\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}\DeclareFontShape{T1}{lmr}{m}{scit}{<->ssub*lmr/m/sc}{}
\usepackage{textcomp}
\usepackage[german,latin,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{paracol}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={August Ferdinand Möbius, Collected Works I to IV (1885 to 1887). Original text with an AI translation into English},
pdfsubject={The four volumes of the Gesammelte Werke of August Ferdinand Möbius: the Barycentric Calculus of 1827 and papers on geometry, the papers on geometry and topology with the surface that has one side, the Textbook of Statics of 1837 with papers, and the Elements of Celestial Mechanics of 1843 with papers on astronomy, lenses, continued fractions and the inversion of series, in German and Latin with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={August Ferdinand Möbius},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\makeatletter\immediate\pdfobj{[0 0 0]}\edef\LightLinks@border{\the\pdflastobj\space 0 R}
\def\Hy@StartlinkName#1#2{\pdfstartlink attr{/Border \LightLinks@border}user{/Subtype/Link/Dest(#2)}\relax}\makeatother
\hypersetup{pageanchor=false}\pdfdecimaldigits=2
\pdftrailerid{}
\makeatletter
\newcommand{\VP}{}\newcommand{\VolNo}{}\newcommand{\BL}{0}
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{\VP#1}{}}\zref@labelbyprops{\VP#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{\VP#1}{abspage}{--}}
\makeatother
\AtBeginDocument{\dimen\footins=690pt\relax}
\newcommand{\NoteDisplays}{\abovedisplayskip=5pt plus 2pt\belowdisplayskip=5pt plus 2pt\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=3pt plus 2pt\relax}
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set}}{\patchcmd{\H@@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set (hyperref)}}{\typeout{NOTES: displays NOT set}}}}\makeatother
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed}}{\patchcmd{\H@@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed (hyperref)}}{\typeout{NOTES: floating penalty NOT changed}}}}\makeatother
\newcommand{\Go}[2]{\hyperlink{\VP#1}{\textcolor{Sea}{#2}}}
\newcommand{\GoG}[2]{{\def\VP{}\Go{#1}{#2}}}
\newcommand{\GoV}[3]{{\def\VP{#1.}\Go{#2}{\mbox{#3}}}}
\newcommand{\Volume}[2]{\clearpage\gdef\VP{#1.}\gdef\VolNo{#1}\gdef\BL{#2}\csname Vol@each@#1\endcsname}\newcommand{\NoVolume}{\clearpage\gdef\VP{}\gdef\VolNo{}\gdef\BL{0}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Moebius-\VP#1,level=\number\numexpr#2+\BL\relax]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\boldmath\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{or}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{or,en}
\csdef{L@or@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\GoG{cover}{\bfseries Möbius\ifx\VolNo\@empty\else\ \VolNo\fi}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\GoG{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\GoG{cover}{\bfseries Möbius\ifx\VolNo\@empty\else\ \VolNo\fi}\quad Editorial appendix\hfil
 \GoG{list-1}{Contents}\quad\ifx\VolNo\@empty\else\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\fi\GoG{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\hfil\sffamily\footnotesize\bfseries\color{Ink}\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 5pt\Rule}
\newcommand{\ContentsLine}{{\sffamily\small\GoG{cover}{Title}\hfill\GoG{list-1}{Contents}\hfill\GoG{edition}{Edition}\hfill\thepage}}
\def\ps@contents{\let\@mkboth\@gobbletwo\let\@oddhead\@empty\let\@evenhead\@empty\def\@oddfoot{\ContentsLine}\let\@evenfoot\@oddfoot}
\newcommand{\ContentsFoot}{}

\newcommand{\PlacePrint}[6]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[14mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3#6}{\ifcsname Vol@#2\endcsname{\scriptsize\csname Vol@#2\endcsname}\,\fi#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NF@place}[3]{\AtKey{\Here-f-#1-#2#3}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}{#3}}}\X}
\newcommand{\NFolio}[2]{\NF@place{#1}{#2}{}}
\newcommand{\NFolioR}[2]{\leavevmode\NF@place{#1}{#2}{r}}
\makeatother
\input{book}
\def\VP{I.}
\UnitName{or}{P}{Front matter\enspace Titelblatt, Vorwort und Inhalt}
\UnitName{or}{B}{Biography\enspace Leben Möbius’, von R. Baltzer}
\UnitName{or}{1.0}{1\enspace Der barycentrische Calcul: Vorrede und Inhalt}
\UnitName{or}{1.1}{1.1\enspace Darstellung des barycentrischen Calculs}
\UnitName{or}{1.2}{1.2\enspace Von den Verwandtschaften der Figuren}
\UnitName{or}{1.3}{1.3\enspace Anwendung auf Kegelschnitte}
\UnitName{or}{2}{2\enspace Zwei geometrische Aufgaben}
\UnitName{or}{3}{3\enspace Schreiben des Herrn Professor Möbius an …}
\UnitName{or}{4}{4\enspace Ueber die Gleichungen, mittelst welcher …}
\UnitName{or}{5}{5\enspace Kann von zwei dreiseitigen Pyramiden …}
\UnitName{or}{6}{6\enspace Von den metrischen Relationen im Gebiete …}
\UnitName{or}{7}{7\enspace Barycentrische Lösung der Aufgabe des …}
\UnitName{or}{8}{8\enspace Ueber eine besondere Art dualer …}
\UnitName{or}{9}{9\enspace Ueber eine allgemeinere Art der …}
\UnitName{or}{10}{10\enspace Ueber die Zusammensetzung unendlich …}
\UnitName{or}{11}{11\enspace Entwickelung einiger trigonometrischer …}
\UnitName{or}{12}{12\enspace Die vom Herrn Dr. Luchterhand am …}
\UnitName{or}{13}{13\enspace Verallgemeinerung des Pascal’schen …}
\UnitName{or}{14}{14\enspace Zu dem Aufsatze des Herrn Dr. Baltzer im …}
\UnitName{or}{15}{15\enspace Ueber die Zusammensetzung gerader Linien …}
\UnitName{or}{16}{16\enspace Die Grassmann’sche Lehre von …}
\UnitName{or}{Anm}{Anmerkungen}
\UnitName{en}{P}{Front matter\enspace Title page, preface and contents}
\UnitName{en}{B}{Biography\enspace Life of Möbius, by R. Baltzer}
\UnitName{en}{1.0}{1\enspace The Barycentric Calculus: preface and contents}
\UnitName{en}{1.1}{1.1\enspace Presentation of the barycentric calculus}
\UnitName{en}{1.2}{1.2\enspace On the relationships of figures}
\UnitName{en}{1.3}{1.3\enspace Application to conic sections}
\UnitName{en}{2}{2\enspace Two Geometrical Problems}
\UnitName{en}{3}{3\enspace Letter from Professor Möbius to the …}
\UnitName{en}{4}{4\enspace On the Equations for Finding, from the …}
\UnitName{en}{5}{5\enspace Can Each of Two Triangular Pyramids Be …}
\UnitName{en}{6}{6\enspace On Metric Relations in Straightedge …}
\UnitName{en}{7}{7\enspace Barycentric Solution of Mr. Clausen’s …}
\UnitName{en}{8}{8\enspace On a Particular Kind of Dual Relations …}
\UnitName{en}{9}{9\enspace On a More General Kind of Affinity of …}
\UnitName{en}{10}{10\enspace On the Composition of Infinitesimal …}
\UnitName{en}{11}{11\enspace Derivation of Some Trigonometric …}
\UnitName{en}{12}{12\enspace The Condition for Five Points to Lie on …}
\UnitName{en}{13}{13\enspace Generalization of Pascal’s Theorem on …}
\UnitName{en}{14}{14\enspace On Dr. Baltzer’s Paper in the 1855 …}
\UnitName{en}{15}{15\enspace On the Composition of Line Segments and …}
\UnitName{en}{16}{16\enspace Grassmann’s Theory of Point Magnitudes …}
\UnitName{en}{Anm}{Notes}
\def\VP{II.}
\UnitName{or}{P}{Front matter\enspace Titelblatt, Vorwort und Inhalt}
\UnitName{or}{1}{1\enspace Ueber eine neue Behandlungsweise der …}
\UnitName{or}{2}{2\enspace Neuer Beweis des in Hamilton’s Lectures …}
\UnitName{or}{3}{3\enspace Entwickelung der Grundformeln der …}
\UnitName{or}{4}{4\enspace Ueber die Grundformen der Linien der …}
\UnitName{or}{5}{5\enspace Selbstanzeige zur Abhandlung: Ueber die …}
\UnitName{or}{6}{6\enspace Ueber die Gestalt sphärischer Curven …}
\UnitName{or}{7}{7\enspace Ueber eine Methode, um von Relationen …}
\UnitName{or}{8}{8\enspace Ueber eine neue Verwandtschaft zwischen …}
\UnitName{or}{9}{9\enspace Ueber die Involution von Puncten in …}
\UnitName{or}{10}{10\enspace Zwei rein geometrische Beweise des …}
\UnitName{or}{11}{11\enspace Die Theorie der Kreisverwandtschaft in …}
\UnitName{or}{12}{12\enspace Ueber imaginäre Kreise}
\UnitName{or}{13}{13\enspace Ueber conjugirte Kreise}
\UnitName{or}{14}{14\enspace Ueber das Gesetz der Symmetrie der …}
\UnitName{or}{15}{15\enspace Ueber symmetrische Figuren}
\UnitName{or}{16}{16\enspace Ueber Erweiterungen des Begriffes der …}
\UnitName{or}{17}{17\enspace Ueber Involutionen höherer Ordnung}
\UnitName{or}{18}{18\enspace Theorie der collinearen Involution von …}
\UnitName{or}{19}{19\enspace Theorie der elementaren Verwandtschaft}
\UnitName{or}{20}{20\enspace Ueber die Bestimmung des Inhaltes eines …}
\UnitName{or}{NI}{Posthumous I\enspace Polyeder und Elementarverwandtschaft}
\UnitName{or}{NII}{Posthumous II\enspace Theorie der symmetrischen Figuren}
\UnitName{en}{P}{Front matter\enspace Title page, preface and contents}
\UnitName{en}{1}{1\enspace On a New Approach to Analytic Spherical …}
\UnitName{en}{2}{2\enspace A New Proof of the Associative Principle …}
\UnitName{en}{3}{3\enspace Derivation of the Fundamental Formulas …}
\UnitName{en}{4}{4\enspace On the Fundamental Forms of Lines of the …}
\UnitName{en}{5}{5\enspace Author’s Notice of the Paper ``On the …}
\UnitName{en}{6}{6\enspace On the Shape of Spherical Curves That …}
\UnitName{en}{7}{7\enspace On a Method for Passing from Relations …}
\UnitName{en}{8}{8\enspace On a New Relationship between Plane …}
\UnitName{en}{9}{9\enspace On the Involution of Points in a Plane}
\UnitName{en}{10}{10\enspace Two Purely Geometrical Proofs of …}
\UnitName{en}{11}{11\enspace The Theory of Circular Transformation in …}
\UnitName{en}{12}{12\enspace On Imaginary Circles}
\UnitName{en}{13}{13\enspace On Conjugate Circles}
\UnitName{en}{14}{14\enspace On the Law of Symmetry of Crystals and …}
\UnitName{en}{15}{15\enspace On Symmetric Figures}
\UnitName{en}{16}{16\enspace On Extensions of the Concept of …}
\UnitName{en}{17}{17\enspace On Involutions of Higher Order}
\UnitName{en}{18}{18\enspace Theory of Projective Involution of Pairs …}
\UnitName{en}{19}{19\enspace Theory of Elementary Relationship}
\UnitName{en}{20}{20\enspace On Determining the Volume of a …}
\UnitName{en}{NI}{Posthumous I\enspace Polyhedra and elementary relationship}
\UnitName{en}{NII}{Posthumous II\enspace Theory of symmetric figures}
\def\VP{III.}
\UnitName{or}{P}{Front matter\enspace Titelblatt, Vorwort und Inhalt}
\UnitName{or}{1.1}{1.1\enspace Lehrbuch der Statik, erster Theil}
\UnitName{or}{1.2}{1.2\enspace Lehrbuch der Statik, zweiter Theil}
\UnitName{or}{2}{2\enspace Beweis eines neuen, von Herrn Chasles in …}
\UnitName{or}{3}{3\enspace Entwickelung der Bedingungen des …}
\UnitName{or}{4}{4\enspace Ueber den Mittelpunct nicht paralleler …}
\UnitName{or}{5}{5\enspace Anwendungen der Statik auf die Lehre von …}
\UnitName{or}{6}{6\enspace Einfacher Beweis des vom Herrn Geh …}
\UnitName{or}{7}{7\enspace Ueber einen Beweis des Satzes vom …}
\UnitName{en}{P}{Front matter\enspace Title page, preface and contents}
\UnitName{en}{1.1}{1.1\enspace Textbook of Statics, part one}
\UnitName{en}{1.2}{1.2\enspace Textbook of Statics, part two}
\UnitName{en}{2}{2\enspace Proof of a New Theorem in Statics …}
\UnitName{en}{3}{3\enspace Derivation of the Conditions of …}
\UnitName{en}{4}{4\enspace On the Center of Nonparallel Forces}
\UnitName{en}{5}{5\enspace Applications of Statics to the Theory of …}
\UnitName{en}{6}{6\enspace Simple Proof of the Theorem in Statics …}
\UnitName{en}{7}{7\enspace On a Proof of the Theorem of the …}
\def\VP{IV.}
\UnitName{or}{P}{Front matter\enspace Titelblatt, Vorwort und Inhalt}
\UnitName{or}{1}{1\enspace Die Elemente der Mechanik des Himmels}
\UnitName{or}{2}{2\enspace Elementare Herleitung des Newton’schen …}
\UnitName{or}{3}{3\enspace Variationum quas elementa motus …}
\UnitName{or}{4}{4\enspace De computandis occultationibus fixarum …}
\UnitName{or}{5}{5\enspace Beitrag zu der Lehre von der Auflösung …}
\UnitName{or}{6}{6\enspace De peculiaribus quibusdam aequationum …}
\UnitName{or}{7}{7\enspace De minima variatione azimuthi stellarum …}
\UnitName{or}{8}{8\enspace Selbstanzeige der vorstehenden …}
\UnitName{or}{9}{9\enspace Beobachtungen auf der Königlichen …}
\UnitName{or}{10}{10\enspace Kurze Darstellung der Haupteigenschaften …}
\UnitName{or}{11}{11\enspace Beiträge zu der Lehre von den …}
\UnitName{or}{12}{12\enspace Entwickelung der Lehre von dioptrischen …}
\UnitName{or}{13}{13\enspace Geometrische Entwickelung der …}
\UnitName{or}{14}{14\enspace Ueber eine besondere Art von Umkehrung …}
\UnitName{or}{15}{15\enspace Geometrische Eigenschaften einer …}
\UnitName{or}{16}{16\enspace Ueber die phoronomische Deutung des …}
\UnitName{or}{17}{17\enspace Ueber eine akustische Aufgabe}
\UnitName{or}{18}{18\enspace Die wahre und die scheinbare Bahn des …}
\UnitName{or}{19}{19\enspace Die Hauptsätze der ASTRONOMIE zum …}
\UnitName{or}{20}{20\enspace Reservefonds einer Lebensversicherung}
\UnitName{or}{21}{21\enspace Geometrische Addition und Multiplication}
\UnitName{or}{22}{22\enspace Entstehung der Schriften, von C. Reinhardt}
\UnitName{or}{23}{23\enspace Chronologisches Verzeichniss}
\UnitName{en}{P}{Front matter\enspace Title page, preface and contents}
\UnitName{en}{1}{1\enspace The Elements of Celestial Mechanics}
\UnitName{en}{2}{2\enspace Elementary Derivation of Newton’s Law …}
\UnitName{en}{3}{3\enspace A New and Easy Derivation of the …}
\UnitName{en}{4}{4\enspace On Calculating Occultations of Fixed …}
\UnitName{en}{5}{5\enspace A Contribution to the Theory of Solving …}
\UnitName{en}{6}{6\enspace An Analytical Investigation of Certain …}
\UnitName{en}{7}{7\enspace On the Minimum Variation of Azimuth for …}
\UnitName{en}{8}{8\enspace Author’s Notice of the Preceding Paper …}
\UnitName{en}{9}{9\enspace Observations at the Royal University …}
\UnitName{en}{10}{10\enspace A Brief Account of the Principal …}
\UnitName{en}{11}{11\enspace Contributions to the Theory of Continued …}
\UnitName{en}{12}{12\enspace Development of the Theory of Dioptric …}
\UnitName{en}{13}{13\enspace Geometrical Development of the …}
\UnitName{en}{14}{14\enspace On a Special Kind of Inversion of Series}
\UnitName{en}{15}{15\enspace Geometric Properties of a Table of …}
\UnitName{en}{16}{16\enspace On the Phoronomic Interpretation of …}
\UnitName{en}{17}{17\enspace On a Problem in Acoustics}
\UnitName{en}{18}{18\enspace The True and Apparent Paths of Halley’s …}
\UnitName{en}{19}{19\enspace The Principal Propositions of Astronomy …}
\UnitName{en}{20}{20\enspace Reserve fund of a life insurance company}
\UnitName{en}{21}{21\enspace Geometric addition and multiplication}
\UnitName{en}{22}{22\enspace Origin of the writings, by C. Reinhardt}
\UnitName{en}{23}{23\enspace Chronological list}
\def\VP{}

\usepackage{onepass}
\begin{document}
\makeatletter\@ifpackagewith{babel}{german}{\shorthandoff{"}}{}\makeatother
\Drop{cover}{0}{August Ferdinand Möbius}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1815 to 1865}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}August Ferdinand Möbius}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Collected Works\par}
\vskip 3.5mm
\noindent{\large\color{Ink}\emph{Gesammelte Werke}, volumes I to IV, edited by R.~Baltzer, F.~Klein and W.~Scheibner\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large Geometry with weights at the corners of a triangle, the relationships of figures, the surface with one side, the statics of forces in space, the motions of the heavens without higher calculus, systems of lenses, and the paper from which the Möbius function comes. Earlier English versions of parts are named at the end.\par}
\vskip 8mm
\noindent\hbox to\linewidth{\Series{READ THE TEXT}\hfil\makebox[22mm][r]{\sffamily\small\color{Ink}Original}\makebox[22mm][r]{\sffamily\small\color{Ink}English}}\par\vskip 5pt\Rule\vskip 5pt
\noindent\hbox to\linewidth{\makebox[11mm][l]{\sffamily\bfseries\color{Ochre}\strut I}\parbox[t]{108mm}{\raggedright\large\Go{I.en-start}{\strut The Barycentric Calculus and Papers on Geometry (1885)\strut}}\hfil\makebox[22mm][r]{\sffamily\Go{I.or-start}{p.~\PageFor{I.or-start}}}\makebox[22mm][r]{\sffamily\Go{I.en-start}{p.~\PageFor{I.en-start}}}}\par\vskip 3.5pt\Rule\vskip 5pt
\noindent\hbox to\linewidth{\makebox[11mm][l]{\sffamily\bfseries\color{Ochre}\strut II}\parbox[t]{108mm}{\raggedright\large\Go{II.en-start}{\strut Papers on Geometry and Topology (1886)\strut}}\hfil\makebox[22mm][r]{\sffamily\Go{II.or-start}{p.~\PageFor{II.or-start}}}\makebox[22mm][r]{\sffamily\Go{II.en-start}{p.~\PageFor{II.en-start}}}}\par\vskip 3.5pt\Rule\vskip 5pt
\noindent\hbox to\linewidth{\makebox[11mm][l]{\sffamily\bfseries\color{Ochre}\strut III}\parbox[t]{108mm}{\raggedright\large\Go{III.en-start}{\strut The Textbook of Statics and Papers (1886)\strut}}\hfil\makebox[22mm][r]{\sffamily\Go{III.or-start}{p.~\PageFor{III.or-start}}}\makebox[22mm][r]{\sffamily\Go{III.en-start}{p.~\PageFor{III.en-start}}}}\par\vskip 3.5pt\Rule\vskip 5pt
\noindent\hbox to\linewidth{\makebox[11mm][l]{\sffamily\bfseries\color{Ochre}\strut IV}\parbox[t]{108mm}{\raggedright\large\Go{IV.en-start}{\strut Celestial Mechanics, Optics and Analysis (1887)\strut}}\hfil\makebox[22mm][r]{\sffamily\Go{IV.or-start}{p.~\PageFor{IV.or-start}}}\makebox[22mm][r]{\sffamily\Go{IV.en-start}{p.~\PageFor{IV.en-start}}}}\par\vskip 3.5pt\Rule\vskip 5pt
\vskip 6mm
\noindent\begin{minipage}[t]{.56\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents}\par\smallskip
\Go{I.en-B}{Life of Möbius, by R. Baltzer}\par\smallskip
\Go{I.en-1.1}{The barycentric calculus (1827)}\par\smallskip
\Go{II.en-11}{Circular transformations (1855)}\par\smallskip
\Go{II.en-19}{Elementary relationship (1863)}\par\smallskip
\Go{II.en-20}{The one-sided surface (1865)}\par\smallskip
\Go{III.en-1.1}{Textbook of Statics (1837)}\par\smallskip
\Go{IV.en-1}{Celestial mechanics (1843)}\par\smallskip
\Go{IV.en-14}{The Möbius function}\par
\end{minipage}\hfill
\begin{minipage}[t]{.40\linewidth}
\Series{TO CONSULT}\par\vskip 7pt
\large\raggedright
Glossary\enspace \Go{I.glossary}{I} $\cdot$ \Go{II.glossary}{II} $\cdot$ \Go{III.glossary}{III} $\cdot$ \Go{IV.glossary}{IV}\par\smallskip
Notation\enspace \Go{I.symbols}{I} $\cdot$ \Go{II.symbols}{II} $\cdot$ \Go{III.symbols}{III} $\cdot$ \Go{IV.symbols}{IV}\par\smallskip
Misprints\enspace \Go{I.misprints}{I} $\cdot$ \Go{II.misprints}{II} $\cdot$ \Go{III.misprints}{III} $\cdot$ \Go{IV.misprints}{IV}\par\smallskip
Notes\enspace \Go{I.after}{I} $\cdot$ \Go{II.after}{II} $\cdot$ \Go{III.after}{III} $\cdot$ \Go{IV.after}{IV}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same place in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\pagestyle{contents}\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The four volumes}
\THead
\par\addvspace{18pt}\Needspace{12\baselineskip}\noindent{\large\color{Ink}Volume I. The Barycentric Calculus and Papers on Geometry (1885)}\par\nobreak\vskip 5pt\Rule
\begingroup\def\VP{I.}%
\URow{P}{}{Titelblatt, Vorwort und Inhalt}{Title page, preface and contents}{\emph{Gesammelte Werke}~I (1885), pp.~V--VIII}
\URow{B}{}{August Ferdinand Möbius. Von Richard Baltzer}{August Ferdinand Möbius. By Richard Baltzer}{\emph{Gesammelte Werke}~I (1885), pp.~IX--XXIV}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{THE BARYCENTRIC CALCULUS (1827)}\par}\nobreak\vskip 5pt\Rule
\URow{1.0}{1}{Der barycentrische Calcul}{The Barycentric Calculus}{Leipzig: Barth, 1827. \emph{Gesammelte Werke}~I (1885), pp.~1--22}
\URow{1.1}{1.1}{Erster Abschnitt. Darstellung des barycentrischen Calculs und einer darauf gegründeten analytischen Geometrie}{Part One. Presentation of the Barycentric Calculus and of an Analytical Geometry Based on It}{Leipzig: Barth, 1827. \emph{Gesammelte Werke}~I (1885), pp.~23--166}
\URow{1.2}{1.2}{Zweiter Abschnitt. Von den Verwandtschaften der Figuren und den daraus entspringenden Classen geometrischer Aufgaben}{Part Two. On Relationships of Figures and the Classes of Geometric Problems That Arise from Them}{Leipzig: Barth, 1827. \emph{Gesammelte Werke}~I (1885), pp.~167--318}
\URow{1.3}{1.3}{Dritter Abschnitt. Anwendung des barycentrischen Calculs auf die Entwickelung mehrerer Eigenschaften der Kegelschnitte}{Part Three. Application of the Barycentric Calculus to Working Out Several Properties of Conics}{Leipzig: Barth, 1827. \emph{Gesammelte Werke}~I (1885), pp.~319--388}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{PAPERS}\par}\nobreak\vskip 5pt\Rule
\URow{2}{2}{Zwei geometrische Aufgaben}{Two Geometrical Problems}{\emph{Beobachtungen auf der Königl. Universitäts-Sternwarte zu Leipzig} (1823). \emph{Gesammelte Werke}~I (1885), pp.~389--398}
\URow{3}{3}{Schreiben des Herrn Professor Möbius an den Herausgeber der Astronomischen Nachrichten}{Letter from Professor Möbius to the Editor of Astronomische Nachrichten}{\emph{Astronomische Nachrichten}~3 (1824). \emph{Gesammelte Werke}~I (1885), pp.~399--404}
\URow{4}{4}{Ueber die Gleichungen, mittelst welcher aus den Seiten eines in einen Kreis zu beschreibenden Vielecks der Halbmesser des Kreises und die Fläche des Vielecks gefunden werden}{On the Equations for Finding, from the Sides of a Polygon to Be Inscribed in a Circle, the Radius of the Circle and the Area of the Polygon}{\emph{Crelle’s Journal}~3 (1828). \emph{Gesammelte Werke}~I (1885), pp.~405--438}
\URow{5}{5}{Kann von zwei dreiseitigen Pyramiden eine jede in Bezug auf die andere um- und eingeschrieben zugleich heissen?}{Can Each of Two Triangular Pyramids Be Both Circumscribed about and Inscribed in the Other?}{\emph{Crelle’s Journal}~3 (1828). \emph{Gesammelte Werke}~I (1885), pp.~439--446}
\URow{6}{6}{Von den metrischen Relationen im Gebiete der Lineal-Geometrie}{On Metric Relations in Straightedge Geometry}{\emph{Crelle’s Journal}~4 (1829). \emph{Gesammelte Werke}~I (1885), pp.~447--480}
\URow{7}{7}{Barycentrische Lösung der Aufgabe des Herrn Clausen in Crelle's Journal 1829 Band 4 p. 391}{Barycentric Solution of Mr. Clausen's Problem in Crelle's Journal, 1829, vol. 4, p. 391}{\emph{Crelle’s Journal}~5 (1830). \emph{Gesammelte Werke}~I (1885), pp.~481--488}
\URow{8}{8}{Ueber eine besondere Art dualer Verhältnisse zwischen Figuren im Raume}{On a Particular Kind of Dual Relations between Figures in Space}{\emph{Crelle’s Journal}~10 (1833). \emph{Gesammelte Werke}~I (1885), pp.~489--515}
\URow{9}{9}{Ueber eine allgemeinere Art der Affinität geometrischer Figuren}{On a More General Kind of Affinity of Geometric Figures}{\emph{Crelle’s Journal}~12 (1834). \emph{Gesammelte Werke}~I (1885), pp.~517--544}
\URow{10}{10}{Ueber die Zusammensetzung unendlich kleiner Drehungen}{On the Composition of Infinitesimal Rotations}{\emph{Crelle’s Journal}~18 (1838). \emph{Gesammelte Werke}~I (1885), pp.~545--570}
\URow{11}{11}{Entwickelung einiger trigonometrischer Formeln durch Hülfe der Lehre von den Doppelschnittsverhältnissen}{Derivation of Some Trigonometric Formulas by Means of the Theory of Cross-Ratios}{\emph{Crelle’s Journal}~24 (1842). \emph{Gesammelte Werke}~I (1885), pp.~571--580}
\URow{12}{12}{Die vom Herrn Dr. Luchterhand am Schlusse des 23ten Bandes mitgetheilte Bedingung, unter welcher fünf Puncte in einer Kugelfläche liegen, aus einem barycentrischen Princip abgeleitet}{The Condition for Five Points to Lie on a Sphere, Reported by Dr. Luchterhand at the End of Volume 23, Derived from a Barycentric Principle}{\emph{Crelle’s Journal}~26 (1843). \emph{Gesammelte Werke}~I (1885), pp.~581--588}
\URow{13}{13}{Verallgemeinerung des Pascal'schen Theorems das in einen Kegelschnitt beschriebene Sechseck betreffend}{Generalization of Pascal's Theorem on the Hexagon Inscribed in a Conic}{\emph{Leipziger Sitzungsberichte}~1 (1847). \emph{Gesammelte Werke}~I (1885), pp.~589--595}
\URow{14}{14}{Zu dem Aufsatze des Herrn Dr. Baltzer im Jahrgang 1855 der Berichte S. 62, die Leibniz'sche Quadratur der Sectoren von Kegelschnitten betreffend}{On Dr. Baltzer's Paper in the 1855 Volume of the Berichte, p. 62, Concerning Leibniz's Quadrature of Sectors of Conic Sections}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~8 (1856). \emph{Gesammelte Werke}~I (1885), pp.~597--600}
\URow{15}{15}{Ueber die Zusammensetzung gerader Linien und eine daraus entspringende neue Begründungsweise des barycentrischen Calculs}{On the Composition of Line Segments and a Resulting New Way to Establish the Barycentric Calculus}{\emph{Crelle’s Journal}~28 (1844). \emph{Gesammelte Werke}~I (1885), pp.~601--612}
\URow{16}{16}{Die Grassmann'sche Lehre von Punctgrössen und den davon abhängenden Grössenformen}{Grassmann's Theory of Point Magnitudes and the Forms of Magnitude That Depend on Them}{\emph{Anhang zu Grassmann’s Geometrische Analyse} (1847). \emph{Gesammelte Werke}~I (1885), pp.~613--633}
\URow{Anm}{}{Anmerkungen}{Notes}{\emph{Gesammelte Werke}~I (1885), p.~634}
\endgroup
\par\addvspace{18pt}\Needspace{12\baselineskip}\noindent{\large\color{Ink}Volume II. Papers on Geometry and Topology (1886)}\par\nobreak\vskip 5pt\Rule
\begingroup\def\VP{II.}%
\URow{P}{}{Titelblatt, Vorwort und Inhalt}{Title page, preface and contents}{\emph{Gesammelte Werke}~II (1886), pp.~V--XI}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{PAPERS}\par}\nobreak\vskip 5pt\Rule
\URow{1}{1}{Ueber eine neue Behandlungsweise der analytischen Sphärik}{On a New Approach to Analytic Spherical Geometry}{\emph{Abhandlungen, herausgegeben von der Jablonowski’schen Gesellschaft} (1846). \emph{Gesammelte Werke}~II (1886), pp.~1--54}
\URow{2}{2}{Neuer Beweis des in Hamilton's Lectures on Quaternions aufgestellten associativen Princips bei der Zusammensetzung von Bögen grösster Kreise einer Kugelfläche}{A New Proof of the Associative Principle Set Out in Hamilton's Lectures on Quaternions for the Composition of Arcs of Great Circles on a Sphere}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~11 (1859). \emph{Gesammelte Werke}~II (1886), pp.~55--70}
\URow{3}{3}{Entwickelung der Grundformeln der sphärischen Trigonometrie in grösstmöglicher Allgemeinheit}{Derivation of the Fundamental Formulas of Spherical Trigonometry in the Greatest Possible Generality}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~12 (1860). \emph{Gesammelte Werke}~II (1886), pp.~71--88}
\URow{4}{4}{Ueber die Grundformen der Linien der dritten Ordnung}{On the Fundamental Forms of Lines of the Third Order}{\emph{Leipziger Abhandlungen math.-phys. Classe}~1 (1852). \emph{Gesammelte Werke}~II (1886), pp.~89--176}
\URow{5}{5}{Selbstanzeige zur Abhandlung: Ueber die Grundformen der Linien der dritten Ordnung}{Author's Notice of the Paper ``On the Fundamental Forms of Lines of the Third Order''}{\emph{Leipziger Sitzungsberichte}~2 (1848). \emph{Gesammelte Werke}~II (1886), pp.~177--182}
\URow{6}{6}{Ueber die Gestalt sphärischer Curven, welche keine merkwürdigen Puncte haben}{On the Shape of Spherical Curves That Have No Special Points}{\emph{Leipziger Sitzungsberichte}~2 (1848). \emph{Gesammelte Werke}~II (1886), pp.~183--188}
\URow{7}{7}{Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen der Planimetrie zu gelangen}{On a Method for Passing from Relations in the Geometry of the Line to Corresponding Theorems in Plane Geometry}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~4 (1852). \emph{Gesammelte Werke}~II (1886), pp.~189--204}
\URow{8}{8}{Ueber eine neue Verwandtschaft zwischen ebenen Figuren}{On a New Relationship between Plane Figures}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~5 (1853). \emph{Gesammelte Werke}~II (1886), pp.~205--218}
\URow{9}{9}{Ueber die Involution von Puncten in einer Ebene}{On the Involution of Points in a Plane}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~5 (1853). \emph{Gesammelte Werke}~II (1886), pp.~219--236}
\URow{10}{10}{Zwei rein geometrische Beweise des Bodenmiller'schen Satzes}{Two Purely Geometrical Proofs of Bodenmiller's Theorem}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~6 (1854). \emph{Gesammelte Werke}~II (1886), pp.~237--242}
\URow{11}{11}{Die Theorie der Kreisverwandtschaft in rein geometrischer Darstellung}{The Theory of Circular Transformation in a Purely Geometrical Exposition}{\emph{Leipziger Abhandlungen math.-phys. Classe}~2 (1855). \emph{Gesammelte Werke}~II (1886), pp.~243--314}
\URow{12}{12}{Ueber imaginäre Kreise}{On Imaginary Circles}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~9 (1857). \emph{Gesammelte Werke}~II (1886), pp.~315--328}
\URow{13}{13}{Ueber conjugirte Kreise}{On Conjugate Circles}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~10 (1858). \emph{Gesammelte Werke}~II (1886), pp.~329--348}
\URow{14}{14}{Ueber das Gesetz der Symmetrie der Krystalle und die Anwendung dieses Gesetzes auf die Eintheilung der Krystalle in Systeme}{On the Law of Symmetry of Crystals and the Application of This Law to the Classification of Crystals into Systems}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~1 (1849). \emph{Gesammelte Werke}~II (1886), pp.~349--360}
\URow{15}{15}{Ueber symmetrische Figuren}{On Symmetric Figures}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~3 (1851). \emph{Gesammelte Werke}~II (1886), pp.~361--372}
\URow{16}{16}{Ueber Erweiterungen des Begriffes der Involution von Puncten}{On Extensions of the Concept of Involution of Points}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~7 (1855). \emph{Gesammelte Werke}~II (1886), pp.~373--382}
\URow{17}{17}{Ueber Involutionen höherer Ordnung}{On Involutions of Higher Order}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~7 (1855). \emph{Gesammelte Werke}~II (1886), pp.~383--408}
\URow{18}{18}{Theorie der collinearen Involution von Punctepaaren in einer Ebene und im Raume}{Theory of Projective Involution of Pairs of Points in a Plane and in Space}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~8 (1856). \emph{Gesammelte Werke}~II (1886), pp.~409--432}
\URow{19}{19}{Theorie der elementaren Verwandtschaft}{Theory of Elementary Relationship}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~15 (1863). \emph{Gesammelte Werke}~II (1886), pp.~433--472}
\URow{20}{20}{Ueber die Bestimmung des Inhaltes eines Polyëders}{On Determining the Volume of a Polyhedron}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~17 (1865). \emph{Gesammelte Werke}~II (1886), pp.~473--512}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{FROM THE PAPERS LEFT AT HIS DEATH}\par}\nobreak\vskip 5pt\Rule
\URow{NI}{}{I. Zur Theorie der Polyëder und der Elementarverwandtschaft}{I. On the Theory of Polyhedra and Elementary Relationship}{\emph{Gesammelte Werke}~II (1886), pp.~513--560}
\URow{NII}{}{II. Theorie der symmetrischen Figuren}{II. Theory of Symmetric Figures}{\emph{Gesammelte Werke}~II (1886), pp.~561--708}
\endgroup
\par\addvspace{18pt}\Needspace{12\baselineskip}\noindent{\large\color{Ink}Volume III. The Textbook of Statics and Papers (1886)}\par\nobreak\vskip 5pt\Rule
\begingroup\def\VP{III.}%
\URow{P}{}{Titelblatt, Vorwort und Inhalt}{Title page, preface and contents}{\emph{Gesammelte Werke}~III (1886), pp.~V--IX}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{TEXTBOOK OF STATICS (1837)}\par}\nobreak\vskip 5pt\Rule
\URow{1.1}{1.1}{Lehrbuch der Statik. Erster Theil}{Textbook of Statics. Part One}{Leipzig: Göschen, 1837. \emph{Gesammelte Werke}~III (1886), pp.~1--270}
\URow{1.2}{1.2}{Lehrbuch der Statik. Zweiter Theil}{Textbook of Statics. Part Two}{Leipzig: Göschen, 1837. \emph{Gesammelte Werke}~III (1886), pp.~271--497}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{PAPERS}\par}\nobreak\vskip 5pt\Rule
\URow{2}{2}{Beweis eines neuen, von Herrn Chasles in der Statik entdeckten Satzes, nebst einigen Zusätzen}{Proof of a New Theorem in Statics Discovered by Mr. Chasles, with Some Additions}{\emph{Crelle’s Journal}~4 (1829). \emph{Gesammelte Werke}~III (1886), pp.~499--506}
\URow{3}{3}{Entwickelung der Bedingungen des Gleichgewichtes zwischen Kräften, die auf einen freien, festen Körper wirken}{Derivation of the Conditions of Equilibrium among Forces Acting on a Free Rigid Body}{\emph{Crelle’s Journal}~7 (1831). \emph{Gesammelte Werke}~III (1886), pp.~507--522}
\URow{4}{4}{Ueber den Mittelpunct nicht paralleler Kräfte}{On the Center of Nonparallel Forces}{\emph{Crelle’s Journal}~16 (1837). \emph{Gesammelte Werke}~III (1886), pp.~523--534}
\URow{5}{5}{Anwendungen der Statik auf die Lehre von den geometrischen Verwandtschaften}{Applications of Statics to the Theory of Geometrical Relationships}{\emph{Crelle’s Journal}~21 (1840). \emph{Gesammelte Werke}~III (1886), pp.~535--566}
\URow{6}{6}{Einfacher Beweis des vom Herrn Geh. Hofrath Schweins im 32. Bande dieses Journals Nr. 25 mitgetheilten statischen Satzes}{Simple Proof of the Theorem in Statics Communicated by Mr. Schweins, Privy Court Councilor, in Vol. 32, No. 25 of This Journal}{\emph{Crelle’s Journal}~36 (1848). \emph{Gesammelte Werke}~III (1886), pp.~567--570}
\URow{7}{7}{Ueber einen Beweis des Satzes vom Parallelogramme der Kräfte}{On a Proof of the Theorem of the Parallelogram of Forces}{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~2 (1850). \emph{Gesammelte Werke}~III (1886), pp.~571--580}
\endgroup
\par\addvspace{18pt}\Needspace{12\baselineskip}\noindent{\large\color{Ink}Volume IV. Celestial Mechanics, Optics and Analysis (1887)}\par\nobreak\vskip 5pt\Rule
\begingroup\def\VP{IV.}%
\URow{P}{}{Titelblatt, Vorwort und Inhalt}{Title page, preface and contents}{\emph{Gesammelte Werke}~IV (1887), pp.~V--XII}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{THE ELEMENTS OF CELESTIAL MECHANICS (1843)}\par}\nobreak\vskip 5pt\Rule
\URow{1}{1}{Die Elemente der Mechanik des Himmels}{The Elements of Celestial Mechanics}{Leipzig: Weidmann, 1843. \emph{Gesammelte Werke}~IV (1887), pp.~1--318}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{PAPERS}\par}\nobreak\vskip 5pt\Rule
\URow{2}{2}{Elementare Herleitung des Newton'schen Gesetzes aus den Kepler'schen Gesetzen der Planetenbewegung}{Elementary Derivation of Newton's Law from Kepler's Laws of Planetary Motion}{\emph{Crelle’s Journal}~31 (1846). \emph{Gesammelte Werke}~IV (1887), pp.~319--324}
\URow{3}{3}{Variationum quas elementa motus perturbati planetarum subeunt nova et facilis evolutio}{A New and Easy Derivation of the Variations Undergone by the Elements of the Perturbed Motion of the Planets}{Leipzig, 1844; \emph{Crelle’s Journal}~32 (1846). \emph{Gesammelte Werke}~IV (1887), pp.~325--342}
\URow{4}{4}{De computandis occultationibus fixarum per planetas}{On Calculating Occultations of Fixed Stars by Planets}{Leipzig, 1815. \emph{Gesammelte Werke}~IV (1887), pp.~343--379}
\URow{5}{5}{Beitrag zu der Lehre von der Auflösung numerischer Gleichungen}{A Contribution to the Theory of Solving Numerical Equations}{\emph{Leipziger Sitzungsberichte, math.-phys. Classe}~4 (1852). \emph{Gesammelte Werke}~IV (1887), pp.~381--386}
\URow{6}{6}{De peculiaribus quibusdam aequationum trigonometricarum affectionibus disquisitio analytica}{An Analytical Investigation of Certain Peculiar Properties of Trigonometric Equations}{Leipzig, 1815. \emph{Gesammelte Werke}~IV (1887), pp.~387--415}
\URow{7}{7}{De minima variatione azimuthi stellarum circulos parallelos uniformiter describentium commentatio}{On the Minimum Variation of Azimuth for Stars Moving Uniformly Along Parallel Circles}{Leipzig, 1816. \emph{Gesammelte Werke}~IV (1887), pp.~417--434}
\URow{8}{8}{Selbstanzeige der vorstehenden Abhandlung von A. F. Möbius über die kleinsten Azimuthsänderungen}{Author's Notice of the Preceding Paper by A. F. Möbius on the Smallest Changes in Azimuth}{\emph{Zeitschrift für Astronomie von Lindenau und Bohnenberger}~3 (1817). \emph{Gesammelte Werke}~IV (1887), pp.~435--440}
\URow{9}{9}{Beobachtungen auf der Königlichen Universitäts-Sternwarte zu Leipzig}{Observations at the Royal University Observatory in Leipzig}{Leipzig, 1823. \emph{Gesammelte Werke}~IV (1887), pp.~441--476}
\URow{10}{10}{Kurze Darstellung der Haupteigenschaften eines Systems von Linsengläsern}{A Brief Account of the Principal Properties of a System of Lenses}{\emph{Crelle’s Journal}~5 (1830). \emph{Gesammelte Werke}~IV (1887), pp.~477--501}
\URow{11}{11}{Beiträge zu der Lehre von den Kettenbrüchen, nebst einem Anhange dioptrischen Inhalts}{Contributions to the Theory of Continued Fractions, with an Appendix on Dioptrics}{\emph{Crelle’s Journal}~6 (1830). \emph{Gesammelte Werke}~IV (1887), pp.~503--539}
\URow{12}{12}{Entwickelung der Lehre von dioptrischen Bildern mit Hülfe der Collineationsverwandtschaft}{Development of the Theory of Dioptric Images by Means of Collineation}{\emph{Leipziger Sitzungsberichte, mathem.-phys. Classe}~7 (1855). \emph{Gesammelte Werke}~IV (1887), pp.~541--568}
\URow{13}{13}{Geometrische Entwickelung der Eigenschaften unendlich dünner Strahlenbündel}{Geometrical Development of the Properties of Infinitely Thin Pencils of Rays}{\emph{Leipziger Sitzungsberichte, math.-phys. Classe}~14 (1862). \emph{Gesammelte Werke}~IV (1887), pp.~569--588}
\URow{14}{14}{Ueber eine besondere Art von Umkehrung der Reihen}{On a Special Kind of Inversion of Series}{\emph{Crelle’s Journal}~9 (1832). \emph{Gesammelte Werke}~IV (1887), pp.~589--612}
\URow{15}{15}{Geometrische Eigenschaften einer Factorentafel}{Geometric Properties of a Table of Factors}{\emph{Crelle’s Journal}~22 (1841). \emph{Gesammelte Werke}~IV (1887), pp.~613--624}
\URow{16}{16}{Ueber die phoronomische Deutung des Taylor'schen Theorems}{On the Phoronomic Interpretation of Taylor's Theorem}{\emph{Leipziger Sitzungsberichte}~1 (1847); \emph{Crelle’s Journal}~36 (1848). \emph{Gesammelte Werke}~IV (1887), pp.~625--630}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{FROM THE PAPERS LEFT AT HIS DEATH}\par}\nobreak\vskip 5pt\Rule
\URow{17}{17}{Ueber eine akustische Aufgabe}{On a Problem in Acoustics}{\emph{Gesammelte Werke}~IV (1887), pp.~631--639}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{PAPERS}\par}\nobreak\vskip 5pt\Rule
\URow{18}{18}{Die wahre und die scheinbare Bahn des HALLEY'SCHEN KOMETEN bei seiner Wiederkunft im Jahre 1835}{The True and Apparent Paths of Halley's Comet at Its Return in 1835}{Leipzig, 1834. \emph{Gesammelte Werke}~IV (1887), pp.~641--642}
\URow{19}{19}{Die Hauptsätze der ASTRONOMIE zum Gebrauche bei seinen Vorlesungen für Gebildete}{The Principal Propositions of Astronomy for Use in His Lectures to an Educated Audience}{Leipzig: Göschen, fourth edition, 1860. \emph{Gesammelte Werke}~IV (1887), pp.~643--644}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{FROM THE PAPERS LEFT AT HIS DEATH}\par}\nobreak\vskip 5pt\Rule
\URow{20}{20}{I. Ueber die Berechnung des Reservefonds einer Lebensversicherungs-Gesellschaft}{I. On Calculating the Reserve Fund of a Life Insurance Company}{\emph{Gesammelte Werke}~IV (1887), pp.~647--658}
\URow{21}{21}{II. Ueber geometrische Addition und Multiplication}{II. On Geometric Addition and Multiplication}{\emph{Gesammelte Werke}~IV (1887), pp.~659--697}
\par\addvspace{14pt}\Needspace{9\baselineskip}{\raggedright\hyphenpenalty10000\noindent\Series{BY CURT REINHARDT}\par}\nobreak\vskip 5pt\Rule
\URow{22}{22}{III. Ueber die Entstehungszeit und den Zusammenhang der wichtigsten Schriften und Abhandlungen von Möbius}{III. On When Möbius's Most Important Writings and Papers Were Written and How They Are Related}{\emph{Gesammelte Werke}~IV (1887), pp.~699--728}
\URow{23}{23}{IV. Chronologisch geordnetes Verzeichniss von Möbius' Gesammelten Werken}{IV. Chronological Register of Möbius's Collected Works}{\emph{Gesammelte Werke}~IV (1887), pp.~729--731}
\endgroup
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{or}{en}{Original}{English}
\bookmark[dest=Moebius-I.or-start,level=0]{AI-transcribed original text}
\Volume{I}{1}
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-1}\BookStart{Erster Band}{I. Band (1885)}
\UnitStart{P}{FRONT MATTER}{Titelblatt, Vorwort und Inhalt}
\Source{\emph{Gesammelte Werke}~I (1885), pp.~V--VIII}
\PaperTitle{\NFolio{MB1}{V}AUGUST FERDINAND MÖBIUS GESAMMELTE WERKE.}
\Center{HERAUSGEGEBEN AUF VERANLASSUNG DER KÖNIGLICH SÄCHSISCHEN GESELLSCHAFT DER WISSENSCHAFTEN.}
\Center{ERSTER BAND}
\Center{MIT EINEM BILDNISSE VON MÖBIUS}
\Center{HERAUSGEGEBEN}
\Center{VON}
\Center{R. BALTZER.}
\Center{LEIPZIG}
\Center{VERLAG VON S. HIRZEL}
\Center{1885.}
\NFolio{MB1}{VII}\Head{\HeadMark{P-h2558}{Inhalt des ersten Bandes}Inhalt des ersten Bandes.}
Vorrede über Möbius von Richard Baltzer, V--XX

\Head{\HeadMark{P-h2560}{Der barycentrische Calcul 1827}Der barycentrische Calcul 1827.}
Vorrede und Inhalt, 1--22

Abschnitt I, 23--166

Abschnitt II, 167--318

Abschnitt III, 319--388

Zwei geometrische Aufgaben 1823. [Beobachtungen auf der Königl. Universitäts-Sternwarte zu Leipzig], 389--398

Brief an Schumacher 1824. [Astronomische Nachrichten Band 3], 399--404

Ueber die Gleichungen, mittelst welcher aus den Seiten eines in einen Kreis zu beschreibenden Vielecks der Halbmesser des Kreises und die Fläche des Vielecks gefunden werden 1828. [Crelle's Journal Band 3], 405--438

Kann von zwei dreiseitigen Pyramiden eine jede in Bezug auf die andere um- und eingeschrieben zugleich heissen? 1828. [Crelle's Journal Band 3], 439--446

Von den metrischen Relationen im Gebiete der Lineal-Geometrie 1829. [Crelle's Journal Band 4], 447--480

Barycentrische Lösung der Aufgabe des Herrn Clausen 1830. [Crelle's Journal Band 5], 481--488

Ueber eine besondere Art dualer Verhältnisse zwischen Figuren im Raume 1833. [Crelle's Journal Band 10], 489--515

Ueber eine allgemeinere Art der Affinität geometrischer Figuren 1834. [Crelle's Journal Band 12], 517--544

Ueber die Zusammensetzung unendlich kleiner Drehungen 1838. [Crelle's Journal Band 18], 545--570

Entwickelung einiger trigonometrischer Formeln durch Hülfe der Lehre von den Doppelschnittsverhältnissen 1842. [Crelle's Journal Band 24], 571--580

\NFolio{MB1}{VIII}Die vom Herrn Dr. Luchterhand am Schlusse des 23. Bandes mitgetheilte Bedingung, unter welcher fünf Puncte in einer Kugelfläche liegen, aus einem barycentrischen Princip abgeleitet 1843. [Crelle's Journal Band 26], 581--588

Verallgemeinerung des Pascal'schen Theorems das in einen Kegelschnitt beschriebene Sechseck betreffend 1847. [Leipziger Sitzungsberichte Band 1], 589--595

Zu dem Aufsatze des Herrn Dr. Baltzer im Jahrgang 1855 der Berichte S. 62, die Leibniz'sche Quadratur der Sectoren von Kegelschnitten betreffend 1856. [Leipziger Sitzungsberichte math.-phys. Classe Band 8], 597--600

Ueber die Zusammensetzung gerader Linien und eine daraus entspringende neue Begründungsweise des barycentrischen Calculs 1844. [Crelle's Journal Band 28], 601--612

Die Grassmann'sche Lehre von Punctgrössen und den davon abhängenden Grössenformen 1847. [Anhang zu Grassmann's Preisschrift: Geometrische Analyse], 613--633

Anmerkungen, 634

\selectlanguage{german}\frenchspacing
\UnitStart{B}{BIOGRAPHY BY RICHARD BALTZER}{Leben Möbius’, von R. Baltzer}
\Source{\emph{Gesammelte Werke}~I (1885), pp.~IX--XXIV}
\PaperTitle{\NFolio{MB1}{IX}August Ferdinand Möbius}
\noindent wurde geboren den 17. November 1790 zu Schulpforta. Er hat seinen Vater, der Tanzmeister an der altberühmten Fürstenschule war, bereits 1793 verloren, erhielt die erste Erziehung von seiner Mutter Johanne Catharine Christiane geb. Keil aus Kötschau und von seinem unverheiratheten Onkel väterlicher Seite, ward Schüler der Schulpforta von 1803 bis 1809, und bezog die Universität Leipzig, um nach dem Rathe eines väterlichen Freundes Jura zu studiren. Bald folgte er ausschliesslich seiner Neigung für die mathematischen Wissenschaften, hörte Vorlesungen des Mathematikers \Sp{von Prasse}, des Physikers \Sp{Gilbert}, besonders des Astronomen \Sp{Mollweide}, von letzterem mit näherer Freundschaft beehrt. Im Mai 1813, unterstützt durch ein Reisestipendium, wandert er aus nach Göttingen, um bei \Sp{Gauss} weitere astronomische Studien zu machen, und kehrt im April 1814, als \Sp{Prasse} in Leipzig gestorben war und durch \Sp{Mollweide} ersetzt werden sollte, nach Leipzig zurück mit der Aussicht, \Sp{Mollweide}'s Nachfolger an der Sternwarte zu werden. Inzwischen findet er sich veranlasst, in Halle eine kleine Lehrerstelle am Pädagogium anzunehmen, und erhält so die Gelegenheit, bei J. F. \Sp{Pfaff} ein Privatissimum über höhere Mathematik zu hören. Es erfolgt nun am 11. December 1814 die Promotion in Leipzig (ohne Dissertation), am 19. April 1815 die Habilitation an der Universität Leipzig auf Grund der mathematischen Abhandlung \emph{De peculiaribus quibusdam aequationum trigonometricarum affectionibus}, ferner in demselben Jahre die Herausgabe der astronomischen Abhandlung \emph{De computandis occultationibus fixarum per planetas}, und am 1. Mai 1816 der Antritt des Amtes als ausserordentlicher Professor der Astronomie und Observator an der Sternwarte zu Leipzig, mit der Abhandlung \emph{De minima variatione azimuthi stellarum circulos parallelos uniformiter describentium} und einer (nicht gedruckten) Rede \emph{De incrementis analyseos per astronomiam subortis}. Der neue Astronom der Sternwarte \NFolio{MB1}{X}wurde sofort durch ein Reisestipendium in den Stand gesetzt, den Seeberg bei Gotha zu besuchen, wo ihm \Sp{Lindenau}'s Freundschaft erwuchs, und die Bekanntschaft mit \Sp{Encke} und \Sp{Nicolai}. Auf der weiteren Reise berührte er Coburg, Nürnberg, Stuttgart, Tübingen, München, Wien, Ofen, und machte die Bekanntschaft mit \Sp{Bohnenberger}, \Sp{Reichenbach}, \Sp{Soldner}, \Sp{Pasquich}, \Sp{Littrow}. Nach der Heimkehr im October 1816 bezog er die Amtswohnung in der Pleissenburg, die er während seines Lebens nicht wieder verlassen sollte. Anfangs stand die Mutter ihm zur Seite, bis sie 1820 durch den Tod ihm entrissen wurde, kurz vor seiner Verheirathung mit Fräulein Dorothea Christiane Johanna Rothe aus Gera, geboren den 26. Juli 1790. In glücklicher Ehe, welche von zwei Söhnen und einer Tochter gesegnet war, lebte er bis zum Tode der geliebten Frau 1859, später verpflegt von einer befreundeten Dame bis zu seinem Tode den 26. September 1868. In den angegebenen Epochen war das stille bescheidene fruchtreiche Gelehrtenleben enthalten, dessen Andenken diese Zeilen gewidmet sind.

Der junge Professor wurde auswärts begehrt als Astronom nach Greifswalde 1816 sogleich nach dem Antritt der Leipziger Professur, und später als Mathematiker nach Dorpat 1819 kurz vor seiner Verheirathung und vor dem Tode der Mutter. In beiden Fällen siegte leicht die Anhänglichkeit an die Heimath und an das gewohnte Dasein über die Anerbietungen von Ehren und auskömmlicheren Verhältnissen. Die Berliner Academie der Wissenschaften ernannte ihn 1829 zu ihrem correspondirenden Mitglied, aber es vergingen darnach noch 15 Jahre, bis eine deutsche Universität den inzwischen hochberühmt gewordenen ausserordentlichen Professor als Ordinarius begehrte. Als die Universität Jena nach \Sp{Fries}' Tode 1844 \Sp{Möbius} berufen hatte, wurde ihm das Verbleiben in der geliebten Heimath erleichtert durch die Verwandlung seiner ausserordentlichen Professur in eine ordentliche Professur der Astronomie und der höheren Mechanik, und durch eine bescheidene Erhöhung seines bis dahin wenig angemessenen Gehaltes.

Die Welt, in der \Sp{Möbius} sich bewegte, war seine Studirstube, seine über derselben wohnende Familie und ein kleiner Kreis von Bekannten und Freunden. Neben seiner Studirstube befand sich sein Auditorium, und in demselben verschlossen in hohen undurchsichtigen Schränken die schöne Bibliothek der Sternwarte. Die Anregung zu seinen Forschungen findet er aber zumeist in dem reichen \NFolio{MB1}{XI}Born seines ursprünglichen Geistes. Seine Anschauungen, die Aufgaben, welche er sich stellt, die Lösungen, welche er findet, haben etwas ungewöhnlich Sinniges, ungesucht Ursprüngliches. Er arbeitet mit ruhiger Stetigkeit, still und einsam, fast verschlossen, bis Alles in die rechte Ordnung gefügt ist. Frei von Ueberhastung, fern von Prunksucht und Anmassung, lässt er die Früchte seines Geistes reifen, bis er nach Horazischer Frist in vollendeter Form sie veröffentlicht. Ganz anders, als es in \Sp{Delambre}'s Bericht über den Astronomen am Hofe des Königs Louis XIV. lautet: la manière de Cassini était d'annoncer longtemps d'avance ses découvertes en les vantant beaucoup sans donner au lecteur le moyen de les apprécier.

Ueberall ist in \Sp{Möbius}' Arbeiten das Bestreben sichtbar, seine Ziele auf kürzesten Wegen, bei geringstem Aufwand von Mitteln, durch die angemessensten Mittel zu erreichen. Nicht nur in den Ergebnissen, welche die mathematischen Wissenschaften bereichern, zeigt sich der Meister, sondern auch in der Auswahl und Handhabung der Mittel, durch welche die Sätze der Wissenschaft begründet und in Verbindung gebracht werden. Grandia parvis ist bei Werken von künstlerischer Vollendung ein besonderer Vorzug, durch welchen die von \Sp{Möbius} verfassten Schriftwerke sich auszeichnen; denselben Vorzug hatten auch die academischen Vorlesungen, in welchen \Sp{Möbius} meist auf engere Gebiete sich beschränkte und durch seine eigenthümlichen Anschauungen anregte. Da es nicht in \Sp{Möbius}' Neigung lag, die mathematische Literatur gleichmässig zu verfolgen, so konnte es in einzelnen Fällen geschehen, dass er auf seinen Wegen fand und für neu hielt, was Andere auf ihren Wegen vor ihm gefunden hatten. Seiner bedächtigen Zurückhaltung und der anspruchslosen Form seiner Mittheilungen ist es zuzuschreiben, dass auch das Entgegengesetzte eintrat, dass Andere in den Fall kamen, da zu ernten, wo \Sp{Möbius} gesäet hatte.

In \Sp{Möbius}' Arbeiten sind vier Zeitabschnitte erkennbar, der erste erstreckt sich von 1817 bis zum Erscheinen des barycentrischen Calculs 1827, der zweite reicht bis zur Statik 1837, der dritte bis zur Mechanik des Himmels 1843, der vierte und letzte umfasst die stattliche Reihe von Abhandlungen, welche in den Schriften der von \Sp{Möbius} mitgegründeten Königl. Sächs. Gesellschaft der Wissenschaften enthalten sind 1846 bis 1865. Aus dem ersten Abschnitt ist zunächst nur eine kleine 1823 veröffentlichte Schrift zu erwähnen, \NFolio{MB1}{XII}»Beobachtungen auf der Leipziger Sternwarte mit Beschreibung der neuen Einrichtung dieser Sternwarte, und einem Anhang geometrischen Inhalts«. Der Anhang zeigt nämlich, dass \Sp{Möbius} 1823 bereits in Besitz seines barycentrischen Calculs und in den zweiten Abschnitt seines Werkes vertieft ist. Die daselbst gestellten neuen geometrischen Aufgaben wurden, wie man durch die Astronomischen Nachrichten erfahren hat, sogleich von \Sp{Gauss} und \Sp{Clausen} besonderer Beachtung gewürdigt.

Der barycentrische Calcul ward 1827 herausgegeben, ein in mehrfacher Hinsicht ganz neues Werk, enthaltend eine neue Art analytischer Geometrie, ferner die darauf gegründete Lehre von den Verwandtschaften der Figuren nebst den daraus entspringenden Classen geometrischer Aufgaben, zuletzt Anwendung des neuen Calculs auf die Entwicklung mehrerer Eigenschaften der Kegelschnitte. Neu und fast befremdend erschien darin zuerst die Bestimmung des Zeichens einer Strecke nach der vorausbestimmten positiven Richtung ihrer Geraden. Ebenso die Bestimmung des Zeichens einer Dreiecksfläche nach dem vorausbestimmten positiven Sinn ihrer Ebene, und die Bestimmung des Zeichens eines Tetraederinhaltes. Man lernte erst später durch \Sp{Möbius} in diesen Bestimmungen die feste Grundlage für den metrischen Theil der Geometrie erkennen, nach welcher \Sp{Carnot} in seiner \emph{géométrie de position} gesucht hatte. Neu und fremd waren ferner gegenüber den gewohnten griechischen und nach \Sp{Descartes} benannten Coordinaten eines Punctes auf 1, 2, 3 Axen die von \Sp{Möbius} erdachten barycentrischen Coordinaten eines Punctes in Bezug auf 2, 3, 4 Fundamentalpuncte, Verhältnisse, durch welche der Punct eindeutig bestimmt wird. Um den Punct \(P\) zu finden, dessen barycentrische Coordinaten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) in Bezug auf die Fundamentalpuncte \(A\), \(B\), \(C\), \(D\) sind, wird die Strecke \(AB\) nach dem Verhältniss \(-\beta:\alpha\) in \(N\) getheilt, dann \(NC\) nach dem Verhältniss \(-\gamma:\alpha+\beta\) in \(\mathrm{O}\), endlich \(OD\) nach dem Verhältniss \(-\delta:\alpha+\beta+\gamma\) in \(P\). Der Punct \(P\) ist alsdann der von \Sp{Archimedes} definirte Schwerpunct, der mit Gewichten, welche wie die Coordinaten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sich verhalten, beschwerten Fundamentalpuncte, und hat als solcher die Eigenschaft: wenn durch \(A\), \(B\), \(C\), \(D\), \(P\) parallele Geraden einer beliebig gegebenen Richtung gehen und von einer beliebig gestellten Ebene in den Puncten \(A'\), \(B'\), \(C'\), \(D'\), \(P'\) geschnitten werden, so sind die parallelen Strecken \(AA'\), \(\ldots\) durch die barycentrische Gleichung verbunden
\NFolio{MB1}{XIII}\[\alpha.AA'+\beta.BB'+\gamma.CC'+\delta.DD'=(\alpha+\beta+\gamma+\delta)PP'.\]
In Folge dieser Gleichung wird die symbolische Formel
\[\alpha A+\beta B+\gamma C+\delta D\]
als »barycentrischer Ausdruck« des Punctes \(P\) gebraucht. Wenn die Coordinaten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) Functionen eines Parameters sind, so liegt der Punct auf einer bestimmten Linie; wenn dieselben von zwei Parametern abhängen, so liegt der Punct auf einer bestimmten Fläche. Die so bestimmten Linien und Flächen sind, wenn die barycentrischen Coordinaten ganze Functionen sind, singuläre Linien und Flächen, und zwar die singulärsten unter den Linien und Flächen, welche einer Ordnung angehören. Durch barycentrischen Calcul werden zunächst Eigenschaften von Linien und Flächen untersucht, ihre unendlichfernen Puncte, die Wendepuncte von Linien, ihre mehrfachen Puncte, ihre Berührungen; insbesondere werden die unebenen Linien dritter Ordnung zum erstenmal in Betracht gezogen.

Die barycentrischen Coordinaten eines Punctes sind die ersten homogenen Coordinaten, welche in die Geometrie eingeführt wurden, und deshalb von besonderer Bedeutung für die historische Betrachtung, obgleich sie alsbald durch homogene Coordinaten und die Einführung der homogenen Gleichungen überboten worden sind. Während nämlich der barycentrische Calcul gedruckt wurde, schrieb \Sp{Plücker}, an \Sp{Gergonne} anknüpfend, mit \Sp{Lamé} und \Sp{Bobillier} in einigen Puncten sich begegnend, seine »Entwickelungen«, in denen die homogenen Coordinaten eines Punctes in Bezug auf 3 Gerade einer Ebene und auf 4 Ebenen mehr und mehr hervortreten. Seitdem nun noch \Sp{Plücker}, anknüpfend an die Lehre von den Enveloppen, die Geometrie durch die von Linien und von Flächen gebildeten Figuren entsprechend den Punctfiguren bereichert hatte, indem er die ebenfalls homogenen Coordinaten einer Geraden in Bezug auf 3 Puncte einer die Gerade enthaltenden Ebene, sowie die homogenen Coordinaten einer Ebene in Bezug auf 4 Puncte hinzufügte; nachdem eine Reihe von Geometern, voran \Sp{Hesse} und \Sp{Cayley}, auf den von \Sp{Plücker} gebahnten Wegen fortgeschritten waren; nachdem endlich \Sp{Plücker} und mit ihm zusammentreffend \Sp{Cayley} noch die homogenen Coordinaten einer Geraden bezogen auf 2 Ebenen (Axen-Coordinaten) oder auf 2 Puncte (Strahlen-Coordinaten) eingeführt hatte, war für die barycentrischen Coordinaten eines Punctes wenig Theilnahme übrig geblieben. Aber die \NFolio{MB1}{XIV}vielfachen Berührungen der \Sp{Plücker}'schen Ergebnisse mit denen des barycentrischen Calculs sind von \Sp{Plücker} selbst nicht verkannt worden.

Durch die barycentrische Bestimmung von Puncten wurde \Sp{Möbius} zur Ausbildung der Lehre von den Verwandtschaften der Punctfiguren geführt, welche in dem zweiten Abschnitt des barycentrischen Calculs dargelegt ist. Collineations-Verwandtschaft hatte er zwei Figuren zugeschrieben, wenn jedem Punct der einen Figur ein Punct der anderen so entspricht, dass je 3 Puncten der einen Figur, welche auf einer Geraden liegen, 3 Puncte der anderen Figur entsprechen, welche ebenfalls auf einer und zwar der entsprechenden Geraden liegen (collineantur). Um diese Verwandtschaft näher zu beleuchten, entwickelt er die Lehre von den Doppelverhältnissen aus 4 Puncten einer Geraden, aus 4 Geraden, welche einer Ebene angehören und einen Punct gemein haben, und aus 4 Ebenen, welche eine Gerade gemein haben; er bildet sein Netz aus 4 Puncten einer Ebene und das Netz aus 5 Puncten des Raumes, und gelangt so zu der bedeutungsvollen Gleichheit der entsprechenden Doppelverhältnisse bei collinearen Figuren.

Die Wirkung dieses Theiles der \Sp{Möbius}'schen Arbeiten auf die weiteren Fortschritte der Geometrie ist unverkennbar, wenn man unter den nächstfolgenden geometrischen Werken \Sp{Steiner}'s systematische Entwickelung 1832, \Sp{Magnus}' Aufgaben 1833, \Sp{Chasles}' Aperçu 1837 betrachtet. Projectivische Gerade und Strahlbüschel sind collineare Figuren von Puncten einer Geraden und von Geraden eines Punctes; anharmonische Function von 4 Puncten einer Geraden ist ihr Doppelverhältniss, Homographie ist das entsprechende griechische Wort für Collineation. Bei Gelegenheit seiner Netze hatte \Sp{Möbius} die Vermuthung ausgesprochen, dass die Fälle, wo bei fortgesetzter Ziehung von Geraden 3 und mehr Puncte auf einer Geraden liegen oder 3 und mehr Gerade sich in einem Puncte schneiden, ohne Rechnung allein durch wiederholte Anwendung eines (früher von \Sp{Desargues} und \Sp{Poncelet} zu demselben Zwecke benutzten) geometrischen Satzes erwiesen werden könnten (Barycentrischer Calcul 207 und 243 Anm.). Auf denselben Satz hat \Sp{Staudt} 1847 die Geometrie der Lage gegründet.

Als neu sind in diesem Abschnitt des barycentrischen Calculs hervorzuheben die Stellung und Lösung von besonderen Aufgaben, welche aus den einzelnen Verwandtschaften von Figuren entspringen, nebst einer Classification der geometrischen Aufgaben; ferner die \NFolio{MB1}{XV}Bemerkungen, dass nicht alle Flächen zweiter Ordnung collinear sind; dass es gleiche und affine Figuren giebt; dass um gleiche und ähnliche Figuren von 3 Dimensionen, welche nicht congruent sind, zur Congruenz zu bringen, Raum von mehr Dimensionen erfordert werde. \Sp{Möbius} hatte wohl nicht erwartet, dass die letztere Bemerkung von der neueren Magie ausgebeutet werden würde.

Der dritte Abschnitt des barycentrischen Calculs ist vorzüglich geeignet, die specifische Mächtigkeit des neuen Instruments ins Licht zu setzen. Es werden Eigenschaften der Kegelschnitte durch barycentrischen Calcul entwickelt, ihrer Puncte und ihrer Tangenten. Dabei werden ausführlich bestimmt der Kegelschnitt von 5 Puncten, die Parabel von 4 Puncten oder Tangenten, der Kegelschnitt von 5 Tangenten; es wird gezeigt, man könne \(\sqrt{\infty}\) gegen 1 wetten, dass 5 auf eine Ebene beliebig hingeworfene Puncte auf einer Hyperbel liegen und nicht auf einer Ellipse. Der barycentrische Calcul soll kein Universalmittel sein; mit welcher Leichtigkeit aber auf bestimmten Aufgabengebieten das neue Werkzeug in der Hand des Meisters arbeitet, ist besonders in den letzten Capiteln dieses Abschnittes bewunderungswürdig. Die Ergebnisse waren theils neu, theils zeigten sie Bekanntes in neuem Zusammenhange und in weiterer Ausführung, insbesondere (ohne Beziehung auf einen zu Grunde gelegten Kegelschnitt und ohne die jetzt üblichen Benennungen) die Reciproke einer Figur von Puncten als Figur von Geraden oder von Ebenen.

Ueber die Aufnahme, welche \Sp{Möbius}' erstes Werk bei den Zeitgenossen gefnnden\Sic{1} hat, liegen mehrfache Zeugnisse vor. Eines der ersten ist die Anzeige des Buches, welche \Sp{Cauchy} in \Sp{Férussac}'s \emph{Bulletin} 1828, p. 77--80 gegeben hat, den Werth des Buches erkennend, Bedenken nicht zurückhaltend. »Il ne nous est pas facile de donner, par forme d'extrait, une idée satisfaisante à nos lecteurs de cet ouvrage, où tout est nouveau, aussi bien la forme que le fond, les idées aussi bien que les notations et les termes. C'est une autre méthode de géométrie analytique, dont les bases sont assurément moins simples; ce n'est que par une étude plus approfondie qu'on peut décider si les avantages de cette méthode en compensent les difficultés.« \Sp{Cauchy} theilt nun den Inhalt des ersten Abschnittes mit, und schliesst den Bericht über die im zweiten Abschnitt vorgetragenen neuen Verwandtschaften mit den Worten: »Il faut être bien sûr qu'on fait faire à la science un grand pas, pour la surcharger de tant de \NFolio{MB1}{XVI}termes nouveaux, et d'exiger des lecteurs qu'ils vous suivent dans des recherches, qui s'offrent à eux avec tant d'étrangeté.« Nach Anführung einiger Sätze des dritten Abschnittes gelangt die Anzeige zu dem Schluss: »On doit penser que l'auteur du calcul barycentrique n'a point eu connaissance de la théorie générale de réciprocité entre les propriétés d'une\Sic{2} système de points et d'un système de lignes, que M. \Sp{Gergonne} a établi\Sic{3}.« Diese Vermuthung war nicht zutreffend, und konnte sofort aus den von \Sp{Möbius} am Schluss der Vorrede zu seinem Buche gemachten Angaben berichtigt werden.

\Sp{Jacobi} und \Sp{Dirichlet} kamen 1829 auf einer Reise nach Leipzig, um den Verfasser des barycentrischen Calculs persönlich kennen zu lernen; in demselben Jahre wählte ihn die Berliner Academie der Wissenschaften zu ihrem correspondirenden Mitgliede. Weiteres Zeugniss geben die Citate bei \Sp{Plücker} in den Analytisch-geometrischen Entwickelungen 1828--1830, und bei \Sp{Steiner} in der Systematischen Entwickelung 1832. \Sp{Steiner} spricht es an mehreren Stellen seines Buches aus, wie sehr er in seinen eigenen Untersuchungen durch \Sp{Möbius}' Arbeiten gefördert worden sei. \Sp{Gauss}, dem das neue Buch anfangs längere Zeit aus den Augen gekommen war, schreibt 1843 Mai 15 an \Sp{Schumacher} (Briefwechsel Bd. 4, p. 147), er habe neuerlich das Buch mit dem Zweifel in die Hand genommen, ob es der Mühe werth sei, eine recht artig ausgesonnene Rechnungsweise sich anzueignen, wenn man durch dieselbe nichts leisten könne, was sich nicht eben so leicht ohne sie leisten lasse; er habe dann bald mit grossem Vergnügen gefunden, dass darin die Quintessenz der Lehre von den Kegelschnitten in nucem gebracht ist, und dass gerade der barycentrische Calcul auf dem leichtesten Wege zur Auflösung aller dahin gehörigen Aufgaben führt. »Ueberhaupt verhält es sich«, fährt \Sp{Gauss} fort, »mit allen solchen neuen Calculs so, dass man durch sie nichts leisten kann, was nicht auch ohne sie zu leisten wäre. Der Vortheil ist aber der, dass, wenn ein solcher Calcul dem innersten Wesen vielfach vorkommender Bedürfnisse correspondirt, jeder der sich ihn ganz angeeignet hat, auch ohne die gleichsam unbewussten Inspirationen des Genies, die niemand erzwingen kann, die dahin gehörigen Aufgaben lösen, ja selbst in verwickelten Fällen gleichsam mechanisch lösen kann, wo ohne eine solche Hülfe auch das Genie ohnmächtig wird. So ist es mit der Erfindung der Buchstabenrechnung überhaupt, so mit der Differentialrechnung gewesen; so ist es auch (wenn auch in partielleren Sphären) \NFolio{MB1}{XVII}mit \Sp{Lagrange}'s Variationsrechnung, mit meiner Congruenzenrechnung und mit \Sp{Möbius}' Calcul. Es werden durch solche Conceptionen unzählige Aufgaben, die sonst vereinzelt stehen und jedesmal neue Efforts (kleinere oder grössere) des Erfindungsgeistes erfordern, gleichsam zu einem organischen Reiche.«

Sogleich nach Vollendung des barycentrischen Calculs zählte das kurz vorher von \Sp{Crelle} 1826 gegründete Journal für Mathematik neben \Sp{Abel}, \Sp{Jacobi}, \Sp{Steiner}, \Sp{Dirichlet}, \Sp{Plücker} auch \Sp{Möbius} zu seinen hervorragendsten Mitarbeitern. Im 3. Band 1828 steht eine durch umfassende Betrachtungen und feine Methoden ausgezeichnete Abhandlung von \Sp{Möbius} zur Lösung der im 2. Band gestellten Aufgabe, aus den Seiten eines in einen Kreis zu beschreibenden Vielecks den Halbmesser des Kreises und die Fläche des Vielecks zu berechnen. Eine Reihe folgender Aufsätze enthält die Darstellung der Verwandtschaften unter Benutzung gemeiner Coordinaten der Puncte 1829, ferner neue Anwendungen des barycentrischen Calculs und der Doppelverhältnisse; dann die Entdeckung, dass von 2 Tetraedern jedes dem anderen um- und eingeschrieben zugleich sein kann, und dass überhaupt eine Figur und ihre Reciproke so beschaffen sein können, dass jeder Punct der Figur auf der ihm entsprechenden Ebene liegt, und die Figur mit ihrer Reciproken zusammen ein sogenanntes Nullsystem bildet (1833). Bemerkenswerth ist ferner die Entdeckung affiner Figuren, welche nicht collinear sind, und deren Puncte sich nur so entsprechen, dass entsprechende Flächeninhalte ein constantes Verhältniss haben (1834). In dieser Abhandlung wird beiläufig ein Satz aus der Lehre von den Functionaldeterminanten bewiesen.

In demselben Zeitabschnitt vollendet \Sp{Möbius} Untersuchungen über Systeme einfacher Linsen, zu welchen er früher durch \Sp{Piola}'s Abhandlung über Fernröhre in den Mailänder Ephemeriden für 1822 angeregt worden war. In einer ersten Abhandlung 1830 werden die für ein System einfacher Linsen geltenden Gleichungen durch Bildung eines Kettenbruchs abgeleitet. In der nächstfolgenden Abhandlung werden auf Grund dieses Zusammenhanges die bekannten Eigenschaften der Kettenbrüche neu entwickelt und ergänzt, wodurch zugleich die Eigenschaften des Linsensystems in einfacherer Weise hervortreten. Durch \Sp{Gauss}' Dioptrische Untersuchungen 1841 und \Sp{Bessel}'s gleichzeitige Abhandlung (Astronomische Nachrichten, Bd. 18, p. 97) wurde festgestellt, dass bei den schönen im Verlauf der Zeit gefundenen Sätzen über Linsensysteme ohne Verlust für ihre Einfachheit \NFolio{MB1}{XVIII}die Dicke der Linsen mit berücksichtigt werden kann. Einen weiteren Schritt vorwärts that \Sp{Möbius} 1855, als er die Eigenschaften eines Systems von endlich dicken Linsen und die Lehre von dioptrischen Bildern überhaupt, statt mit Anwendung von Kettenbrüchen, weit einfacher mittelst der Collinearität ableitete.

Nicht minder feinsinnig und folgenreich sind zwei für sich stehende Arbeiten, welche demselben Zeitabschnitt angehören, über eine besondere Art der Umkehrung der Reihen und über geometrische Eigenschaften einer Factorentafel. Die übrigen Aufsätze aus dieser Zeit stehen in nächster Beziehung zu der Statik, welche \Sp{Möbius} 1837 erscheinen liess. Dazu gehört der Beweis des von \Sp{Chasles} zuerst ohne Beweis veröffentlichten Satzes über den Inhalt des Tetraeders von zwei Kräften, welche die einen starren Körper angreifenden Kräfte zu ersetzen vermögen. In diesem Aufsatze (1829) wird zuerst für den vorliegenden Zweck das Moment der durch die Strecke \(PQ\) ausgedrückten Kraft in Bezug auf die Strecke \(AB\) durch den Inhalt des Tetraeders \(ABPQ\) ausgedrückt. In dem folgenden Aufsatze, 1831, werden die von \Sp{Poinsot} 1806 in die Statik eingeführten couples, unter dem Namen Kräftepaare, benutzt, um für die einen starren Körper angreifenden Kräfte die bekannten Bedingungen des Gleichgewichtes einfach abzuleiten. Andere an die Statik sich anschliessende Aufsätze verbreiten sich über das Gleichgewicht veränderlicher Figuren, welche aber sich ähnlich bleiben oder gleich und affin; über den Mittelpunct nicht paralleler Kräfte, über die Hauptdrehlinie; von besonderem Gewicht ist in dieser Reihe die ebenso geometrische wie mechanische Abhandlung über die Zusammensetzung unendlich kleiner Drehungen.

Das Lehrbuch der Statik, mit welchem \Sp{Möbius} die mathematische Literatur bereichert hat, unterscheidet sich von dem früheren Aufbau dieser Wissenschaft zunächst dadurch, dass sogleich Kräftepaare, welche einen starren Körper angreifen, in Betracht gezogen und nach Aufstellung erforderlicher Axiome die Bedingungen für das Gleichgewicht von Kräftepaaren ermittelt werden. Hieraus ergeben sich dann die Bedingungen für das Gleichgewicht von Kräften, welche einen Punct angreifen, sowie von Kräften, welche einen starren Körper angreifen. Mittelst der Definitionen von Moment eines Paares, von Moment einer Kraft in Bezug auf einen Punct und in Bezug auf eine Strecke (Axe) und von Moment eines Systemes von Kräften werden nun die gesuchten Bedingungen in geometrisch durchsichtiger \NFolio{MB1}{XIX}Weise so dargestellt, dass von der \Sp{Möbius}'schen Statik bis zu der neuerlich entwickelten descriptiven (graphischen) Statik nur ein kurzer Weg zurückzulegen blieb.

Das System von Kräften, welche einen starren Körper angreifend nicht im Gleichgewicht sind, hat aber in Bezug auf eine Strecke ein Moment, welches bei constanter Länge der Strecke abhängt von dem Anfangspunct und von der Richtung der Strecke: demnach werden die Strecken bestimmt, in Bezug auf welche die Momente des Systemes grösste, kleinste, gleiche Werthe haben, oder null sind. Die von einem Puncte ausgehenden Strecken liegen in dem letzten Falle auf einer Ebene, der Nullebene des Punctes, alle Puncte mit ihren Nullebenen bilden ein Nullsystem.

Weitere Untersuchungen betreffen die Frage, wie die Wirkung der einen starren Körper angreifenden Kräfte sich verändert, wenn der Körper durch Rotation und Translation in eine andere Lage übergeführt wird, während die Kräfte ihre Angriffspuncte, Grössen und Richtungen behalten. Hierbei ergeben sich nicht nur der Mittelpunct paralleler Kräfte und eine neue Elementarlehre von dem Schwerpunct eines schweren Körpers, sondern auch im Einklang mit \Sp{Minding}'s gleichzeitigen Resultaten der Mittelpunct von Kräften, die in einer Ebene enthalten sind, ferner die besonderen Geraden, welche bei im Gleichgewicht befindlichen Kräften »Axen des Gleichgewichts«, bei nicht im Gleichgewicht befindlichen Kräften »Hauptaxen des Gleichgewichts« heissen, endlich die Begriffe »Centralpunct, Centrallinie, Centralebene« bei einem System von Kräften. In Folge dieser Betrachtungen wird die Sicherheit des Gleichgewichtes abhängig gemacht von einer ternären quadratischen Form. Functionen der Kräftte\Sic{4} und der Angriffspuncte, welche beim Gleichgewicht grösste oder kleinste Werthe erhalten, und der Satz von den virtuellen Geschwindigkeiten bilden den Schluss des ersten Theiles der Statik. Der zweite Theil enthält eine Fülle von neuen Untersuchungen und schönen Resultaten über das Gleichgewicht verbundener Körper, über die Unbeweglichkeit und die unendlich kleine Beweglichkeit. Dabei wird, um nur Eines zu erwähnen, die Analogie zwischen dem Gleichgewicht an einem Faden und der Bewegung eines Punctes in glänzender Weise durchgeführt und verwerthet.

Während der Ausarbeitung der Statik und in den nächstfolgenden Jahren wurde von \Sp{Möbius} der für Geometrie wie für Mechanik gleich ausgiebige Begriff der »Zusammensetzung oder geometrischen \NFolio{MB1}{XX}Addition« von Strecken und von Polygonflächen ausgebildet, wobei ihm \Sp{Grassmann} und \Sp{Saint-Venant} 1844 begegneten, sowie \Sp{Hamilton}, welcher in seinen Quaternionen 1853 auch die geometrische Summe von Bogen grösster Kreise einer Kugel in Betracht zog. Den Begriff der geometrischen Summe von Strecken, die ihrer Grösse und ihrer Richtung nach gegeben sind, findet man bei \Sp{Argand} 1806, welcher complexe Grössen geometrisch darzustellen beabsichtigte, in der That aber den realen Vector (Modul) einer complexen Zahl, einer Summe, eines Products complexer Zahlen auf einer Ebene construirt hat. Derselbe Begriff tritt deutlicher auf bei \Sp{Bellavitis}, welcher seit 1832 die »Aequipollenz« der geometrischen Summe von Strecken \(AB+BC\) mit der Strecke \(AC\) seinen Ausführungen zu Grunde gelegt hat. Unabhängig von diesen Vorgängen hat \Sp{Möbius} 1844 in \Sp{Crelle}'s Journal Bd. 28 auf elementar-mathematische Weise gezeigt, in welchem Sinne die Strecke \(AB\) beim Calcul durch die Differenz der Puncte \(A-B\) ersetzt werden könne, wodurch er ohne weitere Hülfsmittel zu einer neuen Begründung seines barycentrischen Calculs gelangt. Neben der geometrischen Addition war es auch die von \Sp{Grassmann} ausgebildete geometrische Multiplication, welcher \Sp{Möbius} besondere Aufmerksamkeit zuwendete. Man erkennt dies aus der erläuternden Abhandlung, mit welcher er die Herausgabe von \Sp{Grassmann}'s preisgekrönter geometrischen Analyse 1847 begleitete.

In der 1843 erschienenen Mechanik des Himmels werden zunächst mit Hülfe der geometrischen Addition die Grundbegriffe der Dynamik nebst der Theorie des Schwerpunctes in neuer lichtvoller Weise vorgetragen. Zu der Bahn des bewegten Punctes wird dabei die neue Linie seiner Geschwindigkeiten construirt, welche auch von \Sp{Hamilton} 1846 erfunden und der Hodograph des bewegten Punctes genannt worden ist. Als Vorbereitung zu der Lehre von der Planetenbewegung wird die --- obwohl nur dem Scheine nach --- in der Astronomie veraltete und verachtete Theorie der Epicyclen wieder in's Leben gerufen, weil jede Bewegung eines Punctes durch Zusammensetzung gleichförmiger Kreisbewegungen so nahe als man will dargestellt werden kann. Die ganz leicht sich ergebenden Formeln für die Kräfte, durch welche eine epicyclische Bewegung hervorgebracht wird, sind späterhin das Mittel, durch welches umgekehrt die von den störenden Kräften in den planetarischen Bewegungen bewirkten Ungleichheiten ohne Anwendung weiterer Kunstgriffe bestimmt werden.

\NFolio{MB1}{XXI}In dem letzten Lebensabschnitt sind die Arbeiten theils entstanden theils vollendet worden, welche \Sp{Möbius} in den Schriften der Königl. Sächs. Gesellschaft der Wissenschaften veröffentlicht hat. Die erste dieser Arbeiten ergiebt einen für die Sphärik eingerichteten barycentrischen Calcul und dessen Anwendungen 1846; mit ihr in Verbindung stehen der Aufsatz über sphärische Figuren, welche keine merkwürdigen Puncte haben 1848, und die grosse Abhandlung über die Grundformen der planen Linien 3ter Ordnung 1849. In der letzteren wird statt der Linie 3ter Ordnung ein dieselbe projicirender Kegel oder vielmehr dessen Sphärenschnitt, eine sphärische Linie 3ter Ordnung, in Betracht gezogen, und ohne Rechnung in anschaulicher Weise gezeigt, dass die sphärische Linie drei (reale) Paare von Wendepuncten nebst einer geschlossenen Zwillingscurve hat. Die Zwillingscurve sowie zwei Paare der Wendepuncte können sich in je ein Paar von Puncten zusammenziehen oder die Realität verlieren. Demnach kann die sphärische Linie und die entsprechende Planlinie in fünf verschiedenen Gestalten auftreten, welche unter einander nicht collinear sind, entsprechend den fünf divergenten \Sp{Newton}schen Parabeln.

Diesen Arbeiten folgt die Kreisverwandtschaft in rein geometrischer Darstellung 1853 mit zwei vorbereitenden Aufsätzen 1852/3. \Sp{Möbius} fügt zu seinen collinearen Figuren die kreisverwandten hinzu, deren Puncte einander so entprechen\Sic{5}, dass je vier Puncten der einen Figur, welche auf einem Kreise liegen, Puncte entsprechen, welche ebenfalls auf einem Kreise liegen. Er entwickelt vollständig und einfach die Eigenschaften der Kreisverwandtschaft, die tiefer liegenden mit Hülfe der dazu von ihm ersonnenen Doppelverhältnisse und Doppelwinkel, und bemerkt, dass die Kreisverwandtschaft zu den von \Sp{Magnus} betrachteten Verwandtschaften gehört, bei welchen einer Linie \(n\)ter Ordnung im Allgemeinen eine Linie \(2n\)ter Ordnung entspricht. Dass die durch sogenannte Inversion d. i. durch reciproke Vectoren erzeugten Figuren (\Sp{Liouville}'s Journal 1847 t. 12 p. 265), kreisverwandt sind, war ihm entgangen, und er hatte sich nicht erinnert, dass die Kreisverwandtschaft ein einzelner Fall der allgemeinen Verwandtschaft von Punctfiguren ist, welche durch Conformität (Isogonalität) bezeichnet wird.

Die Sprödigkeit der Krystallographie gegen die geometrischen Umwerbungen hat auch \Sp{Möbius} zu einem krystallographischen Aufsatz gereizt, in welchem er 1849 die Krystalle im Allgemeinen als \NFolio{MB1}{XXII}kaleidoskopische Figuren betrachten, und das System, zu welchem ein Krystall gehört, durch den Spiegelwinkel des Kaleidoskops bestimmen lehrt. Daran anknüpfend giebt er in dem Aufsatz über symmetrische Figuren 1851 eine neue und folgenreiche Definition der Symmetrie nebst weiteren Ausführungen, bei denen er durch das ihm sympathisch geschriebene Mémoire \Sp{Bravais}' (\Sp{Liouville}'s Journal 1849) sich mehrfach unterstützt findet. Es folgen dann die lehrreichen Aufsätze über Involutionen 1853 und 1855/6, welche das damals bekannte Material, jedoch ohne Berücksichtigung dessen, was kurz vorher in der Geometrie der Lage gegeben worden war, auf einfache Weise darstellen, und den Begriff der Involution von Puncten mit dem neuen Begriff der Symmetrie in Verbindung setzen, und denselben nach mehreren Seiten erweitern.

Die Aufsätze über imaginäre Kreise 1857 und über conjugirte Kreise 1858 beziehen sich auf die von \Sp{Chasles} 1852 in der Géom. supér. art. 778 ff. gegebenen Untersuchungen, und eröffnen, ausgehend von der Bestimmung eines Kreises durch seine von \Sp{Möbius} so genannten zwei Scheitel, eine Reihe neuer Aussichten. In dem Bericht 1859 erscheint der neue Beweis eines \Sp{Hamilton}'schen Satzes über geometrische Addition von Bogen grösster Kreise einer Kugel, und der Bericht 1860 giebt die Entwickelung der Grundformeln der sphärischen Trigonometrie bei unbeschränkten Seiten und Winkeln, unabhängig von dem, was \Sp{Gauss} in den Anmerkungen zu der \Sp{Schumacher}'schen Uebersetzung von \Sp{Carnot}'s Géom. de position (\Sp{Gauss} Werke 4 p. 401) zur Erledigung dieser Frage mitgetheilt hatte. Die Eigenschaften unendlich dünner Strahlenbündel, welche \Sp{Kummer} 1860 in seiner Abhandlung über geradlinige Strahlensysteme bekannt gemacht hatte, werden von \Sp{Möbius} in dem Bericht 1862 einfach und anschaulich vorgetragen, indem er von einer rein geometrischen Definition eines unendlich dünnen Strahlenbündels ausgehend statt des Calculs die geometrische Betrachtung eintreten lässt.

Die beiden letzten Arbeiten, welche \Sp{Möbius} 1863 und 1865 erscheinen liess, sind hervorragend durch Erfindung und Scharfsinn, und erfordern auch bei dem Leser ein nicht gewöhnliches Mass von Vorstellungskraft. Die erste dieser Arbeiten giebt die Theorie einer neuen Verwandtschaft von Punctfiguren, Elementarverwandtschaft genannt, so weit abgelöst von Metrik, dass je zwei einander unendlich nahen Puncten (einem Linienelement) der einen Figur zwei Puncte der anderen Figur entsprechen, welche ebenfalls einander unendlich \NFolio{MB1}{XXIII}nahe sind. Eine Planfigur mit mehreren Rändern (geschlossene Grenzlinien, deren keine sich selbst oder eine andere Grenzlinie schneidet) und eine andere Planfigur mit eben so viel Rändern sind elementarverwandt. Ein zusammenhängendes Stück Fläche mit \(n\) Rändern dient als eine »Grundform \(n\)ter Classe«, eine geschlossene Fläche wird durch parallele Ebenen in Grundformen bestimmter Classen zerlegt; demgemäss wird für eine durch Grundformen von gegebenen Classen ausgedrückte geschlossene Fläche die Classenzahl berechnet. Die gefundene Gleichung führt zu einem gewichtigen Satze über die aus einem Puncte zu der Fläche gezogenen Normalen, und wird schliesslich übergeleitet in die \Sp{Euler}'sche Gleichung, welche die Anzahlen der Ecken, Flächen und Kanten eines Polyeders erster Classe verbindet. In wie weit von diesen Untersuchungen die \Sp{Riemann}'sche Bestimmung des \((2p+1)\)fachen Zusammenhanges einer geschlossenen Fläche durch Querschnitte derselben (Grundlagen 1851 Art. 6 und \Sp{Crelle}'s Journal 1857 Bd. 54 p. 133) berührt wurde, ist wie es scheint \Sp{Möbius} unbekannt geblieben.

Die letzte Arbeit über die Polyeder enthält zunächst zwei neue Entdeckungen ersten Ranges: das Gesetz der Kanten bei ordinären Polyedern, wovon eine Andeutung bereits in der Statik \GoV{III}{or-1.1-s55}{§. 55} zu finden ist, und die Existenz von extraordinären Polyedern ohne Rauminhalt, bei denen das Gesetz der Kanten nicht erfüllt ist. Das einfachste unter den neuen \Sp{Möbius}'schen Polydern\Sic{6} hat zehn Dreiecke, sechs fünfkantige Ecken, und nicht vierzehn sondern fünfzehn Kanten; dasselbe ist zweiseitig\Sic{7}, so dass man auf seiner Oberfläche fortgehend anf\Sic{8} die conträre Seite eines Dreiecks, von dem man ausging, gelangen kann. Der Rest der Abhandlung handelt von dem Inhalt eines planen Polygons und eines Polyeders auch bei sich selbst schneidenden Begrenzungen, und bestimmt den Inhalt nicht nur durch die Eckpuncte, wie aus dem barycentrischen Calcul grossentheils bekannt war, sondern auch auf ganz neue reciproke Weise durch die Geraden der Polygonseiten und durch die Ebenen der Polyederflächen. Dass solche Schöpfungen zuerst eine Zeit lang unbeachtet oder nicht hinreichend gewürdigt bleiben konnten, mag zum Theil der anspruchslosen Form zugeschrieben werden, in welcher \Sp{Möbius} seine tiefen und neuen Gedanken veröffentlichte.

Im Anfang des Jahrhunderts, an dessen Spitze \Sp{Gauss} steht, waren es fast nur Astronomen, welche in Deutschland die Mathematik lebendig erhielten und förderten. Erst in dem nächsten Zeitabschnitt, \NFolio{MB1}{XXIV}welchen \Sp{Humboldt}'s mächtiger Einfluss bezeichnet, drang im neuen Centrum deutscher Wissenschaft die Erkenntniss durch, dass daselbst junge Kräfte vorhanden waren, geeignet, in der mathematischen Forschung ein frisches Leben hervorzurufen. Diese Erkenntniss fand in der Gründung des Journals für Mathematik durch \Sp{Crelle} 1826 ihren Ausdruck, und gewann sogleich feste Gestalt, als in den ersten Bänden des Journals \Sp{Abel}, \Sp{Jacobi}, \Sp{Steiner}, \Sp{Poncelet}, \Sp{Clausen}, \Sp{Gauss}, \Sp{Dirichlet}, \Sp{Möbius}, \Sp{Plücker}, \Sp{Gudermann} auftraten. Dem gewaltigen Aufschwung der Analysis steht in der ersten Hälfte unseres Jahrhunderts ein nicht geringerer Fortschritt der Geometrie zur Seite, bezeichnet durch die Reihe \Sp{Dupin}, \Sp{Gergonne}, \Sp{Brianchon}, \Sp{Poncelet}, Disquisitiones generales circa superficies curvas, mit der Fortsetzung \Sp{Möbius}, \Sp{Plücker}, \Sp{Steiner}, \Sp{Chasles}, \Sp{Staudt}.

Welchen Antheil \Sp{Möbius} an der Vertiefung der geometrischen Grundbegriffe und an der Aufschliessung neuer Gebiete für die geometrische Forschung gehabt hat, davon legt der vorstehende Bericht über die von ihm hinterlassenen Werke Zeugniss ab. Die kommenden Geschlechter haben die in diesen Werken liegenden Keime weiter zu entfalten, und werden mit uns in unserem Astronomen \Sp{Möbius} einen hervorragenden Mathematiker deutscher Nation und einen hervorragenden Geometer aller Nationen verehren. Die Königl. Gesellschaft der Wissenschaften zu Leipzig hat beschlossen, die gesammelten Werke Werke\Sic{9} \Sp{Möbius}' neu herauszugeben; sie hat mit der Ausführung ihres Beschlusses die Herren Collegen \Sp{Klein}, \Sp{Scheibner} und den Unterzeichneten beauftragt. Die vorliegende Ausgabe ist demgemäss veranstaltet worden; den ersten Band, den barycentrischen Calcul und eine Reihe geometrischer Abhandlungen enthaltend, hat der Unterzeichnete besorgt; den zweiten und den dritten Band, eine zweite Reihe mathematischer Abhandlungen und die Statik enthaltend, hat Herr \Sp{Klein} übernommen, den vierten Band, astronomische Abhandlungen und die Mechanik des Himmels enthaltend, Herr \Sp{Scheibner}. Das dem Meister aus seinen Werken errichtete Denkmal sei den Mitstrebenden und den Nachkommenden eine Quelle der Erkenntniss und der Erhebung.

\Right{Richard Baltzer.}
\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{1.0}{Der barycentrische Calcul, 1827}
\UnitStart{1.0}{No. 1}{1. Der barycentrische Calcul: Vorrede und Inhalt}
\Source{Leipzig: Barth, 1827. \emph{Gesammelte Werke}~I (1885), pp.~1--22}
\PaperTitle{\NFolio{MB1}{1}Der barycentrische Calcul}
\Center{ein neues Hülfsmittel}
\Center{zur}
\Center{analytischen Behandlung der Geometrie}
\Center{dargestellt}
\Center{und insbesondere}
\Center{auf die Bildung neuer Classen von Aufgaben und die Entwickelung mehrerer Eigenschaften der Kegelschnitte}
\Center{angewendet}
\Center{von}
\Center{August Ferdinand Möbius}
\Center{Professor der Astronomie zu Leipzig.}
\Center{Leipzig}
\Center{Verlag von Johann Ambrosius Barth}
\Center{1827.}
\NFolio{MB1}{3}\Center{Sr. Excellenz}
\Center{dem}
\Center{wirklichen Herrn Geheimen Rathe und Minister}
\Center{Freiherrn von Lindenau}
\Center{Vice-Landschafts-Director zu Altenburg, des Grossherzoglich Weimarischen Falken-Ordens Grosskreuz, des Königl. Sächsischen Civil-Verdienst-Ordens Comthur, des Kaiserl. Russischen Wladimir- und des Königl. Preussischen Johanniter-Ordens Ritter}
\Center{widmet diese Schrift}
\Center{als Zeichen}
\Center{seiner tiefsten und dankbarsten Verehrung}
\Center{der Verfasser.}
\NFolio{MB1}{5}\Head{\HeadMark{1.0-h22}{Vorrede}Vorrede.}
Es ist bekannt, dass die der Mechanik zugehörige Lehre vom Schwerpuncte schon oftmals als Hülfsmittel zur Erfindung rein geometrischer Wahrheiten benutzt worden ist. Die frühesten Versuche sind unstreitig die mechanische Quadratur der Parabel von \Sp{Archimedes} und der schon in des \Sp{Pappus} mathematischen Sammlungen sich vorfindende, jetzt unter dem Namen der \Sp{centrobaryschen} oder \Sp{Guldin}'s Regel bekannte Satz. Mit Uebergehung späterer Bemühungen dieser Art, die, wie die eben gedachten, hauptsächlich die Quadratur und Cubatur von Flächen und Körpern zu ihrem Zwecke haben, erwähne ich nur aus den letzten Zeiten die Mathematiker \Sp{Carnot} und \Sp{L'Huilier}. Beide\Fn{\Sp{Carnot} in seiner \emph{Géométrie de position}, \Sp{L'Huilier} in seinen \emph{Elémens d'analyse géométrique et d'analyse algébrique.}} suchen den Schwerpunct in das Gebiet der niedern Geometrie zu ziehen, indem sie nicht sowohl von Körpern, Flächen und Linien, als vielmehr bloss von einem Systeme gewichtiger Puncte den Schwerpunct betrachten, ihn selbst aber, um alle Vorstellungen des Mechanischen zu beseitigen, den Punct der mittlern Entfernungen nennen, weil nämlich sein Abstand von irgend einer Ebene gleich der mittlern Entfernung aller Puncte des Systems von derselben Ebene ist. Die Bereicherungen, welche sie dadurch der Geometrie verschafft haben, sind allgemein anerkannt.

Von demselben elementaren und rein geometrischen Begriffe des Schwerpuncts gehen auch die vorliegenden Untersuchungen aus. Die erste Veranlassung hierzu war die Erwägung der Fruchtbarkeit \NFolio{MB1}{6}des Satzes, dass jedes System gewichtiger Puncte nur \Sp{einen} Schwerpunct hat, und dass daher, in welcher Folge man auch die Puncte nach und nach in Verbindung bringt, zuletzt doch immer ein und derselbe Punct gefunden werden muss. Die einfache Art, womit ich dadurch, mehrere geometrische Sätze zu beweisen, mich im Stande sah, bewog mich, zu noch grösserer Vereinfachung solcher Untersuchungen einen dafür passenden Algorithmus auszumitteln.

Das Gleichgewicht, um mich der Sprache der Mechanik zu bedienen, drückte ich durch das Gleichheitszeichen aus, auf dessen eine Seite ich die Puncte des Systems mit ihren Gewichten, auf die andere Seite aber den Schwerpunct des Systems mit einem Gewichte setzte, welches der Summe jener Gewichte gleich war. Das auf solche Weise dargestellte Gleichgewicht musste nun fortbestehen, wenn entweder alle Gewichte in gleichen Verhältnissen vergrössert oder verringert wurden, oder wenn Puncte mit ihren Gewichten von der einen auf die andere Seite mit dem entgegengesetzten Zeichen (d. h. in entgegengesetzter Richtung wirkend) gebracht, oder wenn endlich mit beiden Seiten neue in Gleichgewicht stehende Systeme verbunden wurden; Operationen, die, wie man sieht, den gewöhnlichen Verrichtungen der Algebra vollkommen analog waren.

Die Bemerkung, dass irgend dreien Puncten einer Ebene immer solche Gewichte beigelegt werden können, dass ein gegebener vierter Punct der Ebene als Schwerpunct derselben betrachtet werden kann, und dass diese drei Gewichte in Verhältnissen zu einander stehen, die aus der gegenseitigen Lage der vier Puncte nur auf \Sp{eine} Weise bestimmbar sind, führte mich weiter zu einer neuen Methode, die Lage von Puncten in einer Ebene zu bestimmen. Die drei Puncte, welche somit zur Bestimmung aller übrigen dienten, nannte ich \Sp{Fundamentalpuncte}, die sie verbindenden Geraden \Sp{Fundamentallinien}, und das von ihnen gebildete Dreieck das \Sp{Fundamentaldreieck}; die Verhältnisse aber, die für den zu bestimmenden Punct zwischen den Gewichten der Fundamentalpuncte oder ihren \Sp{Coefficienten}, wie ich die Gewichte von jetzt an hiess, stattfinden müssen, waren die Coordinaten dieses Punctes. Auf ähnliche Art verfuhr ich zur Bestimmung eines Punctes im Raume, wo vier \Sp{Fundamentalpuncte} nöthig waren, und es daher sechs \Sp{Fundamentallinien} und eine \Sp{Fundamentalpyramide} gab.

Die Fundamentallinien waren bei dieser Bestimmungsart offenbar dasselbe, was bei der gewöhnlichen Methode der parallelen \NFolio{MB1}{7}Coordinaten die Axen sind. Jeder der Fundamentalpuncte aber war einem Anfangspuncte der Coordinaten analog, so dass folglich das Fundamentaldreieck der Ebene oder die Fundamentalpyramide des Raums als die Vereinigung drei oder vier solcher Axensysteme anzusehen waren, dergleichen bei der gewöhnlichen Coordinatenmethode auf einmal nur eines berücksichtigt werden kann (\Go{or-1.1-s126}{§. 126}). Diese Vereinigung mehrerer Axensysteme konnte aber nicht anders als vortheilhaft sein, da jedes neue Axensystem eine neue Ansicht der Figur gewährt und damit zu neuen Eigenschaften derselben hinführt. Auch gesellte sich noch zu diesem Vortheile die grosse Einfachheit, womit sich die Veränderung der anfangs gewählten Fundamentalpuncte bewerkstelligen liess (\Go{or-1.1-s35}{§. 35}).

Ein Hauptgegenstand der analytischen Geometrie sind die Eigenschaften krummer Linien und Flächen. Um auch diese mit \Sp{barycentrischer} Rechnung behandeln zu können, war es nöthig, die Coefficienten der Fundamentalpuncte nicht mehr constant, sondern veränderlich zu nehmen. Waren die Coefficienten der drei Fundamentalpuncte einer Ebene oder der vier Fundamentalpuncte des Raums Functionen einer veränderlichen Grösse, so bildeten alle die Schwerpuncte, die ich erhielt, indem ich der Veränderlichen nach und nach alle möglichen Werthe beilegte, eine Linie in der Ebene oder im Raume, und zwar eine gerade Linie, wenn die Coefficienten lineäre Functionen der Veränderlichen, eine Linie der zweiten Ordnung, wenn sie quadratische Functionen waren, u. s. w. Einer nähern Betrachtung unterwarf ich die Linien der zweiten Ordnung oder die Kegelschnitte, und ich hoffe, dass die neuen analytischen Ausdrücke für dieselben und die Art, wie daraus theils schon bekannte, theils mehrere neue Eigenschaften dieser Curven entwickelt worden sind, dem Leser nicht unangenehm sein werden. Auch die Lehre von der Berührung und den merkwürdigen Puncten krummer Linien ist mit einiger Ausführlichkeit behandelt worden, die, wenn sie zu gross scheinen sollte, durch die Einfachheit, womit sich alle diese Gegenstände der barycentrischen Methode unterwerfen lassen, zu entschuldigen sein möchte.

Wurden die Coefficienten der vier Fundamentalpuncte des Raums als Functionen zweier Veränderlichen genommen, so ergab sich der Ausdruck einer Fläche. Diese Fläche war eine Ebene bei Functionen von lineärer Form. Noch quadratische Glieder mussten in den Coefficienten vorkommen, wenn die Fläche von der zweiten Ordnung \NFolio{MB1}{8}sein sollte, etc. Unter den dahin gehörigen Untersuchungen, erlaube ich mir, insbesondere auf den in \Go{or-1.1-s108}{§. 108} vorgetragenen Satz, die Berührung krummer Flächen mit Ebenen betreffend, und die in \Go{or-1.1-s109}{§. 109} daraus abgeleiteten Eigenschaften der Krümmungshalbmesser etc. aufmerksam zu machen\Fn{Wiewohl ich zu diesem Satze und den daraus zu ziehenden Folgerungen bei Anstellung eigener Untersuchungen gelangte, so fand ich doch später, kurz vor dem Drucke meines Buchs, dass schon \Sp{Dupin} denselben Satz, in Verbindung mit seiner sehr umfassenden Theorie der conjugirten Tangenten, aufgestellt hatte. \Sp{Dupin} \emph{Développements de Géométrie}. Paris 1813. Pag. 149. Da aber demungeachtet diese Behandlungsart der Berührung nicht allzubekannt sein dürfte, so schien es mir passend, sie bei dieser Gelegenheit, jedoch in der Form, wie ich sie noch vor der Bekanntschaft mit \Sp{Dupin}'s Werke abgefasst, hier mitzutheilen. \NPar Mit diesen Eigenschaften der Berührung hängen die Beiwörter \Sp{elliptisch} und \Sp{hyperbolisch} zusammen, wodurch ich die Hyperboloide und die Paraboloide (welche nebst dem Ellipsoid die drei Hauptarten von Flächen der zweiten Ordnung ausmachen), unterschieden habe. Das elliptische Hyperboloid wird nämlich, ebenso wie das elliptische Paraboloid, von einer Ebene, welche mit einer berührenden Ebene parallel ist, in einer Ellipse, und das hyperbolische Hyperboloid, ebenso wie das hyperbolische Paraboloid, von einer solchen Ebene in einer Hyperbel geschnitten. Doch muss ich hinzufügen, dass ich zu diesen ganz sachgemässen Benennungen, statt welcher ich früher andere gebraucht hatte, erst durch \Sp{Dupin} veranlasst worden bin. \emph{Développements de Géométrie}, pag. 50.}.

Das Bisherige ist ein kurzer Abriss einer analytischen Geometrie, wo statt der Methode der parallelen Coordinaten die barycentrische Bestimmung durch Fundamentalpuncte angewendet ist. Um die auf letzterem Wege erhaltenen Resultate mit denen, welche die erstere Methode gibt, vergleichen zu können, habe ich zum Schlusse des ersten Abschnitts den Zusammenhang zwischen beiden Methoden angegeben, und gezeigt, wie man von dem barycentrischen Ausdrucke einer Curve oder Fläche zu ihrer Gleichung zwischen parallelen Coordinaten, und umgekehrt, übergehen kann.

Ein Umstand, der sich bei diesem wechselseitigen Uebergange insbesondere der Beachtung darbietet, besteht darin, dass sowohl in die gesuchte Gleichung als in die Coefficienten des verlangten Ausdrucks die Coordinaten der Fundamentalpuncte mit hineinkommen, während die Coefficienten der bisher behandelten Ausdrücke von diesen Coordinaten ganz unabhängig waren, und dabei allerdings auch alle durch diese Coordinaten ausdrückbaren Grössen, wie z. B. die Verhältnisse zwischen den gegenseitigen Abständen der Fundamentalpuncte, \NFolio{MB1}{9}die von den Fundamentallinien gebildeten Winkel etc. gar nicht in Rechnung kommen konnten. Wiewohl ich nun hierdurch hätte veranlasst werden können, durch Einführung jener Coordinaten oder von ihnen abhängiger Grössen, den barycentrischen Calcul auf alle Arten geometrischer Untersuchungen anzuwenden, so sah ich doch bald, dass man alsdann oft eine verwickeltere Rechnung haben würde, als beim Gebrauche der gewöhnlichen Coordinatenmethode; da hingegen alle durch den barycentrischen Calcul zu erhaltenden Resultate, wobei die gegenseitige Lage der Fundamentalpuncte nicht berücksichtigt wird, meistentheils leichter auf diese Weise, als mit Anwendung paralleler Coordinaten, gefunden werden können.

Hiernach liess ich also den barycentrischen Calcul in seiner Unabhängigkeit von der Lage der Fundamentalpuncte, wo er nur auf eine gewisse Classe von Untersuchungen anwendbar ist, auf Untersuchungen aber, die zum Ersatz dieser Beschränktheit an sich selbst von desto allgemeinerer Natur sind. Denkt man sich nämlich alle Puncte einer Figur durch die Coefficienten gewisser Fundamentalpuncte gegeben, so werden alle durch diese Coefficienten ausdrückbaren Relationen auch bei jeder anderen Figur vorhanden sein, die man mit denselben Coefficienten, aber nach Belieben anders gewählten Fundamentalpuncten, construirt. Man sieht augenblicklich, dass zwei solche Figuren einander nicht \Sp{ähnlich} sind, sondern in einer allgemeineren Beziehung zu einander stehen. Es ergab sich mir, dass diese Beziehung einerlei sei mit derjenigen, welche von \Sp{Euler} in seiner \emph{Introductio} \Sp{Affinität} genannt wird\Fn{In Bezug auf das in \Go{or-1.2-s147}{§. 147} darüber Gesagte können noch verglichen werden \Sp{Kästner}'s \emph{Anfangsgründe der Analysis endlicher Grössen}. 3. Aufl. S. 248, wo \Sp{Kästner} durch \Sp{Euler}'s unrichtige Ansicht verführt, von der Affinität überhaupt keinen grossen Nutzen sehen will.}.

Zugleich aber wurde ich dadurch bewogen, noch mehrere dergleichen Beziehungen zwischen Figuren auszumitteln, und somit entstand der zweite Abschnitt meines Buchs, welcher von den \Sp{geometrischen Verwandtschaften} handelt, einer Lehre, welche in dem hier gebrauchten Sinne die Grundlage der ganzen Geometrie in sich fasst, die aber auch eine der schwierigsten sein möchte, wenn sie in völliger Allgemeinheit und erschöpfend vorgetragen werden soll. Im Gegenwärtigen sind nur die einfachsten Arten der \NFolio{MB1}{10}Verwandtschaften betrachtet worden, diejenigen nämlich, welche auch in der niederen Geometrie in Anwendung kommen können.

Der Hauptnutzen dieser der niederen Geometrie angehörigen Verwandtschaften besteht aber darin, dass jede derselben zu einer besonderen Classe von Aufgaben hinführt, wo aus gewissen in hinreichender Anzahl gegebenen Stücken einer Figur ein oder mehrere andere Stücke gefunden werden sollen. --- Von diesen Aufgaben scheint man bisher bloss diejenigen gekannt zu haben, welche aus der \Sp{Gleichheit und Aehnlichkeit}, als der einfachsten Verwandtschaft, ihren Ursprung ziehen, und wonach bei einem Systeme von \(n\) Puncten in einer Ebene oder im Raume aus \(2n-3\) oder \(3n-6\) von einander unabhängigen Stücken alle übrigen sich finden lassen; der bekannte Grundsatz der Trigonometrie, Polygonometrie und Polyedrometrie. Die Aufgaben, zu denen die \Sp{Aehnlichkeit} allein führt, sind hiervon nicht wesentlich unterschieden. Wohl aber gelangt man zu Aufgaben ganz anderer Art durch die \Sp{Affinität} und durch die \Sp{Gleichheit}, welche letztere eine ebenso specielle Art von der Affinität ist, als die Gleichheit und Aehnlichkeit von der Aehnlichkeit allein. Noch andere Aufgaben endlich bietet die noch allgemeinere \Sp{Verwandtschaft der Collineation} dar. Die Darstellung dieser verschiedenen Classen von Aufgaben und die Lösung der neuen unter ihnen\Fn{Zwei dergleichen Aufgaben, die eine aus der Gleichheit, die andere aus der Collineationsverwandtschaft entsprungen, hatte ich meinen i. J. 1823 herausgegebenen \emph{Beobachtungen auf der Königlichen Universitäts-Sternwarte zu Leipzig} als Anhang beigefügt. Zwei Lösungen der ersteren (\Go{or-1.2-s165}{§. 165}, 2), vom Herrn Hofrath und Ritter \Sp{Gauss} und von Herrn \Sp{Clausen} in Altona, befinden sich in \Sp{Schumacher}'s \emph{Astronomische Nachrichten} No. 42; nachträgliche Erinnerungen von mir über dieselbe Aufgabe, --- insbesondere, dass man zu derselben Endgleichung gelangt, wenn man statt der 5 Dreiecke die 5 Vierecke gegeben annimmt, welche die Dreiecke zum Fünfeck ergänzen, --- stehen in No. 56 derselben Zeitschrift.} mittelst des barycentrischen Calculs ist der Hauptgegenstand des zweiten Abschnitts und zugleich dasjenige in meinem Buche, was ich der Beachtung des Lesers am meisten empfehlen möchte.

Zu der letzterwähnten Verwandtschaft der Collineation wurde ich durch die Betrachtung der perspectivischen Abbildung einer ebenen Figur geleitet. Bekanntlich hat man die Theorie der perspectivischen Projectionen schon oft angewendet, um schwierigere \NFolio{MB1}{11}Sätze und Aufgaben der Geometrie auf einfachere zurückzuführen\Fn{Dahin gehört unter anderen \Sp{Newton}'s \emph{Genesis Curvarum per umbras}, und die Aufgabe desselben Geometers: \emph{Figuras in alias ejusdem generis figuras mutare. Philos. natur. Princ.} lib. I. lemma 22.}. Hier suchte ich den Gegenstand aus einem noch allgemeineren Gesichtspuncte darzustellen, und die Verwandtschaft, welche zwischen einer ebenen Figur und ihrem perspectivischen Bilde stattfindet, auch auf Figuren im Raume auszudehnen. Es lässt sich nämlich nicht nur bei ebenen, sondern auch bei räumlichen Figuren der Begriff dieser Verwandtschaft schon dadurch bestimmen, dass jeden drei Puncten einer Geraden der einen Figur drei gleichfalls in einer Geraden liegende Puncte der anderen entsprechen. Und diese Erklärungsart ist es auch, wonach die Verwandtschaft ihren Namen erhalten hat. Ich legte ihr denselben bei auf den Rath meines sehr geschätzten Freundes, des hiesigen Herrn Professor \Sp{Weiske}, dem ich auch für noch einige andere hier vorkommende Benennungen Dank schuldig bin.

Eine andere Definition, die sich für die Collineationsverwandtschaft aufstellen lässt, beruht auf der Gleichheit einer gewissen Art zusammengesetzter Verhältnisse, hier \Sp{Doppelschnittsverhältnisse} genannt. Die bis jetzt, so viel ich weiss, noch nicht behandelte Theorie dieser Verhältnisse ist in einem besonderen Capitel vorgetragen. Um aber den Zusammenhang dieser zweiten Definition mit der ersten in gehöriges Licht zu stellen, waren noch andere Untersuchungen vorauszuschicken nöthig, die in dem Capitel von den \Sp{geometrischen Netzen} zusammengefasst sind.

Mit der Theorie der Collineationsverwandtschaft steht auch die Lehre in enger Verbindung, zu der mich eine bekannte Eigenschaft der Kegelschnitte hinführte, und wonach jedem Puncte in der Ebene einer solchen Curve eine Gerade, und umgekehrt, entspricht. Noch ehe ich aber diese Lehre und einige Anwendungen derselben dem Drucke übergeben hatte, belehrte ich mich\Fn{Durch die Anzeige der Gergonne'schen Annalen, Tom. XVI, No. 7, in \Sp{Férussac}'s \emph{Bulletin des sciences mathém.} etc. Février 1826, p. 112--116.}, dass derselbe Gegenstand in grosser Allgemeinheit bereits von französischen Mathematikern behandelt worden sei. Ohne eine nähere Nachricht darüber erhalten zu können, habe ich es in dem letzten Capitel meines Buchs versucht, jene Lehre mit Hülfe des barycentrischen Calculs \NFolio{MB1}{12}in derselben Allgemeinheit vorzutragen, zugleich aber die mit den hierher gehörigen Eigenschaften in Verbindung stehende Theorie der Doppel- und Vieleckschnittsverhältnisse zu benutzen, um dadurch jener Lehre, so wie auch der letzteren Theorie selbst, eine noch grössere Ausdehnung zu verschaffen.

Möge das Gesagte zur Uebersicht des Ganges und der Beschaffenheit der vorliegenden Untersuchungen hinreichen. Ich bemerke nur noch, dass ich das schon von Mehreren gebrauchte Verfahren, nach welchem der positive oder negative Werth einer Linie durch die verschiedene Nebeneinanderstellung der die Endpuncte der Linie bezeichnenden Buchstaben ausgedrückt wird, hier durchgehends angewendet und auch auf die Bezeichnung des Inhalts von Dreiecken (Vielecken, in der Anmerkung zu \Go{or-1.2-s165}{§. 165}) und dreiseitigen Pyramiden erweitert habe. Es wird hierdurch, so wie auch zum Theil durch den barycentrischen Calcul selbst, die Anschaulichkeit der synthetischen Methode mit der Allgemeinheit der analytischen in möglichst nahe Verbindung gebracht, indem man mit Anwendung rein geometrischer Zeichen, dergleichen die für die Puncte einer Figur gewählten Buchstaben sind, die arithmetischen Beziehungen zwischen den Theilen der Figur durch Formeln darstellt, welche für alle möglichen Lagen der Theile Gültigkeit haben.

Die weitere Ausführung hiervon, so wie noch einiger anderer Gegenstände des Buchs, verspare ich auf eine künftige Gelegenheit, und wünsche für jetzt, meine Absicht, durch die hier dargelegten Methoden und Lehrsätze der Geometrie zur Vereinfachung ihrer Untersuchungen und zur Erweiterung ihres Umfangs einigermassen beizutragen, auch nach dem billigen Urtheile Anderer in etwas erreicht zu haben.

\NFolio{MB1}{13}\Head{\HeadMark{1.0-h40}{Inhalt. Erster Abschnitt. Darstellung des barycentrischen Calculs und einer darauf gegründeten analytischen Geometrie. Erstes Capitel. Vom Schwerpuncte}Inhalt.\NL Erster Abschnitt.\NL Darstellung des barycentrischen Calculs und einer darauf gegründeten analytischen Geometrie.\NL Erstes Capitel.\NL Vom Schwerpuncte.}
\Go{or-1.1-s1}{§. 1}. Wie mit der Bezeichnung eines Theils einer Linie durch zwei an die Endpuncte des Theils gesetzte Buchstaben zugleich der positive oder negative Werth dieses Theils auszudrücken ist. --- \Go{or-1.1-s2}{§. 2}--\Go{or-1.1-s8}{8}. Erklärung des Schwerpuncts in rein geometrischem Sinne. Den Schwerpunct eines Systems von gegebenen Puncten mit gegebenen Gewichten oder Coëfficienten zu finden. --- \Go{or-1.1-s9}{§. 9}. Untersuchung des speciellen Falles, wenn die Summe der Coefficienten \(=0\), und, \Go{or-1.1-s10}{§. 10}, wenn überdies einer der Puncte der Schwerpunct der übrigen ist. --- \Go{or-1.1-s11}{§. 11}. \Go{or-1.1-s12}{12}. Mehrere Folgerungen.

\Head{\HeadMark{1.0-h42}{Zweites Capitel. Der barycentrische Calcul}Zweites Capitel.\NL Der barycentrische Calcul.}
\Go{or-1.1-s13}{§. 13}. \Go{or-1.1-s14}{14}. Abkürzung der im vorigen Capitel erhaltenen Formeln, woraus der barycentrische Calcul entspringt. --- \Go{or-1.1-s15}{§. 15}. Grundregeln dieses Calculs. --- \Go{or-1.1-s16}{§. 16}. Nothwendigkeit von Formeln, welche zum Uebergange von der Figur zur Rechnung und umgekehrt dienen. --- \Go{or-1.1-s17}{§. 17}. Mit der Bezeichnung eines Dreiecks durch drei an die Spitzen gesetzte Buchstaben soll zugleich der positive oder negative Werth des Dreiecks ausgedrückt werden. --- \Go{or-1.1-s18}{§. 18}. Allgemeine dabei stattfindende Relationen. --- \Go{or-1.1-s19}{§. 19}. \Go{or-1.1-s20}{20}. Dasselbe in Bezug auf dreiseitige Pyramiden. --- \Go{or-1.1-s21}{§. 21}--\Go{or-1.1-s27}{27}. \Sp{Lehrsätze zur Anwendung des barycentrischen Calculs}.

\Head{\HeadMark{1.0-h44}{Drittes Capitel. Neue Methode, die Lage von Puncten zu bestimmen}Drittes Capitel.\NL Neue Methode, die Lage von Puncten zu bestimmen.}
\Go{or-1.1-s28}{§. 28}. Allgemeine Beschaffenheit dieser Methode. --- \Go{or-1.1-s29}{§. 29}. \Go{or-1.1-s30}{30}. \Sp{Bestimmung eines Punctes in einer geraden Linie durch zwei Fundamentalpuncte}. --- \Go{or-1.1-s31}{§. 31}. \Go{or-1.1-s32}{32}. \Sp{Bestimmung eines Punctes in} \NFolio{MB1}{14}\Sp{einer Ebene mittelst dreier Fundamentalpuncte}. Fundamentallinien, Fundamentaldreieck. Doppelte Art, wie vier Puncte in einer Ebene gegen einander liegen können. --- \Go{or-1.1-s33}{§. 33}. \Go{or-1.1-s34}{34}. \Sp{Bestimmung eines Punctes im Raume durch vier Fundamentalpuncte}. Fundamentalebenen, Fundamentalpyramide. Doppelte Art der Lage von fünf Puncten im Raume. --- \Go{or-1.1-s35}{§. 35}. \Sp{Veränderung der Fundamentalpuncte}. --- \Go{or-1.1-s36}{§. 36}. Beispiel.

\Head{\HeadMark{1.0-h46}{Viertes Capitel. Von Ausdrücken gerader Linien und Ebenen}Viertes Capitel.\NL Von Ausdrücken gerader Linien und Ebenen.}
\Go{or-1.1-s37}{§. 37}. Einfachster Ausdruck einer Geraden.

\Sp{Ausdrücke gerader Linien in einer Ebene}. \Go{or-1.1-s38}{§. 38}. Allgemeiner Ausdruck einer solchen Linie. --- \Go{or-1.1-s39}{§. 39}. Durchschnitte derselben mit den Fundamentallinien. Ausdruck des unendlich entfernten Punctes der Linie. --- \Go{or-1.1-s40}{§. 40}. Vereinfachung des allgemeinen Ausdrucks einer Geraden. --- \Go{or-1.1-s41}{§. 41}--\Go{or-1.1-s43}{43}. Aufgaben, den Schneidepunct zweier Linien, die Bedingungsgleichung für ihren Parallelismus, etc. betreffend. --- \Go{or-1.1-s44}{§. 44}. Ausdrücke für einige besondere Lagen der Geraden gegen das Fundamentaldreieck.

\Sp{Ausdrücke gerader Linien im Raume überhaupt}. \Go{or-1.1-s45}{§. 45}. Allgemeiner Ausdruck einer solchen. --- \Go{or-1.1-s46}{§. 46}. Durchschnitte derselben mit den vier Fundamentalebenen. Ausdruck des unendlich entfernten Punctes der Linie. --- \Go{or-1.1-s47}{§. 47}. Vereinfachung des allgemeinen Ausdrucks der Linie. --- \Go{or-1.1-s48}{§. 48}. Bedingungsgleichung, wenn zwei Gerade in einer Ebene liegen, und darin einander parallel sind.

\Sp{Ausdrücke für Ebenen}. \Go{or-1.1-s49}{§. 49}. Allgemeiner Ausdruck einer Ebene. --- \Go{or-1.1-s50}{§. 50}. Durchschnittspuncte der Ebene mit den Fundamentallinien. Durchschnittslinien mit den Fundamentalebenen. --- \Go{or-1.1-s51}{§. 51}. Vereinfachung des allgemeinen Ausdrucks einer Ebene. --- \Go{or-1.1-s52}{§. 52}. Ausdruck für eine unendlich entfernte Linie einer Ebene. --- \Go{or-1.1-s53}{§. 53}--\Go{or-1.1-s55}{55}. Aufgaben, die Durchschnitte von Ebenen unter sich und mit Geraden, etc. betreffend. --- \Go{or-1.1-s56}{§. 56}. Ausdrücke gerader Linien und Ebenen in einigen speciellen Lagen gegen die Fundamentalpyramide.

\Head{\HeadMark{1.0-h51}{Fünftes Capitel. Von Ausdrücken krummer Linien in Ebenen}Fünftes Capitel.\NL Von Ausdrücken krummer Linien in Ebenen.}
\Go{or-1.1-s57}{§. 57}. Was unter dem Ausdrucke einer Curve zu verstehen ist. --- \Go{or-1.1-s58}{§. 58}. Beschaffenheit der hier zu untersuchenden Curvenausdrücke. --- \Go{or-1.1-s59}{§. 59}. Allgemeiner Ausdruck für die Linien der zweiten Ordnung. --- \Go{or-1.1-s60}{§. 60}. Vereinfachung dieses Ausdrucks durch Einführung einer andern Veränderlichen. --- \Go{or-1.1-s61}{§. 61}. Vereinfachung durch Annahme anderer Fundamentalpuncte. --- \Go{or-1.1-s62}{§. 62}. Von den drei wesentlich verschiedenen Formen der Linien der zweiten Ordnung. --- \Go{or-1.1-s63}{§. 63}. Wie die Lage einer Curve gegen das Fundamentaldreieck aus der Beschaffenheit der Coefficienten erkannt wird. --- \Go{or-1.1-s64}{§. 64}. Ausdrücke für Linien der zweiten Ordnung in einigen merkwürdigen Lagen gegen das Fundamentaldreieck. --- \Go{or-1.1-s65}{§. 65}. Einfache Construction einer Linie der zweiten Ordnung. Merkwürdiger von \Sp{Maclaurin} und \Sp{Braikenridge} entdeckter Satz. --- \Go{or-1.1-s66}{§. 66}. Ausdrücke für Linien höherer Ordnungen. --- \Go{or-1.1-s67}{§. 67}. Die Ordnung einer Curve bleibt bei Aenderung der Fundamentalpuncte dieselbe. --- \Go{or-1.1-s68}{§. 68}. Die Anzahl der Durchschnitte einer \NFolio{MB1}{15}Curve mit einer Geraden kann die Ordnungszahl der Curve nicht übersteigen. --- \Go{or-1.1-s69}{§. 69}. Verminderung der Zahl der Constanten im allgemeinen Ausdrucke einer Curve durch Einführung einer andern Veränderlichen. --- \Go{or-1.1-s70}{§. 70}. Bestimmung einer Curve durch gegebene Puncte. --- \Go{or-1.1-s71}{§. 71}. Verwandlung des Ausdrucks einer Curve in eine nach den Potenzen der Veränderlichen fortlaufende Reihe. Hieraus abgeleitete Construction einer Curve von beliebiger Ordnung durch blosses Ziehen von Geraden.

\Head{\HeadMark{1.0-h53}{Sechstes Capitel. Von der Berührung, den merkwürdigen Puncten und unendlichen Aesten krummer Linien in Ebenen}Sechstes Capitel.\NL Von der Berührung, den merkwürdigen Puncten und unendlichen Aesten krummer Linien in Ebenen.}
\Go{or-1.1-s72}{§. 72}. Zweck der in diesem Capitel enthaltenen Untersuchungen. --- \Go{or-1.1-s73}{§. 73}--\Go{or-1.1-s76}{76}. Bestimmung von Linien, welche mit einer gegebenen Curve in einem gegebenen Puncte eine Berührung von der ersten, zweiten, etc. Ordnung bilden. --- \Go{or-1.1-s77}{§. 77}. Allgemeiner Ausdruck der geradlinigen Tangente. Die Berührung einer Curve mit einer Geraden ist im Allgemeinen von der ersten Ordnung. --- \Go{or-1.1-s78}{§. 78}. Ausnahmen hiervon bei merkwürdigen Puncten. Wendungspunct. --- \Go{or-1.1-s79}{§. 79}. Spitze der ersten Art. --- \Go{or-1.1-s80}{§. 80}. Spitze der zweiten Art. --- \Go{or-1.1-s81}{§. 81}. Allgemeine Form des Ausdrucks bei merkwürdigen Puncten. --- \Go{or-1.1-s82}{§. 82}. Allgemeinere Bedingungen für das Vorhandensein merkwürdiger Puncte. --- \Go{or-1.1-s83}{§. 83}--\Go{or-1.1-s87}{87}. Andere Behandlungsart derselben Gegenstände, indem die Berührung durch das Zusammenfallen anfänglicher Schneidepuncte zweier Linien erklärt wird. --- \Go{or-1.1-s88}{§. 88}. Von doppelten, dreifachen, etc. Puncten einer Curve. Isolirte Puncte.

\Sp{Von den unendlichen Aesten}. \Go{or-1.1-s89}{§. 89}. Unendliche Aeste sind vorhanden, wenn die Coefficientensumme \(=0\) werden kann. --- \Go{or-1.1-s90}{§. 90}. \Go{or-1.1-s91}{91}. Bestimmung einfacherer Linien, welche sich einer gegebenen asymptotisch nähern. --- \Go{or-1.1-s92}{§. 92}. Fälle, den merkwürdigen Puncten analog, in denen die unendlichen Aeste einer Curve gegen die geradlinige Asymptote eine besondere Lage haben. --- \Go{or-1.1-s93}{§. 93}. Fall, wo die Aeste keine Gerade, sondern eine Parabel zur Asymptote haben. --- \Go{or-1.1-s94}{§. 94}. Allgemeine Resultate.

\Head{\HeadMark{1.0-h56}{Siebentes Capitel. Von Ausdrücken krummer Linien im Raume}Siebentes Capitel.\NL Von Ausdrücken krummer Linien im Raume.}
\Go{or-1.1-s95}{§. 95}. Eintheilung dieser Linien in Ordnungen. Eine Linie der \(n\)ten Ordnung kann von einer Ebene in höchstens \(n\) Puncten getroffen werden. --- \Go{or-1.1-s96}{§. 96}. Verwandlung des Ausdrucks einer Linie im Raume in eine nach den Potenzen der Veränderlichen fortgehende Reihe. --- \Go{or-1.1-s97}{§. 97}. Von der Berührung krummer Linien im Raume. --- \Go{or-1.1-s98}{§. 98}. Allgemeiner Ausdruck der geradlinigen Tangente und der Krümmungsebene. Anwendung hiervon auf die Linien der dritten Ordnung. --- \Go{or-1.1-s99}{§. 99}. Doppelte Krümmung bei Linien im Raume; worin sie besteht. Merkwürdige Puncte bei Linien von doppelter Krümmung. Einfacher, doppelter Wendungspunct. --- \Go{or-1.1-s100}{§. 100}. Von der Ebene, welche durch einen unendlichen Ast und die ihm im Unendlichen parallel laufende Asymptote bestimmt wird.

\NFolio{MB1}{16}\Head{\HeadMark{1.0-h58}{Achtes Capitel. Von Ausdrücken für krumme Flächen}Achtes Capitel.\NL Von Ausdrücken für krumme Flächen.}
\Go{or-1.1-s101}{§. 101}. Allgemeine Beschaffenheit dieser Ausdrücke. --- \Go{or-1.1-s102}{§. 102}. Eintheilung der Flächen in Ordnungen. --- \Go{or-1.1-s103}{§. 103}. Lage einer Fläche gegen die Fundamentalpyramide.

\Sp{Von der Berührung der Flächen}. \Go{or-1.1-s104}{§. 104}. Gang der Untersuchung. --- \Go{or-1.1-s105}{§. 105}. Ausdruck der eine Fläche berührenden Ebene. --- \Go{or-1.1-s106}{§. 106}. Allgemeiner Ausdruck einer Fläche, wenn sie von einer der Fundamentalebenen in einem der Fundamentalpuncte berührt wird. --- \Go{or-1.1-s107}{§. 107}. Doppelte Beschaffenheit der Berührung einer Fläche mit einer Ebene. --- \Go{or-1.1-s108}{§. 108}. Betrachtung der berührenden Ebene in der nächstfolgenden Lage, wo sie die Fläche zu schneiden anfängt. Dieser Schnitt ist im Allgemeinen ein Kegelschnitt. --- \Go{or-1.1-s109}{§. 109}. Einfache und anschauliche Art, wie hiermit die bekannten Eigenschaften des Krümmungshalbmessers und unendlich naher Normalen einer krummen Fläche dargestellt werden können.

\Sp{Von den Flächen der zweiten Ordnung}. \Go{or-1.1-s110}{§. 110}. Von den verschiedenen Arten dieser Flächen. --- \Go{or-1.1-s111}{§. 111}. Vereinfachung des Ausdrucks für das hyperbolische Hyperboloid. Eigenschaften dieser Fläche. --- \Go{or-1.1-s112}{§. 112}. Vom hyperbolischen Paraboloid.

\Sp{Von abwickelbaren Flächen}. \Go{or-1.1-s113}{§. 113}. Allgemeiner Ausdruck einer Fläche, welche durch die Bewegung einer Geraden erzeugt wird. --- \Go{or-1.1-s114}{§. 114}. Allgemeiner Ausdruck einer abwickelbaren Fläche, als einer besondern Art der vorigen. --- \Go{or-1.1-s115}{§. 115}. \Go{or-1.1-s116}{116}. Noch andere Ausdrücke dieser Fläche, aus geometrischen Betrachtungen hergeleitet. --- \Go{or-1.1-s117}{§. 117}. Analytischer Zusammenhang zwischen diesen Ausdrücken.

\Head{\HeadMark{1.0-h63}{Neuntes Capitel. Verwandlung barycentrischer Ausdrücke in Gleichungen zwischen parallelen Coordinaten und umgekehrt}Neuntes Capitel.\NL Verwandlung barycentrischer Ausdrücke in Gleichungen zwischen parallelen Coordinaten und umgekehrt.}
\Go{or-1.1-s118}{§. 118}. \Go{or-1.1-s119}{119}. Bestimmung eines barycentrisch ausgedrückten Punctes durch parallele Coordinaten. --- \Go{or-1.1-s120}{§. 120}--\Go{or-1.1-s125}{125}. Das umgekehrte Problem. --- \Go{or-1.1-s126}{§. 126}. Einfachste Gestalt der hierbei nöthigen Formeln. --- \Go{or-1.1-s127}{§. 127}. Ueber die grössere Allgemeinheit, in welcher hier die Bestimmung durch parallele Coordinaten genommen wird. --- \Go{or-1.1-s128}{§. 128}. Erweitertes Gebiet der barycentrischen Untersuchungen, wenn man die Verhältnisse zwischen den gegenseitigen Abständen der Fundamentalpuncte mit berücksichtigt. --- \Go{or-1.1-s129}{§. 129}. Den Ausdruck einer ebenen Curve in eine Gleichung, und umgekehrt, zu verwandeln. --- \Go{or-1.1-s130}{§. 130}. Beispiele. --- \Go{or-1.1-s131}{§. 131}. Dieselbe Aufgabe für Curven im Raume. --- \Go{or-1.1-s132}{§. 132}. Beispiele. --- \Go{or-1.1-s133}{§. 133}. Dieselbe Aufgabe für Flächen. --- \Go{or-1.1-s134}{§. 134}. Beispiele. --- \Go{or-1.1-s135}{§. 135}--\Go{or-1.1-s137}{137}. Zusammenhang zwischen rationalen Ausdrücken und Gleichungen. Jeder rationale Ausdruck einer ebenen Curve lässt sich in eine Gleichung verwandeln, die mit dem Ausdrucke von einerlei Ordnung ist, nicht umgekehrt. --- \Go{or-1.1-s138}{§. 138}. Anzahl der Bedingungsgleichungen, bei welchen die zwei Veränderlichen einer algebraischen Gleichung als rationale Functionen einer dritten Veränderlichen dargestellt werden können.

\ShortRule
\NFolio{MB1}{17}\Head{\HeadMark{1.0-h66}{Zweiter Abschnitt. Von den Verwandtschaften der Figuren und den daraus entspringenden Klassen geometrischer Aufgaben. Erstes Capitel. Von der Gleichheit und Aehnlichkeit}Zweiter Abschnitt.\NL Von den Verwandtschaften der Figuren und den daraus entspringenden Klassen geometrischer Aufgaben.\NL Erstes Capitel.\NL Von der Gleichheit und Aehnlichkeit.}
\Go{or-1.2-s139}{§. 139}. Erklärung der Gleichheit und Aehnlichkeit. --- \Go{or-1.2-s140}{§. 140}. Construction eines Systems von Puncten, welches einem gegebenen Systeme gleich und ähnlich ist. Anmerkung über Figuren im Raume, welche einander gleich und ähnlich sind, aber nicht zur Congruenz gebracht werden können. --- \Go{or-1.2-s141}{§. 141}. Beweis jener Construction. Anzahl von Stücken, welche bei einem Systeme von \(n\) Puncten gegeben sein müssen, um daraus alle übrigen Stücke finden zu können.

\Head{\HeadMark{1.0-h68}{Zweites Capitel. Von der Aehnlichkeit}Zweites Capitel.\NL Von der Aehnlichkeit.}
\Go{or-1.2-s142}{§. 142}. Erklärung der Aehnlichkeit. --- \Go{or-1.2-s143}{§. 143}. Construction ähnlicher Figuren. Anzahl der Verhältnisse, aus denen bei einem Systeme von \(n\) Puncten alle übrigen Verhältnisse gefunden werden können. Allgemeine Bemerkung über den Zusammenhang zwischen Construction und Rechnung.

\Head{\HeadMark{1.0-h70}{Drittes Capitel. Von der Affinität}Drittes Capitel.\NL Von der Affinität.}
\Go{or-1.2-s144}{§. 144}. Wie der Begriff der Affinität aus der barycentrischen Bestimmung von Puncten entspringt. --- \Go{or-1.2-s145}{§. 145}. Erklärung der Affinität ebener Figuren durch Proportionalität zwischen sich entsprechenden Flächentheilen. --- \Go{or-1.2-s146}{§. 146}. Andere Erklärung mittelst paralleler Coordinaten. --- \Go{or-1.2-s147}{§. 147}. Von der Affinität hat schon \Sp{Euler} gehandelt. --- \Go{or-1.2-s148}{§. 148}. Widerlegung einer \Sp{Euler}'schen Behauptung. --- \Go{or-1.2-s149}{§. 149}. Noch andere Erklärung affiner Figuren in Ebenen. --- \Go{or-1.2-s150}{§. 150}--\Go{or-1.2-s153}{153}. Analoge Erklärungen und Eigenschaften affiner Figuren im Raume. --- \Go{or-1.2-s154}{§. 154}. Die Affinität bei Systemen von Puncten in geraden Linien ist einerlei mit der Aehnlichkeit. --- \Go{or-1.2-s155}{§. 155}. \Go{or-1.2-s156}{156}. Construction affiner Figuren in Ebenen. Anzahl von Verhältnissen zwischen Flächentheilen, welche bei einer ebenen geradlinigen Figur gegeben sein müssen, um daraus alle übrigen Verhältnisse dieser Art finden zu können. Zur Lösung der hieraus entspringenden Aufgaben dient der barycentrische Calcul. --- \Go{or-1.2-s157}{§. 157}. Beispiele. --- \Go{or-1.2-s158}{§. 158}--\Go{or-1.2-s160}{160}. Analoge Aufgaben bei räumlichen Figuren.

\Head{\HeadMark{1.0-h72}{Viertes Capitel. Von der Gleichheit}Viertes Capitel.\NL Von der Gleichheit.}
\Go{or-1.2-s161}{§. 161}. \Go{or-1.2-s162}{162}. Engere Bedeutung, in welcher hier die Gleichheit der Figuren genommen wird. Entstehung des Begriffs der Gleichheit aus dem der Affinität. --- \Go{or-1.2-s163}{§. 163}. Gegenseitiges Verhalten der bisher erklärten Verwandtschaften. --- \Go{or-1.2-s164}{§. 164}. Construction gleicher Figuren in Ebenen. Anzahl der Flächentheile, aus welchen sich bei einer ebenen geradlinigen Figur die übrigen Flächentheile ihrem Inhalte nach finden lassen. --- \NFolio{MB1}{18}\Go{or-1.2-s165}{§. 165}. Beispiele. Erklärung des Flächeninhalts eines Vielecks, auch auf Vielecke mit Doppelpuncten anwendbar. --- \Go{or-1.2-s166}{§. 166}. Merkwürdige Relation zwischen den Dreiecken eines durch Diagonalen getheilten Fünfecks, wodurch alle hierher gehörigen Aufgaben in Rechnung sich setzen lassen. --- \Go{or-1.2-s167}{§. 167}. Construction gleicher Figuren im Raume. --- \Go{or-1.2-s168}{§. 168}. Aus wie viel körperlichen Theilen bei einem durch Ebenen verbundenen Systeme von Puncten die übrigen körperlichen Theile gefunden werden können. --- \Go{or-1.2-s169}{§. 169}. Beispiel. --- \Go{or-1.2-s170}{§. 170}. \Go{or-1.2-s171}{171}. Zwei Relationen zwischen Pyramiden, analog der Relation zwischen Dreiecken in \Go{or-1.2-s166}{§. 166}.

\Sp{Von der Affinität und Gleichheit krummer Linien und Flächen}. \Go{or-1.2-s172}{§. 172}. Allgemeine Beziehungen zwischen affinen Curven. --- \Go{or-1.2-s173}{§. 173}. Alle Kegelschnitte von derselben Art sind einander affin. Je zwei Parabeln lassen sich auch als gleiche Figuren betrachten. --- \Go{or-1.2-s174}{§. 174}. Folgerungen aus dieser Eigenthümlichkeit der Parabel. Allgemeine Eigenschaften unendlich kleiner Segmente einer Curve. --- \Go{or-1.2-s175}{§. 175}. Affinität und Gleichheit krummer Flächen überhaupt. --- \Go{or-1.2-s176}{§. 176}. Je zwei Flächen der zweiten Ordnung von derselben Art sind einander affin. Paraboloide von derselben Art können auch als gleich angesehen werden. --- \Go{or-1.2-s177}{§. 177}. \Go{or-1.2-s178}{178}. Beweis dieses Satzes für das hyperbolische Paraboloid und Folgerungen daraus. Cubatur dieses Paraboloids. --- \Go{or-1.2-s179}{§. 179}. Beweis für das elliptische Paraboloid. Cubatur desselben. Anmerkung über unendlich kleine Segmente krummer Flächen überhaupt.

\Head{\HeadMark{1.0-h75}{Fünftes Capitel. Die Doppelschnittsverhältnisse}Fünftes Capitel.\NL Die Doppelschnittsverhältnisse.}
\Go{or-1.2-s180}{§. 180}. Vorerinnerung. --- \Go{or-1.2-s181}{§. 181}. Betrachtung des Verhältnisses, nach welchem eine Gerade von bestimmter Länge in einem Puncte geschnitten wird. --- \Go{or-1.2-s182}{§. 182}. Doppelschnittsverhältnisse. Werthe derselben nach der verschiedenen Lage der vier sie bestimmenden Puncte. --- \Go{or-1.2-s183}{§. 183}. Abgekürzte Bezeichnung der Doppelschnittsverhältnisse. --- \Go{or-1.2-s184}{§. 184}. Relationen zwischen den Doppelschnittsverhältnissen, welche durch Permutation der vier Buchstaben in ihrer Bezeichnung entstehen. Tafel dafür.

\Sp{Relationen zwischen Doppelschnittsverhältnissen bei einem Systeme von mehr als vier Puncten in einer geraden Linie}. \Go{or-1.2-s185}{§. 185}. Grundformeln. --- \Go{or-1.2-s186}{§. 186}. Einfache Anwendungen. --- \Go{or-1.2-s187}{§. 187}. Aus wie viel Doppelschnittsverhältnissen bei einem Systeme von \(n\) Puncten in einer geraden Linie die übrigen gefunden werden können.

\Sp{Doppelschnittsverhältnisse bei einem Systeme gerader Linien in einer Ebene}. \Go{or-1.2-s188}{§. 188}. \Go{or-1.2-s189}{189}. Doppelschnittsverhältnisse bei vier Geraden, welche sich in einem Puncte schneiden. --- \Go{or-1.2-s190}{§. 190}. Relationen zwischen Doppelschnittsverhältnissen bei einem Systeme von fünf Puncten, --- \Go{or-1.2-s191}{§. 191}., bei einem Systeme von fünf Geraden in einer Ebene. --- \Go{or-1.2-s192}{§. 192}. Aus wie viel Doppelschnittsverhältnissen bei einem Systeme \(n\) gerader Linien in einer Ebene etc.

\Sp{Doppelschnittsverhältnisse bei einem Systeme von Ebenen}. \Go{or-1.2-s193}{§. 193}. Allgemeine Betrachtung eines Systems sich schneidender Ebenen. --- \Go{or-1.2-s194}{§. 194}. Aus wie viel Doppelschnittsverhältnissen bei einem Systeme von \(n\) Ebenen etc. --- \Go{or-1.2-s195}{§. 195}. Zweckgemässere Bezeichnung der \NFolio{MB1}{19}Doppelschnittsverhältnisse in den hierbei anzuwendenden Formeln. --- \Go{or-1.2-s196}{§. 196}. Doppelschnittsverhältnisse bei vier Ebenen, welche sich in einer Geraden schneiden. --- \Go{or-1.2-s197}{§. 197}. Beispiel zu \Go{or-1.2-s194}{§. 194}.

\Head{\HeadMark{1.0-h80}{Sechstes Capitel. Die geometrischen Netze}Sechstes Capitel.\NL Die geometrischen Netze.}
\Sp{Das Netz in einer Ebene}. \Go{or-1.2-s198}{§. 198}. Vier Puncte in einer Ebene werden durch Gerade verbunden. Eigenschaften dieser Figur. Harmonische Theilung. --- \Go{or-1.2-s199}{§. 199}. Zusätze. --- \Go{or-1.2-s200}{§. 200}. Durch die ohne Ende fortgesetzte Verbindung der Durchschnittspuncte dieser Figur wird die Ebene mit einem immer dichter werdenden Netze überzogen. --- \Go{or-1.2-s201}{§. 201}--\Go{or-1.2-s205}{205}. Allgemeine Eigenschaften des Netzes. Jedes von Puncten des Netzes gebildete Doppelschnittsverhältniss ist rational; Puncte des Netzes können an allen Stellen der Ebene gefunden werden; etc.

\Sp{Das Netz im Raume}. \Go{or-1.2-s206}{§. 206}. Figur, welche entsteht, wenn fünf Puncte im Raume zu dreien durch Ebenen verbunden werden. --- \Go{or-1.2-s207}{§. 207}. \Go{or-1.2-s208}{208}. Eigenschaften dieser Figur auf rein geometrischem Wege gefunden. Hiermit können rückwärts die Eigenschaften der Figur in \Go{or-1.2-s198}{§. 198} ohne Anwendung von Calcul oder Proportionen dargethan werden. --- \Go{or-1.2-s209}{§. 209}. Barycentrische Entwickelung der Eigenschaften dieses Systems von Ebenen. --- \Go{or-1.2-s210}{§. 210}. Durch fortgesetzte Verbindung je dreier Puncte dieses Systems mit Ebenen entsteht das Netz im Raume. --- \Go{or-1.2-s211}{§. 211}--\Go{or-1.2-s214}{214}. Allgemeine Eigenschaften desselben, analog den obigen für das Netz in einer Ebene.

\Sp{Von Vieleckschnittsverhältnissen}. \Go{or-1.2-s215}{§. 215}. \Go{or-1.2-s216}{216}. Entstehung der Vieleckschnittsverhältnisse. Jedes aus Netzpuncten gebildete Vieleckschnittsverhältniss ist rational. Ein Doppelschnittsverhältniss ist ein Zweieckschnittsverhältniss.

\Head{\HeadMark{1.0-h84}{Siebentes Capitel. Von der Verwandtschaft der Collineation}Siebentes Capitel.\NL Von der Verwandtschaft der Collineation.}
\Go{or-1.2-s217}{§. 217}. Einfachste Erklärung dieser Verwandtschaft durch die gerade Linie. --- \Go{or-1.2-s218}{§. 218}. Die hiernach sich entsprechenden Puncte zweier Ebenen können durch Construction zweier Netze gefunden werden. --- \Go{or-1.2-s219}{§. 219}. Barycentrische Erklärung der Collineationsverwandtschaft bei ebenen Figuren. --- \Go{or-1.2-s220}{§. 220}. Zusätze. Alle Kegelschnitte sind einander collinear. --- \Go{or-1.2-s221}{§. 221}. Gleichheit der Doppel- und Vieleckschnittsverhältnisse zwischen sich entsprechenden Puncten collinear verwandter ebener Figuren. --- \Go{or-1.2-s222}{§. 222}. Erörterung der Collineationsverwandtschaft bei räumlichen Figuren durch Construction von Netzen im Raume. --- \Go{or-1.2-s223}{§. 223}. Barycentrische Erklärung der Collineationsverwandtschaft bei räumlichen Figuren. --- \Go{or-1.2-s224}{§. 224}. Zusätze. Die Flächen der zweiten Ordnung sind nicht insgesammt einander collinear, sondern zerfallen in dieser Hinsicht in zwei Classen. --- \Go{or-1.2-s225}{§. 225}. Gleichheit der Doppel- und Vieleckschnittsverhältnisse bei collinearen Figuren im Raume. --- \Go{or-1.2-s226}{§. 226}. Collineationsverwandtschaft bei Systemen von Puncten in geraden Linien.

\Sp{Construction collinear verwandter Figuren}. \Go{or-1.2-s227}{§. 227}. \Go{or-1.2-s228}{228}. Construction, wenn die gegebene Figur bloss aus Puncten in einer Geraden besteht. --- \Go{or-1.2-s229}{§. 229}. Dieselbe Aufgabe bei ebenen Figuren. --- \Go{or-1.2-s230}{§. 230}. Die Ebenen zweier collinearer Figuren können immer und auf unzählige Weisen \NFolio{MB1}{20}in eine solche gegenseitige Lage gebracht werden, dass die Geraden, welche je zwei sich entsprechende Puncte verbinden, sich in Einem Puncte schneiden. --- \Go{or-1.2-s231}{§. 231}. Construction collinear verwandter Figuren im Raume. --- \Go{or-1.2-s232}{§. 232}. Beweis der vorgetragenen Constructionen, etc.

\Head{\HeadMark{1.0-h87}{Achtes Capitel. Von den aus der Verwandtschaft der Collineation entspringenden Aufgaben}Achtes Capitel.\NL Von den aus der Verwandtschaft der Collineation entspringenden Aufgaben.}
\Go{or-1.2-s233}{§. 233}. \Go{or-1.2-s234}{234}. Wie viel Doppel- und Vieleckschnittsverhältnisse bei einem Systeme von \(n\) Puncten gegeben sein müssen, um daraus die übrigen finden zu können.

\Sp{Der abgekürzte barycentrische Calcul}. \Go{or-1.2-s235}{§. 235}. Gegenstände, die sich diesem Calcul unterwerfen lassen. --- \Go{or-1.2-s236}{§. 236}. Abkürzung der barycentrischen Gleichungen bei einem Systeme von Puncten in einer Geraden. --- \Go{or-1.2-s237}{§. 237}. Berechnung der Doppel- und Vieleckschnittsverhältnisse. --- \Go{or-1.2-s238}{§. 238}. Aus in hinreichender Anzahl gegebenen Doppel- und Vieleckschnittsverhältnissen bei Puncten in einer Geraden die übrigen zu finden. Beispiel. --- \Go{or-1.2-s239}{§. 239}--\Go{or-1.2-s242}{242}. Formeln des abgekürzten Calculs und Regeln für deren Anwendung bei ebenen Figuren. --- \Go{or-1.2-s243}{§. 243}. Beispiele. Merkwürdige Relationen bei in einander beschriebenen Dreiecken und Vierecken. --- \Go{or-1.2-s244}{§. 244}. Anwendung des abgekürzten Calculs auf räumliche Figuren. --- \Go{or-1.2-s245}{§. 245}. \Go{or-1.2-s246}{246}. Beispiel. Eine Gerade zu ziehen, welche vier andere gegebene Gerade schneidet. Allgemeine Auflösung durch Construction eines hyperbolischen Hyperboloids. Auflösung durch Rechnung für eine besondere Lage der gegebenen Geraden.

\Sp{Schlussbemerkungen}. \Go{or-1.2-s247}{§. 247}. Uebersicht der Arten von Aufgaben, welche aus den bisher erklärten Verwandtschaften entspringen. --- \Go{or-1.2-s248}{§. 248}. Eintheilung aller Eigenschaften der Figuren in drei Classen.

\ShortRule
\Head{\HeadMark{1.0-h92}{Dritter Abschnitt. Anwendung des barycentrischen Calculs auf die Entwickelung mehrerer Eigenschaften der Kegelschnitte. Erstes Capitel. Bestimmung eines Kegelschnitts durch gegebene Puncte}Dritter Abschnitt.\NL Anwendung des barycentrischen Calculs auf die Entwickelung mehrerer Eigenschaften der Kegelschnitte.\NL Erstes Capitel.\NL Bestimmung eines Kegelschnitts durch gegebene Puncte.}
\Go{or-1.3-s249}{§. 249}. Vereinfachung des Ausdrucks für einen Kegelschnitt, welcher durch die drei Fundamentalpuncte geht. --- \Go{or-1.3-s250}{§. 250}. Ausdruck eines durch fünf Puncte beschriebenen Kegelschnitts. --- \Go{or-1.3-s251}{§. 251}. Ein Punct in der Ebene eines Kegelschnitts kann gegen denselben drei verschiedene Arten von Lagen haben. Bedingungen dafür. --- \Go{or-1.3-s252}{§. 252}. Ausdruck einer durch die Fundamentalpuncte beschriebenen Parabel. --- \Go{or-1.3-s253}{§. 253}. \Go{or-1.3-s254}{254}. Durch vier Puncte einer Ebene können immer Hyperbeln, nicht aber auch immer Ellipsen und Parabeln beschrieben werden. --- \Go{or-1.3-s255}{§. 255}. Bestimmung der Art des Kegelschnitts, welcher sich durch fünf gegebene Puncte führen lässt. --- \NFolio{MB1}{21}\Go{or-1.3-s256}{§. 256}. Zusätze. Unendlich grössere Wahrscheinlichkeit, dass fünf Puncte in einer Hyperbel, als dass sie in einer Ellipse liegen. --- \Go{or-1.3-s257}{§. 257}. Anderer Beweis des Satzes in \Go{or-1.3-s255}{§. 255}.

\Head{\HeadMark{1.0-h94}{Zweites Capitel. Bestimmung eines Kegelschnitts durch gegebene Tangenten}Zweites Capitel.\NL Bestimmung eines Kegelschnitts durch gegebene Tangenten.}
\Go{or-1.3-s258}{§. 258}. Vereinfachung des Ausdrucks für einen Kegelschnitt, der von den drei Fundamentallinien berührt wird. --- \Go{or-1.3-s259}{§. 259}. Ausdruck einer davon berührten Parabel. --- \Go{or-1.3-s260}{§. 260}. Bestimmung der Art eines Kegelschnitts, wenn drei Tangenten und in zweien derselben die Berührungspuncte gegeben sind. --- \Go{or-1.3-s261}{§. 261}. Ausdruck eines an fünf Gerade beschriebenen Kegelschnitts. --- \Go{or-1.3-s262}{§. 262}. Merkwürdige Sätze bei einer von drei Geraden berührten Parabel. --- \Go{or-1.3-s263}{§. 263}. Dreifache Art der Lage einer Geraden gegen einen Kegelschnitt. Bedingungen dafür. --- \Go{or-1.3-s264}{§. 264}. Bestimmung der Art des Kegelschnitts, der an fünf gegebene Gerade beschrieben werden kann. --- \Go{or-1.3-s265}{§. 265}. Besondere Eigenschaft einer um eine Fläche der zweiten Ordnung beschriebenen dreiseitigen Pyramide.

\Head{\HeadMark{1.0-h96}{Drittes Capitel. Von den Durchmessern und dem Mittelpuncte eines Kegelschnitts und den Asymptoten der Hyperbel}Drittes Capitel.\NL Von den Durchmessern und dem Mittelpuncte eines Kegelschnitts und den Asymptoten der Hyperbel.}
\Go{or-1.3-s266}{§. 266}--\Go{or-1.3-s268}{268}. Eigenschaften der Durchmesser und des Mittelpuncts eines Kegelschnitts. --- \Go{or-1.3-s269}{§. 269}. Construction von Kegelschnitten in in einander beschriebene Dreiecke, wobei die Mittelpuncte der Kegelschnitte in einer Geraden liegen. --- \Go{or-1.3-s270}{§. 270}. \Go{or-1.3-s271}{271}. Eigenschaften des\Sic{10} Asymptoten der Hyperbel.

\Head{\HeadMark{1.0-h98}{Viertes Capitel. Gegenseitiges Entsprechen zwischen Puncten und geraden Linien in Bezug auf einen Kegelschnitt}Viertes Capitel.\NL Gegenseitiges Entsprechen zwischen Puncten und geraden Linien in Bezug auf einen Kegelschnitt.}
\Go{or-1.3-s272}{§. 272}. Eigenschaften von Sehnen eines Kegelschnitts, welche sich in Einem Puncte schneiden. --- \Go{or-1.3-s273}{§. 273}. Jedem Puncte in der Ebene eines Kegelschnitts entspricht in Bezug auf letztern eine gewisse Gerade, und umgekehrt. --- \Go{or-1.3-s274}{§. 274}. \Go{or-1.3-s275}{275}. Gegenseitige Lage dieser Puncte und Geraden. --- \Go{or-1.3-s276}{§. 276}. Anwendung dieser Theorie, um aus schon bekannten Eigenschaften der Kegelschnitte neue, analoge abzuleiten. Beispiele. In und um einen Kegelschnitt beschriebene Vierecke.

\Sp{Eigenschaften in und um einen Kegelschnitt beschriebener Sechsecke}. \Go{or-1.3-s277}{§. 277}--\Go{or-1.3-s280}{280}. Das einbeschriebene Sechseck. Beschreibung eines Kegelschnitts durch fünf Puncte. --- \Go{or-1.3-s281}{§. 281}. Rückkehr zu Eigenschaften der Vierecke. Ein- und umschriebenes Achteck. --- \Go{or-1.3-s282}{§. 282}. Das umschriebene Sechseck. Beschreibung eines Kegelschnitts an fünf gegebene Gerade. --- \Go{or-1.3-s283}{§. 283}. Um (In) zwei um (in) einen Kegelschnitt beschriebene Dreiecke lässt sich ein zweiter Kegelschnitt beschreiben. --- \Go{or-1.3-s284}{§. 284}. Gegenseitiges Entsprechen zwischen den Puncten und Tangenten zweier Kegelschnitte.

\NFolio{MB1}{22}\Head{\HeadMark{1.0-h101}{Fünftes Capitel. Allgemeinere Darstellung des gegenseitigen Entsprechens zwischen Puncten und geraden Linien}Fünftes Capitel.\NL Allgemeinere Darstellung des gegenseitigen Entsprechens zwischen Puncten und geraden Linien.}
\Go{or-1.3-s285}{§. 285}. Auch bei bloss geradlinigen Figuren können durch das Vertauschen der Puncte mit Geraden und der Geraden mit Puncten aus gegebenen Sätzen analoge abgeleitet werden. --- \Go{or-1.3-s286}{§. 286}. Analytischer Beweis dafür. Gegenseitige Beziehung, in welche bei zwei Ebenen alle Puncte der einen mit den Geraden der andern sich setzen lassen. --- \Go{or-1.3-s287}{§. 287}. Jeder Curve der einen Ebene gehört alsdann eine Curve in der andern an, so dass wechselseitig den Puncten der einen Curve die Tangenten der andern entsprechen. --- \Go{or-1.3-s288}{§. 288}. \Go{or-1.3-s289}{289}. Die vier ersten Paare sich entsprechender Puncte und Linien können bei dieser Beziehungsart nach Willkür genommen werden. --- \Go{or-1.3-s290}{§. 290}. Hierbei stattfindende Gleichheit der Doppelschnittsverhältnisse. --- \Go{or-1.3-s291}{§. 291}--\Go{or-1.3-s294}{294}. Merkwürdige Art, wie auch dieselben Vieleckschnittsverhältnisse in der entsprechenden Figur sich wieder zeigen. --- \Go{or-1.3-s295}{§. 295}. Folgerungen daraus. --- \Go{or-1.3-s296}{§. 296}. Erfindung analoger Sätze in Bezug auf Vieleckschnittsverhältnisse. --- \Go{or-1.3-s297}{§. 297}. Beispiele. --- \Go{or-1.3-s298}{§. 298}. Alle Eigenschaften der dritten Classe sind paarweise vorhanden.

\selectlanguage{german}\frenchspacing
\UnitStart{1.1}{No. 1.1}{1.1. Darstellung des barycentrischen Calculs}
\Source{Leipzig: Barth, 1827. \emph{Gesammelte Werke}~I (1885), pp.~23--166}
\PaperTitle{\NFolio{MB1}{23}Erster Abschnitt.\NL Darstellung des barycentrischen Calculs und einer darauf gegründeten analytischen Geometrie.}
\NFolio{MB1}{25}\Head{\HeadMark{1.1-h104}{Erstes Capitel. Vom Schwerpuncte}Erstes Capitel.\NL Vom Schwerpuncte.}
\SecKey{1.1-s1}§. 1. \Sp{Vorerinnerung}. Die Bezeichnung eines Theils einer geraden Linie durch Nebeneinanderstellung der zwei Buchstaben, womit man die Grenzpuncte desselben benannt hat, soll hier nicht als Ausdruck für den absoluten Werth des Theils gebraucht werden, sondern zugleich durch die verschiedene Stellung der Buchstaben angeben, ob dieser Werth, nach der einmal festgesetzten positiven Richtung der Linie, als positiv oder negativ zu betrachten ist.

Ein Punct kann sich nämlich in einer geraden Linie nach zwei verschiedenen Richtungen bewegen, von denen die eine der andern entgegengesetzt ist. Die eine dieser Richtungen heisse die positive, die andere die negative. Sind nun \(A\) und \(B\) beliebige zwei Puncte einer geraden Linie, so verstehe man unter dem Ausdrucke \(AB\) den Werth des zwischen \(A\) und \(B\) enthaltenen Theils der Linie, positiv oder negativ genommen, je nachdem ein in der Linie fortgehender Punct, um von dem, in dem Ausdrucke zuerst gesetzten Puncte \(A\) zu dem nachfolgenden \(B\) zu gelangen, sich in der positiven oder negativen Richtung bewegen muss.

Hiernach ist also immer:
\[AB+BA=0;\]
und wenn \(C\) einen dritten Punct derselben Geraden bedeutet, mag dieser dritte Punct zwischen \(A\) und \(B\), oder ausserhalb, auf der Seite von \(A\) oder der Seite von \(B\) liegen,
\[BC+CA+AB=0 \tag*{I)}\]
\[CB-CA=AB,\text{ u. s. w.} \tag*{II)}\]

Bei zwei verschiedenen geraden Linien ist die positive Richtung der einen von der andern im Allgemeinen ganz unabhängig. Sind \NFolio{MB1}{26}sich aber die Linien parallel, so wollen wir, nach Festsetzung der positiven Richtung der einen, die der andern so bestimmen, dass, wenn die andere parallel mit sich fortbewegt wird, bis sie mit der erstern Linie zusammenfällt, sie dann beide auch hinsichtlich der positiven Richtung identisch sind.

Sind daher \(A\), \(B\), \(C\), \(D\) die vier auf einander folgenden Spitzen eines Parallelogramms, so hat man
\[AB=DC\text{ und }BC=AD,\]
dagegen
\[AB+CD=0\]
und
\[BC+DA=0.\]
Ist ferner \(P\) (\Go{or-fig-MB1_026.1}{Fig. 1}) der Durchschnitt der zwei Geraden \(AB\) und \(A'B'\), und laufen \(AA'\) und \(BB'\) einander parallel, so verhält sich immer
\[AP:BP=AA':BB',\]
mögen die zwei Parallelen \(AA'\) und \(BB'\) auf einerlei oder verschiedenen Seiten des Punctes \(P\) liegen, nur dass im erstern Falle die Exponenten der beiden Verhältnisse positiv, im letztern negativ sind.

\Figs{\OneFig{MB1_026.1}{1}}
\ShortRule
\SecKey{1.1-s2}§. 2. \Sp{Aufgabe}. Durch zwei gegebene Puncte \(A\) und \(B\) (\Go{or-fig-MB1_026.1}{Fig. 1}) sind zwei Parallellinien \(AA'\) und \(BB'\) gezogen. Bezeichnen ferner \(a\) und \(b\) zwei Zahlen, die in einem gegebenen Verhältnisse zu einander stehen, deren Summe aber nicht Null ist. Es wird verlangt, die zwei Parallelen durch eine dritte Gerade so zu schneiden, dass, wenn \(A'\) und \(B'\) die resp. Durchschnittspuncte sind,
\[a.AA'+b.BB'=0\]
ist.

\Sp{Auflösung}. Man ziehe die Gerade \(AB\), und theile dieselbe in \(P\) dergestalt, dass
\[AP:PB=b:a,\]
so wird jede durch \(P\) gehende und die Parallelen schneidende Gerade, wie \(A'PB'\), und keine andere, die geforderte Eigenschaft haben.

\NFolio{MB1}{27}Denn wegen der ähnlichen Dreiecke \(AA'P\), \(BB'P\) verhält sich:
\[AA':BB'=AP:BP=AP:-PB=b:-a;\]
folglich ist
\[a.AA'+b.BB'=0,\]
wie verlangt wurde.

Es kann aber auch keine andere, durch \(P\) nicht gehende Gerade die Parallelen auf die verlangte Weise schneiden. Denn sei \(A''B''\) eine solche Gerade, welche den Parallelen in \(A''\) und \(B''\) begegne. Man lege durch \(P\) mit \(A''B''\) eine Parallele \(A'B'\), welche die Parallelen \(AA'\) und \(BB'\) in \(A'\) und \(B'\) schneide, und mit \(AA'\), \(BB'\) eine Parallele \(PP''\), welche \(A''B''\) in \(P''\) treffe, so ist
\[A'A''=B'B''=PP'',\]
folglich
\[a.A'A''+b.B'B''=(a+b)PP''.\]
Es ist aber nach dem eben Erwiesenen:
\[a.AA'+b.BB'=0,\]
mithin
\[a(AA'+A'A'')+b(BB'+B'B'')=(a+b)PP'',\]
d. i.
\[a.AA''+b.BB''=(a+b)PP'',\]
also nicht \(=0\).

\SecKey{1.1-s3}§. 3. \Sp{Zusätze}. \emph{a}) Was von einer, die Parallelen schneidenden, geraden Linie bewiesen worden, gilt offenbar auch von einer sie schneidenden Ebene. Jede durch \(P\) gelegte Ebene und keine andere wird die zwei Parallelen so schneiden, dass, wenn \(A'\) und \(B'\) die Durchschnittspuncte sind,
\[a.AA'+b.BB'=0\]
ist. Geht aber eine Ebene nicht durch \(P\), und trifft sie die durch \(P\) mit \(AA'\), \(BB'\) gezogene Parallele in \(P''\) und \(AA'\), \(BB'\) in \(A''\), \(B''\), so ist immer:
\[a.AA''+b.BB''=(a+b)PP''.\]

\emph{b}) Die Lage des Punctes \(P\) ist blos von der Lage der Puncte \(A\) und \(B\), mit denen er in gerader Linie enthalten ist, und von dem Verhältnisse \(a:b\) abhängig, keineswegs aber von dem Winkel, den die Parallelen durch \(A\) und \(B\) mit \(AB\) machen. Haben \(a\) und \(b\) einerlei Vorzeichen, so muss einerlei Vorzeichen auch den ihnen proportionalen \(BP\) und \(PA\) zukommen; \(P\) liegt dann folglich zwischen \(A\) und \(B\), näher dem \(A\) oder dem \(B\), nachdem \(a>b\) \NFolio{MB1}{28}oder \(b>a\). Für \(a=b\) ist \(P\) der Mittelpunct von \(AB\). Sind \(a\) und \(b\) mit entgegengesetzten Vorzeichen behaftet, so müssen es auch \(BP\) und \(PA\) sein, folglich \(PB\) und \(PA\) einerlei Vorzeichen haben. In diesem Falle liegt daher \(P\) ausserhalb \(AB\), und zwar auf der Seite von \(A\) oder der Seite von \(B\), nachdem \(PB\) oder \(PA\) der grössere von beiden Abständen, d. h. nachdem absolut \(a>b\) oder \(b>a\) ist. Auch hier also liegt \(P\) demjenigen der beiden Puncte \(A\) und \(B\) näher, welcher den absolut grösseren Coefficienten hat.

\emph{c}) Denkt man sich in \(A\) und \(B\) Gewichte angebracht, welche den Zahlen \(a\) und \(b\) proportional sind, so ist \(P\) der Schwerpunct dieses Systems. Heisse daher auch gegenwärtig \(P\) der \Sp{Schwerpunct} der Puncte \(A\) und \(B\) mit den resp. Coefficienten \(a\) und \(b\).

\SecKey{1.1-s4}§. 4. \Sp{Aufgabe}. Drei Parallelen \(AA'\), \(BB'\), \(CC'\) (\Go{or-fig-MB1_028.2}{Fig. 2}), welche durch drei gegebene Puncte \(A\), \(B\), \(C\) gehen, --- mögen die Parallelen in der Ebene \(ABC\) selbst enthalten sein oder nicht, --- durch eine Ebene so zu schneiden, dass, wenn \(A'\), \(B'\), \(C'\) die resp. Schneidungspuncte, und \(a\), \(b\), \(c\) in gegebenen Verhältnissen zu einander stehende Zahlen bezeichnen, welche nicht Null zur Summe haben,
\[a.AA'+b.BB'+c.CC'=0\]
ist.

\Figs{\OneFig{MB1_028.2}{2}}
\Sp{Auflösung}. 1) Man verbinde beliebige zwei der drei gegebenen Puncte, z. B. \(A\) und \(B\) durch eine Gerade, und theile diese in \(P\) dergestalt, dass
\[BP:PA=a:b,\]
dass folglich \(P\) der Schwerpunct von \(A\) und \(B\) mit den resp. Coefficienten \(a\) und \(b\) ist.

2) Man ziehe \(PC\) und nehme darin den Punct \(Q\) so, dass
\[CQ:QP=a+b:c,\]
dass mithin \(Q\) der Schwerpunct von \(P\) und \(C\) mit den resp. Coefficienten \(a+b\) und \(c\) ist.

Jede durch den Punct \(Q\) gelegte Ebene, und keine andere, wird alsdann der Aufgabe Genüge leisten.

Um dieses zu beweisen, ziehe man noch durch \(P\) eine Parallele \(PP'\) mit den Parallelen \(AA'\), \(BB'\), \(CC'\). Schneide nun irgend eine durch \(Q\) gelegte Ebene die Parallelen durch \(A\), \(B\), \(C\), \(P\) in \(A'\), \(B'\), \(C'\), \(P'\), so ist, nach \Go{or-1.1-s3}{§. 3}, \emph{a} wegen 1):
\[a.AA'+b.BB'=(a+b).PP',\] \NFolio{MB1}{29}und wegen 2):
\[(a+b).PP'+c.CC'=0,\]
folglich:
\[a.AA'+b.BB'+c.CC'=0.\]

Dass aber jede andere nicht durch \(Q\) gehende Ebene die Forderung der Aufgabe nicht erfülle, wird so bewiesen. Schneide eine solche Ebene die Parallelen durch \(A\), \(B\), \(C\), \(P\) in \(A''\), \(B''\), \(C''\), \(P''\), und eine noch durch \(Q\) gezogene Parallele in \(Q''\), so ist wegen 1):
\[a.AA''+b.BB''=(a+b).PP'',\]
und wegen 2):
\[(a+b).PP''+c.CC''=(a+b+c).QQ'';\]
folglich
\[a.AA''+b.BB''+c.CC''=(a+b+c).QQ'',\]
also nicht \(=0\).

\SecKey{1.1-s5}§. 5. \Sp{Zusätze}. \emph{a}) Der Punct \(Q\) ist mit den drei gegebenen Puncten \(A\), \(B\), \(C\) in einer und derselben Ebene enthalten, und seine Lage darin blos von der Lage der Puncte \(A\), \(B\), \(C\) und den Verhältnissen ihrer Coefficienten \(a:b:c\) abhängig, nicht aber von der Lage der Parallelen gegen die Ebene, und eben so wenig von der Wahl der beiden Puncte, mit denen man den Anfang der Construction macht. Denn könnte durch eine andere Wahl auch ein anderer Punct gefunden werden, so müssten alle Ebenen, welche durch diesen und nicht zugleich durch \(Q\) gehen, der Aufgabe ebenfalls Genüge leisten, was gegen das Erwiesene streitet.

\emph{b}) Bringt man in \(A\), \(B\) und \(C\) Gewichte an, die sich wie \(a:b:c\) verhalten, so zeigt die Mechanik, dass \(Q\) der Schwerpunct dieses Systems ist. Heisse demnach auch gegenwärtig \(Q\) der \Sp{Schwerpunct} von \(A\), \(B\) und \(C\) mit den resp. Coefficienten \(a\), \(b\) und \(c\).

\SecKey{1.1-s6}§. 6. \Sp{Aufgabe}. Durch vier gegebene Puncte \(A\), \(B\), \(C\) und \(D\) (\Go{or-fig-MB1_030.3}{Fig. 3}), --- mögen dieselben in einer Ebene liegen oder nicht, --- sind vier Parallelen nach einer beliebigen Richtung gezogen. Es wird verlangt, diese Parallelen durch eine Ebene so zu schneiden, dass, wenn \(A'\), \(B'\), \(C'\), \(D\Sic{11}\) die resp. Durchschnittspuncte und \(a\), \(b\), \(c\), \(d\) Coefficienten bezeichnen, die in gegebenen Verhältnissen zu einander stehen, und nicht Null zur Summe haben,
\[a.AA'+b.BB'+c.CC'+d.DD'=0\]
ist.

\Sp{Auflösung}. 1) Man suche von irgend zweien der gegebenen Puncte mit ihren resp. Coefficienten, z. B. von \(A\) mit dem Coefficienten \NFolio{MB1}{30}\(a\) und \(B\) mit dem Coefficienten \(b\), den Schwerpunct, welcher \(P\) sei.

2) Von \(P\) mit dem Coefficienten \(a+b\) und den beiden übrigen Puncten \(C\) und \(D\) mit ihren Coefficienten \(c\) und \(d\) suche man nach Anleitung der vorigen Aufgabe wiederum den Schwerpunct.

\Figs{\OneFig{MB1_030.3}{3}}
Sei dieser \(Q\), so wird jede durch \(Q\) gelegte Ebene und keine andere die verlangte Eigenschaft haben.

Denn schneide eine solche Ebene die Parallelen durch \(A\), \(B\), \(C\), \(D\) und eine noch durch \(P\) gezogene Parallele in \(A'\), \(B'\), \(C'\), \(D'\) und \(P'\), so ist wegen 1):
\[a.AA'+b.BB'=(a+b).PP',\]
und wegen 2):
\[(a+b).PP'+c.CC'+d.DD'=0,\]
folglich
\[a.AA'+b.BB'+c.CC'+d.DD'=0.\]

Schneide ferner eine andere nicht durch \(Q\) gehende Ebene die Parallelen in \(A''\), \(B''\), \(C''\), \(D''\), \(P''\), und eine noch durch \(Q\) gezogene in \(Q''\), so ist wegen 1):
\[a.AA''+b.BB''=(a+b).PP'',\]
und wegen 2):
\[(a+b).PP''+c.CC''+d.DD''=(a+b+c+d).QQ'',\]
folglich
\[a.AA''+b.BB''+c.CC''+d.DD''=(a+b+c+d).QQ'',\]
also nicht \(=0\).

\SecKey{1.1-s7}§. 7. \Sp{Zusatz}. Heisse der so gefundene Punct \(Q\), aus demselben Grunde wie bei den vorigen Aufgaben, der \Sp{Schwerpunct} der Puncte \(A\), \(B\), \(C\), \(D\) mit den resp. Coefficienten \(a\), \(b\), \(c\), \(d\). Er ist eben so wenig, wie dort, von der Lage der Parallelen und von \NFolio{MB1}{31}der Folge, in welcher man die vier Puncte nach und nach in Betrachtung zieht, abhängig.

\SecKey{1.1-s8}§. 8. So wie in den bisherigen Aufgaben von zwei zu drei und von drei zu vier gegebenen Puncten übergegangen wurde, lässt sich nun weiter von vier zu fünf Puncten u. s. w. fortgehen, und somit im Allgemeinen folgender Satz erweisen.

\emph{Ist eine beliebige Anzahl \(=\nu\) von Puncten \(A\), \(B\), \(C\), \(\ldots\), \(N\) mit resp. Coefficienten \(a\), \(b\), \(c\), \(\ldots\), \(n\) gegeben, deren Summe nicht \(=0\) ist, so kann immer ein Punct \(S\), und nur einer, --- der Schwerpunct, --- von der Beschaffenheit gefunden werden, dass, wenn man durch die gegebenen Puncte und den Punct \(S\) nach einer beliebigen Richtung Parallelen zieht, und diese mit einer willkürlich gelegten Ebene schneidet, welches resp. in \(A'\), \(B'\), \(C'\), \(\ldots\), \(N'\), \(S'\) geschehe, dass dann immer}
\[a.AA'+b.BB'+c.CC'+\ldots+n.NN'=(a+b+c+\ldots+n).SS',\]
\emph{und folglich, wenn die Ebene durch \(S\) selbst geht,}
\[a.AA'+b.BB'+c.CC'+\ldots+n.NN'=0\]
\emph{ist.}

Um diesen Satz sogleich in seiner Allgemeinheit darzuthun, suche man nach \Go{or-1.1-s2}{§. 2} von beliebigen zweien der gegebenen Puncte, z. B. von \(A\) und \(B\) mit ihren Coefficienten \(a\) und \(b\), den Schwerpunct. Heisse dieser \(P\), und eine durch ihn gezogene Parallele schneide die beliebig gelegte Ebene in \(P'\), so ist
\[a.AA'+b.BB'=(a+b).PP',\]
und folglich
\[\begin{aligned} &a.AA'+b.BB'+c.CC'+\ldots+n.NN' \\ &=(a+b).PP'+c.CC'+\ldots\Sic{12} n.NN'. \end{aligned}\]

Auf diese Weise ist das gegebene System von \(\nu\) Puncten mit ihren Coefficienten auf ein anderes von \(\nu-1\) Puncten \(P\), \(C\), \(\ldots\), \(N\) mit den Coefficienten
\[a+b, c, \ldots, n\]
zurückgebracht, bei welchem die Summe der Coefficienten
\[(a+b)+c+\ldots+n\]
und die Summe der Producte aus den Coefficienten in die Abschnitte der Parallelen, der Summe der Coefficienten und der Summe der Producte im ersten Systeme gleich sind. Eben so lässt sich dieses zweite System von \(\nu-1\) Puncten in ein drittes von \(\nu-2\) Puncten umwandeln, und so ferner, bis man endlich nach \(\nu-1\) solchen Umwandlungen auf einen einzigen Punct \(S\) kommt, bei dem der \NFolio{MB1}{32}Coefficient und das Product aus diesem Coefficienten in den dem \(S\) zugehörigen Abschnitt \(SS'\), der Summe der Coefficienten und der Summe der Producte in dem ursprünglich gegebenen Systeme gleich sind.

Dass es übrigens nur Einen Punct dieser Art geben kann, und folglich immer derselbe Punct gefunden werden muss, in welcher Folge man auch die gegebenen Puncte verbindet, erhellet schon daraus, weil, wenn noch ein anderer Punct \(\Sigma\) dieselbe Eigenschaft besässe, für jede durch \(\Sigma\) gelegte Ebene, also auch für eine solche, welche nicht durch \(S\) geht,
\[a.AA'+\ldots+n.NN'=0\]
sein müsste. Dieses widerspricht aber dem Vorigen, weil für eine solche Ebene, wenn sie eine Parallele durch \(S\) in \(S'\) schneidet,
\[a.AA'+\ldots+n.NN'=(a+\ldots+n).SS',\]
also nicht \(=0\) ist.

\SecKey{1.1-s9}§. 9. Es wurde bisher angenommen, dass die Summe der den gegebenen Puncten zugehörigen Coefficienten nicht \(=0\) sei. Ist sie aber dieses, so ersieht man sogleich, dass ein solches System keinen construirbaren Schwerpunct haben kann, indem sonst, wegen
\[a.AA'+b.BB'+\ldots=(a+b+\ldots=0).SS',\]
auch durch jede andere, nicht durch \(S\) gehende Ebene die Forderung der Aufgabe,
\[a.AA'+b.BB'+\ldots=0,\]
erfüllt würde, welches im Allgemeinen, d. h. für jedwede Lage der gegebenen Puncte, gar nicht möglich ist. Es macht daher dieser specielle Fall eine besondere Untersuchung nothwendig.

Seien also die Puncte \(A\), \(B\), \(C\), \(..\), \(N\) mit ihren resp. Coefficienten \(a\), \(b\), \(c\), \(..\), \(n\), deren Summe
\[a+b+c+..+n=0\]
sei, gegeben, so kann nicht auch
\[b+c+..+n=0\]
sein, weil sonst \(a=0\) sein müsste, und in diesem Falle der Punct \(A\) als gar nicht vorhanden zu betrachten wäre. Von den Puncten \(B\), \(C\), \(..\), \(N\) mit ihren Coefficienten \(b\), \(c\), \(..\), \(n\) wird sich daher auf die in \Go{or-1.1-s8}{§. 8} gelehrte Weise der Schwerpunct finden lassen. Sei dieser \(T\), und irgend eine Ebene schneide die durch \(A\), \(B\), \(..\), \(N\), \(T\) gezogenen Parallelen in \(A'\), \(B'\), \(..\), \(N'\), \(T'\), so ist
\[b.BB'+..+n.NN'=(b+..+n).TT'=-a.TT'.\] \NFolio{MB1}{33}Hierdurch wird
\[a.AA'+b.BB'+..+n.NN'=a.AA'-a.TT',\]
und unsere Aufgabe kommt somit darauf hinaus, die Ebene so zu legen, dass
\[a.AA'-a.TT'=0,\]
d. h. \(AA'=TT'\) ist. Wegen des Parallelismus der Linien \(AA'\), \(TT'\) thut aber dieser Bedingung jede Ebene Genüge, welche mit der Geraden \(AT\) parallel geht, und keine andere.

Ist also bei einem gegebenen Systeme von Puncten die Summe der Coefficienten \(=0\), so kann man es immer auf zwei Puncte reduciren, --- wenn es anders nicht blos aus zwei Puncten besteht, --- und für jede Ebene, welche mit der, diese zwei Puncte verbindenden, Geraden parallel geht, und für keine andere, ist die Summe der Producte
\[a.AA'+\ldots=0.\]
Der eine dieser zwei Puncte war vorhin einer der gegebenen Puncte selbst, --- auch kann man dafür begreiflich den Schwerpunct von mehreren derselben nehmen, --- der andere ist der Schwerpunct der übrigen. Es lassen sich daher immer, wenn die Anzahl der gegebenen Puncte grösser als zwei ist, mehrere Paare solcher Puncte finden. Allein die, jedes dieser Paare verbindenden, Geraden sind sämmtlich mit einander parallel, weil es sonst Ebenen gäbe, die nicht einer und derselben Geraden parallel wären, und dennoch zugleich die Forderung der Aufgabe erfüllten.

Der Definition des Schwerpunctes gemäss, als eines solchen, in welchem sich alle, unserer Aufgabe Genüge leistenden Ebenen schneiden, und weil Parallelen als Linien anzusehen sind, die sich erst in unendlicher Entfernung schneiden, können wir daher auch sagen: \emph{der Schwerpunct liegt in dem Falle, wenn die Summe der Coefficienten \(=0\) ist, unendlich entfernt}, nach einer Richtung, die durch die letzt gefundenen Parallelen bestimmt wird.

\SecKey{1.1-s10}§. 10. Indessen findet bei diesem speciellen Falle eine Ausnahme statt. Denn gesetzt, der Schwerpunct \(T\) der Puncte \(B\), \(C\), \(..\), \(N\) ergäbe sich identisch mit dem Puncte \(A\) selbst, so würde auch \(TT'\) identisch mit \(AA'\), und die Summe
\[a.AA'+b.BB'+..+n.NN'\]
immer \(=0\) sein, wie man auch die Ebene legen möchte. \emph{Wenn also bei einem Systeme von Puncten mit ihren Coefficienten die Summe der letztern \(=0\), und überdies einer der Puncte der Schwerpunct der} \NFolio{MB1}{34}\emph{übrigen ist}, so erfüllt jedwede Ebene die Forderung, oder mit anderen Worten, \emph{ein solches System hat gar keinen Schwerpunct.}

Um ein System dieser Art zu erhalten, hat man nur von einem gewöhnlichen Systeme, bei welchem die Summe der Coefficienten nicht \(=0\) ist, den Schwerpunct zu suchen, und diesen als neuen Punct mit einem Coefficienten hinzuzufügen, welcher der negativen Summe der gegebenen gleich ist.

\SecKey{1.1-s11}§. 11. Aus dem in \Go{or-1.1-s8}{§. 8} gegebenen Begriffe des Schwerpunctes lassen sich mehrere Folgerungen ziehen.

Sei von den Puncten \(A\), \(B\), \(C\), \(D\) mit den resp. Coefficienten \(a\), \(b\), \(c\), \(d\) der Schwerpunct \(S\), so ist, \(A'\), \(B'\), \(C'\), \(D'\), \(S'\) in der schon oft gebrauchten Bedeutung genommen und zur Abkürzung
\[a+b+c+d=s\]
gesetzt:
\[a.AA'+b.BB'+c.CC'+d.DD'=s.SS';\]
folglich auch für jede Lage der die Parallelen schneidenden Ebene:
\[a.AA'+b.BB'+c.CC'-s.SS'=-d.DD',\]
d. h. von den Puncten \(A\), \(B\), \(C\), \(S\) mit den resp. Coefficienten \(a\), \(b\), \(c\), \(-s\) ist \(D\) der Schwerpunct.

Man hat ferner:
\[a.AA'+b.BB'=s.SS'-c.CC'-d.DD'.\]

Sei nun von \(A\) und \(B\) mit den Coefficienten \(a\) und \(b\) der Schwerpunct \(P\), also
\[a.AA'+b.BB'=(a+b).PP',\]
so ist auch
\[s.SS'-c.CC'-d.DD'=(a+b).PP';\]
d. h. die Puncte \(A\) und \(B\) mit den Coefficienten \(a\) und \(b\) haben denselben Schwerpunct, welcher den Puncten \(C\), \(D\) und \(S\) mit den Coefficienten \(c\), \(d\) und \(-s\) zukommt.

Da sich das Gesagte auf jede grössere und geringere Anzahl von Puncten anwenden lässt, so schliessen wir daraus: Jeder Punct eines Systems lässt sich als Schwerpunct der übrigen Puncte betrachten, wenn zu diesen, als neuer Punct, der Schwerpunct des ganzen Systems mit einem Coefficienten hinzugefügt wird, welcher der negativen Summe aller Coefficienten gleich ist. --- Auch hat ein beliebiger Theil der Puncte des Systems denselben Schwerpunct, welchen der übrige Theil nebst dem Schwerpuncte des ganzen Systems mit dem gedachten Coefficienten hat.

\NFolio{MB1}{35}Wenn ferner einem Systeme der Schwerpunct gänzlich fehlt (\Go{or-1.1-s10}{§. 10}), so wird auf eben die Art bewiesen, dass nicht nur jeder Punct des Systems der Schwerpunct der übrigen ist, sondern auch je zwei Theile, in welche man das ganze System zerlegt, einerlei Schwerpunct haben.

\SecKey{1.1-s12}§. 12. Noch mannigfaltiger werden die Folgerungen, wenn man zwei oder mehrere Systeme zugleich in Betrachtung zieht. --- Seien \(A\), \(B\), \(C\) die Puncte des einen Systems, \(a\), \(b\), \(c\) die resp. Coefficienten und \(P\) der Schwerpunct; \(D\), \(E\) mit den Coefficienten \(d\), \(e\) die Puncte eines zweiten Systems und \(Q\) dessen Schwerpunct. Man ziehe durch sämmtliche Puncte \(A\), \(B\), \(C\), \(P\), \(D\), \(E\), \(Q\) Parallelen, und schneide diese mit einer beliebig gelegten Ebene in den Puncten \(A'\), \(B'\), \(\ldots\), \(Q'\), so ist, wenn man zur Abkürzung
\[a+b+c=p\text{ und }d+e=q\]
setzt:
\[a.AA'+b.BB'+c.CC'=p.PP' \tag*{1)}\]
\[d.DD'+e.EE'=q.QQ'. \tag*{2)}\]

Man addire beide Gleichungen, nachdem man sie zuvor mit den beliebig zu nehmenden Zahlen \(m\) und \(n\) resp. multiplicirt hat, so kommt:
\[\begin{aligned} &ma.AA'+mb.BB'+mc.CC'+nd.DD'+ne.EE' \\ &=mp.PP'+nq.QQ', \end{aligned} \tag*{3)}\]
d. h. der Schwerpunct von \(A\), \(B\), \(C\), \(D\), \(E\) mit den Coefficienten \(ma\), \(mb\), \(mc\), \(nd\), \(ne\) ist zugleich der Schwerpunct von \(P\) und \(Q\) mit den Coefficienten \(mp\) und \(nq\).

Setzen wir ferner, der Punct \(D\) des zweiten Systems sei identisch mit dem Puncte \(A\) des ersten, also auch \(DD'\) mit \(AA'\), so zieht sich 3) in
\[(ma+nd)AA'+mb.BB'+mc.CC'+ne.EE'=mp.PP'+nq.QQ'\]
zusammen, und wenn wir nun das Verhältniss \(m:n\) so bestimmen, dass
\[ma+nd=0\]
wird, also
\[m:n=d:-a\]
setzen:
\[bd.BB'+cd.CC'-ae.EE'=dp.PP'-aq.QQ'.\]
Somit kann man also einen Punct, welchen zwei Systeme gemeinschaftlich haben, aus ihnen eliminiren.

\NFolio{MB1}{36}Eben so würde, wenn \(C\) mit \(Q\) identisch wäre, die Elimination dieses Punctes
\[aq.AA'+bq.BB'+cd.DD'+ce.EE'=pq.PP'\]
geben, also \(P\) der Schwerpunct von \(A\), \(B\), \(D\), \(E\) mit den Coefficienten \(aq\), \(bq\), \(cd\), \(ce\) sein; u. s. w.

Man begreift ohne weitern Zusatz, wie sich das hier nur von zwei Systemen Gesagte auf die Verbindung jeder beliebigen Anzahl von Systemen und beliebiger Mengen ihrer Puncte ausdehnen lässt.

\ShortRule
\Head{\HeadMark{1.1-h159}{Zweites Capitel. Der barycentrische Calcul}Zweites Capitel.\NL Der barycentrische Calcul.}
\SecKey{1.1-s13}§. 13. Bei Rechnungen, wie wir so eben (\Go{or-1.1-s11}{§. 11} und \Go{or-1.1-s12}{12}) führten, bietet sich gleichsam von selbst eine kleine Abkürzung dar. Da nämlich die Glieder aller jener Gleichungen Producte aus numerischen Coefficienten in Abschnitte von Parallelen sind, von denen die einen Endpuncte sämmtlich in einer Ebene liegen, die andern aber gegebene oder daraus zu bestimmende Puncte sind, und folglich das Unterscheidende der Abschnitte nichts anders, als diese letztern Puncte selbst ausmachen, so können wir, ohne Verwirrung fürchten zu müssen, in den Gleichungen die Abschnitte durch die, diese Puncte bezeichnenden, Buchstaben allein ausdrücken. Ist also z. B. \(S\) der Schwerpunct von \(A\), \(B\), \(C\) mit den Coefficienten \(a\), \(b\), \(-c\), und folglich
\[a.AA'+b.BB'-c.CC'=(a+b-c).SS',\]
so schreibe man statt dessen:
\[aA+bB-cC=(a+b-c)S.\]

Und wirklich könnte man auch nicht einfacher den blossen Satz, dass \(S\) der Schwerpunct von \(A\), \(B\), \(C\) mit den Gewichten \(a\), \(b\), \(-c\) sei, und dass man sich in \(S\) diese Gewichte vereinigt zu denken habe, durch die Zeichen der Algebra darstellen. Allein unsere Formel ist mehr, als ein blos abgekürzter Ausdruck dieses Satzes, in \NFolio{MB1}{37}welchem Falle sie nur die Gestalt einer algebraischen Gleichung hätte, noch nicht aber algebraische Operationen mit sich vornehmen liesse. Indem man \(A\), \(B\), \(C\), \(\ldots\) nicht mehr als die blossen Puncte, sondern als die ihnen entsprechenden Abschnitte nimmt, --- woran man aber im Verlauf der Rechnung nicht weiter zu denken braucht, --- stellt jene Formel zugleich eine Haupteigenschaft des Schwerpuncts in der Sprache der Algebra dar, und wird dadurch eben der Behandlung, wie jede andere algebraische Gleichung, fähig.

\SecKey{1.1-s14}§. 14. Die Rechnung mit solchen abgekürzten Formeln ist es nun, welche ich den \Sp{barycentrischen}, d. i. den aus dem Begriffe des Schwerpuncts abgeleiteten, Calcul genannt habe, einen Calcul, der es nicht nur mit wirklichen Zahlengrössen, sondern scheinbar auch mit blossen Puncten zu thun hat, dennoch aber von der gewöhnlichen Rechnungsweise der Algebra sich im Ganzen nicht unterscheidet. Der bessern Uebersicht willen halte ich es für dienlich, die, wiewohl schon in dem Vorhergehenden zur Genüge enthaltenen, Grundregeln des neuen Calculs in folgenden Sätzen noch kürzlich zusammenzustellen.

\SecKey{1.1-s15}§. 15. 1) Die Gegenstände des barycentrischen Calculs sind Puncte und numerische Coefficienten derselben. Erstere werden mit den grossen Buchstaben des Alphabets, letztere mit den kleinen bezeichnet und erstern mit ihren Zeichen vorgesetzt. So heisst z. B. \(aA\), oder \(+aA\) im Zusammenhange, der Punct \(A\) mit dem Coefficienten \(a\); \(-bB\), der Punct \(B\) mit dem Coefficienten \(-b\). Ist der Coefficient die Einheit, so wird nur das Zeichen derselben dem Puncte vorgesetzt, als \(A\) oder \(+A\), \(-B\), d. i. \(A\) mit dem Coefficienten \(1\), \(B\) mit dem Coefficienten \(-1\).

2) Dass von den Puncten \(A\), \(B\), \(C\), \(D\), \(\ldots\), denen resp. die Coefficienten \(a\), \(b\), \(c\), \(d\), \(\ldots\) zukommen, \(S\) der Schwerpunct ist, wird ausgedrückt durch:
\[aA+bB+cC+dD+\ldots=(a+b+c+d+\ldots)S, \tag*{I)}\]
so dass auf der einen Seite des Gleichheitszeichens die Puncte mit ihren Coefficienten und auf der andern der Schwerpunct mit einem Coefficienten steht, welcher der algebraischen Summe jener Coefficienten gleich ist.

3) Dass die Puncte \(A\), \(B\), \(C\), \(\ldots\) mit den Coefficienten \(a\), \(b\), \(c\), \(\ldots\) denselben Schwerpunct, als die Puncte \(F\), \(G\), \(..\) mit den Coefficienten \(f\), \(g\), \(..\) haben, vorausgesetzt, dass die Summe der Coefficienten der \NFolio{MB1}{38}erstern Punkte \(a+b+c\Sic{13}\ldots=\) der Summe der Coefficienten der letztern \(f+g+\ldots\) ist, dies drückt die Gleichung aus:
\[aA+bB+cC+\ldots=fF+gG+\ldots \tag*{II)}\]

Sind von den ursprünglich gegebenen Coefficienten zweier Systeme mit einerlei Schwerpuncte die Summen nicht gleich, so hat man nur jeden Coefficienten des einen Systems mit der Summe der Coefficienten des andern Systems zu multipliciren, um diese Gleichheit herzustellen, und somit die Identität der Schwerpuncte durch eine Gleichung ausdrücken zu können.

4) Die Gleichung
\[aA+bB+cC+\ldots=0, \tag*{III)}\]
welche nur unter der Voraussetzung statt finden kann, dass auch die Summe der Coefficienten
\[a+b+c+\ldots=0\]
ist, zeigt an, dass das System der Puncte \(A\), \(B\), \(C\), \(\ldots\) mit den Coefficienten \(a\), \(b\), \(c\), \(\ldots\) keinen Schwerpunct hat.

5) Alle Gleichungen des barycentrischen Calculs haben eine der drei Formen I), II) und III) und müssen diese Formen auch bei allen Umwandlungen, die man mit ihnen vornimmt, behalten. Die auf solche Gleichungen anwendbaren Operationen der Algebra beschränken sich daher auf folgende zwei:

\emph{a}) dass man zu beiden Seiten der Gleichung Gleiches addirt oder subtrahirt; nur darf das zu Addirende oder Subtrahirende keine blosse Zahl, sondern muss ein Punct oder das Aggregat mehrerer Puncte mit ihren Coefficienten sein.

\emph{b}) dass man beide Seiten mit Gleichem multiplicirt oder dividirt; nur darf der Multiplicator oder Divisor keine Puncte enthalten, sondern muss eine blosse Zahl sein.

6) Alle unter den Formen I), II), III) begriffenen Gleichungen haben dieses mit einander gemein, dass sie auch nach Weglassung der, die Puncte (oder vielmehr die den Puncten zugehörigen Abschnitte der Parallelen) bezeichnenden, Buchstaben noch Gleichungen bleiben. Den Grund dieser Gleichheit der Coefficientensummen zu beiden Seiten des Zeichens (\(=\)) giebt die im vorigen Capitel entwickelte Theorie. Wollte man nichts weiter, als durch Zeichen darstellen, dass ein gewisser Punct der Schwerpunct eines gegebenen Systems sei, oder dass zwei Systeme einerlei Schwerpunct haben, so wäre, jene Forderung der gleichen Coefficientensummen zu berücksichtigen, offenbar unnöthig, und man würde somit noch etwas \NFolio{MB1}{39}kürzere Formeln erhalten. Da diese Kürze in mehreren Fällen sehr zweckdienlich ist, so wollen wir alsdann, um solche Formeln von den eigentlichen Gleichungen zu unterscheiden, statt des Zeichens (\(=\)) das Zeichen (\(\equiv\)) gebrauchen, und hiernach statt der Gleichung I) die Formel
\[aA+bB+cC+\ldots\equiv S\]
schreiben, und statt der Gleichung II), auch wenn
\[a+b+c+..\]
nicht
\[=f+g+\ldots\]
ist, die Formel:
\[aA+bB+cC+\ldots\equiv fF+gG+\ldots\]

\SecKey{1.1-s16}§. 16. Wenn mit Hülfe der Algebra in der Geometrie ein Lehrsatz erwiesen, oder eine Aufgabe gelöst werden soll, so ist, ausser der Kenntniss der Algebra selbst, noch nöthig, dass man erstlich die geometrischen Bedingungen des Lehrsatzes oder der Aufgabe in algebraische Formeln einzukleiden wisse, und dass man zweitens das Resultat, welches man durch eine passende mit diesen Formeln angestellte Rechnung gefunden hat, wiederum in die Sprache der Geometrie zu übersetzen verstehe. Nun ist in den Sätzen des vorigen §. nur der Mechanismus des barycentrischen Calculs, nur die Form und die Behandlung seiner Gleichungen gezeigt worden. Denn wiewohl diese Gleichungen schon an sich nicht rein arithmetischer, sondern zugleich geometrischer Natur sind, indem sie sich immer auf ein gewisses System von Puncten beziehen, so wird doch von der in dem Vorigen gegebenen geometrischen Bedeutung derselben kein unmittelbarer Gebrauch gemacht werden. Es bleibt uns daher immer noch übrig, die Sätze aufzustellen, mittelst welcher man bei geometrischen Untersuchungen von den Eigenschaften einer Figur zu den barycentrischen Formeln, und umgekehrt, von diesen zu jenen übergehen kann, oder mit andern Worten, zu zeigen, wie und von welchen Eigenschaften einer Figur die oftgedachten Formeln als Bedingungsgleichungen auftreten können. Um aber diese Sätze ohne Unterbrechung mitzutheilen, müssen wir folgende, an \Go{or-1.1-s1}{§. 1} sich schliessende Vorerinnerungen einschalten.

\ShortRule
\SecKey{1.1-s17}§. 17. Der Perimeter eines Dreiecks kann von einem darin sich bewegenden Puncte nach doppeltem Sinne durchlaufen werden. Heisse die eine Bewegung, z. B. die von der Linken nach der \NFolio{MB1}{40}Rechten, wenn man sich innerhalb der Fläche des Dreiecks, und das Auge auf sie herabsehend denkt, die positive; die andere von der Rechten nach der Linken, die negative. Ist nun das Dreieck, wie gewöhnlich, durch irgend eine Zusammenstellung der drei an die Spitzen gesetzten Buchstaben ausgedrückt, so bezeichne dieser Ausdruck den positiven oder negativen Werth der Fläche des Dreiecks, je nachdem die Bewegung eines Punctes, durch den man sich den Perimeter des Dreiecks so beschrieben denkt, dass er die Spitzen in der durch den Ausdruck gegebenen Folge trifft, nach der vorhin gemachten Bestimmung positiv oder negativ ist. Wir ziehen hieraus nachstehende Folgerungen.

\SecKey{1.1-s18}§. 18. \emph{a}) Bezeichnen \(A\), \(B\), \(C\) die drei Spitzen eines Dreiecks, so haben die Ausdrücke für den Flächeninhalt: \(ABC\), \(BCA\), \(CAB\) einerlei Werth, den entgegengesetzten aber von \(CBA\), \(BAC\), \(ACB\).

\emph{b}) Seien \(B\), \(C\), \(D\) drei Puncte in gerader Linie und \(A\) ein vierter ausserhalb derselben. So wie nun nach \Go{or-1.1-s1}{§. 1}
\[CD+DB+BC=0\]
war, ebenso ist mit Vorsetzung von \(A\) die Summe der Dreiecke:
\[ACD+ADB+ABC=0;\]
auch verhält sich:
\[ACD:ADB:ABC=CD:DB:BC.\]

\emph{c}) Seien \(A\), \(B\), \(C\), \(D\) irgend vier in einer Ebene befindliche Puncte, von denen keine drei in einer Geraden liegen. Man verbinde sie zu zweien durch gerade Linien, und sei \(Z\) der Durchschnittspunct der Geraden \(AB\) und \(CD\). (Denn immer wird wenigstens eine von den, durch \(A\) und einen der drei Puncte \(B\), \(C\), \(D\) gelegten Geraden, die Gerade durch die beiden andern Puncte schneiden. Diese eine sei hier \(AB\).) Alsdann ist, weil \(C\), \(D\), \(Z\) in einer Geraden liegen:
\[\begin{aligned} ADZ+AZC+ACD&=0 \\ BDZ+BZC+BCD&=0, \end{aligned}\]
und, weil \(A\), \(B\), \(Z\) in einer Geraden liegen:
\[\begin{aligned} CBZ+CZA+CAB&=0 \\ DBZ+DZA+DAB&=0. \end{aligned}\]

Man addire diese vier Gleichungen mit den Zeichen \(-\), \(+\), \(-\), \(+\), so heben sich alle die mit \(Z\) behafteten Ausdrücke, und es kommt:
\[-ACD+BCD-CAB+DAB=0,\] \NFolio{MB1}{41}wofür man auch noch die symmetrischen Formeln
\[BCD-CDA+DAB-ABC=0 \tag*{I)}\]
oder
\[DBC+DCA+DAB=ABC, \tag*{II)}\]
u. s. w. setzen kann. Vergl. \Go{or-1.1-s1}{§. 1}, I) und II).

\SecKey{1.1-s19}§. 19. Eine dreiseitige Pyramide wird durch irgend eine Zusammenstellung (\(BCAD\)) der vier an ihre Spitzen gesetzten Buchstaben (\(A\), \(B\), \(C\), \(D\)) bezeichnet. Um nun auch hier durch die Folge der Buchstaben in der Zusammenstellung ausdrücken zu können, ob der körperliche Inhalt der Pyramide positiv oder negativ genommen werden solle, und durch dieses Mittel zu eben so allgemeinen Formeln, wie vorhin für das Dreieck, zu gelangen, so denke man sich das Auge an die durch den ersten Buchstaben (\(B\)) in der Complexion bezeichnete Spitze gestellt, und nach dem durch die drei übrigen Buchstaben bezeichneten Dreieck (\(CAD\)) als Grundfläche hinsehend. Je nachdem nun der Folge dieser Buchstaben, nach der in \Go{or-1.1-s17}{§. 17} gegebenen Regel, der positive oder negative Werth der Dreiecksfläche entspricht, stelle auch der Ausdruck der Pyramide den positiven oder negativen Werth ihres körperlichen Inhalts vor. (Denkt man sich die Fläche \(ACD\) der Pyramide [\Go{or-fig-MB1_041.4}{Fig. 4}] in der Ebene des Papiers und die Spitze \(B\) vor [hinter] derselben liegend, und wird wie vorhin die Bewegung von der Linken nach der Rechten für die positive genommen, so drückt \(BCAD\) den positiven [negativen] Werth der Pyramide aus.) Es ergeben sich hieraus folgende Sätze.

\Figs{\OneFig{MB1_041.4}{4}}
\SecKey{1.1-s20}\NFolio{MB1}{42}§. 20. \emph{a}) Bezeichnen \(A\), \(B\), \(C\), \(D\) die vier Spitzen einer dreiseitigen Pyramide, und bringt man auf die beschriebene Weise jede der 24 Permutationen dieser 4 Buchstaben mit der Pyramide in Vergleichung, so erhält man folgende zwei Reihen:
\[\begin{array}{cc} ABCD & ABDC \\ ACDB & ACBD \\ ADBC & ADBC\Sic{14} \\ BADC & BACD \\ BCAD & BCDA \\ BDCA & BDAC \\ CABD & CADB \\ CBDA & CBAD \\ CDAB & CDBA \\ DACB & DABC \\ DBAC & DBCA \\ DCBA & DCAB \end{array}\]
von denen die Ausdrücke jeder Reihe für sich, einerlei Werth, den entgegengesetzten aber der Ausdrücke der andern Reihe haben.

\Sp{Anmerkung}. Bei etwas aufmerksamer Betrachtung dieser 24 Ausdrücke wird man bald gewahr, dass je zwei derselben, wo zwei Buchstaben des einen in dem andern ihre Stellen gegenseitig vertauscht haben, sich entgegengesetzt sind; z. B. \(ABCD\) und \(BACD\), \(ADCB\) und \(ABCD\), \(BDCA\) und \(ADCB\). Soll daher von irgend zweien dieser Ausdrücke ihr gegenseitiges Verhalten erforscht werden, so stelle man mit dem einen die Operation des gegenseitigen Vertauschens zweier Buchstaben so oft an, bis der andere zum Vorschein kommt. Ist die Zahl dieser Operationen gerade, so haben die Ausdrücke einerlei Zeichen; ist sie ungerade, verschiedene.

Man habe z. B. \(ABDC\Sic{15}\) und \(DBAC\). Aus \(\pm BADC\) wird 1) \(\mp DABC\) und 2) \(\pm DBAC\).

Seien zu vergleichen \(ABCD\) und \(BCDA\). Aus \(\pm ABCD\) wird 1) \(\mp BACD\), 2) \(\pm BCAD\) und 3) \(\mp BCDA\).

\emph{b}) Sind \(C\), \(D\), \(E\) drei Puncte einer geraden Linie, \(B\) ein vierter Punct ausserhalb derselben, und \(A\) ein fünfter Punct ausserhalb der durch \(B\), \(C\), \(D\), \(E\) gehenden Ebene, so war (\Go{or-1.1-s18}{§. 18}, \emph{b})
\[BDE+BEC+BCD=0,\]
und auf gleiche Weise ist mit Vorsetzung des Buchstaben \(A\) die Summe der Pyramiden:
\[ABDE+ABEC+ABCD=0;\]
und verhält sich:
\[\begin{aligned} &ABDE:ABEC:ABCD=BDE:BEC:BCD \\ &=ADE:AEC:ACD=DE:EC:CD. \end{aligned}\]

\NFolio{MB1}{43}\emph{c}) Sind \(B\), \(C\), \(D\), \(E\) irgend vier Puncte einer Ebene, und \(A\) ein fünfter Punct ausserhalb derselben, so war (\Go{or-1.1-s18}{§. 18}, \emph{c})
\[CDE-DEB+EBC-BCD=0,\]
und eben so ist mit Vorsetzung von \(A\) die Summe der Pyramiden:
\[ACDE-ADEB+AEBC-ABCD=0,\]
und es verhält sich:
\[ACDE:ADEB:AEBC:ABCD=CDE:DEB:EBC:BCD.\]

\emph{d}) Seien \(A\), \(B\), \(C\), \(D\), \(E\) irgend fünf Puncte im Raume überhaupt, von denen keine vier in einer Ebene liegen. Schneide die Gerade \(DE\) die Ebene \(ABC\) im Puncte \(Z\). (Denn immer wird wenigstens eine von den, durch \(E\) und einen der vier Puncte \(A\), \(B\), \(C\), \(D\) gelegten Geraden die durch die drei übrigen Puncte gehende Ebene schneiden. Die eine sei hier \(DE\).) Da hiernach erstens die Puncte \(D\), \(E\), \(Z\) in einer Geraden liegen, so hat man:
\[\begin{aligned} BCEZ+BCZD+BCDE&=0 \\ CAEZ+CAZD+CADE&=0 \\ ABEZ+ABZD+ABDE&=0. \end{aligned}\]
Weil zweitens die Puncte \(A\), \(B\), \(C\), \(Z\) in einer Ebene enthalten sind, so ist
\[\begin{aligned} DBCZ-DCZA+DZAB-DABC&=0 \\ -EBCZ+ECZA-EZAB+EABC&=0. \end{aligned}\]
Addirt man nun diese fünf Gleichungen, so fallen, weil
\[BCEZ=EBCZ,\quad BCZD=-DBCZ,\]
u. s. w., alle die mit \(Z\) behafteten Glieder heraus, und man bekommt:
\[BCDE+CADE+ABDE-DABC+EABC=0\]
oder symmetrischer:
\[BCDE+CDEA+DEAB+EABC+ABCD=0 \tag*{I)}\]
oder
\[EBCD-ECDA+EDAB-EABC=ABCD \tag*{II)}\]
u. s. w., wie auch die fünf Puncte im Raume liegen mögen. Vergl. die Formeln I) und II) in \Go{or-1.1-s1}{§. 1} und \Go{or-1.1-s18}{18}.

\NFolio{MB1}{44}\Head{\HeadMark{1.1-h188}{Lehrsätze zur Anwendung des barycentrischen Calculs}Lehrsätze zur Anwendung des barycentrischen Calculs.}
\SecKey{1.1-s21}§. 21. \Sp{Lehrsatz}. Wenn
\[aA+bB\equiv C,\]
so liegt \(C\) mit \(A\) und \(B\) in gerader Linie, und es verhält sich:
\[a:b=BC:CA.\]

\Sp{Beweis}. Nach \Go{or-1.1-s2}{§. 2} und \Go{or-1.1-s3}{3} liegt der Schwerpunct \(C\) zweier Puncte \(A\) und \(B\) mit ihnen selbst in gerader Linie, und wird eben dadurch gefunden, dass man die Linie \(BA\) in \(C\) nach dem Verhältnisse der Coefficienten \(a:b\) theilt.

\SecKey{1.1-s22}§. 22. \Sp{Zusätze}. \emph{a}) Wenn
\[aA+bB\equiv C\text{ und }a'A+b'B\equiv C,\]
so verhält sich:
\[a:b=a':b'.\]

\emph{b}) Weil die Linie \(BA\) nur in Einem Puncte \(C\) nach einem gegebenen Verhältnisse \(a:b\) theilbar ist, so gilt der Satz auch umgekehrt. Jeder Punct \(C\) einer Geraden lässt sich daher immer als Schwerpunct irgend zweier anderer in derselben liegenden Puncte \(A\) und \(B\) betrachten, deren Coefficienten in dem, durch die gegenseitige Lage der Puncte gegebenen Verhältnisse \(BC:CA\), und keinem andern stehen.

Allerdings kann jeder gegebene Punct \(P\) einer Geraden als Schwerpunct auch von drei oder mehreren Puncten derselben, \(A\), \(B\), \(C\), \(\ldots\) angesehen werden. Alsdann finden aber zwischen den Coefficienten der Puncte nicht mehr bestimmte Verhältnisse statt. Denn sei \(P\) auf \(A\) und \(B\) bezogen,
\[\equiv aA+bB,\]
und auf \(B\) und \(C\) bezogen,
\[\equiv bB+cC,\]
so ist auch
\[P\equiv aA+bB+m(bB+cC)\equiv aA+(1+m)bB+mcC,\]
wo für \(m\) jede beliebige Zahl genommen werden kann. --- Aehnliche Bemerkungen sind in den folgenden \Go{or-1.1-s24}{§. 24}, \emph{b} und \Go{or-1.1-s26}{§. 26}, \emph{b} zu wiederholen.

\emph{c}) Aus
\[aA+bB=(a+b)C\] \NFolio{MB1}{45}folgt
\[aA+bB-(a+b)C=0,\]
und wenn wir \(-(a+b)=c\) setzen,
\[aA+bB+cC=0,\quad bB+cC\equiv A,\]
und hieraus eben so wie vorhin,
\[b:c=CA:AB.\]
Unser Satz lässt sich daher noch symmetrischer so ausdrücken:

Ist
\[aA+bB+cC=0,\]
so liegen \(A\), \(B\), \(C\) in gerader Linie, und es verhalten sich
\[a:b:c=BC:CA:AB.\]
Auch gilt dieser Satz umgekehrt.

\SecKey{1.1-s23}§. 23. \Sp{Lehrsatz}. Wenn
\[aA+bB+cC\equiv D,\]
und \(A\), \(B\), \(C\) nicht in einer Geraden enthalten sind, so liegt \(D\) mit \(A\), \(B\), \(C\) in einer Ebene (\Go{or-1.1-s4}{§. 4} und \Go{or-1.1-s5}{5}), und es verhalten sich:
\[a:b:c=\text{ die Dreiecke }DBC:DCA:DAB.\]

\Sp{Beweis}. Von den drei Summen, welche sich, je zwei der drei Coefficienten \(a\), \(b\), \(c\) zusammengenommen, bilden lassen, ist immer wenigstens eine nicht \(=0\). Sei \(a+b\) diese Summe, und man setze
\[aA+bB=(a+b)Z, \tag*{I)}\]
so wird
\[D\equiv(a+b)Z+cC. \tag*{II)}\]

Wegen II) liegen nun (\Go{or-1.1-s21}{§. 21}) \(C\), \(D\), \(Z\) in gerader Linie, und es verhält sich:
\[\EqKey{or-eq-198-1}a+b:c=CD:DZ=BCD:BDZ=ACD:ADZ\text{ (§. 18, \emph{b}),} \tag*{1)}\]
folglich
\[\EqKey{or-eq-198-2}DBZ:DZA=DBC:DCA\text{ (§. 18, \emph{a}).} \tag*{2)}\]

Wegen I) liegt \(Z\) aber auch in der Geraden \(AB\), und es verhält sich:
\[\EqKey{or-eq-199-3}a:b=BZ:ZA=DBZ:DZA, \tag*{3)}\]
folglich wegen \Go{or-eq-198-2}{2)}
\[\EqKey{or-eq-199-4}a:b=DBC:DCA. \tag*{4)}\]

Aus \Go{or-eq-199-3}{3)} folgt weiter:
\[b:a+b=DZA:DBZ+DZA=ADZ:DBA\text{ (§. 18, \emph{b}),}\] \NFolio{MB1}{46}folglich in Verbindung mit \Go{or-eq-198-1}{1)}:
\[b:c=ACD:DBA=DCA:DAB,\]
und hieraus in Verbindung mit \Go{or-eq-199-4}{4)} die Proportion des Lehrsatzes.

\SecKey{1.1-s24}§. 24. \Sp{Zusätze}. \emph{a}) Wenn \(A\), \(B\), \(C\) nicht in einer Geraden liegen und
\[aA+bB+cC\equiv D,\quad a'A+b'B+c'C\equiv D\]
ist, so verhalten sich
\[a:b:c=a':b':c'.\]

\emph{b}) Jeder Punct \(D\) einer Ebene lässt sich als Schwerpunct irgend dreier anderer nicht in einer Geraden liegenden Puncte \(A\), \(B\), \(C\) der Ebene betrachten, deren Coefficienten in bestimmten Verhältnissen zu einander stehen.

Denn sei \(Z\) der Durchschnitt der Linien \(AB\) und \(CD\) (\Go{or-1.1-s18}{§. 18}, \emph{c}). Weil er sowohl mit \(A\) und \(B\) als mit \(C\) und \(D\) in gerader Linie liegt, kann man ihn (\Go{or-1.1-s22}{§. 22}, \emph{b})
\[\equiv\alpha A+\beta B\text{ und }\equiv\gamma C+\delta D\]
setzen, wo \(\alpha:\beta\) und \(\gamma:\delta\) bestimmte Verhältnisse sind.

Nimmt man nun, was immer möglich ist, die Zahlen dieser Verhältnisse \(\alpha:\beta\), \(\gamma:\delta\) so, dass \(\alpha+\beta=\gamma+\delta\) (\Go{or-1.1-s15}{§. 15}, 3), wodurch auch \(\beta:\gamma\) ein bestimmtes Verhältniss wird, so kommt:
\[\alpha A+\beta B=\gamma C+\delta D,\]
mithin
\[D\equiv\alpha A+\beta B-\gamma C.\]

Auch können sich nach dem Lehrsatze, \(\alpha\), \(\beta\), \(-\gamma\) nicht anders, als wie die Dreiecke \(DBC\), \(DCA\), \(DAB\) verhalten.

\emph{c}) Man setze in der Formel des Lehrsatzes
\[a+b+c=-d,\]
so wird
\[aA+bB+cC=-dD,\quad aA+bB+cC+dD=0,\quad bB+cC+dD\equiv A,\]
und es verhält sich:
\[b:c:d=ACD:ADB:ABC.\]
Um diese Proportion mit der obigen verbinden zu können, schreibe man sie (\Go{or-1.1-s18}{§. 18}, \emph{a}):
\[\begin{aligned} a:b:c&=BCD:-CDA:DAB \\ b:c:d&=-CDA:DAB:-ABC. \end{aligned}\]
Dies giebt folgenden noch symmetrischeren Satz: Ist
\[aA+bB+cC+dD=0,\] \NFolio{MB1}{47}so liegen \(A\), \(B\), \(C\), \(D\) in einer Ebene und es verhalten sich:
\[a:b:c:d=BCD:-CDA:DAB:-ABC.\]
Vergl. \Go{or-1.1-s18}{§. 18}, \emph{c}. Vermöge vorigen Zusatzes ist dieser Satz auch umgekehrt richtig.

\emph{d}) Ist
\[aA+bB+cC+dD=0,\]
und heissen die Durchschnitte von \(BC\) und \(AD\), \(AC\) und \(BD\), \(AB\) und \(CD\) resp. \(E\), \(F\), \(G\), so hat man:
\[\begin{aligned} E&\equiv bB+cC\equiv aA+dD, \\ F&\equiv aA+cC\equiv bB+dD, \\ G&\equiv aA+bB\equiv cC+dD. \end{aligned}\]

\SecKey{1.1-s25}§. 25. \Sp{Lehrsatz}. Wenn
\[aA+bB+cC+dD\equiv E,\]
und \(A\), \(B\), \(C\), \(D\) nicht in einer Ebene liegen, so verhalten sich:
\[a:b:c:d=\text{ die Pyramiden }BCDE:CDEA:DEAB:EABC.\]

\Sp{Beweis}. Aus den vier Coefficienten \(a\), \(b\), \(c\), \(d\) lassen sich, je drei zusammengenommen, vier Summen bilden, von denen immer wenigstens eine nicht \(=0\) ist. Sei \(a+b+c\) diese eine Summe, und man setze
\[aA+bB+cC=(a+b+c)Z, \tag*{I)}\]
so wird
\[(a+b+c)Z+dD\equiv E. \tag*{II)}\]

Wegen II) liegen nun \(Z\), \(D\), \(E\) in einer Geraden, und es verhält sich:
\[\EqKey{or-eq-210-1}\begin{aligned} a+b+c:d&=DE:EZ=BCDE:BCEZ \\ &=CADE:CAEZ=ABDE:ABEZ \end{aligned} \tag*{1)}\]
(\Go{or-1.1-s20}{§. 20}, \emph{b}), folglich
\[\EqKey{or-eq-210-2}EZBC:EZCA:EZAB=BCDE:CDEA:DEAB. \tag*{2)}\]

Sodann ist (\Go{or-1.1-s23}{§. 23}) wegen I) \(Z\) auch in der Ebene \(ABC\) enthalten, und es verhält sich:
\[\EqKey{or-eq-211-3}a:b:c=ZBC:ZCA:ZAB=EZBC:EZCA:EZAB \tag*{3)}\]
(\Go{or-1.1-s20}{§. 20}, \emph{c}), folglich wegen \Go{or-eq-210-2}{2)}:
\[\EqKey{or-eq-211-4}a:b:c=BCDE:CDEA:DEAB. \tag*{4)}\]

Ferner erhält man aus \Go{or-eq-211-3}{3)}:
\[c:a+b+c=ZAB:ABC\text{ (§. 18, \emph{c}. II) }=EZAB:EABC,\]
und hieraus in Verbindung mit \Go{or-eq-210-1}{1)}:
\[c:d=DEAB:EABC,\] \NFolio{MB1}{48}woraus sich in Verbindung mit \Go{or-eq-211-4}{4)} die im Lehrsatz aufgestellte Proportion ergiebt.

\SecKey{1.1-s26}§. 26. \Sp{Zusätze}. \emph{a}) Wenn \(A\), \(B\), \(C\), \(D\) nicht in einer Ebene liegen, und
\[aA+bB+cC+dD\equiv E,\quad a'A+b'B+c'C+d'D\equiv E\]
ist, so verhalten sich:
\[a:b:c:d=a':b':c':d'.\]

\emph{b}) Jeder Punct \(E\) im Raume lässt sich als Schwerpunct von irgend vier andern nicht in einer Ebene liegenden Puncten \(A\), \(B\), \(C\), \(D\) ansehen, deren Coefficienten in bestimmten Verhältnissen zu einander stehen. Denn schneide die Gerade \(DE\) die Ebene \(ABC\) im Puncte \(Z\) (\Go{or-1.1-s20}{§. 20}, \emph{d}), so kann man nach \Go{or-1.1-s22}{§. 22}, \emph{b}, \Go{or-1.1-s24}{§. 24}, \emph{b} und \Go{or-1.1-s15}{§. 15}, 3
\[Z\equiv\delta D+\varepsilon E=\alpha A+\beta B+\gamma C\]
setzen. Dies giebt:
\[E\equiv\alpha A+\beta B+\gamma C-\delta D.\]
Nach dem Lehrsatze können sich aber \(\alpha\), \(\beta\), \(\gamma\), \(-\delta\) nicht anders als wie die Pyramiden \(BCDE\), \(\ldots\), \(EABC\) verhalten.

\emph{c}) Setzt man
\[a+b+c+d=-e,\]
so erhält man nach derselben Schlussfolge, die in \Go{or-1.1-s22}{§. 22}, \emph{c} bei drei Puncten in einer Geraden und in \Go{or-1.1-s24}{§. 24}, \emph{c} bei vier Puncten in einer Ebene angewendet wurde, den Satz:

Wenn
\[aA+bB+cC+dD+eE=0,\]
so liegen die fünf Puncte \(A\), \(B\), \(C\), \(D\), \(E\) im Raume dergestalt, dass
\[BCDE:CDEA:DEAB:EABC:ABCD=a:b:c:d:e.\]
Vergl. \Go{or-1.1-s20}{§. 20}, \emph{d}. Auch gilt dieser Satz umgekehrt.

\emph{d}) Ist
\[aA+bB+cC+dD+eE=0,\]
und bezeichnet man die Durchschnitte der Geraden und Ebenen, \(AB\) und \(CDE\), \(AC\) und \(BDE\), etc. resp. mit \(F\), \(G\), etc. so kommt:
\[\begin{aligned} F&\equiv aA+bB\equiv cC+dD+eE \\ G&\equiv aA+cC\equiv bB+dD+eE,\text{ u. s. w.} \end{aligned}\]

\SecKey{1.1-s27}§. 27. Die Sätze (\Go{or-1.1-s22}{§. 22}, \emph{c}, \Go{or-1.1-s24}{§. 24}, \emph{c}), dass wenn
\[aA+bB+cC=0\]
ist, \(A\), \(B\), \(C\) in gerader Linie liegen, und wenn
\[aA+bB+cC+dD=0\] \NFolio{MB1}{49}ist, \(A\), \(B\), \(C\), \(D\) in einer Ebene enthalten sind, gelten offenbar nur unter der Voraussetzung, dass nicht jeder Coefficient, einzeln genommen, \(=0\) ist. Denn sonst würden der erstern Gleichung jede drei, auch nicht in einer Geraden liegenden, Puncte, und der letztern jede vier, auch nicht in einer Ebene begriffenen, Puncte Genüge leisten. Weiss man also umgekehrt, dass \(A\), \(B\), \(C\) nicht in einer Geraden liegen, und dennoch
\[aA+bB+cC=0\]
sein soll, so hat man daraus zu schliessen, dass
\[a=b=c=0\]
sein müsse. Dies lässt sich auch folgendergestalt geradezu darthun.

Man setze in der Gleichung,
\[aA+bB+cC=0,\]
\(a=g-h\) und \(b=h-f\), folglich \(c=f-g\), so wird sie
\[(g-h)A+(h-f)B+(f-g)C=0\]
und daher
\[gA+hB+fC=hA+fB+gC.\]
Liegen nun \(A\), \(B\), \(C\) nicht in gerader Linie, so wird durch
\[gA+hB+fC\text{ und }hA+fB+gC\]
ein und derselbe Punct der Ebene \(ABC\) ausgedrückt, und es verhält sich (\Go{or-1.1-s24}{§. 24}, \emph{a}):
\[g:h:f=h:f:g,\]
woraus \(f=g=h\) folgt. Mithin ist \(a=b=c=0\).

Auf ähnliche Art wird bewiesen, dass, wenn
\[aA+bB+cC+dD=0\]
ist und \(A\), \(B\), \(C\), \(D\) nicht in einer Ebene liegen, jeder der vier Coefficienten \(a\), \(b\), \(c\), \(d\) für sich \(=0\) sein muss.

Ist ferner
\[aA+bB+cC+dD=0,\]
und liegen \(A\), \(B\), \(C\) in einer Geraden, \(D\) aber ausserhalb derselben, so muss \(d=0\) sein, indem sonst auch
\[D\equiv aA+bB+cC\]
ein Punct der Geraden \(ABC\) sein würde.

Wenn endlich
\[aA+bB+cC+dD+eE=0\]
ist, und \(A\), \(B\), \(C\), \(D\) in einer Ebene begriffen sind, \(E\) aber ausserhalb derselben liegt, so folgt aus ganz ähnlichem Grunde, \(e=0\).

\ShortRule
\NFolio{MB1}{50}\Head{\HeadMark{1.1-h224}{Drittes Capitel. Neue Methode, die Lage von Puncten zu bestimmen}Drittes Capitel.\NL Neue Methode, die Lage von Puncten zu bestimmen.}
\SecKey{1.1-s28}§. 28. Zu der Bestimmung der Lage von Puncten, sei es in einer gegebenen Geraden, oder in einer gegebenen Ebene oder im Raume überhaupt, werden Stücke von zweierlei Art erfordert. Die einen bleiben für alle Puncte dieselben, wie z. B. die Axen eines gewöhnlichen Coordinatensystems. Die andern, welche Coordinaten im allgemeinsten Sinne heissen, hängen von der verschiedenen Lage der Puncte gegen die erstern ab, und sind daher von einem Puncte zum andern veränderlich.

Die jetzt zu erörternde Methode, Puncte zu bestimmen, besteht nun im Wesentlichen darin, dass, als unveränderliche Stücke, gewisse Puncte genommen werden, die ich \Sp{Fundamentalpuncte} nennen will, und der zu bestimmende Punct als Schwerpunct derselben gedacht wird. Die veränderlichen Stücke oder die Coordinaten sind demnach hier die Verhältnisse, welche zwischen den Coefficienten der Fundamentalpuncte stattfinden müssen, damit der zu bestimmende Punct dieser Puncte Schwerpunct sei.

Zur Vollkommenheit einer Bestimmungsmethode wird erfordert, dass beliebig gegebenen möglichen Werthen der Coordinaten immer ein und nicht mehr als ein gewisser Punct entspreche, und dass umgekehrt für irgend einen gegebenen Punct jede der Coordinaten immer und nur einen möglichen Werth erhalte. Da nun jedes gegebene System von Puncten und deren Coefficienten immer und nicht mehr als einen Schwerpunct hat (\Go{or-1.1-s8}{§. 8}), so wird hiermit der ersten dieser Forderungen immer Genüge geschehen. Wie aber auch die zweite Forderung erfüllt, und jeder gegebene Punct als Schwerpunct der Fundamentalpuncte mit, nur auf eine Weise bestimmbaren, Coefficienten betrachtet werden könne, dies ergiebt sich unmittelbar aus den Sätzen \Go{or-1.1-s22}{§. 22}, \emph{b}, \Go{or-1.1-s24}{§. 24}, \emph{b}, \Go{or-1.1-s26}{§. 26}, \emph{b}, wie wir sogleich mit Weiterem sehen werden.

\NFolio{MB1}{51}\Head{\HeadMark{1.1-h228}{Bestimmung eines Punctes in einer geraden Linie}Bestimmung eines Punctes in einer geraden Linie.}
\SecKey{1.1-s29}§. 29. Man nehme als \Sp{Fundamentalpuncte} irgend zwei Puncte \(A\), \(B\) der Geraden; so ist, wenn man
\[pA+qB\equiv P\]
setzt, für jeden gegebenen Werth des Verhältnisses \(p:q\) ein Punct \(P\) der Geraden bestimmt, und umgekehrt ist mit jedem Puncte \(P\) der Geraden auch das Verhältniss
\[p:q=BP:PA\]
gegeben (\Go{or-1.1-s22}{§. 22}, \emph{b}). Heisse daher \(pA+qB\) \Sp{der Ausdruck} des Punctes \(P\).

\SecKey{1.1-s30}§. 30. Durch die Fundamentalpuncte \(A\), \(B\) wird die Gerade in drei Theile getheilt, von denen der zwischen \(A\) und \(B\) begriffene endlich, die beiden andern unendlich sind. Haben nun \(p\) und \(q\) einerlei Vorzeichen, so liegt \(P\) in dem endlichen Theile. Sind überdies \(p\) und \(q\) einander gleich, so wird \(P\) der Mittelpunct von \(AB\), der daher \(A+B\) zum Ausdrucke hat. Ist der Coefficient des einen Fundamentalpunctes \(=0\), so fällt \(P\) mit dem andern selbst zusammen. Sind die Vorzeichen von \(p\) und \(q\) verschieden, so liegt \(P\) in dem unendlichen Theile auf der Seite von \(A\), oder in dem auf der Seite von \(B\), je nachdem \(p\) oder \(q\) der absolut grössere Coefficient ist (\Go{or-1.1-s3}{§. 3}, \emph{b}). Für \(p=-q\) wird \(P\) ein unendlich entfernter Punct der Linie, dessen Ausdruck daher \(A-B\) oder \(B-A\) ist (\Go{or-1.1-s9}{§. 9}).

\ShortRule
\Head{\HeadMark{1.1-h232}{Bestimmung eines Punctes in einer Ebene}Bestimmung eines Punctes in einer Ebene.}
\SecKey{1.1-s31}§. 31. Man nehme zu \Sp{Fundamentalpuncten} beliebige drei Puncte \(A\), \(B\), \(C\) der Ebene, die nicht in einer Geraden liegen. Die drei sie verbindenden Geraden \(BC\), \(CA\), \(AB\) heissen \Sp{Fundamentallinien}, und das von diesen begrenzte Dreieck \(ABC\) das \Sp{Fundamentaldreieck}. Setzt man nun
\[pA+qB+rC\equiv P,\]
so entspricht beliebig gegebenen Werthen der zwei in \(p:q:r\) liegenden Verhältnisse ein gewisser Punct \(P\) der Ebene. Und umgekehrt, ist irgend ein Punct \(P\) der Ebene gegeben, so sind damit auch die Werthe der Verhältnisse \(p:q:r\) immer und ohne Zweideutigkeit bestimmbar (\Go{or-1.1-s24}{§. 24}, \emph{b}).

\NFolio{MB1}{52}Heisse wiederum \(pA+qB+rC\) der \Sp{Ausdruck} des Punctes \(P\).

Als Coordinaten können hier nach \Go{or-1.1-s23}{§. 23} auch die gegenseitigen Verhältnisse der drei Dreiecke \(PBC\), \(PCA\), \(PAB\), welche \(P\) mit den Fundamentalpuncten bildet, angesehen werden.

\SecKey{1.1-s32}§. 32. Durch die drei Fundamentallinien wird die Ebene in sieben Theile zerlegt, von denen der eine das Fundamentaldreieck selbst ist, die sechs übrigen aber unendliche Flächen sind, die wir nach Angabe der beistehenden \Go{or-fig-MB1_052.5}{Figur 5} mit \(\overline{ABC}\), \(\overline{BC}\), \(\overline{CA}\), \(\overline{AB}\), \(\overline{A}\), \(\overline{B}\), \(\overline{C}\) bezeichnen. Wir wollen nun die Relationen zu bestimmen suchen, die zwischen den Coefficienten von \(A\), \(B\), \(C\) stattfinden, je nachdem \(P\) in dem einen oder andern dieser Theile enthalten ist.

\Figs{\OneFig{MB1_052.5}{5}}
Zu diesem Ende sei
\[qB+rC\equiv X,\]
so ist
\[pA+(q+r)X\equiv P,\]
und \(X\) der Durchschnitt der Linien \(BC\) und \(AP\) (\Go{or-1.1-s23}{§. 23}).

Angenommen nun, dass \(q\) und \(r\) gleiche Zeichen haben, so liegt (\Go{or-1.1-s30}{§. 30}) \(X\) zwischen \(B\) und \(C\), und die Linie \(APX\) geht durch die Felder \(\overline{A}\), \(\overline{ABC}\), \(\overline{BC}\), und zwar durch das erste mit dem ausserhalb \(AX\) auf der Seite von \(A\) befindlichen Theile, durch das zweite mit dem Theile \(AX\) selbst, durch das dritte mit dem ausserhalb \(AX\) auf der Seite von \(X\) gelegenen.

Da nun
\[P\equiv pA+(q+r)X,\]
so fällt \(P\) in den ersten dieser Theile, also in das Feld \(\overline{A}\), wenn \(p\) absolut grösser als die Summe \(q+r\), aber ihr entgegengesetzt ist; in den zweiten Theil, mithin in \(\overline{ABC}\), wenn \(p\) mit \(q+r\) von einerlei Zeichen ist, d. h. wenn \(p\), \(q\) und \(r\) einerlei Zeichen haben; \NFolio{MB1}{53}in den dritten Theil oder in \(\overline{BC}\), wenn \(q+r\) absolut grösser als \(p\) und ihm entgegengesetzt ist.

\(P\) liegt demnach
\[\text{in }\overline{ABC},\text{ wenn }p, q, r\text{ einerlei Zeichen haben,} \tag*{I)}\]
\[\left\{\begin{aligned} &\text{in }\overline{BC},\text{ wenn }q+r>p\text{ und eben so} \\ &\text{in }\overline{CA},\text{ wenn }r+p>q \\ &\text{in }\overline{AB},\text{ wenn }p+q>r \end{aligned}\right. \tag*{II)}\]
\[\left\{\begin{aligned} &\text{in }\overline{A},\text{ wenn }p>q+r\text{ und eben so} \\ &\text{in }\overline{B},\text{ wenn }q>r+p \\ &\text{in }\overline{C},\text{ wenn }r>p+q \end{aligned}\right. \tag*{III)}\]
mit der nothwendigen Bemerkung, dass immer die zwei auf der einen Seite des Zeichens (\(>\)) befindlichen Coefficienten einerlei Vorzeichen unter sich, das entgegengesetzte aber von dem auf der andern Seite stehenden haben.

In dem speciellen Falle, wo der Coefficient des einen Fundamentalpunctes \(=0\) ist, liegt \(P\) in der Fundamentallinie, welche die beiden anderen Fundamentalpuncte verbindet. Sind die Coefficienten zweier Fundamentalpuncte, jeder einzeln, \(=0\), so ist \(P\) der dritte Fundamentalpunct selbst.

Ist endlich die Summe der drei Coefficienten \(=0\), haben also zwei derselben, z. B. \(q\) und \(r\), einerlei Zeichen, und ist ihre Summe dem entgegengesetzten Werthe des dritten \(p\) gleich, so ist \(P\) ein unendlich entfernter Punct nach einer durch die Felder \(\overline{BC}\) und \(\overline{A}\) sich erstreckenden Richtung, die von den drei parallel laufenden Linien durch \(A\) und den Punct \(qB+rC\), durch \(B\) und \(rC-(q+r)A\), durch \(C\) und \(-(q+r)A+qB\) bestimmt wird (\Go{or-1.1-s9}{§. 9}). Unbestimmt aber bleibt es, wenigstens im Allgemeinen, ob \(P\) in \(\overline{PC}\Sic{16}\) oder \(\overline{A}\) enthalten ist.

Da hiermit alle möglichen Fälle erschöpft sind, so gelten diese Sätze auch umgekehrt.

\Sp{Zusatz}. Man setze
\[p+q+r=-s,\]
und schreibe der Symmetrie willen \(D\) statt \(P\), so wird
\[pA+qB+rC+sD=0.\]

Weil
\[p+q+r+s=0,\]
so haben von diesen vier Coefficienten entweder drei, z. B. \(p\), \(q\), \(r\), einerlei Zeichen, und der vierte, \(s\), das entgegengesetzte; oder zwei \NFolio{MB1}{54}derselben, z. B. \(p\) und \(q\), sind positiv, und die beiden andern, \(r\) und \(s\), negativ. Im erstern Falle liegt \(D\) innerhalb des Dreiecks \(ABC\); im letztern setze man
\[pA+qB=-rC-sD\equiv Z,\]
so ist \(Z\) der Durchschnitt der Geraden \(AB\) und \(CD\) und fällt, weil sowohl \(p\) mit \(q\), als \(r\) mit \(s\) einerlei Zeichen hat, innerhalb der Endpuncte beider Geraden, und mithin jeder der vier Puncte \(A\), \(B\), \(C\), \(D\) ausserhalb des Dreiecks, welches die drei übrigen bilden.

\emph{Rücksichtlich der gegenseitigen Lage von vier Puncten in einer Ebene können demnach im Allgemeinen zwei Fälle stattfinden: entweder liegt einer der vier Puncte innerhalb, oder jeder liegt ausserhalb des durch die drei übrigen gebildeten Dreiecks. Im letztern Falle aber zeichnet sich unter den drei verschiedenen Arten, nach welchen die vier Puncte zu zwei Paaren genommen werden können (\(AB\), \(CD\); \(AC\), \(BD\); \(AD\), \(BC\)), die eine Art vor den beiden andern dadurch aus, dass die zwei durch diese zwei Paare bestimmten Geraden sich innerhalb der sie bestimmenden Puncte schneiden, dahingegen bei den zwei andern Paaren der Durchschnittspunct immer ausserhalb fällt.}

\ShortRule
\Head{\HeadMark{1.1-h249}{Bestimmung eines Punctes im Raume}Bestimmung eines Punctes im Raume.}
\SecKey{1.1-s33}§. 33. Hierzu sind vier nicht in einer Ebene enthaltene \Sp{Fundamentalpuncte} \(A\), \(B\), \(C\), \(D\) erforderlich. Die sechs, sie zu zweien verbindenden Geraden \(AB\), \(AC\), \(AD\), \(BC\), \(BD\), \(CD\) heissen \Sp{Fundamentallinien}, die vier, sie zu dreien verbindenden Ebenen \(BCD\), \(CDA\), \(DAB\), \(ABC\) \Sp{Fundamentalebenen}, und die von diesen vier Ebenen begrenzte Pyramide \(ABCD\) die \Sp{Fundamentalpyramide}.

Der \Sp{Ausdruck} eines Punctes \(P\) im Raume hat alsdann die Form:
\[pA+qB+rC+sD.\]
Denn durch jede gegebene Werthe der Verhältnisse der Coefficienten \(p\), \(q\), \(r\), \(s\) ist auch der Punct \(P\) immer und ohne Zweideutigkeit bestimmt. Und umgekehrt, ist \(P\) gegeben, so erhalten auch jene Verhältnisse immer und ohne Zweideutigkeit bestimmte Werthe. Es müssen sich nämlich die Coefficienten wie die Pyramiden \(PBCD\), \(-PCDA\), \(PDAB\), \(-PABC\) verhalten (\Go{or-1.1-s26}{§. 26}, \emph{b}). Die gegenseitigen Verhältnisse der letztern können daher ebenfalls als die Coordinaten von \(P\) bei dieser Bestimmung betrachtet werden.

\SecKey{1.1-s34}\NFolio{MB1}{55}§. 34. Die vier Fundamentalebenen, in das Unendliche erweitert gedacht, begrenzen eine dreiseitige Pyramide und zerlegen den übrigen unendlichen Raum in vierzehn Theile. Vier derselben sind unendliche Pyramiden, von denen jede zu ihrer Spitze eine der vier Spitzen der Fundamentalpyramide, und zu ihren Kanten die verlängerten Kanten dieser Spitze hat. Ihre Bezeichnungen seien nach den Spitzen, an welche sie stossen: \(\overline{\overline{A}}\), \(\overline{\overline{B}}\), \(\overline{\overline{C}}\), \(\overline{\overline{D}}\). Vier andere Räume sind ebenfalls unendliche, aber abgestumpfte Pyramiden, über jeder Seitenfläche der Pyramide eine derselben. Sie werden nach den Seitenflächen, über welchen sie liegen, mit \(\overline{\overline{BCD}}\), \(\overline{\overline{CDA}}\), \(\overline{\overline{DAB}}\), \(\overline{\overline{ABC}}\) bezeichnet. Die sechs übrigen unendlichen Räume könnte man vierseitige Pyramiden nennen. Nur laufen ihre vier Seiten nicht in einer, sondern zwei Spitzen der Fundamentalpyramide zusammen, so dass jede mit der Fundamentalpyramide die zwischen diesen zwei Spitzen liegende Kante gemein, und die vier Seiten der Fundamentalpyramide, welche in den zwei Spitzen zusammentreffen, über die Spitzen hinaus erweitert, zu Grenzen hat. Wir wollen diese Räume nach den mit der Fundamentalpyramide gemeinschaftlichen Spitzenpaaren durch \(\overline{\overline{AB}}\), \(\overline{\overline{AC}}\), \(\overline{\overline{AD}}\), \(\overline{\overline{BC}}\), \(\overline{\overline{BD}}\), \(\overline{\overline{CD}}\) ausdrücken; die Fundamentalpyramide endlich selbst durch \(\overline{\overline{ABCD}}\).

Um die gegenseitige Lage der unendlichen Räume bequem auffassen zu können, denke man sich aus irgend einem Puncte der Pyramide mit einem unendlich grossen Halbmesser eine Kugel beschrieben, so wird jede der vier Fundamentalebenen die Kugelfläche in einem grössten Kreise schneiden, und durch diese vier Kreise die Kugelfläche in vierzehn, den eben so viel unendlichen Räumen entsprechende, Theile getheilt werden. Von dieser Kugelfläche in Bezug auf die Pyramide \Go{or-fig-MB1_041.4}{Fig. 5}\Sic{17} giebt \Go{or-fig-MB1_056.6}{Fig. 6} einen stereographischen Entwurf. Der mittlere Kreis stellt die Ebene \(BCD\) vor, der untere die Ebene \(CDA\), von den beiden oberen der rechte die Ebene \(DAB\), der linke die Ebene \(ABC\).

Es soll nun eben so, wie in \Go{or-1.1-s30}{§. 30} und \Go{or-1.1-s32}{§. 32}, gezeigt werden, wie durch die gegenseitige Relation der Coefficienten \(p\), \(q\), \(r\), \(s\) der Theil des Raumes bestimmt wird, in welchem der Punct
\[P\equiv pA+qB+rC+sD\]
enthalten ist.

Haben erstlich \(q\), \(r\), \(s\) einerlei Vorzeichen, und sei
\[qB+rC+sD\equiv X,\]
also
\[pA+(q+r+s)X\equiv P,\] \NFolio{MB1}{56}so ist \(X\) der Durchschnitt der Geraden \(AP\) mit der Ebene \(BCD\) (\Go{or-1.1-s25}{§. 25}) und liegt innerhalb des Dreiecks \(BCD\) (\Go{or-1.1-s32}{§. 32}), und die Gerade \(AP\) geht durch die Räume \(\overline{\overline{A}}\), \(\overline{\overline{ABCD}}\), \(\overline{\overline{BCD}}\). Ganz auf die Weise, wie in \Go{or-1.1-s32}{§. 32}, wird nun auch hier bewiesen, dass der Punct \(P\) liegt:
\[\text{in }\overline{\overline{ABCD}},\text{ wenn }p, q, r, s\text{ einerlei Zeichen haben;} \tag*{I)}\]
\[\left\{\begin{aligned} &\text{in }\overline{\overline{BCD}},\text{ wenn }q+r+s>p,\text{ und eben so} \\ &\text{in }\overline{\overline{CDA}},\text{ wenn }r+s+p>q \\ &\text{u. s. w.,} \end{aligned}\right. \tag*{II)}\]
\[\left\{\begin{aligned} &\text{in }\overline{\overline{A}},\text{ wenn }p>q+r+s,\text{ und eben so} \\ &\text{in }\overline{\overline{B}},\text{ wenn }q>r+s+p \\ &\text{u. s. w.,} \end{aligned}\right. \tag*{III)}\]
nur dass auch hier bei den Formeln II) und III) die in \Go{or-1.1-s32}{§. 32} gemachte Erinnerung in Betreff der Vorzeichen wiederholt werden muss.

\Figs{\OneFig{MB1_056.6}{6}}
Seien ferner \(p\) und \(q\) positiv, \(r\) und \(s\) negativ, oder umgekehrt, und absolut \(p+q>r+s\). Man setze
\[pA+qB\equiv M\text{ und }rC+sD\equiv N,\]
also
\[(p+q)M+(r+s)N\equiv P,\]
so liegt \(M\) in der Fundamentallinie \(AB\) zwischen \(A\) und \(B\), und \(N\) in der Fundamentallinie \(CD\) zwischen \(C\) und \(D\). Wie man bald wahrnimmt, ist folglich die Gerade \(MN\) mit dem zwischen \(M\) und \NFolio{MB1}{57}\(N\) begriffenen Theile in der Fundamentalpyramide selbst, mit dem Theile über \(M\) hinaus in dem Raume \(\overline{\overline{AB}}\), und mit dem Theile über \(N\) hinaus in dem Raume \(\overline{\overline{CD}}\) enthalten. Da nun \(p+q\) und \(r+s\) entgegengesetzte Zeichen haben, und absolut \(p+q>r+s\) ist, so liegt \(P\) in der Geraden \(MN\), und zwar in dem über \(M\) hinaus sich erstreckenden Theile derselben, d. h. in dem Raume \(\overline{\overline{AB}}\). \(P\) liegt also
\[\left\{\begin{aligned} &\text{in }\overline{\overline{AB}},\text{ wenn }p+q>r+s,\text{ und eben so} \\ &\text{in }\overline{\overline{AC}},\text{ wenn }p+r>q+s \\ &\text{u. s. w.} \end{aligned}\right. \tag*{IV)}\]
mit demselben Zusatze in Betreff der Vorzeichen, wie vorhin.

In dem speciellen Falle, wo einer der vier Coefficienten, z. B. \(p=0\) ist, fällt \(P\) in die Fundamentalebene \(BCD\). Sind zwei Coefficienten zugleich, z. B. \(p\) und \(q=0\), so liegt \(P\) in der Fundamentallinie \(CD\); und wenn drei Coefficienten, z. B. \(p\), \(q\) und \(r=0\) sind, so fällt \(P\) mit dem Fundamentalpuncte \(D\) zusammen.

Wenn endlich, ohne dass jeder Coefficient einzeln \(=0\), die Summe aller \(=0\) ist, und daher entweder drei Coefficienten z. B. \(q\), \(r\), \(s\) einerlei Zeichen, aber das entgegengesetzte von dem vierten \(p\) haben und ohne Rücksicht auf die Zeichen
\[q+r+s=p\]
ist, oder zwei Coefficienten z. B. \(p\), \(q\) positiv, die beiden andern \(r\), \(s\) negativ sind und absolut
\[p+q=r+s\]
ist, so liegt \(P\) von der Fundamentalpyramide unendlich entfernt. Die Richtung, nach welcher er liegt, wird im ersten Falle durch Parallelen mit der durch die Puncte \(A\) und \(qB+rC+sD\) gelegten Geraden, und im zweiten durch Parallelen mit der Geraden durch die Puncte \(pA+qB\) und \(rC+sD\) bestimmt. Im ersten Falle liegt er also im Raume \(\overline{\overline{A}}\) oder \(\overline{\overline{BCD}}\), und im zweiten im Raume \(\overline{\overline{AB}}\) oder \(\overline{\overline{CD}}\).

Alle Sätze dieses §. gelten übrigens auch umgekehrt. Vergl. \Go{or-1.1-s32}{§. 32}.

\Sp{Zusatz}. Man setze
\[p+q+r+s=-t,\]
so wird
\[pA+qB+rC+sD+tE=0,\]
wenn man noch der Symmetrie willen \(E\) für \(P\) schreibt. Da nun
\[p+q+r+s+t=0,\]
so haben von diesen fünf Coefficienten entweder vier, z. B. \(p\), \(q\), \(r\), \(s\), einerlei Zeichen, und der fünfte \(t\) das entgegengesetzte, oder drei \NFolio{MB1}{58}Coefficienten, z. B. \(p\), \(q\), \(r\), sind mit einerlei Zeichen, und die beiden übrigen \(s\), \(t\) mit dem entgegengesetzten behaftet. Dem zufolge \emph{giebt es rücksichtlich der gegenseitigen Lage von fünf Puncten im Raume}, eben so wie \Go{or-1.1-s32}{§. 32} Zusatz, \emph{im Allgemeinen zwei Fälle. Im ersten liegt ein Punct, \(E\), innerhalb der Pyramide, von welcher die vier übrigen, \(A\), \(B\), \(C\), \(D\), die Spitzen sind.} Im zweiten Falle setze man
\[pA+qB+rC=-(sD+tE)\equiv F,\]
so ist \(F\) der Durchschnitt der Ebene \(ABC\) mit der Geraden \(DE\), und liegt sowohl innerhalb der Dreiecksfläche \(ABC\), als auch innerhalb der Puncte \(D\) und \(E\). Wie man bald sieht, \emph{ist also in dem zweiten Falle jeder Punct ausserhalb der von den vier übrigen gebildeten Pyramide enthalten. Zugleich aber zeichnet sich unter den zehn Geraden, welche die fünf Puncte zu zweien verbinden, die eine vor den übrigen dadurch aus, dass ihr Durchschnitt mit der Ebene durch die drei übrigen Puncte, sowohl innerhalb des Dreiecks dieser letzteren, als auch innerhalb der zwei sie selbst bestimmenden Puncte fällt.}

\ShortRule
\Head{\HeadMark{1.1-h263}{Veränderung der Fundamentalpuncte}Veränderung der Fundamentalpuncte.}
\SecKey{1.1-s35}§. 35. Sei ein Punct \(P\) in Bezug auf zwei, drei oder vier Fundamentalpuncte \(A\), \(B\), \(..\), je nachdem er in einer geraden Linie, in einer Ebene oder im Raume enthalten ist, auf die eben gezeigte Art gegeben. Es wird verlangt, den Ausdruck von \(P\) auf zwei, drei oder vier andere Fundamentalpuncte \(A_{\prime}\), \(B_{\prime}\), \(..\) bezogen zu finden, vorausgesetzt, dass die letzteren Fundamentalpuncte in Bezug auf die ersteren ebenfalls gegeben sind.

Offenbar ist diese Aufgabe der Veränderung der Axen eines gewöhnlichen Coordinatensystems analog. Man weiss, dass dieses Geschäft, --- eines der wichtigsten in der analytischen Geometrie, --- wenn auch mit keinen Schwierigkeiten verknüpft, doch nach den verschiedenen Fällen mancherlei Umsicht nöthig hat, und Anwendung von Formeln erfordert, die dem Gedächtnisse nicht immer zu Gebote stehen. Dagegen bedarf man zur Veränderung der Fundamentalpuncte nur der einzigen, aus der Natur der Sache selbst fliessenden und auf jeden Fall anwendbaren Regel:

Sind die neuen Fundamentalpuncte \(A_{\prime}\), \(B_{\prime}\), \(..\) durch die alten \(A\), \(B\), \(..\) ausgedrückt, gegeben, so suche man umgekehrt die Werthe \NFolio{MB1}{59}von \(A\), \(B\), \(..\) durch \(A_{\prime}\), \(B_{\prime}\), \(..\) ausgedrückt. Die Substitution dieser Werthe in dem Ausdrucke von \(P\) giebt das Verlangte.

Die Sache ist so einfach, dass folgendes Beispiel zur Erläuterung vollkommen hinreichen wird.

\SecKey{1.1-s36}§. 36. \Sp{Beispiel}. Seien in einer Ebene die neuen Fundamentalpuncte \(A_{\prime}\), \(B_{\prime}\), \(C_{\prime}\) die Mittelpuncte der Seiten des alten Fundamentaldreiecks \(ABC\), \(A_{\prime}\) der Mittelpunct von \(BC\), \(B_{\prime}\) von \(CA\), \(C_{\prime}\) von \(AB\); so hat man die Gleichungen (\Go{or-1.1-s30}{§. 30}):
\[2A_{\prime}=B+C,\quad 2B_{\prime}=C+A,\quad 2C_{\prime}=A+B,\]
woraus sogleich folgt:
\[A=B_{\prime}+C_{\prime}-A_{\prime},\quad B=C_{\prime}+A_{\prime}-B_{\prime},\quad C=A_{\prime}+B_{\prime}-C_{\prime}.\]

Ist nun der Ausdruck irgend eines Punctes \(P\) der Ebene in Bezug auf die alten Fundamentalpuncte:
\[P\equiv pA+qB+rC,\]
so wird in Bezug auf die neuen:
\[P\equiv p(B_{\prime}+C_{\prime}-A_{\prime})+q(C_{\prime}+A_{\prime}-B_{\prime})+r(A_{\prime}+B_{\prime}-C_{\prime})\]
d. i.
\[P\equiv(q+r-p)A_{\prime}+(r+p-q)B_{\prime}+(p+q-r)C_{\prime}.\]

\Sp{Anmerkung}. Man hat (\Go{or-1.1-s32}{§. 32}) gesehen, wie aus dem gegenseitigen Verhalten der Coefficienten \(p\), \(q\), \(r\) beurtheilt werden kann, in welchem der sieben Felder, worein die Ebene durch die drei Fundamentallinien \(BC\), \(CA\), \(AB\) zerlegt wird, der Punct \(P\) sich befindet. Auf eben die Weise wird man nun mittelst der Coefficienten \(q+r-p\), \(r+p-q\), \(p+q-r\), also ursprünglich auch mittelst \(p\), \(q\), \(r\) angeben können, in welchem der sieben Felder, worein die neuen Fundamentallinien \(B_{\prime}C_{\prime}\),\Sic{18} \(A_{\prime}B_{\prime}\), d. h. die Linien durch die Mittelpuncte der Seiten des Fundamentaldreiecks \(ABC\), die Ebene theilen, der Punct \(P\) enthalten ist.

Heissen diese Felder, analog der in \Go{or-1.1-s32}{§. 32} angewendeten Bezeichnung, \(\overline{A_{\prime}B_{\prime}C_{\prime}}\), \(\overline{B_{\prime}C_{\prime}}\), \(\overline{A_{\prime}}\), u. s. w., so wird man ohne Schwierigkeit folgende Resultate finden:

Der Punct \(P\) liegt

I) in \(\overline{A_{\prime}B_{\prime}C_{\prime}}\), wenn \(p\), \(q\), \(r\) einerlei Zeichen haben, und in absolutem Sinne die Summe je zweier Coefficienten grösser als der dritte ist;

II) in \(\overline{B_{\prime}C_{\prime}}\), wenn ohne Rücksicht auf die Zeichen \(p>q+r\); in \(\overline{C_{\prime}A_{\prime}}\), wenn u. s. w.

III) in \(\overline{A_{\prime}}\), wenn \(p\) ein von dem der beiden anderen Coefficienten verschiedenes Vorzeichen hat, und nächstdem ohne Rücksicht auf die Zeichen die Summe je zweier Coefficienten grösser als der dritte ist; in \(B_{\prime}\Sic{19}\), wenn u. s. w.

Durch die drei ursprünglichen Fundamentallinien \(BC\), \(..\) und die drei neuen \(B_{\prime}C_{\prime}\), \(..\) wird die Ebene in sechszehn Theile zerlegt, von denen vier Theile endlich und zwölf unendlich sind. In Verbindung der oben gegebenen \NFolio{MB1}{60}Kennzeichen rücksichtlich der ersteren Fundamentallinien mit den jetzt aufgestellten rücksichtlich der letzteren lassen sich nun leicht die Kennzeichen für jedes dieser sechszehn Felder einzeln finden. Allein die weitere Ausführung hiervon, so wie auch den Beweis für die eben gegebenen Regeln, muss ich, um nicht zu weitläufig zu werden, den Lesern selbst überlassen.

\ShortRule
\Head{\HeadMark{1.1-h278}{Viertes Capitel. Von Ausdrücken gerader Linien und Ebenen}Viertes Capitel.\NL Von Ausdrücken gerader Linien und Ebenen.}
\SecKey{1.1-s37}§. 37. Bezeichnen \(E\) und \(E'\) zwei Puncte, so ist \(E+wE'\) der Ausdruck eines Punctes in der durch \(E\) und \(E'\) bestimmten geraden Linie, und zwar jedes beliebigen Punctes dieser Linie, wenn es frei steht, dem Verhältnisse \(1:w\) jeden beliebigen Werth beizulegen (\Go{or-1.1-s29}{§. 29}). Man kann daher den Ausdruck \(E+wE'\), sobald darin \(w\) als eine veränderliche Grösse genommen wird, \Sp{den Ausdruck der geraden Linie} \(EE'\) selbst nennen, indem die Construction desselben alle in dieser Linie begriffenen Puncte giebt.

\ShortRule
\Head{\HeadMark{1.1-h281}{I. Ausdrücke gerader Linien in einer Ebene}I. Ausdrücke gerader Linien in einer Ebene.}
\SecKey{1.1-s38}§. 38. Seien nun \(E\) und \(E'\) zwei Puncte einer Ebene; die Fundamentalpuncte derselben heissen \(A\), \(B\), \(C\), und auf diese bezogen sei:
\[eE=aA+bB+cC,\quad e'E'=a'A+b'B+c'C;\]
so wird, wenn man statt \(w\) die Veränderliche \(v\) einführt, so dass \(w=\frac{ve'}{e}\):
\[E+wE'\equiv eE+ve'E'=(a+a'v)A+(b+b'v)B+(c+c'v)C.\]
Dieser letztere Ausdruck mit der Veränderlichen \(v\) ist also der Ausdruck einer Geraden, welche durch die zwei Puncte
\[aA+bB+cC\text{ und }a'A+b'B+c'C\]
der Ebene geht, und folglich der allgemeine Ausdruck für eine \NFolio{MB1}{61}gerade Linie in einer Ebene, weil die Ausdrücke der beiden Puncte von ganz allgemeiner Form sind.

\SecKey{1.1-s39}§. 39. \Sp{Zusätze}. \emph{a}) Eine gerade Linie in einer Ebene wird im Allgemeinen jede der drei Fundamentallinien \(BC\), \(CA\), \(AB\) der Ebene schneiden. Es geschehe dies resp. in den Puncten \(A'\), \(B'\), \(C'\). Für diese Puncte der Linie sollen nun die speciellen Werthe der Veränderlichen \(v\) in dem Ausdrucke der Linie, und somit die Ausdrücke der Puncte selbst gefunden werden. --- Da der Punct \(A'\) zugleich in der Fundamentallinie \(BC\) liegt, so ist für ihn in dem Ausdrucke der Linie der Coefficient von \(A\)
\[a+a'v=0\]
(\Go{or-1.1-s32}{§. 32}), folglich
\[v=-\frac{a}{a'}.\]
Substituirt man diesen Werth in den Coefficienten von \(B\) und \(C\), so kommt:
\[A'\equiv(ab'-a'b)B-(ca'-c'a)C.\]
Setzt man noch der Kürze willen:
\[bc'-b'c=\alpha,\quad ca'-c'a=\beta,\quad ab'-a'b=\gamma, \tag*{1)}\]
so wird
\[\EqKey{or-eq-283-2}\left\{\begin{aligned} &(\gamma-\beta)A'=\gamma B-\beta C, \\ &\text{und eben so findet sich} \\ &(\alpha-\gamma)B'=\alpha C-\gamma A, \\ &(\beta-\alpha)C'=\beta A-\alpha B. \end{aligned}\right. \tag*{2)}\]

\emph{b}) Da die drei Puncte \(A'\), \(B'\), \(C'\) in einer Geraden liegen, so muss auch zwischen ihnen allein eine Gleichung stattfinden. In der That, dividirt man die drei Gleichungen \Go{or-eq-283-2}{2)} resp. mit \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\), und addirt sie hierauf, so kommt:
\[\left(\frac{1}{\beta}-\frac{1}{\gamma}\right)A'+\left(\frac{1}{\gamma}-\frac{1}{\alpha}\right)B'+\left(\frac{1}{\alpha}-\frac{1}{\beta}\right)C'=0.\]

\emph{c}) Wenn man in dem Ausdrucke einer geraden Linie in einer Ebene der Veränderlichen \(v\) einen solchen Werth giebt, dass die Summe der drei Coefficienten null wird, so erhält man den Ausdruck für einen unendlich entfernten Punct der Linie (\Go{or-1.1-s32}{§. 32}). Nun ist jene Summe
\[=a+b+c+(a'+b'+c')v;\]
folglich, wenn man sie gleich 0 setzt:
\[v=-\frac{a+b+c}{a'+b'+c'}.\] \NFolio{MB1}{62}Diesen Werth von \(v\) in dem Ausdrucke substituirt, ergiebt sich der Coefficient von \(A\)
\[=\frac{a(a'+b'+c')-a'(a+b+c)}{a'+b'+c'}=\frac{\gamma-\beta}{a'+b'+c'}\]
und eben so die Coefficienten von \(B\) und \(C\)
\[\frac{\alpha-\gamma}{a'+b'+c'}\text{ und }\frac{\beta-\alpha}{a'+b'+c'}.\]
Hiernach wird, nachdem man zuvor jeden Coefficienten mit
\[-(a'+b'+c')\]
multiplicirt hat, der Ausdruck für den unendlich entfernten Punct der Linie:
\[(\beta-\gamma)A+(\gamma-\alpha)B+(\alpha-\beta)C.\]

Man begreift leicht, dass dieses Verfahren auf die Entwickelung von
\[\frac{aA+bB+cC}{a+b+c}-\frac{a'A+b'B+c'C}{a'+b'+c'}=E-E'\]
hinausläuft. \(E-E'\) ist aber der Ausdruck des in der Geraden \(EE'\) unendlich entfernten Punctes.

Weil \(A'\), \(B'\), \(C'\) ebenfalls Puncte der geraden Linie sind, so werden auch \(B'-C'\), \(C'-A'\), \(A'-B'\) Ausdrücke des unendlich entfernten Punctes sein und, nach \(A\), \(B\), \(C\) entwickelt, zu demselben Ausdrucke hinführen müssen. So ist z. B.
\[\begin{aligned} B'-C'&=\frac{\gamma A-\alpha C}{\gamma-\alpha}-\frac{\alpha B-\beta A}{\alpha-\beta} \\ &=\frac{\alpha(\gamma-\beta)A-\alpha(\gamma-\alpha)B-\alpha(\alpha-\beta)C}{(\gamma-\alpha)(\alpha-\beta)} \\ &\equiv(\beta-\gamma)A+(\gamma-\alpha)B+(\alpha-\beta)C \end{aligned}\]
wie vorhin.

Am einfachsten aber gelangt man zu diesem Ausdrucke durch Addition der Gleichungen \Go{or-eq-283-2}{2)}. Diese giebt:
\[(\gamma-\beta)A'+(\alpha-\gamma)B'+(\beta-\alpha)C'=(\beta-\gamma)A+(\gamma-\alpha)B+(\alpha-\beta)C.\]

Da nun hierin zu beiden Seiten des Gleichheitszeichens die Summe der Coefficienten gleich 0 ist, so sind auch die Ausdrücke auf der einen und anderen Seite entweder gleich 0, oder zeigen einen unendlich entfernten Punct an. Ersteres kann aber nicht sein, weil die drei Puncte \(A\), \(B\), \(C\) rechter Hand nicht in einer Geraden liegen, auch die Coefficienten derselben nicht einzeln gleich 0 sind (\Go{or-1.1-s27}{§. 27}). Mithin wird durch beide Ausdrücke ein unendlich entfernter Punct dargestellt, und zwar der in der Geraden \(A'B'C'\) enthaltene.

\SecKey{1.1-s40}\NFolio{MB1}{63}§. 40. Der allgemeine Ausdruck einer geraden Linie in einer Ebene lässt sich, seiner Allgemeinheit unbeschadet, auf eine weit einfachere Form zurückbringen. Er wurde erhalten, indem man die Ausdrücke irgend zweier Puncte der Linie nahm, und den einen derselben, mit einer Veränderlichen multiplicirt, dem andern hinzufügte. Da nun die Wahl dieser zwei Puncte durch nichts bedingt ist, so nehme man hierzu zwei von den Durchschnitten mit den Fundamentallinien selbst, indem die Ausdrücke der Durchschnitte nur aus zwei Fundamentalpuncten zusammengesetzt sind. So geben z. B. die zwei Durchschnitte \(A'\) und \(B'\) mit einander verbunden, den Ausdruck der Linie:
\[\gamma A-\alpha C+x(\gamma B-\beta C)\equiv A+xB-\frac{\alpha+\beta x}{\gamma}C.\]

Zu demselben vereinfachten Ausdrucke kann man aber auch mittelst bloss analytischer Operationen, durch Einführung einer anderen Veränderlichen, gelangen. In dieser Absicht setze man in dem allgemeinen Ausdrucke:
\[(a+a'v)A+(b+b'v)B+(c+c'v)C\]
zuerst
\[a+a'v=t\]
so dass \(t\) die neue Veränderliche ist. Hierdurch wird
\[v=\frac{t-a}{a'},\]
und
\[\begin{aligned} b+b'v&=\frac{a'b-ab'+b't}{a'}=\frac{-\gamma+b't}{a'}, \\ c+c'v&=\frac{a'c-ac'+c't}{a'}=\frac{\beta+c't}{a'}, \end{aligned}\]
wenn wir zur Abkürzung wiederum die Buchstaben \(\alpha\), \(\beta\), \(\gamma\), in der bisherigen Bedeutung genommen, anwenden; und der Ausdruck erhält die Form:
\[tA-\frac{\gamma-b't}{a'}B+\frac{\beta+c't}{a'}C.\]

Man dividire ihn durch \(t\) und setze
\[\frac{1}{t}=u,\]
so wird er:
\[A+\frac{b'-\gamma u}{a'}B+\frac{c'+\beta u}{a'}C.\]

\NFolio{MB1}{64}Man nehme nun
\[\frac{b'-\gamma u}{a'}\]
zur Veränderlichen gleich \(x\), so wird
\[u=\frac{b'-a'x}{\gamma},\]
und
\[\frac{c'+\beta u}{a'}=\frac{c'\gamma+b'\beta}{a'\gamma}-\frac{\beta x}{\gamma}=-\frac{\alpha+\beta x}{\gamma},\]
weil immer
\[a'\alpha+b'\beta+c'\gamma=0.\]
Hierdurch verwandelt sich der Ausdruck in:
\[A+xB-\frac{\alpha+\beta x}{\gamma}C,\]
wie vorhin. --- Noch etwas einfacher wird er, wenn man
\[-\frac{\alpha}{\gamma}=f\text{ und }-\frac{\beta}{\gamma}=g\]
setzt:
\[A+xB+(f+gx)C,\]
wo nur noch zwei Constanten vorkommen.

\SecKey{1.1-s41}§. 41. \Sp{Aufgabe}. Die Ausdrücke zweier gerader Linien in einer Ebene sind gegeben:
\[A+xB+(a+bx)C, \tag*{I)}\]
\[A+yB+(a'+b'y)C. \tag*{II)}\]
Den Ausdruck für den Schneidungspunct der Linien und die Bedingungsgleichung für ihren Parallelismus zu finden.

\Sp{Auflösung}. Da durch I) jeder Punct der einen, und durch II) jeder Punct der anderen Linie ausgedrückt wird, so verlangt die Aufgabe nichts anderes, als für \(x\) und \(y\) solche Werthe zu finden, für welche der durch I) ausgedrückte Punct mit dem durch II) ausgedrückten identisch wird. Für diese Werthe von \(x\) und \(y\) müssen sich aber nach \Go{or-1.1-s24}{§. 24}, \emph{a} verhalten:
\[1:x:a+bx=1:y:a'+b'y.\]
Hieraus folgt
\[x=y,\quad a+bx=a'+b'y\]
und
\[x=y=-\frac{a-a'}{b-b'}.\] \NFolio{MB1}{65}Diesen Werth für \(x\) oder \(y\) in I) oder II) substituirt, erhält man den gesuchten Ausdruck für den Schneidungspunct:
\[(b-b')A-(a-a')B+(a'b-ab')C.\]

Ist die Summe der Coefficienten dieses Ausdrucks \(=0\), so liegt der den Linien gemeinschaftliche Punct unendlich entfernt, d. h. die Linien sind sich parallel. Die Bedingungsgleichung für den Parallelismus der Linien I) und II) ist daher:
\[b-b'-a+a'+a'b-ab'=0.\]

Dieselbe Relation lässt sich auch noch folgenderweise erhalten. Für den unendlich entfernten Punct der Linie I) ist:
\[1+x+a+bx=0,\]
also
\[x=-\frac{1+a}{1+b}.\]
Hierdurch wird der unendlich entfernte Punct selbst:
\[(1+b)A-(1+a)B+(a-b)C. \tag*{1)}\]

Eben so findet sich der unendlich entfernte Punct der Linie II):
\[(1+b')A-(1+a')B+(a'-b')C. \tag*{2)}\]

Da nun zwei Parallellinien als solche angesehen werden können, die in einem unendlich entfernten Puncte sich schneiden, so wird bei stattfindendem Parallelismus der Punct 1) mit dem Puncte 2) zusammenzufallen und mithin sich verhalten müssen:
\[1+b:1+a:a-b=1+b':1+a':a'-b'.\]

Dies gibt die Bedingungsgleichungen:
\[\frac{1+a}{1+b}=\frac{1+a'}{1+b'}\text{ und }\frac{1+a}{a-b}=\frac{1+a'}{a'-b'},\]
die unter sich und mit der vorhin gefundenen identisch sind.

\SecKey{1.1-s42}§. 42. \Sp{Aufgabe}. Es sind die Ausdrücke dreier gerader Linien in einer Ebene gegeben:
\[\begin{aligned} &A+xB+(a+bx)C, \\ &A+yB+(a'+b'y)C, \\ &A+zB+(a''+b''z)C. \end{aligned}\]
Die Bedingungsgleichung zu finden, bei welcher sich die Linien in einem Puncte schneiden.

\Sp{Auflösung}. Hierzu ist nöthig, dass die gegebenen Ausdrücke für gewisse Werthe der Veränderlichen \(x\), \(y\), \(z\) einen und denselben \NFolio{MB1}{66}Punct darstellen können. Für diese Werthe muss also nach \Go{or-1.1-s24}{§. 24}, \emph{a} sein:
\[x=y=z\]
und
\[a+bx=a'+b'y=a''+b''z.\]

Eliminirt man daraus \(x\), \(y\), \(z\), so kommt:
\[a'b''-a''b'+a''b-ab''+ab'-a'b=0,\]
als die gesuchte Bedingungsgleichung.

\SecKey{1.1-s43}§. 43. \Sp{Aufgabe}. Die Bedingungsgleichung zu finden, bei welcher drei durch ihre Ausdrücke gegebene Puncte einer Ebene
\[\begin{aligned} P&\equiv aA+bB+C \\ P'&\equiv a'A+b'B+C \\ P''&\equiv a''A+b''B+C \end{aligned}\]
in einer Geraden liegen.

\Sp{Auflösung}. Sollen \(P\), \(P'\), \(P''\) in einer Geraden enthalten sein, so muss es (\Go{or-1.1-s22}{§. 22}, \emph{c}) drei solche Verhältnisszahlen \(k\), \(k'\), \(k''\) geben, dass
\[k(a+b+1)P+k'(a'+b'+1)P'+k''(a''+b''+1)P''=0\]
ist. Setzt man hierein \(P\), \(P'\), \(P''\) durch \(A\), \(B\), \(C\) ausgedrückt, und ordnet gehörig, so kommt:
\[(ak+a'k'+a''k'')A+(bk+b'k'+b''k'')B+(k+k'+k'')C=0.\]

Da nun \(A\), \(B\), \(C\) nicht in gerader Linie liegen, so muss nach \Go{or-1.1-s27}{§. 27}
\[ak+a'k'+a''k''=0,\quad bk+b'k'+b''k''=0,\quad k+k'+k''=0\]
sein. Aus den zwei ersten dieser Gleichungen folgt:
\[k:k':k''=a'b''-a''b':a''b-ab'':ab'-a'b,\]
und hieraus in Verbindung mit der dritten:
\[a'b''-a''b'+a''b-ab''+ab'-a'b=0,\]
als die gesuchte Bedingungsgleichung.

\SecKey{1.1-s44}§. 44. Ich füge noch die Ausdrücke für einige specielle Lagen einer geraden Linie gegen das Fundamentaldreieck hinzu.

Geht die Linie durch zwei Fundamentalpuncte selbst, z. B. durch \(A\) und \(B\), so ist ihr Ausdruck: \(A+vB\), der möglich einfachste.

Geht die Linie nur durch einen Fundamentalpunct, z. B. \(A\), so sei irgend ein anderer in ihr liegender Punct
\[\equiv aA+bB+cC.\] \NFolio{MB1}{67}Der Ausdruck der Linie wird alsdann sein:
\[vA+aA+bB+cC=(v+a)A+bB+cC,\]
oder, wenn man die Veränderliche \(v+a=x\) setzt:
\[xA+bB+cC.\]

Ist also die Veränderliche nur in einem der drei Coefficienten enthalten, so gehört der Ausdruck einer durch diesen Punct gehenden Geraden an. --- Der Punct, in welchem diese Gerade die Fundamentallinie \(BC\) schneidet, ist \(\equiv bB+cC\). Für ihn selbst ist \(x=0\), und für den Punct \(A\), \(x=\infty\).

Läuft die Linie mit einer der Fundamentallinien z. B. mit \(BC\) parallel, so kann man sie als eine solche betrachten, welche \(BC\) in dem Puncte \(B-C\) schneidet. Der allgemeine Ausdruck einer solchen ist daher:
\[aA+bB+cC+x(B-C),\]
d. i.
\[aA+(b+x)B+(c-x)C.\]

Eine Parallele mit \(BC\), welche zugleich durch \(A\) geht, hat den Ausdruck: \(xA+B-C\). Eben so ist der Ausdruck einer Parallele mit \(AC\) durch \(B\): \(A+yB-C\). Für \(x=1\) geht der erstere, und für \(y=1\) der letztere Ausdruck in \(A+B-C\) über, welches mithin der Durchschnitt beider Parallelen, d. h. derjenige Punct ist, welcher mit \(A\), \(C\), \(B\) die Spitzen eines Parallelogramms bildet. Vergl. \Go{or-1.1-s36}{§. 36}.

\ShortRule
\Head{\HeadMark{1.1-h314}{II. Ausdrücke gerader Linien im Raume überhaupt}II. Ausdrücke gerader Linien im Raume überhaupt.}
\SecKey{1.1-s45}§. 45. Seien wiederum \(E\) und \(E'\) irgend zwei Puncte der Linie, und als Puncte des Raumes gedacht und auf die vier Fundamentalpuncte \(A\), \(B\), \(C\), \(D\) bezogen:
\[\begin{aligned} eE&=aA+bB+cC+dD, \\ e'E'&=a'A+b'B+c'C+d'D, \end{aligned}\]
so wird der Ausdruck der Linie:
\[eE+ve'E'=(a+a'v)A+(b+b'v)B+(c+c'v)C+(d+d'v)D,\]
welches daher der allgemeine Ausdruck einer geraden Linie im Raume ist.

\SecKey{1.1-s46}§. 46. \Sp{Zusätze}. \emph{a}) Im Allgemeinen schneidet die Linie jede der vier Fundamentalebenen; heissen diese Durchschnitte mit \(BCD\), \NFolio{MB1}{68}\(CDA\), \(DAB\), \(ABC\) resp. \(A'\), \(B'\), \(C'\), \(D'\). Die Ausdrücke derselben ergeben sich aus dem der Linie auf ähnliche Art, wie \Go{or-1.1-s39}{§. 39}, \emph{a}. So muss z. B. für \(A'\), als einen Punct in der Ebene \(BCD\), der Coefficient von \(A\), d. i.
\[a+a'v=0,\]
folglich
\[v=-\frac{a}{a'}\]
sein. Diesen Werth von \(v\) in den übrigen Coefficienten substituirt, und zur Abkürzung
\[\EqKey{or-eq-316-1}\left\{\begin{aligned}&ab'-a'b=\alpha,\quad ac'-a'c=\beta,\quad ad'-a'd=\gamma\\&bc'-b'c=\delta,\quad bd'-b'd=\varepsilon,\quad cd'-c'd=\zeta\end{aligned}\right.\tag*{1)}\]
gesetzt, erhält man:

\noindent und eben so
\[\EqKey{or-eq-317-2}\left\{\begin{aligned}(\alpha+\beta+\gamma)A'&=\alpha B+\beta C+\gamma D\\(\delta+\varepsilon-\alpha)B'&=\delta C+\varepsilon D-\alpha A\\(\beta+\delta-\zeta)C'&=\beta A+\delta B-\zeta D\\(\gamma+\varepsilon+\zeta)D'&=\gamma A+\varepsilon B+\zeta C.\end{aligned}\right.\tag*{2)}\]

\emph{b}) Weil die vier Puncte \(A'\), \(B'\), \(C'\), \(D'\) in einer Geraden liegen, so muss zwischen je dreien derselben besonders eine Gleichung Statt haben. Um diejenige zu finden, welche zwischen \(B'\), \(C'\), \(D'\) obwaltet, multiplicire man die drei letzten der Gleichungen \Go{or-eq-317-2}{2)} resp. mit \(-\zeta\), \(-\varepsilon\), \(\delta\), addire sie hierauf, und es kommt:
\[\delta(\gamma+\varepsilon+\zeta)D'-\zeta(\delta+\varepsilon-\alpha)B'-\varepsilon(\beta+\delta-\zeta)C'=(\alpha\zeta-\beta\varepsilon+\gamma\delta)A.\]

Da aber \(B'\), \(C'\), \(D'\) Puncte der geraden Linie sind, und der Fundamentalpunct \(A\) im Allgemeinen ausserhalb derselben liegt, so muss nach \Go{or-1.1-s27}{§. 27} der Coefficient von \(A\)
\[\alpha\zeta-\beta\varepsilon+\gamma\delta=\delta(\gamma+\varepsilon+\zeta)-\zeta(\delta+\varepsilon-\alpha)-\varepsilon(\beta+\delta-\zeta)=0\]
sein. Diese durch geometrische Betrachtung erhaltene Relation zwischen \(\alpha\), \(\beta\), \(\ldots\), \(\zeta\) bestätigt sich auch durch Rechnung. Denn multiplicirt man von den zwei aus \Go{or-eq-316-1}{1)} sehr leicht fliessenden Gleichungen
\[\begin{aligned}a\delta-b\beta+c\alpha&=0,\\a'\delta-b'\beta+c'\alpha&=0,\end{aligned}\]
die erste mit \(d'\), die zweite mit \(d\), und zieht hierauf die eine von der anderen ab, so kommt, mit wiederholter Anwendung von \Go{or-eq-316-1}{1)}, dasselbe Resultat.

\NFolio{MB1}{69}Es ist demnach:
\[\zeta(\delta+\varepsilon-\alpha)B'+\varepsilon(\beta+\delta-\zeta)C'=\delta(\gamma+\varepsilon+\zeta)D'\]
und eben so
\[\begin{aligned}\zeta(\alpha+\beta+\gamma)A'+\gamma(\beta+\delta-\zeta)C'&=\beta(\gamma+\varepsilon+\zeta)D'\\\gamma(\delta+\varepsilon-\alpha)B'+\alpha(\gamma+\varepsilon+\zeta)D'&=\varepsilon(\alpha+\beta+\gamma)A'\\\beta(\delta+\varepsilon-\alpha)B'+\alpha(\beta+\delta-\zeta)C'&=\delta(\alpha+\beta+\gamma)A'.\end{aligned}\]

\emph{c}) Um den Ausdruck des unendlich entfernten Punctes der Linie zu erhalten, hat man, wie \Go{or-1.1-s39}{§. 39}, \emph{c}, im Ausdrucke der Linie die Summe der Coefficienten gleich \(0\) zu setzen. Dies giebt
\[v=-\frac{a+b+c+d}{a'+b'+c'+d'},\]
und hiermit nach gehöriger Reduction den Ausdruck des Punctes selbst:
\[(\alpha+\beta+\gamma)A+(\delta+\varepsilon-\alpha)B-(\beta+\delta-\zeta)C-(\gamma+\varepsilon+\zeta)D.\]

Denselben Ausdruck bekommt man auch durch Entwickelung von \(A'-B'\), oder \(A'-C'\), u. s. w., wenn man dabei die identische Gleichung
\[\alpha\zeta+\gamma\delta=\beta\varepsilon\]
mit zu Hülfe nimmt. --- Am kürzesten endlich gelangt man zu dem Ausdrucke, wenn man die Gleichungen \Go{or-eq-317-2}{2)} mit den Zeichen \(+\), \(+\), \(-\), \(-\) addirt, und hierauf eine ähnliche Schlussart wie in \Go{or-1.1-s39}{§. 39}, \emph{c} anwendet.

\SecKey{1.1-s47}§. 47. Der allgemeine Ausdruck einer geraden Linie im Raume (\Go{or-1.1-s45}{§. 45}) lässt sich, ähnlicherweise wie in \Go{or-1.1-s40}{§. 40}, dadurch vereinfachen, dass man statt den zwei willkürlich in der Linie genommenen Puncten \(E\) und \(E'\) zwei von den Durchschnitten derselben mit den vier Fundamentalebenen zu Grunde legt. So kann z. B. \(D'\), als ein Punct der Fundamentalebene \(ABC\), \(\equiv fA+gB+C\), und \(C'\), als ein Punct der Fundamentalebene \(ABD\), \(\equiv f'A+g'B+D\) gesetzt werden. Hiernach zieht sich der Ausdruck der Linie zusammen in:
\[(fx+f')A+(gx+g')B+xC+D.\]

Eben so, wie bei der geraden Linie in einer Ebene gezeigt wurde, kann dieser vereinfachte Ausdruck aus dem zusammengesetzteren auch durch analytische Umformungen hergeleitet werden. Da aber der hier zu nehmende Gang dem dortigen ganz ähnlich ist, so wollen wir uns dabei nicht aufhalten.

\SecKey{1.1-s48}\NFolio{MB1}{70}§. 48. \Sp{Aufgabe}. Die Ausdrücke zweier geraden Linien im Raume sind gegeben:
\[\begin{aligned}&(ax+a')A+(bx+b')B+xC+D\\&(\alpha y+\alpha')A+(\beta y+\beta')B+yC+D.\end{aligned}\]
Die Bedingungsgleichungen zu finden, wenn die Linien in einer Ebene liegen, und darin einander parallel sind.

\Sp{Auflösung}. Angenommen, dass die zwei Linien sich in einem Puncte begegnen, so müssen, eben für diesen Punct, die Veränderliche \(x\) im ersten, und die Veränderliche \(y\) im zweiten Ausdrucke solche Werthe erhalten können, dass dadurch die zwei Ausdrücke identisch werden. Unter dieser Voraussetzung hat man nach \Go{or-1.1-s26}{§. 26}, \emph{a} die Gleichungen:
\[\EqKey{or-eq-326-1}ax+a'=\alpha y+\alpha',\tag*{1)}\]
\[bx+b'=\beta y+\beta',\tag*{2)}\]
\[\EqKey{or-eq-326-3}x=y.\tag*{3)}\]
Eliminirt man daraus \(x\) und \(y\), so kommt:
\[\frac{a-\alpha}{a'-\alpha'}=\frac{b-\beta}{b'-\beta'},\tag*{\emph{A})}\]
als die Bedingungsgleichung, wenn die Linien einen Punct gemein haben, mag dieser unendlich entfernt sein oder nicht; also überhaupt, wenn sich die Linien in einer Ebene befinden.

Soll nun überdies der den zwei Linien gemeinsame Punct unendlich entfernt liegen, d. h. sollen die Linien einander parallel sein, so müssen für die bestimmten Werthe, welche \(x\) und \(y\) für den gemeinsamen Punct haben, die Summen der Coefficienten in den Ausdrücken der Linien gleich \(0\), also
\[\EqKey{or-eq-327-4}(a+b+1)x+a'+b'+1=0,\tag*{4)}\]
\[\EqKey{or-eq-327-5}(\alpha+\beta+1)y+\alpha'+\beta'+1=0\tag*{5)}\]
sein. Man hat somit fünf Gleichungen \Go{or-eq-326-1}{1)} \(\ldots\) \Go{or-eq-327-5}{5)}, welche für den Parallelismus zugleich bestehen müssen, von denen aber jede eine Folge der vier anderen ist, so dass nach Elimination von \(x\) und \(y\) aus denselben nur zwei von einander unabhängige Gleichungen übrig bleiben. Die eine dieser Gleichungen stellt \emph{A}) vor. Um eine zweite zu erhalten, eliminire man \(x\) und \(y\) aus \Go{or-eq-326-3}{3)}, \Go{or-eq-327-4}{4)}, \Go{or-eq-327-5}{5)}, und es kommt:
\[\frac{a+b+1}{a'+b'+1}=\frac{\alpha+\beta+1}{\alpha'+\beta'+1}.\tag*{\emph{B})}\]
\emph{A}) und \emph{B}) sind folglich die zum Parallelismus der beiden Linien erforderlichen Bedingungsgleichungen.

\ShortRule
\NFolio{MB1}{71}\Head{\HeadMark{1.1-h329}{III. Ausdrücke für Ebenen}III. Ausdrücke für Ebenen.}
\SecKey{1.1-s49}§. 49. Die Lage einer Ebene wird durch irgend drei Puncte derselben bestimmt, die nicht in gerader Linie liegen. Seien diese Puncte, auf die Fundamentalpuncte des Raums \(A\), \(B\), \(C\), \(D\) bezogen:
\[\begin{aligned}eE&=aA+bB+cC+dD\\e'E'&=a'A+b'B+c'C+d'D\\e''E''&=a''A+b''B+c''C+d''D.\end{aligned}\]
Jeder Punct aber, der mit \(E\), \(E'\), \(E''\) in einer Ebene liegt, hat nach \Go{or-1.1-s24}{§. 24}, \emph{b} einen Ausdruck von der Form
\[eE+e'vE'+e''wE'',\]
wo \(v\) und \(w\) alle beliebigen Werthe haben können. Substituirt man darin die Fundamentalpuncte, so kommt:
\[(a+a'v+a''w)A+(b+b'v+b''w)B+(c+c'v+c''w)C+(d+d'v+d''w)D.\tag*{I)}\]

Dies ist also, \(v\) und \(w\) als Veränderliche genommen, der auf die Fundamentalpuncte bezogene Ausdruck jedes Punctes der Ebene, oder kürzer, der allgemeine \Sp{Ausdruck der Ebene} selbst.

\SecKey{1.1-s50}§. 50. \Sp{Zusätze}. \emph{a}) Im Allgemeinen wird von der Ebene jede der sechs Fundamentallinien geschnitten. Man begreift sogleich, dass, um den Ausdruck eines solchen Durchschnitts zu erhalten, man in dem Ausdrucke der Ebene \(v\) und \(w\) so zu bestimmen hat, dass die Coefficienten der beiden Fundamentalpuncte, durch welche die geschnittene Fundamentallinie \Sp{nicht} geht, gleich Null werden.

Um dieses auf die kürzeste Weise zu bewerkstelligen, setze man die Coefficienten der vier Fundamentalpuncte
\[\EqKey{or-eq-333-1}\left\{\begin{aligned}a+a'v+a''w&=p,\\b+b'v+b''w&=q,\\c+c'v+c''w&=r,\\d+d'v+d''w&=s,\end{aligned}\right.\tag*{1)}\]
und somit den Ausdruck der Ebene selbst:
\[pA+qB+rC+sD.\tag*{II)}\]
Man multiplicire nun die vier Gleichungen \Go{or-eq-333-1}{1)} resp. mit \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), addire sie hierauf und setze:
\[\EqKey{or-eq-333-2}\left\{\begin{aligned}\alpha a+\beta b+\gamma c+\delta d&=0,\\\alpha a'+\beta b'+\gamma c'+\delta d'&=0,\\\alpha a''+\beta b''+\gamma c''+\delta d''&=0,\end{aligned}\right.\tag*{2)}\] \NFolio{MB1}{72}so ist auch
\[\EqKey{or-eq-333-3}\alpha p+\beta q+\gamma r+\delta s=0\tag*{3)}\]
eine Gleichung zwischen den Coefficienten des Ausdrucks, in welcher \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) Zahlen vorstellen, deren gegenseitiges Verhältniss mittelst der Gleichungen \Go{or-eq-333-2}{2)} aus den Constanten des Ausdrucks gefunden werden kann\Fn{Dies geschieht am einfachsten folgendergestalt. --- Man addire die Gleichungen \Go{or-eq-333-2}{2)}, nachdem man sie zuvor resp. mit \(k\), \(k'\), \(k''\) multiplicirt hat, und setze zur Bestimmung dieser neu eingeführten Hülfsgrössen: \[\begin{aligned}ck+c'k'+c''k''&=0,\\dk+d'k'+d''k''&=0,\end{aligned}\] so wird: \[\alpha(ak+a'k'+a''k'')+\beta(bk+b'k'+b''k'')=0.\] Hieraus folgt weiter: \[\begin{aligned}&k:k':k''=c'd''-c''d':c''d-cd'':cd'-c'd,\\&\alpha:\beta=(bk+b'k'+b''k''):-(ak+a'k'+a''k'').\end{aligned}\] Substituirt man nun in letzterer Proportion die Verhältnisswerthe von \(k\), \(k'\), \(k''\) aus der ersteren und setzt zur Abkürzung \[bc'd''-bc''d'+b'c''d-b'cd''+b''cd'-b''c'd=(bcd),\] die eben so aus \(c\), \(d\), \(a\), \(c'\), \(d'\), \(\ldots\) zusammengesetzte Function \(=(cda)\), u. s. w., so verhält sich \[\alpha:\beta=(bcd):-(cda),\] und überhaupt: \[\alpha:\beta:\gamma:\delta=(bcd):-(cda):(dab):-(abc).\]}. Diese Gleichung besteht für alle beliebigen Werthe der Veränderlichen \(v\) und \(w\), und vertritt daher in Verbindung mit dem Ausdrucke II) die Stelle des Ausdrucks I).

Nach dem Obigen sind nun für den Durchschnitt der Ebene mit \(AB\) die Coefficienten von \(C\) und \(D\), also \(r\) und \(s\), gleich \(0\) zu setzen. Hierdurch wird
\[\alpha p+\beta q=0,\]
mithin
\[p:q=\beta:-\alpha,\]
und der Ausdruck des Durchschnittspunctes
\[\equiv pA+qB\equiv\beta A-\alpha B.\]
Eben so leicht finden sich die Ausdrücke auch für die übrigen Durchschnitte, und man bekommt, wenn man den Durchschnitt mit \(AB\) durch \((AB)\), den mit \(AC\) durch \((AC)\), u. s. w. bezeichnet, nachstehende sechs Gleichungen:
\[\begin{aligned}(\alpha-\beta)(AB)&=\alpha B-\beta A,\quad&(\beta-\gamma)(BC)&=\beta C-\gamma B,\\(\alpha-\gamma)(AC)&=\alpha C-\gamma A,\quad&(\beta-\delta)(BD)&=\beta D-\delta B,\\(\alpha-\delta)(AD)&=\alpha D-\delta A,\quad&(\gamma-\delta)(CD)&=\gamma D-\delta C.\end{aligned}\]

\NFolio{MB1}{73}\emph{b}) Aus diesen Gleichungen ergeben sich folgende, zwischen den Durchschnitten selbst stattfindende, Relationen. Zuerst zwischen je dreien, die in einer und derselben Fundamentalebene und mithin in gerader Linie liegen:
\[\begin{aligned}&\left(\frac{1}{\gamma}-\frac{1}{\delta}\right)(CD)+\left(\frac{1}{\delta}-\frac{1}{\beta}\right)(BD\Sic{20}+\left(\frac{1}{\beta}-\frac{1}{\gamma}\right)(BC)=0,\\&\left(\frac{1}{\delta}-\frac{1}{\alpha}\right)(AD)+\left(\frac{1}{\alpha}-\frac{1}{\gamma}\right)(AC)+\left(\frac{1}{\gamma}-\frac{1}{\delta}\right)(CD)=0,\\&\left(\frac{1}{\alpha}-\frac{1}{\beta}\right)(AB)+\left(\frac{1}{\beta}-\frac{1}{\delta}\right)(BD)+\left(\frac{1}{\delta}-\frac{1}{\alpha}\right)(AD)=0,\\&\left(\frac{1}{\beta}-\frac{1}{\gamma}\right)(BC)+\left(\frac{1}{\gamma}-\frac{1}{\alpha}\right)(AC)+\left(\frac{1}{\alpha}-\frac{1}{\beta}\right)(AB)=0.\end{aligned}\]

Da ferner alle sechs Durchschnitte in einer Ebene enthalten sind, so muss auch zwischen je vieren, welche nicht in einer Geraden liegen, eine Gleichung bestehen. Diese Gleichungen sind:
\[\left(\frac{1}{\alpha}-\frac{1}{\beta}\right)(AB)+\left(\frac{1}{\beta}-\frac{1}{\gamma}\right)(BC)+\left(\frac{1}{\gamma}-\frac{1}{\delta}\right)(CD)+\left(\frac{1}{\delta}-\frac{1}{\alpha}\right)(AD)=0,\]
und eben so noch zwei andere,

die eine zwischen \((AB)\), \((BD)\), \((CD)\), \((AC)\),

die andere zwischen \((AC)\), \((BC)\), \((BD)\), \((AD)\).

\emph{c}) Im Allgemeinen schneidet die Ebene jede der vier Fundamentalebenen. Der Ausdruck einer solchen Durchschnittslinie, z. B. der in \(BCD\) liegenden, wird gefunden, wenn man in dem Ausdrucke der Ebene den Coefficienten von \(A\),
\[a+a'v+a''w=0\]
setzt, und mittelst der dadurch zwischen \(v\) und \(w\) hervorgehenden Relation die eine dieser Veränderlichen aus den Coefficienten der drei übrigen Fundamentalpuncte eliminirt. --- Noch leichter gelangt man zum Zweck mit Hülfe des Ausdrucks II) und der zugehörigen Gleichung \Go{or-eq-333-3}{3)}, die sich, für \(p=0\), auf
\[qB+rC+sD\tag*{II*)}\]
und
\[\beta q+\gamma r+\delta s=0\tag*{3*)}\]
reduciren, und in dieser verkürzten Form dem Ausdrucke einer Geraden, der Durchschnittslinie mit \(BCD\) nämlich, gleich zu achten sind. Denn eliminirt man \(s\) mittelst 3*) aus II*), und nimmt hierauf
\[\frac{r}{q}=x\] \NFolio{MB1}{74}zur Veränderlichen, so kommt:
\[\delta B+\delta xC-(\beta+\gamma x)D,\]
derselbe Ausdruck, den man auch durch Verbindung der in die Fundamentalebene \(BCD\) fallenden Durchschnittspuncte \((BD)\) und \((CD)\) erhält.

\emph{d}) Der unendlich entfernte Punct dieser Linie ist:
\[(\gamma-\delta)B+(\delta-\beta)C+(\beta-\gamma)D.\]
Eben so sind:
\[\begin{aligned}&(\delta-\alpha)C+(\alpha-\gamma)D+(\gamma-\delta)A\\&(\alpha-\beta)D+(\beta-\delta)A+(\delta-\alpha)B\\&(\beta-\gamma)A+(\gamma-\alpha)B+(\alpha-\beta)C\end{aligned}\]
die unendlich entfernten Puncte der Durchschnittslinien der Ebene mit den Fundamentalebenen \(CDA\), \(DAB\), \(ABC\).

\SecKey{1.1-s51}§. 51. Auf ähnliche Art, wie in \Go{or-1.1-s40}{§. 40} und \Go{or-1.1-s47}{§. 47} bei der geraden Linie geschah, lässt sich auch der allgemeine Ausdruck der Ebene einfacher darstellen, indem man zu den drei sie bestimmenden Puncten drei von den sechs Durchschnitten mit den Fundamentallinien wählt. Seien diese \((AD)\), \((BD)\), \((CD)\), so kommt, wenn man dafür ihre Werthe aus \Go{or-1.1-s50}{§. 50}, \emph{a} nimmt, sie mit den Veränderlichen \(x\) und \(y\) verbindet und gehörig ordnet:
\[\delta A+\delta xB+\delta yC-(\alpha+\beta x+\gamma y)C\Sic{21},\]
oder noch einfacher, wenn man
\[-\frac{\alpha}{\delta}=f,\quad-\frac{\beta}{\delta}=g,\quad-\frac{\gamma}{\delta}=h\]
setzt:
\[A+xB+yC+(f+gx+hy)D.\]

Dasselbe Resultat kann man auch auf analytischem Wege mittelst des Ausdrucks II) und der zugehörigen Gleichung \Go{or-eq-333-3}{3)} erhalten, wenn man aus ersterem mittelst der letzteren \(s\) eliminirt, und hierauf \(q:p\) und \(r:p\) zu den Veränderlichen \(x\) und \(y\) nimmt.

\SecKey{1.1-s52}§. 52. Wenn in dem Ausdrucke einer Ebene die zwei Veränderlichen solche Werthe erhalten, dass die Summe der Coefficienten null wird, so gilt der Ausdruck für einen unendlich entfernten Punct der Ebene. Setzt man daher die Summe der Coefficienten gleich \(0\), und eliminirt mittelst dieser Gleichung die eine der beiden Veränderlichen, so bekommt man einen Ausdruck, welcher alle unendlich entfernten Puncte der Ebene in sich begreift. In diesem Ausdrucke wird, unabhängig von der darin noch vorkommenden \NFolio{MB1}{75}Veränderlichen, die Summe der Coefficienten immer null sein, so dass sowohl der von der Veränderlichen freie Theil dieser Summe, als der in sie multiplicirte, jeder für sich null ist. Ein solcher Ausdruck wird daher seiner Form nach einer geraden Linie angehören, welche durch zwei unendlich entfernte Puncte der Ebene gelegt ist, oder, wenn man will, er wird der Ausdruck einer unendlich entfernten Geraden sein, von der sich aber eben so wenig bestimmen lässt, nach welcher Gegend der Ebene hin sie liegt, als man bei dem unendlich entfernten Puncte in einer Geraden die Seite der Geraden, nach welcher er liegt, angeben kann.

Zur Erläuterung diene der im vorigen §. gefundene vereinfachte Ausdruck. Die Summe seiner Coefficienten gleich \(0\) gesetzt, giebt
\[y=\frac{\delta-\alpha+(\delta-\beta)x}{\gamma-\delta}.\]
Eliminirt man hiermit \(y\) in dem Ausdrucke, so kommt nach einer leichten Reduction:
\[(\gamma-\delta)A+(\gamma-\delta)xB+[\delta-\alpha+(\delta-\beta)x]C+[\alpha-\gamma+(\beta-\gamma)x]D\]
der Ausdruck der unendlich entfernten Linie der Ebene. Die in ihm durch die Veränderliche \(x\) verbundenen Puncte sind nach \Go{or-1.1-s50}{§. 50}, \emph{d} die unendlich entfernten in den Durchschnitten der Ebene mit \(BCD\) und \(CDA\). Auf ersteren Punct reducirt sich der Ausdruck für \(x=\infty\), auf letzteren für \(x=0\). Setzt man ferner
\[x=-\frac{\delta-\alpha}{\delta-\beta}\text{ und }=-\frac{\alpha-\gamma}{\beta-\gamma},\]
so ergeben sich die Ausdrücke der unendlich entfernten Puncte in den Durchschnitten mit \(DAB\) und \(ABC\).

\SecKey{1.1-s53}§. 53. \Sp{Aufgabe}. Die Ausdrücke zweier Ebenen sind gegeben:
\[A+vB+wC+(a+bv+cw)D,\tag*{I)}\]
\[A+xB+yC+(a'+b'x+c'y)D.\tag*{II)}\]
Den Ausdruck ihrer Durchschnittslinie und die Bedingungsgleichungen zu finden, wenn sie sich parallel sind.

\Sp{Auflösung}. Für einen gemeinschaftlichen Punct der beiden Ebenen ist:
\[\EqKey{or-eq-346-1}v=x,\tag*{1)}\]
\[\EqKey{or-eq-346-2}w=y,\tag*{2)}\]
\[\EqKey{or-eq-346-3}a+bv+cw=a'+b'x+c'y;\tag*{3)}\]
mithin, wenn man \(x\) und \(y\) aus diesen drei Gleichungen eliminirt:
\[a-a'+(b-b')v+(c-c')w=0.\]

\NFolio{MB1}{76}Dies ist demnach die Relation, welche zwischen den Veränderlichen der Ebene I) für jeden Punct, den sie mit II) gemein hat, stattfindet. Eliminirt man also mittelst dieser Relation aus I) die eine der beiden Veränderlichen, z. B. \(w\), so erhält man den Ausdruck der Durchschnittslinie:
\[\begin{gathered}(c-c')A+(c-c')vB-[a-a'+(b-b')v]C\\-[ac'-a'c+(bc'-b'c)v]D.\end{gathered}\]

Findet sich in diesem Ausdrucke die Summe der Coefficienten, unabhängig von \(v\), gleich \(0\), so ist die den beiden Ebenen gemeinschaftliche Linie unendlich entfernt, d. h. die Ebenen sind sich parallel. Die Bedingungsgleichungen für den Parallelismus sind daher:
\[\begin{aligned}c-c'-a+a'-ac'+a'c&=0\\c-c'-b+b'-bc'+b'c&=0.\end{aligned}\]

Ohne vorher den Ausdruck für die Durchschnittslinie entwickelt zu haben, lassen sich diese Gleichungen auch folgendergestalt leicht finden. Für einen unendlich entfernten Punct der Ebene I) ist:
\[\EqKey{or-eq-349-4}1+a+(1+b)v+(1+c)w=0,\tag*{4)}\]
der Ebene II) ist:
\[\EqKey{or-eq-349-5}1+a'+(1+b')x+(1+c')y=0.\tag*{5)}\]

Sollen sich nun die Ebenen parallel sein, so müssen alle gemeinschaftlichen Puncte derselben unendlich entfernt liegen, oder analytisch ausgedrückt: alle Werthe der Veränderlichen \(v\), \(w\), \(x\), \(y\), welche den Gleichungen \Go{or-eq-346-1}{1)}, \Go{or-eq-346-2}{2)}, \Go{or-eq-346-3}{3)} Genüge leisten, müssen auch die Gleichungen \Go{or-eq-349-4}{4)}, \Go{or-eq-349-5}{5)} erfüllen. Da aber jede dieser fünf Gleichungen eine Folge der vier übrigen ist, und mithin eine derselben, z. B. 3), immer unberücksichtigt bleiben kann, so muss, wenn man aus \Go{or-eq-346-1}{1)}, \Go{or-eq-346-2}{2)} und \Go{or-eq-349-5}{5)}, \(x\) und \(y\) eliminirt, nächst 4) zugleich
\[\EqKey{or-eq-350-6}1+a'+(1+b')v+(1+c')w=0\tag*{6)}\]
sein, ohne dass dadurch \(v\) und \(w\) bestimmte Werthe erhalten. Es müssen folglich die Gleichungen \Go{or-eq-349-4}{4)} und \Go{or-eq-350-6}{6)} nicht zwei verschiedene, sondern eine und dieselbe Relation zwischen \(v\) und \(w\) darstellen, und mithin die Coefficienten der einen in denselben Verhältnissen zu einander stehen, wie die der anderen. Dies giebt:
\[\frac{1+a}{1+a'}=\frac{1+b}{1+b'}=\frac{1+c}{1+c'},\]
welches demnach die Bedingungsgleichungen für den Parallelismus sind, die von den vorhin gefundenen sich nur der Form nach unterscheiden.

\SecKey{1.1-s54}\NFolio{MB1}{77}§. 54. \Sp{Aufgabe}. Die Ausdrücke einer geraden Linie und einer Ebene sind gegeben:
\[\begin{gathered}(\alpha u+\alpha')A+(\beta u+\beta')B+uC+D,\\A+vB+wC+(a+bv+cw)D.\end{gathered}\]
Den Ausdruck für ihren Schneidungspunct, so wie die Bedingungsgleichungen ihrer Coincidenz und ihres Parallelismus zu finden.

\Sp{Auflösung}. Für diejenigen Werthe der Veränderlichen, bei welchen diese Ausdrücke einen und denselben Punct darstellen, muss sich verhalten:
\[\alpha u+\alpha':\beta u+\beta':u:1=1:v:w:a+bv+cw.\]

Dies giebt:
\[(\alpha u+\alpha')v=\beta u+\beta',\quad(\alpha u+\alpha')w=u,\quad(\alpha u+\alpha')(a+bv+cw)=1;\]
und wenn man aus diesen drei Gleichungen \(v\) und \(w\) eliminirt:
\[\EqKey{or-eq-353-1}a(\alpha u+\alpha')+b(\beta u+\beta')+cu=1,\tag*{1)}\]
oder \(nu=m\), wenn man
\[a\alpha+b\beta+c=n,\quad1-a\alpha'-b\beta'=m\]
setzt.

Den hieraus entspringenden Werth von \(u\) in dem Ausdrucke der Geraden substituirt, erhält man den der Geraden und der Ebene gemeinschaftlichen Punct, also im Allgemeinen den Durchschnittspunct:
\[(\alpha m+\alpha'n)A+(\beta m+\beta'n)B+mC+nD.\]

Soll die Gerade mit der Ebene zusammenfallen, soll also jeder Punct der ersteren zugleich ein Punct der letzteren sein, so muss für jeden Werth von \(u\) in dem Ausdrucke der Geraden die Gleichung \Go{or-eq-353-1}{1)} bestehen. Es muss daher sein:
\[a\alpha+b\beta+c=0,\quad1-a\alpha'-b\beta'=0,\]
die Bedingungsgleichungen für die Coincidenz, wodurch, was man noch bemerke, in dem Ausdrucke des Durchschnittspunctes die Coefficienten sämmtlicher vier Fundamentalpuncte null werden.

Ist die Gerade der Ebene parallel, so liegt der ihnen gemeinschaftliche Punct unendlich entfernt. Es muss daher für diesen Fall der sich aus \Go{or-eq-353-1}{1)} ergebende Werth von \(u\) zugleich der Gleichung
\[\EqKey{or-eq-356-2}\alpha u+\alpha'+\beta u+\beta'+u+1=0\tag*{2)}\]
Genüge leisten. Die Bedingungsgleichung des Parallelismus ist folglich das Resultat der Elimination von \(u\) aus den Gleichungen \Go{or-eq-353-1}{1)} und \Go{or-eq-356-2}{2)}:
\[\frac{a\alpha'+b\beta'-1}{a\alpha+b\beta+c}=\frac{\alpha'+\beta'+1}{\alpha+\beta+1}.\]

\SecKey{1.1-s55}\NFolio{MB1}{78}§. 55. \Sp{Aufgabe}. Die Ausdrücke dreier Ebenen sind gegeben:
\[A+tB+uC+(a+bt+cu)D\tag*{I)}\]
\[A+vB+wC+(a'+b'v+c'w)D\tag*{II)}\]
\[A+xB+yC+a''\Sic{22}+b''x+c''y)D.\tag*{III)}\]
Den Ausdruck ihres Durchschnittspunctes, so wie die Bedingungsgleichungen für die dabei möglichen speciellen Fälle zu finden.

\Sp{Auflösung}. Für den Punct, welchen diese drei Ausdrücke gemeinschaftlich darstellen, muss sein:
\[\begin{gathered}t=v=x,\quad u=w=y,\\a+bt+cu=a'+b'v+c'w=a''+b''x+c''y.\end{gathered}\]
Man setze daher
\[\EqKey{or-eq-358-1}a+bt+cu=s,\tag*{1)}\]
so ist auch
\[\begin{aligned}a'+b't+c'u&=s,\\a''+b''t+c''u&=s.\end{aligned}\]
Diese drei Gleichungen resp. mit \(c'-c''\), \(c''-c\), \(c-c'\) multiplicirt und hierauf addirt, ergiebt sich, wenn man noch
\[b'c''-b''c'+b''c-bc''+bc'-b'c\]
mit \((bc)\), und die eben so aus \(c\), \(a\), \(c'\), \(\ldots\) und \(a\), \(b\), \(a'\), \(\ldots\) gebildeten Functionen mit \((ca)\) und \((ab)\) bezeichnet:
\[(bc)t=(ca)\]
und auf gleiche Art
\[(bc)u=(ab).\]
Die hieraus fliessenden Werthe für \(t\) und \(u\) in I) substituirt, kommt der Ausdruck des Durchschnittspunctes:
\[(bc)A+(ca)B+(ab)C+[a(bc)+b(ca)+c(ab)]D.\]

Man bemerke dabei, dass, wenn man die Function
\[\EqKey{or-eq-359-2}a(bc)+b(ca)+c(ab)=(abc)\tag*{2)}\]
setzt, auch
\[a'(bc)+b'(ca)+c'(ab)=(abc)\]
und
\[a''(bc)+b''(ca)+c''(ab)=(abc)\]
ist.

Dies folgt unmittelbar aus den Gleichungen \Go{or-eq-358-1}{1)}, wenn man darin für \(t\) und \(u\) die gefundenen Werthe substituirt. --- Uebrigens ist die Function \((abc)\) mit der in \Go{or-1.1-s50}{§. 50}, \emph{a} Anmerkung eben so bezeichneten dieselbe.

Ist nun in dem Ausdrucke des Durchschnittspunctes die Summe der Coefficienten
\[(1+a)(bc)+(1+b)(ca)+(1+c)(ab)=0,\tag*{3)}\] \NFolio{MB1}{79}so liegt dieser Punct unendlich entfernt. Im Allgemeinen sind alsdann die drei Durchschnittslinien der Ebenen mit einander parallel, so dass die drei Ebenen ein unendlich langes dreiseitiges Prisma einschliessen.

Es kann aber auch sein, dass die drei Ebenen sich in einer und derselben Geraden schneiden, oder mit anderen Worten, dass die Durchschnittslinie zweier Ebenen in die dritte Ebene fällt. Sucht man demnach den Ausdruck der Durchschnittslinie von zweien der Ebenen, und hierauf den Ausdruck des Punctes, in welchem diese Linie die dritte Ebene schneidet, so muss für gegenwärtigen Fall in dem letzteren Ausdrucke, d. h. in dem für den Durchschnittspunct aller drei Ebenen, jeder der vier Coefficienten gleich \(0\) sein (\Go{or-1.1-s54}{§. 54}). Die Bedingungsgleichungen, unter welchen sich die drei Ebenen in einer und derselben Geraden schneiden, sind demnach:
\[(bc)=0,\quad(ca)=0,\quad(ab)=0,\]
von denen im Allgemeinen jede eine Folge der beiden anderen ist, wie sich leicht aus den Gleichungen \Go{or-eq-359-2}{2)} ergiebt.

\Sp{Anmerkung}. Setzt man \(a+1=a_{\prime}\), \(b+1=b_{\prime}\), \(c+1=c_{\prime}\), \(a'+1=a'_{\prime}\), u. s. w., und bezeichnet die eben so aus \(b_{\prime}\), \(c_{\prime}\), \(b'_{\prime}\), \(\ldots\) zusammengesetzte Function, als es \((bc)\) aus \(b\), \(c\), \(b'\), \(\ldots\) ist, mit \((b_{\prime}c_{\prime})\), u. s. w.: so sieht man bald, dass \((b_{\prime}c_{\prime})=(bc)\), \((c_{\prime}a_{\prime})=(ca)\), \((a_{\prime}b_{\prime})=(ab)\). Hierdurch wird die Bedingungsgleichung dafür, dass sich die drei Ebenen in Parallellinien schneiden:
\[a_{\prime}(b_{\prime}c_{\prime})+b_{\prime}(c_{\prime}a_{\prime})+c_{\prime}(a_{\prime}b_{\prime})=0,\]
also vermöge der ersten Gleichung in \Go{or-eq-359-2}{2)}:
\[(a_{\prime}b_{\prime}c_{\prime})=0,\]
wenn man die aus \((abc)\) gleicherweise hervorgehende Function durch \((a_{\prime}b_{\prime}c_{\prime})\) ausdrückt. Man würde dies Resultat unmittelbar gefunden haben, hätte man, ohne vorher den Durchschnittspunct zu suchen, die Summen der Coefficienten in den Ausdrücken der Ebenen einzeln gleich \(0\) gesetzt.

\SecKey{1.1-s56}§. 56. Den Beschluss dieses Capitels soll eine Zusammenstellung von Ausdrücken machen, welche geraden Linien und Ebenen in einigen besonderen Lagen gegen die Fundamentalpyramide zukommen. Von der Richtigkeit dieser Ausdrücke wird man sich leicht überzeugen, wenn man jeden derselben in den von der oder den Veränderlichen freien Theil und den oder die damit behafteten Theile zerlegt, und hierauf diese, bei Geraden zwei, bei Ebenen drei Theile einzeln betrachtet. Vergl. \Go{or-1.1-s44}{§. 44}.

I) Ausdruck einer Geraden, welche

1) die gegenüberstehenden Fundamentallinien \(AB\) und \(CD\) schneidet:
\[axA+xB+cC+D;\]

\NFolio{MB1}{80}2) die Fundamentallinie \(AB\) schneidet und mit \(CD\) parallel läuft:
\[axA+xB-C+D;\]

3) durch \(A\) geht und mit \(BCD\) parallel ist:
\[xA+bB-(1+b)C+D;\]

4) \(AB\) schneidet und mit \(BCD\) parallel ist:
\[axA+(b+x)B-(1+b)C+D.\]

II) Ausdruck einer Ebene, welche

1) durch \(BC\) gelegt ist und mit \(AD\) parallel läuft:
\[A+xB+yC-D;\]

2) durch \(A\) geht und mit \(BCD\) parallel ist:
\[A+xB+yC-(x+y)D;\]

3) mit \(AB\) und \(CD\) parallel ist:
\[(a+x)A-xB+yC+(1-y)D.\]

Die Durchschnitte dieser Ebene mit den übrigen Fundamentallinien sind:
\[\begin{aligned}&aA+C,\text{ für }x=0,\ y=1;\quad&&aB+C,\text{ für }x=-a,\ y=1;\\&aA+D,\text{ für }x=0,\ y=0;\quad&&aB+D,\text{ für }x=-a,\ y=0.\end{aligned}\]

Hiernach ist der Ausdruck einer Geraden, welche in einer mit \(AB\) und \(CD\) parallelen Ebene liegt und zugleich \(AC\) und \(BD\) schneidet:
\[axA+aB+xC+D.\]

\ShortRule
\Head{\HeadMark{1.1-h377}{Fünftes Capitel. Von Ausdrücken krummer Linien in Ebenen}Fünftes Capitel.\NL Von Ausdrücken krummer Linien in Ebenen.}
\SecKey{1.1-s57}§. 57. Wenn in dem Ausdrucke eines Punctes in einer Ebene, \(pA+qB+rC\), die Coefficienten \(p\), \(q\), \(r\) beliebig gegebene Functionen einer veränderlichen Grösse \(v\) sind, und man für \(v\) nach und nach alle Werthe substituirt, bei welchen die Exponenten der Verhältnisse \(p:q:r\) reell bleiben, so werden die Puncte aller der somit erhaltenen Ausdrücke construirt, eine Linie in der Ebene bilden, die im Allgemeinen krumm, und nur dann gerade sein wird, wenn, \NFolio{MB1}{81}wie im vorigen Capitel, die Functionen von lineärer Form sind, oder doch durch Umformung darauf gebracht werden können. Heisse daher der Ausdruck \(pA+qB+rC\) mit der Veränderlichen \(v\) \Sp{der Ausdruck der Linie}.

\SecKey{1.1-s58}§. 58. Wir wollen uns gegenwärtig auf die Curven beschränken, in deren Ausdrücken die Coefficienten \Sp{rationale} Functionen der Veränderlichen sind. Da es nun bei einem Ausdrucke nicht auf die absoluten Werthe seiner Coefficienten, sondern bloss auf die gegenseitigen Verhältnisse derselben ankommt, so können wir, sollten der eine, oder zwei, oder alle drei Coefficienten gebrochene Functionen sein, dieselben durch Multiplication mit dem Generalnenner immer in ganze Functionen verwandeln. Wir setzen daher nicht weniger allgemein als vorhin, dass die Coefficienten \Sp{ganze rationale} Functionen der Veränderlichen sein sollen.

\SecKey{1.1-s59}§. 59. Die einfachsten Curven sind hiernach diejenigen, in deren Ausdrücken nächst der ersten noch die zweite Potenz von \(v\) vorkommt, und die wir, der sonst gewöhnlichen Terminologie gemäss, \Sp{Linien der zweiten Ordnung} nennen wollen. Ihr allgemeiner Ausdruck wird sein:
\[(a+a'v+a''v^{2})A+(b+b'v+b''v^{2})B+(c+c'v+c''v\Sic{23})C,\tag*{I)}\]
vorausgesetzt, dass die drei Coefficienten keinen gemeinschaftlichen lineären Factor haben, oder durch Einführung einer anderen Veränderlichen auf lineäre Form gebracht werden können\Fn{Das erstere fände z. B. statt, wenn \(a=b=c=0\). Denn alsdann wäre \(v\) ein gemeinschaftlicher Factor, und nach Division mit demselben würden die Coefficienten: \(a'+a''v\), \(b'+b''v\), \(c'+c''v\), welche nur einer Geraden zukommen. Das letztere würde unter anderen der Fall sein für \(a'=b'=c'=0\), wo, \(v^{2}=w\) gesetzt, der Ausdruck sich gleichfalls in den für eine Gerade verwandeln würde.}.

Mit Ausnahme dieser beiden Fälle giebt die Construction des Ausdrucks immer eine krumme Linie.

\SecKey{1.1-s60}§. 60. Um jetzt diese Curven näher zu untersuchen, wollen wir zuerst ihren allgemeinen Ausdruck auf einfachere Formen zu bringen suchen.

Dieses kann erstlich durch Einführung einer anderen Veränderlichen geschehen.

Hierbei sind zwei Fälle zu unterscheiden, je nachdem nämlich der Coefficient, bei welchem die Vereinfachung beginnen soll, in Factoren zerlegbar ist, oder nicht.

\NFolio{MB1}{82}Sei daher für den ersten Fall der Coefficient von \(A\):
\[a+a'v+a''v^{2}=a''(\alpha+v)(\alpha'+v).\]
Man setze
\[\alpha'+v=w,\]
so wird er:
\[a''[(\alpha-\alpha')w+w^{2}],\]
und wenn man mit \(a''w^{2}\) dividirt, und \(\frac{1}{w}=x\) setzt:
\[1+(\alpha-\alpha')x.\]
Man nehme jetzt
\[1+(\alpha-\alpha')x=y\]
zur neuen Veränderlichen, und man sieht bald, dass die Coefficienten von \(B\) und \(C\), nachdem darin die Veränderlichen \(w\), \(x\), \(y\), auf die angezeigte Weise von \(v\) und von einander abhängig, der Reihe nach eingeführt worden, zuletzt als trinomische Functionen von \(y\) hervorgehen, und folglich nur sechs unbestimmte Constanten im Ausdrucke noch übrig sein werden. Man dividire nun den Ausdruck durch eine der beiden von \(y\) freien Constanten, z. B. durch diejenige, welche in dem Coefficienten von \(B\) vorkommt, und nehme, \(y\) durch diese Constante dividirt gleich \(z\), zur neuen Veränderlichen, so reducirt sich der Ausdruck auf nachstehende Form:
\[zA+(1+\beta'z+\beta''z^{2})B+(\gamma+\gamma'z+\gamma''z^{2})C,\tag*{II)}\]
wo nur noch fünf unbestimmte Constanten vorhanden sind.

Sei zweitens der Coefficient von \(A\) nicht in Factoren zerlegbar, so dass man
\[a+a'v+a''v^{2}=a''[\alpha^{2}+(\alpha'+v)^{2}]=a''\alpha^{2}(1+w^{2})\]
setzen kann, wo
\[w=\frac{\alpha'+v}{\alpha}\]
eine neue Veränderliche ist. Führt man dieselbe auch in den beiden anderen Coefficienten ein, und dividirt sodann den Ausdruck durch \(a''\alpha^{2}\), so erhält er die Form:
\[(1+w^{2})A+(g+g'w+g''w^{2})B+(h+h'w+h''w^{2})C.\]

Um jetzt noch eine der hier vorkommenden sechs Constanten wegzuschaffen, setze man
\[w=\frac{1-dx}{d+x},\]
wo \(x\) die neue Veränderliche, und \(d\) eine noch zu bestimmende Constante ist. Da nun immer
\[(1-dx)^{2}+(d+x)^{2}=(1+d^{2})(1+x^{2}),\] \NFolio{MB1}{83}so wird der Ausdruck, nachdem man in ihm diese Substitution vorgenommen, und hierauf mit
\[\frac{(d+x)^{2}}{1+d^{2}}\]
multiplicirt hat:
\[(1+x^{2})A+(\beta+\beta'x+\beta''x^{2})B+(\gamma+\gamma'x+\gamma''x^{2})C,\]
ein Ausdruck, dessen sechs Constanten aus denen des vorigen und aus \(d\) zusammengesetzt sind. Man bestimme nun \(d\) so, dass eine dieser Constanten einen bestimmten Werth erhalte. So findet sich z. B. nach gehöriger Entwickelung:
\[\beta'=\frac{g'+2(g-g'')d-g'd^{2}}{1+d^{2}}.\]

Man kann daher \(d\) immer so annehmen, dass \(\beta'=0\) wird. Hierdurch reducirt sich der letztere Ausdruck auf:
\[(1+x^{2})A+(\beta+\beta''x^{2})B+(\gamma+\gamma'x+\gamma''x^{2})C,\tag*{III)}\]
wo ebenfalls nur fünf unbestimmte Constanten noch übrig sind.

\SecKey{1.1-s61}§. 61. Geringer lässt sich auf diesem Wege die Anzahl der Constanten nicht machen. Wohl aber kann man, mit Verzichtleistung auf die Allgemeinheit der Lage der Curve gegen das Fundamentaldreieck, noch einfachere Ausdrücke durch Annahme anderer Fundamentalpuncte erhalten; --- eben so, als wie der Ausdruck für eine gerade Linie am einfachsten dadurch wird, dass man irgend zwei in der Geraden selbst liegende Puncte zu Fundamentalpuncten wählt. --- In der That nehme man statt \(A\), \(B\), \(C\) drei andere Fundamentalpuncte \(A_{\prime}\), \(B_{\prime}\), \(C_{\prime}\), die von den ersteren dergestalt abhängen, dass:
\[\begin{aligned}a_{\prime}A_{\prime}&=aA+bB+cC,\\b_{\prime}B_{\prime}&=a'A+b'B+c'C,\\c_{\prime}C_{\prime}&=a''A+b''B+c''C,\end{aligned}\]
so geht der Ausdruck I) über in folgenden:
\[a_{\prime}A_{\prime}+b_{\prime}vB_{\prime}+c_{\prime}v^{2}C_{\prime},\tag*{IV)}\]
oder noch einfacher, wenn man ihn mit \(\frac{c_{\prime}}{b_{\prime}^{2}}\) multiplicirt, und hierauf
\[\frac{c_{\prime}}{b_{\prime}}v=w\text{ und }\frac{a_{\prime}c_{\prime}}{b_{\prime}^{2}}=\alpha\]
setzt:
\[\alpha A_{\prime}+wB_{\prime}+w^{2}C_{\prime}.\tag*{V)}\]

Aber selbst noch diese einzige Constante \(\alpha\) lässt sich durch Einführung einer anderen Veränderlichen und anders gewählte Fundamentalpuncte entfernen. Man setze in dieser Absicht \(w=m+nx\), \NFolio{MB1}{84}wo \(x\) die neue Veränderliche, und \(m\), \(n\) zwei noch zu bestimmende Constanten sind, so wird der Ausdruck:
\[\alpha A_{\prime}+(m+nx)B_{\prime}+(m^{2}+2mnx+n^{2}x^{2})C_{\prime},\]
oder
\[(\alpha+m+m^{2})A_{\prime\prime}+(n+2mn)xB_{\prime\prime}+n^{2}x^{2}C_{\prime},\]
wenn man für \(A_{\prime}\), \(B_{\prime}\) zwei andere Fundamentalpuncte \(A_{\prime\prime}\), \(B_{\prime\prime}\) nimmt, so dass
\[\alpha A_{\prime}+mB_{\prime}+m^{2}C_{\prime}\equiv A_{\prime\prime}\text{ und }nB_{\prime}+2mnC_{\prime}\equiv B_{\prime\prime}.\]

Man bestimme jetzt \(m\) und \(n\) so, dass
\[\alpha+m+m^{2}=n+2mn=n^{2}.\]
Alsdann lässt sich der letztere Ausdruck hiermit dividiren und gewinnt die möglichst einfache Gestalt:
\[A_{\prime\prime}+xB_{\prime\prime}+x^{2}C_{\prime}.\]
Es findet sich aber aus jenen Gleichungen
\[n=\pm\sqrt{\frac{4\alpha-1}{3}},\quad m=\frac{1}{2}\Sic{24}\pm\frac{1}{2}\sqrt{\frac{4\alpha-1}{3}}.\]
Soll demnach diese Umbildung des Ausdrucks möglich sein, so wird erfordert, dass \(\alpha>\frac{1}{4}\).

Ist dagegen \(\alpha<\frac{1}{4}\), so setze man:
\[-\alpha-m-m^{2}=n+2mn=n^{2}.\]
Alsdann wird
\[n=\pm\sqrt{\frac{1-4\alpha}{5}},\quad m=-\frac{1}{2}\pm\frac{1}{2}\sqrt{\frac{1-4\alpha}{5}},\]
und der Ausdruck reducirt sich auf:
\[-A_{\prime\prime}+xB_{\prime\prime}+x^{2}C_{\prime}.\]

Wenn aber endlich \(\alpha=\frac{1}{4}\), so ist keine von beiden Umformungen anwendbar, indem dann \(n^{2}\) und folglich auch die beiden anderen Coefficienten
\[\alpha+m+m^{2}\text{ und }n+2mn\]
null werden.

Wir sehen hieraus, dass der allgemeine Ausdruck für die Linien der zweiten Ordnung immer auf eine dieser drei Formen gebracht werden kann:
\[A+xB+x^{2}C,\tag*{VI)}\]
\[-A+xB+x^{2}C,\tag*{VII)}\]
\[\frac{1}{4}A+xB+x^{2}C,\tag*{VIII)}\]
je nachdem nämlich in V) \(\alpha>\), \(<\), \(=\frac{1}{4}\), folglich in IV) \(4a_{\prime}c_{\prime}>\), \(<\), \(=b_{\prime}^{2}\); d. h. nachdem die zwei Factoren der Coefficientensumme \NFolio{MB1}{85}in IV) \((a_{\prime}+b_{\prime}v+c_{\prime}v^{2})\), folglich auch der Coefficientensumme in I) (weil beide Ausdrücke einerlei Summe haben) entweder unmöglich, oder möglich und ungleich, oder möglich und gleich sind.

\SecKey{1.1-s62}§. 62. Diesen drei verschiedenen Fällen, welche bei der Coefficientensumme im Ausdrucke für eine Linie der zweiten Ordnung stattfinden können, entsprechen nun eben so viel wesentlich verschiedene Formen dieser Curven.

1) Da im Ausdrucke VI) die Coefficientensumme keine möglichen Factoren hat, mithin für keinen möglichen Werth von \(x\) gleich \(0\) werden kann, so kann auch die zugehörige Curve keinen unendlich entfernten Punct haben, sondern muss auf einen endlichen Raum beschränkt sein.

Um die Gestalt dieser Curve und ihre Lage gegen das Fundamentaldreieck noch genauer kennen zu lernen, denke man sich \(x\) von \(-\infty\) durch \(0\) bis \(+\infty\) stetig fortschreitend, nenne \(P\) den die Curve beschreibenden Punct und \(p\), \(q\), \(r\), wie in \Go{or-1.1-s32}{§. 32}, die Coefficienten der Fundamentalpuncte; und es erhellet Folgendes:

Für \(x=-\infty\) verschwinden \(p\) und \(q\) gegen \(r\), und \(P\) fällt mit \(C\) zusammen. Indem hierauf \(x\), als negative Grösse, von \(-\infty\) bis \(0\) abnimmt, sind \(p\) und \(r\) positiv, \(q\) negativ, und absolut \(p+r>q\). \(P\) tritt folglich von \(C\) in das Feld \(\overline{CA}\) und geht darin fort bis \(A\), wo mit \(x\) zugleich \(r\) und \(q\) verschwinden. Wird sodann \(x\) positiv, und nimmt zu bis \(+\infty\), so sind \(p\), \(q\), \(r\) immer positiv, und \(P\) geht in dem Felde \(\overline{ABC}\) von \(A\) bis \(C\) zurück. --- Zugleich ist klar, dass, da \(P\) beim Durchgange durch \(A\) und \(C\) auf einerlei Seite der Fundamentallinien \(AB\) sowohl als \(BC\) bleibt, die Curve diese Linien in \(A\) und \(C\) berühren wird. Siehe \Go{or-fig-MB1_085.7}{Fig. 7}.

\Figs{\OneFig{MB1_085.7}{7}}
2) Im Ausdrucke VII) ist die Coefficientensumme in zwei mögliche Factoren zerlegbar, nämlich
\[-1+x+x^{2}=(x+k)(x-l),\]
wo \(k=\frac{1}{2}(\sqrt{5}+1)\), \(l=\frac{1}{2}(\sqrt{5}-1)\). Sie wird daher, indem \(x\) von \(-\infty\) zu \(+\infty\) fortgeht, zu zweien Malen gleich \(0\), für \(x=-k\) und gleich \(l\). Die Curve selbst hat folglich zwei unendlich entfernte Puncte:
\[-A-kB+k^{2}C\text{ und }-A+lB+l^{2}C;\]
d. h. sie erstreckt sich nach zwei, durch diese Ausdrücke bestimmten Richtungen in das Unendliche.

\NFolio{MB1}{86}Um auch hier den Gang der Curve näher zu erforschen, so bemerke man zuvor, dass die Coefficientensumme positiv ist von \(x=-\infty\) bis \(-k\), wo daher \(r>p+q\), und von \(l\) bis \(\infty\), wo \(q+r>p\); negativ von \(x=-k\) bis \(0\), wo \(p+q>r\), und von \(0\) bis \(l\), wo \(p>q+r\). --- Ich brauche wohl kaum zu erinnern, dass diese Formeln zwischen \(p\), \(q\), \(r\) in demselben absoluten Sinne, wie die Formeln II) und III) in \Go{or-1.1-s32}{§. 32} zu nehmen sind.~---

Von \(x=-\infty\) bis \(-k\) geht demnach der Punct \(P\) von \(C\) durch \(\overline{C}\) in das Unendliche fort. --- Er erscheint hierauf wieder nach entgegengesetzter Richtung in \(\overline{AB}\), wo er, von \(x=-k\) bis \(0\), bis \(A\) sich bewegt. --- Von \(x=0\) bis \(l\) tritt er von \(A\) in \(\overline{A}\), berührt dabei \(AB\), und verliert sich in \(\overline{A}\) zum zweiten Male in dem Unendlichen. --- Aus diesem kehrt er zurück im Felde \(\overline{BC}\), und gelangt darin, von \(x=l\) bis \(\infty\), bis zum Puncte \(C\), von welchem er ausgegangen war, und wo er zugleich die Fundamentallinie \(BC\) berührt. --- Siehe \Go{or-fig-MB1_086.8}{Fig. 8}.

\Figs{\OneFig{MB1_086.8}{8}}
\Sic{25} Im Ausdrucke VIII) ist die Summe der Coefficienten \(=(\frac{1}{2}+x)^{2}\), und wird daher nur einmal gleich \(0\), für \(x=-\frac{1}{2}\). Die zugehörige Curve wird sich mithin bloss nach der einen, durch den Ausdruck
\[\frac{1}{4}A-\frac{1}{2}B+\frac{1}{4}C\equiv A-2B+C\]
bestimmten Richtung in das Unendliche erstrecken.

In der That geht sie, von \(x=-\infty\) bis \(-\frac{1}{2}\), von \(C\) durch \(\overline{CA}\) in das Unendliche, kehrt aber, von \(x=-\frac{1}{2}\) bis \(0\), in demselben Felde wieder zurück, geht, \(AB\) berührend, durch \(A\) in \(\overline{ABC}\) und darin, von \(x=0\) bis \(\infty\), bis \(C\), \(BC\) berührend, zurück. --- Siehe \Go{or-fig-MB1_086.9}{Fig. 9}.

\SecKey{1.1-s63}§. 63. Es springt in die Augen, dass die drei jetzt betrachteten Curven keine anderen, als die Ellipse, Hyperbel und Parabel sind, dass folglich der Ausdruck I) immer einem Kegelschnitte oder einer Linie der zweiten Ordnung, im gewöhnlichen Sinne genommen, angehört. Der strenge Beweis dafür wird weiter unten (\Go{or-1.1-s130}{§. 130}, 1) folgen. Gegenwärtig noch einige allgemeine Bemerkungen über die Lage dieser Curven gegen das Fundamentaldreieck.

\Figs{\OneFig{MB1_086.9}{9}}
1) Jeder Coefficient im Ausdrucke für eine solche Curve ist im Allgemeinen ein Trinomium, und lässt sich daher entweder in zwei \NFolio{MB1}{87}mögliche Factoren zerlegen, oder nicht. Sei nun z. B. der Coefficient von \(A\)
\[a+a'v+a''v^{2}=a''(v-\alpha)(v-\alpha'),\]
also zerlegbar, wenn \(\alpha\) und \(\alpha'\) mögliche Grössen bedeuten: so wird für \(v=\alpha\) sowohl, als für \(v=\alpha'\) der Coefficient von \(A\) gleich \(0\), und der Ausdruck reducirt sich auf die beiden anderen Fundamentalpuncte \(B\) und \(C\), also auf Ausdrücke von Puncten in der Fundamentallinie \(BC\), d. h. die Curve wird für \(v=\alpha\) und \(v=\alpha'\) diese Fundamentallinie schneiden. Ist dagegen der Coefficient von \(A\) nicht zerlegbar, so reducirt sich der Ausdruck für keinen Werth von \(v\) auf \(B\) und \(C\) allein, und die Curve schneidet \(BC\) nicht. --- Wenden wir das Gesagte eben so auf die Coefficienten von \(B\) und \(C\) an, so folgt, dass jede der drei Fundamentallinien von der Curve entweder in zwei Puncten oder in keinem geschnitten wird.

2) Sind die zwei Factoren eines Coefficienten nicht nur möglich, sondern auch gleich, so fallen die zwei Schneidungspuncte in einen zusammen, d. h. die Curve berührt die Fundamentallinie, welche durch die beiden anderen Fundamentalpuncte geht. Wenn also z. B. der Coefficient von \(A=a''(v-\alpha)^{2}\) ist, so wird, für \(v=\alpha\), \(BC\) eine Tangente der Curve sein.

3) Sind die Coefficienten zweier Fundamentalpuncte in mögliche Factoren auflösbar, und haben sie dabei einen Factor gemeinschaftlich, so werden durch Nullsetzung dieses Factors beide Coefficienten zugleich gleich \(0\), und der Ausdruck reducirt sich allein auf den dritten Fundamentalpunct, so dass dieser ein Punct der Curve ist.

\SecKey{1.1-s64}§. 64. Aus diesen Sätzen fliesst leicht die allgemeine Gültigkeit folgender Ausdrücke für einige besonders merkwürdige Verbindungen unserer Curven mit dem Fundamentaldreieck.

1) Eine Linie der zweiten Ordnung, welche durch die drei Fundamentalpuncte geht, hat den Ausdruck:
\[a(v-\beta)(v-\gamma)A+b(v-\gamma)(v-\alpha)B+c(v-\alpha)(v-\beta)C.\]
Durch \(A\) geht die Curve für \(v=\alpha\), durch \(B\) für \(v=\beta\), und durch \(C\) für \(v=\gamma\).

2) Der Ausdruck einer Linie der zweiten Ordnung, welche die drei Fundamentalseiten berührt, ist:
\[a(v-\alpha)^{2}A+b(v-\beta)^{2}B+c(v-\gamma)^{2}C.\]
Die drei Berührungspuncte finden sich, indem man nach und nach \(v=\alpha\), \(\beta\), \(\gamma\) setzt, und sind daher mit der Seite \(BC\):
\[b(\alpha-\beta)^{2}B+c(\alpha-\gamma)^{2}C,\] \NFolio{MB1}{88}mit der Seite \(CA\):
\[c(\beta-\gamma)^{2}C+a(\beta-\alpha)^{2}A,\]
mit der Seite \(AB\):
\[a(\gamma-\alpha)^{2}A+b(\gamma-\beta)^{2}B.\]

Man wird leicht wahrnehmen, dass diese drei Puncte zugleich diejenigen sind, in denen die drei Geraden von den Spitzen \(A\), \(B\), \(C\) nach dem Puncte
\[\frac{a}{(\beta-\gamma)^{2}}A+\frac{b}{(\gamma-\alpha)^{2}}B+\frac{c}{(\alpha-\beta)^{2}}C\]
gezogen die gegenüberstehenden Seiten \(BC\), \(CA\), \(AB\) treffen. Man erhält somit den bekannten schönen Satz:

\emph{Wird um eine Linie der zweiten Ordnung ein Dreieck beschrieben, so schneiden sich die drei Geraden, welche die Spitzen des Dreiecks mit den gegenüberliegenden Berührungspuncten verbinden, in einem Puncte.}

3) Für eine Linie der zweiten Ordnung, welche durch die zwei Fundamentalpuncte \(A\) und \(C\) geht und daselbst die Fundamentalseiten \(AB\) und \(CB\) berührt, ist der Ausdruck:
\[a(v-\alpha)^{2}A+b(v-\alpha)(v-\gamma)B+c(v-\gamma)^{2}C.\]

Denn für \(v=\gamma\) und \(v=\alpha\) reducirt sich der Ausdruck auf \(A\) und \(C\), so dass \(A\) und \(C\) Puncte der Curve sind. In diesen berührt sie aber zugleich die Fundamentalseiten \(AB\) und \(CB\), weil die Coefficienten von \(C\) und \(A\) Quadrate sind.

Jeder dieser drei Ausdrücke kann durch Einführung einer anderen Veränderlichen auf einfachere Formen gebracht werden. Die Vereinfachung der beiden ersteren wird in der Folge gezeigt werden. Um den dritten einfacher darzustellen, darf man ihn nur mit \((v-\alpha)^{2}\) dividiren, \(\frac{v-\gamma}{v-\alpha}\) zur neuen Veränderlichen nehmen, und man gewahrt bald, dass er sich dadurch auf die Form IV) reducirt.

\SecKey{1.1-s65}§. 65. Der Ausdruck IV) bietet uns ein sehr leichtes Mittel zur Construction dieser Curven dar.

Man setze
\[aA+bvB+cv^{2}C\equiv P,\]
wo also \(P\) einen beliebigen Punct der Curve vorstellt. Man setze ferner:
\[\begin{aligned}bB+cC&=gG\text{ und }&bB+cvC&=xX\\aA+bB&=hH&aA+cvC&=yY\\&&aA+bvB&=zZ.\end{aligned}\]

\NFolio{MB1}{89}Aus diesen Gleichungen folgt:
\[\begin{gathered}P\equiv aA+vxX=cv^{2}C+zZ\\aA+xX=bB+yY=hH+cvC\\bvB+yY=cvC+zZ=aA+gvG.\end{gathered}\]

Mithin ist \(X\) (\Go{or-fig-MB1_089.10}{Fig. 10}) der Durchschnitt von \(BC\) mit \(AP\), \(Z\) von \(AB\) mit \(CP\); die drei Geraden \(AX\), \(BY\), \(CH\) schneiden sich in einem Puncte
\[\equiv aA+xX=\text{etc.},\]
welcher \(R\) heisse; und eben so \(AG\), \(BY\), \(CZ\) in einem Puncte
\[\equiv bvB+yY=\text{etc.},\]
welcher \(Q\) heisse, d. i. der Durchschnitt von \(AX\) und \(CH\), und der Durchschnitt von \(AG\) und \(CZ\) liegen mit \(B\) in einer Geraden. --- Hieraus ergiebt sich folgende Construction:

Man bestimme in \(BC\) und \(AB\) die Puncte
\[G\equiv bB+cC\text{ und }H\equiv aA+bB,\]
und ziehe die Geraden \(AG\) und \(CH\). Man lege hierauf durch \(C\) nach beliebiger Richtung eine Gerade \(CZ\), welche \(AG\) in \(Q\) schneide, ziehe \(BQ\), welche \(CH\) in \(R\) schneide, und ziehe \(AR\), welche \(CZ\) in \(P\) schneide; so ist \(P\) ein Punct der Curve. Dies lässt sich auch folgenderweise, als Theorem, darstellen.

\Figs{\OneFig{MB1_089.10}{10}}
\emph{Wenn um drei feste Puncte \(A\), \(B\), \(C\), die nicht in einer Geraden liegen, sich drei Gerade \(AX\), \(BY\), \(CZ\) bewegen, dergestalt, dass der Durchschnitt \(R\) der ersten mit der zweiten eine durch den dritten Punct gehende Gerade \(CH\), und der Durchschnitt \(Q\) der zweiten mit der dritten eine durch den ersten Punct gehende Gerade \(AG\) beschreibt, so beschreibt der Durchschnitt \(P\) der ersten mit der dritten einen Kegelschnitt, welcher durch den ersten und dritten Punct geht, und daselbst die von diesen Puncten nach dem zweiten Puncte gezogenen Geraden \(AB\) und \(BC\) berührt} (\Go{or-1.1-s64}{§. 64}, 3).

\Sp{Anmerkung}. Der Durchschnitt \(P\) bewegt sich auch dann noch in einem Kegelschnitte, wenn die von den Durchschnitten \(R\) und \(Q\) beschriebenen Geraden nicht durch \(C\) und \(A\) gehen, sondern irgend eine andere Lage haben. Unter dieser allgemeineren Form haben den Satz die Geometer \Sp{Maclaurin} und \Sp{Braikenridge}, wie es scheint, jeder für sich, entdeckt. In des letzteren \emph{Exercitatio geometr. de descriptione linear. curv.} ist er die \emph{Prop. I.} \Sp{Robert Simson} berichtet in der Vorrede zu seinen \emph{Sect. con.}, diesen Satz \NFolio{MB1}{90}vorlängst von \Sp{Maclaurin} mitgetheilt erhalten zu haben, und drückt ihn in der Sprache der älteren Geometrie so aus: \emph{Si a tribus punctis datis, quae non sunt in recta linea, ducantur tres rectae lineae, et ipsarum intersectiones duae tangant rectas positione datas; tanget reliqua intersectio scctionem\Sic{26} conicam positione datam.}

\ShortRule
\SecKey{1.1-s66}§. 66. Wie Linien in Ebenen nach den ihnen zugehörigen Ausdrücken in Ordnungen eingetheilt werden können, geht schon aus der zu Anfange dieses Capitels gegebenen Erklärung für die Linien der zweiten Ordnung hinlänglich hervor. Angenommen, dass jeder der drei Coefficienten eine ganze rationale Function der Veränderlichen ist, dass die Coefficienten nicht einen ihnen allen gemeinschaftlichen Factor haben, und dass die höchste im Ausdrucke vorkommende Potenz der Veränderlichen durch Einführung einer anderen Veränderlichen auf keinen niedrigeren Grad gebracht werden kann: so werde eine Linie \Sp{der \(n\)ten Ordnung} beigezählt, wenn die im Ausdrucke vorkommende Veränderliche bis auf den \(n\)ten Grad steigt. Hiernach ist also der allgemeine Ausdruck für eine Gerade in \Go{or-1.1-s38}{§. 38} zugleich der allgemeine für die Linien der ersten Ordnung. Der Ausdruck I) in \Go{or-1.1-s59}{§. 59} war der allgemeine für die Linien der zweiten Ordnung. Bei den Linien der dritten Ordnung wird die allgemeine Form der Coefficienten:
\[a+a'v+a''v^{2}+a'''v^{3}\]
sein, u. s. w.

\SecKey{1.1-s67}§. 67. Der Vortheil, welchen die gewöhnliche Eintheilung der Linien in Ordnungen, nach den ihnen zukommenden Gleichungen zwischen Abscissen und Ordinaten, gewährt, dass nämlich die Ordnung einer Linie von den Aenderungen der Axen des Coordinatensystems ganz unabhängig ist, derselbe Vortheil findet auch hier statt, indem bei jedweder Veränderung der Fundamentalpuncte die Ordnung der Linie doch immer dieselbe bleibt. Denn um eine Linie, welche in Beziehung auf die Fundamentalpuncte \(A\), \(B\), \(C\) gegeben ist, auf beliebige andere Fundamentalpuncte \(A_{\prime}\), \(B_{\prime}\), \(C_{\prime}\) bezogen darzustellen, hat man nur in dem Ausdrucke der Linie für \(A\), \(B\), \(C\) Ausdrücke von der Form
\[a_{\prime}A_{\prime}+b_{\prime}B_{\prime}+c_{\prime}C_{\prime}\]
zu substituiren, wo \(a_{\prime}\), \(b_{\prime}\), \(c_{\prime}\) beständige Grössen sind. Vergl. \Go{or-1.1-s35}{§. 35}.

\SecKey{1.1-s68}§. 68. In dem Ausdrucke einer Linie von der \(n\)ten Ordnung lässt sich jeder der drei Coefficienten, z. B. der Coefficient von \(C\), \NFolio{MB1}{91}in höchstens \(n\) verschiedene lineäre und reelle Factoren auflösen, kann also für höchstens \(n\) verschiedene Werthe der Veränderlichen null werden. Für diese \(n\) Werthe der Veränderlichen reducirt sich der Ausdruck auf die beiden anderen Fundamentalpuncte \(A\) und \(B\) allein, d. i. auf Puncte der Curve in der Fundamentallinie \(AB\). Eine Linie der \(n\)ten Ordnung kann mithin keine der Fundamentallinien in mehr als höchstens \(n\) Puncten schneiden. Da nun durch Veränderung der Fundamentalpuncte jede andere in der Ebene der Curve liegende Gerade zu einer Fundamentallinie gemacht werden kann, durch Veränderuug\Sic{27} der Fundamentalpuncte aber die Ordnung der Curve nicht geändert wird, so folgt, dass die Zahl der Puncte, in denen eine Curve von einer Geraden geschnitten wird, nicht grösser sein kann, als die Zahl der Ordnung, zu welcher die Curve gehört.

\SecKey{1.1-s69}§. 69. Die Anzahl der Constanten, welche in einem Coefficienten des allgemeinen Ausdrucks einer Linie von der \(1\)sten, \(2\)ten, \(3\)ten, \(\ldots\), \(n\)ten Ordnung vorkommen, ist \(=2\), \(3\), \(4\), \(\ldots\), \(n+1\); und daher die Anzahl der Constanten in allen drei Coefficienten \(=6\), \(9\), \(12\), \(\ldots\), \(3n+3\). So lange man diese \(3n+3\) Constanten in dem allgemeinen Ausdrucke einer Linie der \(n\)ten Ordnung unbestimmt lässt, bleibt auch die Linie hinsichtlich ihrer Gestalt, Grösse und Lage gegen das Fundamentaldreieck unbestimmt. Ohne aber diese Unbestimmtheit in etwas zu mindern, kann man immer durch Einführung einer neuen Veränderlichen die Zahl der unbestimmten Constanten um \(4\) geringer machen. --- So wurden die \(6\) Constanten in dem allgemeinen Ausdrucke für die gerade Linie (\Go{or-1.1-s38}{§. 38}) auf \(2\) (\Go{or-1.1-s40}{§. 40}), und die \(9\) Constanten bei den Linien der zweiten Ordnung (\Go{or-1.1-s59}{§. 59}) auf \(5\) herabgebracht (\Go{or-1.1-s60}{§. 60}). --- Um jetzt die Allgemeinheit dieses Satzes darzuthun, substituire man in dem allgemeinen Ausdrucke von der \(n\)ten Ordnung
\[(a+a'v+\ldots+a^{(n)}v^{n})A+(b+\ldots+b^{(n)}v^{n})B+(c+\ldots+c^{(n)}v^{n})C,\]
\(\frac{\zeta x+\eta}{x+\vartheta}\) für \(v\), wo \(x\) die neue Veränderliche, und \(\zeta\), \(\eta\), \(\vartheta\) noch zu bestimmende Constanten sind, multiplicire den Ausdruck, um ihn von den Brüchen zu befreien, mit \((x+\vartheta)^{n}\), und ordne hierauf die drei Coefficienten nach den Potenzen von \(x\). Man wird somit einen Ausdruck von derselben Form wie vorhin erhalten:
\[(\alpha+\alpha'x+\ldots+\alpha^{(n)}x^{n})A+(\beta+\ldots+\beta^{(n)}x^{n})B+(\gamma+\ldots+\gamma^{(n)}x\Sic{28})C,\]
in welchem die \(3n+3\) Constanten \(\alpha\), \(\alpha'\), \(\ldots\), \(\alpha^{(n)}\), \(\beta\), \(\ldots\), \(\beta^{(n)}\), \(\gamma\), \(\ldots\), \(\gamma^{(n)}\) bekannte Functionen der \(3n+3\) vorigen \(a\), \(a'\), \(\ldots\), \(c^{(n)}\) und der \NFolio{MB1}{92}drei neuen \(\zeta\), \(\eta\), \(\vartheta\) sind. Man dividire nun den solchergestalt umgeänderten Ausdruck durch eine seiner Constanten, z. B. durch \(\alpha\), so kommt an die Stelle von \(\alpha\) die Einheit, die \(3n+2\) übrigen werden die vorigen durch \(\alpha\) dividirt, und man kann jetzt die drei von der Gestalt und Lage der Curve ganz unabhängigen Grössen \(\zeta\), \(\eta\), \(\vartheta\) so bestimmen, dass eben so viel der \(3n+2\) übrigen Constanten bestimmte numerische Werthe erhalten, folglich nur \(3n-1\) unbestimmte Constanten noch übrig bleiben; --- nicht noch weniger, weil in der für die Veränderliche \(v\) gemachten Substitution \(\frac{\zeta x+\eta}{x+\vartheta}\) nicht mehr als drei willkürliche Constanten eine Stelle finden können.

\SecKey{1.1-s70}§. 70. Hiermit lässt sich zugleich die Frage beantworten: Wieviel nach Belieben genommener Puncte gegeben sein müssen, damit eine durch sie beschriebene Linie der \(n\)ten Ordnung vollkommen bestimmt sei. Soll nämlich der Punct
\[fA+gB+hC\]
in der Linie
\[(\alpha+\alpha'x+\ldots)A+(\beta+\beta'x+\ldots)B+(\gamma+\gamma'x+\ldots)C\]
liegen, so hat man nach \Go{or-1.1-s24}{§. 24}, \emph{a} die zwei Gleichungen:
\[\frac{\alpha+\alpha'x+\ldots}{f}=\frac{\beta+\beta'x+\ldots}{g}=\frac{\gamma+\gamma'x+\ldots}{h},\]
aus denen, nach Elimination von \(x\), die dazu nöthige Relation zwischen den Constanten im Ausdrucke der Linie und den Coefficienten im Ausdrucke des Punctes hervorgeht. Eben so ergiebt sich für jeden neuen Punct, durch den die Linie gehen soll, eine neue Relation dieser Art. Da nun im allgemeinen Ausdrucke einer Linie der \(n\)ten Ordnung die Anzahl der Constanten immer auf \(3n-1\) gebracht werden kann, zur Bestimmung von \(3n-1\) Grössen aber eben so viel Gleichungen zwischen diesen Grössen erforderlich sind, so folgt, dass durch \(3n-1\) willkührlich genommene Puncte im Allgemeinen immer eine und nicht mehr als eine Linie der \(n\)ten Ordnung beschrieben werden kann.

Eine Linie der ersten Ordnung ist demnach durch \(2\) Puncte, der zweiten durch \(5\), der dritten durch \(8\), der vierten durch \(11\), u. s. w. vollkommen bestimmt.

Nur also bei der ersten und zweiten Ordnung stimmt in dieser Hinsicht die neue Eintheilung der Linien in Ordnungen mit der bisher bekannten Eintheilung überein. Denn bei letzterer ist eine Linie der dritten Ordnung erst durch \(9\) Puncte, eine Linie der \NFolio{MB1}{93}vierten Ordnung erst durch \(14\) Puncte, und überhaupt eine Linie der \(n\)ten Ordnung durch \(\frac{1}{2}n(n+3)\) Puncte bestimmt, also durch
\[\frac{1}{2}n(n+3)-(3n-1)=\frac{1}{2}(n-1)(n-2)\]
Puncte mehr, als bei der neuen Eintheilung, ein Unterschied, der nur für \(n=1\) und \(n=2\) verschwindet. Der Grund dieses Unterschieds liegt darin, dass, wie wir in der Folge sehen werden, zwar jedem Ausdrucke von der dritten oder einer höheren Ordnung eine Gleichung von der ebensovielten Ordnung entspricht, aber nicht umgekehrt jede Gleichung von einer höheren Ordnung, als der zweiten, in einen Ausdruck mit rationalen Coefficienten umgewandelt werden kann.

\SecKey{1.1-s71}§. 71. Die Art und Weise, nach welcher wir (\Go{or-1.1-s61}{§. 61}) den allgemeinen Ausdruck für eine Linie der zweiten Ordnung bloss durch Einführung anderer Fundamentalpuncte auf eine sehr einfache Form zurückbrachten, lässt sich auch bei Ausdrücken für Linien höherer Ordnungen anwenden, nur dass dann die Zahl der festen Puncte, auf welche der bewegliche, die Curve beschreibende Punct bezogen wird, bei jeder höheren Ordnung um eins sich vermehrt. Verfährt man nämlich, wie dort, auch bei den höheren Potenzen von \(v\) und setzt:
\[\begin{aligned}a'''A+b'''B+c'''C&=d_{\prime}D_{\prime},\\a''''A+b''''B+c''''C&=e_{\prime}E_{\prime},\end{aligned}\]
u. s. w., so wird der allgemeine Ausdruck einer Linie der dritten Ordnung:
\[a_{\prime}A_{\prime}+b_{\prime}vB_{\prime}+c_{\prime}v^{2}C_{\prime}+d_{\prime}v^{3}D_{\prime};\]
der vierten Ordnung:
\[a_{\prime}A_{\prime}+b_{\prime}vB_{\prime}+c_{\prime}v^{2}C_{\prime}+d_{\prime}v^{3}D_{\prime}+e_{\prime}v^{4}E_{\prime};\]
u. s. w.

Diese höchst einfachen Ausdrücke sind insbesondere von Nutzen, um durch Fortsetzung des Verfahrens, nach welchem in \Go{or-1.1-s65}{§. 65} die Linien der zweiten Ordnung construirt wurden, Linien jeder höheren Ordnung zu beschreiben. --- Seien \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) (\Go{or-fig-MB1_094.11}{Fig. 11}) die in dem zu construirenden Ausdrucke
\[aA+bvB+cv^{2}C+dv^{3}D+ev^{4}E+\ldots\]
enthaltenen Puncte. Man ziehe die Geraden \(AB\), \(BC\), \(CD\), \(DE\), \(\ldots\), und nehme darin die Puncte:
\[aA+bB,\quad bB+cC,\quad cC+dD,\quad dD+eE,\]
u. s. w.

\NFolio{MB1}{94}Sei ferner \(B'\) ein beliebiger Punct der Geraden \(AB\), den man
\[\equiv aA+bvB\]
setze, so lässt sich hieraus nach \Go{or-1.1-s65}{§. 65} in \(BC\) der Punct
\[C'\equiv bB+cvC\]
bestimmen. --- Es war nämlich in \Go{or-fig-MB1_089.10}{Fig. 10}:
\[H\equiv aA+bB,\quad G\equiv bB+cC\]
und aus der Geraden \(CZ\), welche \(AB\) in
\[Z\equiv aA+bvB\]
traf, wurde durch blosses Ziehen gerader Linien die Gerade \(AX\) gefunden, welche der \(BC\) im Puncte
\[X\equiv bB+cvC\]
begegnete. --- Auf eben die Art lässt sich nun mittelst dieses Punctes, welcher in \Go{or-fig-MB1_094.11}{Fig. 11} \(C'\) heisst, und mit Hülfe der Puncte \(bB+cC\) und \(cC+dD\), in \(CD\) der Punct
\[D'\equiv cC+dvD\]
finden; und so kann man weiter zu den Puncten
\[E'\equiv dD+evE,\quad F',\ldots\]
fortgehen.

\Figs{\OneFig{MB1_094.11}{11}}
Hiernach ist nun:
\[aA+bvB+cv^{2}C=(a+bv)B'+cv^{2}C=aA+v(b+cv)C',\]
folglich \(\equiv\) dem Durchschnitt der Geraden \(B'C\) und \(AC'\), welcher \(C''\) heisse;
\[\begin{gathered}aA+bvB+cv^{2}C+dv^{3}D\\=(a+bv+cv^{2})C''+dv^{3}D=(a+bv)B'+v^{2}(c+dv)D',\end{gathered}\]
folglich \(\equiv\) dem Durchschnitt der Geraden \(C''D\) und \(B'D'\), welcher \(D''\) heisse. Eben so erhält man ferner
\[aA+bvB+cv^{2}C+dv^{3}D+ev^{4}E\]
als den Durchschnitt \(E''\) der Geraden \(D''E\) und \(C''E'\);
\[aA+bvB+\ldots+fv^{5}F\]
als den Durchschnitt \(F''\) der Geraden \(E''F\) und \(D''F'\); u. s. w.

Nachdem also die Puncte \(A\), \(B\), \(C\), \(\ldots\), \(aA+bB\), \(bB+cC\), \(\ldots\) bestimmt, und somit die in den Ausdrücken vorkommenden Constanten construirt sind, kann man für alle Puncte \(B'\) der Geraden \NFolio{MB1}{95}\(aA+bvB\), und mithin für alle Werthe der Veränderlichen \(v\) die entsprechenden Puncte \(C''\), \(D''\), \(\ldots\) in den Linien höherer Ordnungen
\[aA+\ldots+cv^{2}C,\quad aA+\ldots+dv^{3}D,\ldots\]
\Sp{durch blosses Ziehen gerader Linien} finden.

\ShortRule
\Head{\HeadMark{1.1-h442}{Sechstes Capitel. Von der Berührung, den merkwürdigen Puncten und unendlichen Aesten krummer Linien in Ebenen}Sechstes Capitel.\NL Von der Berührung, den merkwürdigen Puncten und unendlichen Aesten krummer Linien in Ebenen.}
\SecKey{1.1-s72}§. 72. Alle in diesem Capitel enthaltenen Untersuchungen haben die Lösung folgender Aufgabe zum Zweck:

Für einen gegebenen Punct einer gegebenen Curve eine andere einfachere Curve oder gerade Linie zu finden, welche der ersteren bei dem gegebenen Puncte so nahe als möglich kommt, um somit aus der Beschaffenheit der einfacheren Curve an jener Stelle und ihrer Lage gegen die gegebene Curve, die Beschaffenheit der gegebenen daselbst kennen zu lernen.

Je wichtiger diese Untersuchungen in der Theorie der Curven sind, um so weniger dürfte es überflüssig sein, zu zeigen, wie auch hierbei der neue Calcul in Anwendung gebracht werden kann.

\SecKey{1.1-s73}§. 73. Sei demnach
\[pA+qB+rC\]
der gegebene Ausdruck einer Linie in einer Ebene, also \(p\), \(q\), \(r\) gegebene Functionen einer Veränderlichen \(v\). Für denjenigen Punct der Linie, bei welchem ihr Gang untersucht werden soll, habe \(v\) den bestimmten Werth \(v'\). Demzufolge substituire man für \(v\), \(v'+x\), so dass \(x\) die Veränderliche abgiebt, und es wird:
\[\begin{aligned}p&=p'+\frac{dp'}{dv'}x+\frac{d^{2}p'}{2dv'^{2}}x^{2}+\ldots\\q&=q'+\frac{dq'}{dv'}x+\frac{d^{2}q'}{2dv'^{2}}x^{2}+\ldots\\r&=r'+\frac{dr'}{dv'}x+\frac{d^{2}r'}{2dv'^{2}}x^{2}+\ldots\end{aligned}\] \NFolio{MB1}{96}wo \(p'\), \(q'\), \(r'\) dieselben Functionen von \(v'\) bezeichnen, welche \(p\), \(q\), \(r\) von \(v\) sind.

Nachdem man nun für \(p\), \(q\), \(r\) diese Reihen in dem Ausdrucke substituirt hat, ordne man ihn nach den Potenzen von \(x\), und setze sodann:
\[\begin{gathered}p'A+q'B+r'C=\mathfrak{a}\mathfrak{A}\\\frac{dp'}{dv'}A+\frac{dq'}{dv'}B+\frac{dr'}{dv'}C=\mathfrak{b}\mathfrak{B}\\\frac{d^{2}p'}{2dv'^{2}}A+\frac{d^{2}q'}{2dv'^{2}}B+\frac{d^{2}r'}{2dv'^{2}}C=\mathfrak{c}\mathfrak{C}\end{gathered}\]
u. s. w., wo also
\[\mathfrak{a}=p'+q'+r',\quad\mathfrak{b}=\frac{d\mathfrak{a}}{dv'},\quad\mathfrak{c}=\frac{d^{2}\mathfrak{a}}{2dv'^{2}},\ldots\]
Hierdurch erhält der Ausdruck die Form einer Reihe:
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x^{2}\mathfrak{C}+\mathfrak{d}x^{3}\mathfrak{D}+\ldots,\tag{\(N\)}\]
welche aus \(n+1\) Gliedern bestehen wird, wenn die Linie zur \(n\)ten Ordnung gehört.

Das erste Glied, \(\mathfrak{a}\mathfrak{A}\equiv\mathfrak{A}\), ist nichts anderes, als der in Betrachtung genommene Punct der Curve selbst, indem für diesen \(v=v'\) und mithin \(x=0\) ist. Je kleiner man \(x\) nimmt, desto näher wird folglich der durch die Reihe ausgedrückte Punct dem Puncte \(\mathfrak{A}\) liegen. Desto geringer wird aber zugleich der Einfluss der mit höheren Potenzen von \(x\) behafteten Glieder auf die Bestimmung eines solchen Punctes sein, so dass mit Weglassung dieser Glieder man Ausdrücke für andere einfachere Linien erhält, welche bei \(\mathfrak{A}\) der Curve \((N)\) möglichst nahe kommen werden.

\SecKey{1.1-s74}§. 74. Man bilde hiernach durch Zusammennahme der zwei, drei, vier, etc. ersten Glieder der Reihe die Ausdrücke:
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}\tag*{I)}\]
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x^{2}\mathfrak{C},\tag*{II)}\]
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x^{2}\mathfrak{C}+\mathfrak{d}x^{3}\mathfrak{D},\tag*{III)}\]
u. s. w., wo die vorgesetzten Zahlen zugleich die Ordnungen der dadurch ausgedrückten Linien bezeichnen.

Seien nun für einen unendlich kleinen Werth von \(x\), welcher \(i\) heisse, die demselben in den Linien I), II), III), \(\ldots\) entsprechenden Puncte \(\mathfrak{B}'\), \(\mathfrak{C}'\), \(\mathfrak{D}'\), \(\ldots\) (\Go{or-fig-MB1_097.12}{Fig. 12}), also:
\[\begin{aligned}\mathfrak{B}'&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B},\\\mathfrak{C}'&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B}+\mathfrak{c}i^{2}\mathfrak{C},\\\mathfrak{D}'&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B}+\mathfrak{c}i^{2}\mathfrak{C}+\mathfrak{d}i^{3}\mathfrak{D},\text{ u. s. w.}\end{aligned}\] \NFolio{MB1}{97}Hieraus folgt:
\[\begin{aligned}\mathfrak{C}'&\equiv(\mathfrak{a}+\mathfrak{b}i)\mathfrak{B}'+\mathfrak{c}i^{2}\mathfrak{C},\\\mathfrak{D}'&\equiv(\mathfrak{a}+\mathfrak{b}i+\mathfrak{c}i^{2})\mathfrak{C}'+\mathfrak{d}i^{3}\mathfrak{D},\end{aligned}\]
u. s. w., oder kürzer, weil es immer nur auf das gegenseitige Verhältniss der Coefficienten ankommt, und \(i\) unendlich klein ist:
\[\mathfrak{B}'\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B},\quad\mathfrak{C}'\equiv\mathfrak{a}\mathfrak{B}'+\mathfrak{c}i^{2}\mathfrak{C},\quad\mathfrak{D}'\equiv\mathfrak{a}\mathfrak{C}'+\mathfrak{d}i^{3}\mathfrak{D},\ldots\]
Eben so findet sich, wenn für \(v\Sic{29}=-i\) die in den Linien I), II), III), \(\ldots\) zugehörigen Puncte mit \(\mathfrak{B}_{\prime}\), \(\mathfrak{C}_{\prime}\), \(\mathfrak{D}_{\prime}\), \(\ldots\) bezeichnet werden:
\[\mathfrak{B}_{\prime}\equiv\mathfrak{a}\mathfrak{A}-\mathfrak{b}i\mathfrak{B},\quad\mathfrak{C}_{\prime}\equiv\mathfrak{a}\mathfrak{B}_{\prime}+\mathfrak{c}i^{2}\mathfrak{C},\quad\mathfrak{D}_{\prime}\equiv\mathfrak{a}\mathfrak{C}_{\prime}-\mathfrak{d}i^{3}\mathfrak{D},\ldots\]
Wie sich durch Auflösung dieser Formeln in Proportionen ergiebt (\Go{or-1.1-s21}{§. 21}), liegen folglich

\Figs{\OneFig{MB1_097.12}{12}}
1) \(\mathfrak{B}'\) und \(\mathfrak{B}_{\prime}\) in der Geraden \(\mathfrak{A}\mathfrak{B}\) dem \(\mathfrak{A}\) unendlich nahe, aber auf entgegengesetzten Seiten dieses Punctes;

2) \(\mathfrak{C}'\) und \(\mathfrak{C}_{\prime}\) in den Geraden \(\mathfrak{B}'\mathfrak{C}\) und \(\mathfrak{B}_{\prime}\mathfrak{C}\) von \(\mathfrak{B}'\) und \(\mathfrak{B}_{\prime}\) um ein Unendlichkleines der zweiten Ordnung entfernt, und zwar zugleich nach \(\mathfrak{C}\) hin oder von \(\mathfrak{C}\) abwärts, also immer auf einerlei Seite der Linie \(\mathfrak{B}_{\prime}\mathfrak{A}\mathfrak{B}'\) oder I);

3) \(\mathfrak{D}'\) und \(\mathfrak{D}_{\prime}\) in den Geraden \(\mathfrak{C}'\mathfrak{D}\) und \(\mathfrak{C}_{\prime}\mathfrak{D}\), von \(\mathfrak{C}'\) und \(\mathfrak{C}_{\prime}\) um ein Unendlichkleines der dritten Ordnung entfernt, und zwar der eine Punct nach \(\mathfrak{D}\) hin, der andere von \(\mathfrak{D}\) abwärts, also beide auf entgegengesetzten Seiten der Linie \(\mathfrak{C}_{\prime}\mathfrak{A}\mathfrak{C}'\) oder II); u. s. w.

\SecKey{1.1-s75}§. 75. \Sp{Lehnsatz}. Wenn von drei Puncten \(A\), \(M\), \(N\) der Punct \(M\) von \(A\) um ein Unendlichkleines der ersten Ordnung und \(N\) von \(M\) um ein Unendlichkleines der zweiten oder dritten, vierten etc. Ordnung absteht, so ist auch \(N\) von \(A\) um ein Unendlichkleines der ersten Ordnung entfernt: und wenn zugleich die Winkel \(AMN\) und \(ANM\) von endlicher Grösse sind, so lassen sich \(AM\) und \(AN\) als die Elemente zweier Curven betrachten, zwischen denen in \(A\) \NFolio{MB1}{98}eine Berührung von der ersten oder zweiten, dritten etc. Ordnung stattfindet.

Allgemeiner: Bedeuten \(m\) und \(n\) zwei positive ganze Zahlen, und ist \(AM\) von der \(m\)ten, \(MN\) von der \((m+n)\)ten Ordnung, so ist auch \(AN\) von der \(m\)ten Ordnung, und, unter derselben Voraussetzung, dass \(AMN\), \(ANM\) endliche Winkel sind, ist die Berührung der beiden Curven, welche \(AM\) und \(AN\) zu Elementen haben, --- der Analogie nach --- von der \(\frac{n}{m}\)ten Ordnung.

\SecKey{1.1-s76}§. 76. Mit Hülfe dieses Satzes, der, wenn auch noch nicht so ausgedrückt, doch Jedem, welcher die abgekürzte Sprache der höheren Analysis versteht, sogleich einleuchten wird, zeigt sich nun Folgendes:

1) Die Abstände \(\mathfrak{A}\mathfrak{B}'\), \(\mathfrak{A}\mathfrak{C}'\), \(\mathfrak{A}\mathfrak{D}'\), \(\ldots\), \(\mathfrak{A}\mathfrak{B}_{\prime}\), \(\mathfrak{A}\mathfrak{C}_{\prime}\), \(\mathfrak{A}\mathfrak{D}_{\prime}\), \(\ldots\) sind von der ersten Ordnung; \(\mathfrak{B}'\mathfrak{C}'\), \(\mathfrak{B}'\mathfrak{D}'\), \(\ldots\), \(\mathfrak{B}_{\prime}\mathfrak{C}_{\prime}\), \(\mathfrak{B}_{\prime}\mathfrak{D}_{\prime}\), \(\ldots\) von der zweiten; \(\mathfrak{C}'\mathfrak{D}'\), \(\ldots\), \(\mathfrak{C}_{\prime}\mathfrak{D}_{\prime}\), \(\ldots\) von der dritten; u. s. w.

2) Da zugleich die gegenseitigen Neigungen der Geraden \(\mathfrak{A}\mathfrak{B}\), \(\mathfrak{A}\mathfrak{C}\), \(\mathfrak{A}\mathfrak{D}\), \(\ldots\) als endlich zu betrachten sind, so berühren sich sämmtliche Linien I), II), III), \(\ldots\), \((N)\) in \(\mathfrak{A}\); und zwar ist die Berührung der Linie I) mit jeder der übrigen II), III), \(\ldots\), \((N)\) von der ersten Ordnung; die Berührung der Linie II) mit III), \(\ldots\), \((N)\) von der zweiten; die Berührung der Linie III) mit jeder der folgenden von der dritten Ordnung; u. s. w.

3) Bei jeder dieser Linien fallen die der Berührung unmittelbar vorangehenden und folgenden Theile auf entgegengesetzte Seiten jeder Geraden, welche durch \(\mathfrak{A}\) geht und gegen \(\mathfrak{A}\mathfrak{B}\) eine endliche Neigung hat, oder, --- wie wir uns kurz ausdrücken wollen, --- auf entgegengesetzte Seiten des Punctes \(\mathfrak{A}\).

4) Alle Linien II), III), \(\ldots\), \((N)\) sind in der Nähe von \(\mathfrak{A}\) auf einerlei Seite der Linie I) enthalten. Eben so hat III) alle folgenden Linien auf einerlei Seite von sich liegen; und so fort jede Linie von höherer ungerader Ordnung. Dagegen wird jede Linie von gerader Ordnung, wie II), von allen folgenden in \(\mathfrak{A}\) durchgangen, wobei aber ebenfalls diejenigen Theile der folgenden Linien, welche mit einander auf einerlei Seite von \(\mathfrak{A}\) liegen, auch auf einer und derselben Seite von II) befindlich sind.

\SecKey{1.1-s77}§. 77. Von jetzt an soll uns bloss die Linie I) oder die geradlinige Tangente noch beschäftigen. Sie hat den Ausdruck: \(\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}\).

Substituirt man darin für \(\mathfrak{a}\mathfrak{A}\) und \(\mathfrak{b}\mathfrak{B}\) aus \Go{or-1.1-s73}{§. 73} ihre Werthe, so kommt:
\NFolio{MB1}{99}\[(p'+\frac{dp'}{dv'}x)A+(q'+\frac{dq'}{dv'}x)B+(r'+\frac{dr'}{dv'}x)C,\]
als allgemeiner Ausdruck der geradlinigen Tangente an die Curve
\[pA+qB+rC\]
in dem Puncte, für welchen \(v=v'\) ist.

Wenn
\[\frac{dp'}{dv'}+\frac{dq'}{dv'}+\frac{dr'}{dv'}=0,\]
also \(\mathfrak{b}=0\), so ist \(\mathfrak{B}\) ein unendlich entfernter Punct, und die Tangente ist eine Linie durch \(\mathfrak{A}\), parallel mit der durch \(\mathfrak{B}\) bestimmten Richtung, also construirbar, obwohl die einzelnen Puncte derselben nicht durch den Ausdruck \(\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}\), sondern mit Hülfe des auf \(A\), \(B\), \(C\) zurückgebrachten gefunden werden können. Dasselbe gilt auch von den Ausdrücken berührender Linien höherer Ordnungen. Ist z. B. in dem Ausdrucke
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x^{2}\mathfrak{C}\]
eine der Summen der Differentialquotienten, welche \(\mathfrak{b}\) und \(\mathfrak{c}\) vorstellen, gleich \(0\), oder sind es beide Summen zugleich, und folglich die Puncte \(\mathfrak{B}\) und \(\mathfrak{C}\) unendlich entfernt, so ist demungeachtet eine berührende Linie der zweiten Ordnung vorhanden. Allein um solche zu construiren, muss man den Ausdruck zuvor auf \(A\), \(B\), \(C\) beziehen. --- In dem Falle, wo \(\mathfrak{a}=0\) und mithin \(\mathfrak{A}\) unendlich entfernt ist, geht die Tangente in eine Asymptote über, wovon später mit Mehrerem die Rede sein wird.~---

Anders verhält es sich, wenn von den drei Differentialquotienten, welche eine der Summen \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) bilden, jeder einzeln gleich \(0\) ist; z. B.
\[\frac{dp'}{dv'}=0,\quad\frac{dq'}{dv'}=0,\quad\frac{dr'}{dv'}=0.\]
Denn alsdann ist das zugehörige Glied \(\mathfrak{b}x\mathfrak{B}\) als gar nicht vorhanhanden\Sic{30} zu betrachten. Nur das erste Glied \(\mathfrak{a}\mathfrak{A}\) kann auf diese Weise nicht wegfallen, indem, wenn \(p'\), \(q'\), \(r'\) zugleich gleich \(0\) sein sollten, jeder der drei Coefficienten \(p\), \(q\), \(r\) den Factor \(v-v'\) enthalten müsste, was der in \Go{or-1.1-s66}{§. 66} gemachten Annahme entgegen ist.

\SecKey{1.1-s78}§. 78. Die Berührung einer Curve mit einer Geraden ist im Allgemeinen von der ersten Ordnung, kann aber an besonderen Stellen der ersteren auch von einer anderen Ordnung sein. Dergleichen Stellen, oder sogenannte \Sp{merkwürdige Puncte}, kommen vor, wenn in dem Anfange der Reihe \((N)\) ein oder etliche Glieder, \NFolio{MB1}{100}\(\mathfrak{a}\mathfrak{A}\) immer ausgenommen, auf die eben gedachte Art wegfallen, so dass das wirklich vorhandene dritte Glied eine höhere Potenz von \(x\), als die zweite, enthält, mag in dem vorhandenen zweiten Gliede, entweder die erste Potenz wie gewöhnlich, oder ebenfalls eine höhere angetroffen werden.

Fehle z. B. das Glied \(\mathfrak{c}x^{2}\mathfrak{C}\), sei also der Anfang der Reihe:
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{d}x^{3}\mathfrak{D}+\ldots\tag{\(N\)}\]
Mit Anwendung der in \Go{or-1.1-s74}{§. 74} gebrauchten Bezeichnung findet sich:
\[\begin{aligned}\mathfrak{B}'&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B},\quad&\mathfrak{D}'&\equiv\mathfrak{a}\mathfrak{B}'+\mathfrak{d}i^{3}\mathfrak{D},\\\mathfrak{B}_{\prime}&\equiv\mathfrak{a}\mathfrak{A}-\mathfrak{b}i\mathfrak{B},\quad&\mathfrak{D}_{\prime}&\equiv\mathfrak{a}\mathfrak{B}_{\prime}-\mathfrak{d}i^{3}\mathfrak{D}.\end{aligned}\]
Die Puncte \(\mathfrak{D}'\), \(\mathfrak{D}_{\prime}\) liegen daher von den Puncten \(\mathfrak{B}'\), \(\mathfrak{B}_{\prime}\) der Linie \(\mathfrak{A}\mathfrak{B}\) oder der geradlinigen Tangente nur um ein Unendlichkleines der dritten Ordnung entfernt und auf entgegengesetzten Seiten dieser Linie (\Go{or-fig-MB1_100.13}{Fig. 13}). Die durch die drei ersten Glieder von \((N)\) ausgedrückte Curve \(\mathfrak{D}_{\prime}\mathfrak{A}\mathfrak{D}'\) durchgeht also in \(\mathfrak{A}\) die Tangente, hat folglich daselbst einen \Sp{Wendungspunct}, und die Berührung ist von der zweiten Ordnung (\Go{or-1.1-s75}{§. 75}). Dasselbe wird aber auch von der Curve \((N)\) selbst gelten, als welche sich bei \(\mathfrak{A}\) nur um ein Unendlichkleines einer noch höheren Ordnung von \(\mathfrak{D}_{\prime}\mathfrak{A}\mathfrak{D}'\) entfernt.

\Figs{\OneFig{MB1_100.13}{13}}
\SecKey{1.1-s79}§. 79. Nehmen wir jetzt an, dass das Glied \(\mathfrak{b}x\mathfrak{B}\) wegfalle, und mithin der Anfang der Reihe:
\[\mathfrak{a}\mathfrak{A}+\mathfrak{c}x^{2}\mathfrak{C}+\mathfrak{d}x^{3}\mathfrak{D}+\ldots\tag{\(N\)}\]
sei. Alsdann wird für ein unendlich kleines \(x\):
\[\begin{aligned}\mathfrak{C}'&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i^{2}\mathfrak{C},\quad&\mathfrak{D}'&\equiv\mathfrak{a}\mathfrak{C}'+\mathfrak{d}i^{3}\mathfrak{D},\\\mathfrak{C}_{\prime}&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i^{2}\mathfrak{C},\quad&\mathfrak{D}_{\prime}&\equiv\mathfrak{a}\mathfrak{C}_{\prime}-\mathfrak{d}i^{3}\mathfrak{D}.\end{aligned}\]
Die Puncte \(\mathfrak{C}'\), \(\mathfrak{C}_{\prime}\) fallen daher in einen zusammen, der in der Geraden \(\mathfrak{A}\mathfrak{C}\) von \(\mathfrak{A}\) um ein Unendlichkleines der zweiten Ordnung absteht, und von welchem die Puncte \(\mathfrak{D}'\), \(\mathfrak{D}_{\prime}\), der eine nach \(\mathfrak{D}\) hin, der andere von \(\mathfrak{D}\) abwärts, um ein Unendlichkleines der dritten Ordnung entfernt sind (\Go{or-fig-MB1_101.14}{Fig. 14}). Hier ist also \(\mathfrak{A}\mathfrak{C}\) die Tangente der Curve \(\mathfrak{D}_{\prime}\mathfrak{A}\mathfrak{D}'\) und mithin auch der Curve \((N)\) in \(\mathfrak{A}\), die Berührung aber von der Ordnung \(\frac{1}{2}\), und so beschaffen, dass die der Berührung unmittelbar vorangehenden und folgenden Theile auf einerlei Seite des Punctes \(\mathfrak{A}\) und auf entgegengesetzten der Tangente \(\mathfrak{A}\mathfrak{C}\) liegen. \NFolio{MB1}{101}Die Curve hat folglich eine sogenannte \Sp{Spitze} oder \Sp{Rückkehrpunct der ersten Art}.

\SecKey{1.1-s80}§. 80. Fehle wiederum das Glied \(\mathfrak{b}x\mathfrak{B}\) und zugleich noch das Glied \(\mathfrak{d}x^{3}\mathfrak{D}\), beginne also die Reihe mit
\[\mathfrak{a}\mathfrak{A}+\mathfrak{c}x^{2}\mathfrak{C}+\mathfrak{e}x^{4}\mathfrak{E}+\ldots\tag{\(N\)}\]

Hier geben die drei ersten Glieder, \(x^{2}=y\) gesetzt, den Ausdruck für eine Linie der zweiten Ordnung, welche die Gerade \(\mathfrak{A}\mathfrak{C}\) im Puncte \(\mathfrak{A}\) berührt, aber von \(\mathfrak{A}\) nur nach einer Seite zu fortgeht, weil \(y\) nicht negativ werden kann. Aus demselben Grunde würde auch die Curve \((N)\) in \(\mathfrak{A}\) unterbrochen sein, wenn die folgenden Glieder ihres Ausdrucks nur gerade Potenzen von \(x\) enthielten. Sie würde dann aber durch die Substitution von \(y\) für \(x^{2}\) auf die Ordnung \(\frac{1}{2}n\) sich reduciren lassen, was dem \Go{or-1.1-s66}{§. 66} entgegen ist. Sei demnach das auf \(\mathfrak{e}x^{4}\mathfrak{E}\) zunächst folgende Glied mit ungerader Potenz, \(\mathfrak{f}x^{5}\mathfrak{F}\), wirklich vorhanden, so wird, wenn man in dem bisherigen Sinne auch die Buchstaben \(\mathfrak{E}\) und \(\mathfrak{F}\) accentuirt:
\[\begin{aligned}\mathfrak{C}'\equiv\mathfrak{C}_{\prime}&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i^{2}\mathfrak{C},\quad&\mathfrak{E}'\equiv\mathfrak{E}_{\prime}&\equiv\mathfrak{a}\mathfrak{C}'+\mathfrak{e}i^{4}\mathfrak{E},\\\mathfrak{F}'&\equiv\mathfrak{a}\mathfrak{E}'+\mathfrak{f}i^{5}\mathfrak{F},\quad&\mathfrak{F}_{\prime}&\equiv\mathfrak{a}\mathfrak{E}'-\mathfrak{f}i^{5}\mathfrak{F}.\end{aligned}\]

\Figs{\OneFig{MB1_101.14}{14}}
Es sind demnach (\Go{or-fig-MB1_101.15}{Fig. 15}) \(\mathfrak{A}\mathfrak{C}'\), in \(\mathfrak{A}\mathfrak{C}\), von der zweiten und \(\mathfrak{C}'\mathfrak{E}'\), in \(\mathfrak{C}'\mathfrak{E}\), von der vierten Ordnung; \(\mathfrak{E}'\mathfrak{F}'\) aber und \(\mathfrak{E}'\mathfrak{F}_{\prime}\), von \(\mathfrak{E}'\) nach entgegengesetzten Seiten in \(\mathfrak{E}'\mathfrak{F}\) liegend, von der fünften Ordnung; woraus weiter folgt, dass \(\mathfrak{F}'\) und \(\mathfrak{F}_{\prime}\) auf einerlei Seite von \(\mathfrak{A}\mathfrak{C}\), und von \(\mathfrak{C}'\) um ein Unendlichkleines der vierten Ordnung entfernt sind. Die dem \(\mathfrak{A}\) zunächst vorangehenden und folgenden Theile der Curve \(\mathfrak{F}_{\prime}\mathfrak{A}\mathfrak{F}'\) liegen mithin auf einerlei Seite sowohl des Punctes \(\mathfrak{A}\), als der Geraden \(\mathfrak{A}\mathfrak{C}\), welche letztere zugleich die Tangente ist und mit jedem der beiden Theile eine Berührung der ersten Ordnung bildet. Es hat daher die Curve \(\mathfrak{F}_{\prime}\mathfrak{A}\mathfrak{F}'\), und folglich auch die Curve \((N)\), in \(\mathfrak{A}\) eine \Sp{Spitze der zweiten Art}.

\Figs{\OneFig{MB1_101.15}{15}}
Zwischen den beiden Zweigen \(\mathfrak{A}\mathfrak{F}'\) und \(\mathfrak{A}\mathfrak{F}_{\prime}\), welche sich zu dieser Spitze vereinigen, geht die Linie der zweiten Ordnung \(\mathfrak{A}\mathfrak{E}'\) hindurch, und die Berührung derselben mit jedem der beiden Zweige \NFolio{MB1}{102}und folglich auch die gegenseitige Berührung der Zweige ist von der Ordnung \(\frac{3}{2}\).

\SecKey{1.1-s81}§. 81. Seien jetzt allgemein die drei ersten Glieder der Reihe:
\[\mathfrak{a}\mathfrak{A}+\mathfrak{g}x^{g}\mathfrak{G}+\mathfrak{h}x^{h}\mathfrak{H}+\ldots,\tag{\(N\)}\]
wo \(g\), \(h\) zwei positive ganze Zahlen bedeuten, und \(g<h\); so erhellet auf dieselbe Weise, nach der wir bei den bisherigen speciellen Fällen zu Werke gingen, Folgendes:

1) Die Curve \((N)\) wird in \(\mathfrak{A}\) von der Geraden \(\mathfrak{A}\mathfrak{G}\) berührt.

2) Die dem \(\mathfrak{A}\) zunächst vorangehenden und folgenden Theile der Curve liegen auf einerlei Seite dieses Punctes (wie \Go{or-fig-MB1_101.14}{Fig. 14} und \Go{or-fig-MB1_101.15}{15}), oder auf entgegengesetzten Seiten desselben (wie \Go{or-fig-MB1_097.12}{Fig. 12} und \Go{or-fig-MB1_100.13}{13}), je nachdem \(g\) gerade oder ungerade ist. Sie liegen ferner auf einerlei Seite der Tangente \(\mathfrak{A}\mathfrak{G}\) (wie \Go{or-fig-MB1_097.12}{Fig. 12} und \Go{or-fig-MB1_101.15}{15}), oder auf entgegengesetzten (wie \Go{or-fig-MB1_100.13}{Fig. 13} und \Go{or-fig-MB1_101.14}{14}), nachdem \(h\) gerade oder ungerade ist.

3) Die Berührung der Curve mit \(\mathfrak{A}\mathfrak{G}\) ist von der Ordnung \(\frac{h}{g}-1\).

\SecKey{1.1-s82}§. 82. Es sind aber diese Regeln über das Vorhandensein und die Beschaffenheit merkwürdiger Puncte nur unter der bis jetzt stillschweigend gemachten Voraussetzung richtig, dass von den drei ersten, wirklich vorhandenen Puncten der Reihe keiner mit dem andern identisch ist, und dass dieselben nicht in einer Geraden liegen. Denn ist z. B. \(\mathfrak{G}\) mit \(\mathfrak{A}\) identisch, so reducirt sich der Anfang der Reihe auf:
\[(\mathfrak{a}+\mathfrak{g}x^{g})\mathfrak{A}+\mathfrak{h}x^{h}\mathfrak{H}=\mathfrak{a}\mathfrak{A}+\mathfrak{h}x^{h}\mathfrak{H},\]
indem man es gegenwärtig nur mit unendlich kleinen Werthen der Veränderlichen zu thun hat, für solche aber \(\mathfrak{g}x^{g}\) gegen \(\mathfrak{a}\) verschwindet. Oder ist \(\mathfrak{H}\) mit \(\mathfrak{G}\) identisch, so wird aus demselben Grunde der Anfang:
\[\mathfrak{a}\mathfrak{A}+(\mathfrak{g}x^{g}+\mathfrak{h}x^{h})\mathfrak{G}=\mathfrak{a}\mathfrak{A}+\mathfrak{g}x^{g}\mathfrak{G}.\]
Liegt aber \(\mathfrak{H}\) mit \(\mathfrak{A}\) und \(\mathfrak{G}\) in einer Geraden, so sei
\[\mathfrak{h}\mathfrak{H}=\mathfrak{a}'\mathfrak{A}+\mathfrak{g}'\mathfrak{G},\]
und der Anfang der Reihe wird:
\[(\mathfrak{a}+\mathfrak{a}'x^{h})\mathfrak{A}+(\mathfrak{g}x^{g}+\mathfrak{g}'x^{h})\mathfrak{G},\]
der sich wie vorhin auf \(\mathfrak{a}\mathfrak{A}+\mathfrak{g}x^{g}\mathfrak{G}\) reducirt. In jedem dieser Fälle fliessen also die drei ersten Glieder in zwei zusammen, und man ist genöthigt, in der Reihe noch weiter fortzugehen, und von den nächstfolgenden Gliedern dasjenige als drittes zu nehmen, dessen Punct \NFolio{MB1}{103}weder mit einem der beiden ersten Puncte, \(\mathfrak{A}\) und \(\mathfrak{G}\) oder \(\mathfrak{H}\), zusammenfällt, noch mit denselben in einer Geraden liegt.

Zugleich ist hieraus ersichtlich, wie es merkwürdige Puncte auch geben kann, ohne dass ein oder etliche Glieder im Anfang der Reihe ausfallen. So findet der Wendungspunct in \Go{or-1.1-s78}{§. 78} auch dann statt, wenn \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) in einer Geraden liegen; die Spitze der ersten Art in \Go{or-1.1-s79}{§. 79} auch dann, wenn \(\mathfrak{A}\) und \(\mathfrak{B}\) identisch sind; die Spitze der zweiten Art in \Go{or-1.1-s80}{§. 80}, wenn \(\mathfrak{A}\) und \(\mathfrak{B}\) identisch, und \(\mathfrak{A}\), \(\mathfrak{C}\), \(\mathfrak{D}\) in einer Geraden liegen\Fn{Nimmt man aus \Go{or-1.1-s73}{§. 73} die Ausdrücke der Puncte \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\mathfrak{D}\), auf \(A\), \(B\), \(C\) bezogen, so lassen sich, mit Hülfe der \Go{or-1.1-s43}{§§. 43} und \Go{or-1.1-s24}{24}, \emph{a}, diese Bedingungen folgenderweise durch Gleichungen darstellen. \NPar Die Curve \(pA+qB+rC\) hat für \(v=v'\) einen Wendungspunct, wenn für diesen Werth von \(v\) \[d^{2}p(qdr-rdq)+d^{2}q(rdp-pdr)+d^{2}r(pdq-qdp)=0;\] eine Spitze der ersten Art, wenn \[qdr=rdq\text{ und }rdp=pdr,\] (folglich auch \(pdq=qdp\)); eine Spitze der zweiten Art, wenn \[qdr=rdq,\quad rdp=pdr\] und \[d^{3}p(qd^{2}r-rd^{2}q)+d^{3}q(rd^{2}p-pd^{2}r)+\ldots=0.\]}. Denn überhaupt wird man
\[\mathfrak{a}\mathfrak{A}+\mathfrak{g}x^{g}\mathfrak{G}+\mathfrak{h}x^{h}\mathfrak{H}\]
als Anfang der Reihe zu nehmen haben, wenn unter den auf \(\mathfrak{A}\) folgenden Puncten, \(\mathfrak{G}\) der erste, mit \(\mathfrak{A}\) nicht identische ist, und unter den auf \(\mathfrak{G}\) folgenden, \(\mathfrak{H}\) der erste ist, der weder mit \(\mathfrak{A}\) oder \(\mathfrak{G}\) identisch ist, noch mit \(\mathfrak{A}\) und \(\mathfrak{G}\) in einer Geraden liegt.

\ShortRule
\SecKey{1.1-s83}§. 83. Hiermit glaube ich, die Hauptumstände bei der Berührung krummer Linien und das Vorzüglichste von der Beschaffenheit ihrer merkwürdigen Puncte auseinandergesetzt zu haben. Es sei mir aber erlaubt, dieselben Gegenstände noch auf eine andere Weise zu behandeln, die, wenn sie auch etwas mehr Zurüstung erfordert, doch den Vorzug einer grösseren Anschaulichkeit besitzt, und insbesondere über die Natur der merkwürdigen Puncte ein helleres Licht verbreitet. Auch wird diese andere Darstellungsart, über die bisher noch nicht erwähnten Puncte, in denen sich zwei oder mehrere Aeste der Curve schneiden, und welche man doppelte, dreifache, etc. Puncte nennt, Einiges zu sagen, Gelegenheit geben.

Ich gehe hierbei von folgender Erklärung der Berührung aus.

\NFolio{MB1}{104}Wenn zwei Linien sich in zwei, drei, vier, etc. Puncten schneiden, und die eine, oder beide Linien zugleich, dergestalt geändert werden, dass die Schneidungspuncte einander immer näher rücken, so sagt man im Augenblicke des Zusammenfallens derselben, dass zwischen den Linien eine Berührung von der ersten, zweiten, dritten, etc. Ordnung stattfinde.

\SecKey{1.1-s84}§. 84. Werde nun statt des Ausdrucks \((N)\) in \Go{or-1.1-s73}{§. 73} zunächst folgender in Betracht gezogen:
\[\begin{gathered}\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x(x-i)\mathfrak{C}+\mathfrak{d}x(x-i)(x-i')\mathfrak{D}\\+\mathfrak{e}x(x-i)(x-i')(x-i'')\mathfrak{E}+\ldots,\end{gathered}\tag{\(N^{*}\)}\]
wo \(i\), \(i'\), \(i''\), \(\ldots\) endliche, constante Grössen bedeuten, die man, um etwas Gewisses zu setzen, positiv und \(i<i'<i''<\ldots\) annehme.

Heissen ferner die Puncte der Curve, in denen die Veränderliche \(x\) diesen Grössen der Reihe nach gleich wird, resp. \(\mathfrak{A}'\), \(\mathfrak{A}''\), \(\mathfrak{A}'''\), \(\ldots\) (\Go{or-fig-MB1_104.16}{Fig. 16}), so dass folglich
\[\begin{aligned}\mathfrak{A}'&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B},\\\mathfrak{A}''&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i'\mathfrak{B}+\mathfrak{c}\Sic{31}(i'-i)\mathfrak{C},\\\mathfrak{A}'''&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i''\mathfrak{B}+\mathfrak{c}i''(i''-i)\mathfrak{C}+\mathfrak{d}i''(i''-i)(i''-i')\mathfrak{D},\end{aligned}\]
u. s. w.

\Figs{\OneFig{MB1_104.16}{16}}
Man nehme jetzt, wie in \Go{or-1.1-s74}{§. 74}, von dem Ausdrucke \((N^{*})\) nach und nach die zwei, drei, vier, etc. ersten Glieder zusammen und bilde die Ausdrücke:
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B},\tag*{I*)}\]
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x(x-i)\mathfrak{C},\tag*{II*)}\]
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x(x-i)\mathfrak{C}+\mathfrak{d}x(x-i)(x-i')\mathfrak{D},\tag*{III*)}\]
u. s. w., die nach den beigesetzten Zahlen Linien der ersten, zweiten, dritten, etc. Ordnung angehören werden.

Nun reducirt sich der Ausdruck I*) für \(x=0\) und gleich \(i\), auf \(\mathfrak{A}\) und \(\mathfrak{A}'\); der Ausdruck II*) für \(x=0\), \(i\) und \(i'\), auf \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{A}''\); der Ausdruck III*) für \(x=0\), \(i\), \(i'\), \(i''\) auf \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{A}''\), \(\mathfrak{A}'''\); u. s. w. Es geht folglich die Linie I*) durch die Puncte \(\mathfrak{A}\) und \(\mathfrak{A}'\); die Linie II*) durch die Puncte \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{A}''\); die Linie III*) nächstdem noch \NFolio{MB1}{105}durch den Punct \(\mathfrak{A}'''\). Ueberhaupt also geht die Linie der \(k\)ten Ordnung durch die ersten \(k+1\) Puncte der Reihe \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\ldots\), und hat dieselben mit allen Linien von höherer Ordnung gemein.

Es können aber die Grössen \(i\), \(i'\), \(i''\), \(\ldots\) immer so klein genommen werden, dass diese Puncte zunächst die einzigen sind, in denen die Linien zusammen kommen. Auch werden sich in denselben je zwei Linien wirklich schneiden, nicht bloss berühren. Wir wollen dieses durch Vergleichung der Linie II*) mit irgend einer der anderen von höherer Ordnung erläutern.

Heisse der die Linie von höherer Ordnung beschreibende Punct, \(P\), und der die Linie II*) beschreibende, \(Q\), so ist:
\[P\equiv[\mathfrak{a}+\mathfrak{b}x+\mathfrak{c}x(x-i)]Q+x(x-i)(x-i')[\mathfrak{d}\mathfrak{D}+\mathfrak{e}(x-i'')\mathfrak{E}+\ldots]\]
ein Ausdruck, der für genugsam kleine Werthe von \(i\), \(i'\), \(i''\), \(\ldots\), und für eben so kleine, oder nicht viel grössere Werthe von \(x\), mit dem Ausdrucke
\[P\equiv Q+p\mathfrak{D},\text{ wo }p=\mathfrak{d}x(x-i)(x-i'):\mathfrak{a},\]
beinahe gleichgeltend angenommen werden kann.

Diesem letzteren Ausdrucke zufolge liegt nun \(P\) mit \(Q\) in einer um \(\mathfrak{D}\) beweglichen Geraden, und, weil \(p\) immer sehr klein ist, dem \(Q\) weit näher als dem \(\mathfrak{D}\), bald von \(Q\) nach \(\mathfrak{D}\) zu, bald auf der anderen Seite von \(Q\), nachdem \(p\) positiv oder negativ ist; für \(p=0\) fällt \(P\) mit \(Q\) zusammen. Es geht aber \(p\) durch Null in das Entgegengesetzte über, wenn \(x\) aus dem Negativen durch Null in das Positive, und fernerhin im Positiven durch \(i\) und \(i'\) fortgeht, d. i. in den Puncten \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{A}''\), und sonst nicht. Mithin werden sich die von den Puncten \(P\) und \(Q\) beschriebenen Curven zunächst nur in diesen drei Puncten begegnen, und darin sich jedesmal schneiden.

Denken wir uns nun die Grössen \(i\), \(i'\), \(i''\), \(\ldots\) bis zum Verschwinden abnehmend, so rücken die Durchschnittspuncte \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{A}''\), \(\ldots\) in Einen zusammen, und die Ausdrücke I*), II*), \(\ldots\), \((N^{*})\) gehen über in I), II), \(\ldots\), \((N)\) (\Go{or-1.1-s74}{§. 74}). Nach der in \Go{or-1.1-s83}{§. 83} gegebenen Erklärung müssen sich daher die Linien I), II), \(\ldots\), \((N)\) in \(\mathfrak{A}\) berühren, und zwar so, dass die Berührung der \(k\)ten dieser Linien mit jeder der folgenden von der \(k\)ten Ordnung ist.

\SecKey{1.1-s85}§. 85. Aus jener Erklärung kann man sehr leicht auch die übrigen bei den Berührungen vorkommenden Umstände ableiten. --- Da von zwei sich in mehreren Puncten schneidenden Linien die zwei Theile der einen Linie, welche über den ersten und letzten Durchschnitt hinaus sich erstrecken, bei einer geraden Anzahl der Durchschnitte auf einerlei, bei einer ungeraden auf verschiedenen \NFolio{MB1}{106}Seiten der anderen Linie liegen, so wird auch bei dem Berührungspuncte die eine Linie ganz auf der einen Seite der anderen enthalten sein, oder sie daselbst durchgehen, je nachdem die Ordnung der Berührung ungerade oder gerade ist.

Nehmen wir ferner von den Linien I*), II*), \(\ldots\), \((N^{*})\) irgend drei in Betracht. Sie heissen \(K\), \(L\), \(M\), seien von der \(k\)ten, \(l\)ten, \(m\)ten Ordnung, und \(k\) kleiner als \(l\) und als \(m\), so wird die Linie \(K\) jede der Linien \(L\) und \(M\) in den ersten \(k+1\) Puncten \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\ldots\), \(\mathfrak{A}^{(k)}\), und in nicht mehreren schneiden. Lägen nun \(L\) und \(M\) vor dem ersten dieser Durchschnitte \(\mathfrak{A}\) auf verschiedenen Seiten von \(K\), so würden sie auch nach demselben, nach jedem anderen, und folglich auch nach dem \((k+1)\)sten Durchschnitte \(\mathfrak{A}^{(k)}\) auf entgegengesetzten Seiten von \(K\) befindlich sein. Da sich aber \(L\) und \(M\), als Linien von höheren Ordnungen als der \(k\)ten, in mehr als den \(k+1\) ersten Puncten schneiden, so würde zu diesem Ende eine dieser Linien noch einmal durch \(K\) gehen müssen, welches nicht sein kann. \(L\) und \(M\) müssen daher vor dem ersten Durchschnitte mit \(K\) sich auf einerlei Seite von \(K\) befinden. Denn alsdann werden sie auch nach dem \((k+1)\)sten Durchschnitte auf einerlei Seite von \(K\) (auf dieselbe wie vorher, oder auf die entgegengesetzte, je nachdem \(k\) ungerade oder gerade ist) zu liegen kommen, und sich nun selbst in noch mehreren Puncten schneiden können, ohne dass eine von ihnen der Linie \(K\) abermals begegnet.

Die Folge hiervon ist, dass auch von je dreien der sich in \(\mathfrak{A}\) berührenden Linien, die Linie der niedrigsten Ordnung auf beiden Seiten von \(\mathfrak{A}\) ausserhalb der beiden anderen Linien liegt. Vergl. \Go{or-1.1-s76}{§. 76}, 4.

\SecKey{1.1-s86}§. 86. Wenden wir jetzt dieselbe Darstellungsweise auf die in \Go{or-1.1-s78}{§. 78} etc. betrachteten merkwürdigen Puncte an.

Für den in \Go{or-1.1-s78}{§. 78} gedachten Fall, wo \(\mathfrak{c}\mathfrak{C}=0\), ist der Anfang der Reihe:
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{d}x(x-i)(x-i')\mathfrak{D}+\ldots\tag{\(N^{*}\)}\]

Bezeichnet man wiederum mit \(\mathfrak{A}'\), \(\mathfrak{A}''\), \(\ldots\) die Puncte, welche \((N^{*})\) für \(x=i\), \(i'\), \(\ldots\) giebt, so wird
\[\mathfrak{A}'\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B},\]
wie vorhin, und
\[\mathfrak{A}''\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i'\mathfrak{B}.\]
Hier hat also die Curve mit der Geraden \(\mathfrak{A}\mathfrak{B}\) \Sp{drei} auf einander folgende Puncte \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{A}''\) gemein, und es lässt sich wie oben (\Go{or-1.1-s84}{§. 84}) zeigen, dass diese Puncte für genugsam kleine Werthe von \(i\), \(i'\), \(\ldots\) \NFolio{MB1}{107}zunächst die einzigen und wirkliche Durchschnitte beider Linien sind. Die Construction davon giebt \Go{or-fig-MB1_107.17}{Fig. 17}, welche für
\[i=i'=\ldots=0\]
in \Go{or-fig-MB1_100.13}{Fig. 13} übergeht.

Für den zweiten Fall (\Go{or-1.1-s79}{§. 79}), wo \(\mathfrak{b}\mathfrak{B}=0\), ist der Anfang der Reihe:
\[\mathfrak{a}\mathfrak{A}+\mathfrak{c}x(x-i)\mathfrak{C}+\mathfrak{d}x(x-i)(x-i')\mathfrak{D}+\ldots\]
und man bekommt für \(x=0\), \(i\) und \(i'\) die Puncte:
\[\mathfrak{A},\quad\mathfrak{A}'\equiv\mathfrak{A},\quad\mathfrak{A}''\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i'(i'-i)\mathfrak{C},\]
so dass hier die Curve zu zweien Malen durch den Punct \(\mathfrak{A}\) geht, und dieser mithin ein \Sp{doppelter} Punct der Curve ist. Um dabei ihren Gang näher kennen zu lernen, setze man, wie in \Go{or-1.1-s84}{§. 84}:
\[\begin{gathered}\mathfrak{a}\mathfrak{A}+\mathfrak{c}x(x-i)\mathfrak{C}\equiv Q,\\{} [\mathfrak{a}+\mathfrak{c}x(x-i)]Q+x(x-i)(x-i')[\mathfrak{d}\mathfrak{D}+\ldots]\equiv P.\end{gathered}\]

\Figs{\OneFig{MB1_107.17}{17}}
Hiernach ist \(Q\) ein Punct der Geraden \(\mathfrak{A}\mathfrak{C}\), und hat darin, das Verhältniss \(\mathfrak{c}:\mathfrak{a}\) positiv angenommen, folgende Bewegung. Von \(x=-\infty\) bis \(0\) geht er von \(\mathfrak{C}\) bis \(\mathfrak{A}\); rückt alsdann, von \(x=0\) bis \(\frac{1}{2}i\), auf die andere Seite von \(\mathfrak{A}\) bis zu dem Puncte \(\mathfrak{a}\mathfrak{A}-\frac{1}{4}i^{2}\mathfrak{c}\mathfrak{C}\); kehrt hierauf, von \(x=\frac{1}{2}i\) bis \(i\), nach \(\mathfrak{A}\) zurück, und geht, von \(x=i\) bis \(\infty\), wieder nach \(\mathfrak{C}\). Nun liegt der die Curve beschreibende Punct \(P\), mit \(Q\) und \(\mathfrak{D}\) (oder vielmehr einem anderen, für sehr kleine Werthe der \(x\), \(i\), \(i'\), \(\ldots\) von \(\mathfrak{D}\) nur wenig entfernten Puncte), in gerader Linie, fällt für \(x=0\), \(i\) und \(i'\) mit \(Q\) zusammen, und durchgeht an diesen drei Stellen und zunächst an keinen anderen die Gerade \(\mathfrak{A}\mathfrak{C}\), so dass folglich die Theile der Curve vor dem ersten und nach dem letzten Durchschnitte auf verschiedenen Seiten von \(\mathfrak{A}\mathfrak{C}\), aber auf einerlei Seite von \(\mathfrak{A}\) liegen. Die Construction dieses Ganges zeigt \Go{or-fig-MB1_107.18}{Fig. 18}. Für \(i=0\) zieht sich die Schleife bei \(\mathfrak{A}\) in einen Punct zusammen, und wenn auch noch \(i'=0\) wird, so vereinigt sich dieser Punct mit \(\mathfrak{A}''\), und aus \Go{or-fig-MB1_107.18}{Fig. 18} wird \Go{or-fig-MB1_101.14}{Fig. 14}.

\Figs{\OneFig{MB1_107.18}{18}}
Der dritte Fall endlich (\Go{or-1.1-s80}{§. 80}), wo \(\mathfrak{b}\mathfrak{B}=0\) und \(\mathfrak{d}\mathfrak{D}=0\), und die Reihe mit den Gliedern beginnt:
\[\mathfrak{a}\mathfrak{A}+\mathfrak{c}x(x-i)\mathfrak{C}+\mathfrak{e}x(x-i)(x-i')(x-i'')\mathfrak{E}+\ldots,\]
unterscheidet sich von dem vorhergehenden Falle nur dadurch, dass die Curve von der Geraden \(\mathfrak{A}\mathfrak{C}\) nach \(\mathfrak{A}''\) noch in dem weiter nach \(\mathfrak{C}\) hin liegenden Puncte
\[\mathfrak{A}'''\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i''(i''-i)\mathfrak{C}\] \NFolio{MB1}{108}geschnitten wird, und folglich nach allen Durchschnitten sich wieder auf die Seite von \(\mathfrak{A}\mathfrak{C}\) wendet, auf welcher sie vor denselben sich befand. Vergl. \Go{or-fig-MB1_108.19}{Fig. 19} und \Go{or-fig-MB1_101.15}{Fig. 15}.

\Sp{Zusatz}. Die in \Go{or-1.1-s83}{§. 83} aufgestellte Regel, aus der Anzahl der anfänglichen Durchschnittspuncte die Ordnung der nachherigen Berührung zu bestimmen, leidet in den Fällen, wo \(\mathfrak{b}\mathfrak{B}=0\) ist, keine unmittelbare Anwendung. Indessen kann man auch hier übereinstimmende Resultate mit den obigen (\Go{or-1.1-s79}{§. 79} und \Go{or-1.1-s80}{§. 80}) erhalten, wenn man die Anwendung jener Regel folgendergestalt modificirt. --- Nennt man den Theil der Curve \Go{or-fig-MB1_107.18}{Fig. 18}, welcher bei der Bewegung des Punctes \(Q\) in der Richtung \(\mathfrak{C}\mathfrak{A}\) erzeugt wurde, den \Sp{ersten}, und denjenigen, welcher entstand, indem \(Q\) nach der entgegengesetzten Richtung \(\mathfrak{A}\mathfrak{C}\) fortging, den \Sp{zweiten}, so schneidet, wie die Figur zeigt, der erste Theil die Gerade \(\mathfrak{A}\mathfrak{C}\) nur einmal, in \(\mathfrak{A}\); der zweite aber zweimal, in \(\mathfrak{A}'\equiv\mathfrak{A}\) und \(\mathfrak{A}''\). Da nun die Ordnungszahl der Berührung gleich ist der um eins verminderten Anzahl der Durchschnitte, so wären hiernach die Berührungen des ersten und zweiten Theils mit \(\mathfrak{A}\mathfrak{C}\) resp. von der \(0\)ten und ersten Ordnung. Offenbar aber ist diese Verschiedenheit der Berührungen nur scheinbar, und hat in den willkürlich zu nehmenden Grössen \(i\) und \(i'\) ihren Grund. Denn man darf nur \(i'<\frac{1}{2}i\), oder \(i\) und \(i'\) negativ und \(i'\) absolut grösser als \(i\) setzen, um zu bewerkstelligen, dass der erste Theil die \(\mathfrak{A}\mathfrak{C}\) zweimal, und der zweite Theil einmal schneidet. Mit dem Verschwinden von \(i\) und \(i'\) wird also diese scheinbare Verschiedenheit sich gegenseitig ausgleichen, und folglich auf die Berührung des ersten sowohl als des zweiten Theils mit \(\mathfrak{A}\mathfrak{C}\) als Ordnungszahl das arithmetische Mittel aus den beiden vorigen, welches \(\frac{1}{2}\) ist, kommen.

\Figs{\OneFig{MB1_108.19}{19}}
Eben so findet sich aus \Go{or-fig-MB1_108.19}{Fig. 19}, dass die Curve \Go{or-fig-MB1_101.15}{Fig. 15} mit \(\mathfrak{A}\mathfrak{C}\) eine Berührung von der ersten Ordnung bildet. Denn nach \Go{or-fig-MB1_108.19}{Fig. 19} ist die Berührung des ersten Theils von der \(0\)ten, des zweiten von der zweiten Ordnung, von \(0\) und \(2\) aber das arithmetische Mittel gleich \(1\).

\SecKey{1.1-s87}§. 87. Ist endlich allgemein, wie in \Go{or-1.1-s81}{§. 81}:
\[\mathfrak{a}\mathfrak{A}+\mathfrak{g}x^{g}\mathfrak{G}+\mathfrak{h}x^{h}\mathfrak{H}+\ldots\tag{\(N\)}\]
der Anfang der Reihe, so setze man statt \(x^{h}\) ein Product von \(h\) Factoren \(x(x-i)(x-i')\ldots\), und statt \(x^{g}\) das Product von irgend \(g\) dieser \(h\) Factoren. Man erhält hiermit den Ausdruck für eine Curve, \NFolio{MB1}{109}welche \(h\)mal die Gerade \(\mathfrak{A}\mathfrak{G}\) schneidet, und mithin vor dem ersten und nach dem letzten Durchschnitte sich auf einerlei oder verschiedenen Seiten von \(\mathfrak{A}\mathfrak{G}\) befindet, nachdem \(h\) gerade oder ungerade ist. Zugleich aber sind \(g\) dieser \(h\) Durchschnittspuncte mit \(\mathfrak{A}\) identisch, so dass die Curve \((g-1)\)mal, zwischen je zwei auf einander folgenden Durchgängen durch \(\mathfrak{A}\) einmal, längs \(\mathfrak{A}\mathfrak{G}\) ihre Richtung ändert, und vor dem ersten und nach dem letzten Durchgange durch \(\mathfrak{A}\) bei einem geraden \(g\) auf einerlei, bei einem ungeraden auf verschiedenen Seiten von \(\mathfrak{A}\) anzutreffen ist.

Lässt man nun \(i\), \(i'\), \(\ldots\) bis zum Verschwinden abnehmen, so zieht sich die \((g-1)\)fache Verschlingung bei \(\mathfrak{A}\) in \(\mathfrak{A}\) selbst zusammen, die übrigen \(h-g\) in \(\mathfrak{A}\mathfrak{G}\) liegenden Durchschnitte vereinigen sich gleichfalls mit diesem Puncte, und die nunmehrige Curve wird \(\mathfrak{A}\mathfrak{G}\) in \(\mathfrak{A}\) berühren dergestalt, dass sie vor und nach der Berührung auf einerlei oder verschiedenen Seiten von \(\mathfrak{A}\mathfrak{G}\) (von \(\mathfrak{A}\)) sich befindet, nachdem \(h\) \((g)\) gerade oder ungerade ist.

\SecKey{1.1-s88}§. 88. Wenn eine Curve durch einen und denselben Punct zwei, drei oder mehrere Male geht, so nennt man einen solchen Punct einen \Sp{doppelten}, \Sp{dreifachen} oder überhaupt \Sp{vielfachen} Punct der Curve. Der Punct \(\mathfrak{A}\), durch welchen die eben betrachtete Curve vor Annullirung der \(i\), \(i'\), \(\ldots\) \(g\)mal hindurch ging, ist daher ein \(g\)facher Punct dieser Curve. Zugleich ersieht man aus dem vorigen §., wie mit dergleichen Puncten versehene Curven durch barycentrische Ausdrücke sehr leicht darstellbar sind.

Setzt man der Kürze willen \(a\), \(b\), \(c\), \(\ldots\) statt \(v-a\), \(v-b\), \(v-c\), \(\ldots\), und bedeuten \(p\), \(q\), \(r\) beliebige andere Functionen von \(v\), so ist der allgemeine Ausdruck für eine Curve, welche

1) in \(A\) einen Doppelpunct hat:
\[pA+abqB+abrC;\]

2) welche \(A\) und \(B\) zu Doppelpuncten hat:
\[cdpA+abqB+abcdrC;\]

3) bei welcher \(A\), \(B\), \(C\) Doppelpuncte sind:
\[cdefpA+abefqB+abcdrC.\]

Es folgt hieraus, dass eine Linie mit einem Doppelpuncte wenigstens von der dritten Ordnung ist. Denn in 1) können \(q\) und \(r\) nicht zugleich Constanten sein, weil sonst der Ausdruck einer Geraden angehören würde. Vermöge der Ausdrücke in 2) und 3), wo \(p\), \(q\), \(r\) zugleich Constanten sein können, gehört eine Linie mit zwei oder drei Doppelpuncten wenigstens zur vierten Ordnung.

\NFolio{MB1}{110}Auf gleiche Art erhellet, dass eine Linie mit einem dreifachen Puncte wenigstens von der vierten, und eine Linie mit zwei oder drei dreifachen Puncten wenigstens von der sechsten Ordnung ist; u. s. w.

Noch werde bemerkt, dass Ausdrücke für Curven bisweilen auch zu \Sp{isolirten} Puncten der letzteren führen können. Ein Beispiel hierzu giebt der einfache Ausdruck von der dritten Ordnung:
\[A+(1+v^{2})B+v(1+v^{2})C.\]

Lässt man darin \(v\) von \(-\infty\) durch \(0\) bis \(+\infty\) anwachsen, so erhält man die Reihe von Puncten, welche den Hauptzug der Curve bilden. Ausser dieser Reihe giebt es aber noch einen zur Curve gehörigen Punct, den Fundamentalpunct \(A\), indem sich auf diesen der Ausdruck für
\[1+v^{2}=0,\]
also für den imaginären Werth von \(v\), \(\sqrt{-1}\), reducirt. \(A\) ist folglich ein isolirter Punct der Curve.

\ShortRule
\Head{\HeadMark{1.1-h521}{Von den unendlichen Aesten}Von den unendlichen Aesten.}
\SecKey{1.1-s89}§. 89. Nachdem wir bisher von der Berührung krummer Linien an endlich gelegenen Stellen ihres Laufs gesprochen haben, ist es noch übrig, von der Berührung an unendlich entfernten Puncten derselben zu handeln. Dergleichen Puncte, und mithin in das Unendliche sich erstreckende Aeste sind aber bei einer durch ihren Ausdruck gegebenen Curve vorhanden, wenn die Summe der Coefficienten für einen oder mehrere Werthe der Veränderlichen gleich \(0\) wird, folglich einen oder mehrere reelle Factoren hat. Sind dagegen die Factoren der Summe der Coefficienten sämmtlich imaginär, was jedoch nur bei einer Curve von einer geraden Ordnung möglich ist, so ist die Curve auf einen endlichen Raum beschränkt.

\SecKey{1.1-s90}§. 90. Sei demnach \(v-v'\) ein Factor von \(p+q+r\), also
\[p'+q'+r'=\mathfrak{a}=0,\]
so wird
\[p'A+q'B+r'C\equiv\mathfrak{A}\]
ein unendlich entfernter Punct der Curve \((N)\), und so auch der einfacheren vorhergehenden Linien \(\ldots\), III), II), I), deren Ausdrücke für \(x=0\) sich sämmtlich auf \(\mathfrak{A}\) reduciren. Alle diese Linien werden \NFolio{MB1}{111}folglich nach einer durch \(\mathfrak{A}\) bestimmten Richtung in das Unendliche fortgehen, und daselbst als zusammenfallend anzusehen sein.

Um aber die gegenseitige Lage dieser Linien im Unendlichen genauer zu bestimmen, so heissen wie bisher die einem unendlich kleinen positiven (negativen) Werthe von \(x=i\), in den Linien I), II), III), \(\ldots\) entsprechenden Puncte \(\mathfrak{B}'\), \(\mathfrak{C}'\), \(\mathfrak{D}'\), \(\ldots\) (\(\mathfrak{B}_{\prime}\), \(\mathfrak{C}_{\prime}\), \(\mathfrak{D}_{\prime}\), \(\ldots\)). Weil hier \(\mathfrak{a}=0\), so wird:
\[\begin{aligned}\mathfrak{B}'&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B},\\\mathfrak{C}'&\equiv\mathfrak{b}i\mathfrak{B}\Sic{32}+\mathfrak{c}i^{2}\mathfrak{C}\equiv\mathfrak{b}\mathfrak{B}'+\mathfrak{c}i\mathfrak{C},\\\mathfrak{D}'&\equiv(\mathfrak{b}i+\mathfrak{c}i^{2})\mathfrak{C}'+\mathfrak{d}i^{3}\mathfrak{D}\equiv\mathfrak{b}\mathfrak{C}'+\mathfrak{d}i^{2}\mathfrak{D},\end{aligned}\]
weil \(\mathfrak{c}i\) gegen \(\mathfrak{b}\) verschwindet; u. s. w.

Auf dieselbe Weise erhält man für ein negatives \(i\):
\[\mathfrak{B}_{\prime}\equiv\mathfrak{a}\mathfrak{A}-\mathfrak{b}i\mathfrak{B},\quad\mathfrak{C}_{\prime}\equiv\mathfrak{b}\mathfrak{B}_{\prime}-\mathfrak{c}i\mathfrak{C},\quad\mathfrak{D}_{\prime}\equiv\mathfrak{b}\mathfrak{C}_{\prime}+\mathfrak{d}i^{2}\mathfrak{D},\]
u. s. w.

Was nun zuerst die Lage der Puncte \(\mathfrak{B}'\) und \(\mathfrak{B}_{\prime}\) betrifft, so sei \({}'\mathfrak{A}\) ein beliebiger in der Geraden \(\mathfrak{A}\mathfrak{B}\), von \(\mathfrak{B}\) endlich entfernt, gelegener Punct. Alsdann lässt sich \(\mathfrak{a}\mathfrak{A}\equiv\mathfrak{B}-{}'\mathfrak{A}\) setzen, und es wird:
\[\begin{aligned}\mathfrak{B}'&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B}\equiv(1+\mathfrak{b}i)\mathfrak{B}-{}'\mathfrak{A},\\\mathfrak{B}_{\prime}&\equiv\mathfrak{a}\mathfrak{A}-\mathfrak{b}i\mathfrak{B}\equiv(1-\mathfrak{b}i)\mathfrak{B}-{}'\mathfrak{A}.\end{aligned}\]
\(\mathfrak{B}'\) und \(\mathfrak{B}_{\prime}\) (\Go{or-fig-MB1_111.20}{Fig. 20}) sind folglich zwei Puncte der Linie \({}'\mathfrak{A}\mathfrak{B}\), von denen der eine von \({}'\mathfrak{A}\) über \(\mathfrak{B}\) hinaus, der andere von \(\mathfrak{B}\) über \({}'\mathfrak{A}\) hinaus unendlich entfernt liegt; d. h. zwei Puncte, die in der Linie \(\mathfrak{A}\mathfrak{B}\) oder I) nach entgegengesetzten Richtungen um ein Unendlichgrosses der ersten Ordnung entfernt sind, --- wenn nämlich, wie in \NFolio{MB1}{112}dem Vorigen, \(i\) als unendlich klein von der ersten Ordnung betrachtet wird.

\Figs{\OneFig{MB1_111.20}{20}}
Es liegen zweitens die Puncte \(\mathfrak{C}'\), \(\mathfrak{C}_{\prime}\) in den Geraden \(\mathfrak{B}'\mathfrak{C}\), \(\mathfrak{B}_{\prime}\mathfrak{C}\), der eine nach \(\mathfrak{C}\) zu, der andere von \(\mathfrak{C}\) abwärts, also auf entgegengesetzten Seiten der Linie I), und von \(\mathfrak{B}'\), \(\mathfrak{B}_{\prime}\) in Entfernungen, die gegen die unendlich grossen \(\mathfrak{B}'\mathfrak{C}\), \(\mathfrak{B}_{\prime}\mathfrak{C}\) unendlich klein, und mithin an sich von endlicher Grösse sind.

Es liegen drittens \(\mathfrak{D}'\), \(\mathfrak{D}_{\prime}\) in den Geraden \(\mathfrak{C}'\mathfrak{D}\), \(\mathfrak{C}_{\prime}\mathfrak{D}\), beide nach \(\mathfrak{D}\) zu oder von \(\mathfrak{D}\) abwärts, und von \(\mathfrak{C}'\), \(\mathfrak{C}_{\prime}\) in Entfernungen, die gegen die unendlich grossen \(\mathfrak{C}'\mathfrak{D}\), \(\mathfrak{C}_{\prime}\mathfrak{D}\) unendlich klein von der zweiten Ordnung, und folglich an sich unendlich klein von der ersten Ordnung sind; u. s. w.

\SecKey{1.1-s91}§. 91. Wenn von zwei in endlicher Entfernung von einander gelegenen Puncten \(M\) und \(N\), und so auch von der diese Puncte verbindenden Geraden ein dritter Punct \(A\) um ein Unendlichgrosses der ersten (\(m\)ten) Ordnung absteht, und wenn ein vierter Punct \(B\), in \(AM\) liegend, von \(A\) um ein Endliches oder Unendlichkleines der ersten, zweiten, etc. (\(n\)ten) Ordnung entfernt ist, so ist derselbe Punct \(B\), folglich auch eine durch ihn mit \(AN\) gezogene Parallele, von \(AN\) um ein Unendlichkleines der ersten, zweiten, dritten etc. [\((m+n)\)ten] Ordnung entfernt.

Mit Anwendung dieses Satzes und mit der Bemerkung, dass die unendlichen Aeste der Linien II), III), \(\ldots\) im Unendlichen selbst als Parallelen mit der Geraden \(\mathfrak{A}\mathfrak{B}\), gelegt durch \(\mathfrak{C}'\) und \(\mathfrak{C}_{\prime}\), durch \(\mathfrak{D}'\) und \(\mathfrak{D}_{\prime}\), u. s. w. angesehen werden können, ergiebt sich nun Folgendes:

1) Jede der Linien I), II), III), \(\ldots\) (\Go{or-fig-MB1_111.20}{Fig. 20}) hat wegen des, in der Coefficientensumme ihres Ausdrucks enthaltenen Factors \(v-v'\) zwei nach entgegengesetzten Richtungen in das Unendliche sich erstreckende Aeste.

2) Je zwei dieser Linien dienen sich gegenseitig zu \Sp{Asymptoten}, indem ihre Aeste, je weiter sie verlängert werden, sich desto mehr und über jeden angebbaren Abstand hinaus einander nähern.

3) In solch einer unendlichen Entfernung, in welcher der gegenseitige Abstand der Linien I) und II) als unendlich klein von der ersten Ordnung betrachtet werden kann, ist der Abstand der Linien II) und III) von der zweiten Ordnung; der Abstand der Linien III) und IV) von der dritten; u. s. w. Wir können dieses so ausdrücken: die \Sp{Asymptosis} der Linie I) mit II), und folglich auch mit III), IV), \(\ldots\) ist von der ersten Ordnung; die Asymptosis der Linie II) mit III), IV), \(\ldots\) von der zweiten; u. s. w.: so dass nämlich überhaupt \NFolio{MB1}{113}die Ordnungszahl der Asymptosis gleich ist der Ordnungszahl der unendlich grossen Entfernung, in welcher man eine Linie mit der ihr sich asymptotisch nähernden vergleicht, dividirt in die Ordnungszahl des unendlich kleinen, in jener Entfernung stattfindenden, gegenseitigen Abstandes der beiden Linien.

4) Hieraus folgt weiter, dass von den Aesten, welche sich nach einer und derselben Richtung erstrecken, jeder Ast alle folgenden, d. h. die Aeste aller Linien von höherer Ordnung, auf einer und derselben Seite von sich liegen hat.

5) Es liegen ferner die beiden Aeste der Linie II) auf entgegengesetzten Seiten der Linie I), d. h. der eine oberhalb, der andere unterhalb dieser Linie; die beiden Aeste der Linie III) auf einerlei Seite der Aeste von II), d. h. beide oberhalb, oder beide unterhalb der Aeste von II); die Aeste von IV) wiederum auf entgegengesetzten Seiten der Aeste von III); und so fort abwechselnd.

6) Ueberhaupt also liegen bei einer Asymptosis von gerader Ordnung irgend zweier Linien die beiden Aeste der einen auf einerlei Seite, und wenn die Ordnung ungerade ist, auf entgegengesetzten Seiten der anderen Linie.

\SecKey{1.1-s92}§. 92. Dies sind die gegenseitigen Lagen, welche bei den sich asymptotisch nähernden Aesten zweier Linien für gewöhnlich stattfinden. Eben so aber, wie bei den Berührungen im endlichen Raume, giebt es auch hier, theils den merkwürdigen Puncten analoge, theils noch andere Fälle, welche von den gewöhnlichen abweichen und daher eine besondere Untersuchung nöthig machen.

Um nur einige dieser Fälle zu erörtern, so sei erstlich nächst \(\mathfrak{a}=0\) zugleich \(\mathfrak{c}\mathfrak{C}=0\), wie in \Go{or-1.1-s78}{§. 78}, und man erhält:
\[\begin{aligned} &\mathfrak{B}'\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B},\quad \mathfrak{B}_{\prime}\equiv\mathfrak{a}\mathfrak{A}-\mathfrak{b}i\mathfrak{B}, \\ &\mathfrak{D}'\equiv\mathfrak{b}\mathfrak{B}'+\mathfrak{d}i^{2}\mathfrak{D},\quad \mathfrak{D}_{\prime}\equiv\mathfrak{b}\mathfrak{B}_{\prime}+\mathfrak{d}i^{2}\mathfrak{D}. \end{aligned}\]

\Figs{\OneFig{MB1_113.21}{21}}
Hier liegen also die Puncte \(\mathfrak{B}'\), \(\mathfrak{B}_{\prime}\) (\Go{or-fig-MB1_113.21}{Fig. 21}) eben so wie vorhin, von ihnen aber \(\mathfrak{D}'\), \(\mathfrak{D}_{\prime}\) zugleich nach \(\mathfrak{D}\) hin oder von \(\mathfrak{D}\) abwärts, also immer auf einerlei Seite der Geraden \(\mathfrak{A}\mathfrak{B}\), und von \(\mathfrak{B}'\), \(\mathfrak{B}_{\prime}\) in Abständen, die gegen \(\mathfrak{B}'\mathfrak{D}\), \(\mathfrak{B}_{\prime}\mathfrak{D}\) unendlich klein von der zweiten \NFolio{MB1}{114}Ordnung sind. Die Curve durch \(\mathfrak{D}'\) und \(\mathfrak{D}_{\prime}\) hat demnach zwei unendliche Aeste, die zwar ebenfalls nach entgegengesetzten Richtungen laufen, aber auf ein und derselben Seite ihrer geradlinigen Asymptote \(\mathfrak{A}\mathfrak{B}\) liegen und mit dieser eine Asymptosis der zweiten Ordnung bilden.

Sei zweitens \(\mathfrak{a}=0\) und nächstdem \(\mathfrak{b}\mathfrak{B}=0\), wie in \Go{or-1.1-s79}{§. 79}. In diesem Falle kommt:
\[\begin{gathered} \mathfrak{C}'\equiv\mathfrak{C}_{\prime}\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i^{2}\mathfrak{C}, \\ \mathfrak{D}'\equiv\mathfrak{c}\mathfrak{C}'+\mathfrak{d}i\mathfrak{D},\quad \mathfrak{D}_{\prime}\equiv\mathfrak{c}\mathfrak{C}'-\mathfrak{d}i\mathfrak{D}. \end{gathered}\]

Man ziehe daher durch \(\mathfrak{C}\) (\Go{or-fig-MB1_114.22}{Fig. 22}) eine Gerade, parallel mit der durch \(\mathfrak{A}\) bestimmten Richtung, so fallen darin die Puncte \(\mathfrak{C}'\), \(\mathfrak{C}_{\prime}\) in einen zusammen, der um ein Unendlichgrosses der zweiten Ordnung entfernt liegt. Von diesem Puncte stehen die Puncte \(\mathfrak{D}'\), \(\mathfrak{D}_{\prime}\), der eine nach \(\mathfrak{D}\) zu, der andere von \(\mathfrak{D}\) abwärts, in Entfernungen, die gegen \(\mathfrak{C}'\mathfrak{D}\) unendlich klein von der ersten Ordnung, also an sich unendlich gross von der ersten Ordnung sind. Die Abstände der Puncte \(\mathfrak{D}'\), \(\mathfrak{D}_{\prime}\) von \(\mathfrak{A}\mathfrak{C}\) sind folglich unendlich klein von der ersten Ordnung. Die Curve hat hiernach die \(\mathfrak{A}\mathfrak{C}\) zur geradlinigen Asymptote, erstreckt sich zu beiden Seiten derselben und nach einer und derselben Richtung in das Unendliche, und die Asymptosis ist von der Ordnung \(\frac{1}{2}\).

\Figs{\OneFig{MB1_114.22}{22}}
Wenn drittens \(\mathfrak{a}=0\), \(\mathfrak{b}\mathfrak{B}=0\) und, wie in \Go{or-1.1-s80}{§. 80}, noch \(\mathfrak{d}\mathfrak{D}=0\) ist, so wird:
\[\begin{gathered} \mathfrak{C}'\equiv\mathfrak{C}_{\prime}\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i^{2}\mathfrak{C}, \\ \mathfrak{E}'\equiv\mathfrak{E}_{\prime}\equiv\mathfrak{c}\mathfrak{C}'+\mathfrak{e}i^{2}\mathfrak{E}, \\ \mathfrak{F}'\equiv\mathfrak{e}\Sic{33}\mathfrak{E}'+\mathfrak{f}i^{3}\mathfrak{F},\quad \mathfrak{F}_{\prime}\equiv\mathfrak{e}\Sic{34}\mathfrak{E}'-\mathfrak{f}i^{3}\mathfrak{F}. \end{gathered}\]

In der Geraden \(\mathfrak{A}\mathfrak{C}\) (\Go{or-fig-MB1_114.23}{Fig. 23}) liegt demnach der Punct \(\mathfrak{C}'\) um ein Unendlichgrosses der zweiten Ordnung entfernt; in der Geraden \(\mathfrak{C}'\mathfrak{E}\) steht der Punct \(\mathfrak{E}'\) von \(\mathfrak{C}'\) um ein gegen \(\mathfrak{C}'\mathfrak{E}\) Unendlichkleines der zweiten Ordnung ab, und in der Geraden \(\mathfrak{E}'\mathfrak{F}\) die Puncte \(\mathfrak{F}'\), \(\mathfrak{F}_{\prime}\) von \(\mathfrak{E}'\) zu beiden Seiten um ein gegen \(\mathfrak{E}'\mathfrak{F}\) Unendlichkleines der dritten Ordnung. Wie hieraus ersichtlich, hat also die Curve zwei unendliche Aeste, die nach einerlei Richtung sich erstrecken und auf einerlei Seite ihrer geradlinigen Asymptote \(\mathfrak{A}\mathfrak{C}\) liegen. Die Asymptosis aber ist von der ersten Ordnung.

\Figs{\OneFig{MB1_114.23}{23}}
\SecKey{1.1-s93}\NFolio{MB1}{115}§. 93. In den beiden letzteren Fällen, wo \(\mathfrak{a}\) und \(\mathfrak{b}\mathfrak{B}\) zugleich gleich \(0\) sind, kann die Summe der Coefficienten, \(p+q+r\), nicht den blossen Factor \(v-v'\) haben, sondern muss das Quadrat desselben enthalten. Kommt aber der Factor \(v-v'\) quadratisch vor, so ist im Allgemeinen nur \(\mathfrak{a}=0\) und \(\mathfrak{b}=0\), nicht auch \(\mathfrak{b}\mathfrak{B}=0\), sondern \(\mathfrak{B}\) ein unendlich entfernter Punct, folglich die Asymptote \(\mathfrak{A}\mathfrak{B}\) eine unendlich entfernte Gerade, und daher nicht construirbar. Um aber auch hier zu finden, wie sich die Curve in das Unendliche ausdehnt, setze man:
\[\mathfrak{b}\mathfrak{B}+\mathfrak{c}i\mathfrak{C}\equiv Q',\quad \mathfrak{b}\mathfrak{B}-\mathfrak{c}i\mathfrak{C}\equiv Q_{\prime},\]
so wird, weil \(\mathfrak{b}=0\):
\[\mathfrak{C}'\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i^{2}Q',\quad \mathfrak{C}_{\prime}\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i^{2}Q_{\prime}.\]

Hiernach sind \(Q'\) und \(Q_{\prime}\) (\Go{or-fig-MB1_115.24}{Fig. 24}) zwei Puncte, die unendlich entfernt nach entgegengesetzten Richtungen in \(\mathfrak{B}\mathfrak{C}\) liegen (\Go{or-1.1-s90}{§. 90}). Denkt man sich ferner durch \(Q'\) und \(Q_{\prime}\) zwei Parallelen nach der durch \(\mathfrak{A}\) bestimmten Richtung gezogen, so liegen in diesen die Puncte \(\mathfrak{C}'\) und \(\mathfrak{C}_{\prime}\) von \(Q'\) und \(Q_{\prime}\) in unendlichen Entfernungen der zweiten Ordnung und nach einerlei Seite zu. Die Curve II), und so auch jede der folgenden, hat daher zwei unendliche Aeste, die nach einer und derselben, durch \(\mathfrak{A}\) bestimmten, Richtung fortgehen und sich dabei immer weiter von einander entfernen, so dass, wenn ihre Länge ein Unendliches der zweiten Ordnung geworden ist, ihr gegenseitiger Abstand ein Unendliches der ersten Ordnung beträgt.

\Figs{\OneFig{MB1_115.24}{24}}
Nennen wir nun, wie gewöhnlich, unter allen den Linien, welche sich einer vorgegebenen Linie asymptotisch nähern, die einfachste vorzugsweise die Asymptote, so ist es im gegenwärtigen Falle die Linie der zweiten Ordnung:
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x^{2}\mathfrak{C}.\]
Weil \(\mathfrak{a}\) und \(\mathfrak{b}=0\) sind, so ist in ihrem Ausdrucke die Summe der Coefficienten gleich \(\mathfrak{c}x^{2}\), und folglich sie selbst eine Parabel. Vergl. \Go{or-1.1-s62}{§. 62} und \Go{or-1.1-s63}{63}.

\SecKey{1.1-s94}\NFolio{MB1}{116}§. 94. Schon aus der Erläuterung dieser wenigen Fälle wird man hinreichend abnehmen können, wie man in allen anderen zu verfahren hat. Ich begnüge mich daher, folgende allgemeine Resultate noch beizufügen.

1) Jeder reelle Werth der Veränderlichen, durch welchen die Summe der Coefficienten null wird, giebt ein Paar unendliche Aeste zu erkennen. Eine Curve hat demnach so viel dieser Paare, als wie viel reelle und ungleiche Factoren in der Coefficientensumme enthalten sind.

2) Die zwei Aeste eines Paares erstrecken sich entweder nach entgegengesetzten Richtungen, oder nach einer und derselben, je nachdem die Potenz des ihnen zugehörigen Factors ungerade oder gerade ist.

3) Um für eines dieser Paare den Ausdruck der Asymptote zu erhalten, substituire man, wenn \((v-v')^{m}\) der zugehörige Factor ist, \(x+v'\) für \(v\) in dem Ausdrucke der Curve, und unterdrücke sodann alle Potenzen von \(x\), welche die \(m\)te übertreffen. Die Coefficientensumme im Ausdrucke der Asymptote ist hiernach gleich \(x^{m}\) in eine Constante multiplicirt, und folglich die Asymptote im Allgemeinen eine Linie der \(m\)ten Ordnung, d. h. ihre Ordnung ist dem Exponenten des zugehörigen Factors gleich. Auch kann sie nicht mehr als ein Paar unendlicher Aeste haben, weil ihre Coefficientensumme nur den Factor \(x\), und keinen anderen enthält.

\ShortRule
\Head{\HeadMark{1.1-h557}{Siebentes Capitel. Von Ausdrücken krummer Linien im Raume}Siebentes Capitel.\NL Von Ausdrücken krummer Linien im Raume.}
\SecKey{1.1-s95}§. 95. Die allgemeine Form des Ausdrucks für eine Linie im Raume ist:
\[pA+qB+rC+sD,\]
wo die Coefficienten \(p\), \(q\), \(r\), \(s\) Functionen einer Veränderlichen \(v\) sind. Vergl. \Go{or-1.1-s33}{§. 33} und \Go{or-1.1-s57}{§. 57}.

Die in \Go{or-1.1-s66}{§. 66} gemachten Annahmen, dass die Coefficienten ganze rationale Functionen von \(v\) seien, dass sie keinen ihnen allen gemeinschaftlichen \NFolio{MB1}{117}Factor haben, und dass der höchste Grad, in welchem die Potenzen von \(v\) im Ausdrucke vorkommen, durch Einführung einer anderen Veränderlichen auf keinen niedrigeren gebracht werden könne, wollen wir auch hier festsetzen, und eben so wie dort die Linien nach der höchsten Potenz von \(v\) in Ordnungen eintheilen.

Bei den Linien der ersten Ordnung sind also \(p\), \(q\), \(r\), \(s\) bloss lineäre Functionen von \(v\), und folglich die Linien selbst Gerade (\Go{or-1.1-s45}{§. 45}).

Der allgemeine Ausdruck für eine Linie der zweiten Ordnung ist:
\[\begin{gathered} (a+a'v+a''v^{2})A+(b+b'v+b''v^{2})B+(c+c'v+c''v^{2})C \\ +(d+d'v+d''v^{2})D. \end{gathered}\]

Zu diesen Coefficienten kommen bei Linien der dritten Ordnung resp. die Glieder \(a'''v^{3}\), \(b'''v^{3}\), \(c'''v^{3}\), \(d'''v^{3}\) hinzu; u. s. f. bei Linien noch höherer Ordnungen.

\Sp{Zusätze}. \emph{a}) Setzt man in dem Ausdrucke einer Linie der \(n\)ten Ordnung den einen der vier Coefficienten, z. B. \(s\), gleich \(0\), und substituirt die daraus für \(v\) hervorgehenden Werthe, deren Anzahl höchstens gleich \(n\) sein kann, der Reihe nach in den drei übrigen Coefficienten \(p\), \(q\), \(r\), so erhält man die Durchschnitte der Linie mit der Fundamentalebene \(ABC\). Eine Linie der \(n\)ten Ordnung kann demnach von einer der Fundamentalebenen, und so auch von jeder anderen Ebene, in höchstens \(n\) Puncten geschnitten werden. Denn durch Veränderung der Fundamentalpuncte kann man jede beliebige Ebene zu einer Fundamentalebene machen, und man begreift eben so leicht, wie in \Go{or-1.1-s67}{§. 67}, dass auch hier bei Annahme anderer Fundamentalpuncte die Ordnung der Linie ungeändert bleibt.

\emph{b}) So wie überhaupt eine Gerade, welche durch den Punct
\[pA+qB+rC+sD\]
und einen der Fundamentalpuncte, z. B. \(A\), gelegt wird, die entgegenstehende Fundamentalebene \(BCD\) im Puncte
\[qB+rC+sD\]
trifft, so wird hier, wo \(p\), \(q\), \(r\), \(s\) Functionen einer Veränderlichen sind, die Kegelfläche, deren leitende Linie
\[pA+qB+rC+sD,\]
und deren Spitze \(A\) ist, die Ebene \(BCD\) in der Curve
\[qB+rC+sD\]
schneiden. Und umgekehrt, beschreibt man in den vier Fundamentalebenen die Curven
\[qB+rC+sD,\quad rC+sD+pA,\ldots,\] \NFolio{MB1}{118}so kann man sich die Curve
\[pA+qB+rC+sD\]
als den Durchschnitt je zweier der vier Kegelflächen vorstellen, deren leitende Linien jene Curven in den Fundamentalebenen, und deren Spitzen die entgegenstehenden Fundamentalpuncte sind.

\SecKey{1.1-s96}§. 96. Ganz auf die Weise, wie in \Go{or-1.1-s61}{§. 61} und \Go{or-1.1-s71}{§. 71}, lässt sich der Ausdruck einer Linie im Raume durch Zusammennahme derjenigen Glieder, in welchen \(v\) in derselben Potenz vorkommt, in eine Reihe umgestalten, deren Gliederzahl der um die Einheit vermehrten Ordnungszahl der Linie gleich ist. Setzt man nämlich:
\[\begin{aligned} aA+bB+cC+dD&=a_{\prime}A_{\prime}, \\ a'A+b'B+c'C+d'D&=b_{\prime}B_{\prime}, \\ a''A+b''B+c''C+d''D&=c_{\prime}C_{\prime}, \end{aligned}\]
u. s. w., so wird der Ausdruck für die Linien der ersten Ordnung:
\[a_{\prime}A_{\prime}+b_{\prime}vB_{\prime},\]
der zweiten Ordnung:
\[a_{\prime}A_{\prime}+b_{\prime}vB_{\prime}+c_{\prime}v^{2}C_{\prime},\]
der dritten Ordnung:
\[a_{\prime}A_{\prime}+b_{\prime}vB_{\prime}+c_{\prime}v^{2}C_{\prime}+d_{\prime}v^{3}D_{\prime},\]
der vierten Ordnung:
\[a_{\prime}A_{\prime}+\ldots+d_{\prime}v^{3}D_{\prime}+e_{\prime}v^{4}E_{\prime}\]
u. s. w.

Wir sehen hieraus, dass die Linien nicht nur der ersten, sondern auch der zweiten Ordnung im Raume, mit den Linien derselben Ordnungen in einer Ebene einerlei sind, indem auch hier eine Linie der zweiten Ordnung ganz in einer Ebene, in der durch \(A_{\prime}\), \(B_{\prime}\), \(C_{\prime}\) gehenden, enthalten ist. Erst die Linien der dritten und höherer Ordnungen liegen im Allgemeinen nicht mehr in einer Ebene.

Der letztgefundene Ausdruck für die Linien der dritten Ordnung
\[a_{\prime}A_{\prime}+b_{\prime}vB_{\prime}+c_{\prime}v^{2}C_{\prime}+d_{\prime}v^{3}D_{\prime}\]
zeichnet sich vor den folgenden höherer Ordnungen dadurch aus, dass man die vier in ihm vorkommenden Puncte zugleich als die vier Fundamentalpuncte des Raums nehmen kann. Er ist daher zugleich der allgemeine und einfachste Ausdruck für die Linien der dritten Ordnung auf die vier Fundamentalpuncte bezogen. Nach \Go{or-1.1-s95}{§. 95}, \emph{b} kann man sich diese Curve als den Durchschnitt zweier \NFolio{MB1}{119}Kegelflächen denken, deren leitende Linien die Linien der zweiten Ordnung
\[a_{\prime}A_{\prime}+b_{\prime}vB_{\prime}+c_{\prime}v^{2}C_{\prime}\text{ und }b_{\prime}B_{\prime}+c_{\prime}vC_{\prime}+d_{\prime}v^{2}D_{\prime},\]
und deren Spitzen resp. \(D_{\prime}\) und \(A_{\prime}\) sind.

Uebrigens können alle diese Ausdrücke in Reihenform vollkommen so, wie in \Go{or-1.1-s71}{§. 71} gezeigt wurde, auch dazu benutzt werden, um die ihnen zugehörigen Curven, und mithin sämmtliche Curven, mit denen wir es hier zu thun haben, durch blosses Ziehen gerader Linien zu construiren. Denn offenbar ist die dortige Annahme, dass die Puncte \(A\), \(B\), \(C\), \(D\), \(\ldots\) in einer Ebene liegen, nicht wesentlich nothwendig.

\SecKey{1.1-s97}§. 97. Eben so kann die Lehre von den Berührungen, merkwürdigen Puncten und unendlichen Aesten krummer Linien im Raume ganz auf dieselbe Art behandelt werden, wie dies im vorigen Capitel bei krummen Linien in einer Ebene geschah. Ist nämlich, wie dort, für den Punct, bei welchem der Gang der Curve untersucht werden soll, \(v=v'\), und setzt man demgemäss das veränderliche \(v=v'+x\), wodurch
\[\begin{aligned} p&=p'+\frac{dp'}{dv'}x+\frac{d^{2}p'}{2dv'^{2}}x^{2}+\ldots \\ q&=q'+\frac{dq'}{dv'}x+\frac{d^{2}q'}{2dv'^{2}}x^{2}+\ldots \\ r&=r'+\frac{dr'}{dv'}x+\frac{d^{2}r'}{2dv'^{2}}x^{2}+\ldots \\ s&=s'+\frac{ds'}{dv'}x+\frac{d^{2}s'}{2dv'^{2}}x^{2}+\ldots \end{aligned}\]
wird; setzt man ferner
\[\begin{gathered} p'A+q'B+r'C+s'D=\mathfrak{a}\mathfrak{A}, \\ \frac{dp'}{dv'}A+\frac{dq'}{dv'}B+\frac{dr'}{dv'}C+\frac{ds'}{dv'}D=\mathfrak{b}\mathfrak{B}, \\ \frac{d^{2}p'}{2dv'^{2}}A+\frac{d^{2}q'}{2dv'^{2}}B+\frac{d^{2}r'}{2dv'^{2}}C+\frac{d^{2}s'}{2dv'^{2}}D=\mathfrak{c}\mathfrak{C}, \end{gathered}\]
u. s. w., so verwandelt sich der Ausdruck der Curve
\[pA+qB+rC+sD\]
in die nämliche Reihe, wie in \Go{or-1.1-s73}{§. 73}:
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x^{2}\mathfrak{C}+\mathfrak{d}x^{3}\mathfrak{D}+\ldots \tag{\(N\)}\]

Insbesondere geht daraus hervor, dass alles, was dort von den berührenden Linien der ersten und zweiten Ordnung, so wie von den merkwürdigen Puncten gesagt wurde, als wobei nur die zwei \NFolio{MB1}{120}oder drei ersten Glieder der Reihe zu berücksichtigen waren, hier wörtliche Anwendung findet. Denn die diesen zwei oder drei Gliedern zugehörigen Puncte sind, wie immer, in einer Geraden oder in einer Ebene enthalten.

\SecKey{1.1-s98}§. 98. Der Ausdruck für die geradlinige Tangente an eine Curve im Raume ist daher \(\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}\), und wenn man darin für \(\mathfrak{a}\mathfrak{A}\) und \(\mathfrak{b}\mathfrak{B}\) ihre Werthe substituirt:
\[(p'+\frac{dp'}{dv'}x)A+(q'+\frac{dq'}{dv'}x)B+(r'+\frac{dr'}{dv'}x)C+(s'+\frac{ds'}{dv'}x)D.\]

Eben so ist
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x^{2}\mathfrak{C}\]
der Ausdruck für die Linie der zweiten Ordnung, welche mit der Curve eine Berührung der zweiten Ordnung bildet, d. h. drei auf einander folgende Puncte mit der Curve gemein hat (\Go{or-1.1-s83}{§. 83}). Dasselbe wird folglich auch von der Ebene \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) gelten, in welcher diese Linie enthalten ist. Unter allen durch \(\mathfrak{A}\mathfrak{B}\) gelegten und mithin die Curve berührenden Ebenen ist daher die Ebene \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) diejenige, welche sich der Curve am meisten anschliesst. Denn sie geht durch drei auf einander folgende Puncte der Curve, während jede andere Ebene durch \(\mathfrak{A}\mathfrak{B}\) nur zwei auf einander folgende Puncte, und jede der übrigen durch \(\mathfrak{A}\) gelegten Ebenen nur den einen Punct \(\mathfrak{A}\) mit der Curve gemein hat.

Man nennt diese Ebene \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) \Sp{die Krümmungsebene}. Da sie erhalten wird, indem drei Durchschnittspuncte der Curve mit einer Ebene sich bis zum Zusammenfallen einander nähern, so erhellet eben so, wie in \Go{or-1.1-s85}{§. 85}, dass die Curve sich von der einen Seite dieser Ebene auf die andere wendet, während sie bei bloss berührenden Ebenen auf einerlei Seite bleibt.

Der Ausdruck für die Krümmungsebene ist
\[\mathfrak{A}+x\mathfrak{B}+y\mathfrak{C},\]
oder wenn man für \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) die ihnen proportionalen Ausdrücke setzt:
\[\begin{gathered} (p'+\frac{dp'}{dv'}x+\frac{d^{2}p'}{dv'^{2}}y)A+(q'+\frac{dq'}{dv'}x+\frac{d^{2}q'}{dv'^{2}}y)B \\ +(r'+\frac{dr'}{dv'}x+\frac{d^{2}r'}{dv'^{2}}y)C+(s'+\frac{ds'}{dv'}x+\frac{d^{2}s'}{dv'^{2}}y)D. \end{gathered}\]

\Sp{Beispiel}. Machen wir hiervon eine Anwendung auf den oben gefundenen Ausdruck für die Linien der dritten Ordnung:
\[aA+bvB+cv^{2}C+dv^{3}D.\]

\NFolio{MB1}{121}Die Tangente derselben in dem Puncte, wo \(v=v'\) ist, hat den Ausdruck:
\[aA+b(v'+x)B+c(v'^{2}+2v'x)C+d(v'^{3}+3v'^{2}x)D.\]

Für den Punct, wo diese Tangente die Fundamentalebene \(ABC\) schneidet, ist der Coefficient von \(D\) gleich \(0\), also \(x=-\frac{1}{3}v'\), folglich der Punct selbst:
\[3aA+2bv'B+cv'^{2}C. \tag{\(K'\)}\]

Sein Ort ist demnach eine Linie der zweiten Ordnung. --- Für den Durchschnitt der Tangente mit der Fundamentalebene \(BCD\) ist \(x=\infty\) zu setzen, und daher dieser Punct
\[bB+2cv'C+3dv'^{2}D, \tag{\(L'\)}\]
also gleichfalls in einer Linie der zweiten Ordnung begriffen.

Dies giebt uns, wenn wir die Linien
\[aA+bvB+cv^{2}C\text{ und }bB+cvC+dv^{2}D\]
kürzlich mit \(K\) und \(L\) bezeichnen, folgenden Satz:

\emph{Seien \(K\) und \(L\)} (\Go{or-fig-MB1_121.25}{Fig. 25}) \emph{zwei Linien der zweiten Ordnung, welche in zwei verschiedenen Ebenen liegen, aber eine gemeinschaftliche Tangente haben, welche die Linie \(K\) im Puncte \(C\), und \(L\) in \(B\) berühre. Man ziehe von \(B\) noch eine zweite Tangente, \(BA\), an \(K\), und von \(C\) noch eine zweite, \(CD\), an \(L\), wo \(A\) und \(D\) die resp. Berührungspuncte sind. Lässt man nun zwei Kegelflächen entstehen, welche \(D\) und \(A\) zu Spitzen, \(K\) und \(L\) aber zu leitenden Linien haben, so wird eine an die Durchschnittscurve dieser Kegelflächen berührend gelegte und daran fortbewegte Gerade in den Ebenen \(ABC\) und \(BCD\) wiederum zwei Linien der zweiten Ordnung \(K'\) und \(L'\) beschreiben, welche, eben so wie \(K\) und \(L\), die \(AB\), \(BC\) in \(A\), \(C\) und die \(BC\), \(CD\) in \(B\), \(D\) berühren.}

\Figs{\OneFig{MB1_121.25}{25}}
Auch findet dabei noch die Merkwürdigkeit statt, dass die Linie \(K'\) bloss von \(K\) abhängig ist, also dieselbe bleibt, wie auch die Gestalt und Ebene der die \(BC\) in \(B\) berührenden Linie der zweiten Ordnung \(L\) geändert werden mag, und dass eben so \(L'\) allein durch \(L\), nicht durch \(K\), bestimmt wird.

Der Ausdruck für die Krümmungsebene an die Curve
\[aA+..+dv^{3}D\]
findet sich
\[aA+b(v'+x)B+c(v'^{2}+2v'x+2y)C+d(v'^{3}+3v'^{2}x+6v'y)D.\]

\NFolio{MB1}{122}Setzt man hierin den Coefficient\Sic{35} von \(D\) gleich \(0\), und eliminirt damit \(y\) aus dem Coefficienten von \(C\), so kommt der Ausdruck für die Durchschnittslinie der Krümmungsebene mit \(ABC\):
\[aA+b(v'+x)B+c(\frac{2}{3}v'^{2}+v'xC)\Sic{36},\]
oder, wenn man \(x=\frac{2}{3}z-\frac{1}{3}v'\) setzt:
\[3aA+2b(v'+z)B+c(v'^{2}+2v'z)C.\]

Um den Durchschnitt der Krümmungsebene mit \(BCD\) zu finden, hat man im Ausdrucke derselben \(x\) und \(y=\infty\) zu setzen. Hierdurch verschwinden alle von \(x\) und \(y\) freien Glieder, und es kommt, wenn man \(\frac{y}{x}\) zur Veränderlichen nimmt und gleich \(z\) setzt:
\[bB+2c(v'+z)C+3d(v'^{2}+2v'z)D.\]

Man bemerkt leicht, dass diese Ausdrücke für die Durchschnittslinien zugleich die Ausdrücke für die an die Linien \(K'\) und \(L'\) gezogenen Tangenten sind. Der geometrische Grund hiervon liegt darin, dass die Krümmungsebene durch drei auf einander folgende Puncte und mithin durch zwei aufeinander folgende Tangenten geht, dass also ihr Durchschnitt mit irgend einer anderen Ebene immer die Linie berührt, welche die an der Curve sich fortbewegende Tangente in dieser anderen Ebene beschreibt.

\SecKey{1.1-s99}§. 99. Curven im Raume sind im Allgemeinen von doppelter Krümmung. Die eine Krümmung besteht, wie bei Curven in einer Ebene, darin, dass die durch je zwei auf einander folgende Puncte der Curve gezogene Gerade, die Tangente, ihre Lage fortwährend ändert. Die andere offenbart sich dadurch, dass die durch je drei folgende Puncte der Curve gelegte Ebene, die Krümmungsebene, für jeden Punct der Curve eine andere ist.

Eben so aber, wie bei Curven in einer Ebene es Stellen giebt, wo die Tangente für zwei oder mehrere auf einander folgende Puncte dieselbe bleibt, so können auch bei Curven im Raume nicht allein in Bezug auf die Tangente, sondern auch rücksichtlich der Krümmungsebene dergleichen Stellen vorkommen, Stellen also, wo vier oder noch mehrere Puncte hinter einander in einer und derselben Ebene liegen. Dies wird der Fall sein, wenn in der Reihe (\(N\)) das Glied \(\mathfrak{d}\mathfrak{D}\) oder noch mehrere der unmittelbar darauf folgenden Glieder wegfallen.

Um nur den einfachsten dieser Fälle zu betrachten, so sei für einen gewissen Werth von \(v'\), \(\mathfrak{d}\mathfrak{D}=0\), also
\[d^{3}p'=d^{3}q'=d^{3}r'=d^{3}s'=0.\] \NFolio{MB1}{123}Bedienen wir uns wiederum der in \Go{or-1.1-s84}{§. 84} ff. angewendeten Methode, so ergiebt sich \(\mathfrak{A}'\), \(\mathfrak{A}''\) wie dort, und
\[\mathfrak{A}'''\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i''\mathfrak{B}+\mathfrak{c}i''(i''-i)\mathfrak{C}.\]
Mithin ist noch dieser Punct in der Ebene \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) oder \(\mathfrak{A}\mathfrak{A}'\mathfrak{A}''\) enthalten. Ursprünglich wird also hier die Curve in vier Puncten hintereinander von der Ebene geschnitten, und der vorangehende und nachfolgende Theil der Curve liegen mithin auf einerlei Seite sowohl dieser als auch der nachherigen Krümmungsebene. In \Sp{Monge} \emph{Application de l'Analyse à la Géometrie\Sic{37}, partie II} pag. 363 heisst eine solche Stelle der Curve \emph{point de simple inflexion.}

Wenn \(\mathfrak{c}\mathfrak{C}=0\), also
\[d^{2}p'=d^{2}q'=d^{2}r'=d^{2}s'=0\]
ist, so liegen, wie in \Go{or-1.1-s86}{§. 86}, die drei Puncte \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{A}''\) in einer Geraden (\(\mathfrak{A}\mathfrak{B}\)), folglich ebenfalls die vier Puncte \(\mathfrak{A}\), .., \(\mathfrak{A}'''\) in einer Ebene (\(\mathfrak{A}\mathfrak{B}\mathfrak{D}\)). Da hiermit beide Krümmungen der Curve zugleich wegfallen, so nennt \Sp{Monge} a. a. O. einen solchen Punct \emph{point de double inflexion.} Auch hier wird übrigens die Curve auf derselben Seite der Krümmungsebene bleiben.

\SecKey{1.1-s100}§. 100. Rücksichtlich der unendlichen Aeste haben wir bei Curven im Raume zu dem, was von \Go{or-1.1-s89}{§. 89} bis \Go{or-1.1-s94}{94} bei Curven in einer Ebene darüber gesagt wurde, und welches auch hier vollkommene Anwendung findet, noch Folgendes hinzuzufügen. Je weiter sich eine Curve in das Unendliche erstreckt, desto mehr wird sie zugleich ihrer Asymptote parallel, so dass in dem Unendlichen selbst Curve und Asymptote als zwei Parallelen angesehen werden können. Bei Linien von doppelter Krümmung kann man daher noch die Ebene dieser zwei Parallelen zu wissen verlangen. Offenbar ist diese Ebene keine andere, als die dortige Krümmungsebene der Curve, und man erhält folglich ihren Ausdruck, wenn man für den Werth von \(v\), welcher den unendlich entfernten Punct giebt, den Ausdruck der Krümmungsebene \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) entwickelt.

Denken wir uns demnach die Ebene \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) für den unendlich entfernten Punct \(\mathfrak{A}\), so liegen in derselben die in \Go{or-1.1-s90}{§. 90} mit \(\mathfrak{B}'\), \(\mathfrak{B}_{\prime}\) und \(\mathfrak{C}'\), \(\mathfrak{C}_{\prime}\) bezeichneten Puncte; ausserhalb aber die Puncte
\[\mathfrak{D}'\equiv\mathfrak{b}\mathfrak{C}'+\mathfrak{d}i^{2}\mathfrak{D},\quad \mathfrak{D}_{\prime}\equiv\mathfrak{b}\mathfrak{C}_{\prime}+\mathfrak{d}i^{2}\mathfrak{D},\]
und diesen Ausdrücken zufolge beide auf einerlei Seite der Ebene; woraus wir nachstehenden Schluss ziehen:

Je mehr zwei zusammengehörige Aeste einer Linie von doppelter Krümmung sich ihrer Asymptote nähern, desto mehr nähern sie sich zugleich einer durch die Asymptote gehenden Ebene dergestalt, dass \NFolio{MB1}{124}im gewöhnlichen Falle beide Aeste auf einerlei Seite dieser Ebene liegen, und von ihr um ein Unendlichkleines der zweiten Ordnung abstehen, wenn sie von der Asymptote selbst um ein Unendlichkleines der ersten Ordnung entfernt sind.

So wie endlich die geradlinige Asymptote für Aeste, welche durch einen quadratischen oder einen noch höheren Factor in der Coefficientensumme angezeigt werden, im Allgemeinen unendlich entfernt liegt und daher nicht construirbar ist (\Go{or-1.1-s93}{§. 93}): eben so kann auch die asymptotische Krümmungsebene nicht construirt werden, wenn der den Aesten zugehörige Factor in der dritten oder einer noch höheren Potenz vorkommt. Denn alsdann sind mit \(\mathfrak{a}\) zugleich \(\mathfrak{b}\) und \(\mathfrak{c}=0\), folglich nächst \(\mathfrak{A}\) zugleich \(\mathfrak{B}\) und \(\mathfrak{C}\) unendlich entfernte Puncte.

\ShortRule
\Head{\HeadMark{1.1-h596}{Achtes Capitel. Von Ausdrücken für krumme Flächen}Achtes Capitel.\NL Von Ausdrücken für krumme Flächen.}
\SecKey{1.1-s101}§. 101. Der Ausdruck
\[pA+qB+rC+sD\]
gehört im Allgemeinen einer Fläche an, wenn seine Coefficienten Functionen zweier Veränderlichen \(v\) und \(w\) sind. In der That, giebt man der einen Veränderlichen \(w\) irgend einen bestimmten Werth, so erhält man den Ausdruck für eine Linie. Alle die Linien aber, welche entstehen, indem man dem \(w\) nach und nach alle möglichen Werthe beilegt, bilden im Allgemeinen eine Fläche. --- Ich sage: im Allgemeinen. Denn lassen sich die Coefficienten als Functionen einer und derselben Function zweier Veränderlichen darstellen, so gehört der Ausdruck offenbar einer Linie und nur scheinbar einer Fläche an. So verwandelt sich z. B. der Ausdruck:
\[w^{3}A+w^{2}vB+wv^{2}C+v^{3}D,\]
wenn man \(\frac{v}{w}=x\) setzt, in:
\[A+xB+x^{2}C+x^{3}D.\]

\NFolio{MB1}{125}Ein Beispiel für den Ausdruck einer Fläche haben wir an dem bereits in \Go{or-1.1-s49}{§. 49} gefundenen Ausdrucke für die Ebene, wo die Coefficienten lineäre Functionen von \(v\) und \(w\) sind. Kommen höhere Potenzen der Veränderlichen vor, so wird der Ausdruck im Allgemeinen für eine krumme Fläche gelten.

\SecKey{1.1-s102}§. 102. Die Flächen, in deren Ausdrücken die Coefficienten ganze rationale Functionen von \(v\) und \(w\) sind, kann man, gleich den Linien (\Go{or-1.1-s66}{§. 66} und \Go{or-1.1-s95}{§. 95}), nach den höchsten in den Coefficienten vorkommenden Dimensionen von \(v\) und \(w\) in Ordnungen eintheilen. Es wird dabei, wie dort, vorausgesetzt, dass die Coefficienten keinen ihnen allen gemeinschaftlichen Factor haben, dass die höchste Dimension der Veränderlichen durch Einführung anderer Veränderlichen nicht auf einen niedrigeren Grad gebracht werden kann, und dass überdies die Coefficienten nicht Functionen von einer und derselben Function der beiden Veränderlichen sind. Doch will ich mich gegenwärtig bei dieser Eintheilung der Flächen in Ordnungen nicht aufhalten und nur bemerken, dass die Ordnung, welche einer Fläche ihrem \Sp{Ausdrucke} nach zukommt, im Allgemeinen niedriger ist, als diejenige, zu welcher sie ihrer \Sp{Gleichung} nach gehört. Wir werden dieses sogleich bei den Ausdrücken für die Flächen der zweiten Ordnung zu sehen Gelegenheit haben, wo
\[a+a'v+a''w+a'''v^{2}+a^{\mathrm{IV}}vw+a^{\mathrm{V}}w^{2}\]
die allgemeine Form der Coefficienten ist.

\SecKey{1.1-s103}§. 103. \Sp{Zusätze}. \emph{a}) Wenn man in dem Ausdrucke für eine Fläche den Coefficienten des einen der vier Fundamentalpuncte gleich \(0\) setzt, und mittelst dieser Gleichung die eine der beiden Veränderlichen aus den drei übrigen Coefficienten eliminirt, so erhält man den Ausdruck für die Linie, in welcher die Fläche von der durch die drei übrigen Fundamentalpuncte gehenden Fundamentalebene geschnitten wird. Sei z. B. der Ausdruck für die Fläche der zweiten Ordnung gegeben:
\[A+vB+vwC+(v^{2}-w)D, \tag{\(A\)}\]
und werde der Durchschnitt dieser Fläche mit der Fundamentalebene \(ABC\) verlangt. --- Man setze den Coefficienten von \(D\),
\[v^{2}-w=0,\]
also \(w=v^{2}\), und man erhält:
\[A+vB+w^{3}\Sic{38}C,\]
als den Ausdruck für die gesuchte Linie, welche hiernach von der \NFolio{MB1}{126}dritten Ordnung auch im gewöhnlichen Sinne ist (\Go{or-1.1-s70}{§. 70} zu Ende). Da aber der Schnitt einer Ebene mit einer Fläche der zweiten Ordnung im gewöhnlichen Sinne immer eine Linie der zweiten Ordnung hervorbringt, so muss jene Fläche, die ihrem Ausdrucke nach von der zweiten Ordnung war, ihrer Gleichung nach zu einer höheren zu zählen sein.

\emph{b}) Um die Puncte zu finden, in denen eine der Fundamentallinien von einer Fläche geschnitten wird, setze man in dem Ausdrucke der letzteren die Coefficienten der beiden anderen nicht in jener Fundamentallinie liegenden Fundamentalpuncte, jeden für sich, gleich \(0\), und substituire die aus diesen zwei Gleichungen hervorgehenden Werthe der beiden Veränderlichen in dem Ausdrucke.

\emph{c}) Setzt man die Coefficienten dreier Fundamentalpuncte, jeden für sich, gleich \(0\), und kann man für \(v\) und \(w\) Werthe finden, welche diesen drei Gleichungen zugleich Genüge leisten, oder, was dasselbe ist, gelangt man durch Elimination von \(v\) und \(w\) aus diesen Gleichungen zu einer identischen Gleichung, so geht die Fläche durch den vierten Fundamentalpunct.

\emph{d}) Sind zwei der vier Coefficienten, z. B. \(q\) und \(r\), Functionen der beiden Veränderlichen, und die beiden anderen constant, hat also der Ausdruck die Form:
\[aA+qB+rC+dD,\]
so kann man \(q\) und \(r\) für die beiden Veränderlichen selbst nehmen, und der Ausdruck gehört einer durch die Fundamentallinie \(BC\) und den Punct \(aA+dD\) gelegten Ebene an, was auch \(q\) und \(r\) für Functionen von \(v\) und \(w\) sein mögen.

\emph{e}) Wenn die Coefficienten dreier Fundamentalpuncte Functionen von der einen Veränderlichen allein sind, so kann man den Coefficienten des vierten Fundamentalpunctes für die andere Veränderliche selbst nehmen, und der Ausdruck bezieht sich auf eine Kegelfläche, deren Spitze der vierte Fundamentalpunct ist, und deren leitende Linie das Aggregat der drei ersteren Fundamentalpuncte mit ihren Coefficienten zum Ausdrucke hat.

\emph{f}) Haben die Coefficienten zweier Fundamentalpuncte einen gemeinschaftlichen Factor, so ist daraus zu schliessen, dass die Fundamentallinie, welche die beiden anderen Fundamentalpuncte verbindet, in der Fläche selbst enthalten ist. Denn setzt man diesen gemeinschaftlichen Factor gleich \(0\), und eliminirt damit die eine der beiden Veränderlichen, so erhält man den Ausdruck für die gedachte Fundamentallinie.

So haben z. B. in dem Ausdrucke (\(A\)) sowohl der Coefficient \NFolio{MB1}{127}von \(B\), als der von \(C\) den Factor \(v\). Annullirt man diesen, so kommt: \(A-wD\). Dividirt man ferner den Ausdruck durch \(w\), und setzt \(\frac{1}{w}=t\), so wird er:
\[tA+tvB+vC+(v^{2}t-1)D,\]
und reducirt sich, für \(t=0\), auf \(vC-D\). Die beiden Fundamentallinien \(AD\) und \(CD\) liegen demnach in der Fläche (\(A\)) selbst.

\emph{g}) Haben die Coefficienten dreier Fundamentalpuncte einen gemeinschaftlichen Factor, so reducirt sich durch Nullsetzung dieses Factors der Ausdruck auf den vierten Fundamentalpunct, und die Fläche bildet daselbst eine Art von Kegelspitze.

\ShortRule
\Head{\HeadMark{1.1-h609}{Von der Berührung der Flächen}Von der Berührung der Flächen.}
\SecKey{1.1-s104}§. 104. Nach demselben Verfahren, welches im Vorigen bei Ausdrücken für Linien angewendet wurde, lässt sich auch der Ausdruck für eine Fläche in eine Reihe entwickeln, deren erstes Glied irgend ein gegebener, in der Fläche selbst liegender Punct ist, und deren folgende Glieder nach den Potenzen der beiden Veränderlichen und den Producten aus diesen Potenzen geordnet sind. Alsdann wird sich auf ähnliche Weise, wie bei den Linien, darthun lassen, dass der Anfang dieser Reihe bis mit den Gliedern von der \(m\)ten Ordnung den Ausdruck für eine zweite Fläche darstellt, welche im Allgemeinen von der \(m\)ten Ordnung ist, und mit der ersten Fläche an jenem in ihr gelegenen Puncte eine Berührung der \(m\)ten Ordnung bildet.

Ohne aber die Entwickelung dieser Reihe vorzunehmen, und noch weniger die gegenseitige Lage aller der sich berührenden Flächen in Untersuchung zu ziehen, als wo mit steigender Ordnung eine immer grössere Anzahl zu unterscheidender Fälle sich darbietet, will ich mich nur auf die Berührung der ersten Ordnung, d. i. auf die Berührung mit einer Ebene, beschränken, und zur Bestimmung dieser Ebene von dem Satze ausgehen: dass jeder dem Berührungspuncte unendlich nahe liegende Punct der Fläche sich auch in der berührenden Ebene befindet (oder vielmehr von dieser um ein Unendlichkleines einer höheren Ordnung entfernt ist).

\SecKey{1.1-s105}§. 105. Sei demnach
\[pA+qB+rC+sD\]
der Ausdruck der Fläche, und für den Punct derselben, an welchen \NFolio{MB1}{128}die berührende Ebene gelegt werden soll, sei \(v=v'\), \(w=w'\), also der Punct selbst:
\[\mathfrak{A}\equiv p'A+q'B+r'C+s'D,\]
wenn \(p'\), \(q'\), \(r'\), \(s'\) dieselben Functionen von \(v'\) und \(w'\) vorstellen, welche \(p\), \(q\), \(r\), \(s\) von \(v\) und \(w\) sind.

Bezeichnen ferner \(x\) und \(y\) zwei unendlich kleine, von einander unabhängige Grössen, so wird man den Ausdruck irgend eines dem \(\mathfrak{A}\) unendlich nahen Punctes \(\mathfrak{A}'\) der Fläche erhalten, wenn man in dem vorigen für \(v'\), \(v'+x\), und für \(w'\), \(w'+y\) substituirt. Hierdurch verwandelt sich \(p'\) in
\[p'+\frac{dp'}{dv'}x+\frac{dp'}{dw'}y,\]
u. s. w., und der Ausdruck für \(\mathfrak{A}'\) wird:
\[\begin{gathered} (p'+\frac{dp'}{dv'}x+\frac{dp'}{dw'}y)A+(q'+\frac{dq'}{dv'}x+\frac{dq'}{dw'}y)B \\ +(r'+\frac{dr'}{dv'}x+\frac{dr'}{dw'}y)C+(s'+\frac{ds'}{dv'}x+\frac{ds'}{dw'}y)D. \end{gathered}\]

Nimmt man nun \(x\) und \(y\) nicht bloss unendlich klein, sondern überhaupt als zwei von einander unabhängige, veränderliche Grössen, so ist dieser Ausdruck der Ausdruck einer Ebene, in welcher \(\mathfrak{A}\) und alle jene dem \(\mathfrak{A}\) unendlich nahen Puncte \(\mathfrak{A}'\) begriffen sind, folglich der Ausdruck der die Fläche in \(\mathfrak{A}\) berührenden Ebene.

\SecKey{1.1-s106}§. 106. \Sp{Zusätze}. \emph{a}) Soll die Fläche von einer der Fundamentalebenen, z. B. von \(ABC\), berührt werden, so muss für gewisse Werthe von \(v\) und \(w\), welche wiederum \(v'\) und \(w'\) heissen, in dem Ausdrucke der Berührungsebene der Coefficient von \(D\) immer gleich \(0\) sein, was auch den Veränderlichen \(x\) und \(y\) für Werthe beigelegt werden; es müssen folglich \(s'\), \(\frac{ds'}{dv'}\), \(\frac{ds'}{dw'}\) zugleich gleich \(0\) sein.

Man setze daher \(s\), als eine Function, die für \(v=v'\) und \(w=w'\) verschwinden soll,
\[=b(v-v')+c(w-w'),\]
wo \(b\) und \(c\) (eben so wie die nachherigen \(d\), \(e\), \(\ldots\), \(h\)) beliebige Functionen von \(v\) und \(w\) vorstellen, die für \(v=v'\) und \(w=w'\) im Allgemeinen endliche Werthe erhalten. Hiernach wird
\[\begin{aligned} \frac{ds}{dv}&=(v-v')\frac{db}{dv}+b+(w-w')\frac{dc}{dv}, \\ \frac{ds}{dw}&=(v-v')\frac{db}{dw}+c+(w-w')\frac{dc}{dw}. \end{aligned}\]

\NFolio{MB1}{129}Da nun \(\frac{ds}{dv}\) und \(\frac{ds}{dw}\) für \(v=v'\) und \(w=w'\) ebenfalls null werden sollen, so müssen \(b\) und \(c\) selbst, als worauf sich dann diese Differentialquotienten reduciren, von der Form
\[b(v-v')+c(w-w'),\]
und folglich \(s\) von der Form
\[f(v-v')^{2}+g(v-v')(w-w')+h(w-w')^{2}\]
sein.

\emph{b}) Soll der Berührungspunct der Fläche mit der Fundamentalebene \(ABC\) der Fundamentalpunct \(A\) selbst sein, so müssen in dem Ausdrucke der Fläche, für \(v=v'\) und \(w=w'\), nächst dem Coefficienten von \(D\) auch die Coefficienten von \(B\) und \(C\) verschwinden, also letztere beide von der Form
\[b(v-v')+c(w-w')\]
sein.

Der allgemeine Ausdruck für eine Fläche, welche durch den Fundamentalpunct \(A\) geht und daselbst die Fundamentalebene \(ABC\) zur berührenden hat, ist folglich:
\[\begin{gathered} aA+[b(v-v')+c(w-w')]B+[d(v-v')+e(w-w')]C \\ +[f(v-v')^{2}+g(v-v')(w-w')+h(w-w')^{2}]D, \end{gathered}\]
wo noch der Gleichförmigkeit willen \(a\) für \(p\) geschrieben ist.

\SecKey{1.1-s107}§. 107. Die Berührung einer Fläche mit einer Ebene ist im Allgemeinen von doppelter Beschaffenheit. Um diese zu untersuchen, wollen wir die Fundamentalpyramide, deren Lage stets willkürlich ist, so gestellt annehmen, dass, wie zu Ende des vorigen §., \(ABC\) eine Berührungsebene und \(A\) der Berührungspunct ist. Da nun gegenwärtig bloss der bei \(A\) unmittelbar gelegene Theil der Fläche in Betracht kommt, für \(A\) aber \(v=v'\) und \(w=w'\) ist, so nehmen wir \(v-v'\) und \(w-w'\) als unendlich klein, und lassen demzufolge im letztgefundenen Ausdrucke der Fläche die Buchstaben \(a\), \(b\), \(\ldots\), \(h\) die Constanten selbst bedeuten, in welche die vorhin damit bezeichneten Functionen für \(v=v'\) und \(w=w'\) übergehen. Werden jetzt, noch grösserer Kürze willen, die Coefficienten von \(B\) und \(C\), jeder durch \(a\) dividirt, zu den beiden Veränderlichen erwählt und resp. gleich \(t\) und \(u\) gesetzt, wo daher \(t\) und \(u\) ebenfalls nur unendlich klein zu nehmen sind, so reducirt sich der Coefficient von \(D\) auf die Form
\[it^{2}+ktu+lu^{2},\]
und der Ausdruck wird
\[A+tB+uC+(it^{2}+ktu+lu^{2})D.\]

\NFolio{MB1}{130}Man setze nun:
\[A+tB+uC\equiv Q\text{ und }Q+(it^{2}+ktu+lu^{2})D\equiv P,\]
so ist \(Q\) ein dem Berührungspuncte \(A\) in der Berührungsebene \(ABC\) unendlich nahe liegender Punct, und \(P\) ein Punct der Fläche selbst, der von \(Q\) und mithin von der Berührungsebene um ein Unendlichkleines der zweiten Ordnung nach \(D\) zu, oder von \(D\) abwärts liegt, je nachdem
\[it^{2}+ktu+lu^{2}\]
positiv oder negativ ist.

Hiernach sind im Allgemeinen zwei Fälle zu unterscheiden, nachdem nämlich das Trinomium
\[it^{2}+ktu+lu^{2}\]
zwei imaginäre oder reelle Factoren hat.

Im \Sp{ersten} Falle, wo also \(k^{2}<4il\), behält das Trinomium stets einerlei Zeichen, und die Fläche ist folglich in der Nähe des Berührungspunctes ganz auf einerlei Seite der Berührungsebene enthalten.

Im \Sp{zweiten} Falle, wo \(k^{2}>4il\), wechselt das Zeichen des Trinomiums, und die Fläche liegt zum Theil auf der einen, zum Theil auf der anderen Seite der Berührungsebene, wird also von dieser zugleich geschnitten. Es geschieht dieses in zwei durch \(A\) gehenden Linien, wovon man die Ausdrücke, oder vielmehr die Ausdrücke für die an diese Linien durch \(A\) gelegten Tangenten, erhält, wenn man die zwei Factoren des Trinomiums hintereinander gleich \(0\) setzt. Durch diese zwei Linien wird die Berührungsebene um \(A\) herum in vier Theile getheilt, über und unter welchen die Fläche abwechselnd befindlich ist.

Als Beispiel einer solchen Fläche dient eine Revolutionsfläche, bei welcher die erzeugende Linie ihre erhabene Seite der Axe zukehrt. Denn man denke sich die erzeugende Linie in irgend einer ihrer Lagen, und durch irgend einen ihrer Puncte den Kreis gezogen, welchen der Punct bei der Umdrehung beschreibt. Beide Linien, die erzeugende und der Kreis, sind in der Fläche selbst begriffen, und folglich die Ebene durch die zwei Tangenten, welche in dem gedachten Puncte an die zwei Linien gezogen werden, die Berührungsebene in diesem Puncte. Nun liegt aber der Kreis von seiner Tangente nach der Axe zu, und die erzeugende Linie von der ihrigen auf der von der Axe abwärts gekehrten Seite. Folglich wird auch die Fläche zum Theil auf der einen und zum Theil auf der anderen Seite der Berührungsebene liegen, also von letzterer geschnitten werden.

Ausser diesen zwei Hauptarten der Berührung giebt es noch eine specielle \Sp{dritte}: wenn nämlich die zwei Factoren des Trinomiums einander gleich sind, also \(k^{2}=4il\) ist. In diesem Falle liegt \NFolio{MB1}{131}zwar eben so, wie im ersten, die Fläche nur auf einer Seite der Ebene, weil der Coefficient von \(D\) für alle Werthe von \(t\) und \(u\) einerlei Zeichen hat; allein die Berührung geschieht nicht bloss in \(A\), sondern in einer durch \(A\) gehenden Linie, deren Tangente, wie im zweiten Falle, durch Nullsetzung des quadratischen Trinomiums erhalten wird. --- Wenn diese Art der Berührung nicht bloss an einzelnen Stellen, sondern überall auf der Fläche stattfindet, so sind die Berührungslinien Gerade, die Fläche selbst aber ist einerlei mit den sogenannten abwickelbaren, wovon der Kegel und der Cylinder besondere Arten sind.

\SecKey{1.1-s108}§. 108. Um in das Wesen der Berührung krummer Flächen mit Ebenen eine noch vollkommenere Einsicht zu erlangen, wollen wir uns die berührende Ebene parallel mit sich fortbewegt vorstellen, und nun die Curve betrachten, in welcher sie unmittelbar vor oder nach der Berührung die Fläche schneidet. Der Ausdruck für diese Curve muss sich offenbar aus dem obigen Ausdrucke der Fläche herleiten lassen. Indess wird die Untersuchung leichter von Statten gehen, wenn wir an der Stelle der Fundamentalpuncte und der barycentrischen Ausdrücke ein System rechtwinkliger Coordinaten \(x\), \(y\), \(z\) anwenden, und die Fläche durch eine Gleichung zwischen \(x\), \(y\), \(z\) gegeben sein lassen.

Sei daher die Ebene der \(x\), \(y\) die berührende, und der Anfangspunct der Coordinaten der Berührungspunct, so muss \(z\) eine solche Function von \(x\) und \(y\) sein, dass für \(x=0\) und \(y=0\) nicht allein \(z\), sondern auch \(\frac{dz}{dx}\) und \(\frac{dz}{dy}=0\) werden. Durch ähnliche Schlüsse, wie in \Go{or-1.1-s106}{§. 106} angewendet wurden, findet sich hiernach
\[z=ax^{2}+bxy+cy^{2},\]
wo \(a\), \(b\), \(c\) Functionen von \(x\) und \(y\) sind, die für \(x=0\) und \(y=0\) endliche Werthe erhalten, und welche Werthe wir jetzt, wo es bloss auf den in unmittelbarer Nähe des Berührungspunctes befindlichen Theil der Curve ankommt, für diese Functionen selbst nehmen.

Hieraus fliesst nun zuerst, eben so wie im vorigen §., dass die Berührung nur in einem Puncte geschieht und die Fläche auf einerlei Seite der Berührungsebene liegt, oder dass die Fläche von der Ebene zugleich geschnitten wird, oder dass sie von der Ebene in einer Linie berührt wird, nachdem \(b^{2}\) kleiner oder grösser oder gleich \(4ac\) ist.

Heisse ferner \(A\) der Anfangspunct der Coordinaten oder der Berührungspunct, und werde durch einen dem \(A\) in der Axe der \(z\) \NFolio{MB1}{132}unendlich nahen Punct \(A'\) eine mit der Ebene der \(x\), \(y\) parallele Ebene gelegt. Die Gleichung für dieselbe ist, wenn wir \(AA'=i\) setzen: \(z=i\); und folglich die Gleichung für die Durchschnittslinie der Ebene mit der Fläche:
\[ax^{2}+bxy+cy^{2}=i.\]

Wir schliessen hieraus: \emph{Die Linie, in welcher eine krumme Fläche von einer daran gelegten Berührungsebene geschnitten zu werden anfängt, wenn diese parallel mit sich fortbewegt wird, ist im Allgemeinen ein Kegelschnitt, welcher (\(A'\) d. h.) die Projection des Berührungspunctes auf die schneidende Ebene zum Mittelpuncte hat, und eine Ellipse oder Hyperbel ist (nachdem \(b^{2}<\) oder \(>4ac\), d. h.), nachdem die Fläche mit der berührenden Ebene bloss den Berührungspunct gemein hat, oder von dieser zugleich geschnitten wird.}

Nur muss im ersten Falle, wo das Trinomium \(ax^{2}+..\) für alle Werthe von \(x\) und \(y\) einerlei Zeichen hat, die Bewegung der Berührungsebene nach der Seite zu geschehen, auf welcher \(i\) das nämliche Zeichen bekommt.

Im zweiten Falle wird die Ebene sowohl vor als nach der Berührung die Fläche schneiden. Nimmt man dabei an, dass die beidesmaligen Durchschnittspuncte der Ebene mit der Axe der \(z\) von \(A\) gleichweit abstehen, so sind die Gleichungen der Durchschnitte mit der Fläche:
\[ax^{2}+bxy+cy^{2}=i\text{ und }ax^{2}+bxy+cy^{2}=-i,\]
also die Durchschnitte selbst zwei Hyperbeln, die, wenn man sie auf die Ebene der \(x\), \(y\) projicirt, zwei conjugirte Hyperbeln werden. Die Gleichung für die gemeinschaftlichen Asymptoten dieser projicirten Hyperbeln ist:
\[ax^{2}+bxy+cy^{2}=0;\]
folglich sind die Asymptoten zugleich die Linien, in denen die Fläche von der Berührungsebene geschnitten wird.

\SecKey{1.1-s109}§. 109. Die betrachteten Durchschnitte einer krummen Fläche mit einer der berührenden unendlich nahe liegenden Ebene sind ganz vorzüglich geschickt zur Entwickelung der merkwürdigen Sätze, welche rücksichtlich der Krümmungshalbmesser und unendlich naher Normalen einer Fläche stattfinden. Wiewohl nun eigentlich von diesen Gegenständen hier eben so wenig, als früher bei der Lehre von der Berührung krummer Linien, die Rede sein kann, indem der dabei zum Grunde liegende Begriff des rechten Winkels, so wie der Begriff des Verhältnisses zweier Winkel überhaupt, von den Untersuchungen, denen die vorliegende Schrift gewidmet ist, völlig ausgeschlossen \NFolio{MB1}{133}bleibt, so kann ich doch nicht umhin, angesehen die besondere Anschaulichkeit, welche die gedachten Gegenstände durch die folgende Darstellungsart gewinnen, die hier vorgesteckten Grenzen einmal zu überschreiten.

Sei (\Go{or-fig-MB1_133.26}{Fig. 26}) die Ebene des Papiers die berührende, und in derselben \(A\) der Berührungspunct und \(PRQS\) die Projection der Ellipse, in welcher die Fläche von einer mit der berührenden parallelen und ihr unendlich nahen Ebene im ersten Falle geschnitten wird. Diese Projection wird eine der ersteren gleiche Ellipse und \(A\) ihr Mittelpunct sein. Der gegenseitige Abstand der beiden Ebenen heisse \(i\), wie vorhin; er ist von der zweiten Ordnung, wenn die Durchmesser der Ellipse als unendlich klein von der ersten Ordnung betrachtet werden. Sei nun \(TAU\) die Projection irgend einer durch den Berührungspunct \(A\) auf der Fläche gezogenen Curve. Der innerhalb der Ellipse liegende Theil dieser Projection, \(TU\), wird wegen der unendlichen Kleinheit der Ellipse als geradlinig angesehen werden können; der Theil der Curve selbst aber, welcher dem Theil \(AT\) oder \(AU\) der Projection zugehört, wird, als Kreisbogen betrachtet, das noch unendlich kleinere \(i\) zu seinem Quersinus haben. Der Krümmungshalbmesser dieser Curve in \(A\) ist daher \(=\frac{AT^{2}}{2i}\), also dem Quadrate des Durchmessers proportional, in welchem die Ellipse von der Curve geschnitten wird.

\Figs{\OneFig{MB1_133.26}{26}}
Aus der Natur der Ellipse folgt nun sogleich, dass unter allen den Krümmungshalbmessern, welche die auf der Fläche durch einen Punct \(A\) derselben gezogenen Curven in diesem Puncte \(A\) haben, der grösste und kleinste zweien Curven angehören, die sich in \(A\) unter rechten Winkeln schneiden. Es sind nämlich diejenigen Curven, welche bei \(A\) mit der grossen und kleinen Axe der Ellipse, \(PQ\) und \(RS\), zusammenfallen.

Man setze den Winkel \(PAT=\varphi\), so sind, \(PQ\) und und\Sic{39} \(RS\) zu den Axen eines rechtwinkligen Coordinatensystems genommen, die Coordinaten von \(T\):
\[AT\cos\varphi,\quad AT\sin\varphi;\]
und aus der bekannten Gleichung zwischen diesen Coordinaten ergiebt sich:
\[\frac{1}{AT^{2}}=\frac{\cos\varphi^{2}}{AP^{2}}+\frac{\sin\varphi^{2}}{AR^{2}}.\]

\NFolio{MB1}{134}Heissen nun die Krümmungshalbmesser der Curven \(PQ\), \(RS\), \(TU\) resp. \(r\), \(r'\), \(\varrho\), so verhalten sich
\[r:r':\varrho=AP^{2}:AR^{2}:AT^{2},\]
und die vorige Gleichung wird:
\[\frac{1}{\varrho}=\frac{\cos\varphi^{2}}{r}+\frac{\sin\varphi^{2}}{r'},\]
die bekannte Relation zwischen dem grössten \(r\), dem kleinsten \(r'\), und irgend einem anderen Krümmungshalbmesser \(\varrho\), dessen Curve die dem grössten zugehörige unter dem Winkel \(\varphi\) schneidet.

Werde endlich in einem beliebigen Puncte der kleinen Ellipse eine Normale auf der Fläche errichtet. Da die Ellipse in der Fläche selbst liegt, so wird diese Normale auch die Peripherie der Ellipse unter rechten Winkeln treffen, und folglich die rechtwinklige Projection der Normale auf die Berührungsebene zugleich eine Normale der auf diese Ebene projicirten Ellipse sein, wie z. B. \(TN\). Die Normale der Fläche in dem Berührungspuncte steht senkrecht auf der berührenden Ebene, und ihre rechtwinklige Projection ist daher der Punct \(A\) selbst. Da nun unter allen Normalen einer Ellipse nur diejenigen auf den Mittelpunct stossen, welche durch die Endpuncte der grossen und kleinen Axe geführt werden, so folgt, dass, wenn man durch einen Punct \(A\) der Fläche eine Normale legt, unter allen anderen unendlich nahen Normalen nur diejenigen die erstere schneiden, welche in den durch \(A\) gehenden Curven der grössten und kleinsten Krümmung auf der Fläche errichtet werden.

Ganz ähnliche Betrachtungen lassen sich bei dem zweiten Falle anstellen, wo die Fläche von der sie berührenden Ebene zugleich geschnitten wird. Seien wiederum (\Go{or-fig-MB1_134.27}{Fig. 27}) die Ebene des Papiers die berührende, \(A\) der Berührungspunct und \(KL\), \(MN\) die Durchschnittslinien der Fläche mit der Berührungsebene. Letztere sind, wie bereits erinnert, die gemeinschaftlichen Asymptoten von den Projectionen der zwei Hyperbeln, in denen die sich parallel fortbewegende Berührungsebene unmittelbar vor und nach der Berührung die Fläche schneidet. Seien \(KPN..MQL\), \(KRM..NSL\) diese Projectionen, von denen die erstere der über, die letztere der unter der berührenden Ebene liegenden Hyperbel, in dem Abstande \(\pm i\), angehöre. Alsdann ist klar, dass von allen auf der Fläche \NFolio{MB1}{135}durch \(A\) gezogenen Curven diejenigen, welche innerhalb der Winkel \(MAL\), \(KAN\) liegen, bei \(A\) ihre hohle Seite und Krümmungshalbmesser nach oben, und diejenigen, welche innerhalb der Winkel \(KAM\), \(NAL\) enthalten sind, ihre hohle Seite und Krümmungshalbmesser nach unten zu kehren; dass folglich, die Krümmungshalbmesser der ersteren Curven positiv gesetzt, die der letzteren negativ, dagegen die Krümmungshalbmesser der Curven, welche mit den Asymptoten zusammenfallen, unendlich sind.

\Figs{\OneFig{MB1_134.27}{27}}
Schneidet eine durch \(A\) gelegte Curve die eine der beiden Hyperbeln in \(T\), so ist ihr Krümmungshalbmesser, absolut genommen, \(=\frac{AT^{2}}{2i}\), und mithin desto kleiner, je kleiner der Winkel ist, welchen die Curve mit der Hauptaxe \(PQ\) (oder \(RS\)), der von ihr geschnittenen Hyperbel macht. Die grösste Krümmung haben folglich unter den ihnen zunächst liegenden diejenigen zwei Curven, welche mit den Hauptaxen selbst zusammenfallen. Sie schneiden sich daher unter rechten Winkeln, und ihre Krümmungshalbmesser haben entgegengesetzte Zeichen.

Bezeichnet man die absoluten Werthe dieser Krümmungshalbmesser von \(PQ\), \(RS\) durch \(r\), \(r'\), und den irgend einer anderen durch \(A\) gehenden Curve \(TU\), welche mit \(PQ\) einen Winkel gleich \(\varphi\) macht, durch \(\varrho\), so lässt sich auf dieselbe Weise aus der Gleichung für die Hyperbel, wie vorhin aus der Gleichung für die Ellipse, darthun, dass
\[\frac{1}{\varrho}=\frac{\cos\varphi^{2}}{r}-\frac{\sin\varphi^{2}}{r'}.\]

Auch erhellet eben so wie vorhin, dass unter allen Normalen, welche durch dem \(A\) unendlich nahe liegende Puncte der Fläche geführt werden, nur diejenigen die in \(A\) errichtete Normale schneiden, deren Puncte in den Curven der grössten Krümmung liegen.

Was zuletzt den Fall betrifft, wo
\[ax^{2}+bxy+cy^{2}\]
ein Quadrat ist, und die Fläche von der Ebene in einer Linie berührt wird, so ergiebt sich durch ein ganz analoges Verfahren, dass, wenn die berührende Ebene um ein Unendlichkleines der zweiten Ordnung nach der Seite, wo die Fläche liegt, parallel fortgeführt wird, sie die Fläche in zwei Parallellinien schneidet, welche um ein Unendlichkleines der ersten Ordnung von einander abstehen, und zwischen welchen der Berührungspunct mitten inne liegt. Hieraus ist weiter zu schliessen, dass unter allen Curven durch den Berührungspunct diejenige, welche mit jenen Parallelen parallel geht, \NFolio{MB1}{136}gar keine Krümmung, diejenige aber, welche die Parallelen rechtwinklig schneidet, die grösste Krümmung hat, --- dass, wenn man den Krümmungshalbmesser der letzteren gleich \(r\) setzt, mit Beibehaltung der vorigen Bezeichnungen
\[\frac{1}{\varrho}=\frac{\cos\varphi^{2}}{r}\]
ist, und dass endlich nur diejenigen Normalen die Normale durch den Berührungspunct schneiden, welche durch Puncte der Curve von der grössten Krümmung gezogen werden, die Normalen aber durch Puncte der Curve von keiner Krümmung mit der gedachten Normale parallel laufen.

\ShortRule
\Head{\HeadMark{1.1-h648}{Von den Flächen der zweiten Ordnung}Von den Flächen der zweiten Ordnung.}
\SecKey{1.1-s110}§. 110. Der in \Go{or-1.1-s107}{§. 107} in Betrachtung gezogene Ausdruck der zweiten Ordnung:
\[A+tB+uC+(it^{2}+ktu+lu^{2})D\]
ist, wenn \(t\) und \(u\) nicht bloss, wie dort, unendlichklein, sondern in ihrer ganzen Ausdehnung genommen werden, der Ausdruck einer Fläche der zweiten Ordnung auch im gewöhnlichen Sinne. Der Beweis dafür wird in dem folgenden Capitel (\Go{or-1.1-s134}{§. 134}, 1) gegeben werden. Diesen aber vorausgesetzt, lassen sich schon jetzt die Merkmale bestimmen, aus denen die Art einer solchen Fläche erkannt werden kann.

Zu diesem Ende haben wir fürs erste die Coefficientensumme des Ausdrucks näher zu untersuchen, welche, nach \(u\) geordnet und mit \(s\) bezeichnet, sich also schreiben lässt:
\[s=lu^{2}+(kt+1)u+it^{2}+t+1.\]

So wie nun allgemein
\[ax^{2}+bx+c=\frac{1}{4a}(v^{2}+d),\]
wo
\[v=2ax+b\text{ und }d=4ac-b^{2},\]
so wird
\[s=\frac{1}{4l}(v^{2}+d),\]
wo
\[v=2lu+kt+1\] \NFolio{MB1}{137}und
\[\begin{aligned} d&=4l(it^{2}+t+1)-(kt+1)^{2} \\ &=(4il-k^{2})t^{2}+2(2l-k)t+4l-1=\frac{w^{2}+e}{4(4il-k^{2})}, \end{aligned}\]
wo
\[w=2(4il-k^{2})t+2(2l-k)\]
und
\[\begin{aligned} e&=4(4il-k^{2})(4l-1)-4(2l-k)^{2} \\ &=16l(4il-k^{2}-i+k-l). \end{aligned}\]
Hiermit wird
\[s=\frac{1}{4l}\left[v^{2}+\frac{w^{2}+e}{4(4il-k^{2})}\right],\]
wo \(v\) und \(w\) lineäre Functionen von \(t\) und \(u\) sind.

Nun giebt es 3 Hauptarten von Flächen der zweiten Ordnung: das \Sp{Ellipsoid}, welches auf einen endlichen Raum beschränkt ist, und zwei, sich in das Unendliche erstreckende, \Sp{Hyperboloide}, das \Sp{elliptische} und das \Sp{hyperbolische}, von denen das erstere ganz auf einerlei Seite jeder Berührungsebene liegt, das letztere aber von einer solchen zugleich geschnitten wird.

Sind die Hyperboloide zugleich Revolutionsflächen, so entsteht das elliptische durch Umdrehung einer Hyperbel um die Hauptaxe, das hyperbolische durch Umdrehung um die zugeordnete Axe.

Die durch den Ausdruck dargestellte Fläche ist demnach ein Ellipsoid, wenn \(s\) niemals gleich \(0\) werden kann, also wenn \(4il-k^{2}\) und \(e\) positiv sind, d. h. wenn
\[4il>k^{2}\text{ und }4il-k^{2}-i+k-l\]
mit \(l\) und folglich auch mit \(i\) einerlei Zeichen hat. Denn wegen \(4il>k^{2}\) müssen \(i\) und \(l\) einerlei Zeichen haben.

Die Fläche ist zweitens ein elliptisches Hyperboloid, wenn \(s=0\) werden kann, und \(4il>k^{2}\) ist (\Go{or-1.1-s107}{§. 107}), folglich wenn \(4il>k^{2}\) ist, und
\[4il-k^{2}-i+k-l\]
das entgegengesetzte Zeichen von \(i\) und \(l\) hat.

Endlich wird die Fläche ein hyperbolisches Hyperboloid sein, wenn \(4il<k^{2}\) ist, mag \(e\) das positive oder negative Zeichen haben.

In dem besonderen Falle, wo
\[4il-k^{2}-i+k-l=0,\]
ist die Fläche ein \Sp{Paraboloid}, und zwar wiederum ein \Sp{elliptisches} oder \Sp{hyperbolisches}, nachdem \(4il>\) oder \(<k^{2}\). Bei ersterem ist daher \(s\) der Summe zweier Quadrate gleich und kann \NFolio{MB1}{138}nur, wenn \(v\) und \(w\) zugleich gleich \(0\) sind, verschwinden, so dass sich das elliptische Paraboloid nur nach der einzigen durch \(v=0\) und \(w=0\) bestimmten Richtung in das Unendliche ausdehnt. Bei dem hyperbolischen Paraboloid wird \(s\) der Differenz zweier Quadrate gleich, folglich in zwei Factoren auflösbar, und kann daher für unendlich viel zusammengehörige Werthe der Veränderlichen gleich null werden.

Ein noch speciellerer Fall ist der, wo
\[4il-k^{2}=0,\]
und mithin die Berührung in einer geraden Linie geschieht. In der That wird der Coefficient von \(D\) alsdann \(\frac{v^{2}}{4l}\), wo
\[v=2lu+kt,\]
und der Ausdruck reducirt sich auf
\[4lA+4ltB+2(v-kt)C+v^{2}D,\]
gehört also einer \Sp{Kegelfläche} an, deren leitende Linie
\[4lA+2vC+v^{2}D\equiv lA+xC+x^{2}D,\text{ für }v=2x,\]
und deren Spitze \(2lB-kC\) ist.

Wenn endlich nicht nur \(4il-k^{2}\), sondern auch
\[4il-k^{2}-i+k-l=0\]
ist, so findet sich
\[k=2i=2l,\]
und die Spitze jener Kegelfläche wird \(\equiv B-C\), also unendlich entfernt; d. h. der vorige Kegel geht in einen \Sp{Cylinder} über, dessen leitende Linie dieselbe ist, wie die des Kegels, und dessen erzeugende Linie sich parallel mit der Fundamentallinie \(BC\) bewegt.

\SecKey{1.1-s111}§. 111. Der Ausdruck für die Flächen der zweiten Ordnung:
\[A+tB+uC+(it^{2}+ktu+lu^{2})D\]
lässt sich in dem Falle, wo der trinomische Coefficient von \(D\) in zwei Factoren aufgelöst werden kann, und mithin die zugehörige Fläche ein hyperbolisches Hyperboloid ist, auf eine sehr einfache Form bringen. Denn seien diese Factoren:
\[it+au=x,\quad t+bu=y,\]
also
\[it^{2}+..=xy,\]
so kann man umgekehrt \(t\) und \(u\) als lineäre Functionen von \(x\) und \(y\) darstellen, und der Ausdruck wird, wenn man \(x\) und \(y\) als Veränderliche einführt, die Form erhalten:
\[A+(cx+dy)B+(ex+fy)C+xyD.\]

\NFolio{MB1}{139}Wird nun noch
\[cB+eC=\beta B\Sic{40}\text{ und }dB+fC=\gamma C\Sic{41}\]
gesetzt, und nimmt man \(B_{\prime}\), \(C_{\prime}\) statt \(B\), \(C\) zu Fundamentalpuncten, so kommt der Ausdruck:
\[A+\beta xB_{\prime}+\gamma yC_{\prime}+xyD,\]
oder noch etwas einfacher, wenn man für \(x\) und \(y\), \(\frac{x}{\beta}\) und \(\frac{y}{\gamma}\) schreibt, \(\frac{1}{\beta\gamma}=\delta\) setzt, und an \(B\) und \(C\) die nicht mehr nöthigen Accente weglässt:
\[A+xB+yC+\delta xyD. \tag*{I)}\]

Die berührende Fundamentalebene und der Berührungspunct \(A\) sind hierbei unverändert geblieben; dagegen sind die jetzigen Fundamentallinien \(AB\) und \(AC\) zugleich diejenigen, in denen die Fläche von der an \(A\) gelegten Berührungsebene geschnitten wird. Denn für \(y=0\) reducirt sich der Ausdruck auf \(A+xB\), und für \(x=0\) auf \(A+yC\). Die zwei Durchschnitte der Fläche mit der Berührungsebene in \(A\) sind folglich \Sp{Gerade}.

Dasselbe gilt aber auch von jeder anderen Berührungsebene. Denn seien für irgend einen Punct der Fläche: \(x=x'\), \(y=y'\); so kommt, wenn man in dem Ausdrucke der Fläche das einemal \(x=x'\) setzt, und \(y\) als Veränderliche beibehält, das anderemal \(y=y'\) setzt, und \(x\) veränderlich lässt:
\[\EqKey{or-eq-663-1}A+x'B+yC+\delta x'yD, \tag*{1)}\]
\[\EqKey{or-eq-663-2}A+xB+y'C+\delta y'xD, \tag*{2)}\]
die Ausdrücke zweier durch jenen Punct gehender und in der Fläche selbst liegender \Sp{gerader} Linien. Da nun die Ebene durch die Tangenten, welche an zwei auf einer Fläche gezogene Linien in ihrem Durchschnittspuncte gelegt werden, die Berührungsebene der Fläche in diesem Puncte ist, eine Gerade aber in jedem ihrer Puncte sich selbst zur Tangente hat, so wird die durch die Geraden 1) und \Go{or-eq-663-2}{2)} gelegte Ebene die berührende in jenem Puncte sein, und mithin die Fläche in diesen zwei Geraden schneiden\Fn{In der That findet sich auch nach \Go{or-1.1-s105}{§. 105} der Ausdruck der Berührungsebene in dem Puncte, für welchen \(x=x'\) und \(y=y'\) ist: \[A+(x'+v)B+(y'+w)C+\delta(x'y'+y'v+x'w)D,\] oder einfacher, wenn man \(x'+v\), \(y'+w\) zu den Veränderlichen nimmt und gleich \(x\), \(y\) setzt: \[A+xB+yC+\delta(y'x+x'y-x'y')D,\] ein Ausdruck, der sich für \(x=x'\) auf \Go{or-eq-663-1}{1)}, und für \(y=y'\) auf \Go{or-eq-663-2}{2)} reducirt.}.

\NFolio{MB1}{140}\emph{Durch jeden Punct des hyperbolischen Hyperboloids können also zwei in der Fläche selbst liegende Gerade gezogen werden. Alle diese Geraden aber bilden zwei Systeme von der Beschaffenheit, dass jede Gerade des einen Systems jede Gerade des anderen schneidet. Das Hyperboloid kann daher immer durch die Bewegung einer Geraden, und zwar auf doppelte Weise, erzeugt werden.}

Aber auch umgekehrt: \emph{Hat man drei Gerade, von denen keine zwei in einer Ebene liegen, so wird eine vierte Gerade, dergestalt bewegt, dass sie die drei ersteren fortwährend schneidet, ein hyperbolisches Hyperboloid erzeugen.}

Denn seien \(AB\) und \(CD\) zwei jener drei Geraden. Eine sie schneidende Gerade hat den Ausdruck (\Go{or-1.1-s56}{§. 56}, I, 1):
\[mxA+xB+nC+D, \tag{\(A\)}\]
wo \(m\) und \(n\) noch unbestimmte Constanten sind, die wir jetzt so bestimmen wollen, dass die Gerade (\(A\)) durch einen bestimmten Punct \(P\) der Geraden
\[(a+a'y)A+(b+b'y)B+yC+D \tag{\(B\)}\]
gehe. Für den bestimmten Werth, den die Veränderliche \(y\) im Ausdrucke (\(B\)) für \(P\) hat, muss daher sein:
\[n=y,\quad mx=a+a'y,\quad x=b+b'y,\]
also
\[m=\frac{a+a'y}{b+b'y}.\]

Substituirt man diese Werthe für \(m\) und \(n\) im Ausdrucke (\(A\)), und nimmt, der Einfachheit willen, statt \(x\) eine andere Veränderliche \(z\), so dass
\[x=(b+b'y)z,\]
so erhält man den Ausdruck für die gesuchte Gerade, welche \(AB\) und \(CD\) schneidet und durch \(P\) geht:
\[(a+a'y)zA+(b+b'y)zB+yC+D.\]

Lässt man nun \(y\) nicht mehr einen bestimmten Werth haben, sondern veränderlich sein, so umfasst der gefundene Ausdruck alle durch \(AB\), \(CD\) und (\(B\)) zugleich gehenden Geraden, ist folglich der Ausdruck der Fläche, welche durch die Bewegung einer Geraden erzeugt wird, deren leitende Linien die drei Geraden \(AB\), \(CD\) und (\(B\)) sind.

Es reducirt sich aber der Ausdruck, wenn man \(D\), \(C\), \(aA+bB\) und \(a'A+b'B\) zu Fundamentalpuncten nimmt, auf die Form des Ausdrucks I); mithin ist die ihm zugehörige Fläche ein hyperbolisches Hyperboloid.

\SecKey{1.1-s112}\NFolio{MB1}{141}§. 112. Das hyperbolische Paraboloid ist als eine besondere Art des hyperbolischen Hyperboloids zu betrachten, indem ersteres aus letzterem entsteht, wenn die Summe der Coefficienten im Ausdrucke des letzteren in zwei Factoren auflösbar wird, also bei dem vereinfachten Ausdrucke I), wenn \(\delta=1\) wird. Der Ausdruck für das hyperbolische Paraboloid ist daher:
\[A+xB+yC+xyD. \tag*{II)}\]

Auch bei dieser Fläche lassen sich durch jeden ihrer Puncte zwei in ihr selbst begriffene Gerade ziehen:
\[\begin{aligned} &A+xB+y'C+y'xD, \\ &A+x'B+yC+x'yD. \end{aligned}\]
Die erstere derselben schneidet die Fundamentallinien \(AC\) und \(BD\), und liegt in einer mit \(AB\) und \(CD\) parallelen Ebene; die letztere schneidet \(AB\) und \(CD\), und liegt in einer Ebene, welche mit \(AC\) und \(BD\) parallel ist. Vergl. \Go{or-1.1-s56}{§. 56} zu Ende.

\emph{Das hyperbolische Paraboloid enthält demnach zwei Systeme gerader Linien von derselben Beschaffenheit, wie bei dem Hyperboloid, nur mit dem Zusatze, dass die Geraden eines jeden Systems mit einer Ebene parallel sind, oder, was auf dasselbe hinauskommt, dass sie drei mit einer Ebene parallele (zum anderen System gehörige) Gerade schneiden.}

\emph{Dass auch umgekehrt ein hyperbolisches Paraboloid immer erzeugt werde, wenn eine Gerade mit einer gegebenen Ebene parallel bewegt wird, und dabei durch zwei gegebene Gerade geht, oder wenn sie drei, mit einer und derselben Ebene parallele Gerade zu leitenden Linien hat,} wird man leicht selbst finden.

Aus diesen Eigenschaften des hyperbolischen Hyperboloids und hyperbolischen Paraboloids ziehen wir zum Schlusse noch den Satz:

\emph{Hat man drei Gerade \(a\), \(b\), \(c\), von denen keine zwei in einer Ebene liegen, und vier oder mehrere andere Gerade \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\), deren jede von \(a\), \(b\), \(c\) zugleich geschnitten wird, so wird jede Gerade \(d\), welche von den Geraden \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) irgend drei \(\alpha\), \(\beta\), \(\gamma\) schneidet, auch alle übrigen \(\delta\), \(\ldots\) schneiden. --- Sind dabei \(a\), \(b\), \(c\) mit einer Ebene parallel, so wird mit derselben Ebene auch \(d\) parallel laufen, und die Geraden \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) werden ebenfalls mit einer Ebene parallel sein.}

\ShortRule
\NFolio{MB1}{142}\Head{\HeadMark{1.1-h677}{Von abwickelbaren Flächen}Von abwickelbaren Flächen.}
\SecKey{1.1-s113}§. 113. Der Ausdruck
\[(pv+q)A+(rv+s)B+vC+D \tag{\(A\)}\]
ist, wenn \(p\), \(q\), \(r\), \(s\) constant und \(v\) veränderlich genommen werden, der allgemeine Ausdruck einer geraden Linie (\Go{or-1.1-s47}{§. 47}). Lässt man aber \(p\), \(q\), \(r\), \(s\) beliebige Functionen einer zweiten, von \(v\) unabhängigen Veränderlichen \(w\) sein, so wird (\(A\)) der allgemeine Ausdruck einer durch die Bewegung einer Geraden erzeugten Fläche. Vergl. \Go{or-1.1-s101}{§. 101}.

Der obige Ausdruck für das hyperbolische Hyperboloid giebt hierzu ein Beispiel ab. Für diese Fläche sind \(p\), \(q\), \(r\), \(s\) lineäre Functionen von \(w\), und folglich der Ausdruck (\(A\)) auch dann einer Geraden angehörig, wenn \(v\) constant und \(w\) veränderlich genommen wird; daher diese Fläche auf doppelte Weise von einer Geraden beschrieben werden kann. Auch sieht man leicht, wie dann der Ausdruck (\(A\)) durch Annahme anderer Fundamentalpuncte auf die einfache Form I) in \Go{or-1.1-s111}{§. 111} sich zurückführen lässt.

\SecKey{1.1-s114}§. 114. Die bei Erzeugung der Fläche (\(A\)) auf die Gerade
\[(pv+q)A+(rv+s)B+vC+D\]
nächstfolgende Gerade ist:
\[[(p+dp)x+q+dq]A+[(r+dr)x+s+ds]B+xC+D.\]

Zwei solcher nächstfolgender Geraden schneiden im Allgemeinen einander nicht. Geschieht dieses aber irgend einmal, so hat man für den Durchschnittpunct\Sic{42} (\Go{or-1.1-s48}{§. 48}) \(v=x\), und:
\[vdp+dq=0,\quad vdr+ds=0,\]
also
\[dp:dq=dr:ds,\]
woraus sich die dem Durchschnitte zugehörigen Werthe von \(v\) und \(w\) bestimmen lassen.

Sollen daher stets je zwei auf einander folgende Lagen der erzeugenden Linie einander schneiden, oder überhaupt in einer Ebene liegen, so muss, unabhängig von einem bestimmten Werthe für \(w\), zwischen den Differentialen der vier Functionen \(p\), \(q\), \(r\), \(s\) eine geometrische Proportion stattfinden.

In diesem Falle kann man sich die ganze Fläche aus ebenen Elementen zusammengesetzt vorstellen, welche von unbegrenzter Länge, aber unendlich kleiner Breite sind und mit ihren langen \NFolio{MB1}{143}Seiten an einander grenzen. Denkt man sich das erste dieser Elemente um seine gerade Durchschnittslinie mit dem zweiten gedreht, bis es in die Ebene des zweiten fällt; hierauf die zwei ersten Elemente zusammen um den Durchschnitt des zweiten und dritten, bis sie in die Ebene des dritten fallen, u. s. w.: so wird die Fläche nach und nach abgewickelt und in eine Ebene ausgebreitet. Man nennt daher Flächen dieser Art \Sp{abwickelbare Flächen}.

Um den allgemeinen Ausdruck derselben zu erhalten, setze man zufolge der obigen Proportion:
\[\frac{dp}{dr}=\frac{dq}{ds}=z,\]
und es wird
\[p=\int zdr,\quad q=\int zds;\]
folglich wenn man diese Integrale für \(p\) und \(q\) in dem Ausdrucke (\(A\)) substituirt:
\[(v\int zdr+\int zds)A+(rv+s)B+vC+D, \tag*{I)}\]
wo \(r\), \(s\), \(z\) beliebige Functionen der Veränderlichen \(w\) sind.

\SecKey{1.1-s115}§. 115. Der Ausdruck einer abwickelbaren Fläche lässt sich noch unter einigen anderen Formen darstellen, die sowohl durch geometrische Betrachtungen, als auch durch analytische Umformungen des Ausdrucks I) gefunden werden können.

Zuerst kann man sich alle die verschiedenen Ebenen, in welchen die ebenen Elemente der Fläche enthalten sind, als die Lagen einer nach einem gewissen Gesetze bewegten Ebene denken, und mithin die Lagen der erzeugenden Linie als die Durchschnitte je zweier nächstfolgenden Lagen der bewegten Ebene ansehen.

Sei nun der Ausdruck dieser Ebene (\Go{or-1.1-s51}{§. 51}):
\[(u+tx+zy)A+yB+xC+D, \tag{\(B\)}\]
wo \(t\), \(u\), \(z\) für dieselbe Ebene constant, von einer zur anderen aber veränderlich sind. Nimmt man daher \(t\), \(u\), \(z\) als beliebige Functionen einer Veränderlichen \(w\), so ist die nächstfolgende Ebene:
\[[u+du+(t+dt)x+(z+dz)y]A+yB+xC+D,\]
und für den Durchschnitt derselben mit der vorigen (\Go{or-1.1-s53}{§. 53}):
\[du+xdt+ydz=0.\]

Hiermit das \(y\) aus dem einen oder anderen Ausdrucke eliminirt, ergiebt sich der Ausdruck der Durchschnittslinie oder der erzeugenden Geraden, also auch der erzeugten abwickelbaren Fläche:
\[\left[u+tx-z\left(\frac{du}{dz}+x\frac{dt}{dz}\right)\right]A-\left(\frac{du}{dz}+x\frac{dt}{dz}\right)B+xC+D. \tag*{II)}\]

\NFolio{MB1}{144}Man bemerke dabei noch, dass die Ebene (\(B\)) in jeder ihrer Lagen die Fläche II) berührt, und die Fläche selbst die \Sp{einhüllende} Fläche des von der Ebene durchlaufenen Raums ist.

\SecKey{1.1-s116}§. 116. Alle die Puncte, in denen sich je zwei nächstfolgende Lagen der eine abwickelbare Fläche erzeugenden geraden Linie schneiden, bilden eine Linie von doppelter Krümmung, die sogenannte \Sp{Wendungscurve} der Fläche (\emph{arête de rebroussement}), von welcher die Geraden selbst die Tangenten sind. Denn in jeder dieser Geraden liegen zwei auf einander folgende Puncte der Curve, der eine, in welchem die Gerade von der nächstvorhergehenden, der andere, in welchem sie von der nächstfolgenden Geraden geschnitten wird. Man kann sich daher eine abwickelbare Fläche auch durch Fortbewegung einer Tangente an einer Linie von doppelter Krümmung erzeugt vorstellen und dadurch noch auf folgende Weise zu dem allgemeinen Ausdrucke dieser Flächen gelangen.

Sei der Ausdruck der Wendungscurve
\[tA+uB+zC+D, \tag{\(C\)}\]
wo \(t\), \(u\), \(z\) beliebige Functionen einer Veränderlichen \(w\), folglich auch \(t\) und \(u\) Functionen von \(z\) sind. Hiernach ist für ein bestimmtes \(z\) der Ausdruck der an die Curve gelegten Tangente:
\[\left(t+x\frac{dt}{dz}\right)A+\left(u+x\frac{du}{dz}\right)B+(z+x)C+D, \tag*{III)}\]
und dieser folglich der Ausdruck einer abwickelbaren Fläche, sobald man nächst \(x\) auch \(z\) veränderlich nimmt.

\SecKey{1.1-s117}§. 117. Ich will nun noch zeigen, wie sich die Ausdrücke II) und III) aus I) auch durch analytische Operationen ableiten lassen. Zu dem Ende setze ich zuerst
\[rdz=-dt,\quad sdz=-du,\]
und es wird:
\[\begin{gathered} r=-\frac{dt}{dz},\quad s=-\frac{du}{dz}, \\ p=\int zdr=zr-\int rdz=-z\frac{dt}{dz}+t, \\ q=\int zds=zs-\int sdz=-z\frac{du}{dz}+u. \end{gathered}\]

Die Substitution dieser Werthe in dem Ausdrucke I) giebt aber den Ausdruck II).

\NFolio{MB1}{145}Weil es ferner nur darauf ankommt, dass die Differentiale der vier Functionen \(p\), \(q\), \(r\), \(s\) in einer geometrischen Proportion stehen, so muss, wenn der Ausdruck
\[(pv+q)A+(rv+s)B+..\]
einer abwickelbaren Fläche angehört, dasselbe auch mit dem Ausdrucke
\[(p+rv)A+(q+sv)B+vC+D\]
der Fall sein. Substituirt man nun im letzteren Ausdrucke die für \(p\), \(q\), \(r\), \(s\) bemerkten Werthe, so kommt:
\[\left[t-(z+v)\frac{dt}{dz}\right]A+\left[u-(z+v)\frac{du}{dz}\right]B+vC+D,\]
welcher Ausdruck sich auf III) reducirt, wenn man \(z+v\) statt \(v\) zur Veränderlichen nimmt, und hierauf \(z\) negativ setzt.

\ShortRule
\Head{\HeadMark{1.1-h696}{Neuntes Capitel. Verwandlung barycentrischer Ausdrücke in Gleichungen zwischen parallelen Coordinaten und umgekehrt}Neuntes Capitel.\NL Verwandlung barycentrischer Ausdrücke in Gleichungen zwischen parallelen Coordinaten und umgekehrt.}
\SecKey{1.1-s118}§. 118. \Sp{Aufgabe}. Von den Puncten \(A\), \(B\), \(C\), \(D\), .. sind in Bezug auf ein beliebiges System dreier Axen \(X\), \(Y\), \(Z\) die Coordinaten gegeben. In Bezug auf dasselbe Axensystem die Coordinaten des Punctes
\[P\equiv pA+qB+rC+sD+\ldots\]
zu finden.

\Sp{Auflösung}. Heissen die gegebenen Coordinaten von \(A\), \(B\), \(C\), \(\ldots\) resp.: \(a\), \(a'\), \(a''\); \(b\), \(b'\), \(b''\); \(c\), \(c'\), \(c''\); u. s. w., und die von \(P\) gesuchten: \(x\), \(y\), \(z\). Nun bedeutet nach \Go{or-1.1-s13}{§. 13} und \Go{or-1.1-s8}{§. 8} der Ausdruck
\[P\equiv pA+qB+\ldots\]
nichts anderes, als dass, wenn man durch die Puncte \(P\), \(A\), \(B\), \(C\), \(\ldots\) nach einer beliebigen Richtung Parallelen zieht, und diese durch eine willkürlich gelegte Ebene in \(P'\), \(A'\), \(B'\), \(C'\), \(\ldots\) schneidet,
\[p.AA'+q.BB'+r.CC'+..=(p+q+r+..)PP'\] \NFolio{MB1}{146}ist. Man gebe daher erstlich den Parallelen die Richtung der Axe \(X\), und nehme zu der schneidenden Ebene die Ebene \(YZ\), so sind jene Abschnitte die mit \(X\) parallelen Coordinaten selbst, also \(AA'=a\), \(BB'=b\), \(CC'=c\), u. s. w., und \(PP'=x\), folglich
\[pa+qb+rc+\ldots=(p+q+r+\ldots)x\]
und
\[x=\frac{pa+qb+rc+\ldots}{p+q+r+\ldots}.\]

Auf eben die Art findet sich, wenn man die Parallelen parallel mit der Axe \(Y\) oder \(Z\) nimmt, und zur schneidenden Ebene die Ebene \(ZX\) oder \(XY\) wählt:
\[y=\frac{pa'+qb'+rc'+\ldots}{p+q+r+\ldots},\quad z=\frac{pa''+qb''+rc''+\ldots}{p+q+r+\ldots}.\]

\SecKey{1.1-s119}§. 119. \Sp{Zusatz}. Sind die Puncte \(A\), \(B\), \(C\), \(\ldots\) und mithin auch \(P\) in einer und derselben Ebene enthalten, so hat man, wenn diese Ebene zur Ebene \(XY\) genommen wird, \(a''\), \(b''\), \(c''\), \(\ldots\) \(z=0\), und der Punct \(P\) ist schon durch die Coordinaten
\[x=\frac{pa+qb+rc+\ldots}{p+q+r+\ldots},\quad y=\frac{pa'+qb'+rc'+\ldots}{p+q+r+\ldots}\]
bestimmt.

Liegen aber sämmtliche Puncte in einer geraden Linie, und nimmt man dieselbe zur Axe \(X\), so sind nicht nur \(a''\), \(b''\), \(c''\), \(\ldots\), \(z=0\), sondern auch \(a'\), \(b'\), \(c'\), \(\ldots\), \(y=0\), und \(P\) wird allein durch die Gleichung
\[x=\frac{pa+qb+rc+\ldots}{p+q+r+\ldots}\]
gefunden, wo \(a\), \(b\), \(c\), \(\ldots\), \(x\) die Abstände der Puncte \(A\), \(B\), \(C\), \(\ldots\), \(P\) von einem in der Linie beliebig gewählten Anfangspuncte bezeichnen.

\SecKey{1.1-s120}§. 120. \Sp{Aufgabe}. Ein Punct \(P\) in einer geraden Linie ist durch seinen Abstand \(x\) von einem beliebigen Anfangspuncte der Linie gegeben. Den Ausdruck von \(P\) in Bezug auf zwei, in derselben Linie enthaltene und durch ihre Abstände \(a\), \(b\) vom Anfangspuncte ebenfalls gegebene Fundamentalpuncte \(A\), \(B\) zu finden.

\Sp{Auflösung}. Man setze
\[P\equiv pA+qB,\]
so ist nach dem Vorigen:
\[x=\frac{pa+qb}{p+q},\] \NFolio{MB1}{147}folglich
\[p(x-a)+q(x-b)=0,\]
und
\[p:q=x-b:-(x-a),\]
folglich
\[P\equiv(x-b)A-(x-a)B.\]

\SecKey{1.1-s121}§. 121. \Sp{Zusätze}. \emph{a}) Weil
\[AP=x-a\text{ und }BP=x-b,\]
so verhält sich
\[AP:PB=x-a:-(x-b),\]
woraus nach \Go{or-1.1-s22}{§. 22}, \emph{b} derselbe Ausdruck für \(P\) hervorgeht.

\emph{b}) Nimmt man den einen der beiden Fundamentalpuncte, z. B. \(B\), selbst zum Anfangspuncte, so ist \(b=0\), \(a=BA\), und die Formeln werden:
\[x=\frac{p.BA}{p+q},\quad p:q=\frac{x}{BA}:1-\frac{x}{BA}. \tag*{I)}\]

\SecKey{1.1-s122}§. 122. \Sp{Aufgabe}. Von einem Puncte \(P\) in einer Ebene und von drei in derselben liegenden Fundamentalpuncten \(A\), \(B\), \(C\) seien die Coordinaten auf ein beliebiges in der Ebene enthaltenes System zweier Axen bezogen: \(x\), \(y\); \(a\), \(a'\); \(b\), \(b'\); \(c\), \(c'\). Den Ausdruck von \(P\) durch \(A\), \(B\), \(C\) zu finden.

\Sp{Auflösung}. Man setze
\[P\equiv pA+qB+rC,\]
so ist nach \Go{or-1.1-s119}{§. 119}:
\[\begin{aligned} p(x-a)+q(x-b)+r(x-c)&=0, \\ p(y-a')+q(y-b')+r(y-c')&=0. \end{aligned}\]
Hieraus folgt:
\[\begin{gathered} p:q:r=(x-b)(y-c')-(x-c)(y-b'): \\ (x-c)(y-a')-(x-a)(y-c'):(x-a)(y-b')-(x-b)(y-a'), \end{gathered}\]
und es ist nur noch übrig, diese den \(p\), \(q\), \(r\) proportionalen Grössen in dem für \(P\) angenommenen Ausdrucke \(pA+qB+rC\) zu substituiren.

\SecKey{1.1-s123}§. 123. \Sp{Zusätze}. \emph{a}) Es ist in \Go{or-1.1-s23}{§. 23} bewiesen worden, dass die Coefficienten \(p\), \(q\), \(r\) den Dreiecken \(PBC\), \(PCA\), \(PAB\) proportional sind. Dasselbe zeigt sich auch hier, indem durch die dem \(p\) proportionale Grösse: \((x-b)(y-c')-(x-c)(y-b')\), wenn die Axen sich rechtwinklig schneiden, das Doppelte des Dreiecks \(PBC\) ausgedrückt wird. Schneiden sich aber die Axen unter irgend einem \NFolio{MB1}{148}anderen Winkel, so ist jene Grösse dem Doppelten des Dreiecks \(PBC\), dividirt durch den Sinus des Axenwinkels, gleich.

\emph{b}) Um die Formeln einfacher, und dadurch zu den künftigen Anwendungen geschickter zu machen, wollen wir zwei der drei Fundamentallinien selbst, z. B. \(CA\) und \(CB\), zu den Axen \(X\) und \(Y\) nehmen. Alsdann sind: \(c\), \(c'\), \(a'\), \(b=0\), \(a=CA\), \(b'=CB\), und es werden:
\[\begin{gathered} x=\frac{p.CA}{p+q+r},\quad y=\frac{q.CB}{p+q+r}, \\ p:q:r=\frac{x}{CA}:\frac{y}{CB}:1-\frac{x}{CA}-\frac{y}{CB}. \end{gathered} \tag*{II)}\]

\emph{c}) Ohne zu der eigentlichen Bedeutung eines barycentrischen Ausdrucks zurückzukehren, kann man diese letzteren Formeln auch folgendergestalt herleiten. --- Man lege durch \(P\) eine Parallele mit \(CB\), welche \(CA\) in \(M\) schneide; so ist \(CM=x\), und es verhält sich:
\[CM:CA=x:CA=CMB:CAB\]
(\Go{or-1.1-s18}{§. 18}, \emph{b}).

Weil aber \(M\) und \(P\) in einer Parallele mit \(CB\) liegen, so ist \(CMB=CPB=PBC\), und daher
\[x:CA=PBC:ABC=p:p+q+r\]
(\Go{or-1.1-s23}{§. 23}).

Eben so findet sich, wenn man durch \(P\) eine Parallele mit \(CA\) legt, der obige Werth für die Coordinate \(y\).

\SecKey{1.1-s124}§. 124. \Sp{Aufgabe}. Ein Punct \(P\) im Raume ist durch drei Coordinaten \(x\), \(y\), \(z\) in Bezug auf ein beliebiges System dreier Axen gegeben; eben so vier Fundamentalpuncte \(A\), \(B\), \(C\), \(D\) in Bezug auf dasselbe System durch ihre Coordinaten: \(a\), \(a'\), \(a''\); \(b\), \(b'\), \(b''\); \(c\), \(c'\), \(c''\); \(d\), \(d'\), \(d''\). Den Ausdruck von \(P\) durch \(A\), \(B\), \(C\), \(D\) zu finden.

\Sp{Auflösung}. Man setze
\[P\equiv pA+qB+rC+sD,\]
so ist nach \Go{or-1.1-s118}{§. 118}:
\[\begin{aligned} p(x-a)+q(x-b)+r(x-c)+s(x-d)&=0, \\ p(y-a')+q(y-b')+r(y-c')+s(y-d')&=0, \\ p(z-a'')+q(z-b'')+r(z-c'')+s(z-d'')&=0, \end{aligned}\]
woraus sich das gegenseitige Verhältniss von \(p\), \(q\), \(r\), \(s\) bestimmen lässt. Bezeichnet man nämlich mit \([bcd]\) eine Function, die eben so aus \(x-b\), \(x-c\), \(x-d\), \(y-b'\), \(\ldots\) zusammengesetzt ist, als es in \Go{or-1.1-s50}{§. 50}, \emph{a} bei einer ganz ähnlichen Rechnung, \((bcd)\) aus \(b\), \(c\), \(d\), \(b'\), \(c'\), \(\ldots\) war, u. s. w.; so verhalten sich:
\[p:q:r:s=[bcd]:-[cda]:[dab]:-[abc].\]

\SecKey{1.1-s125}\NFolio{MB1}{149}§. 125. \Sp{Zusätze}. \emph{a}) Nach \Go{or-1.1-s25}{§. 25} verhalten sich die Coefficienten \(p:q:r:s\) wie die Pyramiden
\[PBCD:-PCDA:PDAB:-PABC.\]
Uebereinstimmend damit ist hier die Function \([bcd]\) bei einem rechtwinkligen Axensystem dem Sechsfachen der Pyramide \(PBCD\) gleich; bei einem schiefwinkligen aber dem Sechsfachen der Pyramide \(PBCD\), dividirt durch das Product aus dem Sinus des Winkels irgend zweier der drei Axen in den Sinus des Winkels, welchen die dritte Axe mit der Ebene der beiden ersteren bildet\Fn{Dieses Product kann wiederum als das Sechsfache einer Pyramide betrachtet werden, deren eine Spitze der Anfangspunct der Coordinaten ist, und deren drei übrige Spitzen in den Axen selbst liegen, jede vom Anfangspuncte um die zur Einheit angenommene Länge entfernt. --- Bezeichnet man die drei Winkel, welche die drei Axen mit einander bilden, durch \(\alpha\), \(\beta\), \(\gamma\), so erhält das Product den symmetrischen Ausdruck: \[\sqrt{1+2\cos\alpha\cos\beta\cos\gamma-\cos\alpha^{2}-\cos\beta^{2}-\cos\gamma^{2}}.\]}.

\emph{b}) Zu ganz einfachen Formeln gelangt man, wenn man drei der Fundamentallinien, z. B. \(DA\), \(DB\), \(DC\), zu den Axen \(X\), \(Y\), \(Z\) nimmt. Hierdurch werden: \(d\), \(d'\), \(d''\), \(a'\), \(a''\), \(b\), \(b''\), \(c\), \(c'=0\), \(a=DA\), \(b'=DB\), \(c''=DC\), und es ergiebt sich:
\[\begin{gathered} x=\frac{p.DA}{p+q+r+s},\quad y=\frac{q.DB}{p+q+r+s},\quad z=\frac{r.DC}{p+q+r+s}, \\ p:q:r:s=\frac{x}{DA}:\frac{y}{DB}:\frac{z}{DC}:1-\frac{x}{DA}-\frac{y}{DB}-\frac{z}{DC}. \end{gathered} \tag*{III)}\]

\emph{c}) Man lege durch \(P\) eine Ebene parallel mit \(BCD\), welche \(DA\) in \(M\) schneide, so ist \(DM=x\), und es verhält sich:
\[DM:DA=x:DA=DMBC:DABC\]
(\Go{or-1.1-s20}{§. 20}, \emph{b}).

Es liegen aber \(P\) und \(M\) in einer mit \(BCD\) parallelen Ebene; folglich ist \(DMCB\Sic{43}=DPBC\), und
\[x:DA=PBCD:ABCD=p:p+q+r+s\]
(\Go{or-1.1-s25}{§. 25}), wie vorhin. Auf eben die Art lassen sich auch die Werthe von \(y\) und \(z\) unabhängig von den allgemeinen Formeln in \Go{or-1.1-s118}{§. 118} finden.

\SecKey{1.1-s126}§. 126. Sämmtliche Formeln, durch welche die barycentrische Bestimmungsart eines Punctes auf die gewöhnliche Bestimmung durch Coordinaten reducirt wird, lassen sich noch etwas einfacher darstellen, wenn man zuvor jeden Coefficienten des Ausdrucks durch \NFolio{MB1}{150}die Summe aller dividirt. Denn heissen die dadurch entstehenden neuen Coefficienten \(\mathfrak{p}\), \(\mathfrak{q}\), \(\mathfrak{r}\), \(\ldots\), so dass:
\[\mathfrak{p}=\frac{p}{p+q+r+..},\quad \mathfrak{q}=\frac{q}{p+q+r+..},\quad \mathfrak{r}=\frac{r}{p+q+r+..},\]
u. s. w., also
\[\mathfrak{p}+\mathfrak{q}+\mathfrak{r}+..=1\text{ und }P=\mathfrak{p}A+\mathfrak{q}B+\mathfrak{r}C+..,\]
so verschwindet in den Formeln für die Coordinaten der Nenner. Insbesondere werden dadurch die Formeln I), II), III):
\[x=\mathfrak{p}.BA, \tag*{I)}\]
wo
\[P=\mathfrak{p}A+\mathfrak{q}B;\]
\[x=\mathfrak{p}.CA,\quad y=\mathfrak{q}.CB, \tag*{II)}\]
wo
\[P=\mathfrak{p}A+\mathfrak{q}B+\mathfrak{r}C;\]
\[x=\mathfrak{p}.DA,\quad y=\mathfrak{q}.DB,\quad z=\mathfrak{r}.DC, \tag*{III)}\]
wo
\[P=\mathfrak{p}A+\mathfrak{q}B+\mathfrak{r}C+\mathfrak{s}D;\]
oder geradezu:
\[x=\mathfrak{p}; \tag*{I)}\]
\[x=\mathfrak{p},\quad y=\mathfrak{q}; \tag*{II)}\]
\[x=\mathfrak{p},\quad y=\mathfrak{q},\quad z=\mathfrak{r}; \tag*{III)}\]
wenn man zur positiven Masseinheit jeder Coordinate die Entfernung nimmt, um welche von dem zum Anfangspunct gewählten Fundamentalpuncte der andere Fundamentalpunct absteht, welcher in der der Coordinate parallelen Axe liegt, und wenn man somit die Richtung einer jeden Axe von dem ersteren Fundamentalpuncte nach dem letzteren hin als die positive festsetzt. Bei diesen Annahmen sind daher die Coordinaten den Coefficienten selbst gleich.

So wie nun, wenn
\[P=\mathfrak{p}A+\mathfrak{q}B+\mathfrak{r}C\]
ist, und \(CA\), \(CB\) als die Axen genommen werden, \(\mathfrak{p}\), \(\mathfrak{q}\) die Coordinaten von \(P\) sind: eben so sind \(\mathfrak{q}\), \(\mathfrak{r}\) die Coordinaten desselben Punctes, wenn man \(AB\), \(AC\) zu Axen nimmt; und \(\mathfrak{r}\), \(\mathfrak{p}\) die Coordinaten für \(BC\), \(BA\) als Axensystem. Ein jeder dreigliedrige \emph{A}\Sic{44}usdruck für einen Punct in einer Ebene lässt sich demnach als eine Zusammenstellung dreier Coordinatensysteme betrachten, von denen je zwei eine Axe gemeinschaftlich haben, und deren drei wesentlich verschiedene Axen das Fundamentaldreieck bilden.

Auf gleiche Art sind die Coefficienten in dem viergliedrigen Ausdrucke für einen Punct im Raume, nach vorangegangener Division \NFolio{MB1}{151}durch die Summe der Coefficienten, nichts Anderes, als die Coordinaten des Punctes auf vier verschiedene Systeme bezogen, deren Anfangspuncte die Spitzen, und deren Axen die Kanten der Fundamentalpyramide sind.

Handelt es sich endlich um einen in einer Geraden liegenden Punct
\[P=\mathfrak{p}A+\mathfrak{q}B,\]
so ist \(\mathfrak{p}\) oder \(\mathfrak{q}\) die Abscisse von \(P\), je nachdem man \(B\) oder \(A\) zum Anfangspunct nimmt.

\SecKey{1.1-s127}§. 127. Die im Vorigen gemachten Annahmen, dass die Fundamentallinien zu Axen genommen, und die zu verschiedenen Axen gehörigen Coordinaten durch verschiedene Längeneinheiten gemessen werden, jede Coordinate nämlich durch den gegenseitigen Abstand der zwei in der ihr zugehörigen Axe liegenden Fundamentalpuncte, diese Annahmen sollen, der einfachern Rechnung wegen, auch bei den nun folgenden Anwendungen geltend bleiben. So wie aber bisher die gegenseitigen Abstände der Fundamentalpuncte unbeachtet gelassen wurden, so werden auch nunmehr nicht bloss die Axenwinkel, sondern auch dass\Sic{45} Verhältniss der Einheiten, womit die Coordinaten der verschiedenen Axen gemessen werden, unbestimmt bleiben. Die grössere Allgemeinheit, welche damit die gewöhnliche Bestimmung durch Coordinaten erlangt, wird späterhin den Gegenstand einer besonderen Untersuchung ausmachen. Gegenwärtig werde nur noch bemerkt, dass, indem man die gegenseitigen Abstände der Fundamentalpuncte, oder vielmehr das gegenseitige Verhältniss dieser Abstände unbestimmt lässt, auch die Winkel des Fundamentaldreiecks und der Fundamentalpyramide, und damit alle Winkel einer darauf bezogenen Figur, so wie alle anderen von Winkelfunctionen abhängigen Verhältnisse unbestimmt bleiben, zu welchen letzteren z. B. das Verhältniss zweier Geraden gehört, die nicht Theile einer und derselben Geraden sind.

\SecKey{1.1-s128}§. 128. Nur dadurch, dass man die Abstände der Fundamentalpuncte mit berücksichtigt und dieselben in die Coefficienten der Fundamentalpuncte einführt, ist man vermögend, Puncte, Linien, etc. auszudrücken, deren Lage gegen die Fundamentalpuncte durch Winkelfunctionen bestimmt ist. So findet sich z. B., wenn man die Seiten des Fundamentaldreiecks \(BC\), \(CA\), \(AB\), resp. mit \(a\), \(b\), \(c\) bezeichnet,
\[P\equiv aA+bB+cC\] \NFolio{MB1}{152}als der Mittelpunct des in das Dreieck \(ABC\) beschriebenen Kreises. Denn ist \(P\) der gedachte Punct, so sind die Dreiecke \(PBC\), \(PCA\), \(PAB\) den halben Producten aus \(a\), \(b\), \(c\) in den Halbmesser des Kreises gleich und verhalten sich folglich wie \(a:b:c\). Dasselbe Verhältniss giebt aber auch der Ausdruck zu erkennen.

Eben so wird man ohne Schwierigkeit finden, dass, wenn man den Punct, in welchem sich die drei von den Spitzen auf die gegenüberstehenden Seiten des Dreiecks gefällten Perpendikel schneiden,
\[Q\equiv fA+gB+hC\]
setzt, der Mittelpunct des umschriebenen Kreises
\[R\equiv (g+h)A+(h+f)B+(f+g)C\]
ist, und, \(a\), \(b\), \(c\) in der vorigen Bedeutung genommen, sich verhalten muss:
\[f:g:h=\frac{1}{b^{2}+c^{2}-a^{2}}:\frac{1}{c^{2}+a^{2}-b^{2}}:\frac{1}{a^{2}+b^{2}-c^{2}}.\]

Hieraus ergiebt sich ferner sehr leicht:
\[Q+2R=A+B+C=3S,\]
woraus der bekannte Satz fliesst, dass in jedem Dreiecke der gemeinschaftliche Durchschnitt der Perpendikel von den Spitzen auf die gegenüberstehenden Seiten, \(Q\), der Mittelpunct des umschriebenen Kreises, \(R\), und der Schwerpunct des Dreiecks, \(S\), in einer geraden Linie liegen, und dass \(SQ=2RS\) ist.

Doch will ich mich hierbei nicht länger aufhalten, da dergleichen Ausdrücke so wie bisher auch in der Folge nicht vorkommen werden.

\ShortRule
\SecKey{1.1-s129}§. 129. \Sp{Aufgabe}. Aus dem Ausdrucke einer Curve in einer Ebene die Gleichung der Curve zwischen parallelen Coordinaten zu finden, und umgekehrt aus der Gleichung den Ausdruck herzuleiten.

\Sp{Auflösung}. Sei der Ausdruck für die Curve:
\[pA+qB+rC,\]
wo \(p\), \(q\), \(r\) gegebene Functionen einer Veränderlichen \(v\) sind, so findet sich, \(CA\) und \(CB\) zu Axen und resp. Längenmassen genommen, die gesuchte Gleichung zwischen \(x\) und \(y\), wenn man aus den Gleichungen
\[(p+q+r)x=p,\quad (p+q+r)y=q\]
\(v\) eliminirt. --- Für den umgekehrten Fall suche man \(x\) und \(y\) als, wo möglich rationale, Functionen einer dritten Veränderlichen \(v\) darzustellen, welche der gegebenen Gleichung zwischen \(x\) und \(y\) \NFolio{MB1}{153}Genüge leisten. Diese Functionen für \(x\) und \(y\) in
\[xA+yB+(1-x-y)C\tag*{II*)}\]
substituirt, erhält man den gesuchten Ausdruck (\Go{or-1.1-s123}{§. 123}, \emph{b}).

\SecKey{1.1-s130}§. 130. \Sp{Beispiele}. 1) Es ist in \Go{or-1.1-s61}{§. 61} bewiesen worden, dass jeder Ausdruck für eine Curve der zweiten Ordnung durch Veränderung der Fundamentalpuncte auf die einfache Form:
\[\alpha A+vB+v^{2}C\]
zurückgeführt werden kann. Um nun die dieser Curve entsprechende Gleichung zu finden, setze man dem Vorigen gemäss:
\[(\alpha+v+v^{2})x=\alpha,\quad (\alpha+v+v^{2})y=v.\]
Hieraus folgt sogleich
\[v=\alpha\frac{y}{x},\]
und wenn man damit \(v\) aus der einen oder anderen dieser Gleichungen eliminirt:
\[x^{2}+xy+\alpha y^{2}=x,\]
die Gleichung für eine Linie der zweiten Ordnung auch im gewöhnlichen Sinne, d. h. für einen Kegelschnitt. Wie schon in \Go{or-1.1-s63}{§. 63} angedeutet wurde, so erhellet auch aus dieser Gleichung, dass die Linie eine Ellipse, Hyperbel oder Parabel ist, je nachdem \(\alpha\) grösser, kleiner, gleich \(\frac{1}{4}\) genommen wird.

Setzt man die Längen \(CA\) und \(CB\), nach einem und demselben Massstab gemessen, resp. gleich \(a\) und \(b\), so hat man, wenn in der Gleichung die Coordinaten durch denselben Massstab ausgedrückt werden sollen, für \(x\) und \(y\) nur \(\frac{x}{a}\) und \(\frac{y}{b}\) zu substituiren, und man erhält:
\[b^{2}x^{2}+abxy+\alpha a^{2}y^{2}=ab^{2}x.\]

Das Kennzeichen, zu welcher Art von Kegelschnitten die Gleichung gehöre (\(\alpha\) grösser, kleiner, gleich \(\frac{1}{4}\)), wird hierdurch nicht geändert.

2) Sei folgender Ausdruck für eine Linie der dritten Ordnung gegeben:
\[A+vB+v^{3}C,\]
so ist:
\[(1+v+v^{3})x=1,\quad (1+v+v^{3})y=v,\]
folglich \(v=\frac{y}{x}\), und wenn man damit \(v\) eliminirt:
\[x^{3}+x^{2}y+y^{3}=x^{2}.\]

Die Linie ist also auch ihrer Gleichung nach von der dritten Ordnung.

\NFolio{MB1}{154}Die \Go{or-fig-MB1_154.28}{Fig. 28} giebt eine Abbildung dieser Curve. Sie hat (\Go{or-1.1-s78}{§. 78}) bei \(A\) einen Wendungspunct und \(AB\) zur Tangente. Setzt man sodann \(v=\frac{1}{w}\), so wird der Ausdruck:
\[w^{3}A+w^{2}B+C,\]
und es erhellet aus \Go{or-1.1-s79}{§. 79}, dass die Curve bei \(C\) eine Spitze der ersten Art bildet und von \(CB\) berührt wird. Endlich giebt der einzige in der Coefficientensumme enthaltene Factor,
\[v+(0,68232=a),\]
zu erkennen, dass die Curve zwei, nach entgegengesetzten Richtungen sich erstreckende, unendliche Aeste mit einer geradlinigen Asymptote hat (\Go{or-1.1-s94}{§. 94}). Um letztere zu finden, setze man jenen Factor
\[v+a=z,\]
substituire \(z-a\) für \(v\) im Ausdrucke der Curve und behalte bloss die erste Potenz von \(z\) bei. Dies giebt den Ausdruck der Asymptote:
\[A+(z-a)B+(3a^{2}z-a^{3})C.\]

Die Durchschnitte derselben mit den Fundamentallinien sind daher:
\[B+3a^{2}C,\quad 2a^{3}C+A,\quad A-\frac{2}{3}aB,\]
oder
\[B+1,397\,C,\quad C+1,574\,A,\quad A-0,455\,B,\]
wonach man die Asymptote leicht construiren kann.

\Figs{\OneFig{MB1_154.28}{28}}
3) Die Gleichung für die Hyperbel zwischen ihren Asymptoten ist:
\[xy=k.\]

Um diese Gleichung in einen Ausdruck umzuwandeln, setze man \(x=v\) und mithin \(y=\frac{k}{v}\). Substituirt man diese Werthe in II*), so kommt nach Wegschaffung der Brüche:
\[v^{2}A+kB+(v-v^{2}-k)C,\]
der Ausdruck für eine Hyperbel, von welcher \(CA\) und \(CB\), als die Axen des vorigen Coordinatensystems, die Asymptoten sind.

Etwas einfacher wird der Ausdruck, wenn man zur dritten Fundamentallinie \(AB\), eine Tangente der Hyperbel nimmt. Nach \Go{or-1.1-s63}{§. 63}, 2 muss alsdann der Coefficient von \(C\) ein Quadrat, folglich \(k=\frac{1}{4}\) sein, und der Ausdruck wird:
\[v^{2}A+\frac{1}{4}B-(v-\frac{1}{2})^{2}C,\]
oder
\[w^{2}A+B-(w+1)^{2}C,\]
wenn man
\[v=-\frac{1}{2}w\] \NFolio{MB1}{155}setzt; der Ausdruck für eine Hyperbel, wo \(CA\) und \(CB\) die Asymptoten, und \(AB\) irgend eine Tangente ist. Für den Berührungspunct der letzteren ist \(v=\frac{1}{2}\) oder \(w=-1\), und folglich dieser Punct selbst \(\equiv A+B\), wonach, wie schon sonst bekannt, der zwischen den Asymptoten enthaltene Theil einer Tangente in dem Berührungspuncte halbirt wird.

Für \(k=\frac{1}{4}\) wird die Gleichung der Hyperbel: \(xy=\frac{1}{4}\), die zufolge des Vorigen von der Beschaffenheit sein muss, dass die Gerade durch die beiden Puncte \(A\), \(B\), welche in den Asymptoten oder Axen von dem Anfangspuncte \(C\) um die resp. Längeneinheiten abstehen, die Hyperbel berührt. In der That ist die Gleichung dieser Geraden:
\[x+y=1,\]
sie selbst aber eine die Hyperbel im Puncte (\(x=\frac{1}{2}\), \(y=\frac{1}{2}\)) berührende.

Nachträglich muss ich hier eine Erinnerung, die Summe der Coefficienten betreffend, beifügen. Diese Summe ist im vorliegenden Beispiele gleich \(v\), indem sich die Quadrate von \(v\) gegenseitig aufheben; und es scheint hiernach, als ob die Curve bloss einen unendlich entfernten Punct, den Punct \(B-C\) für \(v=0\), und mithin nur eine Asymptote \(BC\) hätte. Man bemerke aber, dass, so oft in der Summe der Coefficienten eines Ausdrucks die höchsten Potenzen der Veränderlichen \(v\) sich aufheben, die Summe auch für \(v=\infty\) als in Null übergehend betrachtet werden muss, indem für \(v=\infty\) alle niedrigeren Potenzen von \(v\) gegen die höchste nicht mehr in Betracht kommen. --- So reducirt sich unser Ausdruck der Hyperbel, wenn nur die Quadrate von \(v\) beibehalten werden, auf \(v^{2}A-v^{2}C\), und giebt dadurch das Dasein noch einer zweiten Asymptote \(AC\) zu erkennen. --- Will man das Unendliche nicht zu Hülfe nehmen, so substituire man, vor der Summirung der Coefficienten, für \(v\) irgend eine gebrochene Function, und es wird nach Wegschaffung der Brüche die Summe der Coefficienten auch den Nenner der Function als Factor enthalten, und folglich durch Annullirung desselben, als wodurch \(v=\infty\) wird, ebenfalls gleich 0 werden. --- Setzt man z. B.
\[v=\frac{1}{2}\frac{z+1}{z-1},\]
so wird
\[v-\frac{1}{2}=\frac{1}{z-1},\]
und hierdurch der vorige Ausdruck:
\[(z+1)^{2}A+(z-1)^{2}B-4C,\] \NFolio{MB1}{156}wo die Summe der Coefficienten gleich \(2(z^{2}-1)\), für \(z=\pm 1\) null wird. Es giebt aber \(z=1\) die Asymptote \(AC\), und \(z=-1\) die Asymptote \(BC\).

4) Sei die Gleichung für eine Ellipse zwischen zusammengehörigen Durchmessern \(2a\) und \(2b\):
\[\frac{x^{2}}{a^{2}}+\frac{y^{2}}{b^{2}}=1\]
in einen Ausdruck zu verwandeln. Um fürs erste \(x\) und \(y\) als rationale Functionen einer dritten Veränderlichen darzustellen, setze man
\[\frac{y}{b}=\sqrt{1-\frac{x^{2}}{a^{2}}}=1-\frac{xv}{a},\]
und man erhält nach gehöriger Entwickelung:
\[x=\frac{2av}{1+v^{2}},\quad y=\frac{b(1-v^{2})}{1+v^{2}}.\]

Diese Werthe in II*) substituirt, geben:
\[2avA+b(1-v^{2})B+[1-b-2av+(1+b)v^{2}]C,\]
den Ausdruck einer Ellipse, deren Mittelpunct \(C\), und von welcher zwei zusammengehörige Durchmesser \(2a\) und \(2b\) in die Fundamentallinien \(CA\) und \(CB\) fallen. \(2a\) und \(2b\) sind daher in dem Ausdrucke als die Zahlenwerthe dieser Linien, erstere durch \(CA\) und letztere durch \(CB\) als Einheit gemessen, zu betrachten. Setzt man folglich \(a=1\), d. i. \(=CA\), so wird \(A\) der Endpunct eines Durchmessers, und es kommt der Ausdruck:
\[2vA+b(1-v^{2})B+[(1-v)^{2}-b(1-v^{2})]C,\]
wo, wie gehörig (\Go{or-1.1-s63}{§. 63}, 3), die Coefficienten von \(B\) und \(C\) einen gemeinschaftlichen Factor, \(1-v\), haben. Setzt man noch \(b=1\), d. i. gleich \(CB\), so geht die Ellipse auch durch \(B\), und der Ausdruck wird:
\[2vA+(1-v^{2})B-2v(1-v)C,\]
in welchem auch die Coefficienten von \(B\Sic{46}\) und \(C\) einen Factor, \(v\), gemein haben. Es ist dies also der Ausdruck einer Ellipse, von welcher die Fundamentalseiten \(CA\) und \(CB\) ihrer Lage und Grösse nach zwei zusammengehörige Halbmesser sind.

\SecKey{1.1-s131}§. 131. \Sp{Aufgabe}. Aus dem Ausdrucke für eine Curve im Raume die beiden Gleichungen der Curve, und umgekehrt aus den Gleichungen derselben den Ausdruck zu finden.

\Sp{Auflösung}. Der Ausdruck für die Curve sei:
\[pA+qB+rC+sD,\] \NFolio{MB1}{157}wo demnach \(p\), \(q\), \(r\), \(s\) gegebene Functionen einer Veränderlichen \(v\) sind. Durch Elimination dieses \(v\) aus den drei Gleichungen:
\[(p+q+r+s)x=p,\quad (p+q+r+s)y=q,\quad (p+q+r+s)z=r,\]
erhält man zwei Gleichungen zwischen den den Fundamentallinien \(DA\), \(DB\), \(DC\) parallelen Coordinaten \(x\), \(y\), \(z\), welche Gleichungen die gesuchten für die Curve sein werden.

Sind umgekehrt die zwei Gleichungen zwischen \(x\), \(y\), \(z\) gegeben, so suche man drei, wo möglich rationale Functionen einer Veränderlichen \(v\) zu erhalten, die, resp. für \(x\), \(y\), \(z\) in die Gleichungen gesetzt, ihnen Genüge leisten. Die Substitution dieser Functionen in
\[xA+yB+zC+(1-x-y-z)D\tag*{III*)}\]
giebt den gesuchten Ausdruck (\Go{or-1.1-s125}{§. 125}, \emph{b}).

\SecKey{1.1-s132}§. 132. \Sp{Beispiele}. 1) Der allgemeine Ausdruck für die Linien der dritten Ordnung im Raume lässt sich (\Go{or-1.1-s96}{§. 96}) durch Veränderung der Fundamentalpuncte immer auf die einfache Form:
\[aA+bvB+cv^{2}C+dv^{3}D\]
reduciren. Man setze nun:
\[a+bv+cv^{2}+dv^{3}=t,\]
so ist:
\[tx=a,\tag*{1)}\]
\[\EqKey{or-eq-749-2}ty=bv,\tag*{2)}\]
\[\EqKey{or-eq-749-3}tz=cv^{2},\tag*{3)}\]
woraus sich sogleich
\[b^{2}xz=acy^{2}\tag*{4)}\]
als die eine Gleichung zwischen \(x\), \(y\), \(z\) ergiebt. Ferner ist:
\[t(x+y+z)=a+bv+cv^{2}=t-dv^{3},\]
und wenn man darin für \(v^{3}\) den aus \Go{or-eq-749-2}{2)} und \Go{or-eq-749-3}{3)} hervorgehenden Werth \(\frac{b}{c^{2}}t\frac{z^{2}}{y}\) substituirt:
\[c^{2}y(1-x-y-z)=bdz^{2},\tag*{5)}\]
die andere Gleichung für die Curve.

2) Seien die zwei Gleichungen für eine Curve im Raume gegeben:
\[yz+zx+xy=0,\quad xyz=1.\]
Hieraus \(z\) eliminirt, erhält man:
\[x+y+x^{2}y^{2}=0.\]
Man setze nun \(y=vx\), so wird letztere Gleichung nach geschehener Division mit \(x\):
\NFolio{MB1}{158}\[1+v+v^{2}x^{3}=0,\]
woraus
\[x=-\sqrt[3]{\frac{1+v}{v^{2}}},\quad y=-\sqrt[3]{v(1+v)},\quad z=\frac{1}{xy}=\sqrt[3]{\frac{v}{(1+v)^{2}}}\]
folgt. Hiermit sind nun zwar \(x\), \(y\), \(z\) als Functionen einer vierten Veränderlichen dargestellt, aber als irrationale Functionen derselben, die sich auch durch kein Mittel in rationale verwandeln lassen. Man kann daher nichts weiter thun, als diese irrationalen Werthe für \(x\), \(y\), \(z\) im Ausdrucke III*) substituiren.

\SecKey{1.1-s133}§. 133. \Sp{Aufgabe}. Aus dem Ausdrucke einer Fläche die Gleichung derselben, und umgehrt\Sic{47} aus der Gleichung den Ausdruck zu finden.

\Sp{Auflösung}. Der Ausdruck für die Fläche sei:
\[pA+qB+rC+sD,\]
wo \(p\), \(q\), \(r\), \(s\) gegebene Functionen zweier Veränderlichen \(v\) und \(w\) sind. Eliminirt man diese beide aus den drei Gleichungen:
\[(p+q+r+s)x=p,\quad (p+q+r+s)y=q,\quad (p+q+r+s)z=r,\]
so ist die resultirende Gleichung zwischen \(x\), \(y\), \(z\) die gesuchte für die Fläche.

Ist dagegen die Gleichung zwischen \(x\), \(y\), \(z\) gegeben, so suche man jede dieser drei Veränderlichen als eine wo möglich rationale Function zweier anderer \(v\) und \(w\) auf eine die Gleichung befriedigende Weise darzustellen, und man erhält durch Substitution dieser Functionen in
\[xA+yB+zC+(1-x-y-z)D\tag*{III*)}\]
den gesuchten Ausdruck.

\SecKey{1.1-s134}§. 134. \Sp{Beispiele}. 1) Die Fläche, deren Ausdruck
\[A+tB+uC+(it^{2}+ktu+lu^{2})D\]
(\Go{or-1.1-s110}{§. 110}), gehört auch ihrer Gleichung nach zu der zweiten Ordnung. Um dieses darzuthun, setze man die Summe der Coefficienten:
\[1+t+u+it^{2}+ktu+lu^{2}=\sigma,\]
und es wird: \(\sigma x=1\), \(\sigma y=t\), \(\sigma z=u\), mithin
\[\sigma=\frac{1}{x},\quad t=\frac{y}{x},\quad u=\frac{z}{x},\]
und wenn man diese Werthe in der Gleichung für \(\sigma\) substituirt und dann gehörig ordnet:
\NFolio{MB1}{159}\[x(1-x-y-z)=iy^{2}+kyz+lz^{2},\]
die gesuchte Gleichung von der zweiten Ordnung.

2) Die Gleichung für das hyperbolische Hyperboloid ist, wenn man drei zusammengehörige Durchmesser zu den Axen \(X\), \(Y\), \(Z\), und die Hälften derselben resp. zu den Längenmassen der ihnen parallelen Coordinaten nimmt:
\[x^{2}+y^{2}-z^{2}=1.\]

Um nun \(x\), \(y\), \(z\) als rationale Functionen zweier Veränderlichen auszudrücken, gebe man der Gleichung die Form:
\[(y+z)(y-z)=(1+x)(1-x).\]
Setzt man demnach
\[y+z=w(1+x),\]
so ist
\[y-z=\frac{1}{w}(1-x),\]
woraus in Verbindung
\[2y=w(1+x)+\frac{1}{w}(1-x),\quad 2z=w(1+x)-\frac{1}{w}(1-x)\]
folgt. Man substituire diese Werthe für \(y\) und \(z\) in III*), und man bekommt für das Hyperboloid den Ausdruck:
\[\begin{gathered}2wxA+[w^{2}(1+x)+1-x]B+[w^{2}(1+x)-1+x]C\\+2w[1-x-w(1+x)]D,\end{gathered}\]
nach welchem die Fläche der dritten Ordnung anzugehören scheint. Allein man wird bald gewahr, dass sich der Ausdruck auf die zweite Ordnung bringen lässt, wenn man ihn mit \(1+x\) dividirt und hierauf \(\frac{1-x}{1+x}=u\) statt \(x\) für die eine Veränderliche nimmt; hierdurch wird er:
\[(1-u)wA+(w^{2}+u)B+(w^{2}-u)C+2w(u-w)D.\]

Noch etwas einfacher erhält man den Ausdruck, wenn man \(u=vw\) setzt, und ihn somit durch \(w\) theilbar macht:
\[(1-vw)A+(w+v)B+(w-v)C-2w(1-v)D,\]
der Ausdruck für das hyperbolische Hyperboloid (\Go{or-1.1-s113}{§. 113}), von welchem \(D\) der Mittelpunct, und \(DA\), \(DB\), \(DC\), ihrer Lage und Grösse nach, drei zusammengehörige Halbmesser, die zwei ersteren reell, der dritte imaginär sind.

Setzt man in diesem Ausdrucke die Coefficienten von \(C\), \(B\), \(A\) der Reihe nach gleich 0, so bekommt man die Durchschnitte der Fläche mit den Coordinatenebenen \(DAB\), \(DAC\), \(DBC\):
\NFolio{MB1}{160}\[\begin{gathered}(1-v^{2})A+2vB-2v(1-v)D,\text{ für }w=v;\\(1+v^{2})A-2vC+2v(1-v)D,\text{ für }w=-v;\\(1+v^{2})B+(1-v^{2})C-2(1-v)D,\text{ für }w=\frac{1}{v},\end{gathered}\]
oder wenn man \(v=\frac{1+u}{1-u}\) setzt:
\[(1+u^{2})B-2uC+2u(1-u)D.\]

Der erste dieser drei Ausdrücke entspricht der Gleichung
\[x^{2}+y^{2}=1,\]
und gehört demnach einer Ellipse, von welcher \(DA\) und \(DB\) zusammengehörige Halbmesser sind (\Go{or-1.1-s130}{§. 130}, 4). Der zweite entspricht der Gleichung
\[x^{2}-z^{2}=1,\]
und gilt daher für eine Hyperbel, von welcher \(DA\) ein reeller und \(DC\) der zugehörige imaginäre Halbmesser ist. Eben so bezieht sich der dritte Ausdruck, dem die Gleichung
\[y^{2}-z^{2}=1\]
zukommt, auf eine Hyperbel mit \(DB\) als reellem und \(DC\) als imaginärem Halbmesser.

Setzt man endlich in dem Ausdrucke des Hyperboloids den Coefficienten von \(D=0\), also \(w=0\), oder \(v=1\), so ergiebt sich der Durchschnitt der Fläche mit der Ebene \(ABC\). Es kommt aber für \(w=0\) die Linie
\[A+vB-vC,\]
d. h. eine durch \(A\) mit \(BC\) gezogene Parallele; für \(v=1\) die Linie
\[(1-w)A+(1+w)B-(1-w)C,\]
d. h. eine Parallele mit \(AC\) durch \(B\). Heisst daher \(E\) der Durchschnitt der beiden Parallelen, so ist \(BCAE\) ein Parallelogramm, dessen Ebene das Hyperboloid in den Seiten \(AE\), \(BE\) schneidet und folglich in \(E\) berührt (\Go{or-1.1-s111}{§. 111}). Dies liefert uns folgenden Satz:

\emph{Construirt man ein Octaëder, dessen sechs Spitzen die Endpuncte drei zusammengehöriger Durchmesser eines hyperbolischen Hyperboloids sind, so wird jede der acht Seitenflächen des Octaëders das Hyperboloid berühren, dergestalt, dass der Berührungspunct einer Seitenfläche, mit den drei darin liegenden Endpuncten der Durchmesser ein Parallelogramm bildet, von welchem die Linie durch die Endpuncte der beiden reellen Durchmesser die eine Diagonale ist, und dass die in dem Berührungspuncte zusammenstossenden Seiten des Parallelogramms die zwei Geraden sind, in denen das Hyperboloid von der Ebene des Parallelogramms zugleich geschnitten wird.}

\SecKey{1.1-s135}\NFolio{MB1}{161}§. 135. Wenn wir uns bisher nur mit solchen Ausdrücken für Linien und Flächen beschäftigten, deren Coefficienten rationale Functionen der Veränderlichen waren, und in den eben vorgelegten Aufgaben bei Verwandlung der Gleichungen in Ausdrücke die Forderung machten, für letztere wo möglich rationale Coefficienten zu erhalten zu suchen, so geschah dieses aus dem Grunde, weil sich aus solchen Ausdrücken die Eigenschaften der durch sie dargestellten Linien und Flächen am leichtesten herleiten lassen. Offenbar aber ist die Bedingung der Rationalität nichts wesentlich Nothwendiges, und man sieht bald, dass es unendlich mehr algebraische Linien und Flächen giebt, welche durch Ausdrücke mit rationalen Coefficienten nicht dargestellt werden können, als solche, bei denen dieses möglich ist, und dass hinwiederum nur bei einem sehr kleinen Theile der ersteren die Veränderlichen der Gleichung durch irrationale Functionen darstellbar sind, wie in \Go{or-1.1-s132}{§. 132}, 2, während bei dem ungleich grösseren Theile derselben, wegen der Unvollkommenheit der Algebra, eine gesonderte Darstellung der Veränderlichen nicht einmal mit Anwendung irrationaler Formen möglich ist. Alsdann bleibt nichts übrig, als dem Ausdrucke seine allgemeine Form II*) oder III*) zu lassen, und die eine oder zwei gegebene Gleichungen zwischen \(x\), \(y\) oder \(x\), \(y\), \(z\) darunter zu schreiben.

Weil aber die rationalen Ausdrücke wegen der Leichtigkeit ihrer Behandlung den übrigen Ausdrücken immer vorzuziehen sind, und es auch in rein analytischer Hinsicht interessant ist, zu wissen, wenn die Veränderlichen einer Gleichung als rationale Functionen einer anderen Veränderlichen angegeben werden können, so wollen wir gegenwärtig den Zusammenhang zwischen rationalen Ausdrücken und Gleichungen, und den Uebergang von den einen zu den anderen etwas allgemeiner untersuchen, dabei aber, um nicht zu weitläufig zu werden, und nicht zu vielen Schwierigkeiten zu begegnen, bei Ausdrücken und Gleichungen bloss für Linien in Ebenen stehen bleiben.

\SecKey{1.1-s136}§. 136. Um mit dem Leichtesten den Anfang zu machen, so betrachten wir zuerst den Ausdruck für eine Linie der ersten Ordnung. Sei der Coefficient von \(A=a+a'v\), der Coefficient von \(B=b+b'v\), und die Summe aller drei Coefficienten \(=e+e'v\), so ergiebt sich die Gleichung für die Linie durch Elimination von \(v\) aus den zwei Gleichungen:
\[\EqKey{or-eq-764-1}x=\frac{a+a'v}{e+e'v},\tag*{1)}\]
\NFolio{MB1}{162}\[\EqKey{or-eq-764-2}y=\frac{b+b'v}{e+e'v}.\tag*{2)}\]

Nun findet sich für einen bestimmten Werth von \(x\) aus \Go{or-eq-764-1}{1)} ein bestimmter Werth von \(v\), und für diesen aus \Go{or-eq-764-2}{2)} ein bestimmter Werth von \(y\), so dass also jedem Werthe von \(x\) nur einer von \(y\), und so auch jedem von \(y\) nur einer von \(x\) entspricht. Man setze daher, um diesem Verhalten auf das Allgemeinste Genüge zu leisten:
\[0=1+\alpha x+\beta y+\gamma xy.\tag*{3*)}\]

Gebraucht man aber statt \(x\) und \(y\) zwei andere Veränderliche \(t\) und \(u\), welche beide von der lineären Form \(f+gx+hy\) sind, so sieht man leicht, dass, wegen der gleichen Nenner \((e+e'v)\) in \Go{or-eq-764-1}{1)} und \Go{or-eq-764-2}{2)}, \(t\) und \(u\) durch \(v\) ausgedrückt, ebenfalls von der Form \(\frac{k+lv}{e+e'v}\) sein müssen, und mithin jedem Werthe von \(t\) nur ein Werth von \(u\), und umgekehrt, entsprechen kann. Wenn man dagegen \(t\) und \(u\) statt \(x\) und \(y\) in 3*) einführt, so erhält man wegen des Gliedes \(\gamma xy\) auch noch die Quadrate von \(t\) und \(u\), und es würden hiernach auf jeden Werth von \(t\) zwei Werthe von \(u\), und umgekehrt, kommen, welches dem Ersteren widerspricht; folglich muss \(\gamma=0\) sein. Man setze also:
\[\EqKey{or-eq-766-3}0=1+\alpha x+\beta y.\tag*{3)}\]
Hierin für \(x\) und \(y\) ihre Werthe aus \Go{or-eq-764-1}{1)} und \Go{or-eq-764-2}{2)} substituirt, erhält man eine Gleichung von der Form:
\[0=\mathfrak{a}+\mathfrak{b}v,\tag*{4)}\]
wo \(\mathfrak{a}\) und \(\mathfrak{b}\) gegebene Functionen von \(a\), \(a'\), \(b\), \(b'\), \(e\), \(e'\), \(\alpha\), \(\beta\) sind. Es muss aber diese Gleichung für jeden Werth von \(v\) bestehen; folglich muss \(\mathfrak{a}=0\) und \(\mathfrak{b}=0\) sein. Aus diesen zwei Gleichungen lassen sich nun die Werthe der zwei noch Unbekannten \(\alpha\) und \(\beta\) entwickeln; und diese in \Go{or-eq-766-3}{3)} substituirt, erhält man die dem gegebenen Ausdrucke entsprechende Gleichung für die Linie, die folglich auch ihrer Gleichung nach zu der ersten Ordnung gehört.

Ganz dasselbe Verfahren lässt sich mit Erfolg auch bei den Ausdrücken von der zweiten Ordnung anwenden. Sei hier der Coefficient von \(A=a+a'v+a''v^{2}\), der Coefficient von \(B=b+b'v+b''v^{2}\), und die Summe aller drei Coefficienten \(=e+e'v+e''v^{2}\), so sind
\[\EqKey{or-eq-767-1}x=\frac{a+a'v+a''v^{2}}{e+e'v+e''v^{2}},\tag*{1)}\]
\[\EqKey{or-eq-767-2}y=\frac{b+b'v+b''v^{2}}{e+e'v+e''v^{2}}\tag*{2)}\] \NFolio{MB1}{163}die beiden Gleichungen, aus denen durch Elimination von \(v\) die Gleichung zwischen \(x\) und \(y\) hervorgeht. Jedem Werthe von \(x\) entsprechen hiernach zwei Werthe von \(v\), und jedem der beiden letzteren, wenn er in \Go{or-eq-767-2}{2)} substituirt wird, ein Werth von \(y\), also jedem Werthe von \(x\) zwei Werthe von \(y\), und eben so jedem \(y\) zwei \(x\). Die gesuchte Gleichung muss demnach rücksichtlich jeder der beiden Veränderlichen \(x\) und \(y\) vom zweiten Gerade\Sic{48} sein, und würde folglich im Allgemeinen die Form haben:
\[0=1+\alpha x+\beta y+\gamma x^{2}+\delta xy+\varepsilon y^{2}+\zeta x^{2}y+\eta xy^{2}+\vartheta x^{2}y^{2}.\]
Auf ähnliche Art wie vorhin zeigt sich aber auch hier, dass, wegen der gleichen Nenner \(e+e'v+e''v^{2}\) in \Go{or-eq-767-1}{1)} und \Go{or-eq-767-2}{2)}, alle Glieder, in denen die Summe der Exponenten von \(x\) und \(y\) grösser als 2 ist, wegfallen müssen. Man setze daher:
\[0=1+\alpha x+\beta y+\gamma x^{2}+\delta xy+\varepsilon y^{2},\tag*{3)}\]
und substituire darin für \(x\) und \(y\) ihre Werthe aus \Go{or-eq-767-1}{1)} und \Go{or-eq-767-2}{2)}; so kommt nach gehöriger Reduction eine Gleichung von der Form:
\[\EqKey{or-eq-767-4}0=\mathfrak{a}+\mathfrak{b}v+\mathfrak{c}v^{2}+\mathfrak{d}v^{3}+\mathfrak{e}v^{4},\tag*{4)}\]
wo \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\mathfrak{e}\) gegebene Functionen von \(a\), \(b\), \(e\), \(a'\), \(b'\), \(\ldots\) und \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) sind. Da nun der Gleichung \Go{or-eq-767-4}{4)} jeder beliebige Werth von \(v\) Genüge leisten muss, so hat man die fünf Gleichungen: \(\mathfrak{a}=0\), \(\mathfrak{b}=0\), \(\ldots\), \(\mathfrak{e}=0\), aus denen die Werthe der eben so viel Unbekannten \(\alpha\), \(\beta\), \(\ldots\), \(\varepsilon\), durch \(a\), \(b\), \(e\), \(a'\), \(b'\), \(\ldots\) ausgedrückt, gefunden werden können. Und somit ist der allgemeine Ausdruck für eine Linie der zweiten Ordnung in eine Gleichung verwandelt, die von der ebensovielten Ordnung ist.

\SecKey{1.1-s137}§. 137. Nach derselben Methode wollen wir nunmehr auch die Ausdrücke höherer Ordnungen zu behandeln versuchen. --- Um die dem allgemeinen Ausdrucke einer Linie von der dritten Ordnung entsprechende Gleichung zu finden, hat man aus zwei Gleichungen von der Form:
\[\EqKey{or-eq-768-1}x=\frac{a+a'v+a''v^{2}+a'''v^{3}}{e+e'v+e''v^{2}+e'''v^{3}},\tag*{1)}\]
\[\EqKey{or-eq-768-2}y=\frac{b+b'v+b''v^{2}+b'''v^{3}}{e+e'v+e''v^{2}+e'''v^{3}}\tag*{2)}\]
\(v\) zu eliminiren. Mittelst ähnlicher Schlüsse wie im vorigen §. zeigt sich, dass hier zu jedem Werthe der einen der beiden Veränderlichen \(x\) und \(y\) drei Werthe der anderen gehören. Dem gemäss setze man:
\[\EqKey{or-eq-768-3}0=1+\alpha x+\beta y+\gamma x^{2}+\delta xy+\varepsilon y^{2}+\zeta x^{3}+\eta x^{2}y+\vartheta xy^{2}+\iota y^{3},\tag*{3)}\] \NFolio{MB1}{164}wo wiederum wegen der gleichen Nenner in \Go{or-eq-768-1}{1)} und \Go{or-eq-768-2}{2)} alle Glieder weggelassen worden sind, in denen von den beiden Veränderlichen zwar jede für sich die dritte Potenz nicht übersteigt, aber die Summe der Exponenten grösser als 3 ist.

Hiernach wird also jedem Ausdrucke von der dritten Ordnung eine Gleichung von derselben Ordnung zugehören. Substituirt man aber in \Go{or-eq-768-3}{3)} für \(x\) und \(y\) ihre Werthe aus \Go{or-eq-768-1}{1)} und \Go{or-eq-768-2}{2)}, so kommt eine Gleichung:
\[\EqKey{or-eq-769-4}0=\mathfrak{a}+\mathfrak{b}v+\mathfrak{c}v^{2}+\ldots+\mathfrak{k}v^{9},\tag*{4)}\]
deren 10 Coefficienten \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\), \(\mathfrak{k}\) gegebene Functionen von \(a\), \(b\), \(e\), \(a'\), \(b'\), \(\ldots\) und \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) sind, und insgesammt gleich 0 sein müssen. Dies giebt 10 Gleichungen; dagegen sind nur 9 zu bestimmende Unbekannte \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\iota\) vorhanden. Es lassen sich also die letzteren nicht nur vollkommen bestimmen, sondern es bleibt nach Elimination derselben aus den 10 Gleichungen eine Gleichung zwischen \(a\), \(b\), \(e\), \(a'\), \(b'\), \(\ldots\) selbst zurück. Diese ist aber nothwendig eine identische, keine Bedingungsgleichung. Denn wäre sie das letztere, so könnten für solche Werthe \(a\), \(b\), \(e\), \(\ldots\), durch welche die Bedingung nicht erfüllt würde, auch die Gleichungen \(\mathfrak{a}=0\), \(\mathfrak{b}=0\), \(\ldots\) nicht neben einander bestehen; mithin könnte auch die angenommene Form der Gleichung \Go{or-eq-768-3}{3)} nicht die richtige sein, sondern müsste Glieder von noch höherer Ordnung, als der dritten, enthalten. Dies widerspricht aber erwiesenermassen der Natur der Gleichungen \Go{or-eq-768-1}{1)} und \Go{or-eq-768-2}{2)}. --- Allerdings ist es möglich, dass die nach dem gewöhnlichen Eliminationsprocess aus \Go{or-eq-768-1}{1)} und \Go{or-eq-768-2}{2)} sich ergebende Gleichung von einem höheren Grade als dem dritten erscheint. Alsdann kann man aber gewiss sein, dass durch die algebraischen Umformungen ein oder mehrere ungehörige Factoren hinzugekommen sind, die man durch Division wieder absondern, und somit die Gleichung auf den dritten Grad zurückbringen kann.~---

Fährt man auf dieselbe Art zu schliessen bei dem allgemeinen Ausdrucke von der vierten Ordnung fort, so kommt in den Gleichungen \Go{or-eq-768-1}{1)} und \Go{or-eq-768-2}{2)} noch die vierte Potenz von \(v\) hinzu, die dem Ausdrucke entsprechende Gleichung \Go{or-eq-768-3}{3)} muss von der vierten Ordnung sein, erhält folglich noch die 5 Glieder \(x^{4}\), \(x^{3}y\), \(x^{2}y^{2}\), \(xy^{3}\), \(y^{4}\) mit ihren zu bestimmenden Coefficienten, und die Gleichung \Go{or-eq-769-4}{4)} steigt dadurch bis auf den sechzehnten Grad. Hier giebt es also 14 zu bestimmende Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) und dazu 17 Gleichungen: \(\mathfrak{a}=0\), \(\mathfrak{b}=0\), \(\mathfrak{c}=0\), etc. Mithin bleiben, nach Elimination der ersteren aus den letzteren, 3 Gleichungen zwischen \(a\), \(b\), \(e\), \(a'\), \(b'\), \(\ldots\) zurück, welche, aus demselben Grunde wie vorhin, identische sein müssen.

\NFolio{MB1}{165}Ueberhaupt sieht man, dass eine Linie, die ihrem Ausdrucke nach von der \(m\)ten Ordnung ist, auch rücksichtlich ihrer Gleichung zu der \(m\)ten Ordnung gehört. Diese Gleichung enthält im Allgemeinen \(\frac{1}{2}(m+1)(m+2)\) Glieder, also
\[\frac{1}{2}(m+1)(m+2)-1=\frac{1}{2}m(m+3)\]
zu bestimmende Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) Substituirt man hierin für \(x\) und \(y\) ihre durch \(v\) gegebenen Werthe, so gelangt man zu einer Gleichung für \(v\), die von\Sic{49} \(m^{2}\)ten Grade ist, und deren \(m^{2}+1\) Coefficienten, sämmtlich gleich 0 gesetzt, die zur Bestimmung der Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) erforderlichen Gleichungen geben. Man hat folglich
\[m^{2}+1-\frac{1}{2}m(m+3)=\frac{1}{2}(m-1)(m-2)\]
Gleichungen mehr, als zu bestimmende Grössen; es muss daher, weil die Gleichung für die Linie unbedingt von der \(m\)ten Ordnung ist, zwischen den \(m^{2}+1\) Gleichungen ein solcher Zusammenhang stattfinden, dass aus beliebigen \(\frac{1}{2}m(m+3)\) derselben, welche von einander unabhängig sind, die übrigen \(\frac{1}{2}(m-1)(m-2)\) abgeleitet werden können. Dass dieser Ueberschuss für \(m=1\) und \(m=2\) verschwinde, sahen wir bereits in \Go{or-1.1-s136}{§. 136}.

\SecKey{1.1-s138}§. 138. Wenden wir uns jetzt zu der umgekehrten Aufgabe: aus der gegebenen Gleichung einer Linie den entsprechenden Ausdruck zu finden, oder was dasselbe sagen will, die Veränderlichen \(x\) und \(y\) der Gleichung als rationale Functionen einer dritten Veränderlichen \(v\) darzustellen, welche der Gleichung Genüge leisten. Schon aus \Sp{Euler's} \emph{Introductio} (Tom. I, Cap. III \emph{De transformatione Functionum per substitutionem}) ist bekannt, dass dieses Geschäft nur bei den Gleichungen der ersten und zweiten Ordnung immer von statten geht, dagegen schon bei den Gleichungen der dritten Ordnung in den mehresten Fällen irrationale Formen unvermeidlich sind. Noch etwas näheren Aufschluss erhalten wir auf dem hier eingeschlagenen Wege.

Zuerst ist es gewiss, dass eine Gleichung der \(m\)ten Ordnung auch zu einem Ausdrucke der \(m\)ten Ordnung führen muss, wenn anders, die Gleichung in einen rationalen Ausdruck zu verwandeln, möglich ist; weil umgekehrt jedem Ausdrucke der \(m\)ten Ordnung eine Gleichung der ebensovielten Ordnung entspricht. Man denke sich nun, dass nach der im vorigen §. gezeigten Methode die Werthe der Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), durch \(a\), \(b\), \(e\), \(a'\), \(\ldots\) ausgedrückt, gefunden worden seien: so hat man \(\frac{1}{2}m(m+3)\) Gleichungen: \(\alpha=\ldots\), \(\beta=\ldots\), \(\ldots\), aus denen jetzt umgekehrt die Werthe von \(a\), \(b\), \(e\), \(a'\), \(\ldots\), \NFolio{MB1}{166}durch \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) ausgedrückt, zu entwickeln sind. Es lässt sich aber, wie in \Go{or-1.1-s69}{§. 69} bewiesen worden, die Anzahl der Constanten \(a\), \(b\), \(e\), \(a'\), \(\ldots\), unbeschadet der Allgemeinheit des Ausdrucks, auf \(3m-1\) zurückbringen, und es sind daher
\[\frac{1}{2}m(m+3)-3m+1=\frac{1}{2}(m-1)(m-2)\]
Gleichungen mehr, als zu bestimmende Grössen vorhanden. Da nun die Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) und folglich auch die ihnen zugehörigen \(\frac{1}{2}m(m+3)\) Gleichungen von einander ganz unabhängig sind, so eliminire man aus letzteren die \(3m-1\) zu bestimmenden Grössen, und man wird \(\frac{1}{2}(m-1)(m-2)\) Gleichungen zwischen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) bekommen, welche ebenfalls von einander unabhängig, mithin keine identischen sind, und folglich erfüllt werden müssen, wenn anders, die Gleichung für die Curve in einen rationalen Ausdruck zu verwandeln, möglich sein soll.

Für \(m=1\), 2, 3, 4, 5, etc. erhält \(\frac{1}{2}(m-1)(m-2)\) die resp. Werthe 0, 0, 1, 3, 6, etc. Ist also die Gleichung zwischen \(x\) und \(y\) nur von der ersten oder zweiten Ordnung, so lässt sich ohne weitere Bedingung ein ihr entsprechender rationaler Ausdruck finden. Dagegen muss bei einer Gleichung der dritten Ordnung eine gewisse Bedingungsgleichung zwischen ihren Coefficienten erfüllt werden, wenn \(x\) und \(y\) sich als rationale Functionen einer dritten Veränderlichen sollen ausdrücken lassen. Bei einer Gleichung der vierten Ordnung müssen zu demselben Zwecke 3 Bedingungsgleichungen erfüllt werden, u. s. w. Diese Bedingungsgleichungen selbst aber zu entwickeln, möchte eine sehr weitläufige Rechnung erfordern.

\selectlanguage{german}\frenchspacing
\UnitStart{1.2}{No. 1.2}{1.2. Von den Verwandtschaften der Figuren}
\Source{Leipzig: Barth, 1827. \emph{Gesammelte Werke}~I (1885), pp.~167--318}
\PaperTitle{\NFolio{MB1}{167}Zweiter Abschnitt.\NL Von den Verwandtschaften der Figuren und den daraus entspringenden Classen geometrischer Aufgaben.}
\NFolio{MB1}{169}\Head{\HeadMark{1.2-h776}{Erstes Capitel. Von der Gleichheit und Aehnlichkeit}Erstes Capitel.\NL Von der Gleichheit und Aehnlichkeit.}
\SecKey{1.2-s139}§. 139. Wenn in zwei Figuren jedem Puncte der einen Figur ein Punct der anderen entspricht, dergestalt, dass der gegenseitige Abstand je zweier Puncte der einen Figur dem gegenseitigen Abstande der entsprechenden Puncte in der anderen Figur gleich ist, so sind die Figuren einander \Sp{gleich und ähnlich}. Diese Erklärung der Gleichheit und Aehnlichkeit, --- denn als solche kann man den voranstehenden Satz betrachten, --- ist allgemein anwendbar, mögen die Figuren bloss aus isolirten Puncten, oder aus Linien, oder aus Flächen bestehen, mögen im ersteren Falle die Puncte in einer geraden Linie, oder in einer Ebene, oder im Raume überhaupt liegen.

Die einfachsten Figuren, welche einander gleich und ähnlich sein können, sind demnach Systeme, jedes aus zwei Puncten bestehend. Heissen \(A\) und \(B\) die zwei Puncte des einen Systems, \(A'\) und \(B'\) die ihnen entsprechenden, welche das andere System ausmachen, so sind, der Erklärung zufolge, die beiden Systeme einander gleich und ähnlich, wenn \(B'\) von \(A'\) eben so weit, als \(B\) von \(A\) absteht, oder in Zeichen: wenn \(A'B'=AB\) ist. --- Kommt zu dem Systeme \(A\), \(B\) ein dritter Punct \(C\) hinzu, gleichviel ob dieser mit \(A\) und \(B\) in einer Geraden, oder nicht, liegt, so ist \(C'\) der entsprechende Punct in dem anderen Systeme \(A'\), \(B'\), wenn \(C'A'=CA\) und \(C'B'=CB\). --- Wird dem Systeme \(A\), \(B\), \(C\) ein vierter Punct \(D\) hinzugefügt, mag dieser mit \(A\), \(B\), \(C\) in einer Ebene, oder ausserhalb derselben enthalten sein, so hat man \(D'\) als entsprechenden Punct in dem anderen Systeme \(A'\), \(B'\), \(C'\), wenn noch \(D'A'=DA\), \(D'B'=DB\), \(D'C'=DC\); u. s. w.

\SecKey{1.2-s140}\NFolio{MB1}{170}§. 140. \Sp{Aufgabe}. Ein System von \(n\) Puncten zu construiren, welches einem anderen gegebenen Systeme von \(n\) Puncten gleich und ähnlich ist.

\Sp{Auflösung}. Heissen die Puncte des gegebenen Systems: \(A\), \(B\), \(C\), \(D\), \(\ldots\), und die ihnen resp. entsprechenden in dem zu construirenden: \(A'\), \(B'\), \(C'\), \(D'\), \(\ldots\) Nun hat man drei Fälle zu unterscheiden, je nachdem die ersteren Puncte entweder in einer Geraden, oder in einer Ebene, oder im Raume überhaupt liegen.

Im ersten Falle nehme man \(A'\) wiederum in einer Geraden und trage darein \(A'B'=AB\), gleichviel auf welche Seite von \(A'\). Man trage ferner in diese Gerade \(A'C'=AC\), so dass \(C'\) mit \(B'\) auf einerlei oder verschiedenen Seiten von \(A'\) liegt, je nachdem \(C\) mit \(B\) auf einerlei oder verschiedenen Seiten von \(A\) befindlich ist. Eben so wie bei \(C\) verfahre man mit der Bestimmung aller übrigen Puncte. --- Hiernach ist also \(A'\) ganz willkürlich zu nehmen, jeder der übrigen \(n-1\) Puncte aber wird durch einen Abstand bestimmt, und es werden folglich zur Construction des ganzen Systems nicht mehr und nicht weniger als \(n-1\) Abstände als gegeben erfordert.

Wenn zweitens \(A\), \(B\), \(C\), \(\ldots\) in einer Ebene liegen, so liegen auch \(A'\), \(B'\), \(C'\), \(\ldots\) in einer Ebene. Der Ort von \(A'\) bleibt darin der Willkür überlassen; \(B'\) ist ein beliebiger Punct des Kreises, der aus \(A'\) als Mittelpunct mit \(AB\) als Halbmesser beschrieben wird; \(C'\) ist einer der beiden Durchschnitte der zwei Kreise, welche aus \(A'\) mit \(AC\) und aus \(B'\) mit \(BC\) beschrieben werden. Um einen der übrigen Puncte, z. B. \(D'\) zu finden, beschreibe man aus \(A'\) mit \(AD\) und aus \(B'\) mit \(BD\) Kreise und nehme für \(D'\) denjenigen ihrer beiden Durchschnitte, welcher mit \(C'\) auf einerlei oder verschiedene Seiten von \(A'B'\) fällt, je nachdem \(D\) und \(C\) auf derselben oder verschiedenen Seiten von \(AB\) liegen. --- Hier sind also zur Bestimmung von \(A'\) gar keiner, zur Bestimmung von \(B'\) einer, und zur Bestimmung jedes der übrigen \(n-2\) Puncte zwei Abstände, also in Allem nicht mehr und nicht weniger, als
\[1+2(n-2)=2n-3\]
Abstände erforderlich.

Ist endlich das gegebene System im Raume enthalten, so ist \(A'\) ganz willkürlich; \(B'\) ein beliebiger Punct der Kugelfläche, welche \(A'\) zum Mittelpuncte und \(AB\) zum Halbmesser hat; \(C'\) ein beliebiger Punct des Kreises, in welchem sich die zwei aus \(A'\) mit \(AC\) und aus \(B'\) mit \(BC\) beschriebenen Kugelflächen schneiden; \(D'\) einer von den zwei Puncten, in denen sich die drei Kugelflächen, aus \(A'\) mit \(AD\), aus \(B'\) mit \(BD\) und aus \(C'\) mit \(CD\) als Halbmessern beschrieben, schneiden. Auf eben die Art wie \(D'\) wird dann auch \NFolio{MB1}{171}jeder der übrigen Puncte, z. B. \(E'\) gefunden, nur dass von den zwei gemeinschaftlichen Durchschnitten der aus \(A'\), \(B'\), \(C'\) mit \(AE\), \(BE\), \(CE\) beschriebenen Kugelflächen derjenige zu nehmen ist, welcher mit \(D'\) auf einerlei oder verschiedenen Seiten der Ebene \(A'B'C'\) liegt, je nachdem das eine oder das andere bei den entsprechenden Puncten in dem gegebenen Systeme der Fall ist. --- Zur Bestimmung von \(A'\) wird also kein Abstand, zur Bestimmung von \(B'\) einer, zur Bestimmung von \(C'\) werden zwei, und zur Bestimmung jedes der übrigen \(n-3\) Puncte drei Abstände erfordert, folglich in Allem
\[1+2+3(n-3)=3n-6\]
Abstände.

\Sp{Anmerkung}. Nur also noch bei dem Puncte \(D'\) und bei keinem der folgenden steht es frei, zwischen den zwei auf verschiedene Seiten der Ebene \(A'B'C'\) fallenden Durchschnitten der drei Kugelflächen zu wählen. Es unterscheiden sich diese beiden Durchschnitte dadurch von einander, dass, von dem einen aus gesehen, die Folge der Puncte \(A'B'C'\) von der Rechten nach der Linken, von dem andern aus aber von der Linken nach der Rechten geht, oder, wie man sich auch ausdrücken könnte, dass der erstere Punct auf der linken, der letztere auf der rechten Seite der Ebene \(A'B'C'\) liegt. Je nachdem man nun für \(D'\) den einen oder den anderen dieser zwei Puncte wählt, je nachdem wird die gedachte Folge entweder übereinstimmend oder verschieden von derjenigen sein, in welcher von \(D\) aus die Puncte \(A\), \(B\), \(C\) erscheinen. In beiden Fällen sind sich die Systeme \(A\), \(B\), \(C\), \(D\), \(\ldots\) und \(A'\), \(B'\), \(C'\), \(D'\), \(\ldots\) zwar gleich und ähnlich, können aber nur im ersten Falle zur Coincidenz gebracht werden.

--- Es scheint sonderbar, dass bei körperlichen Figuren Gleichheit und Aehnlichkeit ohne Coincidenz stattfinden kann, da hingegen bei Figuren in Ebenen oder bei Systemen von Puncten in geraden Linien Gleichheit und Aehnlichkeit mit Coincidenz immer verbunden ist. Der Grund davon möchte darin zu suchen sein, dass es über den körperlichen Raum von drei Dimensionen hinaus keinen anderen, keinen von vier Dimensionen giebt. Gäbe es keinen körperlichen Raum, sondern wären alle räumlichen Verhältnisse in einer einzigen Ebene enthalten, so würde es eben so wenig möglich sein, zwei sich gleiche und ähnliche Dreiecke, bei denen aber die Folge der sich entsprechenden Spitzen nach entgegengesetztem Sinne geht, zur Deckung zu bringen. Nur dadurch kann man diese bewerkstelligen, dass man das eine Dreieck um eine seiner Seiten oder um irgend eine andere Gerade der Ebene, als um eine Axe, eine halbe Umdrehung machen lässt, bis es wieder in die Ebene fällt. Dann geht bei ihm und dem anderen Dreiecke die Folge der sich entsprechenden Spitzen nach einerlei Sinn, und es kann mit dem anderen durch Fortbewegung in der Ebene selbst, ohne weitere Zuhülfenahme des körperlichen Raums coincidirend gemacht werden.

Eben so verhält es sich mit zwei gleichen Systemen von Puncten in einer und derselben geraden Linie: \(A\), \(B\), \(\ldots\) und \(A'\), \(B'\), \(\ldots\) Sind sich bei diesen die Richtungen \(AB\) und \(A'B'\) entgegengesetzt, so wird durch blosses Fortbewegen des einen Systems in der geraden Linie selbst auf keine Weise eine Deckung der sich entsprechenden Puncte hervorgebracht, sondern erst nach \NFolio{MB1}{172}einer halben Umdrehung des einen Systems in irgend einer durch die Gerade gehenden Ebene.

Zur Coincidenz zweier sich gleichen und ähnlichen Systeme im Raume von drei Dimensionen: \(A\), \(B\), \(C\), \(D\), \(\ldots\), und \(A'\), \(B'\), \(C'\), \(D'\), \(\ldots\), bei denen aber die Puncte \(D\), \(E\), \(\ldots\) und \(D'\), \(E'\), \(\ldots\) auf ungleichnamigen Seiten der Ebenen \(ABC\) und \(A'B'C'\) liegen, würde also, der Analogie nach zu schliessen, erforderlich sein, dass man das eine System in einem Raume von vier Dimensionen eine halbe Umdrehung machen lassen könnte. Da aber ein solcher Raum nicht gedacht werden kann, so ist auch die Coincidenz in diesem Falle unmöglich.

\SecKey{1.2-s141}§. 141. \Sp{Zusätze}. \emph{a}) Bei einem Systeme von \(n\) Puncten ist die Anzahl aller Abstände je zweier Puncte von einander \(=\frac{1}{2}n(n-1)\). Von diesen Abständen wurden, je nachdem die Puncte in einer Geraden, Ebene, oder im Raume lagen, nur \(n-1\), \(2n-3\), oder \(3n-6\) in beiden Systemen einander gleich gemacht. Dass nun dann immer, wie es die Erklärung der Gleichheit und Aehnlichkeit erfordert, auch die übrigen
\[\begin{aligned}\frac{1}{2}n(n-1)-n+1&=\frac{1}{2}(n-1)(n-2)\\\frac{1}{2}n(n-1)-2n+3&=\frac{1}{2}(n-2)(n-3)\\\frac{1}{2}n(n-1)-3n+6&=\frac{1}{2}(n-3)(n-4)\end{aligned}\]
Abstände des einen Systems den eben so viel entsprechenden Abständen des anderen Systems gleich sind, muss in jedem der drei Fälle besonders bewiesen werden.

Der Beweis für den ersten Fall, wo die Puncte in einer Geraden liegen, fliesst unmittelbar aus der Deckung gerader Linien von gleicher Länge.

Den zweiten Fall anlangend, so haben vermöge der Construction die Dreiecke \(A'B'C'\), \(A'B'D'\), \(A'B'E'\), etc. resp. mit den Dreiecken \(ABC\), \(ABD\), etc. gleiche Seiten und decken sich folglich der Reihe nach; mithin können auch die ganzen Figuren \(ABCD..\) und \(A'B'C'D'..\) zur Deckung gebracht werden.

Der Beweis für den dritten Fall wird, wenn die Puncte \(D\), \(E\), \(\ldots\) und \(D'\), \(E'\), \(\ldots\) auf gleichnamigen Seiten der Dreiecksebenen \(ABC\) und \(A'B'C'\) liegen, ähnlicherweise mittelst des Satzes geführt, dass zwei Pyramiden \(ABCD\) und \(A'B'C'D'\) in einander passen, wenn die sechs Kanten der einen den sechs Kanten der anderen der Reihe nach gleich sind, und \(D'\) auf derselben Seite von \(A'B'C'\) sich befindet, auf welcher \(D\) von \(ABC\) liegt\Fn{Dieser Satz lässt sich folgendergestalt leicht darthun. --- Weil \(A'B'=AB\), \(B'C'=BC\), \(C'A'=CA\), so können die Dreiecke \(ABC\) und \(A'B'C'\) immer zur Deckung gebracht werden. Der gemachten Annahme zufolge liegen alsdann \(D\) und \(D'\) auf einerlei Seite von \(ABC\). Fielen nun \(D\) und \(D'\) nicht zusammen, so entstünden, wegen \(AD=A'D'\), etc., die gleichschenkligen Dreiecke \(ADD'\), \(BDD'\), \(CDD'\) mit der gemeinschaftlichen Basis \(DD'\). Heisse daher \(M\) der Mittelpunct von \(DD'\), so wären \(AM\), \(BM\), \(CM\) auf \(DD'\) perpendikular, mithin \(A\), \(B\), \(C\), \(M\) in einer Ebene befindlich, von welcher \(DD'\) rechtwinklig halbirt würde. Mithin lägen \(D\) und \(D'\) auf verschiedenen Seiten von \(ABC\), welches gegen die Annahme ist. Es fallen daher \(D\) und \(D'\) zusammen, folglich auch \(AD\) und \(A'D'\), etc., und die ganzen Pyramiden passen in einander. \NPar Liegen \(D\) und \(D'\) auf ungleichnamigen Seiten von \(ABC\) und \(A'B'C'\), so folgt nach denselben Schlüssen, dass bei Deckung der Dreiecke \(ABC\) und \(A'B'C'\) die Gerade \(DD'\) von der Ebene \(ABC\) rechtwinklig halbirt wird. --- Dies hier zur Folge erhaltene Resultat ist bei \Sp{Legendre} (Livre VI, Définit. 16) die Erklärung von dergleichen Körpern, \emph{polyèdres symmétriques} von ihm genannt.}. --- Bei ungleichartiger \NFolio{MB1}{173}Lage macht der Beweis mehrere Vorbereitungen nöthig, auf die ich mich aber hier nicht einlassen kann, sondern auf \Sp{Legendre} \emph{Géométrie}, Livre VI, Prop. 2 und Note VII verweise.

\emph{b}) Wenn nicht, wie in der Aufgabe vorausgesetzt wurde, das ganze System von \(n\) Puncten gegeben ist, sondern bloss die \(n-1\) oder \(2n-3\) oder \(3n-6\) Abstände in demselben, die zur Construction eines ihm gleichen und ähnlichen Systems erforderlich waren, so wie auch die Seiten, auf denen die übrigen Puncte von dem Puncte \(A\) oder von der Geraden \(AB\) oder von der Ebene \(ABC\) liegen, so lassen sich daraus, eben vermöge der gelehrten Construction, die übrigen Abstände und alle anderen dabei vorkommenden Grössen finden. Und überhaupt:

\emph{Hat man ein System von \(n\) Puncten in einer Geraden, oder in einer Ebene, oder im Raume, und sind von den Grössen, welche dadurch auf irgenderlei Weise bestimmt werden können, resp. \(n-1\), \(2n-3\), \(3n-6\) von einander unabhängige gegeben, so kann man daraus alle übrigen finden.}

\ShortRule
\NFolio{MB1}{174}\Head{\HeadMark{1.2-h795}{Zweites Capitel. Von der Aehnlichkeit}Zweites Capitel.\NL Von der Aehnlichkeit.}
\SecKey{1.2-s142}§. 142. Die einfachste und engste Art von Verwandtschaft, die zwischen Figuren statt haben kann, ist die Gleichheit und Aehnlichkeit, indem von zwei solchen Figuren die eine nichts anderes, als eine vollkommene Wiederholung, ein nochmaliges Setzen der anderen ist. Weniger einfach und von grösserer Ausdehnung ist die blosse Aehnlichkeit. Hier kann man die eine Figur als eine Wiederholung der anderen nach einem grösseren oder kleineren Massstabe betrachten, oder bestimmter: Zwei Figuren sind einander \Sp{ähnlich}, wenn die gegenseitigen Abstände je zweier Puncte der einen Figur in denselben Verhältnissen zu einander stehen, wie die Abstände der entsprechenden Puncte in der anderen.

Die einfachsten Figuren, bei denen von Aehnlichkeit noch die Rede sein kann, sind daher Systeme, jedes von drei Puncten gebildet. Das System \(A'\), \(B'\), \(C'\) ist dem Systeme \(A\), \(B\), \(C\) ähnlich, wenn
\[A'B':B'C':C'A'=AB:BC:CA,\]
oder, was dasselbe ist, wenn
\[A'B'=m.AB,\quad B'C'=m.BC,\quad C'A'=m.CA\]
ist, wo \(m\) eine beliebige Zahl bezeichnet. Sollen die Systeme \(A\), \(B\), \(C\), \(D\) und \(A'\), \(B'\), \(C'\), \(D'\) einander ähnlich sein, so wird erfordert, dass noch
\[A'D'=m.AD,\quad B'D'=m.BD,\quad C'D'=m.CD;\]
u. s. w.

\SecKey{1.2-s143}§. 143. \Sp{Zusätze und Folgerungen}. \emph{a}) Dass dieser Definition gemäss ähnliche Figuren auch wirklich existiren, ist hieraus im Allgemeinen noch nicht abzunehmen, sondern bedarf eines Beweises. Der Elementargeometrie liegt es ob, denselben zu führen. Diesen Beweis aber vorausgesetzt, sieht man ohne weiteres, dass man zur Construction eines Systems \(A'\), \(B'\), \(C'\), \(\ldots\), welches einem gegebenen Systeme \(A\), \(B\), \(C\), \(\ldots\) ähnlich ist, folgendergestalt verfahren kann. --- Man nehme \(A'\) und \(B'\) ganz willkürlich, denke sich \NFolio{MB1}{175}hierauf, \(A'B'=m.AB\) gesetzt, ein dem gegebenen Systeme ähnliches System, in welchem jeder Abstand dem \(m\)fachen des entsprechenden Abstandes in dem gegebenen gleich ist, als schon vorhanden, und bestimme nun die übrigen Puncte \(C'\), \(D'\), \(\ldots\), indem man auf die in \Go{or-1.2-s140}{§. 140} gezeigte Weise ein diesem eingebildeten Systeme gleiches und ähnliches construirt.

\emph{b}) Statt der in \Go{or-1.2-s140}{§. 140} zur Construction angewendeten Abstände \(AB\), \(AC\), \(BC\), \(\ldots\) werden also gegenwärtig die Längen \(m.AB\), \(m.AC\), \(m.BC\), \(\ldots\) genommen, wo \(m\) eine beliebige Zahl ist. Zur Construction eines ähnlichen Systems braucht man folglich nur die Verhältnisse zu kennen, in welchen von den zur Construction eines gleichen und ähnlichen Systems erforderlichen Abständen irgend einer zu den übrigen steht. Da nun die Anzahl dieser Verhältnisse immer um Eins geringer ist, als die der Abstände selbst, so werden, je nachdem die Puncte des gegebenen Systems in einer Geraden, in einer Ebene oder im Raume liegen, \(n-2\), \(2n-4\) oder \(3n-7\) Verhältnisse erfordert.

\emph{c}) Ist das System nicht selbst gegeben, sondern bloss die Verhältnisse, welche zur Construction eines ähnlichen Systems zu wissen nöthig sind, so kann man mit Hülfe der Construction alle übrigen Verhältnisse je zweier Abstände und alle anderen Grössen finden, welche ähnliche Figuren mit einander gemein haben, als Winkel, Verhältnisse von Flächen, u. s. w. Wir schliessen hieraus, eben so wie in \Go{or-1.2-s141}{§. 141}, \emph{b}:

\emph{Sind von einem Systeme von \(n\) Puncten in einer Geraden, in einer Ebene, oder im Raume resp. irgend \(n-2\), \(2n-4\), \(3n-7\) von einander unabhängige Verhältnisse zwischen den gegenseitigen Abständen der Puncte, oder eben so viel andere von diesen Verhältnissen abhängige Grössen oder Bedingungen gegeben, so lassen sich daraus alle übrigen Verhältnisse zwischen den Abständen und davon abhängigen Grössen finden.}

\emph{d}) Verhältnisse lassen sich immer durch Zahlen ausdrücken. Hier werden also aus gegebenen Zahlen andere durch Construction gefunden. Letztere Zahlen müssen sich daher aus ersteren auch durch Rechnung finden lassen. Es müssen folglich von den gegebenen \(n-2\), \(\ldots\) Verhältnissen des Systems alle übrigen Verhältnisse als analytische Functionen darstellbar sein.

Es fliesst hieraus noch, dass die in \Go{or-1.2-s141}{§. 141}, \emph{b} als lösbar erwiesene Forderung, nicht allein durch Construction, sondern gleichfalls auch durch Rechnung gelöst werden kann. Denn aus den dort gegebenen \(n-1\), \(\ldots\) Stücken, die wir jetzt in Zahlen ausgedrückt annehmen, ist es immer möglich, \(n-2\), \(\ldots\) von einander unabhängige Verhältnisse \NFolio{MB1}{176}zu bilden. Aus diesen aber können, dem eben Gesagten zufolge, durch Rechnung alle übrigen Verhältnisse des Systems, also auch die Verhältnisse der übrigen Stücke zu den gegebenen, also auch die übrigen Stücke selbst in Zahlen gefunden werden.

\Sp{Anmerkung}. Aus der Möglichkeit, eine geometrische Aufgabe durch Construction zu lösen, kann man, ohne die Lehre von der Aehnlichkeit als erwiesen vorauszusetzen, die Möglichkeit einer Auflösung durch Rechnung noch nicht folgern.

Heissen z. B. \(a\), \(b\), \(c\), \(d\) die vier Seiten eines Vierecks; \(e\), \(f\) die zwei Diagonalen desselben. Sei ferner \(r\) irgend eine zur Einheit angenommene Länge, und \(a\), \(b\), \(\ldots\), \(f\), in solchen Einheiten ausgedrückt, \(=\alpha\), \(\beta\), \(\ldots\), \(\zeta\), so dass \(a=\alpha r\), \(b=\beta r\), etc. Nun kann man durch eine sehr einfache Construction aus den Linien \(a\), \(b\), \(c\), \(d\), \(e\) die Linie \(f\), folglich auch aus der Linie \(r\) und den Zahlen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) die Zahl \(\zeta\) finden. Ob aber aus \(\alpha\), \(\beta\), \(\ldots\), \(\varepsilon\) allein die Zahl \(\zeta\) gefunden werden könne, ob also \(\zeta\) ungeändert bleibe, wie gross oder klein auch \(r\) genommen werde, ist hiermit noch nicht entschieden.

Allerdings müsste zwar, wenn zur Bestimmung von \(\zeta\) nächst \(\alpha\), \(\ldots\), \(\varepsilon\) auch \(r\) erforderlich wäre, auch umgekehrt \(r\) aus \(\alpha\), \(\ldots\), \(\zeta\) gefunden werden können, da doch eine Function von Zahlen immer wieder eine Zahl und keine ausgedehnte Grösse sein kann. Allein wenn \Sp{Legendre} eine dergleichen Schlussart anwendet, um die Lehre von der Aehnlichkeit analytisch zu begründen (\emph{Elém. de Géom.}, note 2), so kann wohl mit Recht entgegengesetzt werden, dass, obschon \(r\) durchaus nicht eine analytische Function von \(\alpha\), \(\ldots\), \(\zeta\) sein kann, es doch keineswegs undenkbar ist, dass \(r\) aus \(\alpha\), \(\ldots\), \(\zeta\) auf geometrischen\Sic{50} Wege gefunden werden könne; dass folglich \Sp{Legendre} noch immer zuvor beweisen muss, dass dasjenige, was durch Construction bestimmt werden kann, auch durch Rechnung sich herleiten lasse. Denn hieraus erst kann gefolgert werden, dass dasjenige, was sich durch Rechnung nicht finden lässt, auch nicht durch Construction bestimmbar ist. Es wird folglich von \Sp{Legendre} ein Kreis im Schliessen begangen, da eben erst aus der zu beweisenden Lehre von der Aehnlichkeit die Möglichkeit einer Anwendung der Analysis auf die Geometrie hervorgeht.

\NFolio{MB1}{177}\Head{\HeadMark{1.2-h807}{Drittes Capitel. Von der Affinität}Drittes Capitel.\NL Von der Affinität.}
\SecKey{1.2-s144}§. 144. Ausser der Gleichheit und Aehnlichkeit allein giebt es noch einige andere Arten von Verwandtschaften, die gleichfalls in das Gebiet der Elementargeometrie gehören. Die barycentrische Bestimmungs-Methode von Puncten wird uns zur Erkenntniss dieser Verwandtschaften und der sehr merkwürdigen aus ihnen zu ziehenden Folgerungen hinführen.

Man denke sich ein System von Puncten \(A\), \(B\), \(C\), \(D\), \(\ldots\) in einer Ebene. Drei derselben, \(A\), \(B\), \(C\), nehme man zu Fundamentalpuncten und bestimme in Bezug auf dieselben jeden der übrigen durch einen Ausdruck von der Form: \(aA+bB+cC\). Wenn nun die drei Seiten des Dreiecks \(ABC\) und für jeden der übrigen Puncte die Verhältnisse der Coefficienten im Ausdrucke desselben, \(a:b:c\), gegeben sind, so ist klar, dass alle mit Hülfe jener Seiten und dieser Verhältnisse construirten Figuren einander unter sich und der ersteren gleich und ähnlich sein werden. Eben so leuchtet ein, dass, wenn statt der Seiten der\Sic{51} Fundamentaldreiecks selbst, bloss die gegenseitigen Verhältnisse derselben gegeben sind, zwischen den construirten Figuren und der ursprünglichen nur Aehnlichkeit obwalten wird. Gesetzt aber, dass von dem Fundamentaldreiecke gar nichts, und bloss die Verhältnisse der Coefficienten für die übrigen Puncte gegeben sind, so werden die somit hervorgehenden Figuren, weil nun die drei Fundamentalpuncte ganz nach Willkür genommen werden können, in einer noch entfernteren Beziehung zu einander stehen.

\SecKey{1.2-s145}§. 145. Um das Wesen dieser Beziehung ausfindig zu machen, so seien \(A'\), \(B'\), \(C'\) (\Go{or-fig-MB1_178.29}{Fig. 29}) drei beliebige Puncte, die man den Puncten \(A\), \(B\), \(C\) resp. entsprechend setze. Ist nun irgend einer der übrigen Puncte in der ersten Figur,
\[D\equiv aA+bB+cC,\]
so wird \(D'\) der entsprechende Punct in der zweiten sein, wenn
\[D'\equiv aA'+bB'+cC',\] \NFolio{MB1}{178}d. h. wenn die Dreiecksflächen zwischen \(A'\), \(B'\), \(C'\), \(D'\) sich eben so zu einander verhalten, als wie die ihnen entsprechenden zwischen \(A\), \(B\), \(C\), \(D\) (\Go{or-1.1-s24}{§. 24}, \emph{c}). Man ziehe demnach die Gerade \(CD\), welche \(AB\) in \(Z\) schneide, theile \(A'B'\) in \(Z'\) dergestalt, dass
\[A'B':B'Z'=AB:BZ,\]
ziehe \(C'Z'\) und nehme darin \(D'\), so dass
\[C'D':Z'D'=CD:ZD,\]
so ist \(D'\) gefunden.

\Figs{\OneFig{MB1_178.29}{29}}
Unmittelbar also folgt aus einer solchen Construction nur dieses, dass,
\[A'B'C'=m.ABC\]
gesetzt, auch jedes andere Dreieck der zweiten Figur, welches mit dem Dreiecke \(A'B'C'\) eine Seite gemein hat, dem \(m\)fachen des entsprechenden Dreiecks in der ersten Figur gleich ist; z. B. dass
\[B'C'D'=m.BCD.\]
Es lässt sich aber leicht zeigt\Sic{52} zeigen, dass dieselbe Relation auch zwischen je zwei anderen sich entsprechenden Dreiecken stattfinden muss; z. B. dass
\[D'E'F'=m.DEF.\]

Denn seien \(P\), \(Q\), \(R\), \(S\) irgend vier Puncte der ersten Figur, und, durch ihre Ausdrücke auf \(A\), \(B\), \(C\) bezogen, bestimmt. Man eliminire aus diesen vier Ausdrücken, als Gleichungen behandelt, die drei Fundamentalpuncte, und man erhält eine Gleichung zwischen den vier Puncten selbst:
\[\pi P+\varkappa Q+\varrho R+\sigma S=0,\] \NFolio{MB1}{179}deren Coefficienten \(\pi\), \(\varkappa\), \(\varrho\), \(\sigma\) aus den Coefficienten der ersten vier Gleichungen zusammengesetzt, also ebenfalls gegeben sind. Heissen nun die diesen Puncten in der anderen Figur entsprechenden Puncte \(P'\), \(Q'\), \(R'\), \(S'\), so dass, wenn
\[P\equiv pA+qB+rC,\]
auch
\[P'\equiv pA'+qB'+rC'\]
ist, u. s. w.: so muss zwischen den letzteren vier Puncten eine Gleichung mit denselben Coefficienten stattfinden, wie zwischen den vier ersteren:
\[\pi P'+\varkappa Q'+\varrho R'+\sigma S'=0.\]
Mithin stehen die Dreiecksflächen zwischen \(P'\), \(Q'\), \(R'\), \(S'\) in denselben Verhältnissen zu einander, wie die entsprechenden zwischen \(P\), \(Q\), \(R\), \(S\). --- Wenden wir dieses auf die Systeme \(B\), \(C\), \(D\), \(E\) und \(B'\), \(C'\), \(D'\), \(E'\) an, so muss, weil
\[B'C'D'=m.BCD\]
war, auch
\[C'D'E'=m.CDE\]
sein; und eben so folgt aus letzterer Gleichung in Bezug auf die Systeme \(C\), \(D\), \(E\), \(F\) und \(C'\), \(D'\), \(E'\), \(F'\):
\[D'E'F'=m.DEF.\]
Ueberhaupt also stehen die Dreiecksflächen der einen Figur in denselben Verhältnissen zu einander, wie die entsprechenden der anderen. Da endlich jede ebene Figur durch Ziehung von Diagonalen als ein Aggregat von Dreiecken betrachtet werden kann, so lässt sich das Wesen der in Rede stehenden Verwandtschaft bei ebenen Figuren noch allgemeiner als darin bestehend angeben: dass je zwei Flächentheile der einen Figur sich eben so zu einander verhalten, wie die entsprechenden Flächentheile der anderen.

\SecKey{1.2-s146}§. 146. Eine andere Ansicht, unter welcher man diese entferntere Verwandtschaft auffassen kann, ist folgende. Seien wiederum \(A\), \(B\), \(C\), \(P\) und \(A'\), \(B'\), \(C'\), \(P'\) sich entsprechende Puncte in beiden Figuren, also
\[P'\equiv pA'+qB'+rC',\]
wenn
\[P\equiv pA+qB+rC\]
ist. Man betrachte nun die Linien \(CA\) und \(CB\) als die Axen eines Systems paralleler Coordinaten, \(CA\) als die Axe \(X\), \(CB\) als die Axe \(Y\), so ist für den Punct \(P\) (\Go{or-1.1-s123}{§. 123}, \emph{b}):
\[x=\frac{p}{p+q+r}.CA,\quad y=\frac{q}{p+q+r}.CB.\] \NFolio{MB1}{180}Eben so nehme man in der anderen Figur \(C'A'\) und \(C'B'\) zu den Axen eines Coordinatensystems, und nenne die Coordinaten von \(P'\) auf diese Axen bezogen, \(x'\) und \(y'\), so ist:
\[x'=\frac{p}{p+q+r}C'A',\quad y'=\frac{q}{p+q+r}C'B',\]
folglich
\[x'=\frac{C'A'}{CA}x,\quad y'=\frac{C'B'}{CB}x\Sic{53}.\]

Bezieht man demnach die Puncte einer ebenen Figur durch Coordinaten auf zwei, sich unter einem beliebigen Winkel \((ACB)\) schneidende Axen, und construirt nun eine zweite Figur unter einem von dem vorigen verschiedenen Axenwinkel \((A'C'B')\) dergestalt, dass jede Abscisse in der zweiten zu der ihr entsprechenden in der ersten in einem beliebigen constanten Verhältnisse \((C'A':CA)\) steht, und dass eben so das gegenseitige Verhältniss der sich entsprechenden Ordinaten ein beliebiges constantes, aber von dem der Abscissen verschiedenes Verhältniss \((C'B':CB)\) ist, so wird ebenfalls zwischen beiden Figuren die neue allgemeinere Verwandtschaft stattfinden. --- Mit anderen Worten: Man beziehe eine ebene Figur auf zwei beliebige Axen, messe die Abscissen mit einer willkürlichen zur Einheit angenommenen Länge, und eben so die Ordinaten mit einem beliebigen anderen Längenmass. Lässt man nun die durch diese Messungen für jeden Punct der Figur resultirenden zwei Zahlen gegeben sein, nicht aber den Axenwinkel und die beiden Längenmasse, sondern bleiben diese der Willkür überlassen, so werden alle mit jenen Zahlen construirten Figuren unter sich und mit der ursprünglichen in der gedachten Verwandtschaft stehen. Vergl. \Go{or-1.1-s127}{§. 127}.

\SecKey{1.2-s147}§. 147. Von einer solchen gegenseitigen Beziehung der Figuren hat schon \Sp{Euler} gehandelt. \emph{Introd. in Anal. Inf.} Tom. II, Cap. XVIII. \emph{De Similitudine et Affinitate Linearum curvarum.} --- »Quemadmodum«, heisst es daselbst in artic. 442, »in Curvis similibus Abscissae et Applicatae homologae in eadem ratione sive augentur sive diminuuntur; ita, si Abscissae aliam sequantur rationem, aliam vero Applicatae, Curvae non amplius orientur similes. Verum tamen, quia Curvae hoc modo ortae inter se quandam Affinitatem tenent, has Curvas \Sp{affines} vocabimus: complectitur ergo Affinitas sub se similitudinem tanquam speciem: quippe Curvae affines in similes abeunt, si ambae illae rationes, quas Abscissae et Applicatae seorsim sequuntur, evadant aequales.« --- Der von \Sp{Euler} hier aufgestellte Begriff der Affinitas ist also ganz mit dem vorhin entwickelten einerlei, und ich will daher gleichfalls diese allgemeinere \NFolio{MB1}{181}Verwandtschaft \Sp{Affinität}, und Figuren, zwischen denen sie stattfindet, \Sp{affine} Figuren nennen.

Indess scheint \Sp{Euler} diesen Begriff nicht weiter verfolgt zu haben; sonst würde er nicht zwischen ähnlichen und affinen Curven den, wie ich gleich zeigen werde, unrichtigen Unterschied, artic. 444, finden: »quod Curvae, quae sunt similes respectu unius Axis vel puncti fixi, eaedem similes sint futurae respectu aliorum quorumvis Axium seu punctorum homologorum. Curvae autem, quae tantum sunt affines, tales tantum sunt respectu eorum Axium, ad quos referuntur, neque pro lubitu alii Axes, seu puncta homologa, in ipsis dantur, ad quae affinitas referri possit.«

Die Unrichtigkeit dieser Behauptung, dass die Affinität immer nur hinsichtlich eines einzigen Axensystems stattfinde, erhellet sogleich daraus, dass jede drei Puncte der Ebene, in welcher die Figur enthalten ist, zu den Fundamentalpuncten genommen werden können. Die Behauptung lässt sich aber sehr leicht auch ohne barycentrische Hülfsmittel, durch ganz einfache auf den ersten Elementen beruhende Betrachtungen widerlegen; und ich achte, dieses zu thun, um so weniger für überflüssig, da es nicht einen speciellen Satz, sondern eine wichtige Ansicht der Figuren überhaupt betrifft.

\SecKey{1.2-s148}§. 148. Seien \(P\), \(Q\), \(R\), \(\ldots\) mehrere Puncte in einer Ebene, und ihre Coordinaten, auf ein gewisses Axensystem bezogen, \(=t\), \(u\); \(t'\), \(u'\); \(t''\), \(u''\); \(\ldots\); so werden, nach \Sp{Euler's} Erklärung, die Puncte \(P'\), \(Q'\), \(R'\), \(\ldots\) ein affines System bilden, wenn sie gleichfalls in einer Ebene enthalten, und ihre Coordinaten in Bezug auf ein gewisses Axensystem in derselben resp. \(mt\), \(nu\); \(mt'\), \(nu'\); \(mt''\), \(nu''\); \(\ldots\) sind. Ueberhaupt wird hiernach jedem beliebigen Puncte in der ersten Ebene ein gewisser in der zweiten entsprechen, den man findet, wenn man seine Abscisse dem \(m\)fachen und seine Ordinate dem \(n\)fachen der Abscisse und Ordinate des ersteren gleich macht. Eben so wird es für jede beliebig gezogene gerade oder krumme Linie in der einen Ebene eine entsprechende Linie in der anderen, also eine affine, geben, die man erhält, wenn man die Puncte der anderen Ebene, welche den Puncten der Linie in der ersteren entsprechen, wiederum durch eine Linie verbindet.

Gesetzt nun, es liegen die Puncte \(P\), \(Q\), \(R\) in einer Geraden, so verhalten sich
\[PQ:QR=t'-t:t''-t'=u'-u:u''-u',\]
folglich auch
\[=mt'-mt:mt''-mt'=nu'-nu:nu''-nu';\] \NFolio{MB1}{182}mithin liegen auch \(P'\), \(Q'\), \(R'\) in einer Geraden, und es verhält sich
\[PQ:QR=P'Q':Q'R'.\]

Von allen Puncten der einen Ebene, welche in einer Geraden liegen, sind also die entsprechenden Puncte der anderen wiederum in einer Geraden enthalten; beide Geraden sind sich entsprechende Linien und werden durch die sich entsprechenden Puncte nach einerlei Verhältnissen getheilt.

Der Durchschnitt zweier Geraden in der einen Ebene und der Durchschnitt der ihnen entsprechenden Geraden in der anderen müssen daher ebenfalls sich entsprechende Puncte sein.

Heissen \(t\), \(u\) die Coordinaten des ersteren Durchschnitts, so sind \(mt\), \(nu\) die Coordinaten des letzteren. Laufen nun die ersteren Geraden mit einander parallel, sind also \(t\), \(u\) als unendlich gross zu betrachten, so sind es auch \(mt\), \(nu\), und folglich auch die letzteren Geraden mit einander parallel.

Parallellinien in der einen Ebene entsprechen daher Parallellinien in der anderen. Auch folgt hieraus leicht in Verbindung mit dem Vorigen, dass zwei Gerade (\(b\), \(b'\)), welche durch zwei sich entsprechende Puncte (\(A\), \(A'\)) parallel mit zwei sich entsprechenden Geraden (\(a\), \(a'\)) gezogen werden (\(b\) durch \(A\) und parallel mit \(a\); \(b'\) durch \(A'\) und parallel mit \(a'\)), sich gleichfalls entsprechen.

Dieses vorausgeschickt, seien \(a\), \(b\) zwei beliebige Gerade in der ersten Ebene, welche sich in \(\mathfrak{C}\) schneiden, und \(a'\), \(b'\) die ihnen entsprechenden Geraden in der zweiten Ebene, welche sich in dem dem \(\mathfrak{C}\) entsprechenden Puncte \(\mathfrak{C}'\) schneiden werden. Ich behaupte nun, dass sich die beiden Systeme \(P\), \(Q\), \(R\), \(\ldots\); \(P'\), \(Q'\), \(R'\), \(\ldots\) auch rücksichtlich dieser zwei Paare von Geraden, als Axen betrachtet, affin sind. Um dieses zu beweisen, lege ich durch \(P\), \(Q\), \(R\), \(\ldots\) Parallelen mit \(b\), und durch \(P'\), \(Q'\), \(R'\), \(\ldots\) Parallelen mit \(b'\), so entsprechen die ersteren Parallelen den letzteren, folglich auch die Durchschnitte der ersteren mit \(a\), welche \(\mathfrak{P}\), \(\mathfrak{Q}\), \(\mathfrak{R}\), \(\ldots\) heissen, den Durchschnitten der letzteren mit \(a'\), welche ich \(\mathfrak{P}'\), \(\mathfrak{Q}'\), \(\mathfrak{R}'\), \(\ldots\) nennen will. Mithin sind \(\mathfrak{C}\), \(\mathfrak{P}\), \(\mathfrak{Q}\), \(\mathfrak{R}\), \(\ldots\) und \(\mathfrak{C}'\), \(\mathfrak{P}'\), \(\mathfrak{Q}'\), \(\mathfrak{R}'\), \(\ldots\) zwei Reihen sich entsprechender Puncte, welche in sich entsprechenden Geraden \(a\) und \(a'\) liegen, und folglich
\[\mathfrak{C}\mathfrak{P}:\mathfrak{C}\mathfrak{Q}:\mathfrak{C}\mathfrak{R}:\ldots=\mathfrak{C}'\mathfrak{P}':\mathfrak{C}'\mathfrak{Q}':\mathfrak{C}'\mathfrak{R}':\ldots,\]
d. h., wenn wir \(a\) und \(a'\) zu den Abscissenlinien nehmen: die neuen Abscissen in dem einen Systeme verhalten sich eben so, wie die neuen Abscissen in dem anderen. Da nun dasselbe auch von den neuen in \(b\) und \(b'\) liegenden Ordinaten bewiesen werden kann, so \NFolio{MB1}{183}sind sich die beiden Systeme auch rücksichtlich der neuen Axenpaare affin.

\SecKey{1.2-s149}§. 149. \Sp{Zusätze}. \emph{a}) Heissen die Axenwinkel der zwei vorhin gedachten ursprünglichen Coordinatensysteme \(\varphi\) und \(\psi\), so ist der Flächeninhalt des Dreiecks
\[PQR=\frac{1}{2}\sin\varphi[t(u''-u')+t'(u-u'')+t''(u'-u)]\]
und der Flächeninhalt des Dreiecks
\[P'Q'R'=\frac{1}{2}\sin\psi.mn[t(u''-u')+\ldots],\]
also
\[PQR:P'Q'R'=\sin\varphi:mn\sin\psi,\]
woraus wiederum der obige Satz (\Go{or-1.2-s145}{§. 145}) folgt, dass je zwei sich entsprechende Dreiecke in einem constanten Verhältnisse stehen.

\emph{b}) Auch aus diesem Satze können die im vorigen §. angeführten Eigenschaften affiner Figuren sehr leicht abgeleitet werden. Liegen z. B. \(P\), \(Q\), \(R\) in einer Geraden, so ist das Dreieck \(PQR=0\), folglich auch \(P'Q'R'=0\), mithin liegen auch \(P'\), \(Q'\), \(R'\) in einer Geraden. Sind noch \(S\) und \(S'\) zwei sich entsprechende, aber ausserhalb jenen\Sic{54} Geraden gelegene Puncte, so verhalten sich
\[PQS:QRS=PQ:QR,\text{ und }P'Q'S':Q'R'S'=P'Q':Q'R',\]
folglich
\[PQ:QR=P'Q':Q'R'.\]
Haben die vier Puncte \(P\), \(Q\), \(R\), \(S\) eine solche Lage, dass die Geraden \(PQ\) und \(RS\) einander parallel sind, so ist \(PQR=PQS\), folglich auch \(P'Q'R'=P'Q'S'\), folglich sind \(P'Q'\) und \(R'S'\) ebenfalls einander parallel. --- Noch mehr: unter derselben Voraussetzung, dass \(PQ\) und \(RS\), also auch \(P'Q'\) und \(R'S'\) parallel laufen, verhalten sich:
\[PQS:RQS=PQ:RS\text{ und }P'Q'S':R'Q'S'=P'Q':R'S',\]
folglich
\[PQ:RS=P'Q':R'S',\]
d. h. Theile von Parallelen in der einen Figur verhalten sich eben so, wie die entsprechenden Theile in der anderen.

\emph{c}) Den zwei in \Go{or-1.2-s145}{§. 145} und \Go{or-1.2-s146}{§. 146} gegebenen Erklärungen der Affinität lässt sich noch eine sehr einfache dritte hinzufügen, welche auf dem eben bewiesenen Satze beruht, dass einander entsprechende Gerade durch einander entsprechende Puncte nach einerlei Verhältniss getheilt werden. Zwei ebene Figuren sind sich hiernach affin, wenn in der einen Figur der geradlinige Abstand je zweier Puncte von der Geraden, die je zwei andere Puncte verbindet, in \NFolio{MB1}{184}demselben Verhältnisse geschnitten wird, in welchem dies von den entsprechenden Geraden der anderen Figur geschieht. Oder: denkt man sich je zwei Puncte einer jeden Figur durch Gerade verbunden, so müssen, wenn die Figuren affin heissen sollen, die Verhältnisse, nach welchen bei der einen Figur eine jede dieser Geraden von den übrigen Geraden geschnitten wird, den auf dieselbe Weise in der anderen Figur sich bildenden Verhältnissen gleich sein.

Sind die Figuren einander ähnlich, so sind die Verhältnisse auch zwischen solchen Abschnitten, welche \Sp{nicht} Theile einer und derselben Geraden sind, in beiden Figuren einander gleich. Bei affinen Figuren sind also nur je zwei Reihen sich entsprechender Puncte, welche in zwei sich entsprechenden Geraden liegen, ähnliche Systeme von Puncten, z. B. \(A\), \(M\), \(N\), \(C\), und \(A'\), \(M'\), \(N'\), \(C'\) (\Go{or-fig-MB1_178.29}{Fig. 29}).

\SecKey{1.2-s150}§. 150. Es ist nun nicht schwer, den Begriff der Affinität auch auf körperliche Figuren auszudehnen. So wie nämlich die Affinität ebener Figuren aus der barycentrischen Bestimmung von Puncten in einer Ebene hervorging, eben so wird die Affinität von Figuren dreier Dimensionen aus der barycentrischen Bestimmung von Puncten im Raume abzuleiten sein. Seien demnach \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) und \(A'\), \(B'\), \(C'\), \(D'\), \(E'\), \(\ldots\) zwei Systeme von Puncten im Raume, so werden diese Systeme einander affin heissen, wenn ihre Puncte sich dergestalt entsprechen, \(A'\) dem \(A\), \(B'\) dem \(B\), u. s. w., dass, wenn \(A\), \(B\), \(C\), \(D\) in dem einen und \(A'\), \(B'\), \(C'\), \(D'\) in dem anderen zu Fundamentalpuncten genommen werden, in den Ausdrücken je zweier anderer sich entsprechender Puncte die sich entsprechenden Fundamentalpuncte gleiche Coefficienten haben, z. B.
\[E\equiv aA+bB+cC+dD,\quad E'\equiv aA'+bB'+cC'+dD'.\]

Ist also das System \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) gegeben, und soll ein demselben affines \(A'\), \(B'\), \(C'\), \(D'\), \(E'\), \(\ldots\) construirt werden, so nehme man die vier ersten Puncte \(A'\), \(B'\), \(C'\), \(D'\) willkürlich. Um aber einen der übrigen, z. B. \(E'\), zu finden, ziehe man die Gerade \(ED\), welche die Fundamentalebene \(ABC\) in \(Y\) schneide, und verbinde \(Y\) und \(C\) durch eine Gerade, welche die Fundamentallinie \(AB\) in \(Z\) treffe. Man theile hierauf \(A'B'\) in \(Z'\), \(C'Z'\) in \(Y'\) und \(D'Y'\) in \(E'\) nach denselben Verhältnissen, nach welchen \(AB\) in \(Z\), \(CZ\) in \(Y\) und \(DY\) in \(E\) getheilt ist, und man hat \(E'\) gefunden.

\SecKey{1.2-s151}§. 151. Seien \(P\), \(Q\), \(R\), \(S\), \(T\) beliebige fünf Puncte des einen Systems und \(P'\), \(Q'\), \(R'\), \(S'\), \(T'\) die ihnen entsprechenden des anderen, dass also, wenn
\NFolio{MB1}{185}\[P\equiv pA+qB+rC+sD,\]
auch
\[P'\equiv pA'+qB'+rC'+sD'\]
ist, u. s. w. Alsdann folgt eben so, wie in \Go{or-1.2-s145}{§. 145}, dass, wenn man \(P\), \(Q\), \(R\), \(S\) zu Fundamentalpuncten nimmt, und in Bezug auf dieselben
\[T\equiv \pi P+\varkappa Q+\varrho R+\sigma S\]
findet, auch
\[T'\equiv \pi P'+\varkappa Q'+\varrho R'+\sigma S'\]
sein muss, dass folglich (\Go{or-1.1-s26}{§. 26}, \emph{c}) die fünf Pyramiden, welche sich aus irgend fünf Puncten des einen Systems, als Spitzen genommen, bilden lassen, ihrem körperlichen Inhalte nach in denselben Verhältnissen zu einander stehen, wie die entsprechenden Pyramiden des anderen Systems. Durch Verbindung und Zusammensetzung solcher Verhältnisse ergiebt sich dann weiter, dass überhaupt je zwei Pyramiden der einen Figur, oder noch allgemeiner, --- weil jeder begrenzte körperliche Raum durch Diagonalebenen in Pyramiden zerlegt werden kann, --- dass je zwei Räume der einen Figur dasselbe Verhältniss zu einander haben, als wie die entsprechenden Räume der anderen. Und hierin besteht das Wesen der Affinität bei körperlichen Figuren.

\SecKey{1.2-s152}§. 152. Man nehme \(D\) zum Anfangspuncte eines Coordinatensystems, und \(DA\), \(DB\), \(DC\) zu den drei Axen desselben, so sind die Coordinaten von \(P\) (\Go{or-1.1-s125}{§. 125}, \emph{b}):
\[x=\frac{p}{p+q+r+s}.DA,\quad y=\frac{q}{p+\ldots}.DB,\quad z=\frac{r}{p+\ldots}.DC;\]
und eben so in der affinen Figur, wenn man \(D'A'\), \(D'B'\), \(D'C'\) zu den drei Axen nimmt, die Coordinaten von \(P'\):
\[x'=\frac{p}{p+\ldots}.D'A',\quad y'=\frac{q}{p+\ldots}.D'B',\quad z'=\frac{r}{p+\ldots}.D'C',\]
folglich
\[x'=\frac{D'A'}{DA}.x,\quad y'=\frac{D'B'}{DB}.y,\quad z'=\frac{D'C'}{DC}.z.\]

Sind also von den Puncten einer Figur im Raume, auf drei Axen bezogen, die Coordinaten gegeben, so lässt sich, ähnlicherweise wie in \Go{or-1.2-s146}{§. 146}, eine affine Figur construiren, wenn man ein zweites System dreier Axen unter beliebigen Winkeln bildet, und in diesem Systeme die Coordinaten jeder Axe den gegebenen Coordinaten der entsprechenden Axe, jeder Axe nach einem anderen Verhältnisse, proportional macht. Da ferner je beliebige vier Puncte der einen \NFolio{MB1}{186}Figur und die ihnen entsprechenden der anderen zu Fundamentalpuncten genommen werden können, und in Bezug auf dieselben je zwei andere sich entsprechende Puncte durch einerlei Coefficienten ausgedrückt werden (\Go{or-1.2-s151}{§. 151}), so erhellet, dass auch bei körperlichen Figuren die Affinität sich nicht auf ein einziges Axensystem beschränkt, sondern dass jedem beliebigen Axensysteme für die eine Figur ein entsprechendes für die andere zukommt.

\SecKey{1.2-s153}§. 153. \Sp{Zusätze}. \emph{a}) Liegen drei Puncte der einen Figur in einer Geraden, oder vier Puncte in einer Ebene, so sind auch die ihnen entsprechenden drei oder vier Puncte der anderen Figur in einer Geraden oder Ebene enthalten. Einer Geraden entspricht daher eine Gerade, einer Ebene eine Ebene. Dies lässt sich durch ein ähnliches Verfahren, wie in \Go{or-1.2-s148}{§. 148} bei Figuren in Ebenen, darthun, kann aber auch unmittelbar aus den allgemeinen Ausdrücken für Gerade und Ebenen (\Go{or-1.1-s45}{§. 45} und \Go{or-1.1-s49}{§. 49}) gefolgert werden, indem man darin für \(A\), \(\ldots\), \(D\) nur \(A'\), \(\ldots\), \(D'\) resp. zu setzen braucht, um die Ausdrücke für die entsprechenden Geraden und Ebenen der anderen Figur zu erhalten.

Ueberhaupt leuchtet ein, dass alle Verhältnisse und Eigenschaften einer Figur, welche sich durch die Coefficienten der Fundamentalpuncte ausdrücken lassen, in allen affinen Figuren auf gleiche Art stattfinden müssen. Wenn daher in einer Figur zwei Gerade einander parallel sind, oder sich schneiden (\Go{or-1.1-s48}{§. 48}), oder wenn zwei Ebenen einander parallel sind (\Go{or-1.1-s53}{§. 53}), oder wenn drei Ebenen sich in derselben Geraden schneiden (\Go{or-1.1-s55}{§. 55}), u. s. w., so werden auch in jeder affinen Figur die entsprechenden Geraden sich entweder parallel sein, oder sich schneiden, die entsprechenden zwei Ebenen einander parallel sein, u. s. w. Alle Verhältnisse dagegen, welche durch die Coefficienten der Fundamentalpuncte nicht dargestellt werden können, sind bei affinen Figuren von der einen zu der anderen veränderlich; z. B. die Winkel einer Figur, die Verhältnisse zwischen geraden Linien, welche einen Winkel mit einander bilden, die Verhältnisse zwischen dem Inhalt ebener Figuren, die nicht in einer und derselben Ebene oder in parallelen Ebenen liegen, u. s. w.

\emph{b}) Wenn bei einem Systeme von Puncten im Raume irgend vier Puncte in einer Ebene liegen, so muss zwischen diesen allein schon eine Gleichung obwalten (\Go{or-1.1-s24}{§. 24}, \emph{b}), also dieselbe Gleichung auch zwischen den entsprechenden vier Puncten des affinen Systems bestehen. Zwischen den ersteren und den letzteren vier Puncten findet folglich auch die vorhin für Systeme in Ebenen erklärte Affinität statt. Auf gleiche Art werden bei Systemen im Raume auch je zwei \NFolio{MB1}{187}sich entsprechende Gerade durch die in ihnen liegenden sich entsprechenden Puncte nach einerlei Verhältnissen getheilt.

Man kann hiernach für die Affinität körperlicher Figuren noch folgende Eigenschaften als Definitionen aufstellen: dass, wenn je drei Puncte einer jeden Figur durch Ebenen verbunden werden, die ebenen Figuren, welche in je zwei sich entsprechenden Ebenen von den Durchschnitten derselben mit den übrigen Ebenen gebildet werden, in der oben für affine Figuren in Ebenen erklärten Beziehung stehen; oder, dass jede der Geraden, in denen je zwei Ebenen der einen Figur einander schneiden, von den übrigen Ebenen nach denselben Verhältnissen geschnitten wird, nach welchen dies bei den entsprechenden Stücken der anderen Figur geschieht.

\SecKey{1.2-s154}§. 154. Was endlich noch die Affinität bei Systemen von Puncten anlangt, die in geraden Linien liegen, so werden die Systeme \(A\), \(B\), \(C\) und \(A'\), \(B'\), \(C'\) einander affin sein, wenn,
\[C\equiv aA+bB\]
gesetzt,
\[C'\equiv aA'+bB'\]
ist, also wenn
\[AC:CB=A'C':C'B'.\]
Hier ist also die Affinität mit der Aehnlichkeit ganz einerlei.

Vergleicht man damit die in \Go{or-1.2-s145}{§. 145} und \Go{or-1.2-s151}{§. 151} gegebenen Erklärungen für die Affinität von Systemen in Ebenen und im Raume, so sieht man, dass, --- auf gleiche Art, wie bei einem Systeme im Raume die Theile des Raums, welche durch Verbindung je dreier Puncte durch Ebenen entstehen, und bei einem Systeme in einer Ebene die Theile der Ebene, welche man durch Verbindung je zweier Puncte durch Gerade erhält, --- so auch bei einem Systeme in einer Geraden die Theile derselben, in welche sie durch die darin liegenden Puncte getheilt wird, sich eben so zu einander verhalten, wie die entsprechenden Theile des anderen Systems.

Ueberhaupt also besteht das Eigenthümliche der Affinität in der Gleichheit aller Verhältnisse zwischen den sich entsprechenden Theilen des jedesmaligen Raumes, in welchem die Figuren enthalten sind, nicht auch der Verhältnisse zwischen den sich entsprechenden Begrenzungen der Theile.

\ShortRule
\SecKey{1.2-s155}§. 155. Eben so, wie wir durch die Construction gleicher und ähnlicher und bloss ähnlicher Figuren zu Sätzen geleitet wurden, nach welchen bei einem Systeme von Puncten aus einer gewissen \NFolio{MB1}{188}Anzahl von einander unabhängiger, durch die gegenseitige Lage der Puncte bestimmter Stücke alle übrigen Stücke des Systems gefunden werden konnten: so wird auch die Construction affiner Figuren uns zu neuen Sätzen dieser Art hinführen.

Hatte man ein System von \(n\) Puncten \(A\), \(B\), \(C\), \(D\), \(\ldots\) in einer Ebene, und sollte ein demselben affines System construirt werden, so wurden (\Go{or-1.2-s145}{§. 145}) die den ersten drei Puncten \(A\), \(B\), \(C\) entsprechenden Puncte \(A'\), \(B'\), \(C'\) nach Belieben genommen. Um aber für einen der übrigen \(n-3\) Puncte, z. B. für \(D\), den entsprechenden \(D'\) zu finden, wurde \(D'\) in der Ebene \(A'\), \(B'\), \(C'\) so bestimmt, dass die zwei Verhältnisse der Dreiecksflächen \(D'B'C':D'C'A'\) und \(D'C'A':D'A'B'\) den Verhältnissen der entsprechenden Dreiecke \(DBC:DCA\) und \(DCA:DAB\) resp. gleich waren. In Allem wurden daher \(2(n-3)\) Verhältnisse von Dreiecksflächen des einen Systems eben so viel Verhältnissen des anderen gleich gemacht, worauf dann erwiesenermassen auch alle anderen Verhältnisse zwischen sich entsprechenden Flächentheilen beider Figuren einander gleich sein mussten. Von den ersteren \(2(n-3)\) Verhältnissen müssen folglich alle übrigen Verhältnisse zwischen den Flächentheilen des Systems als Functionen darstellbar sein. Also überhaupt:

\emph{Sind bei einem Systeme von \(n\) Puncten in einer Ebene, von den gegenseitigen Verhältnissen der Flächentheile, welche durch geradlinige Verbindung je zweier Puncte des Systems entstehen, irgend \(2n-6\) von einander unabhängige gegeben, so kann man daraus alle übrigen Verhältnisse dieser Art finden.}

Besteht das System nur aus drei Puncten, so wird \(2n-6=0\), indem durch Verbindung von drei Puncten nur Eine Fläche, also noch kein Verhältniss zwischen Flächen bestimmt wird. Bei Systemen von 4, 5, 6, 7, 8, \(\ldots\) Puncten werden 2, 4, 6, 8, 10, \(\ldots\) Verhältnisse als gegeben erfordert.

Die Lösung der mancherlei Aufgaben, welche diesem Satze zufolge gebildet werden können, geschieht am bequemsten mittelst des barycentrischen Calculs.

Man nehme von den \(n\) Puncten \(A\), \(B\), \(C\), \(D\), \(\ldots\) irgend drei, z. B. \(A\), \(B\), \(C\), zu Fundamentalpuncten, und setze die \(n-3\) übrigen Puncte \(D\), \(E\), \(\ldots\) auf erstere bezogen:
\[\begin{aligned}dA+d'B+C&=(d+d'+1)D,\\eA+e'B+C&=(e+e'+1)E,\end{aligned}\]
u. s. w.

Weil dabei der Coefficient von \(C\) immer gleich 1 gesetzt ist, so bezeichnen die \(2(n-3)\) Buchstaben \(d\), \(d'\), \(e\), \(\ldots\) nicht bloss in bestimmten Verhättnissen\Sic{55} stehende Zahlen, sondern bestimmte Zahlen \NFolio{MB1}{189}selbst. --- Aus diesen Gleichungen nun kann man durch successive Elimination der Puncte \(A\), \(B\) und \(C\) eine Gleichung zwischen je vier anderen Puncten des Systems (\(D\), \(E\), \(F\), \(G\)), ableiten, und hieraus nach \Go{or-1.1-s24}{§. 24}, \emph{c} das Verhältniss je zweier Dreiecke, die eine gemeinschaftliche Seite haben \((DEF:EFG)\), durch \(d\), \(d'\), \(e\), \(\ldots\) ausgedrückt finden. Durch Verbindung und Zusammensetzung dieser Verhältnisse wird man weiter die \(2n-6\) gegebenen Verhältnisse und ein \((2n-5)\)tes gesuchtes als Functionen von \(d\), \(d'\), \(e\), \(\ldots\) darstellen können, und somit \(2n-5\) Gleichungen erhalten, aus denen endlich nach Elimination der \(2n-6\) Hülfsgrössen \(d\), \(d'\), \(e\), \(\ldots\) die Gleichung zwischen den gegebenen Verhältnissen und dem gesuchten hervorgeht.

\SecKey{1.2-s156}§. 156. \Sp{Zusatz}. Ausser den Verhältnissen zwischen Flächentheilen können die gegebenen und zu suchenden Stücke auch beliebige Functionen jener Verhältnisse sein. Dahin gehören alle diejenigen Verhältnisse und Bedingungen, welche das System mit jedem ihm affinen Systeme gemein hat, also unter anderen die Verhältnisse zwischen den Theilen einer und derselben Geraden (\Go{or-1.2-s148}{§. 148}). Man denke sich nun die \(n\) Puncte in einer gewissen Folge, und verbinde hiernach den ersten Punct mit dem zweiten, den zweiten mit dem dritten, etc., und den \(n\)ten mit dem ersten durch gerade Linien, so erhält man ein System von \(n\) von einander unabhängigen Geraden, durch welche umgekehrt die anfänglichen \(n\) Puncte bestimmt sind. Alle Verhältnisse folglich, nach denen jede der \(n\) Geraden von den \(n-1\) übrigen geschnitten wird, werden sich finden lassen, wenn man irgend \(2(n-3)\) dieser Verhältnisse kennt. Da nun alle Verhältnisse zwischen den Abschnitten einer Geraden, welche durch \(n\) in derselben liegende Puncte sich bilden, durch \(n-2\) (\Go{or-1.2-s143}{§. 143}, \emph{c}), und daher bei \(n-1\) Puncten durch irgend \(n-3\) von einander unabhängige Verhältnisse bestimmt werden, so folgern wir:

\emph{Sind bei einem Systeme gerader Linien in einer Ebene die Verhältnisse gegeben, nach denen von irgend zweien dieser Geraden jede für sich von den jedesmal übrigen geschnitten wird, so können daraus die Verhältnisse zwischen den Abschnitten jeder anderen Geraden des Systems, so wie auch die Verhältnisse zwischen den von diesen Geraden begrenzten Figuren gefunden werden.}

Dass auch die hierunter begriffenen Aufgaben sich leicht mittelst des barycentrischen Calculs lösen lassen, sieht man von selbst.

\SecKey{1.2-s157}§. 157. \Sp{Beispiele}. 1) \(AB\), \(BC\), \(CD\), \(DA\) (\Go{or-fig-MB1_190.30}{Fig. 30}) sind vier Gerade in einer Ebene, von denen sich \(AB\) und \(CD\) in \(E\), \NFolio{MB1}{190}\(AD\) und \(BC\) in \(F\) schneiden. Aus den dadurch sich bildenden Verhältnissen
\[AE:EB=a\]
in der ersten, und
\[BF:FC=b\]
in der zweiten Geraden, die Verhältnisse
\[CE:ED=x\]
in der dritten, und
\[DF:FA=y\]
in der vierten zu finden.

\Figs{\OneFig{MB1_190.30}{30}}
Man setze:
\[dA+d'B+C=(1+d+d')D,\]
so ist (\Go{or-1.1-s24}{§. 24}, \emph{d}):
\[\begin{gathered}E\equiv dA+d'B\equiv (1+d+d')D-C,\\F\equiv d'B+C\equiv (1+d+d')\Sic{56}-dA,\end{gathered}\]
mithin
\[\begin{gathered}AE:EB=d':d=a,\\BF:FC=1:d'=b,\\CE:ED=-(1+d+d')=x,\\DF:FA=-d:1+d+d'=y.\end{gathered}\]
Hieraus folgt nach Elimination von \(d\) und \(d'\):
\[1+x=-\frac{1}{b}\left(1+\frac{1}{a}\right),\]
d. h.
\[\frac{DC}{DE}=\frac{FC}{FB}.\frac{AB}{AE},\]
und
\[1+\frac{1}{y}=-a(1+b),\]
d. h.
\[\frac{DA}{DF}=\frac{EA}{EB}.\frac{CB}{CF}.\]

2) Bei einem Systeme von fünf Puncten \(A\), \(\ldots\), \(E\) in einer Ebene (\Go{or-fig-MB1_190.31}{Fig. 31}), aus den vier Verhältnissen von Dreiecken
\[\begin{aligned}ABC:CDA&=p,\\BCD:DAB&=q,\\ABE:CDE&=r,\\DAE:BCE&=s,\end{aligned}\] \NFolio{MB1}{191}das Verhältniss
\[DBE:ACE=t\]
zu finden.

\Figs{\OneFig{MB1_190.31}{31}}
Man setze:
\[dA+d'B+C-d''D=0,\tag*{I)}\]
\[eA+e'B+C-e''E=0,\tag*{II)}\]
wo
\[d''=1+d+d'\text{ und }e''=1+e+e'.\]
Durch Elimination von \(C\) und \(A\) bekommt man:
\[(d-e)A+(d'-e')B-d''D+e''E=0,\tag*{III)}\]
\[(de'-ed')B+(d-e)C+ed''D-de''E=0.\tag*{IV)}\]

Aus diesen vier Gleichungen fliessen nun folgende Proportionen:
\[\begin{gathered}BCD:CDA:DAB:ABC=d:-d':1:d'',\\BCE:CEA:EAB=e:-e':1,\\BDE:DEA:EAB=d-e:e'-d':-d'',\\CDE:EBC=de'-ed':ed'';\end{gathered}\]
und hieraus weiter:
\[\EqKey{or-eq-859-1}ABC:CDA=-\frac{d''}{d'}=p,\tag*{1)}\]
\[\EqKey{or-eq-859-2}BCD:DAB=d=q,\tag*{2)}\]
\[\EqKey{or-eq-859-3}ABE:CDE=\frac{EAB}{BCE}.\frac{EBC}{CDE}=\frac{d''}{de'-ed'}=r,\tag*{3)}\]
\[\EqKey{or-eq-859-4}DAE:BCE=\frac{DAE}{EAB}.\frac{EAB}{BCE}=\frac{e'-d'}{ed''}=s,\tag*{4)}\]
\[\EqKey{or-eq-859-5}DBE:ACE=\frac{DBE}{EAB}.\frac{EAB}{CEA}=\frac{e-d}{e'd''}=t.\tag*{5)}\]

Es ist jetzt noch übrig, aus diesen fünf Gleichungen die Hülfsgrössen \(d\), \(d'\), \(e\), \(e'\) wegzuschaffen. Die Elimination von \(e\) und \(e'\) aus \Go{or-eq-859-3}{3)}, \Go{or-eq-859-4}{4)} und \Go{or-eq-859-5}{5)} giebt:
\[\EqKey{or-eq-860-6}d^{2}rs-d'^{2}rt+d''^{2}st=1.\tag*{6)}\]
Sodann ist nach \Go{or-eq-859-2}{2)}: \(d=q\), und nach \Go{or-eq-859-1}{1)}:
\[-d'p=d''=1+d+d'=1+q+d',\]
folglich
\[d'=-\frac{1+q}{1+p},\quad d''=\frac{p(1+q)}{1+p}.\]
Diese Werthe für \(d\), \(d'\), \(d''\) in \Go{or-eq-860-6}{6)} substituirt, erhält man das Resultat:
\[t=\frac{(1+p)^{2}(1-q^{2}rs)}{(1+q)^{2}(p^{2}s-r)}.\]

\SecKey{1.2-s158}\NFolio{MB1}{192}§. 158. Betrachten wir jetzt ein System von \(n\) Puncten im Raume. Irgend vier Puncte dieses Systems zu Fundamentalpuncten genommen, ist jeder der übrigen \(n-4\) Puncte bestimmt durch die drei Verhältnisse, welche in seinem auf die ersteren vier Puncte bezogenen Ausdrucke zwischen den Coefficienten dieser Puncte stattfinden, oder, was dasselbe ist, durch die Verhältnisse zwischen den vier Pyramiden, deren Grundflächen die vier Seiten der Fundamentalpyramide, und deren gemeinschaftliche Spitze der zu bestimmende Punct ist. Von diesen Verhältnissen, deren Gesammtzahl hiernach \(3(n-4)\) beträgt, ist aber das gegenseitige Verhältniss je zweier anderer Pyramiden oder körperlicher Figuren überhaupt, die durch Verbindung der Puncte des Systems durch Ebenen entstehen, eine unabhängige\Sic{57} Grösse (\Go{or-1.2-s151}{§. 151}). Mithin nach der schon mehrmals angewendeten Schlussfolge:

\emph{Wenn bei einem Systeme von \(n\) Puncten im Raume je drei Puncte durch Ebenen verbunden werden, und von den Verhältnissen zwischen den durch diese Ebenen begrenzten Theilen des Raumes irgend \(3n-12\) von einander unabhängige gegeben sind, so kann daraus jedes andere Verhältniss dieser Art gefunden werden.}

Bei einem Systeme von 5, 6, 7, 8, \(\ldots\) Puncten im Raume werden also 3, 6, 9, 12, \(\ldots\) solcher Verhältnisse als gegeben erfordert.

\SecKey{1.2-s159}§. 159. \Sp{Zusatz}. Heissen die \(n\) Puncte des Systems: \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\), \(L\), \(M\), \(N\). Man verbinde sie in der genannten Ordnung, und indem man auf \(N\) wieder \(A\) folgen lässt, je drei durch Ebenen, so erhält man ein System von \(n\) Ebenen: \(ABC\), \(BCD\), \(CDE\), \(\ldots\), \(LMN\), \(MNA\), \(NAB\), durch welche hinwiederum die \(n\) ersteren Puncte als die Durchschnitte je dreier auf einander folgender Ebenen dieser Reihe, das Ende derselben mit dem Anfang verbunden gedacht, bestimmt werden. Es lassen sich aber alle Verhältnisse finden, nach denen die Durchschnittslinie irgend zweier Ebenen des Systems von den \(n-2\) übrigen Ebenen getheilt wird, wenn man irgend \((n-2)-2\) von einander unabhängige dieser Verhältnisse kennt (\Go{or-1.2-s143}{§. 143}, \emph{c}). Da nun diese Verhältnisse zugleich Functionen der vorhin gedachten Verhältnisse zwischen den Theilen des Raumes sind (\Go{or-1.2-s153}{§. 153}, \emph{b}), und weil
\[3[(n-2)-2]=3n-12\]
ist, so ziehen wir den Schluss:

\emph{Kennt man bei einem Systeme von Ebenen die Verhältnisse, in denen von irgend drei nicht in derselben Ebene enthaltenen Durchschnittslinien \NFolio{MB1}{193}der Ebenen, jede dieser Linien von den jedesmal übrigen Ebenen getheilt wird, so kann man daraus alle übrigen Verhältnisse dieser Art, so wie auch die Verhältnisse zwischen den körperlichen von den Ebenen des Systems begrenzten Figuren finden.}

\SecKey{1.2-s160}§. 160. Man sieht leicht, dass alle aus Sätzen der beiden vorigen §§. entspringenden Aufgaben, auf ähnliche Art, wie in \Go{or-1.2-s155}{§. 155}, mittelst des barycentrischen Calculs gelöst werden können. --- Heissen, wie bisher, \(A\), \(B\), \(C\), \(\ldots\) die \(n\) Puncte des Systems und werde
\[\begin{aligned}eA+e'B+e''C+D&=(e+e'+e''+1)E,\\fA+f'B+f''C+D&=(f+f'+f''+1)F,\end{aligned}\]
u. s. w. gesetzt. Aus diesen \(n-4\) Gleichungen lassen sich die gegebenen sowohl als die gesuchten Verhältnisse in Werthen der \(3(n-4)\) Hülfsgrössen \(e\), \(e'\), \(e''\), \(f\), \(\ldots\) ausdrücken, und aus den somit hervorgehenden Gleichungen, nach Elimination jener Hülfsgrössen, die gesuchten Verhältnisse als Functionen der \(3n-12\) gegebenen darstellen.

Um ein einfaches Beispiel hinzuzufügen, so bestehe das System aus 5 Puncten \(A\), \(\ldots\), \(E\) (\Go{or-fig-MB1_193.32}{Fig. 32}), und seien von den 4 Verhältnissen, in welchen die 4 Geraden \(AE\), \(BE\), \(CE\), \(DE\) von den durch die jedesmal drei übrigen Puncte gelegten Ebenen geschnitten werden, \(AE\) von \(BCD\) in \(A'\), \(BE\) von \(CDA\) in \(B'\), etc., 3 Verhältnisse gegeben und das vierte gesucht. --- Aus
\[eA+e'B+e''C+D=\varepsilon E,\]
wo
\[\varepsilon=e+e'+e''+1,\]
folgt (\Go{or-1.1-s26}{§. 26}, \emph{d}):
\[A'\equiv \varepsilon E-eA,\quad B'\equiv \varepsilon E-e'B,\quad C'\equiv \varepsilon E-e''C,\quad D'\equiv \varepsilon E-D;\]
mithin:
\[\frac{A'E}{A'A}+\frac{B'E}{B'B}+\frac{C'E}{C'C}+\frac{D'E}{D'D}=\frac{e+e'+e''+1}{\varepsilon}=1,\]
wodurch die Aufgabe gelöst ist. --- Man kann diese Formel folgendergestalt in Worten ausdrücken:

\Figs{\OneFig{MB1_193.32}{32}}
\emph{Verbindet man die vier Spitzen einer dreiseitigen Pyramide \(ABCD\) mit irgend einem fünften Puncte \(E\) durch Gerade, so ist die Summe der Verhältnisse, in welchen in jeder dieser vier Linien \(AE\), \(\ldots\) die} \NFolio{MB1}{194}\emph{Entfernungen \(A'E\) und \(A'A\) des fünften Punctes \(E\) und der Pyramidenspitze \(A\) von dem Durchschnitte \(A'\) mit der gegenüberliegenden Seite \(BCD\) der Pyramide zu einander stehen, der Einheit gleich.}

Verbindet man die drei Spitzen eines Dreiecks \(ABC\) (\Go{or-fig-MB1_194.33}{Fig. 33}) mit irgend einem vierten in der Ebene des Dreiecks befindlichen Puncte \(D\), und werden von diesen Linien \(AD\), \(BD\), \(CD\) die gegenüberliegenden Seiten des Dreiecks in \(A'\), \(B'\), \(C'\) geschnitten, so findet sich auf gleiche Art:
\[\frac{A'D}{A'A}+\frac{B'D}{B'B}+\frac{C'D}{C'C}=1,\]
oder noch etwas einfacher:
\[\frac{A'D}{A'A}+\frac{B'D}{B'B}=\frac{DC}{C'C}.\]

\Figs{\OneFig{MB1_194.33}{33}}
\ShortRule
\Head{\HeadMark{1.2-h873}{Viertes Capitel. Von der Gleichheit}Viertes Capitel.\NL Von der Gleichheit.}
\SecKey{1.2-s161}§. 161. Zwei Dreiecke pflegt man einander gleich zu nennen, wenn sie einerlei Flächeninhalt haben. In eben dem Sinne nennt man ein Dreieck einem Vierecke, oder einem Kreise, und überhaupt zwei begrenzte ebene Figuren einander gleich, ohne dabei für die begrenzenden Linien selbst eine andere Rücksicht gelten zu lassen, als dass sie gleiche Flächen einschliessen. Gegenwärtig aber will ich Gleichheit der Figuren in einer engeren Bedeutung nehmen, und diesen Ausdruck nur dann anwenden, wenn die Figuren nicht bloss im Ganzen, sondern auch in allen ihren einzelnen Theilen dem Flächeninhalte nach einander gleich sind; oder deutlicher:

Zwei ebene Figuren oder zwei Systeme von Puncten in Ebenen heissen einander \Sp{gleich}, wenn jedem Puncte des einen Systems ein Punct des anderen auf eine solche Weise entspricht, dass je zwei \NFolio{MB1}{195}geradlinige Figuren, deren Spitzen sich entsprechende Puncte sind, einerlei Flächeninhalt haben.

Nach dieser Erklärung wird also das Viereck \(ABCD\) dem Viereck \(A'B'C'D'\) gleich heissen, wenn nicht nur diese Vierecke selbst, sondern auch die in ihnen begriffenen, sich entsprechenden Dreiecke \(ABC\) und \(A'B'C'\), \(BCD\) und \(B'C'D'\), etc. dem Flächeninhalte nach einander gleich sind.

Dass ein solches Verhalten bei Figuren, welche einander gleich und ähnlich sind (\Go{or-1.2-s139}{§. 139}), immer stattfinde, bedarf keiner Erörterung. Dass aber diese Gleichheit auch ohne Aehnlichkeit vorhanden sein könne, erhellet aus der eben vorgetragenen Lehre von der Affinität. Denn setzen wir, dass bei zwei affinen Figuren in Ebenen irgend zwei sich entsprechende Flächentheile einander gleich sind, so müssen (\Go{or-1.2-s145}{§. 145}) auch je zwei andere sich entsprechende Flächentheile in dem Verhältnisse der Gleichheit stehen.

\SecKey{1.2-s162}§. 162. Auf dieselbe Art wie bei ebenen Figuren, wird nun ferner auch bei Figuren im Raume der Begriff der Gleichheit aus dem der Affinität hervorgehen. Ist nämlich das constante Verhältniss, welches bei zwei affinen körperlichen Figuren zwischen je zwei sich entsprechenden körperlichen Theilen derselben obwalten muss, der Einheit gleich, so werden wir die Figuren selbst einander gleich nennen; oder: zwischen zwei Systemen von Puncten im Raume findet \Sp{Gleichheit} statt, wenn jedem Puncte des einen Systems ein Punct des anderen solchergestalt entspricht, dass je zwei Theile des Raums, deren begrenzende Ebenen durch sich entsprechende Puncte bestimmt werden, einerlei Inhalt haben. --- So sind z. B. die zwei Systeme von fünf Puncten im Raume: \(A\), \(B\), \(C\), \(D\), \(E\) und \(A'\), \(\ldots\), \(E'\) einander gleich, wenn die Pyramiden \(ABCD\) und \(A'B'C'D'\), \(BCDE\) und \(B'..E'\), \(CDEA\) und \(C'..A'\), etc. rücksichtlich ihres Inhalts sich paarweise gleich sind.

Bei Systemen von Puncten endlich, die in geraden Linien liegen, fällt die Gleichheit mit der Gleichheit und Aehnlichkeit zusammen, eben so wie die Affinität zweier solcher Systeme mit der Aehnlichkeit (\Go{or-1.2-s154}{§. 154}).

\SecKey{1.2-s163}§. 163. \Sp{Zusätze}. \emph{a}) So wie vorhin der Begriff der Gleichheit aus dem der Affinität abgeleitet wurde, so lässt sich auch umgekehrt die Affinität durch die Gleichheit erklären. Ist nämlich von drei Figuren die erste der zweiten gleich, und die zweite der dritten ähnlich, so ist die erste der dritten affin.

\NFolio{MB1}{196}\emph{b}) Die Gleichheit ist eine eben so specielle Art von der Affinität, als die Gleichheit und Aehnlichkeit von der Aehnlichkeit allein. Bei zwei affinen oder ähnlichen Figuren stehen je zwei sich entsprechende Stücke von gewisser Beschaffenheit in einem constanten aber unbestimmten Verhältnisse, dahingegen bei zwei bloss gleichen oder gleichen und ähnlichen Figuren dieses constante Verhältniss geradezu der Einheit gleich ist. Alles was in \Go{or-1.2-s148}{§. 148}, \Go{or-1.2-s152}{§. 152} und \Go{or-1.2-s153}{§. 153} von der Affinität, als der allgemeineren Art von Verwandtschaft, gesagt worden ist, muss daher auch von der Gleichheit gelten.

\ShortRule
\SecKey{1.2-s164}§. 164. Ist ein System von \(n\) Puncten \(A\), \(B\), \(C\), \(D\), \(\ldots\) in einer Ebene gegeben, und soll ein ihm gleiches \(A'\), \(B'\), \(C'\), \(D'\), \(\ldots\) construirt werden, so nehme man die Puncte \(A'\), \(B'\) willkürlich; der Ort von \(C'\) ist alsdann eine Gerade, die mit \(A'B'\) in einem solchen Abstande parallel läuft, dass die Dreiecksflächen \(A'B'C'\) und \(ABC\) einander gleich sind. In Betreff der übrigen Puncte \(D'\), \(E'\), \(\ldots\) verfahre man eben so, wie in \Go{or-1.2-s145}{§. 145} gelehrt wurde.

Hier wird also nächst den bei der Affinität (\Go{or-1.2-s155}{§. 155}) erforderlichen \(2n-6\) von einander unabhängigen Verhältnissen ein Flächentheil selbst noch als gegeben verlangt, und dadurch jeder andere Flächentheil der Figur bestimmt. Denken wir uns nun jedes der \(2n-6\) Verhältnisse als bestehend zwischen diesem gegebenen Flächentheile und einem von \(2n-6\) anderen Flächentheilen, die von einander und von dem gegebenen unabhängig sind, so sind mit diesen \(2n-6\) Verhältnissen zugleich auch die \(2n-6\) anderen Flächentheile, also in Allem \(2n-5\) Flächentheile gegeben, und wir erhalten somit folgenden Satz:

\emph{Wenn man bei einem Systeme von \(n\) Puncten in einer Ebene je zwei derselben durch Gerade verbindet und von den somit entstehenden geradlinigen Figuren irgend \(2n-5\) von einander unabhängige ihrem Inhalte nach als gegeben annimmt, so kann man daraus den Inhalt jeder der übrigen finden.}

Besteht also das System aus 4 Puncten, so müssen 3 Figuren gegeben sein; bei 5 Puncten werden 5 Figuren, bei 6 Puncten 7 Figuren, etc. als gegeben verlangt, um daraus die übrigen bestimmen zu können.

\SecKey{1.2-s165}§. 165. \Sp{Beispiele}. 1) Seien die in dem Systeme der vier Puncte \(A\), \(B\), \(C\), \(D\) (\Go{or-fig-MB1_194.33}{Fig. 33}) die drei Dreiecke
\NFolio{MB1}{197}\[BCD=a,\quad CAD=b,\quad ABD=c\]
gegeben, so ist (\Go{or-1.1-s18}{§. 18}, \emph{c}, II):
\[ABC=a+b+c.\tag*{I)}\]
Sind ferner \(A'\), \(B'\), \(C'\) die Durchschnitte der Geraden \(AD\) und \(BC\), \(BD\) und \(CA\), \(CD\) und \(AB\), so verhält sich
\[AC':AB=AC'D:ABD=AC'C:ABC\]
(\Go{or-1.1-s18}{§. 18}, \emph{b}):
\[=(AC'C-AC'D=ADC):(ABC-ABD),\]
d. i.
\[AC'D:c=AC'C:a+b+c=b:a+b,\]
folglich
\[AC'D=\frac{bc}{a+b},\tag*{II)}\]
\[AC'C=\frac{b(a+b+c)}{a+b},\tag*{III)}\]
und eben so
\[\begin{gathered}DB'A=\frac{bc}{a+c},\\ BB'A=\frac{c(a+b+c)}{a+c},\\ DC'B=\frac{ac}{a+b},\end{gathered}\]
u. s. w.

Man gehe noch weiter und ziehe die Geraden \(B'C'\), \(C'A'\), \(A'B'\), so kann man auch die hiermit entstehenden neuen Dreiecke durch \(a\), \(b\), \(c\) ausdrücken. --- Es verhält sich:
\[a+b:b=AB:AC'=\left(ABB'=\frac{c(a+b+c)}{c+a}\right):AC'B',\]
mithin
\[C'B'A=\frac{bc(a+b+c)}{(c+a)(a+b)}.\tag*{IV)}\]
Sodann ist:
\[ABD:ADB'=BD:DB'=C'BD:C'DB',\]
d. i.
\[c:\frac{bc}{a+c}=\frac{ac}{a+b}:C'DB',\]
also
\[B'C'D=\frac{abc}{(c+a)(a+b)}=m(b+c),\tag*{V)}\] \NFolio{MB1}{198}wenn wir die symmetrische Function
\[\frac{abc}{(b+c)(c+a)(a+b)}=m\]
setzen. Eben so ist
\[C'A'D=m(c+a),\quad A'B'D=m(a+b),\]
folglich
\[A'B'C'=B'C'D+C'A'D+A'B'D=2m(a+b+c),\]
d. i.
\[A'B'C'=\frac{2abc(a+b+c)}{(b+c)(c+a)(a+b)}.\tag*{VI)}\]

Werde noch verlangt, aus den drei Dreiecken
\[C'B'A=p,\quad A'C'B=q,\quad B'A'C=r\]
das Dreieck
\[A'B'C'=x\]
zu bestimmen. --- Nach IV) ist
\[p=\frac{bc(a+b+c)}{(c+a)(a+b)},\]
und eben so
\[\begin{gathered}q=\frac{ca(a+b+c)}{(a+b)(b+c)},\\ r=\frac{ab(a+b+c)}{(b+c)(c+a)};\end{gathered}\]
nach VI) aber
\[x=\frac{2abc(a+b+c)}{(b+c)(c+a)(a+b)}.\]
Hieraus folgt ganz leicht:
\[pqr=\frac{1}{4}x^{2}(a+b+c).\]
Zugleich aber ist
\[p+q+r+x=ABC=a+b+c;\]
mithin
\[pqr=\frac{1}{4}x^{2}(p+q+r+x),\]
so dass man, um \(x\) zu finden, die kubische Gleichung zu lösen hat:
\[x^{3}+(p+q+r)x^{2}-4pqr=0.\]

2) Beliebige fünf Puncte \(A\), \(B\), \(C\), \(D\), \(E\) (\Go{or-fig-MB1_199.34}{Fig. 34}) in einer Ebene sind je zwei durch gerade Linien verbunden. Aus den Flächen der somit entstehenden fünf Dreiecke
\[EAB=a,\quad ABC=b,\quad BCD=c,\quad CDE=d,\quad DEA=e\]
die Fläche des Fünfecks
\[ABCDE=x\]
zu finden.

\NFolio{MB1}{199}Man setze, wie in \Go{or-1.2-s157}{§. 157}, 2:
\[\begin{aligned}\delta A+\delta'B+C&=\delta''D\\ \varepsilon A+\varepsilon'B+C&=\varepsilon''E,\end{aligned}\]
und daher
\[(\delta-\varepsilon)A+(\delta'-\varepsilon')B=\delta''D-\varepsilon''E.\]
Hieraus folgt:
\[\EqKey{or-eq-891-1}CDA:DAB=-\delta',\tag*{1)}\]
\[\EqKey{or-eq-891-2}ABC:DAB=\delta'',\tag*{2)}\]
\[\EqKey{or-eq-891-3}CEA:EAB=-\varepsilon',\tag*{3)}\]
\[\EqKey{or-eq-891-4}DEA:EAB=\delta'-\varepsilon':\delta'';\tag*{4)}\]
und wenn man in \Go{or-eq-891-4}{4)} die Werthe von \(\delta'\), \(\delta''\), \(\varepsilon'\) aus \Go{or-eq-891-1}{1)}, \Go{or-eq-891-2}{2)}, \Go{or-eq-891-3}{3)} substituirt:
\[\EqKey{or-eq-891-5}ABC.DEA+EAB.CDA=CEA.DAB.\tag*{5)}\]

\Figs{\OneFig{MB1_199.34}{34}}
Nun ist der gewählten Bezeichnung zufolge und mit Hinblick auf die Figur:
\[\begin{aligned}ABC&=b,\\ DEA&=e,\\ EAB&=a,\\ CDA&=x-b-e,\\ CEA&=x-b-d,\\ DAB&=x-c-e.\end{aligned}\]
Hierdurch wird die Gleichung \Go{or-eq-891-5}{5)}:
\[be+a(x-b-e)=(x-b-d)(x-c-e),\]
und nach gehöriger Reduction:
\[x^{2}-(a+b+c+d+e)x+ab+bc+cd+de+ea=0,\]
wonach also der Aufgabe, wenn diese Gleichung mögliche Wurzeln hat, im Allgemeinen zwei verschiedene Werthe für die Fünfecksfläche Genüge leisten. Hat man diese Werthe berechnet, so kann nun für den einen oder den anderen das Fünfeck \(ABCDE\) selbst auf folgende Weise construirt werden.

Man nehme \(A\) und \(B\) willkürlich und ziehe mit \(AB\) in einem Abstande
\[=b:2AB=ABC:2AB\]
eine Parallele, in welcher man \(C\) nach Belieben bestimme. Man ziehe ferner mit \(AB\) eine Parallele in dem Abstande
\[x-c-e:2AB=ABD:2AB,\]
und mit \(BC\) eine Parallele in dem Abstande
\[c:2BC=BCD:2BC,\] \NFolio{MB1}{200}so wird \(D\) der Durchschnitt dieser zwei Parallelen sein. Nur bemerke man, dass erstere (letztere) Parallele mit \(C\) \((A)\) auf einerlei Seite von \(AB\) \((BC)\) oder auf der entgegengesetzten liegen muss, je nachdem \(x-c-e\) \((c)\) mit \(b\) einerlei oder verschiedene Vorzeichen hat. Auf dieselbe Art wie \(D\) kann nun auch \(E\) mittelst der ihrem Inhalte nach gegebenen Dreiecke
\[ABE=a\text{ und }BCE=x-a-d\]
gefunden werden.

\Sp{Anmerkungen}. Das Fünfeck \(ABCDE\) in \Go{or-fig-MB1_199.34}{Fig. 34} ist von der Beschaffenheit, dass der Perimeter desselben, ohne sich selbst zu schneiden, in sich zurückkehrt. Man sieht aber bald, dass man bei der eben gelehrten Construction sehr oft auch solche Fünfecke bekommen wird, deren Perimeter Doppelpuncte, Durchschnittspuncte mit sich selbst, enthält. (Von dieser Form sind die Fünfecke in \Go{or-fig-MB1_200.35}{Fig. 35} mit einem, in \Go{or-fig-MB1_200.36}{Fig. 36} mit zwei, in \Go{or-fig-MB1_200.37}{Fig. 37} mit drei, in \Go{or-fig-MB1_200.38}{Fig. 38} mit fünf Doppelpuncten.) Aus dem Vorigen ist leicht abzunehmen, was man unter dem Inhalte eines solchen Fünfecks zu verstehen hat. Immer nämlich werden die Formeln mit der Construction in Uebereinstimmung sein, wenn man die Fläche des Fünfecks \(ABCDE\) als die Summe der Dreiecke \(DEA+DAB+DBC\) oder \(EAB+EBC+ECD\), etc., mit gehöriger Berücksichtigung der Vorzeichen dieser Dreiecke (\Go{or-1.1-s17}{§. 17}), definirt.

\Figs{\OneFig{MB1_200.35}{35}}
\Figs{\OneFig{MB1_200.36}{36}}
\Figs{\OneFig{MB1_200.37}{37}}
\Figs{\OneFig{MB1_200.38}{38}}
Dass diese Summen, von denen die eine aus der anderen durch Verwandlung der Buchstaben in die nächst höheren entspringt, bei einem und demselben Fünfecke dessen Flächeninhalte gleich, und folglich auch unter einander gleich sind, begreift man bei einem Fünfecke, dessen Perimeter von einer Geraden in nicht mehr als zwei Puncten geschnitten werden kann, ohne weitere Erörterung. Ist aber das Fünfeck von nicht so einfacher Form, so bedarf die Gleichheit jener Summen eines Beweises, der sich folgendergestalt führen lässt.

Zuerst behaupte ich, dass die Summe der fünf Dreiecke
\[\EqKey{or-eq-901-1}\Sigma=PAB+PBC+PCD+PDE+PEA\tag*{1)}\]
immer dieselbe bleibt, wo auch der Punct \(P\) in der Ebene der fünf Puncte \(A\), \(\ldots\), \(E\) genommen werden mag. Denn, weil
\[PCA+PAC=0\text{ und }PDA+PAD=0,\]
(\Go{or-1.1-s18}{§. 18}, \emph{a}), so hat man auch
\NFolio{MB1}{201}\[\begin{aligned}\Sigma=PAB&+PBC+PCA\\ +PAC&+PCD+PDA\\ +PAD&+PDE+PEA.\end{aligned}\tag*{2)}\]
Nun ist nach \Go{or-1.1-s18}{§. 18}, \emph{c}
\[PAB+PBC+PCA=ABC,\]
und eben so die Summe der drei folgenden Glieder \(=ACD\), und die Summe der drei letzten \(=ADE\), folglich
\[\EqKey{or-eq-901-3}\Sigma=ABC+ACD+ADE,\tag*{3)}\]
und daher \(\Sigma\) unabhängig von der Lage des Punctes \(P\). Dieser unveränderliche Werth von \(\Sigma\) muss daher auch stattfinden, wenn man in \Go{or-eq-901-1}{1)} \(P\) mit einem der fünf Puncte selbst identisch annimmt. In der That, lässt man \(P\) mit \(A\) zusammenfallen, so werden die Dreiecke \(PAB\) und \(PEA\) null, und \(\Sigma\) reducirt sich auf den letzterhaltenen Ausdruck \Go{or-eq-901-3}{3)}. Nimmt man aber \(P\) mit \(D\) oder \(E\) identisch, so kommen die vorhin gedachten Summen \(DEA+\ldots\), \(EAB+\ldots\) Von welcher Gestalt daher auch das Fünfeck \(ABCDE\) sein mag, so haben diese Summen doch einerlei Werth unter sich, einen Werth, der, wenn der Perimeter keine Doppelpuncte hat, der Flächeninhalt des Fünfecks ist, und der folglich, wenn man die Untersuchung auf Fünfecke mit Doppelpuncten ausdehnt, als der Inhalt auch dieser Figuren anzusehen ist.

Man sieht leicht, wie diese Betrachtungen sich verallgemeinern lassen, so dass überhaupt bei einem \(n\)-Ecke \(AB\ldots MN\) die Summe der \(n\) Dreiecksflächen
\[PAB+PBC+\ldots+PMN+PNA\]
von der Lage des Punctes \(P\) ganz unabhängig ist und zugleich den Flächeninhalt des Vielecks vorstellt, von welcher Form dieses auch sein mag.

\SecKey{1.2-s166}§. 166. \Sp{Zusätze}. Die im letzten Beispiele gefundene Relation:
\[ABC.DEA+EAB.CDA=CEA.DAB\]
lässt sich folgendergestalt aussprechen:

\emph{Von sechs Dreiecken in einer Ebene, welche eine gemeinschaftliche Spitze \((A)\) und die vier Seiten und zwei Diagonalen eines Vierecks \((BCDE)\) zu Grundlinien haben, ist die Summe der zwei Producte aus den Dreiecken über den gegenüberliegenden Seiten (\(BC\) und \(DE\), \(BE\) und \(CD\)) gleich dem Producte aus den Dreiecken über den Diagonalen (\(BD\) und \(CE\)).}\Fn{Man wird sich hierbei des der Form nach sehr ähnlichen Satzes erinnern, dass, wenn um ein Viereck \(BCDE\) ein Kreis beschrieben werden kann, \[BC.DE+BE.CD=BD.CE\] ist.}

\emph{b}) Schreibt man die sechs Dreiecke so, dass \(A\) in jedem der erste Buchstabe wird, und bringt alle Glieder auf eine Seite, so \NFolio{MB1}{202}kommt (\Go{or-1.1-s18}{§. 18}, \emph{a}):
\[ABE.ACD+ACE.ADB+ADE.ABC=0,\]
eine Formel, deren Symmetrie rücksichtlich \(A\), \(E\) und \(BCD\) in die Augen fällt.

\emph{c}) Es verdient diese Relation noch um deswillen eine besondere Aufmerksamkeit, weil mittelst derselben allein alle Aufgaben, wo bei einem Systeme von \(n\) Puncten \(A\), \(\ldots\), \(N\) in einer Ebene aus \(2n-5\) Figuren eine \((2n-4)\)te gefunden werden soll, ohne weiteres gelöst werden können. --- Man setze das Dreieck \(ABC=a\), die \(n-3\) Dreiecke \(ABD\), \(ABE\), \(ABF\), \(\ldots\) resp. \(=d\), \(e\), \(f\), \(\ldots\), und die \(n-3\) Dreiecke \(ACD\), \(ACE\), \(ACF\), \(\ldots\) resp. \(=d'\), \(e'\), \(f'\), \(\ldots\); so lässt sich mittelst dieser \(2n-5\) Dreiecke \(a\), \(d\), \(d'\), \(e\), \(\ldots\) jedes andere Dreieck des Systems, welches \(A\) zur Spitze hat, z. B. \(AEH\), bestimmen. Denn bei dem Vierecke \(BCEH\) sind \(a\), \(e\), \(h\), \(e'\), \(h'\) die Dreiecke über den Seiten und Diagonalen \(BC\), \(BE\), \(BH\), \(CE\), \(CH\), woraus sich dann nach dem obigen Satze das Dreieck \(AEH\) über der Seite \(EH\) finden lässt. Da nun die Fläche jeder geradlinigen Figur in der Ebene des Systems, durch Verbindung der Spitzen der Figur mit \(A\), einem Aggregate von Dreiecken gleich zu achten ist, welche \(A\) zur gemeinschaftlichen Spitze haben, so kann man jede der \(2n-5\) gegebenen und die \((2n-4)\)te Figur in Werthen von \(a\), \(d\), \(d'\), \(e\), \(\ldots\) ausdrücken, und aus den somit sich bildenden \(2n-4\) Gleichungen durch Elimination jener \(2n-5\) Hülfsgrössen \(a\), \(d\), \(\ldots\) den Inhalt der gesuchten Figur in Werthen der gegebenen Figuren finden.

\ShortRule
\SecKey{1.2-s167}§. 167. Ist ein System von Puncten \(A\), \(B\), \(C\), \(D\), \(\ldots\) im Raume gegeben, und soll ein ihm gleiches \(A'\), \(B'\), \(C'\), \(D'\), \(\ldots\) construirt werden, so nehme man die drei ersten Puncte \(A'\), \(B'\), \(C'\) nach Willkür und den vierten \(D'\) in einer Ebene, welche mit \(A'B'C'\) in einem solchen Abstande parallel läuft, dass eine Pyramide, welche in der Ebene ihre Spitze und \(A'B'C'\) zur Grundfläche hat, der Pyramide \(ABCD\) gleich ist. Jeder der übrigen Puncte \(E\Sic{58}\), \(\ldots\) wird hierauf eben so, wie in \Go{or-1.2-s150}{§. 150} bei Construction eines affinen Systems gefunden.

\SecKey{1.2-s168}§. 168. Erwiesenermassen kann man bei einem Systeme von \(n\) Puncten im Raume aus irgend \(3n-12\) von einander unabhängigen Verhältnissen zwischen körperlichen Theilen alle übrigen Verhältnisse von derselben Art ableiten. Nun werden zur Bildung von \(3n-12\) von einander unabhängigen Verhältnissen wenigstens \NFolio{MB1}{203}\(3n-11\) von einander unabhängige Grössen erfordert. Sind daher die Verhältnisse zwischen \(3n-11\) von einander unabhängigen Theilen gegeben, so kann man daraus die Verhältnisse derselben zu den übrigen Theilen, und mithin, wenn überdies von einem der \(3n-11\) Theile der Inhalt selbst gegeben ist, den Inhalt jedes anderen finden. --- Wir erhalten hierdurch folgenden auf die Natur der Gleichheit körperlicher Figuren gegründeten Satz:

\emph{Werden bei einem Systeme von \(n\) Puncten im Raume je drei derselben durch Ebenen verbunden, und sind von den somit entstehenden Theilen des Raumes irgend \(3n-11\) von einander unabhängige ihrem Inhalte nach gegeben, so kann man daraus den Inhalt jedes der übrigen bestimmen.}

\SecKey{1.2-s169}§. 169. \Sp{Beispiel}. Bestehe das System aus 5 Puncten \(A\), \(B\), \(C\), \(D\), \(E\), und seien die \(3.5-11=4\) Pyramiden \(EBCD\), \(ECDA\), \(EDAB\), \(EABC\) gegeben\Sic{59}, welche \(E\) zur gemeinschaftlichen Spitze und die Seiten der Pyramide \(ABCD\) zu Grundflächen haben, ihrem Inhalte nach gegeben. Die Seiten \(BCD\), \(CDA\), \(\ldots\) dieser Pyramide werden von den Geraden, welche die gegenüberliegenden Spitzen \(A\), \(B\), \(\ldots\) mit \(E\) verbinden, resp. in \(A'\), \(B'\), \(C'\), \(D'\) geschnitten; man verlangt den Inhalt der Pyramide \(A'B'C'D'\) (\Go{or-fig-MB1_193.32}{Fig. 32}).

Man setze
\[BCDE=a,\quad CDEA=b,\quad DEAB=c,\quad EABC=d,\]
und
\[a+b+c+d=-ABCD\text{ (§. 20, \emph{d}) }=e,\]
so ist (\Go{or-1.1-s26}{§. 26}, \emph{b}):
\[aA+bB+cC+dD=eE,\]
folglich (\Go{or-1.1-s26}{§. 26}, \emph{d}):
\[\begin{aligned}eE-aA&=(e-a)A',\\ eE-bB&=(e-b)B',\\ eE-cC&=(e-c)C',\\ eE-dD&=(e-d)D';\end{aligned}\]
und wenn man diese fünf Gleichungen addirt:
\[3eE=(e-a)A'+(e-b)B'+(e-c)C'+(e-d)D'.\]
Hiernach verhält sich (\Go{or-1.1-s20}{§. 20}, \emph{b}):
\[\begin{aligned}EABC:EA'BC&=EA:EA'=e-a:-a,\\ EA'BC:EA'B'C&=EB:EB'=e-b:-b,\\ EA'B'C:EA'B'C'&=EC:EC'=e-c:-c,\\ EA'B'C':A'B'C'D'&=e-d:-3e,\end{aligned}\]
(\Go{or-1.1-s25}{§. 25}), folglich
\NFolio{MB1}{204}\[EABC:A'B'C'D'=(e-a)(e-b)(e-c)(e-d):3abce;\]
und weil \(EABC=d\), und wenn man für \(e\) wieder \(a+b+c+d\) schreibt:
\[A'B'C'D'=\frac{3abcd(a+b+c+d)}{(b+c+d)(c+d+a)(d+a+b)(a+b+c)}.\]

\SecKey{1.2-s170}§. 170. Statt mehrerer Beispiele will ich zwei Relationen zwischen Pyramiden noch mittheilen, welche für die hierher gehörigen Aufgaben von demselben Nutzen sein werden, als es für ebene Figuren die Relation in \Go{or-1.2-s166}{§. 166} zwischen Dreiecken war.

Seien \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), \(G\) beliebige sieben Puncte im Raume. Die vier ersten zu Fundamentalpuncten genommen, seien die Ausdrücke der drei letzten:
\[\begin{aligned}aA+bB+cC+dD&=eE,\\ a'A+b'B+c'C+d'D&=fF,\\ a''A+b''B+c''C+d''D&=gG.\end{aligned}\]

Man eliminire aus den zwei ersten dieser Gleichungen zuerst \(A\) und sodann \(B\), so kommt:
\[\begin{aligned}(ab'-a'b)B-(ca'-c'a)C+(ad'-a'd)D+a'eE-afF&=0,\\ (ab'-a'b)A-(bc'-b'c)C+(b'd-bd')D-b'eE+bfF&=0.\end{aligned}\]
Mithin verhält sich:
\[\begin{aligned}CDEF:DEFB&=ab'-a'b:-(ca'-c'a),\\ CDEF:DEFA&=ab'-a'b:-(bc'-b'c),\end{aligned}\]
folglich, weil (\Go{or-1.1-s20}{§. 20}, \emph{a}):
\[\begin{gathered}DEFB=-BDEF,\quad DEFA=-ADEF,\\ ADEF:BDEF:CDEF=bc'-b'c:ca'-c'a:ab'-a'b;\end{gathered}\]
auch verhält sich zufolge des Ausdrucks für \(E\):
\[\begin{aligned}a:b:c&=BCDE:CDEA:DEAB\\ &=BCDE:CADE:ABDE.\end{aligned}\]
Da nun immer
\[a(bc'-b'c)+b(ca'-c'a)+c(ab'-a'b)=0,\]
so bekommt man folgende zwischen \(ABC\), \(DE\) und \(F\) ganz symmetrische Formel:
\[ADEF.BCDE+BDEF.CADE+CDEF.ABDE=0.\tag*{I)}\]
Schreibt man sie unter der Gestalt:
\[AFDE.BCDE+ABDE.CFDE=ACDE.BFDE,\]
so kann man sie folgendermassen in Worte fassen:

\NFolio{MB1}{205}\emph{Von sechs dreiseitigen Pyramiden, welche eine gemeinschaftliche Kante \((DE)\) und die vier Seiten und zwei Diagonalen eines, im Allgemeinen nicht in einer Ebene liegenden, Vierecks \((ABCF)\) zu den, der gemeinschaftlichen Kante gegenüberstehenden, Kanten haben, ist die Summe der zwei Producte aus den Pyramiden über den gegenüberliegenden Seiten des Vierecks gleich dem Producte aus den Pyramiden über den Diagonalen}; --- ein Satz, der dem in \Go{or-1.2-s166}{§. 166}, Zusätze für Dreiecke aufgestellten, wie man sieht, völlig analog ist.

\SecKey{1.2-s171}§. 171. Eine zweite Relation dieser Art ergiebt sich, wenn man aus den obigen Ausdrücken für \(E\), \(F\) und \(G\) zwei Fundamentalpuncte immer zugleich eliminirt. Es lässt sich aber diese Rechnung durch dasselbe Mittel, dessen wir uns in \Go{or-1.1-s50}{§. 50}, \emph{a} in einem ganz ähnlichen Falle bedienten, sehr vereinfachen. Sind nämlich \(v\) und \(w\) zwei von einander unabhängige Veränderliche, und haben \(p\), \(q\), \(r\), \(s\), \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) dieselbe Bedeutung, wie dort, dass also auch:
\[\alpha p+\beta q+\gamma r+\delta s=0\]
ist, so kommt, wenn man die Ausdrücke für \(E\), \(F\), \(G\) resp. mit 1, \(v\), \(w\), multiplicirt und hierauf addirt:
\[pA+qB+rC+sD=eF\Sic{60}+vfF+wgG.\]

Bestimmt man nun \(v\) und \(w\) erstlich so, dass \(p\) und \(q\) zugleich gleich 0 werden, so erhält man:
\[\gamma r+\delta s=0,\quad rC+sD-eE-vfF-wgG=0;\]
folglich:
\[\delta:-\gamma=r:s=DEFG:EFGC,\]
oder
\[CEFG:DEFG=\gamma:\delta.\]

Lässt man auf gleiche Weise \(q\) und \(r\), und hierauf \(r\) und \(s\) zugleich gleich 0 werden, so findet sich, Alles zusammengenommen:
\[AEFG:BEFG:CEFG:DEFG=\alpha:\beta:\gamma:\delta.\]
Sodann verhält sich vermöge des Ausdrucks für \(G\):
\[BCDG:-CDAG:DABG:-ABCG=a'':b'':c'':d''.\]
Es war aber nach \Go{or-1.1-s50}{§. 50}:
\[\alpha a''+\beta b''+\gamma g''\Sic{61}+\delta d''=0,\]
folglich:
\[\begin{gathered}AEFG.BCDG-BEFG.CDAG+CEFG.DABG\\ -DEFG.ABCG=0,\end{gathered}\tag*{II)}\]
eine Relation zwischen acht Pyramiden bei einem Systeme von sieben Puncten im Raume. --- Die vier Pyramiden, welche in jedem der \NFolio{MB1}{206}vier Producte zuerst stehen, haben das Dreieck \(EFG\) zur gemeinschaftlichen Grundfläche, und die Puncte \(A\), \(B\), \(C\), \(D\) der Reihe nach zu Spitzen. Von den vier anderen Pyramiden sind die Seiten der Pyramide \(ABCD\) die Grundflächen und \(G\) die gemeinschaftliche Spitze.

Nimmt man an, dass die sechs Puncte \(A\), \(\ldots\), \(F\) in einer Ebene liegen, so sind die Pyramiden ihren in diese Ebene fallenden Seiten proportional. Bei einem Systeme von sechs Puncten in einer Ebene muss folglich sein:
\[AEF.BCD-BEF.CDA+CEF.DAB-DEF.ABC=0,\]
eine Relation zwischen acht Dreiecken, zu der man auch unmittelbar gekommen sein würde, hätte man in den obigen Gleichungen für \(G\) Null gesetzt.

\ShortRule
\Head{\HeadMark{1.2-h922}{Von der Affinität und Gleichheit krummer Linien und Flächen}Von der Affinität und Gleichheit krummer Linien und Flächen.}
\SecKey{1.2-s172}§. 172. Da in diesem sowohl, als dem vorigen Capitel nur Systeme von geraden Linien und Ebenen betrachtet worden sind, so bleibt noch übrig, auch über Curven und krumme Flächen, insofern sie in den jetzt erörterten Beziehungen zu einander stehen, Einiges hinzuzufügen.

Einer Curve in einer Ebene,
\[pA+qB+rC,\]
ist eine andere,
\[pA'+qB'+rC',\]
affin, wenn in beider Ausdrücken die Coefficienten \(p\), \(q\), \(r\) dieselben Functionen einer Veränderlichen bedeuten. Haben überdies die Dreiecke \(ABC\) und \(A'B'C'\) gleichen Inhalt, so sind die Curven einander gleich. Giebt man der Veränderlichen in beiden Ausdrücken einen und denselben Werth, so erhält man sich entsprechende Puncte der Curven. Auch werden die an entsprechende Puncte der Curven gezogenen Tangenten sich entsprechende Gerade sein (\Go{or-1.2-s153}{§. 153}, \emph{a}). Je zwei in oder um die affinen Curven beschriebene Vielecke, deren Spitzen oder Berührungspuncte sich entsprechende Puncte in derselben Folge sind, stehen mithin in dem Verhältnisse der Dreiecke \(ABC:A'B'C'\). Da ferner jeder Bogen als zusammengesetzt aus unendlich vielen und unendlich kleinen Geraden angesehen werden kann, so werden auch die von sich entsprechenden \NFolio{MB1}{207}Sehnen abgeschnittenen Segmente, so wie die Flächen, welche von sich entsprechenden Bögen und den an die Endpuncte derselben gelegten Tangenten begrenzt werden, folglich auch die von den Curven selbst eingeschlossenen Flächen, wenn anders die Curven in sich zurücklaufen, sich wie \(ABC:A'B'C'\) verhalten, also bei gleichen Curven einander gleich sein.

\SecKey{1.2-s173}§. 173. Sind zwei affine Curven gegeben, so ist in der Regel mit jedem Puncte der einen Linie auch der entsprechende Punct in der anderen gegeben. Eine Ausnahme hiervon machen die Kegelschnitte, wo das erste Paar sich entsprechender Puncte nach Belieben gewählt werden kann.

Man habe z. B. zwei Ellipsen. Nimmt man in jeder derselben zwei zusammengehörige Halbmesser \(CA\) und \(CB\), \(C'A'\) und \(C'B'\) zu den Fundamentalseiten, so sind die Ausdrücke dieser Curven:
\[2vA+(1-v^{2})B-2v(1-v)C\]
und
\[2vA'+(1-v^{2})B'-2v(1-v)C'\]
(\Go{or-1.1-s130}{§. 130}, 4). Je zwei Ellipsen sind folglich einander affin, können aber, weil \(A'\) durch \(A\) nicht bestimmt wird, sondern der Willkür überlassen bleibt, auf unzählige Weisen als affine Figuren mit einander verglichen werden. Dabei verhalten sich je zwei einander entsprechende Flächentheile, folglich auch die ganzen Ellipsenflächen, wie die Dreicke\Sic{62} \(ABC\) und \(A'B'C'\). Diese Dreiecke müssen folglich zu den Ellipsenflächen selbst in einem constanten Verhältnisse stehen, wie auch die zusammengehörigen Halbmesser genommen werden mögen; folglich in constantem Verhältnisse auch die Vierfachen dieser Dreiecke; welches den bekannten Satz giebt, \emph{dass in einer Ellipse alle Parallelogramme, deren Diagonalen zwei zusammengehörige Durchmesser sind, gleiche Grösse haben.}

Sind die Dreiecke \(ABC\) und \(A'B'C'\) einander gleich, so sind es auch die Ellipsen und begrenzen gleiche Flächen; und umgekehrt ist jede einer Ellipse gleiche Figur eine Ellipse, welche mit der ersteren gleichen Inhalt hat.

Auf eben die Art folgt aus dem von unbestimmten Constanten freien Ausdrucke für die Hyperbel:
\[-2vA+(1+v^{2})B+2v(1-v)C\]
(\Go{or-1.1-s134}{§. 134}, 2), wobei \(CB\) ein reeller und \(CA\) der zugehörige imaginäre Halbmesser ist, dass je zwei Hyperbeln auf unendlich viele Weisen als einander affine Figuren sich betrachten lassen, und dass jede einer Hyperbel affine oder gleiche Figur ebenfalls eine Hyperbel ist.

\NFolio{MB1}{208}Dasselbe wird endlich auch für die Parabel gelten. Aber noch mehr: bei zwei Parabeln kann nicht nur das erste, sondern auch das zweite Paar sich entsprechender Puncte nach Willkür genommen werden. Denn seien \(A\) und \(C\) irgend zwei Puncte der einen Parabel. Man ziehe an dieselbe in \(A\) und \(C\) zwei Tangenten, welche sich in \(B\) schneiden, so ist, \(A\), \(B\), \(C\) zu Fundamentalpuncten genommen, der Ausdruck der Curve, als eines Kegelschnitts, welcher in \(A\) und \(C\) von \(AB\) und \(CB\) berührt wird:
\[\alpha A+vB+v^{2}C\]
(\Go{or-1.1-s64}{§. 64}, 3). Weil aber bei der Parabel die Summe der Coefficienten ein Quadrat ist, so muss \(\alpha=\frac{1}{4}\) sein, und folglich der Ausdruck:
\[\frac{1}{4}A+vB+v^{2}C.\]
Auf gleiche Art seien \(A'\) und \(C'\) zwei beliebige Puncte der anderen Parabel und \(B'\) der Durchschnitt der zwei in diesen Puncten an die Curve gezogenen Tangenten, so ist
\[\frac{1}{4}A'+vB'+v^{2}C'\]
der Ausdruck dieser zweiten Parabel. Lässt man nun \(A'\) dem \(A\) und \(C'\) dem \(C\) entsprechen, so geben die beiden Ausdrücke alle anderen Paare sich entsprechender Puncte, und je zwei sich entsprechende Flächentheile werden sich wie \(ABC\) zu \(A'B'C'\) verhalten.

Statt dass also bei zwei Ellipsen oder Hyperbeln mit diesen Curven selbst auch das Verhältniss ihrer sich entsprechenden Flächentheile gegeben ist, bleibt hier dieses Verhältniss durchaus unbestimmt, indem mit der verschiedenen Annahme der ganz beliebig zu wählenden Puncte \(A'\) und \(C'\) auch das Verhältniss der Dreiecke \(ABC\) und \(A'B'C'\) sich ändert. \emph{Je zwei Parabeln lassen sich daher auch als einander gleiche Figuren betrachten, wenn man nur, was auf unzählige Weisen möglich ist, die Puncte \(A'\) und \(C'\) so bestimmt, dass jene Dreiecke gleichen Inhalt bekommen.}

\SecKey{1.2-s174}§. 174. Es lassen sich aus dieser Eigenthümlichkeit der Parabeln mehrere sehr merkwürdige Folgerungen ableiten.

1) Ist \(ABC=A'B'C'\) (\Go{or-fig-MB1_209.39}{Fig. 39}), so sind auch die parabolischen Segmente über \(AC\) und \(A'C'\) einander gleich. Jedes parabolische Segment muss folglich zu dem Dreiecke, welches von der Sehne und den an die Endpuncte derselben gelegten Tangenten gebildet wird, in einem constanten Verhältnisse \(1:m\) stehen.

2) Unter derselben Annahme, dass \(ABC=A'B'C'\) ist, seien \(E\) und \(E'\) zwei zwischen \(AC\) und \(A'C'\) in den Parabeln so genommene Puncte, dass die Segmente über \(AE\) und \(A'E'\) einander gleich sind, \NFolio{MB1}{209}so sind \(E\) und \(E'\) sich entsprechende Puncte, und folglich auch die Segmente über \(EC\) und \(E'C'\) einander gleich. Zwischen den drei Segmenten über den Seiten \(AC\), \(AE\), \(EC\) eines in eine Parabel beschriebenen Dreiecks muss folglich eine Gleichung obwalten, so dass aus zweien derselben ohne weiteres das dritte gefunden werden kann.

\Figs{\OneFig{MB1_209.39}{39}}
Man lege an \(E\) eine Tangente, welche \(AB\) und \(BC\) in \(F\) und \(G\) schneide, so ist, wenn wir das Segment über \(AC\) mit \((AC)\), etc. bezeichnen:
\[m(AC)=ABC,\quad m(AE)=AFE,\quad m(EC)=EGC.\]
Dieselbe Gleichung, welche zwischen den drei Segmenten obwaltet, muss folglich auch zwischen diesen, den Segmenten proportionalen, Dreiecken bestehen. Wir werden in der Folge (\Go{or-1.3-s262}{§. 262}) sehen, dass
\[ABC^{\frac{1}{3}}=AFE^{\frac{1}{3}}+EGC^{\frac{1}{3}};\]
mithin wird auch sein:
\[(AC)^{\frac{1}{3}}=(AE)^{\frac{1}{3}}+(EC)^{\frac{1}{3}},\tag*{I)}\]
d. h.

\emph{Bei einem in eine Parabel beschriebenen Dreiecke ist die Cubikwurzel aus dem grössten der über den Seiten liegenden Segmente der Summe der Cubikwurzeln aus den beiden anderen Segmenten gleich.}

3) Cubirt man die Gleichung I), so kommt:
\[\begin{aligned}(AC)&=(AE)+(EC)+3(AE)^{\frac{1}{3}}(EC)^{\frac{1}{3}}[(AE)^{\frac{1}{3}}+(EC)^{\frac{1}{3}}]\\ &=(AE)+(EC)+3(AE)^{\frac{1}{3}}(EC)^{\frac{1}{3}}(AC)^{\frac{1}{3}},\end{aligned}\]
\[(AC)-(AE)-(EC)=AEC,\]
\[AEC=3(AE)^{\frac{1}{3}}(EC)^{\frac{1}{3}}(AC)^{\frac{1}{3}},\tag*{II)}\]
d. h.

\NFolio{MB1}{210}\emph{Ein in eine Parabel beschriebenes Dreieck ist gleich dem dreifachen Producte der Cubikwurzeln aus den Segmenten über den drei Seiten.}

4) In dem speciellen Falle, wo \(FG\) mit \(AC\) parallel geht, ist \(E\) der Mittelpunct von \(FG\)\Fn{Der Beweis hiervon lässt sich mittelst des barycentrischen Calculs so führen. --- Sei für den Punct \(E\), \(v=v'\), also \[E\equiv\frac{1}{4}A+v'B+v'^{2}C.\] Die an \(E\) gelegte Tangente hat den Ausdruck: \[\frac{1}{4}A+(v'+x)B+(v'^{2}+2v'x)C,\] und schneidet folglich die Fundamentallinien in den Puncten: \[\frac{1}{4}A-v'^{2}C,\quad \frac{1}{4}A+\frac{1}{2}v'B\equiv F,\quad B+2v'C\equiv G,\] für \[x=-v',\quad =-\frac{1}{2}v',\quad =\infty.\] \NPar Läuft nun die Tangente mit \(AC\) parallel, so ist der erste dieser drei Puncte unendlich entfernt, also \(v'=\frac{1}{2}\), wodurch \[2F=A+B\text{ und }2G=B+C\] wird, folglich \(AB\) und \(BC\) in \(F\) und \(G\) halbirt werden. \NPar Endlich wird für \(v'=\frac{1}{2}\): \[E\equiv\frac{1}{4}A+\frac{1}{2}B+\frac{1}{4}C\equiv(A+B)+(B+C)\equiv F+G,\] also \(E\) der Mittelpunct von \(FG\).}, und als der der Doppelordinate \(AC\) zugehörige Scheitel zu betrachten. Alsdann sind die Dreiecke \(AFE\) und \(EGC\), mithin auch die Segmente \((AE)\) und \((EC)\) einander gleich, und die Gleichung I) wird:
\[(AC)^{\frac{1}{3}}=2(AE)^{\frac{1}{3}},\]
woraus weiter
\[(AC)=8(AE),\quad (AC)-2(AE)=6(AE),\]
d. i.
\[AEC=\frac{3}{4}(AC)\]
folgt, also:

\emph{Ein in eine Parabel beschriebenes Dreieck, dessen Spitze der der Grundlinie, als Doppelordinate, zugehörige Scheitel ist, verhält sich zu dem Parabelsegment über der Grundlinie, wie drei zu vier.}

(\Sp{Archimedes} Quadratur der Parabel, 17. und 24. Satz.)

5) Unter derselben Voraussetzung, dass \(FG\) mit \(AC\) parallel läuft, ist \(F\) der Mittelpunct von \(AB\), so wie \(G\) von \(BC\), folglich
\[\frac{3}{4}(AC)=AEC=AFC=\frac{1}{2}ABC,\]
also
\[(AC)=\frac{2}{3}ABC,\tag*{III)}\]
d. h.

\NFolio{MB1}{211}\emph{Ein Parabelsegment ist zwei Dritteln des Dreiecks gleich, welches von der Sehne des Segments und den an die Endpuncte der Sehne gelegten Tangenten begrenzt wird.}

Es ist demnach das obige \(m=\frac{3}{2}\).

6) Sei \(E\) wiederum ein beliebiger Punct der Parabel zwischen \(A\) und \(C\). Man multiplicire die Gleichung
\[AEC=(AC)-(AE)-(EC)\]
mit \(m=\frac{3}{2}\), so kommt:
\[\frac{3}{2}AEC=ABC-AFE-EGC=AEC+FBG,\]
folglich:
\[AEC=2FBG,\tag*{IV)}\]
d. h.

\emph{Ein in eine Parabel beschriebenes Dreieck ist dem Doppelten des umschriebenen Dreiecks gleich, dessen Seiten die Parabel in den Spitzen des ersten Dreiecks berühren.}

Es wird dieser Satz in der Folge noch auf eine andere, von dem Vorigen unabhängige Weise bewiesen werden, woraus sich dann umgekehrt der Werth des constanten \(m\) und somit ebenfalls die Quadratur der Parabel finden lässt (\Go{or-1.3-s262}{§. 262}).

\Sp{Anmerkung}. Da ein unendlich kleiner Bogen einer jeden Curve immer als ein Stück einer Parabel angesehen werden kann, so werden die Sätze 2) bis 6) auch \emph{für alle anderen Curven} gelten, sobald man die Puncte \(A\), \(E\), \(C\) einander unendlich nahe nimmt. So wird z. B. jedes unendlich kleine Segment einer Curve zwei Drittel des Dreiecks sein, welches die Sehne und die an die Endpuncte derselben gezogenen Tangenten zu Seiten hat. Auch wird der Durchschnittspunct dieser Tangenten noch einmal so weit, als der Mittelpunct des unendlich kleinen Bogens, von der Sehne entfernt sein.

\SecKey{1.2-s175}§. 175. Einer krummen Fläche
\[pA+qB+rC+sD\]
ist eine andere affin, wenn sich der Ausdruck der letzteren auf die Form
\[pA'+..+sD'\]
bringen lässt, so dass \(p\), \(q\), \(r\), \(s\) in beiden Ausdrücken die nämlichen Functionen zweier Veränderlichen sind. Sich entsprechende Puncte beider Flächen sind diejenigen, für welche die zwei Veränderlichen in dem einem\Sic{63} Ausdrucke dieselben bestimmten Werthe wie in dem anderen haben. Berührende Ebenen an sich entsprechende Puncte gelegt entsprechen einander gleichfalls. Setzt man in beiden Ausdrücken zwischen den zwei Veränderlichen eine und dieselbe Relation fest, so bekommt man die Ausdrücke zweier in den Flächen \NFolio{MB1}{212}liegenden und sich entsprechenden Linien. Ist die eine derselben eine Gerade, so ist es auch die andere; etc. Je zwei sich entsprechende Theile des Raums, d. h. solche, die von sich entsprechenden Ebenen gebildet werden, oder auch sich entsprechende Theile der Flächen selbst zu Grenzen haben, stehen in dem Verhältnisse der Pyramiden \(ABCD\) und \(A'B'C'D'\) zu einander. Haben letztere gleichen Inhalt, so heissen die Flächen einander \Sp{gleich}.

\SecKey{1.2-s176}§. 176. Nimmt man bei einem hyperbolischen Hyperboloid den Mittelpunct und die Endpuncte drei zusammengehöriger Halbmesser zu den vier Fundamentalpuncten, so ist der Ausdruck dieser Fläche der in \Go{or-1.1-s134}{§. 134}, 2 gefundene:
\[(1-vw)A+\ldots\]
Da hierin keine unbestimmten Constanten vorkommen, so schliessen wir, dass nicht nur jede einem hyperbolischen Hyperboloid affine oder gleiche Fläche wiederum ein hyperbolisches Hyperboloid, sondern auch je zwei hyperbolische Hyperboloide einander affin sind und auf unendlich viele Weisen sich als solche betrachten lassen, weil das erste Paar sich entsprechender Halbmesser \(DA\) und \(D'A'\) nach Belieben genommen werden kann. --- Das Nämliche wird auch von den elliptischen Hyperboloiden und den Ellipsoiden gelten. Uebrigens ist bei jeder dieser drei Flächen die Pyramide, welche drei zusammengehörige Halbmesser zu anliegenden Kanten hat, von constanter Grösse, woraus zu schliessen, dass, wie auch das erste Paar sich entsprechender Puncte genommen werden mag, das constante Verhältniss zwischen sich entsprechenden Raumtheilen sich dadurch nicht ändert. Bei dem Ellipsoid erhellet dies auf ähnliche Weise, wie oben bei der Ellipse.

So wie aber die Parabel, so besitzen auch das elliptische und das hyperbolische Paraboloid die merkwürdige Eigenschaft, dass das constante Verhältniss zwischen sich entsprechenden Räumen nach Willkür bestimmt werden kann.

\Figs{\OneFig{MB1_212.40}{40}}
\SecKey{1.2-s177}§. 177. Seien, um dieses zuerst für das hyperbolische Paraboloid darzuthun, \(A\) und \(D\) (\Go{or-fig-MB1_212.40}{Fig. 40}) irgend zwei Puncte einer solchen \NFolio{MB1}{213}Fläche. Durch jeden derselben lassen sich zwei in der Fläche selbst enthaltene gerade Linien legen. Dabei wird die eine Linie des durch \(A\) gehenden Linienpaars von der einen und die andere von der anderen Linie des Linienpaars durch \(D\) geschnitten. Heissen diese zwei Durchschnitte \(B\) und \(C\), so ist
\[A+xB+yC+xyD\]
der Ausdruck der Fläche\Fn{Dass dieser in \Go{or-1.1-s112}{§. 112} erhaltene Ausdruck der eben angenommenen Lage der Fundamentalpuncte Genüge leiste, ist leicht zu erkennen. Dass aber, um den Ausdruck auf diese einfache Form zu bringen, nur jene Annahme der Fundamentalpuncte und keine anderen Bedingungen weiter erforderlich sind, lässt sich folgendergestalt übersehen. --- Für irgend eine nach einem gewissen Gesetz auf einer Fläche gezogene Linie besteht zwischen den Veränderlichen im Ausdrucke der Fläche eine gewisse Relation: \(f(v,w)=0\). Soll also z. B. die Fundamentallinie \(AB\) in der Fläche liegen, so müssen für \(f(v,w)=0\) die Coefficienten von \(C\) und \(D\) null werden, d. h. es müssen diese Coefficienten einen gemeinschaftlichen Factor haben. Hiernach ist der allgemeine Ausdruck einer Fläche, in welcher die vier Fundamentallinien \(AB\), \(AC\), \(BD\), \(CD\) zugleich enthalten sind: \[apqA+bprB+cqsC+drsD,\] wo \(p\), \(q\), \(r\), \(s\) beliebige Functionen von \(v\) und \(w\), und \(a\), \(b\), \(c\), \(d\) entweder gleichfalls solche Functionen, oder auch Constanten sind. Es wird aber dieser Ausdruck, wenn man ihn mit \(apq\) dividirt und hierauf \(\frac{br}{aq}=x\), \(\frac{cs}{ap}=y\), \(\frac{ad}{bc}=\delta\) setzt: \[A+xB+yC+\delta xyD.\] Soll nun diese Fläche die zweite Ordnung nicht übersteigen, so muss \(\delta\) constant sein. Alsdann ist die Fläche ein hyperbolisches Hyperboloid, und nur für \(\delta=1\) ein hyperbolisches Paraboloid.}. Auf gleiche Art seien \(A'\) und \(D'\) zwei beliebige Puncte eines anderen hyperbolischen Paraboloids, und \(B'\) und \(C'\) die Puncte, in denen die durch \(A'\) und \(D'\) gehenden, in der Fläche selbst begriffenen Geraden sich schneiden, also
\[A'+xB'+yC'+xyD'\]
der Ausdruck dieses zweiten Paraboloids. Setzt man nun \(A'\), \(B'\), \(C'\), \(D'\) den \(A\), \(B\), \(C\), \(D\) entsprechend, so sind dieser Ausdruck und der vorige die Ausdrücke zweier affinen Flächen. Das Verhältniss aber, in welchem je zwei sich entsprechende Raumtheile stehen, ist
\[=ABCD:A'B'C'D',\]
und kann jedes beliebige sein, weil nach der verschiedenen Annahme der Puncte \(A'\) und \(D'\) die Pyramide \(A'B'C'D'\) jede beliebige Grösse erreichen kann.

\SecKey{1.2-s178}\NFolio{MB1}{214}§. 178. \Sp{Folgerungen}. Man nehme in \(AB\) einen beliebigen Punct \(E\) und in \(A'B'\) einen Punct \(E'\), so dass
\[A'B':B'E'=AB:BE,\]
so sind \(E\) und \(E'\) sich entsprechende Puncte. Die durch \(E\) und \(E'\) in den Flächen selbst gezogenen Geraden \(EF\) und \(E'F'\) werden sich daher gleichfalls entsprechen, so wie auch die Puncte \(F\) und \(F'\), in denen diese Linien von \(CD\) und \(C'D'\) geschnitten werden, und es wird sich verhalten
\[C'D':D'F'=CD:DF.\]

Mit dem Verhältniss \(AB:BE\) muss daher das Verhältniss \(CD:DF\) und das Verhältniss der Pyramiden \(ABCD:BEDF\) gegeben sein, und aus je zweien der drei Pyramiden \(ABCD\), \(BEDF\), \(AECF\) muss sich die dritte finden lassen. Endlich wird jede dieser Pyramiden von der krummen Fläche selbst nach einem constanten Verhältnisse getheilt werden. --- Wir wollen nunmehr diese Relationen zu bestimmen suchen.

1) Sei \(E\equiv A+bB\), so ist der Ausdruck der Geraden \(EF\):
\[A+bB+yC+byD\]
(\Go{or-1.1-s112}{§. 112}), und daher \(F\), als der Durchschnitt dieser Geraden mit \(CD\), \(\equiv C+bD\), folglich:
\[AB:BE=CD:DF,\tag*{I)}\]
d. h.

\emph{Bei dem hyperbolischen Paraboloid werden alle Geraden des einen Systems von den Geraden des anderen Systems nach einerlei Verhältnissen geschnitten.}

2) Es verhalten sich die Pyramiden:
\[ABCD:BECD=AB:BE\]
(\Go{or-1.1-s20}{§. 20}, \emph{b}),
\[BECD:BEDF=CD:DF=AB:BE,\]
folglich:
\[ABCD:BEDF=AB^{2}:BE^{2}.\tag*{II)}\]

3) Auf gleiche Art verhält sich:
\[ABCD:AECF=AB^{2}:AE^{2},\]
woraus, wenn \(B\) zwischen \(A\) und \(E\) liegt, in Verbindung mit II) folgt:
\[ABCD^{\frac{1}{2}}+BEDF^{\frac{1}{2}}=AECF^{\frac{1}{2}},\tag*{III)}\]
d. i.

\emph{Wird auf der Fläche eines hyperbolischen Paraboloids ein geradliniges Viereck beschrieben, und dieses durch eine fünfte in der Fläche} \NFolio{MB1}{215}\emph{gezogene Gerade in zwei andere Vierecke zerlegt, so ist die Quadratwurzel aus der Pyramide, welche mit dem ersteren Vierecke einerlei Spitzen hat, gleich der Summe der Quadratwurzeln aus den zwei Pyramiden, welche mit den zwei letzteren Vierecken die Spitze\Sic{64} gemein haben.}

Man bemerke hierbei noch, dass eine solche Pyramide, wie \(ABCD\), eine einbeschriebene und umschriebene zugleich genannt werden kann; eine einbeschriebene, weil ihre vier Spitzen in der Fläche des Paraboloids liegen; eine umschriebene, weil ihre vier Seiten die Fläche berühren, die Seite \(CAB\) in der Spitze \(A\), \(ABD\) in \(B\), etc. (\Go{or-1.1-s111}{§. 111}).

4) Der Theil der paraboloidischen Fläche, welcher von den Seiten des Vierecks \(ABDC\) begrenzt wird, liegt innerhalb der Pyramide \(ABCD\) und theilt dieselbe in zwei Theile, von denen der eine von der Fläche \(ABDC\) und von den Dreiecken \(ABC\) und \(BCD\), d. i. von den die Fläche in \(A\) und \(D\) berührenden Ebenen; der andere von derselben viereckigen Fläche und von den Dreiecken \(ABD\) und \(ACD\), d. i. von den an \(B\) und \(C\) gelegten Berührungsebenen begrenzt wird. Werde daher der erstere Theil mit \([AD]\) und der letztere mit \([BC]\) bezeichnet. Diese beiden Theile müssen in einem constanten Verhältnisse, \(1:m\), zu einander stehen, so dass
\[[AD]:[BC]=1:m.\]

Man setze nun in dem Ausdrucke der Fläche
\[A+xB+yC+xyD\]
\(\frac{1}{z}\) statt \(y\), so verwandelt sich der Ausdruck in
\[C+xD+zA+xzB.\]

Das vorige constante Verhältniss wird daher auch stattfinden, wenn man \(C\) mit \(A\), und \(D\) mit \(B\) gegenseitig vertauscht. Hierdurch aber geht \([AD]\) in \([BC]\), und umgekehrt, über; folglich muss sich auch verhalten:
\[[BC]:[AD]=1:m\]
und daher
\[[AD]=[BC]=\frac{1}{2}ABCD\tag*{IV)}\]
sein, d. h.

\emph{Construirt man auf der Fläche eines hyperbolischen Paraboloids ein geradliniges Viereck, so wird die Pyramide, deren Spitzen die Spitzen des Vierecks sind, von der Fläche halbirt.}

5) Wenn, ähnlicherweise wie die Bezeichnungen \([AD]\) und \([BC]\) gebraucht wurden, \([BF]\) den Raum vorstellt, welcher die krumme \NFolio{MB1}{216}Fläche und die an \(B\) und \(F\) gelegten berührenden Ebenen zu Grenzen hat; etc., so giebt die eben erhaltene höchst einfache Cubatur, mit der Gleichung III) in Verbindung gesetzt, folgende Relation:
\[[AD]^{\frac{1}{2}}+[BF]^{\frac{1}{2}}=[AF]^{\frac{1}{2}},\tag*{V)}\]
wo die vier Puncte des Paraboloids, \(A\), \(B\), \(D\), \(F\), dergestalt liegen, dass die drei Geraden \(AB\), \(BD\), \(DF\) in der Fläche selbst enthalten sind, und \(A\) und \(F\) auf entgegengesetzten Seiten von \(BD\) sich befinden; --- die analoge Relation von \Go{or-1.2-s174}{§. 174}, I bei der Parabel.

6) Nach 2) ist \(BECD\), und eben so auch \(ABDF\), die mittlere Proportionalgrösse zwischen \(ABCD\) und \(BEDF\); folglich mit Zuziehung von IV):
\[ABDF=BECD=2[AD]^{\frac{1}{2}}[BF]^{\frac{1}{2}}=2[BC]^{\frac{1}{2}}[ED]^{\frac{1}{2}},\tag*{VI)}\]
analog mit \Go{or-1.2-s174}{§. 174}, II.

\SecKey{1.2-s179}§. 179. Es ist jetzt noch das elliptische Paraboloid in Untersuchung zu nehmen übrig, von welchem wir aber zuvor einen zu dieser Absicht passenden Ausdruck entwickeln müssen. --- Jede Fläche der zweiten Ordnung hat die bekannte Eigenschaft, dass sie von einer Ebene immer in einem Kegelschnitte, \(K\), geschnitten wird, und dass, wenn man an dieser Curve eine zweite Ebene die Fläche berührend fortbewegt, alle Lagen dieser bewegten Ebene durch einen gemeinschaftlichen Punct \(D\) gehen, welcher Punct daher als die Spitze eines die Fläche einhüllenden und sie in \(K\) berührenden Kegels erscheint. Seien nun \(A\), \(B\), \(C\) (\Go{or-fig-MB1_216.41}{Fig. 41}) irgend drei Puncte des Kegelschnitts, so ist sein Ausdruck
\[a(1-v)A+bvB-(1-v)vC,\tag{\(K\)}\]
auf welchen sich, wie wir in der Folge sehen werden, der in \Go{or-1.1-s64}{§. 64}, 1 für diesen Fall gefundene Ausdruck immer reduciren lässt. Werde ferner durch \(D\), \(C\) und irgend einen anderen Punct
\[pP=a(1-v)A+bvB-\ldots\]
der Curve \(K\) eine Ebene gelegt, so wird diese Ebene jenen Kegel in den Geraden \(DC\) und \(DP\), die Fläche selbst aber in einem Kegelschnitte schneiden, welcher in \(C\) und \(P\) von \(DC\) und \(DP\) berührt wird, und dessen Ausdruck daher von der Form
\[\varphi P+xD+x^{2}C\text{ oder }pP+wD+\psi w^{2}C\] \NFolio{MB1}{217}ist (\Go{or-1.1-s64}{§. 64}, 3), wo \(\varphi\) oder \(\psi=\frac{\varphi}{p}\) eine noch zu bestimmende Function von \(v\) bedeutet. Zugleich aber stellt dieser Ausdruck die Fläche selbst dar, wenn man nebst \(w\) noch \(v\) und somit auch den Punct \(P\) veränderlich nimmt. Substituirt man demnach für \(pP\) den obigen Werth, so kommt der Ausdruck der Fläche:
\[a(1-v)A+bvB+(v^{2}+cw^{2}-v)C+wD,\tag{\(F\)}\]
wo \(A\), \(B\), \(C\) Puncte der Fläche selbst sind, und \(D\) der Durchschnitt der drei in diesen Puncten an die Fläche berührend gelegten Ebenen ist. Hierbei ist noch \(c\) statt \(\psi\) geschrieben. Denn es lässt sich leicht zeigen, dass \(\psi\) eine von \(v\) unabhängige Constante sein muss. In der That, setzt man in \((F)\) den Coefficienten von \(C\) null, und eliminirt damit \(w\) aus dem Coefficienten von \(D\), so kommt:
\[a(1-v)A+bvB+\sqrt{\frac{v-v^{2}}{\psi}}D,\]
oder
\[aA+by^{2}B+\frac{1}{\sqrt{\psi}}.yD,\]
wo
\[y=\sqrt{\frac{v}{1-v}},\]
als der Durchschnitt der Fläche mit der Ebene \(ABD\). Dieser Schnitt muss aber ein Kegelschnitt sein, welcher von \(AD\) und \(BD\) in \(A\) und \(D\Sic{65}\) berührt wird; und hiermit stimmt sein Ausdruck nur dann überein, wenn \(\psi\) eine von \(y\), und folglich auch von \(v\) unabhängige Grösse ist.

\Figs{\OneFig{MB1_216.41}{41}}
Soll nun die Fläche ein elliptisches Paraboloid sein, so muss in \((F)\) die Summe der Coefficienten
\[\begin{gathered}=v^{2}-(1+a-b)v+cw^{2}+w+a\\ =[v-\frac{1}{2}(1+a-b)]^{2}+\frac{1}{4c}[2cw+1]^{2}-\frac{1}{4}(1+a-b)^{2}-\frac{1}{4c}+a\end{gathered}\]
die Summe zweier Quadrate ausmachen (\Go{or-1.1-s110}{§. 110}), also \(c\) positiv und
\[=\frac{1}{4a-(1+a-b)^{2}}\]
sein. Auch giebt die hieraus fliessende Bedingung,
\[4a>(1+a-b)^{2},\]
noch zu erkennen, dass der Kegelschnitt \(K\) dann eine Ellipse ist.~---

Man denke sich nun ein zweites elliptisches Paraboloid. Der Schnitt desselben mit einer beliebig gelegten Ebene, im Allgemeinen eine Ellipse, heisse \(K'\), und werde mit der vorigen Ellipse \(K\), als \NFolio{MB1}{218}einer affinen Curve, in Vergleichung gebracht. Zu dem Ende nehme man in \(K'\) einen beliebigen Punct \(A'\), den man dem Puncte \(A\) in \(K\) entsprechend setze; man bestimme ferner in \(K'\) einen anderen Punct \(B'\) so, dass die Ellipsenfläche \(K'\) von der Sehne \(A'B'\) in demselben Verhältniss, als die Ellipsenfläche \(K\) von der Sehne \(AB\) getheilt wird; so ist \(B'\) der dem \(B\) entsprechende Punct. Auf gleiche Art wird auch der Punct \(C'\) gefunden, welcher dem \(C\) entspricht, nur dass \(C'\) in dem grösseren oder kleineren der zwei durch die Sehne \(A'B'\) entstehenden Segmente genommen werden muss, nachdem das eine oder das andere bei \(C\) hinsichtlich der Sehne \(AB\) der Fall ist\Fn{Beigehends werde bemerkt, dass hiernach folgende Aufgabe zu lösen möglich sein muss: \emph{Die drei Segmente über den Seiten eines in eine Ellipse beschriebenen Dreiecks sind ihrem Inhalte nach gegeben. Hieraus den Inhalt der ganzen Ellipse zu finden.}}. Weil also \(A\), \(B\), \(C\) und \(A'\), \(B'\), \(C'\) in den affinen Curven \(K\) und \(K'\) sich entsprechende Puncte sind, so wird man aus dem Ausdrucke von \(K\) sogleich den von \(K'\) erhalten, wenn man nur die Fundamentalpuncte \(A\) mit \(A'\), etc. vertauscht, also:
\[a(1-v)A'+bvB'-(1-v)vC',\tag{\(K'\)}\]
wo \(a\) und \(b\) dieselben Werthe wie in \((K)\) haben.

Man lege endlich an das zweite Paraboloid in \(A'\), \(B'\), \(C'\) drei berührende Ebenen, welche sich in \(D'\) schneiden, so ist nach dem vorhin Erwiesenen:
\[a(1-v)A'+bvB'+(v^{2}+cw^{2}-v)C'+wD'\tag{\(F'\)}\]
der Ausdruck der Fläche, wo, wegen der Natur des elliptischen Paraboloids, \(c\) positiv sein und eben so wie in \((F)\) von \(a\) und \(b\) abhängen muss.

Setzt man also noch \(D'\) dem \(D\) entsprechend, so sind in dieser Beziehung die beiden Flächen einander affin. Da nun hierbei zwei sich entsprechende Raumtheile die durch die Ebenen der Ellipsen \(K\) und \(K'\) abgeschnittenen paraboloidischen Segmente sind, jedes dieser Segmente aber, wegen der durch Nichts bestimmten Lage der Ebenen, von jeder beliebigen Grösse sein kann, so lässt sich auch hier das constante Verhältniss je zwei sich entsprechender Raumtheile nach Willkür annehmen.

Eine unmittelbare Folge hiervon ist, dass das Segment über der Ellipsenfläche \(K\) zu dem vorhin gedachten Kegel, dessen Basis ebenfalls \(K\) und dessen Spitze \(D\) war, in einem constanten Verhältnisse steht. Ist das Paraboloid eine durch Umdrehung erzeugte Fläche, und die Ebene von \(K\) senkrecht auf der Umdrehungsaxe, so ist \(K\) \NFolio{MB1}{219}ein Kreis, und, wie man alsdann sehr leicht durch Integralrechnung findet, beträgt das Segment drei Viertel des Kegels. Dasselbe Verhältniss muss daher auch in jedem anderen Falle stattfinden; also überhaupt:

\emph{Das Segment eines elliptischen Paraboloids ist drei Vierteln des Kegels gleich, welcher mit dem Segmente einerlei Basis hat, und dessen Spitze der gemeinschaftliche Durchschnitt der Ebenen ist, welche das Paraboloid in der Peripherie des Segments berühren.}

\Sp{Anmerkung}. Die Elemente krummer Flächen theilen sich, mit Ausnahme der abwickelbaren, in zwei grosse Classen. Elemente der einen Classe haben mit einer daran gelegten Berührungsebene nur den Berührungspunct gemein; Elemente der anderen Classe werden von der Berührungsebene in zwei durch den Berührungspunct gehenden Linien geschnitten (\Go{or-1.1-s107}{§. 107}). Jedes Flächen-Element der ersteren Classe wird sich als das Element eines elliptischen, und jedes Flächen-Element der letzteren Classe als das Element eines hyperbolischen Paraboloids betrachten lassen. Die einfachen Eigenschaften, welche in diesem §. von dem elliptischen und in \Go{or-1.2-s178}{§. 178} von dem hyperbolischen Paraboloid bewiesen worden sind, werden daher auf unendlich kleine Theile auch jeder anderen krummen Fläche der einen und anderen Classe Anwendung leiden. Vergl. Anmerkung zu \Go{or-1.2-s174}{§. 174}.

\ShortRule
\Head{\HeadMark{1.2-h978}{Fünftes Capitel. Die Doppelschnittsverhältnisse}Fünftes Capitel.\NL Die Doppelschnittsverhältnisse.}
\SecKey{1.2-s180}§. 180. Ausser den bisher erörterten vier Verwandtschaften zwischen Figuren soll in diesem Abschnitte die Theorie noch einer fünften Verwandtschaft dargestellt werden. Zum besseren Verständniss derselben halte ich es aber für dienlich, in diesem und dem folgenden Capitel einige Lehren als Vorbereitung vorauszuschicken. Insbesondere wird bei der fünften Verwandtschaft eine eigene Art zusammengesetzter Verhältnisse eine wichtige Rolle spielen. Die Eigenschaften dieser Verhältnisse und der mit denselben anzustellende Algorithmus werden den Inhalt des gegenwärtigen Capitels ausmachen, das, wie ich noch bemerke, auch als eine für sich bestehende Abhandlung betrachtet werden kann, indem der in den \NFolio{MB1}{220}übrigen Theil dieser Schrift verwebte barycentrische Calcul hier ganz ausgeschlossen bleibt.

\SecKey{1.2-s181}§. 181. Unter dem Verhältnisse, nach welchem eine durch ihre Grenzpuncte \(A\) und \(B\) bestimmte gerade Linie \(AB\) in irgend einem dritten, innerhalb oder ausserhalb der Grenzpuncte liegenden Puncte \(C\) geschnitten wird, verstehe man das Verhältniss zwischen dem Theile \(AC\), welcher sich von dem im Ausdrucke der Linie zuerst gesetzten Puncte oder dem Anfangspuncte \(A\) bis zum Schneidepuncte \(C\) erstreckt, und dem Theile \(CB\) vom Schneidepuncte \(C\) bis zum anderen Grenzpuncte oder Endpuncte \(B\).

Dieses Verhältniss, \(AC:CB\), kann nach der verschiedenen Lage des Schneidepunctes gegen die beiden Grenzpuncte alle möglichen Werthe haben.

Liegt \(C\) zwischen \(A\) und \(B\), ist also
\[ACB\]
die Aufeinanderfolge der Puncte, so ist der Werth des Verhältnisses \(AC:CB\), den ich \(=c\) setzen will, positiv, und zwar desto kleiner oder grösser, je näher \(C\) dem \(A\) oder \(B\) liegt. Ist \(C\) der Mittelpunct von \(AB\), so wird \(c=1\).

Fällt \(C\) ausserhalb \(A\) und \(B\), so ist \(c\) negativ, und zwar, wenn \(C\) auf die Seite von \(A\) fällt, also bei der Folge
\[CAB,\]
absolut kleiner als 1, und desto kleiner, je näher \(C\) dem \(A\) liegt. --- Kommt \(C\) ausserhalb \(AB\) auf die Seite von \(B\) zu liegen, wird also
\[ABC\]
die Folge der Puncte, so wird \(c\) absolut grösser als 1, und desto grösser, je näher \(C\) dem \(B\) rückt.

In den speciellen Fällen endlich, wo \(C\) unendlich entfernt liegt, oder mit \(A\), oder mit \(B\) zusammenfällt, wird \(c=-1\), oder 0, oder \(\infty\).

\SecKey{1.2-s182}§. 182. Ein \Sp{Doppelschnittsverhältniss} (\emph{ratio bissectionalis}) \emph{ist das Verhältniss zwischen den zwei Verhältnissen, nach welchen eine gerade Linie, in Bezug auf zwei in ihr liegende Puncte, als Grenzpuncte, in zwei anderen Puncten geschnitten wird.}

Ist also, wie vorhin, \(A\) der Anfangspunct der Linie, \(B\) ihr Endpunct, und \(C\) der eine, \(D\) der andere Schneidepunct, so ist das Verhältniss zwischen den Verhältnissen \(AC:CB\) und \(AD:DB\), oder
\[\frac{AC}{CB}:\frac{AD}{DB}\] \NFolio{MB1}{221}das Doppelschnittsverhältniss, nach welchem \(AB\) in \(C\) und \(D\) geschnitten wird.

Man setze die Verhältnisse \(AC:CB=c\), \(AD:DB=d\), und das Doppelschnittsverhältniss \(c:d=\Delta\). Liegen nun \(C\) und \(D\) zugleich zwischen \(A\) und \(B\), so sind (voriger §.) \(c\) und \(d\) positiv, und \(c<d\) oder \(c>d\), nachdem \(C\) oder \(D\) der dem \(A\) nähere Punct ist; folglich \(\Delta\) positiv und im ersteren Falle, also bei der Folge \(ACDB\), kleiner als 1; im letzteren Falle, also bei der Folge \(ADCB\), grösser als 1.

Verfährt man auf ähnliche Weise auch bei den übrigen Lagen der Puncte \(C\) und \(D\) gegen \(A\) und \(B\), so ergiebt sich, dass \(\Delta\) überhaupt positiv ist, wenn \(C\) und \(D\) entweder zugleich innerhalb oder zugleich ausserhalb \(A\) und \(B\) liegen, also bei den acht Folgen:
\[\begin{gathered}ACDB,\quad CABD,\quad DCAB,\quad ABDC,\\ ADBC\Sic{66},\quad DABC,\quad CDAB,\quad ABCD,\end{gathered}\]
und zwar bei den vier ersteren kleiner als 1, bei den vier letzteren grösser als 1.

Dagegen ist \(\Delta\) negativ, wenn von den Puncten \(C\) und \(D\) der eine innerhalb und der andere ausserhalb \(A\) und \(B\) fällt, also bei den vier Lagen:
\[ACBD,\quad DACB,\quad ADBC,\quad CADB.\]

Fallen \(C\) und \(D\) zusammen, oder liegen beide unendlich entfernt, so ist \(\Delta=1\); fällt \(C\) mit \(A\), oder \(D\) mit \(B\) zusammen, so ist \(\Delta=0\); und wenn \(C\) mit \(B\) oder \(D\) mit \(A\) zusammenfällt, \(\Delta=\infty\).

Uebrigens begreift man leicht, dass, wenn von den vier Puncten irgend drei gegeben sind, mit dem Werthe des Doppelschnittsverhältnisses immer auch der vierte gefunden werden kann.

\SecKey{1.2-s183}§. 183. Der Kürze willen soll von jetzt an ein zwischen vier Puncten sich bildendes Doppelschnittsverhältniss dadurch ausgedrückt werden, dass man die Buchstaben für den Anfangspunct, für den Endpunct und für den ersten und zweiten Schneidepunct in der genannten Folge neben einander stellt, sie durch Commata unterscheidet und hierauf mit Haken einschliesst.

Statt
\[\frac{AC}{CB}:\frac{AD}{DB}\]
wird daher inskünftige
\[(A,B,C,D),\]
und eben so statt
\[\frac{BA}{AD}:\frac{BC}{CD},\] \NFolio{MB1}{222}wo \(B\) und \(D\) die Grenzpuncte, \(A\) und \(C\) die Schneidepuncte sind, \((B,\penalty300 D,\penalty300 A,\penalty300 C)\), etc. geschrieben werden.

Will man umgekehrt das Doppelschnittsverhältniss \((C,\penalty300 A,\penalty300 B,\penalty300 D)\) auf gewöhnliche Weise ausdrücken, so bilde man zuerst aus den zwei ersten Buchstaben, \(C\) und \(A\), die Form:
\[\frac{C\quad}{\quad A}:\frac{C\quad}{\quad A},\]
und ergänze hierauf das erste Glied durch den dritten Buchstaben \(B\), und das zweite durch den vierten \(D\); und man erhält:
\[\frac{CB}{BA}:\frac{CD}{DA}.\]

\SecKey{1.2-s184}§. 184. Da sich vier Buchstaben, \(A\), \(B\), \(C\), \(D\), auf 24erlei Weise unter einander versetzen lassen, so entsteht zunächst die Frage, ob und in welchem Zusammenhange die diesen 24 Permutationen entsprechenden Doppelschnittsverhältnisse unter einander stehen, vorausgesetzt, dass die gegenseitige Lage der vier Puncte \(A\), \(B\), \(C\), \(D\) unverändert bleibt.

Offenbar ist:
\[\frac{AC}{CB}:\frac{AD}{DB}=\frac{BD}{DA}:\frac{BC}{CA}=\frac{CA}{AD}:\frac{CB}{BD}=\frac{DB}{BC}:\frac{DA}{AC},\]
und daher:
\[(A,B,C,D)=(B,A,D,C)=(C,D,A,B)=(D,C,B,A).\tag*{I)}\]

Auf dieselbe Weise sind auch von den 20 übrigen Doppelschnittsverhältnissen je vier einander gleich, welche eben so, wie die vier ersteren, der Reihe nach \(A\), \(B\), \(C\), \(D\) zu ihren Anfangsbuchstaben haben. Es bleibt uns daher nur übrig, die Relationen zwischen den Doppelschnittsverhältnissen aufzusuchen, welche mit einem und demselben Buchstaben, z. B. mit \(A\), anfangen, und deren es 6 giebt.

Nun ist
\[\left(\frac{AC}{CB}:\frac{AD}{DB}\right)\left(\frac{AD}{DB}:\frac{AC}{CB}\right)=1,\]
also
\[(A,B,C,D)(A,B,D,C)=1,\tag*{II)}\]
und eben so
\[\begin{gathered}(A,C,D,B)(A,C,B,D)=1,\\ (A,D,B,C)(A,D,C,B)=1.\end{gathered}\]

Man hat ferner, \(AB=b\), \(AC=c\), \(AD=d\) gesetzt, die identische Gleichung:
\[b(d-c)+c(b-d)+d(c-b)=0,\] \NFolio{MB1}{223}und mithin, weil \(A\), \(B\), \(C\), \(D\) in einer Geraden liegen, und daher \(d-c=CD\), etc. ist:
\[AB.CD+AC.DB+AD.BC=0.\]
(Vergl. Note zu \Go{or-1.2-s166}{§. 166}.)

Man dividire diese Gleichung durch \(AD.CB\), so kommt:
\[\frac{AC.DB}{AD.CB}+\frac{AB.CD}{AD.CB}=1,\]
wofür man auch schreiben kann:
\[\left(\frac{AC}{CB}:\frac{AD}{DB}\right)+\left(\frac{AB}{BC}:\frac{AD}{DC}\right)=1,\]
d. i.
\[(A,B,C,D)+(A,C,B,D)=1,\tag*{III)}\]
und eben so
\[\begin{gathered}(A,C,D,B)+(A,D,C,B)=1,\\ (A,D,B,C)+(A,B,D,C)=1.\end{gathered}\]

Durch die Gleichungen II) und III) sind aber die Relationen zwischen je zweien der sechs mit \(A\) anfangenden Doppelschnittsverhältnisse bestimmt. Setzt man nämlich:
\[\EqKey{or-eq-1001-1}(A,B,C,D)=a,\tag*{1)}\]
so wird nach II):
\[(A,B,D,C)=\frac{1}{a},\tag*{2)}\]
und hieraus nach III):
\[(A,D,B,C)=\frac{a-1}{a},\tag*{3)}\]
und hieraus nach II):
\[(A,D,C,B)=\frac{a}{a-1},\tag*{4)}\]
und hieraus nach III):
\[(A,C,D,B)=\frac{1}{1-a},\tag*{5)}\]
und hieraus nach II):
\[(A,C,B,D)=1-a,\tag*{6)}\]
welches letztere auch aus \Go{or-eq-1001-1}{1)} nach III) folgt.

Mit Hinzufügung der durch I) bestimmten und den Werth nicht ändernden Versetzungen kann man nun auch jedes der übrigen nicht mit \(A\) anfangenden Doppelschnittsverhältnisse durch \(a\) ausdrücken und somit die Relation zwischen irgend zweien derselben angeben.

Um das Auffinden der Relation zwischen irgend zweien der 24 Doppelschnittsverhältnisse, welche sich aus 4 Puncten in einer Geraden bilden lassen, möglichst leicht zu machen, setze ich folgende \NFolio{MB1}{224}Tafel her, wo die vier Puncte durch die vier Ziffern 1, 2, 3, 4 bezeichnet, und die 24 Permutationen dieser vier Elemente, in arithmetischer Ordnung sich folgend, in Werthen der ersten,
\[(1,2,3,4)=\frac{a}{b},\]
ausgedrückt sind.
\[\begin{array}{ll}(1,2,3,4)=\frac{a}{b} & (3,1,2,4)=\frac{b}{b-a}\\[7pt] (1,2,4,3)=\frac{b}{a} & (3,1,4,2)=\frac{b-a}{b}\\[7pt] (1,3,2,4)=\frac{b-a}{b} & (3,2,1,4)=\frac{a}{a-b}\\[7pt] (1,3,4,2)=\frac{b}{b-a} & (3,2,4,1)=\frac{a-b}{a}\\[7pt] (1,4,2,3)=\frac{a-b}{a} & (3,4,1,2)=\frac{a}{b}\\[7pt] (1,4,3,2)=\frac{a}{a-b} & (3,4,2,1)=\frac{b}{a}\\[7pt] (2,1,3,4)=\frac{b}{a} & (4,1,2,3)=\frac{a}{a-b}\\[7pt] (2,1,4,3)=\frac{a}{b} & (4,1,3,2)=\frac{a-b}{a}\\[7pt] (2,3,1,4)=\frac{a-b}{a} & (4,2,1,3)=\frac{b}{b-a}\\[7pt] (2,3,4,1)=\frac{a}{a-b} & (4,2,3,1)=\frac{b-a}{b}\\[7pt] (2,4,1,3)=\frac{b-a}{b} & (4,3,1,2)=\frac{b}{a}\\[7pt] (2,4,3,1)=\frac{b}{b-a} & (4,3,2,1)=\frac{a}{b}.\end{array}\]

Soll nun z. B. aus dem Werthe von \((B,\penalty300 D,\penalty300 C,\penalty300 A)\) der Werth von \((A,\penalty300 D,\penalty300 B,\penalty300 C)\) gefunden werden, so sehe ich, dass der 1ste, 2te, 3te, 4te Buchstabe der letzteren Complexion der 4te, 2te, 1ste, 3te der ersteren ist, und dass daher,
\[(B,D,C,A)=(1,2,3,4)=\frac{a}{b}\]
oder \(a\) gesetzt,
\[(A,D,B,C)=(4,2,1,3)=\frac{b}{b-a}\text{ oder }\frac{1}{1-a}\]
wird.

\ShortRule
\NFolio{MB1}{225}\Head{\HeadMark{1.2-h1006}{Relationen zwischen Doppelschnittsverhältnissen bei einem Systeme von mehr als vier Puncten in einer geraden Linie}Relationen zwischen Doppelschnittsverhältnissen bei einem Systeme von mehr als vier Puncten in einer geraden Linie.}
\SecKey{1.2-s185}§. 185. \Sp{Lehrsatz}. Sind \(A\), \(B\), \(C\), \(D\), \(E\) fünf in einer Geraden liegende Puncte, so ist:
\[(A,B,C,D)(A,B,D,E)(A,B,E,C)=1.\tag*{I)}\]

\Sp{Beweis}. Man braucht nur diese Doppelschnittsverhältnisse in die gewöhnliche Schreibart zu übersetzen:
\[\left(\frac{AC}{CB}:\frac{AD}{DB}\right)\left(\frac{AD}{DB}:\frac{AE}{EB}\right)\left(\frac{AE}{EB}:\frac{AC}{CB}\right)=1,\]
um sich von der Richtigkeit der Formel zu überzeugen.

\Sp{Zusatz}. Weil
\[(A,B,E,C)(A,B,C,E)=1,\]
(\Go{or-1.2-s184}{§. 184}, II), so lässt sich statt I) auch schreiben:
\[(A,B,C,D)(A,B,D,E)=(A,B,C,E),\tag*{II)}\]
oder
\[(A,B,C,E):(A,B,C,D)=(A,B,D,E).\tag*{III)}\]

\SecKey{1.2-s186}§. 186. Die eben aufgestellten Formeln lehren, wie man aus zwei Doppelschnittsverhältnissen, welche drei Puncte gemein haben, und in welchen daher nur fünf verschiedene Puncte vorkommen, den einen jener gemeinschaftlichen Puncte eliminiren, d. h. das aus den vier übrigen Puncten bestehende Doppelschnittsverhältniss finden kann. Sind daher drei Doppelschnittsverhältnisse, von denen jedes mit dem anderen dieselben drei Puncte gemein hat, gegeben, so wird man aus ihnen zwei dieser Puncte eliminiren können.

In der That, seien die drei Doppelschnittsverhältnisse:
\[(A,B,C,D)=d,\quad (A,B,C,E)=e,\quad (A,B,C,F)=f,\]
welche die drei Puncte \(A\), \(B\), \(C\) gemeinschaftlich enthalten, und von denen \(C\) und \(B\) weggeschafft werden sollen. --- Zuerst kommt nach Elimination von \(C\):
\[(A,B,D,E)=\frac{e}{d},\quad (A,B,E,F)=\frac{f}{e},\]
zwei Doppelschnittsverhältnisse mit den gemeinschaftlichen Puncten \(A\), \(B\), \(E\). Um aus ihnen \(B\) eliminiren zu können, so hat man nach \Go{or-1.2-s184}{§. 184}:
\[(A,E,B,D)=\frac{e-d}{e},\quad (A,E,B,F)=\frac{e-f}{e},\] \NFolio{MB1}{226}und hieraus
\[(A,E,D,F)=\frac{e-f}{e-d}.\]

Sind endlich vier Doppelschnittsverhältnisse mit denselben drei gemeinschaftlichen Puncten \(A\), \(B\), \(C\) gegeben:
\[\begin{gathered}(A,B,C,D)=d,\quad (A,B,C,E)=e,\quad (A,B,C,F)=f,\\ (A,B,C,G)=g,\end{gathered}\]
so kann man daraus diese drei Puncte sämmtlich eliminiren, und somit das Doppelschnittsverhältniss zwischen den vier übrigen Puncten \(D\), \(E\), \(F\), \(G\) finden. Denn so wie aus den drei ersten Doppelschnittsverhältnissen:
\[(A,E,D,F)=\frac{e-f}{e-d}\]
folgt, eben so ergiebt sich durch Verbindung des ersten, zweiten und vierten:
\[(A,E,D,G)=\frac{e-g}{e-d},\]
und hieraus
\[(D,E,A,F)=\frac{e-f}{d-f},\quad (D,E,A,G)=\frac{e-g}{d-g},\]
mithin
\[(D,E,F,G)=\frac{e-g}{d-g}:\frac{e-f}{d-f}.\]

\SecKey{1.2-s187}§. 187. \Sp{Lehrsatz}. \emph{Wenn bei einem Systeme von \(n\) Puncten in einer geraden Linie, von den dadurch sich bildenden Doppelschnittsverhältnissen irgend \(n-3\) von einander unabhängige gegeben sind, so lassen sich daraus alle übrigen finden.}

\Sp{Beweis}. Heissen die \(n\) Puncte des Systems: \(A\), \(B\), \(C\), \(D\), \(\ldots\) Man setze die Doppelschnittsverhältnisse, in deren jedem die 3 Puncte \(A\), \(B\), \(C\) zugleich vorkommen, und deren Anzahl folglich \(=n-3\) ist:
\[(A,B,C,D)=d,\quad (A,B,C,E)=e,\quad (A,B,C,F)=f,\text{ etc.}\]
Nach dem Vorhergehenden kann man hieraus durch successive Elimination von \(A\), \(B\) und \(C\) alle übrigen zwischen den Puncten des Systems entstehenden Doppelschnittsverhältnisse, also auch die \(n-3\) gegebenen und das \((n-2)\)te gesuchte in Werthen der \(n-3\) Grössen \(d\), \(e\), \(f\), \(\ldots\) ausdrücken, und folglich, wenn man aus diesen \(n-2\) Gleichungen die Grössen \(d\), \(e\), \(f\), \(\ldots\) eliminirt, das \((n-2)\)te als Function der \(n-3\) gegebenen Doppelschnittsverhältnisse darstellen.

\ShortRule
\NFolio{MB1}{227}\Head{\HeadMark{1.2-h1016}{Doppelschnittsverhältnisse bei einem Systeme gerader Linien in einer Ebene}Doppelschnittsverhältnisse bei einem Systeme gerader Linien in einer Ebene.}
\SecKey{1.2-s188}§. 188. \Sp{Lehrsatz}. Wenn drei gerade Linien in einer Ebene, \(BP\), \(MC\), \(NQ\) (\Go{or-fig-MB1_227.42}{Fig. 42}) sich in einem und demselben Puncte \(E\) schneiden, und von ihnen zwei andere Gerade, deren Durchschnitt \(A\) ist, resp. in den Puncten \(B\), \(M\), \(N\) und \(P\), \(C\), \(Q\) getroffen werden, so ist:
\[(A,B,M,N)=(A,P,C,Q).\]

\Figs{\OneFig{MB1_227.42}{42}}
\Sp{Beweis}. Es verhält sich:
\[AM:BM=ACM:BCM=AME:BME,\]
mithin
\[=ACE:BCE,\]
weil
\[ACM+AME=ACE,\]
etc.; ferner
\[AC:PC=ACE:PCE,\]
folglich
\[\frac{AM}{BM}:\frac{AC}{PC}=\frac{PCE}{BCE}=\frac{PE}{BE},\]
und eben so
\[\frac{AN}{BN}:\frac{AQ}{PQ}=\frac{PE}{BE},\]
folglich
\[\frac{AM}{MB}:\frac{AN}{NB}=\frac{AC}{CP}:\frac{AQ}{QP},\]
d. i.
\[\EqKey{or-eq-1019-1}(A,B,M,N)=(A,P,C,Q).\tag*{1)}\]

\SecKey{1.2-s189}\NFolio{MB1}{228}§. 189. \Sp{Zusatz}. Man lege durch \(E\) noch eine vierte Gerade \(RS\), welche die \(AB\) und \(AC\) resp. in \(R\) und \(S\) schneide, so ist auf gleiche Art:
\[(A,B,M,R)=(A,P,C,S).\]

Da nun die Gleichheit zweier Doppelschnittsverhältnisse, wie aus \Go{or-1.2-s184}{§. 184} erhellet, sich nicht ändert, wenn man in beiden die vier Buchstaben auf einerlei Weise versetzt, so kann man auch schreiben:
\[\begin{gathered}(B,M,N,A)=(P,C,Q,A),\\ (B,M,A,R)=(P,C,A,S).\end{gathered}\]

Multiplicirt man diese zwei Gleichungen in einander, so kommt (\Go{or-1.2-s185}{§. 185}, II):
\[(B,M,N,R)=(P,C,Q,S),\tag*{2)}\]
welches folgenden noch allgemeineren Satz giebt:

\emph{Wenn man von zwei geraden Linien in einer Ebene die Puncte der einen den Puncten der anderen solchergestalt entsprechen lässt, dass die Geraden, welche je zwei sich entsprechende Puncte verbinden, sich in einem gemeinschaftlichen Puncte schneiden, so ist jedes Doppelschnittsverhältniss der einen Linie dem von den entsprechenden Puncten in der anderen Linie gebildeten Doppelschnittsverhältnisse gleich}; oder:

\emph{Von vier sich in einem Puncte schneidenden und in einer Ebene liegenden Geraden wird jede andere Gerade der Ebene nach einem und demselben Doppelschnittsverhältnisse geschnitten.}

\SecKey{1.2-s190}§. 190. Wenn in der bisher angewendeten Bezeichnungsart eines Doppelschnittsverhältnisses durch Nebeneinanderstellung der die vier Puncte ausdrückenden Buchstaben, statt zweier derselben die Ausdrücke von Linien gesetzt sind, so sollen unter diesen Linien die Puncte verstanden werden, in denen die Gerade durch die zwei anderen Puncte des Doppelschnittsverhältnisses von diesen Linien geschnitten wird.

So wird also der Ausdruck \((A,\penalty300 B,\penalty300 CE,\penalty300 DE)\) das Doppelschnittsverhältniss vorstellen, dessen vier Puncte die Puncte \(A\) und \(B\) und die Durchschnitte von \(AB\) mit \(CE\) und \(DE\) sind. Auf gleiche Art werden in dem Ausdrucke \((A,\penalty300 BE,\penalty300 C,\penalty300 DE)\) durch \(BE\) und \(DE\) die Puncte angedeutet, in denen die Gerade durch die zwei einzeln gesetzten Puncte \(A\) und \(C\) von den Geraden \(BE\) und \(DE\) geschnitten wird.

Vergleicht man damit die 42. Figur, wo \(D\) ein in der Geraden \(NQ\) willkürlich genommener Punct ist, so erhellet, dass ersterer Ausdruck einerlei mit \((A,\penalty300 B,\penalty300 M,\penalty300 N)\), und letzterer einerlei mit \((A,\penalty300 P,\penalty300 C,\penalty300 Q)\) ist, dass man folglich statt \Go{or-eq-1019-1}{1)} setzen kann:
\NFolio{MB1}{229}\[(A,B,CE,DE)=(A,BE,C,DE),\]
eine Formel, welche immer gelten muss, wie auch die fünf Puncte \(A\), \(\ldots\), \(E\) in der Ebene liegen mögen. Denn man sieht leicht, dass diese fünf Puncte in der Figur von einander ganz unabhängig sind.

Ueberhaupt leuchtet ein, dass, wenn \(A\), \(\ldots\), \(E\) beliebige fünf Puncte einer Ebene bezeichnen, alle sechs Doppelschnittsverhältnisse, welche entstehen, wenn man in der Form \((A,\penalty300 B,\penalty300 C,\penalty300 D)\) zu irgend zweien der darin enthaltenen vier Buchstaben den fünften \(E\) hinzufügt:
\[\begin{gathered}(A,B,CE,DE),\quad (A,BE,C,DE),\quad (A,BE,CE,D),\\ (AE,B,C,DE),\quad (AE,B,CE,D),\quad (AE,BE,C,D)\end{gathered}\]
einander gleich sein müssen. Denn es sind die Doppelschnittsverhältnisse, in denen der Reihe nach von den sechs Geraden \(AB\), \(AC\), \(AD\), \(BC\), \(BD\), \(CD\), jede derselben von den vier sich in \(E\) treffenden Geraden \(AE\), \(BE\), \(CE\), \(DE\) geschnitten wird.

\SecKey{1.2-s191}§. 191. Seien wiederum \(A\), \(B\), \(C\), \(D\), \(E\) fünf beliebige Puncte in einer Ebene, und heissen die Puncte, in welchen die Gerade \(AB\) von den Geraden \(DE\), \(EC\), \(CD\) geschnitten wird, resp. \(C'\), \(D'\), \(E'\): so sind \(A\), \(B\), \(C'\), \(D'\), \(E'\) fünf in einer Geraden liegende Puncte, und man hat nach \Go{or-1.2-s185}{§. 185}:
\[(A,B,C',D')(A,B,D',E')=(A,B,C',E'),\]
oder, mit Anwendung der im vorigen §. erörterten Bezeichnungsart:
\[(A,B,DE,CE)(A,B,CE,CD)=(A,B,DE,CD).\]

Von diesen drei Doppelschnittsverhältnissen ist in dem ersten \(E\), in dem zweiten \(C\) und in dem dritten \(D\) der hinzugefügte Buchstabe. Da nun vermöge des zuletzt Erwiesenen der Werth eines solchergestalt ausgedrückten Doppelschnittsverhältnisses bei jeder Ortsveränderung des hinzugefügten Buchstaben immer derselbe bleibt, so wird auch sein:
\[(AE,B,DE,C)(A,BC,E,CD)=(A,B,DE,CD),\]
eine Relation, die sich noch einfacher auf folgende Weise darstellen lässt.

Man verbinde die fünf Puncte \(A\), \(B\), \(C\), \(D\), \(E\) in der genannten Ordnung jeden mit dem nächstfolgenden und den letzten mit dem ersten durch gerade Linien, so erhält man ein System von fünf von einander unabhängigen Geraden in einer Ebene:
\[CD,\quad DE,\quad EA,\quad AB,\quad BC,\]
welche man mit
\[a,\quad b,\quad c,\quad d,\quad e\] \NFolio{MB1}{230}benenne. Alsdann sind die vier Puncte des Doppelschnittsverhältnisses \((AE,\penalty300 B,\penalty300 DE,\penalty300 C)\) diejenigen, in welchen die Gerade \(BC\) der Reihe nach von den Geraden \(AE\), \(AB\), \(DE\), \(CD\), d. i. \(e\) von \(c\), \(d\), \(b\), \(a\) geschnitten wird. Werde daher dieses Doppelschnittsverhältniss kurz durch
\[{}^{e}(c,d,b,a)\]
vorgestellt, so dass ausserhalb der Haken links oben die Linie \(e\) gesetzt wird, in welcher die das Doppelschnittsverhältniss bildenden vier Puncte enthalten sind, statt der vier Puncte selbst aber vier Linien \(c\), \(d\), \(b\), \(a\) stehen, welche die Linie \(e\) in diesen Puncten schneiden.

Auf die nämliche Art ist \((A,\penalty300 BC,\penalty300 E,\penalty300 CD)\) das Doppelschnittsverhältniss, nach welchem \(AE\) von \(AB\), \(BC\), \(DE\) und \(CD\), d. i. \(c\) von \(d\), \(e\), \(b\) und \(a\) geschnitten wird, und kann daher passend durch \({}^{c}(d,\penalty300 e,\penalty300 b,\penalty300 a)\) ausgedrückt werden, so wie endlich \((A,\penalty300 B,\penalty300 DE,\penalty300 CD)\) durch \({}^{d}(c,\penalty300 e,\penalty300 b,\penalty300 a)\).

Substituirt man nun diese Bezeichnungsarten in der obigen Gleichung, so kommt:
\[{}^{e}(c,d,b,a).{}^{c}(d,e,b,a)={}^{d}(c,e,b,a),\]
eine Formel, welche lehrt, wie man bei einem Systeme von fünf Geraden \((a,\penalty300 b,\penalty300 c,\penalty300 d,\penalty300 e)\) in einer Ebene aus den zwei Doppelschnittsverhältnissen, nach welchen beliebige zwei dieser Linien (\(e\) und \(c\)) von den jedesmal vier übrigen Linien (\(c\), \(d\), \(b\), \(a\) und \(d\), \(e\), \(b\), \(a\)) geschnitten werden, das Doppelschnittsverhältniss finden kann, nach welchem jede der anderen drei Linien (z. B. \(d\)) von den vier übrigen \((c,\penalty300 e,\penalty300 b,\penalty300 a)\) geschnitten wird.

Es bedarf keiner Erörterung, dass auch bei diesen Formen der Doppelschnittsverhältnisse die obige Lehre von der Versetzung der vier Elemente vollkommen anwendbar ist. Man kann daher auch schreiben (\Go{or-1.2-s184}{§. 184}, I):
\[{}^{e}(a,b,d,c).{}^{c}(a,b,e,d)={}^{d}(a,b,e,c);\]
und, wenn man statt dieser Doppelschnittsverhältnisse die reciproken setzt (ebenda II):
\[{}^{e}(a,b,c,d).{}^{c}(a,b,d,e)={}^{d}(a,b,c,e)\]
oder
\[{}^{c}(a,b,d,e).{}^{d}(a,b,c,e\Sic{67}).{}^{e}(a,b,c,d)=1,\]
Formeln, welche sich ihrem Aeusseren nach von den Formeln in \Go{or-1.2-s185}{§. 185} nur dadurch unterscheiden, dass, statt der dortigen grossen Buchstaben, hier die entsprechenden kleinen stehen, und der in jeder Complexion von den fünfen \(a\), \(b\), \(c\), \(d\), \(e\) jedesmal fehlende Buchstabe links oben beigefügt ist.

\NFolio{MB1}{231}Um den Satz, dass durch die Doppelschnittsverhältnisse in irgend zweien der fünf Geraden die Doppelschnittsverhältnisse in jeder der drei übrigen gefunden werden können, noch durch ein Beispiel zu erläutern, so seien gegeben:
\[{}^{a}(b,c,d,e)=p,\quad {}^{b}(a,c,d,e)=q,\]
und gesucht werde
\[{}^{e}(d,b,c,a)=x.\]

Nach dem Vorigen hat man:
\[{}^{a}(c,d,b,e).{}^{b}(c,d,e,a)={}^{e}(c,d,b,a).\]
Sodann ist (\Go{or-1.2-s184}{§. 184}):
\[\begin{gathered}{}^{a}(c,d,b,e)=\frac{p-1}{p},\quad {}^{b}(c,d,e,a)=\frac{q}{q-1},\\ {}^{e}(c,d,b,a)=\frac{1}{1-x};\end{gathered}\]
und daher:
\[\frac{p-1}{p}.\frac{q}{q-1}=\frac{1}{1-x},\]
folglich
\[x=\frac{p-q}{(p-1)q}.\]

\SecKey{1.2-s192}§. 192. \Sp{Lehrsatz}. \emph{Wenn bei einem Systeme \(n\) gerader Linien in einer Ebene von den Doppelschnittsverhältnissen, welche in diesen Linien von den gegenseitigen Durchschnitten derselben gebildet werden, irgend \(2n-8\) von einander unabhängige gegeben sind, so lassen sich daraus alle übrigen finden.}

\Sp{Beweis}. Heissen die \(n\) Linien des Systems: \(a\), \(b\), \(c\), \(d\), \(\ldots\), und seien anfänglich alle die Doppelschnittsverhältnisse bekannt, welche in \(a\) und \(b\) von dem gegenseitigen Durchschnitte dieser Linien und den Durchschnitten mit jeder der übrigen gebildet werden. Nach dem vorhergehenden §. lassen sich hieraus alle Doppelschnittsverhältnisse ableiten, welche in einer dritten Linie des Systems, z. B. in \(c\), zwischen den Durchschnitten dieser Linie mit \(a\) und \(b\) und einer vierten und einer fünften, also überhaupt mit zweien anderen, des Systems stattfinden; und hieraus nach \Go{or-1.2-s186}{§. 186} alle übrigen Doppelschnittsverhältnisse in \(c\), und auf gleiche Weise die Doppelschnittsverhältnisse in jeder der übrigen Linien.

Da nun bei einem Systeme von \(n\) Linien in jede derselben \(n-1\) Durchschnittspuncte fallen, und mithin nach \Go{or-1.2-s187}{§. 187} alle Doppelschnittsverhältnisse einer solchen Linie durch beliebige \((n-1)-3\) von einander unabhängige gegeben sind, so lassen sich alle in \NFolio{MB1}{232}unserem Systeme vorkommenden Doppelschnittsverhältnisse, also auch die \(2n-8\) gegebenen und ein \((2n-7)\)tes gesuchtes, als Functionen von \(n-4\) in \(a\), und \(n-4\) in \(b\) begriffenen, von einander unabhängigen Doppelschnittsverhältnissen ausdrücken; woraus sich dann, nach Elimination dieser letzteren \(2(n-4)\), die gesuchte Gleichung zwischen den ersteren \(2n-7\) ergiebt.

\Sp{Zusatz}. Mit diesem Beweise ist zugleich der dem \Go{or-1.2-s156}{§. 156} analoge Satz dargethan:

\emph{Bei einem Systeme gerader Linien in einer Ebene sind mit den Doppelschnittsverhältnissen zweier dieser Linien die Doppelschnittsverhältnisse aller übrigen Linien gegeben.}

\ShortRule
\Head{\HeadMark{1.2-h1043}{Doppelschnittsverhältnisse bei einem Systeme von Ebenen}Doppelschnittsverhältnisse bei einem Systeme von Ebenen.}
\SecKey{1.2-s193}§. 193. Man denke sich ein System von \(n\) Ebenen, welche \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) heissen. Jede dieser Ebenen, wie \(\alpha\), wird von den \(n-1\) übrigen Ebenen \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) in \(n-1\) Geraden \(\alpha\beta\), \(\alpha\gamma\), \(\alpha\delta\), \(\ldots\) geschnitten, wenn wir den Durchschnitt zweier Ebenen durch Zusammenstellung der für sie gewählten Buchstaben bezeichnen. Jede dieser Geraden aber, wie \(\alpha\beta\), enthält ein System von \(n-2\) Puncten, indem sie von den übrigen \(n-2\) Ebenen \(\gamma\), \(\delta\), \(\ldots\) in eben so viel Puncten geschnitten wird, die man ähnlicherweise durch \(\alpha\beta\gamma\), \(\alpha\beta\delta\), \(\ldots\) ausdrücken kann. Auch lassen sich diese \(n-2\) Puncte einer Geraden \(\alpha\beta\) noch ansehen als die Durchschnitte von \(\alpha\beta\) mit den übrigen \(n-2\) Geraden \(\beta\gamma\), \(\beta\delta\), \(\ldots\) der anderen \(\beta\) der zwei Ebenen, von welchen \(\alpha\beta\) der gemeinschaftliche Durchschnitt ist.

Je vier solcher \(n-2\), in einer Geraden liegenden, Puncte, in einer gewissen Folge genommen, bestimmen nun den Werth eines Doppelschnittsverhältnisses, weswegen \(n\) nicht kleiner als 6 sein darf, wenn von Doppelschnittsverhältnissen bei einem Systeme von Ebenen die Rede sein soll. Die gegenseitigen Beziehungen aber, die zwischen allen solchergestalt sich bildenden Doppelschnittsverhältnissen stattfinden, lassen sich ohne neue Hülfsmittel schon aus den, bei einem Systeme gerader Linien in einer Ebene gefundenen, Relationen herleiten, und wir können sogleich folgenden allgemeinen Satz darthun.

\SecKey{1.2-s194}§. 194. \Sp{Lehrsatz}. \emph{Wenn bei einem Systeme von \(n\) Ebenen von den Doppelschnittsverhältnissen, welche in den Durchschnitten je zweier Ebenen zwischen den Durchschnittspuncten derselben mit den übrigen Ebenen stattfinden, irgend \(3n-15\) von einander unabhängige gegeben sind, so lassen sich hieraus alle übrigen finden.}

\NFolio{MB1}{233}\Sp{Beweis}. Heissen die \(n\) Ebenen wiederum: \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) Man fasse zuerst die drei Ebenen \(\alpha\), \(\beta\), \(\gamma\) ins Auge. Ihre gegenseitigen Durchschnitte sind die drei Geraden \(\alpha\beta\), \(\alpha\gamma\), \(\beta\gamma\) mit dem gemeinschaftlichen Puncte \(\alpha\beta\gamma\). Nun lassen sich nach \Go{or-1.2-s192}{§. 192} aus den Doppelschnittsverhältnissen in \(\alpha\beta\) und \(\alpha\gamma\), als in zweien Linien der Ebene \(\alpha\), die Doppelschnittsverhältnisse in allen übrigen \(n-3\) Linien dieser Ebene, also auch die Doppelschnittsverhältnisse in \(\alpha\delta\) finden, und eben so aus den Doppelschnittsverhältnissen in \(\alpha\beta\) und \(\beta\gamma\) die Doppelschnittsverhältnisse in der, gleichfalls der Ebene \(\beta\) zugehörigen, Linie \(\beta\delta\) ableiten. Aus den Doppelschnittsverhältnissen in \(\alpha\delta\) und \(\beta\delta\), als in zweien Linien der Ebene \(\delta\), ergeben sich ferner die Doppelschnittsverhältnisse der Linie \(\delta\varepsilon\) in derselben Ebene; und auf die nämliche Art die Doppelschnittsverhältnisse jeder anderen Linie, welche in keiner der drei Ebenen \(\alpha\), \(\beta\), \(\gamma\) liegt. Jedes in dem Systeme vorkommende Doppelschnittsverhältniss muss sich folglich als eine Function der in den drei Linien \(\alpha\beta\), \(\alpha\gamma\), \(\beta\gamma\) begriffenen Doppelschnittsverhältnisse darstellen lassen. Offenbar aber sind die Doppelschnittsverhältnisse in jeder dieser drei Linien von denen in den jedesmal zwei anderen ganz unabhängig; es enthält ferner eine jede dieser Linien \(n-2\) Puncte und folglich (\Go{or-1.2-s187}{§. 187}) \(n-5\) von einander unabhängige Doppelschnittsverhältnisse, mithin alle drei Linien \(3n-15\) solcher Verhältnisse, wovon jedes andere Doppelschnittsverhältniss des Systems abhängig sein muss. Sind aber diese Beziehungen in Gleichungen gebracht, so werden, eben so wie in \Go{or-1.2-s187}{§. 187} und \Go{or-1.2-s192}{192}, auch aus irgend \(3n-15\) anderen von einander unabhängigen Doppelschnittsverhältnissen des Systems die übrigen gefunden werden können.

\Sp{Zusatz}. Weil jede Linie des Systems \(n-5\), und folglich irgend drei derselben, mögen sie sich, wie vorhin \(\alpha\beta\), \(\alpha\gamma\), \(\beta\gamma\) in einem Puncte, oder auch gar nicht schneiden, \(3n-15\) von einander unabhängige Doppelschnittsverhältnisse in sich fassen, so folgern wir noch analog mit \Go{or-1.2-s159}{§. 159}:

\emph{Bei einem Systeme von Ebenen können aus den Doppelschnittsverhältnissen irgend dreier, nicht in derselben Ebene enthaltener, Durchschnittslinien der Ebenen die Doppelschnittsverhältnisse aller übrigen Durchschnittslinien gefunden werden.}

\SecKey{1.2-s195}§. 195. Man sieht aus dem vorigen §., wie mittelst der für ein System gerader Linien in einer Ebene in \Go{or-1.2-s191}{§. 191} aufgestellten Formel alle, auch bei einem Systeme von Ebenen vorkommenden, Beziehungen zwischen Doppelschnittsverhältnissen ausfindig gemacht werden können. Es lässt sich aber zu dieser Absicht der gedachten \NFolio{MB1}{234}Formel eine noch schicklichere, die Uebersicht der Rechnung mehr erleichternde, Gestalt geben.

Seien \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), \(\zeta\) beliebige sechs Ebenen. Die Durchschnitte der Ebene \(\zeta\) mit den fünf übrigen werden, wie vorhin, durch \(\alpha\zeta\), \(\beta\zeta\), \(\gamma\zeta\), \(\delta\zeta\), \(\varepsilon\zeta\) bezeichnet. Da diese fünf Durchschnitte eben so viel in einer Ebene liegende Gerade sind, so ist (\Go{or-1.2-s191}{§. 191}), wenn man sie der Kürze willen resp. \(a\), \(b\), \(c\), \(d\), \(e\) nennt:
\[{}^{e}(a,b,c,d).{}^{c}(a,b,d,e)={}^{d}(a,b,c,e).\]

Nun begreift das erste dieser drei Doppelschnittsverhältnisse, \({}^{e}(a,\penalty300 b,\penalty300 c,\penalty300 d)\), die vier Puncte der Geraden \(e\) oder \(\varepsilon\zeta\), in welchen dieselbe von den vier Geraden \(a\), \(b\), \(c\), \(d\) oder \(\alpha\zeta\), \(\beta\zeta\), \(\gamma\zeta\), \(\delta\zeta\), und mithin auch von den vier, diese Geraden enthaltenden, Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) geschnitten wird. Es lässt sich hiernach jenes Doppelschnittsverhältniss dem Vorigen analog durch
\[{}^{\varepsilon\zeta}(\alpha,\beta,\gamma,\delta)\]
ausdrücken. Eben so besteht \({}^{c}(a,\penalty300 b,\penalty300 d,\penalty300 e)\) aus den vier Puncten, in welchen die Gerade \(\gamma\zeta\) von den Ebenen \(\alpha\), \(\beta\), \(\delta\), \(\varepsilon\) geschnitten wird, und werde daher ausgedrückt durch \({}^{\gamma\zeta}(\alpha,\penalty300 \beta,\penalty300 \delta,\penalty300 \varepsilon)\), so wie \({}^{d}(a,\penalty300 b,\penalty300 c,\penalty300 e)\) durch \({}^{\delta\zeta}(\alpha,\penalty300 \beta,\penalty300 \gamma,\penalty300 \varepsilon)\).

Substituiren wir diese Ausdrücke in der obigen Formel, so wird sie:
\[{}^{\varepsilon\zeta}(\alpha,\beta,\gamma,\delta).{}^{\gamma\zeta}(\alpha,\beta,\delta,\varepsilon)={}^{\delta\zeta}(\alpha,\beta,\gamma,\varepsilon),\]
eine Formel, die mit der in \Go{or-1.2-s191}{§. 191} ihrem Wesen nach ganz identisch ist, und rücksichtlich ihres Aeusseren sich nur dadurch von jener unterscheidet, dass dem jedesmal links oben stehenden Buchstaben ein neuer, \(\zeta\), beigefügt ist.

\SecKey{1.2-s196}§. 196. \Sp{Zusätze}. \emph{a}) So wie von vier in einer Ebene enthaltenen und sich in einem Puncte schneidenden Geraden jede andere Gerade der Ebene nach demselben Doppelschnittsverhältnisse geschnitten wurde (\Go{or-1.2-s189}{§. 189}), so gilt auch von vier Ebenen im Raume der Satz:

\emph{Vier Ebenen, welche sich in einer und derselben Geraden schneiden, theilen jede andere Gerade nach einem und demselben Doppelschnittsverhältnisse.}

Denn heissen die vier Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), und ihre gemeinschaftliche Durchschnittslinie \(e\). Werden ferner von diesen Ebenen zwei beliebig gezogene Gerade \(f\) und \(f'\), die eine \(f\) in \(A\), \(B\), \(C\), \(D\), die andere \(f'\) in \(A'\), \(B'\), \(C'\), \(D'\) resp. geschnitten. Dass nun dabei
\[(A,B,C,D)=(A',B',C',D'),\] \NFolio{MB1}{235}fliesst in dem Falle, wo \(f\) und \(f'\) in einer Ebene liegen, unmittelbar aus \Go{or-1.2-s189}{§. 189}, weil alsdann die vier Geraden \(AA'\), \(BB'\), \(CC'\), \(DD'\) sich in einem Puncte, dem Durchschnitte dieser Ebene mit der Geraden \(e\), schneiden.

Sind aber \(f\) und \(f'\) nicht in einer Ebene enthalten, so lege man durch jede derselben eine Ebene nach Belieben. Der Durchschnitt dieser zwei Ebenen, welcher \(f''\) heisse, werde von den Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) in den Puncten \(A''\), \(B''\), \(C''\), \(D''\) geschnitten, so ist vermöge des vorigen Falls, weil \(f''\) mit \(f\) in einer Ebene liegt:
\[(A'',B'',\ldots)=(A,B,\ldots),\]
und weil \(f''\) mit \(f'\) in einer Ebene ist:
\[(A'',B'',\ldots)=(A',B',\ldots);\]
also wiederum:
\[(A,B,\ldots)=(A',B',\ldots).\]

\emph{b}) Sind in dem Ausdrucke eines Doppelschnittsverhältnisses statt zweier der vier Puncte zwei Ebenen gesetzt, und versteht man unter diesen Ebenen die Puncte, in welchen die Ebenen von der Geraden, welche die zwei übrigen Puncte im Ausdrucke verbindet, geschnitten werden, so lässt sich mittelst des eben erwiesenen Satzes, ähnlicherweise, wie in \Go{or-1.2-s190}{§. 190}, darthun, dass, wenn \(A\), \(\ldots\), \(F\) beliebige sechs Puncte im Raume sind, und man in der Form \((A,\penalty300 B,\penalty300 C,\penalty300 D)\) zu zweien der darin enthaltenen vier Buchstaben das Buchstabenpaar \(EF\) hinzufügt, sämmtliche sechs auf diese Art entstehenden Doppelschnittsverhältnisse:
\[\begin{gathered}(A,B,CEF,DEF),\quad (A,BEF,C,DEF),\\ (A,BEF,CEF,D),\end{gathered}\]
etc. gleiche Werthe haben. --- Denn es sind die Doppelschnittsverhältnisse, in denen der Reihe nach die sechs Geraden \(AB\), \(AC\), \(AD\), \(\ldots\) von den vier Ebenen \(AEF\), \(BEF\), \(CEF\), \(DEF\), welche sich gemeinschaftlich in \(EF\) schneiden, getheilt werden.

\SecKey{1.2-s197}§. 197. Es soll nun noch die Anwendung der in \Go{or-1.2-s195}{§. 195} gegebenen Formel auf die Lösung der Aufgaben, welche zufolge des Lehrsatzes \Go{or-1.2-s194}{§. 194} gebildet werden können, in einem einfachen Beispiele gezeigt werden.

\Sp{Aufgabe}. Bei sechs Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), \(\zeta\) wird der Durchschnitt je zweier von den vier übrigen in vier Puncten geschnitten, und somit in dem Durchschnitte je zweier Ebenen ein Doppelschnittsverhältniss gebildet. Seien nun die Doppelschnittsverhältnisse in den Durchschnitten \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\):
\[{}^{\beta\gamma}(\alpha,\delta,\varepsilon,\zeta)=p,\quad {}^{\alpha\gamma}(\beta,\delta,\varepsilon,\zeta)=q,\quad {}^{\alpha\beta}(\gamma,\delta,\varepsilon,\zeta)=r\] \NFolio{MB1}{236}gegeben; das Doppelschnittsverhältniss in dem Durchschnitte \(\varepsilon\zeta\),
\[{}^{\varepsilon\zeta}(\alpha,\beta,\gamma,\delta)=x\]
zu finden.

\Sp{Auflösung}. Jede der sechs Ebenen enthält fünf Durchschnitte, also ein System von fünf Geraden, wobei man nach \Go{or-1.2-s191}{§. 191} aus den Doppelschnittsverhältnissen zweier derselben das Doppelschnittsverhältniss jeder der drei übrigen finden kann.

Man suche daher in der Ebene \(\gamma\) aus den gegebenen Doppelschnittsverhältnissen der Geraden \(\alpha\gamma\) und \(\beta\gamma\), das der Geraden \(\gamma\varepsilon\); und eben so in der Ebene \(\beta\) aus den Doppelschnittsverhältnissen der \(\alpha\beta\) und \(\beta\gamma\), das der \(\beta\varepsilon\). Hiermit kennt man zwei Doppelschnittsverhältnisse in der Ebene \(\varepsilon\), die der Geraden \(\gamma\varepsilon\) und \(\beta\varepsilon\), woraus man auf gleiche Weise das gesuchte Doppelschnittsverhältniss der in derselben Ebene liegenden Geraden \(\varepsilon\zeta\) finden kann.

Die Ausführung selbst ist folgende. Man hat nach \Go{or-1.2-s195}{§. 195}:
\[\EqKey{or-eq-1063-1}{}^{\beta\gamma}(\delta,\zeta,\alpha,\varepsilon).{}^{\alpha\gamma}(\delta,\zeta,\varepsilon,\beta)={}^{\gamma\varepsilon}(\delta,\zeta,\alpha,\beta),\tag*{1)}\]
\[\EqKey{or-eq-1063-2}{}^{\beta\gamma}(\delta,\zeta,\alpha,\varepsilon).{}^{\alpha\beta}(\delta,\zeta,\varepsilon,\gamma)={}^{\beta\varepsilon}(\delta,\zeta,\alpha,\gamma),\tag*{2)}\]
\[\EqKey{or-eq-1063-3}{}^{\gamma\varepsilon}(\alpha,\delta,\beta,\zeta).{}^{\beta\varepsilon}(\alpha,\delta,\zeta,\gamma)={}^{\varepsilon\zeta}(\alpha,\delta,\beta,\gamma).\tag*{3)}\]
Setzt man daher noch
\[{}^{\gamma\varepsilon}(\delta,\zeta,\alpha,\beta)=m,\quad {}^{\beta\varepsilon}(\delta,\zeta,\alpha,\gamma)=n,\]
so erhält man nach \Go{or-1.2-s184}{§. 184}:
\[\begin{aligned}{}^{\beta\gamma}(\delta,\zeta,\alpha,\varepsilon)&=1-p,\quad &{}^{\gamma\varepsilon}(\alpha,\delta,\beta,\zeta)&=1-m,\\ {}^{\alpha\gamma}(\delta,\zeta,\varepsilon,\beta)&=\frac{1}{1-q},\quad &{}^{\beta\varepsilon}(\alpha,\delta,\zeta,\gamma)&=\frac{1}{1-n},\\ {}^{\alpha\beta}(\delta,\zeta,\varepsilon,\gamma)&=\frac{1}{1-r},\quad &{}^{\varepsilon\zeta}(\alpha,\delta,\beta,\gamma)&=1-\frac{1}{x}.\end{aligned}\]
Hierdurch werden die Gleichungen \Go{or-eq-1063-1}{1)}, \Go{or-eq-1063-2}{2)}, \Go{or-eq-1063-3}{3)}:
\[\frac{1-p}{1-q}=m,\quad \frac{1-p}{1-r}=n,\quad \frac{1-m}{1-n}=1-\frac{1}{x},\]
und hieraus folgt nach Elimination von \(m\) und \(n\):
\[x=\frac{1-q}{1-p}.\frac{p-r}{q-r}.\]

\ShortRule
\NFolio{MB1}{237}\Head{\HeadMark{1.2-h1065}{Sechstes Capitel. Die geometrischen Netze. I. Das Netz in einer Ebene}Sechstes Capitel.\NL Die geometrischen Netze.\NL I. Das Netz in einer Ebene.}
\SecKey{1.2-s198}§. 198. Seien \(A\), \(B\), \(C\), \(D\) (\Go{or-fig-MB1_237.43}{Fig. 43}) vier beliebige Puncte in einer Ebene, von denen jedoch keine drei in einer Geraden liegen. \(A\), \(B\), \(C\) zu den drei Fundamentalpuncten der Ebene genommen, sei
\[D\equiv aA+bB+cC,\]
oder symmetrischer, wenn man
\[a+b+c=-d\]
setzt (\Go{or-1.1-s24}{§. 24}, \emph{c}):
\[aA+bB+cC+dD=0.\tag*{I)}\]

\Figs{\OneFig{MB1_237.43}{43}}
Man verbinde die vier Puncte zu zweien durch Gerade, und nenne \(A'\) den Durchschnitt der Geraden \(BC\) und \(AD\), \(B'\) den Durchschnitt der \(CA\) und \(BD\), \(C'\) den Durchschnitt der \(AB\) und \(CD\), oder, --- wie wir dies der Kürze willen inskünftige schreiben wollen, --- sei
\[BC\cdot AD\equiv A',\quad CA\cdot BD\equiv B',\quad AB\cdot CD\equiv C'.\]

\NFolio{MB1}{238}Alsdann ist (\Go{or-1.1-s24}{§. 24}, \emph{d}):
\[\left\{\begin{aligned} bB+cC&=-aA-dD=a'A',\\ cC+aA&=-bB-dD=b'B',\\ aA+bB&=-cC-dD=c'C', \end{aligned}\right.\tag*{II)}\]
wo
\[a'=b+c,\quad b'=c+a,\quad c'=a+b.\]

Man ziehe noch die Geraden \(B'C'\), \(C'A'\), \(A'B'\), und setze:
\[B'C'\cdot AD\equiv A'',\quad C'A'\cdot BD\equiv B'',\quad A'B'\cdot CD\equiv C''.\]
Die Ausdrücke für diese neuen Durchschnittspuncte ergeben sich durch paarweise Addition der Gleichungen II), und mit der Berücksichtigung, dass
\[aA+bB+cC=-dD.\]
Es wird nämlich:
\[\left\{\begin{aligned} 2aA+bB+cC&=aA-dD=b'B'+c'C'=(a-d)A''\\ aA+2bB+cC&=bB-dD=c'C'+a'A'=(b-d)B''\\ aA+bB+2cC&=cC-dD=a'A'+b'B'=(c-d)C''. \end{aligned}\right.\tag*{III)}\]

Sei endlich
\[BC\cdot B'C'\equiv F,\quad CA\cdot C'A'\equiv G,\quad AB\cdot A'B'\equiv H,\]
so kommt, wenn man die Gleichungen II) paarweise von einander subtrahirt:
\[\left\{\begin{aligned} bB-cC&=c'C'-b'B'=(b-c)F,\\ cC-aA&=a'A'-c'C'=(c-a)G,\\ aA-bB&=b'B'-a'A'=(a-b)H. \end{aligned}\right.\tag*{IV)}\]

Wir ziehen hieraus nachstehende merkwürdige Eigenschaften unserer Construction.

1) Vermöge II) verhält sich:
\[\begin{aligned} BA':A'C&=c:b,\\ CB':B'A&=a:c,\\ AC':C'B&=b:a, \end{aligned}\]
folglich:
\[\frac{BA'}{A'C}\cdot\frac{CB'}{B'A}\cdot\frac{AC'}{C'B}=1,\]
d. h.:

\emph{Verbindet man die drei Spitzen eines Dreiecks mit einem vierten in der Ebene des Dreiecks liegenden Puncte durch gerade Linien, so ist das Product aus den drei Verhältnissen, nach welchen die Seiten des Dreiecks von diesen Linien geschnitten werden, der positiven Einheit gleich.}

\NFolio{MB1}{239}2) Aus der ersten Gleichung in II) folgt:
\[cC-a'A'\equiv B,\quad a'A'+aA\equiv D,\]
und daher
\[\begin{aligned} CB:BA'&=-a':c,\\ A'D:DA&=a:a'. \end{aligned}\]
Es war aber auch
\[AB':B'C=c:a;\]
mithin
\[\frac{CB}{BA'}\cdot\frac{A'D}{DA}\cdot\frac{AB'}{B'C}=-1,\]
eine Relation, welche folgendergestalt ausgesprochen sich leicht behalten lässt:

\emph{Das Product aus den drei Verhältnissen, nach welchen die drei Seiten eines Dreiecks (\(ACA'\)) von einer vierten Geraden (\(BDB'\)) geschnitten werden (\(CA'\) in \(B\), \(A'A\) in \(D\), \(AC\) in \(B'\)) ist der negativen Einheit gleich.}

3) Nach II) ist:
\[A'\equiv aA+dD,\]
und nach III):
\[A''\equiv aA-dD;\]
folglich
\[\frac{AA'}{A'D}:\frac{AA''}{A''D}=\frac{d}{a}:\frac{-d}{a}=-1,\]
oder
\[(A,D,A',A'')=-1.\]

Auf dieselbe Weise finden sich auch die Doppelschnittsverhältnisse
\[\begin{array}{lll} &(B,D,B',B''),&(C,D,C',C''),\\ (B,C,A',F),&(C,A,B',G),&(A,B,C',H),\\ (B',C',A'',F),&(C',A',B'',G),&(A',B',C'',H) \end{array}\]
der negativen Einheit gleich; also:

\emph{Verbindet man vier beliebige Puncte in einer Ebene zu zweien durch gerade Linien, und die drei somit entstehenden Durchschnitte von Neuem durch Gerade, so erhält man ein System von neun Linien, und in jeder derselben vier Durchschnitte. Das Doppelschnittsverhältniss aber, nach welchem bei je vier solchen Puncten der Theil der Linie zwischen einem der beiden äusseren und dem nicht zunächst liegenden inneren Puncte, in den beiden anderen geschnitten wird, ist der negativen Einheit gleich.}

Diese Gleichheit der Doppelschnittsverhältnisse kann auch schon aus \Go{or-1.2-s188}{§. 188} leicht dargethan werden. Weil nämlich \(AC\), \(DB\), \(A''F\) \NFolio{MB1}{240}sich in einem Puncte, \(B'\), schneiden, so ist
\[(A,D,A',A'')=(C,B,A',F),\]
und eben so, weil \(AB\), \(DC\), \(A''F\) sich in einem Puncte, \(C'\), schneiden:
\[(A,D,A',A'')=(B,C,A',F),\]
folglich
\[(B,C,A',F)=(C,B,A',F).\]

Nun ist nach \Go{or-1.2-s184}{§. 184} von diesen zwei einander gleichen Doppelschnittsverhältnissen das eine auch dem Reciproken des anderen gleich, und mithin jedes derselben \(=\pm 1\). Da aber ein Doppelschnittsverhältniss nicht \(=+1\) sein kann, ohne dass zwei seiner vier Puncte zusammenfallen, oder unendlich entfernt liegen (\Go{or-1.2-s182}{§. 182}), so gilt nur die negative Einheit, und folglich ist
\[(A,D,A',A'')=(B,C,A',F)=-1.\]

Sodann ist
\[(B,C,A',F)=(C',B',A'',F),\]
weil \(BC'\), \(CB'\), \(A'A''\) in \(A\) zusammentreffen. Eben so wird ferner bewiesen, dass
\[(B,D,B',B'')=(C,A,B',G)=(A',C',B'',G)=-1,\]
u. s. w.

Man bemerke hierbei, dass ein der negativen Einheit gleiches Doppelschnittsverhältniss ganz mit der sogenannten harmonischen Theilung übereinkommt. --- Drei Grössen stehen in einer stetigen harmonischen Proportion, wenn ihre Reciproken eine stetige arithmetische Proportion ausmachen, oder was dasselbe ist, wenn die Differenz der ersten und zweiten Grösse sich verhält zur Differenz der zweiten und dritten, wie die erste zur dritten. Sind demnach \(A\), \(B\), \(C\), \(D\) vier Puncte einer Geraden, so bilden die drei Abschnitte \(AB\), \(AC\), \(AD\) eine harmonische Proportion, wenn
\[AC-AB:AD-AC=AB:AD,\]
d. i.
\[BC:CD=AB:AD.\]
Man sagt daher, eine Linie \(AD\) werde harmonisch getheilt, wenn sie in drei Theile \(AB\), \(BC\), \(CD\) zerlegt wird, so dass sich der mittlere Theil zu dem einen der beiden äusseren verhält, wie der andere äussere zu der ganzen Linie. Es folgt aber aus dieser Proportion:
\[\frac{BC}{CD}:\frac{BA}{AD}=-1,\]
d. i.
\[(B,D,C,A)=-1.\]

\Sp{Carnot} sagt dafür in seiner \emph{Géométrie de position}, die Linie \(BD\) werde in \(C\) und \(A\) in proportionale Segmente getheilt.

Uebrigens erhellet aus \Go{or-1.2-s184}{§. 184}, dass, wenn
\[(B,D,C,A)=-1,\]
auch
\[\begin{aligned} (B,D,A,C)&=(D,B,A,C)=(D,B,C,A)=(C,A,B,D)\\ &=(C,A,D,B)=(A,C,B,D)=(A,C,D,B)=-1 \end{aligned}\]
ist.

\NFolio{MB1}{241}4) Durch Addition der drei Gleichungen IV) erhält man:
\[(b-c)F+(c-a)G+(a-b)H=0;\]
mithin liegen \(F\), \(G\) und \(H\) in einer geraden Linie; also:

\emph{Beschreibt man in ein Dreieck (\(ABC\)) ein zweites (\(A'B'C'\)), so dass die drei Geraden, welche die gegenüberliegenden Spitzen verbinden, sich in Einem Puncte (\(D\)) schneiden: so sind die drei Puncte (\(F\), \(G\), \(H\)), in denen sich die gegenüberliegenden Seiten schneiden, in Einer Geraden enthalten.}

5) Zieht man die Gleichungen III) paarweise von einander ab, so kommt mit Berücksichtigung der Gleichungen IV):
\[\begin{aligned} (b-d)B''-(c-d)C''&=(b-c)F,\\ (c-d)C''-(a-d)A''&=(c-a)G,\\ (a-d)A''-(b-d)B''&=(a-b)H. \end{aligned}\]

Mithin liegen auch \(B''\) und \(C''\) mit \(F\), \(C''\) und \(A''\) mit \(G\), \(A''\) und \(B''\) mit \(H\) in gerader Linie, welches folgenden Satz giebt:

\emph{Wird in ein Dreieck \(ABC\) ein zweites \(A'B'C'\), und in dieses ein drittes \(A''B''C''\) einbeschrieben, dergestalt, dass die gleichnamigen Spitzen mit einem vierten Puncte \(D\) immer in einer Geraden liegen, also \(A\), \(A'\), \(A''\) mit \(D\); \(B\), \(B'\), \(B''\) mit \(D\); \(C\), \(C'\), \(C''\) mit \(D\): so schneiden sich hinwiederum die gleichnamigen Seiten dieser drei Dreiecke in einem Puncte, nämlich \(BC\), \(B'C'\), \(B''C''\) in \(F\); \(CA\), \(C'A'\), \(C''A''\) in \(G\); \(AB\), \(A'B'\), \(A''B''\) in \(H\); auch liegen diese drei Puncte \(F\), \(G\), \(H\) in einer Geraden.}

\SecKey{1.2-s199}§. 199. \Sp{Zusätze}. \emph{a}) Die in 2) erhaltene Relation, worauf übrigens schon die in \Go{or-1.2-s157}{§. 157}, 1 gefundenen und die zum Beweise des Satzes \Go{or-1.2-s188}{§. 188} angewendeten Formeln hinauskommen, lässt sich noch symmetrischer aus den allgemeinen Ausdrücken in \Go{or-1.1-s39}{§. 39} für die Durchschnitte einer Geraden mit den Seiten des Fundamentaldreiecks \(ABC\) ableiten. Denn heissen diese Durchschnitte \(I\), \(K\), \(L\), so ist nach \Go{or-1.1-s39}{§. 39}:
\[I\equiv\gamma B-\beta C,\quad K\equiv\alpha C-\gamma A,\quad L\equiv\beta A-\alpha B,\]
und daher, wie vorhin:
\[\EqKey{or-eq-1091-1}\frac{BI}{IC}\cdot\frac{CK}{KA}\cdot\frac{AL}{LB}=\left(-\frac{\beta}{\gamma}\right)\left(-\frac{\gamma}{\alpha}\right)\left(-\frac{\alpha}{\beta}\right)=-1.\tag*{1)}\]

\emph{b}) Werden die Seiten des Dreiecks \(ABC\) von einer zweiten Geraden in \(M\), \(N\), \(O\) geschnitten, so hat man auf gleiche Weise:
\[\EqKey{or-eq-1092-2}\frac{BM}{MC}\cdot\frac{CN}{NA}\cdot\frac{AO}{OB}=-1.\tag*{2)}\]

\NFolio{MB1}{242}Dividirt man nun \Go{or-eq-1092-2}{2)} in \Go{or-eq-1091-1}{1)}, so kommt:
\[(B,C,I,M)(C,A,K,N)(A,B,L,O)=1,\]
oder, wenn man die Geraden \(IKL\) und \(MNO\) mit \(a\) und \(b\) bezeichnet (\Go{or-1.2-s190}{§. 190}):
\[(B,C,a,b)(C,A,a,b)(A,B,a,b)=1,\tag*{3)}\]
und, wenn man die Dreiecksseiten \(BC\), \(CA\), \(AB\) resp. \(c\), \(d\), \(e\) nennt (\Go{or-1.2-s191}{§. 191}):
\[{}^{c}(e,d,a,b).{}^{d}(c,e,a,b).{}^{e}(d,c,a,b)=1,\]
eine Formel, die, wie man gleich erkennt, mit der in \Go{or-1.2-s191}{§. 191} auf weniger einfachem Wege erhaltenen ganz identisch ist. Sie drückt, vermöge der Form 3), folgenden Satz aus:

\emph{Das Product aus den drei Doppelschnittsverhältnissen, nach welchen die Seiten eines Dreiecks (\(ABC\)) von zwei anderen Geraden (\(a\), \(b\)) geschnitten werden, ist der positiven Einheit gleich.}

c) Diese Eigenschaft und die obige in 2), gelten aber nicht bloss für das Dreieck, sondern können auf jedes beliebige Vieleck ausgedehnt werden. Hat man nämlich in einer Ebene ein Vieleck und eine Gerade, so zerlege man ersteres durch Diagonalen aus einem Puncte in Dreiecke, bemerke hierauf die Puncte, in denen die Seiten dieser Dreiecke (oder ihre Verlängerungen) von jener Geraden geschnitten werden, und bilde für jedes Dreieck eine Gleichung, wie \Go{or-eq-1091-1}{1)}. Multiplicirt man nun diese Gleichungen in einander, so heben sich die Verhältnisse, nach denen die Diagonalen geschnitten werden, gegenseitig auf, und man bekommt den Satz:

\emph{Das Product aus den Verhältnissen, nach welchen alle Seiten eines ebenen Vielecks von einer Geraden geschnitten werden, ist der Einheit gleich, und zwar der positiven oder negativen, nachdem die Seitenzahl des Vielecks gerade oder ungerade ist.}

Bildet man dieselbe Gleichung für eine zweite das Vieleck schneidende Gerade und dividirt diese Gleichung in die vorige, so erhält man als Resultat:

\emph{Das Product aus den Doppelschnittsverhältnissen, nach denen alle Seiten eines ebenen Vielecks von zwei Geraden geschnitten werden, ist der positiven Einheit gleich.}

\emph{Ist endlich das Vieleck nicht in einer Ebene enthalten, so gelten dieselben zwei Sätze, wenn man die Seiten des Vielecks mit einer oder zwei Ebenen, statt Geraden, geschnitten werden lässt.}

Der Beweis hierfür ist dem obigen ganz ähnlich. Ich brauche übrigens wohl kaum hinzuzusetzen, dass bei allen diesen Verhältnissen jede Spitze des Vielecks nicht als gemeinschaftlicher Anfangs- \NFolio{MB1}{243}oder Endpunct der zwei darin zusammenstossenden Seiten, sondern immer als Anfangspunct der einen und Endpunct der anderen Seite genommen werden muss (\Go{or-1.2-s181}{§. 181}).

\SecKey{1.2-s200}§. 200. Die Construction der in \Go{or-1.2-s198}{§. 198} betrachteten Figur bestand darin, dass wir vier in einer Ebene liegende Puncte \(A\), \(B\), \(C\), \(D\) durch Gerade verbanden, und die somit sich ergebenden drei Durchschnittspuncte \(A'\), \(B'\), \(C'\) abermals durch Gerade verknüpften. Hierdurch erhielten wir sechs neue Durchschnitte \(A''\), \(B''\), \(C''\), \(F\), \(G\), \(H\), die nun wiederum unter sich und mit den sieben ersteren Puncten durch Gerade\Fn{Dies werden folgende sechszehn sein: \[\begin{gathered} AF,\ BA'',\ CA'',\ DF,\ B''C''F\\ AB'',\ BG,\ CB'',\ DG,\ C''A''G\\ AC'',\ BC'',\ CH,\ DH,\ A''B''H\text{ und }FGH. \end{gathered}\] \NPar Untersucht man die Puncte, in denen sich diese Linien unter einander und mit den vorhergezogenen schneiden, so wird man wiederum eine Menge merkwürdiger Verhältnisse entdecken. Auch wird es mehrere Male, eben so wie im Vorigen, der Fall sein, dass drei dieser Linien sich in einem Puncte schneiden, und dass drei oder mehrere Durchschnittspuncte in einer Geraden enthalten sind. So liegen in \(BC\) die Puncte \[DG\cdot AC''\equiv bB+2cC,\quad DH\cdot AB''\equiv 2bB+cC;\] in \(B'C'\) die Puncte \[\begin{aligned} DG\cdot AB''&\equiv 3aA+2bB+cC,&\quad DH\cdot AC''&\equiv 3aA+bB+2cC,\\ BG\cdot CB^{u}\Sic{68}&\equiv aA+2bB-cC,&\quad CH\cdot BC''&\equiv aA-bB+2cC; \end{aligned}\] in \(AD\) die Puncte \[BC''\cdot CB''\equiv aA+2bB+2cC,\quad CH\cdot BG\equiv -aA+bB+cC.\] \NPar Die auf ähnliche Art in die Geraden \(CA\), \(C'A'\), \(BD\) und \(AB\), \(A'B'\), \(CD\) fallenden Puncte ergeben sich hieraus durch blosse Vertauschung der Buchstaben. \NPar Von der Richtigkeit der beigefügten Ausdrücke wird man sich leicht mittelst der im \Go{or-1.2-s198}{§. 198} mitgetheilten Formeln I) bis IV) versichern können. So findet sich z. B. der Ausdruck \[\begin{aligned} 3aA+2bB+cC&=2(aA+bB)+(aA+cC)=2(a+b)C'+(a+c)B'\\ &=2(aA+bB+cC)+(aA-cC)=-2dD+(a-c)G\\ &=2aA+(aA+2bB+cC)=2aA+(b-d)B''. \end{aligned}\] \NPar Mithin gehört dieser Ausdruck einem Puncte an, der in den drei Geraden \(B'C'\), \(DG\) und \(AB''\) zugleich enthalten ist.} verbunden werden können. Und so lässt sich das Verbinden der durch vorhergegangene Verbindungen entstandenen Durchschnittspuncte ohne Ende fortsetzen.

Das auf solche Weise aus den vier in einer Ebene beliebig genommenen Puncten \(A\), \(B\), \(C\), \(D\) sich nach und nach bildende System von Linien wollen wir \Sp{ein Netz in einer Ebene}, die Linien selbst und ihre gegenseitigen Durchschnittspuncte \Sp{die Linien} \NFolio{MB1}{244}\Sp{und Puncte des Netzes}, und die vier Puncte \(A\), \(\ldots\), \(D\), von denen die Construction ausgeht, \Sp{die vier Hauptpuncte des Netzes} heissen.

Es würde nicht nur sehr ermüdend, sondern auch von keinem erheblichen Nutzen sein, wenn wir, eben so wie in \Go{or-1.2-s198}{§. 198} bei den ersten Linien des Netzes, auch bei der fortgesetzten Construction desselben in das Einzelne gehen wollten. Dagegen soll uns in den nächsten §§. die Entwickelung mehrerer allgemeiner Eigenschaften des Netzes beschäftigen, die schon an sich merkwürdig genng\Sic{69}, besonders aber für die noch vorzutragende fünfte Verwandtschaft von Wichtigkeit sind.

\SecKey{1.2-s201}§. 201. \Sp{Lehrsatz}. Sind \(A\), \(B\), \(C\) und \(D\equiv aA+bB+cC\) die vier Hauptpuncte eines Netzes in einer Ebene, so kann jeder andere Punct \(P\) des Netzes unter einem Ausdrucke von der Form
\[\varphi aA+\chi bB+\psi cC\]
dargestellt werden, wo \(\varphi\), \(\chi\), \(\psi\) rationale Zahlen, Null mit einbegriffen, sind, die nicht von der gegenseitigen Lage der Hauptpuncte, sondern bloss von der Verbindungsart abhängen, durch welche man, von den Hauptpuncten ausgehend, zu \(P\) gelangt.

\Sp{Beweis}. Jeder neu hinzukommende Punct \(P\) des Netzes wird erhalten als der Durchschnitt zweier Geraden \(IK\) und \(LM\), deren Puncte \(I\), \(K\), \(L\), \(M\) schon vorhandene Puncte des Netzes sind. Man nehme nun an, die Ausdrücke dieser vier Puncte seien von der im Lehrsatze angegebenen Beschaffenheit, und setze daher:
\[\EqKey{or-eq-1105-1}\left\{\begin{aligned} iI&=\iota'aA+\iota''bB+\iota'''cC,\\ kK&=\varkappa'aA+\varkappa''bB+\varkappa'''cC,\\ lL&=\lambda'aA+\lambda''bB+\lambda'''cC,\\ mM&=\mu'aA+\mu''bB+\mu'''cC, \end{aligned}\right.\tag*{1)}\]
wo also \(\iota'\), \(\iota''\), \(\iota'''\), \(\varkappa'\), etc. rationale Zahlen sind. Man eliminire aus diesen vier Gleichungen \(A\), \(B\), \(C\), so gehen auch die damit resp. verbundenen Coefficienten \(a\), \(b\), \(c\) heraus, und man erhält eine Gleichung von der Form:
\[\EqKey{or-eq-1105-2}\iota iI+\varkappa kK+\lambda lL+\mu mM=0,\tag*{2)}\]
wo \(\iota\), \(\varkappa\), \(\lambda\), \(\mu\) Coefficienten vorstellen, die aus den vorigen \(\iota'\), \(\iota''\), \(\iota'''\), \(\varkappa'\), \(\ldots\) sich durch lineäre Gleichungen finden lassen. Es folgt aber aus letzterer Gleichung:
\[\iota iI+\varkappa kK\equiv\lambda lL+\mu mM\equiv P;\]
mithin, wenn man für \(iI\) und \(kK\) (oder \(lL\) und \(mM\)) ihre obigen Werthe substituirt, und
\NFolio{MB1}{245}\[\iota\iota'+\varkappa\varkappa'=\varphi,\quad \iota\iota''+\varkappa\varkappa''=\chi,\quad \iota\iota'''+\varkappa\varkappa'''=\psi\]
setzt:
\[P\equiv\varphi aA+\chi bB+\psi cC.\]
Sind nun, wie angenommen wurde, \(\iota'\), \(\iota''\), \(\iota'''\), \(\varkappa'\), \(\ldots\) rationale Zahlen, so werden es auch \(\iota\) und \(\varkappa\), und folglich auch \(\varphi\), \(\chi\), \(\psi\) sein.

Es lassen sich aber die vier Hauptpuncte \(A\), \(B\), \(C\), \(D\) selbst durch Ausdrücke von der angenommenen Form darstellen, indem für \(A\), \(\chi=\psi=0\); etc. und für \(D\), \(\varphi=\chi=\psi\) ist. Mithin wird auch dieselbe Form allen aus \(A\), \(\ldots\), \(D\) abgeleiteten Durchschnitten, d. h. allen übrigen Puncten des Netzes, zukommen.

Beispiele hierzu liefern die Ausdrücke in \Go{or-1.2-s198}{§. 198} und in der Note zu \Go{or-1.2-s200}{§. 200}.

Uebrigens sieht man leicht, dass \(\varphi\), \(\chi\), \(\psi\) nicht von \(a\), \(b\), \(c\) und folglich auch nicht von der gegenseitigen Lage der vier Hauptpuncte abhängen.

\SecKey{1.2-s202}§. 202. \Sp{Zusätze}. \emph{a}) So wie der Durchschnitt \(P\) der Linien \(IK\) und \(LM\) den Ausdruck \(\iota iI+\varkappa kK\) hatte, eben so wird für den Durchschnitt \(Q\) der \(IK\) mit irgend einer anderen Linie des Netzes der Ausdruck \(\iota_{\prime}iI+\varkappa_{\prime}kK\) sein, wo \(\iota_{\prime}\), \(\varkappa_{\prime}\), aus gleichem Grunde wie \(\iota\), \(\varkappa\), rational sind. Es folgt aber aus \(P\equiv\iota iI+\varkappa kK\)
\[IP:PK=\varkappa k:\iota i,\]
und aus \(Q\equiv\iota_{\prime}iI+\varkappa_{\prime}kK\)
\[IQ:QK=\varkappa_{\prime}k:\iota_{\prime}i;\]
mithin ist
\[\frac{IP}{PK}:\frac{IQ}{QK}=(I,K,P,Q)=\frac{\varkappa}{\iota}:\frac{\varkappa_{\prime}}{\iota_{\prime}},\]
also ebenfalls rational, d. h.:

\emph{Jedes in dem ebenen Netze sich bildende Doppelschnittsverhältniss hat einen rationalen bloss von der Constructionsart und nicht zugleich von der gegenseitigen Lage der vier Hauptpuncte abhängigen Werth.}

Als Beispiele dienen die in \Go{or-1.2-s198}{§. 198} gefundenen Doppelschnittsverhältnisse.

\emph{b}) Sei noch \(N\) irgend ein Punct des Netzes, und daher sein Ausdruck:
\[nN=\nu'aA+\nu''bB+\nu'''cC,\]
wo \(\nu'\), \(\nu''\), \(\nu'''\) rationale Zahlen sind. Man eliminire aus dieser Gleichung und den obigen Gleichungen \Go{or-eq-1105-1}{1)} für \(I\), \(K\), \(L\) die Puncte \(A\), \(B\), \(C\), so bekommt man:
\[\EqKey{or-eq-1112-3}\iota_{\prime}iI+\varkappa_{\prime}kK+\lambda_{\prime}lL+\nu nN=0,\tag*{3)}\]
wo, ähnlicherweise wie in \Go{or-eq-1105-2}{2)}, \(\iota_{\prime}\), \(\varkappa_{\prime}\), \(\lambda_{\prime}\), \(\nu\) rationale Zahlen bedeuten. \NFolio{MB1}{246}Setzt man noch \(\iota i=i_{\prime}\), \(\varkappa k=k_{\prime}\), \(\lambda l=l_{\prime}\), so kann man für \Go{or-eq-1105-2}{2)} und \Go{or-eq-1112-3}{3)} auch schreiben:
\[\begin{gathered} M\equiv i_{\prime}I+k_{\prime}K+l_{\prime}L,\\ N\equiv\frac{\iota_{\prime}}{\iota}i_{\prime}I+\frac{\varkappa_{\prime}}{\varkappa}k_{\prime}K+\frac{\lambda_{\prime}}{\lambda}l\Sic{70}L. \end{gathered}\]
Da nun hierbei \(\frac{\iota_{\prime}}{\iota}\), \(\frac{\varkappa'}{\varkappa}\), \(\frac{\lambda'}{\lambda}\)\Sic{71} rational sind, so schliessen wir: Sind \(I\), \(K\), \(L\), \(M\) irgend vier Puncte eines ebenen Netzes, von denen keine drei in einer Geraden liegen, so kann jeder andere Punct \(N\) desselben Netzes auch unter dem Ausdrucke eines Punctes dargestellt werden, welcher dem aus \(I\), \(K\), \(L\), \(M\), als Hauptpuncten, hervorgehenden Netze zugehört.

Es folgt nun der umgekehrte Satz von \Go{or-1.2-s201}{§. 201}.

\SecKey{1.2-s203}§. 203. \Sp{Lehrsatz}. Sind \(A\), \(B\), \(C\) und
\[D\equiv aA+bB+cC\]
vier in einer Ebene gegebene Puncte, von denen keine drei in einer Geraden liegen, und \(\varphi\), \(\chi\), \(\psi\) irgend drei in rationalen Verhältnissen zu einander stehende Zahlen, so lässt sich der Punct der Ebene
\[P\equiv\varphi aA+\chi bB+\psi cC\]
durch fortgesetzte Verbindung der vier ersteren Puncte mit geraden Linien finden.

\Sp{Beweis}. Unter der gemachten Voraussetzung, dass die Verhältnisse \(\varphi:\chi:\psi\) rational sind, können und wollen wir uns unter \(\varphi\), \(\chi\) und \(\psi\) bloss ganze Zahlen vorstellen. Nun ergeben sich:

1) die Puncte
\[aA+bB\text{ und }aA+cC\]
(\Go{or-fig-MB1_247.44}{Fig. 44}) als die Durchschnitte der \(AB\) mit \(CD\) und der \(AC\) mit \(BD\) (\Go{or-1.2-s198}{§. 198}).

2) ist der Punct
\[2aA+bB+cC\FnM{or1}=aA+(aA+bB+cC)=(aA+bB)+(aA+cC),\]\FnT{or1}{Aus Mangel an Raum sind dieser Punct und die folgenden \[3aA+bB+cC,\quad 4aA+\ldots,\] in der Figur nur durch die Ziffern 2, 3, 4 angedeutet worden.}
und wird daher gefunden als der Durchschnitt der Geraden \(AD\) mit der durch
\[aA+bB\text{ und }aA+cC\]
gelegten Geraden. Verbindet man diesen Punct mit \(C\) und \(B\), so erhält man in den Linien \(AB\) und \(AC\) die Durchschnitte
\[2aA+bB\text{ und }2aA+cC.\] \NFolio{MB1}{247}Hiermit ergiebt sich

3) der Punct
\[\begin{gathered} 3aA+bB+cC=2aA+(aA+bB+cC)\\ =(2aA+bB)+(aA+cC)=(2aA+cC)+(aA+bB), \end{gathered}\]
als der Durchschnitt zweier der drei Geraden, welche \(A\) mit \(D\),
\[2aA+bB\text{ mit }aA+cC,\quad 2aA+cC\text{ mit }aA+bB\]
verbinden. Zieht man von diesem Puncte zwei Gerade nach \(C\) und \(B\), so schneiden dieselben die \(AB\) und \(AC\) in den Puncten
\[3aA+bB\text{ und }3aA+cC,\]
wodurch man

4) den Punct
\[4aA+bB+cC\]
erhält als den Durchschnitt zweier der vier Geraden: durch \(A\) und \(D\), durch
\[2aA+bB\text{ und }2aA+cC,\]
durch
\[3aA+bB\text{ und }aA+cC,\]
durch
\[3aA+cC\text{ und }aA+bB;\]
dieser Durchschnitt mit \(C\) und \(B\) verbunden, giebt in \(AB\) und \(AC\) die Puncte
\[4aA+bB\text{ und }4aA+cC.\]

\Figs{\OneFig{MB1_247.44}{44}}
Auf solche Weise fortgefahren, bekommt man die Puncte
\[5aA+bB+cC,\quad 6aA+bB+cC,\]
etc., also allgemein
\[\varphi aA+bB+cC,\]
wo \(\varphi\) jede positive Zahl sein kann.

\NFolio{MB1}{248}Auf ähnliche Art lassen sich nun aus dem Puncte
\[\varphi aA+bB+cC\]
die Puncte
\[\varphi aA+2bB+cC,\quad \varphi aA+3bB+cC,\]
etc. und allgemein der Punct
\[\varphi aA+\chi bB+cC\]
ableiten, wo \(\chi\) wiederum jede positive ganze Zahl vorstellt.

Eben so wird endlich mittelst
\[\varphi aA+\chi bB+cC\]
der Punct
\[\varphi aA+\chi bB+\psi cC\]
gefunden, was auch \(\psi\) für eine positive ganze Zahl ist.

Es bleibt also nur noch übrig, die Construction für einen Punct anzugeben, bei welchem \(\varphi\), \(\chi\), \(\psi\) nicht wie bisher einerlei Zeichen haben. Sei demnach, unter der Voraussetzung, dass \(\varphi\), \(\chi\), \(\psi\) positive ganze Zahlen sind, der zu findende Punct
\[P\equiv\varphi aA+\chi bB-\psi cC.\]

Zuerst suche man den Punct
\[\varphi aA+\chi bB+\psi cC.\]
So wie nun in \Go{or-1.2-s198}{§. 198} aus den Puncten
\[A,\ B,\ C,\ aA+bB+cC\]
die Puncte
\[aA-cC\text{ und }bB-cC\]
abgeleitet wurden, eben so wird man aus
\[A,\ B,\ C,\ \varphi aA+\chi bB+\psi cC\]
die Puncte
\[\varphi aA-\psi cC\text{ und }\chi bB-\psi cC,\]
und hiermit den Punct
\[\varphi aA+\chi bB-\psi cC\]
als den Durchschnitt zweier der drei Linien:
\[\begin{gathered} \text{durch }C\text{ und }\varphi aA+\chi bB+\psi cC,\\ \text{durch }B\text{ und }\varphi aA-\psi cC,\\ \text{durch }A\text{ und }\chi bB-\psi cC, \end{gathered}\]
finden können.

Man erkennt übrigens leicht, dass es ausser den jetzt vorgetragenen Constructionen noch viele andere und in manchen speciellen Fällen ungleich einfachere giebt, durch die man zu dem gesuchten Puncte gelangen kann. Indessen sollte hier nur die Möglichkeit der \NFolio{MB1}{249}Construction überhaupt, so einfach, als es im Allgemeinen geschehen konnte, dargethan werden.

\SecKey{1.2-s204}§. 204. \Sp{Zusatz}. Wir sahen in \Go{or-1.2-s202}{§. 202}, \emph{b}, dass, wenn zwischen vier Puncten \(I\), \(K\), \(L\), \(M\) eines Netzes die Relation stattfand:
\[M\equiv i_{\prime}I+k_{\prime}K+l_{\prime}L,\]
jeder andere Punct \(N\) des Netzes in Bezug auf \(i_{\prime}I\), \(k_{\prime}K\), \(l_{\prime}L\) rationale Coefficienten hatte, also durch einen Ausdruck dargestellt werden konnte, welcher den aus der Verbindung von \(I\), \(K\), \(L\), \(M\) sich ergebenden Puncten zukam. Zu Folge des eben Erwiesenen wird daher \(N\) aus \(I\), \(K\), \(L\), \(M\), d. h. von irgend fünf Puncten eines Netzes der eine aus den vier übrigen, durch fortgesetzte Verbindung dieser letzteren, auch wirklich gefunden werden können; oder:

\emph{Je vier Puncte eines ebenen Netzes, von denen keine drei in einer Geraden liegen, kann man als Hauptpuncte betrachten und durch fortgesetzte Verbindung derselben alle übrigen Puncte des Netzes ableiten.}

So muss man z. B. aus den vier Puncten \(A'\), \(B'\), \(C'\), \(D\) (\Go{or-fig-MB1_237.43}{Fig. 43}) rückwärts die Puncte \(A\), \(B\), \(C\) finden können. Dies wird nach \Go{or-1.2-s198}{§. 198}, 5 durch folgende Verbindungen zu bewerkstelligen sein:
\[\begin{gathered} A'D\cdot B'C'\equiv A'',\quad B'D\cdot C'A'\equiv B'',\quad C'D\cdot A'B'\equiv C'',\\ B'C'\cdot B''C''\equiv F,\quad C'A'\cdot C''A''\equiv G,\quad A'B'\cdot A''B''\equiv H,\\ B'G\cdot C'H\equiv A,\quad C'H\cdot A'F\equiv B,\quad A'F\cdot B'G\equiv C. \end{gathered}\]

\SecKey{1.2-s205}§. 205. \Sp{Lehrsatz}. \emph{Sind \(A\), \(B\), \(C\), \(D\) vier in einer Ebene gegebene Puncte, von denen keine drei in einer Geraden liegen, und ist \(P\) irgend ein fünfter gegebener Punct der Ebene, so kann man, durch fortgesetzte Verbindung der vier ersteren durch gerade Linien, zu einem Puncte gelangen, der mit dem fünften, \(P\), entweder zusammenfällt, oder von ihm um einen Abstand entfernt ist, der kleiner ist, als jeder gegebene.}

\Sp{Beweis}. Seien \(D\) und \(P\), auf \(A\), \(B\), \(C\) als Fundamentalpuncte bezogen:
\[D\equiv aA+bB+cC,\quad P\equiv pA+qB+rC.\]
Man setze
\[\frac{p}{a}:\frac{q}{b}:\frac{r}{c}=\varphi:\chi:\psi,\]
so wird
\[P\equiv\varphi aA+\chi bB+\psi cC.\]

Haben nun \(\varphi\), \(\chi\), \(\psi\) rationale Verhältnisse zu einander, so kann man nach Anleitung des \Go{or-1.2-s203}{§. 203} durch fortgesetzte Verbindung der Puncte \(A\), \(B\), \(C\), \(D\) zu \(P\) selbst gelangen.

\NFolio{MB1}{250}Sind aber die Verhältnisse \(\varphi:\chi\) und \(\chi:\psi\) beide, oder nur eins derselben, irrational, so beschreibe man um \(P\), als Mittelpunct, mit dem gegebenen Abstande, welcher \(\pi\) heisse, als Halbmesser, einen Kreis (\Go{or-fig-MB1_250.45}{Fig. 45}), und ziehe an diesen von \(C\) aus zwei Tangenten \(CU\) und \(CV\), welche \(AB\) in \(U\) und \(V\) treffen. Man setze diese Puncte
\[U\equiv aA+ubB,\quad V\equiv aA+vbB.\]

Zwischen zwei Zahlen aber, mögen sie rational oder irrational, und auch noch so wenig von einander verschieden sein, lassen sich immer eine unendliche Menge rationaler Zahlen einschieben. Sei daher \(w\) eine rationale zwischen \(u\) und \(v\) fallende Zahl, und
\[aA+wbB=tW,\]
so ist \(W\) ein zwischen \(U\) und \(V\) liegender Punct. (Wird der Kreis von \(CA\) oder \(CB\) geschnitten, so kann man für \(W\) den Punct \(A\) oder \(B\) selbst nehmen.) Eine von \(C\) nach \(W\) gezogene Gerade wird daher den Kreis in zwei Puncten, \(X\) und \(Y\), schneiden. Man setze
\[X\equiv tW+xcC,\quad Y\equiv tW+ycC,\]
und sei \(z\) eine zwischen \(x\) und \(y\) fallende rationale Zahl, und
\[tW+zcC\equiv Z,\]
so ist \(Z\) ein, zwischen \(X\) und \(Y\), folglich innerhalb des Kreises liegender und daher von \(P\) um weniger als \(\pi\) abstehender Punct. (Wird der Kreis von \(AB\) geschnitten, so kann \(W\) zugleich die Stelle von \(Z\) vertreten.) Es ist aber dieser Punct
\[Z\equiv tW+zcC\equiv aA+wbB+zcC,\]
und kann mithin durch fortgesetztes Ziehen gerader Linien gefunden werden, weil die Verhältnisse \(1:w:z\) rational sind.

\Figs{\OneFig{MB1_250.45}{45}}
Um diesen Beweis gegen alle Einwürfe sicher zu stellen, sind noch zwei besondere Fälle in Erwägung zu ziehen.

1) Es wurde stillschweigend angenommen, dass die Gerade \(CW\) von \(C\) nach einem Puncte \(W\), der in \(AB\) zwischen den Durchschnitten \(U\) und \(V\) der Tangenten mit \(AB\) liegt, den Kreis immer schneide. Man sieht aber leicht, dass dieses dann nicht mehr geschieht, wenn der Kreis von der durch \(C\) mit \(AB\) gezogenen Parallele geschnitten wird, als in welchem Falle eine durch \(C\) gelegte und den Kreis schneidende Linie der Linie \(AB\) ausserhalb \NFolio{MB1}{251}\(UV\) begegnet. Um diesen Fall zu beseitigen, hat man nur statt des um \(P\) mit \(\pi\) beschriebenen Kreises einen noch kleineren zu nehmen, der in jenem enthalten ist und zugleich ganz auf der einen oder anderen Seite der gedachten Parallele liegt.

2) Wenn \(\pi>PC\), so ist die vorige Beweisführung nicht nur unmöglich, weil dann der Punct \(C\) innerhalb des Kreises fällt, und daher von ihm keine Tangenten an letzteren gezogen werden können, sondern auch unnöthig, weil nun der Punct \(C\) für den gesuchten \(Z\) geradezu genommen werden kann.

\ShortRule
\Head{\HeadMark{1.2-h1140}{II. Das Netz im Raume}II. Das Netz im Raume.}
\SecKey{1.2-s206}§. 206. Seien \(A\), \(B\), \(C\), \(D\), \(E\) fünf beliebige Puncte, von denen keine vier in einer Ebene liegen. Man verbinde sie erstlich zu zweien durch Gerade:
\[AB,\ AC,\ BC,\ AD,\ BD,\ CD,\ AE,\ BE,\ CE,\ DE.\]
Von diesen zehn Geraden kann man sich, des leichteren Auffassens willen, die sechs ersten als die Kanten einer dreiseitigen Pyramide \(ABCD\) (\Go{or-fig-MB1_251.46}{Fig. 46}) vorstellen, die vier letzteren aber als Linien, die von einem fünften Puncte \(E\) nach den Spitzen der Pyramide gezogen sind. Man verbinde nun die fünf Puncte zu dreien durch Ebenen, welches zehn Ebenen giebt: vier derselben \(ABC\), \(ABD\), \(ACD\), \(BCD\) sind die Seiten der Pyramide, und die übrigen sechs gehen durch \(E\) und die sechs Kanten der Pyramide. Jede der zehn Geraden erscheint hiermit als der gemeinschaftliche Durchschnitt dreier der zehn Ebenen, z. B. \(AB\) als der Durchschnitt der Ebenen \NFolio{MB1}{252}\(ABC\), \(ABD\), \(ABE\). Von den sieben übrigen Ebenen geben\Sic{72} drei, \(ACD\), \(ACE\), \(ADE\), durch den einen Endpunct \(A\) dieser Geraden, drei andere, \(BCD\), \(BCE\), \(BDE\), durch den anderen Endpunct \(B\), die siebente \(CDE\) aber schneidet \(AB\) in einem noch anderen Puncte, den wir mit \([AB]\) bezeichnen wollen. Eben so wird jede der neun übrigen Geraden von der Ebene durch die jedesmal drei übrigen Puncte in einem neuen Puncte geschnitten: die Gerade \(AC\) von der Ebene \(BDE\) im Puncte \([AC]\); \(BC\) von \(ADE\) in \([BC]\), u. s. w., und wir erhalten somit zehn neue Puncte:
\[[AB],\ [AC],\ [BC],\ \ldots,\ [DE].\]

\Figs{\OneFig{MB1_251.46}{46}}
Diese zehn Puncte und die ersteren fünf, also in Allem funfzehn, sind übrigens in den zehn Ebenen so vertheilt, dass in jeder derselben sieben Puncte liegen; z. B. in der Ebene \(ABC\) die sieben Puncte:
\[A,\ B,\ C,\ [AB],\ [AC],\ [BC],\ [DE].\]

Legt man jetzt durch je drei der 15 Puncte, welche nicht bereits durch Ebenen verbunden sind, wiederum Ebenen, so erhält man zuerst 15 neue, in deren jede 5 Puncte fallen, nämlich die 3 durch \(D\) gehenden Ebenen
\[\begin{gathered} D[AB][AC][BE][CE]\\ D[BC][AB][CE][AE]\\ D[AC][BC][AE][BE]; \end{gathered}\]
und eben so 3 durch jeden der 4 übrigen Puncte \(A\), \(B\), \(C\), \(E\).

Sodann bekommt man noch 20 Ebenen, in deren jeder nur 3 Puncte enthalten sind, nämlich die Seitenflächen der 5 Pyramiden \([AE][BE][CE][DE]\), \([AD][BD][CD][DE]\), etc.

Nach dieser zweiten Verbindung der Puncte durch Ebenen hat man demnach in Allem ein System von 45 Ebenen, und zwar
\[\begin{array}{cccccc} 10&\text{Ebenen,}&\text{jede}&\text{mit}&7&\text{Puncten,}\\ 15&\text{-}&\text{-}&\text{-}&5&\text{-}\\ 20&\text{-}&\text{-}&\text{-}&3&\text{-} \end{array}\]
diejenigen Puncte abgerechnet, welche durch die zweite Verbindung selbst hervorgehen.

\SecKey{1.2-s207}§. 207. Das jetzt aus fünf Puncten aufgeführte System von Ebenen ist offenbar dasselbe für den Raum, welches in \Go{or-1.2-s198}{§. 198} das aus vier Puncten construirte System von Linien für die Ebene war. Die Relationen, welche bei jenem Systeme von Linien stattfanden, werden daher auch bei dem gegenwärtigen, nur um Vieles zusammengesetzteren, Systeme von Ebenen auf analoge Weise sich wieder zeigen.

\NFolio{MB1}{253}Hierbei ist es aber zuerst sehr merkwürdig, dass diejenigen Relationen, vermöge welcher drei oder mehrere Puncte in einer Geraden liegen, vier oder mehrere Ebenen sich in einem Puncte schneiden, u. s. w., also überhaupt solche Eigenschaften, wobei von keinen Grössenverhältnissen die Rede ist, auch ohne Gebrauch von Grössenverhältnissen, folglich ohne alle Anwendung des Calculs erwiesen werden können; ja, was noch mehr ist, dass die Eigenschaften von der nämlichen Art, welche wir in \Go{or-1.2-s198}{§. 198} bei dem Systeme von Geraden in einer Ebene mit Hülfe des Calculs fanden, sich dadurch, dass man auf passende Weise mit der ebenen Figur noch andere Ebenen in Verbindung bringt, gleichfalls aus den Grundeigenschaften der Ebene einfach ableiten lassen.

\Figs{\OneFig{MB1_253.47}{47}}
So wurde in \Go{or-1.2-s198}{§. 198} dargethan, dass, wenn in ein Dreieck \(ABC\) (\Go{or-fig-MB1_253.47}{Fig. 47}) ein anderes \(IKL\) einbeschrieben wird, dergestalt, dass die Geraden \(AI\), \(BK\), \(CL\), welche die gegenüberliegenden Spitzen verbinden, sich in einem Puncte, \(D'\), schneiden, die Durchschnitte der gegenüberliegenden Seiten, d. h. die Puncte \(BC\cdot KL\), \(CA\cdot LI\), \(AB\cdot IK\) in einer Geraden liegen.

Um nun diesen Satz auf die eben gedachte Art zu beweisen, lege man durch \(D'\) eine die Ebene \(ABC\) schneidende Gerade, nehme darin willkürlich zwei Puncte \(D\), \(E\), und verbinde den einen derselben, \(D\), mit \(A\), \(B\), \(C\), und den anderen, \(E\), mit \(I\), \(K\), \(L\) durch Gerade. Weil \(EI\) mit \(DD'\) und \(AI\), und folglich auch mit \(AD\) in einer Ebene liegt, so wird \(EI\) die \(AD\) schneiden, welches in \(F\) geschehe. Eben so schneidet \(EK\) die \(BD\) in \(G\), und \(EL\) die \(CD\) in \(H\).

Man lege ferner durch \(F\), \(G\), \(H\) eine Ebene, welche die Geraden \(BC\), \(CA\), \(AB\) in Puncten schneide, die ich resp. mit \((BC)\), \((CA)\), \NFolio{MB1}{254}\((AB)\) bezeichnen will; so liegen diese Puncte, als Puncte in dem Durchschnitte zweier Ebenen, \(ABC\) und \(FGH\), in einer geraden Linie. Weil aber \(G\), \(H\) mit \(B\), \(C\) in einer Ebene liegen, so ist \((BC)\) zugleich der Durchschnitt der Geraden \(BC\) und \(GH\). Weil ferner \(G\), \(H\), \(K\), \(L\), als Puncte zweier sich in einem Puncte, \(E\), schneidenden Geraden, in einer Ebene enthalten sind, so sind \(BC\), \(GH\), \(KL\) die gegenseitigen Durchschnitte der drei Ebenen \(GHKL\), \(KLBC\), \(BCGH\), und schneiden sich folglich in einem Puncte. Mithin ist \((BC)\) auch der Durchschnitt der \(BC\) und \(LK\). Auf dieselbe Weise ergiebt sich, dass \(LI\) sowohl als \(HF\) die \(CA\) in \((CA)\), und \(IK\) sowohl als \(FG\) die \(AB\) in \((AB)\) schneiden. Mithin liegen die drei Durchschnitte \(BC\cdot KL\), \(CA\cdot LI\), \(AB\cdot IK\) in einer Geraden.

Dass in \Go{or-fig-MB1_237.43}{Fig. 43} auch \(B''\), \(C''\) mit \(F\); \(C''\), \(A''\) mit \(G\); \(A''\), \(B''\) mit \(H\) in einer Geraden liegen, lässt sich ohne Weiteres mittelst des eben erwiesenen Satzes darthun. Denn nimmt man \(DBC\) zum anfänglichen Dreieck, und zieht an die Spitzen desselben, \(D\), \(B\), \(C\), von \(A\) aus Linien, so schneiden diese die gegenüberstehenden Seiten resp. in \(A'\), \(C'\), \(B'\). Dem Satz zufolge liegen daher \(BC\cdot C'B'\), \(CD\cdot B'A'\), \(DB\cdot A'C'\), d. h. \(F\), \(C''\), \(B''\) in gerader Linie; und auf ähnliche Art hat man bei den übrigen zu verfahren.

Ueberhaupt scheint es, als ob bei diesem auch noch weiter fortgesetzten Systeme gerader Linien, alle Fälle, wo drei oder mehrere Puncte in einer Geraden liegen, oder drei oder mehrere Gerade sich in einem Puncte schneiden, allein schon durch wiederholte Anwendung jenes Satzes erwiesen werden könnten.

\SecKey{1.2-s208}§. 208. Der Grund, aus welchem sich die drei Geraden (\Go{or-fig-MB1_253.47}{Fig. 47})
\[\begin{array}{lcccl} BC,\ GH,\ KL&\text{in}&\text{einem}&\text{Puncte,}&(BC),\\ CA,\ HF,\ LI&\text{-}&\text{-}&\text{-}&(AC),\\ AB,\ FG,\ IK&\text{-}&\text{-}&\text{-}&(AB) \end{array}\]
schneiden, kann kurz als darin bestehend angegeben werden, dass, wenn von drei Geraden je zwei in einer Ebene liegen, nicht aber alle drei in derselben Ebene enthalten sind, diese drei Linien in einem Puncte zusammentreffen. --- Aus demselben Grunde werden sich nun auch
\[\begin{array}{lccccl} AD,\ LG,\ KH&\text{in}&\text{einem}&\text{Puncte,}&\text{welcher}&(AD),\\ BD,\ IH,\ LF&\text{-}&\text{-}&\text{-}&\text{-}&(BD),\\ CD,\ KF,\ IG&\text{-}&\text{-}&\text{-}&\text{-}&(CD) \end{array}\]
heisse, schneiden. So wie daher in dem Durchschnitte der Ebenen
\[ABC\text{ und }FGH\text{ die Puncte }(AB),\ (AC),\ (BC)\]
liegen, eben so sind in dem Durchschnitte der Ebenen
\NFolio{MB1}{255}\[\begin{array}{lccl} ABD\text{ und }KIH&\text{die}&\text{Puncte}&(AB),\ (AD),\ (BD),\\ ACD\text{ und }LIG&\text{-}&\text{-}&(AC),\ (AD),\ (CD),\\ BCD\text{ und }LKF&\text{-}&\text{-}&(BC),\ (BD),\ (CD) \end{array}\]
enthalten. Es fliesst hieraus ganz leicht, dass sämmtliche sechs Puncte \((AB)\), \(\ldots\), \((CD)\), und folglich auch die vier Geraden, in denen sich die vier Paare von Ebenen, \(ABC\) und \(FGH\), u. s. w., schneiden, in einer Ebene liegen; also:

\emph{Wird in ein Tetraeder \(ABCD\) ein Octaeder \(FGHIKL\) dergestalt einbeschrieben, dass die sechs Spitzen des letzteren in den sechs Kanten des ersteren liegen, und dass die drei Geraden \(FI\), \(GK\), \(HL\), welche die gegenüberstehenden Spitzen des Octaeders verbinden, sich in einem Puncte, \(E\), schneiden, so liegen die vier Geraden, in denen die Seiten des Tetraeders von den gegenüberstehenden Seiten des Octaeders geschnitten werden, in einer und derselben Ebene.}

Man ziehe noch die Geraden \(BE\) und \(CE\), welche die Ebenen \(ACD\) und \(ABD\) resp. in den Puncten \(B'\) und \(C'\) schneiden, so liegen \(B'\), \(C'\) mit \(B\), \(C\) in einer Ebene. Ferner liegt \(B'\) in der Ebene \(BDEK\), und daher mit \(D\) und \(K\) in einer Geraden, als dem Durchschnitte der Ebenen \(BDK\) und \(ACD\). Eben so liegt \(C'\) mit \(D\) und \(L\) in einer Geraden, und folglich \(B'\), \(C'\) auch mit \(K\), \(L\) (und \(D\)) in einer Ebene. Folglich sind \(BCB'C'\), \(B'C'KL\), \(BCKL\) drei Ebenen, welche sich zu zweien in den drei Geraden \(KL\), \(BC\), \(B'C'\) schneiden. Mithin müssen diese drei Linien sich in einem Puncte schneiden. Es trafen sich aber die Linien \(BC\) und \(KL\) im Puncte \((BC)\); in demselben Puncte werden sich daher auch \(BC\) und \(B'C'\) begegnen.

Wird nun noch die Gerade \(AE\) gezogen, welche die Ebene \(BCD\) in \(A'\) schneide, so ergiebt sich auf dieselbe Weise, dass, so wie
\[BC\cdot B'C'\equiv(BC),\]
auch
\[AB\cdot A'B'\equiv(AB),\quad AC\cdot A'C'\equiv(AC)\]
und
\[AD\cdot A'D'\equiv(AD),\quad BD\cdot B'D'\equiv(BD),\quad CD\cdot C'D'\equiv(CD)\]
ist.

Es folgt hieraus weiter, dass sich die drei Ebenen \(ABC\), \(A'B'C'\), \(FGH\) in einer und derselben Geraden, in der die drei Puncte \((AB)\), \((AC)\), \((BC)\) enthaltenden, schneiden; und eben so die drei Ebenen \(BCD\), \(B'C'D'\), \(LKF\); u. s. w., woraus wir ganz leicht in Verbindung mit dem vorigen Satze folgendes, dem in \Go{or-1.2-s198}{§. 198}, 4 analoge Resultat ziehen.

\NFolio{MB1}{256}\emph{Wird in ein Tetraeder \(ABCD\) ein zweites \(A'B'C'D'\) einbeschrieben, so dass die Spitzen des letzteren in die Seiten des ersteren fallen, und dass die vier Geraden \(AA'\), \(BB'\), \(CC'\), \(DD'\) durch die gegenüberstehenden Spitzen beider Tetraeder sich in einem Puncte, \(E\), schneiden, so liegen die vier Geraden, in denen sich die gegenüberstehenden Seiten, \(BCD\) und \(B'C'D'\), \(CDA\) und \(C'D'A'\), etc. schneiden, in einer Ebene. Auch sind diese Geraden dieselben, in denen vorhin die Seiten des Tetraeders \(ABCD\) von den gegenüberstehenden Seiten des Octaeders \(FGHIKL\) geschnitten wurden, wenn der dortige Punct \(E\) mit dem hiesigen \(E\) ein und derselbe ist.}

\SecKey{1.2-s209}§. 209. Alles dieses, was sich durch rein geometrische Betrachtungen ergab, lässt sich auch leicht durch den barycentrischen Calcul finden.

\(A\), \(B\), \(C\), \(D\) zu Fundamentalpuncten genommen, sei
\[E\equiv aA+bB+cC+dD,\]
oder, wenn man
\[a+b+c+d=-e\]
setzt:
\[aA+bB+cC+dD+eE=0.\tag*{I)}\]
Hieraus fliesst sogleich:
\[aA+dD=b\Sic{73}B+cC+eE\]
\(\equiv\) dem Durchschnitte \(F\)\Fn{Es bedarf nur geringer Aufmerksamkeit, um wahrzunehmen, dass die Puncte \[F,\quad G,\quad H,\quad I,\quad K,\quad L\] mit \[[AD],\ [BD],\ [CD],\ [BC],\ [AC],\ [AB],\] (\Go{or-1.2-s206}{§. 206}), und \[A',\quad B',\quad C',\quad D'\] mit den ebendaselbst durch \[[AE],\ [BE],\ [CE],\ [DE]\] bezeichneten Puncten einerlei sind.} der Geraden \(AD\) mit der Ebene \(BCE\), also
\[fF=aA+dD,\quad iI=bB+cC,\tag*{II)}\]
und eben so
\[\begin{aligned} gG&=bB+dD,&\quad kK&=aA+cC,\\ hH&=cC+dD,&\quad lL&=aA+bB,\\ a'A'&=aA+eE,&\quad c'C'&=cC+eE,\\ b'B'&=bB+eE,&\quad d'D'&=dD+eE, \end{aligned}\]
wo
\[f=a+b\Sic{74},\quad g=b+d,\]
u. s. w.

\NFolio{MB1}{257}Wir folgern hieraus weiter:
\[\begin{aligned} fF-gG&=kK-iI=a'A'-b'B'=aA-bB,\\ fF-hH&=lL-iI=a'A'-c'C'=aA-cC, \end{aligned}\]
u. s. w., d. h. vier Geraden \(FG\), \(KI\), \(A'B'\), \(AB\) schneiden sich in einem Puncte; und eben so die vier Geraden \(FH\), \(LI\), \(A'C'\), \(AC\); etc. Wir bezeichneten diese Puncte im Vorigen durch \((AB)\), \((AC)\), etc.; daher
\[(AB)\equiv aA-bB,\quad (AC)\equiv aA-cC,\quad (BC)\equiv bC\Sic{75}-cC,\tag*{III)}\]
u. s. w.

Man vergleiche noch \Go{or-1.1-s50}{§. 50}, \emph{a} und \emph{b}, wo die dortigen \((AB)\), \((AC)\), \(\ldots\), als Bezeichnungen der Puncte, in denen eine Ebene von den sechs Fundamentallinien geschnitten wurde, und die dortigen Coefficienten \(\frac{1}{\alpha}\), \(\frac{1}{\beta}\), \(\frac{1}{\gamma}\), \(\frac{1}{\delta}\) mit den hiesigen \((AB)\), \((AC)\), \(\ldots\) und \(a\), \(b\), \(c\), \(d\) einerlei sind.

Man addire die in II) angegebenen Werthe für \(fF\), \(gG\), \(hH\), so kommt:
\[fF+gG+hH=aA+bB+cC+3dD=2dD-eE,\]
(vermöge I), \(\equiv\) dem Durchschnitte der Seite \(FGH\) des einbeschriebenen Octaeders mit der Geraden \(DE\), welcher \(\Delta\) heisse.

Eben so giebt die Addition der Werthe für \(a'A'\), \(b'B'\), \(c'C'\):
\[a'A'+b'B'+c'C'=aA+bB+cC+3eE=2eE-dD\]
\(\equiv\) dem Durchschnitte der Seite \(A'B'C'\) des einbeschriebenen Tetraeders mit der Geraden \(DE\), welcher \(\Delta'\) genannt werde.

Wir haben daher
\[D'\equiv dD+eE,\quad \Delta\equiv 2dD-eE,\quad \Delta'\equiv dD-2eE;\]
folglich
\[\frac{DD'}{D'E}=\frac{e}{d},\quad \frac{D\Delta}{\Delta E}=-\frac{e}{2d},\quad \frac{D\Delta'}{\Delta'E}=-\frac{2e}{d}\]
und
\[(D,E,D',\Delta)=-2,\quad (D,E,D',\Delta')=-\frac{1}{2}\ldots\]

Um hieraus \(E\) zu eliminiren, so ist nach \Go{or-1.2-s184}{§. 184}:
\[(D,D',E,\Delta)=3,\quad (D,D',\Delta',E)=\frac{2}{3},\]
folglich (\Go{or-1.2-s185}{§. 185}):
\[(D,D',\Delta',\Delta)=2,\quad (D,\Delta',D',\Delta)=-1;\]
und auf ähnliche Weise erhält man durch Elimination von \(D\):
\[(E,\Delta,D',\Delta')=-1.\]

Die gegenseitige Lage der fünf Puncte \(E\), \(D\), \(D'\), \(\Delta\), \(\Delta'\) lässt sich hiernach sehr leicht durch folgende Construction darstellen. \NFolio{MB1}{258}Man nehme in einer Geraden die drei Puncte \(E\), \(D'\), \(\Delta\) (\Go{or-fig-MB1_253.47}{Fig. 47}*) nach Belieben, und mit \(D'\) in einer anderen Geraden willkürlich zwei Puncte \(M\) und \(N\). Hiermit suche man die Puncte
\[P\equiv M\Delta\cdot NE,\quad Q\equiv ME\cdot N\Delta,\quad R\equiv N\Delta\cdot D'P,\quad S\equiv M\Delta\cdot D'Q,\]
so ist
\[\Delta'\equiv D'E\cdot PQ\text{ und }D\equiv D'E\cdot RS.\]
Denn vermöge \Go{or-1.2-s198}{§. 198}, 3 ist alsdann im Dreiecke \(\Delta MN\):
\[(E,\Delta,D',\Delta')=-1:\]
und im Dreiecke \(D'RS\):
\[(D,\Delta',D',\Delta)=-1,\]
wie erforderlich.

Dass dieselben Doppelschnittsverhältnisse in der Linie \(AE\) (\Go{or-fig-MB1_253.47}{Fig. 47}) zwischen den Puncten \(A\), \(E\), \(A'\) und den Durchschnitten dieser Linie mit den Ebenen \(FKL\) und \(B'C'D'\) stattfinden, und eben so in den Linien \(BE\) und \(CE\), leuchtet von selbst ein.

\SecKey{1.2-s210}§. 210. Ohne uns bei diesen speciellen Untersuchungen länger aufzuhalten, wollen wir nun das bisherige System von Ebenen, auf dieselbe Art, wie dies im Vorigen bei einem Systeme gerader Linien in einer Ebene geschah, erweitern, indem wir durch je drei der schon gefundenen Durchschnittspuncte, wenn sie noch nicht durch Ebenen verbunden sind, neue Ebenen legen, und so fort ohne Ende.

Ein solches aus fünf Puncten im Raume entstehendes System von Ebenen heisse \Sp{ein Netz im Raume}. Die Ebenen selbst, die Geraden, in denen sich die Ebenen zu zweien, und die Puncte, in denen sie sich zu dreien schneiden, wollen wir \Sp{Ebenen}, \Sp{Linien} und \Sp{Puncte des Netzes} nennen, die fünf Puncte aber, welche der Construction zum Grunde gelegt werden, \Sp{die fünf Hauptpuncte des Netzes}.

Von diesem Netz im Raume sollen nun, eben so wie vorhin von dem ebenen Netze, die allgemeinen Eigenschaften entwickelt werden.

\SecKey{1.2-s211}§. 211. \Sp{Lehrsatz}. Sind \(A\), \(B\), \(C\), \(D\) und
\[E\equiv aA+bB+cC+dD\]
die fünf Hauptpuncte eines Netzes im Raume, so lässt sich jeder andere Punct des Netzes unter einem Ausdrucke von der Form
\[\varphi aA+\chi bB+\psi cC+\omega dD\]
darstellen, wo \(\varphi\), \(\chi\), \(\psi\), \(\omega\) rationale Zahlen sind, die nicht von der gegenseitigen Lage der fünf Hauptpuncte, sondern bloss von der fortgesetzten Verbindungsart derselben durch Ebenen abhängen.

\NFolio{MB1}{259}\Sp{Beweis}. Jeder neue Punct \(P\) des Netzes ergiebt sich als der Durchschnitt dreier Ebenen \(\alpha\), \(\beta\), \(\gamma\), von denen jede durch drei schon vorher gefundene Puncte geht, so dass folglich zur Bestimmung von \(P\) im Allgemeinen neun Puncte erforderlich sind. Man kann sich aber die Fortsetzung des Netzes noch einfacher auf solche Weise vorstellen, dass jeder neue Punct als der Durchschnitt einer Geraden durch zwei, und einer Ebene durch drei bereits gefundene Puncte erhalten wird, und daher in Allem nur fünf Puncte zu seiner Bestimmung erfordert werden.

Denn seien \(F\), \(G\), \(H\) die drei schon bekannten Puncte, wodurch die Ebene \(\alpha\) bestimmt wird. Hieraus werden erhalten \(I\), als der Durchschnittspunct der Geraden \(FG\) mit der Ebene \(\beta\), und \(K\) als der Durchschnitt von \(FH\) mit \(\beta\); so sind \(I\) und \(K\) zwei Puncte in der Durchschnittslinie der Ebenen \(\alpha\) und \(\beta\), und mithin der Durchschnittspunct \(P\) aller drei Ebenen \(\alpha\), \(\beta\), \(\gamma\) einerlei mit dem Durchschnitte der Geraden \(IK\) und der Ebene \(\gamma\).

Werde nun diese letztere durch die drei schon früher erhaltenen Puncte \(L\), \(M\), \(N\) bestimmt. Man setze die fünf Puncte \(I\), \(K\), \(L\), \(M\), \(N\):
\[\begin{gathered} iI=\iota'aA+\iota''bB+\iota'''cC+\iota''''dD,\\ kK=\varkappa'aA+\varkappa''bB+\varkappa'''cC+\varkappa''''dD,\\ lL=\lambda'aA+\ldots,\quad mM=\mu'aA+\ldots,\quad nN=\nu'aA+\ldots \end{gathered}\]

Somit hat man fünf Gleichungen, aus denen man, nach Elimination von \(aA\), \(bB\), \(cC\) und \(dD\), eine Gleichung von der Form bekommt:
\[\iota iI+\varkappa kK+\lambda lL+\mu mM+\nu nN=0,\]
deren Coefficienten \(\iota\), \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\) aus den Coefficienten \(\iota'\), \(\varkappa'\), \(\lambda'\), \(\mu'\), \(\nu'\), \(\iota''\), \(\varkappa''\), \(\ldots\) durch lineäre Gleichungen bestimmt werden.

Hieraus folgt \(P\), als der Durchschnitt der Geraden \(IK\) mit der Ebene \(LMN\):
\[P\equiv\iota iI+\varkappa kK\equiv\lambda lL+\mu mM+\nu nN,\]
und wenn man darin für \(iI\) und \(kK\) ihre durch \(aA\), \(bB\), \(cC\), \(dD\) ausgedrückten Werthe substituirt, und der Kürze willen
\[\iota\iota'+\varkappa\varkappa'=\varphi,\quad \iota\iota''+\varkappa\varkappa''=\chi,\quad \iota\iota'''+\varkappa\varkappa'''=\psi,\quad \iota\iota''''+\varkappa\varkappa''''=\omega\]
setzt:
\[P\equiv\varphi aA+\chi bB+\psi cC+\omega dD.\]

Sind demnach die Coefficienten \(\iota'\), \(\varkappa'\), \(\lambda'\), \(\mu'\), \(\nu'\), \(\iota''\), \(\varkappa''\), \(\ldots\) rational, so haben auch die Coefficienten \(\iota\), \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\), folglich auch \(\varphi\), \(\chi\), \(\psi\), \(\omega\) rationale Werthe. Sind folglich die Ausdrücke der fünf Puncte \(I\), \(K\), \(L\), \(M\), \(N\) von der im Lehrsatze angezeigten Form, so ist es auch der Ausdruck des neuen durch sie bestimmten Punctes \(P\). Nun kommt \NFolio{MB1}{260}aber diese Form den Ausdrücken der fünf Hauptpuncte
\[A,\ B,\ C,\ D,\ E\equiv aA+\ldots+dD\]
selbst zu (vergl. \Go{or-1.2-s201}{§. 201}); mithin auch den Ausdrücken aller daraus abgeleiteten Puncte, d. h. aller übrigen Puncte des Netzes.

\SecKey{1.2-s212}§. 212. \Sp{Zusätze}. \emph{a}) Jeder Punct der Geraden \(IK\), welcher zugleich ein Punct des Netzes ist, hat einen Ausdruck von der Form \(\iota iI+\varkappa kK\), wo \(\iota\) und \(\varkappa\) von einem Puncte zum anderen veränderlich und rational sind. Wir folgern hieraus, wie in \Go{or-1.2-s202}{§. 202}, \emph{a}:

\emph{Jedes in dem Netz im Raume sich bildende Doppelschnittsverhältniss ist rational.}

\emph{b}) Jeder in der Ebene \(LMN\) begriffene Punct des Netzes hat einen Ausdruck von der Form:
\[\lambda lL+\mu mM+\nu nN,\]
wo \(\lambda\), \(\mu\), \(\nu\) von einem Puncte des Netzes zum anderen veränderlich und rational sind. Durch geradlinige Verbindung irgend vier solcher Puncte müssen daher alle übrigen in die Ebene \(LMN\) fallenden Puncte des Netzes abgeleitet werden können (\Go{or-1.2-s204}{§. 204}); oder:

\emph{Das System von Geraden, in welchem eine Ebene eines Netzes im Raume von den übrigen Ebenen des Netzes geschnitten wird, bildet ein Netz in einer Ebene.}

\emph{c}) Sei noch
\[oO=o'aA+o''bB+o'''cC+o''''dD\]
ein Punct des Netzes im Raume, und daher \(o'\), \(\ldots\), \(o''''\) rational. Eliminirt man aus dieser Gleichung und den obigen Gleichungen für \(I\), \(K\), \(L\), \(M\) die Fundamentalpuncte \(A\), \(B\), \(C\), \(D\), so erhält man für \(O\) einen Ausdruck von der Form:
\[O\equiv\iota_{\prime}iI+\varkappa_{\prime}kK+\lambda_{\prime}lL+\mu_{\prime}mM,\]
wo \(\iota_{\prime}\), \(\ldots\), \(\mu_{\prime}\) rational sind; also einen Ausdruck, welcher den Puncten des Netzes zukommt, das aus den fünf Puncten \(I\), \(K\), \(L\), \(M\) und
\[N\equiv\iota iI+\varkappa kK+\lambda lL+\mu mM,\]
als Hauptpuncten, abgeleitet werden kann. (Vergl. \Go{or-1.2-s202}{§. 202}, \emph{b}.) Da nun, wie der folgende §. zeigen wird, nicht nur jeder Punct dieses Netzes seinem Ausdrucke nach von einer solchen Form ist, sondern auch umgekehrt jeder Punct von dieser Form zu dem Netze selbst gehört, so schliessen wir analog mit \Go{or-1.2-s204}{§. 204}:

\emph{Je fünf Puncte eines Netzes im Raume, von denen keine vier in einer Ebene liegen, können als die fünf Hauptpuncte betrachtet, und daraus alle übrigen Puncte durch fortgesetztes Legen von Ebenen gefunden werden.}

\SecKey{1.2-s213}\NFolio{MB1}{261}§. 213. \Sp{Lehrsatz}. Sind \(A\), \(B\), \(C\), \(D\) und
\[E\equiv aA+bB+cC+dD\]
fünf gegebene Puncte, von denen keine vier in einer Ebene liegen, so kann man zu jedem sechsten Puncte
\[P\equiv\varphi aA+\chi bB+\psi cC+\omega dD,\]
wenn \(\varphi\), \(\chi\), \(\psi\), \(\omega\) in rationalen Verhältnissen zu einander stehen, durch fortgesetzte Verbindung der fünf ersteren gelangen.

\Sp{Beweis}. Man lege die Ebene \(ABC\) und ziehe die Gerade \(DE\), welche jene im Puncte
\[D'\equiv aA+bB+cC\]
schneidet, so kann man nach \Go{or-1.2-s203}{§. 203} durch fortgesetzte Verbindung der vier Puncte \(A\), \(B\), \(C\), \(D'\) den Punct
\[\varphi aA+\chi bB+\psi cC\equiv Q\]
finden. Eben so erhält man in der Ebene \(ABD\) den Punct
\[C'\equiv aA+bB+dD,\]
als Durchschnitt dieser Ebene mit der Geraden \(CE\), und hieraus durch fortgesetzte Verbindung der vier Puncte \(A\), \(B\), \(D\), \(C'\) den Punct
\[\varphi aA+\chi bB+\omega dD\equiv R.\]
Zieht man nun die Geraden \(DQ\) und \(CR\), so werden sich diese in dem gesuchten Puncte
\[P\equiv\varphi aA+\chi bB+\psi cC+\omega dD\]
schneiden.

\SecKey{1.2-s214}§. 214. \Sp{Lehrsatz}. \emph{Sind \(A\), \(B\), \(C\), \(D\), \(E\) fünf gegebene Puncte, von denen keine vier in einer Ebene liegen, und ist \(P\) ein gegebener sechster, so kann man durch fortgesetzte Verbindung der fünf ersteren mit Ebenen einen Punct finden, der mit dem sechsten entweder zusammenfällt, oder von ihm um einen Abstand entfernt liegt, der kleiner ist als jeder gegebene.}

\Sp{Beweis}. Seien, \(A\), \(B\), \(C\), \(D\) zu Fundamentalpuncten genommen,
\[E\equiv aA+bB+cC+dD,\quad P\equiv pA+qB+rC+sD.\]

Man setze
\[\frac{p}{a}:\frac{q}{b}:\frac{r}{c}:\frac{s}{d}=\varphi:\chi:\psi:\omega,\]
so wird
\[P\equiv\varphi aA+\chi bB+\psi cC+\omega dD.\]
Sind nun die gegenseitigen Verhältnisse der Coefficienten \(\varphi\), \(\chi\), \(\psi\), \(\omega\) rational, so lässt sich (\Go{or-1.2-s213}{§. 213}) durch fortgesetzte Verbindung der Puncte \(A\), \(B\), \(C\), \(D\), \(E\) ein mit \(P\) zusammenfallender Punct finden.

\NFolio{MB1}{262}Sind aber diese Verhältnisse alle oder doch etliche derselben irrational, so beschreibe man um \(P\) mit dem gegebenen Abstande, als Halbmesser, eine Kugel, und um dieselbe eine sie einhüllende Kegelfläche, welche \(D\) zur Spitze hat. Diese Kegelfläche wird die Ebene \(ABC\) in einer Ellipse schneiden, --- den Fall ausgenommen, wo die Kugel von der durch \(D\) mit \(ABC\) parallel gelegten Ebene geschnitten oder berührt wird. Um aber auch in diesem Falle eine Ellipse zu erhalten, nehme man an der Stelle jener Kugel eine andere in ihr enthaltene Kugel, welche von der gedachten Ebene nicht geschnitten oder berührt wird. --- Man ziehe nun die Gerade \(DE\), welche die Ebene \(ABC\) im Puncte
\[aA+bB+cC\]
trifft, und es lässt sich, ganz so wie in \Go{or-1.2-s205}{§. 205}, darthun, dass es in der Ebene \(ABC\) innerhalb jener Ellipse Puncte giebt, in deren Ausdrücken,
\[zZ=\varphi'aA+\chi'bB+\psi'cC\]
\(\varphi'\), \(\chi'\), \(\psi'\) rational sind. Man verbinde einen solchen Punct \(Z\) mit \(D\) durch eine Gerade, so wird diese die Kugelfläche in zwei Puncten \(M\) und \(N\) schneiden, welche man
\[M\equiv mdD+zZ\text{ und }N\equiv ndD+zZ\]
setze. Sei nun \(\omega'\) eine zwischen \(m\) und \(n\) fallende rationale Zahl, so ist \(\omega'dD+zZ\) ein zwischen \(M\) und \(N\), folglich innerhalb der Kugel liegender Punct, folglich ein Punct, der von \(P\) um einen Abstand entfernt ist, welcher kleiner ist, als der gegebene. Zugleich aber ist der Ausdruck dieses Punctes
\[\omega'dD+zZ=\varphi'aA+\chi'bB+\psi'cC+\omega'dD,\]
wo \(\varphi'\), \(\chi'\), \(\psi'\), \(\omega'\) rationale Zahlen sind. Mithin kann dieser Punct zugleich durch fortgesetzte Verbindung der Puncte \(A\), \(B\), \(C\), \(D\), \(E\) gefunden werden.

\ShortRule
\Head{\HeadMark{1.2-h1194}{Von Vieleckschnittsverhältnissen}Von Vieleckschnittsverhältnissen.}
\SecKey{1.2-s215}§. 215. Bezeichnen \(A\), \(B\), \(\ldots\), \(aA+bB+\ldots\) die vier oder fünf Hauptpuncte eines Netzes in einer Ebene oder im Raume, und sind
\[iI=\iota'aA+\iota''bB+\ldots,\quad kK=\varkappa'aA+\varkappa''bB+\ldots,\]
wo \(\iota'\), \(\iota''\), \(\ldots\), \(\varkappa'\), \(\ldots\) rationale Zahlen vorstellen, irgend zwei andere Puncte des Netzes (\Go{or-fig-MB1_263.48}{Fig. 48}), so kann jeder in der Geraden \(IK\) enthaltene Punct des Netzes,
\NFolio{MB1}{263}\[P\equiv\iota iI+\varkappa kK,\]
oder einfacher
\[\equiv\iota iI+kK\]
gesetzt werden, wo \(\iota\) eine rationale Zahl ist (\Go{or-1.2-s202}{§. 202}, \emph{a} und \Go{or-1.2-s212}{§. 212}, \emph{a}). Wir zogen hieraus (ebendaselbst) den Schluss, dass jedes aus den Puncten eines Netzes entstehende Doppelschnittsverhältniss einen rationalen Werth haben müsse. Dieser Schluss lässt sich aber noch sehr verallgemeinern.

Denn sei
\[lL=\lambda'aA+\lambda''bB+\ldots\]
ein beliebiger dritter Punct des Netzes, also \(\lambda'\), \(\lambda''\), \(\ldots\) rational, so wird man auf gleiche Weise einen in die Gerade \(KL\) fallenden Netzpunct,
\[Q\equiv\varkappa kK+lL,\]
und einen in der Geraden \(LI\) begriffenen,
\[R\equiv\lambda lL+iI\]
setzen können, wo \(\varkappa\) und \(\lambda\) rational sind.

\Figs{\OneFig{MB1_263.48}{48}}
Werden nun diese Ausdrücke für \(P\), \(Q\), \(R\) in Proportionen aufgelöst, so kommt:
\[\frac{IP}{PK}=\frac{k}{\iota i},\quad \frac{KQ}{QL}=\frac{l}{\varkappa k},\quad \frac{LR}{RI}=\frac{i}{\lambda l},\]
und wenn man diese Proportionen zusammensetzt:
\[\frac{IP}{PK}\cdot\frac{KQ}{QL}\cdot\frac{LR}{RI}=\frac{1}{\iota\varkappa\lambda},\tag*{3]}\]
d. h. das Product aus den drei Verhältnissen, nach welchen die Seiten \(IK\), \(KL\), \(LI\) des Dreiecks \(IKL\) in \(P\), \(Q\), \(R\) geschnitten werden, und welches wir kurz ein \Sp{Dreieckschnittsverhältniss} nennen wollen, ist rational. Die einfachsten Beispiele hierzu sind die Sätze 1) und 2) in \Go{or-1.2-s198}{§. 198}.

Sei \(M\) noch irgend ein anderer Netzpunct, der, wenn das Netz im Raume enthalten ist, auch ausserhalb der Dreiecksebene \(IKL\) liegen kann. Seien ferner \(S\) und \(T\) zwei Netzpuncte, welche resp. in den Geraden \(LM\) und \(IM\) liegen, so wird, aus demselben Grunde wie vorhin, das Dreieckschnittsverhältniss
\[\frac{IR}{RL}\cdot\frac{LS}{SM}\cdot\frac{MT}{TI}\]
rational sein. Multiplicirt man dasselbe in das vorige, also Rationales mit Rationalem, so kommt
\NFolio{MB1}{264}\[\frac{IP}{PK}\cdot\frac{KQ}{QL}\cdot\frac{LS}{SM}\cdot\frac{MT}{TI},\tag*{4]}\]
d. i. das Verhältniss, zusammengesetzt aus den Verhältnissen, nach welchen die Seiten des Vierecks \(IKLM\) in \(P\), \(Q\), \(S\), \(T\) getheilt werden. Dieses Verhältniss, welches kurz ein \Sp{Viereckschnittsverhältniss} heissen kann, wird daher ebenfalls einen rationalen Werth haben.

Construirt man über der einen Seite dieses Vierecks, z. B. über \(MI\), ein neues Dreieck \(MNI\), dessen Spitze \(N\) wiederum ein Punct des Netzes ist, und nimmt in den Seiten desselben \(MN\) und \(NI\) zwei Netzpuncte \(U\) und \(V\), so erhellet nach derselben Schlussart die Rationalität des \Sp{Fünfeckschnittsverhältnisses}:
\[\frac{IP}{PK}\cdot\frac{KQ}{QL}\cdot\frac{LS}{SM}\cdot\frac{MU}{UN}\cdot\frac{NV}{VI};\tag*{5]}\]
und so fort bei Vielecken von noch mehreren Seiten. Wir stellen daher die allgemeine Erklärung auf:

\emph{Ein Vieleckschnittsverhältniss (ratio sectionalis polygonica) ist ein Verhältniss, zusammengesetzt aus den Verhältnissen, nach welchen bei einem ebenen oder nicht in einer Ebene enthaltenen Vielecke jede Seite, --- den Anfangs- und Endpunct derselben zum End- und Anfangspunct der anliegenden Seiten genommen, --- von einem beliebigen dritten in der Seite selbst oder in ihrer Verlängerung liegenden Puncte geschnitten wird.}

Und nun das Theorem:

\emph{Jedes Vieleckschnittsverhältniss, bei welchem sowohl die Spitzen des Vielecks, als die Schneidepuncte der Seiten Puncte eines Netzes in einer Ebene oder im Raume sind, hat einen rationalen Werth.}

\SecKey{1.2-s216}§. 216. \Sp{Zusätze}. \emph{a}) Als das einfachste Vieleckschnittsverhältniss ist das Doppelschnittsverhältniss zu betrachten. Schreibt man nämlich das Doppelschnittsverhältniss
\[\frac{AC}{CB}:\frac{AD}{DB}\]
unter der Form
\[\frac{AC}{CB}\cdot\frac{BD}{DA},\tag*{2]}\]
so ist es das Product aus den Verhältnissen, nach welchen die zwei Seiten \(AB\) und \(BA\) eines \Sp{Zweiecks}, erstere in \(C\), letztere in \(D\), geschnitten werden. Ein Doppelschnittsverhältniss könnte man daher auch ein \Sp{Zweieckschnittsverhältniss} nennen.

\NFolio{MB1}{265}\emph{b}) Die Rationalität eines in einem Netze sich bildenden Vieleckschnittsverhältnisses lässt sich sehr leicht auch dadurch beweisen, dass man es nach und nach auf ein in demselben Netze enthaltenes und folglich rationales Doppelschnitts- oder Zweieckschnittsverhältniss reducirt. Denn seien, wie vorhin, \(P\), \(Q\), \(R\) die Schneidepuncte der Seiten des Dreiecks \(IKL\). Man setze
\[IL\cdot PQ\equiv X,\]
so ist auch \(X\) ein Punct des Netzes, und nach \Go{or-1.2-s198}{§. 198}, 2:
\[\frac{IP}{PK}\cdot\frac{KQ}{QL}=-\frac{IX}{XL}.\]

Hierdurch aber reduciren sich die Vieleckschnittsverhältnisse 3], 4], 5], \(\ldots\) auf:
\[\begin{gathered} -\frac{IX}{XL}\cdot\frac{LR}{RI},\quad -\frac{IX}{XL}\cdot\frac{LS}{SM}\cdot\frac{MT}{TI},\\ -\frac{IX}{XL}\cdot\frac{LS}{SM}\cdot\frac{MU}{UN}\cdot\frac{NV}{VI}, \end{gathered}\]
also auf die Formen 2], 3], 4], \(\ldots\), von denen man nun auf gleiche Weise das zweite und die folgenden auf die Formen 2], 3], \(\ldots\), und mithin jedes, nach genugsam wiederholter Anwendung dieses Verfahrens, auf die Form 2], d. i. auf ein aus Netzpuncten gebildetes Doppelschnittsverhältniss bringen kann.

\emph{c}) In dem besonderen Falle, wo die Spitzen des Vielecks und folglich auch die Schneidepuncte in eine und dieselbe Gerade fallen, kann ein Vieleckschnittsverhältniss unmittelbar als ein Product aus Doppelschnittsverhältnissen ausgedrückt werden. Denn alsdann wird
\[\begin{aligned} \text{3]}\quad&=-\left(\frac{IP}{PK}\cdot\frac{KQ}{QI}\right)\left(\frac{IQ}{QL}\cdot\frac{LR}{RI}\right)\\ &=-(I,K,P,Q)(I,L,Q,R),\\ \text{4]}\quad&=\left(\frac{IP}{PK}\cdot\frac{KQ}{QL}\Sic{76}\right)\left(\frac{IQ}{QL}\cdot\frac{LS}{SI}\right)\left(\frac{IS}{SM}\cdot\frac{MT}{TI}\right)\\ &=(I,K,P,Q)(I,L,Q,S)(I,M,S,T); \end{aligned}\]
u. s. w.

\NFolio{MB1}{266}\Head{\HeadMark{1.2-h1208}{Siebentes Capitel. Von der Verwandtschaft der Collineation}Siebentes Capitel.\NL Von der Verwandtschaft der Collineation.}
\SecKey{1.2-s217}§. 217. Die in den ersten Capiteln des gegenwärtigen Abschnitts erklärten vier Verwandtschaften hatten sämmtlich dieses mit einander gemein, dass bei zwei in einer dieser Verwandtschaften stehenden Figuren, --- wenn anders nicht jede Figur bloss ein System von Puncten in einer Geraden war, --- jeder Geraden der einen Figur eine gerade, nicht krumme, Linie der anderen entsprach, und dass folglich bei Figuren im Raume jede Ebene der einen Figur, in der anderen Figur gleichfalls eine Ebene zur entsprechenden Fläche hatte. Zu dieser gemeinsamen Eigenthümlichkeit musste, wenn die Figuren einander affin heissen sollten, die Gleichheit der Verhältnisse zwischen sich entsprechenden Theilen der Ebene oder des Raums hinzukommen. Die Affinität war die allgemeinste Verwandtschaft, und es traten daher noch andere Bedingungen hinzu, wenn die Figuren einander gleich, oder ähnlich, oder beides zugleich sein sollten.

Gegenwärtig soll nun das sich Entsprechen gerader Linien (und Ebenen) als alleiniges Merkmal verwandter Figuren beibehalten, und somit eine Verwandtschaft aufgestellt werden, welche allgemeiner noch als die Affinität, ja die allgemeinste ist, nach welcher in dem Theile der Geometrie, welcher sich bloss mit Geraden und Ebenen beschäftigt, Figuren einander verwandt heissen können. (Bei einer noch allgemeineren Verwandtschaft, --- und deren lassen sich unendlich viele denken, --- wird einer Geraden eine Curve, und einer Ebene eine krumme Fläche entsprechen.)

Das Wesen dieser neuen Verwandtschaft besteht also darin, dass bei zwei ebenen oder körperlichen Räumen, jedem Puncte des einen Raums ein Punct in dem anderen Raume dergestalt entspricht, dass, wenn man in dem einen Raume eine beliebige Gerade zieht, von allen Puncten, welche von dieser Geraden getroffen werden (\emph{collineantur}), die entsprechenden Puncte in dem anderen Raume gleichfalls durch eine Gerade verbunden werden können.

Es ist deshalb diese Verwandtschaft die \Sp{Verwandtschaft der Collineation} genannt worden. Figuren, zwischen denen sie stattfindet, \NFolio{MB1}{267}heissen \Sp{collinear verwandte}, oder schlechthin \Sp{collineare Figuren}.

\SecKey{1.2-s218}§. 218. Die Art und Weise, nach der man die Puncte zweier Räume, bloss dem so eben erklärten Gesetze der Collineation gemäss, gegenseitig auf einander beziehen kann, erhellet ganz leicht aus den im vorigen Capitel entwickelten Eigenschaften der geometrischen Netze.

Denn, um mit ebenen Figuren den Anfang zu machen, so entspreche dem Puncte \(A\) (\Go{or-fig-MB1_267.49}{Fig. 49}) in der einen Ebene, der Punct \(A'\) in der anderen, dem \(B\) in der einen, der \(B'\) in der anderen, und folglich jedem Puncte in der Geraden \(AB\), ein gewisser Punct in der Geraden \(A'B'\). Sei ferner \(C\) ein ausserhalb \(AB\) befindlicher dritter Punct in der ersten Ebene, welchem man in der zweiten einen willkürlich ausserhalb \(A'B'\) genommenen Punct \(C'\) entsprechend setze, so wird wiederum jedem Puncte der Geraden \(AC\) und \(BC\) ein Punct in den resp. Geraden \(A'C'\) und \(B'C'\) entsprechen. Welcher Punct aber in den Linien \(A'B'\), \(A'C'\) oder \(B'C'\) irgend einem gegebenen in den Linien \(AB\), \(AC\) oder \(BC\) als entsprechend zugehöre, bleibt bis auf die Puncte \(A\), \(B\), \(C\), \(A'\), \(\ldots\) selbst noch unbestimmt. Man nehme daher willkürlich noch ein viertes Paar sich entsprechender Puncte, \(D\) und \(D'\), ausserhalb jener Geraden, und es werden die Puncte der Geraden \(A'D'\), \(B'D'\), \(C'D'\) ihre entsprechenden in den Geraden \(AD\), \(BD\), \(CD\) haben. Zugleich aber werden die Durchschnitte dieser Geraden mit den vorigen zu neuen Paaren sich entsprechender Puncte hinführen. Setzt man nämlich:
\[\begin{gathered} AD\cdot BC\equiv E,\quad BD\cdot AC\equiv F,\quad CD\cdot AB\equiv G,\\ A'D'\cdot B'C'\equiv E',\quad B'D'\cdot A'C'\equiv F',\quad C'D'\cdot A'B'\equiv G', \end{gathered}\]
so muss \(E'\), als gemeinschaftlicher Punct der Geraden \(A'D'\) und \(B'C'\), dem \(E\), als dem gemeinschaftlichen Puncte der Geraden \(AD\) \NFolio{MB1}{268}und \(BC\), und aus gleichem Grunde \(F'\) dem \(F\), und \(G'\) dem \(G\) entsprechen.

\Figs{\OneFig{MB1_267.49}{49}}
Man ziehe ferner die Geraden \(EF\), \(EG\), \(FG\) und \(E'F'\), \(E'G'\), \(F'G'\), und setze:
\[EF\cdot CD\equiv H,\quad EF\cdot AB\equiv I,\]
etc.,
\[E'F'\cdot C'D'\equiv H',\quad E'F'\cdot A'B'\equiv I',\]
etc., so sind \(H\) und \(H'\), \(I\) und \(I'\), etc. sich entsprechende Puncte.

Ganz so, wie im vorigen Capitel, lässt sich nun dieses Verbinden der immer neu entstehenden Durchschnittspuncte in beiden Ebenen ohne Ende fortsetzen, und somit eine unendliche Menge sich entsprechender Puncte finden.

Da man nun, vermöge \Go{or-1.2-s205}{§. 205}, durch fortgesetzte Verbindung von vier Puncten in einer Ebene durch gerade Linien zu jedem gegebenen fünften Puncte in derselben Ebene entweder unmittelbar, oder doch in sofern gelangen kann, dass man einen anderen findet, welcher von dem fünften um weniger, als um jeden gegebenen Abstand entfernt ist; so muss sich, nachdem die vier ersten Paare entsprechender Puncte \(A\) und \(A'\), \(\ldots\) nach Belieben bestimmt worden sind, für jeden Punct \(P\) der einen Ebene ein entsprechender \(P'\) in der anderen angeben lassen; dergestalt nämlich, dass man dieselbe Operation des Ziehens gerader Linien, durch welche man, von \(A\), \(B\), \(C\), \(D\) ausgehend, zu \(P\) zu gelangen im Stande ist, in der anderen Ebene, von \(A'\), \(B'\), \(C'\), \(D'\) ausgehend, wiederholt.

\SecKey{1.2-s219}§. 219. Jeder Punct \(P\), den man durch fortgesetzte Verbindung der vier Puncte
\[A,\ B,\ C\text{ und }D\equiv aA+bB+cC\]
findet, hat nach \Go{or-1.2-s201}{§. 201} einen Ausdruck von der Form:
\[\varphi aA+\chi bB+\psi cC,\]
wo \(\varphi\), \(\chi\), \(\psi\) bloss von der Art und Weise der fortgesetzten Verbindung und nicht zugleich von \(a\), \(b\), \(c\) abhängige Coefficienten sind. Dem so eben Gesagten zufolge wird daher,
\[D'\equiv a'A'+b'B'+c'C'\]
gesetzt,
\[P'\equiv\varphi a'A'+\chi b'B'+\psi c'C'\]
sein, wo \(\varphi\), \(\chi\), \(\psi\) dieselben Werthe, als in dem Ausdrucke für \(P\), haben. Da nun auch umgekehrt jeder Punct der Ebene \(ABC\),
\[\equiv\varphi aA+\chi bB+\psi cC\] \NFolio{MB1}{269}gesetzt und nach Angabe der Werthe von \(\varphi\), \(\chi\), \(\psi\) durch blosses Ziehen gerader Linien gefunden werden kann, nur mit der Bemerkung, dass, wenn die Verhältnisse dieser Coefficienten irrational sind, die Anzahl der zu ziehenden Linien unendlich wird, so lassen sich bei der Collineationsverwandtschaft ebener Figuren, entsprechende Puncte auch folgendergestalt barycentrisch definiren:

Werden vier beliebigen Puncten \(A\), \(B\), \(C\), \(D\) der einen Ebene, von denen keine drei in einer Geraden liegen, vier beliebige Puncte \(A'\), \(B'\), \(C'\), \(D'\) unter der nämlichen Bedingung in der anderen Ebene entsprechend angenommen, so entspricht jedem anderen Puncte \(P\) in der ersten Ebene der Punct \(P'\) in der zweiten, wenn,
\[\begin{aligned} D&\equiv aA+bB+cC,&\quad P&\equiv pA+qB+rC,\\ D'&\equiv a'A'+b'B'+c'C',&\quad P'&\equiv p'A'+q'B'+r'C' \end{aligned}\]
gesetzt, sich verhalten:
\[\frac{p}{a}:\frac{q}{b}:\frac{r}{c}=\frac{p'}{a'}:\frac{q'}{b'}:\frac{r'}{c'}(=\varphi:\chi:\psi).\]

Man kann daher auch sagen: in dem allgemeinen Ausdrucke eines Punctes,
\[\varphi aA+\chi bB+\psi cC,\]
sind für eine und dieselbe Ebene \(A\), \(B\), \(C\), \(a\), \(b\), \(c\) constant, und von einem Puncte der Ebene zum anderen \(\varphi\), \(\chi\), \(\psi\) veränderlich; dagegen von einer Ebene zur anderen \(A\), \(B\), \(C\), \(a\), \(b\), \(c\) veränderlich, und für sich entsprechende Puncte verschiedener Ebenen \(\varphi\), \(\chi\), \(\psi\) constant.

\SecKey{1.2-s220}§. 220. \Sp{Zusätze}. \emph{a}) Hat man die vier Paare sich entsprechender Puncte \(A\) und \(A'\), \(B\) und \(B'\), \(C\) und \(C'\), \(D\) und \(D'\) festgesetzt, so wird jedem anderen Puncte \(P\) der Ebene \(ABC\) ein Punct \(P'\), und nur einer, in der Ebene \(A'B'C'\) entsprechen. Denn mit den Puncten \(A\), \(B\), \(C\), \(D\), \(P\) sind die Verhältnisse \(a:b:c\) und \(\varphi:\chi:\psi\), und mit den Puncten \(A'\), \(B'\), \(C'\), \(D'\) die Verhältnisse \(a':b':c'\) gegeben; folglich sind auch in dem Ausdrucke für \(P'\) die Verhältnisse \(\varphi a':\chi b':\psi c'\), und mithin \(P'\) selbst, unzweideutig bestimmt.

\emph{b}) Ist in den Ausdrücken zweier sich entsprechender Puncte,
\[\varphi aA+\chi bB+\psi cC\text{ und }\varphi a'A'+\chi b'B'+\psi c'C',\]
die Summe der Coefficienten des einen
\[\varphi a+\chi b+\psi c=0,\]
so folgt daraus nicht, dass auch
\[\varphi a'+\chi b'+\psi c'=0\]
ist. Einem unendlich entfernten Puncte der einen Ebene, d. h. einem \NFolio{MB1}{270}solchen, der als der Durchschnitt zweier Parallelen anzusehen ist, wird daher im Allgemeinen nicht ebenfalls ein unendlich entfernter in der anderen Ebene entsprechen; und umgekehrt kann es der Fall sein, dass von den Geraden, welche sich in der einen Ebene in \(P\) schneiden, die entsprechenden Geraden in der anderen Ebene einander parallel laufen.

\emph{c}) Bezeichnen \(\varphi\), \(\chi\), \(\psi\) gegebene Functionen einer Veränderlichen, so sind
\[\varphi aA+\chi bB+\psi cC\text{ und }\varphi a'A'+\chi b'B'+\psi c'C'\]
die Ausdrücke zweier sich entsprechenden Linien. Da sich die Coefficienten dieser Ausdrücke nur durch die Verschiedenheit der in \(\varphi\), \(\chi\), \(\psi\) multiplicirten Constanten unterscheiden, so erhellet, dass auch bei der Collineationsverwandtschaft die Ordnung der Linien sich nicht ändert. Wie schon die in \Go{or-1.2-s217}{§. 217} gegebene Erklärung verlangt, entspricht daher einer Geraden eine Gerade. Ferner wird die einer Linie von der zweiten, dritten, etc. Ordnung entsprechende Linie ebenfalls von der zweiten, dritten, etc. Ordnung sein. Einer gegebenen Ellipse kann aber nicht nur jede andere Ellipse, wie bei der Affinität (\Go{or-1.2-s173}{§. 173}), sondern auch jede Hyperbel und jede Parabel entsprechen, oder mit anderen Worten: sämmtliche drei Arten von Kegelschnitten sind collinear verwandt. Dies erhellet sogleich daraus, dass sich jedes Kegelschnittes Ausdruck auf die einfache Form
\[aA+bvB+cv^{2}C\]
bringen lässt (\Go{or-1.1-s61}{§. 61}, IV), bei der Collineationsverwandtschaft aber nicht nur die Puncte \(A\), \(B\), \(C\), sondern auch die Coefficienten \(a\), \(b\), \(c\) von einer Figur zur anderen veränderlich sind.

\SecKey{1.2-s221}§. 221. In dem allgemeinen Ausdrucke
\[\varphi aA+\chi bB+\psi cC\]
eines Punctes, welcher dem aus den vier Hauptpuncten
\[A,\ B,\ C\text{ und }aA+bB+cC\]
entspringenden ebenen Netze zugehörte, standen \(\varphi\), \(\chi\), \(\psi\) in rationalen Verhältnissen zu einander, und alle anderen bei dem Netze als rational erwiesenen Verhältnisse waren es deshalb, weil sie, als rationale Functionen solcher Verhältnisse, wie \(\varphi:\chi:\psi\), dargestellt werden konnten. Bei der gegenwärtigen Untersuchung, welche sich nicht bloss auf die Netzpuncte, sondern auch auf alle anderen Puncte der Ebene erstreckt, sind nun zwar die Verhältnisse \(\varphi:\chi:\psi\) nicht mehr rational, zeichnen sich aber dadurch aus, dass sie von einer Ebene zur anderen ihre Werthe behalten. Wir können folglich den \NFolio{MB1}{271}Schluss machen, dass alle bei dem Netz als rational erwiesenen Verhältnisse gegenwärtig von einer Ebene zur anderen constant sind. Dies berechtigt uns weiter zu nachstehenden Folgerungen:

1) Nach \Go{or-1.2-s204}{§. 204} können je vier Puncte \(I\), \(K\), \(L\), \(M\) eines ebenen Netzes, von denen keine drei in einer Geraden liegen, als Hauptpuncte genommen werden; oder mit anderen Worten: ist
\[M\equiv iI+kK+lL,\]
und wird irgend ein anderer Punct des Netzes
\[P\equiv\iota iI+\varkappa kK+\lambda lL\]
gesetzt, so sind die Verhältnisse \(\iota:\varkappa:\lambda\) rational. Bezeichnen daher \(I\), \(\ldots\), \(M\), \(P\) überhaupt fünf Puncte einer Ebene, und sind \(I'\), \(\ldots\), \(M'\), \(P'\) die ihnen entsprechenden in einer collinearen Figur, so muss, wenn
\[M'\equiv i'I'+k'K'+l'L'\]
gesetzt wird,
\[P'\equiv\iota i'I'+\varkappa k'K'+\lambda l'L'\]
sein. Sind folglich zwei Figuren nach der in \Go{or-1.2-s219}{§. 219} gegebenen Erklärung collinear verwandt, so sind sie dies nicht bloss in Bezug auf ein bestimmtes System von vier Paaren sich entsprechender Puncte (\(A\) und \(A'\), \(\ldots\), \(D\) und \(D'\)), sondern können auch auf jedes andere System dieser Art (\(I\) und \(I'\), \(\ldots\), \(M\) und \(M'\)) als collineare Figuren bezogen werden.

Systeme, deren jedes nur aus vier Puncten in einer Ebene besteht, lassen sich stets als collinear verwandt betrachten, --- eben so, wie alle Dreiecke einander affin, und alle Systeme von bloss zwei Puncten einander ähnlich sind.

2) Wir haben in \Go{or-1.2-s202}{§. 202}, \emph{a} gesehen, dass alle Doppelschnittsverhältnisse eines ebenen Netzes rational sind, und schliessen daraus, dass Doppelschnittsverhältnisse zwischen sich entsprechenden Puncten collinearer Figuren gleiche Werthe haben. Sind also \(A\), \(B\), \(C\), \(D\) vier Puncte der einen Figur, welche in einer Geraden liegen, und \(A'\), \(\ldots\), \(D'\) die ihnen entsprechenden und daher gleichfalls in einer Geraden begriffenen Puncte der anderen Figur, so ist
\[(A,B,C,D)=(A',B',C',D');\]
und überhaupt, sind \(A\), \(\ldots\), \(F\) beliebige sechs Puncte der einen Figur, und \(A'\), \(\ldots\), \(F'\) die ihnen entsprechenden der anderen, so ist (\Go{or-1.2-s190}{§. 190}):
\[(A,B,CD,EF)=(A',B',C'D',EF'\Sic{77}).\]

Man setze
\[AB\cdot CD\equiv M,\quad AB\cdot EF\equiv N,\] \NFolio{MB1}{272}so verhält sich:
\[\begin{aligned} AM:BM&=ACD:BCD,\\ AN:BN&=AEF:BEF; \end{aligned}\]
(vergl. den Beweis zu \Go{or-1.2-s188}{§. 188}), folglich ist
\[(A,B,CD,EF)=(A,B,M,N)=\frac{ACD}{CDB}:\frac{AEF}{EFB},\]
und wir können unsern Satz allgemein verständlich so ausdrücken:

\emph{Werden die Puncte zweier Ebenen dergestalt auf einander bezogen, dass je drei Puncten der einen Ebene, welche in einer Geraden liegen, in der anderen Ebene drei gleichfalls in einer Geraden begriffene Puncte entsprechen: so ist, wenn \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) beliebige sechs Puncte der einen Ebene bezeichnen, das Verhältniss zwischen den Dreiecken}
\[\frac{ACD}{CDB}:\frac{AEF}{EFB}\]
\emph{dem eben so aus den entsprechenden sechs Puncten der anderen Ebene gebildeten Verhältnisse gleich.}

Von den zwei Gliedern, woraus dieses Verhältniss zusammengesetzt ist, und welche gleichfalls Verhältnisse sind, ist bei affinen Figuren schon jedes Glied für sich, wie \(ACD:CDB\), --- und von den zwei Gliedern dieses letzteren Verhältnisses, bei gleichen Figuren, ebenfalls jedes für sich, wie \(ACD\), --- von der einen Figur zur anderen constant. Dieselbe Bemerkung wird sich bei collinearen Figuren im Raume und in geraden Linien wiederholen lassen, und man kann daher die Affinität als eine eben so specielle Art der Collineationsverwandtschaft betrachten, als es die Gleichheit von der Affinität war.

3) Vermöge \Go{or-1.2-s215}{§. 215} sind auch alle Vieleckschnittsverhältnisse zwischen sich entsprechenden Puncten collinearer Figuren einander gleich.

Vieleckschnittsverhältnisse können, eben so wie vorhin die Doppelschnittsverhältnisse, auch durch Verhältnisse zwischen Dreiecken dargestellt werden. Man habe z. B. das Dreieckschnittsverhältniss:
\[\frac{BN}{NC}\cdot\frac{CO}{OA}\cdot\frac{AP}{PB}=\Delta,\]
wo also \(N\) mit \(B\) und \(C\), \(O\) mit \(C\) und \(A\), \(P\) mit \(A\) und \(B\) in Geraden liegen. Man ziehe in der Ebene des Dreiecks durch \(N\), \(O\), \(P\) willkürlich drei andere Gerade und nehme in diesen nach Belieben die Puncte \(D\), \(E\); \(F\), \(G\); \(H\), \(I\); so dass
\[BC\cdot DE\equiv N,\quad CA\cdot FG\equiv O,\quad AB\cdot HI\equiv P.\]

\NFolio{MB1}{273}Da nun alsdann
\[BN:NC=-BDE:DEC,\]
etc., so wird
\[\Delta=-\frac{BDE}{DEC}\cdot\frac{CFG}{FGA}\cdot\frac{AHI}{HIB}.\]

Dass dieses Verhältniss, bei welchem \(A\), \(\ldots\), \(I\) beliebige neun Puncte der Ebene sein können, dem auf gleiche Art aus den entsprechenden Puncten einer collinearen Figur zusammengesetzten Verhältnisse gleich sei, lässt sich auch dadurch sehr leicht beweisen, dass man es, eben so wie in \Go{or-1.2-s216}{§. 216}, \emph{c} die Vieleckschnittsverhältnisse zwischen Puncten in einer Geraden, in ein Product aus Doppelschnittsverhältnissen zerlegt. Es wird nämlich
\[\begin{aligned} \Delta&=-\frac{BDE}{DEC}\cdot\frac{CFG}{FGB}\cdot\frac{BFG}{FGA}\cdot\frac{AHI}{HIB}\\ &=-(B,C,DE,FG)(B,A,FG,HI). \end{aligned}\]
Eben so kann man auch bei Viereckschnittsverhältnissen, u. s. w. verfahren.

4) Die Collineationsverwandtschaft ebener Figuren bestand nach \Go{or-1.2-s219}{§. 219} in der Beständigkeit der Verhältnisse \(\varphi:\chi:\psi\) für jedes Paar sich entsprechender Puncte. Auch diese Verhältnisse können geometrisch nicht anders, als durch Doppelschnittsverhältnisse dargestellt werden. Denn aus
\[D\equiv aA+bB+cC\text{ und }P\equiv\varphi aA+\chi bB+\psi cC\]
folgt
\[a:b=-BCD:CDA\]
und
\[\varphi a:\chi b=-BCP;\Sic{78}CPA,\]
mithin
\[\varphi:\chi=(B,A,CP,CD)=(A,B,CD,CP),\]
und eben so
\[\chi:\psi=(B,C,AD,AP).\]

Man kann folglich die Verwandtschaft der Collineation auch geradezu durch die Gleichheit der Doppelschnittsverhältnisse definiren, so dass nämlich zwei ebene Figuren einander collinear sind, wenn jedes Verhältniss von der Form
\[\frac{ACD}{CDB}:\frac{AEF}{EFB}\]
bei der einen Figur dem eben so aus den entsprechenden Puncten der anderen Figur gebildeten Verhältnisse gleich ist.

\SecKey{1.2-s222}§. 222. Die Verwandtschaft der Collineation zwischen Figuren im Raume besteht, eben so wie bei ebenen Figuren, in dem gegenseitigen \NFolio{MB1}{274}Entsprechen gerader Linien (\Go{or-1.2-s217}{§. 217}). Dass auch jeder Ebene des einen Raums eine ebene Fläche in dem anderen entspricht, ist eine nothwendige Folge hiervon. Denn, sind \(A\), \(B\), \(C\), \(D\) vier in einer Ebene begriffene Puncte des einen Raums, und \(E\) der unter dieser Voraussetzung stattfindende Durchschnitt von \(AB\) und \(CD\), sind ferner \(A'\), \(\ldots\), \(E'\) die diesen fünf Puncten im anderen Raume entsprechenden Puncte, so werden auch \(A'\), \(B'\), \(E'\) und \(C'\), \(D'\), \(E'\) in Geraden, und folglich \(A'\), \(B'\), \(C'\), \(D'\) in einer Ebene liegen.

Zur deutlichen Darstellung dieses collinearen, von jeder anderen Bedingung freien Entsprechens aller in zwei Räumen\Fn{Da jeder dieser Räume unbegrenzt gedacht werden muss, und es gleichwohl nur \Sp{einen} unendlichen Raum giebt, so hat man sich die beiden Räume einander durchdringend vorzustellen, wie zwei in einander fallende unendliche Ebenen oder gerade Linien, so dass jeder Punct die Vereinigung zweier Puncte ist, von denen der eine dem einen und der andere dem anderen Raume zugehört.} enthaltenen Puncte, und zur Entwickelung der übrigen hierbei vorkommenden Relationen wird uns wiederum das geometrische Netz dienen.

Denn seien \(A\), \(B\), \(C\), \(D\) vier beliebige Puncte, welche nicht in einer Ebene liegen. Man verbinde sie zu dreien durch Ebenen, so schneiden sich diese zu dreien nur in den vier Puncten selbst, und es wird mithin durch sie allein kein anderer Punct bestimmt. Kommt aber noch ein fünfter Punct \(E\) hinzu, der mit keinen dreien der vier ersteren in einer Ebene liegt, so kann man nach \Go{or-1.2-s214}{§. 214} durch fortgesetzte Verbindung des nunmehrigen Systems von fünf Puncten nicht nur eine unendliche Menge neuer Puncte erhalten, sondern auch zu jedem gegebenen sechsten Puncte \(P\) entweder vollkommen gelangen, oder doch einen anderen finden, welcher dem \(P\) unendlich nahe liegt und sich daher als mit \(P\) identisch betrachten lässt.

Seien nun \(A'\), \(B'\), \(C'\), \(D'\), \(E'\) fünf andere Puncte, von denen ebenfalls keine vier in einer Ebene liegen. Man setze sie den fünf vorigen der Reihe nach entsprechend, \(A'\) dem \(A\), \(B'\) dem \(B\), u. s. w., und denke sich dieselben eben so zu dreien durch Ebenen verbunden und diese Verbindung auf dieselbe Weise fortgesetzt, auf welche man, von \(A\), \(B\), \(C\), \(D\), \(E\) anfangend, zu \(P\) gelangen konnte, so wird der eben so aus \(A'\), \(B'\), \(C'\), \(D'\), \(E'\) erhaltene Punct, welcher \(P'\) heisse, der dem \(P\) entsprechende sein. Und somit ist klar, dass, nach Festsetzung der fünf Puncte \(A\), \(\ldots\), \(E\) in dem einen, und der fünf ihnen entsprechenden \(A'\), \(\ldots\), \(E'\) in dem anderen Raume, für jeden sechsten Punct des einen Raums ein, der Collineationsverwandtschaft \NFolio{MB1}{275}gemäss, entsprechender sechster in dem anderen Raume sich angeben lassen muss.

\SecKey{1.2-s223}§. 223. Sei, wie in \Go{or-1.2-s211}{§. 211},
\[E\equiv aA+bB+cC+dD,\quad P\equiv\varphi aA+\chi bB+\psi cC+\omega dD,\]
so sind die Verhältnisse der Coefficienten \(\varphi\), \(\chi\), \(\psi\), \(\omega\) bloss von der Art und Weise abhängig, auf welche man von \(A\), \(\ldots\), \(E\) durch fortgesetzte Verbindung mit Ebenen zu \(P\) kommen kann. Setzt man demnach in dem anderen Raume,
\[E'\equiv a'A'+b'B'+c'C'+d'D',\]
so wird der dem \(P\) entsprechende Punct
\[P'\equiv\varphi a'A'+\chi b'B'+\psi c'C'+\omega d'D'\]
sein. Ganz so wie in \Go{or-1.2-s219}{§. 219}, lassen sich daher collinear verwandte Systeme von Puncten im Raume auch dadurch erklären, dass in dem allgemeinen Ausdrucke eines Punctes,
\[\varphi aA+\chi bB+\psi cC+\omega dD,\]
die Puncte \(A\), \(B\), \(C\), \(D\) und Coefficientenverhältnisse \(a:b:c:d\) nur für ein und dasselbe System beständig sind, die Verhältnisse aber zwischen den Coefficienten \(\varphi\), \(\chi\), \(\psi\), \(\omega\) nur für sich entsprechende Puncte verschiedener Systeme ungeändert bleiben.

\SecKey{1.2-s224}§. 224. \Sp{Zusätze}. \emph{a}) Aus dieser Erklärung der Collineationsverwandtschaft durch barycentrische Formeln fliesst eben so, wie in \Go{or-1.2-s220}{§. 220}, \emph{a} und \emph{b}, dass, nachdem die den fünf Puncten \(A\), \(\ldots\), \(E\) entsprechenden fünf \(A'\), \(\ldots\), \(E'\) gewählt worden sind, jedem sechsten Puncte des einen Systems nicht mehr als ein Punct im anderen entsprechen kann, dass aber wohl von zwei sich entsprechenden Puncten der eine ein unendlich entfernter sein kann, ohne dass es deshalb auch der andere ist.

\emph{b}) Sind \(\varphi\), \(\chi\), \(\psi\), \(\omega\) Functionen einer oder zweier Veränderlichen, so stellen
\[\varphi aA+\chi bB+\psi cC+\omega dD\text{ und }\varphi a'A'+\chi b'B'+\psi c'C'+\omega d'D'\]
zwei collinear verwandte Linien im Raume oder Flächen vor, die daher, nach derselben Schlussart, wie in \Go{or-1.2-s220}{§. 220}, \emph{c} immer von einerlei Ordnung sind. Uebereinstimmend mit dem Vorigen, entspricht daher einer Geraden eine Gerade, einer Ebene eine Ebene, folglich einem Systeme gerader Linien in einer Ebene ein System von Geraden, welche ebenfalls in einer Ebene begriffen sind. Schneiden sich mehrere Gerade der einen Figur in einem und demselben Puncte, so thun dasselbe die entsprechenden Geraden der anderen \NFolio{MB1}{276}Figur, können sich aber auch parallel sein, und umgekehrt entspricht einem Systeme paralleler Geraden ein System von Geraden, die sich im Allgemeinen in einem Puncte schneiden. Einem Systeme von Ebenen, welche sich in Parallelen schneiden, wird im Allgemeinen ein System von Ebenen entsprechen, welche durch einen und denselben Punct gehen, und einem Systeme paralleler Ebenen ein System von Ebenen, welche sich in einer gemeinschaftlichen Geraden schneiden.

\emph{c}) Was die Flächen der zweiten Ordnung betrifft, so sind diese nicht eben so, wie die Linien der zweiten Ordnung, sämmtlich einander collinear, sondern zerfallen in dieser Hinsicht in zwei Arten, von denen die eine das Ellipsoid, das elliptische Hyperboloid und das elliptische Paraboloid, die andere das hyperbolische Hyperboloid und das hyperbolische Paraboloid in sich begreift.

Um dieses zu zeigen, bringe man zuvor den allgemeinen Ausdruck dieser Flächen
\[A+tB+uC+(it^{2}+ktu+lu^{2})D\]
(\Go{or-1.1-s110}{§. 110}) auf eine etwas einfachere Form, indem man den Coefficienten von \(D\)
\[=\frac{1}{4i}(2it+ku)^{2}+\frac{1}{4i}(4il-k^{2})u^{2}\]
als das Aggregat zweier Quadrate darstellt. Man setze zu dem Ende
\[2it+ku=2ix,\]
eliminire damit \(t\), nehme hierauf
\[C_{\prime}\equiv 2iC-kB\]
statt \(C\) zum Fundamentalpuncte und setze noch
\[(2i-k)u=2iy\]
und
\[\EqKey{or-eq-1246-1}(4il-k^{2})i=(2i-k)^{2}m;\tag*{1)}\]
so erhält man den Ausdruck:
\[A+xB+yC_{\prime}+(ix^{2}+my^{2})D.\tag*{I)}\]

Der Ausdruck einer damit collinear verwandten Fläche ist:
\[aA'+bxB'+cyC'+d(ix^{2}+my^{2})D',\]
oder einfacher, wenn man
\[bx=av,\quad cy=aw\]
und
\[\EqKey{or-eq-1247-2}adi=b^{2}i',\quad adm=c^{2}m'\tag*{2)}\]
setzt,
\[A'+vB'+wC'+(i'v^{2}+m'w^{2})D\Sic{79}.\tag*{II)}\]

\NFolio{MB1}{277}Aus den Gleichungen \Go{or-eq-1247-2}{2)} folgt nun unmittelbar, dass, wegen der willkürlich zu bestimmenden \(a\), \(b\), \(c\), \(d\), zwischen den Constanten \(i\) und \(m\) im Ausdrucke I) und den Constanten \(i'\) und \(m'\) in II) nur insofern eine Beziehung stattfindet, als die Verhältnisse \(i:m\) und \(i':m'\) einerlei Zeichen haben müssen; dass hingegen \(i'\) und \(m'\) absolut genommen von \(i\) und \(m\) ganz unabhängig sind. Nach \Go{or-eq-1246-1}{1)} ist aber das Zeichen von \(i:m\) einerlei mit dem Zeichen von \(4il-k^{2}\), und letzteres für die vorhin genannten Flächen der ersten Art positiv, für die der zweiten Art negativ (\Go{or-1.1-s110}{§. 110}). Es sind mithin alle Flächen der ersten Art unter sich, und eben so alle Flächen der zweiten Art unter sich collinear verwandt. (Vergl. die \Sp{Anmerkung} zu \Go{or-1.2-s179}{§. 179}.)

\SecKey{1.2-s225}§. 225. Die in \Go{or-1.2-s221}{§. 221} gemachte Schlussfolge, wonach alle diejenigen Verhältnisse, welche beim Netze rationale Werthe hatten, zwischen sich entsprechenden Puncten collinearer Figuren einander gleich waren, findet auch hier vollkommene Anwendung, und wir erhalten damit folgende, den dortigen ganz analoge Resultate.

1) Die in \Go{or-1.2-s223}{§. 223} gegebene Erklärung collinear verwandter Figuren im Raume beschränkt sich nicht auf ein bestimmtes System von fünf Paaren sich entsprechender Puncte. --- Findet zwischen \(P\) und \(P'\) auf \(A\) und \(A'\), \(\ldots\), \(E\) und \(E'\) bezogen, die dort bemerkte Relation statt, so wird eine Relation derselben Art auch bestehen, wenn man \(P\) und \(P'\) auf irgend fünf andere Paare sich entsprechender Puncte bezieht (\Go{or-1.2-s212}{§. 212}, \emph{c}).

Zwischen Systemen, deren jedes nur fünf Puncte im Raume ausmachen, ist noch keine dergleichen Relation, und folglich immer Collineationsverwandtschaft vorhanden.

2) Alle Doppelschnittsverhältnisse (\Go{or-1.2-s212}{§. 212}, \emph{a}) und Vieleckschnittsverhältnisse (\Go{or-1.2-s215}{§. 215}) zwischen sich entsprechenden Puncten collinearer Figuren im Raume haben gleiche Werthe. Sind also \(A\), \(\ldots\), \(H\) irgend 8 Puncte der einen Figur, und \(A'\), \(\ldots\), \(H'\) die ihnen entsprechenden in der anderen, so ist (\Go{or-1.2-s196}{§. 196}, \emph{b})
\[(A,B,CDE,FGH)=(A',B',C'D'E',F'G'H').\]
Man setze
\[E\equiv aA+bB+cC+dD\text{ und }AB\cdot CDE\equiv M,\]
so ist
\[M\equiv aA+bB,\]
folglich \(AM:MB\), oder das Verhältniss, nach welchem die Gerade \(AB\) von der Ebene \(CDE\) geschnitten wird,
\[=b:a=CDEA:BCDE;\] \NFolio{MB1}{278}und auf eben die Art findet sich, wenn man
\[AB\cdot FGH\equiv N\]
setzt,
\[AN:NB=FGHA:BFGH.\]
Hierdurch wird
\[(A,B,CDE,FGH)=\frac{ACDE}{CDEB}:\frac{AFGH}{FGHB},\]
und man bekommt folgenden Satz:

\emph{Werden alle Puncte zweier Räume dergestalt auf einander bezogen, dass von je drei Puncten des einen Raums, welche in einer Geraden sind, die entsprechenden Puncte des anderen Raumes gleichfalls in einer Geraden liegen, so ist das Verhältniss der Pyramiden}
\[\frac{ACDE}{CDEB}:\frac{AFGH}{FGHB}\]
\emph{aus irgend acht Puncten \(A\), \(\ldots\), \(H\) des einen Raums, dem eben so aus den entsprechenden acht Puncten des anderen Raums gebildeten Verhältnisse gleich.}

3) In Betreff der Vieleckschnittsverhältnisse ist noch zu bemerken, dass diese sich gleichfalls, wie die Doppelschnittsverhältnisse, durch Verhältnisse zwischen Pyramiden ausdrücken lassen. Setzt man z. B. bei dem in \Go{or-1.2-s221}{§. 221}, 3 mit \(\Delta\) bezeichneten Dreieckschnittsverhältnisse:
\[N\equiv BC\cdot DEF,\quad O\equiv CA\cdot GHI,\quad P\equiv AB\cdot KLM,\]
so wird
\[BN:NC=BDEF:DEFC,\]
etc., und daher
\[\Delta=\frac{BDEF}{DEFC}\cdot\frac{CGHI}{GHIA}\cdot\frac{AKLM}{KLMB}.\]
Auch kann ein solches Verhältniss, eben so wie dort, in Doppelschnittsverhältnisse zerlegt werden; man hat nämlich:
\[\begin{aligned} \Delta&=-\frac{BDEF}{DEFC}\cdot\frac{CGHI}{GHIB}\cdot\frac{AKLM}{KLMB}\Sic{80}\\ &=-(B,C,DEF,GHI)(B,A,GHI,KLM). \end{aligned}\]

4) Die Verwandtschaft der Collineation kann endlich, wie bei ebenen Figuren, so auch bei Figuren im Raume durch die Gleichheit aller Doppelschnittsverhältnisse zwischen sich entsprechenden Puncten erklärt werden, indem auch hier die in der Erklärung \Go{or-1.2-s223}{§. 223} als von einer Figur zur anderen constant bemerkten Verhältnisse \NFolio{MB1}{279}\(\varphi:\chi:\psi:\omega\) geometrisch durch Doppelschnittsverhältnisse sich darstellen lassen. So findet man
\[\varphi:\chi=(A,B,CDE,CDP),\]
etc.

\SecKey{1.2-s226}§. 226. Die Vollständigkeit erfordert es, noch über die Collineationsverwandtschaft solcher Systeme von Puncten Einiges hinzuzufügen, deren jedes bloss in einer Geraden enthalten ist. Weil aus Puncten, die in einer und derselben Geraden liegen, ein Netz zu construiren unmöglich ist, so kann eine Erklärung, derjenigen analog, nach welcher sich bei Systemen in Ebenen und im Raume gerade Linien gegenseitig entsprachen, in diesem Falle zwar nicht gegeben werden. So wie aber bei zwei sich entsprechenden geraden Linien in zwei ebenen oder körperlichen Räumen, jedes Doppelschnittsverhältniss der einen Linie dem Doppelschnittsverhältniss zwischen den entsprechenden Puncten der anderen Linie gleich war, so wird man auch bei zwei isolirten Geraden die Collineationsverwandtschaft ihrer Puncte in die Gleichheit der Doppelschnittsverhältnisse zu setzen haben.

Sind demnach \(A\), \(B\), \(C\), \(D\), \(\ldots\) mehrere Puncte der einen Geraden, und \(A'\), \(B'\), \(\ldots\) die entsprechenden Puncte der anderen, so ist bei der Collineationsverwandtschaft dieser zwei Systeme
\[(A,B,C,D)=(A',B',C',D'),\]
etc., oder, was dasselbe ausdrückt: setzt man, auf \(A\), \(B\) als Fundamentalpuncte des einen und \(A'\), \(B'\) als Fundamentalpuncte des anderen Systems bezogen,
\[C\equiv aA+bB,\quad C'\equiv a'A'+b'B',\]
so muss, wenn einer der übrigen Puncte des ersten Systems
\[P\equiv\varphi aA+\chi bB\]
ist, der entsprechende des zweiten Systems
\[P'\equiv\varphi a'A'+\chi b'B'\]
sein. Denn es folgt hieraus
\[\varphi:\chi=(A,B,C,P)=(A',B',C',P').\]
Dass aber, wenn \(Q\) und \(Q'\), \(R\) und \(R'\), \(S\) und \(S'\) auf gleiche Weise, wie \(P\) und \(P'\), einander entsprechend genommen sind, auch
\[(P,Q,R,S)=(P',Q',R',S')\]
ist, erhellet schon aus \Go{or-1.2-s186}{§. 186}.

Ich erinnere nur noch, dass alle Systeme, deren jedes bloss aus drei Puncten in einer Geraden besteht, als einander collinear verwandt anzusehen sind.

\ShortRule
\NFolio{MB1}{280}\Head{\HeadMark{1.2-h1260}{Construction collinear verwandter Figuren}Construction collinear verwandter Figuren.}
\SecKey{1.2-s227}§. 227. \Sp{Aufgabe}. Ein System von Puncten in einer Geraden ist gegeben. Ein demselben collinear verwandtes zu construiren.

\Sp{Auflösung}. Heissen bei dieser und den zwei folgenden Aufgaben \(A\), \(B\), \(\ldots\), \(P\), \(\ldots\) die Puncte, welche das gegebene System ausmachen, \(A'\), \(B'\), \(\ldots\), \(P'\), \(\ldots\) die ihnen resp. entsprechenden in dem zu construirenden.

Man nehme in einer Geraden \(a'\) die drei Puncte \(A'\), \(B'\), \(C'\) nach Willkür und gebe dieser Linie gegen die Linie \(a\), in welcher die gegebenen Puncte \(A\), \(B\), \(\ldots\) enthalten sind, eine solche Lage, dass \(A'\) mit \(A\) zusammenfällt, und mithin beide Linien in eine und dieselbe Ebene zu liegen kommen. Man ziehe nun \(BB'\) und \(CC'\), welche sich in \(O\) schneiden, so erhält man für irgend einen anderen Punct \(P\) des gegebenen Systems den entsprechenden Punct \(P'\) als Durchschnitt von \(OP\) mit \(a'\). --- Der Beweis dieses Verfahrens ergiebt sich unmittelbar aus \Go{or-1.2-s189}{§. 189}.

\SecKey{1.2-s228}§. 228. \Sp{Zusatz}. Nimmt man \(O\) (\Go{or-fig-MB1_280.50}{Fig. 50}) willkürlich, so kann man der Geraden \(a'\) immer, und zwar auf doppelte Weise, eine solche Lage geben, dass \(A'\), \(B'\), \(C'\) in \(OA\), \(OB\), \(OC\) fallen, wo dann \(P'\), eben so wie vorhin, der Durchschnitt von \(OP\) mit \(a'\) ist. Denn, da die Seiten \(AA'\), \(A'B'\), \(B'B\), \(BA\) des Vierecks \(AA'B'B\) von der Geraden \(CC'\) resp. in \(O\), \(C'\), \(O\), \(C\) geschnitten werden, so hat man (\Go{or-1.2-s199}{§. 199}, \emph{c})
\[\frac{AO}{OA'}\cdot\frac{A'C'}{C'B'}\cdot\frac{B'O}{OB}\cdot\frac{BC}{CA}=1.\]
Hiernach ist das Verhältniss \(A'O:OB'\) durch die Proportion
\[\frac{AC}{CB}:\frac{A'C'}{C'B'}=\frac{AO}{OB}:\frac{A'O}{OB'}\]
gegeben, und man kann folglich eine Gerade ziehen, welche mit der gesuchten Lage von \(a'\) parallel ist. Schneide diese Parallele die \(OA\) und \(OB\) resp. in \(A''\) und \(B''\), so findet sich \(OA'\) als die vierte Proportionallinie zu \(A''B''\), \(A'B'\) und \(OA''\), wodurch nun die Lage von \(a'\) vollkommen, und zwar auf doppelte Weise, bestimmt wird, \NFolio{MB1}{281}indem man \(OA'\) in \(OA\) auf die eine sowohl als die andere Seite von \(O\) tragen kann.

\Figs{\OneFig{MB1_280.50}{50}}
\SecKey{1.2-s229}§. 229. \Sp{Aufgabe}. Ein, einem gegebenen Systeme von Puncten in einer Ebene collinear verwandtes, System zu construiren.

\Sp{Auflösung}. Man nehme in dem gegebenen Systeme die Geraden \(CA\) und \(CB\) als Axen, und beziehe darauf jeden anderen Punct des Systems, indem man ihn mit \(B\) und \(A\) durch Gerade verbindet und die Durchschnitte dieser Geraden mit den Axen \(CA\) und \(CB\) angiebt. Sei demnach für \(D\):
\[CA\cdot BD\equiv M,\quad CB\cdot AD\equiv N,\]
für \(P\):
\[CA\cdot BP\equiv X,\quad CB\cdot AP\equiv Y.\]

Auf gleiche Art nehme man in dem anderen Systeme, das man sich schon construirt denke, \(C'A'\) und \(C'B'\) zu Axen und projicire darauf aus \(B'\) und \(A'\) den Punct \(D'\) und jeden der übrigen, \(P'\), indem man für \(D'\):
\[C'A'\cdot B'D'\equiv M',\quad C'B'\cdot A'D'\equiv N',\]
für \(P'\):
\[C'A'\cdot B'P'\equiv X',\quad C'B'\cdot A'P'\equiv Y'\]
setzt. Man bestimme nun \(A'\), \(B'\), \(C'\), \(D'\) nach Willkür, so sind damit auch die den Puncten \(M\) und \(N\) entsprechenden \(M'\) und \(N'\) bestimmt. Da ferner von den in der Axe \(C'A'\) liegenden vier Puncten \(C'\), \(A'\), \(M'\), \(X'\) die drei ersten den Puncten \(C\), \(A\), \(M\) in \(CA\) entsprechen, so kann man nach \Go{or-1.2-s227}{§. 227} den dem \(X\) entsprechenden vierten Punct \(X'\), und eben so in der Axe \(C'B'\), aus \(C'\), \(B'\), \(N'\) in Bezug auf \(C\), \(B\), \(N\), den dem \(Y\) entsprechenden Punct \(Y'\) finden. Hiermit bekommt man endlich
\[P'\equiv A'Y'\cdot B'X'.\]

\SecKey{1.2-s230}§. 230. \Sp{Zusatz}. Das einfache Mittel, dessen wir uns bedienten, um zu einem gegebenen Systeme von Puncten in einer Geraden ein collinear verwandtes System zu construiren, und wonach jeder nicht willkürliche Punct des letzteren sich durch Ziehung einer einzigen Geraden ergab, veranlasst zu der Frage, ob nicht ein eben so einfaches Verfahren auch zur Construction collinearer Figuren in Ebenen angewendet werden könne. So viel begreift man leicht, dass, wenn bei zwei Ebenen, die eine beliebige Lage gegen einander haben, von den Puncten der einen Ebene gerade Linien nach irgend einem ausserhalb beider Ebenen befindlichen Puncte \(O\) gezogen werden, die Puncte, in denen diese Geraden die andere \NFolio{MB1}{282}Ebene treffen, ein den ersteren Puncten collineares System bilden werden; weil nach dieser Constructionsart jeder Geraden \(a\) der einen Ebene auch eine Gerade \(a'\) in der anderen entspricht, diejenige nämlich, worin die andere Ebene von der Ebene durch \(O\) und \(a\) geschnitten wird\Fn{Bringt man in \(O\) das Auge, so erscheint das eine System als eine perspectivische Abbildung des anderen. Das auf eine Ebene perspectivisch entworfene Bild einer ebenen Figur steht daher mit letzterer stets in \Sp{Collineationsverwandtschaft}. \NPar Wird das Auge unendlich entfernt angenommen, so sind die Figur und ihr Bild einander \Sp{affin}. Haben die beiden Ebenen eine parallele Lage, so findet \Sp{Aehnlichkeit} statt; und wenn in diesem Falle das Auge entweder unendlich entfernt, oder zwischen beiden Ebenen in der Mitte ist, --- \Sp{Gleichheit und Aehnlichkeit}.}. Kann aber auch umgekehrt, wenn beliebigen vier Puncten \(A\), \(B\), \(C\), \(D\) der einen Ebene irgend vier Puncte \(A'\), .., \(D'\) in der anderen entsprechend gesetzt sind, der einen Ebene immer eine solche Lage gegen die andere gegeben werden, dass die vier Geraden \(AA'\), .., \(DD'\), und folglich auch jede fünfte, welche irgend zwei in Bezug auf \(A\), .., \(D\) und \(A'\), .., \(D'\) sich collinear entsprechende Puncte verbindet, durch einen und denselben Punct \(O\) gehen?

Um dieses näher zu untersuchen, wollen wir anfänglich nur die drei ersten Paare der sich entsprechenden Puncte berücksichtigen. Heissen die Seiten der von ihnen gebildeten Dreiecke \(ABC\) und \(A'B'C'\) (\Go{or-fig-MB1_282.51}{Fig. 51}):
\[BC=f,\quad CA=g,\quad AB=h;\quad B'C'=f',\quad C'A'=g',\quad A'B'=h'.\]

Seien ferner unter der Voraussetzung, dass sich die drei Geraden \(AA'\), \(BB'\), \(CC'\) in einem Puncte \(O\) schneiden:
\[\begin{gathered}OA=x,\quad OB=y,\quad OC=z;\\ OA'=x',\quad O'\Sic{81}B'=y',\quad OC'=z';\end{gathered}\]
so ist nun durch Gleichungen auszudrücken, dass von den zwei Pyramiden, deren Kanten \(f\), \(g\), \(h\), \(x\), \(y\), \(z\) und \(f'\), \(\ldots\), \(z'\) sind, die durch die Kanten \(x\), \(y\), \(z\) und \(x'\), \(y'\), \(z'\) gebildeten körperlichen Winkel, (oder die Kanten des einen mit den rückwärts verlängerten Kanten des anderen), zur Coincidenz gebracht werden können, dass folglich die ebenen Winkel \(yz\), \(zx\), \(xy\) den Winkeln \(y'z'\) etc. resp. gleich sind. Man setze daher in den Dreiecken \(fyz\) und \(f'y'z'\) die Cosinus der Winkel \(yz\) und \(y'z'\), durch \NFolio{MB1}{283}die Seiten der Dreiecke ausgedrückt, einander gleich, so kommt:
\[y'z'(y^{2}+z^{2}-f^{2})=yz(y'^{2}+z'^{2}-f'^{2}),\]
oder nach einer leichten Reduction:
\[\EqKey{or-eq-1271-1}(yz'-y'z)(yy'-zz')=f^{2}y'z'-f'^{2}yz,\tag*{1)}\]
und eben so
\[\begin{gathered}(zx'-z'x)(zz'-xx')=g^{2}z'x'-g'^{2}zx,\\ (xy'-x'y)(xx'-yy')=h^{2}x'y'-h'^{2}xy,\end{gathered}\]
wenn man auch von den Winkeln \(zx\) und \(z'x'\), \(xy\) und \(x'y'\) die Cosinus einander gleich setzt. Dies sind also die verlangten Gleichungen, denen die Werthe von \(x\), \(y\), \(z\), \(x'\), \(y'\), \(z'\) Genüge leisten müssen. Weil man drei Gleichungen weniger, als unbekannte Grössen, hat, so können irgend drei der letzteren nach Willkür bestimmt werden, nur mit der Vorsicht, dass die drei übrigen keine unmöglichen Werthe erhalten.

\Figs{\OneFig{MB1_282.51}{51}}
Diese Willkür wird aber sehr beschränkt, wenn man verlangt, dass noch ein viertes Paar in den Ebenen \(ABC\) und \(A'B'C'\) beliebig genommener Puncte, \(D\) und \(D'\), die man
\[dD=aA+bB+cC,\quad d'D'=a'A'+b'B'+c\Sic{82}C'\]
setze, mit \(O\) in einer Geraden liegen soll. Die hierzu nöthigen Bedingungsgleichungen lassen sich folgendergestalt finden. Weil
\[OA=x,\quad OA'=x',\]
und daher
\[AO:OA'=-x:x',\]
etc., so ist
\[\EqKey{or-eq-1273-2}O\equiv x'A-xA',\quad O\equiv y'B-yB',\quad O\equiv z'C-zC'.\tag*{2)}\]
Man multiplicire diese drei Ausdrücke von \(O\) resp. mit \(\frac{a'}{x}\), \(\frac{b'}{y}\), \(\frac{c'}{z}\), und addire sie hierauf, so kommt:
\[O\equiv a'\frac{x'}{x}A+b'\frac{y'}{y}B+c'\frac{z'}{z}C-d'D'.\]
Da nun die Gerade \(D'O\) die Ebene \(ABC\) im Puncte \(D\) schneiden soll, so hat man
\[a'\frac{x'}{x}A+b'\frac{y'}{y}B+c'\frac{z'}{z}C\equiv D.\]
Hiermit den vorhin für \(D\) angenommenen Ausdruck verglichen, ergiebt sich:
\[\frac{x'}{x}:\frac{y'}{y}:\frac{z'}{z}=\frac{a}{a'}:\frac{b}{b'}:\frac{c}{c'},\] \NFolio{MB1}{284}und die in diesen Verhältnissen begriffenen zwei Gleichungen werden die gesuchten Bedingungen sein. Um sie mit den obigen Gleichungen \Go{or-eq-1271-1}{1)} in Verbindung zu bringen, setze man:
\[\frac{a}{a'}:\frac{b}{b'}:\frac{c}{c'}=\alpha:\beta:\gamma,\]
und
\[\EqKey{or-eq-1273-3}x'=\alpha ux,\tag*{3)}\]
so wird
\[y'=\beta uy,\quad z'=\gamma uz.\]

Hierbei sind \(\alpha\), \(\beta\), \(\gamma\) drei in gegebenen Verhältnissen stehende Zahlen, von denen die eine nach Belieben, z. B. \(=1\), genommen werden kann; \(u\) ist eine noch unbekannte, jedoch von dieser Annahme mit abhängige Zahl. Substituirt man diese Werthe für \(x'\), \(y'\), \(z'\) in den Gleichungen \Go{or-eq-1271-1}{1)}, so erhält man:
\[\EqKey{or-eq-1274-4}\left\{\begin{aligned}(\beta-\gamma)(\beta y^{2}-\gamma z^{2})u^{2}&=f'^{2}-\beta\gamma f^{2}u^{2},\\ (\gamma-\alpha)(\gamma z^{2}-\alpha x^{2})u^{2}&=g'^{2}-\gamma\alpha g^{2}u^{2},\\ (\alpha-\beta)(\alpha x^{2}-\beta y^{2})u^{2}&=h'^{2}-\alpha\beta h^{2}u^{2};\end{aligned}\right.\tag*{4)}\]
und man muss nun die vier Unbekannten \(u\), \(x\), \(y\), \(z\) auf eine, diese drei Gleichungen befriedigende, Weise zu bestimmen suchen. Die erste dieser Unbekannten, \(u\), lässt sich unabhängig von den drei übrigen darstellen. Denn addirt man die Gleichungen, nachdem man sie vorher resp. mit \(\beta-\gamma\), \(\gamma-\alpha\), \(\alpha-\beta\) dividirt hat, so kommt:
\[\frac{f'^{2}-\beta\gamma f^{2}u^{2}}{\beta-\gamma}+\frac{g'^{2}-\gamma\alpha g^{2}u^{2}}{\gamma-\alpha}+\frac{h'^{2}-\alpha\beta h^{2}u^{2}}{\alpha-\beta}=0.\]

Auch zeigt sich bald, dass der hieraus folgende Werth von \(u^{2}\) immer positiv, \(u\) selbst also immer möglich sein muss. Es wird nämlich, wenn man in den gegebenen Dreiecken \(fgh\) und \(f'g'h'\) statt der Seiten \(h\), \(h'\) die ihnen gegenüberstehenden Winkel einführt, und diese \(=\mu\), \(\mu'\), und folglich
\[h^{2}=f^{2}+g^{2}-2fg\cos\mu,\quad h'^{2}=f'^{2}+g'^{2}-2f'g'\cos\mu'\]
setzt:
\[u^{2}=\frac{(\alpha-\gamma)^{2}f'^{2}+(\beta-\gamma)^{2}g'^{2}-2(\alpha-\gamma)(\beta-\gamma)f'g'\cos\mu'}{(\alpha-\gamma)^{2}\beta^{2}f^{2}+(\beta-\gamma)^{2}\alpha^{2}g^{2}-2(\alpha-\gamma)(\beta-\gamma)\alpha\beta fg\cos\mu}.\]

Von diesem Bruche ist aber der Zähler gleich dem Quadrate der Seite eines Dreiecks, in welchem die zwei anderen Seiten
\[=(\alpha-\gamma)f',\quad (\beta-\gamma)g',\]
und der von ihnen eingeschlossene Winkel \(=\mu'\); folglich ist der Zähler immer positiv, und aus gleichem Grunde auch der Nenner.

\NFolio{MB1}{285}Nachdem man nun \(u\) gefunden hat, kann man von den drei Linien \(x\), \(y\), \(z\) die eine, z. B. \(x\), immer und auf unzählige Arten so annehmen, dass die beiden anderen Linien aus den Gleichungen \Go{or-eq-1274-4}{4)} bestimmte mögliche Werthe erhalten. Mittelst der Gleichungen \Go{or-eq-1273-3}{3)} lassen sich dann auch \(x'\), \(y'\), \(z'\) finden, und die Figur kann construirt werden.

Unsere Aufgabe ist daher im Allgemeinen immer und auf unendlich viele Arten zu lösen möglich. Um den geometrischen Zusammenhang dieser Lösungen aufzufinden, bemerke man, dass mit der nicht nach Willkür bestimmbaren Zahl \(u\) zugleich die Linie gegeben ist, in der sich die Ebenen \(ABC\) und \(A'B'C'\), welche der Kürze willen \(\varepsilon\) und \(\varepsilon'\) heissen, schneiden müssen. --- Aus den Formeln \Go{or-eq-1273-2}{2)}, mit \Go{or-eq-1273-3}{3)} verbunden, folgt:
\[(1-\beta u)O=B'-\beta uB,\quad (1-\gamma u)O=C'-\gamma uC,\]
und hieraus nach Elimination von \(O\):
\[\frac{\beta}{1-\beta u}B-\frac{\gamma}{1-\gamma u}C\equiv\frac{1}{1-\beta u}B'-\frac{1}{1-\gamma u}C'\]
\(\equiv\) dem Durchschnitte der Linien \(BC\) und \(B'C'\); eben so findet sich der Durchschnitt von \(CA\) mit \(C'A'\)
\[\equiv\frac{\alpha}{1-\alpha u}A-\frac{\gamma}{1-\gamma u}C\equiv\frac{1}{1-\alpha u}A'-\frac{1}{1-\gamma u}C'.\]

Da nun diese zwei Puncte, (so wie auch die vier übrigen Puncte \(AB\cdot A'B'\), \(AD\cdot A'D'\), \(BD\cdot B'D'\), \(CD\cdot C'D'\)), offenbar in der Durchschnittslinie der Ebenen \(\varepsilon\) und \(\varepsilon'\) liegen, so ist der Ausdruck dieser Linie, bezogen auf \(A\), \(B\), \(C\):
\[\frac{\alpha}{1-\alpha u}A+\frac{\beta v}{1-\beta u}B-\frac{\gamma(1+v)}{1-\gamma u}C,\]
auf \(A'\), \(B'\), \(C'\):
\[\frac{1}{1-\alpha u}A'+\frac{w}{1-\beta u}B'-\frac{1+w}{1-\gamma u}C',\]
wo \(v\) und \(w\) die Veränderlichen sind.

Haben daher die beiden Ebenen die verlangte gegenseitige Lage, so werden sie sich in dieser Linie schneiden. Der Winkel, unter dem dies geschieht, kann jeder beliebige sein. Dies folgt schon daraus, dass \(x\) immer willkürlich bestimmt werden kann, lässt sich aber auch durch eine einfache geometrische Betrachtung darthun. Wenn nämlich die zwei Linien \(AA'\) und \(BB'\) bei einer gewissen Lage der Ebenen \(\varepsilon\) und \(\varepsilon'\) sich treffen, so werden sie sich zu treffen fortfahren, auch wenn die eine oder beide Ebenen um ihre Durchschnittslinie \(\varepsilon\varepsilon'\), als um eine Axe, gedreht werden; aus dem Grunde, \NFolio{MB1}{286}weil, wenn \(AA'\) und \(BB'\) sich treffen, \(AB\) und \(A'B'\) in \(\varepsilon\varepsilon'\) sich begegnen müssen, und umgekehrt. Aus demselben Grunde wird auch jedes andere Paar der vier Linien \(AA'\), \(\ldots\), \(DD'\) sich zu treffen fortfahren, wenn dieses bei der anfänglichen Lage der beiden Ebenen geschieht. Mit Anwendung der in \Go{or-1.2-s208}{§. 208} gebrauchten Schlussfolge müssen daher die vier Linien \(AA'\), \(\ldots\), \(DD'\) immer in Einem, bei der Axendrehung der Ebenen ebenfalls fortrückenden\Fn{Es ist leicht zu erweisen, dass, wenn nur die eine Ebene beweglich genommen wird, der Punct \(O\) einen auf der Axe \(\varepsilon\varepsilon'\) perpendicularen Kreis beschreibt.}, Puncte \(O\) zusammentreffen.

Weil \(u\) nicht unmittelbar, sondern \(u^{2}\) gefunden wurde, folglich \(u\) zwei gleiche aber entgegengesetzte Werthe hat, so wird es noch eine zweite Linie geben, in welcher sich die beiden Ebenen auf eine die Aufgabe befriedigende Weise schneiden können. Die Ausdrücke dieser zweiten Linie finden sich, wenn man in den Ausdrücken der ersten \(-u\) statt \(u\) setzt. Geometrisch kann man die zweite Linie aus der ersten ableiten, wenn man in den vier Linien \(OA\), \(\ldots\), \(OD\) die Abschnitte \(OA'\), \(\ldots\), \(OD'\) von \(O\) auf die entgegengesetzte Seite nach \(A''\), \(\ldots\), \(D''\) trägt, so dass
\[A''A'=2OA',\]
etc. Denn alsdann wird das System der vier Puncte \(A''\), \(\ldots\), \(D''\) gleichfalls in einer Ebene liegen, und dem Systeme der vier Puncte \(A'\), \(\ldots\), \(D'\) gleich und ähnlich sein. Diese Ebene wird folglich die Ebene \(\varepsilon'\), nur in einer anderen Lage, vorstellen, in einer Lage, die mit der ersten offenbar parallel ist; und der Durchschnitt der Ebene \(\varepsilon'\) in dieser zweiten Lage mit der unverändert gebliebenen Ebene \(\varepsilon\) wird die gesuchte zweite Linie sein, die daher in jeder der beiden Ebenen mit der ersten Linie gleichfalls parallel sein muss. Dieser Parallelismus der beiden Linien giebt sich auch zu erkennen, wenn man den unendlich entfernten Punct derselben sucht (\Go{or-1.1-s41}{§. 41}). Aus den obigen Ausdrücken der Linien folgt der Ausdruck dieses Punctes, bezogen auf \(A\), \(B\), \(C\):
\[\left(\frac{1}{\beta}-\frac{1}{\gamma}\right)A+\left(\frac{1}{\gamma}-\frac{1}{\alpha}\right)B+\left(\frac{1}{\alpha}-\frac{1}{\beta}\right)C,\]
auf \(A'\), \(B'\), \(C'\):
\[(\beta-\gamma)A'+(\gamma-\alpha)B'+(\alpha-\beta)C',\]
ist mithin von \(u\) ganz unabhängig, bleibt also derselbe, mag \(u\) positiv oder negativ genommen werden.

\NFolio{MB1}{287}Das Ergebniss der bisherigen Untersuchung ist demnach folgendes:

\emph{Hat man zwei Ebenen \(\varepsilon\) und \(\varepsilon'\), und in jeder derselben vier Puncte: \(A\), \(B\), \(C\), \(D\) in \(\varepsilon\) und \(A'\), \(\ldots\), \(D'\) in \(\varepsilon'\), so kann man den Ebenen im Allgemeinen immer und auf unendlich viele Arten eine solche gegenseitige Lage geben, dass sich die vier Linien \(AA'\), \(BB'\), \(CC'\), \(DD'\) in Einem Puncte schneiden. Es lassen sich nämlich in jeder der beiden Ebenen zwei Parallellinien ziehen, die Parallelen \(p\) und \(q\) in \(\varepsilon\), \(p'\) und \(q'\) in \(\varepsilon'\), von der Beschaffenheit, dass, --- wenn man die vier Puncte jeder Ebene für sich paarweise durch (sechs) Gerade verbindet und die Durchschnitte dieser Geraden mit den zwei Parallelen der jedesmaligen Ebene bestimmt, --- das System der 6 Durchschnitte mit \(p\) dem Systeme der gleichnamigen Durchschnitte mit \(p'\), und eben so das System der 6 Puncte in \(q\) dem der 6 Puncte in \(q'\) gleich und ähnlich ist. Bringt man nun die beiden Ebenen in eine solche Lage, dass die 6 Puncte in \(p\) mit den gleichnamigen in \(p'\), oder die 6 Puncte in \(q\) mit den gleichnamigen in \(q'\) zusammenfallen, so werden sich, welches auch die gegenseitige Neigung der Ebenen sein mag, (auch können sie beide in einander fallen), die vier Linien \(AA'\), \(\ldots\), \(DD'\) in einem Puncte vereinigen.}

\Sp{Anmerkungen}. Diesem Resultate zufolge kann also von je zwei ebenen Vierecken, und mithin von je zwei collinear verwandten ebenen Figuren überhaupt, die eine von der anderen im Allgemeinen immer als perspectivische Abbildung betrachtet werden.

Ein Fall, welcher hierbei noch eine besondere Erwähnung verdient, ist der, wenn die zwei Figuren \(A..D\) und \(A'..D'\) einander \Sp{affin} sind. Alsdann verhalten sich (\Go{or-1.2-s145}{§. 145})
\[a:b:c=a':b':c',\]
woraus nach den obigen Rechnungen weiter folgt:
\[\alpha=\beta=\gamma;\quad f:g:h=f':g':h';\quad x:y:z=x':y':z'.\]
Sind daher \(A..D\) und \(A'..D'\) affine Figuren, so müssen sie einander zugleich ähnlich sein, und ihre Ebenen einander parallel gelegt werden, wenn eine Vereinigung der vier Linien \(AA'\), \(\ldots\) statt haben soll. Sind aber die Figuren einander bloss affin, so ist ein Zusammentreffen der vier Linien entweder durchaus unmöglich, oder doch nur ein Zusammentreffen im Unendlichen, d. h. gegenseitiger Parallelismus derselben, zu bewerkstelligen. Es lässt sich nämlich zeigen, dass die gleichnamigen Spitzen zweier Dreiecke \(ABC\) und \(A'B'C'\) nur dann durch Parallelen verbunden werden können, und dass folglich von zwei affinen Figuren \(A..D..\) und \(A'..D'..\) die eine, als Projection der anderen durch Parallelen, nur in dem Falle gelten kann, wenn, \(f\), \(g\), \(h\), \(f'\), \(\ldots\) in der vorigen Bedeutung genommen und
\[f'^{2}-f^{2}=i,\quad g'^{2}-g^{2}=k,\quad h'^{2}-h^{2}=l\]
gesetzt,
\[i^{2}+k^{2}+l^{2}-2(kl+li+ik)\]
eine positive Grösse ist.

\SecKey{1.2-s231}\NFolio{MB1}{288}§. 231. \Sp{Aufgabe}. Ein einem gegebenen Systeme von Puncten im Raume collinear verwandtes System zu construiren.

\Sp{Auflösung}. Seien \(A\), \(\ldots\), \(E\) fünf Puncte des gegebenen Systems, von denen keine vier in einer Ebene liegen. Man nehme die Linien \(DA\), \(DB\), \(DC\) zu Axen, also \(D\) zum gemeinschaftlichen Anfangspunct und \(A\), \(B\), \(C\) zu den Endpuncten derselben, und beziehe auf sie jeden anderen Punct des Systems, indem man für jede Axe den Punct angiebt, in welchem sie von einer durch die Endpuncte der beiden anderen Axen und durch den zu bestimmenden Punct gelegten Ebene geschnitten wird. Hiernach werde bestimmt \(E\) durch:
\[DA\cdot BCE\equiv M,\quad DB\cdot CAE\equiv N,\quad DC\cdot ABE\equiv O,\]
\(P\) durch:
\[DA\cdot BCP\equiv X,\quad DB\cdot CAP\equiv Y,\quad DC\cdot ABP\equiv Z.\]
Dasselbe Verfahren denke man sich in dem anderen Systeme wiederholt, und bezeichne die den Puncten \(M\), \(N\), \(O\), \(X\), \(\ldots\) entsprechenden Puncte durch \(M'\), \(N'\), \(O'\), \(X'\), \(\ldots\), dass also
\[M'\equiv D'A'\cdot B'C'E',\]
etc.

Man nehme nun \(A'\), \(B'\), \(\ldots\), \(E'\) willkürlich, jedoch so, dass keine vier derselben in einer Ebene liegen. Alsdann sind von den vier Puncten \(D'\), \(A'\), \(M'\), \(X'\), welche in einer Geraden liegen und den gegebenen Puncten \(D\), \(A\), \(M\), \(X\) entsprechen, die drei ersteren ebenfalls bekannt, und man kann folglich nach \Go{or-1.2-s227}{§. 227} den vierten \(X'\) finden. Auf eben die Art erhält man auch \(Y'\) und \(Z'\) in den Geraden \(D'B'N'Y'\) und \(D'C'O'Z'\), woraus sich zuletzt \(P'\) als der gemeinschaftliche Durchschnitt der drei Ebenen \(B'C'X'\), \(C'A'Y'\), \(A'B'Z'\) ergiebt.

\SecKey{1.2-s232}§. 232. \Sp{Zusatz}. Der Beweis für die Richtigkeit dieser Construction und des in \Go{or-1.2-s229}{§. 229} bei ebenen Figuren gelehrten Verfahrens beruhet darauf, dass bei zwei collinear verwandten ebenen Figuren je vier Puncte der einen, für sich betrachtet, von den ihnen entsprechenden vier Puncten der anderen im Allgemeinen ganz unabhängig sind, dass eben so bei zwei collinearen Figuren im Raume zwischen je fünf Puncten der einen und den entsprechenden fünf Puncten der anderen noch keine Beziehung stattfindet, und dass endlich die zwei oder drei Doppelschnittsverhältnisse, wodurch jeder andere Punct der gegebenen Figur in Bezug auf die ersten vier oder fünf Puncte vollkommen bestimmt wird, in der zu construirenden Figur von gleicher Grösse gemacht wurden.

\NFolio{MB1}{289}Nimmt man die vier oder fünf ersten Puncte der zu construirenden Figur nicht willkürlich, sondern lässt sie, als ein System für sich, zu den vier oder fünf ersten Puncten der gegebenen Figur in einer der früher erklärten näheren Verwandtschaften stehen, so ist klar, dass auch die ganze nach den vorhin gegebenen Regeln construirte Figur der gegebenen Figur auf dieselbe Art näher verwandt sein wird. Lässt man z. B. bei der Construction einer collinearen ebenen Figur das Viereck \(A'B'C'D'\) dem Viereck \(A..D\) ähnlich sein, so wird auch zwischen den ganzen Figuren Aehnlichkeit obwalten.

Dasselbe wird endlich auch von collinear verwandten Systemen in geraden Linien gelten, wo, wenn zwischen drei Puncten des einen und den entsprechenden drei Puncten des anderen Systems eine nähere Verwandtschaft stattfindet, dieselbe sich gleichfalls auf die ganzen Systeme erstrecken wird.

\ShortRule
\Head{\HeadMark{1.2-h1293}{Achtes Capitel. Von den aus der Verwandtschaft der Collineation entspringenden Aufgaben}Achtes Capitel.\NL Von den aus der Verwandtschaft der Collineation entspringenden Aufgaben.}
\SecKey{1.2-s233}§. 233. \Sp{Lehrsatz}. \emph{Hat man ein System von \(n\) Puncten in einer Geraden, oder in einer Ebene, oder im Raume, und sind von den daraus zu bildenden Doppel- und Vieleckschnittsverhältnissen resp. irgend \(n-3\), \(2n-8\), \(3n-15\) von einander unabhängige gegeben, so kann man hiermit alle übrigen finden.}

\Sp{Beweis}. Der erste Fall, wo die Puncte in einer Geraden liegen, und wenn die gegebenen Verhältnisse Doppelschnittsverhältnisse sind, ist schon in \Go{or-1.2-s187}{§. 187} bewiesen worden. Dass der Satz auch für Vieleckschnittsverhältnisse gilt, folgt aus \Go{or-1.2-s216}{§. 216}, \emph{c}.

Wenn zweitens die Puncte in einer Ebene enthalten sind, so setze man, wie in \Go{or-1.2-s219}{§. 219}, zwischen vier Puncten des Systems, \(A\), \(\ldots\), \(D\), von denen keine drei in einer Geraden liegen, die Relation fest:
\[aA+bB+cC\equiv D,\] \NFolio{MB1}{290}und bringe den Ausdruck jedes der \(n-4\) übrigen Puncte auf die Form
\[\varphi aA+\chi bB+\psi cC,\]
so dass jeder dieser Puncte in Bezug auf die vier ersten durch zwei solcher Verhältnisse, wie \(\varphi:\chi\) und \(\chi:\psi\), und folglich alle \(n-4\) Puncte durch \(2(n-4)\) solcher Verhältnisse bestimmt sind. Nach \Go{or-1.2-s221}{§. 221} sind aber alle Doppelschnitts- und Vieleckschnittsverhältnisse des Systems Functionen dieser \(2n-8\) Verhältnisse; es muss daher auch aus irgend \(2n-8\) von einander unabhängigen Doppelschnitts- und Vieleckschnittsverhältnissen des Systems jedes andere Verhältniss dieser Art gefunden werden können.

Eben so wird endlich der Beweis für den dritten Fall geführt, wo,
\[E\equiv aA+\ldots+dD\]
gesetzt, jeder der \(n-5\) übrigen Puncte, \(F\), \(G\), \(\ldots\), durch drei solcher Verhältnisse, wie \(\varphi:\chi\), \(\chi:\psi\), \(\psi:\omega\), und folglich alle \(n-5\) Puncte durch \(3(n-5)\) solcher Verhältnisse in Bezug auf die fünf ersten bestimmt werden. Von diesen Verhältnissen aber können alle in dem Systeme vorkommenden Doppelschnitts- und Vieleckschnittsverhältnisse als Functionen dargestellt werden (\Go{or-1.2-s225}{§. 225}).

\SecKey{1.2-s234}§. 234. \Sp{Zusätze}. \emph{a}) Bei einem Systeme von 4, 5, 6, 7, 8, 9, \(\ldots\) Puncten in einer Ebene müssen also 0, 2, 4, 6, 8, 10, \(\ldots\) Doppelschnitts- (und Vieleckschnitts-)verhältnisse gegeben sein, um daraus alle übrigen bestimmen zu können.

Bei einem Systeme von bloss vier Puncten in einer Ebene wird daher noch kein Doppelschnittsverhältniss als gegeben erfordert; d. h. alle Doppelschnittsverhältnisse, welche sich bilden, indem man die vier Puncte durch Gerade verbindet und dieselbe Verbindung mit den dadurch entstehenden Durchschnittspuncten, so weit als man will, fortsetzt, sind bloss von der Art und Weise der Verbindung abhängig, wie dieses bereits aus \Go{or-1.2-s202}{§. 202}, \emph{a} bekannt ist. Auch haben alle dergleichen Doppelschnittsverhältnisse rationale Werthe.

Construirt man ähnlicherweise ein geometrisches Netz aus fünf Puncten in einer Ebene, statt aus vieren, so reicht zur Bestimmung aller darin vorkommenden Doppelschnittsverhältnisse nicht mehr die Kenntniss der Verbindungsart hin, durch welche man, von den fünf Puncten ausgehend, zu den, irgend eines dieser Doppelschnittsverhältnisse bildenden, Puncten gelangt; sondern es müssen noch irgend zwei von einander unabhängige Doppelschnittsverhältnisse selbst gegeben sein. --- Bei dem geometrischen Netze, welchem sechs beliebig in einer Ebene genommene Puncte zum Grunde liegen, lassen sich \NFolio{MB1}{291}aus irgend vier von einander unabhängigen Doppelschnittsverhältnissen die Werthe aller anderen ableiten; u. s. w.

Man wird übrigens schon wahrgenommen haben, dass der eben erläuterte Satz eine Verallgemeinerung des im \Go{or-1.2-s192}{§. 192} erwiesenen ist, indem dort nur von denjenigen Doppelschnittsverhältnissen die Rede war, welche bei einem Systeme \(n\) gerader Linien in einer Ebene in und von diesen Linien selbst gebildet wurden, hier aber bei einem Systeme von \(n\) Puncten in einer Ebene, wodurch ebenfalls nur \(n\) von einander unabhängige Gerade bestimmt werden, die Rechnung nicht bloss auf diese beschränkt ist, sondern auf alle Linien des aus \(n\) Puncten zu construirenden Netzes ausgedehnt werden kann.

\emph{b}) Aehnliche Bemerkungen lassen sich über den Lehrsatz des vorigen §. machen, insofern er Systeme im Raume betrifft, und wo er als eine Erweiterung des Satzes in \Go{or-1.2-s194}{§. 194} erscheint. Bei einem Systeme von 5, 6, 7, 8, 9, \(\ldots\) Puncten ist hier die Anzahl der erforderlichen Doppelschnittsverhältnisse gleich 0, 3, 6, 9, 12, \(\ldots\)

\ShortRule
\Head{\HeadMark{1.2-h1304}{Der abgekürzte barycentrische Calcul}Der abgekürzte barycentrische Calcul.}
\SecKey{1.2-s235}§. 235. Da die Collineationsverwandtschaft eine Verallgemeinerung der Affinität ist, und alles dasjenige, was eine Figur mit einer ihr collinear verwandten gemein hat, zugleich jeder ihr affinen Figur gemeinschaftlich zukommt; da ferner alle aus der Affinität entspringenden Aufgaben mit Hülfe des barycentrischen Calculs sich lösen lassen: so müssen auch alle durch die Collineationsverwandtschaft begründeten Aufgaben mittelst barycentrischer Formeln in Rechnung gesetzt und gelöst werden können. Es lässt sich aber bei dieser letzteren Art von Aufgaben die barycentrische Rechnung bedeutend abkürzen, dadurch nämlich, dass man die Coefficienten der Puncte nur aus solchen Zahlen bestehen lässt, die in jeder Figur, welche mit der gegebenen collinear verwandt ist, dieselben bleiben. Hierdurch geschieht es, dass in demselben Grade, in welchem von der einen Seite wegen der zusammengesetzteren Verhältnisse die Untersuchung erschwert scheint, sie von der anderen Seite durch Abkürzung der Formeln erleichtert wird.

Der Zweck dieses abgekürzten Calculs ist demnach die Entwickelung aller derjenigen Eigenschaften einer Figur, welche sie mit jeder ihr collinear verwandten Figur, als solchen, gemein hat. Bei den durch diesen Calcul zu lösenden Aufgaben und zu erweisenden Lehrsätzen kann daher von keinen anderen Grössenverhältnissen, \NFolio{MB1}{292}als Doppelschnitts- und Vieleckschnittsverhältnissen, und, wenn nur geradlinige und ebenflächige Figuren untersucht werden, von keinen anderen Bedingungen, als solchen die Rede sein, dass drei oder mehrere Puncte in einer Geraden liegen, zwei oder mehrere Gerade sich in einem Puncte, drei oder mehrere Ebenen in einer Geraden treffen, u. dergl.; da hingegen die einfachen Verhältnisse zwischen Abschnitten einer Geraden, oder zwischen Flächentheilen einer Ebene, oder zwischen Theilen des Raums mittelst des abgekürzten Calculs eben so wenig berücksichtigt werden können, als er die Fälle, wo der Durchschnittspunct von Geraden oder die Durchschnittslinie von Ebenen im Unendlichen liegt, und daher jene Geraden und diese Ebenen einander parallel laufen, besonders anzuzeigen vermag (\Go{or-1.2-s220}{§. 220}, \emph{b} und \Go{or-1.2-s224}{§. 224}, \emph{a}, \emph{b}).

Wir wollen nunmehr die drei Arten räumlicher Ausdehnung einzeln durchgehen, und mit der geraden Linie den Anfang machen.

\SecKey{1.2-s236}§. 236. Man habe ein System von Puncten, \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\), welche in einer Geraden liegen. \(A\) und \(B\) zu Fundamentalpuncten genommen, seien die übrigen Puncte durch folgende Gleichungen bestimmt:
\[\begin{gathered}aA+bB+cC=0,\quad \delta aA+\delta'bB+dD=0,\\ \varepsilon aA+\varepsilon'bB+eE=0,\end{gathered}\]
etc., wo also
\[a+b+c=0,\quad \delta a+\delta'b+d=0,\]
etc. Alsdann sind es, nach \Go{or-1.2-s226}{§. 226}, nur die Verhältnisse \(\delta:\delta'\), \(\varepsilon:\varepsilon'\), etc., welche dieses System von Puncten mit allen anderen ihm collinear verwandten gemein hat, während das Verhältniss \(a:b\) von dem einen dieser Systeme zu dem anderen veränderlich ist. Man lasse demnach gegenwärtig die Coefficienten \(a\), \(b\) und die davon abhängigen \(c\), \(d\), \(e\), \(\ldots\), als solche, die nicht weiter in Rechnung kommen, hinweg und schreibe:
\[A+B+C=0,\quad \delta A+\delta'B+D=0,\quad \varepsilon A+\varepsilon'B+E=0,\]
etc., oder einfacher, da man gleich anfangs statt \(\delta:\delta'\), \(\varepsilon:\varepsilon'\) etc. hätte \(\delta:1\), \(\varepsilon:1\), etc. setzen können:
\[A+B+C=0,\quad \delta A+B+D=0,\quad \varepsilon A+B+E=0,\]
etc.

Eigentlich genommen, werden also in diesen nunmehrigen Gleichungen durch die Buchstaben \(A\), \(B\), \(C\), \(\ldots\) nicht wie bisher bloss die Puncte \(A\), \(B\), \(C\), \(\ldots\) (oder vielmehr die Abschnitte \(AA'\), \(BB'\), \(CC'\), \(\ldots\), \Go{or-1.1-s13}{§. 13}), sondern diese Puncte, jeder noch mit einem gewissen, durch den ganzen Verlauf der Rechnung constanten Coefficienten \NFolio{MB1}{293}\(a\), \(b\), \(c\), \(\ldots\) behaftet, ausgedrückt. Man kann daher mit solchen Gleichungen offenbar die nämlichen algebraischen Operationen, wie mit den bisherigen anstellen, kann, durch successive Elimination der Puncte \(A\) und \(B\), eine Gleichung zwischen je drei anderen Puncten des Systems ableiten, z. B.
\[\begin{gathered}(1-\delta)A+C-D=0,\quad (1-\varepsilon)A+C-E=0,\\ (\delta-\varepsilon)C-(1-\varepsilon)D+(1-\delta)E=0,\end{gathered}\]
etc., darf aber aus diesen Gleichungen nur solche Verhältnisse folgern, welche Functionen der beibehaltenen Coefficienten \(\delta\), \(\varepsilon\), \(\ldots\) allein sind, also nur Doppelschnitts- und Vieleckschnittsverhältnisse, als bei welchen die Coefficienten \(a\), \(b\), \(c\), \(\ldots\), hätte man sie anfänglich auch stehen lassen, zuletzt von selbst herausgefallen sein würden.

Werde z. B. der Werth des Doppelschnittsverhältnisses \((C,\penalty300  D,\penalty300  A,\penalty300  E)\) verlangt. Die hierzu nöthigen Gleichungen zwischen \(C\), \(D\), \(A\) und \(C\), \(D\), \(E\) sind:
\[C-D+(1-\delta)A=0,\quad (\delta-\varepsilon)C-(1-\varepsilon)D+(1-\delta)E=0.\]
Aus der ersteren folgt:
\[\begin{gathered}CA:AD=-1:1,\\{} [\text{oder vielmehr }=-d:c];\end{gathered}\]
aus der letzteren:
\[\begin{gathered}CE:ED=-(1-\varepsilon):(\delta-\varepsilon),\\{} [\text{oder vielmehr }=-d(1-\varepsilon):c(\delta-\varepsilon)];\end{gathered}\]
und durch Verbindung dieser Proportionen:
\[(C, D, A, E)=\frac{\delta-\varepsilon}{1-\varepsilon}.\]

Soll ferner der Werth des Dreieckschnittsverhältnisses
\[\frac{AB}{BC}\cdot\frac{CD}{DE}\cdot\frac{EF}{FA}\]
bestimmt werden, so übersieht man leicht, dass erstlich die Coefficienten \(b\), \(d\), \(f\) der Puncte \(B\), \(D\), \(F\) gar nicht ins Spiel kommen, dass zweitens durch Multiplication von \(AB:BC\) mit \(CD:DE\) der Coefficient \(c\) weggeschafft wird, und wenn man hierein nach\Sic{83} \(EF:FA\) multiplicirt, nicht nur \(e\), sondern auch \(a\) herausfällt.

Auf diese Weise lässt sich also jedes Doppelschnitts- und Vieleckschnittsverhältniss zwischen den Puncten des Systems als Function der Coefficienten \(\delta\), \(\varepsilon\), \(\ldots\) darstellen, so wie diese letzteren selbst nichts anderes, als die Werthe der Doppelschnittsverhältnisse \((A,\penalty300  B,\penalty300  C,\penalty300  D)\), \((A,\penalty300  B,\penalty300  C,\penalty300  E)\), etc. ausdrücken (\Go{or-1.2-s226}{§. 226}).

\SecKey{1.2-s237}\NFolio{MB1}{294}§. 237. Um bei Bestimmung dieser zusammengesetzten Verhältnisse nicht nöthig zu haben, die Werthe der einzelnen einfachen Verhältnisse mit niederzuschreiben, kann man sich folgender aus dem Vorigen leicht fliessender Regel bedienen. --- Für jedes einfache Verhältniss, wie \(AB:BC\), suche man die auf Null reducirte Gleichung zwischen den drei Puncten desselben, \(A\), \(B\), \(C\), stelle auch diese Puncte in derselben Folge, in welcher sie im Verhältnisse selbst vorkommen, also hier zuerst \(A\), dann \(B\) und zuletzt \(C\). Alsdann ist das Product aus den Coefficienten der letzten Puncte aller Gleichungen, dividirt durch das Product aus den Coefficienten aller ersten Puncte, der gesuchte Werth des Vieleckschnittsverhältnisses.

Die nämliche Regel lässt sich auch bei der Werthbestimmung eines Doppelschnittsverhältnisses, \((I,\penalty300  K,\penalty300  L,\penalty300  M)\), anwenden, indem man dasselbe als ein Zweieckschnittsverhältniss \((IL:LK)(KM:MI)\), betrachtet. Man suche daher die Gleichungen zwischen \(I\), \(L\), \(K\) und zwischen \(K\), \(M\), \(I\):
\[\begin{gathered}\iota I+\lambda L+\varkappa K=0,\\ \varkappa'K+\mu M+\iota'I=0;\end{gathered}\]
oder, was dasselbe ist: man drücke jeden der beiden Schneidepuncte \(L\), \(M\) durch die beiden Grenzpuncte \(I\), \(K\) aus, und zwar \(L\) durch \(I\) und \(K\), \(M\) durch \(K\) und \(I\):
\[\begin{gathered}\iota I+\varkappa K\equiv L,\\ \varkappa'K+\iota'I\equiv M,\end{gathered}\]
und man hat sogleich
\[(I, K, L, M)=\varkappa\iota':\iota\varkappa'.\]

\SecKey{1.2-s238}§. 238. Sind nun bei \(n\) Puncten \(A\), \(B\), \(C\), \(D\), \(\ldots\), \(N\) in einer geraden Linie, \(n-3\) zwischen denselben gebildete und von einander unabhängige Doppelschnitts- und Vieleckschnittsverhältnisse gegeben, und soll daraus eines der übrigen dieser Verhältnisse gefunden werden (\Go{or-1.2-s233}{§. 233}), so setze man:
\[A+B+C=0,\quad \delta A+B+D=0,\quad \ldots,\quad \nu A+B+N=0,\]
und bestimme hieraus die Werthe der \(n-3\) gegebenen Verhältnisse und des gesuchten als Functionen der \(n-3\) Coefficienten \(\delta\), \(\varepsilon\), \(\ldots\), \(\nu\). Dies giebt ein System von \(n-2\) Gleichungen, aus denen man, nach Elimination der \(n-3\) Hülfsgrössen \(\delta\), \(\varepsilon\), \(\ldots\), \(\nu\) eine Gleichung zwischen den \(n-3\) gegebenen Verhältnissen und dem gesuchten bekommt, und somit das letztere in Werthen der ersteren ausdrücken kann.

\NFolio{MB1}{295}\Sp{Beispiel}. Bei einem Systeme von sechs Puncten \(A\), \(\ldots\), \(F\) in einer Geraden sind die \(6-3=3\) Dreieckschnittsverhältnisse
\[\begin{aligned}(BC:CA)(AE:EF)(FD:DB)&=p\\ (DE:EC)(CA:AB)(BF:FD)&=q\\ (FA:AE)(EC:CD)(DB:BF)&=r\end{aligned}\]
gegeben. Das Dreieckschnittsverhältniss
\[(AD:DC)(CF:FE)(EB:BA)=x\]
zu finden. --- Man setze:
\[\begin{aligned}A+B+C&=0,\quad &\delta A+B+D&=0,\\ \varepsilon A+B+E&=0,\quad &\zeta A+B+F&=0.\end{aligned}\]

Um nun zuerst die Werthe von \(p\), \(q\), \(r\), \(x\) durch \(\delta\), \(\varepsilon\), \(\zeta\) auszudrücken, bilde man nach der im vorigen §. mitgetheilten Regel die Gruppen von Gleichungen für \(p\)
\[\begin{array}{rrr}B+&C+&A=0,\\ (\zeta-\varepsilon)A-&E+&F=0,\\ \delta F-&\zeta D+&(\delta-\zeta)B=0;\end{array}\]
für \(q\)
\[\begin{array}{rrr}-(1-\varepsilon)D+&(1-\delta)E+&(\delta-\varepsilon)C=0,\\ C+&A+&B=0,\\ (\delta-\zeta)B+&\delta F-&\zeta D=0;\end{array}\]
woraus sich
\[p=\frac{\delta-\zeta}{\delta(\zeta-\varepsilon)},\quad q=\frac{(\delta-\varepsilon)\zeta}{(1-\varepsilon)(\delta-\zeta)}\]
ergiebt.

Durch ein gleiches Verfahren erhält man:
\[r=\frac{\delta(1-\varepsilon)}{\zeta(\delta-1)},\quad x=\frac{\varepsilon(\zeta-1)}{(\delta-1)(\zeta-\varepsilon)};\]
und es ist nur noch übrig, aus diesen vier Gleichungen \(\delta\), \(\varepsilon\), \(\zeta\) zu eliminiren. Zu dem Ende bemerke man, dass in jedem der Brüche, wodurch \(p\), \(q\), \(r\) ausgedrückt werden, die Summe des Zählers und Nenners immer dieselbe ist, nämlich
\[\delta-\zeta+\delta(\zeta-\varepsilon)=v;\]
dass folglich mit Anwendung dieser durch \(v\) bezeichneten Summe
\[\begin{gathered}p=\frac{v}{\delta(\zeta-\varepsilon)}-1,\quad q=\frac{v}{(1-\varepsilon)(\delta-\zeta)}-1,\\ r=\frac{v}{\zeta(\delta-1)}-1\end{gathered}\] \NFolio{MB1}{296}geschrieben werden kann.\Fn{Es folgt hieraus, dass für \(v=0\) sich jede der drei Grössen \(p\), \(q\), \(r\) und mithin auch ihr Product auf \(-1\) reducirt. In der That findet sich dieses Product \[pqr=(FA:AB)(BC:CD)(DE:EF)=\frac{\delta-\varepsilon}{(\zeta-\varepsilon)(\delta-1)}=\frac{v}{(\zeta-\varepsilon)(\delta-1)}-1.\]} Man setze daher zur Abkürzung
\[\frac{1}{1+p}=p',\quad \frac{1}{1+q}=q',\quad \frac{1}{1+r}=r',\]
so wird
\[vp'=\delta(\zeta-\varepsilon),\quad vq'=(1-\varepsilon)(\delta-\zeta),\quad vr'=\zeta(\delta-1).\]
Hieraus findet sich weiter:
\[\begin{gathered}v(1-q'-r')=\zeta(1-\varepsilon),\quad v(1-r'-p')=\delta(1-\zeta),\\ v(1-p'-q')=\varepsilon(\delta-\zeta);\end{gathered}\]
mithin, wenn man das Product aus diesen drei Gleichungen durch das Product aus den drei vorhergehenden dividirt:
\[\frac{(1-q'-r')(1-r'-p')(1-p'-q')}{p'q'r'}=\frac{\varepsilon(1-\zeta)}{(\zeta-\varepsilon)(\delta-1)}=-x,\]
oder, wenn \(p'\), \(q'\), \(r'\) wiederum durch \(p\), \(q\), \(r\) ausgedrückt werden:
\[x=\frac{(1-qr)(1-rp)(1-pq)}{(1+p)(1+q)(1+r)}.\]

Setzt man z. B. \(p=-2\), \(q=-2\), \(r=-\frac{5}{4}\), so wird hiernach \(x=27\). Es finden diese Werthe statt für
\[AB=BC=CD=DE=EF.\]

\ShortRule
\SecKey{1.2-s239}§. 239. Betrachten wir jetzt ein System von Puncten \(A\), \(B\), \(\ldots\), welche in einer Ebene enthalten sind. Auf \(A\), \(B\), \(C\) als Fundamentalpuncte bezogen, seien die Gleichungen für die übrigen Puncte:
\[\begin{gathered}aA+bB+cC+dD=0,\\ \varepsilon aA+\varepsilon'bB+\varepsilon''cC+eE=0,\\ \zeta aA+\zeta'bB+\zeta''cC+fF=0,\end{gathered}\]
u. s. w., also
\[a+b+c+d=0,\quad \varepsilon a+\varepsilon'b+\varepsilon''c+e=0,\]
etc. Da wir nun gegenwärtig bloss diejenigen Eigenschaften des Systems berücksichtigen wollen, die dasselbe mit einem ihm collinear verwandten, als solchen, gemein hat, und da hierbei nur die Verhältnisse \(\varepsilon:\varepsilon':\varepsilon''\), \(\zeta:\zeta':\zeta''\), etc. unverändert bleiben (\Go{or-1.2-s219}{§. 219}), so lassen wir abermals die Coefficienten \(a\), \(b\), \(c\), \(d\), \(e\), \(f\), \(\ldots\) weg, setzen auch, weil es nicht auf die absoluten Werthe von \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\), sondern \NFolio{MB1}{297}bloss auf ihr gegenseitiges Verhältniss ankommt, \(\varepsilon''=1\), und eben so \(\zeta''=1\), etc. und schreiben hiernach jene Gleichungen unter folgender einfachst möglicher Form:
\[\begin{aligned}A+B+C+D&=0,\\ \varepsilon A+\varepsilon'B+C+E&=0,\\ \zeta A+\zeta'B+C+F&=0,\end{aligned}\]
u. s. w.

Zur richtigen Anwendung dieser Gleichungen haben wir uns, ebenso wie in \Go{or-1.2-s236}{§. 236}, nur vorzustellen, dass \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) nicht mehr bloss Puncte, sondern Puncte, jeder mit einem gewissen während der ganzen Rechnung unveränderlichen Coefficienten verbunden, bedeuten. Hieraus folgt wiederum, dass die Rechnung mit diesen Gleichungen ganz dieselbe, wie mit den anfänglichen, nicht abgekürzten, ist, und dass man durch successive Elimination der Fundamentalpuncte \(A\), \(B\), \(C\) eine Gleichung zwischen je vier anderen Puncten des Systems entwickeln kann.

\SecKey{1.2-s240}§. 240. \(A\), \(B\), \(C\) in der jetzt angegebenen Bedeutung genommen, drückt \(\varepsilon A+\varepsilon'B\) einen Punct der Geraden \(AB\) aus, (dessen Lage gegen \(A\) und \(B\) erst durch Zusammensetzung des Verhältnisses \(\varepsilon:\varepsilon'\) mit dem der weggelassenen Coefficienten, \(a:b\), vollkommen bestimmt wird). Eben so ist \(C+E\) ein gewisser in \(CE\) liegender Punct, (nicht eben der Mittelpunct (\Go{or-1.1-s30}{§. 30}), sondern der Punct \(cC+eE\)). Da nun
\[\varepsilon A+\varepsilon'B+C+E=0,\]
so folgt
\[\varepsilon A+\varepsilon'B=-(C+E)\]
\(\equiv\) dem Durchschnitte der Geraden \(AB\) und \(CE\). Heisse dieser \(P\), so kann man setzen:
\[\varepsilon A+\varepsilon'B=-C-E=P,\]
ohne dem \(P\) einen anderen Coefficienten, als die Einheit zu geben, indem man den Coefficienten, welchen \(P\) hiernach eigentlich erhalten sollte,
\[[\varepsilon a+\varepsilon'b=-(c+e)],\]
eben so mit dem Buchstaben \(P\), wie \(a\) mit \(A\), \(b\) mit \(B\), etc. vereinigt denkt.

Allgemein also: besteht zwischen den vier Puncten des Systems \(I\), \(K\), \(L\), \(M\) die Gleichung
\[\iota I+\varkappa K+\lambda L+\mu M=0,\]
so folgt daraus für den Durchschnitt \(P\) der Linien \(IK\) und \(LM\):
\[P=\pm(\iota I+\varkappa K)=\mp(\lambda L+\mu M).\]

\NFolio{MB1}{298}Ob man \(P=+\) oder \(-(\iota I+\varkappa K)\) setzt, ist gleichgültig. Nur muss man bei dem einmal Gesetzten im Fortgange der Rechnung bleiben, und darf, wenn man
\[P=+(\iota I+\varkappa K)\]
genommen, den anderen Werth nicht \(+\), sondern \(-(\lambda L+\mu M)\) nehmen, und umgekehrt. Eben so leuchtet ein, dass die positive Annahme sämmtlicher Glieder in den Gleichungen des vorigen §., so wie in den analogen Gleichungen des \Go{or-1.2-s236}{§. 236}, nicht wesentlich nothwendig ist. Man kann eben so gut
\[A-B+C=D,\quad \varepsilon A+\varepsilon'B-C=E,\]
etc. setzen, muss aber nur mit den einmal gewählten Zeichen die Rechnung gleichförmig fortführen.

So wie übrigens zwischen je drei Puncten, z. B. \(I\), \(K\), \(P\), welche der Construction nach in einer Geraden liegen, immer eine Gleichung stattfindet, so folgt auch umgekehrt, dass, wenn zwischen drei Puncten einer Ebene eine Gleichung sich durch den Calcul ergiebt, diese drei Puncte in einer Geraden liegen.

\SecKey{1.2-s241}§. 241. Die Berechnung der Doppelschnitts- und Vieleckschnittsverhältnisse geschieht auf dieselbe Art, wie in dem Vorigen bei einem Systeme von Puncten in einer Geraden. Zuerst sucht man nach Anleitung des vorigen §. für jedes einfache Verhältniss besonders, die Gleichung zwischen den drei in einer Geraden enthaltenen Puncten desselben, und verfährt dann nach der in \Go{or-1.2-s237}{§. 237} angegebenen Regel.

Soll z. B. der Werth eines Doppelschnittsverhältnisses von der Form \((I,\penalty300  K,\penalty300  LM,\penalty300  NO)\) gefunden werden, so suche man zuerst die Gleichungen zwischen \(I\), \(K\), \(L\), \(M\) und \(I\), \(K\), \(N\), \(O\). Seien diese:
\[\EqKey{or-eq-1328-1}\iota I+\varkappa K+\lambda L+\mu M=0,\tag*{1)}\]
\[\EqKey{or-eq-1328-2}\iota'I+\varkappa'K+\nu N+oO=0.\tag*{2)}\]
Sei ferner
\[IK\cdot LM\equiv P,\quad IK\cdot NO\equiv Q,\]
so ist
\[\begin{gathered}\iota I+\varkappa K=P,\\ \varkappa'K+\iota'I=Q,\end{gathered}\]
folglich
\[(I, K, LM, NO)=(I, K, P, Q)=\iota'\varkappa:\iota\varkappa'.\]

Zugleich sieht man hieraus, dass man, auch ohne erst die Bezeichnungen \(P\) und \(Q\) zu gebrauchen, zu dem Werthe des Doppelschnittsverhältnisses \((I,\penalty300  K,\penalty300  LM,\penalty300  NO)\) aus den Gleichungen \Go{or-eq-1328-1}{1)} und \Go{or-eq-1328-2}{2)} \NFolio{MB1}{299}unmittelbar gelangen kann, wenn man darin \(\lambda L+\mu M\) und \(\nu N+oO\) sogleich als die Puncte nimmt, welche in dem Ausdrucke des Doppelschnittsverhältnisses durch \(LM\) und \(NO\) angezeigt werden. --- Eben so lässt sich auch die Berechnung eines Vieleckschnittsverhältnisses abkürzen, wenn die Schneidepuncte der Seiten nicht geradezu, sondern statt jedes derselben zwei Puncte gegeben sind, die mit dem Schneidepuncte in einer Geraden liegen, wie in \Go{or-1.2-s221}{§. 221}, 3.

Hat man nun auf diese Weise die Werthe aller bei der Aufgabe in Betracht kommenden Doppelschnitts- und Vieleckschnittsverhältnisse durch die \(2(n-4)\) Hülfsgrössen \(\varepsilon\) und \(\varepsilon'\), \(\zeta\) und \(\zeta'\), etc. ausgedrückt, so kann man durch Elimination dieser letzteren die zu bestimmende Relation zwischen den \(2n-8\) gegebenen Verhältnissen und einem \((2n-7)\)ten gesuchten, so wie die anderen hierhergehörigen Eigenschaften der Figur, entwickeln.

\SecKey{1.2-s242}§. 242. \Sp{Zusätze}. \emph{a}) Wie schon aus \Go{or-1.2-s221}{§. 221}, 4 folgt, und auch aus dem vorigen §. sich ganz leicht finden lässt, sind die Hülfsgrössen \(\varepsilon\) und \(\varepsilon'\), \(\zeta\) und \(\zeta'\), etc. Werthe von Doppelschnittsverhältnissen in den Linien \(AC\) und \(BC\), nämlich:
\[\varepsilon=(A, C, BD, BE),\quad \varepsilon'=(B, C, AD, AE),\]
u. s. w., so dass hiernach, schon durch die anfänglichen Gleichungen selbst, jeder der \(n-4\) Puncte \(E\), \(F\), .. in Bezug auf die vier ersten \(A\), .., \(D\) durch zwei Doppelschnittsverhältnisse bestimmt ist.

\emph{b}) Wenn einer von den \(n\) Puncten der Figur, \(G\), mit zwei anderen derselben, \(E\) und \(F\), in einer Geraden liegt, so ist damit von den zwei zur Bestimmung von \(G\) nöthigen Doppelschnittsverhältnissen das eine schon als gegeben anzusehen. Denn sind \(H\), \(I\) irgend zwei andere ausserhalb der Geraden \(EFG\) liegende Puncte der Figur, so sind die Puncte \(EF\cdot GH\) und \(EF\cdot GI\) mit \(G\) identisch, und mithin (\Go{or-1.2-s182}{§. 182}):
\[(E, F, GH, GI)=1;\]
so wie umgekehrt aus dieser Gleichung folgt, dass \(E\), \(F\), \(G\) in einer Geraden liegen. Das andere, oder vielmehr das einzige in diesem Falle zur vollkommenen Bestimmung von \(G\) erforderliche Doppelschnittsverhältniss, so wie die Bedingung selbst, dass \(E\), \(F\), \(G\) in einer Geraden sind, wird am einfachsten dargestellt, wenn man \(G\) auf \(E\) und \(F\) unmittelbar bezieht und daher
\[\eta E+F+G=0\]
setzt. Denn aus den Gleichungen für \(E\) und \(F\) folgt:
\[(\varepsilon-\zeta)A+(\varepsilon'-\zeta')B+E-F=0,\] \NFolio{MB1}{300}und hieraus in Verbindung mit
\[G+F+\eta E=0\]
das Doppelschnittsverhältniss:
\[(E, F, AB, G)=-\eta.\]

So vielmal also bei einem Systeme von \(n\) Puncten in einer Ebene der Fall eintritt, dass drei Puncte desselben in einer Geraden liegen, um eben so viel Einheiten wird die Anzahl der Hülfsgrössen \(\varepsilon\), \(\varepsilon'\), \(\ldots\) kleiner als \(2n-8\) sein können, um eben so viel aber die Anzahl der gegebenen Doppelschnittsverhältnisse kleiner als \(2n-8\) sein müssen, wenn zwischen letzteren gegenseitige Unabhängigkeit noch stattfinden soll.

\SecKey{1.2-s243}§. 243. Folgende Beispiele werden das Bisherige noch deutlicher machen.

1) Die einfachste ebene Figur, worauf der abgekürzte barycentrische Calcul angewendet werden kann, ist das aus vier Puncten entstehende ebene Netz, indem man hier noch keiner Hülfsgrössen bedarf. Alle bei dem Netze vorkommenden Doppelschnitts- und Vieleckschnittsverhältnisse, so wie die merkwürdigen Fälle, wo drei oder mehrere Puncte in einer Geraden liegen, etc. können mittelst dieses Calculs, leichter als auf jede andere Weise, gefunden werden. Um dieses nur an den in \Go{or-1.2-s198}{§. 198} entwickelten Eigenschaften zu zeigen, so setze man (\Go{or-fig-MB1_237.43}{Fig. 43}):
\[A+B+C+D=0.\]
Hieraus folgt:
\[-B-C=A+D=A'\]
(\Go{or-1.2-s240}{§. 240})
\[\begin{gathered}-C-A=B+D=B'\\ -A-B=C+D=C',\end{gathered}\]
und hieraus weiter:
\[\begin{gathered}B-C=B'-C'=F\\ C-A=C'-A'=G\\ A-B=A'-B'=H;\end{gathered}\]
mithin:
\[F+G+H=0,\]
d. h. \(F\), \(G\), \(H\) liegen in einer Geraden. Aus den Werthen für \(A'\), \(B'\), \(C'\) ergiebt sich ferner:
\[B'+C'=B+C+2D=D-A=A'',\]
und eben so
\[C'+A'=D-B=B'',\quad A'+B'=D-C=C'';\] \NFolio{MB1}{301}folglich
\[B-C=B'-C'=C''-B''=F,\]
etc., d. h. die Gerade \(B''C''\) geht durch den Durchschnitt \(F\) der Geraden \(BC\) und \(B'C'\), u. s. w.

Sodann fliesst aus
\[A'=A+D\text{ und }A''=D-A\]
das Doppelschnittsverhältniss
\[(A, D, A', A'')=-1;\]
und aus den durch \(A\), \(B\), \(C\) ausgedrückten Werthen von \(A'\), \(B'\), \(C'\) das Dreieckschnittsverhältniss:
\[(BA':A'C)(CB':B'A)(AC':C'B)=1.\]

2) Die Dreiecke \(ABC\) und \(A'B'C'\) in \Go{or-fig-MB1_237.43}{Fig. 43} haben eine solche Lage gegen einander, dass erstlich die Spitzen von \(A'B'C'\) in den Seiten von \(ABC\) liegen, und dass zweitens die Geraden, welche die gegenüberliegenden Spitzen beider Dreiecke verbinden, sich in einem Puncte \(D\) schneiden. Wir wollen nunmehr von diesen zwei Bedingungen das einemal nur die eine und das anderemal nur die andere gelten lassen, und somit die vorigen Sätze auf zweifache Weise zu verallgemeinern suchen.

Seien demnach \(ABC\) und \(A'B'C'\) (\Go{or-fig-MB1_301.52}{Fig. 52}) zwei Dreiecke in einer Ebene, von welchen die Spitzen \(A\), \(B\), \(C\) des einen den Spitzen \(A'\), \(B'\), \(C'\) des anderen bloss dergestalt entsprechen, dass die Geraden, welche die sich entsprechenden Spitzen verbinden, in einem und demselben Puncte \(D\) zusammentreffen. Die dieser Figur zum Grunde zu legenden Gleichungen werden daher sein:
\[A+B+C+D=0,\]
und nach \Go{or-1.2-s242}{§. 242}, \emph{b}
\[\begin{gathered}A'=\alpha A+D,\quad B'=\beta B+D,\\ C'=\gamma C+D.\end{gathered}\]

\Figs{\OneFig{MB1_301.52}{52}}
Heissen nun wiederum die Durchschnitte je zweier sich entsprechenden Seiten:
\[BC\cdot B'C'\equiv F,\quad CA\cdot C'A'\equiv G,\quad AB\cdot A'B'\equiv H,\]
so ist:
\[\begin{gathered}B'-C'=\beta B-\gamma C=F,\\ C'-A'=\gamma C-\alpha A=G,\\ A'-B'=\alpha A-\beta B=H,\end{gathered}\]
mithin
\[F+G+H=0,\] \NFolio{MB1}{302}so dass folglich auch hier die Durchschnitte \(F\), \(G\), \(H\) der drei Paare sich entsprechender Seiten in einer Geraden liegen\Fn{Man wird bald finden, dass dieser Satz, ähnlicherweise wie der speciellere (\Go{or-1.2-s207}{§. 207}), sich auch ohne Rechnung mit Hülfe einer Construction im körperlichen Raume darthun lässt, und dass er selbst dann gilt, wenn die beiden Dreiecke nicht mehr in einer und derselben Ebene liegen.}.

Seien die Durchschnittspuncte je zweier sich nicht entsprechenden Seiten:
\[\begin{gathered}BC\cdot C'A'\equiv M,\quad CA\cdot A'B'\equiv N,\quad AB\cdot B'C'\equiv O,\\ BC\cdot A'B'\equiv P,\quad CA\cdot B'C'\equiv Q,\quad AB\cdot C'A'\equiv R.\end{gathered}\]
Um die Ausdrücke dieser Puncte zu erhalten, hat man:
\[\begin{aligned}A'&=\alpha A+D=(\alpha-1)A-B-C\\ B'&=\beta B+D=-A+(\beta-1)B-C\\ C'&=\gamma C+D=-A-B+(\gamma-1)C,\end{aligned}\]
folglich
\[(\alpha-1)C'+A'=-\alpha B+[(\gamma-1)(\alpha-1)-1]C=M,\]
und eben so
\[\begin{gathered}(\beta-1)A'+B'=N,\quad (\gamma-1)B'+C'=O,\\ A'+(\alpha-1)B'=P,\quad B'+(\beta-1)C'=Q,\quad C'+(\gamma-1)A'=R.\end{gathered}\]

Hieraus ergeben sich die Dreieckschnittsverhältnisse:
\[\begin{aligned}\frac{C'M}{MA'}\cdot\frac{A'N}{NB'}\cdot\frac{B'O}{OC'}&=\frac{1}{(\alpha-1)(\beta-1)(\gamma-1)},\\ \frac{A'P}{PB'}\cdot\frac{B'Q}{QC'}\cdot\frac{C'R}{RA'}&=(\alpha-1)(\beta-1)(\gamma-1),\end{aligned}\]
folglich
\[\frac{B'O.B'Q}{OC'.QC'}\cdot\frac{C'M.C'R}{MA'.RA'}\cdot\frac{A'N.A'P}{NB'.PB'}=1;\]
und auf gleiche Weise:
\[\frac{BM.BP}{MC.PC}\cdot\frac{CN.CQ}{NA.QA}\cdot\frac{AO.AR}{OB.RB}=1;\]
also:

\emph{Wenn zwei Dreiecke in einer Ebene eine solche Lage gegen einander haben, dass die drei Geraden, welche die gleichnamigen Spitzen verbinden, sich in einem Puncte schneiden, so ist das Product aus den Verhältnissen, nach welchen jede Seite des einen Dreiecks von den zwei ungleichnamigen Seiten des anderen geschnitten wird, der Einheit gleich.}

Lässt man den Punct \(A'\) in \(AD\) fortrücken, bis er in die Seite \(BC\) fällt, und eben so \(B'\) in \(BD\) bis \(CA\), \(C'\) in \(CD\) bis \(AB\), so \NFolio{MB1}{303}fallen \(M\), \(P\) mit \(A'\); \(N\), \(Q\) mit \(B'\); \(O\), \(R\) mit \(C'\) zusammen, und die linke Seite der letzteren Gleichung geht über in das Quadrat des für den speciellen Fall 1) der Einheit gleich gefundenen Dreieckschnittsverhältnisses.

3) Wir nehmen jetzt zweitens an, dass die Spitzen des Dreiecks \(A'B'C'\) (\Go{or-fig-MB1_303.53}{Fig. 53}) in den Seiten des Dreiecks \(ABC\) liegen, dass aber die Geraden durch die gegenüberstehenden Spitzen sich nicht in Einem, sondern in den drei Puncten
\[\begin{gathered}BB'\cdot CC'\equiv D,\quad CC'\cdot AA'\equiv E,\\ AA'\cdot BB'\equiv F\end{gathered}\]
schneiden. Sei ferner:
\[AA'\cdot B'C'\equiv I,\quad BB'\cdot C'A'\equiv K,\quad CC'\cdot A'B'\equiv L.\]

\Figs{\OneFig{MB1_303.53}{53}}
Es erhellet nun sogleich, dass zur Construction dieser Figur nur die fünf Puncte \(A\), \(B\), \(C\), \(D\) und der in \(BC\) liegende \(A'\) gegeben zu sein brauchen, indem sich daraus alle übrigen bloss durch Ziehen gerader Linien finden lassen. Man setze daher:
\[\EqKey{or-eq-1347-1}A+B+C+D=0,\tag*{1)}\]
\[\EqKey{or-eq-1347-2}B+cC=A',\tag*{2)}\]
so werden sich alle bei dieser Figur vorkommenden Doppelschnitts- und Vieleckschnittsverhältnisse als Functionen von \(c\) ergeben, und es wird daher schon zwischen je zwei solchen Verhältnissen immer eine Relation stattfinden. Es folgen nämlich aus \Go{or-eq-1347-1}{1)} und \Go{or-eq-1347-2}{2)} die Ausdrücke der übrigen Puncte:
\[\EqKey{or-eq-1347-3}A+C=-B-D=B',\tag*{3)}\]
\[\EqKey{or-eq-1347-4}A+B=-C-D=C',\tag*{4)}\]
aus \Go{or-eq-1347-2}{2)} und \Go{or-eq-1347-4}{4)}:
\[\EqKey{or-eq-1347-5}A+A'=cC+C'=E,\tag*{5)}\]
aus \Go{or-eq-1347-2}{2)} und \Go{or-eq-1347-3}{3)}:
\[\EqKey{or-eq-1347-6}cA+A'=B+cB'=F,\tag*{6)}\]
aus \Go{or-eq-1347-2}{2)}, \Go{or-eq-1347-3}{3)} und \Go{or-eq-1347-4}{4)}:
\[\EqKey{or-eq-1347-7}(1+c)A+A'=cB'+C'=I,\tag*{7)}\]
etc., und aus diesen Gleichungen die Werthe folgender Doppelschnittsverhältnisse durch \(c\) ausgedrückt: aus \Go{or-eq-1347-5}{5)} und \Go{or-eq-1347-6}{6)}:
\[(A, A', E, F)=c,\]
aus \Go{or-eq-1347-5}{5)} und \Go{or-eq-1347-7}{7)}:
\[(A, A', E, I)=1+c,\] \NFolio{MB1}{304}aus \Go{or-eq-1347-6}{6)} und \Go{or-eq-1347-7}{7)}:
\[(A, A', F, I)=\frac{1+c}{c}.\]

Wir haben demnach folgende Relationen zwischen Doppelschnittsverhältnissen:
\[\begin{aligned}&(A', I, A, E)=(A', I, F, A)=-(A, A', E, F)\\ &=(B', K, B, F)=(B', K, D, B)=\text{ etc. }=-c.\end{aligned}\]

Die Gleichheit der beiden ersten Doppelschnittsverhältnisse lässt sich auch so ausdrücken, dass das Verhältniss \(A'A:AI\) die mittlere Proportionalgrösse ist zwischen den Verhältnissen \(A'E:EI\) und \(A'F:FI\), oder, was auf dasselbe hinauskommt, dass
\[A'A^{2}:IA^{2}=A'E.A'F:IE.IF.\]

Noch bieten sich in der Figur mehrere Dreieckschnittsverhältnisse zur Untersuchung dar. --- Aus den Gleichungen \Go{or-eq-1347-2}{2)}, \Go{or-eq-1347-3}{3)}, \Go{or-eq-1347-4}{4)} fliesst:
\[\EqKey{or-eq-1350-c}(BA':A'C)(CB':B'A)(AC':C'B)=c.\tag{\(c\)}\]
Sei ferner
\[BC\cdot B'C'\equiv M,\quad CA\cdot C'A'\equiv N,\quad AB\cdot A'B'\equiv O,\]
so hat man aus \Go{or-eq-1347-3}{3)} und \Go{or-eq-1347-4}{4)}:
\[B-C=-B'+C'\equiv M,\]
aus \Go{or-eq-1347-5}{5)}:
\[cC-A=-C'+A'=N,\]
aus \Go{or-eq-1347-6}{6)}:
\[cA-B=-A'+cB'=O.\]
Hieraus ergeben sich die Dreieckschnittsverhältnisse:
\[\EqKey{or-eq-1350-d}(BM:MC)(CN:NA)(AO:OB)=-\frac{1}{c^{2}},\tag{\(d\)}\]
\[\EqKey{or-eq-1350-e}(B'M:MC')(C'N:NA')(A'O:OB')=-c;\tag{\(e\)}\]
und wir erhalten damit folgendes Theorem:

\emph{Wird in ein Dreieck (\(ABC\)) ein anderes (\(A'B'C'\)) beschrieben, so ist erstlich das Dreieckschnittsverhältniss \Go{or-eq-1350-d}{(\(d\))}, nach welchem die Seiten des umschriebenen Dreiecks von den gegenüberliegenden Seiten des einbeschriebenen geschnitten werden, gleich dem negativen Quadrate des Umgekehrten des Dreieckschnittsverhältnisses \Go{or-eq-1350-e}{(\(e\))}, nach welchem die Seiten des einbeschriebenen Dreiecks von den Seiten des umschriebenen geschnitten werden; und zweitens das letztere Dreieckschnittsverhältniss \Go{or-eq-1350-e}{(\(e\))} gleich dem negativen Werthe des Dreieckschnittsverhältnisses \Go{or-eq-1350-c}{(\(c\))}, nach welchem die Seiten des umschriebenen Dreiecks von den Spitzen des einbeschriebenen getheilt werden.}

Von den drei Dreiecken \(ABC\), \(A'B'C'\), \(DEF\) haben die zwei ersten ihre Spitzen in den Seiten des dritten liegen und sind daher \NFolio{MB1}{305}als in das dritte einbeschrieben zu betrachten. Nehmen wir nun zuerst \(DEF\) als umschriebenes und \(ABC\) als einbeschriebenes Dreieck, so ist nach dem ersten Theile des vorigen Satzes, und weil
\[EF\cdot BC\equiv A',\quad FD\cdot CA\equiv B',\quad DE\cdot AB\equiv C':\]
\[\begin{gathered}(EA':A'F)(FB':B'D)(DC':C'E)\\ =-1:[(BA':A'C)(CB':B'A)(AC':C'B)]^{2}.\end{gathered}\]

Nehmen wir zweitens \(A'B'C'\) als das in \(DEF\) einbeschriebene Dreieck, so ist nach dem zweiten Theile des Satzes, und weil \(EF\cdot B'C'\equiv I\), etc.:
\[\begin{gathered}(B'I:IC')(C'K:KA')(A'L:LB')\\ =-(EA':A'F)(FB':B'D)(DC':C'E).\end{gathered}\]

Durch Verbindung dieser zwei Gleichungen erhalten wir aber zu dem obigen Satze noch folgenden dritten Theil:

\emph{Das Dreieckschnittsverhältniss, nach welchem die Seiten des einbeschriebenen Dreiecks (\(A'B'C'\)) von den Geraden, welche die Spitzen desselben mit den gegenüberliegenden Spitzen des umschriebenen (\(ABC\)) verbinden, geschnitten werden, ist gleich dem Quadrate des Umgekehrten des Dreieckschnittsverhältnisses, nach welchem die Seiten des umschriebenen Dreiecks von den Spitzen des einbeschriebenen geschnitten werden.}

4) Als letztes Beispiel diene ein Viereck \(ABCD\) (\Go{or-fig-MB1_305.54}{Fig. 54}), in welches ein anderes Viereck \(EFGH\) einbeschrieben ist, so dass \(E\) in \(AB\), \(F\) in \(BC\), etc. liegt. Man setze diesen einfachen Bedingungen zufolge:
\[\left\{\begin{aligned}A+B+C+D&=0,\\ eA+B+E&=0,\\ fB+C+F&=0,\\ gC+D+G&=0,\\ hD+A+H&=0.\end{aligned}\right.\tag*{I)}\]
Alle bei dieser Figur statthabenden Doppelschnitts- und Vieleckschnittsverhältnisse werden sich daher durch \(e\), \(f\), \(g\), \(h\) ausdrücken lassen, und man wird folglich aus je vier solchen Verhältnissen den Werth jedes fünften bestimmen können. Sei demnach die Aufgabe vorgelegt:

\Figs{\OneFig{MB1_305.54}{54}}
Aus den vier Doppelschnittsverhältnissen
\[\begin{gathered}(E, G, BD, AC)=a,\quad (F, H, AC, BD)=b,\\ (A, C, EG, FH)=c,\quad (B, D, FH, EG)=d,\end{gathered}\] \NFolio{MB1}{306}nach welchen die Diagonalen des einbeschriebenen Vierecks von den Diagonalen des umschriebenen, und umgekehrt die letzteren von den ersteren geschnitten werden, das Viereckschnittsverhältniss
\[(AE:EB)(BF:FC)(CG:GD)(DH:HA)=x\]
zu finden, nach welchem die Seiten des umschriebenen Vierecks von den Spitzen des einbeschriebenen getheilt werden.

Aus den Gleichungen I) folgern wir:
\[\begin{gathered}gE+eG+e(1-g)D+g(1-e)B=0,\\ G+E-(1-e)A-(1-g)C=0,\\ hF+fH+h(1-f)C+f(1-h)A=0,\\ H+F-(1-f)B-(1-h)D=0,\end{gathered}\]
und hieraus die gegebenen Doppelschnittsverhältnisse in Werthen von \(e\), \(\ldots\), \(h\):
\[\begin{gathered}(E, G, BD, AC)=a=\frac{e}{g},\quad (F, H, AC, BD)=b=\frac{f}{h},\\ (A, C, EG, FH)=c=\frac{f(1-g)(1-h)}{h(1-e)(1-f)},\\ (B, D, FH, EG)=d=\frac{g(1-e)(1-h)}{e(1-f)(1-g)}.\end{gathered}\]
Der Werth von \(x\) ergiebt sich unmittelbar aus den Gleichungen I):
\[x=1:efgh.\]

Mittelst der vier Gleichungen für \(a\), .., \(d\) sind nun umgekehrt die Werthe von \(e\), .., \(h\), durch \(a\), .., \(d\) ausgedrückt, zu suchen und hierauf in der Gleichung für \(x\) zu substituiren, welches nachstehende Rechnung giebt. Zuerst hat man:
\[\begin{gathered}\frac{abd}{c}=\left(\frac{1-e}{1-g}\right)^{2}=a^{2}\left(\frac{1-e}{a-e}\right)^{2},\\ \frac{acd}{b}=\left(\frac{1-h}{1-f}\right)^{2}=\frac{1}{b^{2}}\left(\frac{b-f}{1-f}\right)^{2};\end{gathered}\]
mithin, wenn man zur Abkürzung \(a\), \(b\), \(c\), \(d\) resp. \(=\alpha^{2}\), \(\beta^{2}\), \(\gamma^{2}\), \(\delta^{2}\) setzt:
\[\frac{\beta\delta}{\alpha\gamma}=\frac{1-e}{\alpha^{2}-e},\quad \alpha\beta\gamma\delta=\frac{\beta^{2}-f}{1-f}.\]
Hieraus fliesst nun sogleich:
\[\begin{gathered}e=\frac{\alpha(\alpha\beta\delta-\gamma)}{\beta\delta-\alpha\gamma},\quad f=\frac{\beta(\alpha\gamma\delta-\beta)}{\alpha\beta\gamma\delta-1},\\ g=\frac{e}{\alpha^{2}}=\frac{\alpha\beta\delta-\gamma}{\alpha(\beta\delta-\alpha\gamma)},\quad h=\frac{f}{\beta^{2}}=\frac{\alpha\gamma\delta-\beta}{\beta(\alpha\beta\gamma\delta-1)};\end{gathered}\] \NFolio{MB1}{307}und man bekommt, wenn man noch die Quadratwurzel von \(x\) mit \(\xi\) bezeichnet, folgendes Resultat:
\[\xi=\frac{(\beta\delta-\alpha\gamma)(\alpha\beta\gamma\delta-1)}{(\alpha\beta\delta-\gamma)(\alpha\gamma\delta-\beta)}.\]

Die jetzt betrachtete Figur besteht eben so aus zwei in einander beschriebenen Vierecken, wie die vorherige (\Go{or-fig-MB1_303.53}{Fig. 53}) aus zwei Dreiecken zusammengesetzt war. Es lässt sich daher erwarten, dass mit den sehr einfachen und merkwürdigen Relationen, welche wir bei den zwei in einander beschriebenen Dreiecken entdeckten, einige analoge Relationen auch bei der Figur der zwei Vierecke vorkommen werden. Um dieses näher zu untersuchen, folgere man aus den Gleichungen I):
\[\begin{gathered}efA-C+fE-F=0,\quad fgB-D+gF-G=0,\\ ghC-A+hG-H=0,\quad heD-B+eH-E=0.\end{gathered}\]
Hiernach ist, wenn
\[EF\cdot AC\equiv I,\quad FG\cdot BD\equiv K,\quad GH\cdot AC\equiv L,\quad HE\cdot BD\equiv M\]
gesetzt wird:
\[(A, C, I, L)=(B, D, K, M)=1:efgh\tag*{[\(a\)]}\]
\[(EI:IF)(FK:KG)(GL:LH)(HM:ME)=1:efgh.\tag*{[\(b\)]}\]

Setzt man ferner
\[EF\cdot BD\equiv P,\quad FG\cdot CA\equiv Q,\quad GH\cdot DB\equiv R,\quad HE\cdot AC\equiv S,\]
so ist wegen \((1-e+ef)B-eD+E+eF=0\):
\[P=E+eF\]
und eben so
\[Q=F+fG,\quad R=G+gH,\quad S=H+hE,\]
folglich
\[(EP:PF)(FQ:QG)(GR:RH)(HS:SE)=efgh.\tag*{[\(c\)]}\]
Endlich ist
\[\begin{gathered}(e-1)gA+(1-g)D+gE+G=0,\\ (g-1)eC+(1-e)B+eG+E=0,\end{gathered}\]
und daher
\[(E, G, AD, BC)=1:eg,\tag*{[\(d\)]}\]
und eben so
\[(F, H, AB, CD)=1:fh.\tag*{[\(d\)]}\]
Alles dieses zusammengenommen bildet nun folgenden Satz:

\emph{Wird in ein ebenes Viereck \(ABCD\) ein anderes einbeschrieben, dessen Spitzen \(E\), \(F\), \(G\), \(H\) resp. in die Seiten \(AB\), \(BC\), \(CD\), \(DA\) des ersteren fallen, so haben gleiche Werthe mit einander:}

\NFolio{MB1}{308}1) \emph{das Viereckschnittsverhältniss [\(x\)], nach welchem die Seiten des ersten oder umschriebenen Vierecks von den Spitzen des zweiten oder einbeschriebenen getheilt werden;}

2) \emph{das Viereckschnittsverhältniss [\(b\)], nach welchem die Seiten \(EF\), \(\ldots\) des zweiten Vierecks von den Diagonalen \(AC\), \(BD\) des ersten abwechselnd geschnitten werden;}

3) \emph{das Umgekehrte des Viereckschnittsverhältnisses [\(c\)], nach welchem die Seiten \(EF\), \(\ldots\) des zweiten Vierecks von den Diagonalen \(BD\), \(AC\) des ersten abwechselnd geschnitten werden;}

4) \emph{jedes der zwei Doppelschnittsverhältnisse [\(a\)], nach welchen die Diagonalen \(AC\), \(BD\) des ersten Vierecks, \(AC\) von den Seiten \(EF\) und \(GH\), \(BD\) von den Seiten \(FG\) und \(HE\) des zweiten Vierecks getheilt werden;}

5) \emph{das Product aus den zwei Doppelschnittsverhältnissen [\(d\)], nach welchen die Diagonalen \(EG\), \(FH\) des zweiten Vierecks, \(EG\) von den Seiten \(DA\) und \(BC\), \(FH\) von den Seiten \(AB\) und \(CD\) des ersten getheilt werden.}

\ShortRule
\SecKey{1.2-s244}§. 244. Es ist noch übrig, die Anwendung des abgekürzten Calculs auf Systeme von Puncten im Raume zu zeigen. Folgendes sind die hierzu dienenden Sätze, welche nach dem, was in den vorhergehenden §§. über Systeme in Geraden und Ebenen gesagt worden, von selbst verständlich sein werden.

\emph{a}) Heissen die Puncte des Systems im Raume: \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), \(G\), \(\ldots\), so setze man, \(A\), \(B\), \(C\), \(D\) zu Fundamentalpuncten genommen:
\[\begin{gathered}A+B+C+D+E=0,\\ \zeta A+\zeta'B+\zeta''C+D+F=0,\\ \eta A+\eta'B+\eta''C+D+G=0,\end{gathered}\]
u. s. w.

Aus diesen Gleichungen kann man durch successive Elimination von \(A\), \(B\), \(C\), \(D\) eine Gleichung zwischen je fünf anderen Puncten des Systems ableiten.

\emph{b}) Soll der Punct \(R\) gefunden werden, in welchem eine Gerade durch die zwei Puncte \(I\), \(K\) von einer Ebene durch die drei Puncte \(L\), \(M\), \(N\) des Systems geschnitten wird, so entwickle man die Gleichung zwischen den fünf Puncten \(I\), \(K\), \(L\), \(M\), \(N\):
\[\iota I+\varkappa K+\lambda L+\mu M+\nu N=0,\]
und man hat
\[R=\pm(\iota I+\varkappa K)=\mp(\lambda L+\mu M+\nu N).\]

\NFolio{MB1}{309}c) Jede Gleichung zwischen drei Puncten allein, wie
\[R=\iota I+\varkappa K,\]
giebt zu erkennen, dass die drei Puncte \(R\), \(I\), \(K\) in einer Geraden liegen; und jede Gleichung bloss zwischen vier Puncten, wie
\[R+\lambda L+\mu M+\nu N=0,\]
dass die vier Puncte \(R\), \(L\), \(M\), \(N\) in einer Ebene enthalten sind.

\emph{d}) Die Berechnung der Doppelschnitts- und recurrirenden Verhältnisse richtet sich hier nach denselben Regeln, wie bei Systemen in Geraden und Ebenen, nachdem man für jedes einfache Verhältniss die Gleichung zwischen den drei Puncten desselben hingestellt hat. Um den Werth eines Doppelschnittsverhältnisses von der Form: \((I,\penalty300  K,\penalty300  LMN,\penalty300  POQ\Sic{84})\) zu berechnen, entwickelt man die Gleichungen zwischen \(I\), \(K\), \(L\), \(M\), \(N\) und \(I\), \(K\), \(O\), \(P\), \(Q\):
\[\begin{gathered}\iota I+\varkappa K+\lambda L+\mu M+\nu N=0,\\ \iota'I+\varkappa'K+oO+\pi P+\varrho Q=0,\end{gathered}\]
und schliesst hieraus unmittelbar
\[(I, K, LMN, OPQ)=\iota'\varkappa:\varkappa\iota'\Sic{85}.\]

\emph{e}) Die Anzahl der Coefficienten \(\zeta\), \(\zeta'\), \(\ldots\) bei den Gleichungen in \emph{a}) beträgt \(3(n-5)\), nämlich drei für jeden der \(n-5\) Puncte \(F\), \(G\), \(H\), \(\ldots\) Sind daher bei einem Systeme von \(n\) Puncten im Raume \(3n-15\) von einander unabhängige Doppelschnitts- oder Vieleckschnittsverhältnisse gegeben, und drückt man dieselben, so wie ein \((3n-14)\)tes gesuchtes, durch die \(3n-15\) Coefficienten aus, so wird die Elimination dieser letzteren aus den damit entstehenden \(3n-14\) Gleichungen das verlangte Resultat herbeiführen.

\emph{f}) Aus den Gleichungen
\[\begin{gathered}A+B+C+D+E=0,\\ \zeta A+\zeta'B+\zeta''C+D+F=0,\end{gathered}\]
etc. folgt:
\[\begin{gathered}\zeta=(A, D, BCE, BCF),\quad \zeta'=(B, D, ACE, ACF),\\ \zeta''=(C, D, ABE, ABF),\end{gathered}\]
etc. Jeder der Coefficienten \(\zeta\), \(\zeta'\), \(\zeta''\), \(\eta\), \(\ldots\) ist daher zugleich der Werth eines Doppelschnittsverhältnisses. Vergl. \Go{or-1.2-s225}{§. 225}, 4.

Liegt \(F\) in der Ebene \(ABD\), so ist \(\zeta''=0\); liegt \(F\) in der Geraden \(AD\), so sind \(\zeta'\) und \(\zeta''=0\). Mit der Bedingung, dass vier Puncte des Systems in einer Ebene, oder drei Puncte in einer Geraden liegen, sind daher ein oder zwei Doppelschnittsverhältnisse als gegeben anzusehen.

\SecKey{1.2-s245}\NFolio{MB1}{310}§. 245. \Sp{Beispiel}. In der dreiseitigen Pyramide \(ABCD\) (\Go{or-fig-MB1_310.55}{Fig. 55}) werden die gegenüberstehenden Seiten \(AC\), \(BD\) von der Geraden \(EF\) in den Puncten \(E\), \(F\), und die gegenüberstehenden Seiten \(BC\), \(AD\) von der Geraden \(GH\) in den Puncten \(G\) und \(H\) geschnitten.

Um dieses System von Puncten in Gleichungen zu setzen, denke man sich durch \(A\), \(G\), \(H\) eine Ebene gelegt, welche die Gerade \(EF\) im Puncte \(M\) schneide. Alsdann liegen in einer Ebene die Puncte \(B\), \(D\), \(F\), \(E\), \(M\); in einer zweiten Ebene die Puncte \(A\), \(C\), \(E\), \(F\), \(M\); in einer dritten die Puncte \(A\), \(D\), \(H\), \(G\), \(M\); und der Durchschnitt der ersten dieser drei Ebenen, \(BDM\), mit \(AC\) ist \(E\); der zweiten \(ACM\) mit \(BD\) ist \(F\); der dritten \(ADM\) mit \(BC\) ist \(G\). Sei daher für \(A\), \(B\), \(C\), \(D\) als Fundamentalpuncte:
\[A+B+C+D+M=0,\]
so folgt
\[\EqKey{or-eq-1380-1}A+C=-(B+D+M)=E,\tag*{1)}\]
\[B+D=-(A+C+M)=F,\tag*{2)}\]
\[B+C=-(A+D+M)=G.\tag*{3)}\]
Sei endlich für \(H\), als einem in \(AD\) liegenden und von den übrigen unabhängigen Punct:
\[aA+D=H.\tag*{4)}\]

\Figs{\OneFig{MB1_310.55}{55}}
Alle aus diesem Systeme von acht Puncten entspringenden Doppelschnitts- und Vieleckschnittsverhältnisse werden daher Functionen der einzigen Grösse \(a\) sein, und es wird folglich schon zwischen je zweien dieser Verhältnisse eine Relation bestehen. --- Dasselbe ergiebt sich auch folgenderweise. Bei einem Systeme von 8 Puncten müssen \(3.8-15=9\) Doppelschnittsverhältnisse gegeben sein. Mit der Bedingung aber, dass die 4 Puncte \(E\), \(F\), \(G\), \(H\) resp. in den Geraden \(AC\), etc. liegen sollen, sind eben so viel Paare von Doppelschnittsverhältnissen schon als gegeben zu betrachten, also nur \(9-2.4=1\) noch zu wissen übrig, um jedes andere bestimmen zu können.

Werde nun verlangt, \emph{eine Gerade zu ziehen, welche die vier Geraden \(AB\), \(CD\), \(EF\), \(GH\) insgesammt schneidet.}

\NFolio{MB1}{311}Man bewege eine Gerade dergestalt, dass sie fortwährend die drei ersten gegebenen Geraden, \(AB\), \(CD\), \(EF\), schneidet, und somit ein hyperbolisches Hyperboloid erzeugt (\Go{or-1.1-s111}{§. 111}). Wird nun von dieser Fläche die vierte Gerade \(GH\) geschnitten, welches dann in zwei Puncten geschieht, so wird die bewegte Gerade in jeder der beiden Lagen, wo sie durch den einen oder anderen dieser Durchschnittspuncte geht, die vier gegebenen Geraden zugleich treffen, und mithin die verlangte sein. --- Man erkennt hierdurch schon im Voraus, dass die Lösung der vorgelegten Aufgabe zu einer quadratischen Gleichung führen muss.

In der That, treffe die gesuchte Gerade die \(EF\) und \(GH\) in den Puncten:
\[\begin{gathered}R=rE+F=rA+B+rC+D,\\ S=sG+H=aA+sB+sC+D.\end{gathered}\]
Sie treffe ferner die Geraden \(AB\) und \(CD\) in den Puncten:
\[\begin{gathered}P=pR+S=(pr+a)A+(p+s)B+(pr+s)C+(p+1)D,\\ Q=qR+S=(qr+a)A+(q+s)B+(qr+s)C+(q+1)D.\end{gathered}\]

Da nun \(P\) in \(AB\) und \(Q\) in \(CD\) liegen soll, so hat man die Gleichungen:
\[pr+s=0,\quad p+1=0,\quad qr+a=0,\quad q+s=0,\]
welche aufgelöst:
\[p=-1,\quad -q=r=s=\sqrt{a},\]
geben.

Hierdurch wird
\[R=\sqrt{a}E+F,\tag*{5)}\]
\[S=\sqrt{a}G+H,\tag*{6)}\]
\[P=-R+S=-(1-\sqrt{a})(\sqrt{a}A+B),\tag*{7)}\]
\[\EqKey{or-eq-1387-8}Q=-\sqrt{a}R+S=+(1-\sqrt{a})(\sqrt{a}C+D).\tag*{8)}\]

Aus diesen Gleichungen \Go{or-eq-1380-1}{1)}, \(\ldots\), \Go{or-eq-1387-8}{8)} lassen sich alle in der Figur vorkommenden Vieleckschnittsverhältnisse in Werthen von \(a\) berechnen. Wir heben darunter folgende, als der Einheit selbst gleiche, aus:
\[\begin{gathered}(AP:PB)(BF:FD)(DQ:QC)(CE:EA)=1,\\ (AP:PB)(BG:GC)(CQ:QD)(DH:HA)=1,\\ (ER:RF)(FD:DB)(BP:PA)(AC:CE)=1,\\ (ER:RF)(FB:BD)(DQ:QC)(CA:AE)=1,\\ (GS:SH)(HD:DA)(AP:PB)(BC:CG)=1,\\ (GS:SH)(HA:AD)(DQ:QC)(CB:BG)=1.\end{gathered}\]

\NFolio{MB1}{312}Schon mittelst der beiden ersten dieser Formeln lässt sich nun unsere Aufgabe vollkommen lösen. Denn es ergeben sich daraus die Verhältnisse:
\[\begin{gathered}AP:PB=\sqrt{(AE:EC)(CG:GB)(AH:HD)(DF:FB)},\\ CQ:QD=\sqrt{(CG:GB)(BF:FD)(CE:EA)(AH:HD)},\end{gathered}\]
und hiermit die zwei in der gesuchten Geraden liegenden Puncte \(P\) und \(Q\). Zugleich sieht man aus diesen Formeln, dass die Lösung nur dann, und dann immer, möglich ist, wenn die zwei Producte
\[(BF:FD)(CE:EA)\text{ und }(BG:GC)(DH:HA)\]
einerlei Zeichen haben, dass ferner, je nachdem das gemeinschaftliche Zeichen derselben das positive oder negative ist, die Verhältnisse \(AP:PB\) und \(CQ:QD\) mit einerlei oder verschiedenen Zeichen zu behaften sind\Fn{Die hieraus fliessenden Bedingungen für die Lage der Puncte \(E\), \(F\), \(G\), \(H\) in den Linien \(AC\), \(BD\), \(\ldots\), so wie die hieraus folgende Lage von \(P\) und \(Q\) in \(AB\) und \(CD\), wird man sich leicht selbst entwickeln.}, und dass es endlich, wie schon die Wurzelgrösse \(\sqrt{a}\) andeutet, bei möglicher Lösung immer zwei Linien giebt, welche der Aufgabe Genüge leisten.

Die Puncte \(R\) und \(S\), welche nach Ziehung der Geraden \(PQ\) sich als Durchschnitte derselben mit \(EF\) und \(GH\) ergeben, können auch ohne dieses durch die Verhältnisse \(ER:RF\) und \(GS:SH\) bestimmt werden, deren Werthe sich aus den voranstehenden Formeln ebenfalls leicht finden lassen.

Was noch die gegenseitige Beziehung der zwei, die Aufgabe lösenden, Linien anlangt, so erhellet, dass, wenn \(P'\), \(Q'\), \(R'\), \(S'\) die Puncte heissen, in denen die zweite Linie die Geraden \(AB\), \(CD\), \(EF\), \(GH\) schneidet, wegen des Wurzelzeichens die Werthe der Verhältnisse \(AP:PB\) und \(AP':P'B\), \(CQ:QD\) und \(CQ':Q'D\) etc. paarweise einander gleich, aber entgegengesetzt sind, oder, was dasselbe ausdrückt, dass
\[(A, B, P, P')=(C, D, Q, Q')=(E, F, R, R')=(G, H, S, S')=-1;\]
d. i. jede der vier gegebenen Geraden \(AB\), \(CD\), \(EF\), \(GH\) wird von den zwei gesuchten harmonisch getheilt.

So wie endlich
\[P=-R+S,\quad Q=-\sqrt{a}R+S,\]
eben so ist
\[P'=-R'+S',\quad Q'=+\sqrt{a}R'+S',\]
und folglich:
\[(P, Q, R, S)=-(P', Q', R', S')=\sqrt{a}.\]

\SecKey{1.2-s246}\NFolio{MB1}{313}§. 246. Von den vier Geraden \(AB\), \(CD\), \(EF\), \(GH\), welche im vorigen §. mit einer einzigen Geraden geschnitten werden sollten, waren die beiden ersten ein Paar gegenüberstehender Seiten einer dreiseitigen Pyramide, während die dritte und vierte die beiden anderen Paare gegenüberstehender Seiten der Pyramide durchschnitten. Es kann nun hierbei noch die Frage aufgeworfen werden, ob nicht jedwede vier Gerade, von denen keine zwei in einer Ebene liegen, auf die eben besagte Weise sich auf einander beziehen lassen, ob also nicht durch die Rechnung des vorigen §. die Aufgabe, eine Gerade zu finden, welche vier andere gegebene schneidet, ganz allgemein gelöst sei.

Um dieses näher zu untersuchen, mögen \(AB\), \(CD\), \(EF\), \(GH\) (\Go{or-fig-MB1_310.55}{Fig. 55}) irgend vier gerade Linien in dem Raume vorstellen. Man lege durch \(AB\) und einen beliebig gewählten Punct \(C\) der Geraden \(CD\) eine Ebene, welche \(EF\) in \(E\) und \(GH\) in \(G\) schneide, und ziehe \(CE\) und \(CG\), welche \(AB\) resp. in \(A\) und \(B\) treffen. Man lege ferner durch \(B\) und \(CD\) eine Ebene, welche der \(EF\) in \(F\) begegne, ziehe \(BF\), welche \(CD\) in \(D\) schneide, und ziehe \(AD\). --- Im Allgemeinen wird es nun zwar nicht der Fall sein, dass \(AD\), wie erfordert wird, auch durch \(GH\) geht. Weil aber der Punct \(C\) willkürlich in \(CD\) genommen worden ist, und man durch eine andere Annahme von \(C\) auch \(A\) und \(D\) in den Linien \(AB\) und \(CD\) an anderen Orten erhält, so scheint es allerdings, als ob \(C\) so gewählt werden könne, dass \(AD\) zugleich die \(GH\) schneide. Indessen geschieht dieses im Allgemeinen keineswegs; vielmehr soll sogleich gezeigt werden, dass, wenn für eine gewisse Annahme von \(C\), \(AD\) und \(GH\) sich schneiden, dasselbe auch für jedes anders gewählte \(C\) erfolgt, dass mithin, wenn für ein gewisses \(C\) der Durchschnitt von \(AD\) und \(GH\) nicht erfolgt, derselbe auch für kein anderes \(C\) stattfindet; dass folglich die Lage der vier Linien \(AB\), \(CD\), \(\ldots\) im vorigen §. nur eine specielle ist.

Dieses kann man auch schon aus der oben gefundenen Gleichung:
\[(P, Q, R, S)=-(P', Q', R', S')\]
folgern. --- Man nehme zwei Gerade \(p\) und \(p'\), welche nicht in einer Ebene liegen, und in jeder derselben vier Puncte nach Belieben: \(P\), \(Q\), \(R\), \(S\) in \(p\); \(P'\), \(\ldots\), \(S'\) in \(p'\). Man ziehe hierauf die vier Geraden: \(PP'\), \(QQ'\), \(RR'\), \(SS'\). Wird nun umgekehrt eine Gerade verlangt, welche diese vier Geraden zugleich schneidet, so wird dieser Forderung jede der beiden Geraden \(p\) und \(p'\), und keine andere, Genüge leisten. (Denn die hierzu oben gegebene geometrische Auflösung vermittelst des Hyperboloids beschränkt sich nicht auf eine specielle Lage der vier Linien, und die Antwort muss folglich jederzeit von quadratischer Beschaffenheit sein.) Die vier gegebenen Geraden \(PP'\), \(QQ'\), \(\ldots\) \NFolio{MB1}{314}können daher von den gesuchten in keinen anderen Puncten, als in den vorhin von einander ganz unabhängig genommenen \(P\), \(\ldots\), \(S\) und \(P'\), \(\ldots\), \(S'\) getroffen werden. Die obige Gleichheit der Doppelschnittsverhältnisse zwischen diesen Puncten giebt folglich eine specielle Lage der vier Linien \(AB\), \(\ldots\), \(GH\) zu erkennen.

\emph{In der Pyramide \(ABCD\) werden die gegenüberstehenden Seiten \(AC\), \(BD\) von der Geraden \(EF\) in \(E\), \(F\), und die gegenüberstehenden Seiten \(BC\), \(AD\) von der Geraden \(GH\) in \(G\), \(H\) getroffen. Wird nun eine zweite Pyramide \(A'B'C'D'\) construirt, dergestalt, dass die Seite \(A'B'\) mit \(AB\) und die Seite \(C'D'\) mit \(CD\) in derselben Geraden liegt, und dass \(A'C'\) und \(B'D'\) von \(EF\), und \(B'C'\) von \(GH\) geschnitten werden, so wird \(GH\) auch der \(A'D'\) begegnen.}

\Sp{Beweis}. Die Construction der zweiten Pyramide \(A'B'C'D'\) ist folgende. Man nehme in \(CD\) beliebig die Spitze \(C'\); alsdann schneidet eine Ebene durch \(C'\) und \(EF\) die \(AB\) in \(A'\), eine zweite Ebene durch \(C'\) und \(GH\) die \(AB\) in \(B'\), eine dritte Ebene durch \(B'\) und \(EF\) die \(CD\) in \(D'\); und es ist jetzt noch zu erweisen, dass eine vierte Ebene durch \(A'\) und \(GH\) die \(CD\) ebenfalls in \(D'\) trifft. --- Sei wie vorhin
\[E=A+C,\quad F=B+D,\quad G=B+C,\quad H=aA+D,\]
und überdies
\[C'=cC+D.\]
Hieraus folgt:
\[\begin{gathered}cE+F-C'=cA+B=A',\\ cG+H-C'=aA+cB=B';\end{gathered}\]
und daraus weiter:
\[\begin{gathered}aE+cF-B'=aC+cD=D',\\ aG+cH-aA'=aC+cD.\end{gathered}\]
Mithin wird \(CD\) von den Ebenen \(EFB'\) und \(GHA'\) in einem und demselben Puncte
\[D'=aC+cD\]
geschnitten, wie zu erweisen war.

Noch sind bei dieser Figur folgende Relationen zwischen Doppelschnittsverhältnissen zu bemerken. Man setze, den bisherigen Bezeichnungen analog:
\[\begin{gathered}A'C'\cdot EF\equiv E',\quad B'D'\cdot EF\equiv F',\\ B'C'\cdot GH\equiv G',\quad A'D'\cdot GH\equiv H',\end{gathered}\]
und man hat vermöge der vorigen Gleichungen:
\NFolio{MB1}{315}\[\begin{gathered}E'=cE+F,\quad G'=cG+H,\\ F'=aE+cF,\quad H'=aG+cH,\end{gathered}\]
und aus diesen allen:
\[(A, B, A', B')=(C, D, C', D')=(E, F, E', F')=(G, H, G', H')=\frac{a}{c^{2}}.\]

\ShortRule
\Head{\HeadMark{1.2-h1400}{Schlussbemerkungen}Schlussbemerkungen.}
\SecKey{1.2-s247}§. 247. So wie jede der bisher erklärten fünf Verwandtschaften zu einer besonderen Art geometrischer Aufgaben führt, eben so kann auch umgekehrt jede Aufgabe der niederen Geometrie, wo aus gewissen, in hinreichender Anzahl gegebenen Stücken eines Systems von Puncten, Geraden, oder Ebenen, andere Stücke des Systems gefunden werden sollen, aus einer der fünf Verwandtschaften entsprungen, angesehen werden. Sind nämlich die gegebenen Stücke von der Anzahl und Beschaffenheit, dass damit ein dem System, zu welchem sie gehören, gleiches und ähnliches, oder bloss ähnliches, u. s. w. construirt werden kann, so wird man die Aufgabe zu der Verwandtschaft der Gleichheit und Aehnlichkeit, der Aehnlichkeit allein, u. s. w. zu rechnen haben. Alle Aufgaben der genannten Art lassen sich daher in fünf Classen theilen.

Folgende Tafel giebt eine Uebersicht hiervon, und damit zugleich von den Hauptsätzen, welche in diesem Abschnitte gefunden worden sind. Zur linken Hand stehen die fünf Arten von Verwandtschaften, aus denen die Aufgaben ihren Ursprung nehmen. Die drei darauf folgenden mit I), II), III) bezeichneten Columnen enthalten die Anzahl der von einander unabhängigen Stücke, welche bei einem Systeme von \(n\) Puncten in einer Geraden, oder in einer Ebene, oder im Raume gegeben sein müssen, um daraus die übrigen finden zu können. Zur rechten Seite dieser Columnen ist die Beschaffenheit der gegebenen und gesuchten Stücke bemerkt. Bei den aus der Gleichheit und Aehnlichkeit entspringenden Aufgaben ist diese Angabe weggelassen, weil aus der Anzahl der Stücke und der Bedingung ihrer gegenseitigen Unabhängigkeit die Beschaffenheit, wenigstens die negative, schon erkannt wird. (Bei \(n\) Puncten in einer Ebene z. B. kann zwischen \(2n-3\) Stücken, welche \Sp{bloss} Verhältnisse sind, keine Unabhängigkeit stattfinden.) Eben so ist es bei den Aufgaben, welchen die Aehnlichkeit zum Grunde liegt, hinreichend, zu wissen, dass die gegebenen Stücke nicht räumliche Grössen selbst, sondern nur Verhältnisse zwischen denselben sein dürfen. Dass man aber zu diesen Verhältnissen nicht \Sp{bloss} \NFolio{MB1}{316}Verhältnisse zwischen den Theilen des jedesmaligen Raums (Raumtheilen), in welchem die Figur enthalten ist (\Go{or-1.2-s154}{§. 154} zu Ende), oder nicht \Sp{bloss} Vieleckschnittsverhältnisse nehmen darf, fliesst schon aus der Anzahl und der geforderten Unabhängigkeit der gegebenen Stücke, und war daher ebenfalls nicht nöthig zu bemerken. (So können \(2n-4\) Doppelschnittsverhältnisse bei \(n\) Puncten in einer Ebene nicht von einander unabhängig sein.)
\[\begin{array}{l||c|c|c|l}\hline & \text{I.} & \text{II.} & \text{III.} & \\ \hline\hline \text{Gleichheit und Aehnlichkeit} & n-1 & 2n-3 & 3n-6 & \\ \text{Aehnlichkeit} & n-2 & 2n-4 & 3n-7 & \text{Verhältnisse.} \\ \text{Gleichheit} & n-1 & 2n-5 & 3n-11 & \text{Raumtheile.} \\ \text{Affinität} & n-2 & 2n-6 & 3n-12 & \text{Verhältnisse zwischen Raumtheilen.} \\ \text{Collineationsverwandtschaft} & n-3 & 2n-8 & 3n-15 & \text{Vieleckschnittsverhältnisse.} \end{array}\]

\SecKey{1.2-s248}§. 248. Eine Aufgabe ist als gelöst zu betrachten, wenn zwischen den gegebenen Stücken und dem gesuchten eine Relation oder Gleichung gefunden worden ist. Man kann hierdurch veranlasst werden, auch diese Relationen und die Eigenschaften der Figuren überhaupt in fünf Classen zu theilen, so dass nämlich eine Eigenschaft in die Classe, welche z. B. aus der Affinität entspringt, zu setzen wäre, wenn die Figur diese Eigenschaft mit allen ihr affinen Figuren, als solchen, gemein hätte. Da aber die Relationen zwischen den Theilen einer Figur nicht von der absoluten Grösse, sondern bloss von dem gegenseitigen Verhältniss der Theile abhängen, so kommt jede bei einer gewissen Figur stattfindende Relation immer auch jeder anderen Figur zu, welche der ersteren ähnlich ist. Hiernach würden die beiden ersten Classen von Relationen, welche aus der Gleichheit und Aehnlichkeit allein ihren Ursprung nehmen, in eine zusammengehen, so wie auch die beiden folgenden Classen, denen die Gleichheit und die Affinität zum Grunde liegt (\Go{or-1.2-s163}{§. 163}, \emph{b}); oder vielmehr, man kann nur drei Classen von Eigenschaften der Figuren aufstellen: die erste geht hervor aus der Aehnlichkeit, die zweite aus der Affinität, und die dritte aus der Verwandtschaft der Collineation. Da ferner ähnliche Figuren zugleich \NFolio{MB1}{317}affin, und affine Figuren zugleich collinear verwandt sind, so werden wir, um nicht die eine Classe in der anderen eingeschlossen zu erhalten, auf folgende Weise diese Classen zu unterscheiden haben.

Eine Eigenschaft der \Sp{dritten} Classe findet zwischen solchen Verhältnissen und Bedingungen statt, welche die Figur mit einer anderen gemein haben muss, wenn sie dieser anderen collinear verwandt heissen soll. (Doppelschnitts- und Vieleckschnittsverhältnisse und alle dadurch ausdrückbaren Bedingungen.)

Eine Eigenschaft ist zur \Sp{zweiten} Classe zu rechnen, wenn sie zwischen Verhältnissen einer Figur besteht, die in allen affinen, nicht aber zugleich in bloss collinear verwandten, Figuren dieselben Werthe haben. (Verhältnisse zwischen Abschnitten einer Geraden, zwischen Theilen einer Ebene, zwischen Theilen des Raums, die sich nicht zu Vieleckschnittsverhältnissen zusammensetzen lassen\Fn{Z. B. die Relation in \Go{or-1.2-s160}{§. 160} (\Go{or-fig-MB1_193.32}{Fig. 32}): \[\frac{A'D}{A'A}+\frac{B'D}{B'B}=\frac{DC}{C'C}.\]}.

Alle übrigen Eigenschaften, bei welchen daher Verhältnisse vorkommen, die nur ähnliche, nicht aber zugleich affine Figuren mit einander gemein haben, bilden die erste Classe. (Verhältnisse zwischen Abschnitten verschiedener Geraden, zwischen Theilen verschiedener Ebenen, Winkel, als Functionen solcher Verhältnisse.)

Ganz übereinstimmend mit dieser Classificirung ist folgende, wobei die zur Entwickelung der Eigenschaften dienenden Hülfsmittel zum Eintheilungsgrunde genommen sind. --- Jede Eigenschaft, welche sich mittelst des abgekürzten barycentrischen Calculs finden lässt, gehört zur dritten Classe. Die Eigenschaften, welche mit Hülfe des barycentrischen Calculs selbst und nicht zugleich mittelst des abgekürzten gefunden werden können, begründen die zweite Classe. Die Eigenschaften endlich, welche nicht durch den barycentrischen Calcul selbst und folglich auch nicht durch den abgekürzten erweislich sind, sondern wozu die Lehre von den Winkeln (der pythagorische Lehrsatz, trigonometrische Formeln, u. s. w.) unumgänglich erfordert wird, machen die erste Classe aus\Fn{Auszunehmen sind hiervon die Proportionen in \Go{or-1.1-s18}{§. 18}, \emph{b} und \Go{or-1.1-s20}{§. 20}, \emph{b}, \emph{c}, welche die Grundlage des barycentrischen Calculs bilden, und zu deren Beweis die Lehre von den Winkeln gleichwohl nicht entbehrt werden kann.}.

Diese Eintheilung der Eigenschaften in Classen ist aber nicht bloss auf Systeme von Geraden und Ebenen beschränkt, sondern kann auch auf krumme Linien und Flächen ausgedehnt werden. Im Allgemeinen ist hiervon zu merken, dass in das Wesen des Krummen \NFolio{MB1}{318}selbst die Eigenschaften der zweiten Classe weniger eingehen, als die der ersten, und die der dritten Classe noch weniger, als die der zweiten. Denn der nicht abgekürzte barycentrische Calcul kann mit Hülfe der Analysis des Unendlichen bloss Probleme der Quadratur\Fn{Ist \(pA+qB+rC\) der Ausdruck einer ebenen Curve, so findet sich, den Inhalt des Fundamentaldreiecks \(ABC=1\) gesetzt, das Flächenelement, welches von einem Elemente der Curve und von den zwei, von \(A\) an die Endpuncte dieses Elements gezogenen, Geraden begrenzt wird, \[=\frac{qdr-rdq}{(p+q+r)^{2}}.\]} und Kubatur behandeln. Rectificiren und Applaniren aber ist ohne Betrachtung von Winkeln unmöglich. Für den abgekürzten Calcul bleiben in dieser Hinsicht nur die Berührungen und die verschiedenen Ordnungen derselben zu untersuchen übrig, ausgenommen die Berührungen in unendlicher Entfernung oder die Lehre von den Asymptoten, welche noch Gegenstand des nicht abgekürzten Calculs sein kann. Die Verschiedenheit der Krümmung aber, und folglich die Grösse des Krümmungshalbmessers, kann nur mit Zuziehung von Winkeln untersucht werden und gehört daher zu den Gegenständen der ersten Classe.

Was insbesondere die Eigenschaften der Linien der zweiten Ordnung anlangt, mit denen wir uns, den barycentrischen Calcul zu Hülfe nehmend, sogleich näher beschäftigen werden, so gehören der ersten Classe eigenthümlich an, und können folglich hier nicht in Betracht kommen: der Unterschied zwischen Kreis und Ellipse, zwischen gleichseitiger und ungleichseitiger Hyperbel, die Lehre von den Hauptaxen und den Brennpuncten. Von der dritten Classe bleiben ausgeschlossen, können aber noch in der zweiten behandelt werden: der Unterschied zwischen den drei Arten der Kegelschnitte, die Lehren vom Mittelpuncte, von den conjugirten Diametern und den Asymptoten. Die Eigenschaften der dritten Classe finden für alle drei Arten von Kegelschnitten zugleich statt und betreffen hauptsächlich merkwürdige Doppelschnittsverhältnisse bei sehr einfachen, weder durch Winkel noch Parallelismus bedingten, Verbindungen gerader Linien mit Kegelschnitten, merkwürdige Lagen der durch solche Verbindungen bestimmte\Sic{86} Puncte, u. dergl. m.

\selectlanguage{german}\frenchspacing
\UnitStart{1.3}{No. 1.3}{1.3. Anwendung auf Kegelschnitte}
\Source{Leipzig: Barth, 1827. \emph{Gesammelte Werke}~I (1885), pp.~319--388}
\PaperTitle{\NFolio{MB1}{319}Dritter Abschnitt.\NL Anwendung des barycentrischen Calculs auf die Entwickelung mehrerer Eigenschaften der Kegelschnitte.}
\NFolio{MB1}{321}\Head{\HeadMark{1.3-h1411}{Erstes Capitel. Bestimmung eines Kegelschnitts durch gegebene Puncte}Erstes Capitel.\NL Bestimmung eines Kegelschnitts durch gegebene Puncte.}
\SecKey{1.3-s249}§. 249. Der allgemeine Ausdruck eines durch die drei Fundamentalpuncte \(A\), \(B\), \(C\) beschriebenen Kegelschnitts ist (\Go{or-1.1-s64}{§. 64}, 1):
\[a(v-\beta)(v-\gamma)A+b(v-\gamma)(v-\alpha)B+c(v-\alpha)(v-\beta)C.\]

Es kann aber dieser Ausdruck bedeutend vereinfacht werden. Weil nämlich ein Kegelschnitt durch fünf Puncte bestimmt ist, und gegenwärtiger schon durch die drei Fundamentalpuncte geht, folglich zu seiner völligen Bestimmung nur noch zwei gegebener Puncte bedarf, so müssen sich die sechs in dem Ausdrucke vorkommenden Constanten bis auf zwei vermindern lassen. Dieses kann folgendergestalt geschehen. --- Man dividire den Ausdruck durch \((v-\gamma)(v-\alpha)\), so wird er:
\[a\frac{v-\beta}{v-\alpha}A+bB+c\frac{v-\beta}{v-\gamma}C.\]

Nun hat man die identische Gleichung:
\[(\beta-\gamma)(v-\alpha)+(\gamma-\alpha)(v-\beta)+(\alpha-\beta)(v-\gamma)=0.\]

Setzt man daher:
\[\frac{\alpha-\beta}{\gamma-\alpha}\cdot\frac{v-\gamma}{v-\beta}=-x,\]
so wird
\[\frac{\beta-\gamma}{\gamma-\alpha}\cdot\frac{v-\alpha}{v-\beta}=-1+x.\]

Hiermit in dem Ausdrucke statt \(v\) die Grösse \(x\) als Veränderliche eingeführt, erhält man:
\[\frac{a(\beta-\gamma)}{(\gamma-\alpha)(1-x)}A-bB+\frac{c(\alpha-\beta)}{(\gamma-\alpha)x}C,\] \NFolio{MB1}{322}und wenn man die Constanten
\[a(\beta-\gamma)=f,\quad b(\gamma-\alpha)=g,\quad c(\alpha-\beta)=h\]
setzt:
\[\frac{f}{1-x}A-gB+\frac{h}{x}C,\tag*{I)}\]
oder
\[fxA-gx(1-x)B+h(1-x)C,\]
wo von den drei noch übrigen Constanten \(f\), \(g\), \(h\) die eine nach Belieben, z. B. gleich \(1\), genommen werden kann, welches wir aber, um die Symmetrie nicht zu stören, unterlassen wollen.

\SecKey{1.3-s250}§. 250. Die Verhältnisse \(f:g:h\) werden im Allgemeinen (bei der Ellipse und Hyperbel) bestimmt, wenn nächst den drei Fundamentalpuncten noch zwei andere Puncte gegeben sind, durch welche die Curve gehen soll. Sei der eine dieser Puncte
\[D\equiv aA+bB+cC,\]
so folgt durch Vergleichung seines Ausdrucks mit dem des Kegelschnitts I) (\Go{or-1.1-s24}{§. 24}, \emph{a}):
\[\frac{f}{1-x}:-g:\frac{h}{x}=a:b:c,\]
mithin
\[\frac{f}{a}:\frac{g}{b}:\frac{h}{c}=1-x:-1:x,\]
und daher
\[\EqKey{or-eq-1417-1}\frac{f}{a}+\frac{g}{b}+\frac{h}{c}=0,\tag*{1)}\]
die Bedingungsgleichung dafür, dass der Punct \(D\) in dem Kegelschnitte I) enthalten ist.

Sei der andere Punct, durch welchen der Kegelschnitt noch beschrieben werden soll,
\[E\equiv a'A+b'B+c'C,\]
so findet sich eben so
\[\frac{f}{a'}+\frac{g}{b'}+\frac{h}{c'}=0,\tag*{2)}\]
und durch Verbindung dieser Gleichung mit der vorigen:
\[\begin{aligned}f:g:h&=\left(\frac{1}{bc'}-\frac{1}{b'c}\right):\left(\frac{1}{ca'}-\frac{1}{c'a}\right):\left(\frac{1}{ab'}-\frac{1}{a'b}\right)\\&=a(\beta-\gamma):b(\gamma-\alpha):c(\alpha-\beta),\end{aligned}\]
wenn man
\[a'=\frac{a}{\alpha},\quad b'=\frac{b}{\beta},\quad c'=\frac{c}{\gamma}\]
zur Abkürzung setzt.

\NFolio{MB1}{323}Der Ausdruck für den durch die fünf Puncte \(A\), \(B\), \(C\), \(D\), \(E\) beschriebenen Kegelschnitt ist mithin:
\[a(\beta-\gamma)xA-b(\gamma-\alpha)x(1-x)B+c(\alpha-\beta)(1-x)C.\]
Durch \(A\) geht die Curve für \(x=1\), durch \(B\) für \(x=\infty\), durch \(C\) für \(x=0\), durch \(D\) für
\[x=-(\alpha-\beta):(\gamma-\alpha),\]
durch \(E\) für
\[x=-\gamma(\alpha-\beta):\beta(\gamma-\alpha).\]

Setzt man in diesem Ausdrucke
\[(\alpha-\beta):(\gamma-\alpha)=-m,\]
und folglich
\[(\beta-\gamma):(\gamma-\alpha)=-1+m,\]
so reducirt er sich auf
\[a(1-m)xA+bx(1-x)B+cm(1-x)C,\tag*{II)}\]
welches, wenn \(m\) unbestimmt gelassen wird, der allgemeine Ausdruck für jeden Kegelschnitt ist, in welchem die vier Puncte \(A\), \(B\), \(C\), \(D\) liegen. --- Denselben erhält man auch schon, wenn man, zufolge der Gleichung \Go{or-eq-1417-1}{1)},
\[\frac{f}{a}:\frac{g}{b}:\frac{h}{c}=1-m:-1:m\]
setzt, wodurch
\[f:g:h=a(1-m):-b:cm\]
wird.

\SecKey{1.3-s251}§. 251. Sei jetzt
\[D\equiv aA+bB+cC\]
irgend ein in der Ebene des Kegelschnitts I) befindlicher Punct, und durch denselben an den Kegelschnitt eine Tangente zu legen. --- Der Ausdruck für die Tangente an I) in dem Puncte, für welchen \(x=x'\) ist, findet sich nach \Go{or-1.1-s77}{§. 77}:
\[\frac{f}{(1-x')^{2}}(1-x'+v)A-gB+\frac{h}{x'^{2}}(x'-v)C.\]

Soll nun diese Tangente, wie gefordert wird, durch den Punct \(aA+bB+cC\) gehen, so muss sich verhalten:
\[\frac{f}{(1-x')^{2}}(1-x'+v):-g:\frac{h}{x'^{2}}(x'-v)=a:b:c,\]
oder, wenn man einstweilen
\[\frac{a}{f}=i,\quad \frac{b}{g}=k,\quad \frac{c}{h}=l\]
setzt:
\[1-x'+v:-1:x'-v=i(1-x')^{2}:k:lx'^{2}.\]

\NFolio{MB1}{324}Dies giebt:
\[i(1-x')^{2}+k+lx'^{2}=0,\]
die Gleichung, durch deren Auflösung man den Werth von \(x\) für den Berührungspunct erhält, und somit die Tangente ziehen kann. Es ist aber diese Gleichung nach \(x'\) geordnet:
\[(i+l)x'^{2}-2ix'+i+k=0,\]
und ihre zwei Wurzeln sind mithin möglich und verschieden, oder möglich und gleich, oder unmöglich, je nachdem
\[(i+l)(i+k)-i^{2}=kl+li+ik=\frac{a}{f}\frac{b}{g}\frac{c}{h}\left(\frac{f}{a}+\frac{g}{b}+\frac{h}{c}\right)\]
negativ, null, oder positiv ist. Im ersten Falle lassen sich von dem gegebenen Puncte an den Kegelschnitt zwei verschiedene Tangenten, in dem zweiten zwei identische, in dem dritten gar keine ziehen. Das Erste findet statt, wenn der Punct auf der erhabenen Seite, also ausserhalb des Kegelschnitts, liegt; das Zweite, wenn er ein Punct der Curve selbst ist; das Dritte ereignet sich, wenn er auf der hohlen Seite und mithin innerhalb des Kegelschnitts liegt. Wir ziehen hieraus die Folgerung:

Der Punct \(aA+bB+cC\) liegt innerhalb oder ausserhalb des Kegelschnitts I), je nachdem die Summe der drei Quotienten \(\frac{f}{a}\), \(\frac{g}{b}\), \(\frac{h}{c}\) mit dem Producte derselben einerlei oder verschiedene Zeichen hat. Ist aber diese Summe gleich \(0\), so liegt der Punct in dem Kegelschnitte selbst, wie schon in dem vorigen §. gefunden worden.

\SecKey{1.3-s252}§. 252. Ein durch seinen Ausdruck gegebener Kegelschnitt ist eine Hyperbel, oder Ellipse, je nachdem die Coefficientensumme des Ausdrucks in zwei reelle Factoren zerlegbar ist, oder nicht. Sind die Factoren reell und gleich, so ist der Kegelschnitt eine Parabel. (\Go{or-1.1-s61}{§. 61} bis \Go{or-1.1-s63}{63}.)

Nun ist die Coefficientensumme des Ausdrucks I):
\[fx-gx(1-x)+h(1-x)=gx^{2}-(g+h-f)x+h,\]
und der Ausdruck gehört folglich einer Hyperbel, Parabel, oder Ellipse an, je nachdem
\[(g+h-f)^{2}-4gh=f^{2}+g^{2}+h^{2}-2(gh+hf+fg)\]
positiv, null, oder negativ ist.

Für die Parabel insbesondere wird daher erfordert:
\[g+h-f=2\sqrt{gh},\] \NFolio{MB1}{325}folglich
\[f=\left(\sqrt{g}-\sqrt{h}\right)^{2}.\]
Der Ausdruck für eine Parabel, welche durch die drei Fundamentalpuncte geht, ist demnach:
\[\left(\sqrt{g}-\sqrt{h}\right)^{2}xA-gx(1-x)B+h(1-x)C,\]
oder einfacher, wenn man
\[\sqrt{\frac{h}{g}}=e\]
setzt:
\[(1-e)^{2}xA-x(1-x)B+e^{2}(1-x)C,\]
wobei die Summe der Coefficienten \(=(e-x)^{2}\).

\SecKey{1.3-s253}§. 253. Weil in diesem Ausdrucke für die Parabel nur eine Constante noch zurück ist, \emph{so ist eine Parabel schon durch vier Puncte vollkommen bestimmt.} Sei daher nächst \(A\), \(B\) und \(C\), der vierte Punct, durch den die Parabel geführt werden soll,
\[D\equiv aA+bB+cC,\]
so hat man zur Bestimmung von \(e\) die quadratische Gleichung (\Go{or-1.3-s250}{§. 250}, 1):
\[\frac{(1-e)^{2}}{a}+\frac{1}{b}+\frac{e^{2}}{c}=0,\]
oder
\[(a+c)be^{2}-2bce+(a+b)c=0.\]

Es folgt hieraus, dass sich durch die vier Puncte \(A\), \(B\), \(C\), \(D\) im Allgemeinen entweder zwei verschiedene Parabeln, oder gar keine beschreiben lassen, je nachdem nämlich die beiden Wurzeln dieser nach \(e\) aufgelösten Gleichung reell oder imaginär sind, je nachdem also die Grösse
\[b^{2}c^{2}-(a+b)(a+c)bc=-abc(a+b+c)=abcd,\]
wenn man
\[a+b+c+d=0\]
setzt, einen positiven oder negativen Werth hat. Ist aber dieses Product positiv, so sind zwei seiner Factoren positiv, die beiden anderen negativ, und alsdann liegt jeder der vier Puncte \(A\), \(B\), \(C\), \(D\) ausserhalb des von den drei übrigen gebildeten Dreiecks (\Go{or-1.1-s32}{§. 32}, Zusatz). Ist hingegen das Product negativ, so hat der eine Factor das entgegengesetzte Zeichen von dem der drei übrigen, und der eine Punct, welchem dieser Factor als Coefficient zukommt, liegt innerhalb des Dreiecks, zu welchem die drei anderen Puncte die Spitzen abgeben. --- Also:

\NFolio{MB1}{326}\emph{Haben vier Puncte in einer Ebene eine solche Lage gegen einander, dass jeder derselben ausserhalb des Dreiecks, welches die drei anderen bilden, befindlich ist, so lassen sich durch sie zwei verschiedene Parabeln beschreiben. Liegt dagegen einer der vier Puncte innerhalb des von den drei anderen gebildeten Dreiecks, so kann durch sie keine Parabel beschrieben werden.}

In dem vorhin nicht berührten Falle, wo das Product
\[abc(a+b+c)=0\]
wird, und die beiden Wurzeln der Gleichung einander gleich werden, gehen die zwei möglichen Parabeln in eine zusammen. Wird nämlich von den vier Factoren jenes Products einer der drei ersten, z. B. \(a=0\), so fällt \(D\) in die Fundamentallinie \(BC\). Wenn nun, vor dem wirklichen Einfallen, durch die vier Puncte zwei Parabeln construirbar waren, so wird jede dieser Parabeln, je näher \(D\) an \(BC\) rückt, sich desto mehr der Geraden \(BC\) und der durch \(A\) damit gezogenen Parallele nähern, bis dass, wenn \(D\) in \(BC\) selbst zu liegen kommt, jede Parabel in das System dieser zwei Parallelen übergeht.

Setzen wir zweitens den Factor
\[a+b+c=0,\]
so wird \(D\) ein unendlich entfernter Punct, und es erhellet, dass, je weiter sich \(D\) von \(A\), \(B\), \(C\) entfernt, doch so, dass immer zwei Parabeln zu construiren möglich bleiben, diese zwei Parabeln sich desto mehr aneinander schliessen werden, bis sie für ein unendlich entferntes \(D\) in eine zusammenfallen, welche nächst \(A\), \(B\), \(C\) noch durch die Richtung bestimmt wird, nach welcher \(D\) liegt, und welcher die Durchmesser der Parabel parallel sein müssen.

\SecKey{1.3-s254}§. 254. Ziehen wir jetzt ausser den Parabeln noch die anderen Kegelschnitte in Betracht, welche durch die vier Puncte \(A\), \(B\), \(C\), \(D\) beschrieben werden können. --- Der allgemeine Ausdruck für diese Curven II) mit dem Ausdrucke I) verglichen, giebt
\[f=a(1-m),\quad g=-b,\quad h=cm,\]
oder
\[f=ap,\quad g=bq,\quad h=cr,\]
wenn man der Symmetrie willen die Verhältnisszahlen
\[1-m=p,\quad -1=q,\quad m=r\]
setzt, wo daher
\[p+q+r=0.\]
Hierdurch verwandelt sich die Formel
\[f^{2}+g^{2}+h^{2}-2gh-2hf-2fg\]
(\Go{or-1.3-s252}{§. 252}) in
\[a^{2}p^{2}+b^{2}q^{2}+c^{2}r^{2}-2bcqr-2carp-2abpq.\]

Weil man aber, wegen
\[p+q+r=0,\] \NFolio{MB1}{327}die Coefficienten von \(a^{2}\), \(b^{2}\), \(c^{2}\):
\[p^{2}=-rp-pq,\quad q^{2}=-pq-qr,\quad r^{2}=-qr-rp\]
setzen kann, so zieht sich die Formel zusammen in:
\[-(b+c)^{2}qr-(c+a)^{2}rp-(a+b)^{2}pq,\]
und wird, wenn man wieder \(m\) einführt:
\[(b+c)^{2}m-(c+a)^{2}m(1-m)+(a+b)^{2}(1-m).\]

Der durch die vier Puncte \(A\), \(B\), \(C\) und \(aA+bB+cC\) beschriebene Kegelschnitt II) ist also eine Hyperbel, Parabel, oder Ellipse (\Go{or-1.3-s252}{§. 252}), je nachdem die letzterhaltene Formel
\[f^{2}+\ldots-2gh-\ldots\]
positiv, null, oder negativ ist. Soll aber diese Function von \(m\), die wir in dem Folgenden mit \(M\) bezeichnen wollen, null werden können, soll es also möglich sein, durch die vier Puncte Parabeln zu beschreiben, so muss \(M\), nach \(m\) aufgelöst, in zwei reelle Factoren zerlegbar sein. Hierzu wird erfordert (vergl. \Go{or-1.3-s252}{§. 252}), dass, wenn man
\[b+c=i,\quad c+a=k,\quad a+b=l\]
setzt,
\[\begin{gathered}i^{4}+k^{4}+l^{4}-2k^{2}l^{2}-2l^{2}i^{2}-2i^{2}k^{2}\\=-(-i+k+l)(i-k+l)(i+k-l)(i+k+l)\\=-16abc(a+b+c)=16abcd\end{gathered}\]
eine positive Grösse sei, was wir auch schon im vorigen §. als Kennzeichen für die Parabel gefunden haben. Zugleich aber erhellet, dass alsdann \(M\) für zwei verschiedene Werthe von \(m\) null, und daher für andere Werthe von \(m\) bald positiv bald negativ wird. Ist dagegen \(abcd\) negativ, so kann \(M\) niemals null werden, sondern behält für jeden Werth von \(m\) ein und dasselbe Zeichen, und zwar das positive, weil es sich unter anderen für \(m=0\) auf \((a+b)^{2}\) reducirt. --- Da nun einem positiven \(M\) die Hyperbel, einem negativen die Ellipse, und einem verschwindenden die Parabel zugehört; da ferner, nachdem \(abcd\) positiv oder negativ ist, die vier Puncte \(A\), .., \(D\) die eine oder die andere der zwei im Allgemeinen möglichen Lagen gegen einander haben (voriger §.): so ist das eben erhaltene Resultat, geometrisch ausgedrückt, folgendes:

\emph{Wenn von vier Puncten in einer Ebene jeder derselben ausserhalb des von den drei anderen gebildeten Dreiecks liegt, so lassen sich durch sie sowohl Ellipsen als Hyperbeln und zwei verschiedene Parabeln beschreiben. Liegt aber der eine innerhalb des von den drei anderen gebildeten Dreiecks, so können durch sie weder Ellipsen noch Parabeln, sondern bloss Hyperbeln geführt werden.}

\NFolio{MB1}{328}Heisse in dem Folgenden der Kürze willen die erstere Lage von vier Puncten die parabolische, und die letztere die hyperbolische.

\SecKey{1.3-s255}§. 255. Wir wollen nunmehr die Untersuchung auf ein System von fünf Puncten \(A\), \(B\), \(C\), \(D\), \(E\) in einer Ebene ausdehnen, und aus der gegenseitigen Lage derselben die Art des einzigen durch sie bestimmten Kegelschnitts zu erforschen suchen. Hierzu schicken wir folgenden leicht erweislichen Satz voraus.

Hat man ein System von fünf Puncten in einer Ebene, von denen keine drei in einer Geraden liegen, so giebt es unter den fünf Quaternionen, welche sich, je vier dieser Puncte besonders genommen, bilden lassen, wenigstens eine, deren vier Puncte eine parabolische Lage zu einander haben.

Unter den fünf Puncten \(A\), \(\ldots\), \(E\) seien nun die vier ersten \(A\), \(B\), \(C\), \(D\) (\Go{or-fig-MB1_328.56}{Fig. 56}) die Puncte einer solchen Quaternion, und zwar so, dass die Geraden \(AC\) und \(BD\) sich innerhalb ihrer Endpuncte schneiden (\Go{or-1.1-s32}{§. 32}, Zusatz). Man ziehe die vier Geraden \(AB\), \(BC\), \(CD\), \(DA\). Durch sie wird im Allgemeinen die Ebene in elf Theile zerlegt, von denen die vier, welche von aussen an die Seiten des Vierecks \(ABCD\) grenzen, mit \(G\), die übrigen sieben mit \(H\) bezeichnet worden sind. Liegt nun der fünfte Punct \(E\) in einem dieser letzteren Theile, so ist aus der Figur ersichtlich, dass es alsdann immer drei von den Puncten \(A\), \(B\), \(C\), \(D\) giebt, mit denen sich \(E\) in hyperbolischer Lage befindet, dass also in diesem Falle durch die fünf Puncte immer eine Hyperbel bestimmt wird. Liegt aber der Punct \(E\) in einem der vier mit \(G\) benannten Theile, so sind sämmtliche fünf Quaternionen der fünf Puncte parabolisch, und es kann mithin, nach der jedesmaligen besonderen Lage des Punctes \(E\) in diesen Theilen, durch ihn und die vier übrigen bald eine Hyperbel, bald eine Ellipse, bald eine Parabel beschrieben werden, oder, wie wir uns kurz ausdrücken wollen: \(E\) ist alsdann bald hyperbolisch, bald elliptisch, bald parabolisch. Um zu bestimmen, wenn er das letztere ist, beschreibe man durch \(A\), \(B\), \(C\), \(D\) die zwei möglichen Parabeln (\Go{or-fig-MB1_328.57}{Fig. 57}), die also nur durch die \NFolio{MB1}{329}Räume \(G\) sich fortziehen können. Liegt nun der Punct \(E\) in einer dieser Parabeln selbst, so ist er parabolisch; liegt er nicht darin, so ist er es nicht, indem sonst durch \(A\), \(B\), \(C\), \(D\) noch andere Parabeln müssten beschrieben werden können, welches nicht möglich ist.

\Figs{\OneFig{MB1_328.56}{56}}
\Figs{\OneFig{MB1_328.57}{57}}
Es wird aber durch diese zwei Parabeln die Ebene in sechs Räume abgesondert. Der eine ist das von den Parabelbögen \(AB\), \(BC\), \(CD\), \(DA\) eingeschlossene Viereck und gehört beiden Parabelflächen gemeinschaftlich. Vier andere, welche in der Figur mit \(L\) bezeichnet sind und an die Seiten dieses Vierecks grenzen, liegen innerhalb der einen und ausserhalb der anderen Parabel. Ausserhalb beider Parabeln liegt der noch übrige sechste Raum. Ich behaupte nun, dass alle Puncte eines und desselben dieser Räume von einerlei Beschaffenheit sind, nämlich alle entweder hyperbolisch, oder alle elliptisch; und beweise dieses folgendergestalt.

Der Werth von \(m\) (\Go{or-1.3-s250}{§. 250} und \Go{or-1.3-s254}{§. 254}) ist bekannt, sobald nächst den vier Puncten \(A\), .., \(D\), die hierbei als fest betrachtet werden, noch der fünfte \(E\) gegeben ist. Jedem Orte von \(E\) entspricht daher ein gewisser Werth von \(m\), und folglich auch von \(M\), als einer Function von \(m\). Liegt \(E\) in einer der Parabeln selbst, so ist \(M=0\), und umgekehrt. Denken wir uns nun den Punct \(E\) nach Belieben sich stetig fortbewegend, jedoch so, dass er dabei keiner der beiden Parabeln begegnet, und folglich in demjenigen der sechs Räume, in welchem er beim Anfange der Bewegung ist, fortwährend bleibt, so wird auch die Function \(M\) sich stetig ändern, aber nicht gleich Null werden, und folglich immerfort dasselbe Zeichen behalten\Fn{\(M\) ist eine quadratische Function von \(m\), und kann daher nur durch \(0\), nicht auch durch \(\infty\), aus dem Positiven in das Negative, und umgekehrt, übergehen. --- Es wird \(m=\infty\), und folglich \(M=\infty^{2}\), für \(a\Sic{87}=\gamma\), d. i. \[a:a'=c:c',\] folglich, wenn \(E\) in die Gerade \(BD\) zu liegen kommt.}. Da aber, je nachdem \(M\) positiv oder negativ ist, die fünf Puncte in einer Hyperbel oder Ellipse liegen, und mithin der Punct \(E\) zu den hyperbolischen oder elliptischen gehört, so ist damit die Richtigkeit der obigen Behauptung dargethan.

Nun waren alle Puncte des geradlinigen Vierecks \(ABCD\) hyperbolisch, mithin müssen es auch alle Puncte des mit den Parabelbögen begrenzten Vierecks sein; und eben so folgt, dass alle Puncte des sechsten, von den beiden Parabeln ausgeschlossenen, Raums hyperbolisch sind. Von den vier übrigen mit \(L\) bezeichneten Räumen \NFolio{MB1}{330}wird aber jeder bloss elliptische Puncte enthalten. Denn denkt man sich durch \(A\), \(B\), \(C\), \(D\) eine Ellipse beschrieben, so kann diese nur in den Räumen \(L\) enthalten sein, wird aber durch jeden dieser Räume gehen, weil sie eine in sich zurücklaufende Linie ohne Spitzen ist. Folglich giebt es in jedem der Räume \(L\) eine Reihe elliptischer Puncte, folglich müssen alle Puncte eines jeden dieser vier Räume elliptisch sein.

Das Resultat unserer Untersuchung ist daher übersichtlich folgendes:

\emph{\Sp{Aufgabe}. In einer Ebene sind fünf Puncte gegeben, von denen keine drei in einer Geraden liegen. Die Art des Kegelschnitts zu bestimmen, welcher durch die fünf Puncte beschrieben werden kann.}

\emph{\Sp{Auflösung}. Unter den fünf Puncten lassen sich immer vier auswählen, von denen jeder ausserhalb des von den drei anderen gebildeten Dreiecks liegt. Es sei dieses geschehen, und man beschreibe durch solche vier Puncte zwei Parabeln, was immer möglich ist}\Fn{Sind die Geraden \(AB\) und \(CD\) (\Go{or-fig-MB1_328.57}{Fig. 57}) einander parallel, so ist die Parabel \(BADC\) dem System dieser Parallelen gleich zu achten; und wenn auch \(AD\) mit \(BC\) parallel ist, so hat man die vier ins Unendliche verlängerten Seiten des Parallelogramms \(ABCD\) für die zwei Parabeln zu nehmen.}\emph{. Liegt nun der fünfte Punct in einer dieser Parabeln selbst, so ist diese Parabel der Kegelschnitt, welcher sich durch alle fünf Puncte beschreiben lässt. Liegt der Punct innerhalb beider Parabeln, oder ausserhalb beider, so ist der Kegelschnitt eine Hyperbel. Ist er dagegen innerhalb der einen und ausserhalb der anderen befindlich, so liegt er mit den vier übrigen in einer Ellipse.}

\SecKey{1.3-s256}§. 256. \Sp{Zusätze}. \emph{a}) Stellt man sich durch die vier Puncte \(A\), \(B\), \(C\), \(D\) (\Go{or-fig-MB1_328.57}{Fig. 57}) alle möglichen Kegelschnitte beschrieben vor, so wird durch jeden fünften Punct der Ebene einer derselben gehen, und folglich die Ebene mit Kegelschnitten ganz überdeckt sein. Weil ferner durch fünf Puncte ein Kegelschnitt vollkommen bestimmt ist, so werden sich je zwei derselben nur in den, ihnen allen gemeinschaftlichen, Puncten \(A\), \(B\), \(C\), \(D\) schneiden; an jeder anderen Stelle der Ebene aber werden die zunächst liegenden Elemente dieser Curven einander parallel sein. Endlich werden in die vier Räume \(L\) bloss elliptische Bögen fallen, und die zwei übrigen bloss mit hyperbolischen Bögen angefüllt sein.

\emph{b}) Durch vier Puncte einer Ebene, von denen der eine innerhalb der drei anderen liegt, lassen sich nur Hyperbeln beschreiben. Man denke sich ähnlicherweise durch solche vier Puncte alle nur \NFolio{MB1}{331}möglichen Hyperbeln beschrieben, so wird auch hiermit die ganze Ebene überzogen sein, und keine zwei derselben werden sich irgendwo anders, als in den vier Puncten schneiden.

\emph{c}) Auf eine dritte Weise eine Ebene mit Kegelschnitten zu überziehen, welche sämmtlich durch vier Puncte der Ebene gehen, ist nicht möglich, weil vier Puncte einer Ebene im Allgemeinen nur eine der zwei in \emph{a}) und \emph{b}) angenommenen Lagen gegen einander haben können.

\emph{d}) Da jede dieser beiden Lagen gleich gut möglich ist, und weil die Fläche einer sich in das Unendliche erstreckenden Parabel sich zu der unendlichen Ebene, in welcher sie liegt, wie eine endliche Grösse zu \(\sqrt{\infty}\) verhält, \emph{so kann man immer die Quadratwurzel aus dem Unendlichen gegen ein Endliches wetten, dass fünf in einer Ebene willkürlich genommene Puncte eher in einer Hyperbel, als in einer Ellipse liegen.}

\SecKey{1.3-s257}§. 257. Die Bestimmungsweise der Art eines Kegelschnitts nach der jedesmaligen Lage des fünften Punctes gegen die zwei durch die vier ersten Puncte möglichen Parabeln lässt sich auch folgendergestalt bloss durch Calcul als richtig darthun.

Der Ausdruck für einen durch
\[A,\quad B,\quad C,\quad D\equiv aA+bB+cC\]
gehenden Kegelschnitt ist (\Go{or-1.3-s250}{§. 250}):
\[a(1-m)xA+bx(1-x)B+cm(1-x)C;\]
und ein solcher Kegelschnitt eine Parabel, wenn (\Go{or-1.3-s254}{§. 254}):
\[M=(b+c)^{2}m-(c+a)^{2}m(1-m)+(a+b)^{2}(1-m)=0.\]
Heissen demnach \(m'\) und \(m''\) die beiden Wurzeln dieser nach \(m\) aufgelösten quadratischen Gleichung, so geben dieselben, im Ausdrucke des Kegelschnitts nach einander substituirt, die Ausdrücke der zwei durch \(A\), \(B\), \(C\), \(D\) möglichen Parabeln selbst.

Der fünfte Punct
\[E\equiv a'A+b'B+c'C\]
liegt nun nach \Go{or-1.3-s251}{§. 251} innerhalb oder ausserhalb der einen Parabel, für welche \(m=m'\), und mithin
\[f=a(1-m'),\quad g=-b,\quad h=cm'\]
ist, je nachdem
\[\begin{gathered}-\frac{a(1-m')}{a'}\cdot\frac{b}{b'}\cdot\frac{cm'}{c'}\left[\frac{a(1-m')}{a'}-\frac{b}{b'}+\frac{cm'}{c'}\right]\\=-\alpha\beta\gamma(1-m')m'[\alpha-\beta+(\gamma-\alpha)m']\end{gathered}\] \NFolio{MB1}{332}(\Go{or-1.3-s250}{§. 250}) positiv oder negativ ist; und eben so innerhalb oder ausserhalb der anderen Parabel, für welche \(m=m''\), je nachdem
\[-\alpha\beta\gamma(1-m'')m''[\alpha-\beta+(\gamma-\alpha)m'']\]
positiv oder negativ ist. \(E\) liegt folglich innerhalb beider Parabeln, oder ausserhalb beider, wenn
\[m'm''(1-m')(1-m'')[\alpha-\beta+(\gamma-\alpha)m'][\alpha-\beta+(\gamma-\alpha)m'']\]
positiv; dagegen innerhalb der einen und ausserhalb der anderen, wenn dieselbe Grösse negativ ist. Es fliesst aber aus der quadratischen Gleichung \(M=0\), dass
\[m'm''=\left(\frac{a+b}{c+a}\right)^{2};\]
und eben so, wenn man \(m\) mit \(1-m\), und \(a\) mit \(c\) gegenseitig vertauscht, als wodurch die Formel \(M\) unverändert bleibt:
\[(1-m')(1-m'')=\left(\frac{b+c}{c+a}\right)^{2}.\]
Mithin ist das Product \(m'm''(1-m')(1-m'')\) immer positiv, und die eben gedachten zwei Bedingungen reduciren sich auf
\[[\alpha-\beta+(\gamma-\alpha)m'][\alpha-\beta+(\gamma-\alpha)m'']>,<0.\]

Es sind ferner die Bedingungen, unter welchen ein durch \(A\), \(B\), \(C\), \(D\) gehender Kegelschnitt eine Hyperbel oder Ellipse ist (\Go{or-1.3-s254}{§. 254}):
\[M=(c+a)^{2}(m-m')(m-m'')>,<0.\]

Mithin ist der durch \(A\), \(B\), \(C\), \(D\), \(E\) zu beschreibende Kegelschnitt, als für welchen nach \Go{or-1.3-s250}{§. 250}
\[m=-\frac{\alpha-\beta}{\gamma-\alpha},\]
eine Hyperbel oder Ellipse, je nachdem
\[[\alpha-\beta+(\gamma-\alpha)m'][\alpha-\beta+(\gamma-\alpha)m'']>\text{ oder }<0,\]
Bedingungen, welche mit den vorigen, die Lage von \(E\) gegen die zwei Parabeln betreffend, auf die erforderliche Weise übereinstimmen.

\ShortRule
\NFolio{MB1}{333}\Head{\HeadMark{1.3-h1459}{Zweites Capitel. Bestimmung eines Kegelschnitts durch gegebene Tangenten}Zweites Capitel.\NL Bestimmung eines Kegelschnitts durch gegebene Tangenten.}
\SecKey{1.3-s258}§. 258. Der allgemeine Ausdruck für einen Kegelschnitt, der von den drei Fundamentallinien \(BC\), \(CA\), \(AB\) berührt wird, ist nach \Go{or-1.1-s64}{§. 64}, 2:
\[a(v-\alpha)^{2}A+b(v-\beta)^{2}B+c(v-\gamma)^{2}C.\]
Es lässt sich aber dieser Ausdruck auf ganz ähnliche Weise, wie der Ausdruck in \Go{or-1.3-s249}{§. 249}, vereinfachen, indem man
\[v-\alpha=\frac{p}{\beta-\gamma},\quad v-\beta=\frac{q}{\gamma-\alpha},\quad v-\gamma=\frac{r}{\alpha-\beta},\]
und sodann
\[\frac{a}{(\beta-\gamma)^{2}}=i,\quad \frac{b}{(\gamma-\alpha)^{2}}=k,\quad \frac{c}{(\alpha-\beta)^{2}}=l\]
setzt. Hierdurch wird der Ausdruck
\[ip^{2}A+kq^{2}B+lr^{2}C,\]
und wenn man noch, wegen
\[p+q+r=0,\]
die Verhältnisse
\[p:q:r=1-y:-1:y\]
setzt:
\[i(1-y)^{2}A+kB+ly^{2}C.\tag*{I)}\]

\SecKey{1.3-s259}§. 259. Die Summe der Coefficienten dieses Ausdrucks ist:
\[(i+l)y^{2}-2iy+i+k,\]
und mithin der Kegelschnitt eine Ellipse, Parabel, oder Hyperbel, nachdem (\Go{or-1.3-s252}{§. 252})
\[(i+l)(i+k)-i^{2}=kl+li+ik\]
positiv, null, oder negativ ist.

Um daher den allgemeinen Ausdruck für eine Parabel zu erhalten, welche die drei Fundamentalseiten berührt, setze man
\[kl:li:ik=\frac{1}{i}:\frac{1}{k}:\frac{1}{l}=1-e:-1:e,\] \NFolio{MB1}{334}mithin
\[i:k:l=e:-e(1-e):1-e,\]
und der Ausdruck wird
\[e(1-y)^{2}A-e(1-e)B+(1-e)y^{2}C,\]
wobei die Summe der Coefficienten \(=(e-y)^{2}\).

\SecKey{1.3-s260}§. 260. Die Berührungspuncte des Kegelschnitts I) mit den Seiten des Fundamentaldreiecks sind
\[kB+lC,\quad lC+iA,\quad iA+kB,\]
für \(y=1\), \(\infty\), \(0\). Es folgt hieraus, wie schon in \Go{or-1.1-s64}{§. 64} bemerkt worden, \emph{dass sich die drei Geraden, von den Spitzen eines um einen Kegelschnitt beschriebenen Dreiecks nach den Berührungspuncten in den gegenüberliegenden Seiten gezogen, in einem Puncte schneiden.} Diesem Puncte kommt hier der Ausdruck
\[iA+kB+lC\]
zu.

Da durch einen beliebig in der Ebene \(ABC\) gegebenen Punct
\[D\equiv iA+kB+lC\]
jedes der Verhältnisse \(i:k:l\), und durch dieselben der Kegelschnitt I) vollkommen bestimmt ist, so folgt auch umgekehrt, \emph{dass, wenn man einen nach Willkür in der Ebene eines Dreiecks (\(ABC\)) genommenen Punct (\(D\),} Fig. 43) \emph{mit den Spitzen des Dreiecks durch Gerade verbindet, es immer einen, und nur einen, Kegelschnitt giebt, welcher die Seiten des Dreiecks in ihren Durchschnitten (\(A'\), \(B'\), \(C'\)) mit jenen Geraden berührt.} Da also jedem Puncte \(D\) der Ebene in Bezug auf das Dreieck \(ABC\) ein bestimmter Kegelschnitt entspricht, so entsteht die Frage: für welche Puncte der Ebene ist der zugehörige Kegelschnitt eine Ellipse, für welche eine Parabel, etc.; oder, wie wir uns kurz ausdrücken wollen: welche Puncte der Ebene sind in dieser Beziehung elliptisch, welche parabolisch, welche hyperbolisch?

Die Antwort hierauf ist, zufolge des vorigen §., dass ein Punct \(iA+kB+lC\) zu der ersten, zweiten oder dritten Art gehört, nachdem \(kl+li+ik\) positiv, null oder negativ ist. Die parabolischen Puncte insonderheit werden daher eine Curve bilden, in deren Ausdrucke zwischen den drei Coefficienten \(i\), \(k\), \(l\) die Relation
\[kl+li+ik=0\]
stattfindet. Man setze hiernach
\[kl:li:ik=1-z:-1:z,\] \NFolio{MB1}{335}so wird
\[i:k:l=z:-z(1-z):1-z,\]
und der Ausdruck der Curve
\[zA-z(1-z)B+(1-z)C.\]

Die Curve ist daher (\Go{or-1.3-s252}{§. 252}) eine durch \(A\), \(B\), \(C\) gehende Ellipse, die, zufolge dessen, was das nächste Capitel über die Bestimmung des Mittelpunctes eines Kegelschnitts lehren wird, den Punct \(A+B+C\), d. i. den Schwerpunct des Dreiecks \(ABC\), zum Mittelpuncte hat.

Da endlich nach \Go{or-1.3-s251}{§. 251}, wenn wir die dortigen \(f\), \(g\), \(h\), \(a\), \(b\), \(c\) mit \(1\), \(1\), \(1\), \(i\), \(k\), \(l\) vertauschen, der Punct \(iA+kB+lC\) innerhalb oder ausserhalb des Kegelschnitts \(zA-\) etc. liegt, nachdem \(kl+li+ik\) positiv oder negativ ist, so sind die innerhalb der Ellipse liegenden Puncte elliptisch, die ausserhalb derselben befindlichen hyperbolisch; und das Ergebniss lässt sich nun folgendergestalt zusammenfassen.

\emph{\Sp{Aufgabe}. Ein Punct in der Ebene eines Dreiecks wird mit den Spitzen des Dreiecks durch Gerade verbunden. Die Art des Kegelschnitts zu bestimmen, welcher die Seiten des Dreiecks in den Durchschnitten derselben mit jenen Geraden berührt.}

\emph{\Sp{Auflösung}. Man beschreibe um das Dreieck eine Ellipse, welche den Schwerpunct desselben zum Mittelpunct hat; und der Kegelschnitt ist eine Parabel, Ellipse, oder Hyperbel, je nachdem der erstgedachte Punct in der Peripherie dieser Ellipse, oder innerhalb, oder ausserhalb derselben liegt.}

\SecKey{1.3-s261}§. 261. Der Ausdruck der Tangente an den Kegelschnitt
\[i(1-y)^{2}A+kB+ly^{2}C\tag*{I)}\]
in dem Puncte, für welchen \(y=y'\), findet sich nach \Go{or-1.1-s77}{§. 77}:
\[i(1-y')(1-y'-2v)A+kB+ly'(y'+2v)C,\]
oder, wenn man
\[y'+2v=w\]
setzt:
\[i(1-y')(1-w)A+kB+ly'wC.\tag*{1)}\]

Die Durchschnitte dieser Geraden mit den Fundamentallinien sind:
\[kB+ly'C,\quad ly'C-i(1-y')A,\quad i(1-y')A+kB.\]

Sei nun in der Ebene \(ABC\) eine beliebige Gerade gezogen, welche die Fundamentallinien in den Puncten
\[bB-cC,\quad cC-aA,\quad aA-bB\] \NFolio{MB1}{336}(\Go{or-1.1-s39}{§. 39}, \emph{a}) schneide, und deren Ausdruck daher
\[a(1-v)A-bB+cvC.\tag{\(\mathfrak{d}\)}\]
Es wird die Bedingungsgleichung verlangt, unter welcher diese Gerade eine Tangente an den Kegelschnitt I) ist.

Soll die Tangente 1) für einen gewissen Werth von \(y'\) mit der Geraden \(\mathfrak{d}\) identisch werden können, so müssen für denselben Werth von \(y'\) auch die Durchschnitte beider mit den Fundamentallinien zusammenfallen. Wie sich durch Vergleichung dieser Puncte ergiebt, muss sich daher verhalten:
\[a:b:c=i(1-y'):-k:ly',\]
mithin
\[\frac{a}{i}:\frac{b}{k}:\frac{c}{l}=1-y':-1:y',\text{ und }\frac{a}{i}+\frac{b}{k}+\frac{c}{l}=0,\]
welches demnach die gesuchte Bedingungsgleichung ist.

Noch folgt aus diesen Proportionen:
\[i:k:l=\frac{a}{1-y'}:-b:\frac{c}{y'}.\]
Hierdurch wird der Ausdruck I):
\[\frac{a(1-y)^{2}}{1-y'}A-bB+\frac{cy^{2}}{y'}C,\]
der Ausdruck für alle Kegelschnitte, die von den drei Fundamentallinien und der vierten Geraden \(\mathfrak{d}\) berührt werden. Für den Berührungspunct mit letzterer ist \(y=y'\), und daher dieser Punct selbst:
\[a(1-y')A-bB+cy'C.\]

Soll noch eine fünfte Gerade
\[a'(1-w)A-b'B+c'wC\tag{\(\mathfrak{e}\)}\]
den Kegelschnitt I) berühren, so tritt die Bedingungsgleichung
\[\frac{a'}{i}+\frac{b'}{k}+\frac{c'}{l'}\Sic{88}=0\]
hinzu, aus welcher, in Verbindung mit der vorigen,
\[i:k:l=\frac{1}{bc'-b'c}:\frac{1}{ca'-c'a}:\frac{1}{ab'-a'b}\]
folgt. Der Ausdruck des Kegelschnitts, der von den drei Fundamentallinien und den Geraden \(\mathfrak{d}\), \(\mathfrak{e}\) berührt wird, ist demnach
\[\frac{(1-y)^{2}}{bc'-b'c}A+\frac{1}{ca'-c'a}B+\frac{y^{2}}{ab'-a'b}C.\]

Da hierin keine unbestimmte Constante mehr vorkommt, so schliessen wir, \emph{dass an fünf in einer Ebene liegende Gerade immer ein, und nicht mehr als ein, Kegelschnitt beschrieben werden kann,} \NFolio{MB1}{337}\emph{dass folglich ein Kegelschnitt im Allgemeinen durch fünf Tangenten vollkommen bestimmt ist.}

\SecKey{1.3-s262}§. 262. Eine Parabel ist schon durch vier Tangenten vollkommen bestimmt. Denn soll die von den drei Fundamentallinien berührte Parabel
\[\frac{(1-y)^{2}}{1-e}A-B+\frac{y^{2}}{e}C\]
(\Go{or-1.3-s259}{§. 259}) noch von der vierten Geraden \(\mathfrak{d}\) berührt werden, so muss zufolge des vorigen §.
\[a(1-e)-b+ce=0,\]
mithin
\[e=-\frac{a-b}{c-a}\]
sein. Hierdurch wird der Ausdruck der Parabel:
\[\frac{(1-y)^{2}}{b-c}A+\frac{1}{c-a}B+\frac{y^{2}}{a-b}C.\]

\emph{An vier in einer Ebene befindliche Gerade lässt sich daher immer eine, und nur eine, Parabel berührend legen.}

Heissen die Berührungspuncte der Parabel mit den drei Fundamentallinien: \(D\), \(E\), \(F\) (\Go{or-fig-MB1_338.58}{Fig. 58}), so hat man:
\[(a-b)B+(c-a)C+(b-c)D=0,\]
für \(y=1\);
\[(b-c)C+(a-b)A+(c-a)E=0,\]
für \(y=\infty\);
\[(c-a)A+(b-c)B+(a-b)F=0,\]
für \(y=0\).

Hieraus fliessen die Proportionen:
\[\begin{gathered}CB:BD:DC=EA:AC:CE=AF:FB:BA\\=b-c:c-a:a-b,\end{gathered}\]
die sich durch folgenden Satz ausdrücken lassen:

\emph{Legt man an eine Parabel zwei Tangenten, \(AE\)} und \emph{\(AF\), so werden die Theile derselben zwischen ihrem gemeinschaftlichen Durchschnitte \(A\) und den Berührungspuncten \(E\) und \(F\) von jeder dritten Tangente \(CB\) in umgekehrten Verhältnissen geschnitten} (\(AE\) in \(C\), wie \(FA\) in \(B\)).

Diese einfachen Proportionen sind die Quelle mehrerer anderer merkwürdiger Eigenschaften der Parabel. --- Es verhält sich \NFolio{MB1}{338}(\Go{or-1.1-s18}{§. 18}, \emph{b}):
\[\begin{gathered}ABC:ABE=AC:AE=-(c-a):(b-c),\\ABE:AFE=AB:AF=-(a-b):(b-c),\end{gathered}\]
folglich
\[ABC:AFE=(c-a)(a-b):(b-c)^{2};\]
folglich, wenn man
\[(b-c)(c-a)(a-b)=p\]
setzt:
\[AEF=-ABC.(b-c)^{3}:p,\]
und eben so
\[\begin{gathered}BFD=-ABC.(c-a)^{3}:p,\\CDE=-ABC.(a-b)^{3}:p.\end{gathered}\]

\Figs{\OneFig{MB1_338.58}{58}}
Zieht man aus diesen drei Gleichungen die Kubikwurzeln und addirt sie hierauf, so kommt:
\[\EqKey{or-eq-1484-1}AEF^{\frac{1}{3}}+BFD^{\frac{1}{3}}+CDE^{\frac{1}{3}}=0.\tag*{1)}\]
Das Product aus den drei Gleichungen giebt:
\[AEF.BFD.CDE=-ABC^{3}.\tag*{2)}\]
Weil endlich
\[(b-c)^{3}+(c-a)^{3}+(a-b)^{3}=3(b-c)(c-a)(a-b)=3p\]
ist, so kommt, wenn man die drei Gleichungen unmittelbar addirt:
\[\EqKey{or-eq-1484-3}AEF+BFD+CDE=-3ABC,\tag*{3)}\]
oder
\[AFE-BFD-CDE=3ABC,\]
und hieraus mit Hinblick auf die Figur, in welcher die Dreiecke \NFolio{MB1}{339}der letzteren Formel, \(AFE\), \(BFD\), \(\ldots\), insgesammt einerlei Vorzeichen haben:
\[FED=2ABC.\FnM{or2}\tag*{4)}\]\par\nobreak \FnT{or2}{Ohne die Betrachtung der Figur nöthig zu haben, kann man zu diesem Resultate aus der Gleichung \Go{or-eq-1484-3}{3)} auch folgendergestalt durch Anwendung der allgemeinen Formeln in \Go{or-1.1-s18}{§. 18} gelangen. \NPar Es ist \[0=ABC+ACD+ADB,\] weil \(D\), \(B\), \(C\), \[0=DCA+DAE+DEC,\] weil \(E\), \(C\), \(A\), \[0=DAB+DBF+DFA,\] weil \(F\), \(A\), \(B\) in einer Geraden liegen (\Go{or-1.1-s18}{§. 18}, \emph{b}); und \[DEF=AEF+AFD+ADE\] (\Go{or-1.1-s18}{§. 18}, \emph{c}, II). Addirt man diese vier Gleichungen, so kommt: \[DEF=ABC+AEF+DBF+DEC,\] und wenn man diese Summe zur Gleichung \Go{or-eq-1484-3}{3)} addirt: \[DEF=-2ABC,\] wie vorhin.}

Aus diesen Gleichungen \Go{or-eq-1484-1}{1)}, .., 4) ziehen wir nun folgende Sätze.

\emph{Legt man an eine Parabel drei Tangenten, so ist von den drei Dreiecken, welche von je zweien dieser Tangenten und der durch die Berührungspuncte derselben gezogenen Geraden begrenzt werden, die Kubikwurzel aus dem Dreiecke, welches die zwei äussersten Tangenten zu Seiten hat, der Summe der Kubikwurzeln aus den beiden anderen Dreiecken gleich.} (Der in \Go{or-1.2-s174}{§. 174}, 2 angewendete Satz.)

\emph{Das Product aus diesen drei Kubikwurzeln ist dem von den drei Tangenten eingeschlossenen Dreiecke selbst gleich.} (Analog mit \Go{or-1.2-s174}{§. 174}, 3).

\emph{Dieses umschriebene Dreieck ist auch gleich der Hälfte des einbeschriebenen Dreiecks, dessen Spitzen die Berührungspuncte in den Seiten des ersteren sind} (\Go{or-1.2-s174}{§. 174}, 6). Eine leichte Folge hiervon ist, dass überhaupt \emph{jedes um eine Parabel beschriebene Vieleck halb so gross ist, als das einbeschriebene Vieleck, welches die Berührungspuncte des umschriebenen zu seinen Spitzen hat.}

\Sp{Zusatz}. Bezeichnen \(A'\), \(B'\), \(C'\) die Puncte, in denen die vierte Gerade \(\mathfrak{d}\) von den Fundamentallinien geschnitten wird, so ist
\[(c-a)B'-cC+aA=0,\quad (a-b)C'-aA+bB=0,\]
und folglich
\[\frac{AC}{CB'}:\frac{AB}{BC'}=-\frac{c-a}{a-b}=BD:CD.\]
Mittelst dieser Proportion lässt sich, wie man bald wahrnimmt, folgende Aufgabe lösen.

\NFolio{MB1}{340}\emph{Es sind vier in einer Ebene liegende Gerade gegeben. Die Puncte zu finden, in denen die Geraden von der an sie zu beschreibenden Parabel berührt werden.}

\SecKey{1.3-s263}§. 263. Betrachten wir jetzt die gegenseitige Lage des Kegelschnitts
\[i(1-y)^{2}A+kB+ly^{2}C,\]
und der Geraden
\[a(1-v)A-bB+cvC\]
im Allgemeinen. Für die gemeinschaftlichen Puncte beider, wenn es anderes\Sic{89} deren giebt, muss sich verhalten:
\[i(1-y)^{2}:k:ly^{2}=a(1-v):-b:cv.\]
Hieraus folgt nach der oft gebrauchten Schlussart:
\[\frac{i}{a}(1-y)^{2}+\frac{k}{b}+\frac{l}{c}y^{2}=0,\]
eine quadratische Gleichung, durch deren Auflösung man die Werthe von \(y\) für die Durchschnittspuncte erhält. Die Gerade wird demnach den Kegelschnitt entweder in zwei Puncten schneiden, oder in einem berühren, oder gar nicht treffen, nachdem die Wurzeln dieser Gleichung möglich und verschieden, etc. sind, nachdem also (vergl. \Go{or-1.3-s259}{§. 259})
\[\frac{kl}{bc}+\frac{li}{ca}+\frac{ik}{ab}=\frac{ikl}{abc}\left(\frac{a}{i}+\frac{b}{k}+\frac{c}{l}\right)\]
negativ, null (\Go{or-1.3-s261}{§. 261}), oder positiv ist.

Um diese Bedingungen insbesondere für die gegenseitige Lage der Geraden \(\mathfrak{e}\) und der, an die drei Fundamentallinien und \(\mathfrak{d}\) beschriebenen, Parabel zu finden, hat man in der vorigen Formel \(a\), \(b\), \(c\) mit \(a'\), \(b'\), \(c'\) und \(i\), \(k\), \(l\) mit \(\frac{1}{b-c}\), \(\frac{1}{c-a}\), \(\frac{1}{a-b}\) zu vertauschen, und man erhält:
\[\frac{a'(b-c)+b'(c-a)+c'(a-b)}{a'b'c'(b-c)(c-a)(a-b)}\begin{smallmatrix}<\\=\\>\end{smallmatrix}0,\]
oder
\[\frac{a'-a+b-b'+ab'-a'b}{a'b'(1-a)(1-b)(a-b)}\begin{smallmatrix}<\\=\\>\end{smallmatrix}0,\tag{\(n\)}\]
wenn man, weil es immer nur auf das gegenseitige Verhältniss der Coefficienten ankommt, \(c=c'=1\) setzt. \(a\) und \(b\) sowohl, als \(a'\) und \(b'\), sind alsdann nicht bloss, wie vorher, in bestimmten Verhältnissen zu einander stehende Zahlen, sondern bestimmte Zahlen selbst.

\SecKey{1.3-s264}§. 264. Da durch fünf Tangenten ein Kegelschnitt vollkommen bestimmt ist, so soll nunmehr eine ähnliche Untersuchung, wie in \NFolio{MB1}{341}\Go{or-1.3-s255}{§. 255}, angestellt, und gezeigt werden, wie aus der gegenseitigen Lage fünf gerader Linien in einer Ebene die Art des an sie, als Tangenten, zu beschreibenden Kegelschnitts bestimmt werden kann.

Mit Beibehaltung der bisherigen Bezeichnungen ist der an die drei Fundamentallinien und die Geraden \(\mathfrak{d}\) und \(\mathfrak{e}\) beschriebene Kegelschnitt (\Go{or-1.3-s261}{§. 261}) eine Ellipse, Parabel oder Hyperbel, nachdem die Function (\(kl+li+ik\), \Go{or-1.3-s259}{§. 259})
\[\frac{bc'-b'c+ca'-c'a+ab'-a'b}{(bc'-b'c)(ca'-c'a)(ab'-a'b)}\]
oder
\[\frac{a'-a+b-b'+ab'-a'b}{(a'-a)(b-b')(ab'-a'b)},\tag{\(N\)}\]
wenn man, wie im vorigen §., \(c=c'=1\) setzt, positiv, null, oder negativ ist.

Sei nun \(ABC\) (\Go{or-fig-MB1_338.58}{Fig. 58}) das Fundamentaldreieck, dessen Seiten von der vierten Geraden \(\mathfrak{d}\) in den Puncten
\[bB-C\equiv A',\quad C-aA\equiv B',\quad aA-bB\equiv C'\]
geschnitten werden. Sämmtliche vier Gerade nehmen wir fest, und daher \(a\) und \(b\) unveränderlich an, und beschreiben die diese Geraden berührende Parabel. Die fünfte Gerade \(\mathfrak{e}\), welche die Fundamentallinien in den Puncten
\[b'B-C,\quad C-a'A,\quad a'A-b'B\]
schneidet, denken wir uns in beliebiger Bewegung, also \(a'\) und \(b'\) nach Willkür veränderlich; und unsere Untersuchung wird auf die Bestimmung der Fälle hinauskommen, in denen bei der Bewegung von \(\mathfrak{e}\) die von \(a'\) und \(b'\) abhängige und mit \(N\) bezeichnete Function aus dem Positiven in das Negative, oder umgekehrt, übergeht. Nur wollen wir die Bewegung von \(\mathfrak{e}\) noch durch die Bedingung beschränken, dass diese Gerade keinen zweien der sechs Puncte \(A\), \(B\), .., \(B'\), \(C'\), in denen sich die vier ersteren Geraden schneiden, zugleich begegnet, folglich auch bei der Berührung der Parabel mit keiner dieser Geraden zusammenfällt.

Wird nun zuerst die Gerade \(\mathfrak{e}\) über den Punct \(A\) wegbewegt, so dass folglich ihre Durchschnitte \(C-a'A\) und \(a'A-b'B\) mit \(AC\) und \(AB\), in diesen Linien von der einen auf die andere Seite von \(A\) rücken, so geht \(a'\) durch das Unendliche aus dem Positiven in das Negative, oder umgekehrt; die Function \(N\) aber, welche sich für \(a'=\infty\) auf \(-\frac{1-b}{a'b(b-b')}\) reducirt, verändert ihr Zeichen durch Null. Auf gleiche Art gehen \(b'\) durch \(\infty\) und \(N\) durch \(0\) in das Entgegengesetzte, wenn \(\mathfrak{e}\) über \(B\) fortgeführt wird. Geht die \NFolio{MB1}{342}Bewegung über \(C\), so dass die Durchschnitte von \(\mathfrak{e}\) mit \(AC\) und \(BC\), \(C-a'A\) und \(b'B-C\), in diesen Linien gleichzeitig von der einen auf die andere Seite von \(C\) rücken, so verändern \(a'\) und \(b'\) ihre Zeichen durch Null; und \(N\), welches sich für \(a'=b'=0\) auf \(-\frac{b-a}{ab(ab'-a'b)}\) reducirt, wechselt sein Zeichen durch \(\infty\).

Setzen wir zweitens, dass die Linie \(\mathfrak{e}\) über den Punct \(A'\) bewegt wird, dass folglich ihr Durchschnitt \(b'B-C\) mit \(BC\) in dieser Linie an \(A'\equiv bB-C\) vorbeirückt, so geht \(b'\) an \(b\) vorüber, d. h. die Differenz \(b-b'\) ändert ihr Zeichen durch \(0\), und die Function \(N\), welche \(b-b'\) zum Factor des Nenners hat, verwandelt sich durch \(\infty\) in das Entgegengesetzte. Eben so erhellet, dass, wenn \(\mathfrak{e}\) über \(B'\) oder \(C'\) bewegt wird, die Differenzen \(a'-a\) oder \(ab'-a'b\) durch \(0\), und mithin \(N\) durch \(\infty\), ihre Zeichen ändern.

Wird endlich die Gerade \(\mathfrak{e}\), wenn sie anfänglich der Parabel nicht begegnete, bis zum Schneiden derselben fortgeführt, oder umgekehrt, so erleidet, zufolge des vorigen §., im Momente der Berührung der Zähler von \(N\) und mithin \(N\) selbst einen Zeichenwechsel durch Null. Es ist nämlich der Zähler der dort mit \(n\) bezeichneten Function einerlei mit dem Zähler von \(N\); die veränderlichen Factoren \(a'\) und \(b'\) im Nenner von \(n\) behalten aber bei der Berührung endliche Werthe, indem sonst \(\mathfrak{e}\) mit einer der Fundamentallinien zusammenfallen würde, welches gegen die vorhin gemachte Annahme ist.

So oft also bei der Fortbewegung von \(\mathfrak{e}\) einer der sieben Fälle eintritt, dass einer der sechs Puncte \(A\), \(B\), \(C\), \(A'\), \(B'\), \(C'\) von der einen auf die andere Seite von \(\mathfrak{e}\) zu liegen kommt, oder dass \(\mathfrak{e}\) die Parabel zu schneiden anfängt, wenn sie derselben vorher nicht begegnet war, oder umgekehrt, eben so oft verändert die Function \(N\) ihr Zeichen; ausser diesen Fällen aber in keinem anderen, weil umgekehrt, so lange als \(\mathfrak{e}\) weder einen jener sechs Puncte trifft, noch die Parabel herührt\Sic{90}, die Coefficienten \(a'\) und \(b'\) endliche Werthe haben, die drei Factoren des Nenners von \(N\) eben so wenig, als der Zähler dieser Function, \(=0\) werden können, und mithin \(N\) selbst eine endliche Grösse bleiben muss.

Da nun bei jedem Zeichenwechsel von \(N\), die fünf Linien, wenn sie vorher eine Ellipse berührten, nachher die Tangenten einer Hyperbel werden, und umgekehrt, so ist nur noch übrig, für eine gewisse Lage der Linie \(\mathfrak{e}\), in der sie die Parabel nicht berührt und auch durch keinen der sechs Puncte geht, die Art des dadurch bestimmten Kegelschnitts zu erforschen, um somit für jede andere Lage von \(\mathfrak{e}\) auf die Art des zugehörigen Kegelschnitts einen Schluss \NFolio{MB1}{343}machen zu können. Zu diesem Ende wollen wir annehmen, dass die Parabel von \(\mathfrak{e}\) nicht getroffen werde, und dass die sechs Puncte mit der Parabel auf einerlei Seite von \(\mathfrak{e}\) liegen. Wenn aber fünf Gerade eine Ellipse berühren, so wird von denselben ein entweder ganz oder doch zum Theil begrenzter Raum gebildet, dergestalt, dass man von jedem Puncte desselben zu jeder der fünf Geraden gelangen kann, ohne dabei eine der vier übrigen schneiden zu müssen. Es lehrt aber die unmittelbare Anschauung, dass ein solcher Raum nicht entsteht, wenn \(\mathfrak{e}\) sich in der eben angenommenen Lage befindet; mithin ist für diese Lage der Kegelschnitt eine Hyperbel. Ist nun irgend eine andere Lage der Linie \(\mathfrak{e}\) gegeben, so bewege man sie aus der vorhin angenommenen bis zu der gegebenen fort, und je nachdem während dieser Bewegung eine gerade oder ungerade Anzahl der obigen sieben Fälle sich ereignet, wird der zugehörige Kegelschnitt entweder ebenfalls eine Hyperbel oder eine Ellipse sein. Dies liefert uns folgendes Resultat.

\emph{\Sp{Aufgabe}. Fünf Gerade in einer Ebene sind gegeben, von denen keine drei sich in einem Puncte schneiden. Die Art des Kegelschnitts zu bestimmen, welcher sie insgesammt berührt.}

\emph{\Sp{Auflösung}. Man lege an beliebige vier der gegebenen Geraden die sie berührende Parabel und unterscheide dann folgende drei Fälle:}

1) \emph{Wird die fünfte Gerade von dieser Parabel nicht getroffen, so ist der Kegelschnitt eine Ellipse oder Hyperbel, je nachdem auf der einen und folglich auch auf der anderen Seite der fünften eine ungerade oder gerade Anzahl der sechs Puncte liegt, in welchen sich die vier ersteren Geraden schneiden.}

2) \emph{Wenn die fünfte Gerade die Parabel berührt, so ist der Kegelschnitt kein anderer, als diese Parabel selbst.}

3) \emph{Wird die Parabel von der fünften geschnitten, so ist der Kegelschnitt eine Ellipse oder Hyperbel, je nachdem auf der einen und also auch auf der anderen Seite der fünften eine gerade oder ungerade Anzahl der sechs Durchschnittspuncte der vier ersteren Geraden begriffen ist.}

Die Betrachtung der speciellen Fälle, wo ein oder zwei Paare der fünf Geraden Parallellinien sind, übergehe ich, um nicht zu weitläufig zu werden. Der Fall, wo drei Gerade einander parallel laufen, ist demjenigen gleich zu achten, wo drei Gerade sich in einem Puncte schneiden, und bleibt daher ausgeschlossen.

\ShortRule
\SecKey{1.3-s265}§. 265. Die in \Go{or-1.3-s260}{§. 260} erwiesene merkwürdige Eigenschaft eines um einen Kegelschnitt beschriebenen Dreiecks veranlasste mich zu untersuchen, ob nicht auch bei der analogen Figur im Raume, einer \NFolio{MB1}{344}um eine Fläche der zweiten Ordnung beschriebenen dreiseitigen Pyramide, die vier geraden Linien, welche die Spitzen der Pyramide mit den Berührungspuncten in den gegenüberliegenden Seiten verbinden, sich in einem Puncte schneiden. Wiewohl ich nun bald wahrnahm, dass hier eine so einfache Relation nicht stattfinden könne, so gelang es mir doch, an der Stelle der vermutheten Eigenschaft eine andere zu entdecken, die mir merkwürdig genug scheint, um sie nebst ihrer Entwickelung diesem Capitel als Anhang noch beizufügen.

Seien \(A\), \(B\), \(C\), \(D\) (\Go{or-fig-MB1_344.59}{Fig. 59}) die Spitzen der umschriebenen Pyramide; \(E\), \(F\), \(G\), \(H\) die ihnen resp. gegenüberliegenden Berührungspuncte. --- Um zuerst zu zeigen, dass sich die vier Linien \(AE\), \(BF\), \(\ldots\) im Allgemeinen nicht schneiden, so denke man sich die Fläche selbst und die drei in ihr liegenden Puncte \(E\), \(F\), \(G\) gegeben. Hiermit sind auch der Punct \(D\), als der gemeinschaftliche Durchschnitt der in \(E\), \(F\), \(G\) an die Fläche berührend gelegten Ebenen, und die Geraden \(DA\), \(DB\), \(DC\), als die Durchschnittslinien dieser Ebenen, gegeben. Von den drei Puncten \(A\), \(B\), \(C\) aber können beliebige zwei, z. B. \(A\) und \(B\), in den Linien \(DA\) und \(DB\) nach Willkür genommen werden, wodurch dann der dritte, \(C\), als der Durchschnitt der durch \(AB\) an die Fläche berührend gelegten Ebene mit \(DC\), gefunden wird. Sollten nun für jede Annahme der zwei Puncte \(A\) und \(B\) in den Linien \(DA\) und \(DB\) die Geraden \(AE\) und \(BF\) sich schneiden, sollten also immer die vier Puncte \(A\), \(B\), \(E\), \(F\) in einer Ebene liegen, so müssten \(E\) und \(F\) in der Ebene \(DAB\) selbst enthalten sein, welches gegen die Annahme ist.

\Figs{\OneFig{MB1_344.59}{59}}
Man stelle sich jetzt einen die Fläche einhüllenden Kegel vor, welcher \(D\) zur Spitze hat. Dieser Kegel wird die durch \(D\) gehenden und die Fläche in \(E\), \(F\), \(G\) berührenden Ebenen \(DBC\), \(DCA\), \(DAB\) in den Geraden \(DE\), \(DF\), \(DG\) berühren, und die Ebene \(ABC\) in einer Curve schneiden, welche von den Geraden \(BC\), \(CA\) \(AB\) in den Puncten \(I\), \(K\), \(L\) berührt wird, in denen diese Linien resp. von \(DE\), \(DF\), \(DG\) geschnitten werden.

Es ist aber bekannt, dass die Linie, in welcher eine Fläche der zweiten Ordnung von einem sie umhüllenden Kegel berührt wird, in einer Ebene liegt und von der zweiten Ordnung ist, dass folglich ein solcher Kegel auch von jeder anderen Ebene, wie \(ABC\), in \NFolio{MB1}{345}einer Linie der zweiten Ordnung geschnitten wird. Mithin müssen sich die drei Geraden \(AI\), \(BK\), \(CL\) in einem Puncte \(M\) treffen (\Go{or-1.3-s260}{§. 260}).

Hieraus fliesst weiter, dass sich die drei Ebenen \(DAI\), \(DBK\), \(DCL\) in der Geraden \(DM\) schneiden, und dass folglich die drei in diesen Ebenen resp. liegenden Linien \(AE\), \(BF\), \(CG\) der Geraden \(DM\) begegnen; oder, was dasselbe sagt: dass sich durch \(D\) eine Gerade \(DM\) ziehen lässt, welche die drei Linien \(AE\), \(BF\), \(CG\), und somit alle vier \(AE\), .., \(DH\) zugleich schneidet. Auf dieselbe Art wird bewiesen, dass man durch \(C\) eine Gerade \(CN\), und durch \(B\) eine Gerade \(BO\) (so wie auch durch \(A\) eine Gerade \(AP\)) legen kann, welche den vier Geraden \(AE\), .., \(DH\) zugleich begegnet. Nimmt man daher \(DM\), \(CN\), \(BO\) zu den drei leitenden Linien eines hyperbolischen Hyperboloids, so sind \(AE\), .., \(DH\) vier verschiedene Lagen der das Hyperboloid erzeugenden Linie; welches (vergl. \Go{or-1.1-s112}{§. 112} zu Ende) folgenden Satz giebt:

\emph{Wird um eine Fläche der zweiten Ordnung eine dreiseitige Pyramide beschrieben, und werden die vier Spitzen der Pyramide mit den in die gegenüberliegenden Seiten fallenden Berührungspuncten durch vier gerade Linien verbunden, so schneidet jede andere Gerade, welche dreien dieser vier Linien begegnet, auch die vierte.}

\ShortRule
\Head{\HeadMark{1.3-h1516}{Drittes Capitel. Von den Durchmessern und dem Mittelpuncte eines Kegelschnitts und den Asymptoten der Hyperbel}Drittes Capitel.\NL Von den Durchmessern und dem Mittelpuncte eines Kegelschnitts und den Asymptoten der Hyperbel.}
\SecKey{1.3-s266}§. 266. Der allgemeine Ausdruck eines Kegelschnitts, welcher durch die drei Fundamentalpuncte geht, ist (\Go{or-1.3-s249}{§. 249}):
\[fxA-gx(1-x)B+h(1-x)C.\]

Seien \(P\) und \(Q\) zwei Puncte desselben, für ersteren \(x=p\), für letzteren \(x=q\), so hat man:
\[\begin{gathered}p'P=fpA-gp(1-p)B+h(1-p)C,\\q'Q=fqA-gq(1-q)B+h(1-q)C.\end{gathered}\] \NFolio{MB1}{346}Hieraus folgt nach Elimination von \(A\):
\[p'qP-pq'Q=gpq(p-q)B-h(p-q)C\]
\(\equiv\) dem Durchschnitte der Geraden \(PQ\) und \(BC\).

Wir wollen nun annehmen, dass die Sehne des Kegelschnitts, \(PQ\), mit der Fundamentallinie \(BC\) parallel, und mithin ihr gemeinschaftlicher Durchschnitt unendlich entfernt sei. Hierzu wird erfordert:
\[p'q-pq'=gpq(p-q)-h(p-q)=0.\]
Da aber der Factor \(p-q\) dieser Gleichung nur dann gleich \(0\) ist, wenn \(P\) und \(Q\) zusammenfallen, so wird schon
\[gpq-h=0\]
die zum Parallelismus von \(PQ\) und \(BC\) nöthige Bedingungsgleichung sein.

Man addire jetzt die Gleichungen für \(P\) und \(Q\), nachdem man sie vorher resp. mit \(q\) und \(p\) multiplicirt hat, und es kommt:
\[p'qP+pq'Q=2fpqA-gpq(2-p-q)B+h(p+q-2pq)C.\]
Unter derselben Voraussetzung nun, dass \(PQ\) parallel mit \(BC\), und daher
\[p'q-pq'=0\]
ist, wird
\[p'qP+pq'Q\equiv P+Q\]
\(\equiv\) dem Mittelpuncte der Sehne \(PQ\), und wenn wir diesen mit \(M\) bezeichnen, für \(pq\) den aus der Bedingungsgleichung entspringenden Werth \(h:g\) substituiren und grösserer Einfachheit willen
\[p+q=2h:z\]
setzen:
\[M\equiv fzA+g(h-z)B+h(g-z)C.\]

\SecKey{1.3-s267}§. 267. \Sp{Folgerungen}. 1) In dem eben gefundenen Ausdrucke für den Mittelpunct einer mit \(BC\) parallelen Sehne ist von einer Sehne zur anderen bloss \(z\) veränderlich. Es gehört folglich dieser Ausdruck mit der Veränderlichen \(z\) der Linie an, in welcher die Mittelpuncte aller mit \(BC\) parallelen Sehnen enthalten sind. Diese Linie ist folglich eine Gerade; und weil man jede Sehne zur Fundamentallinie \(BC\) nehmen kann, so ist zu schliessen:

\emph{Die Mittelpuncte dreier oder mehrerer mit einander paralleler Sehnen eines Kegelschnitts liegen in einer geraden Linie.}

Man nennt eine solche Gerade einen \Sp{Durchmesser} des Kegelschnitts.

2) Weil \(f\), \(g\), \(h\) gleichartig aus den Constanten \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\) des symmetrischen Ausdrucks in \Go{or-1.1-s64}{§. 64}, 1 zusammengesetzt sind (\Go{or-1.3-s249}{§. 249}), \NFolio{MB1}{347}so erhält man aus dem Ausdrucke des, die Sehne \(BC\) (für \(z=0\)) und die mit ihr parallelen Sehnen halbirenden, Durchmessers
\[fzA+g(h-z)B+h(g-z)C\tag{\emph{a}}\]
den Ausdruck des Durchmessers, welcher die mit \(CA\) parallelen Sehnen halbirt, wenn man in (\emph{a}) die Buchstaben \(A\) in \(B\), \(B\) in \(C\), \(C\) in \(A\), \(f\) in \(g\), \(g\) in \(h\), \(h\) in \(f\) verwandelt. Es ist daher dieser Durchmesser
\[f(h-w)A+gwB+h(f-w)C;\tag{\emph{b}}\]
und durch dieselbe Verwandlung ergiebt sich hieraus der Durchmesser (\emph{c}), in welchem die Mittelpuncte von \(AB\) und der damit parallelen Sehnen liegen.

Nun ist der Durchschnitt von (\emph{a}) mit \(AC\)
\[\equiv fA+(g-h)C,\]
für \(z=h\); und der Durchschnitt von (\emph{b}) mit \(BC\)
\[\equiv gB+(f-h)C,\]
für \(w=h\).

Wird daher \(A\) in dem Umfange des Kegelschnitts so bestimmt, dass \(AC\) mit (\emph{a}) parallel läuft, so ist ersterer Durchschnitt ein unendlich entfernter Punct, und mithin
\[f+g-h=0;\]
folglich auch letzterer Durchschnitt unendlich entfernt, d. i. \(BC\) parallel mit (\emph{b}); also:

\emph{Wenn von zwei Durchmessern eines Kegelschnitts der eine (a) parallel ist mit den Sehnen (\(AC\)), welche der andere (b) halbirt, so ist auch der andere parallel mit den Sehnen (\(BC\)), durch deren Mittelpuncte der erstere geht.}

Zwei Durchmesser, die in einer Beziehung zu einander stehen, heissen \Sp{zusammengehörige} Durchmesser. Noch folgt hieraus, dass, wenn von zwei zusammengehörigen Durchmessern der eine zugleich eine Sehne ist, er von dem anderen halbirt wird.

3) Für die Puncte, in denen der Durchmesser (\emph{a}) die Curve schneidet, verhält sich:
\[z:h-z:g-z=x:-x(1-x):1-x,\]
mithin
\[z:h=x:x^{2}\text{ und }z:g=x:1,\]
woraus
\[z=\pm\sqrt{gh}\text{ und }x=\pm\sqrt{\frac{h}{g}}\]
folgt. Der Durchmesser (\emph{a}) schneidet daher die Curve entweder in \NFolio{MB1}{348}zwei Puncten, oder in keinem, je nachdem \(g\) und \(h\) einerlei oder verschiedene Vorzeichen haben.

Für die Ellipse ist
\[(g+h-f)^{2}-4gh\]
negativ (\Go{or-1.3-s252}{§. 252}), und daher \(4gh\) immer positiv; folglich, weil je zwei Puncte der Ellipse die Stelle von \(B\) und \(C\) vertreten können:

\emph{Die Ellipse wird von jedem ihrer Durchmesscr\Sic{91} in zwei Puncten geschnitten.}

Für die Puncte, in denen der Durchmesser (\emph{b}) dem Kegelschnitte begegnet, findet sich eben so
\[x=\pm\sqrt{\frac{f}{h}}.\]
Setzen wir nun, wie in 2),
\[f+g-h=0,\]
und sind daher (\emph{a}) und (\emph{b}) zwei zusammengehörige Durchmesser, so reducirt sich die Formel
\[(g+h-f)^{2}-4gh=(f+g-h)^{2}-4fg\]
auf \(-4fg\). Bei der Hyperbel, wo diese Formel immer positiv ist, müssen folglich alsdann \(f\) und \(g\) verschiedene Vorzeichen haben, woraus sich mit Betrachtung der Werthe von \(x\) für (\emph{a}) und (\emph{b}) weiter ergiebt, dass, wenn (\emph{a}) die Hyperbel schneidet, (\emph{b}) ihr gar nicht begegnet, und umgekehrt; also:

\emph{Von zwei zusammengehörigen Durchmessern der Hyperbel trifft der eine die Hyperbel in zwei Puncten, der andere in keinem.}

4) Setzt man in dem Ausdrucke von \(M\) oder (\emph{a})
\[z=\frac{1}{2}(g+h-f),\]
so wird er:
\[M\equiv f(g+h-f)A+g(h+f-g)B+h(f+g-h)C.\]
Da sich dieser Ausdruck bei der in 2) angedeuteten Verwandlung der Buchstaben nicht ändert, so ist der damit ausgedrückte Punct nicht allein in dem Durchmesser (\emph{a}), sondern auch in den beiden anderen (\emph{b}) und (\emph{c}) begriffen; woraus wir schliessen: Je drei Durchmesser und folglich

\emph{Alle Durchmesser eines Kegelschnitts schneiden sich in einem Puncte.} Dieser Punct heisst der \Sp{Mittelpunct} des Kegelschnitts.

\emph{Alle Durchmesser, welche zugleich Sehnen sind, haben daher den Mittelpunct des Kegelschnitts zu ihrem eigenen Mittelpuncte.}

5) Die Summe der Coefficienten in dem Ausdrucke für den Mittelpunct ist:
\[-f^{2}-g^{2}-h^{2}+2gh+2hf+2fg.\]

\NFolio{MB1}{349}Da diese Summe bei der Parabel gleich \(0\) ist (\Go{or-1.3-s252}{§. 252}), so folgt: \emph{Alle Durchmesser einer Parabel sind einander parallel.}

\SecKey{1.3-s268}§. 268. \Sp{Zusätze}. \emph{a}) Der Ausdruck eines in das Fundamentaldreieck \(ABC\) beschriebenen Kegelschnitts ist (\Go{or-1.3-s258}{§. 258}):
\[i(1-y)^{2}A+kB+ly^{2}C.\]
Um für diesen Kegelschnitt den Ausdruck seines Mittelpuncts zu finden, nehme man die Berührungspuncte (\Go{or-1.3-s260}{§. 260}):
\[kB+lC=fA',\quad lC+iA=gB',\quad iA+kB=hC',\]
(\Go{or-fig-MB1_349.60}{Fig. 60}), wo daher
\[f=k+l,\quad g=l+i,\quad h=i+k,\]
zu Fundamentalpuncten, substituire also im vorigen Ausdrucke für \(iA\), \(kB\), \(lC\) resp.
\[\frac{1}{2}(gB'+hC'-fA'),\quad \frac{1}{2}(hC'+fA'-gB'),\quad \frac{1}{2}(fA'+gB'-hC'),\]
und man erhält nach gehöriger Reduction:
\[fyA'-gy(1-y)B'+h(1-y)C'.\]

\Figs{\OneFig{MB1_349.60}{60}}
Für den solchergestalt ausgedrückten Kegelschnitt ist aber der Mittelpunct:
\[M\equiv f(g+h-f)A'+g(h+f-g)B'+h(f+g-h)C'.\]
Wird nun hierin statt \(fA'\), \(gB'\), \(hC'\) wiederum \(kB+lC\), etc., und statt \(g+h-f\), \(\ldots\) resp. \(2i\), \(\ldots\) gesetzt, so kommt:
\[M\equiv i(k+l)A+k(l+i)B+l(i+k)C,\]
als Ausdruck für den Mittelpunct des in das Dreieck \(ABC\) beschriebenen Kegelschnitts.

\emph{b}) Aus den Ausdrücken für \(A'\), \(B'\), \(C'\) folgt:
\[gB'=fA'+hC'-2kB.\]

Eliminirt man hiermit \(B'\) aus dem Ausdrucke des um \(A'B'C'\) beschriebenen Kegelschnitts und aus dem Ausdrucke für den Mittelpunct desselben, so ergiebt sich:
\[fy^{2}A'+2ky(1-y)B+h(1-y)^{2}C',\] \NFolio{MB1}{350}und
\[M\equiv 2fhA'-4k^{2}B+2fhC',\]
oder einfacher, wenn man
\[\frac{1-y}{y}=v\text{ und }\frac{fh}{4k^{2}}=\alpha\]
setzt (\Go{or-1.1-s61}{§. 61}, V):
\[\alpha A'+vB+v^{2}C'\text{ und }M\equiv 2\alpha A'-B+2\alpha C',\]
der allgemeine Ausdruck eines Kegelschnitts, welcher in \(A'\) und \(C'\) von \(A'B\) und \(C'B\) berührt wird, und der Ausdruck für den Mittelpunct desselben.

\emph{c}) Nennt man \(N\) den Mittelpunct von \(A'C'\), so wird
\[M\equiv 4\alpha N-B;\]
also:

\emph{Werden an einen Kegelschnitt zwei Tangenten gezogen, so liegen der Durchschnitt dieser Tangenten und der Mittelpunct der Sehne, welche die Berührungspuncte verbindet, mit dem Mittelpuncte des Kegelschnitts in einer geraden Linie.}

\emph{Wird daher in ein Dreieck \(ABC\) ein zweites \(A'B'C'\) so beschrieben, dass die Geraden durch die gegenüberliegenden Spitzen, \(AA'\), \(\ldots\), sich in einem Puncte schneiden, so treffen sich auch die Geraden, welche die Mittelpuncte der Seiten \(B'C'\), \(\ldots\) des einbeschriebenen Dreiecks mit den Spitzen \(A\), \(\ldots\) des umschriebenen verbinden, in einem Puncte, in dem Mittelpuncte des Kegelschnitts, welcher die Seiten des umschriebenen Dreiecks in den Spitzen des einbeschriebenen berührt.}

\emph{d}) Die Durchschnitte der Geraden \(BNM\) mit dem Kegelschnitte sind:
\[\alpha A'+\sqrt{\alpha}B+\alpha C'\equiv 2\sqrt{\alpha}N+B,\]
für \(v=+\sqrt{\alpha}\);
\[\alpha A'-\sqrt{\alpha}B+\alpha C'\equiv 2\sqrt{\alpha}N-B,\]
für \(v=-\sqrt{\alpha}\).

Heisse der eine Durchschnitt \(K\), der andere \(L\), so folgt aus diesen Ausdrücken in Verbindung mit \(M\equiv 4\alpha N-B\):
\[BM:NM=BK^{2}:NK^{2}=BL^{2}:NL^{2}(=4\alpha:1).\]

\SecKey{1.3-s269}§. 269. \emph{In das Dreieck \(ABC\)} (\Go{or-fig-MB1_351.61}{Fig. 61}) \emph{ist das Dreieck \(A'B'C'\), in dieses das Dreieck \(A''B''C''\), in dieses das Dreieck \(A'''B'''C'''\), u. s. w. einbeschrieben, dergestalt, dass jede der drei Reihen gleichnamiger Spitzen, \(A\), \(A'\), \(\ldots\); \(B\), \(B'\), \(\ldots\); \(C\), \(C'\), \(\ldots\) in einer Geraden liegt, und diese drei Geraden sich in einem Puncte \(D\) schneiden. Alsdann lässt} \NFolio{MB1}{351}\emph{sich in das Dreieck \(ABC\) ein Kegelschnitt beschreiben, der die Seiten desselben in den Puncten \(A'\), \(B'\), \(C'\) berührt; in das Dreieck \(A'B'C'\) ein Kegelschnitt, dessen Berührungspuncte \(A''\), \(B''\), \(C''\) sind; in \(A''B''C''\) ein Kegelschnitt, dessen Berührungspuncte \(A'''\), \(B'''\), \(C'''\); und so fort ohne Ende. Ich behaupte nun, dass die Mittelpuncte aller dieser Kegelschnitte in einer durch \(D\) gehenden Geraden liegen.}

\Sp{Beweis}. Man setze erstlich zur Abkürzung:
\[\begin{gathered}k+l=i',\quad l+i=k',\quad i+k=l',\\k'+l'=i'',\quad l'+i'=k'',\quad i'+k'=l'',\\k''+l''=i''',\quad l''+i''=k''',\quad i''+k''=l''',\end{gathered}\]
u. s. w. Sei nun
\[dD=iA+kB+lC,\]
wo
\[d=i+k+l,\]
so ist
\[i'A'=kB+lC,\quad k'B'=lC+iA,\quad l'C'=iA+kB,\]
folglich
\[i'A'+k'B'+l'C'\equiv iA+kB+lC\equiv D,\]
folglich, weil
\[A'D\cdot B'C'\equiv A'',\]
etc.
\[i''A''=k'B'+l'C',\quad k''B''=l'C'+i'A',\quad l''C''=i'A'+k'B'.\]

\Figs{\OneFig{MB1_351.61}{61}}
Es ist aber der Mittelpunct \(M\) des Kegelschnitts, welcher das Dreieck \(ABC\) in den Puncten
\[A'\equiv kB+lC,\ldots\]
berührt (\Go{or-1.3-s268}{§. 268}, \emph{a}):
\[mM=i(k+l)A+\ldots=ii'A+kk'B+ll'C,\]
wo
\[m=ii'+kk'+ll';\]
und eben so der Mittelpunct \(M'\) des folgenden Kegelschnitts, welcher das Dreieck \(A'B'C'\) in den Puncten
\[A''\equiv k'B'+l'C',\ldots\]
berührt:
\[\begin{aligned}m'M'&=i'(k'+l')A'+\ldots=i'i''A'+k'k''B'+l'l''C'\\&=i''(kB+lC)+k''(lC+iA)+l''(iA+kB)\\&=i(k''+l'')A+\ldots=ii'''A+kk'''B+ll'''C,\end{aligned}\] \NFolio{MB1}{352}wo
\[m'=i'i''+\ldots=ii'''+\ldots\FnM{or3}.\]\par\nobreak \FnT{or3}{Auf gleiche Art ist \[ii''''+kk''''+ll''''=i'i'''+k'k'''+l'l'''=i''^{2}+k''^{2}+l''^{2},\] und allgemein: \[ii^{(p)}+kk^{(p)}+ll^{(p)}=i^{(q)}i^{(p-q)}+\ldots,\] wo \(p\) und \(q\) positive ganze Zahlen bezeichnen, und \(p>q\) ist.}

\noindent Aus diesen Ausdrücken für \(M\) und \(M'\) folgt nun weiter:
\[m'M'-mM=i(i'''-i')A+k(k'''-k')B+l(l'''-l')C,\]
und, weil
\[i'''-i'=k''+l''-i'=i'+k'+l'=2(i+k+l)=2d,\]
und eben so
\[k'''-k'=l'''-l'=2d\]
ist\Fn{Auch diese Relationen lassen sich noch allgemeiner darstellen. Denn erstlich ist: \[i^{(p)}+k^{(p)}+l^{(p)}=2^{p}(i+k+l).\] \NPar Ferner hat man: \[k-i=i'-k'=k''-i''=i'''-k'''=\text{ etc.}\] und \[i^{(p)}-i^{(q)}=k^{(p)}-k^{(q)}=l^{(p)}-l^{(q)}=\frac{1}{3}(2^{p}-2^{q})(i+k+l),\] wenn \(p-q\) eine positive gerade Zahl ist. \NPar Sind endlich \(t\), \(u\), \(v\), \(w\) positive ganze Zahlen, und \(t+u-v-w\) eine positive gerade Zahl, so findet sich: \[(i^{(t)}i^{(u)}+k^{(t)}k^{(u)}+l^{(t)}l^{(u)})-(i^{(v)}i^{(w)}+\ldots)=\frac{1}{3}(2^{t+u}-2^{v+w})(i+k+l)^{2}.\]},
\[m'M'-mM=2d(iA+kB+lC)=2d^{2}D.\]

Es liegen demnach \(M\) und \(M'\), und eben so die Mittelpuncte je zweier anderer auf einander folgender Kegelschnitte, folglich die ganze Reihe von Mittelpuncten, in einer durch \(D\) gehenden Geraden.

Um noch das Gesetz ausfindig zu machen, nach welchem die Mittelpuncte in dieser Geraden vertheilt sind, so hat man
\[m'M'-mM=2d^{2}D=2(i+k+l)^{2}D\]
und eben so
\[m''M''-m'M'=2(i'+k'+l')^{2}D=8d^{2}D;\]
folglich
\[M\equiv m'M'-2d^{2}D,\text{ und }M''\equiv m'M'+8d^{2}D,\]
folglich (\Go{or-1.2-s237}{§. 237})
\[(M',D,M,M'')=-\frac{1}{4},\]
und eben so
\[(M'',D,M',M''')=-\frac{1}{4},\]
u. s. w., woraus man, wenn \(D\), \(M\) und \(M'\) gegeben sind, die folgenden Mittelpuncte \(M''\), \(M'''\), \(\ldots\) finden kann.

\NFolio{MB1}{353}Noch fliesst aus diesen Doppelschnittsverhältnissen (\Go{or-1.2-s184}{§. 184}):
\[(M',M'',D,M)=5,\quad (M',M'',M''',D)=\frac{5}{4},\]
folglich (\Go{or-1.2-s185}{§. 185}):
\[(M',M'',M''',M)=\frac{25}{4},\]
folglich
\[(M,M',M'',M''')=\frac{25}{21},\]
und eben so
\[(M',M'',M''',M'''')=\frac{25}{21},\]
u. s. w., wodurch das Gesetz der Mittelpuncte nach Art der recurrirenden Reihen bestimmt ist.

\ShortRule
\SecKey{1.3-s270}§. 270. Der allgemeine Ausdruck eines Kegelschnitts, welcher von den Fundamentallinien \(AB\) und \(CB\) in den Fundamentalpuncten \(A\) und \(C\) berührt wird, ist (\Go{or-1.1-s61}{§. 61}, V):
\[\alpha A+vB+v^{2}C,\]
und der Ausdruck für eine Tangente an denselben in dem Puncte, für welchen \(v=v'\) ist, (\Go{or-1.1-s77}{§. 77}):
\[\alpha A+(v'+x)B+(v'^{2}+2v'x)C,\]
oder, wenn wir \(v'+2x=y\) setzen:
\[2\alpha A+(v'+y)B+2v'yC.\]

Eben so hat eine zweite Tangente, für deren Berührungspunct \(v=v''\) ist, den Ausdruck:
\[2\alpha A+(v''+z)B+2v''zC.\]

Seien nun \(v'\) und \(v''\) die Wurzeln der quadratischen Gleichung
\[v^{2}+v+\alpha=0,\]
also der Kegelschnitt eine Hyperbel (\Go{or-1.3-s252}{§. 252}), die zwei Berührungspuncte unendlich entfernt (\Go{or-1.1-s89}{§. 89}), und die zwei Tangenten die Asymptoten der Hyperbel. Es folgt aber aus der quadratischen Gleichung, wenn man zuvor, weil \(\alpha<\frac{1}{4}\) sein muss, \(\alpha=\frac{1}{4}(1-m^{2})\) setzt:
\[v'=-\frac{1}{2}(1-m),\quad v''=-\frac{1}{2}(1+m).\]

Substituirt man diese Werthe in den Ausdrücken der Tangenten, so kommt:
\[\begin{gathered}(1-m^{2})A+(2y-1+m)B-2(1-m)yC,\\(1-m^{2})A+(2z-1-m)B-2(1+m)zC,\end{gathered}\]
oder einfacher, wenn man
\[2y=(1-m)t\text{ und }2z=(1+m)u\]
setzt:
\[\begin{gathered}(1+m)A-(1-t)B-(1-m)tC,\\(1-m)A-(1-u)B-(1+m)uC.\end{gathered}\]

\NFolio{MB1}{354}Dies sind demnach die Ausdrücke für die beiden Asymptoten der Hyperbel, die zum Ausdrucke
\[\frac{1}{4}(1-m^{2})A+vB+v^{2}C\]
hat. Wir wollen hieraus einige der vorzüglicheren Eigenschaften dieser Linien zu entwickeln suchen.

\SecKey{1.3-s271}§. 271. Zuerst findet sich für den gegenseitigen Durchschnitt der Asymptoten,
\[t=-\frac{1+m}{1-m},\quad u=-\frac{1-m}{1+m},\]
also der Durchschnitt selbst:
\[(1-m^{2})A-2B+(1-m^{2})C,\]
welches der Mittelpunct der Hyperbel ist (\Go{or-1.3-s268}{§. 268}, \emph{b}); also:

\emph{Die zwei Asymptoten einer Hyperbel schneiden sich in dem Mittelpuncte der letzteren.}

Heissen ferner die Durchschnitte der einen und anderen Asymptote mit den Fundamentallinien \(BC\), \(CA\), \(AB\) resp. \(D\), \(E\), \(F\); \(D'\), \(E'\), \(F'\) (\Go{or-fig-MB1_354.62}{Fig. 62}), so hat man:
\[\begin{aligned}mD&=B-(1-m)C,&\quad -mD'&=B-(1+m)C,\\-2mE&=(1-m)C-(1+m)A,&\quad 2mE'&=(1+m)(C\Sic{92}-(1-m)A,\\mF&=(1+m)A-B,&\quad -mF'&=(1-m)A-B.\end{aligned}\]

\Figs{\OneFig{MB1_354.62}{62}}
Durch Verbindung dieser sechs Gleichungen ergiebt sich nun:
\[D+D'=2C\text{ und }F+F'=2A,\tag*{1)}\]
d. h. \(C\) ist der Mittelpunct von \(DD'\), und eben so \(A\) von \(FF'\); also:

\emph{Legt man an eine Hyperbel eine Tangente, so wird das zwischen die Asymptoten fallende Stück derselben in dem Berührungspuncte halbirt.}
\[E+E'=C+A,\tag*{2)}\]
d. h. \(EE'\) und \(CA\) haben denselben Mittelpunct; also:

\NFolio{MB1}{355}\emph{Von einer die Hyperbel schneidenden Geraden haben der zwischen die Hyperbel, und der zwischen die Asymptoten fallende Theil einerlei Mittelpunct.}
\[D+F=2E\text{ und }D'+F'=2E',\tag*{3)}\]
d. h. \(E\) ist der Mittelpunct von \(DF\), und \(E'\) von \(D'F'\); mithin:

\emph{Werden an eine Hyperbel zwei Tangenten gezogen, so werden die von denselben in der einen und der anderen Asymptote abgeschnittenen Theile durch die Gerade, welche die Berührungspuncte verbindet, halbirt.}
\[m(D-F')=(1-m)(A-C)\text{ und }m(F-D')=(1+m)(A-C),\tag*{4)}\]
d. h. \(DF'\) und \(FD'\) sind mit \(AC\) parallel, oder:

\emph{Die Geraden, welche die Puncte verbinden, in denen zwei an eine Hyperbel gelegte Tangenten die Asymptoten schneiden, sind unter sich und mit der Sehne durch die Berührungspuncte parallel.}

\ShortRule
\Head{\HeadMark{1.3-h1573}{Viertes Capitel. Gegenseitiges Entsprechen zwischen Puncten und geraden Linien in Bezug auf einen Kegelschnitt}Viertes Capitel.\NL Gegenseitiges Entsprechen zwischen Puncten und geraden Linien in Bezug auf einen Kegelschnitt.}
\SecKey{1.3-s272}§. 272. Die im vorigen Capitel bemerkten Eigenschaften paralleler Sehnen eines Kegelschnitts können durch Betrachtung einer damit collinear verwandten Figur noch sehr verallgemeinert werden.

Seien \(A\), \(B\), \(C\), \(D\) und \(A'\), \(B'\), \(C'\), \(D'\) zwei Systeme von vier Puncten, deren jedes in einer Ebene enthalten ist, und bei deren jedem keine drei Puncte in einer Geraden liegen. Man setze diese Puncte der Reihe nach einander entsprechend, \(A'\) dem \(A\), \(B'\) dem \(B\), u. s. w.; so kann man nach dem Gesetze der Collineationsverwandtschaft für jeden fünften Punct des einen Systems den entsprechenden fünften des anderen finden (\Go{or-1.2-s219}{§. 219}).

Werde nun durch erstere vier Puncte ein Kegelschnitt beschrieben. Diesem wird eine durch letztere vier Puncte gehende Curve entsprechen, welche gleichfalls ein Kegelschnitt ist (\Go{or-1.2-s220}{§. 220}, \emph{c}), also jedem Puncte des einen Kegelschnitts ein Punct des anderen, so wie auch der Tangente in dem ersteren Puncte die Tangente in dem letzteren.

\NFolio{MB1}{356}In dem durch \(A\), .., \(D\) beschriebenen Kegelschnitte seien \(E\) und \(F\) (\Go{or-fig-MB1_356.63}{Fig. 63}) noch zwei andere Puncte, so genommen, dass sich die drei Sehnen \(AB\), \(CD\), \(EF\) in einem Puncte \(Z\) schneiden; so wird auch, wenn \(E'\), \(F'\) die den \(E\), \(F\) entsprechenden Puncte in dem anderen Kegelschnitte sind, die Sehne \(E'F'\) durch den dem \(Z\) entsprechenden Punct \(Z'\equiv A'B'\cdot C'D'\) gehen. Weil ferner die anfänglichen zwei Systeme von vier Puncten, \(A\), .., \(D\) und \(A'\), .., \(D'\), von einander ganz unabhängig genommen werden können, so wollen wir setzen, \(A'B'\) und \(C'D'\) seien mit einander parallel, also \(Z'\) ein unendlich entfernter Punct, folglich auch \(E'F'\) mit diesen Sehnen parallel. Bezeichnen wir alsdann die Mittelpuncte von \(A'B'\), \(C'D'\), \(E'F'\) resp. mit \(M'\), \(N'\), \(O'\), so liegen diese Puncte, nach \Go{or-1.3-s267}{§. 267}, in einer durch den Mittelpunct des Kegelschnitts gehenden Geraden, welche \(z'\) heisse; und es werden, wenn \(M\), \(N\), \(O\) die entsprechenden Puncte in den Linien \(AB\), \(CD\), \(EF\) der ersten Figur sind, auch diese Puncte in einer Geraden \(z\) liegen. Aber noch mehr: wegen der Gleichheit der Doppelschnittsverhältnisse zwischen sich entsprechenden Puncten in collinear verwandten Figuren (\Go{or-1.2-s221}{§. 221}, 2), muss sein:
\[(A,B,Z,M)=(A',B',Z',M').\]

\Figs{\OneFig{MB1_356.63}{63}}
Da nun \(Z'\) unendlich entfernt ist, so sind \(A'Z'\) und \(B'Z'\) als gleich zu betrachten, und daher \(A'Z'=-Z'B'\); folglich, weil auch \(A'M'=M'B'\) ist,
\[(A',B',Z',M')=-1;\]
also auch
\[(A,B,Z,M)=-1,\]
und eben so
\[(C,D,Z,N)=-1,\quad (E,F,Z,O)=-1;\]
welches uns folgenden Satz giebt:

\NFolio{MB1}{357}1) \emph{Hat man ein System dreier oder mehrerer Sehnen eines Kegelschnitts, welche sich in einem und demselben Puncte \(Z\) schneiden, und bestimmt man in jeder dieser Sehnen einen noch anderen Punct so, dass die Sehne durch ihn und durch den Punct \(Z\) harmonisch getheilt wird, so liegen alle diese anderen Puncte (\(M\), \(N\), \(O\), ..) in einer geraden Linie \(z\).}

Man ziehe an den zweiten Kegelschnitt in \(A'\) und \(B'\) Tangenten, so liegt ihr gegenseitiger Durchschnitt mit dem Mittelpuncte \(M'\) von \(A'B'\) und mit dem Mittelpuncte des Kegelschnitts in einer Geraden (\Go{or-1.3-s268}{§. 268}, \emph{c}), d. i. in der Geraden \(z'\); folglich, wenn wir dieses auf den ersten Kegelschnitt anwenden:

2) \emph{In der Linie \(z\) sind die Durchschnitte je zweier Tangenten begriffen, welche an die Endpuncte derselben Sehne gelegt werden} (an \(A\) und \(B\), an \(C\) und \(D\), etc.).

Man setze
\[AC\cdot BD\equiv V\text{ und }AD\cdot BC\equiv W,\]
so ist nach \Go{or-1.2-s198}{§. 198}, 3
\[(A,B,Z,VW)=(C,D,Z,VW)=-1.\]
Die Gerade \(VW\) ist folglich einerlei mit \(z\); d. h.

3) \emph{Die Linie \(z\) enthält auch die Durchschnitte je zweier Geraden, womit die Endpuncte je zweier Sehnen verbunden werden.}

Weil endlich
\[(A,B,Z,z)=-1,\]
und daher, wenn \(Z\) ausserhalb \(A\) und \(B\) liegt, der Durchschnitt von \(z\) mit \(AB\) zwischen \(A\) und \(B\) fallen muss, also auch dann noch dazwischen fallen muss, wenn \(A\) und \(B\) einander unendlich nahe liegen, d. h. wenn \(ZAB\) zur Tangente wird, so schliessen wir:

4) \emph{Liegt der gemeinschaftliche Durchschnitt der Sehnen, \(Z\), ausserhalb des Kegelschnitts, und zieht man an letzteren von \(Z\) aus zwei Tangenten, so fallen die Berührungspuncte ebenfalls in die Linie \(z\), sind folglich einerlei mit den Puncten, in denen diese Linie die Curve schneidet.}

\SecKey{1.3-s273}§. 273. Nimmt man umgekehrt in der Geraden \(z\) ausserhalb des Kegelschnitts einen beliebigen Punct \(U\) und zieht von demselben zwei Tangenten \(UG\) und \(UH\) an ersteren, wo \(G\) und \(H\) die Berührungspuncte sind, so liegen \(G\) und \(H\) mit \(Z\) in einer Geraden. Denn wäre dieses nicht, so schneide \(ZG\) die Curve noch einmal in \(H_{\prime}\), und es müsste der Durchschnitt der Tangenten an \(G\) und an \(H_{\prime}\) ein Punct von \(z\) sein; folglich, weil die Tangente an \(G\) die \(z\) in \(U\) schneidet, so müsste auch die Tangente an \(H_{\prime}\) durch \(U\) gehen; \NFolio{MB1}{358}folglich müssten von \(U\) drei Tangenten \(UG\), \(UH\), \(UH_{\prime}\) an den Kegelschnitt gezogen werden können, welches nicht möglich ist; also:

\emph{Hat man in einer Ebene einen Kegelschnitt und eine Gerade \(z\), und zieht man von drei oder mehreren Puncten der Geraden, welche ausserhalb der Curve liegen, Tangentenpaare an dieselbe, so werden sich alle die Geraden, welche die Berührungspuncte je eines Paares verbinden, in einem und demselben Puncte \(Z\) schneiden.}

So wie also in Bezug auf einen Kegelschnitt jedem Puncte \(Z\) in dessen Ebene eine Gerade \(z\) entspricht, eben so entspricht auch umgekehrt jeder Geraden \(z\) ein Punct \(Z\), rücksichtlich dessen die Gerade die vorhin erörterten Eigenschaften besitzt.

\SecKey{1.3-s274}§. 274. Sei wie vorhin \(AB\) eine der durch \(Z\) gehenden Sehnen und \(M\) der Durchschnitt dieser Sehne mit \(z\), so ist
\[(A,B,Z,M)=-1.\]
Es folgt hieraus, dass von den zwei Puncten \(Z\) und \(M\) der eine innerhalb, der andere ausserhalb \(AB\) fällt, dass mithin, nachdem \(Z\) ausserhalb oder innerhalb des Kegelschnitts liegt, \(z\) denselben schneidet, oder ihm nicht begegnet. --- Liegt der Punct \(Z\) ausserhalb des Kegelschnitts, und rückt er alsdann bis an die Curve selbst fort, so gehen die zwei durch \(Z\) zu legenden Tangenten und die, die Berührungspuncte verbindende, Gerade \(z\) (\Go{or-1.3-s272}{§. 272}, 4) in eine zusammen, so dass, wenn \(Z\) in den Umfang des Kegelschnitts fällt, \(z\) eine Tangente in diesem Puncte wird. Für ein unendlich entferntes \(Z\) endlich werden die Sehnen einander parallel und \(z\) ein Durchmesser des Kegelschnitts; welches der zum Grunde gelegte Normalfall ist.

\SecKey{1.3-s275}§. 275. Soll für einen gegebenen Punct \(Z\) die entsprechende Gerade \(z\) gefunden werden, so geschieht dies, wenn \(Z\) ausserhalb des Kegelschnitts liegt, am einfachsten dadurch, dass man von \(Z\) an den Kegelschnitt zwei Tangenten \(ZS\), \(ZT\) (\Go{or-fig-MB1_358.64}{Fig. 64}) legt, wo dann die Gerade \(ST\), welche die Berührungspuncte verbindet, die gesuchte \(z\) sein wird.

Allgemein anwendbar ist nach \Go{or-1.3-s272}{§. 272}, 2 folgendes Verfahren, mag der gegebene Punct \(Y\) innerhalb oder ausserhalb des Kegelschnitts liegen. Man ziehe durch \(Y\) zwei die Curve schneidende Gerade \(ST\) und \(UV\), und an die Endpuncte dieser Sehnen Tangenten, welche sich resp. in \(Z\) und \(W\) schneiden; so ist \(ZW\) die verlangte, dem \(Y\) entsprechende \NFolio{MB1}{359}Gerade \(y\). --- Zugleich folgt hieraus, dass, wenn \(Z\) ausserhalb liegt, jedem Puncte \(Y\) der Geraden \(z\) eine durch \(Z\) gehende Gerade \(y\) entspricht.

\Figs{\OneFig{MB1_358.64}{64}}
Liege \(Y\), wie in der Figur, zwischen \(S\) und \(T\), also innerhalb des Kegelschnitts, und sei \(X\) ein beliebiger dritter Punct in der alsdann ausserhalb fallenden Geraden \(ZW\) oder \(y\), so wird nach \Go{or-1.3-s273}{§. 273} die Gerade, gelegt durch die Berührungspuncte der von \(X\) an den Kegelschnitt gezogenen Tangenten, durch \(Y\) gehen. Da nun diese Gerade die dem Puncte \(X\) entsprechende Linie ist (\Go{or-1.3-s272}{§. 272}, 4), so schliessen wir, dass auch bei einem innerhalb liegenden Puncte \(Y\) und der dann ausserhalb fallenden ihm entsprechenden Geraden \(y\), jedem Puncte \(X\) der letzteren eine durch den ersteren gehende Gerade entspricht.

Weil endlich dem Puncte \(S\) des Kegelschnitts selbst die daran gezogene Tangente \(SZ\) (voriger §.), und dem Puncte \(Z\) derselben die durch \(S\) gehende Gerade \(ST\) entspricht, so können wir allgemein folgenden Satz aufstellen.

1) Entspricht dem Puncte \(X\) die Gerade \(x\), so entspricht auch umgekehrt jedem Puncte von \(x\) eine durch \(X\) gehende Gerade.

Wir folgern hieraus leicht weiter:

2) Sind \(X\), \(Y\) zwei Puncte und \(x\), \(y\) die ihnen entsprechenden Geraden, so entspricht dem Durchschnittspuncte von \(x\), \(y\) die durch \(X\) und \(Y\) gezogene Gerade.

Denn einem Puncte in \(x\) entspricht eine Gerade durch \(X\), und einem Puncte in \(y\) eine Gerade durch \(Y\), folglich dem gemeinschaftlichen Puncte von \(x\) und \(y\) die Gerade, welche durch \(X\) und \(Y\) zugleich geht.

Ist \(Z\) ein dritter Punct der Geraden \(XY\), so muss die ihm entsprechende Gerade \(z\) durch den der Geraden \(XY\) entsprechenden Punct \(x\cdot y\) gehen. Und umgekehrt, wird durch den Punct \(x\cdot y\) eine dritte Gerade \(z\) gezogen, so muss \(Z\) in \(XY\) liegen, indem sonst dem gemeinschaftlichen Durchschnitte von \(x\), \(y\), \(z\) drei verschiedene Gerade \(YZ\), \(ZX\), \(XY\) entsprechen würden. Also:

3) Liegen drei oder mehrere Puncte in einer Geraden, so schneiden sich die ihnen entsprechenden Geraden in einem Puncte, und umgekehrt.

Man bemerke dabei noch, dass, wenn die Gerade, in welcher die Puncte \(X\), \(Y\), \(Z\) liegen, unendlich entfernt angenommen wird, die in einem Puncte zusammentreffenden Geraden \(x\), \(y\), \(z\) Durchmesser des Kegelschnitts werden, und dass man somit auf den Satz zurückkommt, dass alle Durchmesser sich in einem Puncte schneiden.

\SecKey{1.3-s276}\NFolio{MB1}{360}§. 276. Wie man bald wahrnimmt, lassen sich die eben erhaltenen Sätze sehr vortheilhaft dazu anwenden, um aus gewissen schon gefundenen Eigenschaften der Kegelschnitte neue, analoge Eigenschaften abzuleiten. So wie nämlich jedem Puncte in der Ebene einer solchen Curve eine Gerade entspricht, und umgekehrt, eben so giebt es für jede zur dritten Classe (\Go{or-1.2-s248}{§. 248}) gehörige Eigenschaft der Kegelschnitte, wonach gewisse Gerade sich in einem Puncte schneiden, oder gewisse Puncte in einer Geraden liegen, eine entsprechende, mit Hülfe jener Sätze zu findende Eigenschaft, wo Puncte mit Geraden und das Liegen in einer Geraden mit dem Zusammentreffen in einem Puncte gegenseitig vertauscht sind.

Um dieses vorläufig durch ein Paar einfache Beispiele zu erläutern, wollen wir zuerst das um einen Kegelschnitt beschriebene und denselben in \(A'\), \(B'\), \(C'\) berührende Dreieck \(ABC\) (\Go{or-fig-MB1_349.60}{Fig. 60}) in Betrachtung ziehen. Hier entsprechen den Puncten \(A'\), \(B'\), \(C'\) die Geraden \(BC\), \(CA\), \(AB\); folglich den Puncten \(A\), \(B\), \(C\) die Geraden \(B'C'\), \(C'A'\), \(A'B'\); folglich den Geraden \(AA'\), \(BB'\), \(CC'\) die Puncte \(BC\cdot B'C'\), \(CA\cdot C'A'\), \(AB\cdot A'B'\). Da nun jene drei Geraden sich in einem Puncte schneiden (\Go{or-1.3-s260}{§. 260}), so müssen diese drei Puncte in einer Geraden liegen; wie dies auch schon aus \Go{or-1.2-s198}{§. 198}, 4 folgt.

Ein anderes Beispiel ist folgendes. Sind \(A\), \(B\), \(C\), \(D\) vier Puncte eines Kegelschnitts, und bezeichnet man der Kürze willen die an \(A\) gelegte Tangente mit \(\mathrm{t}A\), etc., so liegen die Puncte \(\mathrm{t}A\cdot\mathrm{t}B\) und \(\mathrm{t}C\cdot\mathrm{t}D\) mit \(AC\cdot BD\) in einer Geraden (\Go{or-1.3-s272}{§. 272}, 2, 3); folglich auch, wenn man \(B\) und \(D\) gegenseitig vertauscht: \(\mathrm{t}A\cdot\mathrm{t}D\) und \(\mathrm{t}B\cdot\mathrm{t}C\) mit \(AC\cdot BD\) in einer Geraden. Dies giebt mit Hinblick auf \Go{or-fig-MB1_361.65}{Fig. 65}, wo
\[\begin{gathered}\mathrm{t}A\cdot\mathrm{t}B\equiv E,\quad \mathrm{t}B\cdot\mathrm{t}C\equiv F,\quad \mathrm{t}C\cdot\mathrm{t}D\equiv G,\\\mathrm{t}D\cdot\mathrm{t}A\equiv H,\quad AC\cdot BD\equiv N\end{gathered}\]
ist, den bekannten Satz:

\emph{Beschreibt man um\Sic{93} einen Kegelschnitt ein Viereck (\(ABCD\)) und ein anderes (\(EFGH\)) um denselben, dessen Berührungspuncte die Spitzen des ersteren sind, so schneiden sich die vier Diagonalen beider Vierecke in einem Puncte (\(N\)).}

Um nun für diesen Satz den analogen aufzufinden, so entspricht der Geraden \(AC\) der Punct \(\mathrm{t}A\cdot\mathrm{t}C\equiv I\), der Geraden \(BD\) der Punct \(\mathrm{t}B\cdot\mathrm{t}D\equiv K\), den Puncten \(E\) und \(G\) die Geraden \(AB\) und \(CD\), folglich der Geraden \(EG\) der Punct \(AB\cdot CD\equiv L\), und eben so der Geraden \(FH\) der Punct \(AD\cdot BC\equiv M\). Da nun die vier Geraden \(AC\), \(BD\), \(EG\), \(FH\) sich in einem Puncte schneiden, so müssen die vier Puncte \(I\), \(K\), \(L\), \(M\) in einer Geraden liegen; d. h.:

\NFolio{MB1}{361}\emph{Bei zwei auf eben die Weise in und um einen Kegelschnitt beschriebenen Vierecken liegen die vier Durchschnittspuncte der gegenüberstehenden Seiten in gerader Linie.}

\Figs{\OneFig{MB1_361.65}{65}}
Noch kann bei dieser Figur bemerkt werden, dass die Gerade \(ENG\) auch durch den Punct \(M\) geht, indem die vier Puncte \(E\), \(G\), \(N\), \(M\) in der dem Puncte \(L\) entsprechenden Geraden liegen. Auf gleiche Art sind auch \(F\), \(H\), \(N\), \(L\) in einer Geraden, in der dem Puncte \(M\) entsprechenden, enthalten. Nach \Go{or-1.2-s198}{§. 198}, 3 ist nun
\[(A,B,L,NM)=-1;\]
mithin wird von den vier Geraden \(NA\), \(NB\), \(NL\), \(NM\), d. i. von \(AC\), \(BD\), \(FH\), \(EG\) die Gerade \(ABL\), und folglich auch jede andere Gerade (\Go{or-1.2-s189}{§. 189}) harmonisch geschnitten. Da endlich \(EA\), \(EB\), \(ENM\) die Gerade \(IL\) in \(I\), \(K\), \(M\) schneiden, so ist auch
\[(I,K,L,M)=-1;\]
also:

\emph{Von den vier Diagonalen beider Vierecke wird jede andere Gerade harmonisch geschnitten; und eben so bilden auch die vier in einer Geraden liegenden Durchschnittspuncte der gegenüberstehenden Seiten eine harmonische Theilung.}

\ShortRule
\Head{\HeadMark{1.3-h1613}{Eigenschaften in und um einen Kegelschnitt beschriebener Sechsecke}Eigenschaften in und um einen Kegelschnitt beschriebener Sechsecke.}
\SecKey{1.3-s277}§. 277. Der allgemeine Ausdruck eines Kegelschnitts, welcher jede der drei Fundamentalseiten in zwei Puncten schneidet, ist nach \Go{or-1.1-s63}{§. 63}, 1:
\[\alpha(v-a)(v-a')A+\beta(v-b)(v-b')B+\ldots,\] \NFolio{MB1}{362}oder, wenn wir nur Vieleckschnittsverhältnisse entwickeln wollen und uns daher des abgekürzten Calculs bedienen, nach welchem die Coefficienten \(\alpha\), \(\beta\), \(\gamma\) mit den Buchstaben \(A\), \(B\), \(C\) vereinigt werden können:
\[(v-a)(v-a')A+(v-b)(v-b')B+(v-c)(v-c')C.\]

Heissen die Durchschnitte der Curve mit \(BC\), \(CA\), \(AB\), resp. \(M\), \(P\); \(N\), \(Q\); \(O\), \(R\) (\Go{or-fig-MB1_362.66}{Fig. 66}), so hat man:
\[M=(a-b)(a-b')B+(a-c)(a-c')C,\]
für \(v=a\);
\[N=(b-c)(b-c')C+(b-a)(b-a')A,\]
für \(v=b\);
\[O=(c-a)(c-a')A+(c-b)(c-b')B,\]
für \(v=c\);
\[P=(a'-b)(a'-b')B+(a'-c)(a'-c')C,\]
für \(v=a'\);
\[Q=(b'-c)(b'-c')C+(b'-a)(b'-a')A,\]
für \(v=b'\):
\[R=(c'-a)(c'-a')A+(c'-b)(c'-b')B,\]
für \(v=c'\).

Hieraus fliessen die Dreieckschnittsverhältnisse:
\[\begin{gathered}\frac{BM}{MC}\cdot\frac{CN}{NA}\cdot\frac{AO}{OB}=-\frac{a-c'}{a-b'}\cdot\frac{b-a'}{b-c'}\cdot\frac{c-b'}{c-a'},\\\frac{BP}{PC}\cdot\frac{CQ}{QA}\cdot\frac{AR}{RB}=-\frac{a'-c}{a'-b}\cdot\frac{b'-a}{b'-c}\cdot\frac{c'-b}{c'-a};\end{gathered}\]
folglich ist
\[\frac{BM.BP}{MC.PC}\cdot\frac{CN.CQ}{NA.QA}\cdot\frac{AO.AR}{OB.RB}=1,\tag*{I)}\]
d. h.

\emph{Hat man ein Dreieck \(ABC\) und einen, jede Seite desselben oder ihre Verlängerung schneidenden, Kegelschnitt, so ist das Product aus den sechs Verhältnissen, nach welchen die Seiten des Dreiecks \(BC\), \(CA\), \(AB\), jede zweimal, von dem Kegelschnitte getheilt werden, der Einheit gleich.}

\SecKey{1.3-s278}§. 278. Wird umgekehrt aus sechs Puncten \(M\), \(\ldots\), \(R\) in einer Ebene ein Dreieck \(ABC\) construirt, indem man
\[NQ\cdot OR\equiv A,\quad OR\cdot MP=B\Sic{94},\quad MP\cdot NQ\equiv C\]
setzt, und findet alsdann zwischen den Segmenten der Dreiecksseiten \NFolio{MB1}{363}die Gleichung I) statt, so liegen die sechs Puncte in einem Kegelschnitte. --- Denn durch fünf Puncte ist ein Kegelschnitt vollkommen bestimmt. Träfe nun der durch \(M\), \(N\), \(O\), \(P\), \(Q\) bestimmte Kegelschnitt die Gerade \(AB\) nächst \(O\) nicht noch in \(R\), sondern in einem anderen Puncte \(R'\), so müsste die vorige Gleichung I) noch bestehen, wenn man darin \(R'\) für \(R\) substituirte; es müsste folglich sich verhalten
\[AR:RB=AR':R'B,\]
welches nicht möglich ist.

\Figs{\OneFig{MB1_362.66}{66}}
Nun haben wir in \Go{or-1.2-s243}{§. 243}, 2 gesehen, dass dieselbe Gleichung I) auch bei zwei Dreiecken \(ABC\) und \(A'B'C'\) (Fig. 52) statt hatte, bei denen die Geraden durch die gleichnamigen Spitzen sich in einem Puncte schnitten, folglich die Durchschnitte der gleichnamigen Seiten in einer Geraden lagen, und wo \(M\), \(N\), \(\ldots\), \(R\), eben so wie hier in den Seiten des Dreiecks \(ABC\) vertheilt, die Durchschnitte der ungleichnamigen Seiten waren. Dies giebt uns, in Verbindung mit dem eben umgekehrten Satze des vorigen §., folgendes Theorem:

\emph{Wenn zwei Dreiecke in einer Ebene, \(ABC\) und \(A'B'C'\), eine solche Lage gegen einander haben, dass die drei Geraden durch die gleichnamigen Spitzen, \(AA'\), \(BB'\), \(CC'\), in einem Puncte sich schneiden, so liegen die drei Durchschnitte der gleichnamigen Seiten, \(BC\cdot B'C'\), \(CA\cdot C'A'\), \(AB\cdot A'B'\) in einer Geraden, und die sechs Durchschnitte der ungleichnamigen Seiten, \(BC\cdot C'A'\), \(BC\cdot A'B'\), \(CA\cdot A'B'\), etc. in einem Kegelschnitte.}

\SecKey{1.3-s279}§. 279. Der aus \Go{or-1.2-s243}{§. 243} angezogene Satz kann auf doppelte Weise umgekehrt werden.

\emph{a}) Liegen die Puncte \(BC\cdot B'C'\), \(CA\cdot C'A'\), \(AB\cdot A'B'\) in einer Geraden, so schneiden sich umgekehrt die Geraden \(AA'\), \(BB'\), \(CC'\) in einem Puncte, und es besteht folglich zwischen den Segmenten der Seiten des Dreiecks \(ABC\) die Gleichung I). --- Denn ginge \(CC'\) nicht durch den Punct \(AA'\cdot BB'\), so schneide die durch \(C\) und diesen Punct geführte Gerade die \(B'C'\) in \(C''\), und es müssten zufolge des directen Satzes, und weil \(B'C''\) in \(B'C'\) fällt, die Puncte \(BC\cdot B'C'\), \(CA\cdot C''A'\), \(AB\cdot A'B'\) in einer Geraden liegen; in der Geraden durch \(BC\cdot B'C'\) und \(AB\cdot A'B'\) müsste folglich nächst \(CA\cdot C'A'\) noch \(CA\cdot C''A'\) enthalten sein; folglich müssten sich die drei Linien \(CA\), \(C'A'\), \(C''A'\) in einem und demselben Puncte dieser Geraden schneiden, welches nicht sein kann, da die letzteren zwei sich schon in \(A'\) begegnen.

\emph{b}) Besteht zwischen den Segmenten der Seiten des Dreiecks \(ABC\) die Gleichung I), so werden die Durchschnitte der gleichnamigen \NFolio{MB1}{364}Seiten beider Dreiecke in einer Geraden liegen, und folglich nach \emph{a}) die Geraden durch die gleichnamigen Spitzen sich in einem Puncte schneiden. --- Denn läge in der Geraden durch die Puncte \(BC\cdot B'C'\) und \(AB\cdot A'B'\) nicht auch der Punct \(CA\cdot C'A'\), so werde diese Gerade von \(CA\) in \(X\), und \(AB\) von \(MX\) in \(R'\) geschnitten. Alsdann müsste nach \emph{a}) die Gleichung I) noch bestehen, wenn darin \(R'\) für \(R\) substituirt würde, welches aber, wie schon in \Go{or-1.3-s278}{§. 278} gezeigt worden, nicht möglich ist.

Aus dieser doppelten Umkehrung des Satzes in \Go{or-1.2-s243}{§. 243} und der Umkehrung des Satzes in \Go{or-1.3-s277}{§. 277} fliesst nun leicht, dass von den vier Bedingungen:

1) die drei Geraden durch die gleichnamigen Spitzen schneiden sich in einem Puncte;

2) die drei Puncte, in denen sich die gleichnamigen Seiten schneiden, liegen in einer Geraden;

3) die sechs Durchschnitte der ungleichnamigen Seiten liegen in einem Kegelschnitte;

4) die Gleichung I);

\noindent eine jede zur Voraussetzung gemacht, und die jedesmal drei übrigen zu Folgen genommen werden können. Dies giebt, mit Uebergehung der vierten Bedingung, drei verschiedene Sätze, von denen der eine schon in \Go{or-1.3-s278}{§. 278} aufgestellt worden. Die beiden anderen, wo 3) als Folge von 2) und umgekehrt genommen wird, sollen den Inhalt des nächsten §. ausmachen.

\SecKey{1.3-s280}§. 280. 1) \emph{Wenn von zwei Dreiecken \(ABC\) und \(A'B'C'\) in einer Ebene die drei Durchschnitte der gleichnamigen Seiten in einer Geraden liegen, so kann durch die sechs Durchschnitte der ungleichnamigen Seiten ein Kegelschnitt beschrieben werden.} Oder:

\emph{Wenn bei einem Sechsecke (\(MPNQOR\)) die drei Durchschnitte der drei Paare gegenüberstehender Seiten (\(MP\cdot QO\), \(PN\cdot OR\), \(NQ\cdot RM\)), in einer Geraden liegen, so sind die Spitzen des Sechsecks in einem Kegelschnitte enthalten.}

Mittelst dieses Satzes lässt sich sehr leicht die Aufgabe lösen: \emph{Zu fünf gegebenen Puncten einer Ebene, \(M\), \(P\), \(N\), \(Q\), \(O\), noch andere Puncte der Ebene zu finden, welche in dem durch die gegebenen fünf zu beschreibenden Kegelschnitte liegen.} --- Man ziehe durch \(O\) eine beliebige Gerade \(OB\), suche
\[OB\cdot NP\equiv X,\quad MP\cdot OQ\equiv Y,\quad XY\cdot QN\equiv Z,\]
und es ist \(ZM\cdot OB\equiv R\) ein sechster Punct des Kegelschnitts.

\NFolio{MB1}{365}2) \emph{Bei einem in einen Kegelschnitt beschriebenen Sechsecke liegen die drei Puncte, in denen sich je zwei gegenüberstehende Seiten desselben schneiden, in einer geraden Linie.}

Der Entdecker dieses sehr merkwürdigen Satzes ist \Sp{Robert Simson}. Siehe dessen \emph{Sect. con.} V, 47.

\SecKey{1.3-s281}§. 281. \Sp{Zusätze}. \emph{a}) Aus dem letzteren Satze können auch die im Vorigen entwickelten Eigenschaften eines in einen Kegelschnitt beschriebenen Vierecks sehr leicht abgeleitet werden. Lässt man nämlich die zwei Endpuncte einer Seite \(RM\) des einbeschriebenen Sechsecks, in dem Kegelschnitte bis zum Zusammenfallen sich einander nähern, so wird die Seite selbst gleich Null, ihre Verlängerung aber zu einer Tangente des Kegelschnitts. Setzt man nun, dass eben so \(Q\) mit \(N\) zusammenfalle, so verwandelt sich das Sechseck in das einbeschriebene Viereck \(MPNO\), und die drei Puncte, welche in einer Geraden liegen sollen, werden mit Anwendung der in \Go{or-1.3-s276}{§. 276} gebrauchten Bezeichnung für die Tangenten: \(MP\cdot NO\), \(PN\cdot OM\), \(\mathrm{t}N\cdot\mathrm{t}M\); übereinstimmend mit \Go{or-fig-MB1_356.63}{Fig. 63} und \Go{or-fig-MB1_361.65}{65}, wenn man die dortigen \(A\), \(B\), \(C\), \(D\) mit \(M\), \(N\), \(O\), \(P\) vertauscht.

\Figs{\OneFig{MB1_365.67}{67}}
\emph{b}) Die hierbei verschwindend angenommenen Seiten des Sechsecks sind zwei einander gegenüberstehende. Lässt man aber zwei solche Seiten in Null übergehen, die nur eine zwischen sich haben, z. B. \(QO\) und \(RM\), so erhält man das Viereck \(MPNO\) mit den drei in einer Geraden liegenden Puncten: \(MP\cdot\mathrm{t}O\), \(PN\cdot OM\), \(NO\cdot\mathrm{t}M\). Siehe \Go{or-fig-MB1_365.67}{Fig. 67}. Dies lässt sich folgendergestalt durch Worte ausdrücken:

\emph{Der Schneidepunct der Diagonalen eines in einen Kegelschnitt beschriebenen Vierecks \(MNOP\) liegt in gerader Linie mit den zwei Puncten, in welchen die Tangenten an die Endpuncte einer Diagonale \(MO\) zwei gegenüberstehende Seiten \(MP\), \(NO\) schneiden.}

\emph{c}) Wendet man diese Construction auf beide Paare gegenüberstehender Seiten und auf beide Diagonalen an, so erhält man den achteckigen Stern in \Go{or-fig-MB1_366.68}{Fig. 68}, welcher sich folgendergestalt beschreiben lässt.

\emph{\(ABCD\) ist ein Viereck in einem Kegelschnitte, \(EFGH\) ein anderes um denselben, dessen Berührungspuncte die Spitzen des ersteren sind. Alsdann bilden die Durchschnitte der Seiten des einen mit den} \NFolio{MB1}{366}\emph{Seiten des anderen Vierecks die Spitzen eines Achtecks \(MNOPQRST\), dessen Seiten \(MN\), \(NO\), \(OP\), \(\ldots\) abwechselnd in die Seiten des einen und des anderen Vierecks fallen, und welches nachstehende Eigenschaften besitzt:}

1) \emph{Die vier Diagonalen beider Vierecke, \(AC\), \(BD\), \(EG\), \(FH\), schneiden sich in einem Puncte} (\Go{or-1.3-s276}{§. 276}).

2) \emph{In demselben Puncte treffen auch die vier Diagonalen durch die gegenüberstehenden Spitzen des Achtecks, \(MQ\), \(NR\), \(OS\), \(PT\), zusammen.} (Vorhergehender Satz.)

3) \emph{Durch alle acht Spitzen des Achtecks lässt sich ein Kegelschnitt beschreiben.}

Dieses letztere kann so bewiesen werden. --- Von dem Sechsecke \(MNOPQR\) schneiden sich die gegenüberstehenden Seiten \(MN\) und \(PQ\) in \(D\), \(NO\) und \(QR\) in \(C\). Auch liegen nach dem vorigen Abschnitte dieses §. die drei Puncte
\[AB\cdot CD,\quad \mathrm{t}A\cdot BC,\quad \mathrm{t}B\cdot AD,\]
d. i.
\[OP\cdot CD,\quad R,\quad M,\]
und folglich \(OP\cdot RM\), \(D\), \(C\), d. i. der Durchschnitt des dritten Paares gegenüberstehender Seiten mit den Durchschnitten des ersten und zweiten Paares in einer Geraden. Es sind folglich die sechs auf einander folgenden Spitzen des Achtecks, \(M\), \(N\), \(\ldots\), \(R\), in einem Kegelschnitte enthalten. Eben so werden auch die sechs auf einander folgenden Spitzen \(N\), \(O\), \(P\), \(Q\), \(R\), \(S\) in einem Kegelschnitte liegen. Da nun diese letzteren sechs Puncte mit den sechs ersteren die fünf Puncte \(N\), \(O\), \(P\), \(Q\), \(R\) gemein haben, durch fünf Puncte aber nur Ein Kegelschnitt bestimmt wird, so müssen alle sieben Puncte \(M\), \(N\), \(\ldots\), \(S\) in einem Kegelschnitte liegen, und aus gleichem Grunde auch die sieben Puncte \(N\), \(O\), \(\ldots\), \(T\), und zwar in demselben wie die vorigen; mithin liegen alle acht Puncte \(M\), \(N\), \(\ldots\), \(T\) in einem und demselben Kegelschnitte.

\Figs{\OneFig{MB1_366.68}{68}}
\SecKey{1.3-s282}§. 282. Wir wollen jetzt von dem Satze, dass die drei Durchschnitte der gegenüberliegenden Seiten eines in einen Kegelschnitt beschriebenen Sechsecks in gerader Linie liegen, den analogen aufsuchen. --- Sei \(ABCDEF\) (\Go{or-fig-MB1_367.69}{Fig. 69}) ein in einen Kegelschnitt beschriebenes \NFolio{MB1}{367}Sechseck. Man lege an die Spitzen desselben, \(A\), \(B\), \(C\), etc. die Berührenden \(MG\), \(GH\), \(HI\), etc.: so entsprechen sich \(AB\) und \(\mathrm{t}A\cdot\mathrm{t}B\equiv G\), \(BC\) und \(\mathrm{t}B\cdot\mathrm{t}C\equiv H\), \(CD\) und \(I\), etc.; folglich \(AB\cdot DE\) und \(GK\), \(BC\cdot EF\) und \(HL\), \(CD\cdot FA\) und \(IM\). Da nun nach obigem Satze die drei Puncte \(AB\cdot DE\), \(BC\cdot EF\), \(CD\cdot FA\) in einer Geraden liegen, so müssen sich die drei Geraden \(GK\), \(HL\), \(IM\) in einem Puncte schneiden (\Go{or-1.3-s275}{§. 275}, 3); also:

\emph{Beschreibt man um einen Kegelschnitt ein Sechseck, so schneiden sich die drei Diagonalen, welche die gegenüberliegenden Spitzen verbinden, in einem Puncte.}

\Figs{\OneFig{MB1_367.69}{69}}
Dieser ebenfalls sehr merkwürdige, von \Sp{Brianchon} entdeckte Satz gilt auch umgekehrt, so dass, \emph{wenn bei einem Sechsecke \(GHIKLM\) die drei Diagonalen durch die gegenüberliegenden Spitzen, \(GK\), \(HL\), \(IM\), sich in einem Puncte schneiden, in dasselbe ein Kegelschnitt beschrieben werden kann.} Denn berührte der an die fünf Seiten \(GH\), \(HI\), \(IK\), \(KL\), \(LM\) beschriebene Kegelschnitt (\Go{or-1.3-s261}{§. 261}) nicht auch die sechste \(MG\), so würde eine von \(G\) an denselben gelegte Tangente die Seite \(LM\) in einem von \(M\) verschiedenen Puncte \(M'\) schneiden. Mithin müsste, nach dem directen Satze, nächst \(IM\) auch \(IM'\) durch den Schneidepunct von \(GK\) und \(HL\) gehen, welches nicht möglich ist.

Hieraus fliesst zugleich eine leichte Methode, um, \emph{wenn fünf Gerade \(GH\), \(HI\), \(IK\), \(KL\), \(LM\) gegeben sind, für den durch sie als Tangenten bestimmten Kegelschnitt so viel, als man will, noch andere Tangenten zu finden.} --- Man nehme in \(LM\) einen beliebigen Punct \(M\), und suche, weil \(H\), \(I\), \(K\), \(L\), als die Durchschnitte der ersten und zweiten, \(\ldots\), vierten und fünften Tangente, gegeben sind, die Puncte
\[HL\cdot IM\equiv X,\quad KX\cdot GH\equiv G,\]
so ist \(MG\) die verlangte sechste Tangente.

\SecKey{1.3-s283}§. 283. Noch ein Paar andere Sätze mögen ihrer Eleganz wegen hier eine Stelle finden.

Seien \(ABC\), \(DEF\) (\Go{or-fig-MB1_367.70}{Fig. 70}) zwei um einen Kegelschnitt beschriebene Dreiecke. Man setze
\[AB\cdot DF\equiv G,\quad AC\cdot DE\equiv H,\]
so ist \(BGFEHC\) ein um den Kegelschnitt beschriebenes Sechseck. \NFolio{MB1}{368}Mithin schneiden sich sich\Sic{95} die drei Geraden \(BE\), \(GH\), \(FC\) in einem Puncte, oder wenn wir \(BE\cdot FC\equiv I\) setzen: die drei Puncte \(G\), \(H\), \(I\) liegen in einer Geraden. Es sind aber diese drei Puncte dieselben, in denen sich die gegenüberstehenden Seiten des Sechsecks \(ABEDFC\) schneiden. Mithin kann durch die Spitzen dieses Sechsecks (\Go{or-1.3-s280}{§. 280}), d. i. durch die Spitzen der beiden Dreiecke \(ABC\) und \(DEF\) ein Kegelschnitt beschrieben werden; also:

\Figs{\OneFig{MB1_367.70}{70}}
\emph{Die sechs Spitzen zweier um einen Kegelschnitt beschriebenen Dreiecke liegen wiederum in einem Kegelschnitte.}

Um für diesen Satz noch den entsprechenden zu entwickeln, so heissen die Berührungspuncte in den Seiten der beiden Dreiecke \(ABC\), \(DEF\) (\Go{or-fig-MB1_368.71}{Fig. 71}) nach den, den Seiten gegenüberstehenden, Spitzen: \(A'\), \(B'\), \(C'\), \(D'\), \(E'\), \(F'\). Alsdann entsprechen sich \(A\) und \(B'C'\), \(F\) und \(D'E'\), folglich \(AF\) und \(B'C'\cdot D'E'\equiv M\); auf gleiche Weise \(CD\) und \(A'B'\cdot E'F'\equiv P\), folglich \(AF\cdot CD\) und \(MP\); eben so \(BF\cdot CE\) und \(NQ\); \(BD\cdot AE\) und \(OR\). Da nun die drei Puncte \(AF\cdot CD\), \(BF\cdot CE\), \(BD\cdot AE\) in einer Geraden liegen, weil, wie vorhin erwiesen, die sechs Puncte \(A\), \(B\), \(\ldots\), \(F\) in einem Kegelschnitte begriffen sind, so müssen sich die drei Geraden \(MP\), \(NQ\), \(OR\) in einem Puncte schneiden. Mithin kann in das Sechseck \(MNOPQR\), d. h. in die beiden Dreiecke \(A'B'C'\) und \(D'E'F'\), deren Spitzen in einem Kegelschnitte liegen, wiederum ein Kegelschnitt beschrieben werden.

\Figs{\OneFig{MB1_368.71}{71}}
\emph{Die sechs Seiten zweier in einen Kegelschnitt beschriebenen Dreiecke sind die Tangenten eines zweiten Kegelschnitts.}

Hier ist also der dem vorigen entsprechende Satz zugleich der umgekehrte desselben.

\SecKey{1.3-s284}§. 284. Seien \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) sechs Puncte in der Ebene eines Kegelschnitts, \(a\), \(b\), \(c\), \(d\), \(e\), \(f\) die diesen Puncten in Bezug auf den Kegelschuitt\Sic{96} entsprechenden Geraden: so entsprechen sich auch \(AB\) und \(a\cdot b\), \(BC\) und \(b\cdot c\), etc.; folglich auch
\[AB\cdot DE\equiv I\text{ und }a\cdot b^{-}d\cdot e\equiv i,\]
d. i. der Punct \(I\) und die durch die Puncte \(a\cdot b\) und \(d\cdot e\) geführte Gerade \(i\), und eben so
\[\begin{aligned}BC\cdot EF&\equiv K\text{ und }b\cdot c^{-}e\cdot f\equiv k,\\ CD\cdot FA&\equiv L\text{ und }c\cdot d^{-}f\cdot a\equiv l.\end{aligned}\] \NFolio{MB1}{369}Liegen folglich die Puncte \(I\), \(K\), \(L\) in einer Geraden, so schneiden sich die Geraden \(i\), \(k\), \(l\) in einem Puncte (\Go{or-1.3-s275}{§. 275}, 3); d. h. nach \Go{or-1.3-s280}{§. 280} und \Go{or-1.3-s282}{§. 282}:

\emph{Liegen sechs Puncte \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) in einem Kegelschnitte, so giebt es einen zweiten Kegelschnitt, der von den sechs ihnen entsprechenden Geraden berührt wird.}

Es versteht sich übrigens von selbst, dass jeder dieser beiden Kegelschnitte von dem zuerst gedachten verschieden ist, rücksichtlich dessen die Puncte und Geraden sich gegenseitig entsprechend heissen. Auch sieht man leicht, dass dieser Satz nicht allein umgekehrt werden, sondern auch nach einer, der in \Go{or-1.3-s281}{§. 281}, \emph{c} angewendeten, ähnlichen Schlussart auf jede grössere Anzahl von Puncten und Geraden ausgedehnt werden kann, so dass allgemein, wenn sechs oder mehrere Puncte in einem Kegelschnitte liegen, die ihnen entsprechenden Geraden einen zweiten Kegelschnitt berühren, und umgekehrt. Es ist dieser Satz als ein Nachtrag zu den Sätzen 1), 2), 3) in \Go{or-1.3-s275}{§. 275} anzusehen. Nimmt man an, dass jeder der sechs oder mehreren Puncte ausserhalb des ursprünglichen Kegelschnitts liegt, so kann der Satz (vgl. \Go{or-1.3-s275}{§. 275} zu Anfang) allgemein verständlich so ausgesprochen werden:

Hat man einen Kegelschnitt und ausserhalb desselben sechs oder mehrere Puncte, welche in einem zweiten Kegelschnitte liegen, zieht man hierauf von jedem dieser Puncte an den ersten Kegelschnitt zwei Tangenten und verbindet die zwei Berührungspuncte jedes Tangentenpaares durch eine Gerade, so giebt es einen dritten Kegelschnitt, der von allen diesen letzteren Geraden berührt wird. Oder:

\emph{Bewegen sich zwei Tangenten eines Kegelschnitts so, dass ihr Durchschnittspunct in einem zweiten Kegelschnitte fortgeht, so bewegt sich die, die zwei Berührungspuncte verbindende, Gerade als Tangente eines dritten Kegelschnitts.}

Umgekehrt: Legt man an einen Kegelschnitt sechs oder mehrere Tangenten, zieht sodann an einen zweiten Kegelschnitt, der von diesen Tangenten geschnitten wird, durch die Schneidepuncte neue Tangenten, so liegen die Durchschnitte, je zweier dieser letzteren Tangenten, welche durch eine und dieselbe der ersteren bestimmt werden, ebenfalls in einem Kegelschnitte. Oder:

\emph{Bewegen sich zwei Tangenten eines Kegelschnitts so, dass die Gerade durch die zwei Berührungspuncte als Tangente eines zweiten Kegelschnitts fortgeht, so beschreibt der Durchschnitt jener zwei Tangenten einen dritten Kegelschnitt.}

Endlich ist noch zu bemerken, dass, so wie die den Puncten \NFolio{MB1}{370}eines Kegelschnitts entsprechenden Geraden einen zweiten Kegelschnitt berühren, auch die den Puncten des zweiten entsprechenden Geraden Tangenten des ersten sind. Denn seien \(A\) und \(B\) zwei Puncte des ersten, \(A'\) und \(B'\) zwei Puncte des zweiten, so genommen, dass \(\mathrm{t}A'\) dem \(A\) und \(\mathrm{t}B'\) dem \(B\) entspricht. Es entsprechen sich daher auch \(AB\) und \(\mathrm{t}A'\cdot\mathrm{t}B'\). Sind nun \(A\) und \(B\) einander unendlich nahe Puncte, so sind es auch \(A'\) und \(B'\); alsdann aber wird \(AB\) verlängert zur Tangente, und der Punct \(\mathrm{t}A'\cdot\mathrm{t}B'\) fällt mit \(A'\) oder \(B'\) selbst zusammen. Wenn daher von zwei solchen Kegelschnitten dem Puncte \(A\) des einen die an den andern durch den Punct \(A'\) desselben gelegte Tangente entspricht, so entspricht auch umgekehrt dem Puncte \(A'\) des anderen die an den ersten durch \(A\) gelegte Tangente.

Um sich dieses noch anschaulicher zu machen, betrachte man \Go{or-fig-MB1_370.72}{Fig. 72}, wo durch den Kreis der Kegelschnitt vorgestellt ist, rücksichtlich dessen die Puncte und Geraden der Ebene sich gegenseitig entsprechen sollen, und wo die bei \(A\) und \(A'\) gezeichneten Bögen zwei Kegelschnitte andeuten, die in der eben gedachten Beziehung zu einander stehen. Von dem Puncte \(A\) des einen sind an den Kreis zwei Tangenten gelegt. Die, die Berührungspuncte derselben verbindende und daher dem \(A\) entsprechende, Gerade \(QS\) berührt den anderen Kegelschnitt in \(A'\). Die von \(A'\) an den Kreis gelegten Tangenten haben in \(R\) und \(T\) ihre Berührungspuncte, und die daher dem \(A'\) entsprechende Gerade \(RT\) muss umgekehrt eine Tangente des ersteren Kegelschnitts in \(A\) sein. --- Dies giebt uns schliesslich noch den Satz:

\Figs{\OneFig{MB1_370.72}{72}}
\emph{Wenn von einem um einen Kegelschnitt beschriebenen Vierecke \(MNOP\) der Durchschnittspunct \(A\) des einen Paares gegenüberstehender Seiten \(MN\), \(OP\) in einem Kegelschnitte liegt, und die Gerade \(TR\) durch die in dem anderen Seitenpaare \(MP\), \(NO\) gelegenen Berührungspuncte, Tangente dieses zweiten Kegelschnitts am gedachten Durchschnittspuncte \(A\) ist, so liegt auch der Durchschnitt \(A'\) des anderen Seitenpaares in einem Kegelschnitte, und die Gerade \(QS\) durch die Berührungspuncte des ersten Seitenpaares ist Tangente dieses dritten Kegelschnitts am letzteren Durchschnitte \(A'\).}

\NFolio{MB1}{371}\Head{\HeadMark{1.3-h1671}{Fünftes Capitel. Allgemeinere Darstellung des gegenseitigen Entsprechens zwischen Puncten und geraden Linien}Fünftes Capitel.\NL Allgemeinere Darstellung des gegenseitigen Entsprechens zwischen Puncten und geraden Linien.}
\SecKey{1.3-s285}§. 285. Im vorigen Capitel wurde gezeigt, wie in Bezug auf einen Kegelschnitt einem jeden Puncte in dessen Ebene eine gerade Linie und umgekehrt entsprach, und wie nach den Gesetzen dieses gegenseitigen Entsprechens aus einer grossen Anzahl von Eigenschaften der Kegelschnitte andere, analoge Eigenschaften derselben abgeleitet werden konnten. Diese Ableitung analoger Sätze ist aber nicht allein auf Eigenschaften der Kegelschnitte anwendbar. Auch bei bloss geradlinigen Figuren kann für jede Eigenschaft der dritten Classe, wonach gewisse Puncte in einer Geraden liegen, oder gewisse Gerade sich in einem Puncte schneiden, eine analoge Eigenschaft aufgestellt werden, wo Puncte mit Geraden gegenseitig vertauscht sind.

\Figs{\OneFig{MB1_371.73}{73}}
Hat man z. B. drei sich in \(F\) (\Go{or-fig-MB1_371.73}{Fig. 73}) schneidende Gerade, und werden diese von zwei anderen Geraden resp. in \(A\), \(B\), \(E\) und \(C\), \(D\), \(G\) geschnitten, so liegt der Durchschnitt \(H\) der beiden letzteren mit den Durchschnitten \(I\) und \(K\) der Diagonalen der beiden Vierecke \(ABDC\) und \(BEGD\) in gerader Linie; und dieses aus dem einfachen Grunde, weil die Linie \(BD\) in \(F\) und in dem Durchschnitte mit \(HI\) sowohl als mit \(HK\) harmonisch getheilt wird.

Diese Figur kann also construirt werden, indem man in einer Geraden drei beliebige Puncte \(A\), \(B\), \(E\) nimmt, und ausserhalb dieser Geraden nach Willkür noch zwei andere Puncte \(C\), \(D\). Die übrigen Puncte sind alsdann:
\NFolio{MB1}{372}\[\begin{gathered}F\equiv AC\cdot BD,\quad G\equiv CD\cdot EF,\\ H\equiv AB\cdot CD,\quad I\equiv AD\cdot BC,\quad K\equiv BG\cdot DE,\end{gathered}\]
von denen die drei letzteren in einer Geraden liegen.

Nimmt man nun auf analoge Weise drei sich in einem Puncte schneidende Gerade \(a\), \(b\), \(e\) und noch irgend zwei andere Gerade \(c\), \(d\), und bestimmt hieraus die Geraden:
\[\begin{gathered}f\equiv ac^{-}bd,\quad g\equiv cd^{-}ef,\\ h\equiv ab^{-}cd,\quad i\equiv ad^{-}bc,\quad k\equiv bg^{-}de,\end{gathered}\]
d. h. die Gerade \(f\), geführt durch die Durchschnitte von \(a\) mit \(c\) und von \(b\) mit \(d\), u. s. w., so müssen sich \(h\), \(i\), \(k\) in einem Puncte schneiden.

Um dieses einzusehen, beschreibe man in der Ebene der letzteren Figur irgend einen Kegelschnitt und suche in Bezug auf denselben die den Geraden \(a\), \(b\), \(\ldots\), \(k\) der Figur entsprechenden Puncte, und man wird somit ein System von Puncten \(A'\), \(B'\), \(\ldots\), \(K'\) erhalten, welches hinsichtlich der Vertheilung der Puncte in gerade Linien von derselben Beschaffenheit ist, wie es das anfängliche war, und wo erwiesenermassen die drei Puncte \(H\), \(I\), \(K\) in einer Geraden lagen. Folglich müssen es auch \(H'\), \(I'\), \(K'\), und daher \(h\), \(i\), \(k\) in einem Puncte zusammenkommen.

Man sieht nun leicht, wie diese Beweisführung auch bei jeder anderen geradlinigen Figur anwendbar ist, und dass man daher folgendes allgemeine Theorem aufstellen kann:

\emph{Aus jedem Satze, nach welchem bei einem Systeme willkürlich genommener Puncte und gerader Linien in einer Ebene durch fortgesetzte Verbindung der Puncte und der Durchschnitte der Linien andere Puncte und Linien gefunden werden, von denen gewisse drei der ersteren in einer Linie liegen, oder gewisse drei der letzteren sich in einem Puncte schneiden, lässt sich ein anderer Satz ableiten, indem man Puncte mit Linien und das Liegen in einer Linie mit dem Zusammentreffen in einem Puncte gegenseitig verwechselt.}

\SecKey{1.3-s286}§. 286. Dieses merkwürdige, aus den Eigenschaften der Kegelschnitte gewonnene, jetzt aber ohne alle Beziehung auf diese Curven hingestellte Resultat muss sich nun, so wie es bloss die gegenseitige Lage von Puncten und Geraden betrifft, auch bloss aus der Theorie der geraden Linie ableiten lassen. --- Wir schlagen hierzu folgenden analytischen Weg ein.

Der Ausdruck für eine gerade Linie, welche die Fundamentallinien in den Puncten \(\gamma B-\beta C\), \(\alpha C-\gamma A\), \(\beta A-\alpha B\) (\Go{or-1.1-s39}{§. 39}, \emph{a}) \NFolio{MB1}{373}schneidet, also der allgemeine Ausdruck einer Geraden in einer Ebene, lässt sich unter der Form darstellen:
\[\frac{1-v}{\alpha}A-\frac{1}{\beta}B+\frac{v}{\gamma}C,\]
die sich für \(v=1\), \(\infty\), \(0\) auf jene drei Puncte reducirt. --- Man habe nun in der Ebene \(ABC\) einen Punct
\[X\equiv\varphi\alpha A+\chi\beta B+\psi\gamma C,\]
und eine durch denselben gelegte Gerade
\[\frac{1-v}{p}\alpha A-\frac{1}{q}\beta B+\frac{v}{r}\gamma C,\tag{\(x\)}\]
wo \(\frac{p}{\alpha}\), \(\frac{q}{\beta}\), \(\frac{r}{\gamma}\) statt der vorigen \(\alpha\), \(\beta\), \(\gamma\) gesetzt sind. Hierzu ist nöthig, dass:
\[\varphi:\chi:\psi=\frac{1-v}{p}:-\frac{1}{q}:\frac{v}{r},\]
folglich
\[p\varphi:q\chi:r\psi=1-v:-1:v,\]
und daher
\[p\varphi+q\chi+r\psi=0.\]

Diese Bedingung, unter welcher \(X\) in \(x\) liegt, ist also nicht von \(A\), \(B\), \(C\) und \(\alpha\), \(\beta\), \(\gamma\), sondern nur von \(p\), \(q\), \(r\) und \(\varphi\), \(\chi\), \(\psi\), und zwar von den drei ersteren Coefficienten eben so, wie von den drei letzteren, abhängig. Dieselbe Bedingungsgleichung wird daher auch stattfinden müssen, wenn in einer zweiten Ebene \(A'B'C'\) die Gerade
\[\frac{1-v}{\varphi}\alpha'A'-\frac{1}{\chi}\beta'B'+\frac{v}{\psi}\gamma'C'\tag{\(x'\)}\]
durch den Punct
\[X'\equiv p\alpha'A'+q\beta'B'+r\gamma'C'\]
gehen soll.

Man setze demnach die Puncte und die Geraden beider Ebenen wechselseitig in eine solche Beziehung, dass jedem Puncte der Ebene \(ABC\)
\[X\equiv\varphi\alpha A+\ldots\]
die Gerade
\[\frac{1-v}{\varphi}\alpha'A'+\ldots\tag{\(x'\)}\]
in der Ebene \(A'B'C'\), und umgekehrt jedem Puncte der letzteren Ebene
\[X'\equiv p\alpha'A'+\ldots\]
die Gerade
\[\frac{1-v}{p}\alpha A+\ldots\tag{\(x\)}\] \NFolio{MB1}{374}in der ersteren entspricht. Alsdann wird immer, wenn man in der einen Ebene willkürlich einen Punct \(X\) nimmt und durch diesen eine beliebige Gerade \(x\) zieht, in der anderen Ebene die dem Puncte \(X\) entsprechende Gerade \(x'\) durch den der Geraden \(x\) entsprechenden Punct \(X'\) gehen. Hieraus ist, eben so wie in \Go{or-1.3-s275}{§. 275}, weiter zu folgern, dass, wenn \(X\), \(Y\) zwei Puncte in der einen und \(x'\), \(y'\) die ihnen entsprechenden Geraden in der anderen Ebene sind, dem Durchschnitte \(x'\cdot y'\) der letzteren die Gerade \(XY\) durch die beiden ersteren entspricht, und dass, wenn drei oder mehrere Puncte \(X\), \(Y\), \(Z\), \(\ldots\) der einen Ebene in einer Geraden liegen, die ihnen entsprechenden Geraden \(x'\), \(y'\), \(z'\), \(\ldots\) in der anderen Ebene sich in einem Puncte schneiden müssen, und umgekehrt.

Mittelst dieser Beziehungen ergiebt sich nun die Richtigkeit des obigen Theorems von selbst. Construirt man nämlich in der einen Ebene die Figur des zu beweisenden analogen Satzes und sucht für die Puncte und die Geraden dieser Figur die entsprechenden Geraden und Puncte in der anderen Ebene, so wird man die Figur des ursprünglichen Satzes erhalten und somit rückwärts aus den schon bewiesenen Eigenschaften dieser letzteren Figur auf die analogen Eigenschaften der ersteren einen Schluss machen können.

\SecKey{1.3-s287}§. 287. Eine unmittelbare Folge des Vorigen ist, dass, wenn in der einen Ebene ein Punct \(X\) in einer Geraden \(x\) fortgeht, die dem \(X\) entsprechende Gerade \(x'\) in der anderen Ebene sich um einen festen Punct, um den der Geraden \(x\) entsprechenden \(X'\), bewegt. Wird aber vom ersteren Puncte \(X\) irgend eine krumme Linie beschrieben, so werden sich je zwei nächstfolgende Lagen der entsprechenden Geraden \(x'\) in einem immer anderen Puncte \(X'\) schneiden, welcher umgekehrt dem Curvenelemente, oder vielmehr der Verlängerung \(x\) desselben, entspricht, das während dessen der Punct \(X\) beschrieben hat; oder mit anderen Worten: die Gerade \(x'\) bewegt sich als Tangente einer zweiten Curve, und ihr Berührungspunct \(X'\) mit derselben entspricht der an die erste Curve in \(X\) gelegten Tangente \(x\). Jeder Curve in der einen Ebene gehört also eine Curve in der anderen, und jedem Puncte in der ersteren Curve ein Punct in der letzteren zu, dergestalt, dass immer der eine Punct der an den zugehörigen anderen Punct gelegten Tangente entspricht. Vergl. \Go{or-1.3-s284}{§. 284}.

Um die Relation zwischen den Ausdrücken zweier sich auf solche Weise zugehörigen Curven zu finden, so seien (mit Weglassung von \(\alpha\), \(\beta\), \(\ldots\), \(\gamma'\))
\NFolio{MB1}{375}\[pA+qB+rC,\tag*{I)}\]
\[p_{\prime}A+q_{\prime}B+r_{\prime}C\tag*{I*)}\]
zwei nächstfolgende Puncte der einen Curve, und daher
\[\frac{1-v}{p}A'-\frac{1}{q}B'+\frac{v}{r}C',\tag*{II)}\]
\[\frac{1-w}{p_{\prime}}A'-\frac{1}{q_{\prime}}B'+\frac{w}{r_{\prime}}C'\tag*{II*)}\]
die diesen Puncten entsprechenden, zwei nächstfolgenden Tangenten der anderen Curve. Der gegenseitige Durchschnitt dieser Tangenten, also der dem Puncte I) in der ersten Curve zugehörige Punct in der zweiten, sei
\[sA'+tB'+uC';\tag*{III)}\]
so hat man, weil III) sowohl in II) als in II*) liegen soll, die Gleichungen (voriger §.):
\[ps+qt+ru=0,\quad p_{\prime}s+q_{\prime}t+r_{\prime}u=0,\]
und daher
\[s:t:u=qr_{\prime}-q_{\prime}r:rp_{\prime}-r_{\prime}p:pq_{\prime}-p_{\prime}q.\]

Denkt man sich nun \(p\), \(q\), \(r\) als Functionen einer Veränderlichen \(x\), so ist:
\[p_{\prime}=p+\frac{dp}{dx}dx,\quad q_{\prime}=q+\frac{dq}{dx}dx,\quad r_{\prime}=r+\frac{dr}{dx}dx,\]
folglich
\[s:t:u=q\frac{dr}{dx}-r\frac{dq}{dx}:\text{ etc.}\]
und es wird hierdurch
\[\left(q\frac{dq}{dx}\Sic{97}-r\frac{dq}{dx}\right)A'+\left(r\frac{dp}{dx}-p\frac{dr}{dx}\right)B'+\left(p\frac{dq}{dx}-q\frac{dp}{dx}\right)C',\tag*{III)}\]
welches daher zugleich den Ausdruck für die der Curve I) zugehörige Curve vorstellt.

Ist die Linie I) von der zweiten Ordnung, so hat man (\Go{or-1.1-s59}{§. 59})
\[p=a+a'x+a''x^{2},\quad q=b+b'x+b''x^{2},\quad r=c+c'x+c''x^{2},\]
folglich
\[\frac{dp}{dx}=a'+2a''x,\quad \frac{dq}{dx}=b'+2b''x,\quad \frac{dr}{dx}=c'+2c''x,\]
wodurch, wie man leicht sieht, die Coefficienten in III) ebenfalls von quadratischer Form werden. Die einem Kegelschnitte zugehörige Curve ist daher gleichfalls ein Kegelschnitt; d. h. liegen sechs oder mehrere Puncte in einem Kegelschnitte, so sind die ihnen entsprechenden \NFolio{MB1}{376}Geraden Tangenten eines zweiten Kegelschnitts, und umgekehrt. Vergl. \Go{or-1.3-s284}{§. 284}.

\Sp{Anmerkung}. Da die Curven I) und III) sich gegenseitig zugehören, so müssen eben so, wie aus den Coefficienten in I) die Coefficienten in III) entstehen, aus den letzteren wieder die ersteren zum Vorschein kommen; d. h., wenn man
\[\EqKey{or-eq-1689-1}\begin{aligned}q\,dr-r\,dq&=s\,dx\\ r\,dp-p\,dr&=t\,dx\\ p\,dq-q\,dp&=u\,dx\end{aligned}\tag*{1)}\]
setzt, so müssen sich verhalten:
\[t\,du-u\,dt:u\,ds-s\,du:s\,dt-t\,ds=p:q:r.\]

Um dieses durch Rechnung zu zeigen, addire man die drei Gleichungen \Go{or-eq-1689-1}{1)}, nachdem man sie vorher resp. mit \(dp\), \(dq\), \(dr\) multiplicirt hat, und es kommt:
\[\EqKey{or-eq-1690-2}s\,dp+t\,dq+u\,dr=0.\tag*{2)}\]
Multiplicirt man ferner die Gleichungen \Go{or-eq-1689-1}{1)} resp. mit \(p\), \(q\), \(r\) und addirt sie hierauf, so erhält man:
\[\EqKey{or-eq-1690-3}ps+qt+ru=0,\tag*{3)}\]
und wenn man vom Differential dieser Gleichung die Gleichung \Go{or-eq-1690-2}{2)} abzieht:
\[p\,ds+q\,dt+r\,du=0.\tag*{4)}\]
Hieraus aber folgt in Verbindung mit \Go{or-eq-1690-3}{3)} die zu erweisende Proportion.

\SecKey{1.3-s288}§. 288. Wenn die Puncte und Geraden zweier Ebenen nach dem Gesetze, dass dreien Puncten in einer Geraden drei sich in einem Puncte schneidende Gerade entsprechen, auf einander bezogen werden sollen, so fragt es sich zunächst: wie viel Puncte in der einen und ihnen entsprechen sollende Gerade in der anderen Ebene anfangs nach Willkür genommen werden können. Die Antwort hierauf ergiebt sich schon aus dem Theorem des \Go{or-1.3-s285}{§. 285}.

Denn nur dann erst, wenn vier Puncte in der einen Ebene eben so viel Geraden in der anderen entsprechend gesetzt worden, ist es möglich, durch fortgesetzte Verbindung mit geraden Linien noch andere Paare sich entsprechender Puncte und Geraden zu finden. Man construire daher aus ersteren vier Puncten ein geometrisches Netz und suche für die Puncte und Linien desselben nach der jetzigen Beziehungsart die entsprechenden Linien und Puncte in der anderen Ebene\Fn{Werden den Puncten \[A,\ B,\ C,\ D\] die Linien \[a,\ b,\ c,\ d\] entsprechend gesetzt, so entsprechen ferner den Linien \[AB,\ AC,\ AD,\ BC,\ BD,\ CD\] die Puncte \[ab,\ ac,\ ad,\ bc,\ bd,\ cd;\] den Puncten \[AB\cdot CD,\ AC\cdot BD,\ AD\cdot BC\] die Linien \[ab^{-}cd,\quad ac^{-}bd,\quad ad^{-}bc;\] den Linien \[(AB\cdot CD)^{-}(AC\cdot BD),\ (AB\cdot CD)^{-}(AD\cdot BC),\] etc., die Puncte \[(ab^{-}cd)\cdot(ac^{-}bd),\quad (ab^{-}cd)\cdot(ad^{-}bc),\] etc., und so fort ohne Ende.}. Da nun, wenn drei Puncte eines \NFolio{MB1}{377}Netzes in einer Geraden liegen, oder drei Gerade desselben sich in einem Puncte schneiden, dieses unabhängig von der gegenseitigen Lage der vier Hauptpuncte und folglich immer geschieht, wie auch die vier Hauptpuncte genommen werden mögen, denn alle Netze sind einander collinear verwandt: so werden auch nach dem Satze in \Go{or-1.3-s285}{§. 285} die solchen drei Puncten (Geraden) entsprechenden Geraden (Puncte) sich in einem Puncte schneiden (in einer Geraden liegen). Da man ferner nach \Go{or-1.2-s205}{§. 205} durch fortgesetzte Verbindung von vier Puncten in einer Ebene zu jedem fünften Puncte der Ebene entweder vollkommen gelangen, oder doch demselben unendlich nahe kommen kann, so wird sich auf diese Weise für jeden Punct oder Gerade der ersten Ebene die entsprechende Gerade oder Punct in der zweiten finden lassen. Dasselbe wird man aber auch in der zweiten Ebene hinsichtlich der ersten vermögen, weil durch vier in einer Ebene beliebig gezogene Gerade nicht mehr, als vier von einander unabhänge\Sic{98} Puncte bestimmt werden, und weil folglich die Figur, welche durch fortgesetzte Verbindung der Durchschnitte dieser Geraden entsteht, von einem aus vier Hauptpuncten abgeleiteten Netze nicht verschieden sein kann. Also:

\emph{Nimmt man in einer Ebene vier Puncte, von denen keine drei in einer Geraden liegen, und setzt diesen vier in einer Ebene enthaltene Gerade entsprechend, von denen keine drei sich in einem Puncte schneiden, so lässt sich für jeden anderen Punct oder Gerade der einen Ebene eine entsprechende Gerade oder Punct in der anderen Ebene angeben, dergestalt, dass, wenn drei Puncte der einen Ebene in einer Geraden liegen, die ihnen entsprechenden drei Geraden sich in einem Puncte schneiden, und umgekehrt.}

\SecKey{1.3-s289}§. 289. \Sp{Zusätze}. \emph{a}) Dasselbe Resultat kann auch leicht aus den Formeln in \Go{or-1.3-s286}{§. 286} abgeleitet werden. Setzt man nämlich
\[\alpha A+\beta B+\gamma C\equiv D,\]
so sind \(A\), \(B\), \(C\), \(D\) vier von einander unabhängige Puncte, und eben so werden auch die ihnen entsprechenden Geraden von einander \NFolio{MB1}{378}ganz unabhängig sein. In der That geht der Ausdruck für \(X\) in den Punct \(A\) über, wenn man \(\chi\) und \(\psi=0\) setzt. Hierdurch verschwindet in dem Ausdrucke der entsprechenden Linie \(x'\) der Coefficient von \(A'\) gegen die Coefficienten von \(B'\) und \(C'\), und der Ausdruck stellt die Linie \(B'C'\) dar. Dem Puncte \(A\) entspricht also die Linie \(B'C'\), welche \(a\) heisse, und eben so den Puncten \(B\), \(C\) die Linien \(C'A'\), \(A'B'\), welche man \(b\), \(c\) nenne. Für \(\varphi=\chi=\psi\) endlich erhält man den Punct
\[\alpha A+\beta B+\gamma C\equiv D\]
und die entsprechende Linie
\[(1-v)\alpha'A'-\beta'B'+\gamma'vC',\]
welche \(d\) heisse. Da man nun die Puncte \(A'\), \(B'\), \(C'\) und die Coefficienten \(\alpha'\), \(\beta'\), \(\gamma'\) nach Belieben bestimmen kann, so bleiben auch die vier Linien \(a\), \(b\), \(c\), \(d\) der Willkür überlassen. Hat man aber diese vier Linien und jene vier Puncte bestimmt, so sind damit auch die Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) festgesetzt, und es kann nun, den Formeln in \Go{or-1.3-s286}{§. 286} zufolge, jedem Puncte und jeder Geraden der einen Ebene nur eine bestimmte Gerade und ein bestimmter Punct in der anderen entsprechen.

\emph{b}) Hat man aus den anfänglichen vier Puncten \(A\), .., \(D\) und den ihnen entsprechend gesetzten Geraden \(a\), .., \(d\) zu irgend vier anderen Puncten \(I\), \(K\), \(L\), \(M\) der einen Ebene die ihnen entsprechenden Geraden \(i\), \(k\), \(l\), \(m\) in der anderen gefunden, so wird man durch fortgesetzte Verbindung der Puncte \(I\), .., \(M\) und der Durchschnitte der Geraden \(i\), .., \(m\) zu keinen anderen Paaren sich entsprechender Puncte und Geraden gelangen, als die sich schon aus \(A\), .., \(D\) und \(a\), .., \(d\) erhalten lassen; oder mit anderen Worten: jede vier Puncte der einen Ebene können als die anfänglichen vier Puncte, und die ihnen entsprechenden Geraden in der anderen Ebene als die anfangs ihnen entsprechend gesetzten Geraden betrachtet werden.

\SecKey{1.3-s290}§. 290. Wenn die Puncte zweier Ebenen nach dem Gesetze der Collineationsverwandtschaft auf einander bezogen werden, so ist jedes Doppelschnittsverhältniss in der einen Ebene dem aus den entsprechenden Puncten der anderen Ebene gebildeten Doppelschnittsverhältnisse gleich (\Go{or-1.2-s221}{§. 221}, 2). Der unverkennbare genaue Zusammenhang zwischen der Collineationsverwandtschaft und der Art und Weise, nach welcher wir gegenwärtig die Puncte und Geraden zweier Ebenen auf einander beziehen, berechtigt uns zu der Erwartung, dass auch bei letzterer Art eine solche Gleichheit der Doppelschnittsverhältnisse anzutreffen sein werde.

\NFolio{MB1}{379}Ein Doppelschnittsverhältniss wird durch vier in einer Geraden liegende Puncte gebildet, denen gegenwärtig vier in einem Puncte sich schneidende Gerade entsprechen. Da nun durch vier solche Gerade jede fünfte Gerade nach einem und demselben Doppelschnittsverhältnisse getheilt wird, so werden wir zu untersuchen haben, ob dieses letztere, durch vier sich in einem Puncte treffende Gerade bestimmte, Doppelschnittsverhältniss mit dem von den erstgedachten vier Puncten gebildeten von gleichem Werthe ist.

Nach \Go{or-1.3-s286}{§. 286} entspricht dem Puncte
\[\varphi\alpha A+\chi\beta B+\psi\gamma C\]
die Gerade
\[\frac{1-v}{\varphi}\alpha'A'-\frac{1}{\chi}\beta'B'+\frac{v}{\psi}\gamma'C',\]
oder, wenn man statt \(v\) eine andere Veränderliche \(x\) einführt, so dass \(v=\psi x\) ist, die Gerade
\[\frac{1-\psi x}{\varphi}\alpha'A'-\frac{1}{\chi}\beta'B'+x\gamma'C'.\]
Setzt man nun \(\psi=0\), so entspricht dem Puncte \(\varphi\alpha A+\chi\beta B\) die Gerade
\[\frac{1}{\varphi}\alpha'A'-\frac{1}{\chi}\beta'B'+x\gamma'C',\]
oder
\[\chi\alpha'A'-\varphi\beta'B'+yC',\]
wo \(y=\varphi\chi\gamma'x\), mithin auch dem Puncte \(\alpha A+\beta B\) die Gerade
\[\alpha'A'-\beta'B'+yC'\]
für \(\varphi=\chi\), und, wie schon in \Go{or-1.3-s289}{§. 289}, \emph{a} bemerkt worden, den Puncten \(A\), \(B\) die Geraden \(B'C'\), \(A\Sic{99}C'\), wenn man resp. \(\chi=0\), \(\varphi=0\) nimmt. Man setze demnach (\Go{or-fig-MB1_379.74}{Fig. 74}):
\[\begin{gathered}\alpha A+\beta B\equiv F,\quad \alpha'A'-\beta'B'\equiv F',\\ \varphi\alpha A+\chi\beta B\equiv G,\quad \chi\alpha'A'-\varphi\beta'B'\equiv G',\end{gathered}\]
so entsprechen den vier in einer Geraden liegenden Puncten \(A\), \(B\), \(F\), \(G\) die vier in einem Puncte zusammenkommenden Geraden \(B'C'\), \(A'C'\), \(F'C'\), \(G'C'\), welche von einer fünften Geraden \(A'B'\) in den Puncten \(B'\), \(A'\), \(F'\), \(G'\) geschnitten werden. Aus den Ausdrücken \NFolio{MB1}{380}für \(F\), \(G\), \(F'\), \(G'\) folgt aber die erwartete Gleichheit der Doppelschnittsverhältnisse:
\[(A,\ B,\ F,\ G)=(B',\ A',\ F',\ G')=\varphi:\chi.\]

\Figs{\OneFig{MB1_379.74}{74}}
Bei dem ersten derselben sind \(A\) und \(B\) zwei der vier anfänglichen Puncte \(A\), .., \(D\) selbst, \(F\) der Durchschnitt von \(AB\) mit \(CD\), \(G\) ein beliebiger anderer Punct in \(AB\), und mithin die vier in einer Geraden liegenden Puncte \(A\), .., \(G\) von einander ganz unabhängig. Auf ähnliche Art sind die vier sich in einem Puncte schneidenden Geraden \(B'C'\), .., \(G'C'\), deren Durchschnitte mit einer fünften Geraden die vier Puncte des zweiten Doppelschnittsverhältnisses abgeben, mit den vier anfänglichen Geraden \(a\), .., \(d\) zum Theil identisch und zum Theil durch sie bestimmt, von einander selbst aber unabhängig. Da nun (\Go{or-1.3-s289}{§. 289}, \emph{b}) auch je vier andere Puncte und die ihnen entsprechenden Geraden zu den anfänglichen Puncten und Geraden genommen werden können, so muss jene Gleichheit der Doppelschnittsverhältnisse ganz allgemein stattfinden, und wir haben daher folgenden Satz:

\emph{Werden die Puncte und Geraden zweier Ebenen dergestalt auf einander bezogen, dass je dreien Puncten der einen Ebene, welche in einer Geraden liegen, in der anderen Ebene drei sich in einem Puncte schneidende Gerade entsprechen, so ist jedes Doppelschnittsverhältniss der einen Ebene gleich dem Doppelschnittsverhältnisse, nach welchem in der anderen die den vier Puncten des ersteren entsprechenden vier Geraden von jeder fünften Geraden geschnitten werden.}

\SecKey{1.3-s291}§. 291. Was jetzt von der Gleichheit der Doppelschnittsverhältnisse gezeigt wurde, wollen wir nunmehr auf die Vieleckschnittsverhältnisse auszudehnen suchen. Hierzu ist folgender Satz vorauszuschicken nöthig.

\Figs{\OneFig{MB1_380.75}{75}}
\emph{Werden die drei Spitzen eines Dreiecks \(PQR\)} (\Go{or-fig-MB1_380.75}{Fig. 75}) \emph{mit einem vierten in der Ebene desselben liegenden Puncte \(S\) durch Gerade verbunden, \NFolio{MB1}{381}und wird eine beliebige andere Gerade der Ebene von den Seiten des Dreiecks \(QR\), \(RP\), \(PQ\) in \(X\), \(Y\), \(Z\) und von jenen drei Geraden \(PS\), \(QS\), \(RS\) in \(X'\), \(Y'\), \(Z'\) geschnitten, so ist immer das Dreieckschnittsverhältniss}
\[(YX':X'Z)(ZY':Y'X)(XZ':Z'Y)=-1.\]

\Sp{Beweis}. Man setze \(RP\cdot QS\equiv Q'\). Alsdann schneiden sich \(Q'Y\), \(QZ\), \(SX'\) in einem Puncte \(P\), und es ist folglich (\Go{or-1.2-s188}{§. 188}):
\[(Q',\ Q,\ S,\ Y')=(Y,\ Z,\ X',\ Y'),\]
und eben so
\[(Q',\ Q,\ Y',\ S)=(Y,\ X,\ Y',\ Z'),\]
weil \(Q'Y\), \(QX\), \(SZ'\) sich in einem Puncte \(R\) treffen. Multiplicirt man diese zwei Gleichungen in einander, so kommt (\Go{or-1.2-s184}{§. 184}, II):
\[\begin{aligned}1&=(Y,\ Z,\ X',\ Y')(Y,\ X,\ Y',\ Z')=\frac{YX'}{X'Z}\cdot\frac{ZY'}{Y'Y}\cdot\frac{YY'}{Y'X}\cdot\frac{XZ'}{Z'Y}\\ &=-(YX':X'Z)(ZY':Y'X)(XZ':Z'Y),\end{aligned}\]
wie zu erweisen war.

\SecKey{1.3-s292}§. 292. So wie bei diesem und dem vorigen Satze, so werden wir es auch in dem Folgenden mit einem Systeme gerader Linien zu thun haben, welche alle von einer anderen, nach Belieben zu ziehenden Geraden geschnitten werden. Der Kürze willen sollen dabei durch die für jene Linien gewählten Buchstaben zugleich auch die Durchschnitte derselben mit der willkürlichen Geraden ausgedrückt werden, --- auf analoge Art, wie bei den barycentrischen Formeln die Uncialbuchstaben nicht blosse Puncte, sondern Abschnitte paralleler Geraden mit einer willkürlich zu legenden Ebene bezeichnen. --- Die Sätze der beiden vorigen §§. lassen sich hiernach kurz so darstellen:

1) Sind \(A\), \(B\), \(F\), \(G\) vier in einer Geraden liegende Puncte und \(a\), \(b\), \(f\), \(g\) die ihnen entsprechenden Geraden, welche sich daher in einem Puncte schneiden, so ist:
\[(A,\ B,\ F,\ G)=(a,\ b,\ f,\ g).\tag*{I)}\]

2) Sind \(p\), \(q\), \(r\) drei Gerade in einer Ebene, und werden in derselben Ebene durch die Durchschnitte von \(q\) und \(r\), von \(r\) und \(p\), von \(p\) und \(q\) resp. die Geraden \(p'\), \(q'\), \(r'\) gelegt, welche sich in einem Puncte schneiden, so ist:
\[(qp':p'r)(rq':q'p)(pr':r'q)=-1.\tag*{II)}\]

\SecKey{1.3-s293}§. 293. Seien nun, um zu den Dreieckschnittsverhältnissen überzugehen, \(D\), \(E\), \(F\) (\Go{or-fig-MB1_382.76}{Fig. 76}) die Schneidepuncte der Seiten \NFolio{MB1}{382}\(BC\), \(\ldots\) des Dreiecks \(ABC\), also das Dreieckschnittsverhältniss selbst:
\[(BD:DC)(CE:EA)(AF:FB)=\Delta.\]

Die den Puncten \(A\), \(\ldots\), \(F\) entsprechenden Geraden heissen \(a\), \(\ldots\), \(f\), von denen daher \(b\), \(c\), \(d\); \(c\), \(a\), \(e\); \(a\), \(b\), \(f\), je drei besonders, sich in einem Puncte schneiden. Man setze \(AB\cdot DE\equiv G\), so entspricht diesem Puncte die Linie \(ab^{-}de\), welche \(g\) heisse, und man hat (\Go{or-1.2-s198}{§. 198}, 2):
\[(BD:DC)(CE:EA)(AG:GB)=-1.\]
Hierdurch wird
\[\begin{gathered}\Delta=-(AF:FB)(BG:GA)=-(A,\ B,\ F,\ G)\\ =-(a,\ b,\ f,\ g)\text{ (voriger §. I) }=-(af:fb)(bg:ga).\end{gathered}\]
Es ist ferner nach II), weil \(d\), \(e\), \(g\) sich in einem Puncte schneiden und resp. durch die Durchschnitte von \(b\) mit \(c\), \(c\) mit \(a\), \(a\) mit \(b\) gehen:
\[(bd:dc)(ce:ea)(ag:gb)=-1.\]
Hierdurch reducirt sich der letzterhaltene Ausdruck für \(\Delta\) auf:
\[\Delta=(bd:dc)(ce:ea)(af:fb),\]
der, wie man sieht, eben so aus \(a\), \(\ldots\), \(f\) zusammengesetzt ist, als es der anfängliche aus \(A\), \(\ldots\), \(F\) war. --- Man kann dieses Resultat folgendergestalt in Worte fassen:

\Figs{\OneFig{MB1_382.76}{76}}
\emph{Hat man in einer Ebene drei gerade Linien \(a\), \(b\), \(c\), und drei andere Gerade \(d\), \(e\), \(f\), welche durch die gegenseitigen Durchschnitte der drei ersteren gehen, \(d\) durch den Schneidepunct von \(b\) mit \(c\), etc.: so ist das Dreieckschnittsverhältniss, nach welchem in einer noch anderen Geraden \(z\), die zwischen \(b\) und \(c\), zwischen \(c\) und \(a\), zwischen \(a\) und \(b\) enthaltenen Theile derselben, resp. von \(d\), \(e\), \(f\) geschnitten werden, für jede Lage von \(z\) von derselben Grösse.} --- Es ist nämlich dieses Dreieckschnittsverhältniss gleich dem Dreieckschnittsverhältnisse, nach welchem die Seiten \(BC\), \(\ldots\) eines Dreiecks \(ABC\) resp. \NFolio{MB1}{383}in \(D\), \(E\), \(F\) getheilt werden, wenn \(A\), \(\ldots\), \(F\) die den Linien \(a\), \(\ldots\), \(f\) entsprechenden Puncte sind.

In dem besonderen Falle, wo \(d\), \(e\), \(f\) sich in einem Puncte schneiden, und daher \(D\), \(E\), \(F\) in einer Geraden liegen, wird das letztere Dreieckschnittsverhältniss und folglich auch das erstere \(=-1\); und man kommt somit auf den Satz des \Go{or-1.3-s291}{§. 291} zurück.

\Figs{\OneFig{MB1_383.77}{77}}
\SecKey{1.3-s294}§. 294. Seien jetzt \(E\), \(F\), \(G\), \(H\) (\Go{or-fig-MB1_383.77}{Fig. 77}) die Schneidepuncte der Seiten \(AB\), .., \(DA\) eines ebenen Vierecks \(ABCD\), und die diesen acht Puncten entsprechenden Linien: \(a\), \(\ldots\), \(h\), von denen daher \(a\), \(b\), \(e\); \(b\), \(c\), \(f\); \(c\), \(d\), \(g\); \(d\), \(a\), \(h\), je drei besonders, in einem Puncte sich treffen. Man setze \(AB\cdot CD\equiv I\) und eben so \(ab^{-}cd\equiv i\); alsdann ist, nach dem vorigen Satze, für das Dreieck \(DAI\) mit den Schneidepuncten \(E\), \(G\), \(H\):
\[(AE:EI)(IG:GD)(DH:HA)=(ae:ei)(ig:gd)(dh:ha),\]
und für das Dreieck \(CIB\) mit den Schneidepuncten \(E\), \(F\), \(G\):
\[(IE:EB)(BF:FC)(CG:GI)=(ie:eb)(bf:fc)(cg:gi);\]
und wenn man diese Gleichungen mit einander multiplicirt:
\[\begin{gathered}(AE:EB)(BF:FC)(CG:GD)(DH:HA)\\ =(ae:eb)(bf:fc)(cg:gd)(dh:ha),\end{gathered}\]
eine Relation, welche der vorhin für die Dreieckschnittsverhältnisse gefundenen vollkommen analog ist. Auf eben die Art wird man nun weiter vom Viereck- zum Fünfeckschnittsverhältnisse und so fort übergehen können, und damit folgenden allgemeinen Satz erhalten:

\emph{Heissen \(a\), \(b\), \(c\), \(\ldots\) die Seiten eines ebenen Vielecks, und \(m\), \(n\), \(o\), \(\ldots\) die Seiten eines um dasselbe beschriebenen Vielecks, so dass \(a\) und \(b\) in \(m\), \(b\) und \(c\) in \(n\), etc. sich schneiden. Wird nun in der Ebene eine beliebige andere Gerade \(z\) gezogen, so ist das Vieleckschnittsverhältniss, nach welchem die von je zwei auf einander folgenden Seiten} \NFolio{MB1}{384}\emph{des ersteren Vielecks, \(a\) und \(b\), \(b\) und \(c\), etc. in der Linie \(z\) abgeschnittenen Theile durch die Seiten des letzteren Vielecks, \(m\), \(n\), \(\ldots\) resp. getheilt werden, für jede Lage von \(z\) von einerlei Grösse.} --- Es ist nämlich dem Vieleckschnittsverhältnisse \((AM:MB)(BN:NC)\ldots\) gleich, nach welchem die Seiten des Vielecks \(ABC\ldots\) von den Spitzen des in dasselbe beschriebenen Vielecks \(MNO\ldots\) getheilt werden, wenn \(A\), \(B\), .., \(M\), \(N\), .. die den Geraden \(a\), \(b\), .., \(m\), \(n\), .. entsprechenden Puncte sind. Oder:

\emph{Werden die Puncte und Geraden zweier Ebenen dergestalt auf einander bezogen, dass je drei Puncten in einer Geraden der einen Ebene drei sich in einem Puncte schneidende Gerade in der anderen Ebene entsprechen, so ist jedes Vieleckschnittsverhältniss in der einen gleich dem Vieleckschnittsverhältnisse in der anderen, welches entsteht, wenn man für die Puncte, wodurch das erstere Vieleckschnittsverhältniss bestimmt wird, in der anderen Ebene die Puncte nimmt, in denen eine beliebig darin gezogene Gerade von den, den ersteren Puncten entsprechenden, Geraden geschnitten wird.}

\SecKey{1.3-s295}§. 295. \Sp{Zusatz}. Wenn man von der somit erhaltenen Figur in der zweiten Ebene die entsprechende Figur in der ersten Ebene nachsucht, so bekommt man wieder die anfänglichen Puncte und Geraden, ausserdem aber an der Stelle der willkürlich zu ziehenden Geraden und ihrer Durchschnittspuncte einen beliebig zu nehmenden Punct und die Linien, welche diesen Punct mit den Spitzen und Schneidepuncten des Vielecks verbinden. Die Durchschnitte dieser Linien in der ersten Ebene mit einer beliebig darin gezogenen Geraden müssen aber nach vorigem Satze wiederum ein Vieleckschnittsverhältniss bestimmen, welches dem Vieleckschnittsverhältnisse in der willkürlichen Geraden der zweiten Ebene, also dem ursprünglichen Vieleckschnittsverhältnisse in der ersten Ebene gleich ist. Wir schliessen hieraus:

\emph{Der Werth eines Vieleckschnittsverhältnisses bleibt ungeändert, wenn man für die Puncte, wodurch es bestimmt wird, die Projectionen dieser Puncte auf eine beliebig gezogene Gerade aus einem beliebig genommenen Puncte substituirt.}

Sind z. B. \(D\), \(E\), \(F\) die Schneidepuncte der Seiten \(BC\), .. des Dreiecks \(ABC\), \(Z\) ein beliebiger Punct in der Dreiecksebene, \(z\) eine willkürlich darin gezogene Gerade, und nennt man die Durchschnitte von \(ZA\), \(ZB\), .., \(ZF\) mit \(z\) resp. \(A'\), \(B'\), \(\ldots\), \(F'\), so ist:
\[\frac{BD}{DC}\cdot\frac{CE}{EA}\cdot\frac{AF}{FB}=\frac{B'D'}{D'C'}\cdot\frac{C'E'}{E'A'}\cdot\frac{A'F'}{F'B'}.\]

\NFolio{MB1}{385}Eine leichte Folgerung aus diesem Satze ist:

\emph{Wenn die Spitzen und Schneidepuncte zweier Vielecke von gleich vielen Seiten in einer Ebene sich solchergestalt entsprechen, dass alle die Geraden, welche je zwei sich entsprechende Puncte verbinden, in einem Puncte sich schneiden, so haben die Vieleckschnittsverhältnisse beider Vielecke gleiche Werthe.}

Dass dieser Satz auch dann gilt, wenn die beiden Vielecke in zwei verschiedenen Ebenen liegen, erhellet schon aus \Go{or-1.2-s230}{§. 230} zu Anfang.

\SecKey{1.3-s296}§. 296. Bei jeder Figur, welche durch geradlinige Verbindung mehrerer in einer Ebene nach Willkür genommener Puncte entsteht, finden zwischen den dadurch sich bildenden Vieleckschnittsverhältnissen gewisse Relationen statt, Relationen also, welche dieselben bleiben, wie auch die gegenseitige Lage der anfangs genommenen Puncte geändert werden mag. Construirt man nun eine zweite Figur, deren Puncte und Gerade den Geraden und Puncten der ersten auf die im Satze des \Go{or-1.3-s294}{§. 294} angezeigte Weise entsprechen, in welcher daher alle Vieleckschnittsverhältnisse der ersten auf analoge Weise und in derselben Grösse sich wieder zeigen, und wo folglich auch die vorhin bemerkten Relationen zwischen den entsprechenden Vieleckschnittsverhältnissen stattfinden müssen: so wird jene willkürliche Veränderung der anfänglichen Puncte in der ersten Figur eine willkürliche Veränderung in der Lage der ihnen entsprechenden Geraden in der zweiten zur Folge haben; nichts desto weniger aber werden auch hier die Relationen zwischen den entsprechenden Vieleckschnittsverhältnissen fortbestehen müssen. Dies giebt uns folgendes fruchtbare Theorem:

\emph{Wenn bei einer geradlinigen ebenen Figur aus der Art, wie die Linien derselben in Puncten zusammenlaufen, gewisse Relationen zwischen Vieleckschnittsverhältnissen gefolgert worden sind, und wenn man hierauf eine zweite Figur construirt, indem man die Puncte der ersteren mit Geraden und umgekehrt vertauscht: so werden dieselben Relationen auch zwischen den Vieleckschnittsverhältnissen der zweiten Figur anzutreffen sein, welche hierin von den, den Puncten der ersten entsprechenden, Linien in einer beliebig gezogenen Geraden gebildet werden.}

\SecKey{1.3-s297}§. 297. \Sp{Beispiele}. 1) Der Satz in \Go{or-1.3-s291}{§. 291} ist der analoge von \Go{or-1.2-s198}{§. 198}, 2).

2) Sind \(A\), \(B\), \(C\), \(D\) vier Puncte in einer Ebene, und setzt man
\[AD\cdot BC\equiv A',\quad BD\cdot CA\equiv B',\quad CD\cdot AB\equiv C',\] \NFolio{MB1}{386}so ist
\[(BA':A'C)(CB':B'A)(AC':C'B)=1\]
(\Go{or-1.2-s198}{§. 198}, 1).

Sind daher \(a\), \(b\), \(c\), \(d\) vier gerade Linien in einer Ebene, und setzt man
\[ad^{-}ac\Sic{100}\equiv a',\quad bd^{-}ca\equiv b',\quad cd^{-}ab\equiv c',\]
so muss gleichfalls sein:
\[(ba':a'c)(cb':b'a)(ac':c'b)=1,\]
oder allgemein verständlich (\Go{or-fig-MB1_386.78}{Fig. 78}):

\Figs{\OneFig{MB1_386.78}{78}}
\emph{Wird um ein Dreieck \(ABC\) ein anderes \(A'B'C'\) so beschrieben, dass die Durchschnitte \(D\), \(E\), \(F\) der gleichnamigen Seiten in einer Geraden liegen, (also auch die drei Geraden, welche die gleichnamigen Spitzen verbinden, in einem Puncte sich schneiden,) und wird eine beliebig gezogene Gerade von den Seiten der Dreiecke \(ABC\) und \(A'B'C'\) resp. in \(a\), \(b\), \(c\) und \(a'\), \(b'\), \(c'\) getroffen, so ist:}
\[(ba':a'c)(cb':b'a)(ac':c'b)=1.\]

3) Heissen \(a\), \(b\), \(c\), \(d\), \(\ldots\) die Seiten eines ebenen Vielecks, und \(m\), \(n\), \(o\), \(\ldots\) die Geraden, welche die Spitzen \(ab\), \(bc\), \(cd\), \(\ldots\) mit einem beliebigen Puncte \(Z\) in der Ebene des Vielecks verbinden, so ist das Vieleckschnittsverhältniss
\[(am:mb)(bn:nc)(co:od)\ldots=\pm 1,\]
nachdem die Seitenzahl des Vielecks gerade oder ungerade ist; der analoge Satz von \Go{or-1.2-s199}{§. 199}, \emph{c}.

Hat man ein Viereck, und nimmt für \(Z\) den Durchschnitt der Diagonalen, so kommt:
\[(am:mb)(bn:nc)(cm:md)(dn:na)=1,\]
oder
\[(m,\ n,\ a,\ b)=(m,\ n,\ d,\ c),\]
wo \(m\) und \(n\) die beiden Diagonalen \(ab^{-}cd\) und \(bc^{-}da\) sind; also:

\NFolio{MB1}{387}\emph{Hat man in einer Ebene ein Viereck und eine beliebig gezogene Gerade, so wird der von den zwei Diagonalen des Vierecks abgeschnittene Theil der Geraden von der ersten und zweiten und von der vierten und dritten Seite des Vierecks nach gleichen Dreieckschnittsverhältnissen\Sic{101} getheilt.}

\SecKey{1.3-s298}§. 298. So wie also bei einer geradlinigen ebenen Figur für jeden Satz, welcher allein das Liegen der Puncte in Geraden und das Schneiden der Geraden in Puncten betrifft, durch Verwandlung der Puncte in Gerade, und umgekehrt, ein analoger Satz gefunden werden kann (\Go{or-1.3-s285}{§. 285}), so gilt dasselbe auch für die Relationen zwischen den Doppelschnitts- und Vieleckschnittsverhältnissen einer solchen Figur, also überhaupt für jede Eigenschaft, welche sich mittelst des abgekürzten barycentrischen Calculs ableiten lässt (\Go{or-1.2-s235}{§. 235}), d. h. für jede Eigenschaft der dritten Classe (\Go{or-1.2-s248}{§. 248}). Jeder Satz also, welcher eine Eigenschaft der dritten Classe darstellt, hat das Besondere, dass ihm ein analoger Satz zur Seite steht, den man durch gegenseitiges Vertauschen von Puncten und Geraden erhält, oder mit anderen Worten:

\emph{Alle zur dritten Classe gehörigen Eigenschaften geradliniger ebener Figuren können in Paaren zusammengeordnet werden, dergestalt, dass von den zwei zu je einem Paare gehörigen Eigenschaften die eine aus der anderen durch gegenseitiges Vertauschen von Puncten mit Geraden entspringt.}

\Sp{Anmerkung}. Die jetzt vorgetragenen Lehren über Systeme von Puncten und Geraden in Ebenen lassen sich nun auch auf Systeme von Puncten, Geraden und Ebenen im Raume ausdehnen. Um aber die Grenzen dieser Schrift nicht zu überschreiten, so bemerke ich nur, dass bei räumlichen Figuren jedem Puncte eine Ebene entsprechend zu setzen ist, dass mithin der Geraden, welche zwei Puncte verbindet, die Durchschnittslinie der entsprechenden Ebenen entspricht, dass, wenn drei Puncte in einer Geraden, oder vier Puncte in einer Ebene enthalten sind, die diesen Puncten entsprechenden Ebenen im ersten Falle in einer Geraden, im zweiten in einem Puncte sich schneiden müssen, und dass endlich auch hier alle Eigenschaften der dritten Classe paarweise vorhanden sind.

\NFolio{MB1}{388}Der noch übrige Raum dieses Bogens veranlasst mich, eine sich mir noch darbietende Bemerkung hinzuzufügen, dass nämlich alle Doppel- und Vieleckschnittsverhältnisse, welche auf die in diesem Capitel gezeigte Art durch die Puncte bestimmt werden, in welchen von gewissen Geraden eine beliebige andere Gerade geschnitten wird, sich auch bloss als Functionen der Winkel darstellen lassen, die jene ersteren Geraden mit einander bilden.

Denn seien, um dies nur bei Doppelschnittsverhältnissen zu zeigen, \(a\), \(b\), \(c\), \(d\) vier in einer Ebene liegende und sich in einem Puncte schneidende Gerade, und \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) die Winkel dieser Geraden mit irgend einer anderen Geraden der Ebene, so ist das Doppelschnittsverhältniss
\[(a,\ d,\ b,\ c)=\frac{\sin(\alpha-\beta)}{\sin(\beta-\delta)}:\frac{\sin(\alpha-\gamma)}{\sin(\gamma-\delta)}.\]

Sind die drei Winkel, welche \(a\) mit \(b\), \(b\) mit \(c\), \(c\) mit \(d\) machen, einander gleich, jeder derselben \(=\mu\), so wird
\[(a,\ d,\ b,\ c)=\frac{\sin\mu}{\sin 2\mu}:\frac{\sin 2\mu}{\sin\mu}=\frac{1}{4}\sec\mu^{2}.\]

Sind z. B. \(a\), \(b\), \(c\), \(d\) vier aufeinander folgende Stundenlinien einer Aequinoctial-Sonnenuhr (deren Ebene parallel mit dem Aequator ist), so ist \(\mu=15^{\circ}\) und daher
\[(a,\ d,\ b,\ c)=\frac{1}{4}(\sec 15^{\circ})^{2}.\]

Man bemerke dabei, dass dieselbe Gleichung auch für eine auf irgend einer anderen Ebene construirte Sonnenuhr gelten muss, weil jede andere Sonnenuhr, wenn man das Auge an den mit der Weltaxe parallen\Sic{102} Zeiger bringt, sich als perspectivisches Bild der Aequinoctialuhr darstellt. Werden daher vier auf einander folgende Stundenlinien einer Sonnenuhr von einer beliebig gezogenen Geraden in den Puncten \(A\), \(B\), \(C\), \(D\) geschnitten, so ist immer:
\[\frac{AB}{BD}:\frac{AC}{CD}=\frac{1}{4}(\sec 15^{\circ})^{2}.\]

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{2}{Abhandlungen}
\UnitStart{2}{No. 2}{2. Zwei geometrische Aufgaben (1823)}
\Source{\emph{Beobachtungen auf der Königl. Universitäts-Sternwarte zu Leipzig} (1823). \emph{Gesammelte Werke}~I (1885), pp.~389--398}
\PaperTitle{\NFolio{MB1}{389}Zwei geometrische Aufgaben.}
\Center{[Anhang zu »Beobachtungen auf der Königl. Universitäts-Sternwarte zu Leipzig etc.«, Leipzig bei Carl Cnobloch 1823, p. 57--64.]}
\NFolio{MB1}{391}Zwei Systeme von Puncten heissen einander \Sp{gleich und ähnlich}, wenn jeder Punkt des einen Systems einem Puncte des anderen dergestalt entspricht, dass der geradlinige Abstand je zweier Puncte des einen Systems dem geradlinigen Abstande der entsprechenden Puncte in dem anderen Systeme gleich ist. Ist aber nur das Verhältniss je zweier solcher Abstände in dem einen dem Verhältniss der entsprechenden Abstände in dem anderen gleich, so sind sich die Systeme nur \Sp{ähnlich}.

Ausser der Gleichheit und Aehnlichkeit und der Aehnlichkeit allein, scheint man bisher andere mögliche Verwandtschaften zwischen Systemen von Puncten und folglich geometrischen Figuren überhaupt, wenn auch gekannt, doch keiner genaueren Untersuchung unterworfen zu haben.

Eine andere Verwandtschaft dieser Art ist diejenige, welche in Bezug auf die Benennungen der beiden ersteren die blosse \Sp{Gleichheit} heissen könnte. Es lässt sich nämlich darthun, dass, wenn die Systeme in Ebenen enthalten sind, und man in jedem derselben je zwei Puncte durch eine Gerade verbindet, von den dadurch entstehenden geradlinigen Figuren je zwei sich entsprechende, d. h solche, deren Spitzen sich entsprechende Puncte sind, auch nur dem Flächeninhalte nach, --- und wenn man bei Systemen im körperlichen Raume durch je drei Puncte jedes derselben Ebenen legt, von den dadurch entstehenden körperlichen Figuren je zwei, deren Ecken sich entsprechende Puncte sind, auch nur dem körperlichen Inhalte nach --- sich gleich sein können\Fn{So können z. B. den Puncten \(A\), \(B\), \(C\), \(D\) in einer Ebene die ebenfalls in einer Ebene begriffenen Puncte \(A'\), \(B'\), \(C'\), \(D'\) dergestalt entsprechen, dass dem Flächeninhalte nach das Dreieck \[BCD=B'C'D',\quad CDA=C'D'A',\quad DAB=D'A'B'\text{ und }ABC=A'B'C'\] ist, ohne dass je zwei dieser sich gleichen Dreiecke auch einander ähnlich wären.}. Findet nun diese Gleichheit \NFolio{MB1}{392}statt, so sind sich die Systeme der blossen \Sp{Gleichheit} nach verwandt.

Sei jetzt von zweien einander nur gleichen Systemen (\(S\), \(S'\)) dem einen (\(S\)) ein drittes System (\(S''\)) der Aehnlichkeit nach verwandt, so wird dieses (\(S''\)) zu dem anderen (\(S'\)) der beiden ersteren in einem noch entfernteren Grade von Verwandtschaft stehen; dergestalt nämlich, das\Sic{103} nur das Verhältniss je zweier der eben gedachten, ebenen oder körperlichen Figuren in dem einen Systeme dem Verhältniss der entsprechenden Figuren in dem anderen gleich ist.

Die von \Sp{Euler} im zweiten Theile seiner Introductio Cap. XVIII sogenannte Affinitas ist, wie man sich leicht überzeugen kann, nichts anderes als diese entferntere Verwandtschaft. Das dort darüber Gesagte geht aber nicht über die erste Begriffsentwickelung hinaus, ist zum Theil selbst unrichtig (§. 444: Curvae \(\ldots\) affines tales tantum sunt respectu eorum Axium, ad quos referuntur, etc.); und \Sp{Kästner}, der in seinen Anfangsgr. d. Anal. endl. Gr. (3. Aufl. S. 248) nach \Sp{Euler}'s Vorgang der Affinität gleichfalls Erwähnung thut, will von ihr überhaupt keinen grossen Gebrauch sehen.

Allerdings können viele Eigenschaften geometrischer Figuren, sobald man letztere aus dem Gesichtspuncte der Affinität betrachtet, um mich der Euler'schen Benennung zu bedienen, gar nicht in Untersuchung genommen werden; wie z. B. der pythagoreische Lehrsatz, alle trigonometrischen Formeln, die Lehre von den Hauptaxen und den darin liegenden Brennpuncten eines Kegelschnitts, die Rectification der Curven (nicht auch die Quadratur), und überhaupt Alles, wobei Betrachtung der Winkel unumgänglich erfordert wird.

Dagegen haben die Eigenschaften, welche einer Figur rücksichtlich der Affinität, d. h. dieser Figur und zugleich jeder anderen, nach der Affinität mit ihr verwandten, zukommen, den Vorzug einer grösseren Allgemeinheit. So wird hierher keine Eigenschaft des Quadrates gehören, die nicht auch jedem Parallelogramm zukäme, keine Eigenschaft des Kreises, die nicht auch jeder Ellipse gemein wäre, keine Eigenschaft der beiden Hauptaxen eines Kegelschnitts, die nicht auch jedes andere Paar conjugirter Axen besässe, u. s. w. Dabei ist noch zu bemerken, dass alle dergleichen Eigenschaften einzig und allein aus den Sätzen von der Gleichheit der Parallelen zwischen Parallelen, von dem Verhältniss der Dreiecke, deren Grundlinien und Spitzen in Parallelen liegen, und aus den entsprechenden Sätzen für parallele Ebenen und Pyramiden, wenn man es mit dem körperlichen Raume zu thun hat, hergeleitet werden können.

Es dürfte daher wohl nicht unzweckmässig genannt werden, \NFolio{MB1}{393}wenn man es versuchte, von diesen einfachen Sätzen, gleichsam als Grundsätzen, ausgehend, jene allgemeineren Eigenschaften, --- die in geometrischen Schriften zwar in grosser Menge, aber mit den anderen specielleren Eigenschaften vermischt, und oft durch fremdartige Hülfsmittel, als trigonometrische Formeln u. dergl. bewiesen vorkommen, --- möglichst vollständig zu entwickeln, sie systematisch zu ordnen, und somit ein eigenes geometrisches Gebäude \Sp{ohne Winkelmass und Magister Matheseos} aufzuführen.

In den ersten Jahren meines Hierseins, wo mir meine Berufsgeschäfte eine grössere Musse gestatteten, habe ich einen Versuch dieser Art unternommen. Ich ward hierzu durch eine vorher von mir gefundene, besondere Art eines geometrisch-analytischen Calculs veranlasst, von dem ich bald wahrnahm, dass eben jene allgemeineren Eigenschaften der Figuren sein eigentliches Gebiet waren, und durch den ich hier Sätze zu finden mich in den Stand gesetzt sah, zu denen mich andere Wege schwerlich geführt haben würden. Ohne jetzt in eine nähere Erörterung dieser neuen Methode und des dadurch Gefundenen einzugehen, will ich noch einer aus jenen Untersuchungen entspringenden und, wie ich glaube, ganz neuen Classe von Aufgaben Erwähnung thun.

So wie, wenn zwei Systeme, jedes von \(n\) Puncten, als einander \Sp{gleich und ähnlich} bewiesen werden sollen, hierzu nicht nöthig ist, die Gleichheit jeder zwei sich entsprechenden Stücke besonders darzuthun, sondern je nachdem die Systeme in geraden Linien, Ebenen oder im körperlichen Raume befindlich sind, aus \((n-1)\), \((2n-3)\) oder \((3n-6)\) Paaren sich gleicher entsprechender, aber in jedem System von einander unabhängiger Stücke auf die Gleichheit aller übrigen Paare, wenn auch im Allgemeinen nicht ohne Zweideutigkeit, geschlossen werden kann: ebenso lässt sich zeigen, dass, wenn zwei Systeme nur als sich \Sp{gleich} (im vorhin erklärten Sinne genommen) dargethan werden sollen, es schon hinreicht, bewiesen zu haben, dass, je nachdem die Systeme in Ebenen oder im körperlichen Raume liegen, \((2n-5)\) oder \((3n-11)\) von einander unabhängige Figuren (bloss ihrem Flächen- oder körperlichen Inhalte nach), oder Functionen solcher Figuren in dem einen Systeme den entsprechenden Figuren oder Functionen derselben in dem anderen Systeme gleich seien, indem sich schon hieraus auf die Gleichheit je zweier der übrigen sich entsprechenden Figuren schliessen lässt. --- Sind die Systeme in geraden Linien enthalten, so ist offenbar die blosse Gleichheit mit der Gleichheit und Aehnlichkeit identisch.

Hieraus folgt nun weiter, dass, wenn man bei einem Systeme von \(n\) Puncten in einer Ebene je zwei derselben durch Gerade verbindet, \NFolio{MB1}{394}und von den somit entstehenden geradlinigen Figuren, \((2n-5)\) ihrem Inhalte nach von einander unabhängige als gegeben annimmt, man daraus jede der übrigen bestimmen kann; und dass auf gleiche Art, wenn man von \(n\) Punkten im körperlichen Raume je drei durch Ebenen verbindet, alle dadurch entstehenden körperlichen Figuren gefunden werden können, wenn man den Inhalt von \((3n-11)\) von einander unabhängigen Figuren kennt.

Ist also das System in einer Ebene enthalten und besteht es aus 4 Punkten, (denn bei dreien hat man nur eine Figur und also noch keine Relation), so müssen 3 Figuren gegeben sein\Fn{Heissen die vier Puncte \(A\), \(B\), \(C\), \(D\) und sind z. B. die drei Dreiecke \[BCD=a,\quad CAD=b,\quad ABD=c\] gegeben, so erhält man daraus das Dreieck \[ABC=a+b+c;\] und wenn sich die Linien \(AD\) und \(BC\), \(BD\) und \(CA\), \(CD\) und \(AB\) resp. in \(E\), \(F\), \(G\) schneiden, das Dreieck \[AGD=\frac{bc}{a+b},\] das Dreieck \[FGD=\frac{abc}{(c+a)(a+b)},\] das Dreieck \[EFG=\frac{2abc(a+b+c)}{(b+c)(c+a)(a+b)},\] u. s. w.}. Bei 5 Puncten werden 5 Figuren, bei 6 Puncten 7 Figuren, u. s. w. als gegeben verlangt.

Von den mannigfachen, aus diesen Betrachtungen hervorgehenden Aufgaben, erlaube ich mir, nachstehende den Lesern zur eigenen Lösung zu empfehlen.

\ShortRule
\Head{\HeadMark{2-h1757}{Erste Aufgabe}Erste Aufgabe.}
Beliebige fünf Punkte \(A\), \(B\), \(C\), \(D\), \(E\) einer Ebene sind je zwei durch gerade Linien verbunden. Man kennt die somit entstehenden fünf Dreiecke \(EAB\), \(ABC\), \(BCD\), \(CDE\), \(DEA\) ihrem Inhalte nach und verlangt daraus den Inhalt des Fünfecks \(ABCDE\). Statt der fünf Dreiecke kann man auch die fünf Vierecke \(BCDE\), \(CDEA\), \(DEAB\), \(EABC\), \(ABCD\) als gegeben annehmen, und daraus ebenfalls das Fünfeck \(ABCDE\) zu bestimmen suchen.

\ShortRule
\NFolio{MB1}{395}Endlich giebt es eine noch allgemeinere Verwandtschaft geometrischer Figuren, welche die \Sp{Verwandtschaft bloss nach der geraden Linie} heissen könnte. Sind nämlich die Systeme in Ebenen oder im körperlichen Raume befindlich, so haben sie hier nur dieses mit einander gemein, dass, wenn drei Puncte des einen Systems in einer geraden Linie liegen, auch die drei entsprechenden Puncte im anderen Systeme in einer Geraden enthalten sind.

Seien, um diese nicht bestimmt genug scheinende Erklärung näher zu erläutern, \(A\), \(B\), \(C\), \(D\) vier in einer Ebene gegebene Puncte, von denen keine drei in einer Geraden liegen. Man verbinde sie zu zweien durch Gerade und nenne die Durchschnitte von \(AD\) und \(BC\), von \(BD\) und \(CA\), von \(CD\) und \(AB\) resp. \(E\), \(F\), \(G\). Diese Puncte abermals unter sich verbunden, erhält man sechs neue Durchschnitte, welche \(H\), \(I\), \(\ldots\) heissen, u. s. w. Ist nun \(P\) irgend ein fünfter in der Ebene gegebener Punkt, so lässt sich beweisen, dass man durch immer fortgesetztes Ziehen gerader Linien durch schon gefundene Durchschnitte einen Durchschnitt erhalten könne, der mit \(P\) entweder zusammenfällt, oder ihm doch näher liegt als jeder andere gegebene Punct, und also ebenfalls mit ihm zusammenfallend betrachtet werden kann.

Seien jetzt \(A'\), \(B'\), \(C'\), \(D'\) wiederum vier Puncte in einer Ebene, die man den vorigen gleichnamigen, \(A'\) dem \(A\), \(B'\) dem \(B\), u. s. w. entsprechend setze. Man unterwerfe sie derselben Operation, wie vorhin die Puncte \(A\), \(B\), \(C\), \(D\) und finde die, den Durchschnitten \(E\), \(F\), \(G\), \(H\), \(I\), \(\ldots\) entsprechenden Durchschnitte \(E'\), \(F'\), \(G'\), \(H'\), \(I'\), \(\ldots\), so dass \(E'\) der Durchschnitt von \(A'D'\) und \(B'C'\) ist, u. s. w., bis man zu dem Durchschnitte \(P'\) kommt, der demjenigen Durchschnitte in dem vorigen Systeme entspricht, welcher mit \(P\) als zusammenfallend betrachtet werden konnte.

Sind nun die beiden Systeme \(A\), \(B\), \(C\), \(D\) und \(A'\), \(B'\), \(C'\), \(D'\) einander gleich und ähnlich, oder nur ähnlich, oder nur gleich, oder der Affinität nach verwandt, so ist einleuchtend, dass jedesmal die nämliche Verwandtschaft auch zwischen den Systemen \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\), \(P\) und \(A'\), \(B'\), \(C'\), \(D'\), \(E'\), \(\ldots\), \(P'\) stattfinden wird. Beziehen sich aber die Puncte \(A'\), \(\ldots\), \(D'\) auf die Puncte \(A\), \(\ldots\), \(D\) nach keinem der genannten Gesetze, so steht das System \(A'\), \(\ldots\), \(D'\), \(E'\), \(\ldots\), \(P'\) zu dem Systeme \(A\), \(\ldots\), \(D\), \(E\), \(\ldots\), \(P\) in der zuletzt gedachten noch allgemeineren Verwandtschaft.

Will man zwei sich auf diese Weise im körperlichen Raume entsprechende Systeme construiren, so hat man anfänglich fünf Puncte des einen Systems, von denen nicht vier in einer Ebene liegen, beliebigen fünf, derselben Bedingung unterworfenen Puncten, \NFolio{MB1}{396}welche zu dem anderen Systeme gehören sollen, entsprechend zu setzen. Die den übrigen Puncten des ersten Systemes entsprechenden Puncte in dem zweiten finden sich aldann\Sic{104} durch fortgesetztes Verbinden je dreier Puncte durch Ebenen.

Eine Haupteigenschaft der Verwandtschaft nach der geraden Linie besteht darin, dass wenn \(P\), \(Q\), \(R\), \(S\) irgend vier in einer Geraden liegende Puncte des einen Systems sind, und \(P'\), \(Q'\), \(R'\), \(S'\) die ihnen entsprechenden und mithin ebenfalls in einer Geraden enthaltenen im anderen Systeme, dass dann immer:
\[\EqKey{or-eq-1765-1}\frac{PR}{QR}:\frac{PS}{QS}=\frac{P'R'}{Q'R'}:\frac{P'S'}{Q'S'}.\tag*{1)}\]
Dieselbe Eigenschaft ist als Definition dieser Verwandtschaft zu nehmen, wenn die Puncte der Systeme nur in Geraden liegen.

Es fliesst hieraus weiter, dass, wenn die Puncte in Ebenen liegen, und \(P\), \(Q\), \(R\), \(S\), \(T\) irgend fünf derselben in dem einen Systeme sind, das Verhältniss der Dreiecke:
\[\EqKey{or-eq-1766-2}\frac{PRT}{QRT}:\frac{PST}{QST}\tag*{2)}\]
dem eben so aus den entsprechenden Dreiecken des anderen Systems gebildeten Verhältniss gleich sein muss; und dass, befinden sich die Puncte im körperlichen Raume, und sind in dem einen Systeme \(P\), \(Q\), \(R\), \(S\), \(T\), \(U\) irgend sechs derselben, das Verhältniss der Pyramiden
\[\EqKey{or-eq-1766-3}\frac{PRTU}{QRTU}:\frac{PSTU}{QSTU}\tag*{3)}\]
dasselbe ist, als das ebenso gebildete Verhältniss aus den entsprechenden Pyramiden in dem anderen Systeme.

Ebenso wie bei der Affinität, öffnet sich nun auch hier eine neue Quelle von Aufgaben. Es lässt sich nämlich darthun, dass, wenn bei einem Systeme von \(n\) Puncten in einer Geraden oder in einer Ebene oder im körperlichen Raume \((n-3)\) solcher Verhältnisse, wie \Go{or-eq-1765-1}{1)}, oder \(2n-8\) solcher Verhältnisse, wie \Go{or-eq-1766-2}{2)}, oder \(3n-15\) Verhältnisse, wie \Go{or-eq-1766-3}{3)}, gegeben sind, alle übrigen Verhältnisse von derselben Art dadurch gefunden werden können\Fn{Bei vier in einer Geraden liegenden Puncten wird daher nur \Sp{ein} Verhältniss als gegeben erfordert. In der That, heissen die vier Puncte \(A\), \(B\), \(C\), \(D\), so ist, wenn man \(\frac{AC}{BC}:\frac{AD}{BD}=a\) setzt, \[\frac{AB}{CB}:\frac{AD}{CD}=1-a,\text{ und }\frac{AB}{DB}:\frac{AC}{DC}=1-\frac{1}{a}.\] Dies macht die einfachste Aufgabe dieser Gattung aus.}.

\NFolio{MB1}{397}Dass übrigens die gegebenen Verhältnisse sämmtlich von einander unabhängig sein müssen, und dass statt derselben auch eben so viel aus ihnen gebildete Functionen gegeben sein können, ist von selbst klar.

Aufgaben dieser Art in Rechnung zu setzen, wird man, solange die Puncte in einer Geraden liegen, und bei fünf Puncten in einer Ebene, keine Schwierigkeit finden. Bei mehreren Puncten in einer Ebene und Puncten im körperlichen Raume ist es ohne besondere Hülfsmittel, dergleichen mir der oben erwähnte neue Calcul war, ein oft mühsames Geschäft. Folgende Aufgabe von sechs Puncten in einer Ebene, wo das Resultat der Lösung sehr einfach ist, möge denen, die sich damit zu beschäftigen Lust haben, als Beispiel dienen.

\ShortRule
\Head{\HeadMark{2-h1771}{Zweite Aufgabe}Zweite Aufgabe.}
Sechs in einer Ebene liegende Puncte \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) sind je zwei durch gerade Linien verbunden. Aus den vier Verhältnissen von Dreiecksflächen
\[\begin{gathered}\frac{ADB}{CDB}:\frac{AEB}{CEB},\quad \frac{ADB}{CDB}:\frac{AFB}{CFB},\\ \frac{BDA}{CDA}:\frac{BEA}{CEA},\quad \frac{BDA}{CD\ddot{A}}\Sic{105}:\frac{BFA}{CFA},\end{gathered}\]
das Verhältniss
\[\frac{ACD}{BCD}:\frac{AEF}{BEF}\]
zu finden.

Als Eigenthümlichkeit der Verwandtschaft nach der geraden Linie bemerke ich noch, dass hier nicht nur von Winkeln, sondern selbst von parallelen Linien oder Ebenen nicht mehr die Rede sein kann, und dass folglich bei krummen Linien und Flächen, zwar nicht die Eintheilung derselben in Ordnungen, wohl aber weit mehrere Unterabtheilungen wegfallen werden, als dieses der Fall ist, wenn man den Gesichtspunct der Affinität wählt (z. B. die Eintheilung der Kegelschnitte in Ellipse, Parabel und Hyperbel, so auch die Lehre von den conjugirten Axen derselben). Uebrigens bedarf man als Grundlage aller dahin gehörigen Untersuchungen nur des einzigen Satzes, dass Dreiecke (oder Pyramiden), deren Bases in derselben Geraden (oder Ebene) enthalten sind, und deren Spitzen zusammenfallen, sich wie ihre Bases verhalten.

\NFolio{MB1}{398}Doch ich breche ab, da eine umständlichere Darlegung der Ergebnisse meiner Untersuchungen und der dazu angewendeten Mittel hier nicht am Orte ist. Darf ich hoffen, durch gegenwärtigen Aufsatz einiges Interesse dafür erregt zu haben, so werde ich, was ich über die allgemeineren Verwandtschaften der Figuren bisher ausgearbeitet und zum grossen Theil schon geordnet habe, in dem folgenden Jahre in einer besonderen Schrift mittheilen.

\selectlanguage{german}\frenchspacing
\UnitStart{3}{No. 3}{3. Schreiben des Herrn Professor Möbius an den Herausgeber der Astronomischen Nachrichten (1824)}
\Source{\emph{Astronomische Nachrichten}~3 (1824). \emph{Gesammelte Werke}~I (1885), pp.~399--404}
\PaperTitle{\NFolio{MB1}{399}Schreiben des Herrn Professor Möbius an den Herausgeber der Astronomischen Nachrichten.}
\Center{Leipzig 1824 Februar 11.}
\Center{[Astronomische Nachrichten von Schumacher. Dritter Band 1825 col. 131--136.]}
\NFolio{MB1}{401}Es ist mir angenehm gewesen, in Nr. 42 der Astron. Nachrichten von meiner geometrischen Aufgabe, aus den fünf Dreiecken \(EAB\), \(ABC\), \(\ldots\) das Fünfeck \(ABCDE\) zu finden, zwei Auflösungen, die eine vom Herrn Hofrath Gauss, die andere vom Herrn Clausen zu lesen. Indess ist von beiden Herren\Fn{Dies ist dahin zu berichtigen, dass Herr Hofrath Gauss mündlich, als er Herrn Hansen und mir die in des Herrn Möbius Buch eingeschriebene Auflösung zeigte, sogleich die Auflösung, wenn die Vierecke statt der Dreiecke gegeben sind, hinzufügte. S.} der in meiner kleinen Abhandlung gemachte Zusatz unberücksichtigt geblieben:

»Statt der fünf Dreiecke kann man auch die fünf Vierecke \(BCDE\), \(CDEA\), \(DEAB\), \(EABC\), \(ABCD\) als gegeben annehmen, und daraus ebenfalls das Fünfeck \(ABCDE\) zu bestimmen suchen.«

Man wird hierdurch zu einer nicht uninteressanten Folgerung hingeleitet, und Sie haben daher vielleicht die Güte, Folgendes darüber, als Nachschrift zu jenen Auflösungen, in die Astron. Nachrichten gelegentlich aufzunehmen. Die Sache ist ganz leicht.

Setzt man nämlich die Dreiecke \(EAB\), \(ABC\), \(\ldots=a\), \(b\), \(c\), \(d\), \(e\); die Vierecke \(BCDE\), \(CDEA\), \(\ldots=\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\mathfrak{e}\), und das Fünfeck \(ABCDE=x\), so ist offenbar: \(a=x-\mathfrak{a}\), \(b=x-\mathfrak{b}\), \(c=x-\mathfrak{c}\), \(d=x-\mathfrak{d}\), \(e=x-\mathfrak{e}\). Substituirt man nun diese Werthe in der Nr. 42 gefundenen Gleichung:
\[x^{2}-(a+b+c+d+e)x+ab+bc+cd+de+ea=0,\]
so kommt nach gehöriger Reduction:
\[x^{2}-(\mathfrak{a}+\mathfrak{b}+\mathfrak{c}+\mathfrak{d}+\mathfrak{e})x+\mathfrak{a}\mathfrak{b}+\mathfrak{b}\mathfrak{c}+\mathfrak{c}\mathfrak{d}+\mathfrak{d}\mathfrak{e}+\mathfrak{e}\mathfrak{a}=0;\]
also dieselbe Relation zwischen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\) und \(x\), als zwischen \(a\), \(b\), \(\ldots\) und \(x\). Es entspringt hieraus nachstehender Satz:

Sind fünf Flächen gegeben, und wird das einemal die Fläche eines Fünfecks \(ABCDE\) verlangt, dessen fünf Dreiecke \(EAB\), \(ABC\), \(\ldots\) und das anderemal die Fläche eines Fünfecks \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\mathfrak{D}\mathfrak{E}\), dessen fünf Vierecke \(\mathfrak{B}\mathfrak{C}\mathfrak{D}\mathfrak{E}\), \(\mathfrak{C}\mathfrak{D}\mathfrak{E}\mathfrak{A}\), \(\ldots\) jenen fünf Flächen der Reihe nach gleich sein sollen, so thun der einen Aufgabe sowohl, als der anderen, wenn sie überhaupt zu lösen möglich sind, immer zwei, und zwar beiden die nämlichen, zwei Flächenräume Genüge. \NFolio{MB1}{402}Die Summe dieser Flächen ist der Summe der fünf gegebenen gleich, und ihr Product u. s. w.

Hiernach können also, was anfänglich Manchem paradox scheinen möchte, von zwei dem Flächeninhalte nach sich gleichen Fünfecken die fünf Dreiecke des einen den fünf Vierecken des anderen und folglich auch umgekehrt die fünf Vierecke des ersteren den fünf Dreiecken des anderen gleich sein.

Folgendes einfache Beispiel möge zur Erläuterung dienen.~---

Man setze, die fünf Dreiecksflächen des zu bestimmenden Fünfecks seien sämmtlich einander gleich, jede derselben gleich 1, so wird unsere Gleichung:
\[x^{2}-5x+5=0,\]
und hiermit die Fläche des Fünfecks:
\[x=\frac{1}{2}(5+\sqrt{5})\text{ und }=\frac{1}{2}(5-\sqrt{5}).\]

Es lässt sich nun noch die Bedingung hinzufügen, das\Sic{106} das Fünfeck ein reguläres sei. Die zwei verschiedenen Werthe des \(x\) beziehen sich alsdann auf die zwei verschiedenen Formen regulärer Fünfecke, und zwar der erstere Werth auf das gewöhnliche Fünfeck, dessen Seiten Sehnen von \(\frac{1}{5}\), der letztere auf das sogenannte Pentalpha, dessen Seiten Sehnen von \(\frac{2}{5}\) der Peripherie des umschriebenen Kreises sind. Heissen die Halbmesser der Kreise um diese zwei Fünfecke resp. \(r\) und \(r'\), so sind ihre Flächen
\[\frac{5}{2}r^{2}\sin\alpha\text{ und }\frac{5}{2}r'^{2}\sin 2\alpha,\]
wo \(\alpha=72^{\circ}\). Dies giebt die zwei Gleichungen:
\[5+\sqrt{5}=5r^{2}\sin\alpha,\quad 5-\sqrt{5}=5r'^{2}\sin 2\alpha,\]
woraus, mit der Bemerkung, dass
\[8.\sin\alpha^{2}=5+\sqrt{5}\text{ und }8.\sin 2\alpha^{2}=5-\sqrt{5},\]
\[\begin{aligned}r&=2.\sqrt{(\frac{2}{5}\sin\alpha)}=2^{\frac{3}{4}}\left(\frac{5+\sqrt{5}}{25}\right)^{\frac{1}{4}}=1{,}2336\\ r'&=2\sqrt{(\frac{2}{5}\sin 2\alpha)}=2^{\frac{3}{4}}\left(\frac{5-\sqrt{5}}{25}\right)^{\frac{1}{4}}=0{,}9698\end{aligned}\]
hervorgeht.

Dieselbe Gleichung:
\[x^{2}-5x+5=0,\]
und mithin dieselben zwei Werthe der Fünfecksfläche, wie vorhin, finden statt, wenn jedes der fünf Vierecke gleich 1 sein soll. Nur gehört hier, unter derselben Annahme regulärer Fünfecke, der Werth \(\frac{1}{2}(5-\sqrt{5})\) zu einem gewöhnlichen Fünfeck, und der Werth \(\frac{1}{2}(5+\sqrt{5})\) zu einem Pentalpha. Setzen wir daher die Halbmesser der um diese zwei Fünfecke zu beschreibenden Kreise gleich \(\mathfrak{r}\), \(\mathfrak{r}'\), so haben wir \NFolio{MB1}{403}die Gleichungen:
\[5-\sqrt{5}=5\mathfrak{r}^{2}\sin\alpha,\quad 5+\sqrt{5}=5\mathfrak{r}'^{2}\sin 2\alpha,\]
und folglich
\[\begin{aligned}\mathfrak{r}&=2.\sqrt{\left(\frac{2}{5}.\frac{\sin 2\alpha^{2}}{\sin\alpha}\right)}=2^{\frac{1}{4}}\left(\frac{5-\sqrt{5}}{5}\right)^{\frac{3}{4}}=0{,}7624\\ \mathfrak{r}'&=2.\sqrt{\left(\frac{2}{5}.\frac{\sin\alpha^{2}}{\sin 2\alpha}\right)}=2^{\frac{1}{4}}\left(\frac{5+\sqrt{5}}{5}\right)^{\frac{3}{4}}=1{,}5691.\end{aligned}\]

Diesem allen zufolge beschreibe man also mit den Halbmessern \(r\), \(r'\), \(\mathfrak{r}\), \(\mathfrak{r}'\) ihren angegebenen Werthen nach vier Kreise und in dieselben nach der Reihe die regulären Fünfecke \(ABCDE\), \(A'\ldots E'\), \(\mathfrak{A}\ldots\mathfrak{E}\), \(\mathfrak{A}'\ldots\mathfrak{E}'\), so dass die Seiten \(AB\), \(BC\), \(\ldots\) und \(\mathfrak{A}\mathfrak{B}\), \(\mathfrak{B}\mathfrak{C}\), \(\ldots\) des ersten und dritten Fünfecks Sehnen von \(72^{\circ}\), dagegen die Seiten \(A'B'\), \(\ldots\) und \(\mathfrak{A}'\mathfrak{B}'\), \(\ldots\) des zweiten und vierten Sehnen von \(144^{\circ}\) sind. \NFolio{MB1}{404}Alsdann sind erstlich die Dreiecke \(EAB\), \(ABC\), \(\ldots\) im ersten Fünfeck gleich den Dreiecken \(E'A'B'\), \(A'B'C'\), \(\ldots\) im zweiten, gleich den Vierecken \(\mathfrak{B}\mathfrak{C}\mathfrak{D}\mathfrak{E}\), \(\ldots\) im dritten, gleich den Vierecken \(\mathfrak{B}'\mathfrak{C}'\mathfrak{D}'\mathfrak{E}'\), \(\ldots\)\Fn{Von einem solchen Viereck, wo sich zwei Seiten noch innerhalb ihrer Endpuncte schneiden, ist der Flächeninhalt gleich dem Unterschied der beiden Dreiecke, welche den Durchschnittspunct zu ihrer gemeinschaftlichen Spitze und die beiden anderen Seiten zu Grundlinien haben. \NPar Der Flächeninhalt eines Pentalphas ist gleich der Summe der fünf Dreiecke, welche die fünf Seiten der Figur zu Grundlinien und irgend einen Punct, der innerhalb des kleinen, in der Mitte sich bildenden gewöhnlichen Fünfecks liegt, zur gemeinschaftlichen Spitze haben, folglich gleich dem Doppelten dieses kleinen Fünfecks plus der einfachen Summe der fünf Dreiecke, welche über den Seiten dieses Fünfecks liegen.} im vierten, und zwar jede dieser Figuren gleich 1. Zweitens ist das erste Fünfeck \(ABCDE\) gleich dem vierten \(\mathfrak{A}'\ldots=\frac{1}{2}(5+\sqrt{5})\), und das zweite \(A'\ldots\) gleich dem dritten \(\mathfrak{A}\ldots=\frac{1}{2}(5-\sqrt{5})\), folglich auch die Vierecke im ersten (zweiten\FnAgain{}) gleich den Dreiecken im vierten (dritten) Fünfeck.

\Figs{\OneFig{MB1_403.unnumbered}{}}
\Figs{\OneFig{MB1_403.unnumbered2}{}}
\Figs{\OneFig{MB1_403.unnumbered3}{}}
\Figs{\OneFig{MB1_403.unnumbered4}{}}
\Figs{\OneFig{MB1_403.unnumbered5}{}}
\Sp{Zusatz}. Ganz wie vorhin finden sich die Flächen der Fünfecke
\[\begin{gathered}ACEBD=\frac{5}{2}r^{2}.\sin 2\alpha,\quad A'D'B'E'C'=\frac{5}{2}r'^{2}.\sin\alpha,\\ \mathfrak{A}\mathfrak{C}\mathfrak{E}\mathfrak{B}\mathfrak{D}=\frac{5}{2}\mathfrak{r}^{2}.\sin 2\alpha,\quad \mathfrak{A}'\mathfrak{D}'\mathfrak{B}'\mathfrak{E}'\mathfrak{C}'=\frac{5}{2}.\mathfrak{r}'^{2}\sin\alpha.\end{gathered}\]
Substituirt man für \(r^{2}\), \(r'^{2}\), .. die gefundenen Werthe, so kommt:
\[\begin{gathered}ACEBD=A'D'B'E'C'=\sqrt{5},\\ \mathfrak{A}\mathfrak{C}\mathfrak{E}\mathfrak{B}\mathfrak{D}=\frac{1}{2}(3\sqrt{5}-5),\quad \mathfrak{A}'\mathfrak{D}'\mathfrak{B}'\mathfrak{E}'\mathfrak{C}'=\frac{1}{2}(3\sqrt{5}+5),\end{gathered}\]
wobei noch zu bemerken, dass die daraus entspringenden Folgerungen:
\[\begin{gathered}ACEBD=A'D'B'E'C'=ABCDE=A'\Sic{107}B'C'D'E',\\ \mathfrak{A}\mathfrak{C}\mathfrak{E}\mathfrak{B}\mathfrak{D}=\mathfrak{A}'\mathfrak{B}'\mathfrak{C}'\mathfrak{D}'\mathfrak{E}'-2\mathfrak{A}\mathfrak{B}\mathfrak{C}\mathfrak{D}\mathfrak{E},\\ \mathfrak{A}'\mathfrak{D}'\mathfrak{B}'\mathfrak{E}'\mathfrak{C}'=2\mathfrak{A}'\mathfrak{B}'\mathfrak{C}'\mathfrak{D}'\mathfrak{E}'-\mathfrak{A}\mathfrak{B}\mathfrak{C}\mathfrak{D}\mathfrak{E},\end{gathered}\]
ganz allgemein gelten, auch wenn die Drei- oder Vierecke in einem und demselben Fünfeck einander nicht gleich sind und um das Fünfeck kein Kreis beschrieben werden kann.

Doch genug von einer so leichten Aufgabe, die an sich betrachtet, ein blosses Curiosum ist, und nur noch insofern einiger Aufmerksamkeit werth sein möchte, als sie ein Beispiel zu dem mir neu scheinenden Satze abgiebt: »dass, wenn man bei einem Systeme von \(n\) Puncten in einer Ebene je zwei derselben durch Gerade verbindet, und von den somit entstehenden geradlinigen Figuren \(2n-5\) ihrem Inhalte nach von einander unabhängige als gegeben annimmt, man daraus jede der übrigen bestimmen kann«. (Seite 60 meiner kleinen Schrift über die Leipziger Sternwarte.)

\selectlanguage{german}\frenchspacing
\UnitStart{4}{No. 4}{4. Ueber die Gleichungen, mittelst welcher aus den Seiten eines in einen Kreis zu beschreibenden … (1828)}
\Source{\emph{Crelle’s Journal}~3 (1828). \emph{Gesammelte Werke}~I (1885), pp.~405--438}
\PaperTitle{\NFolio{MB1}{405}Ueber die Gleichungen, mittelst welcher aus den Seiten eines in einen Kreis zu beschreibenden Vielecks der Halbmesser des Kreises und die Fläche des Vielecks gefunden werden.}
\Center{[Crelle's Journal 1828 Band 3 p. 5--34.]}
\NFolio{MB1}{407}Die Gleichungen, mit Hülfe deren man aus den Seiten eines in einen Kreis beschriebenen Dreiecks oder Vierecks den Halbmesser des Kreises und die Fläche des Drei- oder Vierecks findet, sind allgemein bekannt. Von der Entwickelung derselben Gleichungen für Vielecke mit mehreren Seiten, mag bis jetzt theils ihr seltenes Bedürfniss, theils aber und vorzüglich der Umstand abgehalten haben, dass diese Gleichungen bei wachsender Seitenzahl in hohem Grade immer zusammengesetzter werden. Denn die Analysis ist hier, auf ähnliche Art, wie bei der Dreitheilung des Winkels und in vielen anderen Fällen, genöthigt, auch diejenigen Vielecke mit anzugeben, bei welchen der Perimeter, bevor er in sich zurückkehrt, sich selbst ein oder mehrere Male schneidet, und welche man, da sie im Practischen keinen besonderen Nutzen haben, nur als Abarten von Vielecken zu betrachten pflegt. Die Mannigfaltigkeit solcher Vielecke wird aber bei zunehmender Seitenzahl immer grösser, und eben so muss auch die Anzahl der Kreise zunehmen, in denen sich die nämlichen Seiten zu Vielecken zusammensetzen lassen. Uebrigens leuchtet ein, dass bloss die verschiedene Aufeinanderfolge der Seiten zur Vermehrung der Kreise nichts beitragen kann.

Der Zweck des vorliegenden Aufsatzes ist eine nähere Untersuchung der Beschaffenheit der gedachten Gleichungen. Ich habe darin, wenn auch nicht sie selbst entwickelt, doch einen einfachen Weg zu ihrer Entwickelung nachgewiesen, und hoffe, dass dieser Weg, sowie die Bestimmung des Grades der Gleichungen, die Betrachtung der Natur jener sternartigen Vielecke und noch einiges Andere für den Geometer nicht ganz ohne Interesse und für die Wissenschaft von einigem Nutzen sein werde.\Fn{\Sp{Anmerkung}. Diese Abhandlung ist, wie der Herr Verfasser dem Herausgeber des Crelle'schen Journals meldet, durch die Aufgabe Nr. 21, Band 2 p. 100 dieses Journals veranlasst worden. C.}

\ShortRule
\NFolio{MB1}{408}Sei \(A\) ein Punct in der Peripherie eines Kreises, \(B\) ein zweiter Punct in derselben, den man sich anfangs mit \(A\) zusammenfallend denke. \(B\) trenne sich hierauf von \(A\), und bewege sich immerfort nach derselben Richtung, etwa von der Linken nach der Rechten, wenn man sich selbst innerhalb des Kreises befindet.

Während auf diese Weise der Bogen \(AB\) ohne Ende wächst, und der Punct \(B\) jedesmal, wenn der Bogen einem Vielfachen der Peripherie gleich geworden ist, mit dem Puncte \(A\) von Neuem zusammenfällt, wird die Sehne \(AB\), deren anfänglicher Werth gleich 0 ist, so lange zunehmen, bis der Bogen \(AB\) gleich \(180^{\circ}\) geworden, wo sie die Grösse des Durchmessers erreicht hat. Sie wird hierauf ebenso abnehmen, verschwinden, wenn der Bogen bis zu \(360^{\circ}\) gewachsen ist, und alsdann durch 0 in das Entgegensetzte\Sic{108} übergehen, so dass, wenn man die Sehne anfänglich positiv annimmt, sie nunmehr negativ wird, und während der Punct \(B\) den zweiten Umkreis beschreibt, die Sehne, ebenso wie beim ersten, nur negativ, zu- und abnimmt. Kommt hierauf \(B\) von Neuem nach \(A\), wird also der Bogen gleich \(2.360^{\circ}\), so geht die Sehne aus dem Negativen in das Positive zurück, und so wieder umgekehrt, aus dem Positiven ins Negative, wenn der Bogen \(3.360^{\circ}\) geworden. U. s. f.

Bezeichnet daher \(n\) irgend eine positive ganze Zahl, und \(\varphi\) einen Bogen \(<360^{\circ}\), so ist die Sehne des Bogens \(n.360^{\circ}+\varphi\) positiv oder negativ, je nachdem \(n\) gerade oder ungerade ist. Der absolute Werth der Sehne aber ist der Sehne von \(\varphi\) selbst gleich. Auch wird man sich leicht durch ähnliche Betrachtungen überzeugen, dass dieser Satz seine Giltigkeit behält, auch wenn \(n\) negativ genommen wird.

Seien nun \(A\), \(B\), \(C\), \(\ldots\), \(M\) die Spitzen eines in einen Kreis beschriebenen Vielecks, in der Ordnung, in welcher sie im Perimeter auf einander folgen, und daher \(AB\), \(BC\), \(\ldots\), \(MA\) die auf einander folgenden Seiten des Vielecks, deren Anzahl gleich \(m\). Dass die Puncte \(A\), \(B\), \(C\), \(\ldots\), \(M\) auch in der Peripherie des Kreises nach dieser Ordnung fortgehen, ist deshalb keineswegs nothwendig. Vielmehr ist dieser Fall nur als ein specieller und zugleich als der einfachste zu betrachten, indem alsdann keine Seite von der anderen innerhalb ihrer Endpuncte geschnitten wird.

Man lasse nun von \(A\) einen Punct im Kreise nach der einen oder anderen Richtung, die man für die positive nehme, im Kreise fortgehen, bis er nach \(B\), und zwar zum erstenmale kommt, d. h. nicht noch einen ganzen Umkreis weiter, wo er wieder in \(B\) eintreffen würde; hierauf von \(B\) weiter, bis er zum erstenmale nach \(C\) kommt, u. s. w., endlich von der letzten Spitze \(M\) bis zum erstenmale wieder zu der ersten \(A\). Die Summe der so zurückgelegten \NFolio{MB1}{409}Bogen wird offenbar entweder \(360^{\circ}\) selbst oder ein gewisses Vielfache davon, z. B. \(n.360^{\circ}\) sein.

Die diesen Bogen zugehörigen Sehnen aber, oder die Vielecksseiten, sind nach dem vorhin Gesagten insgesammt als positiv zu betrachten, so wie man auch, ohne die positive Beschaffenheit aufzuheben, zu jedem Bogen irgend ein gerades Vielfache von \(360^{\circ}\) hinzufügen oder davon wegnehmen, und daher die Summe aller
\[=n.360^{\circ}\pm 2p.360^{\circ}\]
setzen kann.

Man nehme jetzt bei demselben Vieleck die der vorigen entgegengesetzte Richtung im Kreise für die positive, und bestimme danach, wie vorhin, die Bogen \(AB\), \(BC\), \(\ldots\), \(MA\). Jeder derselben wird offenbar die Ergänzung des vorigen zu \(360^{\circ}\), und folglich die Summe aller \(m\) Bogen gleich \((m-n)360^{\circ}\) sein, zu welcher Summe man aus gleichem Grunde wie vorhin das Glied \(\pm 2p.360^{\circ}\) setzen kann.

Allgemein wird man daher bei einem \(m\)Eck die Summe der Bogen \(AB\), \(BC\), \(\ldots\), \(MA\), wenn die ihnen zugehörigen Sehnen oder Vielecksseiten insgesammt positiv sein sollen, zu setzen haben:
\[=(n\pm 2p)360^{\circ}\text{ oder }=(m-n\pm 2p)360^{\circ},\]
wo \(m\) die Seitenzahl des Vielecks, \(n\) eine von der Aufeinanderfolge der Spitzen im Kreise nach einer festgesetzten Richtung abhängige, \(p\) aber eine beliebige ganze Zahl ist.

Hier zeigt sich sogleich ein merkwürdiger Unterschied zwischen den Vielecken mit gerader und denen mit ungerader Seitenzahl, oder, wie wir uns der Kürze wegen in der Folge ausdrücken wollen, zwischen \Sp{geraden} und \Sp{ungeraden Vielecken}. Findet sich z. B. bei einem vorgegebenen ungeraden Vieleck \(n\) gerade (ungerade), so stellt \(n\pm 2p\) jede andere gerade (ungerade) und \(m-n\pm 2p\) jede ungerade (gerade) Zahl vor.

Bei einem ungeraden Vieleck kann daher die Bogensumme einem geraden sowohl als ungeraden Vielfachen von \(360^{\circ}\) gleich gesetzt werden.

Bei einem geraden Vieleck hingegen ist, wenn \(n\) gerade (ungerade) sich ergiebt, \(n\pm 2p\) sowohl als \(m-n\pm 2p\) der Ausdruck jeder anderen geraden (ungeraden) Zahl.

Alle geraden Vielecke zerfallen daher in zwei verschiedene Classen. Bei den Vielecken der einen Classe ist die Bogensumme einem ungeraden Vielfachen von \(360^{\circ}\) gleich; und diese Classe heisse die \Sp{erste}, weil darin auch die einfachsten Vielecke, wo keine Seite der anderen innerhalb ihrer Endpuncte begegnet, begriffen sind. Bei den geraden Vielecken der zweiten Classe kann die Bogensumme bloss geraden Vielfachen von \(360^{\circ}\) gleich gesetzt werden.

\NFolio{MB1}{410}So ist z. B. bei dem Viereck \(ABCD\), wenn \(B\) und \(D\) auf verschiedenen Seiten der Diagonale \(AC\) liegen, die Bogensumme
\[AB+BC+CD+DA=360^{\circ},\text{ oder }3.360^{\circ}\text{ etc.;}\]
liegen aber \(B\) und \(D\) auf einerlei Seite von \(AC\), so ist dieselbe Bogensumme gleich \(2.360^{\circ}\), \(4.360^{\circ}\) etc., nach welcher Richtung man auch bei diesem, so wie beim vorigen Viereck im Kreise fortgehen mag. Mithin gehört jenes Viereck zur ersten, dieses zur zweiten Classe. Dagegen ist bei ein und demselben Dreieck \(ABC\), die Bogensumme \(AB+BC+CA\), nach der einen Richtung gezählt, gleich \(360^{\circ}\) oder \(3.360^{\circ}\) etc., nach der entgegengesetzten Richtung gleich \(2.360^{\circ}\), \(4.360^{\circ}\) etc.

Man kann auch immer schon aus der niedergeschriebenen Reihe der Buchstaben, nach welcher die damit bezeichneten Spitzen eines geraden Vielecks in der Peripherie auf einander folgen, beurtheilen, ob das Vieleck zur ersten oder zweiten Classe gehört. Vergleicht man nämlich mit dieser Reihe die Ausdrücke für die einzelnen Seiten \(AB\), \(BC\), \(CD\), \(\ldots\), \(MA\), und finden sich in der Reihe bei einer ungeraden (geraden) Zahl der Seiten die zwei jede Seite bezeichnenden Buchstaben in derselben Folge, als wie in jenen Ausdrücken, also auch bei einer ungeraden (geraden) Anzahl in umgekehrter Folge, so gehört das Vieleck der ersten (zweiten) Classe an.

So ist z. B. bei dem Sechseck (\Go{or-fig-MB1_410.1}{Fig. 1}) die Reihe der Spitzen in der Peripherie: \(ABCDEF\), und darin nur der Seitenausdruck \(FA\) in umgekehrter Folge (\(AF\)) anzutreffen. Mithin ist es ein Sechseck der ersten Classe.

\Figs{\OneFig{MB1_410.1}{1}}
\Figs{\OneFig{MB1_410.2}{2}}
\Figs{\OneFig{MB1_410.3}{3}}
Bei dem Seckseck\Sic{109} (\Go{or-fig-MB1_410.2}{Fig. 2}) ist die Reihe der Spitzen \(ABEDCF\), worin \(AB\), \(BC\), \(EF\) in directer, und \(CD\), \(DE\), \(FA\) in umgekehrter Folge sich finden, und das Sechseck gehört daher ebenfalls zur ersten Classe, so wie auch \Go{or-fig-MB1_410.3}{Fig. 3} mit der Reihe \(ABDFEC\).

\NFolio{MB1}{411}Dagegen sind \Go{or-fig-MB1_411.4}{Fig. 4} und \Go{or-fig-MB1_411.5}{5} zur zweiten Classe zu rechnen, indem in der Reihe des ersteren Sechsecks \(ABCFDE\) die zwei Ausdrücke \(EF\) und \(FA\), in der Reihe des letzteren \(ABEFCD\) die zwei Ausdrücke \(DE\) und \(FA\) umgekehrt anzutreffen sind.

\Figs{\OneFig{MB1_411.4}{4}}
\Figs{\OneFig{MB1_411.5}{5}}
\ShortRule
Die oben entwickelten Sätze lassen sich sehr einfach durch trigonometrische Functionen darstellen. Setzen wir nämlich die Bogen \(AB\), \(BC\), \(\ldots\), \(MA\) resp. gleich \(2\alpha\), \(2\beta\), \(\ldots\), \(2\mu\), so ist bei \Sp{ungeraden Vielecken}
\[2\alpha+2\beta+\ldots+2\mu=p.360^{\circ},\]
also
\[\alpha+\beta+\ldots+\mu=p.180^{\circ},\]
oder, was dasselbe ausdrückt:
\[\sin(\alpha+\beta+\ldots+\mu)=0.\tag*{I)}\]
Ferner ist bei den \Sp{geraden Vielecken der ersten Classe}:
\[2\alpha+2\beta+\ldots+2\mu=(2p+1).360^{\circ},\]
folglich:
\[\frac{1}{2}(\alpha+\beta+\gamma+\ldots+\mu)=(2p+1).90^{\circ},\]
oder
\[\cos\frac{1}{2}(\alpha+\beta+\ldots+\mu)=0,\tag*{II)}\]
und bei \Sp{geraden Vielecken der zweiten Classe}:
\[\begin{gathered}2\alpha+2\beta+\ldots+2\mu=2p.360^{\circ},\\ \frac{1}{2}(\alpha+\beta+\ldots)=p.180^{\circ},\end{gathered}\]
oder
\[\sin\frac{1}{2}(\alpha+\beta+\ldots+\mu)=0.\tag*{II*)}\]

Mit Hülfe dieser Gleichungen I), II), II*) können wir nun ohne Weiteres an die Lösung der Haupt-Aufgabe gehen: Aus den gegebenen Seiten eines in einen Kreis zu beschreibenden Vielecks den Halbmesser des Kreises zu finden.

Bezeichnen wir die Seiten des Vielecks, \(AB\), \(BC\), \(\ldots\), \(MA\) mit \NFolio{MB1}{412}\(2a\), \(2b\), \(\ldots\), \(2m\), und den Halbmesser mit \(r\), so ist einleuchtend, dass
\[\sin\alpha=\frac{a}{r},\quad\sin\beta=\frac{b}{r},\quad\ldots,\quad\sin\mu=\frac{m}{r},\]
und die gesuchte Gleichung zwischen den Seiten und dem Halbmesser wird gefunden sein, wenn man mittelst der letzteren Gleichungen aus I) oder II) oder II*) die Hülfswinkel \(\alpha\), \(\beta\), \(\ldots\), \(\mu\) eliminirt hat.

Zu diesem Zwecke wird man die Sinus und Cosinus der Bogensummen in I), II), II*) als Functionen der Sinus der einzelnen Bogen \(\alpha\), \(\beta\), \(\ldots\), \(\mu\) darzustellen haben, und zwar als rationale Functionen dieser Sinus, wenn die Gleichung zwischen \(r\), \(a\), \(b\), \(c\), \(\ldots\), wie wohl immer gefordert wird, rational sein soll.

Um den hierbei zu nehmenden Gang mit möglichster Deutlichkeit vorzulegen, machen wir mit dem \Sp{Dreieck} den Anfang. Für dieses ist die Gleichung:
\[\sin(\alpha+\beta+\gamma)=0.\tag*{\emph{a})}\]
Damit sie zuerst nach \(\sin\alpha\) rational werde, erwäge man, dass das Wesentliche der Function \(\sin\alpha\) und jeder rationalen Function von \(\sin\alpha\) überhaupt darin besteht, dass eine solche Function sich nicht ändert, wenn man statt \(\alpha\)
\[\alpha+2p.180^{\circ},\text{ oder }-\alpha+(2p+1)180^{\circ}\]
substituirt. Nun bleibt \(\sin(\alpha+\beta+\gamma)\) durch erstere Substitution ungeändert, verwandelt sich aber durch letztere Substitution in \(\sin(\alpha-\beta-\gamma)\). Mithin wird die nach \(\sin\alpha\) rationalisirte Gleichung \emph{a}) sein:
\[\sin(\alpha+\beta+\gamma)\sin(-\alpha+\beta+\gamma)=0,\tag*{\emph{b})}\]
als welche bei der einen sowohl, als bei der anderen Substitution für \(\alpha\) unverändert bleibt.

Um jetzt diese Gleichung \emph{b}) nach \(\sin\beta\) rational zu machen, so kommt, wenn man auf der rechten\Sic{110} Seite von \emph{b}) für \(\beta\)
\[-\beta+(2p+1)180^{\circ}\]
setzt,
\[\sin(-\alpha+\beta-\gamma)\sin(\alpha+\beta-\gamma);\]
mithin ergiebt sich die nach \(\sin\beta\) rationalisirte Gleichung, wenn man das zuletzt Erhaltene in \emph{b}) multiplicirt:
\[\sin(\alpha+\beta+\gamma)\sin(-\alpha+\beta+\gamma)\sin(\alpha-\beta+\gamma)\sin(\alpha+\beta-\gamma)=0.\tag*{III)}\]
Zugleich aber erkennt man, dass diese Gleichung III) nach \(\sin\gamma\) schon rational ist, und es daher wegen \(\sin\gamma\) keiner neuen Multiplication bedarf. Es bleibt daher nur die wirkliche Entwickelung der \NFolio{MB1}{413}Gleichung III) vorzunehmen übrig. Diese giebt, wie man bald findet:
\[\begin{gathered}\sin\alpha^{4}+\sin\beta^{4}+\sin\gamma^{4}-2(\sin\beta^{2}\sin\gamma^{2}+\sin\gamma^{2}\sin\alpha^{2}+\sin\alpha^{2}\sin^{2}\beta)\\ +4\sin^{2}\alpha\sin^{2}\beta\sin^{2}\gamma=0,\end{gathered}\]
und wenn man \(\sin\alpha=\frac{a}{r}\), etc. setzt:
\[[a^{4}+b^{4}+c^{4}-2(b^{2}c^{2}+c^{2}a^{2}+a^{2}b^{2})]r^{2}+4a^{2}b^{2}c^{2}=0,\]
oder
\[(a+b+c)(-a+b+c)(a-b+c)(a+b-c)r^{2}-4a^{2}b^{2}c^{2}=0,\]
die bekannte Gleichung zwischen den halben Seiten eines Dreiecks und dem Halbmesser des umschriebenen Kreises.

Auf ähnliche Weise wollen wir die Gleichung für das nächstfolgende ungerade Vieleck, das \Sp{Fünfeck}, abzuleiten suchen.

Die ursprüngliche Gleichung für dasselbe ist:
\[\sin(\alpha+\beta+\gamma+\delta+\varepsilon)=0.\tag*{\emph{a})}\]
Verwandelt man darin \(\alpha\) in \(-\alpha\) und multiplicirt das Ergebniss in \emph{a}), so kommt die nach \(\sin\alpha\) rationalisirte Gleichung:
\[\sin(\alpha+\beta+\gamma+\delta+\varepsilon)\sin(-\alpha+\beta+\gamma+\delta+\varepsilon)=0.\tag*{\emph{b})}\]
Um \emph{b}) nach \(\sin\beta\) rational zu machen, verändere man in \emph{b}) das Zeichen von \(\beta\) in das entgegengesetzte, und man erhält, wenn man das so veränderte \emph{b}) in das vorige multiplicirt:
\[\begin{aligned}&\sin(\alpha+\beta+\gamma+\delta+\varepsilon)\sin(-\alpha+\beta+\gamma+\delta+\varepsilon)\\ \times{}&\sin(\alpha-\beta+\gamma+\delta+\varepsilon)\sin(-\alpha-\beta+\gamma+\delta+\varepsilon)=0,\end{aligned}\tag*{\emph{c})}\]
eine Gleichung, welche nach \(\sin\alpha\) und \(\sin\beta\) zugleich rational ist. Hierin wird noch
\[\begin{aligned}&\sin(\alpha+\beta-\gamma+\delta+\varepsilon)\sin(-\alpha+\beta-\gamma+\delta+\varepsilon)\\ \times{}&\sin(\alpha-\beta-\gamma+\delta+\varepsilon)\sin(-\alpha-\beta-\gamma+\delta+\varepsilon)\end{aligned}\]
multiplicirt werden müssen, um eine auch nach \(\sin\gamma\) rationale Gleichung zu erhalten, und dieses neue Product noch mit
\[\begin{aligned}&\sin(\alpha+\beta+\gamma-\delta+\varepsilon)\sin(-\alpha+\beta+\gamma-\delta+\varepsilon)\\ \times{}&\sin(\alpha-\beta+\gamma-\delta+\varepsilon)\sin(-\alpha-\beta+\gamma-\delta+\varepsilon)\\ \times{}&\sin(\alpha+\beta-\gamma-\delta+\varepsilon)\sin(-\alpha+\beta-\gamma-\delta+\varepsilon)\\ \times{}&\sin(\alpha-\beta-\gamma-\delta+\varepsilon)\sin(-\alpha-\beta-\gamma-\delta+\varepsilon),\end{aligned}\]
damit die Gleichung auch nach \(\sin\delta\) rational werde.

Dieses ganze aus 16 Factoren bestehende Product lässt sich zur Uebersicht am bequemsten auf folgende Weise darstellen. Man bezeichne das Product aus den 5 Factoren, welche man erhält, wenn man in \emph{a}) von den 5 Bogen \Sp{nur einen} auf einmal negativ setzt, durch
\[\Sigma\sin(-\alpha+\beta+\gamma+\delta+\varepsilon),\] \NFolio{MB1}{414}und eben so das Product aus den 10 Factoren, welche entstehen, wenn man in \emph{a}) \Sp{zwei} Bogen immer zugleich negativ nimmt, durch
\[\Sigma\sin(-\alpha-\beta+\gamma+\delta+\varepsilon).\]
Alsdann ist das Product aus allen 16 Factoren:
\[\sin(\alpha+\beta+\gamma+\delta+\varepsilon)\Sigma\sin(-\alpha+\beta+\ldots)\Sigma\sin(-\alpha-\beta+\gamma+\ldots),\tag*{V)}\]
und dieses, gleich Null gesetzt, wird zur unmittelbaren Entwickelung der rationalen Gleichung für das Fünfeck dienen. Denn dass auch \(\sin\varepsilon\) rational darin vorkomme, folgt sogleich daraus, dass die nach \(\sin\alpha\), \(\ldots\), \(\sin\delta\) rational gemachte Gleichung nach \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) zugleich symmetrisch ist.

Es ist nun nicht schwer, auf diesem Wege weiter fortzugehen, und die Gleichungen für ungerade Vielecke von noch mehreren Seiten zu entwickeln. So wird mit Anwendung der vorigen Bezeichnungsart für das \Sp{Siebeneck} die Gleichung sein:
\[\begin{gathered}\sin(\alpha+\beta+\ldots+\eta)\Sigma\sin(-\alpha+\beta+\ldots)\Sigma\sin(-\alpha-\beta+\gamma+\ldots)\\ \times\Sigma\sin(-\alpha-\beta-\gamma+\delta+\ldots)=0,\end{gathered}\tag*{VII)}\]
wo von den drei durch \(\Sigma\) angedeuteten Producten das erste aus 7, das zweite aus 21, das dritte aus 35 Factoren besteht. Dass aber alle diese Factoren, und ausser diesen keine anderen nöthig sind, um
\[\sin(\alpha+\beta+\ldots+\eta)\]
nach \(\sin\alpha\), \(\sin\beta\), \(\ldots\), \(\sin\eta\) rational zu machen, lässt sich folgendermassen übersehen.

Zuerst ist klar, dass, weil
\[\sin(\alpha+\beta+\ldots+\eta)\]
eine symmetrische Function von \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\eta\) ist, auch \(P\) nach diesen Grössen symmetrisch sein muss, wenn wir, der Kürze willen, durch \(P=0\) die rationalisirte Gleichung vorstellen.

2) Aus der bei dem Drei- und Fünfeck angewandten Methode erhellt, dass \(P\) ein Product von \(m\) Factoren von der Form
\[\sin(\pm\alpha\pm\beta\pm\gamma\pm\ldots\pm\eta)\]
sein muss.

3) Jeder dieser Factoren an sich ist irrational, giebt aber in Verbindung mit den \(m-1\) übrigen jedesmal das rationale \(P\).

4) Es ist gewiss, dass
\[\sin(-\alpha+\beta+\ldots+\eta)\]
einer der \(m\) Factoren ist. Mithin kann man \(P\) auch als durch Rationalisirung dieses Factors hervorgehend betrachten. Ursprünglich aber entsteht \(P\) durch Rationalisirung von
\[\sin(\alpha+\beta+\ldots+\eta).\] \NFolio{MB1}{415}\(P\) wird sich folglich nicht ändern, wenn man darin \(-\alpha\) für \(\alpha\), und der symmetrischen Form wegen, überhaupt irgend ein Element in jedem der \(m\) Factoren mit dem entgegengesetzten Zeichen nimmt; d. h. es müssen durch diese Aenderung des Zeichens dieselben Factoren, nur in anderer Ordnung, zum Vorschein kommen.

5) Hieraus folgt nun leicht, dass in den Sinussen
\[\sin(\pm\alpha\pm\beta\pm\ldots),\]
woraus \(P\) zusammengesetzt, alle möglichen und absolut verschiedenen Combinationen der Bogen \(\alpha\), \(\beta\), \(\ldots\) durch \(+\) und \(-\) vorkommen müssen, so wie auch, dass jeder Sinus auf gleiche Art dasein muss, d. h. jeder entweder in der ersten oder in der zweiten oder dritten etc. Potenz.

6) Es reicht aber hin, alle die verschiedenen Sinus, welche man \(p\), \(q\), \(r\), \(s\), \(\ldots\) nenne, nur in der ersten Potenz zu nehmen. Denn gesetzt, dass durch die Vertauschung des \(\alpha\) mit \(-\alpha\), \(p\) in \(q\) und \(q\) in \(p\), \(r\) in \(s\) und \(s\) in \(r\) übergehe, so werden schon die einzelnen Producte \(pq\), \(rs\), \(\ldots\) rationale Functionen von \(\sin\alpha\), also auch das ganze \(pqrs\ldots\) eine rationale Function desselben Sinus sein. Ebenso ist klar, dass durch Zeichenänderung des \(\beta\) von allen den verschiedenen Sinussen \(p\), \(q\), \(r\), \(s\), \(\ldots\) die eine Hälfte in die andere, und umgekehrt, übergehen muss, und dass schon die einzelnen Producte je zweier sich gegenseitig in einander verwandelnder Sinus nach \(\sin\beta\) rational sein müssen. Dasselbe gilt von der Rationalität nach \(\sin\gamma\), u. s. w. Folglich wird schon das einfache Product \(pqrs\ldots\) selbst, nicht erst eine höhere Potenz desselben, nach allen den einzelnen \(\sin\alpha\), \(\sin\beta\), \(\ldots\) rational sein.

Da nun in der That die linke Seite der obigen Gleichung alle Sinus enthält, die aus der Form
\[\sin(\pm\alpha\pm\beta\pm\ldots\pm\eta)\]
durch alle möglichen Combinationen der Vorzeichen entstehen, und auch jeder Sinus nicht mehr als einmal vorkommt, so muss durch diese Gleichung die ursprüngliche,
\[\sin(\alpha+\ldots+\eta)=0,\]
und zwar auf die einfachste Weise rational gemacht sein.

Nach denselben Schlüssen wird allgemein in der rational gemachten Gleichung für das \((2m+1)\) Eck auf der einen Seite Null und auf der anderen ein Product aus folgenden Factoren stehen:

1) der Sinus \(f\) der Summe aller \(2m+1\) Bogen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\);

2) die \(2m+1\) Sinus, welche hervorgehen, wenn man in \(f\) einen der \(2m+1\) Bogen negativ nimmt;

\NFolio{MB1}{416}3) die \(\frac{(2m+1)2m}{1.2}\) Sinus, die aus \(f\) erhalten werden, wenn man 2 Bogen zugleich negativ nimmt;

4) die \(\frac{(2m+1)2m(2m-1)}{1.2.3}\) Sinus, wenn man 3 Bogen zugleich uegativ\Sic{111} setzt; u. s. w.

und endlich die \(\frac{(2m+1)2m(2m-1)\ldots(m+2)}{1.2.3\ldots m}\) Sinus mit \(m\) negativen Bogen.

Die Anzahl aller dieser Sinus ist \(=2^{2m}\).

\ShortRule
Wir gehen nunmehr zu den \Sp{Vielecken von gerader Seitenzahl} fort. Sie zerfallen, wie oben gezeigt wurde, in zwei Classen, von denen wir aber nur die eine, --- es sei die erste ---, einer umständlicheren Betrachtung zu unterwerfen nöthig haben.

Für das \Sp{Viereck der ersten Classe} ist die zu rationalisirende Gleichung:
\[\cos\frac{1}{2}(\alpha+\beta+\gamma+\delta)=0.\]
Dieser Cosinus wird, wenn man für \(\alpha\)
\[-\alpha+(2p+1)180^{\circ}\]
substituirt,
\[\cos[(2p+1)90^{\circ}+\frac{1}{2}(-\alpha+\beta\ldots)]=-\sin\frac{1}{2}(-\alpha+\beta\ldots)\sin(2p+1)90^{\circ};\]
ferner wird
\[\sin\frac{1}{2}(-\alpha+\beta\ldots)\]
durch die nämliche Substitution
\[\sin[\frac{1}{2}(\alpha+\beta+\ldots)-(2p+1)90^{\circ}]=-\cos\frac{1}{2}(\alpha+\beta+\ldots)\sin(2p+1)90^{\circ},\]
mithin wird bei dieser Substitution, weil
\[[\sin(2p+1)90^{\circ}]^{2}=1,\]
das Product
\[\cos\frac{1}{2}(\alpha+\beta+\ldots)\sin\frac{1}{2}(-\alpha+\beta+\ldots)\]
ungeändert bleiben. Es findet sich aber eben so leicht, dass dieses Product sich nicht ändert, wenn man \(\alpha\) mit \(\alpha+2p.180^{\circ}\) vertauscht, indem dadurch \(\cos\frac{1}{2}(\alpha+\beta+\ldots)\) in
\[\begin{gathered}\cos[\frac{1}{2}(\alpha+\beta+\ldots)+p.180^{\circ}]=\cos\frac{1}{2}(\alpha+\beta+\ldots)\cos(p.180^{\circ}),\\ \sin\frac{1}{2}(-\alpha+\beta+\ldots)\text{ in }\sin[\frac{1}{2}(-\alpha+\beta+\ldots)-p.180^{\circ}]\\ =\sin\frac{1}{2}(-\alpha+\beta+\ldots)\cos(p.180^{\circ})\end{gathered}\]
übergeht, und
\[[\cos(p.180^{\circ})]^{2}=1\]
ist.

\NFolio{MB1}{417}Es muss folglich:
\[\cos\frac{1}{2}(\alpha+\beta+\ldots)\sin\frac{1}{2}(-\alpha+\beta+\ldots)\]
nach \(\sin\alpha\) rational sein, so wie es auch in der That
\[=\frac{1}{2}\sin(\beta+\ldots)-\frac{1}{2}\sin\alpha\]
ist. Da nun ebenso, wenn man \(-\alpha\) für \(\alpha\) setzt, auch
\[\cos\frac{1}{2}(-\alpha+\beta+\ldots)\sin\frac{1}{2}(\alpha+\beta+\ldots)\]
nach \(\sin\alpha\) rational sein muss, so entspringt daraus die Regel, dass, um
\[\cos\text{ oder }\sin\frac{1}{2}(\alpha+\beta+\ldots)\]
nach \(\sin\alpha\) rational zu machen, man darin
\[\sin\text{ oder }\cos\frac{1}{2}(-\alpha+\beta+\ldots)\]
multipliciren muss.

Die nach \(\sin\alpha\) rationalisirte Gleichung für das Viereck ist daher:
\[\cos\frac{1}{2}(\alpha+\beta+\gamma+\delta)\sin\frac{1}{2}(-\alpha+\beta+\gamma+\delta)=0.\]
Um sie nach \(\beta\) rational zu machen, wird in sie nach jener Regel
\[\sin\frac{1}{2}(\alpha-\beta+\gamma+\delta)\cos\frac{1}{2}(-\alpha-\beta+\gamma+\delta)\]
zu multipliciren sein. In dieses jetzt aus 4 Factoren bestehende Product multiplicire man
\[\begin{gathered}\sin\frac{1}{2}(\alpha+\beta-\gamma+\delta)\cos\frac{1}{2}(-\alpha+\beta-\gamma+\delta)\cos\frac{1}{2}(\alpha-\beta-\gamma+\delta)\\ \times\sin\frac{1}{2}(-\alpha-\beta-\gamma+\delta),\end{gathered}\]
um es nach \(\sin\gamma\) rational zu machen. Hiernach ist die nach \(\sin\alpha\), \(\sin\beta\), \(\sin\gamma\) rationalisirte Gleichung des Vierecks:
\[0=\left\{\begin{aligned}&\cos\frac{1}{2}(\alpha+\beta+\gamma+\delta)\cos\frac{1}{2}(-\alpha-\beta+\gamma+\delta)\\ \times{}&\cos\frac{1}{2}(-\alpha+\beta-\gamma+\delta)\cos\frac{1}{2}(-\alpha+\beta+\gamma-\delta)\\ \times{}&\sin\frac{1}{2}(-\alpha+\beta+\gamma+\delta)\sin\frac{1}{2}(\alpha-\beta+\gamma+\delta)\\ \times{}&\sin\frac{1}{2}(\alpha+\beta-\gamma+\delta)\sin\frac{1}{2}(\alpha+\beta+\gamma-\delta).\end{aligned}\right.\tag*{IV)}\]
Da aber
\[\cos\frac{1}{2}(-\alpha-\beta+\gamma+\delta)=\cos\frac{1}{2}(\alpha+\beta-\gamma-\delta),\text{ etc.,}\]
so leuchtet ein, dass diese Gleichung nach \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) symmetrisch, mithin auch nach \(\sin\delta\) rational, folglich die gesuchte Gleichung ist.

Hieraus lässt sich endlich die Gleichung zwischen \(r\), \(a\), \(b\), \(c\), \(d\) etwa auf folgende Weise am kürzesten ableiten. Multiplicirt man je einen Cosinus mit einem Sinus, so kommt:
\[\begin{aligned}&[\sin\alpha-\sin(\beta+\gamma+\delta)][\sin\alpha+\sin(-\beta+\gamma+\delta)]\\ \times{}&[\sin\alpha+\sin(\beta-\gamma+\delta)][\sin\alpha+\sin(\beta+\gamma-\delta)]=0,\end{aligned}\]
welche Factoren man der Reihe nach \(f\), \(g\), \(h\), \(i\) setze.

Man hat weiter:
\[\begin{aligned}fg&=\sin\alpha^{2}-2\sin\alpha\sin\beta\cos(\gamma+\delta)-\frac{1}{2}\cos 2\beta+\frac{1}{2}\cos 2(\gamma+\delta),\\ hi&=\sin\alpha^{2}+2\sin\alpha\sin\beta\cos(\gamma-\delta)-\frac{1}{2}\cos 2\beta+\frac{1}{2}\cos 2(\gamma-\delta).\end{aligned}\] \NFolio{MB1}{418}Man setze nun einstweilen \(r=1\) und hiernach \(\sin\alpha=a\), \(\sin\beta=b\), etc., so wird:
\[\begin{gathered}\cos(\gamma\pm\delta)=\cos\gamma\cos\delta\mp cd,\\ \cos 2\beta=1-2b^{2},\\ \cos 2(\gamma\pm\delta)=(1-2c^{2})(1-2d^{2})\mp 2\Sic{112}cd\cos\gamma\cos\delta,\end{gathered}\]
und hiernach:
\[\begin{aligned}fg&=a^{2}+b^{2}-c^{2}-d^{2}+2c^{2}d^{2}+2abcd-2(ab+cd)\cos\gamma\cos\delta,\\ hi&=a^{2}+b^{2}-c^{2}-d^{2}+2c^{2}d^{2}+2abcd+2(ab+cd)\cos\gamma\cos\delta,\end{aligned}\]
folglich \(fghi=0\)
\[\begin{gathered}=[a^{2}+b^{2}-c^{2}-d^{2}+2cd(ab+cd)]^{2}-4(ab+cd)^{2}(1-c^{2})(1-d^{2})\\ =(a^{2}+b^{2}-c^{2}-d^{2})^{2}+4cd(ab+cd)(a^{2}+b^{2}-c^{2}-d^{2})\\ -4(ab+cd)^{2}(1-c^{2}-d^{2}),\end{gathered}\]
und wenn man jetzt noch \(r\) hinzufügt, so dass alle Glieder einerlei Dimension erhalten:
\[\begin{gathered}{}[4(ab+cd)^{2}-(a^{2}+b^{2}-c^{2}-d^{2})^{2}]r^{2}\\ =4(ab+cd)[ab(c^{2}+d^{2})+cd(a^{2}+b^{2})],\end{gathered}\]
welche Gleichung sich ohne Schwierigkeit auf die bekannte Form bringen lässt:
\[\begin{gathered}(-a+b+c+d)(a-b+c+d)(a+b-c+d)(a+b+c-d)r^{2}\\ =4(ab+cd)(ac+bd)(ad+bc).\end{gathered}\]

Bedeuten \(a\), \(b\), \(c\), \(d\) nicht, wie oben angenommen wurde, die halben, sondern die ganzen Seiten, so fällt der Factor 4 weg.

Um jetzt die rationale Gleichung für das Sechseck und die höheren \Sp{geraden Vielecke} überhaupt zu finden, wird es genug sein, zu überlegen,

1) dass diese Gleichung nach allen den darin vorkommenden \(2m\) Bogen (wenn \(2m\) die Seitenzahl ist) symmetrisch sein muss;

2) dass, indem man in
\[\cos\frac{1}{2}(\alpha+\beta+\gamma+\ldots)\]
nach und nach einen, zwei, drei, \(\ldots\) Bogen negativ nimmt, der cosinus in sinus, hierauf wieder in cosinus und so fort abwechselnd, zu verwandeln ist, wie dies unmittelbar aus obiger Regel folgt: dass man also überhaupt cos oder sin vorzusetzen hat, nachdem die Anzahl der negativen Bogen, und folglich auch der positiven (weil die Anzahl aller gleich \(2m\)), gerade oder ungerade ist;

3) dass höchstens nur \(m\) Bogen negativ zu nehmen sind, indem die cosinus oder sinus bei \(m+n\) negativen Bogen mit den cos oder sin bei \(m-n\) negativen die cosinus ganz, die sinus doch ihrem absoluten Werthe nach, identisch sind;

\NFolio{MB1}{419}4) dass man aus eben dem Grunde von den Factoren mit \(m\) negativen Bogen nur die eine Hälfte beizubehalten hat; z. B. alle diejenigen, worin \(\alpha\) negativ vorkommt, wie in IV).

Nach diesen Betrachungen\Sic{113} wird die rationalisirte Gleichung für das Sechseck sein:
\[\begin{gathered}0=\cos\frac{1}{2}(\alpha+\beta+\gamma+\delta+\varepsilon+\zeta)\\ \times\sin\frac{1}{2}(-\alpha+\beta\ldots+\zeta)\sin\frac{1}{2}(\alpha-\beta+\gamma+\ldots+\zeta)\ldots\sin\frac{1}{2}(\alpha+\ldots+\varepsilon-\zeta)\\ \times\cos\frac{1}{2}(-\alpha-\beta+\gamma\ldots+\zeta)\cos\frac{1}{2}(-\alpha+\beta-\gamma+\ldots+\zeta)\ldots\\ \cos\frac{1}{2}(\alpha+\ldots+\delta-\varepsilon-\zeta)\\ \times\sin\frac{1}{2}(-\alpha-\beta-\gamma+\ldots+\zeta)\ldots\sin\frac{1}{2}(-\alpha+\beta+\gamma+\delta-\varepsilon-\zeta).\end{gathered}\tag*{VI)}\]
Die Anzahl sämmtlicher Factoren ist
\[1+6+\frac{6.5}{2}+\frac{1}{2}.\frac{6.5.4}{1.2.3}=32.\]
Dass aber dieses Product nach allen \(\sin\alpha\), \(\sin\beta\), \(\ldots\), \(\sin\zeta\) rational ist, ergiebt sich leicht daraus, dass für jeden dieser Sinus je 2 Factoren zusammengehören, die ein nach demselben rationales Product mit einander bilden. So gehört z. B. für \(\sin\delta\) zu dem Factor
\[\sin\frac{1}{2}(-\alpha-\beta-\gamma+\delta+\varepsilon+\zeta)\]
der Factor
\[\cos\frac{1}{2}(-\alpha-\beta-\gamma-\delta+\varepsilon+\zeta)=\cos\frac{1}{2}(\alpha+\beta+\gamma+\delta-\varepsilon-\zeta),\]
und umgekehrt zu letzterem der erstere, indem ihr Product
\[=\frac{1}{2}\sin\delta-\frac{1}{2}\sin(\alpha+\beta+\gamma-\varepsilon-\zeta)\]
ist.

Auf gleiche Art wird überhaupt die rationalisirte Gleichung für das \(2m\)Eck der ersten Classe sein:
\[\begin{gathered}0=\cos\frac{1}{2}(\alpha+\beta+\ldots)\Sigma\sin\frac{1}{2}(-\alpha+\beta+\ldots)\Sigma\cos\frac{1}{2}(-\alpha-\beta+\gamma+\ldots)\\ \times\Sigma\sin\frac{1}{2}(-\alpha-\beta-\gamma+\delta+\ldots)\end{gathered}\]
und so fort bis zu dem Product aus allen den Cosinussen (wenn \(m\) gerade), oder Sinussen (wenn \(m\) ungerade), bei welchen nebst einem und demselben Bogen, z. B. \(\alpha\), noch \(m-1\) andere negativ, die \(m\) übrigen aber positiv sind. Die Anzahl sämmtlicher Factoren ist:
\[\begin{gathered}1+2m+\frac{2m(2m-1)}{1.2}+\frac{2m(2m-1)(2m-2)}{1.2.3}+\ldots\\ +\frac{1}{2}.\frac{2m(2m-1)\ldots(m+1)}{1.2\ldots m}=2^{2m-1}.\end{gathered}\]

Was die \Sp{geraden Vielecke der zweiten Classe} anbelangt, so hat die hierbei rational zu machende Gleichung die Form:
\[\sin\frac{1}{2}(\alpha+\beta+\gamma+\ldots)=0.\] \NFolio{MB1}{420}Nach der oben gegebenen Regel wird diese Gleichung nach \(\sin\alpha\) rational gemacht, wenn man sie mit
\[\cos\frac{1}{2}(-\alpha+\beta+\ldots)\]
multiplicirt, und dieses nach \(\sin\alpha\) rationale Product wird auch nach \(\sin\beta\) rational werden, wenn man es mit
\[\cos\frac{1}{2}(\alpha-\beta+\gamma\ldots)\sin\frac{1}{2}(-\alpha-\beta+\ldots)\]
multiplicirt etc. Die rationalisirte Gleichung eines geraden Vielecks der zweiten Classe erhält man also unmittelbar aus der Gleichung desselben Vielecks der ersten Classe, wenn man in letzterer Gleichung die Wörter sinus und cosinus mit einander verwechselt. So wird z. B. die rational gemachte Gleichung für das Viereck der zweiten Classe sein:
\[0=\left\{\begin{aligned}&\sin\frac{1}{2}(\alpha+\beta+\gamma+\delta)\sin(\frac{1}{2}\Sic{114}(-\alpha-\beta+\gamma+\delta)\\ \times{}&\sin\frac{1}{2}(-\alpha+\beta-\gamma+\delta)\sin\frac{1}{2}(-\alpha+\beta+\gamma-\delta)\\ \times{}&\cos\frac{1}{2}(-\alpha+\beta+\gamma+\delta)\cos\frac{1}{2}(\alpha-\beta+\gamma+\delta)\\ \times{}&\cos\frac{1}{2}(\alpha+\beta-\gamma+\delta)\cos\frac{1}{2}(\alpha+\beta+\gamma-\delta).\end{aligned}\right.\tag*{IV*)}\]
Hier ist also bei den Cosinussen die Anzahl der negativen Bogen ungerade und bei den Sinussen gerade, während bei der ersten Classe das Gegentheil stattfand. Daraus ergiebt sich ferner, dass IV) in IV*), VI) in VI*) etc., und umgekehrt, auch dann sich verwandelt, wenn man irgend einen der \(2m\) Bogen, z. B. \(\alpha\), oder auch irgend drei, fünf etc. Bogen negativ nimmt, dass aber die Gleichungen IV), VI) etc. sowohl als IV*), VI*) etc. unverändert bleiben, wenn man irgend eine gerade Anzahl der \(2m\) Bogen mit dem entgegengesetzten Zeichen nimmt. Es wird folglich auch die daraus abgeleitete Gleichung zwischen \(r\), \(a\), \(b\), \(\ldots\) eines geraden Vielecks der einen Classe in die Gleichung des der anderen Classe zugehörigen Vielecks sich verwandeln, oder sich nicht ändern, je nachdem man einer ungeraden oder geraden Anzahl der Seiten entgegengesetzte Werthe giebt.

Die Gleichung zwischen \(r\), \(a\), \(b\), \(\ldots\) für das Viereck der zweiten Classe wird demnach sein:
\[\begin{gathered}(a+b+c+d)(-a-b+c+d)(-a+b-c+d)(-a+b+c-d)r^{2}\\ =-4(ab-cd)(ac-bd)(ad-bc).\end{gathered}\]
Diese Gleichung, sowie die vorige für das Viereck der ersten Classe, besitzen demnach die Eigenschaft, dass die eine in die andere übergeht, wenn man irgend eine der vier Grössen negativ nimmt, dass also jede derselben für sich auf gleiche Art sich ändert, man mag \(a\) in \(-a\), oder \(b\) in \(-b\) etc. verwandeln, und dabei in dem ersten Zustande sowohl, wie in dem geänderten, nach \(a\), \(b\), \(c\), \(d\) symmetrisch ist. Wir schliessen hieraus, dass jede der beiden Gleichungen, in \NFolio{MB1}{421}einzelne Glieder aufgelöst, ausser symmetrischen Functionen von \(a^{2}\), \(b^{2}\), \(c^{2}\), \(d^{2}\), als welche bei jedem Zeichenwechsel der Elemente \(a\), \(b\), \(\ldots\) dieselben bleiben, noch das Product \(abcd\) enthalten werde, welches die einfachste symmetrische Function von \(a\), \(b\), \(c\), \(d\) ist, die sich bei dem Zeichenwechsel eines jeden ihrer 4 Elemente auf gleiche Art ändert. Und in der That lassen sich die Gleichungen IV) und IV*) in folgender Form darstellen:
\[\begin{gathered}{}[-a^{4}-\ldots-d^{4}+2(a^{2}b^{2}+a^{2}c^{2}+\ldots+c^{2}d^{2})\pm 8abcd]r^{2}\\ =4(a^{2}b^{2}c^{2}+\ldots+b^{2}c^{2}d^{2})\pm 4abcd(a^{2}+\ldots+d^{2}),\end{gathered}\]
wo das obere Zeichen für die erste, das andere für die zweite Classe gilt. Auf ähnliche Art wird die Gleichung für das Sechseck aus symmetrischen Functionen von \(a^{2}\), \(b^{2}\), \(\ldots\), \(f^{2}\) und aus dem Producte \(abcdef\) zusammengesetzt sein, u. s. w.

Die Gleichungen für ungerade Vielecke dagegen enthalten nur symmetrische Functionen von \(a^{2}\), \(b^{2}\), \(\ldots\) und bleiben daher bei jedem Zeichenwechsel ihrer Elemente unverändert.

Noch kann man bemerken, dass die zwei rationalisirten Gleichungen der ersten und zweiten Classe eines geraden Vielecks, in einander multiplicirt ein Product geben, welches die Form der rationalisirten Gleichung eines ungeraden Vielecks hat, nämlich:
\[\begin{aligned}&\cos\frac{1}{2}(\alpha+\beta+\ldots)\Sigma\sin\frac{1}{2}(-\alpha+\beta+\ldots)\ldots\\ \times{}&\sin\frac{1}{2}(\alpha+\beta+\ldots)\Sigma\cos\frac{1}{2}(-\alpha+\beta+\ldots)\ldots=0,\end{aligned}\]
einerlei mit
\[\sin(\alpha+\beta+\ldots)\Sigma\sin(-\alpha+\beta+\ldots)\ldots=0,\]
und dass, wenn man auch bei einem ungeraden Vielecke als rational zu machende Gleichung eine Gleichung von derselben Form, wie bei geraden Vielecken, zu Grunde legen wollte, man dennoch zu derselben rationalisirten Gleichung wie vorhin gelangen würde. Setze man z. B. für das Dreieck die Gleichung
\[\cos\frac{1}{2}(\alpha+\beta+\gamma)=0,\]
so müsste man sie, um sie nach \(\sin\alpha\) rational zu machen, mit
\[\sin\frac{1}{2}(-\alpha+\beta+\gamma)\]
und wegen \(\sin\beta\) noch mit
\[\sin\frac{1}{2}(\alpha-\beta+\gamma)\cos\frac{1}{2}(-\alpha-\beta+\gamma)\]
multipliciren. Dieses Product ist aber noch nicht nach \(\sin\gamma\) rational, sondern wird es erst durch Multiplication mit:
\[\sin\frac{1}{2}(\alpha+\beta-\gamma)\cos\frac{1}{2}(-\alpha+\beta-\gamma)\cos\frac{1}{2}(\alpha-\beta-\gamma)\sin\frac{1}{2}(-\alpha-\beta-\gamma),\]
wodurch man auf die obige Gleichung III) zurückkommt.

\ShortRule
\NFolio{MB1}{422}Das Bisherige wird genug sein, um zu sehen, wie man aus der Seitenzahl irgend eines in einen Kreis zu beschreibenden Vielecks die Gleichung zwischen den Seiten und dem Halbmesser des Kreises finden könne, zugleich aber auch, um einzusehen, dass diese Gleichungen, die bereits entwickelten für das Dreieck und Viereck ausgenommen, schon vom Fünfeck an sehr zusammengesetzt sein müssen. Ohne daher im Gegenwärtigen diese Entwickelung selbst vorzunehmen, will ich jetzt nur die hierbei gewiss noch am meisten interessirende Frage zu beantworten suchen, bis auf welchen Grad eine solche, nach Potenzen von \(r\) geordnete Gleichung steige, wie viel also verschiedene Kreise existiren, in denen aus einer gegebenen Anzahl von Seiten ein Vieleck zusammengesetzt werden kann.

Weil in der Gleichung zwischen \(r\), \(a\), \(b\), \(c\), \(\ldots\) nur die Quadrate von \(a\), \(b\), \(\ldots\), und bei geraden Vielecken noch das Product aus allen Seiten vorkommen, so ersieht man zuerst, dass die Gleichung nur gerade Potenzen von \(r\) enthalten könne, und dass sie mithin nach ihnen geordnet von der Form sein werde:
\[0=A+Br^{2}+Cr^{4}+\ldots\Sic{115} Pr^{2p},\tag*{\(\Theta\))}\]
wo \(A\), \(B\), \(C\), \(\ldots\) rationale, ganze, symmetrische Functionen von \(a^{2}\), \(b^{2}\), \(c^{2}\), \(\ldots\) (und \(abc\ldots\)) sind, und \(p\) eine ganze von der Seitenzahl \(m\) abhängige, jetzt eben zu bestimmende Zahl ist. Diese Gleichung lässt sich nämlich in \(p\) Factoren von der Form \(r^{2}-q\) auflösen, deren jeder, wenn anders \(q\) eine mögliche und positive Grösse ist, einen besonderen Kreis, dessen Halbmesser \(=\pm\sqrt{q}\), zu erkennen giebt, in welchen das Vieleck beschrieben werden kann.

Um nun den Grad der Gleichung, oder \(2p\), für ein gegebenes \(m\) zu bestimmen, wird es hinreichen, das erste und letzte Glied der Gleichung zu entwickeln, worauf dann der Unterschied in den Dimensionen dieser Glieder dem gesuchten \(2p\) gleich sein wird. Um die dabei anzuwendende Methode zuerst am Dreieck darzulegen, so ist in der rationalisirten Gleichung III) der erste Factor des gleich 0 gesetzten Products: \(\sin(\alpha+\beta+\gamma)\), den man jetzt unter folgender Form darstelle:
\[\begin{gathered}\frac{1}{2i}[\cos(\alpha+\beta+\gamma)+i\sin(\alpha+\beta+\gamma)]\\ -\frac{1}{2i}[\cos(\alpha+\beta+\gamma)-i\sin(\alpha+\beta+\gamma)]\\ =\frac{1}{2i}(\cos\alpha+i\sin\alpha)(\cos\beta+i\sin\beta)(\cos\gamma+i\sin\gamma)\\ -\frac{1}{2i}(\cos\alpha-i\sin\alpha)(\cos\beta-i\sin\beta)(\cos\gamma-i\sin\gamma)=\mathfrak{a},\end{gathered}\] \NFolio{MB1}{423}wo \(i=\sqrt{-1}\) ist, und auf gleiche Weise:
\[\begin{gathered}\sin(-\alpha+\beta+\gamma)=\mathfrak{b}\\ =\frac{1}{2i}(\cos\alpha-i\sin\alpha)(\cos\beta+i\sin\beta)(\cos\gamma+i\sin\gamma)\\ -\frac{1}{2i}(\cos\alpha+i\sin\alpha)(\cos\beta-i\sin\beta)(\cos\gamma-i\sin\gamma),\end{gathered}\]
u. s. w. Es ist aber, wenn man einstweilen \(r=1\) nimmt:
\[\begin{gathered}\cos\alpha\pm i\sin\alpha=\sqrt{1-a^{2}}\pm ia,\\ \cos\beta\pm i\sin\beta=\sqrt{1-b^{2}}\pm ib,\end{gathered}\]
etc. Substituirt man diese Ausdrücke in \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\), so werden sich in dem Producte \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\mathfrak{d}\) die Wurzelzeichen gegenseitig vernichten und dieses Product gleich 0 gesetzt, und mit Hinzufügung der Potenzen von \(r\) die Dimensionen überall gleich gemacht, wird die gesuchte Gleichung für das Dreieck erhalten werden.

Zu demselben Resultate wird man nothwendig auch gelangen, wenn man statt der Wurzelgrössen \(\sqrt{1-a^{2}}\), etc. ihre Entwickelungen in unendliche Reihen: \(1-\frac{1}{2}a^{2}-\ldots\), etc. substituirt. Zugleich aber bieten diese, nach aufsteigenden Potenzen von \(a\), \(\ldots\) geordneten Entwickelungen ein einfaches Mittel dar, um von der Gleichung \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\mathfrak{d}=0\) das Glied von der niedrigsten Dimension separat darzustellen, dadurch nämlich, dass man von jeder Reihe ebenfalls nur das niedrigste Glied, welches überall gleich 1 ist, beibehält. Hierdurch wird
\[\cos\alpha\pm i\sin\alpha=1\pm ia,\]
etc., und
\[\mathfrak{a}=\frac{1}{2i}(1+ia)(1+ib)(1+ic)-\frac{1}{2i}(1-ia)(1-ib)(1-ic),\]
und wenn man diese Producte entwickelt, und dabei gleichfalls nur die niedrigste Dimension von \(a\), \(b\), \(c\) stehen lässt:
\[\mathfrak{a}=a+b+c,\]
und eben so
\[\mathfrak{b}=-a+b+c,\]
u. s. w., folglich das niedrigste Glied in \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\mathfrak{d}\),
\[=(a+b+c)(-a+b+c)(a-b+c)(a+b-c).\]
So wie das niedrigste Glied durch Auflösung der Wurzelgrössen \(\sqrt{1-a^{2}}\), etc. in Reihen, nach aufsteigenden Potenzen von \(a\), \(\ldots\) erhalten wurde, eben so wird sich das Glied ergeben, welches die höchste Dimension von \(a\), \(b\), \(c\) in sich fasst, wenn man die Wurzelgrössen nach absteigenden Potenzen entwickelt, und von diesen Reihen \NFolio{MB1}{424}gleichfalls nur den Anfang beibehält. Alsdann ist:
\[\sqrt{1-a^{2}}=i\sqrt{a^{2}-1}=ia-\frac{i}{2a}-\ldots,\]
folglich:
\[\begin{gathered}\sqrt{1-a^{2}}+ia=2ia,\\ \sqrt{1-a^{2}}-ia=-\frac{i}{2a}=\frac{1}{2ia},\end{gathered}\]
u. s. w., und
\[\mathfrak{a}=\frac{1}{2i}.2ia.2ib.2ic-\frac{1}{2i}.\frac{1}{2ia}.\frac{1}{2ib}.\frac{1}{2ic}=-4abc,\]
weil das zweite Glied, wo \(a\), \(b\), \(c\) im Nenner vorkommen, gegen das erste wegzulassen ist. Aus eben dem Grunde hat man:
\[\begin{gathered}\mathfrak{b}=\frac{1}{2i}.\frac{1}{2ia}.2ib.2ic-\frac{1}{2i}.2ia\frac{1}{2ib}.\frac{1}{2ic}=\frac{bc}{a},\\ \mathfrak{c}=\frac{ac}{b},\quad\mathfrak{d}=\frac{ab}{c},\end{gathered}\]
folglich das höchste Glied in \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\mathfrak{d}\)
\[=-4abc\frac{bc}{a}.\frac{ac}{b}.\frac{ab}{c}=-4a^{2}b^{2}c^{2}.\]
Da dieses nur um 2 Dimensionen höher als das niedrigste ist, so ist die Gleichung selbst nur vom zweiten Grade, hat folglich keine Mittelglieder und ist nach Hinzufügung von \(r^{2}\):
\[(a+b+c)(-a+b+c)(a-b+c)(a+b-c)r^{2}-4a^{2}b^{2}c^{2}=0,\]
wie schon oben gefunden wurde.

Auf ähnliche Art lassen sich auch die Gleichungen für das Fünfeck und die ungeraden Vielecke mit noch mehreren Seiten behandeln. Ueberhaupt nämlich wird von
\[\sin(\pm\alpha\pm\beta\pm\gamma\pm\ldots),\]
nach aufsteigenden Potenzen von \(a\), \(b\), \(c\), \(\ldots\) entwickelt, das erste oder niedrigste Glied
\[=\pm a\pm b\pm c\pm\ldots\]
sein. Entwickelt man aber denselben Sinus nach absteigenden Potenzen, so ist das erste und also höchste Glied
\[=-\frac{1}{2}i(2ia)^{\pm 1}(2ib)^{\pm 1}(2ic)^{\pm 1}\ldots\]
oder
\[\frac{1}{2}i(2ia)^{\mp 1}(2ib)^{\mp 1}(2ic)^{\mp 1}\ldots,\]
nachdem die Dimension des einen oder des anderen Ausdruckes positiv ist, wobei sich, weil die Anzahl von \(a\), \(b\), \(c\), \(\ldots\) ungerade ist, die \(i\) immer gegenseitig aufheben werden.

Bei dem Fünfeck ist demnach von
\[\sin(\alpha+\beta+\gamma+\delta+\varepsilon)\Sigma\sin(-\alpha+\beta+\gamma+\delta+\varepsilon)\Sigma\sin(-\alpha-\beta+\gamma+\ldots)\] \NFolio{MB1}{425}das niedrigste Glied \(P\) in der Gleichung \(\Theta\)),
\[=(a+b+c+d+e)\Sigma(-a+b+c+d+e)\Sigma(-a-b+c+d+e),\]
und dessen Dimension
\[=1+5+\frac{5.4}{1.2}=16;\]
für das höchste Glied \(A\) hat man
\[\begin{gathered}\sin(\alpha+\beta+\ldots)=-\frac{1}{2}i.2ia.2ib.2ic.2id.2ie=16abcde,\\ \sin(-\alpha+\beta+\ldots)=-\frac{1}{2}i(2ia)^{-1}.2ib.2ic.2id.2ie=-\frac{4bcde}{a},\\ \sin(-\alpha-\beta+\gamma+\ldots)=-\frac{1}{2}i(2ia)^{-1}(2ib)^{-1}.2ic.2id.2ie=\frac{cde}{ab},\end{gathered}\]
folglich \(A\) selbst
\[=16abcde\sum\left(-\frac{4bcde}{a}\right)\sum\left(\frac{cde}{ab}\right),\]
und dessen Dimension
\[=5.1+3.5+1.\frac{5.4}{1.2},\]
weil jeder der 5 unter dem ersten \(\Sigma\) begriffenen Factoren von der dritten und jeder der 10 Factoren unter dem zweiten \(\Sigma\) von der ersten Dimension ist; folglich der Unterschied der Dimensionen zwischen \(A\) und \(P\), oder
\[2p=5-1+(3-1)5=4+2.5\text{ und }p=2+1.5=7;\]
d. h. die Gleichung für das Fünfeck ist nach \(r^{2}\) vom siebenten Grade. Sind daher alle 7 Wurzeln dieser Gleichung möglich, so giebt es \Sp{sieben} (im Allgemeinen) verschiedene Kreise, in welche sich mit den gegebenen fünf Seiten ein Fünfeck zeichnen lässt. Weil
\[\sum\left(-4\frac{bcde}{a}\right)=\left(-4\frac{bcde}{a}\right).\left(-4\frac{acde}{b}\right)\ldots=-4^{5}a^{3}b^{3}c^{3}d^{3}e^{3}\]
und
\[\sum\left(\frac{cde}{ab}\right)=\frac{cde}{ab}.\frac{bde}{ac}\ldots\frac{abc}{de}=a^{2}b^{2}\ldots e^{2},\]
so ist das höchste Glied entwickelt
\[=-4^{7}a^{6}b^{6}c^{6}d^{6}e^{6},\]
mithin das Product aus den Quadraten aller 7 Halbmesser:
\[r_{1}^{2}r_{2}^{2}\ldots r_{7}^{2}=\frac{2^{14}a^{6}b^{6}\ldots e^{6}}{(a+\ldots+e)\Sigma(-a+b+\ldots)\Sigma(-a-b+\ldots)};\]
folglich, wenn \(a\), \(b\), \(\ldots\) nicht die halben, sondern die ganzen Seiten selbst bedeuten:
\[r_{1}r_{2}\ldots r_{7}=\frac{a^{3}b^{3}\ldots e^{3}}{\sqrt{(a+b+\ldots+e)\Sigma(-a+b+\ldots)\Sigma(-a-b+c+d+e)}}.\]

\NFolio{MB1}{426}Um ein einfaches Beispiel zu geben, wie sich mit denselben fünf Seiten in sieben verschiedene Kreise Fünfecke beschreiben lassen, so wollen wir zuerst alle fünf Seiten einander gleich annehmen. Alsdann reduciren sich die 7 verschiedenen Kreise auf 3, indem 5 derselben einander gleich werden. Das in den grössten derselben (\Go{or-fig-MB1_426.6}{Fig. 6}) einzuschreibende Fünfeck ist das gewöhnliche reguläre, das Fünfeck in dem kleinsten derselben (\Go{or-fig-MB1_426.8}{Fig. 8}) ist das unter dem Namen des Pentalpha bekannte. Das Fünfeck in dem mittleren Kreise (\Go{or-fig-MB1_426.7}{Fig. 7}) hat die Gestalt eines regulären Dreiecks, indem hier drei auf einander folgende Seiten z. B. \(BC\), \(CD\), \(DE\), in einander fallen. Lassen wir nun jede der fünf Seiten um beliebige kleine Grössen verkleinert oder vergrössert werden, so werden \Go{or-fig-MB1_426.6}{Fig. 6} und \Go{or-fig-MB1_426.8}{8} ihre Gestalt nicht wesentlich ändern; in \Go{or-fig-MB1_426.7}{Fig. 7} aber werden die drei zusammenfallenden Seiten etwas auseinandergehen, und dadurch Figuren wie 9, 10 und 11 bilden. Da nun die mittelste der drei vorher in einander fallenden Seiten, jede der fünf Seiten sein kann, so entstehen aus \Go{or-fig-MB1_426.7}{Fig. 7} fünf verschiedene Fünfecke und ebenso viel, wenn auch nur wenig, von einander verschiedene Kreise.

\Figs{\OneFig{MB1_426.6}{6}}
\Figs{\OneFig{MB1_426.7}{7}}
\Figs{\OneFig{MB1_426.8}{8}}
\Figs{\OneFig{MB1_426.9}{9}}
\Figs{\OneFig{MB1_426.10}{10}}
\Figs{\OneFig{MB1_426.11}{11}}
Man sieht aus dieser für das Fünfeck angestellten Untersuchung, dass überhaupt aus jedem, in der rationalisirten trigonometrischen Gleichung als Factor vorkommenden Sinus, \(\sin(\pm\alpha\pm\beta\pm\ldots)\), für das Glied \(P\) in der nach Potenzen von \(r^{2}\) geordneten Gleichung \(\Theta\)) ein Factor von der ersten Dimension \((\pm a\pm b\pm\ldots)\), für das Glied \(A\) aber ein Factor von der Dimension \(f-g\) erwächst, wenn von \NFolio{MB1}{427}allen den in \(\sin(\pm\alpha\pm\beta\pm\ldots)\) vorkommenden Bogen, \(f\) derselben einerlei Zeichen, die \(g\) übrigen das entgegengesetzte haben, und \(f\) die grössere Zahl ist; dass mithin die Differenz der Dimensionen von \(A\) und \(P\), gleich \(2p\), wegen jedes \(\sin(\pm\alpha\pm\ldots)\) einen Zuwachs von \(f-g-1\), und also wegen jedes \(\Sigma\sin(\pm\alpha\pm\ldots)\) einen Zuwachs von \(n(f-g-1)\) Einheiten erhält, wenn die Anzahl der unter \(\Sigma\) enthaltenen in einander zu multiplicirenden Sinusse gleich \(n\) ist.

Wenden wir dieses auf das Siebeneck an, dessen rationalisirte Gleichung
\[\begin{gathered}\sin(\alpha+\ldots+\eta)\Sigma\sin(-\alpha+\ldots)\Sigma\sin(-\alpha-\beta+\ldots)\\ \times\Sigma\sin(-\alpha-\beta-\gamma+\ldots)=0\end{gathered}\]
ist, so haben wir für
\[\sin(\alpha+\ldots+\eta),\quad f=7,\quad g=0;\]
für das erste Zeichen \(\Sigma\),
\[f-g=5,\quad n=7;\]
für das zweite \(\Sigma\),
\[f-g=3,\quad n=\frac{7.6}{1.2};\]
für das dritte \(\Sigma\),
\[f-g=1,\quad n=\frac{7.6.5}{1.2.3},\]
also \(f-g-1\) der Reihe nach gleich 6, 4, 2, 0, und daher
\[\begin{gathered}2p=6.1+4.7+2.\frac{7.6}{1.2},\\ p=3.1+2.7+1.\frac{7.6}{1.2}=38,\end{gathered}\]
und es kann folglich 38 verschiedene Kreise geben, in welchen sich mit denselben gegebenen 7 Seiten Siebenecke beschreiben lassen.

Ebenso ist nun auch im Allgemeinen bei dem \((2m+1)\)Eck für \(\sin(\alpha+\beta+\ldots)\)
\[f-g-1=2m,\quad n=1,\]
für das erste \(\Sigma\)
\[f-g-1=2m-2,\quad n=2m+1,\]
für das zweite \(\Sigma\)
\[f-g-1=2m-4,\quad n=\frac{2m+1.2m}{1.2},\]
für das vorletzte \(\Sigma\)
\[f-g-1=2,\quad n=\frac{2m+1.2m\ldots m+3}{1.2\ldots m-1},\]
für das letzte \(\Sigma\)
\[f-g-1=0,\] \NFolio{MB1}{428}und hiermit, wenn man von \(f-g-1\) die halben Werthe nimmt:
\[\begin{gathered}p=m.1+(m-1)(2m+1)+(m+2\Sic{116})\frac{2m+1.2m}{1.2}\\ +(m-3)\frac{2m+1.2m.2m-1}{1.2.3}+\ldots+1.\frac{2m+1.2m\ldots m+3}{1.2\ldots m-1}.\end{gathered}\]
Dieser Reihenausdruck für \(p\) lässt sich aber leicht in einen geschlossenen verwandeln. Man hat:
\[\begin{gathered}p=m\left[1+(2m+1)+\frac{(2m+1)2m}{1.2}+\ldots+\frac{(2m+1)2m\ldots m+3}{1.2\ldots m-1}\right]\\ -(2m+1)\left[1+2m+\frac{2m(2m-1)}{1.2}+\ldots+\frac{2m(2m-1)\ldots m+3}{1.2\ldots m-2}\right].\end{gathered}\]

Weil nun
\[\begin{gathered}1+(2m+1)+\ldots+\frac{(2m+1)\ldots(m+3)}{1\ldots m-1}+\frac{(2m+1)\ldots(m+2)}{1\ldots m}=2^{2m},\\ 1+2m+\frac{2m.2m-1}{1.2}+\ldots+\frac{2m\ldots m+3}{1\ldots m-2}\\ +\frac{2m\ldots m+2}{1\ldots m-1}+\frac{1}{2}\frac{2m\ldots m+1}{1\ldots m}=2^{2m-1},\end{gathered}\]
so wird:
\[\begin{gathered}p=m\left[2^{2m}-\frac{2m+1\ldots m+2}{1\ldots m}\right]\\ -(2m+1)\left[2^{2m-1}-\frac{2m\ldots m+2}{1\ldots m-1}-\frac{1}{2}\frac{2m\ldots m+1}{1\ldots m}\right],\end{gathered}\]
welches sich ohne Weiteres auf
\[p=\frac{2m+1}{2}.\frac{2m.2m-1\ldots m+2.m+1}{1.2\ldots m-1.m}-2^{2m-1}\]
reducirt. Hiernach ist also der Grad der nach \(r^{2}\) geordneten Gleichung für das Dreieck
\[=\frac{3}{2}.\frac{2}{1}-2^{1}=1,\]
für das Fünfeck
\[=\frac{5}{2}.\frac{4.3}{1.2}-2^{3}=7,\]
für das Siebeneck
\[=\frac{7}{2}.\frac{6.5.4}{1.2.3}-2^{5}=38,\]
für das Neuneck
\[=\frac{9}{2}.\frac{8.7.6.5}{1.2.3.4}-2^{7}=187,\] \NFolio{MB1}{429}für das Elfeck
\[=\frac{11}{2}.\frac{10.9.8.7.6}{1.2.3.4.5}-2^{9}=874,\]
für das Dreizehneck
\[=\frac{13}{2}.\frac{12.11.10.9.8.7}{1.2.3.4.5.6}-2^{11}=3958,\]
u. s. w., welche Zahlen, wie man sieht, so schnell wachsen, dass mit der Formel für das Dreizehneck ein schon ziemlich starkes Buch ausgefüllt werden könnte.

Es lassen sich diese Zahlen auch noch sehr einfach auf recurrirende Weise darstellen. Es besteht nämlich der Ausdruck für \(p\) aus zwei Theilen: einem Binomial-Coefficienten und einer Potenz von 2. Ebenso ist für das \((2m-1)\)Eck
\[p_{1}=\frac{2m-1}{2}.\frac{2m-2.2m-3\ldots m+1.m}{1.2\ldots m-2.m-1}-2^{2m-3}.\]
Eliminirt man nun aus den Ausdrücken für \(p\) und \(p_{1}\) das eine Mal die Binomial-Coefficienten, das andere Mal die Potenzen der 2, so erhält man folgende zwei recurrirende Bestimmungen:
\[\begin{gathered}mp-2(2m+1)p_{1}=2^{2m-2},\\ p-4p_{1}=\frac{2m-1.2m-2\ldots m+1}{1.2\ldots m-1},\end{gathered}\]
wonach
\[\begin{gathered}7=\frac{1}{2}(10.1+4)=4.1+3,\\ 38=\frac{1}{3}(14.7+4^{2})=4.7+\frac{5.4}{1.2},\\ 187=\frac{1}{4}(18.38+4^{3})=4.38+\frac{7.6.5}{1.2.3},\\ 874=\frac{1}{5}(22.187+4^{4})=4.187+\frac{9.8.7.6}{1.2.3.4},\end{gathered}\]
u. s. w. Noch fliesst hieraus, dass \(p:p_{1}>4:1\), d. h. dass jede folgende Zahl grösser als das Vierfache der vorhergehenden ist. In der That sind die Exponenten des Verhältnisses \(p:p_{1}\) der Reihe nach:
\[\begin{gathered}\frac{7}{1}=7,\quad\frac{38}{7}=5\frac{3}{7},\\ \frac{187}{38}=4\frac{35}{38},\quad\frac{874}{187}=4\frac{126}{187},\quad\frac{3958}{874}=4\frac{231}{437},\end{gathered}\]
etc. Auch lässt sich zeigen, dass diese Ueberschüsse der Exponenten über 4 immer kleiner und über jede angebbare Grenze kleiner werden, je weiter man in der Reihe fortgeht.

\NFolio{MB1}{430}Was nun den Grad der Gleichung für ein gerades Vieleck angeht, so ist zuerst einleuchtend, dass die Gleichungen für das \(2m\)Eck der einen und anderen Classe von gleichem Grade sein müssen, indem jede dieser zwei Gleichungen in die andere durch blosse Veränderung des Vorzeichens irgend eines der Elemente übergeht. Sodann lässt sich zeigen, dass diese zwei Gleichungen für das \(2m\)Eck von demselben Grade, als die Gleichung für das nächst niedrigere ungerade \((2m-1)\)Eck, sind.

Um diesen Satz zuerst an der Gleichung für das Viereck zu erläutern, so ist die Gleichung IV), wenn man darin den Sinus des letzten Bogens \(\delta\) schon rational darstellt:
\[\begin{gathered}0=[\sin(\alpha+\beta+\gamma)-\sin\delta][\sin(-\alpha+\beta+\gamma)+\sin\delta]\\ \times[\sin(\alpha-\beta+\gamma)+\sin\delta][\sin(\alpha+\beta-\gamma)+\sin\delta].\end{gathered}\]
Von der hieraus abzuleitenden rationalen Gleichung zwischen \(a\), \(b\), \(c\), \(d\) wollen wir nun, eben so wie vorhin, das Glied von der niedrigsten und das von der höchsten Dimension zu bestimmen suchen. Zu diesem Zweck wird in beiden Fällen für \(\sin\delta\) nur \(d\) zu substituiren sein. Dagegen wird man die übrigen Sinus \(\sin(\pm\alpha\pm\ldots)\), wie oben beim Dreieck, das eine Mal nach aufsteigenden, das andere Mal nach absteigenden Potenzen von \(a\), \(b\), \(c\) zu entwickeln, und von beiden Entwickelungen nur die Anfangsglieder beizubehalten haben. Substituirt man daher die beim Dreieck für diese Glieder gefundenen Werthe, so ergiebt sich in der Gleichung des Vierecks das Glied von der niedrigsten Dimension
\[=(a+b+c-d)(-a+b+c+d)(a-b+c+d)(a+b-c+d),\]
und das Glied von der höchsten:
\[=(-4abc-d)\left(\frac{bc}{a}+d\right)\left(\frac{ac}{b}+d\right)\left(\frac{ab}{c}+d\right),\]
welches sich, wenn man im ersten Factor das einfache \(d\) gegen das Product \(abc\), wie erforderlich, weglässt, auf
\[-4(bc+ad)(ac+bd)(ab+cd)\]
reducirt. Da nun letzteres Glied nur um zwei Dimensionen höher als das erstere ist, und die Gleichungen für die geraden sowohl als für die ungeraden Vielecke nur gerade Potenzen von \(r\) enthalten können, so wird letzteres Glied, mit Hinzufügung des ersteren, durch \(r^{2}\) noch multiplicirten Gliedes, gleich 0 gesetzt, die Gleichung für das Viereck sein; vollkommen so, wie sie bereits oben auf anderem Wege gefunden wurde.

Wenden wir dieselbe Verfahrungsart auf die Gleichung VI) für das Sechseck der ersten Classe an, so verwandelt sich das darin \NFolio{MB1}{431}gleich 0 gesetzte Product von 32 Factoren, wenn man dasselbe nach dem Sinus des letzten Bogens \(\zeta\) rational darstellt, und deshalb je einen Sinus mit einem Cosinus multiplicirt, in ein Product aus 16 Factoren von der Form
\[\sin(\pm\alpha\pm\beta\pm\ldots\pm\varepsilon)\pm\sin\zeta,\]
wobei \(\sin\zeta\) das Vorzeichen \(+\) oder \(-\) erhält, nachdem in
\[\sin(\pm\alpha\pm\ldots)\]
die Anzahl der positiven Bogen, die ich immer grösser annehme als die Anzahl der negativen, gerade oder ungerade ist. Zu demselben Producte wird man daher auch gelangen, wenn man in der rational gemachten Gleichung V) für das Fünfeck, zu jedem der 16 Sinusfactoren noch \(\sin\zeta\) mit \(+\) oder \(-\) nach der eben gegebenen Vorschrift hinzufügt, so dass sich die Gleichung VI) auch unter folgender Form darstellen lässt:
\[\begin{gathered}{}[\sin(\alpha+\beta+\ldots+\varepsilon)-\sin\zeta]\Sigma[\sin(-\alpha+\beta+\ldots)+\sin\zeta]\\ \times\Sigma[\sin(-\alpha-\beta+\gamma+\ldots)-\sin\zeta]=0.\end{gathered}\]
Denn man sieht leicht, dass die zwei Factoren von der Form
\[\cos\frac{1}{2}(\pm\alpha\pm\ldots\pm\zeta)\text{ und }\sin\frac{1}{2}(\pm\alpha\pm\ldots\pm\zeta),\]
in welche jeder dieser 16 Factoren aufgelöst werden kann, unter den 32 Factoren von VI) vorkommen müssen, so wie auch, dass man unter den 32 aus dieser Lösung entstehenden Factoren keine zwei einander gleich bekommt.

Indem man nun die Gleichung VI) in ihrer gegenwärtigen Form, eben so wie im Vorigen die Gleichung V), zur Erforschung des Grades der Gleichung für das Sechseck anwendet, so wird offenbar durch das Hinzutreten von \(\sin\zeta\), wofür man jetzt \(f\) zu setzen hat, die Dimension des ersten Gliedes in der Entwickelung von
\[\sin(\pm\alpha\pm\ldots)\]
sei es nach aufsteigenden oder absteigenden Potenzen von \(a\), \(b\), \(c\), \(\ldots\) nicht geändert. Ist nämlich in dem einen, wie in dem anderen Falle dieses erste Glied von \(\sin(\pm\alpha\pm\ldots)\) nur von der ersten Dimension, so wird man \(\pm f\), weil es dieselbe Dimension hat, hinzusetzen müssen. Gehört aber das Glied einer höheren Dimension an, so fällt \(f\) gegen dasselbe weg. Es muss folglich auch in der Entwickelung des ganzen Productes für das Sechseck die niedrigste und höchste Dimension mit der niedrigsten und höchsten Dimension des Ausdruckes, welcher aus der Entwickelung des Products für das Fünfeck entspringt, einerlei sein, und es wird folglich auch in der Gleichung für das Sechseck \(r^{2}\) zu demselben Grade als in der Gleichung für das Fünfeck steigen.

\NFolio{MB1}{432}Von den beiden äussersten Gliedern in der Gleichung für das Sechseck der ersten Classe findet sich auf diese Weise das eine
\[\Sigma(-a+b+c+d+e+f)\Sigma(-a-b+c+d+e-f)r^{14},\]
wo das erste \(\Sigma\) 6 Factoren in sich fasst; die Anzahl der Factoren beim zweiten \(\Sigma\), wo drei Elemente, und darunter immer ein und dasselbe, hier \(f\), negativ zu nehmen sind, ist
\[=\frac{5.4}{1.2}=\frac{1}{2}.\frac{6.5.4}{1.2.3}=10.\]
Das andere äusserste Glied ist:
\[\begin{gathered}16abcde\sum\left(-\frac{4bcde}{a}\right)\sum\left(\frac{cde}{ab}-f\right)\\ =16abcde(-4^{5}a^{3}b^{3}\ldots e^{3})\sum\left(\frac{cde-abf}{ab}\right)\\ =-2^{14}(cde-abf)(bde-acf)(bce-adf)(bcd-aef)(ade-bcf)\\ \times(ace-bdf)(acd-bef)(abe-cdf)(abd-cef)(abc-def),\end{gathered}\]
wo \(f\) immer in dem negativen Theile jedes Factors vorkommt, so wie in dem zweiten \(\Sigma\) des ersteren Gliedes \(f\) immer negativ zu nehmen war. Man sieht aber bald, dass sich weder das eine noch das andere Glied ändert, wenn man statt \(f\) irgend ein anderes der 6 Elemente dieser Bedingung unterwirft, dass mithin beide Glieder nach allen 6 Elementen, wie gehörig, symmetrisch sind.

Die Gleichung für das Sechseck der ersten und folglich auch der zweiten Classe ist daher nach \(r^{2}\), eben so wie die Gleichung für das Fünfeck, vom siebenten Grade; und es können mithin unter der Voraussetzung, dass alle Wurzeln möglich und verschieden von einander sind, mit den 6 gegebenen Seiten in 14 verschiedene Kreise Sechsecke gezeichnet werden, von denen die eine Hälfte der einen, die andere Hälfte der anderen Classe angehört.

Auf eben die Art wird nun auch jede der beiden Gleichungen für das Achteck mit der Gleichung für das Siebeneck von einerlei Grade, vom 38., sein, u. s. w. bei mehrseitigen geraden Vielecken. Denn eben so, wie vorhin aus der trigonometrischen Gleichung für das Fünfeck die trigonometrische Gleichung des Sechsecks durch blosses Anfügen von \(\pm\sin\zeta\) zu den einzelnen Factoren der ersteren Gleichung abgeleitet wurde, und durch dieses Anfügen die Dimensionen der beiden äussersten Glieder in der Gleichung des Fünfecks nicht verändert wurden, so wird man denselben Schluss auch von jedem anderen ungeraden Vieleck auf das nächstfolgende gerade machen können.

\ShortRule
\NFolio{MB1}{433}Wir kommen nunmehr zu dem letzten Theile unserer Untersuchung, zu der Bestimmung der \Sp{Fläche} eines in einen Kreis beschriebenen Vielecks aus den gegebenen Seiten. Man denke sich aus dem Mittelpuncte des Kreises nach allen Spitzen des Vielecks Radien gezogen, so wird dadurch die Fläche des Vielecks in ebenso viele gleichschenkelige Dreiecke zerlegt, welche den Mittelpunct des Kreises zur gemeinschaftlichen Spitze und die Seiten des Vielecks zu Grundlinien haben. Da jeder der Schenkel dieser Dreiecke \(=r\) und die Winkel an den Spitzen derselben in ihrer Folge \(=2\alpha\), \(2\beta\), \(\ldots\) sind, so sind die Flächen der Dreiecke \(=\frac{1}{2}r^{2}\sin 2\alpha\), \(\frac{1}{2}r^{2}\sin 2\beta\), \(\ldots\), mithin, wenn man durch \(F\) die Fläche des Vielecks bezeichnet:
\[2F=r^{2}(\sin 2\alpha+\sin 2\beta+\ldots),\]
und es kommt nun darauf an, aus dieser Gleichung, aus der Gleichung für das Vieleck zwischen \(r\), \(a\), \(b\), \(c\), \(\ldots\) und aus den Gleichungen \(r\sin\alpha=a\), \(r\sin\beta=b\), etc. die Grössen \(r\), \(\alpha\), \(\beta\), \(\ldots\) zu eliminiren, um somit eine Gleichung zwischen \(F\), \(a\), \(b\), \(c\), \(\ldots\) zu erhalten.

Bevor wir aber diese Operationen selbst vornehmen, wird es nöthig sein, uns über die Bedeutung der Vielecksfläche vollkommen zu verständigen. Da nämlich die meisten der hier vorkommenden Vielecke von solcher Beschaffenheit sind, dass zwei oder mehrere oder auch alle Seiten sich innerhalb ihrer Endpuncte schneiden, so fragt es sich, was dann unter dem Werthe der Vielecksfläche zu verstehen sei, und ob auch in diesen Fällen die oben gegebene Formel, wobei wir uns stillschweigend ein gewöhnliches Vieleck ohne dergleichen Durchschnittspuncte dachten, angewendet werden könne.

Eine gerade Linie von veränderlicher Länge sei mit dem einen ihrer Endpuncte im Mittelpuncte des Kreises fest, während der andere Endpunct den Perimeter des Vielecks durchlaufe. Die hiermit von der Linie überstrichene Fläche, indem man die mit entgegengesetzter Bewegung beschriebenen Theile mit entgegengesetzten Zeichen nimmt, ist der Flächeninhalt des Vielecks. Sind daher \(A\), \(B\), \(C\) drei auf einander folgende Spitzen im Perimeter und \(Z\) der Mittelpunct des Kreises, so werden, indem der bewegliche Endpunct der Linie von \(A\) bis \(B\) und von \(B\) bis \(C\) geradlinig fortgeht, von der Linie selbst die Dreiecke \(ZAB\) und \(ZBC\) beschrieben, und diese sind, jener Erklärung zufolge, mit einerlei oder verschiedenen Zeichen zu verbinden, nachdem der Mittelpunct \(Z\) innerhalb oder ausserhalb des Winkels \(ABC\) liegt. Geht die eine Seite \(BC\) durch \(Z\) selbst, so ist das ihr zugehörige Dreieck \(ZBC=0\).

\NFolio{MB1}{434}Hiermit ist nun auch die obige Formel für \(F\) im Einklange. Denn die Zeichen der Dreiecksflächen \(\frac{1}{2}r^{2}\sin 2\alpha\), und \(\frac{1}{2}r^{2}\sin 2\beta\) richten sich nach den Zeichen von \(2\alpha\) und \(2\beta\)\Sic{117}. Diese sind aber einerlei, wenn \(2\alpha=\) Bogen \(AB\) und \(2\beta=BC\) zugleich grösser oder zugleich kleiner als \(180^{\circ}\) sind; sie sind verschieden, wenn von den Bogen \(AB\) und \(BC\) der eine grösser, der andere kleiner als \(180^{\circ}\) ist; womit, wie man leicht sieht, die vorhin bemerkte Lage von \(Z\) gegen den Winkel \(ABC\) ganz übereinstimmt.

Um jetzt zur Entwickelung der Gleichung zwischen \(F\), \(a\), \(b\), \(\ldots\) überzugehen, so übersieht man leicht, dass diese Gleichung, wenn die Gleichung zwischen \(r^{2}\), \(a\), \(b\), \(\ldots\) nach \(r^{2}\) vom \(p\)ten Grade ist, ebenfalls \(p\) verschiedene Werthe für \(F\) angeben muss, indem jedes in einen anderen Kreis beschriebene Vieleck auch eine andere Fläche haben wird; dass ferner, weil die Fläche ebenso gut negativ als positiv genommen werden kann, die Gleichung nach Potenzen von \(F^{2}\) fortgehen, und mithin nach \(F^{2}\) vom \(p\)ten Grade sein wird.

Ich will nun wenigstens die Möglichkeit darthun, zu dieser Gleichung zu gelangen, und deshalb zuförderst zeigen, dass \(F^{2}\) immer als rationale Function von \(r^{2}\), \(a\), \(b\), \(\ldots\) dargestellt werden kann. Zu dem Ende lasse man \(a\) um \(da\) wachsen, während \(b\), \(c\), \(\ldots\) unverändert bleiben, und suche die daraus für \(r\) entstehende Zunahme \(dr\). Weil immer \(\alpha+\beta+\gamma+\ldots\) einem Vielfachen von \(180^{\circ}\) gleich ist, so hat man:
\[da\Sic{118}+d\beta+d\gamma+\ldots=0.\]
Sodann folgt aus den Gleichungen \(r\sin\alpha=a\), \(r\sin\beta=b\), u. s. w.
\[r\cos\alpha d\alpha+\sin\alpha dr=da,\quad r\cos\beta d\beta+\sin\beta dr=0,\ldots\]
Dividirt man diese Gleichungen resp. durch \(\cos\alpha\), \(\cos\beta\), \(\cos\gamma\), \(\ldots\) und addirt sie hierauf, so kommt, wegen
\[\begin{gathered}d\alpha+d\beta+d\gamma+\ldots=0,\\ (\operatorname{tang}\alpha+\operatorname{tang}\beta+\operatorname{tang}\gamma+\ldots)dr=\frac{da}{\cos\alpha}.\end{gathered}\]
Es ist folglich, weil \(\operatorname{tang}\alpha+\operatorname{tang}\beta+\ldots\) eine symmetrische Function von \(\alpha\), \(\beta\), \(\ldots\) ist, \(\frac{dr}{da}\) umgekehrt proportional mit \(\cos\alpha\), und eben so \(\frac{dr}{db}\), \(\frac{dr}{dc}\), \(\ldots\) mit \(\cos\beta\), \(\cos\gamma\), \(\ldots\)

Diesen Satz, dass die partiellen Differentialquotienten des Halbmessers eines Kreises nach den Seiten eines eingeschriebenen Vielecks im umgekehrten Verhältnisse der Abstände der Seiten vom Mittelpuncte (\(=r\cos\alpha\), \(r\cos\beta\), \(\ldots\)) sind, wollen wir nun benutzen, \NFolio{MB1}{435}um aus dem Ausdrucke für \(F\) die Cosinus von \(\alpha\), \(\beta\), \(\ldots\) wegzuschaffen. Weil \(\frac{1}{2}r^{2}\sin 2\alpha=ra\cos\alpha\) etc., so hat man:
\[\begin{gathered}F^{2}=r^{2}(a\cos\alpha+b\cos\beta+\ldots)^{2}\\ =\left(\frac{a}{\cos\alpha}r^{2}\cos\alpha^{2}+\frac{b}{\cos\beta}r^{2}\cos^{2}\beta+\ldots\right)(a\cos\alpha+b\cos\beta+\ldots);\end{gathered}\]
mithin, weil \(r^{2}\cos^{2}\alpha=r^{2}-a^{2}\), etc., und wenn man \(\frac{dr}{da}=a'\), \(\frac{dr}{db}=b'\), etc. setzt, wo daher
\[\begin{gathered}\frac{1}{a'}:\frac{1}{b'}:\ldots=\cos\alpha:\cos\beta:\ldots:\\ F^{2}=[aa'(r^{2}-a^{2})+bb'(r^{2}-b^{2})+\ldots]\left[\frac{a}{a'}+\frac{b}{b'}+\ldots\right].\end{gathered}\]

Sei jetzt die aus dem Vorigen als bekannt anzunehmende Gleichung zwischen \(r^{2}\), \(a\), \(b\), \(c\), \(\ldots\)
\[0=A+Br^{2}+Cr^{4}+\ldots,\]
wo \(A\), \(B\), \(C\), \(\ldots\) bekannte rationale Functionen von \(a\), \(b\), \(c\), \(\ldots\) sind. Differentiirt man diese Gleichung nach \(a\) und \(r\), so erhält man:
\[0=\frac{dA}{da}+r^{2}\frac{dB}{da}+r^{4}\frac{dC}{da}+\ldots+2Bra'+4Cr^{3}a'+\ldots,\]
und hieraus:
\[ra'=-\frac{\frac{dA}{da}+r^{2}\frac{dB}{da}+r^{4}\frac{dC}{da}+\ldots}{2B+4Cr^{2}+\ldots}\]
und eben so \(rb'\), \(rc'\), \(\ldots\) gleich bekannten rationalen Functionen von \(r^{2}\), \(a\), \(b\), \(c\), \(\ldots\) Substituirt man nun diese Functionen in dem zuletzt erhaltenen Ausdrucke für \(F^{2}\), so bekommt man auch \(F^{2}\) durch eine rationale Function\Sic{119} \(r^{2}\), \(a\), \(b\), \(c\), \(\ldots\) ausgedrückt, wie zu erweisen war.

Werde diese letztere Gleichung für \(F^{2}\) durch
\[F^{2}=\varphi(r^{2},a,b,\ldots)\]
bezeichnet, so ist jetzt noch übrig, aus ihr und der Gleichung
\[0=A+Br^{2}+\ldots\]
\(r^{2}\) zu eliminiren, ein Geschäft, welches ausserdem, dass es überaus weitläufig ist, keine weitere Schwierigkeit hat. Heissen nämlich die \(p\) Werthe, welche in der Gleichung
\[0=A+Br^{2}+\ldots+Pr^{2p}\] \NFolio{MB1}{436}für \(r^{2}\) substituirt, ihr Genüge leisten: \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\), \(\mathfrak{p}\), so sind \(\frac{A}{P}\), \(\frac{B}{P}\), \(\ldots\) bekannte rationale symmetrische Functionen von \(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\), \(\mathfrak{p}\), und jede andere rationale symmetrische Function von \(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\), \(\mathfrak{p}\) lässt sich auf bekannte Weise durch \(\frac{A}{P}\), \(\frac{B}{P}\), \(\ldots\) rational ausdrücken. Die Quadrate der Vielecksflächen aber, die diesen \(p\) verschiedenen Werthen von \(r^{2}\) angehören, sind
\[\varphi(\mathfrak{a},a,b,c,\ldots),\quad\varphi(\mathfrak{b},a,b,c,\ldots),\quad\varphi(\mathfrak{c},a,b,c,\ldots),\ldots\]
und mithin die Gleichung, welche sie alle umfasst:
\[\{F^{2}-\varphi(\mathfrak{a},a,b,c,\ldots)\}\{F^{2}-\varphi(\mathfrak{b},a,b,c,\ldots)\}\ldots=0.\]
Entwickelt man diese Gleichung, so steigt sie nach \(F^{2}\) bis zum \(p\)ten Grade, und kann von \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) offenbar nur symmetrische Functionen enthalten, die man, wie oben bemerkt, auch durch \(\frac{A}{P}\), \(\frac{B}{P}\), \(\ldots\) ausdrücken kann. Thut man dieses, und setzt endlich statt \(A\), \(B\), \(\ldots\), \(P\) ihre Werthe durch \(a\), \(b\), \(\ldots\) ausgedrückt, so erhält man die gesuchte rationale Gleichung für den Flächeninhalt, die nach \(F^{2}\) vom \(p\)ten Grade ist, und in deren Coefficienten nur \(a\), \(b\), \(c\), \(\ldots\) noch vorkommen.

Um diese Methode schliesslich auf das Dreieck anzuwenden, obwohl sich bei diesem und bei dem Viereck im Kreise die Gleichung zwischen den Seiten und der Fläche auf weit kürzeren Wegen finden lässt, so hat man beim Dreieck:
\[0=A+Br^{2},\]
wo
\[\begin{gathered}A=-4a^{2}b^{2}c^{2},\\ B=2(b^{2}c^{2}+c^{2}a^{2}+a^{2}b^{2})-a^{4}-b^{4}-c^{4}=4b^{2}c^{2}-(b^{2}+c^{2}-a^{2})^{2},\end{gathered}\]
folglich
\[\frac{dA}{da}=-8ab^{2}c^{2},\quad\frac{dB}{da}=4a(b^{2}+c^{2}-a^{2})\]
und
\[\begin{gathered}2Bra'=-\frac{dA}{da}-r^{2}\frac{dB}{da}=\frac{1}{B}\left(A\frac{dB}{da}-B\frac{dA}{da}\right)\\ =\frac{8ab^{2}c^{2}}{B}(c^{2}+a^{2}-b^{2})(a^{2}+b^{2}-c^{2}),\end{gathered}\]
wofür man auch setzen kann:
\[\frac{a}{a'}=Qa^{2}(b^{2}+c^{2}-a^{2}),\] \NFolio{MB1}{437}wo \(Q\) eine symmetrische Function von \(a\), \(b\), \(c\) ist. Auf gleiche Art wird sein:
\[\frac{b}{b'}=Qb^{2}(c^{2}+a^{2}-b^{2}),\quad\frac{c}{c'}=Qc^{2}(a^{2}+b^{2}-c^{2}),\]
folglich
\[\frac{a}{a'}+\frac{b}{b'}+\frac{c}{c'}=QB.\]
Sodann ist
\[r^{2}-a^{2}=-\frac{A+a^{2}B}{B}=\frac{a^{2}(b^{2}+c^{2}-a^{2})^{2}}{B},\]
folglich
\[(r^{2}-a^{2})aa'=\frac{a^{2}(b^{2}+c^{2}-a^{2})}{BQ};\]
und eben so
\[(r^{2}-b^{2})bb'=\frac{b^{2}(c^{2}+a^{2}+b^{2})}{BQ}\Sic{120},\]
etc., mithin
\[(r^{2}-a^{2})aa'+(r^{2}-b^{2})bb'+(r^{2}-c^{2})cc'=\frac{B}{BQ}=\frac{1}{Q},\]
und endlich:
\[F^{2}=[(r^{2}-a^{2})aa'+\ldots]\left[\frac{a}{a'}+\ldots\right]=\frac{1}{Q}.QB=B,\]
d. i.
\[F=\sqrt{(a+b+c)(-a+b+c)(a-b+c)(a+b-c)},\]
von welcher Wurzelgrösse der vierte Theil zu nehmen ist, wenn \(a\), \(b\), \(c\) die ganzen Seiten bedeuten.

Noch kann man bemerken, dass der Ausdruck für \(F^{2}\) durch \(r^{2}\), \(a\), \(b\), \(c\), \(\ldots\), \(a'\), \(b'\), \(\ldots\) mit Verzichtung auf dessen symmetrische Form, sich etwas einfacher darstellen lässt. Es ist nämlich:
\[\frac{F}{r\cos\alpha}=a+b\frac{\cos\beta}{\cos\alpha}+c\frac{\cos\gamma}{\cos\alpha}+\ldots=a+b\frac{a'}{b'}+c\frac{a'}{c'}+\ldots,\]
folglich
\[F^{2}=(r^{2}-a^{2})a'^{2}\left(\frac{a}{a'}+\frac{b}{b'}+\frac{c}{c'}+\ldots\right)^{2}.\]

Einige andere Formeln, die bei weiterer Fortsetzung dieser Untersuchungen von Nutzen sein können, sind:
\[\frac{dF}{da}=2r\cos\alpha,\quad\frac{dF}{db}=2r\cos\beta,\]
etc., folglich:
\[\frac{dF}{da}.\frac{dr}{da}=\frac{dF}{db}.\frac{dr}{db}=\text{ etc. }=\frac{2r}{\operatorname{tang}\alpha+\operatorname{tang}\beta+\ldots}.\] \NFolio{MB1}{438}Da endlich \(r\) und \(F\), durch \(a\), \(b\), \(c\), \(\ldots\) ausgedrückt, homogene Functionen dieser Grössen sind, \(r\) von der ersten, \(F\) von der zweiten Dimension, so hat man:
\[\begin{gathered}r=a\frac{dr}{da}+b\frac{dr}{db}+c\frac{dr}{dc}+\ldots,\\ 2F=a\frac{dF}{da}+b\frac{dF}{db}+c\frac{dF}{dc}+\ldots,\end{gathered}\]
wie dies auch schon aus dem Vorigen sich leicht ergiebt.

\selectlanguage{german}\frenchspacing
\UnitStart{5}{No. 5}{5. Kann von zwei dreiseitigen Pyramiden eine jede in Bezug auf die andere um- und eingeschrieben … (1828)}
\Source{\emph{Crelle’s Journal}~3 (1828). \emph{Gesammelte Werke}~I (1885), pp.~439--446}
\PaperTitle{\NFolio{MB1}{439}Kann von zwei dreiseitigen Pyramiden eine jede in Bezug auf die andere um- und eingeschrieben zugleich heissen?}
\Center{[Crelle's Journal 1828 Band 3 p. 273--278.]}
\NFolio{MB1}{441}Dass, wenn ein Dreieck in ein anderes eingeschrieben ist, dasselbe nicht auch um das andere umschrieben sein kann, ist offenbar. Und ebenso scheint es auch durchaus unmöglich, zwei Pyramiden zu construiren, von denen die Spitzen der einen in den Seitenflächen der anderen und umgekehrt die Spitzen der anderen in den Seitenflächen der ersteren liegen. Auch ist diese Forderung in der That unerfüllbar, wenn die Spitzen einer jeden in den Seitenflächen der anderen selbst, nicht in den Erweiterungen derselben begriffen sein sollen, indem dann die eingeschriebene Pyramide immer die kleinere, die umschriebene die grössere ist. Es schwindet aber das Paradoxe der Forderung (bei den Pyramiden, --- nicht bei den Dreiecken), wenn diese Beschränkung aufgehoben wird, und die Spitzen der einen auch in den \Sp{erweiterten} Seitenflächen der anderen liegen können. Heissen nämlich \(A\), \(B\), \(C\), \(D\) die vier Spitzen der einen, und \(F\), \(G\), \(H\), \(I\) die vier Spitzen der anderen Pyramide, so lässt sich darthun, dass die acht hierzu erforderlichen Bedingungen:
\[\begin{array}{rlrl}\text{I)}&A\text{ in }GHI&\text{V)}&F\text{ in }BCD\\ \text{II)}&B\text{ in }HIF&\text{VI)}&G\text{ in }CDA\\ \text{III)}&C\text{ in }IFG&\text{VII)}&H\text{ in }DAB\\ \text{IV)}&D\text{ in }FGH&\text{VIII)}&I\text{ in }ABC\end{array}\]
sehr wohl neben einander bestehen können, und überdies noch, \emph{dass jede dieser acht Bedingungen eine Folge der sieben übrigen ist.}

Es sei mir erlaubt, den Beweis hiervon mit Anwendung meines barycentrischen Calculs zu führen, wo sich die Sache folgendergestalt symmetrisch und einfach behandeln lässt.

\ShortRule
Weil der Schwerpunct dreier Puncte mit ihnen selbst immer in einer Ebene liegt, und weil jeder Punct in einer Ebene als Schwerpunct irgend dreier anderer Puncte der Ebene, die nicht in einer \NFolio{MB1}{442}Geraden liegen, genommen werden kann, so schreibe ich, um die Bedingung I) auszudrücken, wonach \(A\) ein Punct der Ebene \(GHI\) sein soll:
\[\alpha A=aG+a'H+a''I.\]
Hierbei sind nämlich \(a\), \(a'\), \(a''\) die Gewichte, womit die Puncte \(G\), \(H\), \(I\) belastet werden müssen, damit \(A\) der Schwerpunct derselben wird, und \(\alpha=a+a'+a''\) das Gewicht, welches, in \(A\) angebracht, dieselbe Wirkung als die drei einzelnen Gewichte in \(G\), \(H\), \(I\) hervorbringt.

Auf gleiche Art werden die Bedingungen II) III) und IV) durch die Gleichungen
\[\begin{aligned}\beta B&=bH+b'I+b''F,\\ \gamma C&=cI+c'F+c''G,\\ \delta D&=dF+d'G+d''H\end{aligned}\]
ausgedrückt. Sind nun die Puncte \(F\), \(G\), \(H\), \(I\) mit ihren Gewichten oder Coefficienten \(a\), \(a'\), \(a''\), \(b\), \(\ldots\), \(d''\) gegeben, so sind damit auch die Puncte \(A\), \(B\), \(C\), \(D\) bekannt, und es fragt sich jetzt, ob jene Coefficienten sich so bestimmen lassen, dass auch die Bedingungen V)---VIII) erfüllt werden.

Man setze deshalb, weil nach V) \(F\) ein Punct der Ebene \(BCD\) sein soll:
\[\zeta F=f\beta B+f'\gamma C+f''\delta D,\]
wo \(f\), \(f'\), \(f''\) zu bestimmende Coefficienten sind. Substituirt man in dieser Gleichung die Werthe von \(\beta B\), \(\gamma C\), \(\delta D\) aus den vorhergehenden, so kommt, nachdem man gehörig geordnet hat:
\[(\zeta-fb''-f'c'-f''d)F=(f'c''+f''d')G+(f''d''+fb)H+(fb'+f'c)I.\]

Diese Gleichung drückt im Allgemeinen aus, dass \(F\) in der Ebene \(GHI\) liegt, so lange wenigstens, als von den Coefficienten der Puncte \(G\), \(H\), \(I\) nicht jeder einzeln gleich 0 ist, indem, diesen Fall ausgenommen, die Lage von \(F\) gegen \(G\), \(H\), \(I\) in der Ebene dieser Puncte durch die Verhältnisse zwischen den Coefficienten derselben immer bestimmt ist. Da nun \(F\), \(G\), \(H\), \(I\) nicht in einer Ebene liegen, sondern die vier Spitzen einer Pyramide sein sollen, so schliessen wir, dass
\[f'c''+f''d'=0,\quad f''d''+fb=0,\quad fb'+f'c=0;\]
und hieraus ergiebt sich nicht nur das gegenseitige Verhältniss zwischen \(f\), \(f'\), \(f''\), sondern auch nach Elimination dieser Coefficienten die Bedingungsgleichung:
\[\EqKey{or-eq-1911-1}bcd'=-b'c''d'',\tag*{1)}\] \NFolio{MB1}{443}wenn \(F\) in \(BCD\) liegen soll. Auf eben die Weise führen die Bedingungen VI), VII), VIII) zu den Gleichungen:
\[\EqKey{or-eq-1911-2}cda'=-c'd''a'',\tag*{2)}\]
\[\EqKey{or-eq-1911-3}dab'=-d'a''b'',\tag*{3)}\]
\[\EqKey{or-eq-1911-4}abc'=-a'b''c''.\tag*{4)}\]
Es giebt aber das Product sowohl aus der Gleichung \Go{or-eq-1911-1}{1)} in \Go{or-eq-1911-3}{3)}, als auch \Go{or-eq-1911-2}{2)} in \Go{or-eq-1911-4}{4)}:
\[abcd=a''b''c''d'',\]
woraus man ersieht, dass von den vier Gleichungen \Go{or-eq-1911-1}{1)} \(\ldots\) \Go{or-eq-1911-4}{4)} jede eine Folge aus den drei übrigen ist. Sind mithin die Bedingungen I), \(\ldots\) IV), und noch von den Bedingungen V), \(\ldots\) VIII) irgend drei erfüllt, so ist es damit auch die vierte der letzteren, und da durch Vertauschung der beiden Pyramiden auch die Bedingungen I), \(\ldots\) IV) und V), \(\ldots\) VIII) gegenseitig in einander übergehen, so schliessen wir, dass, wenn von allen acht Bedingungen irgend sieben erfüllt sind, damit auch die achte besteht.

\ShortRule
Ist demnach eine Pyramide \(ABCD\) (\Go{or-fig-MB1_443.1}{Fig. 1}) gegeben, so lässt sich eine zweite \(FGHI\), welche der ersteren zugleich ein- und umschrieben ist, etwa folgendergestalt construiren. --- Man lege durch die Spitze \(D\) der Pyramide \(ABCD\) eine Ebene, welche die Kanten \(BC\), \(CA\), \(AB\) in \(A'\), \(B'\), \(C'\) schneide. In dieser Ebene sei nach IV) die Seitenfläche \(FGH\) der Pyramide \(FGHI\) enthalten. Weil nach V) \(F\) zugleich in der Ebene \(BCDA'\) liegen soll, so wird \(F\) irgend \NFolio{MB1}{444}ein Punct der Geraden \(DA'\) sein müssen; und ebenso wird man wegen VI) und VII) \(G\) und \(H\) beliebig in \(DB'\) und \(DC'\) zu nehmen haben. Vermöge I), II), III) ist ferner \(I\) als der gemeinschaftliche Durchschnittspunct der drei Ebenen \(AGH\), \(BHF\), \(CFG\) zu bestimmen, und es ist somit den Bestimmungen I), \(\ldots\) VII) Genüge geschehen. Zufolge des erwiesenen Satzes muss alsdann, wie es VIII) erfordert, \(I\) in der Ebene \(ABC\) liegen.

\Figs{\OneFig{MB1_443.1}{1}}
Statt die drei Ebenen \(AGH\), \(\ldots\) zu legen, kann man zur Bestimmung des Punctes \(I\) auch so verfahren. --- Man ziehe \(GH\), welche die Gerade \(A'B'C'\) in \(F'\) schneide, so ist \(F'\) ein Punct der Ebene \(ABC\), und folglich \(AF'\) der Durchschnitt der Ebenen \(AGH\) und \(ABC\), worin \(I\) liegen muss. Eben so ziehe man \(HF\), \(FG\), welche \(A'B'C'\) in \(G'\), \(H'\) schneiden, und es muss \(I\) auch in \(BG'\), \(CH'\) enthalten sein. Die drei Geraden \(AF'\), \(BG'\), \(CH'\) müssen sich folglich in einem Puncte, nämlich in \(I\), schneiden. Hieraus fliesst zugleich folgender nicht uninteressante Satz:

\emph{\(ABC\), \(FGH\) sind zwei Dreiecke, \(MN\) eine gerade Linie, welche mit jedem der beiden Dreiecke in einer Ebene liegt, also die Durchschnittslinie der beiden Dreiecksebenen, wenn die Dreiecke in verschiedenen Ebenen liegen. Wird nun \(MN\) von den Dreiecksseiten \(BC\), \(CA\), \(AB\), \(GH\), \(HF\), \(FG\), resp. in \(A'\), \(B'\), \(C'\), \(F'\), \(G'\), \(H'\) geschnitten, und begegnen sich \(A'F\), \(B'G\), \(C'H\) in einem Puncte \(D\), so treffen auch \(AF'\), \(BG'\), \(CH'\) in einem Puncte \(I\) zusammen.}

So wie dieser Satz eine Folge des Vorigen ist, so kann man aus ihm auch umgekehrt jene Eigenschaft der Pyramiden selbst herleiten. Es lässt sich aber dieser Satz, unabhängig von dem Vorhergehenden, mit Hilfe eines anderen Theorems (Baryc. Calcul \Go{or-1.3-s291}{§. 291}) und seiner Inverse darthun, wonach, wenn die drei Spitzen eines Dreiecks \(FGH\) mit einem vierten in der Ebene desselben liegenden Puncte \(D\) durch Gerade verbunden werden, und wenn eine beliebige andere Gerade \(MN\) der Ebene von den Seiten des Dreiecks \(GH\), \(HF\), \(FG\) in \(F'\), \(G'\), \(H'\), und von jenen drei Geraden \(DF\), \(DG\), \(DH\) in \(A'\), \(B'\), \(C'\) geschnitten wird, --- das Product aus den drei Verhältnissen
\[(G'A':H'A')(H'B':F'B')(F'C':G'C')=1\]
ist. Denn ebenso muss auch, mit Anwendung der Inverse, weil \(BC\), \(CA\), \(AB\) die Linie \(MN\) in \(A'\), \(B'\), \(C'\) schneiden, und weil \(AF'\), \(BG'\), \(CH'\) in einem Puncte \(I\) zusammen kommen sollen,
\[(B'F':C'F')(C'G':A'G')(A'H':B'H')=1\]
sein. Diese Gleichung ist aber mit der vorigen identisch.

\ShortRule
\NFolio{MB1}{445}\Sp{Zusatz}: Obschon es durchaus unmöglich ist, zwei Dreiecke zu construiren, von denen ein jedes in das andere eingeschrieben und folglich auch um das andere umschrieben ist, so lässt sich doch bei mehrseitigen Vielecken diese Unmöglichkeit nicht ohne vorangegangene nähere Prüfung behaupten.

Seien z. B. \(A\), \(B\), \(C\), \(D\) (\Go{or-fig-MB1_445.2}{Fig. 2}) die auf einander folgenden Spitzen eines ebenen Viereckes; \(a\), \(b\), \(c\), \(d\) vier durch sie resp. gezogene Gerade, so bilden diese ein um \(ABCD\) umschriebenes Viereck, dessen Spitzen die Durchschnitte von \(a\) mit \(b\), von \(b\) mit \(c\), etc., oder, wie ich der Kürze wegen schreiben will, \(ab\), \(bc\), \(cd\), \(da\) sind. Soll nun dieses Viereck zugleich ein eingeschriebenes sein, so muss \(ab\) in einer der Seiten von \(ABCD\), und zwar in \(CD\), liegen, wenn nicht die Seiten des einen Vierecks mit denen des anderen zum Theil zusammenfallen sollen. Ebenso muss \(bc\) in \(DA\), \(cd\) in \(AD\Sic{121}\), \(da\) in \(BC\) liegen. Man denke sich daher die Linien \(a\), \(b\), \(c\), \(d\) resp. um \(A\), \(B\), \(C\), \(D\) sich drehend; \(a\) willkürlich, \(b\) dergestalt, dass der Punct \(ab\) in \(CD\) fortrückt; \(c\) so, dass \(bc\) in \(AD\) und \(d\) so, dass \(cd\) in \(AB\) fortgeht. Der Punct \(ad\) wird alsdann eine Curve beschreiben, und wenn er dabei einmal durch die Gerade \(BC\) geht, so wird das in diesem Momente von den Linien \(a\), \(b\), \(c\), \(d\) gebildete Viereck zugleich ein eingeschriebenes sein.

\Figs{\OneFig{MB1_445.2}{2}}
Um nun die gedachte Curve und ihre vielleicht möglichen Durchschnitte mit \(BC\) zu finden, so setze man zuerst, weil \(D\) mit \(A\), \(B\), \(C\) in einer Ebene liegt:
\[\delta D=\alpha A+\beta B+\gamma C,\]
oder kürzer, wenn man hier und in dem Verfolg der Rechnung für \(\alpha A\), \(\beta B\), \(\gamma C\), \(\delta D\) schlechthin \(A\), \(B\), \(C\), \(-D\) schreibt:
\[A+B+C+D=0.\]
Man bezeichne ferner die Puncte \(ab\), \(bc\), \(cd\), \(da\) mit \(F\), \(G\), \(H\), \(I\) und setze, weil \(F\) in \(CD\) liegen soll:
\[F=C+xD;\]
[oder vielmehr
\[fF=\gamma C-x\delta D,\]
wo
\[f=\gamma-\delta x\] \NFolio{MB1}{446}ist, und \(\gamma\), \(-\delta x\) die Gewichte sind, womit die Puncte \(C\), \(D\) belastet \(F\) zu ihrem Schwerpunct haben. Eben so aber, wie vorhin in \(C\) und \(D\) die Coefficienten \(\gamma\) und \(-\delta\), so wird hier in \(F\) der Coefficient \(f\) mit eingeschlossen gedacht. Dieselbe Bemerkung gilt auch für die in der Folge vorkommenden Buchstaben \(G\), \(H\), \(I\) (Baryc. Calcul \Go{or-1.2-s235}{§. 235} ff.)].

Substituirt man für \(C\) seinen Werth aus der vorhergehenden Gleichung, so kommt:
\[F=-A-B-D+xD\]
und
\[F+B=-A+(x-1)D=G,\]
weil \(G\) der gemeinschaftliche Punct von \(FB\) und \(AD\) ist. Dies giebt weiter:
\[\begin{gathered}G=-A-(x-1)(A+B+C),\\ G+(x-1)C=-xA-(x-1)B=H,\end{gathered}\]
weil \(GC\) und \(AB\) sich in \(H\) schneiden;
\[\begin{gathered}H=-xA+(x-1)(A+C+D)=-A+(x-1)(C+D)\\ =-A+(x-1)D+(x-1)(F-xD),\\ H+(x-1)^{2}D=-A+(x-1)F=I;\end{gathered}\]
als dem Durchschnitte von \(HD\) mit \(AF\);
\[I=B+C+D+(x-1)(C+xD)=B+xC+(1-x+x^{2})D.\]
\(I\) ist also der Schwerpunct der Puncte \(B\), \(C\), \(D\) mit Gewichten, die sich wie
\[1:x:1-x+x^{2}\]
[oder vielmehr wie
\[\beta:\gamma x:-\delta(1-x+x^{2})]\]
zu einander verhalten.

Lässt man nun \(F\) (oder \(ab\)) in der Geraden \(CD\) sich fortbewegen, so erhält \(x\) nach und nach alle möglichen Werthe, und alle die damit sich ergebenden Schwerpuncte \(I\) (oder \(ad\)) liegen in einem Kegelschnitte (B. C. \Go{or-1.1-s130}{§. 130}). Dieser Kegelschnitt kann aber der \(BC\) nicht begegnen, oder, was dasselbe ist, \(I\) kann niemals mit \(B\) und \(C\) in eine Gerade zu liegen kommen, weil der Ausdruck von \(I\) durch \(B\), \(C\), \(D\) sich niemals auf \(B\) und \(C\) allein reduciren kann. Denn für keinen möglichen Werth von \(x\) kann der Coefficient von \(D\), \(1-x+x^{2}=0\) werden.

Es ist folglich auch nicht möglich, dass von zwei Vierecken ein jedes dem anderen zugleich ein- und umschrieben sein sollte. --- Auf Vielecke von mehreren Seiten habe ich die Untersuchung nicht ausgedehnt.

\selectlanguage{german}\frenchspacing
\UnitStart{6}{No. 6}{6. Von den metrischen Relationen im Gebiete der Lineal-Geometrie (1829)}
\Source{\emph{Crelle’s Journal}~4 (1829). \emph{Gesammelte Werke}~I (1885), pp.~447--480}
\PaperTitle{\NFolio{MB1}{447}Von den metrischen Relationen im Gebiete der Lineal-Geometrie.}
\Center{[Crelle's Journal 1829 Band 4 p. 101--139.]}
\NFolio{MB1}{449}Die Geometrie der geraden Linie oder die Lineal-Geometrie, ein Ausdruck, dessen sich zuerst der scharfsinnige \Sp{Lambert}\Fn{\Sp{Lambert}'s freie Perspective 1774, Anmerkungen und Zusätze S. 162.} bedient zu haben scheint, enthält alle diejenigen geometrischen Aufgaben, die sich bloss mit Hülfe des Lineals, ohne Anwendung des Zirkels, lösen lassen, und beschränkt sich eben so nur auf diejenigen Eigenschaften einer Figur, welche aus den Bedingungen hervorgehen, dass drei oder mehrere gewisse Puncte der Figur in einer Geraden liegen, oder dass drei oder mehrere gewisse Gerade sich in einem Puncte schneiden; auf Eigenschaften also, welche eine Figur unverändert beibehält, wie auch ihre Theile die Lage gegen einander ändern mögen, nur dass jede drei oder mehrere Puncte, welche anfangs in einer Geraden lagen, auch fortwährend in einer Geraden bleiben. Die Beziehung, welche zwischen der so geänderten Figur und der anfänglichen stattfindet, habe ich in meinem Barycentrischen Calcul \Sp{Collineationsverwandtschaft} genannt und von ihr im zweiten Abschnitt Cap. 5--8 gehandelt.

Es ist diese Beziehung oder Verwandtschaft, so lange nur von ebenen Figuren die Rede ist, einerlei mit derjenigen, welche zwischen einer ebenen Figur und ihrer perspectivischen Projection auf eine andere Ebene obwaltet. Liegen nämlich drei Puncte der ersteren Figur in einer Geraden, so sind immer auch ihre Projectionen in einer Geraden enthalten, in derjenigen, worin die letztere Ebene von einer durch das Auge und die erstere Gerade gelegten Ebene geschnitten wird. Und umgekehrt lässt sich zeigen, dass von zwei ebenen Figuren, welche in jener Verwandtschaft zu einander stehen, die eine immer als perspectivische Projection der anderen angesehen werden kann. (Bar. Calc. \Go{or-1.2-s230}{§. 230}, Anmerk.) Doch habe ich von dieser an sich sehr fruchtbaren Ansicht in genannter Schrift keinen Gebrauch gemacht, da mir theils der Hülfsbegriff des Augenpunctes \NFolio{MB1}{450}zu fremdartig schien, theils diese Ansicht bei Figuren im Raume nicht füglich mehr anwendbar ist. Ich bin daher a. a. O. von der gegenseitigen Beziehung der Figuren nach der geraden Linie unmittelbar ausgegangen, habe damit die hierher gehörigen Relationen, die graphischen, so wie die metrischen, entwickelt, und habe, was insbesondere die metrischen anlangt, den allgemeinen Charakter derselben, ihre verschiedenen Formen und gegenseitige Abhängigkeit zu bestimmen gesucht.

Da ich mich aber bei diesen Entwickelungen der barycentrischen Rechnung bedient habe, und hierdurch, sowie durch die neuen dabei gebrauchten Ausdrücke, mancher von einem näheren Eingehen in meine Untersuchungen zurückgehalten werden mag, gleichwohl aber die gefundenen Resultate für die Geometrie nicht ohne einigen Werth sein dürften, so hat es mir zweckmässig geschienen, die gedachten Gegenstände im Vorliegenden mittelst der gewöhnlichen Coordinatenmethode, und somit allgemein verständlich, von neuem zu behandeln, und dieses um so mehr, da die lineal-geometrischen Untersuchungen in neuester Zeit, besonders von französischen Mathematikern, mit einer Art Vorliebe betrieben zu werden scheinen.

Ausserdem aber, dass hier nur die gewöhnliche Coordinatenmethode zu Grunde gelegt ist, unterscheidet sich gegenwärtiger Aufsatz von dem, was oben erwähnte Schrift über diese Gegenstände enthält, durch mehrere neu hinzugekommene Bemerkungen, besonders aber durch die am Schlusse aufgestellten metrischen Relationen bei Kegelschnitten, die ich erst neuerdings gefunden habe. Um übrigens diesem Aufsatze einen nicht zu grossen Umfang zu geben, habe ich mich bloss auf ebene Figuren beschränkt. --- Die citirten §§. beziehen sich auf den Barycentrischen Calcul.

\ShortRule
1. Von zwei Ebenen, deren gegenseitige Lage hierbei nicht in Rücksicht kommt, entspreche jedem Puncte der einen Ebene ein Punct in der anderen so, dass für jede drei Puncte der einen Ebene, welche in einer Geraden liegen, die entsprechenden drei Puncte der anderen ebenfalls in einer Geraden enthalten sind; dass folglich, wenn man in der einen Ebene eine Gerade zieht, die den Puncten dieser Geraden in der anderen Ebene entsprechenden Puncte gleichfalls eine Gerade bilden; oder kürzer, dass jeder Geraden in der einen eine Gerade in der anderen, (folglich auch jeder krummen Linie in der einen eine krumme, nicht gerade Linie in der anderen) entspricht.

\NFolio{MB1}{451}2. Um dieses gegenseitige Entsprechen der Puncte beider Ebenen analytisch auszudrücken, ziehe man in jeder derselben zwei sich unter beliebigem Winkel schneidende Coordinatenaxen, und nenne \(x\), \(y\) die Coordinaten irgend eines Punctes der einen Ebene; \(t\), \(u\) die Coordinaten des entsprechenden Punctes der anderen. Hiernach müssen \(t\) sowohl als \(u\) Functionen von \(x\) und \(y\) sein:
\[t=F(x,y),\quad u=G(x,y).\]
Um die Formen dieser Functionen auszumitteln, nehme man an, es sei in der Ebene der \(t\), \(u\) irgend eine gerade Linie gezogen, deren Gleichung:
\[\alpha t+\beta u+\gamma=0.\]
Die Gleichung für die entsprechende Linie in der Ebene der \(x\), \(y\) wird sein:
\[\EqKey{or-eq-1933-1}\alpha F(x,y)+\beta G(x,y)+\gamma=0.\tag*{1)}\]
Da nun diese Linie ebenfalls gerade sein soll, so muss die Gleichung \Go{or-eq-1933-1}{1)}, so wie sie nach \(\alpha\), \(\beta\), \(\gamma\) linear ist, auch nach \(x\) und \(y\) linear sein. Die allgemeinste Form einer solchen Gleichung ist aber:
\[\EqKey{or-eq-1933-2}\alpha(ax+by+c)+\beta(fx+gy+h)+\gamma(x+my+n)=0,\tag*{2)}\]
wo in dem letzten Gliede der Coefficient von \(x\) weggelassen ist, indem man sich mit demselben alle übrigen Coefficienten \(a\), \(b\), \(\ldots\), \(n\) dividirt vorstellen kann. Aus der Identität der Gleichungen \Go{or-eq-1933-1}{1)} und \Go{or-eq-1933-2}{2)} für alle Werthe, welche man den Constanten \(\alpha\), \(\beta\), \(\gamma\) ertheilen mag, folgt aber:
\[\EqKey{or-eq-1933-3}F(x,y)=t=\frac{ax+by+c}{x+my+n},\quad G(x,y)=u=\frac{fx+gy+h}{x+my+n},\tag*{3)}\]
und hiermit sind die Formen der Functionen, welche \(t\) und \(u\) von \(x\), \(y\) sein müssen, vollkommen bestimmt.

3. Drückt man mittelst der Gleichungen \Go{or-eq-1933-3}{3)} umgekehrt \(x\) und \(y\) durch \(t\), \(u\) aus, so wird man Ausdrücke von derselben Form wie die vorigen erhalten, nämlich Brüche, deren Zähler und Nenner lineare Functionen von \(t\) und \(u\), und deren Nenner überdies einander gleich sind; woraus zu schliessen, dass wenn jeder Geraden in der Ebene der \(t\), \(u\) eine Gerade in der Ebene der \(x\), \(y\) entspricht, auch umgekehrt jede Gerade der letzteren Ebene eine Gerade in der ersteren zur entsprechenden Linie hat.

Ebenso erhellet, dass die Gleichungen \Go{or-eq-1933-3}{3)} ihre Form nicht ändern, wenn statt \(x\) und \(y\), oder statt \(t\) und \(u\) Ausdrücke von der Form \(\delta x+\varepsilon y+\zeta\) oder \(\lambda t+\mu u+\nu\) gesetzt werden, d. h. wenn man \NFolio{MB1}{452}statt der anfänglichen Coordinatenaxen beliebige andere Linien zu Axen wählt; wie dies auch schon aus der Natur der Sache folgt.

Aus der Gleichung \Go{or-eq-1933-3}{3)} geht weiter hervor, dass einem in endlicher Entfernung vom Anfangspuncte der Coordinaten gelegenen Puncte der einen Ebene, in der anderen auch ein unendlich entfernter Punct entsprechen kann, und dass einem unendlich entfernten Puncte der einen Ebene im Allgemeinen ein endlich gelegener in der anderen entspricht. Ueberhaupt nämlich werden alle unendlich entfernten Puncte der Ebene \(t\), \(u\) in der Ebene der \(x\), \(y\), durch die Puncte der Geraden vorgestellt, deren Gleichung
\[x+my+n=0\]
ist; und ebenso giebt es eine gewisse Gerade in der Ebene der \(t\), \(u\) von der Beschaffenheit, dass jeder Punct der Ebene der \(x\), \(y\), welcher einem Puncte dieser Geraden entspricht, unendlich fern ist. --- Bei der perspectivischen Projection ist diese Gerade einerlei mit derjenigen, in welcher eine durch das Auge, parallel mit der abzubildenden Ebene, gelegte Ebene die Tafelebene schneidet.

Von zwei oder mehreren Linien, welche mit einander parallel laufen, sind daher die entsprechenden Linien nicht ebenfalls einander parallel, sondern schneiden sich in einem Puncte. Jedem Systeme paralleler Linien in der einen Ebene gehört daher in der anderen Ebene ein Punct zu: der Durchschnittspunct der den Parallelen des jedesmaligen Systems entsprechenden Geraden. Alle diese Puncte aber sind in einer und derselben Geraden enthalten, in der Geraden, deren Puncte den unendlich entfernten Puncten der ersteren Ebene entsprechen.

4. In den zwei Gleichungen \Go{or-eq-1933-3}{3)} kommen acht von einander unabhängige Constanten \(a\), \(b\), \(c\), \(f\), \(g\), \(h\), \(m\), \(n\) vor. Sie lassen sich bestimmen, wenn man von vier Puncten in der einen und den vier ihnen entsprechenden Puncten in der anderen Ebene die Coordinaten kennt. Substituirt man diese der Reihe nach für \(x\), \(y\), \(t\), \(u\) in den Gleichungen \Go{or-eq-1933-3}{3)}, so erhält man 4 solcher Paare von Gleichungen, woraus sich die 8 Constanten, durch die Coordinaten der vier Paare sich entsprechender Puncte ausgedrückt, ableiten lassen. Auch können nunmehr für jeden fünften durch seine Coordinaten gegebenen Punct der einen Ebene die Coordinaten des entsprechenden Punctes in der anderen gefunden werden. Man bemerke nur noch, dass wenn jene Bestimmung der 8 Constanten ausführbar sein soll, von den anfänglichen vier Puncten in der einen, und folglich auch von den vier ihnen entsprechenden in der anderen Ebene keine drei in gerader Linie liegen dürfen.

\NFolio{MB1}{453}Wenn daher die Puncte zweier Ebenen in die jetzt in Rede stehende lineare Beziehung zu einander gesetzt werden sollen, so nehme man irgend 4 Puncte \(A\), \(B\), \(C\), \(D\) in der einen und beliebige 4 Puncte \(A'\), \(B'\), \(C'\), \(D'\) in der anderen Ebene, --- nur dass weder von den 4 ersteren, noch von den 4 letzteren irgend 3 in einer Geraden sind, --- und setze sie einander entsprechend: \(A'\) dem \(A\), \(\ldots\), \(D'\) dem \(D\). Hiermit ist für jeden fünften Punct \(E\) der einen Ebene der Ort des entsprechenden fünften \(E'\) in der anderen vollkommen bestimmt. Zwischen je vier Puncten, --- dies folgt daraus schliesslich --- und den ihnen entsprechenden, wo weder von jenen noch von diesen vier Puncten irgend drei in einer Geraden sind, kann daher eine hierher gehörige metrische Relation noch nicht stattfinden, wohl aber wenn ein fünftes oder mehrere Paare sich entsprechender Puncte hinzu kommen.

5. Um jetzt diese Relationen zu entwickeln, wollen wir von dem speciellen Falle ausgehen, wo die in Betracht zu ziehenden Puncte der einen, und folglich auch die entsprechenden in der anderen Ebene, in gerader Linie liegen. Heissen \(X\), \(X'\), \(X''\), \(\ldots\) die Puncte in der Ebene der \(x\), \(y\), und \(T\), \(T'\), \(T''\), \(\ldots\) die ihnen entsprechenden in der anderen Ebene der \(t\), \(u\). Weil in jeder der beiden Ebenen die Coordinatenaxen nach Willkür gelegt werden können, so werde die Axe der \(x\) durch die Puncte \(X\), \(X'\), \(\ldots\) und die Axe der \(t\) durch die Puncte \(T\), \(T'\), \(\ldots\) gezogen. Seien hiernach die Abscissen von \(X\), \(X'\), \(\ldots\) resp. gleich \(x\), \(x'\), \(\ldots\), und von \(T\), \(T'\), \(\ldots\) resp. gleich \(t\), \(t'\), \(\ldots\), so hat man, weil die Ordinaten (\(y\) und \(u\)) für die einen sowohl als die anderen Puncte null sind, folgende Gleichungen:
\[t=\frac{ax+c}{x+n},\quad t'=\frac{ax'+c}{x'+n},\quad t''=\frac{ax''+c}{x''+n},\]
etc. Da in jeder derselben von den obigen acht Constanten nur noch drei vorkommen, so wird man durch Verbindung irgend vier solcher Gleichungen eine Gleichung zwischen den Abscissen von vier Paaren sich entsprechender Puncte allein erhalten können. Da ferner durch Annahme anderer Anfangspuncte in den Axen der \(x\) und \(t\) jene Gleichungen zwischen \(t\) und \(x\) ihrer Form nach offenbar unverändert bleiben, und nur die darin vorkommenden Constanten \(a\), \(c\), \(n\) andere Werthe erhalten, so wird auch die durch Elimination dieser Constanten hervorgehende Gleichung von den Anfangspuncten der Abscissen unabhängig sein und nur solche Grössen enthalten, wodurch die gegenseitige Lage der Puncte \(X\), \(X'\), \(\ldots\) und \(T\), \(T'\), \(\ldots\) selbst bestimmt wird.

\NFolio{MB1}{454}Liegen daher die in Betracht gezogenen Puncte der einen und folglich auch die entsprechenden Puncte der anderen Ebene in gerader Linie, so wird zwischen je vier Puncten derselben eine metrische Relation obwalten. Die zu ihrer Herleitung erforderliche Elimination von \(a\), \(c\), \(n\) lässt sich durch folgende Rechnung bewerkstelligen. Zuerst hat man:
\[t'-t=\frac{(an-c)(x'-x)}{(x+n)(x'+n)},\quad t''-t'=\frac{(an-c)(x''-x')}{(x'+n)(x''+n)},\]
und daher
\[\frac{t'-t}{t''-t'}=\frac{x''+n}{x+n}.\frac{x'-x}{x''-x'},\]
und ebenso
\[\frac{t'''-t}{t''-t'''}=\frac{x''+n}{x+n}.\frac{x'''-x}{x''-x'''},\]
folglich
\[\frac{t'-t}{t''-t'}:\frac{t'''-t}{t''-t'''}=\frac{x'-x}{x''-x'}:\frac{x'''-x}{x''-x'''}.\]

Ist nun \(M\) der Anfangspunct in der Axe der \(t\), so hat man \(t=MT\), \(t'=MT'\), \(t''=MT''\), etc., von welchen Linien je zwei, wie \(MT\) und \(MT'\), einerlei oder entgegengesetzte Zeichen haben, je nachdem die Puncte \(T\) und \(T'\) auf einerlei oder verschiedenen Seiten von \(M\) liegen. Hierdurch wird \(t'-t=TT'\), \(t''-t'=T'T''\), etc., von denen man daher wiederum je zwei, wie \(TT'\) und \(T'T''\), mit einerlei oder verschiedenen Zeichen zu nehmen hat, je nachdem die durch die Stellung der Buchstaben zugleich angedeuteten Richtungen, von \(T\) nach \(T'\) und von \(T'\) nach \(T''\), in der Axe der \(t\) einerlei oder entgegengesetzt sind. Auf gleiche Art ist \(x'-x=XX'\), etc. in der Axe der \(x\); die gefundene Proportion aber erhält die Gestalt:
\[\frac{TT'}{T'T''}:\frac{TT'''}{T'''T''}=\frac{XX'}{X'X''}:\frac{XX'''}{X'''X''}.\]

6. Für drei Puncte \(A\), \(B\), \(C\) der einen Ebene, welche in einer Geraden liegen, können daher, --- so lange noch keine anderen Paare sich entsprechender Puncte angenommen worden, --- die entsprechenden Puncte \(A'\), \(B'\), \(C'\) in der anderen Ebene nach Belieben gewählt werden, nur dass sie ebenfalls in einer Geraden sind. Für jeden vierten Punct \(D\) in der Geraden \(ABC\) ist alsdann der entsprechende Punct \(D'\) in der Geraden \(A'B'C'\) durch die Proportion bestimmt:
\[\frac{AB}{BC}:\frac{AD}{DC}=\frac{A'B'}{B'C'}:\frac{A'D'}{D'C'};\] \NFolio{MB1}{455}wo nur die vorigen \(T\), \(T'\), \(X\), \(X'\), mit \(A\), \(B\), \(\ldots\), \(A'\), \(B'\), \(\ldots\) vertauscht sind.

Das erste Glied \(\frac{AB}{BC}\) ist, wie aus dem vorhin Gesagten erhellt, positiv oder negativ, nachdem \(B\) zwischen oder ausserhalb \(A\) und \(C\) liegt, und drückt das Verhältniss aus, nach welchem die Linie \(AC\) im Puncte \(B\) geschnitten wird. Dasselbe ist auch auf die übrigen Glieder der Proportion anzuwenden.

Das Verhältniss \(\frac{AB}{BC}:\frac{AD}{DC}\) ist daher nichts anderes, als das Verhältniss zwischen den Verhältnissen, nach welchen die Gerade \(AC\) das eine Mal in \(B\) und das andere Mal in \(D\) geschnitten wird. Ein solches aus vier Puncten in einer Geraden sich bildende Verhältniss habe ich (\Go{or-1.2-s182}{§. 182}) \Sp{Doppelschnittsverhältniss} genannt.

Da, wie die Folge zeigen wird, \Sp{alle} bei der Linealgeometrie vorkommenden metrischen Relationen aus Doppelschnittsverhältnissen zusammengesetzt sind, oder sich doch auf solche zurückführen lassen, so sah ich mich zur Einführung einer abgekürzten Schreibart veranlasst. Zu dem Ende drückte ich ein Doppelschnittsverhältniss bloss dadurch aus, dass ich die vier Puncte, als den ersten und zweiten Grenzpunct der geschnittenen Linie, den ersten und zweiten Schneidepunct in der genannten Ordnung nebeneinander setzte, sie durch Commata unterschied und mit Haken einschloss (\Go{or-1.2-s183}{§. 183}) und hiernach das vorige Doppelschnittsverhältniss also darstellte: \((A,\penalty300  C,\penalty300  B,\penalty300  D)\).

Das einfachste Beispiel eines Doppelschnittsverhältnisses giebt die bekannte harmonische Theilung. Eine Linie \(AB\) wird in \(C\) und \(D\) harmonisch getheilt, wenn sie in \(C\) und \(D\) nach gleichen Verhältnissen getheilt wird, nur dass die Exponenten dieser Verhältnisse entgegengesetzte Zeichen haben, dass mithin von den zwei Puncten \(C\) und \(D\) der eine innerhalb, der andere ausserhalb \(A\) und \(B\) liegt; also in Zeichen, wenn
\[AC:CB=-(AD:DB),\]
d. i.
\[\frac{AC}{CB}:\frac{AD}{DB}=-1;\]
oder, nach der kürzeren Schreibart, wenn
\[(A, B, C, D)=-1.\]

7. Das in Nr. 5 erhaltene Resultat können wir jetzt kürzlich so ausdrücken: \emph{Jedes Doppelschnittsverhältniss zwischen vier Puncten einer Geraden in der einen Ebene ist dem aus den entsprechenden} \NFolio{MB1}{456}\emph{Puncten der anderen gebildeten Doppelschnittsverhältnisse gleich.} Haben daher \(A\), \(B\), \(\ldots\), \(A'\), \(B'\), \(\ldots\) dieselbe Bedeutung wie in Nr. 6, so ist:
\[(A, B, C, D)=(A', B', C', D').\]
Hiermit kann, wie schon dort bemerkt wurde, wenn von diesen 8 Puncten 7 gegeben sind, der 8te gefunden werden. Auf eben diese Art muss nun auch sein:
\[(A, C, B, D)=(A', C', B', D'), \quad B, A, C, D)=(B', A', C', D)\Sic{122},\]
etc., wie auch die Buchstaben in jedem der zwei einander gleichen Doppelschnittsverhältnisse miteinander vertauscht werden, wenn es nur in beiden auf gleiche Art geschieht. Da aber hierdurch keine neuen Bestimmungen für den achten Punct hervorgehen können, so müssen die Doppelschnittsverhältnisse \((A,\penalty300  B,\penalty300  C,\penalty300  D)\), \((B,\penalty300  A,\penalty300  C,\penalty300  D)\), etc. und wie auch sonst noch die vier Elemente \(A\), \(..\), \(D\) permutirt werden mögen, insgesammt Functionen von \((A,\penalty300  B,\penalty300  C,\penalty300  D)\), also auch von einander abhängig sein. Und in der That findet sich leicht, dass, wenn man \((A,\penalty300  B,\penalty300  C,\penalty300  D)=a\) setzt:
\[(B, A, C, D)=\frac{1}{a}, \tag*{I)}\]
\[(A, C, B, D)=1-a, \tag*{II)}\]
\[(A, B, D, C)=\frac{1}{a} \tag*{III)}\]
ist, woraus man alle übrigen Permutationen berechnen kann. Denn von irgend einer der 24 Permutationen, welche aus 4 Elementen sich bilden lassen, kann man schrittweise zu jeder anderen von ihnen gelangen, indem man nach und nach bald die zwei ersten, bald die zwei mittleren, bald die zwei letzten Elemente mit einander vertauscht. Durch Vertauschung der zwei ersten I) oder der zwei letzten III) erhält man aber den reciproken Werth des vorhergehenden, und durch Vertauschung der zwei mittleren Elemente II) die Ergänzung des vorhergehenden Werthes zur Einheit. Auf diese Weise ergiebt sich, dass jedes der 24 Doppelschnittsverhältnisse, welche sich aus den vier Puncten bilden lassen, einen der 6 Werthe hat:
\[\text{1)}\quad a, \quad \text{2)}\quad \frac{1}{a}, \quad \text{3)}\quad \frac{a-1}{a}, \quad \text{4)}\quad \frac{a}{a-1}, \quad \text{5)}\quad \frac{1}{1-a}, \quad \text{6)}\quad 1-a,\]
(\Go{or-1.2-s184}{§. 184}).

NB. Setzt man diese 6 Werthe in ihrer Folge \(=a\), \(b\), \(c\), \(d\), \(e\), \(f\), so ist:
\[ab=cd=ef=1 \quad\text{ und }\quad b+c=d+e=f+a=1.\] \NFolio{MB1}{457}Eine unendliche Reihe, deren erstes Glied \(=a\), und wo das Product aus jedem ungeraden Gliede in das nächstfolgende gerade gleich 1, so wie die Summe jedes geraden Gliedes und des nächstfolgenden ungeraden \(=1\) sein sollte, würde daher nichts anderes, als eine continuirliche Wiederholung jener 6 Werthe \(a\), \(\frac{1}{a}\), \(\ldots\), \(1-a\) sein.

8. Um, wenn die Puncte \(A\), \(B\), \(C\), \(D\) einer Geraden \(a\), und von den entsprechenden Puncten \(A'\), \(B'\), \(\ldots\) der entsprechenden Geraden \(a'\) drei Puncte \(A'\), \(B'\), \(C'\) gegeben sind, den vierten \(D'\) zu finden, kann man sich folgender einfachen Construction bedienen.

Man setze die Linien \(a\) und \(a'\) (\Go{or-fig-MB1_457.1}{Fig. 1}) unter einem beliebigen Winkel an einander, so dass die Puncte \(A\) und \(A'\) zusammenfallen. Hierauf ziehe man \(BB'\) und \(CC'\), welche sich in \(O\) schneiden, so ist der Durchschnitt von \(OD\) mit \(a'\) der gesuchte Punct \(D'\).

\Figs{\OneFig{MB1_457.1}{1}}
Um die Richtigkeit dieses Verfahrens zu beweisen, ist nur darzuthun, dass
\[(A', B', C', D')=(A, B, C, D).\]
Man denke sich zu dem Ende eine der eben construirten Figur entsprechende gezeichnet; die den Puncten \(A\), \(B\), \(\ldots\), \(B'\), \(\ldots\), \(O\) entsprechenden seien darin \(\alpha\), \(\beta\), \(\ldots\), \(\beta'\), \(\ldots\), \(o\), und daher
\[(\alpha, \beta, \gamma, \delta)=(A, B, C, D), \quad (\alpha, \beta', \gamma', \delta')=(A, B', C', D').\]
Werde nun, was immer geschehen kann (Nr. 3), der Punct \(O\Sic{123}\) unendlich entfernt angenommen, so sind \(\beta\beta'\), \(\gamma\gamma'\), \(\delta\delta'\) mit einander parallel, und es verhält sich
\[\alpha\gamma:\gamma\beta=\alpha\gamma':\gamma'\beta', \quad \alpha\delta:\delta\beta=\alpha\delta':\delta'\beta'.\]
Mithin ist
\[(\alpha, \beta, \gamma, \delta)=(\alpha, \beta', \gamma', \delta'),\]
also auch
\[(A, B, C, D)=(A, B', C', D').\]

\NFolio{MB1}{458}9. Seien jetzt in der Geraden \(AB\) ausser den vier Puncten \(A\), \(..\), \(D\) noch mehrere andere, \(E\), \(F\), \(G\), \(\ldots\) gegeben. Die ihnen entsprechenden in der Geraden \(A'B'\) heissen \(E'\), \(F'\), \(G'\), \(\ldots\). So wie nun nach willkürlicher Annahme von \(A'\), \(B'\), \(C'\), der Punct \(D'\) durch die Gleichheit der Doppelschnittsverhältnisse
\[(A, B, C, D)=(A', B', C', D')=d\]
bestimmt wurde (Nr. 6), so werden auch die übrigen Puncte \(E'\), \(F'\), \(G'\), \(\ldots\) mittelst der Gleichungen
\[\begin{aligned} (A, B, C, E)&=(A', B', C', E')=e, \\ (A, B, C, F)&=(A', B', C', F')=f, \end{aligned}\]
u. s. w., sich finden lassen, und es werden nach verrichteter Construction auch je zwei andere Doppelschnittsverhältnisse zwischen sich entsprechenden Puncten, z. B.:
\[(B, C, E, F) \text{ und } (B', C', E', F')\]
einander gleich sein, jedes derselben gleich \(x\). Da nun zur Construction des Systems der Puncte \(A'\), \(B'\), \(\ldots\) \(E'\), \(F'\), \(\ldots\), wegen der Willkürlichkeit der Bestimmung der drei ersten, auch schon die Kenntniss der Exponenten \(d\), \(e\), \(f\), \(\ldots\) hinreicht, und sich alsdann aus der Construction der Werth von \(x\) selbst ergiebt, so muss \(x\) eine Function von \(d\), \(e\), \(f\), \(\ldots\) sein. Hat man also ein System von \(m\) Puncten \(A\), \(B\), \(C\), \(D\), \(\ldots\) in einer geraden Linie, so ist von den \(m-3\) Doppelschnittsverhältnissen \(d\), \(e\), \(f\), \(\ldots\), welche die drei ersten Puncte \(A\), \(B\), \(C\) mit jedem der \(m-3\) übrigen bilden, jedes andere Doppelschnittsverhältniss \(x\) des Systems eine Function. Denkt man sich daher alle möglichen Doppelschnittsverhältnisse von den \(m\) Puncten als Functionen dieser \(m-3\) Grössen \(d\), \(e\), \(f\), \(\ldots\) ausgedrückt, so kann man, wenn irgend \(m-3\) von einander unabhängige dieser Doppelschnittsverhältnisse gegeben sind, daraus die Werthe von \(d\), \(e\), \(f\), \(\ldots\) und somit den Werth jedes anderen Doppelschnittsverhältnisses finden. Also:

\emph{Aus irgend \(m-3\) von einander unabhängigen Doppelschnittsverhältnissen eines Systems von \(m\) Puncten in einer geraden Linie kann jedes andere Doppelschnittsverhältniss dieses Systems gefunden werden.} (\Go{or-1.2-s187}{§. 187}.)

So findet sich, wenn bei den fünf Puncten \(A\), \(\ldots\), \(E\) die zwei Doppelschnittsverhältnisse
\[(A, B, C, D)=p \text{ und } (B, C, D, E)=q\]
gegeben sind, jedes dritte als Function von \(p\) und \(q\), z. B.:
\[(A, E, B, D)=(1-p)(1-q).\]

\NFolio{MB1}{459}10. Die durch die Gleichheit der Doppelschnittsverhältnisse ausgedrückte Relation zwischen zwei Systemen von Puncten in geraden Linien lässt sich auch noch auf eine andere merkwürdige Art darstellen. --- Man hat:
\[d=(A, B, C, D)=\frac{AC}{CB}:\frac{AD}{DB},\]
und daher
\[AD.CB.d=AC.DB,\]
oder
\[AD(AB-AC)d=AC(AB-AD),\]
und wenn man mit \(AB.AC.AD\) dividirt:
\[\frac{1-d}{AB}+\frac{d}{AC}=\frac{1}{AD},\]
und wenn man noch \(1-d:d=\beta:\gamma\) setzt:
\[\frac{\beta}{AB}+\frac{\gamma}{AC}=\frac{\beta+\gamma}{AD}, \tag*{\emph{a})}\]
so wie umgekehrt hieraus die Gleichung
\[(A, B, C, D)=d=\frac{\gamma}{\beta+\gamma},\]
und hieraus weiter die Gleichung
\[(A', B', C', D')=\frac{\gamma}{\beta+\gamma}\]
folgt. Besteht daher zwischen den Abschnitten \(AB\), \(AC\), \(AD\) die Relation \emph{a}), so muss auch für die entsprechenden Abschnitte \(A'B'\), etc.
\[\frac{\beta}{A'B'}+\frac{\gamma}{A'C'}=\frac{\beta+\gamma}{A'D'} \tag*{\emph{a}\('\))}\]
sein; d. h. ist \(AD\) das harmonische Mittel von \(AB\) und \(AC\) für die Coefficienten \(\beta\) und \(\gamma\), so ist es auch \(A'D'\) von \(A'B'\) und \(A'C'\) für dieselben Coefficienten.

Dass diese Relation auf jede grössere Zahl von Paaren sich entsprechender Puncte in geraden Linien ausgedehnt werden kann, so dass, wenn
\[\frac{\beta}{AB}+\frac{\gamma}{AC}+\frac{\delta}{AD}+\ldots=\frac{\beta+\gamma+\delta+\ldots}{AM}\]
ist, dieselbe Gleichung noch besteht, wenn man für \(A\), \(B\), \(\ldots\), \(M\) die entsprechenden Puncte \(A'\), \(B'\), \(\ldots\), \(M'\) setzt, dies zeigt \Sp{Poncelet} in seinem Mémoire sur les centres de moyennes harmoniques im 3. Bande des Crelle'schen Journals Seite 240.

Um diese Erweiterung des vorigen Satzes mit Hülfe der Lehre von den Doppelschnittsverhältnissen zu beweisen, so folgt aus der \NFolio{MB1}{460}angenommenen Gleichung
\[\beta\left(\frac{1}{AB}-\frac{1}{AM}\right)+\gamma\left(\frac{1}{AC}-\frac{1}{AM}\right)+\delta\left(\frac{1}{AD}-\frac{1}{AM}\right)+\ldots=0,\]
d. i.
\[\beta\frac{BM}{AB.AM}+\gamma\frac{CM}{AC.AM}+\delta\frac{DM}{AD.AM}+\ldots=0,\]
also auch
\[\beta\frac{BM}{AB}:\frac{PM}{AP}+\gamma\frac{CM}{AC}:\frac{PM}{AP}+\delta\frac{DM}{AD}:\frac{PM}{AP}+\ldots=0,\]
wo \(P\) einen beliebigen Punct der Geraden \(\ddot{A}\Sic{124}B\ldots\) bezeichnet; und weil
\[\frac{BM}{AB}:\frac{PM}{AP}=\frac{AP}{PM}:\frac{AB}{BM}=(A, M, P, B), \text{ etc.},\]
so kommt
\[\beta(A, M, P, B)+\gamma(A, M, P, C)+\delta(A, M, P, D)+\ldots=0.\]
Wegen der Unveränderlichkeit der Doppelschnittsverhältnisse von dem einen Systeme zum anderen ist daher auch
\[\beta(A', M', P', B')+\gamma(A', M', P', C')+\ldots=0,\]
woraus sich auf umgekehrtem Wege
\[\frac{\beta}{A'B'}+\frac{\gamma}{A'C'}+\ldots=\frac{\beta+\gamma+\ldots}{A'M'}.\]
ergiebt.

11. Wir gehen nunmehr zu den Relationen zwischen zwei Systemen von Puncten über, wo die Puncte jedes Systems für sich nicht mehr wie bisher bloss in einer Geraden, sondern in einer Ebene überhaupt liegen. Seien demnach \(A\), \(B\), \(C\), \(D\) (\Go{or-fig-MB1_461.2}{Fig. 2}) irgend vier Puncte der einen Ebene, von denen keine drei in einer Geraden sind, und \(A'\), \(B'\), \(C'\), \(D'\) die ihnen entsprechenden Puncte in der anderen, von denen ebenfalls keine drei in einer Geraden liegen. Ausser diesen negativen Bedingungen finden zwischen beiden Systemen keine weiteren statt, und die vier ersteren Puncte sowohl, als die vier letzteren, können ganz nach Willkür genommen werden. Mit jedem fünften Puncte \(E\) aber, der zu den vier ersteren hinzukommt, wird auch der entsprechende Punct \(E'\) in der Ebene der vier letzteren bestimmt sein (Nr. 4).

Um nun \(E'\) zu finden, wenn \(E\) gegeben ist, hat man auch hier bloss das Princip von der Gleichheit der Doppelschnittsverhältnisse in Anwendung zu bringen. Man ziehe zu dem Ende \(BD\), \(BE\), welche \(AC\) in \(M\), \(P\) treffen, und \(AD\), \(AE\), welche \(BC\) in \(N\), \(Q\) \NFolio{MB1}{461}schneiden. Auf dieselbe Art werden \(M'\), \(P'\), \(N'\), \(Q'\) in der anderen Ebene bestimmt, wo \(E'\), und damit \(P'\), \(Q'\), einstweilen als schon bekannt vorausgesetzt werden. Da nun \(B\), \(B'\) und \(D\), \(D'\) zwei Paare sich entsprechender Puncte sind, so wird auch jedem anderen Puncte der Linie \(BD\) ein Punct in \(B'D'\), und ebenso jedem Puncte in \(AC\) ein Punct in \(A'C'\), folglich dem Puncte \(M\), als dem gemeinschaftlichen Puncte der \(BD\) und \(AC\), der Durchschnittspunct \(M'\) von \(B'D'\) und \(A'C'\) entsprechen. Auf gleiche Art sind auch \(N\) und \(N'\), \(P\) und \(P'\), \(Q\) und \(Q'\) Paare sich entsprechender Puncte. Es liegen aber \(A\), \(C\), \(M\), \(P\) und die ihnen entsprechenden Puncte \(A'\), \(C'\), \(M'\), \(P'\) in geraden Linien. Mithin muss sein:
\[\frac{AM}{MC}:\frac{AP}{PC}=\frac{A'M'}{M'C'}:\frac{A'P'}{P'C'}, \tag*{I)}\]
woraus sich \(P\Sic{125}\) finden lässt, da alle übrigen in dieser Proportion vorkommenden Puncte gegeben sind. --- Ebenso wird \(Q'\) durch die Gleichheit der Doppelschnittsverhältnisse \((B,\penalty300  C,\penalty300  N,\penalty300  Q)\) und \((B',\penalty300  C',\penalty300  N',\penalty300  Q')\) gefunden. Hiermit ergiebt sich endlich \(E'\) als der gegenseitige Durchschnitt von \(B'P'\) und \(A'Q'\).

\Figs{\OneFig{MB1_461.2}{2}}
12. So wie der Punct \(E'\), so kann auch für jeden anderen Punct in der ersten Ebene der entsprechende Punct in der zweiten durch zwei Gleichungen zwischen Doppelschnittsverhältnissen gefunden werden, woraus nothwendig folgt, dass alle metrischen Relationen zwischen beiden Systemen auf die Gleichheit ihrer Doppelschnittsverhältnisse hinauskommen, und dass eine solche Relation im allgemeinen Falle, wo von den in Betracht kommenden Puncten \NFolio{MB1}{462}keine drei in einer Geraden liegen, zwischen nicht weniger als fünf Paaren sich entsprechender Puncte bestehen kann.

Die zur Aufstellung einer solchen Relation im Vorigen angewendeten Hülfspuncte \(M\), \(P\), oder \(N\), \(Q\), und die ihnen entsprechenden \(M'\), \(P'\), etc. können folgendergestalt beseitigt werden. Es ist ein bekannter Satz, dass, wenn eine Gerade \(AC\) von einer anderen \(BD\) im Puncte \(M\) geschnitten wird, das Verhältniss, nach welchem dies geschieht,
\[AM:CM=\text{ dem Verhältnisse der Dreiecke }ABD:CBD\]
ist. Auf gleiche Art hat man, weil \(BE\) die \(AC\) in \(P\) schneidet,
\[AP:CP=ABE:CBE,\]
und ebenso in der anderen Figur:
\[A'M':C'M'=A'B'D':C'B'D', \quad A'P':C'P'=\text{ etc.}\]
Hierdurch aber verwandelt sich die obige Proportion I) in:
\[\frac{ABD}{CBD}:\frac{ABE}{CBE}=\frac{A'B'D'}{C'B'D'}:\frac{A'B'E'}{C'B'E'}. \tag*{II)}\]
Sind demnach \(A\), \(\ldots\), \(E\) irgend fünf Puncte der einen Ebene, und \(A'\), \(\ldots\), \(E'\) die ihnen entsprechenden in der anderen, so findet zwischen den durch ihre Verbindung gebildeten Dreiecken immer die Proportion II) statt.

Da die fünf Paare sich entsprechender Puncte ganz nach Belieben zu nehmen sind, so können auch die in II) sie bezeichnenden Buchstaben willkürlich, nur in beiden Systemen auf einerlei Weise, mit einander vertauscht werden. So folgt z. B. durch Verwechselung des \(A\) mit \(B\) und des \(A'\) mit \(B'\):
\[\frac{BAD}{CAD}:\frac{BAE}{CAE}=\frac{B'A'D'}{C'A'D'}:\frac{B'A'E'}{C'A'E'},\]
eine Proportion, welche auch geradezu aus der Gleichung der Doppelschnittsverhältnisse \((B,\penalty300  C,\penalty300  N,\penalty300  Q))\Sic{126}\) und \((B',\penalty300  C',\penalty300  N',\penalty300  Q')\) entspringt (Nr. 11).

13. Wenn es nicht darauf ankommt, bei Angabe der von einer Ebene zur anderen constant bleibenden Verhältnisse nur die möglich kleinste Anzahl (gleich 5) willkürlich genommener Puncte zuzulassen, so kann man diesen Verhältnissen noch mehrere andere Formen geben, die ihrer symmetrischen Bildung wegen angeführt zu werden verdienen. --- Werde die Linie \(AB\) (\Go{or-fig-MB1_463.3}{Fig. 3}) von den Linien \(CD\) und \(EF\) in den Puncten \(M\) und \(N\) geschnitten, so ist, wie in Nr. 12:
\NFolio{MB1}{463}\[\begin{aligned} AM:BM&=ACD:BCD, \\ AN:BN&=AEF:BEF, \end{aligned}\]
und folglich das Verhältniss
\[(ACD:BCD):(AEF:BEF) \tag*{II*)}\]
dem Doppelschnittsverhältnisse
\[(AM:MB):(AN:NB)\]
gleich, und daher das ebenso aus den 6 entsprechenden Puncten \(A'\), \(\ldots\), \(F'\) gebildete von gleichem Werthe; wobei man noch bemerke, dass von den vier Dreiecken des Verhältnisses II*) die zwei ersten und die zwei letzten einerlei Grundlinien (\(CD\) und \(EF\)), das erste und dritte aber, sowie das zweite und vierte einerlei Spitzen (\(A\) und \(B\)) haben.

\Figs{\OneFig{MB1_463.3}{3}}
Kürzer noch kann man daher dieses Verhältniss ausdrücken durch
\[(Aa:Ba):(Ab:Bb)=\frac{Aa}{Ba}.\frac{Bb}{Ab},\]
wo \(a\), \(b\) für die Linien \(CD\), \(EF\) gesetzt sind, und somit \(Aa\) das Dreieck bezeichnet, welches \(A\) zur Spitze und \(a\) zur Grundlinie hat, u. s. w.

14. Seien jetzt \(A\), \(B\), \(C\), \(\ldots\) mehrere Puncte, und \(a\), \(b\), \(c\), \(\ldots\) mehrere gerade Linien von bestimmter Länge in der einen Ebene, so ist, wie wir eben gesehen haben, von dieser Ebene zur anderen das Verhältniss
\[\frac{Aa}{Ba}.\frac{Bb}{Ab}=\alpha\]
constant, und eben so müssen es auch die Verhältnisse
\[\frac{Ab}{Cb}.\frac{Cc}{Ac}=\beta, \quad \frac{Ac}{Dc}.\frac{Dd}{Ad}=\gamma, \quad \frac{Ad}{Ed}.\frac{Ee}{Ae}=\delta,\]
etc. sein. Bildet man aus ihnen die Producte \(\alpha\beta\), \(\alpha\beta\gamma\), \(\alpha\beta\gamma\delta\), etc., so bekommt man:
\[\frac{Aa}{Ba}.\frac{Bb}{Cb}.\frac{Cc}{Ac}, \tag*{III)}\]
\[\frac{Aa}{Ba}.\frac{Bb}{Cb}.\frac{Cc}{Dc}.\frac{Dd}{Ad}, \tag*{IV)}\]
\NFolio{MB1}{464}\[\frac{Aa}{Ba}.\frac{Bb}{Cb}.\frac{Cc}{Dc}.\frac{Dd}{Ed}.\frac{Ee}{Ae}, \tag*{V)}\]
etc., zusammengesetzte Verhältnisse, die daher gleichfalls von der einen Ebene zur anderen constant sein müssen.

Es lassen sich aber diese Verhältnisse noch anschaulicher darstellen, wenn man statt der Linien \(a\), \(b\), \(c\), \(\ldots\) ihre Durchschnitte mit den die Puncte \(A\), \(B\), \(C\), \(\ldots\) untereinander verbindenden Linien einführt. Werde nämlich die Linie \(AB\) von \(a\) im Puncte \(M\), \(BC\) von \(b\) in \(N\), \(CA\) und \(CD\) von \(c\) in \(O\) und \(P\), \(DA\) und \(DE\) von \(d\) in \(Q\) und \(R\), \(EA\) von \(e\) in \(S\), etc. geschnitten, so ist, nach dem in Nr. 12 angeführten Satze:
\[\frac{Aa}{Ba}=\frac{AM}{BM}, \quad \frac{Bb}{Cb}=\frac{BN}{CN}, \quad \frac{Cc}{Ac}=\frac{CO}{AO}, \quad \frac{Cc}{Dc}=\frac{CP}{DP}, \quad \frac{Dd}{Ad}=\frac{DQ}{AQ},\]
etc. und die Verhältnisse III), IV), V), etc. werden damit
\[\frac{AM}{MB}.\frac{BN}{NC}.\frac{CO}{OA}, \tag*{III*)}\]
\[\frac{AM}{MB}.\frac{BN}{NC}.\frac{CP}{PD}.\frac{DQ}{QA}, \tag*{IV*)}\]
\[\frac{AM}{MB}.\frac{BN}{NC}.\frac{CP}{PD}.\frac{DR}{RE}.\frac{ES}{SA}, \tag*{V*)}\]
etc.\Fn{Dass hierbei die Buchstaben in den Nennern der einzelnen Factoren in umgekehrter Folge geschrieben worden, \(MB\) statt des vorigen \(BM\), etc., ist deshalb geschehen, um diese Formeln mit denen im Barycentrischen Calcul übereinstimmend darzustellen. Die absoluten Werthe derselben ändern sich dadurch nicht, sondern nur von III), V), VII), etc., die Vorzeichen.}, wobei jeder einzelne Factor, wie \(\frac{AM}{BM}\), das Verhältniss ausdrückt, nach welchem der zweimal gesetzte Punct \(M\) die Linie schneidet, welche die zwei anderen Puncte \(A\) und \(B\) verbindet, und wo daher die drei in jedem Factor vorkommenden Puncte immer in einer Geraden liegen.

Hiernach ist das Verhältniss III*) zusammengesetzt aus den drei Verhältnissen, nach welchen die drei Seiten \(AB\), \(BC\), \(CA\) des Dreiecks \(ABC\) von den resp. in ihnen liegenden Puncten \(M\), \(N\), \(O\) getheilt werden. Eben so ist IV*) das Verhältniss, nach welchem die vier Seiten \(AB\), \(\ldots\), \(DA\) des Vierecks \(ABCD\) resp. in \(M\), \(N\), \(P\), \(Q\) geschnitten werden, u. s. w. Ich habe daher die solchergestalt gebildeten Verhältnisse III*), IV*), V*), u. s. w. \Sp{Dreieck-, Viereck-, Fünfeckschnittsverhältnisse} u. s. w. und überhaupt \Sp{Vieleckschnittsverhältnisse} genannt (\Go{or-1.2-s215}{§. 215}).

\NFolio{MB1}{465}15. \emph{Jedes Vieleckschnittsverhältniss ist daher von der einen Ebene zur anderen constant}; d. h. sind \(A\) und \(A'\), \(B\) und \(B'\), \(\ldots\), \(I\) und \(I'\) mehrere Paare sich entsprechender Puncte, also \(AB\ldots I\) und \(A'B'\ldots I'\) zwei sich entsprechende Vielecke, sind ferner \(M\), \(N\), \(\ldots\), \(X\) resp. in den Seiten \(AB\), \(BC\), \(\ldots\), \(IA\) des ersteren Vielecks nach Belieben genommene Puncte, und \(M'\), \(N'\), \(\ldots\), \(X'\) die entsprechenden Puncte, die daher resp. in den Seiten \(A'B'\), \(B'C'\), \(\ldots\), \(I'A'\) des anderen Vielecks liegen werden, so ist das Product aus den Verhältnissen \(AM:MB\), \(BN:NC\), \(\ldots\), \(IX:XA\), nach welchen die Seiten \(AB\), \(BC\), \(\ldots\), \(IA\) des einen Vielecks von den in ihnen gewählten Puncten \(M\), \(N\), \(\ldots\), \(X\) getheilt werden, von derselben Grösse, als das Product, welches aus den entsprechenden Verhältnissen \(A'M':M'B'\), \(B'N':N'C'\), \(\ldots\), \(I'X':X'A'\) des anderen Vielecks zusammengesetzt wird.

Dieser Satz gilt immer, wie auch die Puncte \(A\), \(B\), \(\ldots\), \(I\) oder die Spitzen des Vielecks liegen mögen, selbst wenn sie alle, und folglich auch die Schneidepuncte \(M\), \(N\), \(\ldots\), \(X\) in einer und derselben Geraden enthalten sind; er gilt immer, welches auch die Zahl der Spitzen sein mag, selbst wenn deren nur zwei sind, und mithin das Vieleck zum Zweieck wird. Denn seien \(A\), \(B\) die beiden Spitzen und folglich \(AB\), \(BA\) die beiden Seiten, \(M\), \(N\) ihre Schneidepuncte, so reducirt sich das Vieleckschnittsverhältniss auf \((AM:MB)\times(BN:NA)\), welches einerlei mit dem Doppelschnittsverhältniss \((AM:MB):(AN:NB)\), und mithin von der einen Ebene zur anderen ebenfalls constant ist. Ein Doppelschnittsverhältniss lässt sich daher auch als das einfachste Vieleckschnittsverhältniss, nämlich als ein Zweieckschnittsverhältniss, betrachten.

Der Begriff des Vielecks ist demnach hier in ganz allgemeiner Bedeutung zu nehmen und darunter eine Figur zu verstehen, die von einer in sich zurückkehrenden, gebrochenen geraden Linie gebildet wird. Die Rückkehr in sich selbst, welche daran erkannt wird, dass bei jeder der Formeln III*), IV*), V*), etc. die Vielecksspitze im Zähler des ersten Factors zugleich im Nenner des letzten vorkommt, und dass überhaupt von je zwei nebeneinander stehenden Factoren die Spitzen im Nenner des vorangehenden und im Zähler des nachfolgenden einerlei sind, --- diese Rückkehr ist etwas wesentlich Nothwendiges, indem mit Weglassung eines der Factoren, als wodurch die Schliessung des Vielecks unterbrochen würde, auch die Unveränderlichkeit des Verhältnisses von der einen Ebene zur anderen nicht mehr stattfinden würde.

\NFolio{MB1}{466}16. Sind in einer Ebene \(m\) Puncte gegeben, und sollen in einer anderen Ebene die ihnen entsprechenden Puncte gefunden werden, so kann man von letzteren irgend 4 nach Willkür nehmen, worauf jeder der \(m-4\) übrigen Puncte dadurch gefunden wird, dass man zwei die Lage des Punctes in der ersten Ebene bestimmende Doppelschnittsverhältnisse in der anderen Ebene von gleicher Grösse macht (Nr. 11). Zur Construction des ganzen Systems in der anderen Ebene sind daher nicht mehr als \(2(m-4)\) Doppelschnittsverhältnisse überzutragen nöthig, und es werden sodann auch je zwei andere Doppelschnittsverhältnisse zwischen sich entsprechenden Puncten beider Ebenen einander gleich sein. --- Es folgt hieraus, wie in Nr. 9, dass von den gedachten \(2(m-4)\) Doppelschnittsverhältnissen alle anderen in den Figuren noch vorkommenden Doppelschnittsverhältnisse abhängig sind, und überhaupt, weil jedes Vieleckschnittsverhältniss als eine Function von Doppelschnittsverhältnissen, und jedes Doppelschnittsverhältniss zugleich als Vieleckschnittsverhältniss betrachtet werden kann (Nr. 15):

\emph{Sind bei einem Systeme von \(m\) Puncten in einer Ebene von den aus der gegenseitigen Verbindung der Puncte durch gerade Linien entstehenden Vieleckschnittsverhältnissen irgend \(2m-8\) von einander unabhängige gegeben, so kann daraus jedes andere Vieleckschnittsverhältniss der Figur gefunden werden} (\Go{or-1.2-s233}{§. 233}). Oder mit anderen Worten:

\emph{Zwischen je \(2m-7\) Vieleckschnittsverhältnissen, welche durch geradlinige Verbindung von \(m\) Puncten in einer Ebene entstehen, findet immer wenigstens eine Gleichung statt.}

Uebrigens ist diese geradlinige Verbindung keineswegs bloss auf die \(\frac{1}{2}m(m-1)\) Linien zu beschränken, welche die \(m\) Puncte zu zweien mit einander verknüpfen. Denn die hierdurch in beiden Ebenen entstehenden Durchschnittspuncte entsprechen sich wiederum (Nr. 11); die durch je zwei derselben, die noch nicht durch eine Gerade verbunden waren, von Neuem gezogenen Geraden sind daher gleichfalls sich entsprechende Linien, und folglich die neuen durch sie gebildeten Doppelschnitts- und Vieleckschnittsverhältnisse von der einen Ebene zur anderen einander gleich. Wie weit man daher auch die Verbindung der \(m\) Puncte fortsetzen mag, so dass immer die entstehenden Durchschnitte von Neuem unter sich und mit den anfänglichen \(m\) Puncten oder den schon vorhandenen Durchschnittspuncten verbunden werden, so können doch alle hiermit sich bildenden Vieleckschnittsverhältnisse aus irgend \(2m-8\) derselben, die von einander unabhängig sind, gefunden werden.

\NFolio{MB1}{467}17. Eine ganz besondere Aufmerksamkeit verdient der so eben erhaltene Satz für den Fall, wo \(m\) seinen möglich kleinsten Werth gleich 4 hat, und daher \(2m-8=0\) wird. Bei einem Systeme von vier Puncten in einer Ebene, von denen keine drei in einer Geraden liegen, werden daher alle durch fortgesetzte Verbindung dieser Puncte entstehenden Doppelschnitts- und Vieleckschnittsverhältnisse sich finden lassen, ohne dass ein einziges von ihnen gegeben zu sein braucht. Dieses merkwürdige Resultat erhellet auch schon daraus, dass bei der Construction eines entsprechenden Systems die ersten vier, also gegenwärtig alle Puncte nach Willkür genommen werden können, und dass dann alle durch geradlinige Verbindung der Puncte in beiden Systemen auf gleiche Art sich bildenden Vieleckschnittsverhältnisse von gleicher Grösse sind; dass also diese Verhältnisse, oder vielmehr die Exponenten derselben, keineswegs von der gegenseitigen Lage der anfänglichen 4 Puncte, sondern bloss von der Art und Weise abhängen, wie die 4 Puncte nach und nach mit einander verbunden worden sind.

Aber noch mehr: diese Exponenten müssen immer \Sp{rational} sein. Denn sind die vier Puncte gegeben und ausserdem noch die Art ihrer Verbindung durch gerade Linien, wodurch man zu den irgend ein Vieleckschnittsverhältniss bildenden Puncten gelangt, so kann man damit die letzteren Puncte immer ohne Zweideutigkeit finden. Der Exponent des Vieleckschnittsverhältnisses, der nach dem Vorigen nicht von der gegenseitigen Lage der ersteren vier Puncte, sondern bloss von ihrer Verbindungsart durch gerade Linien abhängt, kann daher ebenfalls keine zwei- oder mehrdeutigen Ausdrücke, also keine Wurzelgrössen enthalten, und noch weniger irrationale Zahlen, die aus transcendenten Operationen entspringen; er muss folglich eine ganze Zahl oder ein rationaler Bruch sein.

18. Die Figur, welche hervorgeht, wenn man vier Puncte einer Ebene, von denen keine drei in einer Geraden liegen, durch Gerade verbindet, die drei damit entstehenden Durchschnitte abermals zu zweien durch Gerade zusammenzieht, und diese geradlinige Verbindung der immer neu entstehenden Durchschnitte unter sich und mit den schon vorhandenen, so weit, als man will, fortsetzt, diese Figur habe ich ein \Sp{Netz} genannt (\Go{or-1.2-s200}{§. 200}), die Linien selbst und ihre gegenseitigen Durchschnittspuncte, die \Sp{Linien und Puncte des Netzes}, und die vier Puncte, von denen die Construction ausgeht, die \Sp{Hauptpuncte des Netzes}. Das in dem Vorhergehenden erhaltene Resultat lässt sich hiermit einfach so ausdrücken:

\NFolio{MB1}{468}\emph{Jedes in dem Netze sich bildende Vieleckschnittsverhältniss hat einen rationalen, bloss von der Constructionsart und nicht zugleich von der gegenseitigen Lage der vier Hauptpuncte abhängigen Werth} (\Go{or-1.2-s202}{§. 202} und \Go{or-1.2-s215}{§. 215}).

Sind daher \(A\), \(B\), \(C\), \(D\) die vier Hauptpuncte, \(P\) irgend ein Netzpunct, so sind auch die Durchschnitte von \(PD\) mit \(AB\) und \(BC\), welche \(M\) und \(N\) heissen, Netzpuncte, und folglich das Doppelschnittsverhältniss:
\[(PM:MD):(PN:ND),\]
also auch das ihm gleiche Verhältniss zwischen Dreiecken:
\[(PAB:ABD):(PBC:BCD)\]
rational, und dieses letztere, wie man auch die vier Hauptpuncte darin mit einander vertauschen mag. Die Rationalität dieses Verhältnisses kann als die charakteristische Eigenschaft eines Netzpunctes \(P\) in Bezug auf die vier Hauptpuncte betrachtet werden, indem sich zeigen lässt (\Go{or-1.2-s203}{§. 203}), dass umgekehrt jeder Punct der Ebene, für welchen jene Verhältnisse von Dreiecken zwischen ihm und den Hauptpuncten rational sind, ein Punct des Netzes ist, und mithin durch fortgesetzte Verbindung der Hauptpuncte gefunden werden kann.

Hieraus lässt sich weiter die nicht weniger merkwürdige Eigenschaft eines Netzes folgern (\Go{or-1.2-s205}{§. 205}), dass, wenn nächst den vier Hauptpuncten noch irgend ein fünfter Punct der Ebene gegeben ist, man durch fortgesetzte Verbindung der vier ersteren einen Punct finden kann, der mit dem fünften entweder zusammenfällt, oder von ihm um einen Abstand entfernt ist, der kleiner ist, als jeder gegebene; --- dass folglich, wenn das Weben des Netzes ohne Aufhören fortgesetzt wird, die Ebene in allen ihren Theilen und nach allen Richtungen mit Puncten und Linien des Netzes angefüllt wird.

19. Wir wollen jetzt die in Nr. 17 erwiesene Rationalität der Vieleckschnittsverhältnisse im Netze durch einige Beispiele erläutern.

1) Man verbinde die vier Puncte \(A\), \(B\), \(C\), \(D\) (\Go{or-fig-MB1_469.4}{Fig. 4}) zu zweien durch gerade Linien, und nenne die Durchschnitte von \(AD\) mit \(BC\), von \(BD\) mit \(CA\), von \(CD\) mit \(AB\) resp. \(F\), \(G\), \(H\), so gehören diese Puncte dem aus \(A\), \(B\), \(C\), \(D\) entstehenden Netze an. Ohne daher noch den Exponenten des Dreieckschnittsverhältnisses
\[(BF:FC)(CG:GA)(AH:HB)\]
zu kennen, kann man doch schon im Voraus behaupten, dass er eine rationale Zahl sein werde. Nun weiss man aus den ersten Elementen, dass, wenn \(ABC\) ein gleichseitiges Dreieck, und \(D\) der \NFolio{MB1}{469}Mittelpunct des umschriebenen Kreises ist, \(F\), \(G\), \(H\) die Mittelpuncte der Seiten sind, und folglich der Exponent jenes Verhältnisses gleich 1 ist. Mithin muss er auch für jede andere Lage der vier Puncte \(A\), \(\ldots\), \(D\) gleich 1 sein.

\Figs{\OneFig{MB1_469.4}{4}}
2) Ein anderes bei dieser Figur vorkommendes Dreieckschnittsverhältniss ist
\[(BC:CF)(FD:DA)(AH:HB),\]
nach welchem die Seiten \(BF\), \(FA\), \(AB\) des Dreiecks \(ABF\) von einer Geraden in \(C\), \(D\), \(H\) geschnitten werden. Auch dieses Verhältniss muss daher einen constanten rationalen Werth haben. Es ist aber in dem vorhin zu Hülfe genommenen speciellen Falle \(FD=DH\), und wegen der Aehnlichkeit der Dreiecke \(AHD\), \(AFB\):
\[DH:DA=BF:BA=1:2,\]
also auch
\[FD:DA=\frac{1}{2};\]
ferner
\[BC:CF=-2 \text{ und } AH:HB=1.\]
Hierdurch wird der Werth jenes Dreieckschnittsverhältnisses bei dieser und folglich auch bei jeder anderen Lage von \(A\), \(\ldots\), \(D\)
\[=\frac{1}{2}.-2.1=-1;\]
d. h.:

\emph{Das Product aus den drei Verhältnissen, nach welchen die Seiten eines Dreiecks von einer Transversale geschnitten werden, ist immer der negativen Einheit gleich.}

\Sp{Anmerkung}. Daraus, dass dieses Product immer negativ sein soll, erkennt man, dass von den drei Factoren desselben entweder einer oder alle drei negativ sein müssen; dass folglich die Transversale entweder zwei Seiten selbst und die dritte in ihrer Verlängerung, oder alle drei Seiten in ihren Verlängerungen schneidet. Vergl. \NFolio{MB1}{470}Nr. 5. --- Ebenso ist bei dem vorhergehenden Dreieckschnittsverhältnisse
\[(BF:FC)(CG:GA)(AH:HB),\]
weil es der positiven Einheit gleich gefunden wurde, entweder jeder der drei Factoren, oder nur einer positiv, und daher sind entweder alle drei Puncte \(F\), \(G\), \(H\) in ihren resp. Seiten selbst, oder nur einer derselben in seiner Seite, die beiden anderen in den Verlängerungen der ihrigen enthalten, und ausserdem kein dritter Fall möglich. --- Wiewohl sich nun dieses auch aus höchst einfachen geometrischen Betrachtungen ergiebt, so ist doch eine solche, bis jetzt noch nicht angestellte Vergleichung der Formel mit der Figur schon an sich bemerkenswerth, und kann bei weniger einfachen Figuren selbst Nutzen bringen, indem man dadurch zu Resultaten über die gegenseitige Lage der Theile geführt wird, die man auf anderem Wege nicht eben so leicht erhalten haben würde.

So findet sich z. B. (\Go{or-1.2-s199}{§. 199}, \emph{c}), dass jedes Vieleckschnittsverhältniss, bei welchem die Schneidepuncte in einer Geraden liegen, der Einheit gleich ist, und zwar der positiven oder negativen, nachdem die Seitenzahl des Vielecks gerade oder ungerade ist. Hieraus folgt auf ähnliche Weise, dass, wenn ein Vieleck, dieses in der allgemeinen Bedeutung wie Nr. 15 genommen, von einer Transversale geschnitten wird, die Anzahl der in ihren Verlängerungen geschnittenen Seiten beim Vieleck mit gerader Seitenzahl gerade, mit ungerader ungerade ist; dass folglich, welches auch die Seitenzahl sein mag, die Anzahl der innerhalb ihrer Endpuncte geschnittenen Seiten immer gerade ist. --- Lässt man die Seiten des Vielecks unendlich klein werden, so entsteht eine in sich zurücklaufende Curve, die daher von einer Geraden immer in einer geraden Anzahl von Puncten geschnitten wird. Auch gilt dieses noch, wenn man statt der Geraden eine zweite Curve setzt, die sich entweder über alle Grenzen ausdehnt, oder ebenfalls in sich zurückläuft.

3) Man ziehe \(GH\), welche \(BC\) in \(K\) schneide. Um den Werth des damit entstehenden nothwendig rationalen Doppelschnittsverhältnisses
\[(BF:FC):(BK:KC)\]
zu finden, so ist, unter der in 1) gemachten Annahme,
\[BF:FC=1,\]
\(HG\) mit \(BC\) parallel, und daher \(BK\) der \(CK\) gleich zu achten, also
\[BK:KC=-1,\]
wodurch der Werth jenes Doppelschnittsverhältnisses \(=-1\) wird; d. h. \(BC\) wird in \(F\) und \(K\) harmonisch getheilt (Nr. 6).

\NFolio{MB1}{471}4) Schneide \(GH\) die \(AD\) in \(L\). Man ziehe noch \(FG\), welche \(AB\), \(CD\) in \(M\), \(N\) treffe, und werde der Exponent des Viereckschnittsverhältnisses
\[(AM:MB)(BK:KC)(CN:ND)(DL:LA)\]
verlangt, nach welchem die Seiten des Vierecks \(ABCD\) in \(M\), \(K\), \(N\), \(L\) geschnitten werden. Am einfachsten gelangt man dazu, wenn man sich \(A\), \(B\), \(C\), \(D\) als die Spitzen eines Parallelogrammes vorstellt. Denn alsdann werden, wie man bald aus \Go{or-fig-MB1_471.5}{Fig. 5} wahrnimmt, \(M\), \(N\), \(K\), \(L\) die Mittelpuncte der Seiten desselben, und mithin der gesuchte Exponent gleich 1.

Dass übrigens, und wie mit Hülfe dieser neuen Ansicht der Figur, die Werthe der vorigen Doppel- und Dreieckschnittsverhältnisse hätten gefunden werden können, bedarf keiner Erörterung.

\Figs{\OneFig{MB1_471.5}{5}}
5) Sei \(O\) der Durchschnitt von \(AC\) mit \(BL\), so findet sich das Dreieckschnittsverhältniss:
\[(BL:LO)(OC:CG)(GD:DB)=-2.\]

Zeichnet man nämlich \(ABCD\) als Parallelogramm, und nennt \(Z\) den Durchschnitt von \(BL\) mit \(GM\), so verhält sich
\[LO:OZ=AO:OG=LA:GZ=KB:GZ=LK:LG=2:1.\]
Da ferner \(LZ=ZB\), so ist
\[\begin{gathered} LO=2OZ=\frac{2}{3}LZ=\frac{1}{3}LB; \\ OG=\frac{1}{2}AO=\frac{1}{3}AG=\frac{1}{3}GC; \quad OC=\frac{4}{3}GC; \end{gathered}\]
und endlich
\[GD=\frac{1}{2}BD,\]
woraus der angegebene Werth des Dreieckschnittsverhältnisses hervorgeht.

6) Sei \(P\) der Durchschnitt von \(FH\) mit \(BL\), so hat man:
\[(BL:LO)(OP:PB)=3.\]

Denn beim Parallelogramm ist
\[LB=3LO \text{ und } OP=BP,\]
weil \(F\) und \(H\), also auch \(P\), unendlich entfernte Puncte sind.

7) Dividirt man das Zweieckschnittsverhältniss 6) in das Dreieckschnittsverhältniss 5), so kommt das Dreieckschnittsverhältniss
\[(OC:CG)(GD:DB)(BP:PO)=-\frac{2}{3}.\]

\NFolio{MB1}{472}20. Werden fünf willkürlich in einer Ebene genommene Puncte durch Gerade verbunden, oder was dasselbe ist: construirt man ein Netz, indem man von diesen fünf Puncten als Hauptpuncten ausgeht, so sind nicht mehr alle damit sich bildenden Vieleckschnittsverhältnisse bloss von der Art der Verbindung abhängig; wohl aber wird jedes von ihnen sich bestimmen lassen, wenn man irgend \(2.5-8=2\) von einander unabhängige derselben kennt (Nr. 16).

\Sp{Beispiel}. Seien \(A\), \(B\), \(C\), \(D\), \(E\) (\Go{or-fig-MB1_472.6}{Fig. 6}) fünf beliebige Puncte in einer Ebene. Man ziehe die fünf Geraden \(AB\), \(BC\), \(CD\), \(DE\), \(EA\), welche sich in \(F\), \(G\), \(H\), \(I\), \(K\) schneiden, wie die Figur zeigt. Zwischen den vier Puncten, in denen jede der fünf Geraden von den jedesmal vier übrigen geschnitten wird, bilden sich mehrere Doppelschnittsverhältnisse, die aber, in jeder Geraden für sich, von einander abhängig sind (Nr. 8). Werde daher verlangt: aus einem der Doppelschnittsverhältnisse in \(BC\) und aus einem in \(DE\) ein Doppelschnittsverhältniss in \(CD\) zu finden.

\Figs{\OneFig{MB1_472.6}{6}}
Weil die Seiten \(FC\), \(CD\), \(DF\) des Dreiecks \(CDF\) von \(EA\) in \(I\), \(G\), \(E\), und von \(AB\) in \(B\), \(K\), \(H\) geschnitten werden, so hat man (Nr. 19, 2):
\[\begin{aligned} (FI:IC)(CG:GD)(DE:EF)&=-1, \\ (FB:BC)(CK:KD)(DH:HF)&=-1, \end{aligned}\]
und wenn man die letztere Gleichung in die erstere dividirt:
\[\left(\frac{FI}{IC}:\frac{FB}{BC}\right)\left(\frac{FH}{HD}:\frac{FE}{ED}\right)=\left(\frac{CK}{KD}:\frac{CG}{GD}\right).\]
Setzt man daher die Doppelschnittsverhältnisse
\[(F, C, I, B)=p, \quad (F, D, H, E)=q,\]
so ist
\[(C, D, K, G)=pq;\]
und eben so muss jedes andere Doppelschnitts- und Vieleckschnittsverhältniss dieser Figur durch \(p\) und \(q\) ausgedrückt werden können. So finde ich mittelst barycentrischer Rechnung, dass die beiden Fünfeckschnittsverhältnisse:
\[\frac{AK}{KB}.\frac{BF}{FC}.\frac{CG}{GD}.\frac{DH}{HE}.\frac{EI}{IA} \text{ und } \frac{AG}{GE}.\frac{EF}{FD}.\frac{DK}{KC}.\frac{CI}{IB}.\frac{BH}{HA}\] \NFolio{MB1}{473}einander gleich sind, jedes von ihnen
\[=\frac{pq-1}{pq(p-1)(q-1)}.\]

21. Hat man ein System von 6, 7, 8, \(\ldots\) willkürlich in einer Ebene genommenen Puncten, oder, was auf dasselbe hinauskommt, ein System von eben so vielen in der Ebene beliebig gezogenen Geraden, so müssen, 4, 6, 8, \(\ldots\) von einander unabhängige Vieleckschnittsverhältnisse gegeben sein, um die Werthe aller übrigen finden zu können. Indessen sind die hierher gehörigen Aufgaben zu complicirt, als dass ein Beispiel an diesem Orte gegeben werden könnte. Auch möchten die Hülfsmittel, welche man in der Geometrie gewöhnlich in Anwendung zu bringen pflegt, bei Aufgaben solcher Art nur mühsam zum Ziele führen. Die Vortheile, welche der barycentrische Calcul hierbei gewährt, der sich zu diesem Zwecke noch besonders vereinfachen lässt, habe ich in dem 8. Capitel des 2. Abschnittes auseinander gesetzt, worauf ich daher Diejenigen, welche sich mit diesem Gegenstande näher beschäftigen wollen, verweise. --- Hat man es bloss mit einem Systeme beliebig gezogener Geraden zu thun, deren Durchschnittspuncte nicht wiederum durch Gerade verbunden werden, so reicht auch diejenige Methode aus, die im 5. Capitel desselben Abschnitts erklärt worden, und welche in einem besonderen Algorithmus mit Doppelschnittsverhältnissen besteht.

\ShortRule
22. Den Beschluss dieses Aufsatzes mögen einige Sätze über die metrischen Relationen machen, welche in der Lineal-Geometrie bei \Sp{Kegelschnitten} vorkommen.

Ist in der einen der beiden oft gedachten Ebenen eine Curve verzeichnet, und die Gleichung derselben zwischen den recht- oder schiefwinkligen Coordinaten \(t\) und \(u\) gegeben, so erhält man die Gleichung für die entsprechende Curve zwischen den Coordinaten \(x\), \(y\) in der anderen Ebene, wenn man in der Gleichung zwischen \(t\) und \(u\),
\[t=\frac{ax+by+c}{x+my+n}, \quad u=\frac{fx+gy+h}{x+my+n}\]
setzt (Nr. 2). Da die Nenner in diesen Ausdrücken für \(t\) und \(u\) einander gleich sind, so ersieht man leicht, dass die solchergestalt sich ergebende Gleichung zwischen \(x\) und \(y\) mit der Gleichung zwischen \(t\) und \(u\) von demselben Grade ist, dass also je zwei sich entsprechende Curven immer zu derselben Ordnung gehören. So wie daher einer Geraden immer eine Gerade entspricht, so entspricht auch jedem Kegelschnitte ein Kegelschnitt, u. s. w.

\NFolio{MB1}{474}Sind ferner \(A\) und \(A'\) zwei, in sich entsprechenden Curven liegende, sich entsprechende Puncte, so werden auch die in \(A\) und \(A'\) an die Curven gezogenen Tangenten zwei sich entsprechende Geraden sein. Denn ist \(B\) ein dem \(A\) unendlich nahe liegender Punct der einen Curve, so wird der ihm entsprechende \(B'\) in der anderen Curve dem \(A'\) unendlich nahe sein, weil unendlich kleine Aenderungen von \(t\) und \(u\) auch nur unendlich kleine Aenderungen von \(x\) und \(y\), im Allgemeinen wenigstens, zur Folge haben. Die Geraden \(AB\) und \(A'B'\), so weit man will verlängert gedacht, d. i. die an \(A\) und \(A'\) gezogenen Tangenten, werden sich daher gleichfalls entsprechen.

Werde nur noch erinnert, dass einer Asymptote der einen Curve im Allgemeinen nicht auch eine Asymptote, sondern eine Tangente der anderen entspricht, weil, wenn \(t\), \(u\) unendlich gross sind, deshalb nicht auch \(x\), \(y\) unendlich sein müssen.

23. Ist in der einen Ebene ein Kegelschnitt gegeben, so kann man diesem, so lange noch keine anderen Paare sich entsprechender Puncte bestimmt sind, nicht nur irgend einen beliebig in der anderen Ebene verzeichneten Kegelschnitt entsprechend setzen, sondern noch irgend 3 Puncten des einen Kegelschnitts 3 willkürlich in dem anderen genommene Puncte sich entsprechen lassen.

Seien, um dieses zu beweisen, \(k\) und \(k'\) (\Go{or-fig-MB1_475.7}{Fig. 7}) zwei beliebige Kegelschnitte, \(k\) in der einen, \(k'\) in der anderen Ebene; \(A\), \(B\), \(C\) irgend drei Puncte in \(k\); \(A'\), \(B'\), \(C'\) in \(k'\), die man den ersteren \(A\), \(B\), \(C\) resp. entsprechend setze. Man ziehe noch an \(k\) in \(A\) und \(B\) zwei Tangenten, welche sich in \(D\) schneiden, und an \(k'\) in \(A'\) und \(B'\) zwei Tangenten, welche sich in \(D'\) schneiden, und setze \(D\) und \(D'\) sich entsprechend, so hat man jetzt vier Paare sich entsprechender Puncte: \(A\) und \(A'\), \(\ldots\), \(D\) und \(D'\), und es ist damit für jeden fünften Punct der einen Ebene der entsprechende in der anderen bestimmt (Nr. 4). Ich behaupte nun, dass nach Voraussetzung dieser vier Paare sich entsprechender Puncte jedem Puncte in \(k\) ein Punct in \(k'\) entsprechen wird, oder kürzer, dass \(k\) und \(k'\) sich entsprechende Curven sein werden. Denn entspräche dem Kegelschnitte \(k\) nicht \(k'\), sondern die Curve \(l\), so müsste diese erstlich nach Nr. 22 wieder ein Kegelschnitt sein.

Da ferner \(k\) durch \(A\), \(B\), \(C\) geht und von \(AD\) und \(BD\) berührt wird, so müssen auch \(A'\), \(B'\), \(C'\) in \(l\) liegen und \(A'D'\), \(B'D'\) Tangenten von \(l\) sein. Diese Eigenschaften von \(l\) kommen aber auch dem Kegelschnitte \(k'\) zu.

Da nun ein Kegelschnitt durch drei in ihm liegende Puncte \NFolio{MB1}{475}und durch die an zwei derselben gezogenen Tangenten immer und ohne Zweideutigkeit bestimmt ist, so kann \(l\) von \(k'\) nicht verschieden sein.

\Figs{\OneFig{MB1_475.7}{7}}
Hat man daher zwei Kegelschnitte \(k\) und \(k'\), und setzt drei Puncte \(A\), \(B\), \(C\) des ersten, dreien Puncten \(A'\), \(B'\), \(C'\) des letzteren entsprechend, so wird auch jedem anderen Puncte in \(k\) ein Punct in \(k'\) entsprechen, d. h. \(k\) und \(k'\) werden sich entsprechende Curven sein, wenn man noch als viertes Paar sich entsprechender Puncte die Durchschnitte \(D\) und \(D'\) der in \(A\), \(B\) und \(A'\) und \(B'\) an \(k\) und \(k'\) gezogenen Tangenten hinzufügt. Je zwei Kegelschnitte \(k\) und \(k'\) lassen sich daher immer als sich entsprechende Curven betrachten, und überdies noch irgend dreien Puncten \(A\), \(B\), \(C\) des einen beliebige drei Puncte \(A'\), \(B'\), \(C'\) des anderen entsprechend annehmen.

24. Man ziehe noch an \(C\), \(C'\) Tangenten, welche \(AB\), \(A'B'\) in \(E\), \(E'\) schneiden, ziehe \(CD\), \(C'D'\), welche \(AB\), \(A'B'\) in \(F\), \(F'\) treffen, so sind \(E\), \(E'\) und \(F\), \(F'\) zwei neue Paare sich entsprechender Puncte, und folglich die Doppelschnittsverhältnisse \((A,\penalty300  B,\penalty300  E,\penalty300  F)\) und \((A',\penalty300  B',\penalty300  E',\penalty300  F')\) einander gleich. Wie daher auch in einem Kegelschnitte die drei Puncte \(A\), \(B\), \(C\) genommen werden mögen, so muss immer, wenn \(E\) und \(F\) auf die besagte Weise daraus abgeleitet worden, der Exponent des Doppelschnittsverhältnisses
\[(AE:EB):(AF:FB)\]
denselben Werth haben, also eine bestimmte und zwar rationale Zahl \NFolio{MB1}{476}sein, weil \(E\) und \(F\) aus \(A\), \(B\), \(C\) nur auf eine Weise gefunden werden können. Es ist aber, wenn man für den Kegelschnitt einen Kreis, und \(C\) zum Mittelpuncte des Bogens \(AB\) nimmt, \(E\) in der Geraden \(AB\) unendlich entfernt, und \(F\) der Mittelpunct dieser Geraden; folglich
\[AE:EB=-1, \quad AF:FB=1,\]
und daher der Exponent des Doppelschnittsverhältnisses in diesem Falle, also auch in allen anderen Fällen, gleich \(-1\), d. h. \(AB\) wird in \(E\) und \(F\) harmonisch getheilt.

Schneide ferner \(AC\) die \(BD\) in \(G\), \(GF\) den Kegelschnitt in \(H\), \(DH\) die \(AB\) in \(K\), so muss, nach derselben Art wie vorhin zu schliessen, der Exponent des dadurch sich bildenden Doppelschnittsverhältnisses \((A,\penalty300  B,\penalty300  F,\penalty300  K)\) eine bestimmte Zahl sein, die aber nicht mehr rational ist, sondern eine Quadratwurzel enthält, weil die Gerade \(FG\) den Kegelschnitt nothwendig zweimal trifft, wodurch der Punct \(H\), und somit auch der Punct \(K\), zweideutig wird. In der That findet sich
\[(A, B, F, K)=\frac{1}{2}(3\pm\sqrt{5}) \text{ und } (A, B, F, K_1)=\frac{1}{2}(3\mp\sqrt{5}),\]
wenn \(FG\) dem Kegelschnitte zum zweiten Male in \(H_1\) begegnet, und \(DH_1\) die \(AB\) in \(K_1\) schneidet.

Um sich hiervon auf das Einfachste zu überzeugen, nehme man für den Kegelschnitt einen Kreis, \(A\), \(B\) als Endpuncte eines Durchmessers, und \(C\) als Mittelpunct des Halbkreises \(ACB\). Alsdann sind \(FC\), \(KH\), \(BG\) auf \(AB\) normal, \(F\) ist der Mittelpunct des Kreises, und \(AF=FB=FC=FH=\) dem Halbmesser, den man gleich 1 setze.

Hieraus folgt weiter \(BG=2\), \(FG=\sqrt{5}\), und es verhält sich
\[FB:FK=FG:FH=\sqrt{5}:1,\]
also
\[FB+FK:FB-FK=\sqrt{5}+1:\sqrt{5}-1,\]
d. i.
\[AK:KB=5-1:(\sqrt{5}-1)^{2}=2:3-\sqrt{5}.\]
Da ferner
\[AF:FB=1:1,\]
so hat man
\[(AF:FB):(AK:KB)=\frac{1}{2}(3-\sqrt{5}),\]
wie zu erweisen war.

Auf eben diese Art wird nun auch jedes andere durch ferneres Ziehen gerader Linien in unserer Figur entstehende Doppelschnittsverhältniss oder Vieleckschnittsverhältniss einen bestimmten Werth haben, und wir erhalten somit folgenden merkwürdigen Satz:

\emph{Verbindet man drei in einem Kegelschnitte liegende Puncte durch} \NFolio{MB1}{477}\emph{gerade Linien, und zieht in denselben Puncten Tangenten an den Kegelschnitt; erweitert man hierauf die Figur, indem man immer die schon vorhandenen Durchschnitte, welche die Geraden mit einander und mit dem Kegelschnitte machen, durch neue Geraden verbindet und von den ausserhalb des Kegelschnittes fallenden Durchschnitten Tangenten an denselben zieht, deren Berührungspuncte man wiederum unter sich und mit jenen Durchschnitten verbindet: so ist, wie weit man auch diese Construction fortsetzen mag, der Werth jedes somit sich bildenden Vieleckschnittsverhältnisses weder von den Parametern des Kegelschnittes, noch von der Lage der anfänglichen drei Puncte in demselben, sondern bloss von der Art und Weise abhängig, auf welche man, von jenen drei Puncten ausgehend, zu den Puncten des Vieleckschnittsverhältnisses gelangt ist. Der Werth eines solchen ist daher immer eine bestimmte Zahl. Weil aber jede durch einen Punct innerhalb des Kegelschnitts geführte Gerade denselben in \Sp{zwei} Puncten schneidet, und weil von jedem Puncte ausserhalb des Kegelschnitts \Sp{zwei} Tangenten an ihn gezogen werden können, so wird diese Zahl im Allgemeinen nicht rational sein, sondern Quadratwurzeln enthalten.}

25. Die so eben beschriebene Figur kann, analog dem Obigen (Nr. 18), ein \Sp{Netz} heissen, \Sp{dessen Construction von einem Kegelschnitte und drei in demselben enthaltenen Puncten \(A\), \(B\), \(C\) ausgeht}. Wir wollen jetzt dieser Construction noch einen vierten, willkürlich in dem Kegelschnitte anzunehmenden Punct \(M\) zu Grunde legen. Um den entsprechenden Punct \(M'\) in der anderen Ebene zu finden, ziehe man \(DM\), welche \(AB\) in \(N\) schneide; bestimme hierauf in \(A'B'\) den Punct \(N'\) so, dass
\[(A', B', E', N')=(A, B, E, N),\]
und ziehe \(D'N'\), welche den Kegelschnitt \(A'B'C'\) in zwei Puncten schneiden wird. Um zu entscheiden, welcher von ihnen der dem \(M\) entsprechende \(M'\) ist, denke man sich den Kegelschnitt \(ABC\) von einem Puncte so durchlaufen, dass dieser, von \(A\) ausgehend, nach \(B\) kommt, ohne dem \(C\) zu begegnen, wo er dann, nach derselben Richtung von \(B\) fortgehend, nach \(C\) kommen wird, ohne \(A\) zu treffen, und von \(C\) nach \(A\) zurück, ohne \(B\) zu treffen\Fn{Wie dieser Forderung bei der \Sp{Ellipse} immer Genüge geschehen kann, sieht man ohne Weiteres. --- Eine \Sp{Parabel} hat man sich hierbei als eine sich ins Unendliche erstreckende Ellipse zu denken, so dass der beschreibende Punct, nachdem er unendlich weit in dem einen Schenkel fortgegangen ist, in den anderen Schenkel aus dem Unendlichen zurückkehrt. --- Bei einer \Sp{Hyperbel} muss der Punct beide Male, wenn er sich unendlich weit nach der Richtung einer Asymptote entfernt hat, nach dem entgegengesetzten unendlich entfernten Puncte derselben Asymptote überspringen und in das Endliche zurückkehren.}.

\NFolio{MB1}{478}Man bezeichne die drei somit durchlaufenen Theile durch \(\overline{AB}\), \(\overline{BC}\), \(\overline{CA}\), so sind ihnen die auf gleiche Art in dem anderen Kegelschnitte bestimmten und durch \(\overline{A'B'}\), \(\overline{B'C'}\), \(\overline{C'A'}\) zu bezeichnenden Theile resp. entsprechend; und wenn daher \(M\) z. B. in \(\overline{BC}\) liegt, wie dies in unserer Figur der Fall ist, so muss auch \(M'\) in \(\overline{B'C'}\) begriffen sein.

Irgend zwei Vieleckschnittsverhältnisse, die in beiden Ebenen aus den Kegelschnitten und aus den in jedem derselben liegenden vier Puncten durch Construction von Netzen auf gleiche Art sich bilden, werden nunmehr einander gleich sein; woraus wir zunächst schliessen, dass mit dem Doppelschnittsverhältnisse \((A,\penalty300  B,\penalty300  E,\penalty300  N)\) des einen Netzes auch alle übrigen in demselben vorkommenden Doppelschnitts- und Vieleckschnittsverhältnisse gegeben sind; und überhaupt:

\emph{Alle Vieleckschnittsverhältnisse eines Netzes, das aus einem Kegelschnitte und vier in ihm liegenden Puncten construirt ist, lassen sich finden, wenn irgend eines derselben, das von allen vier Puncten zugleich abhängt, gegeben ist.}

26. So wie der Punct \(M\), so wird auch jeder andere willkürliche Punct des Kegelschnittes, in Bezug auf die drei ersten \(A\), \(B\), \(C\), durch ein Doppelschnittsverhältniss bestimmt. Für jeden neu hinzukommenden willkürlichen Punct des Kegelschnittes muss daher ein Doppelschnitts- oder Vieleckschnittsverhältniss mehr gegeben sein. Da nun bei vier Puncten \Sp{ein} Vieleckschnittsverhältniss nöthig war, so ziehen wir die allgemeine Folgerung:

\emph{Hat man einen Kegelschnitt und beliebige \(m\) in demselben liegende Puncte, so müssen in dem daraus construirten Netze irgend \(m-3\) von einander unabhängige Vieleckschnittsverhältnisse gegeben sein, um alle übrigen finden zu können.}

Es ist dieser Satz als Verallgemeinerung des Satzes in Nr. 9 zu betrachten, wo bei einem Systeme von \(m\) Puncten in einer geraden Linie, ebenfalls \(m-3\) Doppelschnittsverhältnisse gegeben sein mussten. --- Man bemerke noch, dass bei einem Kegelschnitte und fünf Puncten desselben \(5-3=2\) Vieleckschnittsverhältnisse erfordert werden, eben so, als wenn man ein System von fünf Puncten in einer Ebene überhaupt hat (Nr. 20). Der Grund davon liegt in dem bekannten Satze, dass durch fünf Puncte einer Ebene immer ein Kegelschnitt und nur einer beschrieben werden kann, dass folglich mit irgend fünf Puncten der Ebene immer auch schon der Kegelschnitt, in welchem sie liegen, vollkommen bestimmt ist. Sechs Puncte einer Ebene liegen im Allgemeinen nicht in einem Kegelschnitte. \NFolio{MB1}{479}Soll daher auch der sechste Punct in dem Kegelschnitte enthalten sein, welcher durch die fünf ersten geht, so ist eben damit eine Bedingung für die Lage des sechsten in der Ebene gegeben, und da zur vollkommenen Bestimmung eines Punctes in einer Ebene zwei Bedingungen erfordert werden, so bedarf es noch einer zweiten Bedingung für den sechsten, und so für jeden anderen Punct des Kegelschnitts. Diese zweite Bedingung ist aber das für jeden sechsten Punct hinzuzufügende Vieleckschnittsverhältniss.

27. Man habe in einer Ebene einen Kegelschnitt und ausserhalb desselben \(m\) beliebig genommene Puncte, wo \(m>1\). Von jedem derselben ziehe man an den Kegelschnitt zwei Tangenten, so erhält man \(2m\) Berührungspuncte, die ebenfalls von einander unabhängig sein werden, und aus denen man hinwiederum die ersten \(m\) Puncte finden kann. Construirt man nun aus den letzteren \(2m\) Puncten in Verbindung mit dem Kegelschnitte ein Netz, so sind nach dem Vorigen alle Vieleckschnittsverhältnisse desselben bekannt, wenn \(2m-3\) derselben gegeben sind. Dieselbe Anzahl von Vieleckschnittsverhältnissen muss daher auch gegeben sein, wenn man aus dem Kegelschnitte und den ersteren \(m\) Puncten ein Netz construirt, indem dieses Netz mit dem vorigen aus \(2m\) Puncten construirten identisch ist.

Man denke sich jetzt in der Ebene eines Kegelschnittes \(n\) beliebige Puncte innerhalb desselben, wo \(n>2\). Man nehme diese Puncte in einer gewissen Ordnung, und verbinde hiernach den ersten mit dem zweiten, den zweiten mit dem dritten, u. s. w., den \(n\)ten mit dem ersten durch gerade Linien, deren jede den Kegelschnitt in zwei Puncten schneiden wird. Dies giebt ein System von \(n\) von einander unabhängigen Geraden und von \(2n\) sich gegenseitig nicht bestimmenden Puncten im Kegelschnitte, aus welchen letzteren man umgekehrt die \(n\) Geraden und aus diesen die \(n\) anfänglichen Puncte finden kann. Das aus dem Kegelschnitte und den \(n\) anfänglichen Puncten construirte Netz ist daher einerlei mit demjenigen, welchem der Kegelschnitt und die darin enthaltenen \(2n\) Puncte zu Grunde liegen, und ist folglich seinen Vieleckschnittsverhältnissen nach vollkommen bestimmt, wenn \(2n-3\) derselben gegeben sind.

Hat man also endlich in der Ebene eines Kegelschnitts \(m+n\) Puncte, von denen \(m\) ausserhalb, \(n\) innerhalb der Curve liegen, so erhält man auf die eben besagte Weise ein System von \(2m+2n\) von einander unabhängigen Puncten im Kegelschnitte selbst, aus denen sich hinwiederum die anfänglichen \(m+n\) Puncte finden lassen; --- und damit ein System von \(2(m+n)-3\) von einander unabhängigen \NFolio{MB1}{480}Vieleckschnittsverhältnissen. Dass dieses gilt, auch wenn, gegen die vorhin gemachte Annahme, in \(m+n\) entweder \(m=1\) oder \(n=1\) oder 2 ist (nur muss \(m+n>1\) sein), davon überzeugt man sich leicht selbst, und kann somit den Satz folgendergestalt ganz allgemein ausdrücken:

\emph{Wird aus einem Kegelschnitte und irgend \(m\) in seiner Ebene, nicht in ihm selbst, liegenden Puncten ein Netz construirt, so müssen \(2m-3\) von einander unabhängige Vieleckschnittsverhältnisse gegeben sein, um alle übrigen finden zu können, --- also fünf Vieleckschnittsverhältnisse mehr, als wenn die \(m\) Puncte bloss unter sich, nicht auch mit dem Kegelschnitte in Verbindung gesetzt werden.}

\Sp{Beispiel}. \(A\), \(B\) (\Go{or-fig-MB1_480.8}{Fig. 8}) sind zwei Puncte innerhalb eines Kegelschnitts; die Gerade \(AB\) schneide ihn in \(C\) und \(D\). Man ziehe in diesen Puncten Tangenten, welche sich in \(E\) treffen; ziehe \(EA\), \(EB\), welche dem Kegelschnitte in \(F\), \(G\) begegnen; ziehe endlich \(DF\), \(CG\), welche \(CE\), \(DE\) in \(H\), \(I\) schneiden. Hier ist also die Zahl der anfänglichen Puncte, \(m=2\). Damit wird \(2m-3=1\), und es braucht daher bei dieser Figur nur \Sp{ein} Vieleckschnittsverhältniss gegeben zu sein, um die Werthe aller übrigen zu kennen; d. h. zwischen je zwei Vieleckschnittsverhältnissen wird eine Gleichung obwalten.

\Figs{\OneFig{MB1_480.8}{8}}
So ist z. B. die zwischen den zwei Dreieckschnittsverhältnissen
\[\begin{aligned} (CA:AD)(DI:IE)(EH:HC)&=p, \\ (CB:BD)(DI:IE)(EH:HC)&=q, \end{aligned}\]
stattfindende Gleichung:
\[pq=1,\]
ein Resultat, welches sich auch durch die Proportion darstellen lässt:
\[\frac{CA}{AD}.\Sic{127}\frac{DB}{BC}=\left(\frac{CH}{HE}\right)^{2}:\left(\frac{DI}{IE}\right)^{2}.\]
Eben so muss jedes andere Vieleckschnittsverhältniss durch \(p\) oder \(q\) ausgedrückt werden können, wie das Doppelschnittsverhältniss:
\[(CA:AD):(CB:BD)=p:q=p^{2}\]
und das ihm gleiche Viereckschnittsverhältniss:
\[(CE:EH)(HF:FD)(DE:EI)(IG:GC)=p^{2}.\]

\selectlanguage{german}\frenchspacing
\UnitStart{7}{No. 7}{7. Barycentrische Lösung der Aufgabe des Herrn Clausen in Crelle’s Journal 1829 Band 4 p. 391 (1830)}
\Source{\emph{Crelle’s Journal}~5 (1830). \emph{Gesammelte Werke}~I (1885), pp.~481--488}
\PaperTitle{\NFolio{MB1}{481}Barycentrische Lösung der Aufgabe des Herrn Clausen in Crelle's Journal 1829 Band 4 p. 391.}
\Center{[Crelle's Journal 1830 Band 5 p. 102--106.]}
\NFolio{MB1}{483}Wenn von zwei Dreiecken das eine in, das andere um einen Kreis beschrieben ist, und das erstere zugleich in das letztere eingeschrieben sein soll, so sieht man augenblicklich, dass man zu den Spitzen des ersteren die Berührungspuncte des letzteren mit dem Kreise zu nehmen hat. Eine sehr interessante, von Herrn \Sp{Clausen} a. a. O. vorgelegte und gelöste Aufgabe entsteht aber, wenn umgekehrt gefordert wird, dass die Spitzen des um den Kreis beschriebenen Dreiecks in den (verlängerten) Seiten des in ihn beschriebenen liegen sollen. Im Gegenwärtigen will ich diese Aufgabe auf Kegelschnitte überhaupt ausdehnen, und zeigen, wie sie mit Hülfe der barycentrischen Rechnung sich lösen lässt.

Sei \(ABC\) ein in und \(A'B'C'\) ein um einen Kegelschnitt beschriebenes Dreieck, und letzteres zugleich in ersteres beschrieben, so dass \(A'\) in \(BC\), \(B'\) in \(CA\) und \(C'\) in \(AB\) liegt. Weil der Kegelschnitt durch \(A\), \(B\), \(C\) gehen soll, so kann man seinen Ausdruck setzen:
\[fpA+gqB+hrC, \tag*{I)}\]
wo
\[\EqKey{or-eq-2039-1}\frac{1}{p}+\frac{1}{q}+\frac{1}{r}=0 \tag*{1)}\]
die Gleichung ist, welche zwischen den Veränderlichen des Ausdrucks bestehen muss. Und weil der Kegelschnitt die Seiten des Dreiecks \(A'B'C'\) berühren soll, so muss sein Ausdruck auch die Form haben:
\[ixA'+kyB'+lzC', \tag*{II)}\] \NFolio{MB1}{484}wo
\[\EqKey{or-eq-2039-2}\sqrt{x}+\sqrt{y}+\sqrt{z}=0 \tag*{2)}\]
die Gleichung zwischen den Veränderlichen des Ausdrucks ist\Fn{Setzt man nämlich, weil es nur auf das gegenseitige Verhältniss, nicht auf die absoluten Werthe von \(p\), \(q\), \(r\) ankommt, in I) und \Go{or-eq-2039-1}{1)} \[\frac{1}{r}=u, \quad \frac{1}{q}=-1,\] und damit \[\frac{1}{p}=1-u,\] so reducirt sich I) auf den Ausdruck I) im Barycentrischen Calcul \Go{or-1.3-s249}{§. 249}. Ebenso geht II) in die Form I) \Go{or-1.3-s258}{§. 258} über, wenn man \(\sqrt{z}=v\), \(\sqrt{y}=-1\) und damit \(\sqrt{x}=1-v\) setzt.}.

\Figs{\OneFig{MB1_483.unnumbered}{}}
Da ferner \(A'\) in \(BC\) u. s. w. liegen soll, so setze man
\[\left\{\begin{aligned} iA'&=agB+a'hC \\ kB'&=bhC+b'fA \\ lC'&=cfA+c'gB, \end{aligned}\right. \tag*{III)}\]
wo \(a\), \(a'\), \(b\), \(\ldots\) noch zu bestimmende Coefficienten sind. Substituirt man hieraus die Werthe von \(A'\), \(B'\), \(C'\) in II) und setzt der Kürze willen
\[\EqKey{or-eq-2041-3}b'y+cz=\xi, \quad c'z+ax=\eta, \quad a'x+by=\zeta, \tag*{3)}\]
so geht II) über in:
\[f\xi A+g\eta B+h\zeta C, \tag*{IV)}\]
und die hierdurch ausgedrückte Curve muss mit dem Kegelschnitt I) identisch sein. Für einen gemeinschaftlichen Punct beider auf einerlei Fundamentalpuncte bezogenen Curven I) und IV) verhält sich aber:
\[p:q:r=\xi:\eta:\zeta,\]
also auch
\[\frac{1}{p}:\frac{1}{q}:\frac{1}{r}=\frac{1}{\xi}:\frac{1}{\eta}:\frac{1}{\zeta},\]
folglich
\[\frac{1}{\xi}+\frac{1}{\eta}+\frac{1}{\zeta}=0,\]
oder
\[\EqKey{or-eq-2041-4}\eta\zeta+\zeta\xi+\xi\eta=0,\Sic{128}\]
wegen \Go{or-eq-2039-1}{1)}. Wären nun die Curven nicht identisch, so müssten sich aus \Go{or-eq-2041-4}{4)} in Verbindung mit \Go{or-eq-2039-2}{2)}, nachdem man in \Go{or-eq-2041-4}{4)} für \(\xi\), \(\eta\), \(\zeta\) aus \Go{or-eq-2041-3}{3)} ihre Werthe durch \(x\), \(y\), \(z\) ausgedrückt gesetzt hat, die Verhältnisswerthe von \(x\), \(y\), \(z\) für den oder die gemeinschaftlichen Puncte beider Curven finden lassen. Da aber die Curven alle Puncte mit einander \NFolio{MB1}{485}gemein haben sollen, so muss die Gleichung \Go{or-eq-2041-4}{4)} bestehen, was auch den Veränderlichen \(x\), \(y\), \(z\) für Werthe beigelegt werden, wenn nur damit immer auch die Gleichung \Go{or-eq-2039-2}{2)} erfüllt wird.

Nun giebt die Entwickelung von \Go{or-eq-2041-4}{4)}
\[\begin{aligned} 0=aa'x^{2}&+bc'yz+c'a'zx+abxy \\ +bb'y^{2}&+bcyz+ca'zx+a'b'xy \\ +cc'z^{2}&+b'c'yz+ca'\Sic{129}zx+ab'xy, \end{aligned}\]
und wenn man die Bedingungsgleichung \Go{or-eq-2039-2}{2)} rational darstellt:
\[0=x^{2}+y^{2}+z^{2}-2yz-2zx-2xy.\]
Nach der bekannten Methode der Multiplicatoren addire man jetzt diese zwei Gleichungen, nachdem man vorher die letztere mit einem unbestimmten Coefficienten \(m\) multiplicirt hat, und setze hierauf die Coefficienten von \(x^{2}\), \(y^{2}\), \(z^{2}\), \(xy\), \(yz\), \(zx\) jeden für sich gleich 0. Hiermit erhält man:
\[\begin{aligned} aa'+m&=0, \quad & bc+bc'+b'c'&=2m, \\ bb'+m&=0, \quad & ca+ca'+c'a'&=2m, \\ cc'+m&=0, \quad & ab+ab'+a'b'&=2m, \end{aligned}\]
und wenn man die aus den drei ersten Gleichungen fliessenden Werthe von \(a'\), \(b'\), \(c'\) in den drei letzteren substituirt:
\[(m-bc)^{2}=mb^{2}, \quad (m-ca)^{2}=mc^{2}, \quad (m-ab)^{2}=ma^{2},\]
also, wenn man \(m=n^{2}\) setzt:
\[n^{2}-bc=\pm nb, \quad n^{2}-ca=\pm nc, \quad n^{2}-ab=\pm na,\]
wo entweder zugleich die drei oberen oder zugleich die drei unteren Zeichen genommen werden müssen. Beides ist wegen der bleibenden Unbestimmtheit von \(n\) gleichgültig. Wollte man z. B. in der ersten Gleichung das untere und in den beiden anderen die oberen Zeichen nehmen, so würde man \(a=\infty\), \(b=-n\), \(c=0\), folglich \(a'=0\), \(b'=n\) und \(c'=\infty\) erhalten, und dadurch nach III) zu dem unstatthaften Resultate gelangen, dass \(A'\) und \(C'\) mit \(B\) zusammenfallen. Mit Annahme der oberen Zeichen findet sich nun leicht:
\[a=b=c=-\frac{1}{2}(1\pm\sqrt{5})n,\]
und damit
\[a'=b'=c'=-\frac{m}{a}=-\frac{n^{2}}{a}=-\frac{1}{2}(1\mp\sqrt{5})n=-\nu a,\]
wenn man
\[\frac{a'}{a}=\frac{1\mp\sqrt{5}}{1\pm\sqrt{5}}=-\nu;\]
d. i.
\[\frac{\sqrt{5}\mp 1}{\sqrt{5}\pm 1}=\nu\] \NFolio{MB1}{486}setzt. Drückt man somit \(b\), \(c\), \(a'\), \(b'\), \(c'\) in III) insgesammt durch \(a\) aus, so kommt
\[\left\{\begin{aligned} iA'&=agB-\nu ahC, \\ kB'&=ahC-\nu afA, \\ lC'&=afA-\nu agB, \end{aligned}\right. \tag*{V)}\]
und hieraus weiter:
\[kB'+\nu lC'=ahC-\nu^{2}agB.\]
Bezeichnet man daher die Durchschnitte von \(B'C'\) mit \(BC\), von \(C'A'\) mit \(CA\), von \(A'B'\) mit \(AB\), resp. durch \(I\), \(K\), \(L\), so ist
\[I\equiv kB'+\nu lC', \tag*{VI)}\]
und eben so
\[K\equiv lC'+\nu iA', \quad L\equiv iA'+\nu kB'.\]

Nach diesen Vorbereitungen sei zuerst der Kegelschnitt und das um ihn beschriebene Dreieck \(A'B'C'\) gegeben, und werde das einzuschreibende \(ABC\) gesucht. Die damit zugleich gegebenen Berührungspuncte des Kegelschnittes\Sic{130} \(B'C'\), \(C'A'\), \(A'B'\) heissen \(I'\), \(K'\), \(L'\), so hat man zufolge des Ausdrucks II) Barycentrischer Calcul \Go{or-1.3-s260}{§. 260}:
\[I'\equiv kB'+lC', \quad K'\equiv lC'+iA', \quad L'\equiv iA'+kB'. \tag*{VII)}\]
Hiernach verhält sich
\[B'I':I'C'=l:k,\]
und auf gleiche Art wegen VI)
\[B'I:IC'=\nu l:k,\]
folglich
\[B'I:IC'=\nu.B'I':I'C'=(\sqrt{5}\mp 1)B'I':(\sqrt{5}\pm 1)I'C',\]
und eben so
\[C'K:KA'=\nu.C'K':K'A', \quad A'L:LB'=\nu.A'L':L'B'.\]
Hiermit kann man die Puncte \(I\), \(K\), \(L\) finden, welche mit den gegenüberliegenden Spitzen \(A'\), \(B'\), \(C'\) verbunden, die Seiten des in den Kegelschnitt einzuschreibenden Dreiecks \(ABC\) bestimmen.

Wenn zweitens aus dem eingeschriebenen Dreieck \(ABC\) das umschriebene \(A'B'C'\) gefunden werden soll, so lege man an den Kegelschnitt in \(A\), \(B\), \(C\) die Berührenden \(GH\), \(HF\), \(FG\), so dass \(FGH\) ein umschriebenes Dreieck ist; und ziehe die Geraden \(AF\), \(BG\), \(CH\), welche \(BC\), \(CA\), \(AB\), resp. in \(F'\), \(G'\), \(H'\) schneiden. Vermöge des Ausdruckes I) ist alsdann:
\[\left\{\begin{aligned} F&\equiv gB+hC-fA, \\ G&\equiv hC+fA-gB, \\ H&\equiv fA+gB-hC, \end{aligned}\right. \tag*{VIII)}\] \NFolio{MB1}{487}(Bar. Calc. \Go{or-1.3-s268}{§. 268}), und daher \(gB+hC\equiv\) dem Durchschnitte von \(BC\) mit \(AF\equiv F'\), und ebenso
\[hC+fA\equiv G', \quad fA+gB\equiv H'.\]
Es verhält sich daher
\[BF':F'C=h:g,\]
und wegen V)
\[BA':A'C=-\nu h:g,\]
oder
\[BA':CA'=\nu h:g,\]
folglich
\[BA':CA'=\nu.BF':F'C=(\sqrt{5}\mp 1)BF':(\sqrt{5}\pm 1)F'C,\]
und ebenso:
\[CB':AB'=\nu.CG':G'A, \quad AC':BC'=\nu.AH':H'B.\]
Mittelst dieser Proportionen können also die in \(BC\), \(CA\), \(AB\) resp. liegenden Spitzen \(A'\), \(B'\), \(C'\) des umschriebenen Dreiecks gefunden werden.

Uebrigens hat jede dieser beiden Aufgaben zwei Auflösungen, wegen des zweideutigen Werthes von \(\nu\), der durch die quadratische Gleichung
\[\nu^{2}-3\nu+1=0\]
gegeben ist.

\Sp{Zusätze}. 1) Drückt man \(I'\), \(K'\), \(L'\) in VII) mit Hülfe der Gleichung V) durch \(A\), \(B\), \(C\) aus, so kommt:
\[\begin{array}{lrrr} I'\equiv kB'+lC'\equiv & (1-\nu)fA & -\nu gB & +hC, \\ K'\equiv lC'+iA'\equiv & fA & +(1-\nu)gB & -\nu hC, \\ L'\equiv l\Sic{131}A'+kB'\equiv & -\nu fA & +gB & +(1-\nu)hC. \end{array}\]
Man multiplicire den Ausdruck für \(K'\) mit \(v\Sic{132}\) und ziehe ihn von dem Ausdrucke für \(L'\) ab. Dies giebt:
\[-2\nu fA+(1-\nu+\nu^{2})gB+(1-\nu+\nu^{2})hC,\]
welches daher der Ausdruck eines Punctes in der Linie \(K'L'\) sein muss, und welcher sich wegen
\[\nu^{2}=3\nu-1\]
auf
\[-2\nu fA+2\nu gB+2\nu hC\equiv -fA+gB+hC\equiv F\]
(vergl. VIII) reducirt. Es liegen daher \(K'\), \(L'\) mit \(F\), und ebenso \(L'\), \(I'\) mit \(G\); \(I'\), \(K'\) mit \(H\) in gerader Linie, wodurch folgender merkwürdige Satz entsteht:

\emph{Wenn von zwei Dreiecken \(ABC\) und \(A'B'C'\) das erste in und das zweite um einen Kegelschnitt beschrieben ist, und zugleich die Spitzen des zweiten in den Seiten des ersten liegen, so stehen in derselben Beziehung zu einander das eingeschriebene Dreieck \(I'K'L'\), dessen} \NFolio{MB1}{488}\emph{Spitzen die Berührungspuncte des umschriebenen Dreiecks \(A'B'C'\) sind, und das umschriebene Dreieck \(FGH\), dessen Seiten die an den Kegelschnitt in den Spitzen des eingeschriebenen Dreiecks \(ABC\) gezogenen Berührenden sind, indem auch hier die Spitzen von \(FGH\) in den Seiten von \(I'K'L'\) liegen.}

2) Die drei Geraden, welche die Spitzen eines um einen Kegelschnitt beschriebenen Dreiecks mit den gegenüberliegenden Berührungspuncten verbinden, schneiden sich bekanntlich in einem Puncte. Heisse \(P\) dieser Punct für das umschriebene Dreieck \(A'B'C'\), so ist
\[P\equiv iA'+kB'+lC',\]
(Bar. Calc. \Go{or-1.3-s260}{§. 260}). Setzt man ferner
\[Q\equiv fA+gB+hC,\]
so kommt, wenn davon die Ausdrücke für \(F\), \(G\), \(H\) in VIII) subtrahirt werden: \(2fA\), \(2gB\), \(2hC\), d. h. bei dem umschriebenen und den Kegelschnitt in \(A\), \(B\), \(C\) berührenden Dreiecke \(FGH\) schneiden sich \(FA\), \(GB\), \(HC\) gemeinschaftlich in \(Q\). Nun folgt durch Addition der Gleichungen V)
\[iA'+kB'+lC'=a(1-\nu)(fA+gB+hC),\]
d. i. \(P\equiv Q\); also:

\emph{Die sechs Linien \(A'I'\), \(B'K'\), \(C'L'\), \(FA\), \(GB\), \(HC\) schneiden sich in einem Puncte.}

\selectlanguage{german}\frenchspacing
\UnitStart{8}{No. 8}{8. Ueber eine besondere Art dualer Verhältnisse zwischen Figuren im Raume (1833)}
\Source{\emph{Crelle’s Journal}~10 (1833). \emph{Gesammelte Werke}~I (1885), pp.~489--515}
\PaperTitle{\NFolio{MB1}{489}Ueber eine besondere Art dualer Verhältnisse zwischen Figuren im Raume.}
\Center{[Crelle's Journal 1833 Band 10 p. 317--341.]}
\NFolio{MB1}{491}Zu den vorliegenden geometrischen Untersuchungen bin ich zunächst durch einige, bei Beschäftigung mit der Statik erhaltene, an sich sehr einfache Resultate veranlasst worden. Ich fand nämlich, dass von den zwei Kräften, auf welche ein System von Kräften im Raume immer reducirbar ist, und welche im Allgemeinen nicht in einer und derselben Ebene liegen, die Richtung der einen nach Willkür genommen werden kann; dass ferner, wenn die Richtung der einen Kraft durch einen gegebenen Punct geht, die Richtung\Sic{133} in einer mit dem Puncte bestimmten und ihn enthaltenden Ebene liegen muss, und dass umgekehrt, wenn die eine Richtung in einer gegebenen Ebene enthalten ist, die andere einen mit der Ebene gegebenen und in ihr begriffenen Punct trifft. Auf diese Weise entspricht also in Bezug auf ein System von Kräften jedem Puncte des Raumes eine gewisse Ebene, jeder Ebene ein Punct, und jeder Geraden, als der Richtung der einen von zwei mit dem System gleichwirkenden Kräften, eine andere Gerade als die Richtung der anderen Kraft; und es entstehen somit zwischen allen Theilen des Raumes duale Verhaltnisse\Sic{134}, die im Allgemeinen von derselben Beschaffenheit sind, als die in neueren Zeiten schon öfter behandelten Dualitätsverhältnisse der Figuren, nur dass hier die beschränkende Bedingung hinzukommt, dass die einem Puncte entsprechende Ebene durch ihn selbst geht, und dass in jeder Ebene der ihr entsprechende Punct selbst liegt.

Ich habe nun diese Verhältnisse, abgesehen von ihrem statischen Ursprunge, rein geometrisch zu behandeln gesucht, und theile was ich gefunden jetzt mit, in der Hoffnung, dass mehrere aus jener speciellen Voraussetzung hervorgehende Beziehungen nicht ohne Interesse sein werden. Insbesondere dürfte die hier gegebene Construction von Polyedern, die zugleich in und um einander beschrieben sind, so wie das System von Linien, deren jede sich selbst zur entsprechenden hat, und welche bei einem System von Kräften die Axen sind, für welche die Momentensumme der Kräfte Null ist, \NFolio{MB1}{492}einige Aufmerksamkeit verdienen. Zum Schlusse habe ich noch den Zusammenhang erörtert, der zwischen diesen Dualitätsverhältnissen und statischen Sätzen obwaltet.

\ShortRule
1. Seien \(x\), \(y\), \(z\) und \(x'\), \(y'\), \(z'\) die recht- oder schiefwinkeligen Coordinaten zweier Puncte \(P\) und \(P'\), und diese sechs Grössen durch eine einzige Gleichung,
\[V=0,\]
mit einander verbunden. Giebt man alsdann den Coordinaten \(x\), \(y\), \(z\) oder \(x'\), \(y'\), \(z'\) bestimmte Werthe, so wird \(V=0\) eine Gleichung zwischen nur noch drei Unbestimmten \(x'\), \(y'\), \(z'\) oder \(x\), \(y\), \(z\). Die beiden Puncte werden daher durch die Gleichung in eine solche Abhängigkeit von einander gebracht, dass, wenn der Ort des einen \(P\) oder \(P'\) bestimmt ist, der andere \(P'\) oder \(P\) in einer damit gegebenen Fläche liegt.

2. Werde nun verlangt, dass die Fläche, in welcher \(P'\) für einen bestimmten Ort von \(P\) liegt, stets eine Ebene sei, wo auch \(P\) angenommen werde. Zu diesem Ende muss \(V\) von der Form sein:
\[Lx'+My'+Nz'+O,\]
wo \(L\), \(M\), \(N\), \(O\) beliebige Functionen von \(x\), \(y\), \(z\) sind; und nach der Beschaffenheit dieser Functionen richtet sich die Natur der Fläche, in welcher für einen willkürlich gegebenen Ort von \(P'\) der Punct \(P\) begriffen ist. Soll daher auch letztere Fläche stets eine Ebene sein, so müssen \(L\), \(M\), \(N\), \(O\) lineäre Functionen von \(x\), \(y\), \(z\), und daher die Gleichung \(V=0\) von der Form sein:
\[\begin{gathered} (ax+by+cx\Sic{135}+d)x'+(a'x+b'y+c'z+d')y' \\ +(a''x+b''y+c''z+d'')z'+a'''x+b'''y+c'''z+d'''=0. \end{gathered} \tag*{\emph{A})}\]
Die Constanten \(a\), \(b\), \(c\), \(d\), \(a'\), \(\ldots\), \(d'''\) als gegeben angenommen, entspricht alsdann jedem Puncte \(P\) eine Ebene \(p'\), als der geometrische Ort des Punctes \(P'\), und jedem \(P'\) eine Ebene \(p\), als der Ort von \(P\). Ist ferner eine lineäre Gleichung zwischen \(x'\), \(y'\), \(z'\), als Gleichung der Ebene \(p'\) gegeben, und setzt man die Coefficienten dieser Gleichung den Coefficienten derselben Coordinaten in \emph{A}) proportional, so erhält man drei lineäre Gleichungen zwischen \(x\), \(y\), \(z\), aus denen sich letztere Coordinaten, und damit der Punct \(P\) bestimmen lassen. Mithin gehört auch umgekehrt jedem Puncte \(P'\) irgend einer gegebenen Ebene \(p'\) einer und derselbe Punct \(P\), sowie jedem Puncte \(P\) einer Ebene \(p\) einer und derselbe Punct \(P'\) zu.

Hiernach hat man also zwei Systeme von Puncten und Ebenen, --- das eine, dessen Coordinaten mit \(x\), \(y\), \(z\) bezeichnet worden, und \NFolio{MB1}{493}welches \(S\) heisse, das andere \(S'\) mit den Coordinaten \(x'\), \(y'\), \(z'\), --- und diese zwei Systeme stehen in einer solchen gegenseitigen Beziehung, dass jedem Puncte \(P\) und jeder Ebene \(p\) des einen eine Ebene \(p'\) und ein Punct \(P'\) des anderen entspricht.

Der Kürze wegen wollen wir die einem Puncte entsprechende Ebene die \Sp{Gegenebene} des Punctes, und den einer Ebene entsprechenden Punct den \Sp{Gegenpunct} der Ebene nennen.

3. Zwischen einem Puncte und seiner Gegenebene, oder einer Ebene und ihrem Gegenpuncte findet demnach immer die Beziehung statt, dass die Coordinaten dieses Punctes und die Coordinaten irgend eines Punctes der Ebene der Gleichung \emph{A}) Genüge leisten. Und umgekehrt: Hat man zwei Puncte, durch deren Coordinaten die Gleichung erfüllt wird, so liegt jeder von ihnen in der Gegenebene des anderen.

Ist folglich \(P\) ein Punct in der Gegenebene von \(P'\), so wird durch die Coordinaten von \(P\) und \(P'\) die Gleichung \emph{A}) erfüllt, und es ist auch \(P'\) ein Punct in der Gegenebenen\Sic{136} von \(P\); oder mit anderen Worten: Hat man eine Ebene \(p\) und einen darin liegenden Punct \(P\), so liegt auch der Gegenpunct \(P'\) der ersteren in der Gegenebene \(p'\) des letzteren.

Liegen daher vier oder mehrere Puncte in einer Ebene, so müssen die Gegenebenen der Puncte den Gegenpunct der Ebene in sich enthalten, und sich daher in diesem Puncte gemeinschaftlich schneiden. Und umgekehrt: Schneiden sich vier oder mehrere Ebenen in einem Puncte, so liegen die Gegenpuncte der Ebenen in einer Ebene, nämlich in der Gegenebene des Punctes.

Wir schliessen hieraus weiter: Sind mehrere Puncte \(R\), \(S\), \(T\), \(\ldots\) zweien Ebenen \(p\), \(q\) gemeinsam, liegen sie also in der Durchschnittslinie der beiden Ebenen, so muss auch die Gegenebene jedes der Puncte sowohl den Gegenpunct \(P'\) der Ebene \(p\), als den \(Q'\) der Ebene \(q\), mithin die Linie \(P'Q'\) enthalten, d. h. liegen drei oder mehrere Puncte in einer Geraden, so schneiden sich die Gegenebenen der Puncte ebenfalls in einer Geraden. Auf ähnliche Art wird der umgekehrte Satz bewiesen, dass von drei oder mehreren sich in einer Linie schneidenden Ebenen die Gegenpuncte gleichfalls in einer Geraden enthalten sind.

So wie also jeder Punct seine Gegenebene, und jede Ebene ihren Gegenpunct hat, so entspricht auch jeder \Sp{geraden Linie} eine \Sp{Gegenlinie} dergestalt, dass eines jeden in der einen Linie genommenen Punctes Gegenebene die andere Linie in sich enthält, \NFolio{MB1}{494}und einer jeden durch die eine Linie gelegten Ebene Gegenpunct in der anderen Linie sich findet.

4. Ohne uns mit weiterer Entwickelung dieser zudem schon mehrfach behandelten reciproken Verhältnisse aufzuhalten, wollen wir jetzt zwischen den beiden Systemen die specielle Beziehung annehmen, \emph{dass jeder Punct \(P'\) des Systems \(S'\) in seiner dem System \(S\) angehörigen Gegenebene \(p\) selbst enthalten ist}, dass also die Gleichung \emph{A}), da sie als Gleichung der Ebene \(p\) angesehen werden kann, auch dann noch besteht, wenn man \(x=x'\), \(y=y'\), \(z=z'\) setzt. Dies giebt aber:
\[\begin{gathered} ax'^{2}+b'y'^{2}+c''z'^{2}+(b''+c')y'z'+(c+a'')z'x'+(a'+b)x'y' \\ +(d+a''')x'+(d'+b''')y'+(d''+c''')z'+d'''=0; \end{gathered}\]
und da diese Gleichung für jede beliebige Annahme des \(P'\) oder \((x', y', z')\) Gültigkeit haben soll, so muss sein:
\[\begin{gathered} a=0, \quad b'=0, \quad c''=0, \quad c'=-b'', \quad a''=-c, \quad b=-a', \\ a'''=-d, \quad b'''=-d', \quad c'''=-d'', \quad d'''=0. \end{gathered}\]
Hiermit zieht sich die Gleichung \emph{A}) zusammen in:
\[\begin{gathered} (-a'y+cz+d)x'+(a'x-b''z+d')y'+(-cx+b''y+d'')z' \\ -dx-d'y-d''z=0, \end{gathered}\]
oder wenn wir mehrerer Einfachheit willen statt der Coefficienten \(b''\), \(c\), \(a'\), \(d\), \(d'\), \(d''\) von jetzt an \(a\), \(b\), \(c\), \(f\), \(g\), \(h\) schreiben:
\[\begin{gathered} (bz-cy+f)x'+(cx-az+g)y'+(ay-bx+h)z' \\ -fx-gy-hz=0. \end{gathered} \tag*{\emph{B})}\]

Da, wie man leicht wahrnimmt, diese Gleichung ungeändert bleibt, wenn \(x\), \(y\), \(z\) mit \(x'\), \(y'\), \(z'\) gegenseitig vertauscht werden, so liegt nunmehr nicht allein, wie verlangt wurde, jeder Punct \(P'\) des Systems \(S'\) in seiner dem System \(S\) angehörigen Gegenebene \(p\), sondern auch jeder Punct \(P\) des letzteren Systems in seiner Gegenebene \(p'\) des ersteren. Aus demselben Grunde erhellet ferner, dass von zwei zusammenfallenden Puncten \(P\) und \(P'\) des einen und anderen Systems auch die Gegenebenen zusammenfallen, wogegen im Vorigen dem Puncte \((p, q, r)\), wenn er als dem System \(S'\) angehörig betrachtet wurde, eine Gegenebene zukam, deren Gleichung
\[(ax+by+\ldots)p+(a'x+b'y+\ldots)q+\ldots=0\]
war, und demselben Puncte, als einem Puncte des Systems \(S\), eine Gegenebene entsprach, deren Gleichung
\[(ax'+a'y'+\ldots)p+(bx'+b'y'+\ldots)q+\ldots=0.\]

Durch die Gleichung \emph{B}) sind demnach \Sp{alle Puncte und Ebenen des Raumes} in eine solche gegenseitige Beziehung gesetzt, \NFolio{MB1}{495}dass je ein Punct und eine Ebene zusammengehören, und ersterer in letzterer enthalten ist. Aller Unterschied zwischen den beiden Systemen \(S\) und \(S'\) ist daher jetzt als gänzlich aufgehoben anzusehen.

5. Nichts desto weniger aber werden die bei der allgemeinen Betrachtung in Nr. 3 gefundenen Sätze auch jetzt noch gültig bleiben. Ist daher \(p\) eine Ebene, und \(Q\) irgend ein in ihr liegender Punct, so ist auch der Gegenpunct \(P'\) von \(p\) in der Gegenebene \(q'\) von \(Q\) enthalten; und da jetzt \(P'\) in \(p\), und \(Q\) in \(q'\) selbst liegt, so liegen \(P'\) und \(Q\) in dem gegenseitigen Durchschnitte von \(p\) und \(q'\), und wir können den Satz auch folgendergestalt ausdrücken:

\SecKey{8-i2067}I) \emph{Wenn von zwei sich schneidenden Ebenen der Gegenpunct der einen in der Durchschnittslinie liegt, so ist darin auch der Gegenpunct der anderen begriffen; und wenn von zwei Puncten die Gegenebene des einen den anderen Punct trifft, so enthält auch die Gegenebene des anderen den ersteren Punct.} Hieraus folgern wir ebenso wie vorhin weiter:

\SecKey{8-i2068}II) \emph{Von mehreren in einer Ebene liegenden Puncten schneiden sich die Gegenebenen in einem Puncte, welcher in ersterer Ebene liegt und ihr Gegenpunct ist.}

\SecKey{8-i2069}III) \emph{Von mehreren sich in einem Puncte schneidenden Ebenen liegen die Gegenpuncte in einer Ebene, welche ersteren Punct enthält und seine Gegenebene ist.}

\SecKey{8-i2070}IV) \emph{Alle geraden Linien des Raumes lassen sich paarweise als Linien und Gegenlinien zusammennehmen, und jedes dieser Paare besitzt die Eigenschaft, dass von allen in der einen Linie genommenen Puncten die Gegenebenen die andere Linie in sich enthalten; dass also jeder Punct der einen Linie die durch ihn und die andere Linie gelegte Ebene zu seiner Gegenebene hat, und dass ebenso umgekehrt der Gegenpunct einer jeden durch die eine Linie gelegten Ebene der Durchschnitt der Ebene mit der anderen Linie ist.}

\SecKey{8-i2071}V) \emph{Eine durch zwei Puncte gezogene Gerade hat daher den Durchschnitt der Gegenebenen der Puncte zur Gegenlinie, und von der Durchschnittslinie zweier Ebenen ist die Linie, welche die Gegenpuncte der Ebenen verbindet, die Gegenlinie.}

Eine unmittelbare Folgerung aus diesen Eigenschaften der Gegenlinien ist noch:

\SecKey{8-i2073}VI) \emph{Von mehreren in einer Ebene liegenden Geraden schneiden sich die Gegenlinien in einem Puncte der Ebene, nämlich im Gegenpuncte der letzteren; und von mehreren in einem Puncte zusammentreffenden Geraden sind die Gegenlinien in einer durch den Punct gehenden Ebene, in der Gegenebene des Punctes, enthalten.}

\NFolio{MB1}{496}6. Um uns diese Sätze durch ein Beispiel noch deutlicher zu machen, wollen wir die Gegenpuncte der drei Coordinatenebenen zu bestimmen suchen.

Die Gleichung zwischen \(x'\), \(y'\), \(z'\) für die Ebene der \(y\), \(z\) ist: \(x'=0\), was auch \(y'\) und \(z'\) für Werthe haben mögen. Hiernach müssen in \emph{B}) die Coefficienten von \(y'\) und \(z'\), und die Summe der mit \(x'\), \(y'\), \(z'\) nicht behafteten Glieder Null sein; also:
\[\begin{aligned} cx-az+g&=0, \\ ay-bx+h&=0, \\ fx+gy+hz&=0. \end{aligned}\]
Multiplicirt man diese drei Gleichungen resp. mit \(h\), \(-g\), \(a\) und addirt sie, so kommt:
\[(af+bg+ch)x=0,\]
also \(x=0\), und daher
\[y=-\frac{h}{a}, \quad z=\frac{g}{a}.\]
Dies sind demnach die drei Coordinaten des Gegenpunctes der Ebene der \(y\), \(z\). Wir wollen ihn \(A\) nennen; wegen \(x=0\) liegt er, wie gehörig, in der Ebene selbst. Auf gleiche Art ergeben sich die Coordinaten des Gegenpunctes \(B\) der Ebene der \(z\), \(x\):
\[x=\frac{h}{b}, \quad y=0, \quad z=-\frac{f}{b},\]
und des Gegenpunctes \(C\) der Ebene \(x\), \(y\):
\[x=-\frac{g}{c}, \quad y=\frac{f}{c}, \quad z=0,\]
von denen \(B\) in der Ebene der \(z\), \(x\); \(C\) in der Ebene der \(x\), \(y\) enthalten ist. Sämmtliche drei Puncte aber liegen in der Ebene, welcher die Gleichung
\[fx+gy+hz=0\]
zukommt. Diese Ebene ist nach \Go{or-8-i2069}{III)} die Gegenebene des Punctes, in welchem sich die drei Coordinatenebenen schneiden, also des Anfangspunctes \(M\) der Coordinaten. Auch reducirt sich in der That für \(x'=0\), \(y'=0\), \(z'=0\) die Gleichung \emph{B}) auf
\[fx+gy+hz=0.\]
Endlich sind von den Axen der \(x\), \(y\), \(z\) resp. die Linien \(BC\), \(CA\), \(AB\) die Gegenlinien.

7. Die wenigen bis jetzt erhaltenen Resultate reichen hin, um ein System auf besagte Weise sich entsprechender Puncte und Ebenen ohne weitere Hülfe des Calculs construiren zu können. Da \NFolio{MB1}{497}nämlich die Winkel, welche die Coordinatenebenen mit einander machen, ganz willkürlich sind, so lege man durch einen Punct \(M\) nach Belieben drei Ebenen \(\alpha\), \(\beta\), \(\gamma\) als Coordinatenebenen. In \(\alpha\) und \(\beta\) nehme man willkürlich zwei Puncte \(A\) und \(B\), welche die Gegenpuncte dieser Ebenen seien. Durch die Lage von \(A\) sind die Verhältnisse \(h:a\), \(g:a\), und durch \(B\) die Verhältnisse \(h:b\), \(f:b\), also durch beide Puncte die Verhältnisse zwischen \(f\), \(g\), \(h\), \(a\), \(b\) bestimmt.

Man lege durch \(A\), \(B\), \(M\) eine neue Ebene \(\mu\); sie ist die Gegenebene von \(M\), und enthält in ihrem Durchschnitte mit der Ebene \(\gamma\) den Gegenpunct von \(\gamma\). Man nehme daher in diesem Durchschnitte von \(\mu\) mit \(\gamma\) beliebig einen Punct \(C\), als Gegenpunct von \(\gamma\). Mit ihm ist noch das Verhältniss gegeben, in welchem \(c\) zu \(f\) oder \(g\) steht; und da somit die Verhältnisse zwischen allen sechs in der Gleichung \emph{B}) vorkommenden Constanten bestimmt sind, so muss es möglich sein, auch für jeden anderen Punct \(D\) seine Gegenebene \(\delta\), und für jede Ebene \(\delta\) ihren Gegenpunct \(D\) zu bestimmen.

\Figs{\OneFig{MB1_497.unnumbered}{}}
8. \emph{a}) Liege der gegebene Punct \(D\), dessen Gegenebene gesucht werden soll, zuerst in dem Durchschnitte der Ebenen \(\beta\) und \(\gamma\), oder in \(\beta\gamma\), wenn wir der Kürze willen den Durchschnitt zweier Ebenen durch Nebeneinanderstellung der die Ebenen bezeichnenden Buchstaben ausdrücken. Da von \(\beta\) und \(\gamma\) die Gegenpuncte resp. \(B\) und \(C\) sind, so ist nach \Go{or-8-i2071}{V)} von der Linie \(\beta\gamma\) die Gegenlinie \(BC\), und folglich nach \Go{or-8-i2070}{IV)} von \(D\) die Gegenebene \(BCD\). Auf gleiche Art ist \(CAD\) oder \(ABD\) die Gegenebene von \(D\), wenn \(D\) in \(\gamma\alpha\) oder \(\alpha\beta\) sich befindet.

\emph{b}) Eben so erhellt, dass, wenn der Punct \(D\) in einer der drei Linien \(BC\), \(CA\), \(AB\) liegt, seine Gegenebene durch ihn und resp. durch \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\) gelegt werden muss.

\emph{c}) Sei jetzt der Punct \(D\) willkürlich genommen. Man lege durch ihn und durch die drei Linien \(BC\), \(CA\), \(AB\) die Ebenen \(BCD\), \(CAD\), \(ABD\), welche die Linien \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\) resp. in \(A'\), \(B'\), \(C'\) schneiden, so sind dies die Gegenpuncte jener drei sich in \(D\) schneidenden \NFolio{MB1}{498}Ebenen \Go{or-8-i2070}{IV)}, und folglich \Go{or-8-i2069}{(III)} \(A'\), \(B'\), \(C'\) mit \(D\) in einer Ebene, welche die Gegenebene von \(D\), und daher die gesuchte \(\delta\) ist.

Da \(D\) selbst in \(\delta\) liegt, so hätten zur Bestimmung von \(\delta\) schon zwei der drei Puncte \(A'\), \(B'\), \(C'\) hingereicht. Dass auch der dritte in \(\delta\) mit enthalten ist, führt uns zu einer merkwürdigen Eigenschaft unserer Figur. Diese besteht, wenn wir sie etwas aufmerksamer betrachten, aus zwei Tetraedern \(A'B'C'M\) und \(ABCD\). Das erstere ist von den vier Flächen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) begrenzt und um das andere umschrieben, weil \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) resp. die Puncte \(A\), \(B\), \(C\), \(D\) als ihre Gegenpuncte enthalten. Zugleich aber ist es in das andere eingeschrieben, weil \(A'\), \(B'\), \(C'\), \(M\) die Gegenpuncte der Flächen \(BCD\), \(CAD\), \(ABD\), \(ABC\) des anderen sind. Hiermit haben wir also zwei Tetraeder, deren jedes in das andere zugleich um- und eingeschrieben ist, und wir können nun die vorhin gedachte Eigenschaft folgendergestalt in Worte fassen:

\emph{Wenn von zwei Tetraedern \(A'B'C'M\) und \(ABCD\) die vier Ecken \(A'\), \(B'\), \(C'\), \(M\) des einen in den vier Flächen \(BCD\), \(CDA\), \(DAB\), \(ABC\) des anderen, und drei Ecken, \(A\), \(B\), \(C\), des anderen in den Flächen \(B'C'M\), \(C'MA'\), \(MA'B'\) des ersteren liegen, so liegt auch die vierte Ecke \(D\) des anderen in der vierten Fläche \(A'B'C'\) des ersteren, und das eine Tetraeder ist in Bezug auf das andere zugleich um- und eingeschrieben.}

\emph{d}) Die Gegenebene von \(D\) kann auch dergestalt gefunden werden, dass man durch \(D\) und die Linien \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\) drei Ebenen \(D\beta\gamma\), \(D\gamma\alpha\), \(D\alpha\beta\) legt. Schneiden diese die Linien \(BC\), \(CA\), \(AB\) resp. in \(A''\), \(B''\), \(C''\), so sind dies \Go{or-8-i2070}{(IV)} die Gegenpuncte der drei Ebenen, und die durch \(A''\), \(B''\), \(C''\), \(D\) zu legende Ebene wird \Go{or-8-i2069}{(III)} gleichfalls die Gegenebene von \(D\) sein.

Man bemerke indessen, dass, da die drei Ebenen \(\alpha\), \(\beta\), \(\gamma\) den Punct \(M\) gemeinschaftlich haben, und sich daher die drei Ebenen \(D\beta\gamma\), \(D\gamma\alpha\), \(D\alpha\beta\) in der Geraden \(DM\) schneiden, die Gegenpuncte \(A''\), \(B''\), \(C''\) der letzteren Ebenen gleichfalls in einer Geraden, in der Gegenlinie von \(DM\), liegen. Durch diese drei Puncte allein wird daher noch nicht die Gegenebene von \(D\) bestimmt, wohl aber schon durch irgend zwei derselben und den Punct \(D\) selbst. Da übrigens ein Punct nur eine Gegenebene haben kann, so müssen \(A''\), \(B''\), \(C''\) mit \(A'\), \(B'\), \(C'\) in einer Ebene enthalten sein; und da erstere drei Puncte resp. in den Linien \(BC\), \(CA\), \(AB\) liegen, so sind sie nichts Anderes, als die Durchschnitte der Seiten des Dreiecks \(ABC\) mit der Ebene \(A'B'C'\); woraus wiederum hervorgeht, dass \(A''\), \(B''\), \(C''\) in einer Geraden liegen, nämlich in dem gegenseitigen Durchschnitte der Ebenen \(ABC\) und \(A'B'C'\).

\NFolio{MB1}{499}9. Wir gehen jetzt zu der umgekehrten, aber ganz analog zu lösenden Aufgabe fort: Für eine gegebene Ebene \(\delta\) den Gegenpunct \(D\) zu finden.

\emph{a}) Wenn die Ebene \(\delta\) durch eine der sechs Linien \(BC\), \(CA\), \(AB\), \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\) geführt ist, so liegt ihr Gegenpunct daselbst, wo sie resp. von \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\), \(BC\), \(CA\), \(AB\) geschnitten wird.

\emph{b}) Hat die Ebene \(\delta\) irgend eine andere Lage, so schneide sie die Linien \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\) in den Puncten \(A'\), \(B'\), \(C'\). Von diesen drei in \(\delta\) liegenden Puncten sind \(A'BC\), \(B'CA\), \(C'AB\) die Gegenebenen, deren gegenseitiger Durchschnittspunct mithin \Go{or-8-i2068}{(II)} ebenfalls in \(\delta\) liegt und der gesuchte Gegenpunct \(D\) von \(\delta\) ist. Da \(\delta\) und die drei Ebenen \(A'BC\), \(\ldots\) sich in \(D\) schneiden, so sind schon zwei dieser Ebenen nebst \(\delta\) hinreichend, um \(D\) zu finden. Auch gewahrt man leicht, wie diese Construction gleichfalls zu dem obigen Satze von den in und um einander beschriebenen Tetraedern hinführt.

\emph{c}) Noch ein Verfahren, um für eine beliebige Ebene \(\delta\) den Gegenpunct zu finden, besteht im Folgenden. Schneide \(\delta\) die Linien \(BC\), \(CA\), \(AB\) in den Puncten \(A''\), \(B''\), \(C''\). Man lege durch letztere und durch \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\) die Ebenen \(A''\beta\gamma\), \(B''\gamma\alpha\), \(C''\alpha\beta\), so sind dies die Gegenebenen von \(A''\), \(B''\), \(C''\), und schneiden sich daher in einer geraden Linie, weil \(A''\), \(B''\), \(C''\) in einer Geraden, in dem Durchschnitte von \(\delta\) mit \(ABC\) liegen. Jede dieser beiden Linien ist mithin die Gegenlinie der anderen; und da die letztere Gerade in der Ebene \(\delta\) liegt, so muss der Durchschnitt der ersteren Geraden mit \(\delta\) der Gegenpunct von \(\delta\) sein.

10 Dass und wie zu einem gegebenen Tetraeder ein zweites construirt werden kann, welches in Bezug auf das erste zugleich ein- und umschrieben ist, habe ich bereits in einem kleinen, im III. Bande von \Sp{Crelle's} Journal Seite 273 etc. befindlichen Aufsatze gezeigt. Mit Hülfe der eben entwickelten Theorie sieht man aber leicht, wie diese Construction sich verallgemeinern lässt, und wie es möglich ist:

\emph{Zu irgend einem gegebenen Polyeder ein anderes zu construiren, welches eben so viel Ecken und Flächen, als das erstere Flächen und Ecken hat, und dessen Ecken in den Flächen des ersteren liegen, dessen Flächen aber die Ecken des ersteren in sich enthalten.}

Sei um diese Aufgabe zu lösen, \(S\) eine Ecke des gegebenen Polyeders, \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) seien die in \(S\) in der Ordnung, wie sie aufeinander folgen, zusammenstossenden Flächen, so dass \(\alpha\) mit \(\beta\), \(\beta\) mit \(\gamma\), u. s. w. eine gemeinsame Kante hat. Man suche von \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) die Gegenpuncte, welche \(A\), \(B\), \(C\), \(\ldots\) heissen, und construire \NFolio{MB1}{500}damit das Vieleck \(ABC\ldots\); dieses wird eben sein und in seiner Ebene den Punct \(S\) mit enthalten, da \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) im Puncte \(S\) zusammentreffen. Auf gleiche Art construire man um jede andere Ecke des Polygons\Sic{137} ein Vieleck. Von den Seiten aller dieser Vielecke wird nun jede zweien Vielecken zugleich angehören; die Seite \(AB\) des Vielecks \(ABC\ldots\) um \(S\) z. B. wird auch eine Seite des Vielecks um die Ecke \(T\) sein, wenn von der Kante des Polyeders, in welcher die Flächen \(\alpha\) und \(\beta\) an einander grenzen, und welche \(S\) zum einen Endpuncte hat, der andere Endpunct \(T\) ist. Alle die somit erhaltenen Vielecksflächen hängen daher als Flächen eines neuen Polyeders zusammen, und dieses zweite Polyeder ist rücksichtlich des ersteren zugleich ein- und umschrieben zu nennen: eingeschrieben, weil seine Ecken \(A\), \(B\), \(\ldots\) in den Flächen \(\alpha\), \(\beta\), \(\ldots\) des ersteren liegen; umschrieben, weil seine Flächen \(ABC\ldots\), etc. den Ecken \(S\), etc. des ersteren begegnen.

Ueberhaupt, sieht man, findet zwischen beiden Polyedern eine solche gegenseitige Beziehung statt, dass die Ecken, Kanten und Flächen des einen die Gegenpuncte, Gegenlinien und Gegenebenen der Flächen, Kanten und Ecken des anderen sind. Einem Tetraeder entspricht in dieser Beziehung wiederum ein Tetraeder, einem Hexaeder ein Octaeder, einem Dodekaeder ein Ikosaeder, und umgekehrt, einem Octaeder ein Hexaeder, u. s. w.

11. Zur weiteren Verfolgung unserer über reciproke Verhältnisse angestellten Untersuchungen wollen wir jetzt von einer mit der Ebene der \(y\), \(z\) parallelen Ebene den Gegenpunct zu bestimmen suchen. Die Gleichung einer solchen Ebene zwischen den Coordinaten \(x'\), \(y'\), \(z'\) ist: \(x'\) gleich einer constanten Länge \(l\), welches auch die Werthe von \(y'\) und \(z'\) sein mögen. Die Coefficienten von \(y'\) und \(z'\) in \emph{B}) müssen daher Null sein; also
\[cx-az+g=0,\quad ay-bx+h=0,\]
und ausserdem
\[l(bz-cy+f)-fx-gy-hz=0.\]
Aus diesen drei Gleichungen lassen sich die Coordinaten des gesuchten Gegenpunctes bestimmen; es sind dies also die Gleichungen dreier Ebenen, welche sich in dem Gegenpuncte schneiden. Da nur die dritte Gleichung den Abstand \(l\) der gegebenen Ebene von der Ebene der \(y\), \(z\) enthält, so gehören die zwei ersten Gleichungen auch dem Gegenpuncte jeder anderen mit der Ebene der \(y\), \(z\) parallelen Ebene an. Die Gegenpuncte aller mit der Ebene der \(y\), \(z\) \NFolio{MB1}{501}parallelen Ebenen liegen daher in einer geraden Linie, deren Gleichungen
\[cx-az+g=0\text{ und }ay-bx+h=0\]
sind. Auf gleiche Art sind die Gegenpuncte aller mit der Ebene der \(z\), \(x\) parallelen Ebenen in einer Geraden enthalten, deren Gleichungen
\[ay-bx+h=0\text{ und }bz-cy+f=0\]
sind. Letztere Gerade läuft aber mit der vorigen parallel, da jede von beiden parallel mit der durch den Anfangspunct der Coordinaten gelegten Geraden ist, welcher die Gleichungen
\[cx-az=0,\quad ay-bx=0,\text{ also auch }bz-cy=0,\]
oder, was dasselbe ist, die Proportionen
\[x:y:z=a:b:c\]
zukommen. Da nun die Annahme der Coordinaten ganz der Willkür überlassen ist, so schliessen wir:

\SecKey{8-i2095}VII) \emph{Die Gegenpuncte von drei oder mehreren einander parallelen Ebenen liegen in einer geraden Linie, und die geraden Linien, in welchen die Gegenpuncte von zwei und also auch mehreren Systemen paralleler Ebenen liegen, sind sämmtlich einander parallel.}

So muss z. B. die Gerade, welche die Gegenpuncte der mit der Ebene der \(x\), \(y\) parallelen Ebenen verbindet, mit ersteren Parallellinien ebenfalls parallel sein, was auch eine der vorigen ähnliche Rechnung sogleich zu erkennen giebt. Die Gleichungen dieser Geraden sind nämlich
\[bz-cy+f=0\text{ und }cx-az+g=0.\]

Die allen diesen Parallellinien zukommende Richtung ist demnach bei jedem System von Ebenen und Puncten, die man in die gegenwärtige Beziehung zu einander gesetzt hat, einzig in ihrer Art. Wir wollen sie deshalb die \Sp{Hauptrichtung des Systems} nennen. Sie ist in der Gleichung \emph{B}) durch die Verhältnisse zwischen den Coefficienten \(a\), \(b\), \(c\) gegeben, Coefficienten, die, wenn das Coordinatensystem ein rechtwinkliges ist, den Cosinussen der Winkel der Hauptrichtung mit den Axen der \(x\), \(y\), \(z\) proportional sind.

12. Nehmen wir mit dieser Hauptrichtung die Axe der \(z\) parallel an, so werden \(a\) und \(b=0\), und die Gleichung \emph{B}) erhält die einfachere Gestalt:
\[(f-cy)x'+(g+cx)y'+hz'-fx-gy-hz=0.\]
Die Gleichungen für die Gerade, welche durch die Gegenpuncte der \NFolio{MB1}{502}mit der Ebene der \(x\), \(y\) parallelen Ebenen geht, werden damit
\[f-cy=0\text{ und }g+cx=0.\]
Nehmen wir daher noch diese mit der Axe der \(z\) jetzt parallele Gerade zur Axe der \(z\) selbst, so werden nächst \(a\) und \(b\) auch noch \(f\) und \(g=0\), und die Gleichung \emph{B}) gewinnt damit folgende einfachst mögliche Form:
\[xy'-yx'=k(z'-z),\tag*{\emph{C})}\]
wo \(k\) statt des vorigen \(-\frac{h}{c}\) gesetzt worden.

Für eine mit der Ebene der \(x\), \(y\) parallele Ebene, deren Gleichung \(z'=n\), hat man hiernach
\[xy'-yx'=k(n-z),\]
und folglich
\[x=0,\quad y=0,\quad z=n,\]
d. h. der Gegenpunct der Ebene ist, wie gehörig, ihr Durchschnitt mit der Axe der \(z\). Ist aber die Ebene, deren Gegenpunct bestimmt werden soll, parallel mit der Ebene der \(y\), \(z\), und daher \(x'=l\) ihre Gleichung, so wird:
\[xy'-ly=k(z'-z),\]
oder, was dasselbe ist:
\[\frac{x}{y}y'-\frac{k}{y}z'=l-k\frac{z}{y},\]
also
\[\frac{x}{y}=0,\quad \frac{k}{y}=0,\quad l-k\frac{z}{y}=0,\]
d. h. \(y\) und \(z\) müssen unendlich gross sein und sich wie \(k\) zu \(l\) verhalten. Der Gegenpunct der Ebene liegt mithin in ihr unendlich entfernt nach einer durch das Verhältniss \(k:l\) bestimmten Richtung. Ist die gegebene Ebene die Ebene der \(y\), \(z\) selbst, also \(l=0\), so hat man bloss \(y\) unendlich gross zu nehmen, und der Gegenpunct liegt folglich in unendlicher Entfernung nach der Richtung der Axe der \(y\). Letzteres fliesst übrigens auch schon daraus, dass in der Axe der \(y\), in welcher sich die Ebenen der \(y\), \(z\) und der \(x\), \(y\) schneiden, der Gegenpunct der letzteren Ebene, der Anfangspunct der Coordinaten, liegt. Denn nach \Go{or-8-i2067}{I)} muss dann in derselben Axe auch der Gegenpunct der ersteren Ebene enthalten sein. --- Auf gleiche Art findet sich der Gegenpunct der Ebene der \(z\), \(x\) unendlich entfernt in der Axe der \(x\).

Da nun bei dem jetzigen Coordinatensystem die Axe der \(z\) allein eine bestimmte Richtung hat, die Richtungen der beiden anderen Axen aber beliebige sein können, so folgern wir:

\SecKey{8-i2101}\NFolio{MB1}{503}VIII) \emph{Jede mit der Hauptrichtung parallele Ebene hat einen unendlich entfernten Gegenpunct; und umgekehrt ist die Gegenebene eines unendlich entfernten Punctes mit der Hauptrichtung parallel.}

Denn nimmt man \(x\), \(y\), \(z\) unendlich gross und in gegebenen Verhältnissen \(a:b:c\) stehend an, so wird die Gleichung \emph{C}):
\[ay'-bx'+kc=0,\]
und gehört somit einer der Axe der \(z\) parallelen Ebene an.

Ziehen wir eine Ebene noch in Betracht, welche parallel mit der Axe der \(x\) ist, und daher die Gleichung
\[z'=ay'+b\]
hat. Diesen Werth von \(z'\) in \emph{C}) substituirt, erhalten wir
\[xy'-yx'=k(ay'+b-z),\]
und hieraus
\[x=ak,\quad y=0,\quad z=b,\]
als Coordinaten des Gegenpunctes der Ebene. Weil \(y=0\), so liegt dieser Punct immer in der Ebene der \(z\), \(x\), wie auch die mit der Axe der \(x\) parallele Ebene gelegt sein mag. Wegen der Unbestimmtheit der Axe der \(x\) ziehen wir hieraus den Schluss:

\SecKey{8-i2104}IX) \emph{Von zwei oder mehreren mit einer und derselben Geraden parallelen Ebenen liegen die Gegenpuncte in einer und derselben mit dieser Geraden und mit der Hauptrichtung des Systems parallelen Ebene.}

13. Die jetzt durch Analysis gewonnenen Sätze \Go{or-8-i2095}{VII)}, \Go{or-8-i2101}{VIII)} und \Go{or-8-i2104}{IX)} lassen sich aus den früheren Sätzen \Go{or-8-i2067}{I)}, \(\ldots\), \Go{or-8-i2070}{IV)} auch durch einfache geometrische Betrachtungen ableiten.

\emph{a}) Da nach \Go{or-8-i2069}{III)} von mehreren Ebenen, welche sich in einem Puncte schneiden, die Gegenpuncte mit dem Durchschnittspuncte in einer Ebene liegen, von welcher letzterer Punct der Gegenpunct ist, und da mehrere sich in Parallelen schneidende Ebenen auch als solche angesehen werden können, die sich in einem unendlich entfernten Puncte schneiden, so müssen die Gegenpuncte mehrerer sich in Parallelen schneidenden Ebenen in einer mit den parallelen Durchschnittslinien ebenfalls parallelen Ebene enthalten sein, deren Gegenpunct unendlich entfernt nach der durch die Parallelen bestimmten Richtung zu liegt.

\emph{b}) Da ferner von Ebenen, welche sich in einer und derselben Geraden schneiden, die Gegenpuncte ebenfalls in einer Geraden liegen \Go{or-8-i2070}{(IV)}, so müssen auch dann noch, wenn erstere Gerade unendlich entfernt liegt, und damit die Ebenen einander parallel werden, die Gegenpuncte derselben in einer Geraden liegen.

\NFolio{MB1}{504}\emph{c}) Man denke sich jetzt zwei Systeme von Ebenen; die Ebenen jedes dieser Systeme seien unter sich, aber nicht mit denen des anderen parallel. Die Gerade, in welcher die Gegenpuncte des einen Systems liegen, heisse \(a\), die Gerade für die Gegenpuncte des anderen Systems \(b\). Da nun auch je zwei dem einen und anderen System angehörige Ebenen sich in Parallellinien schneiden, so müssen nach \emph{a}) die Gegenpuncte sämmtlicher Ebenen, also auch die beiden Geraden \(a\) und \(b\), in einer Ebene liegen, und folglich sich schneiden, oder einander parallel sein. Schnitten sich aber \(a\) und \(b\) in einem Puncte \(A\), so wäre dies der gemeinschaftliche Gegenpunct zweier Ebenen des einen und anderen Systems. Mithin wären auch diese zwei sich schneidende Ebenen die Gegenebenen eines und desselben Punctes \(A\), welches nicht möglich ist. Es sind daher \(a\) und \(b\) mit einander parallel, und mit ihnen folglich auch jede andere Gerade, welche die Gegenpuncte irgend eines dritten Systems paralleler Ebenen enthält. Wir nannten die gemeinschaftliche Richtung dieser Parallellinien die Hauptrichtung des Systems.

\emph{d}) Umgekehrt: Von zwei Puncten \(A\) und \(B\), welche in einer Parallele mit der Hauptrichtung liegen, sind die Gegenebenen \(\alpha\) und \(\beta\) einander parallel. Denn wären sie es nicht, so lege man durch \(B\) eine Ebene \(\beta'\) parallel mit \(\alpha\). Der Gegenpunct von \(\beta'\) müsste dann derjenige sein, in welchem \(\beta'\) von einer durch \(A\) mit der Hauptrichtung gelegten Parallele getroffen wird, folglich \(B\) selbst. Mithin hätte \(B\) zwei verschiedene Gegenebenen, \(\beta\) und \(\beta'\), welches nicht möglich ist.

\emph{e}) Jede mit der Hauptrichtung parallele Ebene \(\gamma\) hat einen unendlich entfernten Gegenpunct. Denn seien \(A\) und \(B\) zwei Puncte in \(\gamma\), welche in einer mit der Hauptrichtung parallelen Geraden liegen. Die Gegenebenen \(\alpha\) und \(\beta\) von \(A\) und \(B\) sind folglich mit einander parallel, und es sind daher auch die Linien \(a\) und \(b\), in denen \(\gamma\) von \(\alpha\) und \(\beta\) geschnitten wird, zwei Parallellinien. Nach \Go{or-8-i2067}{I)} muss nun der Gegenpunct von \(\gamma\) sowohl in \(a\) als in \(b\), und daher in unendlicher Entfernung nach einer durch diese Parallelen bestimmten Richtung liegen.

Man kann hierbei noch bemerken, dass alle Ebenen überhaupt, deren Gegenpuncte in einer mit der Hauptrichtung parallelen Ebene \(\gamma\) liegen, diese Ebene in Parallellinien schneiden; denn jede dieser Ebenen muss durch den unendlich entfernt liegenden Gegenpunct von \(\gamma\) gehen.

\emph{f}) Ist die Richtung gegeben, nach welcher ein unendlich entfernter Punct liegt, und soll die Gegenebene desselben gefunden werden, so lege man drei Ebenen \(\alpha\), \(\beta\), \(\gamma\) parallel mit dieser Richtung, \NFolio{MB1}{505}bestimme die Gegenpuncte \(A\), \(B\), \(C\) derselben, und es wird \(ABC\) die verlangte Gegenebene sein. --- Nimmt man, wie es dabei möglich ist, \(\alpha\) und \(\beta\) mit einander parallel, so wird \(AB\) mit der Hauptrichtung parallel, und es ist daher \(ABC\) eine mit der Hauptrichtung parallele Ebene. So wie also jede mit der Hauptrichtung parallele Ebene einen unendlich entfernten Gegenpunct hat, so ist auch umgekehrt die Gegenebene eines unendlich entfernten Punctes der Hauptrichtung parallel.

Wir fügen noch hinzu:

X) \emph{Von einem nach der Hauptrichtung zu unendlich entfernt liegenden Puncte \(U\) ist die Gegenebene gleichfalls unendlich entfernt, hat aber keine bestimmte Lage, und umgekehrt liegt von jeder unendlich entfernten Ebene \(u\) der Gegenpunct unendlich entfernt nach der Hauptrichtung.}

Der erste Theil dieses Satzes erhellt daraus, dass, wenn \(\alpha\) irgend eine mit der Hauptrichtung nicht parallele Ebene, und \(A\) ihr Gegenpunct ist, die Linie \(AU\) sich als parallel mit der Hauptrichtung betrachten lässt, und folglich die durch \(U\) parallel mit \(\alpha\) gelegte Ebene die Gegenebene von \(u\Sic{138}\) ist. Um sich von dem umgekehrten Satze zu überzeugen, bemerke man, dass, wenn \(\alpha\) eine mit \(u\) parallele, nicht unendlich entfernte Ebene, und \(A\) ihr Gegenpunct ist, der Gegenpunct der Ebene \(u\) ihr Durchschnitt mit einer durch \(A\) der Hauptrichtung parallel gezogenen Geraden sein muss.

14. Da die Hauptrichtung einzig in ihrer Art ist, und daher in Bezug auf dieselbe in der Lage der Ebenen und ihrer Gegenpuncte eine gewisse Symmetrie herrschen dürfte, die symmetrischen Eigenschaften einer Figur aber sich am bequemsten durch Anwendung eines rechtwinkligen Coordinatensystems entwickeln lassen, so wollen wir jetzt irgend eine die Hauptrichtung rechtwinklig treffende Ebene zur Ebene der \(x\), \(y\) nehmen, und zur Axe der \(z\), wie vorhin, diejenige Parallele mit der Hauptrichtung wählen, welche die Ebene der \(x\), \(y\) in ihrem Gegenpuncte trifft. Die Gleichung zwischen den Coordinaten \(x'\), \(y'\), \(z'\) für die Ebene \(p'\), welche den Punct \((x, y, z)\) oder \(P\) zum Gegenpuncte hat, ist alsdann die bereits in Nr. 12 erhaltene Gleichung \emph{C}).

Liege nun der Punct \(P\) zuvörderst in der Ebene der \(x\), \(y\) selbst, sei also \(z=0\), und daher die Gleichung für \(p'\):
\[xy'-yx'=kz'.\]
Sie wird, wie gehörig, erfüllt für \(x'=x\), \(y'=y\), \(z'=0\), und für \(x'=0\), \(y'=0\), \(z'=0\), d. h. die Ebene \(p'\) geht durch ihren Gegenpunct \NFolio{MB1}{506}\(P\) und durch den Anfangspunct \(M\) der Coordinaten, letzteres darum, weil \(P\) in der Ebene der \(x\), \(y\) liegt, und diese den Punct \(M\) zum Gegenpuncte hat. (Vergl. \Go{or-8-i2067}{I)}.) Da also von jedem in der Ebene der \(x\), \(y\) enthaltenen Puncte \(P\) die Gegenebene durch die ihn mit \(M\) verbindende Linie \(MP\) zu legen ist, so braucht man zur völligen Bestimmung dieser Gegenebene nur noch den Winkel zu kennen, den sie mit der Ebene der \(x\), \(y\) bildet.

Man setze deshalb
\[x=r\cos\varphi,\quad y=r\sin\varphi,\quad x'=r'\cos\varphi',\quad y'=r'\sin\varphi',\]
wo also \(r\) den Abstand des Punctes \(P\) von \(M\), \(\varphi\) den Winkel von \(MP\) mit der Axe der \(x\), und \(r'\), \(\varphi'\) dasselbe für die Projection irgend eines Punctes der Ebene \(p'\) auf die Ebene der \(x\), \(y\) bezeichnen. Die Gleichung wird hiermit:
\[rr'\sin(\varphi'-\varphi)=kz',\]
folglich
\[\frac{r}{k}=\frac{z'}{r'\sin(\varphi'-\varphi)}.\]
Nun ist \(r'\sin(\varphi'-\varphi)\) nichts Anderes, als das Perpendikel, welches in der Ebene der \(x\), \(y\) von der Projection \((x', y')\) eines Punctes \((x', y', z')\) der Ebene \(p'\) auf die Linie \(MP\) oder den Durchschnitt von \(p'\) mit der Ebene der \(x\), \(y\) gefällt wird, und daher \(\frac{z'}{r'\sin(\varphi'-\varphi)}\) gleich der Tangente des Winkels, welchen \(p'\) mit der Ebene der \(x\), \(y\) macht. Diese Tangente ist aber, voriger Gleichung zufolge, \(=\frac{r}{k}\), und somit der noch zu wissen nöthige Winkel höchst einfach bestimmt.

Nennen wir demnach die jetzige Axe der \(z\), oder die Gerade, welche durch die Gegenpuncte der die Hauptrichtung rechtwinklig treffenden Ebenen sich legen lässt, die \Sp{Hauptlinie des Systems}, und erwägen, dass jede darauf normale Ebene zur Ebene der \(x\), \(y\) genommen werden kann, so können wir das erhaltene Resultat folgendergestalt in Worte fassen:

\SecKey{8-i2120}XI) \emph{Die Gegenebene eines Punctes enthält das Perpendikel, welches von dem Puncte auf die Hauptlinie gefällt wird, und macht mit der Hauptlinie einen Winkel, dessen Cotangente diesem Perpendikel proportional ist.}

Von allen Puncten, welche gleichweit von der Hauptlinie entfernt sind, also in der Fläche eines um die Hauptlinie als Axe beschriebenen Cylinders liegen, machen daher die Gegenebenen mit der Hauptlinie gleiche Winkel nach einerlei Seite. Von Puncten in \NFolio{MB1}{507}ungleichen Entfernungen von der Hauptlinie macht die Gegenebene des näheren den grösseren Winkel, und während die Entfernung von Null bis in das Unendliche wächst, nimmt der Winkel von einem Rechten bis auf Null ab. Vergl. \Go{or-8-i2101}{VIII)}.

Der Satz \Go{or-8-i2120}{XI)} lehrt zunächst, wie, mit Hülfe der Hauptlinie, eines gegebenen Punctes Gegenebene bestimmt werden kann. Soll umgekehrt einer gegebenen Ebene \(p\) Gegenpunct gefunden werden, so lege man durch den Durchschnittspunct der \(p\) mit der Hauptlinie eine auf letzterer perpendiculare Ebene. In der Durchschnittslinie dieser Ebene mit \(p\) wird alsdann der Gegenpunct von \(p\) liegen, und darin von der Hauptlinie in einem Abstande sein, welcher der Cotangente des Winkels von \(p\) mit der Hauptlinie proportional ist.

15. Es ist noch übrig, die zwischen Linien und ihren Gegenlinien obwaltenden dualen Verhältnisse etwas näher zu betrachten. In Nr. 5, \Go{or-8-i2073}{VI)} haben wir gesehen, dass von mehreren in einer Ebene enthaltenen Linien die Gegenlinien sich gemeinschaftlich in dem Gegenpuncte der Ebene schneiden. Seien jetzt \(a\), \(b\), \(c\), \(\ldots\) mehrere Linien, welche einer und derselben Ebene nur parallel sind. Man lege parallel mit dieser Ebene durch \(a\), \(b\), \(c\), \(\ldots\) die Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), und seien \(A\), \(B\), \(C\), \(\ldots\) die Gegenpuncte derselben. Da nun die Gegenlinien von \(a\), \(b\), \(c\), \(\ldots\) resp. durch \(A\), \(B\), \(C\), \(\ldots\) gehen \Go{or-8-i2070}{(IV)}, und \(A\), \(B\), \(C\), \(\ldots\) in einer mit der Hauptrichtung parallelen Geraden liegen \Go{or-8-i2095}{(VII)}, so schliessen wir:

XII) \emph{Sind mehrere Linien einer und derselben Ebene parallel, so werden ihre Gegenlinien von einer und derselben Geraden getroffen. Diese Gerade ist parallel mit der Hauptrichtung, und trifft die Ebene in ihrem Gegenpuncte.}

Ist \(a'\) die Gegenlinie von \(a\), und legt man durch \(a\) und durch einen unendlich entfernten Punct \(A\) der \(a'\) eine Ebene, also eine Ebene parallel mit \(a'\), so ist diese die Gegenebene von \(A\) \Go{or-8-i2070}{(IV)}, und mit der Hauptrichtung parallel \Go{or-8-i2101}{(VIII)}; folglich:

\SecKey{8-i2126}XIII) \emph{Jede mit einer Linie und ihrer Gegenlinie zugleich parallele Ebene ist auch mit der Hauptrichtung parallel.}

\SecKey{8-i2127}XIV) \emph{Von jeder mit der Hauptrichtung parallelen Geraden ist die Gegenlinie unendlich entfernt.}

Denn jede durch eine solche Gerade gelegte Ebene hat einen unendlich entfernten Gegenpunct \Go{or-8-i2101}{(VIII)}.

16. Eine besondere Aufmerksamkeit verdienen diejenigen Linien, mit denen ihre Gegenlinien identisch sind. Zu einer gegebenen \NFolio{MB1}{508}Linie \(a\) wird nach \Go{or-8-i2071}{V)} die Gegenlinie gefunden, wenn man von zwei durch \(a\) gelegten Ebenen \(\alpha\) und \(\beta\) die Gegenpuncte \(A\) und \(B\) bestimmt; die Gerade \(AB\) ist alsdann die gesuchte Gegenlinie. Gesetzt nun, dass der Gegenpunct \(A\) der einen von beiden Ebenen, \(\alpha\), in \(a\) selbst liegt, so liegt nach \Go{or-8-i2067}{I)} auch der Gegenpunct \(B\) von \(\beta\), --- so wie der Gegenpunct jeder anderen durch \(a\) zu legenden Ebene, --- in \(a\). Mithin fällt dann die Linie \(a\) mit ihrer Gegenlinie selbst zusammen.

Heisse eine solche mit ihrer Gegenlinie zusammenfallende Linie eine \Sp{Doppellinie}. Von ihr können wir vermöge \Go{or-8-i2067}{I)}, \Go{or-8-i2068}{II)} und \Go{or-8-i2069}{III)} sogleich folgende Sätze aufstellen:

\SecKey{8-i2131}XV) \emph{Von einer jeden durch eine Doppellinie gelegten Ebene liegt der Gegenpunct in der Doppellinie, und eine Doppellinie ist in der Gegenebene eines jeden in ihr liegenden Punctes enthalten.}

\SecKey{8-i2132}XVI) \emph{Jede in einer Ebene durch ihren Gegenpunct gezogene Gerade, und jede durch einen Punct gelegte und zugleich in der Gegenebene des Punctes enthaltene Gerade ist eine Doppellinie.}

\SecKey{8-i2133}XVII) \emph{Liegen zwei Doppellinien in einer Ebene, so ist ihr gegenseitiger Durchschnitt, der auch unendlich entfernt sein kann, der Gegenpunct der Ebene.}

Denn dieser Gegenpunct muss nach \Go{or-8-i2131}{XV)} sowohl in der einen als in der anderen Doppellinie liegen. Es folgt hieraus weiter:

\SecKey{8-i2135}XVIII) \emph{Alle in einer Ebene liegenden Doppellinien schneiden sich in einem Puncte, und umgekehrt sind alle durch einen Punct gehenden Doppellinien in einer Ebene enthalten}, indem sonst wegen \Go{or-8-i2133}{XVII)} dieser eine Punct mehr als eine Gegenebene hätte.

17. Das System der Doppellinien erfüllt hiernach den ganzen Raum. Denn in jedem Puncte des Raumes schneiden sich unzählige Doppellinien, die aber insgesammt in einer Ebene liegen, und in jeder Ebene giebt es unzählige Doppellinien, die aber alle in einem Puncte zusammentreffen.

Ist eine Linie durch ihre Gleichungen gegeben, und verlangt man zu wissen, ob sie zu dem System der Doppellinien gehört, so untersuche man, ob die Coordinaten zweier ihrer Puncte, für \(x\), \(y\), \(z\) und \(x'\), \(y'\), \(z'\) in der Gleichung \emph{C}) substituirt, der Gleichung Genüge leisten. Denn \((x', y', z')\) ist in dieser Gleichung ein Punct der Ebene, welche \((x, y, z)\) zum Gegenpuncte hat, die Linie aber, welche zwei solche Puncte verbindet, ist eine Doppellinie \Go{or-8-i2132}{(XVI)}. Seien daher
\[\frac{x}{a}+\frac{z}{c}=1,\tag*{\emph{a})}\]
\NFolio{MB1}{509}\[\frac{y}{b}+\frac{z}{c'}=1\tag*{\emph{b})}\]
die zwei Gleichungen einer Geraden. Ein in ihr liegender Punct ist \((a, b, 0)\). Setzt man demnach in \emph{C}) \(x'=a\), \(y'=b\), \(z'=0\), so kommt
\[ay-bx=kz\tag*{\emph{c})}\]
als Gleichung der Gegenebene des Punctes \((a, b, 0)\); und in dieser Ebene muss die Linie liegen, wenn sie eine doppelte sein soll. Die Gleichung \emph{c}) und eine der beiden \emph{a}) und \emph{b}) sind daher die zwei allgemeinen Gleichungen einer Doppellinie. Auch kann man die Gleichung
\[\frac{1}{c}-\frac{1}{c'}=\frac{k}{ab},\]
welche durch Elimination von \(x\), \(y\), \(z\) aus \emph{a}), \emph{b}), \emph{c}) hervorgeht, als die Bedingung aufstellen, unter welcher die durch \emph{a}) und \emph{b}) ausgedrückte Linie eine Doppellinie ist.

Nimmt man in \emph{C}) die zwei Puncte \((x, y, z)\) und \((x', y', z')\) einander unendlich nahe an, setzt also \(x'=x+dx\), u. s. w., so geht \emph{C}) über in:
\[xdy-ydx=kdz.\tag*{\emph{D})}\]
Dies ist also die allgemeine Differentialgleichung einer Doppellinie. Und in der That kommt man auch, wenn man \emph{a}) oder \emph{b}) und \emph{c}) differentiirt, und hierauf die willkürlichen Constanten \(a\), \(b\), \(c\) eliminirt, auf diese Differentialgleichung zurück.

18. Sei \(a\) eine Linie, welche eine von ihr verschiedene Linie \(a'\) zur Gegenlinie hat, und \(A\), \(A'\) zwei in \(a\), \(a'\) beliebig genommene Puncte, so ist von \(A\) die Gegenebene \(Aa'\) \Go{or-8-i2070}{(IV)}, und daher \(AA'\) eine Doppellinie \Go{or-8-i2132}{(XVI)}, d. h.

\SecKey{8-i2140}XIX) \emph{Jede, eine einfache Linie und ihre Gegenlinie zugleich schneidende Gerade ist eine Doppellinie.}

Ist ferner \(l\) eine Doppellinie und \(a\) eine einfache Linie, welche von \(l\) geschnitten wird, so ist von der Ebene \(la\), als einer durch \(l\) gehenden, der Gegenpunct in \(l\) enthalten \Go{or-8-i2131}{(XV)}. Zugleich aber muss der Gegenpunct der Ebene \(la\), als einer durch \(a\) gelegten, in der Gegenlinie von \(a\) liegen \Go{or-8-i2070}{(IV)}; folglich muss \(l\) diese Gegenlinie schneiden; d. h.

\SecKey{8-i2142}XX) \emph{Eine Doppellinie, welche eine einfache Linie schneidet, trifft auch die Gegenlinie der einfachen.}

Aus diesem Satze, in Verbindung mit dem vorhergehenden, lässt sich ein merkwürdiger dritter ableiten. Sind nämlich \(a\), \(b\) zwei einfache \NFolio{MB1}{510}Linien, \(a'\), \(b'\) ihre Gegenlinien, und \(l\) eine Gerade, welche \(a\), \(b\), \(a'\) zugleich schneidet, so ist \(l\) wegen der Begegnung mit \(a\) und \(a'\) eine Doppellinie, und als solche muss sie, weil sie \(b\) trifft, auch \(b'\) schneiden; also

XXI) \emph{Hat man zwei Linien und ihre Gegenlinien, so wird jede Gerade, welche dreien dieser vier Linien begegnet, auch die vierte treffen. Vier solche Linien können daher immer als eben so viel verschiedene Lagen einer ein hyperbolisches Hyperboloid erzeugenden Geraden angesehen werden.}

\ShortRule
\Head{\HeadMark{8-h2146}{Zusammenhang zwischen den bis jetzt erläuterten reciproken Verhältnissen und zwischen Sätzen der Statik}Zusammenhang zwischen den bis jetzt erläuterten reciproken Verhältnissen und zwischen Sätzen der Statik.}
19. Seien, wie in Nr. 7, \(\alpha\), \(\beta\), \(\gamma\) drei sich in \(M\) schneidende Ebenen, \(A\), \(B\) zwei beliebige Puncte in \(\alpha\), \(\beta\), und \(C\) ein beliebiger Punct in dem Durchschnitte der Ebenen \(\gamma\) und \(MAB\). Nach den Richtungen \(\alpha\beta\) und \(AB\) lasse man zwei Kräfte wirken, die man mit \([\alpha\beta]\) und \([AB]\) bezeichne. Die Kraft \([\alpha\beta]\) zerlege man nach den Richtungen \(MA\) und \(\alpha\gamma\) in zwei andere, \([MA]\) und \([\alpha\gamma]\), welches immer möglich ist, da letztere Richtungen und \(\alpha\beta\) in einer Ebene liegen und sich in einem Puncte \(M\) schneiden. Uebrigens mag unter der Kraft \([MA]\) auch eine negative oder eine nach \(AM\) gerichtete verstanden werden können, und Gleiches gelte auch von den übrigen auf dieselbe Weise bezeichneten Kräften.

Hiermit sind nun die anfänglichen zwei Kräfte \([\alpha\beta]\) und \([AB]\) in drei verwandelt: \([\alpha\gamma]\), \([MA]\), \([AB]\). Von diesen haben die beiden letzten eine durch \(A\) gehende und in der Ebene \(MAB\) enthaltene Resultante. Welche aber von allen durch \(A\) gehenden und in \(MAB\) liegenden Linien die Richtung dieser Resultante ist, hängt von dem Verhältniss zwischen den Intensitäten der anfänglichen zwei Kräfte \([\alpha\beta]\) und \([AB]\) ab. Wir wollen daher dieses Verhältniss so bestimmt annehmen, dass \(AC\) selbst die Richtung der Resultante ist; und somit haben wir die anfänglichen Kräfte \([\alpha\beta]\) und \([AB]\) auf \([\alpha\gamma]\) und \([AC]\) reducirt, welches uns folgende zwei Sätze giebt:

\emph{a}) \emph{Hat man zwei Kräfte, deren Richtungen \(\alpha\beta\), \(AB\) nicht in einer Ebene liegen, und eine Richtung \(\alpha\gamma\), welche mit der einen \(\alpha\beta\) der beiden ersteren in einer Ebene \(\alpha\) liegt, und daher mit \(\alpha\beta\) einen Punct \(M\) gemein hat, so ist es immer möglich, die zwei Kräfte in zwei mit ihnen gleichwirkende zu verwandeln, von denen die eine die Richtung \(\alpha\gamma\) hat. Die Richtung der anderen geht alsdann durch den} \NFolio{MB1}{511}\emph{Punct \(A\), in welchem die Ebene \(\alpha\) von der Richtung \(AB\) getroffen wird, und ist in der durch \(M\) und \(AB\) zu legenden Ebene enthalten.}

\emph{b}) \emph{Sind von den Ebenen \(\alpha\), \(\beta\), \(\gamma\) die Gegenpuncte \(A\), \(B\), \(C\), und daher \(AB\) von \(\alpha\beta\), und \(AC\) von \(\alpha\gamma\) die Gegenlinie, so ist es immer möglich, nach den Richtungen \(\alpha\beta\) und \(AB\) zwei in solchem Verhältniss zu einander stehende Kräfte wirken zu lassen, dass sie in zwei andere nach den Richtungen \(\alpha\gamma\) und \(AC\) verwandelt werden können.}

Haben nun die Kräfte \([\alpha\beta]\) und \([AB]\) ein solches Verhältniss zu einander, so lässt sich ferner zeigen, dass überhaupt,

\emph{c}) \emph{wenn von irgend zwei mit ihnen gleichwirkenden Kräften \(R\) und \(R'\) die eine in einer gegebenen Ebene \(\delta\) liegt, die andere den Gegenpunct der Ebene trifft.}

Denn seien \(C'\) und \(B'\) zwei beliebige Puncte in \(\alpha\beta\) und \(\alpha\gamma\). Nach \emph{a}) lassen sich nun \([\alpha\beta]\) und \([AB]\) in zwei andere Kräfte \(Q\) und \(Q'\) verwandeln, von denen, wenn, wie wir annehmen wollen, die eine \(Q\) die Richtung \(C'B'\) hat und daher \(\alpha\beta\) in \(C'\) schneidet, die andere \(Q'\) in der Ebene \(C'AB\), also in der Gegenebene von \(C'\) liegt. Weil aber \([\alpha\beta]\) und \([AB]\) gleichwirkend mit \([\alpha\gamma]\) und \([AC]\) sind, und \(\alpha\gamma\) von \(C'B'\) in \(B'\) geschnitten wird, so ist \(Q'\) aus gleichem Grunde in der Ebene \(B'AC\) oder der Gegenebene von \(B'\) enthalten. Die Kraft \(Q'\) hat daher zu ihrer Richtung den Durchschnitt der Ebenen \(C'AB\) und \(B'AC\) d. i. die Gegenlinie der Linie \(C'B'\) oder der Richtung von \(Q\).

Sei nun von den zwei Kräften \(R\) und \(R'\), welche mit \([\alpha\beta]\) und \([AB]\), folglich auch mit \(Q\) und \(Q'\) gleichwirkend sein sollen, die eine \(R\) in einer beliebig gegebenen Ebene \(\delta\) enthalten. Schneide diese Ebene die Linien \(\alpha\beta\) und \(\alpha\gamma\) in \(C'\) und \(B'\), und werde daher \(R\) von der Richtung \(C'B'\) der \(Q\) getroffen. Nach \emph{a}) geht alsdann die Richtung von \(R'\) durch den Punct, in welchem die Ebene \(\delta\), welche \(R\) und \(Q\) gemeinschaftlich enthält, von \(Q'\) geschnitten wird. Weil aber \(Q'\) die Gegenlinie von \(Q\) ist, so ist dieser Punct der Gegenpunct der Ebene \(\delta\), wie zu erweisen war. Wir ziehen hieraus noch die Folgerung:

\emph{d}) \emph{Von zwei Kräften \(R\) und \(R'\), welche mit \([\alpha\beta]\) und \([AB]\), oder mit \(P\) und \(P'\), wie \([\alpha\beta]\) und \([AB]\) von jetzt an heissen mögen, gleichwirkend sein sollen, kann die Richtung der einen im Allgemeinen nach Willkür genommen werden.}

e) \emph{Von den Richtungen zweier mit \(P\) und \(P'\) gleichwirkenden Kräfte \(R\) und \(R'\) ist die eine die Gegenlinie der anderen.}

Denn man lege durch \(R\) zwei Ebenen \(\delta\) und \(\varepsilon\), deren Gegenpuncte \(D\) und \(E\) seien, so muss nach \emph{c}) die Kraft \(R'\) sowohl durch \NFolio{MB1}{512}\(D\) als durch \(E\) gehen; \(DE\) ist aber die Gegenlinie von \(R\). Ebenso erhellt,

\emph{f}) \emph{dass umgekehrt, wenn \(a'\) die Gegenlinie von \(a\) ist, sich immer zwei nach \(a\) und \(a'\) gerichtete Kräfte angeben lassen, welche mit \(P\) und \(P'\) gleiche Wirkung haben;}

\emph{g}) \emph{so wie endlich, wenn \(R\) in einer gegebenen Ebene liegt, \(R'\) den Gegenpunct dieser Ebene trifft, so ist auch umgekehrt, wenn \(R\) durch einen gegebenen Punct \(D\) geht, \(R'\) in der Gegenebene des Punctes enthalten.}

Denn da \(R'\) die Gegenlinie von \(R\) ist, so ist die durch \(D\) und \(R'\) gelegte Ebene die Gegenebene von \(D\).

20. Aus diesen Sätzen erhellt nun zur Genüge der innige Zusammenhang, welcher zwischen den im Vorigen behandelten dualen geometrischen Verhältnissen und einigen ganz elementaren statischen Sätzen stattfindet. Auch begreift man leicht, wie umgekehrt aus den Elementen der Statik jene rein geometrische Theorie abgeleitet werden kann.

In Bezug nämlich auf zwei Kräfte \(P\), \(P'\), deren Richtungen nicht in einer Ebene liegen, entspricht jeder Geraden eine andere Gerade dergestalt, dass sich immer zwei nach ihnen gerichtete Kräfte angeben lassen, welche mit \(P\) und \(P'\) gleichwirkend sind. Es entspricht ferner jedem Puncte eine gewisse ihn enthaltende Ebene, und jeder Ebene ein in ihr liegender Punct, so dass, wenn von zwei mit \(P\) und \(P'\) gleichwirkenden Kräften die eine den Punct trifft, die andere in der Ebene enthalten ist, und umgekehrt.

Mit diesen rein statisch erweisbaren Sätzen sind die Begriffe von Gegenlinie, Gegenebene und Gegenpunct festgestellt, und hieraus lassen sich, wie wir bereits in Nr. 13, 15, 16 und 18 gesehen haben, die übrigen Eigenschaften dieser dualen Verhältnisse ohne Zuhülfenahme eines neuen Princips herleiten. --- Im Folgenden sollen noch einige besonders merkwürdige Beziehungen zwischen beiderlei Verhältnissen, den geometrischen und den statischen, näher erörtert werden.

21. Dass von den Richtungen der zwei Kräfte \(R\), \(R'\), welche mit \(P\), \(P'\) gleichwirkend sein sollen, die eine nach Willkür genommen werden kann, gilt nur im Allgemeinen. Ausgenommen sind davon zuerst alle mit der Hauptrichtung parallelen Richtungen, indem, wenn \(R\) damit parallel wäre, die Kraft \(R'\) unendlich entfernt \Go{or-8-i2127}{(XIV)} und daher nicht construirbar sein würde.

\NFolio{MB1}{513}Um die statische Bedeutung der Hauptrichtung auszumitteln, erwäge man, dass nach \Go{or-8-i2126}{XIII)} die beiden Ebenen, von denen die eine mit \(P\) und \(P'\), die andere mit \(R\) und \(R'\) parallel ist, --- folglich auch der gemeinschaftliche Durchschnitt der beiden Ebenen, --- mit der Hauptrichtung parallel sind. Werden daher die vier Kräfte \(P\), \(P'\), \(R\), \(R'\) parallel mit ihren Richtungen an einen und denselben Punct getragen, so wird der Durchschnitt der Ebenen \(PP'\) und \(RR'\) gleichfalls mit der Hauptrichtung parallel sein. Alsdann aber ist, einem bekannten Satze der Statik zu Folge, die Resultante von \(P\) und \(P'\) einerlei mit der Resultante von \(R\) und \(R'\), und hat mithin den Durchschnitt der Ebenen \(PP'\) und \(TT'\Sic{139}\) zu ihrer Richtung. Die Hauptrichtung ist daher in statischer Hinsicht diejenige, mit welcher parallel die Resultante der Kräfte \(P\) und \(P'\) oder zweier ihnen gleichwirkender läuft, nachdem diese Kräfte parallel mit ihren Richtungen an einen und denselben Punct getragen worden.

Hieraus fliesst noch auf eine andere Weise die Unmöglichkeit, \(R\) mit der Hauptrichtung parallel zu nehmen. Denn hätte \(R\) diese Richtung, so würden \(R\) und \(R'\), an einen und denselben Punct getragen, in dieselbe mit der Hauptrichtung parallele Gerade fallen, und müssten daher in ihrer ursprünglichen Lage entweder auf eine einzige Kraft reducirbar, oder einander gleich, parallel und entgegengesetzt d. i. ein Kräftepaar im engeren Sinne sein. Keines von Beiden aber ist möglich, weil \(P\) und \(P'\) nicht in einer Ebene liegen sollen.

22. Von den Richtungen, welche zwei mit \(P\), \(P'\) gleichwirkende Kräfte erhalten können, sind zweitens noch die Doppellinien ausgenommen, oder diejenigen Linien, welche \(P\) und \(P'\) oder irgend zwei andere Kräfte \(R\) und \(R'\), worauf \(P\) und \(P'\) reducirt worden, zugleich schneiden \Go{or-8-i2140}{(XIX)}. Denn sind \(S\) und \(S'\) zwei mit \(P\) und \(P'\), also auch mit \(R\) und \(R'\), gleichwirkende Kräfte, so sind \(R\), \(R'\) und \(-S\) auf eine einzige Kraft gleich \(S'\) reducirbar. Dieses ist aber offenbar nicht möglich, sobald \(R\) und \(R'\), welche nicht in einer Ebene liegen, von \(S\) zugleich geschnitten werden.

Die Doppellinien haben aber eine andere merkwürdige statische Eigenschaft, welche darin besteht, dass in Bezug auf jede dieser Linien, als Axe, die Summe der Momente von \(P\) und \(P'\) gleich \(0\) ist. Denn ist \(s\) eine Doppellinie, \(r\) eine sie schneidende einfache Linie, und \(r'\) die Gegenlinie der letzteren, so wird nach \Go{or-8-i2142}{XX)} auch \(r'\) von \(s\) getroffen; nach 19, \emph{f}) aber lassen sich \(P\) und \(P'\) in zwei nach \(r\) und \(r'\) gerichtete Kräfte \(R\) und \(R'\) verwandeln. Da also die Richtungen der \(R\) und \(R'\) von \(s\) zugleich getroffen werden, so ist für \(s\) \NFolio{MB1}{514}als Axe das Moment von \(R\) sowohl, als von \(R'\) gleich \(0\), also auch die Summe dieser Momente gleich \(0\), folglich auch die Summe der Momente der damit gleichwirkenden Kräfte \(P\) und \(P'\) gleich \(0\).

Unter allen in einer Ebene liegenden Axen ist daher für diejenigen, welche den Gegenpunct der Ebene treffen, und unter allen durch einen Punct gehenden Axen für diejenigen, welche zugleich in der Gegenebene des Punctes liegen, die Summe der Momente gleich \(0\) \Go{or-8-i2135}{(XVIII)}. Für jede andere durch den Punct gelegte Axe ist, wie ich hier nur historisch erwähne, die Momentensumme dem Sinus des Winkels proportional, welchen die Axe mit der Gegenebene des Punctes macht; am grössten also für diejenige Axe, welche auf der Gegenebene normal steht. Die kleinste unter allen grössten Momentensummen kommt aber derjenigen Axe zu, welche mit der Hauptlinie des Systems (14) zusammenfällt. Man vergleiche deshalb das am Ende von \Sp{Poinsot's} Statik befindliche Mémoire sur la composition des momens et des aires.

23. Werden zwei nicht in einer Ebene enthaltene Kräfte \(P\), \(P'\) parallel mit ihren Richtungen an einen Punct verlegt und dann zu einer Kraft \(T\) vereinigt, so entsteht durch diese Verlegung ein Kräftepaar \(U\), \(-U\), welches in Verbindung mit \(T\) dieselbe Wirkung, als \(P\) und \(P'\), hervorbringt. Legt man nun in der Ebene von \(U\), \(-U\) durch den Punct \(D\), in welchem die Ebene von \(T\) geschnitten wird, eine beliebige Gerade, so wird diese die Kräfte \(T\), \(U\), \(-U\) immer zugleich treffen. In Bezug auf eine solche Gerade ist daher die Summe der Momente von \(T\), \(U\), \(-U\) gleich \(0\), mithin auch die Momentensumme von \(P\) und \(P'\) gleich \(0\), folglich die Gerade eine Doppellinie (22) und der Punct \(D\) der Gegenpunct der Ebene von \(U\), \(-U\). Wie also auch die Kräfte \(P\), \(P'\) in eine einfache Kraft und ein Paar verwandelt werden mögen, so trifft erstere die Ebene des Paares stets in ihrem Gegenpuncte. Auch ist die Richtung der ersteren Kraft immer der Hauptrichtung parallel, da, wenn \(T\), \(U\), \(-U\) an einen Punct getragen werden, \(U\) und \(-U\) sich gegenseitig aufheben und nur \(T\) als Resultante übrig bleibt. Vergl. Nr. 21.

Ein Kräftepaar kann man, ohne seine Wirkung zu ändern, nicht nur in seiner Ebene beliebig verlegen, sondern auch in jede andere damit parallele Ebene bringen. Verlegt man daher das Paar \(U\), \(-U\) aus seiner anfänglichen Ebene in eine damit parallele, so muss auch letztere Ebene von \(T\) in ihrem Gegenpuncte geschnitten werden, in Uebereinstimmung mit dem Satze \Go{or-8-i2095}{VII)}, dass die Gegenpuncte paralleler Ebenen in einer mit der Hauptrichtung parallelen Geraden liegen.

\NFolio{MB1}{515}24. Ich müsste den Leser zu ermüden fürchten, wollte ich noch von allen übrigen im ersten Theile dieser Abhandlung enthaltenen Sätzen die entsprechenden statischen Theoreme in Betracht ziehn. Ich begnüge mich daher, auf den XXI. Satz noch aufmerksam zu machen, welcher statisch ausgedrückt also lautet: Sind zwei Kräfte gleichwirkend mit zwei anderen, oder --- was hier auf dasselbe hinauskommt,~---

\emph{Sind vier Kräfte mit einander im Gleichgewicht, so trifft jede Gerade, welche den Richtungen dreier derselben begegnet, auch die Richtung der vierten.}

Dies folgt auch höchst einfach aus der Theorie der Momente. Denn in Bezug auf eine Axe, welche die Richtungen von drei Kräften trifft, ist das Moment jeder dieser Kräfte gleich \(0\). Da nun die vier Kräfte im Gleichgewicht sein sollen, und mithin die Summe ihrer Momente für jede Axe null sein muss, so muss in Bezug auf jene Axe auch das Moment der vierten null sein. Dieses ist aber nicht anders möglich, als wenn jene Axe die Richtung der vierten ebenfalls schneidet.

\selectlanguage{german}\frenchspacing
\UnitStart{9}{No. 9}{9. Ueber eine allgemeinere Art der Affinität geometrischer Figuren (1834)}
\Source{\emph{Crelle’s Journal}~12 (1834). \emph{Gesammelte Werke}~I (1885), pp.~517--544}
\PaperTitle{\NFolio{MB1}{517}Ueber eine allgemeinere Art der Affinität geometrischer Figuren.}
\Center{[Crelle's Journal 1834 Band 12 p. 109--133.]}
\NFolio{MB1}{519}In meinem »barycentrischen Calcul« habe ich zu zeigen gesucht, dass ausser den schon in den ersten Elementen der Geometrie in Betrachtung kommenden Beziehungen, in welchen Figuren zu einander stehen können, und wonach zwei Figuren einander \Sp{gleich und ähnlich}, oder \Sp{ähnlich} allein, heissen, es noch einige andere dergleichen Beziehungen oder Verwandtschaften gebe, die, obschon von allgemeinerer Beschaffenheit, als jene schon bekannten, doch in das Gebiet der Elementargeometrie noch gehören, indem auch bei ihnen Puncten der einen Figur, welche in einer Geraden liegen, in einer Geraden liegende Puncte der anderen Figur entsprechen. Ich nannte diese allgemeineren Verwandtschaften \Sp{Affinität} und \Sp{Collineationsverwandtschaft}; denn die \Sp{Gleichheit}, die ich an jenem Orte zwar ebenfalls als eine besondere Verwandtschaft behandelt habe, ist im Grunde nur als eine specielle Art der Affinität zu betrachten.

Bei der Collineationsverwandtschaft ist, wie schon ihr Name ausdrücken soll, gedachtes Entsprechen gerader Linien das alleinige sie charakterisirende Merkmal. Bei der Affinität hingegen kommt als zweites Merkmal noch hinzu, dass je zwei Theile der einen Figur --- Flächentheile oder Theile des Raumes, nachdem die Figur in einer Ebene oder im Raume überhaupt enthalten ist, --- sich ihrem Inhalte nach eben so zu einander verhalten, wie die entsprechenden Theile der anderen Figur.

So wie nun aus der Affinität die allgemeinere Verwandtschaft der Collineation entspringt, wenn wir von den oben erwähnten zwei Merkmalen nur das \Sp{erste} beibehalten; so wird die Affinität gleichfalls in eine allgemeinere Verwandtschaft übergehen, wenn wir das erste Kennzeichen nicht mehr berücksichtigen und nur das \Sp{zweite} noch festhalten. Bei dieser allgemeineren Art von Affinität entsprechen also die Puncte zweier Ebenen einander dergestalt, dass, wenn in der einen Ebene irgend eine in sich zurücklaufende Linie \NFolio{MB1}{520}gezogen wird, die entsprechende Linie in der anderen Ebene, d. h. die Linie, welche durch die den Puncten der ersteren Linie entsprechenden Puncte geht, eine Fläche einschliesst, die zu der von der ersteren Linie begrenzten Fläche in einem constanten Verhältnisse steht. Und ebenso ist es bei zwei Räumen von drei Dimensionen, die in dieser allgemeineren affinen Beziehung stehen sollen, hinreichend, wenn je zwei entsprechende Theile des einen und anderen Raumes, d. h. solche deren Grenzflächen durch entsprechende Puncte bestimmt werden, ein constantes Verhältniss zu einander haben. Hierbei können also, und werden im Allgemeinen, geraden Linien und Ebenen des einen Raumes Curven und krumme Flächen im anderen entsprechen, und zwar Curven und Flächen, die jede beliebige Form haben können. Denn so lange noch nicht die einander entsprechen sollenden Puncte bestimmt sind, hindert uns nichts, diese Bestimmung bei zwei Ebenen z. B. damit anzufangen, dass wir dem Perimeter eines geradlinigen Vielecks in der einen Ebene irgend eine in sich zurücklaufende Curve in der anderen entsprechend setzen, wenn nur die Flächen beider Figuren in dem constanten Verhältnisse stehen, welches je zwei entsprechende Flächen zu einander haben sollen.

Schon hieraus ist abzunehmen, dass die Grundformeln dieser Verwandtschaft, d. i. die allgemeinen Relationen zwischen den Coordinaten zweier entsprechenden Puncte, Gleichungen mit partiellen Differenzen sein werden, indem nur solche Gleichungen zu willkürlichen Functionen und damit zu willkürlichen Curven und Flächen führen können. Diese Grundformeln zu entwickeln und ihre Integration auszuführen, welches hier auf besonders einfache Weise geschehen kann, ist der Zweck des vorliegenden Aufsatzes. Ehe wir jedoch diese analytische Untersuchung beginnen, wollen wir, grösserer Anschaulichkeit willen, den Gegenstand erst auf folgende rein geometrische Weise in's Auge fassen.

\ShortRule
\SecKey{9-s1}§. 1. Heissen \(M\) und \(N\) die beiden Ebenen, deren Puncte in affiner Beziehung zu einander stehen sollen. Man denke sich die Ebene \(N\) mit zwei Systemen paralleler Geraden \(T\), \(T_1\), \(T_2\), \(\ldots\), \(U\), \(U_1\), \(U_2\), \(\ldots\) überzogen, von denen die Linien des einen Systems die des anderen rechtwinklig schneiden; die Linien jedes der beiden Systeme für sich seien, jede von der nächstfolgenden, unendlich wenig, aber gleich weit entfernt. Hierdurch wird \(N\) in eine unendliche Menge unendlich kleiner und einander gleicher Rechtecke zerlegt.

\NFolio{MB1}{521}Heissen nun \(X\), \(X_1\), \(X_2\), \(\ldots\), \(Y\), \(Y_1\), \(Y_2\), \(\ldots\) die den \(T\), \(T_1\), \(\ldots\), \(U\), \(U_1\), \(\ldots\) entsprechenden Linien in der Ebene \(M\), so muss \(M\) durch diese Linien ebenfalls in unendlich kleine und einander gleiche Vierecke getheilt werden, deren jedes von irgend zwei auf einander folgenden Linien der einen Reihe \(X\), \(\ldots\) und zwei auf einander folgenden Linien der anderen Reihe \(Y\), \(\ldots\) begrenzt wird. Sind diese Linien wirklich gezogen, so ist damit die affine Beziehung beider Ebenen vollkommen bestimmt. Denn für irgend einen Punct der einen Ebene lässt sich nunmehr der entsprechende in der anderen angeben, --- dem Durchschnitte von \(P_p\Sic{140}\) und \(U_p\) in \(N\) entspricht der Durchschnitt von \(X_p\) und \(Y_p\) in \(M\), --- und je zwei entsprechende Flächentheile in \(N\) und \(M\) verhalten sich wie eines der Elementarrechtecke in \(N\) zu einem der Elementarvierecke in \(M\).

\SecKey{9-s2}§. 2. Es entsteht jetzt die Frage, wie viel von den Linien \(X\), \(X_1\), \(\ldots\), \(Y\), \(Y_1\), \(\ldots\) in \(M\) willkürlich gezogen werden können, und wie hiernach die übrigen zu bestimmen sind, damit die durch die Kreuzung der beiden Systeme entstehenden Vierecke der Forderung gemäss einander gleich werden, und zu den rechteckigen Elementen der Ebene \(N\) in einem gegebenen Verhältnisse stehen. Wir wollen der Antwort hierauf die Betrachtung einiger speciellen Fälle vorangehen lassen.

1) Es ist klar, dass die Forderung gleicher Elemente in \(M\) erfüllt wird, wenn jedes der beiden Systeme \(X\), \(\ldots\) und \(Y\), \(\ldots\) aus parallelen Geraden besteht, die in gleichen und unendlich kleinen Entfernungen auf einander folgen. Denn, welchen Winkel auch die Parallelen des einen Systems mit denen des anderen machen, so wird dann immer die Ebene in einander gleiche und ähnliche Parallelogramme zerlegt. Auch sieht man ohne Schwierigkeit, dass dann je drei Puncten der einen Ebene, welche in einer Geraden liegen, drei ebenfalls in einer Geraden befindliche Puncte der anderen entsprechen. Mithin ist diese Beziehung der beiden Ebenen die Affinität im engeren Sinne selbst.

2) Man lasse, wie im vorigen Falle, \(Y\), \(Y_1\), \(\ldots\) in gleichen Abständen von einander entfernte parallele Gerade sein; \(X\) aber sei eine willkürliche Curve. Denkt man sich nun diese Curve ohne Aenderung ihrer Gestalt parallel sich fortbewegend, so dass jeder ihrer Puncte eine Parallele mit \(Y\) beschreibt, und hält man von allen den verschiedenen Lagen der Curve eine Reihe solcher fest, welche in unendlich kleinen und gleichen Entfernungen von einander abstehen, so werden dies die übrigen Linien \(X_1\), \(X_2\), \(\ldots\) sein. Denn auch auf diese Weise wird die Ebene in einander gleiche \NFolio{MB1}{522}Parallelogramme getheilt, von denen aber nur diejenigen einander zugleich ähnlich sind, welche in einer und derselben Parallele mit \(Y\) liegen.

Hierbei entsprechen also den Geraden \(U\), \(U_1\), \(\ldots\) die Geraden \(Y\), \(Y_1\), \(\ldots\), den Geraden \(T\), \(T_1\), \(\ldots\) die Curven \(X\), \(X_1\), \(\ldots\), und ebenso, wie man leicht wahrnimmt, jedem dritten Systeme paralleler Geraden in \(N\) ein System einander gleicher und ähnlicher und parallel liegender Curven in \(M\), so dass je zwei einander entsprechende Puncte zweier dieser Curven in einer Parallele mit \(Y\) sind.

3) Sei \(X\) eine Gerade, und die Puncte, in denen sie von \(Y\), \(Y_1\), \(\ldots\) geschnitten wird, seien gleich weit von einander entfernt. Die Linien \(Y\), \(Y_1\), \(\ldots\) aber seien Gerade, welche sich in einem von \(X\) endlich entfernten Puncte \(D\) schneiden. Man übersieht dann sogleich, dass die Linie \(X_1\) eine mit \(X\) parallele Gerade sein muss, indem nur unter dieser Bedingung die zwischen \(X\) und \(X_1\) enthaltenen Trapeze einander gleich sein können. Aus demselben Grunde müssen auch \(X_2\) mit \(X_1\), \(X_3\) mit \(X_2\), u. s. w. parallel, also \(X\), \(X_1\), \(X_2\), \(\ldots\) einander parallele Gerade sein und zugleich in demselben Verhältniss einander näher liegen, in welchem sie von \(D\) weiter abstehen, da in dem nämlichen Verhältnisse die von \(D\) ausgehenden Linien \(Y\), \(Y_1\), \(\ldots\) sich desto weiter von einander entfernen. Das System der Parallelen \(X\), \(X_1\), \(\ldots\) ist übrigens nicht bloss auf die eine Seite des Punctes \(D\) beschränkt, sondern erstreckt sich auch auf die andere Seite von \(D\) dergestalt, dass \(D\) zwischen allen diesen Parallelen eine symmetrische Lage hat.

Um das Gesetz, nach welchem hierbei die Puncte beider Ebenen \(M\) und \(N\) auf einander zu beziehen sind, näher noch kennen zu lernen, wollen wir zwei sich entsprechende Vierecke, \(w\) in \(M\), \(v\) in \(N\), in's Auge fassen. Von dem Viereck \(w\) seien \(X\) und \(X_1\), \(Y\) und \(Y_1\) die zwei Paar gegenüberstehender Seiten; also \(T\) und \(T_1\), \(U\) und \(U_1\) die zwei Paar gegenüberstehender Seiten von \(v\). Während nun die Linien \(X\), \(Y\) und \(Y_1\) fest bleiben, bewege sich die Linie \(X_1\), welche gleich anfangs dem Puncte \(D\) näher liege als \(X\), parallel mit \(X\) bleibend, nach \(D\) mit gleichförmiger Geschwindigkeit zu. Hiermit wächst anfangs der Inhalt von \(w\), aber immer langsamer. Von dem Augenblicke an aber, in welchem \(X_1\) durch \(D\) geht, und daher das Viereck \(w\) zu einem Dreiecke wird, verwandelt sich die Zunahme in Abnahme, da gedachtes Dreieck bei der ferneren Bewegung von \(X_1\) ein auf der entgegengesetzten Seite von \(D\) liegendes, und daher negativ zu nehmendes Dreieck als Increment erhält. Hat sich \(X_1\) auf dieser Seite ebenso weit von \(D\) entfernt, als \(X\) auf der anderen \NFolio{MB1}{523}von \(D\) liegt, so ist \(w\) gleich \(0\), und bei noch weiterer Bewegung von \(X_1\) wird \(w\) negativ.

Damit nun diesen Aenderungen des Inhaltes von \(w\) proportionale Veränderungen von \(v\) entsprechen, so muss die Linie \(T_1\), welche parallel sich fortbewegend mit den fest bleibenden Linien \(T\), \(U\), \(U_1\) ein Rechteck \(v\) zu bilden fortfährt, von \(T\) sich immer langsamer entfernen, bis sie in eine Lage \(\Theta\) kommt, welche der durch \(D\) gehenden Lage von \(X_1\) entspricht; sie muss hierauf wieder nach \(T\) zurückkehren, und zuletzt durch \(T\) auf die andere Seite von \(T\) sich wenden, wobei \(v\) aus dem Positiven durch Null in das Negative übergeht. Hieraus ziehen wir nun die Folgerungen:

\emph{a}) \emph{dass dem Puncte \(D\) in \(M\), in welchem sich \(Y\), \(Y_1\), \(\ldots\) schneiden, in \(N\) nicht bloss ein Punct, sondern alle in einer gewissen mit \(T\) parallelen Geraden \(\Theta\) enthaltenen Puncte entsprechen;}

\emph{b}) \emph{dass nur die auf der einen Seite von \(\Theta\) liegenden Puncte in \(N\) entsprechende Puncte in \(M\) haben, und}

\emph{c}) \emph{dass jedem dieser Puncte in \(N\) zwei Puncte in \(M\) entsprechen, zwischen welchen der Punct \(D\) stets in der Mitte liegt.}

4) Wir wollen wiederum die Linien \(Y\), \(Y_1\), \(Y_2\), \(\ldots\) gerade sein und sich in einem Puncte \(D\) schneiden lassen, nächstdem aber annehmen, dass die unendlich kleinen Winkel, welche je zwei nächstfolgende bilden, insgesammt einander gleich sind. Ist dann \(X\) ein aus \(D\) als Mittelpunct beschriebener Kreis, so erhellt leicht, dass die übrigen Linien \(X_1\), \(X_2\), \(\ldots\) mit \(X\) concentrische Kreise sein müssen, und dass der gegenseitige Abstand zweier nächstfolgenden Kreise, oder der Unterschied ihrer Halbmesser, in demselben Verhältniss abnehmen muss, in welchem die Halbmesser selbst zunehmen. Den Geraden \(T\), \(T_1\), \(\ldots\) entsprechen daher jetzt Kreise, und es wird mithin jedem Puncte in \(M\) eine Reihe unendlich vieler Puncte in \(N\) entsprechen, die sämmtlich in einer Parallele mit \(T\) und in gleich grossen endlichen Entfernungen von einander liegen. Eben so wie im vorigen Beispiele wird ferner auch hier dem Puncte \(D\) jeder Punct in \(N\) entsprechen, der in einer gewissen Parallele \(\Theta\) mit \(T\) sich befindet, auch werden nur den auf der einen Seite von \(\Theta\) liegenden Puncten in \(N\) Puncte in \(M\), und zwar jedem in \(N\) zwei in \(M\) entsprechen, zwischen denen \(D\) in der Mitte ist.

\SecKey{9-s3}§. 3. Seien nunmehr, um den ganz allgemeinen Fall zu betrachten, \(Y\), \(Y_1\), \(Y_2\), \(\ldots\) irgend beliebige Linien und nur folgenden zwei aus der Natur der Sache selbst fliessenden Bedingungen im Allgemeinen unterworfen:

\NFolio{MB1}{524}\emph{a}) dass je zwei nächstfolgende derselben, wie \(Y\) und \(Y_1\), überall einander unendlich nahe sind, und dass folglich jedes Element der einen mit dem nächstliegenden Elemente der anderen als parallel angesehen werden kann;

\emph{b}) dass bei je drei nächstfolgenden Curven, wie \(Y\), \(Y_1\), \(Y_2\), die Abstände jedes Elementes der mittleren Linie \(Y_1\) von den nächstliegenden Elementen der zu beiden Seiten befindlichen Linien \(Y\) und \(Y_2\) unendlich nahe im Verhältnisse der Gleichheit zu einander stehen, dass also diese zwei schon an sich unendlich kleinen Abstände nur um ein unendlich Kleines einer höheren Ordnung von einander verschieden sind.

Dieses vorausgesetzt, sei \(X\) eine beliebige die Linien \(Y\), \(Y_1\), \(\ldots\) unter endlichen Winkeln schneidende Linie, und es kommt nun zunächst darauf an, der \(X\) unendlich nahe eine zweite Linie \(X_1\) zu ziehen, dergestalt, dass alle die unendlich kleinen Parallelogramme, in welche der zwischen \(X\) und \(X_1\) gelegene Streifen durch die Linien \(Y\), \(Y_1\), \(Y_2\), \(\ldots\) zerlegt wird, einen und denselben gegebenen Flächeninhalt \(f\) haben. Dieses ist aber immer möglich. Denn heissen \(p\), \(p_1\), \(p_2\), \(\ldots\) die Theile, in welche \(X\) in den Durchschnitten mit \(Y\), \(Y_1\), \(\ldots\) getheilt wird, und \(q\), \(q_1\), \(q_2\), \(\ldots\) die zugehörigen Breiten des Streifens, so sind \(pq\), \(p_1q_1\), \(p_2q_2\), \(\ldots\) jene Parallelogramme ihrem Inhalte nach, und es sollen daher \(pq=p_1q_1=\ldots=f\) sein. Es muss folglich die Breite des Streifens in demselben Verhältnisse zu- oder abnehmen, in welchem die Theile \(p\), \(p_1\), \(\ldots\) ab- oder zunehmen, und da sich diese Theile der Voraussetzung \emph{b}) zufolge nach dem Gesetze der Stetigkeit ändern, so wird auch die Breite stetig wachsen oder kleiner werden, und folglich die Linie \(X_1\), eben so wie \(X\), eine stetige sein. Die Breite des Streifens an einer bestimmten Stelle, z. B. beim Elemente \(p\), ist \(f:p\).

Auf gleiche Weise lässt sich eine auf \(X\) und \(X_1\) folgende und der \(X_1\) unendlich nahe dritte Linie \(X_2\) ziehen, so dass der von \(X_1\) und \(X_2\) begrenzte Streifen durch \(Y\), \(Y_1\), \(\ldots\) in einander und dem \(f\) gleiche Parallelogramme getheilt wird. Unter derselben Bedingung kann man ferner auf \(X_2\) eine vierte Linie \(X_3\), eine fünfte \(X_4\), u. s. w. in's Unendliche, folgen lassen.

Hiermit ist nun, wie gefordert wurde, die Ebene \(M\) durch die zwei Systeme von Linien \(X\), \(X_1\), \(\ldots\) und \(Y\), \(Y_1\), \(\ldots\) in Elemente von einer und derselben Grösse zerlegt. Dabei konnte das eine dieser Systeme \(Y\), \(Y_1\), \(\ldots\), bis auf die unter \emph{a}) und \emph{b}) bemerkten Bedingungen, ganz willkürlich, und gleichergestalt eine der Curven des anderen Systems \(X\) willkürlich angenommen werden. Hiermit aber und mit dem gegebenen constanten Inhalte des Flächenelementes \NFolio{MB1}{525}waren alle übrigen Linien \(X_1\), \(X_2\), \(\ldots\) des anderen Systems vollkommen bestimmt.

\SecKey{9-s4}§. 4. Denselben Gegenstand wollen wir nun mit Hülfe der Analysis untersuchen. Seien \(x\), \(y\) die rechtwinkeligen Coordinaten eines Punctes der Ebene \(M\), und \(t\), \(u\) die rechtwinkeligen Coordinaten des ihm in der Ebene \(N\) nach irgend einem Gesetz entsprechenden Punctes, so sind \(t\) und \(u\) als gewisse Functionen von \(x\), \(y\) zu betrachten, und es ist demnach, wenn wir hier, und ähnlicher Weise in dem Folgenden, die partiellen Differenzen \(\frac{dt}{dx}\), \(\frac{dt}{dy}\), \(\frac{du}{dx}\), \(\frac{du}{dy}\) der Kürze willen mit \(t_x\), \(t_y\), \(u_x\), \(u_y\) bezeichnen:
\[\EqKey{or-eq-2200-1}dt=t_xdx+t_ydy,\tag*{1)}\]
\[\EqKey{or-eq-2200-2}du=u_xdx+u_ydy.\tag*{2)}\]
So wie daher dem Puncte \((x, y)\) der Punct \((t, u)\), so entspricht dem Puncte
\[(x+dx, y+dy)\text{ der Punct }(t+t_xdx+t_ydy, u+u_xdx+u_ydy),\]
\[\begin{array}{llllll}\text{folglich}&\text{dem}&\text{Puncte}&(x+dx, y)&\text{der Punct}&(t+t_xdx, u+u_xdx)\\ \text{und}&\text{-}&\text{-}&(x, y+dy)&\text{-}\quad\text{-}&(t+t_ydy, u+u_ydy).\end{array}\]

Nun ist der Inhalt des Elementardreiecks in der Ebene \(M\), welches die Puncte \((x, y)\), \((x+dx, y)\), \((x, y+dy)\) zu Ecken hat, \(=\frac{1}{2}dxdy\), und der Inhalt des von den entsprechenden Puncten in \(N\) gebildeten Dreiecks
\[=\frac{1}{2}(t_xu_y-t_yu_x)dxdy.\]
Sollen demnach, unserer Aufgabe gemäss, je zwei sich entsprechende Flächenelemente der Ebenen \(M\) und \(N\) in einem constanten Verhältnisse \(=1:m\) zu einander stehen, so hat man die Fundamentalgleichung zwischen partiellen Differenzen:
\[t_xu_y-t_yu_x=m,\tag*{I)}\]
woraus sich alle im Vorigen enthaltenen Resultate werden herleiten lassen. Doch wollen wir zuvor auf eine aus dieser Gleichung sich leicht ergebende, aber vielleicht nicht ganz uninteressante, analytische Folgerung aufmerksam machen.

Da nämlich nach Festsetzung der Gleichung I) auch umgekehrt jedes Element in \(N\) sich zu dem entsprechenden Elemente in \(M\) wie \(\frac{1}{m}:1\) verhält, so muss, indem man \(x\) und \(y\) als Functionen von \(t\), \(u\) betrachtet, und hiernach:
\[\EqKey{or-eq-2202-3}dx=x_tdt+x_udu,\tag*{3)}\]
\NFolio{MB1}{526}\[\EqKey{or-eq-2202-4}dy=y_tdt+y_udu\tag*{4)}\]
setzt, auch die Gleichung stattfinden:
\[x_ty_u-x_uy_t=\frac{1}{m};\]
und da diese Gleichung und die vorige I) offenbar auch dann noch zusammen bestehen, wenn \(m\) von einem Paare entsprechender Puncte zum anderen veränderlich ist, so schliessen wir:

\emph{Was auch \(t\) und \(u\) für Functionen von \(x\) und \(y\), und mithin auch \(x\) und \(y\) für Functionen von \(t\), \(u\) sein mögen, so ist immer:}
\[(t_xu_y-t_yu_x)(x_ty_u-x_uy_t)=1.\]

Rein analytisch dürfte sich diese Formel folgendergestalt am einfachsten beweisen lassen. Aus \Go{or-eq-2200-1}{1)} und \Go{or-eq-2200-2}{2)} folgt:
\[u_ydt-t_ydu=(t_xu_y-t_yu_x)dx.\]
Hierin müssen sich, weil \(dt\) und \(du\) von einander unabhängig sind, die Coefficienten von \(dt\), \(du\), \(dx\) eben so zu einander verhalten, wie in \Go{or-eq-2202-3}{3)} und es ist daher
\[t_xu_y-t_yu_x=-\frac{t_y}{x_u}.\]
Von der anderen Seite fliesst aus \Go{or-eq-2202-3}{3)} und \Go{or-eq-2202-4}{4)}:
\[y_udx-x_udy=(x_ty_u-x_uy_t)dt,\]
und da diese Gleichung mit \Go{or-eq-2200-1}{1)} identisch sein muss, so hat man
\[x_ty_u-x_uy_t=-\frac{x_u}{t_y};\]
folglich u. s. w.

Auf gleiche Art kann man weiter schliessen, dass, wenn \(v\) und \(w\) irgend welche Functionen von \(t\), \(u\), also auch von \(x\), \(y\) sind, und man wie vorhin
\[\EqKey{or-eq-2205-5}\left\{\begin{aligned}dt&=t_xdx+t_ydy,&\quad du&=u_xdx+u_ydy,\\ dv&=v_tdt+v_udu,&\quad dw&=w_tdt+w_udu,\\ dx&=x_vdv+x_wdw,&\quad dy&=y_vdv+y_wdw,\end{aligned}\right.\tag*{5)}\]
und überdies
\[\EqKey{or-eq-2205-6}\begin{gathered}t_xu_y-t_yu_x=m,\quad v_tw_u-v_uw_t=m_1,\\ x_vy_w-x_wy_v=m_2\end{gathered}\tag*{6)}\]
setzt, dass alsdann
\[mm_1m_2=1\]
ist. Denn betrachtet man \(x\) und \(y\), \(t\) und \(u\), \(v\) und \(w\) als rechtwinkelige Coordinaten dreier in drei Ebenen sich entsprechender Puncte, und sind \(e\), \(e_1\), \(e_2\) drei sich einander entsprechende Flächenelemente \NFolio{MB1}{527}der Ebenen, so verhält sich:
\[e:e_1=1:m,\quad e_1:e\Sic{141}=1:m_1,\quad e_2:e=1:m_2,\]
folglich u. s. w.\Fn{Will man sich hiervon analytisch überzeugen, so combinire man die 6 Gleichungen \Go{or-eq-2205-5}{5)} dergestalt, dass man in den zwei letzten derselben, welche \(dx\) und \(dy\) durch \(dv\) und \(dw\) ausdrücken, \(dv\) und \(dw\) mittelst der zwei vorhergehenden Gleichungen durch \(dt\) und \(du\) ausdrückt, und sodann für \(dt\) und \(du\) ihre Werthe aus den zwei ersten Gleichungen substituirt. Auf diese Weise erhält man zwei Gleichungen, jede zwischen \(dx\) und \(dy\), deren vier Coefficienten insgesammt Null sein müssen, weil \(dx\) und \(dy\) von einander unabhängig sind. Die Nullsetzung dieser Coefficienten giebt, wenn man noch der Kürze willen \[\EqKey{or-eq-2205-7}\left\{\begin{aligned}x_vv_t+x_ww_t&=X,&\quad y_vv_t+y_ww_t&=Y,\\ x_vv_u+x_ww_u&=X',&\quad y_vv_u+y_ww_u&=Y'\end{aligned}\right.\tag*{7)}\] setzt, folgende vier zwischen den partiellen Differenzen in \Go{or-eq-2205-5}{5)} bestehenden Relationen \[\begin{aligned}t_xX+u_xX'&=1,&\quad t_yY+u_yY'&=1,\\ t_yX+u_yX'&=0,&\quad t_xY+u_xY'&=0.\end{aligned}\] Hieraus fliessen, mit Rücksicht auf \Go{or-eq-2205-6}{6)}, die vier Gleichungen: \[\begin{aligned}mX&=u_y,&\quad mY&=-u_x,\\ mX'&=-t_y,&\quad mY'&=t_x,\end{aligned}\] und hieraus folgt: \[\EqKey{or-eq-2205-8}m(XY'-X'Y)=1.\tag*{8)}\] Durch Verbindung der Gleichungen \Go{or-eq-2205-7}{7)} ergiebt sich aber: \[x_vm_1=w_uX-w_tX',\quad y_vm_1=w_uY-w_tY',\quad -w_um_2=y_vX'-x_vY';\] und wenn man aus diesen drei Gleichungen \(x_v\) und \(y_v\) eliminirt: \[m_1m_2=XY'-X'Y,\] folglich wegen \Go{or-eq-2205-8}{8)}: \[mm_1m_2=1.\]}.

Dass analoge Relationen auch bei vier und mehreren Paaren veränderlicher Grössen, deren jedes von jedem der übrigen auf beliebige Weise abhängig ist, stattfinden müssen, erhellt auf diesem geometrischen Wege von selbst.

\SecKey{9-s5}§. 5. Unsere Aufgabe besteht nunmehr darin, für \(t\) und \(u\) solche Functionen von \(x\), \(y\) zu finden, welche der Gleichung
\[t_xu_y-t_xu_y\Sic{142}=m,\tag*{I)}\]
wo \(m\) eine gegebene Constante ist, Genüge leisten. Weil aus \Sp{einer} Differentialgleichung sich nur \Sp{eine} Function bestimmen lässt, so kann die eine der Functionen \(t\) und \(u\), es sei \(t\), nach Willkür angenommen werden, (d. h. die Linien \(Y\), \(Y_1\), \(\ldots\) in der Ebene \(M\) können beliebige sein, \Go{or-9-s3}{§. 3}), und die andere \(u\) ist dann durch Integration von I) herzuleiten. Zu diesem Ende wollen wir die Gleichung I) auf eine hierzu noch passendere Form zu bringen suchen.

\NFolio{MB1}{528}Aus der Gleichung \(u=f(x, y)\) kann man sich \(y\) mittelst der Gleichung \(t=F(x, y)\) eliminirt denken. Hierdurch wird \(u\) eine Function von \(t\), \(x\), und es ist alsdann:
\[du=u_tdt+u_xdx=u_t(t_xdx+t_ydy)+u_xdx.\]
Bei dieser Ansicht hat man daher statt der vorigen \(u_x\) und \(u_y\), wo \(u\) geradezu als Function von \(x\), \(y\) betrachtet wurde, resp. \(u_tt_x+u_x\) und \(u_tt_y\) zu setzen, und die Gleichung I) zieht sich nach Substitution dieser Ausdrücke zusammen in:
\[-t_yu_x=m.\]
Hieraus folgt aber
\[u_xdx=-\frac{mdx}{t_y},\]
und es kommt, wenn man, mittelst der Gleichung \(t=F(x, y)\), \(t_y\) als Function von \(x\), \(t\) ausdrückt, und sodann integrirt, indem man \(t\) constant nimmt:
\[u=Q+\varphi t,\]
wo
\[Q=-m\int\frac{dx}{t_y},\]
und \(\varphi t\) eine willkürliche Function von \(t\) ist. Substituirt man dann in \(Q\) und \(\varphi t\) für \(t\) seinen Werth \(F(x, y)\), so hat man, wie verlangt wurde, \(u\) als Function von \(x\) und \(y\) gefunden.

Die willkürliche Function \(\varphi t\) kann in Uebereinstimmung mit \Go{or-9-s3}{§. 3} stets so bestimmt werden, dass der Axe der \(t\) oder irgend einer mit ihr gezogenen Parallele, deren Gleichung \(u=e\) ist, irgend eine gegebene Curve in der Ebene \(M\) entspricht, d. h. dass die Gleichung \(e=Q+\varphi t\) irgend eine gegebene Gleichung \(f_1(x, y)=0\) zwischen \(x\) und \(y\) ist. Man hat deshalb nur \(x\) und \(y\) aus \(Q\) mittelst der Gleichungen \(f_1(x, y)=0\) und \(t=F(x, y)\) zu eliminiren, und auf diese Weise \(Q\) als eine Function von \(t\) auszudrücken. Denn man erhält somit \(\varphi t=e-Q\) als eine bekannte Function von \(t\).

\SecKey{9-s6}§. 6. Dass die willkürliche Function, welche zu dem particulären Werth \(Q\) von \(u\) hinzutritt, eine Function von \(F(x, y)\) oder \(t\) sein muss, lässt sich folgendergestalt auch geometrisch einsehen. Man denke sich wiederum das in \Go{or-9-s1}{§. 1} beschriebene, von den zwei Systemen \(T'\), \(T\)\Sic{143}, \(\ldots\) und \(U\), \(U'\), \(\ldots\) gebildete Netz, wodurch die Ebene \(N\) in einander gleiche rechteckige Elemente zerlegt wird; die Linien \(T\), \(\ldots\) seien mit der Axe der \(t\), und \(U\), \(\ldots\) mit der Axe der \(u\) parallel. Seien ferner \(P\) und \(Q\) zwei solche Functionen von \(x\), \(y\), dass sie resp. gleich \(t\) und \(u\) gesetzt, eine affine Beziehung zwischen \NFolio{MB1}{529}den Ebenen \(M\) und \(N\) hervorbringen, dass also, wenn \(u=b\) und \(t=a\) die Gleichungen sind, welche irgend einer der Geraden \(T\), \(\ldots\) und irgend einer der Geraden \(U\), \(\ldots\) zukommen, in der Ebene \(M\) die entsprechenden Linien der Systeme \(X\), \(\ldots\) und \(Y\), \(\ldots\) die Gleichungen \(Q=b\) und \(P=a\) haben.

Die Gleichheit der Elemente in \(N\) wird nun nicht aufgehoben, und ihre Grösse bleibt dieselbe, wenn wir die Geraden \(U\), \(\ldots\) unverändert lassen, dagegen die Geraden \(T\), \(\ldots\) in beliebige einander gleiche und parallel liegende Curven verwandeln, so dass die zwischen je zwei dieser Curven fallenden Theile von \(U\), \(U_1\), \(\ldots\) noch von derselben Grösse sind, als vorher, wo \(T\), \(\ldots\) Gerade waren (vergl. \Go{or-9-s2}{§. 2}, 2). Es werden folglich \(M\) und \(N\) in affiner Beziehung und nach demselben Verhältnisse \(1:m\) auch dann noch zu einander stehen, wenn wir die Linien \(Y\), \(Y_1\), \(\ldots\) den Geraden \(U\), \(\ldots\) und die Linien \(X\), \(\ldots\) den nunmehrigen Curven \(T\), \(\ldots\) entsprechend setzen.

Sei nun \(u-\varphi t=0\) die Gleichung der Curve, in welche die Axe der \(t\) übergegangen ist, also \(u-\varphi t=b\) die Gleichung der Curve, in welche sich irgend eine andere Gerade des Systemes \(T\), \(\ldots\), deren Gleichung \(u=b\) war, verwandelt hat. Dieser Geraden, und also auch der nunmehrigen Curve, entspricht aber in \(M\) die Curve, deren Gleichung \(Q=b\) ist; und da dieses für jeden beliebigen Werth der Constante \(b\) gilt, so hat man jetzt \(u-\varphi t=Q\) statt der vorigen Gleichung \(u=Q\). Die Gleichung \(t=P\) dagegen bleibt ungeändert, da die Geraden \(U\), \(\ldots\) nach wie vor den Curven \(Y\), \(\ldots\) entsprechen sollen.

Ist daher durch die Gleichungen \(t=P\) und \(u=Q\) eine affine Beziehung zwischen \(M\) und \(N\) festgestellt, so bleibt eine solche Beziehung, und das constante Verhältniss zwischen entsprechenden Flächentheilen ist noch dasselbe, wenn man \(t=P\) und
\[u=Q+\varphi t=Q+\varphi P\]
setzt.

\SecKey{9-s7}§. 7. Wir wollen jetzt die in \Go{or-9-s5}{§. 5} entwickelte analytische Methode an den in \Go{or-9-s2}{§. 2} aufgestellten Beispielen erläutern und daher \Sp{erstens}
\[t=ax+by+c\]
setzen, so dass der Axe der \(u\) und den ihr parallelen Geraden ein System von Parallelen in \(M\) entspricht, und dass der Abstand je zweier der ersteren Parallelen von einander dem gegenseitigen Abstande der entsprechenden letzteren Parallelen proportional ist. Denn für \(t=t'\) und \(t=t''\) schneiden die entsprechenden Parallelen in \(M\) die Axe der \(x\) in Puncten, welche vom Anfangspuncte der \(x\) um \NFolio{MB1}{530}\(\frac{t'-c}{a}\) und \(\frac{t''-c}{a}\), also von einander um die mit \(t''-t'\) proportionale Linie \(\frac{t''-t'}{a}\) entfernt sind.

Aus der Gleichung für \(t\) folgt aber \(t_y=b\), und damit:
\[Q=-m\int\frac{dx}{b}=-\frac{mx}{b}\]
und
\[u=-\frac{mx}{b}+\varphi t.\]

Werde nun verlangt, die Function \(\varphi\) so zu bestimmen, dass für \(u=e\) die erhaltene Gleichung in \(a_1x+b_1y+c_1=0\) übergehe, dass also einer gewissen Parallele mit der Axe der \(t\) eine gegebene Gerade in \(M\) entspreche. Die Elimination von \(y\) aus der Gleichung für diese Gerade und aus der Gleichung für \(t\) giebt
\[x=\frac{b_1t-cb_1+c_1b}{ab_1-a_1b}\]
und damit
\[\varphi t=e+\frac{m(b_1t-cb_1+c_1b)}{b(ab_1-a_1b)};\]
und es wird die Gleichung für \(u\), wenn man in der nun gefundenen Function \(\varphi\) für \(t\) seinen gegebenen Werth setzt, nach gehöriger Reduction:
\[(ab_1-a_1b)(u-e)=m(a_1x+b_1y+c_1).\]
Bestimmt man daher \(a_1\) und \(b_1\) so, dass \(ab_1-a_1b=m\), so wird:
\[u=a_1x+b_1y+c_1,\]
wo \(c_1\) gleich dem vorigen \(c_1+e\), oder, was dasselbe sagt: Bei den Gleichungen:
\[t=ax+by+c,\quad u=a_1x+b_1y+c_1\]
verhält sich jedes Element der Ebene \(M\) zu dem entsprechenden Elemente der Ebene \(N\) wie \(1\) zu \(ab_1-a_1b\), was auch auf elementarem Wege leicht erkannt wird. Es sind dies die beiden Grundformeln für die Affinität in engerem Sinne zwischen ebenen Figuren.

Sei \Sp{zweitens}
\[t=\frac{ax}{y}\tag*{\(\alpha\))}\]
die für \(t\) gegebene Function von \(x\), \(y\), so dass jeder mit der Axe der \(u\) parallelen Geraden, \(t=t'\), eine durch den Anfangspunct der \(x\), \(y\) gehende Gerade \(t'=\frac{ax}{y}\) entspricht, und zwar dergestalt, dass, \NFolio{MB1}{531}wenn erstere Gerade parallel mit sich und mit constanter Geschwindigkeit fortbewegt wird, letztere sich um den Anfangspunct dreht, und ihr Durchschnitt mit einer der Axe der \(x\) parallelen Linie gleichförmig in dieser Linie fortrückt (denn wird \(y\) constant genommen, so wächst \(x\) proportional mit \(t'\)). Aus \(\alpha\)) folgt nun
\[t_y=-\frac{ax}{y^{2}}=-\frac{t^{2}}{ax}\]
nach Elimination von \(y\), mithin
\[Q=m\int\frac{ax}{t^{2}}dx=\frac{max^{2}}{2t^{2}}=\frac{my^{2}}{2a},\]
und
\[u=\frac{my^{2}}{2a}+\varphi t.\]

In Uebereinstimmung mit \Go{or-9-s2}{§. 2}, 3 werde nun die Function \(\varphi\) so bestimmt, dass der Parallele mit der Axe der \(t\), \(u=e\), die Parallele mit der Axe der \(x\), \(y=b\) entspreche. Mit diesen Werthen von \(u\) und \(y\) wird
\[e=\frac{mb^{2}}{2a}+\varphi t,\]
und daher
\[u-e=\frac{m}{2a}(y^{2}-b^{2}),\]
oder geradezu
\[u=\frac{m}{2a}y^{2},\tag*{\(\beta\))}\]
wenn man der Axe der \(t\) die Axe der \(x\) entsprechend setzt. Ist alsdann \(a\) positiv, so gehören zu jedem positiven \(u\) zwei gleiche und entgegengesetzte \(y\), für ein negatives \(u\) wird \(y\) imaginär; d. h. bloss die auf der positiven Seite der Axe der \(t\) liegenden Puncte haben entsprechende in \(M\), und zwar entsprechen jedem der ersteren zwei der letzteren, die wegen \(\alpha\)) den Anfangspunct der \(x\), \(y\) in der Mitte haben, Alles eben so, wie wir es in \Go{or-9-s2}{§. 2} bereits bemerkt haben.

Aus \(\alpha\)) und \(\beta\)) in Verbindung folgt noch \(tu=\frac{1}{2}mxy\). Einer Hyperbel in \(N\), welche die Axen der \(t\) und \(u\) zu Asymptoten hat, oder vielmehr der Hälfte dieser Hyperbel, welche auf der positiven Seite der Axe der \(t\) liegt, entspricht demnach eine vollständige Hyperbel in \(M\) zwischen den Axen der \(x\) und \(y\) als Asymptoten. Dabei verhält sich die Potenz der letzteren Hyperbel zur Potenz der ersteren, wie \(1:\frac{1}{2}m\).

Entspreche \Sp{drittens}, wie im vorigen Beispiele, jeder Parallele mit der Axe der \(u\) eine durch den Anfangspunct der \(x\), \(y\) gehende Gerade, sei aber der Winkel der letzteren mit der Axe der \(y\) proportional \NFolio{MB1}{532}dem Abstande jener Parallele von der Axe der \(u\), also
\[t=a\operatorname{arc}\operatorname{tang}\frac{x}{y}.\]
Hieraus folgt:
\[t_y=-\frac{ax}{x^{2}+y^{2}}=-\frac{a}{x}\left(\sin\frac{t}{a}\right)^{2},\]
und
\[\begin{gathered}Q=m\int\frac{1}{a}\left(\operatorname{cosec}\frac{t}{a}\right)^{2}xdx=\frac{m}{2a}\left(\operatorname{cosec}\frac{t}{a}\right)^{2}x^{2}=\frac{m}{2a}(x^{2}+y^{2}),\\ u=\frac{m}{2a}(x^{2}+y^{2})+\varphi t.\end{gathered}\]

Möge nun der Axe der \(t\) ein aus dem Anfangspuncte der \(x\), \(y\) mit \(b\) als Halbmesser beschriebener Kreis entsprechen, so dass \(u=0\) und \(x^{2}+y^{2}=b^{2}\) Gleichungen entsprechender Linien sind. Dies giebt
\[0=\frac{m}{2a}b^{2}+\varphi t,\]
und somit
\[u=\frac{m}{2a}(x^{2}+y^{2}-b^{2}).\]

Es entspricht daher bei dieser Annahme, und wie wir in \Go{or-9-s2}{§. 2}, 4 schon voraus sahen, auch jeder Parallele mit der Axe der \(t\) ein Kreis, dessen Mittelpunct der Anfangspunct der \(x\), \(y\) ist; auch wird man die übrigen dort bemerkten Eigenschaften durch die hiesigen Formeln bestätigt finden.

Soll der Axe der \(t\) eine Parallele mit der Axe der \(x\), also der Geraden \(u=0\) ebenfalls eine Gerade \(y=b\) entsprechen, so hat man erstlich zufolge der Gleichungen für \(t\) und \(u\), wenn man darin für \(u\) und \(y\) resp. \(0\) und \(b\) setzt, und hierauf \(x\) aus ihnen eliminirt,
\[\varphi t=-\frac{m}{2a}b^{2}\left(\sec\frac{t}{a}\right)^{2}=-\frac{m}{2a}b^{2}\frac{x^{2}+y^{2}}{y^{2}},\]
mithin
\[u=\frac{m}{2a}\frac{y^{2}-b^{2}}{y^{2}}(x^{2}+y^{2}),\]
wonach also jede Parallele mit der Axe der \(t\) eine Linie der vierten Ordnung in \(M\) zur entsprechenden hat.

\SecKey{9-s8}§. 8. Noch allgemeiner, als im Bisherigen, können Aufgaben dieser Art gestellt werden, wenn man nicht geradezu den mit der Axe der \(u\) parallelen Geraden, sondern einem gegebenen Systeme von Linien in \(N\) überhaupt, wie es in \Go{or-9-s3}{§. 3} beschrieben worden, ein dergleichen System in \(M\) entsprechend setzt. Sei das System in \(N\) \NFolio{MB1}{533}durch die Gleichung \(F(t, u)=c\) ausgedrückt, wo \(c\) für eine und dieselbe Linie des Systemes constant und von einer Linie zur anderen veränderlich ist. Die jedem bestimmten Werthe von \(c\), also jeder bestimmten Linie des Systems in \(N\), entsprechende Linie in \(M\) wird eine Gleichung haben, die zwischen \(x\), \(y\) und \(c\) besteht, und welcher man daher die Form \(f(x, y)=c\) geben kann. Man wird folglich die gegebene Relation zwischen \(M\) und \(N\) durch eine Gleichung wie
\[p=q\tag*{1)}\]
ausdrücken können, wo \(p\) und \(q\) gegebene Functionen, erstere von \(x\), \(y\), letztere von \(t\), \(u\) sind; und es kommt nun darauf an, eine zweite Gleichung zwischen \(x\), \(y\) \(t\), \(u\) zu finden, welche in Verbindung mit der ersteren \(t\) und \(u\) als solche Functionen von \(x\), \(y\) giebt, die der Fundamentalgleichung I) Genüge leisten.

In dieser Absicht differentiire man 1) nach den von einander unabhängigen Variabeln \(x\) und \(y\), und man erhält die zwei Gleichungen:
\[\begin{aligned}p_x&=q_tt_x+q_uu_x\\ p_y&=q_tt_y+q_uu_y\end{aligned}\]
und hieraus in Verbindung mit I):
\[\EqKey{or-eq-2225-2}p_xu_y-p_yu_x=mq_t.\tag*{2)}\]

Da nun \(p\) sowohl als \(u\) eine Function von \(x\), \(y\) ist, so kann \(u\) auch als eine Function von \(x\) und \(p\) angesehen werden; und man hat alsdann, ähnlicher Weise wie in \Go{or-9-s5}{§. 5}, für \(u_x\) und \(u_y\) resp. \(u_x+u_pp_x\) und \(u_pp_y\) zu setzen. Hiermit aber verwandelt sich die Gleichung \Go{or-eq-2225-2}{2)} in die einfachere:
\[-p_yu_x=mq_t,\]
mithin
\[\EqKey{or-eq-2226-3}-\frac{u_xdx}{q_t}=\frac{mdx}{p_y}.\tag*{3)}\]

Die partiellen Differenzen \(p_y\) und \(q_t\), welche ebenso wie \(p\) und \(q\) ursprünglich Functionen, erstere von \(x\), \(y\), letztere von \(t\), \(u\), sind, drücke man nun mittelst der gegebenen Gleichungen für \(p\) und \(q\) resp. als Functionen von \(x\), \(p\) und \(u\), \(q\), oder \(u\), \(p\), wegen \(p=q\), aus. Hierdurch und weil jetzt \(u_x\) als Function von \(x\), \(p\) anzusehen ist, wird die Differentialgleichung \Go{or-eq-2226-3}{3)}, indem man \(p\) als constant betrachtet, integrirbar, und es kommt:
\[\EqKey{or-eq-2227-4}-\int\frac{du}{q_t}=m\int\frac{dx}{p_y}+\varphi p,\tag*{4)}\] \NFolio{MB1}{534}also eine Gleichung von der Form:
\[F(u, x, p)=\varphi p,\]
wo \(F\) eine bekannte und \(\varphi\) eine willkürliche Function ist, und worin man nur noch für \(p\) seinen Ausdruck durch \(x\) und \(y\) zu setzen hat, um \(u\), wie verlangt wird, durch \(x\) und \(y\) ausgedrückt darzustellen.

Die willkürliche Function \(\varphi\) kann hier, und so auch schon im Obigen (\Go{or-9-s5}{§. 5}), überhaupt dadurch bestimmt werden, dass irgend einer gegebenen Linie \(y=fx\) in \(M\) eine gegebene Linie \(f_1t\) in \(M\)\Sic{144} entsprechen soll, vorausgesetzt, dass diese Linien nicht mit in den anfänglich gegebenen zwei Systemen sich entsprechender Linien begriffen sind. Denn eliminirt man mit diesen Gleichungen \(y\) und \(u\) aus \(p\), \(q\), und aus der durch Integration gefundenen Gleichung \Go{or-eq-2227-4}{4)}, so kommt:
\[p=F_1x,\quad q=p=F_2t,\quad \varphi p=F_3(t, x, p),\]
und wenn man mittelst der zwei ersten dieser Gleichungen \(x\) und \(t\) aus der dritten wegschafft, so ergiebt sich \(\varphi p\) gleich einer bekannten Function von \(p\).

\SecKey{9-s9}§. 9. Zu der im vorigen Paragraphen erhaltenen Integralformel \Go{or-eq-2227-4}{4)} kann man auch, ohne zu der Fundamentalgleichung I) zurückzukehren, unmittelbar durch die einfachere Formel in \Go{or-9-s5}{§. 5} gelangen. Sei wiederum \(p=q\) die gegebene Gleichung zwischen zwei Systemen entsprechender Linien in \(M\) und \(N\). Man denke sich eine dritte Ebene \(O\) mit den rechtwinkeligen Coordinaten \(v\), \(w\) hinzu, welche zu den Ebenen \(M\) und \(N\) in affiner Beziehung stehe, und zwar dergestalt, dass je zwei sich entsprechenden Puncten \((x, y)\) und \((t, u)\) in \(M\) und \(N\) ein und derselbe Punct \((v, w)\) in \(O\), also auch je zwei sich entsprechenden Linien in \(M\) und \(N\), wie \(p=a\) und \(q=a\), eine und dieselbe Linie in \(O\) entspricht. Sei \(v=a\), also eine Parallele mit der Axe der \(w\), diese Linie in \(O\), welche den Linien \(p=a\), \(q=a\) und zwar für jeden beliebigen Werth von \(a\) entspreche. Hiernach ist \(v=p\) und \(v=q\), und die eine Coordinate \(v\) in \(O\) ist somit rücksichtlich der Ebene \(M\) als Function von \(x\), \(y\) und rücksichtlich der \(N\) als Function von \(t\), \(u\) gegeben. Setzen wir nun noch fest, dass jedes Element in \(O\) zu dem entsprechenden Elemente in \(M\) wie \(n:1\), und folglich zu dem entsprechenden in \(N\) wie \(n:m\) sich verhalten soll, so können wir nach \Go{or-9-s5}{§. 5} auch die andere Coordinate \(w\) als Function, das einemal von \(x\), \(y\), das anderemal von \(t\), \(u\) finden, nämlich:
\[w=-n\int\frac{dx}{p_y}+\varphi_1p,\quad w=-\frac{n}{m}\int\frac{dt}{q_u}+\varphi_2q.\] \NFolio{MB1}{535}Hieraus folgt aber:
\[\int\frac{dt}{q_u}-m\int\frac{dx}{p_y}=\frac{m}{n}(\varphi_2q-\varphi_1p)=\varphi p,\]
weil \(p=q\). In dieser Formel ist vor der Integration \(p_y\) durch \(p\) und \(x\), \(q_u\) durch \(q\) und \(t\) auszudrücken, beim Integriren selbst \(p=q\) constant zu nehmen, und nachher statt \(p\) und \(q\) die für \(p\) gegebene Function von \(x\) und \(y\) zu setzen, und man bekommt somit zunächst \(t\) als Function von \(x\), \(y\).

Die Formel \Go{or-eq-2227-4}{4)} des vorigen §. lehrte uns die Function kennen, welche \(u\) von \(x\), \(y\) ist. Indessen lässt sich die eine Formel leicht auf die andere reduciren; denn weil man \(q\) beim Integriren als eine Constante anzusehen hat, so ist
\[q_tdt+q_udu=0,\]
und daher
\[\int\frac{dt}{q_u}=-\int\frac{du}{q_t},\]
woraus die Identität beider Formeln hervorgeht. Aus gleichem Grunde kann man auch in jeder der beiden Formeln \(\int\frac{dx}{p_y}\) mit \(-\int\frac{dy}{p_x}\) vertauschen.

\SecKey{9-s10}§. 10. Um auch zu der jetzt behandelten allgemeineren Aufgabe ein Beispiel hinzuzufügen, möge:
\[2mxy=t^{2}-u^{2}\tag*{\(\alpha\))}\]
die gegebene Gleichung sein, wonach also Hyperbeln in \(M\), welche die Coordinatenaxen zu Asymptoten haben, gleichseitige Hyperbeln, deren Hauptaxen in die Coordinatenaxen fallen, in \(N\) entsprechen. Es ist demnach:
\[p=2mxy,\quad q=t^{2}-u^{2},\]
mithin:
\[\begin{gathered}p_y=2mx,\quad q_t=2t=2\sqrt{q+u^{2}},\quad q_u=-2u=-2\sqrt{t^{2}-q},\\ m\int\frac{dx}{p_y}=\frac{1}{2}\log x,\quad \int\frac{du}{q_t}=\frac{1}{2}\log(u+\sqrt{q+u^{2}})=\frac{1}{2}\log(t+u),\\ \int\frac{dt}{q_u}=-\frac{1}{2}\log(t+\sqrt{t^{2}-q})=-\frac{1}{2}\log(t+u),\end{gathered}\] \NFolio{MB1}{536}und daher, mag man die Formel des \Go{or-9-s8}{§. 8} oder des \Go{or-9-s9}{§. 9} anwenden:
\[x(t+u)=\varphi p.\tag*{\(\beta\))}\]

Zur Bestimmung der Function \(\varphi\) setze man, dass der Geraden \(y=ax\) in \(M\) die Gerade \(u=bt\) in \(N\) entspreche. Hiermit wird:
\[p=2max^{2},\quad q=(1-b^{2})t^{2},\quad \varphi p=(1+b)xt,\]
also, weil \(q=p\),
\[\varphi p=\frac{p}{\sqrt{2ma}}\sqrt{\frac{1+b}{1-b}}.\]
Diesen Werth von \(\varphi p\) in \(\beta\)) substituirt und \(2mxy\) für \(p\) gesetzt, erhält man:
\[y=(t+u)\sqrt{\frac{a(1-b)}{2m(1+b)}},\]
und hieraus in Verbindung mit \(\alpha\))
\[x=(t-u)\sqrt{\frac{1+b}{2ma(1-b)}},\]
zwei Gleichungen des ersten Grades zwischen \(x\), \(y\), \(t\), \(u\), so dass bei der gemachten Bestimmung von \(\varphi\) zwischen beiden Ebenen Affinität im engeren Sinne stattfindet.

\SecKey{9-s11}§. 11. Wir wollen nunmehr die Affinität räumlicher Figuren, und zwar sogleich auf analytische Weise, in Untersuchung ziehen. Seien \(x\), \(y\), \(z\) die rechtwinkeligen Coordinaten eines Punctes im Raume \(M\), und \(t\), \(u\), \(v\) die rechtwinkeligen Coordinaten des entsprechenden Punctes im Raume \(N\), also jede der drei letzteren eine gewisse Function der drei ersteren, und umgekehrt. Es entspricht demnach dem Puncte
\[\begin{array}{lll}(x, y, z)&\text{der Punct}&(t, u, v),\\ (x+dx, y, z)&\text{-}\quad\text{-}&(t+t_xdx, u+u_xdx, v+v_xdx),\\ (x, y+dy, z)&\text{-}\quad\text{-}&(t+t_ydy, u+u_ydy, v+v_ydy),\\ (x, y, z+dz)&\text{-}\quad\text{-}&(t+t_zdz, u+u_zdz, v+v_zdz).\end{array}\]
Nun ist der Inhalt des von den vier Puncten in \(M\) gebildeten Tetraeders \(=\frac{1}{6}dxdydz\), und der Inhalt des Tetraeders, dessen Ecken die 4 entsprechenden Puncte in \(N\) sind,
\[=\frac{1}{6}dxdydz[v_x(t_yu_z-t_zu_y)+v_y(t_zu_x-t_xu_z)+v_z(t_xu_y-t_yu_x)].\]
Sollen daher die Puncte beider Räume sich dergestalt entsprechen, dass je zwei sich entsprechende räumliche Elemente in \(M\) und \(N\) in dem constanten Verhältnisse \(1:m\) stehen, so ist die Bedingungsgleichung, \NFolio{MB1}{537}also die Fundamentalgleichung für die Affinität räumlicher Figuren:
\[v_x(t_yu_z-t_zu_y)+v_y(t_zu_x-t_xu_z)+v_z(t_xu_y-t_yu_x)=m.\tag*{II)}\]
Man kann hier ähnlicher Weise, wie oben (\Go{or-9-s4}{§. 4}), die Bemerkung machen, dass unter der Voraussetzung: ein Element in \(M\) verhalte sich zu dem entsprechenden in \(N\) wie \(1:m\), ein Element in \(N\) zu dem entsprechenden in \(M\) in dem Verhältnisse \(1:\frac{1}{m}\) stehen müsse, dass daher, indem\Sic{145} \(x\), \(y\), \(z\), als Functionen von \(t\), \(u\), \(v\) betrachtet:
\[z_t(x_uy_v-x_vy_u)+z_u(x_vy_t-x_ty_v)+z_v(x_ty_u-x_uy_t)=\frac{1}{m},\]
und folglich immer
\[[v_x(t_yu_z-t_zu_y)+\ldots][z_t(x_uy_v-x_vy_u)+\ldots]=1\]
sein müsse, wie auch \(t\), \(u\), \(v\) von \(x\), \(y\), \(z\) abhängig sein mögen.

Es dürfte nicht überflüssig sein, auch den analytischen Beweis dieser Formel herzusetzen, da sich dabei einige, vielleicht auch anderswo brauchbare, Relationen zwischen den hier in Rechnung kommenden partiellen Differenzen offenbaren.

Man setze den ersten Factor auf der linken Seite der zu beweisenden Gleichung wie vorhin gleich \(m\), und den zweiten Factor gleich \(m_1\). Nun ist:
\[\begin{aligned}dt&=t_xdx+t_ydy+t_zdz,&\quad dx&=x_tdt+x_udu+x_vdv,\\ du&=u_xdx+u_ydy+u_zdz,&\quad dy&=y_tdt+y_udu+y_vdv,\\ dv&=v_xdx+v_ydy+v_zdz,&\quad dz&=z_tdt+z_udu+z_vdv.\end{aligned}\]
Aus den drei Gleichungen linker Hand folgt aber nach Elimination von \(dy\) und \(dz\):
\[mdx=(u_yv_z-u_zv_y)dt+(v_yt_z-v_zt_y)du+(t_yu_z-t_zu_y)dv.\]
Hält man dieses Ergebniss mit der ersten Gleichung rechter Hand zusammen, so giebt die Vergleichung der Coefficienten von \(dx\) und \(dv\):
\[t_yu_z-t_zu_y=mx_v,\]
und ähnlicher Weise findet sich
\[t_zu_x-t_xu_z=my_v,\]
und, wenn man den umgekehrten Weg einschlägt, und von den drei Gleichungen rechts zu denen links übergeht:
\[x_uy_v-x_vy_u=m_1t_z,\quad x_vy_t-x_ty_v=m_1u_z;\]
auch sieht man leicht, wie sich zu diesen erhaltenen vier \NFolio{MB1}{538}Gleichungen noch 14 andere ihnen analoge (zusammen 18, den 18 partiellen Differenzen entsprechend) hinzusetzen lassen\Fn{Noch andere merkwürdige Relationen ergeben sich, wenn man die Werthe von \(dx\), \(dy\), \(dz\), in denen von \(dt\), \(du\), \(dv\) und umgekehrt, substituirt, und hierauf den Coefficienten jedes der jedesmal drei übrigen Differentiale null setzt. Diese Relationen sind: \[\begin{aligned}t_xx_t+t_yy_t+t_zz_t&=1,&\quad x_tt_x+x_uu_x+x_vv_x&=1,\\ t_xx_u+t_yy_u+t_zz_u&=0,&\quad x_tt_y+x_uu_y+x_vv_y&=0,\\ t_xx_v+t_yy_v+t_zz_v&=0,&\quad x_tt_z+x_uu_z+x_vv_z&=0,\end{aligned}\] u. s. w., Relationen, die, wie der erste Anblick lehrt, ganz denen analog sind, welche bei Transformation der Coordinaten im Raume zwischen den Cosinussen der Axenwinkel stattfinden.}.

Ferner kommt, wenn man aus den obigen zwei ersten Gleichungen links \(dz\), und aus den zwei ersten rechts \(dv\) eliminirt:
\[\begin{aligned}u_zdt-t_zdu&=(t_xu_z-t_zu_x)dx+(t_yu_z-t_zu_y)dy\\ &=-my_vdx+mx_vdy,\\ y_vdx-x_vdy&=(x_ty_v-x_vy_t)dt+(x_uy_v-x_vy_u)du\\ &=-m_1u_zdt+m_1t_zdu.\end{aligned}\]

Da nun durch die von einander unabhängigen \(dx\) und \(dy\) weder \(dt\) allein, noch \(du\) allein bestimmt wird, so müssen in der einen der beiden jetzt erhaltenen Gleichungen die Coefficienten von \(dx\), \(dy\), \(dt\), \(du\) sich ebenso zu einander verhalten, wie in der anderen. Hieraus folgt aber, wenn man z. B. die Coefficienten von \(dx\) und \(dt\) mit einander vergleicht, \(mm_1=1\), wie zu erweisen war.

\SecKey{9-s12}§. 12. Was nun die Integration der Gleichung II) betrifft, als wodurch \(t\), \(u\), \(v\) als Functionen von \(x\), \(y\), \(z\) dargestellt werden sollen, so lässt sich diese Integration nicht eher vollziehen, als bis zwei dieser Functionen, oder überhaupt zwei Gleichungen, jede zwischen einer Function von \(t\), \(u\), \(v\) und einer Function von \(x\), \(y\), \(z\) bereits gegeben sind. Wir wollen mit dem Einfacheren den Anfang machen, und \(t\) und \(u\) als bekannte Functionen von \(x\), \(y\), \(z\) betrachten, und hieraus mit Hülfe der Gleichung II) die noch unbekannte Function \(v\) zu bestimmen suchen.

Die Gleichung II) lässt sich aber zu diesem Zwecke auf ähnliche Art, wie in \Go{or-9-s5}{§. 5} mit der Gleichung I) geschah, noch sehr vereinfachen: Denken wir uns nämlich \(y\) und \(z\) mittelst der gegebenen Gleichungen für \(t\) und \(u\) aus der noch unbekannten Gleichung für \(v\) eliminirt, so wird \(v\) eine Function von \(x\), \(t\), \(u\), folglich:
\[\begin{gathered}dv=v_xdx+v_tdt+v_udu\\ =v_xdx+v_t(t_xdx+t_ydy+t_zdz)+v_u(u_xdx+u_ydy+u_zdz)\end{gathered}\] \NFolio{MB1}{539}und man hat daher bei dieser Vorstellung in II) statt \(v_x\), \(v_y\), \(v_z\) resp.
\[v_x+v_tt_x+v_uu_x,\quad v_tt_y+v_uu_y,\quad v_tt_z+v_uu_z\]
zu setzen. Hierdurch reducirt sich aber die Gleichung II) auf:
\[v_x(t_yu_z-t_zu_y)=m,\]
worin die Eingehakte eine bekannte Function von \(x\), \(y\), \(z\) ist, und sich daher mittelst der Gleichungen für \(t\) und \(u\) auch als eine Function von \(x\), \(t\), \(u\) darstellen lässt. Thut man dieses, und betrachtet \(t\) und \(u\) als constant, so wird, weil \(v\) jetzt als Function von \(x\), \(t\), \(u\) anzusehen ist, \(v_xdx=dv\), und es kommt, wenn man:
\[m\int\frac{dx}{t_yu_z-t_zu_y}=R\]
setzt:
\[v=R+\varphi(t, u);\]
und somit ist \(v\) als Function von von\Sic{146} \(x\), \(t\), \(u\), also auch von \(x\), \(y\), \(z\) gefunden.

Die willkürliche Function \(\varphi\) kann hierbei immer so bestimmt werden, dass irgend einer mit der Ebene der \(t\), \(u\) parallelen Ebene \(v=a\), oder überhaupt irgend einer gegebenen Fläche \(v=f(t, u)\) in \(N\) eine beliebige Fläche \(z=F(x, y)\) in \(M\) entspricht. Denn bezeichnen \(P\) und \(Q\) die gegebenen Functionen, welche \(t\) und \(u\) von \(x\), \(y\), \(z\) sind, so hat man nur aus den vier Gleichungen:
\[t=P,\quad u=Q,\quad z=F(x, y),\quad f(t, u)=R+\varphi(t, u)\]
die drei Variabeln \(x\), \(y\), \(z\) zu eliminiren, und erhält dadurch \(\varphi(t, u)\) gleich einer bekannten Function von \(t\) und \(u\).

\SecKey{9-s13}§. 13. Zu mehrerer Einsicht in die Natur der jetzt behandelten Aufgabe mögen folgende graphische Erörterungen dienen. Dadurch, dass \(t\) und \(u\) als gegebene Functionen von \(x\), \(y\), \(z\) vorausgesetzt werden, nimmt man zwei Systeme von Flächen im Raume \(M\) als gegeben an, welche zwei Systemen von Flächen im Raume \(N\), die resp. der Ebene der \(u\), \(v\) und der Ebene der \(t\), \(v\) parallel sind, entsprechen sollen. Denkt man sich die Ebenen eines jeden der beiden letzteren Systeme in einander gleichen unendlich kleinen Entfernungen von einander, so wird durch sie, und durch ein drittes System von Ebenen, welche der Ebene der \(t\), \(u\) parallel sind, und ebenfalls in unendlich kleinen aber gleichen Entfernungen auf einander folgen, der Raum \(N\) in einander gleiche rechtwinkelige Elemente zerlegt, und die Aufgabe besteht nun darin, für das dritte System von Ebenen ein drittes System von Flächen in \(M\) zu finden, welche die unendlich dünnen vierseitigen, und im Allgemeinen krummen Prismen, in welche der Raum \(M\) durch die beiden ersten Systeme von Flächen getheilt wird, quer durchschneiden, und sie \NFolio{MB1}{540}dadurch in einander gleiche und zu den Elementen in \(N\) in einem gegebenen Verhältnisse \(1:m\) stehende Elemente von parallelepipedischer Form zerlegen. Eine der Flächen dieses dritten Systemes bleibt offenbar der Willkür überlassen; hat man sie aber einmal bestimmt, so sind es damit auch alle übrigen Flächen des Systemes.

Dass die willkürliche Function, welche deshalb im Werthe von \(v\) hinzutritt, eine Function von \(t\), \(u\) ist, lässt sich ebenso, wie im Obigen (\Go{or-9-s6}{§. 6}), auch durch eine geometrische Betrachtung deutlich machen. Hat man nämlich für \(t\), \(u\), \(v\) bereits drei Functionen \(P\), \(Q\), \(R\) von \(x\), \(y\), \(z\) gefunden, welche der Bedingung der Affinität genugthun, so wird die affine Beziehung der beiden Räume nicht aufgehoben, und auch das Verhältniss \(1:m\) nicht geändert, wenn man in \(N\) an die Stelle der Ebene der \(t\), \(u\) und der damit parallelen Ebenen \(v=c\), welchen die Flächen \(R=c\) in \(M\) entsprechen, ein System beliebig gekrümmter, mit einander paralleler Flächen setzt, so dass, wenn \(v=\varphi(t, u)\) die Gleichung der Fläche ist, in welche die Ebene der \(t\), \(u\) selbst übergegangen, die Gleichung \(v=c+\varphi(t, u)\) der Fläche angehört, welche an die Stelle der Ebene \(v=c\) getreten ist. Die der Fläche \(R=c\) entsprechende Fläche in \(N\) ist daher nunmehr: \(v=c+\varphi(t, u)\), und folglich, weil \(c\) jeden constanten Werth haben kann, \(v=R+\varphi(t, u)\) die an die Stelle von \(v=R\) tretende Gleichung.

\SecKey{9-s14}§. 14. Statt der Gleichungen \(t=P\), \(u=Q\) können noch allgemeiner zwei Gleichungen
\[\EqKey{or-eq-2243-1}p=q,\tag*{1)}\]
\[\EqKey{or-eq-2243-2}p'=q'\tag*{2)}\]
angenommen werden, wo \(p\) und \(p'\) gegebene Functionen von \(x\), \(y\), \(z\), und \(q\) und \(q'\) gegebene Functionen von \(t\), \(u\), \(v\) vorstellen. Alsdann nämlich kennt man überhaupt für zwei Systeme von Flächen in \(M\) die entsprechenden Flächensysteme in \(N\), und die affine Beziehung zwischen beiden Räumen wird vollständig bestimmt sein, wenn man noch für irgend ein drittes System von Flächen in \(N\), wofür aber der Einfachheit willen wiederum das System der Parallelebenen mit der Ebene der \(t\), \(u\) genommen werde, die entsprechenden Flächen in \(M\) angeben kann, also, wenn man \(v\) als Function von \(x\), \(y\), \(z\) kennt. Diese Function lässt sich aber aus den zwei gegebenen Gleichungen \Go{or-eq-2243-1}{1)} und \Go{or-eq-2243-2}{2)} auf folgendem Wege erhalten.

Differentiirt man 1) und \Go{or-eq-2243-2}{2)} successive nach \(x\), \(y\), \(z\), so kommt:
\[\EqKey{or-eq-2244-3}p_x=q_tt_x+q_uu_x+q_vv_x,\tag*{3)}\]
\[\EqKey{or-eq-2244-4}p_y=q_tt_y+q_uu_y+q_vv_y,\tag*{4)}\]
\NFolio{MB1}{541}\[\EqKey{or-eq-2244-5}p_z=q_tt_z+q_uu_z+q_vv_z,\tag*{5)}\]
\[\EqKey{or-eq-2244-6}p'_x=q'_tt_x+q'_uu_x+q'_vv_x,\tag*{6)}\]
\[\EqKey{or-eq-2244-7}p'_y=q'_tt_y+q'_uu_y+q'_vv_y,\tag*{7)}\]
\[\EqKey{or-eq-2244-8}p'_z=q'_tt_z+q'_uu_z+q'_vv_z.\tag*{8)}\]

Mit diesen 6 Gleichungen sind aus II) die 6 jetzt nicht mehr in Rechnung kommenden Differentialquotienten \(t_x\), \(t_y\), \(t_z\), \(u_x\), \(u_y\), \(u_z\) wegzuschaffen. Um diese Elimination zu bewerkstelligen, bilde man aus \Go{or-eq-2244-4}{4)}, \Go{or-eq-2244-5}{5)}, \Go{or-eq-2244-7}{7)}, \Go{or-eq-2244-8}{8)} die Gleichung:
\[\begin{gathered}(p_y-q_vv_y)(p'_z-q'_vv_z)-(p_z-q_vv_z)(p'_y-q'_vv_y)\\ =(q_tq'_u-q_uq'_t)(t_yu_z-t_zu_y).\end{gathered}\tag*{9)}\]

Auf dieselbe Art entwickele man aus \Go{or-eq-2244-5}{5)}, \Go{or-eq-2244-3}{3)}, \Go{or-eq-2244-8}{8)}, \Go{or-eq-2244-6}{6)} eine Gleichung 10), und aus \Go{or-eq-2244-3}{3)}, \Go{or-eq-2244-4}{4)}, \Go{or-eq-2244-6}{6)}, \Go{or-eq-2244-7}{7)} eine Gleichung 11). Addirt man nun 9), 10), 11), nachdem man sie vorher resp. mit \(v_x\), \(v_y\), \(v_z\) multiplicirt hat, so kommt mit Berücksichtigung von II) und nach gehöriger Reduction:
\[\EqKey{or-eq-2246-12}\begin{gathered}v_x(p_yp'_z-p_zp'_y)+v_y(p_zp'_x-p_xp'_z)+v_z(p_xp'_y-p_yp'_x)\\ =m(q_tq'_u-q_uq'_t),\end{gathered}\tag*{12)}\]
als die gesuchte Gleichung zwischen partiellen Differenzen. Auch bei ihr lässt sich ein dem schon mehrmals gebrauchten analoges Verfahren sie zu vereinfachen anwenden. Weil nämlich \(v\), \(p\) und \(p'\) Functionen von \(x\), \(y\), \(z\) sind, so kann \(v\) auch als eine von \(x\), \(p\), \(p'\) abhängige Function angesehen werden. Alsdann aber ist statt der bisherigen
\[\begin{array}{llr}v_x&\text{zu setzen:}&v_x+v_pp_x+v_{p'}p'_x,\\ v_y&\text{-}\quad\text{-}&v_pp_y+v_{p'}p'_y,\\ v_z&\text{-}\quad\text{-}&v_pp_z+v_{p'}p'_z,\end{array}\]
und \Go{or-eq-2246-12}{12)} zieht sich bei diesen Substitutionen zusammen in
\[v_x(p_yp'_z-p_zp'_y)=m(q_tq'_u-q_uq'_t).\tag*{13)}\]

Wenn man nun mittelst der 4 Gleichungen, welche \(p\) und \(p'\) als Functionen von \(x\), \(y\), \(z\), und \(q\) und \(q'\) als Functionen von \(t\), \(u\), \(v\) darstellen, \(p_yp'_z-p_zp'_y\) durch \(x\), \(p\), \(p'\), und \(q_tq'_u-q_uq'_t\) durch \(v\), \(q\), \(q'\) ausdrückt, und beim Integriren \(p\), \(p'\) und die ihnen gleichen \(q\), \(q'\) als constant, also \(v\) bloss wegen \(x\) als veränderlich ansieht, so ergiebt sich als endliches Resultat:
\[\EqKey{or-eq-2247-14}\int\frac{dv}{q_tq'_u-q_uq'_t}=m\int\frac{dx}{p_yp'_z-p_zp'_y}+\varphi(p, p').\tag*{14)}\]

Statt \(x\) und \(v\) zu Veränderlichen bei der Integration zu nehmen, muss man offenbar auch je zwei andere Coordinaten, die eine aus \(x\), \(y\), \(z\), die andere aus \(t\), \(u\), \(v\), zu Veränderlichen wählen können. \NFolio{MB1}{542}Die deshalb nöthige Aenderung der letzten Formel ergiebt sich, ohne dass man deshalb zu ihrem Ursprunge zurückzugehen braucht, auf ähnliche Art wie oben (\Go{or-9-s9}{§. 9} zu Ende). Denn da \(q\) und \(q'\) beim Integriren als constant betrachtet werden, so ist:
\[\begin{aligned}q_tdt+q_udu+q_vdv&=0,\\ q'_tdt+q'_udu+q'_vdv&=0,\end{aligned}\]
folglich:
\[dt:du:dv=q_uq'_v-q_vq'_u:q_vq'_t-q_tq'_v:q_tq'_u-q_uq'_t,\]
und
\[\int=\frac{dt}{q_uq'_v-q_vq'_u}\Sic{147}=\int\frac{du}{q_vq'_t-q_tq'_v}=\int\frac{dv}{q_tq'_u-q_uq'_t},\]
worin mittelst der Gleichungen für \(q\) und \(q'\) die partiellen Differenzen als Functionen von \(q\), \(q'\), \(t\) im ersten Integrale, von \(q\), \(q'\), \(u\) im zweiten, und von \(q\), \(q'\), \(v\) im dritten auszudrücken. Diese drei Integrale sind nun einander gleich, oder vielmehr nur um Constanten verschieden, welche hier, wo \(q\) und \(q'\) constant vorausgesetzt worden, auch Functionen von \(q\) und \(q'\) sein können. Auf eben die Weise lässt sich auch das Integral nach \(x\) in ein anderes nach \(y\) oder \(z\) umbilden.

Anlangend endlich die Bestimmung der willkürlichen Function \(\varphi(p, p')\), so seien wie in \Go{or-9-s12}{§. 12} \(z=F(x, y)\) und \(v=f(t, u)\) gegebene Gleichungen zweier einander entsprechen sollender Flächen. Mittelst \(z=F(x, y)\) und der zwei Gleichungen, welche \(p\) und \(p'\) durch \(x\), \(y\), \(z\) geben, drücke man \(x\) durch \(p\) und \(p'\) aus, und ebenso stelle man \(v\) mittelst \(v=f(t, u)\) und der zwei Gleichungen für \(q\) und \(q'\), durch \(q\) und \(q'\) dar. Hiermit aber wird die Gleichung \Go{or-eq-2247-14}{14)}: \(\varphi(p, p')\) gleich einer bekannten Function von \(p\), \(p'\), \(q\), \(q'\), also auch von \(p\), \(p'\) allein, weil \(q=p\) und \(q'=p'\) ist.

\SecKey{9-s15}§. 15. \Sp{Beispiel}. Seien die gegebenen Gleichungen der zwei sich entsprechenden Flächensysteme:
\[\EqKey{or-eq-2250-1}p=\frac{yz}{x}=at+bu+cv=q,\tag*{1)}\]
\[\EqKey{or-eq-2250-2}p'=\frac{zx}{y}=a't+b'u+c'v=q'.\tag*{2)}\]
Hieraus folgt:
\[\begin{gathered}p_y=\frac{z}{x},\quad p'_z=\frac{x}{y},\quad p_z=\frac{y}{x},\quad p'_y=-\frac{zx}{y^{2}},\\ q_t=a,\quad q'_u=b',\quad q_u=b,\quad q'_t=a',\end{gathered}\]
mithin:
\[p_yp'_z-p_zp'_y=\frac{2z}{y}=\frac{2p'}{x},\quad q_tq'_u-q_uq'_t=ab'-a'b,\]
\NFolio{MB1}{543}\[\begin{gathered} \int\frac{dx}{p_yp'_z-p_zp'_y}=\frac{1}{4}\frac{x^2}{p'}=\frac{1}{4}\frac{xy}{z}, \\ \int\frac{dv}{q_tq'_u-q_uq'_t}=\frac{v}{ab'-a'b}, \end{gathered}\]
und die endliche Gleichung wird:
\[\EqKey{or-eq-2250-3}\frac{mxy}{4z}=\frac{v}{ab'-a'b}+\varphi(p,p'). \tag*{3)}\]

Nach dem vorhin Bemerkten kann statt des Integrales nach \(v\) auch das nach \(t\) oder das nach \(u\) genommen werden; diese Integrale sind
\[\frac{t}{bc'-b'c}\text{ und }\frac{u}{ca'-c'a}.\]
Dass diese drei Integrale nach \(v\), \(t\), \(u\) nur um Functionen von \(q\) und \(q'\) von einander differiren, lehrt eine leichte Rechnung. In der That findet sich, wenn man zur Abkürzung \(bc'-b'c=\alpha\), \(ca'-c'a=\beta\), \(ab'-a'b=\gamma\) setzt:
\[\frac{v}{\gamma}=\frac{t}{\alpha}\Sic{148}=\frac{bq'-b'q}{\gamma\alpha},\quad \frac{t}{\alpha}-\frac{u}{\beta}=\frac{cq'-c'q}{\alpha\beta}.\]
Soll daher die Gleichung \Go{or-eq-2250-3}{3)} eine analoge Form:
\[\frac{xy}{z}=a''t+b''u+c''v\]
mit den Gleichungen \Go{or-eq-2250-1}{1)} und \Go{or-eq-2250-2}{2)} erhalten, und soll mithin, wie schon aus \Go{or-eq-2250-1}{1)} und \Go{or-eq-2250-2}{2)} hervorgeht,
\[\varphi(p,p')=\varphi(q,q')\]
eine lineäre Function von \(q\), \(q'\) sein, so können wir die Gleichung \Go{or-eq-2250-3}{3)} auch schreiben:
\[\frac{xy}{z}=\frac{4v}{m\gamma}+g\left(\frac{v}{\gamma}-\frac{t}{\alpha}\right)+h\left(\frac{t}{\alpha}-\frac{u}{\beta}\right).\]

Die Vergleichung dieser letzteren Form mit der vorher gesetzten giebt aber:
\[a''=\frac{h-g}{\alpha},\quad b''=-\frac{h}{\beta},\quad c''=\frac{4+mg}{m\gamma},\]
woraus nach Elimination der eingeführten Coefficienten \(g\) und \(h\)
\[\alpha a''+\beta b''+\gamma c''=\frac{4}{m},\]
d. i.
\[\EqKey{or-eq-2252-4}(bc'-b'c)a''+(ca'-c'a)b''+(ab'-a'b)c''=\frac{4}{m} \tag*{4)}\] \NFolio{MB1}{544}folgt. Durch die drei Gleichungen:
\[\begin{aligned} \frac{yz}{x}&=at+bu+cv, \\ \frac{zx}{y}&=a't+b'u+c'v, \\ \frac{xy}{z}&=a''t+b''u+c''v, \end{aligned}\]
wird demnach immer eine affine Beziehung zwischen den Räumen der \(x\), \(y\), \(z\) und der \(t\), \(u\), \(v\) festgestellt, welches auch die Werthe der Constanten \(a\), \(b\), \(\ldots\), \(c''\) sein mögen. Dabei ist das Verhältniss \(1:m\) zwischen je zwei sich entsprechenden Theilen der beiden Räume durch die Gleichung \Go{or-eq-2252-4}{4)} gegeben.

Setzen wir z. B.
\[b=c=c'=a'=a''=b''=0\text{ und }a=b'=c''=1,\]
so werden die Gleichungen:
\[\frac{yz}{x}=t,\quad \frac{zx}{y}=u,\quad \frac{xy}{z}=v,\]
also
\[x=\sqrt{uv},\quad y=\sqrt{vt},\quad z=\sqrt{tu},\]
und \(m=4\), d. h. jeder Theil des Raumes der \(t\), \(u\), \(v\) ist dann das Vierfache des entsprechenden Theiles im Raume der \(x\), \(y\), \(z\).

\selectlanguage{german}\frenchspacing
\UnitStart{10}{No. 10}{10. Ueber die Zusammensetzung unendlich kleiner Drehungen (1838)}
\Source{\emph{Crelle’s Journal}~18 (1838). \emph{Gesammelte Werke}~I (1885), pp.~545--570}
\PaperTitle{\NFolio{MB1}{545}Ueber die Zusammensetzung unendlich kleiner Drehungen.}
\Center{[Crelle's Journal 1838 Band 18 p. 189--212.]}
\NFolio{MB1}{547}Der vorliegende Aufsatz über die Zusammensetzung unendlich kleiner Drehungen ist eine weitere Ausführung dessen, was ich in dem unlängst von mir herausgegebenen Lehrbuche der Statik (\GoV{III}{or-1.1-s183}{§. 183}) über diesen Gegenstand gesagt habe. Es wird daselbst zuerst auf die bisher gewöhnliche analytische Art der schon seit lange bekannte Satz\Fn{Nach \Sp{Ide}, System der reinen und angewandten Mechanik fester Körper, Vorrede Seite XIV, schreibt sich die Erfindung dieses Satzes aus Italien her.} bewiesen, dass unendlich kleine Drehungen um Axen, welche sich in einem Puncte schneiden, nach demselben Gesetze wie Kräfte zu einer mittleren Drehung sich vereinigen lassen. Hieraus wird mit leichter Mühe weiter geschlossen, dass auch in allen übrigen Fällen die Zusammensetzung und Zerlegung der Drehungen ganz auf dieselbe Art wie bei Kräften bewerkstelligt werden kann. Zuletzt wird noch auf die durchgreifende reciproke Beziehung zwischen Kräften und Drehungen aufmerksam gemacht, und gezeigt, wie auch die Lehre von den statischen Momenten der Kräfte und damit alle die bisher gefundenen merkwürdigen Sätze dieser Theorie auf Drehungen vollkommene Anwendung finden.

Die hier gegebene Darstellung dieser Gegenstände unterscheidet sich von der dortigen, ausser durch grössere Ausführlichkeit, hinzugefügte Beispiele und einige daraus gefolgerte geometrische Sätze, hauptsächlich dadurch, dass, während ich dort analytisch zu Werke ging, ich mich hier der Construction bedient habe. Es veranlasste mich hierzu die Erwägung, dass für einen Gegenstand, der ganz in das Gebiet der Geometrie und noch dazu des elementaren Theiles derselben gehört, eine rein geometrische Behandlung die zweckmässigste ist. Ist es mir auf diesem Wege gelungen, den Gegenstand einfacher als sonst zu entwickeln, so rührt dies besonders noch daher, dass ich die Theorie der Drehungen mit der Betrachtung zweier einander gleichen aber entgegengesetzten Drehungen um \NFolio{MB1}{548}parallele Axen eingeleitet habe --- eben so, wie auch die Lehre von der Zusammensetzung der Kräfte durch Vorausschickung der Theorie der sogenannten Kräftepaare in hohem Grade vereinfacht wird\Fn{Vergl. Crelle's Journal Band 7 p. 205.}.

\SecKey{10-s1}§. 1. Die einfachsten Bewegungen, welche ein Körper annehmen kann und aus denen alle übrigen sich als zusammengesetzt betrachten lassen, sind die drehende Bewegung um eine in Ruhe bleibende Axe und das parallele Fortrücken, oder auch nur die drehende Bewegung allein, da man das parallele Fortrücken als eine Drehung um eine unendlich entfernte Axe ansehen kann. Sind demnach zwei verschiedene Lagen eines Körpers gegeben, so muss es immer möglich sein, ihn durch Drehungen um gewisse Axen aus der einen Lage in die andere zu bringen.

Es lässt sich nun leicht zeigen, dass \Sp{zwei Drehungen} hierzu immer hinreichend sind. Seien nämlich \(A\), \(B\), \(C\) (\Go{or-fig-MB1_548.1}{Fig. 1}) irgend drei nicht in einer Geraden liegende Puncte des Körpers in der einen Lage, und \(A'\), \(B'\), \(C'\) die Oerter dieser Puncte in der anderen Lage des Körpers, also \(ABC\) und \(A'B'C'\) zwei einander gleiche und ähnliche Dreiecke. Da die Lage eines Körpers durch die Oerter vollkommen bestimmt ist, welche drei seiner Puncte einnehmen, die nicht in einer Geraden liegen, so wird der Körper aus der einen Lage in die andere gebracht sein, wenn man das eine der beiden Dreiecke \(ABC\) und \(A'B'C'\) mit dem anderen zur Drehung\Sic{149} gebracht hat. Man halbiere zu dem Ende die Linie \(AA'\) durch eine sie normal schneidende Ebene \(a\), und man wird \(A\) mit \(A'\) durch Drehung des Körpers um irgend eine in \(a\) enthaltene Axe zur Coincidenz bringen können. Ebenso wird \(B\) und \(B'\) zusammentreffen, wenn man den Körper um eine beliebige Axe dreht, welche in der die Linie \(BB'\) rechtwinkelig halbierenden Ebene \(b\) begriffen ist. Dreht man folglich den Körper um die gemeinschaftliche Durchschnittslinie \((ab)\) der Ebenen \(a\) und \(b\), als Axe, so wird sowohl \(A\) nach \(A'\), als \(B\) nach \(B'\) kommen, und zwar gleichzeitig.

\Figs{\OneFig{MB1_548.1}{1}}
Um das gleichzeitige Zusammentreffen darzuthun, nehme man in der Linie \((ab)\) beliebig zwei Puncte \(M\) und \(N\) an. Da \(M\), \(N\) \NFolio{MB1}{549}Puncte der Ebene \(a\) sind, so ist \(MA=MA'\), \(NA=NA'\), und da \(M\), \(N\) zugleich Puncte der Ebene \(b\) sind, so ist \(MB=MB'\), \(NB=NB'\). Da nun auch \(AB=A'B'\), so sind die zwei Pyramiden \(MNAB\) und \(MNA'B'\) einander gleich und ähnlich, und können folglich durch Drehung der einen um die gemeinschaftliche Kante \(MN\), d. i. um \((ab)\), zur Coincidenz gebracht werden, wobei, wie zu beweisen verlangt wurde, \(AB\) und \(A'B'\) zusammenfallen. Um endlich noch \(C\) auf \(C'\) zu bringen, hat man nur den Körper um die jetzt zusammenfallenden \(AB\) und \(A'B'\) als Axe zu drehen.

\SecKey{10-s2}§. 2. \Sp{Zusätze}. \emph{a}) Ein specieller Fall, bei welchem der erste Theil der oben beschriebenen Operation nicht anwendbar ist, ist der, wenn die Ebene \(b\) mit der Ebene \(a\) zusammenfällt. Alsdann sind \(AA'\) und \(BB'\) auf derselben Ebene \(a\) perpendiculär, folglich diese Linien sowohl, als die Linien \(AB\) und \(A'B'\), in einer einzigen Ebene enthalten; der Durchschnitt von \(AB\) und \(A'B\Sic{150}\), welcher \(D\) heisse (\Go{or-fig-MB1_549.2}{Fig. 2}), fällt in die Ebene \(a\), und es ist \(DA=DA'\), so wie \(DB=DB'\). Hier hat man also, um \(AB\) auf \(A'B'\) zu bringen, den Körper um eine in \(D\) auf der Ebene \(ABA'B'\) normal errichtete Axe zu drehen. Die Coincidenz von \(C\) und \(C'\) wird hierauf wie vorhin bewerkstelligt.

\Figs{\OneFig{MB1_549.2}{2}}
\emph{b}) Nimmt man in dem oben besprochenen Falle, wo die Ebenen \(a\) und \(b\) eine und dieselbe sind, in dieser Ebene irgendwo zwei Puncte \(M\) und \(N\), welche mit \(D\) nicht in einer Geraden liegen, so sind \(MNAB\) und \(MNA'B'\) zwei einander gleiche und ähnliche und zugleich symmetrisch liegende Pyramiden. (Liegen die Puncte \(M\) und \(N\) der Ebene \(a\) mit \(D\) in einer Geraden, so sind \(MNAB\) und \(MNA'B'\) nur ebene Figuren.) Und umgekehrt: Haben zwei einander gleiche und ähnliche Pyramiden \(MNAB\) und \(MNA'B'\) eine symmetrische Lage, so wird eine Ebene, welche die Linie \(AA'\) rechtwinkelig halbirt, auch \(BB'\) rechtwinkelig halbiren und die gemeinschaftliche Kante \(MN\) in sich enthalten. Wenn folglich die Ebene, welche \(AA'\) rechtwinkelig halbirt, dieses nicht auch an \(BB'\) thut, d. h. wenn die Ebenen \(a\) und \(b\) nicht zusammenfallen, so ist es nicht möglich, eine Linie \(MN\) so zu ziehen, dass zwei einander gleiche und ähnliche und zugleich symmetrische Pyramiden \(MNAB\) und \(MNA'B'\) entstehen.

Es soll diese Bemerkung zur Ergänzung des in \Go{or-10-s1}{§. 1} geführten Beweises dienen. Unter der dort stillschweigend gemachten Voraussetzung, \NFolio{MB1}{550}dass die Ebenen \(a\) und \(b\) von einander verschieden sind, können nämlich, dem oben Gesagten zufolge, die einander gleichen und ähnlichen Pyramiden \(MNAB\) und \(MNA'B'\) nicht zugleich symmetrisch sein. Sind sie aber dieses nicht, so ist es immer möglich, die eine durch Drehung um \(MN\) mit der anderen zur Coincidenz zu bringen. Denn nur in dem Falle, wenn sie zugleich eine symmetrische Lage gegen einander haben, ist eine Coincidenz auf keine Weise zu bewerkstelligen.

\emph{c}) Da die drei Puncte \(A\), \(B\), \(C\) ganz willkürlich in dem Körper genommen werden können, wofern sie nur nicht in einer Geraden liegen, und da mit anderer Annahme von \(A\), \(B\), \(C\) und den ihnen entsprechenden \(A'\), \(B'\), \(C'\) in der zweiten Lage des Körpers auch die Linie \(MN\) und die nach der ersten Drehung zusammenfallenden Linien \(AB\) und \(A'B'\) ihre Lagen ändern, so erhellt, dass der Körper auf unendlich viele verschiedene Arten durch zwei Drehungen aus der einen Lage in die andere gebracht werden kann.

\emph{d}) Zuweilen reicht schon eine einzige Drehung hin, um den Körper aus der einen der beiden gegebenen Lagen in die andere zu bringen. Dieser Fall kann jedoch nur dann eintreten, wenn die drei Linien \(AA'\), \(BB'\), \(CC'\) einer und derselben Ebene parallel sind. Denn bei einer einzigen Drehung sind die Wege von \(A\), \(B\), \(C\) Kreisbögen, deren Ebenen auf der Drehungsaxe normal und daher mit einander parallel sind. Wenn folglich durch eine einzige Drehung die Puncte \(A\), \(B\), \(C\) nach \(A'\), \(B'\), \(C'\) kommen, so sind die Linien \(AA'\), \(BB'\), \(CC'\), als die Sehnen jener Kreisbögen, einer auf der Drehungsaxe normalen Ebene parallel.

Wir wollen nun untersuchen, ob auch umgekehrt, wenn \(AA'\), \(BB'\), \(CC'\) einer und derselben Ebene \(e\) parallel sind, die Dreiecke \(ABC\) und \(A'B'C'\) durch eine einzige Drehung zur Coincidenz gebracht werden können. Seien zu diesem Ende \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\mathfrak{A}'\), \(\mathfrak{B}'\), \(\mathfrak{C}'\) (\Go{or-fig-MB1_550.3}{Fig. 3})\Sic{151} die rechtwinkeligen Projectionen von \(A\), \(B\), \(C\), \(A'\), \(B'\), \(C'\) auf \(e\), so ist, weil \(AA'\) mit \(e\) parallel ist, \(A\mathfrak{A}=A'\mathfrak{A}'\), und ebenso \(B\mathfrak{B}=B'\mathfrak{B}'\). Hieraus und wegen der rechten Winkel bei \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{B}\), \(\mathfrak{B}'\), und da \(AB=A'B'\) ist, folgt weiter, dass die Vierecke \(A\mathfrak{A}\mathfrak{B}B\) und \(A'\mathfrak{A}'\mathfrak{B}'B'\) einander gleich und ähnlich sind, und dass mithin \(\mathfrak{A}\mathfrak{B}=\mathfrak{A}'\mathfrak{B}'\) ist. Auf gleiche Art zeigt sich, dass \(\mathfrak{B}\mathfrak{C}=\mathfrak{B}'\mathfrak{C}'\) und \(\mathfrak{C}\mathfrak{A}=\mathfrak{C}'\mathfrak{A}'\) ist. Es sind folglich die Dreiecke \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) und \(\mathfrak{A}'\mathfrak{B}'\mathfrak{C}'\) \NFolio{MB1}{551}in der Ebene \(e\) einander gleich und ähnlich, und die Ordnung, in welcher bei ihnen die gleichnamigen Ecken auf einander folgen, ist entweder eine und dieselbe oder nicht.

\Figs{\OneFig{MB1_550.3}{3}}
Im ersten Falle lässt sich das eine Dreieck durch Drehung um einen Punct \(\mathfrak{M}\) in der Ebene \(e\) mit dem anderen zur Deckung bringen. Dieser Punct \(\mathfrak{M}\) wird gefunden als der gemeinschaftliche Durchschnitt der zwei in \(e\) gezogenen, die Linien \(\mathfrak{A}\mathfrak{A}'\) und \(\mathfrak{B}\mathfrak{B}'\) rechtwinkelig halbirenden Geraden \(\mathfrak{a}\) und \(\mathfrak{b}\), und, wenn \(\mathfrak{a}\) und \(\mathfrak{b}\) zusammenfallen, als der gemeinschaftliche Durchschnitt von \(\mathfrak{A}\mathfrak{B}\) und \(\mathfrak{A}'\mathfrak{B}'\) selbst. --- Der Beweis hiervon wird auf analoge Art wie vorhin bei den Körpern geführt. --- In demselben Falle wird folglich auch der eine Körper mit dem anderen durch eine Drehung um eine die Ebene \(e\) in \(\mathfrak{M}\) rechtwinkelig schneidende Axe \(\mathfrak{m}\) zur Deckung gebracht. Denn hierdurch kommen nicht allein \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) gleichzeitig nach \(\mathfrak{A}'\), \(\mathfrak{B}'\), \(\mathfrak{C}'\), sondern auch, da \(\mathfrak{A}A\) und \(\mathfrak{A}'A'\) einander gleich und der Drehungsaxe parallel sind, \(A\) gleichzeitig nach \(A'\) und ebenso \(B\) nach \(B'\) und \(C\) nach \(C'\).

Im anderen Falle, wenn die Aufeinanderfolge der Ecken in dem einen der beiden Dreiecke \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) und \(\mathfrak{A}'\mathfrak{B}'\mathfrak{C}'\) der Aufeinanderfolge der gleichnamigen Ecken in dem anderen entgegengesetzt ist, wird zwar ebenfalls durch eine Drehung um die Axe \(\mathfrak{m}\) die Coincidenz von \(\mathfrak{A}\mathfrak{B}\) mit \(\mathfrak{A}'\mathfrak{B}'\), also auch von \(AB\) mit \(A'B'\), aber nicht von \(\mathfrak{C}\) mit \(\mathfrak{C}'\) und daher auch nicht von \(C\) mit \(C'\) herbeigeführt. Da nun, wenigstens im Allgemeinen, die Coincidenz von \(\mathfrak{A}\mathfrak{B}\) mit \(\mathfrak{A}'\mathfrak{B}'\) auf keine andere Weise als durch eine Drehung um die Axe \(\mathfrak{m}\) bewerkstelligt werden kann, so ersieht man, dass in diesem Falle im Allgemeinen zwei Drehungen nöthig sind, um den Körper aus der einen der beiden gegebenen Lagen in die andere zu bringen.

Nur dann reicht in diesem Falle eine einzige Drehung hin, wenn die Geraden \(\mathfrak{a}\) und \(\mathfrak{b}\) zusammenfallen, also wenn die Dreiecke \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) und \(\mathfrak{A}'\mathfrak{B}'\mathfrak{C}'\) symmetrisch liegen. Alsdann sind \(\mathfrak{A}\mathfrak{A}'\), \(\mathfrak{B}\mathfrak{B}'\), \(\mathfrak{C}\mathfrak{C}'\), folglich auch \(AA'\), \(BB'\), \(CC'\) mit einander parallel; nicht bloss mit einer und derselben Ebene; und gegen die Ebene, in welcher die Mittelpuncte der drei letzten Linien liegen, haben die Dreiecke \(ABC\) und \(A'B'C'\) eine symmetrische Lage. Das eine dieser Dreiecke aber wird mit dem anderen durch Drehung um die Durchschnittslinie ihrer Ebenen zur Coincidenz gebracht.

\SecKey{10-s3}§. 3. Denken wir uns jetzt, dass ein Körper durch Drehungen um drei oder mehrere Axen aus seiner anfänglichen Lage in eine beliebige andere gebracht werde. Da, wie schon oben gezeigt worden, jede Ortsveränderung eines Körpers, wo nicht durch eine, doch \NFolio{MB1}{552}immer durch zwei Drehungen bewerkstelligt werden kann, so werden jene drei oder mehrere Drehungen, wo nicht mit einer, so doch immer mit zweien gleichgeltend sein, sich auf zwei reduciren lassen, und es entsteht hiermit die Aufgabe: \emph{Aus den Richtungen dreier oder mehrerer Axen und aus den Winkeln, um welche ein Körper um sie gedreht wird, zwei Axen und die ihnen zugehörigen Drehungswinkel zu finden, dergestalt, dass die durch letztere Drehungen bewirkte Aenderung der Lage des Körpers einerlei mit der durch erstere Drehungen hervorgebrachten Lageänderung sei.}

Die Lösung dieser Aufgabe in ihrer Allgemeinheit möchte zu einem ziemlich verwickelten Resultate führen. Wir wollen uns daher gegenwärtig auf den möglichst einfachen Fall beschränken, bei welchem die Drehungswinkel unendlich klein sind, und wo es eben deshalb nicht auf ihre absoluten Werthe, sondern nur auf ihre gegenseitigen Verhältnisse ankommt.

\SecKey{10-s4}§. 4. Bei jeder Drehung kann man seinem eigenen Körper eine solche Lage geben, dass die Drehung nach einer und derselben Richtung, etwa von der Linken nach der Rechten gehend, erscheint. Man nenne hiernach die positive Richtung ihrer Axe diejenige, bei welcher, wenn mit ihr die Richtung von den Füssen nach dem Kopfe zusammenfällt, die Drehung nach der Rechten geht. Die Grösse des unendlich kleinen Drehungswinkels drücke man durch einen ihm proportionalen Theil der Axe aus, und verstehe hiernach unter der Drehung \(AB\) eine der Länge \(AB\) proportionale Drehung um eine Axe, deren positive Richtung vom Puncte \(A\) nach dem Puncte \(B\) geht. Und ebenso, wenn es ohne weiteren Zusatz heisst, dass der Körper um \(AB\) gedreht werden soll, werde durch \(AB\) die Richtung der Axe und die Grösse der Drehung zugleich ausgedrückt angenommen.

Sind daher \(A\), \(B\), \(C\), \(D\), \(\ldots\) mehrere in einer Geraden liegende Puncte, so sind die Drehungen \(AB\) und \(BC\) gleichwirkend mit der einzigen \(AC\), die Drehungen \(AB\), \(BC\) und \(CD\) gleichwirkend mit der einzigen \(AD\), u. s. w., in welcher Ordnung auch die Puncte auf einander folgen mögen.

\SecKey{10-s5}§. 5. Bei der Drehung \(AB\) (\Go{or-fig-MB1_553.4}{Fig. 4}) beschreibt der Punct \(P\) des Körpers eine unendlich kleine, auf der Ebene \(ABP\) perpendiculäre Linie, welche proportional mit der Grösse der Drehung, d. i. mit \(AB\), und mit der Entfernung des Punctes \(P\) von \(AB\), also proportional mit der Dreiecksfläche \(PAB\) ist. Die Richtung aber, nach welcher sich \(P\) bewegt, ist einerlei mit der positiven Richtung \NFolio{MB1}{553}einer Axe, welche einer ihrem Sinne nach durch die Aufeinanderfolge von \(PAB\) angedeuteten Drehung zukommt. Ist nämlich \(PP'\) der von \(P\) beschriebene Weg, und erscheint dieser, wenn \(AB\) die Richtung von den Füssen nach dem Kopfe ist, nach rechts gehend, so wird auch, wenn \(PP'\) zur Richtung von den Füssen nach dem Kopfe genommen wird, die Richtung \(AB'\Sic{152}\), folglich auch der Sinn der Drehung \(PAB\), nach rechts gehen.

\Figs{\OneFig{MB1_553.4}{4}}
Bei mehreren Drehungen \(AB\), \(CD\), \(\ldots\) um Axen, welche in einer und derselben Ebene liegen, sind daher die Bewegungen eines in derselben Ebene befindlichen Punctes \(P\) nicht bloss der Grösse, sondern auch dem Zeichen nach, den Dreiecken \(PAB\), \(PCD\), \(\ldots\) proportional, indem die bei den Drehungen \(AB\) und \(CD\) auf der Ebene normalen Wege von \(P\) nach einerlei oder entgegengesetzten Seiten dieser Ebene gerichtet sind, je nachdem die Folgen \(PAB\) und \(PCD\) von einerlei oder entgegengesetztem Sinne sind, also die Dreiecke \(PAB\) und \(PCD\) einerlei oder verschiedene Zeichen haben.

\SecKey{10-s6}§. 6. Seien \(A\), \(B\), \(C\), \(D\), \(\ldots\)\Sic{153} (\Go{or-fig-MB1_553.5}{Fig. 5}) die vier aufeinanderfolgenden Ecken eines Parallelogrammes, und \(C'\), \(D'\) die Oerter, welche die anfänglich mit \(C\), \(D\) zusammenfallenden Puncte des Körpers nach einer Drehung \(AB\) einnehmen. Ebenso seien \(A'\), \(B'\) die Oerter der anfänglich mit \(A\), \(B\) zusammenfallenden Puncte des Körpers nach einer Drehung \(CD\). Da die Puncte \(C'\), \(D'\) resp. den \(C\), \(D\) unendlich nahe liegen, so bleiben sie bei der zweiten Drehung \(CD\) unverrückt, und die nach beiden Drehungen von \(A\), \(B\), \(C\), \(D\) beschriebenen Wege \(AA'\), \(BB'\), \(CC'\), \(DD'\) sind auf der Ebene \(ABCD\) rechtwinkelig und resp. proportional den Dreiecken \(ACD\), \(BCD\), \(CAB\), \(DAB\), also einander gleich, auch dem Zeichen nach; so dass durch beide Drehungen ein paralleles Fortrücken des Körpers ohne Drehung um eine der Hälfte des Parallelogrammes \(ABCD\) proportionale Linie bewirkt wird.

\Figs{\OneFig{MB1_553.5}{5}}
Ueberhaupt also \emph{erzeugen zwei einander gleiche aber entgegengesetzte Drehungen um zwei parallele Axen ein auf der Ebene der Axen perpendiculares Fortrücken, welches dem Producte aus dem gegenseitigen Abstande der beiden Axen in den Drehungswinkel proportional ist.}

\SecKey{10-s7}\NFolio{MB1}{554}§. 7. Seien \(A\), \(B\), \(C\) drei nicht in einer Geraden liegende Puncte, und werde der Körper nach und nach um \(AB\), \(BC\), \(CA\) gedreht. Ein in der Ebene \(ABC\) befindlicher Punct \(P\) des Körpers rückt dabei rechtwinkelig auf der Ebene fort, um Linien, die den Dreiecken \(PAB\), \(PBC\), \(PCA\) proportional sind. Die Totalverrückung von \(P\) ist daher der Summe dieser Dreiecke mit gehöriger Berücksichtigung ihrer Zeichen proportional. Diese Summe ist aber gleich dem Dreiecke \(ABC\). Mithin rückt jeder Punct dieser Ebene, und folglich der Körper selbst, perpendicular auf derselben um eine der Dreiecksfläche \(ABC\) proportionale Grösse fort.

\Sp{Zusatz}. Auf gleiche Art wird bewiesen, dass auch bei einem mehrseitigen ebenen Vieleck, wenn jede seiner Seiten nach der Richtung genommen wird, nach welcher sie von einem den Perimeter der\Sic{154} Vielecks beschreibenden Puncte durchlaufen wird, der um jede Seite um einen ihrer Länge proportionalen Winkel gedrehte Körper perpendicular auf der Ebene des Vielecks um eine der Fläche des letzteren proportionale Linie fortrückt.

Dieses parallele Fortrücken des Körpers findet selbst dann statt, wenn das Vieleck kein ebenes ist. Denn sind z. B. \(A\), \(B\), \(C\), \(D\) vier nicht in einer Ebene liegende Puncte, so bewirken die Drehungen \(AB\), \(BC\), \(CA\) ein auf der Ebene \(ABC\) perpendiculares Fortrücken und die Drehungen \(AC\), \(CD\), \(DA\) ein auf der Ebene \(ACD\) perpendiculares Fortrücken. Von der einen Seite reduciren sich aber diese sechs Drehungen auf die vier \(AB\), \(BC\), \(CD\), \(DA\), indem sich \(CA\) und \(AC\) gegen einander aufheben, und von der anderen erzeugen zwei verschieden gerichtete parallele Fortrückungen in Verbindung ein paralleles Fortrücken nach einer mittleren Richtung.

\SecKey{10-s8}§. 8. Seien wiederum \(A\), \(B\), \(C\), \(D\) die vier Ecken eines Parallelogrammes in ihrer Aufeinanderfolge, so sind die zwei Drehungen \(AB\), \(CD\) gleichwirkend mit den dreien \(AB\), \(BC\), \(CA\), indem erstere sowohl (\Go{or-10-s6}{§. 6}), als letztere (\Go{or-10-s7}{§. 7}), ein dem Inhalte des Dreiecks \(ABC\) proportionales und auf seiner Ebene perpendiculares Fortrücken nach derselben Seite hervorbringen. Mithin sind auch, wenn auf beiden Seiten die Drehungen \(BA\), \(CB\) hinzugefügt werden, die zwei Drehungen \(CB\) und \(CD\) gleichwirkend mit der einzigen \(CA\); d. h.: \emph{Zwei Drehungen, deren Axen sich in einem Puncte schneiden, lassen sich zu einer einzigen zusammensetzen, welche der Richtung ihrer Axe und Grösse nach durch die Diagonale eines Parallelogrammes ausgedrückt wird, in welchem die anliegenden Seiten ihrer Richtung und Grösse nach die ersteren Drehungen vorstellen.}

\NFolio{MB1}{555}\Sp{Zusatz}. Aus der Zusammensetzung zweier Drehungen, deren Axen sich schneiden, muss sich die Zusammensetzung von Drehungen um parallele Axen, als ein specieller Fall der ersteren, herleiten lassen, da parallele Axen auch als solche angesehen werden können, die sich in unendlicher Entfernung schneiden. Indessen lässt sich dieser besondere Fall auch unmittelbar durch Anwendung des in \Go{or-10-s6}{§. 6} erhaltenen Satzes behandeln.

Seien \(ABCD\) und \(FGHI\) (\Go{or-fig-MB1_555.6}{Fig. 6}) zwei in einer Ebene liegende Parallelogramme und ihre Flächen auch dem Zeichen nach einander gleich, so dass durch die Folgen \(ABC\) und \(FGH\) einerlei Sinn der Umdrehung ausgedrückt wird. Alsdann haben die Drehungen \(AB\) und \(CD\) gleiche Wirkung mit den Drehungen \(FG\) und \(HI\), da jedes dieser Paare von Drehungen ein auf der Ebene ihrer Axen perpendiculares, nach einerlei Seite gerichtetes und dem Inhalte des Parallelogrammes proportionales Fortrücken hervorbringt. Es heben sich daher die vier Drehungen \(AB\), \(CD\), \(GF\), \(IH\) gegen einander auf. Werden nun noch, was immer möglich, die zwei Parallelogramme in einer solchen Lage gegen einander angenommen, dass \(CD\) und \(GF\) in dieselbe Gerade fallen und darin einerlei Richtung haben, so ist diese Gerade parallel mit \(AB\) und \(IH\) und liegt zwischen ihnen in Abständen, die sich wegen der Gleichheit der Parallelogramme wie \(IH:AB\) verhalten. Dabei werden die Drehungen \(CD\) und \(GF\) gleichwirkend mit der einzigen \(CD+GF\), und wir schliessen daher:

\Figs{\OneFig{MB1_555.6}{6}}
Wenn von drei Drehungen um parallele Axen in einer Ebene die Drehung um die mittlere Axe den entgegengesetzten Sinn der beiden anderen hat und der Summe derselben gleich ist, und wenn die mittlere Axe von den beiden anderen sich in Abständen befindet, die sich umgekehrt wie die Drehungen um dieselben verhalten, so heben sich die Drehungen gegen einander auf.

Wie hiernach Drehungen um zwei parallele Axen zu einer dritten verbunden werden können, ist ohne weiteres Erörtern klar.

\SecKey{10-s9}§. 9. Wenn in dem Vorhergehenden gezeigt wurde, wie zwei oder mehrere Drehungen ein paralleles Fortrücken hervorbringen, und wie zwei Drehungen sich zu einer einzigen zusammensetzen lassen, so war, wie sich schon aus den dort angewendeten Schlüssen ergab, die Ordnung, in welcher man die zwei oder mehrere Drehungen \NFolio{MB1}{556}auf einander folgen liess, ganz willkürlich. Es lässt sich aber diese Willkür in der Aufeinanderfolge unendlich kleiner Drehungen, abgesehen von jenen speciellen Fällen, auch allgemein darthun. Sie bildet einen Fundamentalsatz in der Theorie der Drehungen und gründet sich darauf, dass die Wege, welche zwei einander unendlich nahe Puncte des Körpers bei einer unendlich kleinen Drehung desselben beschreiben, als zwei einander gleiche Parallelen zu betrachten sind.

Wenn daher der Punct \(A\) (\Go{or-fig-MB1_556.7}{Fig. 7}) bei der Drehung \(FG\) den Weg \(AB\), und bei der Drehung \(HI\) den Weg \(AD\) beschreibt, so wird er, wenn nach der ersten dieser Drehungen die zweite \(HI\) erfolgt, von \(B\) aus, als von einem Puncte, dessen Lage gegen die Axe \(HI\) von der Lage des \(A\) gegen dieselbe Axe nur unendlich wenig verschieden ist, einen dem \(AD\) gleichen und parallelen Weg zurücklegen. Ist er aber zuerst durch die Drehung \(HI\) von \(A\) nach \(D\) gebracht worden, so wird er, wenn hierauf die Drehung \(FG\) geschieht, von \(D\) aus einen Weg, gleich und parallel mit \(AB\), beschreiben. Mag also zuerst die Drehung \(FG\) und nachher die Drehung \(HI\) oder umgekehrt erfolgen, so wird der Punct \(A\) immer nach der vierten Ecke \(C\) des Parallelogrammes gelangen, dessen drei übrige Ecken in ihrer Folge \(B\), \(A\), \(D\) sind. Da nun dasselbe auch von allen übrigen Puncten des Körpers gilt, so schliessen wir, dass die durch zwei unendlich kleine Drehungen um zwei verschiedene Axen bewirkte Verrückung unabhängig ist von der Aufeinanderfolge der Drehungen. Da endlich von irgend zwei Complexionen dreier oder mehrerer Elemente die eine aus den\Sic{155} anderen durch fortgesetztes Vertauschen zweier nebeneinanderstehender Elemente hergeleitet werden kann, so erhellt, dass auch die durch drei oder mehrere Drehungen bewirkte Totalverrückung von der Ordnung, in welcher die Drehungen auf einander folgen, unabhängig ist.

\Figs{\OneFig{MB1_556.7}{7}}
Mit Hülfe dieses Satzes lassen sich auch die im vorigen §. in Anwendung gekommenen Sätze beweisen, nämlich, dass, wenn eine oder mehrere Drehungen gleiche Wirkung mit mehreren anderen Drehungen haben, die ersteren, in Verbindung mit den im entgegengesetzten Sinne genommenen letzteren, den Körper unverrückt lassen, und dass, wenn mehrere Drehungen einander aufheben, eine oder etliche derselben gleichwirkend mit den entgegengesetzt genommenen übrigen sind.

\NFolio{MB1}{557}Denn sind die Drehungen \(AB\), \(CD\), \(\ldots\) gleichwirkend mit den Drehungen \(FG\), \(HI\), \(\ldots\), so sind es auch \(AB\), \(CD\), \(\ldots\), \(GF\), \(IH\), \(\ldots\), mit \(FG\), \(HI\), \(\ldots\), \(GF\), \(IH\), \(\ldots\); letztere aber in der Ordnung \(FG\), \(GF\), \(HI\), \(IH\), \(\ldots\) genommen, heben sich paarweise auf. Mithin muss auch die Totalwirkung der ersteren Null sein.

Auf ähnliche Art wird auch der umgekehrte Satz bewiesen.

\SecKey{10-s10}§. 10. Die Art und Weise, auf welche sich nach \Go{or-10-s4}{§. 4} und \Go{or-10-s8}{§. 8} zwei oder mehrere Drehungen, deren Axen in dieselbe Gerade fallen, und zwei Drehungen, deren Axen in derselben Ebene liegen, zu einer einzigen zusammensetzen lassen, ist ganz der Zusammensetzung von Kräften analog, deren Richtungen in derselben Geraden oder in derselben Ebene enthalten sind. Man hat nämlich nur Richtung und Grösse der Kraft mit Axe und Grösse der Drehung zu vertauschen, um aus der bekannten Vorschrift für die Zusammensetzung der Kräfte die Vorschrift für die der Drehungen abzuleiten. Da nun, wie aus der Statik bekannt ist, mit Anwendung des Satzes von Kräften, deren Richtungen in dieselbe Gerade fallen, und mit Hülfe des Parallelogrammes der Kräfte, alle übrigen die Zusammensetzung und Zerlegung der Kräfte betreffenden Sätze sich ergeben, so erhellt, dass nicht allein in den vorhin besonders betrachteten Fällen, sondern auch in allen übrigen, zwischen Kräften und Drehungen die vollkommenste Analogie herrschen muss. Unter Anderen werden daher alle die merkwürdigen Eigenschaften, welche die sogenannten Kräftepaare besitzen, auch Paaren von Drehungen etc.\Sic{156}, Paaren von einander gleichen, aber entgegengesetzten Drehungen um parallele Axen zukommen. So folgt z. B. schon unmittelbar aus \Go{or-10-s6}{§. 6}, dass ebenso wie ein Kräftepaar auch ein Paar von Drehungen ohne Aenderung seiner Wirkung in seiner Ebene und parallel mit derselben verlegt werden kann.

Ueberhaupt also: \emph{Wenn zwischen mehreren auf einen frei beweglichen Körper wirkenden Kräften Gleichgewicht stattfindet, wird auch der Totaleffect von Drehungen, deren Axen die Richtungen der Kräfte sind und deren Grössen sich wie die Intensitäten der Kräfte verhalten, Null sein.} Oder kürzer ausgedrückt: Halten die ihrer Richtung und Intensität nach durch die Linien \(AB\), \(CD\), \(EF\), \(\ldots\) dargestellten Kräfte einander das Gleichgewicht, so bringen auch die Drehungen \(AB\), \(CD\), \(EF\), \(\ldots\) in Verbindung keine Verrückung hervor.

Insbesondere fliesst hieraus noch, dass --- da drei oder mehrere auf einen Körper wirkende Kräfte sich immer, wo nicht auf eine, doch auf zwei reduciren lassen, --- dass auch Drehungen in beliebiger Anzahl immer auf wenigstens zwei zurückgeführt werden können. \NFolio{MB1}{558}Auch folgerten wir dasselbe schon in \Go{or-10-s3}{§. 3} aus den in \Go{or-10-s1}{§§. 1} und \Go{or-10-s2}{2} angestellten Betrachtungen.

\SecKey{10-s11}§. 11. Die zwischen Kräften und Drehungen stattfindende Analogie ist noch besonders wegen ihrer reciproken Beschaffenheit merkwürdig. Eine einzelne Kraft wird bestimmt durch die Gerade, in welcher sie wirkt, durch ihre doppelt mögliche Richtung in dieser Geraden, und durch ihre Grösse. Die Wirkung zweier einander gleichen parallelen und entgegengesetzten Kräfte, oder eines Kräftepaares, wird bestimmt durch irgend eine auf der Ebene des Paares perpendiculare Linie, durch den Sinn der Drehung um diese Linie und durch das Moment des Paares oder das Product aus der einen der beiden Kräfte in ihre Entfernung von der anderen. Denn jedes andere Paar, bei welchem die genannten Stücke dieselben sind, hat mit ersterem gleiche Wirkung.

Ebenso ist nun, indem man fortrückende und drehende Bewegung mit einander vertauscht, eine einzelne Drehung durch ihre Axe, ihren Sinn und ihre Grösse bestimmt. Ein Paar von Drehungen aber ist es durch irgend eine auf der Ebene der Axen beider Drehungen perpendiculare Linie, durch die Richtung, nach welcher der Körper in dieser Linie fortgerückt wird, und durch die Grösse dieses Fortrückens, welches nach \Go{or-10-s6}{§. 6} dem Producte aus der einen der beiden Drehungen in den gegenseitigen Abstand der beiden Axen gleich ist und daher analoger Weise das Moment des Paares von Drehungen heissen kann.

\SecKey{10-s12}§. 12. Auf ähnliche Art lässt sich auch der Begriff des Momentes einer Kraft in Bezug auf eine gewisse Axe, auf Drehungen anwenden. Das Moment einer Kraft in Bezug auf eine Axe drückt die Grösse aus, mit welcher die Kraft den Körper, an welchen sie angebracht ist, um die Axe, wenn diese festgehalten wird, zu drehen strebt. Denn es herrscht Gleichgewicht, wenn die Momente zweier Kräfte, welche den Körper nach entgegengesetzten Richtungen um eine feste Axe zu drehen streben, in Bezug auf diese Axe einander gleich sind. Indem wir daher das Drehen mit dem Fortrücken vertauschen, wird das auf eine Axe \(MN\) bezogene Moment der Drehung \(AB\) der Grösse proportional sein, um welche die mit \(MN\) Anfangs zusammenfallenden Puncte des Körpers längs \(MN\) durch die Drehung \(AB\) fortgerückt werden. Folgende Betrachtungen werden dieses in noch helleres Licht setzen.

Wenn erstens \(MN\) mit \(AB\) in einer Ebene liegt, so rückt bei der Drehung um \(AB\) jeder Punct dieser Ebene perpendicular auf \NFolio{MB1}{559}derselben, und daher auch jeder Punct in \(MN\) perpendicular auf \(MN\) fort, und es ist folglich das Fortrücken jedes Punctes in \(MN\) längs \(MN\), also auch das Moment der Drehung \(AB\) in Bezug auf \(MN\), gleich \(0\), eben so, wie das Moment einer Kraft für jede Axe, die mit der Kraft in einer Ebene liegt, gleich \(0\) ist.

Man nehme ferner an, dass \(AB\) und \(MN\) nicht in einer Ebene begriffen und zuerst unter einem rechten Winkel gegen einander geneigt sind. Alsdann ist es möglich, durch \(AB\) eine Ebene zu legen, welche von \(MN\) rechtwinkelig geschnitten wird. Durch den Schneidepunct, welcher \(D\) (\Go{or-fig-MB1_559.8}{Fig. 8}) heisse, lege man eine Linie \(DC\) gleich und parallel der \(AB\), welche mithin in letztgedachter Ebene enthalten sein wird. Nun bewirken die Drehungen \(AB\) und \(CD\) ein auf der Ebene \(ABD\) perpendiculares und daher mit \(MN\) paralleles Fortrücken, welches der Fläche \(ABD\) proportional ist. Durch diese zwei Drehungen wird folglich jeder in \(MN\) fallende Punct in \(MN\) selbst um eine mit \(ABD\) proportionale Grösse fortgerückt. Da aber \(MN\) mit \(CD\) in einer Ebene liegt, und daher die Drehung \(CD\) zur Bewegung der Puncte in \(MN\) längs \(MN\) nichts beiträgt, so rückt schon durch die Drehung \(AB\) allein jeder in \(MN\) fallende Punct längs \(MN\) um ein gleich grosses Stück fort, welches mit \(ABD\), d. i. mit dem Producte aus der Drehung in den Abstand ihrer Axe von der Momentenaxe proportional und als Moment der Drehung \(AB\) in Bezug auf \(MN\) anzusehen ist.

\Figs{\OneFig{MB1_559.8}{8}}
Nimmt man den durch \(MN\) ausgedrückten Theil der Momentenaxe von constanter Länge, so kann man das Moment anstatt dem Dreieck \(ABD\) auch dem Product \(\frac{1}{3}MN.ABD\) d. i. der Pyramide \(ABMN\) proportional setzen. Denn, da \(ABM\Sic{157}\) von \(MN\) in \(D\) perpendicular getroffen wird, so ist, wie man leicht sieht, die Pyramide \(ABMN\) einer anderen gleich, welche \(ABD\) zur Grundfläche und \(MN\) zur Höhe hat.

Wenn zweitens die nicht in einer Ebene enthaltenen \(AB\) und \(MN\) einen schiefen Winkel mit einander machen, so beschreibe man, um diesen Fall auf den vorigen zurückzuführen, um \(AB\) als Diagonale ein Rechteck \(AFBG\) (\Go{or-fig-MB1_560.9}{Fig. 9}), dessen Seite \(AG\) mit \(MN\) parallel ist, und dessen Seite \(AF\) folglich einen rechten Winkel mit \(MN\) macht. Hiernach ist die Drehung \(AB\) gleichwirkend mit den Drehungen \(AG\) und \(AF\). Von diesen bringt erstere, da ihre Axe \(AG\) mit \(MN\) in einer Ebene liegt, keine Verrückung der Puncte in \NFolio{MB1}{560}\(MN\) längs \(MN\) hervor. Die durch die Drehung \(AB\) erzeugte Verrückung ist folglich einerlei mit der durch \(AF\) erzeugten, d. h. die Drehungen \(AB\) und \(AF\) haben in Bezug auf \(MN\) einander gleiche Momente. Nach dem Vorigen ist aber das Moment der Drehung \(AF\) proportional der Pyramide \(AFMN\), und diese ist gleich der Pyramide \(ABMN\), weil beide eine gemeinschaftliche Grundfläche \(AMN\) haben, und die Linie durch die Spitzen \(F\) und \(B\) parallel mit \(AG\), folglich mit \(MN\), folglich auch mit der Grundfläche ist. Das Moment der Drehung \(AB\) in Bezug auf \(MN\) ist daher, auch bei jeder beliebigen Lage von \(MN\) gegen \(AB\), der Pyramide \(ABMN\) proportional; d. h. es wird durch die Drehung \(AB\) jeder in die Linie \(MN\) fallende Punct längs \(MN\) um ein gleiches Stück fortgerückt; welches Stück, wenn der Abschnitt \(MN\) dieser Linie von constanter Länge genommen wird, der Pyramide proportional ist, welche diesen Abschnitt und die die Drehung darstellende Linie \(AB\) zu gegenüberstehenden Seiten hat.

\Figs{\OneFig{MB1_560.9}{9}}
Eine unmittelbare Folge hiervon ist, dass auch die durch mehrere Drehungen \(AB\), \(CD\), \(\ldots\) bewirkte Verrückung längs \(MN\) für alle Puncte in \(MN\) von gleicher Grösse ist, nämlich von einer Grösse, die der Summe der Pyramiden \(ABMN+CDMN+\ldots\), mit gehöriger Rücksicht auf ihre Zeichen, proportional ist, und das Moment des Systems der Drehungen \(AB\), \(CD\), \(\ldots\) in Bezug auf die Axe \(MN\) genannt werden kann. Und da nach \Go{or-10-s1}{§§. 1} und \Go{or-10-s2}{2} jede Verrückung eines Körpers durch zwei Drehungen, wenn nicht durch eine einzige, hervorgebracht werden kann, so wird auch durch jede beliebige Verrückung jeder Punct einer beliebig gewählten Axe \(MN\) um ein gleich grosses Stück längs \(MN\) verrückt werden; und dieses Stück wird als das Moment der Verrückung in Bezug auf \(MN\) anzusehen sein.

\SecKey{10-s13}§. 13. Zwischen Kräften und Drehungen herrscht demnach auch hinsichtlich der Momente eine vollkommene Analogie. Denn, wie sich zeigen lässt\Fn{Vergl. des Verfassers Aufsatz im 4ten Bande des Crelle'schen Journals p. 179 und dessen Lehrbuch der Statik \GoV{III}{or-1.1-s59}{§. 59}.}, kann das Moment der Kraft \(AB\) in Bezug auf die Axe \(MN\) geometrisch durch die Pyramide \(ABMN\) dargestellt werden. Alle die merkwürdigen Sätze, welche hinsichtlich der Momente von Kräften gelten, finden folglich auch hier statt.

\NFolio{MB1}{561}Dem Satze z. B. dass, wenn ein System von Kräften im Gleichgewicht ist, die Summe der Momente der Kräfte des Systems, oder kürzer, das Moment des Systems, in Bezug auf jede beliebige Axe Null ist, entspricht folgender Satz. Wenn mehrere Drehungen sich gegenseitig aufheben, so ist ihr Moment, d. i. die Summe der Momente der einzelnen Drehungen in Bezug auf jede beliebige\Sic{158} gewählte Axe Null. Auch folgt die Richtigkeit dieses Satzes schon unmittelbar aus dem vorhin gegebenen Begriff des Momentes einer Drehung. Denn wenn ein Körper nach mehreren Drehungen in seine anfängliche Lage zurück gekommen ist, so hat auch kein Punct desselben längs einer durch den Punct gehenden geraden Linie (Axe des Momentes) seine Lage geändert.

Da ferner, wenn die drei Momente mehrerer in einer Ebene wirkender Kräfte in Bezug auf drei die Ebene rechtwinklig schneidende und nicht in einer Ebene liegende Axen einzeln Null sind, die Kräfte sich das Gleichgewicht halten, so können auch mehrere Drehungen, deren Axen in einer Ebene liegen, wenn ihre drei Momente für drei auf der Ebene normal stehende und nicht in einer Ebene enthaltene Axen einzeln Null sind, keine Verrückung hervorbringen. Uebrigens folgt auch dieser Satz ganz leicht aus der von den Momenten aufgestellten Erklärung. Da nämlich alle Drehungsaxen in einer und derselben Ebene sein sollen, so muss die durch die einzelnen Drehungen erzeugte Bewegung der Puncte der Ebene auf diese perpendicular sein; und da die Momente für drei die Ebene perpendicular schneidende Axen Null sein sollen, so haben die drei Schneidepuncte gar keine Bewegung. Diese drei Puncte liegen aber nicht in gerader Linie, weil die drei Axen nicht in einer Ebene liegen sollen; und wenn drei Puncte eines Körpers, die nicht in einer Geraden liegen, keine Bewegung haben, so ist auch der Körper selbst in Ruhe.

\SecKey{10-s14}§. 14. Einer der fruchtbarsten Sätze in der statischen Theorie der Momente ist folgender. Bestimmt man die Momente eines Systems \(S\) von Kräften rücksichtlich mehrerer Axen, und kann man nach der Richtung einer jeden dieser Axen eine Kraft wirken lassen, von der Grösse, dass alle diese neuen Kräfte einander das Gleichgewicht halten, so ist die Summe der Momente von \(S\), jedes Moment vorher mit einem Coefficienten multiplicirt, welcher der der Axe des Momentes zugehörigen Kraft proportional ist, gleich \(0\)\Fn{Vergl. Lehrbuch der Statik \GoV{III}{or-1.1-s93}{§. 93}.}.

\NFolio{MB1}{562}Auf die Theorie der Drehungen angewendet lautet dieser Satz also:

\emph{Bestimmt man die Momente einer beliebigen Verrückung eines Körpers in Bezug auf mehrere Axen, und kann man für diese Axen Drehungswinkel finden, die in solchen Verhältnissen zu einander stehen, dass alle diese Drehungen einander aufheben, so ist die Summe der Momente der Verrückung, jedes Moment vorher mit einem Coefficienten multiplicirt, welcher dem der Axe des Momentes zugehörigen Drehungswinkel proportional ist, gleich Null.}

Der Beweis dieses Satzes dürfte sich folgendergestalt am einfachsten geben lassen. Man bezeichne durch \(a\), \(b\), \(c\), \(\ldots\) ihrer Lage und Richtung nach bestimmte Geraden; durch \(t\), \(u\), \(v\), \(\ldots\) Zahlen; durch \(a_t\), \(b_u\), \(\ldots\) Abschnitte der Linien \(a\), \(b\), \(\ldots\), welche resp. \(t\), \(u\), \(\ldots\) Linieneinheiten lang sind; durch \([a_tb_u]\) endlich den Inhalt einer Pyramide, welche die Abschnitte \(a_t\) und \(b_u\) zu gegenüberliegenden Seiten hat. Es bedarf kaum der Erinnerung, dass durch \(a\), \(b\), \(t\), \(u\) der Inhalt der Pyramide \([a_tb_u]\) vollkommen bestimmt ist, wenn auch in den Linien \(a\) und \(b\) die Anfangspuncte der Abschnitte \(a_t\) und \(b_u\) unbestimmt gelassen werden. Auch ist, wie man leicht sieht
\[a_t=t.a_1,\quad [a_tb_u]=t[a_1b_u]=u[a_tb_1]=tu[a_1b_1]=[a_ub_t],\]
wo \(a_1\) und \(b_1\) eine Linieneinheit lange Abschnitte der Linien \(a\), \(b\) bedeuten.

Sei nun die in Rede stehende Verrückung durch zwei den Zahlen \(t\), \(u\) proportionale Drehungen um die Axen \(a\) und \(b\) erzeugt worden (\Go{or-10-s12}{§. 12} zu Ende). Sei ferner der Totaleffect der Drehungen \(x\), \(y\), \(z\), \(\ldots\) um die Axen \(f\), \(g\), \(h\), \(\ldots\) Null, und daher, wenn man das Moment dieses Systems von Drehungen das einemal auf \(a\), das anderemal auf \(b\) als Axen bezieht, und diesen Axen resp. die Längen \(t\) und \(u\) giebt:
\[[a_tf_x]+[a_tg_y]+[a_th_z]+\ldots=0\]
oder
\[x[a_tf_1]+y[a_tg_1]+z[a_th_1]+\ldots=0\]
und ebenso
\[x[b_uf_1]+y[b_ug_1]+z[b_uh_1]+\ldots=0.\]

Die Summe dieser zwei Gleichungen ist aber der analytische Ausdruck des zu beweisenden Satzes. Es sind nämlich
\[[a_tf_1]+[b_uf_1],\quad [a_tg_1]+[b_ug_1],\quad [a_th_1]+[b_uh_1],\]
u. s. w., die Momente der durch \(a_t\) und \(b_u\) bestimmten Verrückung in Bezug auf die (gleich langen) Axen (\(f\), \(g\), \(h\), \(\ldots\)), und diese Momente haben in der Summengleichung die Coefficienten \(x\), \(y\), \(z\), \(\ldots\)

\Sp{Beispiel}: Sind \(f\), \(g\), \(h\) drei sich in einem Puncte \(I\) schneidende und in einer Ebene liegende Geraden, so ist damit ein \NFolio{MB1}{563}Parallelogramm \(FGHI\) seiner Form nach gegeben, dessen Ecken \(F\), \(G\), \(H\) resp. in \(f\), \(g\), \(h\) liegen; und die Drehungen um \(f\), \(g\), \(h\) heben sich auf, wenn sie ihrer Grösse nach mit \(IF\), \(GI\), \(IH\) proportional sind. Wenn daher \(p\), \(q\), \(r\) die Momente irgend einer Verrückung in Bezug auf \(f\), \(g\), \(h\) sind, so ist
\[IF.p+GI.q+IH.r=0,\]
so wie
\[IF.p+IH.r=IG.q.\]

In diesen Gleichungen ist jedes Glied, z. B. \(IF.p\), positiv oder negativ zu nehmen, je nachdem die Richtung \(IF\) in \(f\) und die Richtung, nach welcher die in \(f\) fallenden Puncte längs \(f\) um \(p\) bei der Verrückung sich fortbewegen, einerlei oder entgegengesetzt sind.

\SecKey{10-s15}§. 15. Wenn für gegebene Axen sich Drehungen finden lassen, welche einander aufheben, so werden auch Kräfte, welche die Richtungen der Axen haben und den Drehungen proportional sind, das Gleichgewicht sich halten. In \GoV{III}{or-1.1-s98}{§§. 98} und \GoV{III}{or-1.1-s99}{99} des gedachten Lehrbuches der Statik habe ich untersucht, welchen Bedingungen die gegenseitige Lage von zwei, drei und mehreren Richtungen unterworfen sein muss, wenn Kräfte sich sollen angeben lassen, die nach diesen Richtungen wirkend im Gleichgewichte sind. Es ergaben sich hierbei, wenn die Anzahl der Richtungen kleiner als sieben war, gewisse positive Bedingungen für ihre gegenseitige Lage. So muss z. B. bei vier Richtungen jede Gerade, welche drei derselben trifft, auch der vierten begegnen. Für sieben Richtungen dagegen war es im Allgemeinen immer möglich, Kräfte zu finden, welche nach ihnen wirkend sich das Gleichgewicht halten, und es konnte daher eine ihrer Richtung und Intensität nach beliebig gegebene Kraft im Allgemeinen immer in sechs andere zerlegt werden, deren Richtungen beliebig gegeben sein konnten. Der Beisatz »im Allgemeinen« wurde durch die negative Bedingung bestimmt, dass weder alle sechs gegebene Richtungen, noch einige derselben eine solche Lage gegen einander hatten, bei welcher es möglich war, nach ihnen wirkende Kräfte zu finden, welche sich das Gleichgewicht halten.

Bei der Analogie, die zwischen Kräften und Drehungen stattfindet, muss daher auch, --- um hier nur den letzterwähnten Fall zu berücksichtigen, jede Drehung und somit jede Verrückung überhaupt, sechs anderen Drehungen um eben so viele von einander unabhängige, sonst beliebig anzunehmende Axen gleichgesetzt werden können, so dass, \emph{wenn ein Körper um sechs von einander unabhängige Axen drehbar ist, er auf jede mögliche Weise verrückt werden kann.} \NFolio{MB1}{564}Sechs oder weniger Axen werden wir aber von einander unabhängig nennen, wenn es nicht möglich ist, Drehungen um dieselben ausfindig zu machen, welche sich gegen einander aufheben; woraus zugleich erhellt, dass sieben oder mehrere Axen nie von einander unabhängig sein können.

Zufolge des vorigen §. muss sich demnach, wenn von irgend einer Verrückung die Momente in Bezug auf sechs von einander unabhängige Axen gegeben sind, aus ihnen das Moment für jede siebente Axe herleiten lassen. Zerlegt man nämlich, wie es nach dem oben Bemerkten immer möglich ist, eine Drehung um die siebente Axe in sechs Drehungen um die sechs ersteren, so wird die Summe der Producte aus jeder dieser sechs Drehungen in das auf die jedesmalige Drehungsaxe bezogene Moment der Verrückung gleich sein dem Producte aus der Drehung um die siebente Axe in das gesuchte Moment für dieselbe Axe.

\SecKey{10-s16}§. 16. Um auch diese Sätze durch ein Beispiel zu erläutern, wollen wir eine Drehung \(\varrho\) um eine beliebig gegebene Axe \(PQ\) in sechs Drehungen um die sechs Kanten einer dreiseitigen Pyramide \(ABCD\) --- oder, was auf dasselbe hinauskommt, eine nach \(PQ\) gerichtete Kraft \(\varrho\) in sechs andere nach den Kanten von \(ABCD\) gerichtete --- zu zerlegen suchen. Dieses muss möglich sein, da, wie man leicht wahrnimmt, von sechs Kräften, welche nach den sechs Kanten einer Pyramide wirken, keine die Resultante von den fünf übrigen oder von einigen derselben sein kann.

Zur Lösung dieser Aufgabe mag die in \GoV{III}{or-1.1-s102}{§. 102} meines Lehrbuches angegebene, auf den Hauptsatz in der Theorie der Momente gegründete Methode dienen. --- Seien die gesuchten Drehungen um die Axen:
\[\begin{array}{rcccccc} & AD, & BD, & CD, & BC, & CA, & AB \\ \text{resp. }= & \alpha, & \beta, & \gamma, & \delta, & \varepsilon, & \zeta. \end{array}\]

Indem wir nun die Momente sämmtlicher Drehungen auf eine beliebig zu wählende Axe \(XY\) beziehen, ist das Moment einer sowohl hinsichtlich ihrer Axe als ihrer Grösse durch \(AD\) ausgedrückten Drehung gleich der Pyramide \(ADXY\); folglich, wenn die Grösse nicht \(AD\) sondern \(1\) ist:
\[=\frac{1}{AD}ADXY,\]
und wenn \(\alpha\) die Grösse der Drehung ausdrückt:
\[=\frac{\alpha}{AD}ADXY.\] \NFolio{MB1}{565}Eben so ist das Moment der Drehung \(\beta\) um die Axe \(BD\)
\[=\frac{\beta}{BD}BDXY,\]
etc. Da nun die Drehungen \(\alpha\), \(\beta\), \(\ldots\), \(\zeta\) um die Axen \(AD\), \(BD\), \(\ldots\), \(AB\) gleiche Wirkung mit der Drehung \(\varrho\) um die Axe \(PQ\) haben sollen, so ist nach dem Satze von den Momenten (\Go{or-10-s13}{§. 13}):
\[\left\{\begin{aligned} &\frac{\alpha}{AD}ADXY+\frac{\beta}{BD}BDXY+\frac{\gamma}{CD}CDXY \\ &+\frac{\delta}{BC}BCXY+\frac{\varepsilon}{CA}CAXY+\frac{\zeta}{AB}ABXY \end{aligned}\right\}=\frac{\varrho}{PQ}PQXY. \tag*{I)}\]

Man lasse jetzt die willkürlich zu nehmenden Puncte \(X\) und \(Y\) mit \(A\) und \(D\) zusammenfallen, so wird jede der fünf Pyramiden \(ADXY\), \(BDXY\), \(CDXY\), \(CAXY\), \(ABXY\) Null, und die Gleichung I) reducirt sich auf:
\[\EqKey{or-eq-2327-1}\frac{\delta}{BC}BCAD=\frac{\varrho}{PQ}PQAD. \tag*{1)}\]
Auf gleiche Weise findet sich, wenn man \(XY\) nach und nach mit \(BD\), \(CD\), \(BC\), \(CA\), \(AB\) coincidiren lässt:
\[\frac{\varepsilon}{CA}CABD=\frac{\varrho}{PQ}PQBD, \tag*{2)}\]
\[\frac{\zeta}{AB}ABCD=\frac{\varrho}{PQ}PQCD, \tag*{3)}\]
\[\frac{\alpha}{AD}ADBC=\frac{\varrho}{PQ}PQBC, \tag*{4)}\]
\[\frac{\beta}{BD}BDCA=\frac{\varrho}{PQ}PQCA, \tag*{5)}\]
\[\EqKey{or-eq-2327-6}\frac{\gamma}{CD}CDAB=\frac{\varrho}{PQ}PQAB. \tag*{6)}\]

Durch diese sechs Gleichungen werden aber die Grössen der Drehungen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), \(\zeta\) vollkommen bestimmt. Sind nun von irgend einer Verrückung die Momente in Bezug auf die Axen
\[\begin{array}{rccccccc} & AD, & BD, & CD, & BC, & CA, & AB, & PQ \\ \text{resp. }= & a, & b, & c, & d, & e, & f, & r, \end{array}\]
so ist nach \Go{or-10-s15}{§. 15}:
\[a\alpha+b\beta+c\gamma+d\delta+e\varepsilon+f\zeta=r\varrho\]
oder wenn man für \(\alpha\), \(\beta\), \(\ldots\), \(\zeta\) ihre Werthe aus \Go{or-eq-2327-1}{1)}, \(\ldots\), \Go{or-eq-2327-6}{6)} setzt und dabei berücksichtigt, dass die Pyramiden \(BCAD\), \(CABD\) \(\ldots\) nicht \NFolio{MB1}{566}allein ihrem absoluten Werthe, sondern auch ihren Zeichen nach einander\Fn{Lehrbuch der Statik \GoV{III}{or-1.1-s63}{§. 63}, 1.} gleich sind:
\[\left\{\begin{gathered} a.AD.PQBC+b.BD.PQCA+c.CD.PQAB \\ +d.BC.PQAD+e.CA.PQBD+f.AB.PQCD \\ =r.PQ.ABCD; \end{gathered}\right. \tag*{II)}\]
und dieses ist die Gleichung, mittelst welcher man, wenn die Figur \(ABCDPQ\) und die Momente \(a\), \(b\), \(\ldots\), \(f\) einer Verrückung für die Kanten der Pyramide \(ABCD\) als Axen gegeben sind, das Moment \(r\) derselben Verrückung für \(PQ\) finden kann.

\SecKey{10-s17}§. 17. \Sp{Zusätze}: \emph{a}) Substituirt man in der Gleichung I) für \(\alpha\), \(\beta\), \(\ldots\), \(\zeta\) ihre Werthe aus \Go{or-eq-2327-1}{1)}, \(\ldots\), \Go{or-eq-2327-6}{6)}, so kommt:
\[\left\{\begin{gathered} BCPQ.ADXY+CAPQ.BDXY+ABPQ.CDXY \\ +ADPQ.BCXY+BDPQ.CAXY+CDPQ.ABXY \\ =ABCD.PQXY, \end{gathered}\right. \tag*{III)}\]
eine Relation zwischen vierzehn Pyramiden bei einem beliebig angenommenen Systeme von acht Puncten im Raume, deren Symmetrie hinsichtlich \(ABCD\), \(PQ\), \(XY\) in die Augen springt.

\emph{b}) Lässt man \(XY\) mit \(PQ\) zusammenfallen, so reducirt sich III) auf:
\[\begin{gathered} BCPQ.ADPQ+CAPQ.BDPQ \\ +ABPQ.CDPQ=0, \end{gathered} \tag*{IV)}\]
eine Relation zwischen sechs Pyramiden bei acht\Sic{159} Puncten im Raume\Fn{Letztere Relation findet sich bereits in des Verfassers Barycentrischem Calcul \Go{or-1.2-s170}{§. 170} gegeben.}.

\emph{c}) Setzt man in IV) für die sechs Pyramiden ihre aus \Go{or-eq-2327-1}{1)}, \(\ldots\), \Go{or-eq-2327-6}{6)} fliessenden Werthe, so erhält man:
\[\frac{\alpha}{AD}.\frac{\delta}{BC}+\frac{\beta}{BD}.\frac{\varepsilon}{CA}+\frac{\gamma}{CD}.\frac{\zeta}{AB}=0, \tag*{V)}\]
welches die Relation ist, die zwischen sechs Drehungen \(\alpha\), \(\ldots\), \(\zeta\) um die Kanten \(AD\), \(\ldots\), \(AB\) einer Pyramide stattfinden müssen\Sic{160}, wenn sich die Drehungen auf eine einzige sollen reduciren lassen; --- also auch die Bedingungsgleichung, wenn sechs nach den Kanten einer Pyramide gerichtete Kräfte \(\alpha\), \(\ldots\), \(\zeta\) mit einer einzigen Kraft gleiche Wirkung haben sollen.

\SecKey{10-s18}§. 18. Der Satz, dass ein Körper vollkommen frei beweglich ist, wenn er um sechs von einander unabhängige Axen gedreht werden \NFolio{MB1}{567}kann, gehört unstreitig zu den merkwürdigsten in der Theorie der Drehungen. Ein Fall, in welchem man sich von diesem Satze sehr leicht ohne alle Rechnung überzeugen kann, ist der, wenn zu den sechs Axen die sechs Kanten \(DA\), \(DB\), \(DC\), \(BC'\), \(CA'\), \(AB'\) (\Go{or-fig-MB1_567.10}{Fig. 10}) eines Parallelepipedums genommen werden. \(A\), \(B\), \(C\) sind bei demselben die der Ecke \(D\) zunächst liegenden Ecken, und \(A'\), \(B'\), \(C'\), \(D'\) liegen den \(A\), \(B\), \(C\), \(D\) diagonal gegenüber.

Jede Verrückung kann nämlich in eine Drehung um einen beliebig zu nehmenden Punct \(D\) und in eine parallele Fortrückung aufgelöst werden. Hiervon lässt sich die Drehung um \(D\) in drei andere \(\alpha\), \(\beta\), \(\gamma\) um drei durch \(D\) gehende Axen \(DA\), \(DB\), \(DC\) zerlegen, und ebenso kann man die parallele Fortrückung in drei andere zerlegen, welche hier auf den Ebenen \(BC\), \(CA\), \(AB\) perpendicular seien. Für die auf \(BC\) perpendiculare Fortrückung aber können zwei Drehungen \(\beta'\), \(-\beta'\) um zwei parallele Axen \(CA'\), \(DB\) dieser Ebene gesetzt werden. Verwandelt man nun ebenso die auf \(CA\) und \(AB\) perpendicularen Fortrückungen in die Drehungen \(\gamma'\), \(-\gamma'\) um \(AB'\), \(DC\) und in die Drehungen \(\alpha'\), \(-\alpha'\) um \(BC'\), \(DA\), so wird die ganze Verrückung reducirt auf die sechs Drehungen:
\[\begin{array}{cccccc} \alpha-\alpha', & \beta-\beta', & \gamma-\gamma', & \alpha', & \beta', & \gamma' \end{array}\]
um die Axen
\[\begin{array}{cccccc} DA, & DB, & DC, & BC', & CA', & AB'. \end{array}\]

\Figs{\OneFig{MB1_567.10}{10}}
Zur Bestimmung der Werthe von \(\alpha\), \(\alpha'\), \(\beta\), \(\ldots\), wenn irgend eine Drehung \(\varrho\) um eine Axe \(PQ\) gegeben ist, die in Drehungen um die sechs Axen \(DA\), \(DB\), \(\ldots\) zerlegt werden soll, kann man wiederum die vorhin erläuterte Methode mit Vortheil anwenden. Man schreibe für:
\[\begin{array}{ccccccc} DA, & DB, & DC, & BC', & CB'\Sic{161}, & AB', & PQ \end{array}\]
der Kürze wegen
\[\begin{array}{ccccccc} a, & b, & c, & a', & b', & c', & r \end{array}\]
und verstehe ebenso unter \(ab'\), \(ar\), \(\ldots\) die Pyramiden \(DACA'\), \(DAPQ\), \(\ldots\) Alsdann ist, wie in \Go{or-10-s16}{§. 16}, wenn man die Momente sämmtlicher Drehungen auf die unbestimmte Axe \(x\) bezieht:
\[\begin{gathered} \frac{\alpha-\alpha'}{a}ax+\frac{\beta-\beta'}{b}bx+\frac{\gamma-\gamma'}{c}cx \\ +\frac{\alpha'}{a'}a'x+\frac{\beta'}{b'}b'x+\frac{\gamma'}{c'}c'x=\frac{\varrho}{r}rx. \end{gathered}\] \NFolio{MB1}{568}Diese Gleichung reducirt sich, wenn man \(x\) mit \(a\) und dann mit \(a'\) zusammenfallen lässt, auf:
\[\frac{\beta'}{b'}b'a=\frac{\varrho}{r}ra\text{ und }\frac{\gamma-\gamma'}{c}ca'+\frac{\beta'}{b'}b'a'+\frac{\gamma'}{c'}c'a'=\frac{\varrho}{r}ra'.\]
Man gewahrt aber leicht, dass die Pyramiden \(b'a\), \(ca'\), \(b'a'\) und \(c'a'\) sowohl dem Zeichen als dem absoluten Werthe nach einander gleich sind, indem jede von ihnen dem sechsten Theile des Parallelepipedums \(DD'\) gleich ist. Setzt man daher
\[\frac{\varrho}{r}.\frac{1}{b'a}=R,\]
und bemerkt dass \(c'=c\), so ziehen sich die zwei erhaltenen Gleichungen zusammen in:
\[\frac{\beta'}{b'}=R.ra\text{ und }\frac{\gamma}{c}+\frac{\beta'}{b'}=R.ra',\]
und ebenso folgt:
\[\begin{aligned} \frac{\gamma'}{c'}&=R.rb, & \frac{\alpha}{a}+\frac{\gamma'}{c'}&=R.rb', \\ \frac{\alpha'}{a'}&=R.rc, & \frac{\beta}{b}+\frac{\alpha'}{a'}&=R.rc', \end{aligned}\]
wenn man \(x\) der Reihe nach mit \(b\), \(b'\), \(c\), \(c'\) identisch werden lässt.

Mittelst dieser Gleichungen aber werden die sechs Drehungen \(\alpha\), \(\ldots\), \(\gamma'\) durch die Drehung \(\varrho\) und durch die Lage der Axe der letzteren gegen die Axen der ersteren bestimmt, wie verlangt wurde.

Lässt man in der Hauptgleichung \(x\) noch mit \(r\) zusammenfallen, und substituirt dann für \(ar\), \(br\), \(\ldots\), \(c'r\) ihre durch die sechs letzten Gleichungen bestimmten Werthe, so ergiebt sich nach leichter Reduction:
\[\frac{\alpha}{a}.\frac{\beta'}{b'}+\frac{\beta}{b}.\frac{\gamma'}{c'}+\frac{\gamma}{c}.\frac{\alpha'}{a'}=0,\]
und dies ist die Bedingung, unter welcher sich im vorliegenden Falle die sechs Drehungen \(\alpha\), \(\ldots\), \(\gamma'\) auf eine einzige reduciren lassen.

\SecKey{10-s19}§. 19. In dem Bisherigen wurden die Axen, um welche ein Körper nach und nach gedreht wird, als unbeweglich betrachtet. Indessen ist dieses nicht durchaus nothwendig. Denn unter der hier immer geltenden Voraussetzung, dass jeder Drehungswinkel unendlich klein sei, sind zwei gleiche Drehungen \(\alpha\) um zwei ihrer Lage nach unendlich wenig verschiedene Axen \(a\) und \(a'\) (d. h. um zwei Axen, deren kürzester Abstand von einander und deren gegenseitige Neigung unendlich klein sind) als gleichwirkend anzusehen, indem, wenn ein Punct \(A\) durch die Drehung \(\alpha\) um \(a\) von \(A\) nach \NFolio{MB1}{569}\(B\), und durch die Drehung \(\alpha\) um \(a'\) von \(A\) nach \(B'\) gebracht wird, \(BB'\) eine unendlich kleine Linie der zweiten Ordnung ist, während \(AB\) und \(AB'\) von der ersten Ordnung sind. Die Gesammtwirkung von mehreren Drehungen wird folglich noch dieselbe sein, wenn wir die Drehungsaxen mit dem beweglichen Körper selbst fest verbunden annehmen; als wodurch es geschieht, dass bei jeder Drehung die Axen aller jedesmal übrigen Drehungen um ein unendlich Weniges mit verstellt werden.

\SecKey{10-s20}§. 20. Der Umstand, dass eine unendlich kleine Veränderung der Lage der Axen auf die Lage des um sie gedrehten Körpers keinen Einfluss hat, kann uns veranlassen, unsere Betrachtung noch weiter auszudehnen und mit einem Systeme von sechs Axen z. B., welche der Reihe nach \(a\), \(b\), \(c\), \(d\), \(e\), \(f\) heissen, sieben Körper \(A\), \(B\), \(\ldots\), \(F\), \(G\) dergestalt fest verbunden anzunehmen, dass \(A\) und \(B\) um die gemeinschaftliche Axe \(a\), \(B\) und \(C\) um die gemeinschaftliche Axe \(b\), und \(C\) und \(D\) um \(c\), u. s. w. gedreht werden können. Bleibe nun \(A\), folglich auch \(a\) in Ruhe, und werde \(B\) mit den übrigen \(C\), \(D\), \(\ldots\), \(G\) als ein festes Ganzes um \(a\) um den Winkel \(\alpha\) gedreht. Man drehe hierauf, während \(A\) und \(B\), mithin auch \(a\) und \(b\) in Ruhe bleiben, den Körper \(C\) in ungeänderter Verbindung mit den übrigen Körpern \(D\), \(\ldots\), \(G\) um \(b\) um den Winkel \(\beta\), u. s. w., und endlich den Körper \(G\) allein um \(f\) um den Winkel \(\zeta\), während alle vorhergehenden Körper \(A\), \(\ldots\), \(F\) unbewegt bleiben. Nach allen diesen Drehungen wird der Körper \(G\) seine Lage eben so geändert haben, als wenn er nach und nach um die festen Axen \(a\), \(b\), \(\ldots\), \(f\) resp. um die Winkel \(\alpha\), \(\beta\), \(\ldots\), \(\zeta\) gedreht worden wäre. Da nun durch die eben beschriebenen sechs Drehungen das System der sechs Körper \(B\), \(C\), \(\ldots\), \(G\) in jede von der anfänglichen unendlich wenig verschiedene Lage, die es dem Zusammenhange der Körper durch die Axen gemäss anzunehmen vermag, gebracht werden kann, und da ein um sechs von einander unabhängige Axen drehbarer Körper jeder Verrückung fähig ist, so schliessen wir:

\emph{Wenn von mehreren Körpern, in einer gewissen Ordnung gewonnen\Sic{162}, je zwei nächstfolgende um eine gemeinschaftliche Axe drehbar sind, so hat, wenn der erste festgehalten wird, erst der siebente eine vollkommen freie Beweglichkeit, und dieses auch nur dann, wenn die sechs diese sieben Körper verbindenden Axen in eine von einander unabhängige Lage gebracht werden können.}

Als einfaches Beipiel\Sic{163} hierzu kann umstehende Figur dienen, wo von sieben Quadraten 1, 2, 3, 4, 5, 6, 7 je zwei nächstfolgende eine \NFolio{MB1}{570}Seite gemein haben. Denkt man sich diese Seite als Axe, um welche die zwei durch sie verbundenen Quadrate drehbar sind, so kann gegen das erste Quadrat erst das siebente in jede beliebige Lage --- allerdings nur innerhalb gewisser Grenzen --- gebracht werden. Die hierzu erforderliche Unabhängigkeit der Axen ergiebt sich daraus, dass man mit den sieben Quadraten in ihrer Verbindung einen Würfel überdecken kann, bei welchem die zwei nächstfolgenden Quadraten gemeinschaftlichen Seiten \(AD\), \(DB\), \(BA'\), \(A'D'\), \(D'B'\), \(B'A\) eine solche Lage gegen einander haben, dass zwischen Kräften, welche die sechs Seiten zu ihren Richtungen haben, kein Gleichgewicht möglich ist. --- Sehr leicht kann man sich von der vollkommenen gegenseitigen Beweglichkeit der beiden äussersten Quadrate auch durch Proben überzeugen, wenn man die Figur etwa in steifem Papier ausschneidet und dasselbe nach den Seiten bricht, in denen die Quadrate aneinander grenzen.

\Figs{\OneFig{MB1_570.11}{11}}
Schliesslich noch die Bemerkung, dass uns der eben erläuterte Satz zum Aufschluss über eine von der Natur bei den Gliedmaassen der Krebse (und wahrscheinlich auch anderer Insecten) getroffene Einrichtung dienen kann. Bei diesen Thieren bestehen nämlich die Beine, so wie auch die Gliedmaassen, an deren Enden die Scheeren sitzen, aus sechs Gliedern, die unter sich und mit dem Körper selbst durch sechs Axengelenke verbunden sind\Fn{Observationes de sceleto astaci fluviatilis et marini, dissertatio inauguralis auctore C. E. \Sp{Hasse}. Lipsiae 1823 p. 27.}. Hierdurch aber wird nach dem Vorigen der Zweck erreicht, dass, während der Körper ruht, das äusserste Glied jedes Beines vollkommen freie Beweglichkeit hat.

\selectlanguage{german}\frenchspacing
\UnitStart{11}{No. 11}{11. Entwickelung einiger trigonometrischer Formeln durch Hülfe der Lehre von den … (1842)}
\Source{\emph{Crelle’s Journal}~24 (1842). \emph{Gesammelte Werke}~I (1885), pp.~571--580}
\PaperTitle{\NFolio{MB1}{571}Entwickelung einiger trigonometrischer Formeln durch Hülfe der Lehre von den Doppelschnittsverhältnissen.}
\Center{[Crelle's Journal 1842 Band 24 p. 85--92.]}
\NFolio{MB1}{573}Bekannt ist die von \Sp{Euler} zuerst aufgestellte Formel
\[\begin{gathered} \frac{a^p}{(a-b)(a-c)\ldots(a-m)}+\frac{b^p}{(b-a)(b-c)\ldots(b-m)}+\ldots \\ +\frac{m^p}{(m-a)(m-b)\ldots(m-l)}=0, \end{gathered} \tag*{\(A\))}\]
wo \(p\) eine positive ganze Zahl bedeutet, die kleiner ist, als die um \(1\) verminderte Anzahl der Elemente \(a\), \(b\), \(\ldots\), \(l\), \(m\), und auch null sein kann.

Wenn ich nicht irre, hat man auch bereits gefunden, dass es eine, dieser algebraischen analoge, trigonometrische Formel giebt, die aus der ersteren erhalten wird, wenn darin statt der einfachen Differenzen \(a-b\), \(a-c\), \(b-c\), \(\ldots\) in den Nennern die Sinus derselben, und statt der Potenzen von \(a\), \(b\), \(c\), \(\ldots\) die Potenzen der Sinus oder Cosinus von \(a\), \(b\), \(c\), \(\ldots\) gesetzt werden. Indessen dürfte die folgende Art und Weise, wie die trigonometrische Formel aus der algebraischen hergeleitet werden kann, neu sein und vielleicht einige Aufmerksamkeit verdienen.

Werde die Zahl \(p\) um zwei Einheiten geringer als die Zahl der Elemente angenommen und ihr somit ihr grösstmöglicher Werth gegeben. Man ziehe nun fürs Erste den speciellen Fall in Betrachtung, wenn die Elementenzahl gleich \(5\) und mithin \(p=3\) ist. Die identische algebraische Formel ist alsdann:
\[\frac{a^3}{(a-b)(a-c)(a-d)(a-e)}+\frac{b^3}{(b-a)(b-c)(b-d)(b-e)}+\ldots=0,\]
oder, wenn man statt \(a\), \(b\), \(\ldots\) resp. \(a-x\), \(b-x\), \(\ldots\) setzt:
\[\frac{(a-x)^3}{(a-b)(a-c)(a-d)(a-e)}+\frac{(b-x)^3}{(b-a)(b-c)(b-d)(b-e)}+\ldots=0,\]
und wenn man das erste Glied in die übrigen dividirt:
\[1-(b)-(c)-(d)-(e)=0, \tag*{\(A'\))}\] \NFolio{MB1}{574}wo
\[\begin{aligned} (b)&=\frac{(b-x)^3(a-c)(a-d)(a-e)}{(a-x)^3(b-c)(b-d)(b-e)}, \\ (c)&=\frac{(c-x)^3(a-b)(a-d)(a-e)}{(a-x)^3(c-b)(c-d)(c-e)}, \end{aligned}\]
u. s. w.

Den Werth von \((b)\) kann man aber ausdrücken durch
\[(b)=\left(\frac{b-x}{a-x}:\frac{b-c}{a-c}\right)\left(\frac{b-x}{a-x}:\frac{b-d}{a-d}\right)\left(\frac{b-x}{a-x}:\frac{b-e}{a-e}\right),\]
welches als ein Product aus drei Doppelschnittsverhältnissen betrachtet werden kann. Denn nimmt man in einer Geraden \(l\) einen Punct \(Z\) willkürlich, und sechs andere \(X\), \(A\), \(B\), \(C\), \(D\), \(E\) so, dass mit Rücksicht auf die Zeichen von \(x\), \(a\), \(b\), \(\ldots\)
\[ZX=x,\quad ZA=a,\quad ZB=b,\quad \ldots,\quad ZE=e,\]
so wird
\[(b)=\left(\frac{XB}{XA}:\frac{CB}{CA}\right)\left(\frac{XB}{XA}:\frac{DB}{DA}\right)\left(\frac{XB}{XA}:\frac{EB}{EA}\right)\]
gleich dem Product aus den drei Doppelschnittsverhältnissen, nach welchen eine und dieselbe Linie \(BA\) in \(X\) und \(C\), in \(X\) und \(D\), in \(X\) und \(E\) getheilt wird (Baryc. Calc. \Go{or-1.2-s182}{§. 182}).

Ein Doppelschnittsverhältniss hat aber die merkwürdige und sehr leicht erweisliche Eigenschaft, dass sein Werth ungeändert bleibt, wenn statt der Linienabschnitte, die dasselbe bilden, die Sinus der Winkel gesetzt werden, welche die von einem beliebigen, ausserhalb der Geraden \(l\) gelegenen Puncte \(O\) nach den Endpuncten der Abschnitte gezogenen Geraden mit einander machen, und dass hiernach z. B.
\[\frac{XB}{XA}:\frac{CB}{CA}=\frac{\sin XOB}{\sin XOA}:\frac{\sin COB}{\sin COA}.\]
Setzt man daher die nach einer und derselben Seite gerechneten Winkel, welche die Linien \(OX\), \(OA\), \(OB\), \(\ldots\), \(OE\) mit \(OZ\) machen, resp. gleich \(\varphi\), \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), so ist
\[\frac{b-x}{a-x}:\frac{b-c}{a-c}=\frac{XB}{XA}:\frac{CB}{CA}=\frac{\sin(\beta-\varphi)}{\sin(\alpha-\varphi)}:\frac{\sin(\beta-\gamma)}{\sin(\alpha-\gamma)},\]
und eben so
\[\begin{aligned} \frac{b-x}{a-x}:\frac{b-d}{a-d}&=\frac{\sin(\beta-\varphi)}{\sin(\alpha-\varphi)}:\frac{\sin(\beta-\delta)}{\sin(\alpha-\delta)}, \\ \frac{b-x}{a-x}:\frac{b-e}{a-e}&=\frac{\sin(\beta-\varphi)}{\sin(\alpha-\varphi)}:\frac{\sin(\beta-\varepsilon)}{\sin(\alpha-\varepsilon)}. \end{aligned}\] \NFolio{MB1}{575}Hiermit wird
\[(b)=\frac{\sin(\beta-\varphi)^3\sin(\alpha-\gamma)\sin(\alpha-\delta)\sin(\alpha-\varepsilon)}{\sin(\alpha-\varphi)^3\sin(\beta-\gamma)\sin(\beta-\delta)\sin(\beta-\varepsilon)},\]
und ebenso findet sich
\[(c)=\frac{\sin(\gamma-\varphi)^3\sin(\alpha-\beta)\sin(\alpha-\delta)\sin(\alpha-\varepsilon)}{\sin(\alpha-\varphi)^3\sin(\gamma-\beta)\sin(\gamma-\delta)\sin(\gamma-\varepsilon)},\]
u. s. w. Man substituire nun diese Werthe von \((b)\), \((c)\), \(\ldots\) in der Gleichung \(A'\)), so kommt, nach Multiplication mit \(\frac{\sin(\alpha-\varphi)^3}{\sin(\alpha-\beta)\ldots\sin(\alpha-\varepsilon)}\):
\[\begin{gathered} \frac{\sin(\alpha-\varphi)^3}{\sin(\alpha-\beta)\sin(\alpha-\gamma)(\sin(\alpha-\delta)\sin(\alpha-\varepsilon)}\Sic{164} \\ +\frac{\sin(\beta-\varphi)^3}{\sin(\beta-\alpha)\sin(\beta-\gamma)\sin(\beta-\delta)\sin(\beta-\varepsilon)}+\ldots=0, \end{gathered}\]
eine Gleichung, welche identisch sein muss, da eben so, wie die Grössen \(x\), \(a\), \(b\), \(c\), \(d\), \(e\), auch die Winkel \(\varphi\), \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) von einander unabhängig sind.

Auf gleiche Weise zeigt sich, dass bei einer beliebigen Anzahl \(n\) von Winkel-Elementen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\mu\), \(\nu\), wenn der Kürze wegen
\[\begin{array}{c} \frac{1}{\sin(\alpha-\beta)\sin(\alpha-\gamma)\ldots\sin(\alpha-\nu)}=[\alpha], \\[7pt] \frac{1}{\sin(\beta-\alpha)\sin(\beta-\gamma)\ldots\sin(\beta-\nu)}=[\beta], \\[7pt] \hdotsfor{1} \\ \frac{1}{\sin(\nu-\alpha)\sin(\nu-\beta)\ldots\sin(\nu-\mu)}=[\nu] \end{array}\]
gesetzt wird, die Gleichung stattfindet:
\[[\alpha]\sin(\alpha-\varphi)^{n-2}+[\beta]\sin(\beta-\varphi)^{n-2}+\ldots+[\nu]\sin(\nu-\varphi)^{n-2}=0. \tag*{\(O\))}\]

Ist nun erstens \(n\), und damit auch \(n-2\), eine \Sp{gerade} Zahl, so lässt sich \(\sin(\alpha-\varphi)^{n-2}\) in eine Reihe von der Form entwickeln:
\[\begin{aligned} A&+B\cos 2(\alpha-\varphi)+C\cos 4(\alpha-\varphi)+\ldots+N\cos(n-2)(\alpha-\varphi) \\ &=A+B\cos 2\alpha\cos 2\varphi+\ldots+N\cos(n-2)\alpha\cos(n-2)\varphi \\ &\quad +B\sin 2\alpha\sin 2\varphi+\ldots+N\sin(n-2)\alpha\sin(n-2)\varphi, \end{aligned}\]
wo \(A\), \(B\), \(C\), \(\ldots\), \(N\) von \(n-2\) auf bekannte Weise abhängige Zahlen bedeuten. Verfährt man auf dieselbe Art mit \(\sin(\beta-\varphi)^{n-2}\), \(\ldots\), \(\sin(\nu-\varphi)^{n-2}\) und substituirt alle diese Entwickelungen in \(O\)), so kommt eine Gleichung von der Form
\[\begin{aligned} 0=A_1&+B_1\cos 2\varphi+C_1\cos 4\varphi+\ldots+N_1\cos(n-2)\varphi \\ &+B_2\sin 2\varphi+C_2\sin 4\varphi+\ldots+N_2\sin(n-2)\varphi, \end{aligned}\]
welche für alle Werthe von \(\varphi\) bestehen muss. Dieses ist aber nicht anders möglich, als wenn alle die Coefficienten \(A_1\), \(B_1\), \(B_2\), \(C_1\), \(C_2\), \(\ldots\), \NFolio{MB1}{576}\(N_1\), \(N_2\) einzeln null sind. Somit ergeben sich bei einer geraden Anzahl von Elementen die speciellen Formeln
\[\begin{array}{c}{} [\alpha]+[\beta]+[\gamma]+\ldots+[\nu]=0 \\ {[\alpha]}\begin{matrix}\cos\\ \sin\end{matrix}2\alpha+[\beta]\begin{matrix}\cos\\ \sin\end{matrix}2\beta+\ldots+[\nu]\begin{matrix}\cos\\ \sin\end{matrix}2\nu=0 \\ {[\alpha]}\begin{matrix}\cos\\ \sin\end{matrix}4\alpha+[\beta]\begin{matrix}\cos\\ \sin\end{matrix}4\beta+\ldots+[\nu]\begin{matrix}\cos\\ \sin\end{matrix}4\nu=0 \\ \hdotsfor{1} \\ {[\alpha]}\begin{matrix}\cos\\ \sin\end{matrix}(n-2)\alpha+[\beta]\begin{matrix}\cos\\ \sin\end{matrix}(n-2)\beta+\ldots+[\nu]\begin{matrix}\cos\\ \sin\end{matrix}(n-2)\nu=0. \end{array}\]

Ist dagegen \(n\) \Sp{ungerade}, so wird
\[\begin{gathered} \sin(\alpha-\varphi)^{n-2}=A'\sin(\alpha-\varphi)+B'\sin 3(\alpha-\varphi) \\ +C'\sin 5(\alpha-\varphi)+\ldots+N'\sin(n-2)(\alpha-\varphi), \end{gathered}\]
woraus, durch den vorigen ganz analoge Schlüsse, die Formeln
\[\begin{array}{c}{} [\alpha]\begin{matrix}\sin\\ \cos\end{matrix}\alpha+[\beta]\begin{matrix}\sin\\ \cos\end{matrix}\beta+\ldots+[\nu]\begin{matrix}\sin\\ \cos\end{matrix}\nu=0 \\ {[\alpha]}\begin{matrix}\sin\\ \cos\end{matrix}3\alpha+[\beta]\begin{matrix}\sin\\ \cos\end{matrix}3\beta+\ldots+[\nu]\begin{matrix}\sin\\ \cos\end{matrix}3\nu=0 \\ \hdotsfor{1} \\ {[\alpha]}\begin{matrix}\sin\\ \cos\end{matrix}(n-2)\alpha+\ldots+[\nu]\begin{matrix}\sin\\ \cos\end{matrix}(n-2)\nu=0 \end{array}\]
hervorgehen. Ueberhaupt also hat man:
\[[\alpha]\begin{matrix}\sin\\ \cos\end{matrix}p\alpha+[\beta]\begin{matrix}\sin\\ \cos\end{matrix}p\beta+\ldots+[\nu]\begin{matrix}\sin\\ \cos\end{matrix}p\nu=0, \tag*{I)}\]
wo \(p\) absolut kleiner als \(n\), und \(n-p\) eine gerade Zahl ist.

Endlich sieht man leicht, wie hieraus, bei derselben Bestimmung von \(p\), die Formel
\[[\alpha]\left(\begin{matrix}\sin\\ \cos\end{matrix}\alpha\right)^p+[\beta]\left(\begin{matrix}\sin\\ \cos\end{matrix}\beta\right)^p+\ldots+[\nu]\left(\begin{matrix}\sin\\ \cos\end{matrix}\nu\right)^p=0 \tag*{II)}\]
gefolgert werden kann.

\Sp{Zusatz}. Noch allgemeiner lässt sich die letztere Formel also darstellen:
\[\begin{aligned} &[\alpha]\begin{matrix}\sin\\ \cos\end{matrix}(\alpha-\varphi)\begin{matrix}\sin\\ \cos\end{matrix}(\alpha-\chi)\begin{matrix}\sin\\ \cos\end{matrix}(\alpha-\psi)\ldots \\ &+[\beta]\begin{matrix}\sin\\ \cos\end{matrix}(\beta-\varphi)\begin{matrix}\sin\\ \cos\end{matrix}(\beta-\chi)\begin{matrix}\sin\\ \cos\end{matrix}(\beta-\psi)\ldots \\ &+\ldots \\ &+[\nu]\begin{matrix}\sin\\ \cos\end{matrix}(\nu-\varphi)\begin{matrix}\sin\\ \cos\end{matrix}(\nu-\chi)\begin{matrix}\sin\\ \cos\end{matrix}(\nu-\psi)\ldots=0, \end{aligned} \tag*{III)}\] \NFolio{MB1}{577}wo die Anzahl der Elemente \(\varphi\), \(\chi\), \(\psi\), \(\ldots\) gleich dem vorigen \(p\), also um eine gerade Zahl kleiner ist, als die Anzahl der Elemente \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\nu\).

Die Richtigkeit hiervon erhellet sogleich, wenn man die in \([\alpha]\), \([\beta]\), \(\ldots\), \([\nu]\) multiplicirten Producte aus Sinussen oder Cosinussen in Summen von Sinussen und Cosinussen der Vielfachen von \(\alpha\), \(\beta\), \(\ldots\), \(\nu\) verwandelt. Denn in der somit umgeformten Gleichung wird zufolge I) jede der Summen von Gliedern, welche Gleichvielfache von \(\alpha\), \(\beta\), \(\ldots\), \(\nu\) enthalten, für sich null sein.

Von der Formel III) lässt sich noch eine besondere Anwendung auf die Kugel machen. Seien \(A\), \(B\), \(C\), \(\ldots\) \(n\) Puncte in einem grössten Kreise derselben, und \(P\), \(Q\), \(\ldots\) \(p\) Puncte, welche irgend ausserhalb des Kreises auf der Kugel liegen. Man fälle von letzteren auf den Kreis die sphärischen Perpendikel \(PP'\), \(QQ'\), \(\ldots\), und setze die sphärischen Abstände der Puncte \(A\), \(B\), \(C\), \(\ldots\) und \(P'\), \(Q'\), \(\ldots\) von einem im Kreise beliebig gewählten Anfangspuncte resp. gleich \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) und \(\varphi\), \(\chi\), \(\ldots\), so ist zufolge jener Formel:
\[\frac{\cos AP'.\cos AQ'\ldots}{\sin AB.\sin AC.\sin AD\ldots}+\frac{\cos BP'.\cos BQ'\ldots}{\sin BA.\sin BC.\sin BD\ldots}+\ldots=0.\]

Multiplicirt man diese Gleichung mit
\[\cos PP'.\cos QQ'\ldots\]
und bemerkt, dass
\[\begin{gathered} \cos AP'.\cos PP'=\cos AP,\quad \cos AQ'.\cos QQ'=\cos AQ,\quad \ldots, \\ \cos BP'.\cos PP'=\cos BP, \end{gathered}\]
u. s. w., so kommt:
\[\frac{\cos AP.\cos AQ\ldots}{\sin AB.\sin AC.\sin AD\ldots}+\frac{\cos BP.\cos BQ\ldots}{\sin BA.\sin BC.\sin BD\ldots}+\ldots=0.\]

Insbesondere ist daher für \(n=3\) und \(p=1\):
\[\frac{\cos AP}{\sin AB.\sin AC}+\frac{\cos BP}{\sin BA.\sin BC}+\frac{\cos CP}{\sin CA.\sin CB}=0,\]
oder
\[\sin BC.\cos AP+\sin CA.\cos BP+\sin AB.\cos CP=0\FnM{or4}.\]\FnT{or4}{Nimmt man die Puncte \(A\), \(B\), \(C\), \(P\) einander sehr nahe liegend an und berücksichtigt bloss die dritten Potenzen ihrer gegenseitigen Entfernungen, so wird \[\sin BC.\cos AP=(BC-\frac{1}{6}BC^3)(1-\frac{1}{2}AP^2)=BC-\frac{1}{2}BC.AP^2-\frac{1}{6}BC^3,\] u. s. w. Hiermit reducirt sich die obige Formel auf \[BC.AP^2+CA.BP^2+AB.CP^2=-\frac{1}{3}(BC^3+CA^3+AB^3)=B\Sic{165}C.CA.AB,\] wegen \(BC+CA+AB=0\): eine bekannte Relation bei einem System von drei Puncten \(A\), \(B\), \(C\) in einer Geraden und einem vierten \(P\) ausserhalb derselben.}\NFolio{MB1}{578}Für \(n=4\) und \(p=2\) ist
\[\begin{gathered} \frac{\cos AP.\cos AQ}{\sin AB.\sin AC.\sin AD}+\frac{\cos BP.\cos BQ}{\sin BA.\sin BC.\sin BD} \\ +\frac{\cos CP.\cos CQ}{\sin CA.\sin CB.\sin CD}+\frac{\cos DP.\cos DQ}{\sin DA.\sin DB.\sin DC}=0. \end{gathered}\]
Für \(n=5\) kann man \(p=1\) oder \(=3\) setzen, u. s. w.

\ShortRule
Bei der jetzt mitgetheilten Ableitung der trigonometrischen Formeln I) und II) aus der algebraischen \(A\)) wurde eine geometrische Betrachtung mit zu Hülfe genommen. Fände man dieses unstatthaft, da der Gegenstand der Untersuchung ein rein analytischer ist, so könnte man, ohne das Wesentliche des Beweises zu ändern, folgendergestalt zu Werke gehen. Man drücke das Verhältniss
\[\frac{a-c}{b-c}:\frac{a-d}{b-d},\]
analog mit der in meinem Baryc. Calcul (\Go{or-1.2-s183}{§. 183}) gebrauchten Bezeichnung durch \((a,\penalty300 b,\penalty300 c,\penalty300 d)\) aus. Alsdann sind, wie dort (\Go{or-1.2-s184}{§. 184}), die drei aus \((a,\penalty300 b,\penalty300 c,\penalty300 d)\) durch gegenseitige Vertauschung zweier neben einander stehenden Buchstaben entspringenden Functionen:
\[\EqKey{or-eq-2360-1}(b,a,c,d)=\frac{1}{(a,b,c,d)}, \tag*{1)}\]
\[\EqKey{or-eq-2360-2}(a,b,d,c)=\frac{1}{(a,b,c,d)}, \tag*{2)}\]
\[\EqKey{or-eq-2360-3}(a,c,b,d)=1-(a,b,c,d); \tag*{3)}\]
und hierdurch sind wir im Stande, nach und nach auch alle übrigen durch Permutation der vier Elemente \(a\), \(b\), \(c\), \(d\) sich bildenden Functionen durch \((a,\penalty300 b,\penalty300 c,\penalty300 d)\) auszudrücken.

Es ist ferner (\Go{or-1.2-s185}{§. 185})
\[\EqKey{or-eq-2361-4}(a,b,c,d)(a,b,e,c)=(a,b,e,d), \tag*{4)}\]
wodurch sich aus zwei Functionen, welche drei Elemente \(a\), \(b\), \(c\) gemein haben, das eine derselben \(c\) eliminiren, d. h. die aus den vier übrigen Elementen gebildete Function finden lässt, und dieses mit Hülfe der Formeln \Go{or-eq-2360-1}{1)}, \Go{or-eq-2360-2}{2)} und \Go{or-eq-2360-3}{3)}; auch in dem Falle, wenn die Aufeinanderfolge der Elemente in den zwei gegebenen Functionen irgend anders, als in \Go{or-eq-2361-4}{4)}, ist.

Es folgt hieraus weiter, dass man, wenn drei Functionen gegeben sind, welche dieselben drei Elemente \(a\), \(b\), \(c\) gemein haben, z. B.
\[(a,b,c,d)=D,\quad (a,b,c,e)=E,\quad (a,b,c,f)=F,\] \NFolio{MB1}{579}aus ihnen zwei dieser Elemente, etwa \(b\) und \(c\), eliminiren, und damit \((a,\penalty300 d,\penalty300 e,\penalty300 f)\) durch \(D\), \(E\), \(F\) darstellen kann. Ist noch die vierte Function
\[(a,b,c,g)=G\]
gegeben, so wird man noch \(a\) eliminiren und damit \((d,\penalty300 e,\penalty300 f,\penalty300 g)\) durch \(D\), \(E\), \(F\), \(G\) ausdrücken können. In der That findet sich (\Go{or-1.2-s186}{§. 186})
\[(d,e,f,g)=(D,E,F,G).\]

Sind folglich bei \(n\) Grössen \(a\), \(b\), \(c\), \(d\), \(e\), \(f\), \(\ldots\) die \(n-3\) Functionen \(D\), \(E\), \(F\), \(\ldots\) gegeben, deren jede die drei ersten \(a\), \(b\), \(c\) und je eine der \(n-3\) übrigen Grössen \(d\), \(e\), \(f\), \(\ldots\) zu Elementen hat, so wird man aus diesen offenbar von einander unabhängigen Functionen alle übrigen, welche sich aus vier der \(n\) Grössen bilden lassen, bestimmen können (\Go{or-1.2-s187}{§. 187}); und dieses bloss durch wiederholte Anwendung des durch die vier Formeln \Go{or-eq-2360-1}{1)}, \(\ldots\), \Go{or-eq-2361-4}{4)} ausgedrückten Algorithmus.

Hat man folglich irgend eine identische Gleichung zwischen irgend welchen der aus \(a\), \(b\), \(c\), \(d\), \(e\), \(f\), \(\ldots\) gebildeten Functionen, und setzt man darin statt der letzteren ihre durch \(D\), \(E\), \(F\), \(\ldots\) ausgedrückten Werthe, so muss die somit zwischen \(D\), \(E\), \(F\), \(\ldots\) hervorgehende Gleichung ebenfalls eine identische sein, indem sonst durch sie eine Abhängigkeit zwischen den von einander unabhängigen \(D\), \(E\), \(F\), \(\ldots\) ausgedrückt werden würde. Ohne daher etwas Näheres von der Art zu wissen, wie die durch \((a,\penalty300 b,\penalty300 c,\penalty300 d)\) dargestellte Function aus \(a\), \(b\), \(c\), \(d\) zusammengesetzt sei, reicht der gedachte Algorithmus allein hin, um jede Gleichung zwischen solchen Functionen, wenn sie identisch ist, als solche zu beweisen.

Wenn folglich bei einer, auf irgend andere Weise aus vier Elementen zusammengesetzten Function die Relationen \Go{or-eq-2360-1}{1)}, \(\ldots\), \Go{or-eq-2361-4}{4)}, welche jenen Algorithmus begründen, gleichfalls stattfinden, so muss jede Gleichung zwischen Functionen der ersteren Art, wenn sie eine identische ist, identisch bleiben, wenn statt der ersteren die der anderen Art substituirt werden.

Solch eine andere Function von vier Elementen \(a\), \(b\), \(c\), \(d\) ist aber
\[\frac{\sin(a-c)}{\sin(b-c)}:\frac{\sin(a-d)}{\sin(b-d)}.\]
Denn bezeichnet man dieselbe durch \([a,\penalty300 b,\penalty300 c,\penalty300 d]\), so ist ersichtlich
\[[b,a,c,d]=[a,b,d,c]=\frac{1}{[a,b,c,d]}.\]
Sodann ist
\[[a,c,b,d]=1-[a,b,c,d],\] \NFolio{MB1}{580}weil
\[\begin{gathered} \sin(a-b)\sin(c-d)+\sin(a-c)\sin(d-b) \\ +\sin(a-d)\sin(b-c)=0. \end{gathered}\]
Auch hat man
\[[a,b,c,d][a,b,e,c]=[a,b,e,d].\]
Jede identische Gleichung zwischen Functionen der ersten Art, \((a,\penalty300 b,\penalty300 c,\penalty300 d)\), etc. wird mithin identisch bleiben, wenn man statt derselben die Functionen \([a,\penalty300 b,\penalty300 c,\penalty300 d]\), etc. substituirt. Nun war in der identischen Gleichung
\[1=(b)+(c)+(d)+(e) \tag*{\(A'\))}\]
jedes der vier Glieder \((b)\), \(\ldots\), \((e)\) ein Product aus Functionen der ersten Art, nämlich
\[\begin{aligned} (b)&=(b,a,x,c)(b,a,x,d)(b,a,x,e), \\ (c)&=(c,a,x,b)(c,a,x,d)(c,a,x,e), \end{aligned}\]
u. s. w. Mithin muss auch die Gleichung
\[1=[b]+[c]+[d]+[e],\]
worin
\[[b]=[b,a,x,c][b,a,x,d][b,a,x,e],\]
u. s. w. ist, eine identische sein. Das Uebrige folgt hieraus auf die bereits gezeigte Weise.

\selectlanguage{german}\frenchspacing
\UnitStart{12}{No. 12}{12. Die vom Herrn Dr. Luchterhand am Schlusse des 23ten Bandes mitgetheilte Bedingung, unter welcher … (1843)}
\Source{\emph{Crelle’s Journal}~26 (1843). \emph{Gesammelte Werke}~I (1885), pp.~581--588}
\PaperTitle{\NFolio{MB1}{581}Die vom Herrn Dr. Luchterhand am Schlusse des 23ten Bandes mitgetheilte Bedingung, unter welcher fünf Puncte in einer Kugelfläche liegen, aus einem barycentrischen Princip abgeleitet.}
\Center{[Crelle's Journal 1843 Band 26 p. 26--31.]}
\NFolio{MB1}{583}Herr Dr. \Sp{Luchterhand} entwickelt in Crelle's Journal Bd. 23 p. 375 die Relation, welche zwischen den rechtwinkligen Coordinaten von fünf in einer Kugelfläche liegenden Puncten stattfindet, und gelangt durch geometrische Deutung dieser Relation zu dem merkwürdigen Satze, dass, \emph{wenn man von den fünf Pyramiden, welche durch je vier der fünf Puncte bestimmt werden, den Inhalt einer jeden mit dem Quadrate der Entfernung des jedesmal übrig bleibenden fünften Punctes von einem beliebigen sechsten multiplicirt, die Summe von dreien dieser Producte gleich der Summe der beiden anderen ist.} In einer Anmerkung wird der entsprechende Satz für die Ebene hinzugefügt.

Am einfachsten dürften diese Sätze durch Hülfe nachstehender barycentrischer Betrachtungen zu beweisen sein, bei denen sie als specielle Fälle von allgemeineren Sätzen, und letztere hinwiederum als besondere Anwendungen eines barycentrischen Princips erscheinen, das noch für manche andere geometrische Untersuchungen von Nutzen sein kann.

1. In Bezug auf ein rechtwinkliges Coordinatensystem sei \((X,Y,Z)\) der Schwerpunct der in den Puncten \((x,y,z)\), \((x',y',z')\), etc. befindlichen Gewichte \(m\), \(m'\), etc., unter denen hier, wo bloss Raumgrössen in Betracht kommen, beliebige Zahlen, die zum Theil auch negativ sein können, zu verstehen sind. Es ist dann bekanntlich
\[X=\frac{mx+m'x'+\ldots}{m+m'+\ldots}\text{ oder }m(X-x)+m'(X-x')+\ldots=0,\]
folglich
\[\begin{gathered} mx^2+m'x'^2+\ldots=m[X+(x-X)]^2+m'[X+(x'-X)]^2+\ldots \\ =(m+m'+\ldots)X^2+m(x-X)^2+m'(x'-X)^2+\ldots, \end{gathered} \tag*{\(a\))}\]
und eben so
\[\begin{gathered} my^2+m'y'^2+\ldots=(m+m'+\ldots)Y^2+m(y-Y)^2 \\ +m'(y'-Y)^2+\ldots, \end{gathered} \tag*{\(b\))}\]
\[\begin{gathered} mz^2+m'z'^2+\ldots=(m+m'+\ldots)Z^2+m(z-Z)^2 \\ +m'(z'-Z)^2+\ldots. \end{gathered} \tag*{\(c\))}\] \NFolio{MB1}{584}Die Addition von \emph{a}), \emph{b}) und \emph{c}) giebt, wenn noch der Anfangspunct des Coordinatensystems mit \(O\), die Puncte \((x,y,z)\), \((x',y',z')\) etc. mit \(A\), \(A'\), \(\ldots\) und ihr Schwerpunct \((X,Y,Z)\) mit \(S\) bezeichnet werden:
\[\begin{gathered} m.OA^2+m'.OA'^2+\ldots=(m+m'+\ldots)OS^2+m.SA^2 \\ +m'.SA'^2+\ldots. \end{gathered} \tag*{\(d\))}\]

Ist demnach von den Puncten \(A\), \(A'\), \(\ldots\), denen resp. die Gewichte \(m\), \(m'\), \(\ldots\) zukommen, \(S\) der Schwerpunct, so ist, wo auch der Punct \(O\) angenommen werden mag, das Aggregat
\[m.OA^2+m'.OA'^2+\ldots-(m+m'+\ldots)OS^2\]
stets von derselben Grösse. Sein aus \emph{d}) fliessender Werth
\[m.SA^2+m'.SA'^2+\ldots\]
ergiebt sich, wenn man \(O\) mit \(S\) zusammenfallen lässt.

2. Um diese Relationen etwas einfacher darzustellen, werde zu dem System der mit den Gewichten \(m\), \(m'\), \(\ldots\) belasteten Puncte \(A\), \(A'\), \(\ldots\) der Schwerpunct \(S\) selbst mit einem Gewichte hinzugefügt, welches der negativ genommenen Summe der Gewichte von \(A\), \(A'\), \(\ldots\) gleich sei. Man erhält somit ein System, bei welchem die Summe der Gewichte null ist, und welches gar keinen Schwerpunct hat, allein eben deshalb die Eigenschaft besitzt, dass jeder seiner Puncte der Schwerpunct der jedesmal übrigen ist; z. B. \(A\) der Schwerpunct von \(A'\), \(\ldots\) und \(S\) mit den resp. Gewichten \(m'\), \(\ldots\) und \(-(m+m'+\ldots)\). Baryc. Calcul \Go{or-1.1-s10}{§. 10}.

Dass das System der Puncte \(A\), \(B\), \(C\), \(\ldots\), deren Gewichte \(a\), \(b\), \(c\), \(\ldots\) seien, keinen Schwerpunct hat, werde ausgedrückt durch
\[aA+bB+cC+\ldots=0,\]
wobei immer auch
\[a+b+c+\ldots=0\]
sein muss (ebendaselbst \Go{or-1.1-s15}{§. 15}, 4). Die geometrische Bedeutung hiervon ist, dass wenn durch \(A\), \(B\), \(C\), \(\ldots\) nach einer beliebigen Richtung gelegte Parallelen von irgend einer mit dieser Richtung nicht parallelen Ebene in \(A'\), \(B'\), \(C'\), \(\ldots\) geschnitten werden,
\[a.AA'+b.BB'+c.CC'+\ldots=0\]
ist (\Go{or-1.1-s13}{§. 13}) oder, was auf dasselbe hinauskommt, dass, wo auch der Punct \(Z\) angenommen werden mag, das Vieleck, dessen Seiten parallel mit \(ZA\), \(ZB\), \(ZC\), \(\ldots\) und resp. gleich \(a.ZA\), \(b.ZB\), \(c.ZC\), \(\ldots\) sind, ein in sich zurücklaufendes oder geschlossenes ist.

In Verbindung hiervon mit den\Sic{166} in 1. vom Schwerpuncte bewiesenen Satze schliessen wir nun:

\emph{Ist}
\[aA+bB+cC+\ldots=0,\] \NFolio{MB1}{585}\emph{so ist für jeden Ort des Punctes \(O\) die Summe}
\[a.OA^2+b.OB^2+c.OC^2+\ldots\]
\emph{von derselben Grösse;} oder, was dasselbe aussagt: \emph{es ist für eine beliebige Annahme der Puncte \(O\) und \(P\)}
\[a(OA^2-PA^2)+b(OB^2-PB^2)+c(OC^2-PC^2)+\ldots=0.\]

3. \Sp{Anwendungen}. Mit gehöriger Rücksicht auf die Vorzeichen bei Bezeichnung einer geraden Linie, eines Dreiecks oder einer dreiseitigen Pyramide durch Nebeneinanderstellung der zwei, drei oder vier an die End- oder Eckpuncte gesetzten Buchstaben (Bar. Calc. \Go{or-1.1-s1}{§§. 1}, \Go{or-1.1-s18}{18} und \Go{or-1.1-s19}{19}) ist, wenn drei Puncte \(A\), \(B\), \(C\) in einer Geraden liegen:
\[aA+bB+cC=0,\]
wobei sich
\[a:b:c=BC:CA:AB\]
verhalten (\Go{or-1.1-s22}{§. 22}, \emph{c}), oder kurz: es ist
\[BC.A+CA.B+AB.C=0.\]
Ebenso hat man bei vier in einer Ebene enthaltenen Puncten \(A\), \(B\), \(C\), \(D\) (\Go{or-1.1-s24}{§. 24}, \emph{c})
\[BCD.A-CDA.B+DAB.C-ABC.D=0;\]
und bei fünf Puncten \(A\), \(\ldots\), \(E\) im Raume (\Go{or-1.1-s26}{§. 26}, \emph{c})
\[\begin{gathered} BCDE.A+CDEA.B+DEAB.C+EABC.D \\ +ABCD.E=0. \end{gathered}\]
Wo daher auch die Puncte \(O\) und \(P\) angenommen werden mögen, so ist, wenn \(A\), \(B\) und \(C\) in einer Geraden liegen:
\[BC(OA^2-PA^2)+CA(OB^2-PB^2)+AB(OC^2-PC^2)=0, \tag*{[1]}\]
wenn \(A\), \(B\), \(C\) und \(D\) in einer Ebene liegen:
\[\begin{gathered} BCD(OA^2-PA^2)-CDA(OB^2-PB^2) \\ +DAB(OC^2-PC^2)-ABC(OD^2-PD^2)=0, \end{gathered} \tag*{[2]}\]
und wenn \(A\), \(\ldots\), \(E\) fünf Puncte im Raume überhaupt sind:
\[\begin{gathered} BCDE(OA^2-PA^2)+CDEA(OB^2-PB^2) \\ +DEAB(OC^2-PC^2)+EABC(OD^2-PD^2) \\ +ABCD(OE^2-PE^2)=0. \end{gathered} \tag*{[3]}\]

4. \Sp{Weitere Folgerungen}. \emph{a}) Man lasse in [1] den Punct \(P\) mit \(A\) zusammenfallen, so kommt
\[\begin{gathered} BC.OA^2+CA.OB^2+AB.OC^2=CA.AB^2+AB.CA^2 \\ =CA.AB(CA+AB)=CA.AB.CB, \end{gathered}\]
wofür man auch schreiben kann:
\[AB.OC^2+BC.OA^2=AC.OB^2+AB.BC.AC.\] \NFolio{MB1}{586}Diese Formel, in welcher, wenn \(B\) zwischen \(A\) und \(C\) liegend angenommen wird, alle Glieder positiv sind, drückt die bekannte Relation bei einem Dreieck \(ACO\) aus, in welchem man noch die Spitze \(O\) mit einem Puncte \(B\) der Basis \(AC\) verbunden hat.

\emph{b}) Nimmt man in [2] an, dass die vier Puncte \(A\), \(\ldots\), \(D\) in einem Kreise liegen, und lässt \(P\) den Mittelpunct dieses Kreises sein, so wird
\[PA^{2}=PB^{2}=PC^{2}=PD^{2},\]
und da immer
\[BCD-CDA+DAB-ABC=0\]
ist (Bar. Calc. \Go{or-1.1-s18}{§. 18}, \emph{c}), so reducirt sich [2] auf
\[BCD.OA^{2}-CDA.OB^{2}+DAB.OC^{2}-ABC.OD^{2}=0,\]
worin, wenn \(A\), \(B\), \(C\), \(D\) die Ordnung ist, in welcher die vier Puncte im Kreise auf einander folgen, sämmtliche vier Dreiecke \(BCD\), \(CDA\), etc. einerlei Zeichen haben. Dabei kann, wie man noch bemerke, der Punct \(O\) auch ausserhalb der Ebene des Kreises liegen. Es ist die \Sp{Luchterhand}'sche Relation für den Kreis.

\emph{c}) Sind \(A\), \(B\), \(C\), \(D\), \(E\) fünf Puncte in der Oberfläche einer Kugel, deren Mittelpunct \(P\) ist, so ist
\[PA^{2}=PB^{2}=\text{ etc.}\]
Deshalb, und da immer
\[BCDE+CDEA+\ldots+ABCD=0\]
ist (\Go{or-1.1-s20}{§. 20}, \emph{d}), zieht sich unter der gemachten Annahme die Formel [3] zusammen in:
\[\begin{gathered}BCDE.OA^{2}+CDEA.OB^{2}+DEAB.OC^{2}+EABC.OD^{2}\\+ABCD.OE^{2}=0.\end{gathered}\]
Nimmt man dabei an, was immer möglich ist, dass die Puncte \(A\) und \(E\) auf entgegengesetzten Seiten der Ebene \(BCD\) liegen, so haben, wie leicht aus \Go{or-1.1-s19}{§. 19} und mit Hülfe einer Zeichnung erhellet, von den fünf Pyramiden \(BCDE\), \(\ldots\), \(ABCD\) der Formel die erste und die letzte einerlei Zeichen, und das entgegengesetzte die drei übrigen. Dies ist der \Sp{Luchterhand}'sche Satz für die Kugel.

\emph{d}) Um noch eine Folgerung hinzuzufügen, wollen wir setzen, dass in [2] die vier Puncte \(A\), \(B\), \(C\), \(D\) in einer Ellipse liegen, von welcher \(O\) und \(P\) die beiden Brennpuncte seien. Alsdann ist
\[OA+PA=OB+PB=\text{ etc.}\]
gleich der grossen Axe der Ellipse, welche \(2a\) heisse. Hierdurch wird
\[OA^{2}-PA^{2}=2a(OA-PA)=2a(2OA-2a);\]
ebenso
\[OB^{2}-PB^{2}=2a(2OB-2a),\text{ etc.}\] \NFolio{MB1}{587}und die Gleichung [2] verwandelt sich damit in
\[BCD(OA-a)-CDA(OB-a)+\ldots=0,\]
oder da
\[BCD-CDA+\ldots=0\]
ist:
\[OA.BCD-OB.CDA+OC.DAB-OD.ABC=0. \tag*{\(K\))}\]

Durch ganz ähnliche Schlüsse wird man zu derselben Gleichung auch unter der Voraussetzung geführt, dass \(A\), \(B\), \(C\), \(D\) in einer Hyperbel liegen, welche \(O\) und \(P\) zu Brennpuncten hat. Da ferner ein Kegelschnitt durch drei in ihm liegende Puncte und den einen seiner beiden Brennpuncte vollkommen bestimmt ist, so schliessen wir: \emph{dass die Gleichung \(K\)) die nothwendige und hinreichende Bedingung darstellt, unter welcher vier Puncte \(A\), \(B\), \(C\), \(D\) einer Ebene in einem Kegelschnitte liegen, von welchem \(O\) der eine Brennpunct ist.}

\Sp{Zusätze}. \emph{a}) Zerlegt man die Dreiecke \(BCD\), \(CDA\), \(\ldots\) in solche, welche insgesammt \(O\) zur Spitze haben, und wonach
\[\begin{aligned}BCD&=OBC+OCD+ODB,\\CDA&=OCD+ODA+OAC\end{aligned}\]
etc., ist, so geht die Gleichung \(K\)) über in
\[\begin{aligned}&(OD-OA)OBC+(OB-OA)OCD+(OB-OC)ODA\\&+(OD-OC)OAB+(OC-OA)ODB+(OD-OB)OCA=0.\end{aligned}\]

Hieraus fliesst unmittelbar die Gleichung zwischen den Polarcoordinaten von vier Puncten eines Kegelschnittes, wenn dessen einer Brennpunct zum Pol genommen wird (oder die Gleichung zwischen den Radien Vectoren und den Längen von vier Oertern eines Planeten). Setzt man nämlich
\[OA=r,\quad OB=r',\quad OC=r'',\quad OD=r''',\]
und die Winkel, welche diese vier Linien nach einerlei Seite hin mit einer in der Ebene des Kegelschnittes gezogenen Grundlinie machen, gleich \(l\), \(l'\), \(l''\), \(l'''\), so werden die Dreiecke
\[OBC=\frac{1}{2}r'r''\sin(l''-l'),\quad OCD=\frac{1}{2}r''r'''\sin(l'''-l''),\]
etc., und damit die vorige Gleichung
\[\begin{aligned}&(r'''-r)r'r''\sin(l''-l')+(r'-r)r''r'''\sin(l'''-l'')\\&+(r'-r'')r'''r\sin(l-l''')+(r'''-r'')rr'\sin(l'-l)\\&+(r''-r)r'''r'\sin(l'-l''')+(r'''-r')r''r\sin(l-l'')=0.\end{aligned}\]
Auch muss sich dieselbe Gleichung als Resultat der Elimination aus den vier Gleichungen
\[\begin{aligned}p&=r[1+e\cos(l-\omega)],\quad&p&=r''[1+e\cos(l''-\omega)],\\p&=r'[1+e\cos(l'-\omega)],\quad&p&=r'''[1+e\cos(l'''-\omega])\Sic{167}\end{aligned}\]
ergeben, welche der Reihe nach ausdrücken, dass die vier Puncte \NFolio{MB1}{588}\((r, l)\), \((r', l')\), \((r'', l'')\), \((r''', l''')\) in einem Kegelschnitte liegen, dessen halber Parameter gleich \(p\), dessen Excentricität gleich \(e\), dessen Hauptaxe mit der Grundlinie einen Winkel gleich \(\omega\) macht, und von welchem der eine Brennpunct der Anfangspunct der Coordinaten ist.

\emph{b}) Setzt man bei [2], wie vorhin, dass
\[OA\pm PA=OB\pm PB=\text{ etc. }=2a,\]
nimmt aber nicht zugleich an, dass \(O\) und \(P\) mit \(A\), \(B\), \(C\), \(D\) in einer Ebene liegen, so sind \(A\), \(..\), \(D\) vier Puncte einer Fläche, die durch Umdrehung eines Kegelschnittes, dessen Brennpuncte \(O\) und \(P\) sind, um seine Hauptaxe entsteht. \emph{Die Gleichung \(K\)) gilt folglich auch dann, wenn \(A\), \(B\), \(C\), \(D\) in dem Durchschnitte einer Ebene mit einer solchen Revolutionsfläche liegen, welche \(O\) zu dem einen ihrer Brennpuncte hat.}

\emph{c}) Da die Gleichung \(K\)) auch dann noch bestehen muss, wenn bloss \(O\), nicht auch \(P\), in der Ebene \(ABCD\) liegt, und da in diesem Falle nach dem Satze \emph{d}) \(A\), \(..\), \(D\) in einem Kegelschnitte liegen, welcher \(O\) zum Brennpuncte hat, so schliessen wir noch:

\emph{Der Schnitt einer Fläche, welche durch Umdrehung eines Kegelschnittes um seine Hauptaxe entsteht, mit einer durch den einen Brennpunct des Kegelschnittes beliebig gelegten Ebene, ist ein Kegelschnitt, welcher denselben Brennpunct zu dem seinigen hat.}

\emph{d}) Behandelt man die Gleichung [3] ähnlicherweise wie [2], so findet sich:
\[\begin{gathered}OA.BCDE+OB.CDEA+OC.DEAB\\+OD.EABC+OE.ABCD=0,\end{gathered}\]
\emph{als die Bedingungsgleichung dafür, dass fünf Puncte \(A\), \(\ldots\), \(E\) in einer durch Umdrehung eines Kegelschnittes um seine Hauptaxe entstehenden Fläche liegen, von welcher \(O\) der eine Brennpunct ist.}

Indem man jede der fünf Pyramiden \(BCDE\), etc. in vier andere zerlegt, deren jede \(O\) zur Spitze hat, und wonach z. B.
\[BCDE=OCDE-ODEB+OEBC-OBCD\]
ist (\Go{or-1.1-s20}{§. 20} zu Ende), verwandelt sich die vorige Gleichung in
\[\sum(OA-OB)OCED\Sic{168}+\sum(OA-OD)OEBC=0,\]
wo jeder der beiden summatorischen Ausdrücke eine Summe von fünf Gliedern darstellt, deren jedes aus dem nächst vorhergehenden, das zweite aus dem hingeschriebenen ersten, erhalten wird, wenn man \(A\), \(B\), \(C\), \(D\), \(E\) resp. in \(B\), \(C\), \(D\), \(E\), \(A\) verwandelt.

\selectlanguage{german}\frenchspacing
\UnitStart{13}{No. 13}{13. Verallgemeinerung des Pascal’schen Theorems das in einen Kegelschnitt beschriebene Sechseck … (1847)}
\Source{\emph{Leipziger Sitzungsberichte}~1 (1847). \emph{Gesammelte Werke}~I (1885), pp.~589--595}
\PaperTitle{\NFolio{MB1}{589}Verallgemeinerung des Pascal'schen Theorems das in einen Kegelschnitt beschriebene Sechseck betreffend.}
\Center{[Berichte der Königl. Sächsischen Gesellschaft der Wissenschaften math.-phys. Classe 1847 Band 1 p. 170--175 und Crelle's Journal Band 36 p. 216--220.]}
\NFolio{MB1}{591}Eine projective Eigenschaft einer ebenen Figur ist bekanntlich eine solche, welche auch jeder anderen Figur zukommt, welche eine Projection der ersteren Figur auf eine andere Ebene durch Linien aus einem Puncte ist. Hat man daher eine solche Eigenschaft für eine gewisse Projection als richtig bewiesen, so ist sie damit auch für jede andere Projection und folglich allgemein dargethan. Am vortheilhaftesten aber wird es sein, für jene gewisse Projection diejenige zu wählen, bei welcher möglichst viele der von einer Projection zur anderen veränderliche Verhältnisse der Figur möglichst einfache Werthe erhalten, indem somit der Beweis der projectiven Eigenschaft durch Zuhülfenahme anderer aus diesen einfachen Verhältnissen fliessenden nicht projectiven Eigenschaften der Figur am meisten erleichtert werden wird.

Ein Beispiel hierzu giebt die höchst merkwürdige von \Sp{Pascal} entdeckte projective Eigenschaft der Kegelschnitte, wonach die drei Durchschnitte der einander gegenüber liegenden Seiten eines in eine solche Curve beschriebenen Sechsecks in einer Geraden liegen. Weil jeder Kegelschnitt auf eine andere Ebene als Kreis projicirt werden kann, so wird Pascal's Satz für alle Kegelschnitte bewiesen sein, wenn er nur für den Kreis dargethan ist. Aber noch mehr: zu einem Kegelschnitte und einer in seiner Ebene gezogenen, ihn selbst nicht treffenden Geraden \(l\) können eine Projectionsebene und ein Projectionscentrum immer so bestimmt werden, dass die Projection des Kegelschnittes ein Kreis wird, und die Projection jedes Punctes der Geraden \(l\) in die Unendlichkeit fällt, d. h. dass von je zwei Geraden in der Ebene des Kegelschnittes, welche sich in \(l\) schneiden, die Projectionen einander parallel sind. Man wird mithin nur zu zeigen haben, dass, wenn bei einem in einen Kreis beschriebenen Sechsecke zwei aufeinander folgende Seiten beziehungsweise den ihnen gegenüberliegenden parallel sind, auch die zwei noch \NFolio{MB1}{592}übrigen einander gegenüberliegenden Seiten einander parallel sind; und es würde somit das Theorem Pascal's wenigstens für den Fall dargethan sein, wenn die durch zwei der drei Durchschnittspuncte zu führende Gerade \(l\) den Kegelschnitt nicht trifft. Dass es aber auch dann gilt, wenn \(l\) den Kegelschnitt berührt oder schneidet, kann, wenn auch nicht auf diesem einfachen Wege der Projection, doch durch Hinzufügung einer einfachen analytischen Betrachtung gezeigt werden.

Das Voranstehende ist etwa der Gang, auf welchem Herr \Sp{Gergonne} im 4. Bande seiner Annalen der Mathematik Seite 78 ff. das merkwürdige Theorem bewiesen hat. Den Nerv dieses Beweises macht, wie man sieht, die eben bemerkte und noch darzuthuende Eigenschaft eines Sechseckes im Kreise aus. Es gründet sich dieselbe auf den elementaren Satz, dass zwischen parallelen Sehnen liegende Kreisbögen einander gleich sind, und umgekehrt: dass die Endpuncte zweier einander gleichen Kreisbögen sich durch parallele Sehnen verbinden lassen; oder, um mich bestimmter auszudrücken und die Eigenschaft ganz allgemein für jede Gestalt, welche das Sechseck im Kreise haben kann, darthun zu können:

\emph{Sind zwei Sehnen \(AB\) und \(A'B'\) eines Kreises einander parallel, gleichviel ob die Richtungen \(AB\) und \(A'B'\) einerlei oder einander entgegengesetzt sind, so sind die Bögen \(AA'\) und \(B'B\) des Kreises, wenn sie nach einerlei Sinne gerechnet werden, einander gleich; und umgekehrt: sind zwei nach einerlei Sinne gerechnete Bögen \(AA'\) und \(B'B\) eines Kreises einander gleich, so sind die Sehnen \(AB\) und \(A'B'\) einander parallel.}

Zieht man demnach in einem Kreise von zwei beliebigen Puncten \(A\) und \(A'\) derselben\Sic{169} aus irgend zwei einander parallele Sehnen \(AB\) und \(A'B'\), und von \(B\) und \(B'\) aus irgend zwei andere einander parallele Sehnen \(BC\) und \(B'C'\), so sind die nach einerlei Sinne gerechneten Bögen \(AA'\) und \(B'B\) einander gleich, und ebenso die Bögen \(B'B\) und \(CC'\), folglich auch die Bögen \(CC'\) und \(AA'\); folglich sind die Sehnen \(CA'\) und \(C'A\) einander parallel; oder, wie man statt dessen auch sagen kann: Ist bei einem in einen Kreis beschriebenen Sechseck \(ABCA'B'C'\) die erste Seite \(AB\) mit der vierten \(A'B'\), und die zweite \(BC\) mit der fünften \(B'C'\) parallel, so ist es auch die dritte \(CA'\) mit der sechsten \(C'A\).

Der Beweis, welchen Herr \Sp{Gergonne} von diesem Satze beifügt, ist von dem jetzt mitgetheilten allerdings nicht wesentlich, sondern nur hinsichtlich der äusseren Fassung verschieden. Allein ausserdem, dass die hier gebrauchte Fassung einen neuen Beleg des Nutzens giebt, welchen eine stete Berücksichtigung der Aufeinanderfolge \NFolio{MB1}{593}der Buchstaben bei den Bezeichnungen geometrischer Objecte gewährt, so wird man bei dieser Fassung gleichsam von selbst zur Verallgemeinerung des Pascal'schen Satzes hingeleitet.

In der That, zieht man von \(C\) und \(C'\) aus noch zwei einander parallele Sehnen \(CD\) und \(C'D'\) nach beliebiger Richtung, so hat man die einander gleichen Bögen
\[AA'=B'B=CC'=D'D.\]
Mithin müssen auch die Sehnen \(AD\) und \(D'A'\) einander parallel sein. Alle die jetzt gezogenen Sehnen bilden aber zwei Vierecke \(ABCD\) und \(A'B'C'D'\), und wir schliessen somit: Wenn von zwei in einen Kreis beschriebenen Vierecken \(A..D\) und \(A'..D'\) drei Seiten \(AB\), \(BC\), \(CD\) des einen den gleichnamigen \(A'B'\), \(B'C'\), \(C'D'\) des anderen parallel sind, so sind auch die zwei noch übrigen Seiten \(DA\) und \(D'A'\) einander parallel.

Lässt man auf \(CD\) und \(C'D'\) noch ein neues Paar paralleler Sehnen \(DE\) und \(D'E'\) folgen, so sind die Bögen
\[AA'=\ldots=D'D=EE',\]
folglich die Sehnen \(EA'\) und \(E'A\) einander parallel. Dies giebt ein in den Kreis beschriebenes Zehneck \(ABCDEA'B'C'D'E'\), in welchem \(AB\) und \(A'B'\), \(BC\) und \(B'C'\), u. s. w. d. h. je zwei einander gegenüberliegende Seiten einander parallel sind, und wobei der Parallelismus des fünften Paares aus dem der vier vorhergehenden folgt.

Man setze an \(E\) und \(E'\) ein fünftes Paar paralleler Sehnen \(EF\) und \(E'F'\), so sind jetzt die Bögen
\[AA'=\ldots\Sic{170} EE'=F'F,\]
und mithin die Sehnen \(FA\) und \(F'A'\) einander parallel. Man bekommt somit zwei in den Kreis beschriebene Sechsecke \(ABCDEF\) und \(A'\ldots F'\), deren gleichnamige Seiten einander parallel sind, und wobei wiederum der Parallelismus des letzten Paares aus dem vorhergehenden zu schliessen ist.

Schon diese wenige Fälle werden hinreichen, um einzusehen, dass alle auf solche Weise durch fortgesetztes Anlegen paralleler Sehnen entstehenden Figuren von doppelter Art sind, je nachdem die Anzahl der Paare paralleler Seiten ungerade oder gerade ist. Bei einer ungeraden Anzahl von Paaren, gleich \(2m+1\), bilden alle \(4m+2\) Seiten ein einziges Vieleck. Ist die Anzahl der Paare gerade, gleich \(2m\), so erhält man zwei gesonderte Vielecke, jedes von \(2m\) Seiten. Jede dieser Figuren besitzt aber die Eigenschaft, dass der Parallelismus eines jeden Seitenpaares eine Folge aus dem Parallelismus aller jedesmal übrigen Paare ist.

\NFolio{MB1}{594}Es bleibt jetzt noch übrig, diese beim Kreise stattfindende Eigenschaft nach den Gesetzen der Projection auf Kegelschnitte überhaupt auszudehnen. Durch Schlüsse von ganz derselben Art, wie oben beim Sechseck, erhalten wir damit folgende zwei Sätze:

I) \emph{Wenn bei einem in einen Kegelschnitt beschriebenen Vielecke von \(6\), \(10\), \(14\), etc. oder überhaupt \(4m+2\) Seiten die Durchschnitte aller Paare gegenüberliegender Seiten bis auf eines in einer Geraden begriffen sind, so liegt darin auch der Durchschnitt dieses letzten Paares.}

II) \emph{Wird zu einem in einen Kegelschnitt beschriebenen Vielecke von gerader Seitenzahl ein zweites von gleicher Seitenzahl in den Kegelschnitt so beschrieben, dass die Durchschnitte je zweier gleichvielter Seiten beider Vielecke bis auf einen, den letzten, in einer Geraden liegen, so ist auch der letzte in dieser Geraden enthalten.}

Schliesslich füge ich noch die diesen Sätzen nach dem Gesetz der Dualität entsprechenden bei, die, wenn man will, gleichfalls aus der Natur des Kreises hergeleitet werden können, indem man die durch Paare von Ecken der Vielseite zu legenden Geraden sich insgesammt im Mittelpuncte des Kreises schneidend annimmt, um welchen die Vielseite beschrieben worden (vergl. die Gergonne'sche Abhandlung).

I) \emph{Wenn bei einem um einen Kegelschnitt beschriebenen Vielseit mit \(4m+2\) Ecken alle die gegenüberliegenden Ecken verbindenden Geraden bis auf eine sich sich\Sic{171} in einem Puncte schneiden, so trifft diesen Punct auch die das noch übrige Eckenpaar verbindende Gerade.}

II) \emph{Wird zu einem um einen Kegelschnitt beschriebenen Vielseit mit gerader Eckenzahl ein zweites Vielseit mit der nämlichen Eckenzahl so beschrieben, dass die durch je zwei gleichvielte Ecken beider Vielseite zu ziehenden Geraden bis auf eine, die letzte, sich in einem Puncte schneiden, so trifft diesen Punct auch die letzte Gerade.}

\ShortRule
Der Satz, dass die zwischen parallelen Sehnen eines Kreises liegenden Bögen des letzteren einander gleich sind, und dass umgekehrt die Endpuncte zweier einander gleichen Bögen eines Kreises durch parallele Sehnen verbunden werden können, --- dieser Satz kann, etwas anders ausgedrückt, auf alle Kegelschnitte ausgedehnt werden. Setzt man nämlich statt der Bögen die ihnen stets proportionalen Sectoren des Kreises, und projicirt alsdann die Figur durch Parallellinien auf eine gegen ihre Ebene geneigte Ebene, so erhält man folgendes Theorem:

\NFolio{MB1}{595}\emph{Sind \(AB\) und \(A'B'\) zwei parallele Sehnen einer Ellipse und ist \(M\) der Mittelpunct der Ellipse, so sind die elliptischen Sectoren \(MA'A\) und \(MBB'\), sowie \(MA'B\) und \(MAB'\), einander gleich, und dieses auch hinsichtlich des durch die Buchstabenfolge in ihren Ausdrücken bestimmten Vorzeichens. Umgekehrt: Sind zwei elliptische Sectoren \(MA'A\) und \(MBB'\) mit Rücksicht auf die Zeichen einander gleich, so sind die Sehnen \(AB\) und \(A'B'\) einander parallel.} Oder noch anders ausgedrückt:

\emph{Es bewege sich ein Punct \(P\) in einer Ellipse dergestalt, dass der bis zu ihm vom Mittelpuncte der Ellipse aus gezogene Radius in gleichen Zeiten gleiche Flächen überstreicht. Die zwischen zwei parallelen Sehnen \(AB\) und \(A'B'\) der Ellipse enthaltenen Bögen \(A'A\) und \(BB'\), so wie \(A'B\) und \(AB'\), werden dann von \(P\) in gleichen Zeiten durchlaufen, und umgekehrt.}

Dieselben Sätze gelten, wie sich leicht zeigen lässt, auch für die Hyperbel, und zwar der umgekehrte in allen Fällen, der directe aber mit einer Beschränkung, welche aus der Doppelgestalt der Hyperbel entsteht, und wonach zwei Puncte einer Hyperbel nur dann die Endpuncte eines hyperbolischen Bogens sein können, wenn sie in einer und derselben Hälfte der Curve liegen.

Endlich gelten diese phoronomischen Sätze wörtlich auch für die Parabel, wenn man dieselbe von einem Puncte also durchlaufen lässt, dass eine durch den Punct gelegte, mit der Axe der Parabel stets parallel bleibende Gerade in gleichen Zeiten gleich breite Parallelstreifen überstreicht. Es ist dies keine andere, als die parabolische Wurfbewegung, und wir können daher noch schliessen:

\emph{Werden von einem geworfenen Körper die Bögen \(AB\) und \(CD\) in gleichen Zeiten zurückgelegt, so sind die Geraden \(AD\) und \(BC\) einander parallel; und wenn die Bögen \(AB\) und \(BC\) in gleichen Zeiten beschrieben werden, so ist die Gerade \(AC\) parallel mit der an die Curve in \(B\) gelegten Tangente.}

\selectlanguage{german}\frenchspacing
\UnitStart{14}{No. 14}{14. Zu dem Aufsatze des Herrn Dr. Baltzer im Jahrgang 1855 der Berichte S. 62, die Leibniz’sche … (1856)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~8 (1856). \emph{Gesammelte Werke}~I (1885), pp.~597--600}
\PaperTitle{\NFolio{MB1}{597}Zu dem Aufsatze des Herrn Dr. Baltzer im Jahrgang 1855 der Berichte S. 62, die Leibniz'sche Quadratur der Sectoren von Kegelschnitten betreffend.}
\Center{[Berichte der Königl. Sächsischen Gesellschaft der Wissenschaften math.-phys. Classe 1856 Band 8 p. 19--20.]}
\NFolio{MB1}{599}Sei \(O\) der Mittelpunct einer Ellipse, \(AM\) ein Bogen derselben, \(OB\) der mit \(OA\) conjugirte Halbmesser, \(X\) der Durchschnitt von \(OA\) mit einer durch \(M\) parallel mit \(OB\) gezogenen Linie, \(S\) der Durchschnitt von \(OM\) mit der in \(A\) an die Ellipse gelegten und daher mit \(OB\) parallelen Tangente, und \(T\) der Durchschnitt von \(AS\) mit der in \(M\) angelegten Tangente. Alsdann ist, wie a. a. O. mittelst eines sehr einfachen analytischen Calculs bewiesen wird, das Verhältniss des elliptischen Sectors \(OAM\) zu der von einem Paare conjugirter Halbmesser zum anderen constanten Dreiecksfläche \(OAB\)
\[\frac{\operatorname{sect}OAM}{\operatorname{tr}OAB}=\operatorname{arc}\cos\frac{OX}{OA}=\operatorname{arc}\operatorname{tang}\frac{AS}{OB}=2\operatorname{arc}\operatorname{tang}\frac{AT}{OB}.\]

Dieselben Formeln lassen sich aber auch ohne alle Rechnung geradezu aus der Natur des Kreises mittelst des Princips der Affinität ableiten, da jede Ellipse eine dem Kreise affine Curve ist. Man construire zu dem Ende eine der Figur \(OABMXST\) affine Figur \(O'A'B'M'X'S'T'\) also, dass \(O'B'=O'A'\), und \(A'O'B'=90^{\circ}\), was immer thunlich ist. Die vorige Ellipse \(AMB..\) wird dadurch ein Kreis \(A'M'B'..\), dessen Mittelpunct \(O'\) ist. Dabei sind \(O'\), \(X'\), \(A'\), desgleichen \(O'\), \(M'\), \(S'\), sowie \(A'\), \(T'\), \(S'\) in gerader Linie; \(O'B'\), \(X'M'\), \(A'S'\) sind auf \(O'A'\), und \(M'T'\) auf \(O'S'\) perpendicular, und der Bogen \(A'M'\) wird von \(O'T'\) halbirt. Hiernach ist
\[\begin{gathered}\frac{\operatorname{sect}O'A'M'}{\operatorname{tr}O'A'B'}=\frac{\operatorname{arc}A'M'}{O'A'}=\operatorname{arc}\cos\frac{O'X'}{O'A'}\\=\operatorname{arc}\operatorname{tang}\frac{A'S'}{O'B'}=2\operatorname{arc}\operatorname{tang}\frac{A'T'}{O'B'}.\end{gathered}\]
Den metrischen Eigenschaften affiner Figuren gemäss ist aber
\[\begin{gathered}\frac{\operatorname{sect}O'A'M'}{\operatorname{tr}O'A'B'}=\frac{\operatorname{sect}OAM}{\operatorname{tr}OAB},\\\frac{O'X'}{O'A'}=\frac{OX}{OA},\quad\frac{A'S'}{O'B'}=\frac{AS}{OB},\quad\frac{A'T'}{O'B'}=\frac{AT}{OB};\end{gathered}\]
folglich u. s. w.

\NFolio{MB1}{600}Die entsprechenden, vom Herrn Dr. Baltzer gleichfalls aufgestellten, Formeln für den Sector einer Hyperbel lassen sich, wenn man will, aus denen für den elliptischen Sector sogleich dadurch folgern, dass man \(OB\) in \(i.OB\), wo \(i=\sqrt{-1}\), und damit
\[\operatorname{tr}OAB=\frac{1}{2}OA.OB.\sin AOB\]
in \(i.\operatorname{tr}OAB\) verwandelt, und von den bekannten Transformationen
\[i.\operatorname{arc}\cos u=\log(u+\sqrt{u^{2}-1})\text{ und }2i\operatorname{arc}\operatorname{tang}iv=\log\frac{1-v}{1+v}\]
Gebrauch macht.

Ohne hierauf näher einzugehen, will ich noch eine wegen ihrer Einfachheit mir nicht minder bemerkenswerth scheinende Formel für den Sector \(OAM\) hinzufügen. Sie ist, wie aus einer der vorigen ganz analogen Betrachtungsweise hervorgeht, für die Ellipse:
\[\frac{\operatorname{sect}OAM}{\operatorname{tr}OAB}=\operatorname{arc}\sin\frac{\operatorname{tr}OAM}{\operatorname{tr}OAB}.\]

Für die Hyperbel fliesst hieraus:
\[\frac{\operatorname{sect}OAM}{i\operatorname{tr}OAB}=\operatorname{arc}\sin\frac{\operatorname{tr}OAM}{i\operatorname{tr}OAB},\]
und wenn man das reelle Verhältniss \(\operatorname{tr}OAM:\operatorname{tr}OAB=p\) setzt:
\[\frac{\operatorname{sect}OAM}{\operatorname{tr}OAB}=i.\operatorname{arc}\sin\frac{p}{i}=\log(p+\sqrt{1+p^{2}}),\]
eine Formel, die sich auch schon aus der a. a. O. für die Hyperbel gegebenen
\[\frac{\operatorname{sect}OAM}{\operatorname{tr}OAB}=\log\left(\frac{x}{a}+\frac{y}{b}\right)\]
deduciren lässt, indem sich
\[p:1=\operatorname{tr}OAM:\operatorname{tr}OAB=XM:OB=y:b,\]
und damit
\[\sqrt{1+p^{2}}:1=x:a\]
verhält.

\selectlanguage{german}\frenchspacing
\UnitStart{15}{No. 15}{15. Ueber die Zusammensetzung gerader Linien und eine daraus entspringende neue Begründungsweise des … (1844)}
\Source{\emph{Crelle’s Journal}~28 (1844). \emph{Gesammelte Werke}~I (1885), pp.~601--612}
\PaperTitle{\NFolio{MB1}{601}Ueber die Zusammensetzung gerader Linien und eine daraus entspringende neue Begründungsweise des barycentrischen Calculs.}
\Center{[Crelle's Journal 1844 Band 28 p. 1--9.]}
\NFolio{MB1}{603}1. Die einzigen Sätze der Geometrie, die ich hierbei als erwiesen voraussetze, sind die zwei: »dass zwei Gerade, deren jede mit einer dritten parallel ist, auch mit einander parallel sind«, und »dass Parallelen zwischen Parallelen einander gleich sind«.

Im Folgenden soll durch Setzung des Gleichheitszeichens zwischen die Ausdrücke zweier geraden Linien, z. B. durch \(AB=CD\), stets angezeigt werden, dass die zwei Linien nicht bloss von gleicher Länge sind, sondern auch einerlei Richtung haben, so dass, wenn die eine Linie \(CD\) parallel mit sich fortgeführt wird, bis \(C\) mit \(A\) zusammenfällt, dann auch \(D\) mit \(B\) coincidirt. Mit dieser Bezeichnungsart lassen sich jene zwei Sätze kurz also ausdrücken:

I) Ist \(AB=CD\) und \(CD=EF\), so ist auch \(AB=EF\).

II) Ist \(AB=CD\), so ist auch \(AC=BD\).

\noindent Hieraus lässt sich sogleich weiter schliessen:

III) Ist 1) \(AB=A'B'\) und 2) \(BC=B'C'\), so ist auch \(AC=A'C'\).

\noindent Denn nach II) folgt aus 1) \(AA'=BB'\), und 2) \(BB'=CC'\); folglich nach I) \(AA'=CC'\); folglich nach II) \(AC=A'C'\).

IV) Ist 1) \(AB=A'B'\), 2) \(BC=B'C'\), 3) \(CD=C'D'\), 4) \(DE=D'E'\), etc., so ist auch \(AD=A'D'\), \(AE=A'E'\), etc. Denn aus 1) und 2) folgt nach III) \(AC=A'C'\); hieraus und aus 3) eben so \(AD=A'D'\), etc.

2. Sind \(AB\), \(CD\), \(EF\) mehrere ihrer Grösse und Richtung nach gegebene gerade Linien, und setzt man, von einem beliebigen Puncte \(P\) ausgehend, diese Linien parallel mit ihren Richtungen aneinander, macht also
\[PQ=AB,\quad QR=CD,\quad RS=EF,\]
und bildet somit die gebrochene Linie \(PQRS\), so soll diese Operation die \Sp{Zusammensetzung} oder die \Sp{geometrische Addition} \NFolio{MB1}{604}der gegebenen Linien heissen; zum Unterschiede von der \Sp{arithmetischen}, als wobei bloss die Grösse der Linien, nicht auch ihre Richtung in Betracht kommt. Die gerade Linie vom Anfangspuncte \(P\) bis zum Endpuncte \(S\) der gebrochenen Linie \(PQRS\) nenne man die \Sp{geometrische Summe} der Linien \(AB\), \(\ldots\), und drücke dieses hier aus durch
\[AB+CD+EF=PS.\]
Fällt der Endpunct \(S\) mit dem Anfangspuncte \(P\) zusammen, so ist die geometrische Summe Null, und man schreibe alsdann
\[AB+CD+EF=0.\]
Wenn \(AB\), \(CD\) und \(EF\) dieselbe Summe wie \(GH\) und \(IK\) haben, so schreibe man, um dieses auszudrücken:
\[AB+CD+EF=GH+IK.\]
Uebrigens ist von selbst klar, dass, wie auch die Puncte \(A\), \(B\), \(C\), \(D\), \(\ldots\) im Raume liegen mögen, stets sein wird:
\[\begin{gathered}AB+BA=0,\quad AB+BC=AC,\\AB+BC+CA=0,\quad AB+BC+CD=AD,\end{gathered}\]
u. s. w.

3. Wenn man, um \(AB\), \(\ldots\) zusammenzusetzen, statt \(P\) irgend einen anderen Punct \(P'\) zum Ausgangspuncte wählt, und hiernach
\[P'Q'=AB,\quad Q'R'=CD,\quad R'S'=EF\]
macht, so ist nach I)
\[PQ=P'Q',\quad QR=Q'R',\quad RS=R'S',\]
und daher nach IV) \(PS=P'S'\); d. h. die geometrische Summe bleibt dieselbe, welches auch der Punct sei, von welchem man bei der Addition ausgeht.

Die geometrische Summe mehrerer Linien ist aber nicht bloss von dem Orte des Ausgangspunctes, sondern auch von der Ordnung, in welcher man sie zusammensetzt, unabhängig. Denn macht man, um \(AB\) und \(CD\) zu addiren, das einemal, mit \(AB\) anfangend, \(PQ=AB\), \(QR=CD\), und das anderemal mit \(CD\) anfangend, \(PQ'=CD\), \(Q'R'=AB\), so ist hiernach 1) \(PQ=Q'R'\) und 2) \(PQ'=QR\); folglich wegen 1) \(PQ'=QR'\), und gleich \(QR\) wegen 2); also \(R'\) mit \(R\) identisch, so dass sich das eine- wie das anderemal \(PR\) als Summe ergiebt. Eben so können überhaupt bei mehreren zu addirenden Linien irgend zwei nächstfolgende mit einander vertauscht werden; und da man von irgend einer Aufeinanderfolge mehrerer Elemente durch fortgesetztes Vertauschen je zweier nächstfolgenden zu jeder anderen Folge der Elemente \NFolio{MB1}{605}gelangen kann, so wird auch bei mehreren geometrisch zu addirenden Linien, ganz wie bei der arithmetischen Addition, die Ordnung, in welcher man sie nach und nach verbindet, jede beliebige sein können.

4. Sind die Linien \(AB\), \(CD\), \(EF\), \(GH\), \(IK\) ihrer Grösse und Richtung nach gegeben, und macht man, von \(P\) ausgehend,
\[PQ=AB,\quad QR=CD,\quad RS=EF,\quad ST=GH,\quad TU=IK,\]
so ist
\[AB+CD+EF=PS,\quad GH+IK=SU,\]
und
\[AB+CD+\ldots+IK=PU,\quad =PS+SU,\]
nach 2) zu Ende. Setzt man daher
\[AB+CD+EF=LM \tag*{\emph{a})}\]
und
\[GH+IK=NO, \tag*{\emph{b})}\]
so ist
\[LM=PS,\quad NO=SU,\]
und
\[AB+CD+\ldots+IK=PS+SU=LM+NO,\]
d. h. man kann die Formeln \emph{a}) und \emph{b}), und ebenso drei und mehrere solcher Formeln zu einander addiren.

Ist die zu \emph{a}) zu addirende Formel mit \emph{a}) identisch, so kommt:
\[AB+CD+EF+AB+CD+EF=LM+LM,\]
oder wenn man, da Linien in jeder beliebigen Ordnung addirt werden können (3), je zwei gleichnamige unmittelbar auf einander folgen lässt, und unter \(m.AB\) eine Linie versteht, welche mit \(AB\) einerlei Richtung und eine Länge hat, die sich zu der von \(AB\) wie \(m:1\) verhält:
\[2.AB+2.CD+2.EF=2.LM,\]
und eben so, wenn man \(m\) mit \emph{a}) identische Formeln addirt:
\[m.AB+m.CD+m.EF=m.LM; \tag*{\emph{c})}\]
wo \(m\) jede ganze positive Zahl sein kann.

Unter derselben Voraussetzung in Betreff von \(m\) kann man aus \emph{a}) schliessen, dass
\[\frac{1}{m}.AB+\frac{1}{m}.CD+\frac{1}{m}.EF=\frac{1}{m}.LM.\]
Denn setzt man
\[\frac{1}{m}.AB+\frac{1}{m}.CD+\frac{1}{m}.EF=XY,\]
so ist auch, weil man mit \(m\) multipliciren kann,
\[AB+CD+EF=m.XY;\] \NFolio{MB1}{606}folglich wegen \emph{a})
\[m.XY=LM,\]
und daher
\[XY=\frac{1}{m}.LM.\]

Eine Formel wie \emph{a}) kann man daher, ohne ihre Richtigkeit aufzuheben, mit jeder ganzen positiven Zahl, folglich auch mit jedem rationalen positiven Bruche, also nach bekannten Schlüssen auch mit jeder irrationalen positiven Zahl multipliciren oder dividiren\Fn{Dasselbe lässt sich auch leicht mit Hülfe der Lehre von ähnlichen Figuren darthun; so wie umgekehrt diese Lehre aus obigem Satze abgeleitet werden kann. So folgt z. B. aus der identischen Gleichung \[AB+BC=AC,\] dass auch \[m.AB+m.BC=m.AC\] ist. Setzt man daher \[m.AB=FG\text{ und }m.BC=GH,\] so wird \[m.AC=FG+GH=FH;\] d. h., sind zwei Seiten \(FG\), \(GH\) eines Dreiecks den Seiten \(AB\), \(BC\) eines anderen parallel und ihnen proportional, so ist auch die dritte Seite \(FH\) des ersteren der dritten Seite \(AC\) des letzteren parallel, und ihr in demselben Verhältnisse proportional. Oder sind \(FG\), \(GH\), \(HF\) resp. den \(AB\), \(BC\), \(CA\) parallel, und setzt man deshalb \[FG=p.AB,\quad GH=q.BC,\quad HF=r.CA,\] so kommt durch Addition dieser Formeln: \[0=p.AB+q.BC+r.CA.\] Immer ist aber auch \[r.AB+r.BC+r.CA=0,\] und daher (Nr. 5) \[(p-r)AB+(q-r)BC=0.\] So lange aber \(A\), \(B\), \(C\) nicht in einer Geraden liegen, kann von zwei Linien, welche die Richtungen \(AB\) und \(BC\) haben, die geometrische Summe nicht Null sein, und es muss dann folglich jeder der Coefficienten \(p-r\) und \(q-r\) einzeln Null sein, also \[p=q=r\text{ und }FG:GH:HF=AB:BC:CA;\] d. h., wenn die Seiten eines Dreiecks \(FGH\) denen eines anderen \(ABC\) parallel sind, so sind sie ihnen auch proportional.}.

Das für die Formel \emph{a}) jetzt Bewiesene muss endlich auch für Formeln von der allgemeinen Form
\[a.AB+c.CD+\ldots=l.LM \tag*{\emph{a}*)}\]
gelten, wo \(a\), \(c\), \(\ldots\) und \(l\) beliebige positive Zahlen bedeuten. Denn wenn man darin \(a.AB=A'B'\), \(c.CD=C'D'\), etc. und \(l.LM=L'M'\) setzt, so wird diese Form auf die vorige \emph{a}) zurückgeführt.

\NFolio{MB1}{607}5. So wie in der Arithmetik \(a+b=c\) und \(a=c-b\) identische Gleichungen sind, so kann man auch hier die Formeln
\[\text{1)}\quad AB+CD=EF\text{ und }\text{2)}\quad AB=EF-CD\]
als identisch betrachten, und \(AB\) den \Sp{geometrischen Unterschied} zwischen \(EF\) und \(CD\) nennen, wenn \(EF\) die geometrische Summe von \(AB\) und \(CD\) ist. Setzt man zu 1) auf beiden Seiten \(DC\) hinzu, so kommt:
\[AB=EF+DC=EF-CD\]
nach 2); wonach eine Linie von einer anderen geometrisch \Sp{subtrahiren} nichts anderes heisst, als dieselbe Linie, nach der entgegengesetzten Richtung genommen, zu der anderen geometrisch \Sp{addiren}.

Wenn daher in der obigen allgemeinen Formel \emph{a}), gegen die dortige Annahme, eines oder etliche Glieder negative Zeichen haben, so kann man, verlangt man bloss positive Glieder, entweder das Minuszeichen eines Gliedes geradezu in Plus verwandeln, muss aber dann noch den Anfangs- und den Endpunct der zugehörigen Linie mit einander vertauschen; oder man kann das negative Glied bloss mit Aenderung seines Vorzeichens auf die andere Seite des Gleichheitszeichens setzen.

Ueberhaupt geht aus dem Bisherigen hervor, dass man dergleichen Formeln wie \emph{a}) vollkommen so wie gewöhnliche Gleichungen behandeln kann, dafern sie nur rücksichtlich der in ihnen vorkommenden Linien stets von linearer Form bleiben, so dass man nämlich Glieder von der einen Seite des Gleichheitszeichens auf die andere mit dem entgegengesetzten Vorzeichen bringen, alle Glieder mit derselben Zahl multipliciren oder dividiren, und zwei oder mehrere solcher Formeln zu einander addiren, oder die eine von der anderen subtrahiren kann.

6. Wir sind somit zu einer Rechnungsart mit geraden Linien gelangt, deren Richtigkeit, so lange die Linien Theile einer und derselben Geraden, oder mit derselben Geraden parallel sind, keines Beweises bedarf, und deren Zulässlichkeit, wenn die Linien verschiedene Richtungen haben, aus den allerersten Sätzen der Parallelentheorie fliesst.

Es lässt sich aber diese Rechnung mit Linien noch auf eine eigenthümliche Weise umgestalten; und dieses in Folge einer merkwürdigen Beziehung, welche bei geometrisch zu addirenden Linien zwischen den Anfangs- und Endpuncten der Linien stattfindet. Man habe z. B. die Linien \(AB\) und \(CD\) zu addiren. Da immer
\NFolio{MB1}{608}\[AB=AD+DB\text{ und }CD=CB+BD\]
ist, so wird
\[AB+CD=AD+DB+CB+BD=AD+CB,\]
indem
\[DB+BD=0\]
ist. Sind demnach \(A\), \(B\), \(C\), \(D\) irgend vier Puncte im Raume, so erhält man dasselbe Resultat, man mag die Linien \(AB\) und \(CD\), oder die Linien \(AD\) und \(CB\) zusammensetzen; mit anderen Worten: \emph{zur Zusammensetzung zweier Linien reicht es schon hin, dass man weiss, welches ihre Anfangspuncte} (\(A\) und \(C\)) \emph{und welches ihre Endpuncte} (\(B\) und \(D\)) \emph{sind, nicht aber wie letztere zu ersteren gehören} (ob \(B\) zu \(A\) und \(D\) zu \(C\), oder \(D\) zu \(A\) und \(B\) zu \(C\)).

Dasselbe Princip gilt nun, wie man leicht sieht, auch bei der Zusammensetzung von drei und mehreren Linien. Denn sollen z. B. die drei Linien \(AB\), \(CD\) und \(EF\) addirt werden, so kann man zuerst, weil die Ordnung, in welcher sie addirt werden, willkürlich ist, und man daher beliebige zwei zu den zwei ersten nehmen kann, irgend zwei Endpuncte, wie \(B\) und \(D\), oder \(D\) und \(F\), oder \(B\) und \(F\), mit einander vertauschen. Können aber von mehreren in gewisser Ordnung auf einander folgenden Elementen je zwei mit einander vertauscht werden, so lassen sie sich durch Wiederholung dieser Operation in jede beliebige Ordnung bringen, und man kann folglich die Endpuncte \(B\), \(D\), \(F\) auf jede beliebige Weise mit den Anfangspuncten \(A\), \(C\), \(E\) verbinden, so dass z. B.
\[AB+CD+EF=AF+CB+ED.\]

Eben so lässt sich statt \(AB+BC+CA\), worin \(A\), \(B\), \(C\) die Anfangspuncte und \(B\), \(C\), \(A\) die Endpuncte sind, setzen \(AA+BB+CC\); und da jede der Linien \(AA\), \(BB\), \(CC\) offenbar für sich Null ist, so muss auch \(AB+BC+CA=0\) sein (vergl. Nr. 2).

7. Da es also bei jeder beliebigen Anzahl geometrisch zu addirender Linien immer nur darauf ankommt, zu wissen, welches die Anfangs- und welches die Endpuncte sind, nicht aber, wie letztere mit ersteren zusammengehören, so wollen wir alle diese Puncte isolirt schreiben, und zur Unterscheidung den Anfangspuncten das positive, den Endpuncten das negative Zeichen geben, wollen also statt \(AB+CD+EF\)
\[A-B+C-D+E-F,\text{ oder }A+C+E-B-D-F\]
schreiben, oder wie man sonst diese sechs Buchstaben mit ihren Zeichen auf einander folgen lassen will. Auch wird diese Ausdrucksweise noch dadurch gerechtfertigt, dass, so wie der Ausdruck \NFolio{MB1}{609}\(AA\), geometrisch genommen, eine Linie gleich \(0\) bezeichnet, auch \(A-A\) in arithmetischem Sinne gleich \(0\) ist. In Uebereinstimmung mit der Natur der geometrischen Zusammensetzung lässt sich daher die von einem Puncte zu einem anderen zu ziehende gerade Linie, als durch welche der Unterschied zwischen der Lage der beiden Puncte bestimmt wird, im Calcul durch den \Sp{Unterschied der beiden Puncte} selbst ausdrücken.

Da ferner, eben so wie
\[AB+CD=AD+BC\Sic{172},\]
auch
\[a.AB+a.CD=a.AD+a.BC\Sic{173}\]
ist, so wird man auch, wenn in einer Formel Glieder mit numerischen Coefficienten, wie \(a.AB\), etc. vorkommen, statt derselben \(aA-aB\), etc. und daher statt
\[a.AB+c.CD+\ldots=l.LM \tag*{\emph{a})}\]
schreiben können:
\[aA-aB+cC-cD+\ldots=lL-lM \tag*{\emph{a}*)}\]
und jede Folgerung, welche man aus \emph{a}) allein, oder aus \emph{a}) in Verbindung mit noch anderen ihr ähnlichen Formeln, nach den in Nr. 5 bemerkten Regeln ziehen kann, ist dieselbe; und keine anderen wird man auch aus \emph{a}*) und den ihr ähnlichen Formeln ableiten können. Liegen z. B. vier Puncte \(A\), \(B\), \(C\), \(D\) so, dass
\[AB+2CD=2BC,\]
so wird man statt dessen
\[A-B+2C-2D=2B-2C\text{ oder }A+4C=3B+2D\]
schreiben, und daraus unter Anderen folgern können
\[4C-4B+B-A=2D-2A,\]
d. i.
\[4CB+BA=2DA.\]

Mit Formeln, wie \emph{a}*), wird es demnach gestattet sein, alle die arithmetischen Operationen vorzunehmen, bei welchen sie in Bezug auf die in ihnen enthaltenen Puncte von linearer Form bleiben; wobei noch der Vortheil stattfindet, dass man sich der Formeln, welche in geometrischer Bedeutung identisch sind, wie
\[AB+BC=AC,\]
nicht mehr zu erinnern braucht, indem solche in arithmetisch-identische \((A-B+B-C=A-C)\) übergehen.

8. Soll umgekehrt eine Formel, deren Glieder Producte aus Zahlen in Puncte sind, Sinn und Bedeutung haben, so muss die \NFolio{MB1}{610}Summe aller Zahlen auf der einen Seite des Gleichheitszeichens der Summe der Zahlen auf der anderen Seite gleich sein; d. h. die Formel muss auch dann noch richtig sein, wenn alle Puncte weggestrichen werden.

So wird z. B. zum Bestehen der Formel
\[\EqKey{or-eq-2447-1}aA+bB=cC \tag*{1)}\]
erfordert, dass \(a+b=c\) ist. In der That wird alsdann
\[aA-aC=bC-bB,\]
d. i.
\[a.AC=b.CB.\]
Haben aber, wie hierdurch angezeigt wird, die Linien \(AC\) und \(CB\) einerlei Richtung, und überdies den Punct \(C\) gemein, so liegt \(C\) mit \(A\) und \(B\) in einer Geraden. Die Formel \Go{or-eq-2447-1}{1)} drückt daher aus, dass \(A\), \(B\) und \(C\) in einer Geraden liegen, und dass sich dabei
\[AC:CB=b:a\]
verhält.

Damit die Formel
\[\EqKey{or-eq-2448-2}aA+bB+cC=dD \tag*{2)}\]
bestehe, muss \(a+b+c=d\) sein; woraus
\[aA-aD+bB-bD=cD-cC,\]
d. i.
\[a.AD+b.BD=c.DC\]
folgt. Da die aus \(a.AD\) und \(b.BD\) zusammengesetze\Sic{174} Linie offenbar in der durch \(AD\) und \(BD\) zu legenden Ebene enthalten, oder doch mit der Ebene \(ABD\) parallel sein muss, und die Linie die Richtung \(DC\) haben, also durch den Punct \(D\) der Ebene gehen soll, so wird durch \Go{or-eq-2448-2}{2)} ausgedrückt, dass \(A\), \(B\), \(C\) und \(D\) in einer Ebene liegen.

Dasselbe folgt auch daraus, dass, wenn man
\[aA+bB=(a+b)E \tag*{\(\alpha\))}\]
und daher
\[(a+b)E+cC=(a+b+c)D \tag*{\(\beta\))}\]
setzt, \(E\) mit \(A\) und \(B\), und \(D\) mit \(E\) und \(C\) in einer Geraden liegt, also \(AB\) und \(CD\) sich in einem Puncte \(E\) schneiden. Dabei verhält sich
\[AE:EB=b:a\text{ und }ED:DC=c:a+b. \tag*{\(\gamma\))}\]

Mit diesen Proportionen lässt sich, wenn die Puncte \(A\), \(B\), \(C\) und die Verhältnisse zwischen \(a\), \(b\), \(c\) gegeben sind, der Punct \(D\) bestimmen. Die linke Seite der Gleichung \Go{or-eq-2448-2}{2)} wird hiernach der \Sp{Ausdruck des Punctes} \(D\) genannt, der auf der rechten Seite \NFolio{MB1}{611}steht. Eben so ist in \Go{or-eq-2447-1}{1)} \(aA+bB\) der Ausdruck von \(C\). Umgekehrt hat jeder mit \(A\) und \(B\) in einer Geraden liegende Punct einen Ausdruck von der Form 1), und jeder mit \(A\), \(B\) und \(C\) in einer Ebene liegende Punct einen Ausdruck von der Form 2).

In dem besonderen Falle, wenn in \Go{or-eq-2448-2}{2)} \(a+b=0\), also \(b=-a\) ist, muss \(d=c\) sein. Aus \Go{or-eq-2448-2}{2)} wird alsdann:
\[aA-aB=cD-cC,\]
also
\[a.AB=c.DC,\]
d. h. die Linien \(AB\) und \(DC\) sind einander parallel und verhalten sich wie \(c\) und \(a\). Zu demselben Resultate gelangt man auch durch die Proportion \(\gamma\)), welche, wenn \(b=-a\) ist,
\[AE:BE=1:1\]
giebt. Dieses ist aber, so lange \(A\) und \(B\) zwei verschiedene Puncte sein sollen, nicht anders möglich, als wenn \(E\), oder der Durchschnitt von \(CD\) mit \(AB\), unendlich entfernt liegt. Bemerken wir daher noch, dass \(aA-aB\) oder \(A-B\), als Ausdruck eines Punctes genommen, einen in der Richtung \(AB\) unendlich entfernten Punct ausdrückt.

In dem Falle, wenn in der Gleichung \Go{or-eq-2448-2}{2)} die Summe
\[a+b+c=0\]
ist, wird \(D\) zufolge \(\beta\)) ein unendlich entfernter Punct in der Geraden \(EC\), also ein in der Ebene \(ABC\) nach einer bestimmten Richtung unendlich weit liegender Punct.

Aehnlicherweise zeigt sich, dass, wenn \(A\), \(B\), \(C\), \(D\) nicht in einer Ebene liegen, und
\[\EqKey{or-eq-2453-3}aA+bB+cC+dD=(a+b+c+d)E \tag*{3)}\]
gesetzt wird, \(E\) ein durch die Lage von \(A\), \(B\), \(C\), \(D\) und durch die Verhältnisse zwischen \(a\), \(b\), \(c\), \(d\) unzweideutig bestimmter Punct im Raume ist; dass, wenn \(a+b+c+d=0\) ist, \(E\) unendlich entfernt nach einer bestimmten Richtung liegt, und dass umgekehrt jeder Punct im Raume durch einen Ausdruck von der Form 3) dargestellt werden kann.

9. Die Rechnung mit Formeln der Art, wie \Go{or-eq-2447-1}{1)}, \Go{or-eq-2448-2}{2)}, \Go{or-eq-2453-3}{3)}, ist es nun, die ich in meiner Schrift vom Jahre 1827 die \Sp{barycentrische} genannt habe. Offenbar ist die gegenwärtige Herleitung dieser Formeln einfacher, als die in jener Schrift gegebene, indem dort ihre Erklärung noch ein System fremdartiger Hülfslinien erforderte. Es wurde nämlich die Formel
\[aA+bB+cC+\ldots=(a+b+c+\ldots)S \tag*{\(\alpha\))}\] \NFolio{MB1}{612}als der abgekürzte Ausdruck der Gleichung
\[a.AA'+b.BB'+c.CC'+\ldots=(a+b+c+\ldots)SS' \tag*{\(\beta\))}\]
angesehen, wo \(A'\), \(B'\), \(C'\), \(\ldots\) und \(S'\) die Durchschnitte einer beliebig gelegten Ebene \(\varepsilon\) mit Linien waren, die man durch \(A\), \(B\), \(C\), \(\ldots\) und \(S\) parallel mit einer willkürlichen die \(\varepsilon\) schneidenden Richtung \(l\) gelegt hatte\Fn{Die Gleichung \(\beta\)) kann aus der Formel \(\alpha\)) auch sehr leicht mittelst der hier zum Grunde gelegten Principien hergeleitet werden. Es ist nämlich die Formel \(\alpha\)) gleichbedeutend mit \[a.AS+b.BS+c.CS+\ldots=0,\] oder, da \[AS=AA'+A'S'+S'S,\] etc. ist, gleichbedeutend mit \[a(AA'+A'S'+S'S)+b(BB'+B'S'+S'S)+\ldots=0,\] oder mit \[TU+VW=0,\] wenn man \[\begin{gathered}a(AA'+S'S)+b(BB'+S'S)+\ldots=TU,\\a.A'S'+b.B'S'+\ldots=VW\end{gathered}\] setzt. Da aber \(AA'\), \(BB'\), \(\ldots\) und \(SS'\) sämmtlich mit der Linie \(l\) parallel sind, und \(A'S'\), \(B'S'\), \(\ldots\) in der Ebene \(\varepsilon\) liegen, so muss auch \(TU\) mit \(l\), und \(VW\) mit \(\varepsilon\) parallel sein; \(VW\) kann daher nicht mit \(l\) oder \(TU\) parallel sein, weil \(l\) und \(\varepsilon\) sich schneiden sollen. Mithin kann die geometrische Summe von \(TU\) und \(VW\) nicht anders Null sein, als wenn jede dieser Linien einzeln Null ist. Dies giebt die Formeln \[a(AA'+S'S)+b(BB'+S'S)+\ldots=0\] und \[a.A'S'+b.B'S'+\ldots=0,\] von denen die erstere einerlei mit der zu beweisenden \(\beta\)) ist, die letztere aber anzeigt, dass, wenn die geometrische Summe mehrerer Linien Null ist, auch die geometrische Summe der Projectionen dieser Linien auf eine beliebige Ebene durch Parallelen mit einer beliebigen Geraden Null ist.}.

Von der anderen Seite kann freilich nicht geleugnet werden, dass bei einer solchen Erklärung jedes Glied der Formel eine mathematische Bedeutung erhält, während bei der hier gegebenen Darstellung die einzelnen Glieder nicht als wirkliche Grössen, sondern nur, ich möchte sagen, durch ein Spiel des Calculs zum Vorschein kommen. Wie dem aber auch sein mag, so dürfte doch das hier über die geometrische Addition Gesagte, und der innige Zusammenhang, in welchem diese Lehre mit der barycentrischen Rechnung steht, einer Mittheilung nicht ganz unwerth gewesen sein.

\selectlanguage{german}\frenchspacing
\UnitStart{16}{No. 16}{16. Die Grassmann’sche Lehre von Punctgrössen und den davon abhängenden Grössenformen (1847)}
\Source{\emph{Anhang zu Grassmann’s Geometrische Analyse} (1847). \emph{Gesammelte Werke}~I (1885), pp.~613--633}
\PaperTitle{\NFolio{MB1}{613}Die Grassmann'sche Lehre von Punctgrössen und den davon abhängenden Grössenformen.}
\Center{[Anhang zu H. \Sp{Grassmann}'s »geometrische Analyse geknüpft an die von \Sp{Leibniz} erfundene geometrische Characteristik«, enthalten in den Preisschriften gekrönt und herausgegeben von der Fürstlich Jablonowski'schen Gesellschaft zu Leipzig 1847.]}
\NFolio{MB1}{615}Das Studium der voranstehenden Abhandlung des Herrn \Sp{Grassmann} und besonders des letzteren Theils derselben dürfte, ungeachtet des nicht zu verkennenden Strebens ihres Verfassers nach Klarheit, dennoch mit einigen Schwierigkeiten verknüpft sein, welche daraus hervorgehen, dass der Verfasser seine neue geometrische Analysis auf eine Weise zu begründen sucht, welche dem bisher bei mathematischen Betrachtungen gewohnten Gange ziemlich fern liegt, und dass er nach Analogien mit arithmetischen Operationen Objecte als Grössen behandelt, die an sich keine Grössen sind, und von denen man sich zum Theil keine Vorstellung bilden kann. Da gleichwohl diese neue Analysis wegen der Einfachheit, mit welcher sich geometrische Untersuchungen durch sie führen lassen, alle Aufmerksamkeit zu verdienen scheint, so habe ich es im Folgenden versucht, sie auf eine dem Geiste der Geometrie entsprechendere und damit, wie ich hoffe, leichter fassliche Weise zu begründen und zu zeigen, wie jene Scheingrössen als abgekürzte Ausdrücke wirklicher Grössen angesehen werden können. Uebrigens habe ich meinen Aufsatz nicht in der Form eines Commentars, sondern als eine selbständige Abhandlung abgefasst, so dass er Jedem auch noch vor Lesung des Vorhergehenden verständlich sein wird. --- Die von Herrn \Sp{Grassmann} eingeführten Benennungen habe ich unverändert beibehalten, sowie ich auch bei rein mathematischen Entwickelungen dieses Geometers von seinem Gange nicht wesentlich abgewichen bin. Was sonst noch von mir hinzugefügt worden, ist nicht von dem Belange, um hier besonders darauf aufmerksam zu machen.

\SecKey{16-s1}§. 1. Unter \Sp{Linien} sollen im Folgenden stets nur gerade Linien verstanden werden.

Von zwei Linien \(AB\) und \(CD\), welche entweder einander parallel, oder Theile einer und derselben Geraden sind, sagt man, dass sie \Sp{einerlei (entgegengesetzte) Richtungen} haben, wenn, \NFolio{MB1}{616}nachdem die eine Linie, es sei \(CD\), parallel mit sich bis zum Zusammenfallen ihres Anfangspunctes \(C\) mit dem Anfangspuncte \(A\) der anderen fortbewegt worden, die Endpuncte \(B\) und \(D\) beider Linien auf einerlei Seite (auf entgegengesetzten Seiten) des jetzt gemeinsamen Anfangspunctes liegen.

Durch das zwischen die Ausdrücke zweier Linien gesetzte Gleichheitszeichen, z. B. durch
\[AB=CD,\]
soll hier \Sp{stets} angezeigt werden, dass die Linien \(AB\) und \(CD\) nicht nur von gleicher Länge sind, \Sp{sondern auch einerlei Richtung haben}. Eben so verstehe man unter der Formel
\[CD=\alpha AB,\]
in welcher \(\alpha\) einen numerischen Coefficienten bedeutet, dass die absoluten Längen von \(AB\) und \(CD\) sich wie \(1\) und \(\alpha\) verhalten, und dass \(CD\) mit \(AB\) einerlei Richtung oder die entgegengesetzte hat, je nachdem \(\alpha\) positiv oder negativ ist. Hiernach ist immer
\[BA=-1.AB,\]
statt dessen der Kürze willen \(-AB\) geschrieben wird.

\ShortRule
\Head{\HeadMark{16-h2462}{Geometrische Addition der Linien}Geometrische Addition der Linien.}
\SecKey{16-s2}§. 2. Sind zwei oder mehrere Linien \(AB\), \(CD\), \(EF\) ihrer Länge und Richtung nach gegeben, und macht man, von einem beliebigen Puncte \(O\) ausgehend,
\[OP=AB,\quad PQ=CD,\quad QR=EF,\]
so heisst die gerade Linie \(OR\), deren Anfangs- und Endpunct der Anfangs- und Endpunct der durch die vollführte Operation entstandenen gebrochenen Linie \(OPQR\) sind, \Sp{die geometrische Summe} der Linien \(AB\), \(CD\), \(EF\), und die Operation selbst \Sp{geometrische Addition}. Auf gleiche Art wird \(SV\) als die Summe der mit Coefficienten versehenen Linien \(\alpha AB\), \(\gamma CD\), \(\varepsilon EF\) gefunden, wenn man, von einem beliebigen Puncte \(S\) ausgehend,
\[ST=\alpha AB,\quad TU=\gamma CD,\quad UV=\varepsilon EF\]
macht. --- Fällt der Endpunct der gebrochenen Linie \(OPQR\) oder \(STUV\) mit ihrem Anfangspuncte zusammen, und entsteht daher ein geschlossenes Vieleck, so ist die Summe gleich \(0\).

Es lässt sich leicht zeigen, dass die Länge und die Richtung der Linie, welche die Summe ausdrückt, sowohl vom Orte des Ausgangspunctes \(O\) oder \(S\), als von der Ordnung, in welcher die zu \NFolio{MB1}{617}addirenden Linien nach und nach an einander gesetzt werden, unabhängig sind, und mithin bloss von den Längen und Richtungen der letzteren Linien abhängen.

\Sp{Zusatz}. Ist eine Linie \(OR\) die geometrische Summe mehrerer anderer Linien \(AB\), \(CD\), \(EF\), und werden alle diese Linien durch Parallelebenen auf eine Gerade projicirt, so ist die Projection der ersteren \(OR\) die algebraische Summe der Projectionen der anderen Linien. Dies erhellet sogleich daraus, dass, wenn man, um \(OR\) zu finden, wie vorhin,
\[OP=AB,\quad PQ=CD,\quad QR=EF\]
macht und \(OP\), \(PQ\), \(QR\) ebenfalls projicirt, von zwei einander gleichen und gleichgerichteten Linien, wie \(AB\) und \(OP\), auch die Projectionen einander gleich und gleichgerichtet sind, und dass die Projection von \(OR\) der algebraischen Summe der Projectionen von \(OP\), \(PQ\), \(QR\) gleich ist.

\SecKey{16-s3}§. 3. Dass \(SV\) die geometrische Summe von \(\alpha AB\), \(\gamma CD\), \(\varepsilon EF\) ist, werde ausgedrückt durch die Gleichung
\[SV=\alpha AB+\gamma CD+\varepsilon EF.\]

Eben so bedeute die Gleichung
\[\alpha AB+\gamma CD-\varepsilon EF=\varkappa KL-\mu MN,\]
dass die zwei Linien, welche die Summen von \(\alpha AB\), \(\gamma CD\), \(-\varepsilon EF\) und von \(\varkappa KL\), \(-\mu MN\) darstellen, von gleicher Länge und einerlei Richtung sind.

Aus der Natur der geometrischen Zusammensetzung geht hervor, dass man Gleichungen dieser Art ganz wie algebraische behandeln kann, dafern sie nur hinsichtlich der in ihnen vorkommenden Linien von linearer Form bleiben; dass man daher Glieder von der einen Seite des Gleichheitszeichens auf die andere mit entgegengesetzten Vorzeichen setzen, alle Glieder mit derselben Zahl multipliciren oder dividiren, und zwei oder mehrere solcher Gleichungen zu einander addiren, oder die eine von der anderen \Sp{subtrahiren}, d. i. mit veränderten Vorzeichen zu der anderen addiren, kann.

\SecKey{16-s4}§. 4. Wenn von den zu addirenden Linien der Anfangspunct der zweiten und jeder folgenden mit dem Endpuncte der jedesmal vorhergehenden zusammenfällt, und sie daher schon an sich eine gebrochene Linie bilden, wie z. B. die Linien \(AB\), \(BC\), \(CD\), so wird die nach \Go{or-16-s2}{§. 2} zu vollziehende Operation überflüssig. Man hat dann geradezu
\[AB+BC=AC,\quad AB+BC+CD=AD,\] \NFolio{MB1}{618}also auch
\[AB+BC+CA=0,\quad AC=AB-CB=BC-BA,\]
u. s. w., Gleichungen, welche gelten, wie auch die Puncte \(A\), \(B\), \(C\), \(D\) im Raume liegen mögen. Vergl. meine »Elemente der Mechanik des Himmels,« \GoV{IV}{or-1-s1}{§§. 1} und \GoV{IV}{or-1-s2}{2}, und einen Aufsatz von mir in Crelle's Journal für Mathematik, Band 28, Seite 1.

\ShortRule
\Head{\HeadMark{16-h2471}{Innere Multiplication der Linien}Innere Multiplication der Linien.}
\SecKey{16-s5}§. 5. Unter dem Producte zweier Linien wird hier, wie gewöhnlich, die Zahl von Flächeneinheiten verstanden, welche sich ergiebt, wenn man, nach Festsetzung einer gewissen Linie als Längeneinheit und des über dieser Linie zu construirenden Quadrats als Flächeneinheit, die zwei Zahlen in einander multiplicirt, nach welchen die zwei ersteren Linien von der Längeneinheit gemessen werden.

Das Product zweier Linien \(AB\) und \(CD\), multiplicirt mit dem Cosinus des Winkels, den die Richtungen der beiden Linien mit einander machen, heisst das \Sp{innere Product der beiden Linien}\Fn{Das Product einer Linie \(a\) in eine andere \(b\), multiplicirt mit dem Sinus des Winkels \(a^{\wedge}b\), wird das \Sp{äussere Product} von \(a\) in \(b\) genannt (\Sp{Grassmann}'s Ausdehnungslehre 1844 §. 38). Weil \[\sin b^{\wedge}a=-\sin a^{\wedge}b,\] so sind die äusseren Producte von \(a\) in \(b\) und von \(b\) in \(a\) einander gleich, aber entgegengesetzt, während, weil \[\cos b^{\wedge}a=\cos a^{\wedge}b,\] der Werth eines inneren Productes bei Vertauschung seiner Factoren auch dem Zeichen nach ungeändert bleibt.} und wird ausgedrückt durch
\[AB\times CD,\]
oder, was dasselbe sagt: das innere Product zweier Linien \(AB\) und \(CD\) ist gleich dem Producte aus der einen Linie in die auf sie rechtwinkelig projicirte andere Linie, also gleich dem Producte der Linien \(AB\) und \(C'D'\), wenn \(C'\) und \(D'\) die rechtwinkeligen Projectionen der Puncte \(C\) und \(D\) auf die Linie \(AB\) oder deren Verlängerung sind; und dieses Product ist positiv oder negativ zu nehmen, je nachdem \(AB\) und \(C'D'\) einerlei oder entgegengesetzte Richtungen haben.

\SecKey{16-s6}\NFolio{MB1}{619}§. 6. Da das innere Product zweier Linien bloss von den Längen der letzteren und dem Winkel ihrer Richtungen abhängt, so bleibt es ungeändert, wenn statt einer der beiden Linien, oder statt beider, andere gesetzt werden, welche mit ihnen von gleicher Länge und einerlei Richtung sind. Ist daher \(AB=EF\) und \(CD=GH\), so ist auch \(AB\times CD=EF\times GH\). Aus gleichem Grunde erhellet, dass
\[\alpha(AB\times CD)=\alpha AB\times CD=AB\times\alpha CD\]
ist.

\SecKey{16-s7}§. 7. Aus dem Begriffe des inneren Productes folgt ferner, dass, wenn wir uns von zwei Linien die Längen constant, ihre gegenseitige Neigung aber veränderlich denken, ihr inneres Product null wird, wenn die eine Linie mit der anderen einen rechten Winkel macht; dass es dagegen seinen grössten positiven (negativen) Werth erhält, wenn die Linien einerlei (entgegengesetzte) Richtungen haben, und dass dieser Werth, abgesehen vom Zeichen, dem Producte der Linien selbst gleich ist. --- Das innere Product zweier Linien von gleicher Länge und einerlei Richtung ist das Quadrat der einen oder der anderen Linie, welches man wie gewöhnlich durch den an den Linienausdruck rechts oben angesetzten Exponenten \(2\) bezeichne.

\SecKey{16-s8}§. 8. Bedeuten \(a\), \(b\), \(f\) drei Linien von beliebiger Länge und Richtung, und sei \(a+b=c\). Nach \Go{or-16-s2}{§. 2} Zusatz ist alsdann die Projection von \(c\) auf eine beliebige Gerade der algebraischen Summe der Projectionen von \(a\) und \(b\) auf dieselbe Gerade gleich. Man hat daher, wenn man \(a\), \(b\) und \(c\) auf \(f\) rechtwinkelig projicirt, die algebraische Gleichung
\[c\cos f^{\wedge}c=a\cos f^{\wedge}a+b\cos f^{\wedge}b,\]
also auch
\[fc\cos f^{\wedge}c=fa\cos f^{\wedge}a+fb\cos f^{\wedge}b.\]
Statt \(fc\cos f^{\wedge}c\) kann man aber schreiben \(f\times c\), \(=f\times(a+b)\); statt \(fa\cos f^{\wedge}a\), \(f\times a\), u. s. w.; mithin ist
\[f\times(a+b)=f\times a+f\times b,\]
in welcher Gleichung das Pluszeichen zur Linken die in \Go{or-16-s3}{§. 3} angegebene geometrische Bedeutung, das Pluszeichen zur Rechten aber, so wie auch das Gleichheitszeichen, die gewöhnliche arithmetische hat. --- Ueberhaupt ist, wie man hier noch bemerken mag, die Bedeutung des Gleichheitszeichens bei Gleichungen zwischen inneren Producten von der gewöhnlichen nicht verschieden; denn es zeigt die Gleichheit der zu beiden Seiten stehenden Zahlen von Flächeneinheiten an, während es bei Gleichungen, deren Glieder bloss \NFolio{MB1}{620}Linien sind, sich noch auf die Richtung bezieht. So ist z. B., wenn die zwei Linien \(a\) und \(b\) gleich lang sind, nur dann \(a=b\), wenn sie auch einerlei Richtungen haben; dagegen immer \(a^{2}=b^{2}\), welches auch ihre Richtungen sein mögen.

Kommt zu den obigen drei Linien \(a\), \(b\), \(f\) eine vierte \(g\) hinzu, so hat man gleicherweise:
\[\begin{gathered}(f+g)\times(a+b)=(f+g)a+(f+g)b\Sic{175}\\=f\times a+g\times a+f\times b+g\times b,\end{gathered}\]
und eben so lassen sich Producte aus Summen noch mehrerer Linien ganz nach den Regeln der Arithmetik in Partialproducte zerlegen; oder, was dasselbe ausdrückt: \emph{die Rechnung mit beliebig gerichteten Linien wird nicht allein bei ihrer geometrischen Addition, sondern auch bei ihrer inneren Multiplication vollkommen so geführt, als ob alle Linien in einer und derselben Geraden enthalten wären.}

Um ein ganz einfaches Beispiel hinzuzufügen, so hat man, wenn \(a+b=c\) gesetzt wird: \(a^{2}+2a\times b+b^{2}=c^{2}\). Stehen dabei \(a\) und \(b\) rechtwinklig auf einander, so wird \(a\times b=0\), und damit \(a^{2}+b^{2}=c^{2}\), wodurch, wie man sogleich wahrnimmt, der Pythagoreische Lehrsatz bewiesen ist.

\ShortRule
\Head{\HeadMark{16-h2480}{Von Punctgrössen und Grössen erster Stufe überhaupt}Von Punctgrössen und Grössen erster Stufe überhaupt.}
\SecKey{16-s9}§. 9. Wenn in einer Gleichung zwischen Linien zwei oder mehrere derselben einen gemeinschaftlichen Anfangspunct haben, und wenn die Gleichung die Eigenthümlichkeit besitzt, dass sie gültig bleibt, wo auch der gemeinsame Anfangspunct angenommen werden mag, während die Endpuncte dieser Linien und die Anfangs- und Endpuncte der übrigen Linien bestimmte Puncte sind, so werden erstere Linien \Sp{Punctgrössen}, und ihre bestimmten Endpuncte die \Sp{Oerter} der Punctgrössen genannt. --- Der gemeinsame, aber unbestimmt bleibende Anfangspunct der Punctgrössen soll hier immer mit \(X\) bezeichnet werden.

Linien von bestimmter Länge und Richtung heissen \Sp{Strecken}. So ist z. B., wo auch \(X\) liegen mag,
\[XB-XA=AB,\]
d. h. die Differenz zweier Punctgrössen, deren Oerter \(B\) und \(A\) sind, ist einer der Linie \(AB\) gleichen und gleichgerichteten Strecke gleich.

Ist ferner \(C\) der Mittelpunct von \(AB\), so hat man für jeden Ort von \(X\):
\[XC-XA=AC=CB=XB-XC,\] \NFolio{MB1}{621}und daher
\[XA+XB=2XC,\]
d. h. die Summe zweier Punctgrössen ist dem Doppelten einer Punctgrösse gleich, deren Ort der Mittelpunct zwischen den Oertern der ersteren ist.

Bei der Rechnung mit Punctgrössen kann man der Kürze willen den den gemeinschaftlichen Anfangspunct dieser Linien bezeichnenden Buchstaben \(X\) überall weglassen und daher statt der vorigen zwei Gleichungen auch schreiben:
\[B-A=AB,\quad A+B=2C.\]
Doch werde ich im Folgenden, wo bloss die Theorie der Punctgrössen aufgestellt, und keine Anwendungen dieser Theorie gegeben werden sollen, von dieser abgekürzten Schreibart keinen Gebrauch machen.

\SecKey{16-s10}§. 10. In den Gleichungen, mit denen wir uns gegenwärtig beschäftigen, ist entweder jedes Glied eine \Sp{Grösse erster Stufe}, d. i. eine Linie, oder jedes Glied eine \Sp{Grösse zweiter Stufe}, d. i. ein inneres Product zweier Linien. Hiernach, und weil jede Linie entweder eine Strecke oder eine Punctgrösse ist, wird die allgemeine Form einer Gleichung der ersten Art sein:
\[\EqKey{or-eq-2485-1}k+\alpha XA+\alpha'XA'+\ldots=0. \tag*{1)}\]
Hierin bezeichnet nämlich \(k\) die Summe aller der Glieder, welche Strecken sind, eine Summe, die nach dem, was über die Addition von Linien gesagt worden, ebenfalls eine Strecke, oder auch null ist. Die folgenden Glieder sind Punctgrösssen\Sic{176}, mit den numerischen Coefficienten oder \Sp{Gewichten} \(\alpha\), \(\alpha'\), \(\ldots\) begleitet, statt deren Summe mit Anwendung des Summationszeichens kurz \(\sum\alpha XA\) geschrieben werde.

Suchen wir nun zuerst die zum Bestehen einer solchen Gleichung nothwendigen und hinreichenden Bedingungen zu ermitteln. Man hat, wo auch der Punct \(O\) liegen mag:
\[XA=OA-OX,\quad XA'=OA'-OX,\]
u. s. w., und es kann daher statt \Go{or-eq-2485-1}{1)} auch geschrieben werden:
\[\EqKey{or-eq-2486-2}k+\sum\alpha(OA-OX)=0, \tag*{2)}\]
d. i.
\[k+\sum\alpha OA-\sum\alpha OX=0.\]

Bedeute nun \(O\) einen willkürlich bestimmten Punct. Weil die mit \Go{or-eq-2485-1}{1)} identische Gleichung \Go{or-eq-2486-2}{2)} für jeden Ort von \(X\), also auch, \NFolio{MB1}{622}wenn \(X\) mit \(O\) zusammenfällt, bestehen muss, so hat man als erste nothwendige Bedingung die Gleichung:
\[k+\sum\alpha OA=0.\]

Hieraus, in Verbindung mit \Go{or-eq-2486-2}{2)}, folgt, wenn \(X\) mit \(O\) nicht zusammenfällt:
\[\sum\alpha OX=0,\]
mithin \(\sum\alpha=0\).

Die nothwendigen und, wie man sieht, zugleich hinreichenden Bedingungen für das Bestehen der Gleichung \Go{or-eq-2485-1}{1)} sind daher: erstens dass sie besteht, wenn statt \(X\) ein bestimmter Punct \(O\) gesetzt wird, und zweitens dass die Gewichtssumme der Punctgrössen null ist.

Zum deutlicheren Verständniss des bei dieser Untersuchung befolgten Weges denke man sich (\Go{or-16-s8}{§. 8}) alle Strecken, deren Summe \(k\) ist, und die Puncte \(X\), \(A\), \(A'\), \(\ldots\) insgesammt in einer Geraden liegend, und den eingeführten Hülfspunct \(O\) als Anfangspunct der Geraden. Alsdann sind \(OX\), \(OA\), \(OA'\), \(\ldots\) die Abscissen der Puncte \(X\), \(A\), \(A'\), \(\ldots\), welche Abscissen man gleich \(x\), \(a\), \(a'\), \(\ldots\) setze. Dadurch verwandelt sich 2) in die algebraische Gleichung
\[k+\sum\alpha(a-x)=0,\]
d. i. in
\[\mathrm{M}-\mu x=0,\]
wo
\[\mathrm{M}=k+\sum\alpha a\text{ und }\mu=\sum\alpha;\]
und diese Gleichung wird für jeden Werth von \(x\), mithin 2) oder \Go{or-eq-2485-1}{1)} für jeden Ort von \(X\) richtig sein, wenn --- übereinstimmend mit dem Vorigen --- jede der beiden Grössen \(\mathrm{M}\) und \(\mu\) für sich null ist.

\SecKey{16-s11}§. 11. Wie vorhin bemerkt worden, ist eine Summe von Strecken immer auf eine einzige Strecke reducirbar. Untersuchen wir jetzt die einfachste Form, auf welche eine Summe von Punctgrössen \(\sum\alpha XA\) reducirt werden kann. --- Es wird diese Summe, wenn wir, wie vorhin, den willkürlich zu bestimmenden Punct \(O\) einführen,
\[=\sum\alpha(OA-OX)=\sum\alpha OA-\mu OX,\]
wo \(\mu=\sum\alpha\). Ist daher erstens die Gewichtssumme \(\mu=0\), so wird
\[\sum\alpha XA=\sum\alpha OA\]
gleich einer von \(X\) (und eben so auch von \(O\)) unabhängigen Summe von Linien gleich einer Strecke, welche auch gleich \(0\) sein kann.

Ist zweitens die Gewichtssumme \(\mu\) nicht gleich \(0\), so setze man an \(O\) eine Linie
\[OM=\frac{1}{\mu}\sum\alpha OA.\] \NFolio{MB1}{623}Hiermit wird \(\sum\alpha OA=\mu OM\), und folglich
\[\sum\alpha XA=\mu OM-\mu OX=\mu XM\]
gleich einer Punctgrösse, deren Gewicht \(\mu\) die Gewichtssumme der zu addirenden Punctgrössen, und deren Ort \(M\), ebenso wie von \(X\), auch von \(O\) selbst unabhängig ist; es ist der \Sp{Schwerpunct} der in den Puncten \(A\), \(A'\), \(\ldots\) angebrachten Gewichte \(\alpha\), \(\alpha'\), \(\ldots\)

Eine Summe von Punctgrössen ist demnach entweder gleich \(0\), oder gleich einer Strecke, oder gleich einer Punctgrösse; und zwar tritt der erste, oder der zweite Fall ein, wenn die Gewichtssumme der Punctgrössen gleich \(0\), der dritte, wenn sie nicht gleich \(0\) ist.

Wir können daher noch umgekehrt schliessen, dass, jenachdem eine Summe von Punctgrössen auf eine Strecke, welche auch null sein kann, oder auf eine Punctgrösse reducirbar ist, die Gewichtssumme der ersteren entweder null, oder nicht null ist.

\SecKey{16-s12}§. 12. Die Summe einer Strecke \(KL\) und einer Punctgrösse \(\mu XM\) lässt sich immer auf eine Punctgrösse reduciren, deren Gewicht dem Gewichte \(\mu\) der ersteren Punctgrösse gleich ist. Denn setzt man an \(M\) eine Linie \(MN=\frac{1}{\mu}KL\), so wird
\[KL+\mu XM=\mu XM+\mu MN=\mu XN.\]
Durch Verbindung dieses Satzes mit den im vorigen §. erhaltenen Resultaten ziehen wir noch den Schluss, dass ebenso, wie eine Summe von Punctgrössen allein, so auch eine Summe von Strecken und Punctgrössen, also eine Summe von Grössen erster Stufe überhaupt, jenachdem die Gewichtssumme der Punctgrössen null, oder nicht null ist, auf eine Strecke, oder auf eine Punctgrösse mit einem jener Gewichtssumme gleichen Gewichte reducirbar ist. Auch folgt dasselbe schon daraus, dass eine Strecke sich als eine Summe zweier Punctgrössen, deren Gewichtssumme null ist, ausdrücken lässt, wie
\[\alpha KL=\alpha XL-\alpha XK,\]
und dass man daher eine Summe von Strecken und Punctgrössen als eine Summe von Punctgrössen allein darstellen kann, deren Gewichtssumme von der der Punctgrössen in der ersteren Summe nicht verschieden ist.

\NFolio{MB1}{624}\Head{\HeadMark{16-h2496}{Von Grössen zweiter Stufe}Von Grössen zweiter Stufe.}
\SecKey{16-s13}§. 13. Eine Grösse zweiter Stufe, d. i. ein inneres Product zweier Linien (\Go{or-16-s10}{§. 10}), ist entweder ein inneres Product zweier Strecken, also eine bestimmte Zahl von Flächeneinheiten, oder ein inneres Product aus einer Strecke in eine Punctgrösse, wie \(AB\times XC\), oder ein inneres Product zweier Punctgrössen, wie \(XA\times XB\). Es ist aber (\Go{or-16-s8}{§. 8})
\[AB\times XC=\frac{1}{4}(XC+AB)^{2}-\frac{1}{4}(XC-AB)^{2},\]
und wenn man an \(C\) zwei Linien \(CE=AB\) und \(CD=-AB=BA\) setzt, so dass \(C\) der Mittelpunct einer mit \(AB\) gleichgerichteten und doppelt so langen Linie \(DE\) wird:
\[AB\times XC=\frac{1}{4}(XC+CE)^{2}-\frac{1}{4}(XC+CD)^{2}=\frac{1}{4}XE^{2}-\frac{1}{4}XD^{2}.\]
Ferner ist:
\[XA\times XB=\frac{1}{4}(XA+XB)^{2}-\frac{1}{4}(XB-XA)^{2}=XM^{2}-\frac{1}{4}AB^{2},\]
wenn \(M\) den Mittelpunct von \(AB\) bezeichnet (\Go{or-16-s9}{§. 9}).

Man ersieht hieraus, wie eine Summe von Grössen zweiter Stufe stets als eine Summe von inneren Streckenproducten und von Quadraten von Punctgrössen darstellbar ist.

\SecKey{16-s14}§. 14. Hiernach, --- und weil einer Summe von inneren Streckenproducten, als einer Summe von Zahlen von Flächeneinheiten, ein einziges inneres Streckenproduct substituirt werden kann, --- wird eine Gleichung, in welcher jedes Glied eine Grösse zweiter Stufe ist, stets unter die Form
\[\EqKey{or-eq-2499-1}\Delta+\sum\alpha XA^{2}=0 \tag*{1)}\]
gebracht werden können, wo \(\Delta\) ein inneres Streckenproduct bedeutet. Um die Bedingungen für die Richtigkeit einer solchen Gleichung zu finden, wollen wir, wie in \Go{or-16-s10}{§. 10} bei Gleichungen erster Stufe, den willkürlich zu bestimmenden Punct \(O\) einführen und \(OA-OX\) statt \(XA\) schreiben; hierdurch wird die Gleichung:
\[\Delta+\sum\alpha OA^{2}-2(\sum\alpha OA)\times OX+\sum\alpha OX^{2}=0.\]

Soll diese für jeden Ort von \(X\) Gültigkeit haben, so muss sie erstens noch bestehen, wenn \(X\) mit \(O\) zusammenfällt; es muss folglich sein
\[\Delta+\sum\alpha OA^{2}=0,\]
und nächstdem
\[\EqKey{or-eq-2500-2}2(\sum\alpha OA)\times OX-\sum\alpha OX^{2}=0. \tag*{2)}\]

\NFolio{MB1}{625}Aus letzterer Gleichung können wir aber hier nicht, wie in der Algebra, schliessen, dass von den zwei Factoren des zur Linken Stehenden
\[2(\sum\alpha OA)-\sum\alpha OX\text{ und }OX\]
wenigstens einer null sein müsse, indem das innere Product aus ihnen auch dann null ist, wenn die zwei Linien, welche sie ausdrücken, einen rechten Winkel mit einander machen (\Go{or-16-s7}{§. 7}). Um dieser Zweideutigkeit auszuweichen, wollen wir den Ort von \(X\) dergestalt wählen, dass die Linie \(OX\) auf der Strecke \(\sum\alpha OA\), falls diese nicht null sein sollte, perpendicular steht. Hierdurch wird in \Go{or-eq-2500-2}{2)} das erste Glied zur Linken gleich \(0\), und es muss, damit diese Gleichung auch für einen also gewählten Ort von \(X\) richtig bleibe, \(\sum\alpha OX^{2}=0\), folglich jedenfalls \(\sum\alpha=0\) sein. Sie selbst reducirt sich damit auf
\[2(\sum\alpha OA)\times OX=0,\]
eine Gleichung, welche für jeden Ort von \(X\) nur dann und dann immer besteht, wenn \(\sum\alpha OA=0\) ist.

Die nothwendigen und hinreichenden Bedingungen für die Richtigkeit von \Go{or-eq-2499-1}{1)} sind demnach:
\[\Delta+\sum\alpha OA^{2}=0, \tag*{\emph{a})}\]
\[\sum\alpha=0, \tag*{\emph{b})}\]
\[\sum\alpha OA=0. \tag*{\emph{c})}\]
Statt \emph{b}) und \emph{c}) kann man aber die einzige Gleichung
\[\sum\alpha XA=0\]
setzen, als für deren Richtigkeit \emph{b}) und \emph{c}) die nothwendigen und hinreichenden Bedingungen sind (\Go{or-16-s10}{§. 10}).

Die Bedingungen für die Richtigkeit der Gleichung \Go{or-eq-2499-1}{1)} sind daher \Sp{erstens} die Gleichung \emph{a}) oder die Bedingung, dass \Go{or-eq-2499-1}{1)} noch besteht, wenn für \(X\) ein bestimmter Punct gesetzt wird; und \Sp{zweitens}, dass die Summe \(\sum\alpha XA\), welche die \Sp{Mittelgrösse} von \(\Delta+\sum\alpha XA^{2}\) genannt wird, null ist.

\SecKey{16-s15}§. 15. Ehe wir weiter gehen, wird es gut sein, den neuen Begriff der Mittelgrösse etwas näher ins Auge zu fassen. Nach der eben aufgestellten Definition der Mittelgrösse von \(\Delta+\sum\alpha XA^{2}\) ist die Mittelgrösse von \(\Delta\), d. i. von einem inneren Streckenproducte, null. Weil ferner (\Go{or-16-s13}{§. 13})
\[AB\times XC=\frac{1}{4}(XC+AB)^{2}-\frac{1}{4}(XC-AB)^{2},\]
und
\[XA\times XB=XM^{2}-\frac{1}{4}AB^{2},\] \NFolio{MB1}{626}wo \(M\) der Mittelpunct von \(AB\), so ist von \(AB\times XC\) die Mittelgrösse
\[=\frac{1}{4}(XC+AB)-\frac{1}{4}(XC-AB)=\frac{1}{2}AB,\]
und von \(XA\times XB\) die Mittelgrösse gleich \(XM\).

Hiernach lässt sich von einer Summe von Grössen zweiter Stufe, ohne dieselbe vorher in die Form \(\Delta+\sum\alpha XA^{2}\) umgewandelt zu haben, die Mittelgrösse als die Summe der Mittelgrössen der einzelnen Glieder jener Summe unmittelbar angeben.

\Sp{Anmerkung}. Man könnte die Mittelgrösse einer anderen gegebenen Grösse auch folgendergestalt definiren. --- Angenommen, dass \(X'\) irgend ein dem \(X\) unendlich nahe liegender Punct ist, so wird durch den Uebergang des \(X\) in \(X'\) die gegebene Grösse um ein unendlich Weniges ihren Werth ändern. Diese Aenderung lässt sich als ein inneres Product darstellen, von welchem die unendlich kleine Linie \(X'X\) der eine Factor ist. Der andere Factor, halb genommen, heisst die Mittelgrösse der gegebenen.

So ist von \(AB\times XC\) die Aenderung
\[=AB\times X'C-AB\times XC=AB\times X'X,\]
und daher \(\frac{1}{2}AB\) die Mittelgrösse von \(AB\times XC\).

Ferner ist von \(XA\times XB\) die Aenderung
\[\begin{gathered}=(X'X+XA)\times(X'X+XB)-XA\times XB\\=X'X\times(XA+XB)+X'X^{2};\end{gathered}\]
also, nach Weglassung des gegen das erste unendlich kleinen zweiten Gliedes, die Mittelgrösse von \(XA\times XB\),
\[=\frac{1}{2}(XA+XB)=XM.\]

Eben so findet sich die Mittelgrösse von \(XA^{2}\), \(=XA\); von \(XA\), \(=\frac{1}{2}\); u. s. w.

\SecKey{16-s16}§. 16. Der in \Go{or-16-s14}{§. 14} erhaltene Satz lässt sich auch folgendergestalt ausdrücken: zwei Summen von Grössen zweiter Stufe sind nur dann und dann immer einander gleich, wenn Gleichheit zwischen ihnen besteht, sobald für \(X\) ein bestimmter Punct gesetzt wird, und wenn die Mittelgrössen beider Summen einander gleich sind; --- ein Satz, der übrigens wörtlich auch für zwei Summen von Grössen erster Stufe gilt, indem die Mittelgrösse einer solchen Summe nach der in voriger Anmerkung gegebenen Definition die halbe Summe der Gewichte der in ersterer Summe enthaltenen Punctgrössen ist.

Mittelst dieses Criteriums der Gleichheit kann man von einer gegebenen Summe von Grössen zweiter Stufe, welche wie im Vorigen durch \(\Delta+\sum\alpha XA^{2}\) ausgedrückt werde, die Reduction auf die einfachste Form sehr leicht bewerkstelligen. Unterscheiden wir die drei hierbei allein möglichen Fälle (\Go{or-16-s11}{§. 11}), jenachdem die Mittelgrösse \(\sum\alpha XA\) der gegebenen Summe entweder gleich \(0\), oder gleich einer Strecke \(k\), oder gleich einer Punctgrösse \(\mu XM\) ist, und bezeichnen \NFolio{MB1}{627}wir der Kürze willen die Summe \(\Delta+\sum\alpha XA^{2}\), als eine von \(X\) abhängige Grösse, mit \([X]\); also auch \(\Delta+\sum\alpha OA^{2}\) mit \([O]\).

Im ersten Falle ist
\[[X]=[O], \tag*{\emph{a})}\]
d. h. gleich einem inneren Streckenproducte. Denn diese Gleichung bleibt richtig, wenn statt \(X\) der bestimmte Punct \(O\) gesetzt wird. Ferner ist die Mittelgrösse der linken Seite der Gleichung gleich \(0\) nach der Voraussetzung; die der rechten Seite ist es, weil die rechte von \(X\) unabhängig ist. Es sind daher auch die Mittelgrössen beider Seiten einander gleich; folglich u. s. w.

Im zweiten Falle wird man setzen können:
\[[X]=2k\times XN. \tag*{\emph{b})}\]
Denn das innere Product \(k\times ON\), in welchem \(k\) eine gegebene Strecke und \(O\) ein bestimmter Punct ist, kann nach verschiedener Annahme des Punctes \(N\) alle möglichen Werthe erhalten. Es wird daher immer \(N\) so bestimmt werden können, dass
\[[O]=2k\times ON.\]
Hierdurch geschieht der ersten Bedingung für die durch \emph{b}) ausgedrückte Gleichheit Genüge. Es wird aber auch die zweite Bedingung erfüllt, weil die Mittelgrösse der einen, wie der anderen Seite von \emph{b}), gleich \(k\) ist.

Ist endlich drittens die Mittelgrösse der gegebenen Summen\Sic{177} gleich \(\mu XM\), so setze man, damit auf beiden Seiten die Mittelgrössen einander gleich werden:
\[[X]=\mu(\Gamma+XM^{2}), \tag*{\emph{c})}\]
wo \(\Gamma\) ein inneres Streckenproduct bedeutet, dessen Werth wegen der übrigen noch zu erfüllenden Bedingung so zu bestimmen ist, dass Gleichheit noch herrscht, wenn statt \(X\) ein bestimmter Punct \(O\) gesetzt wird, und woraus
\[\Gamma=\frac{1}{\mu}[O]-OM^{2}\]
folgt. --- Eine Summe von Grössen zweiter Stufe lässt sich daher, jenachdem ihre Mittelgrösse entweder null, oder eine Strecke, oder eine Punctgrösse ist, auf ein inneres Streckenproduct, oder auf ein inneres Product einer Strecke in eine Punctgrösse, oder auf die Summe eines Punctquadrates und eines inneren Streckenproductes reduciren.

\SecKey{16-s17}§. 17. \Sp{Zusätze und Erläuterungen}. 1) Die Bedingung \(\sum\alpha XA=0\), welche für den ersten der drei jetzt betrachteten Fälle \NFolio{MB1}{628}stattfindet, drückt aus, dass von den Puncten \(A\), \(A'\), \(\ldots\) mit den an ihnen angebrachten Gewichten \(\alpha\), \(\alpha'\), \(\ldots\) jeder der Schwerpunct der jedesmal übrigen ist\Fn{Denn weil, wenn \(\sum\alpha XA=0\), immer auch \(\sum\alpha=0\) und daher \[\alpha'+\alpha''+\ldots=-\alpha\] ist (\Go{or-16-s11}{§. 11}), so ist erstere Gleichung unter anderen identisch mit \[\alpha'XA'+\alpha''XA''+\ldots=-\alpha XA=(\alpha'+\alpha''+\ldots)XA,\] wonach \(A\) der Schwerpunct der in \(A'\), \(A''\), \(\ldots\) befindlichen Gewichte \(\alpha'\), \(\alpha''\), \(\ldots\) ist.}. Wird diese Bedingung erfüllt, so ist zufolge \emph{a}) die Summe \([X]\), folglich auch \(\sum\alpha XA^{2}\), von \(X\) unabhängig; d. h. die Summe der mit den respectiven Gewichten multiplicirten Quadrate der Entfernungen der Puncte \(A\), \(A'\), \(\ldots\) von einem und demselben Puncte \(X\) ist für jeden Ort von \(X\) von gleicher Grösse. --- Mehrere aus diesem schon früher bekannten merkwürdigen Satze von mir abgeleitete Folgerungen findet man in Crelle's Journal für Mathematik, Band 26, Seite 26.

2) Im zweiten Falle, wo die Mittelgrösse von \([X]\) eine Strecke \(k\) ist, war ein Punct \(N\) dergestalt zu bestimmen, dass die Gleichung
\[[O]=2k\times ON\]
befriedigt wurde. Dieses kann aber auf unzählige Weisen geschehen. Denn für einen von \(N\) verschiedenen Punct \(N_{1}\) wird gleichfalls
\[[O]=2k\times ON_{1}\]
sein, wenn
\[k\times ON_{1}-k\times ON=0,\]
d. i.
\[k\times NN_{1}=0\]
ist, also wenn die Linie \(NN_{1}\) gegen die Strecke \(k\) eine perpendiculare Lage hat (\Go{or-16-s7}{§. 7}), oder, anders ausgedrückt: wenn \(N_{1}\) mit \(N\) in einer und derselben die Strecke \(k\) rechtwinklig schneidenden Ebene liegt.

Auf gleiche Art erhellet, dass der Werth des Productes aus einer Strecke in eine Punctgrösse, wie \(k\times XN\), bei Aenderung des Ortes \(N\) der letzteren dann und nur dann sich nicht ändert, wenn der neue Punct \(N_{1}\) in einer durch \(N\) gelegten, die Strecke \(k\) rechtwinklig schneidenden Ebene enthalten ist. Denn für jeden Punct \(N_{1}\) dieser Ebene, und für keinen anderen, ist die Projection von \(XN_{1}\) auf \(k\) von der nämlichen Grösse (\Go{or-16-s5}{§. 5}). Man nennt deshalb das Product aus einer Strecke in eine Punctgrösse eine \Sp{Plangrösse}, und die durch die Richtung der Strecke und den Ort der Punctgrösse auf gedachte Weise bestimmte Ebene die \Sp{Factorenfläche der Plangrösse}.

\NFolio{MB1}{629}3) Bei dem dritten Falle, wo \([X]\) auf die \(\mu\)fache Summe eines inneren Streckenproductes \(\Gamma\) und eines Punctquadrates \(XM^{2}\) reducirbar ist, sind zwei Unterfälle zu unterscheiden, jenachdem das Streckenproduct \(\Gamma\) negativ oder positiv ist.

Ist es negativ, so lässt sich die Summe \(XM^{2}+\Gamma\) auf ein einziges Glied zurückführen. Man ziehe nämlich durch \(M\) eine Linie nach beliebiger Richtung und bestimme darin zwei von \(M\) nach entgegengesetzten Richtungen gleichweit entfernte Puncte \(K\) und \(L\) so, dass
\[MK^{2}=ML^{2}=-\Gamma;\]
hierdurch wird
\[\begin{gathered}XM^{2}+\Gamma=(XM+MK)\times(XM-MK)\\=(XM+MK)\times(XM+ML)=XK\times XL,\end{gathered}\]
und folglich
\[[X]=\mu XK\times XL\]
gleich dem \(\mu\)fachen des inneren Productes zweier Punctgrössen, deren Oerter \(K\) und \(L\) aus \(M\) und \(\Gamma\) so zu bestimmen sind, dass
\[KL^{2}=-4\Gamma,\]
und \(KL\) von \(M\) halbirt wird, oder mit anderen Worten: dass \(K\) und \(L\) die zwei Endpuncte irgend eines Durchmessers einer Kugel sind, deren Halbmesser gleich \(\sqrt{-\Gamma}\) und deren Mittelpunct \(M\) ist. Wie man hieraus zugleich ersieht, besitzt das Product zweier Punctgrössen \(XK\times XL\) die merkwürdige Eigenschaft, dass es ungeändert bleibt, wenn statt \(K\) und \(L\) die Endpuncte irgend eines anderen Durchmessers der um \(KL\) als Durchmesser beschriebenen Kugel gesetzt werden. Es wird aus diesem Grunde das innere Product zweier Punctgrössen eine \Sp{Kugelgrösse}, und die Fläche der Kugel die \Sp{Factorenfläche der Kugelgrösse} genannt. Die Mittelgrösse der letzteren ist \(XM\) oder die Punctgrösse, welche zu ihrem Orte der Kugel Mittelpunct hat.

Ist \(\Gamma\) positiv, so wird der Halbmesser der Kugel imaginär. Untersuchen wir daher, ob sich nicht in diesem Falle die Summe \(XM^{2}+\Gamma\) an eine Kugel knüpfen lässt, welche gleichfalls \(M\) zum Mittelpuncte und einen Halbmesser hat, dessen Quadrat gleich \(\Gamma\) ist. In der That findet sich, wenn \(K\) und \(L\) die Endpuncte irgend eines Durchmessers dieser Kugel bezeichnen:
\[\begin{aligned}XM^{2}+\Gamma&=XM^{2}+MK^{2}\\&=\frac{1}{2}(XM+MK)^{2}+\frac{1}{2}(XM-MK)^{2}\\&=\frac{1}{2}(XM+MK)^{2}+\frac{1}{2}(XM+ML)^{2}\\&=\frac{1}{2}XK^{2}+\frac{1}{2}XL^{2}.\end{aligned}\]

\NFolio{MB1}{630}Die Summe der Quadrate zweier Punctgrössen \(\frac{1}{2}(XK^{2}+XL^{2})\) besitzt hiernach dieselbe Eigenschaft, wie das innere Product dieser Grössen \(XK\times XL\), und wird deshalb gleichfalls eine \Sp{Kugelgrösse} genannt. Auch ist wie vorhin der Ort ihrer Mittelgrösse der Kugel Mittelpunct. Die Summe \([X]\) aber wird gleich
\[\frac{1}{2}\mu(XK^{2}+XL^{2}).\]

4) Nach diesem allen können wir das am Schlusse des vorigen §. gewonnene Resultat kurz also aussprechen: Jenachdem von einer Summe von Grössen zweiter Stufe die Mittelgrösse null, oder eine Strecke, oder eine Punctgrösse ist, ist die Summe selbst ein inneres Streckenproduct, oder eine Plangrösse, oder eine Kugelgrösse.

\SecKey{16-s18}§. 18. Wir haben im vorigen §. Bedingungen kennen gelernt, unter denen die Functionen von Punctgrössen \(XK\times XL\) und \(XK^{2}+XL^{2}\) bei Aenderung der Oerter ihrer Puncte \(K\) und \(L\) unverändert bleiben. Es lässt sich leicht darthun, dass jene Bedingungen zugleich die einzigen sind, unter denen die bemerkten Functionen ihre Werthe unverändert behalten.

Denn soll \(XK\times XL\) sich nicht ändern, wenn statt \(K\), \(L\) die Puncte \(F\), \(G\) gesetzt werden, soll also die Gleichung
\[XK\times XL=XF\times XG\]
bestehen, so müssen (\Go{or-16-s16}{§. 16}) erstens die Mittelgrössen beider Seiten einander gleich sein, also (\Go{or-16-s15}{§. 15}) \(XM=XH\), wenn \(M\) und \(H\) die Mittelpuncte von \(KL\) und \(FG\) bezeichnen. Hieraus folgt
\[XM-XH=HM=0,\]
d. h. die Mittelpuncte von \(KL\) und \(FG\) müssen zusammenfallen. Die zweite noch zu erfüllende Bedingung für das Bestehen der Gleichung ist ihre Richtigkeit, wenn für \(X\) ein bestimmter Punct gesetzt wird. Nehmen wir als solchen den gemeinschaftlichen Mittelpunct \(M\) der Linien \(KL\) und \(FG\), so findet sich, weil \(-MK=ML=\frac{1}{2}KL\) und \(-MF=MG=\frac{1}{2}FG\) ist: \(KL^{2}=FG^{2}\), d. h. \(KL\) und \(FG\) müssen gleich lang sein. Zum Bestehen der Gleichung ist es daher nicht allein hinreichend, sondern auch nothwendig, dass \(KL\) und \(FG\) Durchmesser einer und derselben Kugel sind.

Ganz auf dieselbe Weise ergiebt sich die nämliche Bedingung als hinreichend und nothwendig für das Bestehen der Gleichung
\[XK^{2}+XL^{2}=XF^{2}+XG^{2}.\]

Denn hieraus folgt die zwischen den Mittelgrössen zu erfüllende Gleichung
\[XK+XL=XF+XG,\] \NFolio{MB1}{631}d. i. \(XM=XH\), wo \(M\) und \(H\) die vorige Bedeutung haben. Wie vorhin müssen daher \(KL\) und \(FG\) einen gemeinschaftlichen Mittelpunct haben, und es kommt, wenn man diesen Punct in der ersteren Gleichung für \(X\) substituirt: \(KL^{2}=FG^{2}\); folglich u. s. w.

Als Zugabe zu diesen Betrachtungen wollen wir noch zu ermitteln suchen, wie überhaupt bei der Summe zweier Punctquadrate mit beliebigen Coefficienten, wie \(\alpha XA^{2}+\beta XB^{2}\), die Puncte \(A\) und \(B\) geändert werden können, ohne dass sich die Summe selbst ändert. --- Soll, wenn man \(A\) und \(B\) in \(C\) und \(D\) verwandelt, noch sein:
\[\alpha XA^{2}+\beta XB^{2}=\alpha XC^{2}+\beta XD^{2}, \tag*{\emph{a})}\]
so muss zuvörderst die Gleichung zwischen den Mittelgrössen beider Summen
\[\alpha XA+\beta XB=\alpha XC+\beta XD\]
bestehen. Mit Ausschliessung des Falles, wenn \(\alpha+\beta=0\) ist, und wo die Summen in \emph{a}) Plangrössen werden (\Go{or-16-s13}{§. 13} und \Go{or-16-s17}{§. 17}, 2), kann man aber setzen (\Go{or-16-s11}{§. 11}):
\[\alpha XA+\beta XB=(\alpha+\beta)XM,\]
also auch
\[\alpha XC+\beta XD=(\alpha+\beta)XM.\]
Hieraus folgt, wenn man \(X\) mit \(M\) zusammenfallen lässt:
\[\alpha MA+\beta MB=0, \tag*{\emph{b})}\]
\[\alpha MC+\beta MD=0. \tag*{\emph{c})}\]
Weil nach \emph{b}) die Linien \(MA\) und \(MB\) einerlei oder entgegengesetzte Richtungen haben (\Go{or-16-s1}{§. 1}), so muss \(M\) ein Punct der Geraden \(AB\), und eben so nach \emph{c}) ein Punct der Geraden \(CD\) sein. Beide Gerade müssen sich daher in einem Puncte \(M\) schneiden, und dieses so, dass
\[AM:MB:AB=CM:MD:CD=\beta:\alpha:\alpha+\beta; \tag*{\emph{d})}\]
oder, was dasselbe ausdrückt: der Schwerpunct der Gewichte \(\alpha\) und \(\beta\), mögen diese in \(A\) und \(B\), oder in \(C\) und \(D\) angebracht werden, muss ein und derselbe Punct \(M\) sein.

Zweitens muss die Gleichung richtig sein, welche aus \emph{a}) hervorgeht, wenn statt \(X\) ein bestimmter Punct, er sei \(M\), gesetzt wird, also die Gleichung:
\[\alpha MA^{2}+\beta MB^{2}=\alpha MC^{2}+\beta MD^{2}.\]
Substituirt man hierin für \(MB\) und \(MD\) ihre aus \emph{b}) und \emph{c}) fliessenden Werthe, so kommt
\[MA^{2}=MC^{2},\]
mithin auch
\[MB^{2}=MD^{2}\text{ und }AB^{2}=CD^{2},\]
wegen der Proportion \emph{d}). Dies führt uns zu folgendem Resultate:

Man theile die Linie \(AB\) in \(M\) nach dem Verhältnisse \(\beta:\alpha\) und beschreibe um \(M\) als Mittelpunct mit \(MA\) und \(MB\) als Halbmessern zwei Kugelflächen; und es wird die Summe \(\alpha XA^{2}+\beta XB^{2}\) bei Aenderung der Oerter von \(A\) und \(B\) dann und nur dann ungeändert bleiben, wenn die neuen Oerter \(C\) und \(D\) eben so, wie \(A\) und \(B\) selbst, die Durchschnitte einer beliebig durch \(M\) gelegten Geraden mit der ersten und zweiten Kugelfläche sind; nur müssen, je nachdem das Verhältniss \(\beta:\alpha\) positiv oder negativ ist, und daher \(A\) und \(B\) auf verschiedenen oder einerlei Seiten von \(M\) liegen, dieselbe Lage gegen \(M\) auch \(C\) und \(D\) haben.

\SecKey{16-s19}\NFolio{MB1}{632}§. 19. Der in \Go{or-16-s16}{§. 16} bewiesene Satz, die Reduction einer Summe von Grössen zweiter Stufe betreffend, hätte auch auf ähnliche Weise, wie der entsprechende Satz für Grössen erster Stufe in \Go{or-16-s11}{§. 11} und \Go{or-16-s12}{12}, und somit auf einem mehr directen Wege dargethan werden können. Ich halte es jedoch für überflüssig, bei der hierzu nöthigen Rechnung mich aufzuhalten, und will nur noch zeigen, wie die Reduction einer Summe von Grössen zweiter Stufe in den einfacheren Fällen unmittelbar ausgeführt werden kann.

1) Die Summe einer Plangrösse, wie \(AB\times XC\), und eines inneren Streckenproductes ist auf eine Plangrösse reducirbar. --- Denn das innere Streckenproduct kann man gleich \(AB\times CD\) setzen, als welches Product nach der verschiedenen Annahme von \(D\) jedweden Werth haben kann. Hierdurch aber wird die Summe
\[=AB\times XC+AB\times CD=AB\times XD.\]

2) Die Summe zweier und folglich auch mehrerer Plangrössen ist auf eine Plangrösse reducirbar. --- Denn die Summe
\[AB\times XF+DE\times XG \tag*{\(S\))}\]
wird, wenn man an \(B\) eine Linie \(BC\), gleich \(DE\), setzt,
\[\begin{gathered}=AB\times XF+BC\Sic{178}(XF+FG)\\=AC\times XF+BC\times FG\end{gathered}\]
gleich einer Plangrösse, nach vorigem Satze.

Die Summation zweier Plangrössen lässt sich auch noch auf folgende etwas einfachere Weise bewerkstelligen. Weil, wenn \(AB\) der Streckenfactor und \(L\) irgend ein Punct der Factorenfläche einer Plangrösse ist, letztere selbst \(AB\times XL\) ist, so erhält man als die Summe zweier Plangrössen, wenn \(AB\) und \(DE\) deren Streckenfactoren und \(L\) ein den Factorenflächen beider gemeinschaftlicher Punct, also irgend ein Punct in der Durchschnittslinie beider Flächen ist,
\[AB\times XL+DE\times XL,\quad =(AB+DE)\times XL=AC\times XL,\]
wenn man, wie vorhin, \(BC=DE\) macht.

Nur in dem Falle, wenn die zwei Factorenflächen einander parallel sind, leidet dieses Summationsverfahren keine Anwendung. Alsdann sind aber auch die zwei auf ihnen perpendicularen Streckenfactoren \(AB\) und \(DE\) einander parallel, und man kann daher (\Go{or-16-s1}{§. 1}) \(DE=\alpha AB\) setzen. Hierdurch wird die Summe \(S\))
\[\begin{gathered}=AB\times XF+\alpha AB\times XG\\=AB\times(XF+\alpha XG)=(1+\alpha)AB\times XH,\end{gathered}\]
also gleich einer Plangrösse, wenn man (\Go{or-16-s11}{§. 11})
\[XF+\alpha XG=(1+\alpha)XH\] \NFolio{MB1}{633}setzt. Lässt man hierin \(X\) mit \(G\) zusammenfallen, so kommt:
\[GF=(1+\alpha)GH,\]
und es ist daher der Punct \(H\) in der Geraden \(FG\) so zu bestimmen, dass man
\[GH=\frac{1}{1+\alpha}GF\]
macht.

3) Die Summe von Punctquadraten \(\alpha XA^{2}\), \(\alpha'XA'^{2}\), \(\ldots\), deren Coefficienten \(\alpha\), \(\alpha'\), \(\ldots\) Null zur Summe haben, lässt sich auf eine Plangrösse reduciren. Denn sei \(O\) ein beliebig bestimmter Punct, so ist
\[\sum\alpha XO^{2}=XO^{2}\sum\alpha=0,\]
wegen \(\sum\alpha=0\), und daher
\[\sum\alpha XA^{2}=\sum\alpha(XA^{2}-XO^{2})=\sum\alpha(XA+XO)\times(XA-XO).\]
Es ist aber, wenn \(M\), \(M'\), \(\ldots\) die Mittelpuncte von \(OA\), \(OA'\), \(\ldots\) bedeuten:
\[XA+XO=2XM,\quad XA'+XO=2XM',\]
u. s. w.; hiermit wird
\[\sum\alpha XA^{2}=2\sum\alpha OA\times XM,\]
d. i. gleich einer Summe von Plangrössen, gleich einer einzigen Plangrösse nach 2).

4) Weil
\[XM=OM-OX,\]
so kann man die letzterhaltene Gleichung auch schreiben:
\[\sum\alpha XA^{2}=2\sum\alpha OA\times OM-2OX\times\sum\alpha OA.\]
Ist daher nicht allein \(\sum\alpha\), sondern auch \(\sum\alpha OA\) null, so wird
\[\sum\alpha XA^{2}=2\sum\alpha OA\times OM;\]
d. h. eine Summe von Punctquadraten \(\sum\alpha OA^{2}\Sic{179}\) lässt sich, wenn ihre Mittelgrösse \(\sum\alpha XA\) null ist (als woraus \(\sum\alpha OA=0\) und \(\sum\alpha=0\) folgt), auf ein inneres Streckenproduct reduciren.

5) Ist \(\sum\alpha\) nicht null, so wird nach 3):
\[\begin{gathered}\sum\alpha XA^{2}=\sum\alpha(XA^{2}-XO^{2})+\sum\alpha XO^{2}\\=2\sum\alpha OA\times XM+\sum\alpha XO^{2}\end{gathered}\]
gleich einer Plangrösse plus einem Punctquadrate. Diese Summe lässt sich aber, auf ähnliche Art, wie \(2ax+x^{2}\) in \((x+a)^{2}-a^{2}\), in die Summe eines Punctquadrates und eines inneren Streckenproductes umwandeln. Auf eine solche Summe ist folglich eine Summe von Punctquadraten, wenn die Summe der Coefficienten der letzteren nicht null ist, stets reducirbar. Vergl. \Go{or-16-s16}{§. 16}.

\selectlanguage{german}\frenchspacing
\UnitStart{Anm}{NOTES OF THE EDITOR}{Anmerkungen}
\Source{\emph{Gesammelte Werke}~I (1885), p.~634}
\PaperTitle{\NFolio{MB1}{634}Anmerkungen.}
p. 8. In der Anmerkung waren neben den Hyperboloiden die Paraboloide unerwähnt geblieben.

p. 131. Vergl. die Anmerkung auf p. 8 dieses Bandes.

p. 161. Die Unvollkommenheit der Algebra würde sich darin zeigen, dass die Algebra Unmögliches verfolgte, Mögliches nicht leistete.

p. 219. Die Anmerkung beginnt im Original mit den Worten: »Alle krummen Flächen theilen sich« u. s. w.

p. 365 wird als Entdecker des berühmten Satzes, den man jetzt den Pascal'schen Satz zu nennen gewöhnt ist, \Sp{Robert Simson} (1735) genannt. Derselbe Satz steht bei \Sp{Carnot} Géom. de position 1803 no. 398 ohne Angabe einer Quelle. \Sp{Brianchon}, der 1806 auf diesen Satz seine Theorie der Pole an Kegelschnitten gründete (Journal de l'École polyt. Cah. 13), beruft sich auf Carnot; erst später 1817 in seinem Mémoire sur les lignes du 2. ordre no. XIII giebt er \Sp{Pascal} als Entdecker des Satzes an auf Grund eines Zeugnisses von \Sp{Leibniz}. \Sp{Pascal}'s Arbeiten über die Kegelschnitte kannte man nämlich früher hauptsächlich aus dem Bericht, welchen Leibniz über den ihm vorgelegten geometrischen Nachlass Pascal's in einem Brief an Périer 1676 August 30 erstattet hatte. In diesem Bericht wird »l'hexagramme mystique mit seinen merkwürdigen Eigenschaften« ohne nähere Angabe erwähnt. \Sp{Pascal}'s Essais pour les Coniques, ein kurzer früh verfasster an \Sp{Desargues} anknüpfender Aufsatz, wieder herausgegeben von Bossut 1779, enthält Entwürfe ohne Beweis, aber nicht den Pascal'schen Satz.

p. 510 ff. Der Ausdruck »Richtung der Kraft« wird hier mehrmal gebraucht für »Gerade der Kraft«.

p. 601. Der Ausdruck »Strecke«, den man hier vermissen könnte, war von \Sp{Steiner} 1833 Geom. Constr. §. 6 gebraucht worden.

\Right{R. B.}
\ShortRule
\Center{Druck von Breitkopf \& Härtel in Leipzig.}

\Volume{II}{1}
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-top}\BookStart{Zweiter Band}{II. Band (1886)}
\UnitStart{P}{FRONT MATTER}{Titelblatt, Vorwort und Inhalt}
\Source{\emph{Gesammelte Werke}~II (1886), pp.~V--XI}
\PaperTitle{\NFolio{MB2}{V}AUGUST FERDINAND MÖBIUS GESAMMELTE WERKE.}
\Center{HERAUSGEGEBEN AUF VERANLASSUNG DER KÖNIGLICH SÄCHSISCHEN GESELLSCHAFT DER WISSENSCHAFTEN.}
\Center{ZWEITER BAND}
\Center{HERAUSGEGEBEN}
\Center{VON}
\Center{F. KLEIN.}
\Center{LEIPZIG}
\Center{VERLAG VON S. HIRZEL}
\Center{1886.}
\NFolio{MB2}{VII}\Head{\HeadMark{P-h2621}{Vorrede}Vorrede.}
Der zweite Band von \Sp{Möbius}' Werken, welchen ich hiermit im Auftrage der Königl. Sächs. Gesellschaft der Wissenschaften der Oeffentlichkeit übergebe, bringt in Uebereinstimmung mit dem allgemeinen Programme, welches Herr College Baltzer in den Vorbemerkungen zum ersten Bande auseinandergesetzt hat, diejenigen geometrischen Untersuchungen von Möbius, welche nicht unmittelbar mit dem barycentrischen Calcul zusammenhängen. Es handelte sich in dieser Hinsicht einmal um den Wiederabdruck zahlreicher von Möbius selbst bereits publicirter Abhandlungen und Noten (Bogen 1--32 des vorliegenden Bandes), andererseits um Mittheilung einiger hierher gehöriger Untersuchungen aus Möbius' Nachlass (Bogen 33 bis Schluss). Ich habe hier vor allen Dingen meinen geehrten Mitarbeitern, Herrn Privatdocenten Dr. \Sp{Staude} in Breslau und Herrn Oberlehrer Dr. \Sp{Reinhardt} in Plauen, meinen besten Dank abzustatten. Herr Staude hat mich bei der Correctur der wiederabzudruckenden Arbeiten auf das Eingehendste unterstützt, was keine ganz leichte Aufgabe war, da es sich mit Rücksicht auf das für die neue Ausgabe gewählte Format um vielfache Umstellung der Formeln u. dergl. handelte. Die Reihenfolge, welche wir dabei für die genannten Arbeiten wählten, ist zunächst durch die sachlichen Beziehungen bedingt und nur innerhalb der fünf im Inhaltsverzeichnisse unterschiedenen Abtheilungen eine chronologische --- ein Verfahren, für welches wir auf die Zustimmung des Lesers rechnen. --- Die Durcharbeitung des aus zahlreichen und vielfach ungeordneten Papieren bestehenden Möbius'schen Nachlasses, insbesondere die Zusammenstellung der hier mitgetheilten zwei Stücke desselben, ist einzig das \NFolio{MB2}{VIII}Verdienst von Herrn Reinhardt, der späterhin noch (im vierten Bande der vorliegenden Ausgabe) einen zusammenfassenden Bericht über den sonstigen Inhalt des Nachlasses veröffentlichen wird. Indem ich wegen der Einzelheiten auf die Bemerkungen verweise, welche Herr Reinhardt den betreffenden Mittheilungen vorausgestellt hat, habe ich an dieser Stelle noch meinen Dank den Herren \Sp{Bertrand} und \Sp{Darboux} auszusprechen für die Unterstützung, welche sie uns in einer früheren Periode unserer Bemühungen erwiesen haben. Es war bekannt geblieben, dass Möbius 1861 bei der Pariser Akademie um den grossen Preis der Mathematik (\emph{Question des polyèdres}) concurrirt hatte. Durch Vermittelung der genannten Herren wurde uns in der That eine auf dem Archive der Akademie aufbewahrte Arbeit zugänglich, die sich durch ihren Inhalt sofort als Möbius angehörig erwies\Fn{Dieselbe trägt die Aufschrift: »\Sp{Tentasse juvat}«, und ist unter den mathematischen Preisarbeiten des Jahres 1861 mit Nr. 5 bezeichnet.} und von der wir eine Copie haben anfertigen lassen, die später (mit dem Nachlasse von Möbius zusammen) auf der Sternwarte der Universität Leipzig aufbewahrt werden soll. Hinterher hat sich dann freilich gezeigt, dass das deutsche Original der genannten Preisarbeit in Möbius' Nachlass völlig erhalten geblieben war. Der wesentliche Inhalt der Preisarbeit erwies sich überdies als von Möbius selbst in seinen letzten beiden Abhandlungen (\emph{Theorie der elementaren Verwandtschaft}, bez. \emph{Ueber die Bestimmung des Inhaltes eines Polyëders}, siehe p. 433--512 des vorliegenden Bandes) publicirt. Was in der Preisarbeit an bemerkenswerthen Einzelheiten noch vorhanden war, ist von Herrn Reinhardt in die erste auf den Nachlass bezügliche Mittheilung (\emph{Zur Theorie der Polyëder und der Elementarverwandtschaft}, p. 513--560 des vorliegenden Bandes) mit aufgenommen worden.

Auf p. VII finden sich einige von Herrn Baltzer zusammengestellte nachträgliche Berichtigungen zum ersten Bande.

\Sp{Leipzig}, im October 1885.

\Right{Felix Klein.}
\NFolio{MB2}{IX}\Head{\HeadMark{P-h2626}{Inhalt des zweiten Bandes}Inhalt des zweiten Bandes.}
Ueber eine neue Behandlungsweise der analytischen Sphärik 1846. [Abhandlungen, herausgegeben von der Jablonowski'schen Gesellschaft], 1--54

Neuer Beweis des in Hamilton's Lectures on Quaternions aufgestellten associativen Princips bei der Zusammensetzung von Bögen grösster Kreise auf der Kugelfläche 1859. [Leipziger Sitzungsberichte math.-phys. Classe Band 11], 55--70

Entwickelung der Grundformen\Sic{1} der sphärischen Trigonometrie in grösstmöglicher Allgemeinheit 1860. [Leipziger Sitzungsberichte math.-phys. Classe Band 12], 71--88

Ueber die Grundformen der Linien dritter Ordnung 1852. [Leipziger Abhandlungen math.-phys. Classe Band 1], 89--176

Selbstanzeige zur Abhandlung: Ueber die Grundformen der Linien dritter Ordnung 1848. [Leipziger Sitzungsberichte Band 2], 177--182

Ueber die Gestalt sphärischer Curven, welche keine merkwürdigen Puncte haben 1848. [Leipziger Sitzungsberichte Band 2], 183--188

Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen der Planimetrie zu gelangen 1852. [Leipziger Sitzungsberichte math.-phys. Classe Band 4], 189--204

Ueber eine neue Verwandtschaft zwischen ebenen Figuren 1853. [Leipziger Sitzungsberichte math.-phys. Classe Band 5], 205--218

Ueber die Involution von Puncten in einer Ebene 1853. [Leipziger Sitzungsberichte math.-phys. Classe Band 5], 219--236

Zwei rein geometrische Beweise des Bodenmiller'schen Satzes 1854. [Leipziger Sitzungsberichte math.-phys. Classe Band 6], 237--242

Die Theorie der Kreisverwandtschaft in rein geometrischer Darstellung 1855. [Leipziger Abhandlungen math.-phys. Classe Band 2], 243--314

Ueber imaginäre Kreise 1857. [Leipziger Sitzungsberichte math.-phys. Classe Band 9], 315--328

\NFolio{MB2}{X}Ueber conjugirte Kreise 1858. [Leipziger Sitzungsberichte math.-phys. Classe Band 10], 329--348

Ueber das Gesetz der Symmetrie der Krystalle und die Anwendung dieses Gesetzes auf die Eintheilung der Krystalle in Systeme 1849. [Leipziger Sitzungsberichte math.-phys. Classe Band 1], 349--360

Ueber symmetrische Figuren 1851. [Leipziger Sitzungsberichte math.-phys. Classe Band 3], 361--372

Ueber Erweiterungen des Begriffs der Involution von Puncten 1855. [Leipziger Sitzungsberichte math.-phys. Classe Band 7], 373--382

Ueber Involutionen höherer Ordnung 1855. [Leipziger Sitzungsberichte math.-phys. Classe Band 7], 383--408

Theorie der collinearen Involution von Punctepaaren in einer Ebene und im Raume 1856. [Leipziger Sitzungsberichte math.-phys. Classe Band 8], 409--432

Theorie der elementaren Verwandtschaft 1863. [Leipziger Sitzungsberichte math.-phys. Classe Band 15], 433--472

Ueber die Bestimmung des Inhaltes eines Polyëders 1867\Sic{2}. [Leipziger Sitzungsberichte math.-phys. Classe Band 17], 473--512

\Head{\HeadMark{P-h2647}{Nachlass}Nachlass.}
I. Zur Theorie der Polyëder und der Elementarverwandtschaft, 513--560

II. Theorie der symmetrischen Figuren, 561--708

\NFolio{MB2}{XI}\Head{\HeadMark{P-h2650}{Nachträgliche Berichtigungen zum ersten Bande}Nachträgliche Berichtigungen zum ersten Bande.}
p. VIII Z. 7 v. u. ist nach Schwerpunct das Comma zu streichen.

p. XIV Z. 2 v. o. ist Bessel's Brief an Gauss 1841 Jan. 20 (p. 532) zu vergleichen.

p. XVII Z. 19 v. u. ist 1855 zu lesen statt 1853.

p. 536 oben ist eine zu lesen statt die.

p. 542 Z. 10 v. o. ist nach \(\int\) das Zeichen \(=\) zu streichen.

p. 634 In der Anmerkung zu p. 365 soll der letzte Satz heissen: Pascal's Essais pour les Coniques, ein kurzer an Desargues anknüpfender Aufsatz, 1640 besonders gedruckt, von Leibniz in Pascal's Nachlass gesehen, und von Bossut 1779 wieder herausgegeben, enthält nicht den Ausdruck hexagramme mystique und nicht den Pascal'schen Satz in der üblichen Form. Aber aus Lemma 1 konnte in der That der Pascal'sche Satz abgelesen werden.

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{1}{Abhandlungen}
\UnitStart{1}{No. 1}{1. Ueber eine neue Behandlungsweise der analytischen Sphärik (1846)}
\Source{\emph{Abhandlungen, herausgegeben von der Jablonowski’schen Gesellschaft} (1846). \emph{Gesammelte Werke}~II (1886), pp.~1--54}
\PaperTitle{\NFolio{MB2}{1}Ueber eine neue Behandlungsweise der analytischen Sphärik.}
\Center{Abhandlungen bei Begründung der Königl. Sächs. Gesellschaft der Wissenschaften, herausgegeben von der Fürstlich Jablonowski'schen Gesellschaft, Leipzig 1846, p. 45--86.}
\NFolio{MB2}{3}Die vorliegenden Blätter enthalten einen Versuch, die früher in meinem »barycentrischen Calcul« dargelegte Methode zur analytischen Behandlung der Geometrie auf den Zweig derselben anzuwenden, welcher sich mit Figuren auf der Oberfläche einer Kugel beschäftigt. So wie nämlich dort jeder Punct einer Ebene dadurch bestimmt wurde, dass man sich denselben als Schwerpunct dreier in gewissen drei Fundamentalpuncten der Ebene anzubringenden Gewichte dachte, so wird auch hier jeder Punct einer Kugelfläche durch drei Fundamentalpuncte der Fläche und diesen beizulegende Gewichte oder Coëfficienten bestimmt. Mit den Formeln, welche dieses ausdrücken, lässt sich eine ganz ähnliche Rechnung, wie dort bei ebenen Figuren, anstellen, daher auch namentlich alle zur \emph{Collineationsverwandtschaft} gehörigen Eigenschaften ebener Figuren in der Sphärik auf vollkommen entsprechende Weise sich wiederfinden. Die sphärischen Formeln sind aber noch einer anderen Behandlung fähig (\Go{or-1-s11}{§. 11}, IV), wodurch es möglich wird, zu denjenigen Eigenschaften zu gelangen, welche sich auf die \emph{Verwandtschaft der Gleichheit und Aehnlichkeit} beziehen, --- Eigenschaften, zu deren Erforschung der barycentrische Calcul sich wenigstens nicht unmittelbar eignete. Gleichwohl aber sind es gerade diese letzteren Eigenschaften, in denen sich die höhere Allgemeinheit der Sphärik und der Reichthum, welchen sie vor der Planimetrie voraus hat, am meisten zu erkennen giebt.

Die Leichtigkeit, mit welcher sich auch die Eigenschaften der letzteren Art dem neuen Algorithmus unterwerfen lassen, hat mich zur Bekanntmachung desselben veranlasst, und ich glaube damit um so weniger etwas ganz Ueberflüssiges gethan zu haben, als die Anzahl der Schriften, in denen die Geometrie der Kugel analytisch behandelt wird, noch immer nur gering ist, sowie auch ein eigentliches \NFolio{MB2}{4}Lehrbuch dieser Wissenschaft ausser dem verdienstlichen \emph{Grundrisse der analytischen Sphärik} von \emph{Gudermann} (Köln 1830) meines Wissens nicht erschienen ist.

Hinsichtlich der Anwendungen des sphärischen Algorithmus, die ich der Erörterung seiner Principien hinzugefügt habe, möchte ich noch bemerken, dass ich, als erstes Beispiel einer solchen Anwendung, die bekannten vier Grundformeln der sphärischen Trigonometrie entwickelt habe, und dieses nicht allein wegen der Einfachheit des Gegenstandes, sondern auch, um von diesen Formeln einen Beweis von derselben Allgemeinheit zu geben, in welcher sie selbst Gültigkeit haben, während die bisherigen Beweise sich auf Dreiecke beschränkten, in denen jede Seite und jeder Winkel kleiner als \(180^{\circ}\) ist.

\ShortRule
\Head{\HeadMark{1-h5}{Vorauszuschickende Sätze}Vorauszuschickende Sätze.}
\SecKey{1-s1}§. 1. Der Winkel \(vf\) (\Go{or-fig-MB2_004.1}{Fig. 1}), welchen von zwei geraden Linien die eine \(f\) mit der anderen \(v\) bildet, ist bestimmt, wenn die positive Richtung einer jeden, und in der Ebene, in welcher sie beide liegen, oder, dafern sie nicht in einer Ebene sind, in einer mit beiden parallelen Ebene der positive Sinn der Drehung bestimmt ist. Legt man nämlich durch einen beliebigen Punct \(O\) zwei Parallelen mit \(v\) und \(f\), trägt auf diese von \(O\) aus zwei gleich lange Linien \(OV\) und \(OA\), so dass die von \(O\) aus nach \(V\) und nach \(A\) gerechneten Richtungen einerlei mit den positiven Richtungen von \(v\) und von \(f\) sind, und dreht hierauf \(OV\) um \(O\) in der mit \(v\) und mit \(f\) parallelen Ebene \(VOA\) nach dem positiven Sinne der Drehung der letzteren, bis \(V\) mit \(A\) zusammenfällt, so ist der somit von \(V\) beschriebene Kreisbogen, oder vielmehr das Verhältniss dieses Bogens zum ganzen Kreise, das Maass des Winkels \(vf\).

\Figs{\OneFig{MB2_004.1}{1}}
\NFolio{MB2}{5}Wird \(OV\) um \(O\) nach dem negativen Sinne bis zum Zusammenfallen mit \(OA\) fortgedreht, so ergänzt der während dessen von \(V\) beschriebene Bogen den vorigen zu einem ganzen Kreise. Da nun von zwei sich zu einem ganzen Kreise ergänzenden Bögen die Cosinus sowohl dem absoluten Werthe, als dem Zeichen nach, einander gleich sind, die Sinus aber verschiedene Zeichen haben, so erhellet, dass, wenn bloss die positiven Richtungen der Linien \(v\) und \(f\), nicht aber auch der positive Sinn der Drehung in einer mit ihnen parallelen Ebene, bestimmt sind, nichtsdestoweniger \(\cos vf\) auch seinem Zeichen nach bestimmt ist, das Zeichen von \(\sin vf\) aber unbestimmt bleibt.

\SecKey{1-s2}§. 2. Seien \(F\), \(G\) zwei beliebige Puncte in der Geraden \(f\), und \(F_1\), \(G_1\) ihre rechtwinkligen Projectionen auf die Gerade \(v\), so hat man
\[F_1G_1=FG\cos vf.\]

Hierbei ist der Abschnitt \(FG\) positiv oder negativ zu nehmen, jenachdem die Richtung von dem zuerst geschriebenen Puncte \(F\) nach dem zweiten \(G\) die positive oder die negative von \(f\) ist; und Analoges gilt von dem in der Geraden \(v\) enthaltenen Abschnitte \(F_1G_1\).

Sei \(H\) irgend ein Punct ausserhalb der Geraden \(f\), \(H_1\) seine rechtwinklige Projection auf \(v\). Man verbinde \(H\) mit \(G\) und \(F\) durch zwei Gerade, die man resp. \(g\) und \(h\) nenne, und bestimme willkürlich die positiven Richtungen derselben. Alsdann ist, wie vorhin, mit gehöriger Rücksicht auf die Vorzeichen,
\[G_1H_1=GH\cos vg \text{ und } F_1H_1=FH\cos vh.\]

Unter derselben Berücksichtigung ist aber, wie auch die Puncte \(F_1\), \(G_1\), \(H_1\) in \(v\) liegen mögen,
\[F_1G_1+G_1H_1=F_1H_1;\]
folglich
\[\EqKey{or-eq-12-1}FG\cos vf+GH\cos vg=FH\cos vh, \tag{1}\]
eine Gleichung, die daher immer gilt, wenn \(f\), \(g\), \(h\) drei in einer Ebene liegende und sich in den Puncten \(F\), \(G\), \(H\) schneidende Gerade sind; welches auch die Lage der vierten Geraden \(v\) sein mag, und wie man auch die positive Richtung einer jeden der vier Geraden bestimmen mag.

\SecKey{1-s3}§. 3. \Sp{Porisma}. \emph{Sind zwei Puncte \(A\), \(B\) einer Kugelfläche und zwei Zahlen \(a\), \(b\) gegeben, so lässt sich noch ein Punct \(P\) auf der Kugel und eine Zahl \(p\) finden, dergestalt, dass, wo auch noch ein anderer Punct \(V\) auf der Kugel angenommen wird,}
\[\EqKey{or-eq-13-2}a\cos VA+b\cos VB=p\cos VP \tag{2}\]
\emph{ist.}

\NFolio{MB2}{6}\Sp{Construction}. Heisse \(O\) der Mittelpunct der Kugel. Man ziehe eine Gerade \(f\), gleichgerichtet mit \(OA\), d. h. eine mit \(OA\) parallele Gerade, deren positive Richtung einerlei mit der Richtung von \(O\) nach \(A\) ist. Nach einer vorher beliebig festgesetzten Linieneinheit mache man in \(f\) den Abschnitt \(FG=a\), so dass die Richtung von \(F\) nach \(G\) die positive oder negative von \(f\) ist, je nachdem \(a\) eine positive oder negative Zahl ist. Durch \(G\) ziehe man eine Gerade \(g\), gleichgerichtet mit \(OB\), und mache darin \(GH=b\). Man verbinde \(F\) und \(H\) durch eine Gerade \(h\), bestimme die positive Richtung derselben nach Willkür, mache hiernach den Halbmesser \(OP\) gleichgerichtet mit \(h\) und setze die Zahl, nach welcher \(FH\) von der Linieneinheit gemessen wird, \(=p\), positiv, wenn die Richtung von \(F\) nach \(H\) die positive von \(h\) ist. Alsdann wird für jeden Ort von \(V\) auf der Kugel die Gleichung \Go{or-eq-13-2}{(2)} bestehen.

\Sp{Beweis}. Weil \(f\), \(g\), \(h\) mit \(OA\), \(OB\), \(OP\) gleiche Richtung haben, so ist (\Go{or-1-s1}{§. 1}), wenn man noch eine mit \(OV\) gleichgerichtete Gerade \(v\) zieht,
\[\cos vf=\cos VA,\quad \cos vg=\cos VB,\quad \cos vh=\cos VP.\]
Da ferner die Abschnitte \(FG\), \(GH\), \(FH\) in \(f\), \(g\), \(h\) den Zahlen \(a\), \(b\), \(p\) proportional sind, so ist die Gleichung \Go{or-eq-13-2}{(2)} identisch mit der für jede Lage von \(v\) bestehenden Gleichung \Go{or-eq-12-1}{(1)}, und daher gleichfalls für jeden Ort von \(V\) richtig.

\SecKey{1-s4}§. 4. \Sp{Zusätze}. \emph{a}) Nach der gemachten Construction bleibt es der Willkür überlassen, welche der beiden Richtungen von \(h\), ob \(FH\), oder \(HF\), man für die positive wählt. Im ersteren Falle hat man die Zahl \(p\), gleich \(FH\), positiv, im letzteren negativ zu nehmen; und wenn der mit \(FH\) gleichgerichtete Halbmesser \(OP\) ist, so ist der zu findende Punct im ersteren Falle \(P\), im letzteren der dem \(P\) diametral gegenüberliegende Punct oder der Gegenpunct von \(P\), er heisse \(P'\). Wie gehörig, bleibt in beiden Annahmen der Werth von \(p\cos VP\) derselbe, da, wo auch \(V\) liegen mag,
\[PV+VP'=180^{\circ},\]
und daher
\[\cos VP'=-\cos VP\]
ist.

\emph{b}) Nächst dem Puncte \(P\) und der Zahl \(p\) thun daher auch \(P'\) und \(-p\) der Forderung des Porisma Genüge; ausserdem aber kein anderer Punct \(Q\) und keine andere Zahl \(q\). Denn alsdann müsste \NFolio{MB2}{7}für jeden Ort von \(V\) die Summe \(a\cos VA+b\cos VB\) nicht allein \(=p\cos VP\), sondern auch \(=q\cos VQ\), mithin auch
\[p\cos VP=q\cos VQ \tag{\emph{a}}\]
sein. Lässt man aber in (\emph{a}) den beliebig zu wählenden Punct \(V\) das eine Mal mit \(P\), das andere Mal mit \(Q\) zusammenfallen, so kommt
\[p=q\cos PQ \text{ und } p\cos PQ=q,\]
folglich nach Elimination von \(q\)
\[p(1-\cos PQ^{2})=0,\]
und daher entweder
\[\cos PQ=1, \text{ oder } \cos PQ=-1, \text{ oder } p=0.\]
Im ersten Falle ist \(q=p\) und \(Q\) identisch mit \(P\); im zweiten ist \(q=-p\) und \(Q\) identisch mit \(P'\). Solange daher nicht \(p=0\), also auch nicht
\[a\cos VA+b\cos VB=0\]
ist, können der zu findende Punct und die zu findende Zahl keine anderen als \(P\) und \(p\), oder \(P'\) und \(-p\) sein.

Noch folgt aus diesen Schlüssen, dass, wenn in einer Gleichung, wie (\emph{a}), \(Q\) weder mit \(P\), noch mit dem Gegenpuncte von \(P\) identisch ist, sie nicht anders bestehen kann, als wenn \(p=0\) und \(q=0\) ist.

\emph{c}) Weil die Geraden \(f\), \(g\), \(h\), mit denen die Halbmesser \(OA\), \(OB\), \(OP\) parallel sind, in einer Ebene liegen, so liegt \(P\) mit \(A\) und \(B\) in einem Hauptkreise. Und da, wie wir eben gesehen haben, der der Gleichung \Go{or-eq-13-2}{(2)} genugthuende Punct \(P\) nur auf die in \Go{or-1-s3}{§. 3} gezeigte Weise gefunden werden kann, so schliessen wir noch: dass, wenn für gewisse drei Puncte \(A\), \(B\), \(P\) der Kugelfläche und ihnen zugehörige Coëfficienten \(a\), \(b\), \(p\), wo auch ein vierter Punct \(V\) auf der Fläche angenommen werden mag, die Gleichung \Go{or-eq-13-2}{(2)} besteht, erstere drei Puncte in einem Hauptkreise liegen.

\emph{d}) In dem besonderen Falle, wenn
\[a\cos VA+b\cos VB=0,\]
und daher, nach dem Zusatz \emph{b}), entweder \(b=-a\) und \(B\) mit \(A\) identisch, oder \(b=a\) und \(B\) der Gegenpunct von \(A\) ist, wird \(p=0\) und \(P\) unbestimmbar. In dem zu construirenden Dreiecke \(FGH\) fällt alsdann \(H\) mit \(F\) zusammen.

\SecKey{1-s5}§. 5. Das in \Go{or-1-s3}{§. 3} bewiesene Porisma lässt sich auch auf Systeme von drei und mehreren mit ihren Coëfficienten gegebenen Puncten der Kugelfläche ausdehnen. Denn sind zuerst drei Punkte \(A\), \(B\), \(C\) \NFolio{MB2}{8}mit den resp. Coëfficienten \(a\), \(b\), \(c\) gegeben, und hat man aus den zwei ersteren auf die im Vorigen gezeigte Art \(P\) und \(p\) dergestalt bestimmt, dass für jeden Ort von \(V\),
\[a\cos VA+b\cos VB=p\cos VP\]
ist, so kann man auf gleiche Weise aus \(P\), \(p\) und \(C\), \(c\) einen neuen Punct \(Q\) mit seinem Coëfficienten \(q\) so bestimmen, dass
\[p\cos VP+c\cos VC=q\cos VQ,\]
und somit
\[\EqKey{or-eq-21-3}a\cos VA+b\cos VB+c\cos VC=q\cos VQ \tag{3}\]
ist. Nur darf zwischen den mit ihren Coëfficienten gegebenen Puncten nicht die Beziehung
\[a\cos VA+b\cos VB+c\cos VC=0\]
stattfinden, indem sonst \(q=0\) sein und \(Q\) unbestimmbar bleiben würde. Es würde dieser Fall dann eintreten, wollte man, nachdem \(P\) und \(p\) aus \(A\), \(B\) und \(a\), \(b\) bestimmt worden, \(A\), \(B\), \(P\) und \(a\), \(b\), \(-p\) die mit ihren Coëfficienten gegebenen Puncte sein lassen.

Wie im vorigen Paragraphen zeigt sich ferner auch hier, dass für \(Q\) auch sein Gegenpunct \(Q'\) genommen werden kann, und alsdann \(q\) in \(-q\) zu verwandeln ist; dass aber ausser \(Q\), \(Q'\) nicht noch ein dritter Punct der Gleichung \Go{or-eq-21-3}{(3)} Genüge thut. Endlich leuchtet ein, dass, wenn \(A\), \(B\), \(C\) in einem Hauptkreise liegen, in demselben (auch \(P\) und mithin) auch \(Q\) sich finden wird.

Auf dieselbe Art, wie von zwei zu drei Puncten, kann man nun weiter von drei Puncten zu vier u. s. w. fortgehen und damit folgendes allgemeine Porisma aufstellen:

\Sp{Porisma}. \emph{Zu zwei oder mehreren auf der Oberfläche einer Kugel gegebenen Puncten \(A\), \(B\), \(C\), \(\ldots\) und ihnen zugehörigen gegebenen Coëfficienten \(a\), \(b\), \(c\), \(\ldots\) lassen sich immer noch ein und nicht mehr als ein Paar Gegenpuncte \(P\) und \(P'\) und diesen zugehörige Coëfficienten \(p\) und \(p'\), welche einander gleich und entgegengesetzt sind, finden, dergestalt, dass für jeden Ort eines noch anderen Punctes \(V\) auf der Kugel}
\[a\cos VA+b\cos VB+c\cos VC+\ldots=p\cos VP=p'\cos VP'\]
\emph{ist, --- mit alleiniger Ausnahme des Falles, wenn die Summe}
\[a\cos VA+b\cos VB+c\cos VC+\ldots=0\]
\emph{ist. --- Liegen die gegebenen Puncte \(A\), \(B\), \(C\), \(\ldots\) in einem Hauptkreise, so sind in demselben auch \(P\) und \(P'\) enthalten.}

Mag nur noch bemerkt werden, dass man, statt wie im Vorigen von zwei zu drei und mehreren Puncten fortzugehen, den Beweis \NFolio{MB2}{9}dieses Satzes auch geradezu dadurch führen kann, dass man eine gebrochene Linie \(FGHI\ldots N\) construirt, deren Theile \(FG\), \(GH\), \(HI\), \(\ldots\) resp. mit den Halbmessern \(OA\), \(OB\), \(OC\), \(\ldots\) parallel und ihrer Länge nach mit \(a\), \(b\), \(c\), \(\ldots\) proportional sind, und dass man die beiden Endpuncte \(F\) und \(N\) dieser Linie mit einer Geraden verbindet. Der Halbmesser \(OP\) ist alsdann dieser Geraden parallel zu ziehen und der Coëfficient \(p\) dem Abschnitte \(FN\) in demselben Verhältnisse, wie \(a\) dem \(FG\), \(b\) dem \(GH\), etc., proportional zu nehmen. Denn nach diesen Bestimmungen drückt die obige Formel den ohne Weiteres verständlichen Satz aus, dass die Summe der Projectionen der einzelnen Theile der gebrochenen Linie \(FG\ldots N\) auf eine mit \(OV\) parallel gezogene Gerade der auf dieselbe Gerade projicirten Linie \(FN\) gleich ist, welche die beiden Endpuncte der gebrochenen verbindet. --- Fallen diese zwei Puncte zusammen, so tritt der specielle Fall ein, dass \(p=0\) und \(OP\) unbestimmbar wird.

\SecKey{1-s6}§. 6. \Sp{Porisma}. \emph{Sind drei in einem Hauptkreise liegende Puncte \(A\), \(B\), \(P\) gegeben, von denen keiner mit dem anderen identisch, oder des anderen Gegenpunct ist, so lassen sich drei in solchen Verhältnissen zu einander stehende Zahlen \(a\), \(b\), \(p\) finden, dass für jeden Ort eines vierten Punctes \(V\) der Kugelfläche stets}
\[\EqKey{or-eq-26-2}a\cos VA+b\cos VB=p\cos VP \tag{2}\]
\emph{ist.}

\Sp{Construction}. In der Ebene des Hauptkreises oder in einer damit parallelen Ebene ziehe man (\Go{or-fig-MB2_004.1}{Fig. 1}) drei sich nicht in einem Puncte schneidende Gerade \(f\), \(g\), \(h\), welche resp. mit \(OA\), \(OB\), \(OP\) gleichgerichtet sind, und nenne \(F\), \(G\), \(H\) die Durchschnitte von \(h\) mit \(f\), von \(f\) mit \(g\), von \(g\) mit \(h\), so stehen die Abschnitte \(FG\), \(GH\), \(FH\) in den gesuchten Verhältnissen.

Der Beweis ist derselbe, wie der für das Porisma in \Go{or-1-s3}{§. 3}.

\SecKey{1-s7}§. 7. \Sp{Zusätze}. \emph{a}) Die Verhältnisse zwischen den drei Zahlen haben nur auf eine Weise bestimmbare Werthe. Denn könnten sich die Zahlen, ausser wie \(a:b:p\), auch wie \(a':b':p\) verhalten, so müsste nächst \Go{or-eq-26-2}{(2)} noch
\[a'\cos VA+b'\cos VB=p\cos VP,\]
mithin
\[(a-a')\cos VA+(b-b')\cos VB=0\]
sein, woraus, da nicht \(a'=a\) und \(b'=b\) sein soll, der hier ausgeschlossene Fall folgen würde, dass \(B\) mit \(A\) identisch, oder der Gegenpunct von \(A\) wäre (\Go{or-1-s4}{§. 4}, \emph{b}).

\NFolio{MB2}{10}\emph{b}) Die nur auf eine Weise bestimmbaren Verhältnisse zwischen \(a\), \(b\), \(p\) sind den Verhältnissen zwischen den Seiten eines Dreiecks \(FGH\) gleich, dessen Winkel von den zwischen \(A\), \(B\), \(P\) begriffenen Bögen gemessen werden, und es müssen daher alle die aus der Trigonometrie bekannten Relationen zwischen den Seiten und Winkeln eines Dreiecks auch zwischen den Zahlen \(a\), \(b\), \(p\) und den von den Puncten \(A\), \(B\), \(P\) begrenzten Bögen stattfinden.

Zu diesen Relationen kann man auch geradezu mittelst der Gleichung \Go{or-eq-26-2}{(2)} durch passende Annahme des unbestimmten Punctes \(V\) gelangen. Um dieses nur an zwei Beispielen zu zeigen, so kommt, wenn man \(V\) successive mit \(A\), \(B\), \(P\) zusammenfallen lässt,
\[\begin{aligned} &a+b\cos AB=p\cos AP, \\ &a\cos AB+b=p\cos BP, \\ &a\cos AP+b\cos BP=p; \end{aligned}\]
und wenn man diese drei Gleichungen resp. mit \(a\), \(b\), \(p\) multiplicirt und sie hierauf addirt,
\[aa+bb+2ab\cos AB=pp,\]
die bekannte Relation zwischen den drei Seiten und einem Winkel eines Dreiecks.

Man nehme ferner den Punct \(V\) im Hauptkreise \(ABP\) also liegend an, dass nach zuvor festgesetzter positiver Richtung dieses Kreises der Bogen \(VB\), d. i. der von dem zuerst geschriebenen Puncte \(V\) nach dieser Richtung bis zum zweiten \(B\) fortgezählte Bogen, \(=90^{\circ}\) ist. Dadurch wird, wie auch \(A\) und \(P\) gegen \(B\) liegen mögen,
\[\begin{aligned} VA&=VB-AB=90^{\circ}-AB, \\ VP&=VB-PB=90^{\circ}-PB, \end{aligned}\]
und die Gleichung \Go{or-eq-26-2}{(2)} reducirt sich auf
\[a\sin AB=p\sin PB\FnM{or1}.\]\FnT{or1}{Nicht ganz überflüssig dürfte hier noch die Erinnerung sein, dass in diesen und anderen Formeln, in denen Sinus von Bögen vorkommen, stets die Stellung der zwei Buchstaben mit berücksichtigt werden muss, durch welche der Bogen ausgedrückt wird. Denn da alle in demselben Hauptkreise liegende Bögen nach einerlei Richtung zu rechnen sind, so hat man \[AB+BA=360^{\circ},\quad \text{ folglich } \sin BA=-\sin AB,\] während \[\cos BA=\cos AB\] ist.}\NFolio{MB2}{11}Aehnlicher Weise findet sich, wenn man \(V\) so bestimmt, dass \(VA=90^{\circ}\) wird,
\[b\sin AB=p\sin AP;\]
mithin verhalten sich
\[a:b:p=\sin PB:\sin AP:\sin AB,\]
d. i. die Seiten eines Dreiecks wie die Sinus der gegenüberstehenden Winkel.

\emph{c}) Das letzterhaltene Resultat wird noch symmetrischer, wenn man \(C\) und \(-c\) statt \(P\) und \(p\), und daher
\[a\cos VA+b\cos VB+c\cos VC=0\]
statt \Go{or-eq-26-2}{(2)} schreibt. Denn hierbei müssen sich verhalten
\[a:b:c=\sin BC:\sin CA:\sin AB.\]

Die Substitution dieser Verhältnisswerthe von \(a\), \(b\), \(c\) in der vorhergehenden Gleichung gibt den bekannten Satz, dass, wenn \(A\), \(B\), \(C\) drei Puncte eines Hauptkreises sind, für jeden vierten Punct \(V\) der Kugelfläche
\[\sin BC\cos VA+\sin CA\cos VB+\sin AB\cos VC=0\]
ist.

\SecKey{1-s8}§. 8. \Sp{Porisma}. \emph{Zu vier Puncten \(A\), \(B\), \(C\), \(Q\) der Kugelfläche, von denen keine drei in einem Hauptkreise liegen, lassen sich immer vier in solchen, nur auf eine Weise bestimmbaren Verhältnissen stehende Zahlen \(a\), \(b\), \(c\), \(q\) finden, dass für jeden Ort eines fünften Punctes \(V\) der Fläche}
\[\EqKey{or-eq-35-3}a\cos VA+b\cos VB+c\cos VC=q\cos VQ \tag{3}\]
\emph{ist.}

\Sp{Beweis}. Sei \(P\) einer der beiden Durchschnitte der Hauptkreise \(AB\) und \(CQ\), so liegen \(A\), \(B\), \(P\) in einem Hauptkreise, und man kann daher (\Go{or-1-s6}{§. 6}) drei in solchen Verhältnissen zu einander stehende Zahlen \(a\), \(b\), \(p\) finden, dass
\[a\cos VA+b\cos VB=p\cos VP \tag{\emph{a}}\]
ist. Da ferner auch \(P\), \(C\), \(Q\) in einem Hauptkreise liegen, so lassen sich aus demselben Grunde zwei zu \(p\) in solchen Verhältnissen stehende Zahlen \(c\), \(q\) finden, dass
\[p\cos VP+c\cos VC=q\cos VQ \tag{\emph{b}}\]
ist. Mithin muss auch die Gleichung \Go{or-eq-35-3}{(3)}, als die Summe von (\emph{a}) und (\emph{b}), bestehen.

\NFolio{MB2}{12}Gäbe es aber noch drei andere Verhältnisse \(a':b':c':q\), welche gleichfalls der Gleichung \Go{or-eq-35-3}{(3)} Genüge thäten, wäre also nächst \Go{or-eq-35-3}{(3)} noch
\[a'\cos VA+b'\cos VB+c'\cos VC=q\cos VQ,\]
so müsste sein
\[(a-a')\cos VA+(b-b')\cos VB+(c-c')\cos VC=0,\]
und es müssten hiernach \(A\), \(B\), \(C\) in einem Hauptkreise liegen (\Go{or-1-s4}{§. 4}, \emph{c}), was gegen die Voraussetzung ist.

\SecKey{1-s9}§. 9. \Sp{Zusätze}. \emph{a}) \emph{Sind demnach drei nicht in einem Hauptkreise liegende Puncte \(A\), \(B\), \(C\) der Kugelfläche gegeben, so ist durch sie und durch die Verhältnisse zwischen gewissen ihnen beizulegenden Coëfficienten jeder vierte Punct \(Q\) der Fläche bestimmbar.} Liegt dabei \(Q\) mit zweien der drei Puncte \(A\), \(B\), \(C\) in einem Hauptkreise, so ist er schon durch diese zwei allein bestimmbar, und der Coëfficient des dritten Punctes ist null. Fällt aber \(Q\) mit einem der drei gegebenen Puncte zusammen, so ist jeder der Coëfficienten der beiden anderen null.

\emph{b}) Liegen \(A\), \(B\), \(C\), \(Q\) in einem Hauptkreise, so lassen sich in \Go{or-eq-35-3}{(3)} die Verhältnisse zwischen \(a\), \(b\), \(c\), \(q\) auf unendlich viele Arten bestimmen. Denn alsdann ist \(Q\) schon durch \(A\) und \(B\) allein, sowie durch \(B\) und \(C\) allein bestimmbar, und man kann demgemäss
\[\begin{aligned} f\cos VA+g\cos VB&=r\cos VQ, \\ h\cos VB+i\cos VC&=s\cos VQ \end{aligned}\]
setzen, wo die Verhältnisse \(f:g:r\) und \(h:i:s\) nur auf eine Weise bestimmbar sind. Hieraus folgt
\[f\cos VA+(g+hx)\cos VB+ix\cos VC=(r+sx)\cos VQ;\]
mithin verhält sich
\[a:b:c:q=f:g+hx:ix:r+sx,\]
was auch dem \(x\) für ein Werth beigelegt werden mag; und es kann folglich eines der Verhältnisse zwischen \(a\), \(b\), \(c\), \(q\) nach Willkür bestimmt werden.

Eben so zeigt sich, dass bei einer Gleichung zwischen \(5\), \(6\), \(\ldots\) in einem Hauptkreise liegenden Puncten von den Verhältnissen zwischen ihren Coëfficienten irgend \(2\), \(3\), \(\ldots\) beliebig bestimmt werden können.

\emph{c}) Aehnlicherweise verhält es sich bei einer Gleichung zwischen mehr als vier Puncten, von denen keine drei in einem Hauptkreise liegen. Denn da in diesem Falle zwischen je vier Puncten eine \NFolio{MB2}{13}Gleichung stattfindet, in welcher die Coëfficienten in nur auf eine Weise bestimmbaren Verhältnissen stehen, so werden hier bei einer Gleichung zwischen \(5\), \(6\), \(\ldots\) Puncten irgend \(1\), \(2\), \(\ldots\) dieser Verhältnisse nach Belieben angenommen werden können.

\ShortRule
\Head{\HeadMark{1-h43}{Grundzüge eines sphärischen Algorithmus}Grundzüge eines sphärischen Algorithmus.}
\SecKey{1-s10}§. 10. Wie wir im Vorhergehenden gesehen haben, kann jeder Punct der Kugelfläche durch Hülfe dreier anderer Puncte der Fläche, welche nicht in einem Hauptkreise begriffen sind, und durch gewisse ihnen beizulegende Coëfficienten bestimmt werden. Der Gedanke liegt nahe, diese Bestimmungsweise eines Punctes auf der Kugel zu einer Coordinatenmethode für die Kugel zu benutzen, und damit, --- weil jede geometrische Untersuchung durch eine Rechnung mit Coordinaten geführt werden kann, --- auf die im Obigen entwickelten Formeln und deren Eigenschaften eine analytische Sphärik zu gründen zu suchen.

Zu dem Ende wollen wir fürs Erste die in jedem Gliede aller bisherigen Formeln auf gleiche Art wiederkehrenden Zeichen \emph{cos} und \(V\) der Kürze willen weglassen, und daher statt
\[a\cos VA+b\cos VB=p\cos VP,\quad a\cos VA+b\cos VB+..=0,\]
u. s. w. von jetzt an schreiben
\[aA+bB=pP,\quad aA+bB+..=0,\quad \text{u. s. w.,}\]
und diese Gleichungen, deren Glieder dem Scheine nach Puncte der Kugelfläche mit numerischen Coëfficienten sind, \emph{sphärische Gleichungen} nennen. Es erhellet von selbst, dass man mit diesen abgekürzten Gleichungen alle die Operationen vorzunehmen berechtigt ist, bei denen ihre Glieder von der angegebenen Form bleiben; dass man sie also zu einander addiren, von einander subtrahiren, mit irgend einer Zahl multipliciren oder dividiren, und Glieder von der einen Seite des Gleichheitszeichens auf die andere mit dem entgegengesetzten Vorzeichen bringen darf.

\SecKey{1-s11}§. 11. Wie nun mit Anwendung solcher Gleichungen irgend eine Aufgabe der Sphärik in Rechnung gesetzt, und wie nach vollbrachter Rechnung von den Endgleichungen das gesuchte Resultat abgelesen werden kann, --- die hierzu dienenden Sätze haben wir zwar bereits kennen gelernt: besserer Uebersicht wegen sollen sie \NFolio{MB2}{14}aber mit noch einigen nachträglichen Bemerkungen hier kürzlich zusammengestellt werden.

I) In Bezug auf zwei Puncte \(A\) und \(B\) der Kugelfläche, die weder mit einander identisch, noch Gegenpuncte von einander sind, kann man (\Go{or-1-s6}{§. 6}) jeden dritten Punct \(P\), welcher mit ihnen in einem Hauptkreise liegt, setzen
\[P=aA+bB.\]

Dabei verhält sich (\Go{or-1-s7}{§. 7}, \emph{b})
\[1:a:b=\sin AB:\sin PB:\sin AP\]
und hat man daher die identische Gleichung
\[\sin AB.P=\sin PB.A+\sin AP.B.\]
Für \(AB=90^{\circ}\) wird dieselbe
\[P=\cos AP.A+\sin AP.B.\]
Ist \(P\) der Mittelpunct von \(AB\), und daher
\[AP=PB=\frac{1}{2}AB,\]
so wird
\[1:a:b=\sin AB:\sin\frac{1}{2}AB:\sin\frac{1}{2}AB=2\cos\frac{1}{2}AB:1:1,\]
und folglich
\[2\cos\frac{1}{2}AB.P=A+B.\]

Man bemerke hierbei noch, dass jedem Bogen zwei Mittelpuncte zukommen, von denen der eine der Gegenpunct des anderen ist. Dasselbe lässt auch die Gleichung erkennen, da
\[\cos\frac{1}{2}AB=\cos\frac{1}{2}(AB+180^{\circ}\pm 180^{\circ})\]
zwei einander gleiche und entgegengesetzte Werthe hat.

II) \emph{In Bezug auf drei Puncte \(A\), \(B\), \(C\) der Kugelfläche, welche nicht in einem Hauptkreise liegen, kann man jeden vierten Punct \(P\) der Fläche setzen:}
\[P=aA+bB+cC,\]
\emph{wo \(a\), \(b\), \(c\) nur auf eine Weise bestimmbare Zahlen sind} (\Go{or-1-s9}{§. 9}, \emph{a}).

III) In jedem Gliede einer sphärischen Gleichung kann, seinem Werthe unbeschadet, statt des Punctes, welchen das Glied enthält, auch sein Gegenpunct gesetzt werden; nur muss zugleich dem Coëfficienten das entgegengesetzte Zeichen gegeben werden. Wenn man daher, wie in der Folge immer geschehen soll, den Gegenpunct eines anderen durch den nämlichen, aber accentuirten Buchstaben bezeichnet, so kann man statt
\[aA+bB+..=pP\]
z. B. auch schreiben
\[aA-bB'+..=-pP'.\]

\NFolio{MB2}{15}IV) Aus jeder sphärischen Gleichung, wie
\[aA+bB+..=pP, \tag{\emph{a}}\]
ist zu schliessen
\[a\cos VA+b\cos VB+..=p\cos VP, \tag{\emph{b}}\]
wo auch der Punct \(V\) auf der Kugelfläche liegen mag. Wenn es daher im Folgenden heisst, dass in einer Gleichung, wie (\emph{a}), an die Stelle von \(V\) ein bestimmter Punct, etwa \(A\), gesetzt werden soll, so ist damit begreiflich die Substitution des \(A\) für \(V\) in (\emph{b}) gemeint, als wodurch
\[a+b\cos AB+..=p\cos AP\]
erhalten wird.

V) Jedes Aggregat von Gliedern (\Go{or-1-s5}{§. 5}) kann, dafern es nicht null ist, einem einzigen Gliede gleich gesetzt werden, wie
\[aA+bB+cC+..=pP,\quad \text{ also auch } =-pP'. \tag{\emph{a}}\]
Dabei sind der Punct \(P\), oder \(P'\), und sein Coëfficient \(p\), oder \(-p\), aus den Puncten und deren Coëfficienten im Aggregate nur auf eine Weise bestimmbar; und wenn \(A\), \(B\), \(C\), \(\ldots\) in einem Hauptkreise liegen, so ist in demselben auch \(P\) begriffen.

Weil der aus \(A\), \(B\), \(C\), \(\ldots\) und \(a\), \(b\), \(c\), \(\ldots\) bestimmbare Coëfficient sowohl \(p\) als \(-p\) sein kann, so erkennt man schon im Voraus, dass die Gleichung, welche ihn bestimmt, eine rein quadratische sein muss. Dies haben wir bereits in \Go{or-1-s7}{§. 7}, \emph{b} bei einem Aggregate von nur zwei Gliedern bestätigt gesehen, und dasselbe lässt sich ganz auf dieselbe Weise auch bei einem Aggregate von mehreren Gliedern zeigen. Setzt man nämlich in (\emph{a}) statt \(V\) nach und nach \(A\), \(B\), \(C\), \(\ldots\) und \(P\), multiplicirt die hervorgehenden Gleichungen resp. mit \(a\), \(b\), \(c\), \(\ldots\) und \(p\), und addirt sie hierauf, so ergiebt sich
\[aa+bb+cc+..+2ab\cos AB+2ac\cos AC+2bc\cos BC+\ldots=pp.\]

Wenn übrigens im Folgenden bloss ausgedrückt werden soll, dass \(P\) der durch \(A\), \(B\), \(\ldots\) und \(a\), \(b\), \(\ldots\) bestimmbare Punct ist, ohne dass man zugleich auf dessen Coëfficienten Rücksicht nimmt, so wird man sich statt \((=)\) des Zeichens \((\equiv)\) bedienen und hiernach
\[P\equiv aA+bB+\ldots\]
schreiben.

VI) \emph{Kommt man durch Rechnung auf eine Gleichung zwischen zwei Puncten, wie}
\[aA=bB,\]
\emph{und weiss man, dass die Coëfficienten \(a\) und \(b\) nicht null sind, so ist daraus zu schliessen, dass entweder \(B\) identisch mit \(A\) und \(b=a\),} \NFolio{MB2}{16}\emph{oder \(B\) der Gegenpunct von \(A\) und \(b=-a\) ist. Weiss man aber, dass \(B\) weder mit \(A\) identisch, noch der Gegenpunct von \(A\) ist, so hat man zu schliessen, dass \(a=0\) und \(b=0\) ist} (\Go{or-1-s4}{§. 4}, \emph{b}).

VII) \emph{Kommt man auf eine Gleichung zwischen drei Puncten, wie}
\[aA+bB+cC=0,\]
\emph{und weiss man, dass \(a\), \(b\), \(c\) nicht einzeln null sind, so hat man zu folgern, dass \(A\), \(B\), \(C\) in einem Hauptkreise liegen} (\Go{or-1-s4}{§. 4}, \emph{c}), \emph{und dass sich}
\[\sin BC:\sin CA:\sin AB=a:b:c\]
\emph{verhält.}

\emph{Weiss man aber, dass \(A\), \(B\), \(C\) nicht in einem Hauptkreise liegen, so müssen \(a\), \(b\), \(c\) einzeln null sein.} --- Denn wären z. B. \(a\) und \(b\) nicht null, und setzte man alsdann
\[aA+bB=pP,\]
so wäre \(P\) ein mit \(A\) und \(B\) in einem Hauptkreise liegender und folglich von \(C\) und \(C'\) verschiedener Punct. Zugleich aber hätte man
\[\begin{gathered} pP+cC=0,\quad \text{ folglich (VI) } p=0,\quad c=0, \\ \text{ folglich } aA+bB=0; \end{gathered}\]
folglich \(B\) mit \(A\) oder mit \(A'\) identisch, welches gegen die Voraussetzung ist, dass \(A\), \(B\), \(C\) nicht in einem Hauptkreise liegen.

VIII) Auf ähnliche Art lässt sich darthun, dass, wenn man zu einer Gleichung zwischen noch mehreren Puncten
\[aA+bB+cC+\ldots=0\]
gelangt, von denen alle mit Ausnahme eines, es sei \(A\), in einem Hauptkreise liegen, der Coëfficient \(a\) dieses einen \(=0\), und folglich auch
\[bB+cC+\ldots=0\]
sein muss.

\SecKey{1-s12}§. 12. Unter der Voraussetzung, dass die Kugelfläche unendlich gross, und dass der Theil ihrer Fläche, in welchem die in Betracht kommenden Puncte liegen, an sich endlich, also gegen die ganze Fläche unendlich klein ist, können wir diesen Theil als eben, die in ihm enthaltenen Bögen von Hauptkreisen als gerade Linien ansehen und statt der Sinus solcher Bögen die Bögen selbst, oder vielmehr die geraden Linien, welche jetzt ihre Stelle vertreten, setzen. Die Gleichung
\[aA+bB=pP\] \NFolio{MB2}{17}wird daher jetzt ausdrücken, dass \(P\) mit \(A\) und \(B\) in einer Geraden liegt, und dass sich
\[a:b:p=PB:AP:AB\]
verhält, und folglich
\[p=a+b\]
ist; mit anderen Worten: dass \(P\) der Schwerpunct von \(A\) und \(B\) mit den Gewichten \(a\) und \(b\) ist. Eben so wird jetzt durch die Gleichung
\[aA+bB+cC=qQ, \text{ oder } (a+b)P+cC=qQ\]
ausgedrückt, dass \(Q\) der Schwerpunct von \(P\), \(C\) mit den Gewichten \(a+b\), \(c\) und mithin der Schwerpunct von \(A\), \(B\), \(C\) mit den Gewichten \(a\), \(b\), \(c\) ist; auch ist dabei
\[q=a+b+c.\]
Analoges gilt von Systemen noch mehrerer Puncte in einer Ebene.

Diejenigen Leser, welche von meinem »barycentrischen Calcul« Kenntniss genommen haben, werden sich erinnern, dass ich daselbst das Verhalten eines Punctes, als Schwerpunctes, zu zwei oder mehreren anderen durch Gleichungen von ganz derselben Form ausgedrückt habe. Von dem barycentrischen Calcul, insofern er sich auf Puncte beschränkt, die in einer Ebene liegen, kann man daher den gegenwärtigen Algorithmus als eine eben solche Erweiterung ansehen, wie es die Sphärik von der Planimetrie ist.

Aber auch umgekehrt lassen sich aus den Principien der Lehre vom Schwerpuncte die Hauptsätze, auf denen der sphärische Calcul beruht, ableiten; und ich achte, dieses zu zeigen, um so weniger für überflüssig, als sich damit einige für den sphärischen Calcul selbst nicht unwichtige Folgerungen ergeben werden.

\SecKey{1-s13}§. 13. Von den in den Puncten \(A\), \(B\), \(C\), \(\ldots\) einer Kugelfläche angebrachten Gewichten \(a\), \(b\), \(c\), \(\ldots\), welche zum Theil auch negativ, d. h. solche sein können, die, statt nach unten, nach oben hin drücken, sei \(S\) der Schwerpunct. Dieser wird im Allgemeinen nicht in der Kugelfläche liegen; man wird aber immer ein solches Gewicht \(o\) im Mittelpuncte \(O\) der Kugel hinzufügen können, dass der Schwerpunct von \(a\), \(b\), \(c\), \(\ldots\) und \(o\) in die Oberfläche fällt. Nach dem Satze nämlich, dass der Schwerpunct eines Systems von Gewichten unverändert bleibt, wenn man einige derselben in dem Schwerpuncte, den letztere für sich haben, sich vereinigen lässt, ist der Schwerpunct, er heisse \(P\), der in \(A\), \(B\), \(C\), \(\ldots\) und \(O\) angebrachten Gewichte \(a\), \(b\), \(c\), \(\ldots\) und \(o\) einerlei mit dem Schwerpuncte eines in \(S\) angebrachten Gewichtes \(s\), gleich \(a+b+c+\ldots\), \NFolio{MB2}{18}und des in \(O\) wirkenden Gewichtes \(o\), also einerlei mit dem Puncte, welcher die Linie \(SO\) in dem Verhältnisse von \(o\) zu \(s\) theilt. Soll daher, wie verlangt wird, der Schwerpunct \(P\) der Gewichte \(a\), \(b\), \(c\), \(\ldots\) und \(o\) in die Kugelfläche fallen, so hat man für ihn einen der zwei Puncte zu nehmen, in welchen \(SO\) die Kugelfläche schneidet, und das Gewicht \(o\) so zu bestimmen, dass
\[o:s=SP:PO.\]

Auf eine willkürlich gelegte Ebene fälle man nun von \(A\), \(B\), \(C\), \(\ldots\) und \(O\), \(P\) die Perpendikel \(AA_1\), \(BB_1\), \(CC_1\), \(\ldots\) und \(OO_1\), \(PP_1\), so ist zufolge der Haupteigenschaft des Schwerpunctes
\[a.AA_1+b.BB_1+c.CC_1+\ldots+o.OO_1=(s+o)PP_1,\]
worin \(OO_1=0\) wird und mithin das Glied \(o.OO_1\) wegfällt, wenn man die Ebene durch den Mittelpunct \(O\) der Kugel selbst legt. Unter dieser Annahme, und wenn ein in \(O\) auf der Ebene errichtetes Perpendikel die Kugelfläche in \(V\) trifft, sind aber \(AA_1\), \(BB_1\), \(CC_1\), \(\ldots\) und \(PP_1\) gleich den mit dem Kugelhalbmesser multiplicirten Cosinus der Bögen \(VA\), \(VB\), \(VC\), \(\ldots\) und \(VP\). Dadurch wird
\[a\cos VA+b\cos VB+c\cos VC+\ldots=(s+o)\cos VP,\]
und es ist somit das Porisma in \Go{or-1-s5}{§. 5} bewiesen, indem der Ort von \(V\) auf der Kugelfläche eben so willkürlich, als die Lage der Ebene ist, von welcher \(V\) abhängt.

\SecKey{1-s14}§. 14. \Sp{Zusätze und Folgerungen}. \emph{a}) Die sphärische Gleichung
\[aA+bB+cC+\ldots=pP,\]
wo \(p\) statt des vorigen \(s+o\) oder \(a+b+c+\ldots+o\) geschrieben worden, hat hiernach die statische Bedeutung, dass die in den Puncten \(A\), \(B\), \(C\), \(\ldots\) der Kugelfläche und im Mittelpuncte \(O\) der Kugel angebrachten Gewichte \(a\), \(b\), \(c\), \(\ldots\) und \(o\), gleich \(p-a-b-c-\ldots\), den Punct \(P\) der Fläche zum Schwerpuncte haben, oder, was dasselbe sagt: dass der Schwerpunct der Gewichte \(a\), \(b\), \(c\), \(\ldots\) in \(A\), \(B\), \(C\), \(\ldots\) einerlei ist mit dem Schwerpuncte der zwei Gewichte
\[a+b+c+\ldots-p \text{ und } p\]
in \(O\) und \(P\).

Man kann sich dieses dadurch veranschaulichen, dass man sich die in \(A\), \(B\), \(C\), \(\ldots\) mit den Gewichten \(a\), \(b\), \(c\), \(\ldots\) belastete Kugel auf eine horizontale Tafel gelegt denkt. Denn alsdann wird die Kugel, wenn sie an sich ganz massenlos ist, oder, was hier auf dasselbe hinauskommt, wenn der Schwerpunct ihrer ursprünglichen Masse ihr Mittelpunct ist, nur dann im Gleichgewichte sein, wenn \NFolio{MB2}{19}sie die Tafel entweder in \(P\), oder im Gegenpuncte von \(P\) berührt. Das eine Gleichgewicht wird ein stabiles, das andere ein nicht stabiles sein. --- Ist
\[aA+bB+cC+\ldots=0,\]
so fällt der Schwerpunct der Gewichte \(a\), \(b\), \(c\), \(\ldots\) in den Mittelpunct der Kugel, und die auf die Tafel gelegte Kugel bleibt in jeder Lage in Ruhe.

\emph{b}) Dass von den Gewichten \(a\), \(b\), \(\ldots\) und \(p-a-b-\ldots\) in \(A\), \(B\), \(\ldots\) und \(O\) der Schwerpunct \(P\) ist, wird barycentrisch ausgedrückt durch
\[aA+bB+\ldots+(p-a-b-\ldots)O=pP,\]
oder
\[aA+bB+\ldots=pP+(a+b+\ldots-p)O.\]

Hiervon unterscheidet sich die dasselbe besagende sphärische Gleichung bloss dadurch, dass in ihr das Glied mit dem Mittelpuncte \(O\) fehlt. Will man daher umgekehrt eine sphärische Gleichung in eine barycentrische verwandeln, so hat man nur auf der einen oder der anderen Seite des Gleichheitszeichens den Mittelpunct der Kugel mit einem Coëfficienten von der Grösse hinzuzusetzen, dass die Summe der Coëfficienten auf beiden Seiten gleich gross wird.

\emph{c}) Ist sphärisch
\[aA+bB=pP,\]
und daher \(P\) der Schwerpunct der in \(A\), \(B\) und \(O\) befindlichen Gewichte \(a\), \(b\) und \(p-a-b\), so liegt, nach der Theorie des Schwerpunctes, \(P\) mit \(A\), \(B\) und \(O\) in einer Ebene, und es verhalten sich \(a\) und \(b\) wie die Dreiecke \(PBO\) und \(POA\) (Baryc. Calc. \GoV{I}{or-1.1-s23}{§. 23}). Dies stimmt auch, wie gehörig, mit dem Obigen (\Go{or-1-s11}{§. 11}, VII) überein, wonach \(P\) mit \(A\) und \(B\) in einem Hauptkreise liegt, und sich
\[a:b=\sin BP:\sin PA\]
verhält. Denn, den Halbmesser der Kugel gleich \(1\) gesetzt, ist (\Go{or-fig-MB2_019.2}{Fig. 2}) das Dreieck
\[PBO=\frac{1}{2}\sin BP\]
und
\[POA=\frac{1}{2}\sin PA.\]

\Figs{\OneFig{MB2_019.2}{2}}
\emph{d}) Hat man die sphärische Gleichung
\[aA+bB+cC=pP,\]
so ist \(P\) der Schwerpunct von \(A\), \(B\), \(C\) und \(O\) mit den Gewichten \NFolio{MB2}{20}\(a\), \(b\), \(c\) und \(p-a-b-c\), und es verhalten sich folglich (Baryc. Calc. \GoV{I}{or-1.1-s25}{§. 25})
\[a:b:c \text{ wie die Pyramiden } OPBC:OPCA:OPAB.\]

Es ist aber von der Pyramide \(OPBC\), wenn \(P\) als Spitze derselben betrachtet, und der Kugelhalbmesser, wie vorhin, gleich \(1\) gesetzt wird, die Basis \(OBC=\frac{1}{2}\sin BC\), die Höhe gleich dem Sinus des von \(P\) auf \(BC\) gefällten sphärischen Perpendikels, welches \(\varphi\) heisse, und daher
\[OPBC=\frac{1}{6}\sin BC\sin\varphi.\]
Analoges gilt von den beiden anderen Pyramiden, und wir sind somit durch die Theorie des Schwerpunctes zu folgendem für unseren Algorithmus merkwürdigen Satze geführt worden:

Ist
\[aA+bB+cC=pP,\]
so verhalten sich
\[a:b:c=\sin BC\sin\varphi:\sin CA\sin\chi:\sin AB\sin\psi,\]
wo \(\varphi\), \(\chi\), \(\psi\) die von \(P\) auf \(BC\), \(CA\), \(AB\) gefällten sphärischen Perpendikel bezeichnen.

\emph{e}) Aus dem Satze der sphärischen Trigonometrie, dass in jedem sphärischen Dreiecke die Sinus der Winkel den Sinus der gegenüberliegenden Seiten proportional sind, folgt ohne Weiteres, dass das Product aus den Sinus zweier Seiten in den Sinus des von ihnen eingeschlossenen Winkels von der nämlichen Grösse ist, welches der drei Seitenpaare auch gewählt wird, und dass dieses Product gleich ist dem Producte aus dem Sinus irgend einer Seite in den Sinus des auf sie von der gegenüberliegenden Ecke gefällten sphärischen Perpendikels. Setzt man daher bei dem sphärischen Dreieck \(ABC\), mit gehöriger Rücksicht auf die Stellung der Buchstaben, das Product
\[\sin AB\sin CA\sin AB^{\wedge}CA=[ABC],\]
also auch
\[\sin BC\sin AB\sin BC^{\wedge}AB=[BCA],\]
u. s. w., so ist
\[[ABC]=[BCA]=[CAB],\]
dagegen
\[=-[CBA]=-[ACB]=-[BAC].\]

Mit dieser Bezeichnungsart kann die vorige Proportion also ausgedrückt werden:
\[a:b:c=[PBC]:[PCA]:[PAB].\]

\NFolio{MB2}{21}\emph{f}) Es hat keine Schwierigkeit, diese Proportion auch geradezu mit Hülfe des sphärischen Calculs zu erweisen. Man setze deshalb
\[aA+bB=hH,\]
so ist der Gleichung für \(P\) zufolge
\[hH+cC=pP,\]
mithin \(H\) ein Punct, welcher in den Hauptkreisen \(AB\) und \(CP\) zugleich liegt, also der gegenseitige Durchschnitt beider (\Go{or-fig-MB2_021.3}{Fig. 3}), und es verhält sich (\Go{or-1-s14}{§. 14}, \emph{c})
\[a:b=\sin HB:\sin AH.\]

\Figs{\OneFig{MB2_021.3}{3}}
Aus den vorhin bemerkten Eigenschaften der Functionen \([ABC]\) des Dreiecks \(ABC\) folgt aber, dass, wenn zwei sphärische Dreiecke gleiche Höhe haben, die Functionen dieser Dreiecke sich wie die Sinus ihrer Bases verhalten. Hiernach verhält sich
\[[PHB]:[PAH]=\sin HB:\sin AH=a:b,\]
und aus demselben Grunde
\[[PHB]:[CPB]=\sin PH:\sin CP=[PAH]:[CAP],\]
folglich
\[a:b=[CPB]:[CAP]=[PBC]:[PCA];\]
und eben so wird bewiesen, dass
\[b:c=[PCA]:[PAB].\]

\emph{g}) Statt der Gleichung für \(P\) kann man auch schreiben
\[aA-pP+bB=-cC,\]
und daraus wie vorhin folgern
\[a:-p=[CPB]:[CBA]=[PBC]:-[ABC];\]
also vollständig
\[a:b:c:p=[PBC]:[PCA]:[PAB]:[ABC].\]

Die Functionen \([PBC]\), etc. der vier Dreiecke, welche von den Puncten \(A\), \(B\), \(C\), \(P\) gebildet werden, treten demnach hier auf ganz analoge Weise auf, wie bei der entsprechenden Formel für drei Puncte \(A\), \(B\), \(P\) eines Hauptkreises die Sinus der drei von letzteren Puncten begrenzten Bögen. --- Liegen \(A\), \(B\), \(C\), \(P\) in einer Ebene, so verwandeln sich die Verhältnisse zwischen \([PBC]\), \([PCA]\), etc. in die Verhältnisse zwischen den Flächen der Dreiecke \(PBC\), \(PCA\), etc. (Baryc. Calc. \GoV{I}{or-1.1-s24}{§. 24}, \emph{c}).

\NFolio{MB2}{22}\emph{h}) Weil
\[[PBC]=\sin PB\sin CP\sin PB^{\wedge}CP,\quad [PCA]=\text{etc.,}\]
so kann man die Verhältnisse zwischen den Coëfficienten noch folgendergestalt symmetrisch darstellen:
\[a:b:c=\frac{\sin BPC}{\sin AP}:\frac{\sin CPA}{\sin BP}:\frac{\sin APB}{\sin CB}\Sic{3}.\]

\ShortRule
\Head{\HeadMark{1-h83}{Anwendung des sphärischen Algorithmus auf die Entwickelung der vier Grundformeln der sphärischen Trigonometrie}Anwendung des sphärischen Algorithmus auf die Entwickelung der vier Grundformeln der sphärischen Trigonometrie.}
\SecKey{1-s15}§. 15. In der sphärischen Trigonometrie kommen nicht bloss, wie bisher, Bögen, sondern auch Winkel in Betracht. Das Maass eines Winkels wird hier am kürzesten und zweckmässigsten dargestellt als der gegenseitige sphärische Abstand der Pole der zwei den Winkel bildenden Hauptkreise. Was den Begriff und die Eigenschaften der Pole anlangt, so wird es, um auch diese aus den Principien im \Go{or-1-s11}{§ 11} abzuleiten, überflüssig hinreichen, wenn ich bemerke, dass die ganze Lehre von den Polen sich auf den Satz gründen lässt, dass, wenn zwei Puncte \(A\) und \(B\) weder identisch, noch Gegenpuncte von einander sind, und von jedem derselben ein anderer Punct \(N\) um einen Quadranten entfernt ist, dieser andere \(N\) von jedem dritten mit \(A\) und \(B\) in einem Hauptkreise liegenden Puncte \(C\) um einen Quadranten absteht; ein Satz, der unmittelbar aus \Go{or-1-s11}{§. 11}, I) fliesst. Denn hiernach kann man setzen
\[C=aA+bB.\]
Lässt man hierin (\Go{or-1-s11}{§. 11}, IV) \(V\) mit \(N\) zusammenfallen, so kommt
\[\cos NC=a\cos NA+b\cos NB.\]
Nach der Voraussetzung sind aber
\[\cos NA=0 \text{ und } \cos NB=0,\]
folglich auch
\[\cos NC=0;\]
folglich u. s. w. Dass \(N\) der Pol des Hauptkreises \(ABC\) genannt wird, brauche ich nicht hinzuzufügen.

\SecKey{1-s16}\NFolio{MB2}{23}§. 16. Drei Puncte \(A\), \(B\), \(C\) (\Go{or-fig-MB2_023.4}{Fig. 4}) der Kugelfläche, welche nicht in einem Hauptkreise liegen, verbinde man paarweise durch Hauptkreise und nenne \(\alpha\) den durch \(B\) und \(C\), \(\beta\) den durch \(C\) und \(A\), \(\gamma\) den durch \(A\) und \(B\) gelegten. Man bestimme nach Willkür die positiven Richtungen dieser drei Hauptkreise, mache hierauf in \(\alpha\) den Bogen \(BK=90^{\circ}\), in \(\gamma\) den Bogen \(BL=90^{\circ}\), lege durch \(K\) und \(L\) einen Hauptkreis, bestimme willkürlich dessen positive Richtung und mache nach dieser die Bögen \(KA_1=LC_1=90^{\circ}\), so sind \(A_1\) und \(C_1\) Pole von \(\alpha\) und \(\gamma\), und zwar \emph{gleichnamige} Pole dieser Hauptkreise. Heisse nämlich von den zwei Polen eines Hauptkreises derjenige, welcher einem auf der äusseren Fläche der Kugel im Hauptkreise nach dessen positiver Richtung Fortgehenden zur Rechten (Linken) liegt, der rechte (linke) Pol. Dass nun, jenachdem \(A_1\) der rechte oder linke Pol von \(\alpha\) ist, auch \(C_1\) der rechte oder linke Pol von \(\gamma\) ist, oder kürzer: dass \(A_1\) und \(C_1\) gleichnamige Pole von \(\alpha\) und \(\gamma\) sind, dies erhellet unmittelbar durch die Anschauung der vollführten Construction.

\Figs{\OneFig{MB2_023.4}{4}}
Man mache auf gleiche Weise in \(\alpha\) den Bogen \(CM=90^{\circ}\) und in \(\beta\) den Bogen \(CN=90^{\circ}\), und verbinde \(M\) und \(N\) durch einen Hauptkreis; dieser wird die Pole von \(\alpha\), von denen der eine \(A_1\) ist, und die von \(\beta\) in sich enthalten. Man bestimme die positive Richtung dieses Hauptkreises dergestalt, dass \(MA_1=90^{\circ}\), nicht \(=270^{\circ}\), ist, und mache hiernach in demselben \(NB_1=90^{\circ}\), so sind, wie vorhin, \(A_1\) und \(B_1\) gleichnamige Pole von \(\alpha\) und \(\beta\), und mithin \(A_1\), \(B_1\), \(C_1\) gleichnamige Pole von \(\alpha\), \(\beta\), \(\gamma\).

Eine Folge hiervon ist, dass von den durch \(B_1\) und \(C_1\), durch \(C_1\) und \(A_1\), durch \(A_1\) und \(B_1\) zu legenden Hauptkreisen, welche man \(\alpha_1\), \(\beta_1\), \(\gamma_1\) nenne, hinwiederum \(A\), \(B\), \(C\) die Pole sind. Da ferner \NFolio{MB2}{24}die vorhin bestimmten positiven Richtungen von \(\beta_1\) und \(\gamma_1\) dergestalt von einander abhängen, dass \(KA_1=MA_1=90^{\circ}\), und in dem durch \(K\) und \(M\) gehenden Kreise \(BK=CM=90^{\circ}\) ist, so erhellet wie im Vorherigen, dass \(B\) und \(C\) gleichnamige Pole von \(\beta_1\) und \(\gamma_1\) sind, und dass daher nach willkürlicher Annahme der positiven Richtung von \(\beta_1\) die vorhin gemachte Bestimmung der positiven Richtung von \(\gamma_1\) auch dadurch ausgedrückt werden kann, dass \(B\) und \(C\) gleichnamige Pole von \(\beta_1\) und \(\gamma_1\) sein sollen.

Endlich wollen wir die positive Richtung des Hauptkreises \(\alpha_1\) so bestimmen, dass \(A\), als der eine seiner beiden Pole, denselben Namen erhält, welchen \(B\) rücksichtlich \(\beta_1\), sowie \(C\) rücksichtlich \(\gamma_1\) führt. Wir haben somit zu einem System dreier Puncte \(A\), \(B\), \(C\) und dreier dadurch bestimmter Hauptkreise \(\alpha\), \(\beta\), \(\gamma\) ein solches System dreier anderer Puncte \(A_1\), \(B_1\), \(C_1\) und dadurch bestimmter Hauptkreise \(\alpha_1\), \(\beta_1\), \(\gamma_1\) gefunden und die positiven Richtungen aller sechs Kreise (die von \(\alpha\), \(\beta\), \(\gamma\) und \(\beta_1\) willkürlich) so festgesetzt, dass die drei Puncte je eines der beiden Systeme gleichnamige Pole der drei Kreise des jedesmal anderen Systems sind.

\SecKey{1-s17}§. 17. Suchen wir jetzt die metrischen Relationen zwischen den sechs Bögen \(BC\), \(CA\), \(AB\), \(B_1C_1\), \(C_1A_1\), \(A_1B_1\) zu entwickeln. Heissen diese Bögen der Reihe nach \(a\), \(b\), \(c\), \(a_1\), \(b_1\), \(c_1\). Weil
\[BL=CN=KA_1=MA_1=90^{\circ}\]
ist, und in diesen vier Bögen (oder in ihren Verlängerungen) resp. die Puncte \(A\), \(A\), \(L\), \(N\) liegen, so hat man (\Go{or-1-s11}{§. 11}, I)
\[\begin{aligned} A&=\cos BA.B+\sin BA.L,\quad & L&=\cos KL.K+\sin KL.A_1, \\ A&=\cos CA.C+\sin CA.N,\quad & N&=\cos MN.M+\sin MN.A_1; \end{aligned}\]
oder wegen \(BA=360^{\circ}-AB=360^{\circ}-c\), \(CA=b\), \(KL=A_1C_1=360^{\circ}-b_1\), \(MN=A_1B_1=c_1\),
\[\begin{aligned} A&=\cos c.B-\sin c.L,\quad & L&=\cos b_1.K-\sin b_1.A_1, \\ A&=\cos b.C+\sin b.N,\quad & N&=\cos c_1.M+\sin c_1.A_1. \end{aligned}\]

Aus den zwei Gleichungen zur Linken folgt
\[\cos c.B-\cos b.C=\sin c.L+\sin b.N,\]
und wenn man hierin für \(L\) und \(N\) ihre Werthe aus den zwei Gleichungen zur Rechten substituirt,
\[\begin{aligned} \cos c.B-\cos b.C&=\sin c\cos b_1.K+\sin b\cos c_1.M \\ &+(\sin b\sin c_1-\sin c\sin b_1)A_1. \end{aligned}\]

Aus dieser Gleichung werden sich die gesuchten Relationen mit grösster Leichtigkeit ableiten lassen. Weil von den fünf Puncten, zwischen denen sie besteht, die vier ersten \(B\), \(C\), \(K\), \(M\) in einem \NFolio{MB2}{25}Hauptkreise liegen, in diesem aber nicht auch der fünfte \(A_1\) mit enthalten ist, so muss der Coëfficient des fünften null sein (\Go{or-1-s11}{§. 11}, VIII), also
\[\EqKey{or-eq-92-I}\sin b\sin c_1=\sin c\sin b_1, \tag{I}\]
und
\[\cos c.B-\cos b.C=\sin c\cos b_1.K+\sin b\cos c_1.M.\]

Hierin für \(V\) das einemal \(B\), das anderemal \(K\) gesetzt, kommt wegen \(BK=90^{\circ}\)
\[\begin{aligned} \cos c-\cos b\cos BC&=\sin b\cos c_1\mathit{cos}\Sic{4}\,BM, \\ -\cos b\cos KC&=\sin c\cos b_1+\sin b\cos c_1\cos KM, \end{aligned}\]
oder weil
\[\begin{gathered} BC=a,\quad BM=BC+CM=a+90^{\circ}, \\ CK=BK-BC=90^{\circ}-a,\quad KM=BC=a \end{gathered}\]
ist,
\[\EqKey{or-eq-93-II}\cos c-\cos a\cos b=-\sin a\sin b\cos c_1, \tag{II}\]
\[\EqKey{or-eq-93-IIIS}-\cos b\sin a=\sin c\cos b_1+\sin b\cos c_1\cos a; \tag{III*}\]
und wenn man in \Go{or-eq-93-IIIS}{(III*)} statt \(\sin c\) dessen aus \Go{or-eq-92-I}{(I)} fliessenden Werth substituirt
\[\EqKey{or-eq-93-III}-\sin a\operatorname{cotg} b=\sin c_1\operatorname{cotg} b_1+\cos c_1\cos a. \tag{III}\]

Weil endlich von den zwei Systemen \(A\), \(B\), \(C\) und \(A_1\), \(B_1\), \(C_1\) das letztere zu dem ersteren in derselben Beziehung, wie das erstere zu dem letzteren steht, so muss es gestattet sein, in den Gleichungen \Go{or-eq-92-I}{(I)}, \Go{or-eq-93-II}{(II)}, \Go{or-eq-93-III}{(III)} die Bögen \(a\), \(b\), \(c\) mit \(a_1\), \(b_1\), \(c_1\) und umgekehrt zu vertauschen. Die Gleichung \Go{or-eq-92-I}{(I)} bleibt bei dieser Vertauschung ungeändert; \Go{or-eq-93-II}{(II)} verwandelt sich damit in
\[\EqKey{or-eq-94-IV}\cos c_1-\cos a_1\cos b_1=-\sin a_1\sin b_1\cos c; \tag{IV}\]
die Gleichung aber, in welche \Go{or-eq-93-III}{(III)} übergeht, wird auch erhalten, wenn man in \Go{or-eq-93-III}{(III)} \(a\) und \(c\), sowie \(a_1\) und \(c_1\) mit einander vertauscht, und ist daher keine wesentlich neue.

\SecKey{1-s18}§. 18. Wird von zwei Hauptkreisen \(\alpha\) und \(\beta\), welche \(A_1\) und \(B_1\) zu gleichnamigen Polen haben, der eine \(\alpha\) um seine zwei Durchschnitte mit dem anderen \(\beta\), d. i. um \(C\) und den Gegenpunct von \(C\), gedreht, bis er mit \(\beta\) auch hinsichtlich der positiven Richtung beider zusammenfällt, so geht \(A_1\) in dem durch seinen anfänglichen Ort und durch \(B_1\) zu legenden Hauptkreise \(\gamma_1\) fort, fällt am Ende der Drehung mit \(B_1\) zusammen und beschreibt somit einen Bogen, welcher den von \(\alpha\) beschriebenen Winkel misst. Beide Bewegungen, \NFolio{MB2}{26}die Drehung von \(\alpha\) um \(C\) und der Fortgang von \(A_1\) in \(\gamma_1\) erscheinen einem in \(C\) auf der Kugelfläche Stehenden nach einerlei Seite gerichtet. Es lehrt aber die unmittelbare Anschauung, dass, jenachdem \(C\) der rechte oder linke Pol von \(\gamma_1\) ist, ein in \(\gamma_1\) nach der positiven Richtung von \(\gamma_1\) fortgehender Punct dem in \(C\) Stehenden rechts oder links sich zu bewegen scheint. Wenn daher unter der Voraussetzung, dass \(C\) etwa der linke Pol von \(\gamma_1\) ist, bei der Drehung von \(\alpha\) der Punct \(A_1\) nach der positiven Richtung von \(\gamma_1\) sich bewegen soll, so muss \(\alpha\) nach der Linken um \(C\) gedreht werden, und der von \(A_1\) beschriebene Bogen \(A_1B_1\), gleich \(c_1\), ist alsdann gleich dem von \(C\) aus nach der Linken gerechneten Winkel \(\alpha\beta\), --- oder auch gleich dem von \(C'\) aus nach der Rechten gerechneten Winkel \(\alpha\beta\), weil \(C'\), als Gegenpunct von \(C\), der rechte Pol von \(\gamma_1\) ist.

Ist aber \(C\) der linke Pol von \(\gamma_1\), so sind, wegen der Gleichnamigkeit der Pole \(A\), \(B\), \(C\), auch \(A\) und \(B\) die linken von \(\alpha_1\) und \(\beta_1\), und daher nach denselben Schlüssen \(a_1\) und \(b_1\) gleich den resp. von \(A\) und \(B\) aus links gerechneten Winkeln \(\beta\gamma\) und \(\gamma\alpha\). Analoges gilt, wenn \(C\) der rechte Pol von \(\gamma_1\) ist. Ob aber, wenn wir die positiven Richtungen von \(\alpha\), \(\beta\), \(\gamma\) als gegeben ansehen, \(C\) der linke oder rechte Pol von \(\gamma_1\) ist, hängt obiger Construction zufolge von der willkürlich zu bestimmenden positiven Richtung des Hauptkreises \(\beta_1\) ab und ist daher gleichfalls willkürlich.

Die im vorigen Paragraphen erhaltenen Gleichungen \Go{or-eq-92-I}{(I)}, \Go{or-eq-93-II}{(II)}, \Go{or-eq-93-III}{(III)} und \Go{or-eq-94-IV}{(IV)} können demnach auch so gedeutet werden, dass in ihnen \(a_1\), \(b_1\), \(c_1\) die resp. von \(A\), \(B\), \(C\) aus nach einerlei Seite, gleichviel welcher, gerechneten Winkel \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\) vorstellen, und somit das System \(A_1B_1C_1\) ganz ausser Acht bleibt.

\SecKey{1-s19}§. 19. \Sp{Zusätze}. \emph{a}) Dass es nur darauf ankommen kann, dass alle drei Winkel nach einerlei Seite gerechnet werden, nicht aber darauf, nach welcher: dies zeigen, wie gehörig, auch die vier Gleichungen \Go{or-eq-92-I}{(I)}, .. \Go{or-eq-94-IV}{(IV)}, als welche unverändert beiben\Sic{5}, wenn man in ihnen \(-a_1\), \(-b_1\), \(-c_1\) statt \(a_1\), \(b_1\), \(c_1\) setzt und somit die drei Winkel nach einer der vorherigen entgegengesetzten Seite rechnet.

\emph{b}) Die Gleichung \Go{or-eq-93-II}{(II)}, in welcher nur ein Winkel \(c_1\) vorkommt, enthält daher eine Function desselben, welche schon an sich ungeändert bleibt, wenn man \(c_1\) in \(-c_1\) verwandelt, nämlich die gerade Function, welche Cosinus heisst.

\emph{c}) Eben so, wie \Go{or-eq-93-II}{(II)}, hat man auch, wenn man \(a\), \(b\), \(c\), \(a_1\) \(\ldots\) in \(b\), \(c\), \(a\), \(b_1\) \(\ldots\) verwandelt,
\NFolio{MB2}{27}\[\EqKey{or-eq-100-IIS}\cos a-\cos b\cos c=-\sin b\sin c\cos a_1, \tag{II*}\]
\[\EqKey{or-eq-100-IISS}\cos b-\cos c\cos a=-\sin c\sin a\cos b_1. \tag{II**}\]

Eliminirt man aus \Go{or-eq-93-II}{(II)}, \Go{or-eq-100-IIS}{(II*)} und \Go{or-eq-100-IISS}{(II**)} das erstemal \(a\) und \(a_1\), das zweitemal \(c\) und \(a_1\), das drittemal \(a\) und \(b\), so erhält man drei Gleichungen, in denen dieselben Grössen, wie resp. in \Go{or-eq-92-I}{(I)}, \Go{or-eq-93-III}{(III)} und \Go{or-eq-94-IV}{(IV)} vorkommen, die aber demungeachtet mit letzteren nicht identisch sein werden. Denn letztere gelten nur unter der Voraussetzung, dass die in jeder zugleich vorkommenden Winkel nach einerlei Seite gerechnet werden, während bei den Gleichungen \Go{or-eq-93-II}{(II)}, \Go{or-eq-100-IIS}{(II*)} und \Go{or-eq-100-IISS}{(II**)}, und folglich auch bei den aus ihnen abzuleitenden, jeder Winkel für sich, nach welcher Seite man will, gerechnet werden kann. Diese abzuleitenden Gleichungen werden daher einerlei mit denen sein, welche hervorgehen, wenn man aus \Go{or-eq-92-I}{(I)}, \Go{or-eq-93-III}{(III)} und \Go{or-eq-94-IV}{(IV)} durch Quadrirung die darin vorkommenden ungeraden Functionen der Winkel wegschafft. So wird man z. B. durch Elimination von \(a\) aus \Go{or-eq-93-II}{(II)} und \Go{or-eq-100-IISS}{(II**)} nicht unmittelbar \Go{or-eq-92-I}{(I)}, sondern die Gleichung
\[\sin b^{2}\sin c_1^{2}=\sin c^{2}\sin b_1^{2}\]
finden.

\SecKey{1-s20}§. 20. Durch die vier Gleichungen \Go{or-eq-92-I}{(I)}, .. \Go{or-eq-94-IV}{(IV)} ist folgende Aufgabe in völliger Allgemeinheit gelöst worden: Drei Puncte \(A\), \(B\), \(C\) der Kugelfläche, welche nicht in einem Hauptkreise liegen, hat man durch drei Hauptkreise \(\alpha\), \(\beta\), \(\gamma\) verbunden und die positiven Richtungen derselben bestimmt. Von den drei nach diesen Richtungen gerechneten Bögen \(BC\), \(CA\), \(AB\), \(=a\), \(b\), \(c\), und den drei aus \(A\), \(B\), \(C\) nach einerlei Seite gerechneten Winkeln \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\), \(=a_1\), \(b_1\), \(c_1\), von diesen sechs Stücken sind irgend drei gegeben; man soll daraus die drei übrigen finden. Ohne die Allgemeinheit dieser Aufgabe zu beschränken, wollen wir sie schliesslich noch so ausdrücken, wie es in der sphärischen Trigonometrie gewöhnlich ist.

Man gehe in jedem der drei Hauptkreise nach dessen positiver Richtung fort: in \(\gamma\) von \(A\) bis \(B\), hierauf in \(\alpha\) von \(B\) bis \(C\), und zuletzt in \(\beta\) von \(C\) bis \(A\) zurück. Die Figur, welcher der somit zurückgelegte Weg als Perimeter dient, heisst ein sphärisches Dreieck; \(A\), \(B\), \(C\) die drei Ecken desselben. Bei jedem der drei durchgangenen Bögen \(AB\), \(BC\), \(CA\) unterscheide man seine rechte und linke Seite, die man aber von jetzt an äussere und innere Seite (oder umgekehrt) nenne. In jeder Ecke stossen die Elemente zweier Bögen zusammen --- z. B. in \(C\) das letzte Element von \(BC\) und das erste von \(CA\) --- und bilden daselbst zwei Winkel, welche einander zu \(360^{\circ}\) ergänzen. Bei dem einen dieser zwei Winkel sind die \NFolio{MB2}{28}äusseren, bei dem anderen die inneren Seiten der zwei Elemente einander zugekehrt. Ersteren Winkel nenne man daher den äusseren, letzteren den inneren Winkel der Ecke.

Werden nun die oben durch \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\) oder \(a_1\), \(b_1\), \(c_1\) ausgedrückten Winkel von \(A\), \(B\), \(C\) aus etwa nach der Linken gerechnet, wird die linke Seite jedes der drei Bögen für die innere genommen, und werden die inneren Winkel bei den Ecken \(A\), \(B\), \(C\) schlechthin mit \(A\), \(B\), \(C\) bezeichnet, so ist, wie man leicht sieht, jede der drei Summen
\[a_1+A,\quad b_1+B,\quad c_1+C \text{ entweder } =180^{\circ} \text{ oder } =180^{\circ}+360^{\circ},\]
und es kommt folglich, wenn man in den Gleichungen \Go{or-eq-92-I}{(I)}, .. \Go{or-eq-94-IV}{(IV)} statt \(a_1\), \(b_1\), \(c_1\) die Winkel \(A\), \(B\), \(C\) einführt,
\[\EqKey{or-eq-104-I}\sin b\sin C=\sin c\sin B, \tag{I}\]
\[\cos c-\cos a\cos b=\sin a\sin b\cos C, \tag{II}\]
\[\sin a\operatorname{cotg} b=\sin C\operatorname{cotg} B+\cos a\cos C, \tag{III}\]
\[\cos C+\cos A\cos B=\sin A\sin B\cos c. \tag{IV}\]

Hier bedeuten demnach \(a\), \(b\), \(c\) die drei den Perimeter des sphärischen Dreiecks ausmachenden Bögen, und \(A\), \(B\), \(C\) die drei inneren (äusseren) Winkel des Dreiecks, d. i. die von den inneren (äusseren) Seiten der Bögen in den Ecken gebildeten Winkel, wobei noch zu bemerken, dass der Unterschied zwischen der äusseren und inneren Seite eines der drei Bögen der Willkür überlassen bleibt; dass aber, nachdem man sich darüber bestimmt hat, die äussere und innere Seite auch jedes der zwei übrigen Bögen bestimmt ist.

Letztere vier Gleichungen sind die allbekannten vier Grundformeln der sphärischen Trigonometrie, hier aber in völliger Allgemeinheit und damit auch für den Fall als richtig erwiesen, wenn die Bögen und Winkel zwischen \(180^{\circ}\) und \(360^{\circ}\) fallende Werthe haben.

\Sp{Zusatz}. Nennt man zwei der sechs Stücke des Dreiecks gleichartig, wenn sie beide zugleich \(<180^{\circ}\), oder beide \(>180^{\circ}\) sind, ungleichartig dagegen, wenn das eine \(<180^{\circ}\), das andere \(>180^{\circ}\) ist, so kann man aus \Go{or-eq-104-I}{(I)} noch den Satz folgern: Jenachdem ein Bogen mit dem ihm gegenüberliegenden Winkel gleichartig oder ungleichartig ist, ist auch jeder der beiden anderen Bögen mit dem ihm gegenüberliegenden Winkel gleichartig oder ungleichartig.

\NFolio{MB2}{29}\Head{\HeadMark{1-h108}{Von merkwürdigen Puncten sphärischer Dreiecke}Von merkwürdigen Puncten sphärischer Dreiecke.}
\SecKey{1-s21}§. 21. Zur Bestimmung dieser Puncte wollen wir zuvörderst die Pole \(A_1\), \(B_1\), \(C_1\) der das Dreieck \(ABC\) begrenzenden Bögen, durch \(A\), \(B\), \(C\) ausgedrückt, zu ermitteln suchen. Man setze
\[A_1=lA+mB+nC. \tag{\emph{a}}\]
Lässt man hierin (\Go{or-1-s11}{§. 11}, IV) \(V\) der Reihe nach mit \(A_1\), \(B_1\), \(C_1\) zusammenfallen, so kommt, weil \(A_1B\), \(A_1C\), \(B_1A\), etc. Quadranten sind,
\[\left\{\begin{aligned} 1&=l\cos A_1A, \\ \cos B_1A_1&=m\cos B_1B, \\ \cos C_1A_1&=n\cos C_1C. \end{aligned}\right. \tag{\emph{b}}\]

Aus der Gleichung
\[A=\cos c.B-\sin c.L\]
in \Go{or-1-s17}{§. 17} folgt aber, wenn man \(A_1\) für \(V\) substituirt:
\[\cos A_1A=-\sin c\cos A_1L=\sin c\sin b_1,\]
wegen
\[LA_1=90^{\circ}-A_1C_1=90^{\circ}+b_1;\]
und wenn man
\[\sin a_1\sin b_1\sin c_1\frac{\sin c}{\sin c_1}=k\]
setzt und bemerkt, dass
\[\frac{\sin a}{\sin a_1}=\frac{\sin b}{\sin b_1}=\frac{\sin c}{\sin c_1},\]
und dass folglich \(k\) eine symmetrische (mit \([A_1B_1C_1]\) in \Go{or-1-s14}{§. 14}, \emph{e} identische) Function von \(a_1\), \(b_1\), \(c_1\) ist,
\[\cos A_1A=\frac{k}{\sin a_1},\]
und eben so
\[\cos B_1B=\frac{k}{\sin b_1},\quad \cos C_1C=\frac{k}{\sin c_1}.\]

Hiermit werden die Gleichungen (\emph{b})
\[\sin a_1=kl,\quad \sin b_1\cos c_1=km,\quad \sin c_1\cos b_1=kn,\]
und damit die Gleichung (\emph{a})
\[kA_1=\sin a_1.A+\sin b_1\cos c_1.B+\sin c_1\cos b_1.C.\]
Dabei ist \(A_1\) der linke (rechte) Pol von \(BC\), wenn die Bögen \(b_1\), \(c_1\) oder die von ihnen gemessenen Winkel \(\gamma\alpha\), \(\alpha\beta\) von \(B\), \(C\) aus nach \NFolio{MB2}{30}der Linken (Rechten) gerechnet werden. Führt man noch statt \(a_1\), \(b_1\) und \(c_1\) die Winkel \(A\), \(=180^{\circ}-a_1\), \(B\), \(=180^{\circ}-b_1\), und \(C\), \(=180^{\circ}-c_1\), (\Go{or-1-s20}{§. 20}) ein, so kommt
\[kA_1=\sin A.A-\sin B\cos C.B-\sin C\cos B.C,\]
und eben so nach gehöriger Verwandlung der Buchstaben
\[\begin{aligned} kB_1&=\sin B.B-\sin C\cos A.C-\sin A\cos C.A, \\ kC_1&=\sin C.C-\sin A\cos B.A-\sin B\cos A.B. \end{aligned}\]

Dies sind demnach die gesuchten Ausdrücke der Pole, und zwar der auf den inneren (äusseren) Seiten der Bögen \(BC\), \(CA\), \(AB\) liegenden, wenn \(A\), \(B\), \(C\) die inneren (äusseren) Winkel des Dreiecks sind.

\SecKey{1-s22}§. 22. \Sp{Folgerungen}. \emph{a}) Aus dem Ausdrucke für \(A_1\) folgt
\[\frac{k}{\cos B\cos C}A_1=\frac{\sin A}{\cos B\cos C}A-\operatorname{tang} B.B-\operatorname{tang} C.C,\]
und daher, wenn man
\[\operatorname{tang} A.A+\operatorname{tang} B.B+\operatorname{tang} C.C=pP\]
setzt,
\[\frac{k}{\cos B\cos C}A_1=\sin A\left(\frac{1}{\cos B\cos C}+\frac{1}{\cos A}\right)A-pP.\]

Hiernach liegt \(P\) mit \(A\) und \(A_1\) in einem Hauptkreise. Da aber der Ausdruck für \(P\) in Bezug auf \(A\), \(B\), \(C\) symmetrisch ist, so wird \(P\) nicht bloss in \(AA_1\), sondern auch in \(BB_1\) und in \(CC_1\) liegen. \emph{Die drei Hauptkreise \(AA_1\), \(BB_1\), \(CC_1\), oder, was dasselbe ist, die drei von den Ecken \(A\), \(B\), \(C\) auf die gegenüberliegenden Bögen \(BC\), \(CA\), \(AB\) gefällten sphärischen Perpendikel, schneiden sich folglich in einem Puncte}
\[P\equiv\operatorname{tang} A.A+\operatorname{tang} B.B+\operatorname{tang} C.C.\]

\emph{b}) Die Addition der Ausdrücke für \(A_1\) und \(B_1\) (\Go{or-1-s21}{§. 21}) gibt
\[\begin{aligned} k(A_1+B_1)&=(1-\cos C)(\sin A.A+\sin B.B) \\ &-\sin C(\cos A+\cos B)C. \end{aligned}\]

Setzt man daher
\[\sin A.A+\sin B.B+\sin C.C=qQ,\]
so wird
\[k(A_1+B_1)=\sin C(1-\cos A-\cos B-\cos C\Sic{6})C+(1-\cos C)qQ.\]

Nun ist \(A_1+B_1\) ähnlich dem Mittelpuncte von \(A_1B_1\) (\Go{or-1-s11}{§. 11}, I), welcher \(C_2\) heisse. Mithin liegt \(Q\) mit \(C\) und \(C_2\) in einem Hauptkreise. Wegen der symmetrischen Form des Ausdrucks für \(Q\) wird aber derselbe Punct auch in dem durch \(A\) und den Mittelpunct \(A_2\) \NFolio{MB2}{31}von \(B_1C_1\), sowie in dem durch \(B\) und den Mittelpunct \(B_2\) von \(C_1A_1\) gelegten Hauptkreise enthalten sein; d. h. die drei durch \(A\), \(B\), \(C\) und die Mittelpuncte von \(B_1C_1\), \(C_1A_1\), \(A_1B_1\) zu legenden Hauptkreise schneiden sich in einem Puncte
\[Q\equiv\sin A.A+\sin B.B+\sin C.C.\]

\emph{c}) Wegen der Reciprocität zwischen \(ABC\) und \(A_1B_1C_1\) müssen auch die drei durch \(A_1\), \(B_1\), \(C_1\) und die Mittelpuncte von \(BC\), \(CA\), \(AB\) zu legenden Hauptkreise sich in einem Puncte
\[Q_1\equiv\sin A_1.A_1+\sin B_1.B_1+\sin C_1.C_1\]
schneiden. Weil
\[\sin A_1:\sin B_1:\sin C_1=\sin a_1:\sin b_1:\sin c_1=\sin A:\sin B:\sin C,\]
so kann man auch schreiben
\[Q_1\equiv\sin A.kA_1+\sin B.kB_1+\sin C.kC_1,\]
und wenn man hierin für \(kA_1\), \(kB_1\), \(kC_1\) aus vorigem Paragraphen ihre Werthe setzt
\[Q_1\equiv\sin A(\sin A-\sin B\cos C-\sin C\cos B)A+\ldots,\]
welches sich durch weitere Rechnung auf
\[\begin{aligned} Q_1&\equiv\sin A\sin\frac{1}{2}(B+C-A).A+\sin B\sin\frac{1}{2}(C+A-B).B \\ &+\sin C\sin\frac{1}{2}(A+B-C).C \end{aligned}\]
reducirt.

\emph{d}) Weil \(C_2\) der Mittelpunct von \(A_1B_1\), so ist (\Go{or-fig-MB2_023.4}{Fig. 4})
\[NC_2=NB_1-C_2B_1=90^{\circ}-\frac{1}{2}c_1=\frac{1}{2}C\text{ (§. 20) }=\frac{1}{2}CN^{\wedge}CB.\]
Von der anderen Seite hat man, weil \(C\) der Pol von \(NC_2\) ist,
\[NC_2=CN^{\wedge}CC_2;\]
mithin halbirt \(CC_2\) den Winkel des Dreiecks, und ebenso halbiren \(AA_2\) und \(BB_2\) die Winkel \(A\) und \(B\). \emph{Nuch\Sic{7} dem Satze in \(b\) begegnen sich daher die drei Hauptkreise, welche die Winkel eines Dreiecks \(ABC\) halbiren, in einem Puncte \(Q\).}

Da ferner \(BC\) von jedem durch \(A_1\) gelegten Hauptkreise, \(CA\) von jedem durch \(B_1\) gelegten, etc. rechtwinklig geschnitten wird, so können wir den Satz in \emph{c} auch also ausdrücken: \emph{die drei Hauptkreise, welche die Bögen eines Dreiecks \(ABC\) rechtwinklig halbiren, treffen sich in einem Puncte \(Q_1\).}

\emph{e}) Wie man weiss, sind die solchergestalt bestimmten Puncte \(Q\) und \(Q_1\) die Mittelpuncte des in und des um das Dreieck \(ABC\) beschriebenen Kreises. Auf gleiche Art sind sie auch die Mittelpuncte \NFolio{MB2}{32}des um und des in das Dreieck \(A_1B_1C_1\) beschriebenen Kreises; woraus zugleich noch folgt, dass, wenn zwei Dreiecke in polarer Beziehung zu einander stehen, der in das eine und der um das andere beschriebene Kreis concentrisch sind.

\ShortRule
\Head{\HeadMark{1-h123}{Von sphärischen Linien und deren verschiedenen Ordnungen}Von sphärischen Linien und deren verschiedenen Ordnungen.}
\SecKey{1-s23}§. 23. Der Satz, dass durch drei Puncte \(A\), \(B\), \(C\) der Kugelfläche, welche nicht in einem Hauptkreise liegen, jeder andere Punct \(P\) der Fläche ausgedrückt werden kann, indem man ersteren Puncten gewisse Coëfficienten \(x\), \(y\), \(z\) beilegt, die von einem Puncte \(P\) zum anderen sich ändernde Werthe haben, dieser Satz kann, wie schon bemerkt worden, zu einer sphärischen Coordinatenmethode, welche der im barycentrischen Calcul aufgestellten ganz ähnlich ist, angewendet werden. Die festen Puncte \(A\), \(B\), \(C\) mögen, wie in jenem Calcul, die \Sp{Fundamentalpuncte}, und die drei durch sie zu legenden Hauptkreise \(BC\), \(CA\), \(AB\) die \Sp{Fundamentalkreise} heissen. Die Coordinaten von \(P\) sind alsdann die zwei Verhältnisse, in welchen einer der drei Coëfficienten, etwa \(x\), zu den beiden anderen, \(y\) und \(z\), steht.

Sind nun diese Verhältnisse \(x:y\) und \(x:z\) gegebene Functionen einer Veränderlichen \(u\), also auch das eine Verhältniss eine gegebene Function des anderen, oder, was auf dasselbe hinauskommt, findet zwischen \(x\), \(y\), \(z\) eine homogene Gleichung statt: so wird für jedes System auf solche Weise zusammengehöriger Werthe von \(x\), \(y\), \(z\) der Ausdruck \(xA+yB+zC\) im Allgemeinen einem immer anderen Puncte \(P\) entsprechen, und alle diese Puncte \(P\) werden eine gewisse Curve bilden. Diese Curve werde eine Linie der \(m\)ten Ordnung genannt, wenn die homogene Gleichung zwischen \(x\), \(y\), \(z\) vom \(m\)ten Grade ist und bloss ganze positive Potenzen von \(x\), \(y\), \(z\) enthält, wenn also jedes Glied der Gleichung von der Form \(ax^{p}y^{q}z^{r}\) ist, wo \(p\), \(q\), \(r\) ganze positive Zahlen, Null mit einbegriffen, bedeuten, deren Summe \(=m\) ist.

\SecKey{1-s24}§. 24. Die Ordnung, zu welcher eine auf die Fundamentalpuncte \(A\), \(B\), \(C\) bezogene Curve gehört, wird nicht geändert, wenn man statt \(A\), \(B\), \(C\) irgend drei andere Puncte \(F\), \(G\), \(H\), welche nicht in einem Hauptkreise liegen, zu Fundamentalpuncten wählt. Denn sei in Bezug auf letztere
\NFolio{MB2}{33}\[\begin{aligned} A&=fF+gG+hH, \\ B&=f'F+g'G+h'H, \\ C&=f''F+g''G+h''H, \end{aligned}\]
so wird
\[xA+yB+zC=tF+uG+vH,\]
wenn man
\[\begin{aligned} fx+f'y+f''z&=t, \\ gx+g'y+g''z&=u, \\ hx+h'y+h''z&=v \end{aligned}\]
setzt. Aus letzteren drei Gleichungen lässt sich jede der drei Veränderlichen \(x\), \(y\), \(z\) durch einen Ausdruck von der Form \(it+ku+lv\) dargestellt finden, wo \(i\), \(k\), \(l\) von den Constanten \(f\), \(g\), \(h\), \(f'\), \(\ldots\) abhängige Grössen sind. Substituirt man aber diese Ausdrücke für \(x\), \(y\), \(z\) in einer homogenen Gleichung des \(m\)ten Grades zwischen \(x\), \(y\), \(z\), so erhält man eine homogene Gleichung desselben Grades zwischen \(t\), \(u\), \(v\); folglich u. s. w.

\SecKey{1-s25}§. 25. Der allgemeine Ausdruck der Curvenpuncte
\[xA+yB+zC\]
reducirt sich, wenn man \(z=0\) setzt, auf \(xA+yB\), also auf diejenigen Curvenpuncte, welche mit \(A\) und \(B\) in einem Hauptkreise liegen, d. h. auf die Durchschnitte des Fundamentalkreises \(AB\) mit der Curve; gleichzeitig reducirt sich die homogene Gleichung zwischen \(x\), \(y\), \(z\), wenn sie vom \(m\)ten Grade ist, auf eine homogene Gleichung desselben Grades zwischen \(x\) und \(y\), d. i. auf eine Gleichung des \(m\)ten Grades für das Verhältniss \(y:x\). Die hieraus folgenden reellen Werthe dieses Verhältnisses, in \(xA+yB\) substituirt, führen zu den einzelnen Durchschnitten des Fundamentalkreises \(AB\) mit der Curve, welche daher in höchstens \(m\) Puncten von \(AB\) geschnitten wird. Und da die Ordnung einer Curve unabhängig von der Annahme der Fundamentalpuncte ist, und daher jeder Hauptkreis zum Fundamentalkreise \(AB\) genommen werden kann, so schliessen wir, dass eine sphärische Linie der \(m\)ten Ordnung von einem Hauptkreise in \(m\), oder \(m-2\), oder \(m-4\), etc. Puncten geschnitten wird, jenachdem nämlich jene Gleichung des \(m\)ten Grades entweder \(m\), oder \(m-2\), oder \(m-4\), etc. reelle Wurzeln hat.

Indessen darf hierbei nicht ausser Acht gelassen werden, dass, da durch \(xA+yB+zC\) immer zwei Puncte zugleich ausgedrückt werden, von denen der eine der Gegenpunct des anderen ist, jede durch eine Gleichung zwischen \(x\), \(y\), \(z\) ausgedrückte sphärische Linie von jedem Puncte, dem sie begegnet, immer auch zugleich den Gegenpunct \NFolio{MB2}{34}enthält, und dass daher, wenn man zwei zusammengehörige Gegenpuncte als verschieden betrachtet, die Anzahl der Durchschnitte einer Linie der \(m\)ten Ordnung mit einem Hauptkreise entweder \(2m\), oder \(2m-4\), oder \(2m-8\), etc. ist.

\SecKey{1-s26}§. 26. Die durch
\[\EqKey{or-eq-129-1}xA+yB+zC \tag{1}\]
ausgedrückte Linie wird eine Linie der ersten Ordnung sein, wenn zwischen \(x\), \(y\), \(z\) die Gleichung
\[\EqKey{or-eq-129-2}\frac{x}{a}+\frac{y}{b}+\frac{z}{c}=0 \tag{2}\]
besteht, wo \(a\), \(b\), \(c\) constante Zahlen bedeuten. Man kann hier sehr leicht die Coëfficienten \(x\), \(y\), \(z\) als Functionen einer einzigen Veränderlichen darstellen und somit die Hinzufügung einer Gleichung überflüssig machen. Substituirt man nämlich den aus \Go{or-eq-129-2}{(2)} fliessenden Werth von \(z\) im Ausdrucke \Go{or-eq-129-1}{(1)}, so wird er
\[xA+yB-c\left(\frac{x}{a}+\frac{y}{b}\right)C;\]
und wenn man ihn hierauf mit \(x\) dividirt, die Veränderliche \(\frac{y}{x}=\frac{b}{a}t\) setzt, und ihn zuletzt mit \(a\) multiplicirt,
\[\EqKey{or-eq-129-3}aA+btB-c(1+t)C, \tag{3}\]
als der schon an sich hinreichende Ausdruck einer Linie der ersten Ordnung. --- Noch einfacher gestaltet er sich, wenn man zwei Puncte \(F\), \(G\) mit ihren Coëfficienten \(f\), \(g\) so bestimmt, dass
\[\EqKey{or-eq-129-4}bB-cC=fF \tag{4}\]
und
\[\EqKey{or-eq-129-5}cC-aA=gG; \tag{5}\]
denn hierdurch zieht er sich zusammen in
\[ftF-gG\]
und stellt somit jeden Punct dar, welcher mit \(F\) und \(G\) in einem Hauptkreise liegt; d. h. er ist der Ausdruck des durch \(F\) und \(G\) zu legenden Hauptkreises. \emph{Eine Linie der ersten Ordnung ist demnach immer ein Hauptkreis.}

\SecKey{1-s27}§. 27. \Sp{Zusätze}. \emph{a}) Die Puncte \(F\) und \(G\), welche in dem durch \Go{or-eq-129-3}{(3)} ausgedrückten Hauptkreise liegen, sind nach \Go{or-eq-129-4}{(4)} und \Go{or-eq-129-5}{(5)} Puncte der Fundamentalkreise \(BC\) und \(CA\); d. h. der Hauptkreis \Go{or-eq-129-3}{(3)} \NFolio{MB2}{35}schneidet diese Fundamentalkreise in den Puncten \(bB-cC\) und \(cC-aA\). Auch reducirt sich \Go{or-eq-129-3}{(3)} auf dieselben Puncte, wenn man \(t\) das einemal gleich \(\infty\) und das anderemal gleich \(0\) setzt. Für \(t=-1\) reducirt sich \Go{or-eq-129-3}{(3)} auf \(aA-bB\), welches daher der Durchschnitt des Hauptkreises mit dem Fundamentalkreise \(AB\) ist. Man sieht übrigens von selbst, wie sich diese drei Durchschnittspuncte auch aus \Go{or-eq-129-1}{(1)} und \Go{or-eq-129-2}{(2)} in Verbindung ergeben, wenn man successive \(x\), \(y\), \(z=0\) setzt.

\emph{b}) Aus \Go{or-eq-129-4}{(4)} und \Go{or-eq-129-5}{(5)} folgen nach \Go{or-1-s11}{§. 11}, I die Proportionen
\[\sin BF:\sin FC=-c:b\text{ und }\sin CG:\sin GA=-a:c;\]
ebenso ist, wenn \(H\) den Durchschnitt des Hauptkreises \Go{or-eq-129-3}{(3)} mit \(AB\) bezeichnet,
\[\EqKey{or-eq-131-6}aA-bB=hH\text{ und }\sin AH:\sin HB=-b:a.\tag{6}\]

Es ergiebt sich hieraus die bekannte Relation, wenn drei Hauptkreise \(BC\), \(CA\), \(AB\) von einem vierten resp. in \(F\), \(G\), \(H\) geschnitten werden:
\[\frac{\sin BF}{\sin FC}\cdot\frac{\sin CG}{\sin GA}\cdot\frac{\sin AH}{\sin HB}=-1.\]

\emph{c}) Weil \(F\), \(G\), \(H\) in einem Hauptkreise liegen, so muss zwischen diesen drei Puncten allein eine Gleichung stattfinden; sie ergibt sich durch Addition der Gleichungen \Go{or-eq-129-4}{(4)}, \Go{or-eq-129-5}{(5)}, \Go{or-eq-131-6}{(6)}:
\[fF+gG+hH=0.\]

\SecKey{1-s28}§. 28. Entwickeln wir noch den Ausdruck für die Pole des durch \Go{or-eq-129-3}{(3)} dargestellten Hauptkreises. Am einfachsten geschieht dieses, wenn wir die gesuchten Pole nicht unmittelbar auf \(A\), \(B\), \(C\), sondern auf die Pole \(A_1\), \(B_1\), \(C_1\) der Fundamentalkreise beziehen. In der That sei \(P\) der eine jener Pole von \Go{or-eq-129-3}{(3)}, und werde derselbe
\[P=pA_1+qB_1+rC_1\]
gesetzt. Lässt man hierin \(V\) successive mit \(A\), \(B\), \(C\) identisch werden, so findet sich
\[\begin{aligned}\cos AP&=p\cos AA_1,\\ \cos BP&=q\cos BB_1,\\ \cos CP&=r\cos CC_1.\end{aligned}\]

Nun folgt aus der Gleichung \Go{or-eq-129-4}{(4)}, wenn man darin \(P\) statt \(V\) setzt,
\[b\cos PB-c\cos PC=f\cos PF.\]

Es ist aber \(F\) ein Punct des Hauptkreises selbst, welcher \(P\) zum Pole hat; also
\[\cos PF=0,\] \NFolio{MB2}{36}und daher
\[\cos PB:\cos PC=c:b;\]
eben so fliesst aus \Go{or-eq-129-5}{(5)}
\[\cos PC:\cos PA=a:c.\]

Man hat ferner nach \Go{or-1-s21}{§. 21}
\[\begin{aligned}\cos AA_1:\cos BB_1:\cos CC_1&=\frac{1}{\sin BC}:\frac{1}{\sin CA}:\frac{1}{\sin AB}\\ &=\frac{1}{\sin A}:\frac{1}{\sin B}:\frac{1}{\sin C}.\end{aligned}\]

Nach allem diesen verhalten sich
\[p:q:r=\frac{\sin A}{a}:\frac{\sin B}{b}:\frac{\sin C}{c},\]
und es ist folglich
\[P\equiv\frac{\sin A}{a}.A_1+\frac{\sin B}{b}.B_1+\frac{\sin C}{c}.C_1\]
der auf gleichnamige Pole der Fundamentalkreise bezogene Ausdruck der Pole des Hauptkreises, welcher die Fundamentalkreise in den Puncten \(bB-cC\), \(cC-aA\), \(aA-bB\) schneidet.

Wollte man \(P\) auf die Fundamentalpuncte \(A\), \(B\), \(C\) selbst bezogen darstellen, so hätte man nur in dem eben gefundenen Ausdrucke statt \(A_1\), \(B_1\), \(C_1\) ihre durch \(A\), \(B\), \(C\) ausgedrückten Werthe aus \Go{or-1-s21}{§. 21} zu substituiren.

In dem besonderen Falle, wenn
\[BC=CA=AB=90^{\circ},\]
werden auch die Winkel
\[A=B=C=90^{\circ}\text{ oder }=270^{\circ};\]
\(A_1\), \(B_1\), \(C_1\) fallen mit \(A\), \(B\), \(C\) selbst, oder mit den Gegenpuncten von \(A\), \(B\), \(C\) zusammen, und es wird folglich
\[P\equiv\frac{1}{a}A+\frac{1}{b}B+\frac{1}{c}C.\]

\SecKey{1-s29}§. 29. Was die sphärischen Linien der zweiten und höherer Ordnungen anlangt, so wird eine nur einigermassen umfassende Discussion derselben hier durch den Raum behindert. Ich begnüge mich daher, Einiges über kleinere Kugelkreise, als die einfachsten unter den Linien der zweiten Ordnung, hinzuzufügen.

Um die Gleichung zwischen \(x\), \(y\), \(z\) zu finden, wenn \(xA+\ldots\) der Ausdruck eines kleineren Kreises sein soll, bezeichne man mit \(U\) einen beliebigen Punct desselben und setze demnach
\[\EqKey{or-eq-142-1}xA+yB+zC=uU.\tag{1}\]

\NFolio{MB2}{37}Lässt man hierin \(V\) mit einem der beiden Pole des Kreises, er heisse \(P\), identisch werden, so kommt
\[x\cos PA+y\cos PB+z\cos PC=u\cos PU,\]
oder wenn man
\[\EqKey{or-eq-143-2}\frac{\cos PA}{\cos PU}=f,\quad\frac{\cos PB}{\cos PU}=g,\quad\frac{\cos PC}{\cos PU}=h\tag{2}\]
setzt,
\[\EqKey{or-eq-143-3}fx+gy+hz=u.\tag{3}\]

Weil \(PA\), \(PB\), \(PC\) die sphärischen Abstände des Poles von den Fundamentalpuncten und \(PU\) der sphärische Halbmesser des Kreises ist, so sind \(f\), \(g\), \(h\) von der Lage und der Grösse des Kreises abhängige Constanten.

Nach \Go{or-1-s11}{§. 11}, V folgt ferner aus \Go{or-eq-142-1}{(1)}
\[xx+yy+zz+2\alpha yz+2\beta zx+2\gamma xy=uu,\]
wo der Kürze willen \(\alpha\), \(\beta\), \(\gamma\) für \(\cos BC\), \(\cos CA\), \(\cos AB\) geschrieben worden. Substituirt man hierin für \(u\) seinen Werth aus \Go{or-eq-143-3}{(3)}, so findet sich
\[\EqKey{or-eq-145-4}\begin{aligned}(1-ff)xx&+(1-gg)yy+(1-hh)zz\\ &+2(\alpha-gh)yz+2(\beta-hf)zx+2(\gamma-fg)xy=0,\end{aligned}\tag{4}\]
welches demnach die gesuchte Gleichung zwischen \(x\), \(y\), \(z\) ist, und woraus zugleich hervorgeht, \emph{dass ein kleinerer Kreis zu den Linien der zweiten Ordnung gehört.}

\SecKey{1-s30}§. 30. Begegnet der Kreis den drei Fundamentalpuncten, so ist
\[\cos PA=\cos PB=\cos PC=\cos PU,\]
und folglich nach \Go{or-eq-143-2}{(2)}
\[f=g=h=1.\]
Damit reducirt sich \Go{or-eq-145-4}{(4)} auf
\[(1-\alpha)yz+(1-\beta)zx+(1-\gamma)xy=0.\]
oder
\[\frac{1-\alpha}{x}+\frac{1-\beta}{y}+\frac{1-\gamma}{z}=0.\]

Setzt man daher
\[\frac{1-\alpha}{x}=pt,\quad\frac{1-\beta}{y}=-p,\]
so wird
\[\frac{1-\gamma}{z}=p(1-t),\] \NFolio{MB2}{38}und es kommt, wenn man die hieraus folgenden Werthe von \(x\), \(y\), \(z\) in \Go{or-eq-142-1}{(1)} substituirt,
\[\frac{1-\alpha}{t}A-(1-\beta)B+\frac{1-\gamma}{1-t}C,\]
oder
\[\sin\frac{1}{2}BC^{2}.(1-t)A-\sin\frac{1}{2}BA^{2}\Sic{8}.t(1-t)B+\sin\frac{1}{2}AB^{2}.tC,\]
als der schon für sich hinreichende Ausdruck des durch die drei Fundamentalpuncte zu beschreibenden Kreises. Den Punct \(A\) trifft der Kreis für \(t=0\), den Punct \(B\) für \(t=\infty\), den Punct \(C\) für \(t=1\).

\SecKey{1-s31}§. 31. \Sp{Zusätze}. \emph{a}) Für
\[f=g=h=1\]
verwandelt sich \Go{or-eq-143-3}{(3)} in
\[x+y+z=u.\]
Wir schliessen hieraus, indem wir der Symmetrie willen \(a\), \(b\), \(c\), \(d\), \(D\) statt \(x\), \(y\), \(z\), \(-u\), \(U\) setzen, den nicht uninteressanten Satz:

\emph{Ist}
\[aA+bB+cC+dD=0,\]
\emph{und liegen \(A\), \(B\), \(C\), \(D\) in einem kleineren Kreise, so ist}
\[a+b+c+d=0.\]
Auch sieht man bald, wie umgekehrt bewiesen werden kann, dass, wenn
\[aA+..+dD=0\text{ und }a+..+d=0\]
ist, \(A\), .., \(D\) in einem Kreise liegen.

\emph{b}) Um ein paar Beispiele zu geben, wie aus dem Ausdrucke einer Linie merkwürdige Relationen abgeleitet werden können, so seien \(S\) und \(T\) (\Go{or-fig-MB2_038.5}{Fig. 5}) die Durchschnitte von \(AU\) mit \(BC\) und von \(CU\) mit \(AB\). Alsdann ist (vergl. \Go{or-1-s14}{§. 14}, \emph{f})
\[\begin{aligned}S&\equiv yB+zC\\ &\equiv-(1-\beta)(1-t)B+(1-\gamma)C,\\ T&\equiv xA+yB\equiv(1-\alpha)A-(1-\beta)tB,\end{aligned}\]
folglich
\[\frac{\sin SC}{\sin SB}=\frac{1-\beta}{1-\gamma}(1-t)\]
und
\[\frac{\sin TA}{\sin TB}=\frac{1-\beta}{1-\alpha}.t.\]

\Figs{\OneFig{MB2_038.5}{5}}
Wird daher in einen kleineren Kreis ein sphärisches Viereck \NFolio{MB2}{39}\(ABCU\) beschrieben, und schneiden sich seine zwei Paare gegenüberliegender Seiten \(AU\) und \(BC\) in \(S\), \(CU\) und \(AB\) in \(T\), so ist
\[\frac{\sin SC}{\sin SB}\sin\frac{1}{2}AB^{2}+\frac{\sin TA}{\sin TB}\sin\frac{1}{2}BC^{2}=\sin\frac{1}{2}CA^{2};\]
denn dies folgt aus den zwei vorhergehenden Gleichungen nach Elimination von \(t\).

\emph{c}) Heissen \(\varphi\), \(\chi\), \(\psi\) die von einem Puncte \(xA+yB+zC\) des um \(ABC\) beschriebenen Kreises auf \(BC\), \(CA\), \(AB\) gefällten sphärischen Perpendikel, so verhalten sich (\Go{or-1-s14}{§. 14}, \emph{d})
\[x:y:z=\sin BC\sin\varphi:\sin CA\sin\chi:\sin AB\sin\psi,\]
und es kommt, wenn man diese Verhältnisswerthe von \(x\), \(y\), \(z\) in der Gleichung
\[\frac{1-\alpha}{x}+\frac{1-\beta}{y}+\frac{1-\gamma}{z}=\frac{2\sin\frac{1}{2}BC^{2}}{x}+..=0\]
des vorigen Paragraphen substituirt, die merkwürdige Relation:
\[\frac{\operatorname{tang}\frac{1}{2}BC}{\sin\varphi}+\frac{\operatorname{tang}\frac{1}{2}CA}{\sin\chi}+\frac{\operatorname{tang}\frac{1}{2}AB}{\sin\psi}=0\FnM{or2}.\]\par\nobreak \FnT{or2}{\emph{Gudermann}'s Grundriss, S. 160.}

\SecKey{1-s32}§. 32. Am einfachsten wird die Gleichung für einen kleineren Kreis, wenn wir letzterem eine solche Lage zu geben suchen, dass er zwei Fundamentalkreise, sie seien \(AB\) und \(BC\), in den Fundamentalpuncten \(A\) und \(C\), welche sie mit dem dritten Fundamentalkreise gemein haben, berührt. --- Damit der Kreis die Fundamentalpuncte \(A\) und \(C\) fürs Erste nur treffe, muss (\Go{or-1-s29}{§. 29})
\[PA=PC=PU,\]
folglich
\[f=h=1\]
sein. Hierdurch zieht sich die allgemeine Gleichung \Go{or-eq-145-4}{(4)} zusammen in
\[\EqKey{or-eq-154-4S}(1-gg)yy+2(\alpha-g)yz+2(\beta-1)zx+2(\gamma-g)xy=0.\tag{4*}\]

Setzen wir darin \(z=0\), so erhalten wir für die zwei Durchschnitte des Kreises mit \(AB\) (\Go{or-1-s25}{§. 25})
\[(1-gg)yy+2(\gamma-g)xy=0,\]
also
\[y=0\tag{\emph{a}}\]
für den einen und
\[(1-gg)y+2(\gamma-g)x=0\tag{\emph{b}}\]
für den anderen Durchschnitt. Der erstere ist der Fundamentalpunct \NFolio{MB2}{40}\(A\), indem sich der Ausdruck \(xA+yB+zC\) für \(z=0\) und \(y=0\) auf \(A\) reducirt. Soll nun, wie verlangt wird, der kleinere Kreis den Fundamentalkreis \(AB\) in \(A\) berühren, so muss auch der andere Durchschnitt, für welchen (\emph{b}) gilt, in \(A\) fallen; es muss folglich auch der aus (\emph{b}) folgende Werth von \(y\), oder vielmehr der daraus folgende Werth des Verhältnisses \(y:x\), null sein. Die Bedingung, unter welcher dieses geschieht, ist
\[\gamma-g=0.\]

Durch ganz analoge Schlüsse findet sich
\[\alpha-g=0\]
als die Bedingung, unter welcher der bereits durch \(C\) gehende kleinere Kreis den Fundamentalkreis \(BC\) daselbst berührt. Mit den Bedingungen
\[\alpha=\gamma=g\]
reducirt sich aber die Gleichung \Go{or-eq-154-4S}{(4*)} des Kreises auf
\[(1-\alpha\alpha)yy=2(1-\beta)xz.\]

Einen Kreis zu beschreiben, welcher die Fundamentalkreise \(AB\) und \(BC\) in \(A\) und \(C\) berührt, ist demnach nur dann möglich, wenn \(\gamma=\alpha\), d. i. wenn
\[\cos AB=\cos BC\]
und daher
\[AB=BC,\text{ nicht }=360^{\circ}-BC\]
ist, sobald wir noch annehmen, dass die Bögen \(AB\) und \(BC\) beide zugleich kleiner, oder beide zugleich grösser als \(180^{\circ}\) sein sollen, oder, was auf dasselbe hinauskommt, dass beide Schenkel des Winkels \(B\) mit ihren inneren, oder beide mit ihren äusseren Seiten den Kreis berühren sollen. Ist aber \(AB=BC\), so hat man im Dreieck \(ABC\) (\Go{or-1-s20}{§. 20}, II)
\[\cos CA=\cos BC^{2}+\sin BC^{2}\cos B,\]
d. i.
\[\beta=\alpha\alpha+(1-\alpha\alpha)\cos B,\]
folglich
\[1-\beta=(1-\alpha\alpha)(1-\cos B)=2(1-\alpha\alpha)\sin\frac{1}{2}B^{2},\]
und damit die Gleichung des Kreises
\[yy=4\sin\frac{1}{2}B^{2}.xz.\]

Sehr leicht können hiernach die Verhältnisse zwischen \(x\), \(y\), \(z\) als Functionen einer Veränderlichen dargestellt werden. Setzt man nämlich
\[\frac{y}{x}=2\sin\frac{1}{2}B\cdot t,\] \NFolio{MB2}{41}so wird
\[\frac{z}{x}=\frac{yy}{xx}\cdot\frac{zx}{yy}=tt,\]
und man erhält auf solche Weise den schon für sich genügenden Ausdruck des Kreises:
\[A+2\sin\frac{1}{2}B.tB+ttC.\]

\SecKey{1-s33}§. 33. \Sp{Folgerungen}. \emph{a}) Für \(t=0\) und \(t=\infty\) reducirt sich der eben gefundene Ausdruck auf die Puncte \(A\) und \(C\). Dagegen erhält man für \(t=1\) und für \(t=-1\) die Puncte des Kreises
\[A+2\sin\frac{1}{2}B.B+C\text{ und }A-2\sin\frac{1}{2}B.B+C,\]
welche \(D\) und \(D_1\) heissen. Es ist aber, wenn \(M\) den Mittelpunct von \(AC\) bezeichnet (\Go{or-1-s11}{§. 11}, I),
\[A+C=2\cos\frac{1}{2}AC.M;\]
folglich
\[\begin{aligned}D&\equiv\cos\frac{1}{2}AC.M+\sin\frac{1}{2}B.B,\\ D_1&\equiv\cos\frac{1}{2}AC.M-\sin\frac{1}{2}B.B.\end{aligned}\]

Hiernach sind \(D\) und \(D_1\) die Puncte des Kreises, in welchen er vom Hauptkreise \(BM\) geschnitten wird (\Go{or-fig-MB2_041.6}{Fig. 6}), und es verhält sich dabei
\[\sin MD:\sin DB=\sin\frac{1}{2}B:\cos\frac{1}{2}AC=-\sin MD_1:\sin D_1B,\]
woraus zugleich noch folgt, dass \(BM\) in \(D\) und \(D_1\) harmonisch getheilt wird.

\emph{b}) Man sieht bald, wie sich dieser Satz von der harmonischen Theilung noch verallgemeinern lässt. Schreibt man nämlich der Kürze willen \(m\) statt \(2\sin\frac{1}{2}B\) und setzt
\[\begin{aligned}A+mtB+ttC&=uU,\\ A-mtB+ttC&=u_1U_1,\end{aligned}\]
so sind \(U\) und \(U_1\) zwei Puncte des Kreises, \(U\) ein beliebiger, und \(U_1\), wegen
\[uU-u_1U_1=2mtB,\]
derjenige, in welchem der Kreis vom Hauptkreise \(BU\) zum zweitenmale geschnitten wird. Man setze ferner
\[A+ttC=qQ,\]
so wird
\[\begin{aligned}qQ+mtB&=uU,\\ qQ-mtB&=u_1U_1.\end{aligned}\]

\Figs{\OneFig{MB2_041.6}{6}}
\NFolio{MB2}{42}Hiernach ist \(Q\) der gegenseitige Durchschnitt von \(AC\) und \(BUU_1\), und es verhält sich
\[\sin BU:\sin UQ=q:mt=-\sin BU_1:\sin U_1Q,\]
so dass der zwischen \(B\) und \(AC\) enthaltene Bogen \(BQ\) eines jeden durch \(B\) gelegten Hauptkreises von dem kleinern Kreise in \(U\) und \(U_1\) harmonisch getheilt wird.

Da hierbei nicht in Betracht kommt, dass \(AB=BC\), und \(m=2\sin\frac{1}{2}B\) ist, so wird das eben Erwiesene von jeder durch \(A+mtB+ttC\) ausgedrückten Curve gelten, welches auch die gegenseitige Lage der Fundamentalpuncte und welches auch der Werth der Constante \(m\) ist, d. h. von jeder Linie der zweiten Ordnung, welche \(AB\) und \(BC\) in \(A\) und \(C\) berührt. Denn dass von jeder solchen Linie der Ausdruck auf jene einfache Form zurückgebracht werden kann, lässt sich folgendergestalt kurz darthun.

Die allgemeine Gleichung einer Linie der zweiten Ordnung ist
\[axx+byy+czz+fyz+gzx+hxy=0\quad\text{(§. 23)}.\]

Damit diese Linie durch \(A\) gehe, als für welchen Punct \(y\) und \(z\) null sind, darf für \(y=0\) und \(z=0\) nicht auch \(x=0\) werden; folglich muss \(a=0\) sein; und eben so muss, damit die Linie durch \(C\) gehe, \(c=0\) sein. Hierdurch reducirt sich die Gleichung auf
\[byy+fyz+gzx+hxy=0\FnM{or3}.\]\par\nobreak \FnT{or3}{Soll die Linie noch den Fundamentalpunct \(B\) treffen, so muss \(b=0\) sein. Die Gleichung für eine durch die drei Fundamentalpuncte beschriebene Linie der zweiten Ordnung ist demnach \[fyz+gzx+hxy=0.\]}

Auf dieselbe Art, wie im vorigen Paragraphen, ergibt sich ferner, dass, damit noch die zweiten Durchschnitte der Curve mit \(AB\) und \(AC\Sic{9}\) in \(A\) und \(C\) selbst fallen, resp. die Coëfficienten von \(xy\) und \(yz\), d. i. \(h\) und \(f\), null sein müssen. Die Gleichung wird somit
\[byy+gzx=0,\]
und es verhält sich daher
\[x:y:z=1:\frac{y}{z}\Sic{10}:-\frac{b}{g}\frac{yy}{xx}=1:mt:tt,\]
wenn man
\[\frac{g}{b}=-mm\text{ und }\frac{y}{x}=mt\]
setzt; folglich u. s. w.

\Figs{\OneFig{MB2_042.7}{7}}
\emph{c}) Legt man durch einen beliebigen Punct \(U\) (\Go{or-fig-MB2_042.7}{Fig. 7}) des kleineren Kreises \NFolio{MB2}{43}zwei Hauptkreise \(AU\) und \(CU\), welche \(BC\) und \(AB\) in \(S\) und \(T\) schneiden, so ist, wie in \Go{or-1-s31}{§. 31}, \emph{b},
\[T\equiv A+mtB,\quad S\equiv mtB+ttC;\]
mithin verhält sich
\[\begin{aligned}\sin AT:\sin TB&=mt:1,\\ \sin CS:\sin SB&=m:t;\end{aligned}\]
folglich ist
\[\frac{\sin AT}{\sin TB}\cdot\frac{\sin CS}{\sin SB}=mm=4\sin\frac{1}{2}B^{2}.\]

\SecKey{1-s34}§. 34. Aus dem Ausdrucke des Kreises, welcher \(AB\) und \(BC\) in \(A\) und \(C\) berührt, lässt sich ohne Schwierigkeit der Ausdruck des Kreises ableiten, welcher sämmtliche drei Fundamentalkreise \(BC\), \(CA\), \(AB\), es sei in \(F\), \(G\), \(H\) (\Go{or-fig-MB2_043.8}{Fig. 8}) berührt. Machen wir hierbei noch die immer mögliche Voraussetzung, dass die drei Fundamentalkreise auf gleichnamigen Seiten berührt werden, so muss, wenn man
\[GA=f,\quad HB=g,\quad FC=h\]
setzt, auch
\[AH=f,\quad BF=g,\quad CG=h\]
sein (\Go{or-1-s32}{§. 32}), und man hat, wenn die Bögen \(BC\), \(CA\), \(AB\), wie in \Go{or-1-s17}{§. 17}, mit \(a\), \(b\), \(c\) bezeichnet werden,
\[g+h=a,\text{ oder }=a+360^{\circ},\]
jenachdem \(F\) im Bogen \(BC\) selbst, oder in dessen Verlängerung liegt; und auf gleiche Weise
\[\begin{aligned}h+f&=b,\text{ oder }=b+360^{\circ},\\ f+g&=c,\text{ oder }=c+360^{\circ}.\end{aligned}\]

\Figs{\OneFig{MB2_043.8}{8}}
Hieraus finden sich, wenn \(a\), \(b\), \(c\) als gegeben angenommen werden, die Werthe von \(f\), \(g\), \(h\), und damit die Oerter der Berührungspuncte \(F\), \(G\), \(H\). Man gewahrt nämlich leicht, dass, für welchen der zwei Werthe einer jeden der drei Summen \(g+h\), \(h+f\), \(f+g\) man sich auch entscheidet, nicht mehr als zwei Systeme von Werthen für \(f\), \(g\), \(h\) hervorgehen, indem entweder
\[f=\frac{1}{2}(b+c-a),\quad g=\frac{1}{2}(c+a-b),\quad h=\frac{1}{2}(a+b-c)\]
ist, oder \(f\), \(g\), \(h\) dieselben, nur jedesmal um \(180^{\circ}\) vermehrten (oder verminderten), Werthe haben; dass es mithin auch zwei Systeme von Berührungspuncten geben muss, von denen die Puncte des einen Systems die Gegenpuncte des anderen sind.

\NFolio{MB2}{44}Hiernach verhalten sich, welches der zwei Systeme von Werthen der \(f\), \(g\), \(h\) man auch wählen mag,
\[\begin{gathered}\sin f:\sin g:\sin h\\ =\sin\frac{1}{2}(b+c-a):\sin\frac{1}{2}(c+a-b):\sin\frac{1}{2}(a+b-c),\end{gathered}\]
und es ist bei jedem der zwei Systeme
\[\begin{aligned}2\sin g\sin h&=2\sin\frac{1}{2}(c+a-b)\sin\frac{1}{2}(a+b-c)\\ &=\cos(b-c)-\cos a=\sin b\sin c+\cos b\cos c-\cos a\\ &=\sin b\sin c(1-\cos A)\text{ (§. 20, II) }=2\sin b\sin c\sin\frac{1}{2}A^{2},\end{aligned}\]
und eben so ist
\[\begin{aligned}\sin h\sin f&=\sin c\sin a\sin\frac{1}{2}B^{2},\\ \sin f\sin g&=\sin a\sin b\sin\frac{1}{2}C^{2};\end{aligned}\]
woraus noch folgt:
\[\begin{aligned}\sin f:\sin g&=\frac{\sin\frac{1}{2}B^{2}}{\sin b}:\frac{\sin\frac{1}{2}A^{2}}{\sin a}=\frac{\sin\frac{1}{2}B^{2}}{\sin B}:\frac{\sin\frac{1}{2}A^{2}}{\sin A}\\ &=\operatorname{tang}\frac{1}{2}B:\operatorname{tang}\frac{1}{2}A,\end{aligned}\]
und auf gleiche Art
\[\sin g:\sin h=\operatorname{tang}\frac{1}{2}C:\operatorname{tang}\frac{1}{2}B.\]

Dieses vorausgeschickt, ist der Ausdruck des Kreises, welcher \(AB\) und \(BC\) auf gleichnamigen Seiten in \(H\) und \(F\) berührt (\Go{or-1-s32}{§. 32}),
\[H+2\sin\frac{1}{2}B.tB+ttF.\]

Nach \Go{or-1-s11}{§. 11}, I ist aber
\[\sin AB.H=\sin HB.A+\sin AH.B,\]
d. i.
\[\sin c.H=\sin g.A+\sin f.B,\]
und ebenso
\[\sin a.F=\sin h.B+\sin g.C.\]

Die hieraus folgenden Werthe von \(H\) und \(F\) im Ausdrucke des Kreises substituirt, erhält man den auf \(A\), \(B\), \(C\) bezogenen Ausdruck
\[\frac{\sin g}{\sin c}A+\left[\frac{\sin f}{\sin c}+2\sin\frac{1}{2}B.t+\frac{\sin h}{\sin a}.tt\right]B+\frac{\sin g}{\sin a}.ttC.\tag{\emph{o}}\]

Dieser von \(AB\) und \(BC\) in \(H\) und \(F\) berührte Kreis wird nun zugleich von \(CA\) in \(G\) berührt werden und daher der gesuchte sein, wenn \(H\) und \(F\) die auf obige Weise bestimmten Puncte sind, wenn also \(f\), \(g\), \(h\) die vorhin gefundenen Werthe haben. Substituiren wir deshalb zunächst den aus obigen Relationen fliessenden Werth von
\[\sin\frac{1}{2}B=\sqrt{\frac{\sin h\sin f}{\sin c\sin a}},\] \NFolio{MB2}{45}so verwandelt sich der Ausdruck in
\[\frac{\sin g}{\sin c}A+\left[\sqrt{\frac{\sin f}{\sin c}}+t\sqrt{\frac{\sin h}{\sin a}}\right]^{2}B+\frac{\sin g}{\sin a}ttC.\]

Werde ferner statt \(t\) eine andere Veränderliche \(u\) eingeführt, so dass
\[t\sqrt{\frac{\sin h}{\sin a}}=u\sqrt{\frac{\sin f}{\sin c}}\]
ist; hierdurch reducirt sich der Ausdruck auf
\[\frac{1}{\sin f}A+\frac{(1+u)^{2}}{\sin g}B+\frac{uu}{\sin h}C,\]
und wird, wenn man noch statt der Verhältnisse zwischen \(\sin f\), \(\sin g\), \(\sin h\) ihre obigen Werthe setzt
\[\frac{1}{\sin\frac{1}{2}(b+c-a)}A+\frac{(1+u)^{2}}{\sin\frac{1}{2}(c+a-b)}B+\frac{uu}{\sin\frac{1}{2}(a+b-c)}C\]
oder
\[\operatorname{tang}\frac{1}{2}A.A+\operatorname{tang}\frac{1}{2}B.(1+u)^{2}B+\operatorname{tang}\frac{1}{2}C.uuC,\]
--- der Ausdruck des Kreises, welcher die drei Fundamentalkreise auf gleichnamigen Seiten berührt. Die drei Berührungspuncte ergeben sich, wenn man successive
\[u=\infty,\quad=-1,\quad=0\]
setzt, und sind daher, wie wir schon wissen,
\[\sin h.B+\sin g.C,\]
u. s. w.

\SecKey{1-s35}§. 35. \Sp{Zusätze}. \emph{a}) Der im Obigen erhaltene und hierauf zur Reduction des Ausdrucks (\emph{o}) benutzte Werth von \(\sin\frac{1}{2}B\) lässt sich auch aus (\emph{o}) unmittelbar herleiten. Setzt man nämlich in diesem Ausdrucke, welcher einem von \(AB\) und \(BC\) berührten Kreise angehört, den Coëfficienten von \(B\) null, so erhält man zwei Werthe für \(t\), und mit diesen die zwei Puncte, in denen der Kreis von \(CA\) im Allgemeinen geschnitten wird. Sollen nun diese zwei Durchschnitte, wie verlangt wird, in einen Berührungspunct zusammengehen, so müssen jene zwei Werthe von \(t\) einander gleich sein, und dieses geschieht nur dann, wenn
\[\sin\frac{1}{2}B^{2}=\frac{\sin f}{\sin c}\cdot\frac{\sin h}{\sin a}\]
ist.

\emph{b}) Der zuletzt erhaltene Ausdruck gewinnt eine noch symmetrischere Form, wenn man \(u=\frac{p-q}{q-r}\) setzt nämlich
\NFolio{MB2}{46}\[\operatorname{tang}\frac{1}{2}A.(q-r)^{2}.A+\operatorname{tang}\frac{1}{2}B.(r-p)^{2}.B+\operatorname{tang}\frac{1}{2}C.(p-q)^{2}.C,\]
worin für \(p\), \(q\), \(r\) alle möglichen Zahlen genommen werden können.

\emph{c}) Schreibt man statt \(\operatorname{tang}\frac{1}{2}A\), \(\operatorname{tang}\frac{1}{2}B\), \(\operatorname{tang}\frac{1}{2}C\) der Kürze willen \(i\), \(k\), \(l\), und setzt
\[i(q-r)^{2}=x,\quad k(r-p)^{2}=y,\quad l(p-q)^{2}=z,\]
so wird einerseits der Ausdruck: \(xA+yB+zC\), und andererseits
\[\sqrt{\frac{x}{i}}+\sqrt{\frac{y}{k}}+\sqrt{\frac{z}{l}}=0,\]
oder nach Wegschaffung der Wurzelzeichen
\[\frac{xx}{ii}+\frac{yy}{kk}+\frac{zz}{ll}-\frac{2yz}{kl}-\frac{2zx}{li}-\frac{2xy}{ik}=0,\]
welches daher die Gleichung für den die drei Fundamentalkreise berührenden Kreis ist, --- oder überhaupt die Gleichung für eine die drei Fundamentalkreise berührende Linie der zweiten Ordnung, sobald \(i\), \(k\), \(l\) überhaupt in constanten Verhältnissen stehende Zahlen bedeuten. Dies erhellet sogleich daraus, dass, wenn man in der allgemeinen Gleichung einer Linie der zweiten Ordnung (\Go{or-1-s33}{§. 33}, \emph{b}) \(x=0\) setzt, welches
\[byy+czz+fyz=0\]
gibt, die zwei hieraus folgenden Werthe des Verhältnisses \(y:z\) einander gleich sein müssen, und dass Analoges für \(y=0\) und für \(z=0\) stattfinden muss.

\emph{d}) Werden von einem Puncte \(xA+yB+zC\) des in \(ABC\) eingeschriebenen Kreises auf die Seiten \(BC\), \(CA\), \(AB\) des Dreiecks die Perpendikel \(\varphi\), \(\chi\), \(\psi\) gefällt, so findet sich, wenn man die mit \(x\), \(y\), \(z\) proportionalen Producte \(\sin BC\sin\varphi\), etc. (\Go{or-1-s14}{§. 14}, \emph{d}), oder, was dasselbe ist, die Producte \(\sin A\sin\varphi\), \(\sin B\sin\chi\), \(\sin C\sin\psi\) in der Gleichung
\[\sqrt{\frac{x}{i}}+\ldots=\sqrt{\frac{x}{\operatorname{tang}\frac{1}{2}A}}+\ldots=0\]
substituirt,
\[\cos\frac{1}{2}A\sqrt{\sin\varphi}+\cos\frac{1}{2}B\sqrt{\sin\chi}+\cos\frac{1}{2}C\sqrt{\sin\psi}=0,\]
d. h. von den drei Producten \(\cos\frac{1}{2}A\sqrt{\sin\varphi}\), etc. ist, wenn sie mit einerlei Zeichen genommen werden, das absolut grösste der Summe der beiden anderen gleich.

\ShortRule
\NFolio{MB2}{47}\Head{\HeadMark{1-h184}{Dualität der bisherigen Sätze und Formeln}Dualität der bisherigen Sätze und Formeln.}
\SecKey{1-s36}§. 36. Zufolge der Grundeigenschaften der Pole von Kugelkreisen lässt sich, wie bekannt, von jedem Satze der Sphärik auf einen zweiten schliessen, indem man Puncte und Hauptkreise, das Liegen mehrerer Puncte in einem Hauptkreise und das Sichschneiden mehrerer Hauptkreise in einem Puncte miteinander vertauscht, und statt der Bögen zwischen Puncten die Winkel zwischen den den Puncten entsprechenden Hauptkreisen, und umgekehrt, setzt. Da der auf gleiche Weise aus dem zweiten Satze gefolgerte Satz wieder der erste ist, so gehören alle Sätze der Sphärik paarweise zusammen, und dieses ist es, worin das in der Sphärik durchweg herrschende Princip der Dualität besteht.

Um dieses Princip auf die voranstehenden Untersuchungen anzuwenden, wollen wir die Kreise, welche die im Vorigen mit \(V\), \(A\), \(B\), \(C\), \(\ldots\) bezeichneten Puncte zu Polen haben, \(\mathrm{V}\), \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\ldots\) nennen und die positiven Richtungen dieser Kreise so bestimmen, dass jene Puncte gleichnamige Pole derselben sind, dass also, wenn z. B. \(A\) und \(A'\) Gegenpuncte von einander sind, die Kreise \(\mathrm{A}\) und \(\mathrm{A}'\) zwar zusammenfallen, aber entgegengesetzte Richtungen haben. Hiernach sind der Cosinus des Bogens zwischen den Puncten \(V\) und \(A\) und der Cosinus des Winkels zwischen den Hauptkreisen \(\mathrm{V}\) und \(\mathrm{A}\) einander gleich, u. s. w., und es wird daher aus den anfänglichen, allen späteren Betrachtungen zur Basis dienenden Porismen in \Go{or-1-s5}{§§. 5}, \Go{or-1-s6}{6} und \Go{or-1-s8}{8} sogleich auf nachstehende Sätze geschlossen werden können.

\emph{Sind zwei oder mehrere Hauptkreise \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\ldots\), ihrer Lage und positiven Richtung nach, und ihnen zugehörige Coëfficienten \(a\), \(b\), \(c\), \(\ldots\) gegeben, so lässt sich noch ein und nicht mehr als ein Hauptkreis \(\mathrm{P}\) und ein Coëfficient \(p\) finden, dergestalt, dass für jede Lage und Richtung eines noch anderen Hauptkreises \(\mathrm{V}\)}
\[a\cos\mathrm{VA}+b\cos\mathrm{VB}+c\cos\mathrm{VC}+\ldots=\pm p\cos\mathrm{VP}\]
\emph{ist, wo das Vorzeichen von \(p\) von der für den Kreis \(\mathrm{P}\) beliebig anzunehmenden Richtung abhängt. Schneiden sich \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\ldots\) in einem Punkte, so trifft denselben auch \(\mathrm{P}\). --- In dem besonderen Falle, wenn die Summe}
\[a\cos\mathrm{VA}+\ldots=0\]
\emph{ist, bleibt die Lage von \(\mathrm{P}\) unbestimmt.}

\emph{Sind drei sich in einem Puncte schneidende Hauptkreise \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{P}\)} \NFolio{MB2}{48}\emph{gegeben, so lassen sich drei in solchen, nur auf eine Weise bestimmbaren Verhältnissen stehende Zahlen \(a\), \(b\), \(p\) finden, dass für jeden vierten Hauptkreis \(\mathrm{V}\)}
\[a\cos\mathrm{VA}+b\cos\mathrm{VB}=p\cos\mathrm{VP}\]
\emph{ist.}

\emph{Zu vier Hauptkreisen \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\mathrm{Q}\), von denen keine drei sich in einem Puncte schneiden, lassen sich vier in solchen, nur auf eine Weise bestimmbaren Verhältnissen stehende Zahlen \(a\), \(b\), \(c\), \(q\) finden, dass für jeden fünften Hauptkreis \(\mathrm{V}\)}
\[a\cos\mathrm{VA}+b\cos\mathrm{VB}+c\cos\mathrm{VC}=q\cos\mathrm{VQ}\]
\emph{ist.}

\SecKey{1-s37}§. 37. Man sieht leicht, wie durch diese Porismen auf analoge Art, wie durch die entsprechenden früheren, eine sphärische Coordinatenmethode sich begründen lässt, nur dass hier durch die Coordinaten nicht Puncte, sondern Hauptkreise bestimmt werden; auch werden nach dieser Methode ähnlicher Weise, wie nach der vorigen, sphärische Curven durch Gleichungen ausgedrückt werden können.

Sind nämlich \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\) drei ihrer Lage und Richtung nach bestimmte Hauptkreise, welche sich nicht in einem Puncte schneiden, und \(x\), \(y\), \(z\) drei in bestimmten Verhältnissen stehende Zahlen, so ist durch die Gleichung
\[x\cos\mathrm{VA}+y\cos\mathrm{VB}+z\cos\mathrm{VC}=u\cos\mathrm{VU}\]
ein noch anderer Hauptkreis \(\mathrm{U}\) bestimmt; oder, was dasselbe sagt: es ist (nach Weglassung der Zeichen \(\cos\) und \(\mathrm{V}\)) \(x\mathrm{A}+y\mathrm{B}+z\mathrm{C}\) der Ausdruck eines anderen bestimmten Hauptkreises. Lassen wir folglich \(x\), \(y\), \(z\) durch eine homogene Gleichung mit einander verbundene Veränderliche sein und substituiren im Ausdrucke \(x\mathrm{A}+\ldots\) für die Verhältnisse zwischen \(x\), \(y\), \(z\) nach und nach alle die, welche dieser Gleichung zufolge statt haben können, so erhalten wir eine Reihe von unendlich vielen Hauptkreisen, und die Curve, welche alle diese Kreise berührt oder umhüllt, wird die durch die Gleichung dargestellte sein.

Sind dabei, wie im Vorigen, \(A\), \(B\), \(C\) gleichnamige Pole der Hauptkreise \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), so ist \(xA+yB+zC\) der Pol des Hauptkreises \(x\mathrm{A}+y\mathrm{B}+z\mathrm{C}\), und zugleich der Ausdruck der Curve, welche die Pole aller der Hauptkreise enthält, die der vorigen Curve \(x\mathrm{A}+..\) als Tangenten dienten. Lässt man daher einen Hauptkreis sich so bewegen, dass seine Pole in der jetzigen Curve, sie heisse \(K\), fortgehen, so wird die vorige, man nenne sie \(\mathrm{K}\), die umhüllende \NFolio{MB2}{49}Curve aller der verschiedenen Lagen des sich bewegenden Hauptkreises sein.

Eben so, wie \(\mathrm{K}\) aus \(K\) entsteht, lässt sich aber auch \(K\) aus \(\mathrm{K}\) erzeugen. Denn ist \(U\) irgend ein Punct der Curve \(K\), und \(W\) derjenige Punct der Curve \(\mathrm{K}\), in welchem diese von dem Hauptkreise, welcher \(U\) zum Pole hat, berührt wird, so kann man \(W\) auch als den Durchschnitt der zwei Hauptkreise betrachten, welche \(U\) und den in \(K\) auf \(U\) nächstfolgenden Punct \(U'\) zu Polen haben. Wegen
\[UW=U'W=90^{\circ}\]
wird aber das Element \(UU'\) der Curve \(K\) zugleich ein Element des Hauptkreises sein, welcher \(W\) zum Pole hat; und es wird folglich auch umgekehrt die Curve \(K\) alle die Hauptkreise umhüllen, deren Pole in \(\mathrm{K}\) liegen. Mit anderen Worten: ein Hauptkreis, welcher berührend an einer der beiden Curven \(K\) oder \(\mathrm{K}\) fortbewegt wird, beschreibt mit seinen Polen die jedesmal andere. --- Noch folgt hieraus, dass ein Hauptkreis, welcher die eine der beiden Curven normal schneidet, auch die andere unter rechten Winkeln trifft, und dass der zwischen beiden Durchschnitten enthaltene Bogen des Hauptkreises ein Quadrant ist.

Wir wollen demnach von zwei Curven, welche in einer solchen gegenseitigen Beziehung, wie \(K\) und \(\mathrm{K}\), stehen, die eine die \Sp{reciproke} der anderen nennen. Ihre Ausdrücke sind \(xA+yB+zC\) und \(x\mathrm{A}+y\mathrm{B}+z\mathrm{C}\) in Bezug auf eine und dieselbe homogene Gleichung zwischen \(x\), \(y\), \(z\).

\SecKey{1-s38}§. 38. Man kann hierbei noch nach dem Ausdrucke der Curve \(\mathrm{K}\) fragen, wenn diese gleichfalls auf die Puncte \(A\), \(B\), \(C\) bezogen wird. Um ihn zu finden, setze man für die zwei in \(K\) einander unendlich nahen Puncte \(U\) und \(U'\)
\[\EqKey{or-eq-195-1}uU=xA+yB+zC,\tag{1}\]
\[\EqKey{or-eq-195-2}u'U'=(x+dx)A+(y+dy)B+(z+dz)C.\tag{2}\]

Hieraus ist nach dem Vorigen der Punct
\[\EqKey{or-eq-196-3}W=pA+qB+rC\tag{3}\]
in der Reciproken \(\mathrm{K}\) so zu bestimmen, dass
\[\cos UW=\cos U'W=0\]
wird. Es muss daher sein, wenn man in \Go{or-eq-195-1}{(1)} \(W\) statt \(V\) setzt,
\[\EqKey{or-eq-196-4}0=x\cos WA+y\cos WB+z\cos WC.\tag{4}\]

\NFolio{MB2}{50}Nehmen wir jetzt zur Vereinfachung der Rechnung noch an, dass \(BC\), \(CA\), \(AB\) Quadranten sind, so folgt aus \Go{or-eq-196-3}{(3)}, wenn statt \(V\) successive \(A\), \(B\), \(C\) gesetzt werden,
\[\cos WA=p,\quad\cos WB=q,\quad\cos WC=r.\]

Damit verwandelt sich \Go{or-eq-196-4}{(4)} in
\[0=px+qy+rz;\]
und eben so folgt aus \Go{or-eq-195-2}{(2)} und \Go{or-eq-196-3}{(3)} in Verbindung
\[0=p(x+dx)+q(y+dy)+r(z+dz);\]
mithin
\[p:q:r=ydz-zdy:zdx-xdz:xdy-ydx,\]
und
\[W\equiv(ydz-zdy)A+(zdx-xdz)B+(xdy-ydx)C,\]
welches zugleich der Ausdruck für die reciproke Curve \(\mathrm{K}\) sein wird.

Man kann hiernach, wenn in dem Ausdrucke \(xA+\ldots\) der Curve \(K\) die Coëfficienten \(x\), \(y\), \(z\) als Functionen einer Veränderlichen \(t\) gegeben sind, die Verhältnisse zwischen den Coëfficienten von \(A\), \(B\), \(C\) im Ausdrucke für \(\mathrm{K}\) ohne Weiteres als Functionen von \(t\) finden, und hat somit der Aufgabe Genüge gethan. Ist aber die Natur der Curve \(K\), wie wir bisher immer angenommen haben, durch eine homogene Gleichung zwischen \(x\), \(y\), \(z\) bestimmt, so erinnere man sich zuerst der Eigenschaft homogener Functionen, wonach, wenn \(v\) eine solche Function vom \(n\)ten Grade zwischen \(x\), \(y\), \(z\) bedeutet,
\[x\frac{dv}{dx}+y\frac{dv}{dy}+z\frac{dv}{dz}=nv\]
ist.

Ist daher \(v=0\) die Gleichung der Curve \(K\), so hat man
\[x\frac{dx}{dv}\Sic{11}+y\frac{dv}{dy}+z\frac{dv}{dz}=0,\]
nächstdem aber auch
\[\frac{dv}{dx}dx+\frac{dv}{dy}dy+\frac{dv}{dz}dz=0;\]
folglich
\[\frac{dv}{dx}:\frac{dv}{dy}:\frac{dv}{dz}=ydz-zdy:zdx-xdz:xdy-ydx;\]
nnd\Sic{12} damit wird der Ausdruck für die Curve \(\mathrm{K}\)
\[\frac{dv}{dx}A+\frac{dv}{dy}B+\frac{dv}{dz}C,\] \NFolio{MB2}{51}wobei zwischen \(x\), \(y\), \(z\) die Gleichung \(v=0\) ebenfalls bestehen muss.

\Sp{Beispiel}. Sei \(K\) eine Linie der zweiten Ordnung, und daher
\[v=axx+byy+czz+2fyz+2gzx+2hxy.\]
Es folgt hieraus
\[\begin{aligned}\frac{1}{2}\cdot\frac{dv}{dx}&=ax+gz+hy,\\ \frac{1}{2}\cdot\frac{dv}{dy}&=by+hx+fz,\\ \frac{1}{2}\cdot\frac{dv}{dz}&=cz+fy+gx.\end{aligned}\]
Setzt man daher noch diese drei Aggregate resp. gleich \(\xi\), \(\eta\), \(\zeta\), so wird der Ausdruck von \(\mathrm{K}\)
\[\xi A+\eta B+\zeta C,\]
in Verbindung mit einer homogenen Gleichung des zweiten Grades zwischen \(\xi\), \(\eta\), \(\zeta\), welche hervorgeht, wenn man aus den drei Gleichungen
\[\xi=ax+gz+hy,\quad\text{etc.}\]
die Werthe von \(x\), \(y\), \(z\), durch \(\xi\), \(\eta\), \(\zeta\) ausgedrückt, sucht und sie in der Gleichung \(v=0\) substituirt.

Betrachten wir noch den speciellen Fall, wo
\[v=2xz-yy.\]
Hieraus ergibt sich
\[\frac{dv}{dx}=2z,\quad\frac{dv}{dy}=-2y,\quad\frac{dv}{dz}=2x;\]
und es wird daher, wenn man noch
\[z=\xi,\quad-y=\eta,\quad x=\zeta\]
setzt, der Ausdruck von \(\mathrm{K}\), \(\ldots\), \(\xi A+\eta B+\zeta C\), mit der Gleichung
\[v=2\xi\zeta-\eta\eta\]
gleich Null. In diesem Falle ist also die reciproke Curve \(\mathrm{K}\) mit der ursprünglichen \(K\) identisch. Der Grund hiervon liegt darin, dass letztere nach \Go{or-1-s32}{§. 32}, weil jetzt die Seiten des Fundamentaldreiecks Quadranten sind und mithin
\[\sin\frac{1}{2}B=\sqrt{\frac{1}{2}}\]
ist, ein kleinerer Kreis ist, welcher von \(AB\) und \(BC\) in \(C\) und \(A\)\Sic{13} berührt wird, und, wie hieraus leicht weiter folgt, einen Quadranten zum Durchmesser hat. Dass aber ein solcher Kreis sich selbst zur Reciproken hat, bedarf keiner Erläuterung.

\NFolio{MB2}{52}\Sp{Zusatz}. Weil von der Curve \(xA+yB+zC\) die reciproke \(x\mathrm{A}+y\mathrm{B}+z\mathrm{C}\) ist, vorausgesetzt, dass für beide Ausdrücke eine und dieselbe Gleichung zwischen \(x\), \(y\), \(z\) gilt, so ist mit der vorigen Untersuchung zugleich die Aufgabe gelöst worden: Aus dem Ausdrucke einer auf drei Hauptkreise \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\) bezogenen Curve den Ausdruck derselben, auf die Pole \(A\), \(B\), \(C\) jener Hauptkreise bezogenen Curve zu finden.

\SecKey{1-s39}§. 39. Analog mit \Go{or-1-s23}{§. 23} kann man eine Curve, wenn sie auf drei Hauptkreise bezogen wird, und die homogene Gleichung zwischen den Coëfficienten der Hauptkreise vom \(m\)ten Grade ist, eine Linie der \(m\)ten Ordnung nennen. Nur gehört eine solche im Allgemeinen nicht zu derselben Ordnung, sobald man sie auf drei Puncte bezieht. Bloss eine Linie, welche nach der einen Beziehung zur zweiten Ordnung gehört, ist auch nach der anderen von dieser Ordnung (\Go{or-1-s38}{§. 38}). Dagegen zeigt sich schon bei der ersten Ordnung ein Unterschied, indem, wenn
\[ax+by+cz=0\]
ist, alle durch \(x\mathrm{A}+\ldots\) dargesellten\Sic{14} Hauptkreise sich in einem Puncte und dessen Gegenpuncte schneiden, und daher eine auf drei Hauptkreise bezogene Linie der ersten Ordnung bloss aus zwei Gegenpuncten besteht.

Uebrigens erhellt eben so, wie in \Go{or-1-s24}{§. 24}, auch hier, dass die Ordnungszahl einer auf \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\) bezogenen Curve durch Annahme dreier anderer Hauptkreise statt \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\) nicht geändert wird. Da endlich für irgend drei zusammengehörige Werthe von \(x\), \(y\), \(z\) durch \(x\mathrm{A}+y\mathrm{B}+z\mathrm{C}\) irgend ein die Curve berührender Hauptkreis ausgedrückt wird, der, wenn \(z=0\) ist, durch die Durchschnitte von \(\mathrm{B}\) mit \(\mathrm{A}\) geht, so können (\Go{or-1-s25}{§. 25}) an die Curve, wenn sie von der \(m\)ten Ordnung ist, durch die Durchschnitte von \(\mathrm{A}\) mit \(\mathrm{B}\), und mithin auch durch jeden anderen Punct der Kugelfläche, höchstens \(m\) Hauptkreise berührend gelegt werden.

\ShortRule
\Head{\HeadMark{1-h207}{Nachträgliche Bemerkung über die Bedeutung sphärischer Gleichungen}Nachträgliche Bemerkung über die Bedeutung sphärischer Gleichungen.}
Sind mehrere gerade Linien ihrer Länge und Richtung nach gegeben, und setzt man diese Linien, ohne ihre Richtungen zu ändern, dergestalt an einander, dass man den Anfangspunct jeder \NFolio{MB2}{53}folgenden mit dem Endpuncte der nächst vorhergehenden zusammenfallen lässt, so kann man die gerade Linie, deren Anfangspunct der Anfangspunct der ersten, und deren Endpunct der Endpunct der letzten der an einander gesetzten Linien ist, als die Summe dieser Linien betrachten und sie zur Unterscheidung von dem Begriffe, den man für gewöhnlich mit dem Wort \emph{Summe} verbindet, \emph{geometrische Summe} nennen. Die Länge und die Richtung der Linie, welche die Summe ausdrückt, bleiben ungeändert, welches auch die Ordnung ist, in welcher man von den zu summirenden Linien die eine an die andere setzt; --- eben so wie in der Arithmetik die Summe mehrerer Zahlen unabhängig von ihrer Aufeinanderfolge beim Addiren ist\Fn{Vergl. des Verfassers »Elemente der Mechanik des Himmels« (Leipzig, 1843) \GoV{IV}{or-1-s2}{§§. 2} u. \GoV{IV}{or-1-s74}{74}, und einen Aufsatz desselben (Ueber die Zusammensetzung gerader Linien und eine daraus entspringende Begründungsweise des barycentrischen Calculs) in \emph{Crelle}'s Journal für Mathematik, Bd. XXVIII, S. 1 etc. Der Begriff der geometrischen Addition, sowie noch der einer geometrischen Multiplication, finden sich auch entwickelt und mit einer Reihe merkwürdiger Folgerungen begleitet in \emph{Grassmann}'s »Die Wissenschaft der extensiven Grösse oder die Ausdehnungslehre« (1. Theil, Leipzig 1844). In der letzten Zeit scheint auf dieselben, der Vereinfachung der Geometrie gewiss sehr förderlichen, neuen Begriffe und Ansichten ein französischer Geometer, Herr \emph{de Saint-Venant}, für sich gekommen zu sein. Sein »Mémoire sur les sommes et les différences géometriques\Sic{15}, et sur leur usage pour simplifier la Mécanique« ist in den Comptes rendus, Tome XXI, p. 620 (1845), angezeigt.}.

Sind nun die Längen mehrerer zu addirender Linien gleich \(a\), \(b\), \(c\), \(\ldots\), die Länge der Linie, welche die geometrische Summe der ersteren darstellt, gleich \(p\); sind ferner die Richtungen aller dieser Linien einerlei mit den Richtungen der Halbmesser einer Kugel, welche resp. nach den Puncten \(A\), \(B\), \(C\), \(\ldots\) und \(P\) der Kugelfläche gezogen werden, so ist für jeden Ort eines noch anderen Punctes \(V\) der Kugel
\[a\cos VA+b\cos VB+c\cos VC+\ldots=p\cos VP,\]
wie aus dem zu Ende des \Go{or-1-s5}{§. 5} Bemerkten sogleich einleuchten wird.

Die Gleichung
\[aA+bB+cC+\ldots=pP,\]
wie wir der Kürze willen anstatt der vorigen geschrieben haben, kann daher auch als der Ausdruck dessen angesehen werden, dass von mehreren geraden Linien, deren Längen gleich \(a\), \(b\), \(c\), \(\ldots\) sind, und deren Richtungen durch die Puncte \(A\), \(B\), \(C\), \(\ldots\) einer Kugelfläche bestimmt werden, die geometrische Summe eine Linie ist, deren Länge gleich \(p\), und deren Richtung durch den Punct \(P\) der Fläche bestimmt wird.

\NFolio{MB2}{54}Um von dieser Deutung sphärischer Gleichungen eine Anwendung zu zeigen, seien in Bezug auf ein System dreier sich recht- oder schiefwinklig schneidender Axen die Coordinaten eines Punctes \(P\) gleich \(x\), \(y\), \(z\). Die geometrische Summe derselben ist, wie man leicht sieht, die vom Anfangspuncte der Coordinaten bis zum Puncte \(P\) gezogene gerade Linie, deren Länge \(p\) heisse. Beschreibt man daher um den Anfangspunct als Mittelpunct mit \(p\) als Halbmesser eine Kugelfläche, und wird diese von den drei coordinirten Axen nach den positiven Richtungen der letzteren hin in \(A\), \(B\), \(C\) geschnitten, so wird sein
\[xA+yB+zC=pP.\]

Und umgekehrt wird man aus dieser sphärischen Gleichung schliessen können, dass die drei Coëfficienten \(x\), \(y\), \(z\) den Coordinaten des Punctes \(P\) in Bezug auf ein Axensystem proportional sind, dessen Anfangspunct der Mittelpunct der Kugel, und dessen Axen die vom Mittelpuncte nach \(A\), \(B\), \(C\) hin gezogenen Geraden zu ihren positiven Richtungen haben; und dass nach demselben Verhältnisse der Coëfficient \(p\) der Entfernung des \(P\) vom Anfangspuncte proportional ist.

Aehnlicherweise endlich werden in der Gleichung
\[x\mathrm{A}+y\mathrm{B}+z\mathrm{C}=p\mathrm{P}\]
die Coëfficienten \(x\), \(y\), \(z\), \(p\) den Flächen der vier Dreiecke proportional sein, welche in vier mit den Ebenen der Hauptkreise \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\mathrm{P}\) parallelen, aber sich nicht in einem Puncte schneidenden Ebenen von den Geraden gebildet werden, in denen jede dieser Ebenen von den jedesmal drei übrigen geschnitten wird.

\selectlanguage{german}\frenchspacing
\UnitStart{2}{No. 2}{2. Neuer Beweis des in Hamilton’s Lectures on Quaternions aufgestellten associativen Princips bei der … (1859)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~11 (1859). \emph{Gesammelte Werke}~II (1886), pp.~55--70}
\PaperTitle{\NFolio{MB2}{55}Neuer Beweis des in Hamilton's Lectures on Quaternions aufgestellten associativen Princips bei der Zusammensetzung von Bögen grösster Kreise einer Kugelfläche.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft d. Wissenschaften, math.-phys. Klasse, 1859, Bd. 11, p. 138--149.]}
\SecKey{2-s1}\NFolio{MB2}{57}§. 1. Sind \(AB\) und \(CD\) zwei in derselben Geraden liegende Strecken, und soll unter Berücksichtigung der Richtungen beider zu der ersteren \(AB\) die letztere \(CD\) addirt werden, so verschiebt man die Strecke \(CD\) in der Geraden, bis ihr Anfangspunct \(C\) mit dem Endpuncte \(B\) von \(AB\) zusammenfällt, und es ist alsdann die Strecke \(AD\) vom Anfangspuncte \(A\) der \(AB\) bis zum Endpuncte \(D\) der \(CD\) die verlangte Summe. Wie man weiss, ist dieses Verfahren in neuerer Zeit auch auf die Addition solcher Strecken angewendet worden, welche nicht Theile einer und derselben Geraden sind. Indem man nämlich zwei Strecken als einander gleich ansieht, wenn sie nicht nur gleiche Längen, sondern auch einerlei Richtung haben, führt man die zu \(AB\) zu addirende Strecke \(CD\) --- mag deren Richtung mit der von \(AB\) übereinstimmen oder nicht --- parallel mit sich fort, bis \(C\) mit \(B\) coïncidirt, und betrachtet dann wiederum die Strecke \(AD\) als die Summe von \(AB\) und \(CD\), die man auch wohl die \Sp{geometrische} Summe nennt, zum Unterschiede von der \Sp{arithmetischen}, welche aus den nach einerlei Richtung an einander gesetzten \(AB\) und \(CD\) besteht.

Auf gleiche Art kann man zu der geometrischen Summe zweier Strecken eine dritte, vierte etc. Strecke geometrisch addiren, und es ist ein ebenfalls bekannter, sehr leicht erweislicher Satz, dass die geometrische Summe beliebig vieler Strecken, ebenso wie die arithmetische, unabhängig von der Folge ist, in welcher die Strecken nach und nach addirt werden.

\SecKey{2-s2}§. 2. Herr \emph{Hamilton} ist in seinen an neuen Ideen und Sätzen sehr reichen »Lectures on Quaternions«\Fn{\emph{William Hamilton}, Lectures on quaternions, containing a new statement of a new mathematical method, Dublin 1853.} zu einer dieser geometrischen \NFolio{MB2}{58}Addition von Strecken ganz analogen Addition von Bögen grösster Kreise einer Kugelfläche geführt worden. Zwei Bögen grösster Kreise\Fn{Der Zusatz »grösster Kreise« wird im Folgenden meistens weggelassen werden, da Bögen kleinerer Kugelkreise nicht in Betracht kommen werden; und ebenso hat man im Folgenden unter »Kreisen« ohne weiteren Zusatz immer nur \Sp{grösste} zu verstehen.} gelten hier \Sp{in engerem Sinne} einander gleich, wenn sie in einem und demselben Kreise enthalten und in diesem, nach einerlei Richtung gerechnet, von gleicher Länge sind, --- oder, wie man statt des Letzteren auch sagen könnte: wenn nach Verschiebung des einen Bogens in dem gemeinschaftlichen Kreise beider, bis sein Anfangspunct mit dem des anderen Bogens zusammenfällt, auch die Endpuncte beider zusammenfallen, --- gleichviel ob die Bögen selbst nach einerlei, oder entgegengesetzten Richtungen gerechnet werden. Denn im letzteren Falle ist ihre algebraische Differenz gleich einem ganzen Kreise; zwei Bögen aber, deren Differenz ein ganzer Kreis, oder ein Vielfaches eines solchen ist, sind einander gleich zu achten.

Soll nun zu dem Bogen \(AB\) der Bogen \(CD\) addirt werden (vergl. die Figur auf folgender Seite), und heissen \(\alpha\) und \(\gamma\) die zwei von einander verschiedenen Kreise, in denen diese Bögen enthalten sind --- denn der Fall, wenn \(AB\) und \(CD\) in demselben Kreise liegen, bedarf keiner Erörterung ---, so hat man, um, analog dem Vorigen, \(B\) und \(C\) zur Coïncidenz zu bringen, \(AB\) in \(\alpha\) und \(CD\) in \(\gamma\) bis dahin zu verschieben, dass \(B\) und \(C\) mit dem einen der zwei gegenseitigen Durchschnitte von \(\alpha\) und \(\gamma\), welcher \(Q\) heisse, zusammenfallen; und wenn dadurch \(A\) nach \(P\) und \(D\) nach \(R\) gelangt, so wird die gesuchte Summe
\[AB+CD=PQ+QR=PR\]
sein.

Man sieht übrigens von selbst, dass, wenn \(P'\), \(Q'\), \(R'\) die Gegenpuncte von \(P\), \(Q\), \(R\) bezeichnen, und man statt \(Q\) den anderen Durchschnitt von \(\gamma\) mit \(\alpha\), welcher \(Q'\) ist, zur Coïncidenz von \(B\) und \(C\) gewählt hätte, der Bogen \(P'R'\) und damit ein dem vorigen \(PR\) in engerem Sinne gleicher Bogen, als Summe sich ergeben haben würde.

\SecKey{2-s3}§. 3. Die geometrische Addition von Strecken und die von Bögen grösster Kreise einer Kugelfläche unterscheiden sich aber hinsichtlich ihrer Ergebnisse wesentlich dadurch von einander, \emph{dass bei der letzteren Addition nicht ebenso, wie bei der ersteren, die Summe von der Aufeinanderfolge der Summanden unabhängig ist.}

\NFolio{MB2}{59}Dies zeigt sich schon bei der Addition \Sp{zweier} nicht in demselben Kreise liegender Bögen. Denn um von denselben zwei wie vorhin in den Kreisen \(\alpha\) und \(\gamma\) liegenden Bögen \(AB\) und \(CD\) jetzt den ersteren zu dem letzteren zu addiren, hat man den Anfangspunct \(A\) von \(AB\) mit dem Endpuncte \(D\) von \(CD\) zur Coïncidenz zu bringen. Dieser Coïncidenzpunct ist wiederum \(Q\) (oder \(Q'\)), und man hat daher in \(\gamma\) den Bogen \(SQ\) gleich \(CD\) und in \(\alpha\) den Bogen \(QT\) gleich \(AB\) zu machen, wodurch
\[CD+AB=SQ+QT=ST\]
wird. Hiernach und der vorigen Construction zufolge ist \(Q\) der gemeinsame Mittelpunct der Bögen \(PT\) und \(RS\), und es sind daher die Bögen \(PR\) und \(ST\), welche die Summen \(AB+CD\) und \(CD+AB\) darstellen, zwar von gleicher Länge, liegen aber in verschiedenen Kreisen und sind mithin nicht in engerem Sinne einander gleich, sondern haben einen geometrischen Unterschied. In der That ist, wenn \(PR\) und \(ST\) sich in \(L\) schneiden, und wenn man \(ML\) gleich \(PR\) und \(NL\) gleich \(ST\) macht, der Unterschied \(PR-ST=ML-NL=ML+LN\) gleich dem Bogen \(MN\).

\Figs{\OneFig{MB2_059.1}{1}}
Aehnlicherweise erhellt, dass bei der Addition von drei oder mehreren Bögen die Bögen, welche die Summen für verschiedene Folgen derselben Summanden ausdrücken, im Allgemeinen nicht bloss in verschiedenen Kreisen liegen, sondern auch von verschiedener Länge sind.

\SecKey{2-s4}§. 4. Indessen gibt es in der Lehre von der arithmetischen Addition einen Satz --- von Herrn \emph{Hamilton} \Sp{das associative Princip} genannt ---, welcher auch bei der geometrischen Addition von Kreisbögen seine Gültigkeit behält, und wonach \emph{die Summe dreier oder mehrerer in gegebener Folge zu addirender Bögen unverändert bleibt, wenn in dem Summenausdrucke, statt zweier oder mehrerer nächstfolgender Bögen, die Summe, welche diese für sich bilden, gesetzt wird.} Es lässt sich dieser Satz leicht in seiner Allgemeinheit darthun, sobald er nur für drei Bögen bewiesen ist, in welchem Falle er, wenn \(q\), \(r\), \(s\) diese Bögen bezeichnen, kurz durch die Formel
\[(q+r)+s=q+(r+s)\] \NFolio{MB2}{60}ausgedrückt werden kann, und wonach, wenn man
\[\begin{aligned}\text{(1)}\quad q+r&=t,&\qquad\text{(3)}\quad r+s&=u,\\ \text{(2)}\quad t+s&=v,&\qquad\text{(4)}\quad q+u&=w\end{aligned}\]
setzt, d. h. wenn \(t\) den Bogen bedeutet, welcher sich durch geometrische Addition von \(r\) zu \(q\) ergibt, u. s. w., die Bögen \(v\) und \(w\) als im engeren Sinne einander gleich zu erweisen sind.

\SecKey{2-s5}§. 5. Um das, was hiermit zu beweisen gefordert wird, in helleres Licht zu setzen, mag die deshalb in den Lectures (art. 294) angegebene Construction hier eine Stelle finden.

Heissen \(\alpha\), \(\beta\), \(\gamma\) die Kreise, von denen \(q\), \(r\), \(s\) Theile sind, sei \(B\) der eine Durchschnitt von \(\beta\) mit \(\alpha\), und werde in \(\alpha\) \(AB\) gleich \(q\) und in \(\beta\) \(BC\) gleich \(r\) gemacht, so wird
\[t=AB+BC=AC.\tag{1}\]
Ist ferner \(E\) der eine Durchschnitt von \(\gamma\) mit dem Kreise \(AC\), und macht man in \(\gamma\) \(EF\) gleich \(s\), und überdies \(DE\) gleich \(AC=t\) (wobei, wie in den folgenden Gleichungen zwischen zwei Bögen, stets eine Gleichheit dieser Bögen in engerem Sinne gemeint ist), so wird
\[v=DE+EF=DF.\tag{2}\]
Anderseits hat man, wenn \(H\) der eine Durchschnitt von \(\beta\) mit \(\gamma\) ist, und wenn \(GH=BC\) gleich \(r\) und \(HI=EF\) gleich \(s\) gemacht wird
\[u=GH+HI=GI,\tag{3}\]
und wenn endlich \(L\) der eine Durchschnitt von \(\alpha\) mit \(GI\) ist, und \(KL=AB\) gleich \(q\) und \(LM=GI\) gleich \(u\) gemacht wird:
\[w=KL+LM=KM.\tag{4}\]

\Figs{\OneFig{MB2_060.2}{2}}
Es ist nun zu zeigen, dass \(DF=KM\), d. h. dass \(D\), \(F\), \(K\), \(M\) in einem grössten Kreise liegen, und dass die darin nach einerlei Richtung gerechneten Bögen \(DF\) und \(KM\) einander gleich sind. Oder mit anderen Worten: es ist darzuthun, dass, wenn die gegenseitige Lage von zwölf Puncten \(A\), \(B\), \(\ldots\), \(M\) auf einer Kugelfläche den fünf Gleichungen
\NFolio{MB2}{61}\[\begin{gathered}\begin{aligned}\text{(\emph{a})}\quad DE&=AC,&\qquad\text{(\emph{c})}\quad HI&=EF,\\ \text{(\emph{b})}\quad GH&=BC,&\qquad\text{(\emph{d})}\quad KL&=AB,\end{aligned}\\ \text{(\emph{e})}\quad LM=GI\end{gathered}\]
Genüge thut, dann auch die sechste Gleichung
\[MK=FD\tag{\emph{f}}\]
erfüllt wird.

\SecKey{2-s6}§. 6. Es lässt sich aber dieser Satz noch unter einer anderen um Vieles leichter aufzufassenden Form darstellen. Offenbar nämlich sind die drei Gleichungen (\emph{a}), (\emph{b}), (\emph{c}) identisch mit
\[\begin{gathered}\text{(\emph{a}*)}\quad DA=EC,\qquad\text{(\emph{b}*)}\quad BG=CH,\\ \text{(\emph{c}*)}\quad IF=HE.\end{gathered}\]
Letztere Gleichungen aber drücken nichts Anderes aus, als dass die drei Bögen \(DA\), \(BG\), \(IF\) durch Verschiebung eines jeden in seinem Kreise zu einem Dreieck \(ECH\) zusammengesetzt werden können, --- zu einem Dreiecke, dessen Ecken die passend gewählten Durchschnitte der drei Kreise \(DA\), \(\ldots\) selbst sind.

Auf gleiche Art geben die Gleichungen (\emph{d}), (\emph{e}), (\emph{f}) unmittelbar zu erkennen, dass sich aus den Bögen \(AB\), \(GI\), \(FD\) durch deren Verschiebung ein Dreieck \(KLM\) bilden lässt.

Der Schluss von (\emph{a}), (\emph{b}), .., (\emph{e}) auf (\emph{f}) kann hiernach kurz also in Worte gefasst werden:

\emph{Hat man ein sphärisches Sechseck (\(DABGIF\)) von solcher Beschaffenheit, dass aus seiner ersten, dritten und fünften Seite (\(DA\), \(BG\), \(IF\)) durch Verschiebung einer jeden in ihrem Kreise ein Dreieck gebildet werden kann, so lässt sich dasselbe auch mit der zweiten, vierten und sechsten Seite (\(AB\), \(GI\), \(FD\)) des Sechsecks bewerkstelligen.}

\SecKey{2-s7}§. 7. Dass die drei Bögen \(DA\), \(BG\), \(IF\) durch Verschiebung in ihren Kreisen zu einem Dreiecke (\(ECH\)) vereinigt werden können, lässt sich kurz durch die Gleichung
\[DA+BG+IF=0\tag{\emph{g}}\]
ausdrücken, als welche hervorgeht, wenn man in der identischen Gleichung
\[EC+CH+HE=0\]
für \(EC\), \(\ldots\) ihre Werthe aus (\emph{a}*), (\emph{b}*), (\emph{c}*) substituirt. Gleicherweise wird durch die aus der identischen Gleichung
\[KL+LM+MK=0\] \NFolio{MB2}{62}mittelst (\emph{d}), (\emph{e}), (\emph{f}) folgende Gleichung
\[AB+GI+FD=0\tag{\emph{h}}\]
die Verschiebbarkeit der Bögen \(AB\), \(\ldots\) zu einem Dreiecke (\(KLM\)) angezeigt.

Statt des vorigen Satzes kann man daher auch sagen, \emph{dass wenn zwischen sechs Puncten \(D\), \(A\), \(B\), \(G\), \(I\), \(F\) einer Kugelfläche die Gleichung (g) besteht, immer auch die Gleichung (h), und überhaupt jede andere statt hat, welche von derselben Form wie (g), dieselben sechs Puncte in derselben cyklischen Folge wie (g) enthält.}

\SecKey{2-s8}§. 8. Was nun den Beweis dieses an sich schon merkwürdigen Satzes und damit den Beweis des in der Theorie der Quaternionen eine besonders wichtige Rolle spielenden associativen Princips anlangt, so zeigt Herr \emph{Hamilton} die Richtigkeit des letzteren zuerst in einigen speciellen Fällen, hierauf allgemeiner für den Fall, wenn jeder der drei Bögen \(q\), \(r\), \(s\) (\Go{or-2-s4}{§. 4}) ein Quadrant ist (Lect. art. 235), und zuletzt für irgend beliebige Werthe von \(q\), \(r\), \(s\). Den Beweis des in dieser Allgemeinheit genommenen Princips führt er (Lect. art. 296) sehr einfach mit Hülfe zweier aus der Lehre von sphärischen Kegelschnitten entlehnten Sätze. Weil es ihm aber ungehörig erscheint, ein für den Quaternionencalcul so wichtiges und wesentliches Princip, wie es das associative ist, auf Eigenschaften sphärischer Kegelschnitte zu gründen, während doch umgekehrt nach seinem Dafürhalten diese Eigenschaften bei dem jetzigen Stande der Wissenschaft durch keine Rechnung leichter und eleganter, als mit Hülfe jenes Calculs sich entwickeln lassen (Lect. art. 297), so giebt er (art. 298--301) einen von dem vorigen Beweise wesentlich nicht verschiedenen, aber auch Denen, welche mit der Theorie der sphärischen Kegelschnitte noch nicht vertraut sind, verständlichen ganz elementaren Beweis, --- nur dass derselbe wegen der dabei angewendeten etwas allzu complicirten Betrachtung und Construction mit der Einfachheit des zu beweisenden Princips nicht in dem zu wünschenden Verhältnisse zu stehen scheint. Späterhin (art. 489) lässt er noch einen zwar kurzen, allein auf tiefer liegenden Eigenschaften der Quaternionen beruhenden und daher nicht als elementar zu betrachtenden Beweis folgen.

Es scheint mir aber, dass das in Rede stehende Princip auf elementare Weise sich am einfachsten darthun lassen dürfte, wenn man von einem von Herrn \emph{Hamilton} gefundenen und in seinen Lectures ebenfalls mitgetheilten die Zusammensetzung von Axendrehungen einer Kugel betreffenden Fundamentalsatze ausgeht, indem nach \NFolio{MB2}{63}diesem Satze die Zusammensetzung solcher Drehungen gleichfalls von associativer Natur ist, und hieraus auf die associative Natur zu addirender Kreisbögen mit leichter Mühe geschlossen werden kann. Das Nachstehende enthält die weitere Ausführung dieses Gedankens, und ich lasse deshalb zuerst eine Entwickelung jenes merkwürdigen Fundamentalsatzes folgen, als welche sich von der in den Lectures gegebenen Entwickelung dadurch unterscheidet, dass ich zu der meinigen, sowie zum Beweise des Princips selbst, so gut wie keiner Figur bedarf.

\SecKey{2-s9}§. 9. Man denke sich um einen und denselben Mittelpunct \(O\) mit gleichen Halbmessern zwei Kugelflächen \(\Sigma\) und \(\sigma\) beschrieben, die eine \(\Sigma\) unbeweglich, die andere \(\sigma\) um \(O\) auf jede Weise drehbar und somit an \(\Sigma\) auf jede Weise verschiebbar. Seien
\[F\quad A\quad B\quad G\quad H\]
fünf in dieser Ordnung in gleichen Intervallen auf einander folgende Puncte eines grössten Kreises der Fläche \(\Sigma\), und heissen \(P\) und \(Q\) die Puncte der Fläche \(\sigma\), welche anfänglich mit \(A\) und \(B\) zusammenfallen. Werde nun \(\sigma\) um \(OA\) als Axe um einen Halbkreis gedreht, so bleibt \(P\) in \(A\), und \(Q\) kommt, einen (kleineren) Halbkreis um \(A\) beschreibend, von \(B\) nach \(F\). Man drehe hierauf \(\sigma\) ein zweites Mal um einen Halbkreis, aber um \(OB\) als Axe, so kommen \(P\) und \(Q\), Halbkreise um \(B\) beschreibend, von \(A\) und \(F\) nach \(G\) und \(H\). Durch die zwei successiven Drehungen von \(\sigma\) um \(OA\) und \(OB\) um Halbkreise gelangen also die zwei anfangs mit \(A\) und \(B\) coïncidirenden Puncte \(P\) und \(Q\) nach \(G\) und \(H\). Diese Ortsveränderung von \(P\) und \(Q\) kann aber auch mit einem Male hervorgebracht werden durch eine Drehung von \(\sigma\) um die Axe des Kreises \(AB\) um einen Winkel, der von dem Bogen \(AG\), gleich \(BH\), gleich \(2AB\) gemessen wird. Da nun die Veränderung der Lage einer um ihren Mittelpunct drehbaren Kugelfläche vollkommen bestimmt ist, wenn von zwei Puncten der Fläche ihre anfänglichen und ihre nachherigen Oerter gegeben sind, so schliessen wir, dass, nicht bloss in Bezug auf \(P\) und \(Q\), sondern auch rücksichtlich jedes anderen Punctes von \(\sigma\), mit den ersteren zwei successiven Drehungen gleichwirkend die letztgedachte dritte ist (Lect. art. 342).

\SecKey{2-s10}§. 10. Wir wollen dieses Resultat kurz durch
\[(A)+(B)=(2AB)\]
ausdrücken, indem wir unter \((A)\) [unter \((B)\)] eine Drehung von \(\sigma\) um \(OA\) [um \(OB\)] als Axe um einen Halbkreis, und unter \((2AB)\) \NFolio{MB2}{64}eine Drehung von \(\sigma\) um die Axe des grössten Kreises \(AB\) um einen von dem Bogen \(2AB\) gemessenen Winkel verstehen, das Additionszeichen aber bei dieser und den folgenden nur Drehungen enthaltenden Gleichungen in der Bedeutung anwenden, dass auf die zu seiner Linken stehende Drehung die Drehung zur Rechten folgen soll.

Es wird daher auch sein, wenn \(C\) einen beliebigen dritten Punct der Kugelfläche \(\Sigma\) bezeichnet,
\[(B)+(C)=(2BC);\]
also auch
\[(A)+(B)+(B)+(C)=(2AB)+(2BC).\]

Offenbar aber sind die hierin unmittelbar auf einander folgenden Drehungen \((B)\) und \((B)\) wirkungslos. Dadurch reducirt sich die linke Seite dieser Gleichung auf \((A)+(C)\), wofür sich nach dem eben Erwiesenen \((2AC)\) schreiben lässt, und wir haben somit
\[\EqKey{or-eq-240-i}(2AB)+(2BC)=(2AC)\quad\text{(Lect. art. 343)}.\tag{\emph{i}}\]

Es lehrt diese Formel, dass die durch irgend zwei (und also auch durch mehrere) auf einander folgende Drehungen bewirkte Veränderung der Lage von \(\sigma\) immer auch durch eine einzige Drehung erzeugt werden kann, und wie diese letztere aus den beiden ersteren sich finden lässt. Da nämlich der Bogen \(AC\) die geometrische Summe der Bögen \(AB\) und \(BC\) ist, so werden auch überhaupt, wenn \(q\) und \(r\) irgend zwei Bögen grösster Kreise sind, und wenn die Addition von \(r\) zu \(q\) den Bogen \(t\) gibt, die zwei successiven Drehungen \((2q)\) und \((2r)\) gleichwirkend mit der Drehung \((2t)\) sein, oder in Zeichen dargestellt:

\emph{Wenn}
\[q+r=t,\]
\emph{so ist}
\[(2q)+(2r)=(2t),\]
\emph{welches auch die anfängliche Lage der um ihren Mittelpunct drehbaren Kugel \(\sigma\) sein mag;} oder, wie wir diese Folgerung des Nächstfolgenden willen noch ausdrücken wollen: es ist
\[X+(2q)+(2r)=X+(2t),\]
wobei unter \(X\) die anfängliche willkürliche Lage von \(\sigma\), und unter \(X+(2q)\), \(X+(2q)+(2r)\), etc. die Lagen verstanden werden sollen, in welche \(\sigma\) aus \(X\) durch die Drehung \((2q)\), durch die zwei successiven Drehungen \((2q)\) und \((2r)\), u. s. w. gebracht wird.

\Sp{Zusatz}. Statt der Gleichung (\(M\)\Sic{16}) lässt sich noch schreiben, wenn man auf beiden Seiten die Drehung \((2CA)\) hinzufügt, und \NFolio{MB2}{65}weil die zwei Drehungen \((2AC)\) und \((2CA)\) sich gegenseitig aufheben
\[(2AB)+(2BC)+(2CA)=0,\tag{\emph{k}}\]
d. h. \emph{drei successive durch die Doppelten der drei successiven Seiten eines sphärischen Dreiecks ausgedrückte Drehungen bringen im Ganzen keine Wirkung hervor} (Lect. art. 344).

\SecKey{2-s11}§. 11. Aus dem in \Go{or-2-s10}{§. 10} entwickelten Fundamentalsatze in der Theorie der Zusammensetzung von Drehungen erhellt nun auf das Leichteste, dass das associative Princip, dessen Richtigkeit für die Zusammensetzung von Bögen noch zu erweisen bleibt, bei der Zusammensetzung von Drehungen stets Anwendung leidet. Setzt man nämlich, wie in \Go{or-2-s4}{§. 4},
\[q+r=t,\quad t+s=v,\quad r+s=u,\quad q+u=w,\]
und ist daher
\[\EqKey{or-eq-244-1}\EqKey{or-eq-244-3}\EqKey{or-eq-244-2}\EqKey{or-eq-244-4}\begin{aligned}\text{(1)}\quad(2q)+(2r)&=(2t),&\qquad\text{(3)}\quad(2r)+(2s)&=(2u),\\ \text{(2)}\quad(2t)+(2s)&=(2v),&\qquad\text{(4)}\quad(2q)+(2u)&=(2w),\end{aligned}\]
so hat man, wenn \(X\), \(X+(2q)\), etc. in der vorhin erklärten Bedeutung genommen werden, nach \Go{or-eq-244-1}{(1)}
\[X+(2q)+(2r)=X+(2t),\]
und wenn man beiderseits die Drehung \((2s)\) hinzufügt,
\[X+(2q)+(2r)+(2s)=X+(2t)+(2s).\]

Man kann aber auch \(X+(2q)\) als die anfängliche Lage von \(\sigma\) ansehen, und alsdann wird zufolge \Go{or-eq-244-3}{(3)}
\[X+(2q)+(2r)+(2s)=X+(2q)+(2u);\]
folglich
\[X+(2t)+(2s)=X+(2q)+(2u),\]
d. h. es kommt auf dasselbe hinaus, ob man zu \((2q)\) die Drehung \((2r)\), und zu der resultirenden \((2t)\) die Drehung \((2s)\) setzt, oder ob man zu \((2r)\) die \((2s)\) und die resultirende \((2u)\) zu \((2q)\) setzt.

\SecKey{2-s12}§. 12. Mit der hierdurch begründeten, durch die letztere Formel, oder zufolge \Go{or-eq-244-2}{(2)} und \Go{or-eq-244-4}{(4)} kürzer durch
\[X+(2v)=X+(2w)\]
auszudrückenden associativen Eigenschaft der Drehungen wird nun zugleich die associative Eigenschaft der Bögen erwiesen sein, sobald es uns gestattet ist, aus den hiernach gleichwirkenden Drehungen \((2v)\) und \((2w)\) einen Schluss auf die Gleichheit der Bögen \(v\) und \(w\) im engeren Sinne (\Go{or-2-s4}{§. 4}) zu machen.

\NFolio{MB2}{66}Die zwei Drehungen \((2v)\) und \((2w)\) sind aber offenbar dann und nur dann von gleicher Wirkung, wenn sie um einerlei Axe um gleiche Winkel nach einerlei Sinne erfolgen, also wenn die zwei Bögen \(2v\) und \(2w\) in einem und demselben grössten Kreise liegen und darin, nach einerlei Richtung gezählt, einander gleich sind. Allerdings müssen daher auch \(v\) und \(w\) selbst in diesen Kreis fallen; und damit ist schon der eine Theil des zu beweisenden Princips erledigt. Weil aber die Bögen \(2w\) und \(2w\pm 360^{\circ}\) einander gleich zu achten sind, so kann aus \(2v=2w\) nicht nur \(v=w\), sondern auch \(v=w\pm 180^{\circ}\) geschlossen werden, so dass, wenn wir den Bögen \(v\) und \(w\) in ihrem gemeinschaftlichen Kreise einerlei Anfangspunct geben, ihre Endpuncte entweder gleichfalls zusammenfallen, oder einander gegenüberliegen. Zum vollständigen Beweise des associativen Princips für Bögen ist daher noch darzuthun, dass hier nur der erstere dieser beiden Fälle eintreten kann.

\SecKey{2-s13}§. 13. Zu dem Ende wollen wir zunächst erwägen, dass, wenn zwei Seiten eines sphärischen Dreiecks ihre Länge und Lage stetig ändern, die dadurch bestimmte Aenderung der Länge und Lage der dritten Seite gleichfalls stetig geschieht. Oder anders ausgedrückt (weil, wenn \(q+r=t\) ist, mit den drei Bögen \(q\), \(r\), \(t\) durch Verschiebung derselben in ihren Kreisen ein sphärisches Dreieck sich construiren lässt): Sind \(q\) und \(r\) zwei Bögen grösster Kreise, und versteht man unter der stetigen Aenderung eines solchen eine stetige Aenderung seiner Länge und der Lage des Kreises, dem er angehört, so wird, wenn \(q\) und \(r\) sich stetig ändern, auch der die geometrische Summe derselben darstellende Bogen \(t\) eine stetige Aenderung erleiden.

Angenommen also, dass jeder der drei von einander unabhängigen Bögen \(q\), \(r\), \(s\) sich stetig ändert, so werden auch die dadurch entstehenden Aenderungen der Bögen \(t\) (\(=q+r\)), \(u\) (\(=r+s\)), \(v\) (\(=s+t\Sic{17}\)), \(w\) (\(=q+u\)) stetig sein. Dabei sind nach vorigem Paragraphen in jedem Zeitpuncte für sich die Bögen \(v\) und \(w\) in einerlei Kreise enthalten und, darin nach einerlei Richtung gezählt, entweder einander gleich, oder um \(180^{\circ}\) von einander verschieden. Wegen der Stetigkeit der Aenderung ist es aber nicht möglich, dass, wenn in einem Zeitpuncte Gleichheit zwischen \(v\) und \(w\) stattfindet, in dem nächstfolgenden eine Verschiedenheit um \(180^{\circ}\) eintritt, oder umgekehrt; und es muss daher, jenachdem irgend einmal \(v=w\) oder \(=w\pm 180^{\circ}\) ist, auch in jedem anderen Zeitpuncte resp. \(v=w\) oder \(=w\pm 180^{\circ}\) sein.

Man lasse nun \(q\), \(r\), \(s\) allmählich immer kleiner werden und zuletzt \NFolio{MB2}{67}gleichzeitig in Null übergehen. Alsdann werden auch ihre geometrischen Summen \(q+r\) und \(r+s\) oder \(t\) und \(u\), folglich auch die Summen \(t+s\) und \(q+u\) oder \(v\) und \(w\) zuletzt gleichzeitig verschwinden. Mit diesem Endzustande ist aber bloss die Gleichung \(v=w\), nicht auch die Gleichung \(v=w\pm 180^{\circ}\), verträglich. Mithin muss auch anfangs \(v=w\) gewesen sein. Q. e. d.

\Sp{Zusatz}. Bei dem eben gemachten Schlusse kommt es bloss darauf an, dass die Bögen \(q\), \(r\), \(s\) immer kleiner werden; dagegen können die grössten Kreise, in denen sie liegen, ihre anfängliche Lage behalten. Man kann aber auch umgekehrt die Längen von \(q\), \(r\), \(s\) unveränderlich annehmen und die drei Kreise ihre Lage allmählich dergestalt ändern lassen, dass sie zuletzt in einen zusammenfallen. Denn bei dieser Coïncidenz sind die vier Gleichungen
\[q+r=t,\quad t+s=v,\quad r+s=u,\quad q+u=w\]
nicht bloss in geometrischem, sondern auch in algebraischem Sinne gültig, mithin \(v=w\); woraus wiederum zu folgern ist, dass auch anfangs \(v=w\) gewesen sein muss.

\SecKey{2-s14}§. 14. Nachträglich mag noch gezeigt werden, wie der im \Go{or-2-s6}{§. 6} aus der vorhergehenden Hamilton'schen Construction von mir abgeleitete Satz, dass mit der Gleichung
\[AB+CD+EF=0\tag{\emph{g}}\]
zwischen sechs Puncten \(A\), \(\ldots\), \(F\) einer Kugelfläche immer auch die Gleichung
\[BC+DE+FA=0\tag{\emph{h}}\]
besteht, --- wie dieser Satz mittelst des Fundamentalsatzes der Drehungen und des Princips der Stetigkeit sich leicht geradezu darthun lässt.

Weil, zufolge (\emph{g}), mit den drei Bögen \(AB\), \(CD\), \(EF\) ihrer Länge, Lage und Richtung nach sich ein sphärisches Dreieck construiren lässt, so ist (\Go{or-2-s10}{§. 10}, Zus.)
\[(2AB)+(2CD)+(2EF)=0,\]
also auch (\Go{or-2-s10}{§. 10})
\[(A)+(B)+(C)+(D)+(E)+(F)=0,\]
oder, was dasselbe ist,
\[(A)+(2BC)+(2DE)+(F)=0,\]
und, wenn man beiderseits die Drehung \((A)\) hinzufügt,
\[(A)+(2BC)+(2DE)+(2FA)=(A).\]

\NFolio{MB2}{68}Hiernach aber muss die Gesammtwirkung der drei auf der linken Seite auf \((A)\) folgenden Drehungen erfolglos sein, also
\[(2BC)+(2DE)+(2FA)=0.\]

Man setze nun
\[BC+DE+PQ=0,\tag{\emph{l}}\]
und damit
\[(2BC)+(2DE)+(2PQ)=0,\]
so ist
\[(2PQ)=(2FA),\]
folglich \(PQ\) entweder gleich \(FA\), oder gleich \(FA\pm 180^{\circ}\) (\Go{or-2-s12}{§. 12}). Dass jedoch nur der erstere dieser zwei Werthe für \(PQ\) angenommen werden kann, dies erhellt ebenso wie in \Go{or-2-s13}{§. 13} mittelst des Princips der Stetigkeit, wenn man die sechs Puncte \(A\), \(\ldots\), \(F\) und damit auch die zwei Puncte \(P\) und \(Q\) einander immer näher rücken lässt. Mit \(PQ=FA\) geht aber die Gleichung (\emph{l}) in die zu erweisende (\emph{h}) über.

\SecKey{2-s15}§. 15. Dass der Schluss von (\emph{g}) auf (\emph{h}) auch bei einem System von nur vier Puncten einer Kugelfläche gültig ist, dass nämlich, wenn
\[AB+CD=0,\]
auch
\[BC+DA=0\]
ist, ersieht man auf den ersten Blick, indem zufolge der einen wie der anderen dieser beiden Gleichungen die vier Puncte \(A\), .., \(D\) in einem grössten Kreise liegen, und daher die durch das Pluszeichen angedeutete Addition eine algebraische ist. Man gewahrt aber auch ohne Mühe, dass und wie die vorhin bei sechs Puncten dargelegte Schlussweise von (\emph{g}) auf (\emph{h}) auch auf jede grössere gerade Anzahl von Puncten einer Kugelfläche ausgedehnt werden kann. Ueberhaupt also:

\emph{Hat man ein sphärisches Vieleck von gerader Seitenzahl, gleich \(2n\), und lässt sich mit den Seiten von ungerader Zahl (mit der ersten, dritten, etc.) in ihrer Folge durch Verschiebung derselben in ihren Kreisen ein sphärisches \(n\)-Eck bilden, so ist auf gleiche Weise auch mit den Seiten von gerader Zahl ein \(n\)-Eck construirbar.}

\noindent Oder, wie man diesen Satz auch noch ausdrücken könnte:

\emph{Hat man ein sphärisches \(n\)-Eck \(ABC\ldots N\) und verschiebt jede Seite desselben beliebig in ihrem Kreise, wodurch \(AB\) nach \(A_2B_1\),} \NFolio{MB2}{69}\emph{\(BC\) nach \(B_2C_1\), \(CD\) nach \(C_2D_1\), etc., \(NA\) nach \(N_2A_1\) kommen, so lässt sich auch mit den Bögen \(A_1A_2\), \(B_1B_2\), \(C_1C_2\), etc., \(N_1N_2\) durch Verschiebung in ihren Kreisen ein \(n\)-Eck construiren.}

\SecKey{2-s16}§. 16. Ohne die Zusammensetzung von Drehungen und das Princip der Stetigkeit von Neuem anzuwenden, kann man aus dem im \Go{or-2-s14}{§. 14} für sechs Puncte erwiesenen Satze den entsprechenden Satz für acht Puncte, aus diesem den Satz für zehn Puncte, u. s. w. auch mit alleiniger Hülfe des associativen Princips ableiten. Um dieses für den Uebergang von sechs zu acht Puncten hier nur noch kurz anzudeuten, so folgt aus
\[AB+CD+EF+GH=0,\]
wenn man
\[\EqKey{or-eq-260-1}EF+GH+IK=0\tag{1}\]
setzt:
\[\EqKey{or-eq-260-2}AB+CD+KI=0.\tag{2}\]
Aus \Go{or-eq-260-1}{(1)} aber fliesst
\[\EqKey{or-eq-260-3}FG+HI+KE=0,\tag{3}\]
und aus \Go{or-eq-260-2}{(2)}
\[BC+DK+IA=BC+DE+EK+IA=0\tag{4}\]
und hieraus mit Anwendung von \Go{or-eq-260-3}{(3)}
\[BC+DE+FG+HI+IA=BC+DE+FG+HA=0.\]

\selectlanguage{german}\frenchspacing
\UnitStart{3}{No. 3}{3. Entwickelung der Grundformeln der sphärischen Trigonometrie in grösstmöglicher Allgemeinheit (1860)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~12 (1860). \emph{Gesammelte Werke}~II (1886), pp.~71--88}
\PaperTitle{\NFolio{MB2}{71}Entwickelung der Grundformeln der sphärischen Trigonometrie in grösstmöglicher Allgemeinheit.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1860, Bd. 12, p. 51--64.]}
\NFolio{MB2}{73}In meiner Abhandlung »über eine neue Behandlungsweise der analytischen Sphärik«, welche unter den im Jahre 1846 bei Begründung unserer Gesellschaft der Wissenschaften von der Fürstlich Jablonowski'schen Gesellschaft herausgegebenen Abhandlungen sich befindet, habe ich einen meinem barycentrischen Calcul ähnlichen Algorithmus für sphärische Figuren aufgestellt und unter den verschiedenen von ihm auf Gegenstände der Sphärik gemachten Anwendungen als erstes Beispiel die Entwickelung der vier Grundformeln der sphärischen Trigonometrie in ihrer grösstmöglichen Allgemeinheit gegeben. Es geschah dieses, wie ich auch in dem Vorworte zu jener Abhandlung bemerkt habe, hauptsächlich aus dem Grunde, weil die gedachten Grundformeln in den bisherigen Lehrbüchern immer nur für solche Dreiecke bewiesen werden, deren Winkel sowohl, als Seiten kleiner als \(180^{\circ}\) sind. Gleichwohl sind die Formeln auch ohne diese Restriction gültig, und es scheint dem jetzigen Stande der Wissenschaft angemessen, sie gleich von vorn herein in ihrer Allgemeinheit darzuthun.

In der That wird erst dadurch, dass man den Begriff eines sphärischen Dreiecks in möglichster Allgemeinheit auffasst\Fn{\emph{Gauss} sagt in dieser Beziehung in seiner Theoria motus corporum coelestium, art. 54: Quodsi quidem idea trianguli sphaerici in maxima generalitate concipitur, ut nec latera nec anguli ullis limitibus restringantur (quod plurima commoda insignia praestat, attamen quibusdam dilucidationibus praeliminaribus indiget) etc.}, eine vollkommene Uebereinstimmung zwischen den Formeln einerseits und der Construction andererseits zu Wege gebracht. Denn wenn von den drei Seiten und den drei Winkeln eines Dreiecks irgend drei Stücke gegeben sind und ein viertes gesucht wird, so ergeben sich für das gesuchte mittelst der zugehörigen Formel stets zwei im Allgemeinen verschiedene Werthe: und, übereinstimmend hiermit, kann \NFolio{MB2}{74}man unter Zulassung auch überstumpfer Seiten und Winkel mit den drei gegebenen Stücken immer zwei verschiedene Dreiecke construiren\Fn{Mit alleiniger Ausnahme des Falles, wenn die drei Seiten gegeben sind, indem sich mit diesen nur ein Dreieck construiren lässt. Allein für die Winkel desselben kann man das eine Mal die inneren, das andere Mal die äusseren nehmen, so dass auch in diesem Falle das gesuchte Stück, nämlich einer der drei Winkel, zwei verschiedene (einander zu \(360^{\circ}\) ergänzende) Werthe hat.}, in deren einem der eine, im anderen der andere der zwei durch die Formel gefundenen Werthe dem gesuchten Stücke zukommt, während, wenn noch die an sich willkürliche Bedingung hinzugefügt wird, dass keine Seite und kein Winkel \(180^{\circ}\) überschreiten soll, in der Mehrzahl der Fälle nur der eine der zwei aus der Formel für das vierte Stück folgenden Werthe statthaft ist.

Sind z. B. von einem sphärischen Dreiecke \(ABC\) zwei Seiten \(a\), \(b\) und der von ihnen eingeschlossene Winkel \(C\) gegeben, und soll die dritte Seite \(c\) gefunden werden, so ist diese von dem durch \(A\) und \(B\) zu legenden Hauptkreise entweder der eine, oder der andere der zwei Theile, in welche dieser Kreis durch \(A\) und \(B\) zerlegt wird, und hat daher zwei einander zu \(360^{\circ}\) ergänzende Werthe. Andererseits wird \(c\) aus \(a\), \(b\) und \(C\) durch die Formel
\[\cos c=\cos a\cos b+\sin a\sin b\cos C\]
gefunden, wonach dem durch seinen Cosinus bestimmten Bogen \(c\) ebenfalls zwei Werthe zukommen, deren Summe gleich \(360^{\circ}\) ist.

Oder, soll aus denselben drei Stücken \(a\), \(b\), \(C\) der Winkel \(A\) gefunden werden, so ergeben sich, jenachdem man für die dritte Seite \(c\), als den einen Schenkel des Winkels \(A\), entweder den einen, oder den anderen der zwei einen ganzen Kreis bildenden Bögen \(AB\) nimmt, zwei um \(180^{\circ}\) verschiedene Winkel, indem sie beide den Schenkel \(AC\) gemein haben, der andere Schenkel des einen aber und der andere des anderen Winkels in dem durch \(A\) und \(B\) zu legenden Hauptkreise von \(A\) aus nach entgegengesetzten Richtungen fortgehen, und die zwei Winkel selbst von \(AC\) aus nach einerlei Sinn zu rechnen sind. --- Uebereinstimmend hiermit findet sich mittelst der Formel
\[\sin b\operatorname{cotg}a-\sin C\operatorname{cotg}A=\cos b\cos C\]
zwischen \(a\), \(b\), \(C\) und \(A\), der Winkel \(A\) durch seine Tangente; und man weiss, dass jeder Tangente zwei Winkel zukommen, deren Differenz gleich \(180^{\circ}\) ist.

Auf gleiche Art wird in allen anderen Fällen, in denen die zwei Werthe des gesuchten Stückes zufolge der allgemeiner aufgefassten \NFolio{MB2}{75}Construction entweder \(360^{\circ}\) oder \(180^{\circ}\) zur Summe, oder \(180^{\circ}\) zur Differenz haben, dieses Stück trigonometrisch resp. durch seinen Cosinus oder seinen Sinus oder seine Tangente gefunden.

Wenn ich nun auch in der oben citirten Abhandlung die vier Grundformeln der sphärischen Trigonometrie in ihrer völligen Allgemeinheit dargethan habe, so ist dieses doch mit einem den Elementen fremdartigen Mittel, einem dem barycentrischen nachgebildeten Calcul, geschehen, und ich achte es daher nicht für überflüssig noch zu zeigen, wie sich jene Formeln in der zu wünschenden Allgemeinheit ganz elementar aus den Grundbegriffen der Trigonometrie und mittelst einiger Sätze aus der Geometrie der Lage entwickeln lassen.

\ShortRule
\Head{\HeadMark{3-h269}{Bestimmung der Bögen und Winkel auf der Kugelfläche}Bestimmung der Bögen und Winkel auf der Kugelfläche.}
\SecKey{3-s1}§. 1. Bezeichnen \(A\) und \(B\) zwei Puncte der Kugelfläche, so soll unter \(AB\) der von \(A\) bis \(B\) sich erstreckende Bogen des durch \(A\) und \(B\) zu legenden Hauptkreises verstanden werden. Nur muss vorher noch der Sinn des Fortganges im Kreise bestimmt worden sein, indem ohne dies der Bogen zweideutig ist, und seine zwei Werthe \(360^{\circ}\) zur Summe haben. --- Alle Bögen eines und desselben Hauptkreises werden nach dem einmal festgesetzten Sinne desselben gerechnet, und es ist daher, wenn \(A\), \(B\), \(C\) in einem Hauptkreise liegen
\[AB+BC=AC,\quad AC+CB=AB,\quad\text{u. s. w.}\]

\SecKey{3-s2}§. 2. Um den Winkel \(bc\) zu bestimmen, den von zwei Hauptkreisen \(b\) und \(c\) der Kugelfläche der letztere mit dem ersteren bildet, müssen vorher die Sinne dieser Kreise und der Sinn der Drehung um den durch ihre gegenseitigen Durchschnitte zu legenden Durchmesser der Kugel bestimmt worden sein. Der Winkel \(bc\) ist alsdann derjenige, um welchen \(b\) um diesen Durchmesser nach letzterem Sinne gedreht werden muss, bis \(b\) mit \(c\) auch dem Sinne nach zusammenfällt. Den Sinn der Drehung aber wollen wir im Folgenden dadurch bestimmen, dass wir von den zwei Durchschnitten des \(b\) mit \(c\), welche \(A\) und \(A'\) heissen mögen, den einen \(A\) als Scheitel-, den anderen \(A'\) als Fusspunct betrachten, und angeben, ob die Drehung, vom Scheitelpuncte \(A\) aus gesehen, nach der Rechten, oder nach der Linken erfolgen soll.

\NFolio{MB2}{76}Heisst \(\alpha\) der nach diesen Bestimmungen sich ergebende Werth des Winkels \(bc\), so geht \(\alpha\) über in \(\alpha+180^{\circ}\), wenn zum Sinne des \(b\) oder des \(c\) der dem ursprünglichen entgegengesetzte genommen wird.

Dagegen verwandelt sich \(\alpha\) in \(360^{\circ}-\alpha\) (oder schlechthin in \(-\alpha\)), wenn bei unverändertem Scheitelpuncte die Drehung nach entgegengesetztem Sinne geschieht, sowie wenn bei unverändertem Sinne der Drehung, jedesmal z. B. nach der Rechten, der Scheitel- und der Fusspunct mit einander vertauscht werden.

\SecKey{3-s3}§. 3. Im Folgenden wird von den zwei gegenseitigen Durchschnitten zweier Hauptkreise immer nur der eine in Betracht kommen, und dieser eine bei dem von den zwei Kreisen gebildeten Winkel stets als der Scheitelpunct angesehen werden. Auch wird man alle in einer und derselben Figur vorkommenden Winkel nach einerlei Sinn der Drehung rechnen, jeden z. B. durch eine Drehung nach rechts um seinen Scheitel entstanden betrachten.

\SecKey{3-s4}§. 4. Bei der in \Go{or-3-s2}{§. 2} gedachten Drehung des Kreises \(b\) um \(A\) bis zu seiner Coïncidenz mit \(c\) beschreibt der Punct \(M\) des \(b\), welcher von \(A\) um \(90^{\circ}\) absteht, einen Hauptkreisbogen \(MN\), welcher den Winkel \(bc\) misst. In diesem neuen Hauptkreise, welcher \(a_1\) heisse, und von welchem \(A\) der eine Pol ist, geschieht die Bewegung von \(M\) nach einem Sinne, welcher, von \(A\) aus betrachtet, nach der Rechten gehend erscheint, wenn die Drehung des \(b\) um \(A\) nach der Rechten geschieht; und einem in \(a_1\) nach diesem Sinne Fortgehenden wird der Pol \(A\) immer zur Rechten, und der andere Pol \(A'\) immer zur Linken liegen. Wir wollen hiernach den Pol \(A\) den \emph{rechten} und den anderen \(A'\) den \emph{linken} Pol von \(a_1\) nennen, und es erhellt, dass umgekehrt dadurch, dass man weiss, welcher von den zwei Polen eines Hauptkreises der rechte (linke) Pol sein soll, der Sinn des Hauptkreises gegeben ist.

Macht man demnach (vergl. \Go{or-fig-MB2_076.1}{Fig. 1}) in zwei sich in \(A\) schneidenden Hauptkreisen \(b\) und \(c\) nach vorheriger Bestimmung ihrer Sinne die Bögen
\[AM=AN=90^{\circ},\]
legt durch \(M\) und \(N\) einen dritten Hauptkreis \(a_1\) und bestimmt dessen Sinn also, dass \(A\) sein rechter Pol ist, so ist der um \(A\) nach der Rechten gerechnete Winkel
\[bc=MN.\]

\Figs{\OneFig{MB2_076.1}{1}}
\NFolio{MB2}{77}Ferner fliesst unmittelbar aus der Anschauung dieser Construction, dass jeder der beiden Winkel \(ba_1\) in \(M\) und \(ca_1\) in \(N\), wenn er nach der Rechten gerechnet wird, gleich \(90^{\circ}\) (nicht \(270^{\circ}\)) ist.

Ist also \(A\) der eine Pol des Hauptkreises \(a_1\), und \(b\) ein durch \(A\) und einen beliebigen Punct \(M\) des \(a_1\) gelegter zweiter Hauptkreis, so ist bei solcher Bestimmung der Sinne von \(b\) und \(a_1\), dass \(AM=90^{\circ}\), und \(A\) der rechte Pol von \(a_1\) ist, der nach der Rechten gezählte Winkel
\[ba_1=90^{\circ}.\]
Wird dagegen \(MA=90^{\circ}\) oder, was dasselbe ist, \(AM=270^{\circ}\) gesetzt, und damit dem Kreise \(b\) der dem vorigen entgegengesetzte Sinn gegeben, während der Sinn von \(a_1\) nicht geändert wird, und folglich \(A\) der rechte Pol von \(a_1\) bleibt, so wird
\[ba_1=270^{\circ}.\]

In beiden Fällen ist daher
\[AM=ba_1,\]
und wir haben somit den allgemeineren Satz:

\emph{\(\alpha\)) Ist \(A\) der rechte Pol des Hauptkreises \(a_1\), und \(M\) ein beliebiger Punct des \(a_1\), so ist, welches auch der Sinn des durch \(A\) und \(M\) zu legenden Hauptkreises \(b\) sein mag, der um \(M\) nach rechts gezählte Winkel}
\[ba_1=AM.\]
Wir schliessen hieraus noch:

\emph{\(\beta\)) Schneiden sich zwei Hauptkreise \(a_1\) und \(b\) rechtwinklig in \(M\), und liegen daher die Pole eines jeden in dem jedesmal anderen, so sind, wenn \(A\) und \(B_1\) die rechten Pole von \(a_1\) und \(b\) bezeichnen, nach den hierdurch zugleich bestimmten Sinnen dieser Kreise die Bögen \(MB_1\) und \(AM\) derselben einander gleich (jeder gleich \(\pm 90^{\circ}\)).}

\noindent Denn, alle Winkel der Figur nach der Rechten gezählt, hat man, weil \(A\) der rechte Pol von \(a_1\) ist,
\[AM=ba_1;\]
und eben so, weil \(B_1\) der rechte Pol von \(b\) ist,
\[B_1M=a_1b;\]
also auch
\[MB_1=ba_1=AM.\]

\ShortRule
\NFolio{MB2}{78}\Head{\HeadMark{3-h285}{Das sphärische Dreieck mit zwei rechten Winkeln}Das sphärische Dreieck mit zwei rechten Winkeln.}
\SecKey{3-s5}§. 5. Ist \(A\) einer der beiden Pole des Hauptkreises \(a_1\), sind \(M\) und \(N\) zwei Puncte des \(a_1\), und bezeichnet man die durch \(A\) und \(M\) und durch \(A\) und \(N\) zu legenden Hauptkreise mit \(b\) und \(c\) (vergl. \Go{or-fig-MB2_076.1}{Fig. 1}), so verhält sich nach beliebiger Wahl der Sinne von \(a_1\), \(b\), \(c\) und des gemeinsamen Sinnes der Drehung für die Winkel der Figur
\[\sin AM:\sin AN:\sin MN=\sin ca_1:\sin ba_1:\sin bc,\]
[also auch gleich \(\sin a_1c:\sin a_1b:\sin cb\), welche drei letzteren Glieder aus den drei ersten \(\sin AM\), u. s. w. hervorgehen, wenn man jeden der Puncte \(A\), \(M\), \(N\) in den nicht durch ihn gehenden Hauptkreis, also in \(a_1\), \(c\), \(b\) verwandelt].

\Sp{Beweis}. Die Richtigkeit dieser Proportion erhellt geradezu aus dem vorigen Paragraphen, wenn die Sinne von \(b\), \(c\), und \(a_1\) dadurch bestimmt werden, dass
\[AM=AN=90^{\circ}\]
und dass \(A\) der rechte Pol von \(a_1\) ist, und wenn man die Winkel durch Drehungen nach der Rechten schätzt, indem dann
\[bc=MN\text{ und }ca_1=ba_1=90^{\circ}\]
wird.

Wird hierauf bloss der Sinn von \(b\) in den entgegengesetzten verwandelt, so gehen \(AM\), \(ba_1\), \(bc\) über in \(360^{\circ}-AM\), \(180^{\circ}+ba_1\), \(180^{\circ}+bc\), und die übrigen Bögen und Winkel bleiben unverändert; mithin verändern in der Proportion bloss die Glieder \(\sin AM\), \(\sin ba_1\) und \(\sin bc\) ihre Zeichen, und sie selbst besteht daher fort. --- Dasselbe gilt und ergibt sich auf analoge Weise, wenn entweder für den Sinn von \(c\), oder für den von \(a_1\) der entgegengesetzte genommen wird.

Wenn ferner ohne Aenderung der Sinne von \(b\), \(c\), \(a_1\) die Winkel durch Drehungen nach der Linken bestimmt werden, so verwandelt sich jeder der drei Winkel \(ca_1\), u. s. w. in seine Ergänzung zu \(360^{\circ}\), und es ändern folglich in der Proportion nur die drei letzten Glieder ihre Zeichen, was ebenfalls die Richtigkeit der Proportion nicht beinträchtigt\Sic{18}.

Dass endlich diese Sinnesänderungen auch in Verbindung mit einander eintreten können, bedarf keiner weiteren Erörterung.

\ShortRule
\NFolio{MB2}{79}\Head{\HeadMark{3-h292}{Das sphärische Dreieck mit einem rechten Winkel}Das sphärische Dreieck mit einem rechten Winkel.}
\SecKey{3-s6}§. 6. \Sp{Lehnsätze}. 1) Der Winkel \(\alpha\beta\), welchen von zwei sich in einem Puncte \(O\) schneidenden Geraden die eine \(\beta\) mit der anderen \(\alpha\) bildet (vergl. \Go{or-fig-MB2_079.2}{Fig. 2}), ist bestimmt, wenn von jeder derselben die Richtung, nach welcher man sie sich von einem Puncte beschrieben denkt, und in der sie beide enthaltenden Ebene der Sinn der Drehung bestimmt ist; es ist der Winkel, um welchen die Gerade \(\alpha\) nach letzterem Sinne um \(O\) gedreht werden muss, bis sie mit \(\beta\) auch der Richtung nach zusammenfällt.

2) Ist \(G\) ein beliebiger Punct in \(\beta\), und \(F\) die rechtwinklige Projection von \(G\) auf \(\alpha\), so ist mit Berücksichtigung der Zeichen, welche den Abschnitten \(OF\) und \(OG\) zu Folge der Richtungen von \(\alpha\) und \(\beta\) zukommen, das Verhältniss
\[OF:OG=\cos\alpha\beta,\quad =\cos\beta\alpha,\]
weil mit Aenderung des Sinnes der Drehung das Verhältniss der Abschnitte sich nicht ändert.

\Figs{\OneFig{MB2_079.2}{2}}
3) Schneiden sich zwei Ebenen rechtwinklig in der Geraden \(\gamma\), ist \(G\) ein Punct der einen Ebene, \(\alpha\) eine Gerade der anderen, \(H\) die rechtwinklige Projection von \(G\) auf \(\gamma\), und \(F\) die rechtwinklige Projection von \(H\) auf \(\alpha\), so ist \(F\) auch die rechtwinklige Projection von \(G\) auf \(\alpha\).

\SecKey{3-s7}§. 7. \Sp{Folgerungen}. 1) Der gegenseitige Durchschnitt der zwei in letztbemerkter Construction in einer Ebene liegenden Geraden \(\alpha\) und \(\gamma\) heisse \(O\), und die durch \(O\) und \(G\) zu ziehende Gerade nenne man \(\beta\). Alsdann ist, zu Folge des zweiten Lehnsatzes, nach willkürlicher Annahme der Richtungen in \(\alpha\), \(\beta\), \(\gamma\):
\[OF:OG=\cos\alpha\beta,\quad OF:OH=\cos\alpha\gamma,\quad OH:OG=\cos\gamma\beta;\]
mithin
\[\cos\alpha\gamma.\cos\gamma\beta=\cos\alpha\beta.\]

2) Eine um \(O\) als Mittelpunct beschriebene Kugelfläche werde von den Geraden \(\alpha\), \(\beta\), \(\gamma\) mit ihren über \(O\) hinaus nach ihren (positiven) Richtungen sich erstreckenden Theilen in \(A\), \(B\), \(C\) getroffen. Ersichtlich ist alsdann
\[\cos AB=\cos\alpha\beta,\quad \cos AC=\cos\alpha\gamma,\] \NFolio{MB2}{80}u. s. w., und von den drei durch \(A\) und \(B\), durch \(A\) und \(C\) und durch \(C\) und \(B\) zu legenden und im Folgenden mit \(c\), \(b\), \(a\) bezeichneten Hauptkreisen schneiden sich \(a\) und \(b\) rechtwinklig, weil die Ebenen dieser zwei Kreise einerlei mit den einander rechtwinklig schneidenden Ebenen \(\beta\gamma\) und \(\alpha\gamma\) sind. Wir schliessen nach allem Diesen:

\emph{Wenn drei Puncte \(A\), \(B\), \(C\) einer Kugelfläche also liegen, dass die durch \(A\) und \(C\) und durch \(C\) und \(B\) zu legenden Hauptkreise einander rechtwinklig schneiden, so ist (unabhängig von den Sinnen der drei Hauptkreise)}
\[\EqKey{or-eq-299-I}\cos AC.\cos CB=\cos AB,\tag{I}\]
eine Formel, aus welcher sich, ohne abermals gerade Linien zu Hülfe zu nehmen, alle übrigen Formeln der sphärischen Trigonometrie ableiten lassen.

\SecKey{3-s8}§. 8. Man bestimme die Sinne der drei Hauptkreise \(a\), \(b\), \(c\) willkürlich und mache diesen Bestimmungen gemäss in \(a\) den Bogen \(CL\), in \(b\) den \(AM\), in \(c\) den \(AN\), jeden derselben gleich \(90^{\circ}\) (vergl. \Go{or-fig-MB2_080.3}{Fig. 3}). Hiernach ist \(L\) der eine Pol von \(b\), folglich
\[ML=\pm 90^{\circ}\text{ und }AL=\pm 90^{\circ}.\]
Wegen des letzteren aber liegen \(L\), \(M\), \(N\) in einem Hauptkreise \(a_1\), dessen einer Pol \(A\) ist, und dessen Sinn man also bestimme, dass \(ML=+90^{\circ}\).

In dem dadurch entstandenen bei \(N\) rechtwinkligen Dreiecke \(BLN\) ist nun nach \Go{or-3-s7}{§. 7}
\[\cos BL=\cos BN.\cos NL.\]
Es ist aber nach \Go{or-3-s1}{§. 1}, wo auch \(B\) in \(a\) liegen mag,
\[CB+BL=CL=90^{\circ}\]
und ebenso
\[AB+BN=90^{\circ},\quad MN+NL=90^{\circ},\]
folglich
\[\cos BL=\sin CB,\quad \cos BN=\sin AB,\quad \cos NL=\sin MN,\]
und damit
\[\sin CB=\sin AB.\sin MN.\]

\Figs{\OneFig{MB2_080.3}{3}}
Ferner verhält sich (\Go{or-3-s5}{§. 5}) in dem zweirechtwinkligen Dreiecke \(AMN\)
\[\sin a_1b:\sin cb=\sin AN:\sin MN=1:\sin MN,\] \NFolio{MB2}{81}und in dem zweirechtwinkligen Dreiecke \(LMC\)
\[\sin ab:\sin a_1b=\sin ML:\sin CL=1:1.\]

Es folgt hieraus
\[\sin MN.\sin ab=\sin cb,\]
und die vorige Gleichung geht damit über in
\[\sin CB.\sin ab=\sin AB.\sin cb\]
oder, was dasselbe ist, in
\[\EqKey{or-eq-304-II}\sin BC.\sin ab=\sin AB.\sin bc,\tag{II}\]
eine stets gültige Formel, wie auch die Sinne der Hauptkreise \(a\), \(b\), \(c\) bestimmt worden sein mögen, und welches auch der gemeinschaftliche Sinn der Drehung ist, nach welchem der Winkel \(ab\) (gleich \(\pm 90^{\circ}\)) in \(C\) und der Winkel \(bc\) in \(A\) gerechnet werden. --- Die Unabhängigkeit der Formel von diesen Sinnen erkennt man übrigens schon aus ihr selbst, indem, wenn z. B. der Sinn von \(a\) in den entgegengesetzten verwandelt wird, \(\sin BC\) und \(\sin ab\) allein ihre Zeichen ändern.

Dieselben Bemerkungen gelten auch für die nächstfolgenden Formeln.

\SecKey{3-s9}§. 9. Ziehen wir noch (vergl. \Go{or-fig-MB2_080.3}{Fig. 3}) die zwei bei \(C\) und \(N\) rechtwinkligen Dreiecke \(BCM\) und \(MNB\) in Betracht, so haben wir zufolge \Go{or-eq-299-I}{(I)}
\[\cos CM.\cos BC=\cos MB=\cos MN.\cos BN,\]
und daher nach \Go{or-3-s8}{§. 8}, und weil \(MN\) entweder gleich \(bc\) oder gleich \(360^{\circ}-bc\) ist,
\[\EqKey{or-eq-306-alpha}\sin AC.\cos BC=\cos bc.\sin AB.\tag{\(\alpha\)}\]

Dividirt man diese Gleichung durch \Go{or-eq-299-I}{(I)}, so kommt
\[\EqKey{or-eq-307-III}\operatorname{tang}AC=\operatorname{tang}AB.\cos bc,\tag{III}\]
und wenn man \Go{or-eq-304-II}{(II)} durch \Go{or-eq-306-alpha}{(\(\alpha\))} dividirt,
\[\EqKey{or-eq-307-IV}\operatorname{tang}BC.\sin ab=\sin AC.\operatorname{tang}bc.\tag{IV}\]
Ferner folgt aus \Go{or-eq-304-II}{(II)}, wenn man \(A\) und \(B\), also auch \(a\) und \(b\), gegenseitig vertauscht,
\[\sin AC.\sin ba=\sin BA.\sin ac\]
oder
\[\EqKey{or-eq-307-IIS}\sin AC.\sin ab=\sin AB.\sin ac,\tag{II*}\] \NFolio{MB2}{82}und eben so aus \Go{or-eq-307-IV}{(IV)}
\[\EqKey{or-eq-307-IVS}\operatorname{tang}AC.\sin ab=\sin BC.\operatorname{tang}ca.\tag{IV*}\]
Die Division von \Go{or-eq-307-IIS}{(II*)} durch \Go{or-eq-306-alpha}{(\(\alpha\))} gibt aber
\[\cos bc.\sin ab=\cos BC.\sin ac,\tag{V}\]
und die Multiplication von \Go{or-eq-307-IVS}{(IV*)} mit \Go{or-eq-307-IV}{(IV)}
\[\sin ab^{2}=\cos BC.\cos AC.\operatorname{tang}bc.\operatorname{tang}ca,\]
oder mit Anwendung von \Go{or-eq-299-I}{(I)}, und weil \(\sin ab^{2}=1\) ist,
\[\EqKey{or-eq-307-VI}\operatorname{cotg}bc.\operatorname{cotg}ca=\cos AB.\tag{VI}\]

\ShortRule
\Head{\HeadMark{3-h309}{Das sphärische Dreieck im Allgemeinen}Das sphärische Dreieck im Allgemeinen.}
\SecKey{3-s10}§. 10. Seien \(A\), \(B\), \(C\) (vergl. \Go{or-fig-MB2_082.4}{Fig. 4}) drei beliebige Puncte der Kugelfläche, und werden die durch \(B\) und \(C\), durch \(C\) und \(A\), durch \(A\) und \(B\) zu legenden Hauptkreise wiederum mit \(a\), \(b\), \(c\) bezeichnet. Man lege durch \(C\) einen vierten, den \(c\) rechtwinklig schneidenden Hauptkreis \(d\) und nenne \(D\) den einen, gleichviel welchen, seiner beiden Durchschnitte mit \(c\). Alsdann verhält sich, nach willkürlicher Bestimmung der Sinne von \(a\), \(b\), \(c\), \(d\) und des gemeinschaftlichen Sinnes der Drehung bei den Winkelschätzungen, in den bei \(D\) rechtwinkligen Dreiecken \(ACD\) und \(BCD\), nach \Go{or-eq-304-II}{(II)} in \Go{or-3-s8}{§. 8}:
\[\begin{aligned}\sin DC:\sin bc&=\sin CA:\sin cd,\\ \sin CB:\sin DC&=\sin cd:\sin ac,\end{aligned}\]
folglich
\[\sin CB:\sin bc=\sin CA:\sin ac\]
oder
\[\EqKey{or-eq-310-A}\sin BC:\sin bc=\sin CA:\sin ca.\tag{A}\]

\Figs{\OneFig{MB2_082.4}{4}}
\SecKey{3-s11}§. 11. Um die zwischen den drei Bögen \(BC\), \(CA\), \(AB\) und dem Winkel \(bc\) bestehende Relation zu entwickeln, suche man zunächst aus den zwei Bögen \(CA\), \(AB\) und dem von ihnen gebildeten Winkel \(bc\) den Bogen \(BC\) zu bestimmen. --- Mit Anwendung des \NFolio{MB2}{83}in \Go{or-3-s10}{§. 10} gebrauchten Hülfspunctes \(D\) sind die hierzu dienenden Gleichungen:
\[\operatorname{tang}DA=\operatorname{tang}CA.\cos bc\tag{a}\]
nach \Go{or-eq-307-III}{(III)}, ferner
\[DB=DA+AB\tag{b}\]
nach \Go{or-3-s1}{§. 1}, und
\[\text{(c)}\quad \cos CA=\cos CD.\cos DA,\qquad \text{(d)}\quad \cos BC=\cos CD.\cos DB\]
nach \Go{or-eq-299-I}{(I)}.

Es folgt aber aus (b)
\[\cos DB:\cos DA=\cos AB-\operatorname{tang}DA.\sin AB\]
und wenn man hierin statt des Verhältnisses \(\cos DB:\cos DA\) das ihm nach (c) und (d) gleiche \(\cos BC:\cos CA\), und statt \(\operatorname{tang}DA\) seinen Werth aus (a) setzt,
\[\EqKey{or-eq-313-B}\cos BC=\cos CA.\cos AB-\sin CA.\sin AB.\cos bc.\tag{B}\]

\SecKey{3-s12}§. 12. Durch ein ähnliches Verfahren kann auch die Gleichung zwischen den drei Winkeln \(bc\), \(ca\), \(ab\) und dem einen Bogen \(BC\) entwickelt werden. Wie bekannt, lässt sich aber diese Gleichung ohne alle Rechnung aus der vorigen \Go{or-eq-313-B}{(B)} selbst, mittelst des Polardreiecks ableiten. Wir wollen uns auch hier dieses Dreiecks bedienen, müssen aber vorher den dazu nöthigen Fundamentalsatz der Sphärik, welcher die Gleichheit des Winkels zweier Hauptkreise und des gegenseitigen Abstandes ihrer Pole ausspricht, in grösserer Allgemeinheit und mit grösserer Schärfe, als es gewöhnlich geschieht, darstellen, nämlich:

\emph{Sind \(B_1\) und \(C_1\)} (vergl. \Go{or-fig-MB2_076.1}{Fig. 1}) \emph{die rechten Pole zweier auch ihren Sinnen nach gegebenen Hauptkreise \(b\) und \(c\), ist \(A\) einer der zwei Durchschnittspuncte des \(b\) mit \(c\), also zugleich einer der beiden Pole des durch \(B_1\) und \(C_1\) zu legenden Hauptkreises, welcher \(a_1\) heisse, und wird der Sinn dieses \(a_1\) also bestimmt, dass \(A\) sein rechter Pol ist, so wird der in \(A\) nach rechts gezählte Winkel \(bc\) vom Bogen \(B_1C_1\) des \(a_1\) gemessen.}

\Sp{Beweis}. Man mache in \(b\) und \(c\) die Bögen
\[AM=AN=90^{\circ},\]
so sind \(M\) und \(N\) Puncte des \(a_1\), und es ist (\Go{or-3-s4}{§. 4})
\[bc=MN.\]
Weil ferner \(A\) und \(B_1\) die rechten Pole der sich in \(M\) rechtwinklig schneidenden Hauptkreise \(a_1\) und \(b\) sind, so ist (\Go{or-3-s4}{§. 4}, \(\beta\))
\[MB_1=AM,\quad =90^{\circ},\] \NFolio{MB2}{84}und ebenso, weil \(C_1\) der rechte Pol von \(c\) ist,
\[NC_1=AN,\quad =90^{\circ};\]
folglich
\[MB_1=NC_1,\quad \text{d. i. }MN+NB_1=NB_1+B_1C_1,\]
folglich
\[bc=MN=B_1C_1.\]

Es braucht übrigens kaum bemerkt zu werden, dass der eben bewiesene Satz auch dann noch gilt, wenn darin überall \Sp{links} statt \Sp{rechts} gesetzt wird.

\SecKey{3-s13}§. 13. Kommt jetzt zu den zwei Hauptkreisen \(b\) und \(c\) ein dritter \(a\) hinzu, von welchem nach Bestimmung seines Sinnes der rechte Pol \(A_1\) ist, so sind die Durchschnitte von \(a\) mit \(b\) und \(c\), die man, wie im Früheren, \(C\) und \(B\) nenne, Pole der durch \(A_1\) und \(B_1\) und durch \(C_1\) und \(A_1\) zu legenden Hauptkreise, welche \(c_1\) und \(b_1\) heissen; und wenn die Sinne dieser neuen Hauptkreise also bestimmt werden, dass \(C\) und \(B\) ihre rechten Pole sind, so hat man, alle Winkel nach rechts gezählt, eben so wie
\[bc=B_1C_1,\]
überhaupt
\[\EqKey{or-eq-318-alpha}bc=B_1C_1,\quad ca=C_1A_1,\quad ab=A_1B_1.\tag{\(\alpha\)}\]

Nach den gemachten Voraussetzungen sind aber die zwei Systeme
\[A, B, C, a, b, c\text{ und }A_1, B_1, C_1, a_1, b_1, c_1\]
nicht allein von einerlei Beschaffenheit, insofern nämlich, als \(a\), \(b\), \(c\) die durch \(B\) und \(C\), u. s. w. gelegten, und \(a_1\), \(b_1\), \(c_1\) die durch \(B_1\) und \(C_1\), u. s. w. gelegten Hauptkreise sind, sondern es hängt, wie von dem ersten Systeme das zweite, auch von dem zweiten das erste ab. Denn auf gleiche Art, wie \(A_1\), \(B_1\), \(C_1\) die rechten Pole von \(a\), \(b\), \(c\) sind, sind \(A\), \(B\), \(C\) die rechten Pole von \(a_1\), \(b_1\), \(c_1\). Mithin muss es auch gestattet sein, in den Gleichungen \Go{or-eq-318-alpha}{(\(\alpha\))} die Elemente des einen mit den entsprechenden Elementen des anderen Systems zu vertauschen, und es müssen daher die um \(A_1\), \(B_1\), \(C_1\) nach rechts gezählten Winkel
\[\EqKey{or-eq-319-beta}b_1c_1=BC,\quad c_1a_1=CA,\quad a_1b_1=AB\tag{\(\beta\)}\]
sein.

Nun ist wegen der gleichen Beschaffenheit der beiden Systeme und mit Anwendung von \Go{or-eq-313-B}{(B)} auf das zweite derselben
\[\cos B_1C_1=\cos C_1A_1.\cos A_1B_1-\sin C_1A_1.\sin A_1B_1.\cos b_1c_1;\] \NFolio{MB2}{85}mithin ist auch in Folge der Gleichungen \Go{or-eq-318-alpha}{(\(\alpha\))} und \Go{or-eq-319-beta}{(\(\beta\))}
\[\cos bc=\cos ca.\cos ab-\sin ca.\sin ab.\cos BC,\tag{C}\]
welches die in \Go{or-3-s12}{§. 12} verlangte Gleichung ist. --- Zu erinnern ist hierbei nur noch, dass nach willkürlicher Annahme der Sinne von \(a\), \(b\), \(c\) die drei Winkel \(bc\), \(ca\), \(ab\), statt, wie im Vorigen, nach der Rechten, auch nach der Linken gezählt werden können, --- wie auch schon daraus erhellt, dass bei Verwandlung des gemeinschaftlichen Sinnes der Drehung in den entgegengesetzten das hierbei allein in Betracht kommende Product \(\sin ca.\sin ab\) sein Zeichen nicht ändert.

\SecKey{3-s14}§. 14. Was noch die Gleichung zwischen zwei Bögen \(CA\) und \(AB\), dem von ihren Kreisen gebildeten Winkel \(bc\) und dem einen der beiden anderen Winkel \(ca\) anlangt, so kann man dieselbe auf ähnliche Art, wie in \Go{or-3-s11}{§. 11}, dadurch erhalten, dass man aus den drei ersten der genannten Stücke das vierte zu bestimmen sucht, in dieser Absicht durch \(C\) einen Hülfskreis \(d\) rechtwinklig auf \(c\) legt, u. s. w. Man gelangt indessen ungleich kürzer zum Ziele, wenn man nach \emph{Lagrange}'s Vorgange (Journal de l'école polytechnique, Cahier VI) in der Gleichung
\[\cos CA=\cos AB.\cos BC-\sin AB.\sin BC.\cos ca,\]
welche aus \Go{or-eq-313-B}{(B)} durch gegenseitiges Vertauschen von \(A\) und \(B\) und von \(a\) und \(b\) folgt, für \(\cos BC\) seinen Werth aus \Go{or-eq-313-B}{(A\Sic{19})} nimmt und in der resultirenden Gleichung
\[\cos CA.\sin AB+\sin CA.\cos AB.\cos bc+\sin BC.\cos ca=0\]
für \(\sin BC\) seinen aus \Go{or-eq-310-A}{(A)} fliessenden Werth setzt. Denn es ergibt sich somit
\[\EqKey{or-eq-321-D}\operatorname{cotg}CA.\sin AB+\cos AB.\cos bc+\sin bc.\operatorname{cotg}ca=0.\tag{D}\]

Mag noch bemerkt werden, dass die Willkür des gemeinschaftlichen Sinnes der Drehung, nach welchem die Winkel \(bc\) und \(ca\) zu schätzen sind, ähnlicherweise, wie bei demselben Falle in \Go{or-3-s13}{§. 13}, schon aus der Form des Gliedes \(\sin bc.\operatorname{cotg}ca\) hervorgeht.

\ShortRule
\Head{\HeadMark{3-h324}{Die gewöhnlichen Formeln der sphärischen Trigonometrie}Die gewöhnlichen Formeln der sphärischen Trigonometrie.}
\SecKey{3-s15}§. 15. Im Bisherigen haben wir nicht sowohl ein sphärisches Dreieck, als vielmehr ein System von drei Puncten \(A\), \(B\), \(C\) einer Kugelfläche und die drei sie paarweise verbindenden Hauptkreise \NFolio{MB2}{86}\(a\), \(b\), \(c\) betrachtet und, nachdem vorher die Sinne der drei Hauptkreise, sowie der gemeinschaftliche Sinn der Drehung für Winkel, willkürlich festgesetzt worden waren, die zwischen den Bögen \(BC\), \(\ldots\) und den Winkeln \(bc\), \(\ldots\) statt habenden Relationen zu entwickeln gesucht.

Etwas anders verhält es sich bei einem eigentlichen sphärischen Dreieck, als bei welchem von Sinnen nie die Rede zu sein pflegt. Man definirt ein solches als ein System dreier Hauptkreisbögen, welche drei Puncte \(A\), \(B\), \(C\) einer Kugelfläche paarweise verbinden. Da aber ein Kreis durch zwei in ihm liegende Puncte \(B\) und \(C\) in zwei Theile getheilt wird, so ist vorher noch zu bestimmen, welcher der beiden einander zu \(360^{\circ}\) ergänzenden Bögen unter \(BC\) gemeint sein soll; und diese Bestimmung vertritt hier die Bestimmung des Sinnes des durch \(B\) und \(C\) zu legenden Hauptkreises \(a\). --- Aehnlicherweise verhält es sich mit den Bögen \(CA\) und \(AB\).

Was ferner die Winkel des Dreiecks \(ABC\) anlangt, so hat jeder derselben, z. B. der Winkel, den die zwei von \(A\) ausgehenden Bögen \(AB\) und \(AC\) mit einander machen, ebenfalls zwei einander zu \(360^{\circ}\) ergänzende Werthe. Um zwischen ihnen zu unterscheiden, durchgehe man in Gedanken auf der äusseren Seite der Kugelfläche den Perimeter des Dreiecks nach dem Sinne \(ABC\), nenne die Seite jedes der drei Bögen, welche auf diesem Wege zur Rechten (Linken) liegt, die innere (äussere) Seite des Bogens und verstehe unter dem inneren (äusseren) Winkel bei \(A\) denjenigen, innerhalb dessen die inneren (äusseren) Seiten seiner zwei Schenkel \(AB\) und \(AC\) fallen. Sowie nun im Vorigen die drei Winkel \(bc\), \(ca\), \(ab\) nach einerlei Sinne der Drehung gerechnet wurden, so haben wir auch jetzt für die drei Winkel des Dreiecks gleichnamige Winkel, d. i. entweder die drei inneren, oder die drei äusseren zu nehmen\Fn{Zur Erleichterung der Auffassung kann man, wie in \Go{or-fig-MB2_086.5}{Fig. 5} geschehen ist, die innere Seite des Perimeters durch eine dicht neben ihm auf seiner rechten Seite laufende punctirte Linie andeuten. Es ist hier jeder der beiden Bögen \(CA\) und \(AB>180^{\circ}\), und der dritte \(BC<180^{\circ}\) angenommen worden, und man ersieht aus der Figur augenblicklich, dass alsdann von den inneren Winkeln bei \(A\), \(B\) und \(C\) die zwei letzten erhaben sind und der erste hohl ist. --- Das umgekehrte Verhältniss würde stattfinden, wenn man in der Figur die Buchstaben \(B\) und \(C\) gegenseitig vertauschen wollte, indem dann die punctirte Linie auf die der anfänglichen entgegengesetzte Seite des Perimeters fallen würde.}.

\Figs{\OneFig{MB2_086.5}{5}}
\NFolio{MB2}{87}Um jetzt diesen Bestimmungen gemäss die obigen vier Gleichungen \Go{or-eq-310-A}{(A)}, \(\ldots\), \Go{or-eq-321-D}{(D)} in die allbekannten für ein sphärisches Dreieck umzuwandeln, wollen wir, wie es gewöhnlich ist, die inneren Winkel des Dreiecks bei \(A\), \(B\), \(C\) mit \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\) und die ihnen gegenüberliegenden Bögen mit \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) bezeichnen. Wir wollen ferner den Sinn des Hauptkreises \(a\) also bestimmen, dass ein in \(a\) nach diesem Sinne von \(B\) bis \(C\) fortgehender Punct den Bogen \(\mathrm{a}\) selbst, nicht dessen Ergänzung zu \(360^{\circ}\), beschreibt. Hiernach ist
\[BC=\mathrm{a},\]
und ebenso
\[CA=\mathrm{b}\text{ und }AB=\mathrm{c},\]
wenn wir auf entsprechende Weise auch die Sinne von \(b\) und \(c\) festsetzen.

Ferner ist der Winkel
\[bc=CA^{\wedge}AB,\quad =AD^{\wedge}AB,\]
wenn \(AD\) ein nach demselben Sinne, wie \(CA\), gerechneter Bogen des Hauptkreises \(b\) ist. Die Schenkel des Winkels \(\mathrm{A}\) aber sind \(AB\) und \(AC\). Von diesen hat nach der obigen Bestimmung der Bogen \(AB\) seine innere Seite zur Rechten, und \(AC\) seine innere Seite zur Linken, weil \(CA\), wie \(AB\), seine innere Seite zur Rechten hat. Der innere Winkel \(\mathrm{A}\) ist mithin derjenige, um welchen der Bogen \(AB\) um \(A\) rechts bis zur Coïncidenz mit \(AC\), --- oder, was dasselbe ist, \(AC\) um \(A\) links bis zur Coïncidenz mit \(AB\), --- gedreht werden muss. Nehmen wir die Drehung nach der Rechten zur Normaldrehung, nach welcher dann auch der Winkel \(bc\) mit derselben Spitze \(A\) zu rechnen ist, so wird
\[\mathrm{A}=AB^{\wedge}AC,\]
folglich
\[bc+\mathrm{A}=AD^{\wedge}AB+AB^{\wedge}AC=AD^{\wedge}AC=180^{\circ},\]
weil \(AD\) und \(AC\) von entgegengesetzten Sinnen sind; folglich
\[bc=180^{\circ}-\mathrm{A};\]
und auf gleiche Weise
\[ca=180^{\circ}-\mathrm{B}\text{ und }ab=180^{\circ}-\mathrm{C}.\]

Durch Substitution von \(\mathrm{a}\), \(\ldots\) \(180^{\circ}-\mathrm{A}\), \(\ldots\) für \(BC\), \(\ldots\), \(bc\), \(\ldots\) in \Go{or-eq-310-A}{(A)}, \(\ldots\), \Go{or-eq-321-D}{(D)} gehen aber diese Gleichungen über in:
\[\sin\mathrm{a}:\sin\mathrm{A}=\sin\mathrm{b}:\sin\mathrm{B},\tag*{[A]}\]
\[\cos\mathrm{a}=\cos\mathrm{b}.\cos\mathrm{c}+\sin\mathrm{b}.\sin\mathrm{c}.\cos\mathrm{A},\tag*{[B]}\]
\[\cos\mathrm{A}=-\cos\mathrm{B}.\cos\mathrm{C}+\sin\mathrm{B}.\sin\mathrm{C}.\cos\mathrm{a},\tag*{[C]}\]
\[\sin\mathrm{c}.\operatorname{cotg}\mathrm{b}-\sin\mathrm{A}.\operatorname{cotg}\mathrm{B}=\cos\mathrm{c}.\cos\mathrm{A}.\tag*{[D]}\]

\NFolio{MB2}{88}Ganz auf dieselbe Weise können endlich die sechs Formeln für ein rechtwinkliges Dreieck aus \Go{or-eq-299-I}{(I)}, \Go{or-eq-304-II}{(II)}, \(\ldots\), \Go{or-eq-307-VI}{(VI)} in \Go{or-3-s7}{§§. 7}, \Go{or-3-s8}{8} und \Go{or-3-s9}{9} hergeleitet werden. Setzt man nämlich den Winkel \(ab\) der sich in \(C\) rechtwinklig schneidenden Hauptkreise \(a\) und \(b\), gleich \(90^{\circ}\) (nicht gleich \(270^{\circ}\)), so wird auch
\[\mathrm{C}=180^{\circ}-ab=90^{\circ};\]
die für \(bc\), \(ca\), \(AB\), \(BC\), \(CA\) zu machenden Substitutionen bleiben dieselben, und man erhält somit:
\[\begin{gathered}\cos\mathrm{a}.\cos\mathrm{b}=\cos\mathrm{c},\quad \sin\mathrm{a}=\sin\mathrm{c}.\sin\mathrm{A},\\ \operatorname{tang}\mathrm{b}=\operatorname{tang}\mathrm{c}.\cos\mathrm{A},\quad \text{u. s. w.}\end{gathered}\]

\selectlanguage{german}\frenchspacing
\UnitStart{4}{No. 4}{4. Ueber die Grundformen der Linien der dritten Ordnung (1852)}
\Source{\emph{Leipziger Abhandlungen math.-phys. Classe}~1 (1852). \emph{Gesammelte Werke}~II (1886), pp.~89--176}
\PaperTitle{\NFolio{MB2}{89}Ueber die Grundformen der Linien der dritten Ordnung.}
\Center{[Abhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1852, Bd. I, p. 1--82.]}
\SecKey{4-s1}\NFolio{MB2}{91}§. 1. Seitdem \emph{Descartes} die Algebra auf die Theorie der krummen Linien angewendet hat, und in Folge dessen die algebraischen Linien nach dem Grade der einer jeden zukommenden Gleichung in Ordnungen eingetheilt worden sind, ist es allgemein bekannt, dass, während zur ersten Ordnung bloss die gerade Linie gehört, alle Linien der zweiten Ordnung aus einem und demselben Kegel mit kreisförmiger Basis geschnitten werden können und somit keine anderen, als die schon von den alten griechischen Geometern betrachteten Kegelschnitte, die Ellipse, die Hyperbel und die Parabel, sind.

Nach den Erörterungen, die ich in meinem »barycentrischen Calcul« über die Verwandtschaften geometrischer Figuren gegeben habe, sind je zwei ebene Figuren, welche sich aus demselben Kegel schneiden lassen, oder --- mit anderen Worten --- je zwei ebene Figuren, von denen die eine das perspectivische Bild der anderen ist, einander \Sp{collinear verwandt}. Und umgekehrt können je zwei einander collineare ebene Figuren in eine solche Lage gegen einander gebracht werden, dass alle Geraden, welche je zwei einander entsprechende Puncte der einen und der anderen Figur verbinden, sich in einem Puncte \(\mathrm{O}\), der Spitze des Kegels oder dem Orte des Auges, schneiden. Dabei liegen die den unendlich entfernten Puncten der einen Ebene entsprechenden Puncte der anderen in einer im Allgemeinen endlich entfernten geraden Linie. --- Rückt der Punct \(\mathrm{O}\) in die Unendlichkeit hinaus, und verwandelt sich damit der Kegel in einen Cylinder, so entsprechen den unendlich entfernten Puncten der einen Ebene die unendlich entfernten der anderen, und die zwei Figuren stehen in der engeren Verwandtschaft der \Sp{Affinität}.

Alle Linien der zweiten Ordnung sind hiernach einander collinear verwandt. Und da aus einem und demselben Cylinder, dessen Basis \NFolio{MB2}{92}eine Ellipse (Hyperbel) ist, jede andere Ellipse (Hyperbel), oder, wo nicht sie selbst, doch eine ihr ähnliche geschnitten werden kann, so sind von den zwei Hauptarten, in welche die Linien der zweiten Ordnung zerfallen, alle zu einer und derselben Hauptart gehörigen Linien einander affin. Ausserdem gibt es noch eine Uebergangsart, die Parabel, und alle zu dieser gehörigen Linien sind, wie man weiss, einander \Sp{ähnlich}.

\SecKey{4-s2}§. 2. Nach dem, was jetzt über die Linien der zweiten Ordnung bemerkt worden, könnte man sich versucht fühlen, auch bei den Linien der dritten oder einer höheren Ordnung die verwandtschaftlichen Beziehungen, in denen sie zu einander stehen, zur Eintheilung jeder Ordnung in Arten zu benutzen. Einen Versuch dieser Art in Bezug auf die Linien der dritten Ordnung, wenigstens den Anfang zu einem solchen, beabsichtigt die vorliegende Abhandlung. Es weichen nämlich die Linien der dritten und höherer Ordnungen von denen der zweiten darin ab, dass nicht eben so, wie die letzteren, auch alle Linien einer und derselben höheren Ordnung einander collinear sind. Ehe man es daher unternimmt, sie in \Sp{Arten} zu sondern, wird man sie zuvor nach einem höheren Collectivbegriff --- nach \Sp{Gattungen} --- einzutheilen haben, so dass alle einander collinearen Linien derselben Ordnung zu einerlei Gattung dieser Ordnung, und hierauf alle einander affinen Linien derselben Gattung zu einerlei Art dieser Gattung gerechnet werden.

Der Hauptzweck der nachfolgenden Untersuchungen ist nun die Eintheilung der Linien dritter Ordnung in Gattungen. Die alsdann vorzunehmende Eintheilung jeder Gattung in ihre Arten ist ein zwar gehörige Umsicht erforderndes, aber durchaus mit keiner Schwierigkeit verbundenes Geschäft, und bleibt hier ausgeschlossen.

\SecKey{4-s3}§. 3. Sei \(l\) irgend eine Linie der dritten oder einer höheren Ordnung, \(\mathrm{O}\) ein ausserhalb ihrer Ebene beliebigwo liegender Punct, und werde die Kegelfläche construirt, von welcher \(\mathrm{O}\) die Spitze und \(l\) die leitende Linie ist. Alle Schnitte dieser Fläche mit Ebenen werden, als einander collineare Linien, mit \(l\) zu einerlei Gattung gehören. Und umgekehrt: ist \(l'\) eine mit \(l\) zu derselben Gattung gehörige Linie, so wird, wenn auch nicht \(l'\) selbst, doch eine mit \(l'\) zu einerlei Art gehörige, d. i. eine mit \(l'\) affine Linie \(l''\), aus der Kegelfläche geschnitten werden können. Denn weil, wenn \(l''\) mit \(l'\) affin sein soll, die unendlich entfernten Puncte in der Ebene von \(l''\) den unendlich entfernten Puncten in der Ebene von \(l'\) entsprechen müssen, so hat man, wenn \(g\) die Gerade in der Ebene von \(l\) ist, deren Puncten \NFolio{MB2}{93}die unendlich entfernten Puncte in der Ebene \(l'\) entsprechen, die Ebene, welche den Kegel in \(l''\) schneiden soll, so zu legen, dass in ihr die von \(\mathrm{O}\) aus projicirte Gerade \(g\) in die Unendlichkeit fällt; d. h. die Ebene von \(l''\) muss mit der durch \(\mathrm{O}\) und \(g\) zu legenden Ebene parallel gelegt werden.

Alle zu einerlei Gattung gehörigen Arten können hiernach immer als Schnitte eines und desselben Kegels vorstellig gemacht werden, und es hat daher jede der zu einerlei Ordnung gehörigen Gattungen von Linien eine gewisse Kegelfläche als Repräsentantin. Da aber schon bei den Linien der dritten Ordnung es einige Schwierigkeit hat, eine solche Kegelfläche sich klar vorzustellen, so wollen wir an die Stelle derselben die immer leicht zur Anschauung zu bringende Curve setzen, in welcher eine um die Spitze \(\mathrm{O}\) des Kegels als Mittelpunct mit einem beliebigen Halbmesser beschriebene Kugelfläche von der Kegelfläche geschnitten wird; oder, was dasselbe ausdrückt: wir wollen als Repräsentantin jeder Gattung die sphärische Curve \(\lambda\) betrachten, welche die Centralprojection irgend einer zu der Gattung gehörigen Linie \(l\) ist, indem man durch centrale Projection von \(\lambda\) auf eine mit der Ebene von \(l\) nicht parallele Ebene, wenn auch nicht jede andere mit \(l\) zu derselben Gattung gehörige Linie \(l'\) selbst, doch eine mit \(l'\) zu einerlei Art gehörige \(l''\) erhalten kann.

\SecKey{4-s4}§. 4. Eine Kegelfläche wird, wenn sie von einer, und damit auch von jeder anderen Ebene in einer Linie der \(n\)ten Ordnung geschnitten wird, eine Kegelfläche der \(n\)ten Ordnung genannt. Den Schnitt einer Kegelfläche der \(n\)ten Ordnung mit einer um die Spitze derselben als Mittelpunct beschriebenen Kugelfläche wollen wir eine sphärische Linie der \(n\)ten Ordnung nennen, welche daher auch als die Centralprojection einer ebenen Linie der \(n\)ten Ordnung auf die Kugelfläche definirt werden kann. Weil die verschiedenen Arten derselben Gattung von ebenen Linien durch eine und dieselbe sphärische Linie vorstellig gemacht werden, so wird bei sphärischen Linien irgend einer Ordnung zwar derselbe Unterschied zwischen Gattungen, wie bei den ebenen Linien von gleicher Ordnung, bestehen; die sphärischen Linien einer Gattung werden aber nicht, gleich den ebenen, in Arten zerfallen.

Es dürfte nicht überflüssig sein, die Natur der sphärischen Linien uns vorläufig an denen der beiden ersten Ordnungen in etwas zu erläutern.

Jeder Punct \(\mathrm{P}\) des Raumes hat zu seiner sphärischen Projection zwei Puncte \(P\) und \(P'\), diejenigen nämlich, in welchen eine durch \(\mathrm{P}\) und den Mittelpunct \(\mathrm{O}\) der Kugel gelegte Gerade die Fläche derselben \NFolio{MB2}{94}schneidet. Ist nun die zu projicirende Linie von der ersten Ordnung, also eine Gerade, und bezeichnen \(\mathrm{A}\) und \(\mathrm{B}\) die zwei nach entgegengesetzten Richtungen liegenden unendlich entfernten Puncte derselben, so wird, während \(\mathrm{P}\) in dieser Linie von \(\mathrm{A}\) bis \(\mathrm{B}\) fortgeht, \(P\) die eine und \(P'\) die andere Hälfte des Hauptkreises beschreiben, in welchem die Kugelfläche von der Kegelfläche, welche \(\mathrm{O}\) zur Spitze und \(\mathrm{AB}\) zur leitenden Linie hat, d. i. von der Ebene \(\mathrm{OAB}\), geschnitten wird. Eine sphärische Linie der ersten Ordnung ist demnach immer ein Hauptkreis. --- Man bemerke noch, dass die Puncte, in denen jene zwei Halbkreise zusammenstossen, oder die Endpuncte des mit der Geraden parallelen Durchmessers des Kreises, die Projection sowohl von \(\mathrm{A}\), als von \(\mathrm{B}\), also überhaupt des unendlich entfernten Punctes der Geraden sind.

Um uns ferner einen Begriff von der Gestalt einer sphärischen Linie der zweiten Ordnung zu bilden, dürfen wir uns nur des Satzes erinnern, dass zu einer Kegelfläche, welche irgend eine ebene Linie der zweiten Ordnung zur leitenden Linie hat, eine Ebene sich immer so legen lässt, dass sie die Fläche in einem Kreise schneidet, und dass daher auch dieser Kreis als leitende Linie betrachtet werden kann. Von einer Kegelfläche mit kreisförmiger Basis wird aber eine um ihre Spitze als Mittelpunct beschriebene Kugelfläche offenbar in zwei gesonderten Curven geschnitten, deren jede in sich zurückläuft, und von denen die eine die Gegencurve der anderen ist, d. h. die Gegenpuncte der anderen enthält.

Während es also drei verschieden geformte Arten von ebenen Linien zweiter Ordnung gibt, haben die sphärischen Linien derselben Ordnung nur die eben beschriebene eine Form, --- übereinstimmend mit dem schon Bemerkten, dass bei sphärischen Linien der Unterschied zwischen Arten wegfällt.

\SecKey{4-s5}§. 5. Sei \(l\) eine ebene Curve und \(g\) eine in ihrer Ebene gezogene Gerade; \(\lambda\) und \(\gamma\) die sphärischen Projectionen von \(l\) und \(g\), also \(\gamma\) ein Hauptkreis. Wird nun \(l\) von \(g\) in \(m\) Puncten geschnitten, so wird, weil jeder Punct der Ebene auf der Kugel sich doppelt abbildet (vergl. \Go{or-4-s4}{§. 4}), \(\lambda\) von \(\gamma\) in \(2m\) Puncten geschnitten, welche paarweise einander gegenüber liegen. Gehen zwei Durchschnitte von \(l\) mit \(g\) in einen Berührungspunct zusammen, so wird \(\lambda\) von \(\gamma\) in den zwei Gegenpuncten, welche die Projectionen des Berührungspunctes sind, berührt. Und wenn mit zwei einander unendlich nahen Puncten der Curve \(l\) noch ihr nächstfolgender dritter Punct in einer Geraden \(g\) liegt, so dass die Curve an dieser Stelle eine Wendung macht, und die diesen drei Puncten nächst vorhergehenden und \NFolio{MB2}{95}folgenden Theile von \(l\) auf entgegengesetzten Seiten von \(l\Sic{20}\) liegen, so werden auch die dieser Stelle entsprechenden zwei Gegenpuncte auf der Kugel Wendepuncte in \(\lambda\) sein und \(\gamma\) zur gemeinschaftlichen Tangente haben. Auf gleiche Art wird jeder in \(l\) vorkommende Knoten oder Doppelpunct, jede Spitze u. s. w. als ein Punct von der nämlichen Beschaffenheit doppelt in \(\lambda\) vorhanden sein,

Hieraus, und weil eine ebene Linie der \(n\)ten Ordnung von einer in ihrer Ebene gezogenen Geraden in \(n\), oder \(n-2\), oder \(n-4\), u. s. w. Puncten geschnitten wird, folgern wir:

\emph{Eine sphärische Linie der \(n\)ten Ordnung wird von einem Hauptkreise in \(2n\), oder \(2n-4\), oder \(2n-8\), u. s. w. Puncten geschnitten, welche paarweise einander gegenüber liegen; und so viel, als eine ebene Linie der \(n\)ten Ordnung Wendepuncte oder andere merkwürdige Puncte haben kann, eben so viel Paare merkwürdiger Puncte}\Fn{Unter einem Paare von Puncten auf der Kugel soll hier und im Folgenden immer nur ein Paar einander gegenüber liegender Puncte verstanden werden.} \emph{von gleicher Beschaffenheit können einer sphärischen Linie der \(n\)ten Ordnung zukommen.}

\SecKey{4-s6}§. 6. Wie wir in \Go{or-4-s4}{§. 4} sahen, ist auf der Kugel eine Linie der ersten Ordnung immer ein Hauptkreis, und eine Linie der zweiten Ordnung ein System zweier geschlossener Curven. Auf gleiche Art besteht nun auch jede sphärische Linie höherer Ordnung oder die sphärische Projection einer ebenen Linie höherer Ordnung aus einer, oder zwei, oder auch mehreren Curven, deren jede in sich zurückläuft. Um dieses zu zeigen, gehe ich von dem bekannten Satze aus, dass eine ebene algebraische Linie \(l\) an keiner endlichen Stelle ihres Laufes plötzlich abbricht. Sollte daher ihre sphärische Projection \(\lambda\) irgendwo unterbrochen sein, so könnte dieses nur an einer Stelle \(A\) sein, welche, um mich so ausdrücken zu dürfen, dem letzten Puncte \(\mathrm{A}\) eines unendlichen Astes von \(l\) entspricht. Dass aber auch hier keine Unterbrechung stattfinden kann, erkennt man sogleich, wenn man \(l\) oder \(\lambda\), welches gleichviel ist, vom Mittelpuncte der Kugel aus auf eine andere Ebene projicirt, die mit der Richtung, nach welcher der unendliche Ast von \(l\) fortgeht, nicht parallel ist. Heisse \(l_1\) diese Projection von \(l\) oder \(\lambda\). Wäre nun \(\lambda\) in \(A\) unterbrochen, so müsste es auch \(l_1\) in \(\mathrm{A}_1\), als der Projection von \(\mathrm{A}\) oder \(A\) auf die andere Ebene, sein, welches aber, weil \(\mathrm{A}_1\) ein endlich gelegener Punct im Laufe von \(l_1\) ist, dem aufgestellten Princip widerspricht.

Eine sphärische Curve aber, welche nirgends abbricht, kehrt nothwendig in sich zurück, --- sie müsste denn, was gleichfalls noch \NFolio{MB2}{96}denkbar wäre, sich einer anderen geschlossenen sphärischen Curve oder auch einem Puncte mit unendlich vielen Windungen asymptotisch nähern. Allein dieser Fall kann hier nicht stattfinden, weil alsdann ein Hauptkreis offenbar so gelegt werden könnte, dass er die Curve in unendlich vielen Puncten schnitte, was gegen die Natur einer sphärischen Curve von bestimmter Ordnung streitet.

\SecKey{4-s7}§. 7. Schon aus dem Bisherigen mag man einigermassen ersehen, welchen Nutzen es hat, die ebenen algebraischen Linien auf die Kugel zu projiciren. Man entkleidet sie dadurch von ihren unwesentlicheren Eigenschaften; die wesentlicheren Eigenschaften, d. i. diejenigen, welche die projicirte Linie mit allen anderen zu derselben Gattung gehörigen gemein hat, bleiben ungeändert. Während eine ebene Linie durch die unendlichen Aeste, welche ihr meistentheils zukommen, entstellt und zerrissen erscheint, ist die sphärische Curve ganz und unzertheilt auf einer endlichen Fläche enthalten, und somit das Zusammengehörige ungleich leichter, als in der Ebene, zu überschauen. Auch können die Eigenschaften, welche einer ebenen Linie in Bezug auf ihre unendlichen Aeste zukommen, nicht zu den wesentlicheren gerechnet werden, da, jenachdem man die sphärische Curve bald auf diese, bald auf jene Ebene zurück projicirt, diejenigen Theile der Curve, welche zufällig von dem mit der Projectionsebene parallelen Hauptkreise getroffen werden, sich in der Ebene als unendliche Aeste abbilden.

Der Vortheil, den die Betrachtung der sphärischen Curven gewährt, zeigt sich aber besonders noch darin, dass man auf solche Weise, wenigstens bei den Linien der zweiten und der dritten Ordnung, die wesentlich verschiedenen Formen dieser Linien zu bestimmen im Stande ist, ohne etwas Anderes, als den Satz von der möglichen Anzahl der Durchschnitte einer sphärischen Linie mit einem Hauptkreise (\Go{or-4-s5}{§. 5}) berücksichtigen zu dürfen. Die folgende rein geometrische Discussion wird diese Behauptung rechtfertigen.

\ShortRule
\Head{\HeadMark{4-h354}{Von den Grundformen der algebraischen Linien überhaupt}Von den Grundformen der algebraischen Linien überhaupt.}
\SecKey{4-s8}§. 8. Nach \Go{or-4-s6}{§. 6} ist eine sphärische Linie von irgend welcher Ordnung entweder eine einzige in sich zurücklaufende Curve, oder ein System von mehreren dergleichen. Weil, wenn \(P\) ein Punct der sphärischen Linie ist, immer auch der Gegenpunct von \(P\) in der \NFolio{MB2}{97}Linie liegt, so werden die verschiedenen das System bildenden Curven in der Regel paarweise, als Curve und Gegencurve, zusammengehören. Indessen kann es auch geschehen, dass eine der Curven mit ihrer Gegencurve coïncidirt, wie dies z. B. bei einem Hauptkreise der Fall ist. Eine solche in sich zurücklaufende Curve, welche von jedem ihrer Puncte den Gegenpunct mit enthält, werde eine \emph{einfache Curve} genannt. Dagegen wollen wir eine geschlossene sphärische Curve, welche von ihrer Gegencurve verschieden ist, in Verbindung mit letzterer gedacht, eine \emph{Zwillingscurve} nennen. Beispiel einer solchen ist das System der beiden Polarkeise\Sic{21} der Erdkugel.

\SecKey{4-s9}§. 9. Aus dem jetzt aufgestellten Begriffe einer einfachen Curve ergeben sich unmittelbar nachstehende Eigenschaften derselben:

1) Sind \(A\), \(B\), \(C\), \(\ldots\) Puncte einer einfachen Curve, und werden, wie dies in der Folge immer geschehen soll, die Gegenpuncte von anderen durch die nämlichen, nur accentuirten, Buchstaben bezeichnet, so liegen auch \(A'\), \(B'\), \(C'\), \(\ldots\) in der Curve. Dabei sind die Theile der Curve von \(A\) bis \(B\), von \(B\) bis \(C\), u. s. w. resp. denen von \(A'\) bis \(B'\), von \(B'\) bis \(C'\), u. s. w. gleich und ähnlich, können aber mit letzteren nicht zur Deckung gebracht werden, eben so wenig, als ein sphärisches Dreieck mit seinem Gegendreiecke. Ist \(A\) irgend ein merkwürdiger Punct der Curve, so ist \(A'\) ein merkwürdiger Punct von derselben Beschaffenheit.

2) Eine einfache Curve wird durch jedes Paar in ihr liegender Gegenpuncte in zwei einander gleiche und ähnliche, aber nicht congruirende Hälften getheilt. Dabei stehen die Theile einer und derselben Hälfte in keiner aus dem Begriffe einer einfachen Curve folgenden gegenseitigen Abhängigkeit. Um daher eine solche zu bilden, lasse man einen Punct von irgend einem Puncte \(A\) der Kugelfläche auf dieser auf beliebigem Wege bis \(A'\) fortgehen, --- nur dass, wenn \(A\) und \(A'\) keine Ecken oder Spitzen der Curve werden sollen, die Richtungen der Bewegung beim Fortgange von \(A\) und beim Eintreffen in \(A'\) einander direct entgegengesetzt sind. --- Hiermit ist die eine Hälfte der einfachen Curve construirt, und man hat, um die ganze zu erhalten, zu dieser Hälfte nur noch die Gegencurve hinzuzufügen.

3) Sind auf einer Kugelfläche eine einfache Curve und ein Hauptkreis verzeichnet, so liegen irgend zwei Gegenpuncte der Curve, wenn sie nicht Puncte des Kreises selbst sind, auf entgegengesetzten Seiten desselben. Hieraus aber und aus der geschlossenen Gestalt beider Linien ist weiter zu folgern, dass eine einfache Curve und \NFolio{MB2}{98}ein Hauptkreis wenigstens ein Paar Gegenpuncte gemein haben müssen.

4) Stellen wir uns vor, dass ein von \(A\) aus in der Curve fortgehender Punct, ehe er darin bis \(A'\) gelangt, den Curvenpuncten \(B\), \(C\), \(D\), \(\ldots\), \(M\) der Reihe nach begegnet, und daher auf der zweiten Hälfte seines Weges von \(A'\) bis \(A\) die Puncte \(B'\), \(C'\), \(D'\), \(\ldots\), \(M'\) in derselben Ordnung trifft. Nehmen wir ferner an, dass die genannten Puncte, und ausser ihnen keine anderen, die Durchgangspuncte eines Hauptkreises \(\mu\) mit der Curve sind. Alsdann werden, wenn wir uns, um die Ideen zu fixiren, den Hauptkreis \(\mu\) horizontal denken, und wenn der Curvenbogen \(AB\) über \(\mu\), folglich \(BC\) unter \(\mu\), \(CD\) über \(\mu\), und so fort liegt, die Curvenbögen \(A'B'\), \(B'C'\), \(C'D'\), u. s. w. abwechselnd unter und über \(\mu\) fallen. Damit aber der Bogen \(A'B'\) unter \(\mu\) fallen kann, muss der nächstvorhergehende \(MA'\), eben so wie \(AB\) selbst, über \(\mu\) liegen. Dieses ist offenbar nicht anders möglich, als wenn die Anzahl der zwischen \(A\) und \(A'\) begriffenen Durchgangspuncte \(B\), \(\ldots\), \(M\) gerade, gleich \(2m\), Null mit einbegriffen, ist. Hiernach ist die Anzahl aller Durchgangspuncte \(A\); \(B\), \(C\), \(\ldots\), \(M\); \(A'\); \(B'\), \(C'\), \(\ldots\), \(M'\) gleich
\[1+2m+1+2m=2(1+2m).\]

\emph{Eine einfache Curve wird demnach von einem Hauptkreise in einem, oder in drei, oder fünf, u. s. w., überhaupt in einer ungeraden Zahl von Paaren von Gegenpuncten durchgangen.}

\SecKey{4-s10}§. 10. Berührt ein Hauptkreis \(\mu\) eine einfache Curve in einem Puncte \(A\), so berührt er sie auch im Gegenpuncte \(A'\) des ersteren. Sei \(A\) kein merkwürdiger Punct der Curve, und liegen daher ihr dem \(A\) nächstvorhergehender Theil \(ZA\) (vergl. \Go{or-fig-MB2_098.1}{Fig. 1}) und ihr nächstfolgender Theil \(AB\) auf einer Seite von \(\mu\). Alsdann werden auch die Curvenbögen \(Z'A'\) und \(A'B'\) auf einerlei Seite von \(\mu\) liegen, aber auf der entgegengesetzten von derjenigen, auf welcher \(ZA\) und \(AB\) sind. Weil die Bögen \(ZAB\) und \(Z'A'B'\) ihre erhabenen Seiten dem Hauptkreise \(\mu\) zukehren und auf verschiedenen Seiten desselben liegen, so wird einem auf der Kugelfläche in der Curve von \(A\) aus nach \(B\) zu und dann weiter durch \(Z'\), \(A'\), \(B'\) Fortgehenden und zuletzt durch \(Z\) nach \(A\) Zurückkehrenden, wenn ihm Anfangs bei \(A\) der Hauptkreis \(\mu\) und damit die erhabene Seite der Curve zur Linken war, auf seinem \NFolio{MB2}{99}sphärischen Wege bei \(A'\) der Hauptkreis und damit die erhabene Seite der Curve zur Rechten liegen. Er muss folglich auf dem Wege von \(A\) bis \(A'\) wenigstens durch einen, oder auch durch drei, oder fünf, u. s. w. Puncte gegangen sein, in denen die Seite der Curve, welche vorher erhaben war, hohl wird, und umgekehrt, d. i. durch eine ungerade Zahl von Wendepuncten; und da eben so viel solcher Puncte von \(A'\) bis \(A\) liegen müssen, so folgern wir:

\Figs{\OneFig{MB2_098.1}{1}}
\emph{Eine einfache Curve hat immer eine ungerade Anzahl von Paaren einander gegenüber liegender Wendepuncte.}

Sie kann aber --- so lange wenigstens, als keine Knoten und Spitzen zugelassen werden --- nicht bloss ein Paar haben. Denn gesetzt, es wären die Puncte \(W\) und \(W'\) einer solchen Curve, durch welche sie in die zwei Hälften \(w\) und \(w'\) getheilt werde, ihr einziges Paar von Wendepuncten. Da ein Curvenpunct \(W\) (oder \(W'\)) erst durch Vergleichung der Krümmungen des vorangehenden und des folgenden Theiles der Curve, nicht aus einem derselben allein, als Wendepunct erkannt wird, so würde sich alsdann von einem Puncte \(W\) der Kugelfläche bis zu seinem Gegenpuncte \(W'\) eine Curve \(w\) (oder \(w'\)) ohne alle merkwürdigen Puncte ziehen lassen, --- welches nicht möglich ist\Fn{Um sich von dieser Unmöglichkeit zu überzeugen, denke man sich auf der Kugelfläche von einem Puncte \(A\) derselben bis zu seinem Gegenpuncte \(A'\) eine von einem Halbkreise verschiedene Curve, welche keine Spitzen oder Ecken hat, gezogen. Der dem \(A\) zunächst liegende Theil dieser Curve wird dem \(A\) seine hohle Seite zukehren, d. h. von einem durch \(A\) und irgendeinen der nächstfolgenden Curvenpuncte, er heisse \(B\), gelegten Hauptkreise wird der Bogen \(AB\), welcher kleiner als ein Halbkreis ist, mit seinem bei \(B\) an die Curve stossenden Elemente auf der hohlen Seite der Curve liegen; und eben so wird der dem \(A'\) nächstliegende Theil der Curve gegen \(A'\) hohl, folglich gegen \(A\) erhaben sein. Indem man daher von \(A\) bis \(A'\) in der Curve fortgeht, wird man nothwendig auf einen Punct \(C\) treffen, wo die bis dahin gegen \(A\) hohle Curve gegen \(A\) erhaben zu werden anfängt. Es muss folglich \(C\) entweder ein Wendepunct sein, oder es muss, wenn \(C\) ein gewöhnlicher Curvenpunct ist, der in ihm die Curve berührende Hauptkreis, ehe er noch von \(C\) aus nach der Richtung des Fortganges der Curve bis zu einem Halbkreise angewachsen ist, den Punct \(A\) treffen (vergl. \Go{or-fig-MB2_099.2}{Fig. 2}). Im letzteren Falle ist der auf \(C\) nächstfolgende Theil der Curve innerhalb des vom Curvenbogen \(ABC\) und vom Kreisbogen \(CA\) begrenzten, den Punct \(A'\) ausschliessenden Raumes des\Sic{22} Kugelfläche enthalten, und es muss daher die Curve, um in ihrem weiteren Fortgange nach \(A'\) zu gelangen, entweder den von ihr schon zurückgelegten Theil \(ABC\) oder den Kreisbogen \(CA\) irgendwo durchschneiden. Letzteres ist aber ersichtlich nicht möglich, ohne noch vor dem Durchschnitte mit \(CA\) eine Wendung zu machen. Mithin ist es auch nicht möglich, von \(A\) bis \(A'\) eine von einem Halbkreise verschiedene Curve zu ziehen, welche keine Spitze oder Ecke, keinen Wendepunct, oder keinen Durchschnitt mit sich selbst, also überhaupt keinen merkwürdigen Punct hat.}. --- \emph{Deshalb und zu Folge des obigen Satzes muss eine einfache} \NFolio{MB2}{100}\emph{Curve, in welcher keine Knoten oder Spitzen vorkommen, wenigstens drei Paare von Wendepuncten haben.}

\Figs{\OneFig{MB2_099.2}{2}}
Dass aber einfache Curven ohne Knoten und Spitzen mit dieser geringen Anzahl (sechs) von Wendepuncten auch wirklich existiren, erhellt aus folgendem einfachen Beispiele. --- Man theile einen Hauptkreis in sechs gleiche Theile und beschreibe vom ersten Theilpuncte bis zum zweiten, vom zweiten bis zum dritten u. s. w. und zuletzt vom sechsten bis zum ersten abwechselnd auf die eine und die andere Seite des Hauptkreises fallende Bögen eines und desselben kleineren Kreises, deren jeder kleiner als ein Halbkreis sein mag. Diese sechs Bögen werden daher einander gleich sein und eine geschlossene Curve ohne Knoten und Spitzen bilden, welche die sechs Theilpuncte zu Wendepuncten hat. Zudem wird die Curve eine einfache sein, da der erste Bogen dem vierten, der zweite dem fünften und der dritte dem sechsten diametral gegenüber liegt.

Hat eine einfache Curve ein Knoten- oder ein Spitzenpaar, so reicht ein Paar Wendepuncte hin. Denn ein Knoten, so wie eine Spitze\Fn{Hier, so wie im Folgenden, ist unter \emph{Spitze} ohne weiteren Zusatz stets eine sogenannte Spitze der \emph{ersten Art} gemeint, d. h. eine solche, bei welcher die zwei die Spitze bildenden Curvenbögen ihre erhabenen Seiten einander zukehren. \NPar Eine Spitze der \emph{zweiten Art}, als bei welcher die erhabene Seite des einen Bogens der hohlen des anderen zugewendet ist, kann, wie hier noch bemerkt werden mag, erst bei Linien der vierten oder einer höheren Ordnung sich bilden. Denn eine an den ersteren jener zwei Bögen sehr nahe bei der Spitze selbst gelegte Tangente schneidet den anderen in zwei Puncten und hat daher, den Berührungspunct als die Vereinigung zweier gedacht, mit der Curve vier Puncte gemein.}, lässt sich als durch das Zusammengehen zweier Wendepuncte entstanden betrachten, mit dem Unterschiede, dass das zwischen den vereinigten Wendepuncten liegende Curvenstück beim Knoten von endlicher Grösse bleibt, bei der Spitze dagegen verschwindet (vergl. \Go{or-fig-MB2_100.3}{Fig. 3} und \Go{or-fig-MB2_100.3}{3}*, wo durch den Buchstaben \(W\) die vorherigen Wendepuncte angedeutet werden).

\Figs{\OneFig{MB2_100.3}{3}}
\Figs{\OneFig{MB2_100.3*}{3*}}
Eine Curve der letztgedachten Art wird unter anderen erhalten, wenn man einen Hauptkreis in den Puncten \(A\), \(B\), \(A'\), \(B'\) in vier \NFolio{MB2}{101}Quadranten theilt und über \(AB\) und \(BA'\) zwei auf der einen, über \(A'B'\) und \(B'A\) zwei auf der anderen Seite des Hauptkreises liegende Halbkreise beschreibt. Denn die aus diesen vier Halbkreisen zusammengesetzte Curve wird eine einfache sein und in \(B\) und \(B'\) Spitzen, in \(A\) und \(A'\) Wendepuncte haben.

\SecKey{4-s11}§. 11. Weniges bleibt noch über die Zwillingscurven hinzuzufügen übrig. --- Ist \(A\) ein Punct einer der zwei geschlossenen, eine Zwillingscurve bildenden Curven, so liegt \(A'\) in der anderen. Ein Bogen \(AB\) der einen Curve ist dem Bogen \(A'B'\) der anderen gleich und ähnlich, obwohl nicht auf ihn passend; und dasselbe gilt auch von den zwei Curven in ihrer Totalität.

Da ferner ein durch \(A\) gelegter Hauptkreis auch den Punct \(A'\) trifft, und da eine geschlossene sphärische Curve von einem Hauptkreise entweder gar nicht, oder in einer geraden Anzahl von Puncten durchgangen wird, so wird eine Zwillingscurve von einem Hauptkreise entweder gar nicht, oder in einer geraden Anzahl von Paaren von Puncten durchgangen. --- Ein Hauptkreis, welcher die eine Curve in \(A\) berührt, berührt die andere in \(A'\).

Was noch die Wendepuncte anlangt, so ist die Anzahl derselben bei einer geschlossenen Curve gerade, Null mit eingeschlossen. Denn wenn demjenigen, welcher, von einem nicht merkwürdigen Puncte der Curve ausgehend, sie ganz durchschreitet, die hohle Seite derselben anfangs etwa zur Rechten liegt, so wird ihm auch am Ende des Weges die hohle Seite zur Rechten sein, und er wird folglich entweder keine oder eine gerade Anzahl von Wendungen gemacht haben. \emph{Eine Zwillingscurve, als ein System zweier einander gleicher und ähnlicher Curven, hat folglich keine oder eine gerade Anzahl Paare von Wendepuncten.}

\SecKey{4-s12}§. 12. \Sp{Weitere Folgerungen}. 1) Eine sphärische Linie von gerader (ungerader) Ordnung wird von einem Hauptkreise in einer geraden (ungeraden) Zahl von Paaren von Puncten geschnitten (\Go{or-4-s5}{§. 5}). Da nun von einem Hauptkreise eine einfache Curve in einer ungeraden und eine Zwillingscurve in einer geraden Anzahl von Paaren von Puncten durchgangen wird, \emph{so können von den Curven, aus denen eine sphärische Linie von ungerader Ordnung zusammengesetzt ist, nicht alle Zwillingscurven sein, sondern wenigstens eine von ihnen, oder drei, oder fünf, u. s. w., überhaupt eine ungerade Anzahl derselben müssen einfache Curven sein.} Eben so erhellt, \emph{dass unter den Curven einer sphärischen Linie von gerader Ordnung einfache Curven nur in gerader Anzahl vorkommen können.} Die Anzahl der Zwillingscurven hingegen \NFolio{MB2}{102}kann in beiden Fällen sowohl gerade als ungerade sein. --- Uebrigens ist hier und so auch im Folgenden unter den geraden Zahlen stets Null mit einbegriffen.

2) Eine einfache Curve hat eine ungerade und eine Zwillingscurve eine gerade Anzahl von Paaren von Wendepuncten. Die Anzahl solcher Paare wird folglich bei einem aus einfachen und Zwillingscurven zusammengesetzten System ungerade oder gerade sein, je nachdem die Zahl der einfachen Curven ungerade oder gerade ist. Hieraus aber fliesst in Verbindung mit dem vorigen Satze, \emph{dass eine sphärische Linie von ungerader Ordnung eine ungerade, eine sphärische Linie von gerader Ordnung eine gerade Anzahl von Paaren von Wendepuncten hat.} --- Eine Linie von ungerader Ordnung hat daher wenigstens ein Paar, und, dafern sie keine Knoten oder Spitzen hat, wenigstens drei Paare von Wendepuncten.

\SecKey{4-s13}§. 13. Ich kann diese allgemeinen Betrachtungen über sphärische Linien nicht verlassen, ohne noch auf einige der Folgerungen aufmerksam gemacht zu haben, welche sich aus ihnen in Bezug auf ebene algebraische Linien, als die Projectionen sphärischer, ableiten lassen.

Bezeichne \(\gamma\) eine der Curven, aus denen eine sphärische algebraische Linie zusammengesetzt ist, und zwar zuerst eine der zwei eine Zwillingscurve bildenden. Indem man sich dieselbe von einem Puncte \(P\) durchlaufen denkt, sei \(\mathrm{P}\) die Centralprojection von \(P\) auf eine bestimmte Ebene, \(c\) die von \(\mathrm{P}\) in der Ebene beschriebene Curve, also die Projection von \(\gamma\) auf diese Ebene; endlich sei \(\nu\) der mit der Ebene parallele Hauptkreis der Kugel. Wenn nun, wie dies bei einer Zwillingscurve möglich ist, die Curve \(\gamma\) ganz auf der einen Seite des Hauptkreises \(\nu\) liegt und ihm auch in keinem Puncte begegnet, so ist \(c\) eine ebene auf einen endlichen Raum beschränkte und in sich zurücklaufende Curve. --- Trifft \(\gamma\) den Kreis \(\nu\) irgendwo, ohne ihn zu durchgehen, so entfernt sich, wenn \(P\) an dieser Stelle anlangt, \(\mathrm{P}\) in das Unendliche und kehrt von derselben Seite der Ebene her in das Endliche wieder zurück, und die Curve \(c\) erhält somit zwei nach einerlei Richtung sich in das Unendliche erstreckende Aeste. --- So oft dagegen \(\gamma\) den Kreis \(\nu\) nicht bloss trifft, sondern zugleich durchgeht, bilden sich in der Ebene zwei Aeste, die sich nach entgegengesetzten Richtungen im Unendlichen verlieren. Die Anzahl der Aestepaare letzterer Art wird aber gerade sein, da \(\gamma\), als eine geschlossene Curve, von \(\nu\) in einer geraden Anzahl von Puncten durchgangen wird. --- Es wird kaum nöthig sein, hinzuzufügen, dass \NFolio{MB2}{103}die andere Curve, welche mit \(\gamma\) in Vereinigung die Zwillingscurve bildet, dieselbe Projection \(c\), wie \(\gamma\) selbst, gibt.

Anders verhält es sich, wenn \(\gamma\) eine der einfachen Curven der sphärischen Linie ist. Heisse alsdann \(K\) der Punct in \(\gamma\), von welchem \(P\) bei seiner Beschreibung der Curve ausgeht. Durch ihn und seinen Gegenpunct \(K'\) wird \(\gamma\) in zwei Hälften getheilt, deren jede die nämliche Projection hat, eben so wie die Projectionen von \(K\) und \(K'\) einer und derselbe Punct sind, welchen man mit \(\mathrm{K}\) bezeichne. Da nun jede der beiden Hälften von \(\gamma\) den Kreis \(\nu\) in einer ungeraden Anzahl von Puncten durchgeht (\Go{or-4-s9}{§. 9}), so muss die Curve \(c\), als die Abbildung einer solchen Hälfte, eine ungerade Anzahl von Paaren von Aesten enthalten, die sich nach entgegengesetzten Richtungen ins Unendliche erstrecken.

\SecKey{4-s14}§. 14. Sowie eine sphärische algebraische Linie aus einer, zwei, oder mehreren Curven besteht, welche theils einfache, theils Zwillingscurven sind, so ist auch eine ebene algebraische Linie, da sie immer als die Projection einer sphärischen angesehen werden kann, entweder eine einzige Curve, oder ein System mehrerer. Nach den im \Go{or-4-s13}{§. 13} gegebenen Erörterungen hat es, wenigstens im Allgemeinen, keine Schwierigkeit, eine ebene Linie in die einzelnen Curven, aus denen sie zusammengesetzt ist, zu zerlegen und von jeder derselben zu bestimmen, ob die sphärische Curve, von welcher sie die Projection ist, zu den einfachen oder Zwillingscurven gehört. Wenn man nämlich in einer ebenen Linie von einem beliebigen Puncte \(\mathrm{K}\) derselben aus fortgeht und dabei jederzeit, wenn man zu dem letzten Puncte (\Go{or-4-s6}{§. 6}) eines unendlichen Astes gekommen ist, zu dem letzten Puncte des zugehörigen dem vorigen parallelen Astes überspringt und in diesem zweiten Aste nach dem endlichen Theile der Ebene zurückgeht, so wird man zuletzt zum Puncte \(\mathrm{K}\) zurückkommen, und der durchgangene Weg wird eine der einzelnen Curven sein, aus denen die Linie zusammengesetzt ist. Dieser Curve aber wird auf der Kugel eine einfache oder Zwillingscurve entsprechen, jenachdem die Zahl derjenigen Paare ihrer unendlichen Aeste, deren Aeste einander entgegengesetzte Richtungen haben, ungerade oder gerade ist; oder, wie man auch sagen kann: jenachdem unter den zu machenden Sprüngen die Anzahl derer, bei welchen die zwei Puncte, zwischen denen zu springen ist, nach entgegengesetzten Richtungen liegen, ungerade oder gerade ist.

Als Beispiel hierzu können uns schon die Linien der zweiten Ordnung dienen. --- Die Ellipse wird von einem in ihr sich bewegenden Puncte ohne allen Sprung zurückgelegt. --- Bei der Parabel \NFolio{MB2}{104}findet ein Sprung statt, der aber hier nicht zu zählen ist, weil die letzten Puncte der zwei Aeste dieser Curve nach einerlei Richtung liegen. --- Die Hyperbel besteht aus zwei gesonderten Hälften, deren jede zwei unendliche Aeste hat, welche paarweise, nämlich ein Ast der einen und ein Ast der anderen Hälfte, sich nach entgegengesetzten Richtungen erstrecken. Heissen \(\mathrm{A}\), \(\mathrm{B}\) die letzten Puncte der zwei Aeste der einen Hälfte und \(\mathrm{A}'\), \(\mathrm{B}'\) die ihnen resp. gegenüberliegenden letzten Puncte der anderen Hälfte. Man gehe nun in der ersteren Hälfte von einem beliebigen Puncte \(\mathrm{K}\) derselben aus bis \(\mathrm{B}\) fort, springe hierauf von \(\mathrm{B}\) nach \(\mathrm{B}'\) in die andere Hälfte, durchwandere diese ganz von \(\mathrm{B}'\) bis \(\mathrm{A}'\), springe dann von \(\mathrm{A}'\) nach \(\mathrm{A}\) in die erste Hälfte zurück und gehe in dieser von \(\mathrm{A}\) bis \(\mathrm{K}\). Somit hat man die Hyperbel ganz durchgangen und dabei zwei unendliche Sprünge in das Entgegengesetzte gemacht. --- Jede der drei Formen einer Linie der zweiten Ordnung muss sich daher auf der Kugel als eine Zwillingscurve abbilden (vergl. \Go{or-4-s4}{§. 4}).

\SecKey{4-s15}§. 15. Um die gegenseitigen Beziehungen zwischen ebenen und sphärischen Curven noch augenfälliger darstellen zu können, wollen wir den Begriff geschlossener ebener Curven auch auf solche mit ausdehnen, welche unendliche Aeste haben, dafern nur ihre sphärischen Projectionen geschlossene Curven sind. Nennen wir ferner eine geschlossene ebene Curve, jenachdem sie zu ihrer Projection auf der Kugel eine einfache oder eine Zwillingscurve hat, \Sp{eine Curve der ersten} oder \Sp{der zweiten Art}, so können wir nach dem Bisherigen folgende Sätze aufstellen:

1) Eine Curve der ersten (zweiten) Art wird von jeder in ihrer Ebene gezogenen Geraden in einer ungeraden (geraden) Anzahl von Puncten durchgangen, --- hat daher eine ungerade (gerade) Anzahl Paare nach entgegengesetzten Richtungen laufender unendlicher Aeste\Fn{Weil jedes Paar solcher Aeste auf einen Durchgang der Curve durch die in ihrer Ebene unendlich entfernt liegende Gerade, --- sphärisch auf einen Durchgang durch den Hauptkreis \(\nu\) (\Go{or-4-s13}{§. 13}), --- hinzeigt.}, --- und hat eine ungerade (gerade) Anzahl von Wendepuncten.

Da diese Sätze von exclusiver Natur sind, so gelten sie auch umgekehrt, und es kann daher aus dem Vorhandensein irgend einer der drei gedachten Eigenschaften auf das Dasein der jedesmal zwei übrigen geschlossen werden, so dass z. B. eine geschlossene Curve mit einer ungeraden (geraden) Anzahl von Paaren entgegengesetzter Aeste eine ungerade (gerade) Anzahl von Wendepuncten hat.

2) Unter den Curven, aus denen eine ebene algebraische Linie \NFolio{MB2}{105}zusammengesetzt ist, ist bei ungerader (gerader) Ordnungszahl der Linie eine ungerade (gerade) Anzahl von Curven der ersten Art begriffen; woraus, wie in \Go{or-4-s12}{§. 12}, 2, noch folgt, dass eine ebene Linie von ungerader (gerader) Ordnung eine ungerade (gerade) Anzahl von Wendepuncten, und überhaupt dieselben drei Eigenschaften hat, welche im vorhergehenden Satze von den Curven der ersten (zweiten) Art ausgesagt wurden.

Schliesslich ist noch zu erinnern, dass man bei Zählung der Puncte, in denen eine ebene Curve von einer in ihrer Ebene gezogenen Geraden durchgangen wird, und bei Zählung der Wendepuncte diejenigen unter ihnen nicht übersehe, welche in unendlicher Entfernung liegen, indem sonst die Sätze in 1) und 2) ihre allgemeine Gültigkeit verlören. --- Ist die gezogene Gerade mit einem Paare unendlicher Aeste der Curve parallel, so hat sie mit letzterer einen unendlich entfernten Punct gemein; zugleich durchgeht sie die Curve in diesem Puncte, wenn die beiden Aeste, jenachdem sie einerlei oder entgegengesetzte Richtungen haben, auf entgegengesetzten oder einerlei Seiten der Geraden sich befinden. --- Ein unendlich entfernter Wendepunct gibt sich dadurch zu erkennen, dass zwei nach entgegengesetzten Richtungen ins Unendliche sich erstreckende Aeste auf einer und derselben Seite ihrer gemeinsamen geradlinigen Asymptote, der Tangente im Wendepuncte, liegen. Es kann aber auch geschehen, dass nicht bloss der Wendepunct, sondern auch seine Tangente unendlich entfernt liegt. In diesem Falle sind die zwei entgegengesetzten Aeste von parabolischer Form, während sie vorher eine hyperbolische hatten, und liegen auf einerlei Seite jeder mit ihnen in der Ebene parallel gezogenen Geraden.

Von der Richtigkeit dieser Behauptungen wird man sich leicht überzeugen, wenn man die Curve auf die Kugel, und zwar zunächst auf die der Ebene der Curve zugewendete, durch den Hauptkreis \(\nu\) (\Go{or-4-s13}{§. 13}) begrenzte Halbkugel, projicirt und dabei erwägt, dass das sphärische Bild eines unendlich entfernten Punctes \(\mathrm{Q}\) der Ebene ein Punct \(Q\) des Kreises \(\nu\) ist, dass eine in der Ebene nach \(\mathrm{Q}\) gerichtete Gerade \(a\) einen durch \(Q\) gehenden Hauptkreis \(\alpha\) zum Bilde hat; dass, wenn \(a\) in der Ebene unendlich entfernt liegt, \(\alpha\) mit \(\nu\) zusammenfällt; dass daher ein hyperbolischer Ast, welcher die in endlicher Entfernung gelegene Gerade \(a\) zur Asymptote hat, sich als ein in \(Q\) endigender und daselbst von \(\alpha\) berührter Bogen abbildet, und dass ein parabolischer nach \(\mathrm{Q}\) gerichteter Ast sich auf der Kugel als ein in \(Q\) endigender und daselbst von \(\nu\) berührter Bogen darstellt. Ergänzt man zuletzt die solchergestalt auf der einen Kugelfläche\Sic{23} construirte Curve durch ihre Gegencurve auf der anderen \NFolio{MB2}{106}Hälfte, so ersieht man die Beschaffenheit der nun vollständigen Curve in ihren Begegnungen mit \(\nu\), und wird damit die obigen Behauptungen bestätigt finden.

\ShortRule
\Head{\HeadMark{4-h389}{Geometrische Entwickelung der Grundformen der sphärischen Linien der dritten Ordnung}Geometrische Entwickelung der Grundformen der sphärischen Linien der dritten Ordnung.}
\SecKey{4-s16}§. 16. Die voranstehenden allgemeinen Betrachtungen über algebraische Linien wollen wir jetzt auf die Linien der dritten Ordnung anwenden; wir wollen die Curven, aus denen eine Linie dieser Ordnung zusammengesetzt ist, ihrer Zahl und Beschaffenheit nach zu bestimmen und dadurch die verschiedenen Grundformen der Linie selbst, soweit dieses ohne Zuhülfenahme des Calculs geschehen kann, zu ermitteln suchen. --- Eine ähnliche Untersuchung für die Linien der zweiten Ordnung vorangehen zu lassen, halte ich für überflüssig, da aus den nachstehenden Betrachtungen über die Linien der dritten Ordnung sich zur Genüge ergeben wird, wie ähnlicherweise der Beweis zu führen ist, dass eine sphärische Linie der zweiten Ordnung eine einzige Zwillingscurve (\Go{or-4-s4}{§. 4}) ohne alle merkwürdigen Puncte ist.

Als Criterium für eine sphärische Linie der dritten Ordnung wird uns bei der nun folgenden Untersuchung der Satz dienen, \emph{dass eine solche Linie} --- wir wollen sie inskünftige kurz mit \(\lambda\) bezeichnen --- \emph{von einem Hauptkreise in drei Paaren von Puncten, oder in einem Paare geschnitten wird; dass daher ein sie in einem Punctepaare berührender Hauptkreis sie in einem zweiten schneidet, nicht aber in einem zweiten berühren kann, und dass in dem besonderen Falle, wenn der Hauptkreis die Linie \(\lambda\) in einem Paare von Wendepuncten oder Knoten oder Spitzen berührt, er mit ihr kein zweites Punctepaar gemein hat.}

\SecKey{4-s17}§. 17. Unter den Curven, aus denen \(\lambda\), als eine Linie von ungerader Ordnung, zusammengesetzt ist, ist nach \Go{or-4-s12}{§. 12}, 1 entweder eine, oder sind drei, fünf u. s. w. einfache Curven enthalten. Es kann aber der \(\lambda\) nicht mehr als eine einfache Curve --- sie heisse \(\varepsilon\) --- zukommen. Denn da eine einfache Curve von einem Hauptkreise stets in einer ungeraden Anzahl von Punctepaaren durchgangen wird (\Go{or-4-s9}{§. 9}), so trifft ein durch zwei Punctepaare der Curve \(\varepsilon\) gelegter Hauptkreis dieselbe noch in einem dritten Paare, und würde einer \NFolio{MB2}{107}zweiten zu \(\lambda\) gehörigen einfachen Curve wenigstens in einem Punctepaare, dem vierten, begegnen, was gegen das obige Criterium streitet.

Unter der einstweiligen Annahme, dass in der zu \(\lambda\) gehörigen einfachen Curve \(\varepsilon\) keine Knoten oder Spitzen vorkommen, hat \(\varepsilon\) nach \Go{or-4-s10}{§. 10} wenigstens drei Paare von Wendepuncten, oder fünf, oder sieben u. s. w. Es wird sich aber wieder mit Hülfe unseres Criteriums zeigen lassen, dass \(\varepsilon\) nicht mehr als drei Paare solcher Puncte haben kann.

Denn setzen wir, dass der Curve \(\varepsilon\) fünf Paare zukommen, und nennen fünf Wendepuncte in der Ordnung, in welcher sie auf einander folgen: \(A\), \(B\), \(C\), \(D\), \(E\); also die fünf übrigen in derselben Folge: \(A'\), \(\ldots\), \(E'\). Man ziehe einen die Curve in \(A\) und \(A'\) berührenden Hauptkreis \(\nu\) und projicire sie auf eine mit \(\nu\) parallele Ebene. Heissen \(\mathrm{B}\), \(\mathrm{C}\), \(\ldots\) die Projectionen von \(B\) und \(B'\), \(C\) und \(C'\), u. s. w. und \(e\) die Projection von \(\varepsilon\) selbst. Weil \(\nu\) die \(\varepsilon\) in dem Wendepunctenpaare \(A\), \(A'\) berührt, so hat die ebene Curve \(e\) zwei einander entgegengesetzte parabolische Aeste, welche auf einerlei Seite jeder mit ihnen in der Ebene der Curve parallelen Geraden \(a\) liegen (\Go{or-4-s15}{§. 15}); ausser ihnen aber nicht noch andere unendliche Aeste, indem sonst \(\varepsilon\) von \(\nu\) noch in anderen Puncten, als in \(A\) und \(A'\), getroffen werden müsste, --- gegen das Criterium. --- Die Curve \(e\) wird sich daher vom letzten Puncte des einen parabolischen Astes bis zum letzten Puncte des anderen ununterbrochen fortziehen und dabei in \(\mathrm{B}\), \(\mathrm{C}\), \(\mathrm{D}\), \(\mathrm{E}\) Wendungen machen. Die letzten Elemente der zwei Aeste, also auch die ihnen parallele Gerade \(a\), wollen wir uns horizontal denken und in der Ebene die Seite von \(a\), auf welcher die Aeste liegen, als die untere vorstellen. Uebrigens wollen wir die Gerade so gelegt annehmen, dass die vier Wendepuncte \(\mathrm{B}\), \(\ldots\), \(\mathrm{E}\) sämmtlich auf ihre obere Seite fallen. Sie wird alsdann die \(e\) schneiden, aber nur in zwei Puncten, weil sie mit \(e\) schon ihren unendlich entfernten Punct gemein hat. Heissen \(\mathrm{A}_1\) und \(\mathrm{A}_2\) die beiden Schneidepuncte, welche mit den vier Wendepuncten in ihrer Aufeinanderfolge die Reihe \(\mathrm{A}_1\mathrm{BCDEA}_2\) bilden; \(\mathrm{A}_1\) liege zur Linken, \(\mathrm{A}_2\) zur Rechten.

Weil sich die Curve \(e\) in \(\mathrm{A}_1\) über die Gerade \(a\) erhebt und in \(\mathrm{A}_2\) wieder zu ihr hinabsenkt, so wird sie zwischen \(\mathrm{A}_1\) und \(\mathrm{A}_2\) einen oder auch mehrere höchste Puncte haben. Sie kann aber nicht mehr als einen haben. Denn hätte sie zwei höchste Puncte \(\mathrm{F}\) und \(\mathrm{G}\) (vergl. \Go{or-fig-MB2_108.4}{Fig. 4}), und legte man an den niedrigeren, welcher \(\mathrm{F}\) sei, eine Tangente \(f\), welche horizontal sein und den Punct \(\mathrm{G}\) über sich liegen haben würde, so müsste die Curve auf ihrem Wege von \(\mathrm{F}\) nach \(\mathrm{G}\) hin, weil sie von \(\mathrm{F}\) aus zunächst unter \(f\) hinabsteigt, sich über \(f\) \NFolio{MB2}{108}bis \(G\Sic{24}\) wieder erheben, dann aber, um die tiefere Horizontale \(a\) in \(\mathrm{A}_2\) (oder in \(\mathrm{A}_1\)) zu treffen, durch \(f\) zurückgehen müssen. Die in \(\mathrm{F}\) an die Curve gelegte Tangente \(f\) würde sie daher in noch zwei Puncten schneiden --- dem Criterium entgegen. --- Eben so wenig können die zwei höchsten Puncte gleiche Höhe haben; denn alsdann würde die an den einen gelegte Tangente die Curve auch in dem anderen berühren.

\Figs{\OneFig{MB2_108.4}{4}}
Nun lässt sich ferner darthun, dass wenigstens eine der zwischen \(\mathrm{B}\) und \(\mathrm{C}\) an die Curve \(e\) gelegten Tangenten horizontal sein, und daher der Bogen \(\mathrm{BC}\) wenigstens einen höchsten oder tiefsten Punct haben muss. Denn wo nicht (vergl. \Go{or-fig-MB2_108.4}{Fig. 4}*), so lege man an die Curve \(e\) eine sie in \(\mathrm{B}\) selbst berührende Gerade \(t\) und drehe diese dergestalt, dass sie mit \(e\) in Berührung bleibt, und der Berührungspunct von \(\mathrm{B}\) bis \(\mathrm{C}\) rückt. Weil \(\mathrm{B}\) ein Wendepunct ist, so hat die Gerade \(t\) in ihrer anfänglichen Lage drei nächstfolgende Puncte mit \(e\) gemein. Von diesen drei Puncten rücken bei der nachherigen Drehung von \(t\) zwei, in Vereinigung bleibend und den Berührungspunct bildend, von \(\mathrm{B}\) bis \(\mathrm{C}\); der dritte gemeinsame Punct von \(e\) und \(t\) geht nach der entgegengesetzten Richtung, also von \(\mathrm{B}\) nach \(\mathrm{A}_1\) zu, auch wohl noch über \(\mathrm{A}_1\) hinaus in dem linken unendlichen Aste fort, ohne jedoch bis zum letzten Puncte des Astes zu gelangen, weil keine der Tangenten von \(\mathrm{B}\) bis \(\mathrm{C}\) horizontal, also keine mit der Richtung des Astes in seinem letzten Puncte parallel sein soll. Auch kann dieser dritte Punct nicht nach \(\mathrm{B}\) zurückkehren, weil der Bogen \(\mathrm{BC}\) nach einer und derselben Seite zu hohl ist, und folglich keine an \(\mathrm{BC}\) gelegte Tangente, mit Ausnahme der Tangente in \(\mathrm{B}\) selbst, \(\mathrm{B}\) treffen kann. Die bis \(\mathrm{C}\) fortgedrehte Tangente \(t\) würde daher dem linken Aste in einem von \(\mathrm{B}\) nach \(\mathrm{A}_1\) zu gelegenen Puncte begegnen, welches aber, weil \(\mathrm{C}\) ein Wendepunct ist, dem Criterium widerspricht.

\Figs{\OneFig{MB2_108.4*}{4*}}
Dieser Widerspruch fällt weg, wenn der Bogen \(\mathrm{BC}\) zwischen seinen Endpuncten wenigstens einen höchsten oder tiefsten Punct hat. Hätte er aber einen tiefsten Punct \(\mathrm{T}\), so müsste eine an \(\mathrm{T}\) gelegte und daher horizontale Tangente die Curve \(e\) zwischen \(\mathrm{A}_1\) \NFolio{MB2}{109}und \(\mathrm{T}\) schneiden, weil \(\mathrm{A}_1\) tiefer als \(\mathrm{T}\) liegt. Aus gleichem Grunde müsste diese Tangente die \(e\) noch einmal zwischen \(\mathrm{T}\) und \(\mathrm{A}_2\) treffen, --- gegen das Criterium. --- Mithin kann der Bogen \(\mathrm{BC}\) keinen tiefsten, sondern muss einen höchsten Punct haben.

Vollkommen eben so zeigt sich, dass auch der Bogen \(\mathrm{DE}\) einen höchsten Punct haben muss, sobald man nur in den vorigen Schlüssen \(\mathrm{A}_1\), \(\mathrm{B}\), \(\mathrm{C}\) mit \(\mathrm{A}_2\), \(\mathrm{E}\), \(\mathrm{D}\) und den linken Ast mit dem rechten vertauscht. Hiernach hätte aber die Curve zwei höchste Puncte, was dem vorher Erwiesenen entgegen ist. Mithin muss die Voraussetzung unrichtig sein, dass die Curve \(e\) fünf Wendepuncte hat; und noch weniger kann sie sieben oder mehrere haben.

Es hat demnach auch die sphärische Curve \(\varepsilon\) nur drei Paare von Wendepuncten, von denen jedoch, wie schon bemerkt worden (\Go{or-4-s10}{§. 10}), zwei Paare zu einem Knoten- oder Spitzenpaare zusammengehen können. Auch würde sich durch ähnliche auf die Geometrie der Lage gegründete Betrachtungen, wie vorhin, geradezu darthun lassen, dass in der Curve \(\varepsilon\), wenn sie ein Knoten- oder Spitzenpaar und ein Paar Wendepuncte hat, nicht noch andere merkwürdige Puncte dieser Art vorhanden sein können. Uebrigens kann es nicht geschehen, dass in \(\varepsilon\) alle drei Paare von Wendepuncten sich in einem Punctepaare vereinigen, indem sonst die Curve von dem einen dieser beiden Puncte bis zum anderen gegenüberliegenden ohne Wendung und ohne sich selbst zu schneiden, fortgehen müsste, welches nach \Go{or-4-s10}{§. 10} nicht möglich ist.

\SecKey{4-s18}§. 18. Es bleibt jetzt noch zu untersuchen übrig, ob und wann eine Linie der dritten Ordnung \(\lambda\) ausser der einfachen Curve \(\varepsilon\), welche ihr unbedingt zukommen muss, noch eine Zwillingscurve haben kann. Denn dass es nicht zwei oder mehrere sein können, folgt sogleich daraus, dass eine Zwillingscurve mit einem Hauptkreise immer eine gerade Anzahl von Punctepaaren gemein hat (\Go{or-4-s11}{§. 11}), und dass daher bei zwei Zwillingscurven ein durch ein Punctepaar der einen und ein Punctepaar der anderen gelegter Hauptkreis der\Sic{25} Curven in wenigstens noch zwei anderen Paaren, also überhaupt wenigstens in vier Paaren begegnet --- gegen \Go{or-4-s16}{§. 16}. --- Aus gleichem Grunde erhellt, dass eine zu \(\lambda\) gehörige Zwillingscurve, wenn anders eine solche bei \(\lambda\) überhaupt möglich ist, von keinem Hauptkreise in mehr als zwei Punctepaaren getroffen werden darf, dass sie also keine Wendepuncte, Knoten oder Spitzen haben darf, dass von den zwei einzelnen Curven, aus denen sie besteht, jede für sich ganz auf einer und derselben Seite, und folglich beide auf verschiedenen Seiten eines sie in einem Punctepaare berührenden Hauptkreises liegen \NFolio{MB2}{110}müssen, und dass endlich weder die einfache Curve \(\varepsilon\) selbst, noch ein an \(\varepsilon\) berührend gelegter Hauptkreis der Zwillingscurve begegnen darf, dass folglich die zwei einzelnen Curven der Zwillingscurve auf entgegengesetzten Seiten der einfachen liegen müssen.

Hat nun die einfache Curve \(\varepsilon\) drei gesondert liegende Paare von Wendepuncten, so kann, obschon nicht jederzeit, eine Zwillingscurve noch stattfinden. Um uns die Möglichkeit hiervon, wenn auch nur an einem sehr extremen Falle, begreiflich zu machen, wollen wir durch zwei Punctepaare von \(\varepsilon\) einen Hauptkreis \(\alpha\) legen, welcher der \(\varepsilon\) in noch einem dritten Punctepaare begegnen wird, und wollen annehmen, dass nicht nur alle übrigen Puncte von \(\varepsilon\) in grosser Nähe von \(\alpha\) liegen, sondern dass auch alle an \(\varepsilon\) berührend gelegten Hauptkreise mit \(\alpha\) sehr kleine Winkel machen, --- wie dies unter anderen der Fall sein würde, wenn in dem in \Go{or-4-s10}{§. 10} gegebenen Beispiele die abwechselnd an die eine und die andere Seite der sechs gleichen Abschnitte eines Hauptkreises gelegten Bögen insgesammt sehr flach, Theile eines von einem Hauptkreise nur wenig verschiedenen kleineren Kreises, wären. --- Alsdann wird jeder durch ein in der Nähe der Pole von \(\alpha\) befindliches Punctepaar gelegter Hauptkreis die \(\varepsilon\) nur in einem Punctepaare schneiden; und wenn wir daher noch annehmen, dass die zwei einzelnen mit keinen merkwürdigen Puncten versehenen Curven der Zwillingscurve sehr klein, etwa zwei kleinere Kreise von nur geringem Durchmesser, sind, und dass die eine derselben in grosser Nähe des einen, mithin die andere in eben so grosser Nähe des anderen Pols von \(\alpha\) liegt, so wird, wie erforderlich, kein Hauptkreis die aus \(\varepsilon\) und der Zwillingscurve zusammengesetzte Linie \(\lambda\) in mehr als drei Punctepaaren schneiden können.

Hat dagegen die einfache Curve \(\varepsilon\) nur ein Paar Wendepuncte und zum Ersatz der beiden anderen ein Knoten- oder ein Spitzenpaar, so kann sie mit einer Zwillingscurve nicht verbunden sein. Denn weil in einem Knoten zwei Curvenpuncte vereinigt sind, so wird ein durch das Knotenpaar gelegter Hauptkreis die \(\varepsilon\) immer noch in einem anderen Punctepaare schneiden. Wäre daher noch eine andere Zwillingscurve vorhanden, so würde ein durch ein Punctepaar der letzteren und durch das Knotenpaar in \(\varepsilon\) gezogener Hauptkreis sowohl die Zwillingscurve als die \(\varepsilon\) in noch einem Punctepaare treffen, was gegen unser Criterium ist. --- Und das von Knoten Gesagte gilt wörtlich auch von Spitzen.

\SecKey{4-s19}§. 19. Nach diesem Allen, und wenn wir noch bemerken, dass die zwei einzelnen Curven einer Zwillingscurve sich zu zwei isolirten Puncten zusammenziehen können, hat jede Linie der dritten Ordnung \NFolio{MB2}{111}eine der nachstehenden fünf Formen. Es besteht nämlich eine solche entweder

1) aus einer einfachen Curve mit drei Paaren von Wendepuncten und aus einer Zwillingscurve ohne merkwürdige Puncte, oder

2) aus einer einfachen Curve mit drei Paaren von Wendepuncten und aus einem isolirten Punctepaare, oder sie ist

3) bloss eine einfache Curve mit drei Paaren von Wendepuncten, oder

4) eine einfache Curve mit einem Paare von Wendepuncten und einem Knotenpaar, oder

5) eine einfache Curve mit einem Paare von Wendepuncten und einem Spitzenpaar.

Ob nun alle diese fünf Formen, welche die sphärischen Linien der dritten Ordnung bei alleiniger Berücksichtigung des oft gedachten Criteriums haben können, ihnen auch in Folge ihrer algebraischen Gleichung zukommen, ist eine Frage, welche erst durch Rechnung entschieden werden kann. Für jetzt steht nur dieses fest, dass eine solche Linie keine Form haben kann, welche nicht unter diesen fünf mit enthalten wäre, dass sie also namentlich immer wenigstens ein Paar, und wenn zwei, auch ein drittes, aber nicht mehr Paare von Wendepuncten hat. Die folgende Untersuchung wird uns indessen auch von der algebraischen Wirklichkeit der erhaltenen fünf Formen überzeugen.

Ich werde dabei von dem Algorithmus Gebrauch machen, den ich in meiner Abhandlung »über eine neue Behandlungsweise der analytischen Sphärik«\Fn{Vergl. Abhandlungen, herausgegeben von der Fürstlich Jablonowski'schen Gesellschaft, Leipzig, 1846, oder auch pag. 1--54 des vorliegenden Bandes.} veröffentlicht habe. Da ich jedoch nicht voraussetzen kann, dass allen Lesern des Vorliegenden jene Abhandlung zu Gesicht gekommen, so will ich eine Erklärung des Fundaments und der Beschaffenheit meines sphärischen Algorithmus, so weit wir desselben hier bedürfen, vorangehen lassen, und, um dieses in möglichster Kürze zu thun, ihn nicht, wie dort geschah, auf geometrische Principien, sondern auf die ersten Sätze vom Gleichgewichte zurückführen, als von welchen seine Formeln, wenn man will, als Symbole angesehen werden können.

\ShortRule
\NFolio{MB2}{112}\Head{\HeadMark{4-h414}{Der sphärische Algorithmus}Der sphärische Algorithmus.}
\SecKey{4-s20}§. 20. 1) Sind \(A\), \(B\), \(\ldots\) Puncte auf der Oberfläche einer Kugel, deren Mittelpunct \(O\) heisse, und \(a\), \(b\), \(\ldots\) irgend welche Zahlen, so sollen
\[aA,\quad bB,\quad \ldots\]
Kräfte bedeuten, welche auf den als frei beweglich zu denkenden Punct \(O\) nach den Richtungen \(OA\), \(OB\), \(\ldots\) wirken, und deren Intensitäten sich wie die Zahlen \(a\), \(b\), \(\ldots\) verhalten.

Durch die Gleichung
\[aA+bB+\ldots=0\tag{\emph{a}}\]
werde ausgedrückt, dass die Kräfte \(aA\), \(bB\), \(\ldots\) sich das Gleichgewicht halten; durch die Gleichung
\[aA+bB+\ldots=pP,\tag{\emph{b}}\]
dass die Kraft \(pP\) die Resultante der Kräfte \(aA\), \(bB\), \(\ldots\) ist; durch die Gleichung
\[aA+bB+\ldots=pP+qQ+\ldots,\tag{\emph{c}}\]
dass die Kräfte \(aA\), \(bB\), \(\ldots\) in Vereinigung dieselbe Wirkung, wie die Kräfte \(pP\), \(qQ\), \(\ldots\) in Vereinigung, haben.

2) Zwei einander gleiche Kräfte, deren Richtungen einander entgegengesetzt sind, können auch als solche betrachtet werden, welche einerlei Richtung haben, und deren Intensitäten, ihrem absoluten Werthe nach einander gleich, entgegengesetzte Vorzeichen haben. Wenn daher in den Gleichungen (\emph{a}), (\emph{b}), (\emph{c}), in denen wir vorhin stillschweigend alle die die Intensitäten ausdrückenden Zahlen als positiv annahmen, ein oder etliche negative Glieder sich vorfinden, so sind die dadurch dargestellten Kräfte Kräften mit eben so grossen positiven Intensitäten, aber mit entgegengesetzten Richtungen, gleich zu achten, und man kann demnach, wenn es gefällt, das Minuszeichen eines Gliedes mit dem Pluszeichen, so wie auch umgekehrt, vertauschen, dafern man nur gleichzeitig statt des in dem Gliede enthaltenen Punctes seinen Gegenpunct setzt. So ist z. B. \(\mp aA\) gleichbedeutend mit \(\pm aA'\) (\Go{or-4-s9}{§. 9}, 1).

3) Da es in den Gleichungen (\emph{a}), (\emph{b}) und (\emph{c}) nicht auf die absoluten Werthe der Coëfficienten \(a\), \(b\), \(\ldots\), \(p\), \(q\), \(\ldots\), sondern nur auf ihr gegenseitiges Verhältniss ankommt, so bleibt jede dieser Gleichungen noch richtig, wenn alle ihre Glieder mit einer und derselben Zahl multiplicirt oder dividirt werden. Aus dem bekannten Satze der Statik, dass, wenn von zwei oder mehreren Systemen von \NFolio{MB2}{113}Kräften jedes für sich im Gleichgewichte ist, auch die Kräfte aller Systeme zusammen sich das Gleichgewicht halten, aus diesem Satze und ihm ähnlichen folgt ferner, dass man zwei oder mehrere solcher Gleichungen, wie (\emph{a}), (\emph{b}), (\emph{c}), zu einander addiren, die eine von der anderen subtrahiren, Glieder von der einen Seite des Gleichheitszeichens mit entgegengesetzten Vorzeichen auf die andere bringen, und überhaupt mit diesen Gleichungen alle die algebraischen Operationen vornehmen darf, bei welchen die einzelnen Glieder ihre obige Form behalten, also Puncte mit numerischen Coëfficienten bleiben.

4) Zwei auf \(O\) wirkende Kräfte sind nur dann und dann immer von gleicher Wirkung, wenn sie einerlei Richtung und einander gleiche Intensitäten haben. Aus der Gleichung
\[aA=pP\]
ist daher zu schliessen, dass \(P\) ein mit \(A\) identischer Punct, und dass \(p=a\) ist, oder auch, dass \(P\) der Gegenpunct von \(A\), und \(p=-a\) ist.

5) Aus der Gleichung
\[aA+bB=pP\]
ist nach dem Satze vom Parallelogramm der Kräfte zu schliessen, dass die drei Geraden \(OA\), \(OB\), \(OP\) in einer Ebene liegen, und dass, wenn man in dieser Ebene ein Parallelogramm construirt, von welchem zwei Seiten und die eine Diagonale in \(OA\), \(OB\) und in \(OP\) fallen, jene zwei Seiten und diese Diagonale sich wie die Zahlen \(a\), \(b\), \(p\) verhalten. Oder, was dasselbe ausdrückt: In Bezug auf ein in der Ebene \(OAB\) enthaltenes Coordinatensystem, dessen Axen die Richtungen \(OA\), \(OB\) haben, sind die Coordinaten des in dieser Ebene gleichfalls begriffenen Punctes \(P\) und der Abstand des \(P\) vom Anfangspuncte \(O\) der Coordinaten den Zahlen \(a\), \(b\), \(p\) proportional. Oder mit noch anderen Worten: Es liegen die Puncte \(A\), \(B\), \(P\) in einem Hauptkreise, und dieses dergestalt, dass sich
\[\sin PB:\sin AP:\sin AB=a:b:p\]
verhalten, wobei die Bögen von \(P\) bis \(B\), von \(A\) bis \(P\) und \(A\) bis \(B\) nach einem und demselben Sinne zu rechnen sind.

6) Eben so folgt nach dem Satze vom Parallelepipedum der Kräfte, und vorausgesetzt, dass \(A\), \(B\), \(C\) nicht in einem Hauptkreise liegen, aus der Gleichung
\[aA+bB+cC=pP,\]
dass \(a\), \(b\), \(c\) sich wie die Coordinaten von \(P\) in Bezug auf drei Axen verhalten, deren Richtungen \(OA\), \(OB\), \(OC\) sind, und dass nach \NFolio{MB2}{114}demselben Verhältnisse der Coëfficient \(p\) dem Abstande des \(P\) vom Anfangspuncte \(O\) der Coordinaten oder dem Kugelhalbmesser proportional ist.

Mit der gegenseitigen Lage der Puncte \(A\), \(B\), \(C\), \(P\) sind demnach die Verhältnisse zwischen \(a\), \(b\), \(c\), \(p\) unzweideutig bestimmt. Und umgekehrt: Sind die Puncte \(A\), \(B\), \(C\) und die Verhältnisse zwischen ihren Coëfficienten \(a\), \(b\), \(c\) gegeben, so sind damit zwei einander gegenüberliegende Puncte der Kugelfläche unzweideutig bestimmt; es sind nämlich die Durchschnitte \(P\) und \(P'\) der Fläche mit einer durch \(O\) dergestalt gelegten Geraden, dass in Bezug auf \(OA\), \(OB\), \(OC\), als Axen, die Coordinaten jedes Punctes dieser Geraden sich wie \(a\), \(b\), \(c\) verhalten.

7) Indem wir auf solche Weise alle Puncte \(P\) der Kugelfläche auf drei nicht in einem Hauptkreise liegende Puncte \(A\), \(B\), \(C\) beziehen, wollen wir letztere Puncte die \Sp{Fundamentalpuncte}, die drei durch je zwei von ihnen zu legenden Hauptkreise \(BC\), \(CA\), \(AB\) die \Sp{Fundamentalkreise} und das von ihnen gebildete Dreieck \(ABC\) das \Sp{Fundamentaldreieck} nennen.

Das Aggregat
\[aA+bB+cC,\]
in welchem die Coëfficienten \(a\), \(b\), \(c\) die Coordinaten von \(P\) in Bezug auf \(OA\), \(OB\), \(OC\) als Axen sind, oder doch diesen Coordinaten proportionale Grössen vorstellen, und durch welches der Punct \(P\) sowie sein Gegenpunct \(P'\) bestimmt wird, heisse der \Sp{Ausdruck} des Punctepaares \(P\), \(P'\), oder kurz: des Punctes \(P\), indem wir unter \(P\) seinen Gegenpunct mit verstehen. Welcher von beiden Puncten gemeint ist, wird erst aus dem Vorzeichen seines Coëfficienten \(p\) erkannt. Um bloss anzuzeigen, dass \(aA+\ldots\) der Ausdruck des \(P\) (und seines Gegenpunctes) ist, werden wir uns, mit Weglassung von \(p\), des Zeichens (\(\equiv\)) bedienen und schreiben
\[aA+bB+cC\equiv P,\]
statt
\[=pP\text{ oder }=-pP'.\]

Ist einer der drei Coëfficienten des Ausdrucks, z. B. \(c\), Null, also
\[P\equiv aA+bB,\]
so liegt \(P\) im Fundamentalkreise \(AB\) (5); sind zwei Coëfficienten zugleich Null, etwa \(b\) und \(c\), so fällt \(P\) mit \(A\) zusammen (4). Dass diese Sätze auch umgekehrt gelten, ist von selbst klar.

8) Heissen jetzt \(x\), \(y\), \(z\) die Coëfficienten von \(A\), \(B\), \(C\), und \(\alpha\), \(\beta\) die Exponenten der Verhältnisse \(x:z\), \(y:z\). Sind diese Exponenten \NFolio{MB2}{115}gegeben, so ist es auch der durch \(xA+yB+zC\) ausgedrückte Punct \(P\); es sind nämlich
\[\frac{x}{z}=\alpha\text{ und }\frac{y}{z}=\beta\]
die Gleichungen der Geraden \(OP\), wenn \(OA\), \(OB\), \(OC\) als Axen der \(x\), \(y\), \(z\) genommen werden. Sind aber \(\alpha\), \(\beta\) nicht selbst, sondern nur eine Gleichung \(\beta=f(\alpha)\) zwischen ihnen gegeben, so dass immer anderen Werthen von \(\alpha\) immer andere von \(\beta\) zugehören, so bilden alle somit sich ergebenden Geraden eine Kegelfläche, welche \(O\) zur Spitze hat, und deren Gleichung
\[\frac{y}{z}=f\left(\frac{x}{z}\right),\tag{\emph{d}}\]
also eine homogene Gleichung zwischen \(x\), \(y\), \(z\) ist; und alle durch \(xA+\ldots\) ausgedrückten Puncte bilden eine sphärische Curve, welche keine andere, als der Durchschnitt der Kugelfläche mit jener Kegelfläche ist.

\emph{Durch den Ausdruck \(xA+yB+zC\) in Verbindung mit einer homogenen Gleichung zwischen \(x\), \(y\), \(z\) wird demnach immer eine sphärische Curve dargestellt, diejenige nämlich, in welcher die Kugelfläche von einer durch dieselbe Gleichung dargestellten Kegelfläche geschnitten wird, wenn die Coordinaten \(x\), \(y\), \(z\) der Gleichung auf \(OA\), \(OB\), \(OC\) als Axen bezogen werden.}

9) Ist die homogene Gleichung (\emph{d}) eine algebraische, und nach Wegschaffung der Bruchform vom \(n\)ten Grade, so dass in jedem ihrer Glieder die Summe der Exponenten von \(x\), \(y\), \(z\) gleich \(n\) ist, so gehört die durch sie ausgedrückte Kegelfläche, mithin auch (\Go{or-4-s4}{§. 4}) die durch dieselbe Gleichung dargestellte sphärische Curve zur \(n\)ten Ordnung.

Die allgemeine Form einer homogenen Gleichung des ersten Grades ist
\[ax+by+cz=0.\]
Die hierdurch ausgedrückte Kegelfläche ist eine den Punct \(O\) enthaltende Ebene, und daher die sphärische Curve ein Hauptkreis (\Go{or-4-s4}{§. 4}). Für \(x=0\) wird
\[y:z=-c:b.\]
Hiermit verwandelt sich der Ausdruck \(xA+yB+zC\) in \(cB-bC\); d. h. der Hauptkreis, dessen Gleichung
\[ax+by+cz=0\] \NFolio{MB2}{116}ist, schneidet den Fundamentalkreis \(BC\) in einem Puncte, dessen Ausdruck
\[cB-bC\]
ist. Eben so finden sich
\[aC-cA\text{ und }bA-aB\]
als die Ausdrücke für die Durchschnitte des Hauptkreises mit den Fundamentalkreisen \(CA\) und \(AB\).

Ist die Constante \(a=0\), so reduciren sich die letzteren zwei Ausdrücke auf \(-cA\) und \(bA\); d. h. der Hauptkreis, dessen Gleichung
\[by+cz=0,\]
geht durch den Fundamentalpunct \(A\) und schneidet den Fundamentalkreis \(BC\) im Puncte \(cB-bC\).

Ist auch noch \(b=0\), so wird letzterer Durchschnitt \(\equiv B\); d. h. der Hauptkreis, dessen Gleichung
\[z=0,\]
ist der Fundamentalkreis \(AB\) selbst; und ähnlicher Weise sind
\[x=0\text{ und }y=0\]
die Gleichungen der Fundamentalkreise \(BC\) und \(CA\).

10) Die Bequemlichkeit unseres sphärischen Algorithmus zeigt sich insbesondere beim Uebergange von einem Fundamentaldreieck oder Coordinatensystem zu einem anderen desgleichen. Ist nämlich eine homogene Gleichung zwischen \(x\), \(y\), \(z\), als Gleichung einer sphärischen Curve in Bezug auf die Fundamentalpuncte \(A\), \(B\), \(C\) gegeben, und soll ihre Gleichung in Bezug auf irgend drei andere Fundamentalpuncte \(A_1\), \(B_1\), \(C_1\) gefunden werden, so setze man, es seien die neuen Fundamentalpuncte, durch die alten ausgedrückt, wie folgt:
\[\left\{\begin{aligned}A_1&=aA+bB+cC,\\ B_1&=a'A+b'B+c'C,\\ C_1&=a''A+b''B+c''C,\end{aligned}\right.\tag{\emph{e}}\]
so dass, den Kugelhalbmesser gleich 1 angenommen, \(a\), \(b\), \(c\) die Coordinaten von \(A_1\), u. s. w. in Bezug auf \(OA\), \(OB\), \(OC\), als Axen, sind. Seien ferner \(t\), \(u\), \(v\) drei von den Veränderlichen \(x\), \(y\), \(z\) und den Constanten \(a\), \(b\), \(c\), \(a'\), \(\ldots\), \(c''\) dergestalt abhängige Veränderliche, dass
\[\left\{\begin{aligned}at+a'u+a''v&=x,\\ bt+b'u+b''v&=y,\\ ct+c'u+c''v&=z,\end{aligned}\right.\tag{\emph{f}}\] \NFolio{MB2}{117}so kommt, wenn man die drei Gleichungen (\emph{e}) der Reihe nach mit \(t\), \(u\), \(v\) multiplicirt und sie hierauf addirt:
\[tA_1+uB_1+vC_1=xA+yB+zC.\]

Da also, wenn \(t\), \(u\), \(v\) auf die durch (\emph{f}) ausgedrückte Weise von \(x\), \(y\), \(z\) abhängen, die durch \(tA_1+\ldots\) und \(xA+\ldots\) ausgedrückten Puncte der Kugelfläche identisch sind, so hat man nur die Werthe von \(x\), \(y\), \(z\) aus (\emph{f}) in der gegebenen Curvengleichung zu substituiren, und es wird die hervorgehende homogene Gleichung zwischen \(t\), \(u\), \(v\) dieselbe auf \(A_1\), \(B_1\), \(C_1\) als Fundamentalpuncte bezogene Curve darstellen.

So war z. B. \(x=0\) die Gleichung des Fundamentalkreises \(BC\); mithin ist
\[at+a'u+a''v=0\]
die Gleichung des auf \(A_1\), \(B_1\), \(C_1\) bezogenen Hauptkreises \(BC\); eben so
\[bt+b'u+b''v=0\]
die Gleichung des Haupkreises\Sic{26} \(CA\); u. s. w.

\ShortRule
\Head{\HeadMark{4-h436}{Analytische Entwickelung der Grundformen der sphärischen Linien der dritten Ordnung}Analytische Entwickelung der Grundformen der sphärischen Linien der dritten Ordnung.}
\SecKey{4-s21}§. 21. Mit Anwendung des jetzt erörterten Calculs wollen wir nunmehr die verschiedenen Formen, welche eine sphärische Linie der dritten Ordnung zu Folge ihrer Gleichung haben kann, zu erforschen suchen und dabei von den vorhin durch geometrische Betrachtungen gefundenen Eigenschaften einer solchen zunächst nur den Satz benutzen, dass sie immer wenigstens einen Wendepunct\Fn{Nicht ein \Sp{Paar} von Wendepuncten, da jetzt, wie schon erinnert worden (\Go{or-4-s20}{§. 20}, 7), unter jedem Puncte der Curve zugleich mit sein Gegenpunct, als ein ebenfalls der Curve angehöriger Punct, verstanden wird.} hat.

Die allgemeine Gleichung einer sphärischen Linie der dritten Ordnung ist:
\[\begin{aligned} ax^{3}+by^{3}+cz^{3}&+fy^{2}z+gz^{2}x+hx^{2}y \\ &+iyz^{2}+kzx^{2}+lxy^{2}+mxyz=0. \end{aligned}\tag{A}\]

Ohne an Allgemeinheit zu verlieren wird sich diese Gleichung etwas einfacher gestalten, wenn wir das Fundamentaldreieck \(ABC\) \NFolio{MB2}{118}so gelegt annehmen, dass \(B\) in den einen nothwendig vorhandenen Wendepunct der Curve fällt, und diese daselbst von \(AB\) berührt wird, oder mit anderen Worten: dass der Punct \(B\) und zwei ihm in \(AB\) nächstliegende Puncte der Curve angehören.

Nun ist für die der Curve mit dem Fundamentalkreise \(AB\) gemeinsamen Puncte \(z=0\) (\Go{or-4-s20}{§. 20}, 7), und daher
\[ax^{3}+by^{3}+hx^{2}y+lxy^{2}=0.\tag{a}\]

Die Puncte selbst aber werden durch \(xA+yB\) ausgedrückt, nachdem darin für das Verhältniss \(x:y\) die drei aus (\emph{a}) folgenden Werthe desselben nach einander substituirt worden.

Soll \(B\) einer dieser drei Puncte sein, soll also die Curve durch \(B\) gehen, so muss, weil sich der Ausdruck \(xA+yB\) nur für \(x=0\) auf \(B\) reducirt, der Gleichung (\emph{a}) Genüge geschehen, wenn man \(x=0\) setzt, und es muss folglich die Constante \(b=0\) sein. In der That reducirt sich damit (\emph{a}) auf
\[ax^{3}+hx^{2}y+lxy^{2}=0,\]
wovon die linke Seite den Factor \(x\) enthält. Sondert man denselben ab, so kommt die Gleichung
\[ax^{2}+hxy+ly^{2}=0,\tag{b}\]
durch deren Auflösung sich die beiden anderen Durchschnitte der Curve mit \(AB\) ergeben.

Soll noch einer derselben in \(B\) fallen, soll also die Curve durch \(B\) gehen und daselbst von \(AB\) berührt werden, so muss aus gleichem Grunde, wie vorhin, \(l=0\) sein, als wodurch sich (\emph{b}) in die abermals mit dem Factor \(x\) begleitete Gleichung
\[ax^{2}+hxy=0\]
verwandelt. Nach Division mit demselben findet sich für den noch übrigen Durchschnitt der Curve mit \(AB\)
\[ax+hy=0.\tag{c}\]

Soll daher, wie gefordert wird, auch dieser noch mit \(B\) identisch sein, so hat man noch \(h=0\), also überhaupt die Coëfficienten von \(y^{3}\), \(xy^{2}\) und \(x^{2}y\) in (\emph{A}) einzeln gleich Null zu setzen.

Bei einer solchen Lage des Fundamentaldreiecks gegen eine Linie der dritten Ordnung, dass \(B\) in einen Wendepunct der Linie fällt, und sie daselbst von \(AB\) berührt wird, ist demnach ihre allgemeine Gleichung
\[ax^{3}+cz^{3}+fy^{2}z+gz^{2}x+iyz^{2}+kzx^{2}+mxyz=0,\] \NFolio{MB2}{119}wofür wir auch schreiben können:
\[[fy^{2}+(mx+iz)y]z+ax^{3}+kzx^{2}+gz^{2}x+cz^{3}=0,\tag{\emph{B}}\]
eine Gleichung, die sich durch nachstehende Betrachtungen noch weiter vereinfachen lässt.

\SecKey{4-s22}§. 22. Sei \(P'\) (vergl. \Go{or-fig-MB2_119.5}{Fig. 5}) ein beliebiger Punct der Curve, und sein Ausdruck
\[p'P'=x'A+y'B+z'C,\tag{\emph{a}}\]
so dass \(x'\), \(y'\), \(z'\), für \(x\), \(y\), \(z\) in der Gleichung (\emph{B}) substituirt, ihr Genüge leisten. Weil die Gleichung nach \(y\) quadratisch ist, so wird, wenn man in ihr
\[x=x'\text{ uud\Sic{27} }z=z'\]
setzt, sich für \(y\) nächst \(y'\) noch ein zweiter sie befriedigender Werth \(y''\) finden. Der demselben zugehörige Curvenpunct heisse \(P''\), so dass
\[p''P''=x'A+y''B+z'C.\tag{\emph{b}}\]

\Figs{\OneFig{MB2_119.5}{5}}
Aus (\emph{a}) und (\emph{b}) folgt
\[p'P'-p''P''=(y'-y'')B,\tag{\emph{c}}\]
und wenn
\[p'P'+p''P''=qQ\tag{\emph{d}}\]
gesetzt wird:
\[qQ=2x'A+(y'+y'')B+2z'C.\tag{\emph{e}}\]

Zu Folge der nach \(y\) quadratischen Gleichung (\emph{B}) ist aber
\[y'+y''=-\frac{mx'+iz'}{f}.\]
Hiermit verwandelt sich (\emph{e}) in
\[fqQ=2fx'A-(mx'+iz')B+2fz'C,\]
und es wird daher, wenn man noch
\[2fA-mB=dD\tag{\emph{f}}\]
und
\[2fC-iB=eE\tag{\emph{g}}\]
setzt:
\[Q\equiv dx'D+ez'E.\tag{\emph{h}}\]

\NFolio{MB2}{120}Nun liegen nach (\emph{c}) die zwei Curvenpuncte \(P'\) und \(P''\) mit \(B\) in einem Hauptkreise, in welchem nach (\emph{d}) auch der Punct \(Q\) mit begriffen ist. Dabei verhalten sich (\Go{or-4-s20}{§. 20}, 5)
\[\sin P'B:\sin BP''=-p'':p'\]
und
\[\sin P'Q:\sin QP''=p'':p',\]
folglich
\[\sin P'B:\sin BP''=-\sin P'Q:\sin QP'',\]
und es wird demnach der Bogen \(P'P''\) in \(B\) und \(Q\) harmonisch getheilt. --- Endlich ist nach (\emph{h}) \(Q\) ein Punct des zufolge (\emph{f}) und (\emph{g}) von dem willkürlich angenommenen \(P'\) unabhängigen Hauptkreises \(DE\), und wir schliessen daher:

\emph{Wird in jeder von drei oder mehreren sich in einem Wendepuncte \(B\) schneidenden sphärischen Sehnen \(P'P''\) der Curve ein Punct \(Q\) so bestimmt, dass die Sehne durch ihn und durch \(B\) harmonisch getheilt wird, so liegen alle diese Puncte \(Q\) in einem Hauptkreise \(DE\).}

Wir wollen diesen Hauptkreis, nach Analogie einer ähnlichen Eigenschaft bei den Linien der zweiten Ordnung, die \Sp{Polare} des Wendepunctes \(B\) nennen.

Ist die Sehne \(P'P''\) unendlich klein, und liegt \(B\) ausserhalb ihrer Endpuncte, so fällt der Punct \(Q\) der Polare nach der Natur der harmonischen Theilung zwischen die Endpuncte, d. h.:

\emph{Der Berührungspunct einer durch einen Wendepunct \(B\) an die Curve gelegten Tangente ist, wo nicht \(B\) selbst, ein Punct der Polare von \(B\). --- Und umgekehrt wird die Curve von einem Hauptkreise, welcher durch \(B\) und einen ihrer Durchschnitte mit der Polare von \(B\) gelegt worden, in dem Durchschnitte berührt.}

\SecKey{4-s23}§. 23. Die Reduction der allgemeinen Gleichung (\emph{A}) der Curve auf die einfachere Form (\emph{B}) wurde dadurch bewirkt, dass wir den Fundamentalpunct \(B\) mit dem einen Wendepuncte der Curve und den Fundamentalkreis \(AB\) mit der Tangente daselbst zusammenfallen liessen. Der Fundamentalkreis \(CA\) und der durch \(B\) zu legende \(BC\) blieben dabei der Willkür überlassen. Zu noch mehrerer Vereinfachung der Gleichung wollen wir jetzt annehmen, dass, während die Fundamentalkreise \(AB\) und \(BC\) ihre vorige Lage unverändert behalten, der dritte \(CA\) mit der Polare \(DE\) des Wendepunctes \(B\) identisch wird, dass also, weil \(DE\) die \(BA\) und \(BC\) nach den Formeln (\emph{f}) und (\emph{g}) in \(D\) und \(E\) schnitt, jetzt \(A\) mit \(D\) und \(C\) mit \(E\) zusammenfällt. Wegen des Ersteren ist nach (\emph{f}) nöthig, dass
\[m=0,\] \NFolio{MB2}{121}und wegen des Letzteren nach (\emph{g}), dass
\[i=0.\]
Hiermit reducirt sich die allgemeine Gleichung (\emph{B}) einer sphärischen Linie der dritten Ordnung auf
\[fy^{2}z+ax^{3}+kzx^{2}+gz^{2}x+cz^{3}=0.\tag{C}\]

\SecKey{4-s24}§. 24. Um die Beschaffenheit der durch (\emph{C}) ausgedrückten Curve zu erforschen, wollen wir zunächst nicht sie selbst, sondern ihre Projection auf eine mit dem Fundamentalkreise \(AB\) parallele Ebene in Untersuchung ziehen. Da die Gleichung einer sphärischen Curve (nach \Go{or-4-s20}{§. 20}, 8) auch als die Gleichung einer\Sic{28} auf \(OA\), \(OB\), \(OC\), als coordinirte Axen, bezogene Gleichung einer Kegelfläche betrachtet werden kann, welche der\Sic{29} Kugelmittelpunct \(O\) zur Spitze und die sphärische Curve zur leitenden Linie hat, und da in Bezug auf dasselbe Coordinatensystem die Gleichung einer durch einen Punct \(\mathrm{C}\) der Axe \(OC\) parallel mit der Ebene \(OAB\) gelegten Ebene
\[z=O\mathrm{C}\]
ist, so werden wir die verlangte Projection, als den Durchschnitt jener Kegelfläche mit dieser Ebene, sogleich erhalten, wenn wir in (\emph{C}) der Coordinate \(z\) den constanten Werth \(O\mathrm{C}\) beilegen. Setzen wir demnach die jetzt constanten Grössen
\[a:fz=-\alpha,\quad k:f=-\beta,\quad gz:f=-\gamma,\quad cz^{2}:f=-\delta,\]
so ergibt sich als die Gleichung der Projection
\[y^{2}=\alpha x^{3}+\beta x^{2}+\gamma x+\delta.\tag{C*}\]

Hierbei sind die Axen der \(x\) und der \(y\) mit \(OA\) und \(OB\) parallel. Ihr gemeinschaftlicher Anfangspunct ist \(\mathrm{C}\) oder die Projection von \(C\), daher diese Axen auch als die Projectionen der Fundamentalkreise \(CA\) und \(CB\) anzusehen sind.

Der Lauf der sphärischen Curve bei \(B\) wird, weil \(B\) ein Punct des mit der Projectionsebene parallelen Hauptkreises \(AB\) ist, durch zwei unendliche mit \(OB\) oder der Axe der \(y\) parallel zu werden strebende Aeste dargestellt (vergl. \Go{or-fig-MB2_122.6}{Fig. 6}). Weil die sphärische Curve in \(B\) den Kreis \(AB\) berührt und daselbst eine Wendung macht, so sind diese Aeste von parabolischer Form und laufen auf einer und derselben Seite der Axe der \(y\), welcher sie ihre hohle Seite zuwenden, nach entgegengesetzten Richtungen (\Go{or-4-s15}{§. 15}). Der Wendepunct \(\mathrm{B}\) der ebenen Curve, welcher dem Wendepuncte \(B\) der sphärischen entspricht, liegt demnach unendlich entfernt nach einer mit der Axe der \(y\) parallelen Richtung. Seine Polare ist die Axe der \(x\), als die Projection der Polare \(CA\) von \(B\). So wie jede durch \(B\) \NFolio{MB2}{122}gehende Sehne \(P'P''\) der sphärischen Curve in \(B\) und von \(CA\) in \(Q\) harmonisch getheilt wird (\Go{or-4-s22}{§. 22}), so wird auch jede nach \(\mathrm{B}\) gerichtete, d. i. mit der Axe der \(y\) parallele Sehne \(\mathrm{P'P''}\) der ebenen Curve in \(\mathrm{B}\) und von der Axe der \(x\), es sei in \(\mathrm{Q}\), harmonisch, d. h. also getheilt, dass
\[\mathrm{P'B}:\mathrm{BP''}=-\mathrm{P'Q}:\mathrm{QP''}\FnM{or4}.\]\FnT{or4}{Nach dem bekannten Satze, dass, wenn \(P'\), \(P''\), \(B\), \(Q\) irgend vier Puncte eines Hauptkreises und \(\mathrm{P'}\), \(\mathrm{P''}\), \(\mathrm{B}\), \(\mathrm{Q}\) ihre Projectionen auf eine beliebige Ebene und daher vier in einer Geraden liegende Puncte sind, die zwei Verhältnisse \[\frac{\sin P'B}{\sin BP''}:\frac{\sin P'Q}{\sin QP''}\text{ und }\frac{\mathrm{P'B}}{\mathrm{BP''}}:\frac{\mathrm{P'Q}}{\mathrm{QP''}}\] einander gleich sind. Liegen die vier ersteren Puncte harmonisch, so ist das erstere, folglich auch das letztere Verhältniss, \(=-1\), und die vier letzteren Puncte haben daher gleichfalls eine harmonische Lage.}Wegen der unendlichen Entfernung von \(\mathrm{B}\) ist aber der Exponent des ersteren dieser beiden Verhältnisse gleich \(-1\), folglich
\[\mathrm{P'Q}=\mathrm{QP''},\]
wie auch unmittelbar aus der Gleichung (\emph{C}*) fliesst, als nach welcher jeder Abscisse \(\mathrm{CQ}\) zwei einander gleiche und entgegengesetzte Ordinaten \(\mathrm{QP'}\) und \(\mathrm{QP''}\) zugehören.

\Figs{\OneFig{MB2_122.6}{6}}
\SecKey{4-s25}§. 25. Die sphärische Curve, deren Gleichung (\emph{C}), und die ebene, deren Gleichung (\emph{C}*) ist, liegen in einer und derselben den Punct \(O\) zur Spitze habenden Kegelfläche, und es sind daher die Projectionen beider Curven durch Linien aus \(O\) auf irgend eine andere Ebene mit einander identisch. Da nun die Gleichung (\emph{C}) dieselben Curven, wie die allgemeine Gleichung (\emph{A}), umfasst, indem sie aus (\emph{A}) durch Annahme einer besonderen Lage des Fundamentaldreiecks hervorgegangen, und da folglich aus der durch (\emph{C}) ausgedrückten sphärischen Curve nach den verschiedenen Werthen der \NFolio{MB2}{123}in (\emph{C}) vorkommenden Constanten und nach der verschiedenen Lage der Ebene, auf welche sie projicirt wird, alle möglichen ebenen Linien der dritten Ordnung entstehen können, so muss dasselbe auch von der durch (\emph{C}*) dargestellten ebenen Curve gelten.

In der That ist es die Gleichung (\emph{C}*), aus welcher \emph{Newton} in seiner \emph{Enumeratio linearum tertii ordinis} die fünf von ihm sogenannten divergirenden Parabeln ableitet, fünf Curven, die, wie er hinzusetzt, mit ihren Schatten alle übrigen Linien der dritten Ordnung erzeugen, ebenso, wie jede Linie der zweiten Ordnung der Schatten eines Kreises ist.

Die fünf verschiedenen Formen aber, welche die mit der Gleichung (\emph{C}*) construirte ebene Curve annehmen kann, erhält \emph{Newton} unmittelbar durch Betrachtung der drei Wurzeln der Gleichung
\[\alpha x^{3}+\beta x^{2}+\gamma x+\delta=0.\tag{\emph{i}}\]
Denn entweder sind alle drei Wurzeln reell, oder nur eine reell und die beiden anderen imaginär. Unter der ersten Annahme sind von den drei reellen Wurzeln entweder

I. keine zwei einander gleich, oder

II. die beiden kleineren, oder

III. die beiden grösseren, oder

IV. alle einander gleich; wozu noch

V. der Fall kommt, wenn die Gleichung (\emph{i}) nur eine reelle Wurzel hat.

Die diesen fünf Fällen entsprechenden fünf Curven wollen wir gleichfalls mit I., II., \(\ldots\), V. bezeichnen und ihre Formen einzeln zu bestimmen suchen.

Zuvor noch die Bemerkung, dass jede dieser fünf Curven zu Folge ihrer gemeinsamen Gleichung (\emph{C}*), wenn das Coordinatensystem ein rechtwinkliges ist, durch die Axe der \(x\) in zwei symmetrische Hälften getheilt wird, dass wir aber hier den Ausdruck \Sp{symmetrisch} auch bei schiefwinkligen Systemen gebrauchen und je zwei Puncte gegen die Axe der \(x\) symmetrisch liegend nennen werden, wenn die sie verbindende gerade Linie mit der Axe der \(y\) parallel ist und von der Axe der \(x\), welche vorzugsweise die \Sp{Axe} heisse, halbirt wird. Man gewahrt augenblicklich, dass auch bei dieser Erweiterung des Begriffes symmetrischer Lage, wenn drei oder mehrere Puncte der Ebene in einer Geraden sind, die ihnen symmetrisch entsprechenden gleichfalls in einer Geraden liegen, dass beide Gerade sich in einem Puncte der Axe schneiden, dass die gegenseitigen Entfernungen der ersteren Puncte in denselben Verhältnissen, wie die gegenseitigen Entfernungen der letzteren, zu \NFolio{MB2}{124}einander stehen; dass daher, wenn vier Puncte harmonisch liegen, auch die ihnen entsprechenden vier harmonische Puncte sind; dass ferner, wenn eine Curve von der Axe in zwei symmetrische Theile getheilt wird, die an zwei einander entsprechende Puncte beider Theile gezogenen Tangenten zwei symmetrisch liegende Gerade sind, dass, wenn der eine der beiden Puncte ein Wendepunct ist, es auch der andere ist, u. s. w.

\SecKey{4-s26}§. 26. Unter der Annahme, dass die drei Wurzeln der Gleichung (\emph{i}) reell sind, können wir die Gleichung (\emph{C}*) schreiben:
\[y^{2}=\alpha(x-l)(x-m)(x-n).\]

Sei nun \(\mathrm{P}\) ein beliebiger Curvenpunct, und \(\mathrm{Q}\) der Punct, in welchem die Axe der \(x\) von einer durch \(\mathrm{P}\) mit der Axe der \(y\) gelegten Parallele geschnitten wird, also
\[y=\mathrm{QP},\quad x=\mathrm{CQ}.\]
Man trage --- mit Rücksicht auf die Vorzeichen --- auf die Axe der \(x\) von ihrem Anfangspuncte \(\mathrm{C}\) aus die Längen
\[\mathrm{CL}=l,\quad \mathrm{CM}=m,\quad \mathrm{CN}=n,\]
so wird
\[x-l=\mathrm{LQ},\quad x-m=\mathrm{MQ},\quad x-n=\mathrm{NQ},\]
und die Curvengleichung verwandelt sich in
\[y^{2}=\alpha.\mathrm{LQ}.\mathrm{MQ}.\mathrm{NQ}.\]

Dabei wollen wir die Constante \(\alpha\) als positiv betrachten, indem der Fall, wenn \(\alpha\) negativ sein sollte, sich sogleich dadurch auf den ersteren reduciren lässt, dass man die vorher negative Richtung der Axe der \(x\) zur positiven, und umgekehrt, nimmt. Wir wollen ferner annehmen, dass die Puncte \(\mathrm{L}\), \(\mathrm{M}\), \(\mathrm{N}\) in dieser Ordnung nach der positiven Richtung der Axe der \(x\) auf einander folgen, dass also die Abschnitte \(\mathrm{LM}\) und \(\mathrm{MN}\) beide positiv sind.

Bei der Curve I. sind nun \(\mathrm{L}\), \(\mathrm{M}\), \(\mathrm{N}\) drei verschiedene Puncte und zugleich die einzigen, in welchen \(y=0\) wird. Liegt \(\mathrm{Q}\) zwischen \(\mathrm{L}\) und \(\mathrm{M}\), oder auf der positiven Seite von \(\mathrm{N}\), so ist die rechte Seite der Gleichung positiv; negativ dagegen, wenn \(\mathrm{Q}\) zwischen \(\mathrm{M}\) und \(\mathrm{N}\), oder auf die negative Seite von \(\mathrm{L}\) fällt. Hieraus folgt, dass von \(\mathrm{N}\) aus nach der positiven Seite der Axe hin zwei symmetrisch gegen sie liegende Aeste sich ins Unendliche erstrecken, und dass \NFolio{MB2}{125}zwischen \(\mathrm{L}\) und \(\mathrm{M}\) und bis zu diesen Grenzen eine in sich zurücklaufende und daher von jenen Aesten isolirte Curve (ovalis) enthalten ist (vergl. \Go{or-fig-MB2_125.7}{Fig. 7}).

Liegt \(\mathrm{Q}\) dem \(\mathrm{N}\) unendlich nahe, so kann statt der vorigen Gleichung geschrieben werden:
\[y^{2}=\alpha.\mathrm{LN}.\mathrm{MN}.\mathrm{NQ}.\]
Es ist dies die Gleichung einer Parabel der zweiten Ordnung, welche die Axe der \(x\) zu ihrer Axe und \(\mathrm{N}\) zum Scheitel hat, und wir schliessen hieraus, dass die Curve in unmittelbarer Nähe von \(\mathrm{N}\) gegen die Axe hohl ist. Da aber die zwei unendlichen Aeste der Curve der Axe der \(y\) ihre hohle (\Go{or-4-s24}{§. 24}) und mithin der Axe der \(x\) ihre erhabene Seite zukehren, so muss, ehe dieses geschieht, jeder der beiden Aeste eine Wendung\Fn{oder drei, fünf, u. s. w. Wendungen, wodurch aber eine grössere Zahl von Wendepuncten entstünde, als bei einer Linie der dritten Ordnung statt haben kann (\Go{or-4-s17}{§. 17}).} machen, und die Curve muss daher über die positive Seite von \(\mathrm{N}\) hinaus zwei symmetrisch liegende, in der Figur mit \(\mathrm{F}\) und \(\mathrm{G}\) bezeichnete Wendepuncte haben.

\Figs{\OneFig{MB2_125.7}{7}}
\emph{Newton} nennt hiernach die Curve I.: \Sp{parabola campaniformis cum ovali}.

Die Curve II., bei welcher \(l=m\) ist, unterscheidet sich von der vorigen nur dadurch, dass die Puncte \(\mathrm{L}\) und \(\mathrm{M}\) hier vereinigt sind, und damit die vorhin zwischen ihnen enthaltene Curve sich in einen isolirten Punct \(\mathrm{M}\) zusammengezogen hat (vergl. \Go{or-fig-MB2_125.8}{Fig. 8}). Sie führt bei \emph{Newton} den Namen \Sp{parabola punctata}, und ihre Gleichung ist
\[y^{2}=\alpha(x-l)^{2}(x-n),\]
wo
\[l<n.\]

Die Curve V., deren Gleichung wir also schreiben können:
\[y^{2}=\alpha[(x-f)^{2}+g^{2}](x-n),\]
hat mit der Axe bloss den Punct \(\mathrm{N}\), einen parabolischen Scheitel, gemein, von welchem aus, wie bei I. \NFolio{MB2}{126}und II., zwei symmetrisch gegen die Axe liegende unendliche Aeste fortgehen, welche ihr Anfangs die hohle, später die erhabene Seite zuwenden, indem sie zuletzt der Axe der \(y\) parallel werden (vergl. Fig. \(9^{\text{a}}\) und \(9^{\text{b}}\)). --- Es ist die \Sp{parabola pura}.

\Figs{\OneFig{MB2_125.8}{8}}
\Figs{\OneFig{MB2_126.9_text_a}{\(9^{\text{a}}\)}}
\Figs{\OneFig{MB2_126.9_text_b}{\(9^{\text{b}}\)}}
Für die Curve III. ist \(m=n\), und daher die Gleichung derselben:
\[y^{2}=\alpha(x-l)(x-n)^{2},\]
wo \(l<n\), oder
\[y^{2}=\alpha.\mathrm{LQ}.\mathrm{NQ}^{2},\]
wo \(\mathrm{LN}\) positiv. Hier ist also die bei I. stattfindende Ovale geblieben; nur hat sich von ihren zwei Scheiteln derjenige \(\mathrm{M}\), welcher dem Scheitel \(\mathrm{N}\) der Parabel am nächsten lag, bis an \(\mathrm{N}\) herangezogen. Um den Gang der Curve bei \(\mathrm{N}\) zu bestimmen, wollen wir \(\mathrm{Q}\) einen dem \(\mathrm{N}\) unendlich nahe liegenden Punct sein lassen. Die Gleichung wird alsdann sehr nahe
\[y^{2}=\alpha.\mathrm{LN}.\mathrm{NQ}^{2}.\tag{k}\]
Sie gehört zwei sich in \(\mathrm{N}\) schneidenden gegen die Axe symmetrisch liegenden Geraden an, den Tangenten der Curve in \(\mathrm{N}\); und wir ersehen hieraus, dass die zwei Aeste der Curve sich jetzt in \(\mathrm{N}\) kreuzen, und somit \(\mathrm{N}\) ein Knoten geworden ist, die vorige Ovale aber die Gestalt einer Schleife angenommen hat (vergl. \Go{or-fig-MB2_126.10}{Fig. 10}). --- \Sp{Parabola nodata}.

Die Constante \(\alpha\) lässt sich hier auf eine eigenthümliche Weise bestimmen. Wird nämlich durch \(\mathrm{L}\) eine mit der Axe der \(y\) parallele Gerade gelegt, welche die eine jener zwei Tangenten, gleichviel welche, in \(\mathrm{K}\) schneidet, so ist \(\mathrm{LK}\) die Ordinate dieses Durchschnittspunctes und \(\mathrm{L}\) der Endpunct seiner Abscisse, also zu Folge der Gleichung (\emph{k})
\[\mathrm{LK}^{2}=\alpha.\mathrm{LN}.\mathrm{NL}^{2}\text{ und }\alpha=\frac{\mathrm{LK}^{2}}{\mathrm{LN}^{3}}.\] \NFolio{MB2}{127}Durch Substitution dieses Werthes von \(\alpha\) in der Curvengleichung wird letztere
\[\frac{y^{2}}{\mathrm{LK}^{2}}=\frac{\mathrm{LQ}.\mathrm{NQ}^{2}}{\mathrm{LN}^{3}},\]
oder, wenn man die Längen
\[\mathrm{LN}=a,\quad \mathrm{LK}=b\]
und die vom Knoten \(\mathrm{N}\) aus gerechnete Abscisse
\[\mathrm{NQ}=x\]
setzt, welches
\[\mathrm{LQ}=\mathrm{LN}+\mathrm{NQ}=a+x\]
gibt:
\[\frac{y^{2}}{b^{2}}=\frac{x^{2}}{a^{2}}+\frac{x^{3}}{a^{3}}.\tag{l}\]

\Figs{\OneFig{MB2_126.10}{10}}
Wenn endlich auch noch der Punct \(\mathrm{L}\) mit \(\mathrm{N}\) zusammenfällt, so entsteht die Curve IV., welcher daher die Gleichung
\[y^{2}=\alpha(x-n)^{3}\text{ oder }y^{2}=\alpha.\mathrm{NQ}^{3}\]
zukommt. Ist hierin \(\mathrm{NQ}\) eine unendlich kleine Linie der ersten Ordnung, so wird \(y\) eine Linie von der noch höheren Ordnung \(\frac{3}{2}\). Die zwei symmetrischen Aeste der Curve werden daher in \(\mathrm{N}\), wo sich die vorige Schleife in eine Spitze zusammengezogen hat, von der Axe berührt (vergl. \Go{or-fig-MB2_127.11}{Fig. 11}). --- \Sp{Parabola cuspidata}.

Man bemerke noch, dass nicht ebenso, wie bei den Curven I., II. und V., auch bei III. und IV. zwei symmetrische Wendepuncte vorhanden sind, indem an die Stelle derselben bei III. ein Knoten und bei IV. eine Spitze getreten ist (vergl. \Go{or-4-s10}{§. 10}). Auch liesse sich der Mangel von Wendepuncten bei III. und IV. sehr leicht aus den Gleichungen dieser Curven nachweisen.

\Figs{\OneFig{MB2_127.11}{11}}
\SecKey{4-s27}§. 27. Wir wollen jetzt die fünf parabolischen Curven I., \(\ldots\), V. auf die Kugel zurück projiciren. Denn somit werden wir alle die verschiedenen Formen erhalten, welche eine sphärische Linie der dritten Ordnung ihrer Gleichung zu Folge annehmen kann.

Weil jede der fünf Parabeln eine stetige Curve mit zwei nach entgegengesetzten Richtungen laufenden Aesten ist, so ist die sphärische Projection einer jeden eine einfache Curve (\Go{or-4-s14}{§. 14}). Der \NFolio{MB2}{128}unendlich entfernte Punct der Aeste bildet sich als ein Wendepunct\Fn{Statt zu sagen: ein Paar von Wendepuncten. Denn auch hier soll, wie in \Go{or-4-s20}{§. 20}, 7, unter jedem Puncte einer sphärischen Curve zugleich mit sein Gegenpunct verstanden werden.} dieser Curve ab. Nächstdem hat von den einfachen Curven, welche aus I., II. und V. entspringen, eine jede noch zwei andere Wendepuncte. Von diesen drei einfachen Curven, deren jede drei Wendepuncte hat, ist die erste noch mit einer Zwillingscurve und die zweite mit einem isolirten Puncte begleitet. Die Curven III. und IV. aber stellen sich auf der Kugel als einfache Curven dar, von denen die eine einen Wendepunct und einen Knoten, die andere einen Wendepunct und eine Spitze hat.

Wir sind somit auf die fünf in \Go{or-4-s19}{§. 19} erhaltenen Formen der sphärischen Linien dritter Ordnung zurückgekommen und ersehen daraus, dass alle aus dem in \Go{or-4-s16}{§. 16} aufgestellten geometrischen Criterium fliessenden Formen dieser Linien sich bei den aus der allgemeinen Gleichung (\emph{A}) des \Go{or-4-s21}{§. 21} ergebenden Curven auch wirklich vorfinden.

Was noch die Subordination anlangt, in welcher diese fünf Formen zu einander stehen, so erkennt man leicht, dass es im Grunde nur zwei Hauptformen gibt. Jede derselben besteht aus einer einfachen Curve mit drei Wendepuncten, zu deren einer (I.) noch eine isolirte Zwillingscurve gehört, die andere (V.) aber keinen weiteren Zusatz hat. Die erstere Hauptform kann sich in die letztere auf doppelte Art verwandeln, indem sich die isolirte Curve entweder in einen isolirten Punct zusammenzieht und dann verschwindet, oder indem sie und die einfache Curve sich bis zur Berührung einander nähern und durch Vereinigung ihrer einander schief gegenüber liegenden Theile einen Knoten bilden, welcher sich alsdann dergestalt wieder auflöst, dass die neben einander liegenden Theile der einen und der anderen Curve sich vereinigen (vergl. \Go{or-fig-MB2_100.3}{Fig. 3}, \Go{or-4-s10}{§. 10}). Dies gibt die zwei Uebergangsformen II. und III. --- Als eine noch speciellere Uebergangsform, nämlich als der Uebergang von II. zu III., oder umgekehrt, ist IV. zu betrachten. Denn IV. entsteht aus II. dadurch, dass sich die einfache Curve und der isolirte Punct von II. einander bis zur Berührung nähern, aus III. aber dadurch, dass sich die Schleife von III. in einen Punct zusammenzieht.

\ShortRule
\NFolio{MB2}{129}\Head{\HeadMark{4-h493}{Haupteigenschaften der Linien der dritten Ordnung mit drei Wendepuncten}Haupteigenschaften der Linien der dritten Ordnung mit drei Wendepuncten.}
\SecKey{4-s28}§. 28. Der von \emph{Newton} uns überlieferte, jedoch ohne Beweis von ihm hingestellte Satz, dass jede Linie der dritten Ordnung als die Projection einer der mittelst der Gleichung (\emph{C}*) in \Go{or-4-s24}{§. 24} zu construirenden Parabeln betrachtet werden kann, scheint mir zu den wichtigsten in der Theorie jener Linien zu gehören. Denn aus der symmetrischen Gestalt dieser Parabeln lassen sich fast alle Grundeigenschaften der Linien dritter Ordnung auf das Einfachste ableiten. Durch die folgenden Betrachtungen, welche zunächst die mit drei Wendepuncten versehenen Linien betreffen, wird man diese Behauptung genüglich bestätigt finden.

1) Jede durch zwei symmetrische Puncte einer der Parabeln gelegte Gerade ist mit der Axe der \(y\) parallel und projicirt sich daher auf der Kugel als ein durch \(B\) gehender Hauptkreis, weil \(B\) die Projection des unendlich entfernten Punctes der Axe der \(y\) ist. Wenden wir dieses auf die zwei symmetrischen Wendepuncte der Parabeln I., II. und V. an und bemerken, dass \(B\) ein Wendepunct der sphärischen Curve ist, so erhalten wir den merkwürdigen Satz, \emph{dass die drei Wendepuncte einer sphärischen (ebenen) Linie der dritten Ordnung in einem Hauptkreise (einer Geraden) liegen.}

2) Zwei an die Parabel in zwei symmetrischen Puncten derselben gelegte Tangenten sind zwei symmetrische Gerade und schneiden sich daher in einem Puncte der Axe der \(x\) (\Go{or-4-s25}{§. 25}), d. i. in einem Puncte der Polare des unendlich entfernten Wendepunctes, mit welchem jene zwei Puncte in einer Geraden sind. \emph{Ueberhaupt also schneiden sich zwei die sphärische Curve berührende Hauptkreise, wenn die Berührungspuncte mit einem Wendepuncte in einem Hauptkreise liegen, in einem Puncte der Polare des Wendepunctes. Insbesondere werden sich daher die zwei in zwei Wendepuncten an die Curve gelegten Tangenten und die Polare des dritten Wendepunctes in einem Puncte schneiden.}

3) Heissen \(\mathrm{F}\) und \(\mathrm{G}\) die zwei symmetrischen Wendepuncte der Parabel; \(\mathrm{F}_1\) und \(\mathrm{G}_1\) seien irgend zwei andere symmetrische Puncte der Curve, und \(\mathrm{F}_2\) und \(\mathrm{G}_2\) die dritten Curvenpuncte, welche resp. mit \(\mathrm{F}\), \(\mathrm{F}_1\) und \(\mathrm{G}\), \(\mathrm{G}_1\) in Geraden sind und daher ebenfalls, so wie diese Geraden selbst, symmetrisch liegen werden. Seien endlich \(\mathrm{F}_3\) und \(\mathrm{G}_3\) die vierten harmonischen Puncte, der erstere zu \(\mathrm{F}_1\), \(\mathrm{F}_2\), \(\mathrm{F}\), der letztere zu \(\mathrm{G}_1\), \(\mathrm{G}_2\), \(\mathrm{G}\), so ist auch dieses vierte Paar von Puncten \NFolio{MB2}{130}in symmetrischer Lage (\Go{or-4-s25}{§. 25}). Nach \Go{or-4-s22}{§. 22} ist aber \(\mathrm{F}_3\) ein Punct der Polare von \(\mathrm{F}\), und \(\mathrm{G}_3\) ein Punct der Polare von \(\mathrm{G}\). Nun lassen sich auf dieselbe Weise, so viel man will, noch andere Paare symmetrischer Puncte in den Polaren von \(\mathrm{F}\) und \(\mathrm{G}\) finden. Mithin sind diese zwei Polaren selbst zwei symmetrische Linien und schneiden sich folglich in einem Puncte der Axe der \(x\), d. i. der Polare von \(\mathrm{B}\). \emph{Die Polaren der drei Wendepuncte schneiden sich demnach in einem Puncte.}

Wir wollen diesen Punct den \Sp{Centralpunct} der Curve nennen.

4) Man bezeichne die Polaren der zwei symmetrischen Wendepuncte \(\mathrm{F}\), \(\mathrm{G}\) mit \(f\), \(g\), und die in \(\mathrm{F}\), \(\mathrm{G}\) an die Parabel gelegten Tangenten mit \(f'\), \(g'\). Letztere sind zwei symmetrische Gerade (\Go{or-4-s25}{§. 25}), und da es, wie eben erwiesen worden, auch \(f\), \(g\) sind, so sind die Durchschnitte von \(f'\) mit \(f\) und von \(g'\) mit \(g\) zwei symmetrische Puncte. Die diese Puncte verbindende Gerade ist folglich mit der Axe der \(y\) parallel, also nach dem unendlich entfernten Wendepuncte \(\mathrm{B}\) gerichtet. Nennen wir daher den Durchschnitt der in einem Wendepuncte an die Curve gelegten Tangenten mit der Polare desselben den \emph{dem Wendepuncte conjugirten} Punct, so haben wir den Satz: \emph{Die zwei Wendepuncten conjugirten Puncte liegen mit dem dritten Wendepuncte in einem Hauptkreise (einer geraden Linie).}

5) Die Sehne \(\mathrm{FG}\) wird von der Axe der \(x\) halbirt, welches in \(\mathrm{D}\) geschehe (vergl. \Go{or-fig-MB2_131.13}{Fig. 13}), und es sind daher (\Go{or-4-s24}{§. 24}) \(\mathrm{F}\), \(\mathrm{G}\), \(\mathrm{B}\) oder der unendlich entfernte Punct in \(\mathrm{FG}\), und \(\mathrm{D}\) vier harmonische Puncte, folglich \(\mathrm{VF}\), \(\mathrm{VG}\), \(\mathrm{VB}\) und \(\mathrm{VD}\) oder die Polare von \(\mathrm{B}\), indem \(\mathrm{V}\) den Centralpunct bezeichne, vier harmonische Linien. Dies durch Projection auf die Kugel oder auf eine andere Ebene übergetragen, erhalten wir den Satz: \emph{Die vom Centralpuncte aus nach den drei in einer beliebigen Ordnung genommenen Wendepuncten gezogenen Hauptkreise (geraden Linien) und die Polare des nach dieser Ordnung dritten Wendepunctes sind vier harmonische Linien.}

Mit den Richtungen, nach welchen vom Centralpuncte aus die drei Wendepuncte liegen, sind daher auch die Richtungen der drei Polaren gegeben. Um letztere Richtungen aus ersteren zu finden, construire man ein Dreieck \(ABC\) (vergl. \Go{or-fig-MB2_130.12}{Fig. 12}), dessen Seiten den ersteren Richtungen parallel sind, so werden die von den Ecken \(A\), \(B\), \(C\) nach den Mittelpuncten \(F\), \(G\), \(H\) der gegenüberliegenden Seiten gezogenen Geraden \(AF\), \(BG\), \(CH\) \NFolio{MB2}{131}mit den drei Polaren parallel sein. Denn \(F\), als der Mittelpunct von \(BC\), ist der vierte harmonische Punct zu \(C\), \(B\) und dem unendlich entfernten Puncte in \(BC\), und daher \(AF\) die vierte harmonische Linie zu \(AC\), \(AB\) und einer mit \(BC\) durch \(A\) gelegten Parallelen, also \(AF\) parallel mit der Polare des Wendepunctes, welcher vom Centralpuncte aus nach einer mit \(BC\) parallelen Richtung liegt. Und auf gleiche Art ergeben sich \(BG\) und \(CH\) als die Richtungen der Polaren der durch die Richtungen \(CA\) und \(AB\) bestimmten Wendepuncte.

\Figs{\OneFig{MB2_130.12}{12}}
Weil übrigens die drei Geraden \(AF\), \(BG\), \(CH\) sich in einem Puncte schneiden, welcher \(U\) heisse, und ähnlicherweise, wie vorhin, die mit \(BC\) durch \(U\) zu legende Parallele die vierte harmonische Linie zu \(UB\), \(UC\), \(UF\), also zu \(BG\), \(CH\), \(AF\) ist, \emph{so sind auch die drei in beliebiger Folge genommenen Polaren und die vom Centralpuncte aus nach dem Wendepuncte, welchem die dritte Polare zugehört, gezogene Linie in harmonischer Lage.} Mit derselben Construction, welche jetzt angewendet wurde, um aus den Richtungen für die drei Wendepuncte die Richtungen der Polaren zu finden, wird man folglich auch umgekehrt aus letzteren Richtungen die ersteren bestimmen können. Macht man nämlich \(BC\), \(CA\), \(AB\) mit den letzteren parallel, so werden \(AF\), \(BG\), \(CH\) parallel mit den ersteren sein.

6) Zu der Parabel I. gehört noch eine in sich zurücklaufende gegen die Axe der \(x\) gleichfalls symmetrisch liegende Curve, welche keine Wendepuncte, Knoten oder Spitzen enthält (\Go{or-4-s18}{§. 18}). Sie ist ganz innerhalb zweier durch \(\mathrm{L}\) und \(\mathrm{M}\) (vergl. \Go{or-fig-MB2_131.13}{Fig. 13}) parallel mit der Axe der \(y\) zu legenden Geraden enthalten (\Go{or-4-s26}{§. 26}), und man sieht leicht, dass der gegenseitige Durchschnitt zweier an die Ovale gelegten Tangenten zwischen jene zwei Parallelen oder ausserhalb derselben fallen wird, jenachdem die zwei Berührungspuncte auf einerlei oder verschiedenen Seiten der Axe der \(x\) liegen.

\Figs{\OneFig{MB2_131.13}{13}}
Die Parabel selbst, und somit auch ihre zwei symmetrischen Wendepuncte \(\mathrm{F}\) und \(\mathrm{G}\), liegen ausserhalb der zwei Parallelen. Zieht man daher von dem einen dieser Wendepuncte \(\mathrm{F}\) zwei Tangenten an die Ovale, so liegen die zwei Berührungspuncte, welche \(\mathrm{H}\) und \(\mathrm{J}\) heissen, auf verschiedenen Seiten von der Axe der \(x\) oder von \(\mathrm{LM}\), \NFolio{MB2}{132}und der Durchschnitt \(\mathrm{V}\) von \(\mathrm{HJ}\) mit \(\mathrm{LM}\) fällt folglich zwischen \(\mathrm{L}\) und \(\mathrm{M}\). Es sind aber \(\mathrm{H}\) und \(\mathrm{J}\) Puncte in der Polare von \(\mathrm{F}\) (\Go{or-4-s22}{§. 22}), also \(\mathrm{HJ}\) diese Polare selbst, sowie \(\mathrm{LM}\) die Polare des unendlich entfernten Wendepunctes \(\mathrm{B}\), mithin \(\mathrm{V}\) der Centralpunct der Curve; und wir schliessen daher: \emph{Der Centralpunct einer Linie der dritten Ordnung, welcher einer\Sic{30} Ovale zukommt, liegt innerhalb der letzteren.}

7) Da dieses gelten muss, wie klein auch die Ovale sein mag, so folgern wir noch: \emph{Bei einer Linie der dritten Ordnung, welche einen isolirten Punct hat, ist letzterer zugleich der Centralpunct der Linie.}

8) In dem Falle, wenn die der Parabel I. zugehörige Ovale unendlich klein ist, und daher die Puncte \(\mathrm{L}\) und \(\mathrm{M}\) einander unendlich nahe liegen, kann die Gleichung dieser Parabel für diejenigen ihrer Puncte, welche in unmittelbarer Nähe von \(\mathrm{L}\) und \(\mathrm{M}\) sind, also geschrieben werden:
\[y^{2}=\alpha.\mathrm{LQ}.\mathrm{MQ}.\mathrm{NL},\quad =\alpha.\mathrm{LN}.\mathrm{LQ}.\mathrm{QM}.\]

Da diese Gleichung einer Ellipse angehört, welche die Axe der \(x\) und eine Parallele mit der Axe der \(y\) zu zwei conjugirten Durchmessern hat, so ziehen wir den Schluss, \emph{dass eine unendlich kleine Ovale die Gestalt einer Ellipse hat,} von welcher ein Durchmesser in die Polare von \(\mathrm{B}\) fällt und der ihm conjugirte nach \(\mathrm{B}\) gerichtet ist. Hieraus, und weil eine unendlich kleine in der Ebene der \(x\), \(y\) liegende Ellipse, auf die Kugelfläche oder eine andere Ebene projicirt, gleichfalls eine Ellipse gibt, und je zwei conjugirte Durchmesser der ersteren Ellipse auch in der Projection zu conjugirten Durchmessern werden, und weil auf der Kugel der Wendepunct \(B\) vor den beiden anderen keinen Vorrang hat, --- hieraus folgern wir weiter, \emph{dass drei Durchmesser der unendlich kleinen elliptischen Ovale in die Polaren der drei Wendepuncte fallen, und die ihnen conjugirten Durchmesser nach den drei Wendepuncten selbst gerichtet sind. Es müssen daher auch der Mittelpunct der Ellipse, als in welchem sich alle Durchmesser schneiden, und der Centralpunct der ganzen Curve, in welchem sich die Polaren der drei Wendepuncte schneiden, identische Puncte sein.}

Da, wenn die drei Seiten \(BC\), \(CA\), \(AB\) eines Dreiecks (vergl. \Go{or-fig-MB2_130.12}{Fig. 12}) die Richtungen haben, nach welchen vom Centralpuncte aus die drei Wendepuncte liegen, die von den Ecken des Dreiecks nach den Mittelpuncten der gegenüberliegenden Seiten gezogenen Geraden \(AF\), \(BG\), \(CH\) parallel mit den drei Polaren sind (5), so wird die unendlich kleine elliptische Ovale die Form und Lage einer Ellipse haben, von welcher drei Paare conjugirter Durchmesser parallel mit \NFolio{MB2}{133}\(BC\) und \(AF\), mit \(CA\) und \(BG\), mit \(AB\) und \(CH\) sind. Eine solche Ellipse ist, wie man leicht erkennt, diejenige, welche die Seiten des Dreiecks \(ABC\) in ihren Mittelpuncten berührt (die grösstmögliche in das Dreieck einzuschreibende Ellipse). Denn da die Sehne \(GH\) dieser Ellipse mit der Tangente \(BC\) parallel ist und von der nach dem Berührungspuncte \(F\) gerichteten Geraden \(AF\) halbirt wird, so fällt ein Durchmesser der Ellipse in \(AF\), und der ihm conjugirte ist mit \(BC\) parallel. Und ähnlicherweise wird dasselbe in Bezug auf \(BG\) und \(CA\), sowie in Bezug auf \(CH\) und \(AB\) bewiesen.

Man bemerke nur noch, dass man nach den in 5) gegebenen Erörterungen eine Ellipse von der gesuchten Form und Lage auch dann erhält, wenn man die Seiten des Dreiecks, welche die Ellipse in ihren Mittelpuncten berühren soll, parallel mit den drei Polaren macht.

\SecKey{4-s29}§. 29. Um die im vorigen Paragraph gefundenen Sätze uns zu grösserer Anschaulichkeit zu bringen, wollen wir von der sphärischen Curve eine stereographische Projection entwerfen (vergl. \Go{or-fig-MB2_133.14}{Fig. 14}). Der Hauptkreis, in dessen einem Pole sich das Auge befindet, und auf dessen Ebene --- oder auf eine mit ihm parallele Ebene --- die Kugelfläche projicirt wird, sei zugleich derjenige, in welchen\Sic{31} die drei Wendepuncte liegen (\Go{or-4-s28}{§. 28}, 1), und welcher deshalb kurz der \Sp{Wendekreis} \NFolio{MB2}{134}genannt werde. Die Wendepuncte selbst nebst ihren Gegenpuncten sind in der Figur mit \(F\), \(G\), \(H\), \(F'\), \(G'\), \(H'\) bezeichnet.

\Figs{\OneFig{MB2_133.14}{14}}
Jeder Punct der Kugelfläche, welcher nicht im Wendekreise liegt, wird, jenachdem er mit dem Auge auf einerlei Seite dieses Kreises, oder nicht liegt, in der Ebene der Projection durch einen entweder ausserhalb oder innerhalb des Wendekreises fallenden Punct abgebildet. Die Puncte innerhalb werden wir durch nicht accentuirte Buchstaben ausdrücken; die ausserhalb fallenden Gegenpuncte der ersteren, die wir aber grösstentheils unberücksichtigt lassen werden, durch accentuirte Buchstaben.

Seien hiernach \(A\), \(B\), \(C\) die gegenseitigen Durchschnitte der in den drei Wendepuncten an die Curve berührend gelegten Hauptkreise; \(A\) der Durchschnitt der Tangenten an \(G\) und \(H\), u. s. w. Die Polaren der Wendepuncte \(F\), \(G\), \(H\) werden durch die drei Hauptkreise \(PP'\), \(QQ'\), \(RR'\) dargestellt; sie gehen durch die Ecken des von den Tangenten gebildeten Dreiecks \(ABC\) (\Go{or-4-s28}{§. 28}, 2) und schneiden die Seiten desselben in \(I\), \(K\), \(L\), den zu den Wendepuncten \(F\), \(G\), \(H\) conjugirten Puncten, welche paarweise mit den Wendepuncten selbst, nämlich \(K\) und \(L\) mit \(F\), \(L\) und \(I\) mit \(G\), \(I\) und \(K\) mit \(H\), in Hauptkreisen liegen (\Go{or-4-s28}{§. 28}, 4). Einander selbst schneiden die Polaren im Centralpuncte \(V\) (\Go{or-4-s28}{§. 28}, 3) und die einfache Curve in den Puncten \(P\), \(P'\), \(Q\), \(Q'\), \(R\), \(R'\), welche füglich die \Sp{Scheitel} der Curve heissen können und die merkwürdige Eigenschaft besitzen, dass die in ihnen an die Curve gelegten Berührungskreise die Wendepuncte treffen, --- die Tangente an \(P\) den Wendepunct \(F\), u. s. w. (\Go{or-4-s22}{§. 22}).

Von den zwei Dreiecken \(ABC\) und \(IKL\) ist demnach das letztere in das erstere eingeschrieben, und sie haben überdies eine solche Lage gegen einander, dass die drei Hauptkreise \(AI\), \(BK\), \(CL\), welche die gegenüberliegenden Ecken verbinden, sich in einem Puncte \(V\) schneiden, und dass die drei Puncte \(F\), \(G\), \(H\), in welchen sich die gegenüberliegenden Seiten \(BC\) und \(KL\) u. s. w. schneiden, in einem Hauptkreise liegen, --- zwei Relationen, von denen die eine eine Folge der anderen ist\Fn{Dies erhellt sogleich, wenn man auf die Kugel nach den Gesetzen der Centralprojection den bekannten Satz überträgt, dass, wenn bei zwei ebenen Dreiecken die drei Geraden durch die gegenüberliegenden Ecken sich in einem Puncte schneiden, die drei Durchschnitte der gegenüberliegenden Seiten in einer Geraden liegen, und umgekehrt. --- Aehnliches gilt auch in Bezug auf den folgenden Schluss (vergl. Baryc. Calcul, \GoV{I}{or-1.2-s198}{§. 198}, 3).}. --- Hieraus ist weiter zu schliessen, dass von den neun Hauptkreisen \(BC\), \(CA\), \(AB\), \(KL\), \(LI\), \(IK\), \(AI\), \(BK\), \(CL\) ein jeder von den jedesmal acht übrigen in vier harmonischen Puncten, z. B. \(BC\) in \(B\), \(C\), \(I\), \(F\), geschnitten wird, so \NFolio{MB2}{135}wie auch, dass von jedem der neun Puncte \(A\), \(B\), \(C\), \(I\), \(K\), \(L\), \(F\), \(G\), \(H\) nach den jedesmal acht übrigen vier harmonische Hauptkreise, z. B. von \(A\) die Hauptkreise \(AB\), \(AC\), \(AI\), \(AF\), sich ziehen lassen.

Dass der Bogen \(BC\) in \(I\) und \(F\) harmonisch geschnitten wird, folgt übrigens auch schon aus \Go{or-4-s28}{§. 28}, 5, wonach die Polaren \(VQ\), \(VR\), \(VP\) der drei Wendepuncte \(G\), \(H\), \(F\) und der durch \(V\) und den dritten Wendepunct \(F\) gelegte Hauptkreis \(VF\) in harmonischer Lage sind. Denn diese vier Kreise treffen die an \(F\) gelegte sphärische Tangente in den vier Puncten \(B\), \(C\), \(I\) und \(F\), welche daher gleichfalls harmonisch sein müssen.

Es lässt sich hieraus noch eine nicht unwichtige Folgerung ziehen. Weil nämlich \(B\), \(C\), \(I\) auf einer und derselben Seite des Wendekreises befindlich sind, und \(F\), als ein Punct des letzteren, ausserhalb \(B\) und \(C\) liegt, so muss nach der Natur der harmonischen Theilung \(I\) zwischen \(B\) und \(C\) fallen. Auf gleiche Art fällt \(K\) zwischen \(C\) und \(A\), so wie \(L\) zwischen \(A\) und \(B\). Der Centralpunct \(V\), als der gegenseitige Durchschnitt von \(AI\), \(BK\), \(CL\), ist folglich innerhalb des Dreiecks \(ABC\) begriffen, welches von den an die Wendepuncte gelegten sphärischen Tangenten gebildet wird und ganz auf einerlei Seite des Wendekreises liegt, --- nicht innerhalb eines der von denselben Tangenten gebildeten Dreiecke, wie \(ABC'\), \(A'B'C\), u. s. w., von welchen zwei Ecken auf die eine und die dritte Ecke auf die andere Seite des Wendekreises fallen.

Gehört zu der einfachen Curve noch eine Zwillingscurve, so schliesst diese den Centralpunct \(V\) ein (\Go{or-4-s28}{§. 28}, 6) und ist, wie letzterer selbst, innerhalb des Dreiecks \(ABC\) enthalten, indem sie sonst, um \(V\) einschliessen zu können, die Seiten von \(ABC\) schneiden müsste. Dieses kann aber nicht geschehen, weil jede dieser Seiten, als Tangente in einem Wendepuncte, schon drei Curvenpuncte in sich fasst.

\Sp{Zusatz}. So wie aus dem Centralpuncte \(V\) und den Durchschnittspuncten \(A\), \(B\), \(C\) der Tangenten \(BC\), u. s. w. in den drei Wendepuncten \(F\), \(G\), \(H\) letztere selbst und damit der Wendekreis sich ergeben, wenn man in das Dreieck \(ABC\) ein zweites \(IKL\) so beschreibt, dass die durch die gegenüberliegenden Ecken beider Dreiecke zu ziehenden Hauptkreise sich in \(V\) schneiden, indem dann \(F\), \(G\), \(H\) die Durchschnitte der gegenüberliegenden Seiten sind: so können ähnlicherweise, nach dem Princip der Dualität durch gegenseitiges Vertauschen von Puncten und Hauptkreisen, aus dem Wendekreise und den drei Tangenten \(BC\), u. s. w. in den Wendepuncten die Polaren der letzteren und damit der Centralpunct \(V\) gefunden werden. Man beschreibe nämlich um das von den drei Tangenten gebildete Dreieck \(ABC\) ein zweites \(STU\) dergestalt, dass die Durchschnitte \NFolio{MB2}{136}der gegenüberliegenden Seiten in den Wendekreis, also in \(F\), \(G\), \(H\) fallen, dass mithin \(S\), \(T\), \(U\) die Durchschnitte von \(BG\) mit \(CH\), von \(CH\) mit \(AF\), von \(AF\) mit \(BG\) sind. Denn alsdann werden die Hauptkreise \(AS\), \(BT\), \(CU\), welche die gegenüberliegenden Ecken beider Dreiecke verbinden, die drei sich in \(V\) schneidenden Polaren sein.

Um von dieser Construction eine Anwendung zu zeigen, wollen wir in einer \emph{Newton}'schen Parabel mit zwei Wendepuncten \(\mathrm{F}\) und \(\mathrm{G}\) (vergl. \Go{or-fig-MB2_136.15}{Fig. 15}), indem wir letztere selbst und den gegenseitigen Durchschnitt \(\mathrm{C}\) der an sie zu ziehenden Tangenten als gegeben voraussetzen, die drei Polaren und den Centralpunct zu bestimmen suchen. Der dritte Wendepunct \(\mathrm{H}\) liegt hier unendlich entfernt nach einer mit \(\mathrm{FG}\) parallelen Richtung; und weil auch die an \(\mathrm{H}\) zu ziehende Tangente \(\mathrm{AB}\) unendlich entfernt ist, so sind \(\mathrm{A}\) und \(\mathrm{B}\) die unendlich entfernten Puncte der Geraden \(\mathrm{CG}\) und \(\mathrm{CF}\). Die Linien \(\mathrm{AF}\), \(\mathrm{BG}\), \(\mathrm{CH}\) sind keine anderen, als die durch die Ecken des Dreiecks \(\mathrm{FGC}\) mit den gegenüberliegenden Seiten desselben zu ziehenden Parallelen. Hiermit ergeben sich die Puncte \(\mathrm{S}\), \(\mathrm{T}\), \(\mathrm{U}\) als die gegenseitigen Durchschnitte dieser Parallelen, und es sind alsdann \(\mathrm{SA}\) und \(\mathrm{TB}\), d. i. die durch \(\mathrm{S}\) mit \(\mathrm{CG}\) und die durch \(\mathrm{T}\) mit \(\mathrm{CF}\) zu ziehende Parallele, die Polaren von \(\mathrm{F}\) und \(\mathrm{G}\), und der gegenseitige Durchschnitt \(\mathrm{V}\) derselben ist der Centralpunct der Parabel.

\Figs{\OneFig{MB2_136.15}{15}}
Weil hiernach \(\mathrm{F}\), \(\mathrm{G}\), \(\mathrm{C}\) die Mittelpuncte der Seiten des Dreiecks \(\mathrm{STU}\) sind, und \(\mathrm{SUTV}\) ein Parallelogramm ist, so sieht man augenblicklich, dass \(\mathrm{CU}\), d. i. die Polare von \(\mathrm{H}\) oder die Axe der Parabel, den erhaltenen Centralpunct \(\mathrm{V}\), wie gehörig, treffen muss, und dass man letzteren schon dadurch hätte finden können, dass man \(\mathrm{FG}\) in \(\mathrm{D}\) halbirt und in der Verlängerung von \(\mathrm{DC}\) \(\mathrm{CV}\) gleich \(2\mathrm{DC}\) gemacht hätte, worauf sich die Polaren von \(\mathrm{F}\) und \(\mathrm{G}\) als die durch \(\mathrm{V}\) mit \(\mathrm{CG}\) und \(\mathrm{CF}\) parallel zu legenden Geraden ergeben hätten.

\ShortRule
\SecKey{4-s30}\NFolio{MB2}{137}§. 30. Den in den zwei letzten Paragraphen angestellten Betrachtungen über Linien der dritten Ordnung legten wir die \emph{Newton}sche Parabel zum Grunde und entwickelten aus der symmetrischen Lage dieser Curve gegen eine Axe, also aus einer Symmetrie nach der Zahl Zwei, eine Reihe von Sätzen, in denen allen sich eine Symmetrie nach der Zahl Drei zu erkennen gab. Da nun der allgemeine Ausdruck eines Punctes der Kugelfläche,
\[xA+yB+zC,\]
gleichfalls nach Drei symmetrisch ist, so steht zu erwarten, dass sich die Gleichung einer Linie der dritten Ordnung besonders einfach gestalten werde, und dass sich aus dieser Gleichung die bereits gefundenen Eigenschaften und noch andere mit besonderer Leichtigkeit werden ableiten lassen, wenn wir zu den drei Fundamentalpuncten im Ausdrucke drei solche wählen, welche in Bezug auf die Curve symmetrisch sind, z. B. die gegenseitigen Durchschnitte der an die drei Wendepuncte gelegten Tangenten.

Um dieses zu bewerkstelligen, wollen wir vorher zwei der drei Wendepuncte zu den Fundamentalpuncten \(B\) und \(C\) und die Tangenten daselbst zu den Fundamentalkreisen \(AB\) und \(AC\) nehmen. Soll aber \(B\) mit einem Wendepuncte und \(AB\) mit dessen Tangente zusammenfallen, so müssen nach \Go{or-4-s21}{§. 21} in der allgemeinen Gleichung der Linie die Coëfficienten von \(y^{3}\), \(xy^{2}\) und \(x^{2}y\) null sein; und ebenso müssen, wenn auch noch \(C\) und \(AC\) mit einem Wendepuncte und seiner Tangente coïncidiren sollen, die Coëfficienten von \(z^{3}\), \(xz^{2}\) und \(x^{2}z\) verschwinden. Unter der Voraussetzung, dass eine Linie der dritten Ordnung wenigstens zwei Wendepuncte hat, und unter der Annahme, dass \(B\) und \(C\) dieselben sind, und dass die Linie daselbst von \(AB\) und \(AC\) berührt wird, ist demnach die allgemeine Gleichung der Linie:
\[ax^{3}+(mx+fy+iz)yz=0,\tag{a}\]
als worauf sich die Gleichung (\emph{A}) in \Go{or-4-s21}{§. 21} bei Nullsetzung der gedachten Coëfficienten reducirt.

Dass, wie wir bereits wissen, die Linie ausser den zwei in ihr vorausgesetzten Wendepuncten \(B\) und \(C\) noch einen dritten hat, und dass dieser mit \(B\) und \(C\) in einem Hauptkreise liegt, lässt sich auch sehr leicht aus der Gleichung (\emph{a}) der Linie folgern. Man suche zu dem Ende die drei Puncte zu bestimmen, welche der durch die Gleichung
\[mx+fy+iz=0\tag{b}\]
ausgedrückte Hauptkreis (\Go{or-4-s20}{§. 20}, 9) mit der Linie (\emph{a}) gemein hat. Dieses wird geschehen, wenn man aus (\emph{a}) und (\emph{b}) eine der Veränderlichen \NFolio{MB2}{138}\(x\), \(y\), \(z\), es sei \(y\), eliminirt. Denn hiermit findet sich eine homogene Gleichung des dritten Grades zwischen \(x\) und \(z\), d. i. eine Gleichung des dritten Grades für das Verhältniss \(x:z\), und die drei hieraus folgenden Werthe dieses Verhältnisses, verbunden mit den damit aus (\emph{b}) fliessenden Werthen des Verhältnisses \(y:z\), werden uns die drei gesuchten Puncte kennen lehren.

Es folgt aber aus (\emph{a}) und (\emph{b}) nach Elimination von \(y\):
\[x^{3}=0.\]

Die drei gesuchten Werthe des Verhältnisses \(x:z\) sind demnach einander gleich, jeder gleich \(0\); die drei hiermit aus (\emph{b}) folgenden Werthe des Verhältnisses \(y:z\) sind daher ebenfalls einander gleich, jeder gleich \(i:-f\). Die drei gemeinsamen Puncte von (\emph{a}) und (\emph{b}) sind daher mit einander identisch, jeder \(\equiv iB-fC\), als worauf sich der allgemeine Ausdruck \(xA+yB+zC\) mit den gefundenen Werthen der Verhältnisse \(x:y:z\) reducirt; d. h. der Hauptkreis (\emph{b}) berührt die Curve (\emph{a}) in einem in den Fundamentalkreis \(BC\) fallenden und daher mit den zwei vorausgesetzten Wendepuncten \(B\) und \(C\) in einem Hauptkreise liegenden dritten Wendepuncte \(\equiv iB-fC\).

\SecKey{4-s31}§. 31. Beziehen wir jetzt die Puncte der Kugelfläche, statt auf \(A\), \(B\), \(C\), auf irgend drei andere nicht in einem Hauptkreise liegende Puncte der Fläche \(A_1\), \(B_1\), \(C_1\). Alsdann sind, wenn durch
\[xA+yB+zC\text{ und }tA_1+uB_1+vC_1\]
stets ein und derselbe Punct ausgedrückt wird, die Grössen \(x\), \(y\), \(z\), und folglich auch das Aggregat \(mx+fy+iz\), welches man gleich \(w\) setze, homogene Functionen des ersten Grades von \(t\), \(u\), \(v\), und dieses dergestalt, dass die Functionen \(x\), \(y\), \(z\), \(w\), der Reihe nach gleich Null gesetzt, die Gleichungen der Hauptkreise \(BC\), \(CA\), \(AB\), (\emph{b}) in Bezug auf \(A_1\), \(B_1\), \(C_1\) als Fundamentalpuncte vorstellen (\Go{or-4-s20}{§. 20}, 10). Nun waren im vorigen Paragraph \(CA\), \(AB\), (\emph{b}) die Tangenten der Curve in ihren drei Wendepuncten, und \(BC\) war der Hauptkreis, in welchem diese drei Puncte selbst liegen. Dieses und die Gleichung (\emph{a}) berücksichtigend, ziehen wir daher den Schluss:

\emph{Bedeuten \(x\), \(y\), \(z\), \(w\) homogene Functionen des ersten Grades der drei Veränderlichen im Ausdrucke eines Punctes, und sind bei einer sphärischen Linie der dritten Ordnung, welche drei Wendepuncte hat,}
\[y=0,\quad z=0,\quad w=0\]
\emph{die Gleichungen der in diesen drei Puncten die Curve berührenden Hauptkreise, und}
\[x=0\] \NFolio{MB2}{139}\emph{die Gleichung des Hauptkreises, in welchem die Puncte selbst liegen, so ist das Verhältniss}
\[x^{3}:yzw\]
\emph{von constanter Grösse.}

Das Fundamentaldreieck \(A_1B_1C_1\), auf welches wir zuletzt jeden Punct der Kugelfläche bezogen und durch \(tA_1+uB_1+vC_1\) ausdrückten, wollen wir nun der schon gedachten Kugelfläche\Sic{32} wegen so gelegt annehmen, dass die Seiten des Dreiecks mit den die Curve in den drei Wendepuncten berührenden Hauptkreisen zusammenfallen. Die Gleichungen dieser drei Kreise sind alsdann:
\[t=0,\quad u=0,\quad v=0,\]
und es wird folglich, wenn wir noch die Gleichung des Hauptkreises, welcher die drei Wendepuncte enthält,
\[\frac{t}{a}+\frac{u}{b}+\frac{v}{c}=0\]
schreiben, und \(d\) eine Constante bedeuten lassen,
\[\left(\frac{t}{a}+\frac{u}{b}+\frac{v}{c}\right)^{3}=dtuv\]
die allgemeine Gleichung der Curve.

Endlich wollen wir zu mehrerer Vereinfachung der nachfolgenden Rechnungen statt \(t\), \(u\), \(v\) andere Veränderliche einführen, welche wiederum \(x\), \(y\), \(z\) heissen mögen, so dass
\[t=ax,\quad u=by,\quad v=cz.\]
Hiernach, und wenn wir noch
\[abcd=e\]
setzen, ist
\[\EqKey{or-eq-533-1}(x+y+z)^{3}=exyz\tag{1}\]
in Verbindung mit dem Ausdrucke
\[\EqKey{or-eq-533-2}axA+byB+czC\tag{2}\]
(wo bei \(A\), \(B\), \(C\) die jetzt nicht mehr nöthigen Indices weggelassen worden) die allgemeine Gleichung einer Linie der dritten Ordnung, welche drei Wendepuncte hat und in diesen von den Seiten des Fundamentaldreiecks berührt wird.

Letzteres erhellt auch ganz leicht aus der Gleichung \Go{or-eq-533-1}{(1)} der Curve selbst. Denn für die Puncte, welche der Fundamentalkreis \(BC\) mit der Curve gemein hat, ist
\[x=0.\] \NFolio{MB2}{140}Hiermit reducirt sich die Gleichung auf
\[(y+z)^{3}=0\]
und gibt auf solche Weise drei nächstfolgende Puncte, für deren jeden
\[x=0\text{ und }z=-y\]
ist, also einen Wendepunct, welcher \(BC\) zur Tangente hat, zu erkennen. Der Ausdruck desselben ist
\[bB-cC,\]
als in welchen sich der allgemeine Ausdruck \Go{or-eq-533-2}{(2)} mit den Gleichungen
\[x=0\text{ und }z=-y\]
zusammenzieht. Und da mit denselben zwei Gleichungen auch der Gleichung
\[\EqKey{or-eq-534-3}x+y+z=0\tag{3}\]
Genüge geschieht, so ist dieser Wendepunct zugleich in dem durch \Go{or-eq-534-3}{(3)} dargestellten Hauptkreise enthalten. --- Auf analoge Weise zeigt sich, dass
\[cC-aA\text{ und }aA-bB\]
die Wendepuncte sind, in denen die Curve von \(CA\) und \(AB\) berührt wird, und dass jeder von ihnen gleichfalls im Hauptkreise \Go{or-eq-534-3}{(3)} liegt, dass folglich \Go{or-eq-534-3}{(3)} die Gleichung des Wendekreises ist.

\SecKey{4-s32}§. 32. Mit derselben Leichtigkeit lassen sich nun auch die übrigen in \Go{or-4-s28}{§. 28} entwickelten Eigenschaften der Curve aus der symmetrischen Gleichung \Go{or-eq-533-1}{(1)} ableiten. Um dieses zu zeigen, bemerken wir zunächst, dass in dieser Gleichung die drei Veränderlichen \(x\), \(y\), \(z\) beliebig mit einander vertauscht werden können, und dass folglich, wenn
\[ax'A+by'B+cz'C\]
ein Punct der Curve ist, auch
\[ax'A+bz'B+cy'C\]
ein solcher sein muss. Man nenne ersteren Punct \(P'\), letzteren \(P''\), und setze daher
\[\begin{aligned} p'P'&=ax'A+by'B+cz'C, \\ p''P''&=ax'A+bz'B+cy'C. \end{aligned}\]

Hieraus folgt
\[\begin{aligned} p'P'-p''P''&=(y'-z')(bB-cC), \\ p'P'+p''P''&=2ax'A+(y'+z')(bB+cC), \end{aligned}\] \NFolio{MB2}{141}und daher, wenn man noch
\[bB-cC=fF,\quad bB+cC=iI\]
und
\[2ax'A+(y'+z')iI=qQ\]
setzt, wo mithin \(F\) den in \(BC\) liegenden Wendepunct und \(I\) einen anderen bestimmten Punct dieses Fundamentalkreises bezeichnet:
\[\begin{aligned} p'P'-p''P''&=(y'-z')fF, \\ p'P'+p''P''&=qQ. \end{aligned}\]

Hieraus ist aber, wie in \Go{or-4-s22}{§. 22}, zu schliessen, dass jede durch einen Wendepunct \(F\) gehende Sehne \(P'P''\) in \(F\) und in ihrem Durchschnitte \(Q\) mit einem Hauptkreise \(AI\) von bestimmter Lage harmonisch getheilt wird. Dieser Hauptkreis, die Polare des Wendepunctes \(F\), geht (übereinstimmend mit \Go{or-4-s28}{§. 28}, 2) durch den Durchschnitt \(A\) der Tangenten \(CA\), \(AB\) in den beiden anderen Wendepuncten und trifft die an \(F\) gelegte Tangente \(BC\) in \(I\), welches daher der dem \(F\) conjugirte Punct ist. Auch ersieht man noch aus den Ausdrücken für \(F\) und \(I\) durch \(B\), \(C\), dass \(BC\) in \(F\) und \(I\) harmonisch geschnitten wird (\Go{or-4-s29}{§. 29}).

Analoges gilt in Bezug auf die beiden anderen Wendepuncte und die ihnen conjugirten Puncte. Werden daher, wie in \Go{or-fig-MB2_133.14}{Fig. 14}, worin die Buchstaben \(A\), \(B\), \(C\), \(F\), \(I\) die jetzt ihnen beigelegte Bedeutung haben, die beiden anderen Wendepuncte mit \(G\), \(H\) und die ihnen conjugirten Puncte mit \(K\), \(L\) bezeichnet, so hat man vollständig:
\[\EqKey{or-eq-538-4}\left\{\begin{aligned} fF&=bB-cC, & gG&=cC-aA, & hH&=aA-bB, \\ iI&=bB+cC, & kK&=cC+aA, & lL&=aA+bB. \end{aligned}\right.\tag{4}\]

Es folgt hieraus weiter
\[fF+gG+hH=0,\]
d. h. die drei Wendepuncte liegen in einem Hauptkreise; so wie
\[lL-kK=fF,\quad iI-lL=gG,\quad kK-iI=hH,\]
d. h. die conjugirten Puncte zweier Wendepuncte liegen mit dem dritten Wendepuncte in einem Hauptkreise (\Go{or-4-s28}{§. 28}, 4).

Setzt man ferner
\[\EqKey{or-eq-540-5}aA+bB+cC=vV,\tag{5}\]
so wird
\[\EqKey{or-eq-540-6}vV=aA+iI=bB+kK=cC+lL,\tag{6}\]
d. h. die drei Polaren \(AI\), \(BK\), \(CL\) haben einen Punct \(V\), den Centralpunct der Curve (\Go{or-4-s28}{§. 28}, 3), gemein, dessen Ausdruck daher
\[aA+bB+cC\]
ist.

\NFolio{MB2}{142}Die Gleichungen der drei Polaren sind
\[y=z,\quad z=x,\quad x=y.\]

Denn mit \(y=z\) z. B. verwandelt sich der allgemeine Ausdruck \Go{or-eq-533-2}{(2)} eines Punctes der Kugelfläche in
\[axA+z(bB+cC),\]
d. i. in den allgemeinen Ausdruck eines Punctes, welcher mit \(A\) und \(bB+cC\) oder \(I\) in einem Hauptkreise liegt. --- Uebrigens folgt auch unmittelbar aus diesen Gleichungen, dass die drei Polaren einen Punct gemeinsam haben. Denn es geschieht diesen Gleichungen zugleich Genüge, wenn man
\[x=y=z\]
setzt. Hiermit aber reducirt sich der allgemeine Ausdruck \Go{or-eq-533-2}{(2)} auf
\[aA+bB+cC.\]

Was noch die in der \Go{or-fig-MB2_133.14}{Figur 14} mit \(S\), \(T\), \(U\) bezeichneten Puncte anlangt, so hat man in Folge der Gleichungen \Go{or-eq-538-4}{(4)}:
\[gG+hH=cC-bB,\]
mithin
\[bB+gG=cC-hH,\]
\(\equiv\) dem gemeinschaftlichen Puncte \(S\) der Hauptkreise \(BG\) und \(CH\) und wenn man daher für \(gG\) oder \(hH\) aus \Go{or-eq-538-4}{(4)} ihre Werthe setzt,
\[S\equiv bB+cC-aA,\]
und eben so
\[T\equiv cC+aA-bB,\quad U\equiv aA+bB-cC.\]

Weil sich diese Ausdrücke mit neuer Anwendung von \Go{or-eq-538-4}{(4)} auf
\[S\equiv iI-aA,\quad T\equiv kK-bB,\quad U\equiv lL-cC\]
reduciren, so liegen \(S\), \(T\), \(U\) in den Polaren \(AI\), \(BK\), \(CL\) (\Go{or-4-s29}{§. 29}).

Noch folgt aus letzteren Ausdrücken, in Verbindung mit \Go{or-eq-540-6}{(6)}, dass
\[AISV,\quad BKTV,\quad CLUV\]
drei Systeme harmonischer Puncte sind.

\Sp{Anmerkung}. Bei der jetzt angestellten Entwickelung von Eigenschaften der durch die Gleichung des dritten Grades \Go{or-eq-533-1}{(1)} ausgedrückten Curve wurde von dieser Gleichung nichts anderes, als ihre symmetrische Beschaffenheit oder der Umstand in Betracht gezogen, dass in ihr die drei Veränderlichen \(x\), \(y\), \(z\) beliebig mit einander vertauscht werden können. Dieselben Eigenschaften müssen folglich auch der durch irgend eine andere Gleichung des dritten Grades in Verbindung mit dem Ausdrucke \Go{or-eq-533-2}{(2)} bestimmten Curve zukommen, dafern nur die Gleichung bei gegenseitiger Vertauschung von \(x\), \(y\), \(z\) unverändert bleibt, wie etwa die Gleichung
\[x^{3}+y^{3}+z^{3}=0.\]

\NFolio{MB2}{143}Es muss demnach auch hier von den drei in einem Hauptkreise liegenden Puncten \(bB-cC\), \(cC-aA\), \(aA-bB\), die man wie vorhin \(F\), \(G\), \(H\) nenne, jeder derselben, z. B. \(F\), die Eigenschaft besitzen, dass der geometrische Ort des vierten harmonischen Punctes zu den zwei Endpuncten \(P'\), \(P''\) einer dem \(F\) begegnenden Sehne und zu \(F\) ein Hauptkreis ist; es müssen der sonach dem \(F\) zugehörige Hauptkreis oder die Polare von \(F\), wie wir ihn vorhin nannten, und die Polaren von \(G\) und \(H\) sich in einem Puncte \(\equiv aA+bB+cC\) schneiden; u. s. w.

Dabei sind \(F\), \(G\), \(H\) hier gleichfalls die drei Wendepuncte der Curve. Denn für \(F\) oder \(bB-cC\) sind in dem allgemeinen Ausdrucke \Go{or-eq-533-2}{(2)} die Veränderlichen \(x=0\) und \(z=-y\). Wird aber in einer nach \(x\), \(y\), \(z\) symmetrischen Gleichung des dritten Grades \(x=0\) gesetzt, so erhält man eine nach \(y\) und \(z\) symmetrische Gleichung desselben Grades, also eine Gleichung von der Form
\[i(y^{3}+z^{3})+k(y^{2}z+yz^{2})=0,\]
und dieser geschieht Genüge für \(z=-y\). Mithin ist \(F\) ein Curvenpunct. Ist nun \(P'\) ein dem \(F\) unendlich naher Curvenpunct, und schneidet ein durch \(F\) und \(P'\) gelegter Hauptkreis die Curve nochmals in \(P''\) und die Polare von \(F\) in \(Q\), so sind \(P'\), \(P''\), \(F\), \(Q\) vier harmonische Puncte, und es muss nach der Natur der harmonischen Theilung, und weil \(P'\) dem \(F\) unendlich nahe ist, \(F\) unendlich nahe der Mitte zwischen \(P'\) und \(P''\) liegen. Es sind folglich \(P'\), \(F\), \(P''\) drei nächstfolgende in einem Hauptkreise liegende Curvenpuncte, und mithin \(F\) ein Wendepunct. --- Auf gleiche Art wird dasselbe für \(G\) und \(H\) bewiesen.

Die jetzigen \(F\), \(G\), \(H\) sind demnach mit den vorhin eben so bezeichneten Puncten identisch, also auch die jetzigen drei Polaren mit den vorigen, und der jetzige Durchschnitt der drei Polaren mit dem vorhin so genannten Centralpuncte. Nur darin findet ein Unterschied statt, dass bei einer Curve, welche durch eine von \Go{or-eq-533-1}{(1)} verschiedene symmetrische Gleichung des dritten Grades dargestellt wird, die drei Hauptkreise \(BC\), \(CA\), \(AB\), obschon sie ebenfalls durch die drei Wendepuncte gehen, die Curve nicht in diesen Puncten berühren.

Dass \(F\), \(G\), \(H\) stets die drei Wendepuncte sind, kann übrigens auch aus dem leicht zu beweisenden Satze gefolgert werden, dass, wenn \(F\) keiner der Wendepuncte, sondern irgend ein anderer Punct einer Linie der dritten Ordnung ist, der geometrische Ort des wie vorhin aus \(F\) zu bestimmenden Punctes \(Q\) eine Linie der zweiten Ordnung, nicht mehr eine Linie der ersten Ordnung ist.

\SecKey{4-s33}§. 33. Der allgemeine Ausdruck \Go{or-eq-533-2}{(2)} eines Punctes geht in den Ausdruck \Go{or-eq-540-5}{(5)} des Centralpunctes \(V\) über für
\[x=y=z.\]
Letzterer wird daher ein Punct der Curve selbst sein, wenn ihre Gleichung \Go{or-eq-533-1}{(1)}, sobald man \(x=y=z\) setzt, befriedigt wird. Wie man augenblicklich wahrnimmt, geschieht dies nur dann, wenn die Constante
\[e=3^{3}\]
ist. Die Gleichung lässt sich alsdann schreiben
\[\EqKey{or-eq-551-7}[\frac{1}{3}(x+y+z)]^{3}=xyz\text{ oder }\frac{1}{3}(x+y+z)=\sqrt[3]{xyz}\tag{7}\] \NFolio{MB2}{144}und drückt somit aus, dass das arithmetische und das geometrische Mitttel\Sic{33} zwischen \(x\), \(y\), \(z\) einander gleich sind, --- während die allgemeinere Gleichung \Go{or-eq-533-1}{(1)} zu erkennen giebt, dass diese beiden Mittel überhaupt in einem constanten Verhältnisse, gleich \(\sqrt[3]{e}:3\), zu einander stehen.

Es lässt sich aber in jenem speciellen Falle der Gleichung noch eine andere merkwürdige Form geben. Man setze zu dem Ende
\[x=p^{3},\quad y=q^{3},\quad z=r^{3}.\]
Hierdurch wird die Gleichung \Go{or-eq-551-7}{(7)}
\[\EqKey{or-eq-552-8}p^{3}+q^{3}+r^{3}-3pqr=0,\tag{8}\]
und der Ausdruck \Go{or-eq-533-2}{(2)}, auf welchen sie zu beziehen ist,
\[\EqKey{or-eq-552-9}ap^{3}A+bq^{3}B+cr^{3}C.\tag{9}\]

Es ist aber
\[\EqKey{or-eq-553-10}p^{3}+q^{3}-(p+q)^{3}+3pq(p+q)=0,\tag{10}\]
und es geschieht daher der Gleichung \Go{or-eq-552-8}{(8)} Genüge, wenn man
\[r=-(p+q)\]
setzt. Mithin ist \(p+q+r\) ein Factor der linken Seite von \Go{or-eq-552-8}{(8)}, und man kann folglich die Gleichung \Go{or-eq-551-7}{(7)} als das Ergebniss der Rationalisirung von
\[p+q+r=0,\]
d. i. von
\[\EqKey{or-eq-553-11}\sqrt[3]{x}+\sqrt[3]{y}+\sqrt[3]{z}=0,\tag{11}\]
ansehen. Diese letztere Gleichung, verbunden mit dem Ausdrucke \Go{or-eq-533-2}{(2)}, müsste daher die Curve, bei welcher \(e=27\) ist, ebenfalls darstellen. Allein merkwürdiger Weise ist alsdann der Centralpunct nicht mehr ein zur Curve gehöriger Punct, indem der Gleichung \Go{or-eq-553-11}{(11)} durch \(x=y=z\) nicht mehr Genüge geschieht, wenigstens so lange nicht, als man von den Cubikwurzeln aus \(x\), \(y\), \(z\) bloss die reellen Werthe berücksichtigt. Der Grund hiervon kann kein anderer sein, als dass bei der gedachten Rationalisirung zu \(p+q+r\) ein Factor hinzutritt, welcher eben jenen Punct ausdrückt.

In der That hat man eben so, wie \Go{or-eq-553-10}{(10)}, die folgende identische Gleichung
\[(p+q)^{3}+r^{3}-(p+q+r)^{3}+3(p+q+r)(p+q)r=0.\]
Addirt man hierzu die Gleichung \Go{or-eq-553-10}{(10)}, so kommt
\[\begin{aligned} p^{3}+q^{3}+r^{3}-3pqr-(p+q+r)[&(p+q+r)^{2} \\ &-3(qr+rp+pq)]=0. \end{aligned}\]
Hiermit aber reducirt sich die Curvengleichung \Go{or-eq-552-8}{(8)} auf
\[\EqKey{or-eq-554-12}(p+q+r)[(q-r)^{2}+(r-p)^{2}+(p-q)^{2}]=0.\tag{12}\]

\NFolio{MB2}{145}Auf solche Weise ist die linke Seite von \Go{or-eq-552-8}{(8)} in zwei Factoren zerlegt, von denen der eingeklammerte nur dann Null wird, wenn
\[p=q=r\]
und folglich
\[x=y=z\]
ist, d. h. für den Centralpunct \(V\); und es muss folglich der andere Factor \(p+q+r\), wenn man ihn null setzt, alle übrigen Puncte der Curve geben.

Um noch zu zeigen, dass \(V\) ein isolirter Punct der Curve ist, setze man die Exponenten der Verhältnisse \(p:r\) und \(q:r\) resp. gleich \(t\) und \(u\), wodurch die homogene Gleichung \Go{or-eq-554-12}{(12)} sich verwandelt in
\[\EqKey{or-eq-556-12S}(1+t+u)[(1-t)^{2}+(1-u)^{2}+(t-u)^{2}]=0.\tag{12*}\]
Für \(V\) ist alsdann jede der beiden Grössen \(t\) und \(u\) gleich \(1\); für jeden anderen Punct der Kugelfläche, welcher dem \(V\) sehr nahe liegt, sind folglich \(t\) und \(u\) sehr nahe gleich \(1\). Man sieht aber augenblicklich, dass mit Werthen von \(t\) und \(u\), welche von \(1\) sehr wenig unterschieden sind, die Gleichung \Go{or-eq-556-12S}{(12*)} nicht befriedigt wird, und dass daher kein in unmittelbarer Nähe von \(V\) liegender Punct der Curve angehören kann.

Die Gleichung \Go{or-eq-554-12}{(12)} in Verbindung mit dem Ausdrucke \Go{or-eq-552-9}{(9)}, oder \Go{or-eq-551-7}{(7)} in Verbindung mit \Go{or-eq-533-2}{(2)}, gehört demnach einer Linie der dritten Ordnung an, welche einen isolirten Punct hat. Von \Go{or-eq-551-7}{(7)} aber unterscheidet sich die noch einfachere Gleichung \Go{or-eq-553-11}{(11)} bloss dadurch, dass der isolirte Punct in ihr nicht mit begriffen ist.

\SecKey{4-s34}§. 34. Die im vorigen Paragraph angestellte Betrachtung des speciellen Falles, dass in der allgemeinen Gleichung \Go{or-eq-533-1}{(1)} die Constante \(e\) den Werth \(3^{3}\) hat, kann uns zur Erforschung der Natur der durch \Go{or-eq-533-1}{(1)} selbst ausgedrückten Curven von Nutzen sein. In der That wird diese Gleichung durch Einführung von \(p\), \(q\), \(r\) statt \(x\), \(y\), \(z\)
\[\EqKey{or-eq-558-1S}p^{3}+q^{3}+r^{3}=\sqrt[3]{e}.pqr,\tag{1*}\]
oder, wenn wir
\[\sqrt[3]{e}=3+f\]
setzen,
\[p^{3}+q^{3}+r^{3}-3pqr=fpqr,\]
wofür nach \Go{or-4-s33}{§. 33} auch geschrieben werden kann
\[f=\frac{p+q+r}{2pqr}[(q-r)^{2}+(r-p)^{2}+(p-q)^{2}],\] \NFolio{MB2}{146}oder mit Anwendung der Exponenten \(t\) und \(u\)
\[f=\frac{1+t+u}{2tu}[(1-t)^{2}+(1-u)^{2}+(t-u)^{2}].\]

Betrachten wir nun die Constante \(f\) zunächst als eine durch diese Gleichung bestimmte Function der Veränderlichen \(t\) und \(u\), so ist, so lange \(t\) sowohl, als \(u\), positiv ist, auch \(f\) positiv, den Fall ausgenommen, wo \(t=1\) und \(u=1\), und wo \(f=0\) wird. Mithin ist \(f\) für
\[t=u=1,\]
d. i. für
\[p=q=r,\]
ein Minimum, gleich Null. Es wird daher auch die Grösse \(\sqrt[3]{e}\), gleich \(3+f\), wenn wir sie als eine durch \Go{or-eq-558-1S}{(1*)} bestimmte Function der Verhältnisse \(p:q:r\), oder als eine durch \Go{or-eq-533-1}{(1)}, d. i. durch
\[\sqrt[3]{e}=\frac{x+y+z}{\sqrt[3]{xyz}}\]
bestimmte Function der Verhältnisse \(x:y:z\) betrachten, im ersteren Falle für \(p=q=r\), im letzteren für \(x=y=z\) ein Minimum, gleich \(3\), sein. Es wird folglich, wenn wir noch
\[\sqrt[3]{e}=3:g\]
setzen, die Function
\[\EqKey{or-eq-559-13}g=\frac{\sqrt[3]{xyz}}{\frac{1}{3}(x+y+z)}\tag{13}\]
bei derselben Gleichheit zwischen \(x\), \(y\), \(z\) ein Maximum, gleich \(1\), sein.

\SecKey{4-s35}§. 35. Weil für jeden bestimmten Punct der Kugelfläche, welcher
\[\equiv axA+byB+czC,\]
die zwei Verhältnisse \(x:y:z\) bestimmte Werthe haben, so wird jedem bestimmten Puncte der Fläche ein bestimmter Werth der Function \(g\) im vorigen Paragraph, und nicht mehr als einer, zugehören, und alle Puncte, für welche \(g\) einen und denselben Werth gleich \(g'\) hat, werden eine Linie der dritten Ordnung bilden, von welcher die Zahl \(g'\) die \Sp{Charakteristik} heissen mag, und deren Gleichung
\[\frac{\sqrt[3]{xyz}}{\frac{1}{3}(x+y+z)}=g'\]
ist. Indem wir daher dem \(g\) nach und nach alle möglichen constanten Werthe beilegen, wird sich die \emph{ganze} Kugelfläche mit Linien \NFolio{MB2}{147}der dritten Ordnung überziehen, deren jede die Puncte \(F\), \(G\), \(H\) oder \(bB-cC\), u. s. w. zu Wendepuncten hat und daselbst von den Fundamentalkreisen \(BC\), \(CA\), \(AB\) berührt wird. Ausser den drei Wendepuncten werden aber keine zwei dieser Curven einen Punct mit einander gemein haben, indem sonst die Function \(g\) für dieselben Werthe der Verhältnisse \(x:y\) und \(y:z\) verschiedene Werthe haben müsste.

Um nun den Lauf dieser die Kugelfläche bedeckenden Linien und damit die Form, welche die durch \Go{or-eq-559-13}{(13)} ausgedrückte Linie für irgend einen gegebenen Werth von \(g\) hat, näher kennen zu lernen, haben wir uns vorher eine ungefähre Kenntniss des Werthes zu verschaffen, welcher der Function \(g\) für jeden Punct der Fläche einzeln zukommt. Werde deshalb, wie in \Go{or-4-s29}{§. 29}, angenommen, dass die drei Fundamentalpuncte \(A\), \(B\), \(C\) in einerlei Hälfte der durch den Wendekreis \(FGH\) getheilten Kugelfläche liegen. Indem wir uns den Wendekreis horizontal denken, wollen wir die Hälfte, welche \(A\), \(B\), \(C\) enthält, als die obere betrachten.

Jede der beiden Hälften wird durch die drei Fundamentalkreise in vier Dreiecke und drei Vierecke zerlegt. Angenommen, dass in den oberen Hälften dieser Kreise ihre Durchschnitte mit einander und mit dem Wendekreise in den Ordnungen
\[F'BCF,\quad G'CAG,\quad H'ABH\]
auf einander folgen (vergl. \Go{or-fig-MB2_147.16}{Fig. 16}), so sind die sieben Felder der oberen Halbkugel
\[\begin{gathered} ABC,\quad AGH', \\ BHF',\quad CFG', \\ BCG'H,\quad CAH'F,\quad ABF'G; \end{gathered}\]
woraus die sieben Felder der unteren Halbkugel sich ergeben, wenn man die nicht accentuirten Buchstaben mit den gleichnamigen accentuirten, und umgekehrt, vertauscht.

Nun folgt aus
\[F\equiv bB-cC\]
(\Go{or-4-s32}{§. 32}) nach \Go{or-4-s20}{§. 20}, 5:
\[\begin{aligned} c:b&=-\sin BF:\sin FC, \\ &=\sin FB:\sin FC. \end{aligned}\]

\Figs{\OneFig{MB2_147.16}{16}}
Ersichtlich aber haben unter der gemachten Voraussetzung, dass \(A\), \(B\), \(C\) auf einerlei Seite des Wendekreises liegen, die Sinus der \NFolio{MB2}{148}nach einerlei Sinne zu rechnenden Bögen \(FB\) und \(FC\) einerlei Zeichen, folglich auch \(b\) und \(c\); und gleicher Weise ergibt sich, dass auch \(a\) mit \(b\) und \(c\) einerlei Zeichen hat.

Setzen wir noch, dass das gemeinschaftliche Zeichen von \(a\), \(b\), \(c\) das positive ist, und dass daher die Zeichen von \(ax\), \(by\), \(cz\) resp. einerlei mit denen von \(x\), \(y\), \(z\) sind. Erstere drei Grössen können aber (\Go{or-4-s20}{§. 20}, 6) als die Coordinaten des durch \(axA+byB+czC\) ausgedrückten Punctes betrachtet werden, wenn man als positiv gerichtete Axen derselben die vom Mittelpuncte der Kugel aus nach \(A\), \(B\), \(C\) gezogenen Geraden nimmt. Hiernach ist die Coordinate \(ax\), folglich auch \(x\) selbst, Null, positiv oder negativ, jenachdem der Punct \(axA+byC\Sic{34}+czC\) entweder im Fundamentalkreise \(BC\), oder mit \(A\) auf einer und derselben Seite dieses Kreises, oder auf der entgegengesetzten Seite liegt. Analoges gilt für \(y\) und \(z\) in Bezug auf die Fundamentalkreise \(CA\) und \(AB\). Endlich ist die Summe \(x+y+z\) Null für alle Puncte des Wendekreises \(FGH\) (\Go{or-4-s31}{§. 31}, 3), positiv für \(A\), \(B\), \(C\) einzeln und daher auch für alle Puncte der oberen Halbkugelfläche, negativ für alle Puncte der unteren.

Mit Rücksicht auf die Gleichung \Go{or-eq-559-13}{(13)} folgt hieraus weiter, dass die Function \(g\) für jeden Punct eines der drei Fundamentalkreise Null, und für jeden Punct des Wendekreises unendlich gross ist; doch sind hiervon die Durchschnitte des letzteren Kreises mit den drei ersteren oder die Wendepuncte auszunehmen, für welche \(g\) jeden beliebigen Werth haben kann. Da ferner beim Durchgange durch einen dieser vier Kreise, dafern er nicht durch einen Wendepunct geschieht, immer nur eine der vier Grössen \(x\), \(y\), \(z\), \(x+y+z\), und folglich auch \(g\), das Zeichen wechselt, so hat für je zwei der vierzehn von den vier Kreisen gebildeten Felder, welche eine Seite gemein haben, die Function \(g\) entgegengesetzte Zeichen. Nun ist nach dem Obigen für jeden innerhalb des Dreiecks \(ABC\) gelegenen Punct jede der vier Grössen \(x\), \(\ldots\), also auch \(g\), positiv. Mithin ist, wie der erste Blick auf die Figur lehrt, für jeden innerhalb eines der Dreiecke (Vierecke) liegenden Punct die Function \(g\) positiv (negativ). Nächstdem hat \(g\) innerhalb des Dreiecks \(ABC\), so wie innerhalb des Gegendreiecks \(A'B'C'\), seinen grössten Werth gleich \(1\) für \(x=y=z\) (\Go{or-4-s34}{§. 34}), d. i. im Centralpuncte, und nimmt von da nach allen Seiten bis zum Perimeter des Dreiecks bis auf Null ab. In den übrigen Drei- und Vierecken hat weder ein Maximum, noch ein Minimum statt. Im Dreiecke \(AGH'\) wächst \(g\) von den Seiten \(AG\) und \(AH'\) an, wo es Null ist, ins Positive, bis es in \(GH'\) unendlich gross wird; im Vierecke \(FCAH'\) wächst \(g\) von den Seiten \NFolio{MB2}{149}\(FC\), \(CA\), \(AH'\), wo es Null ist, ins Negative und wird in \(H'F\) unendlich gross; u. s. w.

\SecKey{4-s36}§. 36. Nach diesen Erörterungen über die Werthe, welche die Function \(g\) für die verschiedenen Puncte der Kugelfläche hat, haben wir uns von der Curve, welche die einem bestimmten Werthe von \(g\) zugehörigen Puncte in sich fasst, und von welcher wir bereits wissen, dass sie die Durchschnitte des Wendekreises mit den Fundamentalkreisen zu Wendepuncten hat und daselbst von den Fundamentalkreisen berührt wird, folgende Vorstellung zu machen.

Für einen bestimmten positiven (negativen) Werth von \(g\) windet sich die Curve schlangenförmig durch die abwechselnd an der oberen und unteren Seite des Wendekreises liegenden sechs Dreiecke (Vierecke) und schliesst sich bei ihren sechs Durchgängen durch den Wendekreis den in die Fundamentalkreise fallenden Seiten der Drei- oder Vierecke an. Ueberhaupt nähert sie sich diesen Seiten desto mehr, je kleiner \(g\) seinem absoluten Werthe nach ist; sie nähert sich dagegen desto mehr dem Wendekreise, je grösser der absolute Werth von \(g\) ist, und fällt für ein unendlich grosses \(g\) mit dem Wendekreise zusammen.

Für einen Werth von \(g\), welcher positiv und kleiner als \(1\) ist, treten zu der einfachen durch die sechs Dreiecke am Wendekreise fortgehenden Curve noch zwei isolirte innerhalb der Dreiecke \(ABC\) und \(A'B'C'\) begriffene und die in ihnen liegenden Centralpuncte \(V\) und \(V'\) umschliessende Curven, als Zwillingscurve, hinzu. Je mehr dieses positive \(g\) an \(1\) heranwächst, desto mehr verengern sich die zwei Curven, bis sie zuletzt für \(g=1\) in \(V\) und \(V'\) verschwinden. Je mehr es hingegen abnimmt, desto mehr nähern sie sich den Perimetern der sie umschliessenden Dreiecke \(ABC\) und \(A'B'C'\).

Für \(g=0\) reducirt sich die ganze Curve auf das System der drei Fundamentalkreise, welches man sich, jenachdem man \(g\) aus dem Positiven, oder aus dem Negativen in Null übergegangen annimmt, entweder als die einfache gebrochene Curve
\[GAH'B'FCG'A'HBF'C'G\]
mit den zwei Dreiecken \(ABC\) und \(A'B'C'\), als Zwillingscurve, --- oder als die einfache gebrochene Curve
\[GABF'C'A'HBCG'A'B'FCAH'B'C'G\]
allein vorzustellen hat. Die erstere einfache Curve bildet mit dem Wendekreise die sechs an ihm liegenden Dreiecke, und die letztere mit demselben Kreise die sechs an ihn grenzenden Vierecke.

\NFolio{MB2}{150}Während also \(g\) von Null an, sei es nach der positiven, oder nach der negativen Seite hin, bis in das Unendliche stetig wächst, verwandelt sich das System der drei Hauptkreise \(BC\), \(CA\), \(AB\) allmählich in den einzigen Hauptkreis \(FGH\), und es hat nach dem Voranstehenden keine Schwierigkeit, den doppelten Weg zu verfolgen, auf welchem diese Umwandlung vor sich geht.

\SecKey{4-s37}§. 37. Die bisher betrachtete Gleichung \Go{or-eq-559-13}{(13)}, oder die damit identische \Go{or-eq-533-1}{(1)} in \Go{or-4-s31}{§. 31}, lässt sich noch als eine sehr einfache Relation zwischen sogenannten Doppelschnittsverhältnissen darstellen. --- Sei \(S\) ein Curvenpunct, für welchen im allgemeinen Ausdrucke \Go{or-eq-533-2}{(2)} die Verhältnisse \(x:y:z\) die speciellen Werthe \(x':y':z'\) haben, und daher
\[sS=ax'A+by'B+cz'C.\]

Hiernach ist der allgemeine Ausdruck eines Punctes, welcher mit \(S\) und \(A\) in einem Hauptkreise liegt,
\[auA+sS=a(u+x')A+by'B+cz'C,\]
wenn es frei steht, dem Verhältnisse von \(u\) zu \(s\) oder \(x'\), u. s. w. jeden beliebigen Werth beizulegen.

Setzt man
\[u=-x',\]
so reducirt sich der Ausdruck auf
\[by'B+cz'C,\]
also auf den Ausdruck eines Punctes, welcher zugleich im Hauptkreise \(BC\) liegt; und es ist daher, wenn man den gemeinsamen Punct der Hauptkreise \(SA\) und \(BC\) mit \(P\) (vergl. \Go{or-fig-MB2_150.17}{Fig. 17}) bezeichnet,
\[P\equiv by'B+cz'C=-ax'A+sS.\]

\Figs{\OneFig{MB2_150.17}{17}}
Ferner ist für jeden Punct \(axA+byB+czC\) der Kugelfläche, welcher zugleich im Wendekreise \(FGH\) liegt (\Go{or-4-s31}{§. 31}),
\[x+y+z=0.\] \NFolio{MB2}{151}Da nun für irgend welchen Punct des Hauptkreises \(SA\) sich \(x:y:z\) wie \(u+x':y':z'\) verhalten, so ist für den gemeinsamen Punct von \(SA\) und \(FGH\), welcher \(T\) heisse,
\[u+x'+y'+z'=0,\]
und folglich
\[T\equiv auA+sS\equiv -a(x'+y'+z')A+sS.\]

Es folgt aber aus dieser Formel für \(T\) und aus der vorhergehenden für \(P\):
\[\begin{aligned} \sin ST:\sin TA&=-a(x'+y'+z'):s, \\ \sin SP:\sin PA&=-ax':s. \end{aligned}\]

In meinem barycentrischen Calcul (\GoV{I}{or-1.2-s183}{§. 183}) habe ich bei vier in einer Geraden liegenden Puncten \(\mathrm{S}\), \(\mathrm{A}\), \(\mathrm{T}\), \(\mathrm{P}\) das Verhältniss zwischen den Verhältnissen, nach welchen die Linie \(\mathrm{SA}\) das eine Mal in \(\mathrm{T}\) und das andere Mal in \(\mathrm{P}\) geschnitten wird, d. i. das Verhältniss
\[\frac{\mathrm{ST}}{\mathrm{TA}}:\frac{\mathrm{SP}}{\mathrm{PA}}\]
durch \((\mathrm{SATP})\) ausgedrückt. Wenn wir daher analoger Weise bei vier in einem Hauptkreise liegenden Puncten \(S\), \(A\), \(T\), \(P\) das Verhältniss
\[\frac{\sin ST}{\sin TA}:\frac{\sin SP}{\sin PA}\]
durch \((SATP)\) ausdrücken, so kommt
\[(SATP)=\frac{x'+y'+z'}{x'}.\]

Eben so findet sich, wenn \(Q\) und \(U\) die Durchschnitte des Hauptkreises \(SB\) mit den Hauptkreisen \(CA\) und \(FGH\), und wenn \(R\) und \(V\) die Durchschnitte von \(SC\) mit \(AB\) und \(FGH\) bezeichnen,
\[(SBUQ)=\frac{x'+y'+z'}{y'}\text{ und }(SCVR)=\frac{x'+y'+z'}{z'}.\]
Hiermit aber verwandelt sich die Gleichung \Go{or-eq-533-1}{(1)} in
\[(SATP)(SBUQ)(SCVR)=e.\]

\SecKey{4-s38}§. 38. Die jetzt erhaltene Gleichung für eine sphärische Linie der dritten Ordnung mit drei Wendepuncten gilt in unveränderter Form auch für jede ebene Linie derselben Ordnung und mit derselben Zahl von Wendepuncten. Denn betrachten wir, wie es immer gestattet ist, die letztere Linie als Centralprojection der ersteren und bezeichnen die den Puncten \(A..F..S\), \(P..T..\) auch der Bedeutung nach entsprechenden Puncte in der Projection mit \(\mathrm{A..F..S}\), \(\mathrm{P..T..}\) \NFolio{MB2}{152}so sind, weil \(S\), \(A\), \(T\), \(P\) in einem Hauptkreise liegen, \(\mathrm{S}\), \(\mathrm{A}\), \(\mathrm{T}\), \(\mathrm{P}\) in gerader Linie, und nach \Go{or-4-s24}{§. 25}\Sic{35}, Anm. ist
\[(SATP)=(\mathrm{SATP}),\quad\text{u. s. w.;}\]
folglich
\[(\mathrm{SATP})(\mathrm{SBUQ})(\mathrm{SCVR})=e.\tag*{[1]}\]

Die hierdurch dargestellte Grundeigenschaft der ebenen Linien dritter Ordnung, welche drei Wendepuncte haben, lässt sich, wenn wir noch, mehrerer Präcision willen, die Gerade, in welcher die Wendepuncte liegen, die Wendelinie, und das von den drei an die Wendepuncte gelegten Tangenten gebildete Dreieck vorzugsweise das Tangentendreieck nennen, folgendergestalt in Worte fassen:

\emph{Das Product aus den drei Doppelverhältnissen, nach welchen die von einem beliebigen Curvenpuncte zu den Ecken des Tangentendreiecks gezogenen geraden Linien (\(\mathrm{SA}\), \(\mathrm{SB}\), \(\mathrm{SC}\)) von der Wendelinie (in \(\mathrm{T}\), \(\mathrm{U}\), \(\mathrm{V}\)) und von den den Ecken gegenüberliegenden Seiten des Dreiecks (in \(\mathrm{P}\), \(\mathrm{Q}\), \(\mathrm{R}\)) geschnitten werden, ist von constanter Grösse (\(=e\)).}

\SecKey{4-s39}§. 39. Die Gleichung [1] für eine Linie der dritten Ordnung mit drei Wendepuncten gewinnt für den Fall, wenn die Ebene, auf welche man die sphärische Linie projicirt, parallel mit dem Wendekreise angenommen wird, eine besonders einfache Gestalt. Weil nämlich alsdann die Wendelinie und folglich auch die in ihr enthaltenen Puncte \(\mathrm{T}\), \(\mathrm{U}\), \(\mathrm{V}\) unendlich entfernt sind, so wird das Verhältniss
\[\mathrm{ST}:\mathrm{TA}=-1,\]
und damit das Doppelverhältniss
\[(\mathrm{SATP})=\frac{\mathrm{ST}}{\mathrm{TA}}:\frac{\mathrm{SP}}{\mathrm{PA}}=-\frac{\mathrm{PA}}{\mathrm{SP}}=\frac{\mathrm{PA}}{\mathrm{PS}}\]
gleich dem Verhältniss der Dreiecksflächen \(\frac{\mathrm{ABC}}{\mathrm{SBC}}\), und eben so
\[(\mathrm{SBUQ})=\frac{\mathrm{BCA}}{\mathrm{SCA}},\quad (\mathrm{SCVR})=\frac{\mathrm{CAB}}{\mathrm{SAB}};\]
wobei noch zu erinnern, dass je zwei dieser Flächen mit einerlei oder entgegengesetzten Zeichen zu nehmen sind, jenachdem der durch die Aufeinanderfolge der Ecken eines Dreiecks ausgedrückte Sinn, nach welchem man sich den Perimeter desselben beschrieben zu denken hat, bei beiden Flächen der nämliche, oder der eine dem anderen entgegengesetzt ist. Hiernach ist
\[\mathrm{ABC}=\mathrm{BCA}=\mathrm{CAB}=-\mathrm{CBA}=-\mathrm{ACB}=-\mathrm{BAC};\] \NFolio{MB2}{153}es haben ferner, wenn \(\mathrm{S}\) innerhalb des Perimeters von \(\mathrm{ABC}\) liegt, die Flächen \(\mathrm{ABC}\) und \(\mathrm{SBC}\) einerlei Zeichen, u. s. w.

Die Gleichung [1] geht auf solche Weise über in
\[\frac{\mathrm{ABC}^{3}}{\mathrm{SBC}.\mathrm{SCA}.\mathrm{SAB}}=e,\]
oder, wenn wir statt \(e\) die Charakteristik \(g\) (\Go{or-4-s35}{§. 35}) gebrauchen, in
\[\frac{3\sqrt[3]{\mathrm{SBC}.\mathrm{SCA}.\mathrm{SAB}}}{\mathrm{ABC}}=g.\tag*{[2]}\]

Es ist demnach bei einer Linie der dritten Ordnung mit drei Wendepuncten, wenn diese unendlich entfernt liegen, das Product aus den Flächen der drei Dreiecke, welche einen Punct \(\mathrm{S}\) der Curve zur gemeinschaftlichen Ecke und die Seiten des von den drei (jetzt asymptotischen) Tangenten in den Wendepuncten gebildeten Dreiecks \(\mathrm{ABC}\) zu gegenüberliegenden Seiten haben, von constanter Grösse. \emph{Es ist folglich auch,} ähnlicherweise wie bei einer Hyperbel der zweiten Ordnung, \emph{das Product aus den Abständen eines Curvenpunctes von den drei Asymptoten von constanter Grösse.}

\SecKey{4-s40}§. 40. Die in \Go{or-4-s35}{§. 35} und \Go{or-4-s36}{§. 36} in Bezug auf die Curvengleichung \Go{or-eq-559-13}{(13)} angestellte Betrachtung lässt sich auch bei der zuletzt erhaltenen Gleichung [2] in Anwendung bringen. Indem wir nämlich \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\) als drei gegebene Puncte einer Ebene ansehen, kommt jedem Puncte \(\mathrm{S}\) der Ebene ein durch [2] bestimmter Zahlenwerth \(g\) zu, dergestalt, dass alle Puncte, für welche \(g\) einen und denselben Werth \(g'\) hat, in einer Linie der dritten Ordnung liegen, deren Charakteristik \(g'\) ist, und welche drei unendlich entfernte Wendepuncte und daselbst die verlängerten Seiten des Dreiecks \(\mathrm{ABC}\) zu asymptotischen Tangenten hat.

Um uns von den verschiedenen Werthen, welche \(g\) für verschiedene Orte von \(\mathrm{S}\) erhält, einen übersichtlichen Begriff zu verschaffen, dürfen wir nur erwägen, dass nach dem, was im vorigen Paragraph über die Vorzeichen der Dreiecksflächen bemerkt worden, jede der drei Flächen \(\mathrm{SBC}\), \(\mathrm{SCA}\), \(\mathrm{SAB}\) einerlei Zeichen mit \(\mathrm{ABC}\) hat, wenn \(\mathrm{S}\) innerhalb dieses Dreiecks liegt, dass die Fläche \(\mathrm{SBC}\) ihr Zeichen durch Null wechselt, wenn \(\mathrm{S}\) durch die Seite \(\mathrm{BC}\) oder deren Verlängerung geht, dass der absolute Werth von \(\mathrm{SBC}\) der Entfernung des \(\mathrm{S}\) von \(\mathrm{BC}\) proportional ist, und dass Analoges von den Flächen \(\mathrm{SCA}\) und \(\mathrm{SAB}\) gilt. Hiernach und der Gleichung [2] gemäss ist die Zahl \(g\) positiv, wenn \(\mathrm{S}\) innerhalb \(\mathrm{ABC}\) fällt, und ändert ihr Zeichen durch Null, so oft als \(\mathrm{S}\) von der einen Seite einer der drei ins Unendliche verlängert zu denkenden Linien \(\mathrm{BC}\), \NFolio{MB2}{154}\(\mathrm{CA}\), \(\mathrm{AB}\) auf die andere tritt. Es wird aber die Ebene durch diese drei Linien in sieben Theile zerlegt (vergl. \Go{or-fig-MB2_154.18}{Fig. 18}), von denen der eine, das Dreieck \(\mathrm{ABC}\) selbst, endlich, die sechs übrigen unendlich gross sind. Von dreien dieser letzteren hat jeder mit dem endlichen Dreieck eine Seite gemein, und in diesen ist daher \(g\) negativ; sie entsprechen auf der Kugel den an den Wendekreis grenzenden Vierecken (\Go{or-4-s35}{§. 35}). In den drei übrigen Theilen, welche, zwischen den vorigen liegend, an die Ecken des Dreicks\Sic{36} stossen und den an den Wendekreis grenzenden Dreiecken entsprechen, ist \(g\) positiv. In diesen sechs unendlichen Theilen kann die Zahl \(g\) ihrem absoluten Werthe nach über alle Grenzen wachsen; dagegen kann sie im endlichen Dreiecke, wo sie positiv ist, die Einheit nicht überschreiten und erreicht diesen grössten Werth im Mittel- oder Schwerpuncte des Dreiecks.

\Figs{\OneFig{MB2_154.18}{18}}
Noch grössere Anschaulichkeit gewinnt diese Betrachtung, wenn man sich auf der Ebene \(\mathrm{ABC}\), welche \(\varepsilon\) genannt werde, in jedem ihrer Puncte \(\mathrm{S}\) ein Perpendikel errichtet denkt, dessen Länge nach einer vorher festgesetzten Linieneinheit durch das dem \(\mathrm{S}\) zugehörige \(g\) ausgedrückt wird. Die Endpuncte dieser Perpendikel werden eine krumme Fläche bilden, und der Schnitt dieser Fläche mit einer der \(\varepsilon\) parallelen und von \(\varepsilon\) um \(g'\) entfernten Ebene \(\varepsilon'\), oder vielmehr die rechtwinklige Projection dieses Schnittes auf \(\varepsilon\), wird die obengedachte Linie der dritten Ordnung sein, welche \(g'\) zur Charakteristik hat.

Anlangend die Form dieser krummen Fläche, so ist zuerst klar dass die ins Unendliche verlängerten drei Geraden \(\mathrm{BC}\), \(\mathrm{CA}\), \(\mathrm{AB}\), in der Fläche selbst liegen und diese eben so, wie die Ebene \(\varepsilon\), in sieben Theile theilen. Denken wir uns ferner die Ebene \(\varepsilon\) horizontal und die Perpendikel, jenachdem \(g\) positiv oder negativ ist, nach oben oder unten zu getragen, so erhebt sich der vom Perimeter des Dreiecks begrenzte Theil der Fläche über \(\varepsilon\); am meisten, um die Linieneinheit, über der Mitte des Dreiecks. Von den sechs übrigen unendlichen Theilen liegen die an die Seiten des Dreiecks grenzenden unterhalb \(\varepsilon\), und die an die Ecken desselben stossenden oberhalb \(\varepsilon\); beiderlei Theile aber entfernen sich von \(\varepsilon\) um desto mehr --- über alle Grenzen ---, je weiter sie vom Dreiecke selbst und von den verlängerten Seiten desselben abliegen.

Eine mit \(\varepsilon\) parallele Ebene \(\varepsilon'\) wird hiernach, jenachdem sie unterhalb oder oberhalb \(\varepsilon\) ist, die drei ersteren oder die drei letzteren \NFolio{MB2}{155}unendlichen Theile der Fläche und zwar in hyperbelartigen Curven schneiden, von denen die drei Geraden \(\mathrm{BC}\), \(\ldots\) die Asymptoten sind. Der oberhalb des endlichen Dreiecks liegende Theil der Fläche wird aber von einer oberhalb liegenden Ebene \(\varepsilon'\) nur dann und zwar in einer geschlossenen Curve geschnitten, wenn der Abstand \(g'\) der \(\varepsilon'\) von \(\varepsilon\) kleiner als \(1\) ist; ist \(g'=1\), so wird dieser Theil in seinem über dem Mittelpuncte des Dreiecks liegenden Puncte von \(\varepsilon'\) berührt. Für \(g'=0\) reducirt sich die Curve auf das System der drei Geraden \(\mathrm{BC}\), \(\ldots\), und für \(g'=\infty\) fällt sie in das Unendliche. --- Die Uebereinstimmung aller dieser Fälle mit den auf der Kugel stattfindenden und in \Go{or-4-s36}{§. 36} erörterten Fällen springt in die Augen.

\SecKey{4-s41}§. 41. Dass eine sphärische Linie der dritten Ordnung mit drei Wendepuncten ausser der einfachen Curve noch eine Zwillingscurve hat, wenn ihre Charakteristik \(g\) zwischen \(0\) und \(1\) fällt, also \(e>27\) ist, und dass die Zwillingscurve für \(g=1\) oder \(e=27\) sich in einen isolirten Punct verwandelt, dies lässt sich auch leicht aus der Betrachtung der Scheitel oder der Durchschnitte der Linie mit den Polaren ihrer Wendepuncte folgern.

Die Gleichung der Polare des Wendepunctes \(H\) ist \(x=y\) (\Go{or-4-s32}{§. 32}). Diese, verbunden mit der Gleichung der Linie \Go{or-eq-533-1}{(1)}, giebt für die gemeinsamen Puncte der Polare und der Linie oder die in die Polare von \(H\) fallenden Scheitel
\[(2x+z)^{3}=ex^{2}z,\]
oder, wenn man
\[z:x=p\]
setzt,
\[(2+p)^{3}=ep.\tag{p}\]

Ist daher \(p'\) eine Wurzel dieser cubischen Gleichung, so verhalten sich für einen jener Scheitel
\[x:y:z=1:1:p',\]
und er selbst hat den Ausdruck
\[aA+bB+p'cC.\tag{$p'$}\]

Da nun jede der drei Polaren die einfache Curve der Linie in einem Puncte und die Zwillingscurve, falls diese vorhanden ist, in zwei Puncten schneidet, die, wenn die Zwillingscurve sich immer mehr verengert, zuletzt in einen isolirten Punct zusammengehen, so wird die Linie entweder bloss aus einer einfachen Curve bestehen, oder noch mit einer Zwillingscurve, oder mit einem isolirten Puncte \NFolio{MB2}{156}begleitet sein, jenachdem von den drei Wurzeln der Gleichung (\emph{p}), oder der Gleichung
\[q^{3}-eq+2e=0,\]
wenn man
\[2+p=q\]
setzt, entweder nur eine reell, oder alle drei reell und verschieden, oder zwei der drei reellen einander gleich sind. Uebereinstimmend mit dem schon Bemerkten tritt aber bei letzterer Gleichung nach einer bekannten Regel der erste, zweite, oder dritte Fall ein, jenachdem \(e-27\) negativ, positiv, oder null ist.

\Sp{Zusätze}. \emph{a}) Ist \(e=27\), und hat folglich die Linie einen isolirten Punct, so reducirt sich (\emph{p}) auf
\[(p-1)^{2}(p+8)=0.\]

Für den isolirten Punct selbst ist daher
\[p=1,\]
und für den in die Polare von \(H\) fallenden Scheitel \(R\) (vergl. \Go{or-fig-MB2_133.14}{Fig. 14})
\[p=-8.\]
Zufolge (\emph{p'}) ist demnach ersterer Punct
\[\equiv aA+bB+cC,\]
d. i. der Centralpunct \(V\) (\Go{or-4-s28}{§. 28}, 7), letzterer
\[\equiv aA+bB-8cC.\]

\emph{b}) Für den Durchschnitt \(L\) der Polare von \(H\) mit der an \(H\) gelegten Tangente hatten wir in \Go{or-4-s32}{§. 32}
\[lL=aA+bB,\]
wodurch
\[V\equiv lL+cC\text{ und }R\equiv lL-8cC\]
wird. Da ferner die Gleichungen dieser Polare und des Wendekreises
\[x=y\text{ und }x+y+z=0\]
sind, so verhält sich für den Durchschnitt beider Kreise mit einander, welcher \(D\) heisse,
\[x:y:z=1:1:-2,\]
und es ist folglich
\[D\equiv aA+bB-2cC\equiv lL-2cC.\]

Aus diesen Ausdrücken für \(V\), \(R\) und \(D\) durch \(L\) und \(C\) ergeben sich ähnlicherweise, wie in \Go{or-4-s37}{§. 37}, die Doppelverhältnisse
\[(CLVD)=-2,\quad (CLVR)=-8,\] \NFolio{MB2}{157}wovon die erstere Gleichung bei allen Werthen von \(e\), die letztere nur für \(e=27\) gilt.

Die nämlichen zwei Gleichungen haben auch noch statt, wenn man unter \(C\), \(L\), \(V\), \(D\), \(R\) die Projectionen dieser Puncte auf irgend eine Ebene versteht. Fällt dabei \(L\) in unendliche Entfernung, wie dies unter Anderem bei den \emph{Newton}'schen Parabeln geschieht, wo die Tangente \(ALB\) an dem einen Wendepuncte \(H\) unendlich entfernt ist, und damit die beiden anderen \(F\) und \(G\) eine symmetrische Lage erhalten, so wird
\[(CLVD)=\frac{CV}{VL}:\frac{CD}{DL}=\frac{CV}{CD},\quad (CLVR)=\frac{CV}{CR},\]
also (mit Rücksicht auf \Go{or-4-s29}{§. 29})
\[VC=2CD=8CR\text{ und }VC:CR:RD=8:1:3.\]

\emph{c}) Bezeichnet demnach \(\mathrm{N}\) den Scheitel einer \emph{Newton}'schen Parabel, \(\mathrm{C}\) den gemeinsamen Durchschnitt der an die symmetrischen Wendepuncte der Parabel gelegten Tangenten und \(\mathrm{D}\) den mit \(\mathrm{C}\) und \(\mathrm{N}\) in der Axe liegenden Mittelpunct von \(\mathrm{FG}\), so ist bei der Parabola punctata (vergl. \Go{or-fig-MB2_125.8}{Fig. 8}, \Go{or-4-s26}{§. 26})
\[\mathrm{CN}=\frac{1}{4}\mathrm{CD}.\]
Dagegen ist bei der Parabola cum ovali (vergl. \Go{or-fig-MB2_125.7}{Fig. 7}, \Go{or-4-s26}{§. 26})
\[\mathrm{CN}<\frac{1}{4}\mathrm{CD},\]
wie sogleich daraus erhellet, dass die Charakteristik \(g\) einer solchen Parabel zwischen \(0\) und \(1\) fällt, während für die punctata
\[g=1\]
ist, und dass nach der Betrachtungsweise in \Go{or-4-s35}{§§. 35} und \Go{or-4-s36}{36} von je zwei zu demselben System von Wendepuncten und Tangenten an denselben gehörigen und auf einerlei Seite dieser Tangenten liegenden Linien die den Tangenten nähere Linie die kleinere Charakteristik hat. --- Aus ähnlichem Grunde ist bei der Parabola pura, wo \(g\) entweder grösser als \(1\), oder negativ ist,
\[\mathrm{CN}>\frac{1}{4}\mathrm{CD};\]
für \(g>1\) fällt \(\mathrm{CN}\) zwischen \(\frac{1}{4}\mathrm{CD}\) und \(\mathrm{CD}\) (vergl. Fig. \(9^{\text{a}}\), \Go{or-4-s26}{§. 26}); für \(g<0\) ist
\[\mathrm{CN}>\mathrm{CD}.\]
(vergl. Fig. \(9^{\text{b}}\), \Go{or-4-s26}{§. 26}). Für \(g=\infty\) ist, dem nachstehenden \Go{or-4-s42}{§. 42} zufolge
\[\mathrm{CN}=\mathrm{CD};\] \NFolio{MB2}{158}\(\mathrm{C}\) liegt dann im Unendlichen, d. h. die Tangenten in \(\mathrm{F}\) und \(\mathrm{G}\) sind einander parallel (vergl. \Go{or-fig-MB2_158.19}{Fig. 19}).

\Figs{\OneFig{MB2_158.19}{19}}
\SecKey{4-s42}§. 42. Bei einer Linie der dritten Ordnung mit drei Wendepuncten kann noch der besondere Fall eintreten, dass die drei an die Wendepuncte gelegten Tangenten sich in einem Puncte schneiden. Die Gleichung einer solchen Linie wird sich am einfachsten mittelst des in \Go{or-4-s31}{§. 31} erhaltenen allgemeinen Satzes ergeben. Heissen nämlich, wie bisher, \(F\), \(G\), \(H\) die drei Wendepuncte (vergl. \Go{or-fig-MB2_158.19}{Fig. 19}), zwischen welchen, als drei Puncten eines Hauptkreises, eine Gleichung von der Form
\[fF+gG+hH=0\]
besteht; bezeichnet \(C\) den Durchschnitt der an \(F\) und \(G\) gelegten Tangenten, und wird in Bezug auf \(FGC\), als Fundamentaldreieck, der allgemeine Ausdruck eines Punctes der Kugelfläche
\[fxF+gyG+czC\]
gesetzt: so ist die Gleichung des Wendekreises
\[z=0,\]
und die Gleichungen der Tangenten \(FC\), \(GC\) an \(F\), \(G\) sind
\[y=0,\quad x=0.\]
Die Gleichung der an \(H\) zu legenden Tangente, welche jetzt gleichfalls den Punct \(C\) treffen soll, ist
\[x-y=0;\]
denn damit reducirt sich der allgemeine Ausdruck eines Punctes \(fxF+gyG+czZ\Sic{37}\) auf \(-hxH+czZ\Sic{38}\), d. i. auf den Ausdruck jedes beliebigen mit \(H\) und \(C\) in einem Hauptkreise liegenden Punctes. Nach \Go{or-4-s31}{§. 31} ist daher die Gleichung der Linie:
\[z^{3}:xy(x-y)=\text{Const.},\] \NFolio{MB2}{159}wo wir die Constante rechterhand gleich \(i^{3}\) setzen wollen; oder noch einfacher, wenn wir \(iz\) statt \(z\) schreiben,
\[\EqKey{or-eq-604-alpha}z^{3}=xy(x-y),\tag{\(\alpha\)}\]
und der zugehörige Ausdruck wird
\[fxF+gyG+cizC,\]
oder wenn wir \(ci=k\) setzen,
\[\EqKey{or-eq-604-beta}fxF+gyG+kzC.\tag{\(\beta\)}\]

\Sp{Zusätze}. \emph{a}) Die Charakteristik der Linie, bei welcher sich die Tangenten an den drei Wendepuncten in einem Puncte schneiden, ist als unendlich gross anzusehen. Dies erhellt sogleich aus dem in \Go{or-4-s37}{§. 37} durch Doppelverhältnisse ausgedrückten Werthe von \(e\). Denn wenn die drei Puncte \(A\), \(B\), \(C\), in denen sich die Tangenten daselbst schneiden, in einen einzigen zusammengehen, so fallen mit diesem Puncte auch die dortigen \(P\), \(Q\), \(R\) zusammen. Hierdurch aber wird jedes der drei Doppelverhältnisse \((SATP)\), \((SBUQ)\), \((SCVR)\) gleich Null, folglich auch
\[e=0,\]
und die Charakteristik gleich
\[3:\sqrt[3]{e}=\infty.\]

\emph{b}) Die Polare von \(H\) trifft den Centralpunct \(C\) und schneidet die durch \(H\) gehende Sehne \(FG\) in einem Puncte \(J\), welcher nach \Go{or-4-s22}{§. 22} der vierte harmonische Punct zu \(F\), \(G\), \(H\), und daher \(\equiv fG\Sic{39}-gG\) ist, weil
\[H\equiv fF+gG.\]
Nehmen wir jetzt \(H\) und \(J\), statt \(F\) und \(G\), zu Fundamentalpuncten, so dass das Fundamentaldreieck von dem Wendekreise \(HJ\), von der Polare \(CJ\) des Wendepunctes \(H\) und von der an \(H\) gelegten Tangente \(HC\) gebildet wird. Weil
\[fF+gG=-hH,\]
und weil wir
\[fF-gG=iJ\]
setzen können, so wird
\[2fF=iJ-hH,\quad 2gG=-iJ-hH,\]
und damit der Ausdruck \Go{or-eq-604-beta}{(\(\beta\))}
\[x(iJ-hH)-y(iJ+hH)+2kc\Sic{40}C,\]
d. i.
\[\EqKey{or-eq-606-gamma}ipJ+hqH+kzC,\tag{\(\gamma\)}\] \NFolio{MB2}{160}wenn wir noch
\[x-y=2p\text{ und }-x-y=2q\]
setzen. Hiermit aber verwandelt sich die Gleichung \Go{or-eq-604-alpha}{(\(\alpha\))} der Linie in
\[\EqKey{or-eq-606-delta}z^{3}=2p(q^{2}-p^{2}).\tag{\(\delta\)}\]

\emph{c}) Schliesslich wollen wir noch diese sphärische Curve auf eine mit dem Fundamentalkreise \(HC\) parallele Ebene projiciren und die Gleichung dieser Projection zu bestimmen suchen. Heissen \(\mathrm{J}\), \(\mathrm{H}\), \(\mathrm{C}\) die Projectionen von \(J\), \(H\), \(C\), so liegen \(\mathrm{H}\) und \(\mathrm{C}\) unendlich entfernt, und es verhalten sich, wenn \(\mathrm{J}\) zum Anfangspuncte und die Geraden \(\mathrm{JH}\) und \(\mathrm{JC}\) zu den Axen der Coordinaten \(y\) und \(x\) genommen werden, die Coëfficienten im Ausdrucke \Go{or-eq-606-gamma}{(\(\gamma\))}
\[ip:hq:kz=c:y:x,\]
wo, wenn \(\mathrm{O}\) den Mittelpunct der Kugel bezeichnet,
\[c=\mathrm{OJ}\]
ist (\Go{or-4-s24}{§. 24}). Die hieraus folgenden Verhältnisswerthe von \(p\), \(q\), \(z\) in \Go{or-eq-606-delta}{(\(\delta\))} substituirt, ergibt sich als die gesuchte Gleichung der Projection
\[\frac{x^{3}}{k^{3}}=2\frac{c}{i}\left(\frac{y^{2}}{h^{2}}-\frac{c^{2}}{i^{2}}\right),\]
oder einfacher
\[\frac{y^{2}}{b^{2}}=1+\frac{x^{3}}{a^{3}},\]
eine Gleichung, die, wie zu erwarten stand, einer \emph{Parabola pura} (\Go{or-4-s26}{§. 26}) angehört. Für den Scheitel der Parabel ist
\[x=-a\text{ und }y=0;\]
für die zwei symmetrischen Wendepuncte \(\mathrm{F}\) und \(\mathrm{G}\), als die Projectionen von \(F\) und \(G\), ist
\[x=0\text{ und }y=\pm b,\]
und die in ihnen an die Curve gelegten Tangenten \(\mathrm{FC}\) und \(\mathrm{GC}\) sind mit \(\mathrm{JC}\), d. i. mit der Axe der Parabel, parallel.

\ShortRule
\Head{\HeadMark{4-h609}{Von den Linien der dritten Ordnung, welche Knoten, oder Spitzen haben}Von den Linien der dritten Ordnung, welche Knoten, oder Spitzen haben.}
\SecKey{4-s43}§. 43. Es bleiben uns noch die sphärischen Linien der dritten Ordnung zu betrachten übrig, bei welchen zwei der drei Wendepuncte zu einem Knoten, oder einer Spitze zusammengegangen sind. Wir kehren deshalb zu der Gleichung
\NFolio{MB2}{161}\[fy^{2}z+ax^{3}+kzx^{2}+gz^{2}x+cz^{3}=0 \tag{C}\]
in \Go{or-4-s23}{§. 23} zurück, welche, auf den Ausdruck \(xA+yB+zC\) bezogen, eine Curve darstellt, bei welcher \(B\) ein Wendepunct, \(AB\) die an denselben gelegte Tangente und \(CA\) seine Polare ist. Wurde in \((C)\) die Variable \(z\) constant gesetzt, so ergab sich (\Go{or-4-s24}{§. 24}) die Projection der Curve auf eine mit dem Fundamentalkreise \(AB\) parallele Ebene; und wenn dieser ebenen Curve statt der zwei anderen Wendepuncte ein Knoten zukommen sollte, so musste in ihrer Gleichung das Aggregat der mit \(y\) nicht behafteten Glieder in Bezug auf \(x\) einen rein quadratischen Factor enthalten (\Go{or-4-s26}{§. 26}). Es wird daher (vergl. \Go{or-4-s5}{§. 5}) auch die durch \((C)\) ausgedrückte sphärische Curve nur dann einen Knoten haben, wenn \((C)\) sich auf die Form
\[y^{2}z=\alpha(x-\beta z)(x-\gamma z)^{2}\]
reduciren lässt. Wie indessen schon aus \Go{or-4-s26}{§. 26} bekannt ist, reicht diese eine Bedingung noch nicht hin. Führen wir nämlich statt \(x\) eine andere Veränderliche \(x_1\), gleich \(x-\gamma z\), ein und setzen
\[\gamma-\beta=\delta,\]
so wird die Gleichung
\[y^{2}z=\alpha x_1^{2}(x_1+\delta z), \tag{$\alpha$}\]
und der zugehörige Ausdruck wird
\[(x_1+\gamma z)A+yB+zC,\]
oder wenn wir
\[\gamma A+C=c_1C_1\]
setzen,
\[x_1A+yB+c_1zC_1. \tag{$\beta$}\]

Nun geschieht der Gleichung \((\alpha)\) Genüge für
\[x_1=0 \text{ und } y=0,\]
und es ist folglich \(C_1\) ein Curvenpunct. Ist aber \(x_1\) sehr klein, und mithin sehr nahe
\[y^{2}=\alpha\delta x_1^{2},\]
so kann die Gleichung nur dann befriedigt werden, wenn das Product \(\alpha\delta\) positiv; nicht, wenn es negativ ist. Im letzteren Falle ist daher \(C_1\) ein isolirter Punct. Im ersteren setze man
\[\alpha\delta=\varepsilon^{2}.\]
Für ein sehr kleines \(x_1\) wird alsdann
\[y=\pm\varepsilon x_1,\]
welches die Gleichungen zweier Hauptkreise sind, deren jeder durch \(C_1\) und einen dem \(C_1\) sehr nahe liegenden Curvenpunct geht, also \NFolio{MB2}{162}die Gleichungen zweier die Curve in \(C_1\) berührenden Hauptkreise. Mithin muss dann \(C_1\) ein Knoten sein.

Die Gleichung für eine sphärische Linie der dritten Ordnung mit einem Knoten ist demnach
\[y^{2}z=\alpha x_1^{3}+\varepsilon^{2}x_1^{2}z,\]
und \((\beta)\) der zugehörige Ausdruck; oder, wenn wir
\[x_1=\frac{x_2}{\varepsilon} \text{ und } z=\frac{\alpha}{\varepsilon^{3}}z_1\]
setzen,
\[y^{2}z_1=x_2^{3}+x_2^{2}z_1\]
die Gleichung, und
\[\frac{x_2}{\varepsilon}A+yB+\frac{\alpha}{\varepsilon^{3}}c_1z_1C_1\]
der Ausdruck; oder endlich, wenn wir
\[1:\varepsilon:\frac{\alpha c_1}{\varepsilon^{2}}=a:b:c\]
setzen und die nicht mehr nöthigen Indices weglassen,
\[y^{2}z=x^{3}+x^{2}z \tag{$\gamma$}\]
die Gleichung und
\[axA+byB+czC \tag{$\delta$}\]
der Ausdruck.

Hierbei ist \(C\) der Knoten, \(B\) der noch übrige Wendepunct, \(AB\) die Tangente an \(B\) und \(AC\) die Polare von \(B\) (vergl. \Go{or-fig-MB2_162.20}{Fig. 20}). --- Da die beiden anderen Wendepuncte jetzt in \(C\) vereinigt sind, so vertritt hier der Hauptkreis \(BC\) die Stelle des Wendekreises.

\Sp{Zusatz}. Wie aus dem Vorigen unmittelbar folgt, sind
\[y=x \text{ und } y=-x\]
die Gleichungen der die Curve in \(C\) berührenden Hauptkreise, und daher die Durchschnitte der letzteren mit dem Fundamentalkreise \(AB\), dessen Gleichung
\[z=0\]
ist, \(\equiv aA+bB\) und \(\equiv aA-bB\). Bezeichnen wir daher diese Durchschnitte, wie in der Figur, mit \(D\) und \(E\), so können wir setzen:
\[-2dD=aA+bB, \quad -2eE=aA-bB,\] \NFolio{MB2}{163}woraus
\[aA=-dD-eE, \quad bB=-dD+eE\]
folgt; und der Ausdruck \((\delta)\) wird, wenn wir \(D\) und \(E\) statt \(A\) und \(B\) zu Fundamentalpuncten wählen,
\[-x(dD+eE)-y(dD-eE)+czC,\]
oder, wenn wir
\[x+y=-u, \quad x-y=-v\]
setzen und \(t\) statt \(z\) schreiben,
\[ctC+duD+evE.\]

\Figs{\OneFig{MB2_162.20}{20}}
Die Gleichung \((\gamma)\) verwandelt sich damit in
\[tuv=\left(\frac{u+v}{2}\right)^{3},\]
d. h. das geometrische Mittel zwischen \(t\), \(u\), \(v\) ist dem arithmetischen zwischen \(u\) und \(v\) gleich (vergl. \Go{or-4-s33}{§. 33}).

Das Fundamentaldreieck wird hierbei von der Tangente am Wendepuncte \(B\) und den zwei Tangenten am Knoten \(C\) gebildet. In Bezug auf dasselbe ist der Wendepunct \(\equiv dD-eE\), und dessen Polare der durch \(C\) und \(dD+eE\) zu legende Hauptkreis. Ein Punct dieses Hauptkreises ist
\[cC+dD+eE,\]
welcher \(L\) heisse. Für ihn ist
\[t=u=v;\]
und da mit dieser Gleichheit der Veränderlichen der Curvengleichung Genüge geschieht, so ist \(L\) der nochmalige Durchschnitt der durch \(C\) gehenden Polare mit der Curve, also der Scheitel der Curve. Dass letztere von dem durch \(L\) und \(B\) gelegten Hauptkreise in \(L\) berührt wird, ist schon in \Go{or-4-s29}{§. 29} bemerkt worden.

\SecKey{4-s44}§. 44. In dem noch specielleren Falle, wenn in der Gleichung \((C)\) der von \(y\) freie Theil rein cubisch, und daher in \((\alpha)\) der Coëfficient
\[\delta=0\]
ist, hat nach \Go{or-4-s26}{§. 26} und mit Anwendung derselben Schlussweise, wie in \Go{or-4-s43}{§. 43}, die sphärische Linie der dritten Ordnung eine Spitze. Die Gleichung einer solchen Linie ist daher
\[y^{2}z=\alpha x^{3},\]
verbunden mit dem Ausdrucke
\[xA+yB+zC.\]

Bestimmen wir noch drei Constanten \(a\), \(b\), \(c\) so, dass
\[b^{2}c=\alpha a^{3},\] \NFolio{MB2}{164}so verwandelt sich die Gleichung in
\[\frac{y^{2}}{b^{2}}\cdot\frac{z}{c}=\frac{x^{3}}{a^{3}},\]
und es wird nunmehr, wenn wir in der Gleichung und im Ausdrucke \(ax\), \(by\), \(cz\) statt \(x\), \(y\), \(z\) schreiben, die erstere
\[y^{2}z=x^{3},\]
der letztere
\[axA+byB+czC.\]

Hierin ist \(C\) die Spitze und, wie vorhin, \(B\) der Wendepunct, \(CA\) seine Polare und \(AB\) die an ihn gelegte Tangente; \(aA+bB+cC\) ist aber ein Punct der Curve, weil mit \(x=y=z\) die Gleichung befriedigt wird.

\ShortRule
\Head{\HeadMark{4-h622}{Von der Collineationsverwandtschaft ebener und sphärischer Figuren}Von der Collineationsverwandtschaft ebener und sphärischer Figuren.}
\SecKey{4-s45}§. 45. Der Hauptzweck dieser Abhandlung sollte die Eintheilung der ebenen Linien der dritten Ordnung nach dem Princip der Collineation sein. Weil alle einander collinearen Linien, und wo nicht sie selbst, doch ihnen affine Linien, als Centralprojectionen einer und derselben sphärischen Linie betrachtet werden können, so untersuchten wir zunächst die verschiedenen Formen und die daran sich knüpfenden Eigenschaften der sphärischen Linien der dritten Ordnung. Nachdem diese Gegenstände zur Genüge, wie ich hoffen darf, erörtert worden, wende ich mich jetzt zu dem Versuche einer Eintheilung selbst, dem ich noch folgende die Collineation ebener und sphärischer Figuren überhaupt betreffende Sätze vorausgehen lasse.

1) Wenn allen Puncten einer Ebene die Puncte einer anderen Ebene dergestalt entsprechen, dass von je drei Puncten der einen Ebene, welche in einer Geraden liegen, die entsprechenden der anderen ebenfalls in einer Geraden begriffen sind, so sagt man, dass die Puncte beider Ebenen sich nach dem Gesetze der \Sp{Collineation} entsprechen, und nennt je zwei Figuren der einen und der anderen Ebene, welche durch entsprechende Puncte bestimmt sind, einander \Sp{collinear}.

2) Sollen die Puncte zweier Ebenen nach dem Gesetze der Collineation auf einander bezogen werden, so kann man die vier ersten Paare sich entsprechender Puncte, sie heissen \(\mathrm{A}\) und \(\mathrm{A}_1\), \(\mathrm{B}\) und \(\mathrm{B}_1\), \NFolio{MB2}{165}\(\mathrm{C}\) und \(\mathrm{C}_1\), \(\mathrm{D}\) und \(\mathrm{D}_1\), nach Willkür annehmen, nur dass keine drei der vier Puncte der einen oder der anderen Ebene in einer Geraden liegen. Der jedem fünften Puncte \(\mathrm{S}\) der einen Ebene entsprechende Punct \(\mathrm{S}_1\) der anderen ist dann vollkommen bestimmt.

Die Bestimmung des Punctes \(\mathrm{S}_1\) aus den gegebenen \(\mathrm{A}..\mathrm{D}\), \(\mathrm{A}_1..\mathrm{D}_1\) und \(\mathrm{S}\) kann unter anderen dadurch bewerkstelligt werden, dass man, was immer möglich ist (Baryc. Calcul, \GoV{I}{or-1.2-s230}{§. 230}), die beiden Ebenen in eine solche Lage gegen einander bringt, dass sich die vier Geraden \(\mathrm{A}\mathrm{A}_1\), \(\mathrm{B}\mathrm{B}_1\), \(\mathrm{C}\mathrm{C}_1\), \(\mathrm{D}\mathrm{D}_1\) in einem Puncte \(\mathrm{X}\) schneiden. Der Punct \(\mathrm{S}_1\) wird alsdann der Durchschnitt der Ebene \(\mathrm{A}_1\mathrm{B}_1\mathrm{C}_1\) mit der Geraden \(\mathrm{XS}\) sein. Denn es ist von selbst klar, dass bei einem solchen Entsprechen der Puncte beider Ebenen drei Puncte der einen jederzeit in einer Geraden liegen, wenn die ihnen entsprechenden der anderen in einer Geraden sind.

Zwei Ebenen, deren Puncte einander collinear entsprechen, können demnach immer in eine perspectivische Lage, d. i. in eine solche gebracht werden, bei welcher alle die Geraden, welche einander entsprechende Puncte verbinden, sich in einem Puncte schneiden.

3) Sind \(\mathrm{F}\), \(\mathrm{G}\), \(\mathrm{H}\), \(\mathrm{J}\) vier Puncte der einen Ebene, \(\mathrm{F}_1\), \(\mathrm{G}_1\), \(\mathrm{H}_1\), \(\mathrm{J}_1\) die ihnen entsprechenden in der anderen, und liegen die vier ersteren, also auch die vier letzteren, in einer Geraden, so sind, weil bei der perspectivischen Lage der beiden Ebenen die vier Geraden \(\mathrm{F}\mathrm{F}_1\), \(\mathrm{G}\mathrm{G}_1\), \(\mathrm{H}\mathrm{H}_1\), \(\mathrm{J}\mathrm{J}_1\) in einer Ebene liegen und sich in einem Puncte schneiden, nach einem bekannten und bereits in \Go{or-4-s38}{§. 38} angewendeten Satze die Doppelverhältnisse
\[(\mathrm{FGHJ}) \text{ und } (\mathrm{F}_1\mathrm{G}_1\mathrm{H}_1\mathrm{J}_1)\]
einander gleich.

4) Eben so, wie die Puncte zweier Ebenen, kann man auch die Puncte zweier Kugelflächen in collineare Beziehung setzen, indem man nämlich alle Puncte der einen Fläche denen der anderen dergestalt entsprechen lässt, dass je dreien Puncten der einen Fläche, welche in einem Hauptkreise liegen, drei in einem Hauptkreise liegende Puncte der anderen Fläche entsprechen. Man gewahrt augenblicklich, dass, wenn die Puncte beider Flächen in dieser Beziehung zu einander stehen, die Centralprojectionen dieser Puncte auf zwei beliebig gelegte Ebenen einander collinear sind, und dass umgekehrt, wenn man die Puncte zweier Ebenen sich collinear entsprechen lässt, man durch Projection derselben auf zwei Kugelflächen zu jedem Puncte der einen Fläche einen ihm nach dem Gesetze der sphärischen Collineation entsprechenden in der anderen erhält. Beides aus dem einfachen Grunde, weil, wenn drei Puncte einer Kugelfläche \NFolio{MB2}{166}in einem Hauptkreise liegen, die Centralprojectionen derselben auf eine Ebene in einer Geraden sind, und umgekehrt.

5) Es folgt hieraus leicht weiter, dass, wenn die Puncte zweier Kugelflächen einander entsprechend gesetzt werden sollen, ebenso wie vorhin bei zwei Ebenen vier Puncte der einen Fläche und die vier ihnen entsprechen sollenden der anderen beliebig genommen werden können, dafern nur keine drei, weder der vier ersteren noch der vier letzteren, in einem Hauptkreise liegen; und dass hiermit für jeden Punct der einen Fläche der entsprechende in der anderen vollkommen bestimmt ist.

6) Sind \(F\), \(G\), \(H\), \(J\) vier in einem Hauptkreise liegende Puncte der einen Fläche, \(F_1\), \(G_1\), \(H_1\), \(J_1\) die ihnen collinear entsprechenden und daher gleichfalls in einem Hauptkreise liegenden Puncte der anderen Fläche, so sind die sphärischen Doppelverhältnisse
\[(FGHJ) \text{ und } (F_1G_1H_1J_1)\]
einander gleich. Denn bezeichnen \(\mathrm{F}\), \(\mathrm{G}\), \(\mathrm{H}\), \(\mathrm{J}\) die Projectionen der vier ersteren Puncte auf eine Ebene, und \(\mathrm{F}_1\), \(\mathrm{G}_1\), \(\mathrm{H}_1\), \(\mathrm{J}_1\) die Projectionen der vier letzteren auf eine zweite Ebene, so ist (\Go{or-4-s24}{§. 25}\Sic{41}, Anm.)
\[(FGHJ)=(\mathrm{FGHJ}) \text{ und } (F_1G_1H_1J_1)=(\mathrm{F}_1\mathrm{G}_1\mathrm{H}_1\mathrm{J}_1).\]
Weil aber die Puncte beider Ebenen, welche Projectionen sich entsprechender Puncte der beiden Kugelflächen sind, sich nach dem Gesetze der Collineation entsprechen, so ist
\[(\mathrm{FGHJ})=(\mathrm{F}_1\mathrm{G}_1\mathrm{H}_1\mathrm{J}_1);\]
folglich u. s. w.

7) Der eben bewiesene Satz gilt, wie von selbst einleuchtet, auch umgekehrt. Hat man nämlich die Puncte zweier Kugelflächen in collineare Beziehung gebracht, und entsprechen dabei drei in einem Hauptkreise liegende Puncte \(F\), \(G\), \(H\) der einen Fläche den Puncten \(F_1\), \(G_1\), \(H_1\) der anderen, welche daher ebenfalls in einem Hauptkreise liegen werden, so werden zwei in denselben zwei Kreisen liegende Puncte \(J\) und \(J_1\) einander entsprechende sein, wenn
\[(FGHJ)=(F_1G_1H_1J_1)\]
ist.

8) Werden vier Puncte \(A\), \(B\), \(C\) und \(M\) \((\equiv aA+bB+cC)\) einer Kugelfläche, von denen keine drei in einem Hauptkreise liegen, vier beliebigen, nur derselben Bedingung unterworfenen Puncten \(A_1\), \(B_1\), \(C_1\) und \(M_1\) \((\equiv a_1A_1+b_1B_1+c_1C_1)\) einer zweiten Kugelfläche \NFolio{MB2}{167}collinear entsprechend gesetzt, so entsprechen sich nach diesem Gesetz auch die Puncte
\[S\equiv axA+byB+czC \text{ und } S_1\equiv a_1xA_1+b_1yB_1+c_1zC_1\]
beider Flächen.

\Sp{Beweis}. Zu Folge der Ausdrücke für \(M\) und \(S\) kann man schreiben
\[aA+bB+cC=mM \text{ und } axA+byB+czC=sS.\]

Man setze hiernach
\[bB+cC=mM-aA\equiv J \text{ und } byB+czC=sS-axA\equiv P.\]
Es sind dann \(J\) und \(P\) die Puncte des Hauptkreises \(BC\), welche er mit den Hauptkreisen \(MA\) und \(SA\) gemein hat (vergl. \Go{or-fig-MB2_167.21}{Fig. 21}), und es verhält sich
\[\frac{\sin BJ}{\sin JC}=\frac{c}{b}, \quad \frac{\sin BP}{\sin PC}=\frac{cz}{by};\]
folglich ist
\[(BCJP)=\frac{y}{z}.\]

Eben so findet sich, wenn \(K\) und \(Q\) die Durchschnitte des Hauptkreises \(CA\) mit \(MB\) und \(SB\) bezeichnen,
\[(CAKQ)=\frac{z}{x}.\]

\Figs{\OneFig{MB2_167.21}{21}}
Haben ferner auf der zweiten Kugelfläche die Puncte \(J_1\), \(P_1\), \(K_1\), \(Q_1\) dieselbe Bedeutung, wie die gleichnamigen auf der ersten, so dass \(J_1\) den Durchschnitt von \(B_1C_1\) mit \(M_1A_1\) u. s. w. ausdrückt, so ist auf gleiche Weise
\[(B_1C_1J_1P_1)=\frac{y}{z} \text{ und } (C_1A_1K_1Q_1)=\frac{z}{x},\]
folglich
\[(BCJP)=(B_1C_1J_1P_1) \text{ und } (CAKQ)=(C_1A_1K_1Q_1).\]

Nach der Voraussetzung und nach der gemachten Construction entsprechen aber den Puncten \(A\), \(B\), \(C\), \(J\), \(K\) die Puncte \(A_1\), \(B_1\), \(C_1\), \(J_1\), \(K_1\). Zu Folge der zwei letzterhaltenen Gleichungen entsprechen sich daher auch die Puncte \(P\) und \(P_1\), so wie \(Q\) und \(Q_1\); mithin sind auch die Durchschnitte von \(AP\) mit \(BQ\) und von \(A_1P_1\) mit \(B_1Q_1\), d. h. \(S\) und \(S_1\), entsprechende Puncte.

9) Sind die vier Puncte \(A\), \(B\), \(C\) und \(M\), wo
\[M\equiv aA+bB+cC,\] \NFolio{MB2}{168}einer Kugelfläche, also auch die Verhältnisse \(a:b\) und \(b:c\), gegeben, sind aber nicht die Verhältnisse \(x:y\) und \(y:z\) einzeln, sondern eine Gleichung zwischen ihnen oder eine homogene Gleichung zwischen \(x\), \(y\), \(z\) gegeben, und ist daher der Ort von \(S\) \((\equiv axA+byB+czC)\) eine sphärische Curve, so sind diese Curve und die mit derselben Gleichung in Bezug auf den Ausdruck
\[a_1xA_1+b_1yB_1+c_1zC_1\]
construirte Curve nach vorigem Satze einander collinear. Es entsprechen sich nämlich je zwei Puncte der einen und der anderen Curve, für welche \(x\), \(y\), \(z\) in den nämlichen Verhältnissen zu einander stehen. Nächstdem sind noch \(A\), \(B\), \(C\), \(M\) und \(A_1\), \(B_1\), \(C_1\), \(M_1\) einander entsprechende Puncte, mögen sie zu den Curven selbst gehören oder nicht.

Zwei Curven, die mit zwei nicht identischen Gleichungen, die eine in Bezug auf den Ausdruck \(axA+byB+czC\), die andere in Bezug auf \(a_1xA_1+byB+czC\Sic{42}\), construirt worden, sind einander nicht collinear, wenigstens nicht dergestalt, dass dabei den Puncten \(A\), \(B\), \(C\) und \(aA+bB+cC\) die Puncte \(A_1\), \(B_1\), \(C_1\) und \(a_1A_1+b_1B_1+c_1C_1\) ensprächen\Sic{43}. Desshalb, und weil durch Annahme anderer Fundamentalpuncte die Ordnung, zu welcher eine Curve gehört, nicht geändert wird, können zwei Curven, welche von verschiedener Ordnung sind, auf keine Weise einander collinear sein.

10) Bedeute \((x, y, z)\) eine homogene Function von \(x\), \(y\), \(z\). Die durch die Gleichung
\[(x, y, z)=0\]
bestimmte Curve heisse \(l_1\), \(l_2\), \(l_3\)\Sic{44}, jenachdem der eine oder andere der drei Ausdrücke
\[\begin{gathered} axA+byB+czC, \\ a_1xA_1+b_1yB_1+c_1zC_1, \quad b_1xB_1+a_1yA_1+c_1zC_1 \end{gathered}\]
zu Grunde gelegt wird.

Hiernach sind \(l\) und \(l_1\) zwei einander collineare Curven, und es entsprechen dabei den Puncten \(A\), \(B\), \(C\) und \(aA+bB+cC\), \((\equiv M)\), die Puncte \(A_1\), \(B_1\), \(C_1\) und \(a_1A_1+b_1B_1+c_1C_1\) \((\equiv M_1)\). Desgleichen sind \(l\) und \(l_2\) einander collinear und dabei \(A\), \(B\), \(C\), \(M\) und \(B_1\), \(A_1\), \(C_1\), \(M_1\) entsprechende Puncte. Im Allgemeinen werden nun die ebenfalls einander collinearen Curven \(l_1\) und \(l_2\) von einander verschieden sein. Nehmen wir aber an, dass \((x, y, z)\) eine nach \(x\) und \(y\) symmetrische Function ist, so können wir als Gleichung für \(l_2\) auch schreiben
\[(x, y, z)=0;\] \NFolio{MB2}{169}und diese Gleichung, verbunden mit dem Ausdrucke
\[a_1yA_1+b_1xB_1+c_1zC_1\]
für \(l_2\), gibt eine mit \(l_1\) identische Curve. Ist daher die Function \((x, y, z)\) nach \(x\) und \(y\) symmetrisch, so sind die Curven \(l\) und \(l_1\) auch dergestalt in collinearer Beziehung, dass \(A\), \(B\), \(C\), \(M\) und \(B_1\), \(A_1\), \(C_1\), \(M_1\) einander entsprechen.

Wenn folglich \((x, y, z)\) eine nach \(x\), \(y\), \(z\) zugleich symmetrische Function ist, so können die Curven \(l\) und \(l_1\) auf sechs verschiedene Arten einander entsprechend gesetzt werden, indem man alsdann den Puncten \(A\), \(B\), \(C\) die Puncte \(A_1\), \(B_1\), \(C_1\), letztere in jeder beliebigen Folge genommen, entsprechen lassen kann. Dabei aber entspricht \(M_1\) stets dem \(M\), weil die Coëfficienten \(a_1\), \(b_1\), \(c_1\) resp. mit den Puncten \(A_1\), \(B_1\), \(C_1\) stets verbunden bleiben.

\ShortRule
\Head{\HeadMark{4-h646}{Von der Collineationsverwandtschaft zwischen Linien der dritten Ordnung}Von der Collineationsverwandtschaft zwischen Linien der dritten Ordnung.}
\SecKey{4-s46}§. 46. Mit Hülfe des Voranstehenden wird es nun keine Schwierigkeit haben, die Bedingungen zu bestimmen, unter denen zwei sphärische Linien der dritten Ordnung einander collinear sind, sobald wir nur noch die leicht erweislichen Sätze berücksichtigen, dass bei zwei einander collinearen sphärischen (oder ebenen) Curven jedem Wendepuncte, Knoten, oder Spitze der einen Curve ein gleichartiger merkwürdiger Punct in der anderen entspricht, und dass zwei an zwei einander entsprechende Puncte beider Curven gelegte Berührungskreise sich gleichfalls entsprechen (vergl. \Go{or-4-s5}{§. 5}).

Wenn demnach von zwei einander collinearen Linien der dritten Ordnung die eine drei Wendepuncte hat, so müssen der anderen gleichfalls drei Wendepuncte zukommen. Da die auf den Ausdruck
\[axA+byB+czC\]
sich beziehende Gleichung einer solchen Linie, den in \Go{or-4-s42}{§. 42} betrachteten Fall ausgenommen, immer auf die Form
\[\sqrt[3]{xyz}=\frac{1}{3}g(x+y+z)\]
gebracht werden kann (\Go{or-4-s35}{§. 35}), so sind je zwei solcher Linien, wenn sie einerlei Charakteristik \(g\) und damit eine gemeinschaftliche Gleichung haben, einander collinear. Dabei entspricht der Centralpunct \(aA+bB+cC\) der einen dem Centralpuncte der anderen, und, wie \NFolio{MB2}{170}gehörig, die Puncte \(bB-cC\), \(cC-aA\), \(aA-bB\), d. i. die Wendepuncte (\Go{or-4-s31}{§. 31}) der einen, den Wendepuncten der anderen, die Fundamentalkreise \(BC\), \(CA\), \(AB\), d. i. die an die Wendepuncte der einen Linie gelegten Berührungskreise, denselben Kreisen bei der anderen, u. s. w. Weil übrigens die Gleichung nach \(x\), \(y\), \(z\) symmetrisch ist, so kann man die Puncte \(A\), \(B\), \(C\) bei der einen Linie den gleichnamigen Puncten bei der anderen, oder, was auf dasselbe hinauskommt, die drei Wendepuncte der einen den drei Wendepuncten der anderen, in jeder beliebigen Folge entsprechend setzen, und es sind daher die beiden Linien auf sechs verschiedene Arten einander collinear.

Da ferner, wenn zwei Linien, deren jede drei Wendepuncte hat, einander collinear sein sollen, die Wendepuncte der einen und die der anderen, also auch die beiderseits von den Tangenten in den Wendepuncten gebildeten Dreiecke (\(ABC\) und \(A_1B_1C_1\)) einander entsprechen müssen, so können die Linien, wenn sie verschiedene Charakteristiken haben, und folglich ihre auf jene Dreiecke bezogenen Gleichungen nicht identisch sind, auch nicht einander collinear sein.

\emph{Zwei Linien der dritten Ordnung, deren jede drei Wendepuncte hat, sind daher nur dann und dann immer, und zwar auf sechserlei Weise, einander collinear, wenn ihre Charakteristiken einander gleich sind.}

Insbesondere sind es alle die Linien, welche eine Charakteristik gleich \(1\) und damit einen isolirten Punct haben (\Go{or-4-s36}{§. 36}).

Das jetzt von Linien mit drei Wendepuncten im Allgemeinen Gesagte gilt aber auch für den speciellen in \Go{or-4-s42}{§. 42} erörterten Fall, wenn die an die drei Wendepuncte \(F\), \(G\), \(H\) gelegten Tangenten sich in einem Puncte \(C\) schneiden. Denn die auf den Ausdruck
\[fxF+gyG+kzC\]
sich beziehende Gleichung einer solchen Linie,
\[z^{3}=xy(x-y),\]
ist frei von einer erst noch zu bestimmenden Constante; mithin sind alle diese Linien einander collinear verwandt. Und da, wie aus \Go{or-4-s42}{§. 42} erhellt, dieselbe Gleichung hervorgeht, wenn statt \(F\) und \(G\) ein anderes Paar von Wendepuncten zu Fundamentalpuncten genommen wird, so können auch je zwei dieser Linien auf sechs verschiedene Arten einander collinear gesetzt werden. Endlich folgt unmittelbar aus dem Princip der Collineation, dass keine dieser Linien einer anderen, bei welcher die Tangenten in den drei Wendepuncten sich nicht in einem Puncte schneiden, collinear sein kann.

\emph{Was die mit einem Knoten versehenen Linien der dritten Ordnung} \NFolio{MB2}{171}\emph{anlangt, so sind diese insgesammt einander collinear}, weil in ihrer auf den Ausdruck
\[ctC+duD+evE\]
bezogenen Gleichung
\[8tuv=(u+v)^{3}\]
(\Go{or-4-s43}{§. 43}) keine erst noch zu bestimmende Constante vorkommt.

Weil die Gleichung nach \(u\) und \(v\) symmetrisch ist, so können je zwei dieser Linien auf doppelte Weise auf einander bezogen werden. Hat man nämlich die eine Linie mit den vier Puncten \(C\), \(D\), \(E\) und \(L\) \((\equiv cC+dD+eE)\) und die andere mit den vier ihnen resp. entsprechenden \(C_1\), \(D_1\), \(E_1\) und \(L_1\) construirt, so kann man auch \(E_1\) dem \(D\) und \(D_1\) dem \(E\) entsprechend setzen; d. h. die zwei Tangenten \(CD\) und \(CE\) am Knoten \(C\) der einen Linie können willkürlich den zwei Tangenten am Knoten der anderen entsprechend gesetzt werden. Je zwei solcher Linien können aber nicht noch auf eine dritte Art einander collinear sein, weil der Knoten \(C\) und der Wendepunct \(B\) der einen Linie und die durch diese Puncte an die Linie gelegten Tangenten \(CD\) und \(CE\), \(BDE\) und \(BL\) denselben Stücken bei der anderen entsprechen müssen.

\emph{Eben so, wie alle Linien, welche einen Knoten haben, sind endlich auch je zwei mit einer Spitze versehene Linien einander collinear}; denn in ihrer auf den Ausdruck
\[axA+byB+czC\]
sich beziehenden Gleichung
\[y^{2}z=x^{3}\]
(\Go{or-4-s44}{§. 44}) ist keine willkürliche Constante enthalten. Dabei entsprechen der Spitze \(C\), dem Wendepuncte \(B\) und dem Durchschnitte \(A\) der an \(C\) und \(B\) gelegten Tangenten der einen Linie die gleichnamigen Stücke bei der anderen. Je zwei solcher Linien können aber auf unendlich viele Arten einander collinear gesetzt werden; denn der Punct \(aA+bB+cC\) ist ein beliebiger Punct der einen Linie, und für den ihm entsprechenden \(a_1A_1+b_1B_1+c_1C_1\) kann man jeden beliebigen Punct der anderen wählen.

\SecKey{4-s47}§. 47. Sind zwei sphärische Linien einander collinear, so sind es auch die Centralprojectionen derselben auf Ebenen, und umgekehrt: sind zwei ebene Linien einander collinear, so sind es auch ihre sphärischen Projectionen. Alles, was im vorigen Paragraph über die collineare Beziehung zwischen \emph{sphärischen} Linien der dritten Ordnung bemerkt worden, muss mithin wörtlich auch bei den \emph{ebenen} dieser Ordnung gelten.

\NFolio{MB2}{172}\emph{Je nachdem daher von zwei ebenen Linien dritter Ordnung die eine drei Wendepuncte, oder statt zweier derselben einen Knoten, oder eine Spitze hat, muss auch die andere, wenn sie der ersteren collinear heissen soll, im ersteren Falle drei Wendepuncte, im zweiten einen Knoten, im dritten eine Spitze haben. Im zweiten und dritten braucht keine anderweitige Bedingung erfüllt zu werden. Im ersten Falle dagegen muss noch, jenachdem sich die Tangenten an den drei Wendepuncten der einen Linie in einem Puncte schneiden, oder nicht, das eine, oder das andere bei der entsprechen sollenden Linie geschehen; und wenn beiderseits die drei Tangenten sich nicht in einem Puncte schneiden, so muss noch die Charakteristik der einen Linie der Charakteristik der anderen gleich sein.}

In \Go{or-4-s40}{§. 40} construirten wir eine krumme Fläche, welche die Eigenschaft besass, dass jeder Schnitt derselben mit einer Ebene, welche einer gewissen Grundebene parallel war, eine Linie der dritten Ordnung mit drei unendlich entfernten Wendepuncten und mit einer dem Abstande \(g'\) der schneidenden Ebene von der Grundebene proportionalen Charakteristik gab. Diese Fläche kann daher als die Repräsentantin aller ebenen Linien der dritten Ordnung mit drei Wendepuncten angesehen werden, indem jede dieser Linien einem gewissen mit der Grundebene parallelen Schnitte der Fläche collinear ist.

Selbst die Linie, bei welcher die Tangenten der drei Wendepuncte sich in einem Puncte treffen, kann man als einen Schnitt dieser Fläche betrachten. Denn je grösser der Abstand \(g'\) der schneidenden Ebene von der Grundebene nach der einen oder der anderen Seite ist, desto mehr liegen die dem Centralpuncte nächsten Puncte der drei hyperbolischen Curven des Schnittes vom Centralpuncte entfernt; desto mehr verschwindet also das von den Asymptoten der auf die Grundebene rechtwinklig projicirten drei Curven gebildete und den Centralpunct als Mittelpunct enthaltende endliche Dreieck gegen die Curven selbst, wie ein blosser Punct; so dass bei einem unendlich grossen \(g'\) der Schnitt sich als eine der in \Go{or-4-s42}{§. 42} betrachteten Linien, nur in unendlicher Vergrösserung, ansehen lässt. Auch stimmt damit die dortige Bemerkung überein, dass die Charakteristik \(g'\) einer solchen Linie unendlich gross ist.

\ShortRule
\NFolio{MB2}{173}\Head{\HeadMark{4-h661}{Eintheilung der Linien der dritten Ordnung in Gattungen}Eintheilung der Linien der dritten Ordnung in Gattungen.}
\SecKey{4-s48}§. 48. Der in \Go{or-4-s2}{§. 2} gemachten Bestimmung zu Folge sollten die Linien der dritten Ordnung nach dem Princip der Collineation in Gattungen vertheilt werden, so dass je zwei dieser Linien, jenachdem sie einander collinear, oder nicht collinear sind, zu einerlei Gattung oder zu verschiedenen gehörten. Eine Gattung würden hiernach die Linien, welche einen Knoten haben, ausmachen; eine zweite Gattung die mit einer Spitze versehenen Linien. Die übrigen Gattungen würden alle mit drei Wendepuncten versehenen Linien enthalten. Die Anzahl dieser Gattungen aber würde unendlich gross sein, da jeder Charakteristik eine besondere Gattung entspräche, und die Charakteristik jeden beliebigen positiven oder negativen, rationalen oder irrationalen Zahlenwerth haben und selbst unendlich gross sein kann.

Wenn nun auch durch Angabe der Charakteristik etwas der Linie Eigenthümliches ausgedrückt wird, und und\Sic{45} die Linie dementsprechend unzählig verschiedene Formen haben kann, so würde doch eine solche Unterscheidung, wo der Uebergang von einer Gattung zur anderen nach dem Gesetze der Stetigkeit durch unendlich viele andere geschähe, nicht eine Classification zu nennen sein. Unter diesen Umständen, und wenn wir die Collineation als oberstes Eintheilungsprincip nicht aufgeben wollen, scheint es am angemessensten, folgende Bestimmung über die Eintheilung in Gattungen festzusetzen: dass je zwei Linien zu verschiedenen Gattungen gerechnet werden, wenn sich, ohne erst eine Messung vorzunehmen, erkennen lässt, dass sie einander nicht collinear sind. Kann man aber ohne vorher angestellte Messung dieses nicht erkennen, so zähle man sie zu einerlei Gattung.

Dieses festgesetzt, werden nach \Go{or-4-s36}{§. 36} die Linien, welche drei Wendepuncte haben, in fünf Gattungen zerfallen. Legen wir nämlich, zunächst nur die sphärischen Linien berücksichtigend, an die Wendepuncte einer solchen drei Berührungskreise, und nehmen für's Erste an, dass sich dieselben nicht in einem Puncte schneiden. Durch sie und durch den Wendekreis wird die Kugelfläche in acht Dreiecke und sechs Vierecke zerlegt, von denen die sechs letzteren und sechs der acht ersteren an den Wendekreis grenzen (\Go{or-4-s35}{§. 35}).

Zu der \Sp{ersten} Gattung rechne man nun alle diejenigen Linien, welche bloss aus einer sich durch die am Wendekreise liegenden sechs Dreiecke windenden Curve bestehen. Die Charakteristik \(g\) jeder dieser Linien ist grösser als \(1\) und von endlicher Grösse.

\NFolio{MB2}{174}Kommt zu einer also geformten Curve ein isolirter Punct hinzu, so rechne man die Linie zur \Sp{zweiten} Gattung; für sie ist \(g=1\).

Bei Linien der \Sp{dritten} Gattung hat sich der isolirte Punct zu einer isolirten Curve erweitert, und es fällt \(g\) zwischen \(1\) und \(0\). --- Aus \Go{or-4-s36}{§. 36} wissen wir, dass sowohl jener Punct und sein Gegenpunct, als diese Curve und ihre Gegencurve, stets in den zwei nicht an den Wendekreis grenzenden Gegendreiecken zu suchen sind.

Die \Sp{vierte} Gattung umfasst alle die Linien, welche aus einer sich durch die sechs Vierecke ziehenden Curve bestehen. Für diese Linien hat \(g\) einen negativen endlichen Werth.

Die \Sp{fünfte} Gattung wird von den Linien gebildet, bei welchen die an die drei Wendepuncte gelegten Tangenten sich in einem Puncte schneiden, und wo \(g\) unendlich gross ist.

Von diesen fünf Gattungen kann man die zweite und die fünfte auch bloss als Uebergangsgattungen betrachten; die zweite als den Uebergang von der ersten zur dritten; die fünfte als den Uebergang von der vierten zur ersten Gattung, da das unendlich grosse \(g\) bei der fünften ebensowohl positiv als negativ genommen werden kann. --- Den hier nicht mit gerechneten Uebergang von der dritten zur vierten Gattung bildet ein System von drei Hauptkreisen, als in welches sich die Linie für \(g=0\) verwandelt (\Go{or-4-s36}{§. 36}).

Zu diesen fünf Gattungen von Linien mit drei Wendepuncten kommen als \Sp{sechste} und \Sp{siebente} Gattung der Inbegriff aller der Linien, bei welchen an die Stelle zweier der drei Wendepuncte das eine Mal ein Knoten, das andere Mal eine Spitze getreten ist.

\SecKey{4-s49}§. 49. Auf gleiche Art, wie die sphärischen, müssen nun auch die ebenen Linien der dritten Ordnung in sieben Gattungen zerfallen, und es wird leicht sein, die Merkmale anzugeben, an denen jede Gattung einzeln erkannt wird. Hat nämlich die zu beurtheilende Linie nur einen Wendepunct und statt der beiden anderen einen Knoten, oder eine Spitze, so gehört sie im ersteren Falle zur sechsten, im letzteren zur siebenten Gattung. Hat sie dagegen drei Wendepuncte, so lege man an diese Puncte drei Tangenten. Schneiden sich dieselben in einem Puncte, so ist die Linie zur fünften Gattung zu rechnen. Im entgegengesetzten Falle wird die Ebene von den drei Tangenten und von der die drei Wendepuncte verbindenden Geraden im Allgemeinen, d. h. wenn keine zwei dieser vier Geraden einander parallel sind, in zwei endliche Dreiecke, ein endliches Viereck und acht unendliche Theile zerlegt (vergl. \Go{or-fig-MB2_175.22}{Fig. 22}). Wird diese Figur auf die Kugel projicirt, so geben die zwei ebenen Dreiecke zwei sphärische Dreiecke und das ebene Viereck ein sphärisches \NFolio{MB2}{175}Viereck; den acht unendlichen Theilen aber entsprechen auf der Kugel abwechselnd Drei- und Vierecke, so dass an die Seiten der Dreiecke bloss Vierecke, und umgekehrt, grenzen\Fn{In der Figur sind die den sphärischen Drei- und Vierecken entsprechenden Räume resp. mit \(+\) und \(-\) bezeichnet.}. Da nun eine sphärische Linie der vierten Gattung sich durch alle Vierecke windet, so wird zu derselben Gattung auch die ebene Linie zu zählen sein, wenn ein Theil derselben innerhalb des endlichen Vierecks enthalten ist. Findet sich im Vierecke nichts von der Linie vor, so gehört sie zu einer der drei ersten Gattungen, und zwar zur zweiten, wenn sie einen isolirten Punct hat; in Ermangelung desselben zur ersten oder dritten Gattung. Um hierüber zu entscheiden, untersuche man auf die in \Go{or-4-s14}{§. 14} angegebene Weise, ob die Linie aus einer einzigen Curve besteht, oder aus zweien zusammengesetzt ist. Denn im ersteren Falle ist sie eine Linie der ersten, im letzteren der dritten Gattung.

\Figs{\OneFig{MB2_175.22}{22}}
Ein anderes Verfahren, um die erste und die dritte Gattung von einander zu unterscheiden, ist folgendes. Man sehe zu, ob die ebene Linie eine Curve, sie heisse \(\lambda\), enthält, welche, sich ununterbrochen (durch mit \(+\) bezeichnete, also dreieckige Räume) fortziehend, zwei nach entgegengesetzten Richtungen sich erstreckende unendliche Aeste hat. Beim Dasein einer solchen Curve unterscheidet sich nun eine Linie der ersten Gattung von einer der dritten dadurch, dass erstere aus \(\lambda\) allein besteht. Ist aber eine Curve, wie \(\lambda\), nicht vorhanden, so zeichnet sich die dritte Gattung vor der ersten dadurch aus, dass sich bei ihr eine endliche in sich zurücklaufende Curve vorfindet. --- Der Grund hiervon ist, dass sich die nur mit einem Paare unendlicher Aeste versehene Curve \(\lambda\) auf die Kugel als eine einfache Curve projicirt, die vom Hauptkreise \(\nu\) (\Go{or-4-s13}{§. 13}), welcher mit der Ebene von \(\lambda\) parallel ist, nur in einem Puncte geschnitten wird, und dass, wenn eine Curve, wie \(\lambda\), fehlt, der Hauptkreis \(\nu\) mit der einfachen zur sphärischen Projection der Linie gehörenden Curve drei Puncte gemein haben muss und folglich nicht auch noch die Zwillingscurve, dafern diese vorhanden ist, treffen kann.

Es wären jetzt noch die Modificationen hinzuzufügen, welche die \NFolio{MB2}{176}voranstehenden Regeln erleiden, wenn einer oder etliche der merkwürdigen Puncte der Linie oder eine der durch diese Puncte bestimmten Geraden in die Unendlichkeit rücken. Da aber die Entwickelung dieser Modificationen durchaus keine Schwierigkeit hat, so genüge es, den Blick noch einmal auf die fünf \emph{Newton}'schen Parabeln, als ein hierher gehöriges Beispiel, zu lenken und zu bemerken, dass die parabola pura, jenachdem die an ihre zwei symmetrischen Wendepuncte gelegten Tangenten nach dem Scheitel zu convergiren, oder divergiren, oder mit einander parallel sind, eine Linie der ersten, oder vierten, oder fünften Gattung repräsentirt, während die vier übrigen Parabeln als Stellvertreterinnen der vier übrigen Gattungen sich betrachten lassen.

Noch weniger kann hier die Entwickelung der verschiedenen \Sp{Arten} von Linien, welche zu jeder der sieben Gattungen gehören, eine Stelle finden. Ich bemerke nur in dieser Hinsicht, dass auf der Kugel die verschiedenen zu einer und derselben Gattung gehörenden Arten sich durch die Lage unterscheiden, welche der mit der Projectionsebene parallele Hauptkreis gegen die die Gattung repräsentirende sphärische Linie hat, und dass man sich daher schon dadurch einen ungefähren Begriff von den Formen der verschiedenen Arten derselben Gattung verschaffen kann, dass man eine Kugel mit der darauf verzeichneten die Gattung vorstellenden Linie in weiter Entfernung aus verschiedenen Gesichtspuncten betrachtet und dabei sich jedesmal die den scheinbaren Rand der Kugel treffenden Linientheile in unendliche Aeste verwandelt denkt.

\selectlanguage{german}\frenchspacing
\UnitStart{5}{No. 5}{5. Selbstanzeige zur Abhandlung: Ueber die Grundformen der Linien der dritten Ordnung (1848)}
\Source{\emph{Leipziger Sitzungsberichte}~2 (1848). \emph{Gesammelte Werke}~II (1886), pp.~177--182}
\PaperTitle{\NFolio{MB2}{177}Selbstanzeige zur Abhandlung: Ueber die Grundformen der Linien der dritten Ordnung.}
\Center{[Berichte über die Verhandlungen der Königlich Sächsischen Gesellschaft der Wissenschaften, 1848, p. 12--15.]}
\NFolio{MB2}{179}Der Zweck, welchen ich bei Abfassung dieser Abhandlung verfolgte, war die Auffindung einer möglichst naturgemässen Grundlage für die Classification der Linien der dritten Ordnung. Ich ging zu diesem Ende von den in meinem barycentrischen Calcul erörterten Verwandtschaften der Collineation und der Affinität aus, zwei Begriffen, welche, soweit als es hier nöthig ist, sich also erklären lassen, dass zwei ebene Curven einander collinear heissen, wenn die eine als perspectivisches Bild der anderen betrachtet werden kann, wenn also beide aus einem und demselben Kegel geschnitten werden können, und dass in dem besonderen Falle, wenn bei der perspectivischen Lage der beiden Curven der Ort des Auges unendlich entfernt ist, und daher beide die Schnitte eines und desselben Cylinders sind, die eine Curve der anderen und jeder dritten, welche der anderen ähnlich ist, affin genannt wird.

Alle Linien der zweiten Ordnung sind hiernach collinear verwandt; denn sie können alle aus einem und demselben Kegel geschnitten werden. Von den zwei Hauptarten --- Ellipsen und Hyperbeln ---, in welche sie zerfallen, sind alle zu einer nnd\Sic{46} derselben Hauptart gehörigen einander affin. Ausserdem gibt es noch eine Uebergangsart --- die Parabel ---, und es weiss Jeder, dass alle Parabeln einander ähnlich sind.

Da hiernach die verschiedenen Arten der Linien zweiter Ordnung durch die Verwandtschaften, in denen sie zu einander stehen, sich bestimmen lassen, so versuchte ich es, die verwandtschaftlichen Beziehungen als Eintheilungsprincip auch bei den Linien dritter Ordnung anzuwenden. Hier tritt aber der die Untersuchung etwas weitläufiger machende Umstand entgegen, dass nicht eben so, wie alle Linien zweiter Ordnung, auch alle zur dritten gehörigen einander collinear sind. Ich wurde hierdurch veranlasst, die Linien dritter Ordnung, ehe ich sie nach \Sp{Arten} zu sondern unternahm, nach einem \NFolio{MB2}{180}höheren Collectivbegriff, nach \Sp{Gattungen}, zu ordnen, so dass alle Linien dritter Ordnung, welcher\Sic{47} einander collinear sind und somit aus einem und demselben Kegel geschnitten werden können, zu einer und derselben Gattung gerechnet, und dann erst alle Linien derselben Gattung, welche einander zugleich affin sind, unter einerlei Art dieser Gattung gruppirt werden.

Jede Gattung wird demnach durch eine besondere Kegelfläche repräsentirt. Eine solche hat eine ungleich weniger einfache Form, als die gewöhnliche Kegelfläche mit kreisförmiger Basis. Man kann sie aber sich leicht zur Anschauung durch die Curve bringen, in welcher eine um die Spitze des Kegels, als Mittelpunct, mit einem beliebigen Halbmesser beschriebene Kugelfläche geschnitten wird. Diese sphärische Curve ist offenbar identisch mit der Centralprojection irgend einer der aus der Kegelfläche zu schneidenden ebenen Curven auf die Kugel, so wie umgekehrt die Projection der sphärischen Curve durch gerade aus dem Mittelpuncte der Kugel gezogene Linien auf beliebig gelegte Ebenen Schnitte des Kegels, und folglich nichts als Linien einer und derselben Gattung gibt. Man kann daher auch diese sphärische Curve als Repräsentantin der Gattung ansehen und somit alle die verschiedenen Gattungen durch eben so viel verschiedene Curven auf der Kugel vorstellig machen.

Schon hieraus ist ersichtlich, welchen Vortheil es gewährt, statt der \emph{ebenen} Linien dritter Ordnung für's Erste ihre Centralprojectionen auf eine Kugelfläche oder die \emph{sphärischen} Linien dritter Ordnung zu betrachten. Denn während in der Ebene die Linien zunächst nach Arten, und diese Arten nach Gattungen zu gruppiren sind, schmelzen auf der Kugel die verschiedenen Arten einer Gattung in eine Form zusammen, und man hat es hier folglich mit nur so viel verschiedenen Formen zu thun, als es in der Ebene Gattungen gibt. Hierzu kommt noch der beachtenswerthe Umstand, dass die unendlichen Aeste, mit denen eine \emph{ebene} Linie dritter Ordnung immer begleitet ist, dadurch aber, fast möchte ich sagen, entstellt und zerrissen erscheint, auf der Kugel wegfallen, indem eine \emph{sphärische} Linie dritter Ordnung, so wie eine sphärische algebraische Linie überhaupt, nur aus einer in sich zurücklaufenden Curve, oder etlichen dergleichen besteht und sich somit ungleich einfacher und übersichtlicher, als die ebene Linie, gestaltet.

Auf diese Art, und indem ich bloss das Gesetz der Stetigkeit und den Satz berücksichtigte, dass eine sphärische Linie dritter Ordnung von einem grössten Kreise entweder in drei Paaren oder in einem Paare einander gegenüber liegender Puncte geschnitten wird, wurde ich in den Stand gesetzt, die wesentlich verschiedenen Formen, \NFolio{MB2}{181}welche eine solche Linie möglicher Weise haben kann, im Voraus zu bestimmen, --- eine Untersuchung, die mich noch zu einigen anderen, die Natur sphärischer Linien überhaupt betreffenden mir merkwürdig scheinenden Ergebnissen hinleitete. So ist es --- um nur eines derselben anzuführen, --- nicht möglich, zwei einander gegenüberliegende Puncte der Kugelfläche durch eine sphärische Curve zu verbinden, welche, von der Hälfte eines grössten Kreises verschieden, keine merkwürdigen Puncte --- nicht wenigstens einen Wendepunct --- hat.

Ob nun den Linien dritter Ordnung diese aus den einfachsten geometrischen Betrachtungen erhaltenen Formen auch in Folge ihrer algebraischen Gleichung zukommen, ist eine Frage, welche sich erst durch Calcul entscheiden lässt. Denn wenn auch die Formen, welche die Gleichung gibt, unter den geometrisch erhaltenen sich vorfinden müssen, so wäre es doch möglich, dass nicht alle letzteren auch aus der Gleichung hergeleitet werden könnten. Eine analytische Discussion zeigt indessen, dass alle jene geometrischen Formen auch algebraisch begründet sind, indem sie ganz mit denen übereinkommen, welche die Projection der fünf \emph{Newton}'schen Parabeln auf die Kugel gibt.

\emph{Newton} stellt nämlich in seiner \emph{Enumeratio linearum tertii ordinis}\Fn{\emph{Newton}, Analysis per quantitatum series, fluxiones ac differentias, cum enumeratione linearum tertii ordinis (1723): V, Genesis curvarum per umbras (p. 93).} ohne Beweis den Satz auf: dass eben so, wie der Kreis, wenn er einem leuchtenden Puncte vorgehalten wird, durch seinen Schatten alle Linien zweiter Ordnung gibt, fünf divergirende Parabeln durch ihren Schatten alle Linien der dritten erzeugen.

Dieses schöne Theorem wurde stets als eines der schwierigsten betrachtet, und es scheint, wie sich \emph{Chasles} in seiner Geschichte der Geometrie\Fn{\emph{Chasles}, Aperçu historique sur l'origine et le developpement\Sic{48} des méthodes en géométrie, Chap. IV, §. 4 (Seite 143 der \emph{Sohnke}'schen Uebersetzung).} darüber ausdrückt, dass die analytischen Betrachtungen, aus welchen mehrere Geometer die hinreichenden Beweise für die Wahrheit des Theorems geschöpft haben, nicht in die Natur und die Grundidee desselben eingedrungen sind.

Ob und in wie weit es mir in der bald erscheinenden Abhandlung gelungen ist, einen einfachen und concinnen Beweis jenes \emph{Newton}'schen Satzes zu geben und damit das wahre Princip der Classification der zur dritten Ordnung gehörigen Linien genügend zu begründen, überlasse ich dem Urtheile Anderer. Der Calcul, dessen ich mich hierbei bedient habe, ist der sphärische Algorithmus, \NFolio{MB2}{182}welcher von mir in der von der Jablonowski'schen Gesellschaft vor zwei Jahren herausgegebenen Sammlung von Abhandlungen veröffentlicht worden\Fn{Vergl. p. 1--54 des vorliegenden Bandes.}. Da ich nicht voraussetzen konnte, dass allen Lesern meiner jetzigen Abhandlung die vorige zu Gesicht gekommen sei, so habe ich hier den gedachten Algorithmus von Neuem auseinandergesetzt, dieses jedoch auf eine einfachere, wenn auch weniger geometrische Weise, indem ich ihn auf die allbekannten Sätze vom Gleichgewichte zwischen Kräften, welche auf einen frei beweglichen Punct wirken, basirte.

Weiter folgende Untersuchungen, die ich mit Hülfe dieses Calculs über die Natur und die gegenseitigen verwandtschaftlichen Beziehungen der Linien dritter Ordnung angestellt habe, sind nicht wohl eines Auszugs fähig.

\selectlanguage{german}\frenchspacing
\UnitStart{6}{No. 6}{6. Ueber die Gestalt sphärischer Curven, welche keine merkwürdigen Puncte haben (1848)}
\Source{\emph{Leipziger Sitzungsberichte}~2 (1848). \emph{Gesammelte Werke}~II (1886), pp.~183--188}
\PaperTitle{\NFolio{MB2}{183}Ueber die Gestalt sphärischer Curven, welche keine merkwürdigen Puncte haben.}
\Center{[Berichte über die Verhandlungen der Königlich Sächsischen Gesellschaft der Wissenschaften, 1848, p. 179--182.]}
\SecKey{6-s1}\NFolio{MB2}{185}§. 1. \emph{Wenn an eine sphärische von merkwürdigen Puncten freie Curve --- also an eine sphärische Curve, welche weder Wendepuncte, noch Spitzen oder Ecken hat und auch nicht sich selbst schneidet, --- ein Hauptkreis berührend gelegt wird, und wenn die vom Berührungspuncte \(A\) aus nach der einen Seite fortgesetzte Curve dem Kreise wieder begegnet} (vergl. \Go{or-fig-MB2_185.1}{Fig. 1}), \emph{so ist der im Kreise von \(A\) nach derselben Seite bis zum Schnittpuncte \(B\) fortgezählte Bogen grösser als ein Halbkreis.}

Von der Richtigkeit dieses Satzes wird man sich leicht durch folgende Betrachtung überzeugen. --- Die im Satze bemerkten Richtungen, nach welchen die Curve fortgesetzt, und im Kreise fortgezählt werden soll, nenne man die positiven Richtungen der Curve und des Kreises; sie sind in der \Go{or-fig-MB2_185.1}{Figur 1} durch Pfeile angedeutet. Während nun der die Curve in \(A\) berührende Kreis, welcher \(a\) heisse, seine Lage unverändert behält, lasse man einen zweiten Hauptkreis \(c\) berührend an der Curve sich fortbewegen, so dass sein Berührungspunct \(C\), von \(A\) ausgehend, in der Curve nach deren positiver Richtung fortrückt. Der Durchschnitt von \(c\) mit \(a\), und zwar derjenige \(D\), welcher in \(c\) nach der positiven Seite hin liegt, wird zunächst der dem \(A\) gegenüberliegende Punct \(A'\) sein und von hier aus ununterbrochen in positiver Richtung in \(a\) fortgehen, bis der Berührungspunct \(C\) wieder in den Kreis \(a\) getreten ist, d. h. bis zum Durchschnitte der Curve mit \(a\). Sollte jedoch dieser Eintritt von \(C\) in \(a\) noch nicht erfolgt sein, wenn \(D\) bis \(A\) gekommen, so kann er auch später nicht stattfinden. Denn befände sich, bei der Coïncidenz von \(D\) mit \(A\), \(C\) erst im Curvenpuncte \(C_m\) \NFolio{MB2}{186}(vergl. \Go{or-fig-MB2_186.2}{Fig. 2}), so würde in Folge der vorausgesetzten Natur der Curve ihr weiterer Fortgang innerhalb des Raumes enthalten sein, welcher vom Curvenbogen \(AC_m\) und dem ihn berührenden Kreisbogen \(C_mA\) umschlossen wird. Der Eintritt der Curve in \(a\) muss daher, wenn anders ein solcher stattfindet, in dem von \(A'\) nach der positiven Seite hin liegenden Halbkreise von \(a\), etwa in \(B\), geschehen und folglich in \(a\) von \(A\) nach derselben Seite hin um mehr als einen Halbkreis entfernt liegen.

\Figs{\OneFig{MB2_185.1}{1}}
Trifft der von \(A\) nach der positiven Seite sich erstreckende Theil der Curve den Kreis \(a\) in \(B\), so kann nicht auch der von \(A\) nach der negativen Seite hin gehende Curvenbogen dem \(a\) begegnen. Denn die nächste Begegnung müsste aus demselben Grunde, wie vorhin, in dem von \(A\) nach der negativen Seite liegenden Halbkreise geschehen. Zu dem Ende müsste aber der negative Curvenbogen den positiven \(AB\) irgendwo durchgehen, welches gegen die Natur der Curve ist, und wir schliessen daher:

\Figs{\OneFig{MB2_186.2}{2}}
\emph{Von den zwei vom Berührungspuncte \(A\) ausgehenden Theilen der Curve kann nur einer dem Berührungskreise \(a\) wieder begegnen.}

\SecKey{6-s2}§. 2. Die Begegnung in \(B\) ist entweder eine zweite Berührung, oder ein Durchschnitt der Curve mit dem Kreise \(a\). Im ersteren Falle ist die Curve bis auf die zwei Berührungspuncte \(A\) und \(B\) ganz auf der einen Seite des Kreises enthalten, und jede ihrer beiden Seiten endigt sich mit einer sich immer mehr verengernden Spirale (vergl. \Go{or-fig-MB2_186.3}{Fig. 3}). Der Kreis \(a\) aber wird in \(A\) und \(B\) in zwei ungleiche Hälften getheilt, dergestalt, dass man von jedem Puncte der kleineren Hälfte, von keinem aber der grösseren, zu jedem Puncte der Curve gelangen kann, ohne den Kreis oder die Curve zu überschreiten.

\Figs{\OneFig{MB2_186.3}{3}}
Es kann auch geschehen, dass keiner der zwei vom Berührungspuncte ausgehenden Theile der Curve dem Berührungskreise wieder begegnet, wie weit sie auch fortgesetzt werden mögen. Die Curve ist alsdann bis auf den einen Berührungspunct ganz auf der einen Seite des Kreises enthalten und hat entweder die vorhin beschriebene zweifach spiralförmige Gestalt (vergl. \Go{or-fig-MB2_186.3}{Fig. 3}), woran man sich jetzt \NFolio{MB2}{187}etwa in \(C\) den Berührungskreis gelegt zu denken hat; oder sie ist eine einfache in sich zurückkehrende Linie.

Es bleibt noch der Fall zu betrachten übrig, wenn die von einem Halbkreise\Sic{49} berührte Curve nach der einen Seite vom Berührungspuncte hin vom Kreise geschnitten wird. Lassen wir hierbei den Kreis nach derselben Seite hin an der Curve berührend sich fortbewegen, und nehmen wir an, dass seine nächste Begegnung mit der Curve stets ein Durchschnitt bleibe (vergl. \Go{or-fig-MB2_187.4}{Fig. 4}), nie in eine Berührung übergehe, so tritt zu dem nach \Go{or-6-s2}{§. 2} gleich Anfangs auf der anderen Seite des Berührungspunctes und innerhalb des Kreises liegenden Theile der Curve ein immer grösserer Theil derselben in die vom Kreise umschlossene Halbkugelfläche, und es gibt mithin keinen Punct der Curve, der nicht sammt ihrem ganzen vorhergehenden Theile durch fortgesetzte Bewegung des Berührungskreises in die von ihm umgrenzte Halbkugel gebracht werden könnte.

\Figs{\OneFig{MB2_187.4}{4}}
Sollte sich die in der Curve auf den Berührungspunct nächstfolgende Begegnung mit dem Berührungskreise aus einem Durchschnitte durch Zusammengehen desselben mit dem nächst weiter folgenden Durchschnitte in eine Berührung verwandeln, so tritt der soeben zuerst bemerkte Fall ein, und die Curve ist alsdann, bis auf die zwei einander nicht diametral gegenüberliegenden Berührungspuncte, innerhalb des Berührungskreises enthalten.

\SecKey{6-s3}§. 3. \emph{Eine sphärische Curve ohne merkwürdige Puncte kann nach diesem Allen drei verschiedene Formen haben. Denn entweder kehrt sie in sich zurück, oder sie läuft nach beiden Seiten in zwei sich verengernde Spiralen aus, oder sie bildet eine einzige Spirale, welche, nach der einen Seite sich verengernd, nach der anderen sich erweiternd und dabei einem Hauptkreise oder auch der hohlen Seite einer anderen in sich zurücklaufenden Curve, welche keine merkwürdigen Puncte hat und daher kleiner als ein Hauptkreis ist, sich asymptotisch nähert. Immer aber lässt sich ein Hauptkreis angeben, welcher sie ganz umschliesst, ohne sie zu treffen; woraus schliesslich noch folgt, dass keine zwei Puncte einer von merkwürdigen Puncten freien sphärischen Curve einander gegenüberliegen können.}

\selectlanguage{german}\frenchspacing
\UnitStart{7}{No. 7}{7. Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen … (1852)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~4 (1852). \emph{Gesammelte Werke}~II (1886), pp.~189--204}
\PaperTitle{\NFolio{MB2}{189}Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen der Planimetrie zu gelangen.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft d. Wissenschaften, math.-phys. Klasse, 1852, Bd. 4, p. 41--54\Fn{Abgedruckt in Crelle's Journal für die reine und angewandte Mathematik, Bd. 52 (1856).}.]}
\SecKey{7-s1}\NFolio{MB2}{191}§. 1. Unter den drei Theilen, in welche man die Geometrie, der Natur des Raumes gemäss, getheilt hat, ist die Longimetrie der bei weitem einfachste. Denn hier kommen bloss ein System von Puncten in einer Geraden und Relationen zwischen den gegenseitigen Entfernungen der Puncte in Betracht. Alle diese Relationen aber ergeben sich durch wiederholte Anwendung der einfachsten unter ihnen, welche besagt, dass, wenn zwei Abschnitte einer Geraden einen Grenzpunct gemein haben, und auf verschiedenen Seiten desselben die beiden anderen Grenzpuncte liegen, der zwischen diesen anderen begriffene Abschnitt der Summe der zwei ersteren Abschnitte gleich ist. Oder allgemeiner, und in Zeichen ausgedrückt: Sind \(A\), \(B\), \(C\) drei Puncte einer Geraden, so ist immer, in welcher Ordnung auch die drei Puncte in der Geraden auf einander folgen mögen,
\[AB+BC=AC,\]
dafern nur auf die durch die Stellung der Buchstaben in den Ausdrücken der Abschnitte bestimmten Richtungen und auf die dadurch bedingten Vorzeichen der Abschnitte gehörige Rücksicht genommen wird.

Ungeachtet dieser grossen Einfachheit der Longimetrie sind doch bereits mehrere sehr merkwürdige in ihr Gebiet gehörige Untersuchungen geführt worden. Schon in den mathematischen Sammlungen des \emph{Pappus} (7. Buch) findet sich eine lange Reihe von Sätzen, Relationen zwischen Abschnitten einer Geraden betreffend, und die neueren Geometer haben theils diese Sätze erweitert, theils neue hinzugefügt.

In der letztvergangenen Zeit ist es mir gelungen, diesen Sätzen eine noch grössere Erweiterung zu geben, indem ich auf eine Methode gekommen bin, durch welche zu jedem auf ein System von Puncten in einer Geraden sich beziehenden Satze ein entsprechender Satz für \NFolio{MB2}{192}ein System von Puncten in einer Ebene gefunden werden kann. Ich gelangte hierzu durch die Betrachtung, dass, wenn zwischen mehreren Abschnitten einer Geraden eine Gleichung bestehen soll, und wenn die Grenzpuncte aller Abschnitte bis auf einen unmittelbar gegeben sind, dieser eine Punct durch die Gleichung bestimmt, deshalb aber nicht immer construirbar ist, indem es geschehen kann, dass sein Abstand von einem der gegebenen Puncte, und somit auch von allen übrigen, von complexer Form, und er selbst folglich in der Geraden imaginär wird. Man weiss aber jetzt, dass ein solcher Punct zwar nicht in der Geraden, in welcher er eigentlich liegen soll, aber doch in einer durch die Gerade zu legenden Ebene als ein reeller Punct construirt werden kann. Ist nämlich \(A\) einer der in der Geraden gegebenen Puncte, \(P\) der gesuchte, und findet sich der Abschnitt
\[AP=x+y\sqrt{-1},\]
so ist \(P\) derjenige Punct der Ebene, dessen rechtwinklige Coordinaten gleich \(x\) und \(y\) in Bezug auf die Gerade, als Axe der Abscissen, und den Punct \(A\), als Anfangspunct, sind.

Man kann hierdurch veranlasst werden, gleich von vorn herein die Grenzpuncte aller in der Gleichung vorkommenden Abschnitte als imaginäre Puncte der Geraden und somit als reelle Puncte der Ebene zu betrachten. Die Gleichung selbst wird bei dieser Ansicht eine, oder vielmehr zwei Relationen ausdrücken, welcher\Sic{50} einer ebenen Figur zukommen und derjenigen Relation entsprechen, welche dieselbe Gleichung ursprünglich in Bezug auf ein System von Puncten in einer Geraden darstellt.

Um diese zwei Relationen für die Ebene zu erhalten, könnte man die Abstände der Grenzpuncte der Abschnitte von einem und demselben Puncte der Geraden, als Anfangspuncte, gleich
\[x+y\sqrt{-1}, \quad x'+y'\sqrt{-1},\]
u. s. w. setzen, wodurch die Abschnitte selbst, als Differenzen je zweier dieser Abstände, gleichfalls von complexer Form würden. Die Substitution dieser complexen Ausdrücke für die Abschnitte in der Gleichung zwischen letzteren gäbe alsdann ein Resultat von der Form
\[X+Y\sqrt{-1}=0,\]
wo \(X\), sowie \(Y\), eine reelle Function der Coordinaten \(x\) und \(y\), \(x'\) und \(y'\), u. s. w. der Puncte der ebenen Figur ist. Die zwei Relationen selbst aber würden
\[X=0 \text{ und } Y=0\]
sein.

\SecKey{7-s2}\NFolio{MB2}{193}§. 2. Indessen kann man einen für die Mehrzahl der hierher gehörenden Relationen ungleich geeigneteren Weg einschlagen, um \emph{von der Geraden durch das Gebiet des Imaginären zu der Ebene} zu gelangen. Folgendes ist eine nähere Bezeichnung dieses Weges.

Sind \(A\) und \(B\) zwei Puncte einer Ebene, so unterscheide man den reellen und den complexen Werth der Strecke \(AB\).

Zur Angabe des reellen Werthes ist zuvor eine Linieneinheit festzusetzen, und von den zwei Richtungen, nach denen die durch \(A\) und \(B\) zu legende gerade Linie durchgangen werden kann, zu bestimmen, welche die positive sein soll. Der reelle Werth von \(AB\) ist alsdann die Zahl, nach welcher \(AB\) von der Linieneinheit gemessen wird, und diese Zahl ist positiv oder negativ zu nehmen, jenachdem die Richtung von \(A\) nach \(B\) die positive oder die negative Richtung der Linie ist.

Um den complexen Werth der Strecke angeben zu können, muss nächst den vorigen zwei Stücken eine beliebige Richtung in der Ebene als Normalrichtung, und von dem doppelten Sinne, nach welchem eine Linie in der Ebene gedreht werden kann, der eine als der positive vorher noch festgesetzt werden. Nach diesen Bestimmungen ist der complexe Werth von \(AB\) gleich dem reellen Werthe von \(AB\), multiplicirt in eine gewisse Function des Winkels der Linie \(AB\) mit der Normalrichtung, d. i. des Winkels, um welchen eine Linie, welche die Normalrichtung hat, in positivem Sinne gedreht werden muss, bis ihre Richtung mit der positiven Richtung der Linie \(AB\) identisch wird. Die Winkelfunction aber ist, wenn \(\alpha\) den Winkel bezeichnet, die bekannte
\[\cos\alpha+\sqrt{-1}.\sin\alpha,\]
die im Folgenden kurz durch \(\varphi(\alpha)\) ausgedrückt werde. --- Bezeichnen wir daher den reellen Werth der Strecke \(AB\) einfach mit \(AB\), ihren complexen Werth aber mit \([AB]\), und eine Linie, welche die Normalrichtung hat, mit \(x\), so ist
\[[AB]=AB.\varphi(x^{\wedge}AB).\]

Hieraus ist zunächst leicht ersichtlich, dass für je drei beliebige Puncte \(A\), \(B\), \(C\) der Ebene
\[[AB]+[BC]=[AC]\]
ist. Denn in Folge der Natur der Function \(\varphi\) drückt diese Gleichung nichts Anderes aus, als dass, wenn man die Puncte \(A\), \(B\), \(C\) das eine Mal auf die Linie \(x\), das andere Mal auf eine in der Ebene auf \(x\) perpendiculare Linie rechtwinklig projicirt, in dem einen, wie im anderen Falle die Summe der Projectionen von \(AB\) und von \NFolio{MB2}{194}\(BC\) der Projection von \(AC\) gleich ist. Zwischen den complexen Werthen der gegenseitigen Abstände irgend dreier Puncte in einer Ebene besteht demnach dieselbe einfache Relation, wie zwischen den reellen Werthen der Abstände, wenn die drei Puncte in einer Geraden liegen. Da nun, wie schon im Eingange bemerkt worden, jede zusammengesetztere Relation zwischen Abschnitten einer Geraden als das Resultat der Verbindung solcher einfachen Gleichungen zwischen den gegenseitigen Abständen dreier Puncte anzusehen ist, und da dieselben einfachen Gleichungen auch zwischen je drei Puncten der Ebene stattfinden, nur dass hier die complexen Werthe der Abstände statt der dortigen reellen zu setzen sind: so muss jede identische Gleichung zwischen den gegenseitigen Abständen von Puncten in einer Geraden auch dann noch bestehen, wenn man die Puncte in einer Ebene beliebig liegend annimmt, die Abstände aber nicht mehr in reeller, sondern in complexer Bedeutung gelten lässt. Durch weitere Entwickelung der also aufgefassten Gleichung, was insbesondere mit Anwendung der bekannten Eigenschaften der Function \(\varphi\):
\[\varphi(\alpha).\varphi(\beta)=\varphi(\alpha+\beta) \text{ und } \frac{\varphi(\alpha)}{\varphi(\beta)}=\varphi(\alpha-\beta)\]
zu bewerkstelligen sein wird, reducirt sich die Gleichung, wie im Obigen, auf die Form
\[X+Y\sqrt{-1}=0,\]
und die Gleichungen
\[X=0, \quad Y=0\]
liefern die gesuchten Beziehungen.

Die nachstehend behandelten zwei Beispiele (I, II) werden den Gegenstand in ein noch helleres Licht setzen. Dabei werde ich zugleich Gelegenheit nehmen, den Gebrauch eines Algorithmus für Winkel zu zeigen, der demjenigen entspricht, dessen ich mich zuerst in meinem »barycentrischen Calcul« für Linien, Dreiecksflächen und Tetraëder bedient habe, --- eines Algorithmus, der mit Anwendung von Zeichen für Dinge, denen keine Grösse, bloss Lage zukommt, die arithmetischen Beziehungen zwischen den Theilen der Figur durch Formeln darstellt, welche für alle möglichen Lagen Gültigkeit haben (vergl. »Baryc. Calcul«, Schluss der Vorrede).

\ShortRule
\NFolio{MB2}{195}\Head{\HeadMark{7-h716}{I. Reduction eines Vierecks auf ein Dreieck}I. Reduction eines Vierecks auf ein Dreieck.}
\SecKey{7-s3}§. 3. Sind \(A\), \(B\), \(C\), \(D\) vier beliebige Puncte einer Geraden, so ist
\[BC=BD-CD, \quad CA=CD-AD, \quad AB=AD-BD.\]

Multiplicirt man diese drei Gleichungen resp. mit \(AD\), \(BD\), \(CD\), und addirt sie hierauf, so kommt
\[AD.BC+BD.CA+CD.AB=0.\]

Es muss daher auch, wenn vier Puncte \(A\), .., \(D\) irgendwie in einer Ebene liegen, die Relation bestehen
\[\EqKey{or-eq-719-1}[AD][BC]+[BD][CA]+[CD][AB]=0. \tag{1}\]
Nun ist
\[[AD]=AD.\varphi(x^{\wedge}AD) \text{ und } [BC]=BC.\varphi(x^{\wedge}BC),\]
folglich
\[[AD][BC]=AD.BC.\varphi(x^{\wedge}AD+x^{\wedge}BC);\]
und ähnlicherweise lassen sich die beiden anderen Glieder in \Go{or-eq-719-1}{(1)} umformen. Setzt man daher der Kürze willen
\[AD.BC=p, \quad BD.CA=q, \quad CD.AB=r \tag{2}\]
und
\[\EqKey{or-eq-719-3}\left\{\begin{aligned} x^{\wedge}AD+x^{\wedge}BC&=\alpha, \\ x^{\wedge}BD+x^{\wedge}CA&=\beta, \\ x^{\wedge}CD+x^{\wedge}AB&=\gamma, \end{aligned}\right. \tag{3}\]
so verwandelt sich \Go{or-eq-719-1}{(1)} in
\[p.\varphi(\alpha)+q.\varphi(\beta)+r.\varphi(\gamma)=0,\]
eine Gleichung, die durch Trennung ihres reellen Theiles vom imaginären in die zwei zerfällt
\[\EqKey{or-eq-719-4}\left\{\begin{aligned} p\cos\alpha+q\cos\beta+r\cos\gamma&=0, \\ p\sin\alpha+q\sin\beta+q\Sic{51}\sin\gamma&=0. \end{aligned}\right. \tag{4}\]

Seien nun, um dieses Resultat anschaulich auszudrücken, \(f\), \(g\), \(h\) drei in einer Ebene liegende und sich nicht in einem Puncte schneidende Gerade, welche mit einer vierten Geraden \(v\) der Ebene Winkel bilden, die resp. gleich \(\alpha\), \(\beta\), \(\gamma\) sind. Man nenne die Durchschnitte von \(g\) mit \(h\), von \(h\) mit \(f\), von \(f\) mit \(g\) resp. \(F\), \(G\), \(H\), so ist
\[\EqKey{or-eq-720-5}v^{\wedge}GH=\alpha, \quad v^{\wedge}HF=\beta, \quad v^{\wedge}FG=\gamma. \tag{5}\]

Nächstdem hat man
\[[GH]+[HF]+[FG]=0,\]
d. i., wenn man \(v\) zur Normalrichtung nimmt,
\[GH.\varphi(\alpha)+HF.\varphi(\beta)+FG.\varphi(\gamma)=0,\] \NFolio{MB2}{196}eine Gleichung, die sich, wie die vorige
\[p.\varphi(\alpha)+q.\varphi(\beta)+r.\varphi(\gamma)=0,\]
in die zwei spaltet
\[\begin{aligned} GH\cos\alpha+HF\cos\beta+FG\cos\gamma&=0, \\ GH\sin\alpha+HF\sin\beta+FG\sin\gamma&=0. \end{aligned}\]

Hieraus aber und aus \Go{or-eq-719-4}{(4)} folgt
\[GH:HF:FG=\sin(\gamma-\beta):\sin(\alpha-\gamma):\sin(\beta-\alpha)=p:q:r,\]
also
\[\EqKey{or-eq-722-6}GH:HF:FG=AD.BC:BD.CA:CD.AB. \tag{6}\]

Ferner ist nach \Go{or-eq-720-5}{(5)} und \Go{or-eq-719-3}{(3)} zu schliessen
\[v^{\wedge}FG-v^{\wedge}HF=x^{\wedge}CD+x^{\wedge}AB-x^{\wedge}BD-x^{\wedge}CA.\]
Sowie aber allgemein, wenn \(a\), \(b\), \(c\) drei in einer Geraden liegende Puncte bedeuten,
\[ac-ab=bc\]
ist, \emph{so ist mit gleicher Allgemeinheit, wenn \(a\), \(b\), \(c\) drei in einer Ebene enthaltene Gerade vorstellen},
\[a^{\wedge}c-a^{\wedge}b=b^{\wedge}c.\]

Hiermit reducirt sich die vorige Gleichung auf
\[\EqKey{or-eq-724-7}HF^{\wedge}FG=BD^{\wedge}CD+CA^{\wedge}AB=CA^{\wedge}CD+BD^{\wedge}AB, \tag{7}\]
und eben so hat man nach \Go{or-eq-720-5}{(5)} und \Go{or-eq-719-3}{(3)} noch
\[\left\{\begin{aligned} FG^{\wedge}GH&=CD^{\wedge}AD+AB^{\wedge}BC=AB^{\wedge}AD+CD^{\wedge}BC \\ GH^{\wedge}HF&=AD^{\wedge}BD+BC^{\wedge}CA=BC^{\wedge}BD+AD^{\wedge}CA. \end{aligned}\right. \tag{7}\]

Construirt man daher zu einem Viereck \(ABCD\) ein Dreieck \(FGH\), dessen Seiten die aus den Winkeln im Viereck durch \Go{or-eq-724-7}{(7)} bestimmten Winkel mit einander machen, so verhalten sich nach \Go{or-eq-722-6}{(6)} die Seiten des Dreiecks wie die Producte \(p\), \(q\), \(r\) aus den Seiten und Diagonalen des Vierecks. Es wird daher auch umgekehrt von diesen drei Producten bei einem Viereck ein jedes, absolut genommen, kleiner als die Summe der beiden übrigen sein, so dass man mit Linien, die ihnen proportional sind, ein Dreieck beschreiben kann; und in diesem Dreieck werden die Winkel die in \Go{or-eq-724-7}{(7)} angegebenen Werthe haben, oder auch --- nach dem Sinne, in welchem das Dreieck verzeichnet worden --- den Ergänzungen dieser Werthe zu \(360^{\circ}\) gleich sein.

\SecKey{7-s4}§. 4. Immer aber sind bei den Formeln \Go{or-eq-722-6}{(6)} und \Go{or-eq-724-7}{(7)}, wenn sie allgemeine Gültigkeit haben sollen, die positiven Richtungen der in ihnen vorkommenden Linien gehörig zu berücksichtigen. Ursprünglich \NFolio{MB2}{197}können die positiven Richtungen der sechs je zwei der vier Puncte \(A\), \(B\), \(C\), \(D\) verbindenden Geraden, ingleichen die von einer der Seiten des Dreiecks, es sei von \(GH\), nach Belieben gewählt werden. Hiernach bestimmen sich die Vorzeichen der sieben Abschnitte \(AD\), \(BD\), \(\ldots\), \(AB\) und \(GH\), und damit nach \Go{or-eq-722-6}{(6)} die Vorzeichen, also auch die positiven Richtungen von \(HF\) und \(FG\). Hiermit aber sind, wenn wir noch den positiven Sinn der Drehung in den Ebenen des Vierecks und des Dreiecks festgesetzt haben, die in \Go{or-eq-724-7}{(7)} enthaltenen Winkel vollkommen bestimmt. Es bedeutet nämlich \(HF^{\wedge}FG\) den Winkel, um welchen die durch \(H\) und \(F\) zu legende Gerade in positivem Sinne gedreht werden muss, bis ihre positive Richtung mit der positiven Richtung der durch \(F\) und \(G\) zu legenden Geraden einerlei wird; und Analoges gilt von den übrigen Winkelausdrücken. --- Bemerken wir noch, dass hiernach bei allen den Ausdrücken \(AD\), \(BD\), \(\ldots\), \(FG\) die Aufeinanderfolge der zwei Buchstaben eines jeden in der Proportion \Go{or-eq-722-6}{(6)} wohl zu beachten ist, nicht mehr aber in den Gleichungen \Go{or-eq-724-7}{(7)}. Denn in \Go{or-eq-722-6}{(6)} haben die Strecken \(GH\) und \(HG\) entgegengesetzte Werthe; dagegen wird in \Go{or-eq-724-7}{(7)} durch \(GH\) eben so gut, als durch \(HG\), eine durch \(G\) und \(H\) zu legende Gerade ausgedrückt.

Am einfachsten ist es nun, die positiven Richtungen der sieben Geraden \(AD\), \(BD\), \(\ldots\), \(AB\) und \(GH\) so zu bestimmen, dass die gleichnamigen Ausdrücke ihrer Abschnitte in \Go{or-eq-722-6}{(6)} positiv werden, also die positive Richtung in \(AD\) von \(A\) nach \(D\) gehend, u. s. w. anzunehmen. Damit werden auch die Abschnitte \(HF\) und \(FG\) positiv, folglich die Richtungen von \(H\) nach \(F\) und von \(F\) nach \(G\) positiv.

Da auf solche Weise in den Winkelgleichungen, wie sie in \Go{or-eq-724-7}{(7)} geschrieben worden, die durch die Aufeinanderfolge der Buchstaben ausgedrückten Richtungen insgesammt positiv genommen werden können, so können wir, den Begriff der \Sp{positiven} Richtung ganz beseitigend, die Winkelausdrücke in diesen Gleichungen auch also deuten, dass wir \(PQ^{\wedge}RS\) als den Winkel nehmen, um welchen die Linie \(PQ\) in positivem Sinne gedreht werden muss, bis ihre durch die Stellung ihrer Buchstaben ausgedrückte Richtung von \(P\) nach \(Q\) mit der durch die Stellung der Buchstaben der anderen Linie ausgedrückten Richtung von \(R\) nach \(S\) identisch wird.

Hierdurch aber sind wir zugleich in den Stand gesetzt, den Winkelgleichungen eine leichter aufzufassende Form zu geben. Berücksichtigen wir nämlich, dass \(PQ^{\wedge}QP\) nach voriger Erklärung gleich \(180^{\circ}\) ist, und drücken wir den Winkel \(PQ^{\wedge}PR\) einfach, und wie es gewöhnlich ist, durch \(QPR\) aus, so wird
\NFolio{MB2}{198}\[\begin{aligned} HF^{\wedge}FG&=HF^{\wedge}FH+FH^{\wedge}FG=180^{\circ}+HFG, \\ BD^{\wedge}CD&=180^{\circ}+DB^{\wedge}CD=2.180^{\circ}+DB^{\wedge}DC=BDC, \\ CA^{\wedge}AB&=180^{\circ}+AC^{\wedge}AB=180^{\circ}+CAB, \end{aligned}\]
u. s. w., und die Gleichungen \Go{or-eq-724-7}{(7)} reduciren sich damit auf
\[\EqKey{or-eq-729-8}\left\{\begin{aligned} HFG&=BDC+CAB=ACD+DBA, \\ FGH&=CDA+ABC=BAD+DCB, \\ GHF&=ADB+BCA=CBD+DAC; \end{aligned}\right. \tag{8}\]
wofür wir auch, weil
\[CAB+BAC=AC^{\wedge}AB+AB^{\wedge}AC=AC^{\wedge}AC=0,\]
u. s. w. ist, schreiben können
\[\EqKey{or-eq-729-8S}\left\{\begin{aligned} HFG&=BDC-BAC=DBA-DCA, \\ FGH&=CDA-CBA=DCB-DAB, \\ GHF&=ADB-ACB=DAC-DBC. \end{aligned}\right. \tag{8*}\]

\SecKey{7-s5}§. 5. Während wir also die Aufeinanderfolge der Buchstaben bei deren paarweisen Verbindungen anfänglich nur in der Gleichung \Go{or-eq-722-6}{(6)} zwischen Abschnitten, nicht mehr aber in den Winkelgleichungen \Go{or-eq-724-7}{(7)} zu beachten hatten, kommt jetzt, umgekehrt, die Stellung der Buchstaben bloss bei letzteren Gleichungen in Betracht und kann bei ersteren ganz vernachlässigt werden, indem es bei der Construction des Dreicecks\Sic{52} \(FGH\) mittelst der Seiten desselben bloss auf die absoluten Werthe der Producte \(p\), \(q\), \(r\) ankommt, denen die Seiten proportional sein sollen; und wir sind somit, ohne dass die allgemeine Anwendbarkeit der Gleichungen in Etwas beeinträchtigt würde, einer vorläufigen Bestimmung der positiven Richtungen der Linien ganz überhoben.

Uebrigens müssen die Gleichungen \Go{or-eq-729-8}{(8)} und \Go{or-eq-729-8S}{(8*)}, die wir unter der Hypothese entwickelten, dass die sieben durch \(AD\), \(\ldots\), \(AB\) und \(GH\) ausgedrückten Richtungen insgesammt positiv seien, auch unter jeder anderen Hypothese über diese Richtungen sich wieder finden. Nehmen wir z. B. von jenen sieben Richtungen \(CA\) negativ an und lassen die sechs übrigen positiv, so wird nach \Go{or-eq-722-6}{(6)} \(HF\) negativ, \(FG\) aber bleibt positiv. Damit ist in den Gleichungen \Go{or-eq-724-7}{(7)}, um die zuletzt gegebene Definition eines Winkelausdrucks auf sie anwendbar zu machen, \(AC\) und \(FH\) statt \(CA\) und \(HF\) zu schreiben. Die erste und die dritte derselben --- denn nur hierin kommen diese Richtungen vor --- verwandeln sich dadurch in
\[\begin{aligned} FH^{\wedge}FG&=BD^{\wedge}CD+AC^{\wedge}AB=\ldots, \\ GH^{\wedge}FH&=AD^{\wedge}BD+BC^{\wedge}AC=\ldots, \end{aligned}\]
und man sieht von selbst, wie diese Gleichungen mit den entsprechenden in \Go{or-eq-729-8}{(8)} übereinstimmen.

\NFolio{MB2}{199}Das Resultat endlich, das durch \Go{or-eq-722-6}{(6)} und \Go{or-eq-729-8}{(8)} oder \Go{or-eq-729-8S}{(8*)} ausgedrückt wird, liesse sich etwa also in Worte fassen:

\emph{Hat man in einer Ebene vier Puncte (\(A\), \(B\), \(C\), \(D\)) und multiplicirt den gegenseitigen Abstand je zweier derselben mit dem gegenseitigen Abstande der jedesmal zwei übrigen, so kann man mit Linien, welche den drei erhaltenen Producten proportional sind, ein Dreieck (\(FGH\)) construiren. Jeder Winkel (wie \(F\)) dieses Dreiecks aber ist dem Unterschiede der Winkel gleich, unter welchen von den zwei Abständen (\(DA\) und \(BC\)), deren Product der dem Winkel gegenüberliegenden Dreiecksseite (\(GH\)) proportional ist, der eine Abstand von den Endpuncten des anderen aus (\(BC\) von \(D\) und \(A\) aus, oder, welches gleichviel ist, \(DA\) von \(B\) und \(C\) aus betrachtet) erscheint.}

Hieran knüpft sich unmittelbar die merkwürdige Folgerung: \emph{Sind bei einem ebenen Viereck von den drei Verhältnissen zwischen den gedachten drei Producten und von den gedachten drei Winkeldifferenzen, sind von diesen sechs Stücken irgend zwei gegeben, so kann man daraus die vier übrigen finden}, --- ganz eben so, wie man bei einem Dreieck aus irgend zweien der sechs Stücke, nämlich der drei Verhältnisse zwischen den Seiten und der drei Winkel, die vier übrigen bestimmen kann.

\SecKey{7-s6}§. 6. Eine besondere Erwähnung dürften noch die nachstehenden zwei speciellen Fälle verdienen.

1) Sind drei der vier Puncte \(A\), .., \(D\), etwa \(A\), \(B\), \(C\), gleichweit von einander entfernt, ist also \(D\) irgend ein Punct in der Ebene eines gleichseitigen Dreiecks \(ABC\), so verhalten sich die Producte \(p\), \(q\), \(r\) wie \(AD\), \(BD\), \(CD\). Man kann folglich alsdann mit \(AD\), \(BD\), \(CD\) selbst ein Dreieck construiren, und die Winkel dieses Dreiecks werden resp. gleich \(BDC-BAC\), u. s. w. sein.

2) Sind \(P\), \(Q\), \(R\), \(S\) vier Puncte eines Kreises, so ist, jenachdem \(R\) und \(S\) auf einerlei, oder verschiedenen Seiten der Geraden \(PQ\) liegen, der Winkelunterschied \(PRQ-PSQ\) entweder gleich Null, oder gleich \(180^{\circ}\), --- vorausgesetzt immer, dass alle in derselben Ebene enthaltenen Winkel nach einerlei Sinne gerechnet werden.

Liegen daher die vier Puncte \(A\), \(B\), \(C\), \(D\) in einem Kreise, und zwar \(C\) und \(D\) auf verschiedenen Seiten von \(AB\), so ist
\[\begin{aligned} BDC-BAC&=0, \\ CDA-CBA&=0, \\ ADB-ACB&=180^{\circ}; \end{aligned}\]
folglich nach \Go{or-eq-729-8S}{(8*)}
\[(\alpha)\quad HFG=0, \qquad (\beta)\quad FGH=0, \qquad (\gamma)\quad GHF=180^{\circ}.\] \NFolio{MB2}{200}Wegen \((\alpha)\) haben \(FH\) und \(FG\) einerlei Richtung, desgleichen \(GF\) und \(GH\) wegen \((\beta)\). Mithin, und wie auch schon aus \((\gamma)\) allein folgt, liegen jetzt \(F\), \(G\), \(H\) in gerader Linie, \(H\) zwischen \(F\) und \(G\); und es ist daher in absolutem Sinne, d. h. abgesehen von der durch die Stellung der Buchstaben angedeuteten Richtung,
\[GH+HF=FG.\]
Hieraus aber folgt nach \Go{or-eq-722-6}{(6)} die allbekannte Gleichung zwischen den Seiten und Diagonalen eines in einen Kreis beschriebenen Vierecks
\[AD.BC+BD.CA=CD.AB.\]

\ShortRule
\Head{\HeadMark{7-h740}{II. Harmonische Lage von vier Puncten in einer Ebene}II. Harmonische Lage von vier Puncten in einer Ebene.}
\SecKey{7-s7}§. 7. Wenn wir in der zu Anfange des \Go{or-7-s3}{§. 3} aufgestellten zwischen je vier Puncten einer Geraden gültigen Gleichung zwei der drei Producte, deren Summe Null war, etwa die zwei ersten, einander gleich setzen, also
\[\EqKey{or-eq-741-1}AD.BC=BD.CA \tag{1}\]
annehmen, so reducirt sich jene Gleichung auf
\[\EqKey{or-eq-741-2}2BD.CA=BA.CD. \tag{2}\]

Bezeichnet ferner \(M\) den Mittelpunct von \(AB\), also einen dergestalt in der Geraden liegenden Punct, dass
\[MA+MB=0 \tag{3}\]
ist, so hat man
\[\begin{gathered} AD=MD-MA, \quad BC=MC-MB=MC+MA, \\ BD=MD-MB=MD+MA, \quad CA=MA-MC. \end{gathered}\]

Mit diesen Werthen für \(AD\), \(BC\), u. s. w. geht \Go{or-eq-741-1}{(1)} über in
\[\EqKey{or-eq-743-4}MA^{2}=MC.MD. \tag{4}\]

Eine andere Form, die man der Gleichung \Go{or-eq-741-1}{(1)} geben kann, ist
\[(CA-CD)CB=(CD-CB)CA,\]
d. i.
\[2CA.CB=CD(CA+CB),\]
oder, weil
\[CA+CB=CM+MA+CM+MB=2CM\]
ist,
\[\EqKey{or-eq-744-5}CA.CB=CD.CM; \tag{5}\] \NFolio{MB2}{201}und solcher Umwandlungen von \Go{or-eq-741-1}{(1)} liessen sich noch verschiedene andere bewerkstelligen.

Wenden wir auf die jetzt gemachten Festsetzungen die im Obigen erörterte Methode an, so wird, wenn man zu drei nicht in einer Geraden liegenden Puncten \(A\), \(B\), \(C\) einen in ihrer Ebenen\Sic{53} begriffenen Punct \(D\) so zu bestimmen weiss, dass
\[[AD][BC]=[BD][CA] \tag*{[1]}\]
ist, --- so wird dann auch
\[2[BD][CA]=[BA][CD] \tag*{[2]}\]
sein; und wenn man einen Punct \(M\) hinzufügt, so dass
\[[MA]+[MB]=0, \tag*{[3]}\]
so wird man noch
\[[MA]^{2}=[MC][MD] \tag*{[4]}\]
und
\[[CA][CB]=[CD][CM] \tag*{[5]}\]
haben.

Nun wird durch die Gleichung \Go{or-eq-741-1}{(1)}, die man auch in Form der Proportion
\[CA:CB=-DA:DB\]
schreiben kann, ausgedrückt, dass die Linie \(AB\) in \(C\) und \(D\) nach Verhältnissen getheilt wird, deren Exponenten einander gleich und entgegengesetzt sind. Bekanntlich ist dieses die Definition der harmonischen Theilung von \(AB\) in \(C\) und \(D\), sowie von \(CD\) in \(A\) und \(B\). Man wird daher auch sagen können, dass zwei in einer Ebene enthaltene Paare von Puncten, \(A\) und \(B\), \(C\) und \(D\), eine \Sp{harmonische Lage} gegen einander haben, wenn zwischen den complexen Werthen der Abstände der Puncte des einen Paares von denen des anderen die Gleichung [1] besteht. Und so wie die aus \Go{or-eq-741-1}{(1)} fliessenden Gleichungen \Go{or-eq-741-2}{(2)}, \Go{or-eq-743-4}{(4)}, \Go{or-eq-744-5}{(5)} noch andere Eigenschaften zweier in einer Geraden harmonisch liegenden Paare von Puncten ausdrücken, so werden durch [2], [4], [5] die entsprechenden Eigenschaften zweier harmonischen Paare in einer Ebene dargestellt werden.

\SecKey{7-s8}§. 8. Es ist jetzt noch übrig, die reelle Bedeutung von [1], \(\ldots\), [5] zu entwickeln. --- Die Gleichung [1] ist identisch mit
\[\frac{[CB][DA]}{[CA][DB]}=-1. \tag{a}\]
Es ist aber
\[\frac{[CB]}{[CA]}=\frac{CB.\varphi(x^{\wedge}CB)}{CA.\varphi(x^{\wedge}CA)}=\frac{CB}{CA}.\varphi(CA^{\wedge}CB),\] \NFolio{MB2}{202}und eben so
\[\frac{[DA]}{[DB]}=\frac{DA}{DB}\cdot\varphi(DB^{\wedge}DA).\]
Damit verwandelt sich (\emph{a}) in
\[\frac{CB}{CA}\cdot\frac{DA}{DB}\cdot\varphi(\alpha)=-1, \tag{\emph{b}}\]
wo
\[\alpha=CA^{\wedge}CB+DB^{\wedge}DA=CA^{\wedge}CB-DA^{\wedge}DB.\]

Die Gleichung (\emph{b}) kann aber nicht anders bestehen, als wenn \(\varphi(\alpha)\) einen reellen Werth hat, also entweder gleich \(1\) oder \(-1\), und damit \(\alpha\) entweder gleich Null, oder gleich \(180^{\circ}\) ist. Beide Hypothesen führen zu demselben Resultate. Nehmen wir die letztere an, so wird
\[CB.DA=CA.DB \tag{\emph{c}}\]
und
\[CA^{\wedge}CB-DA^{\wedge}DB=180^{\circ}. \tag{\emph{d}}\]
In Folge von (\emph{c}) können wir die Richtungen von \(CA\), \(CB\), \(DA\), \(DB\) sämmtlich positiv sein lassen und alsdann, den in \Go{or-7-s4}{§. 4} gegebenen Erörterungen gemäss, statt (\emph{d}) auch schreiben
\[ACB-ADB=180^{\circ}. \tag{\emph{e}}\]

\emph{Die harmonische Lage der Punctepaare \(A\) und \(B\), \(C\) und \(D\) in einer Ebene wird hiernach durch die zwei Gleichungen (c) und (e) bedingt. Wegen (e) müssen die vier Puncte in einem Kreise liegen, und zwar \(C\) und \(D\) auf verschiedenen Seiten von \(AB\), also in der Folge \(A\), \(C\), \(B\), \(D\). Wegen (c) müssen die zwei Producte der gegenüberliegenden Seiten des Vierecks \(ACBD\) einander gleich sein.} Auch kann statt (\emph{c}) die leicht aufzufassende Proportion
\[CA:CB=DA:DB\quad\text{ oder }\quad AC:AD=BC:BD\]
gesetzt werden.

\SecKey{7-s9}§. 9. Was nun die übrigen Eigenschaften der harmonischen Lage betrifft, so folgt zunächst aus der Gleichung [2], wenn man sie ähnlicherweise wie [1] behandelt, ausser der Gleichheit der Winkel \(ABD\) und \(ACD\) und der daraus fliessenden Kreislage der vier Puncte, dass die Gleichung \Go{or-eq-741-2}{(2)} auch für die Ebene gilt, und dass somit das Product aus den Diagonalen des Vierecks \(ACBD\) doppelt so gross als das Product des einen oder des anderen Paares gegenüberliegender Seiten ist, --- was auch unmittelbar aus der eben aufgestellten Definition der harmonischen Lage in Verbindung mit dem in \Go{or-7-s6}{§. 6} gegebenen Satze hervorgeht.

\NFolio{MB2}{203}Aus [3] ersieht man leicht, dass \(M\) auch jetzt noch der Mittelpunct der Linie \(AB\) ist. --- Die Gleichung [4] wird nach dem bei [1] gezeigten Verfahren
\[\frac{MA}{MC}\cdot\frac{MA}{MD}\cdot\varphi(\alpha)=1,\]
wo
\[\alpha=MC^{\wedge}MA+MD^{\wedge}MA.\]
Nehmen wir hierin die Richtungen \(MA\), \(MC\), \(MD\) positiv, so muss
\[\varphi(\alpha)=1,\quad\text{ also }\quad\alpha=0\]
sein. Dies gibt die Winkelgleichung
\[CMA=AMD\]
und die Proportion
\[MC:MA=MA:MD.\]
Aus beiden in Verbindung folgt die Aehnlichkeit und ähnliche Lage der Dreiecke \(CMA\) und \(AMD\); und dasselbe muss auch von den Dreiecken \(CMB\) und \(BMD\) gelten.

Auf gleiche Weise folgt endlich aus [5], dass auch die Dreiecke \(CMB\) und \(CAD\), sowie \(CMA\) und \(CBD\) einander ähnlich und in ähnlicher Lage sind.

\emph{Bei zwei in einer Ebene harmonisch liegenden Paaren von Puncten \(A\) und \(B\), \(C\) und \(D\) sind demnach, wenn \(M\) den Mittelpunct des einen Paares \(AB\) bezeichnet, die Dreiecke}
\[CMA,\quad AMD,\quad CBD,\]
\emph{ingleichen die Dreiecke}
\[CMB,\quad BMD,\quad CAD\]
\emph{einander ähnlich und in ähnlicher Lage.}

\SecKey{7-s10}§. 10. Noch lässt sich aus der Gleichheit der Winkel \(CMA\) und \(AMD\) eine sehr einfache Construction folgern, um, wenn von zwei harmonischen Paaren von Puncten das eine Paar \(A\) und \(B\), und der eine Punct \(C\) des anderen Paares gegeben sind, den anderen Punct \(D\) des letzteren zu finden. Man beschreibe nämlich durch \(A\), \(B\), \(C\) einen Kreis, trage auf diesen von \(B\) aus einen Bogen \(BE\), gleich und in gleichem Sinne mit dem Bogen \(CA\), und lege durch \(E\) und den Mittelpunct \(M\) der Linie \(AB\) eine Gerade, so wird der zweite Durchschnitt derselben mit dem Kreise der gesuchte Punct \(D\) sein.

Man kann den Punct \(D\) auch dadurch finden, dass man in \(A\) und \(B\) an den Kreis zwei Tangenten legt und den gegenseitigen Durchschnitt derselben, welcher \(F\) heisse, mit \(C\) durch eine Gerade \NFolio{MB2}{204}verbindet; denn diese wird den Kreis zum zweiten Male in \(D\) schneiden. --- In der That sind nach dieser Construction die Dreiecke \(AFC\) und \(DFA\), sowie die Dreiecke \(BFC\) und \(DFB\) einander ähnlich; mithin
\[AC:DA=FC:FA\quad\text{ und }\quad BC:DB=FC:FB,\]
woraus, wegen \(FA=FB\), die Fundamentalproportion
\[AC:DA=BC:DB\]
folgt.

\emph{Je zwei Puncte \(C\) und \(D\) eines Kreises}, so schliessen wir hieraus noch, \emph{welche mit zwei bestimmten Puncten \(A\) und \(B\) des Kreises in Harmonie sind, liegen demnach mit einem bestimmten Puncte \(F\) in gerader Linie.} --- Rückt \(C\) unendlich nahe an \(A\) oder an \(B\), so thut dasselbe, in Folge der Fundamentalproportion, auch \(D\), und es muss daher, wie wir bereits wissen, auch jede der beiden an \(A\) und \(B\) gelegten Tangenten den Punct \(F\) treffen.

\ShortRule
Auf ähnliche Art, wie die harmonische Theilung einer Linie, habe ich auch die Eigenschaften der Involution von sechs Puncten in einer Geraden auf die Ebene überzutragen gesucht. Die sehr merkwürdigen Resultate, die ich hierbei gefunden, so wie eine neue Art von Verwandtschaft zwischen ebenen Figuren, eine Verwandtschaft, die sich mir durch Uebertragung collinear verwandter Systeme von Puncten in einer Geraden auf die Ebene ergab, gedenke ich später mitzutheilen und will hier nur noch bemerken, dass aus dieser neuen Verwandtschaft eben so, wie aus jeder der schon bekannten, eine besondere Klasse von Aufgaben entspringt, und dass die einfachste dieser Aufgaben die bereits in \Go{or-7-s5}{§. 5} erwähnte ist, wonach bei einem Viereck aus irgend zweien gewisser sechs Stücke jedes der vier übrigen gefunden werden kann.

\selectlanguage{german}\frenchspacing
\UnitStart{8}{No. 8}{8. Ueber eine neue Verwandtschaft zwischen ebenen Figuren (1853)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~5 (1853). \emph{Gesammelte Werke}~II (1886), pp.~205--218}
\PaperTitle{\NFolio{MB2}{205}Ueber eine neue Verwandtschaft zwischen ebenen Figuren.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, Bd. 5, 1853, p. 14--24\Fn{Abgedruckt in \emph{Crelle}'s Journal für die reine und angewandte Mathematik, Bd. 52 (1856).}.]}
\NFolio{MB2}{207}In einem früheren Berichte\Fn{Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen der Planimetrie zu gelangen; vergl. p. 189--204 des vorliegenden Bandes. Im Folgenden wird diese Abhandlung unter der Bezeichnung: »Planimetrische Sätze« citirt werden.} habe ich gezeigt, wie aus Sätzen der Longimetrie auf einem durch das Gebiet des Imaginären führenden Wege entsprechende Sätze der Planimetrie gefunden werden können, und habe am Schlusse jenes Berichtes bemerkt, dass ich auf diesem Wege, von der Collineationsverwandtschaft ausgehend, welche zwischen Systemen von Puncten in geraden Linien besteht, zu einer neuen Verwandtschaft zwischen ebenen Figuren gelangt sei. Dieses näher zu erörtern und das Wesen der neuen Verwandtschaft darzulegen, ist der Zweck des jetzigen Berichtes.

\SecKey{8-s1}§. 1. Im »Barycentrischen Calcul«\Fn{II. Abschnitt, Kapitel 5, \GoV{I}{or-1.2-s182}{§. 182}.} ist, wenn \(A\), \(B\), \(C\), \(D\) vier beliebig in einer Geraden liegende Puncte sind, das Verhältniss zwischen den Verhältnissen, nach welchen der zwischen zweien der vier Puncte enthaltene Abschnitt der Geraden, etwa \(AB\), in den beiden anderen Puncten \(C\) und \(D\) getheilt wird, also das Verhältniss
\[\frac{AC}{CB}:\frac{AD}{DB},\]
ein \Sp{Doppelverhältniss} genannt und ebenda\Fn{\GoV{I}{or-1.2-s187}{§. 187}.} bewiesen worden, dass, wenn bei einem Systeme von \(n\) Puncten \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) in einer Geraden die \(n-3\) Doppelverhältnisse
\[\frac{AC}{CB}:\frac{AD}{DB},\quad\frac{AC}{CB}:\frac{AE}{EB},\] \NFolio{MB2}{208}u. s. w., welche gewisse drei Puncte \(A\), \(B\), \(C\) des Systems mit jedem der \(n-3\) übrigen \(D\), \(E\), \(\ldots\) bilden, gegeben sind, daraus alle übrigen aus den \(n\) Puncten zu bildenden Doppelverhältnisse unzweideutig gefunden werden können.

\SecKey{8-s2}§. 2. Betrachten wir jetzt ein System von \(n\) Puncten \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) in einer Ebene, bezeichnen, wie früher (Planimetrische Sätze, \Go{or-7-s2}{§. 2}) mit \([AC]\) den complexen Werth der Strecke \(AC\), und nennen
\[\frac{[AC]}{[CB]}:\frac{[AD]}{[DB]}\]
das \Sp{complexe Doppelverhältniss} zwischen \(A\), \(B\), \(C\), \(D\), während
\[\frac{AC}{CB}:\frac{AD}{DB}\]
das \Sp{reelle Doppelverhältniss} zwischen denselben vier Puncten heisse: so wird sich nach den l. c. (\Go{or-7-s2}{§. 2}) gemachten Schlüssen aus den \(n-3\) complexen Doppelverhältnissen zwischen \(A\), \(B\), \(C\), \(D\), zwischen \(A\), \(B\), \(C\), \(E\), u. s. w. jedes der übrigen complexen Doppelverhältnisse des Systems finden lassen, und dieses nach denselben Regeln, welche im Baryc. Calcul (\GoV{I}{or-1.2-s184}{§. 184} und \GoV{I}{or-1.2-s185}{§. 185}) für reelle Doppelverhältnisse bei einem Systeme von Puncten in einer Geraden aufgestellt worden.

Nun ist (vergl. Planimetrische Sätze, \Go{or-7-s8}{§. 8})
\[\frac{[AC]}{[CB]}=\frac{AC}{CB}\cdot\varphi(CB^{\wedge}AC)\quad\text{ und }\quad\frac{[AD]}{[DB]}=\frac{AD}{DB}\cdot\varphi(DB^{\wedge}AD),\]
folglich
\[\frac{[AC]}{[CB]}:\frac{[AD]}{[DB]}=a\varphi(\alpha),\]
wo
\[a=\frac{AC}{CB}:\frac{AD}{DB}\quad\text{ und }\quad\alpha=CB^{\wedge}AC-DB^{\wedge}AD.\]

Dabei bedeutet in der Gleichung für \(\alpha\), \(CB\) eine durch \(B\) und \(C\) zu legende Gerade, deren positive Richtung, ob sie von \(B\) nach \(C\), oder von \(C\) nach \(B\) gehen soll, erst noch bestimmt werden muss; und dasselbe gilt von den drei übrigen Geraden \(AC\), \(DB\), \(AD\). Man kann daher auch schreiben
\[\alpha=CB^{\wedge}CA-DB^{\wedge}DA,\]
und wenn man von jetzt an die durch \(CB\), \(CA\), \(DB\) und \(DA\) ausgedrückten \NFolio{MB2}{209}Richtungen dieser Geraden (Planimetrische Sätze, \Go{or-7-s4}{§. 4}) als die positiven nimmt,
\[\alpha=BCA-BDA,\quad=ADB-ACB.\]
Auch wird bei dieser Annahme \(a\) eine positive Zahl.

Es ist aber die complexe Grösse
\[a\varphi(\alpha)=a.\cos\alpha+a\sqrt{-1}.\sin\alpha\]
gegeben, wenn \(a\) und \(\alpha\) gegeben sind, und umgekehrt ist \(a\) sowohl als \(\alpha\) gegeben, wenn es \(a\varphi(\alpha)\) ist. Dies führt uns zu dem Schlusse, dass, wenn bei unserem Systeme von \(n\) Puncten in einer Ebene die \(n-3\) Doppelverhältnisse
\[\frac{AC}{CB}:\frac{AD}{DB},\quad\frac{AC}{CB}:\frac{AE}{EB}\]
u. s. w., und die \(n-3\) Winkelunterschiede
\[ACB-ADB,\quad ACB-AEB,\]
u. s. w. gegeben sind, aus diesen \(2n-6\) Grössen alle übrigen aus je vier Puncten des Systems zu bildenden Doppelverhältnisse und Winkelsummen unzweideutig gefunden werden können.

\SecKey{8-s3}§. 3. Hat man daher ein System von \(n\) Puncten \(A\), \(B\), \(C\), \(D\), \(\ldots\) in einer Ebene und construirt gleichfalls in einer Ebene ein zweites System von \(n\) Puncten \(A'\), \(B'\), \(C'\), \(D'\), \(\ldots\), indem man \(A'\), \(B'\), \(C'\) willkürlich nimmt, jeden folgenden Punct aber, wie \(D'\), mit Hülfe des gleichnamigen Punctes \(D\) im ersteren Systeme also bestimmt, dass
\[\frac{A'C'}{C'B'}:\frac{A'D'}{D'B'}=\frac{AC}{CB}:\frac{AD}{DB} \tag{\emph{d}}\]
und
\[\EqKey{or-eq-766-delta}A'C'B'-A'D'B'=ACB-ADB \tag{\(\delta\)}\]
wird, so wird auch jedes andere Doppelverhältniss und jeder andere (in der vorigen Bedeutung genommene) Winkelunterschied des einen Systems dem entsprechenden Doppelverhältnisse und dem entsprechenden Winkelunterschiede im anderen Systeme gleich sein.

\emph{Diese Gleichheit der Doppelverhältnisse und der Winkelunterschiede zwischen je vier Puncten des einen Systems und den ihnen entsprechenden des anderen ist es nun, welche das Wesen der neuen Verwandtschaft ausmacht}, --- eben so, wie bei zwei Systemen von Puncten, deren jedes in einer Geraden enthalten ist, durch die Gleichheit der Doppelverhältnisse zwischen entsprechenden Puncten die Collineationsverwandtschaft der beiden Systeme begründet wird (vergl. Baryc. Calcul, \GoV{I}{or-1.2-s225}{§. 225}).

\SecKey{8-s4}\NFolio{MB2}{210}§. 4. Zur weiteren Erforschung der Eigenthümlichkeiten der neuen Verwandtschaft wollen wir zunächst die Construction etwas schärfer ins Auge fassen, durch welche den Gleichungen (\emph{d}) und \Go{or-eq-766-delta}{(\(\delta\))} gemäss der Punct \(D'\) in der Ebene \(A'B'C'\) zu bestimmen ist. --- Aus (\emph{d}) ergibt sich unzweideutig der (stets positive) Werth des Verhältnisses \(A'D':D'B'\), welchen man gleich \(d\) setze, und eben so unzweideutig aus \Go{or-eq-766-delta}{(\(\delta\))} der Werth des Winkels \(A'D'B'\), den man \(\delta\) nenne, nachdem zuvor in jeder der beiden Ebenen \(ABC\) und \(A'B'C'\) der positive Sinn der Drehung festgesetzt worden. Wegen
\[A'D':D'B'=d:1\]
liegt aber \(D'\) in einem Kreise, der die Strecke \(A'B'\) nach den Verhältnissen \(d:1\) und \(-d:1\) rechtwinklig schneidet und daher den einen der beiden Puncte \(A'\) und \(B'\) ein-, den anderen ausschliesst. Wegen
\[A'D'B'=\delta\]
ziehe man eine Gerade \(B'R\), so dass der Winkel
\[A'B'R=\delta\quad(\text{nicht }=360^{\circ}-\delta),\]
und es muss \(D'\) in einem durch \(A'\) gehenden und \(B'R\) in \(B'\) berührenden Kreise und dabei mit \(R\) auf verschiedenen Seiten von \(A'B'\) liegen, --- nicht auf einerlei Seite, als wo
\[A'D'B'=180^{\circ}+\delta\]
sein würde. Da dieser Kreis durch \(A'\) und \(B'\) zugleich geht, so schneidet er den vorigen in zwei auf verschiedenen Seiten von \(A'B'\) liegenden Puncten, und \(D'\) ist derjenige dieser zwei Durchschnitte, welcher mit \(R'\Sic{54}\) nicht auf einerlei Seite von \(A'B'\) fällt, ist also unzweideutig bestimmt.

\SecKey{8-s5}§. 5. Ist auf solche Weise der Punct \(D'\) mittelst (\emph{d}) und \Go{or-eq-766-delta}{(\(\delta\))}, und eben so jeder der übrigen Puncte \(E'\), \(F'\), \(\ldots\) mittelst Gleichungen, welche den (\emph{d}) und \Go{or-eq-766-delta}{(\(\delta\))} analog sind, und die ich mit (\emph{e}) und (\(\varepsilon\)), (\emph{f}) und (\(\zeta\)), u. s. w. bezeichnen will, bestimmt worden, so bestehen für die erhaltene Figur \(A'B'C'D'E'\ldots\) die Winkelgleichungen \Go{or-eq-766-delta}{(\(\delta\))}, (\(\varepsilon\)), (\(\zeta\)), \(\ldots\) auch dann noch, wenn in jeder der beiden Ebenen der ursprünglich negative Sinn der Drehung zum positiven genommen wird; denn damit verwandelt sich jeder der in \Go{or-eq-766-delta}{(\(\delta\))}, (\(\varepsilon\)), \(\ldots\) vorkommenden Winkel in sein Supplement zu \(360^{\circ}\). Dagegen werden durch die Figur \(A'\ldots E'\ldots\) die Winkelgleichungen nicht mehr erfüllt, und man muss zum Bestehen derselben den Puncten \(D'\), \(E'\), \(\ldots\) andere Oerter anweisen, sobald man nur in der einen der beiden Ebenen den Sinn umkehrt. Nachdem daher die Puncte \(A'\), \(B'\), \(C'\) \NFolio{MB2}{211}willkürlich bestimmt worden, gibt es nach der verschiedenen Annahme des Sinnes der Drehung in den beiden Ebenen immer zwei Figuren \(A'B'C'D'E'\ldots\) und \(A'B'C'D''E''\ldots\), und nicht mehr als zwei, deren jede mit der Figur \(ABCDE\ldots\) in der neuen Verwandtschaft steht.

\SecKey{8-s6}§. 6. Zur Bestimmung von \(D'\) kann auch die Gleichung \Go{or-eq-766-delta}{(\(\delta\))} in Verbindung mit der ebenfalls die Gleichheit zweier einander entsprechenden Winkelunterschiede ausdrückenden Gleichung
\[\EqKey{or-eq-770-deltaP}A'B'C'-A'D'C'=ABC-ADC \tag{\(\delta'\)}\]
angewendet werden. Denn so wie der Punct \(D'\) in Folge von \Go{or-eq-766-delta}{(\(\delta\))} in einem bestimmten durch \(A'\) und \(B'\) gehenden Kreise liegt, so liegt er wegen \Go{or-eq-770-deltaP}{(\(\delta'\))} in einem bestimmten durch \(A'\) und \(C'\) zu beschreibenden Kreise und ist folglich der andere Durchschnitt dieser zwei sich bereits in \(A'\) schneidenden Kreise.

Die neue Verwandtschaft wird daher schon dadurch hinreichend definirt, dass jeder Winkelunterschied von der Form \(ACB-ADB\) des einen Systems dem Winkelunterschiede zwischen den entsprechenden Puncten des anderen Systems gleich ist.

Dass übrigens auch hier mit denselben \(A'\), \(B'\), \(C'\) nach der verschiedenen Annahme des Sinnes der Drehung zwei verschiedene mit \(ABCDE\ldots\) verwandte Figuren construirt werden können, erhellt auf dieselbe Weise wie vorhin.

\SecKey{8-s7}§. 7. Der Punct \(D'\) lässt sich auch noch dadurch bestimmen, dass man die Gleichung (\emph{d}) mit der Gleichung
\[\EqKey{or-eq-773-dP}\frac{A'B'}{B'C'}:\frac{A'D'}{D'C'}=\frac{AB}{BC}:\frac{AD}{DC} \tag{\(d'\)}\]
verbindet, als welche, eben so wie (\emph{d}), die Gleichheit zweier entsprechenden Doppelverhältnisse darstellt. Da aber diese zwei Gleichungen keine von der Drehung abhängigen Grössen enthalten, so wird man mit ihnen die zwei Oerter von \(D'\), die sich nach der verschiedenen Annahme des Sinnes der Drehung ergaben, zugleich finden. In der That folgen aus (\emph{d}) und \Go{or-eq-773-dP}{(\(d'\))} die Werthe der Verhältnisse \(A'D':D'B'\) und \(A'D':D'C'\), und man erhält damit als geometrische Oerter von \(D'\) zwei Kreise. Die Construction des ersteren derselben ist in \Go{or-8-s4}{§. 4} bemerkt worden, und Analoges gilt von der Construction des zweiten, welcher den ersteren in \(D'\) und \(D''\) (\Go{or-8-s5}{§. 5}) schneiden wird.

Ungeachtet dieser Zweideutigkeit bei der Bestimmung von \(D'\) durch entsprechende Doppelverhältnisse wird nichtsdestoweniger die Gleichheit dieser Verhältnisse von der einen Figur zur anderen als \NFolio{MB2}{212}genügendes Merkmal zur Definition der neuen Verwandtschaft dienen können, --- ganz eben so, wie die Aehnlichkeit zweier Figuren vollkommen genügend dadurch definirt werden kann, dass die gegenseitigen Abstände je zweier Puncte der einen Figur in denselben Verhältnissen zu einander stehen, wie die Abstände der entsprechenden Puncte in der anderen, obschon, wenn hiernach zu einer ebenen Figur \(ABC\ldots\) eine ihr ähnliche und daher gleichfalls ebene \(A'B'C'\ldots\) construirt werden soll, nach willkürlicher Annahme von \(A'\) und \(B'\), für \(C'\) zwei Puncte gefunden werden, nämlich die gegenseitigen Durchschnitte der zwei Kreise, welche um \(A'\) und \(B'\) als Mittelpuncte mit den Halbmessern \(\frac{A'B'}{AB}\cdot AC\) und \(\frac{A'B'}{AB}\cdot BC\) beschrieben werden.

\Sp{Anmerkung}. Ich kann nicht umhin, bei dieser Vergleichung der neuen Verwandtschaft mit der Aehnlichkeit noch auf eine zwischen beiden Verwandtschaften stattfindende Analogie aufmerksam zu machen, welcher zufolge die neue als eine in gewissem Sinne potenzirte Aehnlichkeit betrachtet werden kann. Bei zwei einander ähnlichen Figuren sind nämlich die geometrischen Verhältnisse zwischen je zwei Strecken der einen Figur den entsprechenden Verhältnissen in der anderen gleich. Desgleichen sind die Winkel, die, wenn man will, sich als Unterschiede von Richtungen und daher als arithmetische Verhältnisse betrachten lassen, von der einen Figur zur anderen gleich gross. Bei der neuen Verwandtschaft hingegen herrscht Gleichheit von der einen Figur zur anderen erst zwischen geometrischen Verhältnissen jener geometrischen (d. i. Doppelverhältnissen) und zwischen arithmetischen dieser arithmetischen Verhältnisse (d. i. Winkelunterschieden). Und so wie bei zwei Figuren, wenn Gleichheit der einfachen geometrischen Verhältnisse zwischen Strecken stattfindet, daraus auf die Gleichheit der einfachen arithmetischen Verhältnisse zwischen Richtungen, und umgekehrt aus letzterer Gleichheit auf die erstere geschlossen werden kann, indem durch die eine, wie durch die andere, die Aehnlichkeit der beiden Figuren definirt wird: so kann auch (\Go{or-8-s7}{§. 7}) aus der Gleichheit der zusammengesetzten geometrischen Verhältnisse die Gleichheit der zusammengesetzten arithmetischen Verhältnisse, und (\Go{or-8-s6}{§. 6}) umgekehrt aus der letzteren die erstere gefolgert werden.

\SecKey{8-s8}§. 8. Liegen vier Puncte \(A\), \(B\), \(C\), \(D\) einer Ebene in einem Kreise, so ist der Winkelunterschied \(ACB-ADB\) entweder gleich Null, oder gleich \(180^{\circ}\), und zwar gleich Null, wenn \(C\) und \(D\) auf einerlei, gleich \(180^{\circ}\), wenn sie auf verschiedenen Seiten der Geraden \(AB\) liegen. Auch gilt dieser Satz umgekehrt. \emph{In Folge der Gleichung} \Go{or-eq-766-delta}{(\(\delta\))} (\Go{or-8-s3}{§. 3}) \emph{sind daher, wenn von zwei in der neuen Verwandtschaft stehenden Figuren vier Puncte der einen in einem Kreise liegen, auch die ihnen entsprechenden der anderen in einem Kreise, und dieses in derselben Aufeinanderfolge, enthalten.} Aber auch umgekehrt lässt sich darthun, dass, --- wenn von zwei Ebenen jedem Puncte der einen ein Punct in der anderen dergestalt entspricht, dass von je \NFolio{MB2}{213}vier Puncten der einen, welche in einem Kreise begriffen sind, die entsprechenden vier der anderen gleichfalls in einem Kreise liegen, --- dass dann auch die Doppelverhältnisse, so wie die Winkelunterschiede zwischen je vier Puncten der einen und den vier entsprechenden der anderen Ebene gleiche Werthe haben. \emph{Nach diesem Satze}, dessen Beweis ich mir für eine andere Gelegenheit vorbehalte, \emph{kann die neue Verwandtschaft auch dadurch definirt werden, dass von je vier Puncten der einen Ebene, welche in einem Kreise liegen, die entsprechenden in der anderen gleichfalls durch einen Kreis verbunden werden können, und dass somit jedem Kreise der einen ein Kreis in der anderen entspricht.} Ich will hiernach die neue Verwandtschaft \Sp{Kreisverwandtschaft} nennen.

\SecKey{8-s9}§. 9. Liegen \(A\), \(B\), \(C\), \(D\) nicht in einem Kreise, so ist der Winkelunterschied \(ACB-ADB\), abgesehen vom Zeichen, dem Winkel gleich, unter welchem sich die zwei durch \(A\), \(C\), \(B\) und \(A\), \(D\), \(B\) zu beschreibenden Kreise in \(A\) und \(B\) schneiden. Wegen der Formel \Go{or-eq-766-delta}{(\(\delta\))} werden daher bei zwei kreisverwandten Figuren, wenn zwei Kreise der einen sich schneiden, auch die entsprechenden Kreise der anderen Figur einander schneiden, und dieses unter demselben Winkel, wie die zwei ersteren.

\SecKey{8-s10}§. 10. Eine unmittelbare Folge hiervon ist, \emph{dass zwei kreisverwandte Figuren in ihren kleinsten Theilen einander ähnlich sind.} Denn ist in der einen Figur \(FGH\) ein unendlich kleines Dreieck und \(K\) ein von ihm in endlicher Entfernung liegender Punct, und sind \(F'\), \(G'\), \(H'\), \(K'\) die entsprechenden Puncte der anderen Figur, so wird, wenigstens im Allgemeinen, auch das Dreieck \(F'G'H'\) unendlich klein sein, und \(K'\) in endlicher Entfernung von ihm liegen. Hiernach ist aber der Winkel \(GFH\) gleich dem Winkel, unter welchem sich die Kreise \(FGK\) und \(FHK\) schneiden, gleich dem Winkel, unter welchem sich die jenen entsprechenden Kreise \(F'G'K'\) und \(F'H'K'\) schneiden, gleich dem Winkel \(G'F'H'\); und eben so wird auch die Gleichheit der Winkel \(HGF\) und \(H'G'F'\) bewiesen. Je zwei einander entsprechende unendlich kleine Dreiecke, wie \(FGH\) und \(F'G'H'\), sind mithin einander ähnlich.

\SecKey{8-s11}§. 11. Eine Gerade kann als ein unendlich kleiner Theil eines unendlich grossen Kreises betrachtet werden. Bei zwei kreisverwandten Figuren --- wir wollen die Ebenen derselben im Folgenden mit \(p\) und \(p'\) bezeichnen --- wird daher einer Geraden \(a\) in \(p\), in \(p'\) \NFolio{MB2}{214}ein Kreis \(a'\) entsprechen; auch kann wohl \(a'\) selbst eine Gerade sein. Dabei entspricht jedem Puncte in \(a\) ein Punct in \(a'\), und so auch dem unendlich entfernten Puncte der Geraden \(a\), welcher \(N\) heisse, ein bestimmter Punct \(N'\) des Kreises \(a'\). Sind ferner \(A\), \(B\) irgend zwei in \(p\) ausserhalb \(a\) liegende Puncte, und \(A'\), \(B'\) die ihnen entsprechenden in \(p'\), so entspricht dem Kreise \(ABN\) der Kreis \(A'B'N'\). Ersterer Kreis ist aber, wegen der unendlichen Entfernung des \(N\), von der Geraden \(AB\) nicht zu unterscheiden, und es entspricht daher nicht bloss der Geraden \(a\), sondern auch jeder anderen in \(p\) gezogenen Geraden, in \(p'\) ein durch \(N'\) gehender Kreis. Ebenso zeigt sich, dass auch umgekehrt jedem in \(p'\) durch \(N'\) beschriebenen Kreise, sowie jeder in \(p'\) durch \(N'\) gelegten Geraden, in \(p\) stets eine Gerade entspricht.

Man hat hiernach den Punct \(N'\) in \(p'\) als einen nicht bloss dem in \(a\), sondern auch dem in jeder anderen Geraden der Ebene \(p\) unendlich entfernt liegenden Puncte entsprechenden Punct anzusehen; und auf gleiche Art muss es auch in \(p\) einen Punct \(M\) geben, dessen entsprechender Punct \(M'\) in \(p'\) unendlich entfernt nach einer unbestimmt bleibenden Richtung liegt. Jeder in \(p'\) durch \(N'\) gelegten Geraden, wie \(N'A'\), wird alsdann, da man sie auch als den Kreis \(M'N'A'\) betrachten kann, in \(p\) der Kreis \(MNA\), d. i. die Gerade \(MA\), und eben so umgekehrt jeder Geraden durch \(M\) eine Gerade durch \(N'\) entsprechen.

\SecKey{8-s12}§. 12. Sind in \(p\) und \(p'\) die Puncte \(M\) und \(N'\), welche den unendlich entfernten Puncten in \(p'\) und \(p\) entsprechen, und noch zwei endlich gelegene einander entsprechende Puncte \(A\) und \(A'\) gegeben, so kann man, nach Festsetzung des positiven Sinnes der Drehung in \(p\) und \(p'\), für jeden anderen Punct \(B\) in \(p\) den ihm in \(p'\) entsprechenden Punct \(B'\) durch eine sehr einfache Construction finden. Denn zwischen den vier Paaren entsprechender Puncte \(A\) und \(A'\), \(B\) und \(B'\), \(M\) und \(M'\), \(N\) und \(N'\) bestehen nach \Go{or-8-s3}{§. 3} die zwei Gleichungen
\[\begin{gathered}\frac{A'M'}{M'B'}:\frac{A'N'}{N'B'}=\frac{AM}{MB}:\frac{AN}{NB},\\ A'M'B'-A'N'B'=AMB-ANB.\end{gathered}\]
Wegen der unendlichen Entfernung der Puncte \(M'\) und \(N\) ist aber
\[A'M':M'B'=AN:NB=1:1,\]
und der Winkel
\[A'M'B'=ANB=0.\] \NFolio{MB2}{215}Damit reduciren sich die zwei Gleichungen auf
\[A'N':N'B'=BM:MA\quad\text{ und }\quad A'N'B'=BMA,\]
und der Punct \(B'\) ist hiernach in \(p'\) so zu bestimmen, dass das Dreieck \(A'N'B'\) dem Dreiecke \(BMA\) ähnlich wird und mit ihm einerlei Zeichen des Sinnes erhält. Uebrigens folgt die Gleichheit der Winkel \(A'N'B'\) und \(AMB\) auch aus dem Satze in \Go{or-8-s9}{§. 9}, indem die Schenkel des einen den Schenkeln des anderen entsprechende Linien sind.

\SecKey{8-s13}§. 13. Aus der in \Go{or-8-s12}{§. 12} zur Bestimmung von \(B'\) entwickelten Construction lässt sich unmittelbar die Folgerung ziehen: Sind \(A\) und \(A'\), \(B\) und \(B'\), \(C\) und \(C'\), u. s. w. Paare einander entsprechender Puncte zweier kreisverwandten Figuren, und sind \(M\) und \(N'\) diejenigen Puncte der Ebenen \(AB\ldots\) und \(A'B'\ldots\), welche den unendlich entfernten Puncten der Ebenen \(A'B'\ldots\) und \(AB\ldots\) entsprechen: so machen je zwei der Richtungen \(N'A'\), \(N'B'\), \(N'C'\), \(\ldots\) dieselben Winkel mit einander, wie die entsprechenden zwei unter den Richtungen \(MA\), \(MB\), \(MC\), \(\ldots\); die Strecken \(N'A'\), \(N'B'\), \(N'C'\), \(\ldots\) aber sind den Strecken \(MA\), \(MB\), \(MC\), \(\ldots\) umgekehrt proportional, oder --- was dasselbe sagt --- die mittleren Proportionallinien zwischen \(MA\) und \(N'A'\), zwischen \(MB\) und \(N'B'\), u. s. w. sind von gleicher Länge.

Diese einfache Beziehung, die zwischen zwei kreisverwandten Figuren rücksichtlich der Puncte \(M\) und \(N'\) stattfindet, führt weiter zu einer Construction, welche auf die Verwandtschaft ein unerwartetes Licht wirft, indem sie die Theorie derselben mit einer anderen schon längst bekannten Theorie in Verbindung setzt. Man bringe nämlich die Ebenen der beiden Figuren in eine solche Lage gegen einander, dass die Strecke von \(M\) bis \(N'\) der constanten Länge jener mittleren Proportionallinien gleich wird, und die zwei Ebenen auf der Linie \(MN'\) normal, also einander parallel werden, und dass, wie es wegen der gleichen Winkel bei \(M\) und \(N'\) möglich sein muss, \(N'A'\) mit \(MA\), \(N'B'\) mit \(MB\), u. s. w. einerlei Richtung erhält. Die zwei Dreiecke \(AMN'\) und \(MN'A'\) liegen alsdann in einer Ebene, sind bei \(M\) und \(N'\) rechtwinklig und sind deshalb, und weil \(MN'\) die mittlere Proportionallinie zwischen \(AM\) und \(N'A'\) ist, einander ähnlich; woraus leicht weiter folgt, dass sich die Hypotenusen \(AN'\) und \(MA'\) dieser Dreiecke rechtwinklig schneiden, welches in \(A_1\) geschehe. Aus ähnlichem Grunde schneiden sich \(BN'\) und \(MB'\) rechtwinklig in einem Puncte, welcher \(B_1\) heisse; \(CN'\) und \(MC'\) rechtwinklig in einem Puncte \(C_1\); u. s. w. Die Puncte \(A_1\), \(B_1\), \(C_1\), \(\ldots\) liegen hiernach \NFolio{MB2}{216}in einer Kugelfläche, von welcher \(MN'\) ein Durchmesser ist, \emph{und die Figuren \(ABC\ldots\) und \(A'B'C'\ldots\) erscheinen somit als die stereographischen Projectionen einer und derselben sphärischen Figur \(A_1B_1C_1\ldots\) von den Augenpuncten \(N'\) und \(M\) aus auf zwei Ebenen, welche die Kugel in \(M\) und \(N'\) berühren.}

Aus dieser Ansicht der Sache folgen aber sogleich die zwei Haupteigenschaften der Kreisverwandtschaft, dass nämlich Kreisen Kreise entsprechen, und dass einander entsprechende Winkel von gleicher Grösse sind. Denn, wie man weiss, haben dieselben Beziehungen auch zwischen jeder sphärischen Figur und ihrer stereographischen Projection statt, und es werden daher je zwei stereographische Projectionen einer und derselben sphärischen Figur, auch wenn die zwei Augenpuncte nicht, wie vorhin, Gegenpuncte von einander sind, einander kreisverwandt sein.

Uebrigens lässt sich leicht darthun, dass
\[\frac{A_1C_1}{C_1B_1}:\frac{A_1D_1}{D_1B_1}=\frac{AC}{CB}:\frac{AD}{DB},\]
und dass daher bei einer sphärischen Figur und ihrer stereographischen Projection auch Gleichheit zwischen entsprechenden Doppelverhältnissen obwaltet.

\SecKey{8-s14}§. 14. Jede der im »Baryc. Calcul« behandelten Verwandtschaften führt, wie dort gezeigt worden, zu einer besonderen Klasse geometrischer Aufgaben, und eben so gehört auch der jetzt betrachteten Kreisverwandtschaft eine solche Klasse zu. In der That ist bereits in \Go{or-8-s2}{§. 2} bemerkt worden, dass bei einem System von \(n\) Puncten in einer Ebene aus den \(n-3\) Doppelverhältnissen und den \(n-3\) Winkelunterschieden, welche gewisse drei Puncte des Systems mit den \(n-3\) übrigen bilden, alle übrigen im System vorkommenden Doppelverhältnisse und Winkelunterschiede gefunden, d. i. als Functionen jener \(2n-6\) Grössen dargestellt werden können. Wir wollen nun der Kürze willen Doppelverhältnisse und Winkelunterschiede, als Grössen, deren jede durch vier Puncte (und dieses nach der in \Go{or-8-s2}{§. 2} angegebenen Form) bestimmt wird, unter dem gemeinsamen Namen \Sp{Quaternionen} begreifen. Indem wir alsdann von den \(2n-6\) vorhin gedachten alle übrigen Quaternionen des Systems als Functionen darstellen, können wir, durch Elimination jener \(2n-6\), auch von irgend \(2n-6\) von einander unabhängigen anderen Quaternionen des Systems alle übrigen als Functionen ausdrücken; welches den Satz gibt:

\NFolio{MB2}{217}\emph{Bei einem System von \(n\) Puncten in einer Ebene können aus irgend \(2n-6\) von einander unabhängigen Quaternionen desselben alle übrigen Quaternionen gefunden werden, und es besteht mithin zwischen irgend \(2n-5\) Quaternionen des Systems wenigstens eine Relation.}

Bei einem System von vier Puncten lassen sich demnach aus je zwei von einander unabhängigen Quaternionen alle übrigen finden. Dass und wie dieses möglich ist, erhellt aus den im vorigen Berichte bemerkten Sätzen (Planimetrische Sätze, \Go{or-7-s5}{§. 5}).

Um ein Beispiel für ein System von fünf Puncten \(A\), \(\ldots\), \(E\) hinzuzufügen, als wo zwischen je fünf Quaternionen wenigstens eine Gleichung besteht, so habe ich gefunden, dass zwischen den fünf Winkelunterschieden
\[\begin{gathered}BCD-BED,\quad CDE-CAE,\quad DEA-DBA,\\ EAB-ECB,\quad ABC-ADC,\end{gathered}\]
wenn man sie der Reihe nach mit \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) bezeichnet, die Gleichung
\[\begin{gathered}\sin(\alpha+\beta+\gamma-\delta-\varepsilon)+\sin(\beta+\gamma+\delta-\varepsilon-\alpha)\\ +\sin(\gamma+\delta+\varepsilon-\alpha-\beta)+\sin(\delta+\varepsilon+\alpha-\beta-\gamma)+\sin(\varepsilon+\alpha+\beta-\gamma-\delta)\\ =\sin(\alpha+\beta+\gamma+\delta+\varepsilon)\end{gathered}\]
statt hat, die, wie sich erwarten liess, vollkommen symmetrisch ist.

Zum Schlusse noch die Bemerkung, dass zu der Kreisverwandtschaft ebener Figuren als Analogon für den Raum von drei Dimensionen eine Verwandtschaft aufgestellt werden kann, bei welcher jeder Kugelfläche des einen Raumes eine Kugelfläche im anderen entspricht.

\selectlanguage{german}\frenchspacing
\UnitStart{9}{No. 9}{9. Ueber die Involution von Puncten in einer Ebene (1853)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~5 (1853). \emph{Gesammelte Werke}~II (1886), pp.~219--236}
\PaperTitle{\NFolio{MB2}{219}Ueber die Involution von Puncten in einer Ebene.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1853, Bd. 5, p. 176--190.]}
\NFolio{MB2}{221}Nach dem von \emph{Desargues}, einem französischen Mathematiker des 17. Jahrhunderts, in die Geometrie eingeführten Begriffe der Involution, kann man sagen, dass drei oder mehrere in einer Geraden enthaltene Paare von Puncten \Sp{in Involution} sind, wenn sich in der Geraden zwei Puncte, \(E\) und \(F\), angeben lassen, gegen welche die zwei Puncte jedes Paares harmonisch liegen (\emph{erste} Definition der Involution).

In Bezug auf \(E\) und \(F\) gehören sonach alle Puncte der Geraden paarweise zusammen, sind einander \Sp{conjugirt}. Je zwei conjugirte Puncte sind von einander verschieden, die Puncte \(E\) und \(F\) allein ausgenommen, als von welchen, nach der Natur der harmonischen Lage, jeder sich selbst conjugirt ist. Man nennt daher \(E\) und \(F\) die \Sp{Doppelpuncte} der Involution. --- Dem unendlich entfernten Puncte der Geraden ist der Mittelpunct von \(EF\), den man mit \(O\) bezeichne, conjugirt. Er heisst der \Sp{Centralpunct} der Involution.

Aus der Theorie der harmonischen Theilung weiss man, dass, wenn die Puncte \(A\) und \(A'\) der Geraden gegen \(E\) und \(F\) harmonisch liegen und daher einander conjugirt sind,
\[OA.OA'=OE^{2}=OF^{2}\]
ist. Dies führt zu einer \emph{zweiten} Definition der Involution, wonach für jedes Paar das Product aus den Abständen seiner zwei Puncte von einem und demselben Puncte der Geraden, dem Centralpuncte \(O\), auch dem Zeichen nach, von constanter Grösse ist. Jenachdem das gemeinschaftliche Vorzeichen das positive oder das negative ist, liegen je zwei conjugirte Puncte auf einerlei, oder entgegengesetzten Seiten von \(O\), nur dass im letzteren Falle die zwei Doppelpuncte \(E\) und \(F\) imaginär werden.

Die drei Paare \(A\) und \(A'\), \(B\) und \(B'\), \(C\) und \(C'\) sind hiernach in Involution, wenn
\[OA.OA'=OB.OB'\quad\text{ und }\quad OA.OA'=OC.OC'\] \NFolio{MB2}{222}ist. Aus diesen zwei Gleichungen lässt sich noch der Punct \(O\) eliminiren und das Resultat unter anderen auf die einfache Form bringen
\[\frac{BA'}{A'C}\cdot\frac{CB'}{B'A}\cdot\frac{AC'}{C'B}=-1,\]
eine Gleichung, mittelst welcher man, wenn zwei Paare \(A\) und \(A'\), \(B\) und \(B'\) gegeben sind, für jeden fünften Punct \(C\) den ihm conjugirten \(C'\) unmittelbar finden kann. Hierdurch ist daher eine \emph{dritte} Definition der Involution von drei Paaren von Puncten gewonnen, welche überdies unabhängig ist von jedem zu den letzteren nicht gehörigem\Sic{55} Puncte.

Werde nur noch bemerkt, dass die linke Seite der Gleichung ein in meinem »Baryc. Calcul« \GoV{I}{or-1.2-s215}{§. 215} so genanntes Dreieckschnittsverhältniss ist; sie ist nämlich das Product aus den drei Verhältnissen, nach welchen die drei jetzt in eine Gerade fallenden Seiten \(BC\), \(CA\), \(AB\) eines Dreiecks in den Puncten \(A'\), \(B'\), \(C'\) geschnitten werden.

\ShortRule
\SecKey{9-s1}§. 1. Dem Vortrage zufolge, welchen ich in der Sitzung am 16. October 1852 gehalten habe\Fn{Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen der Planimetrie zu gelangen, p. 189--204 des vorliegenden Bandes (späterhin wieder durch »Planimetrische Sätze« citirt).}, und wonach sich zu jedem ein System von Puncten in einer Geraden betreffenden Satze ein entsprechender Satz für die Ebene finden lässt, will ich jetzt die bisher auf ein System von Puncten in einer Geraden beschränkt gewesene Theorie der Involution auf die Ebene auszudehnen suchen. Von dem zu einem solchen Zwecke damals angegebenen, durch das Gebiet des Imaginären führenden Wege wird es indessen nicht nöthig sein, auch hier wieder Gebrauch zu machen, da ich dort bereits mit Anwendung dieser Methode die Erweiterung der Theorie harmonisch in einer Geraden liegender Puncte auf Puncte in einer Ebene gezeigt habe, der Begriff der Involution aber nach der vorhin zuerst dafür aufgestellten Erklärung auf den Begriff der harmonischen Lage ganz einfach sich gründen lässt.

Es hat aber nach jenem Vortrage (\Go{or-7-s8}{§. 8} daselbst) von vier in einer Ebene enthaltenen Puncten das eine Paar, \(A\) und \(A'\), gegen das andere, \(E\) und \(F\), eine harmonische Lage, wenn durch alle vier Puncte ein Kreis beschrieben werden kann, und dabei die zwei \NFolio{MB2}{223}Puncte des einen Paares auf verschiedenen Seiten der das andere Paar verbindenden Sehne also liegen, dass sich die Strecken
\[AE:AF=A'E:A'F \tag{\emph{a}}\]
verhalten.

\emph{Wie vorhin in einer Geraden, wird man nun auch in einer Ebene von drei oder mehreren Paaren von Puncten derselben zu sagen haben, dass sie in Involution sind, wenn sich in der Ebene zwei (hier stets reelle) Puncte \(E\) und \(F\) nachweisen lassen, mit denen jedes der Paare auf die eben bemerkte Weise in Harmonie ist (erste Definition).}

Auch hier heissen \(E\) und \(F\) die Doppelpuncte der Involution, indem zu Folge der Proportion (\emph{a}), wenn \(A\) mit \(E\) oder mit \(F\) zusammenfällt, dasselbe auch \(A'\) thut, und daher jeder der beiden Puncte \(E\) und \(F\) sich selbst conjugirt ist.

Liegt \(A\) unendlich entfernt, gleich viel, nach welcher Richtung, so wird das Verhältniss \(AE:AF\), also auch \(A'E:A'F\), gleich \(1:1\), der Kreis \(AEF\) wird unendlich gross, der von ihm wahrnehmbare Theil die Gerade \(EF\), und \(A'\) der Mittelpunct von \(EF\), der wie vorhin der Centralpunct der Involution genannt und mit \(O\) bezeichnet werde. Die Gerade \(EOF\) heisse die \Sp{Axe} der Involution.

\SecKey{9-s2}§. 2. Wie aus der Proportion (\emph{a}) in Verbindung mit der Kreislage ihrer vier Puncte gefolgert werden kann (vergl. auch Planimetrische Sätze, \Go{or-7-s9}{§. 9}), so besitzt der Punct \(O\) die ihm bei der Harmonie in einer Geraden zukommende Eigenschaft, dass
\[OA.OA'=OE^{2}=OF^{2},\]
und dass daher die Figuren \(OAE\) und \(OEA'\), sowie \(OAF\) und \(OFA'\), einander ähnlich sind, auch jetzt noch; nur dass jetzt diese Figuren nicht mehr in einer Geraden liegen, sondern einander ähnliche und einerlei Sinn habende Dreiecke sind, dass folglich der Winkel
\[AOE=EOA'\]
ist, und somit der Winkel \(AOA'\) von \(OE\) halbirt wird. Ist daher \(B\) und \(B'\) ein zweites Paar conjugirter Puncte, so hat man
\[OA.OA'=OB.OB',\]
und die Winkel \(AOA'\) und \(BOB'\) werden von einer und derselben Geraden (\(OE\)) halbirt, oder, was dasselbe sagt: es ist der Winkel
\[BOA=A'OB',\]
sowie
\[BOA'=AOB';\] \NFolio{MB2}{224}so dass, wenn von den Puncten \(O\), \(A\), \(B\), \(A'\), \(B'\) alle bis auf \(B'\) gegeben sind, dieser letztere durch Construction eines dem Dreieck \(OAB\), oder \(OA'B\) ähnlichen und mit ihm einerlei Sinn habenden Dreiecks \(OB'A'\), oder resp. \(OB'A\) unzweideutig gefunden wird.

\emph{Die Involution dreier Paare von Puncten \(A\) und \(A'\) u. s. w. in einer Ebene lässt sich hiernach zweitens auch dadurch definiren, dass sich in der Ebene ein Punct \(O\) also bestimmen lassen muss, dass erstens die Producte \(OA.OA'\), \(OB.OB'\), \(OC.OC'\) von gleicher Grösse sind, und dass zweitens die Winkel \(AOA'\), \(BOB'\), \(COC'\) von einer und derselben Geraden (der Axe der Involution) halbirt werden;} oder mit anderen Worten: dass das Dreieck \(OAB\) dem \(OB'A'\), und das Dreieck \(OBC\) dem \(OC'B'\) ähnlich und gleichsinnig ist, woraus noch die Aehnlichkeit und gleichsinnige Lage der Dreieckspaare
\[\begin{aligned}&OCA\text{ und }OA'C',\quad&&OAB'\text{ und }OBA',\\ &OBC'\text{ und }OCB',\quad&&OCA'\text{ und }OAC'\end{aligned}\]
fliesst.

\SecKey{9-s3}§. 3. Um hiernach zu untersuchen, ob drei in einer Ebene gegebene Paare von Puncten, \(A\) und \(A'\), u. s. w. in Involution sind, suche man zuerst mittelst zweier der Paare, \(A\) und \(A'\), \(B\) und \(B'\), den Punct \(O\) zu bestimmen, was immer möglich sein muss, da umgekehrt mittelst \(O\) und dreier der vier Puncte \(A\), .., \(B'\) der vierte, wie schon bemerkt worden, gefunden werden kann. Und wenn nun mit dem erhaltenen \(O\) die zwei Dreiecke \(OBC\) und \(OC'B'\) einander ähnlich und einerlei Sinnes sich finden, so wird die zu prüfende Involution in der That statt haben.

Es bleibt uns hierbei noch übrig, die Construction aufzusuchen, durch welche die so eben nur als möglich gezeigte Bestimmung des Punctes \(O\) aus den vier gegebenen \(A\), .., \(B'\) wirklich ausgeführt wird. Um aber diese Construction in völliger Allgemeinheit entwickeln zu können, schicke ich folgende drei einfache Sätze voraus.

\emph{a}) Sind \(P\), \(Q\), \(R\) drei Puncte einer Geraden, und \(S\) ein Punct ausserhalb derselben, so ist der Winkelunterschied
\[SPQ-SPR=0\quad\text{ oder }\quad=180^{\circ},\]
jenachdem \(Q\) und \(R\) auf einerlei oder verschiedenen Seiten von \(P\) liegen; es ist also jedenfalls (\(360^{\circ}\) congruent mit \(0\) gerechnet)
\[2SPQ=2SPR,\]
so wie umgekehrt aus dieser Gleichung folgt, dass \(P\), \(Q\), \(R\) in nicht zu bestimmender Folge in einer Geraden liegen.

\NFolio{MB2}{225}\emph{b}) Sind \(P\), \(Q\), \(R\), \(S\) vier Puncte eines Kreises, so ist, jenachdem \(Q\) und \(S\) auf einerlei oder verschiedenen Seiten der Sehne \(PR\) liegen, der Winkelunterschied
\[PQR-PSR=0\quad\text{ oder }\quad=180^{\circ},\]
mithin jedenfalls
\[2PQR=2PSR;\]
und umgekehrt fliesst aus dieser Gleichung die Kreislage der vier Puncte \(P\), .., \(S\), welches auch die Aufeinanderfolge derselben sein mag.

\emph{c}) Bezeichnen \(\alpha\), \(\beta\), \(\gamma\) und \(\alpha'\), \(\beta'\), \(\gamma'\) die nach einerlei Sinne gerechneten Winkel zweier in einer Ebene enthaltenen Dreiecke, und ist
\[\alpha=\alpha'\quad\text{ und }\quad\beta=\beta',\]
so sind die Dreiecke einander ähnlich und von einerlei Sinne. \emph{Sie sind beides aber auch dann, wenn man weiss, dass}
\[2\alpha=2\alpha' \tag{\emph{a}}\]
\emph{und}
\[2\beta=2\beta' \tag{\emph{b}}\]
\emph{ist.} Denn die nach einerlei Sinn gerechneten Winkel eines Dreiecks sind entweder alle drei hohl, oder alle drei erhaben. Wollte man daher von (\emph{a}) nicht auf
\[\alpha'=\alpha,\]
sondern auf
\[\alpha'=180^{\circ}+\alpha \tag{\emph{c}}\]
schliessen, so nähme man damit die Winkel des einen Dreiecks hohl, die des anderen erhaben an und müsste wegen (\emph{b}) auch
\[\beta'=180^{\circ}+\beta \tag{\emph{d}}\]
setzen; und von den Winkeln \(\gamma\) und \(\gamma'\) müsste ebenfalls der eine hohl, der andere erhaben sein, während aus (\emph{c}) und (\emph{d}), in Verbindung mit den in jedem Falle bestehenden Gleichungen
\[\alpha+\beta+\gamma=180^{\circ}\quad\text{ und }\quad\alpha'+\beta'+\gamma'=180^{\circ},\]
sich
\[\gamma=\gamma'\]
ergibt. Aus (\emph{a}) ist daher nicht (\emph{c}), sondern
\[\alpha=\alpha',\]
und ebenso
\[\beta=\beta'\]
aus (\emph{b}) zu schliessen; folglich u. s. w.

\SecKey{9-s4}\NFolio{MB2}{226}§. 4. Soll nun zu zwei beliebig in einer Ebene gegebenen Paaren conjugirter Puncte \(A\) und \(A'\), \(B\) und \(B'\) der Centralpunct, d. i. ein also in der Ebene liegender Punct \(O\) gefunden werden, dass die Dreiecke \(OAB'\) und \(OBA'\) einander ähnlich und einerlei Sinnes sind, und mithin die Winkel
\[\EqKey{or-eq-810-1}OAB'=OBA' \tag{1}\]
und
\[\EqKey{or-eq-810-2}OB'A=OA'B \tag{2}\]
sind: so hat man, wenn die Geraden \(AB'\) und \(A'B\) sich in \(N\) schneiden (vergl. \Go{or-fig-MB2_226.1}{Fig. 1}), und daher \(A\), \(B'\), \(N\) sowohl als \(A'\), \(B\), \(N\) in einer Geraden liegen, nach dem ersten der obigen drei Sätze
\[2OAB'=2OAN\quad\text{ und }\quad 2OBA'=2OBN,\]
folglich, wegen \Go{or-eq-810-1}{(1)},
\[2OAN=2OBN;\]
mithin liegen nach dem zweiten Satze \(O\), \(A\), \(B\), \(N\) in einem Kreise, und ebenso wird mittelst \Go{or-eq-810-2}{(2)} geschlossen, dass auch \(O\), \(A'\), \(B'\), \(N\) in einem Kreise liegen. \emph{Hiernach ist \(O\) der zweite Durchschnitt der durch \(A\), \(B\), \(N\) und \(A'\), \(B'\), \(N\) zu beschreibenden Kreise, wobei \(N\) den gegenseitigen Durchschnitt der Geraden \(AB'\) und \(A'B\) bezeichnet.}

\Figs{\OneFig{MB2_226.1}{1}}
Dass aber mit dem also gefundenen \(O\) die Dreiecke \(OAB'\) und \(OBA'\), wie gefordert wurde, einander ähnlich und einerlei Sinnes sind, dies zeigt sich folgendergestalt. --- Weil \(A\), \(B'\), \(N\), sowie \(A'\), \(B\), \(N\) in einer Geraden, und \(O\), \(A\), \(B\), \(N\) in einem Kreise liegen, so ist
\[2OAB'=2OAN=2OBN=2OBA'; \tag{\emph{a}}\]
und ähnlicher Weise hat man, weil auch \(O\), \(A'\), \(B'\), \(N\) in einem Kreise sind,
\[2OB'A=2OA'B,\]
also auch
\[2AB'O=2BA'O. \tag{\emph{b}}\]
Aus (\emph{a}) und (\emph{b}) aber folgt mit Anwendung des dritten jener drei Sätze das zu Beweisende.

\SecKey{9-s5}§. 5. \Sp{Folgerungen}. \emph{a}) Statt \(A\) mit \(B'\) und \(A'\) mit \(B\) durch Gerade zu verbinden, kann man auch, \(B\) und \(B'\) gegenseitig vertauschend, die Geraden \(AB\) und \(A'B'\) ziehen und, wenn diese sich in \(N'\) schneiden, die Kreise \(AB'N'\) und \(A'BN'\) beschreiben, als \NFolio{MB2}{227}welche sich zum zweitenmale ebenfalls in \(O\) schneiden werden. Es fliesst hieraus der bekannte Satz, \emph{dass die vier Kreise, die man um die vier Dreiecke beschreibt, welche von vier in einer Ebene liegenden Geraden (\(AB'\), \(A'B\), \(AB\), \(A'B'\)) gebildet werden, sich in einem Puncte (\(O\)) schneiden.}

\emph{b}) Suchen wir noch zu \(A\) und \(A'\), \(N\) und \(N'\), als zwei Paaren conjugirter Puncte, den Centralpunct auf. Weil \(AN'\) und \(A'N\) sich in \(B\) treffen, so ist er der zweite Durchschnitt der Kreise \(ANB\) und \(A'N'B\). Wir wissen aber bereits, dass jeder dieser zwei Kreise durch \(O\) geht. Der gesuchte Centralpunct ist daher ebenfalls \(O\), und es sind folglich die Dreiecke \(OAN\) und \(ON'A'\) einander ähnlich und gleichsinnig.

\emph{c}) Weil dieses auch die Dreiecke \(OAB\) und \(OB'A'\) sind, so sind die drei Paare \(A\) und \(A'\), \(B\) und \(B'\), \(N\) und \(N'\) in Involution, welches den merkwürdigen Satz gibt:

\emph{Die sechs Puncte, in denen sich vier in einer Ebene liegende Gerade schneiden, sind in Involution, und dieses dergestalt, dass der Durchschnitt je zweier der vier Geraden dem Durchschnitte der jedesmal zwei übrigen conjugirt ist. Der Centralpunct dieser Involution ist der gemeinschaftliche Durchschnitt der vier Kreise, welche sich um die vier von den vier Geraden gebildeten Dreiecke beschreiben lassen.}

\SecKey{9-s6}§. 6. Ebenso wie den Puncten \(A\), \(B\), \(N\), welche mit \(O\) in einem Kreise liegen, in einer Geraden begriffene Puncte \(A'\), \(B'\), \(N'\) conjugirt sind, so ist auch jedem anderen Puncte \(C\) jenes Kreises ein Punct \(C'\) dieser Geraden conjugirt. Denn nach der zweiten Definition der Involution (\Go{or-9-s2}{§. 2}) ist alsdann, ebenso wie der Winkel
\[OBA=OA'B',\]
auch
\[OCA=OA'C'.\]
Weil aber \(O\), \(A\), \(B\), \(C\) in einem Kreise liegen sollen, so ist der Winkel
\[2OBA=2OCA,\]
folglich
\[2OA'B'=2OA'C',\]
und es liegen daher \(A'\), \(B'\), \(C'\) in einer Geraden.

Dem Kreise \(OAB\) --- so kann man sich ausdrücken --- ist demnach die Gerade \(A'B'\) conjugirt, und auf gleiche Art dem Kreise \(OA'B'\) die Gerade \(AB\), dem Kreise \(OAB'\) die Gerade \(A'B\), dem \NFolio{MB2}{228}Kreise \(OA'B\) die Gerade \(AB'\), \emph{überhaupt also ist jedem durch den Centralpunct gehenden Kreise eine nicht durch ihn gehende Gerade conjugirt.}

Ebenso leicht lässt sich darthun, \emph{dass umgekehrt jeder nicht durch \(O\) gehenden Geraden ein durch \(O\) gehender Kreis conjugirt ist.}

Dagegen erhellet ohne Weiteres, dass jeder durch \(O\) gehenden Geraden eine gleichfalls durch \(O\) gehende Gerade conjugirt ist, dass der von zwei solchen Geraden gebildete Winkel von der Axe der Involution halbirt wird, und dass daher die eine Gerade mit der anderen coïncidirt, wenn die eine mit der Axe coïncidirt, oder auf derselben normal ist.

\Sp{Zusatz}. Die \Go{or-fig-MB2_226.1}{Figur 1} kann vollständig construirt werden, wenn der Kreis \(OAB\), welcher \(k\) heisse, die in ihm liegenden zwei Puncte \(A\) und \(B\), die Gerade \(A'B'\), welche man \(g\) nenne, und der Punct \(A'\) derselben gegeben sind. Denn hiermit erhält man \(N\) als den Durchschnitt der Geraden \(A'B\) mit \(k\), \(B'\) als den Durchschnitt der Geraden \(AN\) mit \(g\), u. s. w. Sind daher ein Kreis \(k\), die ihm conjugirte Gerade \(g\), ein Punct \(A\) des \(k\) und der dem \(A\) conjugirte \(A'\) in \(g\) gegeben, so kann man für jeden anderen Punct \(B\) des \(k\) den ihm conjugirten \(B'\) in \(g\) durch die eben bemerkte Construction finden. Auch lässt sich diese Construction sehr einfach also ausdrücken: Drehen sich zwei Gerade \(a\) und \(a'\) resp. um \(A\) und \(A'\) dergestalt, dass ihr gegenseitiger Durchschnitt (\(N\)) in \(k\) fortrückt, so werden der Durchschnitt von \(a\) mit \(g\) und der zweite Durchschnitt von \(a'\) mit \(k\) stets zwei conjugirte Puncte sein. Dabei wird letzterer Durchschnitt der Centralpunct \(O\) sein, wenn \(a\) mit \(g\) parallel geworden, weil der dem \(O\) conjugirte Punct unendlich entfernt liegt.

\SecKey{9-s7}§. 7. Durch das Vorhergehende werden wir veranlasst, noch die Curve zu untersuchen, welche einem nicht durch \(O\) gehenden Kreise conjugirt ist. --- Seien \(A\), \(B\), \(C\), \(\ldots\) mehrere Puncte eines solchen Kreises, \(A'\), \(B'\), \(C'\), \(\ldots\) die ihnen conjugirten Puncte, und daher die Dreiecke \(OBA\), \(OCB\), u. s. w. resp. den Dreiecken \(OA'B'\), \(OB'C'\), u. s. w. ähnlich und gleichsinnig. Seien ferner \(a\), \(b\), \(c\), \(\ldots\) die Puncte, in denen die Geraden \(OA\), \(OB\), \(OC\), u. s. w. den Kreis nochmals schneiden, so sind nach einer bekannten Eigenschaft des Kreises die Dreiecke \(Oab\), \(Obc\), u. s. w. resp. den Dreiecken \(OBA\), \(OCB\), u. s. w. ähnlich und von entgegengesetztem Sinne. In derselben Beziehung stehen daher aber auch die Dreiecke \(Oab\), \(Obc\), u. s. w. zu den Dreiecken \(OA'B'\), \(OB'C'\), u. s. w., folglich auch die Figur \(abc\ldots\) zu der Figur \(A'B'C'\ldots\). Da nun \NFolio{MB2}{229}\(a\), \(b\), \(c\), \(\ldots\) in einem Kreise sind, so liegen auch \(A'\), \(B'\), \(C'\) in einem solchen, \emph{und es ist daher einem nicht durch \(O\) gehenden Kreise ein Kreis conjugirt, der ebenfalls nicht durch \(O\) geht}, indem sonst die ihm conjugirte Linie eine Gerade wäre.

Es ist demnach, wenn wir die zwei conjugirten Kreise \(ABC..\) und \(A'B'C'..\) kurz mit \(k\) und \(k'\) bezeichnen, jedem Puncte \(P\) des \(k\) ein Punct \(P'\) des \(k'\), so wie umgekehrt jedem Puncte \(\Pi'\) des \(k'\) ein Punct \(\Pi\) des \(k\) conjugirt. Sei nun \(P\) der von \(O\) entfernteste Punct des \(k\), so ist \(P'\) der dem \(O\) nächste Punct des \(k'\). Denn wäre
\[O\Pi'<OP',\]
so müsste, wegen der nach \Go{or-9-s2}{§. 2} bestehenden Gleichung
\[\begin{gathered}OP.OP'=O\Pi.O\Pi',\\ OP<O\Pi\end{gathered}\]
sein, welches gegen die Voraussetzung ist. Der von \(O\) entfernteste Punct \(P\) des \(k\) und der dem \(O\) nächste Punct \(P'\) des \(k'\), und ebenso der dem \(O\) nächste des \(k\) und der von \(O\) entfernteste des \(k'\), sind daher einander conjugirt.

Heissen letztere zwei Puncte \(p\) und \(p'\), so sind nach der Natur des Kreises \(Pp\) und \(P'p'\) zwei Durchmesser von \(k\) und \(k'\), und \(O\) der gegenseitige Durchschnitt derselben. Deshalb, und weil nach \Go{or-9-s2}{§. 2} die Dreiecke \(OPp'\) und \(OpP'\) einander ähnlich und gleichsinnig sind, sind die Geraden \(Pp'\) und \(P'p\) einander parallel. Hiernach liegt (vergl. \Go{or-fig-MB2_229.2}{Fig. 2}) \(O\) entweder ausserhalb der beiden Kreise, deren Durchmesser \(Pp\) und \(P'p'\) sind, oder innerhalb eines jeden von ihnen; das Erstere nämlich, wenn \(O\) ausserhalb, das Letztere, wenn \(O\) innerhalb jener zwei Parallelen liegt.

\Figs{\OneFig{MB2_229.2}{2}}
Sind \(M\) und \(M'\) die Mittelpuncte von \(Pp\) und \(P'p'\), also auch die der beiden Kreise, so ist \(MM'\) mit \(Pp'\) und \(pP'\) parallel. Dabei liegt \(M\) zwischen \(O\) und \(P\), \(M'\) dagegen ausserhalb \(O\) und \(P'\), und \NFolio{MB2}{230}zwar im ersteren jener zwei Fälle auf der Seite von \(P'\), im letzteren auf der Seite von \(O\). Der Winkel \(MOM'\) ist daher im ersteren Falle einerlei mit \(POP'\), im letzteren der Nebenwinkel von \(POP'\). Nun wird nach \Go{or-9-s2}{§. 2} der Winkel \(POP'\) von der Involutionsaxe halbirt. Jenachdem daher \(O\) ausserhalb oder innerhalb der beiden Kreise fällt, ist die den Winkel \(MOM'\) oder die seinen Nebenwinkel halbirende Gerade die Involutionsaxe.

Wegen des Parallelismus von \(MM'\) mit \(Pp'\) verhält sich
\[OM:OM'=MP:M'p',\]
d. h. die Abstände der Mittelpuncte zweier conjugirten Kreise vom Centralpuncte verhalten sich wie ihre Halbmesser. --- Wenn daher \(O\) ausserhalb \(k\) und \(k'\) liegt, so erscheinen \(k\) und \(k'\), von \(O\) aus gesehen, unter gleichen Winkeln.

Endlich ist noch, wenn \(E\), wie im Obigen, den einen der zwei Doppelpuncte der Involution bezeichnet,
\[OE^{2}=OP.OP'=Op.Op',\]
folglich
\[\begin{aligned}OE^{4}&=OP.Op\times OP'.Op'\\ &=(OM^{2}-MP^{2})(OM'^{2}-M'P'^{2})\\ &=OT^{2}.OT'^{2},\end{aligned}\]
wo \(T\) und \(T'\) die zwei, wenn \(O\) ausserhalb \(k\) und \(k'\) fällt, reellen, wenn \(O\) innerhalb, imaginären Berührungspuncte der von \(O\) an \(k\) und \(k'\) gelegten Tangenten bedeuten. Zugleich kann man hieraus in Verbindung mit den vorigen Sätzen leicht folgern, dass, wenn \(O\) ausserhalb \(k\) und \(k'\) fällt, von den vier Berührungspuncten, welche die vier von \(O\) an \(k\) und \(k'\) gelegten Tangenten geben, die zwei von der Involutionsaxe entfernteren, sowie die zwei der Axe näheren, einander conjugirt sind.

\SecKey{9-s8}§. 8. Eine besondere Aufmerksamkeit verdient noch der specielle Fall, wenn die zwei Kreise \(k\) und \(k'\) in einen zusammengehen. In der That, sind \(O\), \(P\), \(p\) drei beliebig in einer Geraden liegende Puncte, \(p'\) irgend ein vierter Punct der Ebene, und bestimmt man in der Geraden \(Op'\) den Punct \(P'\) also, dass --- auch dem Zeichen nach --- sich
\[OP:Op=Op':OP'\]
verhält, so sind nach dem Vorhergehenden die zwei um \(Pp\) und \(P'p'\), als Durchmesser, beschriebenen Kreise in Bezug auf \(O\), als Centralpunct, und auf die den Winkel \(POP'\) halbirende Gerade, als Axe, einander conjugirt. Nimmt man nun \(p'\) mit \(P\) identisch, so coïncidiren zu Folge jener Proportion auch \(p\) und \(P'\), mithin die zwei \NFolio{MB2}{231}Kreise selbst, und es müssen daher alle Puncte eines Kreises in Bezug auf einen beliebig in seiner Ebene gewählten Centralpunct \(O\) zu involutorischen Paaren sich conjugiren lassen.

Ein solches Paar bilden zunächst die Puncte \(P\) und \(P'\), in denen jetzt eine durch \(O\) und den Mittelpunct \(M\) des Kreises gelegte Gerade ihn schneidet, und von welchen \(P'\) der dem \(O\) nähere, \(P\) der entferntere Punct sei. Die Axe der Involution ist hiernach die den Winkel \(POP'\) halbirende Gerade, und daher entweder die Gerade \(OP\) selbst (vergl. die linksstehende \Go{or-fig-MB2_231.3}{Figur 3}), oder das auf ihr in \(O\) errichtete Perpendikel (vergl. die rechtsstehende \Go{or-fig-MB2_231.3}{Figur 3}), jenachdem \(O\) ausserhalb, oder innerhalb des Kreises liegt.

\Figs{\OneFig{MB2_231.3}{3}}
Schneide ferner eine durch \(O\) und einen beliebigen anderen Punct \(A\) des Kreises gelegte Gerade den Kreis nochmals in \(B\), und eine Gerade durch \(O\), welche mit der Axe auf deren anderer Seite denselben Winkel, wie \(OA\), macht, in \(A'\) und \(B'\), so dass
\[OA'<OB',\quad\text{ wenn }\quad OA>OB.\]
Hiernach ist
\[OP.OP'=OA.OB=OA.OA'=OB.OB',\]
und es sind daher die Puncte \(A\) und \(A'\) des Kreises, desgleichen auch \(B\) und \(B'\), einander conjugirt.

Offenbar ist hierbei der gegenseitige Durchschnitt der Sehnen \(AA'\) und \(BB'\), welcher \(M'\) heisse, ein Punct der Geraden \(OM\). Es lässt sich aber dieser Punct noch auf eine von \(A\) ganz unabhängige Weise bestimmen. Denn, wie man leicht wahrnimmt, wird der Winkel \(OBM'\) von der Geraden \(BP'\), und sein Nebenwinkel \(B'BA\) von \(BP\) halbirt. Wegen des Ersteren verhält sich
\[BO:BM'=OP':P'M',\] \NFolio{MB2}{232}und wegen des Letzteren
\[BO:BM'=OP:M'P,\]
folglich
\[OP':OP=P'M':M'P.\]
Mithin ist \(M'\) der Punct, welcher in Verbindung mit \(O\) den Durchmesser \(PP'\) harmonisch theilt.

Deshalb, und weil \(PP'\) in \(M\) halbirt wird, ist noch
\[OP.OP'=OM.OM',\]
und man kann daher \(M'\) auch als den mit \(M\) conjugirten Punct definiren.

Ebenso wie \(A\) wird nun auch jeder andere Punct \(C\) des Kreises denjenigen zu seinem conjugirten haben, in welchem die Gerade \(CM'\) den Kreis zum zweiten Male trifft, und wir schliessen demnach: \emph{Die Paare von Endpuncten dreier oder mehrerer sich in einem Puncte \(M'\) schneidender Sehnen eines Kreises sind in Involution. Der Centralpunct \(O\) dieser Involution liegt in dem durch \(M'\) zu ziehenden Durchmesser \(PP'\) des Kreises, und zwar also, dass \(PP'\) in \(M'\) und \(O\) harmonisch getheilt wird.}

In denselben Durchmesser fallen auch die zwei Doppelpuncte \(E\) und \(F\), wenn \(M'\) innerhalb, und folglich \(O\) ausserhalb des Kreises liegt, und zwar der eine zwischen \(M'\) und den Mittelpunct \(M\) des Kreises (vergl. die linksstehende \Go{or-fig-MB2_231.3}{Figur 3}), indem
\[OE^{2}=OF^{2}=OP.OP'=OM.OM'\]
ist\Fn{Der Punct \(F\) ist in der linksstehenden \Go{or-fig-MB2_231.3}{Figur 3} nicht angegeben, weil er weit unterhalb \(O\) zu liegen kommt.}. Liegt aber \(M'\) ausserhalb und damit \(O\) innerhalb, so sind \(E\) und \(F\) Puncte des in \(O\) auf \(PP'\) errichteten Perpendikels und zwar nach letzteren Formeln die Durchschnitte dieses Perpendikels mit dem Kreise selbst oder, wie dieselben Formeln lehren, die Berührungspuncte der zwei durch \(M'\) an den Kreis gelegten Tangenten. Auch folgt dieses schon daraus, dass die zwei stets conjugirten Endpuncte einer durch \(M'\) gelegten Sehne in einen zusammengehen, wenn die Sehne zur Tangente wird.

\SecKey{9-s9}§. 9. Es ist noch übrig, die Definition der Involution von Puncten in einer Ebene zu entwickeln, welche, analog der dritten im Eingange für Puncte in einer Geraden aufgestellten, von \(E\), \(F\) und \(O\) unabhängig ist. --- Aus der Aehnlichkeit der Dreieckspaare
\[\begin{gathered}OBC'\text{ und }OCB',\quad OCA'\text{ und }OAC',\\ OAB'\text{ und }OBA'\end{gathered}\] \NFolio{MB2}{233}(\Go{or-9-s2}{§. 2}) folgt:
\[\frac{CB'}{BC'}=\frac{OC}{OB},\quad\frac{AC'}{CA'}=\frac{OA}{OC},\quad\frac{BA'}{AB'}=\frac{OB}{OA}.\]
Mithin ist in absolutem Sinne
\[\EqKey{or-eq-837-I}\frac{BA'}{A'C}\cdot\frac{CB'}{B'A}\cdot\frac{AC'}{C'B}=1. \tag{I}\]

Ferner sind wegen der Aehnlichkeit und gleichsinnigen Lage derselben drei Paare von Dreiecken die Winkel
\[OB'C\text{ und }OC'B,\quad OC'A\text{ und }OA'C,\quad OA'B\text{ und }OB'A\]
beziehungsweise einander gleich.

Addirt man daher die drei identischen Gleichungen
\[\begin{aligned}BA'C&=OA'C-OA'B,\\ CB'A&=OB'A-OB'C,\\ AC'B&=OC'B-OC'A,\end{aligned}\]
so kommt
\[\EqKey{or-eq-839-II}BA'C+CB'A+AC'B=0. \tag{II}\]

\emph{Sind demnach die drei Paare \(A\) und \(A'\) u. s. w. in Involution, so bestehen zwischen ihnen die Gleichungen} \Go{or-eq-837-I}{(I)} \emph{und} \Go{or-eq-839-II}{(II)}.

Aber auch umgekehrt können wir behaupten, dass die drei Paare in Involution sind, wenn durch sie diese zwei Gleichungen zugleich erfüllt werden. Das Letztere erhellt daraus, dass nach \Go{or-9-s3}{§. 3} zu fünf beliebig in der Ebene angenommenen Puncten \(A\), \(A'\), \(B\), \(B'\), \(C\), von denen \(A\) und \(A'\), sowie \(B\) und \(B'\), conjugirte sein sollen, der dem \(C\) conjugirte Punct \(C'\) unzweideutig bestimmbar ist; indem in Folge der Gleichung \Go{or-eq-837-I}{(I)} mit den fünf Puncten das Verhältniss \(AC':C'B\), und damit, als Ort für \(C'\), ein Kreis gegeben ist, welcher den einen der beiden Puncte \(A\) und \(B\) ein-, den anderen ausschliesst, und man durch die Gleichung \Go{or-eq-839-II}{(II)} den Winkel \(AC'B\), und durch diesen als zweiten Ort für \(C'\), einen durch \(A\) und \(B\) gehenden Kreis und zugleich die Seite von \(AB\), auf welcher \(C'\) in diesem Kreise liegen muss, kennen lernt.

\SecKey{9-s10}§. 10. Statt der Bedingungsgleichungen \Go{or-eq-837-I}{(I)} und \Go{or-eq-839-II}{(II)} kann man noch verschiedene andere ihnen ähnliche aufstellen. Denn da bei der Definition der Involution dreier Paare, sei es mittelst der zwei Doppelpuncte, oder mit Anwendung des Centralpunctes, weder die Aufeinanderfolge dieser Paare, noch bei jedem Paare einzeln die Aufeinanderfolge seiner zwei Puncte in Betracht kam, so können in I)\Sic{56} und \Go{or-eq-839-II}{(II)} sowohl die zwei Puncte eines Paares mit denen eines \NFolio{MB2}{234}anderen, als die zwei Puncte eines und desselben Paares, gegenseitig vertauscht werden.

So erhält man unter anderen aus \Go{or-eq-837-I}{(I)} und \Go{or-eq-839-II}{(II)}, wenn man statt \(A\) und \(A'\), \(B\) und \(B'\) resp. \(B'\) und \(B\), \(A\) und \(A'\) schreibt, die Gleichungen:
\[\EqKey{or-eq-843-IS}\frac{AB}{BC}\cdot\frac{CA'}{A'B'}\cdot\frac{B'C'}{C'A}=1, \tag{I*}\]
\[\EqKey{or-eq-843-IIS}ABC+CA'B'+B'C'A=0. \tag{II*}\]

Dabei ist jedoch weder \Go{or-eq-843-IS}{(I*)} mit \Go{or-eq-837-I}{(I)}, noch \Go{or-eq-843-IIS}{(II*)} mit \Go{or-eq-839-II}{(II)} identisch. Vielmehr wird ähnlicherweise, wie mittelst \Go{or-eq-837-I}{(I)} und \Go{or-eq-839-II}{(II)}, so überhaupt mittelst irgend zweier dieser vier Gleichungen aus fünf der sechs Puncte der sechste gefunden, daher auch durch irgend zwei solcher Gleichungen, z. B. durch \Go{or-eq-839-II}{(II)} und \Go{or-eq-843-IIS}{(II*)}, die Involution der sechs Puncte definirt werden kann.

Die Gleichungen \Go{or-eq-837-I}{(I)} und \Go{or-eq-839-II}{(II)} [oder \Go{or-eq-843-IS}{(I*)} und \Go{or-eq-843-IIS}{(II*)}] lassen sich auch leicht durch Worte ausdrücken. \emph{Nach ihnen sind nämlich die drei Paare \(A\) und \(A'\), u. s. w. in Involution, wenn in einem Sechseck \(AB'CA'BC'\) (oder \(ABCA'B'C'\)), in welchem die zwei Puncte jedes Paares einander gegenüberliegende Ecken sind, das Product aus der ersten, dritten und fünften Seite dem Producte aus den drei übrigen gleich, und ebenso die Summe des ersten, dritten und fünften Winkels der Summe der drei übrigen gleich, jede der beiden Summen gleich Null (gleich \(360^{\circ}\)), ist.}

Uebrigens sieht man sehr leicht, wie den Gleichungen \Go{or-eq-837-I}{(I)} und \Go{or-eq-839-II}{(II)} die zwei im Obigen (\Go{or-9-s5}{§. 5} und \Go{or-9-s8}{8}) besonders behandelten Involutionen Genüge thun. Namentlich wird bei der Involution der sechs Durchschnitte von vier Geraden in einer Ebene durch \Go{or-eq-837-I}{(I)} die \emph{Ptolemäische} Relation zwischen den Verhältnissen ausgedrückt, nach welchen die Seiten \(BC\), \(CA\), \(AB\) eines Dreiecks von einer vierten Geraden in \(A'\), \(B'\), \(C'\) geschnitten werden. Da ferner bei dieser Figur von den drei Winkeln \(BA'C\), \(CB'A\), \(AC'B\) entweder jeder gleich Null, oder einer gleich Null und jeder der beiden anderen gleich \(180^{\circ}\) ist, so wird auch \Go{or-eq-839-II}{(II)} befriedigt.

\SecKey{9-s11}§. 11. Der Begriff der Involution von Puncten in einer Geraden lässt sich, wie bekannt, auch durch die Collineationsverwandtschaft begründen. Zwei collinear verwandten Systemen von Puncten, die in einer und derselben Geraden liegen, kann nämlich immer eine solche gegenseitige Lage gegeben werden, dass jedem Puncte der Geraden, mag man ihn als Punct des einen oder des anderen Systems betrachten, in dem jedesmal anderen Systeme ein und derselbe Punct \NFolio{MB2}{235}entspricht. Je drei oder mehrere Paare auf solche Weise zusammengehöriger Puncte sind aber in Involution.

In der That, sind in derselben Geraden \(A\), \(B\), \(C\), \(\ldots\) Puncte des einen Systems, und \(A'\), \(B'\), \(C'\), \(\ldots\) die ihnen collinear entsprechenden des anderen, und entspricht ausserdem noch dem unendlich entfernten Puncte \(U\) der Geraden, als einem Puncte des ersten Systems, im zweiten der Punct \(O'\), und demselben \(U\), als einem Puncte des zweiten Systems, im ersten der Punct \(O\): so wird, wenn man das eine der beiden Systeme \(O\), \(A\), \(B\), \(C\), \(\ldots\) und \(O'\), \(A'\), \(B'\), \(C'\), \(\ldots\) in der Geraden so verschiebt, dass \(O\) und \(O'\) zusammenfallen, die gedachte reciproke Beziehung, so wie zwischen \(O\) und \(U\), auch zwischen \(A\) und \(A'\), u. s. w. statthaben. Denn weil bei dieser Verschiebung \(U\) unendlich entfernt bleibt, so sind alsdann die Figuren \(OUAB\) und \(UOA'B'\) einander collinear, und es verhält sich daher
\[\frac{OA}{AU}:\frac{OB}{BU}=\frac{UA'}{A'O}:\frac{UB'}{B'O},\]
eine Proportion, die sich, wegen
\[AU:BU=UA':UB'=1:1,\]
auf
\[OA.OA'=OB.OB'\]
reducirt; und ähnlicherweise findet sich
\[OA.OA'=OC.OC',\]
u. s. w.

In diesen Gleichungen können nun \(A\) und \(A'\), desgleichen \(B\) und \(B'\), u. s. w. gegenseitig vertauscht werden, woraus die zu beweisende Reciprocität dieser Paare von Puncten oder, was dasselbe sagt, die Collineationsverwandtschaft der zwei Systeme
\[A,B,C,\ldots A',B',C',\ldots\]
und
\[A',B',C',\ldots A,B,C,\ldots\]
unmittelbar hervorgeht. Zugleich aber wird durch dieselben Gleichungen die Involution derselben Paare in Bezug auf \(O\) als Centralpunct ausgedrückt; folglich u. s. w.

Mag noch bemerkt werden, dass aus der jetzt bestehenden Collineationsverwandtschaft der Figuren \(BCA'B'\) und \(B'C'AB\) die Proportion
\[\frac{BA'}{A'C}:\frac{BB'}{B'C}=\frac{B'A}{AC'}:\frac{B'B}{BC'},\] \NFolio{MB2}{236}und aus dieser die schon im Eingange gegebene Gleichung
\[\frac{BA'}{A'C}\cdot\frac{CB'}{B'A}\cdot\frac{AC'}{C'B}=-1\]
für die Involution fliesst, und dass ebenso leicht aus der Collineation der Figuren \(ACBA'\) und \(A'C'B'A\) die Gleichung
\[\frac{AB}{BC}\cdot\frac{CA'}{A'B'}\cdot\frac{B'C'}{C'A'}\Sic{57}=-1\]
abgeleitet werden kann.

\SecKey{9-s12}§. 12. Was die Involution von Puncten in einer Ebene anlangt, so ist es die in meinem letzten Berichte\Fn{Ueber eine neue Verwandtschaft zwischen ebenen Figuren, vergl. p. 205--217 des vorliegenden Bandes.} behandelte \emph{Kreisverwandtschaft}, welche zwischen den zwei in einer Ebene liegenden Systemen \(A\), \(A'\), \(B\), \(B'\), \(C\), \(C'\), \(\ldots\) und \(A'\), \(A\), \(B'\), \(B\), \(C'\), \(C\), \(\ldots\) stattfinden muss, wenn die Paare \(A\) und \(A'\), u. s. w. in Involution sein sollen. Denn sind \(ABC\ldots\) und \(A'B'C'\ldots\) zwei in einer Ebene begriffene einander kreisverwandte Figuren, und bezeichnen \(O\) und \(O'\) die zwei der ersten und der zweiten Figur angehörigen Puncte, welche einem unendlich entfernten Puncte der Ebene, resp. als einem Puncte der zweiten und der ersten Figur, entsprechen, so sind nach \Go{or-9-s12}{§. 12} des letzten Berichtes den Dreiecken \(OAB\), \(OBC\), u. s. w. resp. die Dreiecke \(O'B'A'\), \(O'C'B'\), u. s. w. ähnlich und gleichsinnig. Lässt man nun durch Verschiebung der einen Figur in der Ebene den Punct \(O'\) mit \(O\) coïncidiren, so wird das Dreieck \(OB'A'\) dem \(OAB\), \(OC'B'\) dem \(OBC\), u. s. w. ähnlich und gleichsinnig, mithin auch das Dreieck \(OB'A\) dem \(OA'B\), \(OC'B\) dem \(OB'C\), u. s. w., und es steht daher jetzt \(A'\) mit \(A\), \(B'\) mit \(A\Sic{58}\), u. s. w. in der geforderten reciproken Beziehung. Nächstdem aber ist hieraus nach \Go{or-9-s2}{§. 2} des vorliegenden Aufsatzes die Involution dieser Paare von Puncten zu folgern.

\selectlanguage{german}\frenchspacing
\UnitStart{10}{No. 10}{10. Zwei rein geometrische Beweise des Bodenmiller’schen Satzes (1854)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~6 (1854). \emph{Gesammelte Werke}~II (1886), pp.~237--242}
\PaperTitle{\NFolio{MB2}{237}Zwei rein geometrische Beweise des Bodenmiller'schen Satzes.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft d. Wissenschaften, math.-phys. Klasse, Bd. 6, 1854, p. 87--91.]}
\NFolio{MB2}{239}Von diesem merkwürdigen Satze, nach welchem \emph{die drei um die drei Diagonalen eines vollständigen Vierecks, als Durchmesser, beschriebenen Kreise zwei (reelle oder imaginäre) Puncte gemein haben}\Fn{Unter dem Namen von \emph{Bodenmiller} mitgetheilt von \emph{Gudermann} in der Analytischen Sphärik (Köln 1830), p. 138.}, hat (in unserer vorletzten Sitzung) Herr \emph{Schlömilch} einen Beweis mit Anwendung trigonometrischer Formeln gegeben\Fn{\emph{Schlömilch}, Ueber das vollständige Viereck, Berichte über die Verhandl. der Königl. Sächs. Ges. der Wissensch., math.-phys. Klasse, Bd. 6, p. 4--13.}. Seitdem habe ich zwei rein geometrische Beweise des Satzes gefunden, die ich, da sie ziemlich einfach sind, nachträglich mitzutheilen mir erlaube.

\SecKey{10-s1}§. 1. Sind \(k\), \(l\), \(m\), \(n\) vier in einer Ebene enthaltene Gerade, und setzt man
\[\EqKey{or-eq-854-1}\left\{\begin{aligned}k.l&=A_1,\quad&k.m&=B_1,\quad&k.n&=C_1,\\ m.n&=A_2,\quad&n.l&=B_2,\quad&l.m&=C_2,\end{aligned}\right. \tag{1}\]
(d. h. wird der gegenseitige Durchschnitt von \(k\) und \(l\) mit \(A_1\), u. s. w. bezeichnet) so sind \(A_1A_2\), \(B_1B_2\), \(C_1C_2\) die drei Diagonalen des Vierseits \(klmn\).

Wie bekannt, wird von diesen Diagonalen eine jede von den jedesmal zwei übrigen harmonisch getheilt. Setzt man daher noch
\[\EqKey{or-eq-855-2}\left\{\begin{aligned}B_1B_2.C_1C_2&=F,\\ C_1C_2.A_1A_2&=G,\\ A_1A_2.B_1B_2&=H,\end{aligned}\right. \tag{2}\]
so liegen \(G\) und \(H\) harmonisch zu \(A_1\) und \(A_2\), desgleichen \(H\) und \(F\) zu \(B_1\) und \(B_2\), sowie \(F\) und \(G\) zu \(C_1\) und \(C_2\).

Man weiss ferner, dass, wenn eine Strecke \(A_1A_2\) in \(G\) und \(H\) harmonisch getheilt wird, und man um \(A_1A_2\), als Durchmesser, einen Kreis beschreibt, von einem Puncte \(X\) dieses Kreises zum anderen das \NFolio{MB2}{240}Verhältniss \(GX:HX\) constant bleibt, nämlich gleich \(GA_1:HA_1\) gleich \(GA_2:HA_2\), weil auch \(A_1\) und \(A_2\) Puncte des Kreises sind.

Werden daher in unserer Figur um \(A_1A_2\), \(B_1B_2\), \(C_1C_2\), als Durchmesser, drei Kreise \(\alpha\), \(\beta\), \(\gamma\) beschrieben, und bedeutet \(X\) einen beliebigen Punct des Kreises \(\alpha\), \(Y\) einen beliebigen Punct des \(\beta\), und \(Z\) irgend einen des \(\gamma\), so hat man
\[\EqKey{or-eq-857-3}\frac{GX}{HX}=\frac{GA_1}{HA_1},\quad\frac{HY}{FY}=\frac{HB_1}{FB_1},\quad\frac{FZ}{GZ}=\frac{FC_1}{GC_1}, \tag{3}\]
drei Gleichungen, die man als die Gleichungen der drei Kreise betrachten kann.

Wegen \Go{or-eq-855-2}{(2)} liegt aber \(A_1\) in der Geraden \(GH\), \(B_1\) in \(HF\), \(C_1\) in \(FG\), und nach \Go{or-eq-854-1}{(1)} sind \(A_1\), \(B_1\), \(C_1\) Puncte der Geraden \(k\), sind also die Durchschnitte der Seiten des Dreiecks \(FGH\) mit \(k\), und es findet daher zwischen den rechten Seiten der drei Kreisgleichungen die Beziehung statt
\[\frac{GA_1}{HA_1}\cdot\frac{HB_1}{FB_1}\cdot\frac{FC_1}{GC_1}=1.\]
Mithin ist auch
\[\EqKey{or-eq-858-4}\frac{GX}{HX}\cdot\frac{HY}{FY}\cdot\frac{FZ}{GZ}=1. \tag{4}\]

Aus dieser zwischen irgend welchen Puncten der drei Kreise \(\alpha\), \(\beta\), \(\gamma\) bestehenden einfachen Relation lässt sich nun der zu beweisende Satz sehr leicht ableiten. Heissen nämlich \(P\) und \(Q\) die zwei (reellen oder imaginären) Puncte, welche die Kreise \(\alpha\) und \(\beta\) gemein haben, so wird die Gleichung \Go{or-eq-858-4}{(4)} noch gültig bleiben, wenn man in ihr für \(X\) sowohl, als für \(Y\) das eine Mal \(P\), das andere Mal \(Q\) setzt. Dies gibt die zwei Gleichungen
\[\EqKey{or-eq-859-5}\frac{GP}{FP}=\frac{GZ}{FZ} \tag{5}\]
und
\[\EqKey{or-eq-859-6}\frac{GQ}{FQ}=\frac{GZ}{FZ}, \tag{6}\]
welche rücksichtlich des \(Z\) dann und nur dann bestehen, wenn \(Z\) irgend ein Punct des Kreises \(\gamma\) ist. Es besteht aber \Go{or-eq-859-5}{(5)}, wenn \(Z\) mit \(P\), und \Go{or-eq-859-6}{(6)}, wenn \(Z\) mit \(Q\) identisch angenommen wird. Mithin werden \(P\) und \(Q\) auch Puncte des Kreises \(\gamma\) sein, und daher die drei Kreise \(\alpha\), \(\beta\), \(\gamma\) zwei gemeinschaftliche Puncte \(P\) und \(Q\) oder, wie \emph{Plücker} sich ausdrückt, eine gemeinschaftliche Chordale \(PQ\) haben.

\Sp{Zusätze}. 1) Weil drei Kreise nur dann eine gemeinsame Chordale haben können, wenn ihre Mittelpuncte in einer Geraden liegen, \NFolio{MB2}{241}und weil die Mittelpuncte von \(\alpha\), \(\beta\), \(\gamma\) einerlei mit denen von \(A_1A_2\), \(B_1B_2\), \(C_1C_2\) sind, so ist mit dem Vorigen zugleich der \emph{Gauss}'sche Satz dargethan, \emph{dass die Mittelpuncte der drei Diagonalen eines Vierseits in einer Geraden liegen.}

2) Aus den Gleichungen \Go{or-eq-857-3}{(3)} folgt, wenn man in ihnen statt \(X\), \(Y\), \(Z\) den einen oder den anderen der den drei Kreisen gemeinsamen Puncte \(P\) und \(Q\) setzt,
\[\frac{GP}{HP}=\frac{GQ}{HQ},\quad\frac{HP}{FP}=\frac{HQ}{FQ},\]
u. s. w.; folglich ist auch
\[\frac{FP}{FQ}=\frac{GP}{GQ}=\frac{HP}{HQ}.\]

Da hiernach für jeden der drei Puncte \(F\), \(G\), \(H\) das Verhältniss zwischen seinen Abständen von \(P\) und \(Q\) von gleicher Grösse ist, so sind sie (sowie jeder vierte Punct \(V\), für welchen das Verhältniss \(VP:VQ\) von derselben Grösse ist) in einem Kreise enthalten, dessen Mittelpunct in \(PQ\) liegt, und welcher die Linie \(PQ\) harmonisch schneidet.

\emph{Die gemeinschaftliche Chordale der drei Kreise trifft demnach den Mittelpunct des um das Dreieck \(FGH\), welches von den drei Diagonalen gebildet wird, zu beschreibenden Kreises, und ist daher einerlei mit dem Perpendikel, welches von diesem Mittelpuncte auf die Centrallinie jener drei Kreise gefällt wird; der Kreis \(FGH\) selbst aber schneidet die gemeinschaftliche Chordale harmonisch.}

\ShortRule
\SecKey{10-s2}§. 2. Wem im Voranstehenden die Einführung der zwei oft imaginär werdenden gegenseitigen Durchschnitte \(P\) und \(Q\) der Kreise \(\alpha\) und \(\beta\) (während die Gerade \(PQ\) oder die gemeinschaftliche Chordale der Kreise, wie bekannt, immer reell bleibt) zu gewagt scheinen sollte, dem diene der nachfolgende Beweis, bei welchem jedoch der \emph{Gauss}'sche Satz als erwiesen vorausgesetzt wird.

Heissen \(A\), \(B\), \(C\) die Mittelpuncte der Kreise \(\alpha\), \(\beta\), \(\gamma\), so hat man, weil \(G\) und \(H\) harmonisch zu \(A_1\) und \(A_2\) liegen, und weil \(A\) der Mittelpunct auch von \(A_1A_2\) ist,
\[AA_1^{2}=AG.AH.\]
Es ist aber, wenn \(M\) den Mittelpunct des Kreises \(FGH\) und \(m\) seinen Halbmesser bezeichnet,
\[AG.AH=AM^{2}-m^{2};\] \NFolio{MB2}{242}folglich
\[AA_1^{2}=AM^{2}-m^{2},\]
und ebenso
\[BB_1^{2}=BM^{2}-m^{2};\]
folglich
\[AA_1^{2}-BB_1^{2}=AM^{2}-BM^{2}.\]
Mithin geht die Chordale von \(\alpha\) und \(\beta\) durch \(M\), indem bekanntlich für jeden Punct \(U\) der Chordale zweier Kreise, deren Mittelpuncte \(A\) und \(B\), und deren Halbmesser \(a\) und \(b\) sind,
\[a^{2}-b^{2}=AU^{2}-BU^{2}\]
ist. Die Chordale von \(\alpha\) und \(\beta\) ist folglich das von \(M\) auf \(AB\) gefällte Perpendikel.

Ebenso zeigt sich, dass auch die auf \(BC\) perpendikulare Chordale von \(\beta\) und \(\gamma\) durch \(M\) geht. Weil aber nach \emph{Gauss} \(A\), \(B\), \(C\) in einer Geraden liegen, so coïncidiren beide Perpendikel; folglich u. s. w.

\ShortRule
Als das Voranstehende zum Drucke bereits fertig lag, wurde ich durch einen Freund, den Herrn Dr. \emph{Baltzer} in Dresden, aufmerksam darauf gemacht, dass ein sehr einfacher Beweis des \emph{Bodenmiller}'schen Satzes sich in dem neuesten Werke des Herrn \emph{Chasles}, \emph{Traité de Géométrie supérieure} vorfinde\Fn{Vergl. Chapitre XVIII, art. 354 der zweiten Ausgabe.}. Dieser Beweis besteht kürzlich darin, dass die durch einen beliebigen Punct \(O\) in der Ebene der Figur gezogenen drei Paare von Geraden \(OA_1\) und \(OA_2\), \(OB_1\) und \(OB_2\), \(OC_1\) und \(OC_2\) in Involution sind, und dass, wenn jeder der beiden Winkel \(A_1OA_2\) und \(B_1OB_2\) ein rechter ist, wenn also für \(O\) einer der beiden gegenseitigen Durchschnitte der Kreise \(\alpha\) und \(\beta\) genommen wird, nach der Natur der Involution auch der Winkel \(C_1OC_2\) ein rechter sein, und folglich \(O\) auch in \(\gamma\) liegen muss.

Wenn ich nun gegen diesen Beweis, der an Einfachheit nichts zu wünschen übrig lässt, die meinigen zwei nicht zurücknehme, so geschieht dieses lediglich aus dem Grunde, weil bei letzteren sich zugleich eine bemerkenswerthe Eigenschaft der Lage der gemeinschaftlichen Chordale zu erkennen gibt.

\selectlanguage{german}\frenchspacing
\UnitStart{11}{No. 11}{11. Die Theorie der Kreisverwandtschaft in rein geometrischer Darstellung (1855)}
\Source{\emph{Leipziger Abhandlungen math.-phys. Classe}~2 (1855). \emph{Gesammelte Werke}~II (1886), pp.~243--314}
\PaperTitle{\NFolio{MB2}{243}Die Theorie der Kreisverwandtschaft in rein geometrischer Darstellung.}
\Center{[Abhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, Bd. II, 1855, p. 529--595.]}
\NFolio{MB2}{245}Mit Anwendung einer im Jahre 1852\Fn{Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen der Planimetrie zu gelangen, p. 189 ff. des vorliegenden Bandes.} von mir mitgetheilten Methode, welche von Sätzen der Longimetrie durch das Gebiet des Imaginären zu Sätzen der Planimetrie führt, hat sich mir, wie ich bereits am Schlusse jenes Aufsatzes bemerkt habe, durch Uebertragung der Collineationsverwandtschaft zwischen geradlinigen Systemen von Puncten auf Systeme von Puncten in Ebenen eine neue Art von Verwandtschaft zwischen ebenen Figuren ergeben. Die Haupteigenschaften dieser Verwandtschaft habe ich in einem späteren Aufsatze\Fn{Ueber eine neue Verwandtschaft zwischen ebenen Figuren, p. 205 ff. ebenda.} mittelst jener Methode entwickelt, sie selbst aber \Sp{Kreisverwandtschaft} genannt, weil bei je zwei auf solche Art verwandten Figuren jedem Kreise der einen Figur ein Kreis in der anderen entspricht.

Durch fortgesetzte Beschäftigung mit diesen Untersuchungen, insonderheit durch Ausdehnung derselben auf den Raum von drei Dimensionen, bin ich zu Resultaten gekommen, die mir der Veröffentlichung gleichfalls nicht unwerth scheinen, und die ich deshalb in Verbindung mit den früher mitgetheilten, hier jedoch auf andere Weise entwickelten, zum Theil auch erweiterten Sätzen über die Kreisverwandtschaft in vorliegender Abhandlung zusammengestellt habe. Namentlich habe ich gegenwärtig von jener das Imaginäre zu Hülfe nehmenden Methode keinen Gebrauch gemacht, sondern bin unmittelbar von der Definition der Kreisverwandtschaft durch Kreise ausgegangen.

Die Darstellungsweise, deren ich mich hier bedient habe, ist die \NFolio{MB2}{246}rein geometrische, wobei ich jedoch, wie schon in meinem »Baryc. Calcul«, die Allgemeinheit, welche die analytische Methode gewährt, mit der Anschaulichkeit der rein geometrischen dadurch zu verbinden gesucht habe, dass ich in den Ausdrücken für Raumgrössen durch Nebeneinanderstellung von Buchstaben, welche deren Begrenzung bezeichnen, auf die Aufeinanderfolge dieser Buchstaben stets die gehörige Rücksicht genommen habe\Fn{Diese Rücksicht auf die Folge der Buchstaben in Ausdrücken von Abschnitten einer Geraden, sowie von Winkeln in einer Ebene, hat in letzter Zeit auch ein französischer Geometer in einem umfänglicheren Werke genommen und consequent durchgeführt, Herr \emph{Chasles} in seinem sehr werthvollen \emph{Traité de Géométrie supérieure}, Paris 1852. Wenn aber Herr \emph{Chasles} in dieser Beziehung in art. II der Vorrede sich also ausspricht: \NPar \emph{Jusqu'à présent on n'a point introduit, d'une \Sp{manière générale et systématique}, en Géométrie, le \Sp{principe des signes}, pour marquer la direction des segments ou des angles, excepté dans la Géométrie analytique et dans quelques questions particulières, telles que la théorie des centres des \Sp{moyennes distances} et des \Sp{moyennes harmoniques}, où l'on ne considère que des segments formés sur une seule droite; ---} \NPar und weiterhin in art. III: \NPar \emph{On a donc beaucoup perdu à ne pas introduire systématiquement dans la Géométrie pure, le principe des signes; les progrès de la science en ont été nécessairement retardés; ---} \NPar so kann ich ihm bloss insofern beipflichten, als noch in keinem eigentlichen \emph{Lehrbuche der Geometrie}, sein Werk selbst ausgenommen, das Princip der Zeichen bis jetzt Aufnahme gefunden hat. Ich wenigstens habe dasselbe nicht nur in meinem auch von Herrn \emph{Chasles} angeführten Baryc. Calcul, wo ich es an die Spitze gestellt (\GoV{I}{or-1.1-s1}{§. 1}) und auch auf Flächen (\GoV{I}{or-1.1-s17}{§. 17} und \GoV{I}{or-1.2-s165}{§. 165}, Anmerk.) und körperliche Räume (\GoV{I}{or-1.1-s19}{§. 19}) ausgedehnt habe, sondern auch in allen seitdem (seit 1827) von mir veröffentlichten Schriften geometrischen und mechanischen Inhalts stets streng befolgt. \NPar Der Sache selbst willen sei es mir noch gestattet, über eine mir nicht ganz richtig scheinende Bemerkung des Herrn \emph{Chasles} in art. IV ebendaselbst Einiges hinzuzufügen. Herr \emph{Chasles} behauptet dort nämlich, dass mehrere Sätze der Elementargeometrie, namentlich der Satz vom Quadrate der Hypotenuse, der Satz von der Proportionalität homologer Seiten in ähnlichen Dreiecken und der von der Proportionalität der Seiten eines Dreiecks mit den Sinus der gegenüberstehenden Winkel, keine Anwendung des Princips der Zeichen gestatten. \NPar Allerdings kommt bei dem pythagoräischen Satze das Princip der Zeichen nicht in Berücksichtigung, weil die diesen Satz darstellende Formel bloss Quadrate von Linien enthält, und weil, wenn \(A\) und \(B\) die Endpuncte einer Linie sind, \(AB^{2}\) immer positiv ist, mag die positive Richtung der Linie von \(A\) nach \(B\), oder von \(B\) nach \(A\) gehend genommen werden. Allein nicht eben so verhält es sich in Betreff der beiden anderen Sätze. \NPar Denn sind \(a\), \(b\), \(c\) drei beliebig in einer Ebene gezogene Gerade, von denen sich \(b\) und \(c\) in \(A\), \(c\) und \(a\) in \(B\), \(a\) und \(b\) in \(C\) schneiden, bestimmt man willkürlich die positiven Richtungen von \(a\), \(b\), \(c\) und hiernach die Zeichen der Segmente \(BC\), \(CA\), \(AB\), setzt man hierauf noch von den zwei Sinnen, nach welchen eine Linie in der Ebene gedreht werden kann, den einen, etwa den von der Linken nach der Rechten, als positiven fest und bestimmt hiernach die Winkel \(bc\), \(ca\), \(ab\) also, dass \(bc\) den Winkel ausdrückt, um welchen die Gerade \(b\) um \(A\) nach \emph{rechts} gedreht werden muss, bis ihre positive Richtung mit der positiven Richtung von \(c\) identisch wird u. s. w.: so verhält sich immer, \emph{auch den Zeichen nach}, \[BC:CA:AB=\sin bc:\sin ca:\sin ab.\] \NPar Dass Herr \emph{Chasles} bei dieser Proportion das Princip der Zeichen nicht anwendbar findet, hat darin seinen Grund, dass er, statt, wie jetzt geschehen, \emph{alle} Winkel einer und derselben Ebene nach einerlei Sinn zu rechnen, bloss diejenigen Winkel, die eine gemeinsame Spitze haben, nach einerlei Sinn schätzt, dagegen von Winkeln, deren Spitzen verschieden sind, die Sinne als unabhängig von einander betrachtet (a. a. O. art. IV). Eine solche Annahme kommt aber fast auf dasselbe hinaus, als wenn man von Abschnitten einer und derselben Geraden nur solche, die einen gemeinschaftlichen Anfangspunct haben, in Bezug auf ihre Richtungen mit einander vergleichen, hingegen die Richtungen von Abschnitten, deren Anfangspuncte verschieden sind, als unabhängig von einander ansehen wollte. \NPar Was endlich die Proportionen zwischen homologen Seiten zweier ähnlichen Dreiecke betrifft, so lassen sich die Hauptsätze dieser Lehre (\emph{Euclid}, \emph{Elemente} VI, 4 bis 7) unter Beobachtung des Princips der Zeichen etwa folgendergestalt fassen: \NPar Haben \(a\), \(b\), \(c\), \(A\), \(B\), \(C\) dieselbe Bedeutung wie vorhin, werden \(a'\), \(b'\), \(\ldots\), \(C'\) in analoger Bedeutung für ein zweites Dreieck genommen, und werden noch die positiven Richtungen der Geraden \(a\), \(b\), \(\ldots\), \(c'\), und der Sinn, nach welchem bei jedem der beiden Dreiecke für sich die Winkel gerechnet werden sollen, nach Willkür festgesetzt, so sind, wenn sich die Abschnitte \[\EqKey{or-eq-874-I}B'C':C'A':A'B'=BC:CA:AB\tag{I}\] verhalten, die Winkel \(b'c'\), \(c'a'\), \(a'b'\) resp. gleich \(bc\), \(ca\), \(ab\), oder auch resp. gleich \(cb\), \(ac\), \(ba\); und umgekehrt. --- Unmittelbar folgt hieraus, indem man von einer der Geraden, etwa von \(a\), die vorher negative Richtung zur positiven nimmt, dass, wenn sich \[\EqKey{or-eq-874-II}B'C':C'A':A'B'=CB:CA:AB\tag{II}\] verhalten, die Winkel \(b'c'\), \(c'a'\), \(a'b'\) resp. gleich \(bc\), \(ca+180^{\circ}\), \(ab+180^{\circ}\), oder auch resp. gleich \(cb\), \(ac+180^{\circ}\), \(ba+180^{\circ}\) sind; und umgekehrt. \NPar Verhält sich ferner \[C'A':A'B'=CA:AB,\quad\text{ und ist }\quad b'c'=bc,\] so hat eine der beiden Doppelproportionen \Go{or-eq-874-I}{(I)} und \Go{or-eq-874-II}{(II)} mit ihren Folgen statt; unbestimmt aber bleibt es, welche, und man muss daher, um beide zusammenzufassen, schreiben: \[B'C'^{2}:C'A'^{2}=BC^{2}:CA^{2},\quad 2c'a'=2ca,\quad 2a'b'=2ab.\] \NPar Wenn endlich \[C'A':A'B'=CA:AB\quad\text{ und }\quad c'a'=ca\] ist, und wenn die Winkel \(ab\) und \(a'b'\) in einerlei Quadranten fallen, so sind sie auch einander gleich, sowie \[b'c'=bc,\] und es verhält sich \[B'C':C'A'=BC:CA.\]}.

\NFolio{MB2}{247}Nicht unerwähnt darf ich noch lassen, dass schon in einer im J. 1833 im achten Bande des \emph{Crelle}'schen Journals für Mathematik erschienenen Abhandlung des Herrn \emph{J. L. Magnus} in Berlin (\emph{Nouvelle} \NFolio{MB2}{248}\emph{méthode pour découvrir des théorèmes de géométrie}), sowie in desselben »\emph{Sammlung von Aufgaben und Lehrsätzen aus der analytischen Geometrie}«, Berlin 1833, S. 236 u. S. 290, eine mit meiner Kreisverwandtschaft identische gegenseitige Beziehung zweier ebenen Systeme von Puncten, als ein specieller Fall einer noch allgemeineren Beziehung aufgestellt wird, wonach im Allgemeinen einer Geraden ein Kegelschnitt, einem Kegelschnitte eine Linie der vierten Ordnung, und überhaupt einer Linie der \(n\)ten Ordnung eine Linie der \(2n\)ten entspricht, und wodurch man, wie Herr \emph{Magnus} an einigen sehr merkwürdigen Beispielen zeigt, in den Stand gesetzt wird, aus Eigenschaften von Linien niederer Ordnung entsprechende Eigenschaften für Linien höherer Ordnung abzuleiten. Auch wird an dem zuletzt citirten Orte die Bemerkung, jedoch nur vorübergehends, hinzugefügt, dass, wenn, wie im Vorliegenden, die den Geraden der einen Ebene entsprechenden Kegelschnitte in der anderen insgesammt Kreise sind, einem Kreise wiederum ein Kreis, nicht eine Linie der vierten Ordnung entspricht. Dass aber alsdann gewisse Doppelverhältnisse zwischen Linien und gewisse Summen oder Differenzen von Winkeln von der einen Figur zur anderen ihre Werthe nicht ändern, finde ich von Herrn \emph{Magnus} nicht bemerkt. Gleichwohl sind diese schon in meinem früheren Berichte erwiesenen Sätze und die neue daraus entspringende Klasse von Aufgaben, wie es mir scheint, eben Dasjenige, wodurch die Kreisverwandtschaft, die einfachste nach den in meinem Baryc. Calcul betrachteten fünf Verwandtschaften, für die Elemente der Geometrie einen ähnlichen Werth und Bedeutung, wie jene fünf früheren, erhält; weshalb ich auch diesen Sätzen und den daraus zu ziehenden Folgerungen vorzugsweise meine Aufmerksamkeit zugewendet habe.

\ShortRule
\Head{\HeadMark{11-h877}{Kreisverwandtschaft ebener Figuren}Kreisverwandtschaft ebener Figuren.}
\SecKey{11-s1}§. 1. \emph{Angenommen, dass in zwei Ebenen jedem Puncte der einen ein Punct, und nicht mehr als einer, in der anderen dergestalt entspricht, dass von je vier Puncten der einen, welche in einem Kreise} \NFolio{MB2}{249}\emph{liegen, die entsprechenden in der anderen gleichfalls in einem Kreise enthalten sind, so sollen jedes System von Puncten der einen Ebene und das von den entsprechenden Puncten in der anderen gebildete System, also auch jede Linie der einen und die Linie der anderen, welche die den Puncten der ersteren Linie entsprechenden Puncte verbindet, einander kreisverwandt heissen} (vergl. unten \Go{or-11-s10}{§. 10}, f.).

Dabei machen wir, dem Princip der Stetigkeit gemäss, noch die Voraussetzung, dass von je zwei einander unendlich nahen Puncten der einen Ebene die entsprechenden in der anderen gleichfalls --- wenigstens im Allgemeinen --- einander unendlich nahe sind.

\SecKey{11-s2}§. 2. Im Folgenden wollen wir Puncte der einen Ebene mit nicht accentuirten Buchstaben, und die ihnen nach der Kreisverwandtschaft entsprechenden in der anderen mit den gleichnamigen accentuirten Buchstaben bezeichnen; die zwei Ebenen selbst mögen resp. \(p\) und \(p'\) heissen.

Hiernach wird dem in \(p\) durch die Puncte \(A\), \(B\), \(C\) zu beschreibenden Kreise der Kreis \(A'B'C'\) in \(p'\) entsprechen; und wenn \(D\) ein Punct des ersteren Kreises ist, so wird \(D'\) ein Punct des letzteren sein.

Bewegt sich ein Punct \(X\) in einem Kreise mit ungeändertem Sinne, so bewegt sich \(X'\) im entsprechenden Kreise ebenfalls ohne Aenderung des Sinnes. Denn wo nicht, so würde ein und derselbe Punct des letzteren Kreises, auf welchen \(X'\) zuerst bei vorwärts- und später bei rückwärtsgehender Bewegung käme, den zwei verschiedenen Puncten des ersteren Kreises entsprechen, in denen \(X\) gleichzeitig bei seiner stets vorwärtsgehenden Bewegung einträfe. --- Ist daher \(ABCD\) die Aufeinanderfolge von vier Puncten eines Kreises, so wird man auch im entsprechenden Kreise, von \(A'\) ausgehend, nach der einen Seite hin zunächst auf \(B'\), nach der anderen zunächst auf \(D'\) treffen.

Eben so ist es klar, dass, jenachdem zwei Kreise in \(p\) einander entweder schneiden, oder berühren, oder gar nicht begegnen, dasselbe jedesmal auch die zwei entsprechenden Kreise in \(p'\) thun, und dass im Falle des Schneidens oder des Berührens die zwei Schneidepuncte oder der Berührungspunct des einen Paares den zwei Schneidepuncten oder dem Berührungspuncte des anderen entsprechen.

\SecKey{11-s3}§. 3. Im Allgemeinen wird jedem in endlicher Entfernung liegenden Puncte der einen Ebene ein endlich entfernter Punct in der anderen entsprechen. Es kann aber auch geschehen, dass einem gewissen endlich gelegenen Puncte der einen Ebene, es sei dem \NFolio{MB2}{250}Puncte \(M\) in \(p\), ein unendlich entfernter Punct \(M'\) in der anderen Ebene \(p'\) entspricht. Alsdann wird auch einem in \(p\) unendlich entfernten Puncte \(N\) ein endlich gelegener \(N'\) in \(p'\) entsprechen.

Denn seien \(A\) und \(B\) zwei endlich entfernte mit \(M\) nicht in einer Geraden liegende Puncte in \(p\), und \(A'\) und \(B'\) ebenfalls endlich entfernt in \(p'\), und mögen daher die Kreise \(ABM\) und \(ABN\) den Kreisen \(A'B'M'\) und \(A'B'N'\) entsprechen. Von diesen vier Kreisen ist der erste \(ABM\) völlig construirbar. Dagegen ist wegen der unendlichen Entfernung des \(N\) der Kreis \(ABN\) von der Geraden \(AB\) nicht zu unterscheiden; und ebenso ist, wenn nicht allein \(M'\), sondern auch \(N'\) unendlich entfernt in \(p'\) angenommen wird, jeder der Kreise \(A'B'M'\) und \(A'B'N'\) mit der Geraden \(A'B'\) identisch. Mithin würde alsdann der Geraden \(A'B'\) sowohl der Kreis \(ABM\), als die Gerade \(AB\), und folglich jedem Puncte in \(A'B'\) ein Punct in \(ABM\) und einer in \(AB\) entsprechen, welches der in \Go{or-11-s1}{§. 1} gestellten Definition entgegen ist; folglich u. s. w.

Auch kann, wenn dem in der einen Ebene \(p'\) unendlich entfernten Puncte \(M'\) ein endlich gelegener \(M\) in der anderen \(p\) entspricht, einem nach einer anderen Richtung als \(M'\) in \(p'\) unendlich entfernt liegenden Puncte \(P'\) nicht ein von \(M\) verschiedener Punct \(P\) in \(p\) entsprechen. Denn sonst würden, wenn \(A\) und \(B\) zwei mit \(M\) und \(P\) nicht in einem Kreise liegende Puncte wären, den Kreisen \(A'B'M'\) und \(A'B'P'\), d. i. einer und derselben Geraden \(A'B'\) in \(p'\), zwei verschiedene Kreise \(ABM\) und \(ABP\) in \(p\) entsprechen. --- \emph{Entspricht daher einem endlich gelegenen Puncte der einen Ebene ein unendlich entfernter in der anderen, so bleibt die Richtung, nach welcher der letztere liegt, völlig unbestimmt.}

Nehmen wir zuletzt noch an, dass \(N\) und \(N'\) unendlich, \(M\) aber endlich entfernt liegt, so ist auch \(M'\) endlich entfernt. Denn läge \(M'\) im Unendlichen, so würde nach dem eben Erwiesenen auch dem \(N'\) der Punct \(M\), und nicht der unendlich entfernte \(N\) entsprechen.

Nach diesem Allen müssen wir entweder setzen, dass zwei gewissen endlich gelegenen Puncten (\(M\) und \(N'\)) der einen und anderen Ebene unendlich entfernte Puncte (\(M'\) und \(N\)) in der jedesmal anderen entsprechen, --- oder dass einem unendlich entfernten Puncte der einen Ebene ein unendlich entfernter in der anderen entspricht, in welchem Falle, wie wir zuletzt sahen, jedem endlich liegenden Puncte der einen Ebene ein eben solcher in der anderen entsprechen wird.

\SecKey{11-s4}§. 4. Betrachten wir zuerst die aus der letzteren Hypothese, als der einfacheren, fliessenden Folgen. Angenommen also, dass dem \NFolio{MB2}{251}in \(p\) unendlich entfernten Puncte \(N\) der in \(p'\) unendlich entfernte \(N'\) entspricht, so entspricht

1) dem Kreise \(ABN\) der Kreis \(A'B'N'\), d. i. jeder Geraden der einen Ebene eine Gerade in der anderen.

2) Zwei parallelen Geraden der einen Ebene entsprechen zwei parallele in der anderen. Denn wäre der gegenseitige Durchschnitt der letzteren Geraden ein endlich entfernter Punct, so müsste es auch (\Go{or-11-s3}{§. 3}) der Durchschnitt der ersteren sein.

3) Einem Parallelogramme entspricht daher ein Parallelogramm.

4) Lässt sich durch die vier Ecken des einen Parallelogramms ein Kreis beschreiben, so liegen auch die vier Ecken des anderen in einem Kreise, d. h. ein Rechteck entspricht einem Rechteck, und folglich

5) einem rechten Winkel ein rechter Winkel.

6) Schneiden sich daher die zwei Diagonalen des einen Rechtecks rechtwinklig, so müssen, weil ihnen die Diagonalen des anderen entsprechen, auch letztere sich rechtwinklig schneiden; d. h. einem Quadrate entspricht ein Quadrat. --- Hieraus lässt sich leicht weiter folgern, dass

7) je zwei einander entsprechende Rechtecke einander ähnlich sind. Denn sei \(ABCD\) ein Rechteck, dessen Seiten \(AB\) und \(BC\) sich wie zwei ganze Zahlen \(m\) und \(n\) verhalten. Man theile \(AB\) in \(m\) und \(BC\) in \(n\) gleiche Theile, ziehe durch die Theilpuncte Parallelen mit der jedesmal anderen Seite und zerlege somit das Rechteck in \(mn\) Quadrate. Die dieser Figur entsprechende Figur wird daher ein auf gleiche Weise aus \(mn\) Quadraten zusammengesetztes Rechteck sein, also ein Rechteck \(A'B'C'D'\), dessen Seiten \(A'B'\) und \(B'C'\) sich wie \(m\) und \(n\) verhalten, d. i. ein dem \(ABCD\) ähnliches Rechteck.

Dass Aehnlichkeit zwischen beiden auch dann noch stattfindet, wenn das Verhältniss \(AB:BC\) irrational ist, wird hieraus auf bekannte Art weiter geschlossen.

8) Es ist daher auch das dem bei \(B\) rechtwinkligen Dreiecke \(ABC\) entsprechende Dreieck \(A'B'C'\) dem ersteren ähnlich. Und da jedes schiefwinklige Dreieck in zwei rechtwinklige Dreiecke zerlegt werden kann, so sind je zwei einander entsprechende Dreiecke überhaupt, und folglich auch je zwei einander entsprechende Systeme von mehr als drei Puncten, einander ähnlich.

\SecKey{11-s5}§. 5. \emph{Unter der Annahme, dass einem unendlich entfernten Puncte der einen Ebene ein unendlich entfernter in der anderen entspricht, ist} \NFolio{MB2}{252}\emph{demnach die Kreisverwandtschaft mit der Verwandtschaft der Aehnlichkeit identisch.} Da wir also durch diese Annahme zu keiner neuen Verwandtschaft geführt werden, so wollen wir die nach \Go{or-11-s3}{§. 3} hier allein noch zulässige andere Hypothese in Untersuchung nehmen, dass nämlich gewissen zwei endlich gelegenen Puncten \(M\) und \(N'\) in \(p\) und \(p'\) zwei unendlich entfernte \(M'\) und \(N\) in \(p'\) und \(p\) entsprechen. Diese Untersuchung wird sich aber mittelst des für die vorige Annahme gewonnenen Resultats sehr leicht erledigen lassen.

In der That beruhten die in \Go{or-11-s4}{§. 4} gemachten Schlüsse auf der Voraussetzung, dass die Puncte \(N\) und \(N'\) von den in Betracht gezogenen zwei Figuren --- sie mögen \(f\) und \(f'\) heissen --- in Entfernungen liegen, die gegen die Dimensionen dieser Figuren, welche wir uns als endliche dachten, unendlich gross sind. Dieselben Schlüsse werden daher auch noch Geltung haben, wenn \(f\) und \(f'\) unendlich klein sind, und die Puncte \(M'\Sic{59}\) und \(N'\) sich in endlichen Entfernungen von ihnen befinden, oder auch nur \(N'\) von \(f'\) endlich, \(N\) aber von \(f\) unendlich entfernt ist. Denn obwohl dann die durch \(N'\) und Puncte von \(f'\) gehenden Kreise vollkommen construirbar sind, so lassen sich doch die hier allein zu berücksichtigenden Theile derselben von Geraden nicht unterscheiden.

Angenommen also, dass unter der zuletzt gemachten und von jetzt an allein noch in Betracht kommenden Hypothese Kreisverwandtschaft in der That möglich ist, --- eine Möglichkeit, die im Folgenden streng bewiesen werden wird, --- so werden je zwei nach dieser Verwandtschaft einander entsprechende Figuren, wenn die Dimensionen der einen und damit nach dem Gesetze der Stetigkeit, im Allgemeinen wenigstens, auch die der anderen unendlich klein sind, einander ähnlich sein. \emph{Je zwei einander kreisverwandte endliche Figuren sind folglich in ihren kleinsten Theilen einander ähnlich.}

\SecKey{11-s6}§. 6. Die endlich gelegenen Puncte \(M\) und \(N'\) der Ebenen \(p\) und \(p'\), welche den unendlich entfernten Puncten \(M'\) und \(N\) in \(p'\) und \(p\) entsprechen, wollen wir die \Sp{Centralpuncte} der Ebenen \(p\) und \(p'\) nennen. Aus dieser Definition ergeben sich mittelst des Bisherigen nachstehende Eigenschaften dieser Puncte.

\emph{a}) Jedem in der einen Ebene durch ihren Centralpunct beschriebenen Kreise (\(MAB\)) entspricht in der anderen Ebene eine nicht durch ihren Centralpunct gehende Gerade (\(M'A'B'\)), und umgekehrt jeder in der einen Ebene nicht durch ihren Centralpunct gelegten Geraden (\(NAB\)) in der anderen ein durch ihren Centralpunct gehender Kreis (\(N'A'B'\)).

\NFolio{MB2}{253}\emph{b}) Jeder in der einen Ebene durch ihren Centralpunct gezogenen Geraden (\(MAN\)) entspricht in der anderen eine durch ihren Centralpunct gehende Gerade (\(M'A'N'\)). Liegen daher zwei Puncte \(A\) und \(B\) der einen Ebene mit deren Centralpuncte in einer Geraden, so sind auch die entsprechenden Puncte \(A'\) und \(B'\) der anderen Ebene mit dem Centralpuncte \(N'\) derselben in einer Geraden. Denkt man sich diese Geraden als unendlich grosse Kreise, und ist \(MABN\) die Aufeinanderfolge der Puncte in dem einen Kreise, so ist \(M'A'B'N'\) die Aufeinanderfolge im anderen (\Go{or-11-s2}{§. 2}). Wenn demnach die zwei Puncte der einen Ebene auf einerlei Seite des Centralpunctes der Ebene liegen, so sind auch die entsprechenden Puncte in der anderen auf einerlei Seite ihres Centralpunctes, und zwar entspricht der dem Centralpuncte \(M\) in der einen Ebene nähere Punct \(A\) der vom Centralpuncte \(N'\) in der anderen entferntere \(A'\). Bewegt sich daher ein Punct in der einen Ebene geradlinig auf ihren Centralpunct zu, so bewegt sich in der anderen der entsprechende Punct geradlinig von ihrem Centralpuncte abwärts, und wenn der erstere Punct dem Centralpuncte unendlich nahe kommt, so entfernt sich der letztere in das Unendliche. --- Eben so leicht sieht man, dass, wenn die zwei Puncte der einen Ebene auf entgegengesetzten Seiten des Centralpunctes liegen, dasselbe beziehungsweise auch von den entsprechenden Puncten gilt.

\emph{c}) Wird ein Kreis \(k\) in \(p\) von einer durch \(M\) gelegten Geraden \(a\) in \(A\) und \(B\) geschnitten, so liegen \(A\) und \(B\) auf einerlei oder verschiedenen Seiten von \(M\), jenachdem \(M\) vom Kreise aus- oder eingeschlossen wird. Dasselbe gilt in Bezug auf \(N'\) von den Puncten \(A'\) und \(B'\), in denen die der \(a\) entsprechende Gerade den dem \(k\) entsprechenden Kreis schneidet. \emph{Daher werden von zwei einander entsprechenden Kreisen die Centralpuncte ihrer Ebenen entweder beide aus- oder beide eingeschlossen.}

\emph{d}) Aehnlicherweise erhellt aus \emph{b}), \emph{dass bei zwei einander entsprechenden die Centralpuncte ihrer Ebenen einschliessenden Kreisen jedem Puncte innerhalb des einen ein Punct ausserhalb des anderen entspricht, und dass, wenn die zwei Kreise die Centralpuncte ihrer Ebenen ausschliessen, jedem Puncte innerhalb oder ausserhalb des einen ein resp. innerhalb oder ausserhalb des anderen liegender Punct entspricht.}

\SecKey{11-s7}§. 7. Beim Ausdrucke eines Kreises durch Nebeneinanderstellung dreier Buchstaben, welche irgend drei Puncte desselben bezeichnen, soll durch die Aufeinanderfolge dieser Buchstaben zugleich \NFolio{MB2}{254}der Sinn dargestellt werden, nach welchem man sich den Kreis durch die Bewegung eines Punctes beschrieben zu denken hat.

Seien nun \(ABC\) und \(XYZ\) zwei in der Ebene \(p\) enthaltene unendlich kleine, einander unendlich nahe und von \(M\) endlich entfernte Kreise, also auch die Kreise \(A'B'C'\) und \(X'Y'Z'\) in \(p'\) unendlich klein, einander unendlich nahe und von \(N'\) endlich entfernt (\Go{or-11-s6}{§. 6}, \emph{b}). Dabei werden die Figuren \(ABCXYZ\) und \(A'\ldots Z'\), wegen ihrer unendlichen Kleinheit, einander ähnlich sein (\Go{or-11-s5}{§. 5}), woraus unmittelbar folgt, dass, jenachdem die durch die Folgen \(ABC\) und \(XYZ\) ausgedrückten Sinne einerlei, oder einander entgegengesetzt sind, auch die Sinne von \(A'B'C'\) und \(X'Y'Z'\) einerlei sind, oder nicht.

Wenn daher --- so können wir weiter schliessen --- nach Festsetzung des positiven Sinnes in jeder der beiden Ebenen \(p\) und \(p'\) gewisse zwei einander entsprechende unendlich kleine Kreise \(ABC\) und \(A'B'C'\) gleichnamigen Sinnes sind, d. h. der Sinn des \(A'B'C'\) positiv oder negativ ist, jenachdem das eine oder das andere der Sinn des \(ABC\) ist, so sind auch von je zwei anderen einander entsprechenden unendlich kleinen und den ersteren unendlich nahen Kreisen \(XYZ\) und \(X'Y'Z'\) die Sinne gleichnamig.

Man sieht aber leicht, dass dieser Satz auch dann noch gelten muss, wenn letztere zwei Kreise von den zwei ersteren endlich entfernt liegen. Denn man kann sich alsdann zwischen \(ABC\) und \(XYZ\) eine Reihe unendlich vieler unendlich kleiner Kreise \(DEF\), \(GHJ\), \(\ldots\), \(UVW\) construirt denken, von denen je zwei nächstfolgende einander, und überdies der erste \(DEF\) dem \(ABC\) und der letzte \(UVW\) dem \(XYZ\), keiner aber dem \(M\), unendlich nahe liegen. Die dieser Reihe entsprechende Reihe in \(p'\) wird von derselben Beschaffenheit sein, und es lässt sich nun wie vorhin aus dem gleichnamigen Sinne von \(ABC\) und \(A'B'C'\) auf den gleichnamigen von \(DEF\) und \(D'E'F'\), aus diesem auf den von \(GHJ\) und \(G'H'J'\), u. s. w. und zuletzt aus dem von \(UVW\) und \(U'V'W'\) auf den von \(XYZ\) und \(X'Y'Z'\) schliessen.

\emph{Im Folgenden soll nach willkürlicher Festsetzung des positiven Sinnes in \(p\) der positive Sinn in \(p'\) stets also bestimmt werden, dass von zwei gewissen einander entsprechenden unendlich kleinen Kreisbewegungen, und damit nach dem eben Erwiesenen auch von je zwei anderen dergleichen die Sinne gleichnamig werden.} --- Dass keiner von beiden Kreisen dem Centralpuncte seiner Ebene unendlich nahe liegen darf, braucht hier nicht zugesetzt zu werden, weil im gegentheiligen Falle nicht beide Kreise zugleich unendlich klein sein können.

\NFolio{MB2}{255}Untersuchen wir noch das gegenseitige Verhalten der Sinne zweier entsprechenden Kreisbewegungen \(ABC\) und \(A'B'C'\), wenn die zwei Kreise von unendlicher\Sic{60} Grösse sind. Sei \(D\) ein vierter auf \(C\) folgender und dem \(A\) vorangehender Punct des Kreises \(ABC\), und \(E\) ein innerhalb des Kreises in seiner Ebene \(p\) liegender Punct, wonach, wie man leicht wahrnimmt, die zwei Kreisbewegungen \(ABCD\) und \(CDE\) einerlei Sinne haben. In \(p'\) liegt alsdann, jenachdem von den zwei Kreisen \(ABC\) und \(A'B'C'\) die Centralpuncte ihrer Ebenen aus- oder eingeschlossen werden, \(E'\) innerhalb oder ausserhalb des Kreises \(A'B'C'\) (\Go{or-11-s6}{§. 6}, \emph{d}), und es sind folglich die Sinne der Kreisbewegungen \(A'B'C'D'\) und \(C'D'E'\) resp. einerlei oder verschieden.

Setzen wir nun noch, dass die Hülfspuncte \(D\) und \(E\) dem \(C\) unendlich nahe liegen, und dass daher der Kreis \(CDE\), mithin auch der Kreis \(C'D'E'\), unendlich klein wird, so sind nach der vorhin gemachten Annahme die Sinne von \(CDE\) und \(C'D'E'\) stets gleichnamig, und wir ziehen daher den Schluss, \emph{dass je zwei einander entsprechende Kreisbewegungen gleichnamigen Sinnes sind, oder nicht, jenachdem sie beide die Centralpuncte ihrer Ebene\Sic{61} aus-, oder einschliessen.}

\SecKey{11-s8}§. 8. Um die weiterhin folgenden Sätze in möglichster Allgemeinheit darstellen und begründen zu können, achte ich es für nöthig, die den Algorithmus mit Winkeln betreffenden Hauptformeln hier einzuschalten.

Alle in derselben Ebene enthaltenen Winkel sollen nach einerlei Sinn gerechnet werden, und man hat hiernach unter dem Winkel \(ABC\) immer denjenigen zu verstehen, um welchen in seiner Ebene die Gerade \(BA\) um \(B\) nach dem vorher in der Ebene bestimmten positiven Sinne gedreht werden muss, bis die von \(B\) nach \(A\) gehende Richtung mit der von \(B\) nach \(C\) gehenden zusammenfällt.

Indem der positive Sinn in einer Ebene durch den Sinn irgend einer Kreisbewegung in derselben, also durch die Nebeneinanderstellung dreier nach diesem Sinne auf einander folgender Puncte des Kreises ausgedrückt wird, so ist, wenn \(A\), \(B\), \(C\) nicht in einer Geraden liegen, bei dem durch die Folge \(A\), \(B\), \(C\) ausgedrückten positiven Sinne der Ebene jeder der drei Winkel \(ABC\), \(BCA\), \(CAB\) erhaben; hohl dagegen, wenn \(CBA\) den positiven Sinn darstellt.

Je zwei um \(360^{\circ}\) unterschiedene Winkel oder Winkelsummen können stets als identisch betrachtet werden, und es wird daher \(\pm 360^{\circ}\) mit \(0\), \(-180^{\circ}\) mit \(+180^{\circ}\), \(-270^{\circ}\) mit \(+90^{\circ}\), u. s. w. im Folgenden gleich geachtet werden.

Dieses vorausgeschickt, besteht immer die Gleichung
\[ABC+CBA=0,\tag{1}\] \NFolio{MB2}{256}mithin
\[CBA=-ABC;\]
ebenso
\[\EqKey{or-eq-918-2}ABC+BCA+CAB=180^{\circ}.\tag{2}\]
Liegt der Punct \(D\) mit \(A\), \(B\), \(C\) in einer Ebene, so ist
\[\EqKey{or-eq-918-3}ABC+CBD=ABC-DBC=CBD-CBA=ABD.\tag{3}\]
Dasselbe wird durch die Formeln
\[\EqKey{or-eq-918-3S}a^{\wedge}b+b^{\wedge}c=a^{\wedge}b-c^{\wedge}b=b^{\wedge}c-b^{\wedge}a=a^{\wedge}c\tag{3*}\]
ausgedrückt, worin \(a\), \(b\), \(c\) drei in einer Ebene enthaltene und ihren positiven Richtungen nach bestimmte Gerade bedeuten.

Eben so wie \Go{or-eq-918-2}{(2)}, ist
\[CDA+ACD+DAC=180^{\circ},\]
und es kommt, wenn man diese Gleichung zu \Go{or-eq-918-2}{(2)} addirt, mit Berücksichtigung von \Go{or-eq-918-3}{(3)}:
\[\EqKey{or-eq-919-4}ABC+BCD+CDA+DAB=0,\tag{4}\]
wie auch die vier Puncte \(A\), \(\ldots\), \(D\) in der Ebene liegen mögen.

Sind \(A\), \(B\), \(C\) drei Puncte einer Geraden, so ist
\[ABC=0\quad\text{ oder }\quad ABC=180^{\circ},\tag{5}\]
jenachdem \(B\) ausserhalb, oder zwischen \(A\) und \(C\) liegt.

Sind \(A\), \(B\), \(C\), \(D\) vier Puncte eines Kreises, so ist
\[\EqKey{or-eq-921-6}ABC+CDA=ABC-ADC=0\quad\text{ oder }\quad =180^{\circ},\tag{6}\]
jenachdem \(B\) und \(D\) auf einerlei, oder verschiedenen Seiten der Sehne \(AC\) liegen, oder, was dasselbe sagt: jenachdem die Sehnen \(AC\) und \(BD\) sich ausserhalb oder innerhalb des Kreises schneiden.

\Sp{Zusatz}. Sind \(ABC\) und \(A'B'C'\) zwei einander ähnliche Dreiecke, und sind ihre dadurch zugleich ausgedrückten Sinne gleichnamig, so ist der Winkel
\[A'B'C'=ABC,\quad B'C'A'=BCA,\]
u. s. w. Bei ungleichnamigen Sinnen ist
\[A'B'C'=-ABC=CBA,\]
u. s. w.

Wenn daher \(ABC\) und \(A'B'C'\) zwei in zwei kreisverwandten Figuren einander entsprechende Dreiecke von unendlich kleinen Seiten sind, so ist nach \Go{or-11-s5}{§. 5} und zufolge der in \Go{or-11-s7}{§. 7} gemachten Voraussetzung der Winkel
\[A'B'C'=ABC,\quad B'C'A'=BCA,\]
u. s. w.

\SecKey{11-s9}\NFolio{MB2}{257}§. 9. \Sp{Lehrsatz}. \emph{Die zwei Dreiecke \(MAB\) und \(N'B'A'\), welche zwei Puncte \(A\) und \(B\) der einen Ebene mit dem Centralpuncte \(M\) der letzteren und die zwei ihnen entsprechenden in umgekehrter Folge genommenen Puncte \(A'\) und \(B'\) der anderen Ebene mit deren Centralpuncte \(N'\) bilden, sind einander ähnlich und gleichnamigen Sinnes.}

\Sp{Beweis}. Seien \(P\) und \(Q\) (vergl. \Go{or-fig-MB2_257.1}{Fig. 1}) zwei dem \(A\) unendlich nahe Puncte, welche von \(A\) geradlinig nach \(M\) und nach \(B\) zu liegen. Alsdann werden auch \(P'\) und \(Q'\) dem \(A'\) unendlich nahe sein, und zwar \(P'\) in der Geraden \(N'A'\) über \(A'\) hinaus (\Go{or-11-s6}{§. 6}, \emph{b}); \(Q'\) aber wird ein Punct des der Geraden \(AB\) entsprechenden Kreises \(A'B'N'\) sein (\Go{or-11-s6}{§. 6}, \emph{a}) und in diesem Kreise mit \(B'\) auf einerlei Seite der Sehne \(A'N'\) liegen, weil \(AQBN\) die Aufeinanderfolge der Puncte in dem entsprechenden unendlichen Kreise ist (\Go{or-11-s2}{§. 2}).

\Figs{\OneFig{MB2_257.1}{1}}
Es ergeben sich nun für den Winkel \(MAB=PAQ\) die Gleichungen:
\[MAB=P'A'Q'\]
nach \Go{or-11-s8}{§. 8} (Zusatz), weiter
\[MAB=180^{\circ}-Q'A'N'=A'N'Q'+N'Q'A'\]
nach \Go{or-11-s8}{§. 8}, \Go{or-eq-918-2}{(2)}, endlich
\[MAB=N'Q'A',\]
wegen der unendlichen Kleinheit des Winkels \(A'N'Q'\). Ferner ist
\[N'Q'A'=N'B'A'\]
nach \Go{or-11-s8}{§. 8}, \Go{or-eq-921-6}{(6)}, und daher
\[MAB=N'B'A'.\]
Auf analoge Weise zeigt sich, dass der Winkel
\[ABM=B'A'N';\]
folglich u. s. w.

\Sp{Zusatz}. Die aus den eben gemachten Schlüssen fliessende Gleichung
\[N'B'A'=P'A'Q'\]
kann uns noch zu einer späterhin nützlich werdenden Formel hinleiten. Es ist nämlich
\[P'A'Q'=A'P'^{\wedge}A'Q'=N'A'^{\wedge}A'Q',\] \NFolio{MB2}{258}weil \(A'P'\) und \(N'A'\) einerlei Richtung haben. Die Richtung \(A'Q'\) aber ist einerlei mit der Richtung der Kreisbewegung \(A'B'N'\) im Puncte \(A'\). Man kann daher den Winkel \(P'A'Q'\), gleich \(N'B'A'\), auch durch \(N'A'^{\wedge}A'B'N'\) vorstellen und erhält damit, \(A\), \(B\), \(C\) statt \(A'\), \(B'\), \(N'\) geschrieben, die für je drei Puncte gültige Formel
\[CBA=CA^{\wedge}ABC,\]
worin die Ternion \(ABC\) neben dem Winkelzeichen die Richtung bedeutet, welche der von \(A\) durch \(B\) nach \(C\) gehende Kreisbogen im Puncte \(A\) hat. Auch lässt sich diese Formel noch darstellen durch
\[ABC=ABC^{\wedge}CA\quad\text{ oder }\quad ABC=ABC^{\wedge}AC+180^{\circ}.\]

\SecKey{11-s10}§. 10. \Sp{Folgerungen}. \emph{a}) Wegen der Aehnlichkeit und des gleichnamigen Sinnes der Dreiecke \(MAB\) und \(N'B'A'\) ist der Winkel
\[AMB=B'N'A'=-A'N'B',\]
d. h. der Winkel, den in der einen Ebene zwei durch ihren Centralpunct gelegte Gerade mit einander machen, ist dem von den entsprechenden und daher (\Go{or-11-s6}{§. 6}, \emph{b}) durch den Centralpunct der anderen Ebene gehenden Geraden gebildeten Winkel gleich, nur von entgegengesetztem Zeichen.

\emph{b}) Ist
\[MA=MB,\]
so ist auch
\[N'A'=N'B'.\]
Einem Kreise, dessen Mittelpunct \(M\) ist, entspricht folglich ein Kreis, dessen Mittelpunct \(N'\); und zwei einander entsprechende Puncte, welche diese Kreise durchlaufen, beschreiben gleichzeitig ähnliche Bögen in ungleichnamigem Sinne (\Go{or-11-s7}{§. 7}).

\emph{c}) Ueberhaupt verhält sich
\[MA:MB=N'B':N'A'.\]
Die Abstände der Puncte der einen Ebene von deren Centralpuncte, oder kurz die Centralabstände dieser Puncte, sind demnach den Centralabständen der entsprechenden Puncte der anderen Ebene umgekehrt proportional, oder, was dasselbe ausdrückt: von einem Paare entsprechender Puncte zum anderen ist das Product aus ihren Centralabständen von constanter Grösse.

\emph{d}) Aus der Aehnlichkeit der Dreiecke \(MAB\) und \(N'B'A'\) folgt noch die Proportion
\[AB:BM=B'A':A'N';\] \NFolio{MB2}{259}und ebenso hat man, wenn \(C\) und \(C'\), \(D\) und \(D'\) noch zwei andere Paare sich entsprechender Puncte sind, wegen der Aehnlichkeit der Dreiecke \(MBC\) und \(N'B'C'\Sic{62}\), u. s. w.
\[\begin{aligned}MB:BC&=N'C':C'B',\\ CD:DM&=D'C':C'N',\\ MD:DA&=N'A':A'D'.\end{aligned}\]
Die Zusammensetzung dieser vier Proportionen gibt
\[AB.CD:BC.DA=A'B'.C'D':B'C'.D'A',\]
eine von den Centralpuncten freie zwischen vier Paaren entsprechender Puncte bestehende Proportion.

Uebrigens werden in diesen Proportionen --- und so auch in allen später folgenden --- alle einzelnen Linien, als welche im Allgemeinen in verschiedenen Geraden liegen, in absolutem d. i. positivem Sinne genommen.

\emph{e}) Eine dieser Proportion analoge Gleichung lässt sich auch zwischen den Winkeln der beiden Figuren ableiten. Denn es ist der Winkel
\[ABM=B'A'N',\]
und eben so
\[MBC=N'C'B',\quad CDM=D'C'N',\quad MDA=N'A'D'.\]

Die Addition dieser vier Gleichungen gibt aber mit Berücksichtigung der Formel \Go{or-eq-918-3}{(3)} in \Go{or-11-s8}{§. 8}
\[ABC+CDA=B'A'D'+D'C'B',\]
und dieses ist
\[=A'B'C'+C'D'A',\]
weil nach \Go{or-eq-919-4}{(4)} ebendaselbst
\[B'A'D'+A'D'C'+D'C'B'+C'B'A'=0.\]

\emph{f}) \emph{Mittelst des Lehrsatzes in} \Go{or-11-s9}{§. 9} \emph{und der jetzt aus ihm gezogenen Folgerungen lässt sich noch die Realität der bisher nur problematisch angenommenen Kreisverwandtschaft leicht darthun.}

Wenn nämlich in den beiden Ebenen \(p\) und \(p'\) der positive Sinn einer jeden, ihre Centralpuncte \(M\) und \(N'\) und zwei einander entsprechende Puncte \(A\) und \(A'\) gegeben sind, so kann man nach \Go{or-11-s9}{§. 9} zu allen anderen Puncten \(B\), \(C\), \(D\), \(\ldots\) in \(p\) die entsprechenden \(B'\), \(C'\), \(D'\), \(\ldots\) in \(p'\) dadurch bestimmen, dass man die Dreiecke \(N'A'B'\), \(N'A'C'\), \(N'A'D'\), u. s. w. ähnlich und gleichnamigen Sinnes mit den Dreiecken \(MBA\), \(MCA\), \(MDA\), u. s. w. macht; und es ist nun noch zu zeigen, dass, wie es die Definition der Kreisverwandtschaft verlangt, von je vier Puncten in \(p\) oder \(p'\), welche in einem \NFolio{MB2}{260}Kreise liegen, die entsprechenden in \(p'\) oder \(p\) gleichfalls in einem Kreise enthalten sind.

In der That sind in Folge der gemachten Construction erstens die Winkel \(A'N'B'\), \(A'N'C'\), \(A'N'D'\), u. s. w. gleich \(-AMB\), \(-AMC\), \(-AMD\), u. s. w., und daher überhaupt jeder von zweien der Richtungen \(N'A'\), \(N'B'\), \(N'C'\), \(\ldots\) gebildete Winkel gleich dem von den zwei entsprechenden unter den Richtungen \(MA\), \(MB\), \(MC\), \(\ldots\), gebildeten Winkel, nur von entgegengesetztem Zeichen, z. B.
\[B'N'C'=CMB;\]
es sind zweitens die Längen \(N'A'\), \(N'B'\), \(N'C'\), \(\ldots\) den Längen \(MA\), \(MB\), \(MC\), \(\ldots\) verkehrt proportional, z. B.
\[N'B':N'C'=MC:MB.\]
Mithin sind die Dreiecke \(MBC\) und \(N'C'B'\), und ebenso nächst den vorhin genannten auch je zwei andere Dreiecke, welche an \(M\) und \(N'\) von zwei Paaren entsprechender Puncte in umgekehrter Folge gebildet werden, einander ähnlich und gleichnamigen Sinnes. Es besteht folglich zwischen je vier Puncten, etwa \(A\), \(B\), \(C\), \(D\), der einen Ebene und den entsprechenden \(A'\), \(B'\), \(C'\), \(D'\), in der anderen die in \emph{e}) erhaltene Winkelgleichung
\[ABC+CDA=A'B'C'+C'D'A'.\]

Liegen nun \(A\), \(B\), \(C\), \(D\) in einem Kreise, und ist daher nach \Go{or-11-s8}{§. 8}, \Go{or-eq-921-6}{(6)} die linke Seite dieser Gleichung gleich Null, oder gleich \(180^{\circ}\), so müssen zufolge dieser Gleichung und mit Anwendung des auch umgekehrt geltenden Satzes in \Go{or-11-s8}{§. 8} \(A'\), \(B'\), \(C'\), \(D'\) gleichfalls in einem Kreise liegen, wie zu beweisen war. --- Man bemerke nur noch, dass, nach demselben Satze, jenachdem sich die Sehnen \(AC\) und \(BD\) des ersteren Kreises ausserhalb oder innerhalb desselben schneiden, ein Gleiches von den entsprechenden Sehnen des letzteren geschieht, was damit übereinstimmt, dass die sich entsprechenden Puncte sich entsprechender Kreise in jedem nach einerlei Ordnung auf einander folgen (\Go{or-11-s2}{§. 2}).

\SecKey{11-s11}§. 11. Um die in \emph{d}) und \emph{e}) des \Go{or-11-s10}{§. 10} erhaltenen Beziehungen zwischen kreisverwandten Figuren einfach ausdrücken zu können, wollen wir ein durch vier Puncte \(A\), \(B\), \(C\), \(D\) einer Ebene bestimmtes Verhältniss von der Form \(AB.CD:BC.DA\) ein \Sp{Doppelverhältniss}, und eine Winkelsumme von der Form \(ABC+CDA\), die sich auch als der Winkelunterschied \(ABC-ADC\) oder \(CDA-CBA\) schreiben lässt, einen \Sp{Doppelwinkel} nennen.

\NFolio{MB2}{261}\emph{Dieses festgesetzt, ist bei zwei kreisverwandten ebenen Figuren nach der Folgerung d) jedes Doppelverhältniss, und nach e) jeder Doppelwinkel der einen Figur dem auf gleiche Weise aus den entsprechenden Puncten der anderen gebildeten Doppelverhältnisse oder Doppelwinkel gleich.}

Weil die Doppelverhältnisse und Doppelwinkel die einfachsten von den Centralpuncten unabhängigen Grössen sind, welche bei der Kreisverwandtschaft von einer Figur zur anderen gleiche Werthe haben, und weil sich deshalb erwarten lässt, dass diese Grössen bei unseren weiteren Untersuchungen besonders häufig in Rechnung kommen werden, so wollen wir im Voraus einen Algorithmus uns zu bilden suchen, mit dessen Hülfe wir dergleichen Rechnungen möglichst kurz und bequem ausführen können.

Betrachten wir zuerst das Doppelverhältniss \(AB.CD:BC.DA\), so ergibt sich aus dessen erstem Gliede das zweite, wenn man im ersten statt dessen ersten, zweiten, dritten und vierten Buchstaben resp. den zweiten, dritten, vierten und ersten setzt. Wir wollen daher dieses Doppelverhältniss, um uns das doppelte Schreiben seiner Buchstaben zu ersparen, durch sein erstes Glied allein, das wir nach Weglassung des Multiplicationszeichens (.) mit Haken einschliessen, also durch
\[(ABCD)\]
ausdrücken.

Umgekehrt wird hiernach von dem abgekürzt ausgedrückten Doppelverhältnisse \((BCDA)\) das erste Glied \(BC.DA\) und das zweite \(CD.AB\) sein. Zugleich ersehen wir hieraus, dass \((BCDA)\) gleich dem reciproken Werthe von \((ABCD)\) ist, und dass daher, wenn man in dem Ausdrucke eines Doppelverhältnisses die cyklische Aufeinanderfolge der Buchstaben, auch dem Sinne nach, beibehält, zum ersten Buchstaben aber den ursprünglich zweiten nimmt, der Werth des neuen Doppelverhältnisses dem reciproken des ursprünglichen gleich ist. Man hat demnach
\[(ABCD)=\frac{1}{(BCDA)}=(CDAB)=\frac{1}{(DABC)}.\]

Lassen wir jetzt die Buchstaben nach einem dem ursprünglichen entgegengesetzten Sinne auf einander folgen, behalten aber den ersten Buchstaben als ersten bei, so verwandelt sich der Werth des Doppelverhältnisses gleichfalls in den reciproken. Denn aus \((ABCD)\) wird auf solche Weise
\[(ADCB)=AD.CB:DC.BA=\frac{1}{(ABCD)}.\] \NFolio{MB2}{262}Gleicherweise findet sich
\[(BADC)=\frac{1}{(BCDA)}=(ABCD),\]
und eben so
\[(CBAD)=\frac{1}{(ABCD)},\quad (DCBA)=(ABCD).\]

\SecKey{11-s12}§. 12. Immer gibt es drei verschiedene Vierecke, welche dieselben vier Puncte \(A\), \(B\), \(C\), \(D\) zu Ecken haben. Es sind diese Vierecke, wenn man stets \(D\) die vierte Ecke sein lässt,
\[ABCD,\quad BCAD,\quad CABD.\]
Jedes derselben lässt sich auf achterlei Weise ausdrücken, indem man die cyklische Folge seiner Ecken, nicht auch den Sinn dieser Folge, unverändert bleiben lässt, und man erhält somit die vierundzwanzig aus den vier Elementen \(A\), \(\ldots\), \(D\) zu bildenden Permutationen.

Die Betrachtung des \Go{or-11-s11}{§. 11} hat uns gezeigt, dass je zwei der acht Ausdrücke des ersten Vierecks, und damit überhaupt je zwei der acht Ausdrücke eines und desselben Vierecks, als Ausdrücke von Doppelverhältnissen, entweder einander gleich sind, oder in reciproker Beziehung zu einander stehen. Dagegen sind je zwei Ausdrücke zweier verschiedener Vierecke im Allgemeinen von einander unabhängig. Wohl aber gibt es eine Relation zwischen je drei Ausdrücken, deren jeder einem anderen der drei Vierecke angehört; denn es ist, wenn diesmal auch auf die Zeichen bei der Entwicklung Rücksicht genommen wird,
\[(ABCD)(BCAD)(CABD)=-1.\]

\Sp{Zusatz}. In dem besonderen Falle, wenn die vier Puncte in einer Geraden liegen, sind auch je zwei zu verschiedenen Vierecken gehörige Ausdrücke, und somit je zwei aller vierundzwanzig Ausdrücke, von einander abhängig. Denn, wie man leicht findet, ist alsdann mit gehöriger Rücksicht auf die Zeichen
\[(ABCD)+(ACBD)=1,\]
worin der erste Ausdruck zum ersten und der zweite zum zweiten Viereck gehört.

Letztere Formel stimmt übrigens ganz mit derjenigen überein, die sich, gleichfalls unter der Voraussetzung, dass die vier Puncte in einer Geraden enthalten sind, bereits in meinem Baryc. Calcul, \GoV{I}{or-1.2-s184}{§. 184}, III findet, obgleich die Ausdrücke dort in einer etwas anderen Bedeutung als hier genommen werden, indem das dortige \((A,\penalty300 B,\penalty300 C,\penalty300 D)\) einerlei mit dem hiesigen \((ACBD)\) ist. Ich habe aber jene ältere Bezeichnungsweise verlassen und diese ganz neue gewählt, \NFolio{MB2}{263}besonders um deswillen, weil die letztere auch den noch zusammengesetzteren Vieleckschnittsverhältnissen (Baryc. Calcul \GoV{I}{or-1.2-s215}{§. 215}) angepasst werden kann, indem man z. B. das Dreieckschnittsverhältniss
\[\frac{AB}{BC}\cdot\frac{CD}{DE}\cdot\frac{EF}{FA}\]
auf eine der vorigen entsprechende Weise durch \((ABCDEF)\) ausdrückt.

\SecKey{11-s13}§. 13. Ganz analoge Beziehungen, wie zwischen den bei einem System von vier Puncten einer Ebene sich bildenden Doppelverhältnissen, finden auch zwischen den durch ein solches System bestimmten Doppelwinkeln statt. --- In der That ist nach \Go{or-11-s8}{§. 8}, \Go{or-eq-919-4}{(4)} der Doppelwinkel
\[BCD+DAB=-ABC-CDA.\]

Werde nun die Winkelsumme \(ABC+CDA\) oder, was dasselbe ist, der Winkelunterschied \(ABC-ADC\), der Kürze willen schlechthin durch
\[ABCD\]
ausgedrückt, so dass man, um hieraus die Winkelsumme oder den Winkelunterschied rückwärts abzuleiten, die drei ersten Buchstaben des Ausdruckes in ihrer Folge als ersten Winkel schreibt und als die drei Buchstaben des zweiten Winkels, wenn er additiv sein soll, den dritten, vierten und ersten Buchstaben des Ausdruckes setzt, ihn dagegen, soll er subtractiv sein, aus dem ersten Winkel dadurch folgert, dass man dessen mittleren Buchstaben in den vierten des Ausdruckes verwandelt.

Die vorige Gleichung ist hiernach zu schreiben
\[BCDA=-ABCD,\]
und daraus zu schliessen, dass, wenn man einen solchen Ausdruck, ohne die cyklische Folge seiner Buchstaben und den Sinn dieser Folge zu ändern, mit seinem zweiten Buchstaben anfangen lässt, sein Werth in den entgegengesetzten übergeht. Es ist daher
\[ABCD=-BCDA=CDAB=-DABC.\]
Gleicherweise verwandelt sich der Werth des Ausdruckes in den entgegengesetzten, wenn man, die Folge und den Anfangsbuchstaben beibehaltend, den Sinn der Folge umkehrt. Denn man hat
\[ADC+CBA=-ABC-CDA,\]
also
\[ADCB=-ABCD,\] \NFolio{MB2}{264}und eben so
\[BADC=-CBAD=DCBA=ABCD.\]

Alle acht Ausdrücke, welche einerlei cyklische Folge haben und daher ein und dasselbe der drei in \Go{or-11-s12}{§. 12} gedachten Vierecke ausdrücken, sind demnach ihren absoluten Werthen nach einander gleich; je zwei derselben sind aber mit einerlei oder verschiedenen Zeichen behaftet, jenachdem die zwei ihnen homologen Ausdrücke für Doppelverhältnisse entweder einander gleich sind, oder der eine das Reciproke des anderen ist, --- so dass die jetzigen Doppelwinkel sich wie die Logarithmen der entsprechenden Doppelverhältnisse verhalten.

Ebenso, wie in \Go{or-11-s12}{§. 12}, sind ferner auch hier je zwei zu verschiedenen Vierecken gehörige Ausdrücke von einander unabhängig, wogegen zwischen je drei Ausdrücken, welche zu den drei verschiedenen Vierecken gehören, immer eine Relation statt hat. Denn es ist
\[ABC+BCA+CAB=180^{\circ},\]
und
\[CDA+ADB+BDC=0;\]
folglich, wenn man diese Gleichungen addirt,
\[ABCD+BCAD+CABD=180^{\circ},\]
eine Formel, die zu der entsprechenden in \Go{or-11-s12}{§. 12} gleichfalls in logarithmischer Beziehung steht.

\SecKey{11-s14}§. 14. \Sp{Zusätze}. \emph{a}) Liegen \(A\), \(B\), \(C\), \(D\) in einem Kreise, so ist nach \Go{or-11-s8}{§. 8}, \Go{or-eq-921-6}{(6)}, jenachdem sich die Sehnen \(AC\) und \(BD\) ausserhalb, oder innerhalb des Kreises schneiden,
\[ABCD=0\quad\text{ oder }\quad =180^{\circ}\]
also überhaupt
\[2.ABCD=0;\]
und umgekehrt folgt aus dieser Gleichung die Kreislage der vier Puncte.

\emph{b}) Sind \(A\), \(B\), \(C\), \(D\), \(E\) irgend fünf Puncte einer Ebene, so hat man
\[ACBD=ACB-ADB,\quad ADBE=ADB-AEB\]
und
\[AEBC=AEB-ACB,\]
folglich
\[ACBD+ADBE+AEBC=0,\]
wofür man auch schreiben kann
\[ACBD+ADBE=ACBE.\]

\NFolio{MB2}{265}Es lässt sich diese Formel leicht dadurch behalten, dass in jedem ihrer drei Glieder \(A\) der erste und \(B\) der dritte Buchstabe ist, und dass, wenn man diese zwei Buchstaben weglässt, die restirende Formel
\[CD+DE+EC=0\quad\text{ oder }\quad CD+DE=CE\]
die bekannte Relation zwischen den durch drei Puncte in einer Geraden bestimmten Abschnitten darstellt.

Nachträglich werde hier noch die analoge zwischen Doppelverhältnissen obwaltende Relation bemerkt
\[(ACBD)(ADBE)(AEBC)=1\]
oder, was dasselbe ist,
\[(ACBD)(ADBE)=(ACBE)\]
(vergl. Baryc. Calcul \GoV{I}{or-1.2-s185}{§. 185}).

\emph{c}) Der Doppelwinkel \(ABC-ADC\) kann mittelst derselben Buchstaben auch als einziger Winkel dargestellt werden. In der That ist nach \Go{or-11-s9}{§. 9}, Zusatz,
\[CBA=CA^{\wedge}ABC,\quad CDA=CA^{\wedge}ADC.\]
Die erstere dieser Gleichungen von der letzteren abgezogen, gibt aber mit Anwendung der Formel \Go{or-eq-918-3S}{(3*)} in \Go{or-11-s8}{§. 8}
\[ABC-ADC=ABC^{\wedge}ADC,\]
worin die zwei Ternionen zur Rechten zwei Kreise oder vielmehr die Richtungen bedeuten, nach denen sich zwei, diese Kreise nach den zugleich mit ausgedrückten Sinnen derselben beschreibenden, Puncte beim Durchgange durch \(A\) bewegen.

\emph{d}) Die identische Gleichung
\[ABCD=BADC\]
lässt sich hiernach auch schreiben
\[ABC^{\wedge}ADC=BAD^{\wedge}BCD,\]
\emph{wonach, wenn durch je drei von vier in einer Ebene liegenden Puncten Kreise beschrieben werden, die Winkel, welche irgend zwei dieser vier Kreise mit einander machen, den von den jedesmal zwei übrigen Kreisen gebildeten Winkeln gleich sind.}

\emph{e}) Dieselbe Transformation, auf die Gleichung
\[ABCD=A'B'C'D'\]
(\Go{or-11-s10}{§. 10}, \emph{e}) angewendet, gibt
\[ABC^{\wedge}ADC=A'B'C'^{\wedge}A'D'C'\]
und lehrt uns damit den Satz, \emph{dass bei zwei kreisverwandten Figuren je zwei sich schneidende Kreise der einen sich unter denselben Winkeln, wie die entsprechenden Kreise der anderen Figur, schneiden;} was übrigens \NFolio{MB2}{266}schon aus der Erwägung hervorgeht, dass die Durchschnittswinkel zweier Kreise einerlei mit denen sind, welche die zwei in dem einen oder anderen Durchschnitte zusammenstossenden Elemente des einen und des anderen Kreises mit einander machen, und dass kreisverwandte Figuren in ihren Elementartheilen einander ähnlich sind (\Go{or-11-s5}{§. 5}).

\SecKey{11-s15}§. 15. Von den zwei in den \Go{or-11-s11}{§§. 11}--\Go{or-11-s14}{14} betrachteten Grössenformen \((ABCD)\) und \(ABCD\) ist jede von den vier durch vier Puncte einer Ebene bestimmten Linien \(BA\), \(BC\), \(DA\), \(DC\), und zwar die erstere bloss von den Längen, die letztere bloss von den Richtungen dieser Linien abhängig. Es ist nämlich \((ABCD)\) gleich dem Verhältnisse zwischen den Verhältnissen \(BA:BC\) und \(DA:DC\), und \(ABCD\) gleich dem Unterschiede zwischen den Unterschieden, um welche einerseits die Richtung \(BC\) von der \(BA\), und andererseits die Richtung \(DC\) von der \(DA\) abweicht.

Zwischen der Verwandtschaft der Aehnlichkeit und der Kreisverwandtschaft findet hiernach, ausser der Aehnlichkeit in den kleinsten Theilen kreisverwandter Figuren, noch eine andere merkwürdige Beziehung statt. Sowie nämlich bei zwei einander ähnlichen Figuren \(ABC\ldots\) und \(A'B'C'\ldots\) die einfachen Linienverhältnisse \(BA:BC\) und \(B'A':B'C'\), desgleichen die Unterschiede zwischen den Richtungen dieser Linien oder die Winkel \(ABC\) und \(A'B'C'\) von gleicher Grösse sind, so bleiben bei kreisverwandten Figuren Verhältnisse zwischen jenen einfachen Verhältnissen und nicht minder Unterschiede zwischen jenen einfachen Unterschieden oder Winkeln von einer Figur zur anderen constant.

\Sp{Zusatz}. Sowie die Doppelverhältnisse, bleiben auch die in \Go{or-11-s12}{§. 12}, Zusatz angedeuteten noch zusammengesetzteren Verhältnisse zwischen Linien bei kreisverwandten Figuren von gleicher Grösse, indem sich jedes derselben in ein Product von Doppelverhältnissen auflösen lässt. Denn es ist, alle Linien in absolutem Sinne genommen,
\[\frac{AB}{BC}\cdot\frac{CD}{DE}\cdot\frac{EF}{FA}=\frac{AB}{BC}\cdot\frac{CD}{DA}\times\frac{AD}{DE}\cdot\frac{EF}{FA},\]
oder mit Anwendung der abgekürzten Schreibart
\[(ABCDEF)=(ABCD)(ADEF).\]

Analoges hat bei der Zusammensetzung von drei oder mehreren Winkeln statt. Denn versteht man unter \(ABCDEF\) die Summe der drei Winkel \(ABC\), \(CDE\), \(EFA\), so ist
\[ABCDEF=ABC+CDA+ADE+EFA=ABCD+ADEF.\]

\NFolio{MB2}{267}Der dreitheilige Winkel \(A\ldots F\), als der Summe zweier Doppelwinkel gleich, hat mithin ebenfalls in allen kreisverwandten Figuren denselben Werth.

Uebrigens sieht man leicht, dass die einfachen in \Go{or-11-s11}{§. 11} bei Doppelverhältnissen und in \Go{or-11-s13}{§. 13} bei Doppelwinkeln bemerkten Relationen auch bei den zusammengesetzteren Verhältnissen und Winkeln obwalten, indem
\[\begin{aligned}(ABCDEF)&=\frac{1}{(BCDEFA)}=(CDEFAB)=\text{ u. s. w.}\\ =(FEDCBA)&=\frac{1}{(EDCBAF)}=\text{ u. s. w.}\end{aligned}\]
und
\[\begin{aligned}ABCDEF&=-BCDEFA=CDEFAB=\text{ u. s. w.}\\ =FEDCBA&=-EDCBAF=\text{ u. s. w.}\end{aligned}\]
ist.

\SecKey{11-s16}§. 16. Merkwürdige Relationen bestehen noch zwischen den aus denselben vier Puncten gebildeten Doppelverhältnissen einerseits und den Doppelwinkeln andererseits. Um sie zu erhalten, denke man sich zu einem beliebigen System von vier in einer Ebene liegenden Puncten \(A\), \(B\), \(C\), \(D\) ein kreisverwandtes System \(A'\), \(B'\), \(C'\), \(D'\) construirt und nehme dabei \(D\) als Centralpunct jener Ebene, also \(D'\) unendlich entfernt an. Alsdann sind die Doppelverhältnisse und Doppelwinkel der Figur \(A..D\) den einfachen Verhältnissen zwischen den Seiten des Dreiecks \(A'B'C'\) und dessen Winkeln gleich, und alle die bekannten Relationen, welche zwischen diesen einfachen Verhältnissen und Winkeln statt haben, müssen bei den entsprechenden Doppelverhältnissen und Doppelwinkeln der Figur \(A..D\) sich wiederfinden.

In der That verhält sich (\Go{or-11-s10}{§. 10}, \emph{d})
\[AB.CD:BC.DA=A'B'.C'D':B'C'.D'A'=A'B':B'C',\]
weil, wegen der unendlichen Entfernung des \(D'\),
\[C'D':D'A'=1:1\]
ist, und ebenso
\[BC.AD:CA.DB=B'C':C'A'.\]

Ferner hat man
\[ABCD=A'B'C'D'=A'B'C',\]
weil aus demselben Grunde der Winkel
\[C'D'A'=0\] \NFolio{MB2}{268}ist; und gleicherweise
\[BCAD=B'C'A',\quad CABD=C'A'B'.\]

Die drei Winkel
\[ABCD,\quad BCAD,\quad CABD,\]
deren Summe wir bereits in \Go{or-11-s13}{§. 13} gleich \(180^{\circ}\) fanden, sind demnach die Winkel eines Dreiecks, dessen ihnen gegenüberliegende Seiten sich wie
\[AC.BD,\quad BA.CD,\quad CB.AD\]
verhalten\Fn{Ich habe diesen Satz bereits in meinem Aufsatze »Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen der Planimetrie zu gelangen« (\Go{or-7-s5}{§. 5} daselbst) aufgestellt und durch Anwendung complexer Grössen bewiesen. Ich hielt ihn damals für neu. Wie ich indessen durch meinen geehrten Freund, Herrn Dr. \emph{Baltzer} in Dresden, später benachrichtigt worden bin, ist derselbe Satz nebst mehreren aus ihm gezogenen interessanten Folgerungen schon in einer in \emph{Grunert}'s Archive der Math., Bd. II, S. 240 befindlichen Abhandlung des Herrn Prof. \emph{Bretschneider} in Gotha enthalten.}.

Insbesondere ist daher
\[\sin ABCD:\sin BCAD=AC.BD:BA.CD=(CABD).\]

\Sp{Folgerungen}. \emph{a}) Sind die drei Doppelwinkel \(ABCD\), \(BCAD\), \(CABD\) eines ebenen Vierecks den einfachen Winkeln \(A'B'C'\), u. s. w. eines Dreiecks gleich, so sind auch die drei Doppelverhältnisse \((ABCD)\), u. s. w. beim Viereck den einfachen Verhältnissen \(A'B':B'C'\), u. s. w. beim Dreieck gleich, und umgekehrt.

\emph{b}) Wenn der Centralpunct \(D\) der Ebene \(ABC\) ausserhalb (innerhalb) des Kreises \(ABC\) liegt, so liegt auch der Centralpunct der Ebene \(A'B'C'\) ausserhalb (innerhalb) des Kreises \(A'B'C'\) (\Go{or-11-s6}{§. 6}, \emph{c}). Die Sinne der Kreisbewegungen \(ABC\) und \(A'B'C'\) sind alsdann gleichnamig (ungleichnamig) (\Go{or-11-s7}{§. 7}), und folglich die Winkel \(ABC\) und \(A'B'C'\) gleichartig, d. i. beide hohl oder beide erhaben (ungleichartig, d. i. der eine hohl, der andere erhaben) (\Go{or-11-s8}{§. 8}, Zusatz). Der Winkel \(A'B'C'\) ist aber nach dem Obigen gleich \(ABCD\), und folglich \(ABCD\) gleichartig (ungleichartig) mit \(ABC\).

Jenachdem daher von vier Puncten \(A\), \(\ldots\), \(D\) in einer Ebene der eine \(D\) ausser- oder innerhalb des durch die drei übrigen \(A\), \(B\), \(C\) zu beschreibenden Kreises liegt, ist der Doppelwinkel \(ABCD\) gleichartig oder ungleichartig mit dem einfachen \(ABC\).

\ShortRule
\SecKey{11-s17}\NFolio{MB2}{269}§. 17. In \Go{or-11-s10}{§. 10} ist gezeigt worden, wie zu einem Systeme in einer Ebene \(p\) liegender Puncte \(A\), \(B\), \(\ldots\) in einer anderen Ebene \(p'\) ein ihm kreisverwandtes \(A'\), \(B'\), \(\ldots\) construirt werden kann, wenn noch die positiven Sinne in \(p\) und in \(p'\), die beiden Centralpuncte \(M\) und \(N'\), sowie der Punct \(A'\) gegeben sind. Somit sind von drei Puncten \(M\), \(N\), \(A\) in \(p\) die entsprechenden \(M'\), \(N'\), \(A'\) in \(p'\) gegeben, nur dass dabei \(N\) und \(M'\) unendlich entfernt liegen. Indessen kann man hiernach erwarten, dass überhaupt mit drei willkürlich angenommenen Puncten in \(p'\), welche irgend dreien des Systems in \(p\) entsprechen, das System in \(p'\) sich construiren lassen wird. --- Nachfolgende Sätze werden diese Erwartung rechtfertigen.

\Sp{Lehrsatz}. Nach Feststellung der positiven Sinne in den Ebenen \(p\) und \(p'\) zweier Dreiecke \(ABC\) und \(A'B'C'\) kann in der Ebene des einen \(ABC\) ein Punct \(M\) so unzweideutig bestimmt werden, dass die Doppelwinkel des Vierecks \(ABCM\) den Winkeln des Dreiecks \(A'B'C'\) gleich werden, nämlich
\[ABCM=A'B'C',\quad BCAM=B'C'A',\]
also auch
\[CABM=C'A'B'.\]

\Sp{Beweis}. Nach \Go{or-11-s14}{§. 14}, \emph{c}) ist die erste dieser Gleichungen identisch mit
\[ABC^{\wedge}AMC=A'B'C',\]
und die zweite, wofür man auch
\[ACBM=A'C'B'\]
schreiben kann, identisch mit
\[ACB^{\wedge}AMB=ABC^{\wedge}AMB+180^{\circ}=A'C'B'.\]

Hiernach findet sich \(M\), als der zweite Durchschnitt zweier Kreise, von denen der eine, \(AMC\), durch \(A\) und \(C\) gehend, mit dem Kreise \(ABC\) in \(A\) einen Winkel gleich \(A'B'C'\) bildet, und der andere, \(AMB\), durch \(A\) und \(B\) gehend, mit demselben Kreise \(ABC\) in \(A\) einen Winkel gleich \(A'C'B'+180^{\circ}\) macht.

\Sp{Zusatz}. Die Sinne in den Ebenen \(p\) und \(p'\) sind von einander unabhängig. Wird der Sinn in \(p\) so angenommen, dass der Winkel \(ABC\) hohl ist, so kann nach der Bestimmung des Sinnes in \(p'\) der Winkel \(A'B'C'\) entweder gleichfalls hohl, oder auch erhaben sein. Jede dieser zwei Bestimmungen gibt aber für den Punct \(M\) einen anderen Ort. Denn bei der ersteren (letzteren) ist der Winkel \(ABC\) mit \(A'B'C'\), also auch mit \(ABCM\) gleichartig (ungleichartig), und \(M\) liegt folglich (\Go{or-11-s16}{§. 16}, Zus. \emph{b}) ausserhalb (innerhalb) des Kreises \(ABC\).

\SecKey{11-s18}\NFolio{MB2}{270}§. 18. \Sp{Lehrsatz}. Werden, wie es nach vorigem Satze möglich ist, in den Ebenen zweier Dreiecke \(ABC\) und \(A'B'C'\) resp. die Puncte \(M\) und \(N'\) so bestimmt, dass nach Festsetzung der Sinne in den beiden Ebenen die Doppelwinkel des Vierecks \(ABCM\) den Winkeln des Dreiecks \(A'B'C'\), und ebenso die Doppelwinkel des Vierecks \(A'B'C'N'\) den Winkeln des Dreiecks \(ABC\) gleich werden, so sind die Dreiecke \(N'A'B'\), \(N'B'C'\), \(N'C'A'\) resp. den Dreiecken \(MBA\), \(MCB\), \(MAC\) ähnlich und mit ihnen gleichnamigen Sinnes.

\Sp{Beweis}. Zu Folge der geforderten Lage von \(M\) und \(N'\) soll sein
\[ABC+CMA=A'B'C'\quad\text{ und }\quad A'B'C'+C'N'A'=ABC.\]
Die Addition dieser Gleichungen gibt
\[C'N'A'+CMA=0\quad\text{ oder }\quad C'N'A'=AMC.\tag{\(a\)}\]

Aus derselben Gleichheit der Doppelwinkel der Vierecke \(ABCM\) und \(A'B'C'N'\) mit den Winkeln der Dreiecke \(A'B'C'\) und \(ABC\) folgt ferner (\Go{or-11-s16}{§. 16}, Zus., \emph{a})
\[AB.CM:BC.AM=A'B':B'C'\]
und
\[A'B'.C'N':B'C'.A'N'=AB:BC,\]
mithin
\[C'N':A'N'=AM:CM.\tag{\(b\)}\]
Aus (\emph{a}) in Verbindung mit (\emph{b}) fliesst aber, dass die Dreiecke \(N'C'A'\) und \(MAC\) einander ähnlich und gleichnamigen Sinnes sind; und ähnlicherweise lässt sich dasselbe für die Dreiecke \(N'A'B'\) und \(MBA\), \(N'B'C'\) und \(MCB\) beweisen.

\SecKey{11-s19}§. 19. \Sp{Lehrsatz}. \emph{Soll zu einem Systeme von Puncten \(A\), \(B\), \(C\), \(D\), \(\ldots\) in einer Ebene \(p\) ein ihm kreisverwandtes in einer Ebene \(p'\) construirt werden, so können drei Puncte des letzteren,} --- es seien die den \(A\), \(B\), \(C\) entsprechenden \(A'\), \(B'\), \(C'\), --- \emph{desgleichen die positiven Sinne in \(p\) und \(p'\) willkürlich genommen werden. Alsdann aber ist der jedem vierten Puncte des ersten Systems entsprechende Punct des letzteren unzweideutig bestimmt.}

\Sp{Beweis}. Man füge auf die in \Go{or-11-s17}{§. 17} bemerkte Weise zu den Dreiecken \(ABC\) und \(A'B'C'\) die Puncte \(M\) und \(N'\) hinzu, so sind nach \Go{or-11-s18}{§. 18} die Dreiecke \(MBA\) und \(N'A'B'\), sowie \(MCA\) und \(N'A'C'\) einander ähnlich und gleichnamigen Sinnes. Und wenn auf gleiche Art zu jedem vierten Puncte \(D\) der entsprechende \(D'\) dadurch bestimmt wird, dass man dem Dreiecke \(MDA\) das Dreieck \(N'A'D'\) ähnlich und gleichnamigen Sinnes macht, so sind die Figuren \(ABCD\ldots\) und \(A'B'C'D'\ldots\) kreisverwandt (\Go{or-11-s10}{§. 10}, \emph{f}).

\NFolio{MB2}{271}\Sp{Zusätze}. \emph{a}) In den Fällen, wenn einer der beiden Kreise \(ABC\) und \(A'B'C'\), oder auch beide, gerade Linien sind, ist die Bestimmung der Centralpuncte \(M\) und \(N'\) nach \Go{or-11-s17}{§. 17} mit Hülfe von Doppelwinkeln nicht mehr statthaft, sondern es müssen Doppelverhältnisse angewendet werden.

In der That, liegen \(A\), \(B\), \(C\) in einer Geraden, und desgleichen auch \(A'\), \(B'\), \(C'\), so sind in derselben Geraden resp. auch \(M\) und \(N'\) begriffen, so dass
\[(ABCM)=(A'B'C'M')=-A'B':B'C'\]
und
\[(A'B'C'N')=(ABCN)=-AB:BC.\]
Hiernach werden unter gehöriger Berücksichtigung der Vorzeichen, wenn das Verhältniss
\[-(A'B':B'C'):(AB:BC)=e:1\]
gesetzt wird, \(M\) und \(N'\) mittelst der Proportionen
\[CM:MA=e:1\quad\text{ und }\quad C'N':N'A'=1:e\]
gefunden.

Liegen aber nur \(A'\), \(B'\), \(C'\) in einer Geraden, so ist \(M\) ein Punct des Kreises \(ABC\) und nach derselben Proportion wie vorhin zu bestimmen. Es geschieht dieses mittelst eines die Linie \(CA\) rechtwinklig und harmonisch in dem Verhältnisse \(e:1\) schneidenden Kreises (vergl. \Go{or-11-s22}{§. 22}, \emph{a}), indem von den zwei Durchschnitten desselben mit dem Kreise \(ABC\) derjenige der Punct \(M\) ist, von welchem aus \(A\), \(B\), \(C\) im Kreise in derselben Ordnung wie \(A'\), \(B'\), \(C'\) in der Geraden auf einander folgen. \(N'\) kann hierauf dadurch gefunden werden, dass man das Dreieck \(N'A'B'\) ähnlich und gleichnamigen Sinnes mit \(MBA\) macht.

\emph{b}) Der Punct \(D'\) kann, ohne vorherige Ermittelung der Centralpuncte \(M\) und \(N'\), auch geradezu mit Hülfe der Formeln
\[ABC^{\wedge}ADC=A'B'C'^{\wedge}A'D'C'\]
und
\[ACB^{\wedge}ADB=A'C'B'^{\wedge}A'D'B'\]
(\Go{or-11-s14}{§. 14}, \emph{e}) gefunden werden, wonach \(D'\) der zweite Durchschnitt zweier Kreise ist, von denen der eine, durch \(A'\) und \(C'\) gehend, mit dem Kreise \(A'B'C'\) einen Winkel gleich \(ABC^{\wedge}ADC\), und der andere, durch \(A'\) und \(B'\) gehend, mit dem Kreise \(A'C'B'\) einen Winkel gleich \(ACB^{\wedge}ADB\) macht.

\SecKey{11-s20}§. 20. Sind von der Figur, welche mit der gegebenen \(ABCDE\ldots\) kreisverwandt sein soll, bloss die Puncte \(A'\), \(B'\), \(C'\), nicht aber zugleich der positive Sinn ihrer Ebene \(p'\), gegeben, so ist der jedem \NFolio{MB2}{272}vierten Puncte \(D\) in \(p\) entsprechende Punct \(D'\) in \(p'\) im Allgemeinen zweideutig, und es können daher, jenachdem man den einen oder den anderen Sinn der Drehung in \(p'\) für den positiven nimmt, zwei verschiedene die drei ersten Puncte gemein habende Figuren \(A'B'C'D'E'\ldots\) und \(A'B'C'D''E''\ldots\) construirt werden, deren jede mit \(ABCDE\ldots\) kreisverwandt ist, und die es daher auch unter sich sind.

\emph{Zu jeder ebenen Figur \(ABCDE\ldots\) lässt sich demnach in ihrer Ebene eine ihr kreisverwandte \(A'B'C'D'E'\ldots\) construiren, von welcher mit drei Puncten \(A\), \(B\), \(C\) der ersteren die entsprechenden Puncte \(A'\), \(B'\), \(C'\) zusammenfallen, während dadurch, dass man einen und denselben Sinn der Ebene als den positiven für die eine Figur und als den negativen für die andere nimmt, die übrigen Puncte \(D'\), \(E'\), \(\ldots\), im Allgemeinen wenigstens, von den entsprechenden \(D\), \(E\), \(\ldots\) verschieden sind.}

\SecKey{11-s21}§. 21. Das gegenseitige Verhalten zweier solcher Figuren bietet mehreres Merkwürdige dar, was nicht nur an sich, sondern auch des später Folgenden willen, eine nähere Betrachtung verdient.

1) Bezeichnet man, wie bisher, die Centralpuncte der beiden Figuren mit \(M\) und \(N'\), so sind nach \Go{or-11-s9}{§. 9}, weil jeder der Puncte \(A\), \(B\), \(C\) sich selbst entsprechen soll, die Dreiecke \(MAB\) und \(N'BA\), \(MBC\) und \(N'CB\), \(MCA\) und \(N'AC\) einander ähnlich, aber auch gleich, weil
\[AB=BA,\]
u. s. w.; folglich
\[MA=N'B\quad\text{ und }\quad MC=N'B,\]
folglich
\[MA=MC,\quad\text{ und ebenso }\quad =MB,\]
sowie
\[N'A=N'B=N'C.\]
Es coïncidirt daher \(N'\) mit \(M\) im Mittelpuncte des durch \(A\), \(B\), \(C\) zu beschreibenden Kreises, welchen man \(k\) nenne.

Allerdings kann den Proportionen
\[MA:MB:MC=N'A:\text{ etc. }=1:1:1\]
auch dadurch genügt werden, dass man \(M\) und \(N'\) unendlich entfernt annimmt. Alsdann aber entspricht einem unendlich entfernten Puncte \(M\) oder \(N\) der einen Figur ein unendlich entfernter \(M'\) oder \(N'\) der anderen, und die zwei Figuren sind folglich einander nicht bloss kreisverwandt, sondern auch ähnlich (\Go{or-11-s5}{§. 5}) und gleich und decken einander, da die Dreiecke \(ABC\) und \(A'B'C'\) coïncidiren.

\NFolio{MB2}{273}2) Nach dem Lehrsatze in \Go{or-11-s9}{§. 9} sind ferner die Dreiecke \(MAD\) und \(N'D'A\), gleich \(MD'A\), einander ähnlich und gleichnamigen, also jetzt entgegengesetzten Sinnes (wie es auch \(MAB\) und \(MBA\), u. s. w. waren), folglich (nach \Go{or-11-s8}{§. 8}, Zus.) der Winkel
\[AMD=-D'MA=AMD',\]
und es verhält sich
\[MD:MA=MA:MD'.\]
Je zwei einander entsprechende Puncte \(D\) und \(D'\) liegen daher mit \(M\) in einer Geraden und auf einerlei Seite von \(M\) dergestalt, dass \(MA\) oder der Halbmesser des Kreises \(k\) die mittlere Proportionallinie zwischen \(MD\) und \(MD'\) ist, oder, was dasselbe ist: je zwei einander entsprechende Puncte liegen in einem Durchmesser des \(k\) und theilen ihn harmonisch.

\Figs{\OneFig{MB2_273.2}{2}}
Ebenso wie \(A\), \(B\), \(C\), entspricht daher auch jeder andere Punct des Kreises \(k\) sich selbst, und jedem Puncte innerhalb des \(k\) entspricht ein Punct ausserhalb, und umgekehrt. Der einem vierten Puncte \(D\) entsprechende \(D'\) ist folglich dann und nur dann mit \(D\) coïncident, wenn \(D\) im Kreise \(ABC\) liegt.

3) Aus der in 2) erhaltenen Relation zwischen \(D\) und \(D'\) folgt, dass, wenn dem \(D\) in der einen Figur der Punct \(D'\) in der anderen entspricht, dem \(D'\), als einem Puncte der ersteren Figur, der Punct \(D\) in der letzteren entsprechen wird. Das Entsprechen der beiden Figuren ist daher ein sogenanntes involutorisches.

4) Je zwei Paare entsprechender Puncte, wie \(D\), \(D'\) und \(E\), \(E'\), liegen in einem Kreise \(i\) (vergl. \Go{or-fig-MB2_273.2}{Fig. 2}); denn es ist
\[MD.MD'=MA^{2}=ME.ME'.\]
Auf gleiche Weise erhellt, dass auch der jedem anderen Puncte des \(i\) entsprechende Punct in \(i\) enthalten ist, und daher \(i\) sich selbst zum entsprechenden Kreise hat. Ist \(F\) einer der beiden Durchschnitte des \(i\) mit \(k\), so coïncidirt \(F'\) mit \(F\), und die Gerade \(MFF'\) wird eine Tangente des \(i\). Der durch zwei Paare entsprechender Puncte zu beschreibende Kreis entspricht demnach sich selbst und schneidet den Kreis \(k\) rechtwinklig, sowie umgekehrt jeder den \(k\) rechtwinklig schneidende Kreis sich selbst entspricht.

5) Für je zwei einander entsprechende Kreise ist \(M\) der eine der beiden Aehnlichkeitspuncte. Dies erhellt am leichtesten in dem Falle, wenn \(M\) ausserhalb des einen, und damit auch ausserhalb des \NFolio{MB2}{274}anderen Kreises liegt (\Go{or-11-s6}{§. 6}, \emph{c}). Denn die zwei alsdann von \(M\) an den einen Kreis zu ziehenden Tangenten müssen, als sich selbst entsprechende Gerade, auch den anderen berühren; folglich u. s. w.

\SecKey{11-s22}§. 22. \Sp{Folgerungen und Zusätze}. \emph{a}) Ist \(X\) (vergl. \Go{or-fig-MB2_274.3}{Fig. 3}) irgend ein Punct des Kreises \(k\) und daher ein sich selbst entsprechender, so sind die Dreiecke \(MDX\) und \(MXD'\) einander ähnlich, und es verhält sich deshalb
\[MD:DX=MX:XD'.\]
Dies gibt den bekannten Satz, dass von einem Puncte \(X\) eines Kreises zum anderen das Verhältniss \(DX:XD'\) zwischen den Abständen des \(X\) von zwei festen Puncten \(D\) und \(D'\), durch welche ein Durchmesser des Kreises harmonisch getheilt wird, unverändert, gleich \(MD:MX\), bleibt.

\Figs{\OneFig{MB2_274.3}{3}}
Mittelst derselben Figur lässt sich auch der umgekehrte Satz darthun, dass der ebene Ort eines Punctes \(X\), dessen Abstände von zwei festen Puncten \(D\) und \(D'\) der Ebene in einem gegebenen Verhältnisse gleich \(e:1\) stehen, ein Kreis ist, welcher die Linie \(DD'\) rechtwinklig und harmonisch schneidet. Denn bestimmt man in der Geraden \(DD'\) den Punct \(M\) also, dass der Winkel
\[DXM=DD'X\]
wird, so entstehen die zwei einander ähnlichen Dreiecke \(MDX\) und \(MXD'\), und es verhält sich daher
\[MD:MX=MX:MD'=DX:XD'=e:1,\]
mithin
\[MD:MD'=ee:1,\]
und es ist folglich \(M\) eben so, wie \(D\) und \(D'\), ein fester Punct. Deshalb, und weil
\[MX=MD:e=e.MD',\]
ist der Ort von \(X\) ein Kreis, welcher \(M\) zum Mittelpuncte hat. Bezeichnen endlich \(H\) und \(J\) die Durchschnitte dieses Kreises mit \(DD'\), so hat man
\[DH:HD'=DJ:JD'=e:1,\]
und es sind folglich \(D\), \(D'\) und \(H\), \(J\) zwei harmonirende Paare von Puncten.

\emph{b}) Sowie daher, wenn \(A\), \(B\), \(C\) feste Puncte sind, der durch die Gleichung
\[2.ABCX=0\] \NFolio{MB2}{275}bestimmte Ort von \(X\) ein Kreis ist (\Go{or-11-s14}{§. 14}, \emph{a}), so ist es auch der durch die Gleichung
\[(ABCX)=1\tag{\(a\)}\]
d. i. durch die Proportion
\[AX:XC=AB:BC\]
bestimmte Ort. Bei ersterer Gleichung sind \(A\), \(B\), \(C\) Puncte des Kreises selbst; bei letzterer ist nur \(B\) ein solcher, indem der Proportion Genüge geschieht, wenn \(B\) statt \(X\) gesetzt wird, während durch \(A\) und \(C\) ein Durchmesser des Kreises harmonisch getheilt wird.

\emph{c}) In vorliegender Abhandlung werden, wie schon erinnert worden (\Go{or-11-s10}{§. 10}, \emph{d}), alle Linien in absolutem Sinne genommen, so dass zwischen \(AB\) und \(BA\) kein Unterschied statt hat. Berücksichtigt man aber diesen Unterschied, so kann das vorige \((ABCX)\) ebensowohl gleich \(-1\), als gleich \(+1\) sein, da ein Doppelverhältniss nach der willkürlichen Annahme der von einander unabhängigen Richtungen der vier Geraden, in denen seine vier Linien begriffen sind, ebensowohl einen negativen, als einen positiven Exponenten haben kann; und man muss daher, um beide gleich mögliche Werthe zusammenzufassen,
\[(ABCX)^{2}=1\]
statt des vorigen (\emph{a}) schreiben.

Auf solche Weise tritt aber auch hier das schon in \Go{or-11-s13}{§. 13} bemerkte logarithmische Verhältniss der Gleichungen mit Doppelwinkeln zu den entsprechenden Gleichungen mit Doppelverhältnissen wieder hervor, indem die Gleichung, welche mit Hülfe eines Doppelwinkels ausdrückt, dass \(X\) irgend ein Punct eines Kreises ist, nicht einfach
\[ABCX=0\quad\text{ oder }\quad =180^{\circ},\]
sondern
\[2.ABCX=0\]
war.

\emph{d}) Wird der durch die Gleichung
\[\EqKey{or-eq-1008-1}(ADBX)=1\tag{1}\]
bestimmte Ort von \(X\) im Raume überhaupt genommen, so ist er die Kugelfläche, welche durch Drehung des durch \Go{or-eq-1008-1}{(1)} zugleich ausgedrückten in der Ebene \(ADB\) enthaltenen Kreises um \(AB\) als Axe entsteht. Eben so sind
\[\EqKey{or-eq-1008-2}(CDAX)=1\tag{2}\]
und
\[\EqKey{or-eq-1008-3}(BDCX)=1\tag{3}\] \NFolio{MB2}{276}die Gleichungen zweier anderer Kugelflächen, welche die Geraden \(CA\) und \(BC\) zu Axen haben und daher die Ebene \(ABC\) rechtwinklig schneiden. Da in jeder von ihnen beiden der Punct \(D\) liegt, so schneiden sie einander (vergl. \Go{or-fig-MB2_276.4}{Fig. 4}) in einem durch \(D\) gehenden die Ebene \(ABC\) rechtwinklig, etwa in \(F\) und \(G\), treffenden Kreise \(h\), von welchen\Sic{63} \(FG\) ein Durchmesser ist.

Dieser Kreis wird demnach durch die Gleichungen \Go{or-eq-1008-2}{(2)} und \Go{or-eq-1008-3}{(3)} in Verbindung, also auch durch die damit identische Doppelproportion
\[AX:BX:CX=AD:BD:CD\tag{\(h\)}\]
ausgedrückt; und weil mit (\emph{h}) auch der Gleichung \Go{or-eq-1008-1}{(1)} Genüge geschieht, so schneiden sich die drei Kugelflächen \Go{or-eq-1008-1}{(1)}, \Go{or-eq-1008-2}{(2)} und \Go{or-eq-1008-3}{(3)} in einem und demselben Kreise \(h\).

\Figs{\OneFig{MB2_276.4}{4}}
\emph{e}) Weil \(F\) und \(G\) in \(h\) liegen, und sie daher Oerter von \(X\) in (\emph{h}) sind, so verhalten sich
\[\EqKey{or-eq-1011-4}AF:BF:CF=AG:BG:CG=AD:BD:CD.\tag{4}\]

Deshalb, und weil \(F\) und \(G\) zugleich Puncte der Ebene \(ABC\) sind, ist der durch die Gleichung
\[(FAGX)=1\tag{\(k\)}\]
ausgedrückte Kreis \(k\) der Kreis \(ABC\) selbst, indem die mit (\emph{k}) identische Proportion
\[FX:GX=FA:GA\]
erfüllt wird, nicht nur wenn \(A\), sondern auch, wegen \Go{or-eq-1011-4}{(4)}, wenn \(B\) oder \(C\) statt \(X\) gesetzt wird. Dabei fallen nach \emph{b}) \(F\) und \(G\) in einen Durchmesser des Kreises und theilen ihn harmonisch.

\emph{Die Kreise \(k\) und \(h\) haben daher eine solche Lage gegen einander, dass ihre Ebenen sich rechtwinklig schneiden, dass in die Durchschnittslinie dieser Ebenen zwei Durchmesser der Kreise fallen, und dass der eine dieser Durchmesser den anderen harmonisch theilt.} Hiernach kann man, wenn der eine Kreis \(k\), und von dem anderen \(h\) der eine seiner beiden Durchschnitte \(F\) und \(G\) mit der Ebene des \(k\) gegeben sind, den Kreis \(h\) sofort construiren, und es muss folglich die ihn ausdrückende Proportion (\emph{h}), in welcher \(A\), \(B\), \(C\) Puncte des \(k\), und \(X\), \(D\) Puncte des \(h\) sind, gültig bleiben, wo auch die Puncte \(A\), \(B\), \(C\) in \(k\) genommen werden mögen. Nennen wir daher zwei Kreise, die in der eben beschriebenen gegenseitigen Lage sind, \Sp{zwei conjugirte Kreise}, so können wir den Satz aufstellen:

\NFolio{MB2}{277}\emph{Sind in zwei conjugirten Kreisen \(A\), \(B\) irgend zwei Puncte des einen, und \(X\), \(Y\) irgend zwei Puncte des anderen, so verhält sich}
\[AX:BX=AY:BY\FnM{or5}\]\par\nobreak \FnT{or5}{\emph{Chasles}, Traité de géométrie supérieure, art. 795.}

\noindent \emph{und es ist daher}
\[(AXBY)=1.\]

\SecKey{11-s23}§. 23. Die im \Go{or-11-s21}{§. 21} betrachtete specielle gegenseitige Lage zweier kreisverwandten Figuren gewinnt dadurch ein allgemeineres Interesse, dass man je zwei kreisverwandte Figuren in jene specielle Lage gegen einander bringen kann. Man lasse zu dem Ende die Ebene \(p'\) der einen Figur mit der Ebene \(p\) der anderen also zusammenfallen, dass der negative Sinn in \(p'\) mit dem positiven in \(p\) identisch wird, verschiebe sodann \(p'\) auf \(p\), bis \(N'\) mit \(M\) coïncidirt, und drehe zuletzt \(p'\) in sich um \(M\), bis irgend zwei einander entsprechende Puncte, \(A\) und \(A'\), mit \(M\) in einer Geraden und auf einerlei Seite von \(M\) liegen. Denn dann werden dieselbe Lage gegen \(M\) auch je zwei andere entsprechende Puncte, \(B\) und \(B'\), etc. haben, und die mittleren Proportionallinien zwischen \(MA\) und \(MA'\), zwischen \(MB\) und \(MB'\), etc. werden von gleicher Grösse, die man \(c\) nenne, sein. Jeder Punct des in \(p\) um \(M\) als Mittelpunct und mit \(c\) als Halbmesser beschriebenen Kreises, und kein anderer, wird folglich mit dem ihm entsprechenden Puncte zusammenfallen.

\SecKey{11-s24}§. 24. In eine andere noch merkwürdigere Lage können wir die jetzt mit \(p\) auf besagte Weise coïncidirende Ebene \(p'\) gegen \(p\) versetzen, wenn wir sie parallel mit \(p\) und ohne Drehung in sich fortführen, so dass ihr bisher mit \(M\) coïncidirender Centralpunct \(N'\) ein auf \(p\) in \(M\) errichtetes Perpendikel von einer Länge gleich \(c\) beschreibt. Am Ende dieser Bewegung, wo
\[MN'=c\]
geworden, haben \(MA\) und \(N'A'\), ebenso wie anfangs, noch einerlei Richtung. Die Dreiecke \(AMN'\) und \(MN'A'\) liegen daher in einer und derselben auf \(p\) und \(p'\) normalen Ebene, sind folglich (vergl. \Go{or-fig-MB2_277.5}{Fig. 5}) resp. bei \(M\) und \(N'\) rechtwinklig und deshalb und wegen der Proportion
\[AM:MN'=MN':N'A'\] \NFolio{MB2}{278}einander ähnlich. Mithin ist der Winkel
\[AN'M=MA'N'=90^{\circ}-N'MA',\]
und es schneiden sich daher \(MA'\) und \(N'A\) rechtwinklig. Aus analogem Grunde schneiden sich auch \(MB'\) und \(N'B\), \(MC'\) und \(N'C\), etc. unter rechten Winkeln. Die Durchschnittspuncte selbst, die man resp. \(A_1\), \(B_1\), \(C_1\), etc. nenne, liegen folglich auf einer Kugelfläche, von welcher \(MN'\) ein Durchmesser ist.

\Figs{\OneFig{MB2_277.5}{5}}
\emph{Somit erscheinen die zwei ebenen Figuren \(ABC\ldots\) und \(A'B'C'\ldots\) als die stereographischen Projectionen einer und derselben, das eine Mal aus \(N'\), das andere Mal aus \(M\) betrachteten, sphärischen Figur \(A_1B_1C_1\ldots\)}, und man sieht hieraus leicht, wie man mit Anwendung einer Kugelfläche und durch blosses Ziehen gerader Linien zu einem Systeme von Puncten \(A\), \(B\), \(\ldots\) in einer Ebene \(p\) ein ihm in einer anderen Ebene \(p'\) nach dem Gesetz entsprechendes System \(A'\), \(B'\), \(\ldots\), dass die Dreiecke \(MAB\) und \(N'B'A'\), u. s. w. einander ähnlich sind (\Go{or-11-s9}{§. 9}), construiren kann.

Man lege nämlich die zwei Ebenen \(p\) und \(p'\) mit ihren Puncten \(M\) und \(N'\) berührend an eine Kugelfläche, so dass \(MN'\) ein Durchmesser der Kugel wird, projicire hierauf die in \(p\) gegebenen Puncte \(A\), \(B\), \(\ldots\) von \(N'\) aus auf die Kugelfläche, und diese Projectionen \(A_1\), \(B_1\), \(\ldots\) von \(M\) aus auf die Ebene \(p'\), und es werden die damit erhaltenen Puncte die gesuchten \(A'\), \(B'\), \(\ldots\) sein.

Zugleich entspringt aus dieser Construction ein neuer Beweis für die Kreisverwandtschaft der beiden Figuren. Denn es ist eine schon von \emph{Ptolemäus} gekannte Eigenschaft der stereographischen Projection, dass bei ihr jeder Kreis auf der Kugelfläche sich wieder als Kreis projicirt, so wie umgekehrt jeder Kreis in der Projectionsebene, auf die Kugelfläche projicirt, einen Kreis gibt.

Eben so folgt aus einer anderen Haupteigenschaft der stereographischen Projection, aus der Aehnlichkeit zwischen den kleinsten Theilen einer sphärischen Figur und den entsprechenden Theilen in der Projection, dass, wie schon in \Go{or-11-s5}{§. 5} gezeigt worden, dieselbe Eigenschaft auch kreisverwandten Figuren zukommen muss.

Da hiernach unter denselben Winkeln, unter welchen sich zwei Kreise auf der Kugel schneiden, sich auch die projicirten Kreise in der Ebene begegnen (vergl. \Go{or-11-s14}{§. 14}, \emph{e}), so ist, wenn einem innerhalb der Kugelfläche befindlichen Auge die positiven Sinne, nach denen die Winkel auf dieser Fläche und die Winkel in der die Fläche berührenden Projectionsebene gerechnet werden, identisch erscheinen,
\[ABC^{\wedge}ADC=A_1B_1C_1^{\wedge}A_1D_1C_1.\]

\NFolio{MB2}{279}Wenn man daher eben so, wie
\[ABC^{\wedge}ADC=ABCD\]
war (\Go{or-11-s14}{§. 14}, \emph{c}), auch den von zwei Kugelkreisen \(A_1B_1C_1\) und \(A_1D_1C_1\) in \(A_1\) gebildeten Winkel kurz durch \(A_1B_1C_1D_1\) ausdrückt, so werden zwischen Ausdrücken solcher Art bei einem System von Puncten auf einer Kugelfläche alle die Relationen stattfinden, welche wir in \Go{or-11-s13}{§. 13} und \Go{or-11-s14}{§. 14}, \emph{a}), \emph{b}), \emph{d}) bei einer ebenen Figur zwischen Doppelwinkeln erhalten haben. --- So werden z. B., da durch vier nicht in einer Ebene begriffene Puncte immer eine Kugelfläche beschrieben werden kann, von den vier Kreislinien, welche man durch je drei solcher vier Puncte legen kann, je zwei sich unter denselben Winkeln, wie die jedesmal zwei übrigen schneiden.

\SecKey{11-s25}§. 25. Eine sphärische Figur und ihre stereographische Projection haben aber mit kreisverwandten Figuren nicht bloss das gegenseitige Entsprechen von Kreisen und die Aehnlichkeit in den kleinsten Theilen gemein, \emph{sondern es ist auch, wie bei letzteren Figuren, jedes Doppelverhältniss zwischen vier Puncten auf der Kugel dem Doppelverhältnisse zwischen den stereographischen Projectionen dieser Puncte gleich.}

Der Beweis dieser, wie es scheint, bisher noch nicht bemerkten Gleichheit lässt sich folgendergestalt führen. --- Wegen der rechten Winkel bei \(M\) und \(A_1\) in \Go{or-fig-MB2_277.5}{Fig. 5} ist
\[N'A.N'A_1=MN'^{2},\]
und ebenso
\[N'B.N'B_1=MN'^{2},\]
folglich
\[N'A:N'B=N'B_1:N'A_1.\]

Deshalb und wegen der Identität der Winkel \(AN'B\) und \(A_1N'B_1\) sind die Dreiecke \(AN'B\) und \(B_1N'A_1\) einander ähnlich; folglich
\[AB:N'B=B_1A_1:N'A_1,\]
und ebenso
\[CB:N'B=B_1C_1:N'C_1;\]
folglich
\[AB:BC=(A_1B_1:B_1C_1):(N'A_1:N'C_1),\]
und ebenso
\[AD:DC=(A_1D_1:D_1C_1):(N'A_1:N'C_1);\]
folglich
\[(ABCD)=(A_1B_1C_1D_1).\]

\SecKey{11-s26}\NFolio{MB2}{280}§. 26. \Sp{Zusätze}. \emph{a}) Mit Hülfe dieser aus dem Begriffe der stereographischen Projection unmittelbar gefolgerten Gleichheit entsprechender Doppelverhältnisse in den Figuren \(AB\ldots\) und \(A_1B_1\ldots\) kann sehr leicht noch die Aehnlichkeit in den kleinsten Theilen und das Entsprechen von Kreisen bei diesen Figuren bewiesen werden.

Denn ist \(ABC\), und daher auch \(A_1B_1C_1\), ein unendlich kleines Dreieck, und sind resp. \(D\) und \(D_1\) zwei endlich von diesen Dreiecken entfernte Puncte, so verhält sich
\[AD:DC=A_1D_1:D_1C_1=1:1;\]
folglich ist
\[(ABCD)=AB:BC\quad\text{ und }\quad (A_1B_1C_1D_1)=A_1B_1:B_1C_1,\]
folglich
\[AB:BC=A_1B_1:B_1C_1;\]
und eben so wird bewiesen, dass
\[BC:CA=B_1C_1:C_1A_1.\]
Mithin sind \(ABC\) und \(A_1B_1C_1\), d. h. je zwei einander entsprechende unendlich kleine Dreiecke, einander ähnlich.

Liegen ferner die Puncte \(A_1\), \(B_1\), \(C_1\), \(D_1\) der Kugelfläche in der genannten Folge in einem Kreise, so ist nach einem Satze des \emph{Ptolemäus}
\[A_1B_1.D_1C_1+A_1D_1.B_1C_1=B_1D_1.C_1A_1\]
oder
\[(A_1B_1D_1C_1)+(A_1D_1B_1C_1)=1;\]
folglich auch
\[\EqKey{or-eq-1030-alpha}(ABDC)+(ADBC)=1,\tag{\(\alpha\)}\]
woraus, da der Satz des Ptolemäus auch umgekehrt gilt, die Kreislage der Puncte \(A\), \(B\), \(C\), \(D\) fliesst.

\emph{b}) Der ptolemäische Satz und dessen Umkehrung können sehr einfach mit Hülfe des in \Go{or-11-s16}{§. 16} gegebenen Satzes bewiesen werden, dass in einem Dreiecke, dessen Winkel gleich \(ABCD\), \(BCAD\), \(CABD\) sind, die gegenüberliegenden Seiten sich wie
\[AC.BD,\quad BA.CD,\quad CB.AD\]
verhalten. Denn liegen die Puncte \(A\), \(B\), \(C\), \(D\) in dieser Folge in einem Kreise, und ist daher
\[\EqKey{or-eq-1031-1}ABCD=180^{\circ},\tag{1}\]
also ein Winkel des Dreiecks gleich \(180^{\circ}\), so ist die ihm gegenüberliegende Seite der Summe der beiden anderen gleich, folglich
\[\EqKey{or-eq-1031-2}BA.CD+CB.AD=AC.BD,\tag{2}\] \NFolio{MB2}{281}welches der directe Satz ist. Und da umgekehrt aus der Relation \Go{or-eq-1031-2}{(2)} zwischen den Seiten des Dreiecks die Winkelgleichung \Go{or-eq-1031-1}{(1)} folgt (\Go{or-11-s16}{§. 16}, Folg. \emph{a}), so muss auch der umgekehrte Satz bestehen.

\emph{c}) Der ptolemäische Satz und seine Umkehrung sind für die Kreisverwandtschaft insofern noch von besonderem Werthe, \emph{als ihnen zufolge diese Verwandtschaft auch dadurch definirt werden kann, dass jedes Doppelverhältniss zwischen je vier Puncten der einen Ebene dem Doppelverhältnisse zwischen den entsprechenden Puncten der anderen gleich ist.} Denn sind \(A\), \(B\), \(C\), \(D\) vier in einem Kreise auf einander folgende Puncte, und besteht daher zwischen ihnen nach dem directen ptolemäischen Satze die Gleichung \Go{or-eq-1031-2}{(2)} oder \Go{or-eq-1030-alpha}{(\(\alpha\))}, so muss nach dieser Definition dieselbe Gleichung auch zwischen \(A'\), \(B'\), \(C'\), \(D'\) Gültigkeit haben, und es müssen folglich nach dem umgekehrten Satze \(A'\), \(B'\), \(C'\), \(D'\) in Kreislage sein.

Auf gleiche Art kann, wie hier noch bemerkt werden mag, \emph{die Kreisverwandtschaft auch durch die Gleichheit entsprechender Doppelwinkel definirt werden}; denn der Satz, dass, wenn \(A\), \(B\), \(C\), \(D\) in einem Kreise liegen, \(ABCD\) gleich null, oder gleich \(180^{\circ}\) ist, gilt ebenfalls auch umgekehrt.

\emph{d}) Bei dem vorhin gegebenen Beweise des umgekehrten Satzes des Ptolemäus wurde stillschweigend die Bedingung hinzugedacht, dass die vier Puncte \(A\), \(B\), \(C\), \(D\) in einer Ebene liegen. Es ist aber sehr bemerkenswerth, \emph{dass diese Bedingung gar nicht zugesetzt zu werden braucht}, sondern eine Folge der Gleichung \Go{or-eq-1031-2}{(2)} oder \Go{or-eq-1030-alpha}{(\(\alpha\))} selbst ist. Denn beschreibt man durch \(A\), \(B\), \(C\), \(D\), was immer möglich ist, eine Kugelfläche und projicirt hierauf diese vier Puncte stereographisch auf eine Ebene nach \(A_{\prime}\), \(B_{\prime}\), \(C_{\prime}\), \(D_{\prime}\), so ist nach Obigem
\[(ABDC)=(A_{\prime}B_{\prime}D_{\prime}C_{\prime})\quad\text{ und }\quad (ADBC)=(A_{\prime}D_{\prime}B_{\prime}C_{\prime}).\]
Besteht daher zwischen \(A\), \(B\), \(C\), \(D\) die Gleichung \Go{or-eq-1030-alpha}{(\(\alpha\))}, so wird diese auch durch die vier Puncte \(A_{\prime}\), \(B_{\prime}\), \(C_{\prime}\), \(D_{\prime}\) der Ebene erfüllt, und es müssen daher letztere, wie in \emph{b}) gezeigt worden, in einem Kreise \(k_{\prime}\) liegen. Es ist aber dieser Kreis die stereographische Projection des auf der Kugel durch \(A\), \(B\), \(C\) zu beschreibenden Kreises \(k\), und da \(D_{\prime}\) ein Punkt von \(k_{\prime}\) ist, so muss \(D\) in \(k\) liegen; folglich u. s. w.

Eben so kann, wenn bei vier Puncten \(A\), \(B\), \(C\), \(D\) im Raume, \(ABCD\) stets als abgekürzter Ausdruck des Winkels \(ABC^{\wedge}ADC\) genommen wird, die Gleichung \(ABCD=0\), oder \(=180^{\circ}\), wie von selbst einleuchtet, nicht anders bestehen, als wenn \(A\), \(B\), \(C\), \(D\) in einer Ebene und darin in einem Kreise liegen.

\ShortRule
\NFolio{MB2}{282}\Head{\HeadMark{11-h1037}{Kreisverwandtschaft sphärischer Figuren}Kreisverwandtschaft sphärischer Figuren.}
\SecKey{11-s27}§. 27. Nach \Go{or-11-s24}{§§. 24} und \Go{or-11-s25}{25} hat eine sphärische Figur mit ihrer stereographischen Projection auf eine Ebene alle die Grössen und Beziehungen gemein, welche zwei ebenen kreisverwandten Figuren gemeinschaftlich zukommen. Wir können daher die Kreisverwandtschaft, die wir bisher auf ebene Figuren beschränkten, auch auf sphärische ausdehnen, indem wir eine ebene Figur und eine sphärische, oder zwei sphärische kreisverwandt nennen, wenn jedem Kreise der einen ein Kreis in der anderen entspricht.

Bedeuten demnach \(\sigma\) und \(\sigma'\) zwei sphärische Figuren, \(\pi\) und \(\pi'\) ihre stereographischen Projectionen auf irgend welche Ebenen, so sind \(\sigma\) und \(\pi\), ingleichen \(\sigma'\) und \(\pi'\), kreisverwandt. Sind es daher noch \(\pi\) und \(\pi'\), so sind es auch \(\sigma\) und \(\sigma'\), und umgekehrt folgt aus der Kreisverwandtschaft zwischen \(\sigma\) und \(\sigma'\) die zwischen \(\pi\) und \(\pi'\). Hieraus können wir in Verbindung mit den Sätzen in \Go{or-11-s24}{§§. 24} und \Go{or-11-s25}{25} weiter schliessen:

\emph{In zwei kreisverwandten sphärischen Figuren sind je zwei einander entsprechende Doppelverhältnisse, so wie je zwei dergleichen Doppelwinkel, einander gleich.} Denn sind \(\sigma\) und \(\sigma'\), also auch \(\pi\) und \(\pi'\), kreisverwandt, so ist jedes Doppelverhältniss in \(\sigma\) dem entsprechenden in \(\pi\), dieses dem entsprechenden in \(\pi'\), und dieses dem entsprechenden in \(\sigma'\) gleich. Ebenso wird der Beweis für entsprechende Doppelwinkel geführt, nur dass ein solcher hier stets in der am Ende des vorigen Paragraphen angegebenen Bedeutung genommen wird. Und da hiernach je zwei Kreise der einen Figur sich unter Winkeln von derselben Grösse, wie die entsprechenden Kreise der anderen schneiden, \emph{so sind, ebenso wie zwei kreisverwandte ebene Figuren (vergl.} \Go{or-11-s14}{§. 14}, \emph{e), auch zwei sphärische in ihren kleinsten Theilen einander ähnlich.}

\emph{Ist umgekehrt in zwei sphärischen Figuren \(\sigma\) und \(\sigma'\) jedes Doppelverhältniss der einen dem entsprechenden der anderen gleich, so sind die Figuren kreisverwandt.} Denn unter der gemachten Voraussetzunng\Sic{64} ist auch jedes Doppelverhältniss in \(\pi\) dem entsprechenden in \(\pi'\) gleich; folglich sind \(\pi\) und \(\pi'\) kreisverwandt (\Go{or-11-s26}{§. 26}, \emph{c}), folglich auch \(\sigma\) und \(\sigma'\). --- \emph{Auf gleiche Art folgt die Kreisverwandtschaft zwischen \(\sigma\) und \(\sigma'\) auch aus der Gleichheit je zweier entsprechender Doppelwinkel.}

\SecKey{11-s28}§. 28. \emph{Ist ein System von Puncten \(A\), \(B\), \(C\), \(D\), \(\ldots\) einer Kugelfläche \(s\) gegeben, und sind von den entsprechenden Puncten einer} \NFolio{MB2}{283}\emph{anderen Kugelfläche \(s'\) irgend drei, etwa \(A'\), \(B'\), \(C'\), und überdies die Sinne beider Flächen} (\Go{or-11-s29}{§. 29}) \emph{gegeben, so kann man eben so, wie bei ebenen Figuren, zu jedem vierten Puncte \(D\) in \(s\) den entsprechenden \(D'\) in \(s'\) unzweideutig finden.}

Sind nämlich (vergl. \Go{or-fig-MB2_283.6}{Fig. 6}) \(P\) und \(P'\) irgend zwei Puncte in \(s\) und \(s'\), \(Q\) und \(Q'\) deren Gegenpuncte, so lege man in \(P\) und \(P'\) an \(s\) und \(s'\) zwei berührende Ebenen \(p\) und \(p'\), projicire auf \(p\) von \(Q\) aus die Puncte \(A\), \(B\), \(C\), \(D\) nach \(a\), \(b\), \(c\), \(d\), und auf \(p'\) von \(Q'\) aus die Puncte \(A'\), \(B'\), \(C'\) nach \(a'\), \(b'\), \(c'\), und bestimme nach \Go{or-11-s19}{§. 19}, Zus. \emph{b}) in \(p'\) den dem \(d\) entsprechenden Punct \(d'\), indem man hierbei die Sinne in \(p\) und \(p'\) einerlei mit den Sinnen der in \(p\) und \(p'\) bei \(P\) und \(P'\) fallenden Elemente von \(s\) und \(s'\) nimmt. Die Projection des \(d'\) von \(Q'\) aus auf \(s'\) wird alsdann der gesuchte Punct \(D'\) sein.

\Figs{\OneFig{MB2_283.6}{6}}
Auch kann man \(D'\) geradezu, wie in \Go{or-11-s19}{§. 19}, Zus. \emph{b}), durch Construction zweier Kreise \(A'D'C'\) und \(A'D'B'\) auf der Fläche \(s'\) erhalten, welche mit Rücksicht auf die vorausgesetzten Sinne in \(s\) und \(s'\) den Winkelgleichungen
\[ABCD=A'B'C'D'\quad\text{ und }\quad ACBD=A'C'B'D'\]
Genüge thun.

\SecKey{11-s29}§. 29. Im Bisherigen ist bis auf \Go{or-11-s24}{§§. 24} und \Go{or-11-s28}{28} bei Winkelbestimmungen stets nur der Sinn in einer Ebene, nicht aber der Sinn in einer Kugelfläche, in Betracht gekommen. Es ist aber der letztere ein von dem ersteren wohl zu unterscheidender Begriff. Denn eben so, wie ein in einem Kreise sich nach einem und demselben Sinne bewegender Punct von einem Elemente zum anderen die Richtung seiner Bewegung ändert, und es deshalb angemessen erscheint, bei dieser Bewegung für den Begriff, welcher dem Begriffe der \Sp{Richtung} bei einem sich in einer Geraden bewegenden Puncte entspricht, ein anderes Wort, \Sp{Sinn}, zu gebrauchen: so ist auch bei einer Kugelfläche der Sinn von einem Flächenelemente zum anderen verschieden, und es sollte eigentlich ein neuer Ausdruck gewählt werden, um den Complex dieser verschiedenen Sinne aller Elemente einer Kugelfläche zu bezeichnen, auf dieselbe Art, wie das Wort Sinn den Inbegriff der verschiedenen Richtungen aller Elemente eines Kreises darstellt. In Ermangelung eines mir hierzu geeignet scheinenden \NFolio{MB2}{284}Ausdruckes mag vor der Hand das Wort \Sp{Sinn} auch in dieser potenzirten Bedeutung angewendet werden.

Bei einer Kreisbewegung ist mit der Richtung, nach welcher ein Element des Kreises beschrieben wird, die Richtung des nächstfolgenden, mit dieser die Richtung des weiterhin folgenden, u. s. w. und damit der Sinn der Bewegung gegeben. Sind daher \(A\) und \(B\) zwei einander unendlich nahe Puncte eines Kreises, so ist durch die Folge \(AB\) zugleich sein Sinn gegeben; es ist nämlich derjenige, nach welchem ein den Kreis beschreibender Punct, nachdem er durch \(A\) gegangen, zunächst durch \(B\) geht. Ist dagegen \(AB\) ein endlicher Bogen des Kreises (vergl. \Go{or-fig-MB2_284.7}{Fig. 7}), so wird durch die Folge \(AB\) ohne weitere Bemerkung der Sinn noch nicht bestimmt, sondern erst nach Zutritt eines dritten Punctes \(C\), also durch die Folge \(ABC\), als wonach ein den Kreis beschreibender und dabei von \(A\) ausgehender Punct zunächst nach \(B\) und dann erst nach \(C\) gelangen soll. Auch kann man, was auf dasselbe hinauskommt, von \(A\) aus die Puncte \(B\) und \(C\) auf eine den Kreis im Gegenpuncte von \(A\) berührende Gerade nach \(b\) und \(c\) projiciren und, indem man durch die Folge \(bc\) die Richtung jedes Elementes dieser Geraden ausgedrückt annimmt, den durch \(ABC\) ausgedrückten Sinn des Kreises als denjenigen definiren, der mit der Richtung des Elementes übereinstimmt, welches der Kreis mit der Geraden gemein hat.

\Figs{\OneFig{MB2_284.7}{7}}
Aehnlicherweise lässt sich nun auch der Sinn einer Kugelfläche bestimmen. Wie beim Kreise, ist auch hier mit dem Sinne irgend eines Elementes der Fläche der Sinn jedes an dasselbe grenzenden Elementes, hiermit der Sinn jedes weiterhin folgenden Elementes, und solchergestalt der Sinn der Fläche selbst gegeben, so dass, wenn \(A\), \(B\), \(C\) drei einander unendlich nahe Puncte der Fläche und daher in einem Elemente derselben begriffen sind, die jedoch nicht in einem Kreise von endlicher Grösse liegen dürfen, durch eine ihrer Combinationen, wie \(ABC\), der Sinn der Kugelfläche bestimmt ist. Sind aber nicht alle drei Puncte einander unendlich nahe, so wird durch \(ABC\) zwar der Sinn des endlichen Kugelkreises, in dem sie enthalten sind, ohne Weiteres aber noch nicht der Sinn der Fläche selbst bestimmt. Dieses geschieht erst durch Hinzufügung eines vierten Punctes \(D\) der Fläche, welcher mit den drei ersteren nicht in einem Kreise liegt.

Um nun den durch irgend eine Aufeinanderfolge aller vier Puncte, etwa durch \(ABCD\), ausgedrückten Sinn der Fläche sich \NFolio{MB2}{285}zur Anschauung zu bringen, lege man auf analoge Art, wie beim Kreise, durch den Gegenpunct von \(A\), welcher \(A_1\) heisse, eine die Kugel berührende Ebene, projicire auf diese von \(A\) aus die Puncte \(B\), \(C\), \(D\) nach \(b\), \(c\), \(d\) und nehme als Sinn des Elementes, welches die Kugelfläche mit der Berührungsebene gemein hat, den durch die Folge \(bcd\) bestimmten Sinn der Ebene. Denn somit ist, wie schon erinnert worden, der Sinn auch für jedes andere Element, so wie der Sinn der Fläche selbst bestimmt.

Wir wollen hiernach, wenn bei einer Lage der Kugel, in welcher \(A\) ihr oberster und \(A_1\) ihr unterster Punct ist, die Kreisbewegung \(bcd\), also auch die \(BCD\), nach der Rechten geht, den durch \(ABCD\) ausgedrückten Sinn der Kugelfläche einen Sinn nach der Rechten nennen. Es leuchtet aber ein, dass alsdann auch bei einer solchen Lage der Kugel, in welcher die Richtung von \(A\) nach \(B\) von oben nach unten geht, die Kreisbewegung \(BCD\) nach rechts, und die Richtung \(CD\), wenn sie nach vorn liegt, nach rechts gehend erscheinen wird; und es lässt sich daher der nach rechts (links) gehende Sinn auch dadurch definiren, dass, wenn \(A\) oben, \(B\) unten und \(CD\) vorn liegt, die Linie \(CD\) nach der Rechten (Linken) gerichtet ist.

\SecKey{11-s30}§. 30. Untersuchen wir noch, bei welchen Veränderungen der Aufeinanderfolge der vier Buchstaben der durch \(ABCD\) ausgedrückte Sinn einer Kugelfläche sich in den entgegengesetzten verwandelt.

Weil die Folgen \(cbd\) und \(bdc\) den entgegengesetzten Sinn der Folge \(bcd\) ausdrücken, so wird auch jeder der Sinne \(ACBD\) und \(ABDC\) dem \(ABCD\) entgegengesetzt sein.

Man sieht ferner ohne Mühe, dass, wenn bei nach unten gerichteter Linie \(AB\) die Linie \(CD\) nach rechts gehend erscheint, dieselbe Linie \(CD\) bei nach unten gerichteter Linie \(BA\) nach links gerichtet sich zeigen wird, und dass daher die Sinne \(ABCD\) und \(BACD\) einander entgegengesetzt sind.

Werden demnach im Ausdrucke des Sinnes einer Kugelfläche durch die Folgen von vier Puncten der Fläche die zwei ersten, oder, wie wir vorhin sahen, die zwei mittleren, oder die zwei letzten Puncte gegenseitig vertauscht, so verwandelt sich damit der Sinn in den entgegengesetzten. Durch fortgesetzte Vertauschung je zweier nächstfolgenden Buchstaben des Ausdruckes \(ABCD\) können aber alle übrigen 23 aus \(A\), \(B\), \(C\), \(D\) zu bildenden Permutationen erhalten werden, und man wird somit in den Stand gesetzt, diejenigen unter ihnen, welche mit \(ABCD\) einerlei Sinn ausdrücken, und deren es elf gibt, von den übrigen zwölf, welche den entgegengesetzten Sinn \NFolio{MB2}{286}darstellen, abzusondern. Man erhält auf solche Weise dieselben zwei Gruppen, die ich in meinem Baryc. Calcul \GoV{I}{or-1.1-s20}{§. 20} aufgestellt habe.

\SecKey{11-s31}§. 31. Ist zu einem System von Puncten auf einer Kugelfläche \(s_1\) ein kreisverwandtes System \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) auf einer anderen Kugelfläche \(s\) construirt worden, und dieses also, dass man, \(A\), \(B\), \(C\) willkürlich annehmend, jeden der übrigen Puncte \(D\), \(E\), \(\ldots\) durch Uebertragung gewisser Winkel von \(s_1\) auf \(s\) bestimmt hat (\Go{or-11-s28}{§. 28} zu Ende): so kann man, eben so wie in \Go{or-11-s20}{§. 20} bei ebenen Figuren, von denselben \(A\), \(B\), \(C\) ausgehend, für die übrigen Puncte von den vorigen \(D\), \(E\), \(\ldots\) verschiedene Oerter \(D'\), \(E'\), \(\ldots\) finden, indem man bei dieser zweiten Construction die Winkel auf \(s\) nach einem dem vorigen entgegengesetzten Sinne rechnet. Man erhält somit die zwei einander kreisverwandten Figuren \(ABCDE\ldots\) und \(ABCD'E'\ldots\) auf derselben Kugelfläche \(s\), von denen die eine durch die andere unzweideutig bestimmt wird.

Um die gegenseitigen Beziehungen dieser zwei Figuren, welche man \(\sigma\) und \(\sigma'\) nenne, näher zu untersuchen, projicire man sie von einem beliebigen Puncte \(O\) der Kugelfläche aus auf eine die Fläche im Gegenpuncte von \(O\) berührende Ebene und bezeichne diese Projectionen mit \(\pi\) und \(\pi'\), die, weil \(\sigma\) und \(\sigma'\) einander kreisverwandt sind, es gleichfalls sein werden (\Go{or-11-s27}{§. 27}). Da ferner den Puncten \(A\), \(B\), \(C\) in \(\sigma\) dieselben Puncte in \(\sigma'\) entsprechen, so werden auch die Projectionen von \(A\), \(B\), \(C\), als Puncte in \(\pi\), sich selbst zu entsprechenden in \(\pi'\) haben, und die Figuren \(\pi\) und \(\pi'\) werden daher in derselben Beziehung, wie die in \Go{or-11-s21}{§. 21} betrachteten, zu einander stehen. Jeder der Puncte, welcher mit den Projectionen von \(A\), \(B\), \(C\) in einem Kreise liegt, und kein anderer Punct der Ebene, wird hiernach sich selbst entsprechen; das Entsprechen überhaupt wird ein involutorisches sein; u. s. w. Wegen der Kreisverwandtschaft zwischen \(\pi\), \(\pi'\), \(\sigma\), \(\sigma'\) müssen aber alle diese Beziehungen zwischen \(\pi\) und \(\pi'\) auch zwischen \(\sigma\) und \(\sigma'\) statt haben, und wir schliessen somit auf nachstehende Eigenschaften zweier in derselben Kugelfläche begriffenen kreisverwandten Figuren, welche drei Puncte \(A\), \(B\), \(C\) als sich selbst entsprechend, gemein haben:

1) Ausser \(A\), \(B\), \(C\) entspricht auch noch jeder andere Punct sich selbst, welcher mit diesen dreien in einem Kreise \(k\) liegt. Je zwei andere einander entsprechende Puncte der Kugelfläche liegen auf verschiedenen Seiten dieses \(k\).

2) Die zwei Figuren sind in Involution.

\NFolio{MB2}{287}3) Je zwei Paare entsprechender Puncte liegen in einem Kreise. Ein solcher Kreis entspricht sich selbst und schneidet den Kreis \(k\) rechtwinklig. Umgekehrt entsprechen sich alle Puncte eines den \(k\) rechtwinklig schneidenden Kreises paarweise, und somit der Kreis sich selbst.

\Sp{Weitere Folgerungen}. 4) Sei \(D\) einer der beiden Pole des \(k\), so entspricht jeder durch \(D\) gelegte Hauptkreis sich selbst, weil er den \(k\) rechtwinklig schneidet; er enthält mithin auch den dem \(D\) entsprechenden und nach 1) von \(D\) verschiedenen Punct \(D'\). Da nun alle durch \(D\) gelegten Hauptkreise sich im Gegenpuncte von \(D\) schneiden, so ist \(D'\) mit diesem Gegenpuncte identisch, und es sind daher die Pole des \(k\) zwei einander entsprechende Puncte.

5) Wenn zwei in derselben Ebene enthaltene Systeme von Puncten in Involution sind, so fallen ihre Centralpuncte zusammen. Denn entspricht dem unendlich entfernten Puncte \(U\) der Ebene, als einem Puncte des zweiten Systemes, der Punct \(M\) im ersten, so entspricht auch dem \(U\), als einem Puncte des ersten Systemes, der Punct \(M\) im zweiten.

Diesem Satze gemäss hat ein System von Puncten, welche in einem durch die Pole \(D\) und \(D'\) gehenden Hauptkreise oder Meridiane begriffen sind, mit dem ihm entsprechenden und daher in demselben Meridiane, also mit dem vorigen in einerlei Ebene enthaltenen Systeme einen gemeinsamen Centralpunct \(M\), den wir jetzt zu bestimmen suchen wollen.

6) Heissen \(F\) und \(G\) die Durchschnitte des in Betracht gezogenen Meridians mit dem Kreise \(k\) (vergl. \Go{or-fig-MB2_287.8}{Fig. 8}), so ist, weil jeder dieser zwei Puncte nach 1) sich selbst entspricht, das Dreieck \(MFG\) dem \(MGF\) ähnlich (\Go{or-11-s9}{§. 9}), folglich \(MFG\) ein gleichschenkliges Dreieck, und \(M\) ein Punct der Axe \(DD'\).

Die Bestimmung von \(M\) in \(DD'\) ist aber zweideutig, jenachdem man nämlich die gleichnamigen Sinne der zwei in derselben Ebene einander entsprechenden Systeme entweder einerlei, oder einander entgegengesetzt annimmt, und wonach zu jedem Puncte \(X\) der Meridianebene der entsprechende \(X'\) so zu bestimmen ist, dass die Dreiecke \(MFX\) und \(MX'F\) einander ähnlich ähnlich\Sic{65} und entweder stets einerlei, oder stets verschiedenen Sinnes werden (\Go{or-11-s9}{§. 9}), \(X'\) selbst \NFolio{MB2}{288}aber nur dann unzweideutig sich ergibt, wenn, wie gegenwärtig, \(X\), und damit auch \(X'\), ein Punct des Meridians ist.

\Figs{\OneFig{MB2_287.8}{8}}
7) Nun sind die Sinne der Dreiecke \(MFG\) und \(MGF\) stets einander entgegengesetzt, wo auch \(M\) in der Axe \(DD'\) liegen mag, den einzigen Fall ausgenommen, wenn \(M\) der Durchschnitt \(T\) von \(DD'\) mit \(FG\) ist, da durch drei in einer Geraden liegende Puncte \(T\), \(F\), \(G\) ein Sinn der Ebene nicht ausgedrückt wird. Bei der ersten der zwei vorhin gemachten Annahmen, dass nämlich die Sinne der Dreiecke \(MFX\) und \(MX'F\) stets einerlei sein sollen, muss folglich \(M\) mit \(T\) coïncidiren.

8) Bei der zweiten der vorigen Annahmen sind dieselben einander ähnlichen Dreiecke entgegengesetzten Sinnes, folglich der Winkel
\[FMX'=-XMF=FMX,\]
folglich
\[XMX'=0,\]
und es liegen daher \(X\) und \(X'\) mit \(M\) in einer Geraden. Ist aber \(X\) ein dem \(F\) unendlich naher Punct des Meridians, so ist, weil \(F\) sich selbst entspricht, auch \(X'\) ein solcher, und die Gerade \(XX'\) wird eine Tangente des Meridians. Der Ort von \(M\) für die zweite Annahme, welcher \(S\) heisse, ist folglich der Durchschnitt der in \(F\) an den Meridian gelegten Tangente mit \(DD'\).

9) Die Puncte \(T\) und \(S\) kann man auch als den Mittelpunct des Kreises \(k\) und als die Spitze der die Kugelfläche in demselben Kreise berührenden Kegelfläche definiren, und es erhellt aus dem Voranstehenden, wie man mittelst des einen oder des anderen dieser zwei Puncte für jeden Punct \(X\) eines jeden Meridians, d. i. für jeden Punct \(X\) der Kugelfläche, den entsprechenden \(X'\) leicht finden kann. --- Mit Hülfe von \(T\) geschieht dieses, wenn man, wegen der Aehnlichkeit und der Gleichsinnigkeit der Dreiecke \(TDX\) und \(TX'D'\), in der Meridianebene des \(X\) den Winkel
\[D'TX'=XTD\]
macht, oder, was auf dasselbe hinauskommt, wenn man den zweiten Durchschnitt \(X''\) von \(XT\) mit der Kugelfläche bestimmt und im Hauptkreise \(DX\) den Bogen
\[DX'=X''D\]
macht. Und denselben Punct \(X'\) erhält man mittelst \(S\) noch einfacher als zweiten Durchschnitt von \(SX\) mit der Kugelfläche.

10) Liegen die Puncte \(X\), \(Y\), \(\ldots\) der Kugelfläche in einem Kreise, so sind auch \(X'\), \(Y'\), \(\ldots\) in einem solchen enthalten, wegen der Kreisverwandtschaft beider Systeme; und da zu Folge der eben \NFolio{MB2}{289}gemachten Construction \(X'\) und \(X''\), und eben so \(Y'\) und \(Y''\), u. s. w. gegen die Axe \(DD'\) eine symmetrische Lage haben, so liegen \(X''\), \(Y''\), \(\ldots\) in einem dem \(X'Y'\ldots\) gleichen Kreise. Bezeichnen wir daher die drei Systeme, zu denen die Puncte \(X\), \(X'\), \(X''\) gehören, resp. mit \(\sigma\), \(\sigma'\), \(\sigma''\), so sind, ebenso wie \(\sigma\) und \(\sigma'\), auch \(\sigma\) und \(\sigma''\) kreisverwandt, und überdies auch in Involution, da dem \(X''\), als einem Puncte des \(\sigma\), der Punct \(X\) in \(\sigma''\) entspricht.

11) Für die zwei Systeme \(\sigma\) und \(\sigma''\) sind \(T\) und \(S\) gleichfalls die beiden Centralpuncte, jedoch mit Vertauschung ihrer vorigen Rollen. Denn bedeuten \(X\), \(Y\) zwei Puncte eines Meridiankreises, so sind in dessen Ebene die Dreiecke \(TXY\) und \(TY''X''\) einander ähnlich und verschiedenen Sinnes, dagegen die Dreiecke \(SXY\) und \(SY''X''\) einander ähnlich und einerlei Sinnes. Auch unterscheidet sich die Verwandtschaft zwischen \(\sigma\) und \(\sigma''\) von der zwischen \(\sigma\) und \(\sigma'\) noch dadurch, dass in jedem Meridiane bei letzterer von gewissen zwei Puncten (\(F\) und \(G\)) ein jeder sich selbst entspricht, bei ersterer aber es keinen sich selbst entsprechenden Punct gibt.

Dass übrigens durch \(T\) und \(S\) der Durchmesser \(DD'\) harmonisch getheilt wird, ist ohne Weiteres einleuchtend, und ich setze nur noch hinzu, dass, sowie \(S\) die Spitze einer die Kugel in einem Kreise, dessen Mittelpunct \(T\), berührenden Kegelfläche ist, \(T\) als die Spitze einer imaginären Kegelfläche angesehen werden kann, welche die Kugel in einem imaginären Kreise, dessen Mittelpunct \(S\) ist, berührt, und dass die Summe der Quadrate der Halbmesser beider Kreise gleich \(-ST^{2}\) ist.

12) Projicirt man, sei es von \(S\), oder von \(T\) aus, als Centrum, einen Kugelkreis auf die Kugelfläche selbst, so erhält man nach 9) wiederum einen Kreis. Dies gibt, weil nach der verschiedenen Annahme des Kreises \(k\) der Punct \(S\) jeder beliebige ausserhalb, und der Punct \(T\) jeder beliebige innerhalb der Kugelfläche sein kann, den bemerkenswerthen Satz: \emph{Ist von den zwei Schnitten einer Kegelfläche mit einer Kugelfläche der eine ein Kreis, so ist es auch der andere.}

Man kann hieraus noch folgern, \emph{dass, wenn durch zwei Kreise, deren Ebenen nicht parallel sind, eine Kegelfläche beschrieben werden kann, sie auch in einer Kugelfläche liegen, und umgekehrt.}

\ShortRule
\NFolio{MB2}{290}\Head{\HeadMark{11-h1076}{Kreisverwandtschaft zwischen Figuren im Raume überhaupt}Kreisverwandtschaft zwischen Figuren im Raume überhaupt.}
\SecKey{11-s32}§. 32. Unter der Annahme, dass die Kreisverwandtschaft auch auf den Raum von drei Dimensionen ausgedehnt werden kann, so dass, wenn bei zwei solchen Räumen irgend vier Puncte des einen in einem Kreise liegen, immer auch die vier entsprechenden des anderen in einem Kreise begriffen sind, können wir, ohne noch die Realität dieser Annahme erwiesen zu haben (vergl. unten \Go{or-11-s35}{§. 35}), mit Hülfe der im Vorigen für kreisverwandte sphärische Figuren gefundenen Eigenschaften auf nachstehende Eigenschaften der Kreisverwandtschaft im Raume schliessen.

1) Liegen fünf Puncte \(A\), \(B\), \(C\), \(D\), \(E\) des einen Raumes \(r\) in einer Kugelfläche \(\alpha\), so lässt sich auch durch die entsprechenden fünf Puncte \(A'\), \(B'\), \(C'\), \(D'\), \(E'\) des anderen \(r'\) eine Kugelfläche beschreiben; \emph{es entspricht daher jeder Kugelfläche des einen Raumes eine Kugelfläche im anderen.}

\Sp{Beweis}. Man beschreibe die Kreise \(ABC\) und \(ADE\), die sich, als zwei in \(\alpha\) enthaltene Kreise, ausser in \(A\) noch in einem Puncte \(F\) dieser Fläche schneiden werden. Unter der gemachten Annahme werden mithin auch \(A'\), \(B'\), \(C'\), \(F'\) und \(A'\), \(D'\), \(E'\), \(F'\) in Kreisen liegen. Beschreibt man daher durch \(A'\), \(B'\), \(C'\), \(D'\) eine Kugelfläche, so liegt in dieser auch \(F'\), nämlich als Punct des Kreises \(A'B'C'\); in derselben Fläche liegt folglich auch der Kreis \(A'D'F'\), mithin auch der Punct \(E'\), als ein Punct des letzteren Kreises.

2) Da hiernach der durch irgend vier Puncte in \(r\) zu beschreibenden Kugelfläche die durch die entsprechenden vier Puncte in \(r'\) bestimmte Kugelfläche nach dem Gesetze der Kreisverwandtschaft entspricht, so ist nach \Go{or-11-s27}{§. 27} jedes zwischen vier Puncten des einen Raumes stattfindende Doppelverhältniss dem von den entsprechenden vier im anderen Raume gebildeten gleich. Und dasselbe gilt auch von Doppelwinkeln, wenn diese in derselben Bedeutung wie auf Kugelflächen (ebend.) genommen werden; d. h. \emph{je zweien sich in zwei Puncten schneidenden Kreisen des Raumes \(r\) entsprechen in \(r'\) zwei Kreise, welche sich in zwei Puncten unter denselben Winkeln wie erstere schneiden.}

3) Wenn \(A\), \(B\), \(C\), also auch, wenigstens im Allgemeinen, \(A'\), \(B'\), \(C'\) einander unendlich nahe liegen, so sind die Dreiecke \(ABC\) und \(A'B'C'\) einander ähnlich, da sie als Elemente zweier \NFolio{MB2}{291}kreisverwandter Kugelflächen angesehen werden können (\Go{or-11-s27}{§. 27}). Mithin sind auch je zwei entsprechende nach allen Dimensionen unendlich kleine Tetraëder einander ähnlich, indem die vier das eine begrenzenden Dreiecke den entsprechenden vier Dreiecken des anderen ähnlich sind. \emph{Ueberhaupt also sind je zwei kreisverwandte räumliche Figuren, ebenso wie ebene und sphärische, in ihren kleinsten Theilen einander ähnlich.}

4) Hieraus folgt noch, dass die Winkel, unter denen sich in dem einen Raume zwei Kreise, --- wenn auch nur in einem Puncte ---, oder ein Kreis und eine Kugelfläche, oder zwei Kugelflächen schneiden, den Winkeln gleich sind, unter denen sich die entsprechenden Kreise und Kugelflächen im anderen Raume schneiden.

\SecKey{11-s33}§. 33. Die in \Go{or-11-s3}{§. 3} in Bezug auf kreisverwandte ebene Figuren gemachten Schlüsse gelten, wie man leicht wahrnimmt, unverändert auch bei räumlichen Figuren, und es müssen daher, wenn die Kreisverwandtschaft mit der Aehnlichkeit nicht zusammenfallen soll, gewissen zwei endlich entfernten Puncten in \(r\) und \(r'\) --- den Centralpuncten \(M\) und \(N'\) dieser Räume --- zwei unendlich entfernte \(M'\) und \(N\) in \(r'\) und \(r\) nach unbestimmt bleibenden Richtungen entsprechen.

Hiernach entspricht der Kugelfläche \(MABN\) die Kugelfläche \(M'A'B'N'\), d. i. jeder durch \(M\) gelegten Ebene eine durch \(N'\) gehende Ebene, und ebenso jeder Geraden durch \(M\) eine Gerade durch \(N'\), und umgekehrt; wobei zugleich einleuchtet, dass von je zwei durch \(M\) und \(N'\) gelegten einander entsprechenden Ebenen die Centralpuncte, die ihnen für sich, als Ebenen, deren Puncte in kreisverwandter Beziehung stehen, zukommen, mit den Centralpuncten \(M\) und \(N'\) der beiden Räume identisch sind.

In Verbindung mit \Go{or-11-s9}{§. 9} folgt hieraus, dass für je zwei Paare entsprechender Puncte in \(r\) und \(r'\), wie \(A\) und \(A'\), \(B\) und \(B'\), die Dreiecke \(MAB\) und \(N'B'A'\) einander ähnlich sind, dass mithin, wie bei zwei ebenen kreisverwandten Systemen von Puncten, so auch bei zwei räumlichen je zwei der Linien \(N'A'\), \(N'B'\), \(N'C'\), \(\ldots\) Winkel von derselben Grösse mit einander bilden, wie die entsprechenden unter den Linien \(MA\), \(MB\), \(MC\), \(\ldots\), und dass erstere Linien den letzteren umgekehrt proportional sind.

\SecKey{11-s34}§. 34. Soll daher zu einem Systeme von Puncten \(A\), \(B\), \(C\), \(\ldots\) im Raume \(r\) ein ihm kreisverwandtes System in \(r'\) construirt werden, und werden dabei noch die Centralpuncte \(M\) und \(N'\) beider Räume \NFolio{MB2}{292}als gegeben vorausgesetzt, so ziehe man durch \(N'\) gerade Linien \(a'\), \(b'\), \(c'\), \(\ldots\) nach solchen Richtungen, dass das System \(a'\), \(b'\), \(c'\), \(\ldots\) dem von den Richtungen \(MA\), \(MB\), \(MC\), \(\ldots\) gebildeten gleich wird, dass also das eine System entweder geradezu, oder nach Verwandlung seiner Richtungen in die entgegengesetzten, mit dem anderen zur Deckung gebracht werden kann. Man nehme hierauf \(A'\) in \(a'\) willkürlich und bestimme dann \(B'\) in \(b'\), \(C'\) in \(c'\), u. s. w. dergestalt, dass auch hinsichtlich der durch die Richtungen bestimmten Vorzeichen, sich
\[N'B':N'A'=MA:MB,\quad N'C':N'A'=MA:MC,\]
u. s. w. verhält.

Dass nun das auf solche Weise erhaltene System \(A'\), \(B'\), \(C'\), \(\ldots\) dem gegebenen \(A\), \(B\), \(C\), \(\ldots\) in der That kreisverwandt ist, lässt sich auf nachstehende Weise darthun. --- In Folge der Construction sind die Dreiecke \(N'B'A'\), \(N'C'B'\), \(N'D'C'\), \(N'A'D'\) resp. den Dreiecken \(MAB\), \(MBC\), \(MCD\), \(MDA\) ähnlich. Hieraus fliesst ebenso, wie in \Go{or-11-s10}{§. 10}, \emph{d}, die Gleichheit der Doppelverhältnisse \((ABCD)\) und \((A'B'C'D')\), d. i. die Gleichheit je zweier Doppelverhältnisse zwischen entsprechenden Puncten. Liegen daher die Puncte \(A\), \(B\), \(C\), \(D\) in dieser Folge in einem Kreise, und ist mithin
\[(ABDC)+(ADBC)=1\]
(\Go{or-11-s26}{§. 26}, \emph{a}), so besteht dieselbe Gleichung auch zwischen \(A'\), \(B'\), \(C'\), \(D'\), woraus wir schliessen (\Go{or-11-s26}{§. 26}, \emph{d}), dass, wie es die Kreisverwandtschaft erfordert, auch letztere vier Puncte in der genannten Folge in einem Kreise enthalten sind.

\SecKey{11-s35}§. 35. \Sp{Zusätze}. \emph{a}) Wie man sieht, ist hierdurch zugleich die Realität der Kreisverwandtschaft im Raume bewiesen (\Go{or-11-s32}{§. 32}), sowie auch der den Sätzen in \Go{or-11-s26}{§. 26}, \emph{c} und \Go{or-11-s27}{§. 27} analoge Satz, \emph{dass die Kreisverwandtschaft im Raume durch die Gleichheit entsprechender Doppelverhältnisse definirt werden kann.}

Da ferner bei zwei Systemen, deren jedes aus vier nicht in einer Ebene liegenden Puncten besteht, durch die vier Puncte eines jeden sich eine Kugelfläche beschreiben lässt, und aus der Gleichheit entsprechender Doppelwinkel in beiden Systemen auf die Kreisverwandtschaft (\Go{or-11-s27}{§. 27}) und damit auf die Gleichheit der Doppelverhältnisse beider Systeme geschlossen werden kann, \emph{so muss die im Früheren für ebene und sphärische Figuren erwiesene Definition der Kreisverwandtschaft durch Gleichheit entsprechender Doppelwinkel auch für räumliche Figuren Geltung haben.}

\NFolio{MB2}{293}\emph{b}) Bei der in \Go{or-11-s34}{§. 34} ausgeführten Construction bleiben folgende Stücke des Systemes in \(r'\) der Willkür überlassen: 1) der Ort von \(A'\); 2) die durch \(N'A'\) zu legende Ebene, in welcher \(B'\) enthalten sein soll; 3) die Seite der Linie \(N'A'\) in dieser Ebene, auf welcher \(B'\), und 4) die Seite dieser Ebene selbst, auf welcher \(C'\) liegen soll. Nachdem man aber die Wahl über diese vier Stücke getroffen hat, ist das System in \(r'\) vollkommen bestimmt. Denn mit den drei ersten Stücken und dem Winkel \(AMB\), welchem der Winkel \(A'N'B'\) gleich ist, ist die Richtung \(N'B'\) bestimmt, und mit dieser Richtung ist es der Ort von \(B'\) durch die Proportion
\[MB:MA=N'A':N'B'.\]
Mit dem vierten Stücke und den Winkeln \(AMC\) und \(BMC\) ergibt sich hierauf die Richtung von \(N'C'\), indem der von \(N'A'\), \(N'B'\), \(N'C'\) gebildete körperliche Winkel dem von \(MA\), \(MB\), \(MC\) gebildeten gleich sein muss; die Länge von \(N'C'\) aber folgt aus einer der vorigen analogen Proportion. Ebenso, wie \(C'\), lässt sich dann auch jeder der übrigen Puncte, z. B. \(D'\), unzweideutig finden, da, jenachdem \(C\) und \(D\) auf einerlei oder verschiedenen Seiten der Ebene \(MAB\) sind, auch \(C'\) und \(D'\) auf einerlei oder verschiedenen Seiten der Ebene \(N'A'B'\) liegen müssen, und somit die Seite letzterer Ebene, auf welcher \(D'\) liegt, bestimmt ist.

\emph{c}) Sind in \(r'\) ausser dem Centralpuncte \(N'\) noch die Stücke 1) und 2), d. i. der Punct \(A'\) und die Ebene \(N'A'B'\), nicht aber auch die Bestimmungen 3) und 4) gegeben, so kann man in \(r'\) \emph{vier} verschiedene Systeme construiren, deren jedes mit dem gegebenen in \(r\) kreisverwandt ist. Denn den Punct \(B'\) kann man in der Ebene \(N'A'B'\) sowohl rechter, als linker Hand von der Geraden \(N'A'\), und den Punct \(C'\) sowohl vor, als hinter derselben Ebene annehmen.

\SecKey{11-s36}§. 36. Es ist nicht schwer, bei der in \Go{or-11-s34}{§. 34} gezeigten Construction eines einem gegebenen Systeme kreisverwandten Systemes die zu treffenden Abänderungen anzugeben, wenn nicht mehr die Centralpuncte des einen und des anderen unter die gegebenen Stücke gehören, oder, was auf dasselbe hinauskommt, wenn die den gegebenen Puncten \(M\) und \(N'\) entsprechenden Puncte \(M'\) und \(N\) endlich entfernt liegen, und daher jetzt noch gegeben sein müssen, da sie auch vorher in ihrer unendlichen Entfernung als zwei gegebene Puncte zu betrachten waren.

Um diese allgemeinere Aufgabe zu lösen, construire man zunächst ein System von Kreisen \(M'A'N'\), \(M'B'N'\), \(M'C'N'\), u. s. w., von denen sich je zwei in \(M'\) und \(N'\) unter denselben Winkeln, wie \NFolio{MB2}{294}die zwei entsprechenden unter den Kreisen \(MAN\), \(MBN\), \(MCN\), u. s. w. in \(M\) und \(N\), schneiden. Zu dem Ende lege man an letztere Kreise in \(M\) die geradlinigen Tangenten \(a\), \(b\), \(c\), \(\ldots\) und bestimme die positive Richtung einer jeden übereinstimmend mit der Richtung, welche das Element des von ihr berührten Kreises in \(M\), gemäss dem durch die Aufeinanderfolge der drei Buchstaben (\(MAN\), u. s. w.) ausgedrückten Sinne des Kreises, hat. Man construire hierauf, wie in \Go{or-11-s34}{§. 34}, ein dem Systeme der sich in \(M\) schneidenden Richtungen \(a\), \(b\), \(c\), \(\ldots\) gleiches System durch den Punct \(M'\) gehender Richtungen \(a'\), \(b'\), \(c'\), \(\ldots\) Das System von Kreisen, welche, durch \(M'\) und \(N'\) gehend, in \(M'\) die \(a'\), \(b'\), \(c'\), \(\ldots\) berühren und somit vollkommen bestimmt sind, --- dieses System wird, wenn man noch die Sinne der Kreise übereinstimmend mit den Richtungen der Tangenten \(a'\), \(b'\), \(c'\), \(\ldots\) in \(M'\) annimmt, das verlangte sein.

Weil die Sinne letzterer Kreise auch durch die Folgen \(M'A'N'\), \(M'B'N'\), u. s. w. ausgedrückt werden, so ist mit dem Sinne eines jeden zugleich noch bestimmt, auf welcher Seite der gemeinschaftlichen Sehne \(M'N'\) im ersten der Punct \(A'\), im zweiten der Punct \(B'\), u. s. w. liegen muss.

Der Punct \(A'\) kann im ersten Kreise auf der ihm zugehörigen Seite der Sehne \(M'N'\) beliebig genommen werden. Wird alsdann das Verhältniss
\[\frac{M'A'}{A'N'}:\frac{MA}{AN}=\alpha\]
gesetzt, so hat man zufolge der auch im Raume stattfindenden Gleichheit der Doppelverhältnisse zwischen entsprechenden Puncten
\[\frac{M'B'}{B'N'}=\alpha.\frac{MB}{BN},\quad \frac{M'C'}{C'N'}=\alpha.\frac{MC}{CN},\]
u. s. w.

Hiermit aber lassen sich die Puncte \(B'\), \(C'\), \(\ldots\), da noch die Seiten von \(M'N'\) bekannt sind, auf welchen sie in ihren Kreisen \(M'B'N'\), u. s. w. liegen müssen, unzweideutig finden, und die vorgesetzte Aufgabe ist daher gelöst.

\SecKey{11-s37}§. 37. Zählen wir noch, wie in \Go{or-11-s35}{§. 35}, \emph{b}, die Stücke auf, welche bei der eben gemachten Construction nach Willkür bestimmt werden können. Sie sind, wenn wir von dem Systeme in \(r'\) gar nichts als gegeben voraussetzen:

I) die Puncte \(M'\), \(N'\) und \(A'\), wodurch zugleich der Kreis \(M'A'N'\), die ihn in \(M'\) berührende Gerade \(a'\), und durch die letztgenannte \NFolio{MB2}{295}Folge der drei Puncte die positive Richtung von \(a'\) gegeben sind;

II) die durch \(a'\) gehende Ebene, in welcher \(b'\) liegen soll, oder die Ebene \(a'b'\). Weil \(a'\) und \(b'\) die Kreise \(M'A'N'\) und \(M'B'N'\) in \(M'\) berühren, so berührt diese Ebene die Kugelfläche \(M'A'N'B'\), welche \(s'\) heisse, in \(M'\). Der Mittelpunct von \(s'\) ist der gegenseitige Durchschnitt der Axe des Kreises \(M'A'N'\) und des in \(M'\) auf der Ebene \(a'b'\) errichteten Perpendikels; denn beide Linien sind Axen von \(s'\). Hiernach ist mit dem Kreise \(M'A'N'\) und der Ebene \(a'b'\) zugleich \(s'\) gegeben, und es kann daher als zweites Stück statt der Ebene \(a'b'\) auch die Kugelfläche \(s'\) genommen werden;

III) die Seite von \(a'\) in der Ebene \(a'b'\), auf welcher der positive Theil der Richtung \(c'\Sic{66}\) fallen soll, oder --- weil der von \(M'\) durch \(B'\) bis \(N'\) gehende Kreisbogen (vergl. \Go{or-fig-MB2_295.9}{Fig. 9}) und der positive Theil seiner Tangente \(b'\) auf einerlei Seite der Ebene \(M'A'N'a'\) fallen --- die Bestimmung, in welchem der zwei Theile der durch den Kreis \(M'A'N'\) getheilten Kugelfläche \(s'\) der Punct \(B'\) liegen soll;

IV) die Seite der Ebene \(a'b'\), auf welche der positive Theil der Richtung \(c'\) fallen soll, die Bestimmung also, ob dieser Theil bei seinem Ausgange von \(M'\) zunächst in die von \(a'b'\) in \(M'\) berührte Kugel \(s'\) eindringen soll, oder nicht, oder --- weil bei stattfindendem Eindringen, und nur dann, der von \(M'\) durch \(C'\) bis \(N'\) gehende Bogen im Innern von \(s'\) begriffen ist --- die Bestimmung, ob \(C'\) innerhalb oder ausserhalb der Kugelfläche \(s'\) liegen soll.

\Figs{\OneFig{MB2_295.9}{9}}
\SecKey{11-s38}§. 38. \Sp{Zusätze und Folgerungen}. \emph{a}) Dass die unter I) bis IV) aufgezählten Stücke nach Willkür angenommen werden können, so dass nicht mittelst einiger derselben die übrigen in Folge der kreisverwandtschaftlichen Beziehungen zwischen beiden Figuren sich finden lassen, dies ist mit Rücksicht auf dasjenige, was bereits in \Go{or-11-s34}{§. 34} und \Go{or-11-s35}{§. 35}, \emph{b} über die Construction des einem gegebenen Systeme in einem Puncte sich schneidender Richtungen gleichen Systems bemerkt worden, ohne Weiteres einleuchtend. Soll daher zu einem gegebenen Systeme im Raume ein kreisverwandtes construirt werden, und sind für irgend drei Puncte \(M\), \(N\), \(A\) des ersteren \NFolio{MB2}{296}die ihnen entsprechenden \(M'\), \(N'\), \(A'\) des letzteren gegeben, so reichen diese noch nicht hin, um zu den übrigen Puncten des ersteren die entsprechenden des letzteren zu finden. Wollte man dagegen die irgend vier Puncten des ersteren Systems entsprechenden Puncte des letzteren willkürlich gegeben sein lassen, so wären der gegebenen Stücke zu viel, da zwischen diesen vier Puncten sich Doppelverhältnisse und Doppelwinkel bilden, welche den entsprechenden im ersteren Systeme gleich sein müssen. Wohl aber kann man alle auf \(M'\), \(N'\), \(A'\) folgenden Puncte \(B'\), \(C'\), \(\ldots\) des zweiten Systemes unzweideutig finden, wenn nächst jenen drei Puncten noch eine durch sie gehende Kugelfläche \(s'\), die einer gewissen durch \(M\), \(N\), \(A\) gehenden, etwa der noch den Punct \(B\) enthaltenden, Kugelfläche \(s\) entspricht, und ausserdem noch die zwei bloss Lagenverhältnisse betreffenden Stücke III) und IV) gegeben sind.

\emph{b}) Sind nicht zugleich letztere zwei Stücke, sondern bloss die drei Puncte \(M'\), \(N'\), \(A'\) und die Kugelfläche \(s'\) gegeben, so lassen sich damit ähnlicherweise, wie in \Go{or-11-s35}{§. 35}, \emph{c}, vier verschiedene Systeme construiren. Bezeichnet man nämlich die der \(s'\) entsprechende Kugelfläche \(MANB\) mit \(s\), die zwei Theile, in welche die Fläche \(s\) (\(s'\)) durch den Kreis \(MNA\) (\(M'N'A'\)) getheilt wird, mit \(\alpha\) und \(\beta\) (\(\alpha'\) und \(\beta'\)), die von \(s\) und \(s'\) eingeschlossenen Räume mit \(\gamma\) und \(\gamma'\), die ausserhalb \(s\) und \(s'\) befindlichen Räume mit \(\delta\) und \(\delta'\), so kann man den Puncten in \(\alpha\) und \(\beta\) entweder die Puncte in \(\alpha'\) und \(\beta'\), oder die in \(\beta'\) und \(\alpha'\), und dabei jedesmal den Puncten in \(\gamma\) und \(\delta\) entweder die Puncte in \(\gamma'\) und \(\delta'\), oder die in \(\delta'\) und \(\gamma'\) entsprechend setzen.

\emph{c}) Zu einem gegebenen Systeme von Puncten im Raume lassen sich daher immer noch drei andere ihm kreisverwandte construiren, dergestalt, dass erstens drei gewisse Puncte \(M\), \(N\), \(A\) des Systemes mit den ihnen in jedem der drei anderen Systeme entsprechenden Puncten identisch sind, und damit auch jeder andere Punct des Kreises \(MNA\), welcher \(k\) heisse, mit den drei ihm entsprechenden zusammenfällt, und dass zweitens eine gewisse durch \(M\), \(N\), \(A\) gehende Kugelfläche \(s\) in jedem der drei anderen Systeme sich selbst zur entsprechenden hat. Den vorhin mit \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) bezeichneten Flächen und Räumen des gegebenen Systemes können nämlich in dem zu construirenden entweder
\[\beta,\alpha,\gamma,\delta,\text{ oder }\beta,\alpha,\delta,\gamma,\text{ oder }\alpha,\beta,\delta,\gamma\]
entsprechend gesetzt werden.

Eine nähere mit keiner Schwierigkeit verbundene Untersuchung dieser drei Fälle, wobei ich von der Betrachtung in \Go{or-11-s31}{§. 31} ausging, hat mich zu nachstehenden Resultaten geführt.

\NFolio{MB2}{297}Das gegenseitige Entsprechen der Puncte ist in jedem der drei Fälle ein involutorisches. Die zwei Systeme haben daher stets einen gemeinschaftlichen Centralpunct (vergl. \Go{or-11-s31}{§. 31}, 5). Bezeichnen wir diesen mit \(O\) und einen beliebigen Punct des Kreises \(k\) mit \(E\), so ist in jedem der drei Fälle für je zwei einander entsprechende Puncte \(X\) und \(X'\)
\[OX.OX'=OE^{2}.\]

Im ersten Falle ist \(O\) die Spitze des Kegels, welcher die Kugel \(s\) im Kreise \(k\) berührt; \(X\) und \(X'\) liegen mit \(O\) in einer Geraden und auf einerlei Seite von \(O\).

Im zweiten Falle ist \(O\) der Mittelpunct des Kreises \(k\), und der Winkel \(XOX'\) wird von der Ebene dieses Kreises rechtwinklig halbirt.

Im dritten Falle ist \(O\) der Mittelpunct der Kugel \(s\); \(X\) und \(X'\) aber liegen, wie im ersten, mit \(O\) in einer Geraden und auf einerlei Seite von \(O\).

\emph{d}) Zwei kreisverwandte Systeme \(A\), \(B\), \(C\), \(\ldots\) und \(A'\), \(B'\), \(C'\), \(\ldots\) im Raume können immer in eine solche Lage gegen einander gebracht werden, dass erstens die Centralpuncte beider in einem Puncte \(O\) zusammenfallen, und somit die Producte \(OA.OA'\), \(OB.OB'\), \(OC.OC'\), u. s. w. von gleicher Grösse sind, die man gleich \(c^{2}\) setze; und dass zweitens von zwei Paaren entsprechender Puncte \(A\) und \(A'\), \(B\) und \(B'\) die zwei Puncte eines jeden mit \(O\) in einer Geraden und darin auf einerlei Seite von \(O\) liegen. Alsdann werden die zwei Puncte aller übrigen Paare \(C\) und \(C'\), \(D\) und \(D'\), u. s. w. entweder dieselbe Lage gegen \(O\), wie die jener zwei ersteren, haben, oder es werden alle die Winkel \(COC'\), \(DOD'\), u. s. w. von der Ebene \(OAA'BB'\) rechtwinklig halbirt werden.

Im ersteren dieser zwei Fälle entspricht jeder Punct der um \(O\) als Mittelpunct mit \(c\) als Halbmesser beschriebenen Kugelfläche, und kein anderer, sich selbst. Nächstdem entspricht ausser dieser Kugelfläche noch jede andere sie rechtwinklig schneidende Kugelfläche, und keine andere, sich selbst. --- Im letzteren Falle sind es die Puncte des um \(O\) mit \(c\) in der Ebene \(OAB\) zu beschreibenden Kreises, so wie die durch diesen Kreis zu legenden Kugelflächen, welche sich selbst entsprechen.

\ShortRule
\NFolio{MB2}{298}\Head{\HeadMark{11-h1114}{Von den aus der Kreisverwandtschaft entspringenden Aufgaben}Von den aus der Kreisverwandtschaft entspringenden Aufgaben.}
\SecKey{11-s39}§. 39. Der Hauptnutzen, den die Lehre von den Verwandtschaften der Figuren gewährt, besteht unstreitig darin, dass, wenn zwei Systeme von Puncten, als in einer gewissen Verwandtschaft zu einander stehend, bewiesen werden sollen, es nicht nöthig ist, für jedes Stück des einen Systems, welches eben dieser Verwandtschaft willen dem entsprechenden Stücke des anderen Systems gleich sein muss, diese Gleichheit besonders darzuthun, sondern dass immer aus einer viel geringeren Anzahl \(\nu\) solcher Gleichheiten auf die Gleichheit je zweier der übrigen einander entsprechenden Stücke geschlossen werden kann, und dass daher zu Folge jeder Verwandtschaft bei einem Systeme von \(n\) Puncten aus irgend \(\nu\) von einander unabhängigen Stücken, welche von einer durch die jedesmalige Verwandtschaft bedingten Beschaffenheit sind, alle übrigen Stücke von derselben Beschaffenheit gefunden werden können, indem man nämlich ein zweites System von \(n\) Puncten construirt, in welchem die \(\nu\) Stücke, welche den \(\nu\) gegebenen entsprechen, von gleicher Grösse mit den gegebenen sind. --- Dabei ist \(\nu\) eine von der Zahl \(n\), von der Art der Verwandtschaft und von dem Umstande, ob das System in einer Geraden, oder in einer Ebene, oder im Raume enthalten ist, abhängige Zahl.

Aus jeder Verwandtschaft entspringt demnach eine besondere Classe geometrischer Aufgaben. Im zweiten Abschnitte meines «barycentrischen Calculs» habe ich die Classen von Aufgaben, welche aus den fünf dort behandelten Verwandtschaftsarten hervorgehen, einzeln aufgeführt. Dass nun auch die Kreisverwandtschaft zu einer besonderen Classe von Aufgaben hinleitet, dies folgt im Betreff ebener Figuren sogleich aus dem Satze (\Go{or-11-s19}{§. 19}), dass, wenn zu einem Systeme von \(n\) Punkten \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) in einer Ebene ein ihm kreisverwandtes \(A'\), \(B'\), \(C'\), \(D'\), \(E'\), \(\ldots\) construirt werden soll, die drei Puncte \(A'\), \(B'\), \(C'\) willkürlich angenommen werden können, und dass es hinreicht, wenn für jeden der \(n-3\) übrigen Puncte \(D'\), \(E'\), \(\ldots\) zwei Doppelwinkel,
\[\begin{aligned}&\text{für }D'\text{ die Doppelwinkel }ABCD\text{ und }ACBD,\\&\text{für }E'\text{ die Doppelwinkel }ABCE\text{ und }ACBE,\end{aligned}\]
u. s. w. gegeben sind. Hat man aber mit diesen \(2n-6\) Doppelwinkeln das kreisverwandte System construirt, so hat man damit zugleich alle übrigen Doppelwinkel und alle Doppelverhältnisse des ursprünglichen Systems gefunden, indem diese Grössen in beiden \NFolio{MB2}{299}Systemen gleiche Werthe haben. Wenn man daher Doppelwinkel und Doppelverhältnisse, als Grössen, deren jede durch vier Puncte bestimmt wird, unter dem gemeinsamen Namen \Sp{Quaternionen} begreift, so müssen von jenen \(2n-6\) Doppelwinkeln alle übrigen Quaternionen des Systems als Functionen darstellbar sein. Man wird folglich, indem man \(2n-5\) Quaternionen des Systems als Functionen jener \(2n-6\) Doppelwinkel ausdrückt und aus diesen \(2n-5\) Gleichungen letztere Doppelwinkel eliminirt, zwischen den \(2n-5\) Quaternionen wenigstens eine Gleichung erhalten, und zwar nur eine, wenn je \(2n-6\) derselben von einander unabhängig sind.

\emph{Bei einem Systeme von \(n\) Puncten in einer Ebene können demnach, wenn von den durch sie gebildeten Quaternionen irgend \(2n-6\) von einander unabhängige gegeben sind, alle übrigen Quaternionen gefunden werden.}

\SecKey{11-s40}§. 40. Ein anderer Beweis dieses Satzes, der uns zugleich zu der möglich einfachsten Lösung der aus dem Satze entspringenden Aufgaben führen wird, ist folgender.

Man denke sich zu dem Systeme der \(n\) Puncte \(A\), \(B\), \(\ldots\) \(L\), \(M\) ein ihm kreisverwandtes \(A'\), \(B'\), \(\ldots\) \(L'\), \(M'\) hinzu und nehme an, dass einer der \(n\) Puncte des letzteren --- es sei \(M'\) --- unendlich entfernt liege. Jeder Quaternion des ersteren Systems, welche den Punct \(M\) enthält, wird alsdann im letzteren eine ihr gleiche Ternion, d. i. eine schon durch drei Puncte bestimmte Grösse, entsprechen, indem z. B. der Doppelwinkel
\[MCBA=CMAB=BAMC=ABCM\]
gleich dem einfachen Winkel \(A'B'C'\), und das Doppelverhältniss
\[(MCBA)=(CMAB)=(BAMC)=(ABCM)\]
gleich dem einfachen Verhältnisse \(A'B':B'C'\) wird. Eben so ist umgekehrt jede Ternion von einer dieser beiden Formen im zweiten Systeme einer den Punct \(M\) enthaltenden Quaternion im ersten gleich. Die Aufgabe: bei einem ebenen Systeme von \(n\) Puncten \(A\), \(B\), \(\ldots\) \(L\), \(M\) aus \(x\) Quaternionen desselben alle übrigen zu finden, wird somit darauf zurückgebracht: bei einem ebenen Systeme von \(n-1\) Punkten \(A'\), \(B'\), \(\ldots\) \(L'\) aus \(x\) Stücken desselben, welche theils Ternionen, theils Quaternionen und somit Functionen von Ternionen sind, alle übrigen Ternionen des Systems zu finden.

Bekanntlich aber können bei einem ebenen Systeme von \(n-1\) Puncten aus \(2(n-1)-4\) von einander unabhängigen Verhältnissen zwischen den gegenseitigen Abständen der Puncte, oder aus eben so vielen von solchen Verhältnissen abhängigen Grössen, \NFolio{MB2}{300}also aus \(2n-6\) Stücken, welche in ihrer einfachsten Form Ternionen von oben bemerkter Beschaffenheit sind, alle übrigen Stücke derselben Art gefunden werden. Es ist dieses nämlich der Satz, welcher der aus der Aehnlichkeit ebener Figuren entspringenden Klasse von Aufgaben zu Grunde liegt (Baryc. Calc. \GoV{I}{or-1.2-s143}{§. 143}). Mithin ist
\[x=2n-6,\]
und es wird daher auch bei einem ebenen Systeme von \(n\) Puncten, von \(2n-6\) von einander unabhängigen Quaternionen desselben jede \((2n-5)\)te Quaternion abhängig sein. Die Gleichung aber, welche diese Abhängigkeit ausdrückt, wird einerlei sein mit derjenigen, welche zwischen den entsprechenden Stücken des kreisverwandten Systems von \(n-1\) endlich gelegenen Puncten statt hat und nach den bekannten Vorschriften der Polygonometrie gefunden wird.

Diese Reduction der durch die Kreisverwandtschaft begründeten Aufgaben auf solche, die aus der Aehnlichkeit der Figuren entspringen, erhellt übrigens auch daraus, dass alle dem Systeme \(A\), \(B\), \(\ldots\) \(M\) kreisverwandte und daher auch einander kreisverwandte Systeme \(A'\), \(B'\), \(\ldots\) \(M'\) durch die Bedingung, dass bei allen der Punct \(M'\) unendlich entfernt liegen soll, einander ähnlich werden (\Go{or-11-s5}{§. 5}).

\SecKey{11-s41}§. 41. Um hiernach aus irgend \(2n-6\) von einander unabhängigen Quaternionen eines Systems von \(n\) Puncten \(A\), \(\ldots\), \(L\), \(M\) in einer Ebene irgend eine \((2n-5)\)te desselben zu finden, oder, was dasselbe sagt, um die zwischen den \(2n-5\) Quaternionen bestehende Relation zu ermitteln, können wir, die in \Go{or-11-s40}{§. 40} zunächst auf das System \(A'\), \(\ldots\), \(L'\) sich beziehende Lösung auf das System \(A\), \(\ldots\), \(L\), \(M\) selbst übertragend und mit letzterem operirend, als ob es das erstere wäre, folgende Regeln aufstellen:

1) In jeder der \(2n-5\) Quaternionen, welche den Punct \(M\) enthält, bringe man denselben, wenn er nicht bereits die vierte Stelle einnimmt, durch Versetzung der vier Puncte ohne Aenderung des Werthes der Quaternion an die vierte Stelle (vergl. \Go{or-11-s40}{§. 40}), lasse hierauf \(M\) weg und verwandele damit die Quaternion in eine Ternion, nämlich den Doppelwinkel \(ABCM\) in den einfachen Winkel \(ABC\), und das Doppelverhältniss \((ABCM)\) in das einfache \(AB:BC\).

2) Jede der Quaternionen, in welcher \(M\) nicht vorkommt, drücke man durch zwei Ternionen aus, wie etwa \(ABCD\) durch \(ABC+CDA\), und \((ABCD)\) durch \((AB:BC)(CD:DA)\).

3) Man suche die Relation, welche bei dem Systeme von \(n-1\) Puncten \(A\), \(B\), \(\ldots\), \(L\) zwischen den \(2n-5\) theils in Ternionen \NFolio{MB2}{301}verwandelten, theils durch solche ausgedrückten Quaternionen besteht. \emph{Dann wird dieselbe Beziehung auch zwischen den \(2n-5\) von den \(n\) Puncten \(A\), \(B\), \(\ldots\), \(L\), \(M\) gebildeten Quaternionen statt haben.}

\SecKey{11-s42}§. 42. Der kleinste Werth, den die Zahl \(n\) hierbei haben kann, ist 4, wodurch
\[2n-5=3\]
wird. Bei einem Systeme von 4 Puncten wird daher aus je zwei von einander unabhängigen Quaternionen jede dritte sich finden lassen. In der That sind hier die Relationen zwischen
\[ABCD,\quad BCAD,\quad CABD,\quad (ABCD),\quad (BCAD),\quad (CABD),\]
als worauf sich alle übrigen Quaternionen zwischen \(A\), \(\ldots\), \(D\) zurückführen lassen, einerlei mit den Relationen zwischen den durch Weglassung von \(D\) hervorgehenden Winkeln und Verhältnissen
\[ABC,\quad BCA,\quad CAB,\quad AB:BC,\quad BC:CA,\quad CA:AB;\]
und man weiss aus der Trigonometrie, dass zwischen je dreien dieser sechs Stücke des Dreiecks \(ABC\) eine Relation besteht (vergl. \Go{or-11-s16}{§. 16}).

Für \(n=5\) wird
\[2n-5=5,\]
und man wird daher bei einem Fünfeck \(A\), \(B\), \(C\), \(D\), \(E\) zwischen je fünf Quaternionen desselben wenigstens eine Relation angeben können.

Werde z. B. die Relation zwischen den fünf Doppelwinkeln
\[\begin{gathered}BCDE=\alpha,\quad CDEA=\beta,\quad DEAB=\gamma,\\ EABC=\delta,\quad ABCD=\varepsilon\end{gathered}\]
verlangt. --- Durch Weglassung des Punktes \(E\) wird
\[\begin{gathered}\alpha=BCD,\quad \beta=DCAE=DCA,\quad \gamma=ABDE=ABD,\\ \delta=CBAE=CBA,\quad \varepsilon=ABC+CDA=-\delta+CDA,\end{gathered}\]
und unsere Aufgabe ist somit darauf zurückgebracht: beim Viereck \(ABCD\) die Relation zwischen den fünf Winkeln \(BCD\), \(DCA\), \(ABD\), \(CBA\), \(CDA\) zu finden.

Folgendergestalt dürfte diese Relation sich am einfachsten entwickeln lassen. --- Es verhält sich
\[\begin{aligned}BA:AC&=\sin BCA:\sin ABC,\\ CA:AD&=\sin CDA:\sin ACD,\\ DA:AB&=\sin DBA:\sin ADB,\end{aligned}\]
worin, wenn alle Winkel, wie gehörig, nach einerlei Sinne gerechnet werden, die Exponenten aller Verhältnisse positiv sind. Aus der Zusammensetzung dieser Proportionen folgt daher
\[\sin BCA\sin CDA\sin DBA=\sin ABC.\sin ACD.\sin ADB.\tag{\emph{a}}\] \NFolio{MB2}{302}Es ist aber (\Go{or-11-s8}{§. 8}, 3)
\[\begin{gathered}BCA=BCD+DCA=\alpha+\beta,\quad CDA=\delta+\varepsilon,\\ DBA=-\gamma,\quad ABC=-\delta,\quad ACD=-\beta;\end{gathered}\]
ferner ist (\Go{or-11-s8}{§. 8}, 4)
\[BAD=ABC+BCD+CDA=\varepsilon+\alpha,\]
und daher (\Go{or-11-s8}{§. 8}, 2)
\[ADB=180^{\circ}-DBA-BAD=180^{\circ}+\gamma-\varepsilon-\alpha,\]
so wie sich auch alle übrigen von den Seiten und den Diagonalen des Vierecks \(ABCD\) gebildeten Winkel als Aggregate von \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) darstellen lassen.

Die Substitution dieser Werthe von \(BCA\), u. s. w. in (\emph{a}) gibt nun die gesuchte Relation
\[\sin(\alpha+\beta)\sin(\delta+\varepsilon)\sin\gamma+\sin\delta\sin\beta\sin(\varepsilon+\alpha-\gamma)=0,\]
eine Gleichung, die mit Anwendung der identischen Formel
\[\begin{gathered}4\sin x\sin y\sin z\\ =\sin(y+z-x)+\sin(z+x-y)+\sin(x+y-z)-\sin(x+y+z),\end{gathered}\]
wie sich erwarten liess, symmetrische Gestalt annimmt. Man findet:
\[\begin{gathered}\sin(\alpha+\beta+\gamma-\delta-\varepsilon)+\sin(\beta+\gamma+\delta-\varepsilon-\alpha)\\ +\sin(\gamma+\delta+\varepsilon-\alpha-\beta)+\sin(\delta+\varepsilon+\alpha-\beta-\gamma)+\sin(\varepsilon+\alpha+\beta-\gamma-\delta)\\ =\sin(\alpha+\beta+\gamma+\delta+\varepsilon).\end{gathered}\tag{\emph{A}}\]

Suchen wir noch die der eben behandelten analoge Aufgabe zu lösen und die zwischen den fünf Doppelverhältnissen
\[(BCDE),\quad (CDEA),\quad (DEAB),\quad (EABC),\quad (ABCD)\]
obwaltende Relation zu bestimmen.

Durch die ähnlicherweise wie vorhin zu bewerkstelligende Entfernung des \(E\) reduciren sich die vier ersten Doppelverhältnisse auf
\[BC:CD,\quad DC:CA,\quad AB:BD,\quad CB:BA,\]
und die gesuchte Relation ist daher identisch mit derjenigen, welche resp. zwischen diesen vier einfachen Verhältnissen und dem Doppelverhältnisse
\[(AB.CD):(BC.DA)\]
bei einem Viereck \(ABCD\) statt findet.

Man sieht aber sogleich, dass, wenn die letztere Relation entwickelt wäre, man mit Hülfe derselben aus irgend fünf der sechs Linien, welche die vier Puncte \(A\), \(B\), \(C\), \(D\) mit einander verbinden, die sechste würde finden können. Die letztere Relation muss sich \NFolio{MB2}{303}daher unmittelbar aus der Gleichung ergeben, die zwischen den sechs Seiten eines vollständigen Vierecks \(ABCD\) statt hat. Diese Gleichung ist, wenn man
\[\begin{aligned}BC&=\sqrt{f},&\quad CA&=\sqrt{g},&\quad AB&=\sqrt{h},\\ AD&=\sqrt{f'},&\quad BD&=\sqrt{g'},&\quad CD&=\sqrt{h'}\end{aligned}\]
setzt,
\[\begin{gathered}fgh-(g+h-f)ff'-(h+f-g)gg'-(f+g-h)hh'\\ -f(h'-f')(f'-g')-g(f'-g')(g'-h')-h(g'-h')(h'-f')=0\FnM{or6}.\end{gathered}\]\par\nobreak \FnT{or6}{Denn bezeichnen \(l\), \(m\), \(n\) die Cosinus der Winkel \(BDC\), \(CDA\), \(ADB\), so ist \[g'+h'-f=2l\sqrt{g'h'},\quad h'+f'-g=2m\sqrt{h'f'},\quad f'+g'-h=2n\sqrt{f'g'}\] und \[1-l^{2}-m^{2}-n^{2}-2\Sic{67}lmn=0.\] Durch Elimination von \(l\), \(m\), \(n\) aus diesen vier Gleichungen geht aber die obige zuerst wohl von \emph{Carnot} in seiner \emph{Géométrie de position} entwickelte Gleichung hervor.}

Man setze nun die fünf Verhältnisse \(BC:CD\), u. s. w., deren gegenseitige Relation gesucht wird, resp. gleich
\[\frac{1}{\sqrt{a}},\quad \frac{1}{\sqrt{b}},\quad \frac{1}{\sqrt{c}},\quad \frac{1}{\sqrt{d}},\quad \frac{1}{\sqrt{e}},\]
so wird
\[\frac{h'}{f}=a,\quad \frac{g}{h'}=b,\quad \frac{g'}{h}=c,\quad \frac{h}{f}=d,\quad \frac{ff'}{hh'}=e,\]
und damit
\[g=abf,\quad h=df,\quad f'=adef,\quad g'=cdf,\quad h'=af.\]
Substituirt man endlich diese Werthe für \(g\), \(h\), \(f'\), \(g'\), \(h'\) in obiger Gleichung, so kommt nach Division derselben mit \(adf^{3}\) die gesuchte zwischen \(a\), \(b\), \(c\), \(d\), \(e\), d. i. zwischen \(1:(BCDE)^{2}\), \(1:(CDEA)^{2}\), u. s. w., bestehende Relation
\[\EqKey{or-eq-1134-B}\begin{gathered}1-a-b-c-d-e+ab+bc+cd+de+ea\\ +(1-a)eab+(1-b)abc+(1-c)bcd+(1-d)cde+(1-e)dea\\ +abcde=0.\end{gathered}\tag{\emph{B}}\]

\Sp{Zusatz}. Hinsichtlich der letzteren Formel verdient noch bemerkt zu werden, dass sie zugleich die zwischen den gegenseitigen Abständen von fünf Puncten im Allgemeinen geltende Bedingung darstellt, unter der, wenn vier der fünf Puncte in einer Ebene liegen, auch der fünfte in dieser enthalten ist.

\NFolio{MB2}{304}In der That, liegen \(A\), \(B\), \(C\), \(D\) in einer Ebene, und \(E\) ausserhalb derselben, so bestimme man\Sic{68} ihr einen Punct \(E_1\) dergestalt, dass
\[(BCDE_1)=(BCDE)=1:\sqrt{a}\]
und
\[(CDE_1A)=(CDEA)=1:\sqrt{b},\]
dass mithin
\[\EqKey{or-eq-1136-1}DE_1:E_1B=DE:EB\tag{1}\]
und
\[\EqKey{or-eq-1136-2}DE_1:E_1A=DE:EA.\tag{2}\]

Dieses ist immer, und zwar auf doppelte Weise, möglich. Denn wegen \Go{or-eq-1136-1}{(1)} und \Go{or-eq-1136-2}{(2)} ist \(E_1\) ein Punct des durch die Doppelproportion
\[AX:BX:DX=AE:BE:DE\]
bestimmten durch \(E\) gehenden und von der Ebene \(ABD\) rechtwinklig halbirten Kreises (\Go{or-11-s22}{§. 22}, \emph{d}); und weil \(E_1\) zugleich in dieser Ebene liegen soll, so ist \(E_1\) einer der beiden Endpuncte des Durchmessers, in welchem jener Kreis von der Ebene halbirt wird.

Haben nun die Buchstaben \(a\), \(b\), \(c\), \(d\), \(e\) die ihnen im Obigen durch die gegenseitigen Abstände der Puncte \(A\), \(B\), \(C\), \(D\), \(E\) zugewiesene Bedeutung, und bezeichnet man die auf gleiche Weise von den Puncten \(A\), \(B\), \(C\), \(D\), \(E_1\) abhängigen Zahlen mit \(a_1\), \(b_1\), \(c_1\), \(d_1\), \(e_1\), so ist wegen \Go{or-eq-1136-1}{(1)} und \Go{or-eq-1136-2}{(2)}
\[\EqKey{or-eq-1138-3}a_1=a,\quad b_1=b,\quad c_1=c,\tag{3}\]
und überdies
\[e_1=e.\]

Weil aber \(A\), \(B\), \(C\), \(D\), \(E_1\) in einer Ebene liegen, so besteht jetzt zwischen \(a_1\), \(b_1\), \(c_1\), \(d_1\), \(e_1\) die vorhin zwischen \(a\), \(b\), \(c\), \(d\), \(e\) erhaltene Gleichung (\emph{B}). Soll daher jene Relation zwischen \(a\), \(b\), \(c\), \(d\), \(e\) selbst auch gegenwärtig noch statt haben, so muss wegen \Go{or-eq-1138-3}{(3)} noch
\[d_1=d,\]
also
\[(E_1ABC)=(EABC)\]
und daher
\[EC:E_1C=EA:E_1A\]
sein. Hieraus aber folgt in Verbindung mit den Proportionen \Go{or-eq-1136-1}{(1)} und \Go{or-eq-1136-2}{(2)}, wofür wir auch
\[EB:E_1B=ED:E_1D=EA:E_1A\]
schreiben können, dass in einer gewissen durch \(B\), \(D\), \(A\) gehenden Kugelfläche, deren Mittelpunct in \(EE_1\) fällt, auch \(C\) liegen muss, \NFolio{MB2}{305}und dass mithin, wenn \(A\), \(B\), \(C\), \(D\) in einer Ebene sind, \(E\) aber ausserhalb derselben liegt, die Gleichung (\emph{B}) nur in dem speciellen Falle noch besteht, wenn jene vier Puncte in einem Kreise, als dem Durchschnitte der Kugelfläche mit der Ebene, enthalten sind.

\SecKey{11-s43}§. 43. Eine besondere Betrachtung haben wir noch dem Falle zuzuwenden, wenn die \(n\) Puncte \(A\), \(\ldots\), \(M\) des Systems in einem Kreise liegen. Diese Bedingung wird vollständig dadurch ausgedrückt, dass von den \(n-3\) Doppelwinkeln, welche mit gewissen dreien der \(n\) Puncte jeder der übrigen bildet, ein jeder entweder gleich 0, oder gleich \(180^{\circ}\) ist. Von den im Allgemeinen erforderlichen \(2n-6\) von einander unabhängigen Quaternionen sind daher \(n-3\) schon durch die Bedingung der Kreislage als bekannt anzusehen, und es müssen folglich nur noch \(n-3\) Quaternionen, und zwar Doppelverhältnisse, gegeben sein, so wie auch die gesuchte Quaternion nur ein Doppelverhältniss sein kann. \emph{Bei einem System von \(n\) Puncten eines Kreises können daher aus \(n-3\) von einander unabhängigen Doppelverhältnissen alle übrigen Doppelverhältnisse gefunden werden.}

Dasselbe erhellt ähnlicherweise, wie in \Go{or-11-s40}{§. 40}, auch daraus, dass jede mit der Kreisfigur \(A\), \(\ldots\), \(L\), \(M\) kreisverwandte Figur \(A'\), \(\ldots\), \(L'\), \(M'\), wobei \(M'\) unendlich entfernt liegt, in einer Geraden enthalten ist, dass alle diese Figuren, deren jede aus \(n-1\) Puncten \(A'\), \(\ldots\), \(L'\) in einer Geraden besteht, einander ähnlich sind, und dass, um eine einer solchen Figur ähnliche construiren zu können, von ersterer \((n-1)-2\) von einander unabhängige Verhältnisse zwischen den gegenseitigen Abständen ihrer \(n-1\) Puncte gegeben sein müssen.

Uebrigens kann man die Zahl \(n-3\) auch noch daraus folgern, dass jede Relation zwischen Doppelverhältnissen, die von beliebig in einem Kreise liegenden Puncten gebildet werden, zufolge der Natur der Kreisverwandtschaft auch dann noch bestehen muss, wenn die Puncte in einer Geraden genommen werden, und dass aus \(n-3\) von einander unabhängigen Doppelverhältnissen zwischen \(n\) Puncten in einer Geraden alle übrigen sich finden lassen (Baryc. Calcul, \GoV{I}{or-1.2-s187}{§. 187}).

Die Formel, welche bei \(n\) Puncten eines Kreises die Relation zwischen \(n-3\) gegebenen und einem gesuchten Doppelverhältnisse ausdrückt, ist hiernach die nämliche, wie bei \(n\) Puncten einer Geraden. So wie aber im letzteren Falle, wenn die Formel allgemeine Gültigkeit haben soll, bei jedem Doppelverhältnisse nicht bloss sein absoluter Werth, sondern auch sein Zeichen zu berücksichtigen \NFolio{MB2}{306}ist, so muss ein Gleiches auch bei einem System von Puncten in einem Kreise geschehen, und wir haben daher noch das Merkmal zu ermitteln, an welchem das Vorzeichen eines Doppelverhältnisses, dessen vier Puncte in einem Kreise liegen, erkannt wird.

Sind \(A\), \(B\), \(C\), \(\ldots\) Puncte einer Geraden, so ist das Verhältniss \(AB:BC\) positiv oder negativ, jenachdem \(B\) zwischen oder ausserhalb \(A\) und \(C\) liegt, folglich das aus den zwei Verhältnissen \(AB:BC\) und \(CD:DA\) zusammengesetzte Doppelverhältniss \((ABCD)\) dann und nur dann negativ, wenn von den zwei Puncten \(B\) und \(D\) der eine zwischen, der andere ausserhalb \(A\) und \(C\) liegt, also wenn von den zwei Winkeln \(ABC\) und \(ADC\) der eine gleich \(180^{\circ}\), der andere gleich 0 ist, mithin wenn der Doppelwinkel \(ABCD\) gleich \(180^{\circ}\) ist; dagegen wird das Doppelverhältniss positiv sein, wenn der gleichlautende Doppelwinkel gleich 0 ist. Wegen der Gleichheit entsprechender Doppelwinkel in kreisverwandten Figuren wird folglich nach derselben Regel auch dann, wenn \(A\), \(B\), \(C\), \(D\) in einem Kreise liegen, das Doppelverhältniss \((ABCD)\) mit dem einen oder dem anderen Zeichen zu nehmen sein, also (\Go{or-11-s14}{§. 14}, \emph{a}) mit dem negativen oder positiven, jenachdem sich die Sehnen \(AC\) und \(BD\) innerhalb oder ausserhalb des Kreises schneiden, oder --- wie man sich auch ausdrücken könnte --- jenachdem die Bögen \(AC\) und \(BD\), keiner von ihnen grösser als der Halbkreis genommen, in einander greifen, oder nicht.

\SecKey{11-s44}§. 44. Um das Vorstehende durch ein Beispiel zu erläutern, wird es hinreichen, die einfachste unter den hierher gehörigen Aufgaben zu wählen und zu zeigen, wie bei vier in einem Kreise begriffenen Puncten \(A\), \(B\), \(C\), \(D\), wo also
\[n-3=1\]
ist, aus einem der beiden Doppelverhältnisse
\[(ABCD)=a\text{ und }(ACBD)=b\]
das andere gefunden werden kann.

Angenommen, dass \(A\), \(B\), \(C\), \(D\) in einer Geraden liegen, und darin \(D\) unendlich entfernt ist, wird
\[a=(AB:BC)(CD:DA)=-AB:BC=BA:BC,\]
wegen
\[CD:DA=-1,\]
und ebenso
\[b=-AC:CB=AC:BC,\] \NFolio{MB2}{307}folglich
\[a+b=1,\]
wegen
\[BA+AC=BC.\]

Mithin ist auch dann, wenn die vier Puncte in einer Geraden und alle endlich entfernt liegen, so wie auch dann, wenn sie in einem Kreise enthalten sind,
\[(ABCD)+(ACBD)=1\]
(vergl. \Go{or-11-s26}{§. 26}); und diese Gleichung gilt bei gehöriger Berücksichtigung der Zeichen allgemein, für jede Aufeinanderfolge der vier Puncte. Ist z. B. \(ABDC\) diese Folge, so greifen weder \(AC\) und \(BD\), noch \(AB\) und \(CD\) in einander, und es sind daher \(a\) und \(b\) positiv. Dagegen findet sich bei der Folge \(ABCD\) \(a\) negativ und \(b\) positiv.

\Sp{Zusatz}. In jeder Gleichung zwischen Doppelverhältnissen, deren Puncte in einem Kreise liegen, so wie in jeder anderen mit einer solchen identischen Gleichung, z. B. in der nach \(A\), \(B\), \(C\) symmetrisch geordneten
\[AD.BC+BD.CA+CD.AB=0,\]
kann man die Zeichen der einzelnen Glieder auch dadurch ermitteln, dass man zuerst die Zeichen der einzelnen Linien nach folgender Regel bestimmt. Man wähle beliebigwo im Kreise einen Punct \(M\) und nehme jede der Sehnen \(AD\), \(BC\), u. s. w. negativ oder positiv, jenachdem man, im Kreise selbst stets nach einem und demselben Sinne fortgehend, um von \(A\) bis \(D\), von \(B\) bis \(C\), u. s. w. zu gelangen, durch \(M\) gehen muss, oder nicht. --- Die Richtigkeit dieser Vorschrift wird sogleich einleuchten, wenn man in einer kreisverwandten geradlinigen Figur den Punct \(M\) unendlich entfernt annimmt.

\SecKey{11-s45}§. 45. Sowie in Folge der Theorie der Kreisverwandtschaft ebener Figuren jede Relation zwischen Doppelverhältnissen, die von Puncten einer Geraden gebildet werden, auch für ein System von Puncten eines Kreises gilt, so muss, den Sätzen gemäss, die in \Go{or-11-s32}{§. 32} ff. in Bezug auf die Kreisverwandtschaft im Raume entwickelt worden sind, auch jede Gleichung zwischen Quaternionen einer ebenen Figur unverändert von der Ebene auf eine Kugelfläche übergetragen werden können, wie auch schon aus der Theorie der stereographischen Projection (\Go{or-11-s24}{§. 24} und \Go{or-11-s25}{25}) hervorgeht.

\emph{Bei einem Systeme von \(n\) Puncten einer Kugelfläche wird demnach gleichfalls durch \(2n-6\) von einander unabhängige Quaternionen jede} \NFolio{MB2}{308}\emph{der übrigen bestimmt} (\Go{or-11-s39}{§. 39}); nur dass hierbei unter \(ABCD\) der von den zwei Kreisen \(ABC\) und \(ADC\) gebildete Winkel zu verstehen ist.

\emph{Bei vier Puncten einer Kugelfläche, d. i. bei vier im Raume beliebig liegenden Puncten \(A\), \(B\), \(C\), \(D\), werden daher zwischen}
\[\text{\emph{den Producten} }\quad BC.AD,\quad CB.BD\Sic{69},\quad AB.CD\]
\emph{und}
\[\text{\emph{den Winkeln} }\quad BAC^{\wedge}BDC,\quad CBA^{\wedge}CDA,\quad ACB^{\wedge}ADB\]
\emph{dieselben Relationen, wie zwischen den Seiten und den gegenüberliegenden Winkeln eines ebenen Dreiecks statt haben.}

Desgleichen werden die zwei in \Go{or-11-s42}{§. 42} für ein ebenes Fünfeck entwickelten Formeln (\emph{A}) und (\emph{B}) auch bei einem Systeme von fünf Puncten auf einer Kugelfläche bestehen. Und da die Formel (\emph{B}) auch als die zwischen den gegenseitigen Abständen der fünf Puncte zu erfüllende Bedingung angesehen werden konnte, unter welcher, wenn vier der fünf Puncte in einer Ebene liegen, auch der fünfte in ihr begriffen ist, durch vier Puncte aber stets eine Kugelfläche beschrieben werden kann, \emph{so wird} --- den Gesetzen der Kreisverwandtschaft gemäss --- \emph{dieselbe Formel \Go{or-eq-1134-B}{(B)} auch die Bedingung ausdrücken, unter welcher die fünf Puncte in einer Kugelfläche enthalten sind}; wobei ich nur noch bemerke, dass der dort gedachte specielle Fall, in welchem dessen ungeachtet, dass der eine Punct nicht in der Ebene der vier übrigen liegt, die Gleichung (\emph{B}) dennoch gültig ist, hier keine Ausnahme begründet, indem alsdann die vier Puncte in einem Kreise liegen müssen, durch solche vier Punkte aber und jeden fünften sich immer eine Kugelfläche beschreiben lässt.

\SecKey{11-s46}§. 46. Was noch die aus der Kreisverwandtschaft räumlicher Figuren hervorgehenden Aufgaben und insonderheit die Anzahl der Quaternionen anlangt, welche bei einem Systeme von \(n\) Puncten im Raume gegeben sein müssen, um alle übrigen Quaternionen finden zu können, so ergibt sich diese Zahl auf eine den in \Go{or-11-s39}{§§. 39} und \Go{or-11-s40}{40} bei ebenen Figuren angestellten Betrachtungen ganz analoge Weise.

Soll nämlich ein dem Systeme von \(n\) Puncten \(M\), \(N\), \(A\), \(B\), \(C\), \(\ldots\) kreisverwandtes construirt werden, so geschieht dieses nach \Go{or-11-s36}{§. 36} dadurch, dass man erstens an die \(n-2\) Kreise \(MAN\), \(MBN\), \(MCN\), \(\ldots\) in \(M\) geradlinige Tangenten \(a\), \(b\), \(c\), \(\ldots\) legt und ein diesem Liniensystem gleiches System von Geraden \(a'\), \(b'\), \(c'\), \(\ldots\) construirt, welche sich in dem willkürlichen Puncte \(M'\) schneiden. Hierbei kann \(a'\) beliebig durch \(M'\) gelegt werden; \(b'\) wird durch den Winkel
\[a'^{\wedge}b'=a^{\wedge}b,\] \NFolio{MB2}{309}und jede der \(n-4\) übrigen Geraden \(c'\), \(d'\) \(\ldots\) durch zwei Winkel, z. B. \(c'\) durch
\[a'^{\wedge}c'=a^{\wedge}c\text{ und }b'^{\wedge}c'=b^{\wedge}c,\]
bestimmt. Die Anzahl aller Winkel, welche somit dem ursprünglichen Systeme entnommen werden, ist gleich \(1+2(n-4)\), und jeder dieser Winkel ist eine Quaternion, z. B.
\[a^{\wedge}b=MAN^{\wedge}MBN=MANB.\]

Nach willkürlicher Annahme von \(N'\) lassen sich nunmehr die \(n-2\) Kreise \(M'A'N'\), \(M'B'N'\), \(M'C'N'\), u. s. w. beschreiben. In dem ersten derselben ist \(A'\) ein beliebiger Punct; jeder der übrigen Puncte \(B'\), \(C'\), \(\ldots\) aber wird in seinem Kreise durch ein Doppelverhältniss bestimmt, z. B. \(B'\) durch
\[(M'A'N'B')=(MANB).\]
Die Anzahl der hierzu erforderlichen Doppelverhältnisse ist demnach gleich \(n-3\).

Die Anzahl aller Quaternionen, welche zur Construction des kreisverwandten Systemes nöthig sind, ist folglich gleich
\[1+2(n-4)+n-3=3n-10.\]
Hieraus ist aber, wie in \Go{or-11-s39}{§. 39}, zu schliessen, \emph{dass bei einem Systeme von \(n\) Puncten im Raume aus irgend \(3n-10\) von einander unabhängigen Quaternionen desselben alle übrigen Quaternionen gefunden werden können.}

Zu demselben Resultate kann man, wie in \Go{or-11-s40}{§. 40}, auch dadurch gelangen, dass man das System von \(n\) Puncten auf ein anderes von \(n-1\) Puncten reducirt, indem man für das erstere ein ihm kreisverwandtes setzt, dessen einer Punct unendlich entfernt liegt. Jede diesen Punct enthaltende Quaternion verwandelt sich damit auch hier in eine Ternion, und jede hierher gehörige Aufgabe in eine derjenigen, welche aus der Verwandtschaft der Aehnlichkeit entspringen. Wie man weiss, gilt aber hinsichtlich solcher Aufgaben, insofern sie den Raum betreffen, der Satz, dass bei einem Systeme von \(n-1\) Puncten aus \(3(n-1)-7\), gleich \(3n-10\), von einander unabhängigen Stücken, welche theils Ternionen, theils Functionen solcher sind, alle übrigen Stücke derselben Art sich finden lassen.

Es leuchtet übrigens von selbst ein, dass die in \Go{or-11-s41}{§. 41} gegebenen Vorschriften, um eine zur Kreisverwandtschaft in der Ebene gehörige Aufgabe auf eine gewöhnliche der Polygonometrie zurückzuführen, \NFolio{MB2}{310}auch gegenwärtig anwendbar sind, und ich will nur noch bemerken, dass für \(n=4\), wo
\[3n-10=2\]
wird, die Aufgabe mit der bereits in \Go{or-11-s42}{§. 42} für denselben Werth von \(n\) aufgestellten zusammenfällt.

\ShortRule
\SecKey{11-s47}§. 47. Sowie im Letztvorhergehenden, um eine Relation zwischen Quaternionen einer Figur zu erhalten, einer der Puncte der Figur unendlich entfernt angenommen, und damit jede diesen Punct enthaltende Quaternion in eine Ternion verwandelt wurde, so kann man auch aus denselben auf der Natur der Kreisverwandtschaft beruhenden Gründen, aus jeder Gleichung zwischen Ternionen, d. h. aus jedem Satze, welcher eine Relation zwischen einfachen Winkeln und Linienverhältnissen betrifft, dadurch, dass man jeder Ternion einen und denselben neuen Punct hinzufügt, einen entsprechenden Satz zwischen Quaternionen ableiten. --- Die Kreisverwandtschaft wird auf solche Weise eine sehr ergiebige Quelle neuer Sätze, deren Beschaffenheit aus den nachfolgenden Beispielen genüglich erhellen wird.

1) Daraus, dass die Summe der drei Winkel eines Dreiecks
\[ABC+BCA+CAB=180^{\circ}\]
ist, folgt durch Zusetzung von \(D\)
\[ABCD+BCAD+CABD=180^{\circ}\]
(\Go{or-11-s13}{§. 13}), wofür wir auch schreiben können
\[BCD^{\wedge}BAD+CAD^{\wedge}CBD+ABD^{\wedge}ACD=180^{\circ}.\]
\emph{Also auch in einem von drei Kreisbögen gebildeten Dreiecke \(ABC\) ist, wenn sich die drei Kreise noch in einem Puncte \(D\) schneiden, die Summe der drei Winkel zweien Rechten gleich.}

Die analogen Sätze für cyklische in einer Ebene oder auf einer Kugelfläche construirte Vierecke, Fünfecke u. s. w. folgen hieraus von selbst.

2) Aus der trigonometrischen Grundformel
\[CA:AB=\sin ABC:\sin BCA\]
fliesst (nach \Go{or-11-s16}{§. 16})
\[(CABD)=\sin ABCD:\sin BCAD.\]

\NFolio{MB2}{311}3) Ist
\[BAC=180^{\circ},\]
so ist
\[(AB:BC)+(AC:CB)=-1.\]
Ist daher
\[BACD=180^{\circ},\]
d. h. liegen die vier Puncte \(B\), \(A\), \(C\), \(D\) in der genannten Folge in einem Kreise, so hat man, weil für einen unendlich entfernten Punct \(D\)
\[AD:DC=AD:DB=-1\]
ist,
\[(ABCD)+(ACBD)=1\]
(vergl. \Go{or-11-s44}{§§. 44} und \Go{or-11-s26}{26}).

4) Ist
\[BAC=90^{\circ},\]
so ist
\[(AB:BC)^{2}+(AC:CB)^{2}=1.\]
Aus
\[BACD=90^{\circ}\]
folgt daher
\[(ABCD)^{2}+(ACBD)^{2}=1,\]
d. i.
\[AB^{2}.CD^{2}+AC^{2}.BD^{2}=AD^{2}.BC^{2}.\]
\emph{Wenn demnach bei einem ebenen Viereck die Summe zweier gegenüberliegenden Winkel einen Rechten beträgt, oder allgemeiner: wenn bei einem Viereck \(BACD\), mag es eben sein, oder nicht, die damit bestimmten Kreise \(BAC\), \(BDC\), und folglich auch die Kreise \(ACD\), \(ABD\), sich rechtwinklig schneiden, so ist die Summe der Producte aus den Quadraten der gegenüberliegenden Seiten dem Producte aus den Quadraten der Diagonalen gleich;} ein neuer dem ptolemäischen ganz analoger Satz, der eben so aus dem pythagoräischen, wie der ptolemäische aus dem Satze fliesst, dass in einem Dreiecke, welches einen Winkel von \(180^{\circ}\) hat, die Summe der ihn bildenden Seiten der dritten Seite gleich ist.

5) Je zwei Seiten \(AB\), \(AC\) eines Dreiecks werden von einer Parallele \(DE\) mit der dritten Seite in gleichen Verhältnissen geschnitten (vergl. \Go{or-fig-MB2_311.10}{Fig. 10}); oder, in Gleichungen ausgedrückt: Ist
\[\begin{gathered}\text{(\emph{a})}\quad ADB=180^{\circ},\qquad \text{(\emph{b})}\quad AEC=180^{\circ},\\ \text{(\emph{c})}\quad CBD+BDE=180^{\circ},\end{gathered}\] \NFolio{MB2}{312}so verhält sich
\[AD:DB=AE:EC;\tag{\emph{d}}\]
woraus wir, den Punct \(N\) hinzufügend, schliessen: Wenn
\[\begin{gathered}\text{[\emph{a}]}\quad ADBN=180^{\circ},\qquad \text{[\emph{b}]}\quad AECN=180^{\circ},\\ \text{[\emph{c}]}\quad CBDN+BDEN=180^{\circ},\end{gathered}\]
so ist
\[(ADBN)=(AECN).\tag*{[\emph{d}]}\]

\Figs{\OneFig{MB2_311.10}{10}}
Es ist aber [\emph{c}] identisch mit
\[BDN^{\wedge}BCN=180^{\circ}-DEN^{\wedge}DBN=BDN^{\wedge}DEN,\]
und daher
\[BCN^{\wedge}DEN=0,\tag*{[\emph{c}*]}\]
was man auch unmittelbar aus
\[BC^{\wedge}DE=0\]
hätte schliessen können.

Wenn man daher (vergl. \Go{or-fig-MB2_312.11}{Fig. 11}) bei einem von drei sich in einem Puncte \(N\) schneidenden Kreisen \(ABN\), \(ACN\), \(BCN\) gebildeten Dreieck \(ABC\) durch \(N\) einen vierten Kreis \(DEN\) legt, welcher den einen jener Kreise \(BCN\) (wegen [\emph{c}*]) in \(N\) berührt und die beiden anderen \(ABN\) und \(ACN\) (wegen [\emph{a}] und [\emph{b}]) in \(D\) und \(E\) schneidet, so ist (nach [\emph{d}])
\[(AD:DB)BN=(AE:EC).CN\]
oder, was dasselbe ist (\Go{or-11-s12}{§. 12}):
\[(ADBNCE)=-1.\]

Ebenso ergeben sich aus den Proportionen
\[BA:AD=CA:AE\text{ und }AD:DE=AB:BC\]
die Gleichungen
\[(BADN)=(CAEN)\text{ und }(DABCNE)=-1.\]

\Figs{\OneFig{MB2_312.11}{11}}
Auch sind bei der Kreisfigur, ebenso wie bei der geradlinigen, die zwei Dreiecke \(ABC\) und \(ADE\) gleichwinklig.

6) Wird von den drei Seiten \(BC\), \(CA\), \(AB\) eines Dreiecks eine vierte Gerade in \(F\), \(G\), \(H\) geschnitten, so ist bekanntlich
\[\frac{BF}{FC}.\frac{CG}{GA}.\frac{AH}{HB}=-1.\]

Dieselbe Gleichung besteht folglich (\Go{or-11-s15}{§. 15}, Zusatz) auch dann, wenn von den drei durch vier Puncte \(A\), \(B\), \(C\), \(N\) bestimmten und \NFolio{MB2}{313}daher, wo nicht in einer Ebene, in einer Kugelfläche liegenden Kreisen \(BCN\), \(CAN\), \(ABN\) ein vierter durch \(N\) gehender und in derselben Fläche enthaltener Kreis in \(F\), \(G\), \(H\) geschnitten wird. --- Dabei ist das Verhältniss \(BF:FC\) positiv zu nehmen, wenn \(BFCN\), negativ aber, wenn \(FBCN\), oder \(BCFN\) die Aufeinanderfolge dieser vier Puncte in ihrem Kreise ist, weil, wenn \(F\) mit \(B\) und \(C\) in einer Geraden, und \(N\) in dieser Geraden unendlich entfernt liegt, das Verhältniss \(BF:FC\) unter denselben Bedingungen einen positiven, oder negativen Exponenten hat. --- Dass Analoges auch von den Verhältnissen \(CG:GA\) und \(AH:HB\) gilt, brauche ich nicht hinzuzufügen.

7) Wenn die Geraden \(AB\) und \(CD\), und desgleichen \(AC\) und \(BD\) einander parallel sind, so ist
\[AB=CD\text{ und }AC=BD,\]
also
\[BA:AC=DC:CA\]
und
\[CA:AB=DB:BA.\]
Hieraus folgt der Satz (vergl. \Go{or-fig-MB2_313.12}{Fig. 12}):

Legt man in einer Ebene oder einer Kugelfläche durch einen Punct \(N\) zwei Paare einander daselbst berührender Kreise \(ABN\) und \(CDN\), \(ACN\) und \(BDN\), so verhält sich
\[AB:CD=AN.BN:CN.DN\quad \text{ d. i. }\quad (ABNCDN)=1\]
und
\[AC:BD=AN.CN:BN.DN\quad \text{ d. i. }\quad (ACNBDN)=1.\]

\Figs{\OneFig{MB2_313.12}{12}}
Uebrigens ist, wie bei dem geradlinigen Parallelogramm \(ABDC\), auch bei dem gleichnamigen von den vier Kreisen gebildeten Vierecke die Summe je zweier nächstfolgender Winkel gleich \(180^{\circ}\).

8) Werden von vier sich in denselben zwei Puncten schneidenden Kreisen einer Ebene oder einer Kugelfläche zwei andere Kreise, deren jeder nur den einen jener zwei Puncte trifft, in \(A\), \(B\), \(C\), \(D\) und in in\Sic{70} \(F\), \(G\), \(H\), \(J\) geschnitten, so ist
\[(ABCD)=(FGHJ),\]
wie aus dem bekannten Satze von vier sich in einem Puncte schneidenden und in einer Ebene liegenden Geraden hervorgeht. --- Und da dieser Satz auch für ein System von vier sich in derselben Geraden schneidenden Ebenen gilt, \emph{so wird auch von vier durch einen und denselben Kreis gelegten Kugelflächen jeder andere diesen Kreis} \NFolio{MB2}{314}\emph{einmal schneidende Kreis nach einem und demselben Doppelverhältnisse geschnitten.}

9) Werden die drei Seiten \(BC\), \(CA\), \(AB\) eines Dreiecks von einer vierten Geraden in \(A'\), \(B'\), \(C'\) geschnitten, so sind die zwei Systeme
\[A,B,C,A',B',C'\text{ und }A',B',C',A,B,C\]
einander kreisverwandt, wie sich, sei es durch die Gleichheit je zweier entsprechender Doppelwinkel, oder je zweier entsprechender Doppelverhältnisse, leicht darthun lässt. Den vier Geraden \(A'BC\), \(AB'C\), \(ABC'\), \(A'B'C'\) des einen Systemes entsprechen daher im anderen die vier Kreise \(AB'C'\), \(A'BC'\), \(A'B'C\), \(ABC\), die sich folglich in einem Puncte, dem Centralpuncte des anderen Systemes, (der wegen der involutorischen Beziehung zwischen beiden Systemen auch der Centralpunct des ersteren ist,) schneiden müssen. Dies gibt den bekannten Satz, dass die vier Kreise, welche man um die vier von vier in einer Ebene enthaltenen Geraden gebildeten Dreiecke beschreibt, sich in einem Puncte schneiden.

Wir folgern hieraus weiter, dass, wenn vier in einer Ebene oder einer Kugelfläche liegende Kreise einen Punct gemein haben, auch die vier neuen Kreise, welche um die von Bögen der ersteren gebildeten Dreiecke beschrieben werden können, sich in einem Puncte begegnen; oder mit anderen Worten: \emph{Haben sechs Puncte \(A\), \(B\), \(C\), \(A'\), \(B'\), \(C'\) eine solche Lage, dass sich die vier Kreise \(A'BC\), \(AB'C\), \(ABC'\), \(A'B'C'\) in einem Puncte schneiden, worauf die sechs Puncte, wo nicht in einer Ebene, in einer Kugelfläche liegen müssen, so schneiden sich auch die vier Kreise \(AB'C'\), \(A'BC'\), \(A'B'C\), \(ABC\) in einem Puncte.}

\selectlanguage{german}\frenchspacing
\UnitStart{12}{No. 12}{12. Ueber imaginäre Kreise (1857)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~9 (1857). \emph{Gesammelte Werke}~II (1886), pp.~315--328}
\PaperTitle{\NFolio{MB2}{315}Ueber imaginäre Kreise.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, Bd. 9, 1857, p. 38--48.]}
\SecKey{12-s1}\NFolio{MB2}{317}§. 1. Unter einem \Sp{imaginären Kreise} soll hier der imaginäre Durchschnitt einer Ebene mit einer sie nicht schneidenden Kugelfläche verstanden werden, also mit einer Kugelfläche, deren Mittelpunct um mehr als ihren Halbmesser von der Ebene entfernt ist.

Bezeichnen \(S\) und \(r\) den Mittelpunct und den Halbmesser einer Kugelfläche \(\sigma\), und \(K\) und \(h\) den Mittelpunct und den Halbmesser des Kreises \(k\), in welchem von \(\sigma\) eine Ebene \(\varepsilon\) geschnitten wird, so ist \(KS\) auf \(\varepsilon\) perpendicular, und
\[h^{2}=r^{2}-KS^{2}.\]
Ist nun \(KS\) absolut grösser als \(r\), so wird \(h^{2}\) negativ, also \(h\) selbst von der Form \(h_1.\sqrt{-1}\), und man kann daher statt der vorigen geometrischen Definition eines imaginären Kreises auch die analytische setzen, dass es ein Kreis ist, dessen Mittelpunct reell, und von dessen Halbmesser das Quadrat negativ ist.

Nur von imaginären Kreisen dieser Art wird im Folgenden die Rede sein. Denn man hat mit gleichem Rechte auch diejenigen Kreise imaginär zu nennen, deren Mittelpunct reell, und deren Halbmesser von der complexen Form \(c+h.\sqrt{-1}\) ist, desgleichen diejenigen, welche einen reellen Halbmesser und einen imaginären Mittelpunct haben, sowie noch solche, deren Halbmesser und Mittelpunct zugleich imaginär sind.

Sind von einem imaginären Kreise der Art, welche hier allein in Betracht kommen soll, seine Ebene \(\varepsilon\), sein Mittelpunct \(K\), und sein Halbmesser \(h\), gleich \(h_1.\sqrt{-1}\), gegeben, so errichte man, der geometrischen Definition eines solchen Kreises gemäss, auf \(\varepsilon\) in \(K\) ein Perpendikel und beschreibe eine Kugelfläche \(\sigma\) mit einem beliebigen Halbmesser \(r\) um einen Mittelpunct \(S\), welcher in dem Perpendikel oder der Axe des Kreises also liegt, dass
\[KS^{2}=r^{2}-h^{2}=r^{2}+h_1^{2}.\] \NFolio{MB2}{318}Da der Halbmesser \(r\) hierbei willkürlich ist, so wollen wir ihn der Einfacheit\Sic{71} willen unendlich klein oder auch geradezu gleich 0 annehmen, uns also die Kugel in \(S\) concentrirt vorstellen und diesen Punct \(S\) den \Sp{Scheitel} des Kreises nennen. Auf solche Weise ist ein imaginärer Kreis durch seine Ebene \(\varepsilon\) und seinen ausserhalb \(\varepsilon\) liegenden Scheitel \(S\) vollständig bestimmt; sein Mittelpunct ist der Fusspunct \(K\) des von \(S\) auf \(\varepsilon\) gefällten Perpendikels, sein Halbmesser gleich
\[h_1.\sqrt{-1}=KS.\sqrt{-1},\]
er selbst aber der imaginäre Durchschnitt einer in \(S\) concentrirten Kugelfläche mit \(\varepsilon\).

Im Nachstehenden will ich nun zeigen, wie sich mit Hülfe dieser geometrischen Bedeutung des Punctes \(S\) die merkwürdigen Eigenschaften imaginärer Kreise auf das Einfachste entwickeln lassen\Fn{Die meisten dieser Eigenschaften findet man in \emph{Chasles, Traité de Géométrie supérieure}, Chap. XXXIII, zusammengestellt --- um sie im folgenden Chap. auf die Theorie der Kegel mit kreisförmiger Basis anzuwenden. --- Der Verfasser geht von der analytischen Definition imaginärer Kreise aus und kommt gleichfalls auf den Punct \(S\), ohne jedoch, wie es scheint, dessen eigentliche geometrische Bedeutung erkannt zu haben, indem er nur sagt (article 787): Ces propriétés permettent de substituer le point \(S\) au cercle imaginaire dans la définition des \emph{points conjugués}, comme dans celle de la \emph{polaire} d'un point.}.

\Sp{Zusätze}. \emph{a}) Es bedarf kaum der Erinnerung, dass einem imaginären Kreise ausser dem \(S\) noch ein anderer Punct als Scheitel zukommt, welcher in dem auf \(\varepsilon\) in \(K\) errichteten Perpendikel auf der anderen Seite von \(\varepsilon\) eben so weit wie \(S\) von \(K\) entfernt liegt. Zugleich erhellt, dass man einen imaginären Kreis auch als den imaginären Durchschnitt zweier in seinen zwei Scheiteln concentrirten Kugelflächen betrachten kann.

\emph{b}) Auch einem reellen Kreise kann man einen oder vielmehr zwei Scheitel beilegen, nur dass diese, zufolge der ihre Oerter bestimmenden Gleichung
\[KS^{2}=-h^{2},\]
zwei imaginäre Puncte der Axe des Kreises sind, während sie vorhin reell waren. Ein reeller Kreis kann daher ebenfalls als der Durchschnitt seiner Ebene mit einer in seinem (imaginären) Scheitel concentrirten Kugelfläche angesehen werden.

Zu noch mehrerer Erläuterung denke man sich ein System zweier sich rechtwinklig in \(K\) schneidender Geraden \(l\) und \(l'\); gleichweit \NFolio{MB2}{319}von \(K\) und auf verschiedenen Seiten dieses Punctes liegen in \(l\) die reellen Puncte \(A\), \(B\) und in \(l'\) die imaginären \(A'\), \(B'\), so dass
\[KB'=-KA'=KB.\sqrt{-1}=-KA.\sqrt{-1},\]
Wird nun dieses System um \(l\) (\(l'\)) als Axe gedreht, so beschreiben \(A'\), \(B'\) (\(A\), \(B\)) einen imaginären (reellen) Kreis, dessen Scheitel die reellen Puncte \(A\), \(B\) (die imaginären \(A'\), \(B'\)) sind.

\SecKey{12-s2}§. 2. Ist Punct \(P\) ein Punct in der Ebene \(\varepsilon\) eines Kreises \(k\), \(K\) des Kreises Mittelpunct, und \(h\) dessen Halbmesser, so ist für jede in \(\varepsilon\) durch \(P\) gezogene Gerade, wenn \(U\), \(V\) ihre Durchschnitte mit \(k\) bezeichnen, das Product \(PU.PV\) von constanter Grösse, gleich \(PK^{2}-h^{2}\), und wird die \Sp{Potenz} des Punctes \(P\) in Bezug auf den Kreis \(k\) genannt. --- Gleicherweise ist, wenn eine durch \(P\) gelegte Gerade eine Kugelfläche, deren Mittelpunct \(S\), und deren Halbmesser gleich \(r\) ist, in \(U\) und \(V\) schneidet, das Product
\[PU.PV=PS^{2}-r^{2}\]
und heisst die \Sp{Potenz} von \(P\) in Bezug auf die Kugelfläche.

Es folgt hieraus unmittelbar, dass die Potenz eines Punctes \(P\) in Bezug auf eine Kugelfläche \(\sigma\) und die Potenz desselben \(P\) in Bezug auf den Kreis \(k\), in welchem eine beliebig durch \(P\) gelegte Ebene die \(\sigma\) schneidet, einander gleich sind. Denken wir uns nun \(\sigma\) unendlich klein werdend, so reducirt sich die Potenz von \(P\) auf \(PS^{2}\), und es ist daher für jede dnrch\Sic{72} \(P\) gelegte Ebene die Potenz von \(P\) in Bezug auf den imaginären Kreis, dessen Scheitel \(S\) ist, gleich \(PS^{2}\); d. h. \emph{in Bezug auf einen imaginären Kreis ist die Potenz eines in seiner Ebene liegenden Punctes dem Quadrate des Abstandes des Punctes vom Scheitel des Kreises gleich.}

Wie ohne Weiteres erhellt, leidet dieser Satz auch auf einen reellen Kreis, als bei welchem \(S\) imaginär ist, Anwendung. Zu bemerken ist nur, dass die Potenz \(PS^{2}\), \(=PK^{2}-h^{2}\), bei einem imaginären Kreise stets positiv, bei einem reellen dagegen positiv oder negativ ist, jenachdem \(P\) ausserhalb oder innerhalb des Kreises liegt.

\SecKey{12-s3}§. 3. Zwei Puncte \(Q\), \(R\) heissen in Bezug auf einen Kreis \(k\), in dessen Ebene sie liegen, \Sp{conjugirt}, wenn sie zu den zwei Puncten \(U\), \(V\), in welchen die Gerade \(QR\) den Kreis schneidet, harmonisch liegen, wenn also
\[QU:UR=QV:RV,\] \NFolio{MB2}{320}d. i., wenn \(P\) den Mittelpunct von \(QR\) bezeichnet,
\[QP+PU:QP-PU=PV+QP:PV-QP\text{ (vergl. Fig. 1).}\]

\Figs{\OneFig{MB2_320.1}{1}}
Es folgt hieraus
\[QP:PU=PV:QP\text{ und }PQ^{2}=PR^{2}=PU.PV=PS^{2}\]
(\Go{or-12-s2}{§. 2}), unter \(S\) den Scheitel von \(k\) verstanden. Ist daher \(k\) imaginär, folglich \(S\) reell, so ist, weil man in absolutem Sinne
\[PQ=PR=PS\]
hat, der Winkel \(QSR\), als ein Winkel im Halbkreise, ein rechter. \emph{Je zwei in Bezug auf einen imaginären Kreis conjugirte Puncte erscheinen demnach vom Scheitel des Kreises aus unter einem rechten Winkel.}

Sind \(R'\), \(R''\), \(\ldots\) noch andere Puncte, deren jeder mit \(Q\) in Bezug auf \(k\) conjugirt ist, so sind auch \(QSR'\), \(QSR''\), u. s. w. rechte Winkel, und es liegen folglich \(R\), \(R'\), \(R''\), \(\ldots\) in der Geraden, in welcher eine durch \(S\) perpendiculär auf \(SQ\) gelegte Ebene die Ebene von \(k\) schneidet, und welche Gerade, weil \(SK\) auf der Ebene von \(k\) rechtwinklig steht, mit der Geraden \(QK\) rechte Winkel macht. \emph{Der geometrische Ort des mit einem Puncte \(Q\) in Bezug auf einen imaginären Kreis conjugirten Punctes ist hiernach eine Gerade, die sogenannte \Sp{Polare} von \(Q\), welche die durch \(Q\) und den Mittelpunct des Kreises gelegte Gerade rechtwinklig schneidet.}

Man kann hieraus schliessen, dass auch bei einem reellen Kreise alle mit einem Puncte in Bezug auf den Kreis conjugirten Puncte in einer Geraden, in der Polare des Punctes, enthalten sind u. s. w. Umgekehrt lässt sich, wenn man diesen Satz für den reellen Kreis auf gewöhnliche Art erwiesen voraussetzt, der obige Satz vom rechten Winkel beim imaginären Kreise leicht aus ihm ableiten. Denn zuerst folgt aus dem Satze für den reellen Kreis, dass --- wenn man auf analoge Art bei einer Kugelfläche \(\sigma\) zwei Puncte in Bezug auf sie conjugirt nennt, sobald sie und die zwei Durchschnitte \(U\), \(V\) der durch sie gelegten Geraden mit \(\sigma\) zwei harmonirende Paare von Puncten sind --- dass alle mit demselben Puncte \(Q\) in Bezug auf \(\sigma\) conjugirte Puncte in einer Ebene \(\pi\), der Polarebene von \(Q\), enthalten sind, welche auf der den Mittelpunct \(S\) von \(\sigma\) mit \(Q\) verbindenden Geraden rechtwinklig steht, und dass die Polare von \(Q\) in Bezug auf den Kreis \(k\), in welchem eine durch \(Q\) gelegte Ebene \(\varepsilon\) die \(\sigma\) schneidet, der Durchschnitt von \(\pi\) mit \(\varepsilon\) ist. Wird nun \(\sigma\) von \(\varepsilon\) nicht geschnitten, und überdies \(\sigma\) verschwindend \NFolio{MB2}{321}klein angenommen, so wird einerseits \(k\) ein imaginärer Kreis, und \(S\) dessen Scheitel; andererseits wird \(UV\) gleich 0, und die Polarebene \(\pi\) von \(Q\) ist daher jetzt die rechtwinklig auf \(QS\) durch \(S\) selbst gelegte Ebene, und folglich für jeden Punct \(R\) der Ebene \(\varepsilon\Sic{73}\), also auch für jeden Punct \(R\) der Polare von \(Q\) in Bezug auf \(k\), als des Durchschnittes von \(\pi\) mit \(\varepsilon\), der Winkel \(QSR\) ein rechter.

\SecKey{12-s4}§. 4. Schneiden sich zwei in einer Ebene liegende Kreise \(k\), \(k'\) in den Puncten \(A\), \(B\), ist also die Gerade \(AB\) die Chordale der beiden Kreise, so schneiden sich zwei beliebige durch \(k\) und \(k'\) gelegte Kugelflächen \(\sigma\) und \(\sigma'\) in einem dritten durch \(A\), \(B\) gehenden Kreise \(k''\), dessen Ebene die Chordalebene der beiden Kugelflächen genannt werden kann. Die Chordale zweier in einer Ebene liegenden Kreise \(k\), \(k'\) ist daher einerlei mit der Geraden, in welcher ihre Ebene von der Chordalebene irgend zweier durch \(k\) und \(k'\) gelegten Kugelflächen geschnitten wird.

Ist von den zwei Kreisen nur der eine \(k\) reell und der andere \(k'\) imaginär, so nehme man für die durch \(k'\) zu legende Kugelfläche \(\sigma'\) eine unendlich kleine, welche den Scheitel \(S\) von \(k'\) zum Mittelpuncte hat. Für die durch \(k\) zu beschreibende Kugelfläche \(\sigma\) werde diejenige gewählt, welche zugleich durch \(S\) geht. Die Chordalebene von \(\sigma\) und \(\sigma'\) ist alsdann die in \(S\) die Fläche \(\sigma\) berührende Ebene, und \emph{es ist daher die gemeinsame Chordale eines reellen Kreises \(k\) und eines mit ihm in einer Ebene \(\varepsilon\) liegenden imaginären \(k'\) der Durchschnitt von \(\varepsilon\) mit einer zweiten Ebene \(\varepsilon_1\), welche die durch \(k\) und durch den Scheitel \(S\) von \(k'\) zu legende Kugelfläche \(\sigma\) in \(S\) berührt.}

\SecKey{12-s5}§. 5. \Sp{Folgerungen und Zusätze}. \emph{a}) Die Projection des Kreises \(k\) durch gerade von \(S\) aus gezogene Linien auf eine mit der Ebene \(\varepsilon_1\) parallele Ebene ist, weil \(k\) und \(S\) in der Kugelfläche \(\sigma\) enthalten sind, und weil \(\varepsilon_1\) die \(\sigma\) in \(S\) berührt, eine stereographische Projection von \(k\), und daher ebenfalls ein Kreis. Hat man daher einen Kegel, dessen Basis ein Kreis \(k\), und dessen Spitze \(S\) ist, und beschreibt man durch \(k\) und \(S\) eine Kugelfläche, so ist die an letztere in \(S\) gelegte Berührungsebene parallel mit den Ebenen des sogenannten Wechselschnittes; oder anders ausgedrückt: \emph{Hat man in einer Ebene einen reellen und einen imaginären Kreis, so ist die durch den Scheitel des letzteren und die gemeinsame Chordale beider gelegte Ebene parallel mit den Wechselschnitten des Kegels, welcher den reellen Kreis zur Basis und den Scheitel des imaginären zur Spitze hat.}

\NFolio{MB2}{322}\emph{b}) Die Kreise \(k\) und \(k'\) sind gegeben, wenn der Scheitel \(S\) von \(k'\) und die zwei Puncte \(A\), \(B\) gegeben sind, in welchen eine durch die Mittelpuncte \(K\) und \(K'\) von \(k\) und \(k'\) gelegte Ebene den Kreis \(k\) schneidet. Es ist nämlich \(\varepsilon\) oder die gemeinschaftliche Ebene von \(k\) und \(k'\) diejenige, welche die Ebene \(ABS\) in \(AB\) rechtwinklig schneidet, und \(AB\) ist ein Durchmesser des \(k\); und somit ist \(k\) durch \(\varepsilon\) und \(AB\), und \(k'\) durch \(\varepsilon\) und \(S\) bestimmt.

\emph{c}) Die durch \(k\) und \(S\) zu legende Kugelfläche \(\sigma\) wird von der Ebene \(ABS\) in einem grössten Kreise geschnitten, und wenn die an \(\sigma\) in \(S\) zu legende Berührungsebene \(\varepsilon_1\) die Centrallinie \(KK'\) oder \(AB\) in \(O\) schneidet, so ist \(SO\) eine Tangente an den Kreis \(ABS\), und das in der Ebene \(\varepsilon\) auf \(AB\) in \(O\) errichtete Perpendikel ist die Chordale von \(k\) und \(k'\).

Soll daher für die zwei durch das Dreieck \(ABS\) bestimmten Kreise \(k\) und \(k'\) die Chordale gefunden werden (vergl. \Go{or-fig-MB2_322.2}{Fig. 2}), so beschreibe man um das Dreieck einen Kreis, lege an denselben in \(S\) eine Tangente, und wenn diese die \(AB\) in \(O\) trifft, so ist das in \(O\) auf der Ebene \(ABS\) zu errichtende Perpendikel die gesuchte Chordale.

\Figs{\OneFig{MB2_322.2}{2}}
\emph{d}) Weil \(A\), \(B\), \(O\) in einer Geraden liegen und \(OS\) den Kreis \(ABS\) berührt, so ist
\[OS^{2}=OA.OB.\]
Und umgekehrt folgt aus dieser Gleichung, insofern \(A\), \(B\), \(O\) in einer Geraden sind, dass \(OS\) den Kreis \(ABS\) berührt, und dass somit \(S\) der Scheitel eines imaginären Kreises ist, welcher mit dem durch \(AB\) bestimmten reellen Kreise die durch \(O\) bestimmte Gerade zur gemeinsamen Chordale hat. Die Scheitel aller der hierdurch charakterisirten imaginären Kreise liegen daher in einem Kreise, dessen Axe die gemeinsame Chordale jener Kreise, dessen Mittelpunct \(O\), und dessen Halbmesser gleich \(\sqrt{OA.OB}\) ist. --- Die Puncte \(E\), \(F\), in denen dieser Kreis (vergl. \Go{or-fig-MB2_322.2}{Fig. 2}) die \(AB\) schneidet, sind die Oerter von \(S\), für welche der imaginäre Kreis \(k'\) sich auf einen Punct, auf \(E\) oder \(F\) selbst, reducirt.

\NFolio{MB2}{323}\emph{e}) Aus der eben gemachten Construction lassen sich einige, vielleicht noch nicht ausgesprochene, die harmonische Theilung betreffende Sätze ableiten. Weil \(OS\) den Kreis \(ABS\) berührt, so schneiden sich dieser und der Kreis \(ESF\) rechtwinklig; und weil
\[OE^{2}=OF^{2}=OS^{2}=OA\cdot OB,\]
so sind die Paare \(A\), \(B\) und \(E\), \(F\) in Harmonie (vergl. \Go{or-12-s3}{§. 3}). \emph{Schneiden sich mithin zwei Kreise rechtwinklig, so wird jeder Durchmesser (\(EF\)) des einen von dem anderen (in \(A\) und \(B\)) harmonisch getheilt. Und umgekehrt: Zwei Kreise, von denen der eine einen Durchmesser des anderen harmonisch theilt, schneiden sich rechtwinklig.}

Etwas einfacher gestalten sich diese Sätze, wenn man, ebenso wie \(EF\) ein Durchmesser von \(ESF\) ist, auch \(AB\) einen Durchmeser\Sic{74} des Kreises \(ABS\) sein lässt, nämlich: \emph{Die Centrallinie zweier sich rechtwinklig schneidenden Kreise wird von ihnen in zwei harmonirenden Paaren von Puncten geschnitten; und umgekehrt.} Man kann hiernach, wenn \(K\) und \(O\) die Mittelpuncte der in einer Geraden liegenden Punctenpaare \(A\), \(B\) und \(E\), \(F\) sind, als Definition der harmonischen Lage dieser Paare auch die Formel
\[KA^{2}+OE^{2}=KO^{2}\text{ oder }AB^{2}+EF^{2}=4KO^{2}\]
gebrauchen, indem, wenn \(K\), \(O\) die Mittelpuncte zweier sich in \(S\) rechtwinklig schneidenden Kreise sind,
\[KS^{2}+OS^{2}=KO^{2}\]
ist.

\emph{f}) Die voranstehenden Sätze lassen sich dadurch verallgemeinern, dass man zu ihrer Figur eine kreisverwandte construirt, wodurch auch die gerade Linie \(ABEF\) in einen Kreis übergeht, die Winkel aber, unter welchen die Kreise durch \(A\), \(B\) und durch \(E\), \(F\) diese Linie und einander schneiden, unverändert bleiben. Man kann somit unter Anderen schliessen, \emph{dass, wenn von drei in einer Ebene oder auch in einer Kugelfläche liegenden Kreisen je zwei sich rechtwinklig schneiden, ein jeder von den jedesmal zwei übrigen harmonisch getheilt wird.} Es sind aber zwei Puncte \(A\), \(B\) eines Kreises mit zwei anderen \(E\), \(F\) desselben in harmonischer Lage, wenn die Verhältnisse der Sehnen \(AE:EB\) und \(AF:FB\) einander gleich sind\Fn{Vergl. »Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen der Planimetrie zu gelangen«, \Go{or-7-s8}{§. 8} (pag. 189 des vorliegenden Bandes).}.

\emph{g}) In Betreff zweier in einer Ebene liegender und einander rechtwinklig schneidender Kreise mag hier noch folgender mir merkwürdig \NFolio{MB2}{324}scheinende Satz eine Stelle finden: \emph{Wenn zwei Sehnen zweier Kreise sich rechtwinklig halbiren und die Summe ihrer Quadrate Null ist, so schneiden sich die Kreise rechtwinklig.}

Denn weil die zwei Sehnen einander rechtwinklig halbiren sollen, so geht jede derselben durch den Mittelpunct des Kreises, von welchem sie nicht Sehne ist, und es sind daher, wenn \(K\), \(K'\) die Mittelpuncte der beiden Kreise, \(AB\), \(A'B'\) resp. deren Sehnen, und \(M\) den gemeinsamen Mittelpunct der Sehnen bezeichnen, \(A\), \(M\), \(K'\) in einer Geraden, desgl. \(A'MK\) in einer solchen, welche die erstere rechtwinklig schneidet; folglich
\[\EqKey{or-eq-1211-1}MA^{2}+MK^{2}=KA^{2},\tag{1}\]
\[\EqKey{or-eq-1211-2}MA'^{2}+MK'^{2}=K'A'^{2},\tag{2}\]
\[\EqKey{or-eq-1211-3}KK'^{2}=MK^{2}+MK'^{2}.\tag{3}\]

Nächstdem ist nach der Voraussetzung
\[\EqKey{or-eq-1212-4}0=MA^{2}+MA'^{2},\tag{4}\]
so dass --- vollkommen so wie im \Go{or-12-s1}{§. 1} zu Ende --- von den zwei Punctepaaren \(A\), \(B\) und \(A'\), \(B'\) nur das eine reell, das andere imaginär ist. Addirt man aber die Gleichungen \Go{or-eq-1211-1}{(1)}, \Go{or-eq-1211-2}{(2)}, \Go{or-eq-1211-3}{(3)} und \Go{or-eq-1212-4}{(4)}, so kommt
\[KK'^{2}=KA^{2}+K'A^{2}\Sic{75}\]
gleich der Summe der Quadrate der Halbmesser der zwei Kreise, deren Mittelpuncte \(K\), \(K'\) sind; folglich u. s. w.

Eben so leicht lässt sich auch der umgekehrte Satz darthun, \emph{dass nämlich, wenn zwei Sehnen zweier sich rechtwinklig schneidender Kreise sich rechtwinklig halbiren, die Summe ihrer Quadrate Null ist;} woraus in Verbindung mit dem vorigen Satze noch fliesst: \emph{dass, wenn von zwei einander rechtwinklig halbirenden Sehnen zweier Kreise die Summe der Quadrate Null ist, dieselbe Relation auch für jedes andere Paar sich rechtwinklig halbirender Sehnen der beiden Kreise statt hat.}

\emph{h}) Zu dem eben geführten Beweise dürften nachstehende Bemerkungen nicht überflüssig sein. --- Denkt man sich in der Ebene der Figur alle die Kreise construirt, welche theils \(AB\), theils \(A'B'\) zur Sehne haben, und bezeichnet diese zwei Systeme von Kreisen resp. mit \(\Sigma\) und \(\Sigma'\), so ist, weil die Linien \(AB\) und \(A'B'\) einander rechtwinklig halbiren, die Gerade \(AB\) (\(A'B'\)), welche kurz \(l\) (\(l'\)) heisse, die gemeinsame Chordale und \(l'\) (\(l\)) die gemeinsame Centrallinie aller Kreise des Systems \(\Sigma\) (\(\Sigma'\)). Dabei hat man die Gerade \(l\) (\(l'\)) als den unendlich grossen zu \(\Sigma\) (\(\Sigma'\)) gehörigen Kreis anzusehen Ferner ist für den Kreis des Systems \(\Sigma'\), dessen in \(l\) liegender. \NFolio{MB2}{325}Mittelpunct \(K'\) mit \(A\) coïncidirt, das Quadrat seines Halbmessers nach \Go{or-eq-1211-2}{(2)} gleich
\[K'A'^{2}=MA'^{2}+MA^{2},\]
folglich nach \Go{or-eq-1212-4}{(4)} gleich 0. Zu \(\Sigma'\) gehört daher auch der als ein unendlich kleiner Kreis betrachtete Punct \(A\), und desgleichen auch \(B\); und ebenso sind die in \(A'\) und \(B'\) concentrirten Kreise zu \(\Sigma\) gehörig.

Die zwei Punctepaare \(A\), \(B\) und \(A'\), \(B'\) --- oder vielmehr nur das reelle unter ihnen, welches \(A\), \(B\) sei --- ausgenommen, gehen durch jeden anderen reellen Punct \(P\) der Ebene zwei reelle zu \(\Sigma\) und \(\Sigma'\) gehörige und mithin einander rechtwinklig schneidende Kreise. Der eine ist der durch \(P\), \(A\), \(B\) zu beschreibende; und wenn die an diesen Kreis in \(P\) gelegte Tangente die \(l\) in \(K'\) trifft, so ist \(K'\) der Mittelpunct und \(K'P\) der Halbmesser des anderen.

Uebrigens wird von jedem zu \(\Sigma'\)(\(\Sigma\)) gehörigen Kreise der Abschnitt \(AB\) (\(A'B'\)) harmonisch getheilt, oder, was dasselbe ist: je zwei Kreise, von denen der eine zu \(\Sigma\), der andere zu \(\Sigma'\) gehört, schneiden sowohl die Gerade \(l\), als die \(l'\) in zwei Paaren harmonirender Puncte; und ich setze nur noch hinzu, dass man sich die zwei Systeme \(\Sigma\) und \(\Sigma'\) als die stereographische Projection aller Meridiane und aller Parallelkreise der Weltkugel auf eine durch die Weltpole \(A\) und \(B\) gelegte oder mit \(AB\) parallele Ebene veranschaulichen kann.

\SecKey{12-s6}§. 6. Suchen wir noch die Chordale zweier in einer Ebene \(\varepsilon\) liegenden imaginären Kreise \(k\) und \(k'\) zu bestimmen. Sie ist (nach \Go{or-12-s4}{§. 4}) der Durchschnitt von \(\varepsilon\) mit der Chordalebene \(\varepsilon_1\) zweier in den Scheiteln \(S\) und \(S'\) von \(k\) und \(k'\) concentrirt zu denkenden Kugelflächen. Nun sind überhaupt für jeden Punct \(P\) der Chordalebene \(\varepsilon_1\) zweier Kugelflächen \(\sigma\) und \(\sigma'\) seine Potenzen in Bezug auf \(\sigma\) und in Bezug auf \(\sigma'\) einander gleich, da jede derselben der Potenz von \(P\) in Bezug auf den Durchschnittskreis von \(\sigma'\) mit \(\sigma\) gleich ist; also
\[PS^{2}-r^{2}=PS'^{2}-r'^{2},\]
wenn \(S\), \(S'\) die Mittelpuncte und \(r\), \(r'\) die Halbmesser von \(\sigma\), \(\sigma'\) bezeichnen. Im vorliegenden Falle, wo \(r\) und \(r'\) Null sind, hat man daher für jeden Punct \(P\) der Ebene \(\varepsilon_1\)
\[PS^{2}=PS'^{2},\]
d. h. \(\varepsilon_1\) halbirt \(SS'\) rechtwinklig, und \emph{es ist folglich die Chordale zweier in einer Ebene enthaltener imaginärer Kreise der Durchschnitt dieser Ebene mit derjenigen, welche die die Scheitel beider Kreise verbindende Linie rechtwinklig halbirt.}

\NFolio{MB2}{326}\Sp{Zusätze}. \emph{a}) Zur Bestimmung der Chordale zweier in einer Ebene \(\varepsilon\) enthaltenen Kreise \(k\), \(k'\), als des Durchschnittes von \(\varepsilon\) mit der Chordalebene \(\varepsilon_1\) irgend zweier durch \(k\), \(k'\) gelegten Kugelflächen \(\sigma\), \(\sigma'\), und wenn, wie im Vorigen, \(K\), \(K'\), \(S\), \(S'\) die Mittelpuncte, und \(h\), \(h'\), \(r\), \(r'\) die Halbmesser von \(k\), \(k'\), \(\sigma\), \(\sigma'\) bezeichnen, hat man überhaupt die drei Gleichungen
\[\EqKey{or-eq-1218-1}KS^{2}+h^{2}=r^{2},\tag{1}\]
\[\EqKey{or-eq-1218-2}K'S'^{2}+h'^{2}=r'^{2},\tag{2}\]
\[\EqKey{or-eq-1218-3}PS^{2}-r^{2}=PS'^{2}-r'^{2}.\tag{3}\]

Hierin sind \(K\), \(K'\), \(h\), \(h'\) gegeben, und \(S\), \(S'\) oder \(r\), \(r'\) können willkürlich bestimmt werden, wodurch mittelst \Go{or-eq-1218-1}{(1)} und \Go{or-eq-1218-2}{(2)} \(r\), \(r'\) oder \(S\), \(S'\), und alsdann mittelst \Go{or-eq-1218-3}{(3)} die Ebene \(\varepsilon_1\) bestimmt sind. --- Im Vorhergehenden, wo \(h^{2}\), \(h'^{2}\) negativ und damit \(k\), \(k'\) imaginär waren, wurde
\[r=r'=0\]
gesetzt. Zufolge \Go{or-eq-1218-1}{(1)} und \Go{or-eq-1218-2}{(2)} wurden dadurch \(S\), \(S'\) die Scheitel von \(k\), \(k'\), und wegen \Go{or-eq-1218-3}{(3)} wurde \(\varepsilon_1\) eine die \(SS'\) rechtwinklig halbirende Ebene. --- Sind dagegen \(k\), \(k'\) reell, also \(h^{2}\), \(h'^{2}\) positiv, so wird es am einfachsten sein
\[r^{2}=r'^{2}=h^{2}+h'^{2}\]
zu setzen, als wodurch sich die drei Gleichungen auf
\[KS^{2}=h'^{2},\quad K'S'^{2}=h^{2},\quad PS^{2}=PS'^{2}\]
reduciren. Hiernach trage man auf die Axen von \(k\), \(k'\) die Abschnitte
\[KS=h',\quad K'S'=h,\]
gleichviel ob auf einerlei, oder verschiedenen Seiten von \(\varepsilon\), und es wird wiederum eine die \(SS'\) rechtwinklig halbirende Ebene \(\varepsilon_1\) die \(\varepsilon\) in der Chordale schneiden; oder, was dasselbe ist: es wird ein in der Ebene \(KK'SS'\) im Mittelpuncte von \(SS'\) auf \(SS'\) errichtetes Perpendikel die Centrallinie \(KK'\) in dem Puncte \(O\) treffen, durch welchen rechtwinklig auf jener Ebene die gesuchte Chordale zu legen ist.

\emph{b}) Die \emph{P}otenzen von \(O\) in Bezug auf die Kreise \(k\) und \(k'\) sind gleich \(OK^{2}-h^{2}\) und \(OK'^{2}-h'^{2}\); und da diese nach der Natur der Chordale einander gleich sein müssen, so hat man
\[OK'^{2}-OK^{2}=h'^{2}-h^{2}.\]
Hieraus aber und aus
\[OK'-OK=KK'\]
folgt
\[OK=\frac{h'^{2}-h^{2}-KK'^{2}}{2KK'},\quad OK'=\frac{h'^{2}-h^{2}+KK'^{2}}{2KK'};\] \NFolio{MB2}{327}und dieselben Werthe für \(OK\) und \(OK'\) ergeben sich, wie gehörig, auch aus der eben bemerkten einfachen Construction.

\emph{c}) Heisst \(O_1\) der Durchschnitt der Chordale mit der Centrallinie, wenn die Halbmesser der zwei um \(K\), \(K'\) beschriebenen Kreise imaginär, gleich \(h.\sqrt{-1}\) und \(h'.\sqrt{-1}\), sind, so wird
\[O_1K=\frac{-h'^{2}+h^{2}-KK'^{2}}{2KK'}=-OK'\]
und ebenso
\[O_1K'=-OK,\]
d. h. \(OO_1\) und \(KK'\) haben einerlei Mittelpunct; ein Resultat, welches aus den für \(O\) und \(O_1\) angegebenen Constructionen auf den ersten Blick hervorgeht.

\SecKey{12-s7}§. 7. Wenn eine Kugelfläche \(\gamma\) von endlicher Grösse und eine Ebene \(\varepsilon\) sich nicht schneiden, so kann ihr gegenseitiger imaginärer Durchschnitt \(k\), den wir bisher als einen imaginären in \(\varepsilon\) enthaltenen Kreis betrachteten, auch als ein imaginärer Kreis der Kugelfläche \(\gamma\) angesehen werden. Letztere und die zwei in den Scheiteln \(S\), \(S_1\) von \(k\) concentrirten Kugelflächen \(\sigma\), \(\sigma_1\) schneiden sich alsdann gemeinschaftlich in \(k\) und haben mithin eine gemeinsame Centrallinie und eine gemeinsame Chordalebene \(\varepsilon\), welche die Centrallinie im Mittelpuncte \(K\) von \(k\) rechtwinklig schneidet. Dabei müssen von \(K\), als einem Puncte der Chordalebene, die Potenzen in Bezug auf \(\sigma\), \(\sigma_1\), \(\gamma\) einander gleich sein, also
\[KS^{2}=KS_1^{2}=KA.KB,\]
wenn die Gerade \(SS_1\) die Kugelfläche \(\gamma\) in \(A\), \(B\) schneidet, und es sind daher \(S\), \(S_1\) und \(A\), \(B\) zwei harmonirende Paare. \emph{Die zwei Scheitel \(S\), \(S_1\) eines imaginären Kugelkreises liegen demnach mit dem Mittelpuncte der Kugel in einer Geraden und sind mit den zwei Durchschnitten dieser Geraden und der Kugelfläche in Harmonie.} Der Kreis selbst aber hat, wie wir schon wissen, die Gerade \(SS_1\) zur Axe, den Mittelpunct von \(SS_1\) zu seinem Mittelpuncte, und das Quadrat seines Durchmessers ist dem negativen Quadrate von \(SS_1\) gleich.

Was noch \emph{die gemeinsame Chordale zweier Kugelkreise} anlangt, so ist sie, als die ihre zwei (reellen oder imaginären) Durchschnitte verknüpfende Gerade, in der Ebene eines jeden der beiden Kreise zugleich enthalten, mithin \emph{der gegenseitige Durchschnitt ihrer Ebenen, und daher stets reell,} mögen die Kreise selbst entweder beide reell, oder beide imaginär, oder der eine reell und der andere imaginär sein. Es folgt hieraus unmittelbar der Satz, \emph{dass von drei Kugelkreisen \NFolio{MB2}{328}die drei Chordalen der drei Paare, zu denen sich die Kreise verbinden lassen, sich immer in einem Puncte, als dem gegenseitigen Durchschnitte der drei Ebenen dieser Kreise, treffen.}

Man könnte übrigens, um auf der Kugelfläche zu bleiben, die Chordale zweier Kugelkreise auch als den durch ihre zwei Durchschnitte zu legenden Hauptkreis definiren. Es würde dies derjenige sein, in welchem eine durch den Mittelpunct der Kugel und den gegenseitigen Durchschnitt der Ebenen jener zwei Kreise gelegte Ebene die Kugelfläche schneidet; und die drei Chordalen, welche bei drei Kugelkreisen stattfinden, würden drei sich in denselben zwei Gegenpuncten schneidende Hauptkreise sein.

\selectlanguage{german}\frenchspacing
\UnitStart{13}{No. 13}{13. Ueber conjugirte Kreise (1858)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~10 (1858). \emph{Gesammelte Werke}~II (1886), pp.~329--348}
\PaperTitle{\NFolio{MB2}{329}Ueber conjugirte Kreise.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft d. Wissenschaften, math.-phys. Klasse, 1858, Bd. 10, p. 1--17.]}
\SecKey{13-s1}\NFolio{MB2}{331}§. 1. Zwei Kreise, welche in einer solchen Beziehung zu einander stehen, dass ihre Ebenen sich rechtwinklig schneiden, dass in die Durchschnittslinie dieser Ebenen zwei Durchmesser der Kreise fallen, und dass der eine dieser Durchmesser den anderen harmonisch theilt, zwei solche Kreise habe ich in meiner »Theorie der Kreisverwandtschaft« \Sp{conjugirte} Kreise genannt\Fn{Vergl. \Go{or-11-s22}{§. 22} daselbst, pag. 276 des vorliegenden Bandes.} und daselbst von ihnen den schon früher von \emph{Chasles} in seinem »\emph{Traité de géométrie supérieure}«, art. 795, aufgestellten Satz bewiesen, dass das Verhältniss zwischen den Abständen zweier Puncte des einen Kreises von einem Puncte des anderen unabhängig vom letzteren Puncte ist; dass also, wenn \(A\), \(B\) irgend zwei Puncte des einen, und \(X\), \(Y\) irgend zwei Puncte des anderen Kreises sind, sich
\[AX:BX=AY:BY\]
verhält\FnAgain{}.

Die Betrachtungen, welche ich in letzter Zeit über imaginäre Kreise angestellt und im Jahrgange 1857 dieser Berichte\Fn{Vergl. »Ueber imaginäre Kreise«, pag. 315 ff. des vorliegenden Bandes.} veröffentlicht habe, haben mich zu einer neuen ungleich einfacheren Auffassung des Begriffes conjugirter Kreise hingeführt und mich dadurch zugleich eine mir merkwürdig scheinende reciproke Beziehung, welche zwischen zwei Reihen von Kreisen, sowie zwischen zwei Reihen von Kugelflächen statthaben kann, finden lassen.

\SecKey{13-s2}§. 2. Um auch diese neueren Ergebnisse hier vorzulegen, gehe ich, wie in jenem Aufsatze, von der Bestimmung eines Kreises durch seine zwei \Sp{Scheitel} aus. Denn so habe ich dort die zwei Puncte \(S\) und \(T\) genannt, welche in der Axe des Kreises auf verschiedenen Seiten seines Mittelpunctes \(K\) also liegen, dass
\[KS^{2}=KT^{2}\] \NFolio{MB2}{332}gleich dem negativen Quadrate seines Halbmessers ist. Mit \(S\) und \(T\) ist daher der Kreis selbst gegeben, indem seine Axe die Gerade \(ST\), sein Mittelpunct \(K\) der Mittelpunct zwischen \(S\) und \(T\), und das Quadrat seines Halbmessers gleich
\[-KS^{2}=-KT^{2}\]
ist, oder, wie man auch sagen kann: weil der den Puncten \(S\) und \(T\), als Scheiteln, zugehörige Kreis als der gegenseitige Durchschnitt zweier in \(S\) und \(T\) concentrirten Kugelflächen angesehen werden kann. Bei einem reellen Kreise sind hiernach \(KS^{2}\) und \(KT^{2}\) negativ, mithin die Scheitel eines solchen zwei imaginäre Puncte seiner Axe. Sollen aber die Scheitel eines Kreises reell sein, so muss sein Halbmesser von der imaginären Form \(KS.\sqrt{-1}\), also der Kreis selbst imaginär sein, obwohl sein Mittelpunct und seine Axe, folglich auch seine Ebene reell bleiben. Uebrigens werden imaginäre Kreise solcher Art, und keiner anderen, wie in jenem früheren Aufsatze, auch gegenwärtig nur in Betracht kommen.

\SecKey{13-s3}§. 3. \emph{Die zwei Scheitel \(S\), \(T\) eines Kreises lassen sich auch als die zwei Puncte definiren, deren jeder von jedem Puncte \(X\) des Kreises einen Abstand gleich Null hat.}

In der That, ist \(K\) der Mittelpunct, also \(KX\) ein Halbmesser des Kreises, so ist nach dem Vorigen
\[KX^{2}=-KS^{2}.\]
Weil ferner \(KX\) auf der Axe \(ST\) des Kreises senkrecht steht, so ist zugleich
\[SX^{2}=KX^{2}+KS^{2},\]
folglich
\[SX^{2}=0,\]
und ebenso
\[TX^{2}=0.\]

Aber auch umgekehrt: Sind \(S\) und \(T\) die zwei Scheitel eines Kreises, so thun den Gleichungen
\[SX=0\text{ und }TX=0\]
keine anderen Puncte, als Puncte dieses Kreises Genüge. Denn in Folge dieser zwei Gleichungen hat man, wo auch \(K\) angenommen werden mag:
\[\EqKey{or-eq-1231-1}\left\{\begin{aligned} SX^{2}&=KS^{2}+KX^{2}-2.KS.KX\cos SKX=0,\\ TX^{2}&=KT^{2}+KX^{2}-2.KT.KX\cos TKX=0. \end{aligned}\right.\tag{1}\] \NFolio{MB2}{333}Lässt man nun \(K\) den Mittelpunct von \(ST\) sein, so wird
\[KS^{2}=KT^{2},\]
\(SKX\) und \(TKX\) werden Nebenwinkel, also
\[\cos TKX=-\cos SKX,\]
und man erhält durch Abzug der einen der beiden Gleichungen \Go{or-eq-1231-1}{(1)} von der anderen
\[KS.KX\cos SKX=0.\]
Hierin ist
\[KS=\frac{1}{2}TS,\]
also nicht gleich Null, aber auch nicht \(KX=0\), indem sonst zufolge der ersten der Gleichungen \Go{or-eq-1231-1}{(1)} \(KS=0\) würde. Mithin ist
\[\cos SKX=0,\]
also \(KX\) auf \(ST\) normal, und die Gleichungen \Go{or-eq-1231-1}{(1)} reduciren sich auf
\[KS^{2}=KT^{2}=-KX^{2};\]
folglich ist \(X\) der Punct eines Kreises, dessen Mittelpunct \(K\), und dessen Scheitel \(S\) und \(T\) sind.

Die jetzt erwiesenen zwei Sätze, welche die Uebereinstimmung der zuletzt aufgestellten Definition der Scheitel mit der vorhergehenden analytischen (\(KS^{2}=KT^{2}=-KX^{2}\)) darthun, erhellen übrigens auch aus der geometrischen Definition der Scheitel, als nach welcher der Kreis, dessen Scheitel \(S\) und \(T\) sind, von allen den Puncten \(X\), welche in den in \(S\) und in \(T\) concentrirten Kugelflächen zugleich liegen, also von denjenigen, für welche \(SX\) und \(TX\) zugleich Null sind, und von keinen anderen, gebildet wird. --- Eine merkwürdige Folgerung aus dieser Definition enthält das Nachstehende.

\SecKey{13-s4}§. 4. Seien \(S_1\) und \(T_1\) zwei Puncte eines Kreises \(k\), und \(S\), \(T\) die Scheitel desselben, so sind, letzterer Definition zufolge,
\[SS_1=0,\quad TS_1=0,\quad ST_1=0,\quad TT_1=0.\]

Zufolge derselben vier Gleichungen sind dann aber auch umgekehrt \(S\) und \(T\) zwei Puncte des Kreises \(k_1\), welcher \(S_1\) und \(T_1\) zu Scheiteln hat. Dabei liegen, wenn \(K\), \(K_1\) die Mittelpuncte von \(k\), \(k_1\), also auch von \(ST\), \(S_1T_1\), und \(\varepsilon\), \(\varepsilon_1\) die Ebenen von \(k\), \(k_1\) bezeichnen, \(K\) und \(S_1K_1T_1\) in \(\varepsilon\), und ebenso \(K_1\) und \(SKT\) in \(\varepsilon_1\), weil \(S\), \(T\) Puncte des \(k_1\) sind. Mithin schneiden sich \(\varepsilon\) und \(\varepsilon_1\) in der Centrallinie \(KK_1\) der beiden Kreise, und zwar rechtwinklig, weil \(SKT\), in \(\varepsilon_1\) liegend, auf \(\varepsilon\) normal ist. --- Endlich hat man, weil \(KS\) auf \(\varepsilon\) und daher auch auf \(KK_1\) rechtwinklig steht,
\[KS^{2}+KK_1^{2}=K_1S^{2};\] \NFolio{MB2}{334}und weil \(K_1S_1\) auf \(\varepsilon_1\), also auch auf \(K_1S\) normal ist,
\[K_1S_1^{2}+K_1S^{2}=SS_1^{2}=0;\]
folglich
\[KK_1^{2}=-KS^{2}-K_1S_1^{2}=h^{2}+h_1^{2},\]
wenn \(h\), \(h_1\) die Halbmesser von \(k\), \(k_1\) bedeuten. --- Dies gibt uns den allem Folgenden zu Grunde liegenden Satz:

\emph{Geht von zwei Kreisen der eine durch die Scheitel des anderen, so geht auch der andere durch die Scheitel des ersteren; dabei schneiden sich die Ebenen der beiden Kreise rechtwinklig in ihrer Centrallinie, und das Quadrat des gegenseitigen Abstandes ihrer Mittelpuncte ist der Summe der Quadrate ihrer Halbmesser gleich.}

\SecKey{13-s5}§. 5. Der jetzt gewonnene Satz lässt sich folgendergestalt auch mit Hülfe analytischer Geometrie einfach darthun. --- Seien \(S_1\), \(T_1\) zwei beliebige Puncte eines Kreises \(k\), dessen Mittelpunct \(K\). Man nehme die Ebene von \(k\) zur Ebene der \(x\), \(y\) eines rechtwinkligen Coordinatensystems, und das von \(K\) auf \(S_1T_1\) zu fällende Perpendikel zur Axe der \(x\), so liegen die Scheitel von \(k\), welche \(S\), \(T\) heissen, in der Ebene der \(x\), \(z\), und \(ST\) wird von der Axe der \(x\) rechtwinklig in \(K\) halbirt. Setzen wir daher die zwei auf die Axen der \(x\) und der \(z\) sich beziehenden Coordinaten von \(S\), gleich \(\xi'\), \(\zeta'\), so sind \(\xi'\), \(-\zeta'\) die Coordinaten von \(T\), \(\xi'\) ist die Abscisse des Mittelpunctes \(K\) von \(k\), und \(-\zeta'^{2}\) das Quadrat des Halbmessers von \(k\), mithin
\[(x-\xi')^{2}+y^{2}=-\zeta'^{2}\]
die Gleichung für \(k\). Setzen wir ferner von \(S_1\) und \(T_1\), als zwei in der Ebene der \(x\), \(y\) symmetrisch gegen die Axe der \(x\) liegenden Puncten, die Coordinaten gleich \(x'\), \(\pm y'\), so ist, weil \(S_1\), \(T_1\) Puncte von \(k\) sein sollen,
\[\EqKey{or-eq-1236-2}(x'-\xi')^{2}+y'^{2}=-\zeta'^{2}.\tag{2}\]

Wir wollen uns nun einen zweiten Kreis \(k_1\), dessen Scheitel \(S_1\) und \(T_1\) sind, hinzudenken. Er wird zufolge der über \(S_1\) und \(T_1\) gemachten Annahmen in der Ebene der \(x\), \(z\), und sein Mittelpunct \(K_1\) in der Axe der \(x\) liegen; die Abscisse von \(K_1\) wird gleich \(x'\), das Quadrat seines Halbmessers wird gleich \(-y'^{2}\), und folglich seine Gleichung
\[(x-x')^{2}+z^{2}=-y'^{2}\]
sein.

Dieser Gleichung geschieht aber, der Gleichung \Go{or-eq-1236-2}{(2)} zufolge, Genüge, wenn \(\xi'\), \(\pm\zeta'\) statt \(x\), \(z\) geschrieben werden, und es geht daher der Kreis \(k_1\) durch die Scheitel \(S\), \(T\) oder [\(\xi'\), \(\pm\zeta'\)] des \(k\).

\NFolio{MB2}{335}Wenn daher von zwei Kreisen \(k\) und \(k_1\) die Scheitel \(S_1\), \(T_1\) des einen \(k_1\) Puncte des anderen \(k\) sind, so sind auch die Scheitel \(S\), \(T\) des \(k\) Puncte des \(k_1\); die Ebenen von \(k\) und \(k_1\), als die Ebenen der \(x\), \(y\) und der \(x\), \(z\), schneiden sich rechtwinklig in der Axe der \(x\), d. i. in der Centrallinie \(KK_1\), und es ist
\[KK_1^{2}=(x'-\xi')^{2},\]
oder nach \Go{or-eq-1236-2}{(2)}:
\[KK_1^{2}=-y'^{2}-\zeta'^{2};\]
dies ist aber gleich der Summe der Quadrate der Halbmesser von \(k\) und \(k_1\), also nach der in \Go{or-13-s4}{§. 4} eingeführten Bezeichnung:
\[KK_1^{2}=h^{2}+h_1^{2}.\]

\SecKey{13-s6}§. 6. Die Gleichheit zwischen \(KK_1^{2}\) und \(h^{2}+h_1^{2}\) kann man auch dadurch ausdrücken, \emph{dass die Centrallinie der beiden Kreise von ihnen selbst in zwei harmonirenden Paaren von Puncten geschnitten wird.} Wird nämlich der eine Kreis um die Centrallinie als Axe gedreht, bis er in die Ebene des anderen zu liegen kommt, so schneidet er den anderen zufolge jener Gleichheit rechtwinklig. Nach meinem Aufsatze über imaginäre Kreise (vergl. \Go{or-12-s5}{§. 5}, \emph{c} daselbst), wird aber von zwei sich rechtwinklig schneidenden Kreisen jeder Durchmesser des einen von dem anderen Kreise harmonisch getheilt.

Zwei Kreise, von denen der eine durch die Scheitel des anderen geht, sind daher vollkommen einerlei mit zwei solchen, welche ich früher einander conjugirt genannt habe (\Go{or-13-s1}{§. 1}). Ich werde diese Benennung auch im Folgenden beibehalten, kann sie aber jetzt ganz kurz dadurch definiren, \emph{dass von zwei conjugirten Kreisen die zwei Scheitel des einen Puncte des anderen sind.}

\Sp{Zusatz}. Weil \(K\), \(K_1\) stets reelle Puncte sind, so ist \(h^{2}+h_1^{2}\), gleich \(KK_1^{2}\), stets positiv. Von zwei conjugirten Kreisen können daher nicht beide imaginär sein, sondern es sind entweder beide reell, oder der eine reell und der andere imaginär, und im letzteren Falle ist das Quadrat des Halbmessers des reellen Kreises das absolut grössere. Dass zwei imaginäre Kreise nicht conjugirt sein können, folgt übrigens schon daraus, dass alsdann ein imaginärer Kreis durch zwei reelle Puncte, nämlich durch die reellen Scheitel des anderen, gehen müsste, welches aber, wenigstens bei der hier gesetzten Beschränkung des Begriffes imaginärer Kreise, nicht möglich ist.

\SecKey{13-s7}§. 7. \Sp{Folgerungen}. \emph{a}) Von zwei oder mehreren Kreisen, deren jeder durch dieselben zwei Puncte geht, liegen die Scheitel in einem Kreise, in demjenigen nämlich, welcher diese zwei Puncte zu \NFolio{MB2}{336}Scheiteln hat, und daher mit jedem der ersteren Kreise conjugirt ist. --- Umgekehrt:

\emph{b}) Liegen die Scheitel von zwei oder mehreren Kreisen in einem Kreise, so haben die ersteren Kreise zwei Puncte gemein, nämlich die Scheitel des letzteren Kreises, mit welchem daher jeder der ersteren conjugirt ist.

\emph{c}) Zwei Kreise, welche zwei Puncte gemein und damit eine gemeinsame Chorde haben, pflegt man einander \Sp{chordal} zu nennen; und wenn es im Folgenden heisst, \emph{dass zwei Kreise \(k_1\) und \(k_2\) nach dem dritten \(k_{1,2}\) einander chordal sind}, so soll damit gesagt werden, dass die zwei Puncte, welche \(k_1\) und \(k_2\), als zwei chordale Kreise, mit einander gemein haben, die Scheitel des dritten \(k_{1,2}\) sind. Und weil dann auch umgekehrt der Kreis \(k_{1,2}\) durch die Scheitel von \(k_1\) und \(k_2\) geht, so lässt sich der Kreis, nach welchem zwei chordale Kreise dieses sind, auch als derjenige definiren, in welchem die vier Scheitel der zwei chordalen Kreise enthalten sind.

\emph{d}) Sind demnach \(k_1\) und \(k_2\) nach \(k_{1,2}\) chordal, so ist \(k_1\) sowohl, als \(k_2\) mit \(k_{1,2}\) conjugirt; und umgekehrt.

\emph{e}) Wenn daher von drei Kreisen \(k_1\), \(k_2\), \(k_3\) die zwei ersten \(k_1\), \(k_2\) nach dem Kreise \(k_{1,2}\) und die zwei letzten \(k_2\), \(k_3\) nach dem Kreise \(k_{2,3}\) chordal sind, so sind auch \(k_{1,2}\) und \(k_{2,3}\) nach \(k_2\) chordal. Denn der gemachten Annahme zufolge sind \(k_2\) und \(k_{1,2}\), desgleichen \(k_2\) und \(k_{2,3}\) conjugirt; folglich u. s. w.

\SecKey{13-s8}§. 8. Betrachten wir jetzt eine Reihe von Kreisen \(k_1\), \(k_2\), \(k_3\), \(k_4\), \(\ldots\), von denen je zwei nächstfolgende \(k_1\) und \(k_2\), \(k_2\) und \(k_3\), \(k_3\) und \(k_4\), u. s. w. einander chordal, und dieses resp. nach den Kreisen \(k_{1,2}\), \(k_{2,3}\), \(k_{3,4}\), \(\ldots\) sind. Alsdann sind hinwiederum je zwei nächstfolgende Kreise der letzteren Reihe, \(k_{1,2}\) und \(k_{2,3}\), \(k_{2,3}\) und \(k_{3,4}\), u. s. w., resp. nach den Kreisen \(k_2\), \(k_3\), \(\ldots\) der ersteren chordal (\Go{or-13-s7}{§. 7}, \emph{e}), und \emph{es stehen folglich die zwei Reihen in einer solchen reciproken Beziehung zu einander, dass die Paare gemeinsamer Puncte je zweier nächtfolgender\Sic{76} Kreise der einen Reihe die Scheitel der Kreise der jedesmal anderen Reihe sind.}

Nehmen wir hierbei noch an, dass je zwei nächstfolgende Kreise der \emph{ersten} Reihe (\(k_1\), \(k_2\), \(\ldots\)) sowohl hinsichtlich ihrer Lage, als ihrer Grösse unendlich wenig von einander verschieden sind, so wird ein Gleiches offenbar auch von je zwei nächsten Kreisen der \emph{zweiten} Reihe (\(k_{1,2}\), \(k_{2,3}\), \(\ldots\)) gelten. Die gemeinsamen Puncte je zweier nächsten und daher chordalen Kreise der ersten Reihe werden alsdann eine Curve \(c\) bilden, die Enveloppe aller dieser Kreise; und \NFolio{MB2}{337}auf gleiche Art wird von den gemeinsamen Puncten je zweier nächsten Kreise der zweiten Reihe, als welche ebenfalls chordal sind, eine zweite, die zweite Reihe umhüllende Curve \(\gamma\) gebildet werden. Auch kann man nach dem Vorhergehenden diese zwei Curven \(c\) und \(\gamma\), als gebildet von den Scheiteln der Kreise der zweiten und von denen der Kreise der ersten Reihe, betrachten. Sowie aber die zwei Kreisreihen, so werden auch diese zwei Curven in reciproker Beziehung stehen, so dass die aus der zweiten ebenso abgeleitete Curve, wie es die zweite aus der ersten war, wiederum die erste ist.

\SecKey{13-s9}§. 9. Um uns das Gesagte durch den einfachsten hierbei möglichen Fall zu näherer Anschauung zu bringen, wollen wir mit Rücksicht darauf, dass je zwei Kreise einer Ebene chordal sind, setzen, dass die Kreise der ersten Reihe in einer Ebene, es sei in der Ebene der \(x\), \(y\) eines rechtwinkligen Coordinatensystems, und die Mittelpuncte dieser Kreise in einer Geraden, es sei in der Axe \(x\) dieses Systems, enthalten sind. Die Scheitel dieser Kreise liegen daher in der Ebene der \(x\), \(z\) symmetrisch gegen die Axe der \(x\). Seien hiernach in dieser Ebene \(\xi\), \(\pm\zeta\) die Coordinaten der Scheitel eines dieser Kreise \(k\), und \(\xi+d\xi\), \(\pm(\zeta+d\zeta)\) die Coordinaten der Scheitel des nächstfolgenden Kreises \(k'\), so sind \(\xi\) und \(\xi+d\xi\) die Abscissen der Mittelpuncte und \(-\zeta^{2}\) und \(-(\zeta+d\zeta)^{2}\) die Quadrate der Halbmesser von \(k\) und \(k'\). Die Gleichungen für \(k\) und \(k'\) sind daher
\[(x-\xi)^{2}+y^{2}=-\zeta^{2}\]
und
\[(x-\xi-d\xi)^{2}+y^{2}=-(\zeta+d\zeta)^{2}.\]

Die Verbindung dieser beiden Gleichungen oder, was dasselbe ist, die Verbindung der Gleichungen
\[\EqKey{or-eq-1251-1}(x-\xi)^{2}+y^{2}+\zeta^{2}=0\tag{1}\]
\[\EqKey{or-eq-1251-2}(x-\xi)d\xi=\zeta d\zeta\tag{2}\]
gibt die Coordinaten \(x\), \(\pm y\) der zwei gemeinsamen Puncte von \(k\) und \(k'\), also die Coordinaten zweier Puncte der Curve \(c\), die daher in der Ebene der \(x\), \(y\) symmetrisch gegen die Centrallinie aller Kreise der ersten Reihe, d. i. gegen die Axe der \(x\), liegt, während die Curve \(\gamma\), welche durch die Scheitel dieser Kreise, also durch die Puncte [\(\xi\), \(\pm\zeta\)] und [\(\xi+d\xi\), \(\pm(\zeta+d\zeta)\)] geht, in der Ebene der \(x\), \(z\) begriffen ist und gegen die Axe der \(x\) gleichfalls eine symmetrische Lage hat.

Die Gleichungen für \(c\) und \(\gamma\) haben demnach die Formen
\[\EqKey{or-eq-1252-3}\EqKey{or-eq-1252-4}\text{(3)}\quad y^{2}=f(x)\text{ und }\text{(4)}\quad \zeta^{2}=\varphi(\xi),\] \NFolio{MB2}{338}und man kann jetzt, wenn \(\gamma\), also die Function \(\varphi(\xi)\), gegeben ist, mittelst \Go{or-eq-1251-1}{(1)} und \Go{or-eq-1251-2}{(2)} die Function \(f(x)\) und damit \(c\) finden. In der That folgt aus \Go{or-eq-1252-4}{(4)}
\[2\zeta d\zeta=\varphi'(\xi)d\xi,\]
wodurch \Go{or-eq-1251-1}{(1)} und \Go{or-eq-1251-2}{(2)} übergehen in
\[\EqKey{or-eq-1252-6}\text{(5)}\quad (x-\xi)^{2}+y^{2}+\varphi(\xi)=0,\qquad \text{(6)}\quad 2(x-\xi)=\varphi'(\xi).\]

Hieraus aber folgt durch Elimination von \(\xi\) die verlangte Gleichung \Go{or-eq-1252-3}{(3)}.

Soll umgekehrt \(\varphi(\xi)\) aus \(f(x)\), also \(\gamma\) aus \(c\) gefunden werden, so gehe man von den in der Ebene der \(x\), \(z\) liegenden Kreisen oder den Kreisen der zweiten Reihe aus. Als Gleichung eines solchen kann wiederum die Gleichung \Go{or-eq-1251-1}{(1)} betrachtet werden, in welcher jetzt \(\xi\) und \(\zeta\) die von einem seiner Puncte zum anderen veränderlichen Coordinaten, \(x\) die Abcisse\Sic{77} seines Mittelpunctes, und \(-y^{2}\) das Quadrat seines Halbmessers bedeuten, und daher die Puncte [\(x\), \(\pm y\)] seine Scheitel sind. Die zwei Puncte [\(\xi\), \(\pm\zeta\)], welche er mit dem nächstfolgenden durch die Scheitel [\(x+dx\), \(\pm(y+dy)\)] bestimmten Kreise der zweiten Reihe gemein hat, werden durch Verbindung der Gleichung \Go{or-eq-1251-1}{(1)} mit der nach \(x\) und \(y\) differentiirten Gleichung \Go{or-eq-1251-1}{(1)}
\[(\xi-x)dx=ydy\tag{2*}\]
erhalten. Ist daher
\[f(x)=y^{2}\]
gegeben, so hat man
\[\EqKey{or-eq-1254-6S}2(\xi-x)=f'(x),\tag{6*}\]
und findet nun \(\zeta^{2}\) als Function von \(\xi\), indem man \(x\) aus \Go{or-eq-1254-6S}{(6*)} und der aus \Go{or-eq-1251-1}{(1)} fliessenden Gleichung
\[\EqKey{or-eq-1254-5S}(x-\xi)^{2}+f(x)+\zeta^{2}=0\tag{5*}\]
eliminirt.

\Sp{Zusatz}. Wenn die Coordination\Sic{78} \(x\), \(\pm y\) und \(\xi\), \(\pm\zeta\) zweier symmetrisch gegen die Axe der \(x\) liegender und den Curven \(c\) und \(\gamma\) zugehöriger Punctepaare, in der Gleichung \Go{or-eq-1251-1}{(1)} substituirt, ihr Genüge thun, so entsprechen diese Paare, zufolge der doppelten Bedeutung von \Go{or-eq-1251-1}{(1)}, einander dergestalt, dass der Kreis, welcher die eine Curve in den Puncten des einen Paares berührt, die in der anderen Curve liegenden Puncte des anderen Paares zu seinen Scheiteln hat. Zu jedem gegen die Axe der \(x\) symmetrischen Punctepaare der einen Curve gehört ein auf solche Weise ihm entsprechendes in der anderen. Die Relation zwischen den Abscissen \(x\) und \(\xi\) der beiden Paare ist \NFolio{MB2}{339}in der Gleichung \Go{or-eq-1252-6}{(6)}, desgleichen in \Go{or-eq-1254-6S}{(6*)}, sowie in der aus \Go{or-eq-1251-1}{(1)} mittelst \Go{or-eq-1252-3}{(3)} und \Go{or-eq-1252-4}{(4)} hervorgehenden Gleichung
\[(x-\xi)^{2}+f(x)+\varphi(\xi)=0\tag{7}\]
enthalten, wodurch man, wenn das eine Paar gegeben ist, das andere finden kann.

Weil zwei auf besagte Art einander entsprechende Punctepaare die Scheitelpaare zweier conjugirten Kreise sind, und weil von zwei solchen Kreisen entweder beide reell sind, oder der eine reell und der andere imaginär ist (\Go{or-13-s6}{§. 6}, Zus.), so ist, wie man noch bemerke, von zwei zusammengehörigen Punctepaaren entweder jedes aus zwei imaginären Puncten, oder das eine aus zwei imaginären und das andere aus zwei reellen Puncten zusammengesetzt.

\SecKey{13-s10}§. 10. \Sp{Erstes Beispiel}. Sei
\[f(x)=y^{2}=2px,\]
also die Curve \(c\) eine in der Ebene der \(x\), \(y\) enthaltene Parabel, deren Axe mit der Axe der \(x\) coïncidirt, und deren Parameter gleich \(2p\). Hiermit wird
\[f'(x)=2p,\]
und die Gleichungen \Go{or-eq-1254-5S}{(5*)} und \Go{or-eq-1254-6S}{(6*)} werden
\[(x-\xi)^{2}+2px+\zeta^{2}=0\text{ und }\xi-x=p,\]
woraus nach Elimination von \(x\)
\[\zeta^{2}=2p(\frac{1}{2}p-\xi)\]
folgt. Die Curve \(\gamma\) ist daher ebenfalls eine Parabel, welche, in der Ebene der \(x\), \(z\) liegend, die Axe der \(x\) nach einer der vorigen entgegengesetzten Richtung zur Axe hat, deren Parameter gleichfalls gleich \(2p\), und deren Scheitel, als für welchen \(\xi\) gleich \(\frac{1}{2}p\) ist, mit dem Brennpuncte der ersteren Parabel zusammenfällt. \emph{Die zwei reciproken Curven \(c\) und \(\gamma\) sind demnach gegenwärtig zwei Parabeln, deren gegenseitiges Verhalten dadurch genügend charakterisirt ist, dass ihre Ebenen sich rechtwinklig schneiden, und dass der Scheitel einer jeden der Brennpunct der jedesmal anderen ist.}

Zwischen den Abscissen \(x\) und \(\xi\) zweier einander entsprechenden Punctepaare der Parabeln \(c\) und \(\gamma\) findet die schon erhaltene Gleichung
\[\xi-x=p\]
statt. Sind daher \(A\) und \(A_1\) die Scheitel, folglich \(A_1\) und \(A\) die Brennpuncte von \(c\) und \(\gamma\), also
\[2AA_1=p,\] \NFolio{MB2}{340}und bestimmt man in der gemeinschaftlichen Axe \(AA_1\) zwei Puncte \(X\) und \(X_1\) also, dass auch dem Zeichen nach
\[XX_1=2AA_1,\]
so werden zwei rechtwinklig auf die Axe durch \(X\) und \(X_1\) gelegte Ebenen resp. die Parabeln \(c\) und \(\gamma\) in zwei entsprechenden Punctepaaren \(S\), \(T\) und \(S_1\), \(T_1\) treffen. Der letzten Gleichung gemäss sind nun für die Puncte \(A\), \(A_1\), \(X\), \(X_1\), die dazwischen liegenden Grenzfälle abgerechnet, nur nachstehende fünf Folgen möglich:
\[XX_1AA_1,\quad XAX_1A_1,\quad XAA_1X_1,\quad AXA_1X_1,\quad AA_1XX_1;\]
und man sieht leicht, dass bei der ersten und bei der zweiten Folge \(S\), \(T\) imaginär und \(S_1\), \(T_1\) reell, bei der dritten \(S\), \(T\) sowohl, als \(S_1\), \(T_1\) imaginär, und bei der vierten und fünften Folge \(S\), \(T\) reell und \(S_1\), \(T_1\) imaginär sind.

Die Gleichung
\[\xi-x=p\]
muss, wie schon bemerkt worden, auch dadurch hervorgehen, dass man in \Go{or-eq-1251-1}{(1)} für \(y^{2}\) und \(\zeta^{2}\) ihre Werthe \(2px\) und \(p^{2}-2p\xi\) setzt; und in der That findet sich damit
\[(x-\xi)^{2}+2p(x-\xi)+p^{2}=(x-\xi+p)^{2}=0.\]

Dies führt aber zu einer noch anderen, sehr merkwürdigen Eigenschaft der Figur. Denn da die linke Seite von \Go{or-eq-1251-1}{(1)} das Quadrat des gegenseitigen Abstandes der Puncte (\(x\), \(y\)) und (\(\xi\), \(\zeta\)) ausdrückt, so ist, wenn \(P\), \(\Pi\) irgend zwei Puncte der Parabeln \(c\), \(\gamma\), wenn \(x\), \(\xi\) die Abscissen dieser Puncte, und \(X\), \(\Xi\) die rechtwinkligen Projectionen derselben auf die gemeinsame Axe bedeuten,
\[P\Pi^{2}=(x-\xi+p)^{2}=(\Xi X+p)^{2},\]
und daher unter der Voraussetzung, dass \(AA_1\) die positive Richtung der Axe, also
\[p=2AA_1\]
positiv ist, und dass die Strecke \(P\Pi\) stets positiv genommen wird,
\[P\Pi=\Xi X+p.\]
Ebenso hat man, wenn \(P'\) ein anderer in \(c\) enthaltener Punct, und \(X'\) dessen Projection auf die Axe ist,
\[P'\Pi=\Xi X'+p,\]
folglich
\[P'\Pi-P\Pi=\Xi X'-\Xi X=XX';\]
ebenso ist
\[P'\Pi'-P\Pi'=XX',\] \NFolio{MB2}{341}wenn \(\Pi'\) einen zweiten Punct in \(\gamma\) bezeichnet, also:
\[P'\Pi-P\Pi=P'\Pi'-P\Pi'.\]

\emph{Wenn daher von zwei Parabeln der Scheitel einer jeden mit dem Brennpuncte der anderen zusammenfällt, und wenn ihre Ebenen sich rechtwinklig schneiden, so ist der Unterschied zwischen den Abständen eines beliebigen Punctes (\(\Pi\) oder \(\Pi'\)) der einen Parabel von zwei beliebigen Puncten (\(P\) und \(P'\)) der anderen vom ersteren Puncte unabhängig}; ein übrigens schon bekannter Satz, demzufolge die eine Parabel die \Sp{Focallinie} der anderen genannt wird.

\SecKey{13-s11}§. 11. \Sp{Zweites Beispiel}. Sei \(c\) eine Ellipse, deren grosse Axe, gleich \(2a\), in die Axe der \(x\), und deren kleine, gleich \(2b\), in die Axe der \(y\) fällt, also
\[\frac{x^{2}}{a^{2}}+\frac{y^{2}}{b^{2}}=1\]
die Gleichung für \(c\), und folglich
\[f(x)=y^{2}=b^{2}-\frac{b^{2}}{a^{2}}x^{2}\]
und
\[\EqKey{or-eq-1262-6SS}f'(x)=2(\xi-x)=-\frac{2b^{2}}{a^{2}}x.\tag{6**}\]

Wird hierauf der aus letzterer Gleichung folgende Werth von \(x\) in
\[\EqKey{or-eq-1263-5SS}(x-\xi)^{2}+b^{2}-\frac{b^{2}}{a^{2}}x^{2}+\zeta^{2}=0\tag{5**}\]
substituirt, so findet sich
\[\EqKey{or-eq-1263-4S}\frac{\xi^{2}}{a^{2}-b^{2}}-\frac{\zeta^{2}}{b^{2}}=1,\tag{4*}\]
die Gleichung für eine in der Ebene der \(x\), \(z\) liegende Hyperbel, deren Scheitel in die Axe der \(x\) fallen und vom Anfangspuncte der Coordinaten um \(\pm\sqrt{a^{2}-b^{2}}\) abstehen, folglich die Brennpuncte der Ellipse sind, --- sowie umgekehrt die Scheitel der Ellipse mit den Brennpuncten der Hyperbel coïncidiren, indem für die einen, wie für die anderen Puncte die Abscissen gleich \(\pm a\) sind.

\emph{Mit einer Ellipse (Hyperbel) steht demnach eine Hyperbel (Ellipse) in reciproker Beziehung, deren Ebene auf der Ebene der ersteren Curve normal ist, und deren Scheitel und Brennpuncte mit den Brennpuncten und Scheiteln der ersteren coïncidiren.}

Die Relation zwischen den Abcissen\Sic{79} \(x\) und \(\xi\) einander entsprechender Punctepaare der Ellipse und der Hyperbel wird durch \NFolio{MB2}{342}die Gleichung \Go{or-eq-1262-6SS}{(6**)}, oder einfacher, wenn man \(e^{2}\) statt \(a^{2}-b^{2}\) schreibt, durch die Proportion
\[x:\xi=a^{2}:e^{2}\]
dargestellt. Hiernach haben diese Abscissen stets einerlei Zeichen, und es ist absolut \(x>\xi\). Ziehen wir daher bloss positive Werthe von \(x\), also auch von \(\xi\), in Betracht, --- denn für negative findet in absolutem Sinne ganz dasselbe statt, --- und bemerken wir, dass ein Punctepaar der Ellipse nur für \(x<a\) reell, und ein Punctepaar der Hyperbel nur für \(\xi>e\) reell ist, so sind von
\[x=a\text{ bis }x=a^{2}:e,\]
also von
\[\xi=e^{2}:a\text{ bis }\xi=e,\]
sowohl die elliptischen Punctepaare, als die ihnen entsprechenden hyperbolischen imaginär; für kleinere (grössere) Werthe von \(x\) und \(\xi\) sind die elliptischen Paare reell (imaginär), und die entsprechenden hyperbolischen imaginär (reell).

Die linke Seite von \Go{or-eq-1263-5SS}{(5**)} drückt das Quadrat des Abstandes des Punctes (\(x\), \(y\)) der Ellipse vom Puncte (\(\xi\), \(\zeta\)) der Hyperbel aus und wird, wenn man darin für \(\zeta^{2}\) seinen Werth aus \Go{or-eq-1263-4S}{(4*)} setzt:
\[\left(\frac{a}{e}\xi-\frac{e}{a}x\right)^{2}.\]

Wird dieser Ausdruck, wie es die Gleichung \Go{or-eq-1263-5SS}{(5**)} verlangt, gleich \(0\) gesetzt, so kommt man auf das schon bemerkte Verhältniss zwischen den Abscissen \(x\) und \(\xi\) zweier entsprechenden Punctepaare zurück. Sieht man aber von diesem speciellen Falle ab und nimmt \(x\) und \(\xi\) als die Abscissen irgend eines reellen Punctes \(P\) in der Ellipse und eines reellen \(\Pi\) in der Hyperbel, so ist, der Bedeutung des Ausdruckes zufolge,
\[P\Pi=\pm\left(\frac{a}{e}\xi-\frac{e}{a}x\right),\]
worin rechter Hand, wenn die Strecke \(P\Pi\) stets positiv sein soll, das obere, oder das untere Zeichen genommen werden muss, je nachdem \(\xi\) positiv, oder negativ ist, und dieses aus dem Grunde, weil, bei der vorausgesetzten Realität von \(P\) und \(\Pi\), in absolutem Sinne stets \(a\xi:e\) grösser als \(ex:a\) ist. Aus dieser Formel aber, und wenn \(P'\), \(\Pi'\) noch ein anderes Paar reeller Puncte der Ellipse und der Hyperbel bezeichnen, folgt ähnlicher Weise, wie vorhin bei den zwei Parabeln,
\[P'\Pi-P\Pi=\pm(P'\Pi'-P\Pi'),\]
worin das obere, oder das untere Zeichen gilt, jenachdem \(\Pi\) und \(\Pi'\) \NFolio{MB2}{343}in einer und derselben Hälfte der Hyperbel, oder in verschiedenen liegen.

\emph{Ebenso wie von zwei reciproken Parabeln, ist daher}, wie man gleichfalls schon weiss, \emph{auch von einer Ellipse und einer Hyperbel, wenn sie auf die gedachte Weise in reciproker Beziehung zu einander stehen, eine jede der beiden Curven als die Focallinie der anderen zu betrachten.}

\ShortRule
\SecKey{13-s12}§. 12. \Sp{Lehnsatz}. Je zwei Kreise \(k\) und \(k'\) einer Kugelfläche sind chordal.

\Sp{Beweis}. Jede Gerade \(l\) hat mit der Kugelfläche zwei reelle oder zwei imaginäre Puncte \(A\), \(B\) gemein. Ist nun \(l\) der gegenseitige Durchschnitt der Ebenen von \(k\) und \(k'\), so ist \(A\), als ein Punct der Kugelfläche und als ein Punct der Ebene von \(k\), zugleich ein Punct von \(k\) selbst, und ebenso von \(k'\) selbst; und gleicherweise zeigt sich, dass auch \(B\) ein den Kreisen \(k\), \(k'\) gemeinsamer Punct ist. Der gegenseitige Durchschnitt \(l\) oder \(AB\) der Ebenen zweier Kugelkreise ist folglich die gemeinsame Chordale dieser Kreise.

\SecKey{13-s13}§. 13. \Sp{Lehnsatz}. Je zwei chordale Kreise \(k\) und \(k'\) liegen in einer Kugelfläche.

\Sp{Beweis}. Weil die vier Scheitel zweier chordalen Kreise in einem Kreise (\Go{or-13-s7}{§. 7}, \emph{c}), also in einer Ebene begriffen sind, und weil die zwei Scheitel eines Kreises in seiner Axe liegen, so liegen die Axen von \(k\) und von \(k'\) in einer Ebene und schneiden sich folglich, welches in \(O\) geschehe. Sind nun \(A\), \(B\) die zwei Puncte, welche \(k\) und \(k'\) gemein haben, \(X\) irgend ein anderer Punct von \(k\), und \(X'\) einer desgleichen von \(k'\), so ist
\[OA=OB=OX,\]
weil \(O\) in der Axe von \(k\) liegt; aber auch
\[OA=OB=OX',\]
weil \(O\) auch in der Axe von \(k'\) liegt. Mithin sind \(k\) und \(k'\) Kreise einer Kugelfläche, deren Mittelpunct \(O\), und deren Halbmesser gleich \(OA=OB\) ist.

\Sp{Zusatz}. Bezeichnet \(K\) den Mittelpunct von \(k\), so ist \(KA\) ein Halbmesser von \(k\), folglich \(OKA\) ein rechter Winkel, folglich \(OA^{2}\) oder das Quadrat des Kugelhalbmessers gleich \(OK^{2}+KA^{2}\). In diesem Ausdrucke für \(OA^{2}\) ist \(OK^{2}\) stets positiv, weil \(O\) und \(K\) reelle Puncte sind. Dagegen ist \(KA^{2}\) positiv oder negativ, jenachdem \NFolio{MB2}{344}der Kreis \(k\) reell oder imaginär ist. Im letzteren Falle, und wenn zugleich, absolut genommen, \(KA^{2}>OK^{2}\) ist, wird auch \(OA^{2}\) negativ, mithin die Kugelfläche selbst imaginär, und dieses in demselben engeren Sinne, in welchem wir hier einen Kreis imaginär nennen, nämlich eine Kugelfläche, deren Mittelpunct reell, und von deren Halbmesser das Quadrat negativ ist.

\SecKey{13-s14}§. 14. In \Go{or-13-s8}{§. 8} leiteten wir aus einer Reihe von Kreisen, von denen je zwei nächstfolgende chordal waren, eine zweite Reihe von Kreisen ab, welche, gleichfalls paarweise in ihrer Folge mit einander chordal, zu den Kreisen der ersten Reihe in reciproker Beziehung standen. Mit Anwendung der voranstehenden zwei Lehnsätze wird man nun ebenso aus einer Reihe von Kugelflächen von beliebiger Grösse und Lage eine zweite ihr reciproke Reihe von Kugelflächen ableiten können, so dass die aus dieser zweiten Reihe auf gleiche Weise abzuleitende dritte Reihe von Kugelflächen mit der ersten identisch ist. Zu dem Ende hat man nur der ersten \Go{or-eq-1276-1}{(1)} jener zwei Reihen von Kreisen eine solche Reihe von Kugelflächen \Go{or-eq-1276-I}{(I)} vorangehen und der zweiten \Go{or-eq-1277-2}{(2)} eine solche Reihe von Kugelflächen \Go{or-eq-1277-II}{(II)} folgen zu lassen, dass je zwei nächstfolgende Flächen der Reihe \Go{or-eq-1276-I}{(I)} sich in den Kreisen der Reihe \Go{or-eq-1276-1}{(1)} schneiden, und dass die Reihe \Go{or-eq-1277-II}{(II)} von den durch je zwei nächstfolgende Kreise der Reihe \Go{or-eq-1277-2}{(2)} zu legenden Flächen gebildet wird.

In der That sei
\[\EqKey{or-eq-1276-I}\sigma_1,\quad \sigma_2,\quad \sigma_3,\quad \ldots\tag{I}\]
die vorgegebene keiner Bedingung unterworfene Reihe von Kugelflächen, und
\[\EqKey{or-eq-1276-1}k_{12},\quad k_{23},\quad k_{34},\quad \ldots\tag{1}\]
die Reihe von Kreisen, welche \(\sigma_1\) und \(\sigma_2\), \(\sigma_2\) und \(\sigma_3\), u. s. w. gemein haben. Weil hiernach die Kreise \(k_{12}\) und \(k_{23}\) in \(\sigma_2\) zugleich begriffen sind, so sind sie nach dem ersten Lehnsatze chordal; ebenso sind \(k_{23}\) und \(k_{34}\), als zwei Kreise der Kugelfläche \(\sigma_3\), chordal; u. s. w.

Seien ferner die Kreise, nach denen \(k_{12}\) und \(k_{23}\), u. s. w., chordal sind, resp.
\[\EqKey{or-eq-1277-2}k_{123},\quad k_{234},\quad k_{345},\quad \ldots,\tag{2}\]
so sind, wie in \Go{or-13-s8}{§. 8}, auch von diesen je zwei nächstfolgende chordal, und es kann daher nach dem zweiten Lehnsatze durch je zwei nächstfolgende derselben eine Kugelfläche gelegt werden. Seien diese durch \(k_{123}\) und \(k_{234}\), u. s. w. bestimmten Kugelflächen
\[\EqKey{or-eq-1277-II}\sigma_{1234},\quad \sigma_{2345},\quad \sigma_{3456},\quad \ldots,\tag{II}\] \NFolio{MB2}{345}so behaupte ich, dass, wenn man aus \Go{or-eq-1277-II}{(II)}, als einer ursprünglich gegebenen Reihe, auf gleiche Weise eine neue Reihe von Kugelflächen ableitet, man auf die Flächen der Reihe \Go{or-eq-1276-I}{(I)}, von welcher man ausging, zurückkommt, und dass daher \Go{or-eq-1276-I}{(I)} und \Go{or-eq-1277-II}{(II)} in reciproker Beziehung stehen.

Denn die Kreise, welche \(\sigma_{1234}\) und \(\sigma_{2345}\), \(\sigma_{1234}\Sic{80}\) und \(\sigma_{3456}\), \(\ldots\) gemein haben, sind die in ihrer Folge paarweise chordalen Kreise \(k_{234}\), \(k_{345}\), \(\ldots\) der Reihe \Go{or-eq-1277-2}{(2)}; die Kreise, nach denen \(k_{234}\) und \(k_{345}\), u. s. w. chordal sind, bilden, der Reciprocität zwischen \Go{or-eq-1276-1}{(1)} und \Go{or-eq-1277-2}{(2)} zufolge, die Reihe \(k_{34}\), \(k_{45}\), \(\ldots\) oder \Go{or-eq-1276-1}{(1)}, und die Kugelflächen, welche durch \(k_{34}\) und \(k_{45}\), u. s. w. gelegt werden können, sind keine anderen, als die Flächen \(\sigma_4\), \(\sigma_5\), \(\ldots\) der Reihe \Go{or-eq-1276-I}{(I)}.

Weil zur Erlangung jeder Fläche in \Go{or-eq-1277-II}{(II)} vier nächstfolgende Flächen aus \Go{or-eq-1276-I}{(I)} erforderlich sind, z. B. \(\sigma_1\), \(..\), \(\sigma_4\) zu \(\sigma_{1234}\), so enthält, wie man noch bemerken mag, die Reihe \Go{or-eq-1277-II}{(II)} drei Flächen weniger als \Go{or-eq-1276-I}{(I)}, und damit die neue aus \Go{or-eq-1277-II}{(II)} abzuleitende Reihe sechs Flächen weniger als \Go{or-eq-1276-I}{(I)}, indem nämlich in der neuen die drei ersten und die drei letzten Flächen von \Go{or-eq-1276-I}{(I)} wegfallen. Um dieses Deficit zu beseitigen, darf man sich nur die Reihe \Go{or-eq-1276-I}{(I)} cyklisch, d. h. auf ihr letztes Glied wieder ihr erstes folgend, denken. Denn damit werden auch \Go{or-eq-1276-1}{(1)}, \Go{or-eq-1277-2}{(2)} und \Go{or-eq-1277-II}{(II)} von cyklischer Natur und jeder dieser Cykeln hat dieselbe Gliederzahl.

\SecKey{13-s15}§. 15. In dem besonderen Falle, wenn die Kugelflächen \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), \(\ldots\) unendlich klein oder blosse Puncte sind, sind \(k_{12}\), \(k_{23}\), \(\ldots\) die Kreise, welche \(\sigma_1\) und \(\sigma_2\), \(\sigma_2\) und \(\sigma_3\), u. s. w. zu Scheiteln haben. Der Kreis \(k_{123}\), als derjenige, nach welchem \(k_{12}\) und \(k_{23}\) chordal sind, geht durch die Scheitel letzterer Kreise, also durch die Puncte \(\sigma_1\), \(\sigma_2\), \(\sigma_3\); ebenso ist \(k_{234}\) der durch \(\sigma_2\), \(\sigma_3\), \(\sigma_4\) zu beschreibende Kreis, u. s. w. Die Kugelfläche \(\sigma_{1234}\), welche durch die zwei die Puncte \(\sigma_2\), \(\sigma_3\) enthaltenden und daher chordalen Kreise \(k_{123}\) und \(k_{234}\) bestimmt wird, ist folglich die durch die vier Puncte \(\sigma_1\), \(..\), \(\sigma_4\) zu beschreibende; und Entsprechendes ist von den übrigen Kugelflächen \(\sigma_{2345}\), u. s. w. zu sagen.

Da in diesem besonderen Falle \(k_{123}\), als ein durch die Puncte \(\sigma_1\), \(\sigma_2\), \(\sigma_3\) bestimmter Kreis, unabhängig von der Aufeinanderfolge dieser Puncte ist und daher auch z. B. durch \(k_{132}\) ausgedrückt werden kann, und da dasselbe auch rücksichtlich der durch \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), \(\sigma_4\) zu beschreibenden Kugelfläche \(\sigma_{1234}\) gilt, so dürfte wohl eine gleiche Unabhängigkeit auch dann stattfinden, wenn \(\sigma_1\), \(\sigma_2\), \(\ldots\) Kugelflächen von endlicher Grösse sind.

\NFolio{MB2}{346}In der That hat der Kreis \(k_{123}\), als nach welchem \(k_{12}\) und \(k_{23}\) chordal sind, die zwei den letzteren Kreisen gemeinsamen Puncte, welche \(S\) und \(T\) heissen, zu seinen Scheiteln. Weil aber \(k_{12}\) in \(\sigma_1\) und \(\sigma_2\), und \(k_{23}\) in \(\sigma_2\) und \(\sigma_3\) zugleich liegt, so liegen \(S\) und \(T\) beide in \(\sigma_1\), \(\sigma_2\), \(\sigma_3\) zugleich, sind also die zwei diesen drei Kugelflächen gemeinsamen Puncte. Diese zwei Puncte sind aber unabhängig von der Folge, in welcher man, um sie zu finden, die drei Flächen nach einander in Betracht zieht. Mithin muss auch der Kreis \(k_{123}\), welcher \(S\) und \(T\) zu Scheiteln hat, von dieser Folge unabhängig sein.

\Sp{Zusatz}. Der Kreis \(k_{123}\), dessen Scheitel \(S\) und \(T\) sind, geht durch die Scheitel eines jeden durch \(S\) und \(T\) gelegten Kreises, also auch durch die Scheitel der drei Kreise \(k_{12}\), \(k_{23}\) und \(k_{13}\), in welchen sich \(\sigma_1\), \(\sigma_2\), \(\sigma_3\) paarweise schneiden. \emph{Von den drei Kreisen, in welchen sich drei Kugelflächen schneiden, liegen folglich die sechs Scheitel in einem Kreise, dessen Scheitel die zwei den drei Flächen gemeinsamen Puncte (\(S\), \(T\)) sind; die Axe dieses Kreises ist die den drei Flächen gemeinsame Chordallinie, sein Mittelpunct der Mittelpunct der gemeinsamen Chorde (\(ST\)), und seine Ebene die Centralebene der drei Kugelflächen.}

\SecKey{13-s16}§. 16. Es bleibt uns noch die verwandte Betrachtung eines Systemes von vier Kugelflächen \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), \(\sigma_4\) übrig. Sie schneiden sich paarweise in den sechs Kreisen
\[\EqKey{or-eq-1284-1}k_{12},\quad k_{13},\quad k_{14},\quad k_{23},\quad k_{24},\quad k_{34},\tag{1}\]
und die Verbindung der vier Flächen zu dreien giebt die vier Kreise
\[\EqKey{or-eq-1284-2}k_{123},\quad k_{124},\quad k_{134},\quad k_{234},\tag{2}\]
von denen \(k_{123}\) derjenige ist, welcher die zwei den drei Flächen \(\sigma_1\), \(\sigma_2\), \(\sigma_3\) gemeinsamen Puncte zu Scheiteln hat und daher (\Go{or-13-s15}{§. 15}, Zusatz) durch die Scheitel der drei Kreise \(k_{12}\), \(k_{13}\), \(k_{23}\) geht; u. s. w. Je zwei dieser vier Kreise \Go{or-eq-1284-2}{(2)} sind chordal; denn so sind es z. B. \(k_{123}\) und \(k_{234}\), weil sie beide die Scheitel von \(k_{23}\) enthalten. Durch je zwei der vier Kreise \Go{or-eq-1284-2}{(2)} kann folglich eine Kugelfläche gelegt werden. Dies gibt zusammen sechs Flächen, die aber insgesammt identisch sind.

Denn weil \(k_{123}\) durch die Scheitel von \(k_{12}\), \(k_{13}\), \(k_{23}\), und \(k_{234}\) durch die Scheitel von \(k_{23}\), \(k_{24}\), \(k_{34}\) geht, so enthält die durch \(k_{123}\) und \(k_{234}\) bestimmte Fläche \(\sigma_{1234}\) die Scheitel von \(k_{12}\), \(k_{13}\), \(k_{23}\), \(k_{24}\), \(k_{34}\), und geht damit noch durch die Kreise \(k_{124}\) und \(k_{134}\), indem ersterer durch die vier Scheitel von \(k_{12}\) und \(k_{24}\), letzterer durch die vier Scheitel von \(k_{13}\) und \(k_{34}\) mehr als hinreichend bestimmt ist. Die vier Kreise \Go{or-eq-1284-2}{(2)} liegen demnach in einer Kugelfläche \(\sigma_{1234}\), mit \NFolio{MB2}{347}welcher die vorhin gedachten sechs Flächen identisch sind, und es ist somit erwiesen, dass die Fläche \(\sigma_{1234}\) unabhängig von der Ordnung ist, in welcher man die Flächen \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), \(\sigma_4\) auf einander folgen lässt.

\Sp{Zusätze}. \emph{a}) Die Scheitel der sechs Kreise \Go{or-eq-1284-1}{(1)} liegen paarweise in den sechs Kanten des Tetraëders, dessen Ecken die Mittelpuncte der vier Kugeln \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), \(\sigma_4\), und dessen Kanten folglich die Centrallinien dieser paarweise genommenen Kugeln sind, indem die Scheitel des den Kugelflächen \(\sigma_1\) und \(\sigma_2\) gemeinsamen Kreises \(k_{12}\) in der Centrallinie dieser Flächen, als der Axe von \(k_{12}\), begriffen sind; u. s. w. Deshalb, und weil die Scheitel von \(k_{12}\), \(k_{23}\), \(k_{13}\) in \(k_{123}\) liegen, u. s. w., kann man sagen: die Kugelfläche \(\sigma_{1234}\) schneide die Kanten jenes Tetraëders in den Scheiteln der Kreise \Go{or-eq-1284-1}{(1)} und die Seitenflächen desselben in den Kreisen \Go{or-eq-1284-2}{(2)}.

\emph{b}) Da die Scheitel des den Kugelflächen \(\sigma_1\) und \(\sigma_2\) gemeinsamen Kreises \(k_{12}\) symmetrisch gegen die Ebene desselben liegen, so geht diese Ebene durch den Mittelpunct der jene Scheitel enthaltenden Kugelfläche \(\sigma_{1234}\). Dasselbe gilt von den Ebenen der übrigen Kreise \Go{or-eq-1284-1}{(1)}, und wir erhalten damit den Satz:

\emph{Die Ebenen der sechs Kreise, welche vier Kugelflächen paarweise gemein haben, schneiden sich in einem Puncte. Und dieser Punct ist zugleich der Mittelpunct einer Kugelfläche, welche durch die zwölf Scheitel der sechs Kreise beschrieben werden kann.}

Der erste Theil dieses Satzes ist nicht neu und lässt sich, wie bekannt, sehr einfach mittelst der Eigenschaften der Potenzen eines Punctes in Bezug auf Kugelflächen und auf Kreise, in deren Ebenen er liegt, darthun. Aber auch für den zweiten Theil des Satzes kann der Beweis ganz leicht mit Hülfe desselben Princips geführt werden. Denn zufolge des ersten Theiles sind die Potenzen des Mittelpunctes von \(\sigma_{1234}\) in Bezug auf die vier Kugelflächen \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), \(\sigma_4\) und ihre sechs gegenseitigen Durchschnitte oder die Kreise \Go{or-eq-1284-1}{(1)} einander gleich. Eben so gross müssen daher auch die Potenzen desselben Mittelpunctes in Bezug auf die als unendlich kleine Kugelflächen betrachteten Scheitel der Kreise \Go{or-eq-1284-1}{(1)} sein, da diese Kreise auch als die gegenseitigen Durchschnitte letzterer Kugelflächen angesehen werden können. Die Potenz eines Punctes in Bezug auf eine unendlich kleine Kugelfläche ist aber dem Quadrate des Abstandes des Punctes von der Fläche gleich; folglich u. s. w.

\selectlanguage{german}\frenchspacing
\UnitStart{14}{No. 14}{14. Ueber das Gesetz der Symmetrie der Krystalle und die Anwendung dieses Gesetzes auf die Eintheilung … (1849)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~1 (1849). \emph{Gesammelte Werke}~II (1886), pp.~349--360}
\PaperTitle{\NFolio{MB2}{349}Ueber das Gesetz der Symmetrie der Krystalle und die Anwendung dieses Gesetzes auf die Eintheilung der Krystalle in Systeme.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1849, Bd. 1, p. 65--75\Fn{Abgedruckt in \emph{Crelle}'s Journal für die reine und angewandte Mathematik, Bd. 43 (1852).}.]}
\SecKey{14-s1}\NFolio{MB2}{351}§. 1. Zwei Grundgesetze sind es, nach denen jede Krystallbildung geregelt ist: \Sp{das Gesetz der rationalen Verhältnisse} und \Sp{das Gesetz der Symmetrie}.

Das erstere besteht darin, dass, wenn \(A\), \(B\), \(C\), \(D\) die Ecken einer Pyramide bezeichnen, deren Seitenflächen parallel mit vier Flächen eines Krystalls sind, und wenn die drei von einer der Ecken, etwa von \(D\), ausgehenden Kanten \(DA\), \(DB\), \(DC\), oder deren Verlängerungen, von einer mit einer fünften Fläche des Krystalls parallelen Ebene in \(A'\), \(B'\), \(C'\) geschnitten werden, die Exponenten der Verhältnisse
\[DA:DA',\quad DB:DB',\quad DC:DC'\]
sich wie ganze Zahlen zu einander verhalten\Fn{Nach \emph{Miller}, in dessen \emph{Treatise on Crystallography}, Cambridge 1839, art. 2.}.

Werden daher mit drei Flächen eines Krystalls, welche nicht einer und derselben Geraden parallel sind, durch einen beliebigwo angenommenen Punct \(D\) drei Ebenen \(DBC\), \(DCA\), \(DAB\) parallel gelegt, werden diese Ebenen zu coordinirten Ebenen, mithin ihre gegenseitigen Durchschnitte \(DA\), \(DB\), \(DC\) zu coordinirten Axen genommen, und werden die Theile \(DA\), \(DB\), \(DC\) dieser Axen, welche sich von ihrem gemeinschaftlichen Durchschnitte \(D\) bis zu ihren Durchschnitten \(A\), \(B\), \(C\) mit irgend einer vierten Ebene \(ABC\) erstrecken, die \Sp{Parameter} dieser vierten genannt: so kann man das Gesetz der rationalen Verhältnisse auch dadurch ausdrücken, \emph{dass die Verhältnisse zwischen den Verhältnissen, in denen die Parameter irgend einer vierten Fläche des Krystalles zu den gleichnamigen Parametern irgend einer fünften Fläche desselben stehen, stets rational sind.}

Die hiernach zwischen je fünf Flächen eines Krystalles stattfindende Beziehung ist schon in rein geometrischer Hinsicht sehr merkwürdig. --- Hat man vier Ebenen, von denen keine drei einer und derselben Geraden parallel sind, und werden die von einem der \NFolio{MB2}{352}vier Durchschnittspuncte \(D\) je dreier der vier Ebenen ausgehenden drei Durchschnittslinien \(DA\), \(DB\), \(DC\) von der vierten Ebene in \(A\), \(B\), \(C\) und von einer fünften in \(A'\), \(B'\), \(C'\) geschnitten, so nenne man, wenn die zwei Verhältnisse zwischen den drei Verhältnissen
\[DA:DA',\quad DB:DB',\quad DC:DC'\]
rational sind, die fünfte Ebene \(A'B'C'\) aus den vier ersteren \Sp{arithmetisch ableitbar}. Werden ferner zu den vier ersteren Ebenen mehrere andere nach und nach hinzugefügt, dergestalt, dass jede neue mit zweien der gegenseitigen Durchschnittslinien der bereits vorhandenen Ebenen parallel ist, so heisse jede dieser neuen Ebenen aus den vier ersteren \Sp{geometrisch ableitbar}. Es lässt sich alsdann zeigen, dass jede aus den vier ersteren arithmetisch ableitbare Ebene aus ihnen auch geometrisch ableitbar ist, und umgekehrt jede geometrisch ableitbare Ebene es auch arithmetisch ist. --- Es lässt sich ferner darthun, dass, wenn bei einem Systeme von fünf oder mehreren Ebenen aus gewissen vier derselben die übrigen ableitbar sind, auch aus je vier anderen Ebenen des Systems, von denen keine drei einer und derselben Geraden parallel gehen, die jedesmal übrigen abgeleitet werden können. --- Insbesondere kann daher bei jedem Krystalle aus je vier Flächen desselben, von denen keine drei derselben Geraden parallel sind, eine mit irgend einer fünften Fläche des Krystalls parallele Ebene ohne Anwendung von Zirkel und Maassstab schon dadurch gefunden werden, dass man eine Anzahl neuer Ebenen, jede parallel mit zwei Durchschnittslinien der jedesmal schon vorhandenen hinzusetzt, indem man diese Operation immer so anzuordnen im Stande ist, dass man zuletzt eine Ebene, parallel jener fünften Fläche, erhält.

Die Richtigkeit der voranstehenden Sätze ergibt sich leicht aus den in meinem »Barycentrischen Calcul« über »geometrische Netze« angestellten Untersuchungen\Fn{Baryc. Calcul, II. Abschnitt, 6. Kapitel.}, --- Untersuchungen, die ich damals für rein geometrische Speculationen hielt, ohne im Entferntesten den engen Zusammenhang zu ahnen, in welchem sie mit einer Haupteigenschaft aller Krystalle stehen. Zuerst hat \emph{Grassmann} hierauf aufmerksam gemacht in seinem Werke: \emph{Die Wissenschaft der extensiven Grösse oder die Ausdehnungslehre} (Leipzig, 1844, vergl. S. 262 ff. daselbst).

\SecKey{14-s2}§. 2. Nicht eben so bestimmt, wie das Gesetz der rationalen Verhältnisse, findet sich das andere Grundgesetz aller Krystallbildung, \emph{das Gesetz der Symmetrie}, in den Lehrbüchern der Krystallographie \NFolio{MB2}{353}ausgesprochen. Indessen lässt sich auch dieses zweite Princip in einem auf alle Krystalle sich gleichmässig erstreckenden Ausdrucke zusammenfassen. Um dieses thun zu können, muss ich jedoch Einiges über symmetrische Figuren überhaupt vorausschicken.

Eine Figur soll \Sp{symmetrisch} (in weiterem Sinne) heissen, wenn sie einer ihr gleichen und ähnlichen Figur auf mehr als eine Art gleich und ähnlich gesetzt werden kann.

Ebene Figuren, als welche allein wir zunächst in Betracht ziehen wollen, können mit anderen ihnen gleichen und ähnlichen Figuren immer zur Deckung gebracht werden, und es wird daher eine ebene Figur symmetrisch zu nennen sein, wenn sie mit einer ihr gleichen und ähnlichen Figur auf mehr als eine Weise zur Deckung gebracht werden kann. Ist z. B.
\[AB=ab,\quad BC=bc,\quad CA=ca,\]
und sind daher \(ABC\) und \(abc\) zwei einander gleiche und ähnliche Dreiecke, so decken sie einander, wenn das eine und folglich auch das andere ungleichseitig ist, nur auf eine Weise, wobei \(A\) mit \(a\), \(B\) mit \(b\), \(C\) mit \(c\) zusammenfällt; ein ungleichseitiges Dreieck ist mithin eine unsymmetrische Figur. Ist dagegen
\[AB=AC\]
und daher \(ABC\), folglich auch \(abc\), ein gleichschenkliges Dreieck, so kann \(abc\) sowohl auf \(ABC\), als auf \(ACB\) deckend gelegt werden. Sind aber die Dreiecke gleichseitig, so giebt es sechs Deckungen, nämlich die von \(abc\) mit \(ABC\), \(BCA\), \(CAB\) und mit \(CBA\), \(ACB\), \(BAC\).

Wenn eine Figur einer anderen auf \(n\), \(>1\), verschiedene Arten gleich und ähnlich gesetzt werden kann, so wollen wir sie nach der Zahl \(n\) symmetrisch nennen. Ein gleichschenkliges Dreieck ist daher nach der Zahl 2, ein gleichseitiges nach der Zahl 6 symmetrisch, und es besitzt folglich das letztere einen dreimal höheren Grad von Symmetrie, als das erstere. Eben so wie ein Dreieck, oder ein System von drei Puncten, hat auch jedes System von noch mehreren Puncten den höchsten ihm möglichen Grad von Symmetrie, wenn die Puncte die Ecken eines regulären Vielecks sind, und die Zahl, durch welche dieser Grad ausgedrückt wird, ist, wie beim Dreieck, der doppelten Zahl der Puncte gleich. Sind z. B. \(A\), \(B\), \(C\), \(D\) und \(a\), \(b\), \(c\), \(d\) die auf einander folgenden Ecken zweier gleich grossen Quadrate, so kann \(abcd\) auf
\[\begin{array}{llll} ABCD, & BCDA, & CDAB, & DABC,\\ DCBA, & ADCB, & BADC, & CBAD \end{array}\]
deckend gelegt werden.

\NFolio{MB2}{354}Wird in der Ebene des regulären Vierecks \(ABCD\) ein fünfter Punct \(E\) hinzugefügt, so wird damit die Symmetrie im Allgemeinen aufgehoben. Denn die Figur \(ABCDE\) kann von einer ihr gleichen und ähnlichen \(abcde\) im Allgemeinen nur auf eine Weise gedeckt werden. Die durch den Zusatz von \(E\) verloren gegangene Symmetrie wird man aber dadurch wieder herstellen können, dass man in der Ebene von \(ABCDE\) noch sieben neue Puncte \(F\), \(G\), \(H\), \(I\), \(K\), \(L\), \(M\) hinzusetzt; diejenigen nämlich, auf welche der Punct \(e\) der Figur \(abcde\) fällt, wenn man das Quadrat \(ABCD\) auf die noch übrigen sieben Arten vom Quadrate \(abcd\) gedeckt werden lässt (vergl. \Go{or-fig-MB2_354.1}{Fig. 1}). Denn setzt man auch zur Figur \(abcde\) sieben neue Puncte \(f\), \(g\), \(h\), \(i\), \(k\), \(l\), \(m\) hinzu, so dass die Figur \(a\), \(b\), \(\ldots\), \(m\) der Figur \(A\), \(B\), \(\ldots\), \(M\) gleich und ähnlich wird, so werden, so oft sich auf eine der acht verschiedenen Weisen die beiden Quadrate \(ABCD\) und \(abcd\) decken, auch die acht Puncte \(e\), \(\ldots\), \(m\) mit den acht Puncten \(E\), \(\ldots\), \(M\), nur immer in anderer Ordnung, zusammenfallen. Es wird daher, so wie das Quadrat \(ABCD\), auch die hinzugefügte Figur \(E\ldots M\), und desgleichen auch die aus beiden zusammengesetzte \(A\ldots M\), jede nach der Zahl 8, symmetrisch sein.

\Figs{\OneFig{MB2_354.1}{1}}
Wir wollen hierbei das reguläre Viereck, von welchem wir ausgegangen waren, die \emph{Grundfigur} und die aus der willkürlichen Annahme eines Punctes \(E\) in der Ebene desselben entstandene Figur von acht Puncten eine der Grundfigur \emph{zugeordnete Figur} nennen. Man sieht leicht, dass auf gleiche Weise zu jeder anderen symmetrischen Figur eine zugeordnete Figur construirt werden kann, dass der Ort eines ihrer Puncte willkürlich ist, und dass die Zahl ihrer Puncte der Zahl gleich kommt, nach welcher die Grundfigur symmetrisch ist. Ist daher, wie wir im Folgenden annehmen wollen, die Grundfigur ein reguläres \(n\)-Eck, so besteht die zugeordnete Figur aus \(2n\) Puncten; sie ist nämlich, wie man schon aus \Go{or-fig-MB2_354.1}{Fig. 1} ersehen kann, aus zwei einander gleichen regulären \(n\)-Ecken zusammengesetzt, welche mit dem \(n\)-Eck der Grundfigur einerlei Mittelpunct haben, und deren Seiten vom Parallelismus mit den Seiten der Grundfigur um gleiche Winkel, aber entgegengesetzt, abweichen.

Ist die Grundfigur ein System von nur zwei Puncten oder ein Zweieck, als wobei der Unterschied zwischen regulär und irregulär \NFolio{MB2}{355}wegfällt, so hat die zugeordnete Figur vier Puncte, die sich als die vier Ecken eines Rechtecks definiren lassen, dessen Mittelpunct der Mittelpunct der Grundfigur ist, und von welchem zwei gegenüberliegende Seiten von der die zwei Puncte der Grundfigur verbindenden Geraden rechtwinklig halbirt werden.

Besteht aber die Grundfigur aus nur einem Puncte, so hat man, analog dem Vorhergehenden, die zugeordnete Figur von zweien gebildet anzunehmen, zwischen denen der Punct der Grundfigur in der Mitte liegt.

Erinnert werde nur noch, dass bei gewissen Annahmen des ersten willkürlich zu bestimmenden Punctes der irgend einer Grundfigur zugeordneten Figur die Puncte der letzteren paarweise zusammenfallen, und sich somit ihre Zahl auf die Hälfte der vorhin gedachten reducirt; dass aber auch alle diese Puncte in einem einzigen, nämlich im Mittelpuncte der Grundfigur, zusammenfallen können.

\SecKey{14-s3}§. 3. Das jetzt über symmetrische in einer Ebene enthaltene Systeme von Puncten Bemerkte gilt nach dem Gesetze der Dualität vollkommen auch in Bezug auf Systeme nicht in einer Ebene liegender und sich in einem Puncte \(O\) schneidender gerader Linien. So wie nämlich die Ecken einer vollkommen symmetrischen Figur in einer Ebene oder eines ebenen regulären Vielecks definirt werden können als ein in einer Ebene enthaltenes System von Puncten, welche von einem gewissen anderen Puncte der Ebene --- dem Mittelpuncte der Figur --- in gleichen Entfernungen sind, und von denen, in einer gewissen Folge genommen, ein jeder von dem nächstfolgenden und der letzte vom ersten gleichweit absteht: so ist ein System gerader durch einen Punct \(O\) gehender Linien vollkommen symmetrisch zu nennen, wenn dieselben mit einer noch anderen durch \(O\) gehenden Linie --- der Mittellinie des Systems --- gleiche Winkel bilden, und wenn sie in einer solchen Folge genommen werden können, dass die Winkel, welche jede mit der nächstfolgenden und die letzte mit der ersten macht, einander gleich sind. So wie ferner ein reguläres \(n\)-Eck mit einem anderen ihm gleichen auf \(2n\) Arten zur Deckung gebracht werden kann, und dabei ein in der Ebene des einen willkürlich hinzugefügter Punct in der Ebene des anderen eine diesem anderen als Grundfigur zugeordnete nach \(2n\) symmetrische Figur von \(2n\) Puncten erzeugt: so lässt sich auch ein vollkommen symmetrisches System von \(n\) sich in einem Puncte \(O\) schneidenden Linien im Raume mit einem anderen ihm gleichen Systeme auf \(2n\) Arten zur Deckung bringen und erzeugt dabei mit einer ihm willkürlich hinzugefügten durch \(O\) gehenden Linie eine zugeordnete nach \(2n\) symmetrische \NFolio{MB2}{356}Figur von \(2n\) Linien, welche durch den gemeinschaftlichen Durchschnitt der \(n\) Linien des anderen Systems gehen.

Um sich dieses zu näherer Anschauung zu bringen, errichte man auf der Ebene eines regulären Vielecks, etwa eines gleichseitigen Dreiecks \(ABC\), im Mittelpuncte \(M\) desselben ein Perpendikel, und es werden die einen beliebigen Punct \(O\) dieses Perpendikels mit \(A\), \(B\), \(C\) verbindenden und auf beiden Seiten unbestimmt verlängert zu denkenden drei Linien eine nach der Zahl 6 symmetrische Figur im Raume bilden, von welcher \(OM\) die Mittellinie ist (vergl. \Go{or-fig-MB2_356.2}{Fig. 2}). Werden nämlich die den Puncten \(A\), \(B\), \(C\), \(M\), \(O\) entsprechenden Puncte einer anderen, der ersteren gleichen Figur mit \(a\), \(b\), \(c\), \(m\), \(o\) bezeichnet, so werden bei drei Deckungen der beiden Figuren \(om\) mit \(OM\) und \(a\), \(b\), \(c\) der Reihe nach mit \(A\), \(B\), \(C\), mit \(B\), \(C\), \(A\), mit \(C\), \(A\), \(B\), bei den drei übrigen Deckungen \(om\) mit \(OM'\) und \(a\), \(b\), \(c\) der Reihe nach mit \(C'\), \(B'\), \(A'\), mit \(A'\), \(C'\), \(B'\), mit \(B'\), \(A'\), \(C'\) zusammenfallen, wobei \(M'\), \(A'\), \(B'\), \(C'\) Puncte bedeuten, welche in den über \(O\) hinaus verlängerten Linien \(OM\), \(OA\), \(OB\), \(OC\) so liegen, dass \(O\) der gemeinschaftliche Mittelpunct von \(MM'\), \(AA'\), \(BB'\), \(CC'\) ist. Es erhellt endlich ohne Weiteres, dass, wenn die sechs Puncte \(F\), \(G\), \(H\), \(I\), \(K\), \(L\) in der Ebene \(ABC\) eine diesem Dreieck zugeordnete Figur bilden, das System der sechs Linien \(OF\), \(OG\), \(\ldots\), \(OL\) eine den drei Linien \(OA\), \(OB\), \(OC\), als Grundfigur, zugeordnete Figur sein wird. --- Analoges gilt für Grundfiguren, die aus mehr oder weniger als drei Linien zusammengesetzt sind. Ist die Grundfigur eine einzige Linie \(g\), so besteht die zugeordnete Figur aus zweien, welche, sich in einem Puncte der \(g\) schneidend, mit \(g\) in einer Ebene also liegen, dass der von ihnen gebildete Winkel von \(g\) halbirt wird.

\Figs{\OneFig{MB2_356.2}{2}}
Uebrigens gilt auch hier die bei symmetrischen Figuren von Puncten in einer Ebene gemachte Erinnerung, dass in gewissen speciellen Fällen die Linien der zugeordneten Figur paarweise, oder auch alle mit einander in der Mittellinie der Grundfigur, zusammenfallen.

\SecKey{14-s4}§. 4. Mit Hülfe der jetzt über symmetrische Figuren angestellten Betrachtungen wird es nun leicht sein, die fast bei allen Krystallbildungen \NFolio{MB2}{357}sich offenbarende Symmetrie in einem bestimmten Gesetze auszudrücken.

Von den mehr als Ausnahmen zu betrachtenden sogenannten hemiëdrischen Formen und Zwillingskrystallen jetzt und im Folgenden abgesehen, sind die Flächen eines vollkommen ausgebildeten Krystalls paarweise einander parallel. Ferner gibt es bei jedem solchen Krystalle einen \Sp{Mittelpunct}, d. i. einen Punct, welcher zwischen je zwei einander parallelen Flächen in der Mitte liegt. Eine durch den Mittelpunct gelegte und auf einer der Flächen, also auch auf der ihr parallelen Fläche, perpendiculäre Gerade soll der \Sp{Träger} dieser beiden Flächen genannt werden. Alle bei einem Krystalle vorkommenden Träger bilden demnach ein System sich in einem Puncte, im Mittelpuncte des Krystalles, schneidender Geraden, in welchem Puncte der Theil eines jeden Trägers, der zwischen den zwei von ihm getragenen Flächen liegt, halbirt wird.

Es gibt nun Krystalle, bei denen die gegenseitige Lage der Träger gar keine Symmetrie zeigt. Oder aber --- und hierin eben besteht das noch aufzustellende Gesetz der Symmetrie --- \emph{es lassen sich die Träger aller Flächen eines Krystalles in einer, oder zwei, oder mehreren Gruppen zusammenfassen, deren jede eine zugeordnete Figur zu einer und derselben vollkommen symmetrischen Grundfigur ist.} Die Linien, aus denen letztere besteht, hat man sich, gemäss dem Vorigen, gleichfalls durch den Mittelpunct des Krystalles gehend zu denken. Die Anzahl dieser Linien der Grundfigur aber kann nur eine der fünf 1, 2, 3, 4, oder 6 sein, nicht 5, 7, 8 oder irgend eine grössere Zahl, als welches, wie sich zeigen lässt, dem Gesetze der rationalen Verhältnisse widerstreiten würde. Es sind daher nur fünf Grundfiguren möglich. Auch finden sich für jede derselben Krystalle in der Natur vor, und man wird somit von selbst darauf geleitet, die Krystalle nach der Verschiedenheit ihrer Grundfiguren in eben so viel verschiedene Klassen oder Systeme einzutheilen. Indessen ist diese Eintheilung keine neue, sondern stimmt mit der bisher angenommenen, von \Sp{Weiss} begründeten Eintheilung vollkommen überein, wie folgende Uebersicht lehrt:
\[\begin{array}{c|c|c|c|l} \hline \text{Grf.} & \text{Tr.} & \text{Fl.} & \text{Sp.} & \text{Systeme}\\ \hline\hline \text{---} & 1 & 2 & \text{---} & \text{Triklinoëdrisches oder tetraprismatisches System}\\ 1 & 2 & 4 & 180^{\circ} & \text{Monoklinoëdrisches oder hemiprismatisches System}\\ 2 & 4 & 8 & 90 & \text{Rhombisches oder prismatisches System}\\ 3 & 6 & 12 & 60 & \text{Rhomboëdrisches System}\\ 4 & 8 & 16 & 45 & \text{Tetragonales oder pyramidales System}\\ 6 & 12 & 24 & 30 & \text{Hexagonales System} \end{array}\]

\NFolio{MB2}{358}Die Columne Grf. enthält die Zahlen von Linien, welche die Grundfigur haben kann; die Zahlen der Columnen Tr. und Fl. zeigen an, aus wie viel Trägern und Flächen jede zu der entsprechenden Grundfigur gehörige Gruppe im Allgemeinen und höchstens zusammengesetzt ist; die Erklärung der Columne Sp. folgt weiter unten. In der letzten Columne, welche die Namen der verschiedenen Systeme angibt, steht dasjenige voran, welches keine Grundfigur hat, und wo daher die Träger mit ihren Flächenpaaren nicht gruppenweise, sondern einzeln in Betracht kommen.

\SecKey{14-s5}§. 5. Den hiermit aufgezählten Systemen ist aber noch eines hinzuzufügen, das sich durch Symmetrie vor ihnen allen auszeichnet. Es entspringt dasselbe aus einer Grundfigur von drei, oder, wenn man will, von vier Geraden, welche eine besonders merkwürdige Lage gegen einander haben. Während nämlich eine Grundfigur von drei oder von vier Linien, wie wir vorhin sahen, im Allgemeinen nur auf resp. sechs oder acht Arten mit einer ihr gleichen Figur congruirt, können, wenn man zur Grundfigur die drei Linien nimmt, welche die Mittelpuncte der gegenüberliegenden Flächen eines Würfels, oder die vier Linien, welche die gegenüberliegenden Ecken des Würfels mit einander verbinden, vierundzwanzig Congruenzen zu Wege gebracht werden, --- und dieses aus dem Grunde, weil der Würfel mit einem ihm gleichen auf sechsmal vier Arten zur Deckung gebracht werden kann, und dabei immer jene drei und diese vier Linien des einen Würfels mit den entsprechenden drei und vier Linien des anderen zur Deckung kommen. --- Eine noch beliebig durch den Mittelpunct des Würfels gelegte gerade Linie wird bei diesen 24 Deckungen im Allgemeinen und höchstens 24 verschiedene Lagen erhalten, und somit ist einleuchtend, dass eine Figur, welche der jetzt angenommenen Grundfigur in der obigen Bedeutung des Wortes zugeordnet ist, aus 24 Linien besteht, und dass folglich bei einem Krystalle, dem eine solche Grundfigur zukommt, im Allgemeinen und höchstens je 24 Träger mit den 48 von ihnen getragenen Flächen zu einer Gruppe gehören. Das System, in welchem Krystalle dieser Art begriffen sind, wird das \Sp{tessulare}, auch wohl vorzugsweise das \Sp{reguläre}, oder auch das \Sp{octaëdrische} genannt, indem die drei Verbindungslinien der gegenüberliegenden Ecken und die vier Verbindungslinien der Mittelpuncte der gegenüberliegenden Flächen eines Octaëders Figuren bilden, welche mit den vorigen Grundfiguren von drei und von vier Linien identisch sind.

Es lässt sich nun zeigen, dass ausser der jetzt erklärten Weise nicht noch durch eine andere specielle Annahme für die gegenseitige \NFolio{MB2}{359}Lage der 2, 3, 4 oder 6 Linien, welche die Grundfigur eines Krystalles bilden können, die Grundfigur einen höheren Grad von Symmetrie gewinnt, und damit zugleich eine von den vorigen verschiedene und dem Gesetze der rationalen Verhältnisse nicht widersprechende zugeordnete Figur erzeugt wird. Und somit gibt es auch der Theorie nach, wenn diese auf das eben gedachte Gesetz und auf das Gesetz der Symmetrie, wie es im Vorigen ausgesprochen wurde, gegründet wird, nicht mehr und nicht weniger Krystallsysteme, als in der Natur vorgefunden werden.

Die Anzahl dieser Systeme ist sieben: zuerst das in der Anordnung seiner Träger ganz unsymmetrische; sodann fünf Systeme mit einer Grundfigur von 1, 2, 3, 4, oder 6 Linien und zugeordneten Figuren von resp. 2, 4, 6, 8, oder 12 Trägern; zuletzt das vorzugsweise so genannte reguläre System. Doch kann man, wie es gewöhnlich geschieht, die zwei Systeme, bei deren einem die Grundfigur drei, beim anderen sechs Linien hat, für eines rechnen, indem man entweder die Flächengruppen des ersteren als hemiëdrische Formen des letzteren, oder, wie \emph{Miller} thut, jede Flächengruppe des letzteren als aus zweien des ersteren zusammengesetzt betrachtet. Hierdurch reducirt sich die Zahl der Systeme auf sechs\Fn{Noch ein System, welches von mehreren Krystallographen mit aufgestellt wird, ist das sogenannte \emph{diklinoëdrische}. Ich bemerke in dieser Hinsicht, dass man die dahin gehörigen Krystalle, die übrigens bis jetzt nur als Seltenheiten beobachtet worden sind, auch zum triklinoëdrischen Systeme rechnen kann, wobei zwei Träger sich unter rechten Winkeln schneiden. Hierdurch und in Folge des Gesetzes der rationalen Verhältnisse wird allerdings eine Symmetrie möglich gemacht, die sich jedoch nur auf die mit jenen zwei Trägern in einer Ebene liegenden Träger beschränkt, und deren Grundfigur der eine jener zwei Träger selbst ist. --- Eben so, wie das diklinoëdrische, könnte es noch einige andere Systeme geben, bei welchen bloss die in einer gewissen Ebene enthaltenen Träger Symmetrie beobachteten, und dieses in Bezug auf eine Grundfigur, bestehend aus zwei sich rechtwinklig, oder drei sich unter Winkeln von \(60^{\circ}\) schneidenden und in derselben Ebene begriffenen Linien.}, die man --- wenigstens einfacher, als bisher --- das \emph{irreguläre} oder das \emph{vorerste}, das \emph{erste, zweite, dritte, vierte} und das \emph{reguläre} System nennen könnte, wobei die vier mittleren ihre Namen nach der Anzahl der ihren Grundfiguren zukommenden Linien führen. Es verbände sich hiermit noch der Vortheil, dass bei den vier mittleren die Zahl eines jeden, nachdem sie vervierfacht worden, zugleich anzeigte, wie viel Flächen zu den einzelnen Gruppen oder Formen desselben im Allgemeinen zu rechnen sind.

\SecKey{14-s6}§. 6. Uebrigens kann man die Grundfiguren, statt sie, wie im Vorigen geschehen, aus 1, 2, 3, 4, oder 6 Geraden bestehen zu lassen, \NFolio{MB2}{360}auch aus eben so vielen durch den Mittelpunct des Krystalles gelegten Ebenen gebildet annehmen, die sich, wenn es ihrer mehr als zwei sind, in einer und derselben Geraden, und, wenn es mehr als eine sind, unter gleichen Winkeln, also unter Winkeln von \(90^{\circ}\), \(60^{\circ}\), \(45^{\circ}\), oder \(30^{\circ}\) schneiden. Dabei zerfallen die zu einer und derselben Gruppe gehörigen Träger in Bezug auf jede Ebene der Grundfigur in Paare, deren jedes gegen die Ebene symmetrisch liegt. --- Sehr leicht lässt sich dieses veranschaulichen, wenn man zwei ebene Spiegel unter einem Winkel von \(180^{\circ}\), \(90^{\circ}\), \(60^{\circ}\), \(45^{\circ}\), oder \(30^{\circ}\) an einander setzt. Man sehe die Columne Sp. der obigen Tabelle. Die Spiegelflächen selbst und die Bilder, welche sie von sich machen, sind die Ebenen der Grundfigur. Ein zwischen die Spiegel gehaltener, ihre gemeinschaftliche Grenzlinie treffender Stab gewährt in Vereinigung mit seinen Spiegelbildern den Anblick der zu einer Gruppe gehörigen Träger, nur dass man von jedem Träger bloss die auf die eine Seite des Krystallmittelpunctes fallende Hälfte wahrnimmt, als welcher Punct da liegt, wo der Stab die gemeinschaftliche Grenze der Spiegel trifft. Bringt man den zwischen zwei nächstfolgenden Ebenen der Grundfigur enthaltenen Theil eines Krystalles zwischen die zwei unter gleichem Winkel gegen einander geneigten Spiegelebenen, so wird man den ganzen Krystall zu sehen glauben. Aehnlicher Weise wird man den Anblick aller 24 zu einer Gruppe des regulären Systems gehörenden Träger haben, wenn man drei Spiegel unter Winkeln von \(90^{\circ}\), \(60^{\circ}\) und \(45^{\circ}\) an einander setzt und mit einem in die solchergestalt gebildete Pyramide gehaltenen Stabe die Spitze derselben berührt. Ein ebenes Dreieck, dessen Ecken in den Kanten der Pyramide liegen, gibt den Anblick eines sogenannten Achtundvierzigflächners, und in den speciellen Fällen, wenn die Dreiecksebene auf den Kanten des Flächenwinkels von \(90^{\circ}\), \(60^{\circ}\), oder \(45^{\circ}\) normal ist, den Anblick eines Rhombendodekaëders, eines Octaëders, oder eines Würfels.

\emph{Mit Ausnahme der schon oben gedachten Formen sind demnach, wie man kurz sagen kann, die Krystalle kaleidoskopische Figuren, und das System, zu welchem ein Krystall gehört, wird durch den Spiegelwinkel des Kaleidoskopes bestimmt.}

\selectlanguage{german}\frenchspacing
\UnitStart{15}{No. 15}{15. Ueber symmetrische Figuren (1851)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~3 (1851). \emph{Gesammelte Werke}~II (1886), pp.~361--372}
\PaperTitle{\NFolio{MB2}{361}Ueber symmetrische Figuren.}
\Center{[Berichte über die Verhandlungen der Königl Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1851, Bd. 3, p. 19--28\Fn{Abgedruckt in \emph{Crelle}'s Journal für die rein\Sic{81} und angewandte Mathematik, Bd. 44 (1852).}.]}
\NFolio{MB2}{363}Seit dem im Sommer des Jahres 1849 von mir »über das Gesetz der Symmetrie der Krystalle und über die Anwendung dieses Gesetzes auf die Eintheilung der Krystalle in Systeme« gegebenen Berichte\Fn{Vergl. p. 394\Sic{82} ff. des vorliegenden Bandes.} habe ich mich mehrfach mit der Symmetrie geometrischer Figuren überhaupt beschäftigt. Ich beabsichtige jetzt, von Dem, was ich in dieser Beziehung gefunden, Einiges im Auszuge mitzutheilen, will aber vorher noch bemerken, dass gleichzeitig mit jenem Berichte Herr \emph{Bravais} in Paris über denselben Gegenstand eine sehr erschöpfende und in ächt geometrischem Geiste geschriebene Denkschrift\Fn{\emph{Mémoire sur les polyèdres de forme symétrique; par M. A. Bravais, professeur à l'école polytechnique.} [\emph{Extrait du journal de mathématiques pures et appliquées tome XIV.} 1849.]} veröffentlicht hat, die mir bei meinen späteren Untersuchungen, insonderheit rücksichtlich der von ihm mit dem Ausdrucke \emph{polyèdres symétriques sphéroédriques} bezeichneten Figuren, von Nutzen gewesen ist.

\ShortRule
\SecKey{15-s1}§. 1. Sowie jede Grösse sich selbst gleich ist, so ist auch jede Figur sich selbst gleich und ähnlich. Es gibt aber Figuren, welche sich selbst auf mehr als eine Art gleich und ähnlich sind, und solche Figuren sollen \Sp{symmetrisch} genannt werden\Fn{Oder, wie ich mich früher ausgedrückt hatte: eine Figur soll symmetrisch heissen, wenn sie einer ihr gleichen und ähnlichen Figur auf mehr als eine Art gleich und ähnlich gesetzt werden kann. »Ueber das Gesetz der Symmetrie der Krystalle u. s. w.«, a. a. O. \NPar Von Herrn \emph{Bravais} wird das Wesen der Symmetrie durch folgende Definitionen bestimmt: \NPar \emph{I. Je nommerai \Sp{centre de symétrie} d'un polyèdre, un point \(\mathrm{C}\), tel, qu'en le joignant à un sommet quelconque \(\mathrm{S}\) du polyèdre, et prolongeant \(\mathrm{SC}\) d'une} \emph{quantité égale à elle-même, le point \(\mathrm{s}\) ainsi obtenu soit aussi un sommet du polyèdre.} \NPar \emph{II. Je nommerai \Sp{axe de symétrie} d'un polyèdre, une droite \(\mathrm{AB}\), telle, qu'en faisant tourner le polyèdre d'un angle (une partie aliquote de \(360^{\circ}\)) autour de \(\mathrm{AB}\), les nouveaux lieux des sommets coincident avec les anciens.} \NPar \emph{III. Je nommerai \Sp{plan de symétrie} du polyèdre un plan, tel, qu'en, abaissant d'un sommet quelconque \(\mathrm{S}\) une perpendiculaire sur ce plan, et la prolongeant d'une quantité égale à alle-même\Sic{83}, l'extrémité \(\Sigma\) ainsi obtenue soit aussi un sommet du polyèdre.} \NPar \emph{IV. Nous pouvons maintenant définir .. un \Sp{polyèdre symétrique}, celui qui possédera, soit un centre de symétrie, soit un ou plusieurs axes de symétrie, soit un ou plusieurs plans de symétrie.} \NPar Was Herrn \emph{Bravais} zur Aufstellung dieser verschiedenartigen Kennzeichen der Symmetrie in Bezug auf einen Punct, eine Gerade und eine Ebene Veranlassung gegeben hat, geht aus seiner Abhandlung nicht hervor. Wie indessen das Folgende lehren wird, entspringen diese Kennzeichen sämmtlich aus meiner Definition der Symmetrie, als gemeinschaftlicher Quelle, und alle nach Herrn \emph{Bravais} symmetrisch zu nennenden Figuren sind es auch nach mir, sowie umgekehrt.}.

\NFolio{MB2}{364}Zwei Figuren heissen einander \Sp{gleich und ähnlich}, wenn jedem Puncte der einen Figur ein Punct der anderen dergestalt entspricht, dass der gegenseitige Abstand je zweier Puncte der einen Figur dem gegenseitigen Abstande der zwei entsprechenden Puncte der anderen Figur gleich ist.

Dass zwei Systeme von Puncten
\[A,B,C,D,E\text{ und }M,N,O,P,Q\]
einander gleich und ähnlich sind, wobei je zwei gleichvielte Buchstaben der beiden Reihen, also \(A\) und \(M\), \(B\) und \(N\), \(C\) und \(O\), u. s. w. einander entsprechende Puncte bezeichnen, dies wollen wir ausdrücken durch die Gleichung
\[ABCDE=MNOPQ,\]
oder besser noch durch
\[\begin{aligned} &ABCDE\\ =&MNOPQ, \end{aligned}\]
indem bei letzterer Form die einander entsprechenden Puncte über einander stehen, und man somit ungleich leichter, als bei der ersteren Form, wahrnimmt, wie die Puncte des einen und des anderen Systems als einander entsprechend zusammengehören. So ersieht man z. B. aus letzterer Form auf den ersten Blick, dass die Linien \(BD\) und \(NP\) gleiche Länge haben; dass die Winkel \(ACE\) und \(MOQ\) von gleicher Grösse sind; dass, jenachdem die Puncte \(A\) und \(B\) auf einerlei oder verschiedenen Seiten der Ebene \(CDE\) liegen, auch \(M\) und \(N\) auf einerlei oder verschiedenen Seiten der Ebene \(OPQ\) sich \NFolio{MB2}{365}befinden; und was sonst aus dem Begriffe der Gleichheit und Aehnlichkeit gefolgert werden kann.

Die Ordnung übrigens, in welcher man die Buchstaben der einen der beiden Reihen, etwa der oberen, auf einander folgen lässt, ist offenbar ganz willkürlich, dafern man nur unter jeden Buchstaben derselben den ihm entsprechenden der anderen Reihe setzt, und man kann daher z. B. statt
\[\begin{aligned} &ABCDE\\ =&MNOPQ \end{aligned}\]
auch schreiben
\[\begin{aligned} &BEADC\\ =&NQMPO. \end{aligned}\]
Oder mit anderen Worten, indem man je zwei über einander stehende Buchstaben der Gleichung schlechthin ein \Sp{Paar} nennt: die Aufeinanderfolge der Paare kann willkürlich geändert werden; nur müssen alle anfänglich in einer Reihe befindlichen Buchstaben auch nachher in einer Reihe bleiben.

\SecKey{15-s2}§. 2. Dieses vorausgeschickt, wird nach der im Obigen gegebenen Definition symmetrischer Figuren die bei einem System von Puncten stattfindende Symmetrie immer durch eine Gleichung ausgedrückt werden können, indem man nämlich die die Puncte des Systems bezeichnenden Buchstaben in beliebiger Aufeinanderfolge einer anderen Aufeinanderfolge derselben Buchstaben gleich setzt; z. B.
\[\begin{aligned} &ABC\\ =&CBA \end{aligned}\text{ oder }\begin{aligned} &ABC\\ =&CAB. \end{aligned}\]

Aus der ersteren dieser zwei Gleichungen würde bloss folgen:
\[AB=CB;\]
aus der letzteren dagegen:
\[AB=CA=BC.\]
Das Dreieck \(ABC\) würde daher im ersteren Falle ein gleichschenkliges und \(B\) dessen Spitze, im letzteren ein gleichseitiges sein; beiderlei Dreiecke aber würden der Definition gemäss symmetrische Figuren zu nennen sein.

Um nun von den hiernach möglichen verschiedenen Arten symmetrischer Figuren eine Uebersicht zu gewinnen, wollen wir zunächst die an sich willkürliche Aufeinanderfolge der verschiedenen Paare, aus denen eine Gleichung besteht, nach der Regel ordnen, dass auf jedes Paar, wo es möglich ist, zunächst dasjenige folgt, dessen oberer Buchstabe einerlei mit dem unteren Buchstaben des vorhergehenden \NFolio{MB2}{366}Paares ist. Ist man auf solche Weise, von einem beliebigen Paare der Gleichung ausgehend, zu dem Paare gelangt, dessen unterer Buchstabe einerlei mit dem oberen Buchstaben des Ausgangspaares ist, so kann man als nächstes Paar, wenn anders noch welche in der Gleichung vorhanden sind, abermals ein beliebiges unter den noch übrigen wählen. Von diesem, als neuem Anfangspaare, geht man nach der bemerkten Regel bis zu demjenigen fort, dessen unterer Buchstabe identisch mit dem oberen des neuen Anfangspaares ist, und wiederholt dieses Verfahren, bis alle Paare der Gleichung erschöpft sind. Was noch den speciellen Fall anlangt, wenn bei einem oder etlichen Paaren der untere Buchstabe derselbe wie der obere sein sollte, so wird, da in keiner der beiden Reihen derselbe Buchstabe mehr als ein Mal vorkommen kann, durch ein solches Paar kein weiterer Fortgang bedingt, und das nächstfolgende Paar kann ein beliebiges unter den noch übrigen sein.

Nach einer solchen Umwandlung der Gleichung besteht sie nunmehr aus einer oder mehreren Gruppen von Paaren, bei deren jeder das erste Paar eben so von dem letzten, wie jedes der übrigen von dem nächstvorhergehenden abhängt. Ich will daher solche Gruppen \Sp{Perioden} nennen und sie nach der Zahl der Paare, aus denen sie zusammengesetzt sind, in \emph{eingliederige, zweigliederige, dreigliederige,} u. s. w. unterscheiden.

So werden z. B. die zwei obigen Gleichungen für das gleichschenklige und das gleichseitige Dreieck, periodisch geordnet, folgende sein
\[\begin{aligned} &ACB\\ =&CAB, \end{aligned}\quad \begin{aligned} &ACB\\ =&CBA. \end{aligned}\]
Die erste derselben besteht aus einer zwei- und einer eingliederigen, die zweite aus einer dreigliederigen Periode.

Auf dieselbe Art verwandelt sich die Gleichung
\[\begin{aligned} &ABCDEFG\\ =&FGBCEAD \end{aligned}\]
in
\[\EqKey{or-eq-1331-1}\begin{aligned} &AFCBGDE\\ =&FABGDCE \end{aligned}\tag{1}\]
und zerfällt somit in eine zwei-, eine vier- und eine eingliederige Periode.

\SecKey{15-s3}§. 3. Durch diese periodische Anordnung einer Gleichung ist nun zugleich der Weg gebahnt, um die Gestalt des in ihr begriffenen Systems von Puncten näher zu bestimmen.

\NFolio{MB2}{367}Nehmen wir für's Erste an, dass die Gleichung nur aus \Sp{einer} Periode bestehe.

Ist die Periode eingliederig, so drückt die Gleichung nichts Anderes, als das Gesetz der Identität aus, wie
\[A=A.\]
Ebenso wird die Gleichung mit einer zweigliederigen Periode, wie
\[AB=BA,\]
immer erfüllt, welches auch die Oerter von \(A\) und \(B\) sein mögen. Die Gleichung mit einer dreigliederigen Periode gibt, wie wir bereits gesehen haben, ein gleichseitiges Dreieck zu erkennen. Bei vier- und mehrgliederigen Perioden ist zu unterscheiden, ob die Construction auf eine ebene Fläche beschränkt sein, oder im Raume überhaupt ausgeführt werden soll. Im ersteren Falle gibt die Construction einer Gleichung mit einer \(n\)-gliederigen Periode, wie
\[\begin{aligned} &ABCD\ldots MN\\ =&BCDE\ldots NA, \end{aligned}\]
ein gewöhnliches reguläres \(n\)-Eck, indem, der Gleichung zufolge,
\[AB=BC,\quad BC=CD,\quad \text{u. s. w.}\]
und
\[ABC=BCD,\quad BCD=CDE,\quad \text{u. s. w.}\]
ist, und folglich sowohl die Seiten, als die Winkel des \(n\)-Ecks \(AB\ldots N\) einander gleich sind.

Dasselbe reguläre \(n\)-Eck thut der Gleichung auch im Falle einer räumlichen Construction Genüge. Auch wird in diesem Falle die Gleichung durch keine andere Figur befriedigt, sobald \(n\) ungerade ist. Ist aber \(n\) gerade, so lässt sich noch eine andere Construction anwenden. Man beschreibe nämlich in einer Ebene ein reguläres \(n\)-Eck \(A'B'C'\ldots M'N'\) und errichte in den Ecken abwechselnd auf der einen und der anderen Seite der Ebene gleichlange Perpendikel \(A'A\), \(B'B\), \(C'C\), \(\ldots\), \(N'N\), sodass \(A\), \(C\), \(E\), \(..\), \(M\) auf die eine, und \(B\), \(D\), \(F\), \(\ldots\), \(N\) auf die andere Seite der Ebene zu liegen kommen. Die somit entstehende nicht ebene Figur \(ABC\ldots N\) befriedigt ebenfalls die Gleichung und könnte gleichfalls ein reguläres Vieleck genannt werden, da sie mit dem gewöhnlichen regulären Vieleck die Haupteigenschaft gemein hat, dass je zwei Diagonalen derselben, welche gleich viel Seiten überspannen, wie \(AD\) und \(BE\), gleich lang sind. Ein solches nicht ebenes reguläres Vieleck \(AB\ldots MN\) hat übrigens die Eigenthümlichkeit, dass es mit der Figur \(BC..NA\) nicht zur Deckung gebracht werden kann, so dass \(A\) auf auf\Sic{84} \(B\), \(B\) auf \(C\), u. s. w. fiele.

\NFolio{MB2}{368}Noch eine besondere Constructionsart der Gleichung ist in dem Falle ausführbar, wenn die gerade Zahl \(n\) das Doppelte einer ungeraden Zahl, also gleich 6, oder 10, oder 14, u. s. w. ist. Um dieses hier nur für \(n=6\) zu zeigen, so construire man ein reguläres Dreieck \(A'B'C'\) und errichte wie vorhin abwechselnd nach oben und unten auf der horizontal zu denkenden Dreiecksebene die gleichlangen Perpendikel \(A'A\), \(B'B\), \(C'C\), \(A'D\), \(B'E\), \(C'F\). Die hieraus entspringende Figur \(ABCDEF\) wird gleichfalls der Gleichung
\[\begin{aligned} &ABCDEF\\ =&BCDEFA \end{aligned}\]
Genüge thun und aus demselben Grunde wie vorhin ein reguläres Sechseck in weiterem Sinne zu nennen sein.

\SecKey{15-s4}§. 4. Gehen wir jetzt zur Construction einer Gleichung fort, welche mehr als eine Periode enthält, und dieses unter der die Betrachtung vereinfachenden Annahme, dass keine zwei Puncte der Gleichung bei der Construction zusammenfallen. Werden nämlich zwei Reihen, welche dieselben Buchstaben, nur in verschiedener Ordnung, enthalten, einander gleich gesetzt, so wird es sich meistens treffen, dass bei Construction dieser Gleichung zwei oder mehrere Puncte zusammenfallend angenommen werden müssen. Sollte z. B. die oben mit \Go{or-eq-1331-1}{(1)} bezeichnete Gleichung in einer Ebene construirt werden, so müsste man entweder \(A\) und \(F\) getrennt und \(C\), \(B\), \(G\), \(D\), \(E\) in der Mitte zwischen \(A\) und \(F\) vereinigt annehmen, oder man hätte ein Quadrat \(CBGD\) zu verzeichnen, in dessen Mittelpuncte \(A\), \(F\), \(E\) zusammenfielen. Da aber eine Figur dadurch, dass man mit einem ihrer Puncte noch einen oder mehrere vereinigt sein lässt, nicht geändert wird, so werde ich zugleich mit bemerken, wie die Gleichung beschaffen sein muss, damit man nicht nöthig hat, zwei oder mehrere verschiedenartig in der Gleichung bezeichnete Puncte zusammenfallen zu lassen.

1) Soll die Gleichung in einer geraden Linie construirt werden können, so müssen alle Perioden der Gleichung zweigliederig sein, bis auf eine, welche eingliederig sein kann. Die Construction aber besteht darin, dass man in der Geraden von einem und demselben in ihr gelegenen Puncte die zwei Puncte jeder zweigliederigen Periode gleichweit nach entgegengesetzten Seiten entfernt annimmt und jenen Punct den Ort des Punctes der eingliederigen Periode sein lässt, wenn anders eine solche vorhanden ist. --- In der That kann ein System von Puncten in einer Geraden ausserdem, dass man jeden Punct sich selbst entsprechend setzt, nur noch auf eine Art sich \NFolio{MB2}{369}selbst gleich und ähnlich sein; dergestalt nämlich, dass, wenn \(A\), \(B\), \(C\), \(D\), \(E\) die Puncte des Systems, und zwar in derselben Ordnung, in welcher sie in der Linie auf einander folgen, bezeichnen, sie resp. den Puncten \(E\), \(D\), \(C\), \(B\), \(A\) entsprechen. Dies gibt für die Symmetrie des Systems die Gleichung
\[\begin{aligned} &ABCDE\\ =&EDCBA, \end{aligned}\]
oder periodisch geordnet
\[\begin{aligned} &AEBDC\\ =&EADBC, \end{aligned}\]
eine Gleichung, welche aus zwei zweigliederigen und einer eingliederigen Periode zusammengesetzt ist. Zugleich geben die speciellen hieraus folgenden Gleichungen
\[ACE=ECA\text{ und }BCD=DCB\]
zu erkennen, dass \(C\) der gemeinschaftliche Mittelpunct von \(AE\) und \(BD\) ist.

2) Soll die Gleichung in einer Ebene construirt werden können, so kann eine Periode eingliederig sein; alle übrigen aber müssen gleichvielgliederig sein. Heisst \(n\) die gemeinschaftliche Gliederzahl dieser Perioden, so erzeugt jede derselben ein reguläres \(n\)-Eck, dessen Grösse willkürlich, und die gegenseitige Lage dieser \(n\)-Ecke ist bloss dadurch bedingt, dass sie einen gemeinsamen Mittelpunct haben, der zugleich der Ort des Punctes der eingliederigen Periode ist.

In dem besonderen Falle, wenn \(n=2\), ist ausser der eben bemerkten Constructionsweise noch eine andere zulässig. Man kann nämlich den geraden Linien oder Zweiecken, welche die zwei Puncte der verschiedenen zweigliederigen Perioden verbinden, entweder dem Vorigen analog eine solche Lage in der Ebene geben, dass ihre Mittelpuncte zusammenfallen, oder auch eine solche Lage, dass sie von einer und derselben Geraden rechtwinklig halbirt werden. Im letzteren Falle können übrigens unbeschränkt viele eingliederige Perioden in der Gleichung noch vorhanden sein; die Oerter ihrer Puncte sind willkürlich in der halbirenden Geraden anzunehmen.

3) Ist eine Gleichung im Raume zu construiren, so müssen, abgesehen von den ein- und den zweigliederigen Perioden, alle übrigen gleichvielgliederig\Fn{Doch können in dem Falle, wenn \(n\) eine ungerade Zahl, \(>1\), ist, \(n\)-gliederige und \(2n\)-gliederige Perioden zugleich in der Gleichung vorkommen. Die ersteren sind dann als ebene reguläre \(n\)-Ecke und die letzteren als nicht ebene reguläre \(2n\)-Ecke von der gedachten besonderen Art zu construiren; sämmtliche Vielecke aber müssen eine gemeinsame Axe und einen gemeinsamen Mittelpunct haben.}, es sei \(n\)-gliederig, sein. Sind nächst den \(n\)-gliederigen \NFolio{MB2}{370}noch eine oder mehrere zweigliederige vorhanden, so kann nur noch eine eingliederige stattfinden, und wenn es der letzteren mehr als eine gibt, so kann keine zweigliederige vorhanden sein. Versteht man nun unter der Axe eines regulären ebenen Vielecks eine durch seinen Mittelpunct gelegte und auf seiner Ebene normale Gerade, und unter dem Mittelpuncte und der Axe eines regulären nicht ebenen Vielecks den Mittelpunct und die Axe des zu seiner Construction zu Hülfe genommenen ebenen Vielecks, so hat man die \(n\)-gliederigen Perioden der Gleichung durch eben so viel reguläre \(n\)-Ecke mit gemeinschaftlicher Axe\Fn{\emph{Axe de symétrie}, nach Herrn Bravais, nur dass dort die regulären \(n\)-Ecke, welche der Axe angehören, bloss ebene sind.} darzustellen; wobei noch zu bemerken, dass, wenn \(n\) gerade ist, und man eine, oder etliche, oder alle Perioden als nicht ebene \(n\)-Ecke construirt, nicht nur die Axe, sondern auch die Mittelpuncte sämmtlicher \(n\)-Ecke zusammenfallen müssen. --- Eben so müssen die Mittelpuncte aller \(n\)-Ecke auch dann coïncidiren, wenn die Gleichung eine oder auch mehrere zweigliederige Perioden enthält; die Puncte der letzteren sind in der gemeinsamen Axe anzunehmen, in welcher sie in Bezug auf den gemeinsamen Mittelpunct eine symmetrische Figur für sich bilden; und dieser Mittelpunct ist der Ort des Punctes der etwa noch anwesenden eingliederigen Periode. --- Sind nächst den \(n\)-gliederigen zwei oder mehrere Perioden eingliederig, in welchem Falle, wie schon erinnert, keine Periode zweigliederig sein darf, so sind nur \Sp{ebene} reguläre \(n\)-Ecke zulässig, in deren gemeinsamer Axe die Puncte der eingliederigen Perioden beliebig bestimmt werden können.

Eines der einfachsten hierhergehörigen Beispiele gibt die räumliche Construction der obigen Gleichung \Go{or-eq-1331-1}{(1)} ab. Hier ist \(CBGD\) ein reguläres ebenes oder auch nicht ebenes Viereck und \(E\) sein Mittelpunct; \(A\) und \(F\) aber sind zwei Puncte, welche in seiner Axe auf verschiedenen Seiten und gleichweit von \(E\) entfernt liegen.

Wenn endlich, abgesehen von den eingliederigen, alle übrigen Perioden der Gleichung nur zweigliederig sind, so kann die räumliche Construction auf dreifache Weise ausgeführt werden. Es müssen nämlich die Linien, welche die Paare von Puncten, aus denen die zweigliederigen Perioden gebildet werden, einzeln verbinden, entweder einen gemeinsamen Mittelpunct\Fn{\emph{Centre de symétrie}, nach Herrn Bravais.} haben, oder sie alle müssen von einer und derselben Geraden\Fn{\emph{Axe de symétrie binaire}, nach Herrn Bravais.}, oder sie alle von einer und derselben \NFolio{MB2}{371}Ebene\Fn{\emph{Plan de symétrie}, nach Herrn Bravais.} rechtwinklig halbirt werden. Die erste dieser Constructionsweisen ist jedoch nur dann anwendbar, wenn in der Gleichung entweder keine oder bloss eine eingliederige Periode vorhanden ist; der Ort des Punctes dieser Periode ist der gedachte Mittelpunct. Bei der zweiten und dritten Weise kann die Anzahl der eingliederigen Perioden jede beliebige sein, und die Puncte dieser Perioden können willkürlich in der halbirenden Geraden oder der bezüglichen Ebene angenommen werden. Uebrigens ist die Symmetrie, welche eine nach der dritten Weise construirte Figur besitzt, Symmetrie in dem bisher fast allein gebräuchlichen Sinne des Wortes.

\ShortRule
\SecKey{15-s5}§. 6\Sic{85}. Die bisher betrachteten symmetrischen Figuren ergaben sich dadurch, dass wir einer zwischen mehreren Puncten aufgestellten Gleichung Genüge zu leisten suchten. Indessen sind dies nur die einfachsten symmetrischen Figuren. Denn man kann fordern, dass eine Figur zwei oder mehreren, zwischen ihren Puncten bestehenden, von einander unabhängigen Gleichungen zugleich Genüge thut; dass z. B. durch die gegenseitige Lage von vier Puncten \(A\), \(B\), \(C\), \(D\) jede der beiden Gleichungen
\[ABCD=BADC\text{ und }ADBC=DACB,\]
oder jede der beiden Gleichungen
\[ACBD=ACDB\text{ und }ACBD=CABD\]
zugleich erfüllt wird. Wie man leicht wahrnimmt, sind die damit geforderten Figuren, wenn sie als ebene construirt werden, resp. ein Rechteck und ein Rhombus. Solche durch zwei oder mehrere Gleichungen bestimmte Figuren besitzen im Allgemeinen\Fn{Denn dass es Ausnahmen gibt, beweisen schon die angeführten Beispiele vom Oblongum und Rhombus, als welche weniger symmetrisch sind, als das schon durch die eine Gleichung \[ABCD=BCDA\] bestimmte Quadrat. --- Am sichersten dürfte der Grad der Symmetrie einer Figur durch die Zahl bestimmt werden, welche angibt, auf wie viel verschiedene Arten die Figur sich gleich und ähnlich ist. Diese Zahl ist 8 beim Quadrat, 4 beim Oblongum und Rhombus, 2 bei dem Viereck, welches der Gleichung \[ACBD=CADB\] entspricht und entweder ein Rhomboid, oder ein solches Viereck ist, in welchem zwei Seiten einander parallel, aber nicht gleich, und die beiden anderen Seiten einander gleich, aber nicht parallel sind; sowie 2 auch bei dem durch die Gleichung \[ACBD=ACDB\] definirten Viereck, d. i. bei demjenigen, in welchem zwei an einander stossende Seiten (\(AB\) und \(AD\)) für sich, und eben so die beiden anderen Seiten (\(CB\) und \(CD\)) für sich einander gleich sind.} einen \NFolio{MB2}{372}höheren Grad von Symmetrie und erfordern zu ihrer Discussion neue Betrachtungsweisen. Das Umfängliche dieses Gegenstandes verhindert mich, gegenwärtig näher darauf einzugehen; indessen gedenke ich später in einer grösseren Abhandlung die Lehre von symmetrischen Figuren nach der von mir gegebenen Definition möglichst vollständig darzustellen. Hier bemerke ich nur noch, dass die symmetrischen Figuren von der letztgedachten zusammengesetzteren Art es sind, deren Untersuchung Herr \emph{Bravais} seine im Eingange dieses Berichtes erwähnte Denkschrift vorzugsweise gewidmet und deren verschiedene Formen er zu classificiren gesucht hat.

\selectlanguage{german}\frenchspacing
\UnitStart{16}{No. 16}{16. Ueber Erweiterungen des Begriffes der Involution von Puncten (1855)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~7 (1855). \emph{Gesammelte Werke}~II (1886), pp.~373--382}
\PaperTitle{\NFolio{MB2}{373}Ueber Erweiterungen des Begriffes der Involution von Puncten.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1855, Bd. 7, p. 33--39.]}
\NFolio{MB2}{375}Wenn zwei in einer Geraden enthaltene Systeme von Puncten \(A\), \(B\), \(C\), \(D\), \(\ldots\) und \(A'\), \(B'\), \(C'\), \(D'\), \(\ldots\) einander collinear verwandt sind, und dabei je zwei einander entsprechende Puncte des ersten und zweiten Systemes, wie \(A\) und \(A'\), \(B\) und \(B'\), u. s. w. auch als zwei zum zweiten und ersten Systeme gehörige Puncte einander entsprechen, wenn also die zwei Systeme oder Figuren
\[\EqKey{or-eq-1347-alpha}AA'BB'CC'DD'\ldots\text{ und }A'AB'BC'CD'D\ldots\tag{\(\alpha\)}\]
in Collineationsverwandtschaft zu einander stehen, so sagt man, dass die Paare von Puncten \(A\) und \(A'\), \(B\) und \(B'\), u. s. w. in \Sp{Involution} sind.

Wie es mir scheint, wird auf solche Weise das Wesen der Involution am einfachsten erklärt. Ausser ihrer Einfachheit gewährt aber diese Definition vor anderen Definitionen, die man von der Involution von Puncten aufstellen kann, noch den Vortheil, dass sich mit ihrer Hülfe der Begriff der Involution auf verschiedene Arten erweitern lässt.

\SecKey{16-s1}§. 1. \emph{Zuerst} kann man statt der Collineationsverwandtschaft, in welcher die zwei in einer Geraden liegenden Systeme von Puncten \Go{or-eq-1347-alpha}{(\(\alpha\))} zu einander stehen sollen, irgend eine andere Verwandtschaft setzen. Sei diese die Gleichheit und Aehnlichkeit, oder auch die blosse Gleichheit, da letztere bei Figuren, die in Geraden liegen, mit der Gleichheit und Aehnlichkeit identisch ist (\Sp{Symmetrische Involution}). Zwei Figuren heissen aber einander gleich und ähnlich, wenn der gegenseitige Abstand je zweier Puncte der einen Figur dem gegenseitigen Abstande der entsprechenden Puncte in der anderen gleich ist. Sollen daher die zwei Figuren \(AA'B\) und \(A'AB'\) einander gleich und ähnlich sein, so muss
\[AB=A'B'\text{ und }A'B=AB'\] \NFolio{MB2}{376}sein, und dieses ist, weil die vier Puncte \(A\), \(A'\), \(B\), \(B'\) in einer Geraden liegen sollen, nicht anders möglich, als wenn die Abschnitte \(AA'\) und \(BB'\) einen gemeinschaftlichen Mittelpunct \(\Delta\) haben. Alsdann sind auch die Figuren \(AA'BB'\) und \(A'AB'B\) einander gleich, und es erhellt eben so, dass die zwei Figuren \Go{or-eq-1347-alpha}{(\(\alpha\))} es sind, wenn auch noch jeder der Abschnitte \(CC'\), \(DD'\), u. s. w. den Punct \(\Delta\) zum Mittelpuncte hat, wenn also die Paare von Puncten \(A\) und \(A'\), \(B\) und \(B'\), u. s. w. in Bezug auf einen gewissen Punct \(\Delta\) der Geraden symmetrisch liegen. Dieser Punct entspricht hiernach sich selbst und werde deshalb der \emph{Doppelpunct} der Involution genannt.

Zu bemerken ist nur noch, dass man zu derselben symmetrischen Anordnung der Puncte \(A\), \(A'\), \(B\), \(\ldots\) in einer Geraden geführt wird, wenn man statt der Gleichheit die Aehnlichkeit, oder die Affinität, als die zwischen den Figuren \Go{or-eq-1347-alpha}{(\(\alpha\))} bestehende Verwandtschaft, voraussetzt. Denn die Affinität fällt bei Figuren in Geraden mit der Aehnlichkeit zusammen, und wenn die Figuren \Go{or-eq-1347-alpha}{(\(\alpha\))} einander ähnlich sind, so sind sie wegen \(AA'=A'A\) einander auch gleich.

\SecKey{16-s2}§. 2. Eine \emph{zweite} Erweiterung der Involution erlangen wir dadurch, dass wir die zwei in einer Verwandtschaft zu einander stehenden Figuren \Go{or-eq-1347-alpha}{(\(\alpha\))} nicht auf eine Gerade beschränken, sondern sie auf eine Ebene, oder den Raum überhaupt ausdehnen.

Indem wir zunächst wieder die Gleichheit und Aehnlichkeit als Verwandtschaft zu Grunde legen, werden die in einer Ebene begriffenen Paare \(A\) und \(A'\), \(B\) und \(B'\), u. s. w. in Involution sein, wenn die Figuren \Go{or-eq-1347-alpha}{(\(\alpha\))} einander gleich und ähnlich sind. Hierzu aber wird erfordert, dass alle die Linien \(AA'\), \(BB'\), \(\ldots\) entweder einen gemeinschaftlichen Mittelpunct \(\Delta\) haben, oder von einer und derselben Geraden \(\delta\) rechtwinklig halbirt werden, dass also die Paare \(A\) und \(A'\), u. s. w. entweder in Bezug auf einen Punct \(\Delta\), oder in Bezug auf eine Gerade \(\delta\) der Ebene symmetrisch liegen. (Vergl. meinen Aufsatz »Ueber symmetrische Figuren« im Jahrgange 1851 dieser Berichte\Fn{pag. 361 ff. des vorliegenden Bandes.}, insbesondere \Go{or-15-s4}{§. 5}\Sic{86}, 2 daselbst.) Im ersteren Falle ist \(\Delta\), im letzteren jeder Punct der Geraden \(\delta\) ein \emph{Doppelpunct}, daher man \(\delta\) die \emph{Doppellinie} der letzteren Involution nennen kann.

Im Raume dreier Dimensionen findet ähnlicherweise Involution statt, wenn die Linien \(AA'\), \(BB'\), \(\ldots\) entweder von einem und demselben Puncte \(\Delta\), oder rechtwinklig von einer und derselben Geraden \(\delta\), oder rechtwinklig von einer und derselben Ebene \(\varepsilon\) halbirt werden, wenn also die Paare \(A\) und \(A'\), u. s. w. entweder in Bezug \NFolio{MB2}{377}auf einen Punct \(\Delta\), oder in Bezug auf eine Gerade \(\delta\), oder in Bezug auf eine Ebene \(\varepsilon\) symmetrisch liegen (a. a. O., \Go{or-15-s4}{§. 4}), wobei in demselben Sinne, wie vorhin, \(\Delta\) der \emph{Doppelpunct}, \(\delta\) die \emph{Doppellinie} und \(\varepsilon\) die \emph{Doppelebene} der Involution ist.

\SecKey{16-s3}§. 3. \Sp{Affine Involution}. Construiren wir zu den vorgenannten symmetrischen Figuren in der Ebene oder im Raume ihnen affine Figuren, so werden in letzteren die zwei Systeme \Go{or-eq-1347-alpha}{(\(\alpha\))} einander affin sein, und wir werden somit die Bedingungen erhalten, unter denen die Paare \(A\) und \(A'\), u. s. w. in der Ebene oder im Raume in Involution sind, wenn statt der Gleichheit und Aehnlichkeit die Affinität (oder auch die blosse Gleichheit) als Verwandtschaft zu Grunde gelegt wird.

Hier müssen demnach die Linien \(AA'\), \(BB'\), \(\ldots\), wenn sie in einer Ebene begriffen sind, entweder einen gemeinsamen Mittelpunct \(\Delta\) haben, wie vorhin, oder sie müssen einander parallel sein und von einer und derselben, wenn auch nicht auf ihnen normalen, Geraden \(\delta\) halbirt werden.

Im Raume sind die Bedingungen der affinen Involution, dass dieselben Linien entweder gleichfalls einerlei Mittelpunct \(\Delta\) haben; oder dass sie einer Ebene parallel sind, und ihre Mittelpuncte in einer die Ebene unter einem beliebigen Winkel schneidenden Geraden \(\delta\) liegen; oder dass sie einer Geraden parallel sind, und ihre Mittelpuncte in einer gegen dieselbe beliebig geneigten Ebene \(\varepsilon\) liegen. --- Dass der Punct \(\Delta\), jeder Punct in \(\delta\), und jeder in \(\varepsilon\) sich selbst entspricht, und daher \(\Delta\), \(\delta\) und \(\varepsilon\) auch hier \emph{Doppelpunct}, \emph{Doppellinie} und \emph{Doppelebene} zu nennen sind, bedarf keiner Erörterung.

\SecKey{16-s4}§. 4. \Sp{Collineare Involution}. Ebenso, wie wir aus den Bedingungen der auf die Gleichheit und Aehnlichkeit sich gründenden symmetrischen Involution die Bedingungen der auf der Affinität beruhenden dadurch erhielten, dass wir zu einer der ersteren Involution angehörigen Figur eine ihr affine construirten, so können wir weiter die Bedingungen der auf die Collineationsverwandtschaft basirten, oder kurz: der collinearen Involution durch Construction von Figuren finden, welche mit den für die Gleichheit und Aehnlichkeit, oder auch mit den zuletzt für die Affinität erhaltenen Figuren collinear verwandt sind. Hierbei ist vor Allem der Satz in Erinnerung zu bringen, dass, wenn \(\Delta\) der Mittelpunct von \(AA'\) ist, und \(\Delta_1\) den unendlich entfernten Punct der Geraden \(AA'\) bezeichnet, in einer damit nur collinearen Figur der Punct \(\Delta_1\) endlich entfernt liegt, und die Linie \(AA'\) in \(\Delta\) und \(\Delta_1\) harmonisch getheilt wird.

\NFolio{MB2}{378}Wenn daher bei den in einer Geraden liegenden Paaren \(A\) und \(A'\), \(B\) und \(B'\), u. s. w. die Linien \(AA'\), \(BB'\), \(\ldots\) nach dem Vorigen einerlei Mittelpunct \(\Delta\) haben mussten, so wird jetzt erfordert, dass jede dieser Linien von denselben zwei Puncten \(\Delta\) und \(\Delta_1\) harmonisch getheilt wird, --- eine bekannte Eigenschaft der in der Geometrie bisher allein betrachteten Involution. Dabei ist \(\Delta_1\) ebensowohl, als \(\Delta\), ein Doppelpunct; auch kann, wie man weiss, der Fall eintreten, dass die zwei Doppelpuncte imaginär werden.

Da ferner bei collinearer Verwandtschaft der Puncte zweier Ebenen von allen unendlich entfernten Puncten der einen Ebene die entsprechenden Puncte der anderen in einer endlich entfernten Geraden \(\delta\) liegen, so werden in einer Figur, welche der obigen, worin die in einer Ebene enthaltenen Linien \(AA'\), \(BB'\), \(\ldots\) sich in \(\Delta\) halbirten, collinear ist, dieselben Linien sich in einem Puncte \(\Delta\) schneiden und in diesem und ihren Durchschnitten mit einer gewissen Geraden \(\delta\) der Ebene harmonisch getheilt werden. --- Eine Figur von derselben Beschaffenheit geht aber auch aus der zweiten Art hervor, auf welche symmetrische, oder affine Involution in der Ebene stattfinden konnte. Denn da alsdann die Linien \(AA'\), \(\ldots\) einander parallel waren, so müssen sie jetzt sich in einem endlich gelegenen Puncte \(\Delta\) schneiden und von diesem und von einer Geraden \(\delta\), welche der vorigen Halbirungslinie \(\delta\) entspricht, harmonisch getheilt werden. --- Bei der collinearen Involution in einer Ebene gibt es daher stets einen Doppelpunct \(\Delta\) und eine Doppellinie \(\delta\) zugleich, und die Bedingung dieser Involution besteht, kurz ausgedrückt, darin, dass jede der Linien \(AA'\), u. s. w. von \(\Delta\) und \(\delta\) harmonisch getheilt wird.

Auf analoge Weise, wie in der Ebene, sind auch für die collineare Involution im Raume die Bedingungen, welche aus der ersten der drei vorhin im Raume gemachten Constructionen hervorgehen, mit den aus der dritten fliessenden identisch. Denn allen unendlich entfernten Puncten einer räumlichen Figur entsprechen in einer damit collinear verwandten Figur Puncte, welche in einer Ebene liegen, und parallelen Geraden der einen Figur sich in einem Puncte schneidende Gerade in der anderen. Die aus der ersten, wie aus der dritten, jener drei Constructionen folgenden Bedingungen sind hiernach: dass die Linien \(AA'\), \(\ldots\) insgesammt sich in einem Puncte \(\Delta\) --- dem Doppelpuncte --- schneiden und von diesem und einer gewissen Ebene \(\varepsilon\) --- der Doppelebene --- harmonisch getheilt werden.

Verschieden von diesen Bedingungen sind die aus der zweiten der gedachten drei Constructionen entspringenden. Erwägt man nämlich, dass Geraden, welche einer Ebene parallel sind und daher eine \NFolio{MB2}{379}unendlich entfernte Gerade dieser Ebene treffen, in einer collinearen Figur Gerade entsprechen, die eine endlich gelegene Gerade schneiden, so muss zu Folge der zweiten Construction jede der Linien von zwei gewissen Geraden \(\delta\) und \(\delta'\) --- den zwei Doppellinien --- harmonisch geschnitten werden. Nur kann es auch geschehen, dass diese zwei Doppellinien, ebenso wie die zwei Doppelpuncte bei der collinearen Involution in einer Geraden, imaginär werden.

Ueberhaupt besteht demnach die collineare Involution der Punctepaare \(A\) und \(A'\), \(B\) und \(B'\), u. s. w. in der harmonischen Theilung aller Linien \(AA'\), \(BB'\), u. s. w. durch dieselben zwei Elemente. Die zwei Elemente sind, wenn die Puncte in einer Geraden liegen, zwei (reelle oder imaginäre) Puncte; in einer Ebene sind sie ein Punct und eine Gerade; im Raume entweder ein Punct und eine Ebene, oder zwei (reelle oder imaginäre) Gerade.

Sind beide Elemente reell, und liegt das eine oder das andere derselben unendlich entfernt, so sind die Punctepaare in affiner Involution. Hier wird demnach jedes Paar von dem endlich gelegenen Elemente halbirt, und die halbirten Linien sind, wenn das halbirende Element kein blosser Punct ist, entweder zu zweien (d. i. je zwei mit einer und derselben Geraden), oder zu dreien (d. i. je drei mit einer und derselben Ebene) parallel.

Wenn endlich bei dieser parallelen Lage der Linien das halbirende Element auf ihnen rechtwinklig steht, sowie auch dann, wenn das halbirende Element nur ein Punct ist, so haben die Punctepaare gegen das Element eine symmetrische Lage und sind daher in symmetrischer Involution.

\SecKey{16-s5}§. 5. \Sp{Cyklische Involution}. Was noch die aus der jüngst von mir behandelten Kreisverwandtschaft ihren Ursprung ziehende Involution anlangt, so bemerke ich, dass zu dieser Involution, welche die cyklische heissen mag, unter anderen diejenige gehört, welche ich in den Berichten des Jahres 1853 zwischen Puncten einer Ebene dargestellt habe\Fn{Ueber die Involution von Puncten in einer Ebene, p. 221 ff. des vorliegenden Bandes.}, und wozu ich, von der gewöhnlichen Involution zwischen Puncten einer Geraden ausgehend, zunächst mittelst der Methode geführt worden war, welche longimetrische Relationen mit Anwendung des Imaginären in planimetrische verwandelt\Fn{Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, u. s. w., p. 189 ff. des vorliegenden Bandes.} (siehe Berichte des Jahres 1852). Eine andere Art cyklischer Involution \NFolio{MB2}{380}habe ich in meiner »Theorie der Kreisverwandtschaft«, \Go{or-11-s21}{§. 21}, und zwei Arten in Betreff des Raumes dreier Dimensionen in derselben Abhandlung, \Go{or-11-s38}{§. 38}, \emph{c} daselbst, angegeben\Fn{Vergl. p. 272 und p. 295 des vorliegenden Bandes.}. Indessen sind hiermit noch nicht alle Arten dieser Involution erschöpft. Eine vollständige Aufzählung derselben verspare ich auf eine andere Gelegenheit und will jetzt mit Wenigem noch einer \emph{dritten} Erweiterung des Begriffes der Involution Erwähnung thun.

\SecKey{16-s6}§. 6. \Sp{Involutionen höherer Ordnung}. Man denke sich zwei in irgend einer Verwandtschaft zu einander stehende Systeme von Puncten, welche beide entweder in einer Geraden, oder in einer Ebene, oder im Raume überhaupt liegen. Dem Puncte \(A\) des ersten Systems entspreche im zweiten der Punct \(A'\), dem \(A'\), als einem Puncte des ersten, der Punct \(A''\) im zweiten, und dem \(A''\), als einem Puncte des ersten, der Punct \(A\) im zweiten. Ein Gleiches finde statt in Bezug auf die Puncte \(B\), \(B'\), \(B''\); \(C\), \(C'\), \(C''\); u. s. w., so dass jetzt die Involution in der Verwandtschaft der zwei Systeme
\[\EqKey{or-eq-1366-beta}\left\{\begin{aligned}&AA'A''BB'B''CC'C''\ldots\\&A'A''AB'B''BC'C''C\ldots\end{aligned}\right.\tag{\(\beta\)}\]
besteht. Es kann diese Involution eine \emph{ternäre} heissen, während die vorher betrachtete eine \emph{binäre} genannt würde; und man sieht von selbst, wie man analoger Weise eine \emph{quaternäre}, \emph{quinäre}, u. s. w. Involution zu definiren hat.

Ist die zu Grunde gelegte Verwandtschaft die Gleichheit und Aehnlichkeit, so stimmen diese Definitionen, wie vorhin bei der binären Involution, mit denen überein, welche ich in dem schon genannten Aufsatze vom Jahre 1851 für symmetrische Figuren aufgestellt habe\Fn{Vergl. p. 363 des vorliegenden Bandes.}, und man hat daher bei der Gleichheit und Aehnlichkeit auch die Involutionen höherer Ordnung als symmetrische zu bezeichnen. So sind z. B. bei der ternären symmetrischen Involution, wenn die Ternionen von Puncten in einer Ebene liegen, \(AA'A''\), \(BB'B''\), u. s. w. gleichseitige Dreiecke, welche einen gemeinsamen Mittelpunct haben; im Raume sind dieselben Dreiecke gleichseitig, und ihre Mittelpuncte liegen in einer ihre Ebenen rechtwinklig schneidenden Geraden. --- In Bezug auf allgemeinere Verwandtschaften, als die Gleichheit und Aehnlichkeit, habe ich diese höheren \NFolio{MB2}{381}Ordnungen von Involution noch nicht in Untersuchung genommen; auch dürfte eine solche Untersuchung ungleich verwickelter, als bei der blos binären Involution ausfallen.

\ShortRule
\Sp{Schlussbemerkung}. Im letzterwähnten Aufsatze habe ich eine symmetrische Figur als diejenige definirt, welche sich selbst auf mehr als eine Art gleich und ähnlich ist, und bin, von dieser Definition ausgehend, zu dem Ausdrucke der Symmetrie durch die Gleichheit und Aehnlichkeit der Figuren \Go{or-eq-1347-alpha}{(\(\alpha\))}, oder \Go{or-eq-1366-beta}{(\(\beta\))}, u. s. w. gelangt. Hiervon unterscheidet sich die Involution in der ihr jetzt beigelegten Erweiterung durch ihre grössere Allgemeinheit, indem nämlich statt der Gleichheit und Aehnlichkeit irgend eine Verwandtschaft überhaupt gesetzt wird. Symmetrie und Involution sind daher zwei Begriffe, die in ihren Erweiterungen zusammenfallen. Dieser erweiterte Begriff besteht aber darin, \emph{dass eine Figur zu sich selbst auf mehr als eine Art in der nämlichen Verwandtschaft steht.}

\selectlanguage{german}\frenchspacing
\UnitStart{17}{No. 17}{17. Ueber Involutionen höherer Ordnung (1855)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~7 (1855). \emph{Gesammelte Werke}~II (1886), pp.~383--408}
\PaperTitle{\NFolio{MB2}{383}Ueber Involutionen höherer Ordnung.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft d. Wissenschaften math.-phys. Klasse, 1855, Bd. 7, p. 123--140.]}
\NFolio{MB2}{385}In meinem zuletzt (am 1. Juli 1855) hier gehaltenen Vortrage\Fn{Ueber Erweiterungen des Begriffes der Involution von Puncten, p. 373 ff. des vorliegenden Bandes.} habe ich den von Desargues begründeten Begriff der Involution auf dreierlei Art zu erweitern gesucht. Ich ging dabei von der bekannten Definition aus, dass drei oder mehrere Paare in einer Geraden liegender Puncte \(X\) und \(X_1\), \(Y\) und \(Y_1\), \(Z\) und \(Z_1\), u. s. w. in Involution sind, wenn die zwei Systeme
\[\EqKey{or-eq-1371-alpha}\text{(\(\alpha\))}\quad XX_1YY_1ZZ_1\ldots\text{ und }\text{(\(\alpha_1\))}\quad X_1XY_1YZ_1Z\ldots\]
einander collinear verwandt sind. Hiernach liess ich die \Sp{erste} Erweiterung darin bestehen, dass statt der Collineation irgend eine andere Verwandtschaft gesetzt wurde; die \Sp{zweite} ergab sich dadurch, dass ich die Puncte nicht in einer Geraden, sondern in einer Ebene, oder im Raume überhaupt liegend annahm; bei der \Sp{dritten} endlich wurden die Puncte, nicht mehr paarweise, sondern zu dreien, oder zu vieren, u. s. w. zusammengenommen, und verlangt, dass die Systeme
\[\EqKey{or-eq-1371-beta}\text{(\(\beta\))}\quad XX_1X_2YY_1Y_2Z\ldots\text{ und }\text{(\(\beta_1\))}\quad X_1X_2XY_1Y_2YZ_1\ldots,\]
oder
\[\EqKey{or-eq-1371-gamma}\text{(\(\gamma\))}\quad XX_1X_2X_3Y\ldots\text{ und }\text{(\(\gamma_1\))}\quad X_1X_2X_3XY_1\ldots,\]
u. s. w. in einer geometrischen Verwandtschaft zu einander stehen. Dies führte zu dem Begriffe von Involutionen höherer Ordnung, zu einer ternären, quaternären, u. s. w. Involution, während die gewöhnliche eine binäre genannt wurde.

Die einfachste Verwandtschaft, welche zwischen Systemen von Puncten statt haben kann, ist die Gleichheit und Aehnlichkeit. Wurde diese zwischen den Systemen \Go{or-eq-1371-alpha}{(\(\alpha\))} und (\(\alpha_1\)), oder \Go{or-eq-1371-beta}{(\(\beta\))} und (\(\beta_1\)), u. s. w. vorausgesetzt, so bildeten die Puncte eine symmetrische Figur, und es wurde daher auch die damit entstandene Involution eine \NFolio{MB2}{386}symmetrische genannt. Indem ich hierauf eine mit dieser Figur in irgend einer anderen Verwandtschaft, etwa in Collineation, stehende construirte, waren auch die den \Go{or-eq-1371-alpha}{(\(\alpha\))} und (\(\alpha_1\)), oder \Go{or-eq-1371-beta}{(\(\beta\))} und (\(\beta_1\)), u. s. w. entsprechenden Systeme der neuen Figur einander collinear verwandt, die Involution selbst folglich eine collineare, d. i. eine auf der Verwandtschaft der Collineation beruhende. Zugleich aber war ich dadurch in den Stand gesetzt, aus den bekannten und höchst einfachen Eigenschaften einer symmetrischen Figur auf die zusammengesetzteren der collinearen Involution einen Schluss zu machen.

Wenn nun auch die solchergestalt erhaltenen Resultate in der Art, wie ich sie damals ausgedrückt habe, streng richtig sind, so gewährt doch dieses Verfahren nicht in jedem Falle ausreichende Sicherheit und man muss immer noch auf andere Weise die etwa möglichen Modificationen oder Verallgemeinerungen des Gefundenen zu ermitteln suchen, und dieses aus dem einfachen Grunde, weil man --- um die Verwandtschaft der Collineation als Beispiel beizubehalten --- durch Construction einer Figur, welche einer symmetrischen collinear ist, zwar immer eine collineare Involution erhält, nicht aber jede mögliche dieser Art auf solche Weise findet.

Dies zeigt sich schon bei der gewöhnlichen Involution von Puncten in einer Geraden. Denn sind die zwei Systeme \Go{or-eq-1371-alpha}{(\(\alpha\))} und (\(\alpha_1\)) einander gleich, so hat jedes der Paare \(X\) und \(X_1\), \(Y\) und \(Y_1\), u. s. w. denselben Mittelpunct, und wenn man zu dieser Figur eine ihr collineare construirt, so bilden in letzterer die entsprechenden Paare von Puncten eine Involution, von welcher die zwei Puncte, die jenem Mittelpuncte und dem unendlich entfernten Puncte der ersteren Figur entsprechen, die zwei Doppelpuncte sind. Niemals folglich gelangt man auf diesem Wege zu einer Involution, deren zwei Doppelpuncte imaginär sind.

In noch stärkerem Gerade\Sic{88} offenbart sich die Unzulänglichkeit des gedachten Verfahrens bei collinearen Involutionen höherer Ordnung zwischen Puncten, die in einer Geraden liegen. Denn man gewahrt bald, dass, wenn die zwei Systeme \Go{or-eq-1371-beta}{(\(\beta\))} und (\(\beta_1\)) von Puncten in einer Geraden einander gleich und ähnlich sein sollen, die drei Puncte jeder Ternion für sich zusammenfallen müssen, da zur Gleichheit und Aehnlichkeit der Figuren \(XX_1X_2\) und \(X_1X_2X\) die Gleichheit der Linien \(XX_1\), \(X_1X_2\) und \(X_1X\Sic{89}\) erfordert wird, mithin \(XX_1X_2\) ein gleichseitiges Dreieck sein muss, und folglich \(X\), \(X_1\), \(X_2\), ohne zu coïncidiren, nicht in einer Geraden liegen können. Fallen aber die drei Puncte einer jeden Ternion der Figur zusammen, so wird dasselbe auch bei jeder ihr collinearen Figur und damit auch bei der durch eine solche Figur dargestellten ternären Involution \NFolio{MB2}{387}der Fall sein. Und auf ähnliche Coïncidenzen würde man auch bei Involutionen von noch höherer Ordnung zu schliessen haben. So müssten z. B. bei einer quaternären Involution, wo nicht alle vier Puncte \(X\), \(X_1\), \(X_2\), \(X_3\), doch \(X_2\) mit \(X\), und \(X_3\) mit \(X_1\) zusammenfallen. Gleichwohl aber findet sich, wenn man zwei collineare Systeme von Puncten in einer Geraden, wie \Go{or-eq-1371-beta}{(\(\beta\))} und (\(\beta_1\)), oder wie \Go{or-eq-1371-gamma}{(\(\gamma\))} und (\(\gamma_1\)), u. s. w. unmittelbar zu construiren sucht, dass die drei Puncte jeder Ternion, oder die vier Puncte jeder Quaternion, u. s. w. auch ganz von einander verschieden sein können.

Im Nachfolgenden habe ich diese unmittelbaren Constructionen, als ersten Versuch zu einer Theorie der Involutionen höherer Ordnung, zusammengestellt. Auch habe ich sie am Schlusse noch auf die Ebene ausgedehnt, als wo sich die vorher collinearen Involutionen in cyklische, d. i. auf der Kreisverwandtschaft beruhende, Involutionen verwandeln.

\ShortRule
\SecKey{17-s1}§. 1. Von zwei einander collinear verwandten und in einer und derselben Geraden enthaltenen Systemen von Puncten entspreche dem unendlich entfernten Puncte \(U\) der Geraden, als einem Puncte des zweiten (ersten) Systems, der Punct \(M\) (\(N\)) im ersten (zweiten)\Fn{Die also definirten Puncte \(M\) und \(N\) könnte man füglich die \Sp{Brennpuncte} der beiden Systeme nennen, da bei einem Linsenglase eine Reihe in der Axe desselben enthaltener Objecte und die daraus entstehende gleichfalls in der Axe liegende Reihe von Bildern stets einander collinear sind (vergl. meine »Entwickelung der Lehre von dioptrischen Bildern mit Hülfe der Collineationsverwandtschaft« in den Berichten d. J. 1855 [Bd. IV der vorliegenden Ausgabe]), und weil die zwei Oerter des Bildes, wenn das Object auf der einen oder der anderen Seite der Linse unendlich entfernt liegt, die Brennpuncte der Linse genannt werden. --- Zudem hat das Wort »Brennpunct« in der Geometrie bereits das Bürgerrecht erhalten.}, und irgend anderen Puncten \(X\), \(Y\), \(\ldots\) des ersten Systems die Puncte \(X_1\), \(Y_1\), \(\ldots\) im zweiten. Hiernach, und weil die Collineationsverwandtschaft in der Gleichheit der Doppelschnittsverhältnisse zwischen den Puncten des einen und den entsprechenden des anderen Systems besteht, verhält sich
\[\frac{MX}{XU}:\frac{MY}{YU}=\frac{UX_1}{X_1N}:\frac{UY_1}{Y_1N},\]
d. i.
\[MX:MY=\frac{1}{X_1N}:\frac{1}{Y_1N},\] \NFolio{MB2}{388}und es ist daher das Product \(MX.NX_1\) von einem Paare entsprechender Puncte \(X\), \(X_1\) zum anderen constant. Wird diese constante Grösse mit \(b\) bezeichnet, so hat man
\[MX.NX_1=b,\]
und ebenso, wenn dem \(X_1\), als einem Puncte des ersten Systems, der Punct \(X_2\) im zweiten, dem \(X_2\), als einem Puncte des ersten, der Punct \(X_3\) im zweiten u. s. w. entspricht,
\[MX_1.NX_2=b,\quad MX_2.NX_3=b,\]
u. s. w.

Bei der binären Involution sollen nun den Puncten \(X\) und \(X_1\) des ersten Systems im zweiten \(X_1\) und \(X\) entsprechen, und es muss daher der nach den letzterhaltenen Gleichungen aus irgend einem Puncte \(X\) der Geraden abzuleitende Punct \(X_2\) mit \(X\) identisch sein. Ebenso muss bei der ternären Involution, wo den \(X\), \(X_1\), \(X_2\), die \(X_1\), \(X_2\), \(X\) entsprechen sollen, der aus \(X\) abzuleitende Punct \(X_3\) mit \(X\) coïncidiren; u. s. w.

Um diese Bedingungen weiter zu entwickeln, nehme man \(M\) zum Anfangspuncte der Geraden und setze die Abscissen
\[MN=a,\quad MX=x,\quad MX_1=x_1,\quad MX_2=x_2,\]
u. s. w.

Damit wird
\[NX_1=NM+MX_1=x_1-a,\quad NX_2=x_2-a,\quad\text{u. s. w.,}\]
und die vorigen Gleichungen verwandeln sich in
\[\EqKey{or-eq-1381-1}x(x_1-a)=b,\quad x_1(x_2-a)=b,\quad x_2(x_3-a)=b,\tag{1}\]
u. s. w.

Es folgt hieraus
\[x_1=a+\frac{b}{x},\quad x_2=a+\frac{b}{a+\frac{b}{x}},\quad x_3=a+\frac{b}{a+\frac{b}{a+\frac{b}{x}}},\quad\text{u. s. w.}\]
und die Bedingungen für die binäre, ternäre, u. s. w. Involution, welche nach dem Vorigen
\[x_2=x,\quad x_3=x,\quad\text{u. s. w.}\]
sind, werden hiernach beziehungsweise
\[\EqKey{or-eq-1382-2}x=a+\frac{b}{a+\frac{b}{x}},\quad x=a+\frac{b}{a+\frac{b}{a+\frac{b}{x}}},\quad\text{u. s. w.,}\tag{2}\]
unabhängig von einem bestimmten Werthe des \(x\).

\NFolio{MB2}{389}Die gesuchten Bedingungen sind folglich einerlei mit denen, unter welchen die Gleichungen \Go{or-eq-1382-2}{(2)} für jeden Werth von \(x\) Gültigkeit haben. Um diese von \(x\) freien Bedingungsgleichungen zu erhalten, bemerke man zuvörderst, dass jede der Gleichungen \Go{or-eq-1382-2}{(2)} als eine Folge aus
\[x=a+\frac{b}{x}\]
angesehen werden kann, und dass daher jede derselben, wenn sie nach \(x\) aufgelöst wird, dieselben zwei Werthe für \(x\) geben muss, welche aus der Gleichung
\[x^{2}-ax-b=0\]
folgen. Jede der Gleichungen \Go{or-eq-1382-2}{(2)} muss daher, nachdem ihre Bruchform weggeschafft worden, von der Form
\[\EqKey{or-eq-1383-2S}C(x^{2}-ax-b)=0\tag{2*}\]
sein, wo \(C\) eine von \(a\) und \(b\) abhängige Constante ist. Und da eine solche Gleichung unabhängig von \(x\) bestehen soll, so muss entweder \(C=0\), oder es müssen zugleich \(a=0\) und \(b=0\) sein. Letzteres aber anzunehmen, verbietet die Natur der Sache. Denn mit \(a=0\) und \(b=0\) wird \(xx_1=0\), d. i.
\[MX.MX_1=0,\]
und es würde daher für jeden Ort von \(X\), \(MX_1\) gleich \(0\) sein, d. h. allen Puncten der Geraden würde ein und derselbe Punct \(M\) entsprechen.

Die Gleichung \(C=0\) ist es demnach, welche die Bedingung der Involution ausdrückt. Sie wird erhalten, wenn man in \Go{or-eq-1383-2S}{(2*)} \(x=0\) setzt; und die Bedingungen für die binäre, ternäre, u. s. w. Involution werden sich daher ergeben, wenn man resp. in der ersten, zweiten, u. s. w. der Gleichungen \Go{or-eq-1382-2}{(2)} \(x\) annullirt. Diese Bedingungen sind folglich
\[\EqKey{or-eq-1384-3}a=0,\quad a+\frac{b}{a}=0,\quad a+\frac{b}{a+\frac{b}{a}}=0,\tag{3}\]
u. s. w.

\SecKey{17-s2}§. 2. Um aus diesen Gleichungen weitere Folgerungen ziehen zu können, müssen wir zuvor ihre Kettenbruchform beseitigen. Wir setzen zu dem Ende
\[a=B_2,\quad a+\frac{b}{a}=B_3,\quad a+\frac{b}{a+\frac{b}{a}}=B_4,\] \NFolio{MB2}{390}u. s. w. Damit wird
\[B_2=a,\quad B_3=a+\frac{b}{B_2},\quad B_4=a+\frac{b}{B_3},\quad\text{u. s. w.,}\]
oder, wenn man mittelst der \(B_2\), \(B_3\), \(\ldots\) die Grössen \(A_2\), \(A_3\), \(\ldots\) so bestimmt, dass
\[B_2=A_2,\quad B_3=\frac{A_3}{A_2},\quad B_4=\frac{A_4}{A_3},\quad\text{u. s. w.}\]
wird:
\[\EqKey{or-eq-1385-4}\left\{\begin{aligned}&A_4=aA_3+bA_2,&\quad&A_5=aA_4+bA_3,\\&A_2=a,&\quad&A_3=aA_2+b,\end{aligned}\right.\tag{4}\]
u. s. w.

Hiernach sind \(A_2\), \(A_3\), \(A_4\), u. s. w. ganze rationale Functionen von \(a\) und \(b\); nämlich
\[\begin{gathered}A_2=a,\quad A_3=a^{2}+b,\quad A_4=a^{3}+2ab,\\A_5=a^{4}+3a^{2}b+b^{2},\quad A_6=a^{5}+4a^{3}b+3ab^{2},\quad\text{u. s. w.}\end{gathered}\]
und allgemein
\[\EqKey{or-eq-1386-5}\begin{aligned}A_n=a^{n-1}+(n-2)a^{n-3}b&+\frac{(n-3)(n-4)}{2}a^{n-5}b^{2}\\&+\frac{(n-4)(n-5)(n-6)}{2.3}a^{n-7}b^{3}+\ldots\end{aligned}\tag{5}\]
bis zum ersten verschwindenden Gliede.

Zugleich erhellt schon aus der Form der Gleichungen \Go{or-eq-1385-4}{(4)}, dass keine zwei nächstfolgenden \(A\) eine ganze Function von \(a\) und \(b\) als Factor gemein haben. Die Bedingungen für die binäre, ternäre u. s. w. Involution, welche zufolge von \Go{or-eq-1384-3}{(3)} \(B_2=0\), \(B_3=0\), u. s. w. sind, können daher auch geschrieben werden: \(A_2=0\), \(A_3=0\), u. s. w., und sind somit, wie verlangt wurde, durch ganze Functionen von \(a\) und \(b\) ausgedrückt.

\Sp{Zusatz}. Aus der Natur der Involution geht unmittelbar hervor, dass eine binäre Involution zugleich als eine quaternäre, senäre, u. s. w. und überhaupt als eine Involution der \(2n\)ten Ordnung, --- dass eine ternäre zugleich als eine senäre, u. s. w. --- und überhaupt eine Involution der \(m\)ten Ordnung zugleich als eine Involution der \(mn\)ten Ordnung sich betrachten lässt. Hiernach müssen \(A_4\), \(A_6\), \(A_8\), \(\ldots\) durch \(A_2\) oder \(a\); \(A_6\), \(A_9\), \(\ldots\) durch \(A_3\) oder \(a^{2}+b\); und überhaupt \(A_{mn}\) durch \(A_m\) und durch \(A_n\) ohne Rest theilbar sein. Dies bestätigen auch die vorhin entwickelten Werthe von \(A_2\), u. s. w. Denn so ist z. B.
\[A_4=a^{3}+2ab=A_2(a^{2}+2b),\]
und daher
\[a^{2}+2b=0\] \NFolio{MB2}{391}die Bedingung für eine quaternäre Involution, die nicht zugleich eine binäre ist;
\[A_6=a^{5}+4a^{3}b+3ab^{2}=a(a^{2}+b)(a^{2}+3b)=A_2A_3(a^{2}+3b),\]
und somit
\[a^{2}+3b=0\]
die Bedingung für eine bloss senäre, nicht zugleich binäre, oder ternäre Involution.

Dasselbe folgt auch aus den durch Kettenbrüche ausgedrückten Bedingungen \(B_2=0\), u. s w. Denn mit \(B_2=a=0\) wird
\[B_3=a+\frac{b}{B_2}=\infty,\quad B_4=a+\frac{b}{B_3}=0,\quad B_5=a+\frac{b}{B_4}=\infty\]
u. s. w., so dass mit \(B_2\) gleichzeitig \(B_4\), \(B_6\), \(B_8\), \(\ldots\) gleich \(0\), dagegen \(B_3\), \(B_5\), \(B_7\), \(\ldots\) gleich \(\infty\) werden.

Mit
\[B_3=a+\frac{b}{a}=0\]
wird
\[\begin{gathered}B_4=a+\frac{b}{B_3}=\infty,\quad B_5=a+\frac{b}{B_4}=a,\\B_6=a+\frac{b}{B_5}=a+\frac{b}{a}=0,\quad B_7=a+\frac{b}{B_6}=\infty,\quad B_8=a,\end{gathered}\]
u. s. w., und daher überhaupt
\[B_{3n}=0,\quad B_{3n+1}=\infty,\quad B_{3n+2}=a.\]

Ebenso erhält man, \(B_4=0\) gesetzt,
\[B_{4n}=0,\quad B_{4n+1}=\infty,\quad B_{4n+2}=a,\quad B_{4n+3}=a+\frac{b}{a};\]
und es erhellt auf solche Weise, dass überhaupt, wenn von den Grössen \(B_2\), \(B_3\), \(\ldots\) erst \(B_m=0\) wird, auch alle \(B_{mn}\) und keine anderen \(B\) verschwinden; wie zu beweisen war.

\SecKey{17-s3}§. 3. Wir wollen jetzt mittelst der durch ganze Functionen ausgedrückten Bedingungen für die Involutionen der verschiedenen Ordnungen und mit Anwendung der Gleichung
\[MX.NX_1=b\]
die Involutionen selbst zu construiren suchen.

1) Bei der binären Involution ist die Bedingung: \(A_2=0\), d. i. \(a=MN=0\), also \(N\) identisch mit \(M\), und es ist daher, wie schon bekannt, für die zwei Puncte \(X\) und \(X_1\) jeder Binion das Product \(MX.MX_1\) von constanter Grösse, gleich \(b\). --- Dabei liegt der dem \(M\) zugehörige Punct im Unendlichen.

\NFolio{MB2}{392}2) Die Bedingung der ternären Involution ist
\[A_3=a^{2}+b=0,\]
also
\[b=-a^{2}=-MN^{2},\]
woraus
\[XM.NX_1=MN^{2}\text{ und }XM:MN=MN:NX_1\]
folgt. Aus einem Puncte \(X\) der drei Puncte einer Ternion findet man daher den nächstfolgenden \(X_1\), indem man die Figur \(MNX_1\) der Figur \(XMN\) ähnlich macht; ebenso aus \(X_1\) den dritten Punct \(X_2\) durch Construction einer Figur \(MNX_2\), welche der \(X_1MN\) ähnlich ist; und weil der aus \(X_2\) folgende Punct wieder \(X\) ist, so müssen nun die Figuren \(MNX\) und \(X_2MN\) (vergl. \Go{or-fig-MB2_392.1}{Fig. 1}) einander ähnlich sein.

\Figs{\OneFig{MB2_392.1}{1}}
Der Schluss von den Aehnlichkeiten
\[XMN\sim MNX_1\text{ und }X_1MN\sim MNX_2\]
auf
\[X_2MN\sim MNX\]
erhellt übrigens auch unmittelbar. Denn statt der zweiten Aehnlichkeit kann man schreiben:
\[MNX_1\sim NX_2M,\]
woraus, in Verbindung mit der ersten Aehnlichkeit,
\[XMN\sim NX_2M\]
folgt; letztere aber ist mit der dritten identisch.

Man bemerke nur noch, dass zu \(M\), als einem Puncte einer Ternion, als zweiter der unendlich entfernte \(U\), und als dritter \(N\) gehört.

3) Für die quaternäre Involution, welche nicht zugleich eine binäre ist, hat man
\[a^{2}+2b=0,\]
folglich
\[XM.NX_1=-b=\frac{1}{2}a^{2}=\frac{1}{2}MN^{2}=MN.LN,\]
wenn \(L\) den Mittelpunct von \(MN\) bezeichnet. Mithin verhält sich
\[XM:MN=LN:NX_1.\]
Man mache daher
\[LNX_1\sim XMN,\tag{\emph{a}}\] \NFolio{MB2}{393}und auf gleiche Art
\[\text{(\emph{b})}\quad LNX_2\sim X_1MN,\qquad\text{(\emph{c})}\quad LNX_3\sim X_2MN,\]
so sind die drei mit \(X\) zu einer Quaternion gehörigen Puncte \(X_1\), \(X_2\), \(X_3\) gefunden, und es muss rückwärts
\[LNX\sim X_3MN\]
sein.

Auch hier lässt sich der Schluss von den drei ersten Aehnlichkeiten auf die vierte, oder die Coïncidenz von \(X_4\) mit \(X\), wenn man noch
\[LNX_4\sim X_3MN\tag{\emph{d}}\]
macht, leicht für sich darthun. Denn aus (\emph{a}) oder
\[LN:NX_1=XM:MN\]
folgt
\[MN:NX_1=XM:(LN=ML)\]
d. i.
\[MNX_1\sim XML,\]
und hieraus in Verbindung mit (\emph{b}),
\[LNX_2\sim LXM;\tag{\emph{e}}\]
und ebenso muss aus (\emph{c}) und (\emph{d}) folgen
\[LNX_4\sim LX_2M\text{ oder }LN:LX_2=LX_4:LM,\]
d. i.
\[LNX_2\sim LX_4M.\]
Hieraus aber und aus (\emph{e}) erhellt die zu beweisende Coïncidenz von selbst.

Für \(M\), als ersten Punct einer Quaternion, ist \(U\) der zweite, \(N\) der dritte und \(L\) der vierte.

4) Aehnlicher Weise kann man nun auch bei den noch höheren Involutionen zu Werke gehen. Für die quinäre, um auch dieser noch mit Wenigem zu gedenken, war die Bedingungsgleichung
\[a^{4}+3a^{2}b+b^{2}=0,\]
folglich
\[b=\lambda a^{2},\]
wo
\[\lambda=\frac{1}{2}(-3\pm\sqrt{5})\]
ist, und
\[XM.NX_1=-\lambda.MN^{2}=MN.LN,\]
wenn man mit einem der beiden Werthe von \(\lambda\)
\[NL=\lambda.MN\] \NFolio{MB2}{394}macht. Hieraus folgt, wie vorhin,
\[LNX_1\sim XMN,\quad\ldots,\quad LNX_4\sim X_3MN,\]
und hieraus rückwärts
\[LNX\sim X_4MN.\]
Dass dabei, wegen des doppelten Werthes von \(\lambda\), aus jedem Puncte \(X\) zwei verschiedene Quinionen hervorgehen, bedarf keiner Erinnerung.

\SecKey{17-s4}§. 4. Um aus den gegebenen Puncten \(M\), \(N\) und \(X\) die Puncte \(X_1\), \(X_2\), \(\ldots\) zu finden, kann man sich auch der Berechnung ihrer Abscissen \(x_1\), \(x_2\), \(\ldots\) aus den Abscissen \(a\) und \(x\) von \(N\) und \(X\), in Bezug auf \(M\) als Anfangspunct, bedienen.

Nach den Formeln \Go{or-eq-1381-1}{(1)}, und wenn man der Einfachheit willen
\[MN=a=1\]
setzt, ist
\[x_1=1+\frac{b}{x},\]
und damit für die ternäre Involution, wo
\[b=-a^{2}=-1\]
ist,
\[x_1=1-\frac{1}{x},\quad x_2=1-\frac{1}{x_1}=\frac{1}{1-x},\quad x_3=1-\frac{1}{x_2}=x,\]
wie gehörig. --- In \Go{or-fig-MB2_392.1}{Figur 1} ist beispielsweise genommen
\[x=-\frac{3}{2},\]
und damit
\[x_1=\frac{5}{3},\quad x_2=\frac{2}{5}.\]

Bei der quaternären Involution, die nicht zugleich eine binäre ist, hat man
\[b=-\frac{1}{2},\]
und daher
\[\begin{gathered}x_1=1-\frac{1}{2x},\quad x_2=1-\frac{1}{2x_1}=\frac{1-x}{1-2x},\\x_3=1-\frac{1}{2x_2}=\frac{1}{2-2x},\end{gathered}\]
und hiermit
\[x_4=1-\frac{1}{2x_3}=x.\]

Bei der senären Involution, die nicht zugleich eine binäre oder eine ternäre ist, findet sich
\[b=-\frac{1}{3},\] \NFolio{MB2}{395}wodurch
\[\begin{aligned}&x_1=1-\frac{1}{3x},&\quad&x_2=\frac{1-2x}{1-3x},&\quad&x_3=\frac{2-3x}{3-6x},\\&x_4=\frac{1-x}{2-3x},&\quad&x_5=\frac{1}{3-3x},&\quad&x_6=x\end{aligned}\]
wird. --- Für \(x=0\) sind diese Werthe von \(x_1\), \(x_2\), \(\ldots\) gleich \(\infty\), \(1\), \(\frac{2}{3}\), \(\frac{1}{2}\), \(\frac{1}{3}\) und \(0\).

Zu denselben Ergebnissen kann man auch dadurch gelangen, dass man zuerst die allgemeinen durch \(a\), \(b\) und \(x\) ausgedrückten Werthe von \(x_1\), \(x_2\), \(\ldots\) entwickelt und hierauf dem \(b\) den speciellen Werth gibt, der ihm für die jedesmalige Ordnungszahl der Involution zukommt.

Nach \Go{or-eq-1381-1}{(1)} und \Go{or-eq-1385-4}{(4)} ist
\[\begin{gathered}x_1=\frac{b}{x}+a=\frac{b+A_2x}{x},\\x_2=\frac{b}{x_1}+a=\frac{bx}{b+A_2x}+a=\frac{ab+(aA_2+b)x}{b+A_2x}=\frac{A_2b+A_3x}{b+A_2x},\end{gathered}\]
und ebenso
\[x_3=\frac{A_3b+A_4x}{A_2b+A_3x},\quad x_4=\frac{A_4b+A_5x}{A_3b+A_4x},\quad\text{u. s. w.,}\]
oder wenn man für \(A_2\), \(A_3\), \(\ldots\) ihre durch \(a\) und \(b\) ausgedrückten Werthe substituirt und wiederum \(a=1\) sein lässt,
\[\begin{gathered}x_1=\frac{b+x}{x},\quad x_2=\frac{b+(1+b)x}{b+x},\\x_3=\frac{(1+b)b+(1+2b)x}{b+(1+b)x},\quad\text{u. s. w.,}\end{gathered}\]
worin nun bei der ternären, quaternären, u. s. w. Involution \(b\) resp. gleich \(-1\), \(-\frac{1}{2}\), u. s. w. zu setzen ist.

\SecKey{17-s5}§. 5. Die bisher behandelte Aufgabe lässt sich noch auf eine andere mehr geometrische Art lösen, wodurch zugleich in Verbindung mit dem Vorigen einige merkwürdige trigonometrische Relationen hervorgehen werden. --- Indem wir die Buchstaben \(M\), \(N\), \(U\), \(X\), \(X_1\), \(\ldots\) in der vorigen Bedeutung beibehalten, sei \(L\) der dem \(N\), als einem Puncte des ersten Systems, entsprechende Punct im zweiten. Alsdann sind bei einer Involution der \(n\)ten Ordnung die Punctreihen
\[MUNXX_1\ldots X_{n-2}X_{n-1}\text{ und }UNLX_1X_2\ldots X_{n-1}X\]
collinear, also auch, wenn man die von einem ausserhalb der Geraden gelegenen Puncte \(C\) nach \(M\), \(N\), \(U\), \(L\), \(X\), \(X_1\), \(\ldots\), \(X_{n-1}\) zu \NFolio{MB2}{396}ziehenden Geraden (vergl. \Go{or-fig-MB2_396.2}{Fig. 2}) mit \(m\), \(n\), \(u\), \(l\), \(s\), \(s_1\), \(\ldots\), \(s_{n-1}\) bezeichnet, die Strahlenbüschel
\[munss_1\ldots s_{n-2}s_{n-1}\text{ und }unls_1s_2\ldots s_{n-1}s\]
collinear.

\Figs{\OneFig{MB2_396.2}{2}}
Sei nun \(C\) ein Punct einer den Abschnitt \(MN\) rechtwinklig in \(O\) halbirenden Geraden, und werde er darin so bestimmt, dass
\[LC=NL\]
ist, wozu vorausgesetzt wird, dass \(LN^{2}>OL^{2}\). Wir haben hier zunächst die Winkelgleichheit
\[CMN=LNC=NCL,\]
d. i.
\[m^{\wedge}u=u^{\wedge}n=n^{\wedge}l.\]
Bezeichnen wir daher diesen Winkel mit \(\alpha\), so werden durch eine Drehung gleich \(\alpha\) des ersten Büschels um \(C\) seine drei ersten Strahlen \(m\), \(u\), \(n\) mit den drei ersten \(u\), \(n\), \(l\) des zweiten zur Coïncidenz gebracht. Wegen der Collineation beider Büschel werden dann aber auch die übrigen Strahlen \(s\), \(s_1\), \(\ldots\), \(s_{n-1}\) des ersten mit den übrigen \(s_1\), \(s_2\), \(\ldots\), \(s_{n-1}\), \(s\) des zweiten zusammenfallen, und es wird folglich nach \(n\) Drehungen um \(C\), deren jede gleich \(\alpha\), jeder Strahl mit seiner anfänglichen Lage, wenn auch nach einer der anfänglichen entgegengesetzten Richtung, coïncidiren. Es folgt hieraus \(\alpha\) gleich dem \(n\)ten Theile von \(180^{\circ}\), oder allgemeiner von \(p.180^{\circ}\), wo \(p\) jede ganze Zahl, mit Ausnahme von \(n\) und der Vielfachen von \(n\), sein kann, und wo \(p\) gegen \(n\) eine Primzahl sein muss, wenn die Involution nicht noch von einer niedrigeren Ordnung als der \(n\)ten sein soll.

Sind daher die Puncte \(M\) und \(N\) gegeben, so bestimme man in einem die \(MN\) halbirenden Perpendikel den Punct \(C\) dadurch, dass man den Winkel
\[CMN=\frac{p}{n}\cdot180^{\circ}\] \NFolio{MB2}{397}gleich dem halben Centriwinkel eines regulären \(n\)-Ecks macht, und man wird zu einem beliebigen Puncte \(X\) der Geraden \(MN\) die \(n-1\) übrigen \(X_1\), \(X_2\), \(\ldots\) finden, indem man jeden der Winkel \(XCX_1\), \(X_1CX_2\), u. s. w. gleich \(CMN\) auch dem Sinne nach macht. --- \emph{Die \(n\) Puncte \(X\), \(X_1\), \(\ldots\) sind demnach die von \(C\) aus auf \(MN\) projicirten Ecken eines regulären \(2n\)-Ecks, dessen Mittelpunct \(C\) ist.}

\SecKey{17-s6}§. 6. Es ist nicht schwer darzuthun, dass die eben gezeigte Construction zu denselben Puncten \(X_1\), \(X_2\), \(\ldots\) führt, welche wir durch das in \Go{or-17-s3}{§. 3} mitgetheilte Verfahren aus einem gegebenen \(X\) erhalten hatten. --- Weil den Puncten \(X\), \(M\), \(N\), \(U\) der einen Reihe in der anderen die Puncte \(X_1\), \(U\), \(L\), \(N\) entsprechen, so verhält sich
\[\frac{XM}{MN}:\frac{XU}{UN}=\frac{X_1U}{UL}:\frac{X_1N}{NL},\]
d. i.
\[XM:MN=LN:NX_1,\]
wegen der unendlichen Entfernung des \(U\). Ferner ist
\[CN=\frac{1}{2}MN\sec\alpha,\quad LN=\frac{1}{2}CN\sec\alpha=\frac{1}{4}MN\sec\alpha^{2},\]
und daher
\[MX.NX_1=-MN.LN=-\frac{1}{4}MN^{2}\sec\alpha^{2}=-\frac{1}{4}a^{2}\sec\alpha^{2}.\]
Es bleibt mithin (\Go{or-17-s1}{§. 1}) nur noch zu zeigen, dass diese Grösse gleich dem durch die Gleichung \(A_n=0\) (\Go{or-17-s2}{§. 2}) bestimmten \(b\) ist, dass also der Gleichung
\[1-(n-2)\frac{\sec\alpha^{2}}{4}+\frac{(n-3)(n-4)}{1.2}\cdot\frac{\sec\alpha^{4}}{4^{2}}-\ldots=0\]
Genüge geschieht, wenn
\[\alpha=\frac{p}{n}\cdot180^{\circ}\]
gesetzt wird, wo \(p\) jede ganze Zahl mit Ausnahme der Vielfachen von \(n\) sein kann; oder, was dasselbe sagt: dass die Kettenbrüche \(B_3\), \(B_4\), \(\ldots\) null werden, wenn man in ihnen \(b\) durch \(\alpha\) ausdrückt und \(\alpha\) resp. gleich
\[\frac{p}{3}\cdot180^{\circ},\quad\frac{p}{4}\cdot180^{\circ},\]
u. s. w. setzt. Dieses letztere aber lässt sich folgendergestalt beweisen.

Man hat
\[\begin{gathered}2\sin\alpha\cos\alpha=\sin2\alpha,\quad2\sin2\alpha\cos\alpha=\sin3\alpha+\sin\alpha,\\2\sin3\alpha\cos\alpha=\sin4\alpha+\sin2\alpha,\quad\text{u. s. w.;}\end{gathered}\] \NFolio{MB2}{398}folglich
\[\begin{gathered}2\cos\alpha=\frac{\sin2\alpha}{\sin\alpha},\quad2\cos\alpha=\frac{\sin3\alpha}{\sin2\alpha}+\frac{\sin\alpha}{\sin2\alpha},\\2\cos\alpha=\frac{\sin4\alpha}{\sin3\alpha}+\frac{\sin2\alpha}{\sin3\alpha},\quad\text{u. s. w.,}\end{gathered}\]
und daher
\[\begin{aligned}\frac{\sin3\alpha}{\sin2\alpha}&=2\cos\alpha-\frac{1}{2\cos\alpha},\\\frac{\sin4\alpha}{\sin3\alpha}&=2\cos\alpha-\frac{1}{2\cos\alpha-\frac{1}{2\cos\alpha}},\\\frac{\sin5\alpha}{\sin4\alpha}&=2\cos\alpha-\frac{1}{2\cos\alpha-\frac{1}{2\cos\alpha-\frac{1}{2\cos\alpha}}},\end{aligned}\]
u. s. w., wofür man auch, indem man
\[2\cos\alpha=1:c\]
setzt, schreiben kann
\[\begin{gathered}\frac{\sin3\alpha}{2\sin2\alpha\cos\alpha}=1-c^{2},\quad\frac{\sin4\alpha}{2\sin3\alpha\cos\alpha}=1-\frac{c^{2}}{1-c^{2}},\\\frac{\sin5\alpha}{2\sin4\alpha\cos\alpha}=1-\frac{c^{2}}{1-\frac{c^{2}}{1-c^{2}}},\end{gathered}\]
u. s. w.

Nun kommt, wenn man in den mit \(B_3\), \(B_4\), \(\ldots\) in \Go{or-17-s2}{§. 2} bezeichneten Kettenbrüchen
\[b=-\frac{1}{4}a^{2}\sec\alpha^{2}=-a^{2}c^{2}\]
setzt,
\[\begin{gathered}B_3=a(1-c^{2}),\quad B_4=a\left(1-\frac{c^{2}}{1-c^{2}}\right),\\B_5=a\left(1-\frac{c^{2}}{1-\frac{c^{2}}{1-c^{2}}}\right),\end{gathered}\]
u. s. w., d. i. nach dem eben Entwickelten
\[B_3=\frac{a\sin3\alpha}{2\sin2\alpha\cos\alpha},\quad B_4=\frac{a\sin4\alpha}{2\sin3\alpha\cos\alpha},\quad B_5=\frac{a\sin5\alpha}{2\sin4\alpha\cos\alpha},\]
u. s. w.

Dass aber diese Ausdrücke für \(B_3\), \(B_4\), \(\ldots\) die vorhin an sie gemachte Forderung erfüllen, sieht man auf den ersten Blick.

\NFolio{MB2}{399}\Sp{Zusätze}. \emph{a}) Verbindet man mit diesen Werthen von \(B_3\), \(\ldots\) die Gleichungen (\Go{or-17-s2}{§. 2})
\[A_2=B_2=a,\quad A_3=A_2B_3,\quad A_4=A_3B_4,\quad\text{u. s. w.,}\]
so findet sich
\[A_3=\frac{a^{2}\sin3\alpha}{4\sin\alpha\cos\alpha^{2}},\quad A_4=\frac{a^{3}\sin4\alpha}{8\sin\alpha\cos\alpha^{3}},\quad\text{u. s. w.,}\]
und allgemein
\[A_n=\frac{a^{n-1}\sin n\alpha}{2^{n-1}\sin\alpha\cos\alpha^{n-1}}.\]

Wird dieser Werth von \(A_n\) in \Go{or-eq-1386-5}{(4)}\Sic{90} substituirt und zugleich \(-\frac{1}{4}a^{2}\sec\alpha^{2}\) statt \(b\) darin gesetzt, so kommt die vielleicht noch nicht gegebene Reihenentwickelung:
\[\begin{aligned}\sin n\alpha=\sin\alpha&[(2\cos\alpha)^{n-1}-(n-2)(2\cos\alpha)^{n-3}+\\&+\frac{(n-3)(n-4)}{2}(2\cos\alpha)^{n-5}-\frac{(n-4)(n-5)(n-6)}{2.3}(2\cos\alpha)^{n-7}\\&+\text{u. s. w. bis zum ersten verschwindenden Gliede}].\end{aligned}\]

\emph{b}) Ist \(\alpha\) irgend ein constanter und \(\varphi\) ein veränderlicher Winkel, so ist die Function
\[\sin(\alpha+\varphi):\sin\varphi=\sin\alpha\operatorname{cotg}\varphi+\cos\alpha\]
periodischer Natur. Es wird daher auch die Reihe, welche entsteht, wenn man \(\varphi\) nach und nach gleich \(\alpha\), \(2\alpha\), \(3\alpha\), \(\ldots\) setzt, also die Reihe
\[\frac{\sin2\alpha}{\sin\alpha},\quad\frac{\sin3\alpha}{\sin2\alpha},\quad\frac{\sin4\alpha}{\sin3\alpha},\quad\text{u. s. w.}\]
eine periodische wenigstens insofern sein, als die späteren Glieder, wenn auch nicht mit den früheren identisch, doch immer wieder in deren Nähe fallen.

Mithin werden auch die Kettenbrüche
\[k,\quad k-\frac{1}{k},\quad k-\frac{1}{k-\frac{1}{k}},\quad\text{u. s. w.}\]
solch eine periodische Reihe bilden, wenn
\[k=2\cos\alpha\]
gesetzt werden kann, d. h. wenn \(k\) zwischen \(2\) und \(-2\) fällt, indem dann die Kettenbrüche resp. gleich
\[\sin2\alpha:\sin\alpha,\quad\sin3\alpha:\sin2\alpha,\quad\text{u. s. w.}\] \NFolio{MB2}{400}werden. In diesem Falle ist der Werth des Kettenbruches
\[k-\frac{1}{k-\ldots},\]
wenn er ohne Ende fortgesetzt wird, imaginär. Denn heisst dieser Werth \(x\), so wird
\[x=k-\frac{1}{x},\]
folglich
\[x^{2}-kx+1=0,\]
d. i.
\[x^{2}-2\cos\alpha.x+1=0.\]

Ist \(k\) absolut grösser als \(2\), so nähern sich die Kettenbrüche, je weiter sie fortgesetzt werden, immer mehr und ohne Grenzen der absolut grösseren der zwei dann reellen Wurzeln der Gleichung
\[x^{2}-kx+1=0.\]

\ShortRule
\Head{\HeadMark{17-h1422}{Involutionen höherer Ordnung in einer Ebene}Involutionen höherer Ordnung in einer Ebene.}
\SecKey{17-s7}§. 7. Der in \Go{or-17-s3}{§. 3} bei der Construction einer ternären Involution gemachte Schluss von den Aehnlichkeiten
\[XMN\sim MNX_1\text{ und }X_1MN\sim MNX_2\]
auf die Aehnlichkeit
\[X_2MN\sim MNX\]
besteht offenbar auch dann noch, wenn \(X\), \(X_1\), \(X_2\) nicht mehr, wie dort, mit \(M\) und \(N\) in einer Geraden liegen, und wenn daher die Figuren \(XMN\), u. s. w. wirkliche Dreiecke sind. Lassen wir dabei, der Einfachheit willen, sämmtliche Puncte in einer Ebene enthalten sein und construiren hierin die in den Formeln genannten Dreiecke nach einerlei Sinne, so wird der Punct \(X_3\), welcher ebenso aus \(X_2\) abgeleitet wird, wie es \(X_1\) aus \(X\), und \(X_2\) aus \(X_1\) war, mit \(X\) coïncidiren.

Gleicherweise hat die in \Go{or-17-s3}{§. 3} für die quaternäre Involution bewiesene Coïncidenz von \(X_4\) mit \(X\) auch dann noch statt, wenn die Puncte \(X\), \(X_1\), \(\ldots\) mit \(M\), \(L\), \(N\) nicht mehr in einer Geraden, sondern in einer durch \(MN\) gelegten Ebene liegen, und darin je zwei nach den Formeln (\emph{a}), (\emph{b}), (\emph{c}), (\emph{d}) einander ähnlich sein sollende Dreiecke auch einerlei Sinn haben. Denn macht man nach willkürlicher Annahme des \(X\) das Dreieck \(LNX_1\sim XMN\), wobei das \NFolio{MB2}{401}Zeichen \(\sim\) nächst der Aehnlichkeit auch noch den gleichen Sinn beider Dreiecke hier und im Folgenden bedeuten soll, so ist
\[LN:NX_1=ML:NX_1=XM:MN,\]
und der Winkel \(LNX_1=XMN\), also auch \(MNX_1=XML\), folglich das Dreieck \(MNX_1\sim XML\); folglich, wie dort
\[LNX_2\sim LXM,\tag{\emph{e}}\]
und ebenso
\[LNX_4\sim LX_2M,\tag{\emph{f}}\]
woraus gleichfalls wie dort auf
\[LX_4M\sim LNX_2\tag{\emph{g}}\]
geschlossen werden kann, indem nächst der schon dort bemerkten aus (\emph{f}) fliessenden Proportion die Winkel an \(L\) in (\emph{g}) die Winkel an \(L\) in (\emph{f}) zu \(180^{\circ}\) ergänzen.

Es lässt sich nun erwarten, dass ebenso auch die analogen Constructionen für noch höhere Ordnungen von Involutionen von der Geraden auf die Ebene übertragen werden können, so dass überhaupt, wenn man in einer Geraden \(MN\) den Abschnitt \(LN\)
\[=\frac{1}{4}MN\sec\alpha^{2}\]
macht, wo
\[\alpha=\frac{p}{n}.180^{\circ}\]
(\Go{or-17-s6}{§§. 6} und \Go{or-17-s5}{5}), und wenn man hierauf in einer durch \(MN\) gelegten Ebene, von einem beliebigen Puncte \(X\) derselben ausgehend, die Puncte \(X_1\), \(X_2\), \(\ldots\) \(X_{n-1}\), \(X_n\) nach den Formeln
\[LNX_1\sim XMN,\quad LNX_2\sim X_1MN,\quad\ldots,\quad LNX_n\sim X_{n-1}MN\]
bestimmt, dass dann \(X_n\) mit \(X\) zusammenfallen wird.

In der That lässt sich die Statthaftigkeit einer solchen Uebertragung des für die Gerade erwiesenen Satzes auf die Ebene ganz leicht mit Hülfe des Imaginären darthun. Denn denkt man sich \(X\), \(X_1\), \(\ldots\) zuerst in der Geraden \(LMN\) selbst liegend und gibt dem beliebig zu bestimmenden Verhältnisse \(MX:MN\) einen imaginären Werth, setzt also
\[MX:MN=\varrho(\cos\varphi+\sqrt{-1}\sin\varphi),\tag{\emph{i}}\]
so werden auch alle übrigen aus ihm und der gegenseitigen Lage von \(M\), \(N\) und \(L\) ableitbaren Verhältnisse \(NL:NX_1\), \(MX_1:MN\), u. s. w. imaginär, und man kann \(X\), \(X_1\), \(\ldots\) als reelle Puncte in einer durch \(MN\) gelegten Ebene construiren. Nach (\emph{i}) ist nämlich \(X\) ein Punct der Ebene, dessen Abstand von \(M\) gleich \(\varrho.MN\) ist, und dessen Abstandslinie \(MX\) mit \(MN\) einen Winkel gleich \(\varphi\) macht. \NFolio{MB2}{402}Wegen der Gleichheit der Verhältnisse \(MX:MN\) und \(NL:NX\Sic{91}\) ist aber auch letzteres gleich
\[\varrho(\cos\varphi+\sqrt{-1}\sin\varphi),\]
und daher \(X_1\) ein in der Ebene also liegender Punct, dass
\[NL=\varrho.NX_1\text{ und }X_1NL=\varphi.\]
Mithin sind die Dreiecke \(XMN\) und \(LNX_1\) einander ähnlich und von einerlei Sinn. Und ebenso wird dasselbe für die Paare von Dreiecken \(X_1MN\) und \(LNX_2\), u. s. w. aus den Proportionen
\[MX_1:MN=NL:NX_2,\]
u. s. w. geschlossen. Folglich u. s. w.

\SecKey{17-s8}§. 8. Nach \Go{or-17-s5}{§. 5} stehen die in einer Geraden begriffenen Puncte \(M\), \(N\), \(L\), \(X\), \(X_1\), \(\ldots\) \(X_{n-1}\) in einer solchen Beziehung zu einander, dass mit Hinzunahme des unendlich entfernten Punctes \(U\) der Geraden die zwei Systeme
\[\EqKey{or-eq-1427-alpha}\text{(\(\alpha\))}\quad MUNXX_1\ldots X_{n-2}X_{n-1}\text{ und }\text{(\(\alpha_1\))}\quad ULN\Sic{92}X_1X_2\ldots X_{n-1}X\]
einander collinear sind. Wenn dagegen die Puncte \(X\), \(X_1\), \(\ldots\) \(X_{n-1}\) auf die eben besagte Weise in einer durch die Gerade \(LMN\) gelegten Ebene bestimmt werden, so sind, wie man bald wahrnimmt, dieselben zwei Systeme einander kreisverwandt.

Denn sind von zwei kreisverwandten Systemen von Puncten, deren jedes in einer Ebene enthalten ist, \(A\), \(A'\) und \(B\), \(B'\) zwei Paare einander entsprechender Puncte, und \(M\), \(N'\) die Centralpuncte der zwei Ebenen (d. h. die zwei Puncte, von denen jeder allen unendlich entfernten Puncten der jedesmal anderen Ebene entspricht), so sind nach \Go{or-11-s9}{§. 9} meiner Abhandlung »Die Theorie der Kreisverwandtschaft«\Fn{Vergl. p. 257 des vorliegenden Bandes.} die zwei Dreiecke \(MAB\) und \(N'B'A'\) einander ähnlich und gleichnamigen Sinnes; wonach man, nach willkürlicher Annahme von \(M\), \(N'\), \(A\) und \(A'\), und nach willkürlicher Festsetzung des positiven Sinnes in jeder der beiden Ebenen, für jeden Punct \(B\) der einen den entsprechenden \(B'\) in der anderen sogleich finden und damit, wenn das System in der ersteren Ebene gegeben ist, ein ihm kreisverwandtes in der letzteren construiren kann.

Nun wird gegenwärtig in einer und derselben Ebene für jeden Punct \(X\) des Systems \Go{or-eq-1427-alpha}{(\(\alpha\))} der entsprechende \(X_1\) des (\(\alpha_1\)) dadurch bestimmt, dass man ein dem Dreiecke \(MNX\) ähnliches und mit ihm einerlei Sinn habendes Dreieck \(NX_1L\) construirt. Und auf gleiche Weise wird aus \(X_1\), als einem Puncte des Systems \Go{or-eq-1427-alpha}{(\(\alpha\))}, der Punct \(X_2\) \NFolio{MB2}{403}in (\(\alpha_1\)), u. s. w. erhalten. Mithin bilden \(X\), \(X_1\), \(\ldots\) und \(X_1\), \(X_2\), \(\ldots\) zwei kreisverwandte Systeme, von denen \(M\) und \(N\) die Centralpuncte sind, und wobei dem \(N\), als einem Puncte des ersteren Systems, der Punct \(L\) im letzteren entspricht.

Wir ziehen hieraus den für unsere Theorie wichtigen Schluss, \emph{dass, wenn man, von einem oder mehreren willkürlichen Puncten \(X\), \(Y\), \(Z\), \(\ldots\) der Ebene ausgehend, zu jedem von ihnen (mittelst \(M\), \(N\) und \(L\)) die ihm zugehörigen \(n-1\) Puncte bestimmt, das System aller dieser Puncte in einer auf der Kreisverwandtschaft beruhenden oder cyklischen Involution der \(n\)ten Ordnung zusammengehörig ist.}

\SecKey{17-s9}§. 9. Soll der Punct \(X\) der Ebene sich selbst entsprechen, so müssen die Dreiecke \(MNX\) und \(NXL\) einander ähnlich sein und einerlei Sinn haben; es muss folglich der Winkel \(NMX\) gleich \(XNL=XNM\), folglich \(MX=NX\), also auch \(NL=LX\) sein, und es ist daher \(X\) mit dem in \Go{or-17-s5}{§. 5} bestimmten Puncte \(C\) identisch.

\emph{Es gibt demnach einen, oder vielmehr zwei Puncte \(C\) und \(D\), deren jeder sich selbst derart entspricht, dass alle \(n-1\) übrigen aus \(C\) oder \(D\) abzuleitenden Puncte resp. mit \(C\) oder \(D\) zusammenfallen.} Sie sind die Durchschnitte einer die Linie \(MN\) rechtwinklig halbirenden Geraden mit einem Kreise, dessen Mittelpunct \(L\) und dessen Halbmesser \(LN\) ist (vergl. \Go{or-fig-MB2_403.3}{Fig. 3}), oder, was dasselbe sagt: \emph{es ist \(MCND\) ein Rhombus, dessen Winkel}
\[DMC=CND=2\alpha\]
(\Go{or-17-s5}{§. 5}) \emph{gleich dem Centriwinkel, und}
\[MCN=NDM\]
\emph{gleich dem Polygonwinkel eines regulären \(n\)-Ecks sind.}

\Figs{\OneFig{MB2_403.3}{3}}
\SecKey{17-s10}§. 10. Weil jeder der beiden Puncte \(C\) und \(D\) sich selbst entspricht, so ist nach dem in \Go{or-17-s8}{§. 8} aus meiner Abhandlung über die Kreisverwandtschaft citirten Satze das Dreieck
\[MCX\sim NX_1C\text{ und }MDX\sim NX_1D,\]
und es verhält sich daher
\[MC:CX=NX_1:X_1C\text{ und }MD:DX=NX_1:X_1D,\]
folglich
\[CX:DX=CX_1:DX_1,\] \NFolio{MB2}{404}und auf gleiche Weise
\[CX_1:DX_1=CX_2:DX_2,\]
u. s. w. \emph{Mithin liegen die zusammengehörigen \(n\) Puncte \(X\), \(X_1\), \(\ldots\) in einem Kreise, welcher die Linie \(CD\) rechtwinklig und harmonisch --- es sei in \(A\) und \(B\) --- schneidet, und von welchem daher \(AB\) ein Durchmesser ist} (vergl. \Go{or-fig-MB2_403.3}{Fig. 3}). Dabei bemerke man noch, dass von den verschiedenen Kreisen, welche aus verschieden angenommenen Orten von \(X\) hervorgehen, und zu denen auch die Gerade \(MN\) selbst gehört, --- dass von allen diesen Kreisen, weil ein Durchmesser eines jeden die \(CD\) harmonisch theilt, keine zwei einander schneiden, dass daher jeder von ihnen ganz auf der einen, oder der anderen Seite von \(MN\) liegt und hiernach entweder den Punct \(C\), oder den Punct \(D\) einschliesst.

\SecKey{17-s11}§. 11. Aus der Aehnlichkeit und dem gleichen Sinn der Dreiecke \(MCX\) und \(NX_1C\), sowie der Dreiecke \(MDX\) und \(NX_1D\) folgen noch die Winkelgleichungen:
\[MXC=NCX_1\text{ und }MXD=NDX_1;\]
mithin auch
\[MXD-MXC=NDX_1-NCX_1=NDX_1+X_1CN.\tag{\emph{a}}\]
Es ist aber
\[MXD-MXC=CXD,\]
und
\[NDX_1+DX_1C+X_1CN+CND=0.\]
Damit verwandelt sich (\emph{a}) in
\[CXD=-DX_1C-CND\]
oder
\[CX_1D-CXD=CND=2\alpha,\]
wofür man auch wegen
\[CX_1D+X_1DX+DXC+XCX_1=0\]
schreiben kann
\[X_1CX-X_1DX=2\alpha.\tag{\emph{b}}\]

Denken wir uns jetzt zu der eben betrachteten Figur, welche \(f\) heisse, eine ihr kreisverwandte \(f'\) hinzu, in welcher die den \(A\), \(B\), \(C\), \(D\) entsprechenden Puncte \(A'\), \(B'\), \(C'\), \(D'\) gleichfalls in einer Geraden liegen, \(C'\) aber der Mittelpunct von \(A'B'\) und damit der Mittelpunct des um \(A'B'\) als Durchmesser zu beschreibenden Kreises ist, welcher dem vorhin um \(AB\) beschriebenen, die Puncte \(X\), \(X_1\), \(\ldots\) enthaltenden Kreise entsprechen und deshalb die Puncte \(X'\), \(X_1'\), \(\ldots\) in sich \NFolio{MB2}{405}fassen wird. Bei dieser Annahme, und wegen der harmonischen Theilung von \(AB\) in \(C\) und \(D\), liegt \(D'\) unendlich entfernt. Die Gleichung (\emph{b}) reducirt sich dadurch bei der Figur \(f'\) auf
\[X_1'C'X'=2\alpha,\]
und ebenso hat man
\[X_2'C'X_1'=2\alpha,\]
u. s. w. Die Figur \(X'X_1'X_2'\ldots X'_{n-1}\) ist folglich ein reguläres in den Kreis um \(A'B'\) beschriebenes \(n\)-Eck, also ein reguläres \(n\)-Eck, dessen Mittelpunct \(C'\) ist; und ebenso bilden auch je \(n\) andere zusammengehörige Puncte der Figur \(f'\) ein reguläres \(n\)-Eck, welches denselben Mittelpunct hat.

\emph{Eine cyklische Involution der \(n\)ten Ordnung von Puncten in einer Ebene kann man daher auch dadurch erklären, dass die Figur dieser Puncte kreisverwandt mit der Figur ist, welche in einer Ebene die Ecken eines regulären \(n\)-Ecks, oder mehrerer dergleichen concentrisch liegender \(n\)-Ecke bilden.}

\SecKey{17-s12}§. 12. Man beschreibe um \(CD\) als Durchmesser in einer auf der Ebene der Figur \(f\) normalen Ebene (vergl. \Go{or-fig-MB2_405.4}{Fig. 4}) einen Kreis, fälle von einem beliebigen Puncte \(F\) dieses Kreises auf \(CD\) ein Perpendikel, beschreibe um den Fusspunct \(G\) desselben als Mittelpunct mit \(GF\) als Halbmesser eine Kugelfläche und projicire auf diese von \(F\) aus die Puncte \(A\), \(B\), \(C\), \(D\), \(X\), \(\ldots\) der Figur \(f\) nach \(A''\), \(B''\), \(C''\), \(D''\), \(X''\), \(\ldots\) Weil der Kugelhalbmesser \(FG\) auf der Ebene von \(f\) rechtwinklig steht, so ist diese Projection eine stereographische, und daher die Projection des in \(f\) um \(AB\) als Durchmeser\Sic{93} zu beschreibenden Kreises ebenfalls ein Kreis, welcher \(A''B''\) zum Durchmesser haben wird. Da ferner \(CD\) in \(A\) und \(B\) harmonisch getheilt wird, so sind auch die Linien \(FA\) und \(FB\) in harmonischer Lage gegen \(FC\) und \(FD\), und weil zugleich, unserer \NFolio{MB2}{406}Construction zufolge, der Winkel \(CFD\) ein rechter ist, so ist der Winkel
\[AFC=CFB,\]
und daher auf der Kugelfläche, auf welcher \(A''\), \(C''\), \(B''\) in einem grössten Kreise liegen, der Bogen
\[A''C''=C''B'',\]
folglich \(C''\) der eine Pol des Kreises um \(A''B''\); der andere Pol ist \(D''\).

\Figs{\OneFig{MB2_405.4}{4}}
Auf gleiche Art zeigt sich, dass auch von jedem anderen der in \Go{or-17-s10}{§. 10} gedachten Kreise der Figur \(f\) die stereographische Projection auf die Kugelfläche ein Kreis ist, welcher \(C''\) und \(D''\) zu Polen hat, dass mithin alle diese Kugelkreise einander parallel sind, und \(C''D''\) deren gemeinsame Axe ist. --- Jeder dieser Kreise aber wird durch die \(n\) Puncte, welche die Projectionen der \(n\) Puncte des entsprechenden Kreises in \(f\) sind, in \(n\) gleiche Theile getheilt.

Denn um dieses nur für den Kugelkreis um \(A''B''\) zu beweisen, projicire man denselben mit seinen \(n\) Puncten \(X''\), \(X_1''\), \(\ldots\) \(X''_{n-1}\) von \(D''\) aus auf eine Ebene \(\varepsilon\), welche die Axe \(C''D''\) rechtwinklig schneidet. Diese Projection ist hiernach wiederum eine stereographische; überdies ist sie, weil \(\varepsilon\) mit der Ebene des Kreises um \(A''B''\) parallel liegt, diesem Kreise mit seinen \(n\) Puncten ähnlich. Der Mittelpunct des auf \(\varepsilon\) projicirten Kreises ist daher die Projection von \(C''\), und die Projection von \(D''\) liegt in \(\varepsilon\) unendlich entfernt. Nun sind je zwei stereographische Projectionen einer und derselben sphärischen Figur kreisverwandt, da von jedem Kreise einer Kugel die stereographische Projection wiederum ein Kreis ist. Mithin ist die ursprüngliche Figur \(f\), bestehend aus den Puncten \(A\), \(B\), \(C\), \(D\), dem Kreise um \(AB\) und den in ihm liegenden \(n\) Puncten \(X\), \(\ldots\) \(X_{n-1}\), mit der jetzt in \(\varepsilon\) erhaltenen Figur kreisverwandt. In letzterer aber liegt die Projection von \(D''\) oder der dem \(D\) in der Figur \(f\) entsprechende Punct unendlich entfernt. Mithin wird nach \Go{or-17-s11}{§. 11} der Kreis\Sic{94} \(\varepsilon\) durch seine \(n\) Puncte in gleiche Theile getheilt; folglich wird es auch der Kugelkreis um \(A''B''\), durch seine \(n\) Puncte, wegen der Aehnlichkeit beider Kreisfiguren.

Das Resultat dieser Betrachtung ist demnach folgendes:

\emph{Ein System von Puncten in einer Ebene, welche eine cyklische Involution der \(n\)ten Ordnung bilden, kann auf unzählige Arten (wegen der Unbestimmtheit des \(F\) in dem Kreise um \(CD\)) als die stereographische Projection eines symmetrischen Systems der \(n\)ten Ordnung von Puncten einer Kugelfläche angesehen werden, d. i. eines solchen Systems, das, wenn die Kugel um eine ihrer Axen um \(360^{\circ}:n\) gedreht wird, mit sich} \NFolio{MB2}{407}\emph{selbst wieder zur Deckung kommt. Es liegen nämlich von den Puncten auf der Kugel je \(n\) zusammengehörige in einem Kreise und theilen ihn in \(n\) gleiche Theile; alle diese Kreise aber sind einander parallel, und ihre gemeinschaftliche Axe trifft die Kugelfläche in den zwei Puncten, von denen die sich selbst entsprechenden Puncte der Ebene (\(C\) und \(D\)) die Projectionen sind.}

Dabei ist die Gerade \(MN\) die Projection des durch den Augenpunct \(F\) gehenden Parallelkreises, und, \(F\) selbst zu einem Theilpunct dieses Kreises genommen, sind \(M\), \(N\), \(L\) die Projectionen des nächstvorhergehenden und der zwei nächstfolgenden Theilpuncte.

Uebrigens folgt noch aus der Theorie der stereographischen Projection, dass jeder in der Ebene von \(f\) durch \(C\) und \(D\) gelegte Kreis jeden der Kreise um \(AB\), u. s. w. rechtwinklig schneidet, und dass, wenn \(X\), \(X_1\) zwei nächstfolgende Theilpuncte eines der letzteren Kreise sind, die Kreise \(CXD\) und \(CX_1D\) sich unter einem Winkel gleich
\[\frac{p}{n}\cdot360^{\circ}=2\alpha\]
schneiden.

\ShortRule
Nachträglich möchte ich noch auf die aus \Go{or-17-s6}{§. 6} fliessende Folgerung aufmerksam machen, dass von der Gleichung
\[x-\frac{1}{x-\frac{1}{\begin{array}{l}x-\ldots\\\quad\frac{1}{x-\frac{1}{x}}\end{array}}}=0,\]
wenn die Anzahl der einzelnen Brüche \(\frac{1}{x}\) gleich \(n\) und daher die Gleichung selbst vom \((n+1)\)ten Grade ist, die \(n+1\) Wurzeln
\[=2\cos\frac{1}{n+2}\cdot180^{\circ},\quad2\cos\frac{2}{n+2}\cdot180^{\circ},\ldots,\quad2\cos\frac{n+1}{n+2}\cdot180^{\circ}\]
sind.

\selectlanguage{german}\frenchspacing
\UnitStart{18}{No. 18}{18. Theorie der collinearen Involution von Punctepaaren in einer Ebene und im Raume (1856)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~8 (1856). \emph{Gesammelte Werke}~II (1886), pp.~409--432}
\PaperTitle{\NFolio{MB2}{409}Theorie der collinearen Involution von Punctepaaren in einer Ebene und im Raume.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1856, Bd. 8, p. 143--162.]}
\NFolio{MB2}{411}Das Wesen dieser Involution habe ich bereits im Jahrgange 1855 dieser Berichte\Fn{Ueber Erweiterungen des Begriffes der Involution von Puncten, p. 373 ff. des vorliegenden Bandes.} zu entwickeln gesucht. Ich nahm dabei von der symmetrischen Involution, als der einfachsten, meinen Ausgang, also von einem System von Puncten, welche paarweise gegen ein und dasselbe Element eine symmetrische Lage hatten, --- gegen ein Element, welches bei einem geradlinigen Systeme von Puncten ein Punct der Geraden, bei einem ebenen Systeme entweder ein Punct, oder eine Gerade der Ebene, und bei einem räumlichen entweder ein Punct, oder eine Gerade, oder eine Ebene war. Indem ich hierauf zu diesen Systemen ihnen collinear verwandte construirte, erhielt ich Systeme von Punctepaaren, die in collinearer Involution standen. Aus der symmetrischen Beschaffenheit der ursprünglichen Systeme aber und aus der Natur der Collineationsverwandtschaft ergab sich die nachherige collineare Involution als darin bestehend, dass jedes der Punctepaare durch dieselben zwei Elemente harmonisch getheilt wurde, welche zwei Elemente bei einem geradlinigen Systeme zwei Puncte der Geraden, bei einem ebenen Systeme ein Punct und eine Gerade der Ebene, bei einem räumlichen dagegen entweder ein Punct und eine Ebene, oder zwei Gerade waren.

Indessen habe ich schon in demselben Jahrgange der Berichte\Fn{Ueber Involutionen höherer Ordnung, p. 383 ff. des vorliegenden Bandes.} bemerkt, dass man bei einer solchen Ableitung der collinearen Involution, sowie der auf eine allgemeinere Verwandtschaft gegründeten Involution überhaupt, aus der symmetrischen Involution oder derjenigen, welche auf der Gleichheit und Aehnlichkeit beruht, nicht versichert sein kann, die Bedingungen, unter denen die erstere statt hat, in ihrem völligen Umfange zu erhalten, weil durch Construction einer Figur, welche einer symmetrischen Figur collinear ist, zwar \NFolio{MB2}{412}immer eine collineare Involution, nicht aber nothwendig jede mögliche dieser Art hervorgeht. Aus diesem Grunde, und weil die collineare Involution von Punctepaaren \emph{in einer Geraden} die bisher unter dem Namen Involution bekannte und schon genüglich untersuchte Beziehung selbst ist, habe ich die Bedingungen der in der Ueberschrift genannten Involution aus dem Begriffe der Involution überhaupt und mit Anwendung der bekannten analytischen Formeln für die Collineationsverwandtschaft zweier ebenen oder räumlichen Systeme geraden Wegs abgeleitet, und hoffe, dass die etwas ausführlichere Behandlung dieses Gegenstandes in Betracht mehrerer merkwürdiger Beziehungen, die sich hierbei herausstellten, nicht ganz überflüssig erscheinen wird.

\ShortRule
\Head{\HeadMark{18-h1452}{Collineare Involution von Punctepaaren in einer Ebene}Collineare Involution von Punctepaaren in einer Ebene.}
\SecKey{18-s1}§. 1. Hat man zwei in einer Ebene enthaltene einander collinear verwandte Systeme \(\Sigma\) und \(\Sigma'\) von Puncten, und sind, in Bezug auf zwei in der Ebene unter einem beliebigen Winkel sich schneidende Axen, \(x\), \(y\) die Coordinaten eines Punctes \(P\) des Systems \(\Sigma\), und \(x'\), \(y'\) die Coordinaten des entsprechenden Punctes \(P'\) in \(\Sigma'\), so ist, wie man weiss:
\[x'=\frac{a+bx+cy}{k+lx+my},\quad y'=\frac{f+gx+hy}{k+lx+my},\]
wo \(a\), \(b\), \(\ldots\), \(l\), \(m\) von einem Paare entsprechender Puncte zum anderen constante Grössen bedeuten.

Sollen nun diese Paare zugleich in Involution sein, so muss noch jeder Punct \(P'\), wenn er als dem \(\Sigma\) angehörig betrachtet wird, zum entsprechenden in \(\Sigma'\) den Punct \(P\) haben, und es muss daher zugleich
\[x=\frac{a+bx'+cy'}{h+lx'+my'}\Sic{95},\quad y=\frac{f+gx'+hy'}{k+lx'+my'}\]
sein.

Eliminirt man aus diesen zwei Gleichungen die \(x'\) und \(y'\) mittelst der zwei vorhergehenden, so erhält man zwischen \(x\), \(y\) und den Constanten \(a\), \(b\), \(\ldots\), \(l\), \(m\) zwei Gleichungen, deren jede, weil \((x,y)\) jeder beliebige Punct der Ebene sein kann, für alle Werthe von \(x\) und \(y\) bestehen muss, woraus dann die zur Involution der Punctepaare erforderlichen Bedingungsgleichungen zwischen den Constanten unmittelbar fliessen werden.

\NFolio{MB2}{413}Um die hierzu nöthige Rechnung möglichst zu vereinfachen, nehme man erstens die Gerade, deren Gleichung
\[k+lx+my=0\]
ist, zu der einen der beiden Axen, es sei zu der Axe der \(x\). Denn da die Gleichung dieser Axe \(y=0\) ist, so reduciren sich hiermit die voranstehenden vier Gleichungen auf
\[\EqKey{or-eq-1456-1}\EqKey{or-eq-1456-3}\EqKey{or-eq-1456-2}\EqKey{or-eq-1456-4}\begin{aligned}&\text{(1)}\quad x'=\frac{a+bx+cy}{y},&\qquad&\text{(3)}\quad x=\frac{a+bx'+cy'}{y}\Sic{96},\\&\text{(2)}\quad y'=\frac{f+gx+hy}{y},&\qquad&\text{(4)}\quad y=\frac{f+gx'+hy'}{y'}.\end{aligned}\]
Man nehme ferner die Gerade, deren Gleichung \(x=c\), zur Axe der \(y\), schreibe also \(c+x\) und \(c+x'\) statt \(x\) und \(x'\). Die Form von \Go{or-eq-1456-2}{(2)} und \Go{or-eq-1456-4}{(4)} wird hierdurch nicht geändert; \Go{or-eq-1456-1}{(1)} und \Go{or-eq-1456-3}{(3)} aber erhalten die einfachere Form:
\[\EqKey{or-eq-1456-1S}\EqKey{or-eq-1456-3S}\text{(1*)}\quad x'=\frac{a+bx}{y},\qquad\text{(3*)}\quad x=\frac{a+bx'}{y'}.\]

Die noch übrige Substitution der Werthe von \(x'\) und \(y'\) aus \Go{or-eq-1456-1S}{(1*)} und \Go{or-eq-1456-2}{(2)} in \Go{or-eq-1456-3S}{(3*)} und \Go{or-eq-1456-4}{(4)} gibt nun
\[(f+gx+hy)x-ay-b(a+bx)=0\]
und
\[(f+gx+hy)(y-h)-fy-g(a+bx)=0;\]
und man erhält, wenn man in der ersten dieser Gleichungen, wegen der Unbestimmtheit von \(x\) und \(y\), die Coëfficienten von \(xx\), \(xy\), \(x\), \(y\) einzeln gleich \(0\) setzt,
\[g=0,\quad h=0,\quad f=b^{2},\quad a=0,\]
wodurch nicht nur die erste, sondern auch die zweite Gleichung für alle Werthe von \(x\) und \(y\) befriedigt wird. Letztere vier Gleichungen sind demnach die Bedingungen der Involution. Die Gleichungen \Go{or-eq-1456-1S}{(1*)} und \Go{or-eq-1456-2}{(2)} werden damit
\[\EqKey{or-eq-1457-1}\EqKey{or-eq-1457-2}\text{(1)}\quad x'=\frac{bx}{y},\qquad\text{(2)}\quad y'=\frac{b^{2}}{y},\]
aus denen, wie es die Natur der Involution erfordert,
\[\EqKey{or-eq-1457-3}\text{(3)}\quad x=\frac{bx'}{y'},\qquad\text{(4)}\quad y=\frac{b^{2}}{y'}\]
fliesst.

\SecKey{18-s2}§. 2. \Sp{Folgerungen}. \emph{a}) Zwei ein involutorisches Paar bildende Puncte, wie \((x,y)\) und \((x',y')\) oder \(P\) und \(P'\), wollen wir im Folgenden \Sp{conjugirte} Puncte nennen und zunächst diejenigen \NFolio{MB2}{414}Puncte der Ebene betrachten, welche sich selbst conjugirt sind, und deshalb \Sp{Doppelpuncte} genannt werden. Für diese ist \(x'\) gleich \(x\) und \(y'\) gleich \(y\), mithin zufolge der Gleichungen \Go{or-eq-1457-1}{(1)} und \Go{or-eq-1457-2}{(2)}:
\[x(y-b)=0\text{ und }y^{2}-b^{2}=0.\]

Diesen Gleichungen geschieht zugleich Genüge mit \(y=b\) und jedem beliebigen Werthe von \(x\), sowie auch mit \(y=-b\) und \(x=0\). Hiernach ist jeder Punct der Geraden \(y=b\) ein Doppelpunct, daher wir diese Gerade eine \Sp{Doppellinie} nennen und mit \(d\) bezeichnen wollen; der Punct \((0,-b)\) aber ist ein isolirter Doppelpunct und heisse \(D\).

\emph{b}) Für \(y=0\) werden \(x'\) und \(y'\) unendlich gross. Die den Puncten der Axe der \(x\) conjugirten Puncte sind daher unendlich entfernt; und umgekehrt liegen von allen unendlich entfernten Puncten die conjugirten in der Axe der \(x\), die wir, weil sie zwischen dem isolirten Doppelpuncte \((0,-b)\) und der Doppellinie (\(y=b\)), mit welcher sie parallel ist, in der Mitte liegt, die \Sp{Mittellinie} nennen und mit \(m\) bezeichnen wollen.

\emph{c}) Aus \Go{or-eq-1457-2}{(2)} folgt
\[y'(b+y)=b(b+y'),\]
und hieraus in Verbindung mit \Go{or-eq-1457-3}{(3)}
\[b+y:b+y'=x:x',\]
welches die Bedingung dafür ausdrückt, dass die Puncte \((x,y)\), \((x',y')\) und \((0,-b)\) in einer Geraden liegen. \emph{Je zwei conjugirte Puncte \(P\) und \(P'\) liegen daher mit dem isolirten Doppelpuncte in einer Geraden.}

\emph{d}) Wird die durch \(D\) gehende Gerade \(PP'\) zur Axe der \(y\) genommen, als welche gleichfalls den Punct \(D\) trifft, und schneidet diese Gerade (vergl. \Go{or-fig-MB2_414.1}{Fig. 1}) die Doppellinie \(d\) in \(E\) und die Mittellinie \(m\) in \(M\), so ist
\[\begin{aligned}&MD=-b,&\quad&MP=y,\\&ME=b,&\quad&MP'=y';\end{aligned}\]
folglich nach [2]
\[MP.MP'=MD^{2}=ME^{2};\]
woraus wir weiter schliessen, dass \(PP'\) in \(D\) und \(E\) harmonisch getheilt wird, dass also \emph{je zwei conjugirte Puncte \(P\) und \(P'\) zu den in ihrer Geraden enthaltenen zwei Doppelpuncten, dem isolirten \(D\) und dem Durchschnitte \(E\) dieser Geraden mit der Doppellinie \(d\), harmonisch} \NFolio{MB2}{415}\emph{liegen.} --- Zugleich sieht man hieraus, wie sich, wenn \(D\) und \(d\) gegeben sind, zu jedem Puncte \(P\) der Ebene \(Dd\) der ihm conjugirte \(P'\) leicht finden lässt.

\Figs{\OneFig{MB2_414.1}{1}}
\SecKey{18-s3}§. 3. Zu denselben Resultaten kann man auch durch folgende rein geometrische Betrachtung gelangen.

1) Soll zu einem Systeme \(\Sigma\) von Puncten, die in einer Ebene liegen, ein ihm collineares und daher gleichfalls in einer Ebene begriffenes System \(\Sigma'\) construirt werden, so können zu vier Puncten des \(\Sigma\), von denen keine drei in einer Geraden liegen, die vier ihnen entsprechenden in \(\Sigma'\) willkürlich genommen werden, nur dass auch von letzteren keine drei in einer Geraden sind; und es lässt sich dann zu jedem fünften Puncte des \(\Sigma\) der entsprechende in \(\Sigma'\) unzweideutig finden (Baryc. Calcul, \GoV{I}{or-1.2-s229}{§. 229}).

2) Seien hiernach \(A\), \(A'\), \(B\), \(B'\) die vier gegebenen Puncte des Systems \(\Sigma\), denen in \(\Sigma'\) resp. die vier Puncte \(A'\), \(A\), \(B'\), \(B\) entsprechen sollen; und es soll nun zu einem fünften Puncte \(P\) des \(\Sigma\) der entsprechende \(P'\) in \(\Sigma'\) bestimmt werden. --- In Folge dieser Voraussetzung sind erstens beide Systeme in einer und derselben Ebene enthalten. Es entsprechen ferner, nach der Natur der Collineationsverwandtschaft, den Puncten \(AA'\cdot BB'\), \(AB\cdot A'B'\), \(AB'\cdot A'B\) in \(\Sigma\) (d. i. den gegenseitigen Durchschnitten der Geraden \(AA'\) und \(BB'\), u. s. w.) resp. die Puncte \(A'A\cdot B'B\), \(A'B'\cdot AB\), \(A'B\cdot AB'\). Jeder dieser drei Puncte entspricht demnach sich selbst und ist daher ein Doppelpunct. Wir wollen diese drei Doppelpuncte der Reihe nach \(D\), \(L\), \(M\) nennen.

3) Weil \(L\) und \(M\) Doppelpuncte sind, so entspricht der Punct \(LM\cdot AA'\) dem Puncte \(LM\cdot A'A\), d. i. sich selbst. Werde dieser neue, in \(LM\) liegende, Doppelpunct mit \(F\) bezeichnet.

4) Liegen aber drei Doppelpuncte \(L\), \(M\), \(F\) in einer Geraden, so ist auch jeder vierte Punct \(X\) dieser Geraden, welche \(d\) heisse, ein Doppelpunct, und folglich sie selbst eine Doppellinie. Denn der dem \(X\) entsprechende \(X'\) muss gleichfalls in \(d\) liegen; und weil jeder der Puncte \(L\), \(M\), \(F\) sich selbst entspricht, so muss noch das Doppelverhältniss zwischen \(L\), \(M\), \(F\), \(X'\) dem Doppelverhältnisse \NFolio{MB2}{416}zwischen \(L\), \(M\), \(F\), \(X\) gleich sein. Hiernach aber ist \(X'\) mit \(X\) identisch, und folglich \(X\) ein Doppelpunct.

\Figs{\OneFig{MB2_415.2}{2}}
5) Soll nun zu \(P\), als einem Puncte des Systemes \(\Sigma\), der entsprechende \(P'\) in \(\Sigma'\) bestimmt werden (vergl. \Go{or-fig-MB2_415.2}{Fig. 2}), so setze man die Puncte
\[PB'.d=Q\text{ und }PD.d=R,\]
welche beide, als Puncte der Geraden \(d\), sich selbst entsprechen werden. Da hiernach die Puncte \(B'\), \(Q\), \(P\) des \(\Sigma\) in einer Geraden liegen, so müssen es auch die entsprechenden \(B\), \(Q\), \(P'\) in \(\Sigma'\); und gleicherweise sind \(D\), \(R\), \(P'\) in einer Geraden begriffen, weil es \(D\), \(R\), \(P\) sind. Somit aber ist \(P'\) als der Durchschnitt von \(PD\) mit \(BQ\) gefunden, wo \(Q\) der Durchschnitt von \(PB'\) mit \(d\) ist, \(D\) und \(d\) aber aus \(A\), \(A'\), \(B\), \(B'\) auf die besagte Weise bestimmt werden.

6) Nach dem Satze, dass von den drei Diagonalen eines Vierseits \(AB'A'B\) eine jede, wie \(BB'\), von den zwei übrigen, \(AA'\) und \(LM\), harmonisch getheilt wird, liegen \(B'\) und \(B\) harmonisch zu \(D\) und \(G\) \((=BB'.LM)\), folglich auch \(P\) und \(P'\) harmonisch zu \(D\) und \(R\), d. i. zu \(D\) und \(d\), weil die drei Geraden \(B'P\), \(BP'\), \(GR\) sich in einem Puncte \(Q\) schneiden; --- übereinstimmend mit dem schon in \Go{or-18-s2}{§. 2} erhaltenen Ergebniss.

7) Da hiernach, wenn zu \(P'\), als einem Puncte des Systems \(\Sigma\), der entsprechende in \(\Sigma'\) gefunden werden soll, der letztere wieder \(P\) ist, so sind \(P\) und \(P'\) involutorisch conjugirt, ebenso wie es der Annahme gemäss die zwei Paare \(A\) und \(A'\), \(B\) und \(B'\) waren; und man kann daher alle Puncte der Ebene zu solchen Paaren zusammenfassen, sobald nur zwei dieser Paare gegeben sind.

\Sp{Zusatz}. Sind zwei in zwei verschiedenen Ebenen \(\varepsilon\) und \(\varepsilon'\) enthaltene Systeme von Puncten \(A\), \(B\), \(\ldots\) und \(A'\), \(B'\), \(\ldots\) in perspectivischer Lage, so dass alle die Geraden \(AA'\), \(BB'\), \(\ldots\), welche einander entsprechende Puncte verbinden, sich in einem Puncte \(O\) schneiden, und dass daher je zwei einander entsprechende Gerade, wie \(AB\) und \(A'B'\), sich in \((\varepsilon, \varepsilon')\), d. i. in der Durchschnittslinie von \(\varepsilon'\) mit \(\varepsilon\), treffen: so dauert diese perspectivische Lage bekanntlich noch fort, wenn die eine Ebene mit ihren Puncten um \((\varepsilon, \varepsilon')\) gedreht wird, und besteht selbst dann noch, wenn durch eine solche Drehung die eine Ebene mit der anderen zur Coïncidenz gebracht wird.

Es erhellt nun leicht, dass in dieser letzteren Lage die zwei vorhin betrachteten Systeme \(\Sigma\) und \(\Sigma'\) sich befinden, dass \(d\) der vorherige Durchschnitt von \(\varepsilon\) mit \(\varepsilon'\), und \(D\) der Ort von \(O\) nach der \NFolio{MB2}{417}Coïncidenz von \(\varepsilon\) mit \(\varepsilon'\) ist. Hierzu kommt aber noch der besondere die Involution der beiden Systeme bewirkende Umstand, dass die zwei Geraden, \(u\) in \(\varepsilon\) und \(u'\) in \(\varepsilon'\), welche die Puncte enthalten, die den in \(\varepsilon'\) und \(\varepsilon\) unendlich entfernt liegenden Puncten entsprechen, nach der Coïncidenz von \(\varepsilon'\) mit \(\varepsilon\) gleichfalls zusammenfallen, indem bei der vorigen Construction die mit den unendlich entfernten Puncten der Ebene conjugirten Puncte in der mit \(d\) parallelen Mittellinie zwischen \(D\) und \(d\) lagen. Nun sind \(u\) und \(u'\) die zwei mit \((\varepsilon, \varepsilon')\) parallelen Geraden, in denen \(\varepsilon\) und \(\varepsilon'\) von zwei durch \(O\) mit \(\varepsilon'\) und \(\varepsilon\) parallel gelegten Ebenen geschnitten werden. Die zur Involution nöthige Coïncidenz von \(u'\) mit \(u\) wird daher ermöglicht, wenn \(u\) und \(u'\) gleichweit von \((\varepsilon, \varepsilon')\) abliegen, und hierzu ist nöthig und hinreichend, dass \(O\) von \(\varepsilon\) und \(\varepsilon'\) gleichweit entfernt ist.

Eine Involution von Puncten in einer Ebene kann man daher auch durch folgende Construction erhalten. --- Ein System von Puncten \(A\), \(B\) \(\ldots\) in einer Ebene \(\varepsilon\) projicire man auf eine andere Ebene \(\varepsilon'\) nach \(A'\), \(B'\), \(\ldots\) durch Linien aus einem Puncte \(O\), welcher von \(\varepsilon\) und \(\varepsilon'\) gleichweit absteht, und drehe hierauf die eine Ebene mit ihren Puncten um ihre Durchschnittslinie \(d\) mit der anderen, bis die anfänglich dem \(O\) zugekehrten Seiten beider Ebenen zusammenfallen. Denn alsdann werden die in einer Ebene liegenden Paare \(A\) und \(A'\), \(B\) und \(B'\), u. s. w. in Involution sein.

\ShortRule
\Head{\HeadMark{18-h1477}{Collineare Involution von Punctepaaren im Raume}Collineare Involution von Punctepaaren im Raume.}
\SecKey{18-s4}§. 4. Analog dem Vorigen, wollen wir auch hier die Bedingung der Involution zuerst analytisch entwickeln. --- In Bezug auf drei sich unter beliebigen Winkeln schneidende coordinirte Axen seien \((x, y, z)\) und \((x', y', z')\) zwei einander entsprechende Puncte zweier einander collinearen Systeme \(\Sigma\) und \(\Sigma'\) im Raume. Es ist alsdann
\[\begin{gathered}x'=\frac{a+bx+cy+dz}{\zeta},\quad y'=\frac{f+gx+hy+iz}{\zeta},\\ z'=\frac{k+lx+my+nz}{\zeta},\end{gathered}\]
wo
\[\zeta=\alpha+\beta x+\gamma y+\delta z.\]
Hiernach ist \(\zeta=0\) die Gleichung der Ebene, von deren Puncten, als Puncten des Systems \(\Sigma\), die entsprechenden in \(\Sigma'\) unendlich entfernt \NFolio{MB2}{418}liegen, und es werden daher, wenn wir der Einfachheit willen diese Ebene zur Ebene der \(x\), \(y\) nehmen, die vorigen Gleichungen
\[x'=\frac{a+bx+cy+dz}{z},\quad \text{u. s. w.},\]
oder
\[\EqKey{or-eq-1478-1}\EqKey{or-eq-1478-2}\EqKey{or-eq-1478-3}\begin{gathered}\text{(1)}\quad z(x'-d)=a+bx+cy,\qquad \text{(2)}\quad z(y'-i)=f+gx+hy,\\ \text{(3)}\quad zz'=k+lx+my+nz.\end{gathered}\]

Zu noch mehrerer Vereinfachung nehme man bei unveränderter Richtung der Axen den Punct \((d, i, 0)\) zum gemeinsamen Anfangspuncte derselben, wodurch sich \Go{or-eq-1478-1}{(1)} und \Go{or-eq-1478-2}{(2)} auf die Form
\[\EqKey{or-eq-1479-1S}\EqKey{or-eq-1479-2S}\text{(1*)}\quad zx'=a+bx+cy,\qquad \text{(2*)}\quad zy'=f+gx+hy\]
reduciren.

Soll nun das gegenseitige Entsprechen der Puncte in \(\Sigma\) und \(\Sigma'\) ein involutorisches sein, so müssen \(x\), \(y\), \(z\) und \(x'\), \(y'\), \(z'\) in \Go{or-eq-1479-1S}{(1*)}, \Go{or-eq-1479-2S}{(2*)} und \Go{or-eq-1478-3}{(3)} gegenseitig vertauscht werden können, und es muss daher noch sein
\[\EqKey{or-eq-1480-4}\EqKey{or-eq-1480-5}\begin{gathered}\text{(4)}\quad z'x=a+bx'+cy',\qquad \text{(5)}\quad z'y=f+gx'+hy',\\ \text{(6)}\quad z'z=k+lx'+my'+nz'.\end{gathered}\]
Um die hierzu nöthigen Bedingungen zu finden, eliminiren wir \(x'\), \(y'\), \(z'\) aus den Gleichungen \Go{or-eq-1479-1S}{(1*)}, \Go{or-eq-1479-2S}{(2*)}, \Go{or-eq-1478-3}{(3)}, \Go{or-eq-1480-4}{(4)}, \(\ldots\), multipliciren zu dem Ende \Go{or-eq-1480-4}{(4)} und \Go{or-eq-1480-5}{(5)} mit \(z\) und setzen dann für \(zx'\), \(zy'\), \(zz'\) ihre Werthe aus \Go{or-eq-1479-1S}{(1*)}, \Go{or-eq-1479-2S}{(2*)}, \Go{or-eq-1478-3}{(3)}. Dies gibt
\[\begin{aligned}(k+lx+my+nz)x&=az+b(a+bx+cy)+c(f+gx+hy),\\ (k+lx+my+nz)y&=fz+g(a+bx+cy)+h(f+gx+hy),\end{aligned}\]
woraus wir, weil \(x\), \(y\), \(z\) unabhängig von einander sind, folgern
\[\begin{gathered}k=b^{2}+cg=cg+h^{2},\quad l=0,\quad m=0,\quad n=0,\quad a=0,\\ f=0,\quad c(b+h)=0,\quad g(b+h)=0.\end{gathered}\]

Hiermit reduciren sich \Go{or-eq-1479-1S}{(1*)}, \Go{or-eq-1479-2S}{(2*)}, \Go{or-eq-1478-3}{(3)} auf die Gleichungen
\[zx'=bx+cy,\quad zy'=gx+hy,\quad zz'=k,\]
zwischen deren Constanten die Gleichungen
\[\EqKey{or-eq-1481-7}\EqKey{or-eq-1481-8}\EqKey{or-eq-1481-9}\begin{gathered}\text{(7)}\quad b^{2}=h^{2}=k-cg,\qquad \text{(8)}\quad c(b+h)=0\\ \text{(9)}\quad g(b+h)=0\end{gathered}\]
bestehen.

Aus \Go{or-eq-1481-7}{(7)} aber folgt \(h\) entweder gleich \(+b\), oder gleich \(-b\). Im ersteren Falle sind, wegen \Go{or-eq-1481-8}{(8)} und \Go{or-eq-1481-9}{(9)}, \(c=0\) und \(g=0\) zu setzen und man hat daher
\[\EqKey{or-eq-1482-I}zx'=bx,\quad zy'=by,\quad zz'=b^{2}.\tag{I}\] \NFolio{MB2}{419}Im letzteren Falle werden \Go{or-eq-1481-8}{(8)} und \Go{or-eq-1481-9}{(9)} schon erfüllt, und die alsdann stattfindenden Gleichungen sind
\[\EqKey{or-eq-1482-II}zx'=bx+cy,\quad zy'=gx-by,\quad zz'=b^{2}+cg.\tag{II}\]

Dass endlich, wie es die Natur der Involution erfordert, die durch gegenseitige Vertauschung von \(x\), \(y\), \(z\) und \(x'\), \(y'\), \(z'\) aus \Go{or-eq-1482-I}{(I)} fliessenden Gleichungen
\[z'x=bx',\quad z'y=by',\quad z'z=b^{2}\]
auch eine unmittelbare Folge aus \Go{or-eq-1482-I}{(I)} sind, lehrt der erste Blick. Und dass dasselbe auch hinsichtlich der Gleichungen \Go{or-eq-1482-II}{(II)} gilt, zeigt eine einfache Rechnung.

\SecKey{18-s5}§. 5. Es gibt demnach im Raume zwei verschiedene durch die Gleichungen \Go{or-eq-1482-I}{(I)} und \Go{or-eq-1482-II}{(II)} ausgedrückte Arten collinearer Involution\Fn{Die erstere Art entspricht der Symmetrie in Bezug auf einen Punct, sowie der in Bezug auf eine Ebene; die letztere entspricht der Symmetrie in Bezug auf eine Gerade. Vergl. Jahrgang 1855 dieser Berichte: Ueber Erweiterungen des Begriffes der Involution von Puncten, \Go{or-16-s2}{§. 2} daselbst, p. 376 des vorliegenden Bandes.}. Zur näheren Untersuchung derselben wollen wir bei einer jeden von ihnen ebenso, wie vorhin bei der Involution in der Ebene, mit der Bestimmung ihrer Doppelpuncte oder derjenigen Puncte, für welche \(x'=x\), \(y'=y\), \(z'=z\) ist, den Anfang machen.

Die Gleichungen \Go{or-eq-1482-I}{(I)} gehen unter dieser Annahme über in
\[(z-b)x=0,\quad (z-b)y=0,\quad z^{2}-b^{2}=0;\]
und diesen Gleichungen geschieht Genüge, sowohl durch \(z=b\), wobei \(x\) und \(y\) unbestimmt bleiben, als durch \(z=-b\) und \(x=0\), \(y=0\). Die erste Involutionsart hat daher eine \Sp{Doppelebene} \((z=b)\) oder eine Ebene, in welcher jeder Punct sich selbst conjugirt ist, und einen isolirten \Sp{Doppelpunct} \((0, 0, -b)\); erstere werde mit \(\delta\), letzterer mit \(D\) bezeichnet. Parallel mit \(\delta\) und in der Mitte zwischen \(\delta\) und \(D\) liegt die Ebene \((z=0)\), deren Puncte mit den unendlich entfernten Puncten des Raumes conjugirt sind, und welche die \Sp{Mittelebene} heisse.

Sind nun \(P\) und \(P'\) irgend zwei conjugirte Punctc\Sic{97}, und trifft die Gerade \(PD\) die Doppelebene \(\delta\) in \(R\), so müssen nach dem Gesetze der Collineation, weil \(P\), \(D\), \(R\) in einer Geraden liegen, auch die ihnen entsprechenden Puncte \(P'\), \(D\), \(R\) in einer Geraden enthalten sein. Je zwei conjugirte Puncte \(P\) und \(P'\) liegen daher mit dem isolirten Doppelpuncte \(D\) in einer Geraden. Auch müssen noch die zwei Doppelverhältnisse, nach welchen \(DR\) in \(P\) und \(P'\), und \(DR\) in \(P'\) und \(P\) getheilt wird, einander gleich sein. Dieses ist aber, dafern \(P\) und \(P'\) nicht identisch sein sollen, nicht anders möglich, \NFolio{MB2}{420}als wenn \(P\) und \(P'\) gegen \(D\) und \(R\) harmonisch liegen. \emph{Die durch zwei conjugirte Puncte zu legende Gerade wird daher von dem in ihr stets begriffenen isolirten Doppelpuncte und von der Doppelebene harmonisch getheilt.}

Die Grundeigenschaften der ersten Involutionsart im Raume sind demnach denen, welche wir für die Involution in der Ebene erhielten, ganz analog. Dass sie, wie jene (\Go{or-18-s2}{§. 2}), auch ohne Hülfe einer geometrischen Betrachtung, vollständig aus den Gleichungen \Go{or-eq-1482-I}{(I)} hätten hergeleitet werden können, ist von selbst klar.

\SecKey{18-s6}§. 6. Was die durch \Go{or-eq-1482-II}{(II)} dargestellte zweite Involutionsart anlangt, so folgen aus diesen Gleichungen für die Doppelpuncte
\[(z-b)x=cy,\quad (z+b)y=gx,\quad z^{2}-b^{2}=cg,\]
drei Gleichungen, von denen jede eine Folge der beiden übrigen ist, und durch welche in Verbindung daher nicht ein Punct, sondern eine Linie, und zwar ein System zweier Geraden ausgedrückt wird. Setzt man nämlich die Constante
\[b^{2}+cg=p^{2},\]
so sind die Gleichungen für die eine \((d_1)\) und die andere \((d_2)\) der beiden Geraden bezüglich
\[(b-p)x+cy=0,\quad z=p\]
und
\[(b+p)x+cy=0,\quad z=-p.\]
Jeder Punct dieser zwei Geraden, und kein anderer, ist ein Doppelpunct, und die zweite Involutionsart hat daher zwei mit der Ebene der \(x\), \(y\) oder der Mittelebene parallele und von ihr zu verschiedenen Seiten gleichweit abstehende \Sp{Doppellinien} \(d_1\) und \(d_2\), --- jedoch nur unter der Voraussetzung, dass \(b^{2}+cg\) positiv, und damit \(p\) reell ist. Im entgegengesetzten Falle werden \(d_1\) und \(d_2\) imaginär, und kein Punct des Raumes ist alsdann ein Doppelpunct.

\SecKey{18-s7}§. 7. Sind die zwei Doppellinien reell, so werden die Gleichungen \Go{or-eq-1482-II}{(II)} sich am einfachsten gestalten, wenn man bei unverändert bleibender Axe der \(z\) die Projectionen der Doppellinien \(d_1\) und \(d_2\) durch Parallelen mit der Axe der \(z\) auf die Ebene \(z=0\) zu den Axen der \(x\) und der \(y\) wählt, als wodurch die Gleichungen für \(d_1\) und \(d_2\) resp. in
\[y=0,\quad z=p\text{ und }x=0,\quad z=-p\]
übergehen. Um diese Transformation der Coordinaten zu bewerkstelligen, erwäge man, dass, weil wir bei der Legung der Axen der \NFolio{MB2}{421}\(x\) und der \(y\) durch \(O\) (den Durchschnitt der Axe der \(z\) mit der Ebene \(z=0\)) von keiner speciellen Annahme ausgegangen sind, die Gleichungen \Go{or-eq-1482-II}{(II)} von einem Systeme der durch \(O\) gelegten Axen der \(x\) und \(y\) zum anderen von derselben Form bleiben und nur die Constanten \(b\), \(c\), \(g\) immer andere Werthe erhalten.

Demgemäss können und wollen wir diese Constanten so bestimmen, dass für jeden Punct der Doppellinie \(d_1\), als welcher die Gleichungen
\[y=0,\quad z=p\]
zukommen sollen,
\[x'=x,\quad y'=y=0,\quad z'=z=p\]
wird. Die Gleichungen \Go{or-eq-1482-II}{(II)} reduciren sich hiermit auf
\[px=bx,\quad 0=gx,\quad p^{2}=b^{2}+cg,\]
woraus
\[p=b\text{ und }g=0\]
folgt.

Auf gleiche Art hat man für jeden Punct der Doppellinie \(d_2\), d. i. der Linie \((x=0, z=-p)\), zu setzen
\[x'=x=0,\quad y'=y,\quad z'=z=-p.\]
Die Substitution dieser Coordinatenwerthe in \Go{or-eq-1482-II}{(II)} gibt
\[0=cy,\quad -py=-by,\]
und es ist daher \(c=0\), und wie vorhin \(p=b\).

Unter der jetzt gemachten Annahme, die man auch also ausdrücken kann, dass, wenn \(D_1\) und \(D_2\) irgend zwei Puncte der als reell betrachteten Doppellinien \(d_1\) und \(d_2\) sind, die Gerade \(D_2D_1\) zur Axe der \(z\), und die mit \(d_1\) und \(d_2\) durch den Mittelpunct \(O\) von \(D_2D_1\) gelegten Parallelen zu den A\emph{x}en\Sic{98} der \(x\) und der \(y\) gewählt werden, --- unter dieser Annahme erhält man demnach die zwischen den Coordinaten je zweier conjugirten Puncte bestehenden Gleichungen, wenn man in \Go{or-eq-1482-II}{(II)}
\[c=g=0\]
setzt; also
\[\EqKey{or-eq-1492-IIS}zx'=bx,\quad zy'=-by,\quad zz'=b^{2},\tag{II*}\]
wobei
\[b=D_2O=OD_1\]
ist.

\SecKey{18-s8}§. 8. Statt der Gleichungen \Go{or-eq-1492-IIS}{(II*)} kann man auch schreiben
\[z(x'+y')=b(x-y),\quad z(x'-y')=b(x+y),\quad zz'=b^{2}.\tag{II\(_*\)}\]
Nimmt man daher statt der Axen der \(x\) und der \(y\), welche diesen \NFolio{MB2}{422}Gleichungen zu Grunde liegen, zwei neue, deren Gleichungen in Bezug auf die vorigen
\[x+y=0\text{ und }x-y=0\]
sind, und nennt man die auf diese neuen Axen bezogenen Coordinaten zweier conjugirten Puncte \(t\), \(u\) und \(t'\), \(u'\), so hat man zu setzen
\[x+y=ku,\quad x-y=lt,\]
und ebenso
\[x'+y'=ku',\quad x'-y'=lt'.\]
Die Gleichungen \Go{or-eq-1482-II}{(II\(_*\))} werden damit
\[kzu'=blt,\quad lzt'=bku,\quad zz'=b^{2};\]
oder, wenn man die Constanten
\[\frac{bl}{k}=m\text{ und }\frac{bk}{l}=n\]
setzt,
\[\EqKey{or-eq-1493-IISS}zu'=mt,\quad zt'=nu,\quad zz'=mn,\tag{II**}\]
Gleichungen, welche mit \Go{or-eq-1482-II}{(II)}, wenn darin \(b=0\) gesetzt wird, einerlei Form haben.

Für die zwei Doppellinien ist bei diesem Axensystem
\[zu=mt,\quad zt=nu,\quad z^{2}=mn,\]
und ihre Gleichungen sind daher
\[u=\sqrt{\frac{m}{n}}.t,\quad z=\sqrt{mn}\text{ und }u=-\sqrt{\frac{m}{n}}.t,\quad z=-\sqrt{mn}.\]

Die zwei Doppellinien sind hiernach reell oder imaginär, jenachdem \(m\) und \(n\) einerlei oder verschiedene Zeichen haben. Im Falle der Realität sind die Gleichungen \Go{or-eq-1493-IISS}{(II**)} von derselben Allgemeinheit, wie \Go{or-eq-1492-IIS}{(II*)}, also auch von derselben, wie \Go{or-eq-1482-II}{(II)}. Und da die \Go{or-eq-1493-IISS}{(II**)} zugleich den Fall in sich begreifen, wenn die zwei Doppellinien imaginär sind, so werden durch sie vollkommen dieselben involutorischen Beziehungen, wie durch \Go{or-eq-1482-II}{(II)}, nur in möglichst einfacher Form, dargestellt.

\Sp{Zusätze}. \emph{a}) \emph{Wegen \(zz'=mn\) liegen entweder je zwei conjugirte Puncte auf einerlei Seite, oder je zwei auf verschiedenen Seiten der Mittelebene. Im ersteren Falle sind die zwei Doppellinien reell, im letzteren imaginär.}

\emph{b}) Sind die zwei Doppellinien reell, und legt man durch irgend einen Punct \(P\) eine Gerade, welche sie beide, es sei in \(S\) und \(T\), schneidet, so wird in dieser Geraden, weil \(S\) sowohl als \(T\) sich selbst conjugirt ist, auch der dem \(P\) conjugirte Punct \(P'\) liegen, und dieses also, dass \(PP'\) von den zwei Doppellinien (in \(S\) und \(T\)) harmonisch \NFolio{MB2}{423}getheilt wird (vergl. \Go{or-18-s5}{§. 5}). \emph{Umgekehrt trifft jede zwei conjugirte Puncte verbindende Gerade die zwei Doppellinien und wird von ihnen harmonisch getheilt.}

\emph{c}) Die zwei Gleichungen
\[zu=mt\text{ und }zt=nu\]
gehören zwei hyperbolischen Paraboloiden an, deren jedes durch eine die Axe der \(z\) schneidende und mit der Ebene der \(t\), \(u\) sich parallel bewegende Gerade erzeugt werden kann. Diese zwei Flächen schneiden sich daher in der Axe der \(z\), ausserdem aber noch in zwei reellen oder imaginären mit der Ebene der \(t\), \(u\) parallelen Geraden, den zwei Doppellinien der Involution.

\SecKey{18-s9}§. 9. Die Gleichungen \Go{or-eq-1493-IISS}{(II**)} oder die Gleichungen
\[zx'=cy,\quad zy'=gx,\quad zz'=cg,\tag{\(A\)}\]
welche aus \Go{or-eq-1482-II}{(II)} hervorgehen, wenn darin \(b=0\) gesetzt wird, lassen sich auch unmittelbar und sehr leicht aus den allgemeinen Gleichungen
\[\EqKey{or-eq-1499-1}\EqKey{or-eq-1499-2}\text{(1)}\quad zx'=a+bx+cy+dz,\qquad \text{(2)}\quad zy'=f+gx+hy+iz\]
(\Go{or-18-s4}{§. 4}) folgern. Es erhellt nämlich auf den ersten Blick, dass in (\(A\)) jedem Puncte in der Ebene der \(x\), \(z\) ein Punct in der Ebene der \(y\), \(z\) conjugirt ist, und umgekehrt. Soll aber diese \emph{im Allgemeinen immer statthafte} Bedingung bei den Gleichungen \Go{or-eq-1499-1}{(1)} und \Go{or-eq-1499-2}{(2)} in Erfüllung gehen, soll also erstens für \(y=0\), welches auch die Werthe von \(x\) und \(z\) sein mögen, \(x'=0\) sein, so müssen, wegen \Go{or-eq-1499-1}{(1)}, \(a\), \(b\) und \(d\) Null sein; und wenn zweitens für \(x=0\) stets \(y'=0\) werden soll, so müssen, wegen \Go{or-eq-1499-2}{(2)}, \(f\), \(h\) und \(i\) Null sein. Hiermit reduciren sich \Go{or-eq-1499-1}{(1)} und \Go{or-eq-1499-2}{(2)} auf
\[zx'=cy\text{ und }zy'=gx,\]
wozu noch, da wegen der Involution die Coordinaten \(x\), \(y\), \(z\) und \(x'\), \(y'\), \(z'\) sich gegenseitig müssen vertauschen lassen, die Gleichungen
\[z'x=cy',\quad z'y=gx'\]
kommen, aus welchen schliesslich
\[zz'=cg\]
folgt.

In dem Falle, wenn das involutorische System statt der zwei (reellen oder imaginären) Doppellinien eine Doppelebene und einen isolirten Doppelpunct hat, schneiden sich je zwei conjugirte Ebenen in der Doppelebene, also in einer mit der Mittelebene parallelen Geraden (\Go{or-18-s5}{§. 5}), und es können daher nicht, wie vorhin, die Mittelebene und zwei conjugirte Ebenen zu den drei coordinirten Ebenen genommen werden.

\NFolio{MB2}{424}Im Folgenden wollen wir bloss noch den Fall, wenn dem System zwei Doppellinien zukommen, berücksichtigen, und einige Eigenschaften dieser Involution zunächst aus den Gleichungen (\(A\)) zu entwickeln suchen.

\SecKey{18-s10}§. 10. \emph{Wenn die Mittelebene, ein Punct \(A\) derselben, die Richtung, nach welcher der ihm conjugirte unendlich entfernte Punct \(A'\) liegt, und noch zwei mit \(A\) und \(A'\) nicht in einer Ebene enthaltene conjugirte Puncte \(B\) und \(B'\) gegeben sind, so kann man zu jedem anderen Puncte den ihm conjugirten finden.}

\Sp{Beweis}. Man nehme die Mittelebene zur Ebene der \(x\), \(y\), die Ebene \(AA'B\) zur Ebene der \(x\), \(z\), und die ihr conjugirte Ebene \(A'AB'\) zur Ebene der \(y\), \(z\). Durch \(B\) und \(B'\) ziehe man (vergl. \Go{or-fig-MB2_424.3}{Fig. 3}) mit \(AA'\) zwei Parallelen, welche die Mittelebene in \(C\) und \(D\) schneiden, so sind \(AC\), \(AD\), \(AA'\) die Axen der \(x\), \(y\), \(z\), und man hat für die conjugirten \(B\) und \(B'\)
\[x=AC,\quad y=0,\quad z=CB\]
und
\[x'=0,\quad y'=AD,\quad z'=DB';\]
folglich nach den Gleichungen (\(A\)), welchen ebenfalls die Mittelebene und zwei conjugirte Ebenen zu Grunde liegen,
\[CB.AD=g.AC,\quad CB.DB'=cg.\]

\Figs{\OneFig{MB2_424.3}{3}}
Mit den hieraus fliessenden Werthen von
\[c=\frac{AC}{AD}.DB'\text{ und }g=\frac{AD}{AC}.CB\]
kann man aber nach (\(A\)) zu jedem Puncte \((x, y, z)\) die Coordinaten \(x'\), \(y'\), \(z'\) des conjugirten Punctes berechnen.

\Sp{Zusatz}. Weil \(A'\), \(B\) und \(C\) in einer Geraden liegen, so müssen es auch \(A\), \(B'\) und der dem \(C\) conjugirte Punct \(C'\). Deshalb, und weil \(C\) in der Mittelebene liegt, ist \(C'\) der unendlich entfernte Punct der Geraden \(AB'\). Auf gleiche Art liegt der dem \(D\) conjugirte Punct \(D'\) unendlich entfernt in \(AB\) (vergl. \Go{or-fig-MB2_424.3}{Fig. 3}).

\SecKey{18-s11}§. 11. Hat man ein System von Punctepaaren, welche in collinearer Involution sind, so ist auch jedes diesem Systeme collineare System collinear involutorisch, so dass je zwei conjugirten Puncten des ersteren Systems zwei conjugirte im letzteren entsprechen. --- \NFolio{MB2}{425}Dies erhellt sogleich daraus, dass die collineare Involution in der Gleichheit gewisser Doppelverhältnisse besteht, und dass jedes Doppelverhältniss zwischen Puncten einer Figur dem Doppelverhältnisse zwischen den entsprechenden Puncten einer ihr collinearen Figur gleich ist.

Der Satz des \Go{or-18-s10}{§. 10} lässt sich hiermit folgendergestalt noch allgemeiner ausdrücken: Sind zwei Paare conjugirter Puncte \(A\), \(A'\) und \(B\), \(B'\), welche nicht in einer Ebene liegen, und zwei conjugirte resp. durch die Puncte \(A\) und \(A'\) des einen Paares gelegte Ebenen \(ACD\) und \(A'C'D'\) gegeben, so kann man zu jedem anderen Puncte \(P\) den ihm conjugirten \(P'\) finden. --- Denn construirt man zu dem Systeme der Puncte \(A\), \(A'\), \(B\), \(\ldots\), \(D'\) und \(P\) ein zweites ihm collineares \(a\), \(a'\), \(b\), \(\ldots\), \(d'\) und \(p\), in welchem die Ebene \(a'c'd'\) unendlich entfernt liegt, und daher \(acd\) die Mittelebene ist, so kann man nach \Go{or-18-s10}{§. 10} zu \(p\) den conjugirten Punct \(p'\) finden, und es wird der dem \(p'\) im ersten Systeme entsprechende Punct der gesuchte \(P'\) sein.

Weil endlich mit den nach letzterem Satze gegebenen Stücken zugleich die Durchschnitte \(C\) und \(D\) der Ebene \(ACD\) mit den Geraden \(A'B\) und \(A'B'\), sowie die Durchschnitte \(C'\) und \(D'\) von \(A'C'D'\) mit \(AB'\) und \(AB\) gegeben sind, und weil umgekehrt mit diesen vier Durchschnitten und den Puncten \(A\) und \(A'\) die zwei Ebenen \(ACD\) und \(A'C'D'\) gegeben sind, so können wir den letzteren Satz auch also fassen:

\emph{Soll ein räumliches System von Punctepaaren construirt werden, welche in collinearer Involution der zweiten Art} (\Go{or-18-s5}{§. 5}) \emph{sind, so kann man zwei solcher Paare \(A\), \(A'\) und \(B\), \(B'\), welche nicht in einer Ebene liegen, in den hiernach conjugirten Geraden \(A'B\), \(AB'\) ein drittes Paar \(C\), \(C'\), und in den conjugirten \(A'B'\), \(AB\) ein viertes Paar \(D\), \(D'\) willkürlich annehmen. Hiermit aber ist für jeden anderen Punct \(P\) des Raumes der ihm conjugirte Punct \(P'\) unzweideutig bestimmt.}

\SecKey{18-s12}§. 12. Der voranstehende aus den Gleichungen (\(A\)) entwickelte Satz scheint mir der wichtigste in Betreff der jetzt in Rede stehenden Involution zu sein, und ich will daher noch den folgenden rein geometrischen und deshalb den Gegenstand in noch helleres Licht setzenden Beweis des Satzes hinzufügen.

1) Bei der Construction eines Systemes von Puncten, welches einem gegebenen Systeme von Puncten im Raume collinear verwandt ist, können von fünf Puncten \(A\), \(B\), \(C\), \(D\), \(E\) des letzteren, von denen keine vier in einer Ebene liegen, die entsprechenden \(A'\), \(B'\), \(C'\), \(D'\), \(E'\) im ersteren nach Belieben genommen werden, nur dass auch von diesen keine vier in einer Ebene begriffen sind (Baryc. Calcul, \NFolio{MB2}{426}\GoV{I}{or-1.2-s231}{§. 231}). Auch kann man statt des einen der fünf Puncte \(A\), \(\ldots\), \(E\), etwa statt \(E\), die drei Puncte \(F\), \(G\), \(H\) als gegeben annehmen, in denen drei Kanten der Pyramide \(A\), \(B\), \(C\), \(D\), etwa \(AB\), \(BC\), \(CD\), von den durch \(E\) und die drei Gegenkanten \(CD\), \(DA\), \(AB\) zu legenden Ebenen geschnitten werden, weil umgekehrt mit \(F\), \(G\), \(H\) der Punct \(E\), als der gemeinschaftliche Punct der drei Ebenen \(CDF\), \(DAG\), \(ABH\) bestimmt ist.

Sind daher \(A\), \(B\), \(C\), \(D\) vier nicht in einer Ebene enthaltene Puncte eines gegebenen Systems, und \(F\), \(G\), \(H\) drei resp. in den Geraden \(AB\), \(BC\), \(CD\) liegende Puncte des Systems, so können bei der Construction eines dem gegebenen collinearen Systems die den vier ersteren Puncten entsprechenden \(A'\), \(B'\), \(C'\), \(D'\) willkürlich im Raume, nur nicht in einer Ebene, und die den drei letzteren entsprechenden \(F'\), \(G'\), \(H'\) willkürlich in den Geraden \(A'B'\), \(B'C'\), \(C'D'\) angenommen werden, und es lässt sich alsdann zu jedem achten Puncte des ersteren Systems der entsprechende im letzteren unzweideutig finden.

\Sic{99} Seien hiernach \(A\), \(A'\), \(B\), \(B'\), \(C\), \(C'\), \(D\) sieben Puncte des einen Systems \(\Sigma_1\), von denen die vier \(A\), \(A'\), \(B\), \(B'\) nicht in einer Ebene, die drei \(C\), \(C'\), \(D\) aber resp. in \(A'B\), \(AB'\), \(A'B'\) liegen. Den vier ersteren Puncten setze man im anderen Systeme \(\Sigma_2\) resp. \(A'\), \(A\), \(B'\), \(B\) entsprechend, so müssen die den drei letzteren entsprechenden Puncte resp. in \(AB'\), \(A'B\), \(AB\) enthalten sein. Von diesen drei Puncten seien die in \(AB'\) und \(A'B\) begriffenen \(C'\) und \(C\), und der in \(AB\) werde mit \(D'\) bezeichnet. Hiermit kann nach dem Vorigen für jeden anderen Punct des einen Systems der entsprechende im anderen gefunden werden, und wir wollen nun zunächst den dem \(D'\), als einem Puncte des Systems \(\Sigma_1\) entsprechenden und in \(A'B'\) liegenden Punct \(X\) des \(\Sigma_2\) zu bestimmen suchen.

3) Man lege durch \(D\) eine Gerade also, dass sie die \(CC'\) und \(AB\) zugleich schneide. Dieser Geraden, als einer dem Systeme \(\Sigma_1\) angehörigen, entspricht in \(\Sigma_2\) die durch \(D'\) gehende und die \(C'C\) und \(A'B'\) zugleich schneidende Gerade (vergl. \Go{or-fig-MB2_426.4}{Fig. 4}); und wenn erstere Gerade die \(AB\) in \(E\), und letztere die \(A'B'\) in \(E'\) trifft, so sind \(E\) und \(E'\) einander entsprechende Puncte resp. in \(\Sigma_1\) und \(\Sigma_2\). --- Die Relationsscale der bisher gedachten Puncte ist demnach
\[\begin{aligned}\Sigma_1&\ldots A\ A'\ B\ B'\ C\ C'\ D\ D'\ E,\\ \Sigma_2&\ldots A'\ A\ B'\ B\ C'\ C\ D'\ X\ E',\end{aligned}\] \NFolio{MB2}{427}und es ist folglich
\[(AED'B)=(A'E'XB'),\]
d. i.
\[\frac{AE.D'B}{ED'.BA}=\frac{A'E'.XB'}{E'X.B'A'}.\]

\Figs{\OneFig{MB2_426.4}{4}}
Weil aber jede der vier Geraden \(AB'\), \(ED\), \(D'E'\), \(BA'\) jede der drei Geraden \(AB\), \(C'C\), \(B'A'\) schneidet, so ist zugleich
\[(AED'B)=(B'DE'A')=(A'E'DB');\]
folglich
\[(A'E'XB')=(A'E'DB').\]
Mithin ist \(X\) identisch mit \(D\), und man hat in der Relationsscale \(X\) in \(D\) zu verwandeln. --- Hierdurch ist der erste Theil des obigen Satzes, dass nämlich die vier Paare \(A\) und \(A'\), \(\ldots\), \(D\) und \(D'\) stets in Involution sind, bewiesen.

4) Nach 1) lässt sich zu jedem Puncte \(P\) des Raumes ein Punct \(P'\) unzweideutig also bestimmen, dass
\[\EqKey{or-eq-1518-a}AA'BB'CC'DP\ascnode A'AB'BC'CD'P',\tag{\(a\)}\]
d. h. dass die Figuren auf den beiden Seiten des Zeichens \(\ascnode\) einander \Sp{collinear} sind, und dass somit \(P\) und \(P'\) einander entsprechende Puncte in \(\Sigma_1\) und \(\Sigma_2\) sind. Weil ferner dem \(D'\), als zu \(\Sigma_1\) gehörig, erwiesenermaassen \(D\) in \(\Sigma_2\) entspricht, so ist dann auch
\[AA'BB'CC'D'P\ascnode A'AB'BC'CDP'.\]
Hierfür aber kann man schreiben
\[AA'BB'CC'PD'\Sic{100}\ascnode A'AB'BC'CD'P,\]
und erkennt daraus in Verbindung mit \Go{or-eq-1518-a}{(\(a\))}, dass \(P\) und \(P'\) in \(\Sigma_1\) und \(\Sigma_2\) gegenseitig vertauscht werden können und somit einander conjugirt sind, --- welches der zweite Theil des zu beweisenden Satzes war.

\SecKey{18-s13}§. 13. Die Construction selbst, durch welche, wenn die vier Paare \(A\) und \(A'\), \(\ldots\) \(D\) und \(D'\), und ein beliebiger Punct \(P\) gegeben sind, der dem letzteren conjugirte \(P'\) bestimmt wird, kann folgendergestalt ausgeführt werden.

Nehmen wir zuerst an, dass \(P\) in einer der Seiten des Vierecks \(ABA'B'\), etwa in \(AB\), liegt, so liegt \(P'\) in der Gegenseite \(A'B'\), und dieses also, dass \((AD'BP)=(A'DB'P')\). Hierdurch aber ist das Verhältniss \(A'P':P'B'\), und damit \(P'\) selbst bestimmt.

Liegt der Punct \(P\) nicht in einer Seite des Vierecks \(ABA'B'\), so ziehe man durch ihn zwei Gerade, von denen die eine die Gegenseiten \(AB\) und \(A'B'\), es sei in \(Q\) und \(R\), die andere die Gegenseiten \NFolio{MB2}{428}\(AB'\) und \(A'B\), in \(S\) und \(T\), schneide, bestimme auf die eben gezeigte Weise zu \(Q\), \(R\), \(S\), \(T\) die resp. in \(A'B'\), \(AB\), \(A'B\), \(AB'\) liegenden conjugirten Puncte \(Q'\), \(R'\), \(S'\), \(T'\), und es werden \(Q'R'\) und \(S'T'\) sich in \(P'\) schneiden, da \(P\) der gegenseitige Durchschnitt von \(QR\) und \(ST\) ist.

In dem besonderen Falle, wenn \(P\) in einer der beiden Diagonalen des Vierecks, etwa in \(AA'\) liegt, ist dieses Verfahren nicht anwendbar. Man ziehe alsdann durch \(P\) in der Ebene des Dreiecks \(AA'B\) beliebig eine Gerade, und bestimme zu den Durchschnitten derselben mit den Seiten \(AB\) und \(A'B\) des Dreiecks die in \(A'B'\) und \(AB'\) enthaltenen conjugirten Puncte, so wird die durch die letztere\Sic{101} gelegte Gerade die \(AA'\) in \(P'\) treffen.

\SecKey{18-s14}§. 14. \Sp{Zusätze und Folgerungen}. \emph{a}) Jede der drei Geraden \(PST\), \(QAB\), \(RB'A'\) schneidet jede der drei Geraden \(PQR\), \(SAB'\), \(TBA'\), und es gibt daher ein hyperbolisches Hyperboloid, bei welchem erstere drei zu dem einen Systeme \(\sigma_1\), letztere drei zu dem anderen Systeme \(\sigma_2\) der diese Fläche bildenden Geraden gehören. Nun ist nach dem Gesetze der Collineation
\[(SAT'B')=(S'A'TB),\]
also auch
\[(SAT'B')=(TBS'A'),\]
und es sind daher auch \(S\) und \(T\), \(A\) und \(B\), \(T'\) und \(S'\), \(B'\) und \(A'\) Paare einander collinear entsprechender Puncte. Deshalb, und weil \(ST\), \(AB\), \(B'A'\) Gerade des Systems \(\sigma_1\) sind, gehört auch \(T'S'\) zu \(\sigma_1\). Eben so zeigt sich, dass \(R'Q\Sic{102}\) zu \(\sigma_2\) gehört; und es ist mithin (vergl. \Go{or-fig-MB2_428.5}{Fig. 5})
\[T'S'.R'Q',\]
d. i. \(P'\), ein Punct der durch das Viereck \(ABA'B'\) und den Punct \(P\) bestimmten hyperboloidischen Fläche.

Auf gleiche Art ist auch der jedem anderen Puncte \(X\) dieser Fläche conjugirte Punct \(X'\) in der Fläche begriffen, und die zwei durch \(X\) in der Fläche zu ziehenden Geraden sind beziehungsweise den zwei durch \(X'\) zu legenden conjugirt.

\Figs{\OneFig{MB2_428.5}{5}}
\emph{Sind demnach von den zwei Systemen von Geraden, welche sich auf der Fläche eines hyperbolischen Hyperboloids ziehen lassen, zwei Gerade (\(AB\) und \(A'B'\)) des einen Systems, und desgleichen zwei} \NFolio{MB2}{429}\emph{Gerade (\(AB'\) und \(A'B\)) des anderen, einander conjugirt, so sind überhaupt die Geraden eines jeden der beiden Systeme für sich, sowie auch alle Puncte der Fläche, paarweise einander conjugirt.}

\emph{b}) Seien \(a\) und \(a'\), \(b\) und \(b'\), \(c\) und \(c'\), u. s. w. Paare conjugirter Geraden, welche zu dem einen der beiden Systeme \(\sigma_1\) und \(\sigma_2\) gehören; \(l\) und \(l'\) zwei conjugirte Gerade des anderen Systems. Dem Begriffe der Involution gemäss ist alsdann
\[aa', bb', cc', \ldots, ll'\ascnode a'a, b'b, c'c, \ldots, l'l,\]
folglich auch
\[al, a'l, bl, b'l, cl, c'l, \ldots\ascnode a'l', al', b'l', bl', c'l', cl', \ldots,\]
wo \(al\) den Durchschnitt von \(a\) mit \(l\), u. s. w. bezeichnet.

Es ist aber nach der Natur des hyperbolischen Hyperboloids
\[a'l', al', b'l', bl', c'l', cl', \ldots\ascnode a'l, al, b'l, bl, c'l, cl, \ldots,\]
folglich
\[al, a'l, bl, b'l, \ldots\ascnode a'l, al, b'l, bl, \ldots\]
d. h. \emph{die Paare von Puncten, in welchen eine Gerade des einen Systems von Paaren conjugirter Geraden des anderen geschnitten wird, bilden eine Involution für sich.}

\SecKey{18-s15}§. 15. \Sp{Aufgabe}: \emph{Aus den zur Construction einer collinearen Involution im Raume willkürlich anzunehmenden acht Puncten, \(A\), \(\ldots\), \(D'\)} (\Go{or-18-s11}{§. 11} und \Go{or-18-s12}{12}), \emph{die Mittelebene \(\mu\) der Involution zu bestimmen.}

\Sp{Auflösung}. Da diese Ebene von den Puncten gebildet wird, welche den unendlich entfernten Puncten des Raumes conjugirt sind, so suche man nach \Go{or-18-s13}{§. 13} zu den unendlich entfernten Puncten dreier der vier Seiten des Vierecks \(ABA'B'\) die conjugirten Puncte, und es wird die durch letztere zu legende Ebene die gesuchte \(\mu\) sein.

Wir wollen hiernach gleich von vorn herein die Puncte \(C'\) in \(AB'\) und \(D'\) in \(AB\) unendlich entfernt, und somit \(C\) in \(A'B\) und \(D\) in \(A'B'\) als zwei Puncte der Mittelebene annehmen. Sind alsdann \(E'\), \(F'\) die unendlich entfernten Puncte in \(A'B\), \(A'B'\), und \(E\), \(F\) die ihnen conjugirten, also in \(AB'\), \(AB\) liegenden Puncte, so hat man die Gleichungen
\[(AEB'C')=(A'E'BC),\quad (AFBD')=(A'F'B'D),\]
welche sich wegen der unendlichen Entfernung von \(C'\), \(D'\), \(E'\), \(F'\) auf die einfachen Proportionen
\[AE:EB'=BC:CA',\quad AF:FB=B'D:DA'\] \NFolio{MB2}{430}reduciren. Indem man daher unter der Voraussetzung, dass die den \(C\) und \(D\) conjugirten Puncte unendlich entfernt liegen, des Vierecks \(ABA'B'\) Seiten \(AB'\) in \(E\) und \(AB\) in \(F\) nach denselben Verhältnissen theilt, nach welchen \(BA'\) in \(C\) und \(B'A'\) in \(D\) getheilt sind, liegen nicht nur \(C\) und \(D\) (vergl. \Go{or-fig-MB2_430.6}{Fig. 6}), sondern auch \(E\) und \(F\) in der Mittelebene, und die Lage der letzteren ist somit bestimmt.

Dass übrigens mit \(C\) und \(D\) die aus ihnen auf bewusste Weise abgeleiteten Puncte \(E\) und \(F\) in einer Ebene liegen, lässt sich auch folgendergestalt darthun. --- Weil \(C\), \(D\) Puncte der Ebene \(A'BB'\), und \(E\), \(F\) Puncte der Ebene \(ABB'\) sind, so schneiden \(CD\) und \(EF\) die Gerade \(BB'\), welches resp. in \(O\) und \(O_1\) geschehe, und man hat
\[\frac{B'D}{DA'}\cdot\frac{A'C}{CB}\cdot\frac{BO}{OB'}=-1\text{ und }\frac{B'E}{EA}\cdot\frac{AF}{FB}\cdot\frac{BO_1}{O_1B'}=-1,\]
woraus in Verbindung mit obigen Proportionen
\[BO:OB'=BO_1:O_1B'\]
folgt. Mithin sind \(O\) und \(O_1\) identisch; folglich u. s. w.~---

\Figs{\OneFig{MB2_430.6}{6}}
Auf gleiche Weise schneiden sich auch \(CF\), \(DE\), \(AA'\) in einem Puncte.

\SecKey{18-s16}§. 16. Die in \Go{or-18-s15}{§. 15} gemachte Annahme, dass \(C'\) und \(D'\) unendlich entfernt sein sollen, gewährt noch den Vortheil, dass man aus der Lage von \(C\) in \(A'B\) und von \(D\) in \(A'B'\) sogleich beurtheilen kann, ob die zwei Doppellinien der Involution reell oder imaginär sind. Denn da alsdann \(C\) und \(D\) zwei Puncte der Mittelebene \(\mu\) sind, so liegen \(A'\) und \(B\) auf einerlei oder verschiedenen Seiten von \(\mu\), je nachdem \(C\) ausserhalb oder zwischen \(A'\) und \(B\) liegt; und analoger Weise wird die Lage von \(A'\) und \(B'\) gegen \(\mu\) durch \(D\) bestimmt. Wenn folglich, je nachdem \(C\) ausserhalb oder zwischen \(A'\) und \(B\), auch \(D\) ausserhalb oder zwischen \(A'\) und \(B'\) liegt, so liegen die zwei conjugirten Puncte \(B\) und \(B'\) auf einerlei Seite von \(\mu\), und die zwei Doppellinien sind reell, imaginär dagegen, wenn \(C\) ausserhalb (zwischen) \(A'\) und \(B\), und \(D\) zwischen (ausserhalb) \(A'\) und \(B'\) liegt (vergl. \Go{or-18-s8}{§. 8}, Zusatz \emph{a}).

Um, wenn ersterer Fall stattfindet, die zwei dann reellen Doppellinien selbst zu finden, bemerke man zuvörderst, dass die Gerade \(BB'\) \NFolio{MB2}{431}von diesen Linien geschnitten und in den Durchschnitten selbst (vergl. \Go{or-fig-MB2_430.6}{Fig. 6}), welche \(K_1\) und \(K_2\) heissen, harmonisch getheilt wird (\Go{or-18-s8}{§. 8}, Zusatz \emph{b}), und dass, weil die zwei Doppellinien gleichweit und auf verschiedenen Seiten von \(\mu\) liegen, der Punct \(O\), gleich \(\mu.BB'\), der Mittelpunct von \(K_1K_2\) ist. Man hat hiernach
\[OK_1^{2}=OK_2^{2}=OB.OB',\]
wodurch sich die zwei in \(BB'\) gleichweit und auf verschiedenen Seiten von \(O\) abliegenden Puncte \(K_1\) und \(K_2\) finden lassen.

Weil endlich die zwei Doppellinien mit \(\mu\) parallel sind und gleicherweise wie von \(BB'\) auch von \(AA'\) geschnitten werden, so lege man durch \(K_1\) und \(K_2\) zwei mit der Mittelebene parallele Ebenen, nnd\Sic{103} es werden, wenn \(L_1\) und \(L_2\) die Durchschnitte derselben mit \(AA'\) bezeichnen, \(K_1L_1\) und \(K_2L_2\) die gesuchten Doppellinien sein.

\selectlanguage{german}\frenchspacing
\UnitStart{19}{No. 19}{19. Theorie der elementaren Verwandtschaft (1863)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~15 (1863). \emph{Gesammelte Werke}~II (1886), pp.~433--472}
\PaperTitle{\NFolio{MB2}{433}Theorie der elementaren Verwandtschaft.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1863, Bd. 15, p. 18--57.]}
\SecKey{19-s1}\NFolio{MB2}{435}§. 1. Zwei geometrische Figuren sollen einander \Sp{elementar verwandt} heissen, wenn jedem nach allen Dimensionen unendlich kleinen Elemente der einen Figur ein dergleichen Element in der anderen dergestalt entspricht, dass von je zwei an einander grenzenden Elementen der einen Figur die zwei ihnen entsprechenden Elemente der anderen ebenfalls zusammenstossen; oder, was dasselbe ausdrückt: wenn je einem Puncte der einen Figur ein Punct der anderen also entspricht, dass von je zwei einander unendlich nahen Puncten der einen auch die ihnen entsprechenden der anderen einander unendlich nahe sind.

Einer Linie kann hiernach nur eine Linie, einer Fläche nur eine Fläche, und einem körperlichen Raume nur ein körperlicher Raum elementar verwandt sein.

\SecKey{19-s2}§. 2. \emph{Jeder Linie \(l\), welche von endlicher Länge ist, ist jede andere Linie \(l'\) von endlicher Länge elementar verwandt.} Denn bezeichnen \(A\) und \(B\) die Endpuncte von \(l\), \(A'\) und \(B'\) die Endpuncte von \(l'\), und denkt man sich die Linie \(l\) von \(A\) bis \(B\) in Elemente zerlegt, so kann man sich die Linie \(l'\) von \(A'\) bis \(B'\) in gleichviel Elemente zertheilt vorstellen und kann den Elementen von \(l\) in ihrer Folge von \(A\) bis \(B\) die Elemente von \(l'\) in ihrer Folge von \(A'\) bis \(B'\), oder auch von \(B'\) bis \(A'\) entsprechend setzen. --- Hierbei werden also immer den zwei Endpuncten von \(l\) die zwei Endpuncte von \(l'\) entsprechen, und es steht in unserer Willkür, welchen der beiden Endpuncte von \(l'\) wir dem einen und welchen wir dem anderen Endpuncte von \(l\) entsprechend setzen wollen.

Wenn eine Linie von endlicher Länge eine geschlossene ist, und daher an jedes ihrer Elemente ohne Ausnahme zwei andere Elemente derselben grenzen, so wird jede andere in sich zurücklaufende Linie von endlicher Länge, und nur eine solche, der ersteren elementar verwandt sein.

\SecKey{19-s3}\NFolio{MB2}{436}§. 3. Gehen wir jetzt zu der elementaren Verwandtschaft zwischen \emph{Flächen} fort. Wir werden dieselben stets von endlicher Ausdehnung und damit, wenn sie begrenzt sind und nicht, wie etwa die Kugelfläche, nach allen Seiten hin in sich selbst zurücklaufen, ihre Grenzlinien als geschlossene Linien von endlicher Länge voraussetzen.

Zunächst wollen wir \emph{ebene} Flächen, als die einfachsten, mit einander vergleichen. Eine endliche und überall zusammenhängende ebene Fläche ist aber immer von einer, oder mehreren geschlossenen Linien begrenzt, deren jede wir weder sich selbst, noch eine der übrigen, wenn es deren mehrere sind, schneidend annehmen werden. Bei mehreren Grenzlinien wird stets eine alle die übrigen umschliessen, und jede der übrigen wird einen Theil der Ebene umgrenzen, welcher nicht mit zu der Fläche gehört. Erstere Grenzlinie wollen wir die \emph{äussere} und die übrigen die \emph{inneren} Grenzlinien nennen.

\SecKey{19-s4}§. 4. Sollen nun zwei ebene Flächen \(\alpha\) und \(\alpha'\) einander elementar verwandt sein, so kann einem Elemente von \(\alpha\), welches an eine der Grenzlinien von \(\alpha\) stösst, nicht ein Element von \(\alpha'\) entsprechen, welches im Inneren von \(\alpha'\) liegt, weil alle an letzteres Element ringsum grenzenden Elemente der Ebene von \(\alpha'\) Elemente von \(\alpha'\) selbst sind, während von den Elementen der Ebene von \(\alpha\), welche um ersteres Element herum liegen, nur ein Theil zu \(\alpha\) selbst gehört. Jedem Elemente an einer der Grenzen der Fläche \(\alpha\) entspricht daher ein Grenzelement der Fläche \(\alpha'\).

Es wird daher auch von jedem Puncte \(P\), welcher in einer Grenzlinie \(l\) von \(\alpha\) liegt, der entsprechende Punct \(P'\) in einer der Grenzlinien von \(\alpha'\) anzunehmen sein; und wenn \(l'\) diese letztere heisst, und ein dem \(P\) unendlich naher Punct \(Q\) gleichfalls in \(l\) begriffen ist, so wird der entsprechende Punct \(Q'\) dem \(P'\) unendlich nahe sein und deshalb in keiner anderen Grenzlinie als in \(l'\) sich finden.

Jedem Elemente \(PQ\) einer Grenzlinie \(l\) von \(\alpha\) entspricht daher ein Element \(P'Q'\) einer Grenzlinie \(l'\) von \(\alpha'\); und es werden daher, wenn \(P\), \(Q\), \(R\), \(S\), \(\ldots\) eine Reihe unendlich nahe auf einander folgender Puncte in \(l\) ist, die ihnen entsprechenden Puncte \(P'\), \(Q'\), \(R'\), \(S'\), \(\ldots\) in unendlicher Nähe in \(l'\) auf einander folgen. Mithin werden \(l\) und \(l'\) selbst einander entsprechende Linien sein; d. h. \emph{jeder Grenzlinie von \(\alpha\) entspricht eine Grenzlinie von \(\alpha'\);} woraus wir zuletzt noch schliessen, \emph{dass von zwei elementar verwandten ebenen Flächen die eine von derselben Anzahl geschlossener Linien, wie die andere, begrenzt sein muss.}

\SecKey{19-s5}\NFolio{MB2}{437}§. 5. Diese Bedingung ist aber zur elementaren Verwandtschaft zweier ebenen Flächen nicht bloss nothwendig, sondern auch hinreichend. Denn wird die Fläche \(\alpha\)

1) nur von \emph{einer Grenzlinie \(f\)}, und daher auch die \(\alpha'\) nur von einer \(f'\) umschlossen, so nehme man in \(\alpha\) innerhalb \(f\) beliebigwo einen Punct \(A\) an und denke sich, was immer möglich ist, in \(\alpha\) um diesen Punct ein System von \(m\) \((=\infty)\) geschlossenen Linien \(f_1\), \(f_2\), \(\ldots\), \(f_m\) construirt (vergl. \Go{or-fig-MB2_437.1}{Fig. 1}), von denen die erste \(f_1\) den Punct \(A\) in unendlicher Nähe umschliesst, und jede von der nächstfolgenden, die letzte \(f_m\) von \(f\) selbst, in unendlicher Nähe umschlossen wird, und zerlege somit die Fläche \(\alpha\) in das von \(f_1\) begrenzte Flächenelement und in \(m\) unendlich schmale Ringe \(f_1f_2\), \(f_2f_3\), \(\ldots\), \(f_mf\).

\Figs{\OneFig{MB2_437.1}{1}}
Man theile ferner die Linie \(f\), von einem beliebigen Puncte \(F_1\) derselben ausgehend, in \(n\) \((=\infty)\) Elemente \(F_1F_2\), \(F_2F_3\), \(\ldots\), \(F_nF_1\) und ziehe von den Theilungspuncten \(F_1\), \(F_2\), \(\ldots\), \(F_n\) in der Fläche \(\alpha\) nach dem Puncte \(A\) derselben \(n\) Linien \(F_1A\), \(F_2A\), \(\ldots\), \(F_nA\) also, dass je zwei cyklisch nächstfolgende derselben, ebenso wie bei \(f\), auch von \(f\) bis \(A\) hin einander unendlich nahe bleiben, und dass somit die Fläche \(\alpha\) in \(n\) unendlich schmale Sectoren \(F_1AF_2\), \(\ldots\), \(F_nAF_1\) zertheilt wird.

Ganz auf dieselbe Weise zerlege man die von \(f'\) begrenzte Fläche \(\alpha'\) nach willkürlicher Annahme eines Punctes \(A'\) innerhalb \(f'\) und eines Punctes \(F_1'\) in \(f'\) selbst, das einemal durch \(m\) geschlossene Linien \(f_1'\), \(f_2'\), \(\ldots\), \(f_m'\) in ein von \(f_1'\) umgrenztes und den Punct \(A'\) einschliessendes Flächenelement und in \(m\) unendlich schmale Ringe \(f_1'f_2'\), \(f_2'f_3'\), \(\ldots\), \(f_m'f'\), das andere Mal, nachdem man die geschlossene Linie \(f'\) von \(F_1'\) aus in \(n\) Elemente \(F_1'F_2'\), \(F_2'F_3'\), \(\ldots\), \(F_n'F_1'\) getheilt hat, durch \(n\) Linien \(A'F_1'\), \(A'F_2'\), \(\ldots\), \(A'F_n'\) in \(n\) unendlich schmale Sectoren \(F_1'A'F_2'\), \(\ldots\), \(F_n'A\Sic{104}F_1'\).

Indem man nun schliesslich in jeder der beiden Flächen \(\alpha\) und \(\alpha'\) die Ringe und die Sectoren nach der bemerkten Ordnung zählt und hiernach dem Elemente, welches der \(p\)te Ring und der \(q\)te Sector von \(\alpha\) gemein haben, das gemeinsame Element des \(p\)ten Ringes und des \(q\)ten Sectors von \(\alpha'\), sowie auch dem von \(f_1\) umschlossenen Elemente von \(\alpha\) das von \(f_1'\) umschlossene von \(\alpha'\), entsprechend setzt, so werden, wie es die Definition der elementaren Verwandtschaft verlangt, von je zwei aneinander grenzenden Elementen von \(\alpha\) auch die zwei ihnen in \(\alpha'\) entsprechenden eine gemeinsame Grenze haben.

\NFolio{MB2}{438}2) Ein ähnliches Verfahren lässt sich anwenden, um die elementare Verwandtschaft der Flächen \(\alpha\) und \(\alpha'\) darzuthun, wenn \(\alpha\) \emph{zwei Grenzlinien \(f\), \(g\)}, und daher auch \(\alpha'\) zwei dergleichen den ersteren entsprechende \(f'\), \(g'\) hat. Denn man kann erstens die von \(f\), \(g\) begrenzte Fläche \(\alpha\) durch \(m-1\) geschlossene und einander umschliessende Linien in \(m\) unendlich schmale Ringe zerlegen, von denen, wenn \(f\) die äussere und \(g\) die innere Grenze von \(\alpha\) ist, der erste Ring die Linie \(f\) zur äusseren Grenze, und der letzte die \(g\) zur inneren hat. Ist ferner \(F_1\) ein beliebiger Punct in \(f\), \(G_1\) ein beliebiger in \(g\), und theilt man die \(f\) von \(F_1\) aus in \(n\) Elemente \(F_1F_2\), \(\ldots\), \(F_nF_1\), und die \(g\) von \(G_1\) aus nach demselben Sinne herum, wie die \(f\), in \(n\) Elemente \(G_1G_2\), \(\ldots\), \(G_nG_1\), so kann man durch Ziehung von \(n\) einander nicht schneidenden Linien \(F_1G_1\), \(F_2G_2\), \(\ldots\), \(F_nG_n\) die Fläche \(\alpha\) in \(n\) unendlich schmale Streifen, und folglich in Verbindung mit jenen \(m\) Ringen in \(mn\) Elemente zerlegen.

Man wiederhole jetzt dieselbe Construction bei \(\alpha'\) und zerlege somit auch diese Fläche in \(m\) Ringe und \(n\) Streifen, und dadurch in \(mn\) Elemente; und wenn man nun, wie in 1), je zwei dieser Ele-\Sic{105} in \(\alpha\) und \(\alpha'\), welche in gleichvielten Ringen und in gleichvielten Streifen von \(\alpha\) und \(\alpha'\) liegen, einander entsprechend setzt, so werden die zwei Flächen in die verlangte elementar verwandtschaftliche Beziehung gebracht sein.

Zugleich erhellt hieraus, dass, wenn, gemäss der vorigen Annahme, \(f\) die äussere und \(g\) die innere Grenzlinie von \(\alpha\) ist, deshalb nicht auch \(f'\) die äussere und \(g'\) die innere Grenzlinie von \(\alpha'\) sein muss, sondern auch \(g'\) zur äusseren u. s. w. genommen werden kann, und dass es daher in unserer Willkür steht, welche von beiden Grenzlinien der einen Ebene\Sic{106} der einen und welche damit der anderen Grenzlinie der anderen Fläche entsprechen soll.

3) Betrachten wir jetzt zwei ebene Flächen \(\alpha\) und \(\alpha'\), deren jede von \emph{drei Grenzlinien} umschlossen ist: \(\alpha\) von \(f\), \(g\), \(h\) und \(\alpha'\) von \(f'\), \(g'\), \(h'\). Man verbinde (vergl. \Go{or-fig-MB2_438.2}{Fig. 2}) zwei beliebige Puncte \(P\) und \(Q\) der Grenzlinie \(f\), welche die äussere von \(\alpha\) sei, durch eine in \(\alpha\) enthaltene und zwischen \(g\) und \(h\) hindurchgehende Linie \(u\). Von den zwei Theilen der Linie \(f\), in welche sie durch \(P\) und \(Q\) getheilt wird, nenne man \(v\) (\(w\)) denjenigen, welcher mit \(g\) (\(h\)) auf einerlei Seite von \(u\) liegt. Solchergestalt wird \(\alpha\) in zwei Flächen zerlegt, von welchen die eine \(uv\), \(g\) die aus \(u\) und \(v\) zusammengesetzte Linie \(uv\) zur äusseren und die \NFolio{MB2}{439}\(g\) zur inneren Grenze, die andere \(uw\), \(h\) die Linie \(uw\) zur äusseren und die \(h\) zur inneren Grenze hat.

\Figs{\OneFig{MB2_438.2}{2}}
Ist nun auch bei der Fläche \(\alpha'\) die der \(f\) entsprechende Grenzlinie \(f'\) die äussere, so kann man die so eben bei \(\alpha\) gemachte Construction vollkommen auch bei \(\alpha'\) anstellen, kann also nach Annahme zweier Puncte \(P'\) und \(Q'\) und durch Ziehung einer Linie \(u'\) von \(P'\) nach \(Q'\) die \(\alpha'\) in zwei Theile \(u'v'\), \(g'\) und \(u'w'\), \(h'\) sondern, deren jeder zwei Grenzlinien hat, und welche beide dieselbe gegenseitige Lage wie \(uv\), \(g\) und \(uw\), \(h\) haben.

Nach 2) kann man aber sowohl die Flächen \(uv\), \(g\) und \(u'v'\), \(g'\), als die \(uw\), \(h\) und \(u'w'\), \(h'\) als elementar verwandt betrachten, und wenn man hierbei den Puncten von \(u\) das eine wie das andere Mal die nämlichen Puncte von \(u'\) entsprechend setzt, so werden auch die Summen \(uv, g+uw, h\) und \(u'v', g'+u'w', h'\), d. i. \(\alpha\) und \(\alpha'\) selbst in elementar verwandtschaftliche Beziehung gebracht sein.

In dem Falle, wenn, wie vorhin, \(f\) die äussere Grenze der Fläche \(\alpha\) ist, die Fläche \(\alpha'\) aber nicht die der \(f\) entsprechende Linie \(f'\), sondern etwa \(g'\) zur äusseren Grenze hat (vergl. \Go{or-fig-MB2_439.3}{Fig. 3}), wird \(\alpha'\) durch die nach der vorigen Regel gezogene Linie \(u'\) ebenso wie vorhin in die zwei Flächen \(u'v'\), \(g'\) und \(u'w'\), \(h'\) getheilt, nur dass dann von der ersteren derselben \(u'v'\) die innere, und \(g'\) die äussere Grenze ist. Nichtsdestoweniger aber wird man, zufolge des am Ende von 2) Bemerkten, ebenso wie \(u'w'\), \(h'\) mit \(uw\), \(h\), auch \(u'v'\), \(g'\) mit \(uv\), \(g\), und deshalb \(\alpha'\) mit \(\alpha\) selbst elementar verwandt setzen können.

\emph{Zwei ebene Flächen, deren jede drei Grenzlinien hat, sind demnach immer einander elementar verwandt, wie man auch je eine Grenzlinie der einen Fläche je einer Grenzlinie der anderen Fläche entsprechend setzen mag.}

4) \emph{Derselbe Satz gilt aber auch von zwei ebenen Flächen, deren jede von vier, oder von fünf, u. s. w. Linien begrenzt ist.} Denn sind \(f\), \(g\), \(h\), \(i\) die Grenzlinien von \(\alpha\), und \(f'\), \(g'\), \(h'\), \(i'\) die Grenzlinien von \(\alpha'\), so ziehe man, wie dies immer geschehen kann, in der Fläche \(\alpha\) eine geschlosse\Sic{107} Linie \(x\), welche zwei der vier Linien \(f\), \(g\), \(h\), \(i\), etwa \(f\) und \(g\), auf der einen und die beiden übrigen \(h\) und \(i\) auf der anderen Seite von sich liegen hat und somit die Fläche in die zwei Theile \(fgx\) und \(xhi\) zerlegt. Theilt man nun auf gleiche Art die Fläche \(\alpha'\) durch die geschlossene Linie \(x'\) in die zwei Theile \(f'g'x'\) und \(x'h'i'\), so kann man nach 3) den Theil \(f'g'x'\) dem \(fgx\) \NFolio{MB2}{440}und den Theil \(x'h'i'\) dem \(xhi\) elementar verwandt setzen; und wenn man hierbei den Puncten von \(x\) jedesmal die nämlichen Puncte von \(x'\) entsprechend annimmt, so werden auch \(fghi\) und \(f'g'h'i'\), d. i. \(\alpha\) und \(\alpha'\) selbst, in elementar verwandtschaftliche Beziehung gebracht sein.

\Figs{\OneFig{MB2_439.3}{3}}
Aehnlicherweise lässt sich die elementare Verwandtschaft je zweier von fünf, oder noch mehreren Linien begrenzter ebener Flächen darthun, da z. B. eine von fünf Linien begrenzte Fläche \(fghik\) sich durch eine geschlossene Linie \(x\) in zwei von drei und von vier Linien begrenzte Flächen \(fgx\) und \(xhik\) theilen lässt, und für diese einzeln die verwandtschaftliche Beziehung bereits erwiesen ist.

\ShortRule
\SecKey{19-s6}§. 6. Wir wollen jetzt die Bedingungen in Untersuchung nehmen, unter denen zwei nach allen Seiten hin in sich zurücklaufende Flächen, oder kurz zwei \emph{geschlossene Flächen}, einander elementar verwandt sind. Denn da bei Flächen dieser Art die Mannigfaltigkeit der Formen unendlich grösser, als bei geschlossenen Linien ist, so ist es schon im Voraus sehr wahrscheinlich, dass nicht ebenso, wie je zwei geschlossene Linien, auch je zwei geschlossene Flächen einander elementar verwandt sein werden. Die Folge wird dieses bestätigen, nachdem vorher eine Methode entwickelt worden, mittelst welcher die Form einer geschlossenen Fläche, soweit als es zum Folgenden erforderlich ist, durch ein einfaches Schema dargestellt werden kann.

Zu einer geschlossenen Fläche \(\varphi\), die man sich der leichteren Auffassung willen als stetig gekrümmt und sich selbst nicht schneidend vorstelle, denke man sich eine etwa horizontale Ebene \(\varepsilon\) hinzu, welche in ihrer anfänglichen Lage \(\varepsilon_0\) der Fläche \(\varphi\) in keinem Puncte begegne und sie daher ganz auf einer Seite, es sei auf der unteren, von sich liegen habe. Werde diese Ebene \(\varepsilon\) parallel mit sich nach unten fortgeführt, bis zuletzt die Fläche \(\varphi\) ganz auf der oberen Seite von \(\varepsilon\) liegt, so wird das erste Zusammentreffen von \(\varepsilon\) mit \(\varphi\), desgleichen auch das letzte, eine blosse Berührung sein. Zwischen diese zwei Berührungen können auch noch mehrere andere fallen. Immer aber wird \(\varphi\) von \(\varepsilon\) zwischen je zwei nächstfolgenden Berührungen in einer oder mehreren geschlossenen und weder sich selbst, noch einander schneidenden Linien geschnitten werden. Ohne Beeinträchtigung der Allgemeinheit können und wollen wir hierbei annehmen, dass in keine Lage von \(\varepsilon\) zwei oder mehrere Berührungen zugleich \NFolio{MB2}{441}fallen. Auch wollen wir noch setzen, dass jede Berührung immer nur in einem Puncte, nicht in einer Linie geschieht, und eine gewöhnliche, also entweder eine elliptische, oder eine hyperbolische ist.

Hiernach werden die erste und die letzte aller Berührungen stets elliptisch sein, und \(\varphi\) wird von \(\varepsilon\) sowohl zwischen der ersten und zweiten, als zwischen der vorletzten und letzten Berührung nur in \emph{einer} geschlossenen Linie geschnitten werden. Wenn ferner irgend eine Lage der sich parallel nach unten bewegenden Ebene zwischen der ersten und der zweiten Berührung mit \(\varepsilon_1\), irgend eine zwischen der zweiten und dritten mit \(\varepsilon_2\), u. s. w. bezeichnet wird, so dass zwischen \(\varepsilon_0\) und \(\varepsilon_1\) die erste Berührung, zwischen \(\varepsilon_1\) und \(\varepsilon_2\) die zweite, u. s. w. fällt, so werden in je zwei nächstfolgenden dieser Lagen von \(\varepsilon\), wie in \(\varepsilon_m\) und \(\varepsilon_{m+1}\), die Zahlen der in sie fallenden Durchschnittslinien mit \(\varphi\) stets um die Einheit von einander verschieden sein. Indem sich nämlich \(\varepsilon\) von \(\varepsilon_m\) bis \(\varepsilon_{m+1}\) parallel nach unten hin fortbewegt, bewegen sich auch die in \(\varepsilon_m\) enthaltenen Durchschnittslinien parallel fort, obwohl im Allgemeinen mit Veränderung ihrer Gestalt, und sind daher auch in \(\varepsilon_{m+1}\) wieder anzutreffen, nur dass entweder

1) eine in \(\varepsilon_m\) noch nicht vorhandene Linie in \(\varepsilon_{m+1}\) hinzugetreten ist, oder

2) eine der in \(\varepsilon_m\) sich vorfindenden Linien in \(\varepsilon_{m+1}\) verschwunden ist, oder

3) eine der Linien in \(\varepsilon_m\) sich in \(\varepsilon_{m+1}\) in zwei getheilt hat, oder endlich

4) zwei der in \(\varepsilon_m\) begriffenen Linien sich in \(\varepsilon_{m+1}\) zu einer vereinigt haben.

Der erste oder der zweite dieser vier Fälle hat statt, wenn die zwischen \(\varepsilon_m\) und \(\varepsilon_{m+1}\) stattfindende Berührung eine elliptische ist; der dritte oder der vierte Fall tritt ein, wenn die gedachte Berührung eine hyperbolische ist.

Nachfolgende Beispiele werden dies in noch helleres Licht setzen.

\SecKey{19-s7}§. 7. 1) \Sp{Beispiel}. Sei \(\varphi'\) eine Kugelfläche, und \(\varepsilon_0\) eine sie nicht treffende Ebene, so wird eine mit \(\varepsilon_0\) anfangs zusammenfallende und hierauf parallel mit \(\varepsilon_0\) nach der Fläche \(\varphi'\) hin sich bewegende Ebene \(\varepsilon\) sie zweimal elliptisch (oder vielmehr kreisförmig) berühren, in jeder Zwischenlage, dergleichen \(\varepsilon_1\) eine sei, sie in einem Kreise schneiden und in jeder Lage \(\varepsilon_2\), welche über die zweite Berührung hinausfällt, ihr nicht mehr begegnen. --- Die Zahlen der Durchschnittslinien in \(\varepsilon_0\), \(\varepsilon_1\), \(\varepsilon_2\) sind daher resp. 0, 1, 0.

\NFolio{MB2}{442}2) Bedeute \(\varphi''\) die Fläche eines hufeisenförmig gekrümmten Körpers, dessen zwei Schenkel nach oben gerichtet und von ungleicher Länge sind. Sei \(A\) der oberste Punct des längeren Schenkels, \(B\) der oberste des kürzeren, \(C\) der unterste Punct innerhalb der beiden Schenkel, und \(D\) der unterste Punct ausserhalb und damit der unterste der ganzen Fläche. Eine horizontal von oben nach unten sich bewegende Ebene (vergl. \Go{or-fig-MB2_442.4}{Fig. 4}) wird hiernach die Fläche successive in \(A\), \(B\), \(C\), \(D\) berühren, und zwar in \(A\), \(B\), \(D\) elliptisch, in \(C\) hyperbolisch, und zwischen diesen Berührungen sie in einer, in zwei, und dann wieder in einer geschlossenen Linie schneiden. Der Punct \(A\) der ersten elliptischen Berührung erweitert sich nämlich zunächst in eine geschlossene Linie, zu welcher nach der zweiten elliptischen Berührung in \(B\) noch eine dergleichen hinzutritt. Diese zwei ziehen sich nach der hyperbolischen Berührung in \(C\) in eine wieder zusammen, und diese eine reducirt sich zuletzt auf den dritten elliptischen Berührungspunct \(D\). Sind daher \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\) irgend welche Lagen von \(\varepsilon\) zwischen \(A\) und \(B\), zwischen \(B\) und \(C\), zwischen \(C\) und \(D\) und ist \(\varepsilon_0\) eine Lage von \(\varepsilon\) vor \(A\), und liegt \(\varepsilon_4\) über \(D\) hinaus, so wird \(\varphi''\) von \(\varepsilon_0\), \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\), \(\varepsilon_4\) in 0, 1, 2, 1, 0 geschlossenen Linien geschnitten.

\Figs{\OneFig{MB2_442.4}{4}}
3) Wird eine Ebene um eine in ihr enthaltene Gerade \(x\), als um eine Axe, gedreht, so erzeugt ein in der Ebene beschriebener und der Axe nicht begegnender Kreis \(k\) eine Ringfläche \(\varphi'''\), welche in nebenstehender \Go{or-fig-MB2_442.5}{Fig. 5} durch zwei concentrische Kreise angedeutet ist. Es sind dies die Durchschnitte von \(\varphi'''\) mit der Ebene \(\lambda\) des vom Mittelpuncte des \(k\) beschriebenen Kreises (in \Go{or-fig-MB2_442.5}{Fig. 5} mit der Ebene des Papieres), und die Axe \(x\) fällt mit der gemeinsamen Axe der zwei concentrischen Kreise zusammen. Denken wir uns nun die Ebene \(\lambda\) vertical, also die Axe \(x\) horizontal, und wird eine horizontale Ebene \(\varepsilon\), horizontal bleibend, aus ihrer anfänglichen oberhalb \(\varphi'''\) befindlichen Lage \(\varepsilon_0\) nach unten \NFolio{MB2}{443}hin fortgeführt, so berührt sie die \(\varphi'''\) viermal hinter einander in \(A\), \(B\), \(C\), \(D\), und dieses in \(A\) und \(D\) elliptisch, in \(B\) und \(C\) hyperbolisch; und wenn \(\varepsilon_0\), \(\ldots\), \(\varepsilon_4\) in Bezug auf \(A\), \(..\), \(D\) dieselbe Bedeutung wie vorhin haben, so sind, gleichfalls wie vorhin, und wie man aus der Figur ersieht, die Zahlen der in diesen vier\Sic{108} Lagen von \(\varepsilon\) enthaltenen Durchschnittslinien mit \(\varphi'''\), gleich 0, 1, 2, 1, 0.

\Figs{\OneFig{MB2_442.5}{5}}
\SecKey{19-s8}§. 8. Man schreibe nun in Bezug auf jede der Ebenen \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\), \(\ldots\) die in ihr enthaltenen Durchschnittslinien mit der Fläche \(\varphi\), --- jede Linie durch einen einfachen Buchstaben ausgedrückt, --- in eine horizontale Reihe und setze diese Reihen in derselben Ordnung unter einander, in welcher die Ebenen auf einander folgen.

Auf diese Weise gibt jede der beiden Flächen \(\varphi''\) und \(\varphi'''\), wenn wir die eine in \(\varepsilon_1\) enthaltene Linie (vergl. \Go{or-fig-MB2_442.4}{Figg. 4}, \Go{or-fig-MB2_442.5}{5}) mit \(a\), die zwei in \(\varepsilon_2\) enthaltenen mit \(b\), \(c\) und die eine in \(\varepsilon_3\) mit \(d\) bezeichnen, das Schema:
\[\begin{array}{c|c}\varepsilon_1&a\\ \varepsilon_2&bc\\ \varepsilon_3&d\end{array}\]

Nun wird die Fläche \(\varphi\) von den Ebenen \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) in mehrere Theile zerlegt, von denen jeder entweder von einer, oder von zwei, oder von drei der Durchschnittslinien von \(\varphi\) mit den \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) begrenzt wird.

Ist nämlich die zwischen \(\varepsilon_m\) und \(\varepsilon_{m+1}\) fallende Berührung eine elliptische, und \(A\) der Berührungspunct, so ist eben deshalb entweder in \(\varepsilon_m\) eine Durchschnittslinie \(f\) vorhanden, die sich bei der Herabbewegung der \(\varepsilon\) von \(\varepsilon_m\) bis \(A\) in den Punct \(A\) zusammenzieht; oder es findet sich in \(\varepsilon_{m+1}\) eine Linie \(g\), zu welcher sich der Punct \(A\) bei der Bewegung der \(\varepsilon\) von \(A\) bis \(\varepsilon_{m+1}\) ausdehnt. In beiden Fällen gibt es daher zwischen \(\varepsilon_m\) und \(\varepsilon_{m+1}\) einen von nur einer Linie, von \(f\), oder von \(g\), begrenzten und resp. von \(f\) bis \(A\), oder von \(A\) bis \(g\) sich erstreckenden Flächentheil.

Ist aber die Berührung zwischen \(\varepsilon_m\) und \(\varepsilon_{m+1}\) eine hyperbolische, so fällt zwischen diese zwei Ebenen ein von drei Linien begrenzter Flächentheil, indem dann entweder eine in \(\varepsilon_m\) befindliche Linie \(f\) sich in \(\varepsilon_{m+1}\) in zwei, in \(g\) und \(h\), zertheilt, oder zwei Linien \(f\) und \(g\) in \(\varepsilon_m\) zu einer \(h\) in \(\varepsilon_{m+1}\) zusammengehen.

Wenn endlich eine Durchschnittslinie \(f\) von \(\varepsilon_m\) mit \(\varphi\) bei der Bewegung der Ebene \(\varepsilon\) von \(\varepsilon_m\) bis \(\varepsilon_{m+1}\) eine einfache geschlossene Linie bleibt und in \(\varepsilon_{m+1}\) \(g\) genannt wird, so ist eben dadurch ein von zwei Linien \(f\) und \(g\) begrenzter Flächentheil entstanden.

\NFolio{MB2}{444}Diese Flächentheile sollen, je nachdem sie von einer Linie \(f\), oder von zweien \(f\) und \(g\), oder von dreien \(f\), \(g\) und \(h\) begrenzt sind, durch
\[(f), (fg), (fgh)\]
ausgedrückt und im Folgenden der Kürze willen \Sp{Unionen}, \Sp{Binionen}, \Sp{Ternionen} genannt werden.

Wir wollen nun in unserem Schema zwischen je zwei nächstfolgende Reihen von Grenzlinien die Ausdrücke der Flächentheile, welche durch diese Grenzlinien bestimmt werden, zur Rechten hinzufügen, über und unter diese neuen von den Flächentheilen gebildeten Reihen aber die zwei allein noch fehlenden Flächentheile setzen, welche über der ersten \(\varepsilon_1\) und unter der letzten der Ebenen \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) liegen und resp. die erste und die letzte aller Durchschnittslinien zu Grenzen haben.

Das vorige für \(\varphi''\) und für \(\varphi'''\) zugleich geltende Schema ist hiernach also zu vervollständigen:
\[\text{für }\varphi''\quad \begin{array}{c|c|l}\begin{array}{c}\varepsilon_1\\ \varepsilon_2\\ \varepsilon_3\end{array}&\begin{array}{c}a\\ bc\\ d\end{array}&\begin{array}{l}(a)\\ (ab)\ (c)\\ (bcd)\\ (d)\end{array}\end{array};\quad \text{für }\varphi'''\quad \begin{array}{c|c|l}\begin{array}{c}\varepsilon_1\\ \varepsilon_2\\ \varepsilon_3\end{array}&\begin{array}{c}a\\ bc\\ d\end{array}&\begin{array}{l}(a)\\ (abc)\\ (bcd)\\ (d)\end{array}\end{array};\]
und es ist daher die Fläche
\[\varphi''=(a)+(ab)+(c)+(bcd)+(d),\]
die Fläche
\[\varphi'''=(a)+(abc)+(bcd)+(d).\]

Die Kugelfläche \(\varphi'\) des \Go{or-19-s7}{§. 7} hat das Schema
\[\begin{array}{c|c|l}\varepsilon_1&a&\begin{array}{l}(a)\\ (a)\end{array}\end{array};\]
mithin kommt
\[\varphi'=(a)+(a);\]
d. h. wir denken uns diese Fläche aus zwei Theilen bestehend, welche den Kreis \(a\) zur gemeinsamen Grenzlinie haben, und welche daher, obgleich von einander verschieden, dennoch einerlei Bezeichnung \((a)\) erhalten.

\SecKey{19-s9}§. 9. Noch zwei Beispiele für Schemata geschlossener Flächen sind:
\NFolio{MB2}{445}\[\varphi^{\text{IV}}\left\{\begin{array}{l|l}\begin{array}{l}a\\ bc\\ def\\ gh\\ ikl\\ mn\\ o\end{array}&\begin{array}{l}(a)\\ (ab)\ (c)\\ (bde)\ (cf)\\ (eh)\ (dfg)\\ (hk)\ (gi)\ (l)\\ (ikm)\ (ln)\\ (mno)\\ (o)\end{array}\end{array}\right.,\quad \varphi^{\text{V}}\left\{\begin{array}{l|l}\begin{array}{l}a\\ bc\\ def\\ ghik\\ lmn\\ op\\ q\end{array}&\begin{array}{l}(a)\\ (abc)\\ (bd)\ (cef)\\ (dgh)\ (ei)\ (fk)\\ (gl)\ (him)\ (kn)\\ (lmo)\ (np)\\ (opq)\\ (q)\end{array}\end{array}\right.,\]
womit man die nachstehenden beiden Figuren vergleichen mag:

\Figs{\OneFig{MB2_445.6}{6}}
\Figs{\OneFig{MB2_445.7}{7}}
Ich habe diese Beispiele hinzugesetzt, um desto deutlicher die bei einem solchen Schema stets obwaltenden Gesetze erkennen zu lassen. Diese Gesetze sind folgende:

1) Alle Linien aller Linienreihen sind von einander verschieden.

2) Die erste und die letzte aller Linienreihen besteht aus nur einer Linie.

3) Bei drei oder mehreren Linienreihen sind die Zahlen der Linien je zweier nächstfolgender Reihen um die Einheit verschieden (\Go{or-19-s6}{§. 6} gegen Ende). Die Zahlen der Linien in den auf einander folgenden Reihen sind daher abwechselnd ungerade und gerade; und da die Linienzahl in der ersten sowohl, als in der letzten ungerade, nämlich gleich 1 ist, so ist die Zahl der Linienreihen selbst ungerade. Zwischen je zweien dieser Reihen liegt aber eine Berührung von \(\varphi\) mit \(\varepsilon\), und noch eine vor der ersten und eine nach der letzten Reihe. Mithin ist die Zahl aller Berührungen eine gerade, d. h. \emph{eine stetig gekrümmte geschlossene Fläche wird von einer parallel sich fortbewegenden Ebene in einer geraden Anzahl von Puncten berührt.}

\NFolio{MB2}{446}4) Was die in jedem Schema auf die Linienreihen zur Rechten folgenden Reihen von Flächentheilen anlangt, so seien \(\pi\) und \(\varrho\) irgend zwei nächstfolgende Linienreihen, und \(q\) die zwischen sie fallende Reihe von Flächentheilen. Alsdann ist \(q\) aus allen Linien von \(\pi\) und \(\varrho\) zusammengesetzt. Jede Linie des Schemas ist daher in den Reihen der Flächentheile zweimal, immer nämlich in zwei nächstfolgenden Reihen, anzutreffen. --- Da ferner zwischen \(\pi\) und \(\varrho\) eine und nur eine Berührung fällt, und diese entweder eine elliptische, oder eine hyperbolische ist, so wird in \(q\) resp. entweder eine und nur eine Union, oder eine und nur eine Ternion (\Go{or-19-s8}{§. 8}) sich finden. Alle übrigen Flächentheile des Schemas sind Binionen, mit Ausnahme der zwei Unionen, welche allein schon die erste und die letzte Reihe von Flächentheilen bilden und von der ersten und der letzten Linie unter den vorhergehenden Linienreihen begrenzt werden.

5) Jede in \(q\) vorkommende Binion ist aus einer Linie von \(\pi\) und aus einer von \(\varrho\) zusammengesetzt; eine Ternion aber, wenn diese in \(q\) sich vorfindet, aus einer Linie von \(\pi\) und aus zweien von \(\varrho\), oder umgekehrt (\Go{or-19-s6}{§. 5}\Sic{109} zu Ende).

6) Weil die geschlossene Fläche \(\varphi\) überall mit sich zusammenhängen soll, so muss man von jedem ihrer Puncte, in ihr selbst fortgehend, zu jedem anderen Puncte derselben gelangen können. Zwischen je zwei nicht an einander grenzenden Flächentheilen des Schemas muss es daher immer möglich sein, einen oder mehrere andere Flächentheile in solcher Aufeinanderfolge zu interpoliren, dass je zwei nächstfolgende eine gemeinsame Grenzlinie haben.

So gelangt man z. B. im Schema für \(\varphi^{\text{IV}}\) vom Theile \((a)\) zum Theile \((bde)\) durch die zwei Folgen \((a)\), \((ab)\), \((bde)\); --- von \((a)\) zu \((c)\) durch die fünf Folgen \((a)\), \((ab)\), \((bde)\), \((dfg)\), \((cf)\), \((c)\); --- von \((gi)\) zu \((l)\) durch die vier \((gi)\), \((ikm)\), \((mno)\), \((ln)\), \((l)\); --- von \((cf)\) zu \((ikm)\) durch die drei \((cf)\), \((dfg)\), \((gi)\), \((ikm)\); u. s. w.

Ist bei einem Schema ein solcher Fortgang von einem Flächentheile zu einem anderen nicht immer möglich, obgleich das Schema die übrigen unter 1) bis 5) bemerkten Gesetze erfüllt, so hat man zu schliessen, dass dasselbe zwei oder mehrere geschlossene Flächen zugleich ausdrückt.

So kann man z. B. bei dem ersten der zwei nachstehenden Schemata
\[\begin{array}{l|l}\begin{array}{l}a\\ bc\\ d\end{array}&\begin{array}{l}(a)\\ (ac)\ (b)\\ (c)\ (bd)\\ (d)\end{array}\end{array}\text{ und }\begin{array}{l|l}\begin{array}{l}a\\ bc\\ d\end{array}&\begin{array}{l}(a)\\ (ac)\ (b)\\ (cd)\ (b)\\ (d)\end{array}\end{array}\] \NFolio{MB2}{447}von keinem der drei Flächentheile \((a)\), \((ac)\), \((c)\) zu einem der drei übrigen \((b)\), \((bd)\), \((d)\), und eben so wenig beim zweiten Schema von \((b)\) zu einem der Theile \((a)\), \((ac)\), \((cd)\), \((d)\) auf die besagte Weise fortgehen, --- aus dem Grunde, weil durch das erstere Schema die zwei geschlossenen Flächen \((a)+(ac)+(c)\) und \((b)+(bd)+(d)\) zugleich, durch das letztere aber die zwei geschlossenen Flächen \((a)+(ac)+(cd)+(d)\) und \((b)+(b)\) zugleich ausgedrückt werden.

\ShortRule
\SecKey{19-s10}§. 10. Nachdem im Vorhergehenden die Zerlegung einer geschlossenen Fläche durch parallele Ebenen in Unionen, Binionen und Ternionen gezeigt worden, lasse ich jetzt die in \Go{or-19-s6}{§. 6} bereits gedachte Untersuchung der Bedingungen folgen, unter denen zwei geschlossene Flächen elementar verwandt sind, und beweise deshalb zunächst, \emph{dass jede Union, jede Binion und jede Ternion resp. mit einer von einer, von zwei und von drei geschlossenen Linien begrenzten ebenen Fläche in elementarer Verwandtschaft steht.}

1) Der Beweis für die Union und für die Binion kann ganz ähnlicher Weise, wie in \Go{or-19-s5}{§. 5}, 1 und \Go{or-19-s2}{2}, geführt werden. Sind nämlich \(\zeta\) und \(\varepsilon_1\) die zwei Lagen der Ebene \(\varepsilon\), deren erstere die Union \((f)\) in \(A\) elliptisch berührt, und deren letztere die Grenzlinie \(f\) in sich fasst, so denke man sich ein System unendlich vieler, und in unendlich kleinen Intervallen von \(\zeta\) bis \(\varepsilon_1\) auf einander folgender mit \(\zeta\) und \(\varepsilon_1\) paralleler Ebenen, deren unendliche Anzahl mit \(m\) bezeichnet sei, und welche die Fläche \((f)\) in den Linien \(f_1\), \(f_2\), \(\ldots\) schneiden. Hierdurch wird die Fläche, wie in \Go{or-19-s5}{§. 5}, 1 die ebene Fläche \(\alpha\), in \(m\) unendlich schmale Ringe und in das den Punct \(A\) enthaltende und von der unendlich kleinen Ellipse \(f_1\) umgrenzte Element zerlegt. Theilt man hierauf, ebenso wie dort, die Grenzlinie \(f\) in \(n\) Elemente und zerlegt durch Linien, die in \((f)\) von den Theilpuncten nach \(A\) gezogen werden, die \((f)\) in \(n\) unendlich schmale Sectoren, also in Verbindung mit jenen \(m\) Ringen in \(mn+1\) Flächenelemente, so kann man diese den eben so vielen Elementen der Fläche \(\alpha'\) in \Go{or-19-s5}{§. 5}, 1 auf die dort bemerkte Weise nach dem Gesetz der elementaren Verwandtschaft entsprechend setzen.

2) Um zu beweisen, dass jede Binion \((fg)\) einer von zwei geschlossenen Linien \(f'\), \(g'\) begrenzten ebenen Fläche elementar verwandt ist, verfahre man eben so, wie in \Go{or-19-s5}{§. 5}, 2 die elementare Verwandtschaft zweier ebener Flächen \(\alpha\) und \(\alpha'\) dargethan wurde, von \NFolio{MB2}{448}denen \(\alpha\) die Linien \(f\), \(g\), und \(\alpha'\) die \(f'\), \(g'\) zu Grenzen hatte, nur dass man, wenn jetzt \(f\) und \(g\) in den Ebenen \(\varepsilon_1\) und \(\varepsilon_2\) liegen, die Fläche \((fg)\) durch parallele Ebenen, welche in unendlich kleinen Intervallen auf einander folgen, in \(m\) unendlich schmale Ringe zerlegt.

3) Von der Ternion \((fgh)\) seien die Linie \(f\) in der Ebene \(\varepsilon_1\) und die Linien \(g\), \(h\) in der Ebene \(\varepsilon_2\) enthalten. Von einer gewissen mit diesen Ebenen parallelen und zwischen ihnen liegenden Ebene \(\eta\) wird alsdann die Ternion hyperbolisch, es sei im Puncte \(J\), berührt und daher von \(\eta\) in einer geschlossenen und sich selbst in \(J\) schneidenden Linie \(JKLJMNJ\) durchgangen (vergl. \Go{or-fig-MB2_448.8}{Fig. 8} und \Go{or-fig-MB2_448.9}{9}).

Dieselbe Linie können wir aber noch auf zwei andere Arten auffassen (vergl. die punctirten Linien in \Go{or-fig-MB2_448.8}{Fig. 8} und \Go{or-fig-MB2_448.9}{9}): zuerst als eine geschlossene und sich nicht schneidende Linie \(JKLJNMJ\), gleich \(i\), in welcher zwei vorher verschiedene Puncte derselben jetzt bis zur Coïncidenz in \(J\) einander nahe gekommen sind; und zweitens als zwei verschiedene geschlossene und in \(J\) an einander stossende Linien \(JKLJ\), gleich \(k\), und \(JNMJ\), gleich \(n\).

\Figs{\OneFig{MB2_448.8}{8}}
\Figs{\OneFig{MB2_448.9}{9}}
Indem nun die Ebene \(\varepsilon\) aus der Lage \(\varepsilon_1\) bis zur Lage \(\eta\) herabsteigt, verwandelt sich ihre anfängliche Durchschnittslinie \(f\) mit der Fläche allmählich in \(i\) und erzeugt somit die Binion \((fi)\). Beim weiteren Herabsteigen der Ebene \(\varepsilon\) von \(\eta\) bis \(\varepsilon_2\) trennen sich die zwei geschlossenen Linien \(k\) und \(n\), aus denen \(i\) zusammengesetzt ist, vereinigen sich bei der Coïncidenz von \(\varepsilon\) mit \(\varepsilon_2\) resp. mit den Linien \(g\) und \(h\) und erzeugen dadurch die zwei Binionen \((kg)\) und \((nh)\).

Die Ternion \((fgh)\) ist hiernach aus den drei Binionen \((fi)\), \((kg)\) und \((nh)\) zusammengesetzt, und wir werden daher und zufolge des in 2) über Binionen Gesagten eine der Ternion elementare\Sic{110} verwandte ebene Fläche erhalten, wenn wir in der Ebene \(\eta\) drei geschlossene Linien \(g'\), \(h'\), \(f'\), als die den \(g\), \(h\), \(f\) entsprechenden \NFolio{MB2}{449}Linien, also construiren, dass sie resp. mit den in \(\eta\) bereits vorhandenen Linien \(k\), \(n\) und \(i\) \((=k+n)\), drei Flächenräume \((kg')\), \((nh')\), \((fi'\Sic{111})\) begrenzen, von denen keine zwei einen Theil gemein haben. Dieses ist aber immer möglich; nur erwäge man hierbei noch, dass die zwei Linien \(k\) und \(n\), aus denen \(i\) besteht, zwei verschiedene Lagen gegen einander haben können, indem sie entweder neben einander liegen, oder indem die eine, etwa \(n\), von der anderen \(k\) umschlossen wird.

Im ersteren dieser zwei Fälle wird die Linie \(f'\) die \(k\) und die \(n\) zugleich und damit die \(i\) umschliessen, die Linie \(g'\) aber von \(k\) und die \(h'\) von \(n\) umschlossen sein. --- Im letzteren Falle muss \(f'\) zwischen \(k\) und \(n\) liegen, \(g'\) muss die \(k\) umschliessen, und \(h'\) von \(n\) umschlossen sein.

Zugleich folgt hieraus, dass, je nachdem die Linien \(k\) und \(n\) in der Ebene \(\eta\) entweder neben einander liegen, oder die eine innerhalb der anderen begriffen ist, auch die in der Ebene \(\varepsilon_2\) enthaltenen Linien \(g\) und \(h\) entweder neben, oder in einander liegen, und dass es daher zweierlei Arten von Ternionen giebt, je nachdem nämlich die zwei in einerlei Ebene begriffenen Grenzlinien einer Ternion entweder neben, oder in einander liegen. Wir wollen diese zwei Arten resp. als \Sp{erste} und \Sp{zweite} Art von einander unterscheiden.

\Sp{Zusatz}. In der \Go{or-fig-MB2_442.4}{Figur 4} (\Go{or-19-s7}{§. 7}, 2) wurden von den drei Linien der Ternion \((bcd)\) die zwei in der Ebene \(\varepsilon_2\) liegenden \(b\) und \(c\) als neben einander liegend gezeichnet und damit die Ternion als eine der ersten Art construirt. Denn also verlangte es die dort schon im Voraus angenommene hufeisenförmige Gestalt der Fläche. Wäre aber nicht, wie dort, aus der Form der Fläche \(\varphi''\) das Schema derselben, sondern umgekehrt aus dem Schema die Form abzuleiten gewesen, so hätte man \((bcd)\) auch als eine Ternion der zweiten Art darstellen und deshalb in der Ebene \(\varepsilon_2\) die \(c\) von \(b\) umschlossen zeichnen können.

Von der auf diese letztere Weise entstehenden Fläche \(\varphi''\) wird man sich am leichtesten eine Vorstellung machen, wenn man in einer verticalen Ebene eine geschlossene Linie construirt, welche in Bezug auf eine in der Ebene schief gegen den Horizont gezogene Gerade \(x\) als Axe symmetrisch liegt und die Gestalt eines nach unten zu offenen Hufeisens hat, und wenn man diese Linie um die besagte Axe herumdreht (vergl. \Go{or-fig-MB2_450.10}{Fig. 10}). Denn die hierdurch erzeugte glockenförmige Fläche wird ebenfalls dem Schema für \(\varphi''\), und dieses unter der zuletzt gemachten Bedingung, Genüge thun.

In der That wird diese Fläche, ebenso wie \(\varphi''\) in \Go{or-19-s7}{§. 7}, von der sich abwärts bewegenden horizontalen Ebene \(\varepsilon\) viermal hintereinander, \NFolio{MB2}{450}in \(A\) und \(B\) elliptisch, in \(C\) hyperbolisch, in \(D\) wiederum elliptisch, berührt und von den dazwischen fallenden Lagen \(\varepsilon_1\), \(\varepsilon_2\) und \(\varepsilon_3\) der Ebene \(\varepsilon\) in einer Linie \(a\), in zweien \(b\) und \(c\), und in einer \(d\) geschnitten, --- nur mit dem Unterschiede, dass jetzt \(c\) innerhalb \(b\), und daher \(B\) innerhalb des von der Union \((b)\) und der Ebene \(\varepsilon_2\) begrenzten Raumes liegt, und dass die in \(C\) angelegte Berührungsebene die \(\varphi''\) in zwei durch \(C\) gehenden und innerhalb einander liegenden Linien schneidet. Diese zwei Linien kann man aber auch als eine einzige betrachten, welche eine sichelförmige Fläche begrenzt, deren zwei Spitzen in \(C\) aneinander stossen. Bei weiterer Herabbewegung von \(\varepsilon\) trennen sich die zwei Spitzen dieser Sichel, runden sich immer mehr ab, und die nunmehr einzige Grenzlinie \(d\) der vorigen Sichelfläche zieht sich zuletzt in den Punct \(D\) zusammen.

\Figs{\OneFig{MB2_450.10}{10}}
Dass und wie man die in den Schematen für \(\varphi'''\), \(\varphi^{\text{IV}}\), \(\varphi^{\text{V}}\) in \Go{or-19-s8}{§§. 8} und \Go{or-19-s9}{9} vorkommenden Ternionen, welche in den beigefügten Figuren leichterer Zeichnung willen als Ternionen der ersten Art dargestellt worden sind, zum Theil wenigstens auch als Ternionen der zweiten Art hätte construiren können, erhellt aus dem über \(\varphi''\) Gesagten von selbst.

\SecKey{19-s11}§. 11. \Sp{Weitere Folgerungen}. Zwei Flächen, deren jede derselben dritten elementar verwandt ist, sind es offenbar auch unter sich. Da nun jede Union einer von einer Linie umschlossenen ebenen Fläche elementar verwandt ist (\Go{or-19-s10}{§. 10}, 1), so sind auch je zwei Unionen in elementarer Verwandtschaft. Und aus analogem Grunde sind es auch je zwei Binionen, desgleichen je zwei Ternionen.

Ueberhaupt soll eine Fläche, welche von einer oder mehreren geschlossenen und weder sich selbst, noch sich gegenseitig schneidenden Linien begrenzt ist, wenn sie einer ebenen und daher von gleich viel Linien derselben Beschaffenheit begrenzten Fläche elementar verwandt ist, eine \Sp{Grundform} heissen und nach der Zahl ihrer Grenzlinien eine Grundform der \Sp{ersten}, der \Sp{zweiten}, u. s. w. \Sp{Klasse} genannt werden. Nach derselben Schlussweise, wie vorhin, \NFolio{MB2}{451}und mit Rücksicht auf \Go{or-19-s5}{§. 5}, 4 sind mithin je zwei zu derselben Klasse gehörige Grundformen in elementarer Verwandtschaft.

Die Grundformen der drei ersten Klassen sind einerlei mit den vorhin so genannten Unionen, Binionen und Ternionen. Analog mit den für letztere gebrauchten Bezeichnungen wollen wir durch \((fghi)\) eine von den vier Linien \(f\), \(g\), \(h\), \(i\) begrenzte Grundform, u. s. w. ausdrücken.

\Sp{Zusatz}. Ein von einer geschlossenen Linie begrenztes Stück einer Kugelfläche --- oder, wie man auch sagen kann: eine Kugelfläche mit einer Oeffnung --- ist eine Grundform der ersten Klasse. Ebenso ist eine Kugelfläche mit zwei, drei, u. s. w., \(n\) Oeffnungen eine Grundform der zweiten, dritten, u. s. w., \(n\)ten Klasse.

Denn ist \(a\) die Grenzlinie einer der \(n\) Oeffnungen, und \(A\) ein Punct der Kugelfläche, welcher innerhalb des von \(a\) umschlossenen und daher wegzudenkenden Theiles der Fläche liegt, und projicirt man von \(A\) aus die Linie \(a\) und die Grenzlinien der \(n-1\) übrigen Oeffnungen auf eine Ebene, welche auf dem durch \(A\) zu legenden Kugeldurchmesser normal ist, so erhält man in der Ebene ein System von \(n\) geschlossenen Linien, von denen diejenige, welche die Projection von \(a\) ist, die \(n-1\) übrigen umschliesst, und damit eine ebene Grundform der \(n\)ten Klasse. Ersichtlich tritt aber diese ebene Fläche mit der mit \(n\) Oeffnungen versehenen Kugelfläche in elementar verwandtschaftliche Beziehung, sobald man jedem Puncte der letzteren seine, zufolge der Annahme von \(A\), stets in endlicher Entfernung bleibende Projection auf die Ebene entsprechend setzt.

Eine Grundform der \(n\)ten Klasse lässt sich hiernach auch als eine Fläche definiren, welche mit dem von \(n\) geschlossenen Linien begrenzten Theile einer Kugelfläche elementar verwandt ist. Es hat diese Definition vor der früheren durch eine von \(n\) geschlossenen Linien begrenzte Ebene den Vorzug, dass, während in der Ebene eine gewisse Grenzlinie von den übrigen sich durch Umschliessung dieser übrigen unterscheidet, auf der Kugelfläche eine jede der Grenzlinien die jedesmal übrigen umschliessend angesehen werden kann, und dass daher das Willkürliche in der Art, nach welcher man von zwei elementar verwandten Grundformen die Grenzlinien der einen den Grenzlinien der anderen entsprechend setzen kann (vergl. \Go{or-19-s5}{§. 5}), bei der Kugelfläche klarer noch, als bei der Ebene, in die Augen fällt.

\SecKey{19-s12}§. 12. Jede geschlossene Fläche lässt sich durch parallele Ebenen in Grundformen der drei ersten Klassen zerlegen (\Go{or-19-s10}{§. 10} zu Anfang). Wenn es indessen bloss darauf ankommt, die Fläche als \NFolio{MB2}{452}eine Summe von Grundformen darzustellen, und wenn dabei auch höhere Klassen derselben in Anwendung gebracht werden, so sind, wie die folgenden Betrachtungen zeigen werden, immer schon zwei Grundformen zu diesem Zwecke hinreichend.

Durch unmittelbare Anschauung erhellt, dass zwei ebene und in derselben Ebene liegende Grundformen mit beliebig vielen Grenzlinien, wenn sie eine und nur eine gemeinsame Grenzlinie, aber keinen gemeinsamen Flächentheil haben, beide eine einzige Grundform ausmachen, deren Grenzlinien die der zwei ersteren, mit Weglassung der gemeinsamen, sind. Unter den eben bemerkten Bedingungen wird daher sein:
\[\begin{gathered}(a)+(ab)=(b),\quad (ab)+(bc)=(ac),\quad (a)+(abc)=(bc),\\ (ab)+(bcd)=(acd),\quad (abc)+(cde)=(abde),\end{gathered}\]
u. s. w. Zufolge der vorhin gegebenen allgemeineren Definition von Grundformen werden aber diese Formeln für die Combination zweier Grundformen auch dann gelten, wenn dieselben nicht eben sind, dafern sie nur keinen gemeinsamen Flächentheil haben.

Die erste der Formeln kann daher auch bedeuten, dass eine an beiden Enden offene Röhre \((ab)\) durch den Verschluss des einen Endes mit der Grundform \((a)\) in eine von der Grenzlinie \(b\) am anderen Ende umschlossene Grundform \((b)\) übergeht. --- Die zweite Formel kann ausdrücken, dass zwei Röhren \((ab)\) und \((bc)\), welche mit ihren von \(b\) begrenzten Enden an einander stossen, eine einzige Röhre \((ac)\) bilden. --- Die dritte Formel, dass einer Kugelfläche, welche drei von \(a\), \(b\), \(c\) begrenzte Oeffnungen hat, nach Verschliessung der einen Oeffnung durch die Grundform \((a)\) nur zwei Oeffnungen noch übrig bleiben; u. s. w.

\SecKey{19-s13}§. 13. In den in \Go{or-19-s8}{§. 8} und \Go{or-19-s9}{§. 9} aufgestellten schematischen Ausdrücken für geschlossene Flächen durch Grundformen der drei ersten Klassen findet sich jede Grenzlinie zweimal (\Go{or-19-s9}{§. 9}, 4), und keine zwei Grundformen eines solchen Ausdruckes haben einen Theil ihrer Flächen mit einander gemein, da jede derselben in einem der auf einander folgenden von den Ebenen \(\varepsilon_0\) und \(\varepsilon_1\), und \(\varepsilon\)\Sic{112}, u. s. w. begrenzten Räume liegt, und keine zwei Grundformen, welche in einen und denselben dieser Räume fallen, nach den darüber gemachten Annahmen einen gemeinschaftlichen Theil haben.

Diese Bemerkung gewährt aber in Verbindung mit den Formeln des \Go{or-19-s12}{§. 12} ein einfaches Mittel, um die Grundformen der in \Go{or-19-s8}{§§. 8} und \Go{or-19-s9}{9} enthaltenen und ähnlicher Ausdrücke auf eine geringere Zahl zu bringen. Man kann nämlich mit Anwendung jener Formeln \NFolio{MB2}{453}irgend zwei Grundformen eines solchen Ausdruckes, welche nur eine Grenzlinie gemein haben, zu \Sp{einer} Grundform combiniren; und da diese eine offenbar eben so wenig, als die noch vorhandenen übrigen unter sich, mit einer dieser übrigen einen Theil gemein hat, so wird man das Geschäft des Combinirens so lange fortsetzen können, bis man zu einem Systeme von Grundformen gelangt ist, von denen keine zwei nur eine Grenzlinie gemein haben, --- den Fall ausgenommen, in welchem dieses letzte System nur aus zwei von einer und derselben Grenzlinie umschlossenen Grundformen der ersten Klasse besteht.

In der That gibt eine erste Reduction von
\[\varphi''=(a)+(ab)+(c)+(bcd)+(d)\]
in \Go{or-19-s8}{§. 8}, weil
\[(a)+(ab)=(b)\text{ und }(c)+(bcd)=(bd)\]
ist,
\[\varphi''=(b)+(bd)+(d);\]
und eine zweite Reduction, weil
\[(b)+(bd)=(d),\text{ sowie }(bd)+(d)=(b)\]
ist,
\[\varphi''=(d)+(d),\text{ sowie }=(b)+(b);\]
und ähnlicherweise hätte man \(\varphi''\) auch auf \((a)+(a)\) oder \((c)+(c)\) zurückführen können. Jeder dieser vier Werthe von \(\varphi''\) aber zeigt an, dass diese Fläche aus zwei Grundformen der ersten Klasse zusammengesetzt ist.

Die Fläche
\[\varphi'''=(a)+(abc)+(bcd)+(d)\]
in \Go{or-19-s8}{§. 8} reducirt sich wegen
\[(a)+(abc)=(bc)\text{ und }(bcd)+(d)=(bc)\]
auf
\[\varphi'''=(bc)+(bc);\]
d. h. die in \Go{or-19-s7}{§. 7}, 3 als eine geschlossene Ringfläche construirte Fläche \(\varphi'''\) ist aus zwei Grundformen der zweiten Klasse zusammengesetzt, deren jede die Grenzlinien \(b\) und \(c\) hat.

Um den etwas zusammengesetzteren Ausdruck für \(\varphi^{\text{IV}}\) in \Go{or-19-s9}{§. 9} zu vereinfachen, setze man die Summen der dortigen Reihen von Grundformen:
\[\begin{gathered}(a)=\alpha,\quad (ab)+(c)=\beta,\quad (bde)+(cf)=\gamma,\\ (eh)+(dfg)=\delta,\quad (hk)+(gi)+(l)=\varepsilon,\quad (ikm)+(ln)=\zeta,\\ (mno)=\eta,\quad (o)=\vartheta,\end{gathered}\] \NFolio{MB2}{454}und es wird
\[\begin{gathered}\alpha+\beta=(b)+(c),\quad \alpha+\beta+\gamma=(de)+(f),\\ \alpha+\beta+\gamma+\delta=(dh)+(dg)=(gh),\\ \alpha+\ldots+\varepsilon=(gk)+(gi)+(l)=(ik)+(l),\\ \alpha+\ldots+\zeta=(ik)+(ikm)+(n),\\ \alpha+\ldots+\eta=(ik)+(ikm)+(mo)=(ik)+(iko),\\ \alpha+\ldots+\vartheta=\varphi^{\text{IV}}=(ik)+(ik).\end{gathered}\]

Die Fläche \(\varphi^{\text{IV}}\) ist daher, wie die vorige \(\varphi'''\), als eine Ringfläche zu betrachten.

Verfährt man ebenso mit der Fläche \(\varphi^{\text{V}}\) in \Go{or-19-s9}{§. 9} und setzt:
\[\begin{gathered}(a)=\alpha,\quad (abc)=\beta,\quad (bd)+(cef)=\gamma,\\ (dgh)+(ei)+(fk)=\delta,\quad (gl)+(him)+(kn)=\varepsilon,\\ (lmo)+(np)=\zeta,\quad (opq)=\eta,\quad (q)=\vartheta,\end{gathered}\]
so kommt
\[\begin{gathered}\alpha+\beta=(bc),\quad \alpha+\beta+\gamma=(def),\quad \alpha+\ldots+\delta=(ghik),\\ \alpha+\ldots+\varepsilon=(hiln)+(him),\quad \alpha+\ldots+\zeta=(himop)+(him),\\ \alpha+\ldots+\eta=(himop)+(him)+(opq),\\ \alpha+\ldots+\vartheta=\varphi^{\text{V}}=(himop)+(him)+(op);\end{gathered}\]
und es ist daher die Fläche \(\varphi^{\text{V}}\) aus einer Grundform der fünften, einer der dritten und einer der zweiten Klasse zusammengesetzt.

\SecKey{19-s14}§. 14. Das System von Grundformen, es heisse \(\Sigma\), auf welches nach \Go{or-19-s13}{§. 13} ein anfängliches System von Grundformen der drei ersten Klassen reducirt worden ist, enthält ebenso, wie das anfängliche, jede in ihm sich noch vorfindende Grenzlinie zweimal, weil bei jeder einzelnen Reduction zwei identische Linien zugleich weggefallen sind. Es unterscheidet sich aber \(\Sigma\) von dem anfänglichen Systeme dadurch, dass zwei seiner Grundformen niemals nur eine Linie gemein haben (den schon oben gedachten und bei \(\varphi'\) und \(\varphi''\) eintretenden Fall ausgenommen), sondern entweder gar keine, wie \((him)\) und \((op)\) in \(\varphi^{\text{V}}\), oder mehrere, wie \((himop)\) und \((him)\) ebenda, oder alle, wie \((bc)\) und \((bc)\) in \(\varphi'''\). Im letzteren Falle, also im Falle, dass die Ausdrücke zweier Grundformen identisch sind, kann \(\Sigma\) nur aus diesen zwei Grundformen bestehen, indem durch sie allein schon eine geschlossene Fläche ausgedrückt wird. Findet aber diese Identität nicht statt, wie bei \(\varphi^{\text{V}}\), so kann sie doch immer durch Hülfe neuer Grenzlinien herbeigeführt, und damit das System \(\Sigma\) auf ein zweigliederiges reducirt werden.

\NFolio{MB2}{455}Zuerst nämlich erhellt leicht, dass, wenn \(\Sigma\) nicht bereits aus nur zwei Grundformen besteht, es immer derartige Paare von Linien in \(\Sigma\) geben muss, dass die zwei Linien eines solchen in einer Grundform oder Gliede von \(\Sigma\) vereinigt und in zwei anderen einzeln sich finden. Denn bedeute \(A\) den Complex der zwei oder mehreren Linien, welche zwei Glieder von \(\Sigma\) gemein haben, \(B\) den Complex aller noch übrigen Linien des einen, und \(C\) den Complex aller noch übrigen des anderen dieser beiden Glieder; seien also \((AB)\) und \((AC)\) die beiden Glieder selbst. Ist nun \(a\) eine der Linien von \(A\), und \(b\) eine der Linien von \(B\), so finden sich in \((AB)\) \(a\) und \(b\) zugleich, in \((AC)\) aber bloss \(a\), weil \(B\) und \(C\) keine Linie gemein haben; und es muss, wie gezeigt werden sollte, noch ein drittes Glied geben, welches die \(b\), nicht auch die \(a\), enthält, weil jede Linie nur zweimal in \(\Sigma\) sich vorfindet.

Dieses vorausgeschickt, schreibe man noch \(aA'\) statt \(A\), wonach \(A'\) den Complex von Linien bezeichnet, welche in Verbindung mit \(a\) den Complex \(A\) geben; und ähnlicher Art schreibe man \(bB'\) statt \(B\). Das dritte Glied aber, welches nur \(b\), nicht \(a\), enthält, setze man gleich \((bD)\). Die drei mit \(a\) und \(b\) behafteten Glieder sind hiernach
\[(abA'B')+(aA'C)+(bD),\]
und diese lassen sich immer auf zwei reduciren. Denn weil \(A\), \(B\), \(C\) keine Linie gemein haben, so gilt dasselbe auch von \(A'\), \(B'\), \(C'\Sic{113}\); und eben so wenig kann der Complex \(D\) eine Linie mit \(A'\) gemein haben, indem sonst eine und dieselbe Linie allen drei Gliedern gemein wäre. Wenn man daher, was immer möglich ist, in der Grundform \((abA'B')\) eine geschlossene Linie \(x\) also zieht, dass auf der einen Seite von \(x\) die \(a\) und die in \(B'\) begriffenen Linien, auf der anderen die \(b\) und die in \(A'\) begriffenen Linien liegen, und man somit jene Grundform in die zwei Theile \((xaB')\) und \((xbA')\) zerlegt, so werden obige drei Glieder
\[\begin{aligned}&=(xaB')+(aA'C)+(xbA')+(bD)\\ &=(xB'A'C)+(xA'D)\end{aligned}\]
(nach \Go{or-19-s12}{§. 12}), also auf die Summe von zweien gebracht, das System \(\Sigma\) aber ist, wenn es aus \(n\) Grundformen bestand, auf \(n-1\) dergleichen reducirt, in denen an die Stelle der zwei anfänglichen Linien \(a\) und \(b\) eine neue \(x\) getreten ist und alle übrigen in \(A'\), \(B'\), \(C\), \(D\) begriffenen Linien geblieben sind. Auf gleiche Art lassen sich aber diese \(n-1\) Grundformen auf \(n-2\), u. s. w. reduciren, bis man zuletzt auf ein nur zweigliederiges und daher nicht weiter reducirbares System kommt. \emph{Q. e. d.}

\NFolio{MB2}{456}So wurde z. B. der in \Go{or-19-s9}{§. 9} für die geschlosssene\Sic{114} Fläche \(\varphi^{\text{V}}\) aufgestellte Ausdruck in \Go{or-19-s13}{§. 13} auf die drei Glieder
\[(himop)+(him)+(op)\]
reducirt, von denen das erste die Linien \(h\) und \(o\) zugleich, das zweite bloss \(h\) und das dritte bloss \(o\), --- nämlich \(h\) mit \(im\), und \(o\) mit \(p\) verbunden --- enthält. Um daher letzteren Ausdruck in einen zweigliederigen zu verwandeln, setze man
\[(himop)=(xhp)+(xoim),\]
und es wird die Fläche \(\varphi^{\text{V}}\)
\[=(xhp)+(him)+(xoim)+(op)=(ximp)+(ximp),\]
welche wir somit als aus zwei Grundformen der vierten Klasse zusammengesetzt erkennen.

Zu demselben Resultate kann man übrigens auch ohne Einführung einer neuen Linie \(x\), und dieses noch einfacher, auf folgende Weise gelangen. --- Mittelst der in \Go{or-19-s13}{§. 13} bei \(\varphi^{\text{V}}\) angewendeten Zeichen \(\alpha\), \(\beta\), \(\ldots\) fanden wir
\[\alpha+\ldots+\varepsilon=(hiln)+(him).\]
Ferner ist
\[\zeta+\eta+\vartheta=(lmo)+(np)+(op)=(lmn);\]
folglich
\[\varphi^{\text{V}}=\alpha+\ldots+\vartheta=(hiln)+(hiln),\]
gleich der Summe zweier Grundformen der vierten Klasse.

\SecKey{19-s15}§. 15. Das System \(\Sigma\) (\Go{or-19-s14}{§. 14} zu Anf.) ist demnach immer auf eine der zweigliederigen Formen \((a)+(a)\), \((ab)+(ab)\), \((abc)+(abc)\), u. s. w. reducirbar, d. h. \emph{eine geschlossene Fläche lässt sich immer durch eine gewisse Anzahl auf ihr gezogener geschlossener Linien in zwei Grundformen zerlegen, deren jede von allen diesen Linien begrenzt ist und daher eine der Zahl der Linien gleiche Klassenzahl hat.} Nach derselben Zahl wollen wir nun auch die geschlossenen Flächen selbst klassificiren und \emph{eine geschlossene Fläche der \(n\)ten Klasse} diejenige nennen, welche in zwei Grundformen der \(n\)ten Klasse zerlegbar ist.

Den in \Go{or-19-s13}{§§. 13} und \Go{or-19-s14}{14} gemachten Reductionen gemäss gehören daher die hufeisenförmige Fläche \(\varphi''\), ebenso wie die Kugelfläche \(\varphi'\) in \Go{or-19-s8}{§. 8}, zur ersten Klasse; die Ringflächen \(\varphi'''\) und \(\varphi^{\text{IV}}\) zur zweiten, und die Fläche \(\varphi^{\text{V}}\) zur vierten.

Um sich von einer Fläche der \(n\)ten Klasse eine anschauliche Vorstellung zu machen, denke man sich zwei einander nicht schneidende Kugelflächen, deren jede \(n\) Oeffnungen hat, und es wird, wenn \NFolio{MB2}{457}man je eine Oeffnung der einen Fläche mit je einer der anderen durch eine Röhre verbindet, von denen keine zwei einen gemeinsamen Theil haben, eine Fläche der \(n\)ten Klasse entstehen. Denn zieht man um jede der \(n\) Röhren, etwa in der Mitte einer jeden, eine geschlossene Linie, so wird durch die \(n\) Linien die ganze Fläche in zwei Theile zerlegt, deren jeder ebenso, wie jede der zwei mit \(n\) Oeffnungen versehenen Kugelflächen selbst (\Go{or-19-s11}{§. 11} Zusatz), eine Grundform der \(n\)ten Klasse ist.

Oder man bringe eine ebene Fläche, welche \(n-1\) Oeffnungen hat, also eine Grundform der \(n\)ten Klasse ist, mit einer ihr gleichen und ähnlichen Fläche zur Coïncidenz und denke sich, dass, während die \(n\) Grenzlinien der einen mit den \(n\) Grenzlinien der anderen in Deckung bleiben, die eine Fläche nach oben und die andere nach unten hin sich ausdehne. Hierdurch wird gleichfalls eine Fläche der \(n\)ten Klasse erzeugt werden.

Dieselbe kann man sich daher auch als die Oberfläche eines von \(n-1\) Kanälen durchbohrten Körpers vorstellen, vorausgesetzt, dass die Oberfläche vor der Durchbohrung zur ersten Klasse gehörte, und dass keine zwei der Kanäle einen Theil mit einander gemein haben.

In der That, wird ein von einer Fläche der ersten Klasse begrenzter Körper mit einem Kanal durchbohrt, bezeichnet man die Grenzfläche dieses Kanales mit \(\varkappa\) und die übrige Grenzfläche des Körpers mit \(\lambda\), so dass jetzt \(\varkappa+\lambda\) die Oberfläche des Körpers ist, und fügt man noch zwei Kanäle hinzu, welche, von zwei verschiedenen Stellen von \(\lambda\) ausgehend, in zwei verschiedenen Stellen von \(\varkappa\) sich endigen, im Uebrigen aber weder mit einander, noch mit dem ersten Kanale einen Theil gemein haben, so wird die nunmehrige Oberfläche des Körpers zur vierten Klasse gehören. Nimmt man aber die zwei Stellen in \(\varkappa\) einander direct gegenüberliegend an, so kann man den zweiten und den dritten Kanal als einen einzigen den ersten schneidenden Kanal betrachten. Eine geschlossene Fläche der ersten Klasse wird demnach dadurch, dass man den von ihr umgrenzten Körper mit zwei Kanälen durchbohrt, in eine Fläche nicht der dritten, sondern der vierten Klasse verwandelt, sobald die Kanäle einen Raumtheil gemein haben. --- Und auf ähnliche Art wird man auch in allen noch zusammengesetzteren Fällen, in denen die den Körper durchbohrenden Kanäle einander kreuzen, die Klasse der den Körper begrenzenden Fläche zu bestimmen haben.

\SecKey{19-s16}§. 16. Eine geschlossene Fläche der \(n\)ten Klasse sollte nach \Go{or-19-s15}{§. 15} diejenige genannt werden, welche durch \(n\) auf ihr gezogene geschlossene Linien \(a\), \(b\), \(\ldots\), \(n\) in zwei Grundformen getheilt werden \NFolio{MB2}{458}kann. Es ist nun von selbst klar, dass, wenn zwei Puncte \(P\) und \(Q\) der Fläche in einer und derselben der beiden Grundformen enthalten sind, man von \(P\) bis \(Q\), in der Fläche selbst fortgehend, gelangen kann, ohne eine der Linien \(a\), \(b\), \(\ldots\), \(n\) zu durchgehen; dass aber, wenn \(P\) in der einen und \(Q\) in der anderen Grundform liegt, man auf dem Wege von \(P\) bis \(Q\) wenigstens eine der Linien \(a\), \(b\), \(\ldots\), \(n\) durchgehen muss; dass daher, wenn eine dieser Linien, etwa \(a\), weggelassen wird, man von einem beliebigen Puncte \(P\) der Fläche bis zu irgend einem anderen \(Q\) derselben ohne Durchschneidung einer der noch vorhandenen Linien \(b\), \(\ldots\), \(n\) gelangen kann, und dass folglich durch diese letzteren allein die Fläche nicht in zwei gesonderte Theile zerlegt wird.

\emph{Auf einer geschlossenen Fläche der \(n\)ten Klasse lassen sich demnach \(n-1\) geschlossene Linien dergestalt ziehen, dass die Fläche ungetheilt bleibt.}

Auf einer Fläche der ersten Klasse gibt es folglich keine geschlossene Linie, welche sie ungetheilt liesse, d. h. sie wird durch jede solche Linie in zwei Theile zerlegt.

Auf einer Fläche der zweiten Klasse, \((ab)+(ab)\), lässt sich eine sie nicht theilende Linie, die Linie \(a\), oder die \(b\), ziehen, während sie durch zwei Linien in zwei, oder auch drei Theile getheilt wird. --- Bei der in \Go{or-19-s7}{§. 7}, 3 construirten Ringfläche können für \(a\) und \(b\) irgend zwei Lagen des sie erzeugenden Kreises oder auch die zwei Kreise genommen werden, welche irgend zwei Puncte des erzeugenden Kreises bei der Drehung seiner Ebene um die Axe \(x\) beschreiben. Jedes dieser Paare von Kreisen theilt die Ringfläche in zwei Theile. Auf derselben Fläche aber können zwei geschlossene Linien auch also gezogen werden, dass jede von ihnen eine Grundform der ersten Klasse umschliesst, und somit die ganze Fläche in diese zwei Räume und den zwischen ihnen liegenden dritten zerlegt wird.

Eine Fläche der dritten Klasse kann durch zwei geschlossene Linien ungetheilt bleiben, wird aber durch drei Linien in zwei, drei, oder auch vier Theile zerlegt; u. s. w., wobei jedoch immer vorausgesetzt wird, dass keine zwei dieser Linien sich in einem Puncte begegnen.

\SecKey{19-s17}§. 17. \emph{Je zwei geschlossene Flächen \(\varphi\) und \(\varphi'\), welche zu derselben Klasse gehören, sind elementar verwandt.} Denn nach der in \Go{or-19-s15}{§. 15} gegebenen Definition zweier Flächen von gleicher Klassenzahl, gleich \(n\), lässt sich \(\varphi\) sowohl als \(\varphi'\) durch \(n\) geschlossene Linien in zwei Grundformen, \(\varphi\) in \(\chi\) und \(\psi\), \(\varphi'\) in \(\chi'\) und \(\psi'\), theilen, deren jede von der \(n\)ten Klasse ist. Diese vier Grundformen \(\chi\), \(\psi\), \(\chi'\), \(\psi'\) \NFolio{MB2}{459}sind nach \Go{or-19-s11}{§. 11} einander elementar verwandt, wobei je einer der \(n\) gemeinsamen Grenzlinien von \(\chi\) und \(\psi\) je eine der \(n\) gemeinsamen Grenzen von \(\chi'\) und \(\psi'\) entspricht. Es müssen daher auch die aus den Grundformen \(\chi\) und \(\psi\) zusammengesetzte Fläche \(\varphi\) und die aus \(\chi'\) und \(\psi'\) zusammengesetzte \(\varphi'\) in elementar verwandtschaftliche Beziehung gebracht werden können.

\emph{Dagegen sind zwei zu verschiedenen Klassen gehörige geschlossene Flächen nicht in elementarer Verwandtschaft.} Denn seien, um dieses zunächst für den möglichst einfachen Fall zu beweisen, \(\varphi\) eine Fläche der ersten, und \(\varphi'\) eine der zweiten Klasse. Man ziehe, wie dieses nach \Go{or-19-s16}{§. 16} immer möglich ist, auf der Fläche \(\varphi'\) eine sie nicht in zwei Theile theilende geschlossene Linie \(a'\). Wären nun \(\varphi\) und \(\varphi'\) elementar verwandt, so müsste sich auf \(\varphi\) eine der \(a'\) entsprechende Linie \(a\) angeben lassen. Durch \(a\) wird aber \(\varphi\) in zwei Theile geschieden (\Go{or-19-s16}{§. 16}). Sei \(P\) (vergl. \Go{or-fig-MB2_459.11}{Fig. 11}) ein Punct in dem einen, und \(Q\) ein Punct in dem anderen dieser Theile, und \(P'\), \(Q'\) die den \(P\), \(Q\) entsprechenden Puncte in \(\varphi'\). Nun lässt sich auf \(\varphi'\) von \(P'\) bis \(Q'\) eine die \(a'\) nicht schneidende Linie \(r'\) ziehen, welcher auf \(\varphi\) die von \(P\) bis \(Q\) gehende Linie \(r\) entspreche. In Folge der über die Lage von \(P\) und \(Q\) gemachten Voraussetzung wird diese \(r\) die \(a\) wenigstens in einem Puncte \(R\) (oder auch in 3, 5, 7, \(\ldots\) Puncten) schneiden. Der dem \(R\) in \(\varphi'\) entsprechende Punct \(R'\) müsste daher in \(a'\) und \(r'\) zugleich enthalten sein. Einen solchen gibt es aber nicht, weil \(a'\) von \(r'\) nicht getroffen werden soll. Mithin können \(\varphi\) und \(\varphi'\) nicht in elementarer Verwandtschaft zu einander stehen.

\Figs{\OneFig{MB2_459.11}{11}}
So ist es z. B. nicht möglich, die Erdoberfläche auf der in \Go{or-19-s7}{§. 7}, 3 beschriebenen Ringfläche also abzubilden, dass je zwei einander unendlich nahen Puncten der einen Fläche zwei einander unendlich nahe der anderen entsprächen.

Auf ganz ähnliche Art, wie jetzt für eine Fläche der ersten und eine der zweiten Klasse, lässt sich nun auch für zwei Flächen \(\varphi\) und \(\varphi'\), welche verschiedenen Klassen überhaupt, es sei der \(m\)ten und der \((m+n)\)ten, angehören, der Beweis führen, dass sie einander \NFolio{MB2}{460}nicht elementar verwandt sein können. Denn auf \(\varphi'\) lassen sich (nach \Go{or-19-s16}{§. 16}) \(m+n-1\) geschlossene Linien, also um so mehr \(m\) dergleichen Linien \(a'\), \(b'\), \(\ldots\), \(m'\) ziehen, welche die \(\varphi'\) nicht in Theile zerlegen. Unter Voraussetzung der elementaren Verwandtschaft zwischen \(\varphi\) und \(\varphi'\) seien \(a\), \(b\), \(\ldots\), \(m\) die jenen Linien entsprechenden Linien auf \(\varphi\). Durch letztere wird aber die \(\varphi\), als eine Fläche der \(m\)ten Klasse, in wenigstens zwei Theile getheilt, und man trifft nun nach Annahme zweier Puncte \(P\), \(Q\), welche in zwei verschiedenen Theilen von \(\varphi\) liegen, und mittelst der entsprechenden Puncte \(P'\), \(Q'\) in der ungetheilt gebliebenen Fläche \(\varphi'\) auf denselben Widerspruch wie vorhin, dass sich nämlich auf \(\varphi'\) von \(P'\) bis \(Q'\) eine den Linien \(a'\), \(b'\), \(\ldots\), \(m'\) nicht begegnende Linie ziehen lässt, während die entsprechende Linie von \(P\) bis \(Q\) auf \(\varphi\) wenigstens eine der Linien \(a\), \(b\), \(\ldots\), \(m\) durchgehen würde.

Aus dem jetzt Bewiesenen ziehen wir noch den Schluss, dass \emph{je zwei elementar verwandte Flächen zu einer und derselben Klasse gehören.}

\Sp{Zusatz}. Bei den unendlich vielen Arten, auf welche eine geschlossene Fläche in zwei Grundformen zerlegt werden kann, ist es ohne weitere Untersuchung recht wohl denkbar, dass eine und dieselbe Fläche das eine Mal durch gewisse \(n\) Linien und das andere Mal durch gewisse \(n'\) Linien in zwei Grundformen getheilt werden und folglich zwei verschiedenen Klassen, der \(n\)ten und der \(n'\)ten, zugleich angehören könne. Einer solchen Annahme widerstreitet aber das eben Erwiesene, als wonach eine und dieselbe und daher sich selbst elementar verwandte Fläche nicht zu zwei verschiedenen Klassen zugleich gerechnet werden kann.

\ShortRule
\SecKey{19-s18}§. 18. In \Go{or-19-s13}{§. 13} und \Go{or-19-s14}{§. 14} ist gezeigt worden, wie ein aus beliebig vielen Grundformen der drei ersten Klassen zusammengesetzter Ausdruck einer geschlossenen Fläche auf einen nur zwei Grundformen enthaltenden Ausdruck reducirt, und damit die Klassenzahl der Fläche (\Go{or-19-s15}{§. 15}) bestimmt werden kann. Ohne aber jene Reductionen einzeln anzustellen, lässt sich diese Zahl auch unmittelbar aus den Zahlen der Grundformen der ersten und der dritten Klasse im anfänglichen Flächenausdrucke bestimmen.

Denn bestehe dieser Ausdruck aus \(u\) Grundformen der ersten Klasse, aus \(s\) der zweiten und aus \(t\) der dritten, also aus \(u+s+t\) Gliedern, so ist die Anzahl aller in ihm enthaltenen Linien überhaupt \NFolio{MB2}{461}gleich \(u+2s+3t\); und da jede derselben zweimal sich vorfindet (\Go{or-19-s9}{§. 9}, 4), so ist die Anzahl aller verschiedenen Linien des Ausdruckes gleich \(\frac{1}{2}(u+2s+3t)\), --- woraus zugleich noch folgt, dass die Zahlen \(u\) und \(t\) entweder beide gerade, oder beide ungerade sind.

Nun bestand das Verfahren, durch welches der Ausdruck nach und nach bis auf zwei Glieder reducirt wurde, anfänglich darin, dass zwei Glieder, welche nur eine Linie gemein hatten, mit Weglassung der gemeinsamen Linie zu einem verbunden wurden (\Go{or-19-s13}{§. 13}), z. B.
\[(ab)+(bcd)=(acd),\]
und dass man, wenn dieses Verfahren noch nicht ausreichte, drei Glieder von den Formen \((abA'B')+(aA'C)+(bD)\) in zwei von den Formen \((xB'A'C)+(xA'D)\) zusammenzog (\Go{or-19-s14}{§. 14}), wodurch an die Stelle der zwei Linien \(a\) und \(b\) die eine \(x\) trat. Bei jeder dieser beiden Reductionsarten wird folglich sowohl die Gliederzahl, als die Anzahl der verschiedenen Linien um die Einheit vermindert. Es wird daher nach irgend \(r\) Reductionen
\[\begin{aligned} \text{die Gliederzahl } &=u+s+t-r, \\ \text{die Linienzahl } &=\frac{1}{2}(u+2s+3t)-r, \end{aligned}\]
und es ist mithin \Sp{nach}, wie \Sp{vor} allen Reductionen
\[\text{die Linienzahl weniger der Gliederzahl }=\frac{1}{2}(t-u).\]

Nachdem folglich die anfängliche Gliederzahl bis auf 2 reducirt worden, so wird die um 2 verminderte Linienzahl gleich \(\frac{1}{2}(t-u)\), und daher, weil dann die Linienzahl gleich der Klassenzahl \(n\) der Fläche ist (\Go{or-19-s15}{§. 15}),
\[n=\frac{1}{2}(t-u)+2, \tag{A}\]
d. h. \emph{für eine durch Grundformen der drei ersten Klassen ausgedrückte geschlossene Fläche findet sich die Klassenzahl, wenn man die Hälfte des Restes, welcher nach Abzug der Zahl der Grundformen erster Klasse von der Zahl derer der dritten Klasse übrig bleibt, um zwei Einheiten vermehrt.}

So sind zu Folge der in \Go{or-19-s8}{§. 8} und \Go{or-19-s9}{§. 9} aufgestellten Schemata
\[\begin{array}{lccccc} \text{für die Flächen} & \varphi', & \varphi'', & \varphi''', & \varphi^{\text{IV}}, & \varphi^{\text{V}}, \\ \text{die Zahlen } u & 2, & 3, & 2, & 4, & 2, \\ \text{die Zahlen } t & 0, & 1, & 2, & 4, & 6, \\ \text{folglich die Klassenzahlen} & 1, & 1, & 2, & 2, & 4; \end{array}\]
--- vollkommen übereinstimmend mit den schon in \Go{or-19-s15}{§. 15} angegebenen Klassenzahlen dieser Flächen.

\SecKey{19-s19}\NFolio{MB2}{462}§. 19. In der Gleichung \((A)\), durch welche so eben die Klassenzahl \(n\) einer Fläche mittelst der Zahlen \(u\) und \(t\) von Grundformen der ersten und der dritten Klasse bestimmt wurde, kann man die letzteren Zahlen noch auf andere Weise definiren und damit der Gleichung selbst eine noch leichter zu fassende Bedeutung abgewinnen.

Bei der in \Go{or-19-s6}{§§. 6} bis \Go{or-19-s9}{9} angestellten Zerlegung einer geschlossenen Fläche \(\varphi\) durch parallele Ebenen \(\varepsilon_0\), \(\varepsilon_1\), \(\ldots\) in Grundformen der drei ersten Klassen fiel nämlich zwischen je zwei dieser Ebenen, welche zunächst auf einander folgten, entweder eine und nur eine Grundform der ersten, oder eine und nur eine Grundform der dritten Klasse. Erstere Grundform wurde von einer mit \(\varepsilon_0\), \(\varepsilon_1\), \(\ldots\) parallelen Ebene in einem Puncte elliptisch, und letztere von einer solchen Ebene in einem Puncte hyperbolisch berührt, während bei einer Grundform der zweiten Klasse keine dergleichen Berührung stattfand. Die Zahl \(u\) der Grundformen erster Klasse ist daher auch gleich der Zahl der Puncte, in denen die Fläche \(\varphi\) von einer mit \(\varepsilon_0\) parallel sich fortbewegenden Ebene \(\varepsilon\) elliptisch berührt wird, und ebenso ist \(t\) die Zahl der hyperbolischen Berührungspuncte von \(\varphi\) mit \(\varepsilon\).

Sei nun \(E\) ein elliptischer und \(H\) ein hyperbolischer Berührungspunct, so hat nach der Natur der elliptischen Berührung der Punct \(E\) unter allen ihm nächsten Puncten der Fläche \(\varphi\) entweder den grössten, oder den kleinsten Abstand von \(\varepsilon_0\) oder von sonst einer festen mit \(\varepsilon_0\) parallelen Ebene \(\zeta\), je nachdem der dem \(E\) nächstliegende Theil von \(\varphi\) der Ebene \(\zeta\) seine hohle, oder seine erhabene Seite zuwendet; und ähnlicher Weise ist der Abstand des \(H\) von \(\zeta\) ein Maximum und ein Minimum zugleich. Man kann daher \(u\) auch als die Zahl der Puncte der Fläche \(\varphi\) definiren, deren Abstände von einer beliebigen festen Ebene \(\zeta\) theils Maxima, theils Minima sind, und \(t\) als die Zahl der Puncte von \(\varphi\), deren Abstände von derselben Ebene \(\zeta\) Maxima und Minima zugleich sind. Zwischen diesen beiden Zahlen aber und der Klassenzahl \(n\) von \(\varphi\) wird immer die Gleichung \((A)\) bestehen.

\SecKey{19-s20}§. 20. Die zur Theilung der Fläche \(\varphi\) in Grundformen der drei ersten Klassen gebrauchten parallelen Ebenen \(\varepsilon_0\), \(\varepsilon_1\), \(\ldots\) kann man als Stücke von Kugelflächen betrachten, welche einen gemeinsamen im Unendlichen liegenden Mittelpunct haben. Zu demselben Zwecke kann man aber auch eine Reihe endlicher Kugelflächen mit einem gemeinsamen beliebig zu wählenden Mittelpuncte anwenden \NFolio{MB2}{463}und dadurch zu einer noch etwas allgemeineren Auffassung der Zahlen \(u\) und \(t\) gelangen.

Setzen wir nämlich, dass von dieser Reihe concentrischer Kugelflächen \(\sigma_0\), \(\sigma_1\), \(\ldots\) die erste \(\sigma_0\) und die letzte die Fläche \(\varphi\) ganz zwischen sich liegend haben, und dass sie dergestalt auf einander folgen, dass zwischen je zwei nächsten der Reihe eine und nur eine mit ihnen concentrische die Fläche \(\varphi\) berührende Kugelfläche beschrieben werden kann, so wird die Fläche \(\varphi\) durch ihre Schnitte mit \(\sigma_1\), \(\sigma_2\), \(\ldots\), wie vorhin, in Grundformen getheilt, von denen zwischen je zwei nächsten der Kugelflächen \(\sigma_0\), \(\sigma_1\), \(\sigma_2\), \(\ldots\), ausser den Grundformen der zweiten Klasse, immer noch eine und nur eine entweder der ersten, oder der dritten Klasse enthalten ist, je nachdem nämlich die zwischen die beiden Kugelflächen fallende Berührung eine elliptische, oder eine hyperbolische ist.

Das mittelst der Grenzlinien dieser Grundformen zu bildende Schema von \(\varphi\) ist nun ersichtlich von derselben Beschaffenheit, welche das frühere nach \Go{or-19-s9}{§. 9} hatte, und die Schlüsse, durch welche wir, von jenem Schema ausgehend, zu der Gleichung \((A)\) zwischen den Zahlen \(u\) und \(t\) der Grundformen der ersten und der dritten Klasse und der Klassenzahl \(n\) von \(\varphi\) selbst gelangten, müssen auch gegenwärtig anwendbar sein. Wie in \Go{or-19-s19}{§. 19} zeigt sich ferner auch hier, dass \(u\) gleich der Zahl der elliptischen, und \(t\) gleich der Zahl der hyperbolischen Berührungen von \(\varphi\) mit den zwischen \(\sigma_0\), \(\sigma_1\), \(\ldots\) fallenden concentrischen Kugelflächen ist; und es erhellt, dass, wenn \(O\) das gemeinsame Centrum der letzteren, \(E\) einen elliptischen und \(H\) einen hyperbolischen Berührungspunct bezeichnet, unter allen von \(O\) an Puncte von \(\varphi\), welche dem \(E\) unendlich nahe liegen, zu ziehenden Radien der Radius \(OE\) ein Maximum oder ein Minimum ist, je nachdem die Fläche \(\varphi\) in der Nähe von \(E\) ihre hohle oder ihre erhabene Seite dem \(O\) zukehrt, der Radius \(OH\) aber unter allen ihm nächsten Radien ein Maximum und ein Minimum zugleich ist.

\emph{Die Anzahl \((=u+t)\) aller Normalen einer geschlossenen Fläche, welche sich von einem beliebigwo angenommenen Puncte \(O\) bis zur Fläche ziehen lassen, ist demnach stets eine gerade Zahl} (\Go{or-19-s18}{§. 18}); \emph{und wenn \(u\) unter diesen Normalen theils Maxima, theils Minima, die \(t\) übrigen aber Maxima und Minima zugleich sind, so ist \(t-u\) eine von dem Orte des \(O\) unabhängige Zahl, deren Hälfte, um zwei Einheiten vergrössert, die Klassenzahl \(n\) der Fläche gibt.}

So lassen sich z. B. bei dem Ellipsoid von seinem Mittelpuncte aus, wenn dieser für den Punct \(O\) genommen wird, sechs auf der Fläche normale Radien, die Hälften der drei Hauptaxen, ziehen. \NFolio{MB2}{464}Zwei dieser Radien sind Maxima, zwei andere Minima, und die zwei übrigen Maxima und Minima zugleich. Hier ist also \(u=4\), \(t=2\), mithin
\[n=\frac{1}{2}(t-u)+2=1,\]
und daher das Ellipsoid, ebenso wie eine Kugelfläche, eine Fläche der ersten Klasse.

Werde ferner bei der in \Go{or-19-s7}{§. 7}, 3 construirten Ringfläche \(\varphi'''\) der Punct \(O\) irgendwo in der Ebene \(\lambda\) angenommen, welche die Fläche in zwei concentrischen Kreisen symmetrisch halbirte, und treffe eine durch \(O\) und den Mittelpunct dieser Kreise gelegte Gerade den äusseren Kreis in \(A\), \(D\), den inneren in \(B\), \(C\), so dass \(A\), \(B\), \(C\), \(D\) die Aufeinanderfolge dieser vier Puncte sei. Alsdann sind unter allen von \(O\) an die Fläche zu ziehenden Radien die nach \(A\), \(B\), \(C\), \(D\) gehenden allein auf der Fläche normal. Unter diesen vier Radien ist aber, wenn \(O\) dem \(A\) näher, als den drei übrigen Puncten \(B\), \(C\), \(D\) liegt, \(OA\) ein Mininum\Sic{115}, \(OD\) ein Maximum, und \(OB\), \(OC\) sind Maxima und Minima zugleich; liegt aber \(O\) dem \(B\) näher, als den \(A\), \(C\), \(D\), so ist \(OB\) ein Minimum und \(OD\) ein Maximum, während \(OA\), \(OC\) Maxima und Minima zugleich sind; u. s. w. Hier ist also immer \(u=2\), \(t=2\), und folglich nach der Formel \((A)\) in \Go{or-19-s18}{§. 18} die Klassenzahl \(n\) der Fläche \(\varphi'''\) gleich 2 --- übereinstimmend mit \Go{or-19-s15}{§. 15} und \Go{or-19-s18}{§. 18} zu Ende.

\Sp{Zusatz}. Setzt man die Zahl aller von einem beliebigen Puncte \(O\) an eine geschlossene Fläche normal zu ziehenden Radien \((=u+t)\) gleich \(N\), so ergibt sich mit Hülfe von \((A)\) in \Go{or-19-s18}{§. 18}
\[u=\frac{1}{2}N-n+2 \text{ und } t=\frac{1}{2}N+n-2.\]
Für eine geschlossene Fläche der ersten Klasse ist daher
\[u=\frac{1}{2}N+1 \text{ und } t=\frac{1}{2}N-1, \tag{R}\]
für eine der zweiten Klasse
\[u=\frac{1}{2}N \text{ und } t=\frac{1}{2}N,\]
für eine der dritten
\[u=\frac{1}{2}N-1 \text{ und } t=\frac{1}{2}N+1,\]
für eine der vierten
\[u=\frac{1}{2}N-2 \text{ und } t=\frac{1}{2}N+2,\]
u. s. w., wozu ich nur noch bemerke, dass unter diesen Gleichungen die zwei mit \((R)\) bezeichneten, und diese allein, sich bereits in einer im \emph{Journal de l'école polytechnique, cahier} 37, enthaltenen Abhandlung: \emph{Démonstration d'une propriété générale des surfaces fermées, par M. Reech}, bewiesen finden, und dass daher in dieser Abhandlung unter \emph{surfaces fermées} bloss die von mir sogenannten Flächen der \NFolio{MB2}{465}\emph{ersten} Klasse zu verstehen sind, --- ähnlicher Weise, wie man die Gleichung
\[E+F=K+2\]
als allgemeine Relation zwischen den Zahlen der Ecken, Flächen und Kanten eines Polyëders hinzustellen pflegt, obschon sie nur für diejenigen Polyëder gilt, deren Oberflächen geschlossene Flächen der ersten Klasse sind.

\ShortRule
\SecKey{19-s21}§. 21. Die Zahlen \(u\) und \(t\), durch welche die Klassenzahl \(n\) einer geschlossenen Fläche \(\varphi\) bestimmt wurde, lassen sich nach \Go{or-19-s20}{§. 20} auch definiren als die Zahlen der resp. elliptischen und hyperbolischen Berührungen der Fläche \(\varphi\) mit einer veränderlichen Kugelfläche \(\sigma\), welche anfänglich die Fläche \(\varphi\) ganz umhüllt und sich hierauf, ohne den Ort ihres Mittelpunctes \(O\) zu verändern, allmählich bis zu diesem Puncte zusammenzieht.

Man kann aber die Zahlen \(u\) und \(t\) in noch allgemeinerem Sinne auffassen, indem man anstatt einer veränderlichen Kugelfläche eine veränderliche Fläche der ersten Klasse überhaupt anwendet, und kann dadurch den Hauptsatz des \Go{or-19-s20}{§. 20} auf folgende Weise noch verallgemeinern:

\emph{Wird irgend eine geschlossene Fläche \(\chi\) von einer zur ersten Klasse gehörigen Fläche \(\tau\) anfänglich umschlossen, und verkleinert sich hierauf die Fläche \(\tau\), eine Fläche der ersten Klasse bleibend, nach und nach dergestalt, dass von je zwei nächstfolgenden Formen derselben die folgende von der vorhergehenden ganz umschlossen wird, und sich somit die Fläche \(\tau\) zuletzt in einen Punct zusammenzieht, und dass die hierbei stattfindenden successiven Berührungen von \(\tau\) mit \(\chi\) in Puncten, nicht in Linien geschehen, so ist, wenn von diesen Berührungen \(u\) elliptisch und \(t\) hyperbolisch sind, die Klassenzahl der Fläche \(\chi\) gleich \(\frac{1}{2}(t-u)+2\).}

Um diesen Satz darzuthun, will ich vorher zeigen, dass und wie zwei \emph{körperliche Räume}, deren jeder von einer geschlossenen Fläche der ersten Klasse begrenzt ist, in elementar verwandtschaftliche Beziehung gebracht werden können.

Man bezeichne die zwei Räume mit \((S)\) und \((T)\), und die sie begrenzenden Flächen mit \(\sigma_1\) und \(\tau_1\). Man füge zu \(\sigma_1\) eine Reihe anderer Flächen der ersten Klasse \(\sigma\), \(\sigma'\), \(\sigma''\), \(\ldots\), von denen \(\sigma\) von \(\sigma_1\), \(\sigma'\) von \(\sigma\), \(\sigma''\) von \(\sigma'\), u. s. w. in unendlicher Nähe umschlossen ist, hinzu, bis man zuletzt auf eine von einem einfachen Puncte \(M\) nicht mehr zu unterscheidende Fläche kommt. Der Raum \((S)\) wird dadurch \NFolio{MB2}{466}in unendlich viele unendlich dünne Schalen \(\sigma_1\sigma\), \(\sigma\sigma'\), \(\sigma'\sigma''\), \(\ldots\) zerlegt, von denen die eine in der anderen enthalten ist. --- Ganz auf dieselbe Weise denke man sich auch den Raum \((T)\) durch \emph{eben so viele} in einander begriffene Flächen erster Klasse \(\tau\), \(\tau'\), \(\tau''\), \(\ldots\), von denen die letzte ein einfacher Punct \(N\) ist, in unendlich dünne Schalen \(\tau_1\tau\), \(\tau\tau'\), \(\tau'\tau''\), \(\ldots\) zerlegt.

Weil ferner \(\sigma_1\) und \(\tau_1\) Flächen der ersten Klasse sein sollen, so sind sie einander elementar verwandt, und man kann daher je einem Puncte \(T\) in \(\tau_1\) je einen Punct \(S\) in \(\sigma_1\) dergestalt entsprechend setzen, dass je zwei einander unendlich nahen Puncten in \(\tau_1\) zwei einander unendlich nahe Puncte in \(\sigma_1\) entsprechen. Hat man auf solche Weise zu allen Puncten \(T\), \(T'\), \(\ldots\) in \(\tau_1\) die entsprechenden \(S\), \(S'\), \(\ldots\) in \(\sigma_1\) bestimmt, so ziehe man von \(N\) bis zu jedem Puncte \(T\) in \(\tau_1\) eine Linie. Jede dieser Linien wird jede der Flächen \(\ldots\), \(\tau''\), \(\tau'\), \(\tau\) durchgehen. Man ziehe aber die Linien \(NT\) also, dass erstens keine der Flächen \(\ldots\), \(\tau'\), \(\tau\), \(\tau_1\) von \(NT\) in mehr als einem Puncte getroffen wird, und dass zweitens, wenn \(T\) und \(T'\) zwei einander unendlich nahe Puncte in \(\tau_1\) sind, die Linien \(NT\) und \(NT'\) nicht bloss in \(T\) und \(T'\), sondern auch überall zwischen diesen Endpuncten nur unendlich wenig von einander entfernt liegen. --- Nach denselben zwei Regeln verbinde man auch im anderen Raume \((S)\) den Punct \(M\) mit allen Puncten \(S\) der Fläche \(\sigma_1\) durch Linien \(MS\).

Nach diesen Vorbereitungen lässt sich nun zu jedem Puncte \(Q\) des Raumes \((T)\) ein ihm im Raume \((S)\) nach dem Gesetze der elementaren Verwandtschaft entsprechender Punct \(P\) sogleich angeben. Immer nämlich kann man \(Q\) als den Durchschnitt einer gewissen \(\tau^{(\mu)}\) unter den den Raum \((T)\) füllenden Flächen \(\tau\), \(\tau'\), \(\ldots\) mit einer gewissen \(NT^{(\nu)}\) unter den denselben Raum füllenden Linien \(NT\), \(NT'\), \(\ldots\) betrachten; und es wird, wenn im Raume \((S)\) die Fläche \(\sigma^{(\mu)}\) die ebensovielte unter den auf einander folgenden \(\sigma\), \(\sigma'\), \(\ldots\) ist, als es \(\tau^{(\mu)}\) in der Reihe \(\tau\), \(\tau'\), \(\ldots\) war, und wenn \(S^{(\nu)}\) der dem \(T^{(\nu)}\) entsprechende Punct der Fläche \(\sigma_1\) ist, der Durchschnitt von \(\sigma^{(\mu)}\) mit der Linie \(MS^{(\nu)}\) der dem \(Q\) entsprechende Punct \(P\) sein. Denn man ersieht ohne Weiteres, dass hiernach, wenn \(Q\) und \(Q'\) zwei einander unendlich nahe Puncte in \((T)\) sind, auch die ihnen in \((S)\) entsprechenden \(P\) und \(P'\), wie es die elementare Verwandtschaft erfordert, einander unendlich nahe sein werden. --- Man kann hieraus noch folgern, dass, wenn zu allen Puncten einer im Raume \((T)\) enthaltenen geschlossenen Fläche \(\chi\) auf die eben gedachte Art die entsprechenden Puncte im anderen Raume \((S)\) bestimmt werden, die letzteren Puncte eine der \(\chi\) elementar verwandte Fläche in \((S)\) bilden, dass folglich (\Go{or-19-s17}{§. 17} zu Ende) beide Flächen zu einer und derselben \NFolio{MB2}{467}Klasse gehören, und dass jedem Puncte der Fläche \(\chi\), in welchem sie von einer der Flächen \(\tau\), \(\tau'\), \(\ldots\), sei es elliptisch oder hyperbolisch, berührt wird, ein resp. elliptischer oder hyperbolischer Berührungspunct der Fläche \(\varphi\) mit der gleichvielten unter den Flächen \(\sigma\), \(\sigma'\), \(\ldots\) entspricht.

Der jetzt noch übrige Beweis des am Anfang dieses Paragraphen gegebenen Satzes lässt sich nun ohne Schwierigkeit führen. --- Weil die Fläche \(\sigma_1\) und die darauf folgenden \(\sigma\), \(\sigma'\), \(\ldots\), bis zu der in \(M\) verschwindenden, Flächen der ersten Klasse sein sollen, so können und wollen wir sie insgesammt concentrische Kugelflächen sein lassen, deren gemeinsamer Mittelpunct \(M\) ist, und wollen alle die von \(M\) nach den Puncten \(S\), \(S'\), \(\ldots\) der Fläche \(\sigma_1\) zu ziehenden Linien als gerade annehmen. Werde hierauf nach der vorhin gezeigten Weise zu jedem Puncte des Raumes \((T)\) der entsprechende des Raumes \((S)\), und damit zu der gegebenen Fläche \(\chi\) in \((T)\) die entsprechende \(\varphi\) in \((S)\) bestimmt. Von letzterer ergibt sich nach \Go{or-19-s20}{§. 20} die Klassenzahl aus den Zahlen \(u\) und \(t\) der elliptischen und der hyperbolischen Berührungen von \(\varphi\) mit einer sich allmählich in \(\sigma\), \(\sigma'\), \(\ldots\) und zuletzt in \(M\) zusammenziehenden Kugelfläche. Es haben aber, wie eben bemerkt worden, die Flächen \(\varphi\) und \(\chi\) eine und dieselbe Klassenzahl, und es entspricht jeder elliptischen oder hyperbolischen Berührung von \(\varphi\) mit einer der \(\sigma\), \(\sigma'\), \(\ldots\) eine resp. elliptische oder hyperbolische Berührung von \(\chi\) mit einer der \(\tau\), \(\tau'\), \(\ldots\); folglich u. s. w.

\SecKey{19-s22}§. 22. Ich kann hierbei nicht umhin, auf den Zusammenhang noch aufmerksam zu machen, der zwischen der Formel \((A)\) in \Go{or-19-s18}{§. 18} und derjenigen stattfindet, welche zwischen den Ecken-, Flächen- und Kantenzahlen eines Polyëders und der Klassenzahl des letzteren besteht. Vorausgesetzt nämlich, dass die Oberfläche eines Polyëders nicht aus getrennten Theilen zusammengesetzt ist, sondern dass man, auf ihr fortgehend, von jedem Puncte derselben zu jedem anderen ihrer Puncte gelangen kann, und dass jede einzelne Polyëderfläche nur von einem Perimeter, nicht von zwei oder mehreren dergleichen begrenzt ist, --- dieses vorausgesetzt, rechne man eine solche Oberfläche, ebenso wie eine geschlossene Fläche überhaupt, zur \(n\)ten Klasse, wenn bei der immer möglichen Zerlegung der Oberfläche in zwei Grundformen, d. i. in zwei Flächen, deren jede einer ebenen Fläche elementar verwandt ist, eine jede derselben von \(n\) geschlossenen Linien begrenzt ist.

Um jetzt auf ein solches Polyëder den Satz des \Go{or-19-s21}{§. 21} anwenden zu können, wollen wir uns die Ecken und Kanten des Polyëders \NFolio{MB2}{468}um ein unendlich Weniges abgestumpft vorstellen und somit seine Oberfläche, welche \(\pi\) heisse, in eine sich nach dem Gesetze der Stetigkeit fortziehende Fläche übergehen lassen. Wir wollen ferner eine die \(\pi\) umschliessende Fläche \(\tau\) der ersten Klasse beschreiben, diese hierauf, wie im Obigen, allmählich sich verkleinern lassen, und zwar jetzt dergestalt, dass sie während dessen die Fläche \(\pi\) nach und nach in jeder Ecke, Fläche und Kante der letzteren einmal berühre.

Von diesen Berührungen sind die der Ecken und Flächen ersichtlich elliptischer Natur; dagegen werden die der Kanten hyperbolische sein. Denn da man sich den Krümmungshalbmesser des Durchschnittes einer abgestumpften Kante mit einer auf ihrer Längenrichtung perpendicularen Ebene unendlich klein zu denken hat, so liegen in unmittelbarer Nähe bei einer solchen Berührung die eben gedachte Durchschnittslinie und die Längenrichtung der Kante auf entgegengesetzten Seiten der berührenden Fläche \(\tau\).

Setzt man demnach die Zahlen der Ecken, Flächen und Kanten des Polyëders resp. gleich \(E\), \(F\) und \(K\), so werden die im Satze mit \(u\) und \(t\) bezeichneten Zahlen gleich \(E+F\) und \(K\), und damit die Klassenzahl des Polyëders,:
\[n=\frac{1}{2}(t-u)+2=\frac{1}{2}(K-E-F)+2.\]

Die hieraus fliessende Gleichung
\[E+F=K-2(n-2)\]
hat zuerst \emph{Lhuilier} gegeben. Sie findet sich in einem \emph{Mémoire sur la polyédrométrie, contenant une démonstration directe du théorème d'Euler sur les polyèdres, et un examen des diverses exceptions auxquelles ce théorème est assujetti; par M. Lhuilier, \(\ldots\) Extrait par M. Gergonne} im 3. Bande der \emph{Gergonne}'schen Annalen. Dass daselbst (S. 181) \(n-1\) statt des hiesigen \(n-2\) zu lesen ist, hat darin seinen Grund, dass \emph{Lhuilier} das im Vorliegenden so genannte Polyëder der ersten Klasse, also dasjenige, für welches die von \emph{Euler} zuerst aufgestellte Gleichung
\[E+F=K+2\]
gilt, als Regel, die Polyëder höherer Klassen aber als Ausnahmen betrachtet und nach der zu Ende von \Go{or-19-s15}{§. 15} angegebenen Vorstellungsweise unter \(n\) die Anzahl der Kanäle versteht, von denen ein regelrechtes Polyëder, d. i. ein Polyëder der ersten Klasse, durchbohrt ist.

\ShortRule
\SecKey{19-s23}\NFolio{MB2}{469}§. 23. Zum Schlusse füge ich noch Einiges über die elementare Verwandtschaft zwischen \emph{Körpern} hinzu.

In \Go{or-19-s21}{§. 21} ist bereits bewiesen worden, dass zwei körperliche Räume, deren jeder von einer Fläche der ersten Klasse umschlossen ist, einander elementar verwandt sind; und eben so werden auch zwei Körper, von denen jeder eine Fläche der zweiten Klasse, oder jeder eine Fläche der dritten, u. s. w. zur Grenze hat, in elementarer Verwandtschaft stehen.

Ein zusammenhängender Körper, d. i. ein solcher, bei welchem man, in ihm selbst fortgehend, von jedem seiner Puncte zu jedem anderen Puncte desselben gelangen kann, kann aber auch zwei oder mehrere geschlossene Flächen zu Grenzen haben. Die eine derselben ist die \Sp{äussere} Grenze; die übrigen, welche nicht zum Körper gehörige Theile des Raumes umhüllen, und von denen daher je zwei stets neben einander, nicht die eine innerhalb der anderen, liegen, sind die \Sp{inneren} Grenzen des Körpers.

Um von diesen zusammengesetzteren Körpern nur die einfachsten hier noch in Betracht zu ziehen, so erhellt leicht, dass zwei Körper \(K\) und \(K'\), von denen \(K\) die Flächen \(\alpha\) und \(\iota\), \(K'\) die Flächen \(\alpha'\) und \(\iota'\) resp. zur äusseren und zur inneren Begrenzung hat, in dem Falle einander elementar verwandt sind, wenn sämmtliche vier Flächen zur ersten Klasse gehören. Denn offenbar kann man alsdann alle die von \(\alpha\) und \(\alpha'\) umschlossenen Puncte dergestalt in elementar verwandtschaftliche Beziehung bringen, dass die darunter begriffenen von \(\iota\) und \(\iota'\) umschlossenen Puncte für sich in solcher Beziehung stehen. Hiermit aber sind zugleich den Puncten zwischen \(\alpha\) und \(\iota\) die Puncte zwischen \(\alpha'\) und \(\iota'\) entsprechend gesetzt, und dadurch die Körper \(K\) und \(K'\) in elementar verwandtschaftliche Beziehung gebracht.

Auf ähnliche Art erhellt die elementare Verwandtschaft zwischen \(K\) und \(K'\), wenn \(\alpha\), \(\iota\) und \(\alpha'\), \(\iota'\) insgesammt Flächen der zweiten Klasse sind, sowie wenn \(\alpha\) und \(\alpha'\) zur ersten und \(\iota\) und \(\iota'\) zur zweiten Klasse, oder umgekehrt \(\alpha\) und \(\alpha'\) zur zweiten und \(\iota\) und \(\iota'\) zur ersten gehören.

Es herrscht aber zwischen \(K\) und \(K'\) auch dann elementare Verwandtschaft, wenn \(\alpha\) und \(\iota\) von der ersten und zweiten, und \(\alpha'\) und \(\iota'\) von der zweiten und ersten Klasse sind.

Um dieses darzuthun wollen wir die Körper \(K\) und \(K'\) zuerst möglichst regelmässig gebildet annehmen. Sei zu dem Ende \(CAD\) (vergl. \Go{or-fig-MB2_470.12}{Fig. 12}) ein in \(A\) halbirter Halbkreis. Man beschreibe in seiner Ebene und innerhalb desselben einen ihn in \(A\) berührenden Kreis \(k\), dessen Durchmesser daher kleiner als \(\frac{1}{2}CD\) ist, und theile diesen Kreis \NFolio{MB2}{470}in \(n(=\infty)\) Elemente \(AA_1\), \(A_1A_2\), \(\ldots\), \(A_{n-1}A\), und desgleichen die Linie \(CD\) in \(n\) Elemente \(CC_1\), \(C_1C_2\), \(\ldots\), \(C_{n-1}D\). Man ziehe hierauf in der vom Halbkreise \(CAD\), vom Kreise \(k\) und von der Geraden \(CD\) begrenzten Ebene von \(A_1\) bis \(C_1\), von \(A_2\) bis \(C_2\), u. s. w., von \(A_{n-1}\) bis \(C_{n-1}\) Linien dergestalt, dass die erste \(A_1C_1\) dem Quadranten \(AC\), die letzte \(A_{n-1}C_{n-1}\) dem Quadranten \(AD\), und überhaupt je zwei nächstfolgende derselben, ohne einander zu begegnen, überall einander unendlich nahe bleiben. Auch mögen diese Linien, eben so wie die Quadranten \(AC\) und \(AD\), die Gerade \(CD\) rechtwinklig treffen.

Wird nunmehr diese Figur um \(CD\) als Axe gedreht, so beschreibt der Halbkreis \(CAD\) eine Kugelfläche \(\sigma\), der Kreis \(k\) eine Ringfläche \(\varrho\), welche die \(\sigma\) in dem von \(A\) bei der Drehung beschriebenen Kreise berührt, und die Linien \(A_1C_1\), \(A_2C_2\), \(\ldots\), \(A_{n-1}C_{n-1}\) erzeugen gekrümmte von Kreisen begrenzte Flächen \(\varphi_1\), \(\varphi_2\), \(\ldots\), \(\varphi_{n-1}\). Durch letztere Flächen aber wird der von \(\sigma\), als äusserer, und von \(\varrho\), als innerer Grenze, umschlossene Körper \(\sigma\varrho\) in unendlich dünne kreisförmige Schalen zerlegt, z. B. in die Schale, welche \(\varphi_1\) und \(\varphi_2\) zu ihren beiden Hauptflächen hat, und deren Randfläche durch das Element \(A_1A_2\) bei dessen Drehung um \(CD\) entsteht.

\Figs{\OneFig{MB2_470.12}{12}}
Bezeichne jetzt \(\varrho'\) eine zweite Ringfläche, die, gleich der vorigen \(\varrho\), durch Drehung eines Kreises um eine in seiner Ebene enthaltene und ihn nicht treffende Axe erzeugt worden, wobei wir uns diese Axe auf der Ebene der Zeichnung perpendicular denken wollen; und seien \(k'\), \(k_1'\), \(k_2'\), \(\ldots\), \(k_{n-1}'\) \(n\) cyklisch und unendlich nahe auf einander folgende und daher sämmtlich in \(\varrho'\) enthaltene Lagen dieses Kreises. Zu \(k'\) werde noch die Kugelfläche \(\sigma'\) zugefügt, von welcher \(k'\) ein grösster Kreis ist, und welche die \(\varrho'\) in \(k'\) berühren wird. Innerhalb \(\varrho'\) und ausserhalb \(\sigma'\) setze man ferner (vergl. \Go{or-fig-MB2_470.13}{Fig. 13}) von \(k_1'\), \(k_2'\), \(\ldots\), \(k_{n-1}'\) begrenzte Flächen \(\varphi_1'\), \(\varphi_2'\), \(\ldots\), \(\varphi_{n-1}'\) hinzu, von denen \(\varphi_1'\) und \(\varphi_{n-1}'\) den zwei Halbkugelflächen, in welche \(\sigma_1\Sic{116}\) durch \(k'\) getheilt wird, und eben so je zwei nächstfolgende, wie \(\varphi_1'\) und \(\varphi_2'\), einander überall unendlich nahe sind.

\Figs{\OneFig{MB2_470.13}{13}}
\NFolio{MB2}{471}Die \(n\) Schalen, in welche durch diese Flächen der zwischen \(\varrho\Sic{117}\) und \(\sigma'\) begriffene Körper \(\varrho'\sigma'\) getheilt wird, können nun ersichtlich der Reihe nach den \(n\) Schalen, in welche vorhin der Körper \(\sigma\varrho\) zerlegt wurde, elementar verwandt gesetzt werden; und da die \(n\) ersteren Schalen in derselben gegenseitigen Verbindung, wie die \(n\) letzteren stehen, so werden die Körper \(\sigma\varrho\) und \(\varrho'\sigma'\) selbst elementar verwandt sein.

Hierbei werden sich zugleich die Kugelflächen \(\sigma\) und \(\sigma'\) entsprechen, weil sie von den halbkugelförmigen Grenzen der ersten und der letzten Schale bei dem einen, wie bei dem anderen Systeme von Schalen gebildet sind. Eben deshalb aber, und wenn man noch um \(\sigma\) eine mit \(\sigma\) concentrische Kugelfläche \(\sigma_0\), und innerhalb \(\sigma'\) eine mit \(\sigma'\) concentrische Kugelfläche \(\sigma_0'\) construirt, werden nicht nur die Kugelschaalen (von endlicher Dicke) \(\sigma_0\sigma\) und \(\sigma'\sigma_0'\) für sich, sondern auch die Körper \(\sigma_0\sigma+\sigma\varrho\) und \(\varrho'\sigma'+\sigma'\sigma_0'\), d. i. die Körper \(\sigma_0\varrho\) und \(\varrho'\sigma_0'\) elementar verwandt sein, von welchen zwei letzteren weder die zwei Grenzflächen des einen, noch die zwei des anderen einander mehr berühren.

Sind endlich, wie oben, \(\alpha\), \(\alpha'\) die äusseren und \(\iota\), \(\iota'\) die inneren Grenzflächen zweier Körper \(\alpha\iota\) und \(\alpha'\iota'\), und sind \(\alpha\), \(\iota'\) irgend zwei Flächen der ersten, und \(\alpha'\), \(\iota\) irgend zwei der zweiten Klasse, so ist, weil auch \(\sigma_0\), \(\sigma_0'\) zur ersten und \(\varrho\), \(\varrho'\) zur zweiten Klasse gehören, nach dem am Anfange des \Go{or-19-s23}{§. 23} Bemerkten, der Körper \(\alpha\iota\) dem \(\sigma_0\varrho\) und der Körper \(\alpha'\iota'\) dem \(\varrho'\sigma_0'\) elementar verwandt. Erwiesenermaassen stehen aber \(\sigma_0\varrho\) und \(\varrho'\sigma_0'\) selbst in elementarer Verwandtschaft; folglich auch \(\alpha\iota\) und \(\alpha'\iota'\). \emph{Q. e. d.}

\emph{Zwei Körper, deren jeder von einer Fläche der ersten und einer Fläche der zweiten Klasse begrenzt ist, sind demnach stets in elementarer Verwandtschaft, mögen die äusseren Grenzflächen für sich, und damit auch die inneren für sich, entweder zu einerlei Klasse oder zu verschiedenen gehören.}

Es lässt sich hiernach erwarten, dass überhaupt zwei Körper elementar verwandt sein werden, wenn der eine von ihnen von eben so viel geschlossenen Flächen, wie der andere, begrenzt ist, und wenn die Klassenzahlen der Grenzflächen des einen Körpers dieselben, wie bei dem anderen sind, --- gleich viel übrigens, ob die zwei äusseren Grenzflächen der beiden Körper zu einerlei Klasse gehören oder nicht. --- Die nähere Prüfung dieses Satzes bleibe jedoch einer anderen Gelegenheit vorbehalten.

\selectlanguage{german}\frenchspacing
\UnitStart{20}{No. 20}{20. Ueber die Bestimmung des Inhaltes eines Polyëders (1865)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~17 (1865). \emph{Gesammelte Werke}~II (1886), pp.~473--512}
\PaperTitle{\NFolio{MB2}{473}Ueber die Bestimmung des Inhaltes eines Polyëders.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft d. Wissenschaften, math.-phys. Klasse, 1865, Bd. 17, p. 31--68.]}
\NFolio{MB2}{475}Bereits vor fast hundert Jahren ist von A. L. F. \Sp{Meister} in den \emph{novi commentarii societatis reg. scient. Gotting., Tom. I ad annos} 1769 \& 1770 eine Abhandlung (\emph{Generalia de genesi figurarum planarum et inde pendentibus earum affectionibus}) erschienen, deren Gegenstand die Bestimmung des Inhaltes eines ebenen Vielecks in grösstmöglicher Allgemeinheit ist, indem hier auch solche Vielecke in Betracht gezogen werden, deren Perimeter sich selbst ein oder mehrere Male schneiden.

Nicht mit gleicher Allgemeinheit ist man bis jetzt bei Polyëdern zu Werke gegangen, sondern hat nur in einigen speciellen Fällen den Inhalt auch solcher Polyëder ermittelt, deren Oberflächen sich selbst schneiden. Denn hätte man die Eigenthümlichkeiten von Polyëdern dieser Art in ihrem ganzen Umfange durchforscht, so würde man auf den bis jetzt wohl noch nicht ausgesprochenen Satz gekommen sein, dass sich Polyëder construiren lassen, deren Inhalt gar nicht angebbar ist.

Ich will daher im Vorliegenden, nach Aufstellung einer möglichst allgemein gefassten Definition eines Polyëders überhaupt, die Bedingungen aufsuchen, unter welchen demselben ein Inhalt zukommt, und unter der Voraussetzung, dass diese Bedingungen erfüllt werden, die Formeln entwickeln, nach denen der Inhalt berechnet werden kann. Diese Inhaltsbestimmung werde ich aber auf doppelte Weise ausführen, indem ich, dem Principe der Dualität gemäss, das einemal die Ecken des Polyëders, und das anderemal die Ebenen seiner Flächen als gegebene Stücke voraussetze.

\ShortRule
\Head{\HeadMark{20-h1712}{Das Kantengesetz und der Ausdruck eines Polyëders}Das Kantengesetz und der Ausdruck eines Polyëders.}
\SecKey{20-s1}§. 1. Ein \Sp{ebenes Vieleck} kann man definiren als ein in einer Ebene enthaltenes System begrenzter gerader Linien, welche dergestalt mit einander verbunden sind, dass jeder der beiden Grenzpuncte \NFolio{MB2}{476}einer jeden der Linien mit dem Grenzpuncte noch einer und nur einer der übrigen Linien zusammenfällt. Die Linien selbst heissen die \Sp{Kanten} des Vielecks (statt des gewöhnlichen Ausdrucks \Sp{Seiten}, als welcher im Folgenden in einer anderen Bedeutung genommen wird), und den Inbegriff aller dieser Kanten nennt man den \Sp{Perimeter} desselben.

Aehnlicherweise lässt sich ein \Sp{Polyëder} als ein im Raume enthaltenes System dergestalt mit einander verbundener ebener Vielecke definiren, dass jede Kante eines jeden Vielecks die Kante noch eines und nur eines der übrigen Vielecke ist. Die von den einzelnen Vielecken begrenzten ebenen Flächen werden schlechthin die \Sp{Flächen} des Polyëders, und der Inbegriff aller dieser Flächen die \Sp{Oberfläche} des Polyëders genannt.

Indessen ist diesen Definitionen eines ebenen Vielecks und eines Polyëders eine Beschränkung noch hinzuzufügen. Denn nach der ersteren Definition könnten z. B. zwei in einer Ebene begriffene Dreiecke als ein Sechseck angesehen werden, da jeder der beiden Endpuncte einer jeden der sechs Kanten der beiden Dreiecke ein Grenzpunct einer der fünf übrigen Kanten ist; und ebenso würde man ein System von drei in einer Ebene liegenden Vierecken ein Zwölfeck nennen können; u. s. w. Dieses ist aber dem gewöhnlichen Begriffe eines Sechsecks, Zwölfecks, u. s. w. entgegen, und wir müssen daher die obige Definition eines ebenen Vielecks durch den Zusatz beschränken, dass ein Punct, welcher nur in den Kanten des Vielecks sich bewegen und aus einer Kante in eine der zwei anliegenden nur durch den gemeinsamen Grenzpunct beider übergehen kann, dennoch alle Kanten des Vielecks hinter einander zu durchlaufen im Stande ist. Und auf gleiche Art müssen wir, wenn nicht das System zweier Tetraëder ein Octaëder, u. s. w. heissen soll, der obigen Definition eines Polyëders die Bedingung noch zusetzen, dass ein Punct, welcher nur in den Flächen des Polyëders beweglich ist und aus einer derselben in eine der an sie grenzenden nur durch die gemeinsame Kante beider übergehen kann, dennoch aus jeder Polyëderfläche in jede der übrigen zu gelangen vermag.

Es werden daher im Folgenden alle die Polyëder ausgeschlossen bleiben, von deren Flächen eine oder etliche von mehr als einem Perimeter begrenzt sind, sowie alle diejenigen Polyëder, welche eine oder mehrere innere Höhlungen haben.

\SecKey{20-s2}§. 2. \emph{Jeder Kante eines ebenen Vielecks kann man eine solche Richtung beilegen, dass von je zwei Kanten, welche einen gemeinsamen Grenzpunct haben, dieser Punct stets der Endpunct der einen und der} \NFolio{MB2}{477}\emph{Anfangspunct der anderen Kante ist}, indem man nämlich jeder Kante die Richtung gibt, nach welcher sie von einem den ganzen Perimeter des Vielecks beschreibenden Puncte durchgangen wird. Den Complex aller dieser Richtungen nennt man den \Sp{Sinn} des Perimeters, und dieser ist gegeben, sobald nur von einer Kante die Richtung gegeben ist.

Dem eben ausgesprochenen, für jedes Vieleck gültigen und von selbst verständlichen Satze kann man in Bezug auf Polyëder den nachstehenden Satz gegenüberstellen:

\emph{Den Perimetern der ein Polyëder umgrenzenden Flächen können solche Sinne beigelegt werden, dass für jede Kante des Polyëders die zwei Richtungen, welche derselben, als der gemeinschaftlichen Kante zweier Polyëderflächen, in Folge der Sinne dieser zwei Flächen zukommen, einander entgegengesetzt sind.}

Wir wollen diesen für alle von den Geometern bisher in Betracht genommenen Polyëder geltenden und bald schärfer zu begründenden Satz das Gesetz der entgegengesetzten Kanten oder auch schlechthin das \Sp{Gesetz der Kanten} nennen und ihn uns zunächst an dem Tetraëder, als dem einfachsten Beispiele, erläutern.

Bezeichnen \(A\), \(B\), \(C\), \(D\) die vier Ecken eines solchen, und werden die vier Flächen desselben durch
\[BCD, CAD, DAB, ACB\]
ausgedrückt, so sind, in Folge der damit zugleich dargestellten Sinne dieser vier Dreiecke, \(BC\), \(CD\), \(DB\) die Richtungen der Kanten des ersten; \(CA\), \(AD\), \(DC\) die Richtungen der Kanten des zweiten; u. s. w., und man sieht auf den ersten Blick, dass hierbei, wie es das Gesetz der Kanten verlangt, von den zwei einer jeden Kante des Tetraëders zugehörigen Richtungen, wie \(CD\) in \(BCD\), und \(DC\) in \(CAD\), die eine der anderen entgegengesetzt ist.

\SecKey{20-s3}§. 3. Ein ebenes \Sp{Vieleck} soll im Folgenden ein \Sp{gewöhnliches} heissen, wenn sein Perimeter sich nicht selbst schneidet. Ebenso wollen wir ein \Sp{Polyëder} ein \Sp{gewöhnliches} nennen, wenn nicht nur jedes der ebenen Vielecke, von denen es gebildet wird, ein gewöhnliches ist, sondern auch die von den Flächen seiner Vielecke gebildete Oberfläche sich selbst nicht schneidet. Bei einem gewöhnlichen ebenen Vieleck kann man hiernach in der Ebene, in welcher es liegt, die \Sp{äussere} und die \Sp{innere Seite} seines \Sp{Perimeters}, und gleicherweise bei einem gewöhnlichen Polyëder im körperlichen Raume die \Sp{äussere} und die \Sp{innere Seite} der \Sp{Oberfläche} des Polyëders von einander unterscheiden.

\NFolio{MB2}{478}Denkt man sich auf der Ebene eines gewöhnlichen ebenen Vielecks im Perimeter desselben fortgehend, bis man zum Ausgangspuncte zurückgelangt ist, so wird man die innere Seite des Perimeters entweder stets zur Rechten, oder stets zur Linken haben. Man nenne hiernach den Sinn, nach welchem man den Perimeter durchgangen hat, einen resp. \Sp{nach der Rechten}, oder \Sp{nach der Linken} gehenden Sinn, und zwar in Bezug auf die Seite der Vielecksfläche, auf welche man beim Durchgehen ihres Perimeters herabgesehen hat, indem, wenn man sie von der entgegengesetzten Seite her betrachtet, der durch dieselbe Eckenfolge bestimmte Sinn des Perimeters sich in den entgegengesetzten verwandelt.

\SecKey{20-s4}§. 4. Mit Hülfe der in \Go{or-20-s3}{§. 3} definirten Begriffe ist es nun leicht, den Satz am Ende von \Go{or-20-s2}{§. 2} für gewöhnliche Polyëder darzuthun. Denn es wird die daselbst gemachte Forderung erfüllt sein, wenn man die einzelnen Polyëderflächen von derselben Seite her, etwa von der äusseren einer jeden, betrachtend, die Perimeter derselben nach einerlei Sinn, etwa stets nach der Rechten, rechnet.

In der That, werden durch \(ABCD\) und \(ABEF\) die äusseren Seiten zweier in der Kante \(AB\) an einander grenzenden Flächen eines gewöhnlichen Polyëders vorgestellt, so sind die dadurch ausgedrückten Sinne dieser von aussen betrachteten Flächen ungleichnamig, d. h. der Sinn der einen Fläche geht nach der Rechten, und der Sinn der anderen nach der Linken. Von denselben zwei Flächen sind folglich die durch \(ABCD\) und \(BAFE\) ausgedrückten Sinne gleichnamig, d. h. die Sinne gehen entweder beide nach der Rechten, oder beide nach der Linken, wenn zufolge der Sinnesbestimmung beider Flächen die gemeinsame Kante derselben das einemal die Richtung \(AB\), und das anderemal die entgegengesetzte \(BA\) hat.

\SecKey{20-s5}§. 5. Ein Vieleck wird durch die Nebeneinanderstellung der Bezeichnungen seiner Ecken in der Ordnung, nach welcher sie in seinem Perimeter auf einander folgen, ausgedrückt, und es wird hiernach ein Polyëder durch die Zusammenstellung der Ausdrücke aller der Vielecke auszudrücken sein, durch deren Verbindung das Polyëder gebildet wird (\Go{or-20-s1}{§. 1}).

Als Beispiele von Polyëderausdrücken mögen, ausser dem bereits in \Go{or-20-s2}{§. 2} für das Tetraëder aufgestellten, noch folgende drei dienen:
\NFolio{MB2}{479}\[\EqKey{or-eq-1727-1}ABCD, BAE, CBE, DCE, ADE; \tag{1}\]
\[\EqKey{or-eq-1727-2}BCD, CAD, ABD, CBE, ACE, BAE; \tag{2}\]
\[\EqKey{or-eq-1727-3}ABC, FED, BADE, CBEF, ACFD. \tag{3}\]

Bei jedem derselben hat man, wie bei jenem Tetraëderausdrucke, die Ecken in den einzelnen Flächenausdrücken nach dem Gesetze der Kanten (\Go{or-20-s2}{§. 2}) auf einander folgen zu lassen. --- Das Polyëder \Go{or-eq-1727-1}{(1)} ist eine vierseitige Pyramide, welche das Viereck \(ABCD\) zur Basis und die Ecke \(E\) zur Spitze hat. Das zweite \Go{or-eq-1727-2}{(2)} ist aus zwei über dem Dreiecke \(ABC\) construirten Tetraëdern \(ABCD\) und \(ABCE\) zusammengesetzt. Das dritte \Go{or-eq-1727-3}{(3)} kann als dadurch entstanden betrachtet werden, dass man durch die in den Kanten \(OA\), \(OB\), \(OC\) eines Tetraëders \(OABC\) gelegenen Puncte \(D\), \(E\), \(F\) eine Ebene gelegt und damit von diesem Tetraëder das Tetraëder \(ODEF\) weggeschnitten hat.

\SecKey{20-s6}§. 6. Ein seinem Ausdrucke nach gegebenes Polyëder kann, wenn es sich als ein gewöhnliches construiren lässt, immer auch als ein aussergewöhnliches construirt werden, --- mit alleiniger Ausnahme des Tetraëders, dessen einfache Bildung eine aussergewöhnliche Construction nicht zulässt.

So ist von den drei in \Go{or-20-s5}{§. 5} aufgestellten Polyëdern das erste ein gewöhnliches, oder ein aussergewöhnliches, jenachdem das Viereck \(ABCD\) ein gewöhnliches, oder ein aussergewöhnliches, d. h. ein solches ist, bei welchem zwei Gegenseiten, wie \(AB\) und \(CD\), sich innerhalb ihrer Endpuncte schneiden. --- Das zweite ist ein aussergewöhnliches nur dann, wenn \(D\) und \(E\) auf einerlei Seite der Ebene \(ABC\) liegen, und wenn die Gerade \(DE\) diese Ebene in einem ausserhalb des Dreiecks \(ABC\) liegenden Puncte trifft. --- Wird endlich beim dritten Polyëder der den drei Geraden \(AD\), \(BE\), \(CF\) gemeinsame Punct, wie vorhin, mit \(O\) bezeichnet, so ist dieses Polyëder nur in dem Falle ein gewöhnliches, wenn die drei Ecken \(D\), \(E\), \(F\) entweder in den Kanten \(OA\), \(OB\), \(OC\) des Tetraëders \(OABC\) selbst, oder alle drei in den Verlängerungen dieser Kanten über \(A\), \(B\), \(C\) hinaus liegen.

Das in \Go{or-20-s4}{§. 4} für gewöhnliche Polyëder bewiesene Kantengesetz leidet hiernach auch auf alle die aussergewöhnlichen Polyëder Anwendung, welche zufolge ihrer Ausdrücke sich zugleich als gewöhnliche construiren lassen. Ein Polyëder, dessen Ausdruck sich nicht dem Kantengesetze gemäss schreiben lässt, kann folglich kein gewöhnliches sein. Dass es nun aussergewöhnliche Polyëder auch dieser letzteren Art gibt, wird im Nächstfolgenden, wenn auch zunächst nur an Trigonalpolyëdern, gezeigt werden.

\SecKey{20-s7}\NFolio{MB2}{480}§. 7. Man bilde aus den die Ecken eines Trigonalpolyëders bezeichnenden Buchstaben eine Reihe dergestalt, dass je drei nächstfolgende Buchstaben der Reihe ein Dreieck des Polyëders ausdrücken, und dass von diesen Dreiecken je zwei nächstfolgende absolut von einander verschieden sind; dass also, wenn \(F\), \(G\), \(H\) drei nächstfolgende Buchstaben der Reihe sind, und daher \(FGH\) ein Dreieck des Polyëders ist, auf \(H\) die dritte Ecke des Dreiecks folgt, welches mit dem \(FGH\) die Kante \(GH\) gemein hat, und dass dem \(F\) die dritte Ecke des Dreiecks vorangeht, welches an die Kante \(FG\) des \(FGH\) grenzt.

Die Reihe wird daher zu beiden Seiten ohne Ende sich fortsetzen lassen; sie wird aber zugleich eine sich periodisch wiederholende sein. Denn da drei Elemente sich auf sechserlei Weise versetzen lassen, so werden, wenn die Zahl aller das Trigonalpolyëder begrenzenden Dreiecke gleich \(n\) ist, unter \(6n+1\) auf einander folgenden Ternionen \(\ldots\), \(FGH\), \(GHI\), \(\ldots\) der Reihe wenigstens zwei identische sein. Sind aber, von einer gewissen Ternion, als der ersten, an gerechnet, die \(p\)te und die darauf folgende \(q\)te identisch, so sind offenbar auch die \((p+i)\)te und die \((q+i)\)te identisch, wo \(i\) jede positive und jede negative ganze Zahl sein kann, und es besteht daher, dafern sich zwischen der \(p\)ten und der \(q\)ten nicht noch eine mit ihnen identische findet, die Periode der Reihe aus \(q-p\) Gliedern.

Vorausgesetzt nun, dass ein seinem Ausdrucke nach gegebenes Trigonalpolyëder dem Gesetze der Kanten Genüge leistet, so wird man auf keinen Widerspruch stossen, wenn man in der auf besagte Weise aus den Ecken des Polyëders gebildeten Reihe von den durch die einzelnen Ternionen der Reihe ausgedrückten und durch die Aufeinanderfolge der Buchstaben auch ihren Sinnen nach bestimmten Dreiecken die Sinne je zweier nächstfolgenden Dreiecke, wie \(FGH\), \(GHI\), einander entgegengesetzt annimmt. Denn hiermit werden die durch \(FGH\) und \(IHG\) ausgedrückten Sinne gleichnamig, und die, diesen Sinnen zufolge, der gemeinschaftlichen Kante der beiden Dreiecke zukommenden Richtungen \(GH\) und \(HG\) werden, wie es das Gesetz verlangt, einander entgegengesetzt.

So geben z. B. die vier Dreiecke des Tetraëders in \Go{or-20-s2}{§. 2} eine Reihe, deren Periode viergliedrig ist, nämlich
\[\ldots BCDABCDABC\ldots\]

Nehmen wir darin \(BCD\) als erste Ternion oder erstes Dreieck, so ist \(CDA\) das zweite, \(DAB\) das dritte, \(ABC\) das vierte Dreieck, worauf als fünftes wieder \(BCD\) folgt, u. s. w.; und wenn wir die \NFolio{MB2}{481}Sinne dieser Dreiecke abwechselnd positiv und negativ sein lassen, also etwa den Sinn des ersten und damit überhaupt jedes ungeradstelligen positiv, den Sinn jedes geradstelligen aber negativ nehmen, so sind die Sinne von \(BCD\), \(ADC\), \(DAB\), \(CBA\) insgesammt positiv. Letztere vier Sinne sind aber dieselben, die wir bereits in \Go{or-20-s2}{§. 2}, als das Kantengesetz erfüllend, aufgestellt haben.

Suchen wir ferner aus den sechs Dreiecken des Hexaëders \Go{or-eq-1727-2}{(2)} in \Go{or-20-s5}{§. 5} eine Reihe zu bilden und beginnen dieselbe mit dem Dreiecke \(BCD\), so wird \(CDA\) das zweite Dreieck, \(DAB\) das dritte, u. s. w., und wir erhalten eine Reihe mit einer achtzehngliedrigen Periode:
\[\ldots BCDABECADBCEABDCAEBCD\ldots\]
indem erst das neunzehnte Dreieck dieselben Ecken und in derselben Aufeinanderfolge, wie das erste, enthält. In der That kommt in dieser Periode jedes der sechs Dreiecke dreimal vor, nur jedesmal mit einer anderen Folge seiner Ecken, immer aber nach dem Gesetze, dass je zwei Dreiecke der Periode, deren Stellenzahlen eine gerade (ungerade) Differenz haben, einerlei (entgegengesetzten) Sinnes sind. Denn so ist z. B., wenn wir \(BCD\) als erstes Dreieck der Reihe und seinen Sinn positiv nehmen, der Sinn des neunten Dreiecks \(DBC\) ebenfalls positiv, der des vierzehnten \(BDC\) aber negativ.

Uebrigens kann man bei weitem nicht immer, wie jetzt bei dem Tetraëder und dem Hexaëder, aus den Ecken eines Trigonalpolyëders eine Reihe bilden, welche sämmtliche Dreiecke des Polyëders umfasst. Schon bei einem Octaëder, dessen Ausdruck mit dem eines regulären übereinkommt, ist dieses nicht möglich. Denn ist \(ABC\) eines seiner acht Dreiecke, und sind \(D\), \(E\), \(F\) die Gegenecken von \(A\), \(B\), \(C\), so sind
\[ABC, BDC, DEC, EAC, BAF, DBF, EDF, AEF\]
die acht Dreiecke selbst, und die aus ihnen abzuleitende Reihe ist
\[\ldots ABCDEFABC\ldots\]
also eine Reihe mit einer nur sechsgliedrigen Periode, indem die zwei Gegendreiecke \(EAC\) und \(DBF\) ausgeschlossen bleiben.

Die zusammenhängende Fläche, welche von den Dreiecken einer Periode in ihrer Folge gebildet wird, wollen wir eine \Sp{Zone} des Trigonalpolyëders nennen. --- Die einfachste Zone ist viergliedrig, als welche schon für sich ein Trigonalpolyëder --- ein Tetraëder --- einschliesst. Bei einem Trigonalpolyëder, welches mehr als vier Ecken hat, sind folglich alle Zonen mehr als viergliedrig.

\SecKey{20-s8}\NFolio{MB2}{482}§. 8. Nach dem Vorangehenden ist es nun leicht, Polyëder von der am Ende von \Go{or-20-s6}{§. 6} gedachten Structur anzugeben, \emph{d. i. Polyëder, welche mit dem Kantengesetze in Widerspruch sind.} Da nämlich, wenn dieses Gesetz bei einem Trigonalpolyëder besteht, die Dreiecke einer aus seinem Ausdrucke abgeleiteten Zone, um sie gleichsinnig zu machen, abwechselnd positiv und negativ zu nehmen sind (nach \Go{or-20-s7}{§. 7}), und weil deshalb die Differenz der Stellenzahlen zweier nächstfolgender identischer Ternionen der Reihe, d. i. die Gliederzahl der Periode der Reihe, gerade sein muss, so wird das Kantengesetz nicht mehr erfüllt werden, wenn die Gliederzahl der Periode ungerade ist.

Die kleinste als Gliederzahl noch statthafte ungerade Zahl ist \Sp{fünf}. Von den fünf Ecken aber, aus denen alsdann die Periode besteht, können keine zwei identisch sein, indem sonst die Ternionen der Reihe nicht insgesammt Dreiecke vorstellen könnten. Die einfachste mit dem Kantengesetze in Widerspruch stehende Reihe ist demnach
\[\ldots ABCDEABC\ldots\]

In der That folgt hieraus rückwärts die sich periodisch wiederholende Reihe von Dreiecken
\[\ldots, ABC, BCD, CDE, DEA, EAB, \ldots, \tag{R}\]
von denen, da man ihre Sinne abwechselnd positiv und negativ zu nehmen hat, das erste \(ABC\) und das auf \(EAB\) nächstfolgende \(ABC\), als das sechste Dreieck, --- sowie überhaupt je zwei nächstfolgende identische Dreiecke der nach beiden Seiten fortgesetzten Reihe, --- entgegengesetzten Sinnes werden.

Die noch freien Kanten der fünf verschiedenen Dreiecke in (R), d. h. diejenigen, welche keine zwei dieser Dreiecke gemein haben, sind \(AC\), \(BD\), \(CE\), \(DA\), \(EB\). Um daher ein Trigonalpolyëder zu erhalten, welchem die durch (R) dargestellte Zone zukommt, setze man noch fünf andere Dreiecke hinzu, welche eine gemeinsame Ecke \(F\) und jene fünf Kanten zu Gegenkanten von \(F\) haben, also die Dreiecke
\[\ldots, FAC, FBD, FCE, FDA, FEB. \tag{S}\]

Denn, wie es die Definition eines Polyëders (\Go{or-20-s1}{§. 1}) verlangt, ist jede Kante eines jeden der zehn Dreiecke (R) und (S) zweien und nicht mehreren derselben gemein, und man kann, in den Flächen des Polyëders stetig fortgehend, von jeder derselben zu jeder anderen gelangen.

\emph{Unter den Trigonalpolyëdern, welche mit dem Kantengesetze in Widerspruch sind und daher ohne gegenseitiges Durchschneiden ihrer} \NFolio{MB2}{483}\emph{Flächen nicht construirt werden können, ist demnach das durch die Dreiecke} (R) \emph{und} (S) \emph{ausgedrückte als das einfachste anzusehen.} Es hat sechs Ecken, zehn Flächen und fünfzehn Kanten (ist also kein Euler'sches), und zeichnet sich noch durch eine Art von Symmetrie aus, indem, ebenso wie in \(F\), auch in jeder der fünf übrigen Ecken fünf Dreiecke zusammenstossen, und die jedesmal fünf übrigen Dreiecke eine Zone bilden. Denn so liegen z. B. um \(A\) die fünf Dreiecke
\[ABC, ACF, AFD, ADE, AEB\]
und die fünf übrigen lassen sich zu der Zone
\[BDC, DCE, CEF, EFB, FBD\]
zusammenstellen.

\SecKey{20-s9}§. 9. Die Eigenthümlichkeit der Structur eines Polyëders, welches mit dem Kantengesetze in Widerspruch ist, kann dadurch sehr bezeichnend ausgedrückt werden, dass man, auf der Oberfläche eines solchen Polyëders fortgehend, ohne auf diesem Wege irgend einmal die Fläche, auf welcher man geht, zu durchbrechen, auf die entgegengesetzte Seite der Fläche, von welcher man ausging, gelangen kann.

Denn um dieses nur an dem vorigen Dekaëder zu erläutern, so erscheinen dem, welcher die Dreiecke der Zone (R) in ihrer Folge durchgeht, die durch die Ausdrücke dieser Dreiecke zugleich ausgedrückten Sinne derselben abwechselnd positiv und negativ, mithin, wenn \(ABC\) das erste Dreieck ist, der Sinn des sechsten, welches wiederum \(ABC\) ist, negativ. Dieses ist aber nicht anders möglich, als wenn die Seiten des \(ABC\), auf denen er sich am Anfange und am Ende seines Weges befindet, einander entgegengesetzt sind.

Dieselbe Beschaffenheit, wie die Zone (R), hat nun offenbar auch jede andere von einer ungeraden Anzahl von Dreiecken gebildete Zone, sowie jedes Polyëder, dem eine solche Zone zukommt, und welches ebendeshalb das Kantengesetz unerfüllt lässt. Wogegen bei einer Zone mit einer geraden Anzahl von Dreiecken es ohne Durchbrechung ihrer Flächen oder Uebersprung ihrer Grenzlinien nicht möglich ist, von der einen Seite einer ihrer Flächen auf die andere zu gelangen.

Zonen der ersteren Art mögen im Folgenden \Sp{einseitige} Zonen heissen, da, wenn auch an jeder einzelnen Stelle einer solchen zwei Seiten sich unterscheiden lassen, doch die Zone, als ein continuirliches Ganzes betrachtet, nur eine Seite hat. Die Zonen der letzteren Art wollen wir \Sp{zweiseitige} nennen.

\SecKey{20-s10}\NFolio{MB2}{484}§. 10. Zwischen den zweierlei Zonenflächen besteht noch der bemerkenswerthe Unterschied, dass eine Zone mit ungerader Zahl \((2n+1)\) ihrer Dreiecke oder der eben so grossen Zahl ihrer Ecken, also eine einseitige Zone, ein einziges Vieleck, nämlich ein \((2n+1)\)-Eck, zur Grenze hat, und eine Zone mit gerader Eckenzahl \((2n)\), mithin eine zweiseitige, von zwei gesonderten Vielecken, nämlich von zwei \(n\)-Ecken begrenzt wird.

In der That, sind \(F\), \(G\), \(H\), \(I\) vier nächstfolgende Ecken der Periode einer Zone, also \(FGH\), \(GHI\) zwei nächstfolgende Dreiecke, so grenzen diese in der Kante \(GH\) an einander, und mit den Kanten \(FG\) und \(HI\) an das nächstvorhergehende und das nächstfolgende Dreieck der Zone, während die Kanten \(FH\) und \(GI\) zum Perimeter der Zone gehören. Es sind demnach je zwei Ecken der periodischen Reihe, welche eine Ecke zwischen sich liegen haben, also auch der letzte und der zweite, ingleichen der vorletzte und der erste Punct der Periode, die zwei Grenzpuncte einer Kante des Perimeters.

Der Perimeter der aus der fünfgliedrigen Periode \(ABCDE\) hervorgehenden Zone (R) in \Go{or-20-s8}{§. 8} ist demnach das Fünfeck \(ACEBD\); dagegen hat die Zone, welche aus der sechsgliedrigen Periode \(ABCDEF\) folgt, die zwei Dreiecke \(ACE\) und \(BDF\) zu Perimetern (vergl. \Go{or-20-s7}{§. 7}). Die siebengliedrige Periode \(ABCDEFG\) gibt eine von dem Siebeneck \(ACEGBDF\) umgrenzte Zone; die achtgliedrige \(ABCDEFGH\) führt zu einer Zone, welche die zwei Vierecke \(ACEG\) und \(BDFH\) zu Grenzen hat; und so fort abwechselnd.

\SecKey{20-s11}§. 11. Von der verschiedenartigen Form der zweierlei Zonenflächen kann man sich eine sehr anschauliche Vorstellung mittelst eines Papierstreifens verschaffen, welcher die Form eines Rechtecks hat. Sind \(A\), \(B\), \(B'\), \(A'\) (vergl. \Go{or-fig-MB2_484.1}{Fig. 1}) die vier Ecken desselben in ihrer Aufeinanderfolge, und wird er hierauf gebogen, so dass die Kante \(A'B'\) sich stets parallel bleibt, bis sie zuletzt mit \(AB\) zusammenfällt, so erhält der Streifen die Form einer Cylinderfläche, also einer zweiseitigen Zone, welche die zwei nunmehr kreisförmigen Kanten \(AA'\) und \(BB'\) des anfänglichen Rechtecks zu ihren zwei Grenzlinien hat. --- Man kann aber auch, dafern das eine Paar paralleler Kanten \(AA'\) und \(BB'\) gegen das andere \(AB\) und \(A'B'\) hinreichend gross ist, \(A'\) mit \(B\), und \(B'\) mit \(A\) zur Coïncidenz bringen, indem man zuvor, das eine Ende \(AB\) des Streifens festhaltend, das andere Ende \(A'B'\) um die Längenaxe des \NFolio{MB2}{485}Streifens halb herumdreht, als wodurch \(A'B'\) mit \(BA\) einerlei Richtung erhält. Die nach der letztgedachten Coïncidenz entstandene Fläche hat nur eine Grenzlinie, nämlich die aus den jetzt gebogenen und in \(A\) und \(B'\), sowie in \(B\) und \(A'\) an einander grenzenden Linien \(AA'\) und \(BB'\) zusammengesetzte. Auch hat diese Fläche nur eine Seite; denn wenn man sie --- um dieses noch auf andere Weise vorstellig zu machen --- von einer beliebigen Stelle aus mit einer Farbe zu überstreichen anfängt und damit fortfährt, ohne mit dem Pinsel über die Grenzlinie hinaus auf die andere Seite überzugehen, so werden nichtsdestoweniger zuletzt an jeder Stelle die zwei daselbst einander gegenüberliegenden Seiten der Fläche gefärbt sein.

\Figs{\OneFig{MB2_484.1}{1}}
\SecKey{20-s12}§. 12. Ebenso wie zwischen ein- und zweiseitigen Zonen, kann man auch zwischen Polyëdern mit einseitiger und Polyëdern mit zweiseitiger Oberfläche unterscheiden, jenachdem man, auf der Oberfläche stetig fortgehend, entweder auf jede der beiden Seiten jeder einzelnen Fläche gelangen kann, oder stets auf dieselbe Seite der Fläche, von welcher man ausging, zurückkommt.

Sind alle Zonen eines Trigonalpolyëders zweiseitig, wie dies z. B. alle Zonen eines gewöhnlichen Trigonalpolyëders sind, so ist letzteres selbst zweiseitig, und umgekehrt. --- Sind alle Zonen einseitig, wie bei dem Dekaëder in \Go{or-20-s8}{§. 8}, so ist es auch das Trigonalpolyëder, aber nicht umgekehrt, indem es zu einem einseitigen Trigonalpolyëder schon hinreicht, dass ein Theil seiner Zonen einseitig ist.

\ShortRule
\Head{\HeadMark{20-h1758}{Bestimmung des Inhalts eines ebenen Vielecks}Bestimmung des Inhalts eines ebenen Vielecks.}
\SecKey{20-s13}§. 13. Es soll dieser Abschnitt nur als Einleitung zu dem nächstfolgenden dienen, welcher die Inhaltsbestimmung eines Polyëders zum Gegenstande haben wird. In dieser Einleitung werde ich mich aber um so kürzer fassen können, als der grössere Theil des dahin Gehörigen sich bereits in meinem »Barycentrischen Calcul«\Fn{Baryc. Calcul \GoV{I}{or-1.1-s17}{§§. 17}, \GoV{I}{or-1.1-s18}{18}; \GoV{I}{or-1.2-s165}{§. 165}, Anm.} zusammengestellt findet.

Durch den Perimeter eines \Sp{gewöhnlichen} ebenen Vielecks wird in der unendlichen Ebene, in welcher das Vieleck enthalten ist, ein endlicher Flächentheil abgesondert, den man den \Sp{Inhalt des Vielecks} nennt und als eine \Sp{positive} oder \Sp{negative} Grösse betrachtet, \NFolio{MB2}{486}jenachdem im Ausdrucke des Vielecks durch die Aufeinanderfolge seiner Ecken der durch diese Folge ausgedrückte Sinn des Vielecks positiv oder negativ ist (\Go{or-20-s3}{§. 3}).

Hiernach ist für ein und dieselbe Dreiecksfläche
\[ABC=BCA=CAB=-CBA=-ACB=-BAC.\]

Sind ferner \(A\), \(B\), \(C\), \(D\) vier Puncte einer Ebene, so ist, wenn die drei ersten in beliebiger Folge in einer Geraden liegen, und daher die algebraische Summe der drei Abschnitte \(BC\), \(CA\), \(AB\) Null ist, auch nach Vorsetzung des vierten ausserhalb jener Geraden liegenden Punctes \(D\), die Summe der drei Dreiecksflächen
\[DBC+DCA+DAB=0.\]

Hieraus lässt sich leicht weiter schliessen (Baryc. Calcul \GoV{I}{or-1.1-s18}{§. 18}, \emph{c}), dass bei ganz beliebiger Lage von vier Puncten \(A\), \(B\), \(C\), \(D\) in einer Ebene
\[\EqKey{or-eq-1763-m}DBC+DCA+DAB=ABC \tag{m}\]
ist, wofür sich noch etwas symmetrischer
\[\EqKey{or-eq-1763-n}ABC-BCD+CDA-DAB=0 \tag{n}\]
schreiben lässt.

\SecKey{20-s14}§. 14. \emph{Ist \(ABC..MN\) ein ebenes Vieleck, und \(O\) ein beliebiger Punct in der Ebene desselben, so ist die Summe der Dreiecksflächen}
\[\Sigma=OAB+OBC+\ldots+OMN+ONA\]
\emph{d. i. die Fläche, welche ein Radius Vector \(OX\) überstreicht, dessen einer Endpunct \(O\) in der Ebene des Vielecks irgendwo fest ist, während der andere \(X\) im Perimeter des Vielecks einmal herumgeht, --- diese Fläche ist unabhängig vom Orte des \(O\).}

Denn bezeichnet \(O'\) irgend einen anderen Punct der Ebene, so ist nach \Go{or-20-s13}{§. 13}
\[O'AB=OAB+OBO'+OO'A,\]
oder was dasselbe ist
\[O'AB=OAB+OO'A-OO'B,\]
und ebenso
\[\begin{array}{l} O'BC=OBC+OO'B-OO'C, \\ \hdotsfor{1} \\ \hdotsfor{1} \\ O'MN=OMN+OO'M-OO'N, \\ O'NA=ONA+OO'N-OO'A \end{array}\] \NFolio{MB2}{487}Die Addition aller dieser Gleichungen gibt aber
\[\begin{aligned} &O'AB+O'BC+\ldots+O'MN+O'NA \\ ={}&OAB+OBC+\ldots+OMN+ONA, \end{aligned}\]
wodurch unser Satz bewiesen ist.

\SecKey{20-s15}§. 15. \emph{Bei einem gewöhnlichen ebenen Vielecke \(ABC\ldots MN\) ist die durch die Summe}
\[\Sigma=OAB+OBC+\ldots+OMN+ONA\]
(\Go{or-20-s14}{§. 14}) \emph{ausgedrückte Fläche dem Inhalte des Vielecks gleich.}

\Sp{Beweis}. Sei \(\omega\) irgend ein nach allen Dimensionen unendlich kleines Element der Vielecksebene, und werde, was immer möglich ist, der Punct \(O\) in dieser Ebene also angenommen, dass in der Geraden \(O\omega\), falls sie den Perimeter des Vielecks schneidet, diese Durchschnitte und \(\omega\) selbst auf einerlei Seite von \(O\) liegen. Den hier nicht weiter zu berücksichtigenden Fall ausgenommen, wenn in \(\omega\) eine der Ecken des Vielecks fällt, ist die Zahl dieser Durchschnitte stets eine gerade. Man bezeichne sie in der Ordnung, in welcher sie von \(O\) aus auf einander folgen, mit \(F_1\), \(G_1\), \(F_2\), \(G_2\), \(\ldots\), \(F_n\), \(G_n\), und die in diesen Puncten getroffenen Kanten des Vielecks mit \(f_1\), \(g_1\), \(f_2\), \(g_2\), \(\ldots\), \(f_n\), \(g_n\). Die Abschnitte \(OF_1\), \(G_1F_2\), \(G_2F_3\), \(\ldots\) der Geraden \(O\omega\) liegen hiernach (vergl. Fig. 21\Sic{118}) ausserhalb, die Abschnitte \(F_1G_1\), \(F_2G_2\), \(\ldots\) innerhalb des Vielecks. Dem \(O\) kehren die Kanten \(f_1\), \(f_2\), \(\ldots\) ihre äusseren, die Kanten \(g_1\), \(g_2\), \(\ldots\) ihre inneren Seiten zu, und es sind daher, wenn wir die Dreiecksfläche \(Of_1\) negativ annehmen, die Dreiecksflächen \(Of_1\), \(Og_1\), \(Of_2\), \(Og_2\), u. s. w. abwechselnd negativ und positiv.

Nun ist das Element \(\omega\) der Ebene zugleich ein Element der Vielecksfläche \(ABC\ldots MN\) oder nicht, jenachdem es in einem der Abschnitte \(F_1G_1\), \(F_2G_2\), \(F_3G_3\), \(\ldots\) oder in einem der Abschnitte \(OF_1\), \(G_1F_2\), \(G_2F_3\), \(\ldots\) liegt. Liegt es aber in \(OF_1\), so ist es ein Theil aller \(2n\) Dreiecke \(Of_1\), \(Og_1\), \(\ldots\), \(Og_n\); und da diese \(2n\) Dreiecke abwechselnd negativ und positiv sind, so ist der Inhalt dieses \(\omega\), als Theil der durch \(\Sigma\) ausgedrückten Fläche, gleich Null. --- Wenn zweitens das \(\omega\) in \(F_1G_1\) liegt, so ist es ein Theil eines jeden der \(n\) positiven \(Og_1\), \(Og_2\), \(\ldots\), \(Og_n\) und der \(n-1\) negativen Dreiecke \(Of_2\), \(\ldots\), \(Of_n\) und keines \NFolio{MB2}{488}anderen der zu \(\Sigma\) gehörigen, und sein Inhalt, als Theil von \(\Sigma\), ist daher einfach positiv. --- Auf gleiche Weise ist sein Inhalt gleich Null, wenn es in \(G_1F_2\) und damit in jedes der abwechselnd negativen und positiven Dreiecke \(Of_2\), \(Og_2\), \(\ldots\), \(Og_n\) fällt. --- Zwischen \(F_2\) und \(G_2\) ist sein Inhalt wieder einfach positiv; u. s. w.

\Figs{\OneFig{MB2_487.2}{2}}
Ueberhaupt ist daher ein Element der Vielecksebene ein einfach positiver Theil der Summe \(\Sigma\), oder gehört gar nicht zu dieser Summe, jenachdem dasselbe in der Vielecksfläche \(ABC\ldots MN\) selbst liegt, oder nicht. Es muss folglich die Summe \(\Sigma\) den positiven Inhalt der Vielecksfläche selbst ausdrücken, und dieses, weil \(\Sigma\) von \(O\) unabhängig ist (\Go{or-20-s14}{§. 14}), auch dann, wenn \(O\) irgend einen anderen Ort, als den vorhin ihm angewiesenen, in der Ebene einnimmt.

\SecKey{20-s16}§. 16. Da hiernach bei einem ebenen Vielecke die Summe von Dreiecksflächen, welche einen beliebigen Punct \(O\) der Ebene zur gemeinsamen Spitze und die Seiten des Vielecks in ihrer Aufeinanderfolge zu gegenüberliegenden Seiten haben, einerseits von \(O\) unabhängig ist, und andererseits, wenn das Vieleck ein gewöhnliches ist, seinen Inhalt ausdrückt, so wollen wir diese Summe auch dann, wenn das Vieleck ein \Sp{aussergewöhnliches} ist, und daher sein Inhalt nicht mehr unmittelbar erfasst werden kann, als Definition seines Inhaltes annehmen; oder was dasselbe sagt (\Go{or-20-s14}{§. 13}\Sic{119}):

\emph{Unter dem Inhalte eines ebenen Vielecks soll überhaupt die Fläche \(\Sigma\) verstanden werden, welche der von irgend einem als fest angenommenen Puncte \(O\) seiner Ebene ausgehende Radius Vector \(OX\) eines den Perimeter des Vielecks beschreibenden Punctes \(X\) überstreicht, --- nur dass je zwei Theile der Fläche mit entgegengesetzten Zeichen genommen werden, wenn sich der Radius bei ihrer Erzeugung nach entgegengesetzten Sinnen um \(O\) dreht.}

\SecKey{20-s17}§. 17. Ist ein Vieleck \(\Pi\) ein aussergewöhnliches, so wird durch seinen sich ein- oder mehrere Male schneidenden Perimeter die Ebene, in welcher es liegt, in zwei oder mehrere gewöhnliche Vielecksflächen \(\varphi_1\), \(\varphi_2\), \(\varphi_3\), \(\ldots\) und den noch übrigen unendlich grossen Theil der Ebene, welcher \(\varphi_0\) heisse, zerlegt, und wir wollen nun noch untersuchen, ob und wie der Inhalt \(\Sigma\) des \(\Pi\) durch \(\varphi_1\), \(\varphi_2\), \(\varphi_3\), \(\ldots\) ausgedrückt werden kann.

Zu dem Ende denke man sich die Vielecksebene in Elemente zerlegt, deren jedes, wie in \Go{or-20-s15}{§. 15}, nach allen Dimensionen unendlich klein ist. Wird ein solches Element \(\omega\) von dem sich um \(O\) drehenden und in \(O\) und \(X\) begrenzten Radius bei \(p'\) Drehungen nach der \NFolio{MB2}{489}Linken und bei \(p''\) Drehungen nach der Rechten überstrichen, so nenne man die ganze Zahl \(p''-p'\), welche positiv, negativ, oder auch Null sein kann, den \Sp{Coëfficienten} von \(\omega\), und es ist klar, dass die Summe \(\Sigma\) gleich der Summe aller Elemente der Vielecksebene ist, nachdem vorher jedes mit seinem Coëfficienten multiplicirt worden.

Seien nun \(\omega\) und \(\omega'\) zwei also gelegene Elemente, dass die von \(\omega\) bis zu \(\omega'\) zu ziehende gerade Linie von keiner Kante des Vielecks geschnitten wird, und werde der willkürliche Punct \(O\) irgendwo in der Verlängerung der Geraden \(\omega\omega'\), etwa über \(\omega\) hinaus, angenommen. Wie leicht ersichtlich, wird alsdann der Radius \(OX\), wenn er das eine der beiden Elemente \(\omega\) und \(\omega'\) überstreicht, gleichzeitig auch das andere, und dieses nach demselben Sinne, wie das erstere, überstreichen. Mithin werden dem \(\omega\) und dem \(\omega'\) gleiche Coëfficienten zukommen; und eben so gross werden auch die Coëfficienten der Elemente \(\omega''\), \(\omega'''\), \(\ldots\) sein, wenn keine der geraden Linien von \(\omega'\) bis \(\omega''\), von \(\omega''\) bis \(\omega'''\) u. s. w. eine Kante durchschneidet.

Eine unmittelbare Folge hiervon ist, dass alle Elemente eines und desselben der oben mit \(\varphi_1\), \(\varphi_2\), \(\varphi_3\), \(\ldots\) bezeichneten und neben-, nicht ineinander, liegenden gewöhnlichen Vielecke einander gleiche Coëfficienten haben, und dass daher, wenn \(c_1\), \(c_2\), \(c_3\), \(\ldots\) die Coëfficienten der resp. innerhalb \(\varphi_1\), \(\varphi_2\), \(\varphi_3\), \(\ldots\) liegenden Elemente sind, die Fläche
\[\Sigma=c_1\varphi_1+c_2\varphi_2+c_3\varphi_3+\ldots\]
ist. Es bleibt daher nur noch übrig, die Werthe der Coëfficienten \(c_1\), \(c_2\), \(\ldots\) von \(\varphi_1\), \(\varphi_2\), \(\ldots\) zu bestimmen, um den Inhalt \(\Sigma\) des aussergewöhnlichen Vielecks \(\Pi\) angeben zu können.

Werde deshalb eine durch Drehung des Radius \(OX\) um \(O\) nach der Rechten erzeugte Fläche positiv genommen, und sei \(FG\) die Kante eines der Vielecke \(\varphi_1\), \(\varphi_2\), \(\ldots\), also \(FG\) zugleich ein Stück einer Kante von \(\Pi\), in welches kein Durchschnitt des Perimeters von \(\Pi\) mit sich selbst fällt, und welches von dem diesen Perimeter beschreibenden Puncte \(X\) in der Richtung von \(F\) nach \(G\) durchgangen werde. Jenachdem alsdann \(O\) auf der rechten oder der linken Seite dieser Richtung liegt, wird die von \(OX\) erzeugte Fläche \(OFG\) positiv oder negativ sein.

Sind aber unter den die ganze Ebene ausfüllenden Flächen \(\varphi_0\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) etwa \(\varphi_1\) und \(\varphi_2\) diejenigen zwei, welche an \(FG\), als gemeinsame Kante, resp. zur Rechten und zur Linken grenzen, und deren Coëfficienten \(c_1\) und \(c_2\) in der Formel für \(\Sigma\) ohne den Weg des \(X\) von \(F\) bis \(G\) einander gleich gewesen sein würden, so wird, mag \(O\) zur Rechten oder zur Linken von \(FG\) angenommen werden \NFolio{MB2}{490}jedes Element in \(\varphi_1\) einmal in positivem Sinne mehr, als jedes Element in \(\varphi_2\), überstrichen, und es ist folglich in jedem Falle
\[c_1=c_2+1.\]

Zur leichteren Benutzung dieses Satzes wollen wir uns zu dem den Perimeter von \(\Pi\) beschreibenden Puncte \(X\) einen ihn auf seinem Wege stets in möglichster Nähe zur Linken begleitenden Punct \(X'\) hinzudenken, und wollen, indem wir den von \(X'\) beschriebenen zweiten Perimeter als den Schatten des von \(X\) erzeugten ersten Perimeters betrachten, die Seite des ersten, auf welcher der zweite liegt, die Schattenseite des ersten, und die andere Seite seine Lichtseite nennen. Demzufolge können wir statt des Vorhergehenden auch sagen, \emph{dass von je zweien der Flächen \(\varphi_0\), \(\varphi_1\), \(\varphi_2\), \(\ldots\), welche ein Stück des Perimeters von \(\Pi\) zur gemeinsamen Grenze haben, dem Coëfficienten der auf der Schattenseite dieser Grenze liegenden Fläche die positive Einheit hinzugesetzt werden müsse, um den Coëfficienten der Fläche auf der Lichtseite zu erhalten.}

Mit Anwendung dieser Regel und mit der Berücksichtigung, dass der Coëfficient der ganz ausserhalb \(\Pi\) liegenden Fläche \(\varphi_0\) der Natur der Sache nach Null ist, wird man, von \(\varphi_0\) ausgehend, nach und nach die Coëfficienten der übrigen Flächen \(\varphi_1\), \(\varphi_2\), \(\ldots\) mit Leichtigkeit finden und damit den Inhalt des Vielecks \(\Pi\) bestimmen können.

Zur Erläuterung sind noch die Zeichnungen dreier aussergewöhnlicher Vielecke beigefügt und die Schattenseite des Perimeters eines jeden durch eine punctirte Linie angedeutet worden.

Die erste Figur (\Go{or-fig-MB2_490.3}{Fig. 3}) ist ein Viereck \(ABCD\), bei welchem zwei gegenüberliegende Seiten \(DA\) und \(BC\) sich selbst schneiden. Hierdurch entstehen zwei Dreiecke, bei deren einem die Lichtseite, beim anderen die Schattenseite des Perimeters dem Inneren des Dreiecks zugekehrt ist. Den Coëfficienten des übrigen Theiles der Ebene gleich Null gesetzt, sind daher die Coëfficienten der einen und der anderen Dreiecksfläche gleich \(+1\) und \(-1\), und folglich die Vierecksfläche dem Unterschiede der zwei Dreiecksflächen gleich. --- Auch ergibt sich dieses Resultat sehr einfach aus der allgemeinen Formel
\[OAB+OBC+OCD+ODA\]
für den Inhalt des Vierecks \(ABCD\). Denn lässt man den willkürlichen \NFolio{MB2}{491}Punct \(O\) mit dem gegenseitigen Durchschnitte der Geraden \(BC\) und \(DA\) zusammenfallen, so wird
\[OBC=ODA=0,\]
und die Formel reducirt sich auf
\[OAB+OCD=OAB-ODC.\]
Wenn aber der Durchschnitt \(O\) in jede der beiden Seiten \(BC\) und \(DA\) selbst, nicht in ihre Verlängerungen fällt, so haben die Dreiecke \(OAB\) und \(ODC\) einerlei Sinn; folglich u. s. w.

\Figs{\OneFig{MB2_490.3}{3}}
Die zweite Figur (\Go{or-fig-MB2_491.4}{Fig. 4}), ein sternförmiges Fünfeck, besteht aus einem gewöhnlichen Fünfeck und fünf über dessen Seiten liegenden Dreiecken, und aus dem beigefügten Schattenperimeter des ersteren Fünfecks erkennt man, dass beim Uebertritte, sowohl aus dem noch leeren Raume in eines der Dreiecke, als aus einem der Dreiecke durch die Kante, mit welcher es an das gewöhnliche Fünfeck grenzt, man von der Schatten- zur Lichtseite fortgeht, und dass daher der Inhalt des sternförmigen Fünfecks der Summe der fünf Dreiecke, vermehrt um das Doppelte des gewöhnlichen Fünfecks, gleich ist.

\Figs{\OneFig{MB2_491.4}{4}}
\Figs{\OneFig{MB2_491.5}{5}}
Ein Siebeneck, dessen Seiten sich in vier Puncten schneiden, und dadurch ein Dreieck \(\varphi_3\), zwei gewöhnliche Vierecke \(\varphi_4\) und \(\varphi_4'\), ein gewöhnliches Fünfeck \(\varphi_5\) und ein gewöhnliches Sechseck \(\varphi_6\) entstehen lassen, deren Coëfficienten resp. \(+2\), \(+1\), \(0\), \(-1\), \(+1\) sind, dies zeigt die dritte Figur (\Go{or-fig-MB2_491.5}{Fig. 5}), deren Inhalt daher
\[=2\varphi_3+\varphi_4-\varphi_5+\varphi_6\]
ist.

\ShortRule
\Head{\HeadMark{20-h1789}{Bestimmung des Inhalts eines Polyëders}Bestimmung des Inhalts eines Polyëders.}
\SecKey{20-s18}§. 18. Kehren wir jetzt zu den Polyëdern zurück und suchen ebenso, wie wir im Vorigen den Inhalt eines ebenen Vielecks als eine Summe von Dreiecken ausdrückten, den Inhalt eines Polyëders \NFolio{MB2}{492}als eine Summe von Pyramiden darzustellen. In dieser Absicht lasse ich folgende den Sätzen über Dreiecke in \Go{or-20-s13}{§. 12}\Sic{120} analoge und, wie jene, aus meinem Baryc. Calcul entlehnten Sätze über Tetraëder vorangehen.

1) Der Inhalt eines Tetraëders werde, wie gewöhnlich, durch eine Nebeneinanderstellung der seine vier Ecken bezeichnenden Buchstaben ausgedrückt, und, nachdem man festgestellt hat, dass von den zwei Bewegungen nach der Rechten und nach der Linken, etwa die erstere, die positive sein solle, werde der also ausgedrückte Inhalt, z. B. \(ABCD\), positiv oder negativ genommen, jenachdem, wenn der Kopf an die im Ausdrucke vorangestellte Ecke \(A\), die Füsse an die zweite \(B\) gebracht, und das Gesicht nach den beiden übrigen \(C\) und \(D\) gewendet wird, die Richtung von der dritten \(C\) nach der vierten \(D\) nach der Rechten oder nach der Linken gehend erscheint; oder, wie man auch sagen kann: jenachdem einem auf die Ebene \(BCD\) von \(A\) aus herabsehenden Auge der durch \(BCD\) ausgedrückte Sinn nach der Rechten oder nach der Linken geht.

2) Durch unmittelbare Anschauung folgt hieraus, dass die gegenseitige Vertauschung irgend zweier Buchstaben eines solchen Tetraëderausdruckes einen Zeichenwechsel bewirkt. Ist daher z. B. \(ABCD\) positiv, so ist, wenn man \(B\) und \(C\) vertauscht, \(ACBD\) negativ, und der hieraus durch Vertauschung von \(A\) und \(D\) entstehende Ausdruck \(DCBA\) wiederum positiv. Auf solche Weise wird man aus dem Zeichen einer der 24 aus \(A\), \(B\), \(C\), \(D\) zu bildenden Permutationen die Zeichen der 23 übrigen bestimmen können und man wird finden, dass stets 12 derselben positiv, und die 12 übrigen negativ sind (vergl. Baryc. Calcul \GoV{I}{or-1.1-s20}{§. 20}).

3) Liegen drei Puncte \(C\), \(D\), \(E\) in einer Geraden, und ist daher
\[CD+DE+EC=0,\]
so ist auch nach Vorsetzung von \(AB\), wenn die Gerade \(AB\) mit der vorigen nicht in einer Ebene liegt, die Summe der drei Tetraëder
\[ABCD+ABDE+ABEC=0.\]

4) Liegen vier Puncte \(B\), \(C\), \(D\), \(E\) beliebig in einer Ebene, so hat man nach \Go{or-20-s13}{§. 12}\Sic{121}
\[BCD-CDE+DEB-EBC=0,\]
und gleicherweise ist nach Vorsetzung eines ausserhalb dieser Ebene befindlichen Punctes \(A\) das Aggregat der vier Tetraëder
\[ABCD-ACDE+ADEB-AEBC=0.\]

5) Wenn von den fünf Puncten \(A\), \(B\), \(C\), \(D\), \(E\) keine vier in einer Ebene liegen, so ist die Summe der fünf Tetraëder
\NFolio{MB2}{493}\[ABCD+BCDE+CDEA+DEAB+EABC=0,\]
wofür man auch schreiben kann
\[EBCD-ECDA+EDAB-EABC=ABCD,\]
sowie (Baryc. Calcul \GoV{I}{or-1.1-s20}{§. 20})
\[DEBC+DECA+DEAB=DABC-EABC.\]

\SecKey{20-s19}§. 19. Im Folgenden soll ein durch mehr als vier Buchstaben ausgedrücktes Polyëder, wie \(PABCD\), stets eine Pyramide bedeuten, deren Spitze der erste Buchstabe \(P\) des Ausdruckes und deren Grundfläche das ebene durch die folgenden Buchstaben \(A\), \(B\), \(C\), \(D\) ausgedrückte Vieleck ist, --- ebenso, wie auch schon \(PABC\) sich als eine dreiseitige Pyramide mit der Spitze \(P\) und der Grundfläche \(ABC\) betrachten lässt.

Hat die Grundfläche mehr als drei Kanten, so ist sie entweder ein gewöhnliches oder ein aussergewöhnliches Vieleck, und die Pyramide selbst ein gewöhnliches oder ein aussergewöhnliches Polyëder. In jedem dieser beiden Fälle ist die Grundfläche
\[ABCD\ldots=OAB+OBC+OCD+\ldots,\]
wo auch der Punct \(O\) in der Grundfläche liegen mag; also auch nach Hinzufügung eines beliebigen Factors \(p\)
\[p.ABCD\ldots=p.OAB+p.OBC+p.OCD+\ldots\]
Es ist aber, wenn man diesen Factor \(p\) gleich dem dritten Theile der Höhe des \(P\) über der Ebene \(OABC\ldots\) setzt,
\[p.OAB=POAB, \quad p.OBC=POBC, \quad \text{u. s. w.},\]
sowie auch
\[p.ABCD\ldots=PABCD\ldots,\]
dafern das Vieleck \(ABCD\ldots\) ein gewöhnliches ist. Mithin ist in diesem Falle
\[PABCD\ldots=POAB+POBC+POCD+\ldots\]

Auf ähnliche Art, wie in \Go{or-20-s16}{§. 15}\Sic{122}, wollen wir daher auch dann, wenn das Vieleck \(ABCD\ldots\) ein aussergewöhnliches ist, die von \(O\) unabhängige rechte Seite der letzteren Gleichung als \Sp{Definition des Inhaltes der Pyramide} \(PABCD\ldots\) annehmen, so dass dieser Inhalt stets dem Raume gleich ist, welcher von der Fläche eines Dreiecks \(POX\) erzeugt wird, dessen Ecken \(P\) und \(O\) fest sind, nämlich \(P\) als die Spitze der Pyramide, und \(O\) als ein beliebiger fester Punct in der Ebene der Grundfläche derselben, während die dritte Ecke \(X\) den Perimeter der Grundfläche beschreibt.

\SecKey{20-s20}\NFolio{MB2}{494}§. 20. Haben zwei Pyramiden eine gemeinschaftliche Grundfläche \(ABC\ldots\), aber verschiedene Spitzen \(P\) und \(P'\), und ist \(O\) ein beliebiger Punct der Ebene \(ABC\), so hat man nach \Go{or-20-s19}{§. 19}
\[PABC\ldots=POAB+POBC+\ldots, \tag{p}\]
\[P'ABC\ldots=P'OAB+P'OBC+\ldots. \tag{$p'$}\]

Werde nun für \(O\) der Durchschnitt der Geraden \(PP'\) mit der Ebene \(ABC\) genommen, so dass \(P\), \(P'\) und \(O\) in einer Geraden liegen. Alsdann ist (\Go{or-20-s18}{§. 18}, 3)
\[ABPO+ABOP'+ABP'P=0,\]
oder, was dasselbe sagt,
\[POAB-P'OAB=PP'AB,\]
und ebenso
\[POBC-P'OBC=PP'BC,\]
u. s. w.

Die Subtraction der Gleichung \((p')\) von \((p)\) gibt hiernach
\[PABC\ldots-P'ABC\ldots=PP'AB+PP'BC+\ldots\]
d. h. \emph{der Unterschied zweier über derselben Grundfläche construirten Pyramiden, deren Spitzen \(P\) und \(P'\) sind, ist dem vom Dreiecke \(PP'X\) erzeugten Raume gleich, wenn die Ecke \(X\) dieses Dreiecks den Perimeter der Grundfläche durchläuft.}

In dem besonderen Falle, wenn \(PP'\) mit der Grundfläche parallel liegt, ist
\[PABC\ldots=P'ABC\Sic{123},\]
und daher jener von \(PP'X\) erzeugte Raum gleich Null.

\SecKey{20-s21}§. 21. \emph{Wird von einem Polyëder das Gesetz der entgegengesetzten Kanten} (\Go{or-20-s2}{§. 2}) \emph{erfüllt, so ist --- analog dem Satze in} \Go{or-20-s14}{§. 13}\Sic{124} \emph{rücksichtlich eines ebenen Vielecks --- die Summe der Pyramiden, welche eine gemeinsame Spitze \(P\) und die jenem Gesetze gemäss geschriebenen Flächen des Polyëders zu Grundflächen haben, vom Orte des \(P\) unabhängig.}

\Sp{Beweis}. Man bezeichne die gedachte Pyramidensumme mit \((P)\), die nach dem Kantengesetze geschriebenen Ausdrücke der Flächen des Polyëders kurz mit \(a\), \(b\), \(c\), \(\ldots\), und daher die Pyramiden selbst, denen diese Flächen zu Grundflächen dienen, mit \(Pa\), \(Pb\), \(Pc\), \(\ldots\) Es ist demnach
\[(P)=Pa+Pb+Pc+\ldots,\]
und ebenso, wenn man irgend einen anderen Punct \(P'\) zur gemeinsamen Spitze der Pyramiden über \(a\), \(b\), \(c\), \(\ldots\) wählt,
\[(P')=P'a+P'b+P'c+\ldots;\] \NFolio{MB2}{495}folglich
\[(P)-(P')=Pa-P'a+Pb-P'b+Pc-P'c+\ldots\]

Hierin ist nach \Go{or-20-s20}{§. 20} jede der Differenzen \(Pa-P'a\), \(Pb-P'b\), \(Pc-P'c\), u. s. w. einer Summe von Tetraëdern gleich, welche \(PP'\) zur gemeinschaftlichen Kante und die Kanten von resp. \(a\), \(b\), \(c\), \(\ldots\) zu Gegenkanten haben. Ist aber \(KL\) eine Kante des Vielecks \(a\), also eine Kante des Polyëders, und etwa \(b\) das Vieleck, welches in dieser Kante an \(a\) grenzt, so gehört dem \(b\) dieselbe Kante an, und zwar in der Richtung \(LK\), weil die Vielecke \(a\), \(b\), \(\ldots\) nach dem Kantengesetz geschrieben sein sollen. Mithin ist \(PP'KL\) ein Glied in der Entwickelung von \(Pa-P'a\), und \(PP'LK\) ein Glied in der Entwickelung von \(Pb-P'b\). Nun ist
\[PP'KL+PP'LK=0,\]
und gleicherweise müssen sich auch alle übrigen Tetraëder in der Entwickelung der rechten Seite der letzteren Gleichung paarweise aufheben, je zwei Glieder nämlich, welche aus derselben Kante des Polyëders hervorgehen. Es ist daher
\[(P)-(P')=0;\]
folglich u. s. w.

\SecKey{20-s22}§. 22. \emph{Bei einem gewöhnlichen Polyëder ist die Summe}
\[Pa+Pb+Pc+\ldots\]
\emph{von Pyramiden, welche einen beliebigen Punct \(P\) zur gemeinsamen Spitze und die, wie es hier immer möglich ist} (\Go{or-20-s4}{§. 4}), \emph{dem Kantengesetze gemäss ausgedrückten Flächen \(a\), \(b\), \(c\), \(\ldots\) des Polyëders zu Grundflächen haben, dem Inhalte des Polyëders gleich.}

So erhält man z. B., wenn man den nach dem Kantengesetze geschriebenen Flächen des Tetraëders \(ABCD\) in \Go{or-20-s2}{§. 2} den Buchstaben \(P\) vorsetzt,
\[PBCD+PCAD+PDAB+PACB=ABCD,\]
eine Gleichung, welche mit der vorletzten in \Go{or-20-s18}{§. 18} auf dasselbe hinauskommt. Auch folgt die Richtigkeit dieser Gleichung noch daraus, dass nach \Go{or-20-s21}{§. 21} die linke Seite derselben von \(P\) unabhängig ist, und dass, wenn man \(P\) mit einer der vier Ecken des Tetraëders, etwa mit \(A\), coïncidiren lässt, das erste Glied der linken Seite gleich \(ABCD\), und jedes der übrigen gleich Null wird. --- Ebenso reducirt sich bei der Coïncidenz von \(P\) mit \(B\) die linke Seite auf das Tetraëder \(BCAD\), welches gleichfalls gleich \(ABCD\) ist (\Go{or-20-s18}{§. 18}, 2).

Es ist noch übrig, den Satz in seiner Allgemeinheit darzuthun. Dies lässt sich auf ganz ähnliche Art bewerkstelligen, wie im Obigen \NFolio{MB2}{496}(\Go{or-20-s15}{§. 14}\Sic{125}) der analoge Satz für den Inhalt eines gewöhnlichen Vielecks bewiesen wurde.

In der That, sind die Ausdrücke der Flächen eines gewöhnlichen Polyëders dem Kantengesetze gemäss geschrieben, so erscheint die Aufeinanderfolge der Ecken jedes dieser Ausdrücke, wenn die ausgedrückte Fläche von ihrer äusseren Seite her betrachtet wird, stets nach demselben Sinne gehend (\Go{or-20-s4}{§. 4}), etwa nach der Linken. Wenn daher eine Pyramide negativ genommen wird, sobald in ihrem Ausdrucke der Sinn ihrer von der Spitze aus betrachteten Grundfläche nach der Linken geht, so werden von den Pyramiden \(Pa\), \(Pb\), \(\ldots\) alle diejenigen negativ (positiv) sein, für welche der Punct \(P\) auf der äusseren (inneren) Seite der jedesmaligen Polyëderfläche \(a\), oder \(b\), u. s. w. liegt.

Durch ein nach allen Dimensionen unendlich kleines Raumelement \(\omega\) lege man nun eine die Oberfläche des Polyëders schneidende, jedoch nicht auch eine der Kanten oder Ecken desselben treffende Gerade \(l\), bestimme in \(l\) noch einen Punct \(P\) also, dass alle jene Durchschnittspuncte, deren Anzahl immer gerade sein wird, auf einerlei Seite von \(P\) fallen, und bezeichne diese Durchschnitte in der Ordnung, in welcher sie von \(P\) an auf einander folgen, mit \(F_1\), \(G_1\), \(F_2\), \(G_2\), \(\ldots\), \(F_n\), \(G_n\), und die in ihnen von \(l\) geschnittenen Polyëderflächen mit \(f_1\), \(g_1\), \(f_2\), \(g_2\), \(\ldots\), \(f_n\), \(g_n\). Diese Flächen werden dem \(P\) abwechselnd ihre äussere und ihre innere Seite zukehren, und es werden daher die mit zu der Summe \(Pa+Pb+\ldots\) gehörigen Pyramiden \(Pf_1\), \(Pg_1\), \(Pf_2\), \(\ldots\) abwechselnd negativ und positiv sein. Das Element \(\omega\) wird folglich nach ähnlichen Schlüssen, wie in \Go{or-20-s15}{§. 15}, ein Theil des Polyëders sein, oder nicht, jenachdem es in einen der Abschnitte \(F_1G_1\), \(F_2G_2\), u. s. w., oder in einen der \(PF_1\), \(G_1F_2\), \(G_2F_3\), u. s. w. fällt. --- Hieraus ist aber, vollkommen so wie dort, weiter zu schliessen, dass die Summe \(Pa+Pb+\ldots\) für den angenommenen Ort von \(P\), und damit nach vorigem Paragraph auch für jeden anderen Ort den Inhalt des Polyëders ausdrückt.

\SecKey{20-s23}§. 23. Analog mit den in \Go{or-20-s16}{§. 15}\Sic{126} und in \Go{or-20-s19}{§. 19} aufgestellten allgemeinen Definitionen des Inhalts eines ebenen Vielecks und des Inhalts einer Pyramide wollen wir nun auch \emph{den Inhalt eines das Kantengesetz befriedigenden Polyëders allgemein als die Summe von Pyramiden definiren, welche eine gemeinschaftliche Spitze und die dem Kantengesetze gemäss ausgedrückten Flächen des Polyëders zu Grundflächen haben,} --- weil diese Summe erstens, mag das Polyëder ein gewöhnliches, oder ein aussergewöhnliches sein, vom Orte der Spitze \(P\) unabhängig ist \NFolio{MB2}{497}(\Go{or-20-s21}{§. 21}), und weil sie zweitens, wenn das Polyëder ein gewöhnliches ist, den Inhalt desselben in der That darstellt (\Go{or-20-s22}{§. 22}).

\SecKey{20-s24}§. 24. Um uns die jetzt gegebene Definition an Beispielen zu erläutern, wollen wir zu den zwei in \Go{or-20-s5}{§. 5} dem Kantengesetze gemäss geschriebenen Polyëdern \Go{or-eq-1727-2}{(2)} und \Go{or-eq-1727-3}{(3)} zurückkehren.

Aus dem Ausdrucke des Hexaëders
\[BCD, CAD, ABD, CBE, ACE, BAE \tag{2}\]
ergibt sich der Inhalt desselben, welcher \(h\) heisse,
\[h=PBCD+PCAD+PABD+PCBE+PACE+PBAE.\]

Lassen wir hierin den willkürlichen Punct \(P\) mit der Ecke \(A\) zusammenfallen, so verschwinden von den sechs Tetraëdern \(PBCD\), u. s. w. die vier, in denen \(A\) bereits vorkommt, und wir erhalten
\[h=ABCD+ACBE=EABC-DABC, \tag{\(m\)}\]
\[=EABC+DCBA, \tag{\(n\)}\]
wie auch noch, wenn das Hexaëder ein gewöhnliches ist, folgendergestalt leicht erhellt. Die Tetraëder \(DABC\) und \(EABC\) haben einerlei oder verschiedene Zeichen, jenachdem \(D\) und \(E\) auf einerlei oder verschiedenen Seiten der Ebene \(ABC\) liegen. Im letzteren Falle sind die Zeichen von \(DCBA\) und \(EABC\) einerlei; das Hexaëder wird durch \(ABC\) in diese zwei neben einander liegende Tetraëder zerlegt, ist also stets ein gewöhnliches, und sein Inhalt ist, übereinstimmend mit \((n)\), der Summe dieser Tetraëder gleich. --- Im ersteren Falle ist das Hexaëder nur dann ein gewöhnliches, wenn entweder \(E\) innerhalb \(DABC\), oder \(D\) innerhalb \(EABC\) liegt, und sein Inhalt ist ersichtlich dem Unterschiede dieser alsdann mit einerlei Zeichen behafteten Tetraëder gleich, was mit \((m)\) übereinstimmt.

Liegen dagegen \(D\) und \(E\) auf einerlei Seite von \(ABC\), und zwar \(D\) ausserhalb \(EABC\), und \(E\) ausserhalb \(DABC\) (vergl. \Go{or-fig-MB2_497.6}{Fig. 6}), so ist das Hexaëder ein aussergewöhnliches. Alsdann wird eine der Kanten \(EA\), \(EB\), \(EC\) selbst (nicht ihre Verlängerung), es sei \(EA\), von der Fläche \(BCD\) selbst (nicht von ihrer Erweiterung), welche im Tetraëder \(ABCD\) der Ecke \(A\) gegenüberliegt, geschnitten. Heisse \(G\) dieser Schneidepunct, der daher zwischen \(A\) und \(E\) und innerhalb \(BCD\) liegt. Nun kommt, wenn man im allgemeinen Ausdrucke \((h)\) des Inhalts \(G\) statt \(P\) setzt,
\NFolio{MB2}{498}\[\begin{aligned} h&=GCAD+GABD+GCBE \\ &=AGCD+ABGD-EGCB=AGCDB-EGCB, \end{aligned}\]
wo
\[GCDB=GCD+BGD\]
ein gewöhnliches Viereck, und daher \(AGCDB\) eine gewöhnliche Pyramide ist. Weil aber das Viereck \(GCDB\) und das mit ihm in einer Ebene liegende Dreieck \(GCB\) entgegengesetzten Sinnes sind, und weil \(A\) und \(E\) auf verschiedenen Seiten dieser Ebene liegen, so haben die Pyramiden \(AGCDB\) und \(EGCB\) einerlei Zeichen, und das Hexaëder \(h\) ist ihrem Unterschiede gleich.

\Figs{\OneFig{MB2_497.6}{6}}
\SecKey{20-s25}§. 25. Das zweite Beispiel, an welchem wir uns die Bestimmung des Inhalts eines Polyëders erläutern wollten, sollte das in \Go{or-20-s5}{§. 5} von den Flächen
\[\EqKey{or-eq-1817-3}ABC, FED, BADE, CBEF, ACFD \tag{3}\]
begrenzte Pentaëder sein. Bezeichnen wir, wie dort, den gemeinsamen Punct der Ebenen der drei Vierecke in \Go{or-eq-1817-3}{(3)} oder, was dasselbe ist, den gemeinsamen Punct der drei Kanten \(AD\), \(BE\), \(CF\), mit \(O\), und nehmen denselben zur gemeinsamen Spitze der Pyramiden, deren Grundflächen die Flächen \Go{or-eq-1817-3}{(3)} sind, und deren Summe den Inhalt des Pentaëders ausmacht, so verschwinden die Pyramiden über den drei Vierecken, und der Inhalt des Pentaëders reducirt sich auf
\[p=OABC+OFED=OABC-ODEF.\]

Es hat aber das Pentaëder nach den verschiedenen Lagen, welche der Punct \(O\) gegen die zwei Endpuncte einer jeden der drei sich in ihm treffenden Kanten \(AD\), \(BE\), \(CF\) einnehmen kann, verschiedene Formen, von denen ich nur folgende zwei näher in Betracht ziehen will.

1) Sind \(OAD\), \(OBE\), \(OCF\) die Lagen von \(O\), d. h. liegt \(O\) ausserhalb \(A\) und \(D\) auf der Seite von \(A\), ausserhalb \(B\) und \(E\) auf der Seite von \(B\), u. s. w., so sind die drei Vierecke in \Go{or-eq-1817-3}{(3)} gewöhnliche und das Pentaëder selbst ein gewöhnliches; die zwei Tetraëder \(OABC\) und \(ODEF\) haben einerlei Zeichen, und das Pentaëder \(p\) ist dem Unterschiede derselben gleich. Dasselbe gilt ersichtlich auch für die Lagen \(ADO\), \(BEO\), \(CFO\).

2) Bei den Lagen \(AOD\), \(BOE\), \(COF\) sind die drei Vierecke und daher auch das Pentaëder aussergewöhnlich. So wie nämlich alsdann das Viereck \(BADE\) sich unter der Form zweier mit ihrer gemeinsamen Spitze \(O\) gegeneinander liegender Dreiecke \(OAB\) und \(ODE\) darstellt, so ist auch das Pentaëder aus zwei auf entgegengesetzten \NFolio{MB2}{499}Seiten von \(O\) liegenden Tetraëdern \(OABC\) und \(OFED\) zusammengesetzt (vergl. \Go{or-fig-MB2_499.7}{Fig. 7}). Statt dass aber jenes Viereck dem \Sp{Unterschiede} der zwei einerlei Sinne habenden Dreiecke \(OAB\) und \(ODE\) gleich war (\Go{or-20-s17}{§. 16}\Sic{127}), ist dieses Pentaëder, in Folge der Formel
\[p=OABC+OFED,\]
der \Sp{Summe} der zwei Tetraëder \(OABC\) und \(OFED\), welche einerlei Zeichen haben, gleich.

Um uns dieses auf den ersten Blick in etwas befremdende Resultat noch auf eine andere Weise zu erklären, wollen wir uns die Aussenseite des Tetraëders \(OABC\) weiss und die innere schwarz denken. Bezeichnen wir nun von der Fläche \(OAB\) die äussere Seite mit \(a\) und die innere mit \(i\), und ebenso die äussere und die innere Seite der Fläche \(OED\) des Tetraëders \(OFED\) mit \(a'\) und \(i'\), so ist nach der gemachten Annahme \(a\) weiss und \(i\) schwarz. Es sind aber \(i\) und \(a'\) eine und dieselbe Seite der Ebene des Vierecks \(ABED\), und da dieses ein aussergewöhnliches ist, so sind seine beiden Dreiecke \(OAB\) und \(OED\) auf einer und derselben Seite ihrer Ebene verschieden gefärbt (\Go{or-20-s17}{§. 16}\Sic{128}), also \(a'\) weiss, weil \(i\) schwarz ist; und auf ähnliche Art zeigt sich, dass die äusseren Seiten auch der übrigen Flächen von \(OFED\) weiss sein müssen.

\Figs{\OneFig{MB2_499.7}{7}}
\SecKey{20-s26}§. 26. Die Definition des Inhalts eines Polyëders setzte als wesentlich die Erfüllung des Kantengesetzes voraus (\Go{or-20-s23}{§. 23}). Denn nur unter dieser Bedingung waren nach Festsetzung des Sinnes einer der Flächen auch die Sinne der übrigen bestimmt, die Summe der Pyramiden, welche eine gemeinsame Spitze \(P\) und die nach jenen Sinnen geschätzten Flächen zu Grundflächen hatten, war von \(P\) unabhängig, und eben diese mit \(P\) sich nicht ändernde Summe gab uns den Inhalt des Polyëders. \emph{Wird dagegen das Kantengesetz nicht erfüllt, so bleiben die Sinne der Flächen unbestimmt} (\Go{or-20-s9}{§. 9}), \emph{und es kann nicht mehr eine von \(P\) unabhängige Pyramidensumme, also auch nicht mehr ein Inhalt angegeben werden;} --- man müsste denn, weil man, auf der Oberfläche eines solchen Polyëders fortgehend, auf jede der beiden Seiten einer jeden seiner Flächen gelangen kann, jede Fläche desselben doppelt, nur nach entgegengesetzten Sinnen, \NFolio{MB2}{500}rechnen, so dass, wenn \(ABC\) irgend eine der Flächen wäre, auch \(CBA\) mit unter die Flächen gehören würde. Weil aber
\[PABC+PCBA=0\]
ist, so würde man alsdann auch den Gesammtinhalt eines dem Kantengesetze nicht genügenden Polyëders gleich Null zu setzen haben.

\ShortRule
\Head{\HeadMark{20-h1825}{Duale Natur der im Vorhergehenden entwickelten Sätze}Duale Natur der im Vorhergehenden entwickelten Sätze.}
\SecKey{20-s27}§. 27. Die Structur eines Polyëders haben wir bisher dadurch ausgedrückt, dass wir seine Ecken einzeln mit Buchstaben bezeichneten und jede seiner Flächen durch die in ihrem Perimeter auf einander folgenden Ecken darstellten. Denselben Zweck kann man aber auch erreichen, wenn man die Flächen des Polyëders einzeln mit Buchstaben benennt und jede der Ecken, oder vielmehr jeden der körperlichen Eckenwinkel, durch die um die Ecke herum auf einander folgenden Flächen ausdrückt.

Bei der ersteren Darstellungsweise eines Polyëders wird durch je zwei cyklisch nächstfolgende Ecken eines Flächenausdruckes, und bei der letzteren durch je zwei cyklisch nächstfolgende Flächen eines Eckenausdruckes eine Kante des Polyëders ausgedrückt.

Sowie ferner bei der ersteren Darstellungsweise je zwei cyklisch nächstfolgende Buchstaben eines Flächenausdruckes, als Ausdruck einer Kante, stets noch in einem und nur einem der übrigen Flächenausdrücke in unmittelbarer Aufeinanderfolge sich vorfinden, so ist auch bei der letzteren Weise jedes Paar cyklisch nächstfolgender Buchstaben zweimal vorhanden. Denn zwei Flächen, welche in einer Kante an einander grenzen, müssen in den Ausdrücken jeder der zwei Ecken, welche die Grenzpuncte dieser Kante sind, zwei nächstfolgende Flächen sein.

Wir folgern hieraus noch, dass zur Darstellung eines Polyëders, sei es auf die erstere oder die letztere Weise, stets gleichviel Buchstaben zu schreiben sind, nämlich doppelt so viel, als das Polyëder Kanten hat.

\SecKey{20-s28}§. 28. Immer ist es leicht, ein Polyëder, dessen Structur durch die Ausdrücke seiner Flächen bestimmt ist, durch seine Eckenausdrücke darzustellen, und umgekehrt.

\NFolio{MB2}{501}Man bezeichne zu dem Ende die Ecken eines Polyëders mit den grossen Buchstaben des lateinischen Alphabets, wie im Vorigen, die Flächen desselben aber mit den kleinen des griechischen. Vorausgesetzt nun, dass die Ausdrücke der Flächen das Kantengesetz erfüllen und diesem Gesetze gemäss geschrieben sind, substituire man für jeden dieser Ausdrücke die Ternionen je dreier cyklisch nächstfolgender Ecken desselben, also für das Dreieck \(ABC\) die drei Ternionen oder Winkel des Dreiecks: \(ABC\), \(BCA\), \(CAB\); für das Viereck \(ABCD\) die vier Winkel des Vierecks: \(ABC\), \(BCD\), \(CDA\), \(DAB\); u. s. w.

Seien nun \(\varkappa\) und \(\lambda\) die zwei in der Kante \(KL\) an einander grenzenden Flächen und
\[\ldots IKLH\ldots \text{ und } \ldots MLKN\ldots\]
die nach dem Kantengesetze geschriebenen Ausdrücke dieser Flächen, also
\[\ldots, IKL, KLH, \ldots \text{ und } \ldots, MLK, LKN, \ldots\]
die aus ihnen abzuleitenden Winkelreihen.

Mit Hülfe dieser Winkel und der Winkel der übrigen Flächen des Polyëders bilde man jetzt das System seiner Eckenausdrücke, indem man, für jede Ecke besonders, die Winkel, welche die Ecke zur Spitze haben, in solcher Ordnung auf einander folgen lässt, dass der zweite Schenkel jedes Winkels der erste des cyklisch nächstfolgenden ist. Endlich schreibe man für jeden der also geordneten Winkel den griechischen Buchstaben der ihn enthaltenden Fläche.

Man erhält somit für die Ecken \(K\) und \(L\) resp. die Ausdrücke
\[\ldots, IKL, LKN, \ldots \text{ und } \ldots, MLK, KLH, \ldots\]
oder einfacher
\[\ldots\varkappa\lambda\ldots \text{ und } \ldots\lambda\varkappa\ldots\]

Die Vervollständigung dieser Ausdrücke für \(K\) und \(L\) und die analoge Entwickelung der Ausdrücke für die übrigen Ecken \(A\), \(B\), \(\ldots\) durch die Flächen \(\alpha\), \(\beta\), \(\ldots\) gibt die verlangte Darstellung des Polyëders durch seine Flächen \(\alpha\), \(\beta\), \(\ldots\)

Bemerkt werde noch, dass, weil hierbei der Ausdruck des durch \(A\), \(B\), \(\ldots\) gegebenen Polyëders das Kantengesetz erfüllen sollte, auch der daraus abgeleitete Ausdruck desselben durch \(\alpha\), \(\beta\), \(\ldots\) diesem Gesetze Genüge thun wird. Denn so wie im Letztvorhergehenden die gemeinsame Kante der Flächen \(\varkappa\) und \(\lambda\) das eine Mal durch \(\varkappa\lambda\), das andere Mal durch \(\lambda\varkappa\) dargestellt wird, so werden auch je zwei andere in einer Kante an einander stossende Flächen dem Gesetze genügen.

\SecKey{20-s29}\NFolio{MB2}{502}§. 29. Als Beispiel zur Erläuterung der jetzt gegebenen Vorschriften diene das Hexaëder \Go{or-eq-1727-2}{(2)} in \Go{or-20-s5}{§. 5}, dessen sechs Flächen
\[\EqKey{or-eq-1837-I}\begin{array}{lcccccc} & BCD, & CAD, & ABD, & CBE, & ACE, & BAE \\ \text{resp. }= & \alpha, & \beta, & \gamma, & \delta, & \varepsilon, & \zeta \end{array} \tag{I}\]
gesetzt werden sollen. Es ist daher
\[\begin{array}{ll} \alpha=BCD, CDB, DBC; & \delta=CBE, BEC, ECB; \\ \beta=CAD, ADC, DCA; & \varepsilon=ACE, CEA, EAC; \\ \gamma=ABD, BDA, DAB; & \zeta=BAE, AEB, EBA; \end{array}\]
d. h. in der Fläche \(\alpha\) liegen die drei Winkel \(BCD\), \(CDB\), \(DBC\), und keine anderen von den Kanten des Polyëders gebildeten Winkel; u. s. w.

Ordnen wir jetzt diese achtzehn Winkel nach ihren fünf Spitzen \(A\), \(B\), \(C\), \(D\), \(E\) in fünf Gruppen also, dass in jeder Gruppe der zweite Schenkel jedes Winkels der erste des cyklisch nächstfolgenden ist, so ist die Gruppe der um \(A\) herum liegenden Winkel
\[CAD, DAB, BAE, EAC,\]
und da diese vier Winkel resp. in den Flächen \(\beta\), \(\gamma\), \(\zeta\), \(\varepsilon\) enthalten sind, so ist \(\beta\gamma\zeta\varepsilon\) der Ausdruck der körperlichen Ecke \(A\). --- Die körperliche Ecke \(B\) wird ebenso von den vier an einander sich schliessenden Winkeln
\[DBC, CBE, EBA, ABD,\]
d. i. von den Flächen \(\alpha\), \(\delta\), \(\zeta\), \(\gamma\) gebildet, und wir haben demnach
\[B=\alpha\delta\zeta\gamma.\]
Gleicherweise findet sich
\[C=\alpha\beta\varepsilon\delta, \quad D=\alpha\gamma\beta, \quad E=\delta\varepsilon\zeta;\]
und es ist folglich das durch seine Ecken mittelst seiner Flächen ausgedrückte Hexaëder
\[\EqKey{or-eq-1838-II}\begin{array}{rccccl} & \beta\gamma\zeta\varepsilon, & \alpha\delta\zeta\gamma, & \alpha\beta\varepsilon\delta, & \alpha\gamma\beta, & \delta\varepsilon\zeta \\ (= & A, & B, & C, & D, & E). \end{array} \tag{II}\]

\SecKey{20-s30}§. 30. Die umgekehrte Aufgabe: aus dem Systeme \Go{or-eq-1838-II}{(II)} der Eckenausdrücke eines Polyëders durch seine Flächen das System \Go{or-eq-1837-I}{(I)} seiner Flächenausdrücke durch seine Ecken abzuleiten, lässt sich auf dieselbe Weise wie die vorige Aufgabe lösen, sobald man nur während der Rechnung die griechischen Buchstaben als Zeichen für Ecken und die lateinischen für Flächen nimmt und daher, um von \Go{or-eq-1838-II}{(II)} auf \Go{or-eq-1837-I}{(I)} zurückzukommen, die Gleichung \Go{or-eq-1838-II}{(II)} als die Formel für ein Pentaëder betrachtet, welches die fünf Flächen \(A\), \(\ldots\), \(E\) und die sechs Ecken \(\alpha\), \(\ldots\), \(\zeta\) hat.

\NFolio{MB2}{503}In der That ist alsdann nach den vorhin gegebenen Vorschriften zunächst zu schreiben
\[\begin{aligned} A&=\beta\gamma\zeta,\quad \gamma\zeta\varepsilon,\quad \zeta\varepsilon\beta,\quad \varepsilon\beta\gamma; \\ B&=\alpha\delta\zeta,\quad \delta\zeta\gamma,\quad \zeta\gamma\alpha,\quad \gamma\alpha\delta; \\ C&=\alpha\beta\varepsilon,\quad \beta\varepsilon\delta,\quad \varepsilon\delta\alpha,\quad \delta\alpha\beta; \\ D&=\alpha\gamma\beta,\quad \gamma\beta\alpha,\quad \beta\alpha\gamma; \\ E&=\delta\varepsilon\zeta,\quad \varepsilon\zeta\delta,\quad \zeta\delta\varepsilon; \end{aligned}\]
und wenn man diese achtzehn Winkel \(\beta\gamma\zeta\), \(\ldots\), \(\zeta\delta\varepsilon\) nach ihren sechs Spitzen \(\alpha\), \(\ldots\), \(\zeta\) auf die besagte Weise ordnet:
\[\begin{aligned} \alpha&=\gamma\alpha\delta,\quad \delta\alpha\beta,\quad \beta\alpha\gamma; & \delta&=\alpha\delta\zeta,\quad \zeta\delta\varepsilon,\quad \varepsilon\delta\alpha; \\ \beta&=\varepsilon\beta\gamma,\quad \gamma\beta\alpha,\quad \alpha\beta\varepsilon; & \varepsilon&=\zeta\varepsilon\beta,\quad \beta\varepsilon\delta,\quad \delta\varepsilon\zeta; \\ \gamma&=\beta\gamma\zeta,\quad \zeta\gamma\alpha,\quad \alpha\gamma\beta; & \zeta&=\gamma\zeta\varepsilon,\quad \varepsilon\zeta\delta,\quad \delta\zeta\gamma; \end{aligned}\]
oder einfacher, weil nach dem unmittelbar Vorhergehenden die Winkel \(\gamma\alpha\delta\), \(\delta\alpha\beta\), \(\beta\alpha\gamma\) resp. in \(B\), \(C\), \(D\); \(\varepsilon\beta\gamma\), \(\gamma\beta\alpha\), \(\alpha\beta\varepsilon\) in \(A\), \(D\), \(C\); u. s. w. liegen,
\[\alpha=BCD,\quad \beta=ADC,\quad \gamma=ABD,\quad \delta=BEC,\quad \text{u. s. w.}\]
und wir sind somit von dem Systeme \Go{or-eq-1838-II}{(II)} zu dem anfänglichen \Go{or-eq-1837-I}{(I)} zurückgelangt.

\SecKey{20-s31}§. 31. Zufolge der doppelten Darstellungsweise eines Polyëders durch ein System von Combinationen, deren Elemente das eine Mal Ecken, das andere Mal Flächen sind, kann die Darstellung eines Polyëders durch ein solches System stets in doppelter Bedeutung aufgefasst werden, indem man die Buchstaben, welche die Elemente der verschiedenen Combinationen bezeichnen, das eine Mal als Symbole der Ecken des Polyëders, das andere Mal als Symbole seiner Flächen nimmt. Zwei auf solche Weise durch ein und dasselbe System dargestellte Polyëder nennt man einander \Sp{reciprok}, oder auch \Sp{zu einander in dualer Beziehung stehend}.

So wird z. B. durch jeden der beiden Ausdrücke \Go{or-eq-1837-I}{(I)} und \Go{or-eq-1838-II}{(II)} in \Go{or-20-s29}{§. 29} ein Hexaëder und ein Pentaëder zugleich dargestellt; durch \Go{or-eq-1837-I}{(I)} nämlich, wenn \(A\), \(B\), \(C\), \(D\), \(E\) das eine Mal Ecken und das andere Mal Flächen bedeuten; durch \Go{or-eq-1838-II}{(II)}, wenn man unter \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), \(\zeta\) zuerst Flächen, und dann Ecken versteht. Ein Hexaëder mit fünf Ecken und ein Pentaëder mit sechs Ecken sind daher einander reciprok.

Von zwei reciproken Polyëdern entspricht hiernach jeder Ecke des einen eine Fläche des anderen, und von den Ecken des einen, \NFolio{MB2}{504}welche im Perimeter einer seiner Flächen liegen, treffen die entsprechenden Flächen des anderen in der jener Fläche entsprechenden Ecke, und dieses in derselben Folge wie jene Ecken, zusammen. --- Die Eckenzahl des einen Polyëders ist daher der Flächenzahl des anderen gleich, die Kantenzahl aber ist in beiden dieselbe.

\Sp{Zusatz}. In \Go{or-20-s28}{§. 28} zu Ende ist bemerkt worden, dass wenn ein System \Go{or-eq-1837-I}{(I)} der durch die Ecken ausgedrückten Flächen eines Polyëders das Kantengesetz erfüllt, dasselbe auch bei dem daraus abgeleiteten Systeme \Go{or-eq-1838-II}{(II)} der durch die Flächen ausgedrückten Ecken geschieht. Bei der immer statthaften gegenseitigen Vertauschung der Ecken und Flächen wird daher auch umgekehrt, wenn ein gegebenes System \Go{or-eq-1838-II}{(II)} von Eckenausdrücken das Kantengesetz befriedigt, dasselbe auch das daraus abzuleitende System \Go{or-eq-1837-I}{(I)} von Flächenausdrücken thun. Hieraus ist aber weiter zu folgern, dass, wenn nicht in dem einen, auch nicht in dem anderen der beiden Systeme dem Kantengesetze genügt wird, und \emph{dass daher zwei reciproke Polyëder immer zugleich das Kantengesetz entweder erfüllen, oder mit ihm in Widerspruch sind.}

\ShortRule
\SecKey{20-s32}§. 32. Schliesslich soll noch gezeigt werden, wie das Gesetz der Reciprocität sich auch auf die Formeln erstreckt, welche den Inhalt eines ebenen Vielecks durch seine Ecken und einen willkürlichen Punct seiner Ebene (\Go{or-20-s16}{§. 16}), und den Inhalt eines Polyëders durch seine Ecken und einen willkürlichen Punct im Raume (\Go{or-20-s23}{§. 23}) darstellten; \emph{dass nämlich auf ganz entsprechende Weise der Inhalt eines ebenen Vielecks durch die Geraden, in denen seine Kanten liegen, und eine beliebige Ebene\Sic{129} in der Ebene des Vielecks, und ebenso der Inhalt eines Polyëders durch die Ebenen seiner Flächen und eine beliebige Ebene sich ausdrücken lassen.} Um dieses darzulegen, will ich auch hier mit den Sätzen für ebene Figuren, als Vorbereitung zu den Sätzen für räumliche, den Anfang machen.

1) Drei in einer Ebene enthaltene gerade Linien \(a\), \(b\), \(c\) schneiden sich im Allgemeinen in drei Puncten und bilden somit eine Dreiecksfläche, die wir mit \(abc\) bezeichnen wollen. Dem absoluten Werthe derselben gebe man das positive oder negative Zeichen, jenachdem bei Durchgehung der Kanten des Dreiecks in der Folge, in welcher die sie enthaltenden Geraden im Ausdrucke \(abc\) genannt sind, der Sinn dieser Bewegung in der Ebene mit dem vorher \NFolio{MB2}{505}festzusetzenden positiven Sinne übereinstimmt, oder nicht. Hiernach ist
\[abc=bca=cab=-cba=-acb=-bac.\]

2) Werden die drei Kanten \(BC\), \(CA\), \(AB\) eines Dreiecks von einer vierten Geraden der Dreiecksebene resp. in \(F\), \(G\), \(H\) geschnitten (vergl. \Go{or-fig-MB2_505.8}{Fig. 8}), so ist
\[CA=CG+GA,\quad HA=HB+BA,\quad \text{u. s. w.}\]
und daher
\[\begin{aligned} BCA&=BCG+BGA, \\ GHA&=GHB+GBA, \\ BHF&=BHG+BGF, \\ GCF&=GCB+GBF. \end{aligned}\]

Die Addition dieser vier Gleichungen gibt
\[BCA+GHA+BHF+GCF=0,\]
oder, wenn man die drei Geraden \(BCF\), \(CAG\), \(ABH\) mit \(a\), \(b\), \(c\) und die vierte \(FGH\) mit \(d\) bezeichnet,
\[abc+dcb+cda+bad=0,\]
oder, was dasselbe ist,
\[abc=dbc+dca+dab, \tag{\(m^{*}\)}\]
oder
\[abc-bcd+cda-dab=0; \tag{\(n^{*}\)}\]
Gleichungen bei einem System von irgend vier in einer Ebene enthaltenen Geraden. Es sind die reciproken Gleichungen von \Go{or-eq-1763-m}{(\(m\))} und \Go{or-eq-1763-n}{(\(n\))} in \Go{or-20-s13}{§. 12}\Sic{130}, so dass letztere auch dann gelten, wenn man unter \(A\), \(B\), \(C\), \(D\) vier in einer Ebene enthaltene Gerade versteht.

\Figs{\OneFig{MB2_505.8}{8}}
3) Bedeutet \(abcd\) (vergl. \Go{or-fig-MB2_505.9}{Fig. 9}) das ebene Viereck, dessen vier Kanten der Reihe nach in den Geraden \(a\), \(b\), \(c\), \(d\) enthalten sind, also das Viereck \(ABCD\), wenn die Puncte \(ab\), \(bc\), \(cd\), \(da\) resp. \(A\), \(C\), \(B\)\Sic{131}, \(D\) genannt werden, und wird noch der Punct \(ac\) mit \(E\) bezeichnet, so ist die Fläche
\[abcd=ABCD=ABE-DCE.\]

\Figs{\OneFig{MB2_505.9}{9}}
Es ist aber nach 2), wenn \(p\) eine beliebige Gerade der Vierecksebene bedeutet,
\NFolio{MB2}{506}\[ABE=abc=pab+pbc+pca\]
und
\[DCE=adc=pad+pdc+pca;\]
folglich
\[\begin{aligned} abcd&=pab+pbc-pad-pdc \\ &=pab+pbc+pcd+pda. \end{aligned}\]

4) Aehnlicherweise findet sich der Inhalt des ebenen Fünfecks \(ABCDE\). Denn bezeichnet man dessen Kanten \(EA\), \(AB\), \(BC\), \(CD\), \(DE\) mit \(a\), \(b\), \(c\), \(d\), \(e\) und nennt \(F\) den Durchschnitt von \(EA\) mit \(DC\), so hat man
\[ABCDE=abcde=ABCF-DFE.\]

Es ist aber nach dem Vorigen das Viereck
\[ABCF=abcd=pab+pbc+pcd+pda,\]
und das Dreieck
\[DFE=aed-p\Sic{132}ae+ped+pda,\]
folglich das Fünfeck
\[abcde=pab+pbc+pcd+pde+pea;\]
und man sieht von selbst, dass und wie analoge Resultate auch bei Vielecken von noch mehr Seiten stattfinden müssen, und dass man somit zu den reciproken Formeln der Gleichungen in \Go{or-20-s14}{§. 13}\Sic{133} gelangt ist.

\SecKey{20-s33}§. 33. Gehen wir jetzt zu der analogen Untersuchung bei Polyëdern fort und ziehen zunächst ein Tetraëder in Betracht. Die vier Ecken desselben (vergl. \Go{or-fig-MB2_506.10}{Fig. 10}) heissen \(A\), \(B\), \(C\), \(D\), und \(\pi\) sei eine willkürliche Ebene. Man setze
\[BC.\pi=F,\quad CA.\pi=G,\quad AB.\pi=H,\] \NFolio{MB2}{507}d. h. seien \(F\), \(G\), \(H\) die Durchschnitte der Geraden \(BC\), \(CA\), \(AB\) mit der Ebene \(\pi\), so liegen \(F\), \(G\), \(H\) in einer Geraden, nämlich in dem Durchschnitte der Ebenen \(ABC\) und \(\pi\), und es ist daher (\Go{or-20-s32}{§. 32}, 2) das Dreieck
\[\EqKey{or-eq-1856-l}ABC=AHG+BFH+CGF. \tag{\(l\)}\]

\Figs{\OneFig{MB2_506.10}{10}}
Sei ferner
\[DA.\pi=A',\quad DB.\pi=B',\quad DC.\pi=C',\]
so liegen \(B\), \(C\), \(B'\), \(C'\) in der Ebene \(DBC\); mithin schneiden sich \(BC\) und \(B'C'\), und dieses geschieht in \(F\), weil \(B'C'\) in \(\pi\) liegt, und weil
\[BC.\pi=F\]
gesetzt wurde. Gleicherweise ist
\[CA.C'A'=G \text{ und } AB.A'B'=H.\]
Die Kanten des in \(\pi\) enthaltenen Dreiecks \(A'B'C'\) treffen daher die in \(\pi\) liegende Gerade \(FGH\) gleichfalls in \(F\), \(G\), \(H\), und es ist folglich das Dreieck
\[\EqKey{or-eq-1858-m}A'B'C'=A'HG+B'FH+C'GF. \tag{\(m\)}\]

Aus \Go{or-eq-1856-l}{(\(l\))} und \Go{or-eq-1858-m}{(\(m\))} ergeben sich weiter die Tetraëder
\[\begin{aligned} DABC&=DAHG+DBFH+DCGF, \\ DA'B'C'&=DA'HG+DB'FH+DC'GF, \end{aligned}\]
folglich
\[\begin{aligned} DABC-DA'B'C'=DAHG-DA'HG&+DBFH-DB'FH \\ &+DCGF-DC'GF. \end{aligned}\]

Weil aber
\[DA.\pi=A',\]
und daher \(D\), \(A\), \(A'\) in einer Geraden liegen, so wird
\[DAHG-DA'HG=A'AHG;\]
und weil gleicherweise auch \(D\), \(B\), \(B'\) und \(D\), \(C\), \(C'\) in Geraden sind, so reducirt sich die vorige Gleichung auf
\[\EqKey{or-eq-1860-n}DABC-DA'B'C'=A'AHG+B'BFH+C'CGF. \tag{\(n\)}\]
Bezeichnen wir nun die Ebenen \(BCD\), \(CDA\), \(DAB\), \(ABC\), \(A'B'C'\) mit \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) und berücksichtigen, dass die Ebenen \(BCD\), \(CAD\), \(ABD\) resp. mit \(B'C'D\), \(C'A'D\), \(A'B'D\) identisch sind, so wird
\[DABC-DA'B'C'=\delta\alpha\beta\gamma-\varepsilon\alpha\beta\gamma.\]

Ferner ist, der gemachten Construction zufolge, die Ebene \(AHG\) identisch mit der Ebene \(ABC\), d. i. mit \(\delta\); die Ebene \(HGA'\) identisch mit \(B'C'A'\), d. i. mit \(\varepsilon\); die Ebene \(GA'A\) identisch mit \(CDA\), d. i. mit \(\beta\); die Ebene \(A'AH\) identisch mit \(DAB\), d, i. mit \(\gamma\).

\NFolio{MB2}{508}Hiermit wird das Tetraëder
\[A'AHG=\delta\varepsilon\beta\gamma,\]
und ebenso findet sich
\[B'BFH=\delta\varepsilon\gamma\alpha,\quad C'CGF=\delta\varepsilon\alpha\beta.\]
Die Gleichung \Go{or-eq-1860-n}{(\(n\))} geht hiermit über in
\[\delta\alpha\beta\gamma-\varepsilon\alpha\beta\gamma=\delta\varepsilon\beta\gamma+\delta\varepsilon\gamma\alpha+\delta\varepsilon\alpha\beta,\]
wofür man auch schreiben kann
\[\varepsilon\beta\gamma\delta-\varepsilon\gamma\delta\alpha+\varepsilon\delta\alpha\beta-\varepsilon\alpha\beta\gamma=\alpha\beta\gamma\delta,\]
oder
\[\alpha\beta\gamma\delta+\beta\gamma\delta\varepsilon+\gamma\delta\varepsilon\alpha+\delta\varepsilon\alpha\beta+\varepsilon\alpha\beta\gamma=0,\]
Gleichungen zwischen den fünf Tetraëdern, welche von irgend fünf Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), als Grenzebenen, gebildet werden, --- die reciproken Gleichungen von denen zwischen fünf Tetraëdern (\Go{or-20-s18}{§. 18} zu Ende), welche je vier von fünf beliebigen Puncten \(A\), \(B\), \(C\), \(D\), \(E\) des Raumes zu Ecken haben.

\SecKey{20-s34}§. 34. Nach \Go{or-20-s23}{§. 23} ist der Inhalt eines das Kantengesetz erfüllenden Polyëders der Summe von Pyramiden gleich, welche einen beliebigen Punct \(P\) zur gemeinsamen Spitze und die dem Kantengesetze gemäss ausgedrückten Flächen des Polyëders zu Grundflächen haben.

Nach dem Princip der Reciprocität lässt sich daher erwarten, \emph{dass der Inhalt eines solchen Polyëders auch der Summe von Pyramiden gleich ist, deren Grundflächen in einer und derselben beliebigen Ebene \(\pi\) enthalten, und deren Spitzen die Ecken des Polyëders sind, wobei jede Ecke durch die in ihr der Reihe nach zusammenstossenden Flächen ausgedrückt wird, --- nur mit Beobachtung des Kantengesetzes}, so dass, wenn \(AB\) eine Kante des Polyëders ist, und in dieser sich die Flächen \(\alpha\) und \(\beta\) treffen, diese Flächen sowohl im Ausdrucke für \(A\), als in dem für \(B\) nebeneinander stehen müssen, und zwar das eine Mal in der Folge \(\alpha\beta\), das andere Mal in der Folge \(\beta\alpha\).

Es bestätigt sich dieser Satz schon bei dem im \Go{or-20-s33}{§. 33} gefundenen Ausdrucke für den Inhalt eines Tetraëders. Denn sind \(A\), \(B\), \(C\), \(D\) die Ecken desselben, und \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) die ihnen gegenüber liegenden Flächen, so sind die körperlichen Winkel \(A\), \(B\), \(C\), \(D\) durch \(\beta\gamma\delta\), \(\delta\gamma\alpha\), \(\alpha\beta\delta\), \(\gamma\beta\alpha\) darzustellen, als in welchen Ausdrücken, wie verlangt wurde, zugleich das Kantengesetz sich durchgängig beobachtet findet; und es ist hiernach
\[ABCD=\pi\beta\gamma\delta+\pi\delta\gamma\alpha+\pi\alpha\beta\delta+\pi\gamma\beta\alpha=\alpha\beta\gamma\delta,\] \NFolio{MB2}{509}nicht gleich \(-\alpha\beta\gamma\delta\), weil, wenn man die willkürliche Ebene \(\pi\) etwa mit \(\alpha\) coïncidiren lässt, das erste Glied
\[\pi\beta\gamma\delta=\alpha\beta\gamma\delta,\]
jedes der drei folgenden aber gleich Null wird. Diese Formel stimmt aber mit der zu Ende des \Go{or-20-s33}{§. 33} gefundenen vollkommen überein, sobald man noch das dortige \(\varepsilon\) in \(\pi\) verwandelt.

Wir wollen jetzt den voranstehenden Satz in seiner Allgemeinheit zu beweisen suchen und zu dem Ende einige Sätze, die Zerlegung und die Zusammensetzung eines Polyëders in und aus Tetraëdern betreffend, vorausschicken.

\SecKey{20-s35}§. 35. 1) \emph{Euler} hat in seiner denkwürdigen Abhandlung: \emph{Demonstratio nonnullarum insignium proprietatum, quibus solida hedris planis inclusa sunt praedita} (\emph{Novi Comment. acad. Petrop.} tom. IV pag. 145) gezeigt, wie man bei einem Polyëder durch Wegschneiden eines oder mehrerer Tetraëder von demselben die Zahl seiner Ecken um die Einheit vermindern könne. Sei nämlich z. B. \(A\) eine Ecke des Polyëders \(\Pi\), und seien \(AB\), \(AC\), \(AD\), \(AE\), \(AF\) die von \(A\) der Reihe nach ausgehenden Kanten, also \(B\), \(C\), \(D\), \(E\), \(F\) gleichfalls Ecken des Polyëders. Man verbinde dieselben in ihrer Folge durch die Linien \(BC\), \(CD\), \(DE\), \(EF\), \(FB\) und zerlege das im Allgemeinen nicht ebene Fünfeck \(BCDEF\) durch die zwei Diagonalen \(BD\) und \(BE\) in die drei Dreiecke \(BCD\), \(BDE\), \(BEF\). Hiermit entstehen (vergl. \Go{or-fig-MB2_509.11}{Fig. 11}) die drei Tetraëder \(ABCD\), \(ABDE\), \(ABEF\), welche diese drei Dreiecke zu Grundflächen und \(A\) zur gemeinsamen Spitze haben. Werden diese drei Tetraëder entfernt, so bleibt ein Polyëder \(\Pi'\) zurück, welches, \(A\) ausgenommen, dieselben Ecken, wie das anfängliche \(\Pi\) hat, also die \(n-1\) Ecken \(B\), \(C\), \(D\), \(E\), \(\ldots\), wenn \(n\) die Anzahl der Ecken von \(\Pi\) war.

\Figs{\OneFig{MB2_509.11}{11}}
Auf gleiche Art, wie mit \(\Pi\), verfahre man jetzt mit \(\Pi'\), indem man durch Wegnahme aller der Tetraëder, welche eine der Ecken von \(\Pi'\), etwa \(B\), zur gemeinsamen Spitze haben, aus dem Polyëder \(\Pi'\) ein anderes \(\Pi''\) ableitet, welches nur noch \(n-2\) Ecken, nämlich \(C\), \(D\), \(E\), \(\ldots\) hat.

Durch noch weitere Fortsetzung dieses Verfahrens in Bezug auf eine der Ecken des jedesmal übrig bleibenden Polyëders gelangt man nach und nach zu Polyëdern \(\Pi'''\), \(\Pi''''\), \(\ldots\) mit \(n-3\), \(n-4\), \(\ldots\) \NFolio{MB2}{510}Ecken, und zuletzt zu einem Tetraëder selbst, und man hat somit das Polyëder \(\Pi\) in eine gewisse Anzahl von Tetraëdern zerlegt, von deren jedem die Ecken zugleich Ecken von \(\Pi\) sind.

2) Man wird daher auch umgekehrt jedes Polyëder durch Aneinandersetzung von Tetraëdern entstehen lassen können, deren Ecken insgesammt nach deren Zusammenfügung die Ecken des Polyëders abgeben. Dabei wird man die an einander zu setzenden Tetraëder stets in solcher Ordnung auf einander folgen lassen können, dass das neu anzusetzende Tetraëder mit dem zuletzt erhaltenen Polyëder entweder eine oder zwei Flächen gemein hat. So sind bei dem vorigen Beispiele, um aus dem Polyëder \(\Pi_1\), dessen Ecken \(B\), \(C\), \(D\), \(E\), \(\ldots\) sind, dasjenige \(\Pi_4\) abzuleiten, bei welchem noch \(A\) als Ecke hinzugetreten ist, zu \(\Pi_1\) successive die Tetraëder \(ABCD\), \(ABDE\), \(ABEF\) hinzuzufügen. Denn wenn hierdurch aus \(\Pi_1\) successive die Polyëder \(\Pi_2\), \(\Pi_3\), \(\Pi_4\) entstehen, so hat \(ABCD\) mit \(\Pi_1\) nur die eine Fläche \(BCD\), \(ABDE\) mit \(\Pi_2\) die zwei Flächen \(ABD\) und \(BDE\), \(ABEF\) mit \(\Pi_3\) die zwei Flächen \(ABE\) und \(BEF\) gemein. Das Polyëder \(\Pi_3\) wird aber durch den Zutritt von \(ABEF\) in \(\Pi_4\) verwandelt.

Um hiernach den Satz des \Go{or-20-s34}{§. 34} in seiner Allgemeinheit darzuthun, wird man unter Berücksichtigung dessen, dass er für das einfachste Polyëder, nämlich für ein Tetraëder, nach \Go{or-20-s33}{§. 33} gültig ist, noch zu beweisen haben, dass erstens unter Voraussetzung seiner Gültigkeit für ein Polyëder \(\Pi\) mit einer beliebigen Zahl von Ecken \(B\), \(C\), \(D\), \(E\), \(\ldots\), er auch noch Bestand für ein Polyëder \(\Pi'\) hat, welches aus \(\Pi\) entsteht, wenn man an eine äussere Fläche, --- es sei \(BCD\) ---, eines der Tetraëder, in welche man sich \(\Pi\) immer zerlegt denken kann, ein Tetraëder \(ABCD\) ansetzt; und dass zweitens, wenn der Satz für ein Polyëder \(\Pi''\) gültig ist, bei welchem \(ABC\) und \(BCD\) zwei in \(BC\) an einander grenzende Flächen sind, die man sich nach aussen zu einen Hohlwinkel mit einander bildend denken mag, der Satz auch noch für das Polyëder \(\Pi'''\) gilt, welches aus \(\Pi''\) durch den Zusatz des Tetraëders \(ABCD\) an \(\Pi''\) entsteht. Oder, was auf dasselbe hinauskommt: es ist zu zeigen, dass, wenn man nach dem zu beweisenden Satze, welcher im Folgenden kurz der \Sp{Hauptsatz} heisse, das eine Mal die Inhaltswerthe von \(\Pi\) und \(\Pi'\), und das andere Mal die von \(\Pi''\) und \(\Pi'''\) entwickelt, der Unterschied zwischen \(\Pi\) und \(\Pi'\) sowohl, als der zwischen \(\Pi''\) und \(\Pi'''\), dem Tetraëder \(ABCD\) gleich ist.

\SecKey{20-s36}§. 36. Diese zwei Sätze aber lassen sich folgendergestalt darthun.

1) \Sp{Beweis, dass} \(\Pi'-\Pi=ABCD\). Hier sind \(B\), \(C\), \(D\), \(E\), \(\ldots\) die Ecken von \(\Pi\), und das Dreieck \(BCD\) ist eine Fläche \NFolio{MB2}{511}von \(\Pi\). Die Ebene dieses Dreiecks nenne man \(\alpha\), und die Ebenen der Flächen von \(\Pi\), welche an die Kanten \(CD\), \(DB\), \(BC\) dieses Dreiecks noch stossen, bezeichne man mit \(\varepsilon\), \(\zeta\), \(\eta\). Die in den Ecken \(B\), \(C\), \(D\) gebildeten und nach einerlei Sinne, es sei nach der Rechten, gerechneten körperlichen Winkel von \(\Pi\) sind hiernach (vergl. \Go{or-fig-MB2_511.12}{Fig. 12}) \(\eta\alpha\zeta\ldots\), \(\varepsilon\alpha\eta\ldots\), \(\zeta\alpha\varepsilon\ldots\), und es ist daher nach dem Hauptsatze
\[\begin{aligned} \Pi=\pi\eta\alpha\zeta\ldots&+\pi\varepsilon\alpha\eta\ldots+\pi\zeta\alpha\varepsilon\ldots \\ &+[\pi E]+[\pi F]+\text{u. s. w.}, \end{aligned}\]
worin durch \([\pi E]\), \([\pi F]\), u. s. w. die Pyramiden vorgestellt werden, deren Grundflächen in \(\pi\) liegen, und deren Spitzen von den um die Ecken \(E\), \(F\), \(\ldots\) nach rechts herum liegenden Polyëderflächen gebildet werden.

\Figs{\OneFig{MB2_511.12}{12}}
Werde nun an die Fläche \(BCD\) des \(\Pi\) das Tetraëder \(ABCD\) gesetzt, und entstehe damit das Polyëder \(\Pi'\). In diesem wird die körperliche Ecke \(A\) nach der Rechten herum von den Winkeln \(CAD\), \(DAB\), \(BAC\) gebildet, deren Ebenen resp. \(\beta\), \(\gamma\), \(\delta\) heissen. Die körperlichen Ecken in \(B\), \(C\), \(D\) sind jetzt \(\eta\delta\gamma\zeta\ldots\), \(\varepsilon\beta\delta\eta\ldots\), \(\zeta\gamma\beta\varepsilon\),\Sic{134} \(\ldots\), und daher nach dem Hauptsatze
\[\begin{aligned} \Pi'=\pi\beta\gamma\delta+\pi\eta\delta\gamma\zeta\ldots+\pi\varepsilon\beta\delta\eta\ldots&+\pi\zeta\gamma\beta\varepsilon\ldots \\ &+[\pi E]+[\pi F]+\text{u. s. w.}, \end{aligned}\]
wobei die Werthe von \([\pi E]\), \([\pi F]\), u. s. w. dieselben wie in dem Ausdrucke für \(\Pi\) geblieben sind. Mithin ist
\[\begin{aligned} \Pi'-\Pi=\pi\beta\gamma\delta&+\pi\eta\delta\gamma\zeta\ldots+\pi\varepsilon\beta\delta\eta\ldots+\pi\zeta\gamma\beta\varepsilon\ldots \\ &-\pi\eta\alpha\zeta\ldots-\pi\varepsilon\alpha\eta\ldots-\pi\zeta\alpha\varepsilon\ldots. \end{aligned}\]
Offenbar aber ist der körperliche Winkel
\[\eta\delta\gamma\zeta\ldots-\eta\alpha\zeta\ldots=\eta\delta\gamma\zeta-\eta\alpha\zeta=\delta\gamma\alpha,\]
und ebenso
\[\begin{aligned} \varepsilon\beta\delta\eta\ldots-\varepsilon\alpha\eta\ldots&=\beta\delta\alpha, \\ \zeta\gamma\beta\varepsilon\ldots-\zeta\alpha\varepsilon\ldots&=\gamma\beta\alpha; \end{aligned}\]
folglich
\[\Pi'-\Pi=\pi\beta\gamma\delta+\pi\delta\gamma\alpha+\pi\beta\delta\alpha+\pi\gamma\beta\alpha\]
und endlich nach \Go{or-20-s33}{§. 33}
\[\Pi'-\Pi=\alpha\beta\gamma\delta=ABCD.\]
--- \emph{Q. e. d.}

2) \Sp{Beweis, dass} \(\Pi'''-\Pi''=ABCD\). Die Ebenen der Flächen \(ABC\) und \(BCD\) des Polyëders \(\Pi''\), an welche das Tetraëder \(ABCD\) \NFolio{MB2}{512}gesetzt werden soll, bezeichne man mit \(\delta\) und \(\alpha\), und die Ebenen der an die Kanten \(AB\), \(BD\), \(DC\), \(CA\) noch grenzenden Flächen von \(\Pi''\) mit \(\varepsilon\), \(\zeta\), \(\eta\), \(\vartheta\). Alsdann sind die um die Ecken \(A\), \(B\), \(D\), \(C\) nach einerlei Sinne (in \Go{or-fig-MB2_512.13}{Fig. 13} nach der Rechten) gerechneten körperlichen Winkel gleich \(\vartheta\delta\varepsilon\ldots\), \(\varepsilon\delta\alpha\zeta\ldots\), \(\zeta\alpha\eta\ldots\), \(\eta\alpha\delta\vartheta\Sic{135}\), und daher nach dem Hauptsatze
\[\Pi''=\pi\vartheta\delta\varepsilon\ldots+\pi\varepsilon\delta\alpha\zeta\ldots+\pi\zeta\alpha\eta\ldots+\pi\eta\alpha\delta\vartheta\ldots+\text{u. s. w.}\]
worin durch \(+\) u. s. w. die von den übrigen Ecken des \(\Pi''\) entstehenden Glieder ausgedrückt werden.

\Figs{\OneFig{MB2_512.13}{13}}
\Figs{\OneFig{MB2_512.14}{14}}
Setzen wir nun an die Flächen \(ABC\) und \(BCD\) des Polyëders \(\Pi''\) das Tetraëder \(ABCD\) und drücken (vergl. \Go{or-fig-MB2_512.14}{Fig. 14}) die Ebenen der Flächen \(ACD\) und \(ABD\) durch \(\beta\) und \(\gamma\) aus, so bildet sich ein Polyëder \(\Pi'''\), dessen körperliche Winkel in \(A\), \(B\), \(D\), \(C\), nach demselben Sinne wie vorhin gerechnet, gleich \(\vartheta\beta\gamma\varepsilon\ldots\), \(\varepsilon\gamma\zeta\ldots\), \(\zeta\gamma\beta\eta\ldots\), \(\eta\beta\vartheta\ldots\) sind, und es ist daher wiederum nach dem Hauptsatze
\[\Pi'''=\pi\vartheta\beta\gamma\varepsilon\ldots+\pi\varepsilon\gamma\zeta\ldots+\pi\zeta\gamma\beta\eta\Sic{136}+\pi\eta\beta\vartheta\ldots+\text{u. s. w.}\]

Weil endlich
\[\begin{aligned} \vartheta\beta\gamma\varepsilon\ldots-\vartheta\delta\varepsilon\ldots&=\beta\gamma\delta, & \varepsilon\delta\alpha\zeta\ldots-\varepsilon\gamma\zeta\ldots&=\delta\alpha\gamma, \\ \zeta\gamma\beta\eta\ldots-\zeta\alpha\eta\ldots&=\gamma\beta\alpha, & \eta\alpha\delta\vartheta\ldots-\eta\beta\vartheta\ldots&=\alpha\delta\beta, \end{aligned}\]
und weil die in \(\Pi''\) und \(\Pi'''\) unter \(+\) u. s. w. begriffenen Glieder einander gleich sind, so wird, wie es sein muss,
\[\begin{aligned} \Pi'''-\Pi''&=\pi\beta\gamma\delta-\pi\delta\alpha\gamma+\pi\gamma\beta\alpha-\pi\alpha\delta\beta \\ &=\pi\beta\gamma\delta-\pi\gamma\delta\alpha+\pi\delta\alpha\beta-\pi\alpha\beta\gamma \end{aligned}\]
und endlich nach \Go{or-20-s33}{§. 33}
\[\Pi'-\Pi\Sic{137}=\alpha\beta\gamma\delta=ABCD.\]

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{NI}{Aus dem Nachlass}
\UnitStart{NI}{POSTHUMOUS PAPERS, I}{Polyeder und Elementarverwandtschaft}
\Source{\emph{Gesammelte Werke}~II (1886), pp.~513--560}
\PaperTitle{\NFolio{MB2}{513}MITTHEILUNGEN AUS MÖBIUS' NACHLASS.}
\NFolio{MB2}{515}\Head{\HeadMark{NI-h1882}{I. Zur Theorie der Polyëder und der Elementarverwandtschaft}I. Zur Theorie der Polyëder und der Elementarverwandtschaft.}
\NFolio{MB2}{517}\Head{\HeadMark{NI-h1883}{Vorbemerkung}Vorbemerkung.}
Einen wichtigen Theil der nachgelassenen Manuscripte Möbius' bildet eine Reihe wissenschaftlicher Tagebücher, denen er die ersten Resultate seiner mathematischen Untersuchungen anvertraute. Es sind mässig starke, circa 300 Seiten umfassende Quartbände, 11 an Zahl, aus den Jahren 1820--1865, die deshalb von besonderer Bedeutung sind, weil aus ihnen die Zeit und Art der Entstehung der Möbius'schen Arbeiten sich mit Sicherheit erkennen lässt. Diese »Diaria mathematica« sollen inskünftige mit dem Buchstaben \(\mathrm{D}\) bezeichnet und mit den Indices 1, 2, \(\ldots\), 11 versehen werden. Auf Grund des Inhalts von \(\mathrm{D}_{9}\), \(\mathrm{D}_{10}\), \(\mathrm{D}_{11}\) kann über die Zeit, aus welcher die Untersuchungen Möbius' über Polyëder und Elementarverwandtschaft stammen, Folgendes berichtet werden.

Kurz nachdem Möbius die mathematische Preisaufgabe der Pariser Akademie »Perfectionner en quelque point important la théorie géométrique des polyèdres« bekannt geworden war, im Frühling des Jahres 1858, begann er, offenbar in der Absicht, an der Bewerbung um den grossen Preis der Mathematik sich zu betheiligen, seine Untersuchungen über die Theorie der Polyëder (vergl. \(\mathrm{D}_{9}\) und \(\mathrm{D}_{10}\)). Diese Vorarbeiten nahmen ihn während der Jahre 1858 und 1859 vollständig in Anspruch. Am 1. Januar 1860 war er damit so weit gediehen, dass er in \(\mathrm{D}_{11}\) eine erste systematische Bearbeitung seiner Resultate unternehmen konnte. Dieselbe diente ihm als Grundlage für seine anfänglich deutsch geschriebene Preisarbeit, deren Original sich unter den nachgelassenen Manuscripten befindet. Mit der Absendung der Preisschrift nach Paris (Juni 1861) schloss Möbius seine Untersuchungen auf dem Gebiete der Polyëdertheorie vorläufig ab. Erst im Jahre 1863 hat er bei Revision seiner Preisarbeit eine Theilung derselben in die beiden Abhandlungen »\emph{Theorie} \NFolio{MB2}{518}\emph{der elementaren Verwandtschaft}«\Fn{Vergl. p. 433 des vorliegenden Bandes.} und »\emph{Ueber die Bestimmung des Inhalts eines Polyëders}«\Fn{Vergl. p. 473 des vorliegenden Bandes.} vorgenommen.

Bei dieser Zweitheilung hat nun Möbius Manches ausgeschieden, welches das Mittelglied bildete zwischen seinen Untersuchungen über elementar verwandte Flächen und denen über Polyëder. So ist unter Anderen nicht bekannt geworden, dass die Theorie der Elementarverwandtschaft lediglich aus seinen Studien über die Theorie der Polyëder höherer Art herausgewachsen ist. Zudem finden sich in Möbius' Manuscripten manche schätzenswerthen, die Theorie der Flächen und Polyëder betreffenden Untersuchungen, die er überhaupt nicht veröffentlicht, ja nicht einmal in die Preisschrift aufgenommen hat.

In dem Folgenden soll daher versucht werden, einerseits jene Lücken wieder auszufüllen, andererseits die von Möbius selbst herausgegebenen Abhandlungen aus den Manuscripten zu vervollständigen. Der Unterzeichnete ist hierbei genöthigt gewesen, in mehreren Fällen zwischen einzelnen dem Inhalte nach zusammengehörigen, räumlich aber getrennten Theilen der in \(\mathrm{D}_{9}\) und \(\mathrm{D}_{10}\) noch unsystematisch geordneten Aufzeichnungen Möbius' eine Verbindung herzustellen. Wo immer es anging, ist jedoch, abgesehen von einigen sprachlichen Härten und stylistischen Unebenheiten, der Möbius'sche Text unverändert beibehalten und durch Anführungszeichen kenntlich gemacht worden.

\Right{Dr. Curt Reinhardt.}
\NFolio{MB2}{519}\Head{\HeadMark{NI-h1889}{I. Einseitige Polyëder}I. Einseitige Polyëder.}
\SecKey{NI-s1}§. 1. Mit ziemlicher Bestimmtheit kann man Möbius' \Sp{Entdeckung der einseitigen Polyëder} auf das letzte Viertel des Jahres 1858 verlegen. Denn es war nach einer Notiz in \(\mathrm{D}_{9}\) p. 161 im September dieses Jahres, als er die in \Go{or-20-s7}{§. 7} der Polyëdertheorie\Fn{Vergl. p. 480 des vorliegenden Bandes.} erwähnten, aus den Ecken eines Trigonalpolyëders gebildeten periodischen Reihen auffand, mit deren Hülfe der Existenzbeweis für einseitige Zonen (Polyëdertheorie \Go{or-20-s8}{§. 8}) ohne Schwierigkeiten gelang. In dieselbe Zeit ist auch die Auffindung des sogenannten \Sp{Möbius'schen Blattes} zu setzen, durch welches er (Polyëdertheorie \Go{or-20-s11}{§. 11}) die Eigenart der einseitigen Flächen in einfacher Weise erläuterte. Es dürfte nicht uninteressant sein, zu erfahren, wie Möbius auf seine mit Hülfe eines Papierstreifens ausgeführte Darstellung einer einseitigen Zone gekommen ist.

[\(\mathrm{D}_{9}\) p. 183, 187.] »Angenommen, dass alle \(n\) Puncte \(A\), \(B\), \(C\), \(D\), \(\ldots\), \(M\), \(N\) einer periodischen Reihe \(\ldots MNABCD\ldots MNABCD\ldots\), welche eine Zone von \(n\) Dreiecken \(ABC\), \(BCD\), \(CDE\), \(\ldots\), \(MNA\), \(NAB\) darstellt (Polyëdertheorie \Go{or-20-s8}{§. 8}), von einander verschieden sind, so denke man sich die Zone längs der Kante \(AB\) durchschnitten und alsdann in einer Ebene ausgebreitet, so dass sie sich in eine Reihe von \(n\) an einander hängenden Dreiecken \(ABC\), \(BCD\), \(\ldots\) in einer Ebene verwandelt. Weil hiernach die Puncte \(A\) und \(B\) sowohl Ecken des ersten, als auch des letzten Dreiecks sein werden, so sollen dieselben, als Ecken des letzten Dreiecks, mit \(A'\) und \(B'\) bezeichnet werden. Die \(n\) Dreiecke der Zone werden alsdann in der Ebene die Fläche eines \((n+2)\)-Ecks überdecken (vergl. \Go{or-fig-MB2_519.1}{Fig. 1} für \(n=7\)), und die Eckenfolge im Perimeter desselben wird \NFolio{MB2}{520}\(AB\ldots B'A'\ldots A\) für ein gerades \(n\), dagegen \(AB\ldots A'B'\ldots A\) für ein ungerades \(n\) sein. Um nun von diesem \((n+2)\)-Eck zu der ursprünglichen Zone zurück zu gelangen, hat man \(A'\) mit \(A\) und \(B'\) mit \(B\) zur Coïncidenz zu bringen. Alsdann wird, wenn \(n\) gerade ist, die Zone von zwei gesonderten \(\frac{1}{2}n\)-Ecken, dagegen, wenn \(n\) ungerade ist, von einem einzigen \(n\)-Eck begrenzt sein.

\Figs{\OneFig{MB2_519.1}{1}}
Eine Vorstellung von einer Zone der letzteren Art kann man sich mit Hülfe eines Papierstreifens in Form eines Rechtecks \(ABA'B'\) verschaffen. Um diese Fläche als eine der vorhin beschriebenen Zonen betrachten zu können, hat man anzunehmen, dass die \(\frac{1}{2}(n-1)\) Puncte \(C\), \(E\), \(G\), \(\ldots\) zwischen \(A\) und \(B'\) in der Rechteckseite \(AB'\) selbst, und ebenso die \(\frac{1}{2}(n-3)\) Puncte \(D\), \(F\), \(\ldots\) in \(BA'\) selbst liegen, und dass die ungerade Zahl \(n\) so gross ist, dass die Intervalle \(AC\), \(CE\), \(EG\), \(\ldots\), \(BD\), \(DF\), \(\ldots\) gegen \(AB\) (\(=A'B'\)) sehr klein werden. Indem man nun die Seite \(AB\) festhält, drehe man den Streifen um seine mit \(AB'\) parallele Mittellinie um einen Winkel von \(180^{\circ}\), bis \(A'B'\) mit \(AB\) gleichgerichtet ist, und führe sodann \(A'B'\) bis zur Coïncidenz mit \(AB\) fort.

Derselbe Zweck wird aber auch erreicht, und es entsteht eine einseitige, von nur einer Linie begrenzte Fläche, wenn man \(A'B'\), anstatt wie jetzt nur 1 halbe Umdrehung, 3, 5, 7, \(\ldots\) halbe Umdrehungen um die Längenaxe des Streifens machen lässt und zuletzt \(A'B'\) mit \(AB\) zur Coïncidenz bringt. Ist dagegen die Anzahl der halben Umdrehungen gerade, dreht man also \(A'B'\) ein oder mehrere Male ganz herum, so hat die letzte Lage von \(A'B'\) einerlei Richtung mit der ersten, also einerlei mit der Lage von \(BA\), und die nachherige Coïncidenz von \(A'B'\) mit \(BA\) gibt ebenso, wie in dem Falle, wenn \(A'B'\) gar nicht gedreht worden, eine Fläche mit zwei Grenzlinien \(ACEG\ldots B'\) und \(BDF\ldots A'\) und mit zwei unterscheidbaren Seiten.«

Die durch 3, 4, 5 halbe Umdrehungen des rechteckigen Streifens um seine Mittellinie hergestellten Zonen werden der Reihe nach durch folgende (in §. 11 der Preisarbeit befindliche) Figuren dargestellt: Hiervon zeigt \Go{or-fig-MB2_520.2}{Fig. 2} eine einseitige, \Go{or-fig-MB2_520.3}{Fig. 3} eine zweiseitige, \Go{or-fig-MB2_520.4}{Fig. 4} wiederum eine einseitige Zone.

\Figs{\OneFig{MB2_520.2}{2}}
\Figs{\OneFig{MB2_520.3}{3}}
\Figs{\OneFig{MB2_520.4}{4}}
\SecKey{NI-s2}\NFolio{MB2}{521}§. 2. [Preisarbeit §. 11.] »Von einem Trigonalpolyëder, dessen Oberfläche zweiseitig ist, sind offenbar auch alle Zonen zweiseitig. \emph{Dagegen können einem Trigonalpolyëder mit einer einseitigen Oberfläche ausser den einseitigen Zonen auch zweiseitige zukommen.}

Um das einfachste Polyëder dieser Art zu erhalten, setzen wir, dass dasselbe neben der fünfgliedrigen und daher einseitigen Zone
\[ABC,\quad BCD,\quad CDE,\quad DEA,\quad EAB \tag{\(Z\)}\]
auch eine sechsgliedrige, also zweiseitige Zone (\(Z_1\)) habe, --- nicht eine bloss viergliedrige, weil eine solche ein Tetraëder ausdrückt und daher schon für sich einen Raum vollständig umschliesst.

Möglichster Einfachheit willen werde ferner angenommen, dass (\(Z_1\)) mit (\(Z\)) zwei nächstfolgende Dreiecke, etwa \(BCD\) und \(CDE\), gemein habe. Hiernach, und weil von diesen zwei Dreiecken nur noch \(BD\) und \(CE\) freie Seiten sind, setzen wir
\[BDC,\quad DCE,\quad CEF,\quad EFG,\quad FGB,\quad GBD, \tag{\(Z_1\)}\]
wodurch zu den fünf Dreiecken von (\(Z\)) noch die vier Dreiecke
\[CEF,\quad EFG,\quad FGB,\quad GBD \tag{\(Y\)}\]
hinzukommen. Von den neun Dreiecken (\(Z\)) und (\(Y\)) sind aber die noch freien Seiten:
\[AC,\quad DA,\quad EB,\quad CF,\quad EG,\quad FB,\quad GD,\]
und diese bilden das Siebeneck \(ACFBEGD\). Um daher die aus diesen Dreiecken zusammengesetzte Fläche zu der Oberfläche eines Polyëders zu vervollständigen, fügen wir noch die sieben Dreiecke
\[HAC,\quad HCF,\quad HFB,\quad HBE,\quad HEG,\quad HGD,\quad HDA \tag{\(X\)}\]
hinzu, welche \(H\) zur gemeinschaftlichen Spitze und die Seiten des Siebenecks zu gegenüberliegenden Seiten haben.

Das somit entstandene, von den Dreiecken (\(Z\)), (\(Y\)) und (\(X\)) gebildete Polyëder hat demnach 16 Flächen, 8 Ecken \(A\), \(B\), \(\ldots\), \(H\) und 24 Kanten, indem von den Ecken \(A\), \(B\), \(\ldots\), \(H\) der Reihe nach 5, 7, 6, 6, 7, 5, 5, 7 Kanten ausgehen; und dieses Polyëder dürfte unter den einseitigen, denen auch zweiseitige Zonen zukommen, zu den einfachsten gehören.«

\NFolio{MB2}{522}\Head{\HeadMark{NI-h1903}{II. Euler’sche Polyëder}II. Euler'sche Polyëder.}
\SecKey{NI-s3}§. 3. \Sp{Aufbau eines Trigonalpolyëders aus seinen Flächen}. [\(\mathrm{D}_{9}\) pag. 169, 170, 192, 193.] »Ist ein System von Puncten \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) im Raume gegeben, und soll ein \emph{Euler}'sches Trigonalpolyëder construirt werden, welches diese Puncte zu Ecken hat, so kann man folgendermassen verfahren:

1) Man verbinde drei der Puncte, etwa \(A\), \(B\), \(C\), zu einem Dreieck.

2) Man construire mit einer der Seiten des Dreiecks \(ABC\), etwa mit \(AB\), und mit einem der übrigen Puncte, es sei mit \(D\), ein zweites Dreieck \(ABD\).

3) Man füge hierzu eine Reihe neuer Dreiecke, indem man entweder

\(\alpha\)) eine freie Seite eines der bereits vorhandenen Dreiecke, d. h. eine Seite, welche dieses Dreieck mit keinem der schon vorhandenen gemein hat, mit einer der noch nicht in Betracht gekommenen Ecken verbindet (\Sp{Dreieck der ersten Art}), oder

\(\beta\)) indem man zu zwei von einer und derselben Ecke ausgehenden freien Seiten die noch fehlende dritte hinzusetzt (\Sp{Dreieck der zweiten Art}).

Durch fortgesetzte Zufügung neuer Dreiecke, sei es nach der Regel (\(\alpha\)) oder nach der Regel (\(\beta\)), bildet sich somit eine aus Dreiecken zusammengesetzte Fläche; die Eckenzahl ihres Perimeters wird sich beim Zusatz eines Dreiecks der ersten Art um 1 vermehren, dagegen durch Hinzufügen eines Dreiecks der zweiten Art um 1 vermindern. Bei stets abwechselnder Anwendung von (\(\alpha\)) und (\(\beta\)) werden daher die Eckenzahlen des Perimeters, welcher anfangs der Perimeter des Dreiecks \(ABC\) selbst ist, abwechselnd 3 und 4 und zuletzt 3 sein. Lässt man aber (\(\alpha\)) und (\(\beta\)) in irgend einer anderen Ordnung auf einander folgen, und ist \(n\) die Eckenzahl des Perimeters, nachdem man alle Puncte des gegebenen Systems zur Bildung von Dreiecken verwendet hat, so kann man von nun an nur noch von der Regel (\(\beta\)) Gebrauch machen, wodurch sich die Eckenzahl \(n\) successive auf \(n-1\), \(n-2\), \(\ldots\) und zuletzt auf 3 reducirt. Es bleiben also zuletzt noch drei ein Dreieck \(PQR\) bildende freie Seiten übrig, nach dessen Hinzufügung das Polyëder construirt ist.

Heisse nun \(p_1\) der Perimeter des Polyëderdreiecks \(ABC\), \(p_2\) der Perimeter des Vierecks, welches durch den Zusatz eines zweiten an \NFolio{MB2}{523}\(p_1\) grenzenden Polyëderdreiecks entsteht, \(p_3\) der Perimeter des durch den Zusatz eines neuen an \(p_2\) grenzenden Polyëderdreiecks entstandenen Fünfecks (oder auch Dreiecks), u. s. w., endlich \(p_k\) der letzte Perimeter, welcher zugleich der Perimeter des Dreiecks \(PQR\) ist. Man kann sich dann vorstellen, dass jeder dieser Perimeter in den nächstfolgenden nach dem Gesetz der Stetigkeit übergeht, so dass, wenn \(\ldots FGIK\ldots\) den Perimeter \(p_i\) und \(\ldots FGHIK\ldots\) den Perimeter \(p_{i+1}\) vorstellt, alle stetig zwischen \(p_i\) und \(p_{i+1}\) fallenden Perimeter mit \(p_i\) und \(p_{i+1}\) die Stücke \(\ldots FG\) und \(IK\ldots\) gemein haben, und dass das Zwischenstück, welches sich bei \(p_i\) von \(G\) bis \(I\) in gerader Richtung erstreckt, sich allmählich, ohne aus der Dreiecksfläche \(GHI\) herauszugehen, und ohne dass zwei seiner Formen ausser \(G\) und \(I\) noch andere Puncte mit einander gemein haben, in die gebrochene Linie \(GHI\) verwandelt und dabei die Dreiecksfläche \(GHI\) erzeugt. Wenn man dieses auf alle nach und nach zu \(ABC\) gesetzten Dreiecke anwendet, \emph{so wird eine anfänglich mit dem Perimeter von \(ABC\) zusammenfallende Linie, indem sie immer eine geschlossene Linie bleibt und sich selbst nie schneidet, durch allmähliche Aenderung ihrer Form nach und nach die ganze Polyëderfläche bis auf das Dreieck \(PQR\) überstreichen.} Man kann aber durch dieselbe Linie auch noch die Dreiecke \(ABC\) und \(PQR\) und damit die ganze Polyëderfläche erzeugen lassen, wenn man die Linie anfangs unendlich klein, etwa als einen unendlich kleinen Kreis, irgendwo in der Fläche \(ABC\) annimmt und sie hierauf sich erweitern lässt, bis sie mit dem Perimeter \(p_1\) oder \(ABC\) coïncidirt, und wenn man zuletzt, wo die Linie zum Perimeter von \(PQR\) geworden ist, sie sich in der Fläche \(PQR\) immer mehr zusammenziehen lässt, bis sie zuletzt in einen irgendwo in dieser Fläche liegenden Punct oder unendlich kleinen Kreis übergegangen ist.

\emph{Es ist aber diese Erzeugungsart einer Polyëderfläche einerlei mit derjenigen, nach welcher man sich eine Kugelfläche erzeugt denken kann}, indem eine in ihr liegende, in sich zurücklaufende und anfangs einen unendlich kleinen Theil der Fläche umschliessende Linie sich nach dem Gesetze der Stetigkeit also verändert, dass sie, auf der Kugelfläche bleibend, zunächst sich erweitert, und dass von zwei nächstfolgenden Formen derselben die eine nie die andere schneidet. Denn auf solche Weise wird sie späterhin sich wieder verengern und zuletzt, nachdem sie die ganze Kugelfläche überstrichen hat, unendlich klein werden und somit in einen Punct zusammenschwinden.

Eine Kugelfläche kann nun durch Veränderung der Grösse und Gestalt ihrer kleinsten Elemente, nur dass man je zwei anfänglich an einander grenzende Elemente nicht von einander trennt, indem man \NFolio{MB2}{524}also, wie man sich ausdrücken könnte, die Fläche elastisch dehnbar und sich zusammenziehen könnend voraussetzt, in unendlich viel verschiedene Formen gebracht werden. Jede dieser Formen wird aber auf dieselbe Art, wie die Kugelfläche, durch eine geschlossene, von einem Punct aus sich erweiternde und zuletzt wieder in einen Punct zusammengehende Linie erzeugt werden können, wie sogleich einleuchtet, wenn man sich vorstellt, dass jede der verschiedenen Lagen der die Kugelfläche erzeugenden Linie bei Umgestaltung dieser Fläche nicht verloren geht, sondern auch auf der umgeformten Fläche noch dieselben Elemente, wie auf der Kugelfläche, trifft.

\emph{Aber auch umgekehrt wird eine Fläche, wenn sie auf besagte Weise erzeugt werden kann, also insbesondere jede Polyëderfläche, welche allein durch Anwendung der Regeln (\(\alpha\)) und (\(\beta\)) entsteht, nicht nur eine überall geschlossene sein, sondern auch unter Voraussetzung ihrer Elasticität in eine Kugelfläche umgewandelt werden können.}«

Aus diesem Grunde können diese Polyëder auch als \Sp{kugelartige Polyëder} bezeichnet werden\Fn{Die oben angegebene Methode, ein Polyëder durch Aneinanderreihung seiner Flächen zu construiren, war für Möbius der Ausgangspunct für seine Untersuchungen über Elementarverwandtschaft der Flächen. Der Nachweis der Identität der Entstehung eines Polyëders mit Hülfe der Regeln (\(\alpha\)) und (\(\beta\)) und der Entstehung einer Kugelfläche durch eine sich erweiternde geschlossene Linie führte Möbius, wie in \Go{or-NI-s9}{§. 9} des Näheren auseinandergesetzt ist, dazu, diese Methode der Erzeugung einer Fläche auch auf andere Flächen anzuwenden und die Gestalt des restirenden Flächenstücks, welches die Curve zuletzt umschliesst, und das bei der Kugel ein unendlich kleiner Kreis ist, näher zu betrachten. R.}.

\SecKey{NI-s4}§. 4. \Sp{Beweis der Euler'schen Relation für kugelartige Trigonalpolyëder}. [\(\mathrm{D}_{9}\) p. 192, 217.] »Die Eckenzahl \(n\) des Perimeters derjenigen Fläche, welche durch die nach den Regeln (\(\alpha\)) und (\(\beta\)) erfolgende Hinzufügung von Dreiecken an das Fundamentaldreieck \(ABC\) entsteht, wird durch ein Dreieck der ersten Art um 1 vermehrt, durch ein Dreieck der zweiten Art um 1 vermindert. Hat man daher zu dem Dreieck \(ABC\), dessen Perimeter 3 Ecken hat, \(p\) Dreiecke der ersten Art und \(q\) Dreiecke der zweiten Art hinzugesetzt, so ist
\[n=3+p-q.\]

Zuletzt reducirt sich der Perimeter auf ein Dreieck \(PQR\), also \(n\) auf 3, und es wird daher zuletzt
\[3=3+p-q,\]
also \(p=q\). Mithin muss es unter den \(F-2\) Dreiecken, welche man nach den Regeln (\(\alpha\)) und (\(\beta\)) hinzuzusetzen hat (das sind alle \(F\) \NFolio{MB2}{525}Flächen des Polyëders mit Ausnahme von \(ABC\) und \(PQR\)), eben so viel der ersten Art, als der zweiten Art, geben, also \(\frac{1}{2}F-1\) von jeder Art. Die Anzahl der Dreiecke der ersten Art ist aber auch gleich der Anzahl \(E\) aller Ecken des Polyëders, die drei ersten \(A\), \(B\), \(C\) ausgenommen, also \(=E-3\). Man hat demnach die Gleichung
\[\frac{1}{2}F-1=E-3,\]
oder
\[\EqKey{or-eq-1917-1}F=2E-4, \tag{1}\]
wovon in Verbindung mit
\[\EqKey{or-eq-1917-2}2K=3F \tag{2}\]
die Euler'sche Gleichung eine unmittelbare Folge ist. Denn schreibt man \Go{or-eq-1917-1}{(1)} in der Form
\[E+F=3E-4\]
und addirt hierzu \Go{or-eq-1917-2}{(2)}, so ergibt sich
\[E+F+2K=3(E+F)-4,\]
und hieraus die Euler'sche Relation
\[K=E+F-2.\]

Es hat dieser Beweis hauptsächlich um deswillen Werth, weil aus ihm sehr einfach hervorgeht, bei welchen Trigonalpolyëdern die Euler'sche Formel eine Ausnahme erleidet. Dies wird nämlich dann eintreten, wenn nach Zusammensetzung mehrerer Polyëderdreiecke zu einer offenen, von nur einem Perimeter begrenzten Fläche unter den übrigen Polyëderdreiecken nicht nur keines sich findet, welches zwei nächstfolgende Seiten des Perimeters zu seinen Seiten hat, sondern auch keines, dessen eine Seite eine Seite des Perimeters ist, und dessen dieser Seite gegenüberliegende Ecke eine bei Bildung der Fläche noch nicht mitberücksichtigte Ecke des Polyëders ist.«

\SecKey{NI-s5}§. 5. \Sp{Netze der Trigonalpolyëder}. Sobald es sich bei einem Polyëder nicht um die Grösse seiner Flächen und Winkel, sondern nur um deren gegenseitige Lage und Zusammenhang handelt, kann man zur Zeichnung des Polyëders in der Ebene eine Projectionsmethode vortheilhaft verwenden, die Möbius folgendermassen erläutert [\(\mathrm{D}_{9}\) p. 207, 210--212]:

»Denkt man sich die Ecken eines Polyëders in eine Ebene gebracht und je zwei Ecken des Polyëders, welche durch eine Kante verbunden sind, auch in der Ebene durch eine Strecke mit einander verknüpft, so soll die hierdurch entstehende ebene Figur ein \Sp{Netz des Polyëders} genannt werden. Auf solche Weise werden in der Ebene nicht nur die Ecken und Kanten, sondern auch die Flächen \NFolio{MB2}{526}des Polyëders nachweisbar sein. Indessen wird man aus einer solchen Darstellung nicht immer mit Leichtigkeit ersehen können, welche Vielecke des Netzes Polyëderflächen sind, welche nicht, wie z. B. aus dem beigezeichneten Netze eines fünfeckigen Trigonalpolyëders \(ABCDE\) (vergl. \Go{or-fig-MB2_526.5}{Fig. 5}) nicht auf den ersten Blick erkennbar ist, dass das Dreieck \(ABC\) keine Fläche des Polyëders sein kann. Es lässt sich aber diesem Uebelstande bei einem kugelartigen Polyëder durch eine solche Construction des Netzes begegnen, dass keine zwei Flächen des Polyëders in einander greifen, und daher auch im Netze keine zwei Kanten einander innerhalb ihrer Endpuncte schneiden. Es wird genügen, diese merkwürdige Eigenthümlichkeit kugelartiger Polyëder hier bloss für Trigonalpolyëder darzuthun, und zwar lässt sich die Möglichkeit einer derartigen Construction eines Euler'schen Trigonalpolyëders in einer Ebene folgendergestalt sehr einfach beweisen:

\Figs{\OneFig{MB2_526.5}{5}}
1) Angenommen, dass die Ecken des durch die Ausdrücke seiner Flächen gegebenen Polyëders mit \(A\), \(B\), \(C\), \(\ldots\) bezeichnet werden, und dass \(ABC\) eines seiner Dreiecke sei, so construire man dieses Dreieck.

2) Die Polyëderecke \(A\) ist entweder drei- oder mehrkantig. Ist sie nur dreikantig, kommt also zu den Kanten \(AB\) und \(AC\) nur noch eine hinzu, welche \(AD\) sei, so nehme man \(D\) beliebig in der Fläche des Dreiecks \(ABC\) an und ziehe die Kanten \(AD\), \(BD\), \(DC\). Alsdann sind \(ABD\) und \(ACD\) Polyëderdreiecke, und alle übrigen Polyëderdreiecke sind innerhalb des Dreiecks \(BCD\) enthalten. Es kann aber auch sein, dass \(BCD\) selbst ein Polyëderdreieck ist. In diesem Falle ist das Polyëder das Tetraëder \(ABCD\), und die Construction ist beendigt. Ist aber \(BCD\) keine Polyëderfläche, so ist mit diesem Dreiecke ebenso, wie mit \(ABC\) selbst, zu operiren.

3) Ist \(A\) eine vier- oder mehrkantige Ecke, es sei eine fünfkantige, und sind diese fünf Kanten in ihrer cyklischen Folge \(AB\), \(AD\), \(AE\), \(AF\), \(AC\), --- denn \(AB\) und \(AC\) sind wegen des Polyëderdreiecks \(ABC\) zwei cyklisch nächstfolgende, --- so ziehe man innerhalb der Dreiecksfläche \(ABC\) von \(B\) bis \(C\) eine krumme, der geraden Linie \(BC\) stets ihre hohle Seite zuwendende und sich daher selbst nicht schneidende, sonst beliebige Curve, lasse darin die Puncte \(D\), \(E\), \(F\) (vergl. \Go{or-fig-MB2_527.6}{Fig. 6}) in dieser Ordnung auf einander \NFolio{MB2}{527}folgen und ziehe die Kanten \(AD\), \(AE\), \(AF\), \(BD\), \(DE\), \(EF\), \(FC\). Alsdann sind die gesondert neben einander liegenden Dreiecke \(ABD\), \(ADE\), \(AEF\), \(AFC\) Polyëderdreiecke, und alle übrigen sind in der Fläche des Fünfecks \(BDEFC\) enthalten, welches lauter Hohlwinkel hat, und dessen Perimeter sich selbst nicht schneidet.

4) Es kann nun sein, dass zwei nächstfolgende Seiten dieses Fünfecks, etwa \(CB\) und \(BD\), zwei Kanten eines Polyëderdreiecks sind. Alsdann ist \(DC\) die dritte Seite desselben, und es bleibt nur noch das Viereck \(CDEF\) auszufüllen übrig. Auch könnte es geschehen, dass zwei nächstfolgende Seiten dieses Vierecks, etwa \(DC\) und \(CF\), Kanten eines Polyëderdreiecks wären, in welchem Falle man nach Ziehung der Kante \(DF\) das Dreieck \(DEF\) noch auszufüllen hätte, falls dieses nicht selbst ein Polyëderdreieck ist, womit die Construction beendigt wäre.

\Figs{\OneFig{MB2_527.6}{6}}
5) Ueberhaupt leuchtet ein, dass, wenn \(A\) eine \(n\)-kantige Ecke ist, man über \(BC\) als Basis ein mit seinen übrigen Ecken innerhalb der Fläche \(ABC\) liegendes, sich nicht selbst schneidendes \(n\)-Eck mit lauter Hohlwinkeln zu construiren und die mit \(A\) noch nicht verbundenen \(n-2\) Ecken desselben mit \(A\) zu verbinden hat, welches \(n-1\) in \(ABC\) liegende Polyëderdreiecke gibt; dass man ferner, wenn drei nächstfolgende Ecken dieses \(n\)-Ecks die Ecken eines Polyëderdreiecks sind, die dritte Seite dieses Dreiecks zieht und damit das \(n\)-Eck auf ein \((n-1)\)-Eck reducirt; dass man gleicherweise dieses letztere, wenn drei nächstfolgende Ecken einem Polyëderdreieck zukommen, auf ein \((n-2)\)-Eck reducirt, u. s. w. Lässt sich nun nach \(m\) solchen Reductionen keine weitere vornehmen, so findet sich das Dreieck \(ABC\) in \(n-1+m\) Polyëderdreiecke und ein \((n-m)\)-Eck zerlegt, welches lauter Hohlwinkel hat, und dessen Perimeter sich selbst nicht schneidet. Von allen diesen \(n-1+m\) Flächen aber haben keine zwei einen Theil mit einander gemein, und die Operation ist zu Ende, wenn \(n-m=3\), und wenn dieses Dreieck ein Polyëderdreieck ist.

\Figs{\OneFig{MB2_527.7}{7}}
6) Werden diese zwei Bedingungen nicht zugleich erfüllt, so gehen von jeder Ecke des \((n-m)\)-Ecks noch nicht berücksichtigte Polyëderkanten aus. Seien \(G\), \(H\), \(I\) (vergl. \Go{or-fig-MB2_527.7}{Fig. 7}) drei nächstfolgende \NFolio{MB2}{528}Ecken dieses \((n-m)\)-Ecks und \(n'\) die Anzahl der neuen von \(H\) ausgehenden Kanten \(HK\), \(HL\), \(HM\), \(\ldots\) Hierdurch kommen zu den vorigen \(n-1+m\) Polyëderdreiecken \(n'+1\) neue \(GHK\), \(KHL\), \(LHM\), \(\ldots\) hinzu, und das vorige \((n-m)\)-Eck verwandelt sich in ein \((n-m+n'-1)\)-Eck \(\ldots GKLM\ldots I\ldots\) Damit aber von den \(n'+1\) neuen Polyëderdreiecken keines in das andere und auch keines in eins der früheren \(n+m-1\) greife, und damit auch, wo nöthig, die Construction auf gleiche Weise weiter fortgesetzt werden könne, so müssen die \(n'\) Puncte \(K\), \(L\), \(M\), \(\ldots\) innerhalb des Dreiecks \(GHI\) also angenommen werden, dass das \((n'+2)\)-Eck \(GKLM\ldots I\), gleich dem vorigen Fünfeck \(BDEFC\), sich nicht selbst schneidet und seine Winkel insgesammt hohl sind. Dasselbe gilt alsdann auch von dem \((n-m+n'-1)\)-Eck \(\ldots GKLM\ldots I\ldots\)

7) Dafern nun zwei nächstfolgende Seiten desselben, etwa \(GK\) und \(KL\), Kanten eines Polyëderdreiecks sind, oder, wie man sich auch ausdrücken könnte, dafern von der Ecke \(K\) des \((n-m+n'-1)\)-Ecks keine neue Kante ausgeht (es können aber nur von den Ecken \(G\), \(K\), \(L\), \(\ldots\), \(I\) keine neuen Kanten ausgehen; von den übrigen auf \(I\) folgenden bis zur letzten vor \(G\) gehen wegen der in \Go{or-eq-1965-6}{6)}\Sic{138} gemachten Reductionen gewiss solche aus), so ziehe man \(GL\) und reducire damit das \((n-m+n'-1)\)-Eck auf ein \((n-m+n'-2)\)-Eck. Ebenso ist es möglich, dass sich das letztere auf ein \((n-m+n'-3)\)-Eck reduciren lässt, und man somit zuletzt ein \((n-m+n'-1-m')\)-Eck erhält, wenn \(m'\) die Anzahl aller dieser Reductionen ist.

8) Dieses Vieleck, dessen Seiten sich nicht schneiden, und dessen Winkel alle hohl sind, ist alsdann von der Dreiecksfläche \(ABC\) noch übrig, während der ganze übrige Theil der Fläche aus neben einander liegenden Polyëderdreiecken besteht. Die Construction ist beendigt, falls dieses Vieleck selbst ein Polyëderdreieck, das einzige noch übrige, ist. Wo nicht, so hat man dieses Vieleck ebenso zu behandeln, wie in 6) und 7) das \((n-m)\)-Eck und damit fortzufahren, bis alle Dreiecke des Polyëders erschöpft sind. Denn das letzte auf diese Weise hervorgehende \((n-m+n'-1-m'+n''-1-m''+\ldots)\)-Eck muss nothwendig ein Dreieck sein, welches allein noch hinzuzufügen übrig bleibt. Denn wäre dieses Vieleck ein Viereck oder Fünfeck u. s. w., so würde an jede Polyëderkante, welche eine Seite dieses Vierecks, Fünfecks, \(\ldots\) wäre, nur ein Dreieck statt zweier grenzen, welches gegen die Natur des Trigonalpolyëders ist.«

Das Vorhergehende erläutert Möbius durch die Construction von zwei achteckigen Trigonalpolyëdern (vergl. \Go{or-fig-MB2_529.8}{Fig. 8} und \Go{or-fig-MB2_529.9}{Fig. 9}), die durch das System ihrer Flächenausdrücke gegeben sind. In leicht \NFolio{MB2}{529}verständlicher Symbolik kann der Aufbau dieser Trigonalpolyëder folgendermassen dargestellt werden:
\[\text{»}\Pi_1=\left\{\begin{array}{llllll} ABC, & BAD, & ACF, & DAF, & CBE, & BDE, \\ EDG, & GDF, & HCE, & HEG, & HGF, & HFC \end{array}\right\}.\]
\[\begin{aligned} &\text{1) }ABC, \\ &\text{2) }ABC-BAD-DAF-ACF=BDFC, \\ &\text{3) }BDFC-BDE-CBE=CEDF, \\ &\text{4) }CEDF-HCE-HFC=EDFH, \\ &\text{5) }EDFH-EDG-GDF=EGFH, \\ &\text{6) }EGFH-HEG=HGF, \\ &\text{7) }HGF. \end{aligned}\]
\[\Pi_2=\left\{\begin{array}{llllll} ABC, & BAD, & DAC, & CBE, & BDE, & DCF, \\ CEF, & EDG, & DFG, & FEH, & EGH, & HGF \end{array}\right\}.\]
\[\begin{aligned} &\text{1) }EDG, \\ &\text{2) }EDG-BDE-BAD-DAC-DCF-DFG \\ &\qquad\qquad=EBACFG, \\ &\text{3) }EBACFG-ABC=EBCFG, \\ &\text{4) }EBCFG-CBE=ECFG, \\ &\text{5) }ECFG-CEF=EFG, \\ &\text{6) }EFG-FEH-EGH=HGF, \\ &\text{7) }HGF.\text{«} \end{aligned}\]

\Figs{\OneFig{MB2_529.8}{8}}
\Figs{\OneFig{MB2_529.9}{9}}
\SecKey{NI-s6}§. 6. \Sp{Ableitung der \((n+1)\)-eckigen Trigonalpolyëder aus den \(n\)-eckigen}\Fn{Der Inhalt dieses §. und des \Go{or-NI-s7}{§. 7}, soweit derselbe sich auf Ableitung der 8-eckigen Trigonalpolyëder aus den 7-eckigen bezieht, deckt sich fast vollständig mit dem Inhalt einer Abhandlung von \Sp{Cayley}: »\emph{On the \(\Delta\)-faced Polyacrons, in reference to the Problem of the Enumeration of Polyhedra}«, welche von Letzterem am 2. October 1860 der \emph{Literary and Philosophical Society of Manchester} vorgelegt wurde und in deren Memoirs, 3. series I. volume, 1862 im Druck erschien. Die entsprechenden Untersuchungen Möbius' stammen zweifellos aus den Jahren 1858 bez. 1859; allerdings ist Möbius später mit jener Abhandlung Cayley's bekannt geworden, wie ein in \(\mathrm{D}_{9}\) eingelegtes loses Blatt mit den (nach der in \Go{or-NI-s5}{§. 5} angegebenen Methode mehrfach abgeänderten) Cayley'schen Abbildungen der 14 achteckigen Trigonalpolyëder bezeugt.}. [\(\mathrm{D}_{9}\) p. 238, 144, 155.] Wenn man, wie gewöhnlich, \NFolio{MB2}{530}mit \(E\), \(F\), \(K\) die Ecken-, Flächen- und Kantenzahlen eines Polyëders, mit \(E_i\) die Anzahl seiner \(i\)-kantigen Ecken bezeichnet, so bestehen die Gleichungen
\[\begin{aligned} E&=E_3+E_4+E_5+E_6+\ldots, \\ 2K&=3E_3+4E_4+5E_5+6E_6+\ldots. \end{aligned}\]
Insbesondere gelten (\Go{or-NI-s4}{§. 4}) für ein Trigonalpolyëder die Relationen
\[2E-F=4,\quad 2K=3F.\]

Eliminirt man aus diesen vier Gleichungen die drei Grössen \(E\), \(F\), \(K\), so ergibt sich folgende Beziehung zwischen den \(E_i\):
\[3E_3+2E_4+E_5=12+E_7+2E_8+3E_9+\ldots.\]

»Aus dieser Gleichung schliesst man:

1) \emph{Ausser dem Tetraëder, welches vier dreieckige Flächen und vier dreikantige Ecken hat, gibt es nicht noch andere Euler'sche Trigonalpolyëder, deren Ecken insgesammt dreikantig sind.}

2) \emph{Es gibt kein Euler'sches Trigonalpolyëder, welches weder dreikantige, noch vierkantige, noch fünfkantige Ecken hat. Jedes Polyëder}\Fn{Der Kürze halber soll im Folgenden unter einem Polyëder immer nur ein Trigonalpolyëder verstanden werden.}, \emph{welches weder drei-, noch vierkantige Ecken besitzt, hat wenigstens 12 fünfkantige Ecken.}

Ist man also im Stande, aus den als bekannt vorausgesetzten verschiedenen Formen der \(n\)-eckigen Polyëder \(\Pi'\) alle verschiedenen Formen der \((n+1)\)-eckigen Polyëder \(\Pi\) abzuleiten, so wird man überhaupt successive alle Polyëder von 5, 6, 7, \(\ldots\) Ecken aufzählen können, weil die Reihe der viereckigen Polyëder, welche allein das Tetraëder enthält, vollständig bekannt ist. \emph{Nach dem zweiten der obigen Sätze genügt es aber, aus den \(n\)-eckigen Polyëdern \(\Pi'\) abzuleiten}

1) \emph{die \((n+1)\)-eckigen Polyëder \(\Pi\), deren Ecken zum Theil dreikantig sind,}

2) \emph{die \((n+1)\)-eckigen Polyëder \(\Pi\), welche keine dreikantigen, wohl aber noch vierkantige Ecken haben,}

3) \emph{diejenigen \((n+1)\)-eckigen Polyëder \(\Pi\), welche keine drei- und keine vierkantigen, wohl aber noch, wenigstens 12, fünfkantige Ecken haben.}

\NFolio{MB2}{531}Dem entsprechend ergeben sich zur Entwickelung aller \(\Pi\) aus den als bekannt vorausgesetzten \(\Pi'\) folgende drei Regeln:

\(\alpha\)) Wird von einem \(\Pi\), welches eine oder mehrere dreikantige Ecken hat, eine dieser Ecken mit ihren drei Kanten weggelassen und werden die drei frei gewordenen Kanten durch eine Fläche verbunden, so bleibt ein \(\Pi'\) zurück. Jedes \(\Pi\) mit einer oder mehreren dreikantigen Ecken ergibt sich daher, wenn man an eine Dreiecksfläche \(LMN\) eines \(\Pi'\) ein Tetraëder \(LMNO\) ansetzt. \(O\) ist alsdann die neue dreikantige Ecke, und \(L\), \(M\), \(N\) sind \((\lambda+1)\)-, \((\mu+1)\)-, \((\nu+1)\)-kantige Ecken von \(\Pi\), wenn sie bei \(\Pi'\) \(\lambda\)-, \(\mu\)-, \(\nu\)-kantig waren.

\(\beta\)) Zur Entwickelung aller \(\Pi\), welche keine dreikantigen, wohl aber noch vierkantige Ecken haben sollen, suche man unter den \(\Pi'\) zuerst diejenigen auf, welche keine dreikantigen Ecken haben. Sind nun \(KLM\) und \(LMN\) zwei an einander grenzende Dreiecke eines solchen \(\Pi'\) (vergl. \Go{or-fig-MB2_531.10}{Fig. 10}), so entsteht daraus ein \(\Pi\), wenn man die gemeinsame Kante \(LM\) weglässt und eine neue Ecke \(O\) mit den vier Kanten \(KO\), \(LO\), \(MO\), \(NO\) hinzufügt. Wenn bei \(\Pi'\) die Ecken \(K\), \(L\), \(M\), \(N\) resp. \(\varkappa\)-, \(\lambda\)-, \(\mu\)-, \(\nu\)-kantig waren, so sind sie bei \(\Pi\) \((\varkappa+1)\)-, \(\lambda\)-, \(\mu\)-, \((\nu+1)\)-kantig geworden.

\Figs{\OneFig{MB2_531.10}{10}}
Man gehe dann zu den \(\Pi'\) fort, welche nur eine dreikantige Ecke haben, nehme diese als \(K\) oder \(N\) und verfahre wie vorhin. Denn somit werden die Ecken \(K\) oder \(N\), sowie \(O\) vierkantig, und in \(\Pi\) wird die geringste Kantenzahl einer Ecke \(=4\) sein.

Endlich sind noch diejenigen \(\Pi'\) zu benutzen, welche nur zwei dreikantige Ecken haben, dafern diese nur zwei in einer Kante an einander grenzenden Dreiecken angehören und darin dieser Kante gegenüberliegen, wie die Ecken \(K\) und \(N\) der Dreiecke \(KLM\) und \(LMN\). Die Ecken \(K\) und \(N\) werden dann durch Hinzufügung einer Ecke \(O\) vierkantig, das Polyëder \(\Pi\) besitzt also nun keine dreikantigen Ecken mehr. Wir können dieses Resultat auch also ausdrücken:

\emph{Die nothwendige und hinreichende Bedingung der Existenz eines \(\Pi\) mit wenigstens vierkantigen Ecken ist die Existenz eines \(\Pi'\), in welchem von zwei an einander grenzenden Dreiecken \(KLM\) und \(LMN\) die zwei nicht coïncidirenden Ecken \(K\) und \(N\) auch dreikantig sein können, alle übrigen Ecken von \(\Pi'\) aber wenigstens vierkantig sein müssen.}

\(\gamma\)) Um endlich die Bedingung zu finden, unter welcher aus einem \NFolio{MB2}{532}\(\Pi'\) ein \(\Pi\) ableitbar ist, dessen Ecken wenigstens fünfkantig sind, betrachte man das auch dem erzeugenden \(\Pi'\) angehörige Kantenfünfeck \(LIKMN\) (vergl. \Go{or-fig-MB2_532.11}{Fig. 11}), welches nach Wegnahme einer der mindestens 12 fünfkantigen Ecken von \(\Pi\) entsteht, und stelle, indem man von einer Ecke, z. B. von \(L\) aus, die Kanten \(LK\) und \(LM\) zieht, die Flächen \(LIK\), \(LKM\) und \(LMN\) von \(\Pi'\) wieder her. Sollen nun durch Hinzufügung von \(O\) zu dem Kantenfünfeck alle Ecken von \(\Pi\) wenigstens fünfkantig werden, so müssen in \(\Pi'\) die Ecken \(I\) und \(N\) wenigstens vierkantig, \(K\) und \(M\) wenigstens fünfkantig und \(L\) wenigstens sechskantig, alle übrigen Ecken von \(\Pi'\) aber wenigstens fünfkantig sein. Daraus folgt also:

\Figs{\OneFig{MB2_532.11}{11}}
\emph{Die nothwendige und hinreichende Bedingung der Existenz eines \(\Pi\) mit wenigstens fünfkantigen Ecken ist die Existenz eines \(\Pi'\), in welchem von drei Dreiecken \(IKL\), \(KLM\), \(LMN\), welche auf einander folgende Flächen einer und derselben Ecke \(L\) sind, die zwei Ecken \(I\) und \(N\), welche nicht zu den gemeinsamen Kanten \(LK\) und \(LM\) gehören, wenigstens vierkantig, die den drei Dreiecken gemeinsame Ecke \(L\) wenigstens sechskantig, alle übrigen Ecken von \(\Pi'\) wenigstens fünfkantig sind.}«

\SecKey{NI-s7}§. 7. \Sp{Aufzählung der \(n\)-eckigen Trigonalpolyëder [\(n=4\), 5, 6, 7, 8] mit Hülfe des in \Go{or-NI-s6}{§. 6} angegebenen Ableitungsprincips}. [\(\mathrm{D}_{9}\) p. 145--151, 212--216.]

I. \emph{Viereckige Polyëder \(\Pi_4\)}. Diese Klasse umfasst allein das Tetraëder, das als gegeben betrachtet werden soll. Mit Benutzung der folgenden Ausdrücke des Polyëders\Fn{Hier und im Folgenden ist, wie bei Möbius, ein jedes Polyëder auf dreifache Art dargestellt worden, nämlich \Sp{erstens} durch die Kantenzahlen seiner Ecken, \Sp{zweitens} durch die Angabe der Zahl seiner \(i\)-kantigen Ecken, indem z. B. \(4e_3\) bedeuten soll, dass das Polyëder 4 dreikantige Ecken besitzt, endlich \Sp{drittens} durch die Ausdrücke seiner Flächen. R.}
\[\left\{\begin{array}{cccc} A & B & C & D \\ 3 & 3 & 3 & 3 \end{array}\right\}=(4e_3)=(ABC,\quad CBD,\quad DBA,\quad DAC)\]
kann man nach \Go{or-NI-s5}{§. 5} leicht eine Zeichnung dieses und der folgenden Polyëder entwerfen.

II. \emph{Fünfeckige Polyëder \(\Pi_5\)}. Setzt man nach der Regel (\(\alpha\)) (vergl. \Go{or-NI-s6}{§. 6}) an eines der vier gleichwerthigen Dreiecke des Tetraëders, etwa an \(BCD\), ein neues Tetraëder \(BCDE\) an, so erhält man das einzige existirende Polyëder \(\Pi_5\):
\NFolio{MB2}{533}\[\begin{gathered} \left\{\begin{array}{ccccc} A & B & C & D & E \\ 3 & 4 & 4 & 4 & 3 \end{array}\right\}=(2e_3,\quad 3e_4) \\ =(ABC,\quad DBA,\quad DAC,\quad DCE,\quad ECB,\quad EBD). \end{gathered}\]

Ausser diesem gibt es kein anderes \(\Pi_5\), insbesondere keines, welches bloss vier- oder mehrkantige Ecken hätte, indem sonst (vergl. \Go{or-NI-s6}{§. 6}, \(\beta\), \(\gamma\)) \(\Pi_4\) wenigstens zwei nicht dreikantige Ecken haben müsste.

III. \emph{Sechseckige Polyëder \(\Pi_6\)}. Ein \(\Pi_6\), welches unter seinen Ecken auch dreikantige Ecken hat, entsteht aus \(\Pi_5\), wenn man an irgend eines seiner 6 gleichwerthigen Dreiecke, es sei an \(\left\{\begin{array}{ccc} C & D & E \\ 4 & 4 & 3 \end{array}\right\}\), ein neues Tetraëder \(CDEF\) ansetzt, wodurch die Ecken jenes Dreiecks bez. 5-, 5-, 4-kantig werden. Es gibt mithin nur eine Form von \(\Pi_6\) mit auch dreikantigen Ecken, nämlich:
\[\begin{gathered} \left\{\begin{array}{cccccc} A & B & C & D & E & F \\ 3 & 4 & 5 & 5 & 4 & 3 \end{array}\right\}=(2e_3,\quad 2e_4,\quad 2e_5) \\ =(ABC,\quad DBA,\quad DAC,\quad ECB,\quad EBD,\quad EDF,\quad FDC,\quad FCE). \end{gathered}\]

Ebenso gibt es auch nur eine Form von \(\Pi_6\) mit wenigstens vierkantigen Ecken. Denn \(\Pi_5\) besteht aus drei Paaren an einander stossender Dreiecke, in denen bloss die Ecken, welche den zusammenfallenden Kanten jedes Paares gegenüberliegen, dreikantig sind. Die Bedingungen für Anwendung der Regel (\(\beta\)) des \Go{or-NI-s6}{§. 6} sind also erfüllt. Wählt man eines dieser Paare, etwa \(ACD\) und \(ECD\), entfernt die gemeinsame Kante \(CD\) und verbindet \(A\), \(C\), \(D\), \(E\) mit einer sechsten Ecke \(F\), so erhält man ein \(\Pi_6\) mit folgendem Ausdruck:
\[\begin{gathered} \left\{\begin{array}{cccccc} A & B & C & D & E & F \\ 4 & 4 & 4 & 4 & 4 & 4 \end{array}\right\}=(6e_4) \\ =(ABC,\quad DBA,\quad DAF,\quad FAC,\quad FCE,\quad FED,\quad ECB,\quad EBD). \end{gathered}\]

IV. \emph{Siebeneckige Polyëder \(\Pi_7\)}. Die acht Dreiecke des Polyëders \((2e_3,\ 2e_4,\ 2e_5)\) sind von dreierlei Art; wenn man nämlich die Dreiecke durch die Kantenzahlen ihrer Ecken bezeichnet, so sind 445, 345, 355 diese drei verschiedenen Arten, als deren Repräsentanten die Dreiecke \(EBD\), \(EDF\), \(FDC\) gewählt werden mögen. Setzt man an diese Flächen von \(\Pi_6\) nach \Go{or-NI-s6}{§. 6}, \(\alpha\) die Tetraëder \(EBDG\), \(EDFG\) und \(FDCG\) an, so erhält man die folgenden Formen von \(\Pi_7\):
\[\EqKey{or-eq-1960-1}\begin{gathered} \left\{\begin{array}{ccccccc} A & B & C & D & E & F & G \\ 3 & 5 & 5 & 6 & 5 & 3 & 3 \end{array}\right\}=(3e_3,\quad 3e_5,\quad 1e_6) \\ =\left\{\begin{array}{lllll} ABC, & DBA, & DAC, & ECB, & BDG, \\ GDE, & BGE, & EDF, & FDC, & FCE \end{array}\right\}, \end{gathered} \tag{1}\]
\NFolio{MB2}{534}\[\EqKey{or-eq-1960-2}\begin{gathered} \left\{\begin{array}{ccccccc} A & B & C & D & E & F & G \\ 3 & 4 & 5 & 6 & 5 & 4 & 3 \end{array}\right\}=(2e_3,\quad 2e_4,\quad 2e_5,\quad 1e_6) \\ =\left\{\begin{array}{lllll} ABC, & DBA, & DAC, & ECB, & EBD, \\ EDG, & GDF, & GFE, & FDC, & FCE \end{array}\right\}, \end{gathered} \tag{2}\]
\[\EqKey{or-eq-1960-3}\begin{gathered} \left\{\begin{array}{ccccccc} A & B & C & D & E & F & G \\ 3 & 4 & 6 & 6 & 4 & 4 & 3 \end{array}\right\}=(2e_3,\quad 3e_4,\quad 2e_6) \\ =\left\{\begin{array}{lllll} ABC, & DBA, & DAC, & ECB, & EBD, \\ EDF, & FDG, & GDC, & GCF, & FCE \end{array}\right\}. \end{gathered} \tag{3}\]

Eine vierte Form eines \(\Pi_7\) mit dreikantigen Ecken erhält man durch Benutzung des zweiten \(\Pi_6\). Wird an das Dreieck \(FED\) von \((6e_4)\) das Tetraëder \(FEDG\) angesetzt, so entsteht
\[\EqKey{or-eq-1961-4}\begin{gathered} \left\{\begin{array}{ccccccc} A & B & C & D & E & F & G \\ 4 & 4 & 4 & 5 & 5 & 5 & 3 \end{array}\right\}=(1e_3,\quad 3e_4,\quad 3e_5) \\ =\left\{\begin{array}{lllll} ABC, & DBA, & DAF, & FAC, & FCE, \\ FEG, & GED, & GDF, & ECB, & EBD \end{array}\right\}. \end{gathered} \tag{4}\]

Es ist noch übrig, mit Hülfe der Regel (\(\beta\)) diejenigen \(\Pi_7\) zu bestimmen, welche keine dreikantigen Ecken besitzen. Hierzu kann man beide Formen von \(\Pi_6\) benutzen. Bei Anwendung der Form \((2e_3,\ 2e_4,\ 2e_5)\) hat man dasjenige Kantenviereck zu wählen, in welchem die zwei dreikantigen Ecken \(A\) und \(F\) zwei gegenüberliegende Ecken sind, also \(ACFD\). Man erhält dann
\[\EqKey{or-eq-1962-5}\begin{gathered} \left\{\begin{array}{ccccccc} A & B & C & D & E & F & G \\ 4 & 4 & 5 & 5 & 4 & 4 & 4 \end{array}\right\}=(5e_4,\quad 2e_5) \\ =\left\{\begin{array}{lllll} ABC, & DBA, & DAG, & GAC, & GCF, \\ GFD, & ECB, & EBD, & EDF, & FCE \end{array}\right\}. \end{gathered} \tag{5}\]
Benutzt man aber die andere Form von \(\Pi_6\), nämlich \((6e_4)\), so kann man das Kantenviereck ganz beliebig wählen. Nimmt man z. B. \(ADEF\) als Basis für die neue vierkantige Ecke \(G\), so ergibt sich:
\[\EqKey{or-eq-1962-5S}\begin{gathered} \left\{\begin{array}{ccccccc} A & B & C & D & E & F & G \\ 5 & 4 & 4 & 4 & 5 & 4 & 4 \end{array}\right\}=(5e_4,\quad 2e_5) \\ =\left\{\begin{array}{lllll} ABC, & DBA, & DAG, & GAF, & GFE, \\ GED, & FAC, & FCE, & ECB, & EBD \end{array}\right\}. \end{gathered} \tag{5*}\]

Die beiden siebeneckigen Polyëder \Go{or-eq-1962-5}{(5)} und \Go{or-eq-1962-5S}{(5*)} sind jedoch von einerlei Art, denn das eine geht in das andere über, wenn man \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), \(G\) der Reihe nach durch \(C\), \(B\), \(A\), \(E\), \(D\), \(G\), \(F\) ersetzt.

V. \emph{Achteckige Polyëder \(\Pi_8\)}. Das erste der siebeneckigen Polyëder \(\Pi_7\) besitzt Dreiecke von dreierlei Art, nämlich 355, 356, 555. Wählt man deshalb zur Anwendung der Regel (\(\alpha\)) der Reihe \NFolio{MB2}{535}nach die Dreiecke \(BGE\), \(GDE\), \(ECB\), um auf sie resp. die Tetraëder \(BGEH\), \(GDEH\), \(ECBH\) aufzusetzen, so findet man die folgenden Formen von \(\Pi_8\):
\[\EqKey{or-eq-1964-1}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 6 & 5 & 6 & 6 & 3 & 4 & 3 \end{array}\right\}=(3e_3,\quad 1e_4,\quad 1e_5,\quad 3e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & BDG, & GDE, \\ GEH, & HEB, & HBG, & EDF, & FDC, & FCE \end{array}\right\}, \end{gathered} \tag{1}\]
\[\EqKey{or-eq-1964-2}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 5 & 5 & 7 & 6 & 3 & 4 & 3 \end{array}\right\}=(3e_3,\quad 1e_4,\quad 2e_5,\quad 1e_6,\quad 1e_7) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & BDG, & GDH, \\ GHE, & EHD, & BGE, & EDF, & FDC, & FCE \end{array}\right\}, \end{gathered} \tag{2}\]
\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 6 & 6 & 6 & 6 & 3 & 3 & 3 \end{array}\right\}=(4e_3,\quad 4e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & CBH, & HBE, & HEC, \\ BDG, & GDE, & BGE, & EDF, & FDC, & FCE \end{array}\right\}. \end{gathered} \tag{3}\]

Die fünf Arten von Dreiecken des zweiten \(\Pi_7\), nämlich 345, 346, 356, 455 und 456, geben zur Bildung von fünf \(\Pi_8\) mit dreikantigen Ecken Veranlassung. Durch Ansetzen der Tetraëder \(GFEH\), \(GDFH\), \(EDGH\), \(FCEH\), \(FDCH\) erhält man der Reihe nach die folgenden \(\Pi_8\):
\[\EqKey{or-eq-1965-4}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 4 & 5 & 6 & 6 & 5 & 4 & 3 \end{array}\right\}=(2e_3,\quad 2e_4,\quad 2e_5,\quad 2e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & EBD, & EDG, \\ GDF, & GFH, & HFE, & HEG, & FDC, & FCE \end{array}\right\}, \end{gathered} \tag{4}\]
\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 4 & 5 & 7 & 5 & 5 & 4 & 3 \end{array}\right\}=(2e_3,\quad 2e_4,\quad 3e_5,\quad 1e_7) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & EBD, & EDG, \\ GDH, & HDF, & HFG, & GFE, & FDC, & FCE \end{array}\right\}, \end{gathered} \tag{5}\]
\[\EqKey{or-eq-1965-6}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 4 & 5 & 7 & 6 & 4 & 4 & 3 \end{array}\right\}=(2e_3,\quad 3e_4,\quad 1e_5,\quad 1e_6,\quad 1e_7) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & EBD, & EDH, \\ HDG, & HGE, & GDF, & GFE, & FDC, & FCE \end{array}\right\}, \end{gathered} \tag{6}\]
\[\EqKey{or-eq-1965-1S}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 4 & 6 & 6 & 6 & 5 & 3 & 3 \end{array}\right\}=(3e_3,\quad 1e_4,\quad 1e_5,\quad 3e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & EBD, & EDG, \\ GDF, & GFE, & FDC, & FCH, & HCE, & HEF \end{array}\right\}, \end{gathered} \tag{1*}\]
\NFolio{MB2}{536}\[\EqKey{or-eq-1965-2S}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 4 & 6 & 7 & 5 & 5 & 3 & 3 \end{array}\right\}=(3e_3,\quad 1e_4,\quad 2e_5,\quad 1e_6,\quad 1e_7) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & EBD, & EDG, \\ GDF, & GFE, & FDH, & HDC, & HCF, & FCE \end{array}\right\}. \end{gathered} \tag{2*}\]

Die beiden Formen \Go{or-eq-1965-1S}{(1*)} und \Go{or-eq-1965-2S}{(2*)} sind indess identisch mit den Formen \Go{or-eq-1964-1}{(1)} bez. \Go{or-eq-1964-2}{(2)}. Denn ersetzt man in \Go{or-eq-1965-1S}{(1*)} die Buchstaben \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), \(G\), \(H\) der Reihe nach durch \(H\), \(G\), \(E\), \(B\), \(D\), \(C\), \(A\), \(F\), so erhält man den Ausdruck \Go{or-eq-1964-1}{(1)}; und es verwandelt sich ebenso der Ausdruck \Go{or-eq-1965-2S}{(2*)} in den Ausdruck \Go{or-eq-1964-2}{(2)}, wenn man den Buchstaben \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), \(G\), \(H\) die Buchstaben \(H\), \(G\), \(E\), \(D\), \(B\), \(C\), \(A\), \(F\) substituirt.

Das mit \Go{or-eq-1960-3}{(3)} bezeichnete Polyëder \(\Pi_7\) hat dreierlei Dreiecke: 346, 366, 446. Wählt man daher zur Anwendung der Regel (\(\alpha\)) die Dreiecke \(FDG\), \(GDC\), \(EDF\), so ergeben sich folgende \(\Pi_8\):
\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 4 & 6 & 7 & 4 & 5 & 4 & 3 \end{array}\right\}=(2e_3,\quad 3e_4,\quad 1e_5,\quad 1e_6,\quad 1e_7) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & EBD, & EDF, \\ FDH, & HDG, & HGF, & GDC, & GCF, & FCE \end{array}\right\}, \end{gathered} \tag{6*}\]
welches Polyëder in \Go{or-eq-1965-6}{(6)} übergeht, wenn man \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), \(G\), \(H\) mit \(H\), \(G\), \(E\), \(D\), \(F\), \(C\), \(B\), \(A\) vertauscht; ferner:
\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 4 & 7 & 7 & 4 & 4 & 4 & 3 \end{array}\right\}=(2e_3,\quad 4e_4,\quad 2e_7) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & EBD, & EDF, \\ FDG, & GDH, & HDC, & HCG, & GCF, & FCE \end{array}\right\}, \end{gathered} \tag{7}\]
\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 4 & 6 & 7 & 5 & 5 & 3 & 3 \end{array}\right\}=(3e_3,\quad 1e_4,\quad 2e_5,\quad 1e_6,\quad 1e_7) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & EBD, & EDH, \\ HDF, & HFE, & FDG, & GDC, & GCF, & FCE \end{array}\right\}. \end{gathered} \tag{2**}\]

Dieses letztere Polyëder ist mit \Go{or-eq-1964-2}{(2)} identisch, wie die Ersetzung von \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), \(G\), \(H\) durch \(H\), \(G\), \(E\), \(D\), \(B\), \(C\), \(F\), \(A\) zeigt.

Aus dem siebeneckigen Polyëder \Go{or-eq-1961-4}{(4)} gehen durch Ansetzen von Tetraëdern an die Flächen \(FEG\) (355), \(ABC\) (444), \(DAF\) (455), \(ECB\) (445) die folgenden Formen von \(\Pi_8\) hervor:
\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 4 & 4 & 4 & 5 & 6 & 6 & 4 & 3 \end{array}\right\}=(1e_3,\quad 4e_4,\quad 1e_5,\quad 2e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAF, & FAC, & FCE, & FEH, \\ HEG, & HGF, & GED, & GDF, & ECB, & EBD \end{array}\right\}, \end{gathered} \tag{8}\]
\NFolio{MB2}{537}\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 5 & 5 & 5 & 5 & 5 & 5 & 3 & 3 \end{array}\right\}=(2e_3,\quad 6e_5) \\ =\left\{\begin{array}{llllll} ABH, & HBC, & HCA, & DBA, & DAF, & FAC, \\ FCE, & FEG, & GED, & GDF, & ECB, & EBD \end{array}\right\}, \end{gathered} \tag{9}\]
\[\EqKey{or-eq-1969-10}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 5 & 4 & 4 & 6 & 5 & 6 & 3 & 3 \end{array}\right\}=(2e_3,\quad 2e_4,\quad 2e_5,\quad 2e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAH, & HAF, & HFD, & FAC, \\ FCE, & FEG, & GED, & GDF, & ECB, & EBD \end{array}\right\}, \end{gathered} \tag{10}\]
\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 4 & 5 & 5 & 5 & 6 & 5 & 3 & 3 \end{array}\right\}=(2e_3,\quad 1e_4,\quad 4e_5,\quad 1e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAF, & FAC, & FCE, & FEG, \\ GED, & GDF, & ECH, & HCB, & HBE, & EBD \end{array}\right\}. \end{gathered} \tag{11}\]

Obschon nun \Go{or-eq-1969-10}{(10)} denselben Ausdruck hat, wie \Go{or-eq-1965-4}{(4)}, so sind diese beiden Polyëder doch verschieden. Dies folgt schon daraus, dass, wie man auch aus den beigezeichneten Figuren ersieht, nach Wegnahme der beiden Tetraëder \(DEFG\) und \(ADFH\) von \Go{or-eq-1969-10}{(10)} (vergl. \Go{or-fig-MB2_537.12}{Fig. 12}) ein \(\Pi_6\) mit dem Ausdruck \((6e_4)\) übrig bleibt, dagegen die Entfernung der beiden Tetraëder \(ABCD\) und \(EFGH\) von \Go{or-eq-1965-4}{(4)} (vergl. \Go{or-fig-MB2_537.13}{Fig. 13}) die andere der beiden Formen von \(\Pi_6\), nämlich \((2e_3,\ 2e_4,\ 2e_5)\) entstehen lässt.

\Figs{\OneFig{MB2_537.12}{12}}
\Figs{\OneFig{MB2_537.13}{13}}
Endlich hat man, um achteckige Polyëder mit dreikantigen Ecken zu erhalten, noch das siebeneckige Polyëder \Go{or-eq-1962-5}{(5)} zu benutzen. Seine Flächen sind sämmtlich gleichwerthig, nämlich von dem Ausdruck 445. Setzt man an eine derselben, z. B. \(FCE\), ein Tetraëder an, so ergibt sich
\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 4 & 4 & 6 & 5 & 5 & 5 & 4 & 3 \end{array}\right\}=(1e_3,\quad 3e_4,\quad 3e_5,\quad 1e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAG, & GAC, & GCF, & GFD, \\ ECB, & EBD, & EDF, & EFH, & HFC, & HCE \end{array}\right\}. \end{gathered} \tag{12}\]

\NFolio{MB2}{538}Es folgen nun diejenigen achteckigen Polyëder, welche keine dreikantigen Ecken haben. Die Bedingungen zur Bildung eines solchen bietet weder die Form \Go{or-eq-1960-1}{(1)} noch die Form \Go{or-eq-1960-2}{(2)} der siebeneckigen Polyëder. Dagegen lässt sich aus \Go{or-eq-1960-3}{(3)} der gesuchte Körper construiren, indem man auf das Kantenviereck \(ACGD\) (3636) die Regel (\(\beta\)) anwendet. Man erhält dann
\[\EqKey{or-eq-1974-13}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 4 & 4 & 6 & 6 & 4 & 4 & 4 & 4 \end{array}\right\}=(6e_4,\quad 2e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAH, & HAC, & HCG, & HGD, \\ ECB, & EBD, & EDF, & FDG, & GCF, & FCE \end{array}\right\}. \end{gathered} \tag{13}\]

Ein zweites Polyëder \(\Pi_8\) ohne dreikantige Ecken liefert die vierte Form von \(\Pi_7\), indem man auf eines der drei gleichwerthigen Kantenvierecke 3545, z. B. auf \(GECF\), die Regel (\(\beta\)) anwendet. Es ergibt sich dann
\[\EqKey{or-eq-1975-14}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 4 & 4 & 5 & 5 & 5 & 5 & 4 & 4 \end{array}\right\}=(4e_4,\quad 4e_5) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAF, & FAC, & FCH, & HCE, \\ HEG, & HGF, & GED, & GDF, & ECB, & EBD \end{array}\right\}. \end{gathered} \tag{14}\]

Endlich kann man sich zur Bildung eines \(\Pi_8\) ohne dreikantige Ecken der fünften Form der \(\Pi_7\) bedienen. Dieselbe bietet zwei verschiedene Arten von Kantenvierecken. Wählt man behufs Anwendung der Regel (\(\beta\)) das eine Mal das Kantenviereck \(ADBC\) (4545), das andere Mal das Kantenviereck \(ABEC\) (4445), so entstehen daraus die folgenden \(\Pi_8\):
\[\EqKey{or-eq-1976-13S}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 4 & 4 & 6 & 6 & 4 & 4 & 4 & 4 \end{array}\right\}=(6e_4,\quad 2e_6) \\ =\left\{\begin{array}{llllll} DBH, & HBC, & HCA, & HAD, & DAG, & GAC, \\ GCF, & GFD, & ECB, & EBD, & EDF, & FCE \end{array}\right\}, \end{gathered} \tag{13*}\]
\[\EqKey{or-eq-1976-14S}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 5 & 4 & 5 & 5 & 5 & 4 & 4 & 4 \end{array}\right\}=(4e_4,\quad 4e_5) \\ =\left\{\begin{array}{llllll} ABH, & AHC, & CHE, & EHB, & DBA, & DAG, \\ GAC, & GCF, & GFD, & EBD, & EDF, & FCE \end{array}\right\}. \end{gathered} \tag{14*}\]

Es ist indess das Polyëder \Go{or-eq-1976-13S}{(13*)} mit \Go{or-eq-1974-13}{(13)} und \Go{or-eq-1976-14S}{(14*)} mit \Go{or-eq-1975-14}{(14)} identisch, wie man sofort sieht, wenn man in \Go{or-eq-1976-13S}{(13*)} die Buchstaben \(A\), \(H\) durch \(H\), \(A\), und in \Go{or-eq-1976-14S}{(14*)} die Buchstaben \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), \(G\), \(H\) der Reihe nach durch \(E\), \(H\), \(D\), \(C\), \(F\), \(A\), \(B\), \(G\) ersetzt.

Da es nun \(\Pi_8\) ohne drei- und vierkantige Ecken nicht geben kann, weil in einem solchen mindestens 12 fünfkantige Ecken vorkommen, so existiren nicht mehr als die im Vorhergehenden entwickelten 14 achteckigen Trigonalpolyëder.

\ShortRule
\NFolio{MB2}{539}\Head{\HeadMark{NI-h1980}{III. Flächen und Polyëder höherer Classen}III. Flächen und Polyëder höherer Classen.}
\SecKey{NI-s8}§. 8. \Sp{Allgemeines über Flächen höherer Classen}. Der Nachweis, dass man jede Fläche als die Summe zweier Grundformen darstellen kann, deren jede von denselben Linien begrenzt ist (Elementarverw. \Go{or-19-s13}{§. 13} und \Go{or-19-s14}{14}), und die darauf gegründete Classification der Flächen (Elementarverw. \Go{or-19-s15}{§. 15}) beruht wesentlich auf dem der unmittelbaren Anschauung entnommenen Satz, dass zwei Grundformen mit beliebig vielen Grenzlinien, wenn sie eine und nur eine gemeinsame Grenzlinie, aber keinen gemeinsamen Flächentheil haben, eine einzige Grundform ausmachen (Elementarverw. \Go{or-19-s12}{§. 12}).

[\(\mathrm{D}_{11}\) p. 70.] »\emph{Dagegen bilden zwei Grundformen, welche zwei oder mehrere Grenzlinien gemein haben, zwar ebenfalls eine von den übrigen Grenzlinien der beiden Grundformen begrenzte Fläche; allein diese Fläche ist keine Grundform.} So kann man z. B. \((ab)+(abc)\) nicht \(=c\Sic{139}\) setzen. Denn sei (vergl. \Go{or-fig-MB2_539.14}{Fig. 14}) \(x\) eine auf \((ab)\) gezogene geschlossene Linie, welche \(a\) und \(b\) auf verschiedenen Seiten von sich liegen hat, und daher
\[(ab)=(ax)+(xb).\]
Sei ferner \(P\) irgend ein Punct der Fläche \((ax)\), und \(Q\) irgend einer von \((bx)\), also \(P\) und \(Q\) zwei in \((ab)\) auf verschiedenen Seiten von \(x\) liegende Puncte, so kann man in der aus \((ab)\) und \((abc)\) zusammengesetzten und allein von \(c\) umschlossenen Fläche, welche \(\gamma\) heisse, von \(P\) zu \(Q\) gelangen, ohne die \(x\) zu durchschneiden, indem man nämlich von \(P\) in \((ax)\) durch \(a\) in \((abc)\) übergeht und von da, durch \(b\) gehend, seinen Weg in \((bx)\) bis \(Q\) fortsetzt. Dieses würde aber nicht möglich sein, wenn \(\gamma=(c)\), d. i. wenn \(\gamma\) eine Grundform der ersten Classe wäre. Denn in einer solchen kann man zwei ihrer Puncte \(P\) und \(Q\), die auf verschiedenen Seiten einer in ihr gezogenen geschlossenen Linie \(x\) liegen, nur durch eine die Curve \(x\) zugleich schneidende Linie verbinden.

\Figs{\OneFig{MB2_539.14}{14}}
Eben so wenig ist, wie man hier noch bemerken mag, die in \Go{or-NI-s1}{§. 1} betrachtete, von nur einer Linie \(a\) begrenzte einseitige Fläche eine Grundform. Denn sind \(P\) und \(Q\) zwei Puncte der \(a\), so würde die Fläche, wenn sie eine Grundform und daher von der ersten Classe wäre, durch jede auf ihr von \(P\) bis \(Q\) gezogene Linie in zwei Theile \NFolio{MB2}{540}getheilt. Ist sie hingegen eine einseitige Fläche, so kann man auf ihr von \(P\) bis \(Q\) sowohl solche Linien ziehen, welche sie in zwei Theile zerlegen, als solche, die dieses nicht thun, --- eben so wenig, als die Grundform \((ab)\) durch eine Linie von einem Puncte in \(a\) bis zu einem in \(b\) in zwei Theile getheilt wird.«

\SecKey{NI-s9}§. 9. [\(\mathrm{D}_{11}\) p. 75--77, vergl. auch \(\mathrm{D}_{9}\) p. 197 und 198.] »Eine geschlossene Fläche von irgend welcher Classe kann man sich immer von einer geschlossenen Linie erzeugt denken, welche, anfangs irgendwo auf der Fläche einen nach allen Dimensionen unendlich kleinen Raum umschliessend, nach dem Gesetze der Stetigkeit ihre Gestalt also ändert, dass je zwei nächstfolgende Lagen der Linie einander nicht schneiden, sondern einen unendlich schmalen Ring einschliessen, welcher als neues Element zu dem schon überstrichenen Theile der Fläche hinzutritt.

Ist nun die Fläche von der ersten Classe, so erhellt ohne Weiteres, dass die erzeugende Linie, anfangs immer grösser werdend, gegen das Ende hin immer kleiner und zuletzt unendlich klein wird, wie dies z. B. bei Erzeugung einer Kugelfläche durch einen sich immer parallel bleibenden Kreis geschieht (vergl. \Go{or-NI-s3}{§. 3}).

\emph{Anders verhält es sich bei Flächen höherer Classen, indem hier der noch übrig bleibende unendlich kleine Theil der Fläche aus zwei oder mehreren unendlich schmalen Ringen und Streifen zusammengesetzt ist.}

Denn seien --- um dies nur an einer Fläche der zweiten Classe, einer gewöhnlichen \Sp{Ringfläche}, zu zeigen --- \(AFEA\) und \(BCDB\) (vergl. \Go{or-fig-MB2_540.15}{Fig. 15}, \Go{or-fig-MB2_540.16}{16}) die zwei geschlossenen Linien, durch welche eine solche Fläche in zwei Grundformen getheilt wird. Indem man sich diese Linien in einer horizontalen Ebene enthalten vorstellt, liege die eine Grundform \(\alpha\) oberhalb und die andere \(\beta\) unterhalb des von ihnen in der Ebene eingeschlossenen Ringes. Sind nun \(AE\) und \NFolio{MB2}{541}\(BD\) zwei Elemente dieser Linien, und werden auf \(\alpha\) zwei einander unendlich nahe, sich nicht schneidende Linien von \(A\) bis \(B\) und von \(E\) bis \(D\) gezogen, so kann eine irgendwo auf \(\alpha\) befindliche geschlossene unendlich kleine Linie \(i\) sich allmählich bis zu der geschlossenen Linie \(ABCDEFA\) erweitern, so dass die Grundform \(\alpha\) bis auf den noch übrigen unendlich schmalen Streifen \(ABDE\) von der sich erweiternden Linie \(i\) überstrichen wird. Denn die Linien \(AB\) und \(DE\) können nicht in einander rücken, weil zwei nächstfolgende Lagen der erzeugenden Linie keinen Theil gemein haben sollen.

\Figs{\OneFig{MB2_540.15}{15}}
\Figs{\OneFig{MB2_540.16}{16}}
Lassen wir jetzt den Theil \(BCD\) der geschlossenen Linie \(AB\ldots FA\) die untere Grundform \(\beta\), soweit als thunlich, überstreichen. Es ergänzt sich dann dieser Theil zu der geschlossenen Linie \(BCDGHI\) dergestalt, dass von \(\beta\) der unendlich schmale Streifen \(BIGD\) und der unendlich schmale Ring, welcher von der Grenzlinie \(AFE\) des in \(\alpha\) schon überstrichenen Theiles der Fläche und von \(IHG\) eingefasst wird, noch übrig bleiben.

Nehmen wir endlich mehrerer Einfachheit willen an, dass, wie in \Go{or-fig-MB2_540.16}{Fig. 16}, die Puncte \(I\) und \(G\) den Puncten \(A\) und \(E\) unendlich nahe liegen, so verbinden sich die zwei Streifen \(ABDE\) in \(\alpha\) und \(BIGD\) in \(\beta\) zu einem zweiten Ringe; und der von der sich erweiternden Linie \(i\) noch übrig gelassene Theil der ganzen Fläche \(\alpha+\beta\) ist folglich ein System zweier an einander hängender unendlich schmaler Ringe, welches nur eine Linie --- die erweiterte \(i\) --- zur Grenzlinie hat.

Man kann sich einen solchen \emph{Doppelring} leicht zur Anschauung bringen, wenn man ein Blatt Papier in Form eines Kreuzes ausschneidet und hierauf (vergl. \Go{or-fig-MB2_541.17}{Fig. 17}) die Enden \(FH\) und \(F'H'\) des einen Paares einander gegenüberliegender Arme etwa oberhalb der anfänglichen Ebene des Kreuzes und die Enden \(BD\) und \(B'D'\) des anderen Paares unterhalb dieser Ebene mit einander vereinigt.

\Figs{\OneFig{MB2_541.17}{17}}
Es besitzt diese nur von einer Linie \(A\overline{BB'}I\overline{HH'}G\overline{D'D}E\overline{F'F}A\) begrenzte Fläche noch die merkwürdige Eigenschaft\Fn{In \(\mathrm{D}_{11}\) p. 77 findet sich hierzu folgende Bemerkung: »Nach einer mündlichen Mittheilung von \Sp{Gauss}. Wodurch G. zur Betrachtung dieser Fläche geführt worden ist, ist mir unbekannt.«}, dass man von irgend vier in ihrem Perimeter auf einander folgenden Puncten \(P\), \(Q\), \(R\), \(S\) den ersten mit dem dritten und den zweiten mit dem \NFolio{MB2}{542}vierten durch zwei Linien \(P\overline{TT'}R\) und \(Q\overline{UU'}S\) verbinden kann, welche in der Fläche selbst liegen und dennoch einander nicht schneiden, --- wie dies doch immer geschehen würde, wenn die Fläche eine Grundform der ersten Classe wäre.«

\SecKey{NI-s10}§. 10. \Sp{Zerlegung einer geschlossenen Fläche in Grundformen der ersten Classe}. [Preisarbeit §. 56.] »Bei einer geschlossenen Fläche ist, ausser ihrer Zerlegung in Grundformen der drei ersten Classen durch geschlossene Linien, von denen keine zwei einen Theil gemein haben, immer auch eine Zerlegung in Grundformen der ersten Classe allein möglich, nur dass dann jede Grundform an zwei oder mehrere der übrigen grenzt, und daher ihre Grenzlinie aus eben so vielen Theilen besteht, als sie mit anderen Grundformen der Fläche gemein hat\Fn{»Eine einzige Ausnahme hiervon macht eine geschlossene Fläche der ersten Classe, indem diese durch eine einzige geschlossene Linie in zwei Grundformen der ersten Classe getheilt werden kann.«}. Zwischen beiderlei Zerlegungen findet aber eine merkwürdige Beziehung statt. Nennen wir nämlich die Grundformen der ersten, zweiten, u. s. w. Classe der Kürze willen \Sp{Unionen}, \Sp{Binionen} u. s. w. und geben, wenn eine Fläche in Unionen oder Vielecke zerlegt wird, den einzelnen Theilen, in welche sich hierbei die Grenzlinien der Unionen zerlegen, den Namen \Sp{Kanten}, und den Puncten, in welchen zwei oder mehrere dieser Kanten zusammentreffen, den Namen \Sp{Ecken}, \emph{so ist bei einer in Unionen zerlegten Fläche der \(n^{\text{ten}}\) Classe der Unterschied zwischen der Zahl der Kanten und der Summe der Zahlen der Unionen und der Ecken \(=2n-4\)}, also eben so gross als bei Zerlegung derselben Fläche in Unionen, Binionen und Ternionen der Unterschied zwischen der Zahl der Unionen und der Ternionen war (Elementarverwandtschaft \Go{or-19-s18}{§. 18}).

Im Folgenden soll die von den Unionen, in welche eine Fläche zerlegt worden, gebildete Figur ein \Sp{Netz} heissen. Setzen wir daher noch die Zahlen der Unionen oder Flächentheile, der Ecken und der Kanten eines solchen Netzes resp. gleich \(u_1\), \(u_2\) und \(t\), so ist jetzt noch darzuthun, dass bei einem auf einer geschlossenen Fläche der \(n^{\text{ten}}\) Classe construirten Netze
\[\EqKey{or-eq-1997-alpha}t-u_1-u_2=2n-4 \tag{\(\alpha\)}\]
ist.

\Sp{Beweis}. 1) \emph{Eine \(n\)-ion, d. i. eine Grundform der \(n^{\text{ten}}\) Classe, lässt sich in zwei Unionen zerlegen, deren jede dieselben \(2n\) Puncte zu Ecken hat. Die Gesammtzahl der Kanten dieses Netzes ist \(=3n\), von denen \(n\) den beiden Unionen gemeinsam sind.}

Es wird hinreichen, uns dieses an einer Ternion \((abc)\) klar zu \NFolio{MB2}{543}machen; sie ist in \Go{or-fig-MB2_543.18}{Fig. 18} als eine von \(a\) umschlossene Fläche mit zwei von \(b\) und \(c\) begrenzten Oeffnungen dargestellt. Man nehme in jeder ihrer drei Grenzlinien zwei Puncte willkürlich an, in \(a\) die Puncte \(A\) und \(B\), in \(b\) die Puncte \(C\) und \(D\), in \(c\) die Puncte \(E\) und \(F\), und ziehe auf der Fläche von \(B\) bis \(C\), von \(D\) bis \(E\), von \(F\) bis \(A\) Linien. Hierdurch wird die Ternion in zwei Unionen zerlegt, deren jede den Ausdruck \(ABCDEF\), also den eines Sechsecks hat. Es wird nämlich jede der geschlossenen Linien \(a\), \(b\), \(c\) durch die zwei in ihr angenommenen Puncte in zwei Theile getheilt, von denen in der Figur der eine zur Linken, der andere zur Rechten liegt. Unter den Kanten \(AB\), \(CD\), \(EF\) des einen Sechsecks sind nun die zur Linken, und unter den ebenso ausgedrückten Kanten des anderen die zur Rechten fallenden Theile von \(a\), \(b\), \(c\) zu verstehen. Die Kanten \(BC\), \(DE\), \(FA\) hingegen sind beiden Sechsecken gemeinsam, und daher die Gesammtzahl aller Kanten gleich 9.

\Figs{\OneFig{MB2_543.18}{18}}
2) \emph{Eine geschlossene Fläche der \(n^{\text{ten}}\) Classe lässt sich in vier Unionen zerlegen, deren jede dieselben \(2n\) Puncte zu Ecken hat. Die \(8n\) Kanten dieser vier \(2n\)-Ecke sind aber zu zweien identisch, so dass das ganze Netz nur \(4n\) verschiedene Kanten hat.}

Denn sei wiederum \(n=3\), und bestehe die geschlossene Fläche aus den zwei Ternionen \((abc)\) und \((abc)\). Zur Vereinfachung denke man sich die drei Linien \(a\), \(b\), \(c\) in einer horizontalen Ebene begriffen und die eine Ternion oberhalb, die andere unterhalb dieser Ebene sich ausdehnend. Die obere Ternion zertheile man, wie vorhin, durch Ziehung der Linien \(BC\), \(DE\), \(FA\) auf ihrer Fläche in die zwei Sechsecke \(ABC\ldots F\) und \(ABC\ldots F\), von denen das eine zur Linken, das andere zur Rechten der Linien \(BC\), \(DE\), \(FA\) liegt. Man ziehe ferner auch auf der unteren Ternion drei Linien von \(B\) bis \(C\), von \(D\) bis \(E\) und von \(F\) bis \(A\) (vergl. \Go{or-fig-MB2_543.18}{Fig. 18}) und zerlege damit auch diese Ternion in zwei zur Linken und zur Rechten dieser Linien liegende Sechsecke \(ABC\ldots F\) und \(ABC\ldots F\). Hiermit ist aber, wie zu zeigen war, die Fläche der dritten Classe in vier Unionen zerlegt, deren jede, ein Sechseck, dieselben sechs Puncte zu Ecken hat, und von deren zwölf Kanten eine jede zwei Unionen immer zugleich zukommt.

3) \emph{Weil in dem somit construirten Netze \(u_1=4\), \(u_2=2n\) und \(t=4n\) ist, so geht bei diesem speciellen Netze die obige Gleichung \Go{or-eq-1997-alpha}{(\(\alpha\))} in Erfüllung.} Es ist aber leicht, hieraus weiter die allgemeine Gültigkeit derselben zu folgern.

\NFolio{MB2}{544}Betrachten wir deshalb zunächst ein Netz, welches durch Zerlegung einer Union \((a)\) selbst in zwei oder mehrere Unionen entstanden ist\Fn{Eine gewisse Ergänzung finden die Entwickelungen des Textes in einer Mittheilung von R. \Sp{Baltzer} in den Berichten der K. Sächs. Ges. d. Wissenschaften vom 12. Januar 1885: \emph{Eine Erinnerung an Möbius und seinen Freund Weiske.} Es werden dort solche Theile einer Union, von denen sich jeder mit jedem in einer Linie (nicht bloss in einem Puncte) berührt, als spatia confinia bezeichnet, und der Satz aufgestellt und bewiesen: \emph{Fünf spatia confinia sind unmöglich.} R.}, und setzen den Werth, welchen für dasselbe die Zahl \(t-u_1-u_2\) hat, \(=v\). Ein solches Netz bildet sich, wenn man zwei oder mehrere Unionen nach und nach dergestalt an einander setzt, dass jedesmal die neu angesetzte Union entweder eine oder mehrere nächstfolgende Kanten mit dem Perimeter \(p\), welcher die bereits an einander gesetzten Unionen umschliesst, gemein hat. Durch keinen dergleichen neuen Ansatz wird aber die Zahl \(v\) geändert, weil dadurch \(u_1\) in \(u_1+1\), \(t\) in \(t+m\) und \(u_2\) in \(u_2+m-1\) übergeht, wo \(m\) die Anzahl der Kanten bezeichnet, welche die neue Union mit dem Perimeter \(p\) nicht gemein hat. Die Zahl \(v\) wird daher immer \(=-1\) bleiben, weil für eine einfache Union \(u_1=1\) und \(u_2=t\) ist. Wir schliessen hieraus umgekehrt, dass, wenn in einem durch Zerlegung einer Union \((a)\) gebildeten Netze alle innerhalb des Perimeters \(a\) der Union gezogenen Netzlinien entfernt werden, und somit das Netz auf \((a)\) selbst reducirt wird, die Zahl \(v\) unverändert (\(=-1\)) bleibt, und dass daher, wenn das von \(a\) umschlossene Netz der Theil eines grösseren Netzes ist, dessen übriger Theil daher an \(a\) von aussen grenzt, der Werth von \(v\) für dieses grössere Netz durch Weglassung seiner innerhalb \(a\) fallenden Kanten und Ecken nicht geändert wird.

4) Seien auf einer geschlossenen Fläche zwei verschiedene Netze \(R\) und \(R'\) construirt worden. Diese bilden in Vereinigung ein drittes Netz, welches \(R''\) heisse. Die durch die Zahlen der Unionen, Ecken und Kanten eines Netzes bestimmte Zahl \(v\) habe für diese drei Netze die Werthe \(w\), \(w'\), \(w''\). Da nun \(R''\) aus \(R\) und \(R'\) zusammengesetzt ist, so entsteht rückwärts \(R\) aus \(R''\), wenn man in jeder Union von \(R\) alle die in sie fallenden und sie zu einem Netze für sich machenden Linien von \(R'\) weglässt, und es ist daher nach dem vorigen Satze \(w''=w\). Und gleicherweise erhellt, dass \(w''=w'\) ist, wenn man in jeder Union von \(R'\) alle von \(R\) herrührenden Linien wegnimmt und dadurch \(R''\) in \(R\Sic{140}\) übergehen lässt. Folglich ist \(w=w'\), d. h. \emph{für je zwei auf einer und derselben geschlossenen Fläche verzeichnete Netze hat die Zahl \(v\) einen und denselben Werth.}

5) Für das in 2) auf einer Fläche der \(n^{\text{ten}}\) Classe construirte \NFolio{MB2}{545}specielle Netz war aber \(v=2n-4\). Mithin muss auch für jedes andere Netz dieser Fläche, wenn es \(u_1\) Unionen, \(u_2\) Ecken und \(t\) Kanten hat,
\[v=t-u_1-u_2=2n-4\]
sein. Q. E. D.«

\SecKey{NI-s11}§. 11. \Sp{Bestimmung der Classenzahl einer geschlossenen Fläche}. [Preisarbeit §. 57.] »Es bietet diese Gleichung zugleich ein sehr einfaches Mittel dar, um von einer geschlossenen Fläche die Classenzahl \(n\) zu finden. Man zerlege nämlich die Fläche in Unionen, und wenn \(u_1\) die Zahl derselben ist, und das von ihnen gebildete Netz \(u_2\) Ecken und \(t\) Kanten hat, so ist
\[n=\frac{1}{2}(t-u_1-u_2)+2,\]
oder, wie man auch sagen kann: die Fläche gehört zur ersten, zweiten, dritten, vierten, u. s. w. Classe, jenachdem \(u_1+u_2=t+2\), oder \(=t\), oder \(=t-2\), oder \(=t-4\), u. s. w. ist.

Uebrigens ist hier sowohl, als bei Zerlegung einer geschlossenen Fläche in Unionen überhaupt, das Wort Vieleck statt Union im allgemeinsten Sinne zu nehmen, nämlich ein \(m\)-Eck als eine geschlossene Linie, welche durch \(m\) Puncte, Ecken genannt, in \(m\) Theile, welche Kanten heissen, getheilt wird. Dabei kann \(m\) nicht nur \(=\ldots\), \(4\), \(3\), sondern auch \(=2\) oder \(1\), und, bei Theilung einer Fläche der ersten Classe durch eine geschlossene Linie, selbst \(=0\) sein. Ein Zweieck besteht aus zwei verschiedenen, von einem gemeinsamen Puncte ausgehenden und in einem gemeinsamen Puncte endigenden Linien. Eine Linie, deren Endpunct mit ihrem Anfangspuncte zusammenfällt, bildet ein Eineck. Ein Nulleck endlich wird eine geschlossene Linie überhaupt sein, bei der man sich keinen ihrer Puncte als Anfangs- oder Endpunct denkt; auch kann eine solche Linie nicht eine Kante genannt werden, da eine Kante stets zwei, wenn auch zusammenfallende, Endpuncte hat. Es stimmt damit, wie gehörig, auch die Formel für \(n\) überein. Denn wird durch eine solche Linie eine geschlossene Fläche in zwei Unionen getheilt, so ist \(u_1=2\), \(u_2=0\), \(t=0\), und folglich \(n=1\).

Um noch ein Beispiel der allgemeinen Anwendbarkeit jener Formel zu geben, wollen wir auf einer geschlossenen Fläche zwei Einecke mit einer gemeinschaftlichen Ecke construiren. Hierdurch wird die Fläche in drei Theile zerlegt, und wenn jeder dieser Theile eine Union, also die Fläche von der ersten Classe ist, so hat man \(u_1=3\), \(u_2=1\), \(t=2\); woraus nach der Formel \(n=1\) folgt.

Weil endlich jede Grundform in elementarer Verwandtschaft zu \NFolio{MB2}{546}einer ebenen Fläche steht und daher, gleich einer solchen, zwei verschiedene Seiten hat, so muss auch jede in zwei Grundformen zerlegbare geschlossene Fläche zwei Seiten haben.

\emph{Eine einseitige geschlossene Fläche lässt sich daher nicht in zwei Grundformen zerlegen und kann folglich auch nicht unter den jetzt nach Classen geordneten geschlossenen Flächen begriffen sein.}«

\SecKey{NI-s12}§. 12. \Sp{Die erweiterte Euler'sche Gleichung}. [Preisarbeit §. 58.] »Die Oberfläche eines Polyëders ist eine geschlossene Fläche und muss daher --- mit Ausnahme der einseitigen Polyëderflächen --- stets in zwei Grundformen zerlegt werden können, deren jede entweder von der ersten, oder der zweiten, u. s. w. Classe ist, d. h. von einer, oder von zwei, u. s. w. geschlossenen Linien begrenzt wird. Und so wie hiernach geschlossene Flächen im Allgemeinen classificirt wurden, \emph{so wollen wir jetzt ein Polyëder zur \(n^{\text{ten}}\) Classe rechnen, wenn dessen Oberfläche in zwei Grundformen der \(n^{\text{ten}}\) Classe zerlegbar ist.}

Weil aber jede Fläche eines Polyëders ein ebenes Vieleck, also eine Union ist, so können wir die Classenzahl \(n\) eines Polyëders auch geradezu durch die Formel des vorigen §., also durch die Formel
\[F+E=K-2n+4\tag{\(\beta\)}\]
finden, wenn man, wie es bei einem Polyëder üblich ist, die Zahlen seiner Flächen, Ecken und Kanten mit \(F\), \(E\) und \(K\) bezeichnet.

Uebrigens steht diese für die Polyëdrometrie so wichtige Formel in engem Zusammenhange mit dem von Herrn \emph{Reech} für Polyëder erster Classe gefundenen und in \Go{or-19-s20}{§. 20} der Theorie der elementaren Verwandtschaft auch auf höhere Classen ausgedehnten Theorem und kann mittelst desselben, wenn auch nicht für alle Polyëder überhaupt, doch für solche, deren Form gewissen Bedingungen genügt, sehr einfach bewiesen werden.

Sei nämlich diese Form von der Beschaffenheit, dass ein Punct \(O\) dergestalt angenommen werden kann, dass die Fusspuncte \(M\), \(M'\), \(M''\), \(\ldots\) der von \(O\) auf die Flächen des Polyëders gefällten Perpendikel in den Flächen selbst, nicht in deren Erweiterungen liegen, und dass ebenso \(N\), \(N'\), \(N''\), \(\ldots\) die Fusspuncte der Perpendikel von \(O\) auf die Kanten selbst, und nicht auf die Verlängerungen derselben sind, --- eine Voraussetzung, die wenigstens keinen inneren Widerspruch hat, da sie bei jedem regulären Polyëder erfüllt wird, wenn man den Mittelpunct desselben zum Puncte \(O\) wählt.

Es leuchtet nun ein, dass bei dieser Figur unter allen von \(O\) bis an die Oberfläche des Polyëders gezogenen Radien die nach seinen Ecken gehenden, und diese allein, Maxima, dagegen die \NFolio{MB2}{547}Radien \(OM\), \(OM'\), \(OM''\), \(\ldots\), und ausser ihnen keine anderen, Minima sind. Ist ferner \(a\) eine Kante des Polyëders und \(N\) der Fusspunct des von \(O\) auf \(a\) gefällten Perpendikels, so ist \(ON\) unter allen von \(O\) bis \(a\) gezogenen Radien ein Minimum, ein Maximum dagegen unter den Radien aller Puncte der gebrochenen Linie, in welcher das System der zwei in \(a\) an einander grenzenden Polyëderflächen von einer durch \(O\) gelegten und auf \(a\) rechtwinkligen Ebene geschnitten wird.

Die nach \Go{or-19-s20}{§. 20} der Elementarverwandtschaft bei einer geschlossenen Fläche überhaupt bestehende Relation zwischen den Zahlen von Radien, welche, von \(O\) aus an die Fläche gezogen, theils Maxima, theils Minima, u. s. w. sind, muss daher auch bei einem Polyëder von der gedachten Beschaffenheit statthaben, wenn man für die Zahlen der verschiedenen Arten von Radien die Zahlen der Ecken, Flächen und Kanten des Polyëders substituirt.«

\SecKey{NI-s13}§. 13. \Sp{Zerlegung eines Polyëders in Unionen und Ternionen}. [Preisarbeit §. 59.] »Noch folgt aus der Gleichung \((\beta)\) des vorigen §. in Verbindung mit der Gleichung \((A)\) in \Go{or-19-s18}{§. 18} der Elementarverwandtschaft die mir bemerkenswerth scheinende Relation
\[t-u=K-F-E.\]
\emph{Sie drückt aus, dass, wenn man die Oberfläche eines Polyëders von irgend welcher Classe durch geschlossene Linien, von denen keine zwei einen Theil mit einander gemein haben, in Grundformen der drei ersten Classen zerlegt, die Zahl der Ternionen weniger der Zahl der Unionen gleich der Kantenzahl weniger der Summe der Zahlen der Flächen und Ecken des Polyëders ist.}

Man kann diese Relation dadurch noch vereinfachen, dass man die hierbei stets willkürliche Zahl \(u\) von Unionen entweder \(=F+E\), oder \(=E\), oder \(=F\) macht, als wodurch \(t\) resp. \(=K\), \(=K-F\), \(=K-E\) wird.

Wird daher auf der Oberfläche eines Polyëders um jede Ecke und in jeder einzelnen Fläche desselben eine Union verzeichnet, so kann man den noch übrigen Theil der Oberfläche in so viel Ternionen, als das Polyëder Kanten hat, zerlegen.

Construirt man aber bloss um jede Ecke (bloss in jeder Fläche) eine Union, so ist die Zahl der Ternionen, in welche sich der übrige Theil der Oberfläche zerlegen lässt, der Zahl der Kanten weniger der Zahl der Flächen (Ecken) gleich. Beschreibt man z. B. auf der Oberfläche eines Tetraëders vier Unionen \((a)\), \((b)\), \((c)\), \((d)\) um dessen vier Ecken und vier Unionen \((a')\), \((b')\), \((c')\), \((d')\) in den diesen Ecken resp. gegenüberliegenden Flächen, so kann man, weil das \NFolio{MB2}{548}Tetraëder sechs Kanten hat, den noch übrigen Theil seiner Oberfläche in die sechs Ternionen
\[(abp),\quad (pcq),\quad (qd'r),\quad (rds),\quad (sc't),\quad (tb'a')\]
zerlegen, wo \(p\) eine Linie ausdrückt, welche die zwei Unionen \((a)\) und \((b)\) allein umschliesst; \(q\) eine Linie, welche die Linie \(p\) und ausserdem bloss die Union \((c)\) umschliesst; u. s. w.

Werden aber nur vier Unionen, etwa \((a)\), \(\ldots\), \((d)\) auf der Tetraëderfläche beschrieben, so zerlegt sich der übrige Theil der Fläche in \((6-4)\) d. i. in zwei Ternionen \((abp)\) und \((pcd)\).«

\SecKey{NI-s14}§. 14. [Preisarbeit §. 60.] »Hinsichtlich der verschiedenen Grundformen, zu denen sich die Flächen eines Polyëders zusammensetzen lassen, mag noch bemerkt werden, dass, so wie jede einzelne Polyëderfläche eine Union, auch zwei oder mehrere dieser Flächen in ihrer Zusammensetzung eine Union bilden, dafern nur der Perimeter jedes neu hinzukommenden Vielecks mit dem Perimeter, welcher die bereits zusammengesetzten Vielecke umschliesst, eine oder mehrere nächstfolgende Kanten gemein hat.

\emph{Können die Flächen eines Polyëders bis auf eine zu einer Union vereinigt werden, so ist der Perimeter dieser Union einerlei mit dem Perimeter der noch übrigen Fläche und das Polyëder gehört zur ersten Classe, ist ein Euler'sches.}

Werden von einer aus hinreichend vielen Vielecken zusammengesetzten Union ein, zwei oder mehrere Vielecke weggenommen, welche eine Union für sich bilden und keine Kante mit dem Perimeter der ersteren Union gemein haben, so bleibt eine Binion, d. i. eine von zwei Perimetern begrenzte Grundform, zurück. Auf gleiche Art und unter derselben Bedingung entsteht aus einer Binion durch abermalige Wegnahme einer Union eine Ternion; u. s. w. --- So verwandelt sich z. B. die aus dem Dreiecke \(CBA\) und den drei Vierecken \(BCFE\), \(CADF\), \(ABED\) zusammengesetzte Union nach Wegnahme des Dreiecks \(CBA\) in die von den Perimetern \(ABC\) und \(FED\) begrenzte Binion. Ebenso ist die aus dem Viereck \(ABED\) und den zwei Dreiecken \(ACD\) und \(BCE\) zusammengesetzte Grundform eine von \(ABC\) und \(DEC\) begrenzte Binion, weil sie entsteht, wenn man von der Union \(CDE\) das Dreieck \(ABC\) wegnimmt, welches ein Theil der Union ist, und dessen Perimeter mit dem der Union keinen Theil gemein hat. Es kann jedoch diese von \(ABC\) und \(DEC\) begrenzte Binion, wenn man will, auch als eine Union betrachtet werden, deren Perimeter \(ABCEDCA\) ist.

Jede aus ebenen Vielecken zusammengesetze\Sic{141} Union hat nur \NFolio{MB2}{549}einen Perimeter. \emph{Aber nicht umgekehrt ist jede von ebenen Vielecken gebildete Fläche, welche nur einen Perimeter hat, eine Union}, z. B. nicht die Oberfläche eines Polyëders der zweiten Classe, wenn von dieser eine ihrer Grenzflächen weggenommen wird, indem sonst die Oberfläche dieses Polyëders in zwei Unionen zerlegbar sein würde.

Eben so wenig ist das Fünfeck \(ACEBD\) (Polyëdertheorie \Go{or-20-s8}{§. 8}), welches die von den fünf Dreiecken \(ABC\), \(BCD\), \(\ldots\), \(EAB\) gebildete einseitige Fläche umschliesst, eine Union, so wie auch das von diesen Dreiecken und den fünf Dreiecken der Reihe \((S)\) ebendaselbst umgrenzte Polyëder nicht unter die Zahl der jetzt nach Classen geordneten gehören kann. Auch sind in der That bei diesem nur einseitigen Polyëder die Zahlen \(F\), \(E\), \(K=10\), \(6\), \(15\), woraus \(n=\frac{3}{2}\) folgen würde, während bei einem zweiseitigen Polyëder die Zahl \(n\) stets eine positive ganze Zahl, und daher die Summe seiner Flächen, Ecken und Kanten stets eine gerade Zahl ist.

Man wird folglich immer mit Sicherheit schliessen können, dass ein Polyëder, bei welchem diese Summe ungerade ist, eine nur einseitige Oberfläche hat. Indessen gilt dieser Schluss nicht umgekehrt, da bei dem gleichfalls nur einseitigen Polyëder in \Go{or-NI-s2}{§. 2} dieselbe Summe \(=16+8+24\), also gerade war.«

\SecKey{NI-s15}§. 15. \Sp{Anderer Beweis für die erweiterte Euler'sche Gleichung}. Die im Vorhergehenden erwähnte Methode der Umformung einer Union in eine Binion, Ternion, u. s. w. gestattet mit Hülfe des Satzes, dass jedes Polyëder \(n^{\text{ter}}\) Classe in zwei Grundformen der \(n^{\text{ten}}\) Classe mit denselben Grenzen zerlegt, also auch aus zwei solchen zusammengesetzt werden kann, einen directen Nachweis der zwischen den Ecken-, Flächen- und Kantenzahlen eines Polyëders \(n^{\text{ter}}\) Classe bestehenden Relation, der dem in \Go{or-NI-s4}{§. 4} für Euler'sche Trigonalpolyëder geführten entspricht:

[\(\mathrm{D}_9\) p. 229.] »Wenn man nach den Vorschriften des \Go{or-NI-s3}{§. 3} die Flächen eines Polyëders an einander setzt, so sei der Perimeter der Fläche, welche entsteht, wenn an ein Dreieck nach und nach \(p\) Dreiecke erster Art und \(q\) Dreiecke zweiter Art hinzugefügt werden, ein \(m\)-Eck. Bezeichnet man die Eckenzahl dieser Fläche mit \(e\), ihre Flächenzahl mit \(f\), so ist
\[m=3+p-q,\quad e=3+p,\quad f=1+p+q,\]
folglich
\[e-m=q,\quad f-e=q-2,\quad 2e-f=m+2,\]
wobei in \(e\) die \(m\) Ecken des \(m\)-Ecks mit inbegriffen sind.

Es ist diese Fläche, welche man \(\varphi\) nenne, eine Union. Eine \NFolio{MB2}{550}Binion \(\chi\) wird erhalten, wenn man von \(\varphi\) eine Fläche \(\varphi'\), bestehend aus an einander grenzenden Dreiecken von \(\varphi\), welche nicht an den Perimeter von \(\varphi\) stossen, weglässt. Der Perimeter von \(\varphi'\) sei ein \(m'\)-Eck, die Flächen- und die Eckenzahlen von \(\varphi'\) seien \(f'\) und \(e'\); so hat man, weil \(\varphi'\) gleichfalls eine Grundform der ersten Classe ist,
\[2e'-f'=m'+2,\]
folglich
\[2(e-e')-(f-f')=m-m'.\]
Hierin ist \(f-f'\) die Zahl der Dreiecke, aus denen \(\chi\) zusammengesetzt ist, \(=F\); ferner
\[e-e'=E+m,\]
wo \(E\) die Anzahl der zwischen \(m\) und \(m'\) enthaltenen Ecken bedeutet. Damit wird
\[F-2E=m+m'.\]

Ebenso kann man die entsprechende Formel für eine Ternion ableiten. Bedeute \(\varphi=(m,e,f)\), dass \(\varphi\) eine Grundform der ersten Classe ist, welche ein \(m\)-Eck zum Perimeter hat, aus \(f\) Dreiecken zusammengesetzt ist und \(e\) Ecken hat. Analoges mögen die Formeln \(\varphi'=(m',e',f')\) und \(\varphi''=(m'',e'',f'')\) bedeuten. Sind nun \(\varphi'\) und \(\varphi''\) Theile von \(\varphi\), deren Perimeter weder an einander, noch an den Perimeter von \(\varphi\) stossen, so bleibt nach Wegnahme der Flächen \(\varphi'\) und \(\varphi''\) von \(\varphi\) eine Grundform \(\psi\) der dritten Classe zurück. Die Anzahl der Dreiecke, welche in \(\psi\) enthalten sind, ist daher
\[f-f'-f''=F,\]
die Anzahl der Ecken von \(\psi\), welche nicht zugleich in den drei Perimetern von \(\psi\) liegen,
\[e-e'-e''-m=E.\]
Nun hat man:
\[\begin{aligned}2e-f&=m+2,\\2e'-f'&=m'+2,\\2e''-f''&=m''+2.\end{aligned}\]
Daraus folgt
\[2(e-e'-e'')-(f-f'-f'')=m-m'-m''-2,\]
d. i.
\[2(E+m)-F=m-m'-m''-2\]
oder
\[F-2E=m+m'+m''+2.\]
Ueberhaupt wird für eine Grundform der \(n^{\text{ten}}\) Classe
\[F-2E=M+2(n-2).\] \NFolio{MB2}{551}Hierin ist \(M\) die Anzahl der in ihren \(n\) Perimetern liegenden Ecken, also
\[M=m+m'+m''+\ldots,\]
\(E\) die Anzahl ihrer übrigen Ecken, \(F\) die Anzahl ihrer Dreiecke.

Zwei Grundformen der \(n^{\text{ten}}\) Classe bilden nun, wenn die \(n\) Perimeter der einen mit den \(n\) Perimetern der anderen zusammenfallen, ein Polyëder \(n^{\text{ter}}\) Classe. Besteht die eine Grundform aus \(F_1\), die andere aus \(F_2\) Dreiecken; ist bei der einen \(E_1\) und bei der anderen \(E_2\) die Anzahl ihrer ausserhalb der Perimeter liegenden Ecken, und hat \(M\) die vorige Bedeutung für die eine und folglich auch für die andere Grundform, so ist
\[\begin{aligned}F_1-2E_1-M&=2(n-2),\\F_2-2E_2-M&=2(n-2),\end{aligned}\]
und daher
\[F_1+F_2-2(E_1+E_2+M)=4(n-2).\]
Hierin ist \(F_1+F_2\) die Anzahl \(F\) aller Dreiecke des Polyëders, \(E_1+E_2+M\) die Zahl \(E\) aller Ecken desselben; folglich kann man die letzte Gleichung auch schreiben:
\[F-2E=4(n-2).\text{«}\]

Bringt man aber dieselbe in die Form
\[3F-2F-2E=4(n-2),\]
so geht sie zufolge der für Trigonalpolyëder geltenden Gleichung \(3F=2K\), worin \(K\) die Anzahl aller Kanten des Polyëders bedeutet, in die gesuchte Relation
\[F+E=K-2(n-2)\]
über.

\SecKey{NI-s16}§. 16. \Sp{Beispiele von Polyëdern zweiter Classe}. [Preisarbeit §. 61.] »1) Seien mit den Seiten des Dreiecks \(ABC\) (vergl. \Go{or-fig-MB2_551.19}{Fig. 19}) die Seiten der Dreiecke \(FGH\) und \(LMN\) parallel, nämlich \(FG\) und \(LM\) mit \(AB\); \(GH\) und \(MN\) mit \(BC\); u. s. w. Hiernach sind \(ABGF\), \(BCHG\), \(CAFH\) drei ebene Vierecke, welche eine von den zwei Dreiecken \(ABC\) und \(FGH\) begrenzte Binion bilden. Ebenso wird von den drei Vierecken \(FGML\), \(GHNM\), \(HFLN\) eine zweite Binion mit den Grenzlinien \(FGH\) und \(LMN\), und von den drei Vierecken \(MBAL\), \(CBMN\), \(ACNL\) eine dritte mit den Grenzen \(LMN\) und \(ABC\) gebildet. Von diesen drei Binionen setzen \NFolio{MB2}{552}sich aber je zwei, z. B. die erste und die zweite, weil sie eine gemeinsame Grenzlinie \(FGH\) haben, zu einer neuen zusammen, welche dieselben zwei Grenzlinien, wie die dritte, hat und daher mit dieser dritten die Oberfläche eines Polyëders der zweiten Classe ausmacht, eines Polyëders, welches hiernach 9 Flächen, 9 Ecken und 18 Kanten hat und damit der für die zweite Classe geltenden Gleichung
\[F+E=K,\]
wie gehörig, Genüge thut.

\Figs{\OneFig{MB2_551.19}{19}}
Mag nur noch bemerkt werden, dass diese Polyëderfläche ebenso, wie von je zweien der drei Dreiecke \(ABC\), \(FGH\), \(LMN\), auch von je zweien der drei Dreiecke \(AFL\), \(BGM\), \(CHN\) in zwei Binionen getheilt wird.

2) Suchen wir ferner das \Sp{einfachste Trigonalpolyëder der zweiten Classe} zu construiren. Zu dem Ende wollen wir uns eine hinreichende Zahl von Puncten \(A\), \(B\), \(C\), \(\ldots\) in cyklischer Folge denken und je vier cyklisch nächstfolgende derselben als die Ecken eines Tetraëders betrachten. Wir erhalten somit eine cyklische Reihe von eben so viel Tetraëdern als Puncten, von denen je zwei nächstfolgende eine Fläche gemein haben, und deren übrige Flächen das verlangte Trigonalpolyëder begrenzen werden.

Eine Reihe von fünf Puncten genügt hierzu noch nicht. Denn jede Fläche eines jeden der fünf Tetraëder
\[ABCD,\quad BCDE,\quad CDEA,\quad DEAB,\quad EABC\]
ist die Fläche eines der jedesmal vier übrigen, und es bleiben daher keine Flächen zur Begrenzung des Polyëders übrig.

Auch sechs Puncte reichen noch nicht aus. Denn diejenigen Flächen der sechs Tetraëder
\[ABCD,\quad BCDE,\quad CDEF,\quad DEFA,\quad EFAB,\quad FABC,\]
in denen keine zwei der letzteren an einander grenzen, und welche daher die Flächen des Polyëders sein würden, sind:
\[\begin{array}{llllll}ABD,&DCA,&BCE,&EDB,&CDF,&FEC,\\DEA,&AFD,&EFB,&BAE,&FAC,&CBF.\end{array}\]
Hiernach aber würde jede der drei Kanten \(AD\), \(BE\), \(CF\) vier Flächen zugleich angehören.

Erst mit einer Reihe von \Sp{sieben} Puncten lässt sich ein Polyëder von der gewünschten Art construiren. Denn das aus den sieben Tetraëdern
\[\begin{gathered}ABCD,\quad BCDE,\quad CDEF,\quad DEFG,\\EFGA,\quad FGAB,\quad GABC\end{gathered}\] \NFolio{MB2}{553}zusammengesetzte Polyëder wird von den 14 Dreiecken
\[\begin{array}{lllllll}ABD,&DCA,&BCE,&EDB,&CDF,&FEC,&DEG,\\GFD,&EFA,&AGE,&FGB,&BAF,&GAC,&CBG\end{array}\]
begrenzt, von deren jedem eine jede Seite die Seite eines und nur eines der jedesmal übrigen ist. Nächstdem sind diese Dreiecke nach dem Kantengesetze geschrieben, woraus wir ersehen, dass die aus ihnen zusammengesetzte Polyëderfläche eine zweiseitige ist und folglich einer gewissen Classe angehören muss. Diese Klasse ist aber die zweite, weil \(F=14\), \(E=7\) und \(K\), als die Kantenzahl eines Trigonalpolyëders, \(=\frac{3}{2}F=21\), folglich, wie vorhin,
\[F+E=K\]
ist\Fn{Dieses und das folgende Polyëder zweiter Classe, desgleichen dasjenige einseitige Trigonalpolyëder, dessen Construction Möbius in \Go{or-20-s8}{§. 8} der Polyëdertheorie (vergl. p. 482 des vorliegenden Bandes) gezeigt hat, und das ihm polar entsprechende sind von mir modellirt, und die Modelle der Sammlung des mathematischen Instituts der Universität Leipzig einverleibt worden. (Vergl. meine Note \emph{Zu Möbius' Polyëdertheorie} in den Berichten der K. sächs. Ges. d. Wissensch. vom 2. März 1885.) R.}.

Dasselbe ergibt sich auch noch durch die Zerlegung des Polyëders in zwei Grundformen. Denn von den 14 Dreiecken bilden die sechs, welche den Punct \(A\) (vergl. \Go{or-fig-MB2_553.20}{Fig. 20}) zur Ecke haben, eine von dem Sechsecke \(BDCGEF\) begrenzte Union\Fn{Die \Go{or-fig-MB2_553.20}{Fig. 20} und \Go{or-fig-MB2_553.21}{21}, sowie die folgenden Figuren, sind als schematische Abbildungen aufzufassen, bei denen nur der Zusammenhang der Flächen, nicht die Massverhältnisse derselben zur Darstellung gekommen sind.}, die sich durch den Zusatz der Dreiecke \(EDB\) und \(DEG\) in eine Binion mit den Grenzen \(BEF\) und \(DCG\) verwandelt. Auf eine Binion mit denselben zwei Grenzen reduciren sich aber (vergl. \Go{or-fig-MB2_553.21}{Fig. 21}) auch die \NFolio{MB2}{554}noch übrigen sechs Dreiecke \(BCE\), \(FEC\), \(CDF\), \(GFD\), \(FGB\), \(CBG\); folglich u. s. w.

\Figs{\OneFig{MB2_553.20}{20}}
\Figs{\OneFig{MB2_553.21}{21}}
3) Bei dieser Gelegenheit gestatte ich mir noch die Construction eines ebenfalls zur zweiten Classe gehörigen Trigonalpolyëders zu zeigen, welches 12 Ecken, 24 Flächen und 36 Kanten besitzt und welches für Tonkünstler einiges Interesse hat, indem man seine Ecken den zwölf Tönen der chromatischen Tonleiter, seine Flächen den zwölf Dur- und zwölf Mollaccorden und seine Kanten den in diesen Accorden liegenden Intervallen einer grossen Terz, einer kleinen Terz und einer reinen Quinte entsprechend setzen kann\Fn{In der Preisarbeit trägt dieses Polyëder deshalb den Namen »\emph{Polyèdre des accords musicaux}«.}.

Nachstehendes Schema, in welchem \(C\), \(D\), \(E\), \(F\), \(G\), \(A\), \(H\) die Töne der Durtonleiter von \(C\), und \(C^{\sharp}\), \(D^{\sharp}\), \(F^{\sharp}\), \(G^{\sharp}\), \(B\) die zwischen \(C\) und \(D\), zwischen \(D\) und \(E\), zwischen \(F\) und \(G\), zwischen \(G\) und \(A\), zwischen \(A\) und \(H\) fallenden halben Töne bezeichnen, wird dieses deutlich machen:
\[\begin{array}{cccccccc}&C&&E&&G^{\sharp}&&C\\D^{\sharp}&&G&&H&&D^{\sharp}&\\&B&&D&&F^{\sharp}&&B\\C^{\sharp}&&F&&A&&C^{\sharp}&\\&G^{\sharp}&&C&&E&&G^{\sharp}\end{array}\]
Die vier Töne jeder der fünf Horizontalreihen dieses Schemas, wie \(C\), \(E\), \(G^{\sharp}\), \(C\) (oder vielmehr die nächsthöhere Octave des letzteren \(C\)), schreiten in grossen Terzen fort; die Töne der schrägen Reihe \(E\), \(G\), \(B\), \(C^{\sharp}\) und der ihr parallelen Reihen in kleinen Terzen; die Töne der schrägen Reihe \(C\), \(G\), \(D\), \(A\), \(E\) und der ihr parallelen Reihen in Quinten. Je drei in einem Dreieck einander zunächst stehende Töne bilden daher einen Accord, und zwar einen Duraccord, wenn die Spitze des Dreiecks nach unten liegt, wie \(CEG\), \(EG^{\sharp}H\), \(GHD\), u. s. w.; einen Mollaccord aber, wenn die Spitze nach oben gerichtet ist, wie \(CD^{\sharp}G\), \(EGH\), \(GBD\), u. s. w.

Alle diese Dreiecke lassen sich aber nach der Verbindung, in welcher sie zufolge des Schemas mit einander stehen, zu einem Polyëder der zweiten Classe zusammensetzen. Denn erstens bilden (vgl. \Go{or-fig-MB2_554.22}{Fig. 22}) die sechs Dreiecke zwischen je zwei nächstfolgenden Horizontalreihen eine Binion, z. B. die sechs Dreiecke \(CD^{\sharp}G\), \(CEG\), \NFolio{MB2}{555}\(EGH\), \(EG^{\sharp}H\), \(G^{\sharp}HD^{\sharp}\), \(G^{\sharp}CD^{\sharp}\) zwischen den zwei ersten dieser Reihen eine Binion, deren zwei Grenzlinien die Dreiecke \(CEG^{\sharp}\) und \(D^{\sharp}GH\) sind. Ebenso wird die Binion der zwischen der zweiten und der dritten Horizontalreihe enthaltenen sechs Dreiecke von den zwei Dreiecken \(D^{\sharp}GH\) und \(BDF^{\sharp}\) begrenzt und hat daher mit der vorigen Binion die Grenzlinie \(D^{\sharp}GH\) gemein. Gleicherweise haben diese zweite Binion und die nächstfolgende dritte, die dritte und die vierte, die vierte und wiederum die erste resp. die Dreiecke \(BDF^{\sharp}\), \(C^{\sharp}FA\), \(G^{\sharp}CE\) zu gemeinsamen Grenzlinien. Sämmtliche vier Binionen bilden daher zufolge der Formel
\[(ab)+(bc)+(cd)+(da)=(ab)+(ba)\]
ein ringförmiges Polyëder, d. i. ein Polyëder der zweiten Classe.

\Figs{\OneFig{MB2_554.22}{22}}
Uebrigens kann man dieses Polyëder auch als ein System von vier trigonalen, obwohl nicht regulären Oktaëdern betrachten, von denen jedes zwei seiner Flächen, welche einander gegenüberliegen, mit zweien der jedesmal drei übrigen gemein hat. Es erhellt dieses sogleich daraus, dass jede der obigen vier Binionen durch den Zusatz der zwei Dreiecksflächen, welche die zwei Grenzlinien der Binion ausfüllen, ein Oktaëder wird, bei welchem die zwei zugesetzten Flächen einander gegenüberliegen.«

\SecKey{NI-s17}§. 17. [Preisarbeit §. 62.] »Um auch ein \Sp{Beispiel eines Polyëders einer höheren Classe, als der zweiten}, zu geben, will ich eines der vier regulären, aber aussergewöhnlichen Polyëder in Untersuchung nehmen, welche \emph{Poinsot} den fünf regulären Polyëdern des Euclides hinzugefügt hat. Zwei dieser vier neuen Polyëder, das erste und das dritte nach der Ordnung, in welcher sie von Poinsot in seinem \emph{Mémoire sur les polygones et les polyèdres} (\emph{Journal de l'école polytechnique, Cahier X}) aufgeführt sind, haben dieselbe Structur, wie resp. das Ikosaëder und das Dodekaëder des Euclides, und gehören daher gleich letzteren zur ersten Classe. Von ganz anderer, jedoch unter sich gleicher Structur sind das zweite und das vierte, indem jedes derselben von 12 regulären Fünfecken, das zweite von 12 gewöhnlichen, das vierte von 12 sternförmigen, umschlossen ist, welche in 12 Ecken, und zwar zu je 5 in einer, zusammenstossen. Jedes dieser zwei Polyëder hat daher ebenso, wie jedes der beiden ersteren, \(\frac{5.12}{2}=30\) Kanten und gehört mithin zur \([\frac{1}{2}(30-12-12)+2]^{\text{ten}}\) \(=\) fünften Classe.

Von diesen zwei Polyëdern, welche Dodekaëder sind, wird das von 12 gewöhnlichen Fünfecken begrenzte mit Hülfe eines Ikosaëders \NFolio{MB2}{556}des Euclides construirt, indem man die einer Ecke desselben zunächst liegenden fünf Ecken in ihrer Aufeinanderfolge zu den Ecken eines Fünfecks des neuen Dodekaëders nimmt. Ist daher \(F\) (vergl. \Go{or-fig-MB2_556.23}{Fig. 23}) eine Ecke des Ikosaëders, sind \(A\), \(B\), \(C\), \(D\), \(E\) die der Ecke \(F\) nächsten Ecken in ihrer Folge, und \(F'\), \(A'\), \(\ldots\), \(E'\) die den Ecken \(F\), \(A\), \(\ldots\), \(E\) gegenüberliegenden Ecken, so sind, wie man leicht aus der beigezeichneten Figur erkennt, die Ausdrücke der um \(F\), \(A\), \(\ldots\), \(E\) zu construirenden Fünfecke des neuen Dodekaëders:
\[\begin{array}{lll}ABCDE=\zeta,&BFEC'D'=\alpha,&CFAD'E'=\beta,\\DFBE'A'=\gamma,&EFCA'B'=\delta,&AFDB'C'=\varepsilon.\end{array}\]
Die Ausdrücke der sechs übrigen Fünfecke des Dodekaëders ergeben sich hieraus durch Verwandlung der accentuirten Buchstaben in nicht accentuirte und umgekehrt und sind daher, wenn wir sie ebenso, wie die sechs ersten, und in Vereinigung mit denselben nach dem Gesetz der Kanten schreiben:
\[\begin{array}{lll}E'D'C'B'A'=\zeta',&DCE'F'B'=\alpha',&EDA'F'C'=\beta',\\AEB'F'D'=\gamma',&BAC'F'E'=\delta',&CBD'F'A'=\varepsilon'.\end{array}\]
Die griechischen Buchstaben, mit denen diese 12 Fünfecke bezeichnet werden, entsprechen den lateinischen Benennungen der Ecken, um welche die 12 Fünfecke beschrieben sind; und ich setze nur noch hinzu, dass durch dieses System von Ausdrücken die Structur nicht nur des von gewöhnlichen, sondern auch des von sternförmigen Fünfecken gebildeten Dodekaëders, des vierten Poinsotschen Polyëders, dargestellt wird.

\Figs{\OneFig{MB2_556.23}{23}}
\Figs{\OneFig{MB2_556.24}{24}}
Von dem ersteren Dodekaëder, welches zufolge der Zahlen seiner Flächen, Ecken und Kanten, wie wir bereits sahen, zur fünften Classe gehört, wollen wir jetzt diese seine Classenzahl durch Zerlegung seiner Oberfläche in zwei Grundformen zu bestimmen suchen.

\NFolio{MB2}{557}Man bemerke deshalb zuerst, dass die zwei Fünfecke \(\zeta\) und \(\alpha\) die zwei nicht auf einander folgenden Ecken \(B\) und \(E\) gemein haben (vergl. \Go{or-fig-MB2_556.24}{Fig. 24}) und daher eine von dem Viereck
\[ABFE=a\]
und dem Sechseck \(BCDEC'D'\) begrenzte Binion bilden. Ebenso machen die zwei Fünfecke \(\zeta'\) und \(\alpha'\) eine Binion aus, welche das Viereck
\[A'B'F'E'=a'\]
und das Sechseck \(B'C'D'E'CD\) zu Grenzen hat. Die zwei Binionen haben aber die Kanten \(CD\) und \(C'D'\) gemein und bilden somit eine von den vier Vierecken \(a\), \(a'\),
\[b=BCE'D'\text{ und }b'=B'C'ED\]
begrenzte Quaternion \((aa'bb')\).

Auf gleiche Weise lassen sich aber auch die acht noch übrigen Fünfecke zu Quaternionen zusammensetzen. Denn an die Seiten \(AB\), \(BF\), \(FE\), \(EA\) des Vierecks \(a\) (vergl. \Go{or-fig-MB2_556.24}{Fig. 24}) grenzen die Fünfecke \(\delta'\), \(\gamma\), \(\delta\), \(\gamma'\) und constituiren (vergl. \Go{or-fig-MB2_557.25}{Fig. 25}) eine von den vier Vierecken \(a\), \(a'\), \(c=A'DFC\), \(c'=AD'F'C'\) begrenzte Quaternion \((aa'cc')\). Die dann noch rückständigen vier Fünfecke \(\beta\), \(\varepsilon\), \(\beta'\), \(\varepsilon'\) bilden (vergl. \Go{or-fig-MB2_557.26}{Fig. 26}) eine von den vier Vierecken \(b\), \(b'\), \(c\), \(c'\) umschlossene Quaternion \((bb'cc')\).

\Figs{\OneFig{MB2_557.25}{25}}
\Figs{\OneFig{MB2_557.26}{26}}
Die Oberfläche des Dodekaëders wird demnach durch die Perimeter der sechs Vierecke \(a\), \(a'\), \(\ldots\), \(c'\) in die drei Quaternionen
\[(aa'bb'),\quad (aa'cc'),\quad (bb'cc')\]
zerlegt, von denen
\[\begin{aligned}(aa'bb')&=\zeta+\alpha+\zeta'+\alpha',\\(aa'cc')&=\delta'+\gamma+\delta+\gamma',\\(bb'cc')&=\beta+\varepsilon+\beta'+\varepsilon'\end{aligned}\]
ist.

\NFolio{MB2}{558}Sind endlich \(G\) und \(G'\) zwei beliebige Puncte der Kanten \(CD\) und \(C'D'\), so wird durch den Perimeter \(g\) des Vierecks \(EGE'G'\) (vergl. \Go{or-fig-MB2_556.24}{Fig. 24}, die punctirte Linie) die Quaternion \((aa'bb')\) in die zwei Ternionen \((abg)\) und \((a'b'g)\) getheilt, und die Oberfläche des Dodekaëders wird (Elementarverw. \Go{or-19-s13}{§. 13})
\[=(abg)+(aa'cc')+(a'b'g)+(bb'cc')=(a'bcc'g)+(a'bcc'g),\]
d. h. sie lässt sich, wie zu zeigen war, durch fünf geschlossene Linien (Perimeter von fünf Vierecken) in zwei Grundformen der fünften Classe oder Quinionen zerlegen.

Die eine dieser Quinionen umfasst die Quaternion \((aa'cc')\) und die Ternion \((abg)\), d. i. die vier Fünfecke \(\gamma\), \(\delta\), \(\gamma'\), \(\delta'\) und von den vier Fünfecken \(\alpha\), \(\zeta\), \(\alpha'\), \(\zeta'\) die Theile \(D'BFEG'\), \(EABCG\), \(CE'G\), \(E'D'G'\); die andere Quinion ist aus der Quaternion \((bb'cc')\) und der Ternion \((a'b'g)\), d. i. aus \(\beta\), \(\varepsilon\), \(\beta'\), \(\varepsilon'\) und den noch übrigen Theilen \(EC'G'\), \(DEG\), \(E'F'B'DG\), \(C'B'A'E'G'\) von \(\alpha\), \(\zeta\), \(\alpha'\), \(\zeta'\) zusammengesetzt.«

\SecKey{NI-s18}§. 18. Wie schon erwähnt, gehören von den vier Poinsot'schen Polyëdern das erste und das dritte zu den Polyëdern erster Classe, die wir auch als kugelartige Polyëder bezeichnet haben (\Go{or-NI-s3}{§. 3}). Wenn man aber von ihrem Centrum aus sämmtliche Puncte ihrer Oberfläche auf die umgeschriebene Kugel projicirt, so überdecken nach Poinsot die Projectionen die Kugelfläche mehr als einmal, im Gegensatz zu den regulären Polyëdern des Euclides, deren Projectionen die Kugel nur einmal umziehen.

[\(\mathrm{D}_9\) p. 238.] »Ebenso aber, wie ein kugelartiges Polyëder, also auch eine kugelartige Fläche überhaupt, eine Kugelfläche mehrmals bedecken kann, ebenso lassen sich analoge Gestalten auch unter den Polyëdern höherer Classe denken. Von einer in einer Ebene \(\varepsilon\) enthaltenen und in sich zurücklaufenden Linie \(\varphi\), welche sich nicht selbst schneidet, wird eine Fläche zweiter Classe (eine gewöhnliche Ringfläche) erzeugt, wenn die Ebene \(\varepsilon\) um eine in ihr gezogene (die \(\varphi\) nicht schneidende) Gerade \(l\) einmal herumgedreht wird. Dabei kann die Gestalt von \(\varphi\) während der Drehung beliebig veränderlich sein, dafern nur ihre anfängliche Gestalt mit der am Ende einer vollen Umdrehung coïncidirt. Es ist aber auch denkbar, dass diese Coïncidenz erst dann eintritt, nachdem \(\varepsilon\) um \(l\) zweimal oder dreimal u. s. w. ganz herumgedreht worden. Die von \(\varphi\) erzeugte Fläche wird nichts desto weniger zur zweiten Classe gehören. In der That, bezeichnet man die anfängliche Gestalt und \NFolio{MB2}{559}Lage von \(\varphi\) mit \(\varphi_0\), die Gestalt und Lage von \(\varphi\) nach der ersten, zweiten, \(\ldots\), \((n-1)^{\text{ten}}\), \(n^{\text{ten}}\) Umdrehung von \(\varepsilon\) mit \(\varphi_1\), \(\varphi_2\), \(\ldots\), \(\varphi_{n-1}\), \(\varphi_n\), so sind die durch diese Umdrehungen erzeugten cylindrischen Flächen:
\[\varphi_0\varphi_1,\quad \varphi_1\varphi_2,\quad \ldots,\quad \varphi_{n-2}\varphi_{n-1},\quad \varphi_{n-1}\varphi_n.\]
Die durch alle \(n\) Umdrehungen erzeugte Fläche \(\Phi\) ist daher
\[\begin{aligned}\Phi&=\varphi_0\varphi_1+\varphi_1\varphi_2+\ldots+\varphi_{n-2}\varphi_{n-1}+\varphi_{n-1}\varphi_n\\&=\varphi_0\varphi_{n-1}+\varphi_{n-1}\varphi_n,\end{aligned}\]
und dieses
\[=\varphi_0\varphi_{n-1}+\varphi_{n-1}\varphi_0,\]
wenn \(\varphi_n\) mit \(\varphi_0\) zusammenfällt. Letztere Formel drückt aber eine Fläche zweiter Classe aus.«

\selectlanguage{german}\frenchspacing
\UnitStart{NII}{POSTHUMOUS PAPERS, II}{Theorie der symmetrischen Figuren}
\Source{\emph{Gesammelte Werke}~II (1886), pp.~561--708}
\PaperTitle{\NFolio{MB2}{561}II. Theorie der symmetrischen Figuren.}
\NFolio{MB2}{563}\Head{\HeadMark{NII-h2064}{Vorbemerkung}Vorbemerkung.}
Am 14. Juli 1849 hielt Möbius vor der mathematisch-physischen Classe der Gesellschaft der Wissenschaften zu Leipzig einen Vortrag, auf Grund dessen die in dem vorliegenden Bande p. 349 ff. wieder abgedruckte Abhandlung »\emph{Ueber das Gesetz der Symmetrie der Krystalle und die Anwendung dieses Gesetzes auf die Eintheilung der Krystalle in Systeme}« in den Berichten der Gesellschaft erschien. Das Concept zu diesem Vortrag hat sich in dem wissenschaftlichen Nachlass Möbius' wieder vorgefunden. Er bemerkte darin, dass »er sich schon seit lange vorgenommen habe, sich mit dem Studium der Gesetze zu beschäftigen, nach denen die Krystalle gebildet sind, als diejenigen Naturkörper, bei welchen die Elementarformen der Geometrie am reinsten zur Anschauung kommen«. Auch in diese Arbeiten Möbius' gewähren die in der Vorbemerkung zu der vorhergehenden Mittheilung schon erwähnten wissenschaftlichen Tagebücher klaren Einblick. Er begann seine Untersuchungen im Sommer des Jahres 1848 mit dem Studium von \emph{Miller's Crystallographie}, aus dem noch in demselben Jahre die Grundzüge seiner Theorie der symmetrischen Figuren hervorwuchsen (vergl. \(\mathrm{D}_7\) p. 111--127). So hat er sich insbesondere der Methode der geometrischen Gleichungen und der Zerlegung derselben in Cykeln (oder Perioden, wie er sich anfangs und noch 1851 ausdrückte) schon im Jahre 1848 bedient. Während Möbius' Interesse anfänglich darauf gerichtet war, \NFolio{MB2}{564}auf Grund der symmetrischen Eigenschaften der Krystalle eine wissenschaftlich berechtigte Classification der Krystallformen aufzustellen, so widmete er seit dem Jahre 1850 seine Untersuchungen der Symmetrie geometrischer Figuren überhaupt, wobei er durch \emph{Bravais'} Forschungen, wie er hervorhebt, angeregt und unterstützt wurde. In Bezug auf die Quelle der Resultate, hinsichtlich der \emph{Definition} der Symmetrie, weicht jedoch Möbius wesentlich von dem französischen Mathematiker ab. Bravais unterscheidet von Anfang an drei verschiedene Arten von Symmetrie, diejenige gegen einen Punct, gegen eine Gerade und gegen eine Ebene. Seine Stellung diesen Definitionen gegenüber kennzeichnet Möbius selbst in dem im Concept erhalten gebliebenen Vortrage über symmetrische Figuren, der zu der gleich betitelten Mittheilung in den Berichten\Fn{Vergl. p. 361 ff. des vorliegenden Bandes. Der im Text erwähnte Vortrag wurde am 22. Februar 1851 vor der Ges. d. Wiss. gehalten.} Veranlassung gab, mit folgenden Worten: »In der That sind Punct, Gerade und Ebene die drei Elemente der Geometrie. Wenn aber nur die Definitionen [der Symmetrie] in Bezug auf sie gleichmässig wären, so dass man aus der einen die andere ableiten könnte! Wahrscheinlich ist es die bei Krystallen sich offenbarende Symmetrie, die Bravais zu seinen Definitionen geführt hat. Ich glaube nicht, dass man der von mir gegebenen Definition von Symmetrie einen ähnlichen Vorwurf wird machen können.« Wie man annehmen darf, hat diese verschiedenartige Auffassung vom Wesen der Symmetrie Möbius veranlasst, in der oben genannten Mittheilung seine Methode der Behandlung der symmetrischen Figuren wenigstens in den Grundzügen zu veröffentlichen, während er sich einen ausführlicheren Bericht für spätere Zeit vorbehielt\Fn{Vergl. p. 372 des vorliegenden Bandes.}. Diese grössere Abhandlung ist jedoch nicht erschienen, und sie ist es gerade, deren Reconstruction hier versucht wird. Möbius hatte in der That seine schon 1851 ausgesprochene Absicht nicht aufgegeben und ist noch in den letzten Jahren seiner wissenschaftlichen Thätigkeit damit beschäftigt gewesen, sein früher gegebenes Versprechen zu erfüllen. Das Material zu der Abhandlung war schon im Mai des Jahres 1852 \NFolio{MB2}{565}vollständig gesammelt; und zwar findet man dasselbe in den beiden Tagebüchern \(\mathrm{D}_7\) und \(\mathrm{D}_8\), welche aus den Jahren 1847--1855 stammen. Eine erste systematische Bearbeitung seiner hierin niedergelegten Untersuchungen hatte Möbius schon in dem Jahre 1851 begonnen. Sie ist aber unvollendet geblieben und umfasst nur die \Go{or-NII-s1}{§§. 1}--\Go{or-NII-s83}{83} der vorliegenden Abhandlung. Auch die Absicht, welche Möbius gelegentlich in \(\mathrm{D}_8\) p. 24 aussprach, seine Definition der Symmetrie für die Theorie der symmetrischen Functionen verwerthen zu wollen, liess er unausgeführt. Es waren geometrische Untersuchungen über Involutionen von Puncten\Fn{Vergl. p. 219--236 und 373--431 des vorliegenden Bandes.}, die zunächst aus der Beschäftigung mit der Theorie der symmetrischen Figuren entsprangen. Erst im Jahre 1857 kam er auf seinen ursprünglichen Plan wieder zurück und unternahm eine zweite Bearbeitung der »symmetrischen Figuren«, die allem Anscheine nach zum Druck bestimmt war\Fn{Es finden sich nämlich darin für den Setzer bestimmte Randbemerkungen; auch ist die in dem älteren Manuscript fehlende Paragrapheneintheilung festgestellt}. Er unterbrach jedoch, als dieses zweite Manuscript am Anfang des Jahres 1858 bis zu \Go{or-NII-s34}{§. 34} gediehen war, die Fortsetzung, um sich zum Zwecke der Bewerbung um den grossen mathematischen Preis der Pariser Akademie der Theorie der Polyëder zuzuwenden. Dass Möbius nach Vollendung seiner Preisarbeit, also ungefähr im Jahre 1861, sich wiederum mit den symmetrischen Figuren beschäftigt hat, bezeugen eine Anzahl loser Blätter, deren Notizen die aus den regulären Polyëdern hervorgehenden symmetrischen Punctsysteme betreffen.

Ich habe versucht, die im Vorhergehenden näher bezeichneten Manuscripte in ein Ganzes zu verarbeiten. Hierbei ist für die \Go{or-NII-s1}{§§. 1}--\Go{or-NII-s34}{34} das zweite Manuscript allein massgebend gewesen und nach seinem Wortlaut abgedruckt worden. Von \Go{or-NII-s35}{§. 35} bis \Go{or-NII-s83}{§. 83} ist an seine Stelle das ältere Manuscript getreten, indem hierbei nur Aenderungen redactioneller Natur, nie solche in der Darstellung vorgenommen worden sind. Der letzte Theil der Abhandlung wurde dem Diarium \(\mathrm{D}_8\) und den zuletzt erwähnten losen Blättern entnommen. Dass dabei nicht immer die Einheitlichkeit der Darstellung gewahrt \NFolio{MB2}{566}werden konnte, ist erklärlich und war nicht zu vermeiden, weil mir eine pietätvolle Behandlung der Notizen Möbius', also mehr ein Referat, wie eine Bearbeitung, als das allein Richtige erschien.

Möbius hat sich bei Construction der Figuren fast ausschliesslich der stereographischen Projection bedient. In allen Fällen, wo er selbst die Figuren nicht vollständig gezeichnet, sondern nur angedeutet hat, sind sie von mir nach seinen Skizzen ausgeführt worden.

\Right{Dr. Curt Reinhardt.}
\NFolio{MB2}{567}\Head{\HeadMark{NII-h2069}{I. Ausdruck der Gleichheit und Aehnlichkeit zweier Figuren durch eine Gleichung}I. Ausdruck der Gleichheit und Aehnlichkeit zweier Figuren durch eine Gleichung.}
\SecKey{NII-s1}§. 1. \emph{Dass in zwei einander gleichen und ähnlichen Figuren den Puncten \(A\), \(B\), \(C\), \(\ldots\) der einen die Puncte \(N\), \(O\), \(P\), \(\ldots\) der anderen Figur entsprechen, dies soll im Folgenden kurz durch}
\[ABC\ldots=NOP\ldots\tag{\(a\)}\]
\emph{ausgedrückt werden}, oder besser noch --- insonderheit wenn die Anzahl der in Betracht kommenden Puncte etwas grösser ist --- durch
\[\begin{aligned}&ABCDEF\ldots\\={}&NOPQRS\ldots,\end{aligned}\tag{\(a^{*}\)}\]
weil man somit die in den zwei Figuren einander entsprechen sollenden Puncte, als welche bei dieser Schreibart über einander stehen, auf den ersten Blick erkennt.

Da die Gleichungen \((a)\) und \((a^{*})\) nichts anderes aussagen, als dass in zwei einander gleichen und ähnlichen Figuren die Puncte \(A\) und \(N\), \(B\) und \(O\), \(\ldots\) einander entsprechen, so kann man die Puncte auf der einen Seite des Gleichheitszeichens auch in jeder anderen Ordnung auf einander folgen lassen, dafern man nur auf gleiche Weise auch die Puncte der anderen Seite versetzt, oder, wie man sich in Bezug auf \((a^{*})\) auch noch ausdrücken kann: es kommt bloss darauf an, wie die Puncte der einen Reihe mit den darüber oder darunter stehenden Puncten der anderen zu Paaren verbunden sind; die Aufeinanderfolge dieser Paare selbst aber ist willkürlich, und man kann daher statt \((a^{*})\) z. B. auch schreiben:
\[\begin{aligned}&CDAFBE\ldots\\={}&PQNSOR\ldots\end{aligned}\tag{\(a^{**}\)}\]

\SecKey{NII-s2}§. 2. \emph{Eine Formel der Art, wie \((a)\) oder \((a^{*})\) u. s. w., ist mit Ausnahme der einfachsten unter ihnen, \(AB=NO\), nur ihrer Form, nicht auch ihrer Bedeutung nach, eine Gleichung}, sondern vielmehr \NFolio{MB2}{568}als ein Inbegriff mehrerer Gleichungen zu betrachten, indem, nach dem Gesetze der Gleichheit und Aehnlichkeit, jede durch zwei oder mehrere Puncte der einen Figur bestimmte Grösse mit der durch die entsprechenden Puncte der anderen Figur auf gleiche Art bestimmten Grösse gleichen Werth hat. So folgt z. B. aus \((a^{*})\) oder \((a^{**})\), dass die Strecke \(AB=NO\), dass der Winkel \(DCF=QPS\), dass der Inhalt des Dreiecks \(ACE\) gleich dem Inhalte des Dreiecks \(NPR\), dass die vom Puncte \(A\) auf die Ebene \(BCD\) und von \(N\) auf die Ebene \(OPQ\) gefällten Perpendikel von gleicher Länge sind, u. s. w.

\emph{Aus der Natur der Gleichheit und Aehnlichkeit fliesst ferner, dass je zwei Puncte, welche auf gleiche Weise, der eine aus Puncten der einen, der andere aus den entsprechenden Puncten der anderen Figur abgeleitet werden, einander gleichfalls entsprechen und folglich in der die Gleichheit und Aehnlichkeit ausdrückenden Gleichung an einander entsprechenden Stellen hinzugefügt werden können.} Wenn daher in der durch \((a^{*})\) ausgedrückten Relation \(K\) und \(X\) die Mittelpuncte der Strecken \(AB\) und \(NO\), \(L\) und \(Y\) die Fusspuncte der von \(A\) auf \(BC\) und von \(N\) auf \(OP\) gefällten Perpendikel, \(M\) und \(Z\) die Schwerpuncte der Systeme \(A\), \(B\), \(C\), \(D\) und \(N\), \(O\), \(P\), \(Q\) bezeichnen, so wird auch noch
\[\begin{aligned}&ABCDE\ldots KLM\\={}&NOPQR\ldots XYZ\end{aligned}\]
sein.

\SecKey{NII-s3}§. 3. Aus demselben Princip können wir noch schliessen, \emph{dass, wenn in \((a^{*})\) die Puncte der einen Figur in einer Ebene, und damit auch die Puncte der anderen in einer solchen liegen, dass alsdann, jenachdem zwei Dreiecke \(ABC\) und \(DEF\) der einen Figur einerlei Sinn haben, oder nicht, auch die entsprechenden Dreiecke \(NOP\) und \(QRS\) der anderen gleichsinnig sind, oder nicht.} Wenn daher beide Figuren in einer und derselben Ebene enthalten sind, so werden, jenachdem zwei sich entsprechende Dreiecke \(ABC\) und \(NOP\) der beiden Figuren gleichsinnig sind, oder nicht, das Erstere oder das Letztere auch je zwei andere sich entsprechende Dreiecke sein. Wir werden dann die zwei Figuren selbst im ersteren Falle \Sp{gleichsinnig}, im letzteren \Sp{ungleichsinnig} nennen.

\emph{Analoges findet bei räumlichen Figuren statt.} --- Zwei Tetraëder \(ABCD\) und \(NOPQ\) sind gleichsinnig, wenn, von den in ihren Ausdrücken zuerst gesetzten Puncten \(A\) und \(N\) aus betrachtet, die ihnen gegenüberliegenden Dreiecke \(BCD\) und \(OPQ\) einerlei Sinn habend erscheinen. Jenachdem nun, wenn die zwei Figuren in \((a^{*})\) \NFolio{MB2}{569}räumlich sind, zwei einander entsprechende Tetraëder, wie \(ABCD\) und \(NOPQ\), einerlei oder entgegengesetzten Sinnes sind, werden resp. das Eine oder das Andere auch je zwei der übrigen sich entsprechenden Tetraëder, und damit die ganzen Figuren sein.

Sind zwei einander gleiche und ähnliche Figuren \((a^{*})\) in einer und derselben Kugelfläche begriffen, --- ein Fall, der im Folgenden besonders oft in Betracht kommen wird, --- so sind, jenachdem zwei sich entsprechende sphärische Dreiecke, wie \(ABC\) und \(NOP\), einerlei Sinnes sind, oder nicht, von resp. derselben Beschaffenheit auch jedes andere Paar sich entsprechender Dreiecke, und damit auch die zwei sphärischen Figuren selbst. Dies erhellt sogleich aus dem vorhin über räumliche Figuren Bemerkten, wenn man erwägt, dass bei den zwei sphärischen Figuren der Mittelpunct der Kugel, welcher \(\mathsf{M}\) heisse, als Punct der einen Figur, in der anderen sich selbst zum entsprechenden hat, und dass zwei sphärische Dreiecke \(ABC\) und \(NOP\) dann und nur dann einerlei Sinn haben, wenn die Tetraëder \(\mathsf{M}ABC\) und \(\mathsf{M}NOP\) einerlei Sinnes sind.

Uebrigens wollen wir im Folgenden, wenn bei Gleichungen, wie \((a^{*})\) der Sinn zugleich mit berücksichtigt werden soll, der einen Seite das Zeichen \(+\) oder \(-\) vorsetzen, also
\[\begin{aligned}&ABC\ldots\\=+&NOP\ldots\end{aligned}\text{ oder }\begin{aligned}&ABC\ldots\\=-&NOP\ldots\end{aligned}\]
schreiben, jenachdem die zwei Figuren der Gleichung gleich- oder ungleichsinnig sind.

\SecKey{NII-s4}§. 4. Zwei ebene einander gleiche und ähnliche Figuren \(ABCD\ldots\) und \(NOPQ\ldots\) können immer in eine solche Lage gebracht werden, bei welcher \(A\) und \(N\), \(B\) und \(O\), \(C\) und \(P\) zusammenfallen, und es werden dann auch die übrigen Paare sich entsprechender Puncte \(D\) und \(Q\), \(E\) und \(R\), \(\ldots\) congruiren. Sind aber die zwei Figuren in einer und derselben Ebene enthalten und nur in ihr beweglich, so kann die Congruenz der Dreiecke \(ABC\) und \(NOP\) und damit der ganzen Figuren nur dann bewerkstelligt werden, wenn erstere Dreiecke und somit die ganzen Figuren selbst gleichen Sinn haben.

Sind die beiden einander gleichen und ähnlichen Figuren \(ABC\ldots\) und \(NOP\ldots\) räumliche Figuren und haben sie einerlei Sinn, so können durch Fortbewegung der einen Figur die sämmtlichen Puncte derselben mit den entsprechenden Puncten der anderen zur Coïncidenz gebracht werden. Dies ist aber nicht mehr möglich, wenn die beiden Figuren ungleichsinnig sind, indem die Fortbewegung der einen Figur immer nur im Raume von drei Dimensionen selbst, in \NFolio{MB2}{570}welchem beide enthalten sind, geschehen kann, analog demjenigen aber, was hinsichtlich zweier Figuren in der Ebene bemerkt worden, gegenwärtig die eine Figur durch einen Raum von mehr Dimensionen bewegt werden müsste, um mit der anderen zusammenzufallen.

Sind endlich \(ABC\ldots\) und \(NOP\ldots\) zwei einander gleiche und ähnliche Figuren, welche in einer Kugelfläche mit dem Mittelpunct \(\mathsf{M}\) liegen, so sind dieselben gleichsinnig, oder nicht, jenachdem die einander entsprechenden gleichen und ähnlichen Tetraëder \(\mathsf{M}ABC\) und \(\mathsf{M}NOP\) gleichsinnig sind, oder nicht. Nach dem Vorhergehenden können dieselben aber nur im ersteren Falle zur Coïncidenz gebracht werden; folglich können auch zwei gleiche und ähnliche sphärische Figuren nur dann, und zwar durch blosse Verschiebung in der Kugelfläche, zur Deckung gebracht werden, wenn sie gleichsinnig sind.

\ShortRule
\Head{\HeadMark{NII-h2082}{II. Von den die Symmetrie einer Figur ausdrückenden Gleichungen und deren Cykeln}II. Von den die Symmetrie einer Figur ausdrückenden Gleichungen und deren Cykeln.}
\SecKey{NII-s5}§. 5. \emph{Eine Figur nennen wir symmetrisch, wenn sie sich selbst auf mehr als eine Art gleich und ähnlich ist.} Sind z. B. \(AB\) und \(AC\) die zwei Schenkel eines gleichschenkligen Dreiecks, so kann man dasselbe nicht nur dergestalt sich selbst gleich und ähnlich setzen, dass man \(A\) dem \(A\), \(B\) dem \(B\) und \(C\) dem \(C\) entsprechen lässt, sondern auch also, dass \(A\) dem \(A\), \(B\) dem \(C\) und \(C\) dem \(B\) entspricht; oder kürzer: es ist \(ABC\) nicht nur gleich \(ABC\), sondern auch gleich \(ACB\). Ebenso ist ein gleichseitiges Dreieck \(ABC\) nicht nur gleich \(ABC\), sondern auch gleich
\[BCA=CAB=CBA=ACB=BAC,\]
und daher auf sechs verschiedene Arten sich selbst gleich und ähnlich. Ein gleichschenkliges Dreieck ist daher eine symmetrische Figur, und in noch höherem Grade ist es ein gleichseitiges Dreieck; dagegen ist ein ungleichseitiges nicht symmetrisch, indem ein solches nur auf eine Art sich selbst gleich und ähnlich ist.

\emph{Die Symmetrie einer Figur kann man hiernach auch als darin bestehend erklären, dass die in einer beliebigen Folge genommenen Puncte der Figur denselben in einer oder auch mehreren anderen Folgen genommenen Puncten nach dem Gesetze der Gleichheit und Aehnlichkeit} \NFolio{MB2}{571}\emph{entsprechen, und es wird sich mithin die Symmetrie stets durch eine oder auch mehrere der im Vorigen erörterten Gleichungen ausdrücken lassen}, --- durch Gleichungen, in welchen auf beiden Seiten sich dieselben Puncte, nur verschieden geordnet, befinden, auf jeder Seite für sich aber jeder Punct nur einmal vorkommt, z. B.
\[\begin{aligned}&ABCDEFG\\={}&FGBCEAD.\end{aligned}\]
Jede Gleichung dieser Art drückt daher eine symmetrische Figur aus, und unsere Hauptaufgabe wird die Bestimmung der Gestalt sein, welche der Figur in Folge einer solchen Gleichung zwischen ihren Puncten zukommt.

\SecKey{NII-s6}§. 6. Einen besonderen Nutzen gewährt bei dieser Untersuchung der \Sp{Schwerpunct} der in der Gleichung enthaltenen Puncte. Da nämlich die Puncte auf der einen Seite der Gleichung dieselben, wie auf der anderen, sind, so haben beide Seiten einerlei Schwerpunct. \emph{Der Schwerpunct einer symmetrischen Figur entspricht folglich sich selbst} (\Go{or-NII-s2}{§. 2}), und wenn wir ihn, wie im Folgenden immer geschehen wird, mit \(O\) bezeichnen, so können wir die vorige Gleichung auch schreiben:
\[\begin{aligned}&OABCDEFG\\={}&OFGBCEAD.\end{aligned}\]
Zugleich erkennen wir hieraus, \emph{dass je zwei einander entsprechende Puncte der Gleichung vom Schwerpuncte \(O\) gleichweit entfernt sind}, indem (\Go{or-NII-s2}{§. 2})
\[\begin{array}{lll}OA=OF,&OB=OG,&\Sic{142}OD=OC,\\OE=OE,&OF=OA,&OG=OD\end{array}\]
ist.

Nächstdem aber folgt aus diesen sieben Gleichungen, dass die vier Puncte \(B\), \(G\), \(C\), \(D\) in unter sich gleichen Entfernungen von \(O\) abliegen, und dass \(A\) und \(F\) ebenfalls gleich weit in einer von der vorigen unabhängigen Entfernung von \(O\) sind, während der sich selbst entsprechende Punct \(E\) in noch einem anderen Abstande von \(O\) liegen kann.

\SecKey{NII-s7}§. 7. Für unsere weitere Untersuchung wird es jedenfalls Vortheil bringend sein, die an sich willkürliche Aufeinanderfolge der die Gleichung bildenden Paare unter einander stehender Puncte also zu bestimmen, dass man die einzelnen Gruppen gleich weit vom Schwerpuncte der Figur abstehender Puncte unmittelbar aus der Gleichung erkennen kann.

\NFolio{MB2}{572}Zu dem Ende wollen wir, von einem beliebigen Paare, etwa dem Paare \(\begin{pmatrix}B\\G\end{pmatrix}\) in voriger Gleichung ausgehend, zunächst dasjenige Paar \(\begin{pmatrix}G\\D\end{pmatrix}\) folgen lassen, dessen oberer Punct einerlei mit dem unteren des ersten ist; ebenso auf das zweite als drittes dasjenige Paar \(\begin{pmatrix}D\\C\end{pmatrix}\), dessen oberer Punct mit dem unteren des zweiten identisch ist; u. s. w. Dieses wird immer möglich sein, weil jeder Punct der Gleichung einmal in der oberen und einmal in der unteren Reihe der Gleichung sich findet; aber eben deshalb wird man zuletzt auf ein Paar \(\begin{pmatrix}C\\B\end{pmatrix}\) kommen, dessen unterer Punct einerlei mit dem oberen des ersten Paares ist, und auf welches der angegebenen Regel gemäss wieder das erste folgen würde. Wir wollen daher die bis dahin zusammengestellte Reihe von Paaren einen \Sp{Cykel}, die einzelnen Paare selbst \Sp{Glieder des Cykels}, und hiernach den Cykel \Sp{zweigliedrig}, \Sp{dreigliedrig}, u. s. w., oder auch wohl \Sp{eingliedrig} nennen, letzteres nämlich in dem Falle, wenn die zwei Puncte des zum Ausgange gewählten Paares zwei identische sind.

Weil jeder Punct des erhaltenen Cykels zweimal darin vorkommt, so werden die noch übrigen Paare der Gleichung, wenn anders noch solche vorhanden sind, aus Puncten bestehen, die sämmtlich von denen jenes Cykels verschieden sind. Man wird folglich, von einem beliebigen der noch übrigen Paare ausgehend, auf gleiche Weise einen zweiten Cykel bilden können, ebenso aus den alsdann noch übrigen einen dritten Cykel, u. s. w., bis die Gleichung erschöpft ist.

Die in \Go{or-NII-s5}{§. 5} aufgestellte Gleichung wird hiernach, cyklisch geordnet, folgende Gestalt haben:
\[\begin{aligned}&BGDCAFE\\={}&GDCBFAE,\end{aligned}\]
und daher aus einem viergliedrigen, einem zweigliedrigen und einem eingliedrigen Cykel bestehen.

Denkt man sich nun noch jeder der beiden Seiten der Gleichung, wie in \Go{or-NII-s6}{§. 6}, den Schwerpunct \(O\) vorgeschrieben, so erhellt, \emph{dass alle zu einem und demselben Cykel der Gleichung gehörigen Puncte vom Schwerpuncte gleich weit entfernt liegen}, und wir somit unsere Absicht erreicht haben.

\ShortRule
\NFolio{MB2}{573}\Head{\HeadMark{NII-h2093}{III. Construction einer nur aus einem Cykel bestehenden Gleichung}III. Construction einer nur aus einem Cykel bestehenden Gleichung.}
\SecKey{NII-s8}§. 8. Eine Gleichung, deren Cykel eingliedrig ist, wie \(A=A\), ist eine identische. Ebenso ist eine Gleichung mit einem zweigliedrigen Cykel, wie \(AB=BA\), als eine identische zu betrachten, da sie bei jeder Lage ihrer zwei Puncte erfüllt wird. Aus einer Gleichung, deren Cykel ein dreigliedriger ist, wie
\[ABC=BCA,\]
folgt
\[AB=BC=CA,\]
und es sind folglich die drei Puncte einer solchen Gleichung die Ecken eines gleichseitigen Dreiecks. Sie können daher nicht in einer Geraden enthalten sein, --- wir müssten sie denn in einem Puncte zusammenfallend annehmen. \emph{Dergleichen Coïncidenzen sollen aber gegenwärtig und so auch im Folgenden stets ausgeschlossen bleiben, und nur solche Constructionen zugelassen werden, bei denen alle in der Gleichung verschieden bezeichneten Puncte auch verschiedene Oerter im Raume einnehmen}, indem bei coïncidirenden Puncten von symmetrischer Lage derselben nicht weiter die Rede sein kann.

Dieses festgesetzt, können eben so wenig, wie eine Gleichung mit einem dreigliedrigen Cykel, auch solche mit einem vier- oder mehrgliedrigen in einer Geraden construirt werden, wie sogleich daraus erhellt, dass alsdann auch der Schwerpunct der Figur in der Geraden liegen würde, und dass alle Puncte des Cykels von diesem gleich weit entfernt sind. Um daher eine Gleichung in einer Geraden construiren zu können, müssen alle Cykel derselben zweigliedrig sein, bis auf einen, welcher auch eingliedrig sein kann und dann den Schwerpunct der Figur enthält. \emph{Es bleibt uns daher noch zu untersuchen übrig, ob und wie eine von einem vier- oder mehrgliedrigen Cykel gebildete Gleichung, sei es in der Ebene, oder im Raume, zu construiren ist.}

\SecKey{NII-s9}§. 9. Sei \(n\) die Gliederzahl des Cykels, \(A\), \(B\), \(C\), \(D\), \(\ldots\), \(M\), \(N\) seine \(n\) Puncte der Reihe nach, und daher mit Zufügung des Schwerpunctes \(O\) derselben die zu construirende Gleichung
\[\begin{aligned}&OABC\ldots MN\\={}&OBCD\ldots NA.\end{aligned}\tag{\(\alpha\)}\]
Soll nun die Construction zuerst in einer Ebene ausgeführt werden, \NFolio{MB2}{574}so nehme man in dieser die Puncte \(O\) und \(A\) willkürlich und beschreibe in ihr um \(O\) als Mittelpunct mit \(OA\) als Halbmesser eine Kreislinie, als in welcher nächst \(A\) auch \(B\), \(C\), \(\ldots\), \(N\) liegen müssen, und dieses, wie die Gleichung besagt, also, dass die Strecke
\[AB=BC=CD=\ldots=MN=NA.\]
Von den \(n\) gleichnamigen und ebenfalls unter sich gleichen Kreisbögen müssen aber je zwei nächstfolgende, und somit überhaupt alle, einerlei Sinn haben, weil, wenn z. B. die Bögen \(AB\) und \(BC\) entgegengesetzten Sinnes wären, \(C\) mit \(A\) coïncidiren würde. Es muss folglich jeder der \(n\) Bögen der \(n^{\text{te}}\) Theil von \(360^{\circ}\), oder auch von \(m.360^{\circ}\) sein, wo \(m\) irgend eine positive ganze Zahl bezeichnet, welche mit \(n\) keinen Factor gemein hat, indem, wenn \(p\) der grösste gemeinschaftliche Factor von \(n\) und \(m\) wäre, je \(p\) der \(n\) Puncte zusammenfallen würden.

\emph{Die der Gleichung \((\alpha)\) genügende ebene Figur ist demnach ein reguläres \(n\)-Eck \(AB\ldots N\)}, dessen Centriwinkel nicht nur \(=360^{\circ}:n\), \(=\omega\), sondern auch \(=2\omega\), \(3\omega\), \(\ldots\), \((n-1)\omega\) unter der bemerkten Beschränkung sein kann. --- Auch ist, übereinstimmend mit der Gleichung, der Mittelpunct des Vielecks der Schwerpunct seiner Ecken; und man bemerke nur noch, dass bei dieser Construction die zwei in \((\alpha)\) einander gleichgesetzten Figuren auch einerlei Sinnes sind.

\SecKey{NII-s10}§. 10. \emph{Versuchen wir jetzt die Gleichung \((\alpha)\) unter der Voraussetzung zu construiren, dass ihre Puncte \(A\), \(B\), \(\ldots\), \(N\) nicht in einer Ebene liegen.} Sie sind alsdann in einer Kugelfläche enthalten, deren Mittelpunct \(O\) ist.

Zuerst sieht man leicht, dass die drei Puncte \(A\), \(B\), \(C\) nicht in einem Hauptkreise der Kugel liegen können. Denn weil der Gleichung zufolge
\[ABC=BCD=CDE=\ldots\]
ist, so würden dann auch \(B\), \(C\), \(D\) in einem Hauptkreise liegen, desgleichen auch \(C\), \(D\), \(E\), u. s. w., mithin würden alle Puncte in einem Hauptkreise und daher in einer Ebene liegen, --- was gegen die Voraussetzung ist. Die drei Puncte \(A\), \(B\), \(C\) müssen demnach Puncte eines kleineren Kugelkreises sein.

In diesem kleineren Kreise kann aber nicht auch \(D\) liegen. Denn lägen \(A\), \(B\), \(C\), \(D\) in einem solchen, so würde --- wegen der Gleichheit und Aehnlichkeit der Figuren \(ABCD\) und \(BCDE\), und weil durch die drei Puncte \(B\), \(C\), \(D\) der kleinere Kreis schon bestimmt ist, --- in ihm noch \(E\), wegen \(BCDE=CDEF\) noch \(F\), \NFolio{MB2}{575}u. s. w. liegen, und es würden somit alle \(n\) Puncte \(A\), \(B\), \(\ldots\), \(N\) in einem kleineren Kreise, also wiederum in einer Ebene, begriffen sein; auch ist dieses schon deshalb unstatthaft, weil von Puncten eines kleineren Kreises der Mittelpunct \(O\) der Kugel nicht der Schwerpunct sein kann.

Daraus, dass \(A\), \(B\), \(C\), \(D\) nicht in einem Kreise liegen, folgt weiter, dass die zwei einander gleichen und ähnlichen sphärischen Dreiecke \(ABC\) und \(BCD\) verschiedenen Sinnes sind. Denn wäre das Dreieck
\[ABC=+BCD\]
(\Go{or-NII-s3}{§. 3}), so könnte wegen der Gleichheit der Seiten \(AB\), \(BC\), \(CD\) und wegen der Gleichheit und Gleichsinnigkeit der Winkel \(ABC\) und \(BCD\) durch \(A\), \(B\), \(C\), \(D\) offenbar ein Kreis beschrieben werden.

Wenn daher die Puncte \(A\), \(B\), \(\ldots\), \(N\) nicht in einer Ebene liegen und dennoch die Gleichung \((\alpha)\) befriedigen sollen, so müssen wir das Dreieck
\[ABC=-BCD\]
setzen. Alsdann ist aber nach \((\alpha)\) auch
\[BCD=-CDE,\]
u. s. w. (\Go{or-NII-s3}{§. 3}). Je zwei nächstfolgende sphärische Dreiecke der Reihe
\[ABC,\quad BCD,\quad CDE,\quad \ldots,\quad LMN,\quad MNA,\quad NAB\]
sind mithin entgegengesetzten Sinnes; und da auf das letzte \(NAB\) wieder das erste folgt, so muss die Anzahl dieser Dreiecke, also auch die gleich grosse Anzahl \(n\) der Puncte \(A\), \(B\), \(\ldots\), \(N\) gerade sein.

Setzen wir daher beispielsweise \(n=8\), so wird die Gleichung \((\alpha)\), indem wir noch ihrer einen Seite, wegen \(ABC=-BCD\), das Minuszeichen vorschreiben (\Go{or-NII-s3}{§. 3}):
\[\begin{aligned}&ABCDEFGH\\=-&BCDEFGHA.\end{aligned}\tag{\(\alpha\)}\]
Es ist aber diese Gleichung identisch mit
\[\begin{aligned}&BCDEFGHA\\=-&CDEFGHAB;\end{aligned}\tag{\(\beta\)}\]
und aus \((\alpha)\) und \((\beta)\) folgt
\[\begin{aligned}&ABCDEFGH\\=+&CDEFGHAB,\end{aligned}\]
oder cyklisch geordnet:
\[\begin{aligned}&ACEGBDFH\\=+&CEGADFHB.\end{aligned}\tag{\(\gamma\)}\] \NFolio{MB2}{576}Mithin ist
\[ACE=+CEG,\]
d. h. die zwei sphärischen Dreiecke \(ACE\) und \(CEG\) sind einander gleich und ähnlich und haben einerlei Sinn, woraus weiter folgt, dass \(A\), \(C\), \(E\), \(G\) in einem Kreise \(k\) liegen. Sei \(P\) (auf der Kugel) der eine Pol dieses Kreises, so entspricht \(P\), als ein Punct der Gleichung \((\gamma)\), sich selbst, und es ist daher
\[PB=PD=PF=PH.\]
Mithin liegen auch \(B\), \(D\), \(F\), \(H\) in einem Kreise, von welchem \(P\) der eine Pol ist, also in einem Parallelkreise \(k'\) mit \(k\), nicht in \(k\) selbst, indem sonst alle acht Puncte \(A\), \(B\), \(\ldots\), \(H\) in einer Ebene liegen würden.

Nun entsprechen in \((\alpha)\) den Puncten \(A\), \(C\), \(E\), \(G\) die Puncte \(B\), \(D\), \(F\), \(H\), folglich dem Kreise \(k\) der Kreis \(k'\). Mithin wird in \((\alpha)\) eine durch den sich selbst entsprechenden Punct \(O\) parallel mit einem der Parallelkreise \(k\), \(k'\) gelegte Ebene \(\varepsilon\) sich ebenfalls selbst entsprechen.

Nachdem somit erwiesen ist, dass durch \(O\) eine in \((\alpha)\) sich selbst entsprechende Ebene gelegt werden kann, hat die Lösung unserer Aufgabe keine Schwierigkeit mehr. Man fälle nämlich von \(A\), \(B\), \(\ldots\), \(H\) auf \(\varepsilon\) Perpendikel und nenne \(A_1\), \(B_1\), \(\ldots\), \(H_1\) die Fusspuncte derselben. Diesen neuen Puncten entsprechen in \((\alpha)\) die Fusspuncte der von \(B\), \(C\), \(\ldots\), \(A\) auf \(\varepsilon\) gefällten Perpendikel, also \(B_1\), \(C_1\), \(\ldots\), \(A_1\), und es kommt daher, wenn wir diese Puncte und die Ebene \(\varepsilon\) als neue Elemente der Gleichung \((\alpha)\) noch zufügen:
\[\begin{aligned}&\varepsilon ABC\ldots GHA_1B_1C_1\ldots G_1H_1\\=-&\varepsilon BCD\ldots HAB_1C_1D_1\ldots H_1A_1.\end{aligned}\]
Hiernach aber, und weil \(A_1\), \(B_1\), \(\ldots\), \(H_1\) in einer Ebene \(\varepsilon\) liegen, ist \(A_1B_1\ldots H_1\) ein reguläres Achteck (\Go{or-NII-s9}{§. 9}). Denn das vorgesetzte Minuszeichen bezieht sich nur auf körperliche Räume und hat auf die specielle Gleichung
\[A_1B_1\ldots H_1=B_1C_1\ldots A_1,\]
deren Puncte in einer Ebene begriffen sind, und deren beiden Seiten einerlei Zeichen zukommt (\Go{or-NII-s9}{§. 8}\Sic{143} zu Ende), keinen Einfluss.

Ferner ist nach obiger Gleichung
\[AA_1=BB_1=CC_1=\ldots=HH_1.\]
Endlich erhellt aus ihr, dass \(A\) und \(B\) nicht auf einerlei Seite von \(\varepsilon\) liegen können. Denn wegen der Gleichheit und Aehnlichkeit der Figuren \(\varepsilon AB\), \(\varepsilon BC\), \(\varepsilon CD\), u. s. w. müssten dann auch \(B\) und \(C\), \(C\) und \(D\), u. s. w., folglich alle acht Puncte \(A\), \(B\), \(\ldots\), \(H\) auf einerlei \NFolio{MB2}{577}Seite von \(\varepsilon\) liegen, welches nicht möglich ist, weil der Schwerpunct \(O\) derselben Puncte in \(\varepsilon\) enthalten sein soll. Es liegen demnach \(A\) und \(B\), folglich auch \(B\) und \(C\), \(C\) und \(D\), u. s. w. auf verschiedenen Seiten von \(\varepsilon\).

Indem man daher ein reguläres Achteck \(A_1B_1\ldots H_1\) beschreibt, in den Ecken \(A_1\), \(C_1\), \(E_1\), \(G_1\) desselben auf der einen Seite seiner Ebene gleich lange Perpendikel \(A_1A\), \(\ldots\), \(G_1G\) und in \(B_1\), \(D_1\), \(F_1\), \(H_1\) auf der anderen Seite Perpendikel \(B_1B\), \(\ldots\), \(H_1H\) von derselben Länge, wie die ersteren, errichtet, wird man ein System nicht in einer Ebene enthaltener und dennoch die Gleichung \((\alpha)\) befriedigender Puncte \(A\), \(B\), \(\ldots\), \(H\) gefunden haben.

Man sieht nun von selbst, wie die Betrachtungen, welche uns zu dieser Construction eines achtgliedrigen Cykels geführt haben, sich verallgemeinern lassen, und man kann somit folgenden Satz aufstellen:

\emph{Soll eine Gleichung mit einem \(n\)-gliedrigen Cykel, wo \(n>2\), also construirt werden, dass ihre \(n\) Puncte nicht in einer Ebene liegen, so muss \(n\) gerade sein. Die \(n\) Puncte des Cykels sind alsdann die Endpuncte gleich langer Perpendikel, welche in den auf einander folgenden Ecken eines regulären \(n\)-Ecks abwechselnd auf der einen und der anderen Seite seiner Ebene errichtet werden.}

\SecKey{NII-s11}§. 11. Bei der Aufsuchung der eben bemerkten Construction kam es vor Allem darauf an, das Vorhandensein einer in der zu construirenden Gleichung sich selbst entsprechenden Ebene \(\varepsilon\) darzuthun. Ohne aber die nur für den vorliegenden Fall geeigneten Betrachtungen anzustellen, durch welche wir uns von der Existenz einer solchen Ebene überzeugten, kann man schon a priori leicht einsehen, \emph{dass es, im Allgemeinen wenigstens, bei jedem Systeme von Puncten eine nur auf eine Weise bestimmbare Ebene geben müsse, welche, gleich dem Schwerpuncte, von allen Puncten des Systems auf gleiche Art abhängt, und die daher, wenn das System symmetrisch ist, in der Gleichung für dasselbe sich selbst entspricht.}

Man nenne zu dem Ende bei einem gegebenen Systeme von Puncten die Summe der Quadrate der Abstände der Puncte, sei es von einem gewissen anderen Puncte, oder von einer Geraden, oder von einer gewissen Ebene das Moment des Systems in Bezug auf diesen Punct, Gerade oder Ebene. So wie nun der Schwerpunct \(O\) des Systems derjenige Punct ist, für welchen das Moment kleiner ist, wie für jeden anderen Punct, so wird es auch im Allgemeinen unter allen Ebenen eine und nur eine geben, für welche das Moment des Systems ein Minimum ist, und die man daher bei einem symmetrischen \NFolio{MB2}{578}Systeme als die sich selbst entsprechende Ebene annehmen kann. Diese eine Ebene wird aber durch \(O\) zu legen sein, weil, wenn die Ebene \(\varepsilon'\) nicht durch \(O\) geht, und mit ihr die durch \(O\) gehende Ebene \(\varepsilon\) parallel ist, das Moment für \(\varepsilon'\) um das Quadrat des gegenseitigen Abstandes der \(\varepsilon\) und \(\varepsilon'\), multiplicirt mit der Anzahl der Puncte des Systems, grösser ist, als das Moment für \(\varepsilon\). Ist nämlich \(P\) einer der \(n\) Puncte des Systems, und sind \(Q\) und \(Q'\) die mit \(P\) in einer Geraden liegenden Fusspuncte der von \(P\) auf \(\varepsilon\) und \(\varepsilon'\) gefällten Perpendikel, so hat man
\[PQ'=PQ+QQ',\]
folglich
\[PQ'^{2}=PQ^{2}+QQ'^{2}+2QQ'.PQ,\]
und
\[\sum(PQ'^{2})=\sum(PQ^{2})+n.QQ'^{2}+2QQ'.\sum(PQ).\]
Nach der Natur des Schwerpunctes ist aber
\[\sum(PQ)=0;\]
folglich u. s. w.

Bezeichnet man ferner die Momente des Systems in Bezug auf den Punct \(O\), auf eine Gerade \(l\) und auf eine Ebene \(\varepsilon\) resp. mit \([O]\), \([l]\) und \([\varepsilon]\), so ersieht man leicht, dass, wenn \(l\) und \(\varepsilon\) sich in \(O\) rechtwinklig schneiden,
\[[l]+[\varepsilon]=[O]\]
ist, und dass daher gleichzeitig \([l]\) ein Maximum und \([\varepsilon]\) ein Minimum wird. Es ist aber \([l]\) nichts anderes, als das in der Mechanik sogenannte Moment der Trägheit für die Axe \(l\), wenn jedem Puncte des Systems eine Masse \(=1\) beigelegt wird; und man weiss, dass unter allen durch einen und denselben Punct zu legenden Axen es im Allgemeinen eine und nur eine gibt, für welche das Moment der Trägheit ein Maximum ist. Die Ebene, um welche es sich handelt, wird daher diejenige sein, welche die Axe, für welche unter allen durch \(O\) zu legenden Axen das Moment der Trägheit des Systems ein Maximum ist, rechtwinklig in \(O\) schneidet.

Es kann jedoch, wie die Mechanik lehrt, auch der Fall eintreten, dass nicht bloss für eine, sondern für alle durch \(O\) gehende und in einer gewissen Ebene liegende Axen die Momente gleich gross und grösser als für jede andere durch \(O\) gelegte Axe sind; und alsdann würde man diese Ebene selbst, für welche das Moment grösser als für jede andere durch \(O\) gehende Ebene sein würde, als die in der Gleichung sich selbst entsprechende \(\varepsilon\) zu nehmen haben.

Mit Ausschluss des allerdings noch möglichen Falles, dass für alle durch \(O\) zu legenden Axen und folglich auch für alle durch \(O\) \NFolio{MB2}{579}zu legenden Ebenen die Momente gleich gross sind, kann demnach bei jedem System von Puncten eine in ihrer Art einzige und daher in der Gleichung für eine symmetrische Figur sich selbst entsprechende Ebene \(\varepsilon\) vorausgesetzt, damit aber die Entwickelung der Eigenschaften der Figur in verschiedenen Fällen erleichtert werden. --- Um letzteres noch rücksichtlich der im vorigen §. gestellten Aufgabe kurz anzudeuten, so hat man zunächst auf die dort geschehene Weise darzuthun, dass je zwei nächstfolgende Puncte der Reihe \(A\), \(B\), \(C\), \(\ldots\), \(N\) auf verschiedenen Seiten der supponirten Ebene \(\varepsilon\) liegen müssen, und daraus zu schliessen, dass \(n\) gerade sein muss; worauf nur noch übrig bleibt, von \(A\), \(B\), \(\ldots\), \(N\) auf \(\varepsilon\) Perpendikel zu fällen und gleichfalls, wie dort, zu zeigen, dass diese Perpendikel gleich lang sein, und ihre Fusspuncte ein reguläres \(n\)-Eck bilden müssen.

\SecKey{NII-s12}§. 12. \Sp{Die Construction der Gleichung \((\alpha)\) im Raume}, als welche nach dem Vorhergehenden nur bei einer geraden Anzahl \(n\), \(=2m\), der Puncte \(A\), \(B\), \(\ldots\), \(N\) ausführbar ist, kann \Sp{in dem Falle, wenn \(m\) ungerade ist}, auch dadurch bewerkstelligt werden, dass man von dem in einer Ebene \((\varepsilon)\) construirten regulären \(m\)-Eck statt von einem \(n\)- oder \(2m\)-Eck ausgeht. Denn jedes \(m\)-Eck lässt sich auch als ein \(2m\)-Eck betrachten, dessen \(m\) letzte Ecken mit seinen \(m\) ersten der Reihe nach zusammenfallen. Wird aber \(m\) ungerade angenommen, so werden von den \(2m\) gleich langen Perpendikeln, welche man in den Ecken des als ein \(2m\)-Eck betrachteten \(m\)-Ecks \(A_1B_1\ldots N_1\) der Reihe nach abwechselnd auf der einen und der anderen Seite von \(\varepsilon\) zu errichten hat, das erste und das \(m^{\text{te}}\) auf einerlei Seite von \(\varepsilon\) liegen, und folglich das erste und das \((m+1)^{\text{te}}\), welche beide in \(A_1\) zu errichten sind, desgleichen das in \(B_1\) zu errichtende zweite und \((m+2)^{\text{te}}\), u. s. w. entgegengesetzte Richtungen haben, so dass auch bei dieser Construction die Endpuncte der \(2m\) Perpendikel, d. i. die \(n\) Puncte \(A\), \(B\), \(\ldots\), \(N\) der Gleichung \((\alpha)\), sämmtlich verschiedene Stellen einnehmen.

So kann z. B., wenn \(m=3\) gesetzt wird, die durch die Gleichung
\[\begin{aligned}&ABCDEF\\=-&BCDEFA\end{aligned}\]
bedingte Figur nicht bloss dadurch erhalten werden, dass man in einer etwa horizontalen Ebene ein reguläres Sechseck \(A_1B_1\ldots F_1\) beschreibt und die gleich langen, abwechselnd nach oben und unten errichteten Verticallinien \(A_1A\), \(B_1B\), \(\ldots\), \(F_1F\) zieht, sondern auch mit Hülfe eines regulären horizontalen Dreiecks \(A_1B_1C_1\) und der \NFolio{MB2}{580}abwechselnd nach oben und unten gerichteten gleich langen Verticallinien \(A_1A\), \(B_1B\), \(C_1C\), \(A_1D\), \(B_1E\), \(C_1F\).

Dagegen lässt sich die Gleichung
\[\begin{aligned}&ABCD\\=-&BCDA,\end{aligned}\]
wobei \(m=2\) ist, nur durch ein in \(\varepsilon\) beschriebenes Quadrat \(A_1B_1C_1D_1\) construiren, nicht durch ein blosses Zweieck \(A_1B_1\), indem hier die Endpuncte \(A\) und \(C\) (\(B\) und \(D\)) der in \(A_1\) (\(B_1\)) errichteten Perpendikel zusammenfallen würden.

\SecKey{NII-s13}§. 13. Nach \Go{or-NII-s9}{§. 9} gibt die Gleichung \((\alpha)\), wenn sie in einer Ebene construirt wird, ein reguläres Vieleck \(AB\ldots N\), so wie umgekehrt, wenn \(A\), \(B\), \(\ldots\), \(N\) die auf einander folgenden Ecken eines regulären Vielecks sind, zwischen ihnen die Gleichung \((\alpha)\) statt hat. Wir können daher diese Gleichung, dafern ihre Construction in einer Ebene verlangt wird, auch geradezu als die Definition eines regulären Vielecks ansehen. Da wir aber jetzt dieselbe Gleichung auch dergestalt zu construiren gelernt haben, dass ihre Puncte nicht in einer Ebene begriffen sind, so scheint es sachgemäss, den Begriff eines regulären Vielecks zu erweitern und ihn auf alle Figuren auszudehnen, welche der Gleichung \((\alpha)\) Genüge thun.

\emph{Ganz allgemein haben wir hiernach ein Vieleck regulär zu nennen, wenn je zwei Seiten desselben (wie \(AB\) und \(BC\)) und je zwei Diagonalen desselben, welche gleich viel Seiten überspannen (wie \(AC\) und \(BD\), \(AD\) und \(BE\), u. s. w.), einander gleich sind}, indem von einer sattsamen Anzahl solcher Gleichheiten die Gleichung \((\alpha)\) eine Folge ist. So ist z. B. das Viereck \(ABCD\) regulär, wenn
\[AB=BC=CD=DA\text{ und }AC=BD\]
ist; und hiermit wird eben so wohl das nicht ebene reguläre, als das ebene reguläre Viereck (Quadrat) definirt.

\SecKey{NII-s14}§. 14. Von den nicht ebenen regulären Vielecken gibt es nach \Go{or-NII-s10}{§. 10} und \Go{or-NII-s12}{§. 12} zweierlei Formen, die wir im Folgenden durch die Zusätze »\Sp{von der ersten, von der zweiten Art}« unterscheiden wollen. \emph{Ein nicht ebenes reguläres Vieleck \(\Pi\) von der ersten (zweiten) Art wird daher dasjenige sein, bei welchem das zu seiner Construction in der Ebene \(\varepsilon\) zu Hülfe genommene Vieleck eben so viel (halb so viel) Ecken als \(\Pi\) selbst hat.}

Bei einem ebenen regulären Vieleck kann die Eckenzahl jede beliebige sein; bei einem nicht ebenen nur eine gerade Zahl, und zwar bei einem nicht ebenen der ersten Art jede beliebige gerade \NFolio{MB2}{581}Zahl, bei einem nicht ebenen der zweiten Art nur das Doppelte einer ungeraden Zahl.

Umgekehrt schliessen wir hieraus: Ein reguläres Vieleck, dessen Eckenzahl \(n=3\), \(5\), \(7\), \(\ldots\), \(2m+1\), kann nur auf eine Weise construirt werden, nämlich als ein ebenes; auf doppelte Weise, wenn \(n=4\), \(8\), \(12\), \(\ldots\), \(4m\), nämlich als ein ebenes und ein nicht ebenes der ersten Art; auf dreifache Weise endlich, wenn \(n=6\), \(10\), \(14\), \(\ldots\), \(4m+2\), indem es dann sowohl ein ebenes, als ein nicht ebenes der ersten und auch der zweiten Art sein kann.

Man vergleiche hierzu die nachstehenden auf \(n=3\), \(4\), \(5\), \(6\) bezüglichen Figuren, die in der Art entworfen worden sind, dass die den Fällen \(n=4\), \(6\) entsprechenden räumlichen regulären \(n\)-Ecke stereographisch auf ihre sich selbst entsprechende Ebene \(\varepsilon\) (vergl. \Go{or-NII-s10}{§§. 10}--\Go{or-NII-s12}{12}) projicirt wurden.

\Figs{\OneFig{MB2_581.1_7}{1--7}}
\SecKey{NII-s15}§. 15. So wie die Ecken eines regulären Vielecks in einem Kreise liegen, und der Mittelpunct dieses Kreises der Mittelpunct des Vielecks heisst, so sind die Ecken eines nicht ebenen regulären Vielecks (\(2m\)-Ecks) in einer Kugelfläche enthalten, und der Mittelpunct der letzteren soll der \Sp{Mittelpunct des Vielecks} genannt werden. Da ferner die \(2m\) Ecken eines solchen in zwei Systeme von je \(m\) Ecken zerfallen, deren jedes, als ein ebenes reguläres \(m\)-Eck, in einem Kreise der Kugelfläche liegt, und da diese zwei Kreise eine gemeinsame Axe haben, so nenne man diese Axe, als von welcher alle \(2m\) Ecken gleich weit abliegen, die \Sp{Axe} oder \NFolio{MB2}{582}die \Sp{Mittellinie des \(2m\)-Ecks}. Endlich heisse die Ebene des dieser Axe zugehörigen grössten Kreises oder die durch den Mittelpunct des \(2m\)-Ecks gehende, im Obigen mit \(\varepsilon\) bezeichnete und die Axe rechtwinklig schneidende Ebene, von welcher die zwei Systeme von je \(m\) Ecken zu verschiedenen Seiten gleich weit entfernt sind, die \Sp{Mittelebene des \(2m\)-Ecks}.

Man bemerke überdies, dass, weil je zwei nächstfolgende Ecken des nicht ebenen \(2m\)-Ecks auf verschiedenen Seiten seiner Mittelebene liegen, die Mittelpuncte aller seiner Seiten in der Mittelebene begriffen sind, und dass, wenn das \(2m\)-Eck von der zweiten Art, diese Mittelpuncte paarweise zusammenfallen, nämlich die Mittelpuncte der ersten und der \((m+1)^{\text{ten}}\) Seite, der zweiten und der \((m+2)^{\text{ten}}\), u. s. w., also überhaupt die Mittelpuncte je zweier Gegenseiten.

Eine besondere Beachtung verdient bei nicht ebenen \(2m\)-Ecken noch das System der \(m\) \Sp{Hauptdiagonalen}, d. i. derjenigen, welche zwei Gegenecken des \(2m\)-Ecks, die \(i^{\text{te}}\) und die \((m+i)^{\text{te}}\), mit einander verbinden. Je zwei Gegenecken liegen auf einerlei oder verschiedenen Seiten der Mittelebene, jenachdem \(m\) gerade oder ungerade ist, und man ersieht hieraus leicht, dass bei einem \(2m\)-Eck der ersten Art, wenn \(m\) ungerade ist, alle die \(m\) Hauptdiagonalen, eben so wie bei einem ebenen \(2m\)-Eck, vom Mittelpuncte des \(2m\)-Ecks halbirt werden; dass sie aber, wenn \(m\) gerade ist, parallel mit der Mittelebene sind und von der Axe abwechselnd in den Mittelpuncten des einen und des anderen ebenen \(m\)-Ecks, in welche das nicht ebene \(2m\)-Eck zerlegbar ist, rechtwinklig halbirt werden. Gehört endlich das \(2m\)-Eck zur zweiten Art, so ist \(m\) ungerade, und die \(m\) Hauptdiagonalen werden von der Mittelebene rechtwinklig halbirt. --- Sämmtliche \(m\) Hauptdiagonalen eines nicht ebenen regulären \(2m\)-Ecks werden daher entweder vom Mittelpuncte oder rechtwinklig von der Mittellinie, oder rechtwinklig von der Mittelebene halbirt, oder mit anderen Worten:

\emph{Je zwei Gegenecken eines nicht ebenen regulären Vielecks haben entweder gegen den Mittelpunct, oder gegen die Mittellinie, oder gegen die Mittelebene des Vielecks eine symmetrische Lage.} (Vergl. \Go{or-NII-s24}{§. 24}.)

\NFolio{MB2}{583}\Head{\HeadMark{NII-h2129}{IV. Construction einer mehr als einen Cykel enthaltenden Gleichung in einer Geraden und in einer Ebene}IV. Construction einer mehr als einen Cykel enthaltenden Gleichung in einer Geraden und in einer Ebene.}
\SecKey{NII-s16}§. 16. Bei einer in einer Geraden zu construirenden Gleichung können die Cykeln nur ein- und zweigliedrig sein (\Go{or-NII-s8}{§. 8}). Sei \(A=A\) einer der eingliedrigen, und seien \(BC=CB\), \(DE=ED\), u. s. w. die zweigliedrigen Cykeln einer solchen Gleichung, also die Gleichung selbst
\[\begin{aligned}&ABCDE\ldots\\={}&ACBED\ldots\end{aligned}\]

Hiernach ist \(AB=AC\), \(AD=AE\), u. s. w. Die Paare von Puncten, welche die zweigliedrigen Cykeln bilden, haben daher einen gemeinsamen Mittelpunct, und dieser ist zugleich der Ort des einen eingliedrigen Cykel bildenden Punctes, wenn anders ein solcher in der Gleichung vorhanden ist. Auch kann nur ein eingliedriger Cykel in der Gleichung vorkommen, indem sonst mehrere verschieden bezeichnete Puncte zusammenfallen würden (\Go{or-NII-s8}{§. 8}).

\emph{Die Puncte einer symmetrischen Figur in einer Geraden sind demnach paarweise von einem und demselben Puncte der Geraden --- dem Schwerpuncte ihrer aller --- zu verschiedenen Seiten gleich weit entfernt.}

\SecKey{NII-s17}§. 17. Suchen wir jetzt eine aus zwei Cykeln bestehende Gleichung zu construiren, von denen ein jeder mehr als zwei Glieder hat. Die Puncte des einen Cykels seien \(A\), \(B\), \(C\), \(\ldots\), \(N\), die des anderen \(A'\), \(B'\), \(C'\), \(\ldots\), \(N'\); die Anzahl der ersteren Puncte nenne man \(n\), die der letzteren \(n'\), und \(O\) sei der Schwerpunct aller \(n+n'\) Puncte. Die zu construirende Gleichung ist hiernach
\[\begin{aligned}&OAB\ldots NA'B'\ldots N'\\={}&OBC\ldots AB'C'\ldots A',\end{aligned}\tag{\(a\)}\]
woraus wir zunächst schliessen, dass \(ABC\ldots N\) ein reguläres \(n\)-Eck und \(A'B'C'\ldots N'\) ein reguläres \(n'\)-Eck ist, und dass beide Vielecke einen gemeinsamen Mittelpunct \(O\) haben.

Soll nun die Gleichung \((a)\) in einer Ebene construirt werden, so sind beide Seiten der Gleichung
\[\begin{aligned}&OAB\ldots N\\={}&OBC\ldots A\end{aligned}\] \NFolio{MB2}{584}einerlei Sinnes (\Go{or-NII-s9}{§. 9} zu Ende); mithin haben auch beide Seiten von \((a)\) (\Go{or-NII-s3}{§. 3}), folglich auch die nach \((a)\) einander gleichen Winkel \(AOA'\) und \(BOB'\) einerlei Sinn, und es ist daher
\[AOA'+A'OB=A'OB+BOB',\]
d. i.
\[AOB=A'OB'.\]
Die zwei regulären Vielecke haben daher einander gleiche und gleichsinnige Centriwinkel. Dieses ist aber nur dann möglich, und \emph{die Gleichung \((a)\) kann folglich nur dann in einer Ebene construirt werden, wenn \(n'=n\), also wenn die zwei Cykeln der Gleichung gleichvielgliedrig, es sei \(n\)-gliedrig, sind.} Der gemeinsame Centriwinkel ist alsdann \(=m.360^{\circ}:n\), wo \(m\) eine Zahl bedeutet, welche mit \(n\) keinen Factor gemein hat (\Go{or-NII-s9}{§. 9}).

Zur Construction der Figur selbst können der gemeinsame Mittelpunct \(O\) und der gemeinsame Sinn beider \(n\)-Ecke, eine Ecke \(A\) des einen und eine Ecke \(A'\) des anderen \(n\)-Ecks und die Zahl \(m\) nach Willkür bestimmt werden. Denn sind diese Bestimmungen gemacht, so beschreibe man um \(O\) als Mittelpunct mit \(OA\) und \(OA'\) als Halbmessern zwei Kreise, theile das \(m\)-fache eines jeden derselben resp. von \(A\) und \(A'\) aus nach einerlei Sinne zu in \(n\) gleiche Theile und schreibe an die Theilpuncte in ihrer Folge resp. die Buchstaben \(B\), \(C\), \(\ldots\), \(N\) und \(B'\), \(C'\), \(\ldots\), \(N'\), und es wird die somit gebildete Figur der Gleichung \((a)\) Genüge thun.

\SecKey{NII-s18}§. 18. Aus dem Voranstehenden erhellt von selbst, dass auch bei einer aus drei oder mehreren mehr als zweigliedrigen Cykeln zusammengesetzten Gleichung, wenn sie in einer Ebene construirt werden soll, jeder Cykel gleich viel Glieder, \(=n\), haben muss, dass alle diese Cykeln durch eben so viel reguläre concentrische \(n\)-Ecke darzustellen sind, dass der gemeinschaftliche Mittelpunct dieser \(n\)-Ecke und eine Ecke von jedem willkürlich in der Ebene angenommen werden können, und dass damit und nach Festsetzung des gemeinsamen Centriwinkels, \(=m.360^{\circ}:n\), und des gemeinsamen Sinnes, nach welchem die Ecken in jedem der \(n\)-Ecke auf einander folgen sollen, alle übrigen in der Gleichung enthaltenen Puncte vollkommen bestimmt sind; dass endlich in der Gleichung auch noch ein eingliedriger Cykel vorkommen kann, dessen Punct der gemeinsame Mittelpunct der \(n\)-Ecke ist.

\SecKey{NII-s19}§. 19. Eine besondere Betrachtung haben wir noch dem im Vorigen ausgeschlossenen Falle zu widmen, wenn in der in einer Ebene zu construirenden Gleichung zweigliedrige Cykeln vorkommen. Denn \NFolio{MB2}{585}man sieht leicht, dass ein zweigliedriger und ein mehrgliedriger Cykel nicht zusammen in einer Gleichung bestehen können. Denn würde z. B.
\[\begin{aligned}&OABA'B'C'\\={}&OBAB'C'A'\end{aligned}\]
gesetzt, so wäre \(A'B'C'\) ein gleichseitiges Dreieck, und \(O\) dessen Schwerpunct. Ferner wären beide Seiten der Gleichung einerlei Sinnes, da dieses \(A'B'C'\) und \(B'C'A'\) sind, folglich (\Go{or-NII-s17}{§. 17}) der Winkel
\[AOB=A'OB'=120^{\circ}.\]
Die Puncte \(O\), \(A\), \(B\) würden daher nicht in einer Geraden liegen, und folglich \(O\) nicht der Schwerpunct von \(A\), \(B\), \(A'\), \(B'\), \(C'\) sein können.

Eine Gleichung mit mehreren bloss zweigliedrigen Cykeln, wie
\[\begin{aligned}&OABA'B'A''B''\ldots\\={}&OBAB'A'B''A''\ldots,\end{aligned}\tag{\(b\)}\]
lässt sich nun allerdings auf ganz analoge Art, wie in \Go{or-NII-s18}{§. 18} eine Gleichung, deren Cykeln insgesammt dreigliedrig, oder insgesammt viergliedrig, u. s. w. sind, construiren, indem man nämlich den Zweiecken \(AB\), \(A'B'\), \(A''B''\), \(\ldots\) einen gemeinsamen Mittelpunct \(O\) gibt und daher nach willkürlicher Annahme von \(O\), \(A\), \(A'\), \(\ldots\) in der Ebene die Puncte \(B\), \(B'\), \(\ldots\) also bestimmt, dass man in den Verlängerungen von \(AO\), \(A'O\), \(A''O\), \(\ldots\) die Linien \(OB=AO\), \(OB'=A'O\), \(OB''=A''O\), \(\ldots\) macht. Da indessen aus der Gleichung
\[OAB=OBA\]
nicht ohne Weiteres geschlossen werden kann, dass \(O\) der Mittelpunct des Zweiecks \(AB\) ist, sondern nur, dass \(O\) von \(A\) und \(B\) gleich weit entfernt liegt, während bei der Gleichung
\[OAB\ldots N=OBC\ldots A\]
\(O\) der Mittelpunct des regulären Vielecks \(AB\ldots N\) ist, so lässt sich erwarten, dass es für \((b)\) noch eine andere Constructionsart geben wird, bei welcher die Mittelpuncte von \(AB\), \(A'B'\), \(A''B''\), \(\ldots\) nicht zusammenfallen.

In der That entspricht jeder dieser Mittelpuncte in \((b)\) sich selbst (\Go{or-NII-s2}{§. 2}), und man hat daher, wenn man sie resp. mit \(M\), \(M'\), \(M''\), \(\ldots\) bezeichnet:
\[\begin{aligned}&MABM'A'B'M''A''B''\ldots\\={}&MBAM'B'A'M''B''A''\ldots\end{aligned}\]

Hiernach ist der Winkel
\NFolio{MB2}{586}\[\EqKey{or-eq-2140-1}M'MA=M'MB,\tag{1}\]
\[\EqKey{or-eq-2140-2}M''MA=M''MB,\tag{2}\]
u. s. w. Da aber \(M\) mit den Puncten \(A\), \(B\) in gerader Linie und zwischen ihnen liegt, so ist in Folge von \Go{or-eq-2140-1}{(1)}
\[M'MA=M'MB=90^{\circ},\]
also \(MM'\) auf \(AB\) perpendiculär; ebenso wegen \Go{or-eq-2140-2}{(2)} \(MM''\) auf \(AB\) perpendiculär; u. s. w. Die Mittelpuncte \(M\), \(M'\), \(M''\), \(\ldots\) liegen daher in einer Geraden, welche auf \(AB\) und aus ähnlichem Grunde auf jeder der übrigen Linien \(A'B'\), \(A''B''\), \(\ldots\) perpendiculär steht; oder anders ausgedrückt: die Linien \(AB\), \(A'B'\), \(A''B''\), \(\ldots\) werden von einer und derselben Geraden rechtwinklig halbirt. Wie hiernach, wenn diese Gerade, die \Sp{Mittellinie}, und von jedem der Punctepaare \(A\) und \(B\), \(A'\) und \(B'\), \(\ldots\) der eine Punct beliebig gegeben sind, die übrigen Puncte der Paare gefunden werden können, ist von selbst klar.

\SecKey{NII-s20}§. 20. \Sp{Zusätze}. \emph{a}) Da die Mittelpuncte von \(AB\), \(A'B'\), \(\ldots\) entweder zusammenfallen, oder nicht, so ist ausser den zwei jetzt angegebenen Constructionsarten der Gleichung \((b)\) nicht noch eine dritte möglich. Bei der ersten liegen die Puncte der Figur paarweise gegen einen Punct, bei der zweiten paarweise gegen eine Gerade symmetrisch.

\emph{b}) Bei der ersten Constructionsart haben die zwei einander entsprechenden Dreiecke \(OAA'\) und \(OBB'\) ersichtlich einerlei Sinn, und daher die zwei Seiten von \((b)\) einerlei Zeichen. Bei der zweiten Art dagegen sind die zwei einander entsprechenden Dreiecke \(M'MA\) und \(M'MB\) verschiedenen Sinnes, und daher auch die zwei Seiten von \((b)\) einander entgegengesetzt. Hiermit hängt zusammen, dass bei der ersten Art die Figur durch eine Drehung von \(180^{\circ}\) in der Ebene selbst um den Punct \(O\) mit sich zur Coïncidenz (\(A\) mit \(B\), \(A'\) mit \(B'\), \(\ldots\)) gebracht werden kann, während bei der zweiten Art eine Drehung der Figur um \(180^{\circ}\) um die Mittellinie als Axe Coïncidenz bewirkt.

\emph{c}) Eine bloss aus zweigliedrigen Cykeln bestehende Gleichung, sowie eine Gleichung, in welcher zu den zweigliedrigen noch ein eingliedriger Cykel hinzutritt, kann auf beiderlei Art construirt werden. Bei der ersten Art ist der Punct des eingliedrigen Cykels der gemeinsame Mittelpunct der Punctepaare; bei der zweiten Art ist er ein beliebiger Punct der Mittellinie, weil jeder Punct derselben sich selbst entspricht. Eine Gleichung mit zweigliedrigen und \NFolio{MB2}{587}zwei oder mehreren eingliedrigen Cykeln lässt sich aber nur auf die zweite Art construiren, wobei die Puncte der eingliedrigen Cykeln willkürliche Puncte der Mittellinie sind.

\ShortRule
\Head{\HeadMark{NII-h2145}{V. Construction einer aus mehreren Cykeln zusammengesetzten Gleichung im Raume}V. Construction einer aus mehreren Cykeln zusammengesetzten Gleichung im Raume.}
\SecKey{NII-s21}§. 21. Auch hier wollen wir zunächst eine aus zwei mehr als zweigliedrigen Cykeln, einem \(n\)-gliedrigen und einem \(n'\)-gliedrigen, bestehende Gleichung
\[\EqKey{or-eq-2146-a}\begin{aligned} &AB\ldots NA'B'\ldots N' \\ ={}&BC\ldots AB'C'\ldots A' \end{aligned} \tag{\(a\)}\]
zu construiren suchen.

Am leichtesten werden wir das dabei einzuschlagende Verfahren mit Hülfe der durch den Schwerpunct \(O\) gehenden und sich selbst entsprechenden Mittelebene \(\varepsilon\) des Systems der \(n+n'\) Puncte (\Go{or-NII-s11}{§. 11}) finden. In der That, bezeichnen wir die Fusspuncte der von \(A\), \(B\), \(C\), \(\ldots\), \(N\), \(A'\), \(B'\), \(C'\), \(\ldots\), \(N'\) auf \(\varepsilon\) gefällten Perpendikel mit \(\mathrm{A}\), \(\mathrm{B}\), \(\Gamma\), \(\ldots\), \(\mathrm{N}\), \(\mathrm{A}'\), \(\mathrm{B}'\), \(\Gamma'\), \(\ldots\), \(\mathrm{N}'\), so wird, weil zufolge der Gleichung \Go{or-eq-2146-a}{(\(a\))} \(B\) dem \(A\), \(C\) dem \(B\), \(\ldots\) entspricht, auch \(\mathrm{B}\) dem \(\mathrm{A}\), \(\Gamma\) dem \(\mathrm{B}\), \(\ldots\) entsprechen, und es wird daher
\[\EqKey{or-eq-2147-aS}\begin{aligned} &\varepsilon OAB\ldots NA'B'\ldots N'\mathrm{A}\mathrm{B}\ldots \mathrm{N}\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}' \\ ={}&\varepsilon OBC\ldots AB'C'\ldots A'\mathrm{B}\Gamma\ldots \mathrm{A}\mathrm{B}'\Gamma'\ldots \mathrm{A}' \end{aligned} \tag{\(a^{*}\)}\]
sein. Hiernach aber sind \(\mathrm{A}\mathrm{B}\ldots \mathrm{N}\) und \(\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}'\) zwei in \(\varepsilon\) enthaltene reguläre Vielecke, welche \(O\) zum gemeinsamen Mittelpuncte, einerlei Sinn, gleiche Centriwinkel und daher gleich viel, \(=n\), Ecken haben (\Go{or-NII-s17}{§. 17}). \emph{Mithin haben auch die zwei nach \Go{or-eq-2146-a}{(\(a\))} regulären Vielecke \(AB\ldots N\) und \(A'B'\ldots N'\) einerlei Eckenzahl}, \(=n\), und es bleibt nur noch die gegenseitige Lage und Beschaffenheit dieser zwei \(n\)-Ecke zu bestimmen übrig.

Zufolge \Go{or-eq-2147-aS}{(\(a^{*}\))} ist die Figur \(\varepsilon AA'=\varepsilon BB'\). Wenn daher \(A\) und \(A'\) auf einerlei (verschiedenen) Seite von \(\varepsilon\) sind, so sind \(B\) und \(B'\) auf einerlei (verschiedenen) Seite von \(\varepsilon\), woraus leicht weiter folgt, dass, jenachdem \(A\) und \(B\) auf einerlei oder verschiedenen Seiten von \(\varepsilon\) sind, auch \(A'\) und \(B'\) auf einerlei oder verschiedenen Seiten von \(\varepsilon\) liegen.

Im \Sp{ersteren Falle} liegen wegen
\NFolio{MB2}{588}\[\varepsilon AB=\varepsilon BC=\ldots=\varepsilon NA\]
alle \(n\) Ecken \(A\), \(B\), \(\ldots\), \(N\) auf einerlei Seite von \(\varepsilon\), und desgleichen wegen
\[\varepsilon A'B'=\varepsilon B'C'=\ldots=\varepsilon N'A'\]
alle \(n\) Ecken \(A'\), \(B'\), \(\ldots\), \(N'\) auf einerlei Seite von \(\varepsilon\). Deshalb, und weil \(\mathrm{A}A\), \(\mathrm{B}B\), \(\ldots\) \(\mathrm{N}N\) auf \(\varepsilon\) rechtwinklig stehen und nach \Go{or-eq-2147-aS}{(\(a^{*}\))} einander gleich sind, ist \(AB\ldots N\) ein ebenes, mit \(\varepsilon\) paralleles reguläres \(n\)-Eck, dessen Mittelpunct in die durch \(O\) gehende und auf \(\varepsilon\) perpendiculäre Mittellinie (die Axe des \(n\)-Ecks) fällt, dessen Sinn einerlei mit dem von \(\mathrm{A}\mathrm{B}\ldots \mathrm{N}\), und dessen Centriwinkel dem desselben \(n\)-Ecks gleich ist. Ebenso ist \(A'B'\ldots N'\) ein ebenes, mit \(\varepsilon\) paralleles, reguläres \(n\)-Eck, dessen Axe, dessen Sinn und dessen Centriwinkel dieselben sind, wie die von \(\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}'\). Da nun \(\mathrm{A}\mathrm{B}\ldots \mathrm{N}\) und \(\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}'\) einerlei Axe und Sinn und gleiche Centriwinkel haben (\Go{or-NII-s17}{§. 17}), so schliessen wir, dass in diesem ersten Falle \(AB\ldots N\) und \(A'B'\ldots N'\) zwei ebene reguläre \(n\)-Ecke sind, denen eine gemeinsame Axe, einerlei Sinn und gleiche Centriwinkel zukommen.

Im \Sp{zweiten Falle}, in welchem \(A\) und \(B\), also auch \(A'\) und \(B'\) auf verschiedenen Seiten von \(\varepsilon\) liegen, und welcher daher (\Go{or-NII-s10}{§. 10}) nur dann eintreten kann, wenn \(n\) eine gerade Zahl ist, in diesem Falle sind \(AB\ldots N\) und \(A'B'\ldots N'\) zwei nicht ebene reguläre \(n\)-Ecke, die einerlei Mittelpunct \(O\) und einerlei Mittelebene \(\varepsilon\), also auch einerlei Axe haben, und deren Projectionen auf die Mittelebene zwei reguläre Vielecke \(\mathrm{A}\mathrm{B}\ldots \mathrm{N}\) und \(\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}'\) von einerlei Sinn und gleichen Centriwinkeln \(\mathrm{A}O\mathrm{B}\) und \(\mathrm{A}'O\mathrm{B}'\) sind. --- Ist \(n\) das Doppelte einer ungeraden Zahl, und wird, wie es dann möglich ist (\Go{or-NII-s12}{§. 12}), das eine der beiden \(n\)-Ecke, \(AB\ldots N\), als ein nicht ebenes der zweiten Art construirt, so ist \(\mathrm{A}\mathrm{B}\ldots \mathrm{N}\) ein \(\frac{1}{2}n\)-Eck, und es muss wegen der Gleichheit der Centriwinkel in der Projection auch \(\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}'\) ein \(\frac{1}{2}n\)-Eck, folglich auch \(A'B'\ldots N'\) ein nicht ebenes \(n\)-Eck der zweiten Art sein. --- Zugleich ersieht man aus der zufolge \Go{or-eq-2147-aS}{(\(a^{*}\))} stattfindenden, und auch dann noch, wenn \(\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}'\) ein \(\frac{1}{2}n\)-Eck ist, bestehenden Gleichung
\[\begin{aligned} &AB\ldots N\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}' \\ ={}&BC\ldots A\mathrm{B}'\Gamma'\ldots \mathrm{A}', \end{aligned}\]
dass sich, wenn \(n\) (\(>2\)) das Doppelte einer ungeraden Zahl ist, auch eine aus einem \(n\)-gliedrigen und einem \(\frac{1}{2}n\)-gliedrigen Cykel bestehende Gleichung, also eine Gleichung mit zwei Cykeln von ungleicher Gliederzahl construiren lässt, indem man nämlich den \(\frac{1}{2}n\)-gliedrigen Cykel durch ein ebenes reguläres \(\frac{1}{2}n\)-Eck \(\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}'\) darstellt, und den \(n\)-gliedrigen durch ein nicht ebenes reguläres \NFolio{MB2}{589}\(n\)-Eck \(AB\ldots N\) der zweiten Art, welches mit dem \(\frac{1}{2}n\)-Eck den Mittelpunct und die Axe gemein hat.

\Sp{Zusatz}. Beschreibt man um \(O\) als Mittelpunct mit \(OA\) als Halbmesser eine Kugel, so liegen im ersten der zwei jetzt discutirten Fälle die Puncte \(A\), \(B\), \(\ldots\), \(N\) in einem im Allgemeinen kleineren Kreise der Kugel, und die zwei sphärischen Dreiecke \(ABC\) und \(BCD\) sind gleichsinnig; mithin sind es auch die zwei in der Gleichung \Go{or-eq-2146-a}{(\(a\))} einander entsprechenden Pyramiden \(OABC\) und \(OBCD\), und die zwei Seiten von \Go{or-eq-2146-a}{(\(a\))} haben folglich einerlei Zeichen. Dagegen sind die Zeichen der zwei Seiten verschieden im zweiten Falle, da, wie wir schon wissen (\Go{or-NII-s10}{§. 10}), den zwei Seiten der Gleichung
\[\begin{aligned} &AB\ldots N \\ ={}&BC\ldots A, \end{aligned}\]
dafern sie nicht in einer Ebene construirt wird, entgegengesetzte Zeichen zukommen.

\SecKey{NII-s22}§. 22. Soll eine Gleichung mit drei oder mehreren Cykeln, deren jeder mehr als zweigliedrig ist, im Raume construirt werden, so dürfen wir nur erwägen, dass für je zwei dieser Cykeln das im vorigen §. über eine Gleichung mit zwei Cykeln Gesagte gelten muss, und es erhellt damit Folgendes:

\emph{Jeder Cykel der Gleichung muss im Allgemeinen eine und dieselbe Anzahl, \(=n\), von Gliedern enthalten. Diese Cykeln sind durch eben so viel reguläre \(n\)-Ecke darzustellen, welche eine gemeinsame Axe, und deren rechtwinklige Projectionen auf eine die Axe rechtwinklig schneidende Ebene einerlei Sinn und gleiche Centriwinkel haben. Alle diese \(n\)-Ecke müssen ferner im Allgemeinen von einerlei Art sein, d. h. alle entweder}

\emph{a}) \emph{ebene \(n\)-Ecke, oder}

\emph{b}) \emph{nicht ebene der ersten Art, oder}

\emph{c}) \emph{nicht ebene der zweiten Art,}

\noindent \emph{wozu noch zu bemerken, dass die Mittelpuncte der \(n\)-Ecke bei a) beliebige Puncte der gemeinsamen Axe sein können, bei b) und c) hingegen in einem Puncte \(O\) der Axe zusammenfallen müssen.}

Anlangend die Wahl unter diesen drei Constructionsarten, so kann, was auch \(n\) für eine ganze Zahl (\(>2\)) sein mag, jedes der \(n\)-Ecke als ein ebenes construirt werden; in dem speciellen Falle, wenn \(n\) gerade ist, kann man statt der ebenen \(n\)-Ecke nicht ebene der ersten Art, und in dem noch specielleren, wenn \(n\) das Doppelte einer ungeraden Zahl ist, nicht ebene der zweiten Art anwenden.

\NFolio{MB2}{590}Die bei der Construction selbst nach Willkür zu bestimmenden Stücke sind:

1) eine Ecke von jedem \(n\)-Eck,

2) die gemeinsame Axe der \(n\)-Ecke,

3) der gemeinsame Sinn und

4) der gemeinsame Centriwinkel in der Projection, oder statt des letzteren die gegen \(n\) relative Primzahl \(m\), woraus der Centriwinkel in der Projection bei ebenen \(n\)-Ecken und bei nicht ebenen \(n\)-Ecken der ersten Art
\[=m.360^{\circ}:n,\]
und bei nicht ebenen der zweiten Art
\[=2m.360^{\circ}:n\]
fliesst. Hierzu kommt bei nicht ebenen \(n\)-Ecken

5) der in der Axe enthaltene gemeinsame Mittelpunct \(O\) derselben.

Uebrigens können in einer Gleichung mit \(n\)-gliedrigen Cykeln, sobald \(n\) das Doppelte einer ungeraden Zahl ist, auch noch \(\frac{1}{2}n\)-gliedrige in beliebiger Anzahl mit vorkommen. Die ersteren sind als nicht ebene \(n\)-Ecke der zweiten Art darzustellen, die letzteren als ebene \(\frac{1}{2}n\)-Ecke, welche mit ersteren die Axe und den Mittelpunct \(O\) gemein haben und daher in der Mittelebene liegen.

\SecKey{NII-s23}§. 23. Werden die \(n\)-gliedrigen Cykeln der Gleichung durch ebene \(n\)-Ecke dargestellt, und wird von einem dieser \(n\)-Ecke die eine Ecke, etwa die Ecke \(A\) des \(n\)-Ecks \(AB\ldots N\), in der Axe selbst irgendwo angenommen, so coïncidiren mit dieser Ecke \(A\) die \(n-1\) übrigen \(B\), \(C\), \(\ldots\), \(N\), und die Construction ist dieselbe, als wenn in der Gleichung statt des \(n\)-gliedrigen Cykels
\[AB\ldots N=BC\ldots A\]
der eingliedrige \(A=A\) gestanden hätte.

Ist \(n\) gerade und werden, wie es dann geschehen kann, zur Darstellung der Cykeln nicht ebene \(n\)-Ecke angewendet, so liegt, wenn \(A\) in der Axe genommen wird, auch \(B\) in derselben, und zwar dergestalt, dass \(O\) oder der gemeinschaftliche Mittelpunct der nicht ebenen \(n\)-Ecke auch der Mittelpunct von \(AB\) ist, und die \(n-2\) übrigen Puncte \(C\), \(D\), \(\ldots\), \(N\) des Cykels coïncidiren abwechselnd mit \(A\) und \(B\). Der \(n\)-gliedrige Cykel
\[AB\ldots N=BC\ldots A\]
reducirt sich daher in diesem Falle auf einen zweigliedrigen \(AB=BA\), und nur dann auf einen eingliedrigen \(A=A\), wenn man \(A\) mit \(O\) zusammenfallen lässt. --- Wir ziehen hieraus die Folgerungen:

\NFolio{MB2}{591}1) Eine Gleichung mit einem oder mehreren \(n\)-gliedrigen Cykeln kann auch noch eingliedrige Cykeln in beliebiger Zahl enthalten. Dabei sind die \(n\)-gliedrigen als ebene \(n\)-Ecke zu construiren, und die Puncte der eingliedrigen sind beliebig in der Axe zu nehmen. Ist nur ein eingliedriger Cykel vorhanden, so können die \(n\)-Ecke auch nicht ebene sein, und der Punct des eingliedrigen Cykels ist dann der gemeinsame Mittelpunct \(O\).

2) In einer Gleichung mit \(n\)-gliedrigen Cykeln können in dem Falle, wenn \(n\) gerade ist, auch beliebig viel zweigliedrige mit vorkommen. Die \(n\)-Ecke müssen alsdann einen gemeinsamen Mittelpunct \(O\) haben und jedes von ihnen ist daher nur dann ein ebenes, wenn es in der Mittelebene construirt wird. Die zwei Puncte jedes zweigliedrigen Cykels sind durch zwei gegen \(O\) symmetrisch liegende Puncte der Axe darzustellen.

3) In einer Gleichung mit \(n\)-gliedrigen und zwei oder mehreren eingliedrigen Cykeln kann kein zweigliedriger enthalten sein; und wenn zu den \(n\)-gliedrigen noch ein oder mehrere zweigliedrige hinzutreten, so kann nur ein eingliedriger durch \(O\) auszudrückender Cykel noch statt haben.

\SecKey{NII-s24}§. 24. Es bleibt uns noch übrig zu ermitteln, wie die Construction einer aus nur zweigliedrigen Cykeln zusammengesetzten Gleichung
\[\begin{aligned} &ABA'B'A''B''\ldots \\ ={}&BAB'A'B''A''\ldots \end{aligned}\]
im Raume auszuführen ist. Aehnlicher Weise, wie bei der Construction derselben Gleichung in einer Ebene (\Go{or-NII-s19}{§. 19}), können wir auch hier zuerst annehmen, dass die Mittelpuncte \(M\), \(M'\), \(M''\), \(\ldots\) der Zweiecke \(AB\), \(A'B'\), \(A''B''\), \(\ldots\) in einem Puncte \(O\) zusammenfallen. Alsdann wird man nach willkürlicher Annahme von \(A\), \(A'\), \(A''\), \(\ldots\) und \(O\) die Puncte \(B\), \(B'\), \(B''\), \(\ldots\) finden, wenn man in den Verlängerungen von \(AO\), \(A'O\), \(\ldots\) über \(O\) hinaus die Linien \(OB\), \(OB'\), \(\ldots\) resp. gleich \(AO\), \(A'O\), \(\ldots\) macht.

Die Gleichung kann aber auch ohne Coïncidenz der Mittelpuncte \(M\), \(M'\), \(M''\), \(\ldots\) construirt werden, und dann zeigt sich, wie a. a. O., dass \(MM'\) auf \(AB\) und \(A'B'\), \(MM''\) auf \(AB\) und \(A''B''\), \(M'M''\) auf \(A'B'\) und \(A''B''\), u. s. w. rechtwinklig stehen müssen. Nehmen wir daher, wie in \Go{or-NII-s19}{§. 19}, noch an, dass \(M\), \(M'\), \(M''\), \(\ldots\) in einer Geraden \(l\) liegen, so wird jedes der Zweiecke \(AB\), \(A'B'\), \(\ldots\) von \(l\) rechtwinklig halbirt, und nach willkürlicher Annahme von \(A\), \(A'\), \(\ldots\) und \(l\) ergeben sich \(B\), \(B'\), \(\ldots\) dadurch, dass man von \(A\), \(A'\), \(\ldots\) auf \(l\) Perpendikel \(AM\), \(A'M'\), \(\ldots\) fällt u. s. w.

\NFolio{MB2}{592}Wenn endlich die nicht coïncidirenden Puncte \(M\), \(M'\), \(M''\), \(\ldots\) auch nicht in einer Geraden liegen sollen, so folgt aus der perpendiculären Lage von \(MM'\), \(MM''\), \(MM'''\), \(\ldots\) gegen \(AB\) (\Go{or-NII-s19}{§. 19}), sowie von \(M'M\), \(M'M''\), \(M'M'''\), \(\ldots\) gegen \(A'B'\) u. s. w., dass \(M\), \(M'\), \(M''\), \(\ldots\) in einer die \(AB\), \(A'B'\), \(A''B''\), \(\ldots\) rechtwinklig halbirenden Ebene \(\varepsilon\) enthalten sein müssen, so dass man, wenn \(A\), \(A'\), \(\ldots\) und \(\varepsilon\) beliebig gegeben sind, um \(B\), \(B'\), \(\ldots\) zu finden, von \(A\), \(A'\), \(\ldots\) auf \(\varepsilon\) Perpendikel fällt u. s. w.

\emph{Eine Gleichung mit bloss zweigliedrigen Cykeln lässt sich demnach im Raume auf dreierlei Art construiren, indem man den Punctepaaren der einzelnen Cykel eine symmetrische Lage entweder gegen einen Punct (\(O\)), oder gegen eine Gerade (\(l\)), oder gegen eine Ebene (\(\varepsilon\)) gibt.}

Eine vierte Constructionsart aber gibt es nicht, indem die Mittelpuncte der Zweiecke entweder zusammenfallen, oder in einer Geraden liegen, oder weder das Eine noch das Andere thun.

Wenn wir daher, wie im Folgenden geschehen soll, eine durch zweigliedrige Cykeln ausgedrückte Symmetrie eine \Sp{binäre}, und ähnlicher Weise eine durch dreigliedrige, viergliedrige, u. s. w. Cykeln dargestellte resp. eine \Sp{ternäre}, \Sp{quaternäre}, u. s. w. nennen, so können wir sagen, dass eine binäre Symmetrie im Raume auf dreierlei Art stattfinden könne, nämlich in Bezug auf einen Punct, oder auf eine Gerade, oder auf eine Ebene, --- während bei der binären Symmetrie einer ebenen Figur bloss die beiden ersten Arten möglich waren.

\SecKey{NII-s25}§. 25. \Sp{Zusätze}. \emph{a}) In Rücksicht darauf, dass die Mittelpuncte der Zweiecke bei der ersten Constructionsart zusammenfallen, bei der zweiten beliebig in einer Geraden und bei der dritten beliebig in einer Ebene liegen, erscheint die erste Art als die speciellste, und die dritte Art als die allgemeinste. Man kann aber auch umgekehrt die dritte Art als die speciellste und die erste als die allgemeinste betrachten, indem die Zweiecke \(AB\), \(A'B'\), \(\ldots\) bei der dritten parallel mit \Sp{einer} (auf \(\varepsilon\) perpendiculären) Geraden, bei der zweiten parallel mit \Sp{einer} (auf \(l\) perpendiculären) Ebene sind, und bei der ersten alle möglichen Richtungen haben können.

\emph{b}) Bei der zweiten und der dritten Constructionsart können in der Gleichung noch beliebig viele eingliedrige Cykeln mit enthalten sein, die bei der zweiten durch beliebige Puncte der Mittellinie \(l\) und bei der dritten durch beliebige Puncte der Mittelebene \(\varepsilon\) darzustellen sind. Bei der ersten Art würden diese Puncte mit dem gemeinsamen Mittelpuncte \(O\) der Zweiecke zusammenfallen, und es \NFolio{MB2}{593}kann daher die erste nur dann angewendet werden, wenn in der Gleichung entweder kein, oder nur ein durch \(O\) darzustellender eingliedriger Cykel vorhanden ist.

\emph{c}) Eine Gleichung mit \(n\)-gliedrigen Cykeln wurde, wenn \(n\) gerade und \(>2\) war, im Raume durch ein System regulärer ebener oder nicht ebener \(n\)-Ecke mit einer gemeinsamen Axe dargestellt. Waren die \(n\)-Ecke eben, so konnten ihre Mittelpuncte beliebig in der Axe bestimmt werden; waren sie nicht eben, so fielen ihre Mittelpuncte zusammen. Man gewahrt nun leicht, dass diesen zwei Darstellungsweisen die zweite und die erste der drei jetzt gefundenen Constructionsarten einer Gleichung mit zweigliedrigen Cykeln ganz analog sind. Dagegen hat die dritte Constructionsart unter den Darstellungen einer Gleichung mit mehr als zweigliedrigen Cykeln keine ihr entsprechende, sondern ist eigenthümlicher Natur.

\emph{d}) Die zwei ersten Constructionsarten einer Gleichung mit zweigliedrigen Cykeln haben mit den zwei ihnen entsprechenden Constructionen einer Gleichung mit mehrgliedrigen Cykeln noch dieses gemein, dass die zwei durch die beiden Seiten ersterer Gleichung ausgedrückten Figuren bei der zweiten Art einerlei Sinn haben und bei der ersten Art verschiedenen Sinnes sind. --- Dass auch bei der dritten Art die zwei Figuren nicht zur Deckung gebracht werden können und daher verschiedenen Sinnes sind, erhellt ohne Weiteres.

\ShortRule
\Head{\HeadMark{NII-h2182}{VI. Von den verschiedenen Graden der Symmetrie}VI. Von den verschiedenen Graden der Symmetrie.}
\SecKey{NII-s26}§. 26. Da die Symmetrie einer Figur darin besteht, dass die Figur auf mehr als eine Art sich selbst gleich und ähnlich ist, so wird man einer symmetrischen Figur einen desto höheren Grad von Symmetrie beizulegen haben, je grösser die Anzahl dieser Arten ist. \emph{Wir wollen daher, und weil eine nur auf eine Art sich gleiche und ähnliche Figur noch nicht symmetrisch heisst, den Grad der Symmetrie einer Figur der um die Einheit verringerten Anzahl dieser Arten gleich setzen}, so dass wir z. B. einem System von zwei Puncten, sowie einem gleichschenkligen Dreiecke eine Symmetrie des ersten Grades, einem gleichseitigen Dreiecke eine Symmetrie des fünften Grades zuschreiben.

Um hiernach den Grad der Symmetrie einer Figur in jedem Falle zu bestimmen, erinnere man sich zunächst, dass zwei Figuren \NFolio{MB2}{594}einander gleich und ähnlich zu nennen sind, wenn der gegenseitige Abstand je zweier Puncte der einen Figur dem gegenseitigen Abstande der zwei entsprechenden Puncte in der anderen gleich ist, und dass daher, wenn, wie im Bisherigen, die Symmetrie einer Figur durch eine Gleichung dargestellt wird, in welcher jede der beiden Seiten alle Puncte der Figur, nur in verschiedener Aufeinanderfolge, enthält, alle die partiellen Gleichungen erfüllt sein müssen, welche ausdrücken, dass jedes System zweier Puncte auf der einen Seite der Gleichung dem Systeme der zwei gleichstelligen und damit entsprechenden Puncte auf der anderen Seite gleich ist. Wenn daher von zwei Gleichungen, deren jede auf die besagte Art aus den Puncten einer und derselben Figur besteht, alle aus der zweiten fliessenden partiellen Gleichungen zwischen Punctepaaren auch aus der ersten hervorgehen, so wird man die zweite als eine Folge aus der ersten zu betrachten haben, und es wird mithin nächst der Art, auf welche die Figur zufolge der ersten Gleichung sich gleich und ähnlich ist, auch die durch die zweite Gleichung ausgedrückte Art von Gleichheit und Aehnlichkeit noch statthaben.

\SecKey{NII-s27}§. 27. Wenden wir diese Betrachtungen zuerst auf eine aus einem \(n\)-gliedrigen Cykel bestehende Gleichung an; sei also, indem wir die \(n\) Puncte des Cykels jetzt mit \(A_1\), \(A_2\), \(\ldots\), \(A_n\) bezeichnen,
\[\EqKey{or-eq-2185-I}\begin{aligned} &A_1A_2A_3\ldots A_{n-2}A_{n-1}A_n \\ ={}&A_2A_3A_4\ldots A_{n-1}A_nA_1. \end{aligned} \tag{I}\]

Die aus ihr folgenden partiellen Gleichungen sind:
\[\begin{array}{l} A_1A_2=A_2A_3=A_3A_4=\ldots=A_{n-2}A_{n-1}=A_{n-1}A_n=A_nA_1, \\ A_1A_3=A_2A_4=A_3A_5=\ldots=A_{n-2}A_n=A_{n-1}A_1=A_nA_2, \\ A_1A_4=A_2A_5=A_3A_6=\ldots=A_{n-2}A_1=A_{n-1}A_2=A_nA_3, \\ \hdotsfor{1} \\ \hdotsfor{1} \end{array}\]
Jede aus \Go{or-eq-2185-I}{(I)} fliessende partielle Gleichung ist daher von der Form
\[A_fA_g=A_hA_i,\]
worin \(f\), \(g\), \(h\), \(i\) Zahlen der Reihe \(1\), \(2\), \(\ldots\), \(n\) sind, dergestalt, dass die Differenzen \(g-f\) und \(i-h\) in absolutem Sinne entweder einander gleich sind, oder \(n\) zur Summe haben; in absolutem Sinne aber deswegen, weil \(A_1A_2\) ebensowohl \(=A_3A_2\), als \(=A_2A_3\) ist, u. s. w.

Bedeuten nun \(p\), \(q\), \(r\), \(s\), \(\ldots\) die Zahlen \(1\), \(2\), \(\ldots\), \(n\) in einer anderen Folge genommen, und soll
\NFolio{MB2}{595}\[\EqKey{or-eq-2187-II}\begin{aligned} &A_1A_2A_3A_4\ldots A_n \\ ={}&A_pA_qA_rA_s\ldots \end{aligned} \tag{II}\]
eine aus \Go{or-eq-2185-I}{(I)} fliessende Gleichung sein, so dürfen aus \Go{or-eq-2187-II}{(II)} keine anderen partiellen Gleichungen, als aus \Go{or-eq-2185-I}{(I)} folgen. Es muss daher
\[\begin{array}{l} q-p=r-q=s-r=\ldots=\pm 1, \\ r-p=s-q=\ldots=\pm 2, \\ s-p=\ldots=\pm 3, \\ \hdotsfor{1} \end{array}\]
oder resp.
\[=\pm(n-1),\quad \pm(n-2),\quad \pm(n-3),\quad \ldots\]
sein. Hiernach kann \(p\) willkürlich genommen werden; \(q\) aber ist entweder \(=p+1\), oder \(=p-1\) (oder auch \(=n\) für \(p=1\)).

Setzen wir zuerst \(q=p+1\), so ist auch \(r=q+1\), nicht \(=q-1\), indem sonst \(r-p=0\), und nicht, wie es sein muss, \(=\pm 2\) sein würde; ebenso ist ferner \(s=r+1\), u. s. w., und damit
\[\EqKey{or-eq-2188-IIS}\begin{array}{rlllllll} &A_1&A_2&\ldots A_{n-p+1}&A_{n-p+2}&A_{n-p+3}&\ldots A_n \\ =&A_p&A_{p+1}&\ldots A_n&A_1&A_2&\ldots A_{p-1}. \end{array} \tag{II*}\]
Auf gleiche Art findet sich, wenn wir \(q=p-1\) annehmen,
\[r=q-1,\quad s=r-1,\quad \ldots,\]
wodurch \Go{or-eq-2187-II}{(II)} in
\[\EqKey{or-eq-2188-IISS}\begin{array}{rlllllll} &A_1&A_2&\ldots A_{p-1}&A_p&A_{p+1}&A_{p+2}&\ldots A_n \\ =&A_p&A_{p-1}&\ldots A_2&A_1&A_n&A_{n-1}&\ldots A_{p+1} \end{array} \tag{II**}\]
übergeht. Auch überzeugt man sich leicht, dass weder aus \Go{or-eq-2188-IIS}{(II*)} noch aus \Go{or-eq-2188-IISS}{(II**)} eine partielle Gleichung entspringt, die nicht auch aus \Go{or-eq-2185-I}{(I)} geschlossen werden könnte.

Da nun die Zahl \(p\) in \Go{or-eq-2188-IIS}{(II*)} sowohl, als in \Go{or-eq-2188-IISS}{(II**)}, jeden der Werthe \(1\), \(2\), \(3\), \(\ldots\), \(n\) haben kann, so ist die durch \Go{or-eq-2185-I}{(I)} bedingte Figur auf \(2n\) verschiedene Arten sich gleich und ähnlich, --- den Fall ausgenommen, wenn \(n=2\) ist, als wo die Anzahl dieser Arten gleich \(2\), nicht gleich \(4\) ist. \emph{Die Symmetrie, welche durch eine aus einem \(n\)-gliedrigen Cykel bestehende Gleichung ausgedrückt wird, ist daher, wenn \(n>2\) ist, vom \((2n-1)^{\text{ten}}\) Grade.}

\SecKey{NII-s28}§. 28. \Sp{Zusätze}. \emph{a}) Von der Gleichung \Go{or-eq-2185-I}{(I)} ausgehend kann man zu der Gleichung \Go{or-eq-2188-IIS}{(II*)} auch durch die Bemerkung gelangen, dass mit
\[\EqKey{or-eq-2190-I}\begin{aligned} &A_1A_2A_3\ldots A_n \\ ={}&A_2A_3A_4\ldots A_1 \end{aligned} \tag{I}\]
die Gleichungen
\NFolio{MB2}{596}\[\EqKey{or-eq-2190-IS}\begin{aligned} &A_2A_3A_4\ldots A_nA_1 \\ ={}&A_3A_4A_5\ldots A_1A_2, \end{aligned} \tag{I*}\]
\[\EqKey{or-eq-2190-ISS}\begin{aligned} &A_3A_4A_5\ldots A_nA_1A_2 \\ ={}&A_4A_5A_6\ldots A_1A_2A_3, \end{aligned} \tag{I**}\]
u. s. w. identisch sind. Denn indem man von diesen Gleichungen \Go{or-eq-2190-I}{(I)}, \Go{or-eq-2190-IS}{(I*)}, \Go{or-eq-2190-ISS}{(I**)}, \(\ldots\) die zwei ersten, die drei ersten, u. s. w. mit einander verbindet, erhält man die Gleichung \Go{or-eq-2188-IIS}{(II*)} für \(p=3\), \(4\), \(\ldots\)

\emph{b}) Die Gleichung \Go{or-eq-2188-IIS}{(II*)} oder, nachdem man \(q+1\) statt \(p\) geschrieben hat, die Gleichung
\[\begin{array}{rllll} &A_1&A_2&A_3&\ldots A_n \\ =&A_{q+1}&A_{q+2}&A_{q+3}&\ldots A_q \end{array}\]
wird, wenn man sie cyklisch ordnet,
\[\begin{array}{rllll} &A_1&A_{q+1}&A_{2q+1}&\ldots \\ =&A_{q+1}&A_{2q+1}&A_{3q+1}&\ldots, \end{array}\]
worin man für jeden Index \(iq+1\), welcher \(>n\) ist, diejenige der Zahlen \(1\), \(2\), \(\ldots\), \(n\) zu setzen hat, welche mit ihm nach dem Modul \(n\) congruent ist.

Sind nun \(n\) und \(q\) relative Primzahlen, so besteht die Gleichung \Go{or-eq-2188-IIS}{(II*)}, ebenso wie \Go{or-eq-2190-I}{(I)}, aus einem \(n\)-gliedrigen Cykel, weil dann unter den Zahlen \(q\), \(2q\), \(3q\), \(\ldots\) erst \(nq\) durch \(n\) theilbar ist, und daher unter den Indices \(q+1\), \(2q+1\), \(3q+1\), \(\ldots\) erst \(nq+1\) mit \(1\) nach dem Modul \(n\) congruent ist. Die Gleichung \Go{or-eq-2188-IIS}{(II*)} ist dann als identisch mit \Go{or-eq-2190-I}{(I)} anzusehen, indem jede aus \Go{or-eq-2190-I}{(I)} fliessende partielle Gleichung auch aus \Go{or-eq-2188-IIS}{(II*)} folgt.

Haben aber \(n\) und \(q\) gemeinschaftliche Theiler, und ist \(g\) der grösste unter ihnen, so setze man
\[n=gn',\quad q=gq',\]
und es wird unter den Vielfachen von \(q\) nicht erst \(nq\), sondern schon
\[n'q=n'gq'=nq'\]
durch \(n\) theilbar, also schon
\[n'q+1\equiv 1 \mo{n}\]
sein. Es bilden folglich die \(n'\) ersten Glieder der cyklisch geordneten Gleichung \Go{or-eq-2188-IIS}{(II*)} einen Cykel, ebenso die \(n'\) nachfolgenden, u. s. w. Die Gleichung \Go{or-eq-2188-IIS}{(II*)} ist dann also aus \(g\) \(n'\)-gliedrigen Cykeln zusammengesetzt, und nicht alle aus \Go{or-eq-2190-I}{(I)} folgenden partiellen Gleichungen gehen auch aus \Go{or-eq-2188-IIS}{(II*)} hervor, --- obwohl umgekehrt alle aus \Go{or-eq-2188-IIS}{(II*)} entspringenden auch in \Go{or-eq-2190-I}{(I)} enthalten sind.

Beispiele. Sei \(n=6\) und \(q=2\), also \(g=2\) und \(n'=3\). Indem wir der Kürze willen die Buchstaben \(A\) weglassen, ist die aus der Gleichung
\NFolio{MB2}{597}\[\EqKey{or-eq-2194-I}\begin{array}{rcccccc} &1&2&3&4&5&6 \\ =&2&3&4&5&6&1 \end{array} \tag{I}\]
folgende Gleichung
\[\EqKey{or-eq-2194-IIS}\begin{array}{rcccccc} &1&2&3&4&5&6 \\ =&3&4&5&6&1&2 \end{array} \tag{II*}\]
aus zwei dreigliedrigen Cykeln zusammengesetzt. Und in der That verwandelt sich letztere durch cyklische Anordnung in
\[\begin{array}{rcccccc} &1&3&5&2&4&6 \\ =&3&5&1&4&6&2. \end{array}\]
Die aus \Go{or-eq-2194-IIS}{(II*)} fliessenden Gleichungen sind
\[\begin{gathered} 12=34=56,\quad 13=35=51, \\ 14=36=52,\quad 16=32=54, \\ 24=46=62, \end{gathered}\]
zu denen aus \Go{or-eq-2194-I}{(I)} noch die zwei
\[12=23,\quad 13=24\]
hinzukommen.

--- Sei \(n=2m\) und \(q=m\), so ist \(g=m\) und \(n'=2\), und man hat
\[\begin{array}{rcccccccccc} &1&2&\ldots&m&m+1&\ldots&2m-1&2m \\ =&2&3&\ldots&m+1&m+2&\ldots&2m&1, \end{array} \tag{I}\]
\[\begin{array}{rcccccccc} &1&2&\ldots&m&m+1&m+2&\ldots&2m \\ =&m+1&m+2&\ldots&2m&1&2&\ldots&m. \end{array} \tag{II*}\]
Mit letzterer Gleichung ist aber die aus \(m\) zweigliedrigen Cykeln bestehende
\[\begin{array}{rccccccc} &1&m+1&2&m+2&\ldots&m&2m \\ =&m+1&1&m+2&2&\ldots&2m&m \end{array}\]
identisch.

\emph{c}) Die Gleichung \Go{or-eq-2188-IISS}{(II**)} ist immer aus zweigliedrigen Cykeln zusammengesetzt, zu denen entweder kein, oder ein, oder zwei eingliedrige Cykel noch hinzutreten.

Ist nämlich \(n\) \Sp{ungerade}, so hat stets noch ein eingliedriger Cykel statt; z. B.
\[\begin{aligned} &12345 \\ ={}&15432, \end{aligned}\quad \begin{aligned} &12345 \\ ={}&21543, \end{aligned}\quad \begin{aligned} &12345 \\ ={}&32154, \end{aligned}\]
u. s. w., oder cyklisch geordnet:
\[\begin{aligned} &12534 \\ ={}&15243, \end{aligned}\quad \begin{aligned} &41235 \\ ={}&42153, \end{aligned}\quad \begin{aligned} &21345 \\ ={}&23154, \end{aligned}\]
u. s. w. Ist dagegen \(n\) \Sp{gerade}, so kommen entweder kein oder zwei eingliedrige Cykel hinzu, jenachdem nämlich den geraden (ungeraden) \NFolio{MB2}{598}Zahlen der oberen Reihe ungerade (gerade) oder gerade (ungerade) Zahlen der unteren Reihe entsprechen. So hat man z. B. für \(n=6\) die Gleichungen
\[\begin{aligned} &123456 \\ ={}&165432, \end{aligned}\quad \begin{aligned} &123456 \\ ={}&216543, \end{aligned}\quad \begin{aligned} &123456 \\ ={}&321654, \end{aligned}\]
u. s. w., und nach cyklischer Anordnung
\[\begin{aligned} &142635 \\ ={}&146253, \end{aligned}\quad \begin{aligned} &123645 \\ ={}&216354, \end{aligned}\quad \begin{aligned} &251346 \\ ={}&253164, \end{aligned}\]
u. s. w.

\SecKey{NII-s29}§. 29. Untersuchen wir jetzt den Grad der Symmetrie, welche durch eine aus zwei mehr als zweigliedrigen Cykeln bestehende Gleichung ausgedrückt wird. Sei diese Gleichung, deren zwei Cykeln eine gleiche Gliederzahl, wenigstens im Allgemeinen (\Go{or-NII-s21}{§. 21}), haben müssen,
\[\EqKey{or-eq-2198-III}\begin{aligned} &A_1A_2\ldots A_nB_1B_2\ldots B_n \\ ={}&A_2A_3\ldots A_1B_2B_3\ldots B_1; \end{aligned} \tag{III}\]
es fragt sich nun, auf wie viel verschiedene Arten die Puncte der unteren Seite von \Go{or-eq-2198-III}{(III)} in einer anderen Folge geschrieben werden können, so dass jede dadurch entstehende neue Gleichung \Go{or-eq-2199-IV}{(IV)} zu keinen anderen partiellen Gleichungen, als den schon aus \Go{or-eq-2198-III}{(III)} folgenden, führt.

Weil in \Go{or-eq-2198-III}{(III)} unter jedem \(A\) und \(B\) resp. wiederum \(A\) und \(B\) stehen, und daher in jeder partiellen aus \Go{or-eq-2198-III}{(III)} folgenden Gleichung, deren eine Seite von der Form \(A_pA_q\) ist, auch die andere Seite diese Form, nicht aber die Form \(A_rB_s\) oder \(B_rB_s\) hat, so kann auch in \Go{or-eq-2199-IV}{(IV)} unter keinem \(A\) ein \(B\) und unter keinem \(B\) ein \(A\) stehen, indem sonst aus \Go{or-eq-2199-IV}{(IV)} partielle nicht in \Go{or-eq-2198-III}{(III)} begriffene Gleichungen hervorgehen würden. Wir schreiben daher
\[\EqKey{or-eq-2199-IV}\begin{aligned} &A_1A_2A_3\ldots A_nB_1B_2B_3\ldots B_n \\ ={}&A_pA_qA_r\ldots A_zB_{p'}B_{q'}B_{r'}\ldots B_{z'}, \end{aligned} \tag{IV}\]
worin \(p\), \(q\), \(\ldots\), \(z\), sowie \(p'\), \(q'\), \(\ldots\), \(z'\) die Zahlen \(1\), \(2\), \(\ldots\), \(n\) in einer noch zu bestimmenden Folge bedeuten.

Nun folgt aus \Go{or-eq-2199-IV}{(IV)}
\[A_1B_1=A_pB_{p'},\quad A_2B_2=A_qB_{q'},\quad \ldots,\quad A_nB_n=A_zB_{z'},\]
und nach \Go{or-eq-2198-III}{(III)} ist
\[A_1B_1=A_2B_2=\ldots=A_nB_n;\]
mithin muss
\[p'=p,\quad q'=q,\quad \ldots,\quad z'=z\]
sein. Da ferner nach \Go{or-eq-2199-IV}{(IV)} die Gleichung
\NFolio{MB2}{599}\[\begin{aligned} &A_1A_2\ldots A_n \\ ={}&A_pA_q\ldots A_z \end{aligned}\]
auch für sich bestehen muss, so sind \(q\), \(r\), \(\ldots\), \(z\), also auch \(q'\), \(r'\), \(\ldots\), \(z'\) entweder \(=p+1\), \(p+2\), \(\ldots\), \(p-1\), oder \(=p-1\), \(p-2\), \(\ldots\), \(p+1\) (\Go{or-NII-s27}{§. 27}), und es wird somit \Go{or-eq-2199-IV}{(IV)} entweder
\[\EqKey{or-eq-2200-IVS}\begin{array}{rllllll} &A_1&A_2&\ldots A_n&B_1&B_2&\ldots B_n \\ =&A_p&A_{p+1}&\ldots A_{p-1}&B_p&B_{p+1}&\ldots B_{p-1}, \end{array} \tag{IV*}\]
oder
\[\EqKey{or-eq-2200-IVSS}\begin{array}{rllllll} &A_1&A_2&\ldots A_n&B_1&B_2&\ldots B_n \\ =&A_p&A_{p-1}&\ldots A_{p+1}&B_p&B_{p-1}&\ldots B_{p+1}. \end{array} \tag{IV**}\]
Aus \Go{or-eq-2200-IVSS}{(IV**)} aber würde
\[A_1B_2=A_pB_{p-1}\]
fliessen, während nach \Go{or-eq-2198-III}{(III)}
\[A_1B_2=A_2B_3=\ldots=A_pB_{p+1}=\ldots\]
ist. Mithin kann nur \Go{or-eq-2200-IVS}{(IV*)} als Folge aus \Go{or-eq-2198-III}{(III)} angesehen werden.

Da nun in \Go{or-eq-2200-IVS}{(IV*)} die Zahl \(p\) jeden der Werthe \(1\), \(2\), \(\ldots\), \(n\) haben kann, \emph{so ist die durch die Gleichung} \Go{or-eq-2198-III}{(III)} \emph{definirte Figur auf \(n\) verschiedene Arten sich gleich und ähnlich, und daher ihre Symmetrie nur vom \((n-1)^{\text{ten}}\) Grade}, während sie bei der Gleichung
\[A_1A_2\ldots A_n=A_2A_3\ldots A_1\]
bis auf den \((2n-1)^{\text{ten}}\) Grad stieg.

\SecKey{NII-s30}§. 30. \Sp{Zusätze}. \emph{a}) Die Gleichung \Go{or-eq-2200-IVS}{(IV*)} kann aus \Go{or-eq-2198-III}{(III)} noch durch ein ähnliches Verfahren, wie in \Go{or-NII-s28}{§. 28}, \emph{a} \Go{or-eq-2188-IIS}{(II*)} aus \Go{or-eq-2190-I}{(I)} abgeleitet werden. Bezeichnet man nämlich die Reihen
\[\begin{array}{l} A_1A_2\ldots A_nB_1B_2\ldots B_n\text{ mit }a_1, \\ A_2A_3\ldots A_1B_2B_3\ldots B_1\text{ mit }a_2, \\ A_3A_4\ldots A_2B_3B_4\ldots B_2\text{ mit }a_3, \\ \ldots, \end{array}\]
so wird \Go{or-eq-2198-III}{(III)} durch \(a_1=a_2\) ausgedrückt. Letztere Gleichung ist aber mit \(a_2=a_3\), \(a_3=a_4\), \(\ldots\) identisch. Besteht daher die Gleichung \Go{or-eq-2198-III}{(III)}, so ist auch \(a_1=a_3\), \(a_1=a_4\), \(\ldots\), \(a_1=a_p\), welche Gleichungen sämmtlich in \Go{or-eq-2200-IVS}{(IV*)} enthalten sind.

\emph{b}) Es erhellt von selbst, dass das im vorigen §. Gesagte auch auf solche Gleichungen Anwendung findet, welche aus drei oder noch mehr \(n\)-gliedrigen Cykeln zusammengesetzt sind, und dass die einer solchen Gleichung zugehörige Figur ebenfalls eine Symmetrie des \((n-1)^{\text{ten}}\) Grades besitzt.

\ShortRule
\NFolio{MB2}{600}\Head{\HeadMark{NII-h2205}{VII. Von der Basis einer symmetrischen Figur}VII. Von der Basis einer symmetrischen Figur.}
\SecKey{NII-s31}§. 31. Wenn die Gleichung, durch welche eine symmetrische Figur ausgedrückt wird, aus einem einzigen mehr als zweigliedrigen, einem \(n\)-gliedrigen, Cykel besteht, so ist die Figur nach \Go{or-NII-s9}{§§. 9}, \Go{or-NII-s10}{10}, \Go{or-NII-s12}{12}, \Go{or-NII-s13}{13} ein reguläres \(n\)-Eck, und es können daher nach willkürlicher Annahme eines der \(n\) Puncte der Gleichung die \(n-1\) übrigen unzweideutig gefunden werden, sobald noch eine Anzahl gewisser von den einzelnen Puncten unabhängiger Stücke gegeben ist. Den Inbegriff dieser Stücke wollen wir die \Sp{Basis der Figur} sowie \Sp{des Cykels} nennen.

Bei Construction der Figur in einer Ebene gehören demnach zur Basis:

1) der Mittelpunct des \(n\)-Ecks,

2) der Sinn, nach welchem die \(n\) Ecken um den Mittelpunct liegen sollen,

3) die nähere Bestimmung des Centriwinkels, ob dieser einfach der \(n^{\text{te}}\) Theil von \(360^{\circ}\), oder, wenn \(m\) eine zu \(n\) relative Primzahl ist, das \(m\)-fache des \(n^{\text{ten}}\) Theils sein soll.

Soll das \(n\)-Eck im Raume construirt werden, so sind analoger Weise die zur Basis gehörenden Stücke, wenn das \(n\)-Eck ein ebenes ist:

1) die Axe des \(n\)-Ecks,

2) der Sinn desselben,

3) die nähere Bestimmung seines Centriwinkels.

\noindent Hierzu kommt noch, wenn \(n\) gerade ist, und das \(n\)-Eck, wie es dann möglich ist, als ein nicht ebenes construirt wird,

4) der in der Axe liegende Mittelpunct des \(n\)-Ecks,

\noindent und statt des Centriwinkels ist die rechtwinklige Projection desselben auf eine die Axe rechtwinklig schneidende Ebene zu setzen, welche Projection, wenn \(n\) das Doppelte einer ungeraden Zahl ist, auch gleich dem \(\frac{1}{2}n^{\text{ten}}\) Theil von \(360^{\circ}\), oder gleich dem \(m\)-fachen dieses Theils, dafern \(m\) eine Primzahl zu \(\frac{1}{2}n\) ist, genommen werden kann (\Go{or-NII-s12}{§. 12}).

\emph{Nach dieser Feststellung des Begriffs der Basis lassen sich nun die in Betreff einer Gleichung, welche mehrere mehr als zweigliedrige Cykeln enthält, in den} \Go{or-NII-s17}{§§. 17}, \Go{or-NII-s18}{18}, \Go{or-NII-s21}{21}, \Go{or-NII-s22}{22} \emph{gefundenen Resultate in den Satz vereinigen, dass alle Cykeln einer solchen Gleichung mit einer und derselben Basis zu construiren sind.} Und weil zu den Stücken der Basis auch der Centriwinkel gehört, und dieser von der Gliederzahl \NFolio{MB2}{601}\(n\) des Cykels abhängig ist, so ist damit zugleich der Satz ausgesprochen, dass alle mehr als zweigliedrigen Cykeln einer Gleichung gleichvielgliedrig sein müssen.

\SecKey{NII-s32}§. 32. Alle bisher in Betracht gekommenen symmetrischen Figuren waren Systeme von Puncten, und unter einem regulären Vieleck, welches sich uns hierbei als Grundfigur ergab, war daher nur das System seiner Ecken, nicht auch das seiner Seiten gemeint. Offenbar aber gewährt die von den \(n\)-Ecken\Sic{144} eines ebenen regulären \(n\)-Ecks gebildete Figur immer denselben Anblick, mag man bei seiner Construction zum Centriwinkel den \(n^{\text{ten}}\) Theil von \(360^{\circ}\) oder das \(m\)-fache dieses Theils (in der oben bemerkten Beschränkung) genommen, und mag man die \(n\) Ecken um den Mittelpunct herum nach der einen oder der anderen Seite hin aufgetragen haben; und ganz auf die nämliche Weise verhält es sich auch bei einem nicht ebenen regulären \(n\)-Ecke. Inskünftige, wo wir eine Figur symmetrisch gelegener Puncte stets als ein Ganzes betrachten und nicht auf die Aufeinanderfolge der Puncte Rücksicht nehmen werden, wird es daher genügen, wenn wir unter der Basis einer in einer Ebene begriffenen Figur den gemeinsamen Mittelpunct ihrer \(n\)-Ecke, und wenn sie nicht in einer Ebene enthalten ist, die gemeinsame Axe der \(n\)-Ecke verstehen, wozu noch, wenn \(n\) gerade ist, und die \(n\)-Ecke selbst nicht eben sein sollen, ihr in der Axe liegender gemeinsamer Mittelpunct kommt, ausserdem aber noch, wenn \(n\) das Doppelte einer ungeraden Zahl ist, bemerkt werden muss, ob die \(n\)-Ecke von der ersten oder der zweiten Art sein sollen.

\emph{Für \(n>2\) ist demnach die Basis einer ebenen Figur ein Punct; die Basis einer nicht ebenen aber eine Gerade, oder auch eine Gerade und ein in ihr liegender Punct (centrirte Gerade, vergl.} \Go{or-NII-s64}{§. 64}).

\emph{Für \(n=2\) endlich ist nach dem, was in den} \Go{or-NII-s16}{§§. 16}, \Go{or-NII-s19}{19}, \Go{or-NII-s24}{24} \emph{über diesen speciellen Werth von \(n\) gesagt worden, die Basis einer in einer Geraden enthaltenen Figur ein Punct, die Basis einer ebenen Figur ein Punct oder eine Gerade, und die Basis einer räumlichen Figur ein Punct oder eine Gerade oder eine Ebene.}

\SecKey{NII-s33}§. 33. Jenachdem \(n=2\), \(3\), \(4\), \(\ldots\) ist, heisst die Basis eine \Sp{binäre}, \Sp{ternäre}, \Sp{quaternäre}, u. s. w., und im allgemeinen Fall eine \Sp{Basis der} \(n^{\text{ten}}\) \Sp{Ordnung}.

Bei einer Basis der \(n^{\text{ten}}\) Ordnung gehören demnach zu jedem Puncte \(A\) der Figur noch \(n-1\) andere, welche mit \(A\) in Bezug auf die Basis symmetrisch liegen. \emph{Wir wollen von diesen \(n-1\) Puncten sagen, dass sie aus \(A\) durch die Basis erzeugt werden.} Sie sind im \NFolio{MB2}{602}Allgemeinen unter sich und von \(A\) verschieden, coïncidiren aber mit \(A\), wenn \(A\) in der Basis selbst angenommen wird. In dem Falle jedoch, wenn die Basis eine Gerade \(l\) mit einem in ihr liegenden Puncte \(O\), also \(n\) eine gerade Zahl \(>2\) ist, und wenn \(A\) ein von \(O\) verschiedener Punct der \(l\) ist, coïncidirt nur die eine Hälfte aller \(n\) Puncte in \(A\) und die andere Hälfte in dem Puncte der \(l\), welcher mit \(A\) gegen \(O\) symmetrisch liegt.

\emph{Aus dem, was über den Schwerpunct einer symmetrischen Figur im Vorigen gesagt worden, erhellt hierbei von selbst, dass derselbe mit der Basis coïncidirt, wenn diese ein blosser Punct ist; oder in ihr liegt, wenn sie eine Gerade oder Ebene ist; und dass, wenn die Basis aus einer Geraden und einem darin liegenden Puncte besteht, der Schwerpunct mit diesem Puncte zusammenfällt.}

\SecKey{NII-s34}§. 34. Durch eine Basis \(b\), deren Ordnungszahl \(n\) ist, werden aus \(m\) beliebig angenommenen Puncten \(A\), \(A'\), \(A''\), \(\ldots\) eben so viel reguläre \(n\)-Ecke erzeugt, welche die Basis zum gemeinschaftlichen Mittelpuncte oder zur Axe haben, oder auch, dafern \(n=2\) ist, zur Mittelebene haben können. Dieses System von \(m\) \(n\)-Ecken lässt sich aber auch als ein System von \(n\) einander gleichen und ähnlichen und im Allgemeinen irregulären \(m\)-Ecken betrachten, deren \(AA'A''\ldots\) eines ist, und welche um \(b\) herum symmetrisch liegen.

Denn sind \(ABC\ldots\), \(A'B'C'\ldots\), \(A''B''C''\ldots\), u. s. w. die aus \(A\), \(A'\), \(A''\), \(\ldots\) durch \(b\) erzeugten \(n\)-Ecke, so hat man
\[\begin{aligned} &bABC\ldots A'B'C'\ldots A''B''C''\ldots \\ ={}&bBCD\ldots B'C'D'\ldots B''C''D''\ldots, \end{aligned}\]
indem \(b\) sich selbst entspricht. Statt dessen lässt sich aber auch schreiben
\[\begin{aligned} &bAA'A''\ldots BB'B''\ldots CC'C''\ldots \\ ={}&bBB'B''\ldots CC'C''\ldots DD'D''\ldots, \end{aligned}\]
und man ersieht hieraus, dass die \(n\) \(m\)-Ecke \(AA'A''\ldots\), \(BB'B''\ldots\), u. s. w. einander gleich und ähnlich und um \(b\) herum symmetrisch geordnet sind.

Offenbar kann man übrigens statt des willkürlichen Systems von Puncten \(A\), \(A'\), \(A''\), \(\ldots\) irgend eine gerade oder krumme Linie, irgend eine ebene oder krumme Fläche, also überhaupt irgend ein Gebilde setzen. Jedes dergleichen wird durch die Basis \((n-1)\)-mal wiederholt, und es entsteht ein gegen die Basis symmetrisch liegendes Ganzes. --- Nur in dem Falle findet keine Wiederholung statt, wenn das Gebilde die Basis selbst oder eine gegen sie bereits symmetrisch liegende Figur ist.

\SecKey{NII-s35}\NFolio{MB2}{603}§. 35. Die Willkür, welche bei der Construction einer cyklischen Gleichung in der Annahme eines Punctes aus jedem Cykel --- der \(m\) Puncte \(A\), \(A'\), \(A''\), \(\ldots\) in der obigen Gleichung --- übrig bleibt, diese Willkür kann sehr vermindert und die Symmetrie der Figur in gleichem Grade erhöhet werden, wenn man zwischen allen Puncten der Gleichung noch eine zweite cyklische Gleichung bestehend annimmt.

Sei --- um dies vor der Hand durch einige ganz einfache Beispiele zu erläutern --- ein Viereck \(ABCD\) zu construiren, welches den zwei Gleichungen
\[\EqKey{or-eq-2229-a}\EqKey{or-eq-2229-b}\text{(\(a\))}\quad \begin{aligned} &ACBD \\ ={}&ACDB \end{aligned}\text{ und }\text{(\(b\))}\quad \begin{aligned} &BDAC \\ ={}&BDCA \end{aligned}\]
zugleich Genüge thut. Die Gleichung \Go{or-eq-2229-a}{(\(a\))} wird befriedigt, wenn \(AB=AD\) und \(CB=CD\) ist, und es können hiernach die drei Puncte \(A\), \(B\), \(C\) willkürlich angenommen werden. Wegen \Go{or-eq-2229-b}{(\(b\))} muss aber noch \(AB=CB\) sein. \emph{Die gesuchte Figur ist demnach ein gleichseitiges Viereck, also ein Rhombus, wenn sie zuerst in einer Ebene construirt wird.} Der Punct \(B\) muss in diesem Falle nach willkürlicher Annahme von \(A\) und \(C\) in der die \(AC\) rechtwinklig halbirenden Geraden liegen. Weil \(A\) und \(C\) in \Go{or-eq-2229-a}{(\(a\))} sich selbst entsprechende Puncte sind, so ist die Gerade \(AC\) die Basis von \Go{or-eq-2229-a}{(\(a\))}, und aus ähnlichem Grunde \(BD\) die Basis von \Go{or-eq-2229-b}{(\(b\))}.

Bei räumlicher Construction der Figur liegt \(B\) in der die \(AC\) rechtwinklig halbirenden Ebene. Die Basis von \Go{or-eq-2229-a}{(\(a\))} kann alsdann nicht mehr die Gerade \(AC\) sein, indem sonst \(B\) und \(D\), als einen zweigliedrigen Cykel bildende und daher gegen die Basis symmetrisch liegende Puncte, mit \(A\) und \(C\) in einer Ebene sein würden. Die Basis von \Go{or-eq-2229-a}{(\(a\))} ist daher eine durch \(AC\) gehende Ebene, gegen welche \(B\) und \(D\), --- und ebenso die Basis von \Go{or-eq-2229-b}{(\(b\))} eine durch \(BD\) gehende Ebene, gegen welche \(A\) und \(C\) symmetrisch liegen müssen. Heisst \(O\) der Mittelpunct von \(AC\), und \(O'\) der Mittelpunct von \(BD\) (vergl. \Go{or-fig-MB2_603.8}{Fig. 8}), so ist \(ACO'\) die erstere und \(BDO\) die letztere basische Ebene. \(AC\) und \(BD\) machen daher auch jetzt noch rechte Winkel mit einander, und die Ebenen \(ACO'\) und \(BDO\) schneiden sich rechtwinklig in der Geraden \(OO'\), gegen welche \(A\) und \(C\), sowie \(B\) und \(D\) symmetrisch liegen, weshalb auch noch
\NFolio{MB2}{604}\[ACBD=CADB\]
sein muss. Auch ergibt sich diese Gleichung unmittelbar aus \Go{or-eq-2229-a}{(\(a\))} und \Go{or-eq-2229-b}{(\(b\))}. Denn nach \Go{or-eq-2229-a}{(\(a\))} ist
\[ACBD=ACDB,\]
und nach \Go{or-eq-2229-b}{(\(b\))}
\[ACDB=CADB,\]
folglich
\[ACBD=CADB.\]

\Figs{\OneFig{MB2_603.8}{8}}
\SecKey{NII-s36}§. 36. Als zweites Beispiel stellen wir die zwei Gleichungen
\[\EqKey{or-eq-2232-1a}\EqKey{or-eq-2232-1b}\text{(1\(a\))}\quad \begin{aligned} &AA'BB' \\ ={}&A'AB'B \end{aligned}\text{ und }\text{(1\(b\))}\quad \begin{aligned} &A'BB'A \\ ={}&BA'AB' \end{aligned}\]
auf und wollen eine ihnen beiden zugleich genugthuende Figur zuerst in einer Ebene zu construiren suchen. Heisse \(\alpha\) die Basis von \Go{or-eq-2232-1a}{(1\(a\))} und \(\beta\) die Basis von \Go{or-eq-2232-1b}{(1\(b\))} und setzen wir fürs Erste, dass \(\alpha\) ein Punct sei, so ist derselbe der gemeinschaftliche Mittelpunct von \(AA'\) und \(BB'\), und daher die Figur \(ABA'B'\) ein Parallelogramm. \(\beta\) kann alsdann nicht gleichfalls ein Punct sein. Denn dieser müsste mit \(\alpha\) zusammenfallen und der gemeinsame Mittelpunct von \(A'B\) und \(B'A\) sein; mithin würde dann \(A'\) mit \(B'\), sowie \(B\) mit \(A\) identisch sein. \(\beta\) ist daher eine Gerade, von welcher \(A'B\) und \(B'A\) rechtwinklig halbirt werden, und \emph{folglich die durch} \Go{or-eq-2232-1a}{(1\(a\))} \emph{und} \Go{or-eq-2232-1b}{(1\(b\))} \emph{in Verbindung ausgedrückte Figur ein Rechteck \(ABA'B'\).} Aehnlicher Weise müsste, wenn \(\beta\) als Punct genommen wird, \(\alpha\) eine Gerade sein, und es würde sich das Rechteck \(ABB'A'\) als Ergebniss finden.

Endlich können \(\alpha\) und \(\beta\) auch zwei Gerade sein. Alsdann werden nach \Go{or-eq-2232-1a}{(1\(a\))} \(AA'\) und \(BB'\) rechtwinklig von \(\alpha\) halbirt, und \(AB\) und \(B'A'\) schneiden sich in einem Puncte von \(\alpha\). Wegen \Go{or-eq-2232-1b}{(1\(b\))} sind aber \(A'B\) und \(B'A\) perpendiculär auf \(\beta\), und ihr Durchschnitt in \(\alpha\) liegt folglich unendlich entfernt. \emph{Mithin ist jetzt \(AA'BB'\) ein Rechteck, und \(\alpha\) und \(\beta\) sind die zwei Geraden, welche die gegenüberliegenden Seiten desselben halbiren und daher sich rechtwinklig schneiden.}

Dieselben drei Rechtecke ergeben sich noch einfacher durch die Erwägung, dass die durch \Go{or-eq-2232-1a}{(1\(a\))} und \Go{or-eq-2232-1b}{(1\(b\))} bedingte Figur einerlei mit derjenigen ist, welche den drei Gleichungen
\[\EqKey{or-eq-2234-x}AB=A'B',\quad AB'=A'B,\quad AA'=BB', \tag{\(x\)}\]
als den einzigen aus \Go{or-eq-2232-1a}{(1\(a\))} und \Go{or-eq-2232-1b}{(1\(b\))} fliessenden nicht identischen Gleichungen zwischen Linien, Genüge thut. Eine solche Figur ist aber immer ein Rechteck, und die vier Ecken in ihrer Aufeinanderfolge \NFolio{MB2}{605}sind entweder \(A\), \(A'\), \(B\), \(B'\) oder \(A\), \(B\), \(B'\), \(A'\) oder \(A\), \(B\), \(A'\), \(B'\), jenachdem man die zwei Linien der ersten oder der zweiten oder der dritten Gleichung zu Diagonalen nimmt.

\Sp{Anmerkung}. Aus \Go{or-eq-2232-1a}{(1\(a\))} und \Go{or-eq-2232-1b}{(1\(b\))} folgt
\[AB'BA'=A'BB'A=BA'AB',\]
also
\[\EqKey{or-eq-2235-1c}\begin{aligned} &ABA'B' \\ ={}&BAB'A'. \end{aligned} \tag{1\(c\)}\]
Heisst \(\gamma\) die Basis von \Go{or-eq-2235-1c}{(1\(c\))}, so ist von den drei Basen \(\alpha\), \(\beta\), \(\gamma\) die eine ein Punct, und die zwei anderen sind Linien, welche sich in einem Puncte rechtwinklig schneiden.

\SecKey{NII-s37}§. 37. \emph{Sollen die zwei Gleichungen} \Go{or-eq-2232-1a}{(1\(a\))} \emph{und} \Go{or-eq-2232-1b}{(1\(b\))} \emph{im Raume construirt werden, so ist die Figur in Folge der drei Gleichungen \Go{or-eq-2234-x}{(\(x\))} des vorigen} §. \emph{eine dreiseitige Pyramide \(ABA'B'\), in welcher je zwei gegenüberliegende Kanten einander gleich sind.} Das Dreieck \(ABA'\) kann daher beliebig verzeichnet werden, der Punct \(B'\) ist aber so zu bestimmen, dass seine Abstände von \(A\), \(B\), \(A'\) den Seiten \(BA'\), \(A'A\), \(AB\) gleich werden.

Was hierbei noch die Basen von \Go{or-eq-2232-1a}{(1\(a\))} und \Go{or-eq-2232-1b}{(1\(b\))} anlangt, so kann \(\alpha\) kein Punct und auch keine Ebene sein, indem sonst \(AA'\) und \(BB'\) sich in dem Puncte schneiden oder auf der Ebene normal sein und daher beidemale in einer Ebene liegen würden. Es muss daher \(\alpha\), und aus gleichem Grunde \(\beta\) und \(\gamma\), eine Gerade sein, und diese drei Geraden werden sich in einem Puncte, dem Schwerpuncte \(O\) der Figur, schneiden. Weil der Schwerpunct sich selbst entspricht, so kommt, wenn wir uns \(O\) auf beiden Seiten von \Go{or-eq-2232-1a}{(1\(a\))} sowohl, als von \Go{or-eq-2232-1b}{(1\(b\))}, vorgesetzt denken:
\[OA=OA',\quad OB=OB',\quad OA'=OB,\]
und es liegen daher die vier Puncte von ihrem Schwerpuncte \(O\) gleich weit entfernt. Bezeichnen \(P\), \(P'\), \(Q\), \(Q'\) die Mittelpuncte von \(AA'\), \(BB'\), \(A'B\), \(AB'\), so sind in \Go{or-eq-2232-1a}{(1\(a\))}, wo jede der Linien \(AA'\) und \(BB'\) sich selbst entspricht und die Linien \(A'B\) und \(AB'\) sich gegenseitig entsprechen, \(P\) und \(P'\) sich selbst, und \(Q\) und \(Q'\) sich gegenseitig entsprechende Puncte, und daher
\[PP'QQ'=PP'Q'Q. \tag{1\(d\)}\]
Ebenso folgt aus \Go{or-eq-2232-1b}{(1\(b\))}
\[PP'QQ'=P'PQQ'. \tag{1\(e\)}\]
Nach diesen Gleichungen sind aber (\Go{or-NII-s35}{§. 35}) die in die Geraden \(\alpha\) und \(\beta\) fallenden und sich daher in \(O\) schneidenden Linien \(PP'\) und \(QQ'\) \NFolio{MB2}{606}die Diagonalen eines Rhombus, und es schneiden sich daher \(\alpha\) und \(\beta\), und jede von beiden aus ähnlichem Grunde mit \(\gamma\), in \(O\) unter rechten Winkeln.

Hiernach kann die Figur auch dergestalt construirt werden, dass man nach beliebiger Annahme zweier sich rechtwinklig schneidender Geraden \(\alpha\) und \(\beta\) und eines nicht in ihrer Ebene liegenden Punctes \(A\) die Puncte \(A'\), \(B\), \(B'\) (vergl. \Go{or-fig-MB2_606.9}{Fig. 9}) also bestimmt, dass, wie es die Gleichungen \Go{or-eq-2232-1a}{(1\(a\))} und \Go{or-eq-2232-1b}{(1\(b\))} verlangen, \(A'\) mit \(A\) symmetrisch gegen \(\alpha\), und \(B'\) und \(B\) resp. mit \(A\) und \(A'\) symmetrisch gegen \(\beta\) liegen, indem dann auch \(B\) mit \(B'\) symmetrisch gegen \(\alpha\) liegen wird. Dies erhellt sogleich, wenn man nach Hinzufügung der durch \(O\) gehenden und auf \(\alpha\) und \(\beta\) normalen Geraden \(\gamma\) das rechtwinklige Parallelepipedum construirt, von welchem \(O\) der Mittelpunct, \(A\) eine Ecke ist, und dessen Flächen auf \(\alpha\), \(\beta\), \(\gamma\) normal sind. Denn in Folge der Natur dieses Körpers und nach der Art, auf welche \(A'\), \(B\), \(B'\) aus \(A\) gefunden wurden, sind \(A'\), \(B\), \(B'\) gleichfalls Ecken des Parallelepipedums, und \(BB'\) wird von \(\alpha\) rechtwinklig halbirt. Auch ersieht man hieraus, wie der Gleichung \Go{or-eq-2235-1c}{(1\(c\))} gemäss \(A\) und \(B\), sowie \(A'\) und \(B'\) symmetrisch rücksichtlich \(\gamma\) liegen.

\Figs{\OneFig{MB2_606.9}{9}}
Man könnte hiernach die Pyramide \(ABA'B'\) auch dadurch definiren, dass ihre sechs Kanten Diagonalen der sechs Seitenflächen eines rechtwinkligen Parallelepipedums sind.

Zum Schluss dieser Betrachtungen stehe noch folgender aus ihnen sich unmittelbar ergebender Satz:

\emph{Der Punct, in welchem sich die drei durch die Mittelpuncte der gegenüberliegenden Kanten eines Tetraëders gelegten Geraden jederzeit schneiden, ist der Mittelpunct der durch die Ecken des Tetraëders zu beschreibenden Kugelfläche, und die drei Geraden sind auf einander und eine jede auf den zwei von ihr halbirten Kanten normal, wenn je zwei gegenüberliegende Kanten einander gleich sind.}

\SecKey{NII-s38}§. 38. Die Gleichungen \Go{or-eq-2232-1a}{(1\(a\))} und \Go{or-eq-2232-1b}{(1\(b\))} des \Go{or-NII-s36}{§. 36} stellen die allein mögliche Weise dar, auf welche von zwei zwischen denselben vier Puncten bestehenden Gleichungen eine jede aus zwei zweigliedrigen Cykeln zusammengesetzt sein kann. Denn sind \(A\) und \(A'\) die zwei Puncte des einen Cykels in der ersten Gleichung, und ist \(A'\) in der zweiten Gleichung mit \(B\) zu einem Cykel verbunden, \NFolio{MB2}{607}so kann der mit \(B\) in der ersten Gleichung einen Cykel bildende Punct nicht \(A\) sein, weil \(A\) auf jeder Seite dieser Gleichung schon vorkommt; er sei daher \(B'\). Der mit \(B'\) in der zweiten Gleichung verbundene Punct kann aber \(A\) sein, weil \(A\) in der zweiten Gleichung noch nicht enthalten ist. Hiermit schliessen sich aber die beiden Gleichungen, da wir den Punct (\(A'\)) schon bestimmt haben, der dem \(A\) in der ersten entsprechen soll; sie sind nämlich:
\[\text{(1\(a\))}\quad \begin{aligned} &AA'BB' \\ ={}&A'AB'B \end{aligned}\text{ und }\text{(1\(b\))}\quad \begin{aligned} &A'BB'A \\ ={}&BA'AB'. \end{aligned}\]

Aehnlicher Weise lässt sich die allgemeine Form zweier Gleichungen zwischen einerlei Puncten bestimmen, deren jede aus drei oder noch mehr zweigliedrigen Cykeln zusammengesetzt ist. Denn lässt man in der zweiten der vorigen zwei Gleichungen den Punct \(B'\) statt mit \(A\) mit einem neuen Puncte \(C\) zu einem zweigliedrigen Cykel verbunden sein, so muss \(C\) in der ersten ebenfalls ein neuer Punct \(C'\), nicht \(A\), zugehören. Mit diesem \(C'\) aber kann man in der zweiten Gleichung, welche noch nicht \(A\) enthält, \(A\) verbunden sein lassen. Dies gibt die zwei Gleichungen
\[\EqKey{or-eq-2244-2a}\begin{aligned} &AA'BB'CC' \\ ={}&A'AB'BC'C, \end{aligned} \tag{2\(a\)}\]
\[\EqKey{or-eq-2244-2b}\begin{aligned} &A'BB'CC'A \\ ={}&BA'CB'AC'. \end{aligned} \tag{2\(b\)}\]
Ebenso finden sich die zwei aus vier zweigliedrigen Cykeln bestehenden Gleichungen
\[\EqKey{or-eq-2244-3a}\begin{aligned} &AA'BB'CC'DD' \\ ={}&A'AB'BC'CD'D, \end{aligned} \tag{3\(a\)}\]
\[\EqKey{or-eq-2244-3b}\begin{aligned} &A'BB'CC'DD'A \\ ={}&BA'CB'DC'AD', \end{aligned} \tag{3\(b\)}\]
u. s. w.

Was nun die Construction dieser Paare von Gleichungen anlangt, so bemerke man zuvörderst, dass aus je zwei solchen Gleichungen, deren jede aus \(n\) zweigliedrigen Cykeln besteht, sich eine dritte von zwei \(n\)-gliedrigen Cykeln gebildete ableiten lässt. Denn, um dies nur für \(n=3\) und \(n=4\) zu zeigen, so können wir statt \Go{or-eq-2244-2b}{(2\(b\))} auch schreiben
\[\begin{aligned} &AA'BB'CC' \\ ={}&C'BA'CB'A, \end{aligned}\]
und hieraus folgt in Verbindung mit \Go{or-eq-2244-2a}{(2\(a\))}
\[\begin{aligned} &A'AB'BC'C \\ ={}&C'BA'CB'A, \end{aligned}\] \NFolio{MB2}{608}oder cyklisch geordnet:
\[\EqKey{or-eq-2245-2c}\begin{aligned} &ABCC'B'A' \\ ={}&BCAB'A'C'. \end{aligned} \tag{2\(c\)}\]
Verfährt man auf dieselbe Weise mit \Go{or-eq-2244-3b}{(3\(b\))} und \Go{or-eq-2244-3a}{(3\(a\))}, so kommt:
\[\EqKey{or-eq-2245-3c}\begin{aligned} &ABCDD'C'B'A' \\ ={}&BCDAC'B'A'D'. \end{aligned} \tag{3\(c\)}\]

Indem wir uns nun auf Constructionen in einer Ebene beschränken, so sind bei dem System der sechs Puncte \(A\), \(A'\), \(\ldots\), \(C'\) wegen \Go{or-eq-2245-2c}{(2\(c\))} \(ABC\) und \(C'B'A'\) zwei reguläre Dreiecke (vergl. \Go{or-fig-MB2_608.10}{Fig. 10}), die einerlei Mittelpunct \(O\) --- die Basis von \Go{or-eq-2245-2c}{(2\(c\))} ---, einerlei Centriwinkel und einerlei Sinn haben. Ferner ist nach \Go{or-eq-2244-2a}{(2\(a\))} \(AB=A'B'\); mithin sind die zwei Dreiecke einander gleich und ihre Ecken liegen in einem um den basischen Punct \(O\) beschriebenen Kreise. Nach Construction dieses Kreises und willkürlicher Annahme von \(A\) und \(A'\) in demselben sind daher die vier übrigen Puncte \(B\), \(C\), \(B'\), \(C'\) bestimmt, und es lässt sich leicht erkennen, dass mit einer solchen Figur nicht nur der Gleichung \Go{or-eq-2245-2c}{(2\(c\))},\Sic{145} und damit auch der rückwärts aus \Go{or-eq-2244-2a}{(2\(a\))} und \Go{or-eq-2245-2c}{(2\(c\))} fliessenden Gleichung \Go{or-eq-2244-2b}{(2\(b\))} Genüge geschieht. Denn von den sechs Gleichungen
\[\begin{aligned} &AB=A'B', &\quad &AB'=A'B, &\quad &AC=A'C', \\ &AC'=A'C, &\quad &BC=B'C', &\quad &BC'=B'C, \end{aligned}\]
deren Zusammenbestehen durch \Go{or-eq-2244-2a}{(2\(a\))} ausgedrückt wird, werden die erste, dritte und fünfte wegen der Gleichheit der zwei gleichseitigen Dreiecke erfüllt; die zweite, vierte und sechste aber folgen aus \Go{or-eq-2245-2c}{(2\(c\))}, als wonach \(AB'=BA'\), \(AC'=BB'=CA'\) und \(BC'=CB'\) ist.

\Figs{\OneFig{MB2_608.10}{10}}
Wegen der gestatteten Willkür in der Annahme von \(A\) und \(A'\) ist die Basis von \Go{or-eq-2244-2a}{(2\(a\))} eine durch \(O\) und den Mittelpunct von \(AA'\) gehende Gerade, und aus \Go{or-fig-MB2_608.10}{Fig. 10} ist ersichtlich, dass, wie es in Folge von \Go{or-eq-2244-2a}{(2\(a\))} auch sein muss, in Bezug auf diese Gerade nicht allein \(A\) und \(A'\), sondern auch \(B\) und \(B'\), sowie \(C\) und \(C'\) symmetrisch liegen. Ebenso ist die Basis von \Go{or-eq-2244-2b}{(2\(b\))} der die Bogen \(A'B\), \(B'C\), \(C'A\) gleichzeitig halbirende Durchmesser.

Auf gleiche Art endlich gibt es noch einen dritten Durchmesser, in Bezug auf welchen \(A\) und \(B'\), \(A'\) und \(C\), \(B\) und \(C'\) symmetrisch liegen, und die diese Symmetrie ausdrückende Gleichung lässt sich ebenfalls aus \Go{or-eq-2244-2a}{(2\(a\))} und \Go{or-eq-2244-2b}{(2\(b\))} folgern. Setzt man nämlich
\[\begin{aligned} &AB'A'CBC'=\alpha, &\quad &A'BAC'B'C=\beta, \\ &BA'C'ACB'=\gamma, &\quad &B'ACA'C'B=\delta, \end{aligned}\] \NFolio{MB2}{609}so ist die Gleichung \(\alpha=\beta\) sowohl, als \(\gamma=\delta\) identisch mit \Go{or-eq-2244-2a}{(2\(a\))}, und \(\beta=\gamma\) identisch mit \Go{or-eq-2244-2b}{(2\(b\))}. Die hieraus aber folgende Gleichung \(\alpha=\delta\) oder
\[\begin{aligned} &AB'A'CBC' \\ ={}&B'ACA'C'B \end{aligned}\]
ist die verlangte.

Aehnlicher Weise führen die Gleichungen \Go{or-eq-2244-3a}{(3\(a\))} und \Go{or-eq-2244-3b}{(3\(b\))} wegen der aus ihnen folgenden \Go{or-eq-2245-3c}{(3\(c\))} zu zwei concentrischen Quadraten \(ABCD\) und \(D'C'B'A'\), welche einerlei Sinn haben und, weil nach \Go{or-eq-2244-3a}{(3\(a\))} \(AB=A'B'\) ist, von gleicher Grösse sind. Letzteres ergibt sich auch dadurch, dass man den Schwerpunct \(O\) aller 8 Puncte \(A\), \(A'\), \(\ldots\), \(D'\) als einen in \Go{or-eq-2244-3a}{(3\(a\))} und \Go{or-eq-2244-3b}{(3\(b\))} sich selbst entsprechenden Punct, den gemeinsamen Mittelpunct der Quadrate, jeder der beiden Seiten dieser Gleichungen vorsetzt. Denn nach \Go{or-eq-2244-3a}{(3\(a\))} ist alsdann \(OA=OA'\), \(OB=OB'\), u. s. w., und nach \Go{or-eq-2244-3b}{(3\(b\))} \(OA'=OB\), u. s. w.; d. h. die Eckpuncte beider Quadrate liegen auf einem und demselben um \(O\) beschriebenen Kreise. Die Basis von \Go{or-eq-2245-3c}{(3\(c\))} ist \(O\) selbst. Die Basis\Sic{146} von \Go{or-eq-2244-3a}{(3\(a\))} und \Go{or-eq-2244-3b}{(3\(b\))} sind zwei Durchmesser des durch \(A\), \(A'\), \(\ldots\), \(D'\) zu beschreibenden Kreises, von denen der eine den Bogen \(AA'\), der andere den Bogen \(A'B\) halbirt. Ausserdem gibt es noch zwei Durchmesser --- es sind die durch die Mittelpuncte von \(BC'\) und \(BD'\) gelegten ---, in Bezug auf welche die 8 Puncte der Figur sich paarweise symmetrisch gruppiren. Die zwei Gleichungen, denen diese Durchmesser als Basen zukommen, folgen ähnlicher Weise aus \Go{or-eq-2244-3a}{(3\(a\))} und \Go{or-eq-2244-3b}{(3\(b\))}, als vorhin die Gleichung \(\alpha=\delta\) aus \Go{or-eq-2244-2a}{(2\(a\))} und \Go{or-eq-2244-2b}{(2\(b\))} abgeleitet wurde.

\SecKey{NII-s39}§. 39. Ebenso, wie wir im Vorigen eine aus zweigliedrigen Cykeln bestehende Gleichung mit einer aus denselben Puncten gebildeten und ebenfalls nur zweigliedrige Cykeln enthaltenden Gleichung verbanden und die beiden zugleich entsprechende Figur zu bestimmen suchten, so könnten wir, auf diesem Wege fortgehend, eine Gleichung mit zweigliedrigen und eine mit drei-, vier-, \(\ldots\) \(n\)-gliedrigen Cykeln, und allgemein zwei aus einerlei Puncten gebildete Gleichungen, die eine mit \(m\)-, die andere mit \(n\)-gliedrigen Cykeln, zusammenstellen und die beiden zugleich genügende Figur zu ermitteln suchen. Ein Versuch dieser Art würde uns aber bald von einer solchen Procedur abzustehen nöthigen, indem unter der Annahme, dass keine zwei in einer Gleichung verschiedenartig bezeichneten Puncte bei der Construction identisch werden (\Go{or-NII-s8}{§. 8}), die Mehrzahl jener Paare von Gleichungen zu verwerfen und allgemeine Resultate wohl schwerlich auf solchem Wege zu erlangen sein dürften.

\NFolio{MB2}{610}\emph{Wir wollen daher, statt von zwei mit ihren Puncten in extenso niedergeschriebenen Gleichungen auszugehen, zunächst bloss die Basen der zwei Gleichungen festsetzen und aus einem willkürlich angenommenen Puncte, den die Figur haben soll, die übrigen Puncte, welche aus jenem durch die eine und die andere Basis erzeugt werden, zu bestimmen suchen.}

Hierbei ist aber vor Allem zu bemerken, dass eine Figur, welcher zwei Basen zugleich zukommen, im Allgemeinen immer noch rücksichtlich mehrerer anderer Basen symmetrisch ist. Denn bedeute \(\Sigma\) ein gegen die zwei Basen \(b\) und \(\beta\) zugleich symmetrisches System von Puncten. Man füge demselben \(b\) und \(\beta\) selbst als Elemente hinzu und betrachte das damit entstehende System \(b\beta\Sigma\) als ein ursprünglich gegebenes, aus welchem ein gegen \(b\) und \(\beta\) zugleich symmetrisches System erzeugt werden soll. Sei nun die Basis \(b\) von der \(n^{\text{ten}}\) Ordnung, und bezeichne \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{n-1}\) die \(n-1\) aus \(\beta\), und \(\Sigma_1\), \(\Sigma_2\), \(\ldots\), \(\Sigma_{n-1}\) die \(n-1\) aus \(\Sigma\) durch \(b\) erzeugten Gebilde, so sind die aus \(b\beta\Sigma\) durch \(b\) erzeugten \(n-1\) Systeme, weil \(b\) von einem derselben zum anderen sich selbst entspricht:
\[b\beta_1\Sigma_1,\quad b\beta_2\Sigma_2,\quad \ldots,\quad b\beta_{n-1}\Sigma_{n-1}.\]
Alle diese \(n-1\) Systeme sind einander gleich und ähnlich, und es ist mithin \(\beta_1\) eine ebensolche Basis von \(\Sigma_1\), \(\beta_2\) eine ebensolche von \(\Sigma_2\), \(\ldots\), wie \(\beta\) von \(\Sigma\) war. Weil aber \(\Sigma\) in Bezug auf \(b\) schon symmetrisch sein soll, so sind \(\Sigma_1\), \(\Sigma_2\), \(\ldots\), \(\Sigma_{n-1}\) aus denselben Puncten wie \(\Sigma\) bestehende Systeme, nur dass sie diese Puncte in immer anderer Folge enthalten, und wir schliessen demnach:

\emph{Ist ein System von Puncten in Bezug auf zwei Basen (\(b\) und \(\beta\)) zugleich symmetrisch, so sind immer auch noch alle diejenigen Elemente, welche aus der einen Basis (\(\beta\)) durch die andere (\(b\)) erzeugt werden, Basen des Systems, und zwar von derselben Art, wie die Basis (\(\beta\)), aus der sie erzeugt wurden.}

Zwei \Sp{Basen} eines Systems heissen hierbei \Sp{von einerlei Art}, wenn die zwei Figuren, welche entstehen, indem man dem Systeme das eine Mal die eine, das andere Mal die andere Basis als Element hinzufügt, einander gleich und ähnlich sind.

Ganz ebenso, wie \(\beta\) durch \(b\) ver-\(n\)-facht wird, wird aber durch \(\beta\), wenn diese Basis von der \(\nu^{\text{ten}}\) Ordnung ist, eine jede der übrigen Basen \(b\), \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{n-1}\), so wie überhaupt durch jede der Basen \(\beta\), \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{n-1}\) eine jede der von \(b\), \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{n-1}\) jedesmal übrigen ver-\(\nu\)-facht. Bei Fortsetzung dieses Processes ver-\(n\)-facht oder ver-\(\nu\)-facht eine jede der jedesmal vorhandenen Basen, jenachdem sie die Natur von \(b\) oder \(\beta\) hat, eine jede der jedesmal übrigen, \NFolio{MB2}{611}und es würde somit eine unendliche Anzahl theils mit \(b\), theils mit \(\beta\) gleichartiger Basen --- wenigstens im Allgemeinen --- hervorgehen, sobald die zwei Ausgangsbasen \(b\) und \(\beta\) ihrer gegenseitigen Lage und Ordnung nach willkürlich angenommen worden wären. Allein bei solch einer unendlichen Menge von Basen würde auch die Anzahl der Puncte der ihnen zugehörigen Figur eine unendliche sein. Denn gesetzt auch, dass man den willkürlichen Ausgangspunct in einer der Basen selbst, etwa in \(b\), angenommen hätte, so müsste der entsprechende Ort in jeder mit \(b\) gleichartigen Basis ein Punct des Systems sein. Bei der Unstatthaftigkeit eines solchen Systems unendlich vieler Puncte wird man daher immer darauf bedacht sein müssen, die Ordnungszahlen und die gegenseitige Lage der Ausgangsbasen \(b\) und \(\beta\) so zu bestimmen, dass von den aus und durch \(b\) und \(\beta\) erzeugten neuen Basen, wenn auch die anfänglichen ihrer Lage nach durchweg verschieden sind, doch die späteren mit den anfänglichen zusammenfallen, und somit die Anzahl aller endlich bleibt.

\SecKey{NII-s40}§. 40. Eine Basis ist entweder ein \Sp{Punct} oder eine \Sp{Gerade} oder eine \Sp{Ebene}, und es können daher, wenn wir diese drei Elemente kurz mit \(p\), \(g\), \(e\) bezeichnen, die zwei Ausgangsbasen entweder \(p\) und \(g\), oder \(g\) und \(g\), oder \(p\) und \(e\), oder \(g\) und \(e\), oder \(e\) und \(e\) sein. Denn die hier fehlende Combination \(p\) und \(p\) ist deshalb weggelassen worden, weil zwei basische Puncte stets coïncidiren, und weil, wenn sie auch von höherer Ordnung als der zweiten sind, wie dies bei ebenen Figuren möglich ist, sie in Vereinigung aus jedem Puncte der Ebene ein ebenes reguläres Vieleck erzeugen, dessen Eckenzahl die kleinste durch beide Ordnungszahlen theilbare ist, und sie daher gleich wirkend mit einem einfachen basischen Puncte sind, dessen Ordnung durch jene kleinste Zahl ausgedrückt wird. Ist z. B. der eine Punct von der vierten, der andere von der sechsten Ordnung, so ist die erzeugte Figur ein reguläres Zwölfeck, als welches sowohl aus drei regulären Vierecken, als auch aus zwei regulären Sechsecken zusammengesetzt betrachtet werden kann.

Aus analogem Grunde bleiben im Folgenden auch die Fälle ausgeschlossen, wenn die zwei Basen zwei \Sp{coïncidirende Gerade} oder zwei \Sp{coïncidirende Ebenen} sind.

Ebenso kommt hier die Symmetrie in einer Geraden nicht in Betracht, weil bei einer geradlinigen symmetrischen Figur die Basis immer nur ein Punct und dabei von der zweiten Ordnung ist, und daher zwei Basen gleich wirkend mit einer einzigen sein würden.

\NFolio{MB2}{612}Ist die Figur in einer Ebene enthalten, so kommen von den obigen fünf Fällen nur die zwei ersten (\(p\) und \(g\), \(g\) und \(g\)) in Berücksichtigung. Bei räumlichen Figuren dagegen kann jeder der fünf Fälle einzeln stattfinden, von denen jedoch der dritte (\(p\) und \(e\)) sogleich hier seine Erledigung finden mag. Sind nämlich die zwei Basen eine Ebene \(e\) und ein in ihr liegender Punct \(p\), ist also jede der beiden Basen von der zweiten Ordnung, so werden durch sie und aus ihnen keine neuen erzeugt; und wenn aus dem willkürlichen Punct \(A\) durch \(e\) der Punct \(B\) und durch \(p\) der Punct \(C\) erzeugt werden, so sind die aus \(B\) und \(C\) resp. durch \(p\) und \(e\) erzeugten Puncte ein und derselbe Punct \(D\), und die Construction ist damit beendigt. Es ist aber, wie ohne Weiteres einleuchtet, \(ABCD\) ein Rechteck, dessen Mittelpunct \(p\), und dessen Seiten \(AB\) und \(CD\) von \(e\) rechtwinklig halbirt werden.

\ShortRule
\Head{\HeadMark{NII-h2262}{VIII. Von den aus der Annahme zweier Basen entstehenden ebenen symmetrischen Figuren}VIII. Von den aus der Annahme zweier Basen entstehenden ebenen symmetrischen Figuren.}
\SecKey{NII-s41}§. 41. \emph{In einer Ebene können die Basen der zwei Gleichungen entweder ein Punct und eine Gerade, oder zwei Gerade sein.}

Im \Sp{ersteren Falle} heisse \(O\) der basische Punct, und \(P\) sei irgend ein mit \(O\) nicht coïncidirender Punct der durch \(O\) gehenden basischen Geraden. Ist nun \(O\) von der \(n^{\text{ten}}\) Ordnung, so werden aus \(P\) durch \(O\) noch \(n-1\) andere Puncte \(Q\), \(R\), \(S\), \(\ldots\) erzeugt, welche der Reihe nach nebst \(P\) in einem um \(O\) als Mittelpunct mit \(OP\) als Halbmesser beschriebenen Kreise so liegen, dass der Bogen
\[PQ=QR=RS=\ldots=\frac{1}{n}360^{\circ},\]
wenn wir, was immer geschehen kann, annehmen, dass \(Q\) einer der zwei dem \(P\) nächstliegenden Theilpuncte ist. Die Geraden \(OQ\), \(OR\), \(OS\), \(\ldots\) sind alsdann die aus \(OP\) durch \(O\) erzeugten Basen, und zwar ebenso, wie \(OP\) selbst, von der zweiten Ordnung. Ist nun \(n\) ungerade, so sind \(OP\), \(OQ\), \(OR\), \(OS\), \(\ldots\) \(n\) verschiedene Gerade; bei einem geraden \(n\) dagegen liegen die Theilpuncte paarweise einander gegenüber, und die Anzahl der Geraden reducirt sich auf \(\frac{1}{2}n\). \emph{Diese \(n\) Geraden in dem einen und \(\frac{1}{2}n\) in dem anderen Falle} \NFolio{MB2}{613}\emph{bilden in Vereinigung mit \(O\) das vollständige System der Basen}, indem von keinen zwei derselben die eine aus der anderen eine nicht schon vorhandene erzeugt. Denn so wird z. B. durch \(OP\) aus \(OQ\) die der Geraden \(OP\) zunächst vorhergehende, aus \(OR\) die zweite vorhergehende, u. s. w. erzeugt.

\SecKey{NII-s42}§. 42. Um nun die aus einem willkürlichen Puncte \(A\) der Ebene durch die Basen \(O\) und \(OP\) erzeugten übrigen Puncte zu finden, wollen wir zunächst die in Bezug auf diese Basen zwischen \(O\), \(P\), \(Q\), \(R\), \(\ldots\) selbst statthabenden zwei Gleichungen bilden. Sie sind, wenn wir beispielsweise zuerst \(n=3\) setzen,
\[\EqKey{or-eq-2265-I}\EqKey{or-eq-2265-II}\text{(I)}\quad \begin{aligned} &OPQR \\ ={}&OQRP \end{aligned}\text{ und }\text{(II)}\quad \begin{aligned} &OPQR \\ ={}&OPRQ, \end{aligned}\]
wo sich \Go{or-eq-2265-I}{(I)} auf \(O\) und \Go{or-eq-2265-II}{(II)} auf \(OP\) als Basis bezieht. Sind daher \(B\) und \(C\) die aus dem willkürlichen Puncte \(A\) (der nicht nothwendig, wie in \Go{or-fig-MB2_613.11}{Fig. 11} in Rücksicht auf das Folgende, mit \(P\) von \(O\) gleich weit entfernt zu sein braucht) durch \(O\) erzeugten Puncte, und ist \(A'\) der aus \(A\) durch \(OP\) erzeugte, so hat man:
\[\EqKey{or-eq-2265-IS}\begin{aligned} &OPQRABC \\ ={}&OQRPBCA, \end{aligned} \tag{I*}\]
\[\EqKey{or-eq-2265-IIS}\begin{aligned} &OPQRAA' \\ ={}&OPRQA'A. \end{aligned} \tag{II*}\]
Aus \Go{or-eq-2265-IS}{(I*)} folgt aber \(OPQA=OQRB=ORPC\), und aus \Go{or-eq-2265-IIS}{(II*)} \(OPQA=OPRA'\). Mithin haben \(B\) gegen das Dreieck \(OQR\), \(C\) gegen \(ORP\) und \(A'\) gegen \(OPR\) sämmtlich einerlei Lage, dieselbe nämlich, wie \(A\) gegen \(OPQ\); und hierdurch sind mit dem Orte von \(A\) die Oerter von \(B\), \(C\), \(A'\) vollkommen bestimmt. Indessen kann dieses noch einfacher geschehen, wenn wir den beliebigen Punct \(P\) in der gegebenen basischen Geraden in gleicher Entfernung mit \(A\) von dem basischen Puncte \(O\) annehmen (vergl. \Go{or-fig-MB2_613.11}{Fig. 11}). Denn alsdann liegen nach \Go{or-eq-2265-IS}{(I*)} und \Go{or-eq-2265-IIS}{(II*)} \(A\), \(B\), \(C\), \(A'\) mit \(P\), \(Q\), \(R\) in dem um \(O\) beschriebenen Kreise und haben darin resp. gegen die Bögen \(PQ\), \(QR\), \(RP\), \(PR\) einerlei Lage.

\Figs{\OneFig{MB2_613.11}{11}}
Sind aber \(VX\) und \(YZ\) zwei einander gleiche Bögen eines Kreises --- gleichviel, ob sie einerlei Sinn haben, oder nicht ---, und hat von zwei Puncten \(A\) und \(B\) des Kreises der eine \(A\) gegen \(V\) und \(X\) dieselbe Lage, wie der andere \(B\) gegen \(Y\) und \(Z\), ist also \(AVX=BYZ\), so haben wir, indem wir \(A\), als einen auf gewisse \NFolio{MB2}{614}Weise von \(V\) und \(X\) abhängigen Punct, durch das Symbol \(VX\) ausdrücken, den anderen mit \(YZ\) zu bezeichnen.

Geben wir demnach dem willkürlichen Puncte \(A\) das Symbol \(PQ\), so können wir die übrigen aus ihm durch die beiden Basen erzeugten Puncte bequem durch ähnliche Symbole ausdrücken. Denn nach \Go{or-eq-2265-I}{(I)} entspricht dem Puncte \(PQ\) der Punct \(QR\), dem \(QR\) der Punct \(RP\) und dem \(RP\) wieder \(PQ\); d. h. aus \(PQ\) werden durch \(O\) die Puncte \(QR\) und \(RP\) erzeugt.

Gehen wir jetzt zu der Gleichung \Go{or-eq-2265-II}{(II)} über und suchen die Puncte auf, die aus den drei bis jetzt vorhandenen durch die Basis \(OP\) erzeugt werden, so entsteht aus \(PQ\) der Punct \(PR\) (und aus \(PR\) rückwärts \(PQ\)), aus \(QR\) entsteht \(RQ\) und aus \(RP\) der Punct \(QP\). Aus diesen drei neuen Puncten \(PR\), \(RQ\), \(QP\) gehen aber mittelst \Go{or-eq-2265-I}{(I)} keine neuen hervor, sondern wiederum sie selbst, und die Figur ist daher vollständig.

Um sie zu construiren, nehme man in dem durch \(P\), \(Q\), \(R\) in drei gleiche Theile von je \(120^{\circ}\) getheilten Kreise (vergl. \Go{or-fig-MB2_613.11}{Fig. 11}) den Punct \(PQ\) beliebig an. Den von \(P\) nach \(Q\) hin bis zum Puncte \(PQ\) zurückzulegenden Weg nenne man \(\alpha\), so wird gleicherweise \(QP\) von \(Q\) nach \(P\) hin, \(QR\) von \(Q\) nach \(R\) hin, u. s. w. um \(\alpha\) abstehend zu nehmen sein.

Um noch die zwei auf die zwei Basen sich beziehenden Gleichungen zu entwickeln, welche zwischen den sechs Puncten der Figur stattfinden müssen, bezeichne man der Einfachheit willen die sechs Puncte
\[PQ,\quad QR,\quad RP,\quad QP,\quad RQ,\quad PR\]
mit
\[A,\quad B,\quad C,\quad C',\quad B',\quad A'\]
und schreibe auf die linke oder obere Seite jeder Gleichung \(ABCC'B'A'\). In welcher Ordnung diese Buchstaben auf der rechten oder unteren Seite gestellt werden müssen, ergibt sich unmittelbar aus \Go{or-eq-2265-I}{(I)} und \Go{or-eq-2265-II}{(II)}. Denn wir ersehen daraus, dass dem \(A\) oder \(PQ\) in \Go{or-eq-2265-I}{(I)} der Punct \(QR\) oder \(B\), in \Go{or-eq-2265-II}{(II)} der Punct \(PR\) oder \(A'\) entspricht, u. s. w. Wir erhalten auf solche Weise:
\[\text{(I*)}\quad \begin{aligned} &ABCC'B'A' \\ ={}&BCAB'A'C', \end{aligned}\quad \text{(II\(_{*}\))}\quad \begin{aligned} &ABCA'B'C' \\ ={}&A'B'C'ABC, \end{aligned}\]
zwei Gleichungen, von denen die erste bereits cyklisch ist, die zweite aber, wenn wir sie cyklisch ordnen, sich umgestaltet in
\[\EqKey{or-eq-2271-IIS}\begin{aligned} &AA'BB'CC' \\ ={}&A'AB'BC'C. \end{aligned} \tag{II*}\]
Dass die erhaltene Figur auch in Bezug auf \(OQ\) und \(OR\) symmetrisch sein muss, geht aus dem allgemeinen Satze in \Go{or-NII-s39}{§. 39} hervor, \NFolio{MB2}{615}und man sieht leicht (vergl. \Go{or-NII-s38}{§. 38}), wie die diese Symmetrie darstellenden Gleichungen aus \Go{or-eq-2265-I}{(I)} und \Go{or-eq-2265-II}{(II)} abgeleitet werden können. So folgt aus \Go{or-eq-2265-I}{(I)} und \Go{or-eq-2265-II}{(II)} unmittelbar:
\[QRP=PRQ, \tag{III}\]
welches die Gleichung in Bezug auf die basische Gerade \(OR\) ist. Hieraus aber fliesst die entsprechende cyklische Gleichung zwischen den Puncten der Figur:
\[\EqKey{or-eq-2271-IIIS}\begin{aligned} &A'BB'CC'A \\ ={}&BA'CB'AC'. \end{aligned} \tag{III*}\]
Dieselbe Bemerkung gilt auch für alle durch zwei cyklische Gleichungen bestimmte Figuren überhaupt, und ich werde sie daher im Folgenden nicht wiederholen --- eben so wenig als die, dass jeder der aus \(A\) erzeugten Puncte einer solchen Figur, als Ausgangspunct genommen, dasselbe System von Puncten gibt.

\SecKey{NII-s43}§. 43. Ist \(n=4\), so theile man den um \(O\) durch den willkürlichen Ausgangspunct der Figur beschriebenen Kreis in \(P\), \(Q\), \(R\), \(S\) in vier gleiche Theile (vergl. \Go{or-fig-MB2_615.12}{Fig. 12}). Die Gleichungen zwischen diesen Puncten für die quaternäre Basis \(O\) und die binäre Basis \(OP\) sind:
\[\EqKey{or-eq-2272-I}\EqKey{or-eq-2272-II}\text{(I)}\quad \begin{aligned} &PQRS \\ ={}&QRSP \end{aligned}\text{ und }\text{(II)}\quad \begin{aligned} &PQSR \\ ={}&PSQR, \end{aligned}\]
von denen \Go{or-eq-2272-II}{(II)} zugleich für die Basis \(OR\) gilt, oder --- wie wir vielmehr sagen müssen --- es ist \Go{or-eq-2272-II}{(II)} die Gleichung für die binäre Basis \(POR\), indem, nach der schon in \Go{or-NII-s41}{§. 41} gemachten Bemerkung, für \(n=4\) sich die Anzahl der Basen \(OP\), \(OQ\), \(OR\), \(OS\) auf zwei, \(POR\) und \(QOS\), reducirt.

Aus dem, wie vorhin, durch \(PQ\) ausgedrückten Ausgangspuncte der Figur werden nun durch \(O\) nach \Go{or-eq-2272-I}{(I)} die drei Puncte \(QR\), \(RS\), \(SP\), und aus allen diesen vier Puncten durch \(OP\) nach \Go{or-eq-2272-II}{(II)} die vier Puncte \(PS\), \(SR\), \(RQ\), \(QP\), aus diesen aber durch \Go{or-eq-2272-I}{(I)} keine neuen erzeugt. Die Figur besteht demnach aus den acht Puncten
\[\begin{array}{llll} PQ,&QR,&RS,&SP, \\ QP,&RQ,&SR,&PS, \end{array}\]
und ihre Construction ist der für \(n=3\) gezeigten ganz analog. Bezeichnen wir sie der Reihe nach mit \(A\), \(B\), \(C\), \(D\), \(D'\), \(C'\), \(B'\), \(A'\), so finden sich auf eben die Art, wie vorhin, die ihre Symmetrie in Bezug auf \(O\) und \(OP\) darstellenden Gleichungen:
\NFolio{MB2}{616}\[\text{(I*)}\quad \begin{aligned} &ABCDD'C'B'A' \\ ={}&BCDAC'B'A'D', \end{aligned}\quad \text{(II*)}\quad \begin{aligned} &AA'BB'CC'DD' \\ ={}&A'AB'BC'CD'D. \end{aligned}\]
Um endlich noch die Gleichung zwischen \(P\), \(Q\), \(R\), \(S\) für die binäre Basis \(QS\) aus \Go{or-eq-2272-I}{(I)} und \Go{or-eq-2272-II}{(II)} zu entwickeln, so sind \Go{or-eq-2272-I}{(I)} und \Go{or-eq-2272-II}{(II)} resp. identisch mit
\[\begin{aligned} &QRSP \\ ={}&RSPQ \end{aligned}\text{ und }\begin{aligned} &RSPQ \\ ={}&RQPS. \end{aligned}\]
Aus \Go{or-eq-2272-I}{(I)} folgt aber in Vereinigung mit diesen letzten beiden Gleichungen
\[\begin{aligned} &PQRS \\ ={}&RQPS, \end{aligned} \tag{III}\]
welches die verlangte Gleichung ist.

\Figs{\OneFig{MB2_615.12}{12}}
Es würde überflüssig sein, dem \(n\) noch mehrere specielle Werthe beizulegen. Schon aus dem Bisherigen geht zur Genüge hervor, \emph{dass in einer Ebene durch einen basischen Punct \(O\) und eine basische Gerade \(OP\) aus einem willkürlichen Puncte \(A\) im Allgemeinen \(2n-1\) andere Puncte erzeugt werden; dass alle \(2n\) Puncte in einem um \(O\) mit \(OA\) beschriebenen Kreise liegen; dass, wenn \(P\) der eine der beiden Durchschnitte des Kreises mit \(OP\) ist, und man den Kreis von \(P\) aus in \(n\) gleiche Theile theilt, die \(2n\) Puncte paarweise von den \(n\) Theilpuncten in gleichen Entfernungen, die auch von einem Theilpuncte zum anderen einander gleich sind, abstehen; dass endlich, wenn \(A\) mit einem der \(n\) Theilpuncte zusammenfällt, die \(n\) Theilpuncte selbst die aus \(A\) zu construirende Figur bilden.}

Für \(n=2\) liegen die zwei Theilpuncte \(P\) und \(Q\) einander gegenüber, und die vier Puncte der Figur bilden, wie in \Go{or-NII-s36}{§. 36}, ein Rechteck, dessen Seiten abwechselnd mit \(PQ\) parallel und auf \(PQ\) normal sind. Von den zwei allein möglichen Combinationen \(PQ\) und \(QP\) der beiden Theilpuncte würde dann eine jede zwei Puncte zugleich ausgedrückt haben. Sind nämlich \(P\), \(Q\), \(A\), \(B\) vier Puncte eines Kreises und ist \(PQA=PQB\), so können \(A\) und \(B\) nur dann zwei verschiedene Puncte sein, wenn \(PQ=180^{\circ}\) ist; und diese zwei Puncte liegen gegen \(PQ\) symmetrisch.

\SecKey{NII-s44}§. 44. Bei ebenen Figuren ist jetzt noch der Fall zu untersuchen, wenn die zwei Ausgangsbasen \Sp{zwei Gerade} sind. Die aus ihnen und durch sie erzeugten Basen werden ebenfalls Gerade sein, und alle diese Geraden, deren nothwendig endliche Anzahl \(=n\) sei, werden sich in einem Puncte \(O\) schneiden. Man beschreibe um \(O\) mit \(OA\), wenn \(A\) den willkürlichen Ausgangspunct bezeichnet, einen Kreis, welcher die \(n\) Geraden in \(2n\) Puncten schneiden wird. Von diesen \NFolio{MB2}{617}\(2n\) Puncten heissen \(P\), \(Q\), \(R\), \(\ldots\) \(n\) im Kreise zunächst auf einander folgende, die \(n\) übrigen nenne man in derselben Folge \(P'\), \(Q'\), \(R'\), \(\ldots\), so dass \(PP'\), \(QQ'\), \(RR'\), \(\ldots\) die \(n\) Basen sind. Man sieht nun leicht, dass von den \(2n\) Bögen \(PQ\), \(QR\), \(\ldots\), \(P'Q'\), \(Q'R'\), \(\ldots\), in welche der Kreis durch die \(n\) Basen getheilt wird, je zwei nächstfolgende, wie \(PQ\) und \(QR\), einander gleich sein müssen. Denn wären sie ungleich, etwa \(PQ<QR\), so würde die aus \(OP\) durch \(OQ\) erzeugte Basis fehlen. Sind aber die \(2n\) Bögen alle einander gleich, so werden durch jede der \(n\) Basen von den jedesmal\Sic{147} je zwei, welche mit der ersten zu verschiedenen Seiten gleiche Winkel machen, gegenseitig aus einander erzeugt. Jeder der \(2n\) Bögen muss daher \(=360^{\circ}:2n=180^{\circ}:n\) sein; woraus weiter folgt, \emph{dass, wenn die Anzahl der basischen Geraden \(=n\) sein soll, der Winkel, den die zwei Ausgangsbasen mit einander einschliessen, \(=180^{\circ}:n\) oder überhaupt \(m.180^{\circ}:n\) sein muss, wo \(m\) eine Primzahl gegen \(n\) ist.} Der Einfachheit willen nehmen wir im Folgenden \(m=1\) und \(OP\) und \(OQ\) als Ausgangsbasen.

\SecKey{NII-s45}§. 45. Setzen wir nun zuerst \(n=2\), so kommen zu diesen zwei Basen keine neuen hinzu, und in Bezug auf sie sind die Gleichungen zwischen ihren Endpuncten:
\[\EqKey{or-eq-2278-I}\EqKey{or-eq-2278-II}\text{(I)}\quad \begin{aligned} &PP'QQ' \\ ={}&PP'Q'Q, \end{aligned}\quad \text{(II)}\quad \begin{aligned} &QQ'PP' \\ ={}&QQ'P'P. \end{aligned}\]
Aus dem willkürlichen Puncte \(PQ\) des Kreises (vergl. \Go{or-fig-MB2_617.13}{Fig. 13}) wird nun durch \Go{or-eq-2278-I}{(I)}, d. i. durch die Basis, auf welche sich die Gleichung \Go{or-eq-2278-I}{(I)} bezieht, der Punct \(PQ'\) und kein anderer, aus \(PQ'\) durch \Go{or-eq-2278-II}{(II)} der Punct \(P'Q'\), hieraus durch \Go{or-eq-2278-I}{(I)} der Punct \(P'Q\), hieraus durch \Go{or-eq-2278-II}{(II)} wieder \(PQ\) erzeugt. Die Figur besteht demnach aus den vier Puncten \(PQ\), \(PQ'\), \(P'Q'\), \(P'Q\), zwischen denen, wenn wir sie \(A\), \(A'\), \(B\), \(B'\) nennen, in Bezug auf \Go{or-eq-2278-I}{(I)} und \Go{or-eq-2278-II}{(II)} die zwei Gleichungen
\[\text{(I*)}\quad \begin{aligned} &AA'BB' \\ ={}&A'AB'B \end{aligned}\text{ und }\text{(II*)}\quad \begin{aligned} &A'BB'A \\ ={}&BA'AB' \end{aligned}\]
stattfinden, dieselben, welche schon in \Go{or-NII-s36}{§. 36} in Betracht gekommen sind, und wonach die Figur \(AB'BA'\) ein Rechteck ist. Diesem Rechteck kommen nach \Go{or-NII-s43}{§. 43} sein Mittelpunct und die Gerade, welche das eine Paar gegenüberliegender Seiten halbirt, als Basen zu. Aus dem Gegenwärtigen aber folgt, dass auch die durch \NFolio{MB2}{618}die Mittelpuncte des anderen Seitenpaares gelegte Gerade eine Basis ist.

\Figs{\OneFig{MB2_617.13}{13}}
\SecKey{NII-s46}§. 46. Für \(n=3\) wird \(POQ=60^{\circ}\), und die Gleichungen zwischen den Puncten, durch welche die Basen bestimmt werden, oder die \Sp{Basengleichungen}, wie wir sie kurz nennen wollen, in Bezug auf \(PP'\) und \(QQ'\) sind:
\[\EqKey{or-eq-2280-I}\EqKey{or-eq-2280-II}\text{(I)}\quad \begin{aligned} &PQRP'Q'R' \\ ={}&PR'Q'P'RQ, \end{aligned}\quad \text{(II)}\quad \begin{aligned} &QRP'Q'R'P \\ ={}&QPR'Q'P'R. \end{aligned}\]
Die abwechselnd durch \Go{or-eq-2280-I}{(I)} und \Go{or-eq-2280-II}{(II)} aus einander erzeugten Puncte sind, wenn wir von \(PQ\) ausgehen,
\[PQ,\quad PR',\quad RP',\quad Q'P',\quad Q'R',\quad RQ,\quad PQ,\]
die man (vergl. \Go{or-fig-MB2_618.14}{Fig. 14}) mit
\[A,\quad A',\quad B,\quad B',\quad C,\quad C',\quad A\]
bezeichne. Die cyklischen Gleichungen zwischen denselben in Bezug auf \(PP'\) und \(QQ'\) finden sich vermittelst \Go{or-eq-2280-I}{(I)} und \Go{or-eq-2280-II}{(II)}:
\[\begin{aligned} &AA'BB'CC' \\ ={}&A'AB'BC'C, \end{aligned} \tag{I*}\]
\[\begin{aligned} &A'BB'CC'A \\ ={}&BA'CB'AC', \end{aligned} \tag{II*}\]
also einerlei mit den bereits in \Go{or-NII-s42}{§. 42} erhaltenen Gleichungen \Go{or-eq-2271-IIS}{(II*)} und \Go{or-eq-2271-IIIS}{(III*)}, welche wir aus einer basischen Geraden und einem ternären basischen Puncte entwickelt hatten.

\Figs{\OneFig{MB2_618.14}{14}}
Ebenso würde sich für \(n=4\), also für \(POQ=45^{\circ}\), dieselbe symmetrische Figur zwischen acht Puncten ergeben, die wir in \Go{or-NII-s43}{§. 43} zwischen \(A\), \(B\), \(C\), \(D\), \(D'\), \(C'\), \(B'\), \(A'\) unter der Voraussetzung einer basischen Geraden und eines quaternären basischen Punctes erhalten hatten. Aus der jetzigen Ableitung der Figur würden wir aber erkennen, dass ihr ausser den dort schon bemerkten zwei sich rechtwinklig schneidenden basischen Geraden noch zwei andere zukommen, welche diese rechten Winkel halbiren.

\emph{Auf gleiche Art werden nun auch für höhere Werthe von \(n\) die im Vorigen mit einer Geraden und einem Puncte und jetzt mit zwei Geraden als Basen zu construirenden Figuren immer identisch sein. Vollständig sind nämlich die Basen einer solchen Figur ein Punct \(O\) der \(n^{\text{ten}}\) Ordnung und \(n\) sich in ihm unter gleichen Winkeln schneidende Gerade. Die Figur selbst aber besteht aus \(2n\) Puncten, welche in einem um \(O\) zu beschreibenden Kreise also liegen, dass die Bögen} \NFolio{MB2}{619}\emph{zwischen je zwei nächstfolgenden abwechselnd einander gleich sind, und dass der Mittelpunct eines dieser Bögen in eine basische Gerade und damit auch die Mittelpuncte der übrigen in dergleichen fallen.}

\ShortRule
\Head{\HeadMark{NII-h2285}{IX. Von den durch zwei Basen zweiter Ordnung erzeugten symmetrischen Figuren im Raume}IX. Von den durch zwei Basen zweiter Ordnung erzeugten symmetrischen Figuren im Raume.}
\SecKey{NII-s47}§. 47. Die Basen der beiden Gleichungen können (\Go{or-NII-s40}{§. 40}) entweder zwei Ebenen, oder zwei Gerade, oder ein Punct und eine Gerade, oder eine Gerade und eine Ebene sein, da der einfache Fall, wenn die eine Basis ein Punct, die andere eine Ebene ist, schon in Obigem betrachtet worden ist. Wir wollen zunächst diejenigen Figuren in Untersuchung ziehen, bei denen jede der beiden Basen bloss von der zweiten Ordnung ist. Unter dieser Annahme lässt sich der dritte der oben genannten vier Fälle, nämlich wenn die erzeugenden Basen eine Gerade der zweiten Ordnung und ein in ihr liegender Punct sind, sofort dahin erledigen, dass die aus diesen beiden Basen hervorgehende Figur ein Rechteck ist; mithin bleiben nur drei von jenen vier Fällen übrig. Nehmen wir daher fürs Erste

\Head{\HeadMark{NII-h2287}{A. zwei basische Ebenen}A. zwei basische Ebenen}
\noindent an. Liegen zwei Puncte \(A\) und \(B\) symmetrisch in Bezug auf eine Ebene \(\varphi\), so haben sie auch in Bezug auf jede Gerade \(p\), in welcher die Ebene von einer durch \(A\) und \(B\) gelegten und sie mithin rechtwinklig schneidenden Ebene getroffen wird, symmetrische Lage. Sind daher zwei Ebenen \(\varphi\) und \(\chi\) als Basen gegeben, und legt man durch den willkürlichen Ausgangspunct \(A\) eine sie beide rechtwinklig in den Geraden \(p\) und \(q\) schneidende Ebene, so ist der aus \(A\) durch \(\varphi\) erzeugte Punct \(B\) einerlei mit dem in der Ebene \(pq\) aus \(A\) durch \(p\) erzeugten; der aus \(B\) durch \(\chi\) erzeugte Punct \(C\) einerlei mit dem in der Ebene \(pq\) aus \(B\) durch \(q\) erzeugten; u. s. w. \emph{Alle aus \(A\) durch die Ebenen \(\varphi\) und \(\chi\) nach und nach erzeugten Puncte werden folglich in der Ebene \(pq\) liegen und einerlei sein mit denen, welche aus \(A\) durch die basischen Geraden \(p\) und \(q\) hervorgehen.}

Die aus \(A\) entstehende Figur ist daher dieselbe, welche bereits in \Go{or-NII-s44}{§. 44} ff. construirt worden. Es muss deshalb, damit die Anzahl der Puncte der Figur nicht unendlich gross werde, der Winkel \NFolio{MB2}{620}von \(q\) mit \(p\), d. i. der Winkel der beiden basischen Ebenen \(\varphi\) und \(\chi\), \(=m.360^{\circ}\Sic{148}:n\) sein, wo \(m\) und \(n\) relative Primzahlen sind. \emph{Man lege alsdann durch \(A\) eine auf der Durchschnittslinie der beiden Ebenen normale Ebene und beschreibe in dieser zwei reguläre \(n\)-Ecke \(ABC\ldots\) und \(A'B'C'\ldots\), welche die Durchschnittslinie zur gemeinsamen Axe haben, und von deren einem der Punct \(A\), von deren anderem der aus \(A\) durch eine der beiden basischen Ebenen erzeugte Punct \(A'\) eine der \(n\) Ecken ist. Die Basen dieser Figur sind \(n\) durch die Axe gelegte und gleiche Winkel mit einander machende Ebenen, unter denen sich die eine und folglich auch die andere der zwei gegebenen basischen Ebenen mit befinden; nächstdem aber noch die Axe selbst, welche eine basische Gerade der \(n^{\text{ten}}\) Ordnung ist.}

\SecKey{NII-s48}§. 48. Zweitens wollen wir als Ausgangsbasen

\Head{\HeadMark{NII-h2291}{B. zwei basische Gerade zweiter Ordnung}B. zwei basische Gerade zweiter Ordnung}
\noindent in Betracht ziehen. Nennen wir sie \(p\) und \(q\), so ist die aus \(p\) durch \(q\) erzeugte Basis \(r\) eine Gerade der zweiten Ordnung, welche, durch den Durchschnitt \(O\) von \(p\) mit \(q\) gehend, mit \(p\) und \(q\) in einer Ebene so liegt, dass der Winkel \(p^{\wedge}r\) von \(q\) halbirt wird. Die Basen \(p\) und \(q\) und alle durch sie und aus ihnen erzeugten bilden daher, wie in \Go{or-NII-s44}{§. 44}, ein System in einer Ebene liegender und sich in \(O\) unter gleichen Winkeln schneidender Geraden. Ihre Anzahl wollen wir, wie dort, mit \(n\) bezeichnen und unter der Annahme, dass \(p\) und \(q\) zwei nächstfolgende unter ihnen sind, den Winkel \(p^{\wedge}q=180^{\circ}:n\) setzen. Weil aber jetzt der Punct \(A\) im Allgemeinen \Sp{ausserhalb} der Ebene \(pq\) liegen wird, so wollen wir um \(O\) mit \(OA\) als Halbmesser eine Kugelfläche beschreiben. Die \(n\) binären Axen werden dann in der Ebene eines Hauptkreises der Kugel liegen, und wir wollen die \(2n\) Durchschnitte derselben mit der Kugelfläche in der Ordnung, nach welcher sie in diesem Hauptkreise auf einander folgen, wie dort, \(P\), \(Q\), \(R\), \(\ldots\), \(P'\), \(Q'\), \(R'\), \(\ldots\) nennen. Zur Bezeichnung des Punctes \(A\) wird ferner der im Obigen angewendete Ausdruck \(PQ\) nicht mehr hinreichen. Denken wir uns daher noch die auf der Kugelfläche liegenden Pole jenes Hauptkreises hinzu, zwei Puncte, die in Bezug auf jeden der Durchmesser des Hauptkreises, also auch in Bezug auf die \(n\) binären Axen, symmetrisch liegen und \(N\) und \(N'\) heissen mögen. Setzen wir dann vorläufig, dass in Bezug auf die Axe \(p\) oder \(OP\) den Puncten \(Q\) und \(A\) die Puncte \(X\) und \(B\) entsprechen, so haben wir
\[NPQA=N'PXB.\] \NFolio{MB2}{621}Hiernach hat der Punct \(B\) auf der Kugelfläche gegen das sphärische Dreieck \(N'PX\) dieselbe Lage, wie \(A\) gegen das Dreieck \(NPQ\), und es ist daher \(B\) durch \(N'PX\) auszudrücken, wenn wir \(A\) mit \(NPQ\) bezeichnen.

Die Basengleichungen sind hiernach jetzt die nämlichen, wie in \Go{or-NII-s44}{§. 44} ff., nur dass wir bei jeder derselben auf der einen Seite \(NN'\) und auf der anderen \(N'N\) vorsetzen.

\SecKey{NII-s49}§. 49. Auf solche Weise hat man für \(n=2\):
\[\EqKey{or-eq-2294-I}\EqKey{or-eq-2294-II}\text{(I)}\quad \begin{aligned} &NN'PQP'Q' \\ ={}&N'NPQ'P'Q, \end{aligned}\quad \text{(II)}\quad \begin{aligned} &NN'QP'Q'P \\ ={}&N'NQPQ'P' \end{aligned}\]
und man erhält, von \(NPQ\) ausgehend, die abwechselnd durch \Go{or-eq-2294-I}{(I)} und \Go{or-eq-2294-II}{(II)} erzeugten Puncte
\[NPQ,\quad N'PQ',\quad NP'Q',\quad N'P'Q,\]
zwischen denen sich, wenn wir sie resp.
\[A,\quad A',\quad B,\quad B'\]
nennen, dieselben zwei Gleichungen
\[\text{(I*)}\quad \begin{aligned} &AA'BB' \\ ={}&A'AB'B, \end{aligned}\quad \text{(II*)}\quad \begin{aligned} &A'BB'A \\ ={}&BA'AB', \end{aligned}\]
wie in \Go{or-NII-s45}{§. 45}, finden. \Go{or-fig-MB2_621.15}{Fig. 15} stellt das System dieser Puncte in stereographischer Projection dar, wobei \(N'\) der Pol der Projection und damit die Ebene des Hauptkreises \(PQP'Q'\) die Projectionsebene ist. Die gegenseitige Lage der vier Puncte ist die schon in \Go{or-NII-s37}{§. 37} betrachtete; sie sind nämlich vier solche Ecken eines rechtwinkligen Parallelepipedums, von denen keine zwei die Ecken einer Kante und keine zwei die Ecken einer der vier Diagonalen dieses Körpers sind.

\Figs{\OneFig{MB2_621.15}{15}}
\SecKey{NII-s50}§. 50. Für \(n=3\) sind die zwei Basengleichungen
\[\EqKey{or-eq-2296-I}\begin{aligned} &NN'PQRP'Q'R' \\ ={}&N'NPR'Q'P'RQ, \end{aligned} \tag{I}\]
\[\EqKey{or-eq-2296-II}\begin{aligned} &NN'QRP'Q'R'P \\ ={}&N'NQPR'Q'P'R. \end{aligned} \tag{II}\]
Die aus \(NPQ\) abwechselnd mittelst \Go{or-eq-2296-I}{(I)} und \Go{or-eq-2296-II}{(II)} abzuleitenden Puncte sind dieselben, wie die in \Go{or-NII-s46}{§. 46} aus \(PQ\) abgeleiteten, nur dass diesen abwechselnd \(N\) und \(N'\) vorzusetzen sind, also:
\[NPQ,\quad N'PR',\quad NRP',\quad N'Q'P',\quad NQ'R',\quad N'RQ.\]
Nennen wir sie, wie dort,
\[A,\quad A',\quad B,\quad B',\quad C,\quad C',\] \NFolio{MB2}{622}so sind auch die zwei cyklischen Gleichungen für die zu construirende Figur dieselben, wie dort, nämlich mit Vorsetzung von \(N\) und \(N'\):
\[\EqKey{or-eq-2296-IS}\begin{aligned} &NN'AA'BB'CC' \\ ={}&N'NA'AB'BC'C, \end{aligned} \tag{I*}\]
\[\begin{aligned} &NN'A'BB'CC'A \\ ={}&N'NBA'CB'AC', \end{aligned} \tag{II*}\]
woraus durch gleiches Verfahren, wie in \Go{or-NII-s38}{§. 38}, sich ergibt:
\[\EqKey{or-eq-2296-IIIS}\begin{aligned} &NN'ABCC'B'A' \\ ={}&NN'BCAB'A'C'. \end{aligned} \tag{III*}\]
Die Figur besteht demnach auch hier aus zwei einander gleichen gleichseitigen Dreiecken \(ABC\) und \(C'B'A'\), welche \(NN'\) zur gemeinschaftlichen Axe haben, und von deren Ecken \(A\) und \(A'\), \(B\) und \(B'\), \(C\) und \(C'\) in Bezug auf \(PP'\) symmetrisch liegen. Sie unterscheidet sich von der in \Go{or-NII-s38}{§§. 38} und \Go{or-NII-s46}{46} gefundenen dadurch, dass jetzt der Ausgangspunct \(A\) im Allgemeinen ausserhalb der Ebene \(POQ\) liegen wird. Die Basen der Figur, deren stereographische Projection \Go{or-fig-MB2_622.16}{Fig. 16} darstellt, sind drei binäre Axen \(PP'\), \(QQ'\), \(RR'\) und eine ternäre Axe \(NN'\).

\Figs{\OneFig{MB2_622.16}{16}}
Für \(n=4\) ist die Figur aus zwei einander gleichen, ebenen regulären Vierecken \(ABCD\) und \(D'C'B'A'\) zusammengesetzt, welche eine gemeinsame Axe haben. Letztere ist eine quaternäre Axe der Figur. Die vier binären Axen sind in der zwischen den Ebenen der beiden Vierecke in der Mitte liegenden Ebene enthalten und halbiren die Linien \(A'A\), \(AD'\), \(D'B\), \(BC'\).

Die Entwickelung der diese Beschaffenheit der Figur ausdrückenden Gleichungen würde überflüssig sein, und ich bemerke nur noch, dass in der Gleichung
\[ABCDD'C'B'A'=BCDAC'B'A'D',\]
welche die zwei regulären Vierecke zu erkennen gibt, auf beiden Seiten \(NN'\) vorgesetzt werden kann, dass hiernach
\[NA=NB=NC=\ldots,\]
sowie
\[ND'=NC'=NB'=\ldots,\]
und dass deshalb die zwei regulären Vierecke als \Sp{ebene} zu construiren sind. --- Nicht eben würden sie sein, wenn dem \(N\) einerseits \(N'\) andererseits entspräche.

Ganz Analoges gilt auch für jeden höheren Werth von \(n\).

\SecKey{NII-s51}\NFolio{MB2}{623}§. 51. Die beiden Basen seien ferner

\Head{\HeadMark{NII-h2302}{C. eine Ebene und eine binäre Axe}C. eine Ebene und eine binäre Axe.}
Von einer um \(O\), als dem gegenseitigen Durchschnitt der Ebene und der Axe, beschriebenen Kugel seien \(PP'\) und \(QQ'\) zwei Durchmesser, die man sich mehrerer Anschaulichkeit willen horizontal denke, und \(NN'\) ein auf beiden rechtwinklig stehender, also verticaler Durchmesser. Man mache in dem Horizontalkreise die Bogen \(PQ=QR=RS=ST=\ldots=P'Q'=Q'R'=R'S'=S'T'=\ldots\), so ist, wie im Obigen, \(RR'\) der aus \(PP'\) durch \(QQ'\) erzeugte Durchmesser, \(SS'\) der aus \(QQ'\) durch \(RR'\) erzeugte, u. s. w. Zugleich aber wird, wenn wir, wie es immer geschehen kann, die Ebene des Verticalkreises \(NPN'P'\) als die gegebene basische Ebene und \(QQ'\) als die gegebene binäre Axe nehmen, \(NRN'R'\) die aus \(NPN'P'\) durch \(QQ'\) erzeugte Ebene, \(SS'\) die aus \(QQ'\) durch \(NRN'R'\) erzeugte Axe, \(NTN'T'\) die aus \(NRN'R'\) durch \(SS'\) erzeugte Ebene sein, und so fort abwechselnd. Soll daher die Anzahl aller dieser basischen Ebenen und Axen endlich werden, so muss es auch die Anzahl der Durchmesser \(PP'\), \(QQ'\), \(\ldots\), welche \(n\) heisse, sein. Hiernach ist, wie in \Go{or-NII-s48}{§. 48},
\[P\hat{O}Q=\frac{m}{n}180^{\circ},\]
wo \(m\) gegen \(n\) eine Primzahl ist.

Nächstdem aber haben wir hier zu unterscheiden, ob \(n\) gerade oder ungerade ist.

Bei einer \Sp{geraden} Anzahl der Durchmesser \(PP'\), \(QQ'\), \(RR'\), \(\ldots\) ist jeder geradstellige dieser Reihe, also \(QQ'\), \(SS'\), \(\ldots\), eine binäre Axe, statt jedes ungeradstelligen aber, also statt \(PP'\), \(RR'\), \(TT'\), \(\ldots\), hat man die durch ihn und \(NN'\) zu legende Ebene zu setzen, so dass man ein System von \(\frac{1}{2}n\) binären Axen und \(\frac{1}{2}n\) basischen Ebenen erhält. Alsdann werden auch räumlich im horizontalen Kreise herum eine Ebene und eine Axe stets abwechselnd auf einander folgen, und man wird mithin den Winkel \(P\hat{O}Q\) auch geradezu \(=\frac{1}{n}180^{\circ}\) setzen können.

Ist dagegen \(n\) \Sp{ungerade}, so wird jeder der \(n\) Durchmesser eine Axe und die durch jeden und \(NN'\) zu legende Ebene eine basische Ebene, welches ein System von \(n\) Axen und \(n\) Ebenen gibt. Dass auch hier \(P\hat{O}Q=\frac{1}{n}180^{\circ}\) gesetzt werden kann, erhellt von selbst

\SecKey{NII-s52}\NFolio{MB2}{624}§. 52. Erläutern wir uns jetzt das Gesagte an den speciellen Fällen \(n=2\), \(3\), \(4\)\Fn{Für \(n=1\) wird \(PQ=180^{\circ}\). Alsdann fällt, so wie auch für \(n=0\), die Axe \(QQ'\) in die basische Ebene, und keine dieser beiden Basen vermag aus der anderen eine neue zu erzeugen. Sind ferner die aus dem willkürlichen Puncte \(A\) durch die Ebene und durch die Axe abwechselnd erzeugten Puncte \(A'\), \(B\), \(B'\) (vergl. \Go{or-fig-MB2_624.18}{Fig. 18}), so folgt auf \(B'\) wiederum \(A\) und die Figur \(AA'B'B\) ist ein Rechteck, dessen Seiten \(AB\), \(A'B'\) von der Ebene des Horizontalkreises rechtwinklig halbirt werden, und dessen Diagonalen sich in der Axe schneiden.}.

Für \(n=2\) wird der Bogen \(PQ\) des horizontalen Kreises \(=90^{\circ}\), und es hat nur eine basische Ebene \(NPN'P'\) und nur eine auf jener normale Axe \(QQ'\) statt, indem aus der einen der zwei Basen durch die andere die erstere selbst wieder erzeugt wird. --- Die Basengleichungen in Bezug auf die Ebene und die Axe sind:
\[\EqKey{or-eq-2308-I}\EqKey{or-eq-2308-II}\text{(I)}\quad \begin{aligned} &NN'PP'QQ' \\ ={}&NN'PP'Q'Q, \end{aligned}\quad \text{(II)}\quad \begin{aligned} &NN'PP'QQ' \\ ={}&N'NP'PQQ'. \end{aligned}\]
Hiernach sind, wenn man vom Puncte \(NPQ\) ausgeht, die aus einander abwechselnd durch \Go{or-eq-2308-I}{(I)} und durch \Go{or-eq-2308-II}{(II)} erzeugten Puncte
\[NPQ,\quad NPQ',\quad N'P'Q',\quad N'P'Q,\]
die man
\[A,\quad A',\quad B,\quad B',\]
nenne (vergl. \Go{or-fig-MB2_624.17}{Fig. 17}), und es finden sich zwischen ihnen die zwei schon einige Male erhaltenen cyklischen Gleichungen
\[\text{(I*)}\quad \begin{aligned} &AA'BB' \\ ={}&A'AB'B, \end{aligned}\quad \text{(II*)}\quad \begin{aligned} &A'BB'A \\ ={}&BA'AB'. \end{aligned}\]
Die von ihnen gebildete Figur ist ein Rechteck, dessen Diagonalen \(AB\) und \(A'B'\) sind.

\Figs{\OneFig{MB2_624.17}{17}}
\SecKey{NII-s53}§. 53. Für \(n=3\), wo der Bogen \(PQ=60^{\circ}\), sind die Basengleichungen wiederum dieselben, wie in \Go{or-NII-s50}{§. 50}, nur dass die Gleichung \Go{or-eq-2310-I}{(I)}, welche sich jetzt auf die Basis \(NPN'P'\) bezieht, die Puncte \(N\) und \(N'\), jeden sich selbst entsprechend, und die auf \(QQ'\) sich beziehende Gleichung \Go{or-eq-2310-II}{(II)} dieselben Puncte \(N\) und \(N'\), aber jeden dem jedesmal anderen entsprechend, vorgesetzt erhält. Dies gibt:
\[\EqKey{or-eq-2310-I}\EqKey{or-eq-2310-II}\text{(I)}\quad \begin{aligned} &NN'PQRP'Q'R' \\ ={}&NN'PR'Q'P'RQ, \end{aligned}\quad \text{(II)}\quad \begin{aligned} &NN'QRP'Q'R'P \\ ={}&N'NQPR'Q'P'R. \end{aligned}\] \NFolio{MB2}{625}Durch abwechselnde Benutzung von \Go{or-eq-2310-I}{(I)} und \Go{or-eq-2310-II}{(II)} ergeben sich hieraus die Reihen:
\[\begin{array}{lllllll} QQ',&R'R,&P'P,&P'P,&R'R,&QQ',&\ldots, \\ NP,&N'R,&N'Q',&NQ',&NR,&N'P,&\ldots, \end{array}\]
wonach die drei Linien \(PP'\), \(QQ'\), \(RR'\) und die drei durch sie und \(NN'\) gelegten Ebenen insgesammt basisch sind, und woraus zugleich geschlossen werden kann, dass \(NN'\) als ternäre Axe hinzukommt.~---

\Figs{\OneFig{MB2_624.18}{18}}
Man erhält ferner, vom Puncte \(NPQ\) ausgehend, die Puncte
\[\begin{array}{llllll} NPQ,&NPR',&N'RP',&N'Q'P',&NQ'R',&NRQ, \\ N'PQ,&N'PR',&NRP',&NQ'P',&N'Q'R',&N'RQ, \end{array}\]
wofür man schreibe
\[\begin{array}{llllll} A,&A',&B,&B',&C,&C', \\ D,&D',&E,&E',&F,&F'. \end{array}\]
Aus dem willkürlichen Puncte \(A\) werden somit elf andere Puncte erzeugt, so dass in Bezug auf die zwei Ausgangsbasen zwischen den Puncten des erhaltenen symmetrischen Systems die Gleichungen
\[\begin{aligned} &AA'BB'CC'DD'EE'FF' \\ ={}&A'AB'BC'CD'DE'EF'F \end{aligned} \tag{I*}\]
und
\[\begin{aligned} &A'BB'CC'DD'EE'FF'A \\ ={}&BA'CB'DC'ED'FE'AF' \end{aligned} \tag{II*}\]
bestehen.

Um sich von der Lage dieser zwölf Puncte gegen die Basen und gegen einander eine Vorstellung zu bilden, nehme man zuerst an, dass der Ausgangspunct \(NPQ\) oder \(A\) in den horizontalen Kreis selbst falle und daher gegen \(N\) und \(N'\) einerlei Lage habe. Alsdann kann man folglich in seinem Ausdrucke, sowie in den Ausdrücken der aus ihm erzeugten Puncte, die Buchstaben \(N\) und \(N'\) weglassen, und man erhält aus \Go{or-eq-2310-I}{(I)} und \Go{or-eq-2310-II}{(II)} dieselben sechs im Horizontalkreise liegenden Puncte
\[PQ,\quad PR',\quad RP',\quad Q'P',\quad Q'R',\quad RQ,\]
welche sich ergaben, als das System der Basen aus drei sich in \(NN'\) unter gleichen Winkeln schneidenden Ebenen (\Go{or-NII-s47}{§. 47}) oder drei dergleichen Linien (\Go{or-NII-s50}{§. 50}) bestand, und wo im letzten Falle der Punct \(PQ\) in der Ebene der Linien selbst angenommen wurde. Jetzt aber, wo das System der Basen die drei Ebenen und die drei Linien, letztere in ersteren liegend, zugleich enthält, zertheilt sich jeder der sechs Puncte in zwei: \(PQ\) in \(NPQ\) und \(N'PQ\), \(PR'\) in \(NPR'\) und \(N'PR'\), etc. und zwar dergestalt, dass, wenn \(NPQ\) über dem Horizontalkreise mit \(PQ\) in einerlei Verticalkreise begriffen \NFolio{MB2}{626}ist, \(N'PQ\) in demselben Verticalkreise eben so tief unter dem Horizontalkreise liegt, dass in derselben Höhe und Tiefe, wie diese zwei Puncte, \(NPR'\) und \(N'PR'\) über und unter \(PR'\) liegen, u. s. w. (vergl. \Go{or-fig-MB2_626.19}{Fig. 19}, welche die Configuration der zwölf Puncte \(A\), \(A'\), \(B\), \(B'\), \(\ldots\), \(F'\) in stereographischer Projection darstellt).

\SecKey{NII-s54}§. 54. Für \(n=4\) sind die Basengleichungen:
\[\begin{aligned} &NN'PQRSP'Q'R'S' \\ ={}&NN'PS'R'Q'P'SRQ, \end{aligned} \tag{I}\]
\[\begin{aligned} &NN'QRSP'Q'R'S'P \\ ={}&N'NQPS'R'Q'P'SR, \end{aligned} \tag{II}\]
also die Basen selbst
\[\begin{array}{llllll} NPN'P',&N'RNR',&N'R'NR,&NP'N'P,&NP'N'P,&\ldots \\ QQ',&S'S,&SS',&Q'Q,&Q'Q,&\ldots, \end{array}\]
so dass von den vier sich unter Winkeln von \(45^{\circ}\) schneidenden Geraden \(PP'\), \(QQ'\), \(RR'\), \(SS'\) die zweite und die vierte als Basen beizubehalten, statt der ersten und der dritten aber die durch sie und \(NN'\) zu legenden Ebenen zu setzen sind.

\Figs{\OneFig{MB2_626.19}{19}}
Die aus \(NPQ\) erzeugten Puncte sind:
\[\begin{array}{llll} NPQ,&NPS',&N'RS,&N'R'Q', \\ NP'Q',&NP'S,&N'R'S',&N'RQ, \end{array}\]
oder
\[\begin{array}{llll} A,&A',&B,&B', \\ C,&C',&D,&D', \end{array}\]
und die zwei Gleichungen zwischen ihnen:
\[\text{(I*)}\quad \begin{aligned} &AA'BB'CC'DD' \\ ={}&A'AB'BC'CD'D, \end{aligned}\quad \text{(II*)}\quad \begin{aligned} &A'BB'CC'DD'A, \\ ={}&BA'CB'DC'AD'. \end{aligned}\]
Bezeichnen wir daher, wie vorhin, die sphärische rechtwinklige Projection von \(NPQ\) auf den Horizontalkreis mit \(PQ\), so sind von sämmtlichen acht erhaltenen Puncten der Figur die Projectionen:
\[\begin{array}{llll} PQ,&PS',&RS,&R'Q' \\ P'Q',&P'S,&R'S',&RQ, \end{array}\]
dieselben acht Puncte, in jedem der Octanten \(PQ\), \(QR\), \(\ldots\) einer, die man durch zwei unter \(45^{\circ}\) gegen einander geneigte basische Ebenen erhalten würde (vergl. \Go{or-NII-s47}{§. 47}). Um aus ihnen die acht Puncte des gegenwärtigen Systems zurückzuerhalten, hat man jeden von ihnen in seinem Verticalkreise um gleich viel zu erhöhen oder zu vertiefen, so dass je zwei nächstfolgende Puncte, jenachdem sie \NFolio{MB2}{627}eine der zwei Ebenen \(NP\) und \(NR\) oder eine der zwei Geraden \(QQ'\) und \(SS'\) zwischen sich haben, auf einerlei oder verschiedenen Seiten des Horizontalkreises zu liegen kommen (vergl. \Go{or-fig-MB2_627.20}{Fig. 20}, welche die stereographische Projection des Systems der acht Puncte auf die Horizontalebene \(PQR\ldots\) zeigt).

\emph{Es erhellt aus dem Voranstehenden von selbst, wie die aus einem willkürlichen Punct \(A\) entspringenden symmetrischen Figuren auch für grössere Werthe von \(n\) gestattet\Sic{149} sein werden. Jenachdem nämlich \(n\) gerade oder ungerade ist, wird die Figur aus \(2n\) oder \(4n\) Puncten bestehen, von denen sich in beiden Fällen die \(2n\) Puncte, welche sich bei Annahme des \(A\) in der Horizontalebene ergeben, als die rechtwinkligen Projectionen auf diese Ebene betrachten lassen.}

\Figs{\OneFig{MB2_627.20}{20}}
\ShortRule
\SecKey{NII-s55}§. 55. Die von \Go{or-NII-s47}{§. 47} an geführten Untersuchungen enthalten die vollständige Lösung der Aufgabe: \emph{zwei zwischen denselben Puncten bestehende aus zweigliedrigen Cykeln zusammengesetzte Gleichungen, also zwei Gleichungen von der Form}
\[\EqKey{or-eq-2320-I}\EqKey{or-eq-2320-II}\text{(I)}\quad \begin{aligned} & AA'BB'CC'\ldots \\ ={} & A'AB'BC'C\ldots \end{aligned} \qquad \text{(II)}\quad \begin{aligned} & A'BB'CC'D\ldots \\ ={} & BA'CB'DC'\ldots, \end{aligned}\]
\emph{(vgl. auch} \Go{or-NII-s38}{§. 38}) \emph{im Raume zu construiren.} Denn die Basen der zwei Gleichungen können entweder zwei Ebenen (\Go{or-NII-s47}{§. 47}), oder zwei binäre Axen (\Go{or-NII-s48}{§§. 48}--\Go{or-NII-s50}{50}), oder eine Ebene und eine binäre Axe (\Go{or-NII-s51}{§§. 51}--\Go{or-NII-s54}{54}) sein, --- den Fall ausgenommen, wenn jede der beiden Gleichungen nur zwei Cykeln hat, und wo als Basis der einen Gleichung auch ein Punct genommen werden kann (\Go{or-NII-s40}{§§. 40} und \Go{or-NII-s47}{47}).

Wie bereits in \Go{or-NII-s38}{§. 38} bei Construction der Gleichungen \Go{or-eq-2320-I}{(I)} und \Go{or-eq-2320-II}{(II)} in einer Ebene gezeigt worden, lässt sich aus ihnen eine dritte nur zwei Cykeln enthaltende Gleichung
\[\EqKey{or-eq-2321-III}\begin{aligned} & ABC\ldots D'C'B' \\ ={} & BCD\ldots C'B'A' \end{aligned} \tag{III}\]
ableiten, und es muss daher, wenn \(n\) die Anzahl der zweigliedrigen Cykeln in \Go{or-eq-2320-I}{(I)}, also auch in \Go{or-eq-2320-II}{(II)} ist, ebenso, wie die ebene Figur, welche den Gleichungen \Go{or-eq-2320-I}{(I)} und \Go{or-eq-2320-II}{(II)} Genüge thut, auch die räumliche aus zwei regulären und einander gleichen \(n\)-Ecken \(ABC\ldots\) und \(\ldots C'B'A'\), welche eine gemeinsame Axe haben, zusammengesetzt sein. Ueberdies müssen die beiden \(n\)-Ecke, wenn sie nicht eben sind, nach \Go{or-NII-s22}{§. 22} auch einerlei Mittelpunct haben.

\NFolio{MB2}{628}\emph{Umgekehrt wird man durch Construction zweier solcher \(n\)-Ecke stets eine Figur erhalten, welche nicht nur der Gleichung} \Go{or-eq-2321-III}{(III)}, \emph{sondern auch der Gleichung} \Go{or-eq-2320-I}{(I)} \emph{und damit der aus} \Go{or-eq-2320-I}{(I)} \emph{und} \Go{or-eq-2321-III}{(III)} \emph{rückwärts fliessenden Gleichung} \Go{or-eq-2320-II}{(II)} \emph{Genüge thut.} Denn wegen der Gleichheit der \(n\)-Ecke \(ABC\ldots\) und \(A'B'C'\ldots\) ist
\[AB=A'B',\quad AC=A'C',\ldots\]
Sodann ist nach \Go{or-eq-2321-III}{(III)}
\[AB'=BA',\quad AC'=BB'=CA';\]
ebenso
\[AD'=BC'=CB'=DA';\]
u. s. w. Ueberhaupt also ist
\[AX=A'X' \text{ und } AX'=A'X,\]
wo \(X\) jeden der übrigen Puncte \(B\), \(C\), \(\ldots\), \(B'\), \(C'\) \(\ldots\) bedeuten kann. Ebenso kann man in Bezug auf die mit \(B\) und \(B'\), \(C\) und \(C'\), u. s. w. anfangenden einander entsprechenden Linien verfahren und ihre Gleichheit beweisen. Hierdurch aber ist der Beweis für die Richtigkeit von \Go{or-eq-2320-I}{(I)} selbst geführt.

Sind demnach \(ABC\ldots\) und \(A'B'C'\ldots\) zwei einander gleiche reguläre Vielecke, welche um eine gemeinsame Axe nach entgegengesetztem Sinne laufen und, dafern sie nicht eben sind, nothwendig einerlei Mittelpunct haben (\Go{or-NII-s22}{§. 22}), so liegen die Puncte \(A\) und \(A'\), \(B\) und \(B'\), \(C\) und \(C'\), u. s. w. entweder in Bezug auf eine Ebene, oder in Bezug auf eine Gerade symmetrisch, nicht in Bezug auf einen Punct, indem dieser in der gemeinsamen Axe liegen müsste, und alsdann die beiden Vielecke einerlei Sinn haben würden. Und da als erste Puncte in den Ausdrücken der beiden Vielecke zwei beliebige Ecken des einen und anderen genommen werden können, so muss dieselbe symmetrische Lage auch bei den Punctepaaren \(B\) und \(A'\), \(C\) und \(B'\), \(D\) und \(C'\), u. s. w., wie die Gleichung \Go{or-eq-2320-II}{(II)} aussagt, ingleichen bei \(C\) und \(A'\), \(D\) und \(B'\), u. s. w. stattfinden; wodurch, wie man sieht, alle binären Basen der Figur hervorgehen, deren Anzahl mithin \(=n\) ist, und von denen eine jede mit der nächstfolgenden einen Winkel \(=180^{\circ}:n\) bildet.

Sind daher die zwei Vielecke \Sp{eben} und fallen ihre Mittelpuncte, also auch ihre Ebenen zusammen, so sind die Basen von \Go{or-eq-2320-I}{(I)} und \Go{or-eq-2320-II}{(II)} \Sp{zwei gerade Linien} \(a\) und \(b\), wofür auch \Sp{zwei Ebenen} gesetzt werden können, welche die gemeinsame Ebene in \(a\) und \(b\) rechtwinklig schneiden.

Sind die Vielecke \Sp{eben}, fallen aber ihre Mittelpuncte nicht zusammen und sind daher ihre Ebenen einander parallel, so sind, wie \NFolio{MB2}{629}man leicht sieht, weder \(AA'\), \(BB'\), \(\ldots\) noch \(BA'\), \(CB'\), \(\ldots\) Parallellinien, und die Basen von \Go{or-eq-2320-I}{(I)} und \Go{or-eq-2320-II}{(II)} können somit nur \Sp{zwei Gerade} sein. Die sämmtlichen \(n\) binären Basen der Figur sind somit Gerade, von denen eine jede mit der benachbarten einen Winkel \(=180^{\circ}:n\) einschliesst.

Wenn dagegen, falls \(n\) gerade ist, die zwei \(n\)-Ecke \Sp{nicht ebene} sind, so liegen alle \(2n\) Puncte gleich weit von der gemeinsamen Mittelebene \(\mu\) der beiden \(n\)-Ecke entfernt, und wenn wir, um die Ideen zu fixiren, \(\mu\) horizontal und \(A\) und \(A'\) über \(\mu\) liegend annehmen, so sind \(AA'\), \(BB'\), \(CC'\), \(\ldots\) parallel unter sich und mit \(\mu\) und liegen abwechselnd über und unter \(\mu\). Die Basis von \Go{or-eq-2320-I}{(I)} ist alsdann eine \Sp{verticale Ebene}, die Basis von \Go{or-eq-2320-II}{(II)} dagegen eine \Sp{horizontale Gerade}. (Das umgekehrte Verhältniss würde stattfinden, wenn wir \(A\) und \(A'\) auf verschiedenen Seiten von \(\mu\) angenommen hätten.) Ebenso sind auch die übrigen Basen abwechselnd Ebenen und Gerade.

Im Allgemeinen, d. h. wenn man die nicht ebenen \(n\)-Ecke als solche der \Sp{ersten Art} construirt, ist der Winkel je zweier nächstfolgender Basen, wie vorhin, \(=180^{\circ}:n\); die \(\frac{1}{2}n\) basischen Ebenen und \(\frac{1}{2}n\) basischen Geraden folgen abwechselnd auf einander, so dass die letzteren und die Durchschnitte der ersteren mit \(\mu\) ein System von \(n\) in \(\mu\) liegenden und sich unter gleichen Winkeln schneidenden Geraden bilden.

Ist aber \(n=4i+2\), und sind die zwei nicht ebenen Vielecke von der \Sp{zweiten Art}, so ist jener Winkel \(=360^{\circ}:n\), wodurch es geschieht, dass die \(\frac{1}{2}n\) basischen Geraden die Durchschnitte der \(\frac{1}{2}n\) basischen Ebenen mit der Mittelebene sind.

\SecKey{NII-s56}§. 56. Um die Beschaffenheit und gegenseitige Lage dieser Vielecke näher zu bestimmen, füge man den Gleichungen \Go{or-eq-2320-I}{(I)} und \Go{or-eq-2320-II}{(II)}, wenn ihre Basen \Sp{zwei Ebenen} sind, noch zwei Puncte \(N\) und \(N'\) hinzu, welche in dem gegenseitigen Durchschnitt der Ebenen liegen.

Weil jeder Punct einer Basis sich selbst entspricht, so erhält man in diesem Falle:
\[\EqKey{or-eq-2330-I}\begin{aligned} & NN'AA'BB'\ldots \\ ={} & NN'A'AB'B\ldots \end{aligned} \tag{I}\]
und
\[\EqKey{or-eq-2330-II}\begin{aligned} & NN'A'BB'C\ldots \\ ={} & NN'BA'CB'\ldots, \end{aligned} \tag{II}\]
woraus
\[\EqKey{or-eq-2330-III}\begin{aligned} & NN'AB\ldots C'B' \\ ={} & NN'BC\ldots B'A' \end{aligned} \tag{III}\]
folgt. \(NN'\) ist daher die gemeinsame Axe der beiden \(n\)-Ecke, und weil nach \Go{or-eq-2330-III}{(III)}
\NFolio{MB2}{630}\[NA=NB=NC=\ldots,\]
sowie
\[N'A'=N'B'=N'C'=\ldots,\]
so ist jedes derselben ein ebenes.

Setzen wir daher noch, dass \(N\) der Mittelpunct des \(n\)-Ecks \(ABC\ldots\), und dass folglich der Winkel \(N'NA=90^{\circ}\), so ist nach \Go{or-eq-2330-I}{(I)} auch \(N'NA'=N'NA\), folglich \(N\) auch der Mittelpunct des \(n\)-Ecks \(A'B'C'\ldots\); und da nach \Go{or-eq-2330-I}{(I)} \(NA=NA'\), so sind beide \(n\)-Ecke einander gleich.

\emph{Unter der Voraussetzung also, dass die Basen von} \Go{or-eq-2330-I}{(I)} \emph{und} \Go{or-eq-2330-II}{(II)} \emph{Ebenen sind, wird man eine diesen Gleichungen entsprechende Figur erhalten, wenn man in einer Ebene zwei reguläre, concentrische, einander gleiche und einerlei Sinn und Centriwinkel habende \(n\)-Ecke \(ABC\ldots\) und \(\ldots C'B'A'\) construirt, d. i. wenn man einen Kreis, von zwei beliebigen Puncten \(A\) und \(A'\) desselben ausgehend, das eine Mal durch \(A\), \(B\), \(C\), \(\ldots\), das andere Mal nach entgegengesetztem Sinne durch \(A'\), \(B'\), \(C'\) \(\ldots\) in \(n\) gleiche Theile theilt. Die zwei basischen Ebenen selbst schneiden sich alsdann in der gemeinsamen Axe der \(n\)-Ecke, d. i. in der Axe des Kreises, und zwar so, dass die eine Basis den Bogen \(AA'\), die andere den Bogen \(A'B\) halbirt.}

Geschehe dies in den Puncten \(P\) und \(Q\), so hat man
\[AP=PA',\quad A'Q=QB,\]
folglich
\[PA'+A'Q=AP+QB,\]
d. i.
\[PQ=AP+QB,\]
und, wenn man beiderseits \(PQ\) addirt:
\[2PQ=AP+PQ+QB=AB=360^{\circ}:n,\]
woraus \(PQ\) oder der Winkel der zwei basischen Ebenen \(=180^{\circ}:n\) folgt.

Man theile noch den Kreis von \(P\) aus nach der Seite hin, wo \(Q\) liegt, in \(2n\) gleiche Theile. Der nächste Theilpunct wird \(Q\) sein; die folgenden heissen \(R\), \(S\), \(\ldots\), \(P'\), \(Q'\), \(R'\), \(S'\), \(\ldots\), so dass \(PP'\), \(QQ'\), \(RR'\), \(\ldots\) \(n\) gleiche Winkel mit einander machende Durchmesser des Kreises sind, die man \(p\), \(q\), \(r\), \(s\), \(\ldots\) nenne. Die durch die Axe \(NN'\) und jeden der \(n\) Durchmesser gelegten Ebenen mögen der Reihe nach mit \(\overline{p}\), \(\overline{q}\), \(\overline{r}\), \(\overline{s}\), \(\ldots\) bezeichnet werden. Da von je drei nächstfolgenden derselben aus der einen der beiden äusseren durch die mittlere als Basis die andere äussere erzeugt wird, und da die zwei ersten \(\overline{p}\) und \(\overline{q}\) Basen sind, so sind es auch die \(n-2\) übrigen (\Go{or-NII-s39}{§. 39}). Sie bilden um \(NN'\) herum \(2n\) Winkel, deren jeder \NFolio{MB2}{631}\(=180^{\circ}:n\), und in deren jeden einer der \(2n\) Puncte der Figur fällt. Auch kann es nicht noch andere durch \(NN'\) gehende basische Ebenen geben, indem durch jede neue aus jedem der \(2n\) Puncte ein neuer erzeugt werden würde.

\SecKey{NII-s57}§. 57. Als Basen von \Go{or-eq-2320-I}{(I)} und \Go{or-eq-2320-II}{(II)} können wir auch \Sp{zwei Gerade} annehmen. Nennen wir sie \(p\) und \(q\) und fügen eine durch ihren Durchschnitt \(O\) zu legende und auf der Ebene \(pq\) normale Gerade hinzu, in welcher \(N\) und \(N'\) zwei von \(O\) gleich weit zu verschiedenen Seiten abstehende Puncte seien. Alsdann entspricht in Bezug auf \(p\) sowohl, als auf \(q\), jedem der beiden Puncte \(N\) und \(N'\) der jedesmal andere, und es kommt, wenn wir diese Puncte den Gleichungen \Go{or-eq-2320-I}{(I)} und \Go{or-eq-2320-II}{(II)} hinzusetzen:
\[\EqKey{or-eq-2335-I}\begin{aligned} & NN'AA'BB'\ldots \\ ={} & N'NA'AB'B\ldots, \end{aligned} \tag{I}\]
\[\EqKey{or-eq-2335-II}\begin{aligned} & NN'A'BB'C\ldots \\ ={} & N'NBA'CB'\ldots; \end{aligned} \tag{II}\]
die aus ihnen abzuleitende dritte Gleichung wird aber, wie vorhin:
\[\begin{aligned} & NN'AB\ldots C'B' \\ ={} & NN'BC\ldots B'A'. \end{aligned} \tag{III}\]

Hiernach sind wiederum \(ABC\ldots\) und \(\ldots C'B'A'\) zwei ebene reguläre \(n\)-Ecke mit einerlei Axe (\(NN'\)), Sinn und Centriwinkel, und ihre Ebenen sind mit der Ebene \(pq\), als auf welcher \(NN'\) normal ist, parallel. Weil ferner der Punct \(O\) immer sich selbst entspricht, so ist nach \Go{or-eq-2335-I}{(I)} \(ONA=ON'A'\). Wird daher \(N\) so bestimmt, dass \(ONA=90^{\circ}\), und dass daher \(N\) der Mittelpunct des \(n\)-Ecks \(ABC\ldots\) wird, so wird auch \(ON'A'=90^{\circ}\) und \(N'\) der Mittelpunct des \(n\)-Ecks \(\ldots C'B'A'\). Weil dann überdies \(NA=N'A'\), sowie \(ON=ON'\) ist, so sind beide \(n\)-Ecke einander gleich, und ihre Ebenen liegen gleich weit von der Ebene \(pq\) entfernt.

Um noch den Winkel \(p^{\wedge}q\) zu bestimmen, lasse man \(A\) in \(p\) selbst liegen, so dass \(OA\) einerlei mit \(p\) wird. Wegen \Go{or-eq-2335-I}{(I)} coïncidirt dann \(A'\) mit \(A\), also auch \(OA'\) mit \(p\) und die zwei \(n\)-Ecke \(ABC\ldots\) und \(\ldots C'B'A'\) coïncidiren in der Ebene \(pq\). In dieser Ebene ist aber nach \Go{or-eq-2335-II}{(II)}, wonach dem \(A'\) oder jetzt \(A\) in Bezug auf \(q\) der Punct \(B\) entspricht, \(OA^{\wedge}q=OB^{\wedge}q\), folglich
\[p^{\wedge}q=OA^{\wedge}q=\frac{1}{2}OA^{\wedge}OB=\frac{m}{n}180^{\circ},\]
wo \(m\) gegen \(n\) eine Primzahl ist.

Zugleich fliesst hieraus, wie vorhin, dass die Figur ausser \(p\) und \(q\) noch \(n-2\) andere mit \(p\) und \(q\) in einer Ebene liegende \NFolio{MB2}{632}binäre Axen besitzt, und dass alle diese \(n\) Axen gleiche Winkel mit einander machen.

\emph{Sind also die zwei einen Winkel \(=m.180^{\circ}:n\) mit einander bildenden basischen Geraden \(p\) und \(q\) und der Punct \(A\) gegeben, so findet man die \(2n-1\) übrigen Puncte der Gleichungen} \Go{or-eq-2335-I}{(I)} \emph{und} \Go{or-eq-2335-II}{(II)}, \emph{indem man zuerst den mit \(A\) in Bezug auf \(p\) symmetrisch liegenden Punct \(A'\) bestimmt und hierauf zwei ebene reguläre \(n\)-Ecke \(ABC\ldots\) und \(A'B'C'\ldots\), welche die im Durchschnitte von \(q\) mit \(p\) auf der Ebene \(pq\) zu errichtende Normale zur gemeinsamen Axe haben, nach entgegengesetztem Sinne mit einem Centriwinkel \(=2.p^{\wedge}q\) beschreibt.}

\SecKey{NII-s58}§. 58. Die binären Basen von \Go{or-eq-2320-I}{(I)} und \Go{or-eq-2320-II}{(II)} können schliesslich \Sp{eine Ebene} \(\overline{p}\) \Sp{und eine Gerade} \(q\) sein. Erstere wollen wir uns vertical, und letztere, wie es dann immer möglich ist, horizontal denken. In einer durch den gegenseitigen Durchschnitt \(O\) von \(\overline{p}\) und \(q\) gelegten Verticallinie, welche daher in \(\overline{p}\) selbst enthalten und auf \(q\) normal ist, seien \(N\) und \(N'\) zwei von \(O\) gleich weit abstehende Puncte. In Bezug auf \(\overline{p}\) entspricht jeder von ihnen sich selbst, in Bezug auf \(q\) aber der eine dem anderen, und die Gleichungen \Go{or-eq-2320-I}{(I)} und \Go{or-eq-2320-II}{(II)} werden daher mit Hinzufügung dieser Puncte
\[\EqKey{or-eq-2340-I}\begin{aligned} & NN'AA'BB'\ldots \\ ={} & NN'A'AB'B\ldots, \end{aligned} \tag{I}\]
\[\EqKey{or-eq-2340-II}\begin{aligned} & NN'A'BB'C\ldots \\ ={} & N'NBA'CB'\ldots, \end{aligned} \tag{II}\]
woraus
\[\EqKey{or-eq-2340-III}\begin{aligned} & NN'AB\ldots C'B' \\ ={} & N'NBC\ldots B'A' \end{aligned} \tag{III}\]
fliesst. Die zwei regulären \(n\)-Ecke \(ABC\ldots\) und \(\ldots C'B'A'\) mit einerlei Axe (\(NN'\)), Sinn und Centriwinkel sind aber jetzt nicht mehr eben, da nach \Go{or-eq-2340-III}{(III)}
\[NA=N'B=NC=\ldots\]
und
\[N'A'=NB'=N'C'=\ldots\]
Nach \Go{or-NII-s22}{§. 22} haben sie \(O\) zum gemeinsamen Mittelpuncte, und jedes von ihnen ist aus zwei ebenen \(\frac{1}{2}n\)-Ecken zusammengesetzt, welche in zwei von \(O\) gleich weit abstehenden auf \(NN'\) normalen Ebenen liegen. Die Ausführbarkeit der jetzigen Constructionsweise erfordert daher, dass \(n\) eine gerade Zahl, \(=2i\), ist; und wenn wir annehmen, dass von den zwei ebenen \(i\)-Ecken \(ACE\ldots\) und \(BDF\ldots\), \NFolio{MB2}{633}aus denen das \(2i\)- oder \(n\)-Eck \(ABC\ldots\) zusammengesetzt ist, der Punct \(N\) der Mittelpunct des ersteren ist, so ist \(N'\) der Mittelpunct des zweiten. Desgleichen hat auch von den zwei ebenen \(i\)-Ecken, aus denen das \(2i\)-Eck \(A'B'C'\ldots\) besteht, das eine \(A'C'E'\ldots\) den Punct \(N\), das andere \(B'D'F'\ldots\) den Punct \(N'\) zum Mittelpuncte, weil nach \Go{or-eq-2340-I}{(I)} \(A\) und \(A'\) in Bezug auf die verticale Ebene \(\overline{p}\) symmetrisch liegen und daher in einerlei horizontalen Ebene enthalten sind. Auch sind wegen \(NA=NA'\) die zwei letzteren \(i\)-Ecke den zwei ersteren gleich.

\SecKey{NII-s59}§. 59. Zu leichterer Auffassung der Figur wollen wir ihre sämmtlichen \(2n=4i\) Puncte \(A\), \(B\), \(C\), \(\ldots\), \(A'\), \(B'\), \(C'\), \(\ldots\) auf die durch \(O\) gehende horizontale Mittelebene vertical projiciren und ihre Projectionen \(a\), \(b\), \(c\), \(\ldots\), \(a'\), \(b'\), \(c'\), \(\ldots\) nennen. Sie bilden hierin, wenn die vorigen zwei \Sp{nicht ebenen \(2i\)-Ecke von der ersten Art} sind, zwei reguläre \(2i\)-Ecke \(abc\ldots\) und \(\ldots c'b'a'\) mit einerlei Sinn, Mittelpunct \(O\) und Centriwinkel, \(=\frac{m}{2i}360^{\circ}\), wo \(m\) eine ungerade Primzahl zu \(i\) bedeutet. Da, wenn \(A\) gleich anfangs in \(a\) angenommen worden wäre, auch die übrigen Puncte \(A'\), \(B\), \(\ldots\) resp. mit \(a'\), \(b\), \(\ldots\) zusammenfallen würden, so hat die projicirte Figur dieselben zwei Basen \(\overline{p}\) und \(q\), wie die ursprüngliche, kann aber auch schon, wenn \(p\) den Durchschnitt der verticalen Ebene \(\overline{p}\) mit der horizontalen Mittelebene bezeichnet, als durch die basischen Geraden \(p\) und \(q\) erzeugt angesehen werden. Nach \Go{or-NII-s44}{§. 44} ist aber der Winkel \(p^{\wedge}q\), folglich auch \(\overline{p}^{\wedge}q\) gleich dem halben Centriwinkel des einen oder anderen \(2i\)-Ecks
\[=\frac{m}{4i}360^{\circ}=\frac{m}{n}180^{\circ}=\frac{m}{i}90^{\circ}.\]
Und so wie a. a. O. aus \(p\) und \(q\) ein System von \(n\) basischen Geraden entstand, so bildet sich jetzt aus und durch \(\overline{p}\) und \(q\) ein System von \(n=2i\) Basen \(\overline{p}\), \(q\), \(\overline{r}\), \(s\), \(\ldots\), welche abwechselnd Ebenen und Gerade sind.

Die \(4i\) Puncte \(a\), \(a'\), \(b\), \(\ldots\) liegen in einem Kreise der Horizontalebene, dessen Mittelpunct \(O\) ist, in jedem der \(4i\) gleichen Winkel, welche durch die \(2i\) Basen \(\overline{p}\), \(q\), \(\overline{r}\), \(\ldots\) gebildet werden, einer. Man bezeichne die \(4i\) Puncte in der Ordnung, nach welcher sie im Kreise zunächst auf einander folgen, durch 1, 2, 3, 4, \(\ldots\); und ist dabei 1 einerlei mit \(a\), so ist \(1\,3\,5\ldots(4i-1)\) das eine und \(2\,4\,6\ldots 4i\) das andere der beiden \(2i\)-Ecke \(abc\ldots\) und \(\ldots c'b'a'\). Die \(4i\) Puncte \(A\), \(A'\), \(B\), \(\ldots\), welche den \(a\), \(a'\), \(b\), \(\ldots\) entsprechen, wollen \NFolio{MB2}{634}wir durch dieselben Zahlen ausdrücken, nur mit darüber oder darunter gesetzten Puncten, jenachdem die entsprechenden unter den Puncten \(A\), \(A'\), \(B\), \(\ldots\) über oder unter dem Mittelkreise liegen. Nehmen wir alsdann noch an, dass der dem 1 entsprechende über dem Mittelkreise liegt, und dass zwischen 1 und 2 eine basische Ebene, nicht Gerade, fällt, so ist \(\dot{1}\,\underset{.}{3}\,\dot{5}\ldots\underset{.}{(4i-1)}\) das eine und \(\dot{2}\,\underset{.}{4}\,\dot{6}\ldots\underset{.}{4i}\) das andere der beiden \(2i\)-Ecke \(ABC\ldots\) und \(\ldots C'B'A'\), und die Ordnung der Puncte, in welcher sie von einer verticalen, sich um \(NN'\) als Axe drehenden Ebene durchgangen werden, ist
\[\dot{1}\,\dot{2}\,\underset{.}{3}\,\underset{.}{4}\,\dot{5}\,\dot{6}\,\underset{.}{7}\,\underset{.}{8}\ldots\overset{.}{(4i-2)}\,\underset{.}{(4i-1)}\,\underset{.}{4i},\]
wobei noch zu bemerken, dass alle diese Puncte gleich weit von der Mittelebene, sowie gleich weit vom Mittelpuncte \(O\) entfernt liegen, dass zwischen \(\dot{1}\) und \(\dot{2}\) eine basische Ebene, zwischen \(\dot{2}\) und \(\underset{.}{3}\) eine basische Gerade, zwischen \(\underset{.}{3}\) und \(\underset{.}{4}\) eine basische Ebene, und so fort abwechselnd, fällt, und dass daher die gegenseitigen Abstände je zweier nächstfolgender Puncte dieser Reihe --- ebenso wie der vorigen \(1\,2\,3\ldots 4i\) --- abwechselnd einander gleich sind.

Im Falle, wenn \(i\) eine ungerade Zahl, \(=2k+1\), ist, können \(ABC\ldots\) und \(\ldots C'B'A'\) auch als zwei \Sp{nicht ebene \(2i\)-Ecke der zweiten Art} construirt werden. Jedes dieser \(2i\)-Ecke besteht ebenfalls aus zwei \(i\)-Ecken, welche in den durch \(N\) und \(N'\) zu legenden horizontalen Ebenen befindlich sind, nur dass die Ecken des einen über denen des anderen liegen, und dass daher ihre Projectionen auf die Mittelebene in dieser nur ein \(i\)-Eck, nicht ein \(2i\)-Eck, bilden, dass folglich die Projectionen beider \(2i\)-Ecke zwei \(i\)-Ecke in der Mittelebene ausmachen. Werden diese projicirten Ecken in der Ordnung, wie sie im Kreise auf einander folgen, wiederum mit 1, 2, 3, \(\ldots\), \(2i\) bezeichnet, ist also \(1\,3\,5\ldots(2i-1)\) das eine, \(2\,4\,6\ldots 2i\) das andere \(i\)-Eck, so besteht mit Anwendung der vorigen Bezeichnungsweise das eine nicht ebene \(2i\)-Eck aus den Puncten \(\dot{1}\), \(\underset{.}{1}\), \(\dot{3}\), \(\underset{.}{3}\), \(\ldots\), aus \(\dot{2}\), \(\underset{.}{2}\), \(\dot{4}\), \(\underset{.}{4}\), \(\ldots\) das andere. Beide in Vereinigung bilden also das System von \(4i\) Puncten:
\[\begin{aligned} & \dot{1}\,\dot{2}\,\dot{3}\,\dot{4}\,\dot{5}\ldots\overset{.}{(2i-1)}\,\overset{.}{2i} \\ & \underset{.}{1}\,\underset{.}{2}\,\underset{.}{3}\,\underset{.}{4}\,\underset{.}{5}\ldots\underset{.}{(2i-1)}\,\underset{.}{2i}. \end{aligned}\]
Der gemeinschaftliche Centriwinkel der zwei ebenen \(i\)-Ecke, sowie der zwei nicht ebenen \(2i\)-Ecke ist \(\frac{m}{i}360^{\circ}\), folglich
\[p^{\wedge}q=\frac{m}{i}180^{\circ}.\] \NFolio{MB2}{635}Die Anzahl der Linien \(p\), \(q\), \(r\), \(\ldots\) ist daher \(i\). Da sie abwechselnd als basische Linien beizubehalten und in basische Ebenen zu verwandeln sind, so entsteht jetzt, wo ihre Anzahl \(i\) ungerade ist, ein System von \(i\) verticalen Ebenen \(\overline{p}\), \(\overline{q}\), \(\overline{r}\), \(\ldots\) und \(i\) horizontalen Geraden \(p\), \(q\), \(r\), \(\ldots\), von denen die letzteren die Durchschnitte der ersteren mit der Mittelebene sind.

Setzen wir \(m=1\) und fällt \(p\) symmetrisch zwischen 1, 2, so fällt \(q\) symmetrisch zwischen 2, 3, \(r\) zwischen 3, 4, u. s. w., also auch \(p\) zwischen \(\dot{1}\), \(\underset{.}{2}\) und \(\underset{.}{1}\), \(\dot{2}\), \(\overline{p}\) zwischen \(\dot{1}\), \(\dot{2}\) und \(\underset{.}{1}\), \(\underset{.}{2}\), \(q\) zwischen \(\dot{2}\), \(\underset{.}{3}\) und \(\underset{.}{2}\), \(\dot{3}\), u. s. f. Nehmen wir noch an, dass \(\dot{1}\) sehr nahe an \(p\) liegt, so liegen an \(p\) eben so nahe \(\underset{.}{1}\), \(\dot{2}\), \(\underset{.}{2}\), eben so nahe an \(r\) die Puncte \(\dot{3}\), \(\underset{.}{3}\), \(\dot{4}\), \(\underset{.}{4}\), eben so nahe an \(t\) die Puncte \(\dot{5}\), \(\underset{.}{5}\), \(\dot{6}\), \(\underset{.}{6}\); u. s. w. Die Anzahl solcher Quaternionen von Puncten ist gleich \(i\), also ungerade.

Eine Figur, bei welcher die Anzahl solcher Quaternionen gerade, also die Anzahl aller ihrer Puncte durch 8 theilbar wäre, würde zwar ebenfalls symmetrisch sein; allein zwei Gleichungen, wie \Go{or-eq-2340-I}{(I)} und \Go{or-eq-2340-II}{(II)}, würden zur Darstellung dieser Symmetrie nicht mehr hinreichen, sondern es müsste noch eine dritte Gleichung hinzukommen, welche ausdrückte, dass die Puncte der Figur in Bezug auf die Mittelebene paarweise symmetrisch liegen.

Die erhaltenen Resultate können auch folgendergestalt ausgedrückt werden:

\emph{Soll das aus einem willkürlichen Puncte durch eine Ebene und eine binäre Axe in Verbindung erzeugte System von Puncten, welches den Gleichungen} \Go{or-eq-2320-I}{(I)} \emph{und} \Go{or-eq-2320-II}{(II)} \emph{des} \Go{or-NII-s55}{§. 55} \emph{genügt, endlich sein, so muss der Winkel der Axe mit der Ebene \(m.180^{\circ}:n\) betragen. Ist dabei \(n\) gerade (ungerade), so besteht die erzeugte Figur aus zwei einander gleichen, nicht ebenen, regulären \(n\)-Ecken der ersten Art (\(2n\)-Ecken der zweiten Art), welche Axe und Mittelpunct gemein haben. Es ist nämlich der Mittelpunct der Durchschnitt der Ebene mit der Geraden, die Axe aber ist der Durchschnitt der Ebene mit einer zweiten Ebene, welche, durch den Mittelpunct gehend, auf der Geraden normal ist.}

\NFolio{MB2}{636}\Head{\HeadMark{NII-h2348}{X. Von denjenigen symmetrischen Figuren im Raume, welche nur eine Basis nter Ordnung (n>2) haben und durch diese und eine Basis zweiter Ordnung erzeugt werden}X. Von denjenigen symmetrischen Figuren im Raume, welche nur eine Basis \(n^{\text{ter}}\) Ordnung (\(n>2\)) haben und durch diese und eine Basis zweiter Ordnung erzeugt werden.}
\SecKey{NII-s60}§. 60. Wir gehen jetzt zu den symmetrischen Figuren im Raume fort, bei denen von den zwei Basen, durch welche sie bestimmt werden, nur die eine von der zweiten Ordnung, die andere aber von einer höheren Ordnung ist, wo also die erstere entweder ein Punct, oder eine Gerade der zweiten Ordnung, oder eine Ebene, die letztere eine Gerade von höherer Ordnung, als der zweiten, ist.

\emph{Figuren dieser Art haben wir schon kennen gelernt.} Denn aus den zwei Gleichungen \Go{or-eq-2320-I}{(I)} und \Go{or-eq-2320-II}{(II)} des \Go{or-NII-s55}{§. 55}, deren jede \(n\) zweigliedrige Cykeln enthielt, wurde eine dritte Gleichung \Go{or-eq-2321-III}{(III)} mit zwei \(n\)-gliedrigen Cykeln abgeleitet. Aber auch umgekehrt kann aus der dritten und einer der beiden ersten die andere derselben gefolgert werden. Denn um dieses nur für \(n=4\) zu zeigen, so ist von den Gleichungen
\[\EqKey{or-eq-2350-I}\EqKey{or-eq-2350-III}\text{(I)}\quad \begin{aligned} & AA'BB'CC'DD' \\ ={} & A'AB'BC'CD'D \end{aligned} \text{ und } \text{(III)}\quad \begin{aligned} & ABCDD'C'B'A' \\ ={} & BCDAC'B'A'D' \end{aligned}\]
\Go{or-eq-2350-I}{(I)} identisch mit
\[\begin{aligned} & A'BB'CC'DD'A \\ ={} & AB'BC'CD'DA', \end{aligned}\]
und \Go{or-eq-2350-III}{(III)} identisch mit
\[\begin{aligned} & AB'BC'CD'DA' \\ ={} & BA'CB'DC'AD'. \end{aligned}\]
Aus letzteren zwei Gleichungen aber folgt
\[\begin{aligned} & A'BB'CC'DD'A \\ ={} & BA'CB'DC'AD', \end{aligned}\]
welches die Gleichung \Go{or-eq-2320-II}{(II)} ist; und ebenso würde sich \Go{or-eq-2350-I}{(I)} aus \Go{or-eq-2350-III}{(III)} und \Go{or-eq-2320-II}{(II)} ableiten lassen.

Die durch \Go{or-eq-2350-III}{(III)} und \Go{or-eq-2350-I}{(I)} oder durch \Go{or-eq-2350-III}{(III)} und \Go{or-eq-2320-II}{(II)} bestimmte Figur ist daher einerlei mit der durch \Go{or-eq-2350-I}{(I)} und \Go{or-eq-2320-II}{(II)} definirten.

Sind demnach die Gleichungen \Go{or-eq-2350-I}{(I)} und \Go{or-eq-2350-III}{(III)} gegeben, und hat man der Natur der Sache gemäss als Basis für \Go{or-eq-2350-III}{(III)} eine Gerade \(g_n\) der \(n^{\text{ten}}\) Ordnung genommen, die wir uns vertical denken, so ist als Basis für \Go{or-eq-2350-I}{(I)} entweder eine die Axe \(g_n\) enthaltende und daher gleichfalls \NFolio{MB2}{637}verticale Ebene \(e\) oder eine \(g_n\) rechtwinklig schneidende, also horizontale Gerade der zweiten Ordnung, \(g_2\), zu setzen.

Durch \(g_n\) wird nun aus \(A\) ein reguläres \(n\)-Eck \(ABC\ldots\) erzeugt, welches \(g_n\) zur Axe hat, im Allgemeinen eben ist, bei einem geraden \(n\) auch ein nicht ebenes \(n\)-Eck der ersten Art und, wenn \(n\) das Doppelte einer ungeraden Zahl ist, ein nicht ebenes \(n\)-Eck der zweiten Art sein kann. Aus diesem \(n\)-Eck aber wird durch die andere Basis \(e\) oder \(g_2\) ein ihm gleiches und um dieselbe Axe \(g_n\) symmetrisch liegendes \(n\)-Eck \(A'B'C'\ldots\) von entgegengesetztem Sinne erzeugt, und man sieht leicht, wie diese zwei \(n\)-Ecke stets eine der von \Go{or-NII-s47}{§. 47} bis \Go{or-NII-s59}{§. 59} beschriebenen Figuren bilden.

\SecKey{NII-s61}§. 61. \emph{Unter den übrigen räumlichen Figuren, welche zwei Basen, die eine von der zweiten, die andere von einer höheren Ordnung, also eine Gerade \(g_n\), als erzeugende Basen haben, ist die einfachste diejenige, bei welcher die Basis der zweiten Ordnung ein blosser Punct, also \(O\), ist, der in \(g_n\) selbst gelegen sein muss.} Denken wir uns, wie im Vorigen, um die aus dem willkürlichen Puncte \(A\) entspringende Figur zu finden, mit dem Halbmesser \(OA\) um \(O\) eine Kugelfläche beschrieben. Werde diese von der Axe \(g_n\) in \(N\) und \(N'\) getroffen, und sei \(h\) der diesen Puncten als Polen zugehörige Hauptkreis, und \(a\) der Fusspunct des von \(A\) auf \(h\) gefällten sphärischen Perpendikels.

Nehmen wir nun fürs Erste \(a\) selbst zum Ausgangspuncte, so wird aus \(a\) durch \(g_n\) ein reguläres \(n\)-Eck \(abc\ldots\) erzeugt, dessen Ecken in \(h\) liegen, und welches zugleich in Bezug auf die Basis \(O\) symmetrisch ist, wenn \(n\) gerade ist und daher die Ecken paarweise einander gegenüberliegen. Ist aber \(n\) \Sp{ungerade}, so werden durch \(O\) \(n\) neue Puncte aus \(a\), \(b\), \(c\), \(\ldots\) erzeugt, die wir mit \(a'\), \(b'\), \(c'\), \(\ldots\) bezeichnen wollen, und welche, den Puncten \(a\), \(b\), \(c\), \(\ldots\) im Kreise gegenüberliegend, die Ecken eines zweiten mit \(abc\ldots\) gleichsinnigen regulären \(n\)-Ecks sind, also gleichfalls in Bezug auf \(g_n\) symmetrisch liegen und daher in Verbindung mit \(a\), \(b\), \(c\), \(\ldots\) eine in Bezug auf beide Basen zugleich symmetrische Figur bilden.

Die zwei Gleichungen, welche diese Symmetrie rücksichtlich \(O\) und \(g_n\) ausdrücken, sind, wenn wir beispielsweise \(n=3\) setzen und die Puncte \(N\) und \(N'\) hinzufügen:
\[\EqKey{or-eq-2356-I}\EqKey{or-eq-2356-II}\text{(I)}\quad \begin{aligned} & NN'aa'bb'cc' \\ ={} & N'Na'ab'bc'c, \end{aligned} \qquad \text{(II)}\quad \begin{aligned} & NN'abca'b'c' \\ ={} & NN'bcab'c'a'. \end{aligned}\]
Hiermit ergeben sich aber zugleich die durch \(O\) und \(g_n\) aus \(A\) erzeugten Puncte. Denn indem wir \(A\), als einen im Quadranten \(Na\) \NFolio{MB2}{638}liegenden Punct, durch \(Na\) ausdrücken, wird aus ihm durch \Go{or-eq-2356-I}{(I)} der Punct \(N'a'\), d. i. ein auf gleiche Weise im Quadranten \(N'a'\) befindlicher Punct erzeugt (vergl. \Go{or-fig-MB2_638.21}{Fig. 21}). Durch \Go{or-eq-2356-II}{(II)} entstehen aus \(Na\) die Puncte \(Nb\) und \(Nc\), und aus \(N'a'\) die Puncte \(N'b'\) und \(N'c'\). Da aber aus diesen vier neuen Puncten durch \Go{or-eq-2356-I}{(I)} nicht abermals neue entstehen, so ist die Figur geschlossen, und wenn wir die aus \(A\) oder \(Na\) erzeugten fünf Puncte \(Nb\), \(Nc\), \(N'a'\), \(N'b'\), \(N'c'\) resp. mit \(B\), \(C\), \(A'\), \(B'\), \(C'\) bezeichnen, so sind die zwischen ihnen rücksichtlich \(O\) und \(g_n\) bestehenden Gleichungen dieselben, wie die vorigen zwischen \(a\) und \(b\), \(c\), \(a'\), \(b'\), \(c'\), also:
\[\EqKey{or-eq-2356-IS}\EqKey{or-eq-2356-IIS}\text{(I*)}\quad \begin{aligned} & AA'BB'CC' \\ ={} & A'AB'BC'C, \end{aligned} \qquad \text{(II*)}\quad \begin{aligned} & ABCA'B'C' \\ ={} & BCAB'C'A'. \end{aligned}\]
\emph{Indessen sind wir damit zu keiner neuen Figur geführt worden.} Denn aus \Go{or-eq-2356-IS}{(I*)} und der Gleichung
\[\begin{aligned} & A'AB'BC'C \\ ={} & B'BC'CA'A, \end{aligned}\]
welche mit \Go{or-eq-2356-IIS}{(II*)} identisch ist, folgt
\[\begin{aligned} & AA'BB'CC' \\ ={} & B'BC'CA'A, \end{aligned}\]
oder cyklisch:
\[\EqKey{or-eq-2356-IIIS}\begin{aligned} & AB'CA'BC' \\ ={} & B'CA'BC'A, \end{aligned} \tag{III*}\]
welches die Gleichung für ein reguläres Sechseck ist. Aus \Go{or-eq-2356-IIIS}{(III*)} aber lassen sich umgekehrt \Go{or-eq-2356-IS}{(I*)} und \Go{or-eq-2356-IIS}{(II*)} ableiten. Denn setzen wir die obere Seite von \Go{or-eq-2356-IIIS}{(III*)} \(=\alpha\), die untere \(=\beta\), setzen wir ferner
\[CA'BC'AB'=\gamma,\quad A'BC'AB'C=\delta,\quad BC'AB'CA'=\varepsilon,\]
so sind mit \Go{or-eq-2356-IIIS}{(III*)} oder \(\alpha=\beta\) identisch \(\beta=\gamma\), \(\gamma=\delta\), \(\delta=\varepsilon\); folglich ist auch \(\alpha=\delta\) und \(\alpha=\varepsilon\), zwei Gleichungen, welche resp. mit \Go{or-eq-2356-IS}{(I*)} und \Go{or-eq-2356-IIS}{(II*)} identisch sind.

\Figs{\OneFig{MB2_638.21}{21}}
\emph{Den Gleichungen} \Go{or-eq-2356-IS}{(I*)} \emph{und} \Go{or-eq-2356-IIS}{(II*)} \emph{thut daher immer und nur das reguläre Sechseck \(AB'CA'BC'\) Genüge}, und sie können daher im Allgemeinen auf dreierlei Weise construirt werden, indem das Sechseck entweder ein ebenes, oder ein nicht ebenes der ersten, oder ein nicht ebenes der zweiten Art sein kann. Da aber die Basis von \Go{or-eq-2356-IS}{(I*)} ein Punct sein soll, so lassen sich hier bloss die zwei ersten Constructionsweisen \NFolio{MB2}{639}gebrauchen, nicht die dritte, als bei welcher die Basis von \Go{or-eq-2356-IS}{(I*)} eine Ebene, die Mittelebene des Sechsecks, ist.

\emph{Ebenso würde man für \(n=5\) ein reguläres Zehneck erhalten, welches entweder ein ebenes oder ein nicht ebenes der ersten Art sein könnte; u. s. w.}

\SecKey{NII-s62}§. 62. Bei einem \Sp{geraden} \(n\), etwa bei \(n=4\), ist nach dem schon in \Go{or-NII-s61}{§. 61} Bemerkten, wenn der Ausgangspunct \(a\) im Hauptkreise \(h\) selbst liegt (vergl. \Go{or-fig-MB2_639.22}{Fig. 22}), die Figur ein in \(h\) beschriebenes reguläres Viereck, und die Gleichungen in Bezug auf \(O\) und \(g_4\) sind mit Hinzufügung der Pole von \(h\):
\[\EqKey{or-eq-2360-I}\EqKey{or-eq-2360-II}\text{(I)}\quad \begin{aligned} & NN'acbd \\ ={} & N'Ncadb, \end{aligned} \qquad \text{(II)}\quad \begin{aligned} & NN'abcd \\ ={} & NN'bcda. \end{aligned}\]
Aus einem beliebigwo im Quadranten \(Na\) liegenden und durch \(Na\) ausgedrückten Punct werden hiernach durch \(g_4\) die Puncte \(Nb\), \(Nc\), \(Nd\), und aus diesen vier Puncten durch \(O\) der Reihe nach die Puncte \(N'c\), \(N'd\), \(N'a\), \(N'b\), aus letzteren aber weder durch \Go{or-eq-2360-I}{(I)} noch durch \Go{or-eq-2360-II}{(II)} neue Puncte erzeugt. Die Figur besteht demnach aus den acht Puncten \(Na\), \(Nb\), \(Nc\), \(Nd\), \(N'a\), \(N'b\), \(N'c\), \(N'd\), von denen die vier ersteren (letzteren), als gleich weit von \(N\) (\(N'\)) nach den Richtungen \(Na\), \(Nb\), \(\ldots\) (\(N'a\), \(N'b\), \(\ldots\)) auf der Kugelfläche liegend, ein ebenes reguläres Viereck bilden, dergestalt, dass den Ecken \(Na\), \(Nb\), \(\ldots\) des ersteren die Ecken \(N'c\), \(N'd\), \(\ldots\) des letzteren gegenüberliegen.

\Figs{\OneFig{MB2_639.22}{22}}
Bezeichnen wir diese acht Puncte in letztgenannter Folge mit \(A\), \(B\), \(C\), \(D\) und \(A'\), \(B'\), \(C'\), \(D'\), so sind nach \Go{or-eq-2360-I}{(I)} und \Go{or-eq-2360-II}{(II)} die zwischen ihnen in Bezug auf \(O\) und \(g_4\) bestehenden Gleichungen:
\[\text{(I*)}\quad \begin{aligned} & AA'BB'CC'DD' \\ ={} & A'AB'BC'CD'D, \end{aligned} \qquad \text{(II*)}\quad \begin{aligned} & ABCDA'B'C'D' \\ ={} & BCDAB'C'D'A'. \end{aligned}\]

Ebenso werden, wenn die Basen eine senäre Axe \(g_6\) und ein Punct \(O\) sind, aus \(A\) zwei einander gleiche, ebene reguläre Sechsecke \(AB\ldots F\) und \(A'B'\ldots F'\) erzeugt, welche \(g_6\) zur gemeinschaftlichen Axe und überdies eine solche Lage gegen einander haben, dass in Bezug auf den Punct \(O\) dieser Axe eine Ecke \(A\) des einen und eine Ecke \(A'\) des anderen, und damit auch die übrigen Ecken beider Sechsecke paarweise symmetrisch liegen. Die zwei Gleichungen zwischen den zwölf Puncten sind aber:
\NFolio{MB2}{640}\[\EqKey{or-eq-2363-IS}\begin{aligned} & AA'BB'CC'DD'EE'FF' \\ ={} & A'AB'BC'CD'DE'EF'F, \end{aligned} \tag{I*}\]
\[\EqKey{or-eq-2363-IIS}\begin{aligned} & ABCDEFA'B'C'D'E'F' \\ ={} & BCDEFAB'C'D'E'F'A'; \end{aligned} \tag{II*}\]
und auf gleiche Art verhält es sich bei noch grösseren Werthen des geraden \(n\).

Man bemerke nur noch, dass die in den letzten §§. zwischen \(A\), \(B\), \(\ldots\), \(A'\), \(B'\), \(\ldots\) erhaltenen Gleichungen \Go{or-eq-2363-IS}{(I*)} und \Go{or-eq-2363-IIS}{(II*)} von den früheren Gleichungen \Go{or-eq-2296-IS}{(I*)} und \Go{or-eq-2296-IIIS}{(III*)} in \Go{or-NII-s47}{§. 47} bis \Go{or-NII-s59}{§. 59} zwischen denselben Puncten sich dadurch unterscheiden, dass gegenwärtig die zwei regulären Vielecke \(ABC\ldots\) und \(A'B'C'\ldots\) \Sp{einerlei Sinn} haben, im Früheren aber von \Sp{entgegengesetztem Sinne} waren.

\ShortRule
\SecKey{NII-s63}§. 63. Lassen wir jetzt umgekehrt die von \Go{or-NII-s61}{§. 61} an erhaltenen Gleichungen \Go{or-eq-2363-IS}{(I*)} und \Go{or-eq-2363-IIS}{(II*)} gegeben sein und suchen daraus deren Basen zu bestimmen, oder vielmehr nur die Basis von \Go{or-eq-2363-IS}{(I*)}, da die Basis von \Go{or-eq-2363-IIS}{(II*)} jederzeit eine Axe der \(n^{\text{ten}}\) Ordnung ist.

Bei einem \Sp{ungeraden} \(n\) kann eine einzige Gleichung \Go{or-eq-2356-IIIS}{(III*)} mit nur einem Cykel die Stelle von \Go{or-eq-2363-IS}{(I*)} und \Go{or-eq-2363-IIS}{(II*)} vertreten (\Go{or-NII-s61}{§. 61}). Die Figur ist daher in diesem Falle ein reguläres und im Allgemeinen nicht ebenes \(2n\)-Eck, welches, des ungeraden \(n\) wegen, sowohl von der ersten, als von der zweiten Art sein kann. Lässt man es aber von der ersten Art sein, so ist die Basis von \Go{or-eq-2363-IS}{(I*)} ein Punct, nämlich der Mittelpunct des \(n\Sic{150}\)-Ecks; wählt man dagegen ein \(2n\)-Eck der zweiten Art, so ist die Basis von \Go{or-eq-2363-IS}{(I*)} die Mittelebene des Vielecks, also eine auf der Axe von \Go{or-eq-2363-IIS}{(II*)} normale Ebene.

Um den zweiten Fall, wenn \(n\) \Sp{gerade} ist, zu discutiren, wollen wir noch die Mittelpuncte von \(AA'\), \(BB'\), \(CC'\), \(\ldots\), welche \(P\), \(Q\), \(R\), \(\ldots\) heissen, in Betracht ziehen. Weil in \Go{or-eq-2363-IIS}{(II*)} \(BB'\) dem \(AA'\), \(CC'\) dem \(BB'\), u. s. w. entspricht, so entspricht hier \(Q\) dem \(P\), \(R\) dem \(Q\), u. s. w., und es wird daher \Go{or-eq-2363-IIS}{(II*)}
\[\begin{aligned} & PQ\ldots AB\ldots A'B'\ldots \\ ={} & QR\ldots BC\ldots B'C'\ldots. \end{aligned}\]
Es bilden daher \(P\), \(Q\), \(R\), \(\ldots\) gleichfalls ein reguläres \(n\)-Eck, welches mit den \(n\) Ecken\Sic{151} \(ABC\ldots\) und \(A'B'C'\ldots\) einerlei Axe \(l\) und zum Mittelpuncte den in \(l\) fallenden Schwerpunct \(O\) der \(n\) Puncte \(P\), \(Q\), \(R\), \(\ldots\), d. i. der \(2n\) Puncte \(A\), \(B\), \(\ldots\), \(A'\), \(B'\), \(\ldots\) hat. In dem speciellen Falle, wenn \(P\) in der Axe \(l\) liegt, sind auch \(Q\), \(R\), \(\ldots\) in ihr enthalten, so dass \(O\) der gemeinsame Mittelpunct von \(PQ\), \(QR\), \(RS\), \(\ldots\) ist, und daher \(P\), \(R\), \(\ldots\) einerseits von \(O\), \NFolio{MB2}{641}die Puncte \(Q\), \(S\), \(\ldots\) aber andererseits und eben so weit von \(O\) zusammenfallen. Bei der noch specielleren Annahme endlich, dass \(P\) in \(O\) selbst fällt, coïncidiren auch \(Q\), \(R\), \(S\), \(\ldots\) mit \(O\).

Es fallen ferner die Puncte \(P\), \(Q\), \(\ldots\), als die Mittelpuncte von \(AA'\), \(BB'\), \(\ldots\), stets in die Basis von \Go{or-eq-2363-IS}{(I*)}, und diese Basis ist nach \Go{or-NII-s40}{§. 40} entweder ein Punct, oder eine Gerade, oder eine Ebene. Es folgt hieraus in Verbindung mit dem Vorigen, dass, wenn die Gleichung \Go{or-eq-2363-IS}{(I*)} zur Basis einen Punct, oder eine Gerade hat, ersterer der Punct \(O\), letztere die Axe \(l\) ist, und dass im letzteren Falle \(AA'\), \(BB'\), \(CC'\), \(\ldots\) von \(l\) abwechselnd in \(P\) und \(Q\) rechtwinklig halbirt werden; dass endlich, wenn \(P\), \(Q\), \(R\), \(\ldots\) ein reguläres \(n\)-Eck bilden, dieses in einer Ebene, der basischen Ebene von \Go{or-eq-2363-IS}{(I*)}, enthalten sein und \(O\), als den Schwerpunct von \(P\), \(Q\), \(\ldots\), zum Mittelpunct haben muss, dass also auch umgekehrt, wenn die Basis von \Go{or-eq-2363-IS}{(I*)} eine Ebene ist, diese die \(l\), als die Axe jenes \(n\)-Ecks, normal in \(O\) schneidet, und dass von dieser Ebene, welche wir \(\varepsilon\) nennen wollen, die \(AA'\), \(BB'\), \(CC'\), \(\ldots\) rechtwinklig halbirt werden.

Die Basis von \Go{or-eq-2363-IS}{(I*)} ist demnach entweder \(O\), oder \(l\), oder \(\varepsilon\). Die in Bezug auf diese drei Elemente mit dem Puncte \(A\) symmetrisch liegenden Puncte der Figur nenne man resp. \(F\), \(G\), \(H\). Sie bilden mit \(A\) ein Rechteck \(AGFH\) (vergl. \Go{or-fig-MB2_641.23}{Fig. 23}), dessen Mittelpunct \(O\) ist; das eine Paar seiner gegenüberliegenden Seiten, \(AG\) und \(HF\), wird von \(l\), das andere Paar, \(AH\) und \(GF\), von \(\varepsilon\) rechtwinklig geschnitten.

Weil \(n\) gerade sein soll, so liegen im \(n\)-Ecke \(ABC\ldots\) die Ecken einander paarweise gegenüber, und zwar in Bezug auf \(l\), wenn das \(n\)-Eck ein ebenes oder, dafern \(n=4i\), ein nicht ebenes ist; in Bezug auf \(O\) oder \(\varepsilon\), jenachdem, wenn \(n=4i+2\), das \(n\)-Eck ein nicht ebenes der ersten oder der zweiten Art ist. Mögen \(M\), \(N\), \(\ldots\) die den \(A\), \(B\), \(\ldots\) gegenüberstehenden, und ebenso \(M'\), \(N'\), \(\ldots\) die den \(A'\), \(B'\), \(\ldots\) gegenüberstehenden Ecken heissen.

\Figs{\OneFig{MB2_641.23}{23}}
Wird nun \(ABC\ldots\) zuerst als ein ebenes, oder, dafern \(n=4i\), als ein nicht ebenes \(n\)-Eck construirt, so coïncidirt \(M\) mit \(G\). Die Basis von \Go{or-eq-2363-IS}{(I*)} kann daher bei der gemachten Voraussetzung nicht \(l\) sein, indem dann \(A'\) ebenfalls in \(G\) liegen und folglich mit \(M\) zusammenfallen würde. Die Basis von \Go{or-eq-2363-IS}{(I*)} ist daher jetzt entweder \(O\) oder \(\varepsilon\). Im ersteren Falle sind \(F\) und \(H\), im letzteren \(H\) und \(F\) die Oerter von \(A'\) und \(M'\).

Ist zweitens \(n=4i+2\), und wird \(ABC\ldots\) als ein nicht ebenes Vieleck der ersten Art construirt, so ist \(F\) der Ort von \(M\), also die \NFolio{MB2}{642}Basis von \Go{or-eq-2363-IS}{(I*)} nicht \(O\), weil sonst \(A'\) mit \(M\) identisch würde, sondern entweder \(l\) oder \(\varepsilon\), und hiernach die Oerter von \(A'\) und \(M'\) entweder \(G\) und \(H\) oder \(H\) und \(G\).

Ist drittens \(n=4i+2\), und construirt man, wie es dann möglich ist, \(ABC\ldots\) als ein nicht ebenes Vieleck der zweiten Art, so coïncidirt \(M\) mit \(H\), \(A'\) und \(M'\) aber mit \(F\) und \(G\) oder \(G\) und \(F\), jenachdem man \(O\) oder \(l\) als Basis von \Go{or-eq-2363-IS}{(I*)} wählt. Denn diese Basis kann jetzt nicht \(\varepsilon\) sein, weil alsdann \(A'\) mit \(M\) in \(H\) coïncidiren würde.

Die Puncte \(A\), \(M\), \(A'\), \(M'\) bilden daher jedenfalls ein Rechteck, dessen Mittelpunct \(O\) ist, und dessen gegenüberliegende Seiten rechtwinklig von \(l\) und \(\varepsilon\) halbirt werden. Auf gleiche Art wird dasselbe von \(B\), \(N\), \(B'\), \(N'\), u. s. w. bewiesen. Alle diese Rechtecke aber sind nach \Go{or-eq-2363-IIS}{(II*)} einander gleich und machen mit einander gleiche Winkel, je zwei nächstliegende einen Winkel \(=180^{\circ}\Sic{152}:n\). \emph{Aus \(A\) wird man daher die \(2n-1\) übrigen Puncte der Figur am einfachsten erhalten, wenn man ein ebenes \(n\)-Eck construirt, dessen eine Ecke \(A\) und dessen Axe \(l\) ist, und zu diesen \(n\) Puncten noch \(n\) andere hinzufügt, welche mit ersteren, sei es in Bezug auf \(O\), oder, was dasselbe ist, in Bezug auf \(\varepsilon\) symmetrisch liegen. Alle \(2n\) Puncte der Figur sind sonach die Ecken eines geraden Prismas, welches zwei reguläre \(n\)-Ecke zu Basen hat.}

\ShortRule
\Head{\HeadMark{NII-h2378}{XI. Schematische Uebersicht der bisher aus der Annahme zweier Basen erhaltenen symmetrischen Figuren im Raume}XI. Schematische Uebersicht der bisher aus der Annahme zweier Basen erhaltenen symmetrischen Figuren im Raume.}
\SecKey{NII-s64}§. 64. Jede der in den letzten beiden Abschnitten betrachteten symmetrischen Figuren hat eine \Sp{Hauptbasis} oder \Sp{Hauptaxe} \(l\), deren Ordnungszahl eine beliebige, \(=n\), sein kann. Wie jede Basis einer symmetrischen Figur, so entspricht auch die Hauptaxe \(l\) sich selbst; dies kann jedoch auf doppelte Weise geschehen. Entweder nämlich entspricht jeder Punct von \(l\) wiederum sich selbst, oder die Puncte der Hauptaxe entsprechen sich paarweise. In letzterem Falle gibt es einen und nur einen sich selbst entsprechenden Punct von \(l\), welcher zwischen jedem Paare entsprechender Puncte in der Mitte liegt. Dieser Punct soll das \Sp{Centrum der Hauptaxe}, \(l\) selbst \NFolio{MB2}{643}\Sp{in diesem Puncte centrirt} genannt und dann mit \(\dot{l}\) bezeichnet werden (vergl. auch \Go{or-NII-s32}{§. 32}). Ist eine nicht centrirte Axe der \(n^{\text{ten}}\) Ordnung allein als Basis vorhanden, so wird aus einem beliebigen Puncte im Raume jederzeit, mag \(n\) gerade sein oder nicht, ein ebenes reguläres \(n\)-Eck erzeugt. Dagegen entsteht aus einem beliebigen Puncte im Raume durch eine centrirte Axe der \(n^{\text{ten}}\) Ordnung ein nicht ebenes \(n\)-Eck der ersten oder der zweiten Art, jenachdem \(n\) gerade oder ungerade ist. Von den beigegebenen, in stereographischer Projection ausgeführten Figuren veranschaulichen die mit \([l_n]\) bezeichneten \Go{or-fig-MB2_643.24}{Figuren 24}, \Go{or-fig-MB2_643.25}{25} und \Go{or-fig-MB2_643.26}{26} das Verhalten einer nicht centrirten, die unter der Bezeichnung \([\dot{l}_n]\) zusammengefassten \Go{or-fig-MB2_643.27}{Figuren 27}, \Go{or-fig-MB2_643.28}{28} und \Go{or-fig-MB2_643.29}{29} das einer centrirten Axe für die Ordnungszahlen \(n=3\), 4, 6.

\Figs{\OneFig{MB2_643.24}{24}}
\Figs{\OneFig{MB2_643.25}{25}}
\Figs{\OneFig{MB2_643.26}{26}}
\Figs{\OneFig{MB2_643.27}{27}}
\Figs{\OneFig{MB2_643.28}{28}}
\Figs{\OneFig{MB2_643.29}{29}}
\emph{Ausser der Hauptaxe sind alle übrigen Basen der von} \Go{or-NII-s47}{§. 47} \emph{an betrachteten Figuren binär und daher theils Ebenen, theils binäre Axen, oder auch ein Punct, der Schwerpunct \(O\) der Figur, welcher im Falle einer centrirten Hauptaxe mit deren Centrum zusammenfallen muss.} Der Winkel, den eine basische Ebene, sowie eine binäre Axe mit \(l\) macht, ist entweder Null, oder ein rechter, wodurch es geschieht, dass durch eine der binären Basen aus \(l\) nicht noch andere Axen der \(n^{\text{ten}}\) Ordnung erzeugt werden. Ebenso werden durch die Hauptaxe \(l\) aus einer auf ihr normalen basischen Ebene, oder einer mit ihr zusammenfallenden binären Axe, oder aus \(O\) keine neuen Basen hervorgebracht. Dagegen ist eine die Hauptaxe \(l\) enthaltende \NFolio{MB2}{644}basische Ebene, oder eine auf \(l\) normale binäre Axe nicht einzeln vorhanden, sondern immer ein System von \(n\) sich in \(l\) unter gleichen Winkeln schneidenden Ebenen, oder ein System von \(n\) auf \(l\) normalen und sich in \(O\) unter gleichen Winkeln schneidenden binären Axen, oder auch zwei solche Systeme in Vereinigung.

Die durch die Basen aus einem willkürlichen Puncte \(A\) erzeugte Figur besteht aus zwei regulären Vielecken (\(n\)-Ecken bez. \(2n\)-Ecken), welche \(l\) zur gemeinsamen Axe haben.

\SecKey{NII-s65}§. 65. Nach Vorausschickung dieser allgemein gültigen Bemerkungen haben wir dem Bisherigen gemäss bezüglich der Figuren, welche durch je zwei Basen erzeugt werden, im Wesentlichen vier Fälle zu unterscheiden, von denen sich jedoch der letzte wiederum in zwei zerlegen lässt. Die folgenden Formeln und die beigegebene Figurentafel (vergl. die \Go{or-fig-MB2_645.30}{Fig. 30}--\Go{or-fig-MB2_645.44}{44}) veranschaulichen die Entstehung der hierher gehörigen symmetrischen Figuren \(A\), \(B\), \(C\), \(D\), \(D^{*}\) durch die verschiedenen Arten erzeugender Basen. Es ist nämlich:
\[\begin{aligned} A &= [e, m.180^{\circ}:n, e']=[l_n, 0^{\circ}, e], \\ B &= [l_2, m.180^{\circ}:n, l'_2]=[l_n, 90^{\circ}, l_2], \\ C &= [e, m.180^{\circ}:n, l_2]=[\dot{l}_n, 0^{\circ}, e]=[\dot{l}_n, 90^{\circ}, l_2], \\ D &= [l_n, O], \\ D^{*} &= [\dot{l}_n, O]. \end{aligned}\]
Insbesondere ist:
\[\begin{aligned} D &= [\dot{l}_{2n}], \text{ wenn } n=2i+1, \\ &= [l_n, 90^{\circ}, e]=[\dot{l}_n, 90^{\circ}, e], \text{ wenn } n=2i, \\ &= [\dot{l}_n, O], \text{ wenn } n=4i; \\ D^{*} &\left.\begin{aligned} &= [\dot{l}_n, 0^{\circ}, l_2]=[l_{2n}, O]=[l_{2n}, 90^{\circ}, e] \\ &= [\dot{l}_{2n}, 90^{\circ}, e]=[\dot{l}_{2n}, 0^{\circ}, l_2], \end{aligned}\right\} \begin{gathered} \text{ wenn } \\ n=2i+1, \end{gathered} \\ &= [\dot{l}_n, 90^{\circ}, e]=[l_n, 90^{\circ}, e]=[l_n, O], \text{ wenn } n=4i, \\ &= [\dot{l}_n], \text{ wenn } n=4i+2. \end{aligned}\]

In diesen Formeln bezeichnen \(e\) und \(e'\) basische Ebenen, \(l\) und \(l'\) basische Gerade und \(O\) den Schwerpunct der Figur als Basis; \(\dot{l}\) eine centrirte basische Gerade; die an \(l\), \(\dot{l}\), \(l'\) unten angesetzten Zahlen die Ordnungszahlen der Basen. Jeder eingeklammerte Ausdruck bedeutet die Figur, welche aus einem willkürlichen Puncte durch die zwei innerhalb der Klammern stehenden Basen erzeugt wird; der Winkel, den letztere mit einander machen sollen, findet sich zwischen sie gesetzt. --- So bedeutet die erste Zeile, dass die \NFolio{MB2}{646}Figur \(A\) durch zwei basische Ebenen erzeugt wird, welche sich unter einem Winkel von \(m.180^{\circ}:n\) schneiden, und dass dieselbe Figur auch hervorgeht, wenn man eine Gerade der \(n^{\text{ten}}\) Ordnung und eine durch sie gehende Ebene zu Basen nimmt. Analoges gilt auch von den übrigen Figuren \(B\), \(C\), \(D\), \(D^{*}\).

\Figs{\OneFig{MB2_645.30}{30}}
\Figs{\OneFig{MB2_645.31}{31}}
\Figs{\OneFig{MB2_645.32}{32}}
\Figs{\OneFig{MB2_645.33}{33}}
\Figs{\OneFig{MB2_645.34}{34}}
\Figs{\OneFig{MB2_645.35}{35}}
\Figs{\OneFig{MB2_645.36}{36}}
\Figs{\OneFig{MB2_645.37}{37}}
\Figs{\OneFig{MB2_645.38}{38}}
\Figs{\OneFig{MB2_645.39}{39}}
\Figs{\OneFig{MB2_645.40}{40}}
\Figs{\OneFig{MB2_645.41}{41}}
\Figs{\OneFig{MB2_645.42}{42}}
\Figs{\OneFig{MB2_645.43}{43}}
\Figs{\OneFig{MB2_645.44}{44}}
Die beigefügte Tafel zeigt in stereographischer Projection die Lage der Puncte einer jeden der symmetrischen Figuren \(A\), \(B\), \(C\), \(D\), \(D^{*}\), welche aus einem willkürlichen Puncte \(A\) durch die Basen erzeugt werden, wenn man für die Ordnungszahl \(n\) der Hauptaxe die Werthe 3, 4, 6 annimmt.

\SecKey{NII-s66}§. 66. Alle bis jetzt erhaltenen und daher in obigem Schema begriffenen Figuren haben eine und nur eine Basis, \(l_n\), welche von einer höheren Ordnung als der zweiten sein kann, und die wir deshalb die Hauptaxe der Figur genannt haben. \emph{Aber auch umgekehrt sind in obigem Schema alle aus zwei Basen entspringenden Figuren enthalten, welche nur eine die zweite Ordnung übersteigende Basis, \(l_n\), haben.} Denn entweder ist \(l_n\) eine der zwei Ausgangsbasen, oder nicht. Der letztere Fall führt zu den Figuren \(A\), \(B\) und \(C\). Im ersteren Falle kann zu \(l_n\) oder \(\dot{l}_n\) als zweite Basis \(O\), \(l_2\) oder \(e\) hinzukommen. Dabei muss die zweite Basis, wenn sie eine Gerade oder Ebene ist, mit der Hauptaxe entweder einen Winkel von \(0^{\circ}\) oder \(90^{\circ}\) machen, indem sonst die Figur mehr als eine Basis der \(n^{\text{ten}}\) Ordnung erhalten würde. Dies gibt die Figuren:
\[\begin{aligned} a &= [l_n, O], & b &= [\dot{l}_n, O], \\ c &= [l_n, 0^{\circ}, l_2], & d &= [l_n, 90^{\circ}, l_2], \\ e &= [\dot{l}_n, 0^{\circ}, l_2], & f &= [\dot{l}_n, 90^{\circ}, l_2], \\ g &= [l_n, 0^{\circ}, e], & h &= [l_n, 90^{\circ}, e], \\ i &= [\dot{l}_n, 0^{\circ}, e], & k &= [\dot{l}_n, 90^{\circ}, e]. \end{aligned}\]
Von ihnen ist
\[\begin{gathered} a=D; \quad b=D^{*}; \\ c=[l_n] \text{ für } n=2i, \quad c=[l_{2n}] \text{ für } n=2i+1, \\ d=B; \\ e=D^{*} \text{ für } n=2i+1, \quad e=[\dot{l}_n] \text{ für } n=4i, \\ e=D \text{ für } n=4i+2; \\ f=C; \quad g=A; \end{gathered}\]
\NFolio{MB2}{647}\[\begin{gathered} h=[\dot{l}_n] \text{ für } n=2i+1, \quad h=D \text{ für } n=2i; \\ i=C; \\ k=[\dot{l}_n] \text{ für } n=2i+1, \quad k=D \text{ für } n=2i. \end{gathered}\]

Sämmtliche mit einer Hauptaxe versehene Figuren, zu deren Entstehung zwei Basen nothwendig sind, finden sich daher durch \(A\), \(B\), \(C\), \(D\), \(D^{*}\) dargestellt.

\SecKey{NII-s67}§. 67. \emph{Die binären Basen, welche bei den verschiedenen Figuren zu der Hauptaxe hinzukommen, sind, vollständig aufgezählt:}

Bei der Figur \(A\) \(n\) sich in der Hauptaxe unter gleichen Winkeln schneidende Ebenen; die Hauptaxe ist nicht centrirt. Letztere wollen wir uns hier und im Folgenden als vertical und daher auch die \(n\) Ebenen als vertical denken.

Bei \(B\) \(n\) horizontale, in einem Puncte \(O\) der Hauptaxe unter gleichen Winkeln sich schneidende binäre Axen; die Hauptaxe ist nicht centrirt.

Die Figur \(C\) enthält, wenn \(n\) ungerade ist, die zwei vorigen Systeme von \(n\) Ebenen und \(n\) Axen in Verbindung, dergestalt, dass die letzteren in die ersteren fallen; dazu kommt noch die durch \(O\) gelegte horizontale Ebene als Basis. Die Hauptaxe selbst kann sowohl centrirt, als nicht centrirt genommen werden. Ist \(n\) gerade, so hat die Figur \(\frac{1}{2}n\) sich unter gleichen Winkeln schneidende verticale basische Ebenen und \(\frac{1}{2}n\) durch \(O\) gehende und jene Winkel halbirende, folglich horizontale binäre Axen. Auch hier kann die Hauptaxe sowohl centrirt, als nicht centrirt genommen werden, und ist im ersteren Falle von der \(n^{\text{ten}}\), im letzteren dagegen von der \(\frac{1}{2}n^{\text{ten}}\) Ordnung. Für \(n=4i+2\) tritt noch \(O\) als Basis hinzu.

Unter den Figuren \(D\) und \(D^{*}\) ist \([l_{2i+1}, O]\) mit dem nicht ebenen regulären \((4i+2)\)-Eck erster Art oder \([\dot{l}_{4i+2}]\) einerlei, und dasselbe gilt auch von der Figur \([\dot{l}_{4i+2}, O]\), indem aus dem nicht ebenen \((4i+2)\)-Eck durch \(O\) keine neuen Puncte erzeugt werden. Alle übrigen unter \(D\) und \(D^{*}\) begriffenen Figuren haben nächst der Hauptaxe und dem Puncte \(O\) noch die durch \(O\) zu legende horizontale Ebene und eine mit der Hauptaxe zusammenfallende binäre Axe zu Basen. Dabei kann die Hauptaxe sowohl centrirt, als nicht centrirt genommen werden.

\SecKey{NII-s68}§. 68. Was die Figuren selbst anlangt, die durch die verschiedenen Systeme von Basen aus einem willkürlichen Puncte erzeugt werden, so ist jede derselben aus zwei einander gleichen regulären \(n\)-Ecken zusammengesetzt, welche die Hauptaxe zur gemeinschaftlichen \NFolio{MB2}{648}Axe haben. --- \emph{Die Figuren \(A\) und \(B\) bestehen aus zwei ebenen \(n\)-Ecken, unterscheiden sich aber dadurch, dass die zwei \(n\)-Ecke bei \(A\) in einerlei Ebene, bei \(B\) in verschiedenen Ebenen enthalten sind. Die Figur \(C\) ist aus zwei nicht ebenen \(n\)-Ecken zusammengesetzt, welche einen gemeinsamen Mittelpunct haben. Die zwei \(n\)-Ecke von \(D\) und \(D^{*}\) kann man nach Beseitigung von \([l_{2i+1}, O]=[\dot{l}_{4i+2}, O]\) als ebene ansehen, welche in zwei verschiedenen Ebenen so liegen, dass die Ecken des einen und des anderen paarweise durch Parallelen mit der Hauptaxe verbunden werden können.}

Sämmtliche symmetrische Figuren lassen sich folgendergestalt zu einer sehr klaren Anschauung bringen. Man construire in einer horizontalen Ebene zwei einander gleiche concentrische \(n\)-Ecke; ihre \(2n\) Ecken werden in einem um den gemeinschaftlichen Mittelpunct \(O\) beschriebenen Kreise liegen und diesen Kreis in \(2n\) Theile theilen, welche abwechselnd einander gleich sind. Heisse dies die \Sp{Grundfigur}; sie ist zugleich die Figur \(A\).

Aus ihr ergibt sich die Figur \(B\), wenn man die \(2n\) Puncte der Grundfigur in der Ordnung, wie sie im Kreise auf einander folgen, abwechselnd um gleich viel erhöht und vertieft.

Aus der Grundfigur wird man ferner die Figur \(C\) ableiten, wenn man die \(2n\) Puncte der ersteren nach ihrer Ordnung im Kreise zu \(n\) Paaren zusammenfasst und diese \(n\) Paare abwechselnd um gleich viel erhöht und vertieft, so dass, wenn \(n\) gerade ist, \(\frac{1}{2}n\) Paare erhöht und eben so viel vertieft werden, bei einem ungeraden \(n\) aber nach und nach alle \(n\) Paare und somit alle \(2n\) Puncte der Grundfigur erhöht und vertieft werden, und auf solche Weise eine Figur von \(4n\) Puncten (zwei Doppel-\(n\)-Ecke) entsteht.

Bei \(D\) und \(D^{*}\) ist die Grundfigur ein einziges reguläres \(n\)-Eck in einer horizontalen Ebene, und dabei \(n\) eine gerade Zahl. Hieraus entsteht die abgeleitete Figur, wenn man alle \(n\) Ecken um gleich viel erhöht und vertieft. Thut man dies abwechselnd, so entsteht (wenn \(n=4i+2\)) das gleichfalls unter \(D\) mit aufgezählte, nicht ebene reguläre \(n\)-Eck erster Art. Die auf analoge Art bei einem ungeraden \(n\) hervorgehende Figur ist ein nicht ebenes reguläres \(n\)-Eck der zweiten Art; es hat nächst \(l_n\) oder \(\dot{l}_n\) noch eine auf \(l_n\) normale Ebene, aber nicht \(O\) zur Basis.

In Bezug auf die Grundfigur zerfallen hiernach die Figuren \(A\), \(B\), \(C\), \(D\) in zwei Classen, deren eine von \(A\), \(B\), \(C\), die andere von \(D\) allein gebildet wird. Bei der ersten Classe besteht die Grundfigur aus zwei in einer Ebene begriffenen concentrischen \(n\)-Ecken, \NFolio{MB2}{649}bei der zweiten ist sie nur ein \(n\)-Eck. Es stimmt dies damit überein, dass die drei ersteren Figuren durch ein und dasselbe Paar von Gleichungen, die letztere aber durch ein davon verschiedenes Paar ausgedrückt wurde.

\ShortRule
\Head{\HeadMark{NII-h2420}{XII. Von symmetrischen Figuren, welche mehr als eine Axe von einer höheren Ordnung als der zweiten haben}XII. Von symmetrischen Figuren, welche mehr als eine Axe von einer höheren Ordnung als der zweiten haben.}
\SecKey{NII-s69}§. 69. Im Voranstehenden haben wir die Figuren, welche aus zwei Ausgangsbasen entspringen und nur eine Axe von höherer Ordnung besitzen, vollständig durchmustert. Um die Figuren kennen zu lernen, welchen, aus zwei Ausgangsbasen erzeugt, mehrere solche Axen zukommen, haben wir wenigstens die eine Ausgangsbasis von höherer Ordnung zu nehmen, indem, wenn beide nur von der zweiten Ordnung wären, eine der Figuren \(A\), \(B\), \(C\) oder auch nur ein Rechteck (\Go{or-NII-s40}{§. 40}, \Go{or-NII-s47}{§. 47}) sich bilden würde. Die andere Ausgangsbasis wollen wir, wenigstens vor der Hand, nur von der zweiten Ordnung sein lassen, also entweder eine binäre Axe, oder eine Ebene wählen, --- nicht einen Punct, als welcher mit der ersteren Basis eine der Figuren \(D\), \(D^{*}\) erzeugen würde. Diese binäre Axe oder Ebene muss aber mit der ersteren Basis einen schiefen Winkel machen, nicht einen Winkel von \(0^{\circ}\) oder \(90^{\circ}\), indem sonst wiederum eine der Figuren \(A\), \(B\), \(C\), \(D\) zum Vorschein kommen würde.

\emph{Seien demnach fürs Erste eine Axe der \(n^{\text{ten}}\) Ordnung (wo \(n>2\)) und eine mit ihr einen schiefen Winkel machende Axe der zweiten Ordnung die Ausgangsbasen.} Um den allen Basen gemeinsamen Punct \(O\) denke man sich eine Kugelfläche beschrieben und nenne \(A\) einen der zwei Puncte, in denen die Fläche von der ersteren Axe geschnitten wird. Von den zwei Durchschnitten der letzteren Axe mit der Kugelfläche heisse \(M\) der dem \(A\) näher liegende, so dass der Bogen \(AM<90^{\circ}\). Die beiden Axen selbst sind \(OA\) und \(OM\). Macht man in der Verlängerung von \(AM\) den Bogen \(MB=AM\), so ist \(OB\) die aus \(OA\) durch \(OM\) erzeugte Gerade und daher gleichfalls eine Axe der \(n^{\text{ten}}\) Ordnung. An \(B\) setze man einen Bogen \(BC=BA\), welcher mit \(BA\) einen Winkel von \(360^{\circ}:n\) bilde; dann \NFolio{MB2}{650}ist \(OC\) eine der \(n-1\) aus \(OA\) durch \(OB\) erzeugten Geraden und mithin eine dritte Axe der \(n^{\text{ten}}\) Ordnung. Man beschreibe nun durch \(A\), \(B\), \(C\) einen Kreis, der, weil der sphärische Winkel \(ABC<180^{\circ}\), ein kleinerer sein wird, und mache in ihm die Bögen
\[CD=CE\Sic{153}=\ldots=AB=BC;\]
so ist \(ABCDE\ldots\) ein reguläres sphärisches Vieleck, und es sind, wie man leicht sieht, so wie \(OA\), \(OB\), \(OC\), auch \(OD\), \(OE\), \(\ldots\) Axen der \(n^{\text{ten}}\) Ordnung, jede nämlich durch die erste vorhergehende aus der zweiten vorhergehenden erzeugt. So wie ferner \(OM\) eine binäre Axe war, so werden es auch \(ON\), \(OP\), \(OQ\), \(\ldots\) sein, wenn \(N\), \(P\), \(Q\), \(\ldots\) die Mittelpuncte der Seiten \(BC\), \(CD\), \(DE\), \(\ldots\) des Vielecks bezeichnen; \(ON\) nämlich eine der \(n-1\) aus \(OM\) durch \(OB\) erzeugten binären Axen, u. s. w. Das Vieleck \(ABCDE\ldots\) selbst aber muss ein geschlossenes sein, indem sonst die Anzahl der Axen unendlich gross wäre.

\emph{Wir wollen jetzt noch annehmen, dass keine binäre Axe der Figur mit \(OA\) einen kleineren Winkel mache, als \(OM\).} --- Der Punct \(M\), der Mittelpunct der einen von \(A\) ausgehenden Seite \(AB\) des regulären Vielecks \(ABCD\ldots\), ist aber von den Mittelpuncten \(N\), \(P\), \(\ldots\) der übrigen Seiten desselben der Ecke \(A\) nur dann am nächsten, wenn das Vieleck ein gewöhnliches ist, indem bei einem aussergewöhnlichen regulären Vieleck sich Seiten angeben lassen würden, deren Mittelpuncte der Ecke \(A\) näher liegen, als die Mittelpuncte der in \(A\) zusammenstossenden Seiten. \emph{In Folge der letztgemachten Annahme ist also das Vieleck \(ABC\ldots\) ein gewöhnliches, d. i. ein solches, von dessen Seiten keine zwei sich innerhalb ihrer Endpuncte schneiden, und der Centriwinkel desselben ein aliquoter Theil von \(360^{\circ}\), nicht ein Vielfaches eines solchen Theils.}

\SecKey{NII-s70}§. 70. Ganz dieselben Betrachtungen lassen sich anstellen, wenn man zu der \Sp{Axe \(OA\) von der \(n^{\text{ten}}\) Ordnung} eine durch \(O\) gehende \Sp{Ebene} als zweite Ausgangsbasis nimmt. Zu dem durch diese Ebene bestimmten Hauptkreis der Kugelfläche denke man den durch \(A\) zu legenden und mit ersterem rechte Winkel bildenden Hauptkreis hinzu, bezeichne von den zwei Durchschnitten dieser zwei Hauptkreise denjenigen, welcher dem \(A\) am nächsten liegt, mit \(M\), mache in der Verlängerung von \(AM\) den Bogen \(MB=AM\), construire, wie vorhin, mit einem Polygonwinkel \(=360^{\circ}:n\) das reguläre Vieleck \(ABCD\ldots\) und nenne, so wie \(M\) der Mittelpunct des Bogens \(AB\) ist, \(N\), \(P\), \(\ldots\) die Mittelpuncte der Bögen \(BC\), \(CD\), \(\ldots\). So wie \(A\Sic{154}\), sind alsdann auch \(OB\), \(OC\), \(OD\), \(\ldots\) Axen der \NFolio{MB2}{651}\(n^{\text{ten}}\) Ordnung, und ebenso, wie durch \(M\), werden durch \(N\), \(P\), \(\ldots\) basische Ebenen bestimmt, nämlich die Ebenen der Hauptkreise, welche, durch \(N\), \(P\), \(\ldots\) gehend, resp. mit \(BC\), \(CD\), \(\ldots\) rechte Winkel machen. Das Vieleck muss daher ein geschlossenes sein. Endlich setzen wir, dass keine basische Ebene der Figur mit \(OA\) einen kleineren Winkel mache, als die durch \(M\) bestimmte, für welche dieser Winkel gleich \(AOM\) ist, und folgern hieraus, wie vorhin, dass das Vieleck ein gewöhnliches, und somit sein Centriwinkel ein aliquoter Theil von \(360^{\circ}\) ist. Hieraus und aus \Go{or-NII-s69}{§. 69} schliessen wir:

\emph{Die Möglichkeit einer symmetrischen Figur, welche aus zwei Basen entspringt, die einen schiefen Winkel mit einander machen, und von denen nur die eine binär, die andere aber von einer höheren Ordnung, der \(n^{\text{ten}}\), ist, diese Möglichkeit beruht auf der Möglichkeit eines regulären sphärischen Vielecks von gewöhnlicher Form, von welchem sowohl der Centriwinkel, als der Polygonwinkel ein aliquoter Theil von \(360^{\circ}\) ist.}

\SecKey{NII-s71}§. 71. \emph{Dieses Grundvieleck \(ABC\ldots\) kann aber nicht mehr als fünferlei Formen haben.} Denn heisst \(m\) die Eckenzahl des Vielecks \(ABC\ldots\) und \(Z\) der sphärische Mittelpunct desselben, so ist sein Centriwinkel \(AZB=360^{\circ}:m\), und weil die Axen \(OA\), \(OB\), \(OC\), \(\ldots\) von der \(n^{\text{ten}}\) Ordnung sein sollen, sein Polygonwinkel \(ABC=360^{\circ}:n\). Da die Winkelsumme eines jeden sphärischen Dreiecks grösser als \(180^{\circ}\) ist, so ist auch die Summe der Winkel des Dreiecks \(AZB\)
\[AZB+ZAB+ZBA>180^{\circ},\]
d. i.
\[\frac{1}{m}360^{\circ}+\frac{1}{n}360^{\circ}>180^{\circ}\]
oder
\[\frac{1}{m}+\frac{1}{n}>\frac{1}{2},\]
wo \(m\) und \(n\) ganze positive Zahlen, jede \(>2\), sein müssen. Es gibt aber nicht mehr als fünf Paare zusammengehöriger Werthe von \(m\) und \(n\), welche dieser Ungleichheit unter den geforderten Bedingungen Genüge thun, nämlich:
\[\begin{array}{ccc} m=3 & \text{und} & n=3, \\ m=4 & \text{-} & n=3, \\ m=3 & \text{-} & n=4, \\ m=5 & \text{-} & n=3, \\ m=3 & \text{-} & n=5. \end{array}\]

\NFolio{MB2}{652}Zunächst folgt hieraus, \emph{dass unter den Axen von höherer Ordnung bloss ternäre, quaternäre und quinäre zulässig sind. Das Grundvieleck selbst aber kann nur entweder ein Dreieck, oder ein Viereck, oder ein Fünfeck sein; der Polygonwinkel des Dreiecks kann nur \(=120^{\circ}\), oder \(=90^{\circ}\), oder \(=72^{\circ}\), der des Vierecks, sowie der des Fünfecks bloss \(=120^{\circ}\) sein.}

Es ist nun merkwürdig, dass diese Bedingungen für die Möglichkeit der jetzt in Rede stehenden symmetrischen Figuren nicht bloss nothwendig, sondern, wie die Folge zeigen wird, auch hinreichend sind. Den Grund hiervon kann man vorläufig schon daraus erkennen, dass es nicht mehr als fünf reguläre Körper gibt, und dass, wenn man in der um einen solchen zu beschreibenden Kugelfläche je zwei Ecken, welche in kleinster Entfernung von einander sind, durch Bögen von Hauptkreisen mit einander verbindet, die Kugelfläche in einander gleiche reguläre Vielecke getheilt wird, welche von einer der besagten fünf Formen sind; dass es folglich auch umgekehrt nicht mehr als fünferlei Arten gibt, auf welche die Kugelfläche mit einander gleichen regulären Vielecken überdeckt werden kann, so dass letztere paarweise eine Seite gemein haben und dabei weder einen leeren Raum übrig lassen, noch in einander greifen\Fn{Würde das Dreieck \(AZB\) ein ebenes sein, so ergäbe sich in derselben Weise, wie oben, die Gleichung \[\frac{1}{m}+\frac{1}{n}=\frac{1}{2},\] welcher nur Genüge geschieht durch \[\begin{array}{ccc} m=3 & \text{und} & n=6, \\ m=4 & \text{-} & n=4, \\ m=6 & \text{-} & n=3. \end{array}\] Soll daher die Ebene durch reguläre und einander gleiche Vielecke lückenlos ausgefüllt werden, so kann dies nur geschehen durch \[\begin{array}{l} \text{reguläre Dreiecke, von denen 6 in jeder Ecke an einander stossen,} \\ \text{reguläre Vierecke, von denen 4 in jeder Ecke an einander stossen,} \\ \text{reguläre Sechsecke, von denen 3 in jeder Ecke an einander stossen.} \end{array}\]}. In der That sieht man leicht, dass, weil \(m\) die Eckenzahl des Vielecks ist, und \(n\) seiner Polygonwinkel \(360^{\circ}\) ausmachen, also in jeder Ecke \(n\) \(m\)-Ecke zusammenstossen müssen, die Werthe von \(m\) und \(n\) beim Tetraëder 3 und 3, beim Würfel 4 und 3, beim Oktaëder 3 und 4, beim Dodekaëder 5 und 3, beim Ikosaëder 3 und 5 sind.

Wir wollen nun die aus diesen fünf Körpern hervorgehenden symmetrischen Figuren der Reihe nach einzeln betrachten.

\ShortRule
\NFolio{MB2}{653}\Head{\HeadMark{NII-h2431}{XIII. Aus dem Tetraëder entspringende symmetrische Figuren}XIII. Aus dem Tetraëder entspringende symmetrische Figuren.}
\SecKey{NII-s72}§. 72. Für diese Figuren ist \(m=3\) und \(n=3\), also das \Sp{Grundvieleck ein Dreieck \(ABC\) und jeder seiner Winkel} \(=120^{\circ}\). \(OA\), \(OB\), \(OC\) sind ternäre Axen, und von den zwei durch \(OA\) aus \(B\) erzeugten Puncten ist der eine \(C\); bezeichnet man den anderen mit \(D\), so ist auch \(OD\) eine ternäre Axe, und
\[\begin{aligned} & ABCD \\ ={} & ACDB, \end{aligned}\]
also
\[AB=AC=AD,\quad BC=CD=DB.\]
Da nun auch \(AB=BC\) ist, so sind \(BCD\), \(CDA\), \(DAB\), \(ABC\) vier einander gleiche reguläre sphärische Dreiecke, und die aus einer der vier ternären Axen \(OA\), \(\ldots\), \(OD\) durch eine andere derselben erzeugten zwei Axen sind keine neuen, sondern immer die zwei noch übrigen jener vier Axen, also das System derselben ein vollständiges. Von dem auf diese Weise auf der Kugelfläche entstandenen Netze gibt \Go{or-fig-MB2_653.45}{Fig. 45} die stereographische Projection aus dem Gegenpuncte von \(A\). Verbindet man die Puncte \(A\), \(B\), \(C\), \(D\) geradlinig, so ist der Körper \(ABCD\) ein reguläres Tetraëder.

\Figs{\OneFig{MB2_653.45}{45}}
Die zwei Ausgangsbasen sind die ternäre Axe \(OA\) und die binäre \(OM\), wo \(M\), wie in \Go{or-NII-s69}{§. 69}, den Mittelpunct von \(AB\) bezeichnet. Um nun die durch diese zwei Basen aus einem willkürlichen Puncte der Kugelfläche erzeugte Figur zu erhalten, haben wir zunächst die in Bezug auf diese zwei Basen zwischen \(A\), \(B\), \(C\), \(D\) stattfindenden Gleichungen aufzustellen. Die auf \(OA\) sich beziehende Gleichung ist die schon bemerkte
\[\EqKey{or-eq-2434-I}\begin{aligned} & ABCD \\ ={} & ACDB. \end{aligned} \tag{I}\]
Die Gleichung für \(OM\) ist:
\NFolio{MB2}{654}\[\EqKey{or-eq-2434-II}\begin{aligned} & ABCD \\ ={} & BADC. \end{aligned} \tag{II}\]
Denn erstens ist die Gleichung überhaupt gültig, da alle sechs Kanten \(AB\), \(\ldots\), \(CD\) des Tetraëders einander gleich sind, daher je zwei der 24 Permutationen von \(A\), \(B\), \(C\), \(D\) einander gleich gesetzt werden können. Die Basis von \Go{or-eq-2434-II}{(II)} ist ferner binär und daher entweder ein Punct, oder eine Gerade, oder eine Ebene. Sie kann aber weder ein Punct noch eine Ebene sein, weil in dem einen, wie in dem andern Falle \(A\), \(B\), \(C\), \(D\) in einer Ebene liegen müssten. Mithin ist sie eine binäre Axe, und zwar die Axe \(OM\), weil in Bezug auf sie \(A\) und \(B\) zwei einander entsprechende Puncte sind.

\SecKey{NII-s73}§. 73. Wir wollen nun die aus einem willkürlichen Puncte der Kugelfläche durch die Basen von \Go{or-eq-2434-I}{(I)} und \Go{or-eq-2434-II}{(II)} nach und nach erzeugten anderen Puncte zu bestimmen suchen.

Weil in \Go{or-eq-2434-I}{(I)} den Puncten \(A\), \(B\), \(C\), \(D\) die Puncte \(A\), \(C\), \(D\), \(B\) entsprechen, so ist, wenn wir ähnlicher Weise, wie in \Go{or-NII-s48}{§. 48}, den willkürlichen Ausgangspunct mit \(ABC\) bezeichnen, \(ACD\) der aus ihm zunächst durch \Go{or-eq-2434-I}{(I)} erzeugte Punct. Aus \(ACD\) entsteht ebenso durch \Go{or-eq-2434-I}{(I)} der Punct \(ADB\); aus diesem aber, wie gehörig, wieder der Ausgangspunct \(ABC\).

Die aus den drei jetzt vorhandenen Puncten \(ABC\), \(ACD\), \(ADB\) durch die binäre Basis von \Go{or-eq-2434-II}{(II)} erzeugten neuen Puncte sind, wie man ähnlicher Weise findet, resp. \(BAD\), \(BDC\), \(BCA\).

Aus jedem dieser drei entstehen durch \Go{or-eq-2434-I}{(I)} zwei neue, nämlich
\[\begin{array}{cccccc} \text{aus} & BAD & \text{die} & \text{Puncte} & CAB, & DAC, \\ \text{-} & BDC & \text{-} & \text{-} & CBD, & DCB, \\ \text{-} & BCA & \text{-} & \text{-} & CDA, & DBA. \end{array}\]
Hiermit ist aber die Figur geschlossen, da die aus letzteren sechs durch \Go{or-eq-2434-II}{(II)} hervorgehenden Puncte sich bereits vorfinden.

\emph{Die Figur besteht demnach aus zwölf Puncten, welche zu dreien in Bezug auf \(OA\) und zu zweien in Bezug auf \(OM\) symmetrisch liegen, so dass zwischen ihnen zwei Gleichungen, die eine aus vier ternären, die andere aus sechs binären Cykeln bestehend, stattfinden.} Um diese Gleichungen kurz hinschreiben zu können, wollen wir vorher die zwölf Puncte durch einfache Buchstaben ausdrücken und setzen:
\[\begin{array}{llll} ABC=a, & ACD=b, & ADB=c, & BAD=d, \\ CAB=e, & DAC=f, & BCA=g, & CDA=h, \\ DBA=i, & CBD=k, & DCB=l, & BDC=m. \end{array}\] \NFolio{MB2}{655}Die zwei Gleichungen sind alsdann:
\[\EqKey{or-eq-2439-IS}\begin{aligned} & abc\,def\,ghi\,klm \\ ={} & bca\,efd\,hig\,lmk, \end{aligned} \tag{I*}\]
\[\EqKey{or-eq-2439-IIS}\begin{aligned} & ad\,bm\,cg\,ei\,fk\,hl \\ ={} & da\,mb\,gc\,ie\,kf\,lh. \end{aligned} \tag{II*}\]

\SecKey{NII-s74}§. 74. \emph{Die zwölf Puncte der Figur, die wir künftighin als das symmetrische Punctsystem \(T_1\) bezeichnen wollen, können für specielle Annahmen des Ortes des Ausgangspunctes zu dreien oder paarweise zusammenfallen und sich damit auf vier oder sechs reduciren.}

Das erstere geschieht, wenn wir den Ausgangspunct \(ABC\) mit einer der vier Ecken des Tetraëders, etwa mit \(A\), identisch sein lassen. Denn dann wird auf gleiche Weise, wie \(ABC\) mit \(A\), auch jeder der übrigen elf Puncte mit derjenigen Ecke coïncidiren, welche in seinem Ausdrucke die erste Stelle einnimmt, also mit Anwendung der abgekürzten Bezeichnung
\[\begin{array}{lcl} a, b, c & \text{mit} & A, \\ d, g, m & \text{-} & B, \\ e, h, k & \text{-} & C, \\ f, i, l & \text{-} & D. \end{array}\]

Dasselbe geschieht, wenn wir den Punct \(ABC\) oder \(a\) mit dem Gegenpuncte einer der vier Ecken, etwa mit dem Gegenpuncte von \(D\), also mit dem sphärischen Mittelpuncte \(D'\) des Dreiecks \(ABC\), coïncidirend annehmen. Denn dasselbe werden dann auch die Puncte \(BCA\) und \(CAB\) oder \(g\) und \(e\) thun, und es werden, wenn \(A'\), \(B'\), \(C'\), \(D'\) (vergl. \Go{or-fig-MB2_653.45}{Fig. 45} auf p. 653) die Gegenpuncte von \(A\), \(B\), \(C\), \(D\) ausdrücken,
\[\begin{array}{lcl} a, e, g & \text{mit} & D', \\ k, l, m & \text{-} & A', \\ b, f, h & \text{-} & B', \\ c, d, i & \text{-} & C' \end{array}\]
zusammenfallen.

Lassen wir endlich \(ABC\) den sphärischen Mittelpunct einer der sechs Kanten des Tetraëders, etwa der Kante \(AB\), sein, so wird auch jeder der übrigen elf Puncte der Mittelpunct derjenigen Kante des Tetraëders sein, welche durch die zwei ersten Buchstaben im Ausdruck des Punctes bezeichnet wird. Es coïncidiren folglich, wenn wir die sphärischen Mittelpuncte der Kanten \(AB\), \(BC\), \(\ldots\) resp. durch \(A^{\cdot}B\), \(B^{\cdot}C\), \(\ldots\) ausdrücken, die Puncte
\[\begin{array}{lcllcl} a, d & \text{mit} & A^{\cdot}B, & b, e & \text{mit} & A^{\cdot}C, \\ c, f & \text{-} & A^{\cdot}D, & g, k & \text{-} & B^{\cdot}C, \\ i, m & \text{-} & B^{\cdot}D, & h, l & \text{-} & C^{\cdot}D. \end{array}\]

\NFolio{MB2}{656}Diese speciellen Fälle können uns zugleich zu einer \Sp{anschaulichen Vorstellung der gegenseitigen Lage der zwölf Puncte} auf der Kugelfläche behülflich sein. Wenn nämlich, um dies nur am ersten Fall zu erläutern, \(a\) mit \(A\) nicht vollkommen coïncidirend, sondern nur in der Nähe von \(A\) angenommen wird, so werden in gleicher Nähe von \(A\) die Puncte \(b\) und \(c\), in derselben Nähe bei \(B\) die Puncte \(d\), \(g\) und \(m\), u. s. w. liegen. Ebenso können in Folge des zweiten Falls die zwölf Puncte zu dreien in der Nähe der sphärischen Mittelpuncte der vier Dreiecksflächen des Tetraëders, und in Folge des dritten paarweise in der Nähe der Mittelpuncte der sechs Kanten sich befinden.

Eine andere Art, die Vertheilung der zwölf Puncte sich vorzustellen, ist folgende. Man verbinde den Mittelpunct jedes der vier Dreiecke des tetraëdrischen Netzes durch Bögen von Hauptkreisen mit den drei Ecken des Dreiecks und zerlege somit jedes Dreieck in drei und die ganze Kugelfläche in zwölf einander gleiche gleichschenklige Dreiecke. In jedem derselben wird einer der zwölf Puncte enthalten sein, und zwar dergestalt, dass, wenn man irgend zwei der zwölf Dreiecke zur Deckung bringt, auch die darin enthaltenen zwei Puncte coïncidiren. Die Vertheilung der Puncte von \(T_1\) auf der Kugelfläche in diesem Sinne zeigt \Go{or-fig-MB2_656.46}{Fig. 46} in stereographischer Projection.

\Figs{\OneFig{MB2_656.46}{46}}
\SecKey{NII-s75}§. 75. Bezeichnen wir von jetzt an die sphärischen Mittelpuncte der sechs Kanten \(AB\) und \(CD\), \(AC\) und \(DB\), \(AD\) und \(BC\) resp. mit \(X\) und \(X'\), \(Y\) und \(Y'\), \(Z\) und \(Z'\) (vergl. wieder \Go{or-fig-MB2_653.45}{Fig. 45}). Da in Bezug auf die binäre Axe der Gleichung \Go{or-eq-2434-II}{(II)} die Puncte \(A\) und \(B\), \NFolio{MB2}{657}sowie \(C\) und \(D\) symmetrisch liegen, so trifft die Axe die Kugelfläche in \(X\) und \(X'\), welche daher zwei Gegenpuncte sind; und auf gleiche Weise ergeben sich auch \(Y\) und \(Y'\), sowie \(Z\) und \(Z'\) als Gegenpuncte. Da ferner nach \Go{or-NII-s74}{§. 74} aus \(X\) als Ausgangspunct bloss die fünf Puncte \(Y\), \(Z\), \(X'\), \(Y'\), \(Z'\) erzeugt werden, so sind, ebenso wie \(XX'\), auch \(YY'\) und \(ZZ'\) binäre Axen, und ausser ihnen keine anderen; was auch noch daraus leicht hervorgeht, dass durch jede der vier ternären Axen aus jeder der drei binären Axen immer nur die beiden anderen der letzteren erzeugt werden.

\emph{Uebrigens schneiden sich die drei binären Axen in \(O\) unter rechten Winkeln.} Wenn man nämlich die Puncte \(X\), \(Y\), \(\ldots\) in \Go{or-eq-2434-I}{(I)} und \Go{or-eq-2434-II}{(II)} noch hinzufügt, so werden diese Gleichungen:
\[\EqKey{or-eq-2448-ISS}\begin{aligned} & ABCDXYZX'Y'Z' \\ ={} & ACDBYZXY'Z'X', \end{aligned} \tag{I**}\]
\[\EqKey{or-eq-2448-IISS}\begin{aligned} & ABCDXX'YY'ZZ' \\ ={} & BADCXX'Y'YZ'Z. \end{aligned} \tag{II**}\]
Weil nun \(X\) der Schwerpunct von \(A\) und \(B\), \(X'\) der von \(C\) und \(D\) ist, so ist der Schwerpunct von \(A\), \(B\), \(C\), \(D\) zugleich der Schwerpunct von \(X\) und \(X'\); mithin wird \(XX'\) in \(O\), und ebenso \(YY'\) und \(ZZ'\) in \(O\) halbirt. Daher kann man auch den Gleichungen \Go{or-eq-2448-ISS}{(I**)} und \Go{or-eq-2448-IISS}{(II**)} auf beiden Seiten \(O\) vorsetzen. Alsdann ist nach \Go{or-eq-2448-IISS}{(II**)}
\[XOY=XOY',\]
folglich jeder dieser zwei Winkel gleich \(90^{\circ}\), also auch
\[XX'^{\wedge}YY'=90^{\circ},\]
und ebenso
\[XX'^{\wedge}ZZ'=90^{\circ}.\]
Nach \Go{or-eq-2448-ISS}{(I**)} aber ist
\[YY'^{\wedge}ZZ'=ZZ'^{\wedge}XX'=90^{\circ},\]
womit die obige Behauptung erwiesen.

\SecKey{NII-s76}§. 76. \Sp{Folgerungen}: \emph{a}) Die zwölf Puncte \(a\), \(b\), \(\ldots\) \(m\) liegen zufolge der Gleichungen \Go{or-eq-2439-IS}{(I*)} und \Go{or-eq-2439-IIS}{(II*)} in Bezug auf die ternäre Axe \(OA\) und in Bezug auf die binäre Axe \(OX\) symmetrisch. Nach \Go{or-NII-s39}{§. 39} haben sie daher auch gegen jede der drei übrigen ternären und gegen jede der zwei übrigen binären Axen eine symmetrische Lage, und es muss möglich sein, die Gleichungen, welche diese Lage ausdrücken, auf ähnliche Art, wie dies bereits früher gezeigt worden, aus den Gleichungen \Go{or-eq-2439-IS}{(I*)} und \Go{or-eq-2439-IIS}{(II*)} abzuleiten. \NFolio{MB2}{658}So folgt z. B. aus den Gleichungen
\[\text{(I)}\quad \begin{aligned} & ABCD \\ ={} & ACDB \end{aligned} \text{ und } \text{(II)}\quad \begin{aligned} & ABCD \\ ={} & BADC \end{aligned}\]
für die ternäre Axe \(OA\) und die binäre Axe \(OX\) sofort
\[\begin{aligned} & ACDB \\ ={} & BADC \end{aligned} \text{ oder } \begin{aligned} & ABCD \\ ={} & BCAD \end{aligned}\]
d. i. die Gleichung für die ternäre Axe \(OD\) durch den Mittelpunct des Dreiecks \(ABC\).

\emph{Das durch die ternäre Axe \(OA\) und die binäre Axe \(OX\) bei einem Dreieck als Grundvieleck aus einem beliebigen Puncte der Kugelfläche abgeleitete Punctsystem \(T_1\) umfasst demnach zwölf Puncte, welche gegen vier ternäre und drei binäre Axen symmetrisch liegen.}

\emph{b}) Das System derselben zwölf Puncte \(a\), \(b\), \(\ldots\) \(m\) muss wieder erhalten werden, wenn man die Ausgangsbasen \(OA\) und \(OX\) beibehält, statt \(a\) aber irgend einen der elf aus \(a\) abgeleiteten Puncte, es sei \(h\), zum Ausgangspuncte wählt. Denn wie man aus \Go{or-eq-2439-IS}{(I*)} und \Go{or-eq-2439-IIS}{(II*)} ersieht, werden aus \(h\) durch \(OA\) und \(OX\) abwechselnd die Puncte \(i\), \(g\); \(e\), \(c\); \(f\), \(d\), \(a\), \(b\); \(k\), \(m\); \(l\) erzeugt.

\emph{c}) Dieselben elf Puncte, wie vorhin, entspringen aus dem Puncte \(ABC\), wenn man mit der Gleichung für die ternäre Axe \(OA\) die Gleichung für eine der übrigen drei ternären Axen, etwa für \(OB\), verbindet, wenn man also von den zwei Gleichungen
\[(\text{I}_{*})\quad \begin{aligned} & ABCD \\ ={} & ACDB, \end{aligned} \qquad (\text{II}_{*})\quad \begin{aligned} & BCDA \\ ={} & BDAC \end{aligned}\]
ausgeht. In der That erhält man aus \(ABC=a\) durch \((\text{I}_{*})\) die Puncte \(ACD=b\), \(ADB=c\); aus \(a\) durch \((\text{II}_{*})\) die Puncte \(CBD=k\), \(DBA=i\); aus \(b\) durch \((\text{II}_{*})\) die Puncte \(CDA=h\), \(DAC=f\); aus \(c\) durch \((\text{II}_{*})\) die Puncte \(CAB=e\), \(DCB=l\). Endlich entstehen aus \(l\), \(i\), \(f\) durch \((\text{I}_{*})\) die Puncte \(BDC=m\), \(BCA=g\), \(BAD=d\). Aus keinem der zwölf Puncte \(a\), \(b\), \(\ldots\), \(m\) entsteht aber durch \((\text{I}_{*})\) und \((\text{II}_{*})\) ein unter den zwölf Puncten nicht schon vorhandener.

\SecKey{NII-s77}§. 77. Sind \(OA\) und \(OA'\) zwei basische Axen von der \(n^{\text{ten}}\) und \(n'^{\text{ten}}\) Ordnung, und werden durch sie aus dem Puncte \(P\) resp. die Puncte \(Q\) und \(Q'\) erzeugt, so ist auf der Kugelfläche
\[AP=AQ,\quad P\hat{A}Q=\frac{m}{n}360^{\circ},\quad A'P=A'Q',\quad P\hat{A'}Q'=\frac{m'}{n'}360^{\circ}.\]
Sollen daher \(Q\) und \(Q'\) zusammenfallen, so müssen die Dreiecke \(AA'P\) und \(AA'Q\) einander gleich und ähnlich sein, die Winkel \NFolio{MB2}{659}\(P\hat{A}Q\) und \(P\hat{A'}Q\) müssen folglich von \(AA'\) halbirt werden, und es müssen mithin im Dreieck \(AA'P\) die Winkel
\[\hat{A}=\frac{m}{n}180^{\circ} \text{ und } \hat{A'}=\frac{m'}{n'}180^{\circ}\]
sein. Dieses aber bringt zwei Bedingungen für den Punct \(A'\) mit sich, und im Allgemeinen werden daher \(Q\) und \(Q'\) nicht coïncidiren. --- Aehnlicher Weise lässt sich zeigen, dass zwei aus einem Puncte durch eine basische Axe und eine basische Ebene oder durch zwei basische Ebenen erzeugten Puncte im Allgemeinen von einander verschieden sind.

Nun werden aus dem Puncte \(ABC\) durch jede der vier ternären Axen \(AA'\), \(\ldots\), \(DD'\) zwei Puncte und durch jede der drei binären Axen \(XX'\), \(YY'\), \(\ldots\) ein Punct, also in Summa elf Puncte erzeugt. Diese werden daher sämmtlich von einander verschieden und folglich mit den elf aus \(ABC\) in \Go{or-NII-s73}{§. 73} erzeugten Puncten identisch sein, da das aus \(ABC\) und den letzteren elf Puncten bestehende System in Bezug auf jede der vier ternären und jede der drei binären Axen symmetrisch ist. \emph{\(ABC\) ist daher mit jedem der letzteren elf Puncte in Bezug auf eine der sieben Axen in symmetrischer Lage}; und da dasselbe System von zwölf Puncten entstanden sein würde, wenn man statt von \(ABC\) von irgend einem der übrigen elf Puncte ausgegangen wäre, \emph{so müssen je zwei der zwölf Puncte von \(T_1\) überhaupt mit einem dritten Punct gegen eine der vier ternären oder für sich gegen eine der drei binären Axen eine symmetrische Lage haben.}

\SecKey{NII-s78}§. 78. Untersuchen wir jetzt die Figur, welche entsteht, wenn man \Sp{zur zweiten Ausgangsbasis} statt der binären Axe \(OX\) \Sp{eine Ebene} nimmt, und zwar diejenige, welche den Hauptkreis \(AB\) in \(X\) rechtwinklig schneidet (\Go{or-NII-s70}{§. 70}). Die Gleichung zwischen \(A\), \(\ldots\), \(D\) für diese Ebene wird sein:
\[\begin{aligned} & ABCD \\ ={} & BACD. \end{aligned}\]
Denn dass erstens diese Gleichung überhaupt Bestand hat, folgt aus demselben Grunde, der für die allgemeine Gültigkeit der Gleichung \Go{or-eq-2434-II}{(II)} in \Go{or-NII-s72}{§. 72} bemerkt wurde. Sie besteht ferner aus einem zweigliedrigen Cykel \(AB\) und zwei eingliedrigen \(C\) und \(D\); ihre Basis ist daher binär, kann aber nicht ein Punct sein, weil in diesem \(C\) und \(D\) coïncidiren müssten; auch nicht eine Gerade, indem dann \(A\), \(B\), \(C\), \(D\) in einer Ebene enthalten sein würden. Die Basis der Gleichung ist daher eine Ebene, und zwar diejenige, in Bezug auf welche \(A\) und \(B\) symmetrisch liegen, die Gleichung selbst also die \NFolio{MB2}{660}verlangte. Uebrigens ersieht man noch aus ihr, dass in dem Hauptkreise, welcher \(AB\) rechtwinklig halbirt, die Puncte \(C\) und \(D\) mit enthalten sind, und dass daher die basische Ebene auch als die Ebene des Hauptkreises \(CD\) definirt werden kann (vgl. \Go{or-fig-MB2_653.45}{Fig. 45} auf p. 653).

Die zwei Gleichungen, aus denen wir jetzt die Puncte der Figur abzuleiten haben, sind demnach:
\[\text{(I)}\quad \begin{aligned} & ABCD \\ ={} & ACDB, \end{aligned} \qquad \text{(III)}\quad \begin{aligned} & ABCD \\ ={} & BACD. \end{aligned}\]
\emph{Hierdurch erhalten wir aus dem willkürlichen Puncte \(ABC\) ein System von 24 Puncten}, wie nachstehendes Schema zeigt:
\[\begin{gathered} ABC \text{ I } ACD \text{ I } ADB; \\ ABC \text{ III } BAC; \quad ACD \text{ III } BCD; \quad ADB \text{ III } BDA; \\ BAC \text{ I } CAD \text{ I } DAB; \\ BCD \text{ I } CDB \text{ I } DBC; \\ BDA \text{ I } CBA \text{ I } DCA; \\ CAD \text{ III } CBD; \quad CDB \text{ III } CDA; \quad CBA \text{ III } CAB; \\ DAB \text{ III } DBA; \quad DBC \text{ III } DAC; \quad DCA \text{ III } DCB; \\ CBD \text{ I } DCB \text{ I } BDC; \\ CDA \text{ I } DBA \text{ I } BCA; \\ CAB \text{ I } DAC \text{ I } BAD; \\ BDC \text{ III } ADC; \quad BCA \text{ III } ACB; \quad BAD \text{ III } ABD. \end{gathered}\]
Hierin sollen die Ziffern I und III die Basen der betreffenden Gleichungen, und die Anordnung der Punctausdrücke und Basen bedeuten, dass durch die Basis aus dem vorangehenden Puncte der nächstfolgende erzeugt wird. Die Basen dieses Systems, welchem wir die Bezeichnung \(T_2\) geben wollen, sind zunächst die ternäre Axe \(OA\) und die Ebene des Hauptkreises \(CD\); auf gleiche Art aber auch die ternären Axen \(OB\), \(OC\), \(OD\) und die Ebenen der fünf übrigen Hauptkreise \(AB\), \(AC\), \(AD\), \(BC\), \(BD\). Zwischen seinen 24 Puncten müssen sich zwei Gleichungen aufstellen lassen, von denen die eine mit acht dreigliedrigen Cykeln \(OA\) zur Basis, die andere mit zwölf zweigliedrigen Cykeln die Ebene \(OCD\) zur Basis hat; und aus ihnen müssen die analogen Gleichungen für die übrigen basischen Axen und Ebenen abgeleitet werden können.

Die Ausdrücke der 24 Puncte sind alle aus den vier Elementen \(A\), \(B\), \(C\), \(D\) mit Versetzung und ohne Wiederholung zu bildenden Ternionen. Unter diesen 24 Puncten müssen sich daher auch die zwölf Puncte der vorhergehenden symmetrischen Figur \(T_1\) befinden, und die übrigen zwölf Puncte werden die mit ersteren zwölf in Bezug \NFolio{MB2}{661}auf eine der sechs basischen Ebenen symmetrisch liegenden Puncte sein. Auch wird man aus einem derselben z. B. aus \(BAC\) die elf übrigen erhalten, wenn man damit, wie in \Go{or-NII-s73}{§. 73} mit \(ABC\), die in Bezug auf die Axen \(OA\) und \(OX\) symmetrische Figur construirt.

\emph{Das symmetrische System \(T_2\) von} 24 \emph{Puncten hat daher nächst den vier ternären Axen \(OA\), \(OB\), \(\ldots\) und den sechs Ebenen \(OAB\), \(OAC\), \(\ldots\) auch noch die drei binären Axen \(OX\), \(OY\), \(\ldots\) zu Basen.}

\SecKey{NII-s79}§. 79. Die sechs Hauptkreise \(AB\), \(AC\), \(\ldots\), \(CD\) schneiden sich zu dreien in den vier Puncten \(A\), \(\ldots\), \(D\) und deren Gegenpuncten \(A'\), \(\ldots\), \(D'\) unter Winkeln von \(60^{\circ}\); zu zweien in den sphärischen Mittelpuncten \(X\), \(Y\), \(\ldots\), \(Z'\) der sechs Kanten \(AB\), \(AC\), \(\ldots\), \(BC\) unter rechten Winkeln. Sie zerlegen damit jedes der vier sphärischen Dreiecke \(ABC\), \(\ldots\), \(BCD\) in sechs Dreiecke, deren jedes die Winkel \(90^{\circ}\), \(60^{\circ}\), \(60^{\circ}\) hat, also in sechs einander gleiche und ähnliche Dreiecke, z. B. \(ABC\) in die sechs Dreiecke, welche \(D'\) zur gemeinschaftlichen Spitze und \(AX\), \(XB\), \(BZ'\), \(Z'C\), \(CY\), \(YA\) zu gegenüberliegenden Seiten haben (vergl. wieder \Go{or-fig-MB2_653.45}{Fig. 45}). Die ganze Kugelfläche also zerlegen sie in 24 solcher Dreiecke, die sich, wie man leicht sieht, durch die 24 aus \(A\), \(\ldots\), \(D\) bildbaren Ternionen charakterisiren lassen, indem man z. B. unter der Ternion \(ABC\) das Dreieck \(AXD'\) versteht, dessen Ecken der Punct \(A\), der Mittelpunct der Kante \(AB\) und der Mittelpunct der Fläche \(ABC\) sind; auf dieselbe Weise unter der Ternion \(DCA\) das Dreieck \(DX'B'\), dessen Ecken der Punct \(D\), der Mittelpunct von \(DC\) und der Mittelpunct von \(DCA\) sind; u. s. w.

\Figs{\OneFig{MB2_661.47}{47}}
\emph{Eine unmittelbare Folge hiervon ist, dass von den} 24 \emph{Puncten der} \NFolio{MB2}{662}\emph{Figur \(T_2\) in jedem der} 24 \emph{Dreiecke einer sich befindet.} Denn da der Punct \(ABC\) gegen \(A\), \(B\), \(C\) dieselbe Lage, wie der Punct \(DCA\) gegen \(D\), \(C\), \(A\) hat, so muss, wenn wir ersteren Punct der Einfachheit wegen in dem Dreiecke begriffen setzen, welches der Ternion \(ABC\) entspricht, letzterer innerhalb des der Ternion \(DCA\) entsprechenden Dreiecks enthalten sein; u. s. w.

Die \Go{or-fig-MB2_661.47}{Figur 47} (vorige Seite) stellt die Lage der 24 Puncte von \(T_2\) auf der Kugelfläche in den Flächen des tetraëdrischen Netzes in stereographischer Projection dar.

\SecKey{NII-s80}§. 80. Statt der vier Ecken des Tetraëders, durch welche wir im Vorhergehenden die aus diesem Körper entspringenden symmetrischen Figuren \(T_1\) von 12 und \(T_2\) von 24 Puncten ausdrückten, können wir auch die Mittelpuncte \(X\), \(Y\), \(\ldots\), \(Z'\) seiner sechs Kanten anwenden.

Dass dieses möglich ist, geht daraus hervor, dass das System der sechs Puncte \(X\), \(\ldots\), \(Z'\) in Bezug auf die ternäre Axe \(OA\), die binäre Axe \(OX\) und die Ebene \(OCD\) symmetrisch ist, dass daher, wenn wir die drei Gleichungen entwickeln, welche diese Symmetrieen ausdrücken, und in deren jeder alle sechs Puncte, nur in verschiedenen Folgen, auf jeder der beiden Seiten des Gleichheitszeichens enthalten sind, dass alsdann jede Zusammenstellung dreier der sechs Puncte, welche nicht in einem Hauptkreise liegen, und die Zusammenstellung der drei ihnen zufolge einer der drei Gleichungen entsprechenden Puncte --- ebenso wie bei den Gleichungen zwischen \(A\), \(\ldots\), \(D\) --- als die Ausdrücke zweier Puncte angenommen werden können, die einander in Bezug auf die der Gleichung zukommende Basis entsprechen.

Was nun zuerst die drei Gleichungen zwischen \(X\), \(\ldots\), \(Z'\) in Bezug auf die gedachten drei Basen anlangt, so ergeben sich diese unmittelbar aus den bereits bekannten Gleichungen zwischen \(A\), \(\ldots\), \(D\) für dieselben Basen (\Go{or-NII-s72}{§§. 72} und \Go{or-NII-s78}{78}).

Die Gleichung zwischen \(A\), \(\ldots\), \(D\) in Bezug auf die ternäre Axe \(OA\) war
\[\EqKey{or-eq-2466-I}\begin{aligned} & ABCD \\ ={} & ACDB. \end{aligned} \tag{I}\]
Da nun \(X\) der sphärische Mittelpunct von \(AB\), und den Puncten \(A\) und \(B\) zufolge dieser Gleichung die Puncte \(A\) und \(C\) entsprechen, so entspricht dem \(X\) der Mittelpunct von \(AC\), d. i. \(Y\); ebenso entspricht dem Mittelpuncte \(Y\) von \(AC\) der Mittelpunct von \(AD\), d. i. \(Z\), u. s. w., und wir erhalten auf solche Weise die auf die ternäre Axe \(OA\) sich beziehende Gleichung
\NFolio{MB2}{663}\[\EqKey{or-eq-2466-IS}\begin{aligned} & XYZX'Y'Z' \\ ={} & YZXY'Z'X'. \end{aligned} \tag{I*}\]
Ebenso findet sich aus
\[\EqKey{or-eq-2466-II}\begin{aligned} & ABCD \\ ={} & BADC \end{aligned} \tag{II}\]
die zwischen \(X\), \(\ldots\), \(Z'\) bestehende Gleichung für die binäre Axe \(OX\):
\[\begin{aligned} & XYZX'Y'Z' \\ ={} & XY'Z'X'YZ, \end{aligned}\]
oder cyklisch geordnet:
\[\EqKey{or-eq-2466-IIS}\begin{aligned} & XX'YY'ZZ' \\ ={} & XX'Y'YZ'Z. \end{aligned} \tag{II*}\]
Endlich ergibt sich aus der Gleichung
\[\EqKey{or-eq-2466-III}\begin{aligned} & ABCD \\ ={} & BACD \end{aligned} \tag{III}\]
die auf die basische Ebene \(OCD\) sich beziehende Gleichung
\[\begin{aligned} & XYZX'Y'Z' \\ ={} & XZ'Y'X'ZY, \end{aligned}\]
oder cyklisch geordnet:
\[\EqKey{or-eq-2466-IIIS}\begin{aligned} & XX'YZ'ZY' \\ ={} & XX'Z'YY'Z. \end{aligned} \tag{III*}\]
Nehmen wir nun \(XYZ\) als Ausdruck des Ausgangspunctes, so findet sich aus \Go{or-eq-2466-IS}{(I*)} und \Go{or-eq-2466-IIS}{(II*)} abwechselnd nachstehendes \Sp{System von zwölf Puncten}:
\[\begin{array}{lll} XYZ, & YZX, & ZXY, \\ XY'Z', & Y'Z'X, & Z'XY', \\ YZ'X', & Z'X'Y, & X'YZ', \\ Y'ZX', & ZX'Y', & X'Y'Z. \end{array}\]
Mit Anwendung von \Go{or-eq-2466-IS}{(I*)} und \Go{or-eq-2466-IIIS}{(III*)} aber erhalten wir ein \Sp{System von 24 Puncten}, indem zu den zwölf vorigen noch die zwölf neuen, mit jenen in Bezug auf die Ebene \(OCD\) symmetrisch liegenden Puncte
\[\begin{array}{lll} XZ'Y', & Z'Y'X, & Y'XZ', \\ XZY, & ZYX, & YXZ, \\ Z'YX', & YX'Z', & X'Z'Y, \\ ZY'X', & Y'X'Z, & X'ZY' \end{array}\]
hinzukommen.

Bezeichnet man der Kürze halber drei Puncte, welche durch die cyklischen Ternionen \(PQR\), \(QRP\), \(RPQ\) ausgedrückt sind, zusammengenommen durch \([PQR]\), so kann man die beiden Systeme \(T_1\) und \(T_2\) übersichtlich folgendermassen schreiben:

\NFolio{MB2}{664}\emph{Durch die Gleichungen} \Go{or-eq-2466-I}{(I)} \emph{und} \Go{or-eq-2466-II}{(II)} \emph{ergibt sich das System von zwölf Puncten:}
\[\EqKey{or-eq-2468-1S}T_1=[XYZ]\quad [XY'Z']\quad [X'YZ']\quad [X'Y'Z], \tag{1*}\]
\emph{zu denen durch die Gleichungen} \Go{or-eq-2466-I}{(I)} \emph{und} \Go{or-eq-2466-III}{(III)} \emph{noch die zwölf Puncte}
\[\EqKey{or-eq-2468-2S}[ZYX]\quad [Z'Y'X]\quad [Z'YX']\quad [ZY'X'] \tag{2*}\]
\emph{hinzukommen.}

Fasst man ferner die sechs Ternionen, die aus drei Elementen \(P\), \(Q\), \(R\) gebildet werden können, in dem Symbol \(\{PQR\}\), also z. B. die sechs Puncte \([XYZ]\) und \([ZYX]\) durch \(\{XYZ\}\) zusammen, \emph{so kann man das System \(T_2\) in folgender Weise darstellen:}
\[T_2=\{XYZ\}\quad \{XY'Z'\}\quad \{X'YZ'\}\quad \{X'Y'Z\}.\]
Die Puncte \Go{or-eq-2468-1S}{(1*)} liegen in alternirenden Octanten \(XYZ\), \(XY'Z'\), \(\ldots\) und ihre Ausdrücke haben einerlei Sinn. Die Puncte \Go{or-eq-2468-2S}{(2*)} liegen in denselben alternirenden Octanten, ihre Ausdrücke haben aber den entgegengesetzten Sinn, wie die der Puncte \Go{or-eq-2468-1S}{(1*)}.

\ShortRule
\Head{\HeadMark{NII-h2471}{XIV. Aus dem Hexaëder entspringende symmetrische Figuren}XIV. Aus dem Hexaëder entspringende symmetrische Figuren.}
\SecKey{NII-s81}§. 81. Sei jetzt wiederum (\Go{or-NII-s71}{§. 71}) \(n=3\), aber \(m=4\), also das \Sp{Grundvieleck ein sphärisches Viereck \(AB'CD'\) und jeder seiner Winkel} \(=120^{\circ}\). Dann sind \(OA\), \(OB'\), \(OC\), \(OD'\) vier ternäre Axen. Die äusseren Winkel des Vierecks, deren jeder \(=240^{\circ}\) ist, halbire man durch die Bögen \(AC'\), \(B'D\), \(CA'\), \(D'B\) und mache jeden derselben gleich \(AB'\); dann sind \(B'AC'D\), \(CB'DA'\), \(D'CA'B\), \(AD'BC'\) reguläre, dem Viereck \(AB'CD'\) gleiche Vierecke. Wie man leicht erkennt, ist daher auch \(A'BC'D\) ein solches, und es kann folglich über keiner Seite eines dieser sechs Vierecke ein ihnen gleiches beschrieben werden, das nicht schon vorhanden wäre. Die Flächen dieser sechs Vierecke, deren stereographische Projection \Go{or-fig-MB2_665.48}{Fig. 48} zeigt, machen die ganze Kugelfläche aus; die sechs gleichnamigen ebenen Vierecke aber sind Quadrate und bilden daher einen in die Kugel beschriebenen Würfel oder ein Hexaëder.

Die sechs Linien, welche die vier Puncte \(A\), \(B\), \(C\), \(D\) paarweise verbinden, sind Diagonalen der Vierecke und daher einander gleich, also \(ABCD\), wie vorhin, ein Tetraëder. Hiernach ist \(A\) der eine \NFolio{MB2}{665}Pol des kleineren Kreises \(BCD\); der andere Pol ist \(A'\), indem \(A'B\), \(A'C\), \(A'D\) Seiten der Vierecke und daher einander gleich sind. Mithin sind \(A\) und \(A'\) zwei Gegenpuncte, und aus ähnlichem Grunde sind es auch \(B\) und \(B'\), \(C\) und \(C'\), \(D\) und \(D'\). Die vorhin gedachten vier ternären Axen können wir daher auch ausdrücken durch \(AA'\), \(BB'\), \(CC'\), \(DD'\). Aus den zwei ersten derselben werden die zwei letzten, und nicht noch andere erzeugt, da das Netz der sechs Vierecke ein geschlossenes ist. Es sind dieselben vier Axen, wie im Obigen, bei den aus dem Tetraëder entspringenden Figuren.

\Figs{\OneFig{MB2_665.48}{48}}
\SecKey{NII-s82}§. 82. Weil \(AB'CD'\) das Grundvieleck ist, so haben wir jetzt die \Sp{ternäre Axe} \(OA\) und, wenn \(N\) den Mittelpunct des Bogens \(AB'\) bedeutet, die \Sp{binäre Axe} \(ON\), oder die \Sp{Ebene} des Hauptkreises, welcher \(AB'\) in \(N\) rechtwinklig schneidet, als Ausgangsbasen anzunehmen. Es sind nun zunächst die in Bezug auf dieselben zwischen den acht Puncten \(A\), \(B\), \(\ldots\), \(D'\) stattfindenden \Sp{Basengleichungen} zu entwickeln.

Da die Dreiecke \(BCD\) und \(B'C'D'\) regulär sind und eine gemeinsame Axe \(AA'\) und einerlei Sinn haben, so ist (\Go{or-NII-s22}{§. 22})
\[\EqKey{or-eq-2476-I}\begin{aligned} & ABCDA'B'C'D' \\ ={} & ACDBA'C'D'B'. \end{aligned} \tag{I}\]

Es entsprechen sich ferner in Bezug auf die binäre Axe \(ON\) je zwei Puncte, welche mit \(N\) in einem Hauptkreise liegen und darin \NFolio{MB2}{666}von \(N\) nach verschiedenen Seiten gleich weit abstehen, also \(A\) und \(B'\), sowie \(A'\) und \(B\); desgleichen auch \(C\) und \(C'\), weil diese als Gegenpuncte mit \(N\) in einem Hauptkreise liegen und ersichtlich \(NC=NC'\) ist. Ebenso entsprechen sich auch \(D\) und \(D'\), und es hat daher in Bezug auf \(ON\) die Gleichung
\[\EqKey{or-eq-2477-II}\begin{aligned} & ABCDA'B'C'D' \\ ={} & B'A'C'D'BACD \end{aligned} \tag{II}\]
statt. Wird endlich von einer Ebene die eine Seite des Quadrats rechtwinklig halbirt, so wird es auch die gegenüberliegende Seite. Mithin werden von der basischen Ebene die Seiten \(AB'\), \(CD'\), \(BA'\), \(DC'\) rechtwinklig halbirt, und es liegen daher in Bezug auf diese Ebene \(A\) und \(B'\), \(C\) und \(D'\), \(B\) und \(A'\), \(D\) und \(C'\) symmetrisch. Die Gleichung, welche dieses ausdrückt, also die Gleichung zwischen \(A\), \(\ldots\), \(D'\), welcher diese Ebene als Basis zukommt, ist:
\[\EqKey{or-eq-2477-III}\begin{aligned} & ABCDA'B'C'D' \\ ={} & B'A'D'C'BADC. \end{aligned} \tag{III}\]

\SecKey{NII-s83}§. 83. Wir wollen nun, wie zu Ende des vorigen Abschnitts, den willkürlichen Ausgangspunct und die aus ihm abzuleitenden Puncte nicht durch die acht Puncte \(A\), \(B\), \(\ldots\), \(D'\) selbst ausdrücken, sondern durch die Mittelpuncte \(X\), \(Y\), \(Z\), \(X'\), \(Y'\), \(Z'\) von \(AB\), \(AC\), \(AD\), \(CD\), \(BD\), \(BC\), welche zugleich die Mittelpuncte der sechs Quadrate \(AC'BD'\), \(AB'CD'\), \(AB'DC'\), \(CA'DB'\), \(BA'DC'\), \(BA'CD'\), also auch die Mittelpuncte der sechs Diagonalen \(C'D'\), \(B'D'\), \(B'C'\), \(A'B'\), \(A'C'\), \(A'D'\) sind. Die Möglichkeit ergibt sich, wie in \Go{or-NII-s80}{§. 80} daraus, dass diese sechs Puncte in Bezug auf die Axe \(OA\), die Axe \(ON\) und die durch \(N\) gehende basische Ebene symmetrisch liegen. In der That sind die Gleichungen, welche diese Symmetrie darstellen und somit jene Möglichkeit beweisen:
\[\EqKey{or-eq-2478-IS}\begin{aligned} & XYZX'Y'Z' \\ ={} & YZXY'Z'X', \end{aligned} \tag{I*}\]
\[\EqKey{or-eq-2478-IIS}\begin{aligned} & XYZX'Y'Z' \\ ={} & X'ZYXZ'Y', \end{aligned} \tag{II*}\]
\[\EqKey{or-eq-2478-IIIS}\begin{aligned} & XYZX'Y'Z' \\ ={} & X'YZXY'Z'. \end{aligned} \tag{III*}\]
Sie ergeben sich aus den entsprechenden Gleichungen \Go{or-eq-2476-I}{(I)}, \Go{or-eq-2477-II}{(II)}, \Go{or-eq-2477-III}{(III)} auf die schon in \Go{or-NII-s80}{§. 80} erörterte Weise.

\emph{Wird nun wiederum \(XYZ\) als Ausdruck des Ausgangspunctes angenommen, so findet man mittelst} \Go{or-eq-2478-IS}{(I*)} \emph{und} \Go{or-eq-2478-IIS}{(II*)} \emph{folgendes in Bezug \NFolio{MB2}{667}auf die ternäre Axe \(OA\) und die binäre Axe \(ON\) symmetrische System \(H_1\) von 24 Puncten:}
\[\begin{array}{r|lll} a & XYZ & YZX & ZXY \\ a\,\mathrm{II}^{*}\,b & X'ZY & ZYX' & YX'Z \\ b\,\mathrm{I}^{*}\,c & Y'XZ & XZY' & ZY'X \\ c\,\mathrm{I}^{*}\,d & Z'YX & YXZ' & XZ'Y \\ c\,\mathrm{II}^{*}\,e & Z'X'Y & X'YZ' & YZ'X' \\ d\,\mathrm{II}^{*}\,f & Y'ZX' & ZX'Y' & X'Y'Z \\ e\,\mathrm{I}^{*}\,g & Y'Z'X & Z'XY' & XY'Z' \\ g\,\mathrm{II}^{*}\,h & Z'Y'X' & Y'X'Z' & X'Z'Y'. \end{array}\quad [H_1]\]
Es folgen nämlich der zweite und dritte Punct der Zeile \(a\) aus dem ersten mittelst \Go{or-eq-2478-IS}{(I*)}. Aus diesen drei Puncten von \(a\) erhält man mittelst \Go{or-eq-2478-IIS}{(II*)} die Zeile \(b\). Durch \Go{or-eq-2478-IS}{(I*)} folgt aus \(b\) die Zeile \(c\), aus \(c\) die Zeile \(d\); aus \(c\) und \(d\) mittelst \Go{or-eq-2478-IIS}{(II*)} resp. die Zeilen \(e\) und \(f\). Von den sechs Puncten, welche sich aus \(e\) durch \Go{or-eq-2478-IS}{(I*)} ergeben, enthält \(g\) die eine Hälfte, die drei übrigen sind mit \(f\) identisch. Die aus \(f\) mittelst \Go{or-eq-2478-IS}{(I*)} folgenden sechs Puncte sind bereits in \(g\) und \(e\) vorhanden. Aus \(g\) endlich folgen mittelst \Go{or-eq-2478-IIS}{(II*)} die Puncte der Zeile \(h\), aus diesen aber mittelst \Go{or-eq-2478-IS}{(I*)} sie selbst wieder, und die Operation ist daher beendigt.

\emph{Behandelt man auf gleiche Weise die Gleichungen} \Go{or-eq-2478-IS}{(I*)} \emph{und} \Go{or-eq-2478-IIIS}{(III*)}, \emph{so erhält man folgendes in Bezug auf \(OA\) und die basische Ebene, welche \(AB'\) in \(N\) rechtwinklig halbirt, symmetrische System \(H_2\), welches gleichfalls 24 Puncte umfasst:}
\[\begin{array}{r|lll} a & XYZ & YZX & ZXY \\ a\,\mathrm{III}^{*}\,b & X'YZ & YZX' & ZX'Y \\ b\,\mathrm{I}^{*}\,c & Y'ZX & ZXY' & XY'Z \\ c\,\mathrm{I}^{*}\,d & Z'XY & XYZ' & YZ'X \\ c\,\mathrm{III}^{*}\,e & Y'ZX' & ZX'Y' & X'Y'Z \\ d\,\mathrm{III}^{*}\,f & Z'X'Y & X'YZ' & YZ'X' \\ e\,\mathrm{I}^{*}\,g & Z'XY' & XY'Z' & Y'Z'X \\ g\,\mathrm{III}^{*}\,h & Z'X'Y' & X'Y'Z' & Y'Z'X'. \end{array}\quad [H_2]\]

Wie zu Ende des \Go{or-NII-s80}{§. 80} die beiden aus dem Tetraëder hervorgehenden symmetrischen Punctsysteme, so kann man auch hier die aus dem Hexaëder entstehenden Punctsysteme \(H_1\) und \(H_2\) einfacher und übersichtlicher darstellen, indem man je drei cyklische Ternionen \(XYZ\), \(YZX\), \(ZXY\) durch das Symbol \([XYZ]\) zusammenfasst. Man erhält dann:
\NFolio{MB2}{668}\[\begin{gathered} H_1= \\{} [XYZ]\,[X'ZY]\,[Y'XZ]\,[Z'YX]\,[Z'X'Y]\,[Y'ZX']\,[Y'Z'X]\,[Z'Y'X'] \end{gathered}\]
und
\[\begin{gathered} H_2= \\{} [XYZ]\,[X'YZ]\,[Y'ZX]\,[Z'XY]\,[Z'X'Y]\,[Y'ZX']\,[Y'Z'X]\,[Z'X'Y']. \end{gathered}\]
Nimmt man die Symbole \([XYZ]\), \([X'ZY]\), \(\ldots\) als Dreiecke, so werden durch sie diejenigen acht Dreiecke bezeichnet, in welche die Kugelfläche durch die drei Hauptkreise zerlegt wird, deren Gegenpuncte \(X\) und \(X'\), \(Y\) und \(Y'\), \(Z\) und \(Z'\) sind. In jedem dieser Dreiecke liegen drei Puncte eines jeden der beiden symmetrischen Systeme.

Bei \(H_1\) haben diese acht Dreiecke einerlei Sinn; bei \(H_2\) sind je zwei in einer Seite an einander grenzende entgegengesetzten Sinnes, und daher je zwei, welche nur eine Ecke gemein haben, einerlei Sinnes.

\SecKey{NII-s84}§. 84. Um sich eine Vorstellung von der Lage der Puncte der symmetrischen Punctsysteme \(H_1\) und \(H_2\) machen zu können, erübrigt noch das \Sp{vollständige System der Basen} zu bestimmen.

Das \Sp{System \(H_1\) hat vier ternäre Axen} \(AA'\), \(BB'\), \(CC'\), \(DD'\), ausserdem aber noch binäre Axen. In Bezug auf die binäre Axe \(ON\) der Gleichung \Go{or-eq-2477-II}{(II)} liegen, wie diese Gleichung besagt, \(A\) und \(B'\), \(A'\) und \(B\) symmetrisch. Mithin verbindet \(ON\) die Mittelpuncte der Gegenkanten \(AB'\) und \(A'B\) des hexaëdrischen Netzes. In gleicher Weise wird also jede der übrigen gleichartigen binären Axen, welche aus einer derselben durch die vier ternären Axen erzeugt werden, zwei gegenüberliegende Kanten des Netzes rechtwinklig halbiren. Somit kommen dem System \(H_1\) \Sp{sechs binäre Axen} zu.

Ferner folgt aus der Verbindung der Gleichungen \Go{or-eq-2478-IS}{(I*)} und \Go{or-eq-2478-IIS}{(II*)}, und nachdem man cyklisch geordnet hat:
\[\begin{aligned} &XYX'Y'ZZ' \\ ={}&YX'Y'XZZ', \end{aligned}\]
also die Gleichung für die die Mittelpuncte der gegenüberliegenden Hexaëderflächen \(AB'DC'\) und \(A'BD'C\) verbindende Axe \(ZZ'\), deren Ordnungszahl, wie die Gleichung besagt, 4 ist. Ebenso wie \(ZZ'\), sind auch \(XX'\) und \(YY'\) \Sp{quaternäre Axen} von \(H_1\). Man kann daher folgenden Satz aussprechen:

\emph{Das durch eine ternäre Axe \(OA\) und eine binäre Axe \(ON\) bei einem Viereck als Grundfigur aus einem beliebigen Punct der Kugelfläche hervorgehende Punctsystem \(H_1\) enthält} 24 \emph{Puncte, welche gegen drei quaternäre, vier ternäre und sechs binäre Axen symmetrisch liegen.}

\SecKey{NII-s85}\NFolio{MB2}{669}§. 85. Man denke sich nun die Oberfläche der Kugel durch die sechs Hauptkreise, welche die Gegenkanten des hexaëdrischen Netzes enthalten und sich zu zweien in den Endpuncten \(X\), \(X'\), \(\ldots\), \(Z'\) der quaternären Axen schneiden, in 24 congruente Dreiecke zerlegt (vergl. \Go{or-fig-MB2_665.48}{Fig. 48} auf p. 665). Lässt man nun in einem derselben z. B. in \(XAD'\) den Punct \(XYZ\) gelegen sein, so folgt aus den \Go{or-eq-2476-I}{(I)} und \Go{or-eq-2478-IS}{(I*)}, \Go{or-eq-2477-II}{(II)} und \Go{or-eq-2478-IIS}{(II*)} vereinigenden Gleichungen
\[\begin{aligned} &ABCDA'B'C'D'XYZX'Y'Z' \\ ={}&ACDBA'C'D'B'YZXY'Z'X', \\ &ABCDA'B'C'D'XYZX'Y'Z' \\ ={}&B'A'C'D'BACDX'ZYXZ'Y', \end{aligned}\]
dass die Puncte
\[\begin{array}{lcccclll}{} [XYZ] & \text{resp.} & \text{in} & \text{den} & \text{Dreiecken} & XAD', & YAB', & ZAC', \\ {[X'ZY]} & \text{-} & \text{-} & \text{-} & \text{-} & X'B'D, & ZB'A, & YB'C, \\ {[Y'XZ]} & \text{-} & \text{-} & \text{-} & \text{-} & Y'C'B, & XC'A, & ZC'D, \\ {[Z'YX]} & \text{-} & \text{-} & \text{-} & \text{-} & Z'D'C, & YD'A, & XD'B, \\ {[Z'X'Y]} & \text{-} & \text{-} & \text{-} & \text{-} & Z'CA', & X'CB', & YCD', \\ {[Y'ZX']} & \text{-} & \text{-} & \text{-} & \text{-} & Y'DC', & ZDB', & X'DA', \\ {[Y'Z'X]} & \text{-} & \text{-} & \text{-} & \text{-} & Z'BD', & XBC', & Y'BA'\Sic{155}, \\ {[Z'Y'X']} & \text{-} & \text{-} & \text{-} & \text{-} & Y'A'D, & X'A'C, & Z'A'B\Sic{156} \end{array}\]
gelegen sind.

\Figs{\OneFig{MB2_669.49}{49}}
\emph{Es befinden sich somit in jeder der Flächen des Hexaëders vier Puncte von \(H_1\), welche darin zufolge der drei quaternären Axen, die} \NFolio{MB2}{670}\emph{die Mittelpuncte gegenüberliegender Hexaëderflächen verbinden, mit denselben concentrische Quadrate bilden.} \Go{or-fig-MB2_669.49}{Fig. 49} veranschaulicht in stereographischer Projection die Anordnung der Puncte von \(H_1\) auf der Kugelfläche.

\SecKey{NII-s86}§. 86. Das \Sp{System} \(H_2\) ging hervor durch die ternäre Axe \(AA'\) und die basische Ebene, welche \(AB'\) und damit auch die drei mit \(AB'\) parallelen Hexaëderkanten \(CD'\), \(BA'\), \(DC'\) rechtwinklig halbirt und mit \(YZ'Y'Z\) bezeichnet werden kann. Mit \(AA'\) sind auch (\Go{or-NII-s81}{§. 81}) \(BB'\), \(CC'\), \(DD'\) \Sp{ternäre Axen} von \(H_2\). Durch \(AA'\) werden nun aus der gegebenen basischen Ebene noch zwei andere derselben Art, nämlich \(ZX'Z'X\) und \(XY'X'Y\), erzeugt, und aus jeder dieser drei basischen Ebenen durch eine jede der vier ternären Axen immer wieder dieselben.

Stellt man nun mit der Gleichung
\[\EqKey{or-eq-2491-IIIS}\begin{aligned} &XYZX'Y'Z' \\ ={}&X'YZXY'Z', \end{aligned}\tag{III*}\]
welche die Ebene \(YZ'Y'Z\) zur Basis hat, die Gleichung
\[\EqKey{or-eq-2491-IIISS}\begin{aligned} &XYZX'Y'Z' \\ ={}&XYZ'X'Y'Z \end{aligned}\tag{III**}\]
zusammen, deren Basis die Ebene \(XY'X'Y\) ist, so folgt daraus unmittelbar die neue Gleichung
\[\begin{aligned} &X'YZXY'Z' \\ ={}&XYZ'X'Y'Z \end{aligned}\]
oder, cyklisch geordnet,
\[\EqKey{or-eq-2491-IVS}\begin{aligned} &XX'YY'ZZ' \\ ={}&X'XYY'Z'Z, \end{aligned}\tag{IV*}\]
aus welcher hervorgeht, dass die Gerade \(YY'\), in der sich die basischen Ebenen von \Go{or-eq-2491-IIIS}{(III*)} und \Go{or-eq-2491-IIISS}{(III**)} schneiden, eine binäre Axe des Systems \(H_2\) ist. Aus ähnlichen Gründen sind auch \(ZZ'\) und \(XX'\) \Sp{binäre Axen} desselben, so dass \(H_2\) deren im Ganzen drei besitzt.

Endlich folgt noch aus \Go{or-eq-2491-IVS}{(IV*)} und der Gleichung
\[\begin{aligned} &XYZX'Y'Z' \\ ={}&XY'ZX'YZ' \end{aligned}\tag{III***}\]
für die basische Ebene \(ZX'Z'X\) die Gleichung
\[\begin{aligned} &XX'YY'ZZ' \\ ={}&X'XY'YZ'Z, \end{aligned}\tag{V*}\] \NFolio{MB2}{671}woraus sich ergibt, dass der gemeinsame Schnittpunct \(O\) der binären Axen \(XX'\), \(YY'\), \(ZZ'\) ein \Sp{basischer Punct} des Systems \(H_2\) ist. Das letztere lässt sich auch sofort an den in \Go{or-NII-s83}{§. 83} gegebenen Ausdrücken der Puncte von \(H_2\) erkennen, indem \(H_2\) von jedem Puncte auch seinen Gegenpunct enthält, nämlich mit \([XYZ]\) seinen Gegenpunct \([X'Y'Z']\), mit \([X'YZ]\) dessen Gegenpunct \([XY'Z']\), u. s. f. Das Gesagte können wir in den Satz zusammenfassen:

\emph{Durch eine ternäre Axe und eine basische Ebene geht, wenn das Grundvieleck ein Viereck ist, aus einem willkürlichen Puncte der Kugelfläche ein System \(H_2\) von} 24 \emph{Puncten hervor, welches gegen vier ternäre Axen, drei binäre Axen, drei basische Ebenen und einen basischen Punct symmetrisch gelegen ist.}

\SecKey{NII-s87}§. 87. Die Hauptkreise, in welchen die drei basischen Ebenen die Kugelfläche schneiden, zerlegen das Hexaëdernetz in 24 congruente Quadrate, von denen ein jedes eine Ecke des Hexaëders und einen der Puncte \(X\), \(Y\), \(\ldots\), \(Z'\) als gegenüberliegende Ecken hat. Durch Angabe der diese Puncte verbindenden Diagonale ist jedes der Quadrate unzweideutig bezeichnet, und man kann, wenn man beispielsweise den Punct \(XYZ\) in dem Quadrat \(XA\) gelegen sein lässt, durch ein ähnliches Verfahren, wie in \Go{or-NII-s85}{§. 85}, die Lage der übrigen Puncte des Systems aus den die Gleichungen \Go{or-eq-2476-I}{(I)} und \Go{or-eq-2478-IS}{(I*)}, \Go{or-eq-2477-III}{(III)} und \Go{or-eq-2491-IIIS}{(III*)} verbindenden Relationen
\[\begin{aligned} &ABCDA'B'C'D'XYZX'Y'Z' \\ ={}&ACDBA'C'D'B'YZXY'Z'X', \\ &ABCDA'B'C'D'XYZX'Y'Z' \\ ={}&B'A'D'C'BADCX'YZXY'Z' \end{aligned}\]
ermitteln. Es liegen nämlich die Puncte
\[\begin{array}{lcccclll}{} [XYZ] & \text{resp.} & \text{in} & \text{den} & \text{Quadraten} & XA, & YA, & ZA, \\ {[X'YZ]} & \text{-} & \text{-} & \text{-} & \text{-} & X'B', & YB', & ZB', \\ {[Y'ZX]} & \text{-} & \text{-} & \text{-} & \text{-} & Y'C', & ZC', & XC', \\ {[Z'XY]} & \text{-} & \text{-} & \text{-} & \text{-} & Z'D', & XD', & YD', \\ {[Y'ZX']} & \text{-} & \text{-} & \text{-} & \text{-} & Y'D, & ZD, & X'D, \\ {[Z'X'Y]} & \text{-} & \text{-} & \text{-} & \text{-} & Z'C, & X'C, & YC, \\ {[Z'XY']} & \text{-} & \text{-} & \text{-} & \text{-} & Z'B, & XB, & Y'B, \\ {[Z'X'Y']} & \text{-} & \text{-} & \text{-} & \text{-} & Z'A', & X'A', & Y'A'. \end{array}\]
\emph{In jedem der 24 Quadrate befindet sich mithin ein Punct von \(H_2\), in jeder der Hexaëderflächen demnach vier Puncte, welche darin wegen der drei rechtwinklig auf einander stehenden basischen Ebenen} \NFolio{MB2}{672}\emph{im Allgemeinen ein Rechteck bilden}, --- kein Quadrat, weil nach \Go{or-NII-s86}{§. 86} die Geraden \(XX'\), \(YY'\), \(ZZ'\), welche durch die Mittelpuncte der Rechtecke hindurchgehen, im Allgemeinen Axen der zweiten Ordnung sind. Die \Go{or-fig-MB2_672.50}{Figur 50} zeigt dieses Punctsystem \(H_2\) in stereographischer Projection.

\Figs{\OneFig{MB2_672.50}{50}}
\ShortRule
\Head{\HeadMark{NII-h2497}{XV. Aus dem Oktaëder entspringende symmetrische Figuren}XV. Aus dem Oktaëder entspringende symmetrische Figuren.}
\SecKey{NII-s88}§. 88. Für den dritten der in \Go{or-NII-s71}{§. 71} unterschiedenen fünf Fälle ist \(m=3\) und \(n=4\), also das \Sp{Grundvieleck ein Dreieck \(XYZ\) und jeder seiner Winkel} \(=90^{\circ}\). Mithin ist auch jede seiner Seiten gleich \(90^{\circ}\), und die drei Axen \(OX\), \(OY\), \(OZ\) stehen zu zweien auf einander senkrecht und sind identisch mit den in den vorhergehenden beiden Abschnitten betrachteten Axen \(XX'\), \(YY'\), \(ZZ'\), wenn man mit \(X'\), \(Y'\), \(Z'\) die Gegenpuncte von \(X\), \(Y\), \(Z\) bezeichnet. Es sind dann auch \(XY'Z\), \(XY'Z'\), \(XYZ'\), \(X'YZ\), \(X'Y'Z\), \(X'Y'Z'\), \(X'YZ'\) rechtwinklige und rechtseitige Dreiecke, und da die Flächen \NFolio{MB2}{673}dieser Dreiecke die ganze Kugelfläche ausmachen, so ist die Netzconstruction vollendet (vergl. \Go{or-fig-MB2_665.48}{Fig. 48} auf p. 665). Die Sehnen der Seiten dieser acht sphärischen Dreiecke sind die zwölf Kanten eines regulären Oktaëders.

Wir haben somit ein \Sp{System von drei quaternären Axen} \(XX'\), \(YY'\), \(ZZ'\) erhalten, von denen jede aus einer der beiden anderen durch die dritte erzeugt wird. Für die Axe \(XX'\) ist die Gleichung zwischen den sechs Puncten \(X\), \(Y\), \(\ldots\) \(Z'\)
\[\begin{aligned} &XX'YZY'Z' \\ ={}&XX'ZY'Z'Y \end{aligned}\]
oder
\[\EqKey{or-eq-2499-IS}\begin{aligned} &XYZX'Y'Z' \\ ={}&XZY'X'Z'Y. \end{aligned}\tag{I*}\]

Als \Sp{binäre Basis}, welche die Seite \(XY\) des Grundvielecks rechtwinklig halbirt, nehmen wir zuerst eine \Sp{Gerade}, die Halbirungslinie des Winkels \(XOY\). Weil in Bezug auf diese Gerade \(X\) und \(Y\), \(X'\) und \(Y'\), \(Z\) und \(Z'\) ersichtlich symmetrisch liegen, so ist die Gleichung für diese binäre Axe
\[\begin{aligned} &XYZZ'X'Y' \\ ={}&YXZ'ZY'X' \end{aligned}\]
oder
\[\EqKey{or-eq-2500-IIS}\begin{aligned} &XYZX'Y'Z' \\ ={}&YXZ'Y'X'Z. \end{aligned}\tag{II*}\]

\SecKey{NII-s89}§. 89. \emph{Bezeichnet nun wiederum \(XYZ\) einen beliebigen Punct der Kugelfläche, so wird aus diesem durch die Gleichungen} \Go{or-eq-2499-IS}{(I*)} \emph{und} \Go{or-eq-2500-IIS}{(II*)} \emph{folgendes symmetrische System von Puncten, das mit \(O_1\) bezeichnet werden mag, erzeugt:}
\[\begin{array}{r|llll} a & XYZ & XZY' & XY'Z' & XZ'Y \\ a\,\mathrm{II}^{*}\,b & YXZ' & YZ'X' & YX'Z & YZX \\ b\,\mathrm{I}^{*}\,c & ZXY & ZYX' & ZX'Y' & ZY'X \\ c\,\mathrm{I}^{*}\,d & Y'XZ & Y'ZX' & Y'X'Z' & Y'Z'X \\ d\,\mathrm{I}^{*}\,e & Z'XY' & Z'Y'X' & Z'X'Y & Z'YX \\ d\,\mathrm{II}^{*}\,f & X'YZ' & X'Z'Y' & X'Y'Z & X'ZY. \end{array}\quad [O_1]\]
Es ergeben sich nämlich aus \(XYZ\) durch \Go{or-eq-2499-IS}{(I*)} die vier Puncte der Zeile \(a\); aus dieser entsteht mittelst \Go{or-eq-2500-IIS}{(II*)}, welche Gleichung nur binäre Cykeln hat, die Zeile \(b\) und hieraus durch \Go{or-eq-2499-IS}{(I*)} der Reihe nach die Zeilen \(c\), \(d\), \(e\), von welchen die letzte durch \Go{or-eq-2499-IS}{(I*)} wieder in \(b\), durch \Go{or-eq-2500-IIS}{(II*)} in \(c\) verwandelt wird. Demnach geht auch \(c\) durch \NFolio{MB2}{674}\Go{or-eq-2500-IIS}{(II*)} in \(e\) über, und man erhält nur neue Puncte, nämlich die der Zeile \(f\), wenn man auf \(d\) die Gleichung \Go{or-eq-2500-IIS}{(II*)} anwendet. Da schliesslich die Puncte der Zeile \(f\) vermöge der Gleichung \Go{or-eq-2499-IS}{(I*)} cyklisch in einander übergehen, so ist die Operation beendet.

Diese 24 Puncte von \(O_1\) lassen sich nun zu je dreien so zusammenstellen, dass deren Bezeichnungen cyklisch geordnete Ternionen der Buchstaben \(X\), \(Y\), \(\ldots\), \(Z'\) sind. Ist nämlich \(XYZ\) ein Punct von \(O_1\), so gehören demselben System auch die Puncte \(YZX\) und \(ZXY\) an. Man kann dann mit Anwendung der symbolischen Bezeichnungen des \Go{or-NII-s80}{§. 80} das System \(O_1\) auf folgende Weise darstellen:
\[\begin{gathered} O_1= \\{} [XYZ]\,[X'ZY]\,[Y'XZ]\,[Z'YX]\,[Z'X'Y]\,[Y'ZX']\,[Y'Z'X]\,[Z'Y'X']. \end{gathered}\]
Da nun die in diesem Abschnitt mit \(X\), \(Y\), \(\ldots\), \(Z'\) bezeichneten Puncte der Kugelfläche dieselben sind, welche auch bei den symmetrischen Figuren des vorigen Abschnitts in Betracht kamen, so ergibt eine Vergleichung der Punctausdrücke von \(O_1\) mit denen von \(H_1\), \emph{dass das aus dem Hexaëder entspringende System \(H_1\) mit dem aus dem Oktaëder entspringenden System \(O_1\) identisch ist.}

Die Identität der Systeme \(O_1\) und \(H_1\) lässt sich auch auf folgende Art nachweisen.

Wie bereits in \Go{or-NII-s84}{§. 84} gezeigt worden ist, ergibt sich aus den Gleichungen
\[\begin{aligned} &XYZX'Y'Z' \\ ={}&YZXY'Z'X' \end{aligned}\tag{I*}\]
und
\[\EqKey{or-eq-2504-IIS}\begin{aligned} &XYZX'Y'Z' \\ ={}&X'ZYXZ'Y', \end{aligned}\tag{II*}\]
durch welche das System \(H_1\) erzeugt wurde, die Gleichung
\[\begin{aligned} &XYX'Y'ZZ' \\ ={}&YX'Y'XZZ'. \end{aligned}\]
Diese letztere ist die Gleichung für die quaternäre Axe \(ZZ'\) des Oktaëdernetzes; und es muss aus ihr in Verbindung mit der Gleichung \Go{or-eq-2504-IIS}{(II*)} für die binäre Axe \(ON\) dasselbe System \(O_1\) entspringen, welches soeben aus den Gleichungen für die quaternäre Axe \(XX'\) und die den Winkel \(XOY\) halbirende binäre Axe abgeleitet wurde.

Die \Sp{Axen von} \(O_1\) sind also, in Bezug auf das Oktaëder charakterisirt, folgende:

1) \Sp{drei quaternäre Axen}, welche die gegenüberliegenden Ecken \(X\) und \(X'\), \(Y\) und \(Y'\), \(Z\) und \(Z'\) des Oktaëdernetzes mit einander verbinden;

\NFolio{MB2}{675}2) \Sp{vier ternäre Axen} durch die Mittelpuncte je zweier gegenüberliegender Octanten \(XYZ\) und \(X'Y'Z'\), etc.

3) \Sp{sechs binäre Axen}, nämlich die Linien durch die Mittelpuncte je zweier Gegenkanten \(YZ\) und \(Y'Z'\), etc. des Oktaëders.

\SecKey{NII-s90}§. 90. Aus den im vorigen §. gegebenen Ausdrücken der Puncte des Systems \(O_1\) ist ersichtlich, dass in jeder Oktaëderfläche drei der Puncte gelegen sind. Von der gegenseitigen Lage derselben kann man sich auf folgende Weise noch eine klarere Vorstellung bilden.

Man verbinde durch Hauptkreise die Mittelpuncte der acht Dreiecke \(XYZ\), \(X'ZY\), \(\ldots\) mit ihren Ecken. Alsdann erhält man auf der Kugelfläche ein System von sechs Hauptkreisen, welche die Seiten der Dreiecke rechtwinklig halbiren und jede der acht Oktaëderflächen in sechs rechtwinklige Dreiecke zerlegen, deren jedes eine Ecke, einen Flächenmittelpunct und einen Kantenmittelpunct des Oktaëders zu Ecken hat. Das ganze Netz auf der Kugelfläche besteht demnach jetzt aus 48 solcher Dreiecke, von denen je zwei in einer Seite an einander grenzende ungleichen Sinn haben. Zu einem beliebigen dieser 48 Dreiecke gehören also immer noch 23 andere, welche mit ihm gleichen Sinn besitzen, während die übrigen 24, unter einander gleichsinnig, mit jedem der ersteren Dreiecke ungleichen Sinnes sind.

Nun besitzt nach \Go{or-NII-s9}{§. 9} die Gleichung \Go{or-eq-2499-IS}{(I*)} und nach \Go{or-NII-s25}{§. 25}, \(d\) ebenso die Gleichung \Go{or-eq-2500-IIS}{(II*)} \(+\) als Charakteristik des Gleichheitszeichens (\Go{or-NII-s3}{§. 3}). Fügt man also diesen Gleichungen die Mittelpuncte der Oktaëderflächen und Oktaëderkanten hinzu, so ergibt sich, \emph{wenn man einen der Puncte von \(O\Sic{157}\), z. B. \(XYZ\), in einem jener 48 Dreiecke gelegen sein lässt, dass die übrigen Puncte von \(O_1\) in den 23 mit diesem Dreieck gleichsinnigen Dreiecken des Netzes liegen müssen, und zwar in der Art, dass, wenn man irgend zwei der Dreiecke zur Deckung bringt, auch die darin gelegenen Puncte von \(O_1\) auf einander zu liegen kommen.} Keine zwei der 24 Puncte von \(O_1\) liegen mithin in solchen Dreiecken, welche eine Seite gemeinschaftlich haben (vergl. \Go{or-fig-MB2_669.49}{Fig. 49} auf p. 669).

\SecKey{NII-s91}§. 91. Lassen wir jetzt die \Sp{binäre Basis} eine den Winkel \(XX'^{\wedge}YY'\) halbirende und den Quadranten \(XY\) rechtwinklig schneidende \Sp{Ebene} sein. Die Gleichung für die quaternäre Axe \(XX'\) ist, wie vorher (\Go{or-NII-s88}{§. 88}):
\[\EqKey{or-eq-2512-IS}\begin{aligned} &XYZX'Y'Z' \\ ={}&XZY'X'Z'Y. \end{aligned}\tag{I*}\] \NFolio{MB2}{676}In Bezug auf die basische Ebene liegen \(X\) und \(Y\), \(X'\) und \(Y'\) symmetrisch, während \(Z\) und \(Z'\), als in der Ebene selbst begriffene Puncte, sich selbst entsprechen. Die Gleichung für die binäre Basis ist daher jetzt:
\[\EqKey{or-eq-2512-IIIS}\begin{aligned} &XYZX'Y'Z' \\ ={}&YXZY'X'Z'. \end{aligned}\tag{III*}\]

Nach \Go{or-NII-s39}{§. 39} sind nun, wenn \(b\) und \(\beta\) zwei Basen einer symmetrischen Figur bezeichnen, und aus der einen, \(\beta\), als Element genommen, durch die andere, \(b\), die Elemente \(\beta_1\), \(\beta_2\), \(\ldots\) erzeugt werden, auch \(\beta_1\), \(\beta_2\), \(\ldots\) Basen derselben Figur, und zwar von derselben Beschaffenheit, wie \(\beta\). Mithin sind diejenigen Gebilde, welche aus der quaternären Axe \(XX'\) der Gleichung \Go{or-eq-2512-IS}{(I*)} und der den Winkel \(XOY\) rechtwinklig halbirenden und kurz mit \(\overline{XY}\) bezeichneten basischen Ebene der Gleichung \Go{or-eq-2512-IIIS}{(III*)} vermittelst dieser Gleichungen (eigentlich deren Basen) hervorgehen, gleichfalls ternäre\Sic{158} Axen bez. binäre Ebenen. Durch \Go{or-eq-2512-IIIS}{(III*)} und \Go{or-eq-2512-IS}{(I*)} erhält man aber aus \(XX'\) drei quaternäre Axen
\[XX',\quad YY',\quad ZZ',\]
und durch \Go{or-eq-2512-IS}{(I*)} und \Go{or-eq-2512-IIIS}{(III*)} aus \(\overline{XY}\) sechs basische Ebenen
\[\overline{XY},\quad \overline{XZ},\quad \overline{XY'},\quad \overline{XZ'},\quad \overline{YZ},\quad \overline{Y'Z},\]
mit denen die sich gleichfalls aus \Go{or-eq-2512-IS}{(I*)} und \Go{or-eq-2512-IIIS}{(III*)} ergebenden Ebenen
\[\overline{X'Y'},\quad \overline{X'Z'},\quad \overline{X'Y},\quad \overline{X'Z},\quad \overline{Y'Z'};\quad \overline{YZ'}\]
offenbar identisch sind.

\SecKey{NII-s92}§. 92. Ist nun \(XYZ\) ein Punct des Octanten \(XYZ\), so können in letzterem nur noch die fünf anderen aus der Permutation von \(X\), \(Y\), \(Z\) entstehenden Puncte liegen. Diese sind aber alle vorhanden. Denn es ergibt sich aus
\[\begin{array}{rrll} & XYZ & \text{ durch }\overline{XY}\text{ der Punct }YXZ, & \\ XYZ, & YXZ & \text{ durch }\overline{YZ}\text{ die Puncte }XZY, & ZXY, \\ XZY, & ZXY & \text{ durch }\overline{XY}\text{ die Puncte }YZX, & ZYX, \end{array}\]
oder aus
\[XYZ,\quad YXZ\text{ durch }\overline{ZX}\text{ die Puncte }ZYX,\quad YZX.\]
Der Inbegriff dieser sechs Puncte, welcher, wie in \Go{or-NII-s80}{§. 80}, mit \(\{XYZ\}\) bezeichnet werde, verwandelt sich durch die Gleichung \Go{or-eq-2512-IS}{(I*)} oder die quaternäre Axe \(XX'\) successive in \(\{XZY'\}\), \(\{XY'Z'\}\), \(\{XZ'Y\}\), die in den gleichnamigen Octanten liegen.

\NFolio{MB2}{677}Durch die basische Ebene \(\overline{XY'}\) geht \(\{XYZ\}\) über in \(\{Y'X'Z\}\), und dieses Symbol abermals durch \Go{or-eq-2512-IS}{(I*)} oder die quaternäre Axe \(XX'\) in \(\{Z'X'Y'\}\), \(\{YX'Z'\}\), \(\{ZX'Y\}\), so dass in jeden der acht Octanten sechs Puncte zu liegen kommen.

\emph{Damit ist aus einem Puncte durch die quaternäre Axe \(XX'\) und die basische Ebene \(\overline{XY}\) ein System \(O_2\) von 48 Puncten erzeugt worden, nämlich}
\[\begin{gathered} O_2= \\ \{XYZ\}\,\{XZY'\}\,\{XY'Z'\}\,\{XZ'Y\}\,\{Y'X'Z\}\,\{Z'X'Y'\}\,\{YX'Z'\}\,\{ZX'Y\}. \end{gathered}\]
In jedem der 48 Dreiecke, in welche die in \Go{or-NII-s90}{§. 90} charakterisirten sechs Hauptkreise das Oktaëdernetz auf der Kugel zerlegen, befindet sich, wie man aus der beigegebenen stereographischen Projection des Punctsystems \(O_2\) (vergl. \Go{or-fig-MB2_677.51}{Fig. 51}) ersieht, ein Punct desselben, indem jetzt auch diejenigen 24 jener 48 Dreiecke je einen Punct enthalten, welche mit den die Puncte von \(O_1\) umschliessenden 24 Dreiecken ungleichsinnig sind.

\Figs{\OneFig{MB2_677.51}{51}}
Benutzt man die in \Go{or-NII-s80}{§. 80} angegebene Bezeichnung durch eckige Klammern, so wird das System \(O_2\) durch folgendes Schema dargestellt:
\[\begin{gathered} O_2= \\ \begin{array}{l|l}{} [XYZ]\,[XY'Z']\,[X'YZ']\,[X'Y'Z] & [XZY]\,[XZ'Y']\,[X'Z'Y]\,[X'ZY'] \\ \hline {[X'YZ]}\,[XY'Z]\,[XYZ']\,[X'Y'Z'] & [X'ZY]\,[XZY']\,[XZ'Y]\,[X'Z'Y'] \end{array}. \end{gathered}\] \NFolio{MB2}{678}Hieraus erkennt man leicht, \emph{dass in \(O_2\) alle bisher aufgefundenen Systeme \(T_1\), \(T_2\), \(H_1=O_1\), \(H_2\) enthalten sind.} Wenn nämlich die vier Theile des Schemas, welche durch den Vertical- und den Horizontalstrich entstanden sind, und von denen jeder aus zwölf Puncten besteht, kurz auf folgende Weise bezeichnet werden:
\[\begin{array}{c|c} A & \forall \\ \hline A' & \forall' \end{array},\]
so ist nach \Go{or-NII-s80}{§§. 80}, \Go{or-NII-s83}{83}, \Go{or-NII-s89}{89}
\[\begin{gathered} A=T_1,\quad A\forall=T_2, \\ A\forall'=H_1=O_1,\quad AA'=H_2. \end{gathered}\]

\SecKey{NII-s93}§. 93. Wird statt des Punctes \(XYZ\) irgend ein anderer der 48 Puncte von \(O_2\), z. B. der Punct \(P=ZXY'\), zum Ausgangspuncte genommen, so entsteht dasselbe System \(O_2\). Bezeichnet man nämlich \(P\) mit \(XYZ\), so muss \(Z'X'Y\), als der Gegenpunct von \(ZXY'\), jetzt die Bezeichnung des Gegenpunctes von \(XYZ\), also \(X'Y'Z'\) führen. Dann kann man aber das Symbol, durch welches jeder der anderen Puncte jetzt zu bezeichnen ist, ohne Weiteres hinschreiben, indem man \(X\) mit \(Y\), \(Y\) mit \(Z'\), \(Z\) mit \(X\), \(X'\) mit \(Y'\), \(Y'\) mit \(Z\), \(Z'\) mit \(X'\) vertauscht. So kommt z. B. dem Puncte, der vorher mit \(Y'X'Z\) bezeichnet wurde, jetzt das Symbol \(ZY'X\) zu. Ist also \(XYZ\) die neue Bezeichnung von \(P\), so sind, wie man leicht bemerkt, von allen Puncten, deren frühere Symbole mit dem von \(P=ZXY'\) in einerlei Viertel (verticaler, horizontaler Hälfte) des obigen Schemas liegen, die neuen Bezeichnungen identisch mit denen, welche mit \(XYZ\) in einerlei Viertel (verticaler, horizontaler Hälfte) liegen.

Hieraus und aus dem am Schlusse des vorigen §. Bemerkten, nach welchem \(O_2\) die Systeme \(T_1\), \(T_2\), \(H_1\), \(H_2\) umfasst, folgt, dass die sämmtlichen Basen dieser Systeme auch Basen des Systems \(O_2\) sein müssen. Denn um dies nur für einen Fall zu erörtern, so verwandeln sich die Bezeichnungen der Puncte von \(A'\forall\), wenn man einem der darin enthaltenen Puncte die Bezeichnung \(XYZ\) gibt, in die Symbole von \(A\forall'\) oder \(H_1\), also in die Ausdrücke von Puncten, welche in Bezug auf vier ternäre, drei quaternäre, sechs binäre Axen und den basischen Punct \(O\) symmetrisch liegen (\Go{or-NII-s84}{§. 84}).

\SecKey{NII-s94}§. 94. \emph{Wir haben bis jetzt fünf verschiedene symmetrische Punctsysteme \(T_1\), \(T_2\), \(H_1=O_1\), \(H_2\), \(O_2\) kennen gelernt, welche mehr als eine Axe von einer höheren Ordnung als der zweiten haben.} Die \Sp{Systeme von Basen}, gegen welche diese fünf Systeme symmetrisch \NFolio{MB2}{679}liegen, sind, wenn wir sie in Bezug auf das Hexaëder mit den Flächenmittelpuncten \(X\), \(Y\), \(\ldots\), \(Z'\) charakterisiren, folgende:

1) \Sp{drei binäre Axen}, gelegt durch die Mittelpuncte der gegenüberliegenden Flächen,

2) \Sp{sechs binäre Axen}, welche die Mittelpuncte der gegenüberliegenden Kanten verbinden,

3) \Sp{vier ternäre Axen} durch die gegenüberliegenden Ecken,

4) \Sp{drei quaternäre Axen}, die mit den drei binären Axen der ersten Art zusammenfallen,

5) \Sp{drei} mit den gegenüberliegenden Flächen parallele \Sp{basische Ebenen},

6) \Sp{sechs basische Ebenen}, welche die gegenüberliegenden Kanten enthalten,

7) \Sp{ein basischer Punct}, der Mittelpunct des Hexaëders.

\noindent Insbesondere hat von den verschiedenen Systemen

\(T_1\) vier ternäre und drei binäre Axen,

\(T_2\) vier ternäre, drei binäre Axen und sechs basische Ebenen,

\(H_1=O_1\) drei quaternäre, vier ternäre, sechs binäre Axen und einen basischen Punct,

\(H_2\) vier ternäre, drei binäre Axen und drei basische Ebenen,

\(O_2\) drei quaternäre, vier ternäre, sechs binäre Axen, drei und sechs basische Ebenen und einen basischen Punct.

\ShortRule
\Head{\HeadMark{NII-h2536}{XVI. Aus dem Dodekaëder entspringende symmetrische Figuren}XVI. Aus dem Dodekaëder entspringende symmetrische Figuren.}
\SecKey{NII-s95}§. 95. Wir gehen jetzt zu dem vierten der nach \Go{or-NII-s71}{§. 71} möglichen Fälle über und lassen \(m=5\) und \(n=3\) sein, beschäftigen uns also mit den \Sp{symmetrischen Figuren, die aus einer ternären Axe mit einem Fünfeck als Grundfigur entspringen}. Sei \(OA\) die ternäre Axe und \(ABCDE\) ein reguläres sphärisches Fünfeck, von dessen Winkeln jeder \(120^{\circ}\) beträgt. Man beschreibe (vergl. \Go{or-fig-MB2_680.52}{Fig. 52} auf p. 680) auf der Kugel zwei ihm gleiche und ähnliche Fünfecke \(ABGJ'F\) und \(EAFH'K\) über den Seiten \(AB\) und \(EA\) des ersteren. Man erhält somit drei Fünfecke, welche eine gemeinschaftliche Ecke \(A\) und zu zweien eine Seite --- \(EA\), \(FA\), \(BA\) --- gemein haben. Construirt man über \NFolio{MB2}{680}den Seiten \(CD\), \(J'G\) und \(KH'\) derselben wiederum drei ihnen gleiche und ähnliche Fünfecke \(DCHF'J\), \(GJ'D'E'K'\), \(H'KG'B'C'\), so sind auch die Fünfecke \(J'FH'C'D'\), \(CBGK'H\), \(KEDJG'\) den vorigen gleich und ähnlich. Denn es ist, um dies nur für das erste zu beweisen,
\[AB=D'J'=J'F=FH'=H'C'\]
und
\[\hat{J'}=\hat{F}=\hat{H'}=120^{\circ}.\]
Hiermit bleibt von der Kugelfläche nur noch der neuneckige Raum \(B'C'D'E'K'HF'JG'\) übrig, der sich aber gleichfalls in drei den vorigen gleiche Fünfecke zerlegen lässt. Denn halbirt man die äusseren Winkel von \(240^{\circ}\) bei \(B'\) und \(E'\), und treffen sich die halbirenden Linien in \(A'\), so ist in dem Fünfeck \(A'B'C'D'E'\) jede der drei Seiten \(B'C'\), \(C'D'\), \(D'E'\) gleich \(AB\), und jeder seiner vier Winkel \(\hat{B'}\), \(\hat{C'}\), \(\hat{D'}\), \(\hat{E'}\) gleich \(120^{\circ}\). Mithin ist dieses Fünfeck den \NFolio{MB2}{681}vorigen gleich, und in ähnlicher Weise lässt sich dasselbe auch von den Fünfecken \(A'E'K'HF'\) und \(A'F'JG'B'\) beweisen.

\Figs{\OneFig{MB2_680.52}{52}}
\emph{Solchergestalt ist die Kugelfläche mit einem geschlossenen Netz von zwölf unter einander gleichen und ähnlichen regulären Fünfecken überzogen, von denen immer drei einen Eckpunct gemein haben.} Die Anzahl der Eckpuncte dieses Netzes ist 20, die Anzahl seiner Linien 30. Die 20 Puncte \(A\), \(B\), \(\ldots\), \(K\), \(A'\), \(B'\), \(\ldots\), \(K'\) sind auch zugleich die 20 Ecken eines regulären Pentagondodekaëders.

Es liegen aber die Eckpuncte des Netzes, folglich auch die Mittelpuncte seiner Kanten und die Mittelpuncte seiner Flächen einander paarweise gegenüber. Das nicht ebene Zehneck \(FABCHF'A'B'C'H'\) ist nämlich regulär, indem es nicht nur gleiche Seiten hat, sondern auch seine abwechselnd auf der einen und anderen Seite des Perimeters liegenden Winkel einander gleich sind, jeder gleich \(120^{\circ}\). Bei einem solchen Vieleck schneiden sich aber (\Go{or-NII-s15}{§. 15}) die Verbindungslinien der gegenüberliegenden Ecken \(F\) und \(F'\), \(A\) und \(A'\), \(\ldots\) in dem Mittelpuncte des Vielecks, welcher hier der Mittelpunct der Kugel ist. Es sind demnach \(F\) und \(F'\), \(A\) und \(A'\), \(B\) und \(B'\), \(C\) und \(C'\), \(H\) und \(H'\) Gegenpuncte der Kugel, was ebenso von den anderen gleich bezeichneten Puncten \(D\) und \(D'\), \(E\) und \(E'\), \(\ldots\) bewiesen werden kann.

\SecKey{NII-s96}§. 96. Sei nun ausser der \Sp{ternären Axe} \(OA\) oder \(A'A\) noch die \Sp{binäre Axe} gegeben, welche \(O\) mit dem Mittelpunct \(M\) von \(AB\), also auch mit dem Mittelpunct von \(A'B'\), verbindet. Wir wenden uns der Betrachtung des durch diese beiden Axen aus einem beliebigen Punct der Kugel entspringenden symmetrischen Punctsystems zu, das wir mit \(D_1\) bezeichnen wollen.

Man sieht nun leicht, dass sowohl in Bezug auf die ternäre Axe \(OA\), als auch in Bezug auf die binäre Axe \(OM\) die 20 Ecken des in \Go{or-NII-s95}{§. 95} construirten Netzes symmetrisch gelegen sind, oder mit anderen Worten, dass in Bezug auf die ternäre (binäre) Axe \(OA\) (\(OM\)) zu jeder gegebenen Ecke sich immer noch zwei (eine) finden lassen, welche rücksichtlich der Axe symmetrisch liegen.

Sei \(D'\) die gegebene Ecke, so kann man von \(A\) nach \(D'\) auf mehrfache Weise so gelangen, dass man nur in Kanten fortgeht, z. B. durch die Kanten \(AF\), \(FJ'\), \(J'D'\), von denen das erste Paar einen zur Rechten liegenden, das zweite Paar einen zur Linken liegenden Winkel von \(120^{\circ}\) bildet. Nun stossen in \(A\) die Kanten \(AF\), \(AB\), \(AE\) zusammen, und man kann daher, von \(A\) ausgehend, noch auf zweierlei Weise einen mit dem vorigen ganz gleich beschaffenen Kantenweg zurücklegen, nämlich einen Weg durch drei \NFolio{MB2}{682}Kanten, von denen die zwei ersten nach rechts und die zwei letzten nach links einen Winkel von \(120^{\circ}\) machen. Es sind dies die zwei Wege \(ABCH\) und \(AEKG'\), und man gelangt durch sie zu den Ecken \(H\) und \(G'\) und damit zugleich zu den Puncten, welche mit dem gegebenen \(D'\) in Bezug auf die ternäre Axe \(OA\) symmetrisch liegen. Ebenso, wie die Endpuncte \(D'\), \(H\), \(G'\) der drei Kantenwege \(AFJ'D'\), \(ABCH\), \(AEKG'\) eine symmetrisch gegen die Axe \(OA\) gelegene Ternion bilden, so thuen dies auch die ihnen vorhergehenden Puncte \(J'\), \(C\), \(K\), sowie die drei auf \(A\) nächstfolgenden \(F\), \(B\), \(E\). Die drei Dreiecke \(D'HG'\), \(J'CK\), \(FBE\) sind demnach regulär, haben \(OA\) zur gemeinschaftlichen Axe und überdies einerlei Sinn, --- letzteres darum, weil die bei dem ersten Wege \(AFJ'D'\) stattfindenden Abweichungen nach rechts und links auf gleiche Weise auch bei dem zweiten und dritten Wege beobachtet worden sind. Es ist demnach
\[\begin{aligned} &AFBEJ'CKD'HG' \\ ={}&ABEFCKJ'HG'D'. \end{aligned}\]
Diese Gleichung vervollständige man, indem man in derselben Weise für jeden der bisher noch nicht berücksichtigten Eckpuncte des Netzes die entsprechenden Puncte sucht, \emph{und es ergibt sich dann folgende Gleichung, welche die symmetrische Lage der Puncte des dodekaëdrischen Netzes in Bezug auf die ternäre Axe \(OA\) ausspricht:}
\[\EqKey{or-eq-2543-I}\begin{aligned} &ABCDEFGHJKA'B'C'D'E'F'G'H'J'K' \\ ={}&AEKH'FBDG'C'J'A'E'K'HF'B'D'GCJ. \end{aligned}\tag{I}\]

In ähnlicher Weise kann man die zwischen den 20 Puncten \(A\), \(B\), \(\ldots\), \(K'\) bestehende Gleichung für die binäre Axe \(OM\), welche den Mittelpunct von \(AB\) trifft, entwickeln. Möge z. B. derjenige Punct gefunden werden, welcher aus dem Puncte \(A'\) durch die Axe \(OM\) erzeugt wird. Man gehe von \(M\) in Kanten fort bis \(A'\), etwa auf dem Kantenwege \(MBCHF'A'\); hierbei liegen die Winkel \(MBC\), \(BCH\), \(CHF'\), \(HF'A'\) abwechselnd zur Rechten und zur Linken. Der dem \(A'\) entsprechende Punct wird daher derjenige sein, zu dem man gelangt, wenn man, wie dies immer möglich ist, von \(M\) aus in entgegengesetzter Richtung einen dem vorigen, auch in Bezug auf die Abweichungen nach rechts und links, vollkommen gleich beschaffenen Kantenweg beschreibt. Dieser Weg wird \(MAFH'C'B'\) sein, indem auch hier die Winkel \(MAF\), \(AFH'\), \(FH'C'\), \(H'C'B'\) abwechselnd zur Rechten und zur Linken liegen bleiben. Man hat hiernach:
\[\begin{aligned} &MBACFHH'F'C'A'B' \\ ={}&MABFCH'HC'F'B'A'. \end{aligned}\] \NFolio{MB2}{683}Vervollständigt man diese Gleichung, indem man zu jedem der 20 Puncte den entsprechenden sucht, so ergibt sich als Gleichung für die binäre Axe \(OM\):
\[\EqKey{or-eq-2544-II}\begin{aligned} &ABCDEFGHJKA'B'C'D'E'F'G'H'J'K' \\ ={}&BAFJ'GCEH'D'K'B'A'F'JG'C'E'HDK. \end{aligned}\tag{II}\]
\emph{Aus jeder Dodekaëderecke entsteht also sowohl durch die Basis \(OA\), als durch die Basis \(OM\) wiederum eine Dodekaëderecke, durch beide Basen in Verbindung aber vermittelst der Gleichungen} \Go{or-eq-2543-I}{(I)} \emph{und} \Go{or-eq-2544-II}{(II)} \emph{stets die übrigen 19.} Es wird also, wie \(OA\), auch jede Verbindungslinie einer Ecke des Dodekaëdernetzes mit dem Kugelmittelpunct \(O\) eine ternäre, und, wie \(OM\), jede Verbindungslinie eines Kantenmittelpuncts mit \(O\) eine binäre Axe desjenigen symmetrischen Punctsystems \(D_1\) sein, welches aus einem beliebigen Puncte der Kugel durch die Axen \(OA\) und \(OM\) erzeugt wird. Weil aber die Endpuncte des Netzes und also auch die Mittelpuncte seiner Kanten, als Gegenpuncte der Kugel, paarweise einander gegenüberliegen (\Go{or-NII-s95}{§. 95}), \emph{so wird das System \(D_1\) nur 10 ternäre und 15 binäre Axen besitzen.}

\SecKey{NII-s97}§. 97. Drückt nun, wie im Früheren, \(ABC\) einen beliebigen Punct der Kugelfläche aus, so erhält man mittelst der Gleichungen \Go{or-eq-2543-I}{(I)} und \Go{or-eq-2544-II}{(II)} des vorigen §. das symmetrische Punctsystem \(D_1\). Dasselbe lässt sich aber auch, ohne der Gleichungen \Go{or-eq-2543-I}{(I)} und \Go{or-eq-2544-II}{(II)} zu bedürfen, durch folgende Betrachtungen finden.

Als Ausgangselement nehmen wir die Figur, welche aus den Dodekaëderecken \(A\), \(B\), \(C\) und einem beliebigen vierten durch \(ABC\) zu bezeichnenden Punct der Kugelfläche gebildet wird. Ist alsdann die von den Puncten \(X\), \(Y\), \(Z\), \(XYZ\)\Fn{Die Puncte \(X\), \(Y\), \(\ldots\), \(Z'\) der \Go{or-fig-MB2_680.52}{Fig. 52} haben eine andere erst in \Go{or-NII-s108}{§. 108} zur Geltung kommende Bedeutung.} gebildete Figur eine der aus jener durch die Axen \(OA\) und \(OM\) erzeugten, so sind erstens \(X\), \(Y\), \(Z\) Dodekaëderecken, weil \(A\), \(B\), \(C\) es sind (\Go{or-NII-s96}{§. 96}). Weil ferner gegenwärtig alle Erzeugungen durch Axen geschehen, und eine durch eine Axe erzeugte Figur mit derjenigen, aus welcher sie erzeugt wird, jederzeit zur Deckung gebracht werden kann, so müssen ebenso, wie \(A\) und \(C\) die dem \(B\), auch \(X\) und \(Z\) die dem \(Y\) nächstliegenden Dodekaëderecken sein; und so, wie dem von \(A\) durch \(B\) nach \(C\) Gehenden der Hohlwinkel \(ABC\) (vergl. \Go{or-fig-MB2_680.52}{Fig. 52}) rechts liegt, so muss auch auf dem Wege von \(X\) durch \(Y\) bis \(Z\) der eben so grosse Hohlwinkel \(XYZ\) zur Rechten sich befinden. Endlich \NFolio{MB2}{684}muss \(XYZ\) ein ebenso gegen \(X\), \(Y\), \(Z\), wie \(ABC\) ein gegen \(A\), \(B\), \(C\) liegender Punct sein.

Aber auch umgekehrt wird jede Figur der Kugelfläche, welche die von \(X\), \(Y\), \(Z\), \(XYZ\) ausgesagten Eigenschaften besitzt, z. B. \(J'\), \(D'\), \(E'\), \(J'D'E'\), eine der aus \(A\), \(B\), \(C\), \(ABC\) abgeleiteten sein. Denn weil \(J'\) eine Dodekaëderecke und folglich \(OJ'\), eben so wie \(OA\), eine der ternären Axen des Systems ist, so muss es wenigstens eine Figur \(X\), \(Y\), \(Z\), \(XYZ\) geben, welche gegen \(OJ'\) dieselbe Lage hat, wie die Figur \(A\), \(B\), \(C\), \(ABC\) gegen \(OA\). Wegen der ternären Natur von \(OJ'\) gibt es aber drei solcher Figuren, nämlich
\[J',F,H',J'FH';\quad J',G,B,J'GB;\quad J',D',E',J'D'E',\]
deren jede zu dem System mit gehören, und unter welchen die vorgegebene sich befinden muss. In der That ist sie die dritte der genannten, und folglich \(J'D'E'\) einer der aus \(ABC\) erzeugten Puncte, wie bewiesen werden sollte.

Es gibt aber 60 solcher Figuren, wie \(X\), \(Y\), \(Z\), \(XYZ\), indem \(X\) jede der 20 Dodekaëderecken, und \(Y\) jede der drei Dodekaëderecken sein kann, welche der Ecke \(X\) zunächst liegen, durch \(X\) und \(Y\) aber die beiden anderen Puncte \(Z\) und \(XYZ\) unzweideutig bestimmt sind.

\emph{Das System \(D_1\), welches aus einem beliebigen Punct der Kugelfläche durch eine ternäre und eine binäre Axe bei einem Fünfeck als Grundvieleck erzeugt wird, umfasst demnach 60 Puncte der Kugelfläche, welche gegen 10 ternäre, sowie 15 binäre Axen symmetrisch liegen.}

\SecKey{NII-s98}§. 98. \emph{Die 60 Puncte des Systems können, statt durch die 20 Dodekaëderecken, auch schon durch die 12 Flächenmittelpuncte ausgedrückt werden.} Indem wir für den Augenblick die Flächen des Dodekaëdernetzes der Kürze halber nur durch eine ihrer Diagonalen ausdrücken, mögen (vergl. \Go{or-fig-MB2_680.52}{Fig. 52} auf p. 680) die Mittelpuncte der Flächen
\[EB,\quad BF,\quad EF,\quad J'H',\quad KD,\quad CG\]
resp. mit
\[P,\quad Q,\quad R,\quad S,\quad T,\quad U,\]
und die Mittelpuncte der gegenüberliegenden Fünfecke des Netzes
\[E'B',\quad B'F',\quad E'F',\quad JH,\quad K'D',\quad C'G'\]
resp. mit
\[P',\quad Q',\quad R',\quad S',\quad T',\quad U'\]
bezeichnet werden. Denken wir uns nun zu der Ausgangsfigur \(A\), \(B\), \(C\), \(ABC\) noch die Mittelpuncte \(P\), \(Q\), \(R\) der drei Fünfecke hinzugesetzt, \NFolio{MB2}{685}welche in der ersten der in der Figur genannten Ecken zusammenstossen, und zwar in der Folge, dass zuerst der Mittelpunct \(P\) gesetzt wird, welcher dem von der ersten Ecke \(A\) zur zweiten \(B\) Gehenden zur Rechten liegt, und hierauf die zur Linken liegende Ecke\Sic{159} \(Q\), dass also der Sinn des Dreiecks \(PQR\) nach links geht, so werden auch zu jeder anderen der 60 Figuren, wie \(J'\), \(D'\), \(E'\), \(J'D'E'\), die drei Flächenmittelpuncte \(T'\), \(S\), \(Q\) hinzuzufügen sein, von denen \(T'\) und \(S\) auf dem Wege von \(J'\) nach \(D'\) zunächst rechts und links sich befinden, \(Q\) aber mit \(T'\) und \(S\) die Ecke \(J'\) einschliesst.

Umgekehrt wird zu je drei Flächenmittelpuncten, wie \(T'\), \(S\), \(Q\), deren Fünfecke eine der 20 Dodekaëderecken \(J'\) gemein haben, und deren Sinn nach links geht, eine und nicht mehr als eine der 60 durch drei Dodekaëderecken bestimmten Figuren \(J'\), \(D'\), \(E'\), \(J'D'E'\) sich angeben lassen, welche in Verbindung mit \(T'\), \(S\), \(Q\) der Figur \(A\), \(B\), \(C\), \(ABC\), \(P\), \(Q\), \(R\) gleich und ähnlich ist und daher zu dem Systeme gehört. Für den ersten Punct jener Figur ist nämlich die von \(T'\), \(S\), \(Q\) eingeschlossene Dodekaëderecke \(J'\) zu nehmen; für den zweiten Punct der Endpunct \(D'\) der Dodekaëderkante, welche, von \(J'\) ausgehend, zwischen \(T'\) und \(S\) liegt. Der dritte Punct \(E'\) ist alsdann diejenige Dodekaëderecke, welche dem von \(J'\) nach \(D'\) Gehenden am nächsten rechts liegt.

Die Anzahl der aus der Figur \(P\), \(Q\), \(R\) erzeugten Figuren \(T'\), \(S\), \(Q\), u. s. w. ist folglich eben so gross, als die Anzahl der aus \(A\), \(B\), \(C\) erzeugten Figuren \(J'\), \(D'\), \(E'\) u. s. w. Da ferner der Punct \(J'D'E'\) gegen \(J'\), \(D'\), \(E'\) dieselbe Lage hat, wie \(ABC\) gegen \(A\), \(B\), \(C\), so wird ersterer Punct auch gegen \(T'\), \(S\), \(Q\) dieselbe Lage haben, wie letzterer gegen \(P\), \(Q\), \(R\), so dass, wenn wir letzteren Punct mit \(PQR\) bezeichnen, ersterer durch \(T'SQ\) auszudrücken sein wird.

Jeder der aus \(PQR\) erzeugten Puncte ist mithin, wie \(PQR\) selbst, durch die Mittelpuncte dreier Fünfecke auszudrücken, welche eine Dodekaëderecke gemein haben, und diese Mittelpuncte sind in der Ordnung zu setzen, dass das durch sie zugleich ausgedrückte Dreieck mit dem Dreieck \(PQR\) einerlei Sinn hat. Umgekehrt gehören alle auf solche Weise ausdrückbaren Puncte zu dem System der aus \(PQR\) durch die Axen \(OA\) und \(OM\) erzeugten Puncte, deren Anzahl daher, \(PQR\) selbst mitgerechnet, 60 ist.

\SecKey{NII-s99}§. 99. Das durch die Flächenmittelpuncte \(P\), \(Q\), \(\ldots\), \(U'\) ausgedrückte System \(D_1\) lässt sich endlich auch direct ableiten, wenn man die Gleichungen entwickelt, welche die symmetrische Gruppirung der Flächenmittelpuncte gegen die ternäre Axe \(OA\) und die binäre Axe \(OM\) darstellen.

\NFolio{MB2}{686}Weil der durch eine Ecke und den Mittelpunct eines regulären sphärischen Fünfecks gelegte Hauptkreis den Winkel an der Ecke und die gegenüberliegende Seite, letztere unter einem rechten Winkel, halbirt, so liegen die Puncte
\[S,\quad F,\quad A,\quad P,\quad S',\quad F',\quad A',\quad P',\]
desgleichen
\[T,\quad E,\quad A,\quad Q,\quad T',\quad E',\quad A',\quad Q'\]
und
\[U,\quad B,\quad A,\quad R,\quad U',\quad B',\quad A',\quad R'\]
in Hauptkreisen. Nächstdem sind diese drei Punctreihen einander gleich und ähnlich, indem
\[\begin{array}{l} SF=TE=UB, \\ FA=EA=BA, \\ AP=AQ=AR, \\ \hdotsfor{1} \\ \hdotsfor{1} \end{array}\]
Da nun \(F\), \(E\), \(B\) eine symmetrische Ternion rücksichtlich der Axe \(OA\) bilden, so bilden ebensolche Ternionen, und zwar von demselben Sinne, die Puncte
\[S,T,U;\quad P,Q,R;\quad S',T',U';\quad P',Q',R',\]
und wir haben daher zwischen den Mittelpuncten der 12 Fünfecke des Dodekaëdernetzes für die ternäre Basis \(OA\) die Gleichung
\[\EqKey{or-eq-2555-IS}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&QRPTUSQ'R'P'T'U'S'. \end{aligned}\tag{I*}\]

Weil ferner \(U\), \(B\), \(M\), \(A\), \(R\) in dieser Folge in einem Hauptkreise liegen, und \(MBU=MAR\), so entsprechen sich in Bezug auf die binäre Axe \(OM\) die Puncte \(U\) und \(R\), sowie \(U'\) und \(R'\), als die Gegenpuncte der ersteren. Es liegen ferner \(P\) und \(Q\), also auch \(P'\) und \(Q'\), in Bezug auf \(OM\) symmetrisch, weil \(PQ\) und \(AB\) sich rechtwinklig in \(M\) halbiren. Sodann ist
\[MAFS=MBCS',\]
weil
\[MA=MB,\quad AF=BC,\quad FS=CS',\]
und weil die Winkel
\[MAF=MBC,\quad AFS=BCS'=180^{\circ}\]
sind, und die Hohlwinkel \(MAF\) und \(MBC\) für den, welcher auf der Kugel die Wege \(MAFS\) und \(MBCS'\) zurücklegt, einerlei Lage haben. So wie sich daher in Bezug auf \(OM\) die Puncte \(A\) und \(B\) \NFolio{MB2}{687}entsprechen, so entsprechen sich in Bezug auf dieselbe Axe \(S\) und \(S'\). In gleicher Weise wird dargethan, dass auch \(T\) und \(T'\) rücksichtlich \(OM\) symmetrisch liegen. In Bezug auf die binäre Basis \(OM\) besteht also zwischen den Flächenmittelpuncten \(P\), \(Q\), \(\ldots\) \(U'\) die Gleichung
\[\EqKey{or-eq-2556-IIS}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&QPUS'T'RQ'P'U'STR'. \end{aligned}\tag{II*}\]
Wird nun, analog dem Früheren, irgend ein Punct der Kugelfläche durch \(PQR\) ausgedrückt, so erhält man mittelst der eben entwickelten Gleichungen \Go{or-eq-2555-IS}{(I*)} und \Go{or-eq-2556-IIS}{(II*)} das nachstehende System von Puncten, wobei wiederum, wie in \Go{or-NII-s80}{§. 80}, je drei cyklische Ternionen \(XYZ\), \(YZX\), \(ZXY\) zugleich durch das Symbol \([XYZ]\) ausgedrückt worden sind:
\[\begin{gathered} D_1= \\{} [PQR]\,[RQS]\,[SQT']\,[PRT]\,[QPU] \\{} [UPS']\,[US'R']\,[UR'T']\,[QUT']\,[PTS'] \\{} [P'R'Q']\,[R'S'Q']\,[S'TQ']\,[P'T'R']\,[Q'U'P'] \\{} [U'SP']\,[U'RS]\,[U'TR]\,[Q'TU']\,[P'ST']. \end{gathered}\]
Das hier in extenso hingeschriebene System der 60 Puncte ist dasselbe, welches man nach den Ergebnissen des \Go{or-NII-s98}{§. 98} sofort aus der \Go{or-fig-MB2_680.52}{Figur 52} hätte ableiten können.

Man erkennt schliesslich leicht noch folgende auf die Lage der 60 Puncte in der Kugelfläche bezüglichen Eigenschaften des Systems \(D_1\), dessen stereographische Projection die \Go{or-fig-MB2_688.53}{Fig. 53} (auf folgender Seite) darstellt:

\emph{In jedem der 20 regulären Dreiecke, in welche die Kugelfläche durch die die Flächenmittelpuncte \(P\), \(Q\), \(\ldots\), \(U'\) verbindenden Hauptkreise zerlegt wird, liegen drei der 60 Puncte von \(D_1\), welche selbst wieder ein reguläres Dreieck bilden, das mit dem sie umschliessenden Dreieck der Puncte \(P\), \(Q\), \(\ldots\), \(U'\) gleichen Sinn und gleichen Mittelpunct hat. In jede Fläche des Dodekaëdernetzes selbst aber fallen fünf Puncte von \(D_1\), welche ein reguläres mit der betreffenden Netzfläche concentrisches Fünfeck bilden. Je zwei der Flächen des Netzes können mit den fünf von jeder von ihnen eingeschlossenen Systempuncten zur Deckung gebracht werden.}

\SecKey{NII-s100}§. 100. Die binäre Axe \(OM\), welche mit der ternären Axe das in \Go{or-NII-s95}{§§. 95}--\Go{or-NII-s99}{99} betrachtete System \(D_1\) erzeugt, wollen wir jetzt durch die \Sp{basische Ebene} ersetzen, welche die Seite \(AB\) der Grundfigur rechtwinklig halbirt (vergl. wieder \Go{or-fig-MB2_680.52}{Fig. 52}), und also demjenigen symmetrischen Punctsystem \(D_2\) uns zuwenden, welches bei einem Fünfeck \NFolio{MB2}{688}als Grundfigur aus einem beliebigen Punct der Kugelfläche durch eine ternäre Axe und eine Ebene als Basen entspringt.

\Figs{\OneFig{MB2_688.53}{53}}
\emph{Zuvörderst bemerken wir, dass das im Vorigen erhaltene System \(D_1\) von 60 Puncten auch hervorgeht, wenn man die zwei ternären Axen \(OA\) und \(OB\) als Basen wählt.} Denn erstens werden, wie aus den in \Go{or-NII-s69}{§. 69} angestellten Betrachtungen hervorgeht, aus und durch \(OA\) und \(OB\) alle übrigen acht ternären Axen \(OC\), \(OD\), \(\ldots\), \(OK\), und folglich aus der Dodekaëderecke \(A\) alle übrigen 19 Ecken des Netzes und keine anderen erzeugt. Hieraus aber folgt ganz so, wie in \Go{or-NII-s97}{§. 97} gezeigt wurde, dass aus dem Puncte \(ABC\) ein System von 60 Puncten entspringt, deren Bezeichnungen mit den dortigen identisch sind.

Dieselben 60 Puncte müssen daher auch aus \(ABC\) hervorgehen, wenn man die ternäre Axe \(OA\) und die basische Ebene \(\mu\), welche \NFolio{MB2}{689}durch \(O\) geht und \(AB\) in \(M\) halbirt, als erzeugende Basen wählt, weil aus \(OA\) durch \(\mu\) die ternäre Axe \(OB\) sich ergibt. Indessen kommen zu jenen 60 Puncten noch andere Puncte hinzu. Es liegen nämlich die 20 Dodekaëderecken paarweise in Bezug auf \(\mu\) symmetrisch. Will man z. B. den Punct bestimmen, welcher der Ecke \(D'\) in Bezug auf \(\mu\) entspricht, und durchläuft man von \(M\) aus zu diesem Zwecke den Kantenweg \(MAFH'C'D'\), so entspricht diesem der Kantenweg \(MBGK'E'D'\). Da nämlich die Erzeugung durch eine Ebene geschieht, und nach \Go{or-NII-s25}{§. 25}, \(d\) zwei in Bezug auf eine Ebene symmetrisch gelegene Figuren gleich und ähnlich, aber verschiedenen Sinnes sind, so muss jedem auf dem einen Wege zur Rechten liegenden Hohlwinkel von \(120^{\circ}\) ein eben so grosser zur Linken liegender Hohlwinkel auf dem anderen Wege entsprechen. Rücksichtlich \(\mu\) liegen daher die Puncte \(F\) und \(G\), \(H'\) und \(K'\), \(C'\) und \(E'\) symmetrisch, während \(D'\) sich selbst entspricht und daher ein Punct der Ebene \(\mu\) sein muss. Bestimmt man in derselben Weise zu jeder Ecke des Netzes die entsprechende, \emph{so ergibt sich die Gleichung}
\[\EqKey{or-eq-2562-III}\begin{aligned} &ABCDEFGHJKA'B'C'D'E'F'G'H'J'K' \\ ={}&BAEDCGFKJHB'A'E'D'C'G'F'K'J'H', \end{aligned}\tag{III}\]
\emph{welche die symmetrische Gruppirung der Ecken des Dodekaëdernetzes in Bezug auf die basische Ebene \(\mu\) darstellt.}

Alle aus \(A\), \(B\), \(C\) abwechselnd durch \(OA\) und \(\mu\) erzeugten Figuren werden daher aus drei Dodekaëderecken bestehen, von denen, weil alle diese Figuren der Figur \(A\), \(B\), \(C\) gleich und ähnlich sind, die beiden äusseren Puncte zwei der mittleren nächstliegende Dodekaëderecken sind. Nur findet der Unterschied statt, dass eine Figur mit derjenigen, aus welcher sie zunächst hervorging, congruent ist oder nicht, jenachdem \(OA\) oder \(\mu\) die erzeugende Basis war.

Alle erzeugten Figuren bestehen daher aus Dodekaëderecken und sind entweder mit \(A\), \(B\), \(C\) oder mit \(C\), \(B\), \(A\) congruent. Dass aber alle aufzählbaren Figuren der einen, wie der anderen Art auch wirklich erzeugt werden, folgt aus dem Vorhandensein einer einzigen jeder Art nach dem schon in \Go{or-NII-s97}{§. 97} angewendeten Schlusse, dass das auf eine der erzeugten Basen bezogene System dem System in Bezug auf die unmittelbar gegebene Basis gleich und ähnlich ist (\Go{or-NII-s39}{§. 39}).

Nun gibt es, wie wir schon wissen, 60 Figuren der Art \(A\), \(B\), \(C\), also auch 60 Figuren von der Art \(C\), \(B\), \(A\), indem letztere aus ersteren durch Umkehrung der Buchstabenfolge hervorgehen. Das ganze aus \(A\), \(B\), \(C\) erzeugte System besteht demnach aus 120 Figuren, und auf gleiche Art wird folglich auch das aus einem beliebig \NFolio{MB2}{690}angenommenen und mit \(ABC\) bezeichneten Puncte durch die Basen \(OA\) und \(\mu\) erzeugte symmetrische Punctsystem \(D_2\) 120 Puncte enthalten. Dieses System besitzt, ebenso wie \(D_1\), die 10 Verbindungslinien gegenüberliegender Ecken des Netzes als ternäre Axen, während die 15 binären Axen von \(D_1\) jetzt durch die 15 basischen Ebenen ersetzt werden, welche die gegenüberliegenden Kanten des Netzes rechtwinklig halbiren. Wir können also folgenden Satz aussprechen:

\emph{Das System \(D_2\), welches aus einem beliebigen Puncte der Kugelfläche durch eine ternäre Axe und eine basische Ebene bei einem Fünfeck als Grundfigur erzeugt wird, umfasst 120 Puncte der Kugelfläche, welche gegen 10 ternäre Axen und 15 basische Ebenen symmetrisch gruppirt sind.}

Möge hier noch folgende Betrachtung eine Stelle finden.

Weil ein sphärisches Dreieck und sein Gegendreieck nicht congruiren, so können in dem System \(D_1\) keine zwei Puncte Gegenpuncte von einander sein; denn alle Dreiecke, welche durch die Punctausdrücke von \(D_1\) dargestellt werden, sind congruent. Dagegen muss in dem System \(D_2\) von jedem Puncte, z. B. \(ABC\), zugleich sein Gegenpunct, \(A'B'C'\), vorkommen. Denn weil das Dreieck \(A'B'C'\) nicht congruent mit \(ABC\) ist, so ist \(C'B'A'\), als die Umkehrung von \(A'B'C'\), mit \(ABC\) congruent und folglich, als Punctausdruck genommen, im System \(D_1\) von 60 Puncten mit begriffen. \(A'B'C'\), als die Umkehrung von \(C'B'A'\), muss folglich in dem System \(D_2\) der 120 Puncte enthalten sein. Das System \(D_2\) kann man daher auch betrachten als bestehend aus dem System \(D_1\) und den Gegenpuncten seiner 60 Puncte. \emph{Das System \(D_2\) kann folglich auch durch drei Basen entstanden gedacht werden, nämlich durch die ternäre Axe \(OA\), durch die binäre Axe \(OM\) (oder die ternäre Axe \(OB\)) und durch den basischen Punct \(O\), den Mittelpunct der Kugel.}

\SecKey{NII-s101}§. 101. Was im Vorhergehenden von den aus der Figur \(A\), \(B\), \(C\) und dem Puncte \(ABC\) erzeugten Figuren und Puncten gesagt worden, gilt wörtlich auch von den aus \(P\), \(Q\), \(R\) und \(PQR\) erzeugten Figuren und Puncten, weil die 12 Puncte \(P\), \(Q\), \(\ldots\), \(U'\) nicht bloss in Bezug auf \(OA\), sondern auch in Bezug auf die Ebene \(\mu\) symmetrisch liegen. Weil nämlich rücksichtlich \(\mu\) jeder Dodekaëderecke wieder eine Dodekaëderecke entspricht, so wird jedem aus fünf Dodekaëderecken gebildeten Fünfeck des Netzes ein Fünfeck derselben Art, also auch dem Mittelpuncte des ersteren der Mittelpunct des letzteren entsprechen. Daher ist es möglich, aus der Gleichung \Go{or-eq-2562-III}{(III)} des \Go{or-NII-s100}{§. 100}, welche die symmetrische Gruppirung der Ecken des \NFolio{MB2}{691}Dodekaëdernetzes gegen die Ebene \(\mu\) darstellt, sofort die Gleichung \Go{or-eq-2569-IIIS}{(III*)} abzuleiten, aus welcher sich zu jedem der Mittelpuncte \(P\), \(Q\), \(\ldots\), \(U'\) der rücksichtlich \(\mu\) ihm entsprechende ergibt, nämlich die Gleichung:
\[\EqKey{or-eq-2569-IIIS}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&PQUT'S'RP'Q'U'TSR'. \end{aligned}\tag{III*}\]
Vermittelst dieser Gleichung und der Gleichung für die ternäre Axe \(OA\) (\Go{or-NII-s99}{§. 99})
\[\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&QRPTUSQ'R'P'T'U'S' \end{aligned}\tag{I*}\]
ergeben sich dann die folgenden Ausdrücke der 120 Puncte von \(D_2\) von denen je sechs, nämlich die Puncte \([XYZ]\) und \([ZYX]\), in \NFolio{MB2}{692}derselben Weise, wie in \Go{or-NII-s80}{§. 80}, durch das Symbol \(\{XYZ\}\) zusammengefasst worden sind:
\[\begin{gathered} D_2= \\ \{PQR\}\,\{RQS\}\,\{SQT'\}\,\{PRT\}\,\{QPU\} \\ \{UPS'\}\,\{US'R'\}\,\{UR'T'\}\,\{QUT'\}\,\{PTS'\} \\ \{P'R'Q'\}\,\{Q'R'S'\}\,\{S'TQ'\}\,\{P'T'R'\}\,\{Q'U'P'\} \\ \{U'SP'\}\,\{U'RS\}\,\{U'TR\}\,\{Q'TU'\}\,\{P'ST'\}. \end{gathered}\]

\Figs{\OneFig{MB2_691.54}{54}}
Eine Darstellung des Punctsystems \(D_2\) in stereographischer Projection gibt die \Go{or-fig-MB2_691.54}{Fig. 54} (vorige Seite).

\emph{Jedes der durch die Punctausdrücke zugleich dargestellten sphärischen Dreiecke umschliesst somit sechs Puncte von \(D_2\). Die Seiten des von ihnen gebildeten Sechsecks sind, wie man leicht erkennt, abwechselnd einander gleich und die erste, dritte, fünfte sowohl, wie die zweite, vierte, sechste mit den Seiten jenes Dreiecks parallel, dessen Mittelpunct zugleich auch der Mittelpunct des Kreises ist, der durch die sechs Puncte von \(D_2\) beschrieben werden kann. In jeder Fläche des Dodekaëdernetzes aber liegen zehn Puncte von \(D_2\), deren Zehneck gegen dieselbe die gleichen Eigenschaften hat, wie das vorhin betrachtete Sechseck gegen das umschliessende Dreieck.}

\ShortRule
\Head{\HeadMark{NII-h2574}{XVII. Aus dem Ikosaëder entspringende symmetrische Figuren}XVII. Aus dem Ikosaëder entspringende symmetrische Figuren.}
\SecKey{NII-s102}§. 102. Es erübrigt noch, diejenigen Netze und Figuren zu untersuchen, für welche (\Go{or-NII-s71}{§. 71}) \(m=3\) und \(n=5\) ist, welche also bei einem \Sp{Dreieck als Grundvieleck durch eine quinäre Axe und eine binäre Axe oder eine basische Ebene} entspringen. Ein solches Netz muss mithin aus regulären Dreiecken zusammengesetzt sein, deren Winkel \(=72^{\circ}\) sind. Dreiecke dieser Art werden in dem aus regulären Fünfecken gebildeten Dodekaëdernetz (vergl. \Go{or-fig-MB2_680.52}{Fig. 52} auf p. 680) durch die Mittelpuncte je dreier in einer Ecke zusammenstossender Fünfecke, wie \(P\), \(Q\), \(R\), gebildet. Denn das Dreieck \(PQR\) ist ersichtlich gleichseitig, mithin auch gleichwinklig, und da um \(P\) herum nächst \(PQR\) noch vier andere ihm gleiche und ähnliche Dreiecke \(PRT\), \(PTS'\), \(PS'U\), \(PUQ\) liegen, so ist jeder ihrer Winkel \(=72^{\circ}\). Die Anzahl aller dieser Dreiecke ist 20, nämlich eben so gross als die Eckenzahl des Dodekaëders, weil dessen Ecken mit den Mittelpuncten \NFolio{MB2}{693}der Dreiecke identisch sind. Endlich ist das von den 20 Dreiecken gebildete Netz ein geschlossenes, da jede Seite eines jeden Dreiecks immer noch die Seite eines der jedesmal übrigen Dreiecke ist. Die 12 Puncte \(P\), \(Q\), \(\ldots\), \(U'\) liegen aber auf der Kugelfläche, wie die Ecken eines derselben eingeschriebenen regulären Ikosaëders.

\SecKey{NII-s103}§. 103. Jeder der 12 Puncte \(P\), \(Q\), \(\ldots\), \(U'\) ist der Endpunct einer quinären Axe. Da aber (\Go{or-NII-s95}{§. 95}) zu jedem derselben sich auch sein Gegenpunct unter ihnen vorfindet, so reducirt sich die Anzahl der quinären Axen auf sechs. Die symmetrische Gruppirung der Ecken des Ikosaëdernetzes um eine der quinären Axen, z. B. um \(PP'\), erkennt man daraus, dass um \(P\) herum die fünf Puncte \(Q\), \(R\), \(T\), \(S'\), \(U\), mithin um \(P'\) herum die Gegenpuncte derselben \(Q'\), \(R'\), \(T'\), \(S\), \(U'\) symmetrisch liegen, so dass in Bezug auf die \Sp{quinäre Axe} \(PP'\) die Gleichung
\[\begin{aligned} &PQRTS'UP'Q'R'T'SU' \\ ={}&PRTS'UQP'R'T'SU'Q' \end{aligned}\]
oder
\[\EqKey{or-eq-2576-I}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&PRTU'S'QP'R'T'USQ' \end{aligned}\tag{I}\]
besteht.

Der quinären Axe \(PP'\) fügen wir nun fürs Erste wiederum eine \Sp{binäre Axe} hinzu, als welche wir diejenige wählen wollen, die, durch \(O\) gehend, die Linie \(PQ\) halbirt. Da nun dieselbe identisch ist mit der binären Axe, welche \(O\) mit dem Mittelpuncte \(M\) der Dodekaëderkante \(AB\) halbirt\Sic{160} (vergl. \Go{or-fig-MB2_680.52}{Fig. 52} auf p. 680), so gilt die auf diese Axe sich beziehende Gleichung \Go{or-eq-2556-IIS}{(II*)} des \Go{or-NII-s99}{§. 99}, nämlich
\[\EqKey{or-eq-2577-II}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&QPUS'T'RQ'P'U'STR', \end{aligned}\tag{II}\]
zugleich für die binäre Axe \(OM\) des Ikosaëdernetzes.

Bedeutet nun wiederum \(PQR\) einen beliebigen Punct der Kugelfläche, so kann man aus ihm durch abwechselnde Anwendung der Gleichungen \Go{or-eq-2576-I}{(I)} und \Go{or-eq-2577-II}{(II)} ein System von Puncten entwickeln, das mit \(I_1\) bezeichnet werden mag. Bei wirklicher Ausführung der Rechnung würde man erkennen, \emph{dass dieses System \(I_1\) 60 Puncte umfasst und mit dem System \(D_1\)} (\Go{or-NII-s99}{§. 99}), \emph{welches aus dem Dodekaëdernetz hervorging, identisch ist.}

\SecKey{NII-s104}§. 104. Diese Identität der Systeme \(D_1\) und \(I_1\) lässt sich, ohne der Gleichungen \Go{or-eq-2576-I}{(I)} und \Go{or-eq-2577-II}{(II)} zu bedürfen, folgendermassen nachweisen.

\NFolio{MB2}{694}Alle abwechselnd durch die Axen \(OP\) und \(OM\) aus \(PQR\) abgeleiteten Figuren sind congruent (\Go{or-NII-s25}{§. 25}, \(d\)); sie müssen daher erstens aus drei auf der Kugelfläche einander nächstliegenden Puncten der Reihe \(P\), \(Q\), \(\ldots\), \(U'\) bestehen, und aus keinen anderen, weil aus jedem der drei Puncte \(P\), \(Q\), \(R\) durch \(OP\) und \(OM\) die jedesmal 11 übrigen erzeugt werden. Zweitens müssen wegen der Möglichkeit der Deckung alle abgeleiteten Figuren einerlei Sinn mit \(PQR\) haben. Da nun, wenn man je drei nächstliegende der 12 Puncte durch Hauptkreise mit einander verbindet, die Kugelfläche in 20 einander gleiche und ähnliche Dreiecke zerlegt wird, von denen eines \(PQR\) selbst ist, und da jedes dieser Dreiecke drei Figuren mit einerlei Sinn liefert (\(PQR\) z. B. \(PQR\), \(QRP\), \(RPQ\)), so sind in Allem 60 Figuren möglich. Sie sind aber nicht allein möglich, sondern müssen auch zur Symmetrie von \(I_1\) wirklich vorhanden sein. In der That werden aus \(PQR\) durch die Axe \(OP\) noch vier andere und nicht mehr Figuren erzeugt, deren Ausdrücke mit \(P\) beginnen, nämlich \(PRT\), \(PTS'\), \(PS'U\), \(PUQ\). Da nun durch jeden der 12 Puncte \(P\), \(Q\), \(\ldots\), \(U'\) eine quinäre Axe bestimmt wird, und das System \(I_1\) um jede dieser Axen dieselbe Lage haben muss, wie gegen die Axe \(OP\), so kann keine der Figuren fehlen, deren Ausdrücke mit einem dieser Puncte, z. B. mit \(S\), anfangen. Denn es sind diejenigen fünf, die gegen die Axe \(OS\) dieselbe Lage haben, wie die fünf mit \(P\) anfangenden gegen die Axe \(OP\).

Dieses vorausgeschickt, erhellt die Identität des Systems \(D_1\) mit dem System \(I_1\) sogleich daraus, dass nach \Go{or-NII-s98}{§. 98} jeder der Puncte des ersteren durch die Mittelpuncte dreier Fünfecke des Dodekaëdernetzes, welche eine seiner Ecken gemein haben, ausgedrückt werden kann, und zwar in solcher Aufeinanderfolge, dass der Sinn der dadurch ausgedrückten Dreiecke derselbe ist, und dass je drei jener Flächenmittelpuncte mit drei nächstliegenden Ecken des Ikosaëdernetzes identisch sind.

Dieser Identitätsbeweis lässt sich auch in analytischer Form mit Hülfe der Gleichungen \Go{or-eq-2576-I}{(I)} und \Go{or-eq-2556-IIS}{(II)}\Sic{161} des \Go{or-NII-s99}{§. 99} führen. Für das System \(D_1\) bestehen nämlich zwischen den Mittelpuncten \(P\), \(Q\), \(R\), \(\ldots\), \(U'\) der Flächen des Dodekaëdernetzes die Relationen
\[\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&QRPTUSQ'R'P'T'U'S', \end{aligned}\tag{I*}\]
\[\EqKey{or-eq-2582-IIS}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&QPUS'T'RQ'P'U'STR', \end{aligned}\tag{II*}\]
aus denen sich unmittelbar die neue Gleichung
\NFolio{MB2}{695}\[\begin{aligned} &QRPTUSQ'R'P'T'U'S' \\ ={}&QPUS'T'RQ'P'U'STR', \end{aligned}\]
oder, wenn man cyklisch ordnet,
\[\EqKey{or-eq-2582-III}\begin{aligned} &QQ'RPUT'SR'P'U'TS' \\ ={}&QQ'PUT'SRP'U'TS'R' \end{aligned}\tag{III}\]
ergibt. Diese Gleichung \Go{or-eq-2582-III}{(III)} stellt die symmetrische Lage der Ecken \(P\), \(Q\), \(\ldots\), \(U'\) des Ikosaëders gegen die quinäre Axe \(QQ'\) dar, indem \(RPUT'S\) und \(R'P'U'TS'\) zwei reguläre Fünfecke mit der gemeinsamen Axe \(QQ'\) sind. Da nun die Gleichung \Go{or-eq-2556-IIS}{(II*)} mit der Gleichung \Go{or-eq-2577-II}{(II)} des \Go{or-NII-s103}{§. 103} identisch ist, welche die symmetrische Gruppirung der Ikosaëderecken um die die Ikosaëderkante \(QP\) rechtwinklig halbirende binäre Axe \(OM\) ausdrückt, so wird sich aus \Go{or-eq-2582-III}{(III)} und \Go{or-eq-2577-II}{(II)} dasselbe System \(I_1\) ergeben, welches aus \Go{or-eq-2576-I}{(I)} und \Go{or-eq-2577-II}{(II)} in \Go{or-NII-s103}{§. 103} abgeleitet werden kann.

\emph{Das Punctsystem \(D_1=I_1\) umfasst demnach 60 Puncte der Kugel, welche in den Flächen eines Dodekaëdernetzes und desjenigen Ikosaëdernetzes, dessen Ecken die Flächenmittelpuncte des ersteren sind, so liegen, dass sie um 6 quinäre Axen, die Verbindungslinien der Mittelpuncte gegenüberliegender Flächen des Dodekaëders oder der gegenüberliegenden Ecken des Ikosaëders, ferner um 10 ternäre Axen, die Verbindungslinien der gegenüberliegenden Ecken des Dodekaëders oder der Mittelpuncte gegenüberliegender Flächen des Ikosaëders, und um 15 binäre Axen, die Verbindungslinien der Mittelpuncte gegenüberliegender Kanten des Dodekaëders oder Ikosaëders, symmetrisch gruppirt sind.}

\SecKey{NII-s105}§. 105. Ebenso, wie nach \Go{or-NII-s100}{§. 100} das System \(D_1\) aus einem beliebigen Puncte der Kugelfläche durch die zwei ternären Basen \(OA\) und \(OB\) hervorgeht, so zeigt sich auch hier, dass das System \(I_1\) auch erhalten werden kann, wenn man \(OP\) und \(OQ\), also zwei benachbarte quinäre Axen, als Ausgangsbasen wählt. Auch könnte man \(OA\) und \(OP\) zu solchen nehmen, weil durch \(OA\) aus \(OP\) die quinäre Axe \(OQ\) erzeugt wird, oder, was auf dasselbe hinauskommt, weil aus \(OA\) durch \(OP\) die Basis \(OB\) hervorgeht.

\emph{Zu Ausgangsbasen bei der Construction des Punctsystems \(D_1=I_1\) kann man aber auch drei der 15 binären Axen wählen, welche nicht in einer Ebene liegen.} Seien diese drei einander nächstliegende binäre Axen, insbesondere solche, welche die Kanten eines Ikosaëderdreiecks, z. B. \(PQR\), in den Puncten \(L\), \(M\), \(N\) halbiren. Die symmetrische Lage der Puncte \(P\), \(Q\), \(\ldots\), \(U'\) gegen diese Axen, die kurz mit \(L\), \(M\), \(N\) bezeichnet werden sollen, drücken die folgenden Gleichungen aus:
\NFolio{MB2}{696}\[\EqKey{or-eq-2585-lambda}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&QPUS'T'RQ'P'U'STR', \end{aligned}\tag{\(\lambda\)}\]
\[\EqKey{or-eq-2585-mu}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&SRQPT'U'S'R'Q'P'TU, \end{aligned}\tag{\(\mu\)}\]
\[\EqKey{or-eq-2585-nu}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&RTPS'QU'R'T'P'SQ'U. \end{aligned}\tag{\(\nu\)}\]
Diese Gleichungen lehren unmittelbar, dass aus keinem der zwölf Puncte \(P\), \(Q\), \(\ldots\), \(U'\) durch die Axen \(L\), \(M\), \(N\) ein anderer, als einer derselben zwölf Puncte, und zwar aus jedem von ihnen jeder andere derselben erzeugt wird. Z. B. erhält man von \(P\) ausgehend durch \(L\) und \(M\) abwechselnd die Reihe von Puncten \(P\), \(Q\), \(R\), \(U\), \(U'\), \(R'\), \(Q'\), \(P'\), \(S'\), \(S\), \(P\), und aus \(Q\) und \(Q'\) durch \(N\) die Puncte \(T\), bez. \(T'\). Jede aus \(PQ\) ableitbare Figur ist demnach von der Form \(XY\), wo \(X\) und \(Y\), ebenso wie \(P\) und \(Q\), zwei einander nächstliegende Eckpuncte des Ikosaëdernetzes bedeuten, und wo, wenn \(PQ\) der Mittelpunct der Kante \(PQ\) ist, auch \(XY\) den Mittelpunct der Kante \(XY\) bezeichnet. Insbesondere können aus \(PQ\) die Figuren \(PR\), \(PT\), \(PS'\), \(PU\) abgeleitet werden. Denn indem man auf \(L\), \(M\), \(N\) als Basen wiederum \(L\), \(M\), \(N\) u. s. f. in steter Wiederholung folgen lässt, ergeben sich zufolge der Gleichungen \Go{or-eq-2585-lambda}{(\(\lambda\))}, \Go{or-eq-2585-mu}{(\(\mu\))}, \Go{or-eq-2585-nu}{(\(\nu\))} aus \(PQ\) die 15 Figuren
\[\begin{gathered} PQ, QP, RS, PS', QS, RP, PR, QU, \\ RU', PU, QR, RQ, PT, QT', RT, \end{gathered}\]
worunter die vier vorhin genannten enthalten sind. Aus \(PQ\) kann man jedoch durch die Basen \(L\), \(M\), \(N\) nicht nur diese, sondern überhaupt jede Figur \(XY\) ableiten, welche durch zwei einander nächstliegende Ecken \(X\) und \(Y\) des Ikosaëdernetzes gebildet wird. Wie oben gezeigt wurde, ist es nämlich immer möglich, indem man die Basen \(L\), \(M\), \(N\) in einer gewissen Aufeinanderfolge nimmt, die kurz durch \([L,M,N]\) bezeichnet werde, von \(P\) aus zu \(X\) zu gelangen. Kommt man hierdurch von \(Q\) nicht zu \(Y\), sondern zu \(Z\), so ist, ebenso wie \(Y\), auch \(Z\) einer der Puncte von \(P\), \(Q\), \(\ldots\), \(U'\), welche \(X\) am nächsten liegen. Es wird folglich, weil ausser \(Q\) noch \(R\), \(T\), \(S'\), \(U\) dem \(P\) unmittelbar benachbart sind, die Figur \(XZY\) einer der Figuren \(PQR\), \(PQT\), \(PQS'\), \(PQU\) gleich und ähnlich und ähnlich liegend sein. Sei \(PQU\) diese Figur, so wird man nach der Natur der binären Axen, welche nicht bloss gleiche und ähnliche, sondern auch ähnlich liegende Figuren erzeugen, von \(PQU\) durch \([L,M,N]\) zu \(XZY\), also von \(PU\) durch \([L,M,N]\) zu \(XY\) kommen. Es gibt aber nach dem Obigen eine gewisse Aufeinanderfolge \NFolio{MB2}{697}von \(L\), \(M\), \(N\), --- sie werde durch \((L,M,N)\) angedeutet ---, durch die man von \(PQ\) zu \(PU\) gelangt. Mithin wird durch die aus \((L,M,N)\) und \([L,M,N]\) zusammengesetzte Aufeinanderfolge der Basen \(L\), \(M\), \(N\) aus \(PQ\) die Figur \(XY\) erzeugt werden. Bedeutet jetzt \(Z\) denjenigen unter den zwölf Puncten \(P\), \(Q\), \(\ldots\), \(U'\), der gegen \(X\) und \(Y\) dieselbe Lage hat, wie \(R\) gegen \(P\) und \(Q\), so wird durch die Folge \((L,M,N)\) \([L,M,N]\) aus \(PQR\) die Figur \(XYZ\) hervorgehen. Es gibt aber 60 solcher Figuren, wie \(XYZ\); folglich u. s. w.

\SecKey{NII-s106}§. 106. Während bei der Ableitung des Systems \(I_1\) die quinäre Axe \(OP\) und die binäre Axe \(OM\), welche die Seite \(PQ\) des Grunddreiecks \(PQR\) im Mittelpuncte trifft, erzeugende Basen waren, wollen wir jetzt die letztere ersetzen durch diejenige Ebene \(\nu\), die \(PQ\) in \(M\) rechtwinklig schneidet, und das aus diesen beiden Basen entspringende symmetrische Punctsystem \(I_2\) zu entwickeln suchen. Durch \(\nu\) wird aus \(OP\) die quinäre Axe \(OQ\), aus \(P\) und \(Q\) durch diese beiden quinären Axen die übrigen zehn Ecken \(R\), \(\ldots\), \(U'\) des Ikosaëdernetzes, und damit aus dem willkürlich gewählten Punct \(PQR\) das System \(I_1\) erzeugt (\Go{or-NII-s105}{§. 105}). Da nun \(I_1\) mit \(D_1\) identisch ist, und die Ebene \(\nu\), welche die Dodekaëderkante \(AB\) enthält, die Dodekaëderkanten \(KH'\) und \(K'H\) senkrecht halbirt, so wird nach den in \Go{or-NII-s100}{§. 100} gemachten Schlüssen das System der 60 Puncte verdoppelt, so dass noch die 60 Puncte, welche durch \(OP\) und \(OQ\) aus \(RQP\) erzeugt werden, oder, was dasselbe ist, die 60 Gegenpuncte der in \(I_1=D_1\) enthaltenen Puncte hinzukommen.

\emph{Das System \(I_2\) ist demnach mit dem System \(D_2\) identisch und umfasst 120 Puncte, welche in den Flächen eines Dodekaëdernetzes und des einbeschriebenen Ikosaëdernetzes gegen dieselben 6 quinären, 10 ternären und 15 binären Axen, wie die Puncte des Systems \(I_1=D_1\)} (\Go{or-NII-s104}{§. 104}), \emph{ausserdem aber noch gegen 15 basische Ebenen, welche die gegenüberliegenden Kanten des Dodekaëders oder Ikosaëders rechtwinklig halbiren, und gegen einen basischen Punct, den Mittelpunct der Kugelfläche, symmetrisch liegen.}

Die Identität der Systeme \(I_2\) und \(D_2\) lässt sich folgendermassen auch analytisch nachweisen. Die Ausdrücke der Puncte des Systems \(D_2\) gehen aus \(PQR\) hervor vermittelst der Gleichungen (\Go{or-NII-s101}{§. 101})
\[\EqKey{or-eq-2588-IS}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&QRPTUSQ'R'P'T'U'S', \end{aligned}\tag{I*}\]
\[\EqKey{or-eq-2588-IIIS}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&PQUT'S'RP'Q'U'TSR'. \end{aligned}\tag{III*}\] \NFolio{MB2}{698}Gibt man der Gleichung \Go{or-eq-2588-IS}{(I*)} die Form
\[\begin{aligned} &PRQSUTP'R'Q'S'U'T' \\ ={}&RQPUTSR'Q'P'U'T'S' \end{aligned}\]
und schreibt \Go{or-eq-2588-IIIS}{(III*)} um in
\[\begin{aligned} &PRQSUTP'R'Q'S'U'T' \\ ={}&PUQT'RS'P'U'Q'TR'S, \end{aligned}\]
so folgt aus diesen letzten beiden Gleichungen unmittelbar
\[\begin{aligned} &RQPUTSR'Q'P'U'T'S' \\ ={}&PUQT'RS'P'U'Q'TR'S. \end{aligned}\]
Nun kann man diese Gleichung auch schreiben:
\[\begin{aligned} &PUQT'RS'P'U'Q'TR'S \\ ={}&QT'UR'PSQ'TU'RP'S'; \end{aligned}\]
mithin geben diese beiden letzten Relationen:
\[\begin{aligned} &RQPUTSR'Q'P'U'T'S' \\ ={}&QT'UR'PSQ'TU'RP'S', \end{aligned}\]
oder, cyklisch geordnet,
\[\EqKey{or-eq-2588-IVS}\begin{aligned} &PUR'Q'TP'U'RQT'SS' \\ ={}&UR'Q'TPU'RQT'P'SS'. \end{aligned}\tag{IV*}\]
Dies ist aber die Gleichung für die quinäre Axe \(SS'\), und da \Go{or-eq-2588-IIIS}{(III*)} sich auf die Ebene \(OPQ\) bezieht, welche die Kante \(ST'\) des Ikosaëders rechtwinklig halbirt, so muss aus \(PQR\) vermittelst \Go{or-eq-2588-IVS}{(IV*)} und \Go{or-eq-2588-IIIS}{(III*)} dasselbe System \(I_2\) hervorgehen, wie durch die quinäre Axe \(OP\) und die basische Ebene \(OAB\), die die Kante \(PQ\) im Mittelpuncte senkrecht schneidet.

\SecKey{NII-s107}§. 107. \emph{Auch das System \(I_2\) kann, wie \(I_1\)} (\Go{or-NII-s105}{§. 105}), \emph{durch drei binäre Basen entwickelt werden, nämlich durch drei der 15 basischen Ebenen}, als welche wir die Ebenen \(OPQ\), \(OQR\), \(ORP\) wählen (vergl. wieder \Go{or-fig-MB2_680.52}{Fig. 52} auf p. 680), die kurz mit \(\varphi\), \(\chi\), \(\psi\) bezeichnet werden sollen. Die ebenso benannten Gleichungen
\[\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&PQUT'S'RP'Q'U'TSR', \end{aligned}\tag{\(\varphi\)}\]
\[\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&SQRPU'T'S'Q'R'P'UT, \end{aligned}\tag{\(\chi\)}\]
\[\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&PTRU'QS'P'T'R'UQ'S \end{aligned}\tag{\(\psi\)}\]
zeigen zunächst, dass die zwölf Puncte \(P\), \(Q\), \(\ldots\), \(U'\) in Bezug auf jede dieser Ebenen symmetrisch liegen. Hiernach kann aus \(P\) kein \NFolio{MB2}{699}anderer, als einer der zwölf Puncte \(P\), \(Q\), \(\ldots\), \(U'\) erzeugt werden; es geht aber auch jeder derselben aus \(P\) hervor, wie aus folgendem Schema ersichtlich ist:
\[\begin{gathered} P\chi S\varphi T'\chi U\varphi R, \\ P\chi S\psi U'\chi T\psi Q, \\ T\varphi S'\chi P', \\ T'\psi Q', \\ U'\varphi R', \end{gathered}\]
wo immer die zwischen je zwei Puncten stehende Basis bezeichnen soll, dass durch sie der ihr nächstfolgende Punct aus dem ihr nächstvorhergehenden erzeugt wird. Zu der Figur \(PQR\) gibt es nun noch neun ihr gleiche und ähnliche, jedoch nur zum Theil gleichsinnige Figuren, deren Ausdrücke mit \(P\) beginnen; sie alle lassen sich, wie folgt, aus \(PQR\) durch \(\varphi\) und \(\psi\) entwickeln:
\[\begin{gathered} PQR\psi PTR\varphi PS'U\psi PUS'\varphi PRT \\ PRT\psi PRQ\varphi PUQ\psi PS'T\varphi PTS' \\ PTS'\psi PQU\varphi PQR. \end{gathered}\]
Aber nicht nur diese, sondern überhaupt jede der Figur \(PQR\) gleiche und ähnliche, wenn auch nicht gleichsinnige Figur \(XYZ\) kann aus \(PQR\) hergeleitet werden, wo \(X\), \(Y\), \(Z\) drei der zwölf Puncte \(P\), \(Q\), \(\ldots\), \(U'\) bezeichnen. Dies folgt, wenn \(X\) mit \(P\) identisch ist, aus dem Vorhergehenden unmittelbar. Ist aber \(X\) von \(P\) verschieden, so bezeichne \([\varphi,\chi,\psi]\) die Aufeinanderfolge der Basen, durch die man nach dem Obigen von \(P\) zu \(X\) gelangt. Durch die umgekehrte Basenfolge wird man dann von \(X\) zu \(P\), also von \(XYZ\) etwa zu \(PS'T\) geführt, welche Figur mit \(XYZ\) oder \(PQR\) gleich und ähnlich ist. Mithin muss man durch die directe Folge \([\varphi,\chi,\psi]\) von \(PS'T\) auf \(XYZ\) kommen. Ist daher endlich \((\varphi,\chi,\psi)\) die Basenfolge, durch welche \(PS'T\) aus \(PQR\) erzeugt wird, so führt die aus \((\varphi,\chi,\psi)\) und \([\varphi,\chi,\psi]\) zusammengesetzte Folge von \(PQR\) zu \(XYZ\). Da nun das Ikosaëder von 20 Dreiecken begrenzt wird, und die drei Ecken eines jeden auf sechs verschiedene Arten zu einer Figur der Art, wie \(XYZ\), zusammengestellt werden können, so bilden \(PQR\) und alle daraus durch \(\varphi\), \(\chi\), \(\psi\) ableitbaren Combinationen ein System von 120 Figuren, u. s. w.

\ShortRule
\NFolio{MB2}{700}\Head{\HeadMark{NII-h2591}{XVIII. Bestimmung der Coordinaten der sieben aus den regulären Polyëdern ableitbaren symmetrischen Punctsysteme}XVIII. Bestimmung der Coordinaten der sieben aus den regulären Polyëdern ableitbaren symmetrischen Punctsysteme.}
\SecKey{NII-s108}§. 108. Wie in \Go{or-NII-s92}{§. 92} gezeigt worden ist, lassen sich die Puncte eines jeden der \Sp{fünf ersten Systeme} \(T_1\), \(T_2\), \(H_1=O_1\), \(H_2\), \(O_2\) symbolisch durch die sechs Puncte \(X\), \(X'\), \(Y\), \(Y'\), \(Z\), \(Z'\) ausdrücken, in welchen drei auf einander senkrecht stehende Durchmesser der Kugel die Oberfläche derselben schneiden, und welche mit den drei binären Axen von \(T_1\), \(T_2\), \(H_2\) und den drei quaternären Axen von \(H_1=O_1\) und \(H_2\Sic{162}\) identisch sind. Wir nehmen dieselben auch als Coordinatenaxen und geben einem beliebigen Punct jener Systeme, z. B. dem Puncte \(XYZ\), die Coordinaten \(x\), \(y\), \(z\). \emph{Es ist die Aufgabe, die Coordinaten der übrigen Puncte durch \(x\), \(y\), \(z\) auszudrücken.}

Werde beispielsweise der Punct \(YZX\) gewählt, so hat derselbe gegen die Axen \(Y\), \(Z\), \(X\) dieselbe Lage, wie \(XYZ\) gegen die Axen \(X\), \(Y\), \(Z\). Mithin sind auch \(x\), \(y\), \(z\) die Coordinaten von \(YZX\) in Bezug auf die Axen \(Y\), \(Z\), \(X\); oder mit anderen Worten: es sind \(z\), \(x\), \(y\) die Coordinaten von \(YZX\) in Bezug auf die Axen \(X\), \(Y\), \(Z\). Ebenso findet man für den Punct \(ZXY\) die Coordinaten \(y\), \(z\), \(x\).

Bestimmen wir noch die Coordinaten eines Punctes, dessen Ausdruck zum Theil aus accentuirten Buchstaben zusammengesetzt ist, z. B. die des Punctes \(Z'XY'\). Derselbe hat in Bezug auf die Axen \(Z'\), \(X\), \(Y'\) die Coordinaten \(x\), \(y\), \(z\); in Bezug auf die Axen \(X\), \(Y'\), \(Z'\) mithin die Coordinaten \(y\), \(z\), \(x\), also in Bezug auf \(X\), \(Y\), \(Z\) als Axen die Coordinaten \(y\), \(-z\), \(-x\), oder, indem wir der Kürze halber das Minuszeichen über den betreffenden Buchstaben setzen, die Coordinaten \(y\), \(\overline{z}\), \(\overline{x}\). \emph{Hieraus kann man die Regel ableiten, dass die erste, zweite oder dritte Coordinate eines Punctes das Minuszeichen erhält, je nachdem in dem Ausdrucke des Punctes \(X\), \(Y\) oder \(Z\) accentuirt ist.}

Nach dem Vorangehenden ist es möglich, die Coordinaten eines jeden der 48 Puncte sofort anzugeben. Beispielsweise haben die zwölf Puncte, welche das System \(T_1\) ausmachen, folgende Coordinaten:
\[\begin{array}{ccclllll} \text{Die} & \text{drei} & \text{Puncte} & [XYZ] & x,y,z; & z,x,y; & y,z,x; \\ \text{-} & \text{-} & \text{-} & [XY'Z'] & x,\overline{y},\overline{z}; & z,\overline{x},\overline{y}; & y,\overline{z},\overline{x}; \\ \text{-} & \text{-} & \text{-} & [X'YZ'] & \overline{x},y,\overline{z}; & \overline{z},x,\overline{y}; & \overline{y},z,\overline{x}; \\ \text{-} & \text{-} & \text{-} & [X'Y'Z] & \overline{x},\overline{y},z; & \overline{z},\overline{x},y; & \overline{y},\overline{z},x. \end{array}\]

\SecKey{NII-s109}\NFolio{MB2}{701}§. 109. \Sp{Zur Bestimmung der Coordinaten der Puncte der Systeme \(D_1=I_1\) und \(D_2=I_2\)} werde zunächst ein rechtwinkliges Coordinatensystem definirt. Man bemerke zu dem Ende, dass (vergl. \Go{or-fig-MB2_680.52}{Fig. 52} auf p. 680) \(RS\) von \(QU\), \(PT\) von \(RS\), \(QU\) von \(PT\) rechtwinklig halbirt wird. Geschehe dies in den in der Figur angegebenen Puncten \(X\), \(Y\), \(Z\), so ist \(XYZ\) ein rechtwinkliges und rechtseitiges Dreieck, mithin sind \(OX\), \(OY\), \(OZ\) drei sich rechtwinklig schneidende Axen, die wir zu Coordinatenaxen nehmen wollen. Sie treffen die Kugelfläche zum zweiten Male in \(X'\), \(Y'\), \(Z'\), die resp. in \(R'S'\), \(P'T'\), \(Q'U'\) gelegen sind.

Weil hiernach \(P\) in \(YZ\) liegt, so kann man mit Anwendung des sphärischen Algorithmus\Fn{Analytische Sphärik, \Go{or-NII-s11}{§. 11}. I (vergl. p. 14 des vorliegenden Bandes).}
\[\EqKey{or-eq-2597-1}P=aY+bZ\tag{1}\]
setzen; und da die Figuren \(YPZ\), \(ZQX\), \(XRY\) einander gleich und ähnlich sind, so folgt aus \Go{or-eq-2597-1}{(1)}
\[Q=aZ+bX,\tag{2}\]
\[R=aX+bY.\tag{3}\]
Ferner ist \(Y\) der Mittelpunct von \(PT\) und zugleich von \(ZZ'\), indem
\[ZY=YZ'=90^{\circ}.\]
Mithin ist
\[YTZ'=YPZ,\]
und ebenso
\[ZUX'=ZQX,\quad XSY'=XRY.\]
Darnach wird
\[T=aY+bZ',\]
oder
\[T=aY-bZ,\tag{4}\]
und ebenso
\[U=aZ-bX,\tag{5}\]
\[S=aX-bY.\tag{6}\]
Endlich hat man
\[\begin{aligned} P'&=-P=-aY-bZ, \\ Q'&=-Q=-aZ-bX, \\ R'&=-R=-aX-bY; \end{aligned}\]
und ebenso
\[\begin{aligned} T'&=-aY+bZ, \\ U'&=-aZ+bX, \\ S'&=-aX+bY. \end{aligned}\]

\NFolio{MB2}{702}Aus jeder dieser Gleichungen ersieht man, weil sowohl \(YZ\), wie \(ZX\) und \(XY\) Quadranten sind, dass
\[a^{2}+b^{2}=1\]
und dass, weil z. B. \(P\) zwischen \(Y\) und \(Z\) liegt, \(a\) und \(b\) positiv sind. Nun haben die Bögen \(QR\) und \(PS\) einen gemeinsamen Mittelpunct \(W\); man hat daher
\[\begin{aligned} Q+R&=fW, \\ P+S&=gW, \end{aligned}\]
folglich, wenn man \(\frac{g}{f}=c\) setzt,
\[P+S=cQ+cR.\]
Setzt man in diese Gleichung die soeben gefundenen Werthe von \(P\), \(Q\), \(R\), \(S\) ein, so ergibt sich
\[aX+(a-b)Y+bZ=(ac+bc)X+bcY+acZ,\]
oder
\[(a-ac-bc)X+(a-b-bc)Y+(b-ac)Z=0.\]
Da nun \(X\), \(Y\), \(Z\) nicht in einem Hauptkreise liegen, so müssen die Coëfficienten dieser Puncte einzeln gleich Null sein; also
\[\begin{gathered} a-ac-bc=0,\quad a-b-bc=0, \\ b-ac=0, \end{gathered}\]
woraus
\[c=\frac{b}{a}\]
und
\[1-c-c^{2}=0,\]
also
\[c=\frac{\sqrt{5}-1}{2}\]
sich ergibt. Es ist demnach
\[a^{2}c^{2}=b^{2}=1-a^{2},\]
also
\[a^{2}=\frac{1}{2-c}=\frac{2}{5-\sqrt{5}},\quad b^{2}=1-a^{2}=\frac{3-\sqrt{5}}{5-\sqrt{5}},\]
oder
\[a^{2}=\frac{1}{2}\left(1+\frac{1}{\sqrt{5}}\right),\quad b^{2}=\frac{1}{2}\left(1-\frac{1}{\sqrt{5}}\right).\]
Zugleich hat man nach \Go{or-eq-2597-1}{(1)}
\[a=\cos YP,\quad b=\sin YP,\] \NFolio{MB2}{703}und daher
\[c=\frac{b}{a}=\operatorname{tang}YP=\operatorname{ctg}PZ.\]

\SecKey{NII-s110}§. 110. Seien nun in Bezug auf die sich rechtwinklig schneidenden Axen \(OX\), \(OY\), \(OZ\) die Coordinaten des Punctes \(PQR\) resp. \(x\), \(y\), \(z\), so sollen zunächst die \Sp{Coordinaten der vier mit \(PQR\) gegen die quinäre Axe \(PP'\) symmetrisch liegenden Puncte} \(PRT\), \(PTS'\), \(PS'U\) und \(PUQ\) bestimmt werden.

Nach der gemachten Voraussetzung ist
\[\EqKey{or-eq-2600-1}PQR=xX+yY+zZ,\tag{1}\]
also, weil (\Go{or-NII-s109}{§ 109})
\[2aX=R+S,\quad 2aY=P+T,\quad 2aZ=Q+U\]
ist,
\[\EqKey{or-eq-2600-1S}2aPQR=x(R+S)+y(P+T)+z(Q+U).\tag{1*}\]
Zwischen den zwölf Puncten \(P\), \(Q\), \(\ldots\), \(U'\) hat nun in Bezug auf die quinäre Axe \(PP'\) die Gleichung statt (\Go{or-NII-s103}{§. 103}):
\[\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&PRTU'S'QP'R'T'USQ', \end{aligned}\]
und es ist folglich
\[\begin{gathered} PQRSTU=PRTU'S'Q=PTS'Q'UR \\ =PS'UR'QT=PUQT'RS'. \end{gathered}\]
Jede zwischen \(P\), \(Q\), \(R\), \(S\), \(T\), \(U\) bestehende Relation muss daher auch zwischen den Puncten \(P\), \(R\), \(T\), \(U'\), \(S'\), \(Q\), sowie \(P\), \(T\), \(S'\), \(Q'\), \(U\), \(R\), u. s. w. herrschen. Der Gleichung \Go{or-eq-2600-1S}{(1*)} zufolge muss mithin auch sein:
\[\begin{aligned} 2aPRT&=x(T+U')+y(P+S')+z(R+Q), \\ 2aPTS'&=x(S'+Q')+y(P+U)+z(T+R), \\ 2aPS'U&=x(U+R')+y(P+Q)+z(S'+T), \\ 2aPUQ&=x(Q+T')+y(P+R)+z(U+S'). \end{aligned}\]
Man substituire in diesen Gleichungen statt der Puncte \(P\), \(Q\), \(\ldots\), \(U'\) ihre durch \(X\), \(Y\), \(Z\) ausgedrückten Werthe, nachdem man hierin \(b\) durch \(ac\) ersetzt hat, also
\[\begin{gathered} P=a(Y+cZ),\quad Q=a(Z+cX),\quad R=a(X+cY), \\ \text{u. s. w.}\quad \text{u. s. w.} \end{gathered}\]
Man erhält dann, wenn man der Kürze willen \(d\) für \(1+c\) schreibt,
\NFolio{MB2}{704}\[\begin{aligned} 2PRT&=x(-dZ+cX+Y)+y(dY+cZ-X)+z(dX+cY+Z), \\ 2PTS'&=x(-dX+cY-Z)+y(dZ-cX+Y)+z(dY-cZ+X), \\ 2PS'U&=x(-dX-cY+Z)+y(dZ+cX+Y)+z(dY-cZ-X), \\ 2PUQ&=x(dZ+cX-Y)+y(dY+cZ+X)+z(-dX+cY+Z), \end{aligned}\]
oder endlich
\[2PRT=(+dz+cx-y)X+(dy+cz+x)Y+(-dx+cy+z)Z,\tag{2}\]
\[2PTS'=(-dx-cy+z)X+(dz+cx+y)Y+(dy-cz-x)Z,\tag{3}\]
\[2PS'U=(-dx+cy-z)X+(dz-cx+y)Y+(dy-cz+x)Z,\tag{4}\]
\[\EqKey{or-eq-2600-5}2PUQ=(-dz+cx+y)X+(dy+cz-x)Y+(dx+cy+z)Z.\tag{5}\]
Hieraus aber ergeben sich unmittelbar die gesuchten Coordinaten. Es sind nämlich die Coordinaten von \(PRT\)
\[\frac{1}{2}(dz+cx-y),\quad \frac{1}{2}(dy+cz+x),\quad \frac{1}{2}(-dx+cy+z),\]
u. s. w.

Durch specielle Wahl von \(PQR\) kann man aus den Gleichungen \Go{or-eq-2600-1}{(1)}, \(\ldots\), \Go{or-eq-2600-5}{(5)} die Werthe von \(c\) und \(d\) direct bestimmen. Lässt man nämlich den beliebig zu nehmenden Ausgangspunct \(PQR\) mit \(X\) zusammenfallen, so ist
\[x=1,\quad y=0,\quad z=0;\]
mithin wird
\[2PRT=cX+Y+d\Sic{163}Z,\]
und es muss
\[4=c^{2}+1+d^{2}\]
sein, oder, wenn man \(d=1+c\) setzt,
\[4=c^{2}+1+(1+c^{2})\Sic{164}.\]
Hieraus folgt aber, wie in \Go{or-NII-s109}{§. 109},
\[c^{2}+c=1,\]
also
\[c=\frac{\sqrt{5}-1}{2},\quad d=\frac{\sqrt{5}+1}{2}.\]

Man bemerke nur noch, dass, wie gehörig, auch in dem vollständigen Ausdruck für \(PRT\) die Summe der Quadrate der drei Coordinaten \(=1\), also die Summe der Quadrate der Coëfficienten von \(X\), \(Y\), \(Z\) gleich 4 ist. Man hat nämlich:
\[\begin{aligned} &(dz+cx-y)^{2}+(dy+cz+x)^{2}+(-dx+cy+z)^{2} \\ ={}&(x^{2}+y^{2}+z^{2})(d^{2}+c^{2}+1)+2(cd+c-d)(yz+zx-xy)=4. \end{aligned}\]
Denn wegen
\[PQR=xX+yY+zZ\]
ist
\[x^{2}+y^{2}+z^{2}=1,\]
und nach dem Vorangehenden
\NFolio{MB2}{705}\[d^{2}+c^{2}+1=4,\quad cd+c-d=c^{2}-1+c=0.\]
Dieselbe Bemerkung wird man bezüglich der Coordinaten der drei übrigen Puncte bestätigt finden.

Setzt man schliesslich noch
\[\begin{array}{rrr} dz+cx-y=2\alpha, & dy+cz+x=2\beta, & -dx+cy+z=2\gamma, \\ -dx-cy+z=2\alpha_1, & dz+cx+y=2\beta_1, & dy-cz-x=2\gamma_1, \\ -dx+cy-z=2\alpha_2, & dz-cx+y=2\beta_2, & dy-cz+x=2\gamma_2, \\ -dz+cx+y=2\alpha_3, & dy+cz-x=2\beta_3, & dx+cy+z=2\gamma_3, \end{array}\]
so erhält man, wenn jeder Punct durch die Zusammenstellung seiner auf die drei Axen \(OX\), \(OY\), \(OZ\) bezogenen Coordinaten ausgedrückt wird,
\[\begin{gathered} PQR=x,y,z,\quad PRT=\alpha,\beta,\gamma,\quad PTS'=\alpha_1,\beta_1,\gamma_1, \\ PS'U=\alpha_2,\beta_2,\gamma_2,\quad PUQ=\alpha_3,\beta_3,\gamma_3. \end{gathered}\]

\SecKey{NII-s111}§. 111. Aus den im Vorhergehenden bestimmten Coordinaten der fünf gegen die quinäre Axe \(PP'\) symmetrisch und der Ikosaëderecke \(P\) nächstliegenden Puncten\Sic{165} des Systems \(D_1=I_1\) lassen sich nun die Coordinaten der übrigen Puncte desselben unschwer ermitteln.

Man bemerke zuvörderst, dass zwischen den Puncten \(P\), \(Q\), \(\ldots\), \(U'\), \(X\), \(Y\), \(\ldots\), \(Z'\) des Ikosaëdernetzes in Bezug auf die ternären Axen \(AA'\) und \(JJ'\) (vergl. \Go{or-fig-MB2_680.52}{Fig. 52} auf p. 680) die Gleichungen bestehen:
\[\begin{aligned} &PQRSTUXYZP'Q'R'S'T'U'X'Y'Z' \\ ={}&QRPTUSYZXQ'R'P'T'U'S'Y'Z'X', \end{aligned}\tag{\(\alpha\)}\]
\[\begin{aligned} &PQRSTUXYZP'Q'R'S'T'U'X'Y'Z' \\ ={}&U'SP'T'Q'RY'Z'XUS'PTQR'YZX'. \end{aligned}\tag{\(\beta\)}\]
Demzufolge sind die 12 Figuren
\[\begin{aligned} a&=PQRTS'UXYZ, \\ b&=QRPUT'SYZX, \\ c&=RPQSU'TZXY, \\ d&=SP'U'RQT'Z'XY', \\ e&=TQ'S'PRU'X'YZ', \\ f&=UR'T'QPS'Y'ZX', \\ g&=P'U'ST'R'Q'XY'Z', \\ h&=Q'S'TU'P'R'YZ'X', \\ i&=R'T'US'Q'P'ZX'Y', \\ k&=S'TQ'R'UPZ'X'Y, \\ l&=T'UR'P'SQX'Y'Z, \\ m&=U'SP'Q'TRY'Z'X \end{aligned}\] \NFolio{MB2}{706}einander gleich und ähnlich und ähnlich liegend; denn es folgt
\[\begin{array}{lcllcl} a=b & \text{aus} & (\alpha), & g=h & \text{aus} & (\alpha), \\ b=c & \text{-} & (\alpha), & h=i & \text{-} & (\alpha), \\ b=d & \text{-} & (\beta), & h=k & \text{-} & (\beta), \\ d=e & \text{-} & (\alpha), & k=l & \text{-} & (\alpha), \\ e=f & \text{-} & (\alpha), & l=m & \text{-} & (\alpha). \\ c=g & \text{-} & (\beta), & & & \end{array}\]
Mittelst der Gleichung \(a=b\) ergeben sich nun aus den fünf dem \(P\) nächstliegenden Puncten \(PQR\), \(PRT\), \(\ldots\), deren Coordinaten in \Go{or-NII-s110}{§. 110} bestimmt worden sind, die fünf der Ecke \(Q\) nächstliegenden Systempuncte \(QRP\), \(QPU\), \(\ldots\). Es war aber
\[PQR=xX+yY+zZ,\]
mithin ist
\[QRP=xY+yZ+zX,\]
d. h. der Punct \(QRP\) hat, auf die Axen \(OX\), \(OY\), \(OZ\) bezogen, die Coordinaten \(z\), \(x\), \(y\). Ebenso folgt nach der Gleichung \(a=b\) aus
\[PRT=\alpha X+\beta Y+\gamma Z\]
die Gleichung
\[QPU=\alpha Y+\beta Z+\gamma X,\]
d. h. der Punct \(QPU\) hat in Bezug auf die Axen \(OX\), \(OY\), \(OZ\) die Coordinaten \(\gamma\), \(\alpha\), \(\beta\); u. s. f.

Wir erhalten somit, wenn wir auch hier, wie in \Go{or-NII-s110}{§. 110}, jeden Punct durch die Zusammenstellung seiner auf die Axen \(OX\), \(OY\), \(OZ\) bezogenen Coordinaten ausdrücken:
\[\begin{gathered} QRP=z,x,y,\quad QPU=\gamma,\alpha,\beta,\quad QUT'=\gamma_1,\alpha_1,\beta_1, \\ QT'S=\gamma_2,\alpha_2,\beta_2,\quad QSR=\gamma_3,\alpha_3,\beta_3. \end{gathered}\]
In derselben Weise ergeben sich aus der Gleichung \(a=c\) die Ausdrücke:
\[\begin{gathered} RPQ=y,z,x,\quad RQS=\beta,\gamma,\alpha,\quad RSU'=\beta_1,\gamma_1,\alpha_1, \\ RU'T=\beta_2,\gamma_2,\alpha_2,\quad RTP=\beta_3,\gamma_3,\alpha_3. \end{gathered}\]
Gleicherweise lassen sich vermittelst der Gleichung \(a=d\) aus
\[\begin{array}{l} PQR=xX+yY+zZ, \\ PRT=\alpha X+\beta Y+\gamma Z, \\ \hdotsfor{1} \end{array}\]
die Gleichungen
\[\begin{array}{l} SP'U'=xZ'+yX+zY', \\ SU'R'\Sic{166}=\alpha Z'+\beta X+\gamma Y', \\ \hdotsfor{1} \end{array}\] \NFolio{MB2}{707}ableiten, denen man auch die Form
\[\begin{array}{l} SP'U'=yX-zY-xZ, \\ SU'R=\beta X-\gamma Y-\alpha Z, \\ \hdotsfor{1} \end{array}\]
geben kann. Mithin sind die Coordinaten der fünf dem Puncte \(S\) nächstliegenden Systempuncte:
\[\begin{gathered} SP'U'=y,\overline{z},\overline{x},\quad SU'R=\beta,\overline{\gamma},\overline{\alpha},\quad SRQ=\beta_1,\overline{\gamma}_1,\overline{\alpha}_1, \\ SQT'=\beta_2,\overline{\gamma}_2,\overline{\alpha}_2,\quad ST'P'=\beta_3,\overline{\gamma}_3,\overline{\alpha}_3. \end{gathered}\]
In solcher Weise kann man fortfahren und aus den Gleichungen \(a=e\), \(a=f\), \(a=g\), \(\ldots\), \(a=m\) der Reihe nach die Coordinaten der den übrigen Ikosaëderecken \(T\), \(U\), \(P'\), \(Q'\), \(\ldots\), \(U'\) benachbarten Systempuncte bestimmen.

\SecKey{NII-s112}§. 112. Das folgende Schema enthält die \Sp{Coordinaten der 60 Puncte des Systems} \(D_1=I_1\); jede Horizontalreihe wird gebildet von den Coordinaten derjenigen fünf Puncte, welche einer Ikosaëderecke unmittelbar benachbart sind, indem hierbei diese Puncte in demselben Sinne um jede Ecke auf einander folgend genommen sind:
\[\begin{array}{lllll} x,y,z, & \alpha,\beta,\gamma, & \alpha_1,\beta_1,\gamma_1, & \alpha_2,\beta_2,\gamma_2, & \alpha_3,\beta_3,\gamma_3, \\ z,x,y, & \gamma,\alpha,\beta, & \gamma_1,\alpha_1,\beta_1, & \gamma_2,\alpha_2,\beta_2, & \gamma_3,\alpha_3,\beta_3, \\ y,z,x, & \beta,\gamma,\alpha, & \beta_1,\gamma_1,\alpha_1, & \beta_2,\gamma_2,\alpha_2, & \beta_3,\gamma_3,\alpha_3, \\ y,\overline{z},\overline{x}, & \beta,\overline{\gamma},\overline{\alpha}, & \beta_1,\overline{\gamma}_1,\overline{\alpha}_1, & \beta_2,\overline{\gamma}_2,\overline{\alpha}_2, & \beta_3,\overline{\gamma}_3,\overline{\alpha}_3, \\ \overline{x},y,\overline{z}, & \overline{\alpha},\beta,\overline{\gamma}, & \overline{\alpha}_1,\beta_1,\overline{\gamma}_1, & \overline{\alpha}_2,\beta_2,\overline{\gamma}_2, & \overline{\alpha}_3,\beta_3,\overline{\gamma}_3, \\ \overline{z},\overline{x},y, & \overline{\gamma},\overline{\alpha},\beta, & \overline{\gamma}_1,\overline{\alpha}_1,\beta_1, & \overline{\gamma}_2,\overline{\alpha}_2,\beta_2, & \overline{\gamma}_3,\overline{\alpha}_3,\beta_3, \\ x,\overline{y},\overline{z}, & \alpha,\overline{\beta},\overline{\gamma}, & \alpha_1,\overline{\beta}_1,\overline{\gamma}_1, & \alpha_2,\overline{\beta}_2,\overline{\gamma}_2, & \alpha_3,\overline{\beta}_3,\overline{\gamma}_3, \\ \overline{z},x,\overline{y}, & \overline{\gamma},\alpha,\overline{\beta}, & \overline{\gamma}_1,\alpha_1,\overline{\beta}_1, & \overline{\gamma}_2,\alpha_2,\overline{\beta}_2, & \overline{\gamma}_3,\alpha_3,\overline{\beta}_3, \\ \overline{y},\overline{z},x, & \overline{\beta},\overline{\gamma},\alpha, & \overline{\beta}_1,\overline{\gamma}_1,\alpha_1, & \overline{\beta}_2,\overline{\gamma}_2,\alpha_2, & \overline{\beta}_3,\overline{\gamma}_3,\alpha_3, \\ \overline{y},z,\overline{x}, & \overline{\beta},\gamma,\overline{\alpha}, & \overline{\beta}_1,\gamma_1,\overline{\alpha}_1, & \overline{\beta}_2,\gamma_2,\overline{\alpha}_2, & \overline{\beta}_3,\gamma_3,\overline{\alpha}_3, \\ \overline{x},\overline{y},z, & \overline{\alpha},\overline{\beta},\gamma, & \overline{\alpha}_1,\overline{\beta}_1,\gamma_1, & \overline{\alpha}_2,\overline{\beta}_2,\gamma_2, & \overline{\alpha}_3,\overline{\beta}_3,\gamma_3, \\ z,\overline{x},\overline{y}, & \gamma,\overline{\alpha},\overline{\beta}, & \gamma_1,\overline{\alpha}_1,\overline{\beta}_1, & \gamma_2,\overline{\alpha}_2,\overline{\beta}_2, & \gamma_3,\overline{\alpha}_3,\overline{\beta}_3. \end{array}\]
Sollen also aus den Coordinaten eines willkürlichen Ausgangspunctes \(x\), \(y\), \(z\) die Coordinaten der übrigen Systempuncte berechnet werden, so ergeben sich zunächst aus dem Puncte \(x\), \(y\), \(z\) durch cyklische Vertauschung der Coordinaten die Puncte \(y\), \(z\), \(x\) und \(z\), \(x\), \(y\) und hierauf aus diesen drei Puncten noch neun andere, indem man in den Ausdrücken \NFolio{MB2}{708}der Puncte je zwei der drei Coordinaten negativ sein lässt. Hierauf ermittele man nach den Formeln des \Go{or-NII-s110}{§. 110} die Werthe von \(\alpha\), \(\beta\), \(\gamma\), \(\alpha_1\), \(\ldots\), \(\gamma_3\). Dadurch erhält man die vier Puncte \(\alpha\), \(\beta\), \(\gamma\), \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\alpha_2\), \(\beta_2\), \(\gamma_2\), \(\alpha_3\), \(\beta_3\), \(\gamma_3\), aus deren jedem ebenso, wie aus \(x\), \(y\), \(z\), elf andere Puncte abgeleitet werden.

Es gehören demnach immer zwölf Puncte zusammen, welche durch dieselben, nur in immer anderer Folge und mit anderen Zeichen genommenen Coordinaten bestimmt werden. \emph{Diese fünf Partialsysteme von je zwölf Puncten, welche das ikosaëdrische System \(I_1\) bilden, sind für sich symmetrisch in Bezug auf die vier ternären Axen, welche die Mittelpuncte der Octantendreiecke \(XYZ\), \(XY'Z'\), \(\ldots\) treffen, und besitzen, für sich genommen, die Symmetrie des tetraëdrischen Systems \(T_1\).} Das letztere ergibt sich sofort, wenn man die Coordinaten der Puncte eines jeden Systems mit den Coordinaten der Systempuncte von \(T_1\) (\Go{or-NII-s108}{§. 108}) vergleicht.

\SecKey{NII-s113}§. 113. Nachdem nunmehr die Coordinaten der 60 Puncte des Systems \(D_1=I_1\) bestimmt worden sind, gelingt es ohne Schwierigkeit, die \Sp{Coordinaten der 120 Puncte von} \(D_2=I_2\) zu ermitteln. Nach \Go{or-NII-s100}{§. 100} umfasst nämlich das letztere die 60 Puncte des ersteren und ihre Gegenpuncte. Je zwei Gegenpuncte haben aber entgegengesetzt gleiche Coordinaten. Vermittelst der Gleichung \(a=i\) (\Go{or-NII-s111}{§. 111}) erhalten wir z. B. aus
\[PS'U=\alpha_2,\beta_2,\gamma_2\]
den Punct
\[R'Q'P'=\overline{\beta}_2,\overline{\gamma}_2,\alpha_2\]
von \(D_1=I_1\). Der Punct \(RQP\), als der Gegenpunct von \(R'Q'P'\), gehört mithin dem System \(D_2=I_2\) an, und es ist
\[RQP=\beta_2,\gamma_2,\overline{\alpha}_2.\]

\emph{Es ergeben sich also die Coordinaten der 60 Puncte, welche in \(D_2=I_2\) zu den 60 Puncten von \(D_1=I_1\) noch hinzukommen, aus den Coordinaten dieser letzteren} (\Go{or-NII-s112}{§. 112}) \emph{einfach dadurch, dass man das Vorzeichen einer jeden Coordinate in das entgegengesetzte verwandelt.}

\ShortRule
\Center{Druck von Breitkopf \& Härtel in Leipzig.}

\Volume{III}{1}
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-1}\BookStart{Dritter Band}{III. Band (1886)}
\UnitStart{P}{FRONT MATTER}{Titelblatt, Vorwort und Inhalt}
\Source{\emph{Gesammelte Werke}~III (1886), pp.~V--IX}
\PaperTitle{\NFolio{MB3}{V}AUGUST FERDINAND MÖBIUS GESAMMELTE WERKE.}
\Center{HERAUSGEGEBEN AUF VERANLASSUNG DER KÖNIGLICH SÄCHSISCHEN GESELLSCHAFT DER WISSENSCHAFTEN.}
\Center{DRITTER BAND}
\Center{HERAUSGEGEBEN}
\Center{VON}
\Center{F. KLEIN.}
\Center{LEIPZIG}
\Center{VERLAG VON S. HIRZEL}
\Center{1886.}
\NFolio{MB3}{VII}\Head{\HeadMark{P-h2604}{Vorrede}Vorrede.}
Die Fertigstellung von Band III der gesammelten Werke von Möbius, bei der mir wieder Herr Dr. \Sp{Staude} in ausgiebiger Weise behülflich gewesen ist, gestaltete sich verhältnissmässig einfach, insofern es sich in der Hauptsache um einen Abdruck von Möbius' \emph{Lehrbuch der Statik} handelte. Wir haben des Weiteren in chronologischer Reihenfolge sechs Abhandlungen verwandten Inhaltes angeschlossen, denen man füglich noch folgende zwei hinzurechnen könnte, die wegen ihrer geometrischen Bedeutung bereits in Band I (p. 489--515, bez. p. 515--570 daselbst) ihre Stelle gefunden haben: \emph{Ueber eine besondere Art dualer Verhältnisse zwischen Figuren im Raume} (1833), und \emph{Ueber die Zusammensetzung unendlich kleiner Drehungen} (1838). Die Grundsätze, nach denen wir den Wiederabdruck gestalteten, sind durchweg dieselben geblieben wie bei Band II. Insbesondere wurden die Figuren wieder in den laufenden Text gesetzt, und man wird also die Kupfertafeln, von denen auf den hier wiederabgedruckten Titelblättern der beiden Theile des Lehrbuchs der Statik die Rede ist, vergeblich suchen. Die Jahreszahlen, welche wir den einzelnen Abhandlungen zugesetzt haben, sind, wie hier ausdrücklich bemerkt sei, keine eigentlichen Datirungen der Abhandlungen selbst, sondern beziehen sich auf die Zeitschriftenbände, in denen die betreffenden Abhandlungen erschienen sind. Die Ausdrucksweise von Möbius wurde überall möglichst beibehalten, auch wo dieselbe von der heute üblichen abweicht; beispielsweise bezeichnet Möbius, wie dies auch schon Herr Baltzer in den Bemerkungen zu Band I hervorhebt, \NFolio{MB3}{VIII}mit \Sp{Richtung} einer Kraft immer die wohlbestimmte gerade Linie, nach welcher die Kraft wirkt. Wir haben auf solche Abweichungen weiterhin nicht besonders aufmerksam gemacht, da es sich immer nur um ganz einfache Dinge handelt, in denen sich jeder Leser, nachdem einmal auf dieselben ausdrücklich verwiesen ist, mit Leichtigkeit zurecht finden dürfte.

\Sp{Leipzig}, im Februar 1886.

\Right{\textbf{Felix Klein.}}
\NFolio{MB3}{IX}\Head{\HeadMark{P-h2608}{Inhalt des dritten Bandes. Lehrbuch der Statik 1837}Inhalt des dritten Bandes.\NL Lehrbuch der Statik 1837.}
Erster Theil, 1--270

Zweiter Theil, 271--497

Beweis eines neuen, von Herrn Chasles in der Statik entdeckten Satzes nebst einigen Zusätzen 1829. [Crelle's Journal Band 4], 499--506

Entwicklung der Bedingungen des Gleichgewichtes zwischen Kräften, die auf einen freien, festen Körper wirken 1831. [Crelle's Journal Band 7], 507--522

Ueber den Mittelpunct nicht paralleler Kräfte 1837. [Crelle's Journal Band 16], 523--534

Anwendungen der Statik auf die Lehre von den geometrischen Verwandtschaften 1840. [Crelle's Journal Band 21], 535--566

Einfacher Beweis des vom Herrn Geh. Hofrath Schweins im 32. Bande dieses Journals Nr. 25 mitgetheilten statischen Satzes 1848. [Crelle's Journal Band 36], 567--570

Ueber einen Beweis des Satzes vom Parallelogramme der Kräfte 1850. [Leipziger Sitzungsberichte math.-phys. Classe Band 2], 571--580

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{1.1}{Lehrbuch der Statik, 1837}
\UnitStart{1.1}{No. 1.1}{1.1. Lehrbuch der Statik, erster Theil}
\Source{Leipzig: Göschen, 1837. \emph{Gesammelte Werke}~III (1886), pp.~1--270}
\PaperTitle{\NFolio{MB3}{1}Lehrbuch der STATIK}
\Center{von}
\Center{August Ferdinand Möbius,}
\Center{Professor der Astronomie zu Leipzig, Correspondenten der Königl. Akademie der Wissenschaften in Berlin und Mitgliede der naturforschenden Gesellschaft in Leipzig.}
\Center{Erster Theil.}
\Center{Mit zwei Kupfertafeln.}
\Center{Leipzig}
\Center{bei Georg Joachim Göschen}
\Center{1837.}
\NFolio{MB3}{3}\Head{\HeadMark{1.1-h8}{Vorrede}Vorrede.}
Die erste Veranlassung zu einer anhaltenderen Beschäftigung mit der Statik und damit zur Abfassung der vorliegenden Schrift gab mir das Studium des zwar kleinen, aber gehaltreichen und elegant geschriebenen Werkes von \Sp{Poinsot} über die Statik\Fn{Élémens de Statique \(\ldots\) par L. Poinsot, 4ème édit., Paris 1824.}. Ich lernte daraus, wie die Bedingungsgleichungen für das Gleichgewicht zwischen Kräften, welche auf einen frei beweglichen festen Körper wirken, einfacher, als auf irgend einem anderen der bisher bekannten Wege, mit Hülfe der Theorie der von ihm sogenannten \emph{couples} (Paare von einander gleichen und nach parallelen aber entgegengesetzten Richtungen wirkenden Kräften) entwickelt werden können; und die dem Ende des Werkes beigefügte Abhandlung (\emph{Mémoire sur la composition des momens et des aires}), worin die Theorie dieser Kräftepaare noch weiter verfolgt wird, und mehrere zum Theil neue Sätze, die Eigenschaften der Momente von Kräften betreffend, aus dieser Theorie höchst einfach hergeleitet werden, nahm mein ganzes Interesse in Anspruch.

Da ich nun bei fortgesetzter Beschäftigung mit diesen Gegenständen mehrere eigene Untersuchungen anstellte und Ansichten gewann, nach denen, wie es mir schien, die einzelnen Lehren der Statik theils vervollständigt, theils auf eine etwas systematischere Weise, als in den bisherigen Lehrbüchern, geordnet werden könnten, so fühlte ich mich bewogen, meine zum Theil schon in \Sp{Crelle's} mathematischem Journal bekannt gemachten Untersuchungen im Zusammenhange zu veröffentlichen und damit ein für sich bestehendes Lehrbuch der reinen Statik abzufassen, in welchem die Lehren dieser Wissenschaft möglichst vollständig und in systematischer Folge auseinandergesetzt sind.

Die Methode, deren ich mich in diesem Lehrbuche bedient habe, ist ausschliesslich weder die synthetische noch die analytische. Doch habe ich in der Regel der ersteren den Vorzug gegeben, wenn eine einfache geometrische Construction zur Führung eines Beweises oder zur Lösung einer Aufgabe hinreichend war, so wie ich auch nicht selten die schon durch Analysis gefundenen Sätze durch geometrische Betrachtungen noch zu erläutern gesucht habe: beides aus dem \NFolio{MB3}{4}Grunde, weil bei Untersuchungen, welche räumliche Gegenstände betreffen, die geometrische Betrachtung eine Betrachtung der Sache an sich selbst und daher die natürlichste ist, während bei einer analytischen Behandlung, so elegant diese auch sein mag, der Gegenstand sich hinter fremdartigen Zeichen verbirgt und damit unserem Auge mehr oder weniger verloren geht.

Ueberhaupt findet zwischen der Statik und der Geometrie ein sehr inniger Zusammenhang statt, indem nicht allein erstere Wissenschaft der Hülfe der letzteren unumgänglich bedarf, sondern weil auch umgekehrt, gleichsam zum Lohne für die geleistete Hülfe, die Statik der Geometrie neue Sätze zuführt, Sätze, die nicht selten wiederum zum Vortheile der Statik verwendet werden können. Der Belege hierzu wird man nicht wenige in diesem Buche finden. Zuweilen haben Statik und Geometrie sogar einen gemeinschaftlichen Zweck und weichen nur in Hinsicht der zu diesem Zwecke führenden Mittel von einander ab. Ein Beispiel hierzu ist die Untersuchung, in wie viel Puncten zwei oder mehrere Körper einander berühren müssen, wenn ihre gegenseitige Lage unveränderlich sein soll. Denn diese und ähnliche Untersuchungen können eben sowohl mit Hülfe statischer Principien, als rein geometrisch angestellt werden. Möge es daher dem Leser nicht unangenehm auffallen, wenn er hier in Fällen, wo eine Reihe geometrischer Sätze mir entweder an sich merkwürdig oder wegen ihres Einflusses auf andere Untersuchungen der Beachtung werth schien, von dem Gebiete der Statik auf das der reinen Geometrie geführt wird.

Das Werk zerfällt in zwei Theile, von denen der erste das Gleichgewicht an einem einzigen Körper, der zweite das Gleichgewicht an mehreren mit einander verbundenen Körpern behandelt. Jedem der beiden Theile ist eine Anzeige des Inhalts vorangesetzt, woraus die Aufeinanderfolge der behandelten Gegenstände zur Genüge erkannt werden kann. Es dürfte aber nicht überflüssig sein, hier Einiges über ihren gegenseitigen Zusammenhang noch vorauszuschicken, wobei sich zugleich Gelegenheit zu einigen Bemerkungen finden wird, für welche im Buche selbst kein passender Ort war.

Die ersten Elemente habe ich eben so, wie \Sp{Poinsot}, durch die schon erwähnte Theorie der Kräftepaare zu vereinfachen gesucht. Doch bin ich hierin einen Schritt weiter gegangen. \Sp{Poinsot} nämlich trägt diese Theorie erst dann vor, nachdem er parallele Kräfte und auf einen Punkt wirkende Kräfte zusammenzusetzen gelehrt hat. Dagegen folgt hier die Theorie der Paare unmittelbar auf die allgemeinsten Sätze vom Gleichgewichte, und dann erst die Theorie von der Zusammensetzung von Kräften, welche nicht Paare bilden. Denn nicht nur lässt sich die letztere Theorie, nachdem die erstere vorausgegangen, \NFolio{MB3}{5}ungleich einfacher, als ohnedem, entwickeln, sondern es ist auch, wie man sich überzeugen wird, die erstere Theorie ganz unabhängig von der letzteren darstellbar.

Bereits in einem in \Sp{Crelle's} mathematischem Journal befindlichen Aufsatze\Fn{Entwickelung der Bedingungen des Gleichgewichtes zwischen Kräften, die auf einen freien festen Körper wirken, \Sp{Crelle's} Journal, Bd. 7, p. 205--216. (Im vorliegenden Bande weiter unten wieder abgedruckt.)} habe ich gezeigt, wie die Theorie der Paare selbstständig entwickelt und aus ihr ohne weiteres die sechs Bedingungsgleichungen für das Gleichgewicht zwischen Kräften, die nach beliebigen Richtungen im Raume auf einen frei beweglichen Körper wirken, hergeleitet werden können, woraus sich zuletzt die drei Bedingungsgleichungen für das Gleichgewicht zwischen Kräften in einer Ebene, als für einen speciellen Fall, ergeben. Wiewohl nun die grosse Kürze dieses Weges ihm zur Empfehlung gereichen möchte, so dürfte doch der unmittelbare Fortgang zu dem allgemeinsten Falle Manchem für das erste Studium zu überraschend scheinen, und ich habe es daher im Gegenwärtigen vorgezogen, die auf dieselbe Weise behandelte Theorie des Gleichgewichtes in einer Ebene vorauszuschicken und dadurch den Leser zum Verständniss der Theorie des Gleichgewichtes im Raume vorzubereiten.

Die im 6. Kapitel des ersten Theils folgende weitere Ausführung der Theorie der Momente beschäftigt sich mit der Beantwortung der zwei Fragen: erstens, nach welchen Gesetzen das Moment eines Systems von Kräften im Raume, welche nicht im Gleichgewichte sind, von einer Axe zur anderen, auf welche das Moment bezogen wird, veränderlich ist; und zweitens, unter welchen Bedingungen und auf welche Weise aus den Momenten des Systems für eine Anzahl von Axen die Momente für noch andere Axen gefunden werden können. Die Untersuchungen, zu welchen die erste dieser Fragen veranlasst, sind --- die Darstellung der Momente durch Kugelsehnen, den darauf gegründeten Beweis für das Parallelogramm der Kräfte und die Theorie der Nullebenen und Nullpuncte ausgenommen --- schon von \Sp{Poinsot} und Anderen geführt worden. Die zweite Frage habe ich in grösster Allgemeinheit zu beantworten gesucht und Resultate erhalten, von denen bisher nur einige specielle Fälle bekannt waren.

In den noch übrigen Kapiteln des ersten Theils wird angenommen, dass ein frei beweglicher Körper, auf welchen Kräfte wirken, auf irgend eine Weise aus seiner Lage verrückt wird, während die Kräfte auf ihre Angriffspuncte mit unveränderlicher Stärke und parallel mit ihren anfänglichen Richtungen zu wirken fortfahren, und es wird nun untersucht, wie durch diese Lageänderung des Körpers die Wirkung der Kräfte geändert wird. Der einfachste hierbei mögliche \NFolio{MB3}{6}Fall ist der, wenn die Kräfte parallele Richtungen haben und auf eine einzelne Kraft zurückgeführt werden können. Denn alsdann bleiben sie auch bei jeder Verrückung des Körpers auf eine einzelne Kraft reducirbar, und diese Kraft trifft immer auf einen Punct, welcher gegen die Angriffspuncte der ersteren Kräfte eine unveränderliche Lage hat und unter dem Namen des Mittelpunctes paralleler Kräfte bekannt ist. Aehnliche Untersuchungen habe ich hier auch in Bezug auf Systeme nicht paralleler Kräfte angestellt und glaube, dass die gewonnenen Resultate nicht bloss ihrer Neuheit willen\Fn{Neu bis auf die erst kürzlich von \Sp{Minding} über denselben Gegenstand, jedoch auf eine von der meinigen ganz verschiedene Weise angestellten und mit zum Theil merkwürdigen Ergebnissen begleiteten Untersuchungen: Untersuchung betreffend die Frage nach einem Mittelpuncte nicht paralleler Kräfte, \Sp{Crelle's} Journal, Bd. 14, p. 289; Ueber den Ort sämmtlicher Resultanten eines der Drehung unterworfenen Systems von Kräften, Bd. 15, p. 27; Einige Sätze über die Veränderungen, welche ein System von Kräften durch Drehung derselben erleidet, Bd. 15, p. 313. Eine Uebersicht der von mir gefundenen und in gegenwärtiger Schrift dargelegten Resultate siehe in der Abhandlung: Ueber den Mittelpunct nicht paralleler Kräfte, \Sp{Crelle's} Journal, Bd. 16, p. 1. (Letztere Abhandlung ist im vorliegenden Bande weiter unten wieder abgedruckt.)}, sondern auch wegen ihrer verhältnissmässigen Einfachheit und weil sie zu vielleicht noch fruchtreicheren Forschungen über diesen Gegenstand Veranlassung geben können, der Beachtung nicht unwerth sind.

Genau mit diesen Untersuchungen hängt die Lehre von der Sicherheit des Gleichgewichtes zusammen. Denn halten sich die Kräfte anfänglich das Gleichgewicht, so wird dasselbe bei einer auch noch so geringen Lageänderung des Körpers im Allgemeinen aufgehoben, und jenachdem die Kräfte den Körper in die anfängliche Lage zurückzubringen oder noch weiter davon zu entfernen suchen, wird das Gleichgewicht sicher oder unsicher genannt. Ich habe daher nicht angestanden, auch die Lehre von der Sicherheit, so weit es ohne Einmischung der Dynamik geschehen konnte, hier vorzutragen und, unterstützt durch die vorhergehenden Ergebnisse, die Function zu entwickeln, aus deren Vorzeichen erkannt wird, ob ein gegebenes Gleichgewicht sicher oder unsicher ist. Die Umständlichkeit, mit welcher ich diesen Gegenstand behandelt habe, dürfte dadurch, dass ungeachtet der elementaren Behandlung, deren er fähig ist, sich über ihn in den bisherigen Lehrbüchern der Statik nur weniges oder nichts vorfindet, hinlänglich gerechtfertigt werden.

Zwischen dem Zustande des Gleichgewichtes in Bezug auf Sicherheit und den Eigenschaften des grössten oder kleinsten Werthes einer veränderlichen Grösse findet eine grosse Aehnlichkeit statt. Dies leitet auf die Vermuthung, dass es eine Function der die Kräfte und deren Angriffspuncte bestimmenden Grössen gebe, welche beim Gleichgewichte \NFolio{MB3}{7}ein Maximum oder ein Minimum ist. Die Entwickelung dieser Function, deren zweites Differential die Merkmale für die Sicherheit oder Unsicherheit abgibt, ist in dem letzten Kapitel des ersten Theiles enthalten. Das erste Differential derselben Function muss zu Folge der Natur der Grössten und Kleinsten Null sein, welches zu dem in diesem Kapitel gleichfalls behandelten Princip der virtuellen Geschwindigkeiten führt. Die Herleitung einer noch anderen Function, die beim Gleichgewichte ebenfalls ein Maximum oder ein Minimum ist, und die für den Fall, dass die Kräfte durch unendlich kleine Linien ausgedrückt werden, bereits von \Sp{Gauss} aufgestellt worden\Fn{Vergl. unten das Citat zu \Go{or-1.1-s185}{§. 185}.}, macht den Beschluss des ersten Theils.

Im zweiten Theile wird das Gleichgewicht an mehreren mit einander verbundenen Körpern betrachtet. Hier suchte ich zuerst mit möglichster Schärfe und Allgemeinheit die Bedingungen eines solchen Gleichgewichtes zu entwickeln. Ich glaubte in dieser Hinsicht etwas ausführlicher sein zu müssen, da in den mir wenigstens bekannt gewordenen Lehrbüchern der Statik nur einzelne Beispiele vom Gleichgewichte an verbundenen Körpern, oder höchstens eine Angabe der allgemeinen Bedingungen für dasselbe, kein strenger Beweis dieser Bedingungen, anzutreffen sind. Ohne mich über den Gang, den ich dabei genommen, hier weiter zu verbreiten, bemerke ich nur, dass ich hierher auch das Gleichgewicht an einem einzigen an seiner Bewegung zum Theil gehinderten Körper gerechnet habe, indem ein solcher Körper als ein mit einem zweiten ganz unbeweglichen in Verbindung stehender betrachtet werden kann. --- Auf das Gleichgewicht an mehreren mit einander verbundenen Körpern musste jetzt auch das Princip der virtuellen Geschwindigkeiten ausgedehnt werden, da es im Vorigen nur für einen einzigen frei beweglichen Körper bewiesen worden war, und ich hoffe, dass der hier gegebene allgemeine Beweis dieses Princips sowohl hinsichtlich seiner Einfachheit, als seiner Strenge, befriedigen wird.

Unter den mancherlei Verbindungsarten zweier oder mehrerer Körper verdienen diejenigen eine besondere Berücksichtigung, bei welchen die Körper in so vielen Puncten verbunden sind, dass, wenn auch jeder Körper an sich frei beweglich ist, doch keine gegenseitige Beweglichkeit stattfindet, und dass folglich, wenn einer von ihnen unbeweglich gemacht wird, das ganze System unbeweglich wird. Die Bedingungen dieser Unbeweglichkeit werden im 4. Kapitel statisch bestimmt; es werden nämlich die Fälle untersucht, in welchen, was auch für Kräfte an den Körpern angebracht werden, doch keine Bedingungen für das Gleichgewicht hervorgehen.

Wenn aber auch die Lage von Körpern oder der Theile einer \NFolio{MB3}{8}Figur unveränderlich ist, so lassen sich doch immer specielle Bedingungen für das Verhalten der Theile zu einander ausfindig machen, unter denen die Unbeweglichkeit in eine unendlich kleine Beweglichkeit übergeht. Wie diese Bedingungen statisch gefunden werden können, und wie damit zugleich Maxima und Minima der Figur bestimmt werden, dies habe ich im 5. Kapitel gezeigt und die dazu angegebene Methode durch mehrere Beispiele erläutert. Irre ich mich nicht, so ist diese Methode noch einer grösseren Ausbildung fähig und wegen ihres Nutzens für die Geometrie dieser Ausbildung nicht unwerth.

Die einfachste Art, auf welche mehrere Körper mit einander verbunden sein können, besteht darin, dass keiner mit mehr als zwei der übrigen verbunden ist. Ein solches System wird im Allgemeinen eine Kette genannt, und, wenn die Körper unendlich klein sind, ein Faden. Die Lehre vom Gleichgewichte an Fäden wird im 6., 7. und 8. Kapitel behandelt. Nachdem in dem 6. die Theorie des Gleichgewichtes an einem vollkommen biegsamen Faden auseinandergesetzt worden, wird im 7. auf die, wie es scheint, noch nicht beachtete vollkommene Analogie aufmerksam gemacht, die zwischen dem Gleichgewichte an einem solchen Faden und der Bewegung eines materiellen Punctes stattfindet, und wonach jedes Fadengleichgewicht als das Abbild der Bewegung eines Punctes, und umgekehrt, angesehen werden kann, und jedem Satze in der Theorie des einen ein Satz in der Theorie des anderen entspricht. Insbesondere habe ich hiernach das Princip der Flächen, das Princip der lebendigen Kräfte und das Princip der kleinsten Wirkung, insofern diese Sätze die Bewegung nur eines Punctes betreffen, aus der Dynamik auf das Fadengleichgewicht übergetragen und damit drei entsprechende Sätze erhalten, von denen der dritte neu und merkwürdig zugleich sein dürfte.

In Betreff des 8. und letzten Kapitels, welches das Gleichgewicht an elastischen Fäden untersucht, werde noch bemerkt, dass die der Natur der Sache sehr angemessene Eintheilung elastischer Fäden in elastisch dehnbare, biegsame und drehbare aus einer Abhandlung von \Sp{Binet} über diesen Gegenstand\Fn{\Sp{Binet}, Mémoire sur l'expression analytique de l'élasticité et de la raideur des courbes à double courbure, Journal de l'école polytechnique, tome X, p. 418.} entlehnt worden, und dass, obschon zwischen dem Gleichgewichte an einem elastischen Faden und der Bewegung eines Punctes keine Analogie herrscht, es mir doch gelungen ist, in Bezug auf das Gleichgewicht an einem elastisch biegsamen Faden Sätze aufzufinden, welche dem zweiten und dritten der eben gedachten drei Sätze rücksichtlich des Gleichgewichtes an einem vollkommen biegsamen Faden und damit dem Princip der lebendigen Kräfte und dem Princip der kleinsten Wirkung entsprechen.

\ShortRule
\Needspace{13\baselineskip}
\NFolio{MB3}{9}\Head{\HeadMark{1.1-h26}{Inhalt des ersten Theiles. Gesetze des Gleichgewichtes zwischen Kräften, welche auf einen einzigen festen Körper wirken}Inhalt des ersten Theiles.\NL Gesetze des Gleichgewichtes zwischen Kräften, welche auf einen einzigen festen Körper wirken.}
\ShortRule
\Head{\HeadMark{1.1-h28}{Erstes Kapitel. Allgemeine Sätze vom Gleichgewichte}Erstes Kapitel.\NL Allgemeine Sätze vom Gleichgewichte.}
\Go{or-1.1-s1}{§. 1}. Begriffsbestimmung von Kraft, Gleichgewicht und Statik. --- \Go{or-1.1-s2}{§. 2}. Im Vorliegenden sollen die Bedingungen des Gleichgewichtes nur bei \Sp{festen} Körpern in Untersuchung gezogen werden. --- \Go{or-1.1-s3}{§. 3}. Bei jeder Kraft kommt ihr Angriffspunct, ihre Richtung und ihre Intensität oder Stärke in Betracht. --- \Go{or-1.1-s4}{§. 4}. Grundsätze. --- \Go{or-1.1-s5}{§. 5}. Unmittelbare Folgerungen aus denselben. --- \Go{or-1.1-s6}{§. 6}. Begriff gleichwirkender Systeme von Kräften; Eigenschaften derselben. --- \Go{or-1.1-s7}{§. 7}. Begriff der Resultante eines Systems von Kräften; Eigenschaften der Resultante. --- \Go{or-1.1-s8}{§. 8}. Die Statik lässt sich als die Wissenschaft der Bedingungen betrachten, unter welchen zwei Systeme von Kräften gleiche Wirkung haben; hieraus fliessende Beziehung der Statik zur Dynamik. --- \Go{or-1.1-s9}{§§. 9}. \Go{or-1.1-s10}{10}. Von der Resultante von Kräften, die auf einen und denselben Punct wirken. --- \Go{or-1.1-s11}{§. 11}. Bestimmung des Verhältnisses zwischen den Intensitäten zweier Kräfte. --- \Go{or-1.1-s12}{§. 12}. Wie Kräfte durch Zahlen und Linien ausgedrückt werden können. --- \Go{or-1.1-s13}{§. 13}. Bestimmung der Resultante von Kräften, welche auf einen und denselben Punct nach Richtungen wirken, die in eine und dieselbe Gerade fallen. --- \Go{or-1.1-s14}{§. 14}. Eine Kraft kann ohne Aenderung ihrer Wirkung auf jeden Punct ihrer Richtung verlegt werden. Bedingung des Gleichgewichtes zwischen Kräften, die in einer und derselben Geraden wirken.

\Head{\HeadMark{1.1-h30}{Zweites Kapitel. Vom Gleichgewichte zwischen Kräftepaaren in einer Ebene}Zweites Kapitel.\NL Vom Gleichgewichte zwischen Kräftepaaren in einer Ebene.}
\Go{or-1.1-s15}{§. 15}. Gleichgewicht zwischen vier einander gleichen Kräften, deren Richtungen einen Rhombus bilden. --- \Go{or-1.1-s16}{§. 16}. Erklärung eines Kräftepaares, seiner Breite und seines Sinnes. --- \Go{or-1.1-s17}{§. 17}. Ein Paar kann in seiner Ebene, ohne Aenderung seiner Wirkung, wohin man will, verlegt werden. --- \Go{or-1.1-s18}{§. 18}. Mit einem Paare kann eine einfache Kraft nicht im Gleichgewichte sein. --- \Go{or-1.1-s19}{§. 19}. Zusammensetzung mehrerer Paare in einer Ebene, die einander gleiche Kräfte, oder einander gleiche Breiten haben, zu einem einzigen Paare. --- \Go{or-1.1-s20}{§§. 20}. \Go{or-1.1-s21}{21}. Zwei Paare in einer Ebene, die einerlei Sinn haben, und deren Kräfte sich umgekehrt, wie ihre Breiten verhalten, sind gleichwirkend. \NFolio{MB3}{10}--- \Go{or-1.1-s22}{§. 22}. Zusammensetzung mehrerer beliebiger Paare in einer Ebene zu einem mit ihnen gleichwirkenden. --- \Go{or-1.1-s23}{§. 23}. Erklärung des Moments eines Paares. Zwei Paare in einer Ebene, welche einander gleiche Momente haben, sind gleichwirkend, und umgekehrt. Die Bedingung des Gleichgewichtes zwischen zwei oder mehreren Paaren in einer Ebene.

\Sp{Anwendung der Theorie der Paare auf das Gleichgewicht zwischen drei Kräften in einer Ebene.} \Go{or-1.1-s24}{§§. 24}. \Go{or-1.1-s25}{25}. Bedingungen, unter denen zwischen drei einander parallelen Kräften in einer Ebene Gleichgewicht stattfindet. --- \Go{or-1.1-s26}{§. 26}. Zusammensetzung zweier paralleler Kräfte; Zerlegung einer Kraft in zwei mit ihr parallele. --- \Go{or-1.1-s27}{§. 27}. Zusammensetzung zweier nicht paralleler Kräfte in einer Ebene; das Parallelogramm der Kräfte. --- \Go{or-1.1-s28}{§ 28}. Das Dreieck der Kräfte.

\Sp{Gleichgewicht zwischen vier Kräften in einer Ebene.} \Go{or-1.1-s29}{§. 29}. Darstellung der Bedingungen dieses Gleichgewichtes durch zwei Vierecke, von denen das eine die Richtungen, das andere die Intensitäten der Kräfte bestimmt.

\Head{\HeadMark{1.1-h34}{Drittes Kapitel. Vom Gleichgewichte zwischen Kräften in einer Ebene überhaupt}Drittes Kapitel.\NL Vom Gleichgewichte zwischen Kräften in einer Ebene überhaupt.}
\Go{or-1.1-s30}{§. 30}. Erklärung des Moments einer Kraft in Beziehung auf einen Punct. --- \Go{or-1.1-s31}{§. 31}. Erklärung des Moments eines Systems von Kräften in Beziehung auf einen Punct. Das Moment zweier Kräfte, welche ein Paar bilden, ist für alle Puncte der Ebene des Paares von gleicher Grösse. --- \Go{or-1.1-s32}{§. 32}. Ein System von Kräften in einer Ebene ist entweder im Gleichgewichte, oder auf ein Paar, oder auf eine einfache Kraft reducirbar. --- \Go{or-1.1-s33}{§. 33}. Die Bedingungen, unter denen diese drei Fälle einzeln stattfinden, durch Relationen zwischen Momenten des Systems ausgedrückt. --- \Go{or-1.1-s34}{§. 34}. Anwendung hiervon auf das Parallelogramm der Kräfte. Wie mit der Bezeichnung eines Dreiecks durch drei an die Ecken gesetzte Buchstaben zugleich der positive oder negative Werth des Dreiecks ausgedrückt werden kann. --- \Go{or-1.1-s35}{§. 35}. Ausdruck des Inhalts eines Dreiecks durch die Coordinaten seiner Ecken. --- \Go{or-1.1-s36}{§. 36}. Bestimmung einer in einer Ebene wirkenden Kraft durch die Coordinaten irgend eines Punctes ihrer Richtung und durch die Projectionen der Kraft auf die zwei Coordinatenaxen. --- \Go{or-1.1-s37}{§. 37}. Analytischer Ausdruck für das Moment eines Systems von Kräften in einer Ebene, in Bezug auf einen beliebigen Punct der Ebene. --- \Go{or-1.1-s38}{§. 38}. Die Bedingungsgleichungen für das Gleichgewicht des Systems. --- \Go{or-1.1-s39}{§. 39}. Die Bedingungsgleichungen, wenn das System sich auf ein Paar reducirt; Werth des Moments des resultirenden Paares. --- \Go{or-1.1-s40}{§. 40}. Im Allgemeinen reducirt sich das System auf eine einfache Kraft; Bestimmung der Grösse und Richtung dieser Kraft. --- \Go{or-1.1-s41}{§§. 41}. \Go{or-1.1-s42}{42}. Untersuchung der speciellen Fälle, wenn die Richtungen der Kräfte des Systems sich in einem Puncte schneiden, und --- \Go{or-1.1-s43}{§. 43}. wenn sie einander parallel sind.

\Sp{Geometrische Folgerungen.} \Go{or-1.1-s44}{§. 44}. Eigenschaften der Summe von Dreiecken in einer Ebene, welche unveränderliche Grundlinien und eine gemeinschaftliche aber veränderliche Spitze haben. --- \Go{or-1.1-s45}{§. 45}. Lehnsätze, die Flächen ebener Vielecke betreffend. --- \Go{or-1.1-s46}{§. 46}. Geometrischer Beweis des Satzes in \Go{or-1.1-s44}{§. 44}. --- \Go{or-1.1-s47}{§. 47}. Folgerungen aus diesem Beweise für die Statik. Erläuterungen statischer Sätze durch Geometrie. --- \Go{or-1.1-s48}{§. 48}. Aus den Momenten eines Systems von Kräften in Bezug auf drei Puncte der Ebene das Moment für irgend einen vierten Punct der Ebene und die \NFolio{MB3}{11}Resultante des Systems zu finden. --- \Go{or-1.1-s49}{§. 49}. Hieraus fliessende geometrische Relationen.

\Head{\HeadMark{1.1-h37}{Viertes Kapitel. Vom Gleichgewichte zwischen Kräftepaaren im Raume}Viertes Kapitel.\NL Vom Gleichgewichte zwischen Kräftepaaren im Raume.}
\Go{or-1.1-s50}{§. 50}. Ein Paar kann nicht nur in seiner Ebene, sondern auch in jeder damit parallelen Ebene, wohin man will, verlegt werden. --- \Go{or-1.1-s51}{§. 51}. Zusammensetzung zweier Paare, welche nicht in einer Ebene oder in zwei parallelen Ebenen liegen, zu einem dritten. --- \Go{or-1.1-s52}{§. 52}. Wenn drei oder mehrere Paare im Raume sich das Gleichgewicht halten, und ihre Ebenen sich in einem Puncte schneiden, so ist die algebraische Summe der Pyramiden, welche die durch die Paare bestimmten Parallelogramme zu Grundflächen und irgend einen Punct des Raumes zur gemeinschaftlichen Spitze haben, gleich Null. --- \Go{or-1.1-s53}{§. 53}. Die Zusammensetzung von Paaren im Raume lässt sich auf die Zusammensetzung einfacher Kräfte zurückführen, die sich in einem Puncte treffen, auf den Ebenen der Paare normal stehen und den Momenten der Paare proportional sind. --- \Go{or-1.1-s54}{§. 54}. Zusammensetzung von Paaren im Raume durch Projection derselben auf drei sich in einem Puncte schneidende Ebenen. --- \Go{or-1.1-s55}{§. 55}. Ein System von Kräften, welche durch die Seiten eines Polygons dargestellt werden, ist mit einem Paare gleichwirkend. Ein System von Paaren, welche durch die Flächen eines Polyëders dargestellt werden, ist im Gleichgewichte. Hauptebene eines Systems von Paaren. Eigenschaften derselben. --- \Go{or-1.1-s56}{§. 56}. Die Eigenschaften der Hauptebene rein geometrisch ausgedrückt.

\Head{\HeadMark{1.1-h39}{Fünftes Kapitel. Vom Gleichgewichte zwischen Kräften im Raume überhaupt}Fünftes Kapitel.\NL Vom Gleichgewichte zwischen Kräften im Raume überhaupt.}
\Go{or-1.1-s57}{§. 57}. Zwei Kräfte, deren Richtungen nicht in einer Ebene liegen, sind nicht auf eine einzige Kraft reducirbar. Ein System von Kräften im Raume ist entweder im Gleichgewichte, oder lässt sich auf ein Paar, oder auf eine einzelne, oder auf zwei nicht in einer Ebene enthaltene Kräfte zurückbringen. --- \Go{or-1.1-s58}{§. 58}. Beim Gleichgewichte zwischen Kräften im Raume ist die algebraische Summe der Pyramiden, welche irgend eine Gerade zur gemeinschaftlichen Kante und die Kräfte zu gegenüberliegenden Kanten haben, gleich Null. --- \Go{or-1.1-s59}{§. 59}. Erklärung des Moments einer Kraft und des Moments eines Systems von Kräften in Bezug auf eine Axe. Ist das System im Gleichgewichte, so ist sein Moment in Bezug auf jede Axe Null. --- \Go{or-1.1-s60}{§. 60}. Beweis des umgekehrten Satzes. --- \Go{or-1.1-s61}{§. 61}. Aus den Sätzen der \Go{or-1.1-s59}{§§. 59}. \Go{or-1.1-s60}{60} lassen sich rückwärts die entsprechenden Sätze für Systeme von Kräften in einer Ebene und in einer geraden Linie herleiten. --- \Go{or-1.1-s62}{§. 62}. Analytische Bestimmung einer Kraft im Raume durch ihre Projectionen auf drei coordinirte Axen und durch die Coordinaten eines Punctes ihrer Richtung. --- \Go{or-1.1-s63}{§. 63}. Lehnsätze, den Inhalt einer Pyramide und dessen Vorzeichen betreffend. --- \Go{or-1.1-s64}{§. 64}. Den Inhalt einer Pyramide durch die Coordinaten ihrer Ecken auszudrücken. --- \Go{or-1.1-s65}{§. 65}. Analytischer Ausdruck des Moments eines Systems von Kräften im Raume. --- \Go{or-1.1-s66}{§. 66}. Durch Nullsetzung dieses Ausdrucks ergeben sich unmittelbar die Bedingungsgleichungen für das Gleichgewicht des Systems. --- \Go{or-1.1-s67}{§. 67}. Andere Herleitung dieser Gleichungen. Bedingungsgleichungen des Gleichgewichtes, wenn die Richtungen der Kräfte sich in einem Puncte begegnen. --- \Go{or-1.1-s68}{§. 68}. Ist ein System von Kräften im Raume im Gleichgewichte, so ist es auch die \NFolio{MB3}{12}Projection des Systems auf eine beliebig gelegte Ebene oder gerade Linie. --- \Go{or-1.1-s69}{§. 69}. Analytische Bestimmung der zwei Kräfte, auf welche sich ein System von Kräften im Raume im Allgemeinen reduciren lässt. Merkwürdige Beziehungen zwischen den Richtungen der beiden Kräfte. --- \Go{or-1.1-s70}{§. 70}. Untersuchung des Falles, wenn die zwei Kräfte ein Paar bilden. --- \Go{or-1.1-s71}{§§. 71}. \Go{or-1.1-s72}{72}. Entwickelung der Bedingungsgleichung, bei welcher das System auf eine einzige Kraft reducirbar ist. Merkwürdiger von \Sp{Chasles} entdeckter Satz.

\Sp{Vom Gleichgewichte zwischen parallelen Kräften im Raume.} \Go{or-1.1-s73}{§. 73}. Ein System paralleler Kräfte reducirt sich entweder auf eine einfache Kraft, oder auf ein Paar, oder ist im Gleichgewichte. Analytische Betrachtung dieser Fälle.

\Head{\HeadMark{1.1-h42}{Sechstes Kapitel. Weitere Ausführung der Theorie der Momente}Sechstes Kapitel.\NL Weitere Ausführung der Theorie der Momente.}
\Go{or-1.1-s74}{§. 74}. Gegenstand der folgenden Untersuchungen.

\Sp{Relationen zwischen Momenten, deren Axen sich in einem Puncte schneiden.} \Go{or-1.1-s75}{§. 75}. Jedes dieser Momente ist dem Sinus des Winkels proportional, der von der Axe mit einer dem Puncte zugehörigen Ebene gebildet wird; oder, was dasselbe ist: --- \Go{or-1.1-s76}{§. 76}. Durch jeden Punct lässt sich eine Kugelfläche beschreiben, so, dass das Moment jeder durch den Punct gehenden Axe dem von dieser Kugelfläche abgeschnittenen Theile der Axe proportional ist. --- \Go{or-1.1-s77}{§. 77}. Begriff der Linie des grössten Moments. --- \Go{or-1.1-s78}{§. 78}. Eigenschaft dieser Linie. --- \Go{or-1.1-s79}{§. 79}. Hieraus folgende Zusammensetzung von Kugeln und Kreisen, analog der Zusammensetzung von Kräften. --- \Go{or-1.1-s80}{§. 80}. Neuer darauf gegründeter Beweis für das Parallelogramm der Kräfte.

\Sp{Von den Axen der grössten Momente.} \Go{or-1.1-s81}{§. 81}. Vorläufige Betrachtungen. --- \Go{or-1.1-s82}{§. 82}. Entwickelung der Gesetze, nach welchen die Linie des grössten Moments vom\Sic{1} einem Puncte des Raumes zum anderen veränderlich ist. Hauptlinie eines Systems. --- \Go{or-1.1-s83}{§. 83}. Die Gleichungen für die Hauptlinie und den Werth des kleinsten unter den grössten Momenten zu finden.

\Sp{Von den Axen, deren Momente Null sind.} \Go{or-1.1-s84}{§. 84}. Alle durch einen Punct gehende Axen, für welche das Moment des Systems Null ist, liegen in einer Ebene: Nullebene des Punctes; und alle in einer Ebene liegende Axen, für welche das Moment Null ist, schneiden sich in einem Puncte: Nullpunct der Ebene. Folgerung dieses Satzes aus \Go{or-1.1-s82}{§. 82}. --- \Go{or-1.1-s85}{§. 85}. Einfacherer Beweis dieses Satzes, nachdem vorher durch elementare Betrachtungen gezeigt worden, dass in Bezug auf ein System von Kräften jedem Puncte eine durch ihn gehende Ebene und jeder Ebene ein in ihr liegender Punct entspricht etc. --- \Go{or-1.1-s86}{§§. 86}. \Go{or-1.1-s87}{87}. Weitere Entwickelung der Gesetze dieser Reciprocität zwischen Puncten und Ebenen. --- \Go{or-1.1-s88}{§. 88}. Anwendung der vorhergehenden Theorie auf um und in einander beschriebene Polyëder. Ein und dasselbe Polyëder kann zugleich um und in ein anderes beschrieben sein.

\Sp{Relationen zwischen Momenten, deren Axen beliebige Richtungen haben.} \Go{or-1.1-s89}{§. 89}. Aus den Momenten für drei Axen, welche sich in einem Puncte schneiden, das Moment für jede vierte denselben Punct treffende Axe zu finden. Lösung dieser Aufgabe durch Construction. --- \Go{or-1.1-s90}{§. 90}. Lösung durch Rechnung für den Fall, wenn die drei Axen, für welche die Momente gegeben sind, rechte Winkel mit einander machen. --- \Go{or-1.1-s91}{§§. 91}. \Go{or-1.1-s92}{92}. Gleichung zwischen den vier Momenten für beliebige Winkel \NFolio{MB3}{13}zwischen den Axen derselben. --- \Go{or-1.1-s93}{§. 93}. Gleichung zwischen den Momenten eines Systems, die sich auf beliebige Axen beziehen; nur müssen die Axen eine solche Lage gegen einander haben, dass sich Kräfte angeben lassen, welche, nach den Richtungen der Axen wirkend, sich das Gleichgewicht halten. --- \Go{or-1.1-s94}{§. 94}. Beispiele. --- \Go{or-1.1-s95}{§. 95}. Verhalten zwischen den Momenten für Axen, die in einer Ebene liegen, und für Axen, die einander parallel sind. --- \Go{or-1.1-s96}{§. 96}. Verschiedene Methoden, aus den Momenten dreier in einer Ebene liegender Axen das Moment für jede vierte Axe der Ebene zu finden. --- \Go{or-1.1-s97}{§. 97}. Je nachdem sich für die Richtungen gegebener Axen Kräfte, die im Gleichgewichte mit einander sind, angeben lassen oder nicht, findet auch zwischen den Momenten eines Systems in Bezug auf diese Axen Abhängigkeit oder keine statt. Gesetz dieser Abhängigkeit. --- \Go{or-1.1-s98}{§. 98}. Entwickelung der Aufgaben: zu 3, 4, 5 gegebenen Richtungen resp. eine 4., 5., 6. zu finden, welche resp. 1, 2, 3 andere gegebene Gerade schneidet, dergestalt, dass sich Kräfte angeben lassen, welche, nach diesen 4, 5, 6 Richtungen wirkend, sich das Gleichgewicht halten. Zu 7 gegebenen Richtungen lassen sich im Allgemeinen immer sich das Gleichgewicht haltende Kräfte finden. --- \Go{or-1.1-s99}{§. 99}. Bemerkungen zu diesen Aufgaben. Von vier sich das Gleichgewicht haltenden Kräften müssen die Richtungen, wenn sie nicht in einer Ebene enthalten sind, eine hyperboloidische Lage gegen einander haben. --- \Go{or-1.1-s100}{§. 100}. Aus dem Vorigen fliessende Bedingungen für die gegenseitige Lage von 2, 3, 4, 5, 6 Axen, wenn zwischen den auf sie bezogenen Momenten eines Systems eine Relation stattfinden soll. --- \Go{or-1.1-s101}{§. 101}. Zusätze. Ein System ist im Gleichgewichte, wenn seine Momente in Bezug auf sechs von einander unabhängige Axen einzeln Null sind. --- \Go{or-1.1-s102}{§§. 102}. \Go{or-1.1-s103}{103}. Noch ein anderes Verfahren, die Bedingungen für die gegenseitige Lage der Richtungen von 4, 5 oder 6 sich das Gleichgewicht halten sollenden Kräften und die Verhältnisse zwischen diesen Kräften zu finden. Erläuterung dieses Verfahrens an einem Systeme von 4 Kräften.

\Head{\HeadMark{1.1-h48}{Siebentes Kapitel. Von den Mittelpuncten der Kräfte}Siebentes Kapitel.\NL Von den Mittelpuncten der Kräfte.}
\Go{or-1.1-s104}{§. 104}. Allgemeiner Begriff des Mittelpunctes von Kräften.

I. \Sp{Von dem Mittelpuncte paralleler Kräfte.} \Go{or-1.1-s105}{§. 105}. Jedes System paralleler Kräfte, welche eine einfache Resultante haben, hat einen Mittelpunct. Bestimmung desselben durch Construction. --- \Go{or-1.1-s106}{§. 106}. Lage des Mittelpunctes von 2, 3, 4 parallelen Kräften gegen die Angriffspuncte derselben. --- \Go{or-1.1-s107}{§. 107}. Betrachtung der Fälle, wenn das System ein Paar zur Resultante hat, oder im Gleichgewichte ist. --- \Go{or-1.1-s108}{§. 108}. Analytische Bestimmung des Mittelpunctes. --- \Go{or-1.1-s109}{§. 109}. Folgerungen.

\Sp{Vom Schwerpunkte.} \Go{or-1.1-s110}{§. 110}. Erklärung von Schwerpunct, Schwerkraft, Gewicht, Masse, Dichtigkeit. --- \Go{or-1.1-s111}{§. 111}. Allgemeine Ausdrücke für die Coordinaten des Schwerpunctes eines Körpers, einer Fläche und einer Linie. --- \Go{or-1.1-s112}{§. 112}. Elementare Bestimmung des Schwerpunctes einer geraden Linie, eines Parallelogramms, eines Parallelepipedums, eines Dreiecks, eines dreiseitigen Prisma und einer dreiseitigen Pyramide mit Hülfe des Archimedischen Grundsatzes, dass ähnliche Figuren ähnlich liegende Schwerpuncte haben. --- \Go{or-1.1-s113}{§. 113}. Bestimmung des Schwerpunctes eines ebenen Vierecks; merkwürdige Eigenschaften desselben.

II. \Sp{Von dem Mittelpuncte nicht paralleler in einer Ebene} \NFolio{MB3}{14}\Sp{wirkender Kräfte.} \Go{or-1.1-s114}{§. 114}. Es wird hierbei vorausgesetzt, dass bei der Verrückung des Körpers die Ebene der Kräfte nur in sich selbst gedreht oder verschoben wird. --- \Go{or-1.1-s115}{§. 115}. Jedes System von Kräften in einer Ebene, welches auf eine Kraft reducirbar ist, hat einen Mittelpunct. Bestimmung desselben durch Construction. --- \Go{or-1.1-s116}{§§. 116}. \Go{or-1.1-s117}{117}. Die Ordnung, in welcher man bei dieser Construction die Kräfte nach und nach in Betracht zieht, ist willkürlich; hieraus entspringende geometrische Sätze, an ein Viereck beschriebene Kreise betreffend. --- \Go{or-1.1-s118}{§§. 118}. \Go{or-1.1-s119}{119}. Verallgemeinerung dieser Sätze durch Betrachtung eines Systems von Puncten und eines Systems ihnen entsprechender Kreise. --- \Go{or-1.1-s120}{§§. 120}. \Go{or-1.1-s121}{121}. Noch eine Methode, den Mittelpunct durch Construction zu finden; neue daraus abgeleitete geometrische Sätze. --- \Go{or-1.1-s122}{§§. 122}--\Go{or-1.1-s125}{125}. Analytische Bestimmung der Art, auf welche sich die Wirkung eines in einer Ebene enthaltenen Systems von Kräften ändert, wenn die Ebene in sich selbst gedreht wird. Werthe der Coordinaten des Mittelpunctes.

\Head{\HeadMark{1.1-h53}{Achtes Kapitel. Von den Axen des Gleichgewichtes}Achtes Kapitel.\NL Von den Axen des Gleichgewichtes.}
\Go{or-1.1-s126}{§. 126}. Zweck der nächstfolgenden Untersuchungen. --- \Go{or-1.1-s127}{§. 127}. Die Bedingungsgleichungen, bei denen zwischen Kräften, die, auf einen Körper nach beliebigen Richtungen wirkend, sich das Gleichgewicht halten, auch dann noch Gleichgewicht besteht, wenn die Lage des Körpers geändert wird, und die Kräfte auf die anfänglichen Angriffspuncte parallel mit ihren anfänglichen Richtungen zu wirken fortfahren. --- \Go{or-1.1-s128}{§§. 128}. \Go{or-1.1-s129}{129}. Geometrische Bedeutung der eingeführten Hülfsgrössen. --- \Go{or-1.1-s130}{§§. 130}. \Go{or-1.1-s131}{131}. Entwickelung des Begriffs einer Axe des Gleichgewichtes, als einer Axe von der Eigenschaft, dass, wenn der Körper um sie gedreht wird, das anfängliche Gleichgewicht fortdauert. Bedingungsgleichung, bei welcher einem Systeme von Kräften eine Gleichgewichtsaxe zukommt. --- \Go{or-1.1-s132}{§. 132}. Einfacher Ausdruck der Bedingungen, unter welchen ein System eine Gleichgewichtsaxe von gegebener Richtung hat. --- \Go{or-1.1-s133}{§. 133}. Geometrischer Beweis dieser Bedingungen. --- \Go{or-1.1-s134}{§. 134}. Gibt es bei einem Systeme zwei Gleichgewichtsaxen, so sind es auch alle diejenigen Axen, welche mit ersteren beiden einer und derselben Ebene parallel laufen. Ist ein Körper in vier verschiedenen Lagen im Gleichgewichte, so ist er es im Allgemeinen auch in jeder fünften.

\Go{or-1.1-s135}{§. 135}. Wie zu einem Systeme von Kräften, das im Gleichgewichte ist, aber keine Axe des Gleichgewichtes besitzt, zwei neue das Gleichgewicht nicht störende Kräfte immer hinzugefügt werden können, so dass das System eine Gleichgewichtsaxe von gegebener Richtung erhält. --- \Go{or-1.1-s136}{§. 136}. Zusätze und geometrische Erläuterungen.

\Go{or-1.1-s137}{§. 137}. Wie zu einem Systeme von Kräften, welche nicht im Gleichgewichte sind, zwei Kräfte hinzugefügt werden können, dass ein auch bei der Drehung um eine gegebene Axe fortdauerndes Gleichgewicht entsteht. --- \Go{or-1.1-s138}{§. 138}. Statt die Axe als gegeben anzunehmen, kann man die Bedingung hinzusetzen, dass die Angriffspuncte der zwei hinzuzufügenden Kräfte in der Axe liegen sollen. Eine also bestimmte Axe heisse eine Hauptaxe der Drehung. Eigenschaft derselben. --- \Go{or-1.1-s139}{§. 139}. Jedes System von Kräften, das weder im Gleichgewichte, noch auf ein Paar reducirbar ist, hat im Allgemeinen entweder zwei Hauptaxen der Drehung, oder keine. --- \Go{or-1.1-s140}{§§. 140}. \Go{or-1.1-s141}{141}. Bestimmung der zwei Hauptaxen bei einem nur aus zwei Kräften bestehenden \NFolio{MB3}{15}Systeme. --- \Go{or-1.1-s142}{§. 142}. Hiernach können auch von drei oder mehreren Kräften, die mit einer Ebene parallel sind, die zwei Hauptaxen gefunden werden. Es wird hieraus gefolgert, dass wenn von Kräften, die derselben Ebene parallel sind, jede nach denselben zwei mit der Ebene parallelen Richtungen zerlegt wird, die zwei Mittelpuncte der mit der einen und mit der anderen Richtung parallelen Kräfte immer in derselben Geraden liegen, wie auch die zwei Richtungen angenommen werden. --- \Go{or-1.1-s143}{§. 143}. Beweis dieses Satzes für Kräfte, welche in einer Ebene enthalten sind, ohne Anwendung der Theorie der Hauptaxen. --- \Go{or-1.1-s144}{§. 144}. Ausdehnung des Satzes auf Kräfte, die nach beliebigen Richtungen im Raume wirken. --- \Go{or-1.1-s145}{§. 145}. Hieraus entstehen die Begriffe von Centrallinie und Centralebene eines Systems; --- \Go{or-1.1-s146}{§. 146}. Centrallinie der Centralebene, Centralpunct der Centrallinie. --- \Go{or-1.1-s147}{§. 147}. Beziehungen, die bei einem Systeme von Kräften in einer Ebene zwischen der Centrallinie, dem Centralpuncte und den beiden Hauptaxen stattfinden. --- \Go{or-1.1-s148}{§. 148}. Analoge Beziehungen bei einem Systeme von Kräften im Raume. --- \Go{or-1.1-s149}{§§. 149}. \Go{or-1.1-s150}{150}. Merkwürdige Beziehungen in dem speciellen Falle, wenn das System im Raume sich auf eine einzige Kraft reduciren lässt. Ein solches System hat stets zwei Hauptaxen. Es gibt nämlich in der Richtung seiner Resultante zwei Puncte und zwei durch sie gehende Axen von der Eigenschaft, dass das durch Befestigung des einen oder anderen Punctes entstehende Gleichgewicht bei Drehung des Körpers um die dem Puncte zugehörige Axe fortdauert.

\Go{or-1.1-s151}{§. 151}. Ist ein System nicht anders, als auf zwei Kräfte reducirbar, so kann für jede Richtung eine ihr parallele Axe gefunden werden, von der Beschaffenheit, dass durch Befestigung derselben Gleichgewicht entsteht und bei Drehung des Körpers um dieselbe fortdauert. --- \Go{or-1.1-s152}{§. 152}. Zusätze.

\Go{or-1.1-s153}{§§. 153}. \Go{or-1.1-s154}{154}. Untersuchung der Bedingungen, unter welchen einem Systeme, das mit einem Paare gleiche Wirkung hat, Hauptaxen der Drehung zukommen.

\Head{\HeadMark{1.1-h59}{Neuntes Kapitel. Von der Sicherheit des Gleichgewichtes}Neuntes Kapitel.\NL Von der Sicherheit des Gleichgewichtes.}
\Go{or-1.1-s155}{§. 155}. Begriff der Sicherheit und Unsicherheit des Gleichgewichtes. --- \Go{or-1.1-s156}{§§. 156}. \Go{or-1.1-s157}{157}. Das Gleichgewicht zwischen nur zwei Kräften ist sicher oder unsicher, jenachdem die Kräfte ihre Angriffspuncte von einander zu entfernen oder einander zu nähern streben. Dauerndes Gleichgewicht. --- \Go{or-1.1-s158}{§§. 158}. \Go{or-1.1-s159}{159}. Bestimmung der Merkmale, bei welchen das Gleichgewicht zwischen parallelen Kräften sicher, dauernd, oder unsicher ist. --- \Go{or-1.1-s160}{§§. 160}. \Go{or-1.1-s161}{161}. Dieselbe Untersuchung für das Gleichgewicht zwischen Kräften in einer Ebene und in Bezug auf eine solche Verrückung des Körpers, bei welcher die Ebene sich parallel bleibt.

\Go{or-1.1-s162}{§. 162}. Dem Gleichgewichte eines und desselben Systems kann nach der Verschiedenheit der Verrückung des Körpers Sicherheit und Unsicherheit zugleich zukommen. --- \Go{or-1.1-s163}{§. 163}. Analytische Bestimmung der Beschaffenheit des Gleichgewichtes zwischen Kräften, die auf einen Körper nach beliebigen Richtungen im Raume wirken, bei Drehung des Körpers um eine ihrer Richtung nach gegebene Axe. --- \Go{or-1.1-s164}{§. 164}. Durch Construction geführter Beweis, dass das Gleichgewicht von einerlei Beschaffenheit mit dem Gleichgewichte der auf eine die Drehungsaxe normal schneidende Ebene projicirten Kräfte ist. --- \Go{or-1.1-s165}{§. 165}. Vom neutralen Gleichgewichte. --- \Go{or-1.1-s166}{§§. 166}. \Go{or-1.1-s167}{167}. Entwickelung der Bedingungen, unter welchen das Gleichgewicht für \NFolio{MB3}{16}alle Axen von einerlei Beschaffenheit ist. --- \Go{or-1.1-s168}{§. 168}. Noch einige bemerkenswerthe Relationen zwischen den hierbei eingeführten Hülfsgrössen. --- \Go{or-1.1-s169}{§. 169}. Im allgemeinen Falle werden von allen durch einen Punct gehenden Axen die des sicheren Gleichgewichtes von denen des unsicheren durch eine Kegelfläche des zweiten Grades abgesondert; für diejenigen Axen, welche die Kegelfläche selbst bilden, ist das Gleichgewicht neutral. --- \Go{or-1.1-s170}{§§. 170}. \Go{or-1.1-s171}{171}. Untersuchung der Sicherheit des Gleichgewichtes, wenn das System der Kräfte Axen des Gleichgewichtes hat.

\Head{\HeadMark{1.1-h62}{Zehntes Kapitel. Von den Maximis und Minimis beim Gleichgewichte}Zehntes Kapitel.\NL Von den Maximis und Minimis beim Gleichgewichte.}
\Go{or-1.1-s172}{§. 172}. Analogie zwischen der Sicherheit und Unsicherheit des Gleichgewichtes und der Natur der grössten und kleinsten Werthe einer veränderlichen Grösse. --- \Go{or-1.1-s173}{§. 173}. Für ein System von zwei Kräften wird eine Function der Coordinaten der Angriffspuncte der Kräfte entwickelt, welche beim Gleichgewichte des Systems ein Maximum oder Minimum ist, und zwar ersteres beim sicheren, letzteres beim unsicheren Gleichgewichte. --- \Go{or-1.1-s174}{§. 174}. Entwickelung der analogen Functionen für ein System von mehreren Kräften in einer Ebene und --- \Go{or-1.1-s175}{§§. 175}. \Go{or-1.1-s176}{176}. für ein System von Kräften im Raume überhaupt.

\Sp{Das Princip der virtuellen Geschwindigkeiten.} \Go{or-1.1-s177}{§. 177}. Folge dieses Princips aus der Function, welche beim Gleichgewichte ein Maximum oder ein Minimum ist. --- \Go{or-1.1-s178}{§. 178}. Elementarer Beweis des Princips. --- \Go{or-1.1-s179}{§. 179}. Beweis des umgekehrten Satzes, dass, wenn die Gleichung zwischen den virtuellen Geschwindigkeiten bei jeder Verrückung des Körpers erfüllt wird, Gleichgewicht herrscht. --- \Go{or-1.1-s180}{§. 180}. Mit Hülfe des Princips der virtuellen Geschwindigkeiten können alle Aufgaben der Statik in Rechnung gesetzt und gelöst werden. Kurze Andeutung des hierbei von \Sp{Lagrange} beobachteten Verfahrens. --- \Go{or-1.1-s181}{§. 181}. Erläuterung dieses Verfahrens durch Entwickelung der Bedingungen für das Gleichgewicht eines einzigen frei beweglichen Körpers. --- \Go{or-1.1-s182}{§. 182}. Es wird hieraus umgekehrt die Function in \Go{or-1.1-s163}{§. 163} abgeleitet, welche durch ihren positiven oder negativen Werth zu erkennen gibt, ob das Gleichgewicht in Bezug auf eine gegebene Axendrehung sicher oder unsicher ist. --- \Go{or-1.1-s183}{§. 183}. Aus den Formeln in \Go{or-1.1-s181}{§. 181} hergeleitete Theorie der Zusammensetzung unendlich kleiner Drehungen. Diese Zusammensetzung geschieht ganz auf dieselbe Weise, auf welche Kräfte zu einer Resultante mit einander verbunden werden. Analogie zwischen Kräften und Drehungen in Bezug auf Paare und Momente.

\Sp{Das Princip der kleinsten Quadrate.} \Go{or-1.1-s184}{§. 184}. Wird zu dem beweglichen Systeme der Angriffspuncte von Kräften ein zweites System von eben so viel unbeweglichen Puncten hinzugefügt, so dass die Entfernungen der letzteren von den ersteren ihrer Richtung und Grösse nach die Kräfte ausdrücken, so ist die Summe der Quadrate dieser Entfernungen beim Gleichgewichte ein Maximum oder Minimum. Der umgekehrte Satz. --- \Go{or-1.1-s185}{§. 185}. Sind die gedachten Entfernungen unendlich klein, so ist die Summe ihrer Quadrate stets ein Minimum. --- \Go{or-1.1-s186}{§. 186}. Diese Summe wächst bei einer unendlich kleinen Verrückung des beweglichen Systems um die Summe der Quadrate der beschriebenen Wege. --- \Go{or-1.1-s187}{§. 187}. Anwendung hiervon auf die einfachsten Fälle.

\ShortRule
\Needspace{13\baselineskip}
\NFolio{MB3}{17}\Head{\HeadMark{1.1-h67}{Erster Theil. Gesetze des Gleichgewichtes zwischen Kräften, welche auf einen einzigen festen Körper wirken}Erster Theil.\NL Gesetze des Gleichgewichtes zwischen Kräften, welche auf einen einzigen festen Körper wirken.}
\ShortRule
\NFolio{MB3}{19}\Head{\HeadMark{1.1-h69}{Erstes Kapitel. Allgemeine Sätze vom Gleichgewichte}Erstes Kapitel.\NL Allgemeine Sätze vom Gleichgewichte.}
\SecKey{1.1-s1}§. 1. Ein ruhender Körper kann nicht von selbst sich zu bewegen anfangen. Die Ursache der Bewegung eines vorher ruhenden Körpers muss daher eine äussere sein. Diese äussere Ursache der Bewegung nennt man \Sp{Kraft}.

Nicht immer wird durch die Wirkungen von Kräften auf einen oder mehrere in Verbindung mit einander stehende Körper Bewegung erzeugt. Es kann auch geschehen, dass die Wirkungen der Kräfte sich gegenseitig aufheben. Dieser Zustand der Ruhe, welcher ungeachtet mehrfacher Veranlassung zur Bewegung stattfindet, heisst \Sp{Gleichgewicht}, und die Wissenschaft der Bedingungen, unter welchen die auf einen, oder mehrere mit einander verbundene, Körper wirkenden Kräfte im Gleichgewichte sind, wird die \Sp{Statik} genannt.

\SecKey{1.1-s2}§. 2. Im Vorliegenden werden wir die Bedingungen des Gleichgewichtes nur bei \Sp{festen} Körpern, d. h. bei denen in Untersuchung ziehen, bei welchen die gegenseitigen Entfernungen ihrer Theilchen durch keine Kraft geändert werden können. Allerdings ist dieser Begriff von Festigkeit nur ideal, indem es keinen Körper in der Natur gibt, dessen Gestalt durch die Einwirkung von Kräften nicht in etwas, sei es auch noch so unmerklich, geändert würde. Die Resultate, zu denen wir unter der Annahme solch einer idealen Festigkeit durch die Theorie gelangen, werden daher durch keine Erfahrung vollkommen bestätigt werden. Indessen wird von diesen Resultaten die Erfahrung um so weniger abweichen, je weniger die dabei angewendeten Körper von jener idealen Festigkeit sich entfernen.

Uebrigens werden wir in diesem ersten Theile der Statik das Gleichgewicht nur an einem einzigen, mit keinem anderen in Berührung \NFolio{MB3}{20}stehenden und somit frei beweglichen, festen Körper betrachten. Ein solcher ist daher in dem Nächstfolgenden, auch wenn er nicht besonders erwähnt wird, stets als vorausgesetzt anzunehmen.

\SecKey{1.1-s3}§. 3. Derjenige Punct eines Körpers, den eine auf den Körper wirkende Kraft zunächst in Bewegung zu setzen strebt, heisst \Sp{der Angriffspunct der Kraft}. Die Richtung aber, nach welcher sich dieser Punct, wäre er ohne Verbindung mit dem Körper, durch die Kraft getrieben, bewegen würde, nennt man \Sp{die Richtung der Kraft}.

Ausser dem Angriffspuncte und der Richtung ist bei jeder Kraft noch ihre \Sp{Intensität} oder \Sp{Stärke} zu berücksichtigen, eine Grösse, deren Begriff hier noch nicht näher bestimmt werden kann, sondern erst im weiteren Fortgange dieses Kapitels durch die Principien des Gleichgewichtes selbst seine Bestimmung erhalten wird.

\SecKey{1.1-s4}§. 4. I. \Sp{Grundsatz.} \emph{An einem frei beweglichen Puncte, auf welchen eine Kraft wirkt, kann immer eine zweite, der ersteren das Gleichgewicht haltende Kraft angebracht werden, und diese zweite muss, wenn Gleichgewicht stattfinden soll, eine der ersteren entgegengesetzte Richtung haben.}

Nicht je zwei auf einen frei beweglichen Punct nach entgegengesetzten Richtungen wirkende Kräfte halten einander das Gleichgewicht. Geschieht dieses aber, so sollen die Kräfte \Sp{ihrer Intensität nach einander gleich}, oder schlechthin einander \Sp{gleich} genannt werden.

Wenn von drei Kräften die erste und zweite, an einem Puncte nach entgegengesetzten Richtungen angebracht, mit einander im Gleichgewichte sind, und wenn dasselbe auch von der zweiten und dritten gilt, so gilt es auch von der ersten und dritten; oder kürzer:

II. \Sp{Grundsatz.} \emph{Zwei Kräfte, deren jede einer dritten gleich ist, sind einander selbst gleich.}

III. \Sp{Grundsatz.} \emph{Ist von zwei oder mehreren auf einen Körper wirkenden Systemen von Kräften jedes für sich im Gleichgewichte, so sind es auch die Kräfte aller Systeme in Vereinigung.}

IV. \Sp{Grundsatz.} \emph{Wenn zwischen mehreren auf einen Körper wirkenden Kräften Gleichgewicht stattfindet, und eine Anzahl derselben für sich im Gleichgewichte ist, so herrscht auch zwischen den übrigen, für sich genommen, Gleichgewicht.}

\SecKey{1.1-s5}§. 5. \Sp{Folgerungen.} \emph{a}) Hält eine Kraft \(p\) einem Systeme \(S\) \NFolio{MB3}{21}zweier oder mehrerer Kräfte das Gleichgewicht, so ist auch jede andere der Kraft \(p\) gleiche Kraft \(q\), wenn sie an dem Angriffspuncte \(A\) von \(p\) und nach der Richtung von \(p\) angebracht wird, mit \(S\) im Gleichgewichte. Denn sei \(r\) eine zweite der Kraft \(p\), also nach \Go{or-1.1-s4}{§. 4}, II auch der Kraft \(q\), gleiche Kraft. Man bringe \(q\) in \(A\) nach der Richtung von \(p\), und \(r\) ebendaselbst nach der entgegengesetzten Richtung, an. Alsdann ist \(q\) mit \(r\) im Gleichgewichte, und es wird folglich das Gleichgewicht zwischen \(p\) und \(S\) dadurch nicht gestört (\Go{or-1.1-s4}{§. 4}, III). Bei dem nunmehrigen Systeme von \(p\), \(q\), \(r\), \(S\) sind aber auch \(p\) und \(r\) im Gleichgewichte; folglich muss auch zwischen \(q\) und \(S\) Gleichgewicht stattfinden (\Go{or-1.1-s4}{§. 4}, IV).

\emph{b}) Halten sich mehrere Kräfte \(p\), \(q\), \(r\), \(\ldots\) das Gleichgewicht, so besteht dasselbe auch zwischen Kräften \(p'\), \(q'\), \(r'\), \(\ldots\), die den ersteren resp. gleich sind und auf die Angriffspuncte der ersteren nach entgegengesetzten Richtungen wirken. Denn lässt man \(p'\), \(q'\), \(r'\), \(\ldots\) mit \(p\), \(q\), \(r\), \(\ldots\) zugleich wirken, so ist \(p'\) mit \(p\), \(q'\) mit \(q\), u. s. w. besonders im Gleichgewichte; folglich sind es auch \(p\), \(q\), \(r\), \(\ldots\) und \(p'\), \(q'\), \(r'\), \(\ldots\) in Vereinigung (\Go{or-1.1-s4}{§. 4}, III). Weil aber \(p\), \(q\), \(r\), \(\ldots\) für sich im Gleichgewichte sind, so herrscht dasselbe auch zwischen \(p'\), \(q'\), \(r'\), \(\ldots\) (\Go{or-1.1-s4}{§. 4}, IV).

In dem System von \(p'\), \(q'\), \(r'\), \(\ldots\) kann nach \emph{a}) für \(p'\) die ihr gleiche Kraft \(p\) nach der Richtung von \(p'\), und eben so \(q\) für \(q'\) nach der Richtung von \(q'\), u. s. w. gesetzt werden. Hiernach lässt sich der voranstehende Satz auch also ausdrücken:

\emph{Das Gleichgewicht zwischen mehreren Kräften wird nicht unterbrochen, wenn man jede Kraft an ihrem Angriffspuncte nach einer, ihrer anfänglichen entgegengesetzten Richtung anbringt.}

\emph{c}) Bezeichne \(P\) ein System von Kräften, und \(P'\) ein zweites, in welchem die Angriffspuncte und Intensitäten der Kräfte dieselben wie im ersten, die Richtungen aber die entgegengesetzten sind. In derselben gegenseitigen Beziehung stehen die Systeme \(Q\) und \(Q'\), \(S\) und \(S'\). Ist nun 1) \(P\) mit \(Q\) und 2) \(P\) mit \(S\) im Gleichgewichte, so ist es auch \(Q'\) mit \(S\). Denn wegen 1) ist nach \emph{b}) \(P'\) mit \(Q'\) im Gleichgewichte, folglich sind wegen 2) nach \Go{or-1.1-s4}{§. 4}, III \(P'\), \(Q'\), \(P\), \(S\) zusammen im Gleichgewichte. Es sind aber die Systeme \(P\) und \(P'\) für sich im Gleichgewichte, weil sie zusammen aus Paaren von einander gleichen Kräften bestehen, die auf einerlei Punct einander entgegen wirken. Mithin müssen nach \Go{or-1.1-s4}{§. 4}, IV auch \(Q'\) und \(S\) sich das Gleichgewicht halten.

Da endlich nach \emph{a}) statt \(Q'\) die Kräfte des Systems \(Q\) selbst, nach entgegengesetzten Richtungen genommen, gesetzt werden können, \NFolio{MB3}{22}so lässt sich der eben erwiesene Satz folgendergestalt aussprechen:

\emph{Wenn von zwei Systemen von Kräften (\(Q\) und \(S\)) jedes mit einem dritten (\(P\)) im Gleichgewichte ist, so sind sie es auch unter sich, nachdem die Kräfte des einen (\(Q\)) an ihren Angriffspuncten nach entgegengesetzten Richtungen angebracht worden.}

\SecKey{1.1-s6}§. 6. Zwei auf einen Körper wirkende Systeme von Kräften nenne man \Sp{gleichwirkend}, wenn das eine, nachdem die Richtungen seiner Kräfte in die entgegengesetzten verwandelt worden, dem anderen das Gleichgewicht hält. So sind, mit Anwendung der vorigen Bezeichnung, die Systeme \(P'\) und \(Q\), oder \(P'\) und \(S\), sowie \(P\) und \(S'\), gleichwirkend, wenn \(P\) mit \(Q\), oder \(P\) mit \(S\) im Gleichgewichte ist; und eben so sind \(Q\) und \(S\) gleichwirkend, wenn \(Q'\) und \(S\), also auch \(Q\) und \(S'\) sich das Gleichgewicht halten.

Mit Hülfe dieser Benennung lässt sich der Satz in \Go{or-1.1-s5}{§. 5}, \emph{c} auf mehrfache Weise ausdrücken:

1) \emph{Zwei Systeme von Kräften (\(Q\) und \(S\)), deren jedes mit einem dritten (\(P\)) im Gleichgewichte ist, sind von gleicher Wirkung;}

und umgekehrt:

2) \emph{Sind zwei Systeme (\(P\) und \(S'\)) gleichwirkend, so ist mit jedem dritten Systeme (\(Q\)), mit welchem das eine (\(P\)) das Gleichgewicht hält, auch das andere (\(S'\)) im Gleichgewichte; d. i.: Gleichwirkende Systeme können in Bezug auf das Gleichgewicht für einander gesetzt werden.}

3) \emph{Zwei Systeme (\(Q\) und \(S\)), deren jedes einem dritten (\(P'\)) gleichwirkend ist, sind es auch unter sich.}

\SecKey{1.1-s7}§. 7. Eben so, wie ganze Systeme, können auch einzelne Kräfte unter sich und mit Systemen einerlei Wirkung haben. Sollen zwei einzelne Kräfte gleichwirkend sein, so muss, nach der vorhergehenden Definition gleichwirkender Systeme, die eine, in entgegengesetzter Richtung genommen, der anderen das Gleichgewicht halten. Es müssen folglich beide, wenn sie auf einen und denselben Punct des Körpers wirken, einerlei Richtung und gleiche Intensität haben.

Eine einzelne Kraft, welche mit einem Systeme von zwei oder mehreren Kräften gleichwirkend ist, heisst die \Sp{Resultante} des Systems.

\emph{Hat daher ein System eine Resultante, und wird diese mit entgegengesetzter Richtung als neue Kraft dem Systeme hinzugefügt, so kommt dadurch das System ins Gleichgewicht. Und umgekehrt: ist ein System im Gleichgewichte, so ist jede Kraft desselben, nach entgegengesetzter Richtung genommen, die Resultante der jedesmal übrigen.}

\NFolio{MB3}{23}Ist die Kraft \(p\) die Resultante des Systems \(S\), und soll auch die Kraft \(q\) als Resultante von \(S\) gelten können, so müssen nach \Go{or-1.1-s6}{§. 6}, 3 \(p\) und \(q\) gleichwirkend sein und folglich, wenn sie auf einerlei Punct wirken, einerlei Richtung und gleiche Intensität haben.

\emph{Einem Systeme von Kräften können daher nicht zwei Resultanten zukommen, die, auf denselben Punct wirkend, an Intensität oder Richtung verschieden wären. Und ebenso müssen zwei Kräfte, deren jede auf denselben Punct wirkend mit demselben Systeme das Gleichgewicht hält, gleiche Intensität und einerlei Richtung haben.}

\SecKey{1.1-s8}§. 8. Aus jedem Systeme von mehr als zwei Kräften, welche im Gleichgewichte sind, lassen sich immer auf mehrfache Weise zwei gleichwirkende Systeme bilden, indem man zu dem einen System einen beliebigen Theil der Kräfte des anfänglichen Systems nach entgegengesetzten Richtungen nimmt, und das andere System aus den übrigen Kräften mit nicht veränderten Richtungen bestehen lässt. Man kann daher die \Sp{Statik} auch (vergl. \Go{or-1.1-s1}{§. 1}) als die Wissenschaft betrachten, welche lehrt, unter welchen Bedingungen zwei Systeme von Kräften gleiche Wirkung mit einander haben, und wie ein gegebenes System in ein anderes von gleicher Wirkung verwandelt werden kann, --- auf ähnliche Art wie die mathematische Analysis in Bezug auf Grössen überhaupt die aus ihnen zusammengesetzten Ausdrücke mit einander vergleichen und umformen lehrt.

Sind aber zwei Systeme in statischer Rücksicht von einerlei Wirkung, so sind sie es auch in dynamischer, d. h. sie bringen einerlei Bewegung hervor, wie dies ganz leicht mit Zuziehung des Grundsatzes erhellt, dass die Bewegung eines Körpers durch Hinzufügung oder Wegnahme von Kräften, die unter sich im Gleichgewichte sind, nicht geändert wird. Die Statik ist hiernach die nothwendige Vorbereitungswissenschaft zu der \Sp{Bewegungslehre} oder \Sp{Dynamik}, indem sie die vorgegebenen Kräfte dergestalt mit einander verbinden, oder in andere verwandeln lehrt, dass daraus mittelst der Principien der Dynamik die bewirkten Bewegungen am einfachsten hergeleitet werden können.

\SecKey{1.1-s9}§. 9. V. \Sp{Grundsatz.} \emph{Wenn Kräfte in beliebiger Anzahl einen gemeinschaftlichen Angriffspunct haben und nicht im Gleichgewichte sind, so kann dieses immer durch Hinzufügung einer neuen auf denselben Punct wirkenden Kraft hergestellt werden;}

\noindent oder:

\emph{Ein System von Kräften, die auf einen und denselben Punct wirken} \NFolio{MB3}{24}\emph{und nicht im Gleichgewichte sind, hat eine auf denselben Punct wirkende Resultante.}

\Sp{Zusätze.} \emph{a}) Die Richtung und Stärke jener das Gleichgewicht haltenden Kraft oder dieser Resultante ist aus den Kräften des Systems nur auf eine Weise bestimmbar (\Go{or-1.1-s7}{§. 7}). Fallen daher die Richtungen sämmtlicher Kräfte in dieselbe gerade Linie, so ist darin auch die Richtung ihrer Resultante enthalten, indem sonst, wenn die Resultante mit dieser Linie einen Winkel bildete, jede andere Gerade, welche mit der Linie denselben Winkel macht, die Richtung der Resultante sein könnte.

\emph{b}) Aus gleichem Grunde ist von zwei Kräften \(p\) und \(q\), die einerlei Angriffspunct \(A\) haben und mit einander einen Winkel bilden, die ihnen das Gleichgewicht haltende Kraft \(r\), folglich auch ihre Resultante, in der Ebene des Winkels enthalten. Denn seien (vergl. \Go{or-fig-MB3_024.1}{Fig. 1}) \(AP\), \(AQ\), \(AR\) die Richtungen von \(p\), \(q\), \(r\), so müssen, auch wenn diese Linien über \(A\) hinaus nach \(P'\), \(Q'\), \(R'\) verlängert werden, die Kräfte \(p\), \(q\), \(r\) nach den Richtungen \(AP'\), \(AQ'\), \(AR'\) im Gleichgewichte sein (\Go{or-1.1-s5}{§. 5}, \emph{b}). Man drehe nun das System letzterer drei Richtungen in der Ebene des Winkels \(P'AQ'\) um \(A\) herum, bis \(AP'\) in \(AP\) fällt, so fällt \(AQ'\) in \(AQ\); \(AR'\) aber muss in \(AR\) fallen, indem, wenn \(AR'\) nicht die Richtung \(AR\), sondern irgend eine andere \(AS\) erhielte, die nach \(AP\) und \(AQ\) wirkenden Kräfte \(p\) und \(q\) sowohl durch eine nach \(AR\) als durch eine nach \(AS\) gerichtete Kraft ins Gleichgewicht gebracht werden könnten, welches nicht möglich ist (\Go{or-1.1-s7}{§. 7}). Die Richtung \(AR'\) fällt aber nach der Drehung ersichtlich nur dann, und dann immer, mit \(AR\) zusammen, wenn \(AR\) in der Ebene \(PAQ\) enthalten ist.

\Figs{\OneFig{MB3_024.1}{1}}
\emph{c}) Sind zwei auf einen Punct \(A\) wirkende Kräfte \(p\) und \(q\) einander gleich, so wird der Winkel ihrer Richtungen \(AP\) und \(AQ\) von ihrer Resultante halbirt. Denn man vertausche die Kräfte, indem man \(p\) nach \(AQ\) und \(q\) nach \(AP\) wirken lässt, so wird die Resultante nunmehr mit \(AQ\) denselben Winkel machen, den sie vorher mit \(AP\) bildete. Da aber \(p\) und \(q\) einander gleich sein sollen, so ist durch diese Vertauschung das System der beiden Kräfte, folglich auch ihre Resultante, unverändert geblieben. Die Resultante muss daher mit \(AP\) und \(AQ\) gleiche Winkel machen, d. i. den Winkel \(PAQ\) halbiren.

\SecKey{1.1-s10}\NFolio{MB3}{25}§. 10. VI. \Sp{Grundsatz.} \emph{Zwischen Kräften, die auf einen und denselben Punct nach einerlei Richtung wirken, gibt es kein Gleichgewicht.}

Die ihnen das Gleichgewicht haltende Kraft hat daher die entgegengesetzte Richtung, und ihre Resultante mit ihnen selbst einerlei Richtung.

VII. \Sp{Grundsatz.} \emph{Wenn die Richtungen zweier auf einen Punct wirkender Kräfte einen Winkel bilden, so fällt die Richtung der Kraft, welche zum Gleichgewichte erforderlich ist, in den Scheitelwinkel, also die Richtung der Resultante in den Winkel selbst.}

\SecKey{1.1-s11}§. 11. \Sp{Die Intensität} einer Kraft nennt man das \Sp{Doppelte}, \Sp{Dreifache} u. s. w. \Sp{der Intensität} einer anderen Kraft, oder geradezu die eine Kraft das Doppelte, Dreifache u. s. w. der anderen, wenn sie von zwei, drei u. s. w. Kräften, welche einzeln der anderen gleich sind und auf einen Punct nach einerlei Richtung wirken, die Resultante ist.

Zwei Kräfte \(P\) und \(Q\), sagt man hiernach, verhalten sich wie die ganzen Zahlen \(p\) und \(q\), wenn es eine dritte Kraft gibt, von welcher \(P\) das \(p\)-fache und \(Q\) das \(q\)-fache ist; oder was auf dasselbe hinauskommt: wenn das \(q\)-fache von \(P\) dem \(p\)-fachen von \(Q\) gleich ist. Weil aber Kräfte auch in irrationalen Verhältnissen zu einander stehen können, so stellen wir noch folgende Definition des Verhältnisses zwischen Kräften auf, die der bekannten Euklidischen Definition des Verhältnisses zwischen Grössen überhaupt, nachgebildet ist:

\emph{Zwei Kräfte \(P\) und \(Q\) verhalten sich wie die Zahlen \(p\) und \(q\), wenn von beliebigen Gleichvielfachen, die man von \(P\) und \(p\), und beliebigen Gleichvielfachen, die man von \(Q\) und \(q\) nimmt, das Vielfache von \(p\) dem Vielfachen von \(q\) gleich, oder kleiner, oder grösser als dasselbe ist, je nachdem die Vielfachen von \(P\) und \(Q\), wenn man beide nach entgegengesetzten Richtungen auf einen Punct wirken lässt, sich entweder das Gleichgewicht halten, oder man in der Richtung des Vielfachen von \(P\), oder des Vielfachen von \(Q\) eine Kraft hinzuzufügen nöthig hat, um Gleichgewicht hervorzubringen.}

Hiernach kann das Verhältniss zweier Kräfte \(P\) und \(Q\) stets durch Zahlen, und dieses so genau, als man will, bestimmt werden. Sei nämlich \(P=Q+Z\), wo \(Q+Z\) einstweilen noch nicht die Summe, sondern die Resultante zweier nach einerlei Richtung wirkender Kräfte \(Q\) und \(Z\) bezeichnen soll, so dass in Folge der gesetzten Gleichung auf der Seite von \(Q\) noch eine Kraft \(Z\) angebracht werden muss, um der Kraft \(P\) auf der anderen Seite das Gleichgewicht \NFolio{MB3}{26}zu halten. Man nehme nun von \(P\) irgend ein Vielfaches \(nP\), und von \(Q\), wenn es möglich ist, ein Vielfaches \(mQ\), welches dem \(nP\) gleich ist, und es werden sich die Kräfte \(P\) und \(Q\) wie die Zahlen \(m\) und \(n\) verhalten. Gibt es aber kein dem \(nP\) gleiches Vielfaches von \(Q\), so lässt sich doch immer von \(Q\) ein solches Vielfaches \(mQ\) nehmen, dass mit Anwendung der vorigen Bezeichnungsart 1) \(nP=mQ+X\) und 2) \(nP+Y=(m+1)Q\) ist. Verhalten sich nun \(P\) und \(Q\), wie die Zahlen \(p\) und \(q\), so muss, zufolge der Definition, wegen 1) \(np>mq\), und wegen 2) \(np<(m+1)q\) sein. Das gesuchte Verhältniss \(p:q\) ist daher zwischen den zwei Verhältnissen \(m:n\) und \(m+1:n\) enthalten, deren Unterschied desto kleiner, kleiner als jede angebbare Grösse, wird, je grösser man \(n\), und folglich auch \(m\), nimmt.

\SecKey{1.1-s12}§. 12. So wie auf diese Weise das Verhältniss je zweier Kräfte numerisch bestimmt werden kann, so ist auch umgekehrt, wenn von zwei Kräften ihr numerisches Verhältniss und die eine gegeben ist, auch die andere gegeben. Von zwei oder mehreren Kräften werden daher alle bestimmt sein, wenn es nur eine derselben unmittelbar ist, für jede andere aber ihr Verhältniss zu jener bestimmt ist. Man pflegt hiernach eine gewisse Kraft als Einheit anzunehmen und jede andere Kraft durch die \Sp{Zahl} auszudrücken, die sich eben so zu der numerischen Einheit, wie letztere Kraft zu der als Einheit festgesetzten Kraft verhält.

Wenn daher in dem Folgenden von der Summe oder dem Unterschiede zweier Kräfte die Rede sein wird, so ist darunter nichts anderes, als die Kraft zu verstehen, deren Zahl der Summe oder dem Unterschiede der den ersteren Kräften zugehörigen Zahlen gleich ist. Eben so wird eine Kraft kleiner, als eine andere, genannt werden, wenn die Zahl der ersteren kleiner, als die der letzteren ist, oder, was nach obiger Definition des Verhältnisses dasselbe aussagt: wenn die erstere erst in Verbindung mit einer anderen nach derselben Richtung wirkenden Kraft mit der anderen gleiche Wirkung erhält. Denn die gewöhnliche Erklärung, wonach eine Grösse kleiner, als eine andere, heisst, wenn sie einem Theile der anderen gleich ist, kann auf Kräfte nicht angewendet werden, da Kräfte, als intensive Grössen, nicht, gleich den extensiven, aus unterscheidbaren Theilen zusammengesetzt sind.

Sehr vortheilhaft kann man in der Statik die Kräfte auch durch \Sp{Linien} ausdrücken. Ist nämlich \(A\) der Angriffspunct einer Kraft, so trage man nach der Richtung zu, in welcher sie wirkt, eine ihrer Intensität proportionale Linie \(AB\), d. i. eine Linie, welche in demselben \NFolio{MB3}{27}Verhältniss zu der als Linieneinheit angenommenen Länge steht, als die Kraft zu der Einheit der Kräfte; und auf diese Weise wird mit der Linie \(AB\) der Angriffspunct, die Richtung und die Intensität der Kraft zugleich vorgestellt.

\SecKey{1.1-s13}§. 13. \Sp{Lehrsatz.} \emph{Die Resultante zweier auf einen Punct nach einerlei Richtung wirkender Kräfte \(P\) und \(Q\) ist der Summe derselben gleich.}

\Sp{Beweis.} Verhalten sich \(P\) und \(Q\) wie zwei ganze Zahlen \(p\) und \(q\), gibt es also eine Kraft \(U\), von welcher \(P\) das \(p\)-fache und \(Q\) das \(q\)-fache ist, so kann man statt \(P\), \(p\) Kräfte, und statt \(Q\), \(q\) Kräfte, deren jede gleich \(U\) ist und nach derselben Richtung wie \(P\) oder \(Q\) wirkt, setzen. Von diesen \(p+q\) Kräften mit einerlei Richtung ist aber die Resultante das \((p+q)\)-fache von \(U\), oder die Kraft \(p+q\), wenn \(P\) und \(Q\) durch die ihnen proportionalen Zahlen \(p\) und \(q\) ausgedrückt werden.

Dasselbe erhellt auch daraus, dass, wenn sich \(P:Q=p:q\) verhält, das \(q\)-fache von \(P\), oder \(qP\), mit \(pQ\), also auch \(pP\) und \(qP\) (nach einerlei Richtung genommen) mit \(pP\) und \(pQ\) (nach einerlei Richtung genommen), d. i. das \((p+q)\)-fache von \(P\) mit dem \(p\)-fachen der Resultante von \(P\) und \(Q\) ins Gleichgewicht gebracht werden kann, und dass sich daher diese Resultante zu der Kraft \(P\) wie \(p+q\) zu \(p\) verhält.

Lässt sich das Verhältniss zwischen \(P\) und \(Q\) nicht durch ganze Zahlen ausdrücken, so ist der Beweis mit Anwendung der Grenzverhältnisse zu führen, oder auf ähnliche Art, wie Euklides in seiner Lehre von den Verhältnissen zu Werke geht, was ich aber, um Weitläufigkeit zu vermeiden, hier unterlasse.

\Sp{Zusatz.} Auf ganz ähnliche Weise ergibt sich, dass auch von drei oder mehreren Kräften, welche auf einen Punct nach einerlei Richtung wirken, die Resultante ihrer Summe gleich ist; dass von zwei einander nicht gleichen Kräften, welche auf einen Punct nach entgegengesetzten Richtungen wirken, die Resultante der Unterschied der beiden Kräfte ist und die Richtung der grösseren hat; dass von mehreren an einem Puncte angebrachten Kräften, welche in derselben Linie zum Theil nach einerlei, zum Theil nach entgegengesetzten Richtungen wirken, und deren je zwei, wenn sie entgegengesetzte Richtung haben, mit entgegengesetzten Zeichen genommen werden, die Resultante der algebraischen Summe der Kräfte gleich ist, und nach der Richtung derjenigen Kräfte wirkt, mit denen sie einerlei Zeichen hat; dass endlich, wenn diese algebraische Summe sich Null findet, Gleichgewicht herrscht.

\SecKey{1.1-s14}\NFolio{MB3}{28}§. 14. VIII. \Sp{Grundsatz.} \emph{Zwei Kräfte, welche auf zwei Puncte eines frei beweglichen festen Körpers wirken, sind nur dann, und dann immer, im Gleichgewichte, wenn sie gleiche Intensitäten und einander gerade entgegengesetzte Richtungen haben, so dass letztere in die, die beiden Puncte verbindende Gerade selbst fallen.}

\Sp{Folgerungen.} \emph{a}) Sind zwei Kräfte auf die besagte Art im Gleichgewichte, und wird von einer derselben die Richtung in die entgegengesetzte verwandelt, so hat man zwei Kräfte, die gleiche Intensität und einerlei Richtung haben und nach \Go{or-1.1-s6}{§. 6} gleichwirkend sind. Die Wirkung einer Kraft wird daher nicht geändert, wenn man zu ihrem Angriffspuncte einen beliebigen anderen Punct ihrer Richtung wählt, der mit dem anfänglichen fest verbunden ist; oder, wie man sich kurz auszudrücken pflegt:

\emph{Eine Kraft kann ohne Aenderung ihrer Wirkung auf jeden Punct ihrer Richtung \Sp{verlegt} werden.}

\emph{b}) Es wird daher auch das Gleichgewicht eines Systems von Kräften nicht gestört und überhaupt die Wirkung eines Systems nicht geändert werden, wenn man die Intensität und Richtung jeder Kraft ungeändert lässt, für den Angriffspunct aber irgend einen anderen mit dem ersteren fest verbundenen Punct ihrer Richtung nimmt; mit anderen Worten: die Wirkung einer Kraft auf einen festen Körper ist schon genugsam durch die Richtung und Intensität der Kraft bestimmt, indem für ihren Angriff jeder Punct des innerhalb des Körpers fallenden Theiles ihrer Richtung genommen werden kann.

\emph{c}) Der Satz, dass auf einen Punct wirkende Kräfte eine auf denselben Punct wirkende Resultante haben, lässt sich hiernach allgemeiner also ausdrücken: Zwei oder mehrere Kräfte, deren Richtungen sich in einem Puncte schneiden, haben eine durch denselben Punct gehende Resultante.

\emph{d}) Ebenso gilt Alles, was im \Go{or-1.1-s13}{§. 13} von Kräften erwiesen wurde, die einerlei Angriffspunct und in dieselbe Gerade fallende Richtungen haben, auch dann schon, wenn bloss die letztere Bedingung erfüllt ist. \emph{Unter der Voraussetzung also, dass je zwei Kräfte, deren Richtungen einander entgegengesetzt sind, mit entgegengesetzten Zeichen genommen werden, ist von zwei oder mehreren Kräften, von denen die Richtungen (und mithin auch die Angriffspuncte) in dieselbe Gerade fallen, die Resultante gleich der Summe der Kräfte und die Richtung der Resultante einerlei mit der Richtung derjenigen Kräfte, mit denen sie einerlei Zeichen hat; ihr Angriffspunct aber kann willkürlich in der Geraden genommen werden. Ist die Summe der Kräfte Null, so sind sie im Gleichgewichte.}

\ShortRule
\NFolio{MB3}{29}\Head{\HeadMark{1.1-h131}{Zweites Kapitel. Vom Gleichgewichte zwischen Kräftepaaren in einer Ebene}Zweites Kapitel.\NL Vom Gleichgewichte zwischen Kräftepaaren in einer Ebene.}
\SecKey{1.1-s15}§. 15. Seien \(p\) und \(q\) zwei auf einen Punct \(A\) (vergl. \Go{or-fig-MB3_029.2}{Fig. 2}) nach den Richtungen \(AP\) und \(AQ\) wirkende Kräfte, \(r\) ihre Resultante, deren Richtung \(AR\) in die Ebene \(PAQ\) fällt (\Go{or-1.1-s9}{§. 9}, \emph{b}). Die Intensität dieser Resultante und die Winkel ihrer Richtung mit den Richtungen von \(p\) und \(q\) können von nichts Anderem, als den Intensitäten und dem Winkel der Richtungen von \(p\) und \(q\) abhängig sein. Bringt man daher an irgend einem anderen Puncte \(A'\) zwei den \(p\) und \(q\) resp. gleiche Kräfte \(p'\) und \(q'\) nach Richtungen \(A'P'\) und \(A'Q'\) an, die mit \(AP\) und \(AQ\) parallel sind, so wird die Resultante \(r'\) von \(p'\) und \(q'\) der \(r\) gleich sein und eine mit \(AR\) parallele Richtung \(A'R'\) haben. Ist dabei \(A'\) ein Punct der \(AR\) selbst, wie in \Go{or-fig-MB3_029.2}{Fig. 2}, so fallen die Richtungen \(AR\) und \(A'R'\) zusammen, und die beiden Resultanten \(r\) und \(r'\) werden gleichwirkend (\Go{or-1.1-s14}{§. 14}, \emph{a}), also auch \(p'\) und \(q'\) gleichwirkend mit \(p\) und \(q\). Lassen wir folglich die Kräfte \(p'\) und \(q'\) nach den entgegengesetzten Richtungen \(P'A'\) und \(Q'A'\) wirken, so sind sie mit \(p\) und \(q\) zusammen im Gleichgewichte. Zwei Kräfte, deren Richtungen sich schneiden (vergl. \Go{or-1.1-s14}{§. 14}, \emph{b}), kommen demnach ins Gleichgewicht, wenn durch einen Punct ihrer Resultante zwei ihnen resp. gleiche, parallele und entgegengesetzte Kräfte gelegt werden; woraus wir weiter schliessen:

\Figs{\OneFig{MB3_029.2}{2}}
1) Zwei sich schneidende Kräfte (\(p\), \(q\)) und eine dritte (\(p'\)), der einen (\(p\)) von ihnen gleiche, parallele und entgegengesetzte Kraft können nicht im Gleichgewichte sein, indem dieses erst dann entsteht, wenn durch den Punct, in welchem die dritte (\(p'\)) die Resultante (\(r\)) der beiden ersteren schneidet, eine vierte, der anderen (\(q\)) jener beiden gleiche, parallele und entgegengesetzte Kraft (\(q'\)) gelegt wird.

Die Richtungen von \(p\), \(q\), \(p'\), \(q'\) bilden hierbei ein Parallelogramm, \NFolio{MB3}{30}in dessen eine Diagonale die Richtungen der Resultanten \(r\) und \(r'\) fallen. Ist nun noch \(p=q\), also auch \(=p'=q'\), so halbirt jene diagonale Richtung die Winkel von \(q\) mit \(p\) und von \(q'\) mit \(p'\) (\Go{or-1.1-s9}{§. 9}, \emph{c}), und das Parallelogramm wird ein Rhombus, welches folgenden Satz gibt:

2) \emph{Sind \(A\), \(B\), \(C\), \(D\)} (vergl. \Go{or-fig-MB3_031.3}{Fig. 3}) \emph{die vier auf einander folgenden Ecken eines Rhombus, so halten sich vier einander gleiche nach \(AD\), \(AB\), \(CB\), \(CD\) gerichtete Kräfte das Gleichgewicht.}

\SecKey{1.1-s16}§. 16. Um die Ergebnisse des \Go{or-1.1-s15}{§. 15} einfacher ausdrücken und damit bequemer benutzen zu können, nenne man zwei einander gleiche nach parallelen, aber entgegengesetzten Richtungen wirkende Kräfte ein \Sp{Kräftepaar} oder schlechthin ein \Sp{Paar}. Der gegenseitige Abstand der beiden Richtungen, oder das von irgend einem Puncte der einen Richtung auf die andere gefällte Perpendikel, heisse die \Sp{Breite} des Paares. Zwei Paare nenne man einander \Sp{gleich}, wenn die zwei Kräfte und die Breite des einen Paares den zwei Kräften und der Breite des anderen gleich sind.

Denkt man sich auf der Ebene des Paares zwischen den beiden Kräften stehend, und erscheint dann die eine Kraft, nach welcher man das Auge gewendet hat, von der Rechten nach der Linken (oder von der Linken nach der Rechten) gerichtet, so wird nach einer halben Drehung des Auges um eine auf der Ebene normale Axe auch die andere Kraft in dieser Richtung erscheinen. Man sage alsdann: das Kräftepaar habe einen \Sp{Sinn} von der Rechten nach der Linken (oder von der Linken nach der Rechten). Auch kann man den einen Sinn, etwa den von rechts nach links, den \Sp{positiven} und den anderen den \Sp{negativen} Sinn nennen. Hiernach verstehe man auch den Ausdruck: zwei Paare in einer Ebene, --- oder auch in zwei parallelen Ebenen, --- haben \Sp{einerlei}, oder sie haben \Sp{entgegengesetzten} Sinn. --- Der so erklärte Sinn eines Paares ist übrigens zugleich mit demjenigen einerlei, nach welchem jede der beiden Kräfte den Körper, worauf sie wirken, zu drehen strebt, wenn dieser an einer auf der Ebene der Kräfte normalen und zwischen ihnen hindurch gehenden Axe befestigt ist.

\SecKey{1.1-s17}§. 17. Von den vier einander gleichen Kräften in dem 2. Satze des \Go{or-1.1-s15}{§. 15} bilden demnach die nach \(AD\) und \(CB\) (vergl. \Go{or-fig-MB3_031.3}{Fig. 3}) gerichteten ein Paar, und die nach \(AB\) und \(CD\) gerichteten ein zweites von entgegengesetztem Sinne. Beide Paare aber sind einander gleich, da die vier Kräfte es sind, und zwei einander gegenüberliegende Seiten eines Rhombus eben so weit von einander entfernt \NFolio{MB3}{31}sind, als die beiden anderen Seiten. Da nun auch umgekehrt die Richtungen der vier Kräfte zweier einander gleichen Paare in einer Ebene, den einzigen Fall ausgenommen, wenn sämmtliche vier Richtungen einander parallel sind, einen Rhombus bilden, so können wir, mit einstweiliger Beseitigung dieses Falles, den obigen Satz also ausdrücken:

\emph{Zwei Paare in einer Ebene, die einander gleich und von entgegengesetztem Sinne sind, halten einander das Gleichgewicht;}

folglich auch nach \Go{or-1.1-s6}{§. 6}, wenn man die Richtungen der Kräfte des einen Paares in die entgegengesetzten verwandelt:

\Figs{\OneFig{MB3_031.3}{3}}
\emph{Zwei Paare in einer Ebene, die einander gleich und von einerlei Sinne sind, haben gleiche Wirkung;}~---

oder, was dasselbe aussagt:

\emph{Ein Paar kann in seiner Ebene, ohne Aenderung seiner Wirkung, wohin man will, verlegt werden.}

Was noch den hierbei beseitigten Fall anlangt, wenn die Kräfte der zwei einander gleichen Paare einander parallele Richtungen haben, so denke man sich noch ein drittes Paar hinzu, das mit jenen zweien in einer Ebene liegt, jedem derselben gleich ist, mit ihnen einerlei Sinn hat, und dessen Kräfte die Kräfte der ersteren unter einem beliebigen Winkel schneiden. Vermöge des vorhin Erwiesenen ist nun dieses dritte Paar mit jedem der beiden ersteren gleichwirkend; mithin sind auch die beiden ersteren selbst von gleicher Wirkung, und der aufgestellte Satz gilt daher ohne Beschränkung.

\SecKey{1.1-s18}§. 18. Aus dem 1. Satze in \Go{or-1.1-s15}{§. 15} folgern wir:

Zwischen drei Kräften (\(p\), \(p'\), \(q\)) in einer Ebene, von denen zwei (\(p\), \(p'\)) ein Paar bilden, kann kein Gleichgewicht bestehen. Wohl aber kann dieses durch Hinzufügung einer vierten Kraft (\(q'\)) hergestellt werden, welche mit derjenigen (\(q\)) der drei Kräfte, die nicht zum Paare gehört, ein zweites in derselben Ebene gelegenes Paar, mit einem dem ersteren entgegengesetzten Sinne, ausmacht; oder mit Berücksichtigung von \Go{or-1.1-s6}{§. 6}:

\emph{Sind in einer Ebene ein Paar und eine einzelne Kraft gegeben, so lässt sich letztere durch eine noch andere Kraft in der Ebene zu einem Paare ergänzen, welches mit dem gegebenen Paare einerlei Wirkung hat. Dieses zweite Paar aber muss mit dem gegebenen, wenn es ihm gleichwirkend sein soll, einerlei Sinn haben.}

Dass, wie hier hinzugesetzt wurde, zwei sich das Gleichgewicht haltende Paare von entgegengesetztem, und folglich zwei gleichwirkende \NFolio{MB3}{32}von einerlei Sinne sein müssen, erhellt leicht mittelst des VII. Grundsatzes in \Go{or-1.1-s10}{§. 10}. Ist nämlich \(ABCD\) (vergl. \Go{or-fig-MB3_032.4}{Fig. 4}) das von den zwei Paaren \(p\), \(p'\) und \(q\), \(q'\) gebildete Parallelogramm, und \(AB\) die Richtung von \(p\), so ist \(CD\) die Richtung von \(p'\); und die zwei Paare sind von einerlei oder entgegengesetztem Sinne, jenachdem \(DA\) oder \(AD\) die Richtung von einer der beiden Kräfte des anderen Paares, etwa von \(q\), ist. Sollen nun die Paare im Gleichgewichte sein, und wäre \(q\) nach \(DA\) oder \(AE\) gerichtet, wo \(E\) einen Punct in der Verlängerung von \(DA\) über \(A\) bezeichnet, so würde nach jenem Grundsatze die durch \(A\) gehende Resultante von \(p\) und \(q\) innerhalb des Winkels \(BAE\) liegen, könnte also nicht dem innerhalb des Winkels \(BAD\) fallenden Durchschnitte \(C\) von \(p'\) und \(q'\) begegnen, wie doch zum Gleichgewichte erforderlich ist (\Go{or-1.1-s15}{§. 15}). Diese Begegnung wird aber möglich, sobald \(AD\) die Richtung von \(q\) ist, und mithin die Resultante von \(p\) und \(q\) innerhalb des Winkels \(BAD\) fällt.

\Figs{\OneFig{MB3_032.4}{4}}
Noch ist zu bemerken, dass zufolge des 1. Satzes in \Go{or-1.1-s15}{§. 15}, von welchem der obige nur ein anderer Ausdruck ist, die gegebene einzelne Kraft \(q\) die Kräfte \(p\), \(p'\) des gegebenen Paares jedenfalls schneiden sollte. Statt dessen ist hier bloss gesetzt worden, dass \(q\) mit \(p\) und \(p'\) in einer Ebene liege, indem der Fall, wenn \(q\) mit \(p\) und \(p'\) parallel ist, durch Verlegung des Paares \(p\), \(p'\) in seiner Ebene, so dass es eine gegen \(q\) geneigte Lage erhält, auf den in \Go{or-1.1-s15}{§. 15} vorausgesetzten Fall zurückgeführt wird.

\Sp{Zusatz.} Dass mit zwei Kräften \(p\), \(p'\), welche ein Paar ausmachen, eine dritte in der Ebene des Paares enthaltene mit \(p\) und \(p'\) nicht parallele Kraft \(q\) nicht im Gleichgewichte sein und folglich auch nicht gleiche Wirkung haben kann, dies erhellt schon daraus, dass nach dem Satz in \Go{or-1.1-s17}{§. 17} jede in der Ebene von \(p\), \(p'\) enthaltene mit der Richtung von \(q\) parallele Gerade gegen \(p\) und \(p'\) vollkommen dieselbe Lage, wie \(q\), hat, und dass daher eine der \(q\) gleiche, nach irgend einer dieser Richtungen wirkende Kraft mit \(p\) und \(p'\) ebenfalls im Gleichgewichte sein müsste, wenn \(q\) es wäre. Eine solche Kraft müsste daher mit \(q\) selbst gleiche Wirkung haben, welches nicht möglich ist (\Go{or-1.1-s14}{§. 14}).

Auf eben die Weise zeigt sich, dass auch keine nicht in der Ebene eines Paares \(p\), \(p'\) wirkende und mit dessen Kräften nicht parallele Kraft \(q\) mit ihm im Gleichgewichte sein kann. Denn jede mit \(q\) parallele und in der durch \(q\) mit \(p\) und \(p'\) parallel gelegten \NFolio{MB3}{33}Ebene enthaltene Richtung hat gegen \(p\) und \(p'\) vollkommen dieselbe Lage, welche \(q\) hat.

Ist endlich \(q\) mit \(p\) und \(p'\) parallel, so kann man immer noch eine Richtung angeben, die gegen \(p'\) und \(p\) ganz dieselbe Lage hat, welche \(q\) gegen \(p\) und \(p'\) hat.

\emph{Es ist daher in jedem Falle das Gleichgewicht oder die gleiche Wirkung einer einzigen Kraft mit den Kräften eines Paares unmöglich.}

\SecKey{1.1-s19}§. 19. Aus dem Satze von der Verlegung eines Paares (\Go{or-1.1-s17}{§. 17}) lassen sich mehrere für das Folgende sehr wichtige Schlüsse ziehen.

\emph{a}) Indem wir Kräfte ihrer Intensität und Richtung nach durch gerade Linien darstellen (\Go{or-1.1-s12}{§. 12}), seien \(AB\), \(CD\) und \(EF\), \(GH\) (vergl. \Go{or-fig-MB3_033.5}{Fig. 5}) zwei Paare in einer Ebene, die einerlei Sinn haben, und deren Kräfte sämmtlich einander gleich sind. Auf der Seite von \(CD\), welche derjenigen, auf welcher \(AB\) liegt, entgegengesetzt ist, ziehe man \(KL\) gleich und parallel mit \(CD\) und in demselben Abstande von \(CD\), welchen \(GH\) von \(FE\) hat. Alsdann ist das Paar \(EF\), \(GH\) gleichwirkend mit dem Paare \(DC\), \(KL\), und folglich die Paare \(AB\), \(CD\) und \(EF\), \(GH\) zusammen gleichwirkend mit \(AB\), \(CD\), \(DC\), \(KL\), d. i. mit dem Paare \(AB\), \(KL\).

\Figs{\OneFig{MB3_033.5}{5}}
\emph{Statt zweier Paare in einer Ebene, die einerlei Sinn und gleiche Kräfte haben, kann man daher ein einziges Paar mit demselben Sinne und denselben Kräften setzen, dessen Breite der Summe der Breiten der ersteren Paare gleich ist.}

Es erhellt ohne weitere Erörterung, dass sich auf gleiche Weise drei und mehrere in einer Ebene gelegene Paare von einerlei Sinne und von insgesammt einander gleichen Kräften zu einem Paare verbinden lassen, dessen Kräfte und Sinn dieselben, wie bei den zu verbindenden Paaren sind, und dessen Breite der Summe der Breiten dieser Paare gleich ist.

Sind von den zu verbindenden Paaren auch die Breiten einander gleich, so haben wir folgenden Satz:

Ein Paar, dessen Kräfte denen eines anderen Paares gleich sind, und dessen Breite irgend ein Vielfaches der Breite des anderen ist, hat gleiche Wirkung mit eben so viel in seiner Ebene und mit ihm nach einerlei Sinn wirkenden Paaren, deren jedes dem anderen gleich ist.

\NFolio{MB3}{34}\emph{b}) Auf ähnliche Art, wie Paare mit gleichen Kräften, lassen sich auch Paare, die einander gleiche Breiten haben, zusammensetzen. Seien \(AB\), \(CD\) und \(EF\), \(GH\) (vergl. \Go{or-fig-MB3_034.6}{Fig. 6}) zwei dergleichen, die in einer Ebene liegen und einerlei Sinn haben. Man mache in den Richtungen von \(AB\) und \(CD\) resp. \(BK\) und \(DL\) den Kräften des anderen Paares \(EF\) und \(GH\) gleich, so sind wegen der noch hinzukommenden gleichen Breiten die Paare \(BK\), \(DL\) und \(EF\), \(GH\) gleichwirkend, also die Paare \(AB\), \(CD\) und \(EF\), \(GH\) zusammen gleichwirkend mit \(AB\), \(BK\), \(CD\), \(DL\), d. i. mit \(AK\), \(CL\) (\Go{or-1.1-s14}{§. 14}, \emph{d}).

\emph{Also sind zwei Paare in einer Ebene, die einerlei Sinn und gleiche Breite haben, gleichwirkend mit einem Paare, welches denselben Sinn und dieselbe Breite, wie die beiden ersteren Paare, hat, und dessen Kräfte der Summe der Kräfte der ersteren Paare gleich sind.}

\Figs{\OneFig{MB3_034.6}{6}}
Ebenso sind drei und mehrere Paare, die in einer Ebene liegen und einerlei Sinn und gleiche Breiten haben, gleichwirkend mit einem einzigen Paaare\Sic{2} von demselben Sinne und derselben Breite, dessen Kräfte die Summen der Kräfte der ersteren Paare sind.

Wenn daher von zwei Paaren, die gleiche Breiten haben, die Kräfte des einen beliebige Vielfache der Kräfte des anderen sind, so ist das erstere gleichwirkend mit eben so viel dem anderen gleichen Paaren, die in der Ebene des ersteren liegen und mit ihm einerlei Sinn haben.

\SecKey{1.1-s20}§. 20. \Sp{Lehrsatz.} \emph{Sind \(A\), \(B\), \(C\), \(D\)} (vergl. \Go{or-fig-MB3_034.7}{Fig. 7}) \emph{die vier auf einander folgenden Ecken eines Parallelogramms, so haben die durch \(AB\), \(CD\) und \(BC\), \(DA\) dargestellten Paare gleiche Wirkung.}

\Sp{Beweis.} In dem besonderen Falle, wenn das Parallelogramm ein Rhombus ist, folgt der Beweis schon aus \Go{or-1.1-s15}{§. 15}, 2.

Seien ferner die anliegenden Seiten \(AB\), \(AD\) überhaupt in einem rationalen Verhältnisse zu einander, und \(m\), \(n\) die ganzen Zahlen, durch welche dieses Verhältniss ausgedrückt werden kann. Man nehme in \(AB\) von \(A\) nach \(B\) zu einen Abschnitt \(AM\) gleich dem \(m\)-ten Theile von \(AB\), und \NFolio{MB3}{35}in \(AD\) von \(A\) nach \(D\) zu einen Abschnitt \(AN\) gleich dem \(n\)-ten Theile von \(AD\), so ist \(AM=AN\), und wenn man durch \(M\), \(N\) Parallelen mit \(AD\), \(AB\) zieht, welche \(DC\), \(BC\) in \(K\), \(L\), sich selbst aber in \(O\) schneiden, so ist \(AMON\) ein Rhombus. Hiernach ist die Breite des Paares \(AB\), \(CD\) das \(n\)-fache der Breite des Paares \(AB\), \(LN\), und die Kräfte des letzteren sind die \(m\)-fachen von \(AM\), \(ON\). Nach \Go{or-1.1-s19}{§. 19}, \emph{a} ist folglich das Paar \(AB\), \(CD\) gleichwirkend mit dem \(n\)-fachen des Paares \(AB\), \(LN\), d. i. mit \(n\) Paaren, deren jedes dem Paare \(AB\), \(LN\) gleich ist und mit ihm einerlei Sinn hat. Das Paar \(AB\), \(LN\) aber ist gleichwirkend mit dem \(m\)-fachen des Paares \(AM\), \(ON\) (\Go{or-1.1-s19}{§. 19}, \emph{b}); folglich \(AB\), \(CD\) gleichwirkend mit dem \(n.m\)-fachen von \(AM\), \(ON\). Auf gleiche Art zeigt sich durch Vermittlung des Paares \(MK\), \(DA\), dass das Paar \(BC\), \(DA\) mit dem \(m.n\)-fachen des Paares \(MO\), \(NA\) gleiche Wirkung hat. Da aber \(AMON\) ein Rhombus ist, so sind die Paare \(AM\), \(ON\) und \(MO\), \(NA\) selbst von gleicher Wirkung, folglich auch die \(m.n\)-fachen derselben, d. i. die Paare \(AB\), \(CD\) und \(BC\), \(DA\).

\Figs{\OneFig{MB3_034.7}{7}}
Ist endlich das Verhältniss \(AB:AD\) (vergl. \Go{or-fig-MB3_035.8}{Fig. 8}) irrational, und wäre nicht \(AB\), \(CD\) gleichwirkend mit \(BC\), \(DA\), so müsste sich \(AB\) durch eine andere Kraft zu einem Paare ergänzen lassen, das mit \(BC\), \(DA\) gleiche Wirkung hätte (\Go{or-1.1-s18}{§. 18}). Diese andere Kraft würde daher durch eine zwischen den Parallelen \(BC\), \(AD\) enthaltene und mit \(CD\) parallele Linie \(EF\) dargestellt werden können, die, weil das Paar \(AB\), \(EF\), ebenso wie \(AB\), \(CD\), mit \(BC\), \(DA\) einerlei Sinn haben muss (ebend.), mit \(CD\) auf einerlei Seite von \(AB\) liegen müsste. Sei nun \(G\) ein zwischen \(C\) und \(E\) so gelegener Punct, dass \(BG\) zu \(AB\) in einem rationalen Verhältnisse steht. Man ziehe durch \(G\) eine Parallele mit \(CD\), welche \(AD\) in \(H\) schneide, so sind nach dem Vorigen die Paare \(AB\), \(GH\) und \(BG\), \(HA\) mit einander gleichwirkend, oder, was dasselbe ist, die Paare \(AB\), \(EF\) und \(FE\), \(GH\) zusammen von gleicher Wirkung mit den Paaren \(BC\), \(DA\) und \(CG\), \(HD\) in Vereinigung. Nach der Voraussetzung \NFolio{MB3}{36}aber soll \(AB\), \(EF\) mit \(BC\), \(DA\) gleichwirkend sein, mithin müsste es auch \(FE\), \(GH\) mit \(CG\), \(HD\) sein, welches nicht möglich ist, da letztere zwei Paare von entgegengesetztem Sinne sind.

\Figs{\OneFig{MB3_035.8}{8}}
\SecKey{1.1-s21}§. 21. \Sp{Lehrsatz.} \emph{Zwei Paare in einer Ebene, die einerlei Sinn haben, und deren Kräfte sich umgekehrt wie ihre Breiten verhalten, sind von gleicher Wirkung.}

Weil ein Paar in seiner Ebene beliebig verlegt werden kann, so lässt sich immer annehmen, dass die Kräfte des einen der beiden Paare die des anderen schneiden, und dass folglich die Richtungen der vier Kräfte ein Parallelogramm \(ABCD\) (vergl. \Go{or-fig-MB3_035.8}{Fig. 8}) bilden. Seien demnach \(AB\), \(CD\) die Richtungen der Kräfte des einen Paares, und, weil beide Paare einerlei Sinn haben sollen, \(BC\), \(DA\) die Richtungen der Kräfte des anderen. Aus der Geometrie ist aber bekannt, dass sich zwei aneinander stossende Seiten \(AB\), \(BC\) eines Parallelogramms umgekehrt wie ihre Abstände von den gegenüberliegenden Seiten, also umgekehrt wie die Breiten der Paare \(AB\), \(CD\) und \(BC\), \(DA\) verhalten. Da nun in demselben Verhältnisse die Kräfte der beiden Paare stehen sollen, und da wegen der willkürlichen Annahme der Länge, durch welche die Krafteinheit ausgedrückt wird, die Linien \(AB\), \(CD\) die Kräfte des einen Paares selbst vorstellen können, so sind alsdann die Kräfte des anderen durch \(BC\), \(DA\) auszudrücken. Dass aber die Kräfte \(AB\), \(CD\) mit den Kräften \(BC\), \(DA\) gleiche Wirkung haben, ist in \Go{or-1.1-s20}{§. 20} dargethan worden.

\Sp{Zusatz.} Wenn in den zwei in einer Ebene liegenden Parallelogrammen \(AC\) und \(GI\) (vergl. \Go{or-fig-MB3_036.9}{Fig. 9}) eine Seite \(AB\) des einen und eine Seite \(GH\) des anderen sich umgekehrt wie ihre Abstände von den gegenüberliegenden Seiten verhalten, so sind nach dem jetzt Erwiesenen die Paare \(AB\), \(CD\) und \(GH\), \(IK\) von gleicher Wirkung. Unter der gemachten Voraussetzung sind aber die Parallelogramme \(AC\) und \(GI\) bekanntlich von gleichem Inhalte, und umgekehrt, und wir können daher den jetzigen Satz sehr einfach auch folgendergestalt in Worte fassen:

\Figs{\OneFig{MB3_036.9}{9}}
\emph{Sind zwei Paare in einer Ebene von einerlei Sinne, und haben die durch sie bestimmten Parallelogramme gleichen Inhalt, so sind die Paare gleichwirkend.}

\SecKey{1.1-s22}\NFolio{MB3}{37}§. 22. \Sp{Folgerungen.} Sind \(AB\), \(CD\) und \(EF\), \(GH\) (vergl. \Go{or-fig-MB3_037.10}{Fig. 10}) zwei Paare in einer Ebene, die einerlei Sinn haben, und construirt man in ihrer Ebene ein Parallelogramm \(IKLM\), dessen Fläche der Summe der Flächen der Parallelogramme \(AC\) und \(EG\) gleich ist, so wird das Paar \(IK\), \(LM\), von dem ich annehme, dass es mit ersteren Paaren einerlei Sinn hat, mit ihnen auch gleiche Wirkung haben. Denn theilt man das Parallelogramm \(IL\) durch eine mit \(IK\) gezogene Parallele \(ON\) in zwei Parallelogramme \(IN\) und \(OL\), so dass \(IN=AC\) und folglich \(OL=EG\) ist, so sind (\Go{or-1.1-s21}{§. 21}) die Paare \(AB\), \(CD\) und \(EF\), \(GH\) resp. gleichwirkend mit den Paaren \(IK\), \(NO\) und \(ON\), \(LM\), d. i. mit dem Paare \(IK\), \(LM\).

Man sieht nun leicht, dass auf gleiche Weise auch drei und mehrere Paare in einer Ebene, die von einerlei Sinne sind, sich zu einem Paare vereinigen lassen. Man verzeichne nämlich in ihrer Ebene ein Parallelogramm, welches der Summe der Parallelogramme, die von den zusammenzusetzenden Paaren gebildet werden, gleich ist, und es wird das durch dieses Parallelogramm bestimmte Paar, so genommen, dass es mit den gegebenen Paaren einerlei Sinn hat, das resultirende sein.

\Figs{\OneFig{MB3_037.10}{10}}
Sollen zwei Paare \(IK\), \(LM\) und \(BA\), \(DC\) von entgegengesetztem Sinne verbunden werden, so construire man ein Parallelogramm \(EFGH\), welches dem Unterschiede der Parallelogramme \(IL\) und \(AC\) gleich ist, und das durch \(EG\) so bestimmte Paar \(EF\), \(GH\), dass sein Sinn mit dem Sinne desjenigen \(IK\), \(LM\) der zwei gegebenen Paare übereinkommt, dessen Parallelogramm das grössere ist, wird gleiche Wirkung mit den zwei gegebenen haben. Denn schneidet man von dem grösseren Parallelogramme \(IL\) durch eine Parallele \(ON\) mit \(IK\) ein Parallelogramm \(IN\) ab, welches dem kleineren \(AC\) gleich ist, so ist der Rest \(OL=EG\) und \(BA\), \(DC\) gleichwirkend mit \(KI\), \(ON\); folglich \(IK\), \(LM\) und \(BA\), \(DC\) zusammen gleichwirkend mit \(ON\), \(LM\), d. i. mit \(EF\), \(GH\).

Haben zwei Paare, die von entgegengesetztem Sinne sind, einander gleiche Parallelogramme, ist also der Unterschied der letzteren Null, so sind die Paare im Gleichgewichte, wie sogleich aus \Go{or-1.1-s21}{§. 21} in Verbindung mit \Go{or-1.1-s6}{§. 6} folgt. Aber auch umgekehrt können wir behaupten: Halten sich zwei Paare in einer Ebene das Gleichgewicht, so sind sie von entgegengesetztem Sinne (\Go{or-1.1-s18}{§. 18}) und haben \NFolio{MB3}{38}einander gleiche Parallelogramme. Denn fände zwischen letzteren ein Unterschied statt, so wären die Paare gleichwirkend mit einem einzigen Paare, dessen Parallelogramm diesem Unterschiede gleich wäre, und würden mithin nicht im Gleichgewichte sein. Sind folglich, --- so können wir nach \Go{or-1.1-s6}{§. 6} noch schliessen, --- zwei Paare in einer Ebene gleichwirkend mit einander, so sind sie von einerlei Sinne und haben einander gleiche Parallelogramme.

\emph{Endlich können, um noch den allgemeinsten Fall zu berücksichtigen, drei oder mehrere Paare in einer Ebene, die nicht von einerlei Sinne sind, zu einem einzigen Paare zusammengesetzt werden.}

Zu dem Ende sondere man sie in zwei Gruppen, deren jede aus Paaren von einerlei Sinne besteht, und bestimme von jeder dieser Gruppen das resultirende Paar. Die Zusammensetzung dieser zwei Paare, welche von entgegengesetztem Sinne sind, gibt alsdann das resultirende Paar des ganzen Systems. Falls aber die zwei Paare sich das Gleichgewicht halten, so ist auch das ganze System im Gleichgewichte.

\emph{Eben so wenig, als ein einziges Paar, kann daher auch ein System von Paaren in einer Ebene mit einer einzigen Kraft gleiche Wirkung haben.}

\SecKey{1.1-s23}§. 23. Das Product aus der einen der beiden Kräfte eines Paares in die Breite desselben, --- dieses Product positiv oder negativ genommen, nachdem das Paar einen positiven oder negativen Sinn hat (\Go{or-1.1-s16}{§. 16}), --- wird das \Sp{Moment des Paares} genannt. Das Moment ist daher nichts anderes, als der arithmetisch ausgedrückte Flächeninhalt des Parallelogramms, welches von den geometrisch dargestellten Kräften des Paares gebildet wird, und wir können nach dem, was in den \Go{or-1.1-s21}{§§. 21} und \Go{or-1.1-s22}{22} von diesen Parallelogrammen erwiesen worden, sogleich folgende Sätze aufstellen:

\emph{Zwei Paare in einer Ebene, welche einander (auch hinsichtlich der Zeichen) gleiche Momente haben, sind gleichwirkend;}

und umgekehrt:

\emph{Sind zwei Paare in einer Ebene von gleicher Wirkung, so haben sie gleiche Momente.}

\emph{Zwei oder mehrere Paare in einer Ebene haben gleiche Wirkung mit einem einzigen Paare in derselben Ebene, dessen Moment der (algebraischen) Summe der Momente ersterer Paare gleich ist. Ist aber diese Summe Null, so halten sich die Paare das Gleichgewicht;} woraus wir noch, in Verbindung mit dem vorigen Satze, umgekehrt schliessen:

\emph{Sind zwei oder mehrere Paare in einer Ebene gleichwirkend mit einem Paare in derselben Ebene, so ist die Summe der Momente der} \NFolio{MB3}{39}\emph{ersteren gleich dem Momente des letzteren. Sind aber die Paare im Gleichgewichte, so ist die Summe ihrer Momente Null.}

Die Resultate, zu denen die Theorie in einer Ebene wirkender Kräftepaare führt, sind hiernach ganz denen analog, welche hinsichtlich einfacher in einer Geraden wirkender Kräfte gelten. Ebenso, wie eine einfache Kraft in der Geraden, worin sie wirkt, nach Belieben verlegt werden kann, so bleibt auch die Wirkung eines Paares unverändert, wenn nur seine Ebene und sein Moment sich nicht ändern; und ebenso, wie die Summe der Intensitäten von Kräften, die in einer Geraden wirken, der Intensität der Resultante gleich ist, und letztere in derselben Geraden wirkt, so ist auch die Summe der Momente von Paaren in einer Ebene dem Momente des resultitirenden\Sic{3} Paares gleich, und die Ebene desselben einerlei mit der Ebene der ersteren. Der Geraden, in welcher eine einfache Kraft wirkt, ihrer Richtung in dieser Geraden und ihrer Intensität entspricht demnach bei einem Paare die Ebene, worin es enthalten ist, sein Sinn in dieser Ebene und sein Moment.

\emph{Das Paar ist folglich ganz das Analoge für die Ebene, was die einfache Kraft für die gerade Linie ist.}

Etwas Analoges für den Raum von drei Dimensionen existirt nicht.

\ShortRule
\Head{\HeadMark{1.1-h198}{Gleichgewicht zwischen drei Kräften in einer Ebene}Gleichgewicht zwischen drei Kräften in einer Ebene.}
\SecKey{1.1-s24}§. 24. So speciell auch der Gegenstand scheint, dessen Theorie wir so eben entwickelt haben, indem nur solche Systeme von Kräften betrachtet wurden, bei denen zu jeder Kraft eine zweite ihr gleiche, parallele und entgegengesetzte gehörte, so ist doch die Theorie dieser Kräftepaare der Schlüssel zu allen ferneren Untersuchungen über das Gleichgewicht.

Alle \Sp{statischen} Untersuchungen können in ihren Elementen auf \Sp{Zusammensetzung von Kräften}, die sich entweder parallel sind, oder sich in einem Puncte begegnen, und auf die umgekehrte Operation der \Sp{Zerlegung von Kräften} zurückgebracht werden. Es wird daher schon im Voraus der Nutzen der Theorie der Paare erhellen, wenn wir zeigen, wie mit Hülfe derselben sich ganz einfach die Regeln ergeben, nach denen von zwei Kräften, die entweder mit einander parallel sind, oder sich schneiden, die Resultante gefunden werden kann.

Seien \(AB\), \(CD\) und \(KL\), \(MN\) zwei Paare in einer Ebene, die \NFolio{MB3}{40}einander das Gleichgewicht halten und daher von entgegengesetztem Sinne sind. Man verlege sie, was unbeschadet des Gleichgewichtes immer geschehen kann (\Go{or-1.1-s17}{§. 17}), in der Ebene so, dass die Richtung einer Kraft \(CD\) des einen Paares mit der Richtung einer Kraft \(KL\) der\Sic{4} anderen Paares in eine und dieselbe Linie fällt, und dass diese zwei Richtungen einerlei, nicht einander entgegengesetzt, sind (vergl. \Go{or-fig-MB3_040.11}{Fig. 11}), --- obwohl auch die letztere Annahme zu demselben Resultate, wie die erstere, führen würde. --- Somit sind die anfänglichen vier Kräfte auf drei reducirt: \(AB\), \(MN\) und \(KL+CD\), von welchen die dritte der Summe der zwei ersten gleich ist, die zwei ersten aber, wie man leicht sieht, auf verschiedenen Seiten der dritten liegen und eine der dritten entgegengesetzte Richtung haben. Nächstdem aber verhalten sich \(AB\) und \(MN\) umgekehrt wie die Breiten der beiden Paare (\Go{or-1.1-s21}{§. 21}), d. i. die beiden ersten Kräfte umgekehrt wie ihre Abstände von der dritten.

\Figs{\OneFig{MB3_040.11}{11}}
\emph{Wenn daher von drei parallelen Kräften in einer Ebene} 1) \emph{die mittlere eine den beiden äusseren entgegengesetzte Richtung hat und} 2) \emph{der Summe der äusseren gleich ist, und wenn sich} 3) \emph{die äusseren umgekehrt wie ihre Abstände von der mittleren verhalten, so herrscht Gleichgewicht.}

Denn man wird immer nach Anleitung des Vorigen ein solches System in zwei einander das Gleichgewicht haltende Paare zerlegen können.

\SecKey{1.1-s25}§. 25. Die eben gefundenen drei Bedingungen für das Gleichgewicht dreier paralleler Kräfte in einer Ebene lassen sich noch etwas kürzer und damit für die Anwendung brauchbarer darstellen.

Zu dem Ende werde hier, so wie auch immer in dem Folgenden, bei Bezeichnung eines \Sp{Abschnitts einer Geraden} durch Nebeneinanderstellung der zwei an die Enden des Abschnitts gesetzten Buchstaben die durch diese Stellung zugleich angedeutete \Sp{Richtung} berücksichtigt, so dass je zwei Abschnitte einer und derselben Geraden mit einerlei oder entgegengesetzten Zeichen genommen werden, nachdem die durch die Bezeichnungen der Abschnitte ausgedrückten Richtungen einerlei oder einander entgegengesetzt sind; dass daher immer
\[AB+BA=0,\] \NFolio{MB3}{41}und dass, wenn \(A\), \(B\), \(C\) drei in einer Geraden befindliche Puncte sind, mag \(C\) zwischen \(A\) und \(B\), oder ausserhalb auf der Seite von \(A\), oder der Seite von \(B\) liegen, man immer
\[\begin{gathered}AB+BC+CA=0,\\ AB+BC=AB-CB=BC-BA=AC,\end{gathered}\]
u. s. w. hat.

Dieses vorausbemerkt, nenne man die beiden äusseren Kräfte \(P\) und \(Q\), die mittlere \(R\), welche man, weil sie nach der ersten Bedingung die entgegengesetzte Richtung von \(P\) und \(Q\) hat, als negativ betrachte, wenn man \(P\), \(Q\) positiv nimmt. Alsdann ist zufolge der zweiten Bedingung:
\[P+Q=-R,\quad\text{ oder }\quad P+Q+R=0.\]
Man ziehe ferner in der Ebene der Kräfte eine ihnen nicht parallele Gerade, welche von den Richtungen von \(P\), \(Q\), \(R\) resp. in \(F\), \(G\), \(H\) geschnitten werde, so haben die Abschnitte \(HF\) und \(GH\) einerlei Zeichen und sind den Abständen der \(P\) und \(Q\) von \(R\) proportional. Es verhält sich daher zufolge der dritten Bedingung:
\[P:Q=GH:HF,\]
also auch
\[P:(P+Q=-R)=GH:(GH+HF=GF),\]
also
\[P:R=GH:FG,\]
und in Verbindung mit der ersten Proportion:
\[P:Q:R=GH:HF:FG,\]
so dass jede der drei Kräfte dem gegenseitigen Abstande der beiden anderen proportional ist.

Da hierin jede Kraft und ihr Durchschnitt mit der geraden Linie auf gleiche Art vorkommen, nämlich \(P\) und \(F\) ebenso wie \(Q\) und \(G\), oder wie \(R\) und \(H\), so ist es gleichviel, welche der drei Kräfte wir als die mittlere ansehen, und wir können unsern Satz ganz einfach so ausdrücken:

\emph{Zwischen drei parallelen Kräften \(P\), \(Q\), \(R\) in einer Ebene herrscht Gleichgewicht, wenn sie eine gerade Linie in \(F\), \(G\), \(H\) so schneiden, dass}
\[P:Q:R=GH:HF:FG.\]

In der That folgt daraus
\[P+Q+R=0,\]
weil immer
\[GH+HF+FG=0,\] \NFolio{MB3}{42}in welcher Ordnung auch \(F\), \(G\), \(H\) in der Geraden auf einander folgen mögen. Es muss daher eine der drei Kräfte nach der entgegengesetzten Richtung der beiden anderen wirken, und, absolut genommen, der Summe der anderen gleich sein. Sei, wie vorhin, \(R\) diese eine Kraft, so haben, vermöge der Proportion, \(GH\) und \(HF\) einerlei Richtung, \(FG\) die entgegengesetzte. Es muss folglich \(H\) zwischen \(F\) und \(G\), also \(R\) zwischen \(P\) und \(Q\) liegen. --- Ebenso würde man \(P\) zwischen \(Q\) und \(R\) liegend und der Summe von \(Q\) und \(R\), absolut genommen, gleich gefunden haben, wenn man \(P\) nach der entgegengesetzten Richtung von \(Q\) und \(R\) hätte wirken lassen.

\SecKey{1.1-s26}§. 26. \Sp{Zusätze}. \emph{a}) Eine der Kraft \(R\) gleiche und gerade entgegengesetzte Kraft \(R'=-R=P+Q\) ist die Resultante von \(P\) und \(Q\).

\emph{Sollen daher zwei gegebene parallele Kräfte \(P\) und \(Q\) in eine zusammengesetzt werden}, so ziehe man in ihrer Ebene eine gegen ihre Richtungen beliebig geneigte Gerade und nenne \(F\), \(G\) die Durchschnitte derselben mit \(P\), \(Q\). Man theile nun die Gerade \(FG\) in \(H\) so, dass
\[GH:HF=P:Q.\]
Nach der Regel der Zeichen fällt dieser Punct \(H\) entweder zwischen \(F\) und \(G\), oder ausserhalb und zwar auf die Seite von \(F\) (wo absolut \(GH>HF\)), oder auf die Seite von \(G\) (wo absolut \(GH<HF\)), je nachdem \(P\) und \(Q\) einerlei Zeichen, d. i. einerlei Richtungen, oder entgegengesetzte haben und nachdem alsdann \(P\) absolut grösser oder kleiner als \(Q\) ist. Eine durch \(H\) mit \(P\) und \(Q\) parallel gelegte Kraft \(R'=P+Q\), die daher im ersten jener drei Fälle die gemeinschaftliche Richtung von \(P\) und \(Q\) hat und der Summe von \(P\) und \(Q\) gleich ist, in den beiden anderen nach der Richtung der jedesmal grösseren, \(P\) oder \(Q\), wirkt und der Differenz von \(P\) und \(Q\) gleich ist, wird die verlangte Resultante sein.

\emph{b}) Nur in dem Falle kann der Punct \(H\) nicht angegeben, also auch die Resultante von \(P\) und \(Q\) nicht construirt werden, wenn \(P=-Q\) ist, d. i. wenn die zwei zusammenzusetzenden Kräfte ein Paar ausmachen (vergl. \Go{or-1.1-s18}{§. 18}, Zus.). Denn alsdann wird \(R'=0\), und \(GH:HF=1:-1\), also \(GH:FH=1:1\), welcher Proportion, da \(F\) und \(G\) nicht zusammenfallen sollen, streng genommen, nicht Genüge geschehen kann, der man aber um so näher kommt, je weiter man \(H\) in der Linie \(FG\) nach der einen oder anderen Seite hinausrückt. Denn hierdurch nähern sich die Verhältnisse
\NFolio{MB3}{43}\[GH:FH=P:-Q\]
immer mehr der Einheit, und \(R'\) wird gegen \(P\) und \(Q\) immer kleiner.

\emph{In der Sprache der Analysis ist daher die Resultante eines Paares eine Kraft von der Intensität Null in unendlicher Entfernung.}

\emph{c}) \emph{Soll umgekehrt eine gegebene Kraft \(R'=-R\) in zwei andere mit ihr parallele und in derselben Ebene enthaltene Kräfte \(P\) und \(Q\) zerlegt werden}, so schneide eine gerade Linie die Richtung von \(R'\) und die ebenfalls als gegeben vorauszusetzenden Richtungslinien von \(P\) und \(Q\) in den Puncten \(H\), \(F\), \(G\), und man hat nach dem Vorigen die Gleichungen:
\[P=\frac{GH}{FG}\cdot R=\frac{HG}{FG}\cdot R',\quad Q=\frac{HF}{FG}\cdot R=\frac{FH}{FG}\cdot R',\]
wodurch mit gehöriger Rücksicht auf die Vorzeichen der Abschnitte \(FG\) u. s. w. die Intensitäten von \(P\) und \(Q\) und ihre Richtungen in Bezug auf \(R'\) vollkommen bestimmt werden.

\SecKey{1.1-s27}§. 27. Mittelst der Theorie der Kräftepaare wollen wir jetzt noch die Resultante zweier sich schneidenden Kräfte zu bestimmen suchen. Seien diese Kräfte durch \(FA\), \(FB\) (vergl. \Go{or-fig-MB3_043.12}{Fig. 12}) dargestellt. Die ihnen das Gleichgewicht haltende Kraft, deren Richtung ebenfalls durch \(F\) geht und in den Scheitelwinkel von \(AFB\) fällt (Grundsatz V und VII) sei \(FC\).

Man ergänze den Winkel \(AFB\) zu einem Parallelogramm \(AFBD\), so ist das Paar \(FA\), \(DB\) gleichwirkend mit dem Paare \(AD\), \(BF\) (\Go{or-1.1-s20}{§. 20}). Folglich sind auch die Kräfte \(FA\), \(FB\) gleichwirkend mit den Kräften \(AD\), \(BD\), folglich die durch \(F\) gehende Resultante der beiden ersteren Kräfte gleichwirkend mit der durch \(D\) gehenden Resultante der beiden letzteren; mithin ist \(FD\) die gemeinschaftliche Richtung der beiden Resultanten. Da nun wegen des Gleichgewichtes zwischen \(FA\), \(FB\), \(FC\), durch \(CF\) die Resultante von \(FA\), \(FB\) dargestellt wird, so müssen \(FD\) und \(FC\) in dieselbe Gerade fallen. Ebenso wird bewiesen, dass, wenn man den Winkel \(AFC\) zu einem Parallelogramm \(AFCE\) vollendet, die \(FB\) in die Verlängerung von \(EF\) fallen muss.

\Figs{\OneFig{MB3_043.12}{12}}
Hiernach ist \(AD\) mit \(FB\) sowohl, als auch mit \(EF\), und \(AE\) \NFolio{MB3}{44}mit \(FC\) sowohl, als mit \(DF\), parallel. Folglich ist auch \(ADFE\) ein Parallelogramm, mithin \(FD=EA=CF\), d. i. gleich der Resultante von \(FA\) und \(FB\), und es wird daher diese Resultante durch \(FD\) nicht allein der Richtung, sondern auch der Grösse nach ausgedrückt. --- Dies gibt den berühmten Satz vom Parallelogramm der Kräfte:

\emph{Schneiden sich die Richtungen zweier Kräfte, so ist, wenn man vom Schneidepuncte aus auf die Richtungen den Kräften proportionale Linien abträgt und diese zwei Linien zu einem Parallelogramm ergänzt, die durch den Schneidepunct der Kräfte gehende Diagonale des Parallelogramms ihrer Richtung und Grösse nach die Resultante der beiden Kräfte.}

\SecKey{1.1-s28}§. 28. \Sp{Zusätze}. \emph{a}) Soll eine gegebene Kraft \(FD\) in zwei andere durch \(F\) gehende und nach gegebenen Richtungen \(FG\), \(FH\) wirkende Kräfte zerlegt werden, so ziehe man durch \(D\) mit \(FH\), \(FG\) Parallelen, welche \(FG\), \(FH\) resp. in \(A\), \(B\) schneiden, und \(FA\), \(FB\) werden die gesuchten Kräfte sein.

\emph{b}) Die Kräfte \(FA\), \(FB\), \(FC\) sind resp. den Seiten \(FA\), \(AD\), \(DF\) des Dreiecks \(DFA\) gleich, und kommen auch ihren Richtungen nach mit denselben überein. Sind daher drei Kräfte bloss ihrer Intensität nach gegeben, und will man sie dergestalt auf einen Punct \(F'\) wirken lassen, dass sie einander das Gleichgewicht halten, so construire man aus ihnen ein Dreieck \(DFA\), und es werden die durch \(F'\) mit den Seiten des Dreiecks gleich und parallel gelegten Kräfte \(F'A'\), \(F'B'\), \(F'C'\) mit einander im Gleichgewichte sein. --- Kann aus den drei Kräften kein Dreieck construirt werden, ist also eine Kraft grösser, als die Summe der beiden anderen, so ist auch zwischen ihnen, wenn sie auf einen Punct wirken, auf keine Weise Gleichgewicht möglich.

\emph{c}) In dem aus den drei Kräften gebildeten Dreiecke \(DFA\) sind die Winkel \(ADF\), \(DFA\), \(FAD\) resp. den Nebenwinkeln gleich von denen, welche die auf \(F\) oder \(F'\) wirkenden Kräfte mit einander machen, d. i. den Nebenwinkeln von \(BFC\), \(CFA\), \(AFB\).

\emph{Alle zwischen den Seiten und Winkeln eines Dreiecks aus der Trigonometrie bekannten Relationen finden daher auch beim Gleichgewichte dreier auf einen Punct wirkender Kräfte zwischen ihnen selbst und den Supplementen der von ihnen mit einander gebildeten Winkel statt.} Es verhält sich daher beim Gleichgewichte:
\[FA:FB:FC=\sin BFC:\sin CFA:\sin AFB,\]
d. h. jede Kraft ist dem Sinus des von den zwei anderen Kräften \NFolio{MB3}{45}gebildeten Winkels proportional, --- auf analoge Art, wie bei drei parallelen Kräften im Gleichgewichte jede Kraft mit der gegenseitigen Entfernung der beiden anderen im Verhältnisse war. Diese Aehnlichkeit der Gesetze für beiderlei Arten von Gleichgewicht rührt, wie man leicht wahrnimmt, daher, dass parallele Kräfte auch als solche angesehen werden können, die sich in unendlicher Entfernung unter unendlich kleinen Winkeln schneiden, und dass die Sinus dieser Winkel den gegenseitigen Abständen der Parallelen proportional zu achten sind. Man hätte daher das Gleichgewicht zwischen parallelen Kräften auch unmittelbar aus dem Gleichgewichte zwischen Kräften, die sich in einem Puncte treffen, als den Grenzfall dieses letzteren ableiten können.

\ShortRule
\Head{\HeadMark{1.1-h226}{Gleichgewicht zwischen vier Kräften in einer Ebene}Gleichgewicht zwischen vier Kräften in einer Ebene.}
\SecKey{1.1-s29}§. 29. Die eben erhaltenen Sätze vom Gleichgewichte zwischen drei Kräften in einer Ebene sind, wie sich zeigen lässt, hinreichend, um die Bedingungen des Gleichgewichtes für irgend ein System auf einen freien Körper wirkender Kräfte zu entwickeln. Indessen werde ich, um zu diesen allgemeinen Bedingungen zu gelangen, von jenen Sätzen keinen unmittelbaren Gebrauch machen, sondern, von der Theorie der Paare ausgehend, einen mehr analytischen Weg einschlagen, auf dem sich zuletzt jene Sätze, als die speciellsten Fälle der allgemeinen Resultate, wieder finden werden. --- Mag hier nur noch eine einfache Anwendung des Parallelogramms der Kräfte auf ein System von vier Kräften in einer Ebene eine Stelle finden.

\emph{Von vier in einer Ebene wirkenden Kräften sind die Richtungen gegeben; man soll hieraus unter der Voraussetzung, dass sich die Kräfte das Gleichgewicht halten, die Verhältnisse ihrer Intensitäten finden.}

Vier in einer Ebene enthaltene Gerade bestimmen im Allgemeinen drei Vierecke, bei deren einem von keiner Seite oder der Verlängerung derselben die gegenüberliegende Seite innerhalb ihrer Endpuncte geschnitten wird. Sei \(ABCD\) (vergl. \Go{or-fig-MB3_046.13}{Fig. 13}, folgende Seite) dieses eine der drei Vierecke, welche von den Richtungen der vier Kräfte gebildet werden.

Die Kräfte in den Linien \(AB\), \(BC\), \(CD\), \(DA\) heissen resp. \(p\), \(q\), \(r\), \(s\); die Resultante von \(p\) und \(q\), welche durch \(B\) geht, heisse \(t\), und die durch \(D\) gehende Resultante von \(r\) und \(s\) nenne man \(u\). \NFolio{MB3}{46}Weil \(p\), \(q\), \(r\), \(s\), folglich auch \(t\) und \(u\), einander das Gleichgewicht halten sollen, so sind \(t\) und \(u\) einander gleich und wirken in der Diagonale \(BD\) nach entgegengesetzten Richtungen. Nimmt man daher \(AB\), nicht \(BA\), als die Richtung von \(p\), so muss, damit die Resultante \(t\) innerhalb des Winkels von \(p\) mit \(q\) fällt, \(CB\) die Richtung von \(q\) sein. \(DB\) ist dann die Richtung von \(t\), folglich \(BD\) die von \(u\), und \(CD\), \(AD\) die Richtungen von \(r\), \(s\).

\Figs{\OneFig{MB3_046.13}{13}}
Man construire nun ein Dreieck, dessen Seiten \(ab\), \(bc\), \(ac\) mit \(AB\), \(CB\), \(DB\), als den Richtungen von \(p\), \(q\), \(t\) parallel sind, so verhalten sich (\Go{or-1.1-s28}{§. 28}, \emph{b})
\[p:q:t=ab:bc:ac;\]
und ebenso ist, wenn man über \(ab\) ein zweites Dreieck beschreibt, dessen Seiten \(da\) und \(db\) mit \(AD\) und \(AC\), als den Richtungen, welche \(s\) und die Resultante von \(p\) und \(s\) haben, parallel sind:
\[p:s=ab:da,\]
folglich
\[s:t=da:ac.\]

Da ferner \(s\), \(t\), \(r\) sich das Gleichgewicht halten, und \(da\), \(ac\) mit den Richtungen der Kräfte \(s\), \(t\) parallel, ihnen selbst aber erwiesenermaassen proportional sind, so ist \(cd\) der Kraft \(r\) parallel und es verhält sich:
\[s:r=da:cd,\]
und somit sind die Verhältnisse zwischen den Intensitäten der Kräfte gefunden.

Bemerkt man hierbei noch, dass das Viereck \(abcd\) zu dem Viereck \(ABCD\) in derselben Beziehung steht, wie letzteres zu ersterem, und dass, wenn die Richtung von \(p\) gleichlaufend mit \(ab\), nicht mit \(ba\) ist, die Richtung von \(q\) gleichlaufend mit \(bc\), nicht mit \(cb\), genommen werden muss u. s. w., so kann man das erhaltene Resultat folgendergestalt ausdrücken:

\emph{Wenn von zwei ebenen Vierecken \(ABCD\) und \(abcd\) die Diagonalen \NFolio{MB3}{47}des einen mit den ungleichnamigen Diagonalen des anderen, d. i. \(AC\) mit \(bd\) und \(BD\) mit \(ac\), und drei Seiten \(DA\), \(AB\), \(BC\) des einen mit den gleichnamigen Seiten \(da\), \(ab\), \(bc\) des anderen parallel sind, so sind auch die zwei übrigen Seiten \(CD\) und \(cd\) einander parallel; und vier Kräfte, deren Intensitäten den Seiten des einen Vierecks proportional sind, und deren Richtungen in die entsprechenden Seiten des anderen Vierecks fallen und dabei mit den im ersten Vierecke durch die Aufeinanderfolge der Ecken bestimmten Richtungen der Seiten übereinstimmen, halten einander das Gleichgewicht.}

\ShortRule
\Head{\HeadMark{1.1-h237}{Drittes Kapitel. Vom Gleichgewichte zwischen Kräften in einer Ebene überhaupt}Drittes Kapitel.\NL Vom Gleichgewichte zwischen Kräften in einer Ebene überhaupt.}
\SecKey{1.1-s30}§. 30. Bei Untersuchungen über das Gleichgewicht eines Systems von Kräften in einer Ebene verstehe man unter \Sp{dem Momente einer Kraft in Bezug auf einen Punct der Ebene} das Moment des Paares (vergl. \Go{or-1.1-s23}{§. 23}), welches von der Kraft und einer ihr gleichen, parallelen und entgegengesetzten durch den Punct gelegten Kraft gebildet wird. Der geometrische Ausdruck des Momentes der Kraft \(AB\) in Bezug auf den Punct \(M\) ist daher das Parallelogramm, zu welchem sich das Dreieck \(MAB\) ergänzen lässt, oder das Doppelte dieses Dreiecks. Der numerische Werth des Moments aber ist das Product aus der Kraft in ihren Abstand von dem Puncte, und dieses Product ist nach \Go{or-1.1-s23}{§. 23} und \Go{or-1.1-s16}{§. 16} positiv oder negativ zu nehmen, je nachdem die Richtung der Kraft, von dem Puncte aus beobachtet, von der Rechten nach der Linken z. B. oder von der Linken nach der Rechten geht, oder, was dasselbe ist: je nachdem, wenn der Punct unbeweglich wäre, die Ebene um ihn nach der einen oder anderen Seite zu von der Kraft gedreht werden würde.

Das Moment einer und derselben Kraft ist demnach ihrem Abstande von dem Puncte, worauf sie bezogen wird, proportional, und kann nur für solche Puncte von gleicher Grösse sein, die in einer mit der Kraft gezogenen Parallele liegen. Für zwei Puncte, die auf \NFolio{MB3}{48}entgegengesetzten Seiten der Kraft sich befinden, haben die Momente entgegengesetzte Zeichen, und für einen in der Richtung der Kraft selbst gelegenen Punct ist das Moment gleich Null. Für drei Puncte endlich, die nicht in einer Geraden liegen, kann es keine Kraft geben, die in Bezug auf dieselben der Grösse und dem Zeichen nach gleiche Momente hätte.

\SecKey{1.1-s31}§. 31. Was wir in dem zweiten Kapitel das Moment eines Paares genannt haben, ist nichts anderes, als die Summe der Momente der zwei das Paar bildenden Kräfte in Bezug auf einen beliebigen Punct der Ebene des Paares. Denn sind \(AB\), \(CD\) (vergl. \Go{or-fig-MB3_048.14}{Fig. 14}) die zwei Kräfte eines Paares, und \(M\) der Punct ihrer Ebene, auf welchen sie bezogen werden sollen, so ist, wenn man durch \(M\) eine der Kraft \(AB\) gleiche, parallele und entgegengesetzte Kraft \(FG\) legt, das Moment von \(AB\) in Bezug auf \(M\), gleich dem Momente des Paares \(AB\), \(FG\), und das Moment von \(CD\) in Bezug auf \(M\) gleich dem Momente des Paares \(CD\), \(GF\); folglich die Summe der Momente von \(AB\) und \(CD\) in Bezug auf \(M\) gleich der Summe der Momente der Paare \(AB\), \(FG\) und \(CD\), \(GF\), gleich dem Momente des Paares \(AB\), \(CD\), da die Paare \(AB\), \(FG\) und \(CD\), \(GF\) zusammen gleichwirkend mit dem Paare \(AB\), \(CD\) sind.

\Figs{\OneFig{MB3_048.14}{14}}
\emph{Ein Kräftepaar besitzt demnach die merkwürdige Eigenschaft, dass die Summe der Momente seiner Kräfte ganz unabhängig von dem Puncte ist, worauf die Momente bezogen werden.}

Es ist diese Summe dem Momente der einen Kraft selbst gleich, wenn man dasselbe auf einen in der Richtung der anderen Kraft liegenden Punct bezieht.

So wie übrigens diese constante Summe der Momente von den Kräften eines Paares in dem Vorigen das Moment des Paares selbst genannt wurde, so soll auch in der Folge die Summe der Momente von den Kräften eines beliebigen Systems in Bezug auf einen gewissen Punct der Ebene, worin das System enthalten ist, \Sp{das Moment des Systems} in Beziehung auf diesen Punct heissen.

\SecKey{1.1-s32}§. 32. Dieses vorausgeschickt, seien \(AB\), \(CD\), \(EF\), \(\ldots\) (vergl. \Go{or-fig-MB3_049.15}{Fig. 15}) mehrere in einer Ebene nach beliebigen Richtungen wirkende Kräfte. Durch einen willkürlich in der Ebene genommenen Punct \(M\) lege man \(A'B'\), \(C'D'\), \(E'F'\), \(\ldots\) resp. den Kräften \(AB\), \NFolio{MB3}{49}\(CD\), \(EF\), \(\ldots\) gleich, parallel und nach entgegengesetzten Richtungen. Alsdann ist das System der Kräfte \(AB\), \(CD\), \(EF\), \(\ldots\), welches der Kürze willen \(S\) genannt werde, gleichwirkend mit dem Systeme der Paare \(AB\), \(A'B'\); \(CD\), \(C'D'\); \(EF\), \(E'F'\); \(\ldots\), welches \(W\) heisse, in Verbindung mit dem Systeme der durch den Punct \(M\) gehenden Kräfte \(B'A'\), \(D'C'\), \(F'E'\), \(\ldots\), welches man \(V\) nenne, indem sich in den beiden letzteren Systemen die Kräfte \(A'B'\), \(C'D'\), \(\ldots\) mit \(B'A'\), \(D'C'\), \(\ldots\) aufheben, und bloss die Kräfte \(AB\), \(CD\), \(\ldots\) des ersten Systems übrig bleiben. --- Hinsichtlich des Gleichgewichtes können nun dabei folgende vier Fälle eintreten:

\Figs{\OneFig{MB3_049.15}{15}}
1) Jedes der beiden Systeme \(V\) und \(W\) ist für sich im Gleichgewichte, mithin auch \(S\).

2) \(V\) ist für sich im Gleichgewichte, nicht aber \(W\). \(S\) ist dann gleichwirkend mit \(W\), und hat daher ein Paar zur Resultante (\Go{or-1.1-s23}{§. 23}).

3) \(W\) ist allein im Gleichgewichte. Alsdann ist \(S\) gleichwirkend mit \(V\), hat also zur Resultante eine einfache Kraft (\Go{or-1.1-s9}{§. 9}, V).

4) Weder \(V\) noch \(W\) ist im Gleichgewichte. Die einfache Kraft, welche dann \(V\), und das Paar, welches \(W\) zur Resultante hat, lassen sich aber wieder zu einer einfachen Kraft (\Go{or-1.1-s18}{§. 18}) zusammensetzen, welche die Resultante des mit \(V\) und \(W\) gleichwirkenden \(S\) ist.

\emph{Wir ersehen hieraus, dass ein System \(S\) von Kräften in einer Ebene entweder im Gleichgewichte ist, oder ein Paar, oder eine einfache Kraft zur Resultante hat.} Zugleich aber sind wir damit in den Stand gesetzt, die Bedingungen anzugeben, unter denen diese drei Fälle einzeln stattfinden.

\SecKey{1.1-s33}§. 33. Soll zuerst in dem Systeme \(S\) Gleichgewicht herrschen, so ist dieses nicht anders möglich, als wenn von den Systemen \(V\) und \(W\) jedes für sich im Gleichgewichte ist. Sind aber die Paare \(AB\), \(A'B'\); \(CD\), \(C'D'\); \(\ldots\), aus denen \(W\) besteht, im Gleichgewichte, so ist die Summe der Momente dieser Paare Null (\Go{or-1.1-s23}{§. 23}). Da nun das Moment des Paares \(AB\), \(A'B'\) einerlei mit dem Momente der einfachen Kraft \(AB\) in Bezug auf den in \(A'B'\) liegenden Punct \(M\) ist (\Go{or-1.1-s31}{§. 31}), und dasselbe auch rücksichtlich der übrigen Paare gilt, so ist die Summe der Momente von \(AB\), \(CD\), \(EF\), oder kürzer, das Moment des Systems \(S\) (\Go{or-1.1-s31}{§. 31}), in Bezug auf \(M\), Null; also:

\NFolio{MB3}{50}A. \emph{Ist ein System von Kräften, die in einer Ebene nach beliebigen Richtungen wirken, im Gleichgewichte, so ist das Moment des Systems für jeden Punct der Ebene Null.}

Aus zwei mit einander gleichwirkenden Systemen von Kräften lässt sich immer ein im Zustande des Gleichgewichtes befindliches System bilden, wenn man die Kräfte des einen der beiden Systeme mit entgegengesetzten Richtungen den Kräften des anderen hinzufügt. Da nun zwei einander gleiche und gerade entgegengesetzte Kräfte in Bezug auf denselben Punct offenbar auch gleiche und entgegengesetzte Momente haben, so können wir den vorigen Satz auch folgenderweise ausdrücken:

\emph{Zwei gleichwirkende Systeme von Kräften in einer Ebene haben in Bezug auf einen und denselben Punct der Ebene gleiche Momente.} --- Das Moment eines Systems, welches ein Kräftepaar, oder eine einfache Kraft zur Resultante hat, ist daher dem Momente des Paares, oder der einfachen Kraft gleich; also mit Berücksichtigung der Eigenschaften dieser letzteren Momente (\Go{or-1.1-s30}{§§. 30}. \Go{or-1.1-s31}{31}):

B. \emph{Hat ein in einer Ebene enthaltenes System ein Kräftepaar zur Resultante, so ist das Moment des Systems für keinen Punct der Ebene Null, für alle aber von einer und derselben Grösse.}

C. \emph{Reducirt sich das System auf eine einzige Kraft, so sind seine Momente nur für diejenigen Puncte der Ebene Null, welche in der Resultante selbst liegen, und überhaupt sind die Momente, welche das System für irgend drei, nicht in einer Geraden liegende Puncte hat, nicht alle drei einander gleich.}

Da es ausser diesen drei Fällen A, B und C keinen anderen noch gibt, so ist es gestattet, auch umgekehrt zu schliessen:

A*. \emph{Hat man ein System von Kräften in einer Ebene, und sind für drei Puncte der Ebene, welche nicht in einer Geraden liegen, die Momente des Systems einzeln Null, so ist das System im Gleichgewichte, und sein Moment auch für jeden vierten Punct der Ebene Null.}

B*. \emph{Sind für gedachte drei Puncte die Momente nicht Null, jedoch von gleicher Grösse, so reducirt sich das System auf ein Kräftepaar, und sein Moment ist für jeden vierten Punct der Ebene von derselben Grösse.}

C*. \emph{Wird keine dieser beiden Bedingungen erfüllt, so hat das System eine einfache Kraft zur Resultante.}

\SecKey{1.1-s34}§. 34. Um von dem Vorigen eine einfache und zugleich für das Folgende nutzbare Anwendung zu machen, wollen wir bei dem Parallelogramm \(OACB\) (vergl. \Go{or-fig-MB3_051.16_a}{Fig. 16}, \emph{a}) das Moment der drei durch \NFolio{MB3}{51}\(OA\), \(OB\), \(CO\) dargestellten Kräfte in Bezug auf die drei Puncte \(O\), \(A\), \(B\) betrachten.

Weil \(O\) ein Punct in der Richtung jeder der drei Kräfte ist, so ist in Bezug auf ihn das Moment jeder derselben gleich Null, also auch die Summe dieser Momente oder das Moment der drei Kräfte gleich Null.

In Bezug auf \(A\) sind die Momente von \(OB\) und \(CO\) einander entgegengesetzt, und ihrem absoluten Werthe nach einander gleich, weil es die Dreiecke \(AOB\) und \(ACO\) sind, deren Doppelte diese Momente ausdrücken. Es ist mithin die Summe derselben gleich Null, und da in Bezug auf \(A\) das Moment von \(OA\) gleich Null ist, so ist für \(A\) das Moment aller drei Kräfte gleichfalls gleich Null.

\Figs{\OneFig{MB3_051.16_a}{16, a}}
Ebenso wird bewiesen, dass auch in Bezug auf den Punct \(B\) das Moment dieser Kräfte gleich Null ist.

Da also für jeden der drei Puncte \(O\), \(A\), \(B\) das Moment der drei Kräfte Null ist, und diese Puncte nicht in einer Geraden liegen, so sind die Kräfte im Gleichgewichte, und ihr Moment auch für jeden vierten Punct ihrer Ebene Null, oder, was dasselbe ausdrückt: \(OC\) ist die Resultante von \(OA\) und \(OB\) (\Go{or-1.1-s27}{§. 27}) und für jeden Punct \(H\) in der Ebene dieser Kräfte ist die Summe der Dreiecke \(HOA\) und \(HOB\) dem Dreiecke \(HOC\) gleich; d. h.

\emph{Von drei Dreiecken in einer Ebene, welche eine gemeinschaftliche Ecke \(H\) und zu gegenüberstehenden Seiten zwei anstossende Seiten \(OA\) und \(OB\), und die durch die denselben gemeinschaftliche Ecke gehende Diagonale \(OC\) eines Parallelogramms haben, ist die Summe der beiden ersten Dreiecke \(HOA\) und \(HOB\) dem dritten \(HOC\) gleich.}

Nur hat man in dieser Formel, wenn sie allgemeine Gültigkeit haben soll, stets die \Sp{Vorzeichen der Dreiecke} gehörig mit zu berücksichtigen, und, nach der in \Go{or-1.1-s30}{§. 30} für die Momente gegebenen Regel, jedes Dreieck \Sp{positiv} oder \Sp{negativ} zu nehmen, jenachdem, von der in seinem Ausdrucke zuerst gesetzten Ecke \(H\) aus, die Richtung von der zweiten nach der dritten nach rechts z. B. oder nach links gehend erscheint. So haben in \Go{or-fig-MB3_051.16_a}{Fig. 16}, \emph{a} die drei Dreiecke \(HOA\), \(HOB\), \(HOC\) einerlei Zeichen; dagegen liegt in \Go{or-fig-MB3_051.16_a}{Fig. 16}, \emph{b} (folgende Seite) der Punct \(H\) so, dass dem Dreiecke \(HOB\) das entgegengesetzte Zeichen der beiden übrigen zukommt.

\NFolio{MB3}{52}Auch in dem Folgenden hat man, wenn Dreiecksflächen durch Nebeneinanderstellung der die Ecken bezeichnenden Buchstaben ausgedrückt werden, auf die Ordnung der Buchstaben immer mit Rücksicht zu nehmen und hiernach das Vorzeichen der Fläche zu beurtheilen. Man lasse nämlich, was mit der vorigen Bestimmung auf dasselbe hinauskommt, um den im Ausdrucke zuerst gesetzten Punct eine von ihm ausgehende Gerade sich dergestalt drehen, dass ihr Endpunct von dem zweiten nach dem dritten Puncte des Ausdrucks fortgeht, sie selbst also die Fläche des Dreiecks beschreibt; und jenachdem der Sinn dieser Drehung mit dem voraus festgesetzten positiven Sinne der Drehung in der Ebene übereinstimmt oder nicht, lege man der \Sp{Fläche} einen \Sp{positiven} oder \Sp{negativen Werth} bei.

\Figs{\OneFig{MB3_052.16_b}{16, b}}
Wie man leicht sieht, haben hiernach von den sechs möglichen Ausdrücken
\[ABC,\quad BCA,\quad CAB,\quad ACB,\quad BAC,\quad CBA\]
für eine Dreicksfläche\Sic{5}, deren Ecken \(A\), \(B\), \(C\) sind, die drei ersteren einerlei Zeichen, die drei letzteren aber das entgegengesetzte der ersteren.

\SecKey{1.1-s35}§. 35. \Sp{Zusätze}. \emph{a}) Der geometrische Satz des \Go{or-1.1-s34}{§. 34} kann noch folgendergestalt ausgedrückt werden: Legt man durch eine Ecke \(O\) eines Dreiecks \(OCH\) in seiner Ebene zwei sich unter einem beliebigen Winkel schneidende Axen \(m\) und \(n\), und projicirt auf sie durch Parallelen mit ihnen eine der beiden anderen Ecken, \(C\), so ist, wenn \(A\) und \(B\) diese Projectionen von \(C\) auf \(m\) und \(n\) sind, das Dreieck \(OCH\) gleich der Summe der beiden Dreiecke \(OAH\) und \(OBH\), die man erhält, wenn man in dem Ausdrucke des ersteren für die Ecke \(C\) successive ihre Projectionen setzt.

\emph{b}) Auf gleiche Weise hat man, wenn \(F\) und \(G\) die Projectionen von \(H\) auf dieselben Axen \(m\) und \(n\) sind:
\[\begin{aligned}OAH&=OAF+OAG,\\ OBH&=OBF+OBG.\end{aligned}\]

Weil aber \(O\), \(A\), \(F\) sowohl, als \(O\), \(B\), \(G\), in gerader Linie liegen, so ist jedes der Dreiecke \(OAF\) und \(OBG\) Null, und daher
\[OAH=OAG,\quad OBH=OBF,\] \NFolio{MB3}{53}folglich
\[OCH=OAH+OBH=OAG+OBF=OAG-OFB.\]

\emph{c}) Werden \(m\), \(n\) zu zwei Coordinatenaxen genommen, so sind \(OA\), \(OB\) die Coordinaten von \(C\), und \(OF\), \(OG\) die Coordinaten von \(H\). Mittelst der letzterhaltenen Formel lässt sich dann leicht der Inhalt eines Dreiecks \(OCH\), dessen eine Ecke der Anfangspunct der Coordinaten ist, durch die Coordinaten der beiden anderen Ecken ausdrücken. Bezeichnet nämlich in dem Ausdrucke \(OAG\) eines Dreiecks der zuerst gesetzte Buchstabe \(O\) den Anfangspunct der Coordinaten, der zweite \(A\) einen Punct in der Axe \(m\), der dritte \(G\) einen Punct in der Axe \(n\), und ist \(\alpha\) der Winkel, um welchen nach dem vorher festgesetzten positiven Sinne der Drehung der positive Theil von \(m\) gedreht werden muss, bis er mit dem positiven Theile von \(n\) zusammenfällt, so ist immer nicht allein rücksichtlich des absoluten Werthes, sondern auch mit Hinsicht auf das Zeichen, der Inhalt des Dreiecks \(OAG\) dargestellt durch
\[OAG=\frac{1}{2}.OA.OG.\sin\alpha.\]

Denn liegen \(A\) und \(G\) von \(O\) nach den positiven Seiten der Axen \(m\) und \(n\) zu, und ist \(\alpha<180^{\circ}\), so sind sämmtliche Factoren des den Werth von \(OAG\) ausdrückenden Products positiv, und man überzeugt sich durch unmittelbare Anschauung, dass dann nach der zu Ende des \Go{or-1.1-s34}{§. 34} gegebenen Regel auch die Dreiecksfläche \(OAG\) einen positiven Werth hat. Eben so leicht gewahrt man, dass, wenn entweder \(A\) von der positiven auf die negative Seite von \(m\) rückt und damit \(OA\) negativ wird, oder wenn \(OG\) negativ wird, oder wenn \(\sin\alpha\) es wird, jedesmal auch die Fläche \(OAG\) ihr Zeichen ändert, und dass somit letztere Formel allgemeine Gültigkeit hat.

Bezeichnet man daher die Coordinaten von \(C\) mit \(a\), \(b\) und die von \(H\) mit \(f\), \(g\), so ist in jedem Falle
\[OAG=\frac{1}{2}ag\sin\alpha,\quad\text{ ebenso }\quad OFB=\frac{1}{2}fb\sin\alpha,\]
und ergibt sich nach der Formel in \emph{b}) \emph{als Ausdruck des Inhaltes des Dreiecks \(OCH\) durch die Coordinaten seiner Ecken:}
\[OCH=\frac{1}{2}(ag-fb)\sin\alpha.\]

\SecKey{1.1-s36}§. 36. Um jetzt, den in \Go{or-1.1-s33}{§. 33} erhaltenen Resultaten gemäss, irgend ein vorgelegtes System von Kräften in einer Ebene leicht beurtheilen und, falls es eine Resultante hat, dieselbe berechnen zu können, wollen wir alle Puncte der Ebene auf zwei Axen von Coordinaten \(x\) und \(y\) beziehen. Der Winkel der Axe der \(y\) mit der der \(x\) sei gleich \(\alpha\) (von dessen Bestimmung dasselbe gelte, was in \NFolio{MB3}{54}\Go{or-1.1-s35}{§. 35} von der Bestimmung des Winkels der Axe \(n\) mit \(m\) gesagt worden).

Indem wir nun, wie in dem Vorhergehenden, eine in der Ebene wirkende Kraft \(C\Sic{6}\) ihrer Intensität und Richtung nach durch eine gerade Linie \(AB\) ausdrücken, seien die Coordinaten des Punctes \(A\) mit \(x\), \(y\); die des Punctes \(B\) mit \(x+X\), \(y+Y\) bezeichnet. Hiernach sind \(X\) und \(Y\) die Projectionen der Linie \(AB\) auf die Axen der \(x\) und der \(y\), und stellen damit zugleich Kräfte vor, zu denen sich die Kraft \(P\) ebenso, wie die Linie \(AB\) zu ihren Projectionen verhält.

Durch \(x\), \(y\), \(X\), \(Y\) ist daher die Kraft vollkommen bestimmt: durch \(x\), \(y\) ein Punct ihrer Richtung, und durch \(X\), \(Y\) ihre Intensität und die Winkel ihrer Richtung mit den Coordinatenaxen, --- die Winkel schon durch das Verhältniss \(X:Y\). Ist nämlich \(\varphi\) der Winkel, den die Kraft \(AB=P\) mit der Axe der \(x\) macht, d. h. der Winkel, um welchen diese Axe nach dem vorher als positiv bestimmten Sinne gedreht werden muss, bis sie mit \(P\) parallel wird, und ihre positive Richtung mit der Richtung von \(P\) selbst, nicht mit der entgegengesetzten, übereinkommt, so folgt aus der Betrachtung des Dreiecks, welches von \(AB\) und von den durch \(A\) und \(B\) mit den Axen der \(x\) und \(y\) gelegten Parallelen gebildet wird:
\[\frac{P}{\sin\alpha}=\frac{X}{\sin(\alpha-\varphi)}=\frac{Y}{\sin\varphi},\]
wodurch sich \(X\) und \(Y\) aus \(P\) und \(\varphi\), und umgekehrt \(P\) und \(\varphi\) aus \(X\) und \(Y\), finden lassen.

In der analytischen Geometrie ist es gewöhnlich, einen Punct, dessen Coordinaten \(x\) und \(y\) sind, durch \((x,y)\) auszudrücken. Auch hier werde ich von dieser Abkürzung Gebrauch machen, und zugleich auf analoge Weise eine \Sp{Kraft}, deren \Sp{Projectionen auf die Axen} der \(x\) und \(y\) resp. \(X\) und \(Y\) sind, mit \((X,Y)\) bezeichnen.

Eine andere Kraft \((X',Y')\) ist hiernach mit \((X,Y)\) parallel, wenn \(X':X=Y':Y\), und jenachdem der Exponent dieser Verhältnisse positiv oder negativ ist, haben die beiden Kräfte einerlei oder entgegengesetzte Richtungen. Die Kräfte \((X,Y)\) und \((-X,-Y)\) bilden daher im Allgemeinen ein Paar, halten aber einander das Gleichgewicht, wenn die parallelen Richtungen beider zusammenfallen. \((X,0)\) ist der Ausdruck einer mit der Axe der \(x\) parallel wirkenden Kraft \(X\), sowie \((0,Y)\) die Kraft \(Y\) in einer mit der Axe der \(y\) parallelen Lage vorstellt; u. s. w.

\SecKey{1.1-s37}§. 37. Bezeichnet \(O\) den Anfangspunct der Coordinaten, so ist, wie man aus der analytischen Geometrie weiss, und wie auch in \NFolio{MB3}{55}\Go{or-1.1-s35}{§. 35} durch statische Betrachtungen erwiesen worden, der doppelte Inhalt der Dreiecksfläche \(OAB\), von deren Ecken \(A\) und \(B\) die Coordinaten resp. \(x\), \(y\) und \(x+X\), \(y+Y\) sind,
\[2OAB=(x[y+Y]-y[x+X])\sin\alpha=(xY-yX)\sin\alpha.\]

\emph{Dies ist also zugleich das Moment der durch den Punct \((x,y)\) gehenden Kraft \((X,Y)\) in Bezug auf den Anfangspunct der Coordinaten.}

Wird das Moment nicht in Bezug auf den Anfangspunct, sondern für irgend einen anderen Punct \(H\) der Ebene, dessen Coordinaten \(f\), \(g\) sind, verlangt, so kommt, weil für diesen als Anfangspunct die vorigen Coordinaten \(x\), \(y\) in \(x-f\), \(y-g\) übergehen:
\[[(x-f)Y-(y-g)X]\sin\alpha.\]

Hat man daher ein System von Kräften \((X,Y)\), \((X',Y')\), \((X'',Y'')\), \(\ldots\) in einer Ebene, welche resp. durch die Puncte \((x,y)\), \((x',y')\), \((x'',y'')\), \(\ldots\) gehen, so erhält man das Moment des ganzen Systems in Bezug auf den Punct \(H\) oder \((f,g)\), wenn man nach letzterer Formel das Moment jeder Kraft einzeln entwickelt und alle diese Momente in eine Summe bringt.

\emph{Dies gibt, wenn das Moment des Systems in Beziehung auf \(H\) mit \((H)\) bezeichnet, und die von den Coordinaten dieses Punctes unabhängigen Summen}
\[\begin{aligned}X+X'+X''+\ldots&=A\\ Y+Y'+Y''+\ldots&=B\\ xY-yX+x'Y'-y'X'+\ldots&=N\end{aligned}\]
\emph{gesetzt werden:}
\[(H)=(gA-fB+N)\sin\alpha.\]

Mit Hülfe dieses Ausdrucks für das Moment eines Systems von Kräften in einer Ebene lassen sich nun alle hierher gehörigen Aufgaben ohne Schwierigkeit lösen.

\SecKey{1.1-s38}§. 38. Soll erstlich das System im Gleichgewichte sein, so muss für jede Lage des Punctes \(H\) in der Ebene, also für alle Werthe, die \(f\) und \(g\) annehmen können, das Moment \((H)=0\) sein (\Go{or-1.1-s33}{§. 33}, A). Dieses ist aber nicht anders möglich, als wenn:
\[A=0,\quad B=0,\quad N=0;\]
und umgekehrt wird, wenn diese Gleichungen erfüllt werden, für jeden Ort von \(H\), \((H)=0\), und findet somit Gleichgewicht statt (\Go{or-1.1-s33}{§. 33}, A*).

\emph{Daher sind diese drei Gleichungen die nothwendigen und hinreichenden Bedingungen für das Gleichgewicht.}

\NFolio{MB3}{56}Die zwei ersten drücken aus, dass die Summe der Projectionen der Kräfte auf die Axe der \(x\), und die Summe der Projectionen auf die Axe der \(y\), jede für sich, gleich Null ist. Die dritte Gleichung gibt zu erkennen, dass das Moment des Systems in Bezug auf den Anfangspunct der Coordinaten gleich Null ist. Denn versetzt man \(H\) in den Anfangspunct, so werden \(f\) und \(g\) gleich Null und damit \((H)=N\sin\alpha\).

Uebrigens würde man zu diesen drei Bedingungsgleichungen schon gekommen sein, wenn man nur für drei Puncte \((f,g)\), \((f',g')\), \((f'',g'')\), wobei nicht die Relation
\[f(g'-g'')+f'(g''-g)+f''(g-g')=0\]
obwaltet, das Moment gleich Null gesetzt hätte; --- übereinstimmend damit, dass, wenn das Moment für drei Puncte der Ebene, die nicht in einer Geraden liegen, gleich Null ist, es damit auch für alle übrigen Puncte der Ebene verschwindet.

\SecKey{1.1-s39}§. 39. Soll zweitens sich das System auf ein Paar reduciren, so muss \((H)\) für jede Lage des Punctes \(H\) von constanter Grösse, also unabhängig von \(f\) und \(g\) sein (\Go{or-1.1-s33}{§. 33}, B). Dies führt zu den zwei Gleichungen \(A=0\), \(B=0\), wodurch \((H)\) den constanten Werth \(N\sin\alpha\) erhält, welcher nicht Null sein darf. Sind umgekehrt \(A\) und \(B\) gleich Null, so ist \((H)\) für alle Werthe von \(f\) und \(g\) von derselben Grösse, und das System, wenn es nicht im Gleichgewichte ist, hat ein Paar zur Resultante (\Go{or-1.1-s33}{§. 33}, B*), dessen Moment seinem Sinne und seiner Grösse nach durch \(N\sin\alpha\) gegeben ist.

Die Bedingungen, dass die Summen der Projectionen der Kräfte auf die Axen der \(x\) und \(y\) einzeln gleich Null sind, sind demnach hinreichend und nothwendig, um uns zu vergewissern, dass das System, wofern es nicht im Gleichgewichte ist, sich auf ein Kräftepaar reducirt. Man bemerke hierbei noch, dass, wenn die Kräfte durch Parallelen mit der Axe der \(y\) (der \(x\)) auf die Axe der \(x\) (der \(y\)) projicirt werden, und die Summe der Projectionen Null ist, sie dieses bleibt, wenn man statt der Axe der \(x\) (der \(y\)) irgend eine andere Gerade der Ebene zur Projectionslinie wählt. Da also die Lage der Geraden, auf welche projicirt wird, hierbei nicht in Rücksicht kommt, so können wir, diese Gerade ganz unerwähnt lassend, das eben erhaltene Resultat folgendergestalt ausdrücken:

\emph{Werden die Kräfte zu zweien Malen, jedes Mal durch Parallelen mit einer anderen Richtung in der Ebene, projicirt, und ist beide Male die Summe der Projectionen Null, so halten sich die Kräfte das Gleichgewicht, oder sie reduciren sich auf ein Paar, und die Summe der} \NFolio{MB3}{57}\emph{Projectionen ist auch für jede dritte Richtung der projicirenden Parallelen Null.}

Denken wir uns die Projectionen als in der Axe selbst, worauf projicirt wird, wirkende Kräfte, so können wir statt des Ausdrucks: die Summe der Projectionen sei Null, nach \Go{or-1.1-s14}{§. 14}, \emph{d} auch sagen: die Projectionen der Kräfte seien im Gleichgewichte mit einander.

\SecKey{1.1-s40}§. 40. Werden die Bedingungen \(A=0\), \(B=0\) nicht erfüllt, so hat das System eine einfache Resultante. Sie sei \((X_1,Y_1)\), und \((x_1,y_1)\) ein beliebiger Punct ihrer Richtung. Da die Resultante, in gerade entgegengesetzter Richtung genommen, mit dem Systeme das Gleichgewicht hält, so hat man, um sie zu bestimmen, nur die Bedingungen für das Gleichgewicht zwischen den Kräften des Systems und einer durch den Punct \((x_1,y_1)\) gehenden Kraft \((-X_1,-Y_1)\) niederzuschreiben. Diese Gleichungen sind (\Go{or-1.1-s38}{§. 38}):
\[\begin{gathered}-X_1+A=0,\quad -Y_1+B=0,\\ -x_1Y_1+y_1X_1+N=0.\end{gathered}\]

Hieraus folgt:
\[X_1=A,\quad Y_1=B,\quad x_1B-y_1A=N.\]

Nach den zwei ersten dieser drei Gleichungen sind die Projectionen der Resultante auf die Axen der \(x\) und \(y\) resp. den Summen der Projectionen der gegebenen Kräfte auf dieselben Axen gleich, oder mit anderen Worten (vergl. \Go{or-1.1-s39}{§. 39}):

\emph{Werden die Kräfte und ihre Resultante auf eine und dieselbe Linie der Ebene projicirt, so ist die Projection der Resultante die Resultante der Projectionen der Kräfte.}

Hiermit ist die Resultante ihrer Grösse und den Winkeln nach, die sie mit den Axen bildet, bestimmt.

Die dritte Gleichung gibt je zwei zusammengehörige Werthe der Coordinaten eines Punctes in der Richtung der Resultante und ist daher die \Sp{Gleichung dieser Linie}, deren Lage somit vollkommen bestimmt ist. Auch erkennt man aus den Coëfficienten von \(x_1\) und \(y_1\), dass diese Linie, wie gehörig, mit den Axen der \(x\) und \(y\) dieselben Winkel macht, welche sich aus den Werthen von \(X_1\) und \(Y_1\) für die Richtung der Resultante ergeben. Findet sich \(N=0\), so geht die Resultante durch den Anfangspunct der Coordinaten.

\Sp{Zusatz}. Auf eben die Art, wie wir jetzt von einem Systeme, welches eine einfache Resultante hatte, dieselbe fanden, lässt sich auch der Fall in \Go{or-1.1-s39}{§. 39}, wo \(A\) und \(B\) gleich Null, behandeln, indem man durch Hinzufügung zweier Kräfte das Gleichgewicht herzustellen \NFolio{MB3}{58}sucht. Denn man sieht sogleich, dass durch den Zusatz einer einzigen Kraft die Summen der Projectionen nicht mehr gleich Null bleiben können, wie doch zum Gleichgewichte erforderlich ist. Seien daher \((-X_1,-Y_1)\), \((-X_2,-Y_2)\) die zwei neuen Kräfte und \((x_1,y_1)\), \((x_2,y_2)\) Puncte ihrer Richtungen, so hat man, wenn diese Kräfte mit dem System im Gleichgewichte sein sollen:
\[\begin{gathered}-X_1-X_2+A=0,\quad -Y_1-Y_2+B=0,\\ -x_1Y_1+y_1X_1-x_2Y_2+y_2X_2+N=0,\end{gathered}\]
folglich, weil \(A\) und \(B\) gleich Null sind:
\[X_2=-X_1,\quad Y_2=-Y_1,\]
d. h. die zwei neuen Kräfte bilden ein Paar (\Go{or-1.1-s36}{§. 36}). Die dritte Gleichung aber drückt bloss aus, dass das Moment dieses Paares dem Momente des gegebenen Systems gleich ist, ohne etwas weiteres über die Grösse der Kräfte und ihre Richtungen kund zu geben, --- übereinstimmend mit dem in \Go{or-1.1-s39}{§. 39} erhaltenen Resultat und mit der Eigenschaft der Paare, dass sie in ihrer Ebene, wohin man will, verlegt werden können.

\SecKey{1.1-s41}§. 41. Eine besondere Betrachtung verdienen noch die zwei speciellen Fälle, wenn sich alle Kräfte des Systems in einem Puncte schneiden, und wenn sie alle mit einander parallel sind.

Den ersteren Fall anlangend, nehme man der Einfachheit willen den gemeinschaftlichen Schneidepunct der Richtungen zum Anfangspuncte der Coordinaten. Hierdurch wird das Moment einer jeden Kraft in Bezug auf den Anfangspunct, als einen Punct ihrer Richtung, gleich Null (\Go{or-1.1-s30}{§. 30}). Es ist daher auch \(N\), oder die Summe aller Momente in Bezug auf den Anfangspunct, gleich Null, und es bleiben für das Gleichgewicht eines solchen Systems nur
\[A=0\quad\text{ und }\quad B=0\]
als Bedingungsgleichungen übrig. Werden sie nicht erfüllt, so hat das System eine durch den Anfangspunct gehende Resultante \((X_1,Y_1)\), wo
\[X_1=A,\quad Y_1=B;\]
d. h.: \emph{Wenn sich alle Kräfte des Systems in einem Puncte schneiden, so hat das System eine den gemeinschaftlichen Durchschnitt der Kräfte treffende Resultante \((A,B)\).}

\SecKey{1.1-s42}§. 42. \Sp{Zusätze}. \emph{a}) Die zwei Gleichungen \(A=0\), \(B=0\) ergaben sich in \Go{or-1.1-s38}{§§. 38} und \Go{or-1.1-s39}{39} als die Bedingungen, unter denen das Moment irgend eines Systems von Kräften in einer Ebene für jeden \NFolio{MB3}{59}Punct der Ebene entweder Null oder überhaupt constant war. Dem jetzt Gefundenen gemäss können wir diese \Sp{Bedingungen für die Unveränderlichkeit des Moments} auch so ausdrücken:

\emph{Die Kräfte müssen, wenn sie parallel mit sich fortgeführt werden, so dass ihre Richtungen sich in einem Puncte schneiden, einander das Gleichgewicht halten.}

Dasselbe fliesst auch aus \Go{or-1.1-s32}{§. 32}, wo, wenn das System \(S\) im Gleichgewichte sein oder sich auf ein Paar reduciren soll, das System \(V\), d. h. die parallel mit den Kräften des Systems \(S\) durch einen und denselben Punct gelegten Kräfte, im Gleichgewichte sein müssen.

\emph{b}) Besteht das System nur aus zwei sich schneidenden Kräften, so nehme man die Richtung der einen Kraft zur Axe der \(x\), die Richtung der anderen zur Axe der \(y\), und bezeichne daher die Kräfte mit \((X,0)\), \((0,Y)\). Hieraus folgt
\[A=X,\quad B=Y,\]
und die Resultante ist \((X,Y)\). Von zwei sich schneidenden Kräften wird folglich die Resultante ebenso gefunden, wie aus den zwei Projectionen einer Linie sie selbst hergeleitet wird, also dadurch, dass man aus den zwei Kräften ein Parallelogramm, \Sp{das Parallelogramm der Kräfte} (\Go{or-1.1-s27}{§. 27}), construirt, von welchem dann die durch den Schneidepunct der Kräfte gehende Diagonale die Resultante ihrer Grösse und Richtung nach vorstellt.

\emph{c}) Die Projectionen einer Kraft auf die beiden Axen sind daher nichts anderes, als die zwei Kräfte, welche man erhält, indem man erstere Kraft in irgend einem Puncte ihrer Richtung in zwei andere, parallel mit den beiden Axen zerlegt. In dieser Bedeutung die Projectionen genommen, wird umgekehrt die Richtigkeit des obigen Verfahrens, um von mehreren auf einen Punct wirkenden Kräften die Resultante zu finden, noch einleuchtender. Es sind nämlich
\[X_1=X+X'+\ldots\quad\text{ und }\quad Y_1=Y+Y'+\ldots\]
die in den Axen der \(x\) und \(y\) wirkenden Resultanten der zwei Systeme, die durch Zerlegung jeder Kraft des gegebenen Systems nach diesen zwei Axen hervorgehen. Die Resultante von \(X_1\) und \(Y_1\), oder die Kraft \((X_1,Y_1)\), muss folglich die Resultante des ganzen Systems sein.

\SecKey{1.1-s43}§. 43. Der zweite specielle Fall, dem wir noch Aufmerksamkeit widmen wollen, ist der, wenn alle Kräfte des Systems einander parallel sind. Werde dann, um möglichst einfache Formeln zu erhalten, die Axe der \(x\) mit den Kräften parallel gelegt, so sind, welches auch die Richtung der Axe der \(y\) sein mag, \(Y\), \(Y'\), \(Y''\), \(\ldots\) \NFolio{MB3}{60}gleich Null. \(X\), \(X'\), \(X''\), \(\ldots\) drücken dann die Kräfte des Systems selbst aus, und es werden:
\[B=0,\quad N=-yX-y'X'-y''X''-\ldots\]

Die drei Bedingungen des Gleichgewichtes (\Go{or-1.1-s38}{§. 38}) reduciren sich hiermit auf die zwei:
\[A=0,\quad N=0,\]
d. h. \emph{Wenn alle Kräfte des Systems einander parallel sind und Gleichgewicht stattfinden soll, so müssen die Summe der Kräfte und die Summe ihrer Momente in Bezug auf einen beliebigen Punct der Ebene beiderseits gleich Null sein.}

Ist bloss \(A=0\), so hat das System ein Paar zur Resultante, dessen Moment gleich \(N\sin\alpha\).

Wenn \(A\) nicht gleich Null ist, so reducirt sich das System auf eine einfache Kraft. Sei diese, wie in \Go{or-1.1-s40}{§. 40}, \((X_1,Y_1)\), und \((x_1,y_1)\) ein Punct ihrer Richtung, so ist nach den dortigen Formeln:
\[X_1=A,\quad Y_1=0,\quad -y_1A=N.\]

Die Resultante ist demnach \((A,0)\), d. h. mit der Axe der \(x\) parallel, also parallel mit den Kräften des Systems, und der Summe derselben gleich. Der Abstand \(y_1\) der Resultante von einem beliebigen Puncte der Ebene ergibt sich aus den Kräften \(X\), \(X'\), \(\ldots\) und ihren Abständen \(y\), \(y'\), \(\ldots\) von demselben Puncte mittelst der dritten Gleichung und ist:
\[y_1=-\frac{N}{A}=\frac{yX+y'X'+y''X''+\ldots}{X+X'+X''+\ldots}.\]

Wird dieser Punct in der Resultante selbst genommen, sind also \(y\), \(y'\), \(y''\), \(\ldots\) die Abstände der Kräfte von ihrer Resultante, so ist \(y_1=0\) und
\[yX+y'X'+y''X''+\ldots=0.\]

Bei bloss zwei Kräften hat man
\[yX+y'X'=0,\]
folglich
\[y:y'=X':-X;\]
d. h. die Abstände zweier parallelen Kräfte von ihrer Resultante, die in diesem speciellen Falle ebenso, wie in dem allgemeinen, mit den Kräften parallel geht und ihrer Summe gleich ist, verhalten sich umgekehrt wie die Kräfte, und die Kräfte liegen, wenn sie einerlei Richtung haben, auf entgegengesetzten Seiten der Resultante (vergl. \Go{or-1.1-s26}{§. 26}).

\ShortRule
\NFolio{MB3}{61}\Head{\HeadMark{1.1-h320}{Geometrische Folgerungen}Geometrische Folgerungen.}
\SecKey{1.1-s44}§. 44. Das Moment eines Systems von Kräften in einer Ebene ist entweder für alle Puncte der Ebene von constanter Grösse (\Go{or-1.1-s39}{§. 39}), --- Null mit eingeschlossen, wo Gleichgewicht stattfindet --- oder es ist von einem Puncte zum anderen veränderlich, und alsdann lässt sich aus den Kräften des Systems eine neue Kraft, die Resultante, finden von der Beschaffenheit, dass für jeden Punct der Ebene das Moment des Systems dem Momente dieser neuen Kraft gleich ist.

Da nun das Moment einer Kraft \(AB\) in Bezug auf den Punct \(M\) dem doppelten Inhalte des Dreiecks \(MAB\) gleich ist (\Go{or-1.1-s37}{§. 37}), so lässt sich der voranstehende Satz von den Momenten auf folgende Art rein geometrisch darstellen:

\emph{Hat man ein System gerader Linien \(AB\), \(CD\), \(\ldots\) in einer Ebene, so ist die algebraische} (\Go{or-1.1-s34}{§. 34}) \emph{Summe der Dreiecke \(MAB\), \(MCD\), \(\ldots\), welche diese Linien zu Grundlinien und einen und denselben Punct \(M\) der Ebene zur gemeinschaftlichen Spitze haben, entweder für jeden Ort dieses Punctes von einerlei Grösse, oder von einem Orte zum anderen veränderlich. Im letzteren Falle aber lässt sich in der Ebene noch eine Linie von solcher Lage und Grösse angeben, dass für jeden Punct der Ebene jene Summe von Dreiecken dem Dreiecke gleich ist, welches denselben Punct zur Spitze und diese letztere Linie zur Basis hat.}

Wir wollen jetzt diesen Satz mit Hülfe der Geometrie selbst zu beweisen suchen, indem dieses zu mehrerer Veranschaulichung einiger der vorigen Sätze dienen, und zur Entwickelung einiger neuen das Gleichgewicht betreffenden Beziehungen Gelegenheit geben wird. Um aber den Beweis in möglichster Allgemeinheit führen zu können, ist es nöthig, folgende Sätze vorauszuschicken.

\SecKey{1.1-s45}§. 45. \Sp{Lehnsätze}. 1) Sind \(A\), \(B\), \(C\) drei in einer Geraden liegende Puncte, \(D\) ein vierter ausserhalb der Geraden, so ist, ebenso wie in \Go{or-1.1-s25}{§. 25}
\[AC=AB+BC=AB-CB,\]
u. s. w. war, auch mit Vorsetzung von \(D\), das Dreieck
\[DAC=DAB+DBC=DAB-DCB=\text{ u. s. w.}\]
und es verhalten sich:
\[AB:BC:CA=DAB:DBC:DCA.\]
Nur müssen dabei nach der in \Go{or-1.1-s34}{§. 34} gegebenen Regel stets die Vorzeichen der Dreiecke gehörig berücksichtigt werden.

\NFolio{MB3}{62}2) Ist \(M\) ein beliebiger Punct in der Ebene des Dreiecks \(ABC\), so ist immer
\[MAB+MBC+MCA=ABC.\]

\Sp{Beweis}. Von den drei Geraden, welche \(M\) mit den Ecken des Dreiecks verbinden, wird wenigstens eine, es sei \(AM\), die der Ecke \(A\) gegenüberliegende Seite \(BC\) schneiden. Geschehe dieses in \(Z\), so ist nach 1)
\[\begin{aligned}&\left.\begin{aligned}ABC&=ABZ+AZC\\ MBZ&=MBC+MCZ\end{aligned}\right\}\text{ weil }B,\ C,\ Z\\ &\left.\begin{aligned}BZA&=BZM+BMA\\ CAZ&=CAM+CMZ\end{aligned}\right\}\text{ weil }A,\ M,\ Z\end{aligned}\]
in einer Geraden liegen. Addirt man diese vier Gleichungen und bemerkt, dass nach \Go{or-1.1-s34}{§. 34}
\[ABZ=BZA,\]
u. s. w., so erhält man die zu beweisende Gleichung, die daher richtig ist, mag \(M\) innerhalb oder ausserhalb des Dreiecks \(ABC\) liegen, wenn nur die Vorzeichen der Dreiecke gehörig beachtet werden.

3) Ebenso, wie nach dem jetzt Erwiesenen, die algebraische Summe der drei Dreiecke, welche die Seiten eines Dreiecks zu Grundlinien und einen Punct \(M\) in der Ebene des letzteren zur gemeinschaftlichen Spitze haben, dem letzteren Dreiecke selbst gleich, und daher von der Lage von \(M\) unabhängig ist, so ist auch bei jedem ebenen Vielecke von mehreren Seiten die algebraische Summe der über den Seiten sich erhebenden und in einer gemeinschaftlichen Spitze \(M\) zusammenstossenden Dreiecke für jeden Ort von \(M\) in der Vielecksebene von gleicher Grösse.

Denn sind \(A\), \(B\), \(C\), \(D\) die vier auf einander folgenden Ecken eines Vierecks, so ist diese Summe
\[\begin{aligned}&MAB+MBC+MCD+MDA\\ ={}&MAB+MBC+MCA+MAC+MCD+MDA,\end{aligned}\]
weil
\[MCA+MAC=0.\]
Letztererer\Sic{7} Ausdruck der Summe zieht sich aber nach \Go{or-1.1-s45}{§. 45}, 2 zusammen in
\[ABC+ACD\]
und ist daher von \(M\) unabhängig.

Sind ferner \(A\), \(B\), \(C\), \(D\), \(E\) die fünf auf einander folgenden Ecken eines ebenen Fünfecks, so ist die Summe der fünf Dreiecke
\NFolio{MB3}{63}\[\begin{aligned}&MAB+MBC+MCD+MDE+MEA\\ ={}&MAB+MBC+MCD+MDA+MAD+MDE+MEA\\ ={}&ABC+ACD+ADE,\end{aligned}\]
also gleichfalls von \(M\) unabhängig; und auf dieselbe Art lässt sich die Unabhängigkeit der Summe \(MAB+\ldots\) von \(M\) auch bei jedem mehrseitigen Vielecke darthun.

Ist nun das Vieleck ein gewöhnliches, d. h. von der Beschaffenheit, dass keine zwei seiner Seiten sich innerhalb ihrer Grenzpuncte schneiden, so erhellt ohne Weiteres, dass die Summe
\[ABC+ACD+\ldots\]
den Flächeninhalt des Vielecks ausdrückt. Der Analogie nach wird daher auch in dem Falle, wenn der Perimeter des Vielecks, bevor er in sich zurückkehrt, sich selbst ein oder mehrere Male schneidet, dieselbe von \(M\) unabhängige, von jeder Seite aber auf gleiche Weise abhängige Summe \(MAB+MBC+\ldots\) \Sp{der Inhalt des Vielecks} genannt werden müssen.

Liegen z. B. die vier Ecken \(A\), \(B\), \(C\), \(D\) eines Vierecks so, dass von den vier Seiten \(AB\), \(BC\), \(CD\), \(DA\) die erste und dritte sich innerhalb ihrer Endpuncte in \(G\) (vergl. \Go{or-fig-MB3_063.17}{Fig. 17}) schneiden, so haben die zwei Dreiecke der Summe
\[ABC+ACD\]
entgegengesetzte Zeichen und die Summe ist dem Unterschiede der Dreiecke
\[GBC-GAD\]
gleich. Als der Inhalt eines solchen Vierecks ist daher dieser Unterschied anzusehen, so dass, wenn \(DB\) mit \(AC\) parallel läuft, und mithin \(GBC\) und \(GAD\) einander gleich sind, der Inhalt gleich Null ist.

\Figs{\OneFig{MB3_063.17}{17}}
Von der Summe der Dreiecke
\[MAB+MBC+\ldots\]
kann man sich eine sehr anschauliche Vorstellung machen, wenn man sich, wie in \Go{or-1.1-s34}{§. 34}, jedes dieser Dreiecke durch die Bewegung einer geraden Linie um \(M\), als um den einen ihrer Endpuncte, entstanden denkt, während der andere Endpunct die gegenüberstehende Seite \(AB\), oder \(BC\), \(\ldots\) durchläuft.

\emph{Die Summe der Dreiecke \(MAB\), \(MBC\), \(\ldots\), oder die Fläche des Vielecks, lässt sich daher als die Fläche betrachten, welche erzeugt wird, indem eine Gerade, welche von einem willkürlich in der Vielecksebene zu bestimmenden Puncte \(M\) ausgeht, mit ihrem anderen Endpuncte \NFolio{MB3}{64}den Perimeter des Vielecks beschreibt; nur dass dabei Theile der Fläche, bei welchen die Bewegung um \(M\) nach entgegengesetztem Sinne geht, als sich gegenseitig aufhebend genommen werden müssen.}

Uebrigens werden wir, wie gewöhnlich, die Fläche eines Vielecks durch Nebeneinanderstellung der Ecken in der Ordnung, nach welcher sie im Perimeter auf einander folgen, ausdrücken, so dass hiernach von dem Vierecke \(ABCD\) z. B. das Viereck \(BCDA\) weder der Grösse noch dem Zeichen nach verschieden ist, dagegen \(ADCB\) ein Viereck ausdrückt, das mit dem ersteren zwar einerlei absolute Grösse, aber das entgegengesetzte Zeichen hat, \(ACBD\) aber ein von \(ABCD\) ganz verschiedenes Viereck darstellt.

4) Wird in dem Ausdrucke \(ABC\) eines Dreiecks statt eines der drei Puncte, z. B. statt \(B\), ein anderer \(E\) gesetzt, der mit dem ersteren in einer der gegenüberstehenden Seite \(CA\) parallelen Geraden liegt, so ist das neue Dreieck \(AEC\) dem ersteren \(ABC\) sowohl der absoluten Grösse, als auch dem Zeichen nach, gleich.

\Figs{\OneFig{MB3_064.18}{18}}
5) Ist \(ABCD\) (vergl. \Go{or-fig-MB3_064.18}{Fig. 18}) ein Parallelogramm, und \(M\) ein beliebiger Punct in dessen Ebene, so ist
\[MAB+MCD=MBC+MDA=\frac{1}{2}ABCD.\]

\Sp{Beweis}. Man ziehe durch \(M\) mit \(AB\) eine Parallele, welche \(DA\) in \(L\) treffe, so ist, nach \Go{or-1.1-s45}{§. 45}, 4,
\[MAB=LAB\quad\text{ und }\quad MCD=LCD=LBD,\]
folglich:
\[\begin{gathered}MAB+MCD=LAB+LBD\\ =BDL+BLA=BDA\text{ (§. 45, 1)}\\ =\frac{1}{2}ABCD;\end{gathered}\]
und ebenso wird gezeigt, dass auch
\[MBC+MDA=\frac{1}{2}ABCD.\]

Dieser Satz ist, statisch betrachtet, offenbar kein anderer, als der schon in \Go{or-1.1-s31}{§. 31} bewiesene, dass die Summe der Momente der zwei Kräfte eines Paares für jeden Punct in der Ebene des Paares von gleicher Grösse ist.

\SecKey{1.1-s46}§. 46. Wir lassen jetzt den Beweis des Satzes in \Go{or-1.1-s44}{§. 44} folgen. Sei \(A_1B_2\), \(B_1C_2\), \(C_1D_2\) (vergl. \Go{or-fig-MB3_064.19}{Fig. 19}) ein System gerader Linien in \NFolio{MB3}{65}einer Ebene, und die Summe der Dreiecke zu untersuchen, welche diese Linien zu Grundlinien und irgend einen Punct \(M\) der Ebene zur gemeinschaftlichen Spitze haben. --- Durch einen beliebigen Punct \(A\) der Ebene ziehe man die Linie \(AB\) gleich und parallel mit \(A_1B_2\); durch \(B\) die Linie \(BC\) gleich und parallel mit \(B_1C_2\); durch \(C\) die Linie \(CD\) gleich und parallel mit \(C_1D_2\). Alsdann ist (\Go{or-1.1-s45}{§. 45}, 5), wo auch der Punct \(M\) genommen wird:
\[MA_1B_2+MBA=AA_1B_2,\]
oder
\[MA_1B_2=MAB+AA_1B_2,\]
und ebenso
\[\begin{aligned}MB_1C_2&=MBC+BB_1C_2,\\ MC_1D_2&=MCD+CC_1D_2.\end{aligned}\]

\Figs{\OneFig{MB3_064.19}{19}}
Addirt man diese drei Gleichungen, setzt die zu untersuchende Summe der Dreiecke
\[MA_1B_2+MB_1C_2+MC_1D_2=S,\]
die Summe
\[AA_1B_2+BB_1C_2+CC_1D_2=\Delta,\]
und bemerkt, dass nach \Go{or-1.1-s45}{§. 45}, 3
\[MAB+MBC+MCD+MDA=ABCD,\]
so kommt:
\[S=ABCD+\Delta-MDA.\tag{\emph{a}}\]

Tritt demnach bei der eben gemachten Construction der specielle Fall ein, dass der letzte Punct \(D\) der gebrochenen Linie \(ABCD\) mit dem ersten \(A\) zusammenfällt, so wird
\[MDA=0,\]
das Vieleck \(ABCD\) geht in eines mit einer um eins geringeren Seitenzahl \(ABC\) über, und man erhält:
\[S=ABC+\Delta,\]
d. h. die Summe \(S\) ist für jeden Ort von \(M\) von constanter Grösse.

Fällt aber \(D\) mit \(A\) nicht zusammen, so sei \(D_1A_2\) eine der Linie \(DA\) gleiche und parallele Linie und man hat
\[MD_1A_2=MDA+DD_1A_2,\]
und, wenn man den hieraus fliessenden Werth von \(MDA\) in (\emph{a}) substituirt:
\[S=ABCD+\Delta+DD_1A_2-MD_1A_2.\]

Bestimmt man nun den noch willkürlichen Abstand der Linien \(D_1A_2\) und \(DA\) so, dass das Dreieck
\[DA_2D_1=ABCD+\Delta,\] \NFolio{MB3}{66}so wird
\[S=MA_2D_1.\]

\emph{Man hat somit eine Linie \(A_2D_1\) gefunden, welche die Eigenschaft besitzt, dass für jeden Ort der gemeinschaftlichen Spitze \(M\) die Summe der Dreiecke über den gegebenen Linien \(A_1B_2\), \(B_1C_2\), \(C_1D_2\) dem Dreiecke über \(A_2D_1\) gleich ist.}

\SecKey{1.1-s47}§. 47. \Sp{Zusätze}. \emph{a}) Aus der Gleichung \(S=MA_2D_1\) folgt, dass, wenn \(M\) in \(A_2D_1\) selbst liegt, \(S\) gleich Null ist, dass für alle Puncte \(M\), welche mit \(A_2D_1\) in einer Parallele liegen, \(S\) gleiche Werthe hat, und dass überhaupt der Werth von \(S\) dem Abstande des \(M\) von \(A_2D_1\) proportional ist.

\emph{b}) Werden durch \(A_1B_2\), \(B_1C_2\), \(C_1D_2\) Kräfte vorgestellt, so ist \(A_2D_1\) die Resultante derselben. Die Resultante eines Systems von Kräften kann daher ihrer Grösse und den Winkeln nach, welche sie mit den Kräften bildet, auch gefunden werden, wenn man die den Kräften proportionalen Linien, in beliebiger Folge genommen, parallel mit sich so fortbewegt, dass der Anfangspunct jeder folgenden mit dem Endpuncte der nächstvorhergehenden zusammenfällt, und somit eine zusammenhängende gebrochene Linie entsteht. Die vom Anfangspuncte dieser gebrochenen Linie bis zu ihrem Endpuncte geführte Gerade ist dann der Resultante gleich und parallel. Fallen aber der Anfangs- und Endpunct der gebrochenen Linie zusammen, so dass die Kräfte nach ihrer parallelen Fortbewegung ein geschlossenes Vieleck bilden, so hat das System keine einfache Resultante, sondern reducirt sich entweder auf ein Paar, oder ist im Gleichgewichte.

\emph{c}) \emph{Kräfte in einer Ebene, die durch die Seiten eines geschlossenen Vielecks \(ABC\ldots\) dargestellt werden, sind daher immer gleichwirkend mit einem Paare oder im Gleichgewichte. Das Moment des Paares ist gleich \(2MAB+2MBC+\ldots\), also dem doppelten Inhalte des Vielecks gleich, und wenn dieser Inhalt sich gleich Null findet, so herrscht Gleichgewicht.} Sind daher z. B. \(ABC\ldots\) und \(FGH\ldots\) zwei in einer Ebene beliebig gelegene Vielecke von gleichem Inhalte, so sind die zwei Systeme von Kräften \(AB\), \(BC\ldots\) und \(FG\), \(GH\ldots\) von gleicher Wirkung.

\emph{d}) Ist \(ABCD\) ein ebenes Vieleck und sind \(A'\), \(B'\), \(C'\), \(D'\) die Projectionen seiner Ecken auf eine in einer Ebene enthaltene Gerade, --- gleichviel, unter welchem Winkel die mit einander parallelen projicirenden Linien die Gerade schneiden, --- so ist die Summe der Projectionen der Seiten gleich dem Ausdrucke
\NFolio{MB3}{67}\[A'B'+B'C'+C'D'+D'A',\]
also immer gleich Null; und ebenso ist die Summe der Projectionen der Theile einer gebrochenen Linie \(ABCD\), also
\[A'B'+B'C'+C'D'=A'D',\]
d. i. gleich der Projection der vom Anfange bis zum Ende der gebrochenen Linie gezogenen Geraden. Da nun bei paralleler Fortbewegung einer Linie die Projection derselben ihrer Grösse nach sich nicht ändert, so ist, wenn die Summe der Dreiecke in \Go{or-1.1-s46}{§. 46} für alle Puncte der Ebene unverändert bleibt, die Summe der Projectionen der Linien des Systems auf jede Gerade in der Ebene gleich Null. Hat aber das System eine Resultante, so ist die Summe der Projectionen der Projection der Resultante gleich.

Ist, umgekehrt, für eine gewisse Richtung der projicirenden Linien die Summe der Projectionen gleich Null, so schliessen wir, dass, wenn die Linien des Systems durch parallele Fortbewegung zu einer gebrochenen Linie vereinigt werden, der Anfangs- und Endpunct dieser gebrochenen in einer mit den projicirenden Linien parallelen Linie liegen. Ist daher die Summe der Projectionen für zwei verschiedene Richtungen der projicirenden Linien jedesmal gleich Null, so fallen Anfang und Ende der gebrochenen Linie zusammen, und es entsteht ein geschlossenes Vieleck, weil sonst die Linie durch den Anfangs- und Endpunct mit den zwei verschiedenen Richtungen der projicirenden Linien zugleich parallel sein müsste. Die Bedingung, unter welcher die Summe der Dreiecke von einem Puncte der Ebene zum anderen constant ist, kann daher auch dadurch ausgedrückt werden, dass die Summe der Projectionen der Linien des Systems für zwei verschiedene Richtungen der projicirenden Linien, und damit auch für alle anderen Richtungen, gleich Null ist (vergl. \Go{or-1.1-s39}{§§. 39} und \Go{or-1.1-s40}{40}).

\emph{e}) Wenn alle Linien des Systems sich in einem Puncte \(O\) schneiden, so ist die Summe der Dreiecke für diesen Punct gleich Null, also auch für jeden anderen Punct gleich Null, wenn die Summe nicht veränderlich ist. Ist sie aber veränderlich, so hat das System eine durch \(O\) gehende Resultante, weil eine veränderliche Summe nur für Puncte der Resultante gleich Null ist. Nimmt man daher bei der Construction der gebrochenen Linie den Punct \(O\) zum Anfangspuncte, so ist die von \(O\) bis zum Endpuncte der gebrochenen gezogene Linie die Resultante selbst, nicht bloss mit ihr parallel. Die Anwendung hiervon auf ein System von nur zwei sich schneidenden Linien führt unmittelbar zu dem geometrischen Satze in \Go{or-1.1-s34}{§. 34}, wie ohne weiteres klar ist.

\NFolio{MB3}{68}\emph{f}) Sind sämmtliche Linien des Systems mit einander parallel, so geht die vorhin gebrochene Linie in eine einzige, mit den Linien des Systems parallele Gerade über. Die Resultante, wenn eine solche stattfindet, ist daher ebenfalls den Linien des Systems parallel und der algebraischen Summe derselben gleich.

\SecKey{1.1-s48}§. 48. \Sp{Aufgabe}. \emph{Von einem System in einer Ebene enthaltener Kräfte (Linien) sind für drei Puncte \(A\), \(B\), \(C\)} (vergl. \Go{or-fig-MB3_068.20}{Fig. 20}) \emph{der Ebene, welche nicht in einer Geraden liegen, die Momente des Systems (die Summen der Dreiecke) gleich \((A)\), \((B)\), \((C)\) gegeben. Die Resultante, sowie das Moment \((M)\) für irgend einen vierten Punct \(M\) der Ebene zu finden.}

\Sp{Auflösung}. 1) Die Momente \((A)\), \((B)\), \((C)\) sind den Abständen der Puncte \(A\), \(B\), \(C\) von der Resultante proportional (\Go{or-1.1-s47}{§. 47}, \emph{a}). Es verhalten sich aber, wenn die Gerade \(BC\) von der Resultante in \(D\) geschnitten wird, die Abstände der Puncte \(B\) und \(C\) von der Resultante wie \(BD\) und \(CD\). Man theile daher \(BC\) in \(D\) so, dass auch hinsichtlich der Vorzeichen
\[BD:CD=(B):(C),\]
und auf gleiche Weise \(CA\) in \(E\) so, dass
\[CE:AE=(C):(A),\]
so sind \(D\) und \(E\) zwei Puncte der Resultante, und die Resultante ist somit ihrer Lage nach gefunden. Auch muss, wenn man noch \(AB\) in \(F\) nach dem Verhältnisse
\[AF:BF=(A):(B)\]
theilt, \(F\) in der Resultante, also in \(DE\), liegen. Nimmt man hierauf in \(DE\) einen Abschnitt \(GH\) von der Länge, dass das Dreieck
\[AGH=\frac{1}{2}(A),\quad[\text{oder }\quad BGH=\frac{1}{2}(B),\quad\text{ oder }\quad CGH=\frac{1}{2}(C)],\]
so ist \(GH\) die Gröse\Sic{8} der Resultante.

\Figs{\OneFig{MB3_068.20}{20}}
2) Für den Punct \(M\) ist das Moment \((M)=2MGH\). Ohne aber zuvor die Resultante \(GH\) bestimmt zu haben, kann man aus der gegenseitigen Lage der vier Puncte \(A\), \(B\), \(C\), \(M\) und aus den Momenten für die drei ersten das Moment für den vierten auch unmittelbar finden. --- Werde \(BC\) von \(AM\) in \(N\) geschnitten, und sei \((N)\) das Moment für den Punct \(N\), so verhält sich, wie vorhin:
\[BD:CD:ND=(B):(C):(N).\]

\NFolio{MB3}{69}Man hat aber die identische Gleichung:
\[\begin{aligned}0&=BD(CD-ND)+CD(ND-BD)+ND(BD-CD)\\ &=BD.CN+CD.NB+ND.BC.\end{aligned}\]
Substituirt man darin für \(BD\), \(CD\), \(ND\) die ihnen proportionalen \((B)\), \((C)\), \((N)\), so kommt:
\[CN.(B)+NB.(C)+BC.(N)=0,\]
die Relation zwischen den Momenten für drei in einer Geraden liegende Puncte. Sie geht hervor, wenn man in der Gleichung zwischen den gegenseitigen Abständen dieser Puncte jeden Abstand mit dem Momente für den jedesmal übrigen Punct multiplicirt.

Auf gleiche Weise hat man in der Geraden \(AMN\):
\[MN.(A)+NA.(M)+AM.(N)=0.\]

Es verhält sich aber
\[CN:NB=MCN:MNB=ACN:ANB\text{ (§. 45, 1),}\]
folglich
\[\begin{aligned}&=CNM-CNA:BMN-BAN\\ &=CAM:BMA=MCA:MAB,\end{aligned}\]
und ebenso
\[MN:NA=MBC:ACB.\]

Hiermit werden die vorigen zwei Gleichungen:
\[\begin{aligned}MCA.(B)+MAB.(C)-(MCA+MAB)(N)&=0,\\ MBC.(A)+ACB.(M)-(MBC+ACB)(N)&=0.\end{aligned}\]

Addirt man dieselben, so kommt, weil dabei der Coëfficient von \((N)\) sich auf Null reducirt (\Go{or-1.1-s45}{§. 45}, 2):
\[MBC.(A)+MCA.(B)+MAB.(C)=ABC.(M),\]
welches daher die gesuchte Relation zwischen den Momenten für irgend vier Puncte der Ebene ist. Sie entsteht, wie man sieht, unmittelbar aus der Gleichung (\Go{or-1.1-s45}{§. 45}, 2) zwischen den vier Dreiecken, die sich aus den vier Puncten bilden lassen, indem man zu jedem dieser Dreiecke das Moment des jedesmal fehlenden Punctes als Factor hinzufügt.

\SecKey{1.1-s49}§. 49. \Sp{Zusätze}. \emph{a}) Aus dem ersten Theile dieser Auflösung fliesst der bekannte Satz:

\emph{Das Product aus den drei Verhältnissen, nach denen die drei Seiten eines Dreiecks \(ABC\) von einer vierten Geraden \(DEF\) geschnitten werden:}
\[(BD:CD)(CE:AE)(AF:BF),\]
\emph{ist der Einheit gleich.}

\NFolio{MB3}{70}\emph{b}) Setzt man in der zuletzt erhaltenen Gleichung statt \((A)\), \((B)\), \(\ldots\) die Werthe dieser Momente: \(2AGH\), \(2BGH\), \(\ldots\), so kommt:
\[MBC.AGH+MCA.BGH+MAB.CGH=ABC.MGH,\]
eine Gleichung, die immer stattfinden muss, wie auch die sechs Puncte \(A\), \(B\), \(C\), \(G\), \(H\), \(M\) in der Ebene liegen mögen.

Lässt man \(M\) mit \(H\) zusammenfallen, so ergibt sich:
\[HBC.AGH+HCA.BGH+HAB.CGH=0,\]
eine Gleichung zwischen sechs Dreiecken, welche eine gemeinschaftliche Spitze \(H\), und die vier Seiten und zwei Diagonalen eines Vierecks \(ABCG\) zu Grundlinien haben.

\ShortRule
\Head{\HeadMark{1.1-h370}{Viertes Kapitel. Vom Gleichgewichte zwischen Kräftepaaren im Raume}Viertes Kapitel.\NL Vom Gleichgewichte zwischen Kräftepaaren im Raume.}
\SecKey{1.1-s50}§. 50. \Sp{Lehrsatz}. \emph{Zwei einander gleiche Paare, die in zwei parallelen Ebenen liegen und einerlei Sinn haben, sind gleichwirkend.}

\Sp{Beweis}. Sei \(AB\), \(CD\) (vergl. \Go{or-fig-MB3_070.21}{Fig. 21}) das eine Paar und \(EG\) die mit seiner Ebene parallele Ebene des andederen\Sic{9} Paares \(EF\), \(GH\), welches darin so gelegt worden, dass seine Kräfte mit denen des ersteren parallel sind. Man nehme überdies an, dass die vier Puncte \(A\), \(D\), \(E\), \(H\) in einer Ebene liegen, und dass daher und wegen der Gleichheit beider Paare die vier Kräfte derselben vier einander parallele Kanten eines Parallelepipedums vorstellen. Sei alsdann \(M\) der Durchschnitt von \(AH\) mit \(DE\) und \(N\) der Durchschnitt von \(BG\) mit \(CF\), so sind \(M\) und \(N\) zugleich die Mittelpuncte dieser Linien, und \(MN\) ist den vier Kräften gleich und parallel.

\Figs{\OneFig{MB3_070.21}{21}}
Nun ist das Paar \(AB\), \(CD\) gleichwirkend mit den Paaren \(AB\), \NFolio{MB3}{71}\(NM\) und \(CD\), \(MN\). Von diesen ist aber ersteres gleichwirkend mit \(MN\), \(GH\), und letzteres mit \(NM\), \(EF\) (\Go{or-1.1-s17}{§. 17}). Folglich ist das Paar \(AB\), \(CD\) gleichwirkend mit \(MN\), \(GH\), \(NM\), \(EF\), d. i. mit dem Paare \(EF\), \(GH\).

\Sp{Folgerung}. \emph{Ein Kräftepaar kann daher nicht nur in seiner Ebene, sondern auch in jeder damit parallelen Ebene, wohin man will, verlegt werden.}

Auch sind die Bedingungen für das Gleichgewicht zwischen Paaren, die in parallelen Ebenen liegen, mit den oben für den Fall gefundenen Bedingungen, wenn die Paare in einer und derselben Ebene enthalten sind, ganz einerlei.

\SecKey{1.1-s51}§. 51. \Sp{Lehrsatz}. \emph{Zwei Paare, die in zwei einander nicht parallelen Ebenen liegen, können sich nicht das Gleichgewicht halten, sondern sind gleichwirkend mit einem Paare, dessen Ebene durch die Durchschnittslinie jener Ebenen geht, oder} (\Go{or-1.1-s50}{§. 50}) \emph{mit dieser Linie parallel ist.}

\Sp{Beweis}. Ueber einem willkürlich in der Durchschnittslinie genommenen Abschnitte \(AN\) (vergl. \Go{or-fig-MB3_071.22}{Fig. 22}) beschreibe man in den Ebenen der beiden Paare zwei Parallelogramme \(ANCB\) und \(ANED\), welche ihrem Sinne und Inhalte nach den Momenten der Paare gleich sind. Alsdann können \(NC\), \(BA\) und \(NE\), \(DA\) als die beiden Paare selbst angesehen werden. Ist nun von \(NC\) und \(NE\) die Resultante \(NG\), und von \(BA\) und \(DA\) die Resultante \(FA\), so sind, wie schon aus \Go{or-1.1-s15}{§. 15} fliesst, \(NG\), \(FA\) einander gleich, parallel und entgegengesetzt und bilden daher ein Paar, dessen Ebene durch \(NA\) geht, und welches mit den gegebenen zwei Paaren gleiche Wirkung hat.

\Figs{\OneFig{MB3_071.22}{22}}
\Sp{Folgerungen}. \emph{a}) Drei Paare können nur dann einander das Gleichgewicht halten, wenn ihre Ebenen entweder zusammenfallen, oder einander parallel, oder mit einer und derselben Geraden parallel sind, also überhaupt, wenn ihre Ebenen keine körperliche Ecke bilden. Zwei Paare sind aber nur dann, und dann immer, im Gleichgewichte, \NFolio{MB3}{72}wenn sie in einerlei, oder in parallelen Ebenen liegen, von entgegengesetztem Sinne sind und einander gleiche Momente haben.

\emph{b}) Da zwei Paare, auch wenn sie nicht in einer Ebene liegen, entweder ein resultirendes Paar haben, oder im Gleichgewichte sind, \emph{so wird jedes System von Paaren überhaupt, indem man die Zahl derselben durch successive Verbindung je zweier immer um eins vermindert, sich entweder auf ein Paar zurückführen lassen, oder im Gleichgewichte sein, wenn es die letzten zwei zu verbindenden Paare sind.}

\SecKey{1.1-s52}§. 52. Ohne dasjenige zu benutzen, was vom \Go{or-1.1-s24}{§. 24} an über die Zusammensetzung einfacher Kräfte gelehrt worden, lassen sich mit Hülfe der in \Go{or-1.1-s51}{§. 51} gemachten Construction noch folgende Schlüsse bilden.

In der Ebene \(CNEG\) nehme man willkürlich einen Punct \(M\) und lege durch ihn \(MH\), \(MI\), \(MK\) gleich und parallel mit \(NC\), \(NE\), \(NG\), so ist \(KM\) die Resultante von \(HM\) und \(IM\), und es sind daher die Paare \(NC\), \(HM\) und \(NE\), \(IM\) zusammen gleichwirkend mit dem Paare \(NG\), \(KM\); folglich (\Go{or-1.1-s22}{§. 22}) sind die Parallelogramme
\[NCHM+NEIM=NGKM,\tag{\emph{a}}\]
folglich ihre Hälften oder die Dreiecke
\[MNC+MNE=MNG,\]
folglich die Pyramiden, welche diese in einer Ebene liegenden Dreiecke zu Grundflächen und den Punct \(A\) zur gemeinschaftlichen Spitze haben,
\[MNCA+MNEA=MNGA,\]
drei Pyramiden, welche man auch als solche betrachten kann, deren gemeinschaftliche Spitze \(M\) ist, und deren Grundflächen \(NCA\), \(NEA\), \(NGA\) in den Ebenen der Paare \(NC\), \(BA\); \(NE\), \(DA\); \(NG\), \(FA\) liegen und den halben Momenten dieser Paare gleich sind. Es ist aber \(M\) ein willkürlicher Punct in der Ebene \(CNE\), und diese Ebene ist selbst willkürlich, weil es der Punct \(N\) in dem Durchschnitte der Ebenen \(AC\), \(AE\) und die Winkel \(ANC\), \(ANE\) sind; folglich ist \(M\) ein willkürlicher Punct im Raume überhaupt, und wir sind somit zu folgendem Satze gelangt:

Wenn die Ebenen zweier Paare und ihres resultirenden Paares sich in einem Puncte \(N\) (folglich in einer und derselben durch diesen Punct gehenden Geraden) schneiden, so ist von den drei Pyramiden, welche einen beliebigen anderen Punct \(M\) zur gemeinschaftlichen Spitze haben, und deren Grundflächen in den Ebenen der Paare liegen und den Momenten der letzteren proportional sind, die \NFolio{MB3}{73}Summe der zwei Pyramiden, welche den zwei zusammenzusetzenden Paaren angehören, der Pyramide des resultirenden Paares gleich.

Uebrigens müssen hierbei noch die Zeichen der Pyramiden gehörig beachtet werden. Denn in der Gleichung (\emph{a}) bekommen je zwei Parallelogramme nur dann einerlei Zeichen, wenn die Paare, zu denen sie gehören, von einerlei Sinne sind, und nachdem je zwei dieser Paare, wie \(NC\), \(HM\) und \(NE\), \(IM\), einerlei oder entgegengesetzten Sinn haben, erscheinen offenbar die Paare \(NC\), \(BA\) und \(NE\), \(DA\), wenn von \(M\) auf die Ebene des jedesmaligen Paares herabgesehen wird, mit einerlei oder entgegengesetztem Sinne. Mithin müssen sich auch die Vorzeichen der Pyramiden nach dem Sinne richten, mit welchem die Paare, über deren Flächen sie construirt sind, von \(M\) aus betrachtet, sich zeigen.

Der eben erwiesene Satz gilt aber nicht nur für zwei, sondern auch für jede grössere Anzahl zusammenzusetzender Paare. Denn werden zwei Paare kurz durch \(p\) und \(p'\), und ihr resultirendes Paar durch \(r\) bezeichnet, und drückt \(Mp\) die Pyramide aus, deren Spitze \(M\), und deren Grundfläche ihrer Lage und Grösse nach das Parallelogramm des Paares \(p\) ist, u. s. w., so ist, wenn die Ebenen der drei Paare durch einen und denselben Punct \(N\) gehen:
\[Mp+Mp'=Mr.\]

Kommt nun zu den Paaren \(p\), \(p'\) ein drittes \(p''\), dessen Ebene gleichfalls durch \(N\) gehe, --- gleichviel, ob sie auch durch die gemeinschaftliche Durchschnittslinie von \(p\), \(p'\), \(r\) geht, oder nicht --- und gibt dieses Paar \(p''\) in Verbindung mit \(p\) und \(p'\), oder mit \(r\), das Paar \(r'\) als resultirendes, so hat man, wenn auch die Ebene von \(r'\) durch \(N\) gelegt wird,
\[Mr+Mp''=Mr',\]
folglich
\[Mp+Mp'+Mp''=Mr',\]
und so fort bei noch mehreren durch denselben Punct \(N\) gelegten Paaren, wenn auch hier je zwei Pyramiden mit einerlei oder entgegengesetzten Zeichen genommen werden, je nachdem die Paare, zu denen sie gehören, von \(M\) aus gesehen, mit einerlei oder entgegengesetztem Sinne erscheinen.

\emph{Hat man daher ein System von Paaren im Raume, deren Ebenen sich in einem und demselben Puncte \(N\) schneiden, so ist die algebraische Summe der Pyramiden, welche irgend einen anderen Punct \(M\) zur gemeinschaftlichen Spitze haben, und deren Grundflächen in den Ebenen der Paare liegen und den Momenten der letzteren proportional sind, gleich einer Pyramide mit derselben Spitze \(M\) und mit einer Grundfläche, \NFolio{MB3}{74}die in der durch \(N\) gelegten Ebene des resultirenden Paares enthalten und dem Momente desselben proportional ist.}

\emph{Haben aber die Paare kein resultirendes, sondern sind sie im Gleichgewichte, so ist für jeden Ort von \(M\) die Summe der Pyramiden Null.}

Denn weil dann jedes der Paare, z. B. \(p\), im entgegengesetzten Sinne genommen, das resultirende der jedesmal übrigen ist, und mit dem Sinne eines Paares zugleich das Zeichen seiner Pyramide in das entgegengesetzte verwandelt wird, so hat man
\[-Mp=Mp'+Mp''+\ldots,\]
folglich
\[Mp+Mp'+Mp''+\ldots=0.\]

\SecKey{1.1-s53}§. 53. Kehren wir noch einmal zu der in \Go{or-1.1-s51}{§. 51} gemachten Construction zurück und nehmen an, dass die in den Ebenen der zwei zusammenzusetzenden Paare über dem Durchschnitte \(AN\) dieser Ebenen beschriebenen, den Momenten der Paare gleichen Parallelogramme \(AC\), \(AE\) (vergl. \Go{or-fig-MB3_071.22}{Fig. 22} auf pag. 71) rechtwinklig gemacht worden sind. Alsdann wird in Folge der Construction auch \(AG\) ein Rechteck, die zwei Paare \(CN\), \(AB\); \(EN\), \(AD\) und ihr resultirendes \(GN\), \(AF\) erhalten gleiche Breiten gleich \(AN\), die einfachen Kräfte \(CN\), \(EN\) und \(GN\) werden folglich den Momenten der Paare proportional, und die Winkel dieser Kräfte werden den Winkeln gleich, unter denen sich die Ebenen der Paare schneiden. Sollen daher zwei in zwei nicht parallelen Ebenen liegende Paare zusammengesetzt werden, so kann man auch so verfahren, dass man zwei den Momenten der Paare proportionale gerade Linien unter demselben Winkel an einander setzt, den die Ebenen der Paare mit einander machen, und von diesen Linien, als Kräfte betrachtet, die Resultante bestimmt. Das Moment des resultirenden Paares ist alsdann dieser Resultante proportional, und seine Ebene macht mit den Ebenen der gegebenen Paare dieselben Winkel, welche die Resultante mit jenen zwei Linien bildet.

Da der Winkel zweier Ebenen immer dem Winkel gleich ist, welchen zwei auf den Ebenen errichtete Normalen mit einander machen, so lässt sich die Regel für die Zusammensetzung zweier Paare auch folgendergestalt abfassen:

Durch einen beliebigen Punct \(O\) lege man zwei, die Ebenen der beiden Paare normal treffende und den Momenten derselben proportionale Linien \(OP\), \(OQ\), und suche die Resultante dieser Linien, welche \(OR\) (die Diagonale des Parallelogramms \(POQR\)) sei. Ein \NFolio{MB3}{75}Paar, dessen Ebene normal auf \(OR\), und dessen Moment der Linie \(OR\) proportional ist, wird das verlangte resultirende sein. Dabei ist hinsichtlich des Sinnes der Paare noch zu bemerken, dass, wenn die Richtungen von \(P\) nach \(O\), von \(Q\) nach \(O\), von \(R\) nach \(O\), successive als die Richtung vom Kopfe nach den Füssen des Beschauenden genommen werden, jedes der zugehörigen Paare mit einerlei Sinn erscheinen muss.

Um diese Vorschrift für die Zusammensetzung zweier Paare noch einfacher ausdrücken zu können, wollen wir gerade Linien, die auf den Ebenen der Paare normal stehen, deren Längen sich wie die Momente der Paare verhalten, und deren Richtungen so genommen sind, dass in Bezug auf sie die resp. Paare einerlei Sinn haben, die \Sp{Axen der Paare} nennen. Alsdann ist, wenn die Axen sämmtlich durch einen und denselben Punct gelegt werden, die Resultante der Axen der zwei zusammenzusetzenden Paare die Axe des resultirenden Paares; und man übersieht leicht, dass dieselbe einfache Regel auch bei jeder grösseren Zahl zusammenzusetzender Paare ihre Richtigkeit hat.

\emph{Somit ist die Zusammensetzung von Paaren in jedem Falle auf die Zusammensetzung einfacher Kräfte, die in einem Puncte sich treffen, zurückgeführt.}

Sind diese durch die Axen der Paare vorgestellten Kräfte im Gleichgewichte, so herrscht auch Gleichgewicht zwischen den Paaren selbst.

\SecKey{1.1-s54}§. 54. Noch eine Methode, Paare, die in verschiedenen Ebenen liegen, zusammenzusetzen, gründet sich auf folgende Betrachtungen.

1) Bei dem Parallelogramm \(ABCD\) ist die Kraft \(CA\) gleichwirkend mit den Kräften \(CB\), \(CD\); folglich sind \(BC\), \(CA\), \(AB\) gleichwirkend mit \(CD\), \(AB\); d. h. drei Kräfte, welche ihrer Richtung und Grösse nach durch die drei Seiten eines Dreiecks dargestellt werden, sind gleichwirkend mit einem Paare, welches in der Ebene des Dreiecks (oder in einer damit parallelen Ebene) liegt, und dessen Moment durch den doppelten Inhalt des Dreiecks ausgedrückt wird (vergl. \Go{or-1.1-s47}{§. 47}, \emph{c}).

2) Seien \(A\), \(B\), \(C\), \(D\) die vier Ecken einer dreiseitigen Pyramide. Man lasse in jeder der sechs Kanten derselben zwei der Kante proportionale und einander entgegengesetzte Kräfte wirken: \(AB\), \(BA\), \(AC\), \(CA\), u. s. w. Diese zwölf, einander zu zweien, und daher auch alle zusammen, das Gleichgewicht haltenden Kräfte kann man aber auch zu dreien so zusammenfassen, dass man vier in den vier \NFolio{MB3}{76}Seitenflächen der Pyramide wirkende Paare erhält: nämlich erstens das Paar, worauf sich die drei Kräfte \(AB\), \(BC\), \(CA\) in der Ebene \(ABC\) reduciren, und dessen Moment der doppelte Inhalt des Dreiecks \(ABC\) ist, und ebenso noch drei andere Paare, deren Ebenen und Momente durch die Dreiecke \(CBD\), \(CDA\), \(ADB\) bestimmt sind.

Vier in den vier Seitenflächen einer Pyramide wirkende Paare, deren Momente den Flächen selbst proportional sind, und welche für den Beschauenden, wenn dessen Richtung vom Kopfe nach den Füssen jedesmal von der äusseren nach der inneren Seite der Fläche geht, einerlei Sinn haben, halten demnach einander das Gleichgewicht.

3) Werden die Kräfte dreier dieser vier Paare, z. B. der in \(CBD\), \(CDA\), \(ADB\) wirkenden, in die entgegengesetzten verwandelt, so dass nunmehr \(2.DBC\), \(2.DCA\), \(2.DAB\) die Momente der Paare ausdrücken, so werden diese Paare zusammen gleichwirkend mit dem vierten, dessen Moment \(2.ABC\) ist. Es lassen sich aber die Dreiecke \(DBC\), \(DCA\), \(DAB\) auch ansehen als die Projectionen des Dreiecks \(ABC\) auf die Ebenen dieser drei Dreiecke durch Linien, welche resp. mit \(DA\), \(DB\), \(DC\) parallel sind. Zugleich verhält sich dabei jede in der Ebene \(ABC\) enthaltene Fläche, z. B. das Parallelogramm eines Paares, zu ihrer Projection auf eine der drei Ebenen \(DBC\) u. s. w., wie das Dreieck \(ABC\) zu dem Dreiecke \(DBC\) u. s. w.

\emph{Projicirt man demnach ein Paar auf drei sich unter beliebigen Winkeln in einem Puncte schneidende Ebenen, und zwar so, dass jedesmal die projicirenden Linien mit dem Durchschnitte der beiden Ebenen, auf welche nicht projicirt wird, parallel sind, so erhält man drei Paare, welche zusammen gleiche Wirkung mit dem ersteren Paare haben.}

4) Soll daher von mehreren gegebenen Paaren das resultirende Paar gefunden werden, so projicire man auf besagte Weise jedes der ersteren auf drei Ebenen, die sich in einem Puncte schneiden. Die hierdurch in jeder dieser Ebenen entstehenden Paare sind aber (\Go{or-1.1-s23}{§. 23}) gleichwirkend mit einem einzigen, dessen Moment der Summe der Momente der ersteren gleich ist; und somit reduciren sich alle gegebenen Paare auf drei in den drei Ebenen wirkende, die nun wiederum, durch Verbindung je zweier, zu einem Paare zusammenzusetzen sind.

5) Findet sich in jeder der drei Ebenen das Moment der Projectionen Null, so herrscht in jeder der Ebenen, und mithin auch zwischen den gegebenen Paaren selbst, Gleichgewicht; und umgekehrt: sollen die gegebenen Paare im Gleichgewichte sein, so muss \NFolio{MB3}{77}dieses zwischen den Projectionen in jeder Ebene besonders stattfinden, und daher das Moment der Projectionen in jeder Ebene Null sein. Denn wäre nur in zwei Ebenen das Moment der Projectionen Null, so reducirte sich das System auf ein Paar in der dritten Ebene. Wäre aber bloss in einer oder in gar keiner der drei Ebenen das Moment Null, so hätte man zuletzt zwei Paare in zwei nicht parallelen Ebenen, oder drei Paare, deren Ebenen sich nur in einem Puncte schneiden, und es könnte dann nach \Go{or-1.1-s51}{§. 52}\Sic{10}, \emph{a} ebenso wenig Gleichgewicht vorhanden sein.

6) Hat man alle Paare des Systems auf drei in drei coordinirten Ebenen liegende Paare, deren Momente gleich \(L\), \(M\), \(N\) seien, zurückgebracht, und hat man diese drei Paare zu einem einzigen, dessen Moment gleich \(W\), zusammengesetzt, so muss man durch Projection von \(W\) auf die drei Ebenen die drei Momente \(L\), \(M\), \(N\) selbst wieder erhalten. Denn ergäben sich als Projectionen von \(W\) drei Paare, deren Momente \(L'\), \(M'\), \(N'\) von den vorigen verschieden wären, so müssten, weil \(L\), \(M\), \(N\) sowohl, als \(L'\), \(M'\), \(N'\) mit \(W\) gleichwirkend sind, die drei Paare, deren Momente gleich \(L'-L\), \(M'-M\), \(N'-N\), im Gleichgewichte sein. Dieses ist aber, wie eben gezeigt worden, nicht anders möglich, als wenn
\[L'-L=0,\quad M'-M=0,\quad N'-N=0;\]
folglich u. s. w.

\SecKey{1.1-s55}§. 55. \Sp{Zusätze}. \emph{a}) Ist \(ABCD\) ein Viereck, mag es in einer Ebene liegen, oder nicht, so sind die vier Kräfte \(AB\), \(BC\), \(CD\), \(DA\) gleichwirkend mit den Kräften \(AB\), \(BC\), \(CA\) und \(AC\), \(CD\), \(DA\), also (\Go{or-1.1-s54}{§. 54}, 1) gleichwirkend mit zwei Paaren, deren Ebenen und Momente die Dreiecke \(ABC\) und \(ACD\) angeben, folglich immer gleichwirkend mit einem einzigen Paare, das, wenn das Viereck ein ebenes ist, in der Ebene desselben liegt, und zum Momente die doppelte Summe der zwei Dreiecke, d. i. den doppelten Inhalt des Vierecks hat. Auf dieselbe Art kann man bei jedem Vieleck von mehreren Seiten verfahren, indem man dasselbe durch Diagonalen in Dreiecke zerlegt, und kann daher den allgemeinen Satz aufstellen:

\emph{Ein System von Kräften, welche ihren Richtungen und Intensitäten nach durch die Seiten irgend eines Vielecks vorgestellt werden, lässt sich immer auf ein Paar reduciren, das, wenn das Vieleck ein ebenes ist, in der Ebene desselben liegt und ein dem doppelten Inhalte des Vielecks gleiches Moment hat.}

\emph{b}) Auf ähnliche Weise lässt sich auch der Satz in 2) des \Go{or-1.1-s54}{§. 54} von der dreiseitigen Pyramide verallgemeinern und auf jedes Polyëder \NFolio{MB3}{78}ausdehnen. --- Jede Kante eines Polyëders ist die gemeinschaftliche Seite zweier dasselbe begrenzenden Flächen, und wenn der Sinn jeder dieser Flächen so genommen wird, dass er einem auf ihre Aussenseite herabschauenden Auge bei allen derselbe ist, so hat in den Perimetern je zweier an einander stossenden Flächen die ihnen gemeinschaftliche Seite entgegengesetzte Richtungen; z. B. die Kante \(BC\) der obigen Pyramide \(ABCD\), als die Seite \(BC\) der Fläche \(ABC\), und als die Seite \(CB\) der Fläche \(CBD\). Lässt man daher in jeder, ihrem Sinne nach auf die beschriebene Weise genommenen Fläche jede Seite eine Kraft vorstellen, so halten sich diese Kräfte paarweise das Gleichgewicht. Zugleich aber sind alle zum Perimeter einer und derselben Fläche gehörigen Kräfte mit einem Paare gleichwirkend, dessen Moment dem Inhalte der Fläche proportional ist; und wir schliessen daher:

\emph{Ein System von Paaren, deren Ebenen und Momente durch die Flächen eines Polyëders dargestellt werden, und welche, wenn alle Flächen von einerlei Seite (von der äusseren oder der inneren) betrachtet werden, insgesammt einerlei Sinn haben, ist im Gleichgewichte.}

\emph{c}) Nach \Go{or-1.1-s54}{§. 54}, 6 ist das Moment \(L\) der Projection eines Systems von Paaren auf eine beliebige Ebene dem Momente der Projection des resultirenden Paares \(W\) auf dieselbe Ebene gleich. Da nun das Moment der Projection eines Paares \(W\) auf eine mit seiner Ebene parallele Ebene dem Momente des projicirten Paares selbst gleich ist, was auch die projicirenden Linien mit den zwei parallelen Ebenen für einen Winkel machen; und da, wenn man ein Paar \(W\) durch Linien, die in seiner Ebene selbst liegen, auf irgend eine andere Ebene projicirt, das Moment der Projection immer Null ist: so besitzt die Ebene des Paares, worauf sich ein System von Paaren reduciren lässt, und welche Ebene man \Sp{die Hauptebene des Systems} nennt, die folgenden zwei Eigenschaften:

\emph{Erstens ist das Moment der Projection des Systems auf die Hauptebene immer von derselben Grösse, unter welchem Winkel auch die projicirenden Linien die Hauptebene schneiden; zweitens ist, wenn das System durch Linien, welche mit der Hauptebene parallel sind, auf irgend eine andere, mit ihr nicht parallele, Ebene projicirt wird, das Moment der Projection Null.}

Uebrigens ist schon wegen \Go{or-1.1-s50}{§. 50} die Lage der Hauptebene nicht vollkommen, sondern nur den Winkeln nach bestimmt, welche sie mit den Ebenen der Paare des Systems bildet; d. h. es gibt ein System paralleler Ebenen, deren jede als die Hauptebene angesehen werden kann.

\NFolio{MB3}{79}Eine dritte merkwürdige Eigenschaft der Hauptebene besteht in Folgendem:

\emph{Wenn man die projicirenden Linien die Projectionsebene immer rechtwinklig schneiden lässt, ist das Moment der Projection auf die Hauptebene grösser als das Moment der Projection auf irgend eine andere Ebene.}

Denn da das Moment der Projection des Systems immer dem Momente der Projection des resultirenden Paares gleich ist, und dieses Paar in der Hauptebene liegt, so ist unter der Voraussetzung rechtwinkliger Projectionen das Moment der Projection des Systems auf irgend eine Ebene gleich dem Momente des resultirenden Paares, multiplicirt in den Cosinus des Winkels, den diese Ebene mit der Hauptebene macht; folglich am grössten, wenn der gedachte Winkel Null ist, also die Projectionsebene mit der Hauptebene parallel geht. --- Ist dieser Winkel ein rechter, steht also die Projectionsebene auf der Hauptebene normal, so ist der Cosinus des Winkels, und daher auch das Moment der Projection des Systems Null, wie auch schon daraus folgt, dass dann die projicirenden Linien mit der Hauptebene parallel laufen. Ebenso leicht sieht man endlich:

\emph{Für alle Ebenen, welche mit der Hauptebene gleiche Winkel machen, ist das Moment der Projection von gleicher Grösse.}

\SecKey{1.1-s56}§. 56. Alle die vorigen Sätze kann man auch \Sp{rein geometrisch} ausdrücken, indem man dem Systeme der Paare ein System begrenzter Flächen, die in verschiedenen Ebenen liegen, und dem Momente der Projection auf eine beliebige Ebene die Summe der Projectionen der Flächen auf dieselbe Ebene substituirt. Wenn demnach von einem solchen Systeme von Flächen die drei algebraischen Summen ihrer Projectionen auf drei Ebenen, die sich nur in einem Puncte schneiden, einzeln Null sind, so ist es auch die Summe ihrer Projectionen auf jede vierte Ebene. Ist aber diese Summe für keine, oder doch nicht für jede der drei Ebenen Null, so lässt sich immer eine Ebene angeben, die mit den Ebenen des Systems bestimmte Winkel macht, die Hauptebene des Systems, und in dieser Ebene eine Fläche von bestimmtem Inhalte, die resultirende Fläche, so dass die Summe der Projectionen der gegebenen Flächen auf irgend eine Ebene der Projection der resultirenden Fläche gleich ist; dass daher, wenn nur rechtwinklige Projectionen zugelassen werden, die Summe der Projectionen auf die Hauptebene die grösste unter allen und der resultirenden Fläche selbst gleich ist; u. s. w.

Da endlich ein System von Kräften, welche durch die Seiten \NFolio{MB3}{80}eines Vielecks vorgestellt werden, sich auch dann, wenn das Vieleck kein ebenes ist, auf ein Paar reducirt (\Go{or-1.1-s55}{§. 55}, \emph{a}), so kann man die eben aufgestellten geometrischen Sätze noch mehr verallgemeinern, indem man, statt in Ebenen enthaltener Flächen, nicht ebene Vielecke, oder selbst in sich zurücklaufende Curven von doppelter Krümmung setzt. So muss es z. B. für jede Curve dieser Art eine Hauptebene geben von der Beschaffenheit, dass wenn man die Curve durch Parallelen mit dieser Ebene auf irgend eine andere damit nicht parallele Ebene projicirt, der Inhalt der Projection gleich Null ist. Diese Projection muss folglich eine in sich zurücklaufende und dabei sich selbst ein oder mehrere Male schneidende Curve sein (vergl. \Go{or-1.1-s45}{§. 45}, 3).

\Sp{Zusatz}. Besteht das System aus begrenzten Ebenen, so kann man zufolge des \Go{or-1.1-s52}{§. 52} unter die Eigenschaften der Hauptebene noch die setzen, dass, wenn man alle Ebenen des Systems und die Hauptebene durch einen und denselben Punct gehen lässt, die Summe der Pyramiden, welche irgend einen Punct zur gemeinschaftlichen Spitze und die begrenzten Ebenen zu Grundflächen haben, der Pyramide gleich ist, welche dieselbe Spitze und die resultirende Fläche in der Hauptebene zur Grundfläche hat.

Diese Gleichung zwischen Pyramiden findet selbst dann noch statt, wenn die Ebenen des Systems sich nicht in einem Puncte schneiden, sondern irgend andere bestimmte Lagen haben. Die Hauptebene --- wenn anders eine solche existirt, und wenn nicht, wie es auch geschehen kann, die Summe der Pyramiden über den Flächen des Systems für jeden Ort der gemeinschaftlichen Spitze von gleicher Grösse ist --- hat dann ebenfalls eine vollkommen bestimmte Lage.

Dieser letztere Satz kann aus dem vorhergehenden leicht ververmittelst\Sic{11} des Lehnsatzes erwiesen werden, dass die algebraische Summe zweier Pyramiden über zwei einander gleichen, parallelen und ihrem Sinne nach entgegengesetzten Flächen für alle Oerter ihrer gemeinschaftlichen Spitze constant ist. Doch hat dieser Lehnsatz ebenso wenig, als der damit erweisbare Satz selbst, einen ihm in der Statik vollkommen entsprechenden.

\NFolio{MB3}{81}\Head{\HeadMark{1.1-h422}{Fünftes Kapitel. Vom Gleichgewichte zwischen Kräften im Raume überhaupt}Fünftes Kapitel.\NL Vom Gleichgewichte zwischen Kräften im Raume überhaupt.}
\SecKey{1.1-s57}§. 57. Seien \(AB\), \(CD\), \(EF\), \(\ldots\) mehrere auf einen festen Körper nach beliebigen Richtungen im Raume wirkende Kräfte. Durch einen beliebigen Punct \(N\) des Körpers lege man \(A'B'\), \(C'D'\), \(E'F'\), \(\ldots\) resp. mit \(AB\), \(CD\), \(EF\), \(\ldots\) gleich, parallel und nach entgegengesetzten Richtungen, so ist, wie in \Go{or-1.1-s32}{§. 32}, das System der Kräfte \(AB\), \(CD\), \(\ldots\) welches \(S\) heisse, gleichwirkend mit dem Systeme \(V\) der einfachen durch \(N\) gehenden Kräfte \(B'A'\), \(D'C'\), \(\ldots\) und dem Systeme \(W\) der Paare \(AB\), \(A'B'\); \(CD\), \(C'D'\); \(\ldots\) und es können nun, wie a. a. O., nicht mehr als folgende vier Fälle eintreten: dass entweder jedes der beiden Systeme \(V\) und \(W\) für sich, oder nur das System \(V\), oder nur \(W\), oder keines von beiden im Gleichgewichte ist; und dass daher das System \(S\) selbst entweder im Gleichgewichte ist, oder sich auf ein Paar \(w\) (\Go{or-1.1-s51}{§. 51}, \emph{b}), oder auf eine einfache Kraft \(v\), oder auf ein Paar \(w\) und eine einfache Kraft \(v\) zugleich reducirt.

Letzterer Fall, welches der allgemeinste ist, macht noch eine Erörterung nothwendig. Liegt nämlich \(v\) in der Ebene von \(w\), so lassen sich beide auf eine einfache Kraft, wie im zweiten\Sic{12} Falle, zurückbringen. Dasselbe gilt auch dann, wenn \(v\) mit der Ebene von \(w\) parallel läuft; denn man hat nur das Paar \(w\) parallel mit sich fortzuführen (\Go{or-1.1-s50}{§. 50}), bis es mit \(v\) in dieselbe Ebene kommt, und kann es hierauf mit \(v\), wie vorhin, vereinigen.

Schneidet aber \(v\) die Ebene von \(w\), so lassen sich die eine Kraft \(v\) und die zwei Kräfte von \(w\) zwar nicht auf eine, aber doch immer auf zwei reduciren. Denn man verlege das Paar \(w\) in seiner Ebene so, dass die eine seiner Kräfte durch den Durchschnitt der Ebene mit \(v\) geht, also \(v\) selbst schneidet, und verbinde hierauf diese eine Kraft mit \(v\). Die Resultante dieser Verbindung und die andere Kraft des Paares \(w\) sind dann die zwei mit \(v\) und \(w\) gleichwirkenden Kräfte, die, wie überdies einleuchtet, nicht in einer Ebene liegen.

Ebenso können auch umgekehrt zwei Kräfte \(v\) und \(v'\), welche \NFolio{MB3}{82}nicht in einer Ebene enthalten sind, immer in ein Paar und eine einfache Kraft verwandelt werden. Denn legt man durch einen beliebigen Punct in der Richtung von \(v'\) zwei der Kraft \(v\) gleiche, parallele und einander entgegengesetzte, sich selbst also das Gleichgewicht haltende Kräfte, so bildet die eine derselben mit \(v\) ein Paar, und die andere lässt sich mit \(v'\) zu einer die Ebene des Paares schneidenden Kraft zusammensetzen.

\emph{Dass aber zwei Kräfte, welche nicht in einer Ebene liegen, also auch ein Paar \(w\) und eine die Ebene desselben schneidende Kraft \(v\), nicht auf eine einzige Kraft reducirbar sind,} dass folglich dieses \(w\) und \(v\) nicht mit einer einzigen Kraft \(v'\) ins Gleichgewicht gebracht werden können, dies lässt sich also beweisen. --- Gesetzt, es wäre Gleichgewicht zwischen \(w\), \(v\) und \(v'\) möglich, so kann erstlich die Kraft \(v'\) mit \(v\) nicht in einer Ebene liegen. Denn sie würde dann mit \(v\) entweder im Gleichgewichte sein, oder mit \(v\) ein Paar bilden, oder sich mit \(v\) zu einer einfachen Kraft zusammensetzen lassen. Alsdann bliebe im ersten Falle \(w\) zurück, im zweiten Falle hätte man nächst \(w\) ein zweites nicht in der Ebene von \(w\) liegendes Paar, und im dritten nächst \(w\) noch eine einfache Kraft, also in keinem der drei Fälle Gleichgewicht. Setzen wir aber zweitens, dass \(v\) und \(v'\) nicht in einer Ebene liegen, so lassen sie sich nach dem Vorigen in ein Paar \(w'\) und eine einfache Kraft umwandeln, und es müsste daher die letztere mit dem aus \(w\) und \(w'\) zusammenzusetzenden Paare das Gleichgewicht halten, welches ebenfalls unmöglich ist (\Go{or-1.1-s18}{§. 18}, Zus.); folglich u. s. w.

\emph{Nach diesem Allen sind daher bei einem Systeme \(S\) von Kräften im Raume vier Fälle zu unterscheiden, indem dasselbe entweder im Gleichgewichte ist, oder sich auf ein Paar, oder auf eine einfache Kraft, oder auf zwei nicht in einer Ebene enthaltene Kräfte zurückbringen lässt.}

Der erste dieser Fälle tritt ein, wenn von den Systemen \(V\) und \(W\) jedes für sich im Gleichgewichte ist; der zweite, wenn es nur \(V\) ist; der dritte, wenn es nur \(W\) ist, oder wenn \(W\) sich auf ein Paar reducirt, dessen Ebene mit der Resultante von \(V\) parallel geht; der vierte, wenn weder \(V\) noch \(W\) im Gleichgewichte ist, und die Resultante von \(V\) und die Ebene des resultirenden Paares von \(W\) sich schneiden.

Da mit diesen Beziehungen zwischen \(V\) und \(W\) alle möglichen Fälle erschöpft sind, so sind sie nicht bloss die nothwendigen, sondern auch die hinreichenden Bedingungen, unter welchen das System \(S\) im Gleichgewichte ist, oder sich auf ein Paar reduciren lässt, \NFolio{MB3}{83}u. s. w. und wir können daher umgekehrt schliessen: Soll in dem Systeme \(S\) Gleichgewicht herrschen, so muss von den Systemen \(V\) und \(W\) jedes für sich im Gleichgewichte sein; u. s. w.

\SecKey{1.1-s58}§. 58. Das mit \(W\) bezeichnete System von Paaren wurde gebildet, indem durch einen beliebigen Punct \(N\) mit den Kräften \(AB\), \(CD\), \(\ldots\) des Systems \(S\) gleiche und parallele, aber nach entgegengesetzten Richtungen wirkende Kräfte \(A'B'\), \(C'D'\), \(\ldots\) gelegt wurden. Die Momente der Paare \(AB\), \(A'B'\); \(CD\), \(C'D'\); \(\ldots\), aus denen \(W\) besteht, sind daher den Doppelten der Dreiecke \(NAB\), \(NCD\), \(\ldots\) gleich. Zudem ist das System \(W\) so beschaffen, dass die Ebenen seiner Paare sich in einem und demselben Puncte \(N\) schneiden, und man kann folglich auf dasselbe den in \Go{or-1.1-s52}{§. 52} erhaltenen Satz anwenden. Soll demnach das System \(S\), mithin auch das System \(W\) (\Go{or-1.1-s57}{§. 57}), im Gleichgewichte sein, so muss jenem Satze zufolge die Summe der Pyramiden, welche die \emph{D}\Sic{13}reiecke \(NAB\), \(NCD\), \(\ldots\) zu Grundflächen und einen beliebigen Punct \(M\) zur gemeinschaftlichen Spitze haben, d. i. die Summe der Pyramiden \(MNAB\), \(MNCD\), \(\ldots\) also der Pyramiden, welche \(MN\) zur gemeinschaftlichen Kante und \(AB\), \(CD\), \(\ldots\) zu gegenüberstehenden Kanten haben, Null sein; und wir haben somit folgendes Theorem gefunden:

\emph{Beim Gleichgewichte eines Systems von Kräften, welche auf einen frei beweglichen Körper nach beliebigen Richtungen im Raume wirken, ist die Summe der Pyramiden, welche eine gemeinschaftliche Kante von beliebiger Lage und Länge, und die Kräfte selbst, ihrer Richtung und Intensität nach, durch gerade Linien vorgestellt, zu gegenüberstehenden Kanten haben, immer gleich Null.}

Was die Vorzeichen dieser Pyramiden anlangt, so richtet sich jedes, z. B. das Zeichen von \(MNAB\), nach dem Sinne, mit welchem das zugehörige Paar \(AB\), \(A'B'\) einem von \(M\) auf dasselbe herabsehenden Auge erscheint (\Go{or-1.1-s52}{§. 52}), oder auch, --- weil \(N\) ein Punct in \(A'B'\) ist, --- nach dem durch die Folge der Buchstaben \(NAB\) ausgedrückten Sinne aus demselben Gesichtspuncte. Man nehme daher die Richtung \(MN\) der gemeinschaftlichen Kante, als die Richtung vom Kopfe nach den Füssen, und bestimme das Zeichen jeder Pyramide, nachdem die Richtung \(AB\) der gegenüberliegenden Kante dem ihr zugewendeten Auge nach rechts oder nach links gehend erscheint; oder, was auf dasselbe hinauskommt: man denke sich den Körper, auf welchen die Kräfte wirken, an \(MN\), als einer Axe, befestigt, und gebe dann je zwei Pyramiden einerlei oder entgegengesetzte Zeichen, jenachdem die Kräfte, welche durch die gegenüberliegenden \NFolio{MB3}{84}Kanten vorgestellt werden, den Körper um \(MN\) nach einerlei oder entgegengesetzten Seiten zu drehen streben.

\SecKey{1.1-s59}§. 59. Beim Gleichgewichte eines in einer Ebene enthaltenen Systems von Kräften war (\Go{or-1.1-s44}{§. 49}\Sic{14}) die Summe der Dreiecke, welche irgend einen Punct \(M\) der Ebene zur gemeinschaftlichen Spitze und die Kräfte zu gegenüberliegenden Seiten hatten, gleich Null. Was also dort ein einfacher Punct \(M\) war, geht hier, wo die Kräfte nicht mehr in derselben Ebene liegen, in eine gerade Linie \(MN\) über und die dortigen Dreiecke \(MAB\), \(\ldots\) verwandeln sich damit in dreiseitige Pyramiden \(MNAB\), \(\ldots\). So wie nun in jenem einfacheren Falle die Doppelten der Dreiecke \(MAB\), \(\ldots\), oder die Parallelogramme, zu denen sie sich ergänzen lassen, die Momente der Kräfte \(AB\), \(\ldots\) in Bezug auf den Punct \(M\) hiessen, so wollen wir auf analoge Weise die Sechsfachen der Pyramiden \(MNAB\), \(\ldots\) oder die Parallelepipeda, welche \(MN\) und \(AB\), u. s. w. zu gegenüberliegenden Kanten haben, jedes derselben mit dem ihm nach der Regel des \Go{or-1.1-s58}{§. 58} zukommenden Zeichen genommen, die \Sp{Momente} der Kräfte \(AB\), \(\ldots\) in Bezug auf die Gerade oder \Sp{Axe} \(MN\) nennen. Die Summe der Momente aller Kräfte des Systems in Bezug auf dieselbe Axe soll, ebenso wie bei Systemen in Ebenen, \Sp{das Moment des Systems} selbst rücksichtlich dieser \Sp{Axe} heissen. --- Der Satz des \Go{or-1.1-s58}{§. 58} lautet damit also:

\emph{Ist ein System von Kräften im Raume im Gleichgewichte, so ist für jede beliebige Axe das Moment des Systems Null;} woraus nach der schon in \Go{or-1.1-s33}{§. 33} angewendeten Schlussart weiter folgt:

\emph{Gleichwirkende Systeme haben in Bezug auf eine und dieselbe beliebige Axe einander gleiche Momente.}

\Sp{Zusatz}. Eine der Flächen des Parallelepipedums, von welchem \(MN\) und \(AB\) zwei gegenüberliegende Kanten sind, ist das Parallelogramm, welches \(MN\) und eine von \(M\) ausgehende, der \(AB\) gleiche und parallele Gerade zu anstossenden Kanten hat. Der Inhalt dieses Parallelogramms ist dargestellt durch
\[MN.AB.\sin(MN^{\wedge}AB).\]
Betrachten wir dasselbe als Grundfläche des Parallelepipedums, so ist die Höhe des letzteren gleich dem von einem Puncte der Geraden \(AB\) auf die Grundfläche gefällten Perpendikel, d. i. dem kürzesten Abstande der Geraden \(AB\) von \(MN\). Der Inhalt des Parallelepipedums \(MNAB\), oder der numerische Werth des Moments der Kraft \(AB\) in Bezug auf die Axe \(MN\), ist daher, wenn wir noch die Länge der Axe gleich \(1\) setzen, gleich dem Product aus der \NFolio{MB3}{85}Kraft in den kürzesten Abstand ihrer Richtung von der Axe und in den Sinus des Winkels dieser Richtung mit der Axe.

Hiermit stimmt auch, wie man leicht wahrnimmt, die gewöhnliche Definition des Moments einer Kraft in Bezug auf eine Axe vollkommen überein. Denn nach dieser Definition wird das Moment erhalten, wenn man die Kraft auf eine die Axe rechtwinklig schneidende Ebene rechtwinklig projicirt und diese Projection (gleich der Kraft, multiplicirt mit dem Sinus des Winkels ihrer Richtung mit der Axe) in den Abstand der Projection von der Axe (gleich dem kürzesten Abstande der Kraft von der Axe) multiplicirt.

Uebrigens soll in dem Folgenden, so lange es nur auf das gegenseitige Verhältniss der Momente, nicht auf ihre absoluten Werthe, ankommt, grösserer Kürze willen \Sp{die Pyramide \(MNAB\) selbst}, nicht ihr Sechsfaches oder das Parallelepipedum, welches mit ihr zwei gegenüberliegende Seiten gemein hat, als das Moment von \(AB\) in Bezug auf \(MN\) genommen werden.

\SecKey{1.1-s60}§. 60. Von einer einzigen Kraft \(AB\) ist das Moment in Bezug auf die Axe \(MN\), oder die Pyramide \(MNAB\), nur dann Null, wenn \(MN\) mit \(AB\) in einerlei Ebene liegt. Ebenso ist von zwei Kräften \(AB\), \(CD\), deren Richtungen nicht zusammenfallen, die Summe der Momente nicht für jede Axe Null. Legt man z. B. die Axe so, dass sie mit \(AB\), nicht aber zugleich mit \(CD\), in einer Ebene liegt, so ist nur von \(AB\), aber nicht von \(CD\) das Moment Null, also auch nicht die Summe der Momente Null\Fn{Liegen drei Kräfte nicht in einer Ebene, so schneidet nicht jede Axe, welche zweien derselben begegnet, auch die dritte. Für eine Axe, welche bloss zwei derselben trifft, ist aber das Moment aller drei Kräfte gleich dem Momente der nicht getroffenen dritten, also nicht Null. Drei Kräfte, die nicht in einer Ebene liegen, können sich folglich nicht das Gleichgewicht halten, und zwei Kräfte, die nicht in einer Ebene enthalten sind, können nicht auf eine einzige Kraft reducirt werden. Dasselbe ist schon in \Go{or-1.1-s57}{§. 57}, jedoch auf eine weniger einfache Art, bewiesen worden.}.

Ist demnach ein System von Kräften nicht im Gleichgewichte, sondern gleichwirkend mit einer einfachen Kraft, oder mit einem Paare, oder mit zwei nicht in einer Ebene enthaltenen Kräften (\Go{or-1.1-s57}{§. 57}), so ist nach \Go{or-1.1-s59}{§. 59} das Moment des Systems dem Momente dieser einen oder zwei resultirenden Kräfte gleich, und daher nicht für jede Axe Null. Da also, je nachdem zwischen den Kräften eines Systems Gleichgewicht herrscht, oder nicht, das Moment des Systems für jede, oder nicht für jede Axe Null ist, so gelten die Sätze des \Go{or-1.1-s59}{§. 59} auch umgekehrt, nämlich:

\NFolio{MB3}{86}\emph{Ist das Moment eines Systems von Kräften im Raume für jede beliebige Axe Null, so halten sich die Kräfte das Gleichgewicht; und wenn die Momente zweier Systeme für jede beliebige Axe, auf welche sie gemeinschaftlich bezogen werden, einander gleich sind, so sind die Systeme gleichwirkend.}

\SecKey{1.1-s61}§. 61. Die Bedingung, dass das Moment des Systems für jede Axe Null ist, d. h. dass die Summe der Pyramiden, welche eine gemeinschaftliche Kante und die Kräfte selbst zu gegenüberliegenden Kanten haben, für jede Lage der gemeinschaftlichen Kante sich auf Null reducirt, ist demnach bei Kräften, die auf einen frei beweglichen Körper wirken, die für alle möglichen Richtungen der Kräfte geltende Bedingung des Gleichgewichtes, das \Sp{oberste Princip dieses Gleichgewichtes}. Aus ihm müssen sich daher die im Früheren erhaltenen Bedingungen für die speciellen Fälle, wenn die Kräfte in einer und derselben Ebene liegen, oder ihre Richtungen in eine und dieselbe Gerade fallen, rückwärts ableiten lassen.

In der That, sind die Kräfte \(AB\), \(CD\), \(\ldots\) in einer Ebene enthalten, so werden die Pyramiden \(MNAB\), \(MNCD\), \(\ldots\), wenn man den willkürlichen Punct \(N\) und damit die Dreiecke \(NAB\), \(NCD\), \(\ldots\) in der Ebene selbst nimmt, diesen Dreiecken proportional, und es muss folglich beim Gleichgewichte die Summe dieser Dreiecke Null sein. Fallen aber die Kräfte in eine einzige Gerade, so sind die Dreiecke \(NAB\), \(NCD\), \(\ldots\) gleichfalls in einer Ebene enthalten, und ihnen nicht nur die Pyramiden \(MNAB\), \(\ldots\), sondern auch die Kräfte \(AB\), \(\ldots\), also auch die Kräfte den Pyramiden proportional, daher in diesem Falle zum Gleichgewichte nur erfordert wird, dass die Summe der Kräfte selbst Null ist.

\SecKey{1.1-s62}§. 62. \emph{Wir wollen nunmehr die auf einen Körper wirkenden Kräfte, indem wir sie auf ein beliebiges Coordinatensystem beziehen, ihrer Grösse und Richtung nach durch Zahlen ausgedrückt annehmen und die Relationen zu bestimmen suchen, die zwischen diesen Zahlen beim Gleichgewichte stattfinden müssen.}

Seien daher, in Bezug auf ein System dreier sich unter beliebigen Winkeln schneidenden Coordinatenaxen, von einer, durch ihre Richtung und Länge die Richtung und Intensität einer Kraft ausdrückenden Geraden \(AB\) die Coordinaten ihrer Endpuncte \(A\) und \(B\) respective
\[x, y, z \text{ und } x+X, \quad y+Y, \quad z+Z.\]

Hierbei sind also \(x\), \(y\), \(z\) die Coordinaten eines beliebigen \NFolio{MB3}{87}Punctes in der Richtung der Kraft, welcher Punct nach der gewöhnlichen Art durch \((x, y, z)\) ausgedrückt werde. \(X\), \(Y\), \(Z\) aber sind die Projectionen der auf analoge Weise mit \((X, Y, Z)\) zu bezeichnenden Kraft \(AB\) auf die drei Coordinatenaxen. Durch diese Projectionen, die sich ihrer Grösse nach nicht ändern, wenn \(AB\) parallel mit sich fortgeführt wird, werden die Grösse und die Winkel von \(AB\) mit den Coordinatenaxen bestimmt, so dass \((mX, mY, mZ)\) eine Kraft vorstellt, die mit der Kraft \((X, Y, Z)\) zusammenfällt oder parallel ist und sich zu ihr wie \(m\) zu \(1\) verhält; also mit ihr im Gleichgewichte ist, oder ein Paar bildet, wenn \(m=-1\) ist. --- Das Symbol einer in der Ebene der \(x\), \(y\), oder mit ihr parallel wirkenden Kraft ist \((X, Y, 0)\), so wie \((0, 0, Z)\) das Symbol einer Kraft, deren Richtung in die Axe der \(z\) fällt, oder mit ihr parallel ist; u. s. w.

Setzen wir noch von der Axe \(MN\), worauf die Kraft \(AB\) bezogen werden soll, die Coordinaten der Endpuncte \(M\) und \(N\) resp.
\[f, g, s\Sic{15} \text{ und } f+F, \quad g+G, \quad h+H,\]
so ist jetzt der Inhalt der durch die Coordinaten ihrer Ecken gegebenen Pyramide \(MNAB\), als das Moment von \(AB\) für \(MN\), zu entwickeln. Nun könnte zwar der Ausdruck dieses Inhaltes als bekannt genug aus den Elementen der analytischen Geometrie vorausgesetzt werden. Indessen will ich eine Entwickelung dieses Ausdrucks hier noch mittheilen, die, analog der in \Go{or-1.1-s34}{§. 34} und \Go{or-1.1-s35}{§. 35} gegebenen Entwickelung für eine Dreiecksfläche, auf die Statik selbst gegründet ist, und die wegen des einfachen Aufschlusses, den sie über die Bedeutung und den Zusammenhang der einzelnen Glieder des Ausdrucks gibt, einiger Aufmerksamkeit nicht unwerth sein dürfte.

\SecKey{1.1-s63}§. 63. \Sp{Lehnsätze über die Pyramide}. 1) Um über das dem Ausdrucke \(ABCD\) einer Pyramide zukommende Zeichen zu urtheilen, hat man, der in \Go{or-1.1-s58}{§. 58} gegebenen Vorschrift gemäss, den Kopf nach der im Ausdrucke zuerst gesetzten Ecke \(A\) und die Füsse nach der zweiten \(B\) zu bringen, und wenn nun, die Augen nach \(CD\) gewendet, die Richtung von \(C\) nach \(D\) von der rechten nach der linken Hand geht, und die Richtung nach links jedesmal für die positive genommen wird, so hat \(ABCD\) das positive Zeichen.

Der Ausdruck \(ABDC\) derselben Pyramide wird daher negativ sein.

Ebenso wird auch der Ausdruck \(ACBD\) einen negativen Werth haben. Denn lässt man den Kopf in \(A\), bringt aber die Füsse nach \NFolio{MB3}{88}\(C\), so leuchtet ein, dass dann die Richtung von \(B\) nach \(D\) rechts gehend erscheinen wird.

Endlich wird auch der Ausdruck \(BACD\) negativ sein. Denn bringt man seinen Körper in eine, der im ersten Falle statthabenden entgegengesetzte Lage, so dass der Kopf nach \(B\) und die Füsse nach \(A\) kommen, so wird auch die Richtung \(CD\) der dortigen entgegengesetzt, also nach rechts gehend, erscheinen.

Man sieht hieraus, dass die drei Versetzungen \(ABDC\), \(ACBD\), \(BACD\), welche sich ergeben, wenn man in \(ABCD\) je zwei neben einander stehende Buchstaben gegenseitig vertauscht, von \(ABCD\) das entgegengesetzte Zeichen haben. Da nun durch fortgesetztes Vertauschen je zweier neben einander stehender Elemente nach und nach alle die 24 Permutationen, welche sich aus 4 Elementen bilden lassen, erhalten werden können, so wird man hiermit von allen durch diese Permutationen ausgedrückten Pyramiden die Vorzeichen anzugeben im Stande sein. Ist nämlich \(ABCD\), wie vorhin, positiv, so ist \(ACBD\) negativ, \(CABD\) positiv, \(CADB\) negativ, \(CDAB\) positiv, u. s. w.

2) Habe die Pyramide \(ABCD\) gegen ein System dreier coordinirter Axen der \(x\), \(y\), \(z\) eine solche Lage, dass \(A\) in den Anfangspunct oder den gemeinschaftlichen Durchschnitt der Axen, und \(B\), \(C\), \(D\) resp. in die Axen der \(x\), \(y\), \(z\) fallen. Den Winkel der Axe der \(y\) mit der Axe der \(x\) setze man gleich \(\alpha\), und den Winkel der Axe der \(z\) mit der Ebene der \(x\), \(y\) gleich \(\beta\). Alsdann ist, ohne Rücksicht auf die Zeichen, der Inhalt des Dreiecks \(ABC\) gleich
\[\frac{1}{2}AB.AC.\sin\alpha,\]
der Abstand des \(D\) von der Ebene dieses Dreiecks gleich \(AD.\sin\beta\), und daher der Inhalt \(\Pi\) der Pyramide \(ABCD\)
\[\Pi=\frac{1}{6}r.AB.AC.AD, \quad \text{ wo } \quad r=\sin\alpha\sin\beta.\]

Wir wollen nun für jeden der beiden Winkel \(\alpha\) und \(\beta\) den Sinn der Drehung, wodurch er bestimmt wird, so annehmen, dass jeder von ihnen kleiner als \(180^{\circ}\), und folglich \(r\) positiv wird. Indem wir ferner den Kopf nach \(A\) und die Füsse nach \(B\) bringen, wollen wir diejenige Richtung (nach rechts, oder links) als die positive setzen, welche \(CD\) hat, wenn \(B\), \(C\), \(D\) von \(A\) nach den positiven Seiten der Axen der \(x\), \(y\), \(z\) zu liegen. Da nun alsdann jeder der drei Abschnitte \(AB\), \(AC\), \(AD\) positiv ist, so stimmen in diesem Falle der Ausdruck \(ABCD\) und sein numerischer Werth \(\Pi\) dem Zeichen nach überein. Es erhellt aber durch unmittelbare Anschauung, dass jedesmal, wenn eine der Ecken \(B\), \(C\), \(D\) von der positiven Seite der Axe, worin sie liegt, durch \(A\) in die negative übertritt, der Ausdruck \NFolio{MB3}{89}\(ABCD\) einen Zeichenwechsel erleidet; zugleich aber ändert damit auch der zugehörige Factor von \(\Pi\) sein Zeichen. Mithin wird, unter den gemachten Voraussetzungen, in jedem Falle nicht allein dem absoluten Werthe, sondern auch dem Zeichen nach, durch das Product \(\Pi\) der Inhalt der Pyramide \(ABCD\) ausgedrückt.

3) Von zwei auf einen Punct \(O\) (vergl. \Go{or-fig-MB3_089.23}{Fig. 23}) wirkenden Kräften \(OP\), \(OQ\) ist die Resultante die Diagonale \(OS\) des aus den Kräften construirten Parallelogramms. Die Resultante von \(OS\) und einer dritten auf \(O\) gerichteten Kraft \(OR\), oder die Resultante von \(OP\), \(OQ\), \(OR\), ist die Diagonale \(OT\) des aus \(OS\) und \(OR\) construirten Parallelogramms, d. i. die Diagonale des aus \(OP\), \(OQ\), \(OR\) construirten Parallelepipedums, vorausgesetzt, dass die drei Kräfte nicht in einer Ebene liegen. So wie also zwei sich schneidende Kräfte mit Hülfe eines Parallelogramms, so lassen sich drei auf einen Punct wirkende Kräfte durch Construction eines Parallelepipedums zusammensetzen.

\Figs{\OneFig{MB3_089.23}{23}}
Verbinden wir damit den Satz (\Go{or-1.1-s59}{§. 59}) von der Gleichheit der Momente bei gleichwirkenden Systemen von Kräften, so kommt in Bezug auf die Axe \(MN\):
\[MNOP+MNOQ+MNOR=MNOT.\]
Dies gibt uns folgendes, dem in \Go{or-1.1-s34}{§. 34} aufgestellten Satze analoge, Theorem:

\emph{Die algebraische Summe dreier Pyramiden, welche eine gemeinschaftliche Kante \(MN\) haben, und deren gegenüberliegende Kanten von einer gemeinschaftlichen Ecke \(O\) ausgehen, ist gleich einer Pyramide, welche dieselbe Kante \(MN\) hat, und deren gegenüberliegende Kante die von der Ecke \(O\) ausgehende Diagonale des aus ersteren drei gegenüberliegenden Kanten construirten Parallelepipedums ist.}

Auch lässt sich dieser Satz noch folgendergestalt ausdrücken: Legt man durch eine Ecke \(O\) einer Pyramide \(MNOT\) drei nicht in einer Ebene enthaltene Axen und projicirt auf jede derselben eine der anderen Ecken, \(T\), durch eine Gerade, welche mit der Ebene der beiden Axen, auf welche nicht projicirt wird, jedesmal parallel ist, so ist die Pyramide \(MNOT\) der Summe der drei Pyramiden gleich, die hervorgehen, wenn man in dem Ausdrucke der ersteren für die Ecke \(T\) nach und nach ihre drei Projectionen (\(P\), \(Q\), \(R\)) \NFolio{MB3}{90}setzt. --- Uebrigens sieht man von selbst, dass hierbei \(OP\), \(OQ\), \(OR\) die Coordinaten von \(T\) in Bezug auf das durch \(O\) gelegte Axensystem sind.

\SecKey{1.1-s64}§. 64. \Sp{Aufgabe}. \emph{Den Inhalt einer Pyramide \(MNAB\) durch die Coordinaten ihrer Ecken auszudrücken.}

\Sp{Auflösung}. Man lege durch \(M\), als den Anfangspunct des Coordinatensystems, die Axen der \(x\), \(y\), \(z\) und nenne \(N_1\), \(N_2\), \(N_3\) die Projectionen von \(N\) auf diese Axen durch Linien, welche resp. mit den Ebenen der \(yz\), \(zx\), \(xy\) parallel sind; auf gleiche Art seien \(A_1\), \(A_2\), \(A_3\) die Projectionen von \(A\), und \(B_1\), \(B_2\), \(B_3\) die Projectionen von \(B\) auf die Axen. Alsdann ist dem eben erwiesenen Satze zufolge:
\[MNAB=MN_1AB+MN_2AB+MN_3AB, \tag{\emph{a}}\]
und ebenso
\[MN_1AB=MN_1A_1B+MN_1A_2B+MN_1A_3B. \tag{\emph{b}}\]

In (\emph{b}) ist aber das erste Glied rechter Hand gleich Null, weil \(N_1\) und \(A_1\) mit \(M\) in einer Geraden, in der Axe der \(x\), liegen. Das zweite Glied ist
\[MN_1A_2B=MN_1A_2B_1+MN_1A_2B_2+MN_1A_2B_3=MN_1A_2B_3,\]
weil \(N_1\), \(B_1\) in der Axe der \(x\) und \(A_2\), \(B_2\) in der Axe der \(y\) liegen, und daher \(MN_1A_2B_1\) sowohl, als \(MN_1A_2B_2\), gleich Null ist. Gleicherweise findet sich das dritte Glied in (\emph{b})
\[MN_1A_3B=MN_1A_3B_2,\]
folglich
\[MN_1AB=MN_1A_2B_3+MN_1A_3B_2,\]
und ebenso
\[\begin{aligned} MN_2AB&=MN_2A_3B_1+MN_2A_1B_3, \\ MN_3AB&=MN_3A_1B_2+MN_3A_2B_1. \end{aligned}\]

Addirt man diese drei Gleichungen, so kommt linker Hand: \(MNAB\), zufolge der Gleichung (\emph{a}), und man erhält, wenn man in den Ausdrücken zur Rechten die Buchstaben so versetzt, dass die Indices stets in der Ordnung 1, 2, 3 auf einander folgen, dass also die drei letzten Ecken jeder Pyramide der Reihe nach in den Axen der \(x\), \(y\), \(z\) liegen, und wenn man dabei die durch die Versetzungen nöthig werdenden Zeichenwechsel nach \Go{or-1.1-s63}{§. 63}, 1 gehörig beobachtet:
\[\begin{aligned} MNAB&=MN_1A_2B_3+MB_1N_2A_3+MA_1B_2N_3 \\ &-MN_1B_2A_3-MA_1N_2B_3-MB_1A_2N_3. \end{aligned}\]

Nun wird nach \Go{or-1.1-s63}{§. 63}, 2, wenn man die Coordinaten von \(N\):
\NFolio{MB3}{91}\[MN_1=n_1, \quad MN_2=n_2, \quad MN_3=n_3,\]
von \(A\):
\[MA_1=a_1, \quad MA_2=a_2, \quad MA_3=a_3,\]
von \(B\):
\[MB_1=b_1, \quad MB_2=b_2, \quad MB_3=b_3\]
setzt:
\[MN_1A_2B_3=\frac{1}{6}r.n_1a_2b_3,\]
u. s. w., folglich
\[MNAB=\frac{1}{6}r[n_1(a_2b_3-a_3b_2)+n_2(a_3b_1-a_1b_3)+n_3(a_1b_2-a_2b_1)];\]
und hiermit ist unter der Annahme, dass \(M\) der Anfangspunct der Coordinaten ist, der Werth der Pyramide \(MNAB\), durch die Coordinaten der übrigen Ecken ausgedrückt, gefunden.

Ist \(M\) nicht der Anfangspunct, so hat man nur, um diesen Fall auf den hier vorausgesetzten zurückzuführen, die Coordinaten jeder der übrigen Ecken um die auf die entsprechenden Axen sich beziehenden Coordinaten von \(M\) zu vermindern.

\SecKey{1.1-s65}§. 65. Nach den Bezeichnungen, welche in \Go{or-1.1-s62}{§. 62} für die Coordinaten von \(M\), \(N\), \(A\), \(B\) gewählt wurden, sind, nach Abzug derer von \(M\), die Coordinaten
\[\begin{aligned} &\text{von }N\ldots F, G, H, \\ &\text{von }A\ldots x-f, \quad y-g, \quad z-h, \\ &\text{von }B\ldots x-f+X, \quad y-g+Y, \quad z-h+Z. \end{aligned}\]

Substituirt man dieselben für \(n_1\), \(n_2\), \(n_3\), \(a_1\), \(\ldots\) in der zuletzt erhaltenen Formel, so ergibt sich der sechsfache Werth der Pyramide \(MNAB\), d. i. das Moment der auf den Punct \((x, y, z)\) wirkenden Kraft \((X, Y, Z)\) in Bezug auf eine Axe, deren Endpuncte \((f, g, h)\) und \((f+F, g+G, h+H)\) sind,
\[\begin{gathered} =rF[(y-g)Z-(z-h)Y] \\ +rG[(z-h)X-(x-f)Z]+rH[(x-f)Y-(y-g)X], \end{gathered}\]
wo das Zeichen \(r\) die in \Go{or-1.1-s63}{§. 63}, 2 angegebene, von der gegenseitigen Lage der Axen abhängige Bedeutung hat, und dieser zufolge bei einem rechtwinkligen Axensystem gleich \(1\) ist.

Hieraus kann nun leicht weiter das Moment eines Systems von Kräften in beliebiger Anzahl gefunden werden. Denn man hat nur für jede Kraft einzeln ihr Moment nach letzterer Formel zu entwickeln und alle diese Momente zu addiren.

\emph{Sind daher \((X, Y, Z)\), \((X', Y', Z')\), \((X'', Y'', Z'')\), \(\ldots\) die Kräfte des Systems und resp. \((x, y, z)\), \((x', y', z')\), \((x'', y'', z'')\), \(\ldots\)} \NFolio{MB3}{92}\emph{beliebige Puncte ihrer Richtungen, so ist, wenn man zur Abkürzung die Summen}
\[\begin{gathered} X+X'+X''+\ldots=A, \\ Y+Y'+Y''+\ldots=B, \\ Z+Z'+Z''+\ldots=C, \\ yZ-zY+y'Z'-z'Y'+\ldots=L, \\ zX-xZ+z'X'-x'Z'+\ldots=M, \\ xY-yX+x'Y'-y'X'+\ldots=N \end{gathered}\]
\emph{setzt, das Moment des Systems in Bezug auf die durch \(f\), \(g\), \(h\), \(F\), \(G\), \(H\) bestimmte Axe dargestellt durch den Ausdruck}
\[rF[L-gC+hB]+rG[M-hA+fC]+rH[N-fB+gA].\]

\SecKey{1.1-s66}§. 66. Soll nun das jetzt betrachtete System von Kräften im Gleichgewichte sein, so muss das Moment des Systems für jede Lage der Axe \(MN\), also unabhängig von \(f\), \(g\), \(h\), \(F\), \(G\), \(H\), Null sein. Dies gibt folgende sechs nothwendige Bedingungen des Gleichgewichtes:
\[\begin{array}{lll} A=0, & B=0, & C=0, \\ L=0, & M=0, & N=0. \end{array}\]

In der That wird, wenn man z. B. \(g\), \(h\), \(G\), \(H\) gleich Null setzt, also die Axe \(MN\) in der Axe der \(x\) liegend und von einer Länge gleich \(F\) annimmt, das Moment des Systems gleich \(rFL\), und daher beim Gleichgewichte \(L=0\). Ebenso ist \(rGM\) oder \(rHN\) das Moment des Systems, wenn die Axe des Moments in die Axe der \(y\) oder der \(z\) fällt und von der Länge \(G\) oder \(H\) ist; also beim Gleichgewichte \(M=0\) und \(N=0\). Setzt man aber bloss \(h=0\), \(G=0\), \(H=0\), und lässt daher die Axe der Momente in der Ebene der \(x\), \(y\) parallel mit der Axe der \(x\) liegen, so wird das Moment
\[=rF(L-gC),\]
folglich beim Gleichgewichte \(C=0\), weil dann, wie schon erwiesen, \(L=0\) ist.

\emph{Die sechs Bedingungsgleichungen}
\[\begin{array}{lll} A=0, & B=0, & C=0, \\ L=0, & M=0, & N=0 \end{array}\]
\emph{sind aber nicht allein die nothwendigen, sondern auch die hinreichenden Bedingungen des Gleichgewichtes.}

Denn wenn sie erfüllt werden, ist das Moment für jede Lage der Axe Null und findet somit Gleichgewicht statt.

Die drei ersten dieser sechs Gleichungen drücken aus, dass die \NFolio{MB3}{93}Summen der Projectionen der Kräfte auf die Axen der \(x\), der \(y\) und der \(z\) einzeln Null sind, und die drei letzten bedeuten, dass das Moment des Systems in Bezug auf jede dieser drei Axen einzeln Null ist.

\Sp{Zusatz}. Werden die Richtungen der Kräfte eines Systems in die direct entgegengesetzten verwandelt, so gehen die sechs von den Intensitäten und Richtungen der Kräfte abhängigen Grössen: \(A\), \(B\), \(\ldots\) \(N\) über in \(-A\), \(-B\), \(\ldots\) \(-N\).

Bezeichnen ferner bei einem zweiten auf dieselben Coordinatenaxen bezogenen Systeme von Kräften, \(A'\), \(B'\), \(\ldots\) \(N'\) dieselben Functionen der Intensitäten und Richtungen der Kräfte, welche \(A\), \(B\), \(\ldots\) \(N\) rücksichtlich des vorigen Systems waren, so sind dieselben Functionen für das aus beiden Systemen zusammengesetzte System:
\[A+A', \quad \ldots \quad N+N'.\]

Ist folglich das zweite System mit dem ersten gleichwirkend, so hat man, weil dann das zweite System, nachdem die Richtungen seiner Kräfte in die entgegengesetzten verwandelt worden, mit dem ersten verbunden, im Gleichgewichte sein muss, die sechs Gleichungen:
\[A-A'=0, \ldots N-N'=0;\]
d. h.: \emph{Die Gleichungen}
\[\begin{array}{lll} A=A', & B=B', & C=C', \\ L=L', & M=M', & N=N' \end{array}\]
\emph{sind die nothwendigen und hinreichenden Bedingungsgleichungen, unter denen die zwei durch \(A\), \(B\), \(C\), \(L\), \(M\), \(N\) und \(A'\), \(B'\), \(C'\), \(L'\), \(M'\), \(N'\) bestimmten Systeme von Kräften gleiche Wirkung haben.}

\SecKey{1.1-s67}§. 67. Der Weg, auf welchem wir jetzt zu den Bedingungen für das Gleichgewicht zwischen Kräften im Raume gekommen sind, ist ganz dem analog, den wir bei einem Systeme von Kräften in einer Ebene befolgten. So wie dort die Bedingungen sich daraus ergaben, dass das Moment des Systems für jeden Punct der Ebene, worauf es bezogen wurde, Null sein musste, so fanden sich hier die Bedingungen, indem wir den allgemeinen Ausdruck des Moments, unabhängig von den die Axe des Moments bestimmenden Grössen, Null setzten; und ebenso, wie die dortige Entwickelung sich bloss auf die Zusammensetzung in einer Ebene wirkender Paare gründete, so wurde auch hier nur die Theorie von Paaren im Raume zu Hülfe genommen, so dass die eine Entwickelung von der anderen ganz unabhängig war.

Indessen kann man auch, ohne zuvor die Nullität des Moments \NFolio{MB3}{94}für jede Axe bewiesen und den allgemeinen Ausdruck dieses Moments entwickelt zu haben, die Bedingungen des Gleichgewichtes eines Systems im Raume aus denen, welche für ein System in einer Ebene gelten, leicht auf folgende Weise herleiten.

1) Aus der Natur der Projectionen folgt, dass, wenn man eine Kraft \(P\) und ihre Projectionen \(X\), \(Y\), \(Z\) auf die Axen der \(x\), \(y\), \(z\) parallel mit ihren Richtungen an einen Punct \(O\) trägt, die von \(O\) ausgehende Diagonale des Parallelepipedums, welches \(X\), \(Y\), \(Z\) zu Kanten hat, \(P\) selbst ist. Nach dem in \Go{or-1.1-s63}{§. 63}, 3 Bemerkten ist aber bei dieser Lage von \(P\), \(X\), \(Y\), \(Z\) die erstere Kraft die Resultante der drei letzteren, d. h.: die Kraft \((X, Y, Z)\) ist gleich und parallel der Resultante von den in den Coordinatenaxen wirkenden Kräften \(X\), \(Y\), \(Z\).

2) Zum Gleichgewichte eines Systems \(S\) im Raume wird erfordert, dass von den zwei Systemen \(V\) und \(W\) (\Go{or-1.1-s57}{§. 57}) jedes für sich im Gleichgewichte ist. Es besteht aber \(V\) aus den parallel mit ihren Richtungen durch einen Punct \(O\) gelegten Kräften von \(S\). Man nehme nun für den Punct \(O\) den Anfangspunct der Coordinaten, so wird die Kraft \((X, Y, Z)\) des Systems \(S\) nach ihrer Verlegung auf \(O\) gleichwirkend mit den Kräften \(X\), \(Y\), \(Z\) in den Axen der \(x\), \(y\), \(z\); und dasselbe gilt auch von den übrigen Kräften \((X', Y', Z')\), \(\ldots\) des Systems \(S\). Das aus der Verlegung entstehende System \(V\) ist daher gleichwirkend mit den Kräften \(X\), \(X'\), \(\ldots\) in der Axe der \(x\), den Kräften \(Y\), \(Y'\), \(\ldots\) in der Axe der \(y\) und den Kräften \(Z\), \(Z'\), \(\ldots\) in der Axe der \(z\). Soll aber dieses System im Gleichgewichte sein, so muss es jedes der drei Systeme \(X\), \(X'\), \(\ldots\); \(Y\), \(Y'\), \(\ldots\); \(Z\), \(Z'\), \(\ldots\) für sich sein, und daher, wenn, wie in \Go{or-1.1-s65}{§. 65}
\[X+X'+\ldots=A,\]
u. s. w. gesetzt wird, jede der drei Summen \(A\), \(B\), \(C\) Null sein. Denn da zwei Kräfte, die nicht in einer Geraden wirken, sowie drei Kräfte, deren Richtungen nicht in eine und dieselbe Ebene fallen, sich nicht das Gleichgewicht halten können, so würde, wenn von den drei Summen \(A\), \(B\), \(C\) nur zwei, oder eine, oder keine, Null wären, das System eine Resultante haben.

\emph{Die erste Bedingung des Gleichgewichtes zwischen Kräften im Raume, dass die Kräfte, wenn sie parallel mit sich an einen und denselben Punct getragen werden, sich das Gleichgewicht halten, wird daher erfüllt, wenn}
\[A=0, \quad B=0, \quad C=0.\]

3) Die zweite Bedingung für das Gleichgewicht des Systems \(S\) ist das Gleichgewicht des Systems der Paare \(W\). Hierzu wird nach \NFolio{MB3}{95}\Go{or-1.1-s54}{§. 54}, 5 erfordert, dass, wenn man die Paare auf die Ebene der \(yz\), \(zx\) und \(xy\) projicirt, in jeder dieser Ebenen für sich die projicirten Paare im Gleichgewichte sind. Das zu dem Systeme \(W\) gehörige Paar, welches aus der auf den Punct \((x, y, z)\) wirkenden Kraft \((X, Y, Z)\) des Systems \(S\) und der durch \(O\) gehenden Kraft \((-X, -Y, -Z)\) besteht, hat aber zu seiner Projection auf die Ebene der \(xy\) ein Paar, dessen Kräfte \((X, Y)\) und \((-X, -Y)\) resp. auf die Puncte \((x, y)\) und \(O\) gerichtet sind; und von diesem Paare ist das Moment gleich dem Momente der Kraft \((X, Y)\) in Bezug auf \(O\) (\Go{or-1.1-s31}{§. 31}),
\[=(xY-yX)\sin\alpha\]
(\Go{or-1.1-s37}{§. 37}). Auf gleiche Weise verhält es sich mit jedem der übrigen Paare des Systems \(W\). Nach der in \Go{or-1.1-s65}{§. 65} angenommenen Bezeichnung ist daher das Moment aller auf die Ebene der \(x\), \(y\) projicirten Paare des Systems \(W\) gleich \(N\sin\alpha\), und folglich Gleichgewicht zwischen ihnen, wenn \(N=0\) ist. Ebenso zeigt sich, dass resp. \(L=0\) und \(M=0\) die Bedingungen sind, unter denen die Projectionen von \(W\) auf die Ebenen der \(yz\) und \(zx\) sich das Gleichgewicht halten. Die Bedingungen für das Gleichgewicht des Systems \(W\) sind demnach:
\[L=0, \quad M=0, \quad N=0,\]
welche in Verbindung mit den drei vorigen Gleichungen \(A=0\), u. s. w. die Bedingungen für das Gleichgewicht des Systems \(S\) vollständig darstellen.

\Sp{Zusatz}. Aus 2) dieser Entwickelung schliessen wir noch, dass, wenn die Kräfte des Systems ursprünglich auf einen und denselben Punct wirken, die drei Gleichungen:
\[A=0, \quad B=0, \quad C=0,\]
die einzigen zum Gleichgewichte erforderlichen Bedingungen sind, und dass, wenn sie nicht erfüllt werden, das System eine auf denselben Punct gerichtete Resultante \((A, B, C)\) hat.

\SecKey{1.1-s68}§. 68. Setzt man in den sechs Gleichungen \(A=0\), \(B=0\), \(\ldots\) \(N=0\) die Projectionen \(Z\), \(Z'\), \(\ldots\) und die Coordinaten \(z\), \(z'\), \(\ldots\) sämmtlich gleich Null, so werden die Gleichungen \(C=0\), \(L=0\), \(M=0\) identisch, und man erhält rückwärts
\[A=0, \quad B=0, \quad N=0,\]
wie in \Go{or-1.1-s38}{§. 38}, als die einzigen Bedingungen des Gleichgewichtes für den speciellen Fall, wenn die Kräfte in einer und derselben Ebene, in der Ebene der \(x\), \(y\), wirken.

Da \((X, Y, 0)\), \(\ldots\) und \((x, y, 0)\), \(\ldots\) die Projectionen der Kräfte \((X, Y, Z)\), \(\ldots\) und der Puncte \((x, y, z)\), \(\ldots\) auf die Ebene der \(x\), \(y\) \NFolio{MB3}{96}sind, so geben die drei Gleichungen \(A=0\), \(B=0\), \(N=0\) noch zu erkennen, dass, wenn ein System im Raume im Gleichgewicht ist, auch Gleichgewicht zwischen den auf die Ebene der \(xy\) projicirten Kräften desselben stattfindet. Ebenso wird durch die Gleichungen \(B=0\), \(C=0\), \(L=0\) das Gleichgewicht der Projectionen auf die Ebene der \(yz\), und durch die Gleichungen \(C=0\), \(A=0\), \(M=0\) das Gleichgewicht der Projectionen auf die Ebene der \(zx\) ausgedrückt. Wir folgern hieraus:

\emph{Ist ein System von Kräften im Raume im Gleichgewichte, so ist es auch die Projection des Systems auf eine beliebig gelegte Ebene. Ist aber von drei Projectionen eines Systems im Raume auf drei sich nur in einem Puncte schneidende Ebenen jede Projection für sich im Gleichgewichte, so ist es auch das System selbst und mithin auch die Projection desselben auf jede vierte Ebene.}

Vermöge der drei Gleichungen
\[A=0, \quad B=0, \quad C=0,\]
gilt der erste Theil dieses Satzes auch von Projectionen eines Systems im Raume auf gerade Linien.

\emph{Wenn also die Kräfte des Systems im Gleichgewichte sind, so herrscht zwischen den auf eine beliebige Gerade projicirten Kräften ebenfalls Gleichgewicht. Wenn aber von drei Projectionen des Systems auf drei nicht in einer Ebene liegende und nicht mit einer Ebene parallele Gerade jede für sich im Gleichgewichte ist, so ist es auch die Projection auf jede vierte Gerade, allein deshalb noch nicht das System selbst.}

\SecKey{1.1-s69}§. 69. \emph{Ist ein System von Kräften im Raume nicht im Gleichgewichte, so lässt es sich immer auf zwei Kräfte zurückbringen, die im allgemeineren Falle nicht weiter zu vereinigen sind.}

Seien \((X_1, Y_1, Z_1)\), \((X_2, Y_2, Z_2)\) diese zwei Kräfte und resp. \((x_1, y_1, z_1)\), \((x_2, y_2, z_2)\) zwei Puncte ihrer Richtungen. Um die gleiche Wirkung des Systems mit diesen zwei Kräften auszudrücken, hat man nach \Go{or-1.1-s66}{§. 66}, Zusatz die von den Kräften des Systems abhängigen sechs Grössen \(A\), \(B\), \(\ldots\), \(N\) den ebenso durch letztere zwei Kräfte bestimmten Grössen gleich zu setzen. Dies gibt die sechs Gleichungen:
\[\begin{array}{ll} A=X_1+X_2, & L=y_1Z_1-z_1Y_1+y_2Z_2-z_2Y_2, \\ B=Y_1+Y_2, & M=z_1X_1-x_1Z_1+z_2X_2-x_2Z_2, \\ C=Z_1+Z_2, & N=x_1Y_1-y_1X_1+x_2Y_2-y_2X_2. \end{array}\]
Betrachtet man daher das System, und damit die sechs Grössen \(A\), \NFolio{MB3}{97}\(B\), \(\ldots\) \(N\), als gegeben, und will man die zwei mit ihm gleichwirkenden Kräfte finden, so hat man sechs Gleichungen zwischen zwölf Unbekannten:
\[X_1, \ldots X_2, \ldots x_1, \ldots x_2, \ldots.\]
Man kann folglich sechsen der letzteren beliebige Werthe geben, hierdurch die sechs übrigen bestimmen und somit auf unendlich viele Arten zwei Kräfte finden, die mit dem gegebenen Systeme gleiche Wirkung haben.

Nur dürfen unter den sechs willkürlich zu nehmenden Grössen nicht solche sein, zwischen denen allein schon vermöge der sechs Gleichungen Relationen stattfinden; z. B. nicht \(X_1\) und \(X_2\) zugleich, weil durch die Gleichung
\[A=X_1+X_2\]
mit der einen dieser Grössen auch die andere bestimmt ist.

Ebensowenig können die sechs Coordinaten \(x_1\), \(y_1\), \(z_1\), \(x_2\), \(y_2\), \(z_2\) beliebig genommen werden. Denn aus den drei letzten der sechs Gleichungen fliesst:
\[\begin{gathered} Lx_1+My_1+Nz_1 \\ =X_2(y_1z_2-y_2z_1)+Y_2(z_1x_2-z_2x_1)+Z_2(x_1y_2-x_2y_1) \\ Lx_2+My_2+Nz_2 \\ =X_1(y_2z_1-y_1z_2)+Y_1(z_2x_1-z_1x_2)+Z_1(x_2y_1-x_1y_2) \end{gathered}\]
und hieraus mit Anwendung der drei ersten Gleichungen:
\[\EqKey{or-eq-494-alpha}\begin{gathered} L(x_2-x_1)+M(y_2-y_1)+N(z_2-z_1) \\ =A(y_2z_1-y_1z_2)+B(z_2x_1-z_1x_2)+C(x_2y_1-x_1y_2). \end{gathered} \tag{\(\alpha\)}\]

Die sechs Coordinaten sind daher nicht von einander unabhängig. Vielmehr sieht man aus letzterer Gleichung, dass, wenn die eine Kraft \((X_1, Y_1, Z_1)\) durch einen gegebenen Punct \((a_1, b_1, c_1)\) geht, die andere in einer damit gegebenen, den Punct enthaltenden Ebene liegt. Setzt man nämlich in \Go{or-eq-494-alpha}{(\(\alpha\))} die Coordinaten \(a_1\), \(b_1\), \(c_1\) an die Stelle von \(x_1\), \(y_1\), \(z_1\), so ist die hervorgehende Gleichung zwischen \(x_2\), \(y_2\), \(z_2\) die Gleichung dieser Ebene; und da diese Gleichung, wenn man auch \(x_2\), \(y_2\), \(z_2\) resp. gleich \(a_1\), \(b_1\), \(c_1\) setzt, identisch wird, so geht die Ebene durch den gegebenen Punct.

Ist umgekehrt die eine Kraft \((X_2, Y_2, Z_2)\) in einer gegebenen Ebene enthalten, deren Gleichung
\[\EqKey{or-eq-496-beta}\frac{x_2}{a_2}+\frac{y_2}{b_2}+\frac{z_2}{c_2}=1 \tag{\(\beta\)}\]
sei, so geht die Richtung der anderen Kraft \((X_1, Y_1, Z_1)\) durch einen damit gegebenen, in der Ebene begriffenen Punct. Denn aus der Vergleichung von \Go{or-eq-496-beta}{(\(\beta\))} mit \Go{or-eq-494-alpha}{(\(\alpha\))} ergibt sich:
\NFolio{MB3}{98}\[\begin{aligned} Lx_1+My_1+Nz_1&=a_2(L+Bz_1-Cy_1), \\ Lx_1+My_1+Nz_1&=b_2(M+Cx_1-Az_1), \\ Lx_1+My_1+Nz_1&=c_2(N+Ay_1-Bx_1). \end{aligned}\]
Hiermit erhalten \(x_1\), \(y_1\), \(z_1\) bestimmte Werthe, und diese sind die Coordinaten des Punctes, durch welchen die Kraft \((X_1, Y_1, Z_1)\) zu legen ist. Substituirt man endlich die aus den drei letzteren Gleichungen fliessenden Werthe von \(a_2\), \(b_2\), \(c_2\) in \Go{or-eq-496-beta}{(\(\beta\))} und setzt \(x_2\), \(y_2\), \(z_2\) resp. gleich \(x_1\), \(y_1\), \(z_1\), so wird \Go{or-eq-496-beta}{(\(\beta\))} identisch; mithin ist der Punct \((x_1, y_1, z_1)\) gleichfalls in der Ebene \Go{or-eq-496-beta}{(\(\beta\))} enthalten.

In dieser Beziehung entspricht daher jedem Puncte eine durch ihn gehende Ebene und jeder Ebene ein in ihr liegender Punct. Ist demnach von zwei Kräften, welche mit dem Systeme gleichwirkend sind, die Richtung der einen gegeben, so hat damit auch die Richtung der anderen eine bestimmte Lage. Denn sie ist die Durchschnittslinie zweier Ebenen, die irgend zweien Puncten der ersteren Richtung entsprechen, oder auch die Linie durch zwei Puncte, welche irgend zweien in der ersteren Richtung sich schneidenden Ebenen entsprechen. So wie daher jedem Puncte eine Ebene und jeder Ebene ein Punct entspricht, so hat auch jede Gerade eine andere ihr entsprechende Gerade. --- Weiter unten werden wir auf diesen Gegenstand zurückkommen.

\SecKey{1.1-s70}§. 70. Die zwei Kräfte, worauf sich ein nicht im Gleichgewichte befindliches System mittelst der sechs Gleichungen in \Go{or-1.1-s69}{§. 69} immer reduciren lässt, sind im Allgemeinen nicht in einer Ebene enthalten.

\emph{Um daher noch zu untersuchen, unter welchen Bedingungen die zwei Kräfte in einer und derselben Ebene liegen,} erwäge man, dass sie dann im Allgemeinen sich auf eine einzige Kraft reduciren, im specielleren Falle aber ein Paar bilden. Da nun jede mit \((X_1, Y_1, Z_1)\) ein Paar bildende Kraft den Ausdruck \((-X_1, -Y_1, -Z_1)\) hat, so wird das System mit einem Paare gleiche Wirkung haben, wenn
\[X_1+X_2=0, \quad Y_1+Y_2=0, \quad Z_1+Z_2=0,\]
also wenn (\Go{or-1.1-s69}{§. 69})
\[A=0, \quad B=0, \quad C=0\]
ist, --- was auch schon daraus erhellt, dass alsdann von den zwei Systemen \(V\) und \(W\), welche in \Go{or-1.1-s57}{§. 57} für das System \(S\) substituirt wurden, das System \(V\) im Gleichgewichte sein muss (vergl. \Go{or-1.1-s67}{§. 67}, 2).

Die Werthe von \(L\), \(M\), \(N\) in \Go{or-1.1-s69}{§. 69} werden damit, wenn man der Kürze willen
\NFolio{MB3}{99}\[x_1-x_2=\xi, \quad y_1-y_2=\eta, \quad z_1-z_2=\zeta\]
setzt:
\[L=\eta Z_1-\zeta Y_1, \quad M=\zeta X_1-\xi Z_1, \quad N=\xi Y_1-\eta X_1;\]
und hieraus lassen sich die Ebene und das Moment des resultirenden Paares bestimmen. Denn zuerst hat man:
\[L\xi+M\eta+N\zeta=0,\]
welches, wenn \(\xi\), \(\eta\), \(\zeta\) selbst zu Coordinaten genommen werden, die Gleichung für eine durch den Anfangspunct der Coordinaten gelegte, mit der Ebene des Paares parallele Ebene ist. Sodann findet sich
\[\begin{gathered} L^{2}+M^{2}+N^{2} \\ =(X_1^{2}+Y_1^{2}+Z_1^{2})(\xi^{2}+\eta^{2}+\zeta^{2})-(X_1\xi+Y_1\eta+Z_1\zeta)^{2}. \end{gathered}\]

Lässt man daher das Coordinatensystem ein rechtwinkliges sein und bestimmt von den zwei Puncten \((x_1, y_1, z_1)\) und \((x_2, y_2, z_2)\) in den Richtungen der Kräfte des Paares den einen so, dass die Gerade, welche ihn mit dem anderen verbindet, die Richtungen rechtwinklig schneidet, so ist
\[X_1\xi+Y_1\eta+Z_1\zeta=0,\]
der Ausdruck
\[\sqrt{\xi^{2}+\eta^{2}+\zeta^{2}}\]
gleich der Breite, und
\[\sqrt{X_1^{2}+Y_1^{2}+Z_1^{2}}\]
gleich jeder der zwei Kräfte des Paares; folglich der Ausdruck
\[\sqrt{L^{2}+M^{2}+N^{2}}\]
gleich dem Momente desselben.

Diess fliesst auch sogleich daraus, dass \(L\), \(M\), \(N\) die Momente der auf die drei Coordinatenebenen projicirten Kräfte des Systems in Bezug auf den Anfangspunct der Coordinaten (\Go{or-1.1-s67}{§. 67}, 3), also auch die Momente des auf dieselben drei Ebenen projicirten Paares sind, auf welches sich jetzt das System zurückführen lassen soll; und dass, wenn man eine begrenzte Ebene auf drei sich rechtwinklig schneidende Ebenen projicirt, die Summe der Quadrate der Projectionen dem Quadrate der begrenzten Ebene selbst gleich ist.

\SecKey{1.1-s71}§. 71. Wenn die zwei Kräfte, welche mit einem gegebenen Systeme gleichwirkend sind, in einer Ebene liegen und sich darin, wie es im Allgemeinen der Fall ist, auf eine einzige Kraft reduciren lassen, so kann man die Kraft \((X_1, Y_1, Z_1)\) für diese eine nehmen und die andere \((X_2, Y_2, Z_2)\) Null setzen. Hiermit werden \(X_2\), \(Y_2\), \(Z_2\) einzeln gleich Null, und die sechs Gleichungen in \Go{or-1.1-s69}{§. 69} gehen über in:
\NFolio{MB3}{100}\[\begin{gathered} A=X_1, \quad B=Y_1, \quad C=Z_1, \\ L=y_1Z_1-z_1Y_1, \quad M=z_1X_1-x_1Z_1, \quad N=x_1Y_1-y_1X_1. \end{gathered}\]
Eliminirt man hieraus \(X_1\), \(Y_1\), \(Z_1\), so kommt:
\[L=Cy_1-Bz_1, \quad M=Az_1-Cx_1, \quad N=Bx_1-Ay_1, \tag{\emph{a}}\]
und, wenn man noch \(x_1\), \(y_1\), \(z_1\) wegschafft:
\[AL+BM+CN=0, \tag{\emph{b}}\]
eine Gleichung zwischen \(A\), \(B\), \(\ldots\) \(N\) allein, also \emph{die Bedingungsgleichung, bei welcher das System auf eine einzige Kraft reducirbar ist.} Diese Kraft selbst ist \((A, B, C)\) und die drei Gleichungen (\emph{a}), von denen, vermöge der Relation (\emph{b}), eine jede aus den zwei übrigen fliesst, sind die Gleichungen für die Richtung der Kraft. Finden sich daher
\[L=0, \quad M=0, \quad N=0,\]
so hat das System eine durch den Anfangspunct der Coordinaten gehende Resultante, und umgekehrt.

Da übrigens die Gleichung (\emph{b}) auch dann erfüllt wird, wenn \(A\), \(B\), \(C\) gleich Null sind, d. i. wenn das System mit einem Paare gleiche Wirkung hat, so erhellt, \emph{dass diese Gleichung überhaupt die Bedingung ausdrückt, bei welcher die zwei Kräfte \((X_1, Y_1, Z_1)\) und \((X_2, Y_2, Z_2)\) in einer Ebene liegen,} und dass, wenn das System eine einfache Kraft zur Resultante haben soll, zu der positiven durch (\emph{b}) ausgedrückten Bedingung noch die negative hinzugesetzt werden muss, dass nicht jede der drei Grössen \(A\), \(B\), \(C\) Null sein darf.

\SecKey{1.1-s72}§. 72. \Sp{Zusätze}. \emph{a}) Zu der Gleichung (\emph{b}) kann man noch auf verschiedenen anderen Wegen gelangen; am einfachsten wohl folgendergestalt. Man verwandle, wie in \Go{or-1.1-s57}{§. 57}, das System \(S\) in zwei andere \(V\) und \(W\), von denen \(V\) aus den auf den Anfangspunct der Coordinaten parallel mit sich verlegten Kräften von \(S\) besteht, \(W\) aber die Kräfte von \(S\) selbst und die direct entgegengesetzten von \(V\) enthält. Die Resultante von \(V\) ist nun eine durch den Anfangspunct gehende Kraft \(v\), deren Ausdruck \((A, B, C)\), und es verhält sich daher für jeden Punct \((x, y, z)\) ihrer Richtung:
\[\EqKey{or-eq-505-v}x:y:z=A:B:C. \tag{\(v\)}\]

Die Resultante von \(W\) ist ein Paar \(w\), dessen Projectionen auf die Coordinatenebenen gleich \(L\), \(M\), \(N\) sind. Die Ebene dieses Paares hat folglich, wenn sie durch den Anfangspunct gelegt wird, die Gleichung (\Go{or-1.1-s70}{§. 70})
\[\EqKey{or-eq-506-w}Lx+My+Nz=0. \tag{\(w\)}\]

Soll nun das System \(S\) sich auf eine einfache Kraft reduciren \NFolio{MB3}{101}so muss, wenn \(W\) nicht schon für sich im Gleichgewichte, und daher \(L\), \(M\), \(N\) gleich Null sind, die Richtung von \(v\) in die Ebene von \(w\) fallen. Alsdann aber müssen die den \(x\), \(y\), \(z\) proportionalen Werthe aus \Go{or-eq-505-v}{(\(v\))} in \Go{or-eq-506-w}{(\(w\))} substituirt, dieser Gleichung Genüge leisten, und es muss daher wie vorhin sein
\[AL+BM+CN=0.\]

\emph{b}) Noch eine andere Herleitung dieser Gleichung ist folgende. Sollen die zwei Kräfte \((X_1, Y_1, Z_1)\) und \((X_2, Y_2, Z_2)\), worauf sich ein System im Raume immer reduciren lässt, in einer Ebene enthalten sein, so müssen die vier Puncte \((x_1, y_1, z_1)\), \((x_1+X_1, y_1+Y_1, z_1+Z_1)\), \((x_2, \ldots)\), \((x_2+X_2, \ldots)\) in einer Ebene liegen (\Go{or-1.1-s62}{§. 62}), oder mit anderen Worten: es muss der Inhalt der Pyramide, welche diese vier Puncte zu Ecken hat, gleich Null sein. Dieser Inhalt findet sich sogleich, wenn man in der Formel des \Go{or-1.1-s65}{§. 65} \(x_2\), \(y_2\), \(z_2\), \(X_2\), \(Y_2\), \(Z_2\) für \(f\), \(g\), \(h\), \(F\), \(G\), \(H\), und \(x_1\), \(\ldots\) \(X_1\), \(\ldots\) für \(x\), \(\ldots\) \(X\), \(\ldots\) schreibt und ist daher:
\[\begin{aligned} \frac{1}{6}rX_2[(y_1-y_2)Z_1&-(z_1-z_2)Y_1]+\ldots \\ &=\frac{1}{6}r\{X_1(y_2Z_2-z_2Y_2)+X_2(y_1Z_1-z_1Y_1) \\ &\quad +Y_1(z_2X_2-x_2Z_2)+Y_2(z_1X_1-x_1Z_1) \\ &\quad +Z_1(x_2Y_2-y_2X_2)+Z_2(x_1Y_1-y_1X_1)\}. \end{aligned}\]

Es fliesst aber aus den drei letzten der sechs Gleichungen in \Go{or-1.1-s69}{§. 69}:
\[\begin{aligned} X_1L+Y_1M+Z_1N&=X_1(y_2Z_2-z_2Y_2)+\ldots \\ X_2L+Y_2M+Z_2N&=X_2(y_1Z_1-z_1Y_1)+\ldots \end{aligned}\]
Hiermit wird der Inhalt der Pyramide
\[\begin{aligned} &=\frac{1}{6}r\{(X_1+X_2)L+(Y_1+Y_2)M+(Z_1+Z_2)N\} \\ &=\frac{1}{6}r\{AL+BM+CN\} \end{aligned}\]
zufolge der drei ersten jener sechs Gleichungen. Soll daher diese Pyramide verschwinden, und damit das System auf zwei in einer Ebene liegende Kräfte reducirt werden können, so muss
\[AL+BM+CN=0\]
sein.

\emph{c}) Merkwürdiger Weise gibt also der Ausdruck \(\frac{1}{6}r(AL+BM+CN)\), --- oder \(\frac{1}{6}(AL+BM+CN)\) selbst, wenn das Coordinatensystem ein rechtwinkliges ist, --- im Allgemeinen den Inhalt der Pyramide an, welche durch die zwei resultirenden Kräfte \((X_1, \ldots)\) und \((X_2, \ldots)\) bestimmt wird; und wir ziehen hieraus den Schluss:

\emph{Wie auch ein System von Kräften im Raume auf zwei Kräfte} \NFolio{MB3}{102}\emph{reducirt werden mag, so ist doch immer die Pyramide, welche diese zwei Kräfte zu gegenüberliegenden Kanten hat, von demselben Inhalte.}

Sehr einfach lässt sich dieser Satz auch folgendergestalt beweisen. --- Sei das System das eine Mal auf die zwei Kräfte \(PQ\), \(RS\), und das andere Mal auf die zwei Kräfte \(P'Q'\), \(R'S'\) reducirt worden, so sind erstere Kräfte gleichwirkend mit letzteren, und es ist daher in Bezug auf die willkürlich zu nehmende Axe \(MN\) (\Go{or-1.1-s59}{§. 59}):
\[MNPQ+MNRS=MNP'Q'+MNR'S'.\]

Man lasse nun die willkürlichen zwei Puncte \(M\), \(N\) resp. mit \(P\), \(Q\) zusammenfallen, so wird die Pyramide
\[MNPQ=0,\]
und man erhält:
\[PQRS=PQP'Q'+PQR'S'.\]

Ebenso ergibt sich, wenn man \(MN\) nach und nach mit \(RS\), \(P'Q'\), \(R'S'\) zusammenfallen lässt:
\[\begin{aligned} RSPQ&=RSP'Q'+RSR'S', \\ P'Q'PQ+P'Q'RS&=P'Q'R'S', \\ R'S'PQ+R'S'RS&=R'S'P'Q'. \end{aligned}\]

Addirt man diese vier Gleichungen, und bemerkt, dass
\[PQRS=RSPQ \quad \text{ u. s. w.}\]
(\Go{or-1.1-s63}{§. 63}, 1), so kommt:
\[2PQRS=2P'Q'R'S',\]
und damit
\[PQRS=P'Q'R'S',\]
wie zu erweisen war\Fn{Der Entdecker dieses merkwürdigen Theorems ist Hr. \Sp{Chasles} (vergl. \Sp{Gergonne}, Démonstration d'un théorème de M. Chasles, Gergonne Annales, tom. XVIII, p. 372). Auf die letztere Art habe ich es in \Sp{Crelle}'s Journal für die reine und angewandte Mathematik dargethan und daselbst durch ganz ähnliche Betrachtungen folgenden viel allgemeineren Satz hergeleitet: \emph{Hat man eine beliebige Anzahl \((n)\) von Kräften, welche auf einen freien festen Körper wirken, und sind diese Kräfte im Gleichgewichte, oder lassen sie sich auf eine einzige Kraft reduciren, so ist die algebraische Summe der \(\frac{1}{2}n(n-1)\) dreiseitigen Pyramiden, welche hervorgehen, indem man die Kräfte durch Linien ausdrückt, und je zwei derselben zu gegenüberliegenden Seiten einer Pyramide nimmt, gleich Null. Im allgemeinen Falle aber, wo die \(n\) Kräfte sich nicht auf eine, jedoch immer auf zwei Kräfte zurückführen lassen, ist jene Summe von Pyramiden der aus den zwei resultirenden Kräften gebildeten Pyramide selbst gleich.} (Beweis eines neuen, von Herrn \Sp{Chasles} in der Statik entdeckten Satzes, Crelle's Journal, Bd. 4, p. 179 [im vorliegenden Bande weiter unten wieder abgedruckt]).}.

\ShortRule
\NFolio{MB3}{103}\Head{\HeadMark{1.1-h517}{Vom Gleichgewichte zwischen parallelen Kräften im Raume}Vom Gleichgewichte zwischen parallelen Kräften im Raume.}
\SecKey{1.1-s73}§. 73. Wir wollen noch die jetzt vorgetragene allgemeine Theorie des Gleichgewichtes auf den besonderen Fall anwenden, wenn sämmtliche Kräfte des Systems mit einer und derselben Geraden \Sp{parallel} sind. Denkt man sich die Kräfte eines solchen Systems nach und nach zu zweien mit einander verbunden, so übersieht man schon im Voraus, dass, da die Resultante zweier parallelen Kräfte, die kein Paar ausmachen, eine mit ihnen parallele Kraft ist (\Go{or-1.1-s26}{§. 26}), ein solches System im Allgemeinen eine mit jener Geraden parallele einfache Resultante hat, oder sich auf ein Paar reducirt, dessen Ebene mit jener Geraden parallel läuft, oder endlich im Gleichgewichte ist. Die Rechnung hierzu ist folgende.

Sei \(p\) ein Abschnitt einer mit den Kräften des Systems parallelen Linie, und von \(p\) die Projectionen auf die drei Coordinatenaxen gleich \(a.p\), \(b.p\), \(c.p\), wo \(a\), \(b\), \(c\) aus den Winkeln, welche die drei Coordinatenaxen und \(p\) mit einander bilden, bestimmbare Zahlen sind. Alsdann ist, wenn wir die Kräfte \((X, Y, Z)\), \((X', Y', Z')\), u. s. w. einfach mit \(P\), \(P'\), \(\ldots\) bezeichnen:
\[\begin{array}{lll} X=aP, & Y=bP, & Z=cP, \\ X'=aP', & Y'=bP', & Z'=cP', \end{array}\]
u. s. w.; und es werden mit Anwendung des Summationszeichens \(\sum\) die sechs den Zustand des Systems bestimmenden Grössen (\Go{or-1.1-s65}{§. 65}):
\[\begin{gathered} A=a.\sum P, \quad B=b.\sum P, \quad C=c.\sum P, \\ L=c.\sum yP-b.\sum zP, \quad M=a.\sum zP-c.\sum xP, \\ N=b.\sum xP-a.\sum yP. \end{gathered}\]

Hieraus folgt sogleich:
\[AL+BM+CN=0;\]
daher sich ein System paralleler Kräfte, --- übereinstimmend mit dem gleich Eingangs Bemerkten, --- immer auf zwei in derselben Ebene enthaltene Kräfte, folglich im Allgemeinen auf eine einfache Kraft reduciren lassen muss. Diese Kraft ist \((a\sum P, b\sum P, c\sum P)\) also eine mit den Kräften des Systems parallele Kraft, \(P_1=\sum P\), die der algebraischen Summe der letzteren gleich ist. Die Gleichung für die Projection dieser Resultante auf die Ebene der \(yz\) (\Go{or-1.1-s71}{§. 71}, \emph{a}) ist:
\[c.\sum yP-b.\sum zP=(cy_1-bz_1)\sum P,\] \NFolio{MB3}{104}oder, wenn wir
\[\frac{\sum xP}{\sum P}=\xi, \quad \frac{\sum yP}{\sum P}=\eta, \quad \frac{\sum zP}{\sum P}=\zeta\]
setzen:
\[c(\eta-y_1)=b(\zeta-z_1),\]
und ebenso sind
\[a(\zeta-z_1)=c(\xi-x_1) \text{ und } b(\xi-x_1)=a(\eta-y_1)\]
die Gleichungen der Projectionen der Resultante auf die Ebenen der \(zx\) und \(xy\).

Ist die Summe der Kräfte \(P\), \(P'\), \(\ldots=0\), so sind es auch \(A\), \(B\), \(C\), und das System reducirt sich im Allgemeinen auf ein Paar, dessen Ebene, wenn sie durch den Anfangspunct der Coordinaten gelegt wird, die Gleichung (\Go{or-1.1-s70}{§. 70})
\[\begin{gathered} Lx+My+Nz \\ =(bz-cy)\sum xP+(cx-az)\sum yP+(ay-bx)\sum zP=0 \end{gathered}\]
hat, und daher mit den Richtungen der Kräfte parallel liegt. Das Moment des Paares ist, unter Annahme rechtwinkliger Coordinaten,
\[\begin{gathered} \sqrt{L^{2}+M^{2}+N^{2}} \\ =\sqrt{(\sum xP)^{2}+(\sum yP)^{2}+(\sum zP)^{2}-(a.\sum xP+b.\sum yP+c.\sum zP)^{2}}, \end{gathered}\]
indem bei einem rechtwinkligen Coordinatensysteme
\[a^{2}+b^{2}+c^{2}=1\]
ist.

Wenn endlich nicht nur \(\sum P=0\), und damit
\[A=0, \quad B=0, \quad C=0,\]
sondern auch
\[L=0, \quad M=0, \quad N=0\]
sind, also sich
\[\sum xP:\sum yP:\sum zP=a:b:c\]
verhalten, so herrscht Gleichgewicht. Da diese Doppelproportion die Stelle zweier Gleichungen vertritt, so sind zum Gleichgewichte eines Systems paralleler Kräfte drei Bedingungsgleichungen nothwendig und hinreichend.

\Sp{Zusatz}. Viel einfacher wird diese ganze Rechnung, wenn man das Coordinatensystem so legt, dass die eine Axe, z. B. die der \(z\), mit den Kräften parallel wird. Hiermit werden
\[a=0, \quad b=0, \quad c=1,\]
und die Bedingungen des Gleichgewichtes reduciren sich auf:
\[\sum P=0, \quad \sum xP=0, \quad \sum yP=0.\]

Wird bloss die erste dieser Gleichungen erfüllt, so ist das System der Kräfte gleichwirkend mit einem Paare, dessen Ebene die Gleichung
\NFolio{MB3}{105}\[x.\sum yP-y.\sum xP=0\]
zukommt, und dessen Moment bei rechtwinkligen Coordinaten gleich
\[\sqrt{(\sum xP)^{2}+(\sum yP)^{2}}\]
ist.

Ist \(\sum P\) nicht gleich Null, so haben die Kräfte eine mit der Axe der \(z\) parallele Resultante gleich \(\sum P\), welche die Ebene der \(xy\) in einem Puncte schneidet, dessen Coordinaten gleich \(\xi\) und \(\eta\) sind.

\ShortRule
\Head{\HeadMark{1.1-h527}{Sechstes Kapitel. Weitere Ausführung der Theorie der Momente}Sechstes Kapitel.\NL Weitere Ausführung der Theorie der Momente.}
\SecKey{1.1-s74}§. 74. Ist ein System von Kräften im Raume nicht im Gleichgewichte, so ist sein Moment, oder das Moment der zwei Kräfte, auf welche sich das System immer reduciren lässt, von einer Axe zur anderen im Allgemeinen veränderlich. Die sehr merkwürdigen Gesetze, nach denen diese Aenderungen sich richten, sollen den Gegenstand unserer nächsten Untersuchungen ausmachen.

Die höchst einfachen Beziehungen, welche bei einem in einer Ebene enthaltenen und auf eine einzige Kraft reducirbaren Systeme zwischen den Momenten desselben oder seiner Resultante für verschiedene Puncte der Ebene stattfinden, haben wir in \Go{or-1.1-s30}{§. 30} und \Go{or-1.1-s48}{§. 48} kennen gelernt. Die jetzt anzustellenden Untersuchungen werden daher den dortigen zwar verwandt, aber in dem Grade zusammengesetzter sein, als es überhaupt jede geometrische Untersuchung wird, sobald man sie aus dem Gebiete von zwei Dimensionen in das von drei Dimensionen überträgt.

\ShortRule
\Head{\HeadMark{1.1-h531}{Relationen zwischen Momenten, deren Axen sich in einem Puncte schneiden}Relationen zwischen Momenten, deren Axen sich in einem Puncte schneiden.}
\SecKey{1.1-s75}§. 75. Alle zu einem Systeme im Raume gehörigen Kräfte kann man auf eine einfache, durch einen beliebig gewählten Punct \NFolio{MB3}{106}\(M\) (vergl. \Go{or-fig-MB3_106.24}{Fig. 24}) gehende Kraft \(v\) und ein Paar \(w\), dessen Kräfte \(PQ\) und \(P'Q'\) seien, zurückführen (\Go{or-1.1-s57}{§. 57}). Die Ebene des Paares und die eine Kraft \(P'Q'\) desselben nehme man gleichfalls durch \(M\) gehend an, was nach \Go{or-1.1-s50}{§. 50}, Folgerung immer möglich ist. Alsdann ist in Bezug auf eine durch \(M\) gelegte Axe \(MN\) das Moment von \(v\) sowohl, als von \(P'Q'\), Null, und daher in Bezug auf dieselbe Axe das Moment des Systems gleich dem Momente von \(v\) und \(w\) (\Go{or-1.1-s59}{§. 59}), gleich dem Momente von \(PQ\), gleich dem Sechsfachen der Pyramide \(MNPQ\),
\[=2MPQ.MN.\sin(MPQ^{\wedge}MN).\]

Wenn daher, wie in diesem Kapitel immer geschehen soll, alle Axen, worauf ein System bezogen wird, von gleicher Länge angenommen werden, so hat man folgenden Satz:

\Figs{\OneFig{MB3_106.24}{24}}
\emph{Für jeden Punct \(M\) gibt es eine durch ihn gehende Ebene \(MPQ\) von der Beschaffenheit, dass das Moment des Systems für jede den Punct \(M\) treffende Axe dem Sinus des von der Axe mit dieser Ebene gebildeten Winkels proportional ist.}

\SecKey{1.1-s76}§. 76. Um uns die Verhältnisse, die hiernach zwischen den Momenten für die durch \(M\) gehenden Axen stattfinden, anschaulicher zu machen, wollen wir von \(M\) aus auf die einzelnen Axen, wie \(MS\) und \(MN\), Abschnitte, \(Ms\) und \(Mn\), tragen, die den Momenten, welche den Axen zukommen, proportional sind. Ist daher \(MS\) auf der Ebene \(MPQ\) normal, so verhält sich
\[Ms:Mn=1:\cos SMN,\]
folglich ist \(Mns\) ein rechter Winkel, d. h. der Punct \(n\) liegt in einer um \(Ms\) als Durchmesser beschriebenen und daher die Ebene \(MPQ\) in \(M\) berührenden Kugelfläche; oder mit anderen Worten:

\emph{Das Moment jeder durch \(M\) gehenden Axe ist dem von dieser Kugelfläche abgeschnittenen Theile \(Mn\) der Axe proportional.}

So wie nun unter allen durch \(M\) gehenden Sehnen der Kugel die auf der Berührungsebene in \(M\) normal stehende Sehne, als Durchmesser, die grösste ist, und alle von \(M\) ausgehende, mit ihr gleiche Winkel bildende Sehnen einander gleich sind, so hat auch unter allen durch \(M\) gelegten Axen die auf der Ebene \(MPQ\) normale Axe das grösste Moment, und allen Axen, die gegen sie unter \NFolio{MB3}{107}gleichen Winkeln geneigt sind, kommen Momente von gleicher Grösse zu. So wie ferner die Sehnen, wenn sie in die Berührungsebene selbst zu liegen kommen, in Null übergehen, so ist auch von jeder in dieser Ebene enthaltenen und durch \(M\) gehenden Axe das Moment gleich Null. Sind endlich \(MN\) und \(MO\) zwei von \(M\) nach gerade entgegengesetzten Richtungen ausgehende Axen, und schneidet die Gerade, in welcher sie beide liegen, die Kugelfläche in \(n\), so wird das Moment einer jeden von ihnen zwar durch dieselbe Gerade \(Mn\) ausgedrückt. Da aber \(n\) mit \(N\) auf einerlei und mit \(O\) auf entgegengesetzte Seiten von \(M\) fällt, so stellt \(Mn\) für die eine Axe ein positives und für die andere ein eben so grosses negatives Moment vor.

Man lege durch \(M\) eine beliebige Ebene; sie schneidet die Kugelfläche in einem Kreise, von welchem der Durchschnitt der Ebene mit der die Kugel in \(M\) berührenden Ebene eine Tangente ist. Von den Sehnen dieses Kreises gilt offenbar dasselbe, was so eben von den Sehnen der Kugel bemerkt worden. So wie daher durch jeden Punct im Raume eine Kugel, so lässt sich durch jeden Punct einer Ebene in ihr ein Kreis beschreiben, welcher die Eigenschaft besitzt, dass das Moment jeder durch den Punct gehenden und in der Ebene enthaltenen Axe der Sehne proportional ist, welche der Kreis von der Axe abschneidet. Unter allen diesen Axen hat daher die den Kreis berührende ein Moment gleich Null, die darauf normale Axe das grösste Moment, u. s. w.

Da übrigens das Sechsfache der Pyramide \(MNPQ\) zunächst das Moment der Kraft \(PQ\) ausdrückt, so gilt das bisher von den Momenten eines ganzen Systems Gesagte auch von den Momenten einer einzelnen Kraft \(PQ\), d. h. die Momente der Kraft \(PQ\) in Bezug auf Axen, die durch \(M\) gehen, sind den Theilen dieser Axen, welche in eine die Ebene \(MPQ\) in \(M\) berührende Kugel fallen, proportional.

\SecKey{1.1-s77}§. 77. Unter allen Momenten, welche einem System in Bezug auf die durch \(M\) gehenden Axen zukommen, ist das grösste gleich \(2MN.MPQ\). Die Richtung seiner Axe und seine Grösse in Vergleich zu den Momenten für die übrigen in \(M\) sich schneidenden Axen stellt der von \(M\) ausgehende, auf \(MPQ\) normale Durchmesser der Kugel vor. Will man daher in Bezug auf durch \(M\) gelegte Axen die Momente nicht bloss von einem, sondern von mehreren Systemen, oder auch von mehreren einzelnen Kräften, mit einander vergleichen, so hat man durch \(M\) eben so viele Kugelflächen zu beschreiben, deren von \(M\) ausgehende Durchmesser auf den Dreiecken \(MPQ\), welche den einzelnen Systemen oder Kräften angehören, rechtwinklig stehen \NFolio{MB3}{108}und den Flächen dieser Dreiecke proportional sind. Ein solcher Durchmesser, welcher, in der Axe des grösssten\Sic{16} Moments liegend, diesem Momente proportional ist, werde \Sp{die Linie des grössten Moments} genannt.

Von einer einzelnen Kraft \(PQ\) ist daher, rücksichtlich des Punctes \(M\), die Linie des grössten Moments ein in \(M\) auf der Ebene \(MPQ\) errichtetes und diesem Dreiecke proportionales Perpendikel.

\SecKey{1.1-s78}§. 78. Bei der Reduction eines Systems von Kräften \(AB\), \(CD\), \(\ldots\) auf eine einfache durch \(M\) gehende Kraft \(v\) und auf ein Paar \(PQ\), \(P'Q'\) (\Go{or-1.1-s75}{§. 75}) entsteht letzteres durch Zusammensetzung von Paaren, welche in den Ebenen \(MAB\), \(MCD\), \(\ldots\) liegen, und deren Momente den Doppelten dieser Dreiecke gleich sind (\Go{or-1.1-s58}{§. 58}). Diese Zusammensetzung kann aber nach \Go{or-1.1-s53}{§. 53} dadurch bewerkstelligt werden, dass man auf den Ebenen \(MAB\), \(MCD\), \(\ldots\) in \(M\) Normalen errichtet, ihre Längen diesen Dreiecken proportional macht, und von diesen Linien, als Kräfte betrachtet, die Resultante bestimmt. Denn diese ist auf der Ebene des gesuchten resultirenden Paares \(PQ\), \(P'Q'\) rechtwinklig und, wenn \(P'Q'\) durch \(M\) gelegt wird, dem Dreiecke \(MPQ\) proportional.

Nach der in \Go{or-1.1-s77}{§. 77} gegebenen Erklärung werden aber durch diese Normalen zugleich die Linien der grössten Momente der einzelnen Kräfte und des von ihnen gebildeten Systems rücksichtlich des Punctes \(M\) dargestellt, und wir schliessen daher:

\emph{Die in Bezug auf einen gewissen Punct stattfindende Linie des grössten Moments für ein System von Kräften ist die Resultante der durch denselben Punct gehenden Linien der grössten Momente für die einzelnen Kräfte des Systems.}

\SecKey{1.1-s79}§. 79. Aus dem eben entwickelten Satze lässt sich eine nicht uninteressante geometrische Folgerung ziehen. Seien in Bezug auf den Punct \(M\) die Linien \(Ms\), \(Ms'\), \(\ldots\) die Linien der grössten Momente für die Kräfte \(AB\), \(CD\), \(\ldots\); \(Ms_1\) die Linie des grössten Moments für das System dieser Kräfte. Man beschreibe um \(Ms\), \(Ms'\), \(\ldots\) und \(Ms_1\), als Durchmesser, Kugeln und lege durch \(M\) eine beliebige Axe \(MN\), welche die Oberflächen dieser Kugeln, ausser in \(M\), resp. noch in \(n\), \(n'\), \(\ldots\) und \(n_1\) schneide, so sind die Abschnitte \(Mn\), \(Mn'\), \(\ldots\) und \(Mn_1\) die der Axe \(MN\) zugehörigen Momente der einzelnen Kräfte \(AB\), \(CD\), \(\ldots\) und des von ihnen gebildeten Systems; folglich
\[Mn+Mn'+\ldots=Mn_1,\]
welches uns folgenden Satz gibt:

\NFolio{MB3}{109}\emph{Beschreibt man durch einen Punct \(M\) mehrere Kugelflächen, legt durch \(M\) beliebig eine Gerade und bestimmt auf ihr von \(M\) aus einen Abschnitt, welcher der algebraischen Summe der Sehnen gleich ist, die von den Kugelflächen in der Geraden abgeschnitten werden, so ist dieser Abschnitt die Sehne einer neuen durch \(M\) gehenden Kugel, deren durch \(M\) gelegter Durchmesser, statisch ausgedrückt, die Resultante der durch \(M\) gelegten Durchmesser der ersteren Kugeln ist.}

Auf dieselbe Art, wie die Wirkungen mehrerer sich in einem Puncte schneidender Kräfte auf die Wirkung einer einzigen, denselben Punct treffenden Kraft reducirt werden können, lassen sich daher auch mehrere sich in einem Puncte schneidende Kugelflächen zu einer einzigen zusammensetzen, und ebenso wird man auch mehrere in einer Ebene enthaltene und durch denselben Punct gehende Kreise zu einem neuen Kreise vereinigen können.

Sind demnach \(DA\), \(DB\) (vergl. \Go{or-fig-MB3_109.25}{Fig. 25}) zwei anliegende Seiten und \(DC\) die Diagonale eines Parallelogramms, und beschreibt man um diese drei Linien, als Durchmesser, Kreise, so ist der dritte Kreis als durch Zusammensetzung der zwei ersteren entstanden zu betrachten, indem, wenn eine beliebige durch \(D\) gezogene Gerade die drei Kreise resp. in \(a\), \(b\), \(c\) schneidet, die Sehne \(Dc\) des dritten aus den Sehnen \(Da\) und \(Db\) der beiden ersten zusammengesetzt ist.

\Figs{\OneFig{MB3_109.25}{25}}
Um dieses unmittelbar zu beweisen, erwäge man, dass \(DaA\), \(DbB\), \(DcC\), als in Halbkreisen gelegen, rechte Winkel, und daher \(Da\), \(Db\), \(Dc\) die rechtwinkligen Projectionen von \(DA\), \(DB\), \(DC\) auf eine und dieselbe Gerade sind. Es ist aber immer die Projection von \(DC\) gleich der Summe der Projectionen von \(DA\) und \(AC\); und die Projection von \(AC\) gleich der Projection von \(DB\), als von einer der \(AC\) gleichen und parallelen Linie; folglich
\[Dc=Da+Db.\]

\SecKey{1.1-s80}§. 80. Diese aus statischen Betrachtungen hervorgegangene, jetzt aber rein geometrisch dargestellte und erwiesene Zusammensetzung \NFolio{MB3}{110}von Kreisen kann nun hinwiederum zum Vortheil der Statik verwendet werden, indem sich darauf ein \Sp{neuer Beweis für das Parallelogramm der Kräfte} gründen lässt, ein Beweis, der sich von den meisten übrigen dadurch unterscheidet, dass sich bei ihm die Richtung und Grösse der Resultante zugleich ergeben. Folgendes sind die hierzu nöthigen Betrachtungen.

1) Schneidet eine durch \(D\) gezogene Gerade die drei Kreise in \(a\), \(b\), \(c\), und eine zweite Gerade durch \(D\) in \(a'\), \(b'\), \(c'\), so sind die drei Bögen \(aa'\), \(bb'\), \(cc'\) einander ähnlich, indem jeder von ihnen die Hälfte des von den beiden Geraden gebildeten Winkels misst. Und umgekehrt: schneidet man von drei, mit \(D\) in einer Geraden liegenden Puncten \(a\), \(b\), \(c\) der drei Kreise auf den Kreisen nach einerlei Seite hin drei einander ähnliche Bögen \(aa'\), \(bb'\), \(cc'\) ab, so sind auch \(a'\), \(b'\), \(c'\) mit \(D\) in einer Geraden.

2) Werde nun jeder der drei Kreise, die ich nach den Endpuncten ihrer Durchmesser kurz mit \(A\), \(B\), \(C\) bezeichnen will, in eine und dieselbe Anzahl gleicher Theile getheilt, und dieses so, dass ein gewisser Theilungspunct des Kreises \(A\), einer des \(B\), einer des \(C\), und \(D\) selbst in einer Geraden liegen. Alsdann werden, dem eben Bemerkten zufolge, wenn man von diesen drei Puncten in ihren resp. Seiten\Sic{17} nach einerlei Seite zu weiter fortzählt, je drei gleichvielte Theilpuncte mit \(D\) wiederum in einer Geraden sein.

3) Werde noch bei dieser Eintheilung festgesetzt, dass der den Kreisen gemeinschaftliche Punct \(D\) in jedem von ihnen ein Theilpunct sei. Da nun, wenn \(a\), \(b\), \(c\) irgend drei zusammengehörige Theilpuncte, d. h. drei solche sind, die mit \(D\) in einer Geraden liegen, man
\[Da+Db=Dc\]
hat, so muss, wenn \(a\) in \(D\) fällt, also die Gerade den Kreis \(A\) in \(D\) berührt,
\[Db=Dc\]
sein, also \(b\) mit \(c\) zusammenfallen; d. h. die durch \(D\) an den Kreis \(A\) gelegte Tangente geht durch den gegenseitigen Durchschnitt \(E\) der Kreise \(B\) und \(C\). Ist daher, wie verlangt wird, \(D\) ein Theilpunct im Kreise \(A\), so ist auch \(E\) ein Theilpunct in den Kreisen \(B\) und \(C\). Damit folglich, der Forderung gemäss, \(D\) auch in jedem der zwei letzteren Kreise ein Theilpunct sein könne, ist es hinreichend und nothwendig, dass von den Bögen derselben \(DFE\) und \(DGE\) ein jeder zu seinem ganzen Kreise in einem rationalen Verhältnisse stehe.

Weil aber \(DEB\) und \(DEC\), als Winkel in Halbkreisen, rechte \NFolio{MB3}{111}Winkel sind, und daher \(E\), \(B\), \(C\) in einer Geraden liegen, so misst der Bogen \(DFE\) den Winkel
\[2.DBE=2.ADB,\]
und der Bogen \(DGE\) den Winkel
\[2.DCE=2.ADC\FnM{or1}.\]\FnT{or1}{Ueberhaupt ist diese Figur an merkwürdigen Beziehungen reichhaltig. Die Punkte \(E\), \(H\), \(I\), in denen sich die Kreise \(B\) und \(C\), \(A\) und \(C\), \(A\) und \(B\) ausser in \(D\) noch schneiden, liegen in den Seiten \(BC\), \(AC\) und der Diagonale \(AB\) des Parallelogramms, und die in \(E\), \(H\), \(I\) auf \(BC\), \(AC\), \(AB\) errichteten Normalen schneiden sich in \(D\). Von diesen Normalen berührt \(DE\) den Kreis \(A\), \(DH\) den Kreis \(B\), und wenn \(DI\) bis nach \(K\) an den Kreis \(C\) fortgesetzt wird, so ist \(DI=IK\). So wie ferner im Obigen die Bögen \(DFE\) und \(DGE\), so lassen sich auch alle übrigen Bögen, in welche die drei Kreise einander zerschneiden, durch Winkel im Parallelogramm \(AB\) ausdrücken. So sind z. B. die Bögen \(HLD\), \(DFE\), \(HDE\) der Kreise \(A\), \(B\), \(C\) einander ähnlich und messen einen Winkel gleich \(2.ADB\). Die Bögen \(DaI\), \(EbI\) der Kreise \(A\), \(B\) sind sich ähnlich und messen einen Winkel gleich \(2.DAB\); die Bögen \(IAH\), \(IMD\) der Kreise \(A\), \(B\) sind sich ähnlich, indem jeder von ihnen einen Winkel gleich \(2.DBA\) misst; u. s. w.}
Mithin ist es nur nöthig, dass in dem Parallelogramm \(DACB\) jeder der beiden Winkel, welche die Diagonale \(DC\) mit den Seiten macht, zu \(360^{\circ}\) rational ist. Setzen wir daher \(360^{\circ}\) in \(m\) gleiche Theile getheilt, von denen \(p\) Theile auf den Winkel \(ADC\), und \(q\) auf \(CDB\) gehen, so kommen, wenn auch die Peripherie jedes der drei Kreise in \(m\) gleiche Theile getheilt wird, auf den Bogen \(DFE\) \(2(p+q)\) und auf \(DGE\) \(2p\) solcher Theile, und es liegen, wenn in jedem der drei Kreise \(D\) zum ersten Theilpuncte genommen und nach der durch die Folge \(DBCA\) bestimmten Richtung herumgezählt wird, der \(x\)te Theilpunct des Kreises \(A\), der \((x+2[p+q])\)te des Kreises \(B\) und nnd\Sic{18} der \((x+2p)\)te des Kreises \(C\) mit \(D\) immer in gerader Linie.

4) Wir wollen jetzt von \(D\) nach allen \(m-1\) übrigen Theilpuncten des Kreises \(A\) gerade Linien ziehen, deren jede, ihrer Grösse und Richtung nach, eine auf \(D\) wirkende Kraft vorstelle. Auf gleiche Art werde durch die Theilpuncte des Kreises \(B\) ein zweites, und durch die Theilpuncte des Kreises \(C\) ein drittes System auf \(D\) wirkender Kräfte bestimmt. Wegen der Gleichung
\[Da+Db=Dc,\]
wenn \(a\), \(b\), \(c\) drei zusammengehörige Theilpuncte sind (wie in 3)), ist nun von den diesen Theilpuncten zugehörigen Kräften die Kraft in dem Kreise \(C\) gleichwirkend mit den beiden anderen; und da die Theilpuncte aller drei Kreise zu dreien so zusammen genommen werden können, dass sie mit \(D\) in einer Geraden liegen, so wird die \NFolio{MB3}{112}Resultante der Kräfte des Kreises \(A\), verbunden mit der Resultante der Kräfte des Kreises \(B\), gleichwirkend mit der Resultante der Kräfte des Kreises \(C\) sein.

5) Betrachten wir aber die Kräfte eines der drei Kreise besonders, so sind je zwei, die von \(D\) aus nach gleichweit von \(D\) zu beiden Seiten liegenden Theilpuncten des Kreises gerichtet sind, einander gleich und haben daher eine Resultante, welche den durch \(D\) gelegten Durchmesser zur Richtung hat. Dieselbe Richtung muss folglich auch der Resultante aller Kräfte des Kreises zukommen.

Offenbar sind ferner je zwei Kreise mit ihren Sehnen, oder den dadurch vorgestellten Kräften, einander ähnliche Figuren, von denen die eine in die andere übergeht, wenn man jede Kraft des einen Kreises in dem Verhältnisse ändert, in welchem sein Durchmesser zu dem Durchmesser des anderen steht. In demselben Verhältnisse werden folglich auch die Resultanten aller Kräfte des einen und des anderen Kreises zu einander sein, so dass die Durchmesser \(DA\), \(DB\), \(DC\) nicht allein die Richtungen, sondern auch die Grössenverhältnisse der Resultanten der drei Systeme von Kräften angeben.

6) Zu Folge des in 4) Erwiesenen ist daher von drei durch \(DA\), \(DB\), \(DC\) vorgestellten Kräften die letztere gleichwirkend mit den beiden ersteren, und somit das Parallelogramm der Kräfte für den Fall dargethan, wenn die Diagonale \(DC\) mit den Seiten Winkel macht, deren jeder zu \(360^{\circ}\) in einem rationalen Verhältnisse steht. Die Ergänzung des Beweises für den Fall irrationaler Verhältnisse bleibe dem Leser selbst überlassen.

\ShortRule
\Head{\HeadMark{1.1-h562}{Von den Axen der grössten Momente}Von den Axen der grössten Momente.}
\SecKey{1.1-s81}§. 81. Ist für einen Punct \(M\) die Linie des grössten Moments, welche durch ihre Richtung und Länge die dem Puncte zugehörige Axe des grössten Moments und den Werth desselben angibt (\Go{or-1.1-s77}{§. 77}), gegeben, so lässt sich das Moment für jede andere durch \(M\) gehende Axe sogleich finden. Wie diese Linie des grössten Moments bestimmt werden kann, ist in \Go{or-1.1-s78}{§. 78} gezeigt worden, und wir wollen nun untersuchen, nach welchem Gesetze die \Sp{Richtung} und \Sp{Länge} dieser Linie von einem Puncte zum anderen \Sp{veränderlich} ist.

Sei demnach ein System von Kräften auf eine einfache, durch einen willkürlich angenommenen Punct \(M\) gehende Kraft \(v\) und auf ein Paar \(w\) reducirt worden. Ebenso habe man das System auf eine \NFolio{MB3}{113}durch einen beliebigen anderen Punct \(M'\) gehende Kraft \(v'\) und auf ein Paar \(w'\) zurückgebracht.

Da hiernach \(v\) und \(w\) gleichwirkend mit \(v'\) und \(w'\) sind, so sind es auch \(v\), \(w\) und \(-w'\) mit \(v'\). Die Kraft \(v\) muss daher in der Ebene des aus \(w\) und \(-w'\) resultirenden Paares liegen, oder doch dieser Ebene parallel sein (\Go{or-1.1-s57}{§. 57}), und muss mit \(-v'\) ein diesem resultirenden Paare das Gleichgewicht haltendes Paar bilden (\Go{or-1.1-s15}{§. 15}, 1). Die Kräfte \(v\) und \(v'\) sind folglich einander gleich und haben gleichlaufende Richtungen, und die Ebene dieser Richtungen wird von den Ebenen der Paare \(w\) und \(w'\) in parallelen Geraden geschnitten (\Go{or-1.1-s51}{§. 51}). --- Ist \(M'\) ein Punct in der Richtung von \(v\) selbst, so fallen \(v\) und \(v'\) zusammen, und haben daher gleiche Wirkung; mithin sind dann auch die Paare \(w\) und \(w'\) einander gleichwirkend, d. i. sie liegen in parallelen Ebenen und haben gleiche Momente.

Dass die Kraft \(v\) von einem Puncte \(M\) zum anderen ihre Richtung und Intensität unverändert behält, geht übrigens auch daraus hervor, dass \(v\) die Resultante der an einem Puncte \(M\) parallel mit ihren Richtungen getragenen Kräfte des Systems ist.

Weil \(w\) mit \(w'\) und \(v'\), \(-v\) gleichwirkend ist, so ist, wenn wir sämmtliche drei Paare auf eine Ebene projiciren, das Moment der Projection von \(w\) gleich dem Momente der Projectionen von \(w'\) und \(v'\), \(-v\) (\Go{or-1.1-s54}{§. 54}, 5). Um ein bestimmteres Bild zu haben, wollen wir uns die gemeinschaftliche Richtung von \(v\) und \(v'\) vertical aufwärts gehend denken. Lassen wir nun die Projectionsebene horizontal sein und projiciren darauf rechtwinklig, so ist die Projection des Paares \(v'\), \(-v\) Null und die Momente der Projectionen von \(w\) und \(w'\) sind einander gleich.

Das Moment der Projection des Paares \(w\) auf eine horizontale Ebene ist demnach für alle Puncte \(M\) von gleicher Grösse, und mithin das Moment von \(w\) selbst am kleinsten für diejenigen Puncte \(M\), für welche sich die Ebene von \(w\) horizontal findet.

Um diese Puncte, wenn es anders solche gibt, zu bestimmen, wollen wir die Paare \(w\) und \(w'\) auf die Ebene des Paares \(v'\), \(-v\) rechtwinklig projiciren. Nach obigem Satze von den Projectionen ist alsdann das Moment der Projection von \(w\) gleich der Summe der Momente des in der Projectionsebene liegenden Paares \(v'\), \(-v\) selbst und der Projection von \(w'\). In dem Falle nun, wenn \(w'\) horizontal, also auf der Projectionsebene rechtwinklig ist, ist das Moment seiner Projection Null, folglich haben dann die Projection des Paares \(w\) und das Paar \(v'\), \(-v\) gleiche Momente; und weil immer die Durchschnittslinien der Ebenen von \(w\) und \(w'\) mit der Ebene von \((v', -v)\) einander parallel sind, jetzt aber \(w'\) horizontal sein soll, so sind jetzt \NFolio{MB3}{114}die beiden Durchschnitte von \(w\) und \(w'\) mit der verticalen Ebene von \((v', -v)\) horizontal. Dies gibt zur Bestimmung der Puncte \(M'\), für welche \(w'\) horizontal ist, folgende Regel:

Man lege durch die irgend einem Puncte \(M\) zugehörige Kraft \(v\) eine (verticale) Ebene so, dass sie die Ebene des demselben Puncte zukommenden Paares \(w\) in einer Horizontalen schneidet. Auf diese Ebene projicire man das Paar rechtwinklig und ergänze die Kraft \(-v\) durch eine zweite \(v'\) in derselben Ebene zu einem Paare, welches mit der Projection von \(w\) einerlei Moment hat. Jedes Paar \(w'\), das einem Puncte \(M'\) in der Richtung von \(v'\) zukommt, wird alsdann eine horizontale Lage haben.

Sind umgekehrt die sich rechtwinklig schneidenden \(v'\) und \(w'\) gegeben, und legt man durch irgend einen Punct \(M\) eine der \(v'\) parallele und gleiche Kraft \(v\), so ist das Paar, welches aus der Zusammensetzung der Paare \(w'\) und \(v'\), \(-v\) entspringt, das dem \(M\) zugehörige. Die Ebene desselben schneidet die Ebene von \((v', -v)\) in einer Horizontalen, sein Moment aber und sein Winkel mit dem horizontalen \(w'\) ist um so grösser, je grösser das Moment des Paares \(v'\), \(-v\) ist, je weiter also \(M\) von \(v'\) entfernt liegt.

\SecKey{1.1-s82}§. 82. Dieses vorausgeschickt ist nun die Bestimmung der jedem Puncte \(M\) zugehörigen Linie des grössten Moments ganz leicht. Diese Linie steht nach \Go{or-1.1-s77}{§. 77} auf dem Paare \(w\) des Punctes rechtwinklig und ist dem Momente dieses Paares proportional; sie ist daher dasselbe, was wir in \Go{or-1.1-s53}{§. 53} die Axe des Paares nannten. Da nun die Resultante der Axen zweier zusammenzusetzenden Paare die Axe des resultirenden Paares ist (ebendas.), und da jetzt das Paar \(w\) aus der Zusammensetzung der Paare \(w'\) und \(v'\), \(-v\) hervorgeht, so ist die Linie des grössten Moments für den Punct \(M\) die Resultante der Linie des grössten Moments für einen in \(v'\) liegenden Punct \(M'\) und der nach demselben Maassstabe bestimmten Axe des Paares \(v'\), \(-v\). Die hierzu nöthige Construction ist folgende.

\Figs{\OneFig{MB3_114.26}{26}}
Sei, wie im Vorigen, \(v'\) auf \(w'\) rechtwinklig; \(AB\) (vergl. \Go{or-fig-MB3_114.26}{Fig. 26}) stelle die Richtung von \(v'\) vor; wir wollen sie \Sp{die Hauptlinie des Systems} nennen und sie uns wiederum vertical denken. Für jeden ihrer Puncte \(M'\) ist die Linie des grössten Moments eine von \NFolio{MB3}{115}\(M'\) aus auf sie getragene, dem Momente von \(w'\) proportionale Länge \(M's'\).

Ist nun \(M\) irgend ein anderer Punct des Raumes, und \(M'\) der Punct der Hauptlinie, welcher mit \(M\) in einer Horizontalen liegt, so ist \(MAB\) die Ebene des Paares \(v'\), \(-v\); \(M'M\) seine Breite, also \(M'M.v\) sein Moment und ein auf der Ebene \(MAB\) errichtetes, diesem Momente proportionales Perpendikel \(MO\) die Axe des Paares. Die Linie des grössten Moments für \(M\) wird hiernach gefunden als die Resultante \(Ms\) von \(MO\) und einer an \(M\) der \(M's'\) gleich und parallel getragenen \(MQ\), oder, was dasselbe ist, als die Hypotenuse \(Ms\) des bei \(O\) rechtwinkligen Dreiecks \(MOs\), in welchem \(Os\) gleich und parallel der \(M\Sic{19}s'\) ist; sie ist daher rechtwinklig auf dem von \(N\Sic{20}\) auf die Hauptlinie gefällten Perpendikel \(M'M\), und ihre Grösse, sowie ihr Winkel mit der Hauptlinie, sind bei einem und demselben Systeme bloss von der Grösse dieses Perpendikels abhängig.

Weil \(MO\) proportional mit \(M'M.v\) ist, so ist das Verhältniss \(MO:M'M\), oder die Tangente des Winkels \(MM'O\) proportional mit \(v\), also constant, weil \(v\) von einem Puncte \(M\) zum anderen seine Grösse nicht ändert. Für alle Puncte, welche in einer und derselben durch \(M'\) gehenden Horizontalen \(M'C\) enthalten sind, liegen daher die zugehörigen \(O\) in einer gleichfalls durch \(M'\) gehenden Horizontalen \(M'D\). Vertical über \(O\) in einer Höhe gleich \(M's'\), also in einer durch \(s'\) mit \(M'D\) gezogenen Parallelen \(s'E\) liegt der Punct \(s\). Lässt man daher die Puncte \(M\) und \(s\) in \(M'C\) und \(s'E\) sich so fortbewegen, dass die Gerade \(Ms\) auf \(M'C\) immer normal steht, so ist \(Ms\) jederzeit die Linie des grössten Moments für \(M\), und man sieht hieraus deutlich, wie bei wachsender Entfernung des \(M\) von \(M'\) die Grösse dieser Linie und ihr Winkel mit der Hauptlinie immer zunehmen.

Setzt man den Winkel \(OsM\), oder den Winkel von \(Ms\) mit der Hauptlinie, gleich \(\omega\) und den constanten Winkel \(CM'D=\alpha\), so ist
\[Ms=\sqrt{M's'^{2}+M'M^{2}\operatorname{tang}\alpha^{2}} \text{ und } \operatorname{tang}\omega=\frac{M'M}{M's'}\operatorname{tang}\alpha,\]
woraus dasselbe erkannt wird.

Zum Schlusse wollen wir die erhaltenen Resultate in folgenden Sätzen zusammenstellen.

1) \emph{Für alle Puncte, welche in der Fläche eines um die Hauptlinie, als Axe, beschriebenen Cylinders liegen, sind die Linien der grössten Momente einander gleich, berühren insgesammt diesen Cylinder und machen mit der Hauptlinie gleiche Winkel. Für alle Puncte, die in einer und derselben Seitenlinie des Cylinders liegen, sind daher diese} \NFolio{MB3}{116}\emph{Linien einander parallel und in einer Ebene enthalten, die den Cylinder in der Seitenlinie berührt. Für alle Puncte dagegen, welche in dem Durchschnitte der Cylinderfläche mit einer auf der Hauptlinie normalen Ebene, also in einem Kreise, liegen, bilden die zugehörigen Linien die Fläche eines durch Umdrehung um die Hauptlinie erzeugten hyperbolischen Hyperboloids.}

2) \emph{Je weiter ein Punct von der Hauptlinie absteht, je grösser also der Durchmesser des Cylinders ist, desto grösser ist die zugehörige Linie des grössten Moments und desto mehr nähert sich der Winkel dieser Linie mit der Hauptlinie einem rechten, indem die Tangente desselben dem Abstande des Punctes von der Hauptlinie proportional ist. Für Puncte, die in einer auf der Hauptlinie normalen Geraden liegen, bilden die zugehörigen Linien die Fläche eines hyperbolischen Paraboloids.}

Denn indem \(M\) in \(M'C\) fortbewegt wird, bleibt \(Ms\) einer auf \(M'C\) normalen Fläche parallel und trifft fortwährend die zwei Geraden \(M'C\) und \(s'E\).

3) \emph{Für jeden Punct in der Hauptlinie fällt die Linie des grössten Moments in die Hauptlinie selbst und ist kleiner, als für jeden anderen Punct, also ein \Sp{Minimum maximorum}.}

\SecKey{1.1-s83}§. 83. \Sp{Aufgabe}. \emph{Die Gleichungen für die Hauptlinie und den Werth des kleinsten unter den grössten Momenten zu finden.}

\Sp{Auflösung}. Das Coordinatensystem sei ein rechtwinkliges. Beziehen wir nun das System der Kräfte zuerst auf eine Axe \(t\), welche durch den Punct \((f, g, h)\) geht, eine Länge gleich \(1\) hat und mit den Axen der \(x\), \(y\), \(z\) die Winkel \(\varphi\), \(\chi\), \(\psi\) macht, so sind die Projectionen der Axe auf die Coordinatenaxen gleich \(\cos\varphi\), \(\cos\chi\), \(\cos\psi\), und es ergibt sich das Moment für diese Axe, wenn wir in dem in \Go{or-1.1-s65}{§. 65} erhaltenen Ausdrucke des Moments für \(F\), \(G\), \(H\) diese Cosinus substituiren. Bezeichnen wir daher dieses Moment mit \(T\) und setzen zur Abkürzung:
\[\EqKey{or-eq-584-1}\begin{gathered} L-gC+hB=L', \quad M-hA+fC=M', \\ N-fB+gA=N', \end{gathered} \tag{1}\]
so wird
\[\EqKey{or-eq-584-2}T=L'\cos\varphi+M'\cos\chi+N'\cos\psi. \tag{2}\]

Setzen wir ferner
\[\sqrt{L'^{2}+M'^{2}+N'^{2}}=T',\]
und
\[\EqKey{or-eq-585-3}\frac{L'}{T'}=\cos\varphi', \quad \frac{M'}{T'}=\cos\chi', \quad \frac{N'}{T'}=\cos\psi', \tag{3}\] \NFolio{MB3}{117}so ist
\[\EqKey{or-eq-585-4}\cos\varphi'^{2}+\cos\chi'^{2}+\cos\psi'^{2}=1 \tag{4}\]
und
\[T=T'(\cos\varphi\cos\varphi'+\cos\chi\cos\chi'+\cos\psi\cos\psi').\]

Wegen \Go{or-eq-585-4}{(4)} lassen sich aber \(\varphi'\), \(\chi'\), \(\psi'\) als drei Winkel betrachten, die eine Gerade --- sie heisse \(t'\) und werde gleichfalls durch \((f, g, h)\) gelegt --- mit den Axen der \(x\), \(y\), \(z\) bildet; und es ist mithin
\[\cos\varphi\cos\varphi'+\cos\chi\cos\chi'+\cos\psi\cos\psi'=\cos t^{\wedge}t',\]
folglich
\[T=T'\cos t^{\wedge}t'.\]

Nehmen wir daher bloss \(\varphi\), \(\chi\), \(\psi\) veränderlich, so ist der grösste Werth von \(T=T'\) und dafür der Winkel \(t^{\wedge}t'=0\), d. h. unter allen durch den Punct \((f, g, h)\) gehenden Axen \(t\) ist \(t'\) diejenige, welcher das grösste Moment zukommt; die Winkel dieser Axe mit den Coordinatenaxen sind gleich \(\varphi'\), \(\chi'\), \(\psi'\), und das grösste Moment selbst gleich \(T'\).

Unter den verschiedenen Axen \(t'\) der grössten Momente, welche den verschiedenen Puncten \((f, g, h)\) zugehören, fallen aber diejenigen in die Hauptlinie, welche mit \(v\), d. i. mit der Resultante von \(A\), \(B\), \(C\), parallel sind, für welche sich also
\[\cos\varphi':\cos\chi':\cos\psi'=A:B:C\]
verhalten. Hiermit folgt aus \Go{or-eq-585-3}{(3)} und \Go{or-eq-584-1}{(1)}:
\[\frac{L-gC+hB}{A}=\frac{M-hA+fC}{B}=\frac{N-fB+gA}{C},\]
welches daher zwei Gleichungen zwischen den Coordinaten \(f\), \(g\), \(h\) aller derjenigen Puncte sind, welche nebst ihren Axen in die Hauptlinie fallen; es sind folglich die zwei Gleichungen der Hauptlinie selbst.

Setzen wir zuletzt noch in dem allgemeinen Ausdrucke des Moments \Go{or-eq-584-2}{(2)} die durch \(\varphi\), \(\chi\), \(\psi\) bestimmte Richtung der Axe parallel mit der Hauptlinie, also mit der Resultante von \(A\), \(B\), \(C\), so werden
\[\cos\varphi=\frac{A}{D}, \quad \cos\chi=\frac{B}{D}, \quad \cos\psi=\frac{C}{D},\]
wo
\[D=\sqrt{A^{2}+B^{2}+C^{2}},\]
und damit
\[T=\frac{AL'+BM'+CN'}{D}=\frac{AL+BM+CN}{\sqrt{A^{2}+B^{2}+C^{2}}}\]
wegen \Go{or-eq-584-1}{(1)}, also unabhängig von \(f\), \(g\), \(h\). Alle mit der Hauptlinie \NFolio{MB3}{118}parallele Axen haben daher gleiche Momente, deren gemeinschaftlicher Werth der eben gefundene ist. Dieser Werth kommt daher auch dem Momente einer in die Hauptlinie selbst fallenden Axe zu, d. i. dem kleinsten unter den grössten Momenten.

\Sp{Zusatz}. Dass alle mit der Hauptlinie parallelen Axen gleiche Momente haben, wird auch leicht aus \Go{or-fig-MB3_114.26}{Fig. 26} erkannt. Denn da \(Ms\) die Linie des grössten Moments für den Punct \(M\), und \(MQS\Sic{21}\) ein rechter Winkel ist, so ist die der \(M's'\) gleiche und parallele Linie \(MQ\) dem Momente der in sie fallenden Axe proportional (\Go{or-1.1-s76}{§. 76}).

\ShortRule
\Head{\HeadMark{1.1-h592}{Von den Axen, deren Momente Null sind}Von den Axen, deren Momente Null sind.}
\SecKey{1.1-s84}§. 84. Noch eine besondere Aufmerksamkeit verdienen diejenigen Axen, in Bezug auf welche das Moment des Systems Null ist. Sie ergeben sich unmittelbar aus dem Vorigen, da es unter allen durch einen Punct \(M\) gehenden Axen alle diejenigen und keine anderen sind, welche auf der dem Puncte zukommenden Linie des grössten Moments rechtwinklig sind, also in der Ebene des dem \(M\) zugehörigen und durch ihn selbst gelegten Paares \(w\) liegen. In dieser Beziehung wollen wir die durch \(M\) gelegte Ebene von \(w\) \Sp{die Nullebene des Punctes} \(M\) nennen.

So wie es nun für jeden Punct eine Nullebene gibt, so lässt sich auch umgekehrt in jeder Ebene ein Punct angeben, in Bezug auf welchen sie die Nullebene ist, also ein Punct, den man \Sp{den Nullpunct der Ebene} nenne, und welcher die Eigenschaft besitzt, dass von allen in der Ebene enthaltenen Axen bloss für diejenigen, welche den Punct selbst treffen, das Moment des Systems Null ist.

Denn werde die Ebene von der verticalen Hauptlinie \(AB\) (vergl. wieder \Go{or-fig-MB3_114.26}{Fig. 26}) im Puncte \(M'\) geschnitten und sei \(M'C\) eine in der Ebene durch \(M'\) gelegte Horizontale, so liegt darin der Nullpunct \(M\) der Ebene und ist von \(M'\) um einen Abstand
\[M'M=M's'\frac{\operatorname{tang}\omega}{\operatorname{tang}\alpha}\]
entfernt, wo \(M's'\) und \(\alpha\) constant sind, und \(\omega\) den Winkel der Ebene mit dem Horizonte bezeichnet (\Go{or-1.1-s82}{§. 82}). Ist aber die Ebene mit der Hauptlinie parallel und von ihr um einen Abstand gleich \(x\) entfernt, berührt sie also einen um die Hauptlinie mit einem Halbmesser gleich \(x\) beschriebenen Cylinder, so liegen in der Ebene die Axen, deren Momente Null sind, einander parallel und machen mit der \NFolio{MB3}{119}Ebene des Horizonts einen Winkel, dessen Tangente gleich \(\frac{x\operatorname{tang}\alpha}{M's'}\) (vergl. \Go{or-1.1-s82}{§. 82}). In diesem Falle ist also der Nullpunct der Ebene als unendlich entfernt zu betrachten.

Hat man somit den Nullpunct \(M\) einer Ebene gefunden, so kann für eine andere durch \(M\) nicht gehende Axe \(t\) der Ebene das Moment nicht gleich Null sein. Denn ist erstens die Ebene nicht parallel mit der Hauptlinie, so lässt sich unter der hier allein geltenden Voraussetzung, dass die zwei Kräfte, worauf das System reducirbar ist, nicht in einer Ebene liegen, das System auf ein in der Ebene enthaltenes Paar \(w\) und auf eine durch \(M\) gehende mit der Hauptlinie parallele Kraft \(v\) reduciren, und für die Axe \(t\) sind nur die Momente der zwei Kräfte, welche das Paar ausmachen, nicht aber das Moment von \(v\), also auch nicht das Moment des Systems, Null.

Ist zweitens die Ebene mit der Hauptlinie parallel, und ist \(p\) eine der in ihr liegenden parallelen Axen, für welche das Moment des Systems Null ist, \(t\) irgend eine andere in der Ebene enthaltene Axe, welche \(p\) im Puncte \(N\) schneidet, so ziehe man durch \(N\) (in der Ebene) eine Parallele \(v\) mit der Hauptlinie und beschreibe in der Ebene einen Kreis, welcher \(p\) in \(N\) berühre. Alsdann verhalten sich die Momente in Bezug auf die Axen \(v\) und \(t\), wie die in den Kreis fallenden Theile von \(v\) und \(t\) (\Go{or-1.1-s76}{§. 76}). Da nun das Moment für \(v\) gleich dem kleinsten unter den grössten Momenten ist (\Go{or-1.1-s83}{§. 83}, Zus.), und dieses unter der gemachten Voraussetzung nicht Null sein kann, so kann es auch nicht das Moment für die Axe \(t\) sein.

\SecKey{1.1-s85}§. 85. Die Eigenschaften von Nullebenen und Nullpuncten lassen sich auch ganz leicht aus den oben (\Go{or-1.1-s69}{§. 69}) analytisch bewiesenen Sätzen herleiten, dass von der einen der beiden Kräfte, worauf ein System reducirbar ist, die Richtung im Allgemeinen nach Willkür genommen werden kann, und dass, wenn die eine der beiden Kräfte durch einen gegebenen Punct geht, die andere in einer damit gegebenen, den Punct enthaltenden Ebene liegt, und umgekehrt. Von diesen Sätzen will ich jetzt noch einen anderen auf ganz einfache Betrachtungen sich gründenden Beweis mittheilen, und hierauf den Zusammenhang zwischen ihnen und den Eigenschaften der Nullebenen und Nullpuncte kürzlich angeben.

1) Hat man zwei Kräfte \(P\) und \(P_1\) (vergl. \Go{or-fig-MB3_120.27}{Fig. 27}), deren Richtungen nicht in einer Ebene liegen, und eine Richtung \(q\), welche mit der einen \(P\) der beiden ersteren in einer Ebene \(a\) liegt, und daher, im Allgemeinen wenigstens, mit \(P\) einen Punct \(A\) gemein \NFolio{MB3}{120}hat, so ist es im Allgemeinen immer möglich, die zwei Kräfte in zwei mit ihnen gleichwirkende \(Q\) und \(Q_1\) zu verwandeln, von denen die eine \(Q\) die Richtung \(q\) hat.

Denn da \(P\) und \(P_1\) mit \(Q\) und \(Q_1\) gleichwirkend sein sollen, so müssen es auch \(P\) und \(-Q\) mit \(Q_1\) und \(-P_1\) sein. \(P\) und \(-Q\) haben aber, als zwei Kräfte, deren Richtungen in einer Ebene \(a\) liegen und im Puncte \(A\) derselben sich schneiden, eine durch den Schneidepunct \(A\) gehende und in der Ebene \(a\) enthaltene Resultante \(R\). Diese Resultante \(R\) muss daher auch den Kräften \(Q_1\) und \(-P_1\) zukommen, es muss folglich auch \(Q_1\) die Resultante von \(P_1\) und \(R\) sein; und da zwei nicht in einer Ebene enthaltene Kräfte nicht auf eine einzige Kraft reducirt werden können (\Go{or-1.1-s57}{§. 57}), so müssen \(P_1\) und \(R\), so wie auch \(Q_1\), in einer Ebene \(a_1\) enthalten sein und sich darin, im Allgemeinen wenigstens, in einem Puncte \(A_1\) schneiden. Hiernach ist die Richtung von \(R\) bestimmt als der Durchschnitt der Ebene \(a\), in welcher \(P\) und \(Q\) wirken, mit der durch \(P_1\) und den Schneidepunct \(A\) von \(P\) und \(Q\) zu legenden Ebene \(a_1\). Da also von den drei Kräften \(P\), \(-Q\), \(-R\), welche im Gleichgewichte sind, die Richtungen, und von der ersten derselben, \(P\), die Intensität, gegeben sind, so lassen sich auch von \(Q\) und \(R\) die Intensitäten finden (\Go{or-1.1-s28}{§. 28}, \emph{a}), und hieraus die Richtung und Intensität von \(Q_1\), als von einer Kraft, welche mit \(-R\) und \(-P_1\) im Gleichgewichte ist.

\Figs{\OneFig{MB3_120.27}{27}}
2) Wir folgern hieraus weiter: Ist von der Richtung der Kraft \(Q\) nur der Punct \(A\) gegeben, in welchem sie die Kraft \(P\) schneiden soll, so kennt man von der Kraft \(Q_1\) nur die Ebene \(a_1\), in welcher sie mit \(P_1\) liegen muss; es ist nämlich die durch \(A\) und \(P_1\) zu legende Ebene \(a_1\). Ist aber für \(Q\) nur die Ebene \(a\) gegeben, in welcher sie mit \(P\) liegen soll, so ist von \(Q_1\) nur der Punct \(A_1\) bekannt, in welchem sie \(P_1\) schneiden muss; es ist nämlich der Durchschnitt der Ebene \(a\) mit \(P_1\).

Wenn demnach von irgend zwei Kräften, die mit zwei nicht in einer Ebene liegenden Kräften \(P\) und \(P_1\) gleiche Wirkung haben, \NFolio{MB3}{121}die eine der \(P\) in einem Puncte \(A\) begegnet, so liegt die andere in der durch \(A\) und \(P_1\) bestimmten Ebene; und wenn die eine mit \(P\) in einer Ebene \(a\) liegt, so geht die andere durch den Schneidepunct\Sic{22} \(a\) mit \(P_1\).

3) Auch in dem Falle, wenn die gegebene Richtung von \(Q\) nicht, wie vorhin, mit der Richtung von \(P\) in einer Ebene liegt, lassen sich im Allgemeinen die Intensität von \(Q\) und die Richtung und Intensität von \(Q_1\) so bestimmen, dass \(Q\) und \(Q_1\) mit \(P\) und \(P_1\) gleichwirkend werden. Denn zieht man eine Gerade \(s\), welche die Richtung von \(P\) und \(Q\) zugleich schneidet, so kann man nach dem Vorigen \(P\) und \(P_1\) zuerst in zwei Kräfte \(S\) und \(S_1\) verwandeln, von denen \(S\) die Richtung \(s\) hat, und kann sodann auf dieselbe Weise aus \(S\) und \(S_1\) die mit ihnen, und folglich auch mit \(P\) und \(P_1\), gleichwirkenden Kräfte \(Q\) und \(Q_1\) herleiten.

4) \emph{Ist daher ein System von Kräften auf zwei nicht in einer Ebene liegende Kräfte reducirbar, so kann die Richtung der einen von beiden im Allgemeinen jede beliebige sein.}

Um so mehr kann folglich das noch Unbestimmtere verlangt werden, dass die eine der beiden Kräfte durch einen beliebig gegebenen Punct gehe, oder in einer beliebig gegebenen Ebene liege. Der Punct \(A\) und die Ebene \(a\) in dem Satze unter 2) können daher ebenfalls ganz nach Willkür bestimmt werden, welches uns zu dem Schlusse führt:

\emph{In Bezug auf ein System von Kräften, welches auf zwei nicht in einer Ebene liegende Kräfte \(P\) und \(P'\Sic{23}\) reducirt werden kann, entspricht jedem Puncte \(A\) eine durch ihn gehende Ebene \(a_1\) und jeder Ebene \(a\) ein in ihr liegender Punct \(A_1\) dergestalt, dass, wenn die eine der beiden Kräfte, \(P\), dem Puncte \(A\) begegnet, oder in der Ebene \(a\) wirkt, die andere \(P_1\) in der entsprechenden Ebene \(a_1\) enthalten ist, oder den entsprechenden Punct \(A_1\) trifft.}

5) Geht aber die Kraft \(P\) durch den Punct \(A\), und liegt folglich die Kraft \(P_1\) in der dem \(A\) entsprechenden Ebene \(a_1\), so schneidet jede durch \(A\) gehende und in \(a_1\) enthaltene Axe sowohl die Richtung von \(P\), als die von \(P_1\), und es ist daher in Bezug auf jede dieser Axen das Moment von \(P\) und \(P_1\), folglich auch das Moment des Systems, Null.

Die einem Puncte \(A\) entsprechende Ebene \(a_1\) ist mithin die Nullebene des Punctes, und ebenso der einer Ebene \(a\) entsprechende Punct \(A_1\) der Nullpunct der Ebene.

\Sp{Zusätze}. \emph{a}) Ist \(a_1\) die dem Puncte \(A\) entsprechende Ebene, so ist auch \(A\) der der Ebene \(a_1\) entsprechende Punct, indem, wenn \NFolio{MB3}{122}die eine Kraft \(P_1\) in \(a_1\) wirkt, die andere \(P\) dem \(A\) begegnen muss; und ebenso erhellt, dass, wenn der Ebene \(a\) der Punct \(A_1\) entspricht, auch umgekehrt letzterer die erstere zur Entsprechenden hat.

\emph{b}) Ist \(A\) ein Punct der Ebene \(a\), und wird die willkürliche Richtung der Kraft \(P\) so genommen, dass sie zugleich durch \(A\) geht und in \(a\) liegt, so muss die Kraft \(P_1\) wegen des ersteren in der Ebene \(a_1\) liegen und wegen des letzteren durch den Punct \(A_1\) gehen; mithin muss \(A_1\) ein Punct der Ebene \(a_1\) sein, d. h.:

Liegt ein Punct in einer Ebene, so geht die dem Puncte entsprechende Ebene durch den der Ebene entsprechenden Punct.

\SecKey{1.1-s86}§. 86. Diese gegenseitigen Beziehungen zwischen Puncten und Ebenen sind eine besondere Art der sogenannten dualen oder reciproken Verhältnisse, welche in der neueren Zeit so mannigfach untersucht worden sind, und wobei zwei Systeme von Puncten und Ebenen in einer solchen Beziehung zu einander betrachtet werden, dass jedem Puncte des einen Systems eine Ebene des anderen und jeder Ebene des einen ein Punct des anderen entspricht. Im Gegenwärtigen kommt noch die besondere Bedingung hinzu, dass jeder Punct in der ihm entsprechenden Ebene selbst liegt, und --- was eine Folge davon ist --- jede Ebene den ihr entsprechenden Punct selbst enthält. Hierdurch werden nicht nur die bei der Dualität im Allgemeinen statthabenden Beziehungen in etwas modificirt, sondern es treten noch Relationen von eigenthümlicher Beschaffenheit hinzu. Nachstehende Sätze geben eine kurze Uebersicht dieser merkwürdigen Beziehungen\Fn{Ausführlicher habe ich diesen Gegenstand in einer Abhandlung »Ueber eine besondere Art dualer Verhältnisse zwischen Figuren im Raume« in Crelle's Journal, Bd. 10, p. 317 (im 1. Bande der vorliegenden Ausgabe p. 489 ff. abgedruckt) untersucht.}.

Zuerst folgt unmittelbar aus dem Vorhergehenden:

1) \emph{Zu jedem Puncte gehört eine ihn enthaltende Nullebene und zu jeder Ebene ein in ihr liegender Nullpunct.}

2) \emph{Ist von einer Ebene und einem in ihr liegenden Puncte erstere die Nullebene des letzteren, so ist auch letzterer der Nullpunct der ersteren, und umgekehrt.}

3) \emph{Liegt ein Punct in einer Ebene, so geht die Nullebene des Punctes durch den Nullpunct der Ebene;}

oder was dasselbe ist:

\(3'\)) \emph{Geht eine Ebene durch einen Punct, so liegt der Nullpunct der Ebene in der Nullebene des Punctes.}

\NFolio{MB3}{123}Aus 3) fliesst weiter: Liegen mehrere Puncte in einer Ebene, so gehen die Nullebenen der Puncte durch den Nullpunct der Ebene; d. h.:

4) \emph{Von mehreren in einer Ebene liegenden Puncten schneiden sich die Nullebenen in einem Puncte, welcher in ersterer Ebene liegt und ihr Nullpunct ist.}

Ebenso folgt aus 3'):

4') \emph{Von mehreren sich in einem Puncte schneidenden Ebenen liegen die Nullpuncte in einer Ebene, welche ersteren Punct enthält und seine Nullebene ist.}

Aus 4) schliessen wir ferner: Von mehreren in zwei Ebenen zugleich, d. i. in einer Geraden, liegenden Puncten gehen die Nullebenen sowohl durch den Nullpunct der einen, als durch den der anderen jener zwei Ebenen, d. i. sie schneiden sich in der diese zwei Nullpuncte verbindenden Geraden; also:

5) \emph{Die Nullebenen mehrerer in einer Geraden liegenden Puncte schneiden sich wiederum in einer Geraden.}

Aehnlicherweise ergibt sich aus 4'):

5') \emph{Die Nullpuncte mehrerer sich in einer Geraden schneidenden Ebenen liegen wiederum in einer Geraden.}

Nach 5) und 5') entspricht also jeder Geraden eine zweite Gerade, so dass jeder Punct der einen zu seiner Nullebene die durch ihn und durch die andere Gerade gelegte Ebene hat, und dass von jeder durch die eine Gerade gelegten Ebene der Nullpunct derjenige ist, in welchem sie von der anderen Geraden geschnitten wird. Je zwei solchergestalt sich entsprechende Gerade sind zugleich die Richtungen zweier Kräfte, auf welche sich das System reduciren lässt. Denn sind \(a\) und \(b\) die Nullebenen der Puncte \(A\) und \(B\), und geht die eine der beiden Kräfte durch \(A\) oder \(B\), so muss die andere resp. in \(a\) oder \(b\) liegen; geht folglich die eine durch \(A\) und \(B\) zugleich, so muss die andere den Durchschnitt von \(a\) mit \(b\), d. i. die der \(AB\) entsprechende Gerade zur Richtung haben.

In dem besonderen Falle, wenn \(B\) in \(a\) liegt, geht nach 3) die Nullebene \(b\) von \(B\) durch den Nullpunct \(A\) von \(a\), d. i. \(a\) und \(b\) schneiden sich in \(AB\) selbst. Jede in einer Ebene \(a\) durch den Nullpunct \(A\) derselben gezogene Gerade, oder, was dasselbe ist, jede durch einen Punct \(A\) gelegte Gerade, welche zugleich in der Nullebene \(a\) des Punctes liegt, also jede Axe, in Bezug auf welche das Moment des Systems Null ist, hat folglich sich selbst zur Entsprechenden, und es ist daher unmöglich, das System auf zwei Kräfte zu reduciren, von denen die eine eine solche Gerade zur Richtung hat.

\NFolio{MB3}{124}Um diese Sätze durch ein Beispiel zu erläutern, wollen wir von den drei Coordinatenebenen, worauf das System der Kräfte in dem Vorigen bezogen worden, die Nullpuncte, und von dem Anfangspuncte der Coordinaten \(O\) die Nullebene zu bestimmen suchen.

Für eine in der Ebene der \(xy\) liegende Axe sind \(h\) und \(H\) Null (\Go{or-1.1-s62}{§. 62}), folglich das Moment des Systems (\Go{or-1.1-s65}{§. 65}) in Bezug auf eine solche Axe gleich
\[rF(L-gC)+rG(M+fC).\]
Man sieht nun sogleich, dass, wenn man \(f\) und \(g\) durch die Gleichungen
\[M+fC=0\text{ und }L-gC=0\]
bestimmt, dieses Moment, unabhängig von \(F\) und \(G\), also für jede in der Ebene der \(xy\) enthaltene Axe, welche durch den Punct \((f, g)\) geht, Null wird. Dieser Punct, d. i.
\[\left(-\frac{M}{C},\quad \frac{L}{C},\quad 0\right)\]
ist daher der Nullpunct der Ebene der \(xy\), und ebenso finden sich
\[\left(0,\quad -\frac{N}{A},\quad \frac{M}{A}\right)\text{ und }\left(\frac{N}{B},\quad 0,\quad -\frac{L}{B}\right)\]
als die Nullpuncte der Ebenen der \(yz\) und \(zx\).

Ferner ist für eine durch \(O\) gelegte Axe, wenn wir den Anfangspunct \((f, g, h)\) derselben mit \(O\) zusammenfallen lassen und daher \(f\), \(g\), \(h\) gleich Null setzen, das Moment dargestellt durch
\[rFL+rGM+rHN.\]
Da nun jetzt \((F, G, H)\) der Endpunct der Axe ist, so liegt derselbe, und mithin die von \(O\) ausgehende Axe selbst, wenn in Bezug auf sie das Moment Null ist, in einer Ebene, deren Gleichung
\[Lx+My+Nz=0,\]
welches also die Gleichung der Nullebene des Punctes \(O\) ist.

In dieser Ebene müssen nach 4') die Nullpuncte der in \(O\) sich schneidenden Coordinatenebenen liegen. Auch finden wir dieses durch unsere Rechnung bestätigt, wenn wir in der Gleichung für erstere Ebene die vorhin für die Nullpuncte erhaltenen Coordinaten substituiren.

\SecKey{1.1-s87}§. 87. Weitere Folgerungen ergeben sich, wenn wir Systeme von Ebenen betrachten, die entweder mit einer und derselben Geraden, oder mit einander parallel sind.

Drei oder mehrere sich in Parallelen schneidende Ebenen können \NFolio{MB3}{125}als solche angesehen werden, die sich in einem unendlich entfernten Puncte schneiden, und wir schliessen daher nach 4'):

6) \emph{Die Nullpuncte mehrerer sich in Parallelen schneidenden Ebenen liegen in einer mit den parallelen Durchschnittslinien ebenfalls parallelen Ebene, deren Nullpunct unendlich entfernt nach der durch die Parallelen bestimmten Richtung zu liegt.}

Da ferner parallele Ebenen als solche betrachtet werden können, die sich in einer unendlich entfernt liegenden Geraden schneiden, so müssen nach 5')

7) \emph{die Nullpuncte mehrerer paralleler Ebenen in einer Geraden liegen.}

Seien \(a\), \(a'\), \(a''\), \(\ldots\) mehrere unter sich parallele Ebenen, und bilden ebenso \(b\), \(b'\), \(b''\), \(\ldots\) ein zweites System unter sich, aber nicht auch mit den ersteren paralleler Ebenen. Von \(a\), \(a'\), \(\ldots\) seien \(A\), \(A'\), \(\ldots\) und von \(b\), \(b'\), \(\ldots\) seien \(B\), \(B'\), \(\ldots\) die Nullpuncte, so liegen nach 7) \(A\), \(A'\), \(\ldots\) in einer Geraden \(\alpha\), und \(B\), \(B'\), \(\ldots\) in einer zweiten Geraden \(\beta\). Da ferner die Ebenen \(a\), \(a'\), \(\ldots\) von den Ebenen \(b\), \(b'\), \(\ldots\) in einander parallelen Geraden geschnitten werden, so liegen nach 6) sämmtliche Nullpuncte \(A\), \(A'\), \(\ldots\) \(B\), \(B'\), \(\ldots\), also auch die Geraden \(\alpha\) und \(\beta\), in einer Ebene. Zugleich aber können \(\alpha\) und \(\beta\) keinen Punct mit einander gemein haben. Denn fiele z. B. \(A\) mit \(B\) zusammen, so müssten auch die Nullebenen \(a\) und \(b\) dieser Puncte zusammenfallen, welches gegen die Voraussetzung ist. Mithin sind \(\alpha\) und \(\beta\) mit einander parallel, und wir können den Satz aufstellen:

Hat man mehrere Systeme paralleler Ebenen, so sind die Geraden, welche sich in jedem Systeme durch die Nullpuncte der Ebenen legen lassen, insgesammt mit einander parallel.

Diese parallele Richtung der Geraden ist, wie man leicht sieht, dieselbe, welche wir im Obigen bei jedem Systeme von Kräften als einzig in ihrer Art fanden und uns vertical dachten. Wir wollen anch\Sic{24} gegenwärtig diese Richtung vertical annehmen und hiernach den vorigen Satz so aussprechen:

8) \emph{Die Nullpuncte eines Systems paralleler Ebenen liegen in einer verticalen Linie.}

Hieraus folgt leicht der umgekehrte Satz:

9) \emph{Von zwei Puncten \(A\) und \(B\), die in einer Verticallinie liegen, sind die Nullebenen \(a\) und \(b\) parallel.}

Denn wären sie es nicht, so lege man durch \(B\) eine Ebene \(b'\) parallel mit \(a\). Der Nullpunct von \(b'\) müsste dann derjenige sein, \NFolio{MB3}{126}in welchem \(b'\) von einer durch \(A\) gelegten Verticale getroffen wird, folglich \(B\) selbst. Mithin hätte \(B\) zwei verschiedene Nullebenen, welches nicht möglich ist.

10) \emph{Jede verticale Ebene \(c\) hat einen unendlich entfernten Nullpunct, und jeder unendlich entfernte Punct \(C\) eine verticale Nullebene.}

Denn seien \(A\) und \(B\) zwei Puncte in \(c\), welche in einer verticalen Linie liegen. Die Nullebenen \(a\) und \(b\) von \(A\) und \(B\) sind folglich (9) einander parallel, und da nach 3) in \(a\) sowohl, als in \(b\), der Nullpunct von \(c\) liegt, so muss dieser unendlich entfernt sein.

Um den zweiten Theil des Satzes zu beweisen, lege man durch \(C\) eine Ebene \(a\), und eine mit \(a\) parallele Ebene \(b\), die, weil \(C\) unendlich entfernt sein soll, ebenfalls als durch \(C\) gehend zu betrachten ist. Nach 3') geht aber die Nullebene von \(C\) sowohl durch den Nullpunct \(A\) von \(a\), als durch den Nullpunct \(B\) von \(b\), also durch die Verticallinie \(AB\) (8) und ist daher selbst vertical.

Da die Nullebenen zweier Puncte, die in einer Verticale liegen, einander parallel sind (9), also sich erst in einer unendlich entfernten Geraden schneiden, so ist die einer Verticalen entsprechende Gerade unendlich entfernt. Von den zwei Kräften, worauf sich das System zurückführen lässt, kann daher keine eine verticale (mit der Hauptlinie parallele) Richtung haben, ebenso wenig, als sie mit einer Axe, für welche das Moment des Systems Null ist, zusammenfallen kann (\Go{or-1.1-s86}{§. 86}).

\SecKey{1.1-s88}§. 88. \Sp{Zusätze}. Sei \(ABCD\) eine dreiseitige Pyramide, und von ihren Seitenflächen \(BCD\), \(CDA\), \(DAB\), \(ABC\) seien die Nullpuncte resp. \(F\), \(G\), \(H\), \(I\), so ist \(FGHI\) eine in \(ABCD\) \Sp{eingeschriebene} Pyramide, zugleich aber auch eine um letztere \Sp{umschriebene}. Denn die Ebene durch die Nullpuncte \(G\), \(H\), \(I\) der sich in \(A\) schneidenden Ebenen \(CDA\), \(DAB\), \(ABC\) ist nach \Go{or-1.1-s86}{§. 86}, 4') die Nullebene von \(A\), und auf gleiche Art sind \(HIF\), \(IFG\), \(FGH\) die Nullebenen von \(B\), \(C\), \(D\). Die zwei Pyramiden stehen daher in einer solchen gegenseitigen Beziehung, dass die Ecken der einen die Nullpuncte der Flächen der anderen, und die Flächen der einen die Nullebenen der Ecken der anderen sind. Dabei entspricht jeder Kante der einen Pyramide eine Kante in der anderen; z. B. der Kante \(AB\), in welcher sich die Flächen \(DAB\) und \(ABC\) schneiden, die Kante \(HI\), welche die Nullpuncte dieser Flächen verbindet\Fn{Ueber die Construction zweier solcher Pyramiden siehe den Aufsatz des Verf.: »Kann von zwei dreiseitigen Pyramiden eine jede in Bezug auf die andere um- und eingeschrieben zugleich heissen?« in Crelle's Journal, Bd. 3, p. 273 (im 1. Bande der vorliegenden Ausgabe p. 439 ff. abgedruckt). Vergl. auch \Sp{Steiner}, Systematische Entwickelungen der Abhängigkeit geometrischer Gestalten von einander (Berlin, 1832), Art. 58.}.

\NFolio{MB3}{127}Dieselbe Betrachtung lässt sich auch auf jedes andere Polyëder anwenden. Sei \(S\) die Ecke eines Polyëders, \(a\), \(b\), \(c\), \(\ldots\) die in dieser Ecke in der Ordnung, wie sie an einander grenzen (\(a\) an \(b\), \(b\) an \(c\), u. s. w.), zusammenstossenden Seitenflächen, und \(A\), \(B\), \(C\), \(\ldots\) die Nullpuncte dieser Flächen, die daher in einer Ebene, in der Nullebene von \(S\), liegen. \(ABC\ldots\) ist mithin ein ebenes Vieleck, und auf gleiche Art wird bei jeder anderen Ecke durch die Nullpuncte der um die Ecke herumliegenden Flächen ein ebenes Vieleck bestimmt. Von allen Seiten aller dieser Vielecke gehört aber jede Seite, z. B. \(AB\), zweien Vielecken zugleich an. Denn wenn die Kante des Polyëders, in welcher sich die Flächen \(a\) und \(b\) schneiden, und von welcher \(S\) der eine Endpunct ist, zum anderen Endpuncte die Ecke \(T\) hat, so gehört die Seite \(AB\) des Winkels\Sic{25} \(ABC\ldots\) auch zu dem Vielecke, welches sich in der Nullebene von \(T\) aus den Nullpuncten der in \(T\) zusammenstossenden Flächen bildet. Alle diese Vielecke hängen daher als Seitenflächen eines zweiten \Sp{Polyëders} zusammen, welches in das erstere \Sp{zugleich um- und eingeschrieben} ist; eingeschrieben, weil seine Ecken \(A\), \(B\), \(\ldots\) die Nullpuncte der Flächen \(a\), \(b\), \(\ldots\) des ersteren sind, --- umschrieben, weil seine Flächen \(ABC\ldots\), u. s. w. die Ecken \(S\), u. s. w. des ersteren zu Nullpuncten haben. Jedes von ihnen hat daher ebenso viel Ecken und Flächen, als das andere resp. Flächen und Ecken hat; nach dem bekannten Euler'schen Satze, dass die Kantenzahl der um zwei Einheiten verminderten Summe der Ecken- und Flächenzahlen gleich ist, haben folglich beide Polyëder gleichviel Kanten, was auch schon daraus fliesst, dass jeder Kante des einen eine Kante des anderen entspricht, z. B. der Kante des ersten, in welcher sich die Flächen \(a\) und \(b\) schneiden, die Kante \(AB\) des zweiten.

Seien, um diese Betrachtungen noch durch ein Beispiel deutlicher zu machen, \(a\) und \(a'\), \(b\) und \(b'\), \(c\) und \(c'\) die sechs sich zu zweien gegenüberliegenden Vierecke eines Hexaëders, im weiteren Sinne genommen, so sind die Nullpuncte \(A\), \(A'\), \(B\), \(B'\), \(C\), \(C'\) dieser Flächen die Ecken eines in und um das Hexaëder beschriebenen Octaëders, welche sich ebenso paarweise, \(A\) und \(A'\), u. s. w. gegenüberstehen. Sowie das Hexaëder 6 Flächen und 8 Ecken hat, kommen dem Octaëder 8 Flächen und 6 Ecken zu. Die Zahl der Kanten ist aber bei jedem der beiden Körper gleich 12.

Ist das Hexaëder ein Parallelepipedum, und daher \(a'\) mit \(a\), \(b'\) \NFolio{MB3}{128}mit \(b\), \(c'\) mit \(c\) parallel, so sind die drei Diagonalen \(AA'\), \(BB'\), \(CC'\) des Octaëders einander parallel (\Go{or-1.1-s87}{§. 87}, 8); die Ebene \(AA'BB'\) ist parallel mit den vier Kanten des Parallelepipedums, in denen sich die Flächen \(a\), \(a'\), \(b\), \(b'\) schneiden; u. s. w. (\Go{or-1.1-s87}{§. 87}, 6). Allerdings macht es einige Schwierigkeit, sich ein Octaëder, dessen Diagonalen einander parallel sind, vorzustellen. Es gehört zu den bis jetzt noch nicht betrachteten Polyëdern, deren Flächen sich innerhalb der sie begrenzenden Kanten schneiden, zu Polyëdern, welche den in \Go{or-1.1-s45}{§. 45}, 3) gedachten Vielecken analog sind, deren Perimeter, bevor sie in sich zurückkehren, sich gleichfalls ein oder mehrere Male begegnen.

\ShortRule
\Head{\HeadMark{1.1-h655}{Relationen zwischen Momenten, deren Axen beliebige Richtungen haben}Relationen zwischen Momenten, deren Axen beliebige Richtungen haben.}
\SecKey{1.1-s89}§. 89. Die Momente eines Systems in Bezug auf mehrere sich in einem Puncte \(M\) schneidende Axen sind, wie wir in \Go{or-1.1-s76}{§. 76} gesehen haben, den Theilen der Axen proportional, welche in letzteren von einer gewissen durch \(M\) zu beschreibenden Kugelfläche abgeschnitten werden. Sind daher von drei sich in einem Puncte \(M\) schneidenden und nicht in einer Ebene liegenden Axen \(MA\), \(MB\), \(MC\) die Momente \(\alpha\), \(\beta\), \(\gamma\) gegeben, so lässt sich daraus das Moment \(\delta\) für irgend eine vierte durch \(M\) gehende Axe \(MD\) durch folgende einfache Construction finden:

\emph{Man nehme in den Axen \(MA\), \(MB\), \(MC\) die Abschnitte \(Ma\), \(Mb\), \(Mc\) proportional mit \(\alpha\), \(\beta\), \(\gamma\) und beschreibe durch die vier Puncte \(M\), \(a\), \(b\), \(c\) eine Kugelfläche. Schneidet nun diese die Axe \(MD\) in \(d\), so wird \(Md\) dem gesuchten \(\delta\) proportional sein.}

Ebenso lässt sich aus den Momenten \(Ma\), \(Mb\) zweier sich schneidenden Axen \(MA\), \(MB\) das Moment \(Md\) für jede dritte durch \(M\) gehende und mit ersteren beiden in einer Ebene liegende Axe \(MD\) finden, indem man durch \(M\), \(a\), \(b\) einen Kreis beschreibt, welcher \(MD\) in \(d\) schneiden wird.

\SecKey{1.1-s90}§. 90. Schneiden sich die drei Axen, deren Momente gegeben sind, unter rechten Winkeln, so lässt sich die Aufgabe sehr einfach durch Rechnung lösen. --- Sei unter allen durch \(M\) gehenden Axen \(MS\) die Axe des grössten Moments, und daher, wenn diese von der Kugelfläche in \(s\) geschnitten wird, \(Ms\) ein Durchmesser der Kugel. Alsdann ist
\NFolio{MB3}{129}\[Ma=Ms.\cos SMA,\]
oder, wenn wir das grösste Moment gleich \(\sigma\) setzen und uns eine zweite Kugel denken, die um \(M\) als Mittelpunct mit der gemeinschaftlichen Länge der Axen als Halbmesser beschrieben ist, und auf deren Oberfläche daher die Puncte \(S\), \(A\), \(B\), \(C\), \(D\) liegen:
\[a\Sic{26}=\sigma\cos AS,\]
und ebenso
\[\beta=\sigma\cos BS,\quad \gamma=\sigma\cos CS,\quad \delta=\sigma\cos DS.\]

Schneiden sich nun, wie angenommen worden, die drei Axen \(MA\), \(MB\), \(MC\) unter rechten Winkeln, und sind daher die Seiten und Winkel des sphärischen Dreiecks insgesammt gleich \(90^{\circ}\), so hat man:
\[\cos DS=\cos AD\cos AS+\cos BD\cos BS+\cos CD\cos CS.\]
Hierin für \(\cos DS\), \(\cos AS\), \(\ldots\) die ihnen nach vorigen Formeln proportionalen Werthe \(\delta\), \(\alpha\), \(\ldots\) substituirt, erhält man:
\[\delta=\alpha\cos AD+\beta\cos BD+\gamma\cos CD.\tag{A}\]

\emph{Aus den Momenten für drei sich unter rechten Winkeln in einem Puncte schneidenden Axen findet sich demnach das Moment für jede vierte durch denselben Punct gehende Axe, wenn man erstere drei Momente resp. mit den Cosinus der Winkel multiplicirt, welche von den Axen dieser Momente mit der Axe des vierten gebildet werden, und diese Producte addirt.}

Uebrigens ist unter derselben Voraussetzung, dass \(BC=CA=AB=90^{\circ}\):
\[\cos AS^{2}+\cos BS^{2}+\cos CS^{2}=1\]
und daher
\[\alpha^{2}+\beta^{2}+\gamma^{2}=\sigma^{2},\]
\[\cos AS=\frac{\alpha}{\sqrt{\alpha^{2}+\beta^{2}+\gamma^{2}}},\quad \cos BS=\text{ u. s. w.},\]
Formeln, mittelst deren man aus den Momenten für drei sich rechtwinklig in einem Puncte schneidende Axen, von der durch denselben Punct gehenden Axe, welche das grösste Moment hat, dieses Moment selbst und die Lage der Axe finden kann.

\SecKey{1.1-s91}§. 91. Die in \Go{or-1.1-s90}{§. 90} erhaltene Relation zwischen vier Momenten, von deren vier Axen sich drei unter rechten Winkeln treffen, ist zuerst von \Sp{Euler} gegeben worden\Fn{Nova Acta Petropolitana, tom. VII, vom Jahre 1793.}. Es ist aber nicht schwer, eine \NFolio{MB3}{130}eben so einfache Formel für den allgemeineren Fall herzuleiten, wenn die vier Axen willkürliche Winkel mit einander machen.

1) Von einer durch die Gerade \(PQ\) vorgestellten Kraft ist das Moment in Bezug auf die Axe \(A_1B_1\) die Pyramide \(A_1B_1PQ\) (\Go{or-1.1-s59}{§. 59}, Zus.). Seien nun \(A\) und \(B\) zwei beliebige andere Puncte in \(A_1B_1\), so verhalten sich die Pyramiden \(A_1B_1PQ:ABPQ\) wie die Dreiecke \(A_1B_1P:ABP\), und diese wie die Geraden \(A_1B_1:AB\); und es ist daher, wenn wir die Axenlänge \(A_1B_1\) zur Einheit des Maasses nehmen:
\[ABPQ=AB.A_1B_1PQ,\]
wo die Linie \(AB\) positiv oder negativ zu nehmen ist, jenachdem sie mit der in sie fallenden Axe \(A_1B_1\) einerlei oder entgegengesetzte Richtung hat.

2) Auf gleiche Art ist, wenn wir noch andere Kräfte \(P'Q'\), \(P''Q''\), \(\ldots\) auf die Axe \(A_1B_1\) beziehen:
\[ABP'Q'=AB.A_1B_1P'Q',\]
u. s. w. Addiren wir alle diese Gleichungen, so kommt mit Anwendung des Summationszeichens \(\sum\), und wenn wir das Moment des von den Kräften \(PQ\), \(P'Q'\), \(\ldots\) gebildeten Systems in Bezug auf eine Axe, welche in der Geraden \(AB\) liegt, aber nicht \(AB\) selbst, sondern die eben festgesetzte Linieneinheit \(A_1B_1\) zur Länge hat, mit \([AB]\) bezeichnen:
\[\sum ABPQ=AB.\sum A_1B_1PQ=AB.[AB].\]

3) Seien \(MA_1\), \(MB_1\), \(MC_1\), \(MD_1\) vier sich in einem Puncte \(M\) schneidende Axen, von denen wenigstens die drei ersten nicht in einer Ebene liegen. Man nehme in \(MD_1\) beliebig einen Punct \(D\) und construire um \(MD\) als Diagonale ein Parallelepipedum, dessen in \(M\) zusammenstossende Kanten in die Axen \(MA_1\), \(MB_1\), \(MC_1\) fallen. Seien resp. \(A\), \(B\), \(C\) die anderen Endpuncte dieser Kanten, so ist, wenn \(PQ\) wiederum eine Kraft bezeichnet:
\[MDPQ=MAPQ+MBPQ+MCPQ\]
(\Go{or-1.1-s63}{§. 63}, 3), folglich auch bei einem Systeme von mehreren Kräften \(PQ\), \(P'Q'\), u. s. w.:
\[\sum MDPQ=\sum MAPQ+\sum MBPQ+\sum MCPQ,\]
folglich nach 2):
\[MD.[MD]=MA.[MA]+MB.[MB]+MC.[MC].\tag{B}\]

\emph{Wenn demnach für die drei Axen \(MA_1\), \(MB_1\), \(MC_1\) die Momente \([MA]\), \([MB]\), \([MC]\) gegeben sind, und das Moment \([MD]\) für die Axe \(MD_1\) gesucht wird, so construire man das Parallelepipedum \(MABCD\), als wodurch sich die Verhältnisse zwischen \(MA\), \(MB\),} \NFolio{MB3}{131}\emph{\(MC\), \(MD\) ergeben, und man erhält damit nach letzterer Gleichung das gesuchte Moment.}

\SecKey{1.1-s92}§. 92. \Sp{Zusätze}. \emph{a}) Macht man in den Axen \(MA_1\), \(\ldots\), \(MD_1\) die Linien \(Ma\), \(\ldots\), \(Md\) den Momenten der Axen resp. proportional, so liegen \(a\), \(b\), \(c\), \(d\) mit \(M\) in der Oberfläche einer Kugel (\Go{or-1.1-s76}{§. 76}), und man bekommt damit den geometrischen Satz:

\emph{Hat man eine Kugel und ein Parallelepipedum, dessen eine Ecke \(M\) in der Fläche der ersteren liegt, und sind \(a\), \(b\), \(c\), \(d\) die Puncte, in denen die Kugelfläche resp. von den in \(M\) zusammenstossenden Kanten \(MA\), \(MB\), \(MC\) und der Diagonale \(MD\) des Parallelepipedums geschnitten wird, so ist:}
\[MD.Md=MA.Ma+MB.Mb+MC.Mc.\]

\emph{b}) Schneiden sich die drei Axen \(MA_1\), \(MB_1\), \(MC_1\) unter rechten Winkeln, so besteht die Proportion
\[MA:MB:MC:MD=\cos A_1MD_1:\cos B_1MD_1:\cos C_1MD_1:1,\]
und man kommt durch Substitution dieser Verhältnisswerthe in die allgemeine Gleichung (\emph{B}) auf die specielle Gleichung (\emph{A}) in \Go{or-1.1-s90}{§. 90} wieder zurück.

\SecKey{1.1-s93}§. 93. So sehr auch die Gleichung (\emph{B}) die Euler'sche (\emph{A}) an Allgemeinheit übertrifft, so ist sie doch nur als ein specieller Fall einer weit allgemeineren Relation anzusehen, die sich auf ganz ähnliche Art wie (\emph{B}) entwickeln lässt.

Man habe, wie vorhin, ein beliebiges System von Kräften \(PQ\), \(P'Q'\), \(P''Q''\), \(\ldots\), welches \(S\) heisse. Seien ferner \(AA'\), \(BB'\), \(CC'\), \(\ldots\) die Kräfte eines zweiten Systems \(T\), welche einander das Gleichgewicht halten. Alsdann ist wegen dieses Gleichgewichts von \(T\), wenn man \(T\) nach und nach auf alle Kräfte \(PQ\), \(P'Q'\), \(\ldots\) des Systems \(S\), als auf Axen, bezieht (\Go{or-1.1-s58}{§. 58}):
\[\begin{aligned}AA'PQ&+BB'PQ&&+CC'PQ&&+\ldots=0\\AA'P'Q'&+BB'P'Q'&&+CC'P'Q'&&+\ldots=0\end{aligned}\]
u. s. w.; und wenn man alle diese Gleichungen summirt:
\[\sum AA'PQ+\sum BB'PQ+\sum CC'PQ+\ldots=0;\]
folglich nach \Go{or-1.1-s91}{§. 91}, 2:
\[AA'.[AA']+BB'.[BB']+CC'.[CC']+\ldots=0,\]
wo \([AA']\), \([BB']\), \([CC']\), \(\ldots\) die Momente des Systems \(S\) für Axen bezeichnen, welche an Länge einander gleich sind und resp. in den Geraden \(AA'\), \(BB'\), \(CC'\), \(\ldots\) liegen, und wo man, wie schon erinnert, \NFolio{MB3}{132}die Coëfficienten \(AA'\), \(BB'\), \(CC'\), \(\ldots\) dieser Momente positiv oder negativ zu nehmen hat, jenachdem die Richtungen dieser Linien mit denen der in sie fallenden Axen übereinstimmen, oder nicht.

\emph{Bezieht man demnach ein System \(S\) von Kräften auf mehrere (einander gleiche) Axen, und kann man nach der Richtung einer jeden dieser Axen eine Kraft wirken lassen von der Grösse, dass alle diese neuen Kräfte einander das Gleichgewicht halten, so ist die Summe der Momente von \(S\), jedes Moment vorher mit einem Coëfficienten multiplicirt, welcher der, der Axe des Moments zugehörigen Kraft proportional ist, gleich Null.}

Auf gleiche Art findet sich, wenn \(AA'\) die Resultante von \(BB'\), \(CC'\), \(\ldots\) ist:
\[AA'.[AA']=BB'.[BB']+CC'.[CC']+\ldots\]

Auch fliesst dieses schon aus der vorhergehenden Formel. Denn alsdann sind \(A'A\), \(BB'\), \(CC'\), \(\ldots\) mit einander im Gleichgewichte und daher
\[A'A.[A'A]+BB'.[BB']+CC'.[CC']\Sic{27}\ldots=0.\]

Es ist aber \(A'A=-AA'\) und \([A'A]=[AA']\), indem der eine Ausdruck, so gut wie der andere, das Moment des Systems \(S\) in Bezug auf eine Axe vorstellt, welche in der durch die zwei Puncte \(A\) und \(A'\) gezogenen Geraden enthalten ist; folglich u. s. w.

\SecKey{1.1-s94}§. 94. \Sp{Beispiele}. 1) Hat man vier sich in einem Puncte schneidende Axen, so kann man immer ein Parallelepipedum construiren, von welchem drei in dem Puncte zusammenstossende Kanten und die durch denselben Punct gehende Diagonale in die vier Axen zu liegen kommen. Von vier Kräften aber, welche ihrer Grösse und Richtung nach durch diese drei Kanten und die Diagonale vorgestellt werden, ist die Kraft in der Diagonale die Resultante der drei anderen. Hiermit das vorige Theorem in Verbindung gebracht, kommen wir auf den Satz in \Go{or-1.1-s91}{§. 91} zurück, der daher von dem vorigen nur ein besonderer Fall ist.

2) Ist \(ABCD\) ein Parallelogramm, so sind die Kräfte \(AB\) und \(AD\) mit den Kräften \(BC\) und \(DC\) gleichwirkend, und daher:
\[AB.[AB]+AD.[AD]=BC.[BC]+DC.[DC].\]

3) Construirt man zu einem ebenen Vierecke \(ABCD\) (vergl. \Go{or-fig-MB3_046.13}{Fig. 13} auf p. 46) ein zweites \(abcd\), dessen Seiten \(ab\), \(bc\), \(\ldots\) mit den gleichnamigen \(AB\), \(BC\), \(\ldots\) des ersteren, und dessen Diagonalen \(ac\), \(bd\) mit den ungleichnamigen \(BD\), \(AC\) des ersteren parallel sind, so sind vier Kräfte, welche in den vier Seiten des einen Vierecks wirken, \NFolio{MB3}{133}und deren Intensitäten sich wie die entsprechenden Seiten des anderen verhalten, im Gleichgewichte (\Go{or-1.1-s29}{§. 29}); folglich:
\[ab.[AB]+bc.[BC]+cd.[CD]+da.[DA]=0,\]
so wie
\[AB.[ab]+BC.[bc]+CD.[cd]+DA.[da]=0,\]
zwei Gleichungen, deren jede die Relation zwischen den Momenten für irgend vier in einer Ebene gelegene Axen darstellt.

\SecKey{1.1-s95}§. 95. \Sp{Folgerungen}. \emph{a}) Ist in dem zweiten Beispiele des \Go{or-1.1-s94}{§. 94} \(D\) der Nullpunct der Ebene des Parallelogramms \(ABCD\), so ist \([AD]=0\), \([DC]=0\), und die Formel wird:
\[AB.[AB]=BC.[BC];\]
folglich verhalten sich die Momente \([AB]\) und \([BC]\) wie \(BC\) und \(AB\), d. i. wie die Abstände der Linien \(AB\) und \(BC\) von \(D\); also:

\emph{Von je zwei in einer Ebene liegenden Axen sind die Momente den Abständen der Axen vom Nullpuncte der Ebene proportional, so dass, wenn man um den Nullpunct als Mittelpunct Kreise in der Ebene beschreibt, alle Axen, welche einen und denselben Kreis berühren, gleiche Momente haben, und dass für Axen, welche Tangenten verschiedener Kreise sind, die Momente sich wie die Halbmesser der Kreise verhalten.}

\emph{b}) Sind daher \(AA'\), \(BB'\) (vergl. \Go{or-fig-MB3_133.28}{Fig. 28}) zwei parallele Axen, und trägt man auf sie Längen \(Aa\), \(Bb\), welche den Momenten für diese Axen proportional sind, so muss in der Geraden \(DD'\), welche durch den Schneidepunct \(D\) der Geraden \(AB\) und \(ab\) parallel mit den Axen gezogen wird, der Nullpunct der Ebene der Axen liegen. Denn die Abstände der \(AA'\) und \(BB'\) von irgend einem Puncte dieser, und nur dieser Geraden \(DD'\) verhalten sich wie \(Aa\) und \(Bb\). In Bezug auf \(DD'\), als Axe, ist daher das Moment Null, und für je zwei mit \(DD'\) parallele und in einer Ebene gelegene Axen sind die Momente den Abständen der Axen von \(DD'\) proportional. Für eine dritte mit \(AA'\) und \(BB'\) parallele und mit ihnen in derselben Ebene liegende Axe \(CC'\), die von \(AB\) in \(C\) und von \(ab\) in \(c\) geschnitten wird, ist folglich das Moment proportional mit \(Cc\).

\Figs{\OneFig{MB3_133.28}{28}}
\emph{c}) Auf ähnliche Art, wie hiernach aus den Momenten für zwei parallele Axen das Moment für jede dritte mit ihnen parallele und \NFolio{MB3}{134}in derselben Ebene enthaltene Axe gefunden werden kann, lässt sich auch aus den Momenten \(Aa\), \(Bb\), \(Cc\) (vergl. \Go{or-fig-MB3_134.29}{Fig. 29}) für drei parallele und nicht in einer Ebene liegende Axen das Moment für jede vierte mit ihnen parallele Axe \(p\) überhaupt bestimmen. --- Eine durch \(Aa\) und \(Bb\) gelegte Ebene und eine durch \(Cc\) und \(p\) gelegte mögen sich in der Geraden \(q\) schneiden, die mit den vier Axen \(Aa\), \(Bb\), \(Cc\), \(p\) parallel sein wird. Sind daher \(F\) und \(f\) die Durchschnitte von \(q\) mit \(AB\) und \(ab\), so ist \(Ff\) das Moment für \(q\), und ebenso, wenn \(p\) von \(CF\) und \(cf\) resp. in \(G\) und \(g\) getroffen wird, \(Gg\) das Moment für \(p\). Es liegt aber \(G\) mit \(A\), \(B\), \(C\), und \(g\) mit \(a\), \(b\), \(c\) in einer Ebene, welches folgende noch kürzere Regel gibt: Man lege durch \(A\), \(B\), \(C\) eine Ebene und eine zweite durch \(a\), \(b\), \(c\), und wenn diese Ebenen die vierte Axe \(p\) resp. in \(G\) und \(g\) schneiden, so ist \(Gg\) das für \(p\) gesuchte Moment.

\Figs{\OneFig{MB3_134.29}{29}}
Sind daher von drei parallelen aber nicht in einer Ebene liegenden Axen die Momente einander gleich, so ist auch das Moment jeder vierten mit ihnen parallelen Axe von derselben Grösse, indem dann jene zwei Ebenen eine parallele Lage haben. Sind aber die drei Momente ungleich, so schneiden sich die zwei Ebenen, und wenn man durch ihre Durchschnittslinie eine Ebene \(\alpha\) parallel mit den Axen \(Aa\), \(\ldots\) legt, so ist von jeder mit \(Aa\), \(\ldots\) parallelen Axe das Moment dem Abstande der Axe von \(\alpha\) proportional. Alle Axen, die parallel mit \(Aa\), \(\ldots\) und in einer und derselben mit \(\alpha\) parallelen Ebene enthalten sind, haben daher einander gleiche Momente. Jede in \(\alpha\) selbst fallende und mit \(Aa\), \(\ldots\) parallele Axe hat ein Moment gleich Null. Der Nullpunct der Ebene \(\alpha\) ist daher unendlich entfernt und liegt nach der durch die Parallelen \(Aa\), \(\ldots\) bestimmten Richtung. Die Ebene \(\alpha\) ist folglich mit der Hauptlinie des Systems parallel (\Go{or-1.1-s87}{§. 87}, 10).

\SecKey{1.1-s96}§. 96. \Sp{Zusatz}. Aus dem Satze des \Go{or-1.1-s95}{§. 95}, dass die Momente für Axen, die in einer Ebene liegen, sich wie die Abstände der Axen vom Nullpuncte der Ebene verhalten, fliesst eine leichte Methode, \emph{um aus den Momenten dreier Axen in einer Ebene, die nicht alle drei mit einander parallel sind oder sich in einem Puncte schneiden, den Nullpunct der Ebene und damit das Moment für jede vierte Axe der Ebene zu finden.} Sei \(ABC\) (vergl. \Go{or-fig-MB3_135.30}{Fig. 30}) das von den Richtungen \NFolio{MB3}{135}der drei Axen gebildete Dreieck, (von welchem die eine Ecke auch unendlich entfernt sein kann,) und die Momente dieser nach \(BC\), \(CA\), \(AB\) gerichteten Axen seien \(f\), \(g\), \(h\). Man construire ein zweites Dreieck \(A'B'C'\), dessen Seiten \(B'C'\), \(\ldots\) mit den gleichnamigen \(BC\), \(\ldots\) des ersteren parallel laufen und von \(BC\), \(\ldots\) sich in Abständen befinden, die den Momenten \(f\), \(g\), \(h\) proportional sind. Da hiernach die Abstände des Punctes \(A'\) von \(CA\) und \(AB\) sich wie \(g\) zu \(h\) verhalten, und in demselben Verhältnisse die Abstände jedes anderen Punctes der Linie \(AA'\), und nur dieser, von \(CA\) und \(AB\) sind, so muss jenem Satze zufolge der Nullpunct der Ebene in \(AA'\), und aus ähnlichem Grunde auch in \(BB'\) und \(CC'\), liegen. Die drei Geraden \(AA'\), \(BB'\), \(CC'\) schneiden sich daher in einem Puncte \(N\), im Nullpuncte der Ebene, und das Moment für jede vierte Axe der Ebene verhält sich z. B. zu \(f\), wie der Abstand der vierten Axe von \(N\) zum Abstande der Axe \(BC\) von \(N\).

\Figs{\OneFig{MB3_135.30}{30}}
Beiläufig folgt hieraus der auch sonst schon bekannte geometrische Satz, dass bei zwei ähnlichen und ähnlich liegenden Dreiecken die drei Geraden, welche die sich entsprechenden Ecken verbinden, sich in einem Puncte schneiden.

Die Aufgabe, aus den Momenten dreier in einer Ebene liegenden Axen das Moment für irgend eine vierte Axe der Ebene zu finden, kann auch mittelst einer der beiden Formeln in \Go{or-1.1-s94}{§. 94}, 3 gelöst werden, wie von selbst einleuchtet.

Noch eine Lösung der Aufgabe geht aus der in \Go{or-1.1-s89}{§. 89}, zu Ende bemerkten Construction hervor. Liegen nämlich die Axen, deren Momente gegeben sind, in den Seiten des Dreiecks \(ABC\), und ist \(D\) ein beliebiger Punct der vierten Axe, so erhält man mittelst jener Construction aus den Momenten der Axen in \(AB\) und \(AC\) das Moment der Axe in \(AD\), aus den Momenten der Axen in \(AC\) und \(BC\) das Moment der Axe in \(CD\), und aus den Momenten der Axen in \(AD\) und \(CD\) das Moment der vierten Axe selbst. --- Hiermit \NFolio{MB3}{136}ergeben sich zugleich einige geometrische Sätze, bei deren Entwickelung ich mich aber nicht aufhalten will.

\SecKey{1.1-s97}§. 97. Die im Vorhergehenden erhaltenen Relationen zwischen den Momenten eines Systems in Bezug auf mehrere Axen fanden nur dann statt, wenn Kräfte bestimmt werden konnten, welche, nach den Axen wirkend, einander das Gleichgewicht hielten. Die Relationen selbst waren von \Sp{linearer} Form, und jene Kräfte traten darin als Coëfficienten der Momente auf. Es entsteht nun die Frage, ob nicht auch dann, wenn ein solches Gleichgewicht nicht möglich ist, Relationen, wenn auch von \Sp{anderer, als linearer} Form, zwischen den Momenten sich angeben lassen.

Um dieses zu untersuchen, wollen wir mehrere Axen in solcher Anzahl \(n\), und in solcher Lage gegen einander voraussetzen, dass zwischen den auf sie bezogenen Momenten irgend eines Systems von Kräften stets eine Gleichung, und nur eine, stattfindet. Für ein System \(S\) seien diese \(n\) Momente gleich \(M\), \(M'\), \(M''\), \(\ldots\); für ein beliebiges andere \(S'\) seien sie gleich \(M+N\), \(M'+N'\), \(M''+N''\), \(\ldots\). Nach der Natur der Momente werden alsdann für ein drittes System, welches aus den Kräften von \(S'\) und den direct entgegengesetzten von \(S\) besteht, die Momente in Bezug auf dieselben \(n\) Axen, gleich \(N\), \(N'\), \(N''\), \(\ldots\) sein. Besteht daher die gesuchte Gleichung das einemal zwischen \(M\), \(M'\), \(\ldots\) und das anderemal zwischen \(M+N\), \(M'+N'\), \(\ldots\), so muss sie auch bestehen zwischen \(N\), \(N'\), \(\ldots\), d. i. wenn man für \(M\), \(M'\), \(\ldots\) die Incremente setzt, welche diese Grössen der Gleichung zufolge haben können. Wie die Analysis lehrt, ist dieses aber nur dann möglich, wenn die Gleichung von der linearen Form
\[pM+p'M'+p''M''+\ldots=0\]
ist, wo \(p\), \(p'\), \(p''\), \(\ldots\) Zahlen vorstellen, die von einem Systeme \(S\) zum anderen in constanten Verhältnissen zu einander stehen\Fn{In der That, sind z. B. drei Veränderliche \(x\), \(y\), \(z\) durch eine Gleichung \(z=f(x, y)\) mit einander verbunden, so ist die allgemeine Gleichung zwischen ihren Incrementen \(\Delta x\), \(\Delta y\), \(\Delta z\): \[\Delta z=p\Delta x+q\Delta y+\frac{1}{2}r\Delta x^{2}+s\Delta x\Delta y+\frac{1}{2}t\Delta y^{2}+\ldots,\] wo \(p\), \(q\), \(r\), \(s\), \(t\), \(\ldots\) die aus der Gleichung \(z=f(x, y)\) zu bestimmenden Differentialquotienten \[\frac{dz}{dx}, \frac{dz}{dy}, \frac{d^{2}z}{dx^{2}}, \frac{d^{2}z}{dxdy}, \frac{d^{2}z}{dy^{2}}, \ldots\] bezeichnen. Soll nun zwischen den Incrementen dieselbe Gleichung, wie zwischen \(x\), \(y\), \(z\), stattfinden, soll also \(\Delta z\) bloss von \(\Delta x\) und \(\Delta y\), nicht aber von \(x\) und \(y\) abhängen, so müssen auch in jener allgemeinen Gleichung der Incremente die Coëfficienten \(p\), \(q\), \(r\), \(s\), \(t\), \(\ldots\) unabhängig von \(x\) und \(y\), folglich constant sein. Sind aber \(p\) und \(q\) constant, so sind alle folgenden \(r\), \(s\), \(t\), \(\ldots\) Null. Hiernach ist die Gleichung zwischen den Incrementen: \[\Delta z=p\Delta x+q\Delta y,\] und damit die Gleichung zwischen \(x\), \(y\), \(z\) selbst: \[z=px+qy,\] wo \(p\) und \(q\) constant sind.}.

\NFolio{MB3}{137}Um diese constanten Verhältnisse zu bestimmen, setze man, das System \(S\) bestehe aus einer einzigen Kraft. Alsdann sind \(M\), \(M'\), \(\ldots\) die (sechsfachen) Pyramiden, welche diese eine Kraft \(S\) zur gemeinschaftlichen Kante und die der Längeneinheit gleichen \(n\) Axen zu gegenüberstehenden Kanten haben. Die Producte \(pM\), \(p'M'\), \(\ldots\) sind folglich Pyramiden, die man erhält, wenn man in den vorigen die mit den Axen zusammenfallenden Kanten resp. gleich \(p\), \(p'\), \(\ldots\), statt gleich 1, nimmt; folglich auch die Momente\Sic{28} \(p\), \(p'\), \(\ldots\), welche in den \(n\) Axen wirken, in Bezug auf eine in der Richtung von \(S\) liegende Axe. Da nun die Summe dieser Momente für jede Lage von \(S\) Null sein soll, so müssen die Kräfte \(p\), \(p'\), \(\ldots\) einander das Gleichgewicht halten.

\emph{Sind demnach mehrere Axen in solcher Anzahl \(n\) und in solcher Lage gegen einander vorhanden, dass die Momente \(M\), \(M'\), \(\ldots\) \(M^{(n-2)}\) für \(n-1\) derselben nach der Beschaffenheit des Systems, welches auf sie bezogen wird, alle möglichen Werthe haben können, das Moment \(M^{(n-1)}\) für die \(n^{\text{te}}\) Axe aber durch jene \(n-1\) Momente bestimmt wird, so ist die deshalb zwischen den \(n\) Momenten stattfindende Gleichung von der linearen Form:}
\[pM+p'M'+\ldots+p^{(n-1)}M^{(n-1)}=0,\]
\emph{und Kräfte, welche die Richtungen der \(n\) Axen haben und sich wie die Coëfficienten \(p\), \(p'\), \(\ldots\) \(p^{(n-1)}\) verhalten, sind mit einander im Gleichgewichte.}

Sind folglich --- so können wir hieraus noch schliessen --- die Momente für irgend \(n-1\) Axen von einander unabhängig, und lassen sich für die \(n-1\) Axen und eine \(n^{\text{te}}\) keine Kräfte angeben, welche, nach ihnen wirkend, einander das Gleichgewicht halten, so ist auch das Moment für die \(n^{\text{te}}\) Axe von den Momenten für die \(n-1\) ersteren unabhängig.

Dieselbe Folgerung gilt aber auch dann noch, wenn die Momente für die \(n-1\) ersteren Axen, oder für einige derselben, von einander abhängig sind, so dass zwischen ihnen eine oder auch etliche Gleichungen \((\alpha)\) stattfinden. Denn gäbe es eine Gleichung \((\beta)\) zwischen dem \(n^{\text{ten}}\) Momente und den übrigen, so könnte man \NFolio{MB3}{138}aus \((\beta)\) mittelst der Gleichungen \((\alpha)\) so viel der \(n-1\) ersteren Momente eliminiren, dass in \((\beta)\) ausser dem \(n^{\text{ten}}\) Momente nur solche zurückblieben, welche von einander unabhängig wären, und es müssten dann Kräfte, nach den Axen dieser Momente wirkend, mit der Kraft in der \(n^{\text{ten}}\) Axe im Gleichgewichte sein können, welches gegen die Voraussetzung streitet; überhaupt also:

\emph{Jenachdem sich für die Richtungen gegebener Axen Kräfte, die im Gleichgewichte mit einander sind, angeben lassen, oder nicht, findet auch zwischen den Momenten eines Systems in Bezug auf diese Axen Abhängigkeit, oder keine, statt.}

\SecKey{1.1-s98}§. 98. Nach den Ergebnissen des \Go{or-1.1-s97}{§. 97} ist die Untersuchung über die gegenseitige Abhängigkeit zwischen den Momenten eines Systems in Bezug auf gegebene Axen in jedem Falle auf die Beantwortung der Frage zurückgebracht: \emph{Welches muss die gegenseitige Lage einer gegebenen Anzahl gerader Linien sein, wenn Kräfte sollen gefunden werden können, welche, nach diesen Linien wirkend, einander das Gleichgewicht halten?}

Wir gehen, um diese schon an sich nicht uninteressante Frage zu beantworten, von den sechs allgemeinen Bedingungen des Gleichgewichts aus:
\[\left\{\begin{aligned}&A=0,&\quad &B=0,&\quad &C=0,\\&L=0,&\quad &M=0,&\quad &N=0,\end{aligned}\right.\tag{a}\]
wo, wenn \(P\), \(P'\), \(\ldots\) die Kräfte des Systems und \(\varphi\), \(\chi\), \(\psi\); \(\varphi'\), \(\chi'\), \(\psi'\); \(\ldots\) die Winkel bezeichnen, welche die Richtungen von \(P\); \(P'\); \(\ldots\) mit den drei Axen eines rechtwinkligen Coordinatensystems machen, und wenn \((x, y, z)\), \((x', y', z')\), \(\ldots\) beliebige in den Richtungen von \(P\), \(P'\), \(\ldots\) genommene Puncte sind:
\[\begin{gathered}A=\sum P\cos\varphi,\quad B=\sum P\cos\chi,\quad C=\sum P\cos\psi,\\L=\sum P(y\cos\psi-z\cos\chi),\quad M=\sum P(z\cos\varphi-x\cos\psi),\\N=\sum P(x\cos\chi-y\cos\varphi).\end{gathered}\]

Aus dem Früheren wissen wir, dass zwischen zwei Kräften nur dann Gleichgewicht herrschen kann, wenn ihre Richtungen in eine und dieselbe Gerade fallen (\Go{or-1.1-s4}{§. 4}, I), und zwischen drei Kräften nur dann, wenn ihre Richtungen in einer und derselben Ebene liegen (vergl. \Go{or-1.1-s85}{§. 85}, 1) und sich darin entweder in einem Puncte schneiden oder einander parallel sind. Dasselbe muss sich auch aus den Gleichungen (\emph{a}) folgern lassen. Doch wollen wir uns bei den hierzu nöthigen Rechnungen nicht aufhalten, sondern sogleich zu dem Falle übergehen, wenn

1) das System aus vier Kräften besteht. Eliminirt man diese vier \NFolio{MB3}{139}Kräfte aus den Gleichungen (\emph{a}), so bleiben, weil in (\emph{a}) nur die gegenseitigen Verhältnisse der Kräfte vorkommen, drei Gleichungen, sie mögen (\emph{b}) heissen, --- zwischen den die Richtungen der vier Kräfte bestimmenden Grössen \(x\), \(y\), \(z\), \(\varphi\), \(\chi\), \(\psi\), \(x'\), \(\ldots\) \(\psi'''\) zurück. Diese Gleichungen (\emph{b}) geben daher für die gegenseitige Lage der vier Richtungen die Bedingungen an, unter denen es möglich ist, dass vier nach diesen Richtungen wirkende Kräfte sich das Gleichgewicht halten können.

Nun wird die Lage einer geraden Linie im Raume im Allgemeinen durch vier Constanten bestimmt, z. B. die Richtung der Kraft \(P\) durch die zwei Coordinaten \(x\), \(y\) ihres Durchschnitts mit der Ebene der \(x\), \(y\), und durch die zwei Winkel \(\varphi\) und \(\chi\), welche \(P\) mit den Axen der \(x\) und \(y\) macht. Die Lage einer Geraden ist daher als bestimmt anzusehen, wenn zwischen diesen vier Constanten vier Gleichungen gegeben sind. Zu einer solchen Gleichung führt unter anderen die Bedingung, dass die Gerade eine andere gegebene Linie schneiden soll; zu zwei solchen Gleichungen die Bedingung, dass die Gerade durch einen gegebenen Punct gehen, oder in einer gegebenen Ebene liegen soll.

Bezeichnen wir daher die Richtungen der vier Kräfte mit \(a\), \(b\), \(c\), \(d\) und nehmen \(a\), \(b\), \(c\) als willkürlich gegeben an, so haben wir für die Bestimmung der vier Constanten von \(d\) die drei Gleichungen (\emph{b}), und wir können daher nach Willkür noch eine vierte Gleichung hinzusetzen, welche z. B. die Bedingung ausdrückt, dass \(d\) eine gegebene Gerade \(l\) schneiden soll. Dies führt zu der bestimmten Aufgabe:

\emph{Zu drei gegebenen Richtungen \(a\), \(b\), \(c\) eine vierte \(d\) zu finden, welche eine noch andere gegebene Gerade \(l\) schneidet, dergestalt, dass sich vier Kräfte angeben lassen, welche, nach diesen vier Richtungen wirkend, im Gleichgewichte sind.}

2) Bestehe das System aus fünf Kräften. Nach Elimination derselben aus den sechs Gleichungen (\emph{a}) erhält man zwei Bedingungsgleichungen (\emph{b}) zwischen ihren Richtungen. Lässt man daher vier dieser Richtungen gegeben sein, so muss die fünfte den zwei Gleichungen (\emph{b}) Genüge leisten, und man kann daher zur vollständigen Bestimmung der vier Constanten der fünften Richtung noch zwei beliebige andere Gleichungen zwischen diesen Constanten hinzufügen, wodurch z. B. die Bedingung ausgedrückt wird, dass die fünfte Richtung durch einen gegebenen Punct \(M\) gehen, oder in einer gegebenen Ebene \(\mu\) liegen soll. Hieraus fliesst die bestimmte Aufgabe:

\NFolio{MB3}{140}\emph{Zu vier gegebenen Richtungen \(a\), \(b\), \(c\), \(d\) eine fünfte \(e\) zu finden, welche durch einen gegebenen Punct \(M\) geht, oder in einer gegebenen Ebene \(\mu\) enthalten ist, dergestalt, dass sich nach diesen fünf Richtungen wirkende Kräfte angeben lassen, welche sich das Gleichgewicht halten.}

3) Hat man ein System von sechs Kräften, so geht nach Elimination derselben aus (\emph{a}) eine einzige Gleichung (\emph{b}) zwischen den Richtungen hervor. Hier können also fünf Richtungen beliebig gegeben sein und für die sechste drei Bedingungen nach Willkür genommen werden, z. B. dass die sechste drei gegebene Gerade, oder einen gegebenen Punct und eine gegebene Gerade treffen soll. Man hat daher die Aufgabe:

\emph{Zu fünf gegebenen Richtungen \(a\), \(b\), \(c\), \(d\), \(e\) eine sechste \(f\) zu finden, welche in einer gegebenen Ebene \(\mu\) liegt und darin einen gegebenen Punct \(M\) trifft, dergestalt, dass sich nach diesen sechs Richtungen wirkende Kräfte angeben lassen, welche sich das Gleichgewicht halten.}

4) Ist das System aus sieben Kräften zusammengesetzt, so lassen sich aus (\emph{a}) je fünf derselben eliminiren, und man bekommt damit das Verhältniss je zweier Kräfte zu einander, ausgedrückt durch die Grössen, welche die Richtungen der sieben Kräfte bestimmen.

\emph{Sind daher sieben Richtungen gegeben, so ist es im Allgemeinen immer möglich, Kräfte zu finden, welche, nach diesen Richtungen wirkend, einander das Gleichgewicht halten. Die Intensität einer dieser Kräfte kann nach Willkür bestimmt werden.}

Aehnlicherweise erhellt, dass im Allgemeinen für acht, neun etc. gegebene Richtungen sich Kräfte im Gleichgewichte finden lassen, und dass von diesen Kräften resp. zwei, drei, etc. ihrer Intensität nach willkürlich genommen werden können.

\SecKey{1.1-s99}§. 99. \Sp{Zusätze}. \emph{a}) Von den drei in \Go{or-1.1-s98}{§. 98} gestellten Aufgaben lässt sich die erste, ohne die allgemeinen Formeln (\emph{a}) zu Hülfe zu nehmen, auch folgendergestalt durch Construction lösen. Zuerst sieht man leicht, dass jede Gerade \(x\), welche die drei gegebenen Richtungen \(a\), \(b\), \(c\) zugleich schneidet, auch die vierte \(d\) schneiden muss. Denn heissen \(P\), \(Q\), \(R\), \(S\) die nach \(a\), \(b\), \(c\), \(d\) gerichteten Kräfte, so sind in Bezug auf \(x\), als Axe, die Momente von \(P\), \(Q\), \(R\) einzeln Null (\Go{or-1.1-s60}{§. 60}), mithin muss wegen des Gleichgewichtes zwischen \(P\), \(Q\), \(R\), \(S\) auch das Moment von \(S\) für \(x\) Null sein; dieses ist aber nicht anders möglich, als wenn \(x\) der Richtung \(d\) begegnet.

\emph{Halten sich daher vier Kräfte das Gleichgewicht, so trifft jede} \NFolio{MB3}{141}\emph{Gerade, welche die Richtungen dreier der vier Kräfte schneidet, auch die Richtung der vierten.}

Es ist aber bekannt, dass, wenn eine Gerade \(x\) so fortbewegt wird, dass sie drei andere \(a\), \(b\), \(c\) fortwährend schneidet, jede Gerade \(d\), welche drei verschiedenen Lagen \(h\), \(i\), \(k\) der \(x\) begegnet, auch jede vierte Lage der \(x\) trifft, dass folglich die durch die Bewegung der \(x\) erzeugte Fläche, --- \Sp{ein hyperbolisches Hyperboloid}, --- auch entsteht, wenn \(d\) an \(h\), \(i\), \(k\) fortgeführt wird.

Man ziehe demnach drei Gerade \(h\), \(i\), \(k\), deren jede die Richtungen \(a\), \(b\), \(c\) zugleich schneidet, und die Aufgabe ist darauf zurückgebracht: eine Gerade \(d\) so zu legen, dass sie die vier Geraden \(h\), \(i\), \(k\), \(l\) zugleich trifft. Dieses ist aber im Allgemeinen entweder auf doppelte Weise, oder gar nicht möglich, jenachdem nämlich das durch die Bewegung von \(x\) oder \(d\) erzeugte Hyperboloid von der Geraden \(l\) entweder in zwei Puncten, oder gar nicht getroffen wird. Im ersteren Falle führe man die Gerade \(d\) an \(h\), \(i\), \(k\) so weit fort, bis sie durch den einen oder den anderen Schneidepunct geht, und sie wird dann die verlangte Lage haben. Im letzteren Falle aber ist die Lösung der Aufgabe unmöglich.

Nachdem somit die Richtung von \(d\), wo möglich, bestimmt worden, hat es keine Schwierigkeit, die Verhältnisse zwischen den Kräften \(P\), \(Q\), \(R\), \(S\) noch auszumitteln. Man lege die Kräfte parallel mit ihren bekannten Richtungen \(a\), \(b\), \(c\), \(d\) an einen und denselben Punct. Weil dadurch das Gleichgewicht, das zwischen ihnen bestehen soll, nicht gestört wird (\Go{or-1.1-s67}{§. 67}, 2), so muss jetzt die Resultante von \(P\) und \(Q\), welche \(T\) heisse, der Resultante von \(R\) und \(S\) gleich und direct entgegengesetzt sein. Die Richtung von \(T\) ergibt sich hiermit als der Durchschnitt der Ebene, in welcher \(P\) und \(Q\) liegen, mit der Ebene, in welcher \(R\) und \(S\) sind. Nach \Go{or-1.1-s28}{§. 28}, \emph{a} kennt man damit die Verhältnisse zwischen \(P\), \(Q\), \(T\), sowie zwischen \(R\), \(S\), \(-T\), folglich auch die Verhältnisse zwischen \(P\), \(Q\), \(R\), \(S\) selbst.

\emph{b}) Ohne bei der Lösung der zweiten und dritten Aufgabe zu verweilen, will ich über diese Aufgaben nur folgende Bemerkungen hinzufügen.

Da sich bei vier gegebenen Richtungen \(a\), \(b\), \(c\), \(d\) zu jedem Puncte \(M\) eine durch ihn gehende fünfte, sowie zu jeder Ebene \(\mu\) eine in ihr liegende fünfte Richtung finden lässt, so wird durch alle fünften Richtungen, die zu vier gegebenen gefunden werden können, der ganze Raum erfüllt, jedoch so, dass sich im Allgemeinen keine zwei derselben schneiden, oder, was dasselbe ist, keine zwei in einer Ebene liegen, indem, wenn es für einen Punct zwei durch ihn gehende fünfte Richtungen \(e\) und \(e_1\) gäbe, auch jede andere durch \NFolio{MB3}{142}\(M\) gehende und in der Ebene von \(e\) und \(e_1\) liegende Gerade \(f\) eine fünfte Richtung sein könnte. Sind nämlich \(P\), \(Q\), \(R\), \(S\), \(T\) Kräfte, die, nach \(a\), \(b\), \(c\), \(d\), \(e\) gerichtet, sich das Gleichgewicht halten, und sind die nach \(a\), \(b\), \(c\), \(d\), \(e_1\) gerichteten Kräfte \(P_1\), \(Q_1\), \(R_1\), \(S_1\), \(T_1\) ebenfalls im Gleichgewichte, so würden auch die Kräfte \(P+P_1\), \(Q+Q_1\), \(R+R_1\), \(S+S_1\) mit der Resultante der nach \(e\) und \(e_1\) gerichteten Kräfte \(T\) und \(T_1\) im Gleichgewichte sein. Weil es aber sowohl bei den ersteren fünf Kräften \(P\), \(Q\), \(R\), \(S\), \(T\), als bei den fünf letzteren \(P_1\), \(Q_1\), \(R_1\), \(S_1\), \(T_1\), nur auf ihr gegenseitiges Verhältniss ankommt, so würde man das noch willkürliche Verhältniss von \(T\) zu \(T_1\) so bestimmen können, dass die gedachte Resultante irgend eine durch \(M\) gehende und in der Ebene von \(e\) und \(e_1\) liegende Richtung \(f\) hätte. Hiernach aber hätte die Aufgabe, ihrer Natur entgegen, unzählig viele Lösungen.

Haben die vier gegebenen Richtungen eine solche Lage, dass sich zwei Gerade \(m\) und \(n\) angeben lassen, von deren jeder jede der vier Richtungen geschnitten wird, so ist die einem Puncte \(M\) zugehörige fünfte Richtung \(e\) diejenige, welche durch \(M\), die \(m\) und \(n\) zugleich schneidend, gelegt wird. Denn für \(m\) und \(n\), als Axen, ist das Moment jeder der nach \(a\), \(b\), \(c\), \(d\) wirkenden Kräfte Null. Mithin muss auch das Moment der nach \(e\) gerichteten Kraft in Bezug auf \(m\) sowohl, als auf \(n\), Null sein.

\emph{c}) Sind fünf Richtungen \(a\), \(b\), \(c\), \(d\), \(e\) gegeben, so sind alle daraus herzuleitenden sechsten Richtungen \(f\), \(f_1\), \(f_2\), \(\ldots\), welche durch einen und denselben Punct \(M\) gehen, in einer Ebene enthalten. Denn gesetzt, es lägen \(f\), \(f_1\), \(f_2\) nicht in einer Ebene. Da nun drei Kräfte, die nach drei sich in einem Puncte \(M\) schneidenden und nicht in einer Ebene liegenden Richtungen wirken, immer in solchen Verhältnissen zu einander genommen werden können, dass ihre durch \(M\) gehende Resultante irgend eine beliebige Richtung hat, so würde man nach ähnlichen Schlüssen, wie vorhin, von den fünf Richtungen \(a\), \(b\), \(c\), \(d\), \(e\) zu allen durch \(M\) gehenden Richtungen überhaupt, also auch zu allen durch \(M\) gehenden und in der Ebene \(\mu\) enthaltenen Richtungen, nicht bloss zu einer derselben, wie es die dritte Aufgabe fordert, gelangen können. Sind aber die sechsten Richtungen, welche den Punct \(M\) treffen, in einer Ebene \(\nu\) enthalten, so ist die in der Aufgabe geforderte Richtung der Durchschnitt der Ebenen \(\mu\) und \(\nu\).

Auf ähnliche Weise zeigt sich, dass alle aus \(a\), \(b\), \(c\), \(d\), \(e\) herzuleitenden sechsten Richtungen, welche in einer und derselben Ebene \(\mu\) liegen, sich in einem Puncte \(N\) dieser Ebene schneiden müssen, und dass die in der Aufgabe verlangte Richtung die Gerade \(MN\) ist.

\NFolio{MB3}{143}Bei einer solchen Lage der fünf Richtungen endlich, bei welcher sie sämmtlich von einer Geraden \(m\) geschnitten werden, wird jede aus ihnen herzuleitende Richtung von \(m\), als von einer der Axen, für welche das Moment der sechs Kräfte Null ist, gleichfalls getroffen. Die in diesem Falle gesuchte sechste Richtung ist daher die von \(M\) nach dem Durchschnitte von \(\mu\) und \(m\) gezogene Gerade.

\SecKey{1.1-s100}§. 100. Dieselben Bedingungen, die wir somit für die Richtungen von Kräften gefunden haben, wenn die Kräfte sich das Gleichgewicht sollen halten können, müssen nun auch für die Richtungen von Axen stattfinden, wenn zwischen den Momenten irgend eines Systems in Bezug auf diese Axen eine Relation bestehen soll, oder, was dasselbe ist, wenn das Moment für eine dieser Axen aus den Momenten für die übrigen soll hergeleitet werden können. Es findet daher

1) \emph{zwischen den Momenten eines Systems in Bezug auf zwei Axen nur dann eine Relation statt, wenn letztere in einer und derselben Geraden liegen. Die zwei Momente sind dann einander gleich und haben einerlei oder entgegengesetzte Zeichen, jenachdem die Axen einerlei oder entgegengesetzte Richtungen haben.}

2) \emph{Zwischen den Momenten in Bezug auf drei Axen, von denen keine zwei in dieselbe Gerade fallen, gibt es nur dann, und dann immer eine Relation, wenn die drei Axen in einer Ebene liegen und sich darin entweder in einem Puncte schneiden} (\Go{or-1.1-s89}{§. 89}), \emph{oder einander parallel sind} (\Go{or-1.1-s95}{§. 95}, \emph{b}).

3) \emph{Sind die Momente dreier Axen von einander unabhängig, so kann aus ihnen das Moment für jede vierte bestimmt werden, welche gegen die ersteren drei eine solche Lage hat, dass jede Gerade, welche erstere drei schneidet, auch der vierten Axe begegnet.}

Von den Momenten dreier Axen, die in einer Ebene liegen, aber sich nicht in einem Puncte schneiden, ist daher das Moment jeder vierten Axe in der Ebene abhängig (\Go{or-1.1-s96}{§. 96}), und aus den Momenten dreier Axen, die sich in einem Puncte schneiden, aber nicht in einer Ebene liegen, kann das Moment für jede vierte den Punct treffende Axe gefunden werden (\Go{or-1.1-s89}{§. 89} und \Go{or-1.1-s91}{§. 91}). Wenn keine von drei Axen die andere schneidet, so ist von ihren Momenten das Moment jeder vierten abhängig, welche zu den drei ersteren eine hyperboloidische Lage hat (\Go{or-1.1-s99}{§. 99}, \emph{a}).

4) \emph{Bei vier Axen, die rücksichtlich der auf sie bezogenen Momente von einander unabhängig sind, gibt es für jeden Punct eine durch ihn} \NFolio{MB3}{144}\emph{gehende, und für jede Ebene eine in ihr liegende Axe, deren Moment aus den Momenten der vier ersteren bestimmt werden kann} (\Go{or-1.1-s99}{§. 99}, \emph{b}).

Wird jede der vier Axen von denselben zwei Geraden getroffen, so sind von ihnen alle diejenigen, und keine anderen, abhängig, welche gleichfalls von diesen Geraden geschnitten werden.

5) \emph{Bei fünf von einander unabhängigen Axen gibt es für jeden Punct eine durch ihn gehende Ebene, und für jede Ebene einen in ihr liegenden Punct dergestalt, dass aus den Momenten für erstere fünf Axen das Moment für jede durch den Punct gehende und in der Ebene zugleich enthaltene Axe gefunden werden kann} (\Go{or-1.1-s99}{§. 99}, \emph{c}).

Werden die fünf Axen von einer und derselben Geraden gesshnitten\Sic{29}, so sind von ihnen alle diejenigen, und keine anderen, abhängig, welche dieser Geraden ebenfalls begegnen.

6) \emph{Aus den Momenten für sechs von einander unabhängige Axen kann das Moment für jede siebente gefunden werden} (\Go{or-1.1-s98}{§. 98} zu Ende).

\SecKey{1.1-s101}§. 101. \Sp{Zusatz}. Da die Gleichung zwischen den von einander abhängigen Momenten von linearer Form ist und darin kein von den Momenten freies Glied vorkommt (\Go{or-1.1-s97}{§. 97}), so schliessen wir noch, dass wenn von den \(n-1\) Momenten, woraus sich ein \(n^{\text{tes}}\) bestimmen lässt, jedes gleich Null ist, auch das \(n^{\text{te}}\) gleich Null sein muss.

\emph{Sind also die Momente für sechs von einander unabhängige Axen einzeln gleich Null, so ist es auch das Moment jeder siebenten, und es herrscht Gleichgewicht.}

Ebenso, wie bei einem Systeme von Kräften in einer Ebene daraus, dass die Momente des Systems für drei nicht in einer Geraden liegende Puncte der Ebene gleich Null waren, die Nullität des Moments für jeden anderen Punct der Ebene, und somit das Gleichgewicht des Systems, sich folgern liess (\Go{or-1.1-s33}{§. 33}, A*), kann also bei einem System im Raume auf die Nullität aller Momente und somit auf das Gleichgewicht geschlossen werden, wenn man weiss, dass für irgend sechs von einander unabhängige Axen die Momente einzeln gleich Null sind. --- Dasselbe ergibt sich auch aus dem allgemeinen Ausdrucke für das Moment eines Systems im Raume (\Go{or-1.1-s65}{§. 65}):
\[F(L-gC+hB)+G(M-hA+fC)+H(N-fB+gA).\]
Denn schon dadurch, dass man denselben für sechs verschiedene Axen, also für sechs verschiedene Systeme zusammengehöriger Werthe von \(f\), \(g\), \(h\), \(F\), \(G\), \(H\), Null setzt, gelangt man zu den sechs Bedingungen des Gleichgewichts: \(A=0\), \(\ldots\), \(N=0\).

\NFolio{MB3}{145}Wenn ferner in Bezug auf fünf von einander unabhängige Axen die Momente eines nicht im Gleichgewichte befindlichen Systems einzeln gleich Null sind, so sind es auch die Momente aller anderen, von ersteren fünf abhängigen Axen, nicht aber das Moment einer Axe, welche von ihnen unabhängig ist, indem sonst nach dem Vorhergehenden das System im Gleichgewichte wäre, gegen die Voraussetzung. Aus fünf von einander unabhängigen Axen, deren Momente gleich Null sind, lassen sich daher alle übrigen Axen, die ein Moment gleich Null haben, finden. --- Eben so, wie alle durch einen Punct gehenden Axen, deren Momente Null sind, in einer Ebene liegen (\Go{or-1.1-s84}{§. 84}), müssen daher auch alle in einem Puncte zusammentreffenden Axen überhaupt, deren Momente aus den Momenten für fünf von einander unabhängige Axen gefunden werden können, in einer Ebene enthalten sein, u. s. w. (vergl. \Go{or-1.1-s100}{§. 100}).

\SecKey{1.1-s102}§. 102. Die Bedingungen, unter denen sich für vier, fünf oder sechs Richtungen Kräfte finden lassen, die mit einander im Gleichgewichte sind, so wie die Verhältnisse zwischen den sich das Gleichgewicht haltenden Kräften selbst, können ausser den im Obigen angezeigten Verfahrungsweisen, noch auf eine \Sp{andere Art} hergeleitet werden, die sich unmittelbar auf den das Gleichgewicht im Raume betreffenden Hauptsatz (\Go{or-1.1-s58}{§. 58}) gründet und wegen der Einfachheit, mit welcher sie die gesuchten Resultate liefert, eine nähere Anzeige verdient. Es wird hinreichen, wenn ich diese Methode an dem Falle erläutere, wenn das System nur aus vier Kräften besteht.

Seien daher \(P\), \(Q\), \(R\), \(S\) vier Kräfte, zwischen denen Gleichgewicht herrschen soll. Stellt man diese Kräfte durch Linien dar, bezeichnet durch \(x\) irgend eine andere Linie von bestimmter Länge, und drückt durch \(Px\), \(Qx\), \(\ldots\) die Pyramiden aus, welche \(P\) und \(x\), \(Q\) und \(x\), \(\ldots\) zu gegenüberliegenden Kanten haben, so ist jenem Hauptsatze zufolge:
\[Px+Qx+Rx+Sx=0,\tag{1}\]
welches auch die Lage und Länge von \(x\) sein mag.

Man nehme nun in den Richtungen von \(P\), \(Q\), \(R\), \(S\) Abschnitte \(a\), \(b\), \(c\), \(d\) von beliebiger Länge, so ist (\Go{or-1.1-s91}{§. 91}, 1) \(Px=\frac{P}{a}\cdot ax\), \(\ldots\) wo \(ax\) die durch die Geraden \(a\) und \(x\) bestimmte Pyramide vorstellt, und es wird die vorige Gleichung, wenn man noch der Kürze willen
\[\EqKey{or-eq-740-2}\frac{P}{a}=p,\quad \frac{Q}{b}=q,\quad \frac{R}{c}=r,\quad \frac{S}{d}=s\tag{2}\] \NFolio{MB3}{146}setzt:
\[\EqKey{or-eq-740-3}p.ax+q.bx+r.cx+s.dx=0.\tag{3}\]

Man lasse jetzt die noch unbestimmte Gerade \(x\) nach und nach mit \(a\), \(b\), \(c\), \(d\) identisch werden, so erhält man, weil die Pyramiden \(aa\), \(bb\) Null sind, und \(ab=ba\) ist, u. s. w. (\Go{or-1.1-s72}{§. 72} zu Ende):
\[\EqKey{or-eq-741-4}\left\{\begin{aligned}q.ab+r.ac+s.ad&=0,\\p.ab+r.bc+s.bd&=0,\\p.ac+q.bc+s.cd&=0,\\p.ad+q.bd+r.cd&=0,\end{aligned}\right.\tag{4}\]
vier Gleichungen, welche die gesuchten Bedingungen des Gleichgewichtes enthalten müssen.

Eliminirt man \(r\) und \(s\) das einemal aus den drei letzten dieser Gleichungen und das anderemal aus der ersten, dritten und vierten, so kommt:
\[\EqKey{or-eq-742-5}p.(ab.cd-ac.bd-ad.bc)=2q.bc.bd,\tag{5}\]
\[2p.ac.ad=q(ab.cd-ac.bd-ad.bc),\tag{6}\]
und wenn hieraus noch das Verhältniss \(p:q\) eliminirt wird:
\[\EqKey{or-eq-742-7}(ab.cd-ac.bd-ad.bc)^{2}=4ac.bd.ad.bc,\tag{7}\]
welches die Bedingungsgleichung für die gegenseitige Lage der vier Richtungen ist. Nach dem bereits in \Go{or-1.1-s99}{§. 99} Gefundenen kann sie daher nichts anderes, als die \Sp{hyperboloidische} Lage dieser Richtungen ausdrücken. Auch lässt sich dies unter der Voraussetzung, dass es zwei Gerade \(t\) und \(t'\) gibt, deren jede jeder der vier Richtungen zugleich begegnet (ebendas.), folgendergestalt leicht darthun.

Schneide die eine dieser Geraden \(t\) die Richtungen, in denen die Abschnitte \(a\), \(b\), \(c\), \(d\) liegen, resp. in \(A\), \(B\), \(C\), \(D\) (vergl. \Go{or-fig-MB3_146.31}{Fig. 31}), und die andere Gerade \(t'\) resp. in \(A'\), \(B'\), \(C'\), \(D'\). Man nehme ferner die noch unbestimmt gelassenen Abschnitte \(a\), \(b\), \(c\), \(d\) resp. gleich \(AA'\), \(BB'\), \(CC'\), \(DD'\). Hiermit werden die Pyramiden
\[\begin{aligned}ab=AA'BB'&=-ABA'B',\\bc&=-BCB'C',\end{aligned}\]
etc. Nach \Go{or-1.1-s59}{§. 59}, Zusatz ist aber das Sechsfache der Pyramide \(ABA'B'\) gleich
\[AA\Sic{30}.A'B'.u\sin\varphi,\]
wo \(u\) den kürzesten Abstand der beiden Geraden \(AB\) und \(A'B'\), oder \(t\) und \(t'\), von einander, und \(\varphi\) den Winkel von \(t'\) mit \(t\) bezeichnet. \NFolio{MB3}{147}Die Pyramiden \(ab\), \(bc\), \(\ldots\) werden daher proportional den Producten \(AA\Sic{31}.A'B'\), \(BC.B'C'\), \(\ldots\) Substituirt man diese Verhältnisswerthe in der Gleichung \Go{or-eq-742-7}{(7)} und setzt noch zur Abkürzung:
\[\begin{aligned}AB.CD&=f,&\quad AC.BD&=g,&\quad AD.BC&=h,\\A'B'.C'D'&=f',&\quad A'C'.B'D'&=g',&\quad A'D'.B'C'&=h',\end{aligned}\]
so wird die Gleichung:
\[(ff'-gg'-hh')^{2}=4gg'hh'.\]

\Figs{\OneFig{MB3_146.31}{31}}
Weil aber \(A\), \(B\), \(C\), \(D\) und ebenso \(A'\), \(B'\), \(C'\), \(D'\) in einer Geraden liegen, so ist, wie man leicht findet:
\[f=g-h,\quad f'=g'-h'.\tag{a}\]
Hiermit reducirt sich die vorige Gleichung auf
\[(gh'-g'h)^{2}=0,\]
also:
\[g:h=g':h',\tag{b}\]
d. i.
\[\frac{AC}{BC}:\frac{AD}{BD}=\frac{A'C'}{B'C'}:\frac{A'D'}{B'D'},\tag{c}\]
d. h. das Verhältniss zwischen den Verhältnissen, nach welchen die Linie \(AB\) das einemal in \(C\) und das anderemal in \(D\) geschnitten wird, ist dem eben so durch die Puncte \(A'\), \(B'\), \(C'\), \(D'\) bestimmten Verhältnisse gleich. Wie bekannt, ist dies aber das charakteristische Merkmal, bei welchem ausser \(t\) und \(t'\) auch jede dritte Gerade, welche dreien der vier Geraden \(AA'\), \(BB'\), \(CC'\), \(DD'\) begegnet, zugleich die vierte trifft\Fn{Vergl. \Sp{Steiner}, Systematische Entwickelung der Abhängigkeit geometrischer Gestalten von einander, art. 51.}.

Mittelst der Abschnitte \(AB\), \(BC\), \(\ldots\) \(A'B'\), \(B'C'\), \(\ldots\) lassen sich auch die Verhältnisse zwischen den in Betracht kommenden Kräften sehr einfach darstellen. Setzt man nämlich noch
\[BC.BD=i,\quad B'C'.B'D'=i',\]
so geht die Gleichung \Go{or-eq-742-5}{(5)} über in:
\[p(ff'-gg'-hh')=2qii',\]
und wenn man darin für \(f\), \(f'\), \(h\) aus (\emph{a}) und (\emph{b}) ihre Werthe setzt:
\[-pgh'=qii',\]
folglich
\[p:q=-BC.B'D':AC.A'D',\] \NFolio{MB3}{148}d. i.
\[\frac{P}{AA'}:\frac{Q}{BB'}=-\frac{BC}{AC}:\frac{A'D'}{B'D'}=-\frac{BD}{AD}:\frac{A'C'}{B'C'}\]
nach (\emph{c}), woraus durch gehörige Vertauschung der Buchstaben sich die Verhältnisse zwischen je zwei der übrigen Kräfte ergeben.

Zugleich folgt hieraus, dass, wenn die Puncte \(A\), \(B\), \(C\), \(D\) in der genannten Ordnung in der Geraden \(t\) auf einander folgen, und mithin auch \(A'\), \(B'\), \(C'\), \(D'\) die Folge der Puncte in der Geraden \(t'\) ist, und wenn \(P\) nach der Richtung \(AA'\) wirkt, \(Q\) die Richtung \(-BB'\), d. i. \(B'B\), hat. Auf eben die Weise zeigt sich, dass unter denselben Voraussetzungen \(CC'\) die Richtung von \(R\) und \(D'D\) die Richtung von \(S\) ist.

\SecKey{1.1-s103}§. 103. \Sp{Zusätze}. \emph{a}) Nicht je drei Kräfte können auf eine einzige Kraft reducirt werden, also auch nicht mit einer einzigen Kraft ins Gleichgewicht gebracht werden. Sind daher von den \Sp{Richtungen} der vier Kräfte \(P\), \(Q\), \(R\), \(S\), welche im Gleichgewichte sein sollen, irgend drei, z. B. die von \(P\), \(Q\), \(R\), willkürlich gegeben, so können nicht auch \(P\), \(Q\), \(R\) \Sp{selbst} nach Belieben genommen werden, und es muss folglich zwischen \(P\), \(Q\), \(R\) und den Grössen, welche die gegenseitige Lage der Richtungen dieser drei Kräfte bestimmen, eine Relation stattfinden. Diese Relation ergibt sich ebenfalls ganz leicht aus den vier Gleichungen \Go{or-eq-741-4}{(4)}. Denn multiplicirt man sie der Reihe nach mit \(p\), \(q\), \(r\), \(s\) und zieht hierauf von der Summe der drei ersten die vierte ab, so kommt:
\[p.q.ab+p.r.ac+q.r.bc=0,\]
und mit Zuziehung von \Go{or-eq-740-2}{(2)}:
\[\frac{P.Q}{a.b}\cdot ab+\frac{P.R}{a.c}\cdot ab\Sic{32}+\frac{Q.R}{b.c}\cdot bc=0,\]
welches die gesuchte Gleichung ist. Sie drückt aus, dass die Summe der drei Pyramiden, welche \(P\) und \(Q\), \(P\) und \(R\), \(Q\) und \(R\) zu gegenüberliegenden Seiten haben, Null ist. Denn so wie \(\frac{P}{a}\cdot ab\) die Pyramide darstellt, deren gegenüberliegende Seiten die Linie \(P\), welche in \(a\) fällt, und \(b\) sind, so drückt \(\frac{P}{a}\cdot\frac{Q}{b}\cdot ab\) die Pyramide aus, die zu gegenüberliegenden Seiten zwei Linien hat, welche in \(a\) und \(b\) fallen, und deren Längen resp. \(P\) und \(Q\) sind, u. s. w.

\emph{b}) Auf eine andere Weise, als vorhin geschah, lassen sich die Verhältnisse zwischen den vier Kräften folgendergestalt darstellen. Man multiplicire wiederum die Gleichungen \Go{or-eq-741-4}{(4)} in ihrer Folge mit \NFolio{MB3}{149}\(p\), \(q\), \(r\), \(s\) und ziehe dann von der Summe je zweier die Summe der beiden anderen ab; dies gibt:
\[\begin{aligned}p.q.ab&=r.s.cd,\\p.r.ac&=q.s.bd,\\p.s.ad&=q.r.bc\text{\FnM{or2}},\end{aligned}\]\FnT{or2}{Nach dem vorhin Bemerkten sind diese drei Gleichungen identisch mit: \(PQ=RS\), \(PR=QS\), \(PS=QR\), und stellen daher den schon in \text{\Go{or-1.1-s72}{§. 72}}, \emph{c} gefundenen, von \Sp{Chasles} entdeckten Satz dar. Auch ist die Schlussfolge, durch welche wir gegenwärtig zu diesem Satze gelangt sind, von der dortigen nicht wesentlich verschieden.}
und wenn man je zwei dieser drei Gleichungen mit einander multiplicirt:
\[\begin{aligned}p^{2}.ac.ad&=q^{2}.bc.bd,\\p^{2}.ab.ad&=r^{2}.bc.cd,\\p^{2}.ab.ac&=s^{2}.bd.cd,\end{aligned}\]
folglich
\[\begin{gathered}p:q:r:s=\\=+\sqrt{bc.bd.cd}:-\sqrt{ac.ad.cd}:+\sqrt{ab.ad.bd}:-\sqrt{ab.ac.bc},\end{gathered}\]
wo nur noch \(\frac{P}{a}\), \(\frac{Q}{b}\), \(\ldots\) für \(p\), \(q\), \(\ldots\) zu setzen sind, und wo die Vorzeichen so gewählt sind, wie sie stattfinden müssen, wenn \(a\), \(b\), \(c\), \(d\) die Ordnung ist, in welcher diese Linien von einer sie alle zugleich schneidenden Geraden getroffen werden.

Substituirt man diese Verhältnisswerthe von \(p\), \(q\), \(\ldots\) in einer der Gleichungen \Go{or-eq-741-4}{(4)}, so ergibt sich:
\[\sqrt{ab.cd}-\sqrt{ac.bd}+\sqrt{ad.bc}=0,\]
welches die Bedingungsgleichung für die hyperboloidische Lage der vier Geraden \(a\), \(b\), \(c\), \(d\) ist, die, wenn sie rational gemacht wird, mit der bereits erhaltenen \Go{or-eq-742-7}{(7)}, wie gehörig, zusammenfällt.

\emph{c}) Durch Substitution derselben Werthe von \(p\), \(q\), \(r\), \(s\) in \Go{or-eq-740-3}{(3)} erhält man nachstehenden geometrischen Satz:

\emph{Sind \(a\), \(b\), \(c\), \(d\) vier Gerade von beliebigen Längen und so gelegen, dass jede andere Gerade, welche drei derselben schneidet, auch die vierte trifft, so findet zwischen den Pyramiden \(ax\), \(bx\), \(cx\), \(dx\), welche eine beliebige fünfte Gerade \(x\) zur gemeinschaftlichen Kante und \(a\), \(b\), \(c\), \(d\) zu gegenüberliegenden Kanten haben, immer eine lineare Relation statt. Es ist nämlich:}
\[\begin{gathered}\sqrt{bc.bd.cd}.ax-\sqrt{ac.ad.cd}.bx+\sqrt{ab.ad.bd}.cx\\-\sqrt{ab.ac.bc}.dx=0.\end{gathered}\]

\NFolio{MB3}{150}\emph{d}) Heissen \(K\), \(L\), \(M\), \(N\) die Momente irgend eines Systems in Bezug auf vier Axen, welche resp. in die hyperboloidisch gelegenen Linien \(a\), \(b\), \(c\), \(d\) fallen, so bekommt man die Relation zwischen diesen Momenten, wenn man in letzterer Gleichung für \(ax\), \(bx\), \(cx\), \(dx\) resp. \(a.K\), \(b.L\), \(c.M\), \(d.N\) setzt.

\ShortRule
\Head{\HeadMark{1.1-h755}{Siebentes Kapitel. Von den Mittelpuncten der Kräfte}Siebentes Kapitel.\NL Von den Mittelpuncten der Kräfte.}
\SecKey{1.1-s104}§. 104. Bei allen bisherigen Untersuchungen über Systeme von Kräften, die auf einen frei beweglichen festen Körper wirken, zogen wir bloss die Intensitäten und die Richtungen der Kräfte in Betracht, liessen aber die Angriffspuncte, oder die Puncte der Richtungen, auf welche die Kräfte zunächst ihre Wirkung äusserten, unberücksichtigt, indem nach \Go{or-1.1-s14}{§. 14}, \emph{a} eine Kraft ohne Aenderung ihrer Wirkung auf jeden Punct ihrer Richtung verlegt werden konnte. In den noch folgenden Kapiteln dieses ersten Theils der Statik werden aber die Angriffspuncte der Kräfte stets mit in Rücksicht genommen werden. Wir werden uns nämlich vorstellen, dass die Lage des frei beweglichen festen Körpers, oder, was dasselbe ist: die Lage des frei beweglichen Systems der in unveränderlichen Entfernungen von einander stehenden Angriffspuncte, auf irgend eine Weise geändert werde, während die Kräfte mit unveränderter Intensität und nach Richtungen, die ihren anfänglichen parallel sind, auf die Angriffspuncte zu wirken fortfahren. Wir werden sodann untersuchen, ob und inwiefern durch diese Aenderung der Lage des Körpers die Wirkung der Kräfte sich ändert.

Haben die Kräfte anfänglich eine einfache Resultante, und findet es sich, dass bei jeder beliebigen Aenderung der Lage des Körpers die auf die anfänglichen Angriffspuncte parallel mit ihren anfänglichen Richtungen fortwirkenden Kräfte sich immer auf eine einfache Kraft reduciren lassen, und dass die Richtung dieser Resultante fortwährend einem und demselben Puncte des Körpers, oder allgemeiner: einem Puncte, welcher gegen die Angriffspuncte \NFolio{MB3}{151}eine unveränderliche Lage hat, begegnet, so soll dieser Punct der \Sp{Mittelpunct der Kräfte} heissen. Bringt man an ihm eine der Resultante gleiche aber entgegengesetzte Kraft an, so erfolgt Gleichgewicht, das auch bei beliebiger Veränderung der Lage des Körpers fortdauern wird. Ebenso wird Gleichgewicht entstehen, wenn man den Mittelpunct unbeweglich macht, so dass der Körper nur noch um diesen Punct gedreht werden kann, indem eine auf einen unbeweglichen Punct eines Körpers gerichtete Kraft offenbar keine Bewegung erzeugen kann.

\ShortRule
\Head{\HeadMark{1.1-h759}{I. Von dem Mittelpuncte paralleler Kräfte}I. Von dem Mittelpuncte paralleler Kräfte.}
\SecKey{1.1-s105}§. 105. Auf zwei Puncte \(A\) und \(B\) eines Körpers (vergl. \Go{or-fig-MB3_151.32}{Fig. 32}) wirken zwei parallele Kräfte \(P\) und \(Q\), welche kein Paar ausmachen und daher eine mit ihrer Richtung gleichfalls parallele Resultante
\[X=P+Q\]
haben. Man theile die Gerade \(AB\) in \(H\) nach dem Verhältnisse
\[AH:HB=Q:P,\]
wobei \(H\) zwischen oder ausserhalb \(A\) und \(B\) fällt, jenachdem \(P\) und \(Q\) einerlei oder verschiedene Zeichen, d. h. einerlei oder entgegengesetzte Richtung haben. Die Resultante \(X\) trifft alsdann den Punct \(H\) des Körpers (\Go{or-1.1-s26}{§. 26}, \emph{a}), welches auch der Winkel ist, den die Kräfte \(P\) und \(Q\) mit der Geraden \(AB\) bilden, wie folglich auch die Lage des Körpers geändert werden mag, wenn nur die Kräfte \(P\) und \(Q\) parallel mit einander die Puncte \(A\) und \(B\) des Körpers zu treffen fortfahren; \(H\) ist folglich der Mittelpunct der parallelen Kräfte \(P\) und \(Q\), und wir folgern daraus:

\Figs{\OneFig{MB3_151.32}{32}}
\emph{Zwei parallele Kräfte, die kein Paar bilden, haben einen Mittelpunct. Er liegt mit den Angriffspuncten der beiden Kräfte in einer Geraden und seine Abstände von den Angriffspuncten verhalten sich umgekehrt wie die den letzteren zugehörigen Kräfte.}

Kommt zu den zwei Kräften \(P\), \(Q\) eine dritte ihnen parallele Kraft \(R\) hinzu, deren Angriffspunct \(C\) ist (vergl. wieder \Go{or-fig-MB3_151.32}{Fig. 32}), und ist \(H\), wie vorhin, der Mittelpunct der beiden ersteren, so sind alle drei Kräfte gleichwirkend mit den zwei auf \(H\) und \(C\) gerichteten \(X\), \NFolio{MB3}{152}gleich \(P+Q\), und \(R\), folglich gleichwirkend mit der einzigen auf \(I\) gerichteten Kraft \(X+R=P+Q+R\), wenn \(HC\) in \(I\) nach dem Verhältnisse
\[HI:IC=R:P+Q\]
getheilt wird. Der Punct \(I\) der Ebene \(ABC\), dessen Lage gegen \(A\), \(B\), \(C\) nur von der gegenseitigen Lage dieser Puncte und von den Verhältnissen zwischen den Intensitäten der Kräfte \(P\), \(Q\), \(R\) abhängt, ist daher der Mittelpunct dieser Kräfte.

Hat man vier parallele Kräfte \(P\), \(Q\), \(R\), \(S\), welche auf die Puncte \(A\), \(B\), \(C\), \(D\) eines Körpers wirken (vergl. noch einmal \Go{or-fig-MB3_151.32}{Fig. 32}), so bestimme man wie vorhin den Mittelpunct \(I\) der drei Kräfte \(P\), \(Q\), \(R\), und schneide die Gerade \(ID\), welche ihn mit dem Angriffspuncte \(D\) der vierten \(S\) verbindet, in \(K\) nach dem Verhältnisse
\[IK:KD=S:P+Q+R.\]
Eine durch \(K\) parallel mit \(P\), \(\ldots\) gelegte Kraft gleich \(P+Q+R+S\) ist dann immer die Resultante der vier Kräfte, \(K\) selbst folglich ihr Mittelpunct.

Auf gleiche Weise kann man auch bei einem Systeme von fünf und mehreren Kräften zu Werke gehen und daher allgemein schliessen:

\emph{Bei einem Systeme paralleler Kräfte, die auf bestimmte Puncte eines festen Körpers wirken und eine einfache Resultante haben, gibt es einen Punct, der gegen die Angriffspuncte eine bestimmte Lage hat, und welchen die Resultante immer trifft, wie auch die Lage des Körpers gegen die Kräfte geändert werden mag, --- den Mittelpunct der parallelen Kräfte.}

\SecKey{1.1-s106}§. 106. \Sp{Zusätze und Folgerungen}. \emph{a}) Ebenso, wie der Mittelpunct zweier parallelen Kräfte mit ihren Angriffspuncten in gerader Linie liegt, so ist auch, wenn die Angriffspuncte dreier oder mehrerer parallelen Kräfte in einer Geraden sind, der Mittelpunct der Kräfte immer in dieser Geraden enthalten. Gleicherweise ist von vier oder mehreren parallelen Kräften, deren Angriffspuncte in eine Ebene fallen, der Mittelpunct in derselben Ebene befindlich.

\emph{b}) Die Folge, in welcher man die Kräfte zur Bestimmung ihres Mittelpunctes nach und nach berücksichtigt, ist willkürlich. Denn könnte bei einer anderen Folge ein anderer Mittelpunct gefunden werden, so müsste bei jeder Lageänderung des Körpers die den Kräften stets parallele und den einen Mittelpunct treffende Resultante immer auch dem anderen begegnen, welches nicht möglich ist.

Statt daher bei drei parallelen Kräften \(P\), \(Q\), \(R\), welche auf \NFolio{MB3}{153}die Puncte \(A\), \(B\), \(C\) wirken, zuerst die Linie \(AB\) in \(H\) nach dem Verhältnisse
\[AH:HB=Q:P\]
zu theilen, kann man auch damit anfangen, dass man den in \(BC\) liegenden Mittelkunct\Sic{33} \(F\) der Kräfte \(Q\) und \(R\) durch die Proportion
\[BF:FC=R:Q\]
bestimmt. Der Punct der Linie \(AF\), welcher sie in dem Verhältnisse \(R+Q:P\) theilt, muss dann ebenfalls der Mittelpunct \(I\) aller drei Kräfte sein. Die Linien \(AF\) und \(CH\) werden sich daher in \(I\) schneiden, und wenn man noch \(CA\) in \(G\) nach dem Verhältnisse
\[CG:GA=P:R\]
theilt, so wird die Gerade \(GB\) gleichfalls durch \(I\) gehen.

Auf gleiche Art erhellt, dass, wenn man bei vier parallelen Kräften jede der sechs Kanten \(AB\), \(BC\), \(\ldots\) der Pyramide \(ABCD\), von welcher die Angriffspuncte der Kräfte die Ecken sind, in dem umgekehrten Verhältnisse der auf die Enden der Kante wirkenden Kräfte resp. in \(H\), \(F\), \(\ldots\) theilt, jede der sechs durch eine Kante und den in der gegenüberliegenden Kante befindlichen Theilpunct gelegten Ebenen, wie \(CDH\), \(ADF\), etc. den Mittelpunct \(K\) der vier Kräfte enthält, und dass sich daher alle sechs Ebenen in diesem Puncte schneiden.

\emph{c}) Es verhalten sich
\[P:Q=HB:AH\]
also wie die Dreiecke
\[HBC:AHC=HBI:AHI,\]
folglich wie
\[HBC-HBI:AHC-AHI,\]
d. i.
\[P:Q=IBC:ICA,\]
und ebenso
\[Q:R=ICA:IAB,\]
d. h.:

\emph{Der Mittelpunct dreier paralleler Kräfte liegt in der Ebene der Angriffspuncte so, dass jedes der drei Dreiecke, welche der Mittelpunct mit zwei Angriffspuncten bildet, der auf den dritten Angriffspunct wirkenden Kraft proportional ist.}

Bei den vier parallelen Kräften \(P\), \(\ldots\), \(S\) verhalten sich
\[P:Q:R\]
wie die Dreiecke
\[IBC:ICA:IAB.\] \NFolio{MB3}{154}wie die Pyramiden
\[IDBC:IDCA:IDAB\]
oder wie die Pyramiden
\[IKBC:IKCA:IKAB,\]
folglich wie
\[IDBC-IKBC:IDCA-IKCA:IDAB-IKAB,\]
d. i. wie
\[KDBC:KDCA:KDAB,\]
und ebenso
\[Q:R:S=KACD:KADB:KABC,\]
folglich
\[P:Q:R:S=KBCD:-KCDA:KDAB:-KABC\]
(vergl. \Go{or-1.1-s63}{§. 63}, 1), d. h.:

\emph{Bei einem Systeme von vier parallelen Kräften ist jede Kraft, abgesehen vom Zeichen, der Pyramide proportional, welche der Mittelpunct des Systems mit den Angriffspuncten der drei übrigen Kräfte bildet.}

Uebrigens ist die Resultante der vorigen drei Kräfte dem Dreiecke \(ABC\), und die Resultante dieser vier Kräfte der Pyramide \(ABCD\), aus den Angriffspuncten selbst gebildet, proportional.

\emph{d}) Sind die Kräfte \(P\), \(Q\), \(R\), \(S\) einander gleich und von einerlei, nicht entgegengesetzter Richtung, so ist vermöge der Proportionen in \Go{or-1.1-s105}{§. 105}:
\[BH=HA,\quad CI=2.IH,\quad DK=3.KI,\]
also auch
\[CH=3.IH\text{ und }DI=4.KI,\]
woraus wir die Folgerungen ziehen:

\emph{Der Mittelpunct zweier einander gleicher und paralleler Kräfte ist der Mittelpunct der ihre Angriffspuncte verbindenden Linie.}

\emph{Von drei einander gleichen und parallelen Kräften liegt der Mittelpunct in dem Dreieck ihrer Angriffspuncte so, dass er von jeder Seite des Dreiecks, diese Seite als Basis genommen, um den dritten Theil der Höhe entfernt ist.}

\emph{Bei vier sich gleichen und parallelen Kräften ist der Mittelpunct von jeder Seitenfläche der Pyramide der Angriffspuncte, wenn man diese Fläche als Basis betrachtet, um den vierten Theil der Höhe der Pyramide entfernt.}

Unter derselben Voraussetzung, dass \(P=Q=R=S\) ist, geben die in \emph{c}) erhaltenen Proportionen folgenden Satz:

\emph{Ebenso, wie der Mittelpunct zweier sich gleicher und paralleler} \NFolio{MB3}{155}\emph{Kräfte die Linie zwischen ihren Angriffspuncten halbirt, so wird durch den Mittelpunct von drei solchen Kräften das Dreieck der Angriffspuncte in drei einander gleiche Dreiecke, und durch den Mittelpunct von vier solchen Kräften die Pyramide der Angriffspuncte in vier gleiche Pyramiden getheilt.}

\emph{e}) Die in \Go{or-1.1-s105}{§. 105} gegebene Methode, um den Mittelpunct eines Systems paralleler Kräfte zu finden, lässt sich auch so abändern, dass man zuerst das System in zwei oder mehrere Systeme zerlegt und von jedem dieser Systeme besonders die Resultante und den Mittelpunct bestimmt. Die Kräfte des ganzen Systems sind alsdann, auch bei jeder beliebigen Ortsveränderung des Körpers, gleichwirkend mit diesen ebenfalls einander parallelen Resultanten, welche die gefundenen Mittelpuncte resp. zu Angriffspuncten haben; und man wird daher den Mittelpunct des ganzen Systems erhalten, wenn man von den Resultanten der einzelnen Systeme und ihren Mittelpuncten, als Angriffspuncten, den Mittelpunct sucht.

So kann z. B. von vier einander gleichen und parallelen, auf \(A\), \(B\), \(C\), \(D\) wirkenden Kräften \(P\), \(Q\), \(R\), \(S\) (vergl. \Go{or-fig-MB3_151.32}{Fig. 32} auf p. 151) der Mittelpunct \(K\) auch so gefunden werden, dass man zuerst die Linien \(AB\) und \(CD\) in \(H\) und \(L\) halbirt, worauf \(K\) der Mittelpunct der Linie \(HL\) sein wird. Denn \(H\) und \(L\) sind die den Resultanten von \(P\), \(Q\) und \(R\), \(S\) zugehörigen Mittelpuncte, mithin u. s. w. Es folgt hieraus noch, dass die drei Geraden, welche die Mittelpuncte je zweier gegenüberstehender Kanten einer dreiseitigen Pyramide verbinden, sich in einem Puncte schneiden und daselbst einander halbiren.

\SecKey{1.1-s107}§. 107. Bei den im Vorhergehenden betrachteten Systemen paralleler Kräfte ist immer vorausgesetzt worden, dass die Kräfte eine \Sp{Resultante} haben, und folglich ihre Summe nicht gleich Null ist. Sei jetzt die \Sp{Summe der Kräfte gleich Null}. Man zerlege das System in zwei Gruppen, bei deren keiner die Summe der zugehörigen Kräfte gleich Null, und was, wenn das System aus mehr als zwei Kräften besteht, immer auf mehrfache Art möglich ist. Die Summe der Kräfte der einen Gruppe sei gleich \(X\), also die der anderen gleich \(-X\); von der ersteren Gruppe sei \(M\), von der letzteren \(N\) der Mittelpunct. Alsdann ist für jede Lage des Körpers das System der Kräfte gleichwirkend mit einem Paare, dessen Kräfte \(X\) und \(-X\) die Angriffspuncte \(M\) und \(N\) haben. Das Moment dieses Paares ist dem Product aus \(X\) in den Abstand des einen der beiden Puncte \(M\) und \(N\) von einer durch den anderen mit den Kräften gelegten Parallele gleich, also von einer Lage des Körpers zur anderen veränderlich. Bei einer solchen Lage, wo die Gerade, \NFolio{MB3}{156}welche \(M\) mit \(N\) verbindet, parallel mit den Kräften wird, --- und solcher Lagen gibt es zwei, einander gerade entgegengesetzte, --- ist das Moment des Paares gleich Null, und es herrscht Gleichgewicht; und wie man dann auch das System in zwei Gruppen zertheilt, wird immer der Mittelpunct der einen mit dem der anderen, also auch der Angriffspunct jeder einzelnen Kraft mit dem Mittelpuncte der jedesmal übrigen, in einer mit den Kräften parallelen Geraden liegen.

Finden sich die beiden Mittelpuncte \(M\) und \(N\) identisch, so sind bei jeder Lage des Körpers die Kräfte im Gleichgewicht. Es muss folglich auch bei jeder anderen Zerlegung eines solchen Systems in zwei Gruppen der Mittelpunct der einen Gruppe mit dem der anderen zusammenfallen, so wie der Angriffspunct jeder einzelnen Kraft der Mittelpunct der jedesmal übrigen sein. Um ein System dieser Art zu erhalten, darf man nur zu einem Systeme paralleler Kräfte, welches einen Mittelpunct hat, eine neue der Resultante des Systems gleiche, aber entgegengesetzte Kraft hinzufügen.

\SecKey{1.1-s108}§. 108. Alle die bisher auf synthetischem Wege erhaltenen Resultate lassen sich auch sehr leicht \Sp{analytisch} herleiten. Seien von den Kräften \(P\), \(P'\), \(\ldots\), auf ein System dreier Coordinatenaxen bezogen, die Angriffspuncte resp. \((x, y, z)\), \((x', y', z')\), etc.; \((x_1, y_1, z_1)\) irgend ein Punct der Resultante, und \(a\), \(b\), \(c\) die Projectionen einer mit den Kräften parallel laufenden Linie auf die drei Axen. Alsdann sind, wenn man noch
\[\EqKey{or-eq-786-1}\frac{\sum xP}{\sum P}=\xi,\quad \frac{\sum yP}{\sum P}=\eta,\quad \frac{\sum zP}{\sum P}=\zeta\tag{1}\]
setzt,
\[\frac{\xi-x_1}{a}=\frac{\eta-y_1}{b}=\frac{\zeta-z_1}{c}\tag{2}\]
die Gleichungen der Resultante (\Go{or-1.1-s73}{§. 73}).

Die Resultante trifft daher den Punct, dessen Coordinaten \(\xi\), \(\eta\), \(\zeta\) sind; und da vermöge \Go{or-eq-786-1}{(1)} diese Coordinaten bloss von den Intensitäten der Kräfte und den Coordinaten der Angriffspuncte, nicht aber von \(a\), \(b\), \(c\), abhängen, so geht bei unveränderlich bleibenden Intensitäten und Angriffspuncten die Resultante immer durch denselben Punct, wie auch die gegenseitige Lage des Systems der Angriffspuncte und der Richtungen der parallelen Kräfte sich ändern mag; \((\xi, \eta, \zeta)\) ist folglich der Mittelpunct der Kräfte.

\SecKey{1.1-s109}§. 109. \Sp{Folgerungen}. \emph{a}) Aus den Formeln \Go{or-eq-786-1}{(1)} fliesst noch eine sehr einfache Methode zur Bestimmung des Mittelpuncts. Es \NFolio{MB3}{157}wird nämlich nach ihnen der Abstand des Mittelpuncts von einer beliebig gelegten Ebene gefunden, wenn man die Kräfte in die Abstände ihrer resp. Angriffspuncte von dieser Ebene multiplicirt und die Summe dieser Producte durch die Summe der Kräfte dividirt. Hat man auf diese Weise die Abstände des Mittelpuncts von drei sich in einem Puncte schneidenden Ebenen bestimmt, so ist damit der Mittelpunct selbst gefunden.

\emph{b}) Die Summe der Producte aus den Kräften in die Abstände ihrer Angriffspuncte von irgend einer durch den Mittelpunct selbst gelegten Ebene ist daher immer gleich Null.

\emph{c}) Sind die Kräfte insgesammt einander gleich und nach einerlei Seite gerichtet, so ist der Abstand ihres Mittelpuncts von einer beliebigen Ebene gleich der Summe der Abstände ihrer Angriffspuncte von derselben Ebene, dividirt durch die Anzahl der Kräfte, also gleich dem arithmetischen Mittel letzterer Abstände.

\emph{d}) Liegen die Angriffspuncte sämmtlicher Kräfte \(P\), \(P'\), \(\ldots\) in einer Ebene und nimmt man dieselbe zur Ebene der \(x\), \(y\), so sind \(z\), \(z'\), \(\ldots\) gleich Null, folglich auch \(\sum zP\) und \(\zeta\) gleich Null, also der Mittelpunct in derselben Ebene enthalten. Befinden sich aber die Angriffspuncte insgesammt in einer Geraden, in der Axe der \(x\) zum Beispiel, so werden auf gleiche Weise \(\eta\) und \(\zeta\) gleich Null, und der Mittelpunct ist ebenfalls in dieser Geraden begriffen.

\emph{e}) Bringt man im Mittelpuncte \((\xi, \eta, \zeta)\) eines Systems paralleler Kräfte \(P\), \(P'\), \(\ldots\) eine neue ihrer Resultante gleiche, aber entgegengesetzte Kraft, gleich \(-\sum P\), an, so erhält man ein System, das bei jeder Lage des Körpers im Gleichgewichte bleibt. Da man nun vermöge der Gleichungen \Go{or-eq-786-1}{(1)},
\[\sum xP+\xi(-\sum P)=0,\]
u. s. w. hat, so ist bei einem solchen Systeme die obige Summe der Producte für jede beliebige Ebene gleich Null.

\ShortRule
\Head{\HeadMark{1.1-h794}{Vom Schwerpuncte}Vom Schwerpuncte.}
\SecKey{1.1-s110}§. 110. Die Lehre vom Mittelpuncte paralleler Kräfte gewinnt dadurch noch ein besonderes Interesse, dass auf alle Theilchen der auf der Oberfläche unserer Erde befindlichen Körper fortwährend Kräfte wirken, deren Richtungen \Sp{vertical}, d. i. rechtwinklig auf der Oberfläche der Erde sind, und die daher bei einem und demselben \NFolio{MB3}{158}Körper, so wie bei mehreren Körpern, deren Dimensionen und gegenseitige Entfernungen gegen den Durchmesser der Erde unbedeutend sind, als einander parallel angesehen werden können. Der Mittelpunct aller dieser auf einen Körper wirkenden Kräfte heisst \Sp{der Schwerpunct}, und ihre Resultante \Sp{das Gewicht} des Körpers. Indem man sich diese Kräfte als Theile einer einzigen sich über alle Theile der Körper verbreitenden Kraft denkt, nennt man letztere die \Sp{Schwerkraft}.

Die Einwirkung der Schwerkraft auf einen Körper, oder das Gewicht desselben, bleibt an einem und demselben Orte für alle Zeiten unverändert und ändert sich auch von einem Orte an oder nahe bei der Oberfläche der Erde zum anderen nur wenig, indem es von einem Puncte des Aequators bis zu dem einen und anderen Pole nur um \(1:194\) zunimmt, und bei verticaler Erhebung des Körpers im umgekehrten Verhältnisse des Quadrats seiner Entfernung vom Mittelpuncte der Erde abnimmt. Ueberhaupt bleibt das Verhältniss zwischen den Gewichten zweier Körper, die sich an einem und demselben Orte der Erde befinden, das nämliche, wenn sie beide an einen und denselben anderen Ort gebracht werden. Dieses von dem Orte, wo sich die Körper zugleich befinden, unabhängige Verhältniss ihrer Gewichte ist einerlei mit dem, welches man das Verhältniss ihrer \Sp{Massen} nennt, und man kann daher auch sagen: die auf jeden Theil eines Körpers wirkende Schwerkraft sei der Masse des Theils proportional.

Wenn je zwei Theile eines Körpers, die dem Inhalte nach einander gleich sind, auch gleiche Massen haben, so wird der Körper \Sp{gleichförmig dicht} genannt. Von zwei gleichförmig dichten Körpern heisst die Dichtigkeit des einen das \(m\)-fache der Dichtigkeit des anderen, wenn von zwei dem Inhalte nach gleichen Theilen des einen und anderen Körpers die Masse des einen das \(m\)-fache der Masse des anderen ist. Bei gleichem Inhalte ist daher die Masse der Dichtigkeit proportional, und bei ungleichem Inhalte dem Product aus der Dichtigkeit in den Inhalt proportional, oder auch diesem Producte geradezu gleich, wenn man von einem gleichförmig dichten Körper, dessen Inhalt gleich 1 und dessen Masse gleich 1 gesetzt worden, auch die Dichtigkeit gleich 1 setzt.

\SecKey{1.1-s111}§. 111. Zur Bestimmung des Schwerpunctes eines Körpers dienen die Formeln \Go{or-eq-786-1}{(1)} in \Go{or-1.1-s108}{§. 108}. Man denke sich den Körper in mehrere andere zerlegt, deren Massen gleich \(m\), \(m'\), \(m''\), \(\ldots\) seien. Auf die diesen Massen resp. zugehörigen Puncte \((x, y, z)\), \((x', y', z')\), \((x'', y'', z'')\), \(\ldots\) lasse man nach einerlei Richtung parallele den Massen \NFolio{MB3}{159}proportionale Kräfte wirken, und sei \((\xi, \eta, \zeta)\) der Mittelpunct dieser Kräfte, so hat man nach jenen Formeln:
\[\xi=\frac{mx+m'x'+m''x''+\ldots}{m+m'+m''+\ldots}\tag{a}\]
nnd\Sic{34} ähnliche Gleichungen für \(\eta\) und \(\zeta\). Diese Gleichungen geben für \(\xi\), \(\eta\), \(\zeta\) nach und nach andere Werthe, wenn man für \((x, y, z)\), \((x', y', z')\), \(\ldots\) andere und andere Puncte der Massen \(m\), \(m'\), \(\ldots\) wählt. Es hört aber diese Veränderlichkeit der Werthe von \(\xi\); \(\eta\), \(\zeta\) auf, wenn man den Körper in unendlich viele Theile zerlegt, deren jeder nach allen Dimensionen unendlich klein ist. Denn je kleiner man die Dimensionen der Theile sein lässt, desto geringer wird der Unterschied zwischen den äussersten Werthen, die jede der Coordinaten \(x\), \(y\), \(z\), \(x'\), \(\ldots\) haben kann; desto kleiner werden mithin die Aenderungen, welche die Producte \(mx\), \(m'x'\), \(\ldots\) erleiden können, gegen die Producte selbst; desto mehr nähern sich folglich \(\xi\), \(\eta\), \(\zeta\) gewissen Grenzwerthen, die sie aber erst dann erreichen, wenn die Theilchen unendlich klein geworden sind. Und diese Grenzwerthe sind die Coordinaten des Schwerpunctes.

Bezeichnen daher \(dm\) die Masse eines nach allen Dimensionen unendlich kleinen Elementes des Körpers und \(x\), \(y\), \(z\) die Coordinaten dieses Elementes, so sind die des Schwerpunctes:
\[\xi=\frac{\int xdm}{\int dm},\quad \eta=\frac{\int ydm}{\int dm},\quad \zeta=\frac{\int zdm}{\int dm}.\tag{A}\]

Es ist aber bei einem rechtwinkligen Coordinatensysteme, wenn man sich den Körper durch Ebenen, die mit den Coordinatenebenen parallel sind, in unendlich kleine rechtwinklige Parallelepipeda zerlegt denkt, der Inhalt desjenigen, welches den Coordinaten \(x\), \(y\), \(z\) entspricht, gleich \(dxdydz\), und daher, wenn \(\varrho\) die Dichtigkeit des Körpers im Puncte \((x, y, z)\) ausdrückt:
\[dm=\varrho dxdydz.\]

Diesen Werth von \(dm\) hat man nun in (\emph{A}) zu substituiren und hierauf die angedeuteten Integrationen innerhalb der den Körper einschliessenden Flächen, deren Gleichungen gegeben sein müssen, auszuführen. Die Dichtigkeit \(\varrho\) wird dabei als eine Function von \(x\), \(y\), \(z\) gegeben vorausgesetzt. Ist der Körper gleichförmig dicht, also \(\varrho\) constant, so geht \(\varrho\) aus den Formeln (\emph{A}) heraus; der Schwerpunct ist dann folglich bloss von der Gestalt des Körpers abhängig.

Aehnlicher Weise kann man auch den Schwerpunct einer blossen Fläche, ja selbst einer Linie zu bestimmen suchen, indem man sich jedes Element der Fläche oder der Linie, als von einer der Wirkung der Schwerkraft unterworfenen Masse gebildet denkt, einer Masse, \NFolio{MB3}{160}die der Grösse des Elements und der daselbst herrschenden Dichtigkeit proportional ist. Die allgemeinen Ausdrücke für die Coordinaten des Schwerpuncts einer Fläche oder Linie wird man daher erhalten, wenn man in den obigen Ausdrücken das einemal
\[dm=\varrho\sqrt{1+\left(\frac{dz}{dx}\right)^{2}+\left(\frac{dz}{dy}\right)^{2}}\cdot dxdy\]
und das anderemal
\[dm=\varrho\sqrt{1+\left(\frac{dy}{dx}\right)^{2}+\left(\frac{dz}{dx}\right)^{2}}\cdot dx\]
setzt. Die Anwendung dieser allgemeinen Formeln auf bestimmte Fälle übergehe ich, da solche Anwendungen in den bisherigen Lehrbüchern der Statik zur Genüge angetroffen werden.

\Sp{Zusatz}. Sind die Massen \(m\), \(m'\), \(\ldots\), in die man sich einen Körper zerlegt denkt, nicht unendlich klein, sondern von endlicher Grösse, so ergeben sich mittelst der Formeln (\emph{a}) nichtsdestoweniger die Coordinaten des Schwerpunctes des Körpers, wenn nur für \((x, y, z)\), \((x', y', z')\), \(\ldots\) die Schwerpuncte der einzelnen Massen genommen werden. Denn da die auf einen Körper wirkende Schwerkraft bei jeder Verrückung desselben gleichwirkend mit einer verticalen, an seinem Schwerpuncte angebrachten und seiner Masse proportionalen Kraft bleibt, und dasselbe auch rücksichtlich der Masse und des Schwerpunctes jedes Theiles des Körpers gilt, so müssen verticale Kräfte, die an den Schwerpuncten der einzelnen Theile eines Körpers angebracht und den Massen der Theile proportional sind, stets gleiche Wirkung mit einer der Masse des ganzen Körpers proportionalen und auf seinen Schwerpunct vertical gerichteten Kraft haben.

Aus den Formeln (\emph{a}) geht daher hervor:

\emph{Die Summe der Producte aus den Massen der einzelnen Theile eines Körpers in die Abstände ihrer Schwerpuncte von einer beliebigen Ebene ist gleich dem Product aus der Masse des ganzen Körpers in den Abstand seines Schwerpuncts von derselben Ebene.}

\SecKey{1.1-s112}§. 112. Unter Voraussetzung gleichförmiger Dichtigkeit lässt sich der Schwerpunct einer geraden Linie, einer von geraden Linien begrenzten Ebene und eines von Ebenen begrenzten Körpers auch ohne Gebrauch der Infinitesimalrechnung oder der sonst ihre Stelle vertretenden Exhaustionsmethode finden, wenn man nur den Satz zu Ende des \Go{or-1.1-s111}{§. 111} und den schon von \Sp{Archimedes} aufgestellten Grundsatz zu Hülfe nimmt, \emph{dass ähnliche Figuren ähnlich liegende Schwerpuncte haben}\Fn{\Sp{Archimedes}, Vom Gleichgewichte ebener Flächen, 6. Forderung.}.

\NFolio{MB3}{161}Seien \(AB\) und \(A'B'\) zwei einander parallele Gerade und \(a\), \(b\), \(a'\), \(b'\) die Abstände der Puncte \(A\), \(B\), \(A'\), \(B'\) von einer beliebig gelegten Ebene; alsdann verhält sich:
\[a-b:a'-b'=AB:A'B'.\]

Hat man daher zwei einander ähnliche und parallel liegende Figuren, d. h. welche so liegen, dass, wenn \(A\), \(B\) irgend zwei Puncte der einen und \(A'\), \(B'\) die ihnen entsprechenden Puncte der anderen Figur sind, die Linien \(AB\) und \(A'B'\) parallel laufen; werden ferner, wie eben jetzt, so auch in der Folge die Abstände der Puncte von einer beliebigen Ebene mit den gleichnamigen Buchstaben aus dem kleinen Alphabete bezeichnet, und drückt \(m:m'\) das constante Verhältniss aus, in welchem jede Linie der einen Figur zu der entsprechenden Linie der anderen steht, so verhält sich:
\[a-b:a'-b'=m:m'.\]

Ist dabei \(A\) oder \(B\) der Schwerpunct der einen Figur, so ist nach Archimedes' Grundsatz \(A'\) oder \(B'\) der Schwerpunct der anderen.

Um nun, dieses vorausgeschickt,

1) den Schwerpunct einer geraden Linie \(AB\) (vergl. \Go{or-fig-MB3_161.33}{Fig. 33}) zu finden, verlängere man dieselbe nach \(E\), bis \(BE=AB\). Seien von \(AB\), \(BE\), \(AE\) die Schwerpuncte \(P\), \(Q\), \(R\), so ist nach dem Satze des \Go{or-1.1-s111}{§. 111}, da wegen der angenommenen gleichförmigen Dichtigkeit die Massen der Linien ihren Längen proportional sind,
\[p+q=2r,\]
und weil zufolge des Archimedischen Grundsatzes \(P\), \(Q\), \(R\) ähnlich liegende Puncte in den nach einerlei Richtung liegenden Geraden \(AB\), \(BE\), \(AE\) sind:
\[p-a:q-b:r-a=1:1:2,\]
folglich
\[p-a=q-b=\frac{1}{2}(r-a).\]

\Figs{\OneFig{MB3_161.33}{33}}
Werden hiermit \(q\) und \(r\) aus der vorigen Gleichung eliminirt, so kommt:
\[p=\frac{1}{2}(a+b).\]

\emph{Der Schwerpunct einer geraden Linie ist also derselbe, den ihre zwei Endpuncte, als zwei einander gleiche Massen betrachtet, haben} (\Go{or-1.1-s109}{§. 109}, \emph{c}), \emph{und ist folglich der Mittelpunct der Linie} (\Go{or-1.1-s106}{§. 106}, \emph{d}).

\NFolio{MB3}{162}2) Den Schwerpunct der Fläche eines Parallelogramms \(ABCD\) zu finden. --- Man verlängere (vergl. \Go{or-fig-MB3_161.33}{Fig. 33}) \(AB\) nach \(E\) und \(AD\) nach \(I\), bis \(BE=AB\) und \(DI=AD\), construire das Parallelogramm \(AEGI\), und verlängere noch \(DC\) bis zum Durchschnitte \(F\) mit \(EG\), und \(BC\) bis zum Durchschnitte \(H\) mit \(IG\). Von dem gegebenen Parallelogramme \(AC\), den drei durch diese Construction entstandenen, ihm gleichen und ähnlichen Paralellogrammen\Sic{35} \(BF\), \(CG\), \(DH\), und von dem aus allen vier zusammengesetzten Parallelogramme \(AG\) seien die Schwerpuncte der Reihe nach \(P\), \(Q\), \(R\), \(S\), \(T\), so hat man, weil bei der hier immer vorausgesetzten gleichförmigen Dichtigkeit die Masse jeder dieser Flächen ihrem Inhalte proportional ist:
\[p+q+r+s=4t;\]
und weil sämmtliche fünf Parallelogramme einander ähnliche und parallel liegende Figuren sind, und die Puncte \(A\), \(B\), \(C\), \(D\), \(A\) ebenso, wie \(P\), \(Q\), \(R\), \(S\), \(T\), in ihnen auf ähnliche Weise liegen:
\[p-a=q-b=r-c=s-d=\frac{1}{2}(t-a).\]

Drückt man hiermit in voriger Gleichung die Werthe von \(q\), \(r\), \(s\), \(t\) durch \(p\), \(a\), \(b\), \(c\), \(d\) aus, so kommt:
\[p=\frac{1}{4}(a+b+c+d).\]

\emph{Der Schwerpunct eines Parallelogramms wird mithin ebenso gefunden, wie der Schwerpunct von vier an den vier Ecken der Figur angebrachten einander gleichen Massen und ist daher der gemeinschaftliche Mittelpunct der beiden Diagonalen}, also auch einerlei mit dem Schwerpuncte zweier an den zwei Endpuncten einer Diagonale befindlichen gleichen Massen, d. i.
\[p=\frac{1}{2}(a+c)=\frac{1}{2}(b+d).\]

3) Den Schwerpunct eines Parallelepipedums zu finden. --- Indem man die drei in einer Ecke des Körpers zusammenstossenden Kanten verlängert, bis die Verlängerungen den Kanten selbst gleich werden, und auf ganz ähnliche Art, wie vorhin, weiter verfährt, ergibt sich, dass \emph{der Schwerpunct eines Parallelepipedums der gemeinschaftliche Mittelpunct der drei\Sic{36} Diagonalen, also einerlei mit dem Schwerpuncte aller acht Ecken ist, wenn diese als gleichschwere Puncte betrachtet werden.}

\Figs{\OneFig{MB3_162.34}{34}}
4) Den Schwerpunct einer Dreiecksfläche \(ABC\) (vergl. \Go{or-fig-MB3_162.34}{Fig. 34}) zu finden. --- Man halbire die Seiten \(BC\), \(CA\), \(AB\) resp. in \(D\), \(E\), \NFolio{MB3}{163}\(F\) und ziehe \(DE\), \(EF\). Hiermit hat man die drei einander ähnlichen und parallel liegenden Dreiecke \(AFE\), \(EDC\), \(ABC\), deren Lineardimensionen sich wie \(1:1:2\) verhalten, und in denen resp. \(A\), \(E\), \(A\) ähnliche\Sic{37} liegende Puncte sind. Nennt man daher \(Q\), \(R\), \(S\) die Schwerpuncte dieser Dreiecke und \(P\) den Schwerpunct des Parallelogramms \(BE\), so verhält sich nach Archimedes' Grundsatz
\[q-a:r-e:s-a=1:1:2,\]
also
\[q-a=r-e=\frac{1}{2}(s-a),\]
folglich
\[q+r=s+e;\]
auch ist nach 2)
\[p=\frac{1}{2}(b+e).\]

Nach \Go{or-1.1-s111}{§. 111} aber ist, weil sich die Figuren \(BE\), \(AFE\), \(EDC\) und das aus ihnen zusammengesetzte Dreieck \(ABC\) ihrem Inhalte nach wie \(2:1:1:4\) verhalten:
\[2p+q+r=4s.\]

Eliminirt man hieraus \(p\), \(q\), \(r\), so kommt:
\[b+2e=3s,\]
und, weil \(E\) der Mittelpunct von \(CA\), und daher
\[2e=c+a\]
ist:
\[s=\frac{1}{3}(a+b+c).\]

\emph{Der Schwerpunct einer Dreiecksfläche ist daher einerlei mit dem Schwerpuncte der drei Ecken des Dreiecks, diese als gleichschwere Puncte betrachtet, also einerlei mit dem Puncte, von welchem aus das Dreieck sich in drei einander gleiche Theile theilen lässt.}

5) Den Schwerpunct eines dreiseitigen Prisma \(ABCA''B''C''\) zu finden. --- Man halbire (vergl. \Go{or-fig-MB3_162.34}{Fig. 34}) die parallelen Seitenkanten \(AA''\), \(BB''\), \(CC''\) in \(A'\), \(B'\), \(C'\) und die Seiten der drei einander gleichen und ähnlichen und parallel liegenden Dreiecke \(ABC\); \(A'B'C'\); \(A''B''C''\) in \(D\), \(E\), \(F\); \(D'\), \(E'\), \(F'\); \(D''\), \(E''\), \(F''\). Hiermit kann man das Prisma, dessen Inhalt man gleich \(8\) setze, und dessen Schwerpunct \(S\) heisse, zerlegen: in ein Parallelepipedum \(BE''\), dessen Inhalt gleich \(4\) ist, und dessen Schwerpunct \(P\) sei, und in vier dem gegebenen Prisma ähnliche und mit ihm parallel liegende Prismen
\[AFEA'F'E',\quad EDCE'D'C',\quad A'F'E'A''F''E'',\quad E'D'C'E''D''C'',\]
die insgesammt einerlei Inhalt gleich \(1\) haben, und deren Schwerpuncte resp. \(Q\), \(R\), \(Q'\), \(R'\) seien. In diesen vier Prismen sind resp. \NFolio{MB3}{164}\(A\), \(E\), \(A'\), \(E'\) mit dem Puncte \(A\) des gegebenen Prisma ähnlich liegende Puncte, und man hat daher dem Grundsatze zufolge:
\[q-a=r-e=q'-a'=r'-e'=\frac{1}{2}(s-a),\]
mithin
\[q+r+q'+r'=2s-a+e+a'+e'=2s+2e',\]
weil die Linien \(AE'\) und \(EA'\) sich in ihren Mittelpuncten schneiden, und daher
\[a+e'=a'+e\]
ist.

Da ferner der Schwerpunct \(P\) des Parallelepipedums \(BE''\) der Mittelpunct der Linie \(BE''\), folglich auch der Linie \(B'E'\) ist, so hat man:
\[p=\frac{1}{2}(b'+e').\]

Sodann ist nach \Go{or-1.1-s111}{§. 111}:
\[4p+q+q'+r+r'=8s.\]

Hieraus folgt nach Elimination von \(p\), \(q\), \(q'\), \(r\), \(r'\) mittelst der vorigen Gleichungen:
\[4e'+2b'=6s,\]
und weil
\[\begin{gathered}2e'=c'+a',\\ s=\frac{1}{3}(a'+b'+c'),\end{gathered}\]
oder weil
\[2a'=a+a'',\]
etc.,
\[s=\frac{1}{6}(a+b+c+a''+b''+c'').\]

\emph{Der Schwerpunct eines dreiseitigen Prisma fällt daher zusammen mit dem Schwerpuncte seiner sechs Ecken, also auch mit dem Mittelpuncte der Linie, welche die Schwerpuncte der zwei parallelen Flächen des Prisma verbindet.}

6) Den Schwerpunct einer dreiseitigen Pyramide \(ABCD\) (vergl. \Go{or-fig-MB3_164.35}{Fig. 35}) zu finden. --- Man halbire die sechs Kanten \(AD\), \(BD\), \(CD\), \(BC\), \(CA\), \(AB\) in \(E\), \(F\), \(G\), \(H\), \(I\), \(K\) und lege die drei Ebenen \(EFG\), \(EIK\), \(EGHK\). Hierdurch wird die Pyramide \(ABCD\) in zwei ihr ähnliche und mit ihr parallel liegende Pyramiden \(AKIE\), \(EFGD\) und in zwei dreieckige Prismen \(BKHFEG\), \(HGCKEI\) zerlegt, welche vier Körper dem Inhalte nach sich zu einander und zu der gegebenen Pyramide wie \NFolio{MB3}{165}\(1:1:3:3:8\) verhalten. Sind daher \(P\), \(Q\), \(R\), \(S\), \(T\) die Schwerpuncte aller dieser fünf Körper, so haben wir zuerst
\[p+q+3r+3s=8t;\]
sodann, weil \(A\), \(E\), \(A\) resp. in den Pyramiden \(AKIE\), \(EFGD\), \(ABCD\) ähnlich liegende Puncte sind:
\[p-a=q-e=\frac{1}{2}(t-a),\]
folglich
\[p+q=t+e,\]
und endlich nach dem Vorigen:
\[\begin{aligned}r&=\frac{1}{6}(b+f+e+h+g+k),\\ s&=\frac{1}{6}(c+i+e+h+g+k).\end{aligned}\]

\Figs{\OneFig{MB3_164.35}{35}}
Es ist aber
\[b+d=2f,\quad a+c=2i,\quad \text{u. s. w.},\]
folglich
\[a+b+c+d=2f+2i=2e+2h=2g+2k,\]
und daher, wenn wir jede dieser vier einander gleichen Summen gleich \(4u\) setzen:
\[r+s=\frac{1}{6}(b+c+10u)=\frac{1}{6}(2h+10u).\]

Mit diesen Werthen für \(p+q\) und \(r+s\) wird nun die zuerst stehende Gleichung:
\[8t=t+e+h+5u=t+7u,\]
folglich
\[t=u=\frac{1}{4}(a+b+c+d).\]

\emph{Der Schwerpunct einer dreiseitigen Pyramide ist daher einerlei mit dem Schwerpuncte ihrer vier Ecken, also mit dem Puncte, von welchem aus sie in vier gleiche Theile getheilt werden kann}\Fn{Auf ähnliche Art, wie hier, hat bereits \Sp{Poinsot} in seinen \emph{Élémens de Statique, 4ème edit.}, p. 180 und p. 186 den Schwerpunct des Dreiecks, des Prisma und der Pyramide zu finden gelehrt.}.

\SecKey{1.1-s113}§. 113. Nachdem wir somit den Schwerpunct eines Dreiecks und einer dreiseitigen Pyramide zu finden gelernt haben, ist es nun leicht, von jeder anderen mit geraden Linien begrenzten Ebene und jedem anderen mit Ebenen begrenzten Körper den Schwerpunct zu bestimmen, da sich \NFolio{MB3}{166}alle diese Figuren durch Diagonallinien und Diagonalflächen in Dreiecke und Pyramiden zerlegen lassen.

\Figs{\OneFig{MB3_165.36}{36}}
Werde z. B. der Schwerpunct des ebenen Vierecks \(ABCD\) (vergl. \Go{or-fig-MB3_165.36}{Fig. 36} auf p. 165) gesucht. --- Man theile das Viereck durch die Diagonale \(AC\) in die zwei Dreiecke \(ABC\), \(CDA\) und bestimme nach dem Vorigen ihre Schwerpuncte, welche \(P\), \(Q\) seien. Der Schwerpunct des Vierecks ist alsdann der Mittelpunct zweier parallelen auf \(P\), \(Q\) wirkenden und den Dreiecksflächen \(ABC\), \(CDA\) proportionalen Kräfte. Theilt man daher die Gerade \(PQ\) in \(R\) so, dass
\[PR:RQ=CDA:ABC,\]
so wird \(R\) der gesuchte Schwerpunct sein (\Go{or-1.1-s105}{§. 105}).

Hiernach kann man auch, wenn die Abstände der Ecken des Vierecks von irgend einer Ebene gegeben sind, den Abstand des Schwerpuncts von der Ebene finden. Es ist nämlich, wenn wir diese Abstände, wie in \Go{or-1.1-s112}{§. 112}, mit den Buchstaben des kleinen Alphabets bezeichnen, welche den grossen Buchstaben entsprechen, womit die Puncte benannt sind:
\[\EqKey{or-eq-837-1}3p=a+b+c,\quad 3q=a+c+d\tag{1}\]
und
\[ABCD.r=ABC.p+CDA.q,\]
oder, wenn man die vier Dreiecke \(EAB\), \(EBC\), \(ECD\), \(EDA\), in welche das Viereck durch seine Diagonalen getheilt wird, resp. gleich \(f\), \(g\), \(h\), \(i\) setzt und erwägt, dass sich
\[ABCD:ABC:CDA=DAB:EAB:EDA=i+f:f:i\]
verhalten:
\[(i+f)r=fp+iq,\]
und wenn man hierin für \(p\) und \(q\) ihre Werthe aus \Go{or-eq-837-1}{(1)} setzt:
\[\EqKey{or-eq-837-2}(i+f)(3r-a-c)=fb+id.\tag{2}\]

Gleicherweise findet sich:
\[\EqKey{or-eq-838-3}(f+g)(3r-b-d)=gc+fa.\tag{3}\]

Durch Verbindung dieser zwei Gleichungen kann man den Abstand \(r\) auch durch drei der vier Abstände \(a\), \(b\), \(c\), \(d\) allein ausdrücken und damit noch zu anderen nicht uninteressanten Folgerungen gelangen. Um z. B. \(a\) zu eliminiren, schreibe man zuerst statt der Gleichung \Go{or-eq-838-3}{(3)}, weil
\[f:g=i:h=f+i:g+h\]
ist:
\[(f+g+h+i)(3r-b-d)=(g+h)c+(i+f)a.\]

\NFolio{MB3}{167}Hiervon die Gleichung \Go{or-eq-837-2}{(2)} abgezogen, kommt:
\[3(g+h)r=(g+h+i)b+(g+h-i-f)c+(f+g+h)d,\]
d. h. \(R\) ist der Mittelpunct dreier paralleler Kräfte, welche \(B\), \(C\), \(D\) zu Angriffspuncten haben und den Coëfficienten von \(b\), \(c\), \(d\) in dieser Gleichung proportional sind. Nach \Go{or-1.1-s106}{§. 106}, \emph{c} verhalten sich folglich die Dreiecke
\[RBC:RCD=f+g+h:g+h+i.\]

Setzen wir daher noch die Dreiecke \(RAB\), \(RBC\), \(RCD\), \(RDA\), welche der Schwerpunct des Vierecks mit den Seiten des letzteren bildet, resp. gleich \(F\), \(G\), \(H\), \(I\), und die Vierecksfläche gleich \(V\), so verhalten sich
\[G:H=V-i:V-f\]
und ebenso
\[H:I:F=V-f:V-g:V-h,\]
folglich
\[F:F+G+H+I=V-h:4V-(f+g+h+i).\]
Es ist aber
\[F+G+H+I=f+g+h+i=V;\]
mithin
\[F=\frac{1}{3}(V-h),\]
und auf gleiche Art
\[G=\frac{1}{3}(V-i),\quad H=\frac{1}{3}(V-f),\quad I=\frac{1}{3}(V-g),\]
oder
\[F=\frac{1}{3}(i+f+g),\quad G=\frac{1}{3}(f+g+h),\quad \text{etc.},\]
woraus noch
\[F+G-f-g=\frac{1}{3}(h+i-f-g),\]
d. i
\[RCA=\frac{1}{3}(ABC-CDA)\]
folgt.

\emph{Der Schwerpunct einer Vierecksfläche liegt demnach so, dass immer das Dreieck, welches er mit einer Seite des Vierecks bildet, dem dritten Theil der Summe der drei Dreiecke gleich ist, welche der Durchschnitt der Diagonalen mit derselben Seite und den zwei angrenzenden Seiten macht; oder} (weil \(3F+h=V\) ist) \emph{dass das Dreieck des Schwerpuncts mit einer Seite, dreimal genommen, und dazu das Dreieck des Diagonalendurchschnitts mit der gegenüberliegenden Seite addirt, die Fläche des ganzen Vierecks ausmacht. Auch ist das Dreieck des Schwerpuncts mit der einen Diagonale gleich dem dritten Theile des Unterschieds zwischen den zwei Dreiecken, in welche das Viereck durch die Diagonale getheilt wird.}

\NFolio{MB3}{168}Noch eine merkwürdige Relation besteht zwischen den vier Dreiecken \(F\), \(G\), \(H\), \(I\) selbst, welche der Schwerpunct mit den vier Seiten des Vierecks bildet. Man erhält diese Relation, wenn man in der Proportion \(f:g=i:h\) für \(f\), \(g\), \(i\), \(h\) ihre Werthe \(V-3H\), \(V-3I\), \(V-3G\), \(V-3F\) setzt. Hiermit kommt:
\[V(F+H-G-I)=3(FH-GI).\]
Wegen
\[V=F+G+H+I\]
reducirt sich dieses auf:
\[F^{2}-FH+H^{2}=G^{2}-GI+I^{2},\]
eine Gleichung, welcher man auch die Form geben kann:
\[\begin{gathered}(F+G+H+I)(F-G+H-I)\\ +3(F+G-H-I)(F-G-H+I)=0.\end{gathered}\]

\Sp{Zusatz}. Die in voriger Rechnung gefundene Gleichung:
\[RCA=\frac{1}{3}(ABC-CDA)\]
kann sehr einfach auch folgendergestalt hergeleitet werden. --- Es verhält sich
\[PR:RQ=DAC:BCA,\]
und weil
\[DAC=3QAC\text{ und }BCA=3PCA\]
ist (\Go{or-1.1-s112}{§. 112}, 4):
\[PR:RQ=QAC:PCA=MQ:PM,\]
wenn \(PQ\) von der Diagonale \(AC\) in \(M\) geschnitten wird. Aus letzterer Proportion folgt aber unmittelbar:
\[PR=MQ,\]
mithin
\[RM=PM-MQ\]
und
\[RCA=PCA-QAC=\frac{1}{3}(BCA-DAC),\]
wie zu erweisen war.

Zugleich sieht man aus der Gleichung \(PR=MQ\), wie man aus den Schwerpuncten \(P\) und \(Q\) der beiden Dreiecke \(ABC\) und \(CDA\) den Schwerpunct \(R\) des Vierecks auf das einfachste bestimmen kann.

\NFolio{MB3}{169}\Head{\HeadMark{1.1-h846}{II. Von dem Mittelpuncte nicht paralleler in einer Ebene wirkender Kräfte}II. Von dem Mittelpuncte nicht paralleler in einer Ebene wirkender Kräfte.}
\SecKey{1.1-s114}§. 114. Streng genommen, hat nur ein System \Sp{paralleler} Kräfte einen Mittelpunct. Indessen lässt sich auch bei einem Systeme \Sp{nicht paralleler, in einer Ebene wirkender} Kräfte ein Mittelpunct angeben, wenn nur die Aenderung der Lage des Körpers der Bedingung unterworfen wird, dass die Ebene der Kräfte sich parallel bleibt, und daher der Körper nur um eine auf dieser Ebene normale Axe gedreht werden kann, während die Axe selbst entweder unbewegt gelassen, oder parallel mit sich fortgeführt wird. Dass bei einer so bedingten Lageänderung des Körpers, und wenn die Kräfte auf ihre anfänglichen Angriffspuncte parallel mit ihren anfänglichen Richtungen zu wirken fortfahren, die Resultante der Kräfte, wenn sie anders eine solche haben, immerfort demselben Puncte des Körpers begegnet; dass folglich, wenn dieser Punct unbeweglich gemacht wird, die Kräfte bei jeder Lage, in die der Körper durch Drehung um eine durch den Punct gehende und auf jener Ebene normale Axe gebracht werden kann, sich das Gleichgewicht halten: dies wird aus nachstehenden Betrachtungen ohne Mühe erhellen.

\SecKey{1.1-s115}§. 115. Seien \(PA\) und \(QA\) (vergl. \Go{or-fig-MB3_169.37}{Fig. 37}) zwei in einer Ebene liegende und sich in \(A\) schneidende Richtungen zweier Kräfte; \(P\) und \(Q\) die Angriffspuncte der Kräfte und \(TA\) die Richtung der Resultante derselben. Ob nun die zwei Kräfte auf die Puncte \(P\) und \(Q\) des Körpers parallel mit ihren jetzigen Richtungen fortwirken, während der Körper um einen beliegen\Sic{38} Winkel \(\alpha\) um eine auf der Ebene \(PQA\) normale Axe gedreht wird, oder ob man den Körper in Ruhe lässt, dagegen aber die Richtungen \(PA\) und \(QA\) um die Angriffspuncte \(P\) und \(Q\) nach der, der vorigen entgegengesetzten, Seite, jede um denselben Winkel, gleich \(\alpha\), in der Ebene dreht, ist hinsichtlich der gegenseitigen \NFolio{MB3}{170}Lage des Körpers und der Richtungen der Kräfte offenbar einerlei. Es geschehe das Letztere, so bleibt die Grösse des Winkels von \(QA\) mit \(PA\) unverändert, und die Spitze \(A\) desselben beschreibt einen durch die Puncte \(P\) und \(Q\) gehenden Kreis. Da also die Intensitäten der beiden Kräfte und die Winkel ihrer Richtungen unverändert bleiben, so werden auch die Intensität der Resultante und die Winkel \(TAP\), \(TAQ\) der Resultante mit den beiden Kräften sich nicht ändern. Ist daher \(T\) der Durchschnitt der Resultante mit dem Kreise beim Anfange der Drehung, so wird auch fernerhin die Resultante den Kreis in \(T\) treffen, indem der Bogen \(PT\) das Doppelte des constanten Winkels \(PAT\) misst. Die Resultante wird sich daher um denselben Winkel \(\alpha\) und nach derselben Seite, wie jede der beiden Kräfte, um den Punct \(T\) drehen; \(T\) wird folglich der Mittelpunct der beiden Kräfte sein.

\Figs{\OneFig{MB3_169.37}{37}}
\emph{Sind demnach in einer Ebene zwei Kräfte und ihre Angriffspuncte gegeben, so findet sich der Mittelpunct der Kräfte als der Durchschnitt ihrer Resultante mit dem durch die Angriffspuncte und den Durchschnitt der Richtungen der beiden Kräfte zu beschreibenden Kreise.}

Sind die zwei Kräfte mit einander parallel, so liegt ihr Durchschnittspunct unendlich entfernt, der zu beschreibende Kreis wird unendlich gross, und der Bogen desselben durch die beiden Angriffspuncte verwandelt sich in eine gerade Linie, so dass, wie wir bereits im Obigen (\Go{or-1.1-s105}{§. 105}) sahen, von zwei parallelen Kräften der Mittelpunct mit den beiden Angriffspuncten in einer Geraden liegt.

Es erhellt nun leicht, wie auch von drei und mehreren Kräften in einer Ebene der Mittelpunct gefunden werden kann. --- Seien \(p\), \(q\), \(r\) drei solcher Kräfte und \(P\), \(Q\), \(R\) ihre Angriffspuncte. Man suche erstlich von \(p\) und \(q\) die Resultante \(t\) und den in ihr liegenden Mittelpunct \(T\). Man suche zweitens von den Kräften \(t\) und \(r\), deren Angriffspuncte \(T\) und \(R\) sind, die Resultante \(s\) und den in ihr befindlichen Mittelpunct \(S\), so wird \(S\) auch der Mittelpunct der drei Kräfte \(p\), \(q\), \(r\) sein. Denn werden sämmtliche Kräfte \(p\), \(q\), \(r\), \(t\), \(s\) um die Puncte \(P\), \(Q\), \(R\), \(T\), \(S\) um gleiche Winkel nach einerlei Seite in der Ebene gedreht, --- als welches mit der Drehung des Körpers nach der entgegengesetzten Seite auf eins hinauskommt, --- so sind auch nach dieser Drehung \(p\) und \(q\) noch gleichwirkend mit \(t\), und \(t\) und \(r\) gleichwirkend mit \(s\), folglich auch \(p\), \(q\), \(r\) gleichwirkend mit \(s\); folglich \(S\) der zu bestimmende Mittelpunct. --- Hat man vier Kräfte mit ihren Angriffspuncten, so wird die Resultante und der Mittelpunct von dreien dieser Kräfte in Verbindung mit der vierten Kraft und ihrem Angriffspuncte die Resultante und den Mittelpunct aller vier Kräfte geben, u. s. w.

\NFolio{MB3}{171}\emph{Jedes System von Kräften in einer Ebene, welches auf eine Kraft reducirbar ist, hat demnach einen Mittelpunct;}

oder, wie wir diesen Satz auch noch ausdrücken können:

\emph{Sind von mehreren Kräften in einer Ebene, welche eine einfache Resultante haben, die Intensitäten, die Winkel, welche ihre Richtungen mit einander bilden, und in der Richtung einer jeden irgend ein Punct gegeben, so kann man daraus die Intensität der Resultante, den Winkel ihrer Richtung mit jeder der ersteren Richtungen und einen in ihrer Richtung liegenden Punct finden,} --- nämlich den Mittelpunct des Systems, wenn erstere Puncte als die Angriffspuncte der Kräfte genommen werden.

\SecKey{1.1-s116}§. 116. Ebenso, wie ein System von parallelen Kräften, hat auch ein System von Kräften in einer Ebene nur einen Mittelpunct. Denn gäbe es noch einen zweiten, so müsste die Resultante des Systems nicht nur sie beide enthalten, sondern auch, nachdem sie das einmal um den einen, das anderemal um den anderen nach einerlei Seite zu um einerlei Winkel von beliebiger Grösse gedreht worden wäre, in beiden Fällen einerlei Wirkung haben; welches nicht möglich ist. In welcher Ordnung man daher auch die Kräfte nach und nach mit einander verbindet, um zu ihrem Mittelpuncte zu gelangen, so muss zuletzt doch immer derselbe Punct gefunden werden. Diese Bemerkung kann uns zur Entdeckung mehrerer geometrischer Sätze führen.

Seien, um dieses nur an dem einfachsten Beispiele zu zeigen, \(p\), \(q\), \(r\) drei Kräfte in einer Ebene, \(AD\), \(AB\), \(CB\) (vergl. \Go{or-fig-MB3_171.38_a}{Fig. 38}, \emph{a}) ihre Richtungen und die Puncte \(P\), \(Q\), \(R\) dieser Linien die Angriffspuncte der Kräfte. Von \(p\) und \(q\) sei \(t\) die Resultante und \(AC\) ihre Richtung; von \(t\) und \(r\) sei \(s\) die Resultante und \(DC\) ihre Richtung; also \(s\) auch die Resultante von \(p\), \(q\), \(r\).

\Figs{\OneFig{MB3_171.38_a}{38, a}}
\NFolio{MB3}{172}Um nun den in \(DC\) liegenden Mittelpunct von \(p\), \(q\), \(r\) zu finden, beschreibe man erstlich durch \(P\), \(Q\) und \(A\) einen Kreis, welcher \(AC\) noch in \(T\) schneide, und es wird \(T\) der Mittelpunct von \(p\) und \(q\), oder der Angriffspunct von \(t\) sein. Man beschreibe ferner einen Kreis durch \(T\), \(R\) und \(C\), so wird sein Durchschnitt \(S\) mit \(DC\) der Mittelpunct von \(t\) und \(r\), d. i. von \(p\), \(q\) und \(r\), also der gesuchte, sein.

Es lässt sich aber dieser Mittelpunct noch auf zwei andere Arten bestimmen. --- Da die vier Kräfte \(p\), \(q\), \(r\), \(-s\) im Gleichgewichte sind, so ist die Resultante von \(q\) und \(r\), welche \(u\) heisse, einerlei mit der Resultante von \(-p\) und \(s\), und die gemeinschaftliche Richtung beider ist \(DB\). Bezeichnet ferner \(E\) den Durchschnitt von \(AD\) mit \(CB\), und \(F\) den Durchschnitt von \(AB\) mit \(DC\), so geht die Resultante von \(p\) und \(r\), welche man \(v\) nenne, durch \(E\), und die Resultante von \(-q\) und \(s\) durch \(F\); und da wegen des gedachten Gleichgewichtes auch diese zwei Resultanten identisch sind, so ist \(EF\) ihre gemeinschaftliche Richtung.

Indem man nun zuerst \(q\) und \(r\) zu \(u\) vereinigt und hierauf \(u\) und \(p\) zu \(s\) zusammensetzt, beschreibe man einen Kreis durch \(Q\), \(R\), \(B\), welcher \(DB\), als die Richtung von \(u\), in \(U\), dem Mittelpuncte von \(q\) und \(r\), treffe, und einen Kreis durch \(U\), \(P\), \(D\), welcher \(DC\) ebenfalls in \(S\) schneiden wird.

Endlich kann man auch von den drei Kräften \(p\), \(q\), \(r\) zuerst \(p\) mit \(r\) zu \(v\), und alsdann \(v\) mit \(q\) zu \(s\) verbinden. Man beschreibe deshalb durch \(P\), \(R\), \(E\) einen Kreis, welcher \(EF\), als die Richtung von \(v\), in \(V\) schneide, so ist \(V\) der Mittelpunct von \(p\) und \(r\); und es wird ein durch \(V\), \(Q\) und \(F\) gelegter Kreis der \(DC\) gleicherweise in \(S\) begegnen.

Erwägen wir nun noch, dass die drei Richtungen von Kräften, \(AD\), \(AB\), \(CB\), und die in ihnen liegenden Puncte \(P\), \(Q\), \(R\), sowie die Richtungen \(CA\), \(DB\) der durch \(A\) und \(B\) gehenden Resultanten ganz nach Belieben genommen werden können, so liefert uns die Zusammennahme der drei verschiedenen Arten, den Punct \(S\) zu finden, folgendes Theorem:

\emph{Hat man ein ebenes Viereck \(ABCD\) und beschreibt zwei Kreise, den einen durch \(A\), den anderen durch \(C\), welche die Diagonale \(AC\) in einem und demselben Puncte \(T\) schneiden, und nennt man \(P\), \(Q\) die Durchschnitte des ersteren Kreises mit den Seiten \(DA\), \(AB\), und \(R\), \(S\) die Durchschnitte des letzteren mit \(BC\), \(CD\): so schneiden auch die Kreise \(QBR\) und \(SDP\) die Diagonale \(BD\) in einem und demselben Puncte \(U\); und wenn man die Durchschnitte von \(DA\) mit \(BC\) und} \NFolio{MB3}{173}\emph{von \(AB\) mit \(CD\), \(E\) und \(F\) nennt, so gehen auch die Kreise \(PER\) und \(QSF\) durch einen und denselben Punct \(V\) der Diagonale \(EF\).}

Diese Figur besitzt aber noch eine merkwürdige Eigenschaft.

\emph{Es schneiden sich nämlich sämmtliche sechs durch \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) gelegten Kreise in einem und demselben Puncte \(Z\), und sind die Bögen \(ZA\), \(ZB\), \(\ldots\), \(ZF\) dieser Kreise, alle von \(Z\) aus nach derselben Seite zu genommen, einander ähnlich.}

Um dieses einzusehen, wollen wir uns sämmtliche sieben Linien der Figur, d. i. die Richtungen der Kräfte \(p\), \(q\), \(r\), \(s\) und der Resultanten \(t\), \(u\), \(v\) um ihre Angriffspuncte \(P\), \(Q\), \(R\), \(S\), \(T\), \(U\), \(V\) nach einerlei Seite mit einerlei Winkelgeschwindigkeit sich zu drehen anfangen lassen. Je zwei Kräfte und ihre Resultante (wie \(p\), \(q\) und \(t\), oder \(q\), \(r\) und \(u\)) fahren dabei fort, sich in einem Puncte (\(A\), oder \(B\)) zu schneiden; dieser Punct rückt in dem durch die Angriffspuncte der beiden Kräfte und ihrer Resultante zu legenden Kreise (\(PQT\), oder \(QRU\)) fort, und alle diese Durchschnittspuncte \(A\), \(B\), \(\ldots\) beschreiben, wegen der Gleichheit der Winkelgeschwindigkeiten von \(p\), \(q\), \(\ldots\), in gleichen Zeiten ähnliche Bögen ihrer Kreise und kehren in demselben Zeitpuncte zu ihren anfänglichen Oertern zurück, um ihre Kreisbewegung von Neuem anzufangen.

Sei nun von den zwei Kreisen \(PQT\) und \(QRU\) (vergl. \Go{or-fig-MB3_171.38_a}{Fig. 38}, \emph{b}), welche sich das einemal in \(Q\) schneiden, \(Z\) der zweite Durchschnittspunct, und sei der Punct \(A\) in seinem Kreise \(PQT\) bis \(Z\) gekommen. Weil \(A\), \(Q\), \(B\) immer in gerader Linie, in der Richtung der Kraft \(q\), sind, so muss, wenn \(A\) in \(Z\) ist, der im Kreise \(QRU\) fortgehende Punct \(B\) in der Geraden \(QZ\), also entweder in \(Q\) oder \(Z\) sein. Ist aber \(B\) in \(Q\), so wird die Gerade \(BQ\) eine den Kreis \(QRU\) in \(Q\) Berührende, und \(A\) befindet sich daselbst, wo diese Tangente den Kreis \(PQT\) schneidet, also nicht in \(Z\). Ist daher \(A\) nach \(Z\) gelangt, so muss auch \(B\) gleichzeitig in \(Z\) eingetroffen sein. Alsdann schneiden sich folglich die Richtungen \(AP\), \(AQ\), \(RB\), \(AT\), \(UB\) der Kräfte \(p\), \(q\), \(r\) und ihrer Resultanten \(t\), \(u\), mithin auch die Richtungen von \(v\) und \(s\), als den Resultanten von \(p\), \(r\) und \(p\), \(q\), \(r\), in einem Puncte \(Z\). Nächst \(A\) und \(B\) müssen daher auch die übrigen Durchschnittspuncte \(C\), \(D\), \(E\), \(F\) je zweier Kräfte und ihrer Resultante gleichzeitig in \(Z\) eintreffen. Sämmtliche sechs durch die anfänglichen Oerter von \(A\), \(B\), \(\ldots\), \(F\) gelegten Kreise schneiden sich folglich in einem und demselben \NFolio{MB3}{174}Puncte \(Z\), und die Bögen derselben \(ZA\), \(ZB\), \(\ldots\), \(ZF\) müssen einander ähnlich sein, indem sonst \(A\), \(B\), \(\ldots\), \(F\) nicht gleichzeitig in \(Z\) eintreffen könnten.

\Figs{\OneFig{MB3_173.38_b}{38, b}}
\SecKey{1.1-s117}§. 117. \Sp{Zusätze}. \emph{a}) Während sich die Resultanten \(t\) und \(u\) um ihre Angriffspuncte \(T\) und \(U\) drehen, beschreibt ihr Durchschnittspunct, welcher \(G\) heisse, einen durch \(T\) und \(U\) gehenden Kreis und trifft, wenn \(p\), \(q\), \(r\), \(s\) in \(Z\) zusammenkommen, ebenfalls in \(Z\) ein. Es liegen daher \(T\), \(U\), \(G\) mit \(Z\) ebenfalls in einem Kreise, und es ist der Bogen \(ZG\) den Bögen \(ZA\), \(\ldots\) ähnlich. Wir können hieraus den Schluss ziehen:

\emph{Werden in den drei Seiten \(BG\), \(GA\), \(AB\) eines Dreiecks \(ABG\) (oder in ihren Verlängerungen) nach Belieben drei Puncte \(U\), \(T\), \(Q\) genommen, so schneiden sich die drei Kreise \(ATQ\), \(BQU\), \(GUT\) in einem Puncte \(Z\), und die Bögen \(ZA\), \(ZB\), \(ZG\) dieser Kreise sind einander ähnlich.}

Auf gleiche Weise erhellt, dass, wenn \(AC\), \(EF\) in \(H\) und \(BD\), \(EF\) in \(I\) sich schneiden, die Puncte \(T\), \(V\), \(H\) sowohl, als \(U\), \(V\), \(I\) mit \(Z\) in einem Kreise liegen, und dass die Bögen \(ZH\), \(ZI\) dieser Kreise einander und den Bögen \(ZA\), \(\ldots\) ähnlich sind.

\emph{b}) Da, wenn die Kräfte \(p\), \(q\), \(r\), \(s\), \(t\), \(u\), \(v\) um ihre Angriffspuncte \(P\), \(\ldots\), \(V\) auf die gedachte Weise gedreht werden, die Winkel je zweier Kräfte mit einander sich nicht ändern, und da je drei Kräfte, wie \(p\), \(q\), \(t\), welche sich anfangs in einem Puncte \(A\) schneiden, auch bei der Drehung damit fortfahren, so wird jedes der anfangs von den Kräften gebildeten Dreiecke sich ähnlich bleiben und die Anzahl dieser Dreiecke nicht geändert werden; mithin wird auch das System der Durchschnittspuncte \(A\), \(B\), \(\ldots\), \(G\), \(H\), \(I\), also die ganze Figur, bei der Drehung sich ähnlich bleiben.

Mit dieser neuen Eigenschaft der Figur lässt sich die vorige, dass sämmtliche Kreise, welche die Puncte \(A\), \(\ldots\), \(I\) beschreiben, sich in einem Puncte \(Z\) schneiden, auch folgendergestalt darthun. Da nämlich erwiesenermaassen die zwei Puncte \(A\) und \(B\) gleichzeitig in dem Durchschnitte \(Z\) ihrer Kreise eintreffen, und damit ihr gegenseitiger Abstand gleich Null wird, so müssen dann auch alle übrigen Puncte \(C\), \(D\), \(\ldots\), \(I\) in \(Z\) zusammenkommen, indem sie sonst eine Figur bildeten, welche der anfänglichen nicht ähnlich wäre.

\SecKey{1.1-s118}§. 118. Die so eben aus statischen Betrachtungen erhaltenen geometrischen Sätze führen zu einer besonderen Art von \Sp{Reciprocität zwischen Puncten und Kreisen}, woraus sich umgekehrt \NFolio{MB3}{175}jene anfangs vielleicht überraschenden Sätze auf das Natürlichste herleiten und so weit, als man will, verallgemeinern lassen.

Man habe eine beliebige Anzahl gegebener Puncte \(A\), \(B\), \(C\), \(\ldots\) in einer Ebene. Jeder derselben werde mit noch einem anderen gegebenen Punct \(Z\) der Ebene durch einen Kreis von solcher Grösse verbunden, dass jeder der Bögen \(ZA\), \(ZB\), \(ZC\), \(\ldots\), wenn man ihn in seinem Kreise vom Mittelpuncte des letzteren aus betrachtet und immer nach einer und derselben Seite zu rechnet, einen und denselben gegebenen Winkel gleich \(2\alpha\) misst, und daher alle diese Bögen einander ähnlich sind. Die hiermit vollkommen bestimmte Figur besitzt nun folgende Eigenschaften:

1) Die zwei durch \(A\) und \(B\) gelegten Kreise mögen sich ausser in \(Z\) noch in \(P\) (vergl. \Go{or-fig-MB3_175.39}{Fig. 39}) schneiden, so ist der Winkel
\[ZPA=ZPB=\alpha,\]
und \(P\), \(A\), \(B\) liegen folglich in gerader Linie; d. h. die durch zwei Puncte des Systems geführten Kreise schneiden sich in einem Puncte der jene zwei Puncte verbindenden Geraden.

2) Es werden daher auch, wenn drei Puncte \(A\), \(B\), \(C\) des Systems oder mehrere in einer Geraden liegen, die den Puncten zugehörigen Kreise sich in einem und demselben Puncte \(P\) dieser Geraden schneiden. Jeder Geraden \(AB\) kommt hiernach ein gewisser in ihr liegender Punct \(P\) zu, den wir den \Sp{festen Punct} der Geraden nennen wollen. Er wird gefunden als der Durchschnitt der Geraden \(AB\) mit einer zweiten \(ZP\), welche, durch \(Z\) gelegt, mit der ersteren den constanten Winkel \(\alpha\) nach einerlei Seite zu macht.

\Figs{\OneFig{MB3_175.39}{39}}
3) Seien \(AP\), \(AQ\), \(AB\Sic{39}\), \(\ldots\) mehrere sich in demselben Puncte \(A\) schneidende Geraden und \(P\), \(Q\), \(R\), \(\ldots\) ihre festen Puncte. Der dem Puncte \(A\) zugehörige Kreis muss nun, da \(A\) in einer Geraden liegt, deren fester Punct \(P\) ist, durch \(P\) gehen, und aus ähnlichem Grunde wird er auch die Puncte \(Q\), \(R\), \(\ldots\) treffen. Schneiden sich daher zwei oder mehrere Gerade in einem Puncte \(A\), so liegt dieser Punct mit den festen Puncten der Geraden und dem Puncte \(Z\) in dem dem Puncte \(A\) zugehörigen Kreise; oder mit anderen Worten: der einem Puncte zugehörige Kreis schneidet alle durch den Punct gehenden Geraden in ihren festen Puncten.

4) Man lasse jetzt sämmtliche Puncte \(A\), \(B\), \(C\), \(\ldots\) des Systems \NFolio{MB3}{176}in ihren Kreisen nach einerlei Seite sich gleichmässig fortbewegen, so dass jeder in derselben Zeit denselben Theil seines Kreises zurücklegt, und alle gleichzeitig in ihren anfänglichen Stellen wieder eintreffen. Weil \(ZA\), \(ZB\), \(\ldots\) ähnliche Bögen sind, so werden sie auch bei der Bewegung einander ähnlich bleiben, also gleichzeitig gleich Null werden, d. h. sämmtliche Puncte \(A\), \(B\), \(C\), \(\ldots\) werden zu gleicher Zeit nach \(Z\) kommen.

Aus der Aehnlichkeit der Bögen \(ZA\) und \(ZB\) wurde in 1) der Durchgang der Geraden \(AB\) durch den Durchschnitt \(P\) der Kreise durch \(A\) und \(B\) geschlossen. Es wird daher auch bei der Bewegung die \(AB\) den Punct \(P\) zu treffen fortfahren, d. h. die \(AB\), und eben so jede andere zwei Puncte des Systems verbindende Gerade, wird sich um ihren festen Punct drehen.

Hieraus folgt weiter, dass das Dreieck \(ZAB\) sich fortwährend ähnlich bleibt. Denn der Nebenwinkel von \(ZAB\) wird von dem Bogen \(\frac{1}{2}PZ\) des Kreises durch \(A\), und der Winkel \(ZBA\) von dem Bogen \(\frac{1}{2}PZ\) des Kreises durch \(B\) gemessen. Auf gleiche Art bleibt auch jedes der Dreiecke \(ZBC\), \(ZAC\), etc. sich ähnlich. Mithin wird auch das ganze System des ruhenden Punctes \(Z\) und der sich bewegenden \(A\), \(B\), \(C\), \(\ldots\) nur der Grösse, nicht der Form nach, sich ändern. Dieses System schwindet beim Eintreffen der \(A\), \(B\), \(\ldots\) in \(Z\) in einen Punct zusammen und wird am grössten, wenn jeder der Puncte \(A\), \(B\), \(\ldots\) sich in seinem Kreise von \(Z\) um den Durchmesser des Kreises entfernt hat. Da alsdann die Mittelpuncte der Linien \(ZA\), \(ZB\), \(\ldots\) mit den Mittelpuncten der Kreise zusammenfallen, so folgt, dass auch das System der Mittelpuncte der Kreise eine dem System der Puncte \(A\), \(B\), \(\ldots\) ähnliche Figur bildet, und dass in beiden \(Z\) ein ähnlich liegender Punct ist.

\SecKey{1.1-s119}§. 119. Bei der jetzt betrachteten Figur wurden die Puncte \(A\), \(B\), \(C\), \(\ldots\), so wie der Punct \(Z\) und der Winkel \(2\alpha\), beliebig angenommen und damit die Kreise durch \(A\), \(B\), \(C\), \(\ldots\) construirt. Statt des Punctes \(Z\) und des Winkels \(2\alpha\) können wir aber auch zwei von den Kreisen als zum Theil beliebig gegeben setzen und daraus die übrigen zu bestimmen suchen.

Sei demnach in einer Ebene ein System von Puncten \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) (vergl. \Go{or-fig-MB3_176.40}{Fig. 40}) gegeben und werde

\Figs{\OneFig{MB3_176.40}{40}}
1) durch \(A\) willkürlich ein Kreis beschrieben, den man als den \NFolio{MB3}{177}dem Puncte \(A\) zugehörigen betrachte. Er schneide die Geraden \(AB\), \(AC\), \(AD\), \(AE\), \(\ldots\) in Puncten, die ich mit \(A.B\), \(A.C\), \(A.D\), \(A.E\) bezeichnen will, und welche die festen Puncte dieser Linien sein werden. --- Der durch \(B\) zu beschreibende Kreis muss ausserdem noch durch den Punct \(A.B\) und den im Kreise durch \(A\) liegenden Punct \(Z\) gehen. Man beschreibe daher

2) durch \(B\) und \(A.B\) willkürlich einen zweiten Kreis und nenne \(Z\) den Durchschnitt desselben mit dem Kreise durch \(A\). Die Durchschnitte \(B.C\), \(B.D\), \(B.E\), \(\ldots\) des Kreises durch \(B\) mit den Linien \(BC\), \(BD\), \(BE\), \(\ldots\) sind die festen Puncte dieser Linien.

3) Der Kreis für den Punct \(C\) muss ausser \(C\) noch die schon erhaltenen Puncte \(A.C\), \(B.C\), \(Z\) treffen und ist hierdurch mehr als vollkommen bestimmt. Dies gibt, wie man leicht wahrnimmt, den schon in \Go{or-1.1-s117}{§. 117}, \emph{a} gefundenen Satz. --- Treffe der Kreis durch \(C\) die Geraden \(CD\), \(CE\), \(\ldots\) in \(C.D\), \(C.E\), \(\ldots\), als den festen Puncten dieser Linien, so liegen nunmehr

4) die fünf Puncte \(D\), \(A.D\), \(B.D\), \(C.D\), \(Z\) in einem Kreise, in dem, welcher dem Puncte \(D\) zugehört, und wir haben damit den in \Go{or-1.1-s116}{§. 116} vom Vierecke bemerkten Satz wiedergefunden. --- Der Kreis durch \(D\) treffe die Linien \(DE\), \(\ldots\) in \(D.E\), \(\ldots\), so müssen

5) die sechs Puncte \(E\), \(A.E\), \(B.E\), \(C.E\), \(D.E\), \(Z\) in einem Kreise liegen. Dies ist der Kreis für den Punct \(E\), von dem man auf ähnliche Art zu den Kreisen der noch übrigen Puncte fortgeht. --- Das damit gewonnene allgemeine Resultat kann etwa folgendergestalt ausgedrückt werden:

\emph{Hat man ein System von Puncten in einer Ebene, und verbindet sie paarweise durch gerade Linien, so kann man in jeder dieser Linien noch einen Punct angeben, dergestalt, dass alle die letzteren Puncte, welche in Linien liegen, die von einem und demselben Puncte des Systems ausgehen, mit diesem Puncte selbst immer in einem Kreise enthalten sind. Drei der Puncte, welche in Linien liegen, die nicht alle drei von demselben Puncte des Systems ausgehen, können willkürlich genommen werden. Alle die gedachten Kreise schneiden sich übrigens noch in einem Puncte, und die Bögen derselben von diesem Puncte bis zu den Puncten des Systems sind insgesammt einander ähnlich.}

\SecKey{1.1-s120}§. 120. Bei der Construction, wodurch in \Go{or-1.1-s115}{§. 115} der Mittelpunct eines Systems von Kräften in einer Ebene gefunden wurde, gibt es einige noch nicht erwähnte Beziehungen, welche uns, den Mittelpunct noch auf eine andere Weise zu finden, in Stand setzen.

Seien, wie in \Go{or-1.1-s115}{§. 115}, \(PA\), \(QA\), \(TA\) (vergl. \Go{or-fig-MB3_169.37}{Fig. 37} auf p. 169) die Richtungen zweier Kräfte \(p\), \(q\) und ihrer Resultante \(t\); \(P\), \(Q\) die \NFolio{MB3}{178}Angriffspuncte der ersteren und \(T\) der in der Resultante enthaltene Mittelpunct. Weil \(T\) mit \(P\), \(Q\), \(A\) in einem Kreise liegt, so ist der Winkel \(PAT=PQT\), \(QAT=QPT\) und \(PAQ\) gleich dem Nebenwinkel von \(PTQ\). Construirt man daher ein Dreieck \(P'Q'T'\), dessen Seiten \(T'Q'\), \(P'T'\), \(P'Q'\) den Richtungen von \(p\), \(q\), \(t\) parallel sind, so wird dieses dem Dreiecke \(PQT\) ähnlich sein, jedoch, wie die Figur zeigt, die umgekehrte Lage von \(PQT\) haben, so dass man das eine Dreieck nicht durch blosses Drehen in seiner Ebene, sondern erst nach einer halben Wendung um eine in der Ebene liegende Axe in eine solche Lage bringen kann, dass seine Seiten mit denen des anderen parallel werden.

Sind folglich im Gegentheile die Angriffspuncte \(P\) und \(Q\) zweier Kräfte und das Dreieck \(P'Q'T'\) gegeben, dessen Seiten \(T'Q'\), \(P'T'\) und \(P'Q'\) den Richtungen der beiden Kräfte und ihrer Resultante parallel sein sollen, so construire man, um den Mittelpunct zu finden, über \(PQ\) ein dem \(P'Q'T'\) ähnliches, aber umgekehrt liegendes Dreieck \(PQT\), und es wird \(T\) der gesuchte Mittelpunct sein.

Hierbei verdient noch bemerkt zu werden, dass nach \Go{or-1.1-s28}{§. 28}, \emph{b} die Seiten des Dreiecks \(P'Q'T'\), und folglich auch des Dreiecks \(PQT\), den Intensitäten von \(p\), \(q\), \(t\) proportional sind. Lassen wir daher noch auf \(T\) eine der Resultante \(t\) gleiche aber entgegengesetzte Kraft, also nach der Richtung \(AT\), wirken, als wodurch ein bei der Drehung sich nicht aufhebendes Gleichgewicht entsteht, so haben wir folgenden durch seine Beziehungen zwischen den Stücken eines Dreiecks und den bestimmenden Stücken dreier Kräfte nicht uninteressanten Satz:

\emph{Sind die Ecken \(P\), \(Q\), \(T\) eines Dreiecks die Angriffspuncte dreier Kräfte \(p\), \(q\), \(t\), sind die Winkel des Dreiecks den Supplementen der von den Richtungen der Kräfte mit einander gebildeten Winkel gleich, \(P=180^{\circ}-q^{\wedge}t\), etc., und sind die Seiten des Dreiecks den Intensitäten der Kräfte proportional, \(QT\) proportional mit \(p\), etc., so herrscht Gleichgewicht.}

Dass dieses Gleichgewicht durch Drehung nicht gestört wird, geht schon aus dem Satze selbst hervor, indem eine der drei Richtungen nach Willkür genommen werden kann, und unabhängig von dieser Annahme die gegenseitigen Winkel der Richtungen bestimmt werden.

\SecKey{1.1-s121}§. 121. Wir wollen jetzt nach dieser zweiten Methode den Mittelpunct von drei Kräften \(p\), \(q\), \(r\) zu bestimmen suchen. Seien die Geraden \(ad\), \(ba\), \(cb\) (vergl. \Go{or-fig-MB3_171.38_a}{Fig. 38}, \emph{a} auf p. 171) parallel mit den Richtungen \NFolio{MB3}{179}derselben; die Gerade \(bd\) parallel mit der Resultante \(t\) von \(p\) und \(q\); \(ca\) parallel mit der Resultante \(u\) von \(q\) und \(r\). Alsdann ist, wie sich auch ohne das Parallelogramm der Kräfte erweisen lässt, \(cd\) parallel mit der Resultante von \(p\), \(q\), \(r\), welche \(s\) heisse\Fn{Denn construirt man ein Viereck \(ABCD\), dessen drei Seiten \(DA\), \(AB\), \(BC\) und zwei Diagonalen \(AC\), \(BD\) resp. den Seiten \(da\), \(ba\), \(bc\) und Diagonalen \(bd\), \(ac\) des Vierecks \(abcd\) parallel sind, und lässt man \(AD\), \(AB\), \(CB\) die Richtungen der Kräfte \(p\), \(q\), \(r\) vorstellen, so sind \(AC\), \(DB\) die Richtungen der Resultanten \(t\), \(u\). Die Resultante \(s\) von \(p\), \(q\), \(r\), d. i. von \(t\), \(r\) oder von \(p\), \(u\), muss daher sowohl durch \(C\), als durch \(D\) gehen, folglich in \(CD\) fallen. Heisst nun noch \(g\) der Durchschnitt von \(ac\) mit \(bd\), und \(G\) der Durchschnitt von \(BD\) mit \(AC\), so sind wegen des Parallelismus von \(DA\) mit \(da\), u. s. w. die Dreiecke \(gda\) und \(GAD\), \(gab\) und \(GBA\), \(gbc\) und \(GCB\) paarweise einander ähnlich, und es verhält sich daher \[\begin{aligned}gd:ga&=GA:GD,\\ ga:gb&=GB:GA,\\ gb:gc&=GC:GB,\end{aligned}\] folglich \[gd:gc=GC:GD.\] Mithin sind auch die Dreiecke \(gcd\) und \(GDC\) einander ähnlich, und \(cd\) ist mit \(DC\), d. i. mit der Richtung von \(s\), parallel. --- Uebrigens ist der jetzt geometrisch erwiesene Parallelismus von \(cd\) mit \(DC\), unter denselben Voraussetzungen, wie hier, bereits in \Go{or-1.1-s29}{§. 29} durch Statik dargethan worden.}. Seien endlich \(P\), \(Q\), \(R\) die gegebenen Angriffspuncte von \(p\), \(q\), \(r\).

Man construire nun über \(PQ\) ein dem Dreiecke \(bda\), d. i. dem Dreiecke der Richtungen von \(p\), \(q\), \(t\) ähnliches Dreieck \(PQT\), indem man die Spitze \(T\) auf derjenigen Seite von \(PQ\) nimmt, wodurch \(PQT\) die umgekehrte Lage des Dreiecks \(pqt\) erhält. Ebenso mache man über \(RT\) das Dreieck \(RTS\) dem Dreiecke \(rts\) in umgekehrter Lage ähnlich, und man hat damit \(S\), als den Mittelpunct von \(p\), \(q\), \(r\) gefunden.

Oder man verzeichne über \(QR\) das dem Dreiecke \(qru\) ähnliche und umgekehrt liegende Dreieck \(QRU\) und über \(PU\) das dem Dreiecke \(pus\) ähnliche und umgekehrt liegende Dreieck \(PUS\).

Da sich auf beide Arten derselbe Punct \(S\) ergeben muss, so hat man folgenden Satz:

\emph{Sind \(p\), \(q\), \(r\), \(s\) die aufeinander folgenden Seiten eines ebenen Vierecks, \(t\) die durch den Durchschnitt von \(p\) mit \(s\) und den von \(q\) mit \(r\) gehende Diagonale, \(u\) die andere Diagonale, so kann man zu drei beliebig genommenen Puncten \(P\), \(Q\), \(R\) drei andere \(S\), \(T\), \(U\) in derselben Ebene hinzufügen, dergestalt, dass die vier Dreiecke \(PQT\), \(QRU\), \(RST\), \(SPU\) den Dreiecken \(pqt\), \(qru\), \(rst\), \(spu\) der ersteren Figur ähnlich sind.}

Sämmtliche Dreiecke \(PQT\), etc. können hierbei übrigens die \NFolio{MB3}{180}umgekehrte Lage der Dreiecke \(pqt\), etc. haben, wie vorhin, oder auch die directe, indem man nur die Ebene der einen Figur von der entgegengesetzten Seite zu betrachten braucht, um die eine Lage sogleich in die andere zu verwandeln.

Auf dieselbe Weise kann man nun auch bei einem Systeme von noch mehreren Kräften verfahren, und damit folgenden allgemeinen Satz gewinnen:

\emph{Hat man ein System von \(m\) Puncten in einer Ebene und verbindet je zwei derselben durch eine Gerade, so kann man jeder dieser \(\frac{1}{2}m(m-1)\) Geraden einen Punct entsprechen lassen, dergestalt, dass jedem der \(\frac{1}{6}m(m-1)(m-2)\) Dreiecke, welches drei der \(m\) ersteren Puncte zu Ecken hat, das Dreieck ähnlich ist, dessen Ecken die den Seiten des ersteren Dreiecks entsprechenden Puncte sind. Dabei können von den \(\frac{1}{2}m(m-1)\) Puncten irgend \(m-1\), von deren entsprechenden Linie\Sic{40} keine drei oder mehrere ein geschlossenes Vieleck bilden, nach Willkür bestimmt werden.}

Die übrigen \(\frac{1}{2}m(m-1)-(m-1)=\frac{1}{2}(m-1)(m-2)\) Puncte werden durch Construction eben so vieler Dreiecke gefunden, die den entsprechenden Dreiecken in dem Systeme der \(m\) Puncte ähnlich sind. Zufolge des Satzes müssen dann auch die übrigen \(\frac{1}{6}m(m-1)(m-2)-\frac{1}{2}(m-1)(m-2)=\frac{1}{6}(m-1)(m-2)(m-3)\) Dreiecke der einen Figur den entsprechenden Dreiecken in der anderen ähnlich sein.

\SecKey{1.1-s122}§. 122. Nachdem wir in dem Bisherigen von Kräften, die nach beliebigen Richtungen in einer Ebene wirken, den Mittelpunct durch \Sp{Construction} zu finden gelernt haben, wollen wir diesen Punct noch durch \Sp{Rechnung} zu bestimmen suchen, wobei sich uns zugleich einige andere für die Folge wichtige Bemerkungen darbieten werden.

Seien, in Bezug auf ein rechtwinkliges Coordinatensystem, \((X, Y)\), \((X', Y')\), etc. mehrere Kräfte in einer Ebene, die sich das Gleichgewicht halten; \((x, y)\), \((x', y')\), etc. die Angriffspuncte der Kräfte. Alsdann ist wegen des Gleichgewichtes (\Go{or-1.1-s38}{§. 38}):
\[\EqKey{or-eq-909-1}\EqKey{or-eq-909-2}\EqKey{or-eq-909-3}\text{(1)}\quad \sum X=0,\qquad \text{(2)}\quad \sum Y=0,\qquad \text{(3)}\quad \sum(xY-yX)=0.\]

Indem nun die Kräfte mit parallel bleibenden Richtungen und unveränderten Intensitäten auf dieselben Puncte des Körpers zu wirken fortfahren, werde der Körper verrückt, jedoch so, dass die Ebene der Kräfte nicht aus ihrer Lage komme. Durch diese Verrückung seien in Bezug auf das vorige Coordinatensystem, welches an der Bewegung nicht Theil genommen habe, die Coordinaten der Angriffspuncte resp. in \(x_1\), \(y_1\); \(x'_1\), \(y'_1\); etc. übergegangen. Soll daher \NFolio{MB3}{181}auch jetzt noch Gleichgewicht herrschen, so muss zu den vorigen drei Gleichungen noch die vierte
\[\sum(x_1Y-y_1X)=0\]
hinzukommen.

Es ist aber, wenn der Punct des Körpers, welcher anfänglich mit dem Anfangspuncte der Coordinaten zusammenfiel, nachher die Coordinaten \(a\), \(b\) erhält, und wenn die Linie des Körpers, welche anfangs mit der Axe der \(x\) coïncidirte, nach der Verrückung einen Winkel \(\alpha\) mit derselben macht:
\[\begin{aligned}x_1&=a+x\cos\alpha-y\sin\alpha,\\ y_1&=b+x\sin\alpha+y\cos\alpha,\end{aligned}\]
u. s. w. Mit diesen Werthen von \(x_1\), \(y_1\), \(\ldots\) wird
\[\begin{aligned}\sum(x_1Y-y_1X)=a.\sum Y-b.\sum X&+\cos\alpha.\sum(xY-yX)\\ &-\sin\alpha.\sum(xX+yY),\end{aligned}\]
oder mit Anwendung der Abkürzungen \(A\), \(B\), \(N\) (\Go{or-1.1-s37}{§. 37}), und wenn wir
\[\sum(xX+yY)=h\]
setzen:
\[\sum(x_1Y-y_1X)=aB-bA+N\cos\alpha-h\sin\alpha=-h\sin\alpha,\]
wegen \Go{or-eq-909-1}{(1)}, \Go{or-eq-909-2}{(2)} und \Go{or-eq-909-3}{(3)}; und es ist demnach
\[\EqKey{or-eq-911-4}h=0\tag{4}\]
die Bedingungsgleichung für die Fortdauer des Gleichgewichtes.

\SecKey{1.1-s123}§. 123. \Sp{Zusätze}. \emph{a}) Durch \(a\), \(b\) und \(\alpha\) wird die Verrückung des Körpers, wie sie jetzt angenommen worden, vollkommen bestimmt. Sie kann hiernach als zusammengesetzt betrachtet werden aus einer mit der Ebene der \(x\), \(y\) parallelen \Sp{Fortbewegung}, welche durch \(a\), \(b\) gegeben ist, und aus einer durch \(\alpha\) gegebenen \Sp{Drehung} um eine auf dieser Ebene normale Axe.

\emph{b}) So wie \(\sum(xY-yX)\) das anfängliche Moment des Systems in Bezug auf den Anfangspunct der Coordinaten ist, so ist \(\sum(x_1Y-y_1X)\) das Moment in Bezug auf denselben Punct \Sp{nach der Verrückung}. Beim anfänglichen Gleichgewicht ist ersteres Moment gleich Null, und unter derselben Voraussetzung das letztere gleich \(-h\sin\alpha\), also nur abhängig von dem Winkel, um welchen der Körper gedreht worden, und unabhängig von der durch \(a\), \(b\) bestimmten parallelen Fortbewegung. Es ist daher auch unabhängig von der Axe der Drehung, wenn diese nur auf der Ebene der \(x\), \(y\) senkrecht steht.

\emph{c}) Weil sowohl anfangs, als bei der nachherigen Drehung, \(A\) \NFolio{MB3}{182}und \(B\) Null sind, so wird das System, welches anfangs im Gleichgewichte ist, bei der Drehung mit einem Paare gleichwirkend (\Go{or-1.1-s39}{§. 39}). Das Moment des Systems, \(-h\sin\alpha\), ist daher eben so, wie das Moment eines Paares, für alle Puncte der Ebene von gleicher Grösse (\Go{or-1.1-s31}{§. 31}).

\emph{d}) Das Moment nach der Drehung ist dem Sinus des Drehungswinkels \(\alpha\) proportional und erreicht daher nach einer Drehung um \(90^{\circ}\) oder \(270^{\circ}\) seinen grössten Werth, welcher gleich \(\mp h\) ist. Dagegen ist es gleich Null und das Gleichgewicht besteht noch, wenn \(\alpha\) gleich einem Vielfachen von \(180^{\circ}\), und daher der Körper seiner anfänglichen Lage parallel ist, oder halb um sich herum gedreht worden ist (vergl. \Go{or-1.1-s5}{§. 5}, \emph{b}).

Dass \(-h\) der Werth des Moments nach einer Drehung um \(90^{\circ}\) ist, folgt übrigens auch unmittelbar daraus, dass durch eine solche Drehung des Systems um den Anfangspunct der Coordinaten, \(x\) in \(-y\) und \(y\) in \(x\), folglich \(xY-yX\) in \(-(xX+yY)\) übergeht.

\SecKey{1.1-s124}§. 124. Ist in der Ebene, worin die Kräfte \((X, Y)\), \((X', Y')\), \(\ldots\) wirken, noch ein zweites System von Kräften befindlich, die sich bei der anfänglichen Lage des Körpers ebenfalls das Gleichgewicht halten, und ist nach einer Drehung um \(90^{\circ}\) das Moment dieses zweiten Systems eben so gross, als das des ersten, gleich \(-h\), so ist es nach einer Drehung um \(\alpha\) gleich \(-h\sin\alpha\), folglich stets mit dem ersten gleichwirkend.

Bestehe das zweite System nur aus zwei Kräften \(P_1\) und \(P_2=-P_1\), deren Angriffspuncte \(A_1\) und \(A_2\) seien. Das Coordinatensystem, dessen Lage willkürlich ist, wollen wir so annehmen, dass beim anfänglichen Gleichgewichte der Punct \(A_1\) in den Anfangspunct der Coordinaten und die Gerade \(A_1A_2\) in die Axe der \(x\) fällt. Alsdann ist für den Punct \(A_2\)
\[x=A_1A_2,\quad y=0,\]
und für die Kraft \(P_2\)
\[X=P_2,\quad Y=0;\]
folglich
\[h=xX=A_1A_2.P_2,\]
wo die Richtung von \(P_2\) und die anfängliche von \(A_1A_2\) einerlei oder einander entgegengesetzt sein müssen, jenachdem \(h\) positiv oder negativ ist.

Hat man daher für ein System von Kräften in einer Ebene, die im Gleichgewichte sind, das Moment \(h\) berechnet, und bringt man an zwei willkürlich in der Ebene genommenen Puncten \(A_1\) und \(A_2\) \NFolio{MB3}{183}zwei einander direct entgegengesetzte Kräfte \(P_1\) und \(P_2\) an, deren jede gleich \(\frac{h}{A_1A_2}\) ist, und von welchen \(P_2\) auf \(A_2\) nach der Richtung \(A_1A_2\) oder \(A_2A_1\) wirkt, jenachdem \(h\) das positive oder negative Zeichen hat, so dass mithin beide Kräfte bei einem positiven \(h\) ihre Angriffspuncte von einander zu entfernen, bei einem negativen einander zu nähern streben: so werden bei der Drehung das Paar, in welches diese zwei Kräfte übergehen, und das erstere System selbst immer gleiche Wirkung haben. Mit anderen Worten:

\emph{Ein System von Kräften in einer Ebene, welche sich das Gleichgewicht halten, wird bei Drehung der Ebene in sich selbst gleichwirkend mit einem Paare, dessen Kräfte ebenso, wie die des Systems, mit parallel bleibenden Richtungen und unveränderter Stärke fortwährend auf dieselben zwei Puncte der Ebene wirkend sich annehmen lassen. Die zwei Punete\Sic{41} selbst, oder auch der eine Punct und die auf ihn gerichtete Kraft, können dabei willkürlich bestimmt werden.}

Ist das System anfänglich nicht im Gleichgewichte, sondern auf ein Paar reducirbar, werden also von den Gleichungen \Go{or-eq-909-1}{1)}, \Go{or-eq-909-2}{2)}, \Go{or-eq-909-3}{3)} nur die beiden ersten erfüllt, so wird
\[\sum(x_1Y-y_1X)=N\cos\alpha-h\sin\alpha,\]
folglich, wenn wir
\[\sum(x_1Y-y_1X)=0\]
setzen:
\[\operatorname{tang}\alpha=\frac{N}{h},\]
d. h. das Moment des Systems verschwindet nach einer Drehung, deren Winkel \(\alpha\) durch letztere Gleichung bestimmt ist und somit zwei um \(180^{\circ}\) verschiedene Werte hat.

\emph{Ist demnach ein System von Kräften in einer Ebene mit einem Paare gleichwirkend, so gibt es bei Drehung der Ebene in sich selbst zwei einander entgegengesetzte Lagen, in denen Gleichgewicht stattfindet. Ein System dieser Art muss daher ebenso, wie das vorige, bei der Drehung mit einem Paare gleichwirkend sein, dessen Kräfte auf zwei willkürlich zu nehmende Puncte der Ebene nach parallel bleibenden Richtungen wirken.}

\SecKey{1.1-s125}§. 125. Wenn endlich das in einer Ebene enthaltene System durch eine einzelne Kraft \((X_1, Y_1)\) ins Gleichgewicht gebracht werden kann, so lässt sich der Angriffspunct \((x_1, y_1)\) dieser Kraft in ihrer Richtung immer so bestimmen, dass auch bei der Drehung das Gleichgewicht fortdauert. Man hat nämlich, wenn zu den Kräften \NFolio{MB3}{184}des Systems noch die Kraft \((X_1, Y_1)\) hinzugefügt wird, zufolge der vier Gleichungen \Go{or-eq-909-1}{(1)}, \Go{or-eq-909-2}{(2)}, \Go{or-eq-909-3}{(3)}, \Go{or-eq-911-4}{(4)} (\Go{or-1.1-s122}{§. 122}), welche das bei der Drehung fortdauernde Gleichgewicht bedingen:
\[\begin{array}{ll}X_1+A=0,&x_1Y_1-y_1X_1+N=0,\\ Y_1+B=0,&x_1X_1+y_1Y_1+h=0.\end{array}\]

Hieraus fliesst nach Elimination von \(X_1\) und \(Y_1\):
\[Bx_1-Ay_1=N,\quad Ax_1+By_1=h,\]
und hieraus weiter:
\[x_1=\frac{Ah+BN}{A^{2}+B^{2}},\quad y_1=\frac{Bh-AN}{A^{2}+B^{2}}.\]

\emph{Ein auf eine einzelne Kraft \((-X_1, -Y_1)\) reducirbares System bleibt daher auch bei der Drehung mit dieser Kraft gleichwirkend, und die Richtung derselben trifft fortwährend den durch die eben gefundenen Coordinaten \(x_1\), \(y_1\) bestimmten Punct der Ebene, --- den Mittelpunct des Systems.}

Für den besonderen Fall, wenn die Kräfte einander parallele Richtungen haben, und \(\varphi\) den Winkel bezeichnet, unter dem diese Richtungen gegen die Axe der \(x\) geneigt sind, \(P\), \(P'\), \(\ldots\) aber die Intensitäten der Kräfte ausdrücken, hat man:
\[\begin{array}{ll}A=\cos\varphi.\sum P,&N=\sin\varphi.\sum xP-\cos\varphi.\sum yP,\\[9pt] B=\sin\varphi.\sum P,&h=\cos\varphi.\sum xP+\sin\varphi.\sum yP.\end{array}\]

Substituirt man diese Werthe in den obigen Ausdrücken für \(x_1\) und \(y_1\), so ergeben sich nach leichter Reduction:
\[x_1=\frac{\sum xP}{\sum P},\quad y_2\Sic{42}=\frac{\sum yP}{\sum P},\]
die schon in \Go{or-1.1-s108}{§. 108} gefundenen Werthe für die Coordinaten des Mittelpuncts paralleler Kräfte.

\ShortRule
\NFolio{MB3}{185}\Head{\HeadMark{1.1-h929}{Achtes Kapitel. Von den Axen des Gleichgewichtes}Achtes Kapitel.\NL Von den Axen des Gleichgewichtes.}
\SecKey{1.1-s126}§. 126. Die Untersuchungen, welche wir im siebenten Kapitel über Systeme von parallelen Kräften, sowie von Kräften, die in einer Ebene wirken, angestellt haben, wollen wir jetzt auf Systeme von Kräften im Raume überhaupt ausdehnen und uns deshalb zunächst folgende Frage vorlegen:

\emph{Auf einen frei beweglichen festen Körper wirken Kräfte nach beliebigen Richtungen und halten einander das Gleichgewicht. Unter welchen Bedingungen wird dieses Gleichgewicht bei Aenderung der Lage des Körpers fortdauern, wenn die Kräfte auf die anfänglichen Angriffspuncte parallel mit ihren anfänglichen Richtungen zu wirken fortfahren?}

Die in den nächsten §§. zu gebende Beantwortung dieser Frage wird die Grundlage aller übrigen hierher gehörigen Untersuchungen bilden.

\SecKey{1.1-s127}§. 127. In Bezug auf ein rechtwinkliges Coordinatensystem, dessen Axen eine unveränderliche Lage im Raume haben, seien \((X, Y, Z)\), \((X', Y', Z')\), \(\ldots\) die auf den Körper wirkenden Kräfte und \((x, y, z)\), \((x', y', z')\), \(\ldots\) die Angriffspuncte derselben vor der Verrückung des Körpers. Alsdann ist, weil sich die Kräfte das Gleichgewicht halten sollen (\Go{or-1.1-s66}{§. 66}):
\[\EqKey{or-eq-933-1}\EqKey{or-eq-933-2}\text{(1)}\quad \left\{\begin{aligned}\sum X&=0,\\ \sum Y&=0,\\ \sum Z&=0,\end{aligned}\right.\qquad \text{(2)}\quad \left\{\begin{aligned}\sum(yZ-zY)&=0,\\ \sum(zX-xZ)&=0,\\ \sum(xY-yX)&=0.\end{aligned}\right.\]

Man denke sich noch ein zweites System dreier sich rechtwinklig schneidender Coordinatenaxen, welches mit dem beweglichen Körper fest verbunden ist, und für welches daher die Coordinaten der Angriffspuncte bei der Bewegung des Körpers ungeändert bleiben. Dieses zweite System falle anfangs mit dem ersten Systeme zusammen, so dass die Coordinaten der Angriffspuncte in beiden Systemen anfangs sich gleich sind. Die nachherige Verrückung des Körpers wird nun vollkommen bestimmt sein, wenn wir die dadurch \NFolio{MB3}{186}erfolgte Aenderung der Lage des zweiten Systems gegen das erste angeben.

Sei daher nach der Verrückung \((a, b, c)\) der Anfangspunct des zweiten Systems in Bezug auf das erste; seien ferner die Cosinus der Winkel, welche mit den Axen der \(x\), \(y\), \(z\) im ersten Systeme
\[\begin{array}{cccccccl}\text{die}&\text{Axe}&\text{der}&x&\text{im}&\text{zweiten}&\text{macht,}&=\alpha,\ \beta,\ \gamma,\\ \text{-}&\text{-}&\text{-}&y&\text{-}&\text{-}&\text{-}&=\alpha',\ \beta',\ \gamma',\\ \text{-}&\text{-}&\text{-}&z&\text{-}&\text{-}&\text{-}&=\alpha'',\ \beta'',\ \gamma''.\end{array}\]

Alsdann ist, wenn wir noch die für das erste System veränderten Coordinaten der Angriffspuncte mit \(x_1\), \(y_1\), \(z_1\); \(x'_1\), \(y'_1\), \(z'_1\); etc. bezeichnen:
\[\begin{aligned}x_1&=a+\alpha x+\alpha'y+\alpha''z,\\ y_1&=b+\beta x+\beta'y+\beta''z,\\ z_1&=c+\gamma x+\gamma'y+\gamma''z,\\ x'_1&=a+\alpha x'+\alpha'y'+\alpha''z',\end{aligned}\]
u. s. w., u. s. w.

Da nun auch nach der Verrückung zwischen den sich parallel gebliebenen Kräften Gleichgewicht noch herrschen soll, so müssen nächst den obigen sechs Gleichungen \Go{or-eq-933-1}{(1)} und \Go{or-eq-933-2}{(2)} noch folgende drei
\[\EqKey{or-eq-937-3}\left\{\begin{aligned}\sum(y_1Z-z_1Y)&=0,\\ \sum(z_1X-x_1Z)&=0,\\ \sum(x_1Y-y_1X)&=0,\end{aligned}\right.\tag{3}\]
erfüllt werden.

Es wird aber, wenn man für \(x_1\), \(y_1\), \(z_1\) ihre durch \(x\), \(y\), \(z\) ausgedrückten Werthe substituirt:
\[\begin{aligned}y_1Z-z_1Y=bZ&+\beta xZ+\beta'yZ+\beta''zZ\\ -cY&-\gamma xY-\gamma'yY-\gamma''zY.\end{aligned}\]

Setzt man daher noch der Kürze willen und mit Rücksicht auf \Go{or-eq-933-2}{(2)}:
\[\EqKey{or-eq-939-4}\left\{\begin{array}{ll}\sum yZ=\sum zY=F,&\sum xX=l,\\[9pt] \sum zX=\sum xZ=G,&\sum yY=m,\\[9pt] \sum xY=\sum yX=H,&\sum zZ=n,\end{array}\right.\tag{4}\]
und erwägt, dass nach \Go{or-eq-933-1}{(1)} \(\sum X=0\), etc., so verwandelt sich die erste der Gleichungen \Go{or-eq-937-3}{(3)} in:
\[\EqKey{or-eq-939-5}\left\{\begin{array}{l}(\beta'-\gamma'')F+\beta G-\gamma H-\gamma'm+\beta''n=0;\\ \text{und ebenso folgen}\\ (\gamma''-\alpha)G+\gamma'H-\alpha'F-\alpha''n+\gamma l=0,\\ (\alpha-\beta')H+\alpha''F-\beta''G-\beta l+\alpha'm=0\end{array}\right.\tag{5}\]
aus den beiden anderen Gleichungen \Go{or-eq-937-3}{(3)}.

\NFolio{MB3}{187}An die Stelle dieser mit \Go{or-eq-937-3}{(3)} identischen Gleichungen \Go{or-eq-939-5}{(5)} lassen sich aber drei aus ihnen fliessende ungleich einfachere setzen. Zu dem Ende erinnere man sich zuerst der bekannten Relationen:
\[\text{(A)}\quad \left\{\begin{aligned}\alpha'\alpha''+\beta'\beta''+\gamma'\gamma''&=0,\\ \alpha''\alpha+\beta''\beta+\gamma''\gamma&=0,\\ \alpha\alpha'+\beta\beta'+\gamma\gamma'&=0,\end{aligned}\right.\qquad \text{(B)}\quad \left\{\begin{aligned}\beta\gamma+\beta'\gamma'+\beta''\gamma''&=0,\\ \gamma\alpha+\gamma'\alpha'+\gamma''\alpha''&=0,\\ a\Sic{43}\beta+\alpha'\beta'+\alpha''\beta''&=0,\end{aligned}\right.\]
\[\left\{\begin{array}{ll}\alpha^{2}+\alpha'^{2}+\alpha''^{2}=1,&\alpha^{2}+\beta^{2}+\gamma^{2}=1,\\ \beta^{2}+\beta'^{2}+\beta''^{2}=1,&\alpha'^{2}+\beta'^{2}+\gamma'^{2}=1,\\ \gamma^{2}+\gamma'^{2}+\gamma''^{2}=1,&\alpha''^{2}+\beta''^{2}+\gamma''^{2}=1,\end{array}\right.\tag{C}\]
und der aus ihnen sich ergebenden
\[\left\{\begin{array}{lll}\beta'\gamma''-\beta''\gamma'=\alpha,&\gamma'\alpha''-\gamma''\alpha'=\beta,&\alpha'\beta''-\alpha''\beta'=\gamma,\\ \beta''\gamma-\beta\gamma''=\alpha',&\gamma''\alpha-\gamma\alpha''=\beta',&\alpha''\beta-\alpha\beta''=\gamma',\\ \beta\gamma'-\beta'\gamma=\alpha'',&\gamma\alpha'-\gamma'\alpha=\beta'',&\alpha\beta'-\alpha'\beta=\gamma'',\end{array}\right.\FnM{or3}\tag{D}\]\par\nobreak \FnT{or3}{Um letztere weniger oft vorkommende Relationen (\emph{D}) aus den vorhergehenden abzuleiten, denke man sich in den Relationen (\emph{D}) auf der rechten Seite des Gleichheitszeichens statt \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\ldots\) einstweilen \(a\), \(b\), \(c\), \(a'\), \(\ldots\), als abkürzende Bezeichnungen von \(\beta'\gamma''-\beta''\gamma'\), etc. geschrieben. Der dann noch zu führende Beweis, dass \(a=\alpha\), \(b=\beta\), \(\ldots\), \(c''=\gamma''\), ist folgender. \NPar Aus der zweiten und dritten der Gleichungen (\emph{A}) fliesst: \[\alpha:\beta:\gamma=\beta'\gamma''-\beta''\gamma':\gamma'\alpha''-\gamma''\alpha':\alpha'\beta''-\alpha''\beta',\] d. i. \[\alpha:\beta:\gamma=a:b:c,\] ebenso aus der zweiten und dritten der Gleichungen (\emph{B}): \[\alpha:\alpha':\alpha''=a:a':a'';\] und man sieht leicht, indem man auf gleiche Art auch die übrigen Verbindungen zweier Gleichungen in (\emph{A}) und in (\emph{B}) in Rechnung zieht, dass überhaupt die neun Grössen \(a\), \(b\), \(\ldots\), \(c''\) den neun Cosinussen \(\alpha\), \(\beta\), \(\ldots\), \(\gamma''\) proportional sind. Man setze daher \[a=m\alpha,\quad b=m\beta,\quad \ldots,\quad c''=m\gamma'',\] wo \(m\) eine für alle diese Gleichungen unveränderliche Zahl ist. Um sie zu bestimmen, nehme man etwa die drei letzten Gleichungen von (\emph{D}): \[\beta\gamma'-\beta'\gamma=m\alpha'',\quad \gamma\alpha'-\gamma'\alpha=m\beta'',\quad \alpha\beta'-\alpha'\beta=m\gamma'',\] und addire ihre Quadrate, so kommt nach leichter Transformation: \[(\alpha^{2}+\beta^{2}+\gamma^{2})(\alpha'^{2}+\beta'^{2}+\gamma'^{2})-(\alpha\alpha'+\beta\beta'+\gamma\gamma')^{2}=m^{2}(\alpha''^{2}+\beta''^{2}+\gamma''^{2}),\] eine Gleichung, die sich vermöge der Gleichungen (\emph{C}) und der dritten von (\emph{A}) auf \[1=m^{2}\] reducirt; folglich entweder immer \(m=+1\), oder immer \(m=-1\). \NPar Ueber die Wahl zwischen diesen beiden Werthen von \(m\) entscheidet der Umstand, dass die zwei Axensysteme, deren gegenseitige Lage durch \(\alpha\), \(\beta\), \(\ldots\), \(\gamma''\) bestimmt wird, anfangs zusammenfallen sollen, die positiven Axen der \(x\), \(y\), \(z\) des einen mit den gleichnamigen positiven Axen des anderen. Bei dem Zusammenfallen beider Systeme ist aber offenbar \[\alpha=\beta'=\gamma''=1,\] und jeder der sechs übrigen Cosinus gleich Null. Substituirt man diese Werthe von \(\alpha\), \(\ldots\), \(\gamma''\) in die erste der Gleichungen (\emph{D}): \[\beta'\gamma''-\beta''\gamma'=m\alpha,\] so erhält man \[m=+1.\] Die Gleichungen (\emph{D}), wie sie oben geschrieben sind, haben daher ihre Richtigkeit. \NPar Hätte das eine Axensystem gegen das andere eine solche Lage, dass sie beide nicht zur Coïncidenz gebracht werden könnten, sondern dass, wenn z. B. die positiven Axen der \(x\) und \(y\) des einen in die positiven Axen der \(x\) und \(y\) des anderen fielen, die positiven Axen der \(z\) einander entgegengesetzt wären, so würde man, wie sich auf gleiche Art zeigen lässt, \(m=-1\) zu nehmen haben.}

\NFolio{MB3}{188}Nun folgt aus den zwei letzten der Gleichungen \Go{or-eq-939-5}{(5)}, wenn man aus ihnen \(l\) wegschafft, sie deshalb resp. mit \(\beta\) und \(\gamma\) multiplicirt und hierauf addirt, mit Anwendung der Relationen (\emph{D}):
\[(\alpha''\gamma-\alpha'\beta)F-(\alpha\beta+\alpha')G+(\alpha\gamma+\alpha'')H+\alpha'\gamma m-\alpha''\beta n=0.\]

Hierin ist vermöge (\emph{D}) der Coëfficient von \(F\),
\[=\gamma''\alpha-\beta'-\alpha\beta'+\gamma''=(1+\alpha)(\gamma''-\beta').\]

Multiplicirt man daher noch die erste der Gleichungen \Go{or-eq-939-5}{(5)} mit \(1+\alpha\) und addirt sie zu der letztgefundenen, so geht \(F\) heraus, und man bekommt nach gehöriger Reduction mittelst (\emph{D}):
\[(\beta-\alpha')G+(\alpha''-\gamma)H+(\beta''-\gamma')(m+n)=0;\]
und ebenso findet sich
\[\begin{aligned}(\gamma'-\beta'')H+(\beta-\alpha')F+(\gamma-\alpha'')(n+l)&=0,\\ (\alpha''-\gamma)F+(\gamma'-\beta'')G+(\alpha'-\beta)(l+m)&=0,\end{aligned}\]
nachdem man die Gleichungen \Go{or-eq-939-5}{(5)} das einemal mit \(\alpha'\), \(1+\beta'\), \(\gamma'\), das anderemal mit \(\alpha''\), \(\beta''\), \(1+\gamma''\) multiplicirt und sie hierauf beidemale addirt hat.

Man setze nun noch zur Abkürzung:
\[\EqKey{or-eq-944-6}\gamma'-\beta''=\varphi.\tau,\quad \alpha''-\gamma=\chi.\tau,\quad \beta-\alpha'=\psi.\tau;\tag{6}\]
\[\EqKey{or-eq-944-7}\left\{\begin{aligned}m+n&=\sum(yY+zZ)=f,\\ n+l&=\sum(zZ+xX)=g,\\ l+m&=\sum(xX+yY)=h,\end{aligned}\right.\tag{7}\]
so werden die eben erhaltenen drei Gleichungen
\[\EqKey{or-eq-944-8}\left\{\begin{aligned}\psi G+\chi H&=\varphi f,\\ \varphi H+\psi F&=\chi g,\\ \chi F+\varphi G&=\psi h.\end{aligned}\right.\tag{8}\]

\NFolio{MB3}{189}Dies sind demnach die Gleichungen, welche die Stelle von \Go{or-eq-939-5}{(5)} oder \Go{or-eq-937-3}{(3)} vertreten können, also die Bedingungen, unter denen auch nach der Verrückung des Körpers Gleichgewicht noch stattfindet. In ihnen sind \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) nach \Go{or-eq-939-4}{(4)} und \Go{or-eq-944-7}{(7)} durch die Richtungen und Intensitäten der sich das Gleichgewicht haltenden Kräfte und durch die anfänglichen Coordinaten ihrer Angriffspuncte gegeben; die Verhältnisse zwischen \(\varphi\), \(\chi\), \(\psi\) aber sind nach \Go{or-eq-944-6}{(6)} durch die Lage des Körpers nach der Verrückung gegen seine anfängliche Lage bestimmt.

\SecKey{1.1-s128}§. 128. Die Verhältnissgrössen \(\varphi\), \(\chi\), \(\psi\) haben hier eine noch besonders merkwürdige Bedeutung. Addirt man nämlich die Gleichungen \Go{or-eq-944-6}{(6)}, nachdem man sie vorher resp. mit \(\alpha\), \(\beta\), \(\gamma\) multiplicirt hat, so kommt mit abermaliger Anwendung von (\emph{D}):
\[\alpha\varphi\tau+\beta\chi\tau+\gamma\psi\tau=\gamma'-\beta''=\varphi\tau,\]
d. i.
\[\EqKey{or-eq-946-9}\left\{\begin{array}{l}\alpha\varphi+\beta\chi+\gamma\psi=\varphi,\\ \text{und ähnlicherweise}\\ \alpha'\varphi+\beta'\chi+\gamma'\psi=\chi,\\ \alpha''\varphi+\beta''\chi+\gamma''\psi=\psi.\end{array}\right.\tag{9}\]

Man bestimme nun die in \Go{or-eq-944-6}{(6)} bis jetzt beliebig zu nehmende Grösse \(\tau\) so, dass
\[\EqKey{or-eq-947-10}\tau^{2}=(\gamma'-\beta'')^{2}+(\alpha''-\gamma)^{2}+(\beta-\alpha')^{2}.\tag{10}\]

Hierdurch wird
\[\EqKey{or-eq-948-11}\varphi^{2}+\chi^{2}+\psi^{2}=1,\tag{11}\]
und man kann nunmehr \(\varphi\), \(\chi\), \(\psi\) als die Cosinus dreier Winkel betrachten, welche eine Gerade \(p\) mit den drei Axen des ersten Coordinatensystems macht. Weil \(\alpha\), \(\beta\), \(\gamma\) die Cosinus der Winkel der Axe der \(x\) des zweiten Systems mit den drei Axen des ersten sind, so ist \(\alpha\varphi+\beta\chi+\gamma\psi\) der Cosinus des Winkels, den die Gerade \(p\) mit der Axe der \(x\) des zweiten Systems macht. Dieser Cosinus ist aber zufolge der ersten Gleichung in \Go{or-eq-946-9}{(9)}, gleich \(\varphi\); d. h. die Gerade \(p\) macht mit der Axe der \(x\) des zweiten Systems denselben Winkel, als mit der Axe der \(x\) des ersten. Auf gleiche Art erkennt man aus der zweiten der Gleichungen \Go{or-eq-946-9}{(9)}, dass \(p\) mit den Axen der \(y\), und aus der dritten, dass \(p\) mit den Axen der \(z\) beider Systeme einerlei Winkel macht.

Nimmt man daher an, dass beide Systeme einen gemeinschaftlichen Anfangspunct haben, so gibt es immer eine durch denselben \NFolio{MB3}{190}gehende, durch \(\varphi\), \(\chi\), \(\psi\) bestimmte Gerade \(p\), welche gegen beide Systeme einerlei Lage hat\Fn{Der Entdecker dieses merkwürdigen Satzes ist \Sp{Euler}. Siehe dessen Abhandlung: \emph{Formulae generales pro translatione quacunque corporum rigidorum} in den \emph{Nov. Comment. Petrop. Tom.} XX, wo der Satz sehr einfach durch eine geometrische Construction bewiesen ist.}.

\SecKey{1.1-s129}§. 129. Man denke sich um den gemeinschaftlichen Anfangspunct beider Systeme mit einem beliebigen Halbmesser eine Kugelfläche beschrieben. Werde diese von den Axen der \(x\), \(y\), \(z\) des ersten und zweiten Systems resp. in\Sic{44} \(A_1\), \(B_1\), \(C_1\) und von \(p\) in \(P\) (vergl. \Go{or-fig-MB3_190.41}{Fig. 41}) getroffen, so sind zu Folge des Erwiesenen die Bögen
\[PA_1=PA,\quad PB_1=PB,\quad PC_1=PC,\]
und daher die sphärischen Dreiecke \(B_1PC_1\), \(C_1PA_1\), \(A_1PB_1\) resp. gleich und ähnlich den Dreiecken \(BPC\), \(CPA\), \(APB\). Hieraus folgt leicht weiter, dass die drei Winkel \(A_1PA\), \(B_1PB\), \(C_1PC\) einander gleich sind, und dass mithin das eine System durch blosse Drehung um die Gerade \(p\) um einen Winkel \(A_1PA=B_1PB=C_1PC\) mit dem anderen zur Deckung gebracht werden kann.

\Figs{\OneFig{MB3_190.41}{41}}
Die Grösse dieses Winkels muss sich ebenfalls durch \(\alpha\), \(\ldots\), \(\gamma''\) ausdrücken lassen. In der That hat man in dem sphärischen Dreiecke \(A_1PA\):
\[\cos A_1A=\cos PA_1.\cos PA+\sin PA_1.\sin PA.\cos A_1PA,\]
mithin, weil
\[\cos A_1A=\alpha,\quad \cos PA_1=\cos PA=\varphi,\]
und wenn man den Cosinus von \(A_1PA=B_1PB=C_1PC\) mit \(\sigma\) bezeichnet:
\[\EqKey{or-eq-952-12}\alpha=\varphi^{2}+(1-\varphi^{2})\sigma,\tag{12}\]
worin man nur noch, mittelst \Go{or-eq-944-6}{(6)} und \Go{or-eq-947-10}{(10)}, \(\varphi\) durch \(\alpha\), \(\ldots\), \(\gamma''\) auszudrücken hat. Um aber einen symmetrischen Ausdruck für \(\sigma\) zu erhalten, entwickele man seinen Werth auf gleiche Weise durch Betrachtung der Dreiecke \(B_1PB\), \(C_1PC\), und es kommt:
\[\left\{\begin{aligned}\beta'&=\chi^{2}+(1-\chi^{2})\sigma,\\ \gamma''&=\psi^{2}+(1-\psi^{2})\sigma;\end{aligned}\right.\tag{12}\]
mithin, wenn man diese zwei Gleichungen zu der vorigen addirt, und mit Berücksichtigung von \Go{or-eq-948-11}{(11)}:
\[\EqKey{or-eq-952-13}\alpha+\beta'+\gamma''=1+2\sigma.\tag{13}\] \NFolio{MB3}{191}--- Der Werth von \(\sigma\) hängt auf eine sehr einfache Weise mit der Hülfsgrösse \(\tau\) zusammen. Es ist nämlich zufolge der Gleichungen (\emph{C}):
\[\gamma'^{2}+\beta''^{2}=1+\alpha^{2}-\beta'^{2}-\gamma''^{2},\]
und nach (\emph{D}):
\[-2\gamma'\beta''=2\alpha-2\beta'\gamma''.\]

Hiermit wird:
\[(\gamma'-\beta'')^{2}=(1+\alpha+\beta'+\gamma'')(1+\alpha-\beta'-\gamma'')=4(1+\sigma)(\alpha-\sigma),\]
und ebenso
\[\begin{aligned}(\alpha''-\gamma)^{2}&=4(1+\sigma)(\beta'-\sigma),\\ (\beta-\alpha')^{2}&=4(1+\sigma)(\gamma''-\sigma);\end{aligned}\]
folglich nach \Go{or-eq-947-10}{(10)} und \Go{or-eq-952-13}{(13)}:
\[\tau^{2}=4(1+\sigma)(1-\sigma)=4\sin A_1PA^{2}.\tag{14}\]

\emph{So wie daher \(\varphi\), \(\chi\), \(\psi\) die Cosinus der Winkel der Drehungsaxe mit den Axen der Coordinaten sind, so ist \(\frac{1}{2}\tau\) der Sinus des Winkels selbst, um welchen das System gedreht worden}\Fn{Mittelst der neun Gleichungen \Go{or-eq-944-6}{(6)}, \Go{or-eq-946-9}{(9)} und \Go{or-eq-952-12}{(12)} lassen sich umgekehrt sämmtliche neun zur gegenseitigen Verwandlung der Coordinaten dienende Cosinus \(\alpha\), \(\ldots\), \(\gamma''\) durch \(\sigma\) oder \(\tau=2\sqrt{1-\sigma^{2}}\) und \(\varphi\), \(\chi\), \(\psi\) ausdrücken. Die Werthe von \(\alpha\), \(\beta'\), \(\gamma''\) geben die Gleichungen \Go{or-eq-952-12}{(12)} unmittelbar. Die Werthe der übrigen finden sich nach leichter Rechnung: \[\begin{array}{ll}\beta''=(1-\sigma)\chi\psi-\frac{1}{2}\tau\varphi,&\gamma'=(1-\sigma)\chi\psi+\frac{1}{2}\tau\varphi,\\[7pt] \gamma=(1-\sigma)\psi\varphi-\frac{1}{2}\tau\chi,&\alpha''=(1-\sigma)\psi\varphi+\frac{1}{2}\tau\chi,\\[7pt] \alpha'=(1-\sigma)\varphi\chi-\frac{1}{2}\tau\psi,&\beta=(1-\sigma)\varphi\chi+\frac{1}{2}\tau\psi.\end{array}\] \NPar Diese Formeln sind gleichfalls von \Sp{Euler} gefunden worden, \emph{Nov. Comment. Petrop. Tom.} XX, \emph{Nova methodus motum corporum rigidorum determinandi}, §. 22. Vergl. \Sp{Jacobi}, \emph{Euleri formulae de transformatione coordinatorum}, Crelle's Journal, Bd. 2, p. 188, und \Sp{Grunert}, \emph{Ueber die Verwandlung der Coordinaten im Raume}, Crelle's Journal, Bd. 8, p. 153.}.

\SecKey{1.1-s130}§. 130. Um den Körper aus seiner anfänglichen in die nachherige durch \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\ldots\), \(\gamma''\) bestimmte Lage zu bringen, kann man auch so verfahren, dass man ihn zuerst parallel mit sich fortbewegt, bis in Bezug auf das erste im Raume unveränderliche Coordinatensystem der im Anfangspuncte desselben befindliche Punct des Körpers nach \((a, b, c)\) kommt, und dass man zweitens den Körper um diesen Punct dreht, bis die Coordinatenaxen die durch \(\alpha\), \(\beta\), \(\ldots\), \(\gamma''\) bestimmten Richtungen erhalten. Dieses letztere aber lässt sich, wie wir so eben gesehen haben, immer dadurch bewerkstelligen, dass man den Körper um eine durch den Punct gehende, durch \(\varphi\), \(\chi\), \(\psi\) ihrer Richtung nach bestimmte, Axe um einen Winkel dreht, dessen \NFolio{MB3}{192}Sinus gleich \(\frac{1}{2}\tau\) ist. Jede Verrückung eines Körpers kann daher als zusammengesetzt aus einer parallelen Fortbewegung und aus einer Drehung um eine gewisse Axe betrachtet werden. Durch die parallele Bewegung wird aber das anfängliche Gleichgewicht nicht aufgehoben, indem die Coordinaten \(a\), \(b\), \(c\) aus den Bedingungsgleichungen \Go{or-eq-939-5}{(5)} oder \Go{or-eq-944-8}{(8)} für die Fortdauer des Gleichgewichtes herausgegangen sind, und wie auch schon daraus erhellt, dass jede Kraft parallel mit ihrer anfänglichen Richtung auf denselben Punct des Körpers fortwirken soll. Bei der Untersuchung über die Fortdauer des Gleichgewichtes kommen daher bloss die Werthe von \(\alpha\), \(\ldots\), \(\gamma''\) oder die Winkel in Betracht, welche die Coordinatenaxen in ihrer neuen Lage mit den Axen in der alten Lage bilden, und diese Winkel nicht einmal vollständig, sondern zufolge der Gleichungen \Go{or-eq-944-8}{(8)} bloss die durch die Winkel bestimmte Axe der Drehung.

Sind daher zwei nicht parallele Lagen des Körpers gegeben, in deren jeder Gleichgewicht stattfindet, so lassen sich daraus noch unzählige andere Lagen finden, welche denselben Zweck erfüllen. Indem man nämlich mit dem Körper ein rechtwinkliges Coordinatensystem fest verbindet und die zwei Lagen desselben, welche es bei den zwei verschiedenen Lagen des Körpers hat, mit einander vergleicht, ergeben sich die Werthe von \(\alpha\), \(\ldots\), \(\gamma''\), und aus diesen nach \Go{or-eq-947-10}{(10)} und \Go{or-eq-944-6}{(6)} die Werthe von \(\tau\), \(\varphi\), \(\chi\), \(\psi\), von denen die drei letzten wegen des Gleichgewichtes den drei nothwendigen Bedingungsgleichungen \Go{or-eq-944-8}{(8)} Genüge leisten werden. Da diese Gleichungen aber auch hinreichend sind, so wird mit Beibehaltung von \(\varphi\), \(\chi\), \(\psi\) und beliebig anderer Annahme von \(\tau\) das Gleichgewicht noch bestehen; oder mit anderen Worten:

\emph{Zu zwei einander nicht parallelen Lagen eines Körpers lässt sich immer eine Richtung finden, so dass der Körper durch Drehung um eine mit dieser Richtung parallele Axe aus der einen Lage in eine mit der anderen parallele Lage gebracht werden kann; und wenn der Körper in jeder dieser beiden Lagen im Gleichgewichte ist, so ist er es auch in jeder dritten, in welche er durch weitere Drehung um jene Axe und durch parallele Fortbewegung versetzt wird.}

Ein Fall, dessen wir hierbei noch besonders gedenken müssen, ist der, wenn zugleich
\[\gamma'=\beta'',\quad \alpha''=\gamma,\quad \beta=\alpha'\]
ist. Alsdann bleiben die Verhältnisse zwischen \(\varphi\), \(\chi\), \(\psi\) nach den Formeln \Go{or-eq-944-6}{(6)} unbestimmt, \(\tau\) oder der doppelte Sinus des Drehungswinkels wird gleich Null, und daher dieser Winkel selbst entweder gleich Null, oder gleich \(180^{\circ}\). Im ersteren Falle sind die beiden \NFolio{MB3}{193}Lagen des Körpers, wo nicht identisch, doch mit einander parallel. Im letzteren hat zwar eine Drehung stattgefunden, auch lassen sich dann die Werthe von \(\varphi\), \(\chi\), \(\psi\) mittelst der Formeln \Go{or-eq-952-12}{(12)} bestimmen, indem \(\sigma\), als der Cosinus des Drehungswinkels, gleich \(-1\), und damit
\[\varphi^{2}=\frac{1}{2}(1+\alpha),\quad \chi^{2}=\frac{1}{2}(1+\beta'),\quad \psi^{2}=\frac{1}{2}(1+\gamma'')\]
werden. Da aber \(\tau\) in den Formeln \Go{or-eq-944-6}{(6)} jetzt nicht mehr unbestimmt bleibt, so kann aus dem anfänglichen Gleichgewichte und dem Gleichgewichte nach einer Drehung um \(180^{\circ}\) noch nicht auf das Gleichgewicht nach einer Drehung um dieselbe Axe um irgend einen anderen Winkel geschlossen werden.

\SecKey{1.1-s131}§. 131. Wenn das Gleichgewicht zwischen mehreren auf einen Körper wirkenden Kräften durch Drehung des Körpers um eine gewisse Axe nicht aufgehoben wird, so wollen wir die Axe \Sp{eine Axe des Gleichgewichtes} nennen. Jede mit einer solchen parallelen Axe ist bei einem frei beweglichen Körper, den wir bisher allein in Betrachtung nahmen, ebenfalls eine Axe des Gleichgewichtes, da ihre Lage bloss durch die Winkel, welche sie mit den Coordinatenaxen bildet, bestimmt wird. Doch wollen wir der Kürze wegen von diesem Systeme paralleler Axen, als wie von einer einzigen, sprechen, und unter der einen, welche genannt wird, die übrigen ihr parallelen zugleich mit verstehen.

Nicht bei jedem Systeme von Kräften, welche an einem frei beweglichen Körper im Gleichgewichte sind, gibt es eine Axe des Gleichgewichtes. Denn aus der zweiten und dritten der Gleichungen \Go{or-eq-944-8}{(8)} folgt:
\[\EqKey{or-eq-960-15}\varphi:\chi:\psi=gh\Sic{45}F^{2}:FG+Hh:HF+Gg,\tag{15}\]
und wenn man diese Verhältnisswerthe von \(\varphi\), \(\chi\), \(\psi\) in der ersten jener Gleichungen substituirt:
\[\EqKey{or-eq-960-16}2FGH+F^{2}f+G^{2}g+H^{2}h-fgh=0.\tag{16}\]

Dies ist demnach die Bedingungsgleichung, unter welcher eine Gleichgewichtsaxe stattfindet. Wird sie erfüllt, so erhält man aus \Go{or-eq-960-15}{(15)} die Verhältnisse zwischen \(\varphi\), \(\chi\), \(\psi\), und damit die Winkel, welche die Gleichgewichtsaxe mit den Axen der Coordinaten macht.

\SecKey{1.1-s132}§. 132. Soll ein System von Kräften, welche im Gleichgewichte sind, eine Gleichgewichtsaxe von einer durch \(\varphi\), \(\chi\), \(\psi\) gegebenen Richtung haben, so müssen die drei Gleichungen \Go{or-eq-944-8}{(8)} einzeln erfüllt werden.

Werde z. B. gefordert, dass die Axe der \(z\) eine Gleichgewichtsaxe \NFolio{MB3}{194}sei. Alsdann sind \(\varphi\) und \(\chi\) gleich Null, und die drei Gleichungen ziehen sich zusammen in:
\[G=0,\quad F=0,\quad h=0,\]
d. i.
\[\sum xZ=0,\quad \sum yZ=0,\quad \sum(xX+yY)=0.\]

Die zwei ersten dieser Gleichungen geben, in Verbindung mit der wegen des anfänglichen Gleichgewichtes nöthigen Gleichung \(\sum Z=0\), zu erkennen (\Go{or-1.1-s73}{§. 73}, Zus.), dass, wenn man jede Kraft an ihrem Angriffspuncte in zwei zerlegt, von denen die eine parallel mit der Ebene der \(x\), \(y\), die andere parallel mit der Axe der \(z\) ist, die mit der Axe der \(z\) parallelen Kräfte für sich im Gleichgewichte sein müssen. Die dritte Gleichung, in Verbindung mit den Gleichungen
\[\sum X=0,\quad \sum Y=0,\quad \sum(xY-yX)=0,\]
deutet an (\Go{or-1.1-s122}{§. 122}), dass, wenn die Kräfte auf die Ebene der \(x\), \(y\) projicirt werden, das Gleichgewicht zwischen diesen Projectionen durch Drehung des Körpers um die Axe der \(z\), als wodurch die Ebene der \(x\), \(y\) in sich selbst gedreht wird, nicht aufgehoben werden darf. Wir können daher auch sagen:

\emph{Zur Fortdauer des Gleichgewichtes, wenn der Körper, auf welchen die Kräfte wirken, um eine Axe gedreht wird, ist es nöthig und hinreichend, dass erstens die Projectionen der Kräfte auf Linien, welche man parallel mit der Axe durch die Angriffspuncte der Kräfte legt, für sich im Gleichgewichte sind, und dass zweitens das Gleichgewicht zwischen den Projectionen der Kräfte auf eine die Axe rechtwinklig schneidende Ebene bei der Drehung nicht aufhört.}

\SecKey{1.1-s133}§. 133. Dass diese zwei Bedingungen die einzig nothwendigen zum Fortbestehen des Gleichgewichtes sind, lässt sich ohne Zuhülfenahme der vorhergehenden Rechnung auch folgendergestalt sehr anschaulich \Sp{durch Construction} darthun.

\Figs{\OneFig{MB3_194.42_a}{42, a}}
Sei \(AB\) (vergl. \Go{or-fig-MB3_194.42_a}{Fig. 42}, \emph{a}) die Drehungsaxe, welche man sich vertical denke; \(MN\) eine darauf normal gesetzte, also horizontale, Ebene. \(PQ\) sei eine der Kräfte des Systems und \(P\) ihr Angriffspunct, so wie auch in dem Folgenden bei Darstellung einer Kraft \NFolio{MB3}{195}durch eine gerade Linie der in dem Ausdrucke der Linie zuerst gesetzte Buchstabe immer den Angriffspunct bezeichne.

Sei \(TU\) die rechtwinklige Projection von \(PQ\) auf \(MN\), und \(PR\), \(QS\) zwei Perpendikel von \(P\), \(Q\) auf \(QU\), \(PT\). Man verlängere noch \(UT\) bis \(O\), so dass \(TO=UT\). Alsdann ist, auch bei beliebiger Verrückung des Körpers, die Kraft \(PQ\) gleichwirkend mit den an den Puncten \(P\), \(T\) des Körpers angebrachten Kräften \(PR\), \(PS\), \(TU\), \(TO\), d. i. mit den Kräften \(TU\), \(PS\) und dem Paare \(PR\), \(TO\).

Man verfahre auf gleiche Art mit jeder der übrigen Kräfte des Systems und zerlege es somit in drei andere Systeme: in ein System \(H\), dessen Kräfte \(TU\), \(\ldots\) in der horizontalen Ebene \(MN\) liegen, in ein System \(V\) von verticalen Kräften \(PS\), \(\ldots\) und in ein System \(W\), aus Paaren \(PR\), \(TO\), \(\ldots\) in verticalen Ebenen bestehend. Da nun \(H\), \(V\), \(W\) zusammen im Gleichgewichte sein sollen, und die einfache horizontale Kraft oder das horizontale Paar, worauf sich \(H\) reduciren könnte, mit der einfachen verticalen Kraft oder dem verticalen Paare, worauf sich \(V\) und \(W\) in Verbindung zurückführen lassen könnten, nicht im Gleichgewichte sein kann, so müssen \(H\) für sich und \(V\) und \(W\) zusammen für sich im Gleichgewichte sein; also muss entweder \(V\) und \(W\), jedes besonders, im Gleichgewichte sein, oder \(V\) muss sich auf ein dem \(W\) gleiches und entgegengesetztes Paar reduciren lassen.

Man denke sich jetzt den Körper um die Axe \(AB\) um einen beliebigen Winkel gedreht, während die Kräfte \(PQ\), \(\ldots\) auf die Puncte \(P\), \(\ldots\), oder, was dasselbe ist, die Kräfte \(TU\), \(PS\), \(PR\) und \(TO\), etc. auf die Puncte \(P\) und \(T\), etc. des Körpers, parallel mit ihren anfänglichen Richtungen, zu wirken fortfahren. Die Kräfte von \(H\) bleiben dabei in der horizontalen Ebene \(MN\), die Kräfte von \(V\) bleiben vertical, und eben so wenig wird die Verticalität der Ebenen der Paare von \(W\) geändert. Da nun auch jetzt noch zwischen \(H\), \(V\), \(W\) Gleichgewicht herrschen soll, so muss, wie vorhin, \(H\) für sich im Gleichgewichte sein, welches die zweite der obigen Bedingungen gibt: dass nämlich zwischen den Projectionen der Kräfte auf eine die Drehungsaxe rechtwinklig schneidende Ebene bei Drehung der Ebene in sich selbst das Gleichgewicht besonders fortbestehe.

Ferner muss, wie vorhin, das System \(V\) entweder für sich im Gleichgewichte sein, oder ein dem \(W\) das Gleichgewicht haltendes Paar zur Resultante haben. Bei Drehung des Körpers um \(AB\) haben aber die mit \(AB\) parallelen Kräfte \(PS\), \(\ldots\), aus denen \(V\) zusammengesetzt ist, ihre Lage gegen den Körper unverändert beibehalten. Jenachdem daher \(V\) anfangs im Gleichgewichte war, oder \NFolio{MB3}{196}sich auf ein Paar reducirte, wird es auch jetzt noch im Gleichgewichte sein, oder mit einem Paare gleiche Wirkung haben, dessen Moment dem des ersteren Paares gleich ist, dessen Ebene aber mit der Ebene des ersteren Paares einen dem Drehungswinkel gleichen Winkel macht.

Anders verhält es sich mit dem Systeme \(W\) der Paare \(PR\) und \(TO\), etc. Die verticale Ebene eines jeden derselben bleibt bei der Drehung sich selbst parallel, mithin bleibt auch die Wirkung jedes Paares ungeändert (\Go{or-1.1-s50}{§. 50}); und jenachdem \(W\) anfänglich im Gleichgewichte war, oder sich auf ein Paar reducirte, wird es auch jetzt noch im Gleichgewichte, oder mit demselben, auch seiner Lage nach unverändert gebliebenen Paare gleichwirkend sein.

Hieraus folgt nun unmittelbar, dass jedes der beiden Systeme \(V\) und \(W\) für sich im Gleichgewichte sein muss, indem sonst, wenn sie anfangs auf zwei sich das Gleichgewicht haltende Paare sich reducirt hätten, bei der Drehung des Körpers das von \(V\) herrührende Paar sich mit gedreht hätte, die Ebene des anderen aber sich parallel geblieben, und somit das Gleichgewicht aufgehoben worden wäre. Das Gleichgewicht von \(V\), oder das Gleichgewicht zwischen den nach Parallelen mit der Axe geschätzten Kräften des Systems, ist demnach die zweite, oben zuerst genannte Bedingung für die Fortdauer des Gleichgewichtes, und, da hiervon das Gleichgewicht des Systems \(W\) eine nothwendige Folge ist, keine dritte Bedingung weiter erforderlich.

Wir nahmen bei dieser Beweisführung den Drehungswinkel beliebig an. Ist er gerade gleich \(180^{\circ}\), so kommen die horizontalen Kräfte des Systems \(H\) in Bezug auf den Körper in eine ihrer anfänglichen direct entgegengesetzte Lage und sind daher, so wie anfangs, auch jetzt wieder im Gleichgewichte. Damit also nach einer Drehung um \(180^{\circ}\) noch Gleichgewicht stattfinde, ist es nur nöthig, dass das System \(V\) oder die nach der Drehungsaxe geschätzten Kräfte des Systems unter sich im Gleichgewichte sind. --- Daraus also, dass nach einer Drehung um \(180^{\circ}\) das Gleichgewicht noch besteht, kann noch nicht auf die Fortdauer desselben bei irgend einem anderen Drehungswinkel geschlossen werden (\Go{or-1.1-s130}{§. 130} zu Ende).

\SecKey{1.1-s134}§. 134. Ebenso wie
\[F=0,\quad G=0,\quad h=0\]
die Bedingungen sind, unter denen die Axe der \(z\) eine Axe des Gleichgewichtes ist, so drücken
\[G=0,\quad H=0,\quad f=0\] \NFolio{MB3}{197}die Bedingungen aus, unter welchen der Körper, ohne das Gleichgewicht zu verlieren, um die Axe der \(x\) gedreht werden kann. Sind daher \(F\), \(G\), \(H\), \(f\), \(h\) zugleich gleich Null, so sind sowohl die Axe der \(z\), als die der \(x\), und alle mit ihnen parallelen Axen, und nicht allein diese, sondern auch alle mit der Ebene der \(z\), \(x\) überhaupt parallelen Axen, Axen des Gleichgewichtes. Denn für jede dieser Axen ist \(\chi=0\), und mit den sechs Gleichungen
\[F=0,\quad G=0,\quad H=0,\quad f=0,\quad h=0,\quad \chi=0\]
wird den drei Gleichungen \Go{or-eq-944-8}{(8)} Genüge geleistet. Wenn folglich von zwei Axen, welche einen rechten Winkel mit einander machen, eine jede eine Gleichgewichtsaxe ist, so ist es auch jede andere, welche mit der Ebene des Winkels parallel läuft.

Um die Sache allgemeiner zu untersuchen, seien irgend zwei einander nicht parallele, durch \(\varphi\), \(\chi\), \(\psi\) und \(\varphi'\), \(\chi'\), \(\psi'\) bestimmte Axen Gleichgewichtsaxen zugleich. Alsdann muss sein:
\[\EqKey{or-eq-977-8}\left\{\begin{aligned}-\varphi f+\chi H+\psi G&=0,\\ \varphi H-\chi g+\psi F&=0,\\ \varphi G+\chi F-\psi h&=0,\end{aligned}\right.\tag{8}\]
und
\[\EqKey{or-eq-977-8S}\left\{\begin{aligned}-\varphi'f+\chi'H+\psi'G&=0,\\ \varphi'H-\chi'g+\psi'F&=0,\\ \varphi'G+\chi'F-\psi'h&=0.\end{aligned}\right.\tag{8*}\]

Es folgt aber, wenn man zur Abkürzung
\[\chi\psi'-\chi'\psi=p,\quad \psi\varphi'-\psi'\varphi=q,\quad \varphi\chi'-\varphi'\chi=r\]
setzt und die erste Gleichung in \Go{or-eq-977-8}{(8)} mit der ersten in \Go{or-eq-977-8S}{(8*)} verbindet:
\[-f:H:G=p:q:r,\]
und ebenso durch Verbindung der zweiten und dritten Gleichung in \Go{or-eq-977-8}{(8)} mit der zweiten und dritten in \Go{or-eq-977-8S}{(8*)}:
\[\begin{aligned}H:-g:F&=p:q:r,\\ G:F:-h&=p:q:r.\end{aligned}\]

Eliminirt man hieraus die Grössen \(p\), \(q\), \(r\), von denen höchstens nur eine gleich Null sein kann, indem sonst die beiden Gleichgewichtsaxen einander parallel oder identisch wären, so erhält man nicht mehr, als folgende drei von einander unabhängige Gleichungen:
\[fF+GH=0,\quad gG+HF=0,\quad hH+FG=0.\]

Dies sind demnach die Bedingungsgleichungen, bei denen zwei Gleichgewichtsaxen zugleich vorhanden sind. Eliminirt man aber damit \(f\), \(g\), \(h\) aus \Go{or-eq-977-8}{(8)} oder \Go{or-eq-977-8S}{(8*)}, so erhält man jedesmal dieselbe Gleichung:
\NFolio{MB3}{198}\[\frac{\varphi}{F}+\frac{\chi}{G}+\frac{\psi}{H}=0,\text{ oder }\frac{\psi'}{F}\Sic{46}+\frac{\chi'}{G}+\frac{\psi'}{H}=0,\]
als die einzige jetzt zwischen den \(\varphi\), \(\chi\), \(\psi\) der einen und anderen Gleichgewichtsaxe zu erfüllende Relation. Dieser Gleichung leisten aber nicht bloss die vorigen zwei, sondern auch alle diejenigen Gleichgewichtsaxen Genüge, welche parallel mit der Ebene sind, deren Gleichung
\[\frac{x}{F}+\frac{y}{G}+\frac{z}{H}=0\]
ist.

\emph{Gibt es daher bei einem Körper, welcher im Gleichgewichte ist, zwei einander nicht parallele Gleichgewichtsaxen, so sind es auch noch alle diejenigen, welche mit ersteren beiden einer und derselben Ebene parallel laufen.}

Hieraus ist leicht weiter zu folgern, \emph{dass, wenn ein Körper drei Gleichgewichtsaxen \(a\), \(b\), \(c\) hat, welche nicht einer und derselben Ebene parallel sind, auch jede vierte Axe \(d\) eine Gleichgewichtsaxe ist.}

Denn denken wir uns sämmtliche Axen durch einen und denselben Punct gehend (\Go{or-1.1-s131}{§. 131}), und werde dann eine durch \(a\) und \(b\) gelegte Ebene von der Ebene durch \(c\) und \(d\) in der Geraden \(e\) geschnitten, so dass \(e\) mit \(a\) und \(b\) in einer Ebene ist, und desgleichen \(d\) mit \(c\) und \(e\). Da nun \(a\) und \(b\) Gleichgewichtsaxen sind, so muss auch \(e\) eine solche sein; und weil \(e\) und \(c\) es sind, so muss es auch \(d\) sein. --- Wir können den hiermit bewiesenen Satz auch so ausdrücken: Ist ein Körper im Gleichgewichte, und wird dieses durch drei verschiedene Verrückungen nicht aufgehoben, so dauert es im Allgemeinen auch bei jeder vierten Verrückung fort; oder mit noch anderen Worten:

\emph{Ist ein Körper in vier verschiedenen Lagen im Gleichgewichte, so ist er es im Allgemeinen auch in jeder fünften.}

Uebrigens ist dann, wie man leicht findet, jede der sechs Grössen \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) einzeln gleich Null.

\SecKey{1.1-s135}§. 135. Ein im Gleichgewichte befindlicher Körper hat im Allgemeinen keine Axe des Gleichgewichtes, da zum Vorhandensein einer solchen Axe die Erfüllung der Bedingungsgleichung \Go{or-eq-960-16}{(16)} erfordert wird.

\emph{Indessen ist es doch immer möglich, zu den sich anfangs das Gleichgewicht haltenden Kräften zwei neue das Gleichgewicht nicht störende Kräfte hinzuzufügen, welche ebenso, wie die schon vorhandenen, auf bestimmte Puncte des Körpers mit parallel bleibenden Richtungen \NFolio{MB3}{199}wirken, und wodurch es geschieht, dass der Körper eine Gleichgewichtsaxe von gegebener Richtung erhält.}

Denn seien \(P_1\) und \(P_2\), oder, wenn wir sie nach den drei Coordinatenaxen zerlegen, \((X_1, Y_1, Z_1)\) und \((X_2, Y_2, Z_2)\) die zwei neuen Kräfte; \(A_1\) und \(A_2\), oder \((x_1, y_1, z_1)\) und \((x_2, y_2, z_2)\) ihre Angriffspuncte. Da das anfängliche Gleichgewicht des Körpers durch Hinzufügung dieser zwei Kräfte nicht aufgehoben werden soll, so müssen letztere zu Anfange einander ebenfalls das Gleichgewicht halten. Mithin muss sein (\Go{or-1.1-s66}{§. 66}):
\[\begin{gathered}X_1+X_2=0,\quad Y_1+Y_2=0,\quad Z_1+Z_2=0,\\ y_1Z_1+y_2Z_2=z_1Y_1+z_2Y_2,\quad z_1X_1+z_2X_2=x_1Z_1+x_2Z_2,\\ x_1Y_1+x_2Y_2=y_1X_1+y_2X_2,\end{gathered}\]
und wenn wir \(X_1\), \(Y_1\), \(Z_1\) hieraus eliminiren:
\[\begin{gathered}(y_2-y_1)Z_2=(z_2-z_1)Y_2,\quad (z_2-z_1)X_2=(x_2-x_1)Z_2,\\ (x_2-x_1)Y_2=(y_2-y_1)X_2,\end{gathered}\]
folglich, wenn wir noch die von \(A_1\) bis \(A_2\) gezogene Gerade gleich \(r\), die Cosinus der Winkel dieser Geraden mit den Coordinatenaxen gleich \(\lambda\), \(\mu\), \(\nu\), und daher
\[x_2-x_1=r\lambda,\quad y_2-y_1=r\mu,\quad z_2-z_1=r\nu\]
setzen:
\[X_2:Y_2:Z_2=\lambda:\mu:\nu.\]

Mithin wirkt \(P_2\) in der Linie \(r\), wie schon aus dem VIII. Grundsatze in \Go{or-1.1-s14}{§. 14} fliesst, und es ist, wenn wir diese Kraft positiv annehmen, sobald sie nach der Richtung \(A_1A_2\) wirkt, also den Punct \(A_2\) von \(A_1\) zu entfernen strebt:
\[X_2=P_2\lambda,\quad Y_2=P_2\mu,\quad Z_2=P_2\nu.\]

Hiermit haben wir in unserem Systeme von Kräften über sieben neue Grössen: \(x_1\), \(y_1\), \(z_1\), \(r\), \(P_2\) und die zwei Verhältnisse zwischen \(\lambda\), \(\mu\), \(\nu\) zu verfügen, und werden diese Grössen auf unendlich viele Arten so bestimmen können, dass den drei Gleichungen \Go{or-eq-977-8}{(8)}, in denen \(\varphi\), \(\chi\), \(\psi\) als gegeben anzusehen sind, Genüge geschieht. Die Rechnung hierzu, deren Ergebniss uns im nächsten Kapitel von besonderem Nutzen sein wird, ist folgende.

Heissen \(F'\), \(G'\), \(H'\), \(f'\), \(g'\), \(h'\) die Werthe, welche \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) erhalten, sobald noch die Kräfte \(P_1\) und \(P_2\) zu dem gegebenen Systeme hinzugefügt werden, so ist zufolge der Gleichungen \Go{or-eq-939-4}{(4)}:
\[F'=F+y_1Z_1+y_2Z_2=F+(y_2-y_1)Z_2=F+rP_2\mu\nu,\]
und wenn noch der Kürze willen
\[rP_2=Q\tag{a}\] \NFolio{MB3}{200}gesetzt wird:
\[F'=F+Q\mu\nu,\]
und ebenso
\[G'=G+Q\nu\lambda,\quad H'=H+Q\lambda\mu,\]
ferner:
\[f'=f+y_1Y_1+y_2Y_2+z_1Z_1+z_2Z_2=f+(y_2-y_1)Y_2+(z_2-z_1)Z_2,\]
d. i.
\[f'=f+Q(\mu^{2}+\nu^{2}),\]
und ebenso
\[g'=g+Q(\nu^{2}+\lambda^{2}),\quad h'=h+Q(\lambda^{2}+\mu^{2}).\]

Soll nun das jetzt um \(P_1\) und \(P_2\) vermehrte und durch \(F'\), \(G'\), \(H'\), \(f'\), \(g'\), \(h'\) bestimmte System eine durch \(\varphi\), \(\chi\), \(\psi\) gegebene Axe des Gleichgewichtes haben, so muss sein \Go{or-eq-977-8}{(8)}:
\[\begin{aligned}G'\psi+H'\chi-f'\varphi&=0,\\ H'\varphi+F'\psi-g'\chi&=0,\\ F'\chi+G'\varphi-h'\psi&=0.\end{aligned}\]

Substituirt man hierin die für \(F'\), \(G'\), \(H'\), \(f'\), \(g'\), \(h'\) erhaltenen Werthe, so wird die erste dieser Gleichungen:
\[G\psi+H\chi-f\varphi=Q[\varphi(\mu^{2}+\nu^{2})-\lambda(\mu\chi+\nu\psi)]=Q(\varphi-\varkappa\lambda),\]
wenn man die Relation
\[\lambda^{2}+\mu^{2}+\nu^{2}=1\tag{b}\]
beachtet und
\[\lambda\varphi+\mu\chi+\nu\psi=\varkappa\tag{c}\]
setzt.

Ebenso verwandeln sich die beiden anderen Gleichungen in:
\[\begin{aligned}H\varphi+F\psi-g\chi&=Q(\chi-\varkappa\mu),\\ F\chi+G\varphi-h\psi&=Q(\psi-\varkappa\nu).\end{aligned}\]

Um diese Formeln und die nachfolgende Rechnung noch mehr abzukürzen, setze man die als bekannt anzusehenden Grössen
\[\left\{\begin{aligned}G\psi+H\chi-f\varphi&=D\alpha,\\ H\varphi+F\psi-g\chi&=D\beta,\\ F\chi+G\varphi-h\psi&=D\gamma,\end{aligned}\right.\tag{d}\]
und
\[\alpha^{2}+\beta^{2}+\gamma^{2}=1,\tag{e}\]
wobei aus (\emph{d}) die Verhältnisse zwischen \(\alpha\), \(\beta\), \(\gamma\), und hieraus in Verbindung mit (\emph{e}) diese Grössen selbst, so wie auch \(D\), sich finden lassen.

Die drei Bedingungsgleichungen werden damit:
\NFolio{MB3}{201}\[\left\{\begin{aligned}D\alpha&=Q(\varphi-\varkappa\lambda),\\ D\beta&=Q(\chi-\varkappa\mu),\\ D\gamma&=Q(\psi-\varkappa\nu).\end{aligned}\right.\tag{f}\]

Aus den fünf Gleichungen (\emph{b}), (\emph{c}), (\emph{f}) muss man nun die Werthe der eben so viel Unbekannten \(\lambda\), \(\mu\), \(\nu\), \(\varkappa\), \(Q\) zu bestimmen suchen. Zu dem Ende multiplicire man die drei Gleichungen (\emph{f}) resp. mit \(\varphi\), \(\chi\), \(\psi\) und addire sie hierauf, so kommt mit Berücksichtigung von \Go{or-eq-948-11}{(11)} und (\emph{c}):
\[D(\alpha\varphi+\beta\chi+\gamma\psi)=Q(1-\varkappa^{2}).\]

Ebenso folgt mit Rücksicht auf (\emph{b}) und (\emph{c}), wenn man die Gleichungen (\emph{f}), nach vorausgegangener Multiplication mit \(\lambda\), \(\mu\), \(\nu\), addirt, und \(D\) von Null verschieden annimmt, indem sonst die drei Grössen \(G\psi+H\chi-f\varphi\), etc. in (\emph{d}) Null wären, mithin das System die durch \(\varphi\), \(\chi\), \(\psi\) gegebene Axe zur Gleichgewichtsaxe schon hätte und keine neuen Kräfte deshalb hinzuzufügen nöthig wäre:
\[\alpha\lambda+\beta\mu+\gamma\nu=0.\tag{g}\]

Addirt man endlich die Gleichungen (\emph{f}), nachdem man sie mit \(\alpha\), \(\beta\), \(\gamma\) multiplicirt hat, so kommt mit Rücksicht auf (\emph{e}) und (\emph{g}):
\[D=Q(\alpha\varphi+\beta\chi+\gamma\psi).\]

Hieraus fliesst sogleich:
\[Q=\frac{D}{\alpha\varphi+\beta\chi+\gamma\psi},\tag{h}\]
\[1-\varkappa^{2}=(\alpha\varphi+\beta\chi+\gamma\psi)^{2},\tag{i}\]
oder weil
\[1=(\alpha^{2}+\beta^{2}+\gamma^{2})(\varphi^{2}+\chi^{2}+\psi^{2})\]
ist:
\[\varkappa^{2}=(\beta\psi-\gamma\chi)^{2}+(\gamma\varphi-\alpha\psi)^{2}+(\alpha\chi-\beta\varphi)^{2}.\tag{i*}\]

Die Werthe von \(\lambda\), \(\mu\), \(\nu\) ergeben sich dann aus (\emph{f}), nämlich
\[\lambda=\frac{Q\varphi-D\alpha}{Q\varkappa}=\frac{\varphi-\alpha(\alpha\varphi+\beta\chi+\gamma\psi)}{\varkappa},\quad \text{u. s. w.}\tag{k}\]

Somit ist unsere Aufgabe: Zu einem durch \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) gegebenen Systeme von Kräften, welche sich das Gleichgewicht halten, zwei neue Kräfte hinzuzufügen, wodurch das System eine durch \(\varphi\), \(\chi\), \(\psi\) ihrer Richtung nach gegebene Axe des Gleichgewichtes erhält, als gelöst zu betrachten.

Aus \(F\), \(G\), \(H\), \(f\), \(g\), \(h\), \(\varphi\), \(\chi\), \(\psi\) berechne man nämlich mittelst der Formeln (\emph{d}) und (\emph{e}) die Werthe von \(D\), \(\alpha\), \(\beta\), \(\gamma\), und hieraus mit Hülfe der Formeln (\emph{h}), (\emph{i}) oder (\emph{i}*), und mit (\emph{k}) die Werthe von \(Q\), \(\varkappa\) und \(\lambda\), \(\mu\), \(\nu\). In einer Geraden, parallel mit der durch \(\lambda\), \(\mu\), \(\nu\) \NFolio{MB3}{202}bestimmten Richtung, nehme man hierauf beliebig zwei Puncte \(A_1\) und \(A_2\) und lasse resp. auf sie zwei einander gleiche Kräfte \(P_1\) und \(P_2\) nach entgegengesetzten Richtungen in der Geraden wirken, dergestalt, dass, vermöge (\emph{a}), \(A_1A_2.P_2=Q\) ist, und \(P_2\) die Richtung \(A_1A_2\) oder \(A_2A_1\) hat, also die Kräfte \(P_1\), \(P_2\) die Linie \(A_1A_2\) aus einander zu ziehen oder zusammenzudrücken streben, jenachdem \(Q\) positiv oder negativ ist; und es wird das um diese zwei Kräfte vermehrte System bei Drehung des Körpers um die durch \(\varphi\), \(\chi\), \(\psi\) gegebene Axe im Gleichgewichte beharren.

\SecKey{1.1-s136}§. 136. \Sp{Zusätze und Erläuterungen}. \emph{a}) Von \(\varkappa\) wird unmittelbar nur das Quadrat gefunden. Dieses ist vermöge (\emph{i}*) positiv, und daher \(\varkappa\), folglich die Lösung der Aufgabe überhaupt, immer möglich. Ob man von den daraus entspringenden zwei Vorzeichen für \(\varkappa\) das positive oder negative nimmt, ist gleichgültig. Denn mit Aenderung des Zeichens von \(\varkappa\) ändern sich auch die Zeichen der Cosinus \(\lambda\), \(\mu\), \(\nu\). Eine durch \(-\lambda\), \(-\mu\), \(-\nu\) bestimmte Gerade aber hat dieselbe Lage gegen das Coordinatensystem, als eine durch \(\lambda\), \(\mu\), \(\nu\) bestimmte, nur die entgegengesetzte Richtung der letzteren; und die Seite, nach welcher man die Richtung positiv nimmt, hat auf das Endresultat keinen Einfluss.

\emph{b}) Mit nur einiger Aufmerksamkeit auf die Formeln des \Go{or-1.1-s135}{§. 135} wird man wahrnehmen, dass die zwei Hauptstücke, welche zur Lösung unserer Aufgabe erforderlich sind: die anfängliche Lage der Linie \(A_1A_2\) und die Grösse \(Q\), auch durch eine sehr einfache Construction aus den gegebenen Grössen \(F\), \(G\), \(H\), \(f\), \(g\), \(h\), \(\varphi\), \(\chi\), \(\psi\) gefunden werden können.

Man drücke die drei Grössen
\[G\psi+H\chi-f\varphi,\quad \text{etc.}\]
in (\emph{d}) durch Linien aus, trage dieselben vom Anfangspuncte der Coordinaten aus auf die Axen der \(x\), \(y\), \(z\) und vollende die Figur zu einem Parallelepipedum. Zufolge der Formeln (\emph{d}) und (\emph{e}) ist alsdann \(D\) gleich der vom Anfangspuncte aus gezogenen Diagonale dieses Parallelepipedums, und \(\alpha\), \(\beta\), \(\gamma\) sind die Cosinus der Winkel, welche \(D\) mit den Axen der \(x\), \(y\), \(z\) macht. Man bezeichne die Richtung dieser Diagonale mit \(\Delta\) (vergl. \Go{or-fig-MB3_202.43}{Fig. 43}) und ebenso die Richtung der Gleichgewichtsaxe mit \(\Phi\) und die anfängliche Richtung von \(A_1A_2\) mit \(\Lambda\). Da nun \(\Phi\) und \(\Lambda\) ebenso \NFolio{MB3}{203}durch \(\varphi\), \(\chi\), \(\psi\) und \(\lambda\), \(\mu\), \(\nu\), wie \(\Delta\) durch \(\alpha\), \(\beta\), \(\gamma\) bestimmt werden, so ist
\[\begin{aligned} \varkappa=\lambda\varphi+\mu\chi+\nu\psi&=\cos\Lambda\Phi, \\ \alpha\varphi+\beta\chi+\gamma\psi&=\cos\Delta\Phi, \\ \alpha\lambda+\beta\mu+\gamma\nu&=\cos\Delta\Lambda. \end{aligned}\]

\Figs{\OneFig{MB3_202.43}{43}}
Hiermit werden die Gleichungen (\emph{g}) und (\emph{i}):
\[\cos\Delta\Lambda=0 \text{ und } \sin\Lambda\Phi^{2}=\cos\Delta\Phi^{2}.\]

Denken wir uns daher sämmtliche drei Linien \(\Delta\), \(\Lambda\) und \(\Phi\) durch einen und denselben Punct gehend, so schneiden sich \(\Delta\) und \(\Lambda\) unter rechten Winkeln, und hiermit kann die Gleichung (\emph{i}) nicht anders bestehen, als wenn \(\Phi\) mit \(\Delta\) und \(\Lambda\) in einer Ebene liegt.

Mittelst der bekannten Linien \(\Phi\) und \(\Delta\) wird demnach \(\Lambda\) ganz einfach dadurch gefunden, dass man in der durch \(\Phi\) und \(\Delta\) bestimmten Ebene auf \(\Delta\) eine Normale errichtet. --- Zieht man hierauf durch die Endpuncte des in \(\Delta\) liegenden Abschnitts \(D\) Parallelen mit \(\Lambda\), so wird vermöge der Gleichung (\emph{h}), welche jetzt in
\[Q=D.\sec\Delta\Phi\]
übergeht, der zwischen diesen Parallelen enthaltene Theil von \(\Phi\) gleich \(Q\) sein.

\emph{c}) Sobald der Körper um die Gleichgewichtsaxe gedreht zu werden anfängt, gehen die Kräfte \(P_1\) und \(P_2\), welche anfangs in die Linie \(A_1A_2\) fallen und sich das Gleichgewicht halten, in ein Paar über, und dieses Paar ist mit den gegebenen Kräften des Systems stets im Gleichgewichte, folglich das Paar \(-P_1\), \(-P_2\) mit den gegebenen Kräften gleichwirkend. Wir können daher das im Vorigen erhaltene Resultat auch folgendergestalt ausdrücken:

\emph{Wird ein Körper, auf welchen mehrere sich das Gleichgewicht haltende Kräfte wirken, um eine Axe gedreht, so hört das Gleichgewicht im Allgemeinen auf, und die Wirkung der Kräfte reducirt sich auf die eines Paares, dessen Kräfte man ebenso, wie die ersteren Kräfte, auf zwei bestimmte Puncte des Körpers mit unveränderter Richtung und Intensität wirkend setzen kann.}

\emph{d}) Dass sich das Gleichgewicht bei Verrückung des Körpers in die Wirkung eines Paares verwandelt, geht schon aus den ersten drei Bedingungen des Gleichgewichtes:
\[\Sigma X=0, \quad \Sigma Y=0, \quad \Sigma Z=0,\]
hervor, als welche von den Angriffspuncten und mithin von der Verrückung unabhängig sind und auch dann noch stattfinden, wenn sich das System auf ein Paar reducirt (\Go{or-1.1-s70}{§. 70}). Dass aber bei Drehung des Körpers um eine und dieselbe Axe die Angriffspuncte, Richtung \NFolio{MB3}{204}und Intensität der Kräfte des Paares unveränderlich angenommen werden können, folgt erst aus der jetzt entwickelten Theorie.

\emph{e}) Von den sieben Grössen \(x_1\), \(y_1\), \(z_1\), \(r\), \(P_2\), \(\lambda:\mu\), \(\mu:\nu\), welche zur vollkommenen Bestimmung der zwei hinzuzufügenden Kräfte \(P_1\), \(P_2\) und ihrer Angriffspuncte \(A_1\), \(A_2\) erforderlich sind, können durch die drei Bedingungsgleichungen für die Fortdauer des Gleichgewichtes bei der Drehung um eine gegebene Axe nur drei, oder drei von den sieben abhängige Grössen bestimmte Werthe erhalten. In der That fanden wir durch unsere Rechnung nur den Werth des Products \(rP_2\) und die durch \(\lambda:\mu\) und \(\mu:\nu\) bestimmte Lage von \(r\) gegen die Coordinatenaxen. Vier Stücke, wofür wir die drei Coordinaten \(x_1\), \(y_1\), \(z_1\) des einen Angriffspunctes \(A_1\) und seinen Abstand \(r\) vom anderen \(A_2\) rechnen können, blieben der Willkür überlassen.

Es ist nicht schwer, von der willkürlichen Beschaffenheit dieser vier Stücke aus der Natur der Sache selbst sich zu überzeugen. Denn sei \(s\) irgend eine mit \(r\) parallele und, eben so wie \(r\), mit dem Körper fest verbundene Linie, auf deren Endpuncte zwei einander gleiche und einander direct entgegengesetzte Kräfte \(S_1\) und \(S_2\) wirken, so dass \(sS_2=Q\). Nachdem der Körper gedreht worden, mache die Linie \(r\), und folglich auch die mit ihr parallel gebliebene \(s\), mit den der anfänglichen Lage von \(r\) und \(s\) parallel gebliebenen Kräften \(P_1\), \(P_2\), \(S_1\), \(S_2\) den Winkel \(\delta\). Hiermit haben sich \(P_1\) und \(P_2\) in ein Paar verwandelt, dessen Moment gleich
\[rP_2.\sin\delta=Q.\sin\delta,\]
und ebenso sind \(S_1\) und \(S_2\) in ein Paar übergegangen, dessen Moment gleich
\[sS_2.\sin\delta=Q.\sin\delta.\]
Beide Paare haben mithin einander gleiche Momente, und da sie überdies, wie leicht einzusehen, in parallelen Ebenen liegen, so haben sie auch gleiche Wirkung, und es kann folglich das eine für das andere gesetzt werden.

\SecKey{1.1-s137}§. 137. Ein System von Kräften, welche nicht im Gleichgewichte sind, kann, wo nicht schon durch \Sp{eine}, doch immer durch \Sp{zwei} neue Kräfte, und dieses \Sp{auf unendlich viele Arten}, in den Zustand des Gleichgewichtes gebracht werden. So wie wir nun im Vorigen zu einem schon im Gleichgewichte befindlichen Systeme zwei neue Kräfte hinzufügten, wodurch das Gleichgewicht nicht nur nicht gestört wurde, sondern auch bei der darauf folgenden Drehung um eine gegebene Axe noch fortdauerte, so wollen wir jetzt bei einem Systeme von Kräften, welche nicht im Gleichgewichte sind, \NFolio{MB3}{205}die zwei zum Gleichgewichte noch erforderlichen Kräfte so zu bestimmen suchen, dass das Gleichgewicht durch die Drehung um eine gegebene Axe nicht unterbrochen wird.

Indem wir die ursprünglichen Kräfte und die zwei hinzuzufügenden, so wie die Angriffspuncte ihrer aller mit denselben Charakteren, wie vorhin, ausdrücken und überdies
\[\EqKey{or-eq-1017-1}\left\{\begin{gathered} \Sigma X=A, \quad \Sigma yZ=F, \quad \Sigma zY=F', \\ \Sigma Y=B, \quad \Sigma zX=G, \quad \Sigma xZ=G', \\ \Sigma Z=C, \quad \Sigma xY=H, \quad \Sigma yX=H', \\ \Sigma(yY+zZ)=f, \quad \Sigma(zZ+xX)=g, \\ \Sigma(xX+yY)=h \end{gathered}\right. \tag{1}\]
setzen, haben wir zuerst wegen des anfänglichen Gleichgewichtes die sechs Gleichungen:
\[\EqKey{or-eq-1017-2}\left\{\begin{aligned} X_1+X_2+A&=0, \\ Y_1+Y_2+B&=0, \\ Z_1+Z_2+C&=0. \end{aligned}\right. \tag{2}\]
\[\EqKey{or-eq-1017-3}\left\{\begin{aligned} y_1Z_1+y_2Z_2+F&=z_1Y_1+z_2Y_2+F'=F'', \\ z_1X_1+z_2X_2+G&=x_1Z_1+x_2Z_2+G'=G'', \\ x_1Y_1+x_2Y_2+H&=y_1X_1+y_2X_2+H'=H''. \end{aligned}\right. \tag{3}\]

Setzen wir ferner
\[\EqKey{or-eq-1018-4}\left\{\begin{aligned} y_1Y_1+y_2Y_2+z_1Z_1+z_2Z_2+f&=f', \\ z_1Z_1+z_2Z_2+x_1X_1+x_2X_2+g&=g', \\ x_1X_1+x_2X_2+y_1Y_1+y_2Y_2+h&=h', \end{aligned}\right. \tag{4}\]
und wird, wie im Vorigen, die Richtung der Gleichgewichtsaxe durch \(\varphi\), \(\chi\), \(\psi\) bestimmt, so kommen wegen der Fortdauer des Gleichgewichtes zu den sechs Gleichungen \Go{or-eq-1017-2}{(2)} und \Go{or-eq-1017-3}{(3)} noch die drei hinzu
\[\EqKey{or-eq-1018-5}\left\{\begin{aligned} G''\psi+H''\chi&=f'\varphi, \\ H''\varphi+F''\psi&=g'\chi, \\ F''\chi+G''\varphi&=h'\psi; \end{aligned}\right. \tag{5}\]
und man hat somit zur Bestimmung der zwölf gesuchten Grössen \(X_1\), \(\ldots\), \(Z_2\), \(x_1\), \(\ldots\), \(z_2\) nicht mehr als neun Gleichungen, so dass drei dieser Grössen oder drei von ihnen abhängige Functionen der Willkür überlassen bleiben.

Den Anfang der hierzu nöthigen Rechnung mache man damit, dass man \(X_1\), \(Y_1\), \(Z_1\) aus \Go{or-eq-1017-3}{(3)} und \Go{or-eq-1018-4}{(4)} mittelst \Go{or-eq-1017-2}{(2)} eliminirt. Setzt man dabei, wie im Obigen, die von \((x_1, y_1, z_1)\) bis \((x_2, y_2, z_2)\) gezogene Gerade gleich \(r\), und die Cosinus der Winkel dieser Geraden mit den drei Coordinatenaxen gleich \(\lambda\), \(\mu\), \(\nu\), also
\NFolio{MB3}{206}\[\EqKey{or-eq-1019-6}\left\{\begin{gathered} x_2-x_1=r\lambda, \quad y_2-y_1=r\mu, \quad z_2-z_1=r\nu, \\ \lambda^{2}+\mu^{2}+\nu^{2}=1, \end{gathered}\right. \tag{6}\]
so kommt nach vollzogener Elimination:
\[\EqKey{or-eq-1019-7}\left\{\begin{aligned} r\mu Z_2-y_1C+F&=r\nu Y_2-z_1B+F'=F'', \\ r\nu X_2-z_1A+G&=r\lambda Z_2-x_1C+G'=G'', \\ r\lambda Y_2-x_1B+H&=r\mu X_2-y_1A+H'=H'', \end{aligned}\right. \tag{7}\]
\[\EqKey{or-eq-1019-8}\left\{\begin{aligned} r\mu Y_2+r\nu Z_2-y_1B-z_1C+f&=f', \\ r\nu Z_2+r\lambda X_2-z_1C-x_1A+g&=g', \\ r\lambda X_2+r\mu Y_2-x_1A-y_1B+h&=h'. \end{aligned}\right. \tag{8}\]

Da die Substitution dieser Werthe von \(F''\), \(\ldots\), \(h'\) in \Go{or-eq-1018-5}{(5)} eine allzu complicirte Rechnung geben würde, so wollen wir das Coordinatensystem so gelegt annehmen, dass die Axe der \(z\) mit der Axe, um welche der Körper gedreht werden soll, zusammenfällt. Hierdurch werden \(\varphi=0\), \(\chi=0\), \(\psi=1\), die Gleichungen \Go{or-eq-1018-5}{(5)} reduciren sich damit auf
\[G''=0, \quad F''=0, \quad h'=0,\]
und wir bekommen vermöge \Go{or-eq-1019-7}{(7)} und \Go{or-eq-1019-8}{(8)} folgende sechs, die Lösung unsers Problems enthaltenden, Gleichungen:
\[\left\{\begin{aligned} &r\mu Z_2-y_1C+F=0, \\ &r\nu Y_2-z_1B+F'=0, \\ &r\nu X_2-z_1A+G=0, \\ &r\lambda Z_2-x_1C+G'=0, \\ &r\lambda Y_2-x_1B+H=r\mu X_2-y_1A+H', \\ &r\lambda X_2+r\mu Y_2-x_1A-y_1B+h=0, \end{aligned}\right. \tag{\emph{a}}\]
welche sich nach Elimination von \(X_2\), \(Y_2\), \(Z_2\) auf folgende drei reduciren:
\[\left\{\begin{aligned} &\lambda(F-y_1C)-\mu(G'-x_1C)=0, \\ &\lambda(F'-z_1B)-\mu(G-z_1A)+\nu(H'-H+x_1B-y_1A)=0, \\ &\lambda(G-z_1A)+\mu(F'-z_1B)-\nu(h-x_1A-y_1B)=0. \end{aligned}\right. \tag{\emph{b}}\]

Hieraus kann man noch \(\lambda\), \(\mu\), \(\nu\) wegschaffen und man erhält damit:
\[\begin{aligned} 0=&[(F-y_1C)(G-z_1A)-(G'-x_1C)(F'-z_1B)](h-x_1A-y_1B) \\ &-[(F-y_1C)(F'-z_1B)-(G'\Sic{47}-x_1C)(G-z_1A)](H'-H+x_1B-y_1A), \end{aligned} \tag{\emph{c}}\]
eine Gleichung, die, wie die weitere Entwickelung derselben zeigt, nur vom zweiten Grade ist.

Der Punct \((x_1, y_1, z_1)\) liegt demnach in einer Fläche der zweiten Ordnung; und in derselben Fläche ist auch der Punct \((x_2, y_2, z_2)\) enthalten. Denn die Gleichungen (\emph{b}), und folglich auch die aus \NFolio{MB3}{207}ihnen abgeleitete (\emph{c}), bleiben auch dann noch richtig, wenn man für \(x_1\), \(y_1\), \(z_1\) resp. \(x_1+r\lambda\), \(y_1+r\mu\), \(z_1+r\nu\), als die Werthe von \(x_2\), \(y_2\), \(z_2\), substituirt. Da ferner bei dieser Substitution die Grösse \(r\) herausgeht, und daher ganz willkürlich angenommen werden kann, so erhellt, dass nicht nur die Puncte \((x_1, y_1, z_1)\) und \((x_2, y_2, z_2)\) selbst, sondern auch alle übrigen mit ihnen in einer Geraden liegenden Puncte in der Fläche enthalten sind, dass mithin diese Fläche der zweiten Ordnung durch Bewegung einer Geraden erzeugt werden kann und folglich ein hyperbolisches Hyperboloid ist.

\emph{Hat man demnach ein System von Kräften, welche nicht im Gleichgewichte sind, so können zwei Kräfte hinzugefügt werden, wodurch ein auch bei der Drehung um eine gegebene Axe fortdauerndes Gleichgewicht entsteht; oder, was dasselbe ist: die zwei Kräfte, auf welche das System zurückgeführt werden kann, lassen sich so bestimmen, dass das System bei der Drehung um eine gegebene Axe auf sie reducirbar bleibt. Dabei lässt sich ein hyperbolisches Hyperboloid angeben, von dessen zwei die Fläche erzeugenden Geraden die eine die Eigenschaft besitzt, dass die Angriffspuncte der zwei Kräfte willkürlich in irgend einer der Lagen dieser Geraden genommen werden können.}

Sind auf diese Weise die zwei Angriffspuncte bestimmt worden, so ergeben sich die zwei Kräfte selbst aus (\emph{a}) und \Go{or-eq-1017-2}{(2)}.

\SecKey{1.1-s138}§. 138. Die zwei Kräfte, auf welche ein System von Kräften im Allgemeinen immer zurückgeführt werden kann, wurden in \Go{or-1.1-s137}{§. 137} so bestimmt, dass, wenn der Körper, auf den die Kräfte wirken, um eine gegebene Axe gedreht wird, diese zwei Kräfte mit den Kräften des Systems immer gleichwirkend bleiben. Die Wirkung der zwei Kräfte, und mithin der Kräfte des Systems, auf die Axe wird während der Drehung im Allgemeinen veränderlich sein, da die Angriffspuncte der zwei Kräfte gegen die Axe eine immer andere Lage bei der Drehung im Allgemeinen einnehmen. Nur in dem Falle werden die Kräfte des Systems auf die Axe fortwährend dieselbe Wirkung ausüben, wenn von den zwei Kräften, auf welche sie reducirt worden sind, die Angriffspuncte in die Axe selbst fallen.

Eine solche Axe, welche die Eigenschaft besitzt, dass, wenn der Körper um sie gedreht wird, die auf ihn wirkenden Kräfte auf zwei die Axe selbst treffende Kräfte reducirbar bleiben, und dass mithin, wenn an ihr die zwei Kräfte nach entgegengesetzter Richtung angebracht werden, ein auch bei der Drehung dauerndes Gleichgewicht entsteht, eine solche Axe wollen wir \Sp{eine Hauptaxe der Drehung} nennen.

Sie ist in gewissem Sinne dasselbe für ein System von Kräften, \NFolio{MB3}{208}die keine einfache Resultante haben, was für parallele Kräfte, die sich auf eine einzige Kraft reduciren lassen, der Mittelpunct war. Denn so wie der Mittelpunct eines Systems paralleler Kräfte bei Drehung des Körpers um denselben fortwährend den nämlichen auf ihn unmittelbar gerichteten Druck erleidet, so wird auch die Hauptaxe, wenn der Körper um sie gedreht wird, von den Kräften des Systems stets auf dieselbe Weise gedrückt und kann durch zwei an ihr selbst angebrachte Kräfte im Gleichgewichte erhalten werden.

\SecKey{1.1-s139}§. 139. Die Hauptaxe der Drehung, welche einem gegebenen Systeme von Kräften zukommt, kann aus den Formeln des \Go{or-1.1-s137}{§. 137} ohne Schwierigkeit gefunden werden. Es wurde daselbst durch \(\varphi\), \(\chi\), \(\psi\) die Richtung der Drehungsaxe überhaupt, und durch \(\lambda\), \(\mu\), \(\nu\) die Richtung der Geraden bestimmt, an welcher die zwei zur Erhaltung des Gleichgewichtes nöthigen Kräfte angebracht wurden. Ist nun die Axe der Drehung eine Hauptaxe, so sind beide Richtungen identisch, und es ist daher in diesem Falle:
\[\varphi=\lambda, \quad \chi=\mu, \quad \psi=\nu.\]

Hiermit werden die Gleichungen \Go{or-eq-1018-5}{(5)}:
\[\EqKey{or-eq-1029-5S}\left\{\begin{aligned} H''\mu+G''\nu&=f'\lambda, \\ F''\nu+H''\lambda&=g'\mu, \\ G''\lambda+F''\mu&=h'\nu. \end{aligned}\right. \tag{5*}\]

Man substituire darin für \(f'\), \(g'\), \(h'\) ihre Werthe aus \Go{or-eq-1019-8}{(8)}, und für \(F''\), \(G''\), \(H''\) ihre Werthe aus \Go{or-eq-1019-7}{(7)}, und zwar für jede der letzteren Grössen ihren ersten oder zweiten Werth aus \Go{or-eq-1019-7}{(7)}, je nachdem sie im ersten oder zweiten Gliede der linken Seite der Gleichungen \Go{or-eq-1029-5S}{(5*)} sich befindet. Dies gibt nach leichter Reduction:
\[\begin{aligned} (H-x_1B)\mu+(G'-x_1C)\nu&=(f-y_1B-z_1C)\lambda, \\ (F-y_1C)\nu+(H'-y_1A)\lambda&=(g-z_1C-x_1A)\mu, \\ (G-z_1A)\lambda+(F\Sic{48}-z_1B)\mu&=(h-x_1A-y_1B)\nu; \end{aligned}\]
und wenn man noch die Gleichungen \Go{or-eq-1019-7}{(7)} resp. mit \(\lambda\), \(\mu\), \(\nu\) multiplicirt und dann addirt:
\[\begin{gathered} (F-F'-y_1C+z_1B)\lambda+(G-G'-z_1A+x_1C)\mu \\ +(H-H'-x_1B+y_1A)\nu=0. \end{gathered}\]

Dies sind die Gleichungen, welche nach Wegschaffung von \(X_2\), \(Y_2\), \(Z_2\) aus \Go{or-eq-1018-5}{(5)} und \Go{or-eq-1019-7}{(7)} übrigbleiben, und aus denen die in ihnen noch vorkommenden Unbekannten \(x_1\), \(y_1\), \(z_1\), \(\lambda\), \(\mu\), \(\nu\) zu bestimmen sind.

Man setze der Kürze willen
\NFolio{MB3}{209}\[\EqKey{or-eq-1032-9}\left\{\begin{gathered} f\lambda-H\mu-G'\nu=L, \\ g\mu-F\nu-H'\lambda=M, \\ h\nu-G\lambda-F'\mu=N, \\ (F-F')\lambda+(G-G')\mu+(H-H')\nu=O. \end{gathered}\right. \tag{9}\]
\[\EqKey{or-eq-1032-10}z_1\mu-y_1\nu=\xi, \quad x_1\nu-z_1\lambda=\eta, \quad y_1\lambda-x_1\mu=\zeta, \tag{10}\]
woraus
\[\EqKey{or-eq-1032-11}\xi\lambda+\eta\mu+\zeta\nu=0 \tag{11}\]
folgt; und es werden die erhaltenen vier Gleichungen:
\[\EqKey{or-eq-1032-12}\left\{\begin{gathered} L=B\zeta-C\eta, \quad M=C\xi-A\zeta, \quad N=A\eta-B\xi, \\ O=A\xi+B\eta+C\zeta. \end{gathered}\right. \tag{12}\]

Hieraus fliesst:
\[\EqKey{or-eq-1033-13}\left\{\begin{aligned} M\nu-N\mu&=-A(\eta\mu+\zeta\nu)+B\xi\mu+C\xi\nu \\ &=(A\lambda+B\mu+C\nu)\xi \text{ wegen (11)}, \\ N\lambda-L\nu&=(A\lambda+B\mu+C\nu)\eta, \\ L\mu-M\lambda&=(A\lambda+B\mu+C\nu)\zeta; \end{aligned}\right. \tag{13}\]
und daraus in Verbindung mit der vierten der Gleichungen \Go{or-eq-1032-12}{(12)}:
\[\EqKey{or-eq-1033-14}\begin{gathered} A(M\nu-N\mu)+B(N\lambda-L\nu)+C(L\mu-M\lambda) \\ =(A\lambda+B\mu+C\nu)O, \end{gathered} \tag{14}\]
wozu noch die aus den drei ersten Gleichungen von \Go{or-eq-1032-12}{(12)} unmittelbar folgende Gleichung kommt:
\[\EqKey{or-eq-1033-15}AL+BM+CN=0. \tag{15}\]

Somit haben wir noch \(\xi\), \(\eta\), \(\zeta\), also auch \(x_1\), \(y_1\), \(z_1\) eliminirt und dadurch zwei Gleichungen zwischen \(\lambda\), \(\mu\), \(\nu\) erhalten, von denen, weil \(L\), \(M\), \(N\), \(O\) selbst homogene lineare Functionen von \(\lambda\), \(\mu\), \(\nu\) sind \Go{or-eq-1032-9}{(9)}, die Gleichung \Go{or-eq-1033-14}{(14)} eine homogene Gleichung vom zweiten, und \Go{or-eq-1033-15}{(15)} eine homogene Gleichung vom ersten Grade ist. Nehmen wir daher für den Augenblick an, dass die durch die Cosinus \(\lambda\), \(\mu\), \(\nu\) ihrer Richtung nach bestimmte Axe durch den Anfangspunct der Coordinaten gehe, so können wir \(\lambda\), \(\mu\), \(\nu\) als die Coordinaten eines Punctes der Axe betrachten, und alsdann ist \Go{or-eq-1033-14}{(14)} die Gleichung einer Kegelfläche, welche im Anfangspuncte ihre Spitze hat, \Go{or-eq-1033-15}{(15)} aber die Gleichung einer durch denselben Punct, also durch die Spitze des Kegels gehenden Ebene. Je nachdem nun jene Kegelfläche und diese Ebene sich schneiden, welches immer in zwei Geraden geschieht, oder bloss den gedachten Punct gemein haben, ist die \NFolio{MB3}{210}Lösung unserer Aufgabe möglich, oder unmöglich, und im ersten Falle wird die Richtung jeder der beiden Durchschnittslinien die Richtung der gesuchten Axe sein können.

\emph{Es gibt daher entweder zwei Hauptaxen der Drehung, die auch zusammenfallen können, oder gar keine.}

Hat man die im möglichen Falle doppelt vorhandenen Werthe der Verhältnisse zwischen \(\lambda\), \(\mu\), \(\nu\) bestimmt, so ergeben sich mittelst \Go{or-eq-1033-13}{(13)} die zugehörigen Werthe von \(\xi\), \(\eta\), \(\zeta\). Diese Werthe, zwischen denen die Gleichung \Go{or-eq-1032-11}{(11)} obwaltet, in \Go{or-eq-1032-10}{(10)} substituirt, erhält man zwischen \(x_1\), \(y_1\), \(z_1\) drei Gleichungen, von denen aus je zweien die dritte folgt, also die Gleichungen für eine gerade Linie, in welcher der eine Angriffspunct \((x_1, y_1, z_1)\) und zufolge \Go{or-eq-1019-6}{(6)} auch der andere \((x_2, y_2, z_2)\) enthalten ist. Diese mit der Richtung \((\lambda, \mu, \nu)\), wie gehörig, parallele Linie ist demnach die gesuchte Hauptaxe. In dieser können die zwei Angriffspuncte willkürlich genommen werden, da zur Bestimmung ihrer Coordinaten keine Gleichungen weiter vorhanden sind.

Die in den zwei Puncten anzubringenden Kräfte ergeben sich jetzt aus \Go{or-eq-1019-7}{(7)} und \Go{or-eq-1017-2}{(2)}. Erstere Gleichungen gehören, wenn man \(X_2\), \(Y_2\), \(Z_2\) als Coordinaten betrachtet, einer geraden Linie an, welche die durch \(\lambda\), \(\mu\), \(\nu\) bestimmte Richtung hat. Construirt man daher diese Linie, indem man \((x_2, y_2, z_2)\) zum Anfangspuncte der Coordinaten nimmt, so wird jede von \((x_2, y_2, z_2)\) bis zu einem Puncte der Linie gezogene Gerade die Kraft \((X_2, Y_2, Z_2)\) vorstellen können. --- Die andere Kraft \((X_1, Y_1, Z_1)\) ist hierauf durch die Gleichungen \Go{or-eq-1017-2}{(2)} vollkommen bestimmt.

\SecKey{1.1-s140}§. 140. Um die jetzt vorgetragene Theorie durch ein Beispiel zu erläutern, wollen wir sie auf den möglich einfachsten Fall anwenden und für ein nur aus zwei Kräften bestehendes System die zwei Hauptaxen zu bestimmen suchen.

Seien demnach \((X, Y, Z)\), \((X', Y', Z')\) die beiden Kräfte des Systems und \((x, y, z)\), \((x', y', z')\) ihre Angriffspuncte. Zur möglichsten Abkürzung der Rechnung werde die Ebene der \(x\), \(y\) so gelegt, dass die erstere Kraft in ihr enthalten und die letztere mit ihr parallel ist, und daher \(z\), \(Z\), \(Z'\) gleich Null sind. Zum Anfangspuncte der Coordinaten nehme man den Angriffspunct der ersten Kraft selbst und setze daher noch \(x\), \(y\) gleich Null. Die noch willkürliche Ebene der \(x\), \(z\) lege man durch den Angriffspunct der zweiten Kraft, wodurch \(y'=0\) wird.

Hiermit ergeben sich nach \Go{or-eq-1017-1}{(1)}:
\NFolio{MB3}{211}\[\begin{array}{lll} A=X+X', & B=Y+Y', & C=0, \\ F=0, & G=z'X', & H=x'Y', \\ F'=z'Y', & G'=0, & H'=0, \\ f=0, & g=h=x'X'; & \end{array}\]
und hieraus weiter nach \Go{or-eq-1032-9}{(9)}:
\[\begin{gathered} L=-H\mu, \quad M=h\mu, \quad N=h\nu-G\lambda-F'\mu, \\ O=-F'\lambda+G\mu+H\nu. \end{gathered}\]

Wie man leicht findet, reduciren sich damit und wegen \(C=0\) die zwei aufzulösenden Gleichungen \Go{or-eq-1033-14}{(14)} und \Go{or-eq-1033-15}{(15)} zwischen \(\lambda\), \(\mu\), \(\nu\) auf:
\[\begin{gathered} (AF'-BG)(\lambda^{2}+\mu^{2})-(AH-Bh)\lambda\nu=0, \\ (AH-Bh)\mu=0; \end{gathered}\]
und wenn man darin für \(A\), \(B\), \(G\), \(H\), \(F'\), \(h\) ihre Werthe, durch \(X\), \(\ldots\), \(z'\) ausgedrückt, setzt:
\[(XY'-X'Y)[z'(\lambda^{2}+\mu^{2})-x'\lambda\nu]=0, \tag*{I.}\]
\[(XY'-X'Y)x'\mu=0. \tag*{II.}\]

Im Allgemeinen, d. h. ohne Voraussetzung einer besonderen Beschaffenheit des Systems, ist daher zufolge II:
\[\mu=0.\]

Hiermit wird I im Allgemeinen:
\[z'\lambda^{2}-x'\lambda\nu=0,\]
also entweder
\[\lambda=0, \text{ oder } z'\lambda-x'\nu=0.\]

Für die eine der beiden Hauptaxen sind daher
\[\lambda=0, \quad \mu=0, \text{ und mithin } \nu=1;\]
für die andere aber verhalten sich
\[\lambda:\mu:\nu=x':0:z'.\]

Die eine Hauptaxe steht daher auf der Ebene der \(x\), \(y\), d. i. auf einer mit den beiden Kräften parallelen Ebene, rechtwinklig, und die andere ist parallel mit der Geraden durch die Angriffspuncte \((0, 0, 0)\) und \((x', 0, z')\) der beiden Kräfte.

Die Gleichungen selbst, welche den Hauptaxen zugehören, lassen sich nun folgendergestalt finden. Mit Anwendung der Werthe \(0\), \(0\), \(1\) für \(\lambda\), \(\mu\), \(\nu\), reduciren sich die für gegenwärtiges System bereits bemerkten Werthe von \(L\), \(M\), \(N\), \(O\) auf:
\[L=0, \quad M=0, \quad N=h, \quad O=H.\]

Hiermit, und weil \(C=0\), werden die Gleichungen \Go{or-eq-1032-12}{(12)}:
\[0=\zeta, \quad h=A\eta-B\xi, \quad H=A\xi+B\eta.\]

\NFolio{MB3}{212}Die Gleichungen \Go{or-eq-1032-10}{(10)} werden:
\[\xi=-y_1, \quad \eta=x_1, \quad \zeta=0,\]
und man erhält damit:
\[h=Ax_1+By_1, \quad H=-Ay_1+Bx_1,\]
als die Gleichungen der einen Hauptaxe. Sie gehören einer Geraden an, welche die Ebene der \(x\), \(y\) rechtwinklig in dem Puncte schneidet, dessen Coordinaten
\[x_1=\frac{Ah+BH}{A^{2}+B^{2}}, \quad y_1=\frac{Bh-AH}{A^{2}+B^{2}}\]
sind, und man erkennt bei Vergleichung derselben mit den Formeln in \Go{or-1.1-s125}{§. 125}, dass dieser Punct kein anderer, als der Mittelpunct des auf die Ebene der \(x\), \(y\) projicirten Systems ist. Denn die dortigen \(A\), \(B\), \(h\) haben hier die nämliche Bedeutung, und das dortige \(N=\Sigma(xY-yX)\) ist einerlei mit dem hiesigen \(H-H'=H\), weil \(H'=0\) ist.

Was die andere Hauptaxe anlangt, für welche \(\mu=0\) ist, und sich \(\lambda:\nu=x':z'\), also auch gleich \(h:G\) verhalten, so werden damit:
\[L=0, \quad M=0, \quad N=0;\]
folglich nach \Go{or-eq-1033-13}{(13)}:
\[\xi=0, \quad \eta=0, \quad \zeta=0;\]
und hiermit nach \Go{or-eq-1032-10}{(10)}:
\[y_1=0, \quad x_1z'-z_1x'=0,\]
welches die Gleichungen für eine Gerade sind, die durch die Puncte \((0, 0, 0)\) und \((x', 0, z')\), d. i. durch die Angriffspuncte der beiden Kräfte, geht.

\emph{Ein nur aus zwei Kräften bestehendes System hat demnach im Allgemeinen zwei verschiedene Hauptaxen. Die eine derselben steht normal auf einer Ebene, welche mit den beiden Kräften parallel ist, und trifft diese Ebene in dem Mittelpuncte der zwei auf die Ebene rechtwinklig projicirten Kräfte. Die andere Hauptaxe geht durch die Angriffspuncte der beiden Kräfte.}

Ausnahmen hiervon finden statt:

1) Wenn \(x'=0\) ist, d. h. wenn die Gerade durch die beiden Angriffspuncte auf jeder der beiden Kräfte normal steht. Denn damit wird die Gleichung II identisch, und I reducirt sich auf \(\lambda^{2}+\mu^{2}=0\); folglich ist immer
\[\lambda=0, \quad \mu=0, \quad \nu=1.\]
In diesem Falle coïncidiren also die beiden Hauptaxen mit jener Geraden.

\NFolio{MB3}{213}2) Wenn \(x'\) und \(z'\) beide gleich Null sind, d. h. wenn die zwei Kräfte einen gemeinschaftlichen Angriffspunct haben. Alsdann werden die Gleichungen I und II für alle Verhältnisse zwischen \(\lambda\), \(\mu\), \(\nu\) erfüllt, und jede durch den gemeinsamen Angriffspunct gehende Gerade besitzt die Eigenschaft einer Hauptaxe.

3) Wenn \(XY'=X'Y\), d. h. wenn die zwei Kräfte parallele Richtungen haben. Denn auch hier bleiben die Verhältnisse zwischen \(\lambda\), \(\mu\), \(\nu\) unbestimmt, und jede durch den Mittelpunct der zwei parallelen Kräfte gelegte Gerade ist eine Hauptaxe.

Ist \(z'\) allein gleich Null, hat man also zwei einander nicht parallele auf zwei verschiedene Puncte in einer und derselben Ebene wirkende Kräfte, so reducirt sich I auf \(\lambda\nu=0\), und es ist folglich entweder
\[\lambda=0, \quad \mu=0, \quad \nu=1,\]
oder
\[\lambda=1, \quad \mu=0, \quad \nu=0.\]
In diesem Falle gibt es daher, wie im Allgemeinen, und wie auch zu erwarten stand, zwei Hauptaxen. Die eine derselben ist ein auf der Ebene der Kräfte in dem Mittelpuncte der letzteren errichtetes Perpendikel; die andere ist die Verbindungslinie der beiden Angriffspuncte \((0, 0, 0)\) und \((x', 0, 0)\), und fällt daher jetzt mit der Axe der \(x\) zusammen.

\SecKey{1.1-s141}§. 141. Dass, wenn ein der Wirkung nur zweier Kräfte unterworfener Körper um eine der beiden in \Go{or-1.1-s140}{§. 140} gefundenen Axen gedreht wird, die zwei Kräfte gleichwirkend mit zwei an der jedesmaligen Axe selbst angebrachten Kräften bleiben, die von unveränderlicher Lage und Intensität sind, dies ist für die Axe, welche durch die Angriffspuncte der zwei gegebenen Kräfte geht, von selbst klar. Dass aber dasselbe auch für die andere Axe gilt, welche auf der mit beiden Kräften parallelen Ebene normal steht, erhellt ohne Hülfe des Calculs auf folgende Weise.

Seien \(PQ\) und \(P'Q'\) (vergl. \Go{or-fig-MB3_213.44}{Fig. 44}) die beiden Kräfte, \(P\) und \(P'\) ihre Angriffspuncte, \(MN\) eine durch \(PQ\) gelegte und mit \(P'Q'\) parallele Ebene. \(RS\) sei die rechtwinklige Projection von \(P'Q'\) auf \(MN\), und \(RT=SR\) in der Verlängerung von \(SR\). Von \(PQ\) und \NFolio{MB3}{214}\(RS\) sei \(A\) der Mittelpunct und \(AF\) die Resultante. Alsdann sind bei der Drehung um eine in \(A\) auf \(MN\) normal errichtete Axe \(AB\) die Kräfte \(PQ\) und \(P'Q'\) gleichwirkend mit \(PQ\), \(RS\), \(P'Q'\) und \(RT\), also gleichwirkend mit der an der Axe selbst angebrachten Kraft \(AF\) und dem Paare \(P'Q'\), \(RT\). Da die Angriffspuncte \(P'\), \(R\) der Kräfte dieses Paares in einer Parallelen mit der Axe \(AB\) liegen, so bleibt die Ebene des Paares bei der Drehung sich parallel, mithin seine Wirkung ungeändert und eben so gross als die Wirkung eines ihm parallelen Paares, welches dasselbe Moment hat, und von dessen Kräften die Angriffspuncte in \(AB\) fallen. Sind daher \(BC\), \(AD\) die Kräfte dieses neuen Paares, so sind \(PQ\) und \(P'Q'\) bei der Drehung des Körpers um \(AB\) fortwährend gleichwirkend mit den an \(AB\) selbst angebrachten Kräften \(AF\), \(BC\), \(AD\), d. i. mit den zweien \(AG\), \(BC\), wenn \(AG\) die in \(A\) angebrachte Resultante von \(AF\) und \(AD\) ist.

\Figs{\OneFig{MB3_213.44}{44}}
Wiewohl nun hiermit auch \Sp{synthetisch} erwiesen worden, dass die zwei vorhin durch Analysis gefundenen Axen die den Hauptaxen zukommenden Eigenschaften besitzen, so erhellt doch aus diesen synthetischen Betrachtungen noch keineswegs, dass \Sp{ausser diesen zwei} Hauptaxen \Sp{keine dritte} existirt. Eben dieser Umstand aber wird uns sogleich zu neuen, für die Theorie der Hauptaxen überhaupt sehr fruchtreichen, Folgerungen hinleiten.

\SecKey{1.1-s142}§. 142. Auf den in den \Go{or-1.1-s140}{§§. 140} und \Go{or-1.1-s141}{141} umständlich betrachteten Fall, wenn das System nur aus zwei Kräften besteht, lässt sich auch der zusammengesetztere Fall zurückführen, wenn alle auf den Körper wirkenden Kräfte \(P\), \(P'\), \(P''\), \(\ldots\) einer und derselben Ebene parallel sind. --- Man ziehe in dieser Ebene zwei unter beliebigem Winkel sich schneidende Gerade und zerlege parallel mit denselben jede Kraft in ihrem Angriffspuncte in zwei andere: \(P\) in \(X\) und \(Y\), \(P'\) in \(X'\) und \(Y'\), u. s. w. Von den parallelen Kräften \(X\), \(X'\), \(\ldots\) suche man den Mittelpunct, welcher \(A\) heisse; ebenso von den parallelen Kräften \(Y\), \(Y'\), \(\ldots\) den Mittelpunct \(B\), und setze noch
\[X+X'+\ldots=X_1 \text{ und } Y+Y'+\ldots=Y_1.\]
Alsdann sind, wie auch der Körper verrückt werden mag, die Kräfte \(P\), \(P'\), \(\ldots\) gleichwirkend mit den Kräften \(X\), \(X'\), \(\ldots\); \(Y\), \(Y'\), \(\ldots\), und diese immer gleichwirkend mit den Kräften \(X_1\) und \(Y_1\), deren Angriffspuncte resp. \(A\) und \(B\) sind. Dieselben zwei Hauptaxen, welche dem Systeme der zwei Kräfte \(X_1\) und \(Y_1\) zukommen, müssen folglich auch den Kräften \(P\), \(P'\), \(\ldots\) angehören. Die eine Hauptaxe der Kräfte \(P\), \(P'\), \(\ldots\) ist daher \(AB\); die andere steht auf der Ebene, \NFolio{MB3}{215}mit welcher die Kräfte parallel sind, normal und trifft diese Ebene in dem Mittelpuncte der auf sie projicirten Kräfte \(X_1\) und \(Y_1\), oder, was auf dasselbe hinauskommt, in dem Mittelpuncte der auf die Ebene projicirten Kräfte \(P\), \(P'\), \(\ldots\)

Ausser diesen zwei Hauptaxen gibt es keine dritte. Wie daher auch in der Ebene, mit welcher \(P\), \(P'\), \(\ldots\) parallel sind, die zwei Geraden gezogen werden, mit denen parallel jede Kraft \(P\) in zwei andere, \(X\) und \(Y\), zerlegt wird, so muss doch immer der Mittelpunct \(A\) der parallelen Kräfte \(X\), \(X'\), \(\ldots\) und der Mittelpunct \(B\) der parallelen Kräfte \(Y\), \(Y'\), \(\ldots\) in eine und dieselbe Gerade fallen.

\SecKey{1.1-s143}§. 143. Wir sind hiermit unerwarteter Weise zu einem merkwürdigen Satze gelangt, der, unabhängig von dem Begriffe der Gleichgewichtsaxen, sich auch ohne Zuhülfenahme der Theorie derselben beweisen lassen muss. Wir wollen diesen Beweis zuerst für den einfacheren Fall führen, wenn die Kräfte in einer Ebene enthalten sind, wo der Satz folgendergestalt lauten wird:

\emph{Hat man ein System von Kräften in einer Ebene und zerlegt jede Kraft an ihrem Angriffspuncte parallel mit zwei einander nicht parallelen Richtungen in der Ebene in zwei andere, so ist die Gerade, welche die zwei Mittelpuncte der mit der einen und der mit der anderen Richtung parallelen Kräfte verbindet, immer dieselbe, wie auch die zwei sich schneidenden Richtungen in der Ebene genommen sein mögen;}

oder, wie dieser Satz auch noch ausgedrückt werden kann:

\emph{Werden durch die Angriffspuncte in einer Ebene wirkender Kräfte Parallelen mit einer beliebigen Richtung in der Ebene gezogen und auf diese Parallelen die Kräfte durch Parallelen mit einer anderen Richtung in der Ebene projicirt, so ist der Ort des Mittelpunctes der projicirten Kräfte eine gerade Linie.}

\Sp{Beweis}. Zuerst ist klar, dass, wenn mehrere parallele Kräfte \(X\), \(X'\), \(\ldots\), mögen sie in einer Ebene enthalten sein, oder nicht, auf Linien projicirt werden, die, mit irgend einer anderen Richtung parallel, durch die Angriffspuncte der Kräfte gelegt sind, die projicirten Kräfte \(\Xi\), \(\Xi'\), \(\ldots\) denselben Mittelpunct \(A\), als die ersteren Kräfte, haben. Dies folgt sogleich daraus, dass, um den Mittelpunct eines Systems paralleler Kräfte zu finden, es schon hinreicht, die Angriffspuncte der Kräfte und die Verhältnisse ihrer Intensitäten zu einander zu kennen. Die Kräfte \(X\), \(X'\), \(\ldots\) haben aber mit resp. \(\Xi\), \(\Xi'\), \(\ldots\) einerlei Angriffspuncte, und vermöge der Natur der Projectionen stehen letztere Kräfte in denselben Verhältnissen zu einander, wie die ersteren; folglich u. s. w.

\NFolio{MB3}{216}Seien nun \(P\), \(P'\), \(\ldots\) mehrere Kräfte in einer Ebene von beliebigen Richtungen. Man zerlege jede derselben in ihrem Angriffspuncte parallel mit zwei unter beliebigem Winkel sich schneidenden Richtungen in zwei: \(P\) in \(X\) und \(Y\), \(P'\) in \(X'\) und \(Y'\), etc. und sei von den parallelen Kräften \(X\), \(X'\), \(\ldots\) der Mittelpunct \(A\), von \(Y\), \(Y'\), \(\ldots\) der Mittelpunct \(B\).

Man ziehe durch die Angriffspuncte Parallelen mit einer willkürlichen dritten Richtung in der Ebene und projicire auf sie sämmtliche Kräfte \(P\), \(P'\), \(\ldots\); \(X\), \(X'\), \(\ldots\); \(Y\), \(Y'\), \(\ldots\) durch Parallelen mit irgend einer vierten Richtung. Heissen diese Projectionen resp. \(\Pi\), \(\Pi'\), \(\ldots\); \(\Xi\), \(\Xi'\), \(\ldots\); \(H\), \(H'\), \(\ldots\) Alsdann fallen \(\Pi\), \(\Xi\), \(H\) in dieselbe Gerade, haben mit \(P\) einerlei Angriffspunct und es ist, weil \(X\) und \(Y\), \(P\) zur Resultante haben, \(\Pi\) die Resultante von \(\Xi\) und \(H\) (\Go{or-1.1-s40}{§. 40}), folglich \(\Pi=\Xi+H\). Dasselbe gilt auch von den Projectionen der übrigen Kräfte \(P'\), \(\ldots\). Das System der Kräfte \(\Pi\), \(\Pi'\), \(\ldots\) ist daher ganz identisch mit dem System \(\Xi\), \(H\), \(\Xi'\), \(H'\), \(\ldots\) und hat mit ihm einerlei Mittelpunct. Nach dem vorhin Bemerkten ist aber der Mittelpunct von \(\Xi\), \(\Xi'\), \(\ldots\) einerlei mit dem Mittelpuncte \(A\) von \(X\), \(X'\), \(\ldots\). und der Mittelpunct von \(H\), \(H'\), \(\ldots\) einerlei mit dem Mittelpuncte \(B\) von \(Y\), \(Y'\), \(\ldots\). Der Mittelpunct von \(\Xi\), \(\Xi'\), \(\ldots\) \(H\), \(H'\), \(\ldots\) in Vereinigung, d. i. der Mittelpunct von \(\Pi\), \(\Pi'\), \(\ldots\), fällt folglich immer in die Gerade \(AB\), welches auch die Richtung sein mag, mit welcher \(\Pi\), \(\Pi'\), \(\ldots\) parallel laufen.

\SecKey{1.1-s144}§. 144. Es lässt sich schon voraussehen, dass der Satz des \Go{or-1.1-s143}{§. 143} auch auf ein System von Kräften im Raume sich ausdehnen lassen und hier also lauten wird:

\emph{Zieht man durch die Angriffspuncte nach beliebigen Richtungen im Raume wirkender Kräfte Parallelen mit irgend einer Richtung \((p)\) und projicirt auf diese Parallelen die Kräfte durch Linien, welche einer und derselben Ebene parallel sind, so ist der Ort des Mittelpunctes der projicirten Kräfte eine Ebene.}

Der Beweis hiervon ist dem vorigen ganz ähnlich. Sei \(P\) eine der Kräfte des Systems. Man zerlege sie in ihrem Angriffspuncte parallel mit drei beliebigen Axen in \(X\), \(Y\), \(Z\), und verfahre ebenso mit jeder der übrigen Kräfte. Seien resp. \(A\), \(B\) und \(C\) die Mittelpuncte der parallelen Kräfte \(X\), der parallelen \(Y\) und der \(Z\).

Die Projectionen von \(P\), \(X\), \(Y\), \(Z\) auf die durch den gemeinschaftlichen Angriffspunct dieser vier Kräfte mit der Richtung \(p\) gezogene Parallele seien \(\Pi\), \(\Xi\), \(H\), \(\Psi\), so ist
\[\Pi=\Xi+H+\Psi,\] \NFolio{MB3}{217}und daher der Mittelpunct aller \(\Pi\) einerlei mit dem Mittelpuncte aller \(\Xi\), \(H\) und \(\Psi\). Zufolge des Satzes, welcher gleich zu Anfange des Beweises in \Go{or-1.1-s143}{§. 143} aufgestellt wurde, haben aber die Kräfte \(\Xi\) denselben Mittelpunct \(A\), welcher den Kräften \(X\) zukommt, und ebenso sind \(B\) und \(C\) die Mittelpuncte der Kräfte \(H\) und der Kräfte \(\Psi\). Folglich muss der Mittelpunct der parallelen Projectionen \(\Pi\) mit \(A\), \(B\), \(C\) in einer Ebene liegen.

\SecKey{1.1-s145}§. 145. Den in den \Go{or-1.1-s143}{§§. 143} und \Go{or-1.1-s144}{144} bewiesenen Sätzen gemäss, wollen wir bei einem Systeme von Kräften in einer Ebene die Gerade der Ebene, in welche der Mittelpunct der mit irgend einer Richtung parallelen Projectionen der Kräfte immer zu liegen kommt, \Sp{die Centrallinie}, und bei Kräften im Raume die Ebene, in welche der Mittelpunct der parallelen Projectionen stets fällt, \Sp{die Centralebene des Systems} nennen.

Jedes System von Kräften, --- nur darf es weder im Gleichgewichte sein, noch sich auf ein Paar reduciren, --- hat daher, je nachdem es in einer Ebene oder im Raume enthalten ist, eine Centrallinie oder eine Centralebene. Doch kann es auch geschehen, dass bei einem Systeme in einer Ebene die Mittelpuncte \(A\) und \(B\) von den \(X\) und den \(Y\), also auch die damit identischen von den \(\Xi\) und den \(H\), zusammenfallen, und daher der Mittelpunct der parallelen Projectionen \(\Pi\) immer derselbe Punct ist, und dass bei einem System im Raume die Puncte \(A\), \(B\), \(C\) wo nicht coïncidiren, doch in eine Gerade zu liegen kommen, und folglich der Mittelpunct der parallelen Projectionen immer in dieselbe Gerade fällt.

Letzteres geschieht unter anderen, wenn, wie in \Go{or-1.1-s142}{§. 142}, die Kräfte des Systems einer und derselben Ebene parallel sind. Denn hier kann jede Kraft nach zwei mit der Ebene parallelen Richtungen in zwei andere, folglich das ganze System in zwei Systeme paralleler Kräfte zerlegt werden, und es zeigt sich dann wie im Vorigen, dass mit den Mittelpuncten dieser zwei Systeme der Mittelpunct der nach irgend einer anderen Richtung projicirten Kräfte des ursprünglichen Systems immer in einer Geraden liegt.

\emph{Bei einem Systeme mit einer Ebene paralleler Kräfte, desgleichen bei Kräften, die in einer und derselben Ebene wirken, ist demnach die Centrallinie des Systems die eine Hauptaxe.}

\SecKey{1.1-s146}§. 146. Bei einem Systeme von Kräften im Raume ist in der Centralebene des Systems eine Linie noch besonders zu beachten. Zerlegt man nämlich jede Kraft \(P\) in \(X\), \(Y\), \(Z\) parallel mit drei Axen \(x\), \(y\), \(z\), von denen \(z\) auf der Centralebene normal ist, \(x\) und \(y\) \NFolio{MB3}{218}aber in der Ebene selbst liegen, und sind \(A\) und \(B\) die Mittelpuncte aller \(X\) und aller \(Y\), so werden diese Puncte immer in dieselbe Gerade der Ebene fallen, wie auch die Axen \(x\) und \(y\) in der Ebene genommen sein mögen, in die Centrallinie nämlich der mit derselben Ebene parallelen Kräfte \((X, Y, 0)\), \((X', Y', 0)\), etc. Heisse diese Gerade \Sp{die Centrallinie der Centralebene}.

Auf gleiche Art wollen wir auch, wenn von den mit der Centralebene parallelen Kräften \(X\), \(X'\), \(\ldots\) und \(Y\), \(Y'\), \(\ldots\) die einen auf der Centrallinie normal, die anderen mit ihr parallel genommen werden, den Mittelpunct der mit der Centrallinie parallelen Kräfte \Sp{den Centralpunct der Centrallinie} nennen.

\SecKey{1.1-s147}§. 147. Um hiervon eine Anwendung zunächst auf ein System von Kräften \(P\), \(P'\), \(\ldots\) in einer Ebene zu machen, setze man, nachdem jede Kraft \(P\) parallel mit zwei rechtwinkligen Coordinatenaxen in \(X\) und \(Y\) zerlegt worden, die Coordinaten des Mittelpunctes der Kräfte \(X\) gleich \(p\), \(q\), und die Coordinaten des Mittelpunctes der Kräfte \(Y\) gleich \(p'\), \(q'\). Alsdann ist (\Go{or-1.1-s108}{§. 108}):
\[p=\frac{\Sigma xX}{\Sigma X}, \quad q=\frac{\Sigma yX}{\Sigma X}, \quad p'=\frac{\Sigma xY}{\Sigma Y}, \quad q'=\frac{\Sigma yY}{\Sigma Y}.\]

Die Gerade durch die Puncte \((p, q)\) und \((p', q')\) ist die Centrallinie des Systems. Nehmen wir sie zur Axe der \(x\), so werden \(q\) und \(q'\) gleich Null, also \(\Sigma yX=0\) und \(\Sigma yY=0\), und der Centralpunct des Systems ist der Mittelpunct \((p, 0)\) der jetzt mit der Centrallinie parallel laufenden Kräfte \(X\). Wir wollen ihn zum Anfangspuncte der Coordinaten wählen, und daher noch \(p=0\), also \(\Sigma xX=0\) setzen. Hiermit wird
\[h=\Sigma(xX+yY)=0,\]
und die Ausdrücke in \Go{or-1.1-s125}{§. 125} für die Coordinaten des Mittelpunctes der Kräfte \(P\), \(P'\), \(\ldots\) reduciren sich auf
\[x_1=\frac{BN}{A^{2}+B^{2}}, \quad y_1=\frac{-AN}{A^{2}+B^{2}},\]
wo \(A=\Sigma X\), \(B=\Sigma Y\) und \(N=\Sigma xY\). Es folgt hieraus:
\[Ax_1+By_1=0,\]
woraus wir ersehen, \emph{dass bei einem Systeme von Kräften in einer Ebene, die durch den Centralpunct \((0, 0)\) und den Mittelpunct \((x_1, y_1)\) der Kräfte, d. i. den Durchschnitt der einen Hauptaxe mit der Ebene geführte Gerade die Resultante \((A, B)\) der Kräfte rechtwinklig schneidet.} Die andere Hauptaxe ist, wie schon bemerkt worden, die Centrallinie selbst.

\SecKey{1.1-s148}\NFolio{MB3}{219}§. 148. So wie bei einem Systeme von Kräften in einer Ebene die beiden Hauptaxen mit der Centrallinie und dem Centralpuncte in genauer Verbindung stehen, so lässt sich erwarten, dass auch bei einem Systeme von Kräften im Raume eine solche Verbindung stattfinden und sich daher unsere Rechnung sehr vereinfachen werde, wenn wir bei der Wahl der Coordinatenaxen die Centralebene, die Centrallinie und den Centralpunct zum Grunde legen.

Sei, wie im Vorigen, jede Kraft \(P\) des Systems in ihrem Angriffspuncte \((x, y, z)\) in drei Kräfte \(X\), \(Y\), \(Z\) nach den Richtungen dreier sich rechtwinklig schneidenden Coordinatenaxen zerlegt, und seien in Bezug auf dieses Coordinatensystem \((p, q, r)\), \((p', q', r')\) und \((p'', q'', r'')\) die resp. Mittelpuncte der einander parallelen Kräfte \(X\), der Kräfte \(Y\) und der Kräfte \(Z\). Alsdann ist mit Anwendung der Bezeichnungen \Go{or-eq-1017-1}{(1)} in \Go{or-1.1-s137}{§. 137}:
\[\begin{gathered} p=\frac{\Sigma xX}{\Sigma X}=\frac{g+h-f}{2A}, \\ q=\frac{\Sigma yX}{\Sigma X}=\frac{H'}{A}, \quad r=\frac{\Sigma zX}{\Sigma X}=\frac{G}{A}; \end{gathered}\]
und eben so findet sich:
\[\begin{gathered} p'=\frac{H}{B}, \quad q'=\frac{h+f-g}{2B}, \quad r'=\frac{F'}{B}, \\ q''\Sic{49}=\frac{G'}{C}, \quad q''=\frac{F}{C}, \quad r''=\frac{f+g-h}{2C}. \end{gathered}\]

Wir wollen nun das Coordinatensystem so gelegt annehmen, dass erstlich die Ebene der \(x\), \(y\) mit der Centralebene zusammenfällt, und dass daher \(r\), \(r'\), \(r''\) gleich Null sind. Da hiermit die Kräfte \(Z\) auf der Centralebene normal stehen, so ist die Gerade durch \((p, q, 0)\) und \((p', q', 0)\) die Centrallinie; sie werde zur Axe der \(x\) genommen und daher \(q\), \(q'\) gleich Null gesetzt. Endlich werde der Centralpunct, der jetzt \((p, 0, 0)\) zum Ausdrucke hat, zum Anfangspuncte der Coordinaten gewählt, wodurch noch \(p\) gleich Null wird.

Bei dieser im Allgemeinen immer möglichen Annahme des Coordinatensystems sind also \(p\), \(q\), \(r\), \(q'\), \(r'\), \(r''\) insgesammt gleich Null. Es folgt aber aus der Nullität von \(r'\), \(r\), \(q\):
\[F'=0, \quad G=0, \quad H'=0,\]
und daraus, dass \(p\), \(q'\), \(r''\) gleich Null sind:
\[f=0, \quad g=0, \quad h=0.\]

Hiermit ziehen sich die Werthe \Go{or-eq-1032-9}{(9)} der vier Hülfsgrössen \(L\), \(M\), \(N\), \(O\) in \Go{or-1.1-s139}{§. 139} zusammen in:
\NFolio{MB3}{220}\[\begin{gathered} L=-H\mu-G'\nu, \quad M=-F\nu, \quad N=0, \\ O=F\lambda-G'\mu+H\nu, \end{gathered}\]
und die zwei Gleichungen \Go{or-eq-1033-14}{(14)} und \Go{or-eq-1033-15}{(15)} für die Verhältnisse zwischen \(\lambda\), \(\mu\), \(\nu\) werden nach Substitution dieser Werthe:
\[\EqKey{or-eq-1085-14S}\begin{gathered} AF\lambda^{2}-(BG'-CH)\mu^{2}+(AF-BG'+CH)\nu^{2} \\ +AH\nu\lambda-(AG'-BF)\lambda\mu=0, \end{gathered} \tag{14*}\]
\[\EqKey{or-eq-1085-15S}AH\mu+(AG'+BF)\nu=0. \tag{15*}\]

Letztere Gleichung kann als eine Gleichung zwischen rechtwinkligen Coordinaten \(\lambda\), \(\mu\), \(\nu\) für diejenige Ebene angesehen werden, welche, durch den Anfangspunct der Coordinaten gelegt, mit den beiden Hauptaxen parallel ist (\Go{or-1.1-s139}{§. 139}). Da in dieser Gleichung der Coëfficient von \(\lambda\) gleich Null, und folglich die Axe der \(x\), d. i. die Centrallinie, in dieser Ebene enthalten ist, so schliessen wir:

\emph{Bei einem Systeme von Kräften im Raume sind die zwei Hauptaxen der Drehung und die Centrallinie einer und derselben Ebene parallel.}

Aus der Gleichung \(N=0\) folgt noch in Verbindung mit \Go{or-eq-1032-12}{(12)}:
\[A\eta-B\xi=0.\]
Für den Durchschnitt einer der beiden Hauptaxen mit der Ebene der \(x\), \(y\) oder der Centralebene ist \(z_1=0\), und daher nach \Go{or-eq-1032-10}{(10)} in \Go{or-1.1-s139}{§. 139}:
\[\xi=-y_1\nu, \quad \eta=x_1\nu.\]
Hiermit wird jene Gleichung:
\[Ax_1+By_1=0.\]

Die Linie durch den Centralpunct \((0, 0, 0)\) und den gedachten Durchschnitt \((x_1, y_1, 0)\) macht folglich mit der Projection von \((A, B, C)\) auf die Centralebene, also auch mit \((A, B, C)\) selbst, einen rechten Winkel; und da dasselbe auch von der anderen Hauptaxe gilt, so folgern wir:

\emph{Die Puncte, in denen die beiden Hauptaxen die Centralebene schneiden, liegen mit dem Centralpuncte in einer Geraden, und diese Gerade ist normal auf der Resultante aller Kräfte des Systems, wenn diese parallel mit ihren Richtungen an einen und denselben Punct verlegt werden.}

Man sieht ohne Mühe, dass dieser Satz die Erweiterung von der in \Go{or-1.1-s147}{§. 147} für ein System in einer Ebene gefundenen Eigenschaft ist.

\SecKey{1.1-s149}§. 149. Ohne uns bei der näheren Bestimmung der Lage der beiden Hauptaxen länger zu verweilen, wollen wir noch den speciellen Fall in Untersuchung ziehen, wenn die Kräfte des Systems \NFolio{MB3}{221}eine \Sp{einzige Kraft} zur \Sp{Resultante} haben. Die Bedingungsgleichung dafür (\Go{or-1.1-s71}{§. 71}), in den jetzigen Zeichen ausgedrückt, ist:
\[A(F-F')+B(G-G')+C(H-H')=0,\]
die sich bei der jetzt angenommenen Lage des Coordinatensystems, wo \(F'\), \(G\), \(H'\) gleich Null sind, in
\[AF-BG'+CH=0\]
zusammenzieht. Hiermit wird die Gleichung \Go{or-eq-1085-14S}{(14*)}:
\[AF(\lambda^{2}-\mu^{2})+AH\nu\lambda-(AG'-BF)\lambda\mu=0.\]

Eliminirt man daraus \(\nu\) mittelst der unverändert bleibenden Gleichung \Go{or-eq-1085-15S}{(15*)}, so kommt:
\[\EqKey{or-eq-1093-16}\left(\frac{\mu}{\lambda}\right)^{2}+\frac{A^{2}H^{2}+A^{2}G'^{2}-B^{2}F^{2}}{AF(AG'+BF)}\cdot\frac{\mu}{\lambda}-1=0. \tag{16}\]

Diese Gleichung, nach \(\frac{\mu}{\lambda}\) aufgelöst, hat immer zwei reelle Wurzeln, daher denn bei einem Systeme von Kräften, welche eine einfache Resultante haben, es immer zwei reelle Hauptaxen der Drehung gibt.

Nach \Go{or-1.1-s139}{§. 139} ist aber die Gleichung
\[y_1\lambda-x_1\mu=\zeta\]
in \Go{or-eq-1032-10}{(10)}, wenn man darin für \(\zeta\) seinen Werth aus \Go{or-eq-1033-13}{(13)} substituirt, die Gleichung der Projection einer Hauptaxe auf die Ebene der \(x\), \(y\), und folglich \(\frac{\mu}{\lambda}\) gleich der Tangente des Winkels dieser Projection mit der Axe der \(x\). In der für \(\frac{\mu}{\lambda}\) erhaltenen quadratischen Gleichung ist nun das Product aus ihren beiden Wurzeln, also das Product aus den Tangenten der Winkel, welche die Projectionen der einen und anderen Hauptaxe mit der Axe der \(x\) machen, gleich \(-1\), und daher die Differenz beider Winkel einem Rechten gleich, woraus folgt:

\emph{Die rechtwinkligen Projectionen der beiden Hauptaxen auf die Centralebene schneiden sich unter rechten Winkeln.}

\SecKey{1.1-s150}§. 150. Um noch andere Eigenschaften der beiden Hauptaxen eines Systems, welches eine einfache Resultante hat, kennen zu lernen, wollen wir die Resultante zu einer der Coordinatenaxen, z. B. zur Axe der \(z\), wählen. Hiernach müssen
\[F'-F=0, \quad G'-G=0, \quad H'-H=0, \quad A=0, \quad B=0\]
sein, indem erstere drei Gleichungen die Bedingungen ausdrücken, unter denen die Resultante durch den Anfangspunct der Coordinaten \NFolio{MB3}{222}geht (\Go{or-1.1-s71}{§. 71}), letztere zwei aber die Bedingungen, unter denen die Resultante die Richtung der Axe der \(z\) hat. Hiermit werden:
\[\begin{aligned} L&=f\lambda-H\mu-G\nu, & \quad M&=g\mu-F\nu-H\lambda, \\ N&=h\nu-G\lambda-F\mu, & \quad O&=0, \end{aligned}\]
und damit \Go{or-eq-1033-14}{(14)} und \Go{or-eq-1033-15}{(15)}:
\[L\mu-M\lambda=0 \text{ und } N=0,\]
d. i.
\[\begin{gathered} H(\lambda^{2}-\mu^{2})-G\mu\nu+F\lambda\nu+(f-g)\lambda\mu=0, \\ h\nu-G\lambda-F\mu=0. \end{gathered}\]

Die Elimination von \(\nu\) aus diesen zwei Gleichungen gibt:
\[\left(\frac{\mu}{\lambda}\right)^{2}-\frac{F^{2}-G^{2}+fh-gh}{FG+Hh}\cdot\frac{\mu}{\lambda}-1=0, \tag{16*}\]
eine Gleichung, woraus ähnlicher Weise, wie aus \Go{or-eq-1093-16}{(16)}, zu schliessen, dass ein System mit einer einfachen Resultante immer zwei Hauptaxen hat, und dass die Projectionen dieser Axen auf eine die Resultante normal treffende Ebene (als die jetzige Ebene der \(x\), \(y\)) sich unter rechten Winkeln schneiden.

Die Gleichungen \Go{or-eq-1032-12}{(12)}, welche die Lage der Hauptaxen näher bestimmen, werden jetzt:
\[L=-C\eta, \quad M=C\xi, \quad 0=\zeta,\]
von denen die dritte: \(\zeta=0\), d. i.
\[y_1\lambda-x_1\mu=0,\]
zu erkennen gibt, dass jede der beiden Hauptaxen die Axe der \(z\), d. i. die Resultante, schneidet, wie auch schon ohnedies einleuchtet. Denn die zwei Kräfte \((X_1, Y_1, Z_1)\) und \((X_2, Y_2, Z_2)\), die, an den Puncten \((x_1, y_1, z_1)\) und \((x_2, y_2, z_2)\) der Hauptaxe angebracht, zur Herstellung des Gleichgewichtes und zu seiner Erhaltung während der Drehung um die Hauptaxe erforderlich sind, müssen der einfachen Resultante des Systems das Gleichgewicht halten, und dieses ist nicht anders möglich, als wenn sie beide, und folglich auch die von ihnen getroffene Hauptaxe, mit der Resultante in einer Ebene liegen.

Da übrigens die zwei Kräfte bei der Drehung des Körpers um die Hauptaxe ihre Lage nicht ändern, so wird auch die Resultante ihre anfängliche Lage unverändert behalten und mithin die Hauptaxe fortwährend in demselben Puncte schneiden.

Zur besseren Uebersicht wollen wir noch die Ergebnisse dieses und des \Go{or-1.1-s149}{§. 149} in folgendem Satze vereinigt darstellen.

\emph{Wenn ein auf einen freien Körper wirkendes System von Kräften eine einfache Kraft zur Resultante hat, so lassen sich in der Richtung dieser Kraft zwei Puncte und zwei durch diese Puncte gehende Axen} \NFolio{MB3}{223}\emph{angeben von der Beschaffenheit, dass, wenn der Körper um die eine oder die andere Axe gedreht wird, während die Kräfte auf ihre Angriffspuncte mit unveränderter Richtung und Intensität zu wirken fortfahren, das System mit einer einzigen Kraft, die mit der anfänglichen Resultante der Lage und Intensität nach identisch ist, gleichwirkend bleibt; dass folglich, wenn der Körper in dem einen oder dem anderen jener Puncte befestigt wird, ein Gleichgewicht entsteht, welches durch Drehung des Körpers um die dem Puncte zugehörige Axe nicht aufgehoben wird.}

\emph{Diese zwei Axen haben übrigens eine solche Lage, dass \Sp{erstens} ihre Projectionen auf eine die Resultante normal treffende Ebene, so wie \Sp{zweitens} ihre Projectionen auf die Centralebene, sich rechtwinklig schneiden, dass \Sp{drittens} eine mit den beiden Axen parallele Ebene zugleich mit der Centrallinie parallel ist, und dass \Sp{viertens} die zwei Puncte, in denen die Centralebene von den Axen getroffen wird, mit dem Centralpuncte in einer Geraden liegen, welche mit der Resultante rechte Winkel bildet.}

\SecKey{1.1-s151}§. 151. So wie es demnach bei einem Systeme paralleler Kräfte in der im Allgemeinen ihm zukommenden einfachen Resultante einen Mittelpunct, d. h. einen solchen Punct gibt, dass, wenn er fest gemacht wird, das dadurch entstehende Gleichgewicht bei beliebiger Drehung des Körpers um diesen Punct nicht aufhört, so gibt es ähnlicher Weise bei einem Systeme nicht paralleler Kräfte, welche sich auf eine einzige Kraft reduciren lassen, in dieser Resultante zwei solcher Mittelpuncte, nur mit dem Unterschiede, dass jedem derselben eine bestimmte Axe zukommt, um welche der Körper gedreht werden muss, wenn das durch Festmachung des einen oder des anderen Punctes erzeugte Gleichgewicht durch die Drehung nicht aufgehoben werden soll.

Ist das System nicht anders als auf zwei Kräfte reducirbar, so reicht es zur Herstellung des Gleichgewichtes nicht mehr hin, einen einzigen Punct fest zu machen, sondern es müssen dann zwei in den zwei Resultanten genommene Puncte, oder die durch diese Puncte gehende Gerade, unbeweglich gemacht werden, und solcher Geraden, welche zugleich die Eigenschaft besitzen, dass, wenn der Körper um sie gedreht wird, das Gleichgewicht fortdauert, und dass die Drückungen, welche sie erleiden, ihrer Richtung und Stärke nach unverändert bleiben, solcher Axen gibt es nach \Go{or-1.1-s139}{§. 139} entweder zwei oder gar keine.

Wenn dagegen, was ausdrücklich noch bemerkt werden muss, bloss dieses gefordert wird, dass durch Befestigung einer Axe des \NFolio{MB3}{224}Körpers Gleichgewicht entsteht, und dieses Gleichgewicht bei Drehung um die Axe fortdauert, und wenn nicht zugleich Unveränderlichkeit der Richtung und Stärke des während der Drehung von den Kräften auf die Axe ausgeübten Druckes verlangt wird, so kann die Axe jeder beliebigen Richtung parallel sein.

Sei nämlich \(MN\) (\Go{or-fig-MB3_194.42_a}{Fig. 42}, \emph{a} auf p. 194) eine beliebig gegebene Ebene, auf welcher die Axe normal sein soll. Nach \Go{or-1.1-s133}{§. 133} kann dann für jede Kraft \(PQ\) des Systems substituirt werden: ihre Projection \(TU\) auf \(MN\), ihre Projection \(PS\) auf eine durch \(P\) mit der Axe gezogene Parallele, und das Paar \(PR\), \(TO\), von dessen Kräften die Angriffspuncte \(P\), \(T\) in einer Parallele mit der Axe liegen. Ist nun die Axe fest, so können die Kraft \(PS\) und das Paar \(PR\), \(TO\) auch während der Drehung des Körpers um die Axe keine Bewegung hervorbringen. Denn die Ebene des Paares bleibt immer der Axe parallel, und das Paar ist daher stets gleichwirkend mit einem Paare, dessen Kräfte an der Axe selbst angebracht sind. Ist ferner \(AB\) die Axe selbst, und nimmt man darin \(FG=PS\), so ist das Paar \(PS\), \(GF\) gleichwirkend mit dem Paare \(SG\), \(FP\) (\Go{or-1.1-s20}{§. 20}), folglich \(PS\) gleichwirkend mit \(FG\) und dem Paare \(SG\), \(FP\). Die Kraft \(PS\) kann mithin keine Bewegung erzeugen, da \(FG\) in der Axe selbst wirkt, und die Kräfte \(SG\), \(FP\) des Paares sowohl anfänglich, als bei der nachherigen Drehung, die Axe immer treffen.

Bei Drehung des Körpers um die feste Axe \(AB\) ist daher die in \(P\) angebrachte Kraft \(PQ\) von gleicher Wirkung mit der auf \(T\) wirkenden Kraft \(TU\), d. h. mit ihrer Projection auf irgend eine die Axe rechtwinklig schneidende Ebene \(MN\).

Soll demnach bei Drehung des Körpers um eine feste Axe, welche auf der gegebenen Ebene \(MN\) normal steht, immer Gleichgewicht herrschen, ohne Rücksicht darauf, ob der Druck, der auf die Axe während der Drehung ausgeübt wird, stets derselbe bleibt, oder nicht, so projicire man sämmtliche Kräfte mit ihren Angriffspuncten auf die Ebene \(MN\) und suche von diesen Projectionen den Mittelpunct \(A\); und es wird zufolge der Eigenschaft dieses Punctes eine in ihm auf \(MN\) errichtete Normale \(AB\) die gesuchte Axe sein.

\SecKey{1.1-s152}§. 152. \Sp{Zusätze}. \emph{a}) Dass die somit bestimmte Axe bei der Drehung im Allgemeinen einen veränderlichen Druck erleidet, ist leicht einzusehen. Denn dieser Druck wird hervorgebracht von den Resultanten 1) der Kräfte \(TU\), 2) der Paare \(PR\), \(TO\), 3) der Kräfte \(FG\) und 4) der Paare \(SG\), \(FP\). Nun bleiben die drei ersteren Resultanten, und folglich auch der von ihnen auf die Axe ausgeübte Druck, unverändert. Denn der Hypothese zufolge geht die Resultante \NFolio{MB3}{225}aller \(TU\) fortwährend durch \(A\) selbst und ändert weder ihre Richtung noch Intensität. Die Paare \(PR\), \(TO\) bleiben bei der Drehung immer der Axe und sich selbst parallel und wirken daher auf die Axe unausgesetzt auf dieselbe Weise. Eben so wenig können die längs der Axe selbst gerichteten Kräfte \(FG\) ihre Wirkung ändern. Dagegen werden die Paare \(SG\), \(FP\), und folglich auch ihre Resultante bei der Drehung des Körpers um einen eben so grossen Winkel mit gedreht und drücken daher die Axe nach immer anderen Richtungen. --- Nur dann also, wenn letztere Paare \(SG\), \(FP\) sich das Gleichgewicht halten, ist die Axe fortwährend demselben Druck unterworfen; sie ist dann eine Hauptaxe der Drehung.

\emph{b}) Unter allen Richtungen, mit denen die feste Axe parallel sein kann, ist allein die Richtung der Hauptlinie des Systems (\Go{or-1.1-s82}{§. 82}) ausgenommen. Denn die Projectionen der Kräfte auf eine die Hauptlinie rechtwinklig schneidende Ebene reduciren sich im Allgemeinen auf ein Paar, und es ist daher unmöglich, durch Befestigung der Hauptlinie oder einer mit ihr parallelen Axe Gleichgewicht zu erhalten.

Ist ein solches Paar nicht vorhanden, sondern halten sich die Projectionen das Gleichgewicht, so hat das System eine einfache Resultante, deren Richtung die der Hauptlinie ist. Alsdann wird zwar durch Befestigung einer mit der Hauptlinie parallelen Axe ein anfängliches Gleichgewicht hervorgebracht; dasselbe geht aber sogleich bei der nachherigen Drehung verloren, --- es müsste denn von den sich das Gleichgewicht haltenden Projectionen der Angriffspunct einer jeden der Mittelpunct der jedesmal übrigen sein. Denn in diesem speciellen Falle hat jede mit der Hauptlinie parallele Axe die Eigenschaft, dass, wenn sie unbeweglich gemacht wird, ein auch bei der Drehung dauerndes Gleichgewicht entsteht.

\SecKey{1.1-s153}§. 153. Der Vollständigkeit wegen ist noch zu untersuchen übrig, ob und wann sich bei einem Systeme, welches mit einem Paare gleichwirkend ist, Hauptaxen der Drehung angeben lassen. Alsdann sind \(A\), \(B\), \(C\) gleich Null, und die Gleichungen \Go{or-eq-1032-12}{(12)} reduciren sich hiermit auf:
\[L=0, \quad M=0, \quad N=0, \quad O=0\]
d. i. wegen \Go{or-eq-1032-9}{(9)}:
\[\EqKey{or-eq-1113-17}\left\{\begin{gathered} f\lambda-H\mu-G'\nu=0, \\ g\mu-F\nu-H'\lambda=0, \\ h\nu-G\lambda-F'\mu=0, \\ (F-F')\lambda+(G-G')\mu+(H-H')\nu=0. \end{gathered}\right. \tag{17}\]

\NFolio{MB3}{226}Hiermit haben wir vier Gleichungen zwischen den zwei die Richtung der Hauptaxe bestimmenden Verhältnissen \(\lambda:\mu\) und \(\mu:\nu\), jede vom ersten Grade, erhalten; die Coordinaten der Angriffspuncte der zwei hinzuzufügenden Kräfte aber sind ganz herausgegangen. Dies führt uns zu der Folgerung:

\emph{Bei einem Systeme, welches sich auf ein Paar reducirt, sind nur dann Hauptaxen der Drehung vorhanden, wenn die zwei Gleichungen erfüllt werden, welche nach Elimination von \(\lambda\), \(\mu\), \(\nu\) aus den vier Gleichungen \Go{or-eq-1113-17}{(17)} hervorgehen; und kann, wenn diesen zwei Gleichungen Genüge geschieht, jede Gerade, welche mit der durch \(\lambda\), \(\mu\), \(\nu\) aus zweien der vier Gleichungen bestimmten Richtung parallel ist, als Hauptaxe dienen.}

Die hierzu nöthige Rechnung lässt sich dadurch noch sehr vereinfachen, dass man die Ebene des mit dem Systeme gleichwirkenden Paares zu einer der Coordinatenebenen wählt. Nach \Go{or-1.1-s70}{§. 70} hat die Ebene des resultirenden Paares, wenn sie durch den Anfangspunct der Coordinaten gelegt wird, die Gleichung:
\[(F-F')x+(G-G')y+(H-H')z=0.\]

Nehmen wir daher diese Ebene zur Ebene der \(x\), \(z\), deren Gleichung \(y=0\) ist, so wird \(F=F'\) und \(H=H'\). Hiermit reducirt sich von den Gleichungen \Go{or-eq-1113-17}{(17)} die vierte auf
\[\mu=0,\]
d. h. \emph{die Hauptaxen sind mit der Ebene der \(x\), \(z\), also mit der Ebene des resultirenden Paares, parallel;} die drei ersten Gleichungen aber werden:
\[f\lambda-G'\nu=0, \quad F\nu+H\lambda=0, \quad h\nu-G\lambda=0,\]
und es müssen die drei hieraus folgenden Werthe des Verhältnisses \(\lambda:\nu\) einander gleich sein, also
\[G':f=F:-H=h:G,\]
wenn Hauptaxen vorhanden sein sollen.

\Sp{Beispiel}. Bestehe das System nur aus zwei Kräften, welche daher für sich ein Paar bilden müssen. Die Ebene dieses Paares nehme man zur Ebene der \(x\), \(z\), und setze hiernach die Kräfte: \((X, 0, Z)\), \((-X, 0, -Z)\), und ihre Angriffspuncte: \((x, 0, z)\), \((x', 0, z')\). Dies gibt nach \Go{or-eq-1017-1}{(1)}:
\[\begin{gathered} G'=(x-x')Z, \quad f=(z-z')Z, \quad F=0, \quad H=0, \\ h=(x-x')X, \quad G=(z-z')X. \end{gathered}\]

Da diese Werthe von \(G'\), \(f\), \(F\), \(H\), \(h\), \(G\) der vorigen Doppelproportion Genüge leisten, so hat gegenwärtiges System Hauptaxen; und da
\[\lambda:\nu=x-x':z-z',\] \NFolio{MB3}{227}so sind sie parallel mit der die Angriffspuncte beider Kräfte verbindenden Geraden.

\SecKey{1.1-s154}§. 154. Soll ein System, welches auf ein Paar reducirbar ist, Hauptaxen des Gleichgewichtes haben, und sollen diese parallel mit einer durch \(\lambda\), \(\mu\), \(\nu\) gegebenen Richtung sein, so sind die vier Gleichungen \Go{or-eq-1113-17}{(17)} die Bedingungen, unter denen dieses möglich ist. Sollen daher die Hauptaxen parallel mit der Axe der \(z\) sein, als für welche \(\lambda\) und \(\mu\) gleich Null sind, so hat man als Bedingungen:
\[G'=0, \quad F=0, \quad h=0, \quad H-H'=0,\]
d. i.
\[\Sigma xZ=0, \quad \Sigma yZ=0, \quad \Sigma(xX+yY)=0, \quad \Sigma(xY-yX)=0.\]

Wegen der zwei ersteren, und weil zugleich \(\Sigma Z=0\), müssen die Projectionen der Kräfte auf Linien, die durch die Angriffspuncte der Kräfte gelegt und mit der Axe der \(z\), also mit den Hauptaxen, parallel sind, für sich im Gleichgewichte sein. Aus den zwei letzteren Gleichungen aber folgt in Verbindung mit \(\Sigma X=0\) und \(\Sigma Y=0\), dass die Projectionen der Kräfte auf eine die Hauptaxen rechtwinklig schneidende Ebene einander das Gleichgewicht halten müssen, und dass dieses Gleichgewicht bei Drehung der Ebene in sich selbst, also auch bei Drehung des Körpers um eine der Hauptaxen, nicht verloren gehen darf (\Go{or-1.1-s122}{§. 122}).

Wir haben hiermit dieselben zwei Bedingungen erhalten, welche im Obigen (\Go{or-1.1-s132}{§. 132}) zur Fortdauer des schon anfänglich bestehenden Gleichgewichtes bei der Axendrehung nöthig waren, und es erhellt leicht, wie diese Bedingungen für den jetzigen Fall, ebenso wie für den früheren, auch durch die in \Go{or-1.1-s133}{§. 133} angewendete Construction hätten gefunden werden können. Auf ähnliche Art endlich, wie in \Go{or-1.1-s151}{§. 151}, zeigt sich auch hier, dass, wenn die Axe, um welche der Körper gedreht werden soll, fest ist, und es nicht darauf ankommt, dass sie einen der Richtung und Stärke nach unveränderlichen Druck erfahre, schon die Erfüllung der zweiten Bedingung, oder das fortdauernde Gleichgewicht zwischen den auf die normale Ebene projicirten Kräften, hinreichend ist.

\ShortRule
\NFolio{MB3}{228}\Head{\HeadMark{1.1-h1124}{Neuntes Kapitel. Von der Sicherheit des Gleichgewichtes}Neuntes Kapitel.\NL Von der Sicherheit des Gleichgewichtes.}
\SecKey{1.1-s155}§. 155. Wenn mehrere auf einen frei beweglichen Körper wirkende Kräfte im Gleichgewichte sind, und der Körper um so wenig, als es auch sei, aus seiner Lage gebracht wird, während die Kräfte parallel mit ihren anfänglichen Richtungen und mit unveränderter Intensität auf ihre Angriffspuncte zu wirken fortfahren, so hört das Gleichgewicht im Allgemeinen auf und die Kräfte suchen den Körper entweder in seine anfängliche Lage zurückzubringen, oder sie streben ihn noch mehr davon zu entfernen. Im ersteren Falle wird das Gleichgewicht \Sp{sicher}, \Sp{stabil}, genannt, im letzteren \Sp{unsicher}, \Sp{nicht stabil}.

Die Lehre von der Sicherheit des Gleichgewichtes, in ihrer ganzen Ausdehnung genommen, gehört nicht sowohl der Statik, als vielmehr der Mechanik an. Letztere Wissenschaft zeigt, dass, wenn das Gleichgewicht sicher ist, und wenn der aus der Lage des Gleichgewichtes verrückte Körper durch die Kräfte in diese Lage zurückgebracht ist, er gleichwohl nicht darin verharrt, sondern vermöge der erlangten Geschwindigkeit sich eben so weit nach der entgegengesetzten Seite entfernt, aus der er dann abermals zurückgetrieben wird und somit, gleich einem Pendel, um die Lage des Gleichgewichtes hin und her Schwingungen macht. In der Natur werden diese Schwingungen wegen der Reibungen, denen die Bewegung des Körpers stets ausgesetzt ist, immer kleiner, hören zuletzt ganz auf, und der Körper kommt in der Lage des Gleichgewichtes wieder zur Ruhe.

So wenig nun auch diese Bewegungen ein Gegenstand der Statik sein können, so vermag doch diese Wissenschaft Regeln anzugeben, mittelst deren sich in jedem besonderen Falle erkennen lässt, ob das Gleichgewicht im Zustande der Sicherheit oder der Unsicherheit ist.

\SecKey{1.1-s156}§. 156. Um uns die Sache zuerst an dem einfachsten Beispiele deutlich zu machen, wollen wir auf einen Körper nur zwei Kräfte \(P_1\), \(P_2\) wirken lassen. Ihre Angriffspuncte denke man sich in einer \NFolio{MB3}{229}Verticalen liegend; \(A_1\) sei der tiefere, \(A_2\) der höhere Punct. Wegen des Gleichgewichtes, das zwischen den zwei Kräften stattfinden soll, müssen sie einander gleich, und ihre Richtungen ebenfalls vertical, aber einander entgegengesetzt sein. Dieses ist auf doppelte Weise möglich, jenachdem nämlich entweder die im oberen Puncte \(A_2\) angebrachte Kraft \(P_2\) nach oben und die im unteren Puncte \(A_1\) angebrachte \(P_1\) nach unten, oder \(P_2\) nach unten und \(P_1\) nach oben wirkt, jenachdem also die zwei Kräfte ihre Angriffspuncte von einander zu entfernen, oder einander näher zu bringen streben.

Wird nun der Körper verrückt, und die Linie \(A_1A_2\) dadurch aus der verticalen Lage gebracht, z. B. von der Linken nach der Rechten gedreht, so bilden jetzt die zwei Kräfte ein Paar, welches im ersteren Falle einen Sinn von der Rechten nach der Linken hat, also die Linie \(A_1A_2\) in die verticale Lage zurückzubringen strebt (vergl. \Go{or-fig-MB3_229.45_a}{Fig. 45}, \emph{a}), im letzteren Falle aber einen Sinn von der Linken nach der Rechten hat und mithin die Linie von der verticalen Lage noch mehr zu entfernen sucht (vergl. \Go{or-fig-MB3_229.45_a}{Fig. 45}, \emph{b}). Im ersteren Falle ist mithin das anfängliche Gleichgewicht sicher, im letzteren unsicher, und wir erhalten damit den Satz:

\emph{Das Gleichgewicht zwischen zwei Kräften ist sicher oder unsicher, jenachdem die Kräfte ihre Angriffspuncte von einander zu entfernen oder einander zu nähern streben.}

\Figs{\OneFig{MB3_229.45_a}{45, a}}
\SecKey{1.1-s157}§. 157. \Sp{Zusätze}. \emph{a}) Zu noch mehrerer Erläuterung des voranstehenden Satzes kann folgende Betrachtung dienen. --- Wie auch die verticale Linie \(A_1A_2\) aus der verticalen Lage gebracht werden mag, so wird dadurch der gegenseitige Abstand ihrer Endpuncte, wenn man ihn nach verticaler Richtung schätzt, immer verkleinert. Wenn demnach die zwei nach verticalen Richtungen wirkenden Kräfte den Abstand der Endpuncte zu vergrössern streben, so werden sie den durch die Verrückung kleiner gewordenen Abstand auf seinen anfänglichen grössten Werth und die Linie \(A_1A_2\) in ihre anfängliche Lage zurückzubringen suchen; ihn aber noch mehr zu verkleinern und dadurch die Linie noch mehr von der verticalen Linie zu entfernen suchen, wenn schon vor der Verrückung das Streben der Kräfte auf Verkleinerung des Abstandes gerichtet war.

\Figs{\OneFig{MB3_229.45_b}{45, b}}
\NFolio{MB3}{230}\emph{b}) Die Bedingung für die Sicherheit des Gleichgewichtes zwischen zwei Kräften kann man auch dadurch ausdrücken, dass die Richtung von dem einen Angriffspuncte \(A_1\) zum anderen \(A_2\) mit der Richtung der auf den letzteren wirkenden Kraft \(P_2\), also auch die Richtung von \(A_2\) nach \(A_1\) mit der Richtung von \(P_1\), einerlei sein muss. Sind diese zwei Richtungen einander entgegengesetzt, so ist das Gleichgewicht unsicher. Oder kürzer, indem wir diese Bedingungen analytisch ausdrücken:

\emph{Das Gleichgewicht ist sicher oder unsicher, jenachdem das Product}
\[A_1A_2.P_2=A_2A_1.P_1\]
\emph{einen positiven oder negativen Werth hat.}

\emph{c}) Das zwischen zwei Kräften bestehende Gleichgewicht hört nur bei einer solchen Verrückung des Körpers auf, wodurch die Richtung der die Angriffspuncte der beiden Kräfte verbindenden Geraden geändert wird. Dreht man dagegen den Körper um diese Linie als um eine Axe, oder bewegt ihn parallel mit sich fort, so streben die zwei Kräfte den also verrückten Körper weder in seine anfängliche Lage zurückzuführen, noch von derselben noch mehr zu entfernen; das Gleichgewicht bleibt unverändert.

\emph{d}) Wenn die zwei Angriffspuncte zusammenfallen, also die zwei Kräfte auf einen und denselben Punct des Körpers wirken, so wird ihr Gleichgewicht durch keinerlei Verrückung aufgehoben; ein solches Gleichgewicht wollen wir ein \Sp{dauerndes} nennen.

\SecKey{1.1-s158}§. 158. Das in den \Go{or-1.1-s156}{§§. 156} und \Go{or-1.1-s157}{157} behandelte Beispiel von der Sicherheit des Gleichgewichtes, das einfachste, welches sich aufstellen lässt, wird uns zugleich als Grundlage für alle anderen Fälle dienen, indem wir mit Hülfe der in den vorhergehenden Kapiteln vorgetragenen Theorieen von dem Mittelpuncte der Kräfte und den Axen des Gleichgewichtes jedes zusammengesetztere System auf ein System von nur zwei Kräften zurückführen werden. Wir wollen auch hier dieselbe Ordnung befolgen, in welcher jene Theorieen entwickelt worden sind, und daher zuerst die Sicherheit eines Systems paralleler Kräfte in Untersuchung nehmen.

Seien \(P\), \(P'\), \(P''\), \(\ldots\) mehrere mit einander parallel auf einen Körper wirkende und sich das Gleichgewicht haltende Kräfte; \(A\), \(A'\), \(A''\), \(\ldots\) ihre Angriffspuncte. Man suche von allen Kräften, die eine \(P\) ausgenommen, den Mittelpunct, welcher \(A_2\) sei, so sind, wie auch der Körper verrückt werden mag, die Kräfte \(P'\), \(P''\), \(\ldots\) immer gleichwirkend mit einer einzigen in \(A_2\) angebrachten Kraft
\[P_2=P'+P''+\ldots=-P;\] \NFolio{MB3}{231}folglich alle Kräfte des Systems \(P\), \(P'\), \(P''\), \(\ldots\) bei jeder Verrückung gleichwirkend mit den zwei Kräften \(P\) und \(P_2\), deren Angriffspuncte \(A\) und \(A_2\) sind. \emph{Mithin wird auch das Gleichgewicht zwischen \(P\), \(P'\), \(P''\), \(\ldots\) sicher oder unsicher sein, je nachdem es das Gleichgewicht zwischen \(P\) und \(P_2\) ist, je nachdem also die Richtung von \(A_2\) nach \(A\) mit der Richtung von \(P\) einerlei oder ihr entgegengesetzt ist.}

Denken wir uns z. B. unter \(P'\), \(P''\), \(\ldots\) die Wirkungen der Schwerkraft auf die einzelnen Theile eines Körpers, und ist daher \(A_2\) der Schwerpunct und \(P_2\) das Gewicht des Körpers (\Go{or-1.1-s110}{§. 110}), \(P\) aber die der Schwerkraft direct entgegen, also nach oben zu, wirkende und den Körper vor dem Fallen schützende Kraft, so muss \(A_2A\) nach oben gerichtet sein, und folglich der Angriffspunct von \(P\) über dem Schwerpuncte liegen, wenn das Gleichgewicht sicher sein und sich bei einer Verrückung des Körpers von selbst wieder herstellen soll.

\SecKey{1.1-s159}§. 159. Um einen mehr symmetrischen Ausdruck für die Bedingung der Sicherheit des Gleichgewichtes zwischen parallelen Kräften zu erhalten, wollen wir die Kräfte parallel mit der Axe der \(z\) eines beliebigen recht- oder schiefwinkligen Coordinatensystems nehmen und daher durch \((0, 0, Z)\), \((0, 0, Z')\), \((0, 0, Z'')\), etc. ausdrücken. Ihre Angriffspuncte seien \((x, y, z)\), \((x', y', z')\), etc. Alsdann ist erstens wegen des Gleichgewichtes (\Go{or-1.1-s73}{§. 73}, Zusätze):
\[\Sigma Z=0, \quad \Sigma xZ=0, \quad \Sigma yZ=0,\]
oder
\[Z+\Sigma Z'=0, \quad xZ+\Sigma x'Z'=0, \quad yZ+\Sigma y'Z'=0.\]

Sodann ist von den Kräften \(Z'\), \(Z''\), \(\ldots\) die Resultante:
\[P_2=\Sigma Z'=-Z\]
und die Coordinaten ihres Mittelpunctes \(A_2\) sind (\Go{or-1.1-s108}{§. 108})
\[x_2=\frac{\Sigma x'Z'}{\Sigma Z'}, \quad y_2=\frac{\Sigma y'Z'}{\Sigma Z'}, \quad z_2=\frac{\Sigma z'Z'}{\Sigma Z'},\]
von denen sich, mittelst der vorhergehenden Gleichungen, \(x_2\) und \(y_2\) resp. gleich \(x\) und \(y\) finden. \(A_2\) liegt daher, wie gehörig, mit dem Puncte \(A\) oder \((x, y, z)\) in einer den Kräften parallelen Geraden, und es ist
\[AA_2=z_2-z=-\frac{\Sigma z'Z'}{Z}-z=-\frac{\Sigma zZ}{Z},\]
folglich
\[AA_2.P_2=-AA_2.Z=\Sigma zZ.\] \NFolio{MB3}{232}Das Gleichgewicht ist demnach sicher, dauernd, oder unsicher, je nachdem \(\Sigma zZ\) positiv, Null, oder negativ ist.

Da das Product \(AA_2.P_2\) unabhängig von der Lage der Ebene der \(x\), \(y\) ist, und mithin auch die Summe \(\Sigma zZ\) sich nicht ändert, wie auch diese Ebene gelegt werden mag, so können wir das erhaltene Resultat folgendergestalt in Worte fassen:

\emph{Wenn man bei einem Systeme von parallelen Kräften, welche im Gleichgewichte sind, die Richtungen der Kräfte durch eine Ebene schneidet und jede Kraft in den von dem Durchschnitte mit der Ebene bis zu ihrem Angriffspuncte genommenen Theil ihrer Richtung multiplicirt, so ist die algebraische Summe dieser Producte für jede Lage der Ebene von einerlei Grösse, und jenachdem sich diese Summe positiv, Null, oder negativ findet, ist das Gleichgewicht sicher, dauernd, oder unsicher.}

\SecKey{1.1-s160}§. 160. Ein System von Kräften, welche in einer Ebene nach beliebigen Richtungen wirken und sich das Gleichgewicht halten, wird bei Drehung der Ebene in sich selbst gleichwirkend mit einem Paare von Kräften \(P_1\) und \(P_2\), deren Angriffspuncte \(A_1\) und \(A_2\) willkürlich in der Ebene genommen werden können, deren Richtungen und Intensitäten aber dadurch bestimmt werden, dass \(P_1\) und \(P_2\) vor der Drehung einander ebenfalls das Gleichgewicht halten, und dass \(A_1A_2.P_2\) und \(h=\Sigma(xX+yY)\), d. i. die Momente des Paares und des Systems nach einer Drehung der Ebene um \(270^{\circ}\) oder \(-90^{\circ}\), einander gleich sind (\Go{or-1.1-s124}{§. 124}). Wegen der stets gleichen Wirkung des Paares und des Systems hat nun auch das Gleichgewicht des Systems einerlei Beschaffenheit mit dem Gleichgewichte von \(P_1\) und \(P_2\). \emph{Es ist daher das Gleichgewicht des Systems in Bezug auf eine solche Verrückung des Körpers, bei welcher die Ebene, in der die Kräfte wirken, sich parallel bleibt, sicher, dauernd, oder unsicher, je nachdem \(A_1A_2.P_2\), d. i. \(\Sigma(xX+yY)\), positiv, Null, oder negativ ist.}

\Sp{Zusatz}. Der Zusammenhang zwischen dem Vorzeichen des Productes \(A_1A_2.P_2\) und der Beschaffenheit des Gleichgewichtes von \(P_1\) und \(P_2\) lässt sich noch folgendergestalt nachweisen.

Nach einer Drehung der Ebene um \(90^{\circ}\) verwandeln sich die zwei auf \(A_1\) und \(A_2\) wirkenden und sich anfangs das Gleichgewicht haltenden Kräfte \(P_1\) und \(P_2\) in ein Paar, dessen Moment gleich \(-A_1A_2.P_2\) ist. Es ist nämlich \(A_1A_2\) die Breite des Paares, und wenn \(P_2\) anfangs die Richtung \(A_1A_2\), also mit der Linie \(A_1A_2\) einerlei Zeichen hat, so ist, wie die Anschauung lehrt, der Sinn des \NFolio{MB3}{233}durch Drehung der Ebene entstandenen Paares dem Sinne der Drehung selbst entgegengesetzt, mithin das Moment des Paares negativ. In diesem Falle, wo das Product \(A_1A_2.P_2\) positiv ist, suchen die Kräfte die Ebene zurückzudrehen, und das anfängliche Gleichgewicht war folglich sicher.

Auf gleiche Weise zeigt sich, dass bei einem negativen Werthe dieses Products das Gleichgewicht unsicher ist.

\SecKey{1.1-s161}§. 161. Die Summe \(h=\Sigma(xX+yY)\) lässt sich auch sehr einfach geometrisch darstellen. Sie ist das Moment des Systems, nachdem die Ebene in sich um \(-90^{\circ}\) gedreht worden, und zwar das Moment für einen beliebigen Punct der Ebene, da das System nach der Drehung mit einem Paare gleiche Wirkung hat. Nach \Go{or-1.1-s115}{§. 115} ist aber dieses Moment einerlei mit dem Momente des Systems, welches entsteht, wenn man die Ebene unbewegt lässt, und jede Kraft, wie \(AB\) (vergl. \Go{or-fig-MB3_233.46}{Fig. 46}) um ihren Angriffspunct \(A\) um \(+90^{\circ}\) dreht. Sei \(AC\) die Lage, in welche \(AB\) hierdurch gebracht wird. In Bezug auf den Punct \(M\) der Ebene ist das Moment von \(AC\) gleich
\[2.MAC=2.DAC,\]
wenn \(MD\) ein von \(M\) auf \(AB\) gefälltes Perpendikel ist (\Go{or-1.1-s45}{§. 45}, 4). Nun verhält sich
\[DAC:ABC=DA:AB\]
(\Go{or-1.1-s45}{§. 45}, 1), und es ist der Dreiecksausdruck \(ABC\) positiv, weil der Sinn, nach welchem sich die Seite \(AB\) um \(A\) drehen muss, um in die Lage \(AC\) zu kommen und damit die Fläche des Dreiecks zu beschreiben, einerlei mit dem vorhin bei der Drehung um \(90^{\circ}\) als positiv angenommenen Sinne ist (\Go{or-1.1-s34}{§. 34}, zu Ende). Das Dreieck \(DAC\) ist daher positiv oder negativ, nachdem \(DA\) und \(AB\) einerlei oder entgegengesetzte Richtungen haben, und es ist folglich auch dem Zeichen nach das Moment von \(AC\) gleich
\[2.DAC=DA.AB.\]
Fällt man daher auf die Kräfte \(AB\), \(A'B'\), \(\ldots\) des Systems von einem beliebigen Puncte \(M\) der Ebene Perpendikel \(MD\), \(MD'\), \(\ldots\), so ist \(\Sigma DA.AB\) gleich dem Momente des Systems, nachdem jede Kraft um \(90^{\circ}\) gedreht worden, also gleich \(h\).

\Figs{\OneFig{MB3_233.46}{46}}
\NFolio{MB3}{234}Man ziehe noch von \(M\) an die Richtungen \(AB\), \(A'B'\), \(\ldots\) gerade Linien, welche sie resp. in \(E\), \(E'\), \(\ldots\) treffen und daselbst mit ihnen nach einerlei Seite einander gleiche Winkel gleich \(\alpha\) machen, so dass, wenn man diese Winkel um den gemeinschaftlichen Punct \(M\) ihrer Schenkel \(ME\), \(ME'\), \(\ldots\) dreht, bis diese Schenkel in eine Gerade fallen, die anderen Schenkel \(AB\), \(A'B'\), \(\ldots\) einander parallel werden. Dem zufolge sind die Dreiecke \(MED\), \(ME'D'\), \(\ldots\) einander ähnlich, und es verhalten sich die \(ED\) zu den entsprechenden \(DM\), also auch die Producte \(ED.AB\) zu den \(DM.AB\), wie \(1\) zu \(\operatorname{tang}\alpha\), folglich auch
\[\Sigma ED.AB:\Sigma DM.AB=1:\operatorname{tang}\alpha.\]

Dadurch wird
\[\begin{aligned} \Sigma EA.AB&=\Sigma ED.AB+\Sigma DA.AB \\ &=\operatorname{cotang}\alpha.\Sigma DM.AB+\Sigma DA.AB \\ &=2\operatorname{cotang}\alpha.\Sigma MAB+h. \end{aligned}\]

Ist nun das System anfänglich im Gleichgewichte, so ist, für jeden Ort von \(M\), \(\Sigma MAB=0\), folglich die Summe \(\Sigma EA.AB=h\), also von \(\alpha\) unabhängig. Findet aber kein Gleichgewicht statt, so ist \(\Sigma MAB\) nicht gleich Null, wenigstens nicht für jeden Ort von \(M\), also \(\Sigma EA.AB\) von \(\alpha\) abhängig. Hiermit noch die Eigenschaften der Summe \(h\) in Verbindung gesetzt, erhalten wir folgenden mit dem für parallele Kräfte in \Go{or-1.1-s159}{§. 159} gefundenen ganz analogen Satz:

\emph{Hat man ein System von Kräften in einer Ebene, und zieht man von einem Puncte \(M\) der Ebene an die Richtungen der Kräfte gerade Linien, welche die Richtungen nach einerlei Seite zu unter einander gleichen Winkeln gleich \(\alpha\) schneiden, so ist, wenn sich die Kräfte das Gleichgewicht halten, und nur dann, die Summe der Producte aus jeder Kraft in den Theil ihrer Richtung, welcher sich vom Durchschnitte mit der an sie gezogenen Geraden bis zum Angriffspuncte der Kraft erstreckt, eine bei jeder Lage von \(M\) und bei jedem Werthe von \(\alpha\) sich gleichbleibende Grösse, und jenachdem diese Grösse positiv, Null, oder negativ ist, ist das Gleichgewicht sicher, dauernd, oder unsicher.}

\SecKey{1.1-s162}§. 162. Bei der jetzt angestellten Untersuchung über die Sicherheit des Gleichgewichtes zwischen Kräften, die in einer Ebene enthalten sind, berücksichtigten wir bloss solche Verrückungen des Körpers, wodurch die Lage dieser Ebenen\Sic{50} nicht geändert wurde, also Drehungen des Körpers um eine auf der Ebene normale Axe. Die in Bezug auf eine solche Axe stattfindende Beschaffenheit gilt \NFolio{MB3}{235}aber im Allgemeinen nicht auch für jede andere auf der Ebene nicht normale Axe, so dass von \Sp{zwei} Axen, welche einen Winkel mit einander machen, das Gleichgewicht rücksichtlich der \Sp{einen sicher} sein kann, während es in Bezug auf die \Sp{andere unsicher} ist.

Bestehe das System z. B. aus vier Kräften \(P\), \(P'\), \(Q\), \(Q'\), welche, in einer Ebene wirkend, im Gleichgewichte sind. Dabei seien \(P\) und \(P'\) für sich im Gleichgewichte, folglich auch \(Q\) und \(Q'\); ersteres Gleichgewicht, für sich betrachtet, sei sicher, letzteres unsicher. Sind nun resp. \(A\), \(A'\), \(B\), \(B'\) die Angriffspuncte dieser vier Kräfte, und wird der Körper um \(AA'\), als um eine Axe, gedreht, so bleibt das Gleichgewicht zwischen den Kräften \(P\), \(P'\), welche in der Linie \(AA'\) wirken, unverändert, und die Kräfte \(Q\), \(Q'\) verwandeln sich in ein Paar, welches den Körper noch mehr aus seiner anfänglichen Lage zu bringen strebt. Dreht man dagegen den Körper um \(BB'\), so dauert das Gleichgewicht zwischen \(Q\), \(Q'\) fort, die Kräfte \(P\), \(P'\) aber bemühen sich, den Körper in seine erste Lage wieder zurückzuführen. Das Gleichgewicht zwischen den vier Kräften ist daher in Bezug auf die erstere Drehung unsicher, in Bezug auf die letztere sicher. Uebrigens sieht man von selbst, dass die hierbei gemachte Bedingung, dass sämmtliche vier Kräfte in einer Ebene wirken, keine wesentliche ist.

So wie dem jetzt betrachteten Systeme von Kräften nach der Verschiedenheit der Verrückung des Körpers Sicherheit und Unsicherheit zugleich zukommen kann, so gilt dieses, wenige specielle Fälle ausgenommen, unter denen ein System paralleler Kräfte der merkwürdigste ist, auch von jedem anderen Systeme. Den Inhalt der nächstfolgenden §§. soll daher eine ganz allgemeine Untersuchung der Merkmale ausmachen, aus denen bei Kräften, die nach beliebigen Richtungen auf einen frei beweglichen Körper wirken und im Gleichgewichte sind, die Sicherheit oder Unsicherheit dieses Gleichgewichtes für eine gegebene Verrückung des Körpers erkannt werden kann, --- eine Untersuchung, die durch die \Go{or-1.1-s135}{§§. 135} und \Go{or-1.1-s136}{136} im achten Kapitel vollkommen eingeleitet ist.

\SecKey{1.1-s163}§. 163. Jede Verrückung eines Körpers lässt sich in eine parallele Fortbewegung und eine Drehung desselben um eine gewisse Axe zerlegen (\Go{or-1.1-s130}{§. 130}). Durch die parallele Bewegung wird das Gleichgewicht nicht gestört, wohl aber im Allgemeinen durch die Drehung, und wir haben daher auch gegenwärtig, wo die Sicherheit untersucht werden soll, nur den zweiten Theil der Verrückung oder die Drehung in Betracht zu ziehen.

Nun sahen wir in \Go{or-1.1-s136}{§. 136}, \emph{c}, dass, sobald der Körper um eine \NFolio{MB3}{236}Axe gedreht wird, die vorher im Gleichgewichte befindlichen Kräfte gleichwirkend mit einem Paare werden, dessen Kräfte \(-P_1\) und \(-P_2\) man, ebenso wie die Kräfte des Systems, auf zwei bestimmte Puncte \(A_1\) und \(A_2\) des Körpers mit sich gleichbleibender Richtung und Stärke wirkend setzen kann. Je nachdem folglich das anfängliche Gleichgewicht zwischen diesen zwei Kräften sicher oder unsicher ist, je nachdem also \(-P_2.A_1A_2\) eine positive oder negative Grösse ist, wird auch dem Gleichgewichte des Systems Sicherheit oder Unsicherheit beizulegen sein.

Es ist aber nach den Formeln (\emph{a}), (\emph{h}), (\emph{d}), (\emph{e}) in \Go{or-1.1-s135}{§. 135}:
\[-P_2.A_1A_2=-rP_2=-Q=\frac{D^{2}}{-D(\alpha\varphi+\beta\chi+\gamma\psi)},\]
von welchem Bruche der Zähler
\[\begin{gathered} D^{2}=(f\varphi-G\psi-H\chi)^{2}+(g\chi-H\varphi-F\psi)^{2} \\ +(h\psi-F\chi-G\varphi)^{2}, \end{gathered}\]
also immer positiv, und nur dann gleich Null ist, wenn
\[f\varphi=G\psi+H\chi, \quad g\chi=H\varphi+F\psi, \quad h\psi=F\chi+G\varphi\]
ist, also nur in dem speciellen Falle, wenn das System eine Axe des Gleichgewichtes hat und um diese gedreht wird. Der Nenner \(S\) des Bruches findet sich
\[\begin{gathered} S=-D(\alpha\varphi+\beta\chi+\gamma\psi)=(f\varphi-G\psi-H\chi)\varphi \\ +(g\chi-H\varphi-F\psi)\chi+(h\psi-F\chi-G\varphi)\psi. \end{gathered}\]

\emph{Das Gleichgewicht eines durch \(F\), \(G\), \(H\), \(f\), \(g\), \(h\)} (\Go{or-1.1-s127}{§. 127}, 4 \emph{und} \Go{or-1.1-s7}{7}) \emph{gegebenen Systems ist demnach bei der Drehung um eine durch \(\varphi\), \(\chi\), \(\psi\) ihrer Richtung nach gegebene Axe sicher oder unsicher, je nachdem die mit \(S\) bezeichnete Function dieser Grössen einen positiven oder negativen Werth hat.}

\SecKey{1.1-s164}§. 164. Lassen wir die Drehungsaxe parallel mit der Axe der \(z\) sein, so werden \(\varphi=0\), \(\chi=0\), \(\psi=1\), und damit
\[S=h=\Sigma(xX+yY),\]
welches uns in Verbindung mit \Go{or-1.1-s160}{§. 160} folgenden Satz gibt:

\emph{Das Gleichgewicht zwischen Kräften, die nach beliebigen Richtungen auf einen frei beweglichen Körper wirken, ist bei Drehung des Körpers um eine Axe sicher oder unsicher, jenachdem es bei der Drehung um dieselbe Axe das Gleichgewicht zwischen den Projectionen der Kräfte auf eine die Axe rechtwinklig schneidende Ebene ist.}

Es dürfte der Mühe nicht unwerth sein, zu untersuchen, wie dieses einfache Resultat auch ohne Hülfe des obigen zusammengesetzten \NFolio{MB3}{237}Ausdrucks für \(S\) aus einfachen geometrischen Betrachtungen hergeleitet werden kann.

1) Sei \(AB\) (vergl. \Go{or-fig-MB3_194.42_a}{Fig. 42}, \emph{a} auf p. 194), wie in \Go{or-1.1-s133}{§. 133}, die Axe der Drehung, welche man sich, wie dort, vertical denke, \(MN\) eine horizontale, die Axe in \(A\) schneidende Ebene und \(PQ\) eine der Kräfte des Systems, welche sich das Gleichgewicht halten. Für \(PQ\), und ebenso für jede andere Kraft des Systems, substituire man ihre horizontale Projection \(TU\), das in einer verticalen Ebene gelegene Paar horizontaler Kräfte \(PR\), \(TO\) und die verticale Kraft \(PS\).

2) Da die Angriffspuncte \(P\), \(T\) der Kräfte jedes Paares \(PR\), \(TO\) in einer Verticalen liegen, so kann man nach \Go{or-1.1-s136}{§. 136}, \emph{e} für jedes dieser Paare ein anderes setzen, dessen Kräfte ebenfalls horizontal sind und ihre Angriffspuncte in zwei beliebigen Stellen, z. B. in \(A\) und \(B\), der verticalen Axe haben. Sind demnach die Horizontalen \(AC\), \(BD\) (vergl. \Go{or-fig-MB3_194.42_a}{Fig. 42}, \emph{b}) die Resultanten dieser auf \(A\) und \(B\) wirkenden Kräfte, so bilden diese Resultanten ein Paar, welches mit sämmtlichen Paaren \(PR\), \(TO\) gleichwirkend ist.

\Figs{\OneFig{MB3_237.42_b}{42, b}}
3) Die Kräfte \(TU\) in der horizontalen Ebene sind vor der Drehung für sich im Gleichgewichte (\Go{or-1.1-s133}{§. 133}), und man kann daher, wenn der Körper um \(AB\) gedreht werden soll, statt aller dieser Kräfte zwei einander gleiche und direct entgegengesetzte in der Ebene substituiren, wobei nur erfordert wird, dass das Product aus der einen in den Abstand ihres Angriffspunctes von dem der anderen gleich dem Moment der Kräfte \(TU\) ist, nachdem jede der letzteren um ihren Angriffspunct um \(90^{\circ}\) in der Ebene gedreht worden (\Go{or-1.1-s124}{§. 124} und \Go{or-1.1-s161}{§. 161}). Da hiernach von den zwei für \(TU\) zu setzenden Kräften die eine nebst ihrem Angriffspuncte willkürlich genommen werden kann, so sei \(A\) der Angriffspunct der einen und sie selbst, durch \(AE\) vorgestellt, sei der \(AC\) gleich und entgegengesetzt; hiermit finde sich \(A_1\), als der Angriffspunct der anderen Kraft \(A_1E_1\), gleich \(AC\). Anfangs und auch während der Drehung sind daher \(AE\) und \(AC\) im Gleichgewichte und können folglich weggelassen werden. Die Paare \(PR\), \(TO\) und die Kräfte \(TU\) sind demnach fortwährend gleichwirkend mit dem Paare \(A_1E_1\), \(BD\).

4) Was noch die verticalen Kräfte \(PS\) anlangt, so müssen sie zu ihrer Resultante ein Paar haben, welches mit dem vorigen \(A_1E_1\), \(BD\) anfänglich das Gleichgewicht hält. Ist daher von allen verticalen Kräften, die eine \(PS\) selbst ausgenommen, der Mittelpunct \NFolio{MB3}{238}\(P_1\) und die Resultante \(P_1S_1\), so bilden \(PS\) und \(P_1S_1\) dieses resultirende Paar. Die Ebene desselben ist wegen des Gleichgewichtes anfänglich mit der Ebene \(ABC\) parallel, und es hat, wie auch der Körper verrückt werden mag, mit den verticalen Kräften immer gleiche Wirkung.

Statt dieses Paares kann aber jedes andere gesetzt werden, das mit ihm anfänglich gleichwirkend ist, und dessen Kräfte ebenfalls vertical sind. Denn wenn zwei Paare, aus verticalen Kräften bestehend, einander gleiche Wirkung haben, und wenn der Körper, an welchem sie angebracht sind, um eine verticale Axe gedreht wird, so bleiben sie gleichwirkend, da durch eine solche Drehung die gegenseitige Lage ihrer Kräfte nicht geändert wird.

Für das Paar \(PS\), \(P_1S_1\), dessen Kräfte in einer mit \(ABC\) parallelen Ebene vertical wirken, kann man daher ein anderes setzen, dessen Kräfte in \(A_1\) und \(B\) selbst angebracht sind. Seien \(A_1H\) und \(BK\) (vergl. \Go{or-fig-MB3_194.42_a}{Fig. 42}, \emph{b}) diese Kräfte, und sei von \(A_1E_1\), \(AH\Sic{51}\) die Resultante \(A_1I\), und von \(BD\), \(BK\) die Resultante \(BL\), so sind sämmtliche Kräfte des Systems bei der Drehung um \(AB\) stets gleichwirkend mit \(A_1I\) und \(BL\). Wegen des anfänglichen Gleichgewichtes müssen aber letztere Kräfte anfangs einander direct entgegengesetzt sein, daher man die zu ihrer Bestimmung dienenden Puncte auch geradezu findet, indem man durch \(E_1\) und \(D\) Verticalen legt, welche \(A_1B\) in \(I\) und \(L\) schneiden werden.

5) Nachdem somit die Kräfte des Systems rücksichtlich einer Drehung um \(AB\) auf \(A_1I\) und \(BL\) reducirt worden, ist nun das Gleichgewicht des Systems in Bezug auf dieselbe Drehung sicher oder unsicher, jenachdem es das Gleichgewicht zwischen \(A_1I\) und \(BL\) ist, also jenachdem \(A_1B.BL\) positiv oder negativ, folglich auch, weil \(A\), \(E\) die Projectionen von \(B\), \(L\) auf die horizontale Ebene sind, jenachdem \(A_1A.AE\) positiv oder negativ ist, d. h. jenachdem das Gleichgewicht zwischen den Projectionen \(TU\) der Kräfte des Systems auf eine die Drehungsaxe rechtwinklig schneidende Ebene sicher oder unsicher ist.

\SecKey{1.1-s165}§. 165. \Sp{Zusätze}. \emph{a}) Dass die Sicherheit des Gleichgewichtes des Systems bloss von der Sicherheit des Gleichgewichtes zwischen \(AE\) und \(A_1E_1\), oder des Gleichgewichtes zwischen den Projectionen der Kräfte auf die Ebene \(MN\) abhängt, erhellt auch folgendergestalt. --- Die Kräfte des Systems wurden in die horizontalen Kräfte \(TU\), in die Paare \(PR\), \(TO\) und in die verticalen Kräfte \(PS\) zerlegt, und diese drei einzelnen Systeme waren resp. gleichwirkend mit den drei Paaren \(AE\), \(A_1E_1\); \(AC\), \(BD\); \(A_1H\), \(BK\). Von diesen \NFolio{MB3}{239}streben das zweite und dritte, sowohl anfangs, als auch während der Drehung um \(AB\), die Axe \(AB\) selbst aus ihrer Lage zu bringen, nicht aber den um die Axe aus seiner anfänglichen Lage gedrehten Körper noch weiter vorwärts oder zurück zu drehen. Eine solche Drehung um die Axe können blos die Kräfte \(AE\), \(A_1E_1\) bewirken, und diese sind es daher auch allein, von denen die Sicherheit des Gleichgewichtes des ganzen Systems abhängt.

\emph{b}) Wenn demnach das Gleichgewicht zwischen den horizontalen Kräften \(TU\) sich dauernd findet, und daher diese Kräfte ganz weggelassen werden können, mithin die Kräfte des Systems sich nur auf die zwei Paare \(AC\), \(BD\) und \(A_1H\), \(BK\) reduciren, so kann man das Gleichgewicht des Systems weder sicher noch unsicher nennen. Es ist aber auch nicht dauernd, da jene zwei Paare bei der Drehung die Axe selbst aus ihrer Lage zu bringen streben. Dieser specielle Fall begründet daher eine neue Art von Gleichgewicht, welches ich, um doch einen Ausdruck dafür zu haben, \Sp{neutrales Gleichgewicht} nennen will.

Wollte man bei einem solchen Gleichgewichte für alle Kräfte des Systems nur zwei substituiren, so müssten diese unendlich gross und mit der Axe der Drehung selbst parallel sein. Denn je mehr sich das Gleichgewicht zwischen den \(TU\) dem dauernden Zustande nähert, und wenn immer, wie vorhin,
\[A_1E_1=-AE=AC\]
genommen wird, desto näher rückt \(A_1\) dem \(A\). Desto mehr nähert sich folglich \(A_1B\) der verticalen Lage, und
\[BL=-A_1I=\frac{A_1B}{A_1A}.BD\]
wächst ohne Ende.

Aendert sich das System allmählich so, dass der Punct \(A_1\) in der Linie \(AC\) durch \(A\) von der einen auf die andere Seite von \(A\) geht, so verwandelt sich das Gleichgewicht in ein unsicheres, wenn es vorher sicher war, und umgekehrt. So wie man daher von dem Positiven zum Negativen auf doppeltem Wege gelangen kann, das einemal durch Null und das anderemal durch das unendlich Grosse, so gibt es auch zwei Uebergänge vom sicheren zum unsicheren Gleichgewichte. Der eine ist das dauernde Gleichgewicht, wo gar keine Kräfte, und der andere das neutrale Gleichgewicht, wo zwei unendlich grosse Kräfte hinzuzufügen nöthig sind, wenn das Gleichgewicht bei Drehung des Körpers nicht verloren gehen soll.

\emph{c}) Bei einer Drehung um eine überhaupt durch \(\varphi\), \(\chi\), \(\psi\) gegebene Axe wird das Gleichgewicht des Systems neutral sein, wenn die in \NFolio{MB3}{240}\Go{or-1.1-s163}{§. 162}, 3\Sic{52} mit \(S\) bezeichnete Function gleich Null, und nicht zugleich \(D=0\) ist, d. h. wenn nicht zugleich das System eine Axe des Gleichgewichtes hat, und um diese der Körper gedreht wird. Denn hiermit wird
\[Q=P_2.A_1A_2=\infty,\]
also jede der beiden mit dem Systeme bei der Drehung gleichwirkenden Kräfte unendlich gross, und vermöge der aus (\emph{h}) und (\emph{i}) in \Go{or-1.1-s135}{§. 135} fliessenden Formel:
\[D^{2}=Q^{2}(1-\varkappa^{2}), \quad \varkappa=1,\]
also der Winkel, dessen Cosinus \(\varkappa\) ist, gleich Null, d. h. die Linie, in welcher diese zwei Kräfte anzubringen sind, wird mit der Axe der Drehung parallel (\Go{or-1.1-s136}{§. 136}, \emph{b}); --- übereinstimmend mit dem Vorigen.

\SecKey{1.1-s166}§. 166. Wie schon im \Go{or-1.1-s162}{§. 162} vorläufig bemerkt worden, kann das Gleichgewicht eines und desselben Systems von Kräften nach der verschiedenen Lage der Axe, um welche der Körper gedreht wird, bald sicher, bald unsicher sein. Dasselbe gibt auch die den jedesmaligen Zustand des Gleichgewichtes bestimmende Function
\[S=f\varphi^{2}+g\chi^{2}+h\psi^{2}-2F\chi\psi-2G\psi\varphi-2H\varphi\chi\]
zu erkennen, die nach den verschiedenen Werthen, welche man den die Richtung der Axe bestimmenden Grössen \(\varphi\), \(\chi\), \(\psi\) beilegt, während \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) unverändert bleiben, im Allgemeinen bald positiv, bald negativ ist. Um uns darüber näher zu unterrichten, wollen wir diese Function zuvor auf eine einfachere Form bringen. --- Es ist
\[\begin{aligned} f\varphi^{2}-2G\psi\varphi-2H\varphi\chi&=f(\varphi^{2}-2\frac{G\psi+H\chi}{f}\varphi) \\ &=f\varphi'^{2}-\frac{(G\psi+H\chi)^{2}}{f}, \end{aligned}\]
wenn man
\[f\varphi-G\psi-H\chi=f\varphi'\]
setzt. Hiermit wird
\[fS=f^{2}\varphi'^{2}-g'\psi^{2}-h'\chi^{2}-2F'\chi\psi,\]
wo zur Abkürzung
\[G^{2}-hf=g', \quad H^{2}-fg=h', \quad Ff+GH=F'\]
gesetzt sind. --- Ferner ist
\[h'\chi^{2}+2F'\chi\psi=h'(\chi+\frac{F'}{h'}\psi)^{2}-\frac{F'^{2}}{h'}\psi^{2}.\]

\NFolio{MB3}{241}Sei daher noch
\[h'\chi+F'\psi=h'\chi' \text{ und } F'^{2}-g'h'=f'',\]
so wird
\[S=f\varphi'^{2}-\frac{h'}{f}\chi'^{2}+\frac{f''}{fh'}\psi^{2},\]
und es ist somit \(S\) durch Einführung der Veränderlichen \(\varphi'\), \(\chi'\) statt \(\varphi\), \(\chi\), als ein Aggregat von drei Quadraten dargestellt.

Da nun nach der verschiedenen Lage der Drehungsaxe die Werthe von \(\varphi\), \(\chi\), \(\psi\), und daher auch die von \(\varphi'\), \(\chi'\), \(\psi\), in allen möglichen Verhältnissen zu einander stehen können, so ist \(S\) immer positiv, und folglich das Gleichgewicht \Sp{für jede Drehungsaxe sicher}, wenn \(f\), \(-h'\) und \(-f''\) zugleich positiv sind. Dagegen ist \(S\) immer negativ, und das Gleichgewicht \Sp{für jede Axe unsicher}, wenn \(f\), \(h'\), \(f''\) negativ sind. Das Gleichgewicht ist demnach für jede Axe von einerlei Beschaffenheit, wenn \(h'\) und \(f''\) negativ sind, und zwar ist es sicher oder unsicher, nachdem \(f\) positiv oder negativ ist.

\SecKey{1.1-s167}§. 167. Auf analoge Art, wie \(g'\), \(h'\), \(F'\), \(f''\) aus \(f\), \(\ldots\), \(H\) abgeleitet worden sind, bilde man noch \(f'\), \(G'\), \(H'\), \(g''\), \(h''\), so dass überhaupt
\[\EqKey{or-eq-1181-4}\EqKey{or-eq-1181-2}\EqKey{or-eq-1181-3}\begin{gathered} \text{(1)}\quad f'=F^{2}-gh, \qquad \text{(4)}\quad F'=Ff+GH, \\ \text{(2)}\quad g'=G^{2}-hf, \qquad \text{(5)}\quad G'=Gg+HF, \\ \text{(3)}\quad h'=H^{2}-fg, \qquad \text{(6)}\quad H'=Hh+FG, \end{gathered}\]
\[\EqKey{or-eq-1181-7}f''=F'^{2}-g'h', \tag{7}\]
\[\EqKey{or-eq-1181-8}g''=G'^{2}-h'f', \tag{8}\]
\[\EqKey{or-eq-1181-9}h''=H'^{2}-f'g'. \tag{9}\]
Substituirt man in \Go{or-eq-1181-7}{(7)} für \(g'\), \(h'\), \(F'\) ihre Werthe aus \Go{or-eq-1181-2}{(2)}, \Go{or-eq-1181-3}{(3)}, \Go{or-eq-1181-4}{(4)}, so kommt:
\[\EqKey{or-eq-1181-10}f''=Rf, \tag{10}\]
wo
\[R=F^{2}f+G^{2}g+H^{2}h+2FGH-fgh\]
die symmetrische Function von \(f\), \(g\), \(h\), \(F\), \(G\), \(H\) ist, welche, gleich Null gesetzt, die Bedingung für das Vorhandensein einer Gleichgewichtsaxe ausdrückt (\Go{or-1.1-s131}{§. 131}).

Ebenso erhält man:
\[\EqKey{or-eq-1182-11}\EqKey{or-eq-1182-12}\text{(11)}\quad g''=Rg, \qquad \text{(12)}\quad h''=Rh.\]

Sind nun \(h'\) und \(f''\) negativ (\Go{or-1.1-s166}{§. 166}), so ist nach \Go{or-eq-1181-7}{(7)} auch \(g'\) negativ, und daraus, dass \(g'\), \(h'\) negativ sind, folgt nach \Go{or-eq-1181-2}{(2)} und \Go{or-eq-1181-3}{(3)}, \NFolio{MB3}{242}dass den Grössen \(f\), \(g\), \(h\) einerlei Zeichen zukommen. Nach \Go{or-eq-1181-10}{(10)}, \Go{or-eq-1182-11}{(11)}, \Go{or-eq-1182-12}{(12)} müssen daher auch \(g''\), \(h''\) mit \(f''\) einerlei Zeichen, also das negative, haben, woraus wegen \Go{or-eq-1181-8}{(8)} oder \Go{or-eq-1181-9}{(9)} noch folgt, dass ebenso, wie \(g'\), \(h'\), auch \(f'\) negativ ist.

Hiernach und wegen der Symmetrie in der Bildung der Grössen \(f''\), \(g''\), \(h''\), \(f'\), \(g'\), \(h'\) schliessen wir:

\emph{Wenn von den sechs Grössen \(f'\), \(g'\), \(h'\), \(f''\), \(g''\), \(h''\) eine der drei ersteren (z. B. \(h'\)) und eine ihr nicht entsprechende der drei letzteren (z. B. \(f''\)) negativ sind, so sind es auch die vier übrigen, und \(f\), \(g\), \(h\) haben einerlei Zeichen. Das Gleichgewicht ist alsdann bei jeder Verrückung des Körpers von einerlei Beschaffenheit, und zwar sicher oder unsicher, jenachdem das gemeinschaftliche Zeichen von \(f\), \(g\), \(h\) das positive oder negative ist.}

\SecKey{1.1-s168}§. 168. Zwischen den Grössen \(F\), \(\ldots\), \(H'\) und \(f\), \(\ldots\), \(h''\) finden noch einige andere bemerkenswerthe Relationen statt. Um sie zu erhalten, wollen wir zu den Gleichungen (\emph{d}) in \Go{or-1.1-s135}{§. 135}, nämlich
\[\left\{\begin{aligned} -f\varphi+H\chi+G\psi&=D\alpha, \\ H\varphi-g\chi+F\psi&=D\beta, \\ G\varphi+F\chi-h\psi&=D\gamma \end{aligned}\right. \tag{\emph{d}}\]
zurückkehren, welche \(\alpha\), \(\beta\), \(\gamma\) durch \(\varphi\), \(\chi\), \(\psi\) ausdrücken, und daraus umgekehrt \(\varphi\), \(\chi\), \(\psi\) durch \(\alpha\), \(\beta\), \(\gamma\) auszudrücken suchen. In der That folgt aus diesen Gleichungen, wenn man sie, um \(\chi\) und \(\psi\) zu eliminiren, mit \(a\), \(b\), \(c\) multiplicirt, hierauf addirt und zur Bestimmung von \(a:b:c\)
\[\begin{aligned} aH-bg+cF&=0, \\ aG+bF-ch&=0 \end{aligned}\]
setzt:
\[(-af+bH+cG)\varphi=D(a\alpha+b\beta+c\gamma).\]
Es fliesst aber aus den zwei ersten dieser Gleichungen:
\[a:b:c=-f':H':G',\]
folglich, wenn man diese Verhältnisswerthe von \(a\), \(b\), \(c\) in der dritten substituirt:
\[(ff'+HH'+GG')\varphi=D(-f'\alpha+H'\beta+G'\gamma). \tag{\emph{A}}\]

Substituirt man sie in den zwei ersten selbst, so kommen die identischen Gleichungen:
\[-Hf'-gH'+FG'=0, \quad -Gf'+FH'-hG'=0,\]
und ähnliche identische Gleichungen erhält man bei der Elimination von \(\psi\), \(\varphi\) und \(\varphi\), \(\chi\) aus (\emph{d}).

\NFolio{MB3}{243}Nun wird vermöge (\emph{A})
\[ff'+GG'+HH'=0,\]
wenn \(\alpha\), \(\beta\), \(\gamma\) Null sind. Unter derselben Voraussetzung ist daher die Function \(ff'+GG'+HH'\), gleich Null gesetzt, das Resultat der Elimination von \(\varphi\), \(\chi\), \(\psi\) aus (\emph{d}), d. i. aus den Gleichungen \Go{or-eq-944-8}{(8)} in \Go{or-1.1-s127}{§. 127}. Sie muss daher, bis auf das Zeichen wenigstens, einerlei mit der in \Go{or-1.1-s131}{§. 131}, 16 gefundenen und vorhin mit \(R\) bezeichneten symmetrischen Function von \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) sein. In der That findet sie sich auch dem Zeichen nach von \(R\) nicht verschieden, also
\[ff'+GG'+HH'=R,\]
und ebenso wegen der Symmetrie
\[\begin{aligned} gg'+HH'+FF' &=R, \\ hh'+FF'+GG' &=R. \end{aligned}\]

Hiernach wird:
\[\left\{\begin{aligned} -f'\alpha+H'\beta+G'\gamma &=R\varphi:D, \\ \text{und ebenso kommt:} & \\ H'\alpha-g'\beta+F'\gamma &=R\chi:D, \\ G'\alpha+F'\beta-h'\gamma &=R\psi:D, \end{aligned}\right. \tag{d*}\]
nach Elimination von \(\psi\), \(\varphi\) und von \(\varphi\), \(\chi\) aus (\emph{d}).

Diese Gleichungen lassen sich aber aus den vorigen (\emph{d}) unmittelbar bilden, wenn man \(\alpha\), \(\beta\), \(\gamma\) mit \(\varphi\), \(\chi\), \(\psi\) gegenseitig vertauscht, \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) in \(F'\), \(G'\), \(H'\), \(f'\), \(g'\), \(h'\) und \(D\) in \(R:D\) verwandelt. Es muss daher auch sein, indem man auf dieselbe Weise mit den Gleichungen (\emph{d}*) verfährt und die ebenso aus \(F'\), \(G'\), \(H'\), \(f'\), \(g'\), \(h'\) gebildete Function, welche \(R\) von \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) war, gleich \(R'\) setzt, also für \(R:D\), \(R':(R:D)\) schreibt, und wenn \(F''\), \(G''\), \(H''\), \(f''\), \(g''\), \(h''\) dieselben Functionen von \(F'\), \(G'\), \(H'\), \(f'\), \(g'\), \(h'\) bedeuten, welche \(F'\), \(G'\), \(H'\), \(f'\), \(g'\), \(h'\) von \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) sind:
\[\left\{\begin{aligned} -f''\varphi+H''\chi+G''\psi &=R'D.\alpha:R, \\ H''\varphi-g''\chi+F''\psi &=R'D.\beta:R, \\ G''\varphi+F''\chi-h''\psi &=R'D.\gamma:R. \end{aligned}\right. \tag{d**}\]

Wegen der Unabhängigkeit je zweier der drei Grössen \(\varphi\), \(\chi\), \(\psi\) von einander müssen nun die Coëfficienten derselben und der davon abhängigen \(\alpha\), \(\beta\), \(\gamma\) in den Gleichungen (\emph{d}**) in denselben Verhältnissen zu einander stehen, wie in (\emph{d}), folglich:
\[f'':f=H'':H=G'':G=g'':g'\Sic{53}=F'':F=h'':h=R':R.\]

Durch Elimination von \(f'\) aus den zwei Gleichungen:
\[\begin{aligned} R &=ff'+HH'+GG', \\ 0 &=-Hf'-gH'+FG' \end{aligned}\] \NFolio{MB3}{244}folgt aber:
\[RH=h'H'+F'G'=H''.\]

Es ist daher:
\[R'=R^{2}\]
und
\[\begin{aligned} f''&=Rf, & g''&=Rg, & h''&=Rh, \\ F''&=RF, & G''&=RG, & H''&=RH. \end{aligned}\]

\SecKey{1.1-s169}§. 169. Wenn die in \Go{or-1.1-s167}{§. 167} zu Ende bemerkten Bedingungen nicht erfüllt werden, so kann \(S\) (\Go{or-1.1-s166}{§. 166}) nach der verschiedenen Annahme von \(\varphi\), \(\chi\), \(\psi\) bald positiv, bald negativ, und folglich auch Null werden. Alsdann bilden die durch die Gleichung \(S=0\) bestimmten Axen, sobald sie durch einen und denselben Punct, z. B. den Anfangspunct der Coordinaten, gelegt werden, \Sp{eine Kegelfläche des zweiten Grades}, deren Spitze dieser Punct ist, und deren Gleichung zwischen rechtwinkligen Coordinaten man erhält, wenn man in der Gleichung \(S=0\) diese Coordinaten für die ihnen proportionalen \(\varphi\), \(\chi\), \(\psi\) substituirt.

Indem wir nun jetzt, und so auch in den folgenden §§., nur die durch den Anfangspunct der Coordinaten gehenden Axen in Betracht ziehen, --- denn für je zwei einander parallele Axen ist das Gleichgewicht von einerlei Beschaffenheit (\Go{or-1.1-s163}{§. 163}), --- so ist für jede Axe, welche in die Fläche des Kegels selbst fällt, \(S=0\), mithin \(Q=\infty\) und das Gleichgewicht neutral (\Go{or-1.1-s165}{§. 165}, \emph{c}). Für alle innerhalb des Kegels fallende Axen hat \(S\) einerlei Zeichen, und das entgegengesetzte für alle Axen, welche ausserhalb des Kegels liegen. Für die einen Axen ist folglich das Gleichgewicht sicher und für die anderen unsicher.

\emph{So werden demnach in dem allgemeinen Falle, wo das Gleichgewicht bald sicher, bald unsicher ist, die Axen des einen von denen des anderen durch eine Kegelfläche gesondert.}

Ob aber die innerhalb dieser Fläche liegenden Axen, oder ob die ausserhalb liegenden es sind, denen das sichere Gleichgewicht zukommt, lässt sich ohne weiteres nicht entscheiden. Denn behält man die Angriffspuncte und Intensitäten der Kräfte bei, verändert aber ihre Richtungen in die entgegengesetzten, als wodurch abermals Gleichgewicht entsteht, so gehen die Werthe von \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) in die eben so grossen, entgegengesetzten über, mithin auch der Werth von \(S\), als einer linearen Function dieser Grössen. Die Gleichung \(S=0\) bleibt daher ungeändert, und folglich auch die Kegelfläche. Bei solchen Werthen von \(\varphi\), \(\chi\), \(\psi\) aber, bei welchen \(S\) vorher einen positiven Werth hatte, erhält es jetzt einen negativen, und umgekehrt. \NFolio{MB3}{245}Wenn folglich beim ersteren Gleichgewichte den innerhalb des Kegels fallenden Axen Sicherheit zukam, so gehört sie beim letzteren den ausserhalb fallenden, und umgekehrt.

\SecKey{1.1-s170}§. 170. Die Function \(S\), welche hinsichtlich \(\varphi\), \(\chi\), \(\psi\) vom zweiten Grade ist, und welche sich nach dem Vorigen im Allgemeinen als ein Aggregat \Sp{dreier Quadrate} darstellen lässt, kann in besonderen Fällen auch schon in \Sp{zwei Quadrate} auflösbar sein. Alsdann muss auch die gleichgeltende Form
\[f\varphi'^{2}-\frac{h'}{f}\chi'^{2}+\frac{R}{h'}\psi^{2},\]
wo die ganze rationale Function \(R\) statt des vorigen \(f'':f\) geschrieben worden, in zwei Quadrate sich zerlegen lassen. Dieses ist aber wegen der gegenseitigen Unabhängigkeit von \(\varphi'^{2}\), \(\chi'^{2}\), \(\psi^{2}\) nicht anders möglich, als wenn einer der drei Coëfficienten \(f\), \(-h':f\), \(R:h'\) dieser Quadrate Null ist. Nun kann nicht der erste gleich Null sein, indem sonst der zweite gleich \(\infty\) würde, und ebenso wenig kann es der zweite sein, indem damit der dritte gleich \(\infty\) würde. Mithin bleibt nur übrig, den dritten gleich Null zu setzen. Die Bedingung, unter welcher \(S\) als ein Aggregat zweier Quadrate ausgedrückt werden kann, ist demnach:
\[R=0,\]
d. h. \emph{das System muss eine Axe des Gleichgewichtes haben.}

Bei dem jetzt nur aus zwei Quadraten zusammengesetzten Ausdrucke für \(S\)
\[S=f\varphi'^{2}-\frac{h'}{f}\chi'^{2}=\frac{1}{f}(f^{2}\varphi'^{2}-h'\chi'^{2})\]
sind nun drei Fälle zu unterscheiden, jenachdem nämlich die Coëfficienten der zwei Quadrate entweder 1) beide das positive, oder 2) beide das negative, oder 3) einander entgegengesetzte Zeichen haben.

Im ersten Falle ist \(f\) positiv und \(h'\) negativ; und da, wegen \(R=0\), nach \Go{or-eq-1181-10}{(10)} und \Go{or-eq-1182-11}{(11)} in \Go{or-1.1-s167}{§. 167} \(f''\) und \(g''\) Null sind, folglich nach \Go{or-eq-1181-7}{(7)} und \Go{or-eq-1181-8}{(8)} \(F'^{2}=g'h'\) und \(G'^{2}=h'f'\) ist, so sind auch \(g'\) und \(f'\) negativ, und nach \Go{or-eq-1181-2}{(2)} und \Go{or-eq-1181-3}{(3)} \(h\) und \(g\) positiv. Alsdann ist für jede Axe das Gleichgewicht sicher, ausgenommen für diejenige, für welche \(\varphi'=0\) und \(\chi'=0\), d. i.
\[f\varphi-H\chi-G\psi=0\quad\text{ und }\quad h'\chi+F'\psi=0\]
sind. Es ist aber die erste dieser zwei Gleichungen die erste der drei Bedingungsgleichungen \Go{or-eq-944-8}{(8)} in \Go{or-1.1-s127}{§. 127}, wenn die durch \(\varphi\), \(\chi\), \(\psi\) bestimmte Axe eine Gleichgewichtsaxe ist; und die zweite, für welche man, weil jetzt \(R=0\), folglich
\NFolio{MB3}{246}\[H''=H'h'+F'G'=0\]
ist, auch
\[G'\chi-H'\psi=0\]
setzen kann, entspringt durch Elimination von \(\varphi\) aus der zweiten und dritten jener drei Gleichungen. Die aus \(\varphi'=0\) und \(\chi'=0\) hervorgehenden Verhältnisse zwischen \(\varphi\), \(\chi\), \(\psi\) gehören daher der Gleichgewichtsaxe an, die dem Systeme gegenwärtig zukommt. Wird aber die Gleichgewichtsaxe zur Axe der Drehung genommen, so ist das Gleichgewicht dauernd.

Im zweiten Falle sind \(f\) und \(h'\) zugleich negativ, womit sich auf ähnliche Art, wie vorhin, auch \(g\), \(h\), \(f'\), \(g'\) negativ finden. Das Gleichgewicht ist dann für jede Axe unsicher, ausgenommen, wenn \(\varphi'\) und \(\chi'\) zugleich gleich Null sind, d. i. für die Gleichgewichtsaxe, wo das Gleichgewicht Dauer hat.

Wenn endlich drittens \(h'\) positiv ist, und daher, wegen \(G'^{2}=h'f'\) und \(F'^{2}=g'h'\), auch \(f'\) und \(g'\) positiv sind, so lässt sich \(S\) in zwei Factoren auflösen:
\[S=\frac{1}{f}(f\varphi'+\sqrt{h'}.\chi')(f\varphi'-\sqrt{h'}.\chi').\]

Setzt man jeden dieser Factoren für sich gleich Null, drückt in ihm \(\varphi'\) und \(\chi'\) durch \(\varphi\), \(\chi\), \(\psi\) aus und substituirt \(x\), \(y\), \(z\) für \(\varphi\), \(\chi\), \(\psi\), so erhält man die Gleichungen zweier durch den Anfangspunct der Coordinaten gehenden Ebenen. Für die Durchschnittslinie derselben sind beide Factoren zugleich gleich Null, also \(\varphi'=0\) und \(\chi'=0\); mithin ist diese Linie die Gleichgewichtsaxe.

\emph{Durch die zwei Ebenen wird nun der Raum in vier Theile getheilt, welche paarweise einander gegenüber liegen, und jenachdem die Axe der Drehung in dem einen oder anderen dieser Paare enthalten ist, ist das Gleichgewicht sicher oder unsicher. Für Axen, welche in eine der beiden Ebenen selbst fallen, ist das Gleichgewicht neutral, ausgenommen für die mit der Durchschnittslinie der Ebenen zusammenfallende Axe, für welche es Dauer hat.}

\SecKey{1.1-s171}§. 171. Es ist jetzt der noch speciellere Fall zu untersuchen übrig, in welchem \(S\) sich auf ein \Sp{einziges Quadrat} reducirt. Dies geschieht aber bei dem in \Go{or-1.1-s170}{§. 170} bereits auf zwei Quadrate zurückgebrachten Ausdrucke für \(S\) nur dann, wenn, nächst der für jenen Ausdruck geltenden Gleichung \(R=0\), noch \(h'=0\) ist, wodurch
\[S=f\varphi'^{2}=\frac{1}{f}(f\varphi-H\chi-G\psi)^{2}\]
wird. Mit \(R=0\) werden aber \(F''\), \(G''\), \(H''\), \(f''\), \(g''\), \(h''\) sämmtlich \NFolio{MB3}{247}gleich Null, woraus, wenn noch \(h'=0\), mittelst der Formeln in \Go{or-1.1-s167}{§. 167} und \Go{or-1.1-s168}{§. 168} leicht zu schliessen ist, dass auch \(F'\), \(G'\), \(H'\), \(f'\), \(g'\) Null sind. Nach \Go{or-eq-1181-4}{(4)} in \Go{or-1.1-s167}{§. 167} ist alsdann
\[f=-GH:F,\]
und \(S\) erhält damit den symmetrischen Ausdruck:
\[S=-FHG\left(\frac{\varphi}{F}+\frac{\chi}{G}+\frac{\psi}{H}\right)^{2}.\]

Gegenwärtig ist also das Gleichgewicht für alle Axen von einerlei Art, und zwar sicher oder unsicher, nachdem das Product \(FGH\) negativ oder positiv ist, oder, was auf dasselbe herauskommt, nachdem \(f\), \(g\), \(h\), die jetzt einerlei Zeichen haben, positiv oder negativ sind. Doch machen hiervon diejenigen Axen eine Ausnahme, für welche \(S=0\) ist, und welche daher in der Ebene liegen, deren Gleichung
\[\frac{x}{F}+\frac{y}{G}+\frac{z}{H}=0\]
ist. Denn nach \Go{or-1.1-s134}{§. 134} sind, unter den jetzt stattfindenden Bedingungen \(F'=0\), \(G'=0\), \(H'=0\), alle Axen dieser Ebene Axen des Gleichgewichtes, und es ist mithin für jede derselben das Gleichgewicht von Dauer.

\ShortRule
\Head{\HeadMark{1.1-h1208}{Zehntes Kapitel. Von den Maximis und Minimis beim Gleichgewichte}Zehntes Kapitel.\NL Von den Maximis und Minimis beim Gleichgewichte.}
\SecKey{1.1-s172}§. 172. Das Gleichgewicht zwischen mehreren auf einen frei beweglichen Körper wirkenden Kräften besitzt, wie wir im neunten Kapitel erkannt haben, die Eigenschaft, dass wenn der Körper um eine Axe, sei es nach der einen oder nach der anderen Seite, gedreht wird, während die Kräfte auf ihre Angriffspuncte mit parallel bleibenden Richtungen zu wirken fortfahren, die Kräfte beide Male den Körper entweder der Lage des Gleichgewichtes wieder zu nähern, oder beide Male ihn noch mehr von dieser Lage zu entfernen streben. Die Analogie dieser Eigenschaft des Gleichgewichtes mit den Merkmalen \NFolio{MB3}{248}\Sp{der grössten und kleinsten Werthe einer veränderlichen Grösse} fällt in die Augen. Denn hat man z. B. eine ebene Curve und geht darin, nach welcher Seite man will, von dem Puncte aus, welchem die grösste Ordinate zugehört, so nähert man sich jedesmal der Abscissenlinie, entfernt sich aber von ihr, wenn man den Punct, dessen Ordinate die kleinste ist, zum Anfangspuncte wählt. Es steht daher zu erwarten, dass auch beim Gleichgewichte eine gewisse Function der das System der Kräfte bestimmenden Grössen ein Maximum oder Minimum sein werde, und dass, wenn diese Function beim sicheren Gleichgewichte z. B. ein Maximum ist, sie beim unsicheren als Minimum sich zeigen werde.

\SecKey{1.1-s173}§. 173. In der That ist auch schon bemerkt worden (\Go{or-1.1-s157}{§. 157}, \emph{a}), dass bei dem Gleichgewichte, welches zwischen zwei einander gleichen und entgegengesetzten Kräften \(P_1\) und \(P_2\) besteht, die Linie \(A_1A_2\), welche die Angriffspuncte der Kräfte verbindet, eine solche Lage haben muss, dass sie, nach der Richtung der Kräfte geschätzt, ihren \Sp{grösstmöglichen positiven oder negativen Werth} hat. Wird nämlich die Richtung von \(P_2\) für die positive genommen, so muss die hiernach geschätzte Linie \(A_1A_2\), d. i. \(A_1A_2\cos(A_1A_2^{\wedge}P_2)\), beim sicheren Gleichgewichte ein positives Maximum, beim unsicheren ein negatives Maximum oder ein Minimum sein.

Es ist aber, wenn in Bezug auf ein rechtwinkliges Coordinatensystem \(P_1\), \(P_2\) und \(A_1\), \(A_2\) durch \((X_1, Y_1, Z_1)\), \((X_2, Y_2, Z_2)\) und \((x_1, y_1, z_1)\), \((x_2, y_2, z_2)\) ausgedrückt werden:
\[\begin{aligned} A_1A_2.P_2.\cos(A_1A_2^{\wedge}P_2)&=(x_2-x_1)X_2+(y_2-y_1)Y_2+(z_2-z_1)Z_2 \\ &=x_1X_1+x_2X_2+y_1Y_1+y_2Y_2+z_1Z_1+z_2Z_2. \end{aligned}\]

Mithin ist auch dieser Ausdruck, wenn die Coordinaten der Angriffspuncte dergestalt veränderlich angenommen werden, dass die gegenseitige Entfernung dieser Puncte
\[\sqrt{(x_2-x_1)^{2}+(y_2-y_1)^{2}+(z_2-z_1)^{2}}\]
constant bleibt, beim sicheren Gleichgewichte ein Maximum und beim unsicheren ein Minimum.

Liegen die zwei Kräfte und ihre Angriffspuncte in der Ebene der \(x\), \(y\), und wird der Körper so verrückt, dass die Puncte in dieser Ebene bleiben, so ist es die Function
\[x_1X_1+x_2X_2+y_1Y_1+y_2Y_2,\]
welche beim Gleichgewichte ihren grössten oder kleinsten Werth hat.

\SecKey{1.1-s174}\NFolio{MB3}{249}§. 174. So wie wir im neunten Kapitel nach den Kennzeichen für die Sicherheit des Gleichgewichtes eines nur aus zwei Kräften bestehenden Systems die Sicherheit jedes anderen Systems beurtheilten, so können wir auch gegenwärtig aus der eben gefundenen Function, welche beim Gleichgewichte zwischen \Sp{zwei} Kräften ein Maximum oder Minimum ist, die entsprechende Function für \Sp{jedes andere System} herleiten.

Ist ein System von Kräften in einer Ebene im Gleichgewichte, und bleibt es darin, auch wenn der Körper um eine auf der Ebene normale Axe gedreht wird, so ist
\[\sum(xX+yY)=0\]
(\Go{or-1.1-s122}{§. 122}). Diese Gleichung wird aber nicht allein anfangs, sondern auch während der Drehung selbst zwischen den auf ein festes Axensystem bezogenen und daher mit der Drehung sich ändernden Coordinaten der Angriffspuncte bestehen, da jede neue Lage, in welche das System dieser Puncte gegen die Kräfte versetzt wird, Gleichgewicht mit sich führt und daher als eine anfängliche betrachtet werden kann.

Im Allgemeinen aber geht das anfängliche Gleichgewicht verloren, und das System wird gleichwirkend mit zwei Kräften \(P_1\) und \(P_2\), welche nebst ihren Angriffspuncten \(A_1\) und \(A_2\) so zu bestimmen sind (\Go{or-1.1-s124}{§. 124}), dass sie anfangs einander ebenfalls das Gleichgewicht halten, und dass anfangs \(h=h_1\) ist, wo
\[h=\sum(xX+yY)\]
und
\[h_1=A_1A_2.P_2=x_1X_1+y_1Y_1+x_2X_2+y_2Y_2\]
(\Go{or-1.1-s173}{§. 173}).

Die Gleichung \(h=h_1\) besteht nun aus demselben Grunde, wie vorhin, auch während der Drehung, oder, allgemeiner ausgedrückt: wenn die Coordinaten sämmtlicher Angriffspuncte so geändert werden, dass die gegenseitigen Entfernungen dieser Puncte constant bleiben. Denn das Gleichgewicht des neuen Systems, welches man erhält, wenn man zu dem vorigen die Kräfte \(P_1\) und \(P_2\), nach entgegengesetzten Richtungen auf \(A_1\) und \(A_2\) wirkend, hinzufügt, dauert auch während der Drehung fort.

Da also unausgesetzt \(h=h_1\) ist, und da \(h_1\) beim sicheren Gleichgewichte von \(P_1\) mit \(P_2\), also auch beim sicheren zwischen \((X, Y)\), \((X', Y')\), \(\ldots\) ein Maximum, beim unsicheren dagegen ein Minimum ist, so muss dasselbe auch von \(h\) gelten.

\emph{Beim Gleichgewichte zwischen Kräften in einer Ebene ist demnach die Function}
\NFolio{MB3}{250}\[\sum(xX+yY)\]
\emph{ein Maximum oder Minimum, und zwar ersteres beim sicheren, letzteres beim unsicheren Gleichgewichte.}

\SecKey{1.1-s175}§. 175. Auf ganz ähnliche Weise lässt sich auch bei einem Systeme von Kräften im Raume eine Function ermitteln, die, wenn die Kräfte sich das Gleichgewicht halten, ein Maximum oder Minimum ist. Seien \(P_1\) und \(P_2\) die beiden Kräfte, welche, an den Puncten \(A_1\) und \(A_2\) angebracht, anfangs ebenso, wie die Kräfte des Systems, mit einander im Gleichgewichte sind und bei der nachherigen Drehung um eine durch \(\varphi\), \(\chi\), \(\psi\) bestimmte Axe mit dem Systeme gleichwirkend werden (\Go{or-1.1-s136}{§. 136}, \emph{c}), Kräfte also, die in den entgegengesetzten Richtungen zu dem Systeme hinzugefügt, ein System hervorbringen, welches bei der Drehung um dieselbe Axe sein Gleichgewicht nicht verliert. Alsdann muss sein (\Go{or-1.1-s127}{§. 127}, 8):
\[\begin{aligned} \varphi.\sum(yY+zZ)&=\psi.\sum xZ+\chi.\sum xY, \\ \chi.\sum(zZ+xX)&=\varphi.\sum yX+\psi.\sum yZ, \\ \psi.\sum(xX+yY)&=\chi.\sum zY+\varphi.\sum zX, \end{aligned}\]
Gleichungen, in denen sich das Summenzeichen ausser auf die Kräfte des ursprünglichen Systems noch auf die Kräfte \(-P_1\) und \(-P_2\) erstreckt, und die, weil das Gleichgewicht zwischen \(-P_1\), \(-P_2\) und den Kräften des Systems fortdauert, nach demselben Schlusse, wie in \Go{or-1.1-s174}{§. 174}, nicht allein bei den anfänglichen, sondern auch bei den durch die Drehung veränderten Werthen der Coordinaten ihre Gültigkeit haben.

Man multiplicire nun diese drei Gleichungen resp. mit \(\varphi\), \(\chi\), \(\psi\) und addire sie, so kommt mit der Berücksichtigung, dass
\[\begin{gathered} \varphi^{2}xX+\chi^{2}yY+\psi^{2}zZ+\chi\psi(yZ+zY)+\psi\varphi(zX+xZ)+\varphi\chi(xY+yX) \\ =(\varphi x+\chi y+\psi z)(\varphi X+\chi Y+\psi Z), \end{gathered}\]
und dass
\[\varphi^{2}+\chi^{2}+\psi^{2}=1\]
ist:
\[\sum(xX+yY+zZ)=\sum[(\varphi x+\chi y+\psi z)(\varphi X+\chi Y+\psi Z)],\]
eine Gleichung, welche eben so, wie die drei vorigen, nicht bloss für den Anfang, sondern auch bei der nachherigen Drehung gilt.

Nun bleiben \(\varphi\), \(\chi\), \(\psi\) und die Kräfte \((X, Y, Z)\), \((X', Y', Z')\), \(\ldots\), während der Drehung unverändert. Ebenso bleiben es auch die rechtwinkligen Projectionen der Angriffspuncte auf die Drehungsaxe, als die Mittelpuncte der von den Angriffspuncten um die Axe beschriebenen Kreise; mithin ändern sich auch nicht die Projectionen der vom Anfangspuncte der Coordinaten bis zu den Angriffspuncten gezogenen \NFolio{MB3}{251}geraden Linien auf dieselbe Axe, und diese Projectionen sind gleich \(\varphi x+\chi y+\psi z\), \(\varphi x'+\chi y'+\psi z'\), \(\ldots\) In Folge der zuletzt erhaltenen Gleichung bleibt daher auch die Summe \(\sum(xX+yY+zZ)\) constant. Es ist aber diese Summe, wenn wir das Summenzeichen die Kräfte des ursprünglichen Systems allein umfassen lassen, gleich
\[\sum(xX+yY+zZ)-(x_1X_1+x_2X_2+y_1Y_1+y_2Y_2+z_1Z_1+z_2Z_2),\]
und sie erhält somit die Form einer Differenz. Die zwei diese constante Differenz bildenden Summen müssen daher gleichzeitig ihre grössten und kleinsten Werthe erreichen.

Nun hat die Summe
\[x_1X_1+x_2X_2+y_1Y_1+y_2Y_2+z_1Z_1+z_2Z_2\]
ihren grössten positiven Werth beim sicheren Gleichgewichte, und ihren grössten, dem positiven absolut gleichen, negativen Werth beim unsicheren Gleichgewichte zwischen \(P_1\) und \(P_2\) (\Go{or-1.1-s173}{§. 173}), folglich auch beim sicheren oder unsicheren Gleichgewichte zwischen den Kräften des Systems.

\emph{Mithin ist auch die Summe}
\[\sum(xX+yY+zZ)\]
\emph{beim sicheren Gleichgewichte zwischen den Kräften des Systems ein Maximum und beim unsicheren ein Minimum.}

\SecKey{1.1-s176}§. 176. Auf noch kürzere Weise kann man zu diesem Resultate gelangen, wenn man die in \Go{or-1.1-s174}{§. 174} erhaltene Formel für das Maximum oder Minimum beim Gleichgewichte eines in einer Ebene enthaltenen Systems zu Hülfe nimmt. Sind nämlich die auf die Puncte \((x, y, z)\), \((x', y', z')\), \(\ldots\) wirkenden Kräfte \((X, Y, Z)\), \((X', Y', Z')\), \(\ldots\) im Gleichgewichte, so sind es auch die Projectionen derselben auf die Ebene der \(x\), \(y\), d. i. die auf die Puncte \((x, y, 0)\), \(\ldots\) wirkenden Kräfte \((X, Y, 0)\), \(\ldots\) (\Go{or-1.1-s68}{§. 68}), und es ist, wenn man den Körper um eine auf dieser Ebene normale, d. i. mit der Axe der \(z\) parallele, Axe dreht, die Function \(\sum(xX+yY)\) ein Maximum beim sicheren und ein Minimum beim unsicheren Gleichgewichte der Kräfte \((X, Y, 0)\), \(\ldots\) folglich auch der Kräfte \((X, Y, Z)\), \(\ldots\) (\Go{or-1.1-s164}{§. 164}). Da ferner bei dieser Drehung die Coordinaten \(z\), \(\ldots\), mithin auch die Summe \(\sum zZ\), ungeändert bleiben, so ist unter denselben Bedingungen auch \(\sum(xX+yY+zZ)\) ein Maximum oder Minimum. Es ist aber diese Summe, wenn wir die Kräfte mit \(P\), \(P'\), \(\ldots\), ihre Angriffspuncte mit \(A\), \(A'\), \(\ldots\) und den Anfangspunct der Coordinaten mit \(O\) bezeichnen, gleich
\[\sum OA.P.\cos(OA^{\wedge}P),\]
und daher unabhängig von dem durch \(O\) gelegten Systeme der Coordinatenaxen, also ein Maximum oder Minimum, auch wenn der \NFolio{MB3}{252}Körper um eine andere, mit der Axe der \(z\) nicht parallele Axe gedreht wird.

\Sp{Zusatz}. Trifft ein von \(O\) auf die Richtung von \(P\) gefälltes Perpendikel dieselbe in \(M\) (vergl. \Go{or-fig-MB3_252.47}{Fig. 47}), so ist
\[MA=OA.\cos(OA^{\wedge}P),\]
und die vorige Summe wird gleich \(\sum MA.P\). Wird hierauf der Körper verrückt, und geht damit \(A\) nach \(A_1\) fort, und ist \(M_1\) der Fusspunct des von \(O\) auf die nunmehrige Richtung von \(P\) gefällten Perpendikels, so verwandelt sich die Summe in \(\sum M_1A_1.P\). Weil aber die Richtungen von \(P\) in der ersten und zweiten Lage des Körpers einander parallel sind, so ist \(OMM_1\) eine auf der Richtung von \(P\) normale Ebene. Die Summe, welche beim Gleichgewichte ein Grösstes oder ein Kleinstes ist, wird daher auch erhalten, wenn man durch einen unbeweglichen Punct \(O\) Ebenen legt, welche die Richtungen der Kräfte rechtwinklig schneiden, hierauf jede Kraft in den Theil ihrer Richtung vom Durchschnitte der letzteren mit der auf ihr normalen Ebene bis zum Angriffspuncte der Kraft multiplicirt und diese Producte addirt.

\Figs{\OneFig{MB3_252.47}{47}}
Weil die Richtungen der Kräfte sich parallel bleiben, so sind die durch \(O\) gelegten Ebenen ebenso, wie \(O\) selbst, unbeweglich. Man sieht aber leicht, dass man statt der in \(O\) sich gemeinschaftlich schneidenden Ebenen irgend andere unbewegliche, auf den Richtungen der Kräfte normale Ebenen setzen kann. Denn wird die Richtung von \(P\) von einer auf ihr normalen und nicht durch \(O\) gehenden Ebene in \(N\) geschnitten, so ist der Unterschied
\[MA.P-NA.P=MN.P,\]
also constant, weil es sowohl \(P\), als der gegenseitige Abstand \(MN\) der beiden unbeweglichen Ebenen ist. Mithin ist auch der Unterschied der Summen \(\sum MA.P\) und \(\sum NA.P\) constant, und daher die eine mit der anderen gleichzeitig ein Grösstes oder Kleinstes; also:

\emph{Halten sich mehrere auf einen frei beweglichen Körper wirkende Kräfte das Gleichgewicht, und denkt man sich die Richtung jeder Kraft von einer unbeweglichen Ebene normal geschnitten und multiplicirt jede Kraft in den Theil ihrer Richtung vom Durchschnitte der auf ihr normalen Ebene bis zu ihrem Angriffspuncte, so ist, wenn der Körper um eine beliebige Axe, sei es nach der einen, oder nach der anderen Seite, gedreht wird, die damit sich ändernde Summe jener} \NFolio{MB3}{253}\emph{Producte beim anfänglichen Gleichgewichte selbst ein Maximum oder ein Minimum, und zwar ersteres, wenn das Gleichgewicht in Bezug auf diese Drehung sicher, letzteres, wenn es unsicher ist.}

\ShortRule
\Head{\HeadMark{1.1-h1231}{Das Princip der virtuellen Geschwindigkeiten}Das Princip der virtuellen Geschwindigkeiten.}
\SecKey{1.1-s177}§. 177. Jede Verrückung eines Körpers kann in eine Axendrehung und in eine parallele Fortbewegung zerlegt werden. Sind nun die auf einen Körper wirkenden Kräfte im Gleichgewichte, und wird der Körper um eine Axe gedreht, so ist, wie eben gezeigt worden, die Summe \(\sum(xX+yY+zZ)\) für die Lage im Gleichgewichte selbst ein Maximum oder Minimum. Wird aber der Körper parallel mit sich fortbewegt, und nimmt alsdann der Punct, welcher anfangs mit dem Anfangspuncte der Coordinaten zusammenfiel, den Ort \((a, b, c)\) ein, so wird die gedachte Summe gleich
\[\sum[(x+a)X+(y+b)Y+(z+c)Z]=\sum(xX+yY+zZ),\]
wegen \(\sum X=0\), \(\sum Y=0\), \(\sum Z=0\) (\Go{or-1.1-s66}{§. 66}), und bleibt daher ungeändert. Deshalb und zufolge der bekannten Natur der Grössten und Kleinsten wird daher die Summe überhaupt sich nicht ändern, wenn der Körper aus der Lage des Gleichgewichtes um ein unendlich Weniges auf irgend eine Weise verrückt wird, d. h. es wird
\[\sum(Xdx+Ydy+Zdz)=0\]
sein, wofern nur die Differentiale \(dx\), \(dy\), \(dz\), \(dx'\), \(dy'\), \(dz'\), \(\ldots\) so genommen werden, dass die gegenseitigen Entfernungen der Puncte \((x, y, z)\), \((x', y', z')\), \(\ldots\) unverändert bleiben.

Es ist aber \(Xdx+Ydy+Zdz\) gleich dem Producte aus der Kraft \((X, Y, Z)\) in den auf ihre Richtung projicirten Weg, den ihr Angriffspunct \((x, y, z)\) bei der unendlich kleinen Verrückung des Körpers genommen hat; und wir können daher auch sagen:

\emph{Ist ein System von Kräften, welche auf einen frei beweglichen Körper wirken, im Gleichgewichte, und wird der Körper um ein unendlich Weniges verrückt, so ist die Summe der Producte aus jeder Kraft in den nach ihrer Richtung geschätzten Weg ihres Angriffspunctes jederzeit Null.}

Die bei einem sich bewegenden Körper in einem unendlich kleinen Zeittheile durchlaufenen Wege seiner Puncte sind den alsdann stattfindenden Geschwindigkeiten der Puncte proportional. Diese Wege, geschätzt nach den Richtungen der Kräfte, welche an \NFolio{MB3}{254}den die Wege beschreibenden Puncten angebracht sind, nennt man daher die \Sp{virtuellen Geschwindigkeiten} der Puncte; und der Satz, welcher aussagt, dass die Summe der in die virtuellen Geschwindigkeiten ihrer Angriffspuncte multiplicirten Kräfte beim Gleichgewichte Null ist, heisst hiernach \Sp{das Princip der virtuellen Geschwindigkeiten}.

\SecKey{1.1-s178}§. 178. Die Reihe der Schlüsse, durch welche wir uns nach und nach zu diesem Princip erhoben haben, ist ziemlich zusammengesetzt. Da nun gleichwohl die Einfachheit des Princips einen derselben angemessenen Beweis wünschenswerth macht, und es auch an sich interessant ist, zu sehen, wie das Princip in den einfachsten Fällen sich bestätigt, so will ich noch folgenden \emph{möglichst kurzen und auf den ersten Gründen der Statik beruhenden} Beweis desselben hinzufügen.

1) Seien \(P\) und \(P'\) (vergl. \Go{or-fig-MB3_254.48}{Fig. 48}) zwei sich das Gleichgewicht haltende Kräfte, \(A\) und \(A'\) ihre Angriffspuncte, welche durch eine unendlich kleine Verrückung nach \(B\) und \(B'\) kommen, so dass \(B\) dem \(A\) und \(B'\) dem \(A'\) unendlich nahe liegt, und \(BB'=AA'\) ist. Die Projectionen von \(B\) und \(B'\) auf \(AA'\) seien \(C\) und \(C'\), so ist wegen des unendlich kleinen Winkels von \(BB'\) mit \(AA'\),
\[CC'=BB'=AA',\]
folglich \(AC=A'C'\). Wegen des Gleichgewichtes sind aber die Kräfte \(P\) und \(P'\) einander gleich, und ihre Richtungen in der Linie \(AA'\) einander direct entgegengesetzt, also \(AC\) und \(A'C'\) die virtuellen Geschwindigkeiten ihrer Angriffspuncte. Nimmt man daher jede Kraft positiv, und die virtuellen Geschwindigkeiten positiv oder negativ, nachdem sie mit den ihnen zugehörigen Kräften einerlei oder entgegengesetzte Richtungen haben, so ist
\[P.AC+P'.A'C'=0,\]
und somit das Princip für den einfachsten Fall bewiesen.

\Figs{\OneFig{MB3_254.48}{48}}
2) Seien \(P\), \(P'\), \(P''\), \(\ldots\) (vergl. \Go{or-fig-MB3_255.49}{Fig. 49}) mehrere auf denselben Punct \(A\) eines Körpers wirkende und sich das Gleichgewicht haltende Kräfte. Durch eine Verrückung des Körpers komme \(A\) nach \(B\), und die Projectionen von \(B\) auf die anfänglichen Richtungen \NFolio{MB3}{255}der Kräfte seien \(C\), \(C'\), \(C''\), \(\ldots\), also \(AC\), \(AC'\), \(AC''\), \(\ldots\) die virtuellen Geschwindigkeiten von \(A\). Wegen des Gleichgewichtes ist nun die Summe der Projectionen der Kräfte auf die durch \(A\) und \(B\) zu legende Gerade gleich Null, wie ganz einfach aus dem Parallelepipedum der Kräfte fliesst (\Go{or-1.1-s67}{§. 67}, 2). Es ist daher
\[P\cos\varphi+P'\cos\varphi'+\ldots=0,\]
wenn \(\varphi\), \(\varphi'\), \(\ldots\) die von \(P\), \(P'\), \(\ldots\) mit \(AB\) gebildeten Winkel bezeichnen. Zugleich ist aber
\[\cos\varphi=\frac{AC}{AB},\quad\cos\varphi'=\frac{AC'}{AB},\quad\ldots;\]
folglich auch hier:
\[P.AC+P'.AC'+P''.AC''+\ldots=0.\]

\Figs{\OneFig{MB3_255.49}{49}}
3) Treffen sich die Richtungen der sich das Gleichgewicht haltenden Kräfte \(P\), \(P'\), \(\ldots\) in einem Puncte \(A\), wirken sie aber nicht unmittelbar auf diesen Punct, sondern auf beliebige andere Puncte ihrer Richtungen, so bringe man in \(A\) die resp. den Kräften \(P\), \(P'\), \(\ldots\) gleichen und direct entgegengesetzten Kräfte \(Q\), \(Q'\), \(\ldots\) an, so dass \(Q\) mit \(P\), \(Q'\) mit \(P'\), \(\ldots\) und \(Q\), \(Q'\), \(\ldots\) untereinander, eben so wie \(P\), \(P'\), \(\ldots\) untereinander, im Gleichgewichte sind. Verrücken wir nun den Körper um ein unendlich Weniges und bezeichnen dabei die virtuelle Geschwindigkeit des Angriffspunctes einer Kraft mit dem Buchstaben aus dem kleinen Alphabete, welcher dem grossen Buchstaben entspricht, womit die Kraft ausgedrückt ist, so haben wir nach 1):
\[Pp+Qq=0,\quad P'p'+Q'q'=0,\quad\ldots\]
und nach 2):
\[Qq+Q'q'+Q''q''+\ldots=0,\]
folglich wiederum:
\[Pp+P'p'+P''p''+\ldots=0.\]

4) Aus letzterer Gleichung folgt:
\[P'p'+P''p''+\ldots=-Pp,\]
d. h.: Bei mehreren nach einem Puncte gerichteten und sich nicht das Gleichgewicht haltenden Kräften ist die Summe der in die virtuellen Geschwindigkeiten ihrer Angriffspuncte multiplicirten Kräfte \NFolio{MB3}{256}gleich dem Producte aus der Resultante in die virtuelle Geschwindigkeit ihres Angriffspunctes.

5) Bei drei Kräften, welche im Gleichgewichte und einander nicht parallel sind, muss nach 3) das Princip der virtuellen Geschwindigkeiten immer Gültigkeit haben, weil dann die Richtungen der Kräfte sich immer in einem Puncte begegnen.

6) Sind drei sich das Gleichgewicht haltende Kräfte \(P\), \(Q\), \(R\) einander parallel, so zerlege man die eine derselben, \(P\), in der Ebene, worin sie alle drei enthalten sein müssen, in zwei andere \(S\) und \(T\), welche nicht mit einander, folglich auch nicht mit \(P\), \(Q\), \(R\), parallel sind. Von \(Q\) und \(S\) sei die Resultante \(U\), und von \(R\) und \(T\) sei die Resultante \(V\), so halten sich \(U\) und \(V\) das Gleichgewicht, und es ist nach 4) und 5) mit Anwendung der in 3) gewählten Bezeichnungsart:
\[Pp=Ss+Tt,\quad Qq+Ss=Uu,\quad Rr+Tt=Vv\]
und nach 1)
\[Uu+Vv=0,\]
mithin, wenn man diese vier Gleichungen addirt:
\[Pp+Qq+Rr=0;\]
das Princip ist folglich auch in diesem Falle gültig.

7) Betrachten wir jetzt ganz allgemein ein System von Kräften \(P\), \(P'\), \(P''\) \(\ldots\), die, auf beliebige Puncte \(A\), \(A'\), \(A''\), \(\ldots\) eines frei beweglichen Körpers wirkend, im Gleichgewichte sind. Seien \(F\), \(G\), \(H\) irgend drei andere Puncte des Körpers, welche nicht in einer Geraden liegen. Vermittelst des Parallelepipedums der Kräfte zerlege man die Kraft \(P\) nach den Richtungen \(AF\), \(AG\), \(AH\) in drei andere \(Q\), \(R\), \(S\); eben so die Kraft \(P'\) nach den Richtungen \(A'F\), \(A'G\), \(A'H\) in die Kräfte \(Q'\), \(R'\), \(S'\); die Kraft \(P''\) nach \(A''F\), \(A''G\), \(A''H\) in die Kräfte \(Q''\), \(R''\), \(S''\); u. s. w. Man setze hierauf die nach \(F\) gerichteten Kräfte \(Q\), \(Q'\), \(Q''\), \(\ldots\) zu einer einzigen \(Q_1\) zusammen; auf gleiche Art bestimme man von den nach \(G\) gerichteten Kräften \(R\), \(R'\), \(\ldots\) die \emph{R}esultante \(R_1\), und von den nach \(H\) gerichteten \(S\), \(S'\), \(\ldots\) die Resultante \(S_1\). Hiermit ist das ganze System auf die drei Kräfte \(Q_1\), \(R_1\), \(S_1\) reducirt, welche sich daher ebenfalls das Gleichgewicht halten müssen. Wird nun der Körper um ein unendlich Weniges verrückt, so haben wir nach 4) die Gleichungen:
\[\begin{gathered} Pp=Qq+Rr+Ss,\quad P'p'=Q'q'+R'r'+S's',\quad\text{etc.} \\ Qq+Q'q'+\ldots=Q_1q_1, \\ Rr+R'r'+\ldots=R_1r_1, \\ Ss+S's'+\ldots=S_1s_1, \end{gathered}\] \NFolio{MB3}{257}und nach 5) oder 6), nachdem die Kräfte \(Q_1\), \(R_1\), \(S_1\) sich in einem Puncte treffen oder einander parallel sind:
\[Q_1q_1+R_1r_1+S_1s_1=0.\]

Die Addition aller dieser Gleichungen aber gibt:
\[Pp+P'p'+P''p''+\ldots=0,\]
wie zu erweisen war.

\SecKey{1.1-s179}§. 179. Der in \Go{or-1.1-s178}{§. 178} bewiesene Satz lässt sich auch umkehren, also:

\emph{Wenn jederzeit, wie auch der Körper um ein unendlich Weniges verrückt werden mag, die Summe der in die virtuellen Geschwindigkeiten multiplicirten Kräfte \(Pp+P'p'+\ldots\) Null ist, so halten sich die Kräfte \(P\), \(P'\), \(\ldots\) das Gleichgewicht.}

Denn wären sie nicht im Gleichgewichte, so müssten sie durch Hinzufügung einer Kraft \(R\), oder im allgemeineren Falle durch Hinzufügung zweier nicht zu einer Kraft vereinbaren Kräfte \(S\) und \(T\), ins Gleichgewicht gebracht werden können. Vermöge des \Go{or-1.1-s178}{§. 178} müsste daher sein:
\[Rr+Pp+P'p'+\ldots=0,\]
oder
\[Ss+Tt+Pp+P'p'+\ldots=0,\]
also entweder \(Rr=0\), oder \(Ss+Tt=0\), weil jetzt
\[Pp+P'p'+\ldots=0\]
sein soll.

Es ist aber nicht bei jeder Verrückung des Körpers \(r=0\) und daher \(Rr=0\), sondern nur dann, wenn der Angriffspunct von \(R\) entweder in Ruhe bleibt, oder sein Weg auf der Richtung von \(R\) rechtwinklig ist.

Eben so wenig kann bei den zwei einander nicht das Gleichgewicht haltenden und nicht auf eine Kraft reducirbaren Kräften \(S\) und \(T\) jederzeit
\[Ss+Tt=0\]
sein. Denn heissen \(S_0\) und \(T_0\) die Angriffspuncte von \(S\) und \(T\), und wird der Körper um eine durch \(S_0\) gehende Axe gedreht, so ist \(s=0\). Alsdann ist der Weg von \(T_0\) nur in dem Falle Null, wenn die Axe zugleich durch \(T_0\) geht, und nur in dem Falle auf \(T\) perpendiculär, wenn sie zugleich mit \(T\) in einer Ebene liegt. Bei der Drehung um jede andere durch \(S_0\) gehende Axe macht der Weg von \(T_0\) mit \(T\) einen schiefen Winkel, und es ist daher nicht \(t=0\), also auch nicht
\[Ss+Tt=0.\] \NFolio{MB3}{258}Wird durch \(S_0\) und \(T\) keine Ebene bestimmt, liegt also \(S_0\) in \(T\), so lassen sich \(S\) und \(T\) auf eine einzige Kraft reduciren, was gegen die Voraussetzung streitet.

Da also weder \(Rr\) noch \(Ss+Tt\) stets gleich Null sein können, wie doch, wenn zwischen \(P\), \(P'\), \(\ldots\) kein Gleichgewicht bestände, erforderlich wäre, so müssen \(P\), \(P'\), \(\ldots\) im Gleichgewichte sein.

\SecKey{1.1-s180}§. 180. Auch bei jedem Systeme \Sp{mehrerer} auf irgend eine Art \Sp{mit einander verbundener Körper}, auf welche Kräfte wirken, lässt sich, wie wir späterhin sehen werden, darthun, dass, wenn die Kräfte sich das Gleichgewicht halten, bei jeder möglichen Verrückung des Systems die Summe der Kräfte, multiplicirt in die virtuellen Geschwindigkeiten ihrer Angriffspuncte, Null ist, und dass umgekehrt, wenn diese Summe bei jeder Verrückung, welche die Verbindung der Körper zulässt, sich Null findet, Gleichgewicht herrscht. Das Princip der virtuellen Geschwindigkeiten in seiner umgekehrten Form schliesst daher die Bedingungen des Gleichgewichtes für jeden möglichen Fall in sich, und es müssen sich durch dasselbe ohne weitere Zuhülfenahme von Sätzen der Statik alle Aufgaben dieser Wissenschaft in Rechnung setzen und lösen lassen.

\Sp{Johann Bernoulli} scheint der erste gewesen zu sein, welcher das in Rede stehende Princip in seiner grossen Allgemeinheit aufgefasst und seinen Nutzen für die Statik erkannt hat. Wie aber dasselbe zur Lösung statischer Aufgaben wirklich angewendet werden kann, und wie sich aus ihm analytische Formeln herleiten lassen, welche die Lösungen aller das Gleichgewicht betreffenden Probleme in sich fassen, dies hat zuerst \Sp{Lagrange} gezeigt\Fn{Lagrange, Mécanique analytique, Section I.}. Sein Verfahren besteht dem Wesentlichen nach in Folgendem:

Bei jeder Aufgabe der Statik sind gewisse Bedingungen gegeben, denen die Angriffspuncte der Kräfte bei jeder möglichen Verrückung der Körper, auf welche die Kräfte wirken, unterworfen sind. Diese Bedingungen lassen sich immer durch eine gewisse Anzahl von Gleichungen zwischen den Coordinaten der Angriffspuncte ausdrücken. Man differentiire diese Gleichungen, wenn sie anders nicht schon ihrer Natur nach Differentialgleichungen sind, und eliminire damit aus der das Princip ausdrückenden Gleichung
\[\sum(Xdx+Ydy+Zdz)=0\]
so viele Differentiale, als möglich, und verwandele auf diese Weise \NFolio{MB3}{259}die Gleichung in eine andere, welche bloss von einander unabhängige Differentiale enthält. Setzt man alsdann, wie gehörig, den Coëfficienten jedes dieser Differentiale für sich gleich Null, so hat man eben dadurch die zum Gleichgewichte nöthigen Bedingungen gefunden.

\SecKey{1.1-s181}§. 181. Zur Erläuterung dieser Methode wollen wir damit die schon aus \Go{or-1.1-s66}{§. 66} bekannten Bedingungen des Gleichgewichtes für einen \Sp{einzigen frei beweglichen Körper} herzuleiten suchen.

Ausser dem rechtwinkligen Coordinatensysteme, dessen Axen eine unveränderliche Lage im Raume haben, und rücksichtlich dessen die Kräfte und ihre Angriffspuncte durch \((X, Y, Z)\), \((X', Y', Z')\), \(\ldots\) und \((x, y, z)\), \((x', y', z')\), \(\ldots\) bezeichnet werden, beziehe man jeden Angriffspunct noch auf ein zweites Coordinatensystem, dessen sich gleichfalls unter rechten Winkeln schneidende Axen mit dem Körper fest verbunden sind. Rücksichtlich dieses zweiten Systems seien die Angriffspuncte: \((x_1, y_1, z_1)\), \((x_1', y_1', z_1')\), \(\ldots\) Sei ferner \((a, b, c)\) der Anfangspunct des zweiten Systems in Bezug auf das erste und \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\ldots\), wie in \Go{or-1.1-s127}{§. 127}, die Cosinus der Winkel, welche die Axen des einen Systems mit denen des anderen machen, so ist:
\[\begin{aligned} x&=a+x_1\alpha+y_1\alpha'+z_1\alpha'', \\ y&=b+x_1\beta+y_1\beta'+z_1\beta'', \\ z&=c+x_1\gamma+y_1\gamma'+z_1\gamma'', \end{aligned}\]
und analog für die übrigen Angriffspuncte. Hierin sind, der Natur des festen Körpers gemäss, \(x_1\), \(y_1\), \(z_1\) constant; dagegen sind \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\ldots\), \(\gamma''\) und damit \(x\), \(y\), \(z\) bei der Bewegung des Körpers veränderlich. Differentiirt man daher diese Gleichungen, so kommt:
\[\left\{\begin{aligned} dx&=da+x_1d\alpha+y_1d\alpha'+z_1d\alpha'', \\ dy&=db+x_1d\beta+y_1d\beta'+z_1d\beta'', \\ dz&=dc+x_1d\gamma+y_1d\gamma'+z_1d\gamma''; \end{aligned}\right. \tag{a}\]
und somit lassen sich die virtuellen Geschwindigkeiten der Angriffspuncte, wie viel ihrer auch sein mögen, durch die zwölf Differentiale \(da\), \(db\), \(dc\), \(d\alpha\), \(\ldots\), \(d\gamma''\) ausdrücken.

Es sind aber vermöge der Gleichungen (\emph{A}), oder (\emph{B}), und (\emph{C}) in \Go{or-1.1-s127}{§. 127} von den neun Cosinus \(\alpha\), \(\ldots\), \(\gamma''\), und mithin auch von ihren Differentialen, nur drei von einander unabhängig. Um dieses zu berücksichtigen und um zugleich die deshalb nöthige Rechnung möglichst zu vereinfachen, wollen wir die Axen der \(x_1\), \(y_1\), \(z_1\) mit denen der \(x\), \(y\), \(z\) anfänglich zusammenfallen lassen und daher die anfänglichen Werthe von \(a\), \(b\), \(c\), \(\alpha'\), \(\alpha''\), \(\beta''\), \(\beta\), \(\gamma\), \(\gamma'\) gleich Null und \NFolio{MB3}{260}von \(\alpha\), \(\beta'\), \(\gamma''\) gleich \(1\) setzen. Differentiiren wir nun die Gleichungen (\emph{A}) und (\emph{C}) und setzen alsdann für \(\alpha\), \(\ldots\), \(\gamma''\) die bemerkten Werthe, so findet sich:
\[\begin{aligned} d\beta''+d\gamma'&=0, & d\gamma+d\alpha''&=0, & d\alpha'+d\beta&=0, \\ d\alpha&=0, & d\beta'&=0, & d\gamma''&=0, \end{aligned}\]
und es kommt, wenn wir damit \(d\beta''\), \(d\gamma\), \(d\alpha'\), \(d\alpha\), \(d\beta'\), \(d\gamma''\) aus (\emph{a}) eliminiren und mehrerer Symmetrie willen \(dp\), \(dq\), \(dr\) für \(d\gamma'\), \(d\alpha''\), \(d\beta\) schreiben:
\[\left\{\begin{aligned} dx&=da-ydr+zdq, \\ dy&=db-zdp+xdr, \\ dz&=dc-xdq+ydp, \end{aligned}\right. \tag{b}\]
wo noch \(x\), \(y\), \(z\) für \(x_1\), \(y_1\), \(z_1\) gesetzt sind, da unter der gemachten Annahme anfänglich \(x_1=x\), \(y_1=y\), \(z_1=z\) ist.

Mit diesen Werthen für \(dx\), \(dy\), \(dz\) wird nun:
\[\begin{gathered} Xdx+Ydy+Zdz=Xda+Ydb+Zdc \\ +(yZ-zY)dp+(zX-xZ)dq+(xY-yX)dr. \end{gathered} \tag{c}\]

Bilden wir eine ähnliche Gleichung für jede andere Kraft des Systems und summiren dann alle diese Gleichungen, so kommt, weil nach dem Princip der virtuellen Geschwindigkeiten beim Gleichgewichte
\[\sum(Xdx+Ydy+Zdz)=0\]
ist, und weil \(da\), \(db\), \(dc\), \(dq\), \(dp\), \(dr\) nicht von einander und bloss von der willkürlichen Bewegung des Körpers abhängen, mithin für alle Kräfte einerlei Werth haben:
\[\begin{gathered} \sum X=0,\quad\sum Y=0,\quad\sum Z=0, \\ \sum(yZ-zY)=0,\quad\sum(zX-xZ)=0,\quad\sum(xY-yX)=0, \end{gathered}\]
welches die gesuchten Bedingungen für das Gleichgewicht sind.

\SecKey{1.1-s182}§. 182. Zu der beim Gleichgewichte stattfindenden Gleichung zwischen den virtuellen Geschwindigkeiten
\[\sum(Xdx+Ydy+Zdz)=0\]
gelangten wir in \Go{or-1.1-s177}{§. 177} durch die Betrachtung, dass die Function \(S=\sum(Xx+Yy+Zz)\) beim Gleichgewichte ein Maximum oder Minimum sein müsse. Da wir uns hierauf (\Go{or-1.1-s178}{§§. 178}, \Go{or-1.1-s179}{179}) von der Richtigkeit dieser Gleichung noch auf andere Weise überzeugt haben, so können wir aus ihr nach der Theorie der Grössten und Kleinsten jetzt umgekehrt schliessen, dass die Function \(S\) beim Gleichgewichte ihren grössten\Sic{54} Werth erreicht, und zwar ersteren, wenn das zweite Differential der Function negativ, letzteren, wenn es positiv ist. \NFolio{MB3}{261}Es gibt aber die Differentiation der Gleichung (\emph{c}) für dies zweite Differential:
\[\begin{aligned} d^{2}S&=Xd^{2}x+Yd^{2}y+Zd^{2}z=Xd^{2}a+Yd^{2}b+Zd^{2}c \\ &+(yZ-zY)d^{2}p+(zX-xZ)d^{2}q+(xY-yX)d^{2}r \\ &+(Zdy-Ydz)dp+(Xdz-Zdx)dq+(Ydx-Xdy)dr. \end{aligned}\]

Setzen wir hierin für \(dx\), \(dy\), \(dz\) ihre Werthe aus (\emph{b}), summiren dann, erwägen, dass beim Gleichgewichte \(\sum X\), \(\ldots\) und \(\sum(yZ-zY)\), \(\ldots\) Null sind, und gebrauchen endlich die in \Go{or-1.1-s127}{§. 127} für \(\sum yZ=\sum zY\), \(\ldots\) und für \(\sum(yY+zZ)\), \(\ldots\) eingeführten Bezeichnungen \(F\), \(G\), \(H\) und \(f\), \(g\), \(h\), so ergibt sich:
\[\begin{gathered} d^{2}S=-fdp^{2}-gdq^{2}-hdr^{2} \\ +2Fdqdr+2Gdrdp+2Hdpdq. \end{gathered} \tag{d}\]

Nun ist nach den Gleichungen (\emph{b}) für alle Puncte der durch den Anfangspunct der Coordinaten gehenden Geraden, welcher die Gleichungen
\[\frac{dp}{x}=\frac{dq}{y}=\frac{dr}{z}\]
zukommen, und welche wir \(l\) nennen wollen, \(dx=da\), \(dy=db\), \(dz=dc\). Alle Puncte dieser Geraden \(l\) bewegen sich daher bei der Verrückung des Körpers um gleiche Theile nach parallelen Richtungen fort, so dass, wenn man den ganzen Körper an dieser parallelen Bewegung der \(l\) theilnehmen lässt, er dann nur noch um einen gewissen Winkel um \(l\) gedreht werden muss, um aus seiner anfänglichen in die neue durch \(da\), \(db\), \(dc\), \(dp\), \(dq\), \(dr\) bestimmte Lage zu gelangen (vergl. \Go{or-1.1-s130}{§. 130}).

Setzen wir nun
\[dp=\varphi.ds,\quad dq=\chi.ds,\quad dr=\psi.ds,\]
und
\[ds^{2}=dp^{2}+dq^{2}+dr^{2},\]
also
\[\varphi^{2}+\chi^{2}+\psi^{2}=1,\]
so sind, den Gleichungen für \(l\) zufolge, \(\varphi\), \(\chi\), \(\psi\) die Cosinus der Winkel der Drehungsaxe \(l\) mit den Axen der \(x\), \(y\), \(z\), haben also dieselbe Bedeutung, wie oben (\Go{or-1.1-s128}{§. 128}).

\emph{Es ist also vermöge der Gleichung (d), nachdem wir darin für \(dp\), \(dq\), \(dr\) ihre jetzigen Werthe substituirt haben, die Summe \(S\) ein Maximum oder ein Minimum, je nachdem die Function}
\[f\varphi^{2}+g\chi^{2}+h\psi^{2}-2F\chi\psi-2G\psi\varphi-2H\varphi\chi\]
\emph{positiv oder negativ ist;} --- übereinstimmend mit den bereits im Vorigen erhaltenen Resultaten, dass, je nachdem diese Function einen \NFolio{MB3}{262}positiven oder negativen Werth hat, das Gleichgewicht sicher oder unsicher ist, und dass beim sicheren Gleichgewichte die Summe \(S\) ein Grösstes, beim unsicheren ein Kleinstes ist.

\SecKey{1.1-s183}§. 183. \Sp{Zusätze}. \emph{a}) Wird der Körper nur gedreht, und dieses um die durch den Anfangspunct \(O\) der Coordinaten gehende Axe \(l\), nicht aber zugleich parallel mit sich fortgerückt, so sind \(da\), \(db\), \(dc\) gleich Null, und die Gleichungen (\emph{b}) werden
\[dx=zdq-ydr,\quad dy=xdr-zdp,\quad dz=ydp-xdq. \tag{b*}\]

Addirt man die Quadrate derselben, nachdem man in ihnen wie vorhin, \(\varphi.ds\), \(\ldots\) für \(dp\), \(\ldots\) gesetzt hat, so ergibt sich:
\[\begin{aligned} dx^{2}+dy^{2}+dz^{2}&=(x^{2}+y^{2}+z^{2})ds^{2}-(x\varphi+y\chi+z\psi)^{2}ds^{2} \\ &=r^{2}ds^{2}-(rds.\cos r^{\wedge}l)^{2} \\ &=(rds.\sin r^{\wedge}l)^{2}, \end{aligned}\]
wenn man noch die von \(O\) bis zum Puncte \((x, y, z)\) geführte Gerade \(r\) nennt. Es ist aber \(r.\sin r^{\wedge}l\) das von \((x, y, z)\) auf die durch \(O\) gehende Axe \(l\) gefällte Perpendikel, und \(\sqrt{dx^{2}+dy^{2}+dz^{2}}\) der von \((x, y, z)\) bei der Drehung beschriebene Weg. Da nun dieser Weg der Natur der Sache nach auf jenem Perpendikel und der Drehungsaxe normal ist, so ist
\[ds=\sqrt{dx^{2}+dy^{2}+dz^{2}}:r.\sin r^{\wedge}l\]
gleich dem unendlich kleinen Winkel selbst, um welchen der Körper gedreht worden.

\emph{b}) Fällt die Axe der Drehung mit der Axe der \(x\) zusammen, so werden \(\varphi=1\), \(\chi=0\), \(\psi=0\), folglich \(dp=ds\) gleich dem Drehungswinkel, und \(dq\), \(dr\) gleich Null. Wenn daher der Körper um die Axe der \(x\) um einen Winkel gleich \(dp\) gedreht wird, so sind nach (\emph{b}*) die nach den Coordinatenaxen geschätzten Verrückungen des Punctes \((x, y, z)\):
\[dx=0,\quad dy=-zdp,\quad dz=ydp.\]

Auf gleiche Weise finden sich diese Verrückungen bei einer Drehung um die Axe der \(y\) um einen Winkel gleich \(dq\):
\[dx=zdq,\quad dy=0,\quad dz=-xdq,\]
und eben so bei einer Drehung um die Axe der \(z\) um einen Winkel gleich \(dr\):
\[dx=-ydr,\quad dy=xdr,\quad dz=0.\]

Wird folglich der Körper nach und nach um die Axen der \(x\), \(y\), \(z\) resp. um die Winkel \(dp\), \(dq\), \(dr\) gedreht, so sind nach den Principien der Differentialrechnung die dadurch bewirkten Verrückungen \NFolio{MB3}{263}des Punctes \((x, y, z)\) die Summen der eben gefundenen, d. i.
\[dx=zdq-ydr,\quad dy=xdr-zdp,\quad dz=ydp-xdq,\]
also dieselben, wie in (\emph{b}*), d. h. die drei Drehungen \(dp\), \(dq\), \(dr\) um die Axen der \(x\), \(y\), \(z\) sind gleichwirkend mit einer einzigen Drehung
\[ds=\sqrt{dp^{2}+dq^{2}+dr^{2}}\]
um eine durch \(O\) gehende Axe \(l\), welche mit jenen Axen Winkel macht, deren Cosinus sich wie \(dp\), \(dq\), \(dr\) verhalten.

\emph{Unendlich kleine Drehungen um drei sich unter rechten Winkeln in einem Puncte schneidende Axen lassen sich daher ganz auf dieselbe Weise, wie Kräfte, zu einer einzigen Drehung zusammensetzen, indem man nämlich den Axen und Winkeln der Drehungen die Richtungen und Intensitäten der Kräfte entsprechen lässt.}

\emph{c}) Diese merkwürdige Analogie zwischen Drehungen und Kräften dehnt sich aber noch viel weiter aus. Denn so wie Kräfte, deren Richtungen in eine und dieselbe Gerade fallen, gleiche Wirkung mit einer einzigen nach derselben Geraden gerichteten Kraft haben, welche der algebraischen Summe der Kräfte gleich ist, oder sich das Gleichgewicht halten, wenn ihre Summe Null ist, so sind auch Drehungen um eine und dieselbe Axe gleichwirkend mit einer ihrer Summe gleichen Drehung um die nämliche Axe, oder sie lassen den Körper unverrückt, wenn ihre Summe Null ist. Da nun mit Hülfe des rechtwinkligen Parallelepipedums der Kräfte und des Satzes von Kräften, deren Richtungen in dieselbe Gerade fallen, sich alle Zusammensetzungen und Zerlegungen von Kräften, die auf einen und denselben Punct gerichtet sind, ausführen lassen, und da durch passende Verbindung dieser Operationen jedes System von Kräften überhaupt, wenn es nicht im Gleichgewichte ist, auf die geringste Anzahl von Kräften reducirt werden kann, so müssen sich auf dieselbe Weise, wie Kräfte, auch Drehungen um beliebig gerichtete Axen auf eine oder höchstens zwei Drehungen reduciren lassen und unter denselben Bedingungen keine Verrückung hervorbringen, unter welchen Kräfte mit einander im Gleichgewichte sind, d. h.:

\emph{Unendlich kleine Drehungen heben sich stets gegen einander auf, wenn ihnen proportionale und nach ihren Axen gerichtete Kräfte sich das Gleichgewicht halten, und umgekehrt.}

\emph{d}) Die gegenseitige Beziehung zwischen Kräften und rein geometrischen Drehungen offenbart sich noch auf eine sehr bemerkenswerthe Art bei Paaren von Kräften und Drehungen. Ein Kräftepaar strebt den Körper, auf den es wirkt, um eine auf der Ebene der Kräfte normale Axe zu drehen, und die Grösse dieses Strebens wird \NFolio{MB3}{264}durch das Moment des Paares, d. h. durch das Product aus der einen Kraft in ihre Entfernung von der anderen, gemessen, da Paare in einer Ebene von gleichen Momenten auch gleiche Wirkungen haben. Dagegen wird der Körper durch zwei einander gleiche und entgegengesetzte Drehungen um zwei parallele Axen parallel mit einer Normallinie auf der Ebene der Axen fortgerückt, und dieses um eine Grösse, die dem Product aus dem Drehungswinkel in den gegenseitigen Abstand der beiden Axen gleich ist. Es leuchtet hieraus von selbst ein, dass das Axenpaar der Drehungen ebenso, wie das Kräftepaar, ohne Aenderung seiner Wirkung beliebig in seiner Ebene und in jeder damit parallelen Ebene verlegt werden kann, und dass eben so wenig, wie ein Kräftepaar sich auf eine einzige Kraft reduciren lässt, auch ein Paar von Drehungen mit einer einzigen Drehung gleiche Wirkung hat.

\emph{e}) Das Moment einer Kraft in Bezug auf eine Axe des Körpers kann als die Grösse des Strebens betrachtet werden, mit welchem die Kraft den Körper um die Axe, falls diese unbeweglich gemacht wird, zu drehen sucht. Denn, wie schon aus dem Früheren leicht erhellt und späterhin besonders bewiesen werden wird, sind an einem Körper, der eine unbewegliche Axe hat, zwei Kräfte gleichwirkend, wenn sie in Bezug auf die Axe einander gleiche Momente haben. Zufolge der eben bemerkten Reciprocität zwischen drehender und fortrückender Bewewegung\Sic{55} wird daher umgekehrt durch eine unendlich kleine Drehung des Körpers um eine Axe ein gleichförmiges Fortrücken desselben in Bezug auf eine andere Gerade erzeugt werden, und die Grösse dieses Fortrückens wird auf ganz ähnliche Art, wie das Moment einer Kraft, von der Lage der Geraden gegen die Drehungsaxe und von der Grösse der Drehung abhängig sein.

In der That folgt dies auch unmittelbar aus jeder der Gleichungen (\emph{b}*). Denn so ist z. B. \(dz\), oder die nach der Axe der \(z\) geschätzte Verrückung des Punctes \((x, y, z)\), gleich \(ydp-xdq\), also unabhängig von \(z\), d. h. jeder Punct der die Ebene der \(x\), \(y\) im Puncte \((x, y)\) normal treffenden Geraden rückt längs derselben um gleichviel fort, wenn der Körper um die Axe \(l\) um \(ds\) gedreht wird. Die Fortrückung selbst aber ist, wenn für \(dp\) und \(dq\) ihre Werthe aus \Go{or-1.1-s182}{§. 182} substituirt werden, gleich \((y\varphi-x\chi)ds\), und auf gleiche Weise findet sich (\Go{or-1.1-s65}{§. 65}) in Bezug auf dieselbe Gerade das Moment einer Kraft \(P\), welche die Axe \(l\) zur Richtung hat, also durch den Anfangspunct \(O\) geht und mit den Axen der \(x\), \(y\), \(z\) Winkel macht, deren Cosinus gleich \(\varphi\), \(\chi\), \(\psi\) sind, gleich \((y\varphi-x\chi)P\). Die längs einer Geraden geschätzte Fortrückung ihrer Puncte, wenn der Körper um einen unendlich kleinen Winkel gedreht wird, ist daher \NFolio{MB3}{265}nichts anderes, als das auf diese Gerade bezogene Moment der Drehung, also das Product aus der Drehung in den kürzesten Abstand ihrer Axe von der Geraden und in den Sinus des Winkels, den beide Linien mit einander machen (\Go{or-1.1-s59}{§. 59}, Zus.).

Eine weitere Ausführung dieses Gegenstandes gestattet der Raum nicht, und ich bemerke nur noch, dass zu Folge des jetzt Erörterten Alles, was bis zum Ende des sechsten Kapitels von Kräften und den Momenten derselben gelehrt worden ist, auch vollkommene Anwendung auf unendlich kleine Drehungen und deren Momente erleidet.

\ShortRule
\Head{\HeadMark{1.1-h1279}{Das Princip der kleinsten Quadrate}Das Princip der kleinsten Quadrate.}
\SecKey{1.1-s184}§. 184. Ausser der Function \(\sum(Xx+Yy+Zz)\), die beim Gleichgewichte ein Maximum oder ein Minimum wird, gibt es noch eine andere Function, welche dieselbe Eigenschaft besitzt, und die sich ebenfalls aus der Gleichung zwischen den virtuellen Geschwindigkeiten durch Integration herleiten lässt. Zu dem Ende wollen wir uns jede Kraft, wie im Früheren, ihrer Richtung und Grösse nach durch eine von ihrem Angriffspuncte ausgehende gerade Linie ausgedrückt vorstellen. Für die Kraft \((X, Y, Z)\) ist daher \((x, y, z)\) der Anfangspunct dieser Linie; der Endpunct sei \((\xi, \eta, \zeta)\), also \(\xi-x\), \(\eta-y\), \(\zeta-z\) proportional mit \(X\), \(Y\), \(Z\). Nach dem Princip der virtuellen Geschwindigkeiten muss daher beim Gleichgewichte sein:
\[\sum[(\xi-x)dx+(\eta-y)dy+(\zeta-z)dz]=0.\]

Von der linken Seite dieser Gleichung ist aber, sobald wir die Coordinaten \(\xi\), \(\eta\), \(\zeta\) der Endpuncte der Kräfte constant nehmen und die Gleichung noch mit \(-2\) multipliciren, das Integral:
\[\sum[(\xi-x)^{2}+(\eta-y)^{2}+(\zeta-z)^{2}]=M.\]
Dieser Ausdruck muss daher beim Gleichgewichte gleichfalls ein Maximum oder Minimum sein.

\emph{Sind demnach auf einen frei beweglichen Körper wirkende Kräfte im Gleichgewichte, und werden sie ihrer Richtung und Intensität nach durch gerade von ihren Angriffspuncten \(A\), \(A'\), \(\ldots\) aus gezogene Linien \(AF\), \(A'F'\), \(\ldots\) dargestellt, so ist, wenn man bei Verrückung des Körpers die Puncte \(F\), \(F'\), \(\ldots\) unbeweglich annimmt, die Summe der Quadrate \(AF^{2}+A'F'^{2}+\ldots\) bei der Lage des Körpers im Gleichgewichte ein Maximum oder Minimum.}

Da das Princip der virtuellen Geschwindigkeiten nach \Go{or-1.1-s179}{§. 179} \NFolio{MB3}{266}umgekehrt werden kann, so muss dieses auch mit dem voranstehenden Satze geschehen können, und wir erhalten damit folgenden neuen Satz:

\emph{Hat man ein bewegliches System in unveränderlichen Entfernungen von einander liegender Puncte \(A\), \(A'\), \(\ldots\) und ein unbewegliches System von eben so vielen Puncten \(F\), \(F'\), \(\ldots\), und bringt man das erstere System gegen das letztere in eine solche Lage, dass die Summe der Quadrate \(AF^{2}+A'F'^{2}+\ldots\) rücksichtlich je zweier einander entgegengesetzter Verrückungen ein Maximum oder ein Minimum ist, so halten sich in dieser Lage in \(A\), \(A'\), \(\ldots\) nach den Richtungen \(AF\), \(A'F'\), \(\ldots\) angebrachte und denselben Linien \(AF\), \(A'F'\), \(\ldots\) ihrer Intensität nach proportionale Kräfte das Gleichgewicht.}

\SecKey{1.1-s185}§. 185. Ob bei einem gegebenen Systeme im Gleichgewichte befindlicher Kräfte, nachdem diese durch Linien ausgedrückt worden sind, die Summe \(M\) der Quadrate dieser Linien in Bezug auf eine gegebene Verrückung ein Maximum oder Minimum sei, ist aus dem zweiten Differentiale von \(M\) zu beurtheilen. Dieses findet sich
\[d^{2}M=2\sum(dx^{2}+dy^{2}+dz^{2})-2\sum(Xd^{2}x+Yd^{2}y+Zd^{2}z),\]
nachdem zuletzt für \(\xi-x\), \(\eta-y\), \(\zeta-z\) wieder \(X\), \(Y\), \(Z\) gesetzt worden.

Es folgt hieraus zunächst, dass wenn der Körper, auf welchen die Kräfte wirken, nicht gedreht, sondern nur parallel mit sich verrückt wird, die Summe \(M\) stets ein Minimum ist. Denn wegen der Beständigkeit der von einander unabhängigen Differentiale \(da\), \(db\), \(dc\), \(ds\) werden, wenn der Drehungswinkel \(ds\) gleich Null gesetzt wird, auch \(d^{2}x\), \(d^{2}y\), \(d^{2}z\), \(d^{2}x'\), \(\ldots\) gleich Null, folglich
\[d^{2}M=2\sum(dx^{2}+dy^{2}+dz^{2})\]
gleich einer positiven Grösse, folglich u. s. w.

Eben so ist \(M\) rücksichtlich jeder Bewegung des Körpers ein Minimum, wenn das Gleichgewicht Sicherheit hat. Denn in diesem Falle ist \(\sum(Xd^{2}x+Yd^{2}y+Zd^{2}z)\) negativ (\Go{or-1.1-s182}{§. 182}, zu Ende) und daher \(d^{2}M\) positiv.

Ist dagegen das Gleichgewicht unsicher, so kann nach Beschaffenheit der übrigen Umstände \(d^{2}M\) bald positiv, bald negativ, und daher die Summe \(M\) bald ein Grösstes, bald ein Kleinstes sein.

Immer aber können die die Kräfte vorstellenden Linien so klein genommen werden, dass auch bei jedem unsicheren Gleichgewichte die Summe ihrer Quadrate stets ein Kleinstes ist. Denn lässt man \(X\), \(Y\), \(Z\), \(X'\), \(\ldots\) unendlich klein sein, so wird das zweite Glied in dem Ausdrucke für \(d^{2}M\) von der dritten Ordnung und verschwindet \NFolio{MB3}{267}damit gegen das erste Glied, welches von der zweiten Ordnung und immer positiv ist.

\emph{Wird demnach zu dem beweglichen Systeme der Angriffspuncte \(A\), \(A'\), \(\ldots\) mehrerer sich das Gleichgewicht haltender Kräfte ein zweites System von eben so viel den ersteren resp. unendlich nahe liegenden unbeweglichen Puncten \(F\), \(F'\), \(\ldots\) hinzugefügt, so dass die Entfernungen \(AF\), \(A'F'\), \(\ldots\) der letzteren Puncte von den ihnen entsprechenden Angriffspuncten ihrer Richtung und Grösse nach die Kräfte ausdrücken, so wird die Summe der Quadrate dieser Entfernungen bei jeder Verrückung des Systems der Angriffspuncte aus der Lage des Gleichgewichtes stets grösser werden.}

Diese Eigenschaft des Gleichgewichtes ist es, welche ich in der Ueberschrift dieses Abschnitts das Princip der kleinsten Quadrate genannt habe. Es ist dieses Princip zuerst von \Sp{Gauss} aufgestellt worden, und zwar als ein specieller Fall eines weit allgemeineren von ihm entdeckten Princips, auf welches die ganze Mechanik gegründet werden kann\Fn{\Sp{Gauss}, Ueber ein neues allgemeines Grundgesetz der Mechanik, Crelle's Journal, Bd. 4, p. 232.}.

\SecKey{1.1-s186}§. 186. Zum Schlusse wollen wir noch untersuchen, um wie viel die Summe der unendlich kleinen Quadrate wächst, wenn der Körper von der Lage des Gleichgewichtes um ein unendlich Weniges entfernt wird.

Seien \(\Delta M\), \(\Delta x\), \(\Delta y\), \(\Delta z\) die Incremente, welche \(M\), \(x\), \(y\), \(z\) bei irgend einer Verrückung des Körpers erhalten, so ist (\Go{or-1.1-s184}{§. 184}):
\[\begin{gathered} \Delta M=-2\sum[(\xi-x)\Delta x+(\eta-y)\Delta y+(\zeta-z)\Delta z] \\ +\sum(\Delta x^{2}+\Delta y^{2}+\Delta z^{2}). \end{gathered}\]

Werden nun die Incremente \(\Delta x\), \(\Delta y\), \(\Delta z\) unendlich klein genommen, so wird \(\sum(\Delta x^{2}+\Delta y^{2}+\Delta z^{2})\) ein unendlich Kleines der zweiten Ordnung, und wegen des vor der Verrückung angenommenen Gleichgewichtes,
\[\begin{gathered} \sum[(\xi-x)\Delta x+(\eta-y)\Delta y+(\zeta-z)\Delta z] \\ =\sum(X\Delta x+Y\Delta y+Z\Delta z)=0, \end{gathered}\]
d. h. gleich einem unendlich Kleinen von einer höheren Ordnung, als der ersten, so lange \(X\), \(Y\), \(Z\) endliche Grössen sind. Lässt man folglich auch \(X\), \(Y\), \(Z\), \(X'\), \(\ldots\) unendlich klein sein, so wird \(\sum(X\Delta x+\ldots)\) von einer höheren Ordnung, als der zweiten, und verschwindet damit gegen \(\sum(\Delta x^{2}+\ldots)\), und die vorige Gleichung reducirt sich auf:
\[\Delta M=\sum(\Delta x^{2}+\Delta y^{2}+\Delta z^{2}).\]

\NFolio{MB3}{268}Bezeichnen daher \(A\), \(A'\), \(\ldots\) die Oerter der Angriffspuncte beim Gleichgewichte und \(B\), \(B'\), \(\ldots\) die Oerter derselben nach einer unendlich kleinen Verrückung, so hat man
\[\sum(BF^{2})-\sum(AF^{2})=\sum(AB^{2}),\]
\emph{d. h. die Summe der Quadrate der Entfernungen der Puncte des beweglichen Systems von den entsprechenden unbeweglichen Puncten wächst bei einer unendlich kleinen Verrückung des beweglichen Systems um die Summe der Quadrate der von den Puncten dieses Systems beschriebenem\Sic{56} Wege.}

\SecKey{1.1-s187}§. 187. \Sp{Zusätze}. \emph{a}) Wirken alle Kräfte auf einen einzigen Punct \(A\), fallen also \(A'\), \(A''\), \(\ldots\) mit \(A\), und daher auch \(B'\), \(B''\), \(\ldots\) mit \(B\) zusammen, so wird die vorige Gleichung
\[\sum(BF^{2})-\sum(AF^{2})=n.AB^{2},\]
wo \(n\) die Anzahl der Kräfte ist. Da hierbei \Sp{alle} Entfernungen zwischen den noch vorhandenen Puncten \(A\), \(B\), \(F\), \(F'\), \(\ldots\) unendlich klein sind, mithin das unendlich Kleine mit dem Endlichen nicht mehr in Vergleichung kommt, so wird diese Gleichung auch noch gelten, wenn wir die Puncte in endliche Entfernungen von einander gestellt, also die Kräfte durch endliche Linien ausgedrückt und die Verrückung \(AB\) ebenfalls endlich annehmen. Wir kommen hiermit auf einen anderen schon seit lange bekannten Satz zurück. Sind nämlich auf den Punct \(A\) wirkende und durch die Linien \(AF\), \(AF'\), \(\ldots\) vorgestellte Kräfte im Gleichgewichte, so ist die Summe der Projectionen dieser Linien auf jede durch \(A\) gelegte Gerade gleich Null (\Go{or-1.1-s67}{§. 67}, Zusätze), und daher \(A\) der Mittelpunct von einander gleichen und parallelen auf \(F\), \(F'\), \(\ldots\) wirkenden Kräften (\Go{or-1.1-s109}{§. 109}, \emph{b}), also auch der Schwerpunct von einander gleichen in \(F\), \(F'\), \(\ldots\) angebrachten Massen oder der sogenannte Punct der mittleren Entfernungen von \(F\), \(F'\), \(\ldots\). Die obige Formel drückt demnach folgenden Satz aus:

\emph{Hat man ein System von \(n\) Puncten, so ist die Summe der Quadrate ihrer Abstände von einem beliebigen anderen Puncte \(B\) stets grösser, als die Summe der Quadrate ihrer Abstände von dem Puncte \(A\) der mittleren Entfernungen, und zwar grösser um das \(n\)-fache Quadrat des Abstandes dieses letzteren Punctes von jenem willkürlich genommenen}\Fn{Unter anderen findet sich dieser Satz nebst mehreren interessanten Folgerungen in \Sp{Carnot's} Geometrie der Stellung, übersetzt von \Sp{Schumacher}, 2. Theil, Artik. 274--296.}.

\NFolio{MB3}{269}\emph{b}) Besteht das System nur aus zwei Kräften, so wird die allgemeine Gleichung in \Go{or-1.1-s186}{§. 186}:
\[BF^{2}+B'F'^{2}-AF^{2}-A'F'^{2}=AB^{2}+A'B'^{2}.\]

Dies lässt sich unter den nöthigen Voraussetzungen, dass \(A\), \(A'\), \(F\), \(F'\) in einer Geraden liegen, dass \(FA=A'F'\), dass \(AA'=BB'\), und dass \(AF\), \(A'F'\), \(AB\), \(A'B'\) unendlich klein sind, ohne Schwierigkeit auch geometrisch darthun. Ist dieses geschehen, so kann man letztere Gleichung in Verbindung mit der ebenfalls leicht geometrisch erweislichen Gleichung in \emph{a}) dazu benutzen, um das Princip der kleinsten Quadrate auf ähnliche Art, wie das Princip der virtuellen Geschwindigkeiten (\Go{or-1.1-s178}{§. 178}), aus den ersten Gründen der Statik herzuleiten.

\selectlanguage{german}\frenchspacing
\UnitStart{1.2}{No. 1.2}{1.2. Lehrbuch der Statik, zweiter Theil}
\Source{Leipzig: Göschen, 1837. \emph{Gesammelte Werke}~III (1886), pp.~271--497}
\PaperTitle{\NFolio{MB3}{271}Lehrbuch der STATIK}
\Center{von}
\Center{August Ferdinand Möbius,}
\Center{Professor der Astronomie zu Leipzig, Correspondenten der Königl. Akademie der Wissenschaften in Berlin und Mitgliede der naturforschenden Gesellschaft in Leipzig.}
\Head{\HeadMark{1.2-h1303}{Zweiter Theil}Zweiter Theil.}
\Center{Mit einer Kupfertafel.}
\ShortRule
\Center{Leipzig}
\Center{bei Georg Joachim Göschen}
\Center{1837.}
\Needspace{13\baselineskip}
\NFolio{MB3}{273}\Head{\HeadMark{1.2-h1309}{Inhalt des zweiten Theiles. Gesetze des Gleichgewichtes zwischen Kräften, welche auf mehrere mit einander verbundene feste Körper wirken}Inhalt des zweiten Theiles.\NL Gesetze des Gleichgewichtes zwischen Kräften, welche auf mehrere mit einander verbundene feste Körper wirken.}
\ShortRule
\Head{\HeadMark{1.2-h1311}{Erstes Kapitel. Vom Gleichgewichte bei zwei mit einander verbundenen Körpern}Erstes Kapitel.\NL Vom Gleichgewichte bei zwei mit einander verbundenen Körpern.}
\Go{or-1.2-s188}{§. 188}. Begriff des mit einander Verbundenseins von Körpern im Allgemeinen. --- \Go{or-1.2-s189}{§. 189}. Die Art der Verbindung, welche hier allein berücksichtigt werden soll, ist die gegenseitige Berührung der Körper.

\Go{or-1.2-s190}{§. 190}. Grundsätze. --- \Go{or-1.2-s191}{§. 191}. Bedingungen des Gleichgewichtes zwischen Kräften, welche auf einen frei beweglichen Körper und einen in dessen Oberfläche beweglichen Punct wirken. --- \Go{or-1.2-s192}{§. 192}. Bedingungen des Gleichgewichtes, wenn entweder der Körper oder der Punct unbeweglich angenommen wird; wenn auf mehrere in der Oberfläche des Körpers bewegliche Puncte Kräfte wirken, u. s. w. Geometrische Folgerungen. --- \Go{or-1.2-s193}{§. 193}. Ein Körper, dessen Oberfläche durch sechs oder mehrere unbewegliche Puncte zu gehen genöthigt ist, ist im Allgemeinen ebenfalls unbeweglich. Bei weniger als sechs unbeweglichen Puncten findet stets noch Beweglichkeit statt.

\Go{or-1.2-s194}{§. 194}. Bedingungen des Gleichgewichtes bei zwei sich in einem Puncte mit ihren Flächen berührenden Körpern. --- \Go{or-1.2-s195}{§. 195}. Begriff der Gegenkräfte. --- \Go{or-1.2-s196}{§§. 196}. \Go{or-1.2-s197}{197}. Bedingung des Gleichgewichtes bei zwei sich in mehreren Puncten berührenden Körpern.

\Go{or-1.2-s198}{§. 198}. Ausser der Flächenberührung kann die Begegnung zweier Körper in einem Puncte auch darin bestehen, dass eine Ecke oder Kante des einen Körpers an eine Ecke, Kante oder Fläche des anderen trifft. Wie diese Arten der Begegnung auf die Flächenberührung immer zurückgeführt werden können. Die Richtung der Gegenkräfte wird hierbei zum Theil oder ganz unbestimmt. --- \Go{or-1.2-s199}{§. 199}. Allgemeinere Bestimmung des Begriffs der Gegenkräfte. Bedingung des Gleichgewichtes zwischen zwei sich berührenden Körpern im allgemeinsten Falle. --- \Go{or-1.2-s200}{§. 200}. Uebereinstimmung und Verschiedenheit zwischen den im Vorigen eingeführten \NFolio{MB3}{274}Gegenkräften und den in der Wirklichkeit stattfindenden Pressungen und Spannungen.

\Sp{Gleichgewicht an einem nicht völlig frei beweglichen Körper}. \Go{or-1.2-s201}{§. 201}. Die Bedingungsgleichungen des Gleichgewichtes, wenn ein Punct des Körpers unbeweglich ist, oder wenn ein Punct in einer unbeweglichen Linie oder Fläche beweglich ist; --- \Go{or-1.2-s202}{§. 202}. wenn zwei Puncte des Körpers unbeweglich sind, oder wenn einer derselben, oder beide in unbeweglichen Linien etc. beweglich sind; --- \Go{or-1.2-s203}{§. 203}. wenn drei Puncte des Körpers in einer unbeweglichen Ebene beweglich sind. Sind drei Puncte des Körpers unbeweglich oder in unbeweglichen Linien beweglich, so ist der Körper selbst im Allgemeinen unbeweglich. --- \Go{or-1.2-s204}{§. 204}. Den sechs Bedingungsgleichungen für das Gleichgewicht eines Körpers entsprechen sechs von einander unabhängige Bewegungen des Körpers. Ist er an einigen dieser Bewegungen gehindert, so ist die Erfüllung der Gleichungen, die den noch möglichen übrigen Bewegungen entsprechen, die Bedingung des Gleichgewichtes.

\Head{\HeadMark{1.2-h1317}{Zweites Kapitel. Vom Gleichgewichte bei einer beliebigen Anzahl mit einander verbundener Körper}Zweites Kapitel.\NL Vom Gleichgewichte bei einer beliebigen Anzahl mit einander verbundener Körper.}
\Go{or-1.2-s205}{§. 205}. Bedingung dieses Gleichgewichtes, wenn alle Körper des Systems an sich frei beweglich sind. --- \Go{or-1.2-s206}{§. 206}. Nachträgliche Bemerkungen. --- \Go{or-1.2-s207}{§. 207}. Die Bedingung des Gleichgewichtes eines Systems von Körpern besteht in jedem Falle in der Möglichkeit, in den Berührungspuncten der Körper Gegenkräfte von solcher Intensität anzubringen, dass jeder Körper des Systems für sich ins Gleichgewicht kommt.

\Sp{Gleichung der virtuellen Geschwindigkeiten bei mit einander verbundenen Körpern}. \Go{or-1.2-s208}{§§. 208}--\Go{or-1.2-s210}{210}. Beweis, dass die in \Go{or-1.1-s178}{§. 178} für das Gleichgewicht eines einzigen Körpers bewiesene Gleichung auch beim Gleichgewichte mehrerer mit einander verbundener Körper Gültigkeit hat. --- \Go{or-1.2-s211}{§. 211}. Beweis des umgekehrten Satzes nach \Sp{Laplace} und \Sp{Poisson}. --- \Go{or-1.2-s212}{§. 212}. Anderer Beweis des umgekehrten Satzes.

\Go{or-1.2-s213}{§. 213}. Bei jedem Systeme von Körpern, welches sich im Gleichgewichte befindet, ist die Summe der Producte aus jeder Kraft in die Entfernung ihres Angriffspunctes von einem unbeweglichen in ihrer Richtung beliebig genommenen Puncte ein Maximum oder Minimum, und zwar ersteres, wenn das Gleichgewicht sicher, letzteres, wenn es unsicher ist. --- \Go{or-1.2-s214}{§. 214}. Elementarer Beweis dieses Satzes.

\Head{\HeadMark{1.2-h1321}{Drittes Kapitel. Anwendung der vorhergehenden Theorie auf einige Beispiele}Drittes Kapitel.\NL Anwendung der vorhergehenden Theorie auf einige Beispiele.}
\Go{or-1.2-s215}{§. 215}. Uebersicht des Verfahrens, nach welchem jede hierbei vorkommende Aufgabe in Gleichungen gesetzt und gelöst werden kann. --- \Go{or-1.2-s216}{§§. 216}. \Go{or-1.2-s217}{217}. Die Bedingungen des Gleichgewichtes zwischen Kräften, welche auf vier sich berührende Kugeln wirken. --- \Go{or-1.2-s218}{§§. 218}. \Go{or-1.2-s219}{219}. Die Bedingungen \NFolio{MB3}{275}des Gleichgewichtes zwischen vier Kräften, welche auf die Ecken eines Vierecks wirken, dessen Seiten von unveränderlicher Länge, dessen Winkel aber veränderlich sind. --- \Go{or-1.2-s220}{§§. 220}--\Go{or-1.2-s223}{223}. Betrachtung des speciellen Falles, wenn das Viereck ein ebenes ist. --- \Go{or-1.2-s224}{§. 224}. Ebenso, wie bei einem Vierecke, lassen sich auch bei einem mehrseitigen Vielecke mit veränderlichen Winkeln und Seiten von constanter Länge die Bedingungen des Gleichgewichtes zwischen Kräften, die an den Ecken angebracht sind, ausmitteln. Geometrische Folgerungen. --- \Go{or-1.2-s225}{§§. 225}. \Go{or-1.2-s226}{226}. Die Bedingungen des Gleichgewichtes zwischen Kräften zu finden, welche auf die Seiten eines Vierecks wirken, dessen Seiten von constanter Länge, dessen Winkel aber veränderlich sind. --- \Go{or-1.2-s227}{§§. 227}--\Go{or-1.2-s230}{230}. Dieselbe Aufgabe unter einigen speciellen Voraussetzungen. --- \Go{or-1.2-s231}{§§. 231}. \Go{or-1.2-s232}{232}. Die Bedingungen des Gleichgewichtes zwischen Kräften, die auf drei Gerade wirken, welche an drei unbeweglichen Puncten verschiebbar sind, und deren gegenseitige Durchschnitte in drei unbeweglichen Geraden einer Ebene beweglich sind. Geometrische Folgerungen. --- \Go{or-1.2-s233}{§. 233}. Die Bedingungen des Gleichgewichtes zwischen Kräften, welche auf die gegenseitigen Durchschnitte von drei Geraden wirken, die um drei unbewegliche Puncte beweglich sind.

\Sp{Bedingungen des Gleichgewichtes bei sich ähnlich bleibenden Figuren}. \Go{or-1.2-s234}{§§. 234}. \Go{or-1.2-s235}{235}. Sind drei Puncte in einer Ebene dergestalt beweglich, dass das von ihnen gebildete Dreieck sich immer ähnlich bleibt, und sollen drei auf sie in der Ebene wirkende Kräfte sich das Gleichgewicht halten, so müssen sich die Richtungen der Kräfte in einem Puncte schneiden, der mit ersteren drei Puncten in einem Kreise liegt. Weitere Folgerungen. --- \Go{or-1.2-s236}{§. 236}. Ausdehnung dieser Untersuchung auf Systeme von vier und mehreren Puncten.

\Head{\HeadMark{1.2-h1324}{Viertes Kapitel. Von den Bedingungen der Unbeweglichkeit}Viertes Kapitel.\NL Von den Bedingungen der Unbeweglichkeit.}
\Go{or-1.2-s237}{§. 237}. Wenn das Gleichgewicht eines Systems mit einander verbundener, an sich frei beweglicher Körper, auf welche Kräfte nach beliebigen Richtungen wirken, durch nicht mehr als sechs Gleichungen bedingt ist, so kann keine gegenseitige Beweglichkeit zwischen den Körpern stattfinden. --- \Go{or-1.2-s238}{§§. 238}. \Go{or-1.2-s239}{239}. Wie überhaupt bei einem Systeme mit einander verbundener Körper aus der Anzahl der Körper und der Anzahl und Beschaffenheit ihrer Begegnungen über ihre gegenseitige Beweglichkeit geurtheilt werden kann. --- \Go{or-1.2-s240}{§. 240}. Geometrischer Beweis, dass die gegenseitige Lage zweier Körper im Allgemeinen unveränderlich ist, wenn in der Oberfläche des einen Körpers sechs bestimmte Puncte des anderen enthalten sein sollen. --- \Go{or-1.2-s241}{§. 241}. Hieraus abgeleitete Fälle, in denen einem Systeme von weniger als sechs Puncten, die in unabänderlichen Entfernungen von einander sind, keine Bewegung mehr gestattet ist. --- \Go{or-1.2-s242}{§. 242}. Sollen \(n\) Körper, die durch Berührung ihrer Flächen mit einander verbunden sind, eine unveränderliche Lage gegen einander haben, so müssen sie sich wenigstens in \(6(n-1)\) Puncten berühren. Fälle, in denen man sich schon im Voraus der gegenseitigen Unbeweglichkeit versichert halten kann. --- \Go{or-1.2-s243}{§. 243}. Analoge Sätze bei krummen Linien in Ebenen.

\NFolio{MB3}{276}\Go{or-1.2-s244}{§. 244}. Nutzen der vorhergehenden Betrachtungen, um bei einer geometrischen Figur zu bestimmen, wie viel Stücke derselben gegeben sein müssen, um daraus alle übrigen finden zu können. --- \Go{or-1.2-s245}{§. 245}. Erläuterung an einem Polyëder, von welchem alle Kanten ihrer Länge nach gegeben angenommen werden. --- \Go{or-1.2-s246}{§. 246}. Bedingung, unter welcher bei einem Systeme zusammenhängender Vielecke in einer Ebene aus den Längen der Seiten allein alle übrigen Stücke der Figur bestimmt werden können. --- \Go{or-1.2-s247}{§. 247}--\Go{or-1.2-s249}{249}. Enthält eine Figur unbewegliche Puncte, eine ebene wenigstens zwei, eine räumliche wenigstens drei, so wird die gegenseitige Unbeweglichkeit der Theile der Figur eine vollkommene Unbeweglichkeit. Statische Untersuchung dieser Unbeweglichkeit. Beispiele.

\Head{\HeadMark{1.2-h1327}{Fünftes Kapitel. Von der unendlich kleinen Beweglichkeit}Fünftes Kapitel.\NL Von der unendlich kleinen Beweglichkeit.}
\Go{or-1.2-s250}{§. 250}. Werden von den Theilen einer Figur so viele unveränderlich angenommen, dass die gegenseitige Lage der Theile im Allgemeinen unveränderlich wird, so lassen sich immer noch specielle Bedingungen für das Verhalten der Theile zu einander ausfindig machen, unter denen die gegenseitige Unbeweglichkeit aufhört. --- \Go{or-1.2-s251}{§. 251}. Untersuchung der Beschaffenheit der Gleichungen, welche diese Bedingungen ausdrücken. --- \Go{or-1.2-s252}{§. 252}. Die bei einer solchen Bedingungsgleichung stattfindende Beweglichkeit der Figur ist im Allgemeinen unendlich klein, und es hat alsdann jedes von den unveränderlich gesetzten Stücken der Figur, wenn man es veränderlich werden, die übrigen aber constant bleiben lässt, seinen grössten oder kleinsten Werth. Hieraus entspringende neue Methode, um mit Hülfe der Statik geometrische Aufgaben über Maxima und Minima zu lösen. --- \Go{or-1.2-s253}{§. 253}. Die Bedingung zu finden, unter welcher ein Winkel eines ebenen Vierecks, dessen Seiten constante Längen haben, seinen grössten oder kleinsten Werth erreicht. --- \Go{or-1.2-s254}{§§. 254}--\Go{or-1.2-s256}{256}. Die Bedingung, unter welcher ein Viereck beweglich wird, welches Seiten von constanter Länge, aber veränderliche Winkel hat, und dessen Ecken in unbeweglichen in seiner Ebene enthaltenen Linien beweglich sind. Analoge Bedingung für das Dreieck und mehrseitige Vielecke. --- \Go{or-1.2-s257}{§§. 257}. \Go{or-1.2-s258}{258}. Vier gerade Linien von unbestimmter Länge, von denen jede der nächstfolgenden und die letzte der ersten zu begegnen genöthigt ist, liegen in einer horizontalen Ebene und sind um unbewegliche Puncte in verticalen Ebenen drehbar. Man soll für dieses System, welches im Allgemeinen unbeweglich ist, die Bedingung der Beweglichkeit und die dann nöthige Bedingung des Gleichgewichtes finden. Duales Verhältniss zwischen dieser Aufgabe und der vorigen. --- \Go{or-1.2-s259}{§. 259}. Dieselbe Aufgabe für ein System von drei Linien. Lösung eines statischen Paradoxons. --- \Go{or-1.2-s260}{§. 260}. Bedingung der Beweglichkeit eines Systems dreier Geraden, welche in einer Ebene an drei unbeweglichen Puncten verschiebbar, und deren gegenseitige Durchschnitte in unbeweglichen Linien der Ebene beweglich sind. --- \Go{or-1.2-s261}{§§. 261}. \Go{or-1.2-s262}{262}. Bedingung der Beweglichkeit eines in einer Ebene begriffenen Vierecks mit constanten Seitenlängen und veränderlichen Winkeln, von dessen Seiten zwei einander gegenüberliegende zwei unbewegliche Puncte enthalten. --- \Go{or-1.2-s263}{§. 263}. Bedingung des Gleichgewichtes an diesem \NFolio{MB3}{277}Vierecke. Die Roberval'sche Wage. --- \Go{or-1.2-s264}{§§. 264}. \Go{or-1.2-s265}{265}. Bedingung der Beweglichkeit eines ebenen Sechsecks mit constanten Seitenlängen und veränderlichen Winkeln, bei welchem eine Seite um die andere einen unbeweglichen Punct enthält. --- \Go{or-1.2-s266}{§§. 266}. \Go{or-1.2-s267}{267}. Bedingung der Beweglichkeit eines ebenen Vierecks mit constanten Seitenlängen und veränderlichen Winkeln, bei welchem jede Seite an einem unbeweglichen Puncte verschiebbar ist.

\Head{\HeadMark{1.2-h1329}{Sechstes Kapitel. Vom Gleichgewichte an Ketten und an vollkommen biegsamen Fäden}Sechstes Kapitel.\NL Vom Gleichgewichte an Ketten und an vollkommen biegsamen Fäden.}
\Go{or-1.2-s268}{§. 268}. Erklärung einer Kette und eines Fadens. --- \Go{or-1.2-s269}{§. 269}. Die Bedingungen des Gleichgewichtes zwischen zwei Kräften, welche auf den Anfang und das Ende einer frei beweglichen Kette oder --- \Go{or-1.2-s270}{§. 270}. eines beweglichen Fadens wirken. --- \Go{or-1.2-s271}{§. 271}. Die Bedingungen des Gleichgewichtes, wenn die Kette oder --- \Go{or-1.2-s272}{§. 272}. der Faden, auf dessen Enden Kräfte wirken, über eine unbewegliche Fläche gelegt ist. Grösse und Richtung der Spannung des Fadens. --- \Go{or-1.2-s273}{§§. 273}. \Go{or-1.2-s274}{274}. Bestimmung der vom Faden auf die Fläche ausgeübten Pressung. Bedingungen, die Richtung der Kräfte und die Seite, welche die Fläche dem Faden zukehrt, betreffend. --- \Go{or-1.2-s275}{§. 275}. Untersuchung der Fälle, wenn der Faden nur zum Theil über die Fläche gelegt ist, und --- \Go{or-1.2-s276}{§. 276}. wenn die Fläche beweglich ist. --- \Go{or-1.2-s277}{§§. 277}. \Go{or-1.2-s278}{278}. Beispiele zu diesen Fällen. --- \Go{or-1.2-s279}{§. 279}. Das Gleichgewicht eines über eine Fläche gespannten Fadens dauert fort, wenn man die Fläche wegnimmt und auf alle seine Puncte Kräfte wirken lässt, welche die Stelle der von der Fläche auf den Faden ausgeübten Pressung ersetzen.

\Go{or-1.2-s280}{§. 280}. Die Bedingungen des Gleichgewichtes eines frei beweglichen Fadens, wenn auf alle seine Puncte ihrer Richtung und Grösse nach gegebene Kräfte wirken. Darstellung dieser Bedingungen durch zwei aus dem Princip der Spannung entwickelte Integralgleichungen. --- \Go{or-1.2-s281}{§. 281}. Entwickelung derselben Gleichungen aus dem Princip der Momente. Bestimmung der bei der Integration hinzukommenden drei oder fünf Constanten, jenachdem der Faden in einer Ebene oder im Raume überhaupt enthalten ist. --- \Go{or-1.2-s282}{§. 282}. Die Bedingungen des Gleichgewichtes, durch zwei Differentialgleichungen ausgedrückt. --- \Go{or-1.2-s283}{§. 283}. Entwickelung noch anderer bemerkenswerther Relationen, welche beim Gleichgewichte stattfinden. --- \Go{or-1.2-s284}{§§. 284}. \Go{or-1.2-s285}{285}. Die Bedingungen des Gleichgewichtes, wenn der in allen seinen Theilen der Wirkung von Kräften unterworfene Faden auf einer unbeweglichen Fläche beweglich ist. --- \Go{or-1.2-s286}{§. 286}. Wie in den vorhergehenden Formeln die Dichtigkeit und die Dicke des Fadens zu berücksichtigen sind.

\Sp{Von der Kettenlinie}. \Go{or-1.2-s287}{§. 287}. Die Bedingungen des Gleichgewichtes, wenn die auf alle Puncte des Fadens wirkenden Kräfte parallele Richtungen haben. Gesetz der Spannung in diesem Falle. --- \Go{or-1.2-s288}{§. 288}. Begriff und einfachste Gleichung der Kettenlinie. --- \Go{or-1.2-s289}{§. 289}. Gleichung der Kettenlinie zwischen rechtwinkligen Coordinaten. Parameter und Directrix einer Kettenlinie. --- \Go{or-1.2-s290}{§. 290}. Rectification und Quadratur der Kettenlinie. --- \NFolio{MB3}{278}\Go{or-1.2-s291}{§§. 291}. \Go{or-1.2-s292}{292}. Zwei Gleichungen für die Spannung der Kettenlinie. Folgerungen aus denselben. Elementare Beweise dieser Gleichungen und damit der Gleichung für die Kettenlinie selbst. --- \Go{or-1.2-s293}{§. 293}. Ein gleichförmig schwerer Faden von gegebener Länge wird mit seinen Enden an zwei gegebenen unbeweglichen Puncten befestigt. Die Elemente der von ihm gebildeten Kettenlinie zu bestimmen. --- \Go{or-1.2-s294}{§. 294}. Zusätze und Folgerungen. --- \Go{or-1.2-s295}{§. 295}. Ein gleichförmig schwerer mit seinen Enden befestigter Faden bildet auch dann eine Kettenlinie, wenn er auf eine gegen den Horizont geneigte Ebene gelegt ist.

\Head{\HeadMark{1.2-h1333}{Siebentes Kapitel. Analogie zwischen dem Gleichgewichte an einem Faden und der Bewegung eines Punctes}Siebentes Kapitel.\NL Analogie zwischen dem Gleichgewichte an einem Faden und der Bewegung eines Punctes.}
\Go{or-1.2-s296}{§. 296}. Einleitung. --- \Go{or-1.2-s297}{§. 297}. Durch Construction wird gezeigt, wie aus dem Gleichgewichte an einem Faden auf die Bewegung eines Körpers in der Fadenlinie mit einer der Spannung des Fadens überall proportionalen Geschwindigkeit geschlossen werden kann. --- \Go{or-1.2-s298}{§. 298}. Beispiele. Bewegung in einer Kettenlinie. --- \Go{or-1.2-s299}{§. 299}. Umgekehrt kann von der Bewegung eines Körpers auf das Gleichgewicht an einem Faden, dessen Gestalt der Bahn des Körpers und dessen Spannung der Geschwindigkeit des letzteren proportional ist, ein Schluss gemacht werden. Gleichgewicht an einem parabolisch gekrümmten Faden. --- \Go{or-1.2-s300}{§. 300}. Modification des Ueberganges von der Bewegung zum Gleichgewichte durch Anwendung eines Fadens, dessen Masse ungleichförmig vertheilt ist. Statische Darstellung der Planetenbewegungen. --- \Go{or-1.2-s301}{§. 301}. Die vorigen Sätze leiden auch dann noch vollkommene Anwendung, wenn die Beweglichkeit des Fadens und die des Körpers auf eine unbewegliche Fläche beschränkt sind. --- \Go{or-1.2-s302}{§. 302}. Analytische Darstellung des Zusammenhanges zwischen dem Gleichgewichte eines Fadens und der Bewegung eines Körpers.

\Go{or-1.2-s303}{§. 303}. Die Sätze der Dynamik, welche unter den Namen des Princips der Flächen, des Princips der lebendigen Kräfte und des Princips der kleinsten Wirkung bekannt sind, können ebenfalls auf das Fadengleichgewicht übergetragen werden. --- \Go{or-1.2-s304}{§. 304}. Uebertragung des ersten dieser Principe. --- \Go{or-1.2-s305}{§. 305}. Uebertragung des zweiten und dritten. --- \Go{or-1.2-s306}{§. 306}. Letztere zwei gelten auch dann noch, wenn der Faden über eine Fläche gespannt ist. --- \Go{or-1.2-s307}{§. 307}. Erläuterung des dritten Princips an der Kettenlinie. Die Tiefe des Schwerpuncts einer Kettenlinie ist ein Maximum. Bestimmung der Coordinaten dieses Schwerpuncts. --- \Go{or-1.2-s308}{§. 308}. Ein\Sic{57} Kettenlinie zu beschreiben, welche durch zwei in einer Horizontalen liegende gegebene Puncte geht und eine andere gegebene Horizontale zur Directrix hat. --- \Go{or-1.2-s309}{§. 309}. Maximum und Minimum, welchen die zwei die vorige Aufgabe lösenden Kettenlinien angehören.

\Head{\HeadMark{1.2-h1336}{Achtes Kapitel. Vom Gleichgewichte an elastischen Fäden}Achtes Kapitel.\NL Vom Gleichgewichte an elastischen Fäden.}
\Go{or-1.2-s310}{§. 310}. Begriff der Elasticität im Allgemeinen. Erklärung einer elastischen Linie, Fläche, Körpers. --- \Go{or-1.2-s311}{§. 311}. Wie bei einem Systeme von \NFolio{MB3}{279}Puncten, von denen je zwei elastisch mit einander verbunden sind, die durch Einwirkungen äusserer Kräfte entstehenden elastischen Kräfte und die Aenderung der gegenseitigen Lage der Puncte bestimmt werden können. --- \Go{or-1.2-s312}{§. 312}. Anwendung des Vorigen auf eine geradlinige Reihe von Puncten.

\Sp{Gleichgewicht an einem elastisch dehnbaren Faden}. \Go{or-1.2-s313}{§. 313}. Die Bedingungsgleichungen für dieses Gleichgewicht. --- \Go{or-1.2-s314}{§. 314}. Gleichung der elastischen Kettenlinie. Um wie viel hierbei jeder Theil der Kette ausgedehnt wird. --- \Go{or-1.2-s315}{§. 315}. Ausdehnung eines frei herabhängenden elastischen Fadens durch sein eigenes und ein an sein unteres Ende befestigtes Gewicht. Von \Sp{John Herschel} vorgeschlagene Methode, das Verhältniss zu bestimmen, nach welchem sich von einem Orte der Erde zum anderen die Schwerkraft ändert.

\Sp{Gleichgewicht an einem elastisch biegsamen Faden}. \Go{or-1.2-s316}{§. 316}. Eigenschaften des elastischen Winkels. --- \Go{or-1.2-s317}{§. 317}. Hiermit können die Bedingungen für das Gleichgewicht an einem elastisch biegsamen Faden ohne Weiteres aus den Bedingungen, welche an einem vollkommen biegsamen Faden gelten, hergeleitet werden. --- \Go{or-1.2-s318}{§. 318}. Bemerkungen, das Moment der Elasticität in irgend einem Puncte des Fadens betreffend. Was zur Erhaltung des Gleichgewichtes geschehen muss, wenn der Faden irgendwo unterbrochen wird. Begriff der Spannung am elastischen Faden. --- \Go{or-1.2-s319}{§. 319}. Gleichung für das Gleichgewicht an einem elastisch biegsamen Faden, wenn auf alle Puncte desselben in einer Ebene enthaltene Kräfte wirken; vorausgesetzt wird, dass das Moment der Elasticität der Krümmung des Fadens proportional ist. Bestimmung der fünf willkürlichen Constanten bei der Integration der Gleichung. --- \Go{or-1.2-s320}{§. 320}. Gleichung des Gleichgewichtes, wenn das erste und das letzte Element des Fadens in gegebenen Lagen in einer Ebene befestigt sind, sonst aber keine Kräfte auf den Faden wirken, oder Gleichung der elastischen Linie in einer Ebene. Axe der Linie. --- \Go{or-1.2-s321}{§. 321}. Andere Formen dieser Gleichung. Spannung der Linie. --- \Go{or-1.2-s322}{§. 322}. Gleichung bei einer nur sehr geringen Abweichung der Linie von der Axe. Elastische Kraft der Linie; Gesetz dieser Kraft. --- \Go{or-1.2-s323}{§. 323}. Die elastische Linie kann auch die Gestalt eines Kreises haben. Die Axe ist alsdann unendlich entfernt und die Spannung überall Null. --- \Go{or-1.2-s324}{§. 324}. Die Gleichungen für das Gleichgewicht eines elastisch biegsamen Fadens im Raume. --- \Go{or-1.2-s325}{§. 325}. Bestimmung der neun willkürlichen Constanten bei der Integration dieser Gleichungen. Sicherung des Gleichgewichtes, wenn der Faden irgendwo unterbrochen wird. Spannung des Fadens. --- \Go{or-1.2-s326}{§. 326}. Die Gleichungen der elastischen Linie im Raume oder der Gestalt eines elastisch biegsamen Fadens, wenn auf ihn keine äusseren Kräfte wirken, sondern bloss das erste und das letzte Element desselben irgend gegebene Lagen im Raume einnehmen. Merkwürdige Eigenschaften dieser Linie. --- \Go{or-1.2-s327}{§. 327}. Unter die verschiedenen Arten der elastischen Linie im Raume gehört auch die cylindrische Spirallinie.

\Go{or-1.2-s328}{§. 328}. Wie den in \Go{or-1.2-s305}{§. 305} auf das Gleichgewicht an einem vollkommen biegsamen Faden übergetragenen Sätzen von der lebendigen Kraft und der kleinsten Wirkung verwandte Sätze auch beim Gleichgewichte an einem elastisch biegsamen Faden entsprechen. --- \Go{or-1.2-s329}{§. 329}. Anwendung hiervon auf die elastische Linie. Ein merkwürdiger Satz \Sp{Daniel Bernoulli}'s. \NFolio{MB3}{280}Ausdehnung der vorigen Untersuchung auf den Fall, wenn das Moment der Elasticität in jedem Puncte des Fadens einer beliebigen Function des Krümmungshalbmessers daselbst proportional ist.

\Sp{Gleichgewicht an einem elastisch drehbaren Faden}. \Go{or-1.2-s330}{§. 330}. Begriff dieser Drehbarkeit. Bestimmung der Elasticität eines von zwei Ebenen gebildeten Winkels. --- \Go{or-1.2-s331}{§. 331}. Die Bedingungsgleichungen für das Gleichgewicht an dem elastisch drehbaren Faden. --- \Go{or-1.2-s332}{§. 332}. Bestimmung der zwölf Constanten bei der Integration dieser Gleichungen. --- \Go{or-1.2-s333}{§. 333}. Vereinfachung der einen Gleichung für den Fall, wenn nur am Anfang und Ende des Fadens Kräfte angebracht sind. In diesem Falle, und wenn die anfängliche Gestalt des Fadens ein Kreis ist, kann seine nachherige Gestalt auch die einer cylindrischen Spirale sein.

\ShortRule
\NFolio{MB3}{281}\Head{\HeadMark{1.2-h1343}{Zweiter Theil. Gesetze des Gleichgewichtes zwischen Kräften, welche auf mehrere mit einander verbundene feste Körper wirken}Zweiter Theil.\NL Gesetze des Gleichgewichtes zwischen Kräften, welche auf mehrere mit einander verbundene feste Körper wirken.}
\NFolio{MB3}{283}\Head{\HeadMark{1.2-h1344}{Erstes Kapitel. Vom Gleichgewichte bei zwei mit einander verbundenen Körpern}Erstes Kapitel.\NL Vom Gleichgewichte bei zwei mit einander verbundenen Körpern.}
\SecKey{1.2-s188}§. 188. Nachdem wir in dem Bisherigen die Gesetze des Gleichgewichtes zwischen Kräften, die auf einen und denselben Körper wirken, erforscht haben, wollen wir gegenwärtig die Bedingungen zu bestimmen suchen, welche stattfinden müssen, wenn Kräfte, welche an einem \Sp{Systeme mit einander verbundener Körper} angebracht sind, sich das Gleichgewicht halten sollen.

Zwei oder mehrere Körper nennen wir aber überhaupt mit einander verbunden, wenn die gegenseitige Lage der Körper gewissen, durch keine Kraft verletzbaren, Bedingungen unterworfen ist, so dass, wenn die Lage eines oder etlicher Körper gegeben ist, die Lage der übrigen mehr oder weniger, oder auch ganz, bestimmt ist. Hierdurch geschieht es, dass, wenn von einem Systeme mit einander verbundener Körper der eine bewegt wird, einer oder mehrere der übrigen Körper, wo nicht alle, gleichfalls ihre Lage zu verändern genöthigt sind, dass folglich die Kraft, welche die Bewegung des einen Körpers hervorbringt, auch auf die übrigen Körper Einfluss übt, und dass daher, wenn ein solches System im Gleichgewichte sein soll, bei jedem einzelnen Körper des Systems die unmittelbar auf ihn wirkenden Kräfte mit den Einflüssen, welche er von den an den übrigen Körpern angebrachten Kräften erfährt, das Gleichgewicht halten müssen.

Die Ermittelung dieser Einflüsse ist demnach die Hauptaufgabe des nun folgenden zweiten Theiles der Statik, indem mit Berücksichtigung derselben jede Aufgabe über das Gleichgewicht eines Systems verbundener Körper auf das im ersten Theile behandelte Gleichgewicht isolirter Körper reducirt werden kann.

\SecKey{1.2-s189}\NFolio{MB3}{284}§. 189. Die Bedingungen, denen man die gegenseitige Lage der Körper unterworfen annehmen kann, sind entweder ganz willkürliche, oder solche, welche in der Natur der Körper selbst ihren Grund haben. Eine willkürliche Bedingung wäre z. B. die, dass von drei Körpern, wie sie auch ihre gegenseitige Lage ändern, der Inhalt des Dreiecks, welches ihre Schwerpuncte bilden, von gleicher Grösse bleiben soll. Wenn nun auch selbst für dergleichen nur in der Idee existirende, aber nicht wohl physisch darstellbare Systeme die Gesetze des Gleichgewichtes sich entwickeln lassen, so könnten diese Entwickelungen doch nur in rein mathematischer Hinsicht von Interesse sein, sonst aber nicht, wenigstens nicht unmittelbar, einen reellen Nutzen gewähren. Wir wollen daher gegenwärtig nur diejenigen Verbindungen der Körper berücksichtigen, welche in den \Sp{allgemeinen physischen Eigenschaften} derselben begründet sind.

Von diesen Eigenschaften, deren man insgemein vier zu rechnen pflegt: \Sp{Ausdehung\Sic{58}}, \Sp{Theilbarkeit}, \Sp{Trägheit} und \Sp{Undurchdringlichkeit}, kann nun offenbar nur die letztere zugleich Ursache sein, dass die auf den einen von zwei Körpern wirkenden Kräfte gleichzeitig auf den anderen ihre Wirkung äussern, und dieses auch nur in dem Falle, wenn die Körper einander berühren, und wenn die den einen von ihnen angreifenden Kräfte ihn in den von dem anderen eingenommenen Raum einzudringen nöthigen, ihn also nach der Seite zu treiben, wo ihn der andere berührt, nicht nach einer anderen Richtung, indem sonst die Berührung und damit die Einwirkung aufgehoben würde.

Von dieser der Natur gemässen Bedingung wollen wir aber zur Vereinfachung und Erleichterung unserer Untersuchungen insofern wieder abweichen, dass wir die Berührung der Körper als unauflöslich betrachten, so dass, wenn von zwei durch Berührung mit einander verbundenen Körpern der eine festgehalten wird, dem anderen nur diejenige Bewegung gestattet ist, bei welcher er den ersteren in eben so vielen Puncten, als anfänglich, zu berühren fortfährt. Streitet nun diese Hypothese, in den meisten Fällen wenigstens, gegen die Natur der Dinge, und ist nichts vorhanden, welches zwei sich nur berührende Körper, sobald sie nach entgegengesetzten Seiten getrieben werden, sich zu trennen verhinderte, so wird es doch in jedem speciellen Falle leicht sein, die Bedingungen zu finden, die wegen der möglichen Trennung der Körper zu den übrigen Bedingungen des Gleichgewichtes noch hinzugefügt werden müssen.

Auch gibt es in der That Systeme in der Natur, die mit unserer Hypothese mehr oder weniger in Uebereinstimmung sind. Ganz \NFolio{MB3}{285}besonders ist dieses mit einem biegsamen Faden der Fall. Denn einen solchen kann man sich als ein System unendlich vieler unendlich kleiner Körper vorstellen, von denen jeder mit zwei anderen durch unzertrennbare Berührung verbunden ist; und man erlangt dadurch den Vortheil, das Gleichgewicht an einem biegsamen Faden nach denselben Principien, wie das Gleichgewicht jedes anderen Systems sich berührender Körper, untersuchen zu können.

Diese \Sp{durch keine Kräfte auflösliche Berührung} ist also die Art und Weise, auf welche wir die Körper mit einander verbunden annehmen wollen, und wodurch es geschehen soll, dass die an dem einen Körper angebrachten Kräfte auf die anderen Körper Einfluss haben. Das Beiwort »unauflöslich« wird jedoch der Kürze willen in dem Folgenden weggelassen werden, da wir uns jede Berührung, dafern nicht das Gegentheil erinnert wird, als eine solche zu denken haben.

\SecKey{1.2-i1353}\SecKey{1.2-s190}§. 190. \Sp{Grundsätze}. I. \emph{Findet zwischen Kräften, welche auf mehrere mit einander verbundene Körper wirken, Gleichgewicht statt, so dauert dasselbe noch fort, wenn die gegenseitige Lage einiger oder aller dieser Körper unveränderlich gemacht wird.}

Unter den Bedingungen, welche zum Gleichgewichte mit einander verbundener Körper nöthig sind, müssen folglich alle diejenigen enthalten sein, welche erfordert werden, wenn die gegenseitige Lage einiger oder aller dieser Körper unveränderlich angenommen wird. Insbesondere müssen daher die sechs Bedingungsgleichungen für das Gleichgewicht zwischen Kräften, welche an einem einzigen frei beweglichen Körper angebracht sind (\Go{or-1.1-s66}{§. 66}), auch beim Gleichgewichte zwischen Kräften stattfinden, welche auf mehrere mit einander verbundene, an sich frei bewegliche Körper wirken.

II. \emph{Das Gleichgewicht bei mehreren mit einander verbundenen Körpern wird nicht aufgehoben, wenn einer oder etliche derselben unbeweglich gemacht werden.}

Die Bedingungen, welche zum Gleichgewichte eines zum Theil aus unbeweglichen Körpern bestehenden Systems nöthig sind, müssen daher auch dann in Erfüllung gehen, wenn man die unbeweglichen beweglich werden lässt.

III. \emph{Sind von mehreren mit einander verbundenen Körpern einer oder etliche unbeweglich, und herrscht zwischen Kräften, welche auf die beweglichen wirken, Gleichgewicht, so ist es immer möglich, an den unbeweglichen Kräfte anzubringen, dergestalt, dass, wenn die unbeweglichen \NFolio{MB3}{286}gleichfalls beweglich angenommen werden, das Gleichgewicht nicht unterbrochen wird.}

Die Bedingungen für das Gleichgewicht eines Systems, in welchem bewegliche Körper mit unbeweglichen verbunden sind, müssen daher so beschaffen sein, dass, wenn man die unbeweglichen beweglich werden lässt, es möglich ist, an den unbeweglichen Kräfte anzubringen, welche mit den Kräften an den beweglichen das Gleichgewicht halten.

Noch ist zu bemerken, dass die in \Go{or-1.1-s4}{§. 4} in Bezug auf einen einzigen Körper aufgestellten Grundsätze III und IV auch auf jedes System von Körpern Anwendung leiden, und dass der Grundsatz VIII in \Go{or-1.1-s14}{§. 14} auch dann noch gilt, wenn die zwei Puncte, auf welche Kräfte wirken, zwei verschiedenen Körpern angehören, die dergestalt mit einander verbunden sind, dass die gegenseitige Entfernung der zwei Puncte unveränderlich ist.

\SecKey{1.2-s191}§. 191. Mit Hülfe dieser Grundsätze wollen wir nun zuvörderst das Gleichgewicht an einem Systeme von nur zwei sich berührenden frei beweglichen Körpern in Untersuchung ziehen. Der eine von ihnen sei, um von dem einfachsten Falle auszugehen, unendlich klein oder ein physischer Punct \(A\); den anderen, in dessen Oberfläche dieser Punct nach allen Richtungen beweglich ist, wollen wir uns anfangs kugelförmig denken. Wirken nun auf \(A\) und den Mittelpunct \(C\) der Kugel zwei Kräfte \(P\) und \(R\), und sind diese einander gleich, und ihre Richtungen einander direct entgegengesetzt, also normal auf der Oberfläche, so halten sie sich das Gleichgewicht, weil die gegenseitige Entfernung ihrer Angriffspuncte \(A\) und \(C\) unveränderlich ist (\Go{or-1.1-s14}{§. 14}, VIII und \Go{or-1.2-s190}{§. 190}).

Da jede Kraft, ihrer Wirkung unbeschadet, auf jeden Punct ihrer Richtung, der mit ihrem anfänglichen Angriffspuncte fest verbunden ist, verlegt werden kann, so wird das Gleichgewicht noch fortbestehen, wenn wir die auf \(C\) wirkende Kraft \(R\) in einem beliebigen anderen Puncte des durch \(A\) zu legenden Kugeldurchmessers anbringen. Auch können wir statt derselben zwei oder mehrere andere, auf beliebige Puncte der Kugel wirkende Kräfte setzen, wenn nur von letzteren Kräften die erstere die Resultante ist. Endlich werden wir, ohne das Gleichgewicht aufzuheben, dem mit einer Kugelfläche begrenzten Körper jede beliebige andere Form geben können, wenn nur das Flächenelement, in welchem sich der bewegliche Punct \(A\) befindet, seine Lage, in welcher es von der auf \(A\) wirkenden Kraft \(P\) normal getroffen wird, beibehält; denn nur \NFolio{MB3}{287}von der Lage dieses Elements der Fläche, und keines anderen, kann das in Rede stehende Gleichgewicht ahhängig\Sic{59} sein.

\emph{Zwischen mehreren an einem frei beweglichen Körper angebrachten Kräften und einer Kraft, welche auf einen in der Oberfläche des Körpers beweglichen Punct \(A\) wirkt, herrscht demnach Gleichgewicht, wenn erstere Kräfte eine der letzteren gleiche und direct entgegengesetzte Resultante haben, und wenn die Richtung der auf \(A\) wirkenden Kraft, folglich auch die Resultante der übrigen, die Oberfläche in \(A\) normal trifft.}

Diese zwei Bedingungen sind aber zum Gleichgewichte nicht allein \Sp{hinreichend}, sondern auch \Sp{nothwendig}. Denn sind die Kräfte im Gleichgewichte, so wird dieses auch noch bestehen, wenn man den Punct in der Fläche unbeweglich und somit als einen mit den Angriffspuncten der übrigen Kräfte in fester Verbindung stehenden Punct nimmt (\Go{or-1.2-s190}{§. 190}, I). Alsdann aber muss, wie bei einem einzigen festen Körper, die auf den Punct wirkende Kraft den übrigen das Gleichgewicht halten und folglich, in entgegengesetzter Richtung genommen, die Resultante der übrigen sein.

Um die Nothwendigkeit der zweiten Bedingung zu beweisen, setze man, die Linie, in welche die Richtungen der Kraft \(P\) am Puncte \(A\) und der Resultante \(R\) der übrigen fallen, sei nicht auf der Fläche normal, sondern beliebig gegen dieselbe geneigt. Den Punct dieser Linie, in welchem sie die Fläche schneidet, also den Punct der Fläche, über welchem sich \(A\) befindet, nehme man zum Angriffspuncte von \(R\), und zerlege hierauf \(R\) nach einer auf der Fläche normalen und einer die Fläche berührenden Richtung in die Kräfte \(R_1\) und \(R_2\). Nach denselben Richtungen zerlege man auch \(P\) in \(P_1\) und \(P_2\). Wie leicht ersichtlich, erhält man hierdnrch\Sic{60} zwei Paare einander gleicher und direct entgegengesetzter Kräfte \(P_1\) und \(R_1\), \(P_2\) und \(R_2\). Von diesen sind nun \(P_1\) und \(R_1\) normal auf der Fläche und daher im Gleichgewichte. Sollten mithin \(P\) und \(R\) sich das Gleichgewicht halten, so müssten es auch \(P_2\) und \(R_2\). Dieses ist aber nicht möglich, da der in der Fläche bewegliche Punct \(A\) und der Punct der Fläche selbst, über welchem ersterer liegt, den tangentiellen entgegengesetzten Richtungen, nach denen sie von \(P_2\) und \(R_2\) getrieben werden, gleichzeitig zu folgen, durch nichts gehindert werden; folglich u. s. w.

\SecKey{1.2-s192}§. 192. \Sp{Zusätze}. \emph{a}) Wenn zwischen den Kräften, welche auf den frei beweglichen Körper und den in seiner Oberfläche beweglichen Punct wirken, Gleichgewicht herrscht, so wird dieses nicht \NFolio{MB3}{288}unterbrochen, wenn wir \Sp{den Körper unbeweglich} werden lassen. Alsdann aber sind die an ihm angebrachten Kräfte von keiner Wirkung mehr, und wir erkennen daraus:

\emph{Wenn auf einen in einer unbeweglichen Fläche beweglichen Punet\Sic{61} eine die Fläche normal treffende Kraft wirkt, so ist der Punct im Gleichgewichte.}

Umgekehrt:

\emph{Bleibt ein auf einer unbeweglichen Fläche beweglicher und der Wirkung einer Kraft ausgesetzter Punct in Ruhe, so ist die Richtung der Kraft auf der Fläche normal.}

Denn lässt man die Fläche beweglich werden, so kann man das dadurch verloren gehende Gleichgewicht durch Kräfte, welche man an der Fläche anbringt, wieder herstellen (\Go{or-1.2-s190}{§. 190}, III). Dieses neue Gleichgewicht ist aber nach \Go{or-1.2-s191}{§. 191} nur dann möglich, wenn die auf den Punct wirkende Kraft die Fläche normal trifft.

\emph{b}) Wird umgekehrt, statt des Körpers, \Sp{der Punct unbeweglich} gesetzt, und somit die Beweglichkeit des Körpers dergestalt beschränkt, dass seine Oberfläche einem unbeweglichen Puncte \(A\) zu begegnen genöthigt ist, so ergibt sich auf ganz ähnliche Weise, wie im vorigen Falle, die zum Gleichgewichte der auf den Körper wirkenden Kräfte hinreichende und nothwendige Bedingung, dass die Kräfte eine durch den Punct \(A\) gehende und die Oberfläche daselbst normal treffende Resultante haben.

\emph{c}) Sind in der Oberfläche eines beweglichen Körpers \Sp{zwei oder mehrere bewegliche Puncte} \(A\), \(B\), \(\ldots\), und wirken auf jeden der Puncte eine Kraft, \(P\) auf \(A\), \(Q\) auf \(B\), \(\ldots\) und auf den Körper mehrere Kräfte, oder nur eine, oder auch gar keine Kraft, so wird zum Gleichgewichte erfordert, dass sämmtliche Kräfte sich ebenso, als wären ihre Angriffspuncte fest mit einander verbunden, das Gleichgewicht halten, und dass die Richtungen der auf die beweglichen Puncte wirkenden Kräfte die Oberfläche normal treffen.

Die Nothwendigkeit der ersten Bedingung leuchtet sogleich ein, wenn man die Puncte \(A\), \(B\), \(\ldots\) mit der Oberfläche sich fest vereinigen lässt; die Nothwendigkeit der zweiten erhellt aus Zusatz \emph{a}, wenn man die Puncte in der Oberfläche beweglich, den Körper selbst aber unbeweglich annimmt (\Go{or-1.2-s190}{§. 190}, II). Die zwei Bedingungen sind aber auch die einzigen, welche zum Gleichgewichte erfordert werden. Denn sind die auf den Körper wirkenden Kräfte mit den Kräften \(P\), \(Q\), \(\ldots\) an den beweglichen Puncten ebenso im Gleichgewichte, als wenn die Puncte an der Oberfläche fest wären, so müssen sich für erstere Kräfte den letzteren gleiche, direct entgegengesetzte und \NFolio{MB3}{289}auf Puncte des Körpers selbst wirkende Kräfte \(-P\), \(-Q\), \(\ldots\) substituiren lassen. Da nun der zweiten Bedingung zufolge \(P\), \(Q\), \(\ldots\) auf der Oberfläche normal sind, so herrscht nach \Go{or-1.2-s191}{§. 191} zwischen \(P\) und \(-P\) besonders, zwischen \(Q\) und \(-Q\) besonders etc., mithin zwischen sämmtlichen Kräften Gleichgewicht.

\emph{d}) Werden die \Sp{Puncte} \(A\), \(B\), \(\ldots\) \Sp{unbeweglich} angenommen, wird aber der Körper beweglich gelassen und mithin der Bedingung unterworfen, dass seine Fläche zwei oder mehreren unbeweglichen Pnncten\Sic{62} begegnet, so ist die einzige zum Gleichgewichte der auf den Körper wirkenden Kräfte nöthige Bedingung, dass es möglich sein muss, diese Kräfte in andere zu verwandeln, deren Richtungen die unbeweglichen Puncte treffen und daselbst auf der Oberfläche normal sind.

Diese Bedingung ist hinreichend, weil nach Zusatz \emph{b} keine der durch die Verwandlung erhaltenen normalen Kräfte Bewegung hervorbringen kann. Sie ist aber auch nöthig, weil, wenn man die Puncte wieder beweglich werden lässt, die Kräfte, welche nach \Go{or-1.2-s190}{§. 190}, III zur Erhaltung des Gleichgewichtes an den Puncten angebracht werden können, nach Zusatz \emph{c} auf der Fläche normal sein und, in entgegengesetzter Richtung genommen, mit den Kräften am Körper gleiche Wirkung haben müssen.

\emph{e}) Ist die Oberfläche des Körpers an einem oder mehreren unbeweglichen Puncten \Sp{verschiebbar}, und sind in derselben Fläche ein oder mehrere bewegliche Puncte, so ist es zum Gleichgewichte zwischen Kräften, welche an diesen beweglichen Puncten und an Puncten des Körpers selbst angebracht sind, nöthig und hinreichend, dass die Kräfte an den beweglichen Puncten die Fläche normal treffen, und dass diese Kräfte in Verbindung mit den auf den Körper unmittelbar wirkenden Kräften sich in andere verwandeln lassen, welche die Fläche in den unbeweglichen Puncten normal treffen.

Den Beweis hiervon übergehe ich, da er denen für die vorigen Fälle der Zusätze \emph{c} und \emph{d} ganz ähnlich ist. Ich kann aber nicht umhin, auf \Sp{geometrische Folgerungen} eigener Art aufmerksam zu machen, die sich aus diesem Satze ziehen lassen.

Sei die Oberfläche eines beweglichen Körpers durch einen unbeweglichen Punct \(A\) zu gehen genöthigt, und in ihr ein beweglicher Punct \(B\), auf welchen eine Kraft nach parallel bleibender Richtung wirke; am Körper selbst aber sei keine Kraft angebracht. Nach letzterem Satze wird nun beim Gleichgewichte der Körper und der in seiner Fläche bewegliche Punct \(B\) eine solche Lage einnehmen, dass die Richtung der Kraft auch durch \(A\) geht und in \(A\) \NFolio{MB3}{290}sowohl als in \(B\) die Fläche normal trifft. In eine solche Lage aber werden der Körper und der Punct \(B\) gewiss kommen, indem sonst die sich parallel bleibende Kraft ein Perpetuum mobile um den unbeweglichen Punct \(A\) erzeugen würde, welches nicht möglich ist. Dies führt zu dem Schlusse:

\emph{In einer jeden in sich zurückkehrenden stetig gekrümmten Fläche gibt es wenigstens ein Paar von Puncten, welches die Eigenschaft besitzt, dass eine durch sie gelegte Gerade die Fläche in beiden Puncten normal trifft.}

Beim Ellipsoid z. B. hat man drei solcher Paare von Puncten. Die sie verbindenden Linien sind die drei Hauptaxen; ausser ihnen gibt es keine andere die Fläche des Ellipsoids zweimal rechtwinklig schneidende Gerade.

Geht die Fläche eines Körpers durch zwei unbewegliche Puncte \(A\) und \(B\), und wirkt auf einen in ihr beweglichen Punct \(C\) eine Kraft nach einer sich parallel bleibenden und folglich mit \(AB\) stets denselben Winkel machenden Richtung, so ist diese Richtung, wenn der Körper in die Lage des Gleichgewichtes gekommen, in \(C\) auf seiner Fläche normal, liegt mit den durch \(A\) und \(B\) zu ziehenden Normalen in einer Ebene und trifft diese Normalen in einem und demselben Puncte. Da nun der Körper in die Gleichgewichtslage gewiss kommen wird, so folgern wir:

\emph{In einer in sich zurücklaufenden stetig gekrümmten Fläche ist es immer möglich, drei Puncte dergestalt zu bestimmen, dass die durch sie zu ziehenden Normalen in einer Ebene liegen und sich in einem Puncte schneiden, dass der gegenseitige Abstand zweier der drei Puncte von gegebener, die grösste Sehne der Fläche nicht überschreitender Grösse ist, und dass mit dieser Abstandslinie die Normale durch den dritten Punct einen gegebenen Winkel macht.}

Durch Annahme noch mehrerer unbeweglicher Puncte lassen sich noch einige andere Sätze dieser Art finden. Es wäre aber überflüssig, dieselben herzusetzen, da sie Jeder nach der durch die mitgetheilten gegebenen Anleitung leicht selbst wird entwickeln können.

\SecKey{1.2-s193}§. 193. Das \Go{or-1.2-s192}{§. 192}, \emph{d} und \emph{e} betrachtete Gleichgewicht eines Körpers, dessen Fläche durch mehrere unbewegliche Puncte zu gehen genöthigt ist, macht noch eine besondere Erörterung nöthig. Die Bedingung dieses Gleichgewichtes war, dass für die am Körper angebrachten Kräfte, --- zu denen in \Go{or-1.2-s192}{§. 192}, \emph{e} noch die zu rechnen sind, welche an den in der Oberfläche beweglichen Puncten wirken, --- dass für alle diese Kräfte ein System gleichwirkender Kräfte substituirt \NFolio{MB3}{291}werden konnte, deren Richtungen die Oberfläche normal in den unbeweglichen Puncten trafen. Sollen aber zwei an einem Körper angebrachte Systeme von gleicher Wirkung sein, so müssen zwischen den die Intensitäten und Richtungen der Kräfte bestimmenden Grössen sechs Gleichungen erfüllt sein (\Go{or-1.1-s66}{§. 66}, Zusätze). Soll folglich ein gegebenes System in ein anderes verwandelt werden, von dessen Kräften, deren Anzahl gleich \(n\) sei, die Richtungen gegeben sind, so ist dieses im Allgemeinen, wenn \(n>5\), immer möglich. Denn ist \(n=6\), so lassen sich die sechs unbekannten Intensitäten aus jenen sechs Gleichungen finden; ist aber \(n>6\), so kann man von \(n-6\) Kräften die Intensitäten willkürlich annehmen und damit die sechs übrigen bestimmen. Wenn dagegen \(n<6\), so können die \(n\) Intensitäten aus den sechs Gleichungen eliminirt werden, und es bleiben dann \(6-n\) Bedingungsgleichungen zurück, welche erfüllt sein müssen, wenn die Reduction des gegebenen Systems möglich sein soll.

Ist demnach die Fläche eines Körpers durch \(n\) unbewegliche Puncte zu gehen genöthigt, so können für \(n>5\) die auf den Körper wirkenden Kräfte immer in \(n\) andere die Fläche in den \(n\) Puncten normal treffende Kräfte verwandelt werden, deren Intensitäten für \(n=6\) bestimmte Werthe erhalten, für \(n>6\) aber zum Theil unbestimmt bleiben. Es herrscht folglich hier immer Gleichgewicht, welches auch die auf den Körper wirkenden Kräfte sein mögen; oder mit anderen Worten:

\emph{Ein Körper, dessen Oberfläche durch sechs oder mehrere unbewegliche Puncte zu gehen genöthigt ist, ist ebenfalls unbeweglich.}

Ist die Zahl \(n\) der unbeweglichen Puncte, und mithin der normalen Kräfte, kleiner als sechs, so müssen \(6-n\) Bedingungen zwischen den Richtungen dieser Kräfte und den Richtungen und Intensitäten der am Körper angebrachten Kräfte erfüllt werden, wenn letztere Kräfte auf erstere sollen reducirt werden können. In diesem Falle findet also nicht immer Gleichgewicht statt, d. h.:

\emph{Die Beweglichkeit eines Körpers ist nie völlig aufgehoben, wenn seine Oberfläche durch weniger als sechs unbewegliche Puncte zu gehen genöthigt ist.}

Werden die \(6-n\) Bedingungen erfüllt, und herrscht mithin Gleichgewicht, so erhalten die normalen Kräfte bestimmte Werthe.

Diese allgemeinen Sätze sind indessen mehreren \Sp{Ausnahmen} unterworfen. Denn zuerst kann in gewissen Fällen auch bei sechs und noch mehreren unbeweglichen Puncten Beweglichkeit stattfinden. Ist die Fläche eine Ebene, oder die Fläche einer Kugel, \NFolio{MB3}{292}oder allgemeiner eine Revolutionsfläche, oder ist sie eine Schraubenfläche, so kann die Anzahl der unbeweglichen Puncte jede beliebige sein, ohne dass die Beweglichkeit der Fläche aufgehoben wird; denn jede dieser Flächen ist in sich selbst verschiebbar. Analytisch gibt sich diese Beweglichkeit dadurch zu erkennen, dass die in beliebiger Zahl genommenen normalen Kräfte aus den vorhin gedachten sechs Gleichungen sich sämmtlich eliminiren lassen, und dadurch von diesen Kräften unabhängige Gleichungen hervorgehen, welche die Bedingungen des Gleichgewichtes zwischen den ursprünglich auf den Körper wirkenden Kräften angeben.

Sodann kann es geschehen, dass auch bei sechs oder weniger unbeweglichen Puncten einige oder alle der auf sie gerichteten normalen Kräfte ihren Intensitäten nach unbestimmt bleiben. Dieser Fall tritt dann ein, wenn von den sechs, fünf, vier, \(\ldots\) normalen Richtungen einige oder alle solche Lage haben, dass sich Kräfte angeben lassen, welche, nach ihnen wirkend, im Gleichgewichte sind. Denn liegen z. B. bei drei Puncten die zugehörigen Normalen \(\alpha\), \(\beta\), \(\gamma\) in einer Ebene und schneiden sich in einem Puncte, und hat man die gegebenen Kräfte auf drei nach \(\alpha\), \(\beta\), \(\gamma\) wirkende \(P\), \(Q\), \(R\) reduciren können, so sind mit ihnen die gleichfalls nach \(\alpha\), \(\beta\), \(\gamma\) gerichteten Kräfte
\[P+S.\sin\beta^{\wedge}\gamma,\quad Q+S.\sin\gamma^{\wedge}\alpha,\quad R+S.\sin\alpha^{\wedge}\beta\]
gleichwirkend, welches auch die Intensität von \(S\) sein mag, indem die drei mit \(S\) proportionalen Kräfte sich besonders das Gleichgewicht halten.

\SecKey{1.2-s194}§. 194. Auf die vorhergehenden Betrachtungen über das Gleichgewicht an einem \Sp{Körper} und mehreren mit ihm verbundenen, theils beweglichen, theils unbeweglichen \Sp{Puncten} lassen sich die nun folgenden Untersuchungen, welche das Gleichgewicht an \Sp{zwei oder mehreren} mit einander verbundenen \Sp{Körpern} zum Gegenstande haben, immer zurückführen. Denn um dies gleich an dem einfachsten Falle zu zeigen, wenn das System nur aus zwei sich mit ihren Flächen in einem Puncte berührenden frei beweglichen Körpern \(a\) und \(a'\) besteht, so kann diese Flächenberührung offenbar auch dadadurch\Sic{63} ausgedrückt werden, dass es einen Punct \(A\) geben soll, welcher in den Flächen beider Körper zugleich beweglich ist, einen Punct also, der, wenn wir uns ihn als ein nach allen Dimensionen unendlich kleines Körperchen denken, die Körper \(a\) und \(a'\) an der Stelle, an welcher sie ohne ihn zusammentreffen würden, um ein unendlich Geringes von einander getrennt erhält.

\NFolio{MB3}{293}Seien nun die auf die zwei Körper wirkenden Kräfte im Gleichgewichte, und lassen wir zuerst den \Sp{Zwischenpunct} \(A\), wie wir ihn nennen können, unbeweglich im Raume werden. Da hierdurch das Gleichgewicht nicht aufgehoben wird, und da die Körper nicht unmittelbar an einander, sondern an den unbeweglichen Punct \(A\) stossen und daher ausser aller Verbindung mit einander sind, so müssen (\Go{or-1.2-s192}{§. 192}, \emph{b}) die auf \(a\) wirkenden Kräfte sowohl, als die an \(a'\) angebrachten, eine in die gemeinschaftliche Normale der Flächen beider Körper fallende Resultante haben. Beide Resultanten aber müssen überdies einander gleich und entgegengesetzt sein, damit, wenn \(A\) wieder beweglich wird, statt dessen aber die gegenseitige Lage der Körper unveränderlich angenommen wird, die an ihnen, als an einem einzigen festen Körper, angebrachten Kräfte sich das Gleichgewicht halten.

Diese Bedingungen sind aber nicht allein nothwendig, sondern auch hinreichend. Denn haben die auf \(a\) wirkenden Kräfte eine in die Normale bei \(A\) fallende Resultante \(P\), die auf \(a'\) wirkenden eine der \(P\) gleiche und direct entgegengesetzte Resultante \(P'\), und bringt man hierauf am Zwischenpuncte \(A\) selbst zwei diesen Resultanten gleiche und entgegengesetzte Kräfte \(-P\) und \(-P'\) an, so halten diese letzteren einander das Gleichgewicht und können daher den Zustand des Systems nicht ändern. Da aber jetzt nach \Go{or-1.2-s191}{§. 191} \(P\) und \(-P\) für sich und ebenso \(P'\) und \(-P'\) besonders im Gleichgewichte sind, so ist auch das ganze System im Gleichgewichte.

\SecKey{1.2-s195}§. 195. Zwei einander gleiche und entgegengesetzte Kräfte, welche an zwei sich berührenden Körpern, die eine an dem einen, die andere an dem anderen Körper, im Berührungspuncte angebracht sind, und deren Richtungen in die gemeinschaftliche Normale daselbst fallen, wollen wir \Sp{Gegenkräfte} nennen. Zwei solcher Kräfte halten daher einander stets das Gleichgewicht, und wir können mit ihnen die vorhin erhaltenen \emph{Bedingungen für das Gleichgewicht zweier sich in einem Puncte berührender Körper} auch folgendergestalt ausdrücken:

\emph{Es muss möglich sein, im Berührungspuncte zwei Gegenkräfte von solcher Intensität anzubringen, dass an jedem Körper besonders zwischen den ursprünglich auf ihn wirkenden Kräften und der hinzugefügten Gegenkraft Gleichgewicht stattfindet.}

\SecKey{1.2-s196}§. 196. Auf ganz ähnliche Art lässt sich auch der allgemeinere Fall behandeln, wenn zwei Körper \(a\) und \(a'\) sich in zwei oder mehreren Puncten \(A\), \(B\), \(C\), \(\ldots\) berühren, und wenn zwischen den auf \NFolio{MB3}{294}sie wirkenden Kräften Gleichgewicht stattfinden soll. --- Man setze zuerst bei jeder Berührung einen Zwischenpunct hinzu und lasse diese Puncte im Raume unbeweglich werden. War nun anfangs Gleichgewicht vorhanden, so kann dieses hierdurch nicht verloren gehen; vielmehr muss jetzt an jedem der beiden Körper einzeln Gleichgewicht herrschen. Mithin (\Go{or-1.2-s192}{§. 192}, \emph{d}) müssen die auf \(a\) wirkenden Kräfte in andere \(P\), \(Q\), \(R\), \(\ldots\) und die auf \(a'\) wirkenden in andere \(P'\), \(Q'\), \(R'\), \(\ldots\) verwandelt werden können, deren Richtungen in die Normalen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) der Berührungspuncte \(A\), \(B\), \(C\), \(\ldots\) fallen; \(P\) und \(P'\) in die Normale \(\alpha\); \(Q\) und \(Q'\) in die Normale \(\beta\); u. s. w. Es müssen ferner, wenn wir die Unbeweglichkeit der Zwischenpuncte wieder aufheben, dagegen aber die gegenseitige Lage von \(a\) und \(a'\) unveränderlich annehmen, die ursprünglichen Kräfte, also auch diejenigen, auf welche sie reducirt worden, d. i. die nach \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) gerichteten Kräfte \(P\) und \(P'\), \(Q\) und \(Q'\), \(R\) und \(R'\), \(\ldots\), als beziehungsweise auf einen einzigen beweglichen Körper wirkend, im Gleichgewichte mit einander sein.

Bei Verwandlung der auf \(a\) ursprünglich wirkenden Kräfte in andere \(P\), \(Q\), \(R\), \(\ldots\) nach den Richtungen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), erhalten nun \(P\), \(Q\), \(R\), \(\ldots\) entweder nur auf eine Art bestimmbare Werthe, oder nicht. Ist Ersteres der Fall, so sind
\[P+P'=0,\quad Q+Q'=0,\quad \ldots,\]
d. h. je zwei nach derselben Normale \(\alpha\), \(\beta\), \(\ldots\) wirkende Kräfte sind für sich im Gleichgewichte, indem sonst, weil \(P\), \(Q\), \(\ldots\) \(P'\), \(Q'\), \(\ldots\) zusammen im Gleichgewichte, also \(P\), \(Q\), \(\ldots\) mit \(-P'\), \(-Q'\), \(\ldots\) gleichwirkend sein sollen, es gegen die Annahme auf zweierlei Weise möglich wäre, die ursprünglichen Kräfte an \(a\) in andere nach einerlei Richtungen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) zu verwandeln, nämlich das einemal in die Kräfte \(P\), \(Q\), \(\ldots\) und das anderemal in die davon verschiedenen Kräfte \(-P'\), \(-Q'\), \(\ldots\). Können dagegen eine oder etliche, z. B. zwei, von den Kräften \(P\), \(Q\), \(\ldots\), folglich auch eben so viele der mit ihnen nach denselben Richtungen gleichwirkenden \(-P'\), \(-Q'\), \(\ldots\) nach Willkür bestimmt werden, und nimmt man hierauf \(P\), \(Q\) nach Belieben und setzt
\[-P'=P,\quad -Q'=Q,\]
also
\[P+P'=0,\quad Q+Q'=0,\]
so müssen aus demselben Grunde, wie vorhin, wo alle Kräfte bestimmte Werthe hatten, auch \(-R'=R\), \(\ldots\), folglich \(R+R'=0\), \(\ldots\) sein.

Als nothwendige Bedingung für das Gleichgewicht zwischen \NFolio{MB3}{295}Kräften, die auf zwei sich in mehreren Puncten berührende Körper wirken, lässt sich daher jedenfalls folgende aufstellen:

\emph{Es muss möglich sein, an jedem Berührungspuncte zwei Gegenkräfte} (\Go{or-1.2-s195}{§. 195}) (\emph{\(-P\) und \(-P'\) an \(A\), \(-Q\) und \(-Q'\) an \(B\), \(\ldots\)}), \emph{von solcher Intensität anzubringen, dass an jedem der beiden Körper besonders zwischen den ursprünglichen und den jetzt an ihn hinzugefügten Kräften Gleichgewicht besteht.}

Aber auch umgekehrt:

\emph{Ist nach Hinzufügung von Gegenkräften jeder der beiden Körper für sich im Gleichgewichte, so müssen die Körper, durch Berührungen mit einander verbunden, auch ohne Gegenkräfte im Gleichgewichte sein.}

Denn das Gleichgewicht der mit einander verbundenen Körper, welches nach Hinzufügung der Gegenkräfte, wegen des dadurch bewirkten Gleichgewichtes jedes einzelnen, stattfinden muss, kann, wenn man die Gegenkräfte paarweise nach und nach wieder entfernt, nicht verloren gehen, da je zwei zusammengehörige derselben für sich im Gleichgewichte sind (\Go{or-1.2-s195}{§. 195}).

\Sp{Zusatz}. Man sieht leicht, wie die in \Go{or-1.2-s193}{§. 193} gemachten Bemerkungen auch hier ihre Anwendung finden. Berühren sich nämlich zwei Körper in sechs oder weniger Puncten, so haben die Intensitäten der Gegenkräfte im Allgemeinen bestimmte Werthe; unbestimmt bleiben sie bei \(7\), \(8\), \(\ldots\) Berührungen. Ferner sind die Körper bei \(5\), \(4\) \(\ldots\) Berührungen stets an einander verschiebbar, im Allgemeinen aber nicht mehr, wenn sie sich in sechs oder mehreren Puncten berühren, so dass, mit Ausnahme gewisser einfacher Formen der Oberflächen, bei \(6\), \(7\), \(\ldots\) Berührungen zum Gleichgewichte nur erfordert wird, dass sich die Kräfte an beiden Körpern ebenso, als wären sie nur an einem einzigen angebracht, das Gleichgewicht halten. Endlich können auch bei \(6\), \(5\), \(\ldots\) Berührungen die Gegenkräfte unbestimmt bleiben, und zwar dann, wenn die Normalen, nach denen sie gerichtet sind, eine solche Lage gegen einander haben, dass sich Kräfte angeben lassen, welche, nach diesen Normalen wirkend, sich das Gleichgewicht halten.

\SecKey{1.2-s197}§. 197. Wir haben bisher einen jeden der beiden sich in einem oder mehreren Puncten berührenden Körper als frei beweglich angenommen. Sei jetzt der eine von ihnen \Sp{unbeweglich}, und es erhellt ohne Weiteres, dass, jenachdem die auf den beweglichen Körper wirkenden Kräfte Bewegung zu erzeugen im Stande sind, oder nicht, weder im ersteren Falle die Bewegung gehemmt, noch die im letzteren herrschende Ruhe gestört wird, wenn wir, wie im Vorigen, \NFolio{MB3}{296}an den Berührungsstellen Zwischenpuncte einschieben, und diese mit dem unbeweglichen Körper fest verbunden annehmen. Die Bedingungen des Gleichgewichtes im vorliegenden Falle müssen daher ganz identisch sein mit denen (\Go{or-1.2-s192}{§. 192}, \emph{d}), welche stattfanden, wenn die Fläche des Körpers durch unbewegliche Puncte zu gehen genöthigt war.

Berührt demnach ein beweglicher Körper einen unbeweglichen in einem oder mehreren Puncten, so sind die auf ersteren wirkenden Kräfte nur dann und dann immer im Gleichgewichte, wenn es möglich ist, sie in andere zu verwandeln, welche die Oberfläche des Körpers in den Berührungspuncten normal treffen. --- Bei sechs und mehreren Berührungen ist diese Verwandlung im Allgemeinen immer ausführbar, und daher ein mit einem unbeweglichen in \(6\), \(7\), \(\ldots\) Puncten durch Berührung verbundener Körper ebenfalls unbeweglich.

\SecKey{1.2-s198}§. 198. Ausser der bisher betrachteten Flächenberührung gibt es noch einige andere Arten, nach denen zwei Körper in einem oder mehreren Puncten einander begegnen können. Denn ist jeder der beiden Körper nicht von einer einzigen sich stetig fortziehenden Fläche begrenzt, sondern ist er es von mehreren, und hat er somit \Sp{Kanten} und \Sp{Ecken}, so kann eine Begegnung der beiden Körper in einem Puncte auch darin bestehen, dass eine Ecke oder Kante des einen Körpers an eine Ecke, Kante oder Fläche des anderen trifft.

Ohne zu den ersten Principien wieder zurückzukehren, können wir die Bedingungen des Gleichgewichtes, die bei solchen Arten der Begegnung zweier Körper nöthig und hinreichend sind, auch unmittelbar aus den soeben bei der Flächenberührung gefundenen Bedingungen herleiten. Sind nämlich zwei bewegliche Körper auf beliebige Weise mit ihren Ecken, Kanten und Flächen verbunden, und herrscht zwischen den auf die Körper wirkenden Kräften Gleichgewicht, so wird dieses nicht unterbrochen werden, wenn wir die zusammentreffenden Ecken und Kanten um ein unendlich Weniges abstumpfen, oder, was dasselbe ist, wenn wir auf den Ecken unendlich kleine Kugeln und längs der Kanten cylinderförmige Körper von unendlich kleinem Durchmesser befestigen. Findet aber kein Gleichgewicht statt, so wird dasselbe durch Hinzufügung der Kügelchen und sehr dünnen Cylinder auch nicht hervorgebracht werden.

Durch diese hinzugesetzten Kügelchen und Cylinder wird aber das Zusammentreffen der Körper mit Ecken und Kanten auf die Flächenberührung zurückgeführt, und es wird nun auch hier die allgemeine Bedingung des Gleichgewichtes in \Go{or-1.2-s196}{§. 196} anwendbar, wonach \NFolio{MB3}{297}es möglich sein muss, in den Berührungspuncten Gegenkräfte von solcher Intensität anzubringen, dass an jedem der beiden Körper besonders Gleichgewicht entsteht. Nur haben wir in Betreff der Richtungen dieser Gegenkräfte wegen der zum Theil unendlich kleinen Dimensionen der bei der Berührung hinzugefügten Körper Einiges zu berücksichtigen.

1) Trifft eine \Sp{Kante oder Ecke} des einen Körpers \(a\) mit einer \Sp{Fläche} des anderen \(a'\) in einem Puncte zusammen, und wird hierauf längs der Kante ein unendlich dünner Cylinder, an die Ecke aber eine unendlich kleine Kugel gesetzt, so ist bei der dadurch bewirkten Flächenberührung die gemeinschaftliche Normale, oder die Linie, in welcher die Gegenkräfte wirken müssen, als Normale der Fläche des Körpers \(a'\) im Berührungspuncte, vollkommen bestimmt. Dasselbe gilt auch, wenn

2) eine \Sp{Kante} des einen Körpers einer \Sp{Kante} des anderen unter einem beliebigen Winkel begegnet. Denn zieht man durch den Punct der Begegnung eine auf beiden Kanten zugleich normal stehende Gerade, so ist es diese Gerade, und keine andere, welche auch in dem Berührungspuncte der Cylinder, womit die Kanten versehen werden, auf den Cylindern normal steht. Trifft aber

3) eine \Sp{Ecke} des einen Körpers auf eine \Sp{Kante} des anderen, so ist die Richtung der Gegenkräfte nicht vollkommen bestimmt. Denn heisst \(A\) der Punct, in welchem die Ecke der Kante begegnet, so kann die Berührung der an die Ecke zu setzenden kleinen Kugel mit dem längs der Kante zu befestigenden dünnen Cylinder in irgend einem Puncte des kleinen Kreises geschehen, in welchem der Cylinder von einer in \(A\) normal auf seine Axe oder die Kante gesetzten Ebene geschnitten wird. Die Normale im Berührungspuncte oder die Richtung der Gegenkräfte ist daher irgend ein Halbmesser dieses Kreises, d. h. irgend eine der die Kante in \(A\) rechtwinklig schneidenden Geraden.

4) Ganz unabhängig von der gegenseitigen Lage der Körper ist die Richtung der Gegenkräfte, wenn \Sp{Ecke} mit \Sp{Ecke} zusammentrifft. Denn hat man die beiden Ecken mit Kügelchen versehen und lässt diese, statt der Ecken, einander berühren, so kann die Normale derselben im Berührungspuncte, mithin auch die durch den Begegnungspunct der Ecken gelegte Linie für die Gegenkräfte, jede beliebige Richtung haben.

\SecKey{1.2-s199}§. 199. Nach diesen Erörterungen lässt sich nun das Gesetz des Gleichgewichtes bei zwei sich in einem oder mehreren Puncten auf beliebige Weise begegnenden Körpern mit denselben Worten, \NFolio{MB3}{298}wie in \Go{or-1.2-s196}{§. 196}, wo die Körper sich nur mit ihren Flächen berührten, ausdrücken, sobald nur der Begriff der Gegenkräfte etwas allgemeiner gefasst und unter ihnen überhaupt zwei einander gleiche Kräfte verstanden werden, die an der Stelle, wo zwei Körper sich in einem Puncte begegnen, die eine auf den einen, die andere auf den anderen Körper, nach entgegengesetzten Richtungen wirken, mit dem Zusatze, dass, wenn der Punct, in welchem der eine Körper von dem anderen getroffen wird, nicht eine Ecke oder sonst ein bestimmter Punct des Körpers ist, sondern in einer Kante oder überhaupt in einer bestimmten Linie, oder in einer Fläche desselben liegt und darin bei gegenseitiger Bewegung der Körper die Stelle wechseln kann, dass dann die Linie, in welche die Richtungen der Gegenkräfte fallen, auf dieser Kante oder Fläche normal ist. Auf solche Weise den Begriff der Gegenkräfte festgestellt, ist demnach Folgendes das allgemeine Resultat der bisherigen Untersuchungen:

\emph{Zwischen Kräften, welche auf zwei in einem oder in mehreren Puncten mit einander verbundene frei bewegliche Körper wirken, herrscht nur dann und dann immer Gleichgewicht, wenn sich in den Verbindungspuncten Gegenkräfte von solcher Intensität anbringen lassen, dass an jedem der beiden Körper besonders zwischen den ursprünglichen und den hinzugefügten Kräften Gleichgewicht stattfindet; oder, was auf dasselbe hinauskommt: wenn die Kräfte an dem einen der beiden Körper sich auf andere reduciren lassen, deren Richtungen die Begegnungspuncte treffen und daselbst bei Begegnungen von Flächen oder Kanten auf diesen Flächen oder Kanten normal sind, und wenn die Kräfte an beiden Körpern ebenso, als wenn sie auf einen einzigen wirkten, einander das Gleichgewicht halten.}

\emph{Ist der eine von beiden Körpern unbeweglich, so ist es für das Gleichgewicht hinreichend und nothwendig, dass die erste der zwei letzteren Bedingungen in Bezug auf den beweglichen Körper erfüllt wird.}

\SecKey{1.2-s200}§. 200. Eine etwas nähere Betrachtung verdient noch die \Sp{Natur der Gegenkräfte}. Da beim Gleichgewichte zwischen Kräften, welche auf zwei mit einander verbundene Körper wirken, an jedem derselben die ursprünglichen Kräfte mit den an ihm anzubringenden Gegenkräften im Gleichgewichte sein müssen, ohne diese aber im Gleichgewichte mit den ursprünglichen Kräften am anderen Körper sind, so wird von den an dem einen Körper anzubringenden Gegenkräften auf ihn dieselbe Wirkung, als von den zunächst auf den anderen Körper wirkenden Kräften, hervorgebracht. Man kann daher die Gegenkräfte auch als den Ausdruck des von \NFolio{MB3}{299}den Kräften des einen Körpers auf den anderen Körper bewirkten Einflusses betrachten.

Bei wirklichen und daher nicht absolut festen, sondern mehr oder weniger elastischen Körpern gibt sich dieser Einfluss durch eine, wenn auch oft nur äusserst geringe Veränderung in der gegenseitigen Lage ihrer Theilchen zu erkennen, indem sich die Theilchen bald etwas näher gebracht, bald etwas weiter von einander entfernt werden. Diese Veränderung ist an den Stellen selbst, wo die Körper mit einander verbunden sind, am grössten, ebenso, als wenn auf diese Stellen Kräfte wirkten, die das einemal eine Richtung von aussen nach innen, das anderemal von innen nach aussen haben. Man nennt eine solche Kraft im ersteren Falle Druck oder Pressung, im letzteren Spannung, oder begreift sie auch unter dem gemeinschaftlichen Namen \Sp{Pressung}, indem man Spannung als negative Pressung ansieht.

Indessen muss man sich wohl hüten, diese Pressungen mit den vorigen Gegenkräften als völlig identisch zu betrachten. Die Gegenkräfte ergaben sich nicht als wirklich vorhandene Kräfte, sondern wurden nur als Hülfskräfte eingeführt, um damit die Demonstrationen zu erleichtern und die Bedingungen des Gleichgewichtes einfacher darzustellen. Die Pressungen dagegen sind Kräfte, die sich beim Gleichgewichte ebenso, wie jede andere Kraft, durch Veränderung der gegenseitigen Lage der Theilchen der Körper, als wirklich vorhanden offenbaren, und die daher sowohl hinsichtlich ihrer Intensitäten, als ihrer Richtungen, jederzeit vollkommen bestimmt sind, während die Intensitäten der Gegenkräfte nur bei sechs oder weniger Flächenberührungen zweier Körper, um bloss dieser Art der Begegnung zu gedenken, bestimmte Werthe haben können (\Go{or-1.2-s196}{§. 196}, Zusätze).

\emph{Soviel ist gewiss, dass im Falle des Gleichgewichtes die Pressungen, welche ein Körper erleidet, eben so wohl als die an ihm anzubringenden Gegenkräfte, mit den ursprünglich auf ihn wirkenden Kräften im Gleichgewichte sein müssen.}

Sind folglich die Gegenkräfte nur auf eine Weise bestimmbar, wie dieses im Allgemeinen der Fall ist, wenn sich zwei Körper in sechs oder weniger Puncten berühren, so muss die auf jeden einzelnen Berührungspunct wirkende Pressung der ebendaselbst anzubringenden Gegenkraft gleich sein, indem sich sonst gegen die Hypothese in den Berührungspuncten noch andere Kräfte anbringen liessen, welche mit den ursprünglichen im Gleichgewichte wären.

Berühren sich aber zwei Körper in mehr als sechs Puncten, so \NFolio{MB3}{300}werden den sechs, zwischen den sieben oder mehreren Gegenkräften bestehenden Gleichungen die Pressungen, statt der Gegenkräfte substituirt, zwar ebenfalls Genüge leisten. Allein es muss bei elastischen Körpern eine hinreichende Anzahl noch anderer Gleichungen geben, aus denen in Verbindung mit den vorigen sechs die Pressungen insgesammt bestimmt werden können. Die Entwicklung dieser anderen Gleichungen gehört aber nicht für unseren gegenwärtigen Zweck, wo wir uns bloss mit vollkommen festen Körpern beschäftigen.

Allerdings kann man die Frage aufwerfen, ob nicht auch bei zwei sich in mehr als sechs Puncten berührenden absolut festen Körpern an den Berührungspuncten Pressungen von bestimmter Grösse stattfinden, und welches ihre Werthe seien. Indessen lässt sich auf diese Frage nicht mit Hülfe der Erfahrung und auch nicht mit Anwendung von Rechnung antworten, man müsste denn das Gesetz der Pressungen, welches bei elastischen Körpern obwaltet, auch bei vollkommener Festigkeit der Körper, als dem Grenzzustande der Elasticität, noch gelten lassen, oder irgend ein neues Gesetz zu Hülfe nehmen, dessen Gründe aber nur metaphysisch sein könnten.

Wie dem aber auch sein mag, so kann uns diese Unsicherheit in Bestimmung der Pressungen wenig kümmern, da wir es im Vorliegenden nicht mit eigentlichen Pressungen, sondern nur mit Hülfskräften zu thun haben, die aber inskünftige, um dem gewöhnlichen Sprachgebrauche nicht entgegen zu sein, statt Gegenkräfte, ebenfalls \Sp{Pressungen} genannt werden sollen.

\ShortRule
\Head{\HeadMark{1.2-h1425}{Gleichgewicht an einem nicht völlig frei beweglichen Körper}Gleichgewicht an einem nicht völlig frei beweglichen Körper.}
\SecKey{1.2-s201}§. 201. Die in dem Vorhergehenden entwickelte Theorie des Gleichgewichtes zweier mit einander verbundener Körper wollen wir schliesslich durch einige Beispiele erläutern. Dabei werden wir den einen der beiden Körper als unbeweglich annehmen, indem, wenn auch er beweglich ist, zum Gleichgewichte des Ganzen nur noch erfordert wird, dass die Kräfte an beiden Körpern, als auf einen einzigen wirkend, sich das Gleichgewicht halten (\Go{or-1.2-s199}{§. 199}).

Sei der bewegliche Körper mit dem unbeweglichen zuerst nur in einem Puncte verbunden. Welches nun auch diese Verbindung \NFolio{MB3}{301}sein mag, so ist die zum Gleichgewichte stets nöthige Bedingung, dass die an dem beweglichen Körper wirkenden Kräfte eine einzige den Punct treffende Resultante haben. Ist daher in Bezug auf drei coordinirte Axen das System der auf den Körper wirkenden Kräfte, wie im Früheren, durch \(A\), \(B\), \(C\), \(L\), \(M\), \(N\) gegeben, ist \((a, b, c)\) der Punct der Begegnung und \((U, V, W)\) die ihn treffende Resultante der Kräfte oder die Pressung daselbst, so hat man nach \Go{or-1.1-s69}{§. 69} die Gleichungen:
\[\begin{aligned} A&=U, & L&=bW-cV, \\ B&=V, & M&=cU-aW, \\ C&=W, & N&=aV-bU. \end{aligned}\]

Hieraus die auf die Pressung sich beziehenden Grössen \(U\), \(V\), \(W\) eliminirt, ergeben sich die Bedingungsgleichungen:
\[L=bC-cB,\quad M=cA-aC,\quad N=aB-bA,\]
oder einfacher:
\[L=0,\quad M=0,\quad N=0,\]
sobald der Punct der Begegnung zum Anfangspuncte der Coordinaten genommen wird. Die auf ihn ausgeübte Pressung aber ist \((A, B, C)\). Wenn nun

1) eine Ecke, oder überhaupt ein bestimmter Punct des beweglichen Körpers, mit einem bestimmten Puncte des unbeweglichen verbunden ist, oder, was auf dasselbe hinauskommt: wenn ein bestimmter Punct eines Körpers unbeweglich, der Körper selbst aber um ihn nach allen Richtungen drehbar ist, so kann die Richtung der Pressung jede beliebige sein (\Go{or-1.2-s198}{§. 198}, 4). Die drei erhaltenen Bedingungsgleichungen
\[L=0,\quad M=0,\quad N=0\]
sind daher in diesem Falle die einzigen, d. h.

\emph{Zum Gleichgewichte eines Körpers, der einen unbeweglichen Punct hat, ist es nöthig und hinreichend, dass in Bezug auf jede von drei sich in dem Puncte schneidenden und nicht in einer Ebene liegenden Axen das Moment der Kräfte Null ist.}

2) \emph{Ist die Beweglichkeit eines Körpers dadurch beschränkt, dass ein bestimmter Punct desselben in einer unbeweglichen Linie zu verharren, oder dass eine bestimmte Linie desselben einem unbeweglichen Puncte zu begegnen genöthigt ist, so wird zum Gleichgewichte erfordert, dass die Kräfte eine die Linie in dem Puncte rechtwinklig treffende Resultante haben} (\Go{or-1.2-s198}{§. 198}, 3).

Lässt man daher den Punct, wie vorhin, mit dem Anfangspuncte der Coordinaten, und die Linie, oder ihre Tangente in diesem Puncte, \NFolio{MB3}{302}wenn die Linie krumm ist, mit der Axe der \(x\) zusammenfallen, so ist bei Annahme eines rechtwinkligen Coordinatensystems die Resultante in der Ebene der \(yz\) enthalten, und daher \(U=0\). Hierdurch kommt, wegen \(A=U\), zu den vorigen drei Bedingungsgleichungen
\[L=0,\quad M=0,\quad N=0\]
noch die vierte
\[A=0,\]
d. h. \emph{es muss noch die Summe der nach der Linie, oder ihrer Tangente im Begegnungspuncte, geschätzten Kräfte Null sein.}

3) \emph{Ist ein bestimmter Punct eines Körpers in einer unbeweglichen Fläche beweglich, oder eine Fläche des Körpers einem unbeweglichen Puncte zu begegnen genöthigt, so muss die Resultante der Kräfte die Fläche im Begegnungspuncte normal treffen.}

Es muss folglich, wenn der Punct wiederum zum Anfangspuncte eines rechtwinkligen Coordinatensystems genommen, und wenn die Fläche von der Ebene der \(x\), \(y\) daselbst berührt wird, die Resultante in die Axe der \(z\) fallen, woraus \(U=0\) und \(V=0\) folgen. Ausser den obigen Bedingungsgleichungen
\[L=0,\quad M=0,\quad N=0,\]
müssen daher jetzt noch die zwei:
\[A=0,\quad B=0\]
erfüllt werden, d. h. \emph{es muss noch die Summe der Kräfte, nach irgend zwei in der Berührungsebene gezogenen und sich schneidenden Geraden geschätzt, beidemale Null sein.}

\SecKey{1.2-s202}§. 202. Wird ein Körper in zweien seiner Puncte \(F\) und \(F'\) an der Bewegung gehindert, so müssen beim Gleichgewichte sämmtliche Kräfte sich auf zwei diese Puncte treffende Kräfte zurückführen lassen. Nimmt man daher \(F'\) zum Anfangspuncte eines rechtwinkligen Coordinatensystems, \(F'F\) zur Axe der \(x\), setzt \(F'F=a\) und bezeichnet die auf \(F\) und \(F'\) gerichteten Resultanten oder die Pressungen, welche diese Puncte erleiden, durch \((U, V, W)\), \((U', V', W')\), so muss sein:
\[\left\{\begin{aligned} A&=U+U', & L&=0, \\ B&=V+V', & M&=-aW, \\ C&=W+W', & N&=aV. \end{aligned}\right.\tag{A}\]

Hieraus folgt:

1) Wenn \(F\) und \(F'\) völlig unbeweglich angenommen werden, so lässt sich über die Richtungen der Pressungen im Voraus nichts bestimmen, und es gibt daher zwischen \(U\), \(V\), \(W\), \(U'\), \(V'\), \(W'\) keine anderen \NFolio{MB3}{303}Relationen, als die, welche aus jenen Gleichungen selbst hervorgehen. Hieraus können aber blos \(V\), \(V'\), \(W\), \(W'\), d. i. die in \(F\) und \(F'\) auf \(FF'\) normalen Theile der Pressungen bestimmt werden; dagegen findet sich von den längs der Linie \(FF'\) selbst gerichteten Pressungen \(U\) und \(U'\) nur die Summe, \(U+U'=A\), und es bleibt \(L=0\), als die einzige von den Pressungen freie Gleichung, als Bedingung des Gleichgewichtes, zurück, woraus wir schliessen:

\emph{Zum Gleichgewichte eines an einer unbeweglichen Axe \((FF')\) befestigten Körpers ist es nöthig und hinreichend, dass das Moment der Kräfte in Bezug auf diese Axe Null ist.}

2) Ist nur der Punct \(F'\) unbeweglich, \(F\) aber in einer unbeweglichen Linie beweglich, und macht die in \(F\) an diese Linie gezogene Tangente mit den Coordinatenaxen die Winkel \(\alpha\), \(\beta\), \(\gamma\), so kommt, weil die Pressung \((U, V, W)\) auf der Linie normal sein muss, noch die Gleichung
\[U\cos\alpha+V\cos\beta+W\cos\gamma=0\]
hinzu. Hiermit erhalten wir zu der vorigen Bedingung des Gleichgewichtes \(L=0\), zwar keine neue, aber es hört nun die Unbestimmtheit von \(U\) und \(U'\) auf.

Doch ist hiervon der Fall auszunehmen, wenn \(\cos\alpha=0\) und daher die Linie auf \(FF'\) normal ist. Lassen wir alsdann grösserer Einfachheit willen die Tangente der Linie mit der Axe der \(y\) parallel sein, setzen also noch \(\cos\gamma=0\), so wird \(V=0\), und es entsteht noch die Bedingungsgleichung: \(N=0\); die Unbestimmtheit zwischen \(U\) und \(U'\) aber dauert fort, und wir folgern hieraus:

\emph{Ist ein Punct \(F'\) eines Körpers unbeweglich und ein anderer Punct \(F\) desselben in einer unbeweglichen Linie beweglich, deren Tangente \(FG\)} (vergl. \Go{or-fig-MB3_303.50}{Fig. 50}) \emph{auf \(F'F\) normal ist, so muss beim Gleichgewichte das Moment der auf den Körper wirkenden Kräfte sowohl rücksichtlich der Linie \(F'F\), als rücksichtlich der auf der Ebene \(F'FG\) in \(F'\) zu errichtenden Normalen \(F'H\) Null sein.}

\Figs{\OneFig{MB3_303.50}{50}}
Durch die Nullität des Momentes in Bezug auf \(FF'\) wird, wie in 1), die Drehung des Körpers um diese Axe aufgehoben. Es erhellt aber nicht sogleich, warum auch in Bezug auf \(F'H\) das Moment Null sein soll, da doch bei der Unbeweglichkeit der Linie, in welcher \(F\) beweglich ist, der Körper sich nicht um \(F'H\) drehen lässt, wenigstens nicht im Allgemeinen, sondern nur in dem speciellen Falle, wenn die Linie der Bogen eines aus \(F'\), als Mittelpunct, \NFolio{MB3}{304}mit dem Halbmesser \(F'F\) in der Ebene \(F'FG\) beschriebenen Kreises ist. Indessen kann man doch, wenn die Linie irgend eine andere Curve ist, die der Annahme gemäss von \(FG\) berührt wird, das bei dem Puncte \(F\) befindliche Element der Curve als das Element eines aus \(F'\) beschriebenen Kreises betrachten, und der Körper kann folglich jederzeit, wenn auch im Allgemeinen nur um ein unendlich Geringes, um \(F'H\) als Axe gedreht werden. --- Die Rechnung gibt uns daher ein genaueres Resultat, als wir erwartet hatten, indem sie den Körper selbst vor einer unendlich kleinen Drehung zu sichern sucht. Die Betrachtung von dergleichen unendlich kleinen Beweglichkeiten ist besonders in rein geometrischer Hinsicht von Interesse, und wir werden deshalb diesem Gegenstande späterhin (Kapitel V) eine specielle Untersuchung widmen.

3) Sind beide Puncte \(F\) und \(F'\) in gegebenen Linien beweglich, so hat man, wenn die Richtungen derselben bei \(F\) und \(F'\) durch die Winkel \(\alpha\), \(\beta\), \(\gamma\) und \(\alpha'\), \(\beta'\), \(\gamma'\) gegeben sind, nächst den sechs Gleichungen \((A)\), noch folgende zwei:
\[\begin{aligned} &U\cos\alpha+V\cos\beta+W\cos\gamma=0, \\ &U'\cos\alpha'+V'\cos\beta'+W'\cos\gamma\Sic{64}=0; \end{aligned}\]
und es lassen sich jetzt nicht nur sämmtliche Pressungen vollkommen bestimmen, sondern man erhält auch noch zu \(L=0\) eine neue Bedingungsgleichung. Sind z. B. \(F\) und \(F'\) in der Axe der \(x\), also in \(FF'\) selbst, beweglich, so werden \(U=0\), \(U'=0\), und daher \(A=0\) die neue Bedingung, d. h. die Summe der nach der Richtung von \(FF'\) geschätzten Kräfte muss Null sein.

Können die in der Axe der \(x\) befindlichen Puncte \(F\) und \(F'\) sich in Parallellinien mit der Axe der \(y\) bewegen, so sind die Pressungen parallel mit der Ebene der \(x\), \(z\), mithin \(V=0\) und \(V'=0\), und es werden damit \(B=0\), \(N=0\). In diesem speciellen Falle kommen also zu \(L=0\), statt einer, noch zwei Bedingungsgleichungen hinzu. Die Erfüllung der einen, \(B=0\), hebt die mit der Axe der \(y\) parallele Bewegung auf; durch die andere, \(N=0\), wird ähnlicherweise, wie in 2), eine hierbei noch mögliche unendlich kleine Drehung um die Axe der \(z\) gehindert.

4) Berührt der Körper mit beiden Puncten eine Ebene, z. B. die Ebene der \(x\), \(y\), so haben die Pressungen eine auf derselben normale Richtung; es werden folglich
\[U=0,\quad V=0,\quad U'=0,\quad V'=0,\]
und man erhält damit
\[A=0,\quad B=0,\quad L=0,\quad N=0,\]
als Bedingungen des Gleichgewichtes.

\SecKey{1.2-s203}\NFolio{MB3}{305}§. 203. Betrachten wir noch einen in drei Puncten \(F\), \(F'\), \(F''\) an seiner Bewegung gehinderten Körper. Seien diese Puncte: \((a, b, c)\), \((a', b', c')\), \((0, 0, 0)\), so dass \(F''\) der Anfangspunct der Coordinaten ist. Die Pressungen in \(F\), \(F'\), \(F''\) seien \((U, V, W)\), \((U', V', W')\), \((U'', V'', W'')\), und man hat alsdann nachstehende sechs Gleichungen:
\[\left\{\begin{aligned} A&=U+U'+U'', \\ B&=V+V'+V'', \\ C&=W+W'+W'', \\ L&=bW-cV+b'W'-c'V', \\ M&=cU-aW+c'U'-a'W', \\ N&=aV-bU+a'V'-b'U'. \end{aligned}\right.\tag{B}\]

\emph{Da sich aus ihnen allein die Pressungen nicht eliminiren lassen, so gibt es, wenn die drei Puncte unbeweglich sind, im Allgemeinen keine Bedingung des Gleichgewichtes, und der Körper ist ebenfalls unbeweglich}; was auch schon daraus erhellt, dass die bei zwei unbeweglichen Puncten noch übrig bleibende Axendrehung durch die Annahme eines dritten unbeweglichen Punctes ausserhalb der Axe vollkommen aufgehoben wird. --- Die Pressungen selbst bleiben zum Theil unbestimmt.

Lässt man die Puncte in gegebenen Linien beweglich sein, so kommen drei neue Gleichungen zwischen den neun Grössen \(U\), \(\ldots\), \(W''\) hinzu, und man hat somit neun Gleichungen, aus denen man diese neun Grössen, also die drei Pressungen ihrer Intensität und Richtung nach, bestimmen kann. Eine von den Pressungen freie Gleichung lässt sich aber damit noch nicht finden, und der Körper ist folglich auch jetzt noch unbeweglich.

Eine Ausnahme hiervon findet statt, wenn die drei Linien einander parallel sind, als wodurch der Körper selbst parallel mit ihnen beweglich wird. Lässt man sie z. B. parallel mit der Axe der \(z\) sein, so werden
\[W=0,\quad W'=0,\quad W''=0,\]
welches die Bedingung: \(C=0\) gibt, d. h. die Summe der nach den Richtungen der Parallellinien geschätzten Kräfte muss Null sein.

Wenn endlich der Körper mit den drei Puncten eine Ebene, es sei die der \(x\), \(y\), berührt, und folglich die Puncte in dieser Ebene beweglich sind, so hat man \(c=0\), \(c'=0\), und noch ausserdem, weil dann die Pressungen die Ebene normal treffen:
\[U=0,\quad U'=0,\quad U''=0,\quad V=0,\quad V'=0,\quad V''=0.\] \NFolio{MB3}{306}Hiermit finden sich aus den Gleichungen \((B)\) die Bedingungen:
\[A=0,\quad B=0,\quad N=0.\]
Die drei übrigen Gleichungen werden:
\[\begin{gathered} C=W+W'+W'', \\ L=bW+b'W',\quad M=-aW-a'W', \end{gathered}\]
und hieraus lassen sich die drei auf der Ebene normalen Pressungen \(W\), \(W'\), \(W''\) bestimmen.

Liegen die drei Puncte, in denen der Körper die Ebene der \(x\), \(y\) berührt, in einer Geraden, z. B. in der Axe der \(x\), so hat man noch \(b=0\) und \(b'=0\) zu setzen. Hierdurch verwandelt sich die zweite Gleichung für die Pressungen in eine vierte Bedingung für das Gleichgewicht: \(L=0\), d. h. es muss noch das Moment der Kräfte in Bezug auf die Gerade, in welcher die Puncte liegen, Null sein. Die drei Pressungen aber lassen sich aus den für sie noch übrig bleibenden zwei Gleichungen nicht mehr vollkommen bestimmen.

\SecKey{1.2-s204}§. 204. \Sp{Zusatz}. Wenn der Körper bloss parallel mit der Axe der \(z\) beweglich ist, so dass jeder Punct desselben eine Parallele mit dieser Axe beschreibt, so ist nach \Go{or-1.2-s203}{§. 203} \(C=0\) die Bedingung des Gleichgewichtes. Eben so ist \(A=0\) oder \(B=0\) die Bedingung, wenn der Körper bloss parallel mit der Axe der \(x\) oder der \(y\) fortgerückt werden kann.

Lässt sich der Körper bloss um die Axe der \(x\) drehen, so dass jeder seiner Puncte keine andere Linie, als einen Kreis um diese Axe beschreiben kann, so ist \(L=0\) die Bedingung des Gleichgewichtes (\Go{or-1.2-s202}{§. 202}); und auf gleiche Art ist \(M=0\) oder \(N=0\) die Bedingung, wenn der Körper nur um die Axe der \(y\) oder der \(z\) gedreht werden kann.

\emph{Den sechs Gleichungen}
\[A=0,\quad B=0,\quad C=0,\quad L=0,\quad M=0,\quad N=0\]
\emph{entsprechen daher resp. die Fortbewegungen des Körpers längs der Axen der \(x\), \(y\), \(z\) und die Drehungen um dieselben Axen dergestalt, dass wenn der Körper nur einer dieser sechs Bewegungen folgen kann, die derselben entsprechende Gleichung es ist, wodurch das Gleichgewicht der auf den Körper wirkenden Kräfte bedingt wird.}

Diese drei fortrückenden und drei drehenden Bewegungen sind von einander vollkommen unabhängig, d. h. man kann einen Körper mit einem oder mehreren anderen ganz oder zum Theil unbeweglichen Körpern immer so verbinden, dass er nur an einer dieser \NFolio{MB3}{307}sechs Bewegungen, oder an etlichen derselben, welche man will, Theil nehmen, keiner der übrigen aber folgen kann.

So wie nun, wenn der Körper nur einer einzigen der sechs Bewegungen fähig ist, die dieser Bewegung entsprechende Gleichung die Bedingung des Gleichgewichtes ist, so sind auch, wenn der Körper zwei oder mehrere der sechs Bewegungen zugleich annehmen kann, an den übrigen aber gehindert ist, die den möglichen Bewegungen entsprechenden Gleichungen die nöthigen und hinreichenden Bedingungen des Gleichgewichtes.

Berührt z. B. ein Körper in drei Puncten, welche nicht in einer Geraden liegen, eine unbewegliche Ebene und wird diese zur Ebene der \(x\), \(y\) genommen, so sind damit von den sechs Bewegungen aufgehoben: die mit der Axe der \(z\) parallele Fortrückung und die Drehungen um die Axen der \(x\) und der \(y\); dagegen kann der Körper noch parallel mit den Axen der \(x\) und der \(y\) bewegt und um die Axe der \(z\) gedreht werden. Von den sechs Gleichungen, welche beim Gleichgewichte eines vollkommen frei beweglichen Körpers erfüllt sein müssen, sind daher die drei:
\[C=0,\quad L=0,\quad M=0,\]
durch das Hinderniss, welches die Ebene der Bewegung des Körpers entgegenstellt, schon als erfüllt anzusehen, und es bleiben noch die drei:
\[A=0,\quad B=0,\quad N=0\]
als zu erfüllende Bedingungen übrig (vergl. \Go{or-1.2-s203}{§. 203}).

Ist nur ein Punct des Körpers unbeweglich, so kann, diesen Punct zum Anfangspuncte der Coordinaten genommen, der Körper um jede der drei Axen gedreht, aber keiner entlang verschoben werden. Die Bedingungen sind aber in diesem Falle:
\[L=0,\quad M=0,\quad N=0\]
(\Go{or-1.2-s201}{§. 201}).

Kann umgekehrt der Körper um keine Axe gedreht, aber nach jeder beliebigen Richtung parallel mit seiner anfänglichen Lage fortbewegt werden, so ergeben sich auf gleiche Art:
\[A=0,\quad B=0,\quad C=0,\]
als die Bedingungen des Gleichgewichtes.

\ShortRule
\NFolio{MB3}{308}\Head{\HeadMark{1.2-h1462}{Zweites Kapitel. Vom Gleichgewichte bei einer beliebigen Anzahl mit einander verbundener Körper}Zweites Kapitel.\NL Vom Gleichgewichte bei einer beliebigen Anzahl mit einander verbundener Körper.}
\SecKey{1.2-s205}§. 205. Durch die im ersten Kapitel entwickelte Theorie des Gleichgewichtes zwischen Kräften, welche auf \Sp{zwei} mit einander verbundene Körper wirken, sind wir genugsam vorbereitet, um sogleich zur Untersuchung der Bedingungen des Gleichgewichtes in dem ganz allgemeinen Falle übergehen zu können, wenn \Sp{eine beliebige Anzahl} mit einander verbundener Körper der Wirkung von Kräften unterworfen ist. Folgende Betrachtungen werden uns zu diesen Bedingungen hinführen.

1) Denken wir uns ein System von mehr als zwei Körpern \(a\), \(b\), \(c\), \(d\), \(\ldots\), von denen jeder, wie wir fürs erste annehmen wollen, frei beweglich ist und mit einem oder mehreren oder auch allen übrigen, sei es in einem oder in mehreren Puncten zusammentrifft. Mehrerer Gleichförmigkeit wegen wollen wir die Körper nur durch gegenseitiges Berühren ihrer Flächen mit einander verbunden annehmen, als worauf sich nach \Go{or-1.2-s198}{§. 198} alle übrigen Arten des Zusammentreffens zurückführen lassen. Endlich sollen an zwei, oder mehreren, oder allen Körpern Kräfte angebracht und soll das Ganze im Gleichgewichte sein.

2) Man bringe an den Stellen, in denen einer der Körper, \(a\), die anderen \(b\), \(c\), \(\ldots\) berührt, zwischen ihm und den anderen Körpern Zwischenpuncte \(A\), \(A'\), \(A''\), \(\ldots\) an (\Go{or-1.2-s194}{§. 194}), lasse diese unbeweglich werden und entferne hierauf den Körper \(a\). Das Gleichgewicht wird dadurch nicht verloren gehen, da durch die unbeweglich angenommenen Zwischenpuncte aller Einfluss von \(a\) auf \(b\), \(c\), \(\ldots\), und umgekehrt, aufgehoben ist.

3) Sei \(b\) einer der von \(a\) berührten Körper und \(A\) einer der zwischen \(a\) und \(b\) gesetzten Zwischenpuncte. Nach Wegnahme von \(a\) lasse man \(A\) in der Fläche von \(b\) beweglich werden. Geht hierdurch das Gleichgewicht verloren, so muss es möglich sein, an \(A\) eine das Gleichgewicht wieder herstellende Kraft \(P\) anzubringen (\Go{or-1.2-s190}{§. 190}, III), und diese Kraft muss auf der Fläche von \(b\) normal sein, \NFolio{MB3}{309}indem sonst, wenn \(b\) unbeweglich gesetzt würde, \(A\) auf \(b\) nicht in Ruhe bleiben könnte (\Go{or-1.2-s192}{§. 192}, \emph{a}). Auch kann man die Kraft \(P\) an der Fläche von \(b\) selbst, da, wo sich \(A\) befindet, anbringen und sodann den Zwischenpunct \(A\), als überflüssig, wegnehmen.

4) Man entferne demnach den unbeweglichen Zwischenpunct \(A\) und setze, wo nöthig, statt desselben eine auf \(b\) normale, das Gleichgewicht herstellende Kraft \(P\). Auf gleiche Weise entferne man nach und nach alle übrigen Zwischenpuncte \(A'\), \(A''\), \(\ldots\) und bringe statt ihrer an den Flächen von \(b\), \(c\), \(\ldots\), wo sie sich befanden, d. i. an den Berührungspuncten dieser Flächen mit \(a\), die zur Erhaltung des Gleichgewichtes nöthigen, auf den Flächen normalen Kräfte \(P'\), \(P''\), \(\ldots\) an.

5) Somit sind jetzt an dem Systeme von \(b\), \(c\), \(\ldots\) die ursprünglich auf diese Körper wirkenden Kräfte mit den hinzugefügten \(P\), \(P'\), \(\ldots\) im Gleichgewichte. Da nun bei dem Systeme sämmtlicher Körper \(a\), \(b\), \(c\), \(\ldots\) die ursprünglichen Kräfte an \(b\), \(c\), \(\ldots\) mit den Kräften an \(a\) im Gleichgewichte sind, so sind die Kräfte an \(a\) mit \(P\), \(P'\), \(\ldots\) gleichwirkend, und es muss \(a\) für sich ins Gleichgewicht kommen, wenn an ihm noch die Kräfte \(P\), \(P'\), \(\ldots\), nach entgegengesetzten Richtungen genommen, angebracht werden. Dies liefert uns folgendes Resultat:

Sind Kräfte, welche auf ein System sich berührender frei beweglicher Körper \(a\), \(b\), \(c\), \(\ldots\) wirken, im Gleichgewichte, so ist es möglich, an den Stellen, in denen irgend einer der Körper, \(a\), die übrigen \(b\), \(c\), \(\ldots\) berührt, Gegenkräfte (\Go{or-1.2-s195}{§. 195}) von solcher Intensität anzubringen, dass sowohl der Körper \(a\) für sich, als das System der einander berührenden Körper \(b\), \(c\), \(\ldots\) für sich, in den Zustand des Gleichgewichtes kommt.

6) Man bringe nun an dem Systeme von \(a\), \(b\), \(c\), \(d\), \(\ldots\), wie es ursprünglich gegeben war, diese Gegenkräfte wirklich an. Wegen des Gleichgewichtes, welches hierdurch das System von \(b\), \(c\), \(d\), \(\ldots\) für sich erlangt, kann man gleicher Weise an den Berührungsstellen eines dieser Körper \(b\) mit den übrigen \(c\), \(d\), \(\ldots\) solche Gegenkräfte hinzufügen, dass nächst \(a\) noch \(b\) für sich und das System von \(c\), \(d\), \(\ldots\) für sich im Gleichgewichte sind. Durch Wiederholung desselben Verfahrens an dem Systeme von \(c\), \(d\), \(\ldots\) kann man es ferner bewirken, dass ausser \(a\) und \(b\) noch \(c\) für sich und das System der noch übrigen Körper \(d\), \(\ldots\) für sich ins Gleichgewicht kommen, und kann diese Operation so lange fortsetzen, bis jeder Körper des anfänglichen Systems einzeln im Gleichgewichte ist. Alsdann sind nach und nach an allen Stellen, in denen zwei Körper des Systems sich berühren, und wo es nach 3) für nöthig zu erachten war, \NFolio{MB3}{310}Gegenkräfte hinzugesetzt worden, und man hat somit folgende, der in \Go{or-1.2-s196}{§. 196} für nur zwei Körper erhaltenen ganz analoge Bedingung für das Gleichgewicht des Systems gefunden:

\emph{Sollen Kräfte, welche auf ein System einander berührender und an sich frei beweglicher Körper wirken, einander das Gleichgewicht halten, so muss es möglich sein, an den Berührungsstellen der Körper Gegenkräfte von solcher Intensität anzubringen, dass an jedem Körper besonders die ursprünglichen Kräfte mit den an ihm angebrachten im Gleichgewichte sind.}

Dass diese \Sp{nothwendige} Bedingung des Gleichgewichtes auch stets \Sp{hinreichend} ist, wird ebenso, wie im \Go{or-1.2-s196}{§. 196} bewiesen. Lassen sich nämlich an dem Systeme der einander berührenden Körper solche Gegenkräfte hinzufügen, dass jeder einzelne Körper ins Gleichgewicht kommt, und somit auch das ganze System im Gleichgewichte ist, so muss das System auch ohne Anbringung von Gegenkräften im Gleichgewichte sein, da je zwei zusammengehörige Gegenkräfte für sich im Gleichgewichte sind, und daher jedes dieser Paare ohne Störung des Gleichgewichtes des Systems wieder entfernt werden kann.

\SecKey{1.2-s206}§. 206. \Sp{Nachträgliche Bemerkungen}. \emph{a}) Nachdem bei den Berührungsstellen von \(a\) mit \(b\), \(c\), \(\ldots\) unbewegliche Zwischenpuncte \(A\), \(A'\), \(\ldots\) eingeschoben, der Körper \(a\) abgesondert und hierauf \(A\) in der Fläche von \(b\) beweglich angenommen worden war, wurde im Falle, dass durch die Beweglichkeit von \(A\) das Gleichgewicht \Sp{verloren} ging, an \(A\) eine auf \(b\) normale, das Gleichgewicht wieder herstellende Kraft \(P\) angebracht.

Geht das Gleichgewicht dadurch, dass man \(A\) beweglich macht, \Sp{nicht verloren}, so können zwei Fälle eintreten. Denn entweder sind die noch übrigen unbeweglichen Puncte \(A'\), \(A''\), \(\ldots\) in solcher Anzahl und Lage vorhanden, dass keine auch noch so grosse an \(A\) angebrachte und auf \(b\) normal gerichtete Kraft Bewegung hervorbringen kann; oder es ist jede auch noch so geringe Intensität dieser Kraft vermögend, das bestehende Gleichgewicht aufzuheben. Letzterer Fall ereignet sich z. B. dann, wenn \(a\) nur einen der übrigen Körper berührt, und wenn die auf \(a\) ursprünglich wirkenden Kräfte für sich, also auch die ursprünglichen Kräfte an \(b\), \(c\), \(\ldots\) unter einander, im Gleichgewichte sind.

Im letzteren Falle ist daher die an \(A\) anzubringende Kraft nothwendiger Weise gleich Null; dagegen kann man im ersteren an \(A\) eine Kraft \(P\) von beliebiger Intensität setzen, und ebenso ist es \NFolio{MB3}{311}möglich, dass noch an einigen der übrigen Zwischenpuncte \(A'\), \(A''\), \(\ldots\), nachdem sie in den Flächen, welche sie berühren, beweglich gemacht worden, normale Kräfte \(P'\), \(P''\), \(\ldots\) von willkürlicher Intensität angebracht werden können.

Statt also nach \Go{or-1.2-s205}{§. 205} an denjenigen unter den Puncten \(A\), \(A'\), \(\ldots\), durch deren Beweglichmachung das Gleichgewicht noch nicht verloren geht, keine Kräfte anzubringen, kann man, grösserer Allgemeinheit willen, jedoch mit Ausnahme des letzteren der oben gedachten zwei Fälle, normale Kräfte \(P\), \(P'\), \(\ldots\) von willkürlicher Intensität auf sie wirken lassen und hiernach die zur Erhaltung des Gleichgewichtes nöthigen Intensitäten der Kräfte an den noch übrigen Puncten bestimmen. Bringt man hierauf sämmtliche Kräfte \(P\), \(P'\), \(\ldots\) an den Flächen von \(b\), \(c\), \(\ldots\) selbst, und an dem wieder hinzugefügten Körper \(a\) die direct entgegengesetzten \(-P\), \(-P'\), \(\ldots\) an, so wird nunmehr ebenso, wie vorhin, sowohl \(a\), als das System von \(b\), \(c\), \(\ldots\), jedes für sich, im Gleichgewichte erhalten. Auf gleiche Weise kann man auch hinsichtlich der an \(b\) und \(c\), \(d\), \(\ldots\) anzubringenden Gegenkräfte zu Werke gehen u. s. w. Die daraus zuletzt sich ergebende Bedingung für das Gleichgewicht des ganzen Systems aber ist mit der in \Go{or-1.2-s205}{§. 205} ausgesprochenen einerlei.

\emph{b}) In \Go{or-1.2-s205}{§. 205}, 4 wurde gezeigt, wie nach Wegnahme irgend eines der Körper, \(a\), von den übrigen \(b\), \(c\), \(\ldots\) diese übrigen ein System bilden, welches durch Anbringung der Kräfte \(P\), \(P'\), \(\ldots\) für sich ins Gleichgewicht kommt. Es kann aber auch geschehen, dass die nach Wegnahme von \(a\) übrig bleibenden Körper, statt eines, zwei oder mehrere Systeme ausmachen, welche vorher durch \(a\) zu einem einzigen vereinigt waren. Die Bündigkeit der nachfolgenden Schlüsse wird hierdurch keineswegs beeinträchtigt. Denn ebenso, wie vorhin, wird auch in diesen Fällen das Gleichgewicht bei jedem der einzelnen Systeme, welche nach Wegnahme von \(a\) entstehen, durch die unbeweglichen Puncte \(A\), \(A'\), \(\ldots\) und nach Absonderung dieser Puncte durch die normalen Kräfte \(P\), \(P'\), \(\ldots\) erhalten; an \(a\) selbst aber werden gleichfalls, wie vorhin, die ursprünglichen Kräfte mit \(-P\), \(-P'\), \(\ldots\) im Gleichgewichte sein.

\SecKey{1.2-s207}§. 207. In dem Bisherigen wurde jeder Körper des Systems als frei beweglich angenommen. Setzen wir jetzt, der in \Go{or-1.2-s205}{§. 205} betrachtete Körper \(a\) sei unbeweglich, und somit jeder der übrigen nur innerhalb gewisser Grenzen beweglich, so erhellt ebenso, wie dort, dass, wenn das System im Gleichgewichte ist, sich in den Berührungspuncten von \(a\) mit den übrigen Körpern \(b\), \(c\), \(\ldots\) normale Kräfte \(P\), \(P'\), \(\ldots\) an \(b\), \(c\), \(\ldots\) anbringen lassen, so dass diese Körper auch \NFolio{MB3}{312}nach Wegnahme von \(a\) in Ruhe bleiben. Ein Gleiches gilt, wenn mehrere Körper des Systems unbeweglich angenommen werden; auch kann man mehrere unbewegliche Körper immer als Theile eines einzigen unbeweglichen betrachten. Da nun die Kräfte \(-P\), \(-P'\), \(\ldots\), an dem unbeweglichen \(a\) angebracht, von keiner Wirkung sind, so findet die in \Go{or-1.2-s205}{§. 205} erhaltene nothwendige Bedingung des Gleichgewichtes auch bei der Unbeweglichkeit eines oder mehrerer Körper des Systems völlige Anwendung; und ebenso, wie zu Ende des \Go{or-1.2-s205}{§. 205}, wird auch für gegenwärtigen Fall bewiesen, dass diese nothwendige Bedingung zugleich hinreichend ist.

\emph{Mag also jeder Körper des Systems an sich frei beweglich, oder mögen einer oder etliche derselben unbeweglich sein, mögen sie ferner, wie bisher angenommen wurde, durch gegenseitige Berührung ihrer Flächen zusammenhängen, oder auf eine der anderen in} \Go{or-1.2-s198}{§. 198} \emph{bemerkten Arten mit einander verbunden sein} (\Go{or-1.2-s205}{§. 205}, 1), \emph{so besteht immer die nothwendige und hinreichende Bedingung des Gleichgewichtes in der Möglichkeit, in den Begegnungspuncten der Körper Gegenkräfte} (\Go{or-1.2-s199}{§. 199}) \emph{von solcher Intensität anzubringen, dass jeder bewegliche Körper für sich ins Gleichgewicht kommt.}

Endlich ist noch zu bemerken, dass auch hier, wie in \Go{or-1.2-s200}{§. 200}, die Gegenkräfte, wenn sie völlig bestimmte Werthe haben, die Pressungen ausdrücken, welche die Körper in den Begegnungspuncten auf einander ausüben.

\ShortRule
\Head{\HeadMark{1.2-h1482}{Gleichung der virtuellen Geschwindigkeiten bei mit einander verbundenen Körpern}Gleichung der virtuellen Geschwindigkeiten bei mit einander verbundenen Körpern.}
\SecKey{1.2-s208}§. 208. In dem ersten Theile der Statik (\Go{or-1.1-s178}{§. 178}) ist bewiesen worden, dass, wenn Kräfte, die auf einen frei beweglichen Körper wirken, im Gleichgewichte sind, bei einer unendlich kleinen Verrückung des Körpers die Summe der Producte aus jeder Kraft in die virtuelle Geschwindigkeit ihres Angriffspunctes jederzeit Null ist. Wir wollen nun die eben entwickelte Bedingung für das Gleichgewicht mehrerer mit einander verbundener Körper zunächst dazu benutzen, dass wir zeigen, wie jenes Princip \Sp{in völliger Allgemeinheit auch bei jedem dergleichen Systeme} Anwendung findet. In dieser Absicht werden wir die Gültigkeit des Princips zuerst für \Sp{zwei} in dem Begegnungspuncte zweier Körper angebrachte und sich immer das Gleichgewicht haltende Gegenkräfte darthun.

\NFolio{MB3}{313}1) Seien \(a\) und \(b\) zwei Körper, welche sich mit ihren Flächen in einem Puncte berühren. Heisse \(C\) (vergl. \Go{or-fig-MB3_313.51}{Fig. 51}) der Punct des Raumes, in welchem die Berührung stattfindet, und \(A\) und \(B\) seien die zwei in \(C\) zusammentreffenden Puncte in den Oberflächen der Körper \(a\) und \(b\), die gemeinschaftliche Normale der beiden Flächen in dem Berührungspuncte \(C\) heisse \(c\).

2) Werde nun das System der beiden Körper um ein unendlich Weniges verrückt, ohne dass sie sich zu berühren aufhören (\Go{or-1.2-s189}{§. 189}). Den Punct des Raumes, in welchem jetzt die Berührung geschieht, nenne man \(C'\), und die jetzige Normale in der Berührung sei \(c'\). Die beiden Puncte \(A\) und \(B\) in den Oberflächen, welche vorher mit \(C\) zusammentrafen, werden jetzt nicht mehr, wenigstens im Allgemeinen nicht mit \(C'\) coïncidiren, weil sich die eine Fläche an der anderen zugleich verschoben haben kann. Seien daher \(A'\) und \(B'\) die Stellen des Raumes, welche nunmehr die Puncte \(A\) und \(B\) der Oberflächen einnehmen.

\Figs{\OneFig{MB3_313.51}{51}}
3) Weil hiernach \(A'\) und \(B'\) in den Flächen unendlich nahe bei dem Berührungspuncte \(C'\) der letzteren nach der Verrückung liegen, so ist der Winkel der Geraden \(A'B'\) mit \(c'\) unendlich nahe ein rechter; und weil \(c'\) mit \(c\) nur einen unendlich kleinen Winkel macht, so ist auch der Winkel von \(A'B'\) mit \(c\) von einem rechten unendlich wenig verschieden. Sind folglich \(F\) und \(G\) die rechtwinkligen Projectionen von \(A'\) und \(B'\) auf \(c\), so ist \(FG\) als verschwindend oder Null gegen \(A'B'\) und gegen die anderen kleinen Grössen, wodurch die Verrückung bestimmt wird, zu betrachten.

4) Lassen wir nun auf die in \(C\) anfangs coïncidirenden Puncte \(A\) und \(B\) der Körper zwei einander gleiche Kräfte nach entgegengesetzten in die Normale \(c\) fallenden Richtungen wirken. Diese Kräfte, welche \(P\) und \(-P\) heissen, halten sich nach \Go{or-1.2-s195}{§. 195} das Gleichgewicht. Die virtuellen Geschwindigkeiten ihrer Angriffspuncte, d. i. die Verrückungen \(AA'\) und \(BB'\) dieser Puncte, projicirt auf die Richtungen der Kräfte, sind \(CF\) und \(CG\); folglich die Summe der Producte aus den Kräften in die virtuellen Geschwindigkeiten gleich
\[CF.P-CG.P=GF.P=0.\]

5) \emph{Hiermit ist das Princip der virtuellen Geschwindigkeiten für das Gleichgewicht zweier bei der Flächenberührung anzubringenden} \NFolio{MB3}{314}\emph{Gegenkräfte erwiesen. Ganz auf eben die Art wird es für zwei Gegenkräfte dargethan, die beim Zusammentreffen einer Fläche mit einer Linie oder mit einem Puncte, oder bei der Begegnung zweier Linien wirksam sind.}

Denn in allen diesen Fällen hat die Normallinie bei der Berührung, als in welche die Richtungen der Gegenkräfte fallen, eine durch die Elemente der Berührung vollkommen bestimmte Lage, und es wird wie vorhin gezeigt, dass die zwei anfänglich zusammenfallenden Puncte \(A\) und \(B\) nach einer unendlich kleinen Verrückung in eine Lage kommen, bei welcher ihre gegenseitige nach der Normallinie geschätzte Entfernung von einer höheren Ordnung ist.

6) Was den Fall anlangt, wenn ein bestimmter Punct \(B\) des einen Körpers in einer bestimmten Linie des anderen beweglich ist, so heisse \(A\) der Punct der Linie, wo sich \(B\) befindet. Gelangen nun nach der Verrückung beider Körper \(A\) nach \(A'\) und \(B\) nach \(B'\), so ist \(A'B'\) ein Element der Linie in ihrer zweiten Lage und steht daher auf der durch \(A'\) gelegten Normalebene dieser Linie, folglich auch auf der Normalebene durch den Punct \(A\) der Linie in ihrer ersten Lage, unendlich nahe rechtwinklig, und die rechtwinklige Projection von \(A'B'\) auf jede in dieser letzteren Normalebene durch \(A\) gezogene Gerade ist von der zweiten, oder einer höheren Ordnung. Da nun von zwei auf \(A\) und \(B\) wirkenden Gegenkräften die Richtungen immer in irgend einer der durch \(A\) auf die Curve zu setzenden Normallinien liegen müssen, so ist auch in diesem Falle die Projection von \(A'B'\) auf die Richtung der Gegenkräfte jederzeit von einer höheren Ordnung, als der ersten, woraus das Uebrige, wie in 4), folgt.

7) Sind endlich \(A\) und \(B\) zwei unzertrennliche Puncte zweier Körper, so coïncidiren nach der Verrückung auch \(A'\) und \(B'\). Welches daher auch die ohne Weiteres hier noch unbestimmt bleibende Richtung der Gegenkräfte sein mag, so fallen die Projectionen von \(A'\) und \(B'\) auf diese Richtung immer zusammen, und das Princip ist folglich auch hier gültig.

\SecKey{1.2-s209}§. 209. Seien wiederum zwei an sich frei bewegliche Körper \(a\) und \(b\) in einem Puncte mit einander verbunden; treffe daselbst der Punct \(A\) von \(a\) mit dem Puncte \(B\) von \(b\) zusammen, und die Art der Verbindung sei irgend eine der vorhin aufgezählten. Auf die Puncte \(A_1\), \(A_2\), \(\ldots\) des \(a\) wirken die Kräfte \(P_1\), \(P_2\), \(\ldots\) und auf die Puncte \(B_1\), \(B_2\), \(\ldots\) des \(b\) die Kräfte \(Q_1\), \(Q_2\), \(\ldots\) und das System beider Körper sei im Gleichgewichte. Seien, wie hierzu erfordert wird, \(P\) und \(Q\) die zwei in \(A\) und \(B\) anzubringenden Gegenkräfte, so dass \NFolio{MB3}{315}jedes der drei Systeme: 1) \(P\), \(P_1\), \(P_2\), \(\ldots\), 2) \(Q\), \(Q_1\), \(Q_2\), \(\ldots\), 3) \(P\), \(Q\) für sich im Gleichgewichte ist. Wird nun der eine der beiden Körper beliebig, und der andere auf irgend eine Weise so verrückt, wie es seine Verbindungsart mit dem ersteren zulässt, und bezeichnen \(p\), \(p_1\), \(p_2\), \(\ldots\), \(q\), \(q_1\), \(q_2\), \(\ldots\) die dabei stattfindenden virtuellen Geschwindigkeiten der Angriffspuncte \(A\), \(A_1\), \(A_2\), \(\ldots\), \(B\), \(B_1\), \(B_2\), \(\ldots\), so ist nach \Go{or-1.1-s178}{§. 178}
\[\begin{aligned} &Pp+P_1p_1+P_2p_2+\ldots=0, \\ &Qq+Q_1q_1+Q_2q_2+\ldots=0, \end{aligned}\]
und
\[0=Pp+Qq,\]
weil \(Q=-P\), und nach \Go{or-1.2-s208}{§. 208} für jede Verbindungsart \(p=q\) ist. Addirt man aber diese drei Gleichungen, so kommt:
\[P_1p_1+P_2p_2+\ldots+Q_1q_1+Q_2q_2+\ldots=0.\]

\emph{Hierdurch ist die Richtigkeit des Princips für zwei sich in einem Puncte begegnende Körper bewiesen.}

Sind zwei oder mehrere Puncte \(A\), \(A'\), \(\ldots\) des einen Körpers mit eben so vielen \(B\), \(B'\), \(\ldots\) des anderen auf irgend eine Weise verbunden, \(A\) mit \(B\), \(A'\) mit \(B'\), \(\ldots\) und sind resp. \(P\), \(P'\), \(\ldots\), \(Q\), \(Q'\), \(\ldots\) die an ihnen beim Gleichgewichte anzubringenden Gegenkräfte; \(p\), \(p'\), \(\ldots\), \(q\), \(q'\), \(\ldots\) aber die virtuellen Geschwindigkeiten der Puncte, so führt die Bedingung, dass an jedem Körper die ursprünglichen Kräfte mit den hinzugesetzten Gegenkräften im Gleichgewichte sein müssen, zu den zwei Gleichungen:
\[\begin{aligned} &Pp+P'p'+\ldots+P_1p_1+P_2p_2+\ldots=0, \\ &Qq+Q'q'+\ldots+Q_1q_1+Q_2q_2+\ldots=0. \end{aligned}\]

Aus gleichem Grunde, wie vorhin, ist nun auch hier
\[Pp+Qq=0,\]
und ebenso
\[P'p'+Q'q'=0,\quad \ldots\]
und man gelangt daher durch Addition der beiden Gleichungen zu derselben Gleichung der virtuellen Geschwindigkeiten, wie vorhin.

Ist einer der beiden Körper, z. B. \(b\), unbeweglich, so sind \(q\), \(q'\), \(\ldots\), \(q_1\), \(q_2\), \(\ldots\) gleich Null. Hiermit wird die zweite jener Gleichungen von selbst erfüllt. Weil aber stets \(p=q\), \(p'=q'\), \(\ldots\), so sind auch \(p\), \(p'\), \(\ldots\) gleich Null. Hierdurch reducirt sich die erste Gleichung auf
\[P_1p_1+P_2p_2+\ldots=0,\]
und drückt somit das Princip der virtuellen Geschwindigkeiten für die zuletzt gemachte Annahme aus.

\SecKey{1.2-s210}\NFolio{MB3}{316}§. 210. Auf ganz ähnliche Art lässt sich die Gültigkeit des Princips auch für ein System \Sp{von drei oder mehreren} mit einander verbundenen frei beweglichen Körpern darthun. Zuerst nämlich wird für jeden Körper besonders die Gleichung der virtuellen Geschwindigkeiten für das Gleichgewicht zwischen den ursprünglich auf ihn wirkenden Kräften und den an ihm in den Begegnungspuncten mit den übrigen Körpern anzubringenden Gegenkräften (\Go{or-1.2-s207}{§. 207}) aufgestellt. Man addirt hierauf alle diese Gleichungen, und weil je zwei zu derselben Begegnung gehörige Gegenkräfte für sich im Gleichgewichte sind, so werden sich in der erhaltenen Summe je zwei Glieder, welche zwei zusammengehörige Gegenkräfte enthalten, für sich aufheben, und mithin nur die von den ursprünglichen Kräften herrührenden Glieder zurückbleiben. Die Summe dieser Glieder, d. h. die Summe der Producte aus jeder ursprünglichen Kraft in die virtuelle Geschwindigkeit ihres Angriffspunctes, wird folglich auch hier Null sein.

Sind unter den Körpern des Systems einer oder etliche unbeweglich, so ändert sich der Gang des eben angedeuteten Beweises nur dahin ab, dass man bloss für die beweglichen Körper Gleichungen aufstellt und in diesen Gleichungen die Glieder weglässt, welche die Gegenkräfte enthalten, die an den beweglichen Körpern bei den Begegnungsstellen mit den unbeweglichen anzubringen sind, indem, wie schon in \Go{or-1.2-s209}{§. 209} bemerkt worden, an diesen Stellen die virtuellen Geschwindigkeiten jederzeit Null sind. In der Summe aller Gleichungen heben sich dann die von den Begegnungen je zweier beweglicher herrührenden Glieder ebenso, wie vorhin, paarweise auf, und man kommt wiederum zu dem Resultate, dass die Summe der in ihre virtuellen Geschwindigkeiten multiplicirten Kräfte bei jeder möglichen unendlich kleinen Verrückung des Systems Null ist.

\emph{Hiermit ist das Princip für alle möglichen Arten bewiesen, nach denen Körper in beliebiger Anzahl durch unmittelbare Begegnung mit einander verbunden sein können. Selbst biegsame Linien oder Fäden und biegsame Flächen sind davon nicht ausgeschlossen, da man eine dergleichen Linie oder Fläche als ein System unendlich kleiner unbiegsamer mit einander verbundener Körper betrachten kann.}

\SecKey{1.2-s211}§. 211. Es ist noch übrig, den umgekehrten Satz zu beweisen:

\emph{Wenn bei jeder, der Verbindungsweise der Körper nicht widerstreitenden Verrückung die Gleichung der virtuellen Geschwindigkeiten erfüllt wird, so sind die Kräfte im Gleichgewichte.}

\NFolio{MB3}{317}Dieser Beweis kann nach \Sp{Laplace}\Fn{Traité de mécanique céleste, tome I, livre I, Chap. III.} und \Sp{Poisson}\Fn{Traité de mécanique, sec. édit., tome I, Art. 336.} also geführt werden.

Wäre bei jeder möglichen Verrückung des Systems
\[P_1p_1+P_2p_2+\ldots=0,\]
fände aber demungeachtet Bewegung statt und fingen dieser zufolge die Angriffspuncte \(A_1\), \(A_2\), \(\ldots\) sich nach den Richtungen \(A_1B_1\), \(A_2B_2\), \(\ldots\) zu bewegen an, so müsste es möglich sein, nach den entgegengesetzten Richtungen \(B_1A_1\), \(B_2A_2\), \(\ldots\) Kräfte von passenden Intensitäten \(Q_1\), \(Q_2\), \(\ldots\) an \(A_1\), \(A_2\), \(\ldots\) anzubringen, wodurch diese Bewegungen aufgehoben und Gleichgewicht herbeigeführt würde. Bezeichnen daher \(q_1\), \(q_2\), \(\ldots\) die bei irgend einer Verrückung des Systems nach den Richtungen von \(Q_1\), \(Q_2\), \(\ldots\) geschätzten Wege von \(A_1\), \(A_2\), \(\ldots\), so müsste, wegen des Gleichgewichtes zwischen \(P_1\), \(P_2\), \(\ldots\) und \(Q_1\), \(Q_2\), \(\ldots\),
\[P_1p_1+P_2p_2+\ldots+Q_1q_1+Q_2q_2+\ldots=0\]
sein, mithin auch wegen der vorausgesetzten Gleichung:
\[Q_1q_1+Q_2q_2+\ldots=0.\]

Dieses ist aber nicht möglich. Denn wählen wir zu den unendlich kleinen Verrückungen von \(A_1\), \(A_2\), \(\ldots\) die Linien selbst, welche diese Puncte nach den Richtungen \(A_1B_1\), \(A_2B_2\), \(\ldots\) wegen des nicht stattfindenden Gleichgewichtes im ersten Zeitelemente beschreiben sollen, so sind die virtuellen Geschwindigkeiten \(q_1\), \(q_2\), \(\ldots\) mit diesen Linien identisch und haben direct entgegengesetzte Richtungen von \(Q_1\), \(Q_2\), \(\ldots\) Mithin wäre dann jedes der Producte \(Q_1q_1\), \(Q_2q_2\), \(\ldots\) negativ, oder doch ein Theil derselben negativ, und die übrigen Null, jenachdem entweder alle Angriffspuncte, oder nur etliche derselben sich zu bewegen anfingen. Die Summe dieser Producte könnte folglich nicht Null sein.

So einfach dieser Beweis auch ist, so scheint er mir doch in der \Sp{Statik} nicht wohl zulässig, indem der dabei gleich anfangs zu Hülfe genommene Satz erst in der \Sp{Dynamik} volle Evidenz erhalten kann, wo nicht bloss Kräfte und deren Angriffspuncte, sondern auch die von den ersteren hervorgebrachten Geschwindigkeiten der letzteren in Betracht kommen. Es dürfte daher nicht überflüssig sein, wenn ich einen Beweis hinzufüge, der, wenn gleich weniger einfach, doch dieses für sich hat, dass er bloss auf den bisher angewendeten Grundsätzen beruht.

\SecKey{1.2-s212}\NFolio{MB3}{318}§. 212. Man denke sich ein System von \(n\) beweglichen Körpern \(a\), \(b\), \(c\), \(\ldots\), die mit einander und, wenn man will, noch mit anderen unbeweglichen Körpern auf beliebige Weise verbunden sind. Auf diese Körper wirken die Kräfte: \(P_1\), \(P_2\), \(\ldots\), \(Q_1\), \(Q_2\), \(\ldots\), \(R_1\), \(R_2\), \(\ldots\), und \(p_1\), \(p_2\), \(\ldots\), \(q_1\), \(q_2\), \(\ldots\), \(r_1\), \(r_2\), \(\ldots\) seien die virtuellen Geschwindigkeiten der Angriffspuncte der Kräfte. Von diesem Systeme wollen wir nun der Reihe nach folgende Sätze beweisen:

\SecKey{1.2-i1508}I. \emph{Wirken nur auf einen Körper \(a\) des Systems Kräfte \(P_1\), \(P_2\), \(\ldots\) und ist}
\[\sum P_1p_1=0,\]
\emph{so herrscht Gleichgewicht.}

\Sp{Beweis}. Die Kräfte \(P_1\), \(P_2\), \(\ldots\) sind entweder für sich im Gleichgewichte, d. h. auch dann noch, wenn \(a\) von den übrigen Körpern isolirt wird; oder sie lassen sich auf eine Kraft \(P\), oder auf zwei nicht weiter reducirbare Kräfte \(P\), \(Q\) zurückführen.

Im ersten Falle ist der zu erweisende Satz für sich klar.

Im zweiten Falle hat man bei jeder möglichen Verrückung des Körpers \(a\), wenn er ganz frei ist (\Go{or-1.1-s178}{§. 178}), und folglich auch, wenn er durch unbewegliche Körper an seiner Beweglichkeit zum Theil gehindert ist:
\[\sum P_1p_1=Pp,\]
folglich \(p=0\); d. h. der Angriffspunct \(A\) der Kraft \(P\), --- ein Punct des Körpers \(a\), --- ist entweder unbeweglich, oder in einer unbeweglichen, auf der Richtung von \(P\) normalen Linie oder Fläche beweglich. Die Kraft \(P\) kann folglich niemals den Punct \(A\) (\Go{or-1.2-s192}{§. 192}, \emph{a}), also auch nicht das System in Bewegung setzen; mithin können es auch nicht die mit \(P\) gleichwirkenden \(P_1\), \(P_2\), \(\ldots\),

Im dritten Falle ist
\[\sum P_1p_1=Pp+Qq,\]
und daher
\[Pp+Qq=0.\]
Man nehme den Angriffspunct \(B\) der Kraft \(Q\) unbeweglich an, so wird \(q=0\), folglich auch \(p=0\), d. h. die Kraft \(P\), welche von den zweien \(P\) und \(Q\), bei der angenommenen Unbeweglichkeit von \(B\), allein noch thätig sein kann, vermag keine Bewegung zu erzeugen (2. Fall). Es muss mithin möglich sein, an \(B\) eine Kraft \(Q'\) anzubringen, welche, wenn \(B\) wieder beweglich gesetzt und \(Q\) weggelassen wird, der \(P\) das Gleichgewicht hält (\Go{or-1.2-s190}{§. 190}, III). Hiernach ist
\[Pp+Q'q'=0\]\Sic{65} \Go{or-1.2-s210}{§. 210}), folglich
\[Qq-Q'q'=0.\] \NFolio{MB3}{319}Da nun \(Q\) und \(-Q'\) auf einen und denselben Punct \(B\) wirken und daher auf eine einzige Kraft reducirt werden können, so halten sie in Folge letzterer Gleichung einander das Gleichgewicht (2. Fall); mithin sind auch \(P\), \(Q'\), \(Q\), \(-Q'\), d. i. \(P\) und \(Q\), also auch die damit gleichwirkenden \(P_1\), \(P_2\), \(\ldots\) im Gleichgewichte.

II. \emph{Wenn auf zwei Körper \(a\) und \(b\) des Systems resp. die Kräfte \(P_1\), \(P_2\), \(\ldots\) und \(Q_1\), \(Q_2\), \(\ldots\) wirken, und}
\[\sum P_1p_1+\sum Q_1q_1=0\]
\emph{ist, so herrscht Gleichgewicht.}

\Sp{Beweis}. Man nehme \(b\) unbeweglich an, so werden \(q_1\), \(q_2\), \(\ldots\) gleich Null, und die Gleichung reducirt sich auf \(\sum P_1p_1=0\); mithin findet dann Gleichgewicht statt \Go{or-1.2-i1508}{(I)}. Setzt man hierauf \(b\) wieder beweglich, ohne jedoch die Kräfte \(Q_1\), \(Q_2\), \(\ldots\) auf \(b\) wirken zu lassen, so muss es möglich sein, an \(b\) eine oder zwei Kräfte \(Q\) und \(Q'\) anzubringen, wodurch das Gleichgewicht erhalten wird. Bei dem hinsichtlich seiner Beweglichkeit wieder in den anfänglichen Zustand versetzten Systeme ist daher
\[\sum P_1p_1+Qq+Q'q'=0\]
(\Go{or-1.2-s210}{§. 210}), folglich auch
\[\sum Q_1q_1-Qq-Q'q'=0,\]
woraus wir schliessen, dass die auf \(b\) wirkenden Kräfte \(Q_1\), \(Q_2\), \(\ldots\) \(-Q\), \(-Q'\) für sich im Gleichgewichte sind. Da es nun auch \(P_1\), \(P_2\), \(\ldots\) \(Q\), \(Q'\) an \(a\) und \(b\) sind, so können auch alle diese Kräfte in Vereinigung, d. i. \(P_1\), \(P_2\), \(\ldots\), \(Q_1\), \(Q_2\), \(\ldots\), keine Bewegung des Systems hervorbringen.

III. \emph{Wenn auf drei Körper \(a\), \(b\) und \(c\) des Systems die Kräfte \(P_1\), \(P_2\), \(\ldots\); \(Q_1\), \(Q_2\), \(\ldots\) und \(R_1\), \(R_2\), \(\ldots\) wirken, und}
\[\sum P_1p_1+\sum Q_1q_1+\sum R_1r_1=0\]
\emph{ist, so findet Gleichgewicht statt.}

\Sp{Beweis}. Man lasse \(c\) unbeweglich werden, so werden
\[r_1=0,\quad r_2=0,\quad \ldots\]
also
\[\sum P_1p_1+\sum Q_1q_1=0,\]
und das System ist nach vorigem Satze im Gleichgewichte. Gibt man hierauf dem \(c\) seine Beweglichkeit wieder, entfernt aber die ursprünglich auf \(c\) wirkenden Kräfte \(R_1\), \(R_2\), \(\ldots\), so wird man das Gleichgewicht erhalten können, indem man an \(c\) zwei Kräfte \(R\) und \NFolio{MB3}{320}\(R'\), oder auch nur eine, anbringt. Alsdann ist folglich bei jeder Verrückung des Systems:
\[\sum P_1p_1+\sum Q_1q_1+Rr+R'r'=0,\]
mithin
\[\sum R_1r_1-Rr-R'r'=0.\]
Es müssen daher an \(c\) die Kräfte \(R_1\), \(R_2\), \(\ldots\), \(-R\), \(-R'\) für sich im Gleichgewichte sein. Hieraus aber folgt in Verbindung mit dem Gleichgewichte zwischen \(P_1\), \(P_2\), \(\ldots\), \(Q_1\), \(Q_2\), \(\ldots\), \(R\), \(R'\) das zu erweisende Gleichgewicht zwischen \(P_1\), \(P_2\), \(\ldots\), \(Q_1\), \(Q_2\), \(\ldots\), \(R_1\), \(R_2\), \(\ldots\)

IV. \emph{Wirken auf mehrere oder alle Körper des Systems Kräfte, und besteht zwischen diesen Kräften die Gleichung der virtuellen Geschwindigkeiten, so ist das System im Gleichgewichte.}

\Sp{Beweis}. In I., II. und III. wurde dieser Satz für die speciellen Fälle dargethan, wenn auf einen, zwei, oder drei Körper des Systems Kräfte wirken. Ebenso aber, wie dabei von einem Körper auf zwei, und von zweien auf drei geschlossen wurde, so lässt sich von dreien auf vier u. s. w. und zuletzt auf alle Körper des Systems ein Schluss machen.

\SecKey{1.2-s213}§. 213. Aus der Gleichung der virtuellen Geschwindigkeiten, insofern sie für einen einzigen frei beweglichen Körper galt, wurden in \Go{or-1.1-s182}{§. 182} und \Go{or-1.1-s184}{§. 184} durch Integration zwei Functionen abgeleitet, deren jede beim Zustande des Gleichgewichtes ihren \Sp{grössten} oder \Sp{kleinsten} Werth erreichte. Da nun, wie jetzt erwiesen worden, die Gleichung der virtuellen Geschwindigkeiten auch auf jedes System mit einander verbundener Körper anwendbar ist, so werden die dort gefundenen Functionen auch gegenwärtig \Sp{Maxima} oder \Sp{Minima} sein.

\emph{Es ist daher, um nur der ersten dieser Functionen zu gedenken, bei jedem Systeme von Körpern, welches im Zustande des Gleichgewichtes sich befindet, die Summe der Producte aus jeder Kraft in die Entfernung ihres Angriffspunctes von einer unbeweglichen auf der Richtung der Kraft normalen Ebene} (\Go{or-1.1-s176}{§. 176}, Zus.), \emph{oder, was dasselbe ist, von einem unbeweglichen in ihrer Richtung beliebig genommenen Puncte ein Maximum oder Minimum; d. h. bei je zwei Verrückungen, von denen die eine nach dem entgegengesetzten Sinne der anderen geschieht, nimmt diese Summe zugleich ab oder zugleich zu.}

Wir sahen ferner (\Go{or-1.1-s182}{§§. 182}. 189\Sic{66}), dass jenachdem diese Summe bei der Verrückung eines freien Körpers aus der Lage des Gleichgewichtes als Maximum oder Minimum sich darstellte, die Kräfte den Körper entweder in seine anfängliche Lage zurückzubringen, \NFolio{MB3}{321}oder noch weiter davon zu entfernen strebten, und wir nannten hiernach das Gleichgewicht im ersteren Falle \Sp{sicher}, im letzteren \Sp{unsicher}. Dieselbe Eigenschaft des Gleichgewichtes findet nun auch bei mehreren mit einander verbundenen Körpern statt. Einen sehr elementaren Beweis dieses Satzes, sowie des Princips der virtuellen Geschwindigkeiten selbst, hat \Sp{Lagrange} gegeben\Fn{\Sp{Lagrange} Mécanique analytique, tome I, sect. II. III.}, indem er, von den einfachsten Eigenschaften des Gleichgewichtes an einem vollkommen biegsamen Faden ausgehend, mit Hülfe eines solchen um Flaschenzüge gelegten Fadens alle auf die Körper wirkenden Kräfte durch eine einzige vertreten lässt. Einen ähnlichen Beweis enthält der folgende \Go{or-1.2-s214}{§. 214}, nur dass hier ausser den Sätzen vom Gleichgewichte an einem Faden noch die Lehre vom Mittelpuncte paralleler Kräfte zu Hülfe genommen worden ist.

\SecKey{1.2-s214}§. 214. Auf die Puncte \(A\), \(A'\), \(A''\), \(\ldots\) (vergl. \Go{or-fig-MB3_321.52}{Fig. 52}) eines oder mehrerer auf irgend eine Weise mit einander verbundener Körper wirken die Kräfte \(P\), \(P'\), \(P''\), \(\ldots\) nach den Richtungen \(AF\), \(A'F'\), \(A''F''\), \(\ldots\), so dass \(F\), \(F'\), \(F''\), \(\ldots\) beliebig in den Richtungen genommene Puncte sind. Statt nun die Kräfte auf \(A\), \(A'\), \(\ldots\) unmittelbar wirken zu lassen, wollen wir in \(F\), \(F'\), \(\ldots\) unendlich kleine unbewegliche Ringe anbringen, an den beweglichen Puncten \(A\), \(A'\), \(\ldots\) Fäden anknüpfen, diese resp. durch die Ringe in \(F\), \(F'\), \(\ldots\) leiten und an den anderen Enden \(G\), \(G'\), \(\ldots\) der Fäden die Kräfte \(P\), \(P'\), \(\ldots\) nach den verticalen Richtungen \(FG\), \(F'G'\), \(\ldots\), als angehängte Gewichte wirken lassen. Denn es wird späterhin bewiesen werden, dass somit die Puncte \(A\), \(A'\), \(\ldots\) ebenso getrieben werden, als ob an ihnen selbst die Kräfte \(P\), \(P'\), \(\ldots\) nach den Richtungen \(AF\), \(A'F'\), \(\ldots\) angebracht wären. Uebrigens sollen die Puncte \(G\), \(G'\) \(\ldots\), in einer horizontalen Ebene enthalten sein, so dass, wenn sie sich um ein unendlich Weniges in verticaler Richtung auf- oder niederwärts bewegen, ihre gegenseitigen Abstände \(GG'\), \(\ldots\) als constant bleibend angesehen werden können.

\Figs{\OneFig{MB3_321.52}{52}}
Statt aber in \(G\) und \(G'\) die Gewichte \(P\) und \(P'\) anzuhängen, kann man auch \(G\) und \(G'\) durch eine steife gerade Linie verbinden und in dem Puncte \(H\) derselben, welcher der Schwerpunct von \(P\) \NFolio{MB3}{322}und \(P'\) ist, ein einziges Gewicht \(Q=P+P'\) anbringen. Man thue dieses, verbinde hierauf ebenso die Puncte \(H\) und \(G''\) durch eine steife Gerade und substituire in dem Puncte \(I\) dieser Geraden, welcher der Schwerpunct der in \(H\) und \(G''\) befindlichen Gewichte \(Q\) und \(P''\) ist, statt dieser Gewichte, also statt \(P\), \(P'\) und \(P''\), ein einziges \(R=Q+P''\). Man ersetze ferner die Gewichte \(R\) und \(P'''\) durch ein Gewicht \(S\) im Puncte \(K\), welcher in einer von \(I\) bis \(G'''\) zu legenden steifen Geraden der Schwerpunct von \(R\) und \(P'''\) ist; und auf diese Art fahre man fort, bis man zuletzt auf ein Gewicht \(P_1\) gekommen, welches im Schwerpuncte \(G_1\) aller ursprünglichen Gewichte \(P\), \(P'\), \(P''\), \(\ldots\) angebracht, die Stelle derselben zu vertreten im Stande ist.

Findet nun zwischen den auf das System der Körper wirkenden Kräften \(P\), \(P'\), \(\ldots\) Gleichgewicht statt, und kann daher auch das mit ihnen gleichwirkende Gewicht \(P_1\) keine Bewegung hervorbringen, so wird, wenn man das System auf irgend eine mit der gegenseitigen Verbindung der Körper verträgliche Weise um ein unendlich Weniges verrückt, das Gewicht \(P_1\) weder sinken, noch steigen. Denn sinken kann es nicht, weil es bei seinem Bestreben zu sinken die Verrückung, welche sein Sinken zur Folge hätte, von selbst hervorbringen würde, was dem vorausgesetzten Gleichgewichte widerstreitet. Das Gewicht kann aber auch nicht steigen, weil je zwei einander gerade entgegengesetzte Verrückungen gleich gut möglich sind, und weil es bei einer Verrückung, die derjenigen, bei welcher es steigt, entgegengesetzt ist, um eben so viel sinken würde, welches nach dem eben Bemerkten nicht möglich ist.

Die Tiefe des Gewichtes \(P_1\) unter irgend einer über ihm liegenden horizontalen Ebene ist daher beim Gleichgewichte im Allgemeinen entweder ein Maximum oder ein Minimum, und zwar ersteres, wenn es, sobald das System nach demselben Sinne zu, oder nach dem gerade entgegengesetzten, noch weiter verrückt wird, zu steigen anfängt; letzteres, wenn es unter denselben Umständen zu sinken beginnt. Da es nun bei seinem fortwährenden Streben zu sinken im ersteren Falle zu seiner anfänglichen grössten Tiefe wieder herabzukommen und damit das System in seine anfängliche Lage zurückzubringen strebt, im letzteren dagegen sich von seinem anfänglichen höchsten Stande und damit auch das System von der Lage des Gleichgewichtes immer mehr zu entfernen sucht, so ist beim Maximum der Tiefe das Gleichgewicht sicher und beim Minimum unsicher.

Setzen wir nun, dass durch eine unendlich kleine Verrückung des Systems die Puncte \(A\), \(A'\), \(\ldots\), \(G\), \(G'\), \(\ldots\), \(H\), \(I\), \(\ldots\), \(G_1\) nach \NFolio{MB3}{323}\(a\), \(a'\), \(\ldots\), \(g\), \(g'\), \(\ldots\), \(h\), \(i\), \(\ldots\), \(g_1\) kommen, so ist zuerst klar, dass, wenn die Puncte \(G\), \(G'\), \(\ldots\) durch keine steifen Linien \(GG'\), \(HG''\), \(\ldots\) mit einander verbunden, und an ihnen unmittelbar die Gewichte \(P\), \(P'\), \(\ldots\) angehängt wären, die unendlich kleinen Bewegungen \(Gg\), \(G'g'\), \(\ldots\) vertical sein würden. Dies werden sie aber auch noch dann sein, wenn die steifen Linien dem Systeme hinzugefügt und statt der Gewichte \(P\), \(P'\), \(\ldots\) ein einziges \(P_1\) gesetzt worden. Denn durch dieses Gewicht werden die Puncte \(G\), \(G'\), \(\ldots\) mit denselben Kräften, wie durch die Gewichte \(P\), \(P'\), \(\ldots\), niederwärts gezogen, und wegen der rechten Winkel, welche die Fäden \(FG\), \(F'G'\), \(\ldots\) mit den steifen Verbindungslinien machen, wird durch diese Linien die verticale Bewegung von \(G\), \(G'\), \(\ldots\) nicht gehindert. Es sind demnach \(Gg\), \(G'g'\), \(\ldots\), folglich auch \(Hh\), \(Ii\), \(\ldots\) und \(G_1g_1\) selbst vertical.

Ferner leuchtet ein, dass ebenso, wie \(G_1\) der Schwerpunct der in \(G\), \(G'\), \(\ldots\) angebrachten Gewichte \(P\), \(P'\), \(\ldots\) ist, \(g_1\) den Schwerpunct derselben nach \(g\), \(g'\), \(\ldots\) fortgerückten Gewichte abgibt. Hiernach, und weil \(G\), \(G'\), \(\ldots\) in einer Ebene liegen, hat man (\Go{or-1.1-s108}{§. 108})
\[\sum Gg.P=G_1g_1.\sum P=G_1g_1.P_1.\]

Es ist aber
\[AF+FG=aF+Fg\]
und damit gleich der constant bleibenden Länge des an \(A\) befestigten Fadens, und daher
\[Gg=Fg-FG=AF-aF,\]
folglich
\[\sum(AF-aF)P=G_1g_1.P_1.\]

Nun ist offenbar \(AF-aF\) gleich der Verrückung \(Aa\) des Punctes \(A\), geschätzt nach der Richtung \(AF\) der auf \(A\) wirkenden Kraft \(P_1\Sic{67}\), also gleich der virtuellen Geschwindigkeit von \(A\); und da nach dem vorhin Erörterten beim Gleichgewichte das in \(G_1\) angehängte Gewicht \(P_1\) bei jeder Verrückung in Ruhe bleibt, und daher \(G_1g_1=0\) ist, so ist mit letzterer Formel das \Sp{Princip der virtuellen Geschwindigkeiten} dargethan.

Es lässt sich aber die Summe
\[\sum(AF-aF)P=\sum(Fa-FA)P\]
(\Go{or-1.1-s25}{§. 25}) auch betrachten als das Increment von \(\sum FA.P\), d. i. von der Summe der Kräfte, nachdem jede derselben \(P\) in den Abstand ihres Angriffspunctes \(A\) von einem unbeweglichen in ihrer Richtung gelegenen Puncte \(F\) multiplicirt worden. Das Increment dieser Summe ist daher dem Incremente \(G_1g_1\) der Tiefe des Gewichtes \(P_1\) \NFolio{MB3}{324}proportional; und da überdies beide Incremente einerlei Zeichen haben, so ist diese Summe mit der Tiefe von \(P_1\) zugleich ein Maximum oder ein Minimum, und daher ersteres beim sicheren, letzteres beim unsicheren Gleichgewichte des Systems, wie zu erweisen war.

\ShortRule
\Head{\HeadMark{1.2-h1533}{Drittes Kapitel. Anwendung der vorhergehenden Theorie auf einige Beispiele}Drittes Kapitel.\NL Anwendung der vorhergehenden Theorie auf einige Beispiele.}
\SecKey{1.2-s215}§. 215. Die Lösung der allgemeinsten Aufgabe der Statik: die Bedingungen des Gleichgewichtes bei einem Systeme mit einander verbundener Körper zu finden, kommt zufolge des zweiten Kapitels auf die Bestimmung der Bedingungen hinaus, unter denen es möglich ist, Gegenkräfte in den Verbindungspuncten anzubringen, durch welche jeder Körper des Systems für sich ins Gleichgewicht gebracht wird. Man sieht aber leicht, wie diese letzteren Bedingungen, und damit auch die ersteren, \Sp{durch Hülfe der Analysis immer gefunden werden können}. Nachdem man nämlich in den Verbindungspuncten je zweier Körper zwei Gegenkräfte, als ihrer Intensität nach und auch wohl zum Theil oder ganz ihrer Richtung nach unbekannte Kräfte, in Gedanken hinzugefügt hat, stelle man für jeden einzelnen Körper die Bedingungsgleichungen des Gleichgewichtes zwischen den auf ihn unmittelbar wirkenden Kräften und den an ihm hinzugefügten Gegenkräften auf, eliminire aus diesen Gleichungen die von den Gegenkräften herrührenden unbekannten Grössen, und die somit hervorgehenden Gleichungen werden die gesuchten Bedingungen für das Gleichgewicht des Systems darstellen. Nachfolgende Beispiele werden dieses Verfahren in volles Licht setzen.

\SecKey{1.2-s216}§. 216. \Sp{Aufgabe}. \emph{Die Bedingungen des Gleichgewichtes zwischen Kräften zu finden, welche auf vier Kugeln \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) wirken, von denen sich \(\alpha\) und \(\beta\), \(\beta\) und \(\gamma\), \(\gamma\) und \(\delta\), \(\delta\) und \(\alpha\) berühren.}

\Sp{Auflösung}. Seien \(A\), \(B\), \(C\), \(D\) (vergl. \Go{or-fig-MB3_325.53_a}{Fig. 53}, \emph{a}) die Mittelpuncte \NFolio{MB3}{325}von \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) und \(F\), \(G\), \(H\), \(I\) die vier Berührungspuncte in der gedachten Folge, so ist \(AI=AF\), d. i. gleich dem Halbmesser von \(\alpha\), \(BF=BG\), d. i. gleich dem Halbmesser von \(\beta\), u. s. w. Ferner liegt \(F\) mit \(A\) und \(B\) in der gemeinschaftlichen Normale der Kugeln \(\alpha\) und \(\beta\) bei ihrer Berührung in \(F\); ebenso geht die Gerade \(BC\) durch \(G\) und ist die Normale der sich in \(G\) berührenden \(\beta\) und \(\gamma\), u. s. w. Die in \(F\) an \(\alpha\) und \(\beta\) anzubringenden Gegenkräfte, oder die Pressungen, welche \(\alpha\) von \(\beta\) und \(\beta\) von \(\alpha\) in \(F\) erleiden, haben demnach die Richtungen \(FA\) und \(FB\); die Intensität jeder derselben sei \(a\), die als negativ zu betrachten ist, wenn die Richtungen den vorigen entgegengesetzt, und daher \(AF\) und \(BF\) sind. Auf gleiche Art sei \(b\) die gemeinschaftliche Intensität der zwei in \(G\) an \(\beta\) und \(\gamma\) nach den Richtungen \(GB\) und \(GC\) anzubringenden Gegenkräfte. Dasselbe bedeuten \(c\) und \(d\) für die Berührungen in \(H\) und \(I\).

\Figs{\OneFig{MB3_325.53_a}{53, a}}
An der Kugel \(\alpha\) müssen nun die unmittelbar auf sie wirkenden Kräfte mit den Pressungen \(d\) und \(a\), welche sie in \(I\) und \(F\) nach den Richtungen \(IA\) und \(FA\) erleidet, im Gleichgewichte sein. Da aber diese Richtungen in \(A\) zusammentreffen, so müssen auch die unmittelbaren Kräfte an \(\alpha\) sich zu einer durch \(A\) gehenden Kraft \(p\) zusammensetzen lassen. Diese Kraft \(p\) muss wegen ihres Gleichgewichtes mit \(d\) und \(a\) in der Ebene \(DAB\) enthalten sein, und es muss sich, wenn \(AP\) die Richtung derselben ist, verhalten (\Go{or-1.1-s28}{§. 28}, \emph{c}):
\[d:a:p=\sin PAB:\sin DAP:\sin DAB.\tag{\(\alpha\)}\]

Aus gleichen Gründen müssen die drei Systeme der auf die Kugeln \(\beta\), \(\gamma\), \(\delta\) wirkenden Kräfte einfache Resultanten \(q\), \(r\), \(s\) haben, welche resp. durch \(B\), \(C\), \(D\) gehen und in den Ebenen \(ABC\), \(BCD\), \(CDA\) liegen, und es müssen, wenn \(BQ\), \(CR\), \(DS\) die Richtungen derselben sind, die Proportionen erfüllt werden:
\[a:b:q=\sin QBC:\sin ABQ:\sin ABC,\tag{\(\beta\)}\]
\[b:c:r=\sin RCD:\sin BCR:\sin BCD,\tag{\(\gamma\)}\]
\[c:d:s=\sin SDA:\sin CDS:\sin CDA.\tag{\(\delta\)}\]

Nach Elimination von \(a\), \(b\), \(c\), \(d\) folgt hieraus zuerst eine Bedingungsgleichung für die Richtungen der Kräfte \(p\), \(q\), \(r\), \(s\):
\[\EqKey{or-eq-1540-I}\frac{\sin PAB}{\sin DAP}\cdot\frac{\sin QBC}{\sin ABQ}\cdot\frac{\sin RCD}{\sin BCR}\cdot\frac{\sin SDA}{\sin CDS}=1;\tag{I}\] \NFolio{MB3}{326}und sodann das gegenseitige Verhältniss der Kräfte \(p\) und \(q\):
\[\EqKey{or-eq-1540-II}p:q=\frac{\sin DAB}{\sin DAP}:\frac{\sin ABC}{\sin QBC},\tag{II}\]
und ebenso durch gehöriges Vertauschen der Buchstaben die Verhältnisse \(q:r\) und \(r:s\).

Alles dieses zusammengefasst, hat man folgende vier Bedingungen des Gleichgewichtes: 1) bei jeder der vier Kugeln müssen die auf sie wirkenden Kräfte eine durch der Kugel Mittelpunct gehende Resultante haben; 2) jede dieser Resultanten muss mit den Mittelpuncten der zwei anliegenden Kugeln in einer Ebene enthalten sein; 3) zwischen den Richtungen der Resultanten muss noch die Relation \Go{or-eq-1540-I}{(I)}, und 4) zwischen den Intensitäten derselben müssen die Verhältnisse \Go{or-eq-1540-II}{(II)} bestehen.

\SecKey{1.2-s217}§. 217. \Sp{Zusätze}. \emph{a}) Ist \Sp{eine} der vier Kugeln, z. B. \(\delta\), \Sp{unbeweglich}, so kommt das partielle Gleichgewicht von \(\delta\) nicht mehr in Rücksicht. Von den vier Proportionen \((\alpha)\), \((\beta)\), \((\gamma)\), \((\delta)\) sind daher bloss die drei ersten zu beachten, woraus sich die Verhältnisse zwischen \(p\), \(q\) und \(r\), wie in \Go{or-eq-1540-II}{(II)} ergeben; die Bedingungsgleichung \Go{or-eq-1540-I}{(I)} aber fällt weg. Auch lässt sich dann statt der Kugel \(\delta\) irgend ein anderer, die Kugeln \(\alpha\) und \(\gamma\) berührender, unbeweglicher Körper setzen, und die Berührungspuncte mit demselben, \(I\) und \(H\), können auch so liegen, dass die Normalen \(AI\) und \(CH\) sich nicht mehr in einem Puncte \(D\) treffen. Begreiflich sind dann \(IAB\) und \(BCH\) die Ebenen, in welche \(p\) und \(r\) fallen müssen, und ebenso hat man in den Proportionen \Go{or-eq-1540-II}{(II)} bei den Winkeln \(DAB\), \(DAP\) den Buchstaben \(D\) in \(I\) und bei \(RCD\), \(BCD\) \(D\) in \(H\) zu verwandeln.

\emph{b}) Nimmt man \Sp{zwei} Kugeln \(\delta\) und \(\gamma\) \Sp{unbeweglich} an, oder berühren zwei bewegliche Kugeln \(\alpha\) und \(\beta\) überhaupt zwei unbewegliche Flächen, oder auch nur eine, in \(I\) und \(G\), sich selbst aber in \(F\), so müssen beim Gleichgewichte die auf \(\alpha\) und \(\beta\) wirkenden Kräfte \(p\) und \(q\) resp. durch \(A\) und \(B\) gehen und in den Ebenen \(IAB\) und \(ABG\) liegen, und es muss sich zufolge der Proportionen \((\alpha)\) und \((\beta)\) verhalten:
\[p:q=\frac{\sin IAB}{\sin IAP}:\frac{\sin ABG}{\sin QBG}.\]

\SecKey{1.2-s218}§. 218. \Sp{Aufgabe}. \emph{Die Bedingungen des Gleichgewichtes zwischen vier Kräften \(p\), \(q\), \(r\), \(s\) zu finden, welche auf die Ecken eines Vierecks \(ABCD\) wirken, dessen Seiten von unveränderlicher Länge, dessen Winkel aber veränderlich sind.}

\NFolio{MB3}{327}\Sp{Auflösung}. Ein solches Viereck ist offenbar das von den Mittelpuncten der soeben betrachteten vier Kugeln gebildete, da bei den möglichen Veränderungen der gegenseitigen Lage der Kugeln die Winkel \(DAB\), \(\ldots\) im Allgemeinen sich ändern, die Seiten \(AB\), \(\ldots\) aber constant bleiben, indem \(AB\) gleich der Summe der Halbmesser von \(\alpha\) und \(\beta\), u. s. w. Die gesuchten Bedingungen des Gleichgewichtes werden daher mit den vorhin für die Kräfte \(p\), \(q\), \(r\), \(s\) gefundenen identisch sein. Denn obschon zwischen den Seiten des Vierecks, welches von den Mittelpuncten \(A\), \(B\), \(C\), \(D\) der vier Kugeln gebildet wird, stets die Relation
\[AB+CD=BC+DA\]
obwaltet, so begreift man doch leicht, dass diese Eigenthümlichkeit auf die Bedingungen des Gleichgewichtes keinen Einfluss haben kann.

Will man unabhängig von dem Gleichgewichte der Kugeln die jetzt vorgelegte Aufgabe lösen, so betrachte man das Viereck \(ABCD\) als ein System von acht Stücken, nämlich von vier Puncten und vier Linien: \(A\), \(AB\), \(B\), \(BC\), \(C\), \(CD\), \(D\), \(DA\), die in der jetzt genannten Ordnung, jedes mit dem nächstfolgenden und das letzte mit dem ersten, verbunden sind. Die vier Kräfte \(p\), \(q\), \(r\), \(s\) sind nun unmittelbar an den vier Puncten \(A\), \(B\), \(C\), \(D\) angebracht, und auf die vier Linien wirken daher bloss Pressungen, nämlich zwei auf die zwei Enden einer jeden. An jeder Linie müssen diese zwei Pressungen sich das Gleichgewicht halten und folglich einander gleich und direct entgegengesetzt sein. Ist also \(a\) die Pressung, welche die Linie \(AB\) am Ende \(A\) nach der Richtung \(AB\) erfährt, so wirkt auf das andere Ende \(B\) eine Pressung \(a\) nach der Richtung \(BA\). Gleicherweise sei \(b\) jede der beiden Pressungen auf die Enden \(B\) und \(C\) von \(BC\), und \(BC\) und \(CB\) seien ihre Richtungen, u. s. w.

Nachdem somit das Gleichgewicht der vier Linien ausgedrückt worden, ist es noch übrig, das Gleichgewicht jedes der vier Puncte zu berücksichtigen. --- Auf den mit den Linien \(DA\) und \(AB\) verbundenen Punct \(A\) wirken nach dem Gesetze der Gegenkräfte zwei Pressungen \(d\) und \(a\) nach den Richtungen \(DA\) und \(BA\), und diese müssen im Gleichgewichte sein mit der an demselben Puncte unmittelbar angebrachten Kraft \(p\). Die Richtung von \(p\), welche \(AP\) sei, muss daher in die Ebene \(DAB\) fallen, und es muss die obige Proportion \((\alpha)\) stattfinden. Auf ähnliche Art verhält es sich mit dem Gleichgewichte der drei übrigen Puncte \(B\), \(C\), \(D\), und man wird somit zu denselben Bedingungen des Gleichgewichtes des ganzen Systems, wie vorhin, geführt.

\SecKey{1.2-s219}\NFolio{MB3}{328}§. 219. \Sp{Zusätze}. \emph{a}) Sind das Viereck \(ABCD\) und die resp. durch \(A\), \(B\), \(C\) gehenden und in den Ebenen \(DAB\), \(ABC\), \(BCD\) enthaltenen Richtungen \(AP\), \(BQ\), \(CR\) von \(p\), \(q\), \(r\) willkürlich gegeben, so kann man mittelst der Gleichung \Go{or-eq-1540-I}{(I)} die in der Ebene \(CDA\) durch \(D\) zu legende Richtung von \(s\) und mittelst der Proporportionen\Sic{68} \Go{or-eq-1540-II}{(II)} die Verhältnisse zwischen den Intensitäten von \(p\), \(q\), \(r\), \(s\), finden.

Dasselbe lässt sich auch leicht durch \Sp{Construction} bewerkstelligen (vergl. wieder \Go{or-fig-MB3_325.53_a}{Fig. 53}, a). Denn da am Puncte \(A\) die nach \(DA\), \(BA\), \(AP\) wirkenden Kräfte \(d\), \(a\), \(p\) im Gleichgewichte sind, so kann man mit einer willkürlich angenommenen Intensität von \(p\) durch Construction eines Parallelogramms (\Go{or-1.1-s28}{§. 28}, \emph{a}) die Intensitäten von \(d\) und \(a\) finden. Am Puncte \(B\) sind die Kräfte \(a\), \(b\), \(q\) nach den Richtungen \(AB\), \(CB\), \(BQ\) im Gleichgewichte, und man erhält daher mit der gefundenen Intensität von \(a\) durch Construction eines zweiten Parallelogramms die Intensitäten von \(b\) und \(q\). Auf gleiche Weise ergeben sich mit \(b\) am Puncte \(C\) die Intensitäten von \(c\) und \(r\), und endlich am Puncte \(D\), wo die nach ihrer Intensität und Richtung nun bekannten \(c\) und \(d\) mit \(s\) das Gleichgewicht halten, die Intensität und Richtung von \(s\).

\emph{b}) Da die vier Kräfte \(p\), \(q\), \(r\), \(s\) auch dann noch im Gleichgewichte sind, wenn die Theile des Systems, worauf sie wirken, ihre gegenseitige Lage nicht ändern können, so müssen die Richtungen der Kräfte eine hyperboloidische Lage gegen einander haben, so dass jede Gerade, welche drei derselben trifft, auch der vierten begegnet (\Go{or-1.1-s99}{§. 99}, \emph{a}). Hiermit lässt sich aus den Richtungen \(AP\), \(BQ\), \(CR\) die Richtung \(DS\), ohne vorher die Verhältnisse zwischen den Kräften \(p\), \(q\), \(r\) und den Pressungen \(a\), \(b\), \(c\), \(d\) bestimmt zu haben, folgendergestalt sehr einfach finden. --- Man ziehe eine Gerade \(l\), welche \(AP\), \(BQ\), \(CR\) zugleich schneidet, und sei \(S\) der Durchschnitt von \(l\) mit der Ebene \(CDA\). Da nun \(l\) und \(s\) sich gleichfalls treffen müssen, und \(s\) in der Ebene \(CDA\) liegt, so ist \(DS\) die gesuchte Richtung von \(s\).

Weil übrigens die Richtung der Kraft \(s\) durch die gegebenen Stücke nur auf eine Weise bestimmt ist, so muss jede andere Gerade \(l'\), welche den dreien \(AP\), \(BQ\), \(CR\) zugleich begegnet, die Ebene \(CDA\) in einem Puncte der \(DS\) treffen. Dasselbe folgt auch leicht aus der Natur des hyperbolischen Hyperboloids. Eine solche Fläche kann nämlich auf doppelte Weise durch Bewegung einer Geraden erzeugt werden (\Go{or-1.1-s99}{§. 99}, \emph{a}), so dass es zwei Systeme von Geraden gibt, deren jedes die ganze Fläche erfüllt. Jede Gerade folglich, welche drei Gerade des einen Systems trifft, schneidet auch alle übrigen Geraden desselben Systems und gehört zu den Geraden des anderen \NFolio{MB3}{329}Systems. Nun wird offenbar jede der drei Geraden \(AB\), \(CD\)\Sic{69}, \(l\) von jeder der vier Geraden \(AP\), \(BQ\), \(CR\), \(DS\) geschnitten. Nimmt man daher erstere drei als drei Gerade des einen Systems, so gehören letztere vier zu dem anderen Systeme. Jede andere Gerade \(l'\), welche \(AP\), \(BQ\), \(CR\) zugleich schneidet, gehört daher zum ersten Systeme und schneidet folglich auch die vierte Gerade \(DS\) des zweiten Systems, d. h. sie trifft die Ebene \(CDA\) in einem Punkte der \(DS\).

\emph{c}) Seien \(P\) und \(R\) die Puncte, in denen \(BD\) von den in den Ebenen \(DAB\) und \(BCD\) liegenden \(AP\) und \(CR\) geschnitten wird, und ebenso werde \(AC\) von \(BQ\) und \(DS\) in \(Q\) und \(S\) geschnitten. Da also die vier hyperboloidisch gelegenen \(AP\), \(BQ\), \(CR\), \(DS\) der \(AC\) in \(A\), \(Q\), \(C\), \(S\), und der \(BD\) in \(P\), \(B\), \(R\), \(D\) begegnen, so verhält sich (\Go{or-1.1-s102}{§. 102}, \emph{c}):
\[\EqKey{or-eq-1552-IS}\frac{AQ}{QC}:\frac{AS}{SC}=\frac{PB}{BR}:\frac{PD}{DR}=\frac{BP}{PD}:\frac{BR}{RD},\tag{I*}\]
d. h. \(AC\) wird von den Richtungen der \(q\), \(s\) nach demselben Doppelverhältnisse, wie \(BD\) von den Richtungen der \(p\), \(r\) getheilt. Und auch hiermit kann man, wenn von den Richtungen der Kräfte irgend drei, also drei der vier Puncte \(P\), \(Q\), \(R\), \(S\) gegeben sind, den vierten Punct und damit die Richtung der vierten Kraft finden. --- Uebrigens ergibt sich diese Proportion auch unmittelbar aus der Gleichung \Go{or-eq-1540-I}{(I)}. Denn es verhält sich:
\[\sin PAB:\sin DAP=\frac{BP}{AB}:\frac{PD}{AD}.\]

Aehnlicherweise kann man auch die übrigen Verhältnisse in \Go{or-eq-1540-I}{(I)} ausdrücken, und wenn man alle diese Verhältnisse verbindet, so kommt man auf die Proportion \Go{or-eq-1552-IS}{(I*)} zurück.

Nach \Go{or-1.1-s102}{§. 102} hat man ferner für das Verhältniss der Kräfte \(p\) und \(q\):
\[\frac{p}{AP}:\frac{q}{BQ}=\frac{QC}{AC}:\frac{PD}{BD}.\]

Dasselbe Verhältniss folgt auch aus den Proportionen \Go{or-eq-1540-II}{(II)}. Denn weil
\[\sin DAB:\sin DAP=\frac{BD}{AB}:\frac{PD}{AP},\]
und
\[\sin ABC:\sin QBC=\frac{AC}{AB}:\frac{QC}{QB},\]
so verhält sich nach \Go{or-eq-1540-II}{(II)}
\[\EqKey{or-eq-1555-IIS}p:q=\frac{BD.AP}{PD}:\frac{AC.QB}{QC},\tag{II*}\]
übereinstimmend mit dem Vorigen.

\NFolio{MB3}{330}\emph{d}) \emph{Die Bedingungen des Gleichgewichtes zwischen den Kräften \(p\), \(q\), \(r\), \(s\) am Vierecke \(ABCD\) können, wie man leicht wahrnimmt, auch folgendergestalt ausgesprochen werden: 1) Hinsichtlich der Richtungen und Intensitäten der vier Kräfte müssen dieselben Bedingungen erfüllt sein, als wenn die Kräfte an einem einzigen Körper angebracht wären; insbesondere muss daher jede Gerade, welche drei oder\Sic{70} vier Richtungen trifft, auch der vierten begegnen. 2) Zwei solcher Gerader müssen die zwei Diagonalen des Vierecks sein, und es müssen daher in der einen dieser Geraden die Angriffspuncte der ersten und dritten Kraft, in der anderen die der zweiten und vierten Kraft liegen.}

Hat man also vier Kräfte \(p\), \(q\), \(r\), \(s\), die sich an einem einzigen Körper das Gleichgewicht halten, so ziehe man zwei Gerade, deren jede dreien dieser Kräfte, und folglich auch immer der vierten, begegnet. Die Begegnungspuncte der einen Geraden mit \(p\), \(q\), \(r\), \(s\) seien resp. \(A\), \(Q\), \(C\), \(S\), die der anderen Geraden: \(P\), \(B\), \(R\), \(D\). Man nehme nun die vier Kräfte in beliebiger Folge und wähle zu den Angriffspuncten der ersten und dritten die Durchschnitte ihrer Richtungen mit der einen, und zu den Angriffspuncten der zweiten und vierten Kraft die Durchschnitte ihrer Richtungen mit der anderen Geraden. Alsdann wird nicht allein bei vollkommener gegenseitiger Unbeweglichkeit der vier Puncte Gleichgewicht stattfinden, sondern auch dann noch, wenn man die Puncte in derselben Ordnung, in welcher man die auf sie wirkenden Kräfte genommen hat, jeden mit dem nächstfolgenden und den letzten mit dem ersten durch Gerade von unveränderlicher Länge verbindet, die Winkel dieses Vierecks aber veränderlich sein lässt.

Auf solche Weise sind die Kräfte \(p\), \(q\), \(r\), \(s\) am Vierecke \(ABCD\) sowohl, als am Vierecke \(PQRS\), die Kräfte \(p\), \(q\), \(s\), \(r\) an jedem der beiden Vierecke \(ABSR\) und \(PQDC\), und die Kräfte \(p\), \(r\), \(q\), \(s\) an den Vierecken \(ARQD\) und \(PCBS\) im Gleichgewichte.

\SecKey{1.2-s220}§. 220. Eine nähere Betrachtung wollen wir noch dem speciellen Falle widmen, wenn das Viereck \(ABCD\) ein \Sp{ebenes} ist. Da alsdann die Ebenen \(DAB\), \(ABC\), \(\ldots\), in welchen die Richtungen der Kräfte enthalten sein müssen, mit der Ebene des Vierecks zusammenfallen, so müssen auch die Richtungen sämmtlicher Kräfte in dieser Ebene liegen. Die Gleichungen \Go{or-eq-1540-I}{(I)} oder \Go{or-eq-1552-IS}{(I*)} für die Richtungen und die Verhältnisse \Go{or-eq-1540-II}{(II)} oder \Go{or-eq-1555-IIS}{(II*)} zwischen den Intensitäten der Kräfte bleiben ungeändert. Indessen wird es, späterer Untersuchungen willen, nicht überflüssig sein, von diesen Formeln für den Fall, wenn das Viereck ein ebenes ist, nachstehende Entwickelung noch beizufügen.

\NFolio{MB3}{331}Bezeichnen \(\mathrm{p}\), \(\mathrm{q}\), \(\mathrm{r}\), \(\mathrm{s}\) die Winkel, welche die Richtungen der Kräfte \(p\), \(q\), \(r\), \(s\) mit einer in der Ebene beliebig gezogenen Linie oder Axe machen. Gleicherweise seien \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) die Winkel der Linien \(AB\), \(BC\), \(CD\), \(DA\) mit jener Axe und \(a\), \(b\), \(c\), \(d\) die Pressungen, welche dieselben Linien \(AB\), \(BC\) resp. in den Enden \(A\), \(B\), \(C\), \(D\) nach den Richtungen \(AB\), \(BC\), \(\ldots\) erleiden, also \(-a\), \(-b\), \(-c\), \(-d\) die Pressungen auf die anderen Enden \(B\), \(C\), \(D\), \(A\) der Linien \(AB\), \(BC\), \(\ldots\) nach denselben Richtungen \(AB\), \(BC\), \(\ldots\). Auf den Punct \(A\) wirken demnach die Kräfte \(p\), \(-a\), \(d\) nach Richtungen, welche mit der Axe die Winkel \(\mathrm{p}\), \(\mathrm{a}\), \(\mathrm{d}\) machen, und man hat folglich, weil diese Kräfte sich an \(A\) das Gleichgewicht halten müssen, die zwei Gleichungen (\Go{or-1.1-s41}{§. 41}):
\[\begin{gathered} p\cos\mathrm{p}-a\cos\mathrm{a}+d\cos\mathrm{d}=0, \\ p\sin\mathrm{p}-a\sin\mathrm{a}+d\sin\mathrm{d}=0; \end{gathered}\]
und wenn man daraus das einemal die Pressung \(d\), das anderemal die Pressung \(a\) eliminirt:
\[\begin{gathered} p\sin(\mathrm{p}-\mathrm{d})-a\sin(\mathrm{a}-\mathrm{d})=0, \\ p\sin(\mathrm{p}-\mathrm{a})-d\sin(\mathrm{a}-\mathrm{d})=0. \end{gathered}\]

Ebenso bekommt man für das Gleichgewicht der Kräfte \(q\), \(-b\), \(a\) am Puncte \(B\) die zwei Gleichungen:
\[\begin{gathered} q\sin(\mathrm{q}-\mathrm{a})-b\sin(\mathrm{b}-\mathrm{a})=0, \\ q\sin(\mathrm{q}-\mathrm{b})-a\sin(\mathrm{b}-\mathrm{a})=0, \end{gathered}\]
und gleicherweise noch zwei Paare von Gleichungen für das Gleichgewicht an \(C\) und \(D\). Aus diesen acht Gleichungen sind nun die vier Pressungen \(a\), \(b\), \(c\), \(d\) noch wegzuschaffen. Die Elimination von \(a\) gibt:
\[\frac{p\sin(\mathrm{p}-\mathrm{d})}{\sin(a-\mathrm{d})}\Sic{71}=\frac{q\sin(\mathrm{q}-\mathrm{b})}{\sin(\mathrm{b}-\mathrm{a})},\]
und ebenso findet sich nach Elimination von \(b\), \(c\), \(d\):
\[\begin{gathered} \frac{q\sin(\mathrm{q}-\mathrm{a})}{\sin(\mathrm{b}-\mathrm{a})}=\frac{r\sin(\mathrm{r}-\mathrm{c})}{\sin(\mathrm{c}-\mathrm{b})},\quad \frac{r\sin(\mathrm{r}-\mathrm{b})}{\sin(\mathrm{c}-\mathrm{b})}=\frac{s\sin(\mathrm{s}-\mathrm{d})}{\sin(\mathrm{d}-\mathrm{c})}, \\ \frac{s\sin(\mathrm{s}-\mathrm{c})}{\sin(\mathrm{d}-\mathrm{c})}=\frac{p\sin(\mathrm{p}-\mathrm{a})}{\sin(\mathrm{a}-\mathrm{d})}. \end{gathered}\]
In diesen vier Gleichungen sind also die gesuchten Bedingungen des Gleichgewichtes enthalten, --- ganz übereinstimmend mit den oben gefundenen \Go{or-eq-1540-I}{(I)} und \Go{or-eq-1540-II}{(II)}.

Sind an den Puncten \(A\), \(B\), \(C\), \(D\) ausser den Kräften \(p\), \(q\), \(r\), \(s\) noch resp. die Kräfte \(p'\), \(q'\), \(r'\), \(s'\) angebracht, welche mit der in der \NFolio{MB3}{332}Ebene gezogenen Axe die Winkel \(\mathrm{p}'\), \(\mathrm{q}'\), \(\mathrm{r}'\), \(\mathrm{s}'\) bilden, so hat man nur in vorigen Gleichungen statt \(p\sin\mathrm{p}\), \(p\cos\mathrm{p}\), \(\ldots\) resp.
\[p\sin\mathrm{p}+p'\sin\mathrm{p}',\quad p\cos\mathrm{p}+p'\cos\mathrm{p}',\quad \ldots\]
zu setzen, und es werden damit die vier Bedingungen des Gleichgewichtes:
\[\frac{p\sin(\mathrm{p}-\mathrm{d})+p'\sin(\mathrm{p}'-\mathrm{d})}{\sin(\mathrm{a}-\mathrm{d})}=\frac{q\sin(\mathrm{q}-\mathrm{b})+q'\sin(\mathrm{q}'-\mathrm{b})}{\sin(\mathrm{b}-\mathrm{a})},\quad \ldots\]
und auf ähnliche Weise sind die Formeln umzubilden, wenn noch mehrere Kräfte an den Puncten \(A\), \(B\), \(C\), \(D\) angebracht sein sollten.

\SecKey{1.2-s221}§. 221. Da die Formeln \Go{or-eq-1540-I}{(I)} und \Go{or-eq-1540-II}{(II)} auch für das ebene Viereck gelten, so müssen auch bei diesem aus den willkürlich angenommenen Richtungen \Sp{dreier} der vier Kräfte \(p\), \(q\), \(r\), \(s\) die Richtung der \Sp{vierten} und die Verhältnisse zwischen den Intensitäten bestimmt werden können. Die in \Go{or-1.2-s219}{§. 219}, \emph{b} gegebene graphische Methode, wenn bloss die Richtung der vierten Kraft gefunden werden soll, wird zwar jetzt unbrauchbar; indessen lässt sich dafür eine andere substituiren, die hinwiederum eben so wenig Anwendung findet, sobald das Viereck nicht mehr in einer Ebene begriffen ist.

Da nämlich am Puncte \(A\) die Kräfte \(p\), \(d\), \(a\) nach den Richtungen \(AP\), \(DA\), \(BA\), und am Puncte \(B\) die Kräfte \(q\), \(a\), \(b\) nach den Richtungen \(BQ\), \(AB\), \(CB\) im Gleichgewichte sind, so herrscht auch zwischen sämmtlichen sechs Kräften, also auch, weil \(a\) und \(a\) sich gegenseitig aufheben, zwischen \(p\), \(q\) und den nach \(DA\), \(CB\) gerichteten \(d\), \(b\) Gleichgewicht. Es muss folglich, sobald wir uns die Theile des Vierecks als ein fest zusammenhängendes Ganzes denken, die Resultante von \(p\) und \(q\) mit der Resultante der nach \(AD\) und \(BC\) gerichteten \(d\) und \(a\Sic{72}\) identisch sein. Diese gemeinsame Resultante geht mithin durch den Schneidepunct der Richtungen von \(p\) und \(q\), welcher \(T\) (vergl. \Go{or-fig-MB3_325.53_a}{Fig. 53}, \emph{b}) sei, und durch den Schneidepunct \(X\) der Linien \(AD\) und \(BC\). Da endlich \(p\), \(q\), \(r\), \(s\) im Gleichgewichte sind, und daher die Resultante von \(r\) und \(s\) der Resultante von \(p\) und \(q\) direct entgegengesetzt ist, so muss auch der Durchschnitt \(U\) der Richtungen von \(r\) und \(s\) in die Gerade \(TX\) fallen.

\Figs{\OneFig{MB3_332.53_b}{53, b}}
Sind demnach das ebene Viereck \(ABCD\) und die durch \(A\), \(B\), \NFolio{MB3}{333}\(C\) gehenden und in der Ebene des Vierecks enthaltenen Richtungen der Kräfte \(p\), \(q\), \(r\) gegeben, so verlängere man \(AD\), \(BC\) bis zu ihrem Durchschnitte \(X\), und \(p\), \(q\) bis zu ihrem Durchschnitte \(T\), ziehe die Gerade \(TX\), welche von \(r\) in \(U\) getroffen werde, und es wird \(DU\) die gesuchte Richtung von \(s\) sein.

\SecKey{1.2-s222}§. 222. \Sp{Zusätze}. \emph{a}) Ebenso, wie bewiesen worden, dass die Durchschnitte \(X\) von \(DA\) mit \(BC\), \(T\) von \(p\) mit \(q\), \(U\) von \(r\) mit \(s\) in einer Geraden enthalten sind, so müssen auch die Durchschnitte \(Y\) von \(AB\) mit \(CD\), \(V\) von \(s\) mit \(p\), \(W\) von \(q\) mit \(r\) in einer Geraden liegen. Man kann daher aus den gegebenen Richtungen von \(p\), \(q\), \(r\) die Richtung von \(s\) auch dergestalt finden, dass man die damit und mit dem Vierecke gegebenen Puncte \(W\) und \(Y\) durch eine Gerade verbindet. Wird diese Gerade von \(p\) in \(V\) geschnitten, so ist \(DV\) die gesuchte Richtung von \(s\).

\emph{b}) Von dem Vierecke \(UVTW\), welches die vier Kräfte bilden, gehen demnach die Diagonalen \(TU\) und \(VW\) durch die Durchschnitte \(X\) und \(Y\) je zweier gegenüberstehender Seiten des Vierecks \(ABCD\), auf dessen Ecken die Kräfte wirken. Nächstdem folgt hieraus der geometrische Satz:

\emph{Wird um ein ebenes Viereck \(ABCD\) in seiner Ebene ein anderes \(UVTW\) dergestalt beschrieben, dass die eine Diagonale \(TU\) des letzteren durch den Durchschnitt \(X\) des einen Paares gegenüberliegender Seiten des ersteren geht, so trifft auch die andere Diagonale \(VW\) des letzteren den Durchschnitt \(Y\) des anderen Paares gegenüberliegender Seiten des ersteren.}

\emph{c}) Ebenso, wie in \Go{or-1.2-s219}{§. 219} \emph{d}, so sind auch hier, wo die Figur eben ist, am Vierecke \(PQRS\) die Kräfte \(p\), \(q\), \(r\), \(s\), am Vierecke \(ABSR\) die Kräfte \(p\), \(q\), \(s\), \(r\) u. s. w. im Gleichgewichte. Der dort geführte Beweis ist zwar hier nicht mehr anwendbar, da er Vierecke, welche nicht eben sind, voraussetzt. Man kann sich aber von dem Gleichgewichte der jetzt ebenen Vielecke folgender Weise leicht überzeugen. --- Die auch hier geltende Proportion \Go{or-eq-1552-IS}{(I*)} gibt zu erkennen, dass die zwei Reihen von Puncten \(A\), \(Q\), \(C\), \(S\) und \(P\), \(B\), \(R\), \(D\) in eine solche Lage gegen einander gebracht werden können, bei welcher die vier Geraden \(AP\), \(QB\), \(CR\), \(SD\) sich in einem Puncte schneiden\Fn{\Sp{Steiner}, Systematische Entwickelung der Abhängigkeit geometrischer Gestalten, Art. 14.}.

\emph{Als nothwendige und hinreichende Bedingungen des Gleichgewichtes zwischen den Kräften, welche auf die Ecken des ebenen Vierecks} \NFolio{MB3}{334}\emph{\(ABCD\) wirken, lassen sich daher folgende zwei angeben: 1) Die Kräfte müssen in der Ebene des Vierecks enthalten sein und sich darin unter der Annahme, dass die Gestalt des Vierecks unveränderlich ist, das Gleichgewicht halten. 2) Die zwei Diagonalen des Vierecks müssen in eine solche Lage gegen einander gebracht werden können, dass die vier Geraden sich in einem Puncte schneiden, welche die vier Puncte der einen Diagonale, in denen sie von den vier Kräften getroffen wird, mit den entsprechenden Puncten der anderen verbinden.}

Sind daher die Kräfte \(p\), \(q\), \(r\), \(s\) am Vierecke \(ABCD\) im Gleichgewichte, so sind es auch die Kräfte \(p\), \(q\), \(s\), \(r\) am Vierecke \(ABSR\). Denn von \(p\), \(q\), \(s\), \(r\) werden die Diagonalen \(AS\) und \(BR\) des letzteren Vierecks resp. in \(A\), \(Q\), \(S\), \(C\) und \(P\), \(B\), \(D\), \(R\) getroffen. Dass aber diese zwei Reihen von Puncten in die verlangte Lage sich bringen lassen, folgt aus dem vorausgesetzten Gleichgewichte am Vierecke \(ABCD\).

\emph{d}) Da am Vierecke \(ABSR\) vier nach \(AP\), \(BQ\), \(DS\), \(CR\) gerichtete Kräfte im Gleichgewichte sein können, so muss nach \emph{b}) der Durchschnitt der zwei gegenüberliegenden Seiten \(RA\) und \(BS\), oder der Punct \(RA.BS\), wie wir der Kürze willen den Durchschnitt zweier Linien bezeichnen wollen, mit den Punkten \(AP.BQ\) und \(RC.SD\), d. i. mit \(T\) und \(U\), in einer Geraden liegen, und ebenso der Punct \(AB.SR\) mit den Puncten \(BQ.SD\) und \(AP.RC\) in einer Geraden sein. --- Auf gleiche Art liegt wegen des Gleichgewichtes am Vierecke \(PQRS\) der Punct \(PS.QR\) in der Geraden \(TU\) und der Punkt \(QP.RS\) in der Geraden \(VW\).

Man sieht, wie somit das Gleichgewicht der Vierecke \(PQRS\), \(ABSR\), \(\ldots\) zur Entdeckung noch mehrerer Relationen der Figur Veranlassung gibt.

\SecKey{1.2-s223}§. 223. Bei der uns jetzt beschäftigenden Aufgabe dürften noch folgende besondere Fälle eine Erwähnung verdienen.

1) Wenn die auf \(B\) und \(D\) wirkenden Kräfte \(q\) und \(s\) sich in einem Puncte der Diagonale \(AC\) begegnen, und daher \(S\) mit \(Q\) zusammenfällt, so wird
\[AQ:QC=AS:SC,\]
mithin zufolge \Go{or-eq-1552-IS}{(I*)} auch
\[BP:PD=BR:RD;\]
es fallen daher auch \(P\) und \(R\) zusammen, d. h. \emph{die auf \(A\) und \(C\) wirkenden Kräfte \(p\) und \(r\) schneiden sich alsdann in einem Puncte der Diagonale \(BD\).}

\NFolio{MB3}{335}Dasselbe folgt, wenn das Viereck kein ebenes ist, schon daraus, dass sich die Kräfte, wie an einem einzigen Körper, das Gleichgewicht halten müssen. Denn fällt \(S\) mit \(Q\) zusammen, so haben \(s\) und \(q\) eine durch \(Q\) gehende Resultante. Mithin müssen sich auch \(p\) und \(r\) zu einer, dieser Resultante gleichen und entgegengesetzten Kraft vereinigen lassen, und folglich in einer Ebene liegen. Schneidet nun diese Ebene die Diagonale \(BD\) im Puncte \(P\), so sind, weil \(p\) und \(r\) resp. in den Ebenen \(DAB\) und \(BCD\) liegen müssen, \(AP\) und \(CP\) die Richtungen von \(p\) und \(r\).

2) Ist das Viereck ein ebenes, und gehen die Richtungen dreier der vier Kräfte durch den Durchschnitt \(Z\) der Diagonalen, so muss nach vorigem Satze auch die Richtung der vierten diesen Durchschnitt treffen. Alsdann sind \(p\) und \(r\), so wie \(q\) und \(s\) einander direct entgegengesetzt, die vier Puncte \(P\), \(Q\), \(R\), \(S\) coïncidiren mit \(Z\) und es verhalten sich nach \Go{or-eq-1555-IIS}{(II*)}:
\[p:q=\frac{AZ.ZC}{AC}:\frac{BZ.ZD}{BD},\]
oder:
\[\frac{1}{p}:\frac{1}{q}=\frac{1}{AZ}+\frac{1}{ZC}:\frac{1}{BZ}+\frac{1}{ZD},\]
und ebenso
\[\frac{1}{q}:\frac{1}{r}=\frac{1}{BZ}+\frac{1}{ZD}:\frac{1}{CZ}+\frac{1}{ZA}.\]

\emph{Die entgegengesetzten Kräfte \(p\) und \(r\) sind daher einander gleich, und ebenso müssen auch \(q\) und \(s\) einander gleich sein.}

Diese Gleichheit fliesst unmittelbar auch aus der nöthigen Fortdauer des Gleichgewichtes, wenn die gegenseitige Lage von \(A\), \(B\), \(C\), \(D\) ganz unveränderlich angenommen wird. Ueberhaupt folgt daraus, dass, wenn drei der vier Kräfte sich in einem Puncte schneiden, auch die vierte diesen Punct treffen muss. Wird nun der Schneidepunct der Diagonalen zu diesem Puncte genommen, so fallen die Kräfte \(p\), \(r\), also auch ihre Resultante, in die Diagonale \(AC\), und die Kräfte \(q\), \(s\), sowie ihre Resultante, in die Diagonale \(BD\). Diese zwei Resultanten können aber nicht anders im Gleichgewichte sein, als wenn jede von ihnen Null ist; mithin müssen \(p\) und \(r\), und ebenso \(q\) und \(s\) einander gleich und direct entgegengesetzt sein.

3) Ist das Viereck ein Parallelogramm, so wird das Verhältniss der nach dem Mittelpuncte desselben gerichteten Kräfte:
\[(p=r):(q=s)=AC:BD.\]

\SecKey{1.2-s224}§. 224. Auf ganz ähnliche Art, wie bei einem Vierecke, lassen sich auch bei einem \Sp{mehrseitigen Vielecke}, dessen Seiten von \NFolio{MB3}{336}constanter Länge, dessen Winkel aber veränderlich sind, die Bedingungen ausdrücken, denen Kräfte, an den Ecken des Vielecks angebracht, beim Gleichgewichte unterworfen sein müssen. Es muss nämlich jede Kraft besonders mit den zwei Pressungen im Gleichgewichte sein, welche die Ecke des Vielecks, auf welche die Kraft zunächst wirkt, von den zwei anliegenden Seiten erleidet, und an jeder Seite müssen sich die zwei Pressungen auf die Enden der Seite das Gleichgewicht halten.

\emph{Hieraus fliessen aber die Bedingungen: 1), dass jede Kraft mit den zwei anliegenden Seiten in einer Ebene enthalten sein muss, und 2), dass, wenn jede Kraft nach den zwei anliegenden Seiten in zwei zerlegt wird, je zwei der somit entstehenden Kräfte, welche auf die beiden Enden einer Seite wirken, einander gleich und entgegengesetzt sein müssen.}

Sind daher das Vieleck und die Richtungen der Kräfte, bis auf eine, gegeben, so kann man ebenso, wie in \Go{or-1.2-s219}{§. 219}, \emph{a}, die noch übrige Richtung und die Verhältnisse sämmtlicher Kräfte zu einander bestimmen.

Wird bloss die noch fehlende Richtung verlangt, und ist das Vieleck in einer Ebene enthalten, so kann man ähnlicher Weise, wie in \Go{or-1.2-s221}{§. 221}, die Richtung auch durch blosses Ziehen gerader Linien finden, woraus, da dieses immer auf mehrfache Art sich bewerkstelligen lässt, neue geometrische Sätze, das Liegen von Puncten in Geraden betreffend, hervorgehen.

Seien z. B. das Fünfeck \(ABCDE\) (vergl. \Go{or-fig-MB3_336.54}{Fig. 54}) und die Richtungen der auf \(A\), \(B\), \(C\), \(D\) wirkenden Kräfte \(p\), \(q\), \(r\), \(s\) gegeben, und werde die Richtung der an \(E\) anzubringenden Kraft \(t\) gesucht. Bezeichnet man der Kürze willen die Resultante von \(p\) und \(q\) mit \((pq)\), die Resultante von \(p\), \(q\), \(r\) mit \((pqr)\), u. s. w., so geht aus ähnlichem Grunde wie beim Vierecke in \Go{or-1.2-s221}{§ 221},
\[\begin{array}{rl} (pq)\text{ durch die Puncte } & p.q\text{ und }EA.BC, \\ (pqr)\quad\text{-}\quad\text{-}\quad\text{-}\quad & (pq).r\text{ und }EA.CD, \\ (pqrs)\text{, also auch }t\text{, durch die Puncte } & (pqr).s\text{ und }E. \end{array}\]

\Figs{\OneFig{MB3_336.54}{54}}
Hiermit kann man also nach und nach die Richtungen von \((pq)\), \((pqr)\) und \(t\) durch Ziehen von Geraden finden. Auch kann man umgekehrt zuerst \((sr)\), hieraus \((srq)\) und hieraus \((srqp)\) oder \(t\) bestimmen.

\NFolio{MB3}{337}Ein noch anderes Verfahren besteht darin, dass man ebenso, wie \((pq)\), noch \((qr)\) und \((rs)\) sucht, hierauf \((pqr)\) durch \((pq).r\) und \(p.(qr)\), und \((qrs)\) durch \((qr).s\) und \(q.(rs)\) legt, und endlich zwei der drei Punkte \((pqr).s\), \((pq).(rs)\), \(p.(qrs)\) bestimmt. Denn diese drei Puncte sind in der gesuchten Richtung von \(t\) oder \((pqrs)\) enthalten.

Die aus diesen verschiedenartigen Constructionen sich ergebenden geometrischen Sätze mit Worten auszudrücken, bleibe dem Leser überlassen.

Sehr bemerkenswerth ist es noch, dass man zu dergleichen geometrischen Sätzen auch schon durch Betrachtung eines \Sp{einzigen} Körpers und durch Zuhülfenahme des einzigen Satzes gelangen kann, dass sich von drei in einer Ebene liegenden und sich in einem Puncte schneidenden Geraden die eine, welche man will, als die Richtung der Resultante zweier nach den beiden anderen Geraden wirkenden Kräfte ansehen lässt.

Sind also z. B. \(p\), \(q\), \(r\), \(s\) irgend vier in einer Ebene enthaltene Gerade, und legt man durch die Puncte \(p.q\), \(q.r\), \(r.s\) in derselben Ebene willkürlich drei andere Gerade \((pq)\), \((qr)\), \((rs)\), so kann man letztere immer als die Richtungen der Resultanten von Kräften betrachten, welche die Richtungen von \(p\) und \(q\), etc. haben. Hieraus kann man, wie vorhin, die Resultanten \((pqr)\) und \((qrs)\) bestimmen und damit drei Puncte finden, deren jeder in der Resultante aller vier Kräfte liegen muss, also drei Puncte, die in einer Geraden sind. Der hieraus entspringende geometrische Satz führt übrigens, gleich dem in \Go{or-1.2-s222}{§. 222}, \emph{b} und, wie \Go{or-fig-MB3_337.55}{Fig. 55} zeigt, auf ein eingeschriebenes und ein umschriebenes Vieleck, von welchem letzteren die Diagonalen durch die Durchschnitte der gegenüberliegenden Seiten des ersteren gehen.

\Figs{\OneFig{MB3_337.55}{55}}
\Figs{\OneFig{MB3_337.56}{56}}
\SecKey{1.2-s225}§. 225. \Sp{Aufgabe}. \emph{Die Bedingungen des Gleichgewichtes zwischen vier Kräften \(P\), \(Q\), \(R\), \(S\) zu finden, welche auf die Seiten eines} \NFolio{MB3}{338}\emph{Vierecks \(ABCD\) wirken}, (vergl. \Go{or-fig-MB3_337.56}{Fig. 56}), \emph{dessen Seiten von constanter Länge, dessen Winkel aber veränderlich sind.}

\Sp{Auflösung}. Seien \(F\), \(G\), \(H\), \(I\) die in den Seiten \(AB\), \(BC\), \(CD\), \(DA\) gelegenen Angriffspuncte der Kräfte, und \(FK\), \(GL\), \(HM\), \(IN\) die Richtungen der letzteren. Beim Gleichgewichte des Systems wirken nun auf die Seiten \(DA\) und \(AB\) im Puncte \(A\), in welchem sie mit einander verbunden sind, zwei einander gleiche und entgegengesetzte Pressungen, welche resp. \(n\) und \(-n\) heissen. Desgleichen wirken auf \(AB\) und \(BC\) in \(B\) zwei einander gleiche und entgegengesetzte Pressungen \(k\) und \(-k\). Da nun an jedem Theile des Systems die auf ihn wirkenden Kräfte und Pressungen für sich im Gleichgewichte sind, so halten an der Linie \(AB\) die Pressungen \(-n\) und \(k\) der Kraft \(P\) das Gleichgewicht, und es müssen daher die Richtungen der beiden ersteren der Richtung der letzteren in einem und demselben Puncte begegnen. Sei \(K\) dieser Punct, so fallen \(-n\) und \(k\), also auch \(n\) und \(-k\), in \(AK\) und \(BK\), und es erhellt aus gleichem Grunde, dass die Richtung \(AK\) der Richtung \(IN\) in einem Puncte \(N\), und \(BK\) der Richtung \(GL\) in einem Puncte \(L\) begegnen muss, und dass \(DN\) und \(CL\) sich in einem Puncte \(M\) der Geraden \(HM\) schneiden müssen. Die auf die Seiten \(BC\) und \(CD\) in \(C\) wirkenden Pressungen fallen alsdann in \(LM\), und die Pressungen auf die Seiten \(CD\) und \(DA\) in \(D\) fallen in \(MN\).

1) Die erste Bedingung des Gleichgewichtes beruht demnach auf der Möglichkeit, ein Viereck \(KLMN\) zu verzeichnen, dessen Seiten durch die Ecken des Vierecks \(ABCD\) gehen, und dessen Ecken in den Richtungen \(FK\), \(GL\), \(HM\), \(IN\) der Kräfte liegen. --- Denkt man sich das Viereck \(ABCD\) und die Richtungen \(FK\), \(\ldots\) gegeben, und ist die Figur in einer Ebene enthalten, so führt die Forderung, das Viereck \(KLMN\) zu beschreiben, zu einer Gleichung des zweiten Grades und ist daher im Allgemeinen entweder auf doppelte Weise, oder gar nicht erfüllbar. Ist aber die Figur nicht eben, so ist die Construction von \(KLMN\) nur bei gewissen speciellen Lagen der Richtungen \(FK\), \(\ldots\) gegen das Viereck \(ABCD\) möglich. Da ferner durch Zerlegung der durch die Ecken des Vierecks \(KLMN\) gehenden Kräfte \(P\), \(Q\), \(R\), \(S\) nach den Seiten desselben Vierecks die auf \(A\), \(B\), \(C\), \(D\) wirkenden Pressungen sich ergeben, --- z. B. durch Zerlegung der nach \(FK\) gerichteten Kraft \(P\) nach den Seiten \(NK\) und \(KL\) die Pressungen \(n\) und \(k\), --- und da je zwei dieser Pressungen, welche in dieselbe Seite fallen, sich gegenseitig aufheben, so ist die zweite Bedingung des Gleichgewichtes: dass, wenn man die Seitenlängen des Vierecks \(KLMN\) constant und die Winkel desselben veränderlich annimmt, die Kräfte \(P\), \(Q\), \(R\), \(S\), an den Spitzen dieses \NFolio{MB3}{339}Vierecks angebracht, im Gleichgewichte sind. Es müssen daher (\Go{or-1.2-s219}{§. 219}, \emph{d})

2) wenn die gegenseitige Lage der Theile, worauf die Kräfte wirken, unveränderlich angenommen wird, die Kräfte im Gleichgewichte sein; und diese Bedingung reicht hin, wenn das Viereck \(KLMN\) nicht eben ist. Denn die alsdann noch nöthige Bedingung, dass die Richtungen \(FK\), \(GL\), \(\ldots\) resp. in die Ebenen \(NKL\), \(KLM\), \(\ldots\) fallen, ist hier bereits erfüllt, da \(FK\) in der Ebene \(AKB\), also auch in der Ebene \(NKL\) liegt, u. s. w. Wenn aber das Viereck \(ABCD\) und die darauf wirkenden Kräfte, folglich auch das Viereck \(KLMN\), in einer Ebene enthalten sind, so müssen

3) die Diagonalen des von den Kräften gebildeten Vierecks die Durchschnitte der gegenüberstehenden Seiten des Vierecks \(KLMN\) treffen (\Go{or-1.2-s221}{§. 221}).

Dass diese Bedingungen des Gleichgewichtes jederzeit hinreichen, leuchtet ein. Denn sind die Kräfte am Vierecke \(KLMN\), auf dessen Ecken sie wirken, im Gleichgewichte, so sind sie es zu Folge des zu Anfange dieses §. Gesagten, auch dann, wenn sie an den Seiten irgend eines in \(KLMN\) einbeschriebenen Vierecks da, wo sie dieselben treffen, angebracht werden.

\SecKey{1.2-s226}§. 226. Wir wollen jetzt die Bedingungen dieses Gleichgewichtes am Vierecke durch \Sp{Gleichungen} auszudrücken suchen, dabei jedoch nur den Fall berücksichtigen, wenn das Viereck und die Kräfte \Sp{in einer und derselben Ebene} enthalten sind. Am Einfachsten werden wir hierbei verfahren, wenn wir die an den Seiten angebrachten Kräfte in andere verwandeln, welche auf die Spitzen wirken. Denn hierdurch werden wir in den Stand gesetzt, von den bereits in \Go{or-1.2-s220}{§. 220} erhaltenen Formeln unmittelbaren Gebrauch zu machen.

Sei zu dem Ende
\[\begin{array}{llll} AB=a, & BC=b, & CD=c, & DA=d; \\ AF=a_1, & FB=a_2, & BG=b_1, & GC=b_2,\quad \ldots \end{array}\]
also
\[a_1+a_2=a,\quad b_1+b_2=b,\quad \ldots\]
Man zerlege nun die in \(F\) angebrachte Kraft \(P\) in zwei mit ihr parallele auf die Endpuncte \(A\), \(B\) der Seite \(AB\) wirkende Kräfte \(\frac{a_2}{a}\cdot P\) und \(\frac{a_1}{a}\cdot P\) (\Go{or-1.1-s26}{§. 26}, \emph{c}). Ebenso setze man statt der in \(I\) angebrachten Kraft \(S\) zwei ihr parallele auf \(D\) und \(A\) wirkende Kräfte \(\frac{d_2}{d}\cdot S\) \NFolio{MB3}{340}und \(\frac{d_1}{d}\cdot S\), und verfahre auf gleiche Art mit den Kräften \(Q\) und \(R\).

Werden daher noch die Winkel, welche die Richtungen der Kräfte \(P\), \(Q\), \(R\), \(S\) und die Linien \(AB\), \(BC\), \(CD\), \(DA\) mit einer willkürlich in der Ebene gezogenen Axe machen, resp. mit \(\mathrm{P}\), \(\mathrm{Q}\), \(\mathrm{R}\), \(\mathrm{S}\) und \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) bezeichnet, so wirken jetzt auf \(A\) die zwei Kräfte \(S\cdot\frac{d_1}{d}\) und \(P\cdot\frac{a_2}{a}\) nach den durch die Winkel \(\mathrm{S}\) und \(\mathrm{P}\) bestimmten Richtungen, auf \(B\) die Kräfte \(P\cdot\frac{a_1}{a}\) und \(Q\cdot\frac{b_2}{b}\) nach den durch \(\mathrm{P}\) und \(\mathrm{Q}\) bestimmten Richtungen etc., und hat man zu Folge der Gleichung am Ende von \Go{or-1.2-s220}{§. 220}, wenn statt der dortigen Kräfte \(p\), \(p'\), \(q\), \(q'\) resp. \(S\cdot\frac{d_1}{d}\), \(P\cdot\frac{a_2}{a}\), \(P\cdot\frac{a_1}{a}\), \(Q\cdot\frac{b_2}{b}\), und statt der dortigen Winkel \(\mathrm{p}\), \(\mathrm{p}'\), \(\mathrm{q}\), \(\mathrm{q}'\) resp. \(\mathrm{S}\), \(\mathrm{P}\), \(\mathrm{P}\), \(\mathrm{Q}\) gesetzt werden:
\[\begin{gathered} S\frac{d_1}{d}\frac{\sin(\mathrm{S}-\mathrm{d})}{\sin(\mathrm{a}-\mathrm{d})}+P\left(\frac{a_2}{a}\frac{\sin(\mathrm{P}-\mathrm{d})}{\sin(\mathrm{a}-\mathrm{d})}+\frac{a_1}{a}\frac{\sin(\mathrm{P}-\mathrm{b})}{\sin(\mathrm{a}-\mathrm{b})}\right) \\ +Q\frac{b_2}{b}\frac{\sin(\mathrm{Q}-\mathrm{b})}{\sin(\mathrm{a}-\mathrm{b})}=0, \end{gathered}\]
und ebenso noch drei andere Gleichungen, welche auch schon aus dieser durch gehörige Verwandlung der Buchstaben in die nächstfolgenden hervorgehen und mit ihr die Bedingungen des Gleichgewichtes ausmachen.

Da in diesen vier Gleichungen nicht die Seiten des Vierecks selbst, sondern nur die Winkel derselben unter sich und mit den Kräften, so wie die Verhältnisse vorkommen, nach denen die Seiten durch die Angriffspuncte der Kräfte getheilt werden, so erhellt, dass, wenn auf die jetzt in Rede stehende Weise Gleichgewicht an einem Vierecke stattfindet, dieselben Kräfte auch an jedem anderen Vierecke im Gleichgewichte sein werden, welches dem ersteren nicht ähnlich, sondern mit ihm nur gleichwinklig ist, und dessen Seiten mit den Kräften dieselben Winkel, wie im ersteren, machen und von den Angriffspuncten nach denselben Verhältnissen, wie im ersteren, getheilt werden.

Aus allen vier Gleichungen lassen sich die vier Kräfte eliminiren, und man bekommt damit eine Gleichung, mittelst welcher, wenn z. B. das Viereck, die Angriffspuncte in den Seiten desselben und die Richtungen dreier Kräfte gegeben sind, die Richtung der vierten gefunden werden kann. Es drückt diese Gleichung die Bedingung aus, unter welcher das Viereck \(KLMN\), welches um das Viereck \(ABCD\) und in das von den Kräften gebildete Viereck möglichen Falles beschrieben werden kann, eine solche Lage hat, dass \NFolio{MB3}{341}die Durchschnitte seiner gegenüberstehenden Seiten in die Diagonalen des Vierecks der Kräfte fallen. --- Die gegenseitigen Verhältnisse zwischen den vier Kräften können dann gleichfalls bestimmt werden.

\SecKey{1.2-s227}§. 227. Zum Beschlusse der Untersuchungen über das Gleichgewicht am Vierecke mögen noch einige merkwürdige specielle Fälle folgen, die aber so einfach sind, dass, um sie zu beurtheilen, es angemessener sein wird, zu den Principien selbst zurückzukehren, als von den zuletzt entwickelten Formeln Gebrauch zu machen.

\Sp{Aufgabe}. \emph{Die Bedingungen des Gleichgewichtes zwischen zwei Kräften \(P\) und \(R\) zu finden, welche in \(F\) und \(H\)} (vergl. \Go{or-fig-MB3_341.57}{Fig. 57}) \emph{an zwei gegenüberliegenden Seiten \(AB\) und \(CD\) eines Vierecks mit constanten Seitenlängen und veränderlichen Winkeln angebracht sind.}

\Sp{Auflösung}. Weil an der Seite \(DA\) keine Kraft angebracht ist, so müssen sich die auf \(DA\) in \(D\) und \(A\) wirkenden Pressungen allein das Gleichgewicht halten, und ihre Richtungen müssen daher in \(DA\) fallen. Die Pressung, welche \(AB\) in \(A\) erleidet, fällt daher ebenfalls in \(DA\), und aus ähnlichem Grunde die Pressung auf \(AB\) im Puncte \(B\) in \(BC\). Da nun an \(AB\) die in \(F\) angebrachte Kraft \(P\) mit den Pressungen in \(A\) und \(B\) im Gleichgewichte sein muss, so müssen sich \(DA\), \(BC\) und die Richtung von \(P\) in einem Puncte \(X\) schneiden, woraus zugleich folgt, dass 1) das Viereck ein ebenes sein muss. Da ferner das Gleichgewicht nicht aufhören darf, wenn die Seiten des Vierecks unbeweglich gegen einander angenommen werden, so müssen 2) die Kräfte \(P\) und \(R\) einander gleich und direct entgegengesetzt sein, also in die Gerade \(FH\) fallen, und diese Gerade muss 3) den Durchschnitt \(X\) von \(DA\) mit \(BC\) treffen, weil \(FX\) die Richtung von \(P\) war. --- Dass diese drei nothwendigen Bedingungen auch hinreichend sind, erhellt ohne weitere Erörterung.

\Figs{\OneFig{MB3_341.57}{57}}
\SecKey{1.2-s228}§. 228. \Sp{Zusätze}. \emph{a}) Wird die Seite \(CD\) unbeweglich angenommen, und wirkt nur auf \(AB\) in \(F\) eine Kraft \(P\), so zeigt sich auf gleiche Weise, dass nur dann und dann immer Gleichgewicht stattfindet, wenn das Viereck ein ebenes ist, und wenn die Richtung von \(P\) durch den Durchschnitt \(X\) der beiden übrigen Seiten geht.

\emph{b}) Wird das Viereck \(ABCD\), während \(CD\) unbewegt bleibt, in seiner Ebene verschoben, so beschreibt jeder Punct \(F\) der Seite \(AB\) eine gewisse Curve, --- die Puncte \(A\) und \(B\) Kreise um \(D\) und \(C\) als \NFolio{MB3}{342}Mittelpuncte. --- Statt daher den Angriffspunct \(F\) als einen bestimmten Punct in der beweglichen Geraden \(AB\) zu betrachten, kann man ihn auch als einen in einer unbeweglichen Curve (in der von ihm beschriebenen) beweglichen Punct ansehen. Dieser Ansicht zu Folge muss aber die Kraft auf der Curve normal sein, und wir schliessen daraus:

\emph{Wird ein ebenes Viereck \(ABCD\), dessen Seitenlängen constant sind, dessen Winkel aber sich ändern können, in seiner Ebene verschoben, während eine Seite \(CD\) festgehalten wird, so vereinigen sich die Normalen aller der Curven, welche die Puncte der gegenüberliegenden Seite \(AB\) beschreiben, stets in einem Puncte, in demjenigen nämlich, in welchem sich die beiden anderen Seiten \(DA\) und \(BC\), als Normalen der von \(A\) und \(B\) beschriebenen Kreise, schneiden}\Fn{Von dieser Eigenschaft des Vierecks kann man sich folgendergestalt auch geometrisch überzeugen. Seien \(A'\), \(B'\), \(F'\) die Oerter, welche \(A\), \(B\), \(F\) nach einer unendlich kleinen Verschiebung einnehmen, so sind \(DAA'\) und \(CBB'\), folglich auch \(XAA'\) und \(XBB'\), rechte Winkel, folglich \(XA'=XA\) und \(XB'=XB\); und weil auch \(A'B'=AB\), so sind die Dreiecke \(XAB\) und \(XA'B'\) einander gleich und ähnlich. Die Linie \(AB\) kann daher auch dadurch in die Lage \(A'B'\) gebracht werden, dass man das Dreieck \(XAB\) um \(X\) dreht. Alsdann aber beschreibt ebenso, wie \(A\) und \(B\), auch jeder andere Punkt \(F\) der Linie \(AB\) ein Element \(FF'\), welches auf seiner Verbindungslinie \(FX\) mit \(X\) normal ist.}.

c) Werde, wie in \Go{or-1.2-s227}{§. 227}, \(CD\) wieder beweglich angenommen, und seien \(P\) und \(R\) zwei sich das Gleichgewicht haltende Kräfte. Seien überdies \(BC\) und \(DA\) einander parallel (vergl. \Go{or-fig-MB3_342.58}{Fig. 58}), also ihr Durchschnitt unendlich entfernt, so muss mit ihnen auch \(FH\) parallel sein. Man ziehe mit \(BC\) und \(DA\) noch eine zweite Parallele \(F'H'\), welche \(AB\) und \(CD\) in \(F'\) und \(H'\) schneide, und bringe in diesen Puncten zwei Kräfte \(P'\) und \(R'\) an, welche resp. den \(P\) und \(R\) gleich und entgegengesetzt sind, folglich mit ihren Richtungen in \(F'H'\) fallen und einander das Gleichgewicht halten. Alsdann wird auch zwischen den vier Kräften \(P\), \(P'\), \(R\), \(R'\) Gleichgewicht bestehen. Es bilden aber \(P\), \(P'\) ein Paar, und \(R\), \(R'\) ein zweites Paar, das in der Ebene des ersteren liegt und mit ihm ein gleiches, aber entgegengesetztes Moment hat. Da nun ein Paar in seiner Ebene und an dem Körper, woran es angebracht ist, ohne Aenderung seiner Wirkung beliebig verlegt werden kann, wenn nur sein Moment sowohl dem Sinne als der absoluten Grösse nach dasselbe bleibt, so schliessen wir:

\Figs{\OneFig{MB3_342.58}{58}}
\NFolio{MB3}{343}\emph{Bei einem Vierecke \(ABCD\) mit constanten Seitenlängen und veränderlichen Winkeln, von welchem zwei Seiten \(BC\) und \(DA\) einander parallel sind, halten sich zwei in der Ebene des Vierecks an den beiden anderen Seiten \(AB\) und \(CD\) angebrachte Kräftepaare \(P\), \(P'\) und \(R\), \(R'\) unter denselben Bedingungen, wie an einem einzigen Körper, das Gleichgewicht.}

\emph{d}) Sei noch \(AB\) parallel mit \(CD\), also das Viereck ein Parallelogramm (vergl. \Go{or-fig-MB3_343.59}{Fig. 59}). Man nehme in \(AB\) beliebig zwei Puncte \(F\), \(F'\), in \(CD\) einen beliebigen Punct \(H\), und trage von \(H\) nach \(H'\) eine Linie gleich \(FF'\). Man bringe ferner an \(F\), \(F'\), \(H\), \(H'\) und in der Ebene des Vierecks vier einander gleiche Kräfte \(P\), \(P'\), \(R\), \(R'\) an, von denen \(P\) und \(R'\) einerlei Richtung, \(P'\) und \(R\) die entgegengesetzte haben. Zwischen diesen vier Kräften herrscht nach vorigem Satze Gleichgewicht. Denn \(P\), \(P'\) und \(R\), \(R'\) sind zwei an \(AB\) und \(CD\) wirkende Paare von einander gleichen und entgegengesetzten Momenten. Mithin sind \(P\) und \(R\) gleichwirkend mit \(-P'\) und \(-R'\), d. h.

\Figs{\OneFig{MB3_343.59}{59}}
\emph{Die Wirkung eines Paares, dessen Kräfte an zwei gegenüberliegenden Seiten und in der Ebene eines Parallelogramms mit constanten Seitenlängen und veränderlichen Winkeln angebracht sind, wird nicht geändert, wenn man die Kräfte ihren anfänglichen Richtungen parallel bleiben lässt, ihre Angriffspuncte aber in den Seiten, worin sie liegen, um gleich viel und nach einerlei Seite hin verrückt.}

\SecKey{1.2-s229}§. 229. \Sp{Aufgabe}. \emph{Von einem Vierecke \(ABCD\)} (vergl. \Go{or-fig-MB3_343.60}{Fig. 60}), \emph{dessen Seitenlängen constant und dessen Winkel veränderlich sind, ist die eine Ecke \(D\) unbeweglich. Die Bedingungen des Gleichgewichtes zwischen zwei Kräften \(P\) und \(Q\) zu finden, welche auf die zwei der Ecke nicht anliegenden Seiten \(AB\) und \(BC\) in \(F\) und \(G\) wirken.}

\Sp{Auflösung}. An der Seite \(DA\), deren einer Endpunct \(D\) mit einem unbeweglichen Puncte verbunden ist, muss die Pressung auf \(D\) mit der Pressung auf den anderen Endpunct \(A\) im Gleichgewichte sein. Beide Pressungen, \NFolio{MB3}{344}also auch die Pressung auf \(A\), als den einen Endpunct von \(AB\), fallen daher in \(DA\).

\Figs{\OneFig{MB3_343.60}{60}}
An der Seite \(AB\) sind die Pressungen auf die Endpuncte \(A\) und \(B\) derselben mit der Kraft \(P\) im Gleichgewichte. Da nun die Pressung auf \(A\) in \(DA\) fällt, so muss \(P\) mit \(DA\) in einer Ebene liegen, und wenn demnach \(P\) die \(DA\) in \(M\) schneidet, so fällt die Pressung auf \(B\) in \(BM\).

Die Pressung auf \(B\), als den einen Endpunct von \(BC\), fällt daher gleichfalls in \(BM\); die Pressung auf der Seite \(BC\) anderes Ende \(C\) fällt in \(CD\) wegen des unbeweglichen Punctes, an welchem \(CD\) mit dem Ende \(D\) befestigt ist. Mit beiden Pressungen zusammen ist aber die Kraft \(Q\) im Gleichgewichte. Mithin müssen \(BM\) und \(CD\) in einer Ebene liegen, und die Richtung von \(Q\) muss den Durchschnitt \(N\) dieser Geraden treffen.

Hieraus fliessen nun zunächst folgende Bedingungen des Gleichgewichtes: 1) das Viereck \(ABCD\) muss ein ebenes sein; 2) die Richtungen der Kräfte \(P\) und \(Q\) müssen in dieser Ebene begriffen sein; 3) die Puncte \(M\) und \(N\), in denen diese Richtungen resp. die Seiten \(DA\) und \(CD\) treffen, müssen mit der Ecke \(B\) in einer Geraden liegen.

Sind daher das ebene Viereck \(ABCD\), die beiden Angriffspuncte \(F\), \(G\) und die Richtung \(MF\) der einen Kraft \(P\) gegeben, so findet man damit auch die Richtung \(GN\) der anderen \(Q\). Kennt man ferner die Intensität der einen Kraft \(P\), so ergibt sich die Intensität der anderen \(Q\) dadurch, dass, wenn man \(P\) nach \(MA\) und \(MB\) und \(Q\) nach \(BN\) und \(CN\) zerlegt, die zwei in \(MB\) fallenden Kräfte sich aufheben müssen.

Es verhält sich aber, wenn man diese in \(MB\) fallenden, durch die Zerlegung von \(P\) und \(Q\) sich ergebenden, Kräfte \(Z\) und \(-Z\) nennt:
\[\begin{gathered} P:Z=\sin AMB:\sin AMF=\frac{AB}{MB}:\frac{AF}{MF}, \\ Q:-Z=\sin BNC:\sin GNC=\frac{BC}{NB}:\frac{GC}{NG}; \end{gathered}\]
folglich:
\[P:Q=-\frac{AB}{MB}\cdot\frac{MF}{AF}:\frac{BC}{NB}\cdot\frac{NG}{GC}.\]

Die Erfüllung dieser Proportion ist daher die vierte und letzte Bedingung des Gleichgewichtes.

\SecKey{1.2-s230}§. 230. \Sp{Zusätze}. \emph{a}) Heissen \(U\), \(V\) die Durchschnitte von \(BC\) mit \(MA\), \(MF\), und \(W\), \(X\) die Durchschnitte von \(AB\) mit \(NG\) und \(NC\), so findet sich ebenso, wie vorhin:
\NFolio{MB3}{345}\[P:Z=\frac{UB}{MB}:\frac{UV}{MV},\quad Q:-Z=\frac{BX}{NB}:\frac{WX}{NW},\]
folglich:
\[P:Q=-\frac{UB}{MB}\cdot\frac{MV}{UV}:\frac{BX}{NB}\cdot\frac{NW}{WX}.\]

\emph{b}) Ist das Viereck \(ABCD\) ein Parallelogramm, so sind \(U\) und \(X\) unendlich entfernte Puncte, folglich \(UB:UV=1\), \(BX:WX=1\), und man hat daher in diesem Falle:
\[P:Q=-\frac{MV}{MB}:\frac{NW}{NB}.\]

\emph{c}) Wenn der Punct \(M\), in welchem die Richtung von \(P\) die Seite \(DA\) trifft, in \(D\) fällt, so fällt damit auch \(N\) zusammen, und es wird, wenn zugleich das Viereck ein Parallelogramm ist (vergl. \Go{or-fig-MB3_345.61}{Fig. 61}):
\[P:Q=-DV:DW,\]
oder, weil
\[DV=DC\frac{\sin C}{\sin V}\]
und
\[DW=DA\frac{\sin A}{\sin W}\]
ist:
\[P.BC.\sin P^{\wedge}BC+Q.AB.\sin Q^{\wedge}AB=0.\]

\Figs{\OneFig{MB3_345.61}{61}}
\emph{d}) Will man den bisher unbeweglichen Punct \(D\) beweglich sein lassen, so muss man an ihm eine mit \(P\) und \(Q\) das Gleichgewicht haltende Kraft, oder auch zwei den \(P\) und \(Q\) gleiche, parallele und entgegengesetzte Kräfte \(P'\) und \(Q'\) anbringen. Ist dabei das Viereck ein Parallelogramm, so kann man nach \Go{or-1.2-s228}{§. 228}, \emph{d} die Angriffspuncte des Paares \(P\), \(P'\) in \(AB\) und \(DC\) um gleichviel nach einerlei Seite hin und ebenso die Angriffspuncte von \(Q\) und \(Q'\) in \(CB\) und \(DA\) fortrücken lassen, ohne dass das Gleichgewicht verloren geht. Hierdurch erhält man die Bedingungen, unter denen am Parallelogramm \(ABCD\) ein Paar von Kräften, deren Angriffspuncte in zwei gegenüberliegende Seiten fallen, mit einem anderen Paare, welches auf die beiden anderen Seiten wirkt, im Gleichgewichte ist.

Treffen die Richtungen von \(P\) und \(Q\) den Punct \(D\), so sind ihnen \(P'\) und \(Q'\) direct entgegengesetzt, und es ergibt sich damit das Resultat:

\emph{An einem Parallelogramm \(ABCD\), welches constante Seitenlängen und veränderliche Winkel hat, sind zwei auf die gegenüberliegenden Seiten \(AB\), \(CD\) wirkende einander gleiche und direct entgegengesetzte Kräfte \(P\), \(P'\) mit zwei auf die beiden anderen Seiten \(BC\), \(DA\) wirkenden \NFolio{MB3}{346}Kräften \(Q\), \(Q'\) im Gleichgewichte, wenn letztere ebenfalls einander gleich und direct entgegengesetzt sind, und wenn überdies}
\[P.BC.\sin P^{\wedge}BC+Q.AB.\sin Q^{\wedge}AB=0\]
\emph{ist.}

\SecKey{1.2-s231}§. 231. \Sp{Aufgabe}. \emph{Drei Puncte \(A\), \(B\), \(C\)} (vergl. \Go{or-fig-MB3_346.62}{Fig. 62}) \emph{sind in drei unbeweglichen Geraden \(l\), \(m\), \(n\) einer Ebene beweglich. In derselben Ebene wirken auf drei Gerade \(a\), \(b\), \(c\), welche resp. den Puncten \(B\) und \(C\), \(C\) und \(A\), \(A\) und \(B\) zu begegnen genöthigt sind, resp. die Kräfte \(P\), \(Q\), \(R\). Die Bedingungen des Gleichgewichtes zwischen diesen Kräften zu finden.}

\Sp{Auflösung}. Das vorgelegte System besteht aus sechs beweglichen Theilen, drei Punkten \(A\), \(B\), \(C\) und drei Linien \(a\), \(b\), \(c\), von deren jedem besonders das Gleichgewicht zu berücksichtigen ist.

Der Punkt \(A\), den wir zuerst betrachten wollen, ist in der Linie \(l\) beweglich, und an ihm sind die Linien \(b\), \(c\) beweglich; von diesen drei Linien erleidet er drei normale Pressungen, welche sich das Gleichgewicht halten müssen. Sind daher \(p\), \(b_1\), \(c_1\) diese drei Pressungen, so hat man, weil ihre Richtungen dieselben Winkel mit einander machen, als die auf ihnen normalen \(l\), \(b\), \(c\):
\[p:b_1:c_1=\sin bc:\sin cl:\sin lb,\]
oder, wenn \(L\), \(M\), \(N\) die gegenseitigen Durchschnitte von \(l\), \(m\), \(n\) sind:
\[b_1:c_1=\sin BAN:\sin MAC.\]

\Figs{\OneFig{MB3_346.62}{62}}
Auf gleiche Weise ist, wenn \(c_2\) und \(a_2\) die von den Linien \(c\) und \(a\) auf den Punkt \(B\) normal ausgeübten Pressungen bezeichnen:
\[c_2:a_2=\sin CBL:\sin NBA,\]
und, wenn \(a_3\), \(b_3\) die normalen Pressungen auf \(C\) von \(a\) und \(b\) sind;
\[a_3:b_3=\sin ACM:\sin LCB.\]

Gehen wir jetzt zu dem Gleichgewichte der drei Linien \(a\), \(b\), \(c\) über. --- Die Linie \(a\), welche nur der Bedingung unterworfen ist, dass sie durch die zwei Puncte \(B\) und \(C\) geht, erleidet von diesen Puncten die normalen Pressungen \(-a_2\) und \(-a_3\), und diese müssen mit der an der Linie angebrachten Kraft \(P\) im Gleichgewichte sein. Die Richtung dieser Kraft muss daher gleichfalls die Linie rechtwinklig schneiden, und wenn \(F\) der Angriffspunct von \(P\) ist, so muss sich verhalten:
\NFolio{MB3}{347}\[P:a_2:a_3=BC:FC:BF.\]

Aus gleichen Gründen sind auch \(Q\) und \(R\) auf \(b\) und \(c\) normal, und man hat, wenn \(G\) und \(H\) die Angriffspuncte dieser Kräfte bezeichnen:
\[\begin{gathered} Q:b_3:b_1=CA:GA:CG, \\ R:c_1:c_2=AB:HB:AH. \end{gathered}\]

Eliminirt man aus diesen drei einfachen und drei Doppel-Proportionen die sechs Pressungen, so erhält man zuerst die Verhältnisse zwischen den drei Kräften:
\[\EqKey{or-eq-1642-I}\left\{\begin{aligned} Q:R&=CA.HB.\sin BAN:AB.CG.\sin MAC, \\ R:P&=AB.FC.\sin CBL:BC.AH.\sin NBA, \\ P:Q&=BC.GA.\sin ACM:CA.BF.\sin LCB; \end{aligned}\right.\tag{I}\]
und wenn man diese Verhältnisse zusammensetzt:
\[\EqKey{or-eq-1642-II}\frac{BF}{FC}\cdot\frac{CG}{GA}\cdot\frac{AH}{HB}=\frac{MA}{AN}\cdot\frac{NB}{BL}\cdot\frac{LC}{CM},\tag{II}\]
weil \(\sin BAN:\sin NBA=BN:AN\), etc.

Sind daher das Dreieck \(LMN\) der drei unbeweglichen Geraden, das eingeschriebene Dreieck \(ABC\) der drei beweglichen Geraden und zwei von den drei Angriffspuncten \(F\), \(G\), \(H\) gegeben, so finden sich mittelst der Gleichung \Go{or-eq-1642-II}{(II)} der dritte, und mittelst der Proportionen \Go{or-eq-1642-I}{(I)} die Verhältnisse zwischen den Kräften selbst; die Richtungen derselben aber müssen auf den Seiten des Dreiecks \(ABC\) normal sein.

\SecKey{1.2-s232}§. 232. \Sp{Zusätze}. \emph{a}) Das Gleichgewicht des Systems dauert noch fort, wenn zwei der drei Kräfte, etwa \(Q\) und \(R\), entfernt und statt derselben zwei unbewegliche Curven \(\beta\) und \(\gamma\) in der Ebene angebracht werden, welche die Geraden \(b\) und \(c\) zu berühren genöthigt sind und gegenwärtig in \(G\) und \(H\) berühren.

Ist demnach die Beweglichkeit dreier Geraden \(a\), \(b\), \(c\) in einer Ebene dergestalt beschränkt, dass ihre gegenseitigen Durchschnitte \(A\), \(B\), \(C\) in drei unbeweglichen Geraden \(MN\), \(NL\), \(LM\) der Ebene liegen müssen, und dass zwei derselben, \(b\) und \(c\), zwei unbewegliche Curven \(\beta\) und \(\gamma\) der Ebene zu berühren genöthigt sind, so wird eine auf die dritte Gerade \(a\) in der Ebene wirkende Kraft nur dann keine Bewegung hervorbringen, wenn ihre Richtung auf \(a\) normal ist, und ihr Angriffspunct \(F\) in \(a\) und die zwei Berührungspuncte \(G\) und \(H\) in \(b\) und \(c\) so liegen, dass der Gleichung \Go{or-eq-1642-II}{(II)} Genüge geschieht.

\emph{b}) Werden die Geraden \(b\) und \(c\), die Curven \(\beta\) und \(\gamma\) berührend, bewegt, während ihr Durchschnitt \(A\) in \(MN\) fortgeht, so bewegt sich \NFolio{MB3}{348}die durch die Schneidepuncte \(C\) und \(B\) der Tangenten \(b\) und \(c\) mit \(LM\) und \(NL\) gelegte Gerade \(a\) als Tangente einer dritten Curve \(\alpha\). Die Beweglichkeit von \(a\) wird aber offenbar nicht gemindert, wenn wir diese dritte Curve wirklich hinzufügen und annehmen, dass \(a\) sie zu berühren gezwungen ist; und eben so wenig wird die Beweglichkeit von \(a\) vermehrt, wenn wir hierauf \(a\) ausser Verbindung mit \(b\) und \(c\) bringen. Es muss daher auch jetzt noch bei einer normal auf \(a\) in \(F\) wirkenden Kraft Ruhe herrschen. Dieses ist aber nicht anders möglich, als wenn \(F\) der Berührungspunct von \(a\) mit \(\alpha\) ist. Wir schliessen hieraus mit Rücksicht auf die Gleichung \Go{or-eq-1642-II}{(II)}:

A) \emph{Bewegen sich drei Puncte \(A\), \(B\), \(C\) willkürlich in den Seiten eines unbeweglichen Dreiecks \(LMN\), so ist immer das Product aus den drei Verhältnissen, nach denen die Seiten des Dreiecks von den Puncten getheilt werden, gleich dem Product aus den drei Verhältnissen, nach denen die Seiten des von den Puncten gebildeten Dreiecks \(ABC\) in den Berührungspuncten \(F\), \(G\), \(H\) mit den drei Curven getheilt werden, welche diese Seiten bei der gedachten Bewegung als Tangenten erzeugen.}

\emph{c}) Treffen \(l\), \(m\), \(n\), also auch \(L\), \(M\), \(N\), in einem Puncte zusammen, sind also \(A\), \(B\), \(C\) in drei Geraden beweglich, welche sich in einem Puncte schneiden, so wird jedes der drei Verhältnisse \(MA:AN\), \(NB:BL\), \(LC:CM=-1\), also auch zufolge \Go{or-eq-1642-II}{(II)}:
\[(BF:FC)(CG:GA)(AH:HB)=-1.\]
\(F\), \(G\), \(H\) liegen dann folglich in einer Geraden\Fn{Vergl. des Verf. Baryc. Calcul \GoV{I}{or-1.2-s198}{§. 198}, 2 (p. 239 des I. Bandes der vorliegenden Ausgabe.)}, und man hat den Satz:

\emph{Bewegen sich drei Puncte \(A\), \(B\), \(C\) auf beliebige Weise in drei Geraden, die sich in einem Puncte schneiden, so liegen in jedem Augenblicke die drei Puncte \(F\), \(G\), \(H\), in denen die drei Geraden \(BC\), \(CA\), \(AB\) die von ihnen als Tangenten erzeugten Curven berühren, in einer Geraden.}

\emph{d}) Der Satz A) kann noch allgemeiner gefasst werden, wenn man die Puncte \(A\), \(B\), \(C\) sich in beliebigen unbeweglichen Curven \(\lambda\), \(\mu\), \(\nu\) bewegen lässt, von denen \(MN\), \(NL\), \(LM\) die Tangenten in \(A\), \(B\), \(C\), \(\ldots\) sind; er lautet dann also:

B) \emph{Hat man ein in einer Ebene sich stetig veränderndes Dreieck \(ABC\), so ist in jedem Augenblicke das Product aus den Verhältnissen, nach denen die Seiten des Dreiecks in den Berührungspuncten \(F\), \(G\), \(H\) mit den Curven \(\alpha\), \(\beta\), \(\gamma\) getheilt werden, welche die Seiten als Tangenten erzeugen, gleich dem Product aus den Verhältnissen, nach denen} \NFolio{MB3}{349}\emph{bei einem zweiten Dreiecke \(LMN\), dessen Seiten die Tangenten der von den Ecken \(A\), \(B\), \(C\) des ersteren Dreiecks beschriebenen Curven \(\lambda\), \(\mu\), \(\nu\) sind, diese Seiten von den Ecken \(A\), \(B\), \(C\), als den Berührungspuncten, getheilt werden.}

Dieser allgemeinere Satz lässt sich wiederum specialisiren, indem man an die Stelle der Curven \(\alpha\), \(\beta\), \(\gamma\), an denen sich \(BC\), \(CA\), \(AB\) als Tangenten fortbewegen, blosse Puncte setzt, und er lautet dann folgendermassen:

C) \emph{Wenn sich in einer Ebene die Seiten eines darin enthaltenen Dreiecks \(ABC\) um unbewegliche Puncte \(F\), \(G\), \(H\) drehen, so ist stets das Product aus den Verhältnissen, nach welchen die Seiten von diesen Puncten getheilt werden, gleich dem Producte aus den Verhältnissen, nach welchen von den Ecken desselben Dreiecks \(ABC\) die Seiten eines zweiten Dreiecks \(LMN\) getheilt werden, dessen Seiten die von den Ecken des ersteren beschriebenen Curven \(\lambda\), \(\mu\), \(\nu\) berühren.}

Wie man sogleich sieht, entspricht dieser Satz dem obigen Satz A) nach dem bekannten Gesetze der \Sp{Dualität}. Denn so wie dort die Puncte \(A\), \(B\), \(C\) sich in unbeweglichen Geraden \(l\), \(m\), \(n\) bewegten, und die diese Puncte verbindenden Geraden \(a\), \(b\), \(c\) durch ihre Bewegung Curven erzeugten, welche von \(a\), \(b\), \(c\) selbst in \(F\), \(G\), \(H\) berührt wurden: so drehen sich hier die Geraden \(a\), \(b\), \(c\) um unbewegliche Puncte \(F\), \(G\), \(H\), und von den gegenseitigen Durchschnitten \(A\), \(B\), \(C\) der Geraden werden die Curven beschrieben, die in den Puncten \(A\), \(B\), \(C\) selbst die Geraden \(l\), \(m\), \(n\) zu Tangenten haben. Den Puncten \(A\), \(B\), \(C\), \(F\), \(G\), \(H\) einerseits entsprechen daher die Geraden \(a\), \(b\), \(c\), \(l\), \(m\), \(n\) andererseits, und umgekehrt.

Nach dem Gesetze der Dualität müssen daher auch, zufolge des Satzes in \emph{c}), wenn in C) die drei Puncte \(F\), \(G\), \(H\) in einer Geraden liegen, die drei Tangenten der von \(A\), \(B\), \(C\) beschriebenen Curven sich in einem Puucte\Sic{73} schneiden\Fn{Eine leicht hieraus fliessende Folgerung ist, dass, wenn die zwei von \(A\) und \(B\) beschriebenen Linien gerade sind, auch die dritte von \(C\) beschriebene es ist und durch den Durchschnitt der beiden ersten geht. Dies führt zu dem bekannten Satze: \NPar \emph{Wenn von zwei Dreiecken \(ABC\) und \(A'B'C'\) die drei Durchschnitte der gleichnamigen Seiten \(BC.B'C'\), etc. in einer Geraden liegen, so schneiden sich die drei Geraden \(AA'\), etc., welche die gleichnamigen Ecken verbinden, in einem Puncte.} \NPar Ebenso folgt aus \emph{c}), dass, wenn die Geraden \(a\) und \(b\) sich um feste Puncte \(F\) und \(G\) drehen, auch die dritte \(c\) sich um einen festen Punct \(H\) dreht, welcher mit \(F\) und \(G\) in einer Geraden liegt, und man erhält damit den umgekehrten Satz des vorigen.}.

\NFolio{MB3}{350}Uebrigens gelten, wie sich leicht zeigen lässt, die über ein \Sp{Dreieck} aufgestellten Sätze A), B), C) wörtlich auch von jedem \Sp{mehrseitigen Vielecke}.

\SecKey{1.2-s233}§. 233. Der Satz C) der \Go{or-1.2-s232}{§. 232} lässt sich, ebenso wie der Satz A), auch unmittelbar aus statischen Betrachtungen herleiten. Zu dem Ende hat man nur in \Go{or-1.2-s231}{§. 231} die auf die Geraden \(a\), \(b\), \(c\) in \(F\), \(G\), \(H\) wirkenden Kräfte als Pressungen auf diese Geraden von unbeweglichen Puncten \(F\), \(G\), \(H\), durch welche sie gehen müssen, und die Pressungen auf die Puncte \(A\), \(B\), \(C\) von den unbeweglichen Geraden \(l\), \(m\), \(n\), in denen sie beweglich gesetzt wurden, als an diesen Puncten angebrachte Kräfte zu betrachten; dies führt zu folgender

\Sp{Aufgabe}. \emph{Um drei unbewegliche Puncte \(F\), \(G\), \(H\) und in der Ebene derselben sind drei gerade Linien \(a\), \(b\), \(c\) beweglich. Die Bedingungen des Gleichgewichtes zwischen drei Kräften \(p\), \(q\), \(r\) zu finden, welche in der Ebene auf die gegenseitigen Durchschnitte \(A\), \(B\), \(C\) der drei Geraden, d. i. auf Puncte wirken, welche in \(b\) und \(c\), \(c\) und \(a\), \(a\) und \(b\) zugleich beweglich sind.}

Die Lösung dieser Aufgabe geht ohne Weiteres aus den Formeln in \Go{or-1.2-s231}{§. 231} hervor. Sind nämlich \(AS\), \(BT\), \(CU\) die noch unbekannten Richtungen von \(p\), \(q\), \(r\) (vergl. \Go{or-fig-MB3_346.62}{Fig. 62} daselbst), und sind \(l\), \(m\), \(n\) auf dieselben winkelrecht gezogene Gerade, so hat man, wie dort:
\[\begin{aligned} p:b_1:c_1&=\sin bc:\sin cl:\sin lb \\ &=\sin CAB:\cos BAS:\cos SAC, \end{aligned}\]
und ebenso:
\[\begin{aligned} q:c_2:a_2&=\sin ABC:\cos CBT:\cos TBA, \\ r:a_3:b_3&=\sin BCA:\cos ACU:\cos UCB. \end{aligned}\]

Eliminirt man hieraus die Pressungen mittelst der schon oben erhaltenen Proportionen:
\[\begin{gathered} a_2:a_3=FC:BF,\quad b_3:b_1=GA:CG, \\ c_1:c_2=HB:AH, \end{gathered}\]
so kommt:
\[\EqKey{or-eq-1660-IS}\left\{\begin{aligned} q:r&=CA.FC.\cos ACU:AB.BF.\cos TBA, \\ r:p&=AB.GA.\cos BAS:BC.CG.\cos UCB, \\ p:q&=BC.HB.\cos CBT:CA.AH.\cos SAC, \end{aligned}\right.\tag{I*}\]
und hieraus die Gleichung:
\[\EqKey{or-eq-1660-IIS}\frac{BF}{FC}\cdot\frac{CG}{GA}\cdot\frac{AH}{HB}=\frac{\cos CBT}{\cos UCB}\cdot\frac{\cos ACU}{\cos SAC}\cdot\frac{\cos BAS}{\cos TBA},\tag{II*}\]
in welcher nur noch die Richtungen der Kräfte vorkommen, und wonach, wenn die Richtungen zweier Kräfte gegeben sind, die Richtung \NFolio{MB3}{351}der dritten gefunden werden kann. Die Verhältnisse zwischen den Kräften selbst ergeben sich alsdann aus den Proportionen \Go{or-eq-1660-IS}{(I*)}.

Werden nun diese Bedingungen erfüllt, und ist daher das System im Gleichgewichte, so kann man auch die Puncte \(A\) und \(B\), statt auf sie die Kräfte \(p\) und \(q\) wirken zu lassen, in unbeweglichen Curven, welche auf den Richtungen von \(p\) und \(q\) normal sind und daher \(l\) und \(m\) zu Tangenten haben, beweglich annehmen. Hiermit wird der dritte Punct \(C\) in einer dritten Curve beweglich, welche auf der Richtung von \(r\) normal sein und folglich \(n\) zur Tangente haben muss, indem sonst der Punct \(C\) nicht in Ruhe bleiben könnte. Die hierbei allein noch zu berücksichtigende Gleichung \Go{or-eq-1660-IIS}{(II*)} ist aber, wie man sich leicht überzeugt, mit der obigen Gleichung \Go{or-eq-1642-II}{(II)} identisch, und gibt damit für den obigen Satz C) den Beweis ab.

\ShortRule
\Head{\HeadMark{1.2-h1663}{Bedingungen des Gleichgewichtes bei sich ähnlich bleibenden Figuren}Bedingungen des Gleichgewichtes bei sich ähnlich bleibenden Figuren.}
\SecKey{1.2-s234}§. 234. \Sp{Aufgabe}. \emph{Zwei Gerade \(a\) und \(c\) (vergl. \Go{or-fig-MB3_351.63}{Fig. 63}) sind in \(B\) unter einem Winkel von unveränderlicher Grösse fest mit einander verbunden; desgleichen zwei andere Gerade \(a'\) und \(b\) unter einem unveränderlichen Winkel in \(C\). Die Schenkel \(a\) und \(a'\) sollen zusammenfallen und an einander verschiebbar sein, und die Winkel selbst sollen in einer und derselben Ebene liegen. In dieser Ebene wirken auf die Spitzen der Winkel \(B\) und \(C\) und auf den gegenseitigen Durchschnitt ihrer Schenkel \(b\) und \(c\), oder vielmehr auf einen in \(b\) und \(c\) zugleich beweglichen Punct \(A\), resp. die Kräfte \(q\), \(r\), \(p\). Welches sind die Bedingungen des Gleichgewichtes?}

\Figs{\OneFig{MB3_351.63}{63}}
\Sp{Auflösung}. Das gegebene System besteht aus drei beweglichen Stücken: aus dem Winkel \(ac\), dem Winkel \(a'b\) und dem Puncte \(A\), und wir haben nun das Gleichgewicht jedes dieser drei Stücke besonders zu untersuchen.

1) Die auf die Spitze \(B\) des Winkels \(ac\) wirkende Kraft muss mit der Pressung \(c_1\), welche sein Schenkel \(c\) rechtwinklig von dem in ihm beweglichen Puncte \(A\) erleidet, und mit der Pressung auf \NFolio{MB3}{352}seinen anderen Schenkel \(a\) von dem an \(a\) verschiebbaren \(a'\) im Gleichgewichte sein. Da diese Verschiebbarkeit sich dadurch bewerkstelligen lässt, dass man in \(a'\) zwei beliebig bestimmte Puncte \(D\) und \(E\) annimmt, welchen \(a\) zu begegnen genöthigt ist, so ist die Pressung von \(a'\) auf \(a\) zwei auf \(a\) in \(D\) und \(E\) rechtwinkligen Pressungen gleich zu achten, die sich aber, als zwei parallele Kräfte, zu einer einzigen \(f\) zusammensetzen lassen, welche den Schenkel \(a\) gleichfalls rechtwinklig, etwa in \(F\), trifft. Die Richtung von \(q\) und die auf \(c\) in \(A\) und auf \(a\) in \(F\) errichteten Normalen müssen sich daher in einem Puncte \(G\) schneiden. Nimmt man folglich die Richtung \(BG\) von \(q\) als willkürlich gegeben an und errichtet in \(A\) auf \(BA\) eine Normale \(AG\), welche \(BG\) in \(G\) schneide, so wird der Fusspunct einer von \(G\) auf \(BC\) gefällten Normale der gedachte Punct \(F\) sein. Auch kann man damit, wenn noch die Intensität von \(q\) gegeben ist, die Intensitäten von \(c_1\) und \(f\) finden.

2) Beim Winkel \(a'b\) ist die Kraft \(r\) an der Spitze \(C\) desselben im Gleichgewichte mit der normalen Pressung \(b_1\) des Punctes \(A\) auf seinen Schenkel \(b\) und den von \(a\) herrührenden normalen Pressungen auf die Puncte \(D\) und \(E\) seines Schenkels \(a'\), oder der damit gleichwirkenden einzigen Pressung \(-f\) auf \(a'\) im Puncte \(F\). Die Richtungen von \(r\), \(b_1\) und \(-f\) müssen sich daher in einem Puncte begegnen. Trifft demnach eine auf \(AC\) in \(A\) errichtete Normale die bereits gezogene \(FG\) in \(H\), so ist \(CH\) die Richtung von \(r\), und es lassen sich mittelst der schon bekannten Intensität von \(-f\) die Intensitäten von \(r\) und \(b_1\) bestimmen.

3) Am Puncte \(A\) muss die auf ihn unmittelbar wirkende Kraft \(p\) den Pressungen \(-b_1\) und \(-c_1\), welche er von den Linien \(b\) und \(c\) erleidet, das Gleichgewicht halten und kann somit ohne Weiteres gefunden werden, noch leichter aber dadurch, dass \(p\) auch im Gleichgewichte mit \(q\) und \(r\) ist, und dass folglich die Richtung von \(p\), nächst \(A\), noch den Schneidepunct \(I\) der Richtungen \(BG\) und \(CH\) von \(q\) und \(r\) treffen muss. Die Intensität von \(p\) ergibt sich alsdann aus denen von \(q\) und \(r\).

Nach diesem Allen sind die gesuchten Bedingungen des Gleichgewichtes folgende: 1) Die auf \(A\), \(B\), \(C\) wirkenden Kräfte müssen ebenso, als wären diese Puncte fest mit einander verbunden, im Gleichgewichte sein, und sich daher in einem Puncte \(I\) schneiden. 2) Die resp. Durchschnitte \(G\) und \(H\) der auf \(AB\) und \(AC\) in \(A\) errichteten Perpendikel mit den Richtungen \(BI\) und \(CI\) müssen in einer auf \(BC\) normalen Geraden liegen.

\SecKey{1.2-s235}\NFolio{MB3}{353}§. 235. Das von den zwei Winkeln \(ac\) und \(a'b\) gebildete Dreieck \(ABC\) ist dergestalt beweglich, dass es erstens, ohne seine Seitenlängen zu verändern, jede beliebige Lage in der Ebene einnehmen kann. Zweitens kann eine Seite desselben, welche man will, durch Verschiebung der Schenkel \(a\) und \(a'\) an einander jede beliebige Länge erhalten; allein das Dreieck bleibt sich dabei immer ähnlich, weil die zwei unveränderlichen Winkel \(ac\) und \(a'b\) zugleich Winkel desselben sind. Diesem gemäss lässt sich die vorige Aufgabe auch folgendermaassen abfassen:

\emph{Die Bedingungen des Gleichgewichtes zwischen drei in einer Ebene auf drei Puncte wirkenden Kräften zu finden, wenn die Puncte in der Ebene dergestalt beweglich sind, dass das von ihnen gebildete Dreieck sich immer ähnlich bleibt.}

Man kann hiernach erwarten, dass der Ort des Punctes \(I\), in welchem sich die auf \(A\), \(B\), \(C\) wirkenden Kräfte schneiden, von der gegenseitigen Lage der \(A\), \(B\), \(C\) auf symmetrische Weise abhängen werde; und dies bestätigt sich auch, wenn man die Curve untersucht, in welcher alle nach der in \Go{or-1.2-s234}{§. 234} erhaltenen Bedingung zu construirenden Oerter von \(I\) begriffen sind. Diese Bedingung besteht darin, dass \(GH\), \(HA\), \(AG\) resp. auf \(BC\), \(CA\), \(AB\) normal sind; es sind folglich die Dreiecke \(ABC\) und \(AGH\) einander ähnlich, und es verhält sich \(AB:AG=AC:AH\). Mithin sind auch die rechtwinkligen Dreiecke \(BAG\) und \(CAH\) einander ähnlich, folglich die Winkel \(ABI\) und \(ACI\) einander gleich, folglich liegen die drei Angriffspuncte \(A\), \(B\), \(C\) der Kräfte und der gegenseitige Durchschnitt \(I\) ihrer Richtungen in einem Kreise.

Man wird sich hierbei der Untersuchungen erinnern, welche im 7. Kapitel des ersten Theiles über den Mittelpunct nicht paralleler Kräfte in einer Ebene angestellt worden sind. Von den zwei Kräften \(p\) und \(q\), welche auf die Puncte \(A\) und \(B\) wirken und sich in \(I\) schneiden, ist hiernach der Mittelpunct derjenige Punct \(C\) in der Richtung \(CI\) ihrer Resultante \(-r\), in welchem dieselbe von dem durch \(A\), \(B\), \(I\) zu ziehenden Kreise getroffen wird (\Go{or-1.1-s115}{§. 115}), und dieser Punct \(C\) besitzt die Eigenschaft, dass, wenn das Dreieck \(ABC\) ohne Aenderung seiner Grösse und Gestalt beliebig in seiner Ebene verschoben wird, und die Kräfte \(p\), \(q\) auf \(A\), \(B\) nach Richtungen, die mit ihren anfänglichen parallel sind, zu wirken fortfahren, auch ihre Resultante, der Grösse und Richtung nach sich nicht ändernd, stets durch \(C\) geht (\Go{or-1.1-s114}{§. 114}). Wird folglich an \(C\) eine dieser Resultante gleiche und entgegengesetzte Kraft \(r\) angebracht, so werden die Kräfte \(p\), \(q\), \(r\), (deren Intensitäten sich nach \Go{or-1.1-s120}{§. 120} wie die Seiten \(BC\), \(CA\), \(AB\) des Dreiecks verhalten müssen,) bei jeder Verrückung \NFolio{MB3}{354}des Dreiecks in seiner Ebene im Gleichgewichte verharren. Hieraus ergeben sich aber in Verbindung mit dem Vorigen die merkwürdigen Resultate:

\emph{Sind drei Puncte in einer Ebene dergestalt beweglich, dass das von ihnen gebildete Dreieck sich immer ähnlich bleibt, und halten sich drei auf sie wirkende Kräfte das Gleichgewicht, so herrscht auch noch Gleichgewicht bei jeder anderen Lage, welche man den Puncten zufolge ihrer Beweglichkeit geben kann, wenn nur die Kräfte ihren anfänglichen Richtungen parallel bleiben;}

\noindent und umgekehrt:

\emph{Sind drei Kräfte, welche auf drei fest mit einander verbundene Puncte in einer Ebene wirken, im Gleichgewichte, und dauert dasselbe noch fort, wenn das System der drei Puncte in seiner Ebene beliebig verschoben wird, die Kräfte aber parallel mit ihren anfänglichen Richtungen fortwirken, so wird das Gleichgewicht auch nicht unterbrochen, wenn man den Puncten eine solche gegenseitige Beweglichkeit noch beilegt, bei welcher das von ihnen gebildete Dreieck sich immer ähnlich bleibt.}

\SecKey{1.2-s236}§. 236. Keine Schwierigkeit hat es, auch an vier, fünf, oder mehreren Puncten, die in einer Ebene liegen und darin dergestalt beweglich sind, dass die durch sie bestimmte Figur sich immer ähnlich bleibt, sich das Gleichgewicht haltende Kräfte anzubringen. Denn seien \(A\), \(B\), \(C\), \(D\) vier solche Puncte, an denen sich die Kräfte \(p\), \(q\), \(r\), \(s\) das Gleichgewicht halten sollen; zwei derselben, etwa \(p\) und \(q\), seien gegeben. Durch \(A\), \(B\) und den Durchschnitt \(N\) von \(p\) mit \(q\) beschreibe man einen Kreis, welcher die Resultante \(x\) von \(p\) und \(q\) ausser in \(N\) noch im Puncte \(X\) schneide. Denkt man sich nun \(X\) als neuen Punct des Systems, also mit \(A\), \(B\), \(C\), \(D\) in solcher Verbindung, dass er gegen sie immer in ähnlicher Lage bleibt, und bringt man an \(X\) die sich aufhebenden Kräfte \(x\) und \(-x\) an, so sind \(p\), \(q\), \(-x\) an \(A\), \(B\), \(X\) im Gleichgewichte; mithin müssen es auch \(x\), \(r\), \(s\) an \(X\), \(C\), \(D\) sein, und man kann mittelst der bekannten Kraft \(x\) und eines durch \(X\), \(C\), \(D\) zu beschreibenden Kreises die Intensitäten und Richtungen von \(r\), \(s\) finden.

Sind ferner \(A\), \(B\), \(C\), \(D\), \(E\) fünf Puncte in einer Ebene, die in ähnlicher Lage gegen einander verharren sollen; \(p\), \(q\), \(r\), \(s\), \(t\) die auf sie wirkenden Kräfte, und von ihnen \(p\), \(q\), \(r\) gegeben, so suche man wie vorhin den Mittelpunct \(X\) der Kräfte \(p\), \(q\) in ihrer Resultante \(x\) und denke sich diesen mit den Kräften \(x\) und \(-x\) als einen zum Systeme gleichfalls gehörigen Punct. Da nun \(p\), \(q\), \(-x\) an \(A\), \(B\), \(X\) im Gleichgewichte sind, so müssen es auch \(x\), \(r\), \(s\), \(t\) an \NFolio{MB3}{355}\(X\), \(C\), \(D\), \(E\) sein, wenn Gleichgewicht zwischen \(p\), \(q\), \(r\), \(s\), \(t\) herrschen soll; und die Aufgabe ist somit auf die vorige, welche ein System von vier Puncten betraf, zurückgeführt.

Ueberhaupt also, --- denn auf analoge Weise kann man von fünf Puncten auf sechs, u. s. w. schliessen ---: Wenn \(n\) Puncte in einer Ebene so beweglich sind, dass sie stets in ähnlicher Lage gegen einander bleiben, und wenn auf \(n-2\) derselben beliebig gegebene Kräfte in der Ebene wirken, so kann man immer an den zwei übrigen Puncten zwei Kräfte hinzufügen, welche mit ersteren Gleichgewicht hervorbringen.

Zugleich aber erhellt, dass dieselbe Construction, womit sich diese zwei Kräfte finden lassen, auch dann anzuwenden ist und die nämlichen zwei Kräfte gibt, die, wenn die \(n\) Puncte in unveränderlicher Lage gegen einander genommen werden, am \((n-1)\)ten und \(n\)ten Puncte angebracht werden müssen, damit Gleichgewicht entstehe und bei beliebiger Verrückung des Systems in der Ebene auch fortdauere, sobald nur sämmtliche \(n\) Kräfte ihren anfänglichen Richtungen parallel bleiben. Die Bedingungen zwischen den \(n\) Kräften sind also in dem einen Falle dieselben, wie in dem anderen, und wir ziehen hieraus die Folgerung:

\emph{Die zwei Sätze zu Ende des} \Go{or-1.2-s235}{§. 235} \emph{haben nicht bloss für drei, sondern für jede beliebige Anzahl von Puncten in einer Ebene Gültigkeit.}

Ich bemerke nur noch, dass ebenso, wie in der Aufgabe des \Go{or-1.2-s234}{§. 234} ein sich ähnlich bleibendes Dreieck gebildet wurde, auch ein System von jeder grösseren Anzahl in ähnlicher Lage bleibender Puncte leicht construirt werden kann. Denn man hat nur in einer Ebene ein System von Geraden, welche sich unter unveränderlichen Winkeln in einem Puncte treffen, mit einem anderen Systeme von derselben Beschaffenheit dergestalt zu verbinden, dass eine Gerade des einen Systems mit einer Geraden des anderen zusammenfällt und längs derselben verschiebbar ist. Alle Durchschnittspuncte zweier Geraden des einen und anderen Systems, so wie jeder der zwei Puncte selbst, in welchem alle Geraden eines und desselben Systems zusammenlaufen, werden dann stets in ähnlicher Lage gegen einander verharren.

\ShortRule
\NFolio{MB3}{356}\Head{\HeadMark{1.2-h1685}{Viertes Kapitel. Von den Bedingungen der Unbeweglichkeit}Viertes Kapitel.\NL Von den Bedingungen der Unbeweglichkeit.}
\SecKey{1.2-s237}§. 237. Unter den Gleichungen, welche die Bedingungen des Gleichgewichtes zwischen Kräften ausdrücken, die auf ein System mit einander verbundener, an sich frei beweglicher Körper wirken, kommen zu Folge des Grundsatzes \Go{or-1.2-i1353}{(I)} in \Go{or-1.2-s190}{§. 190} immer auch diejenigen Gleichungen mit vor, welche erfüllt sein müssen, sobald die gegenseitige Lage der Körper unveränderlich angenommen wird, und somit \Sp{sämmtliche Körper einen einzigen frei beweglichen} ausmachen.

\emph{Dieser letzteren Gleichungen gibt es im allgemeinsten Falle sechs. Weiss man folglich irgendwoher, dass das Gleichgewicht eines Systems mit einander verbundener, an sich frei beweglicher Körper, auf welche beliebige Kräfte wirken, immer schon durch sechs Gleichungen bedingt ist, so können diese keine anderen, als die sechs zum Gleichgewichte eines einzigen Körpers erforderlichen Gleichungen sein. Aber nicht allein dieses, sondern es kann auch keine gegenseitige Beweglichkeit zwischen den Körpern stattfinden.}

Um sich von der Richtigkeit des letzteren Schlusses vollkommen zu überzeugen, bringe man an den mit einander verbundenen Körpern beliebige Kräfte an. Alsdann ist es immer möglich, an einem der Körper, er heisse \(a\), oder an Puncten, die mit ihm fest verbunden sind, zwei solche Kräfte hinzuzufügen, welche in Vereinigung mit den ersteren Kräften den sechs Gleichungen Genüge leisten. Sind nun die sechs Gleichungen die einzigen zum Gleichgewichte erforderlichen Bedingungen, und ist folglich durch Hinzufügung der zwei Kräfte Gleichgewicht zu Wege gebracht worden, so muss dieses auch noch bestehen, wenn man \(a\) unbeweglich setzt. Wenn aber, sobald einer der Körper unbeweglich angenommen wird, keine auf die übrigen Körper wirkenden Kräfte Bewegung zu erzeugen vermögen, so findet keine gegenseitige Beweglichkeit statt.

\SecKey{1.2-s238}§. 238. Ob Körper, die auf gegebene Weise mit einander verbunden sind, ihre Lage gegen einander noch ändern können oder nicht, die Beantwortung dieser Frage kann nicht allein in der Mechanik, \NFolio{MB3}{357}sondern auch bei rein geometrischen Untersuchungen oft von Interesse sein. Die Statik bietet uns hierzu ein sehr einfaches Mittel in dem Satze des \Go{or-1.2-s237}{§. 237} dar, dass es bei gegenseitiger Unbeweglichkeit nicht mehr als sechs Gleichungen des Gleichgewichtes gibt. Ich glaube daher, indem ich dieses Princip etwas weiter zu entwickeln suche, nichts Ueberflüssiges zu thun, um so weniger, als der Geometrie wohl nicht immer gleich einfache Mittel zur Aburtheilung über die Beweglichkeit zu Gebote stehen dürften.

Um bei einem Systeme von \(n\) mit einander verbundenen Körpern die Bedingungen des Gleichgewichtes zu finden, hat man nach \Go{or-1.2-s215}{§. 215} für jeden einzelnen Körper des Systems die Gleichungen des Gleichgewichtes, im Allgemeinen sechs, zwischen den unmittelbar auf ihn wirkenden Kräften und den Pressungen, denen er ausgesetzt ist, zu entwickeln und aus diesen \(6n\) Gleichungen die Intensitäten der Pressungen, sowie auch ihre Richtungen, wenn diese unbekannt sind, zu eliminiren. Die somit hervorgehenden Gleichungen, \(6n-p\) zum wenigsten, wenn \(p\) die Zahl der von den Pressungen herrührenden unbekannten Grössen ist, sind die gesuchten Bedingungen des Gleichgewichtes. Man setze daher die Zahl dieser Bedingungsgleichungen gleich \(6n-p+q\), wo \(q\) eine positive ganze Zahl oder auch Null ist.

Ist nun jeder Körper des Systems an sich frei beweglich, so gibt es nicht weniger als sechs Bedingungsgleichungen, und wenn es ihrer nur sechs sind, also wenn \(6n-p+q=6\), d. i. \(6(n-1)+q=p\) ist, so können nach \Go{or-1.2-s237}{§. 237} die Körper ihre Lage gegen einander nicht ändern. Ist dagegen \(6(n-1)+q>p\), so herrscht in dem Systeme gegenseitige Beweglichkeit.

\emph{Hieraus schliessen wir endlich, dass, wenn \(p<6(n-1)\), stets gegenseitige Beweglichkeit stattfindet, und dass, wenn gegenseitige Unbeweglichkeit eintreten soll, \(p=\) oder \(>6(n-1)\) sein muss, dass aber diese Bedingung, wenn auch stets nothwendig, doch nicht immer hinreichend für die Unbeweglichkeit ist.}

\SecKey{1.2-s239}§. 239. Berühren sich je zwei Körper des Systems mit ihren Flächen, oder berührt eine Kante oder Ecke eines Körpers die Fläche eines anderen, oder kreuzen sich die Kanten zweier Körper unter einem beliebigen endlichen Winkel, so ist die Richtung der daselbst stattfindenden Pressungen schon im Voraus bekannt, und \(p\) ist der Anzahl der Pressungen selbst, d. i. der Begegnungspuncte, gleich.

\emph{Begegnen sich daher \(n\) Körper auf die eine oder die andere der eben gedachten Arten in weniger als \(6(n-1)\) Puncten, so kann immer die gegenseitige Lage derselben verändert werden, ohne dass eine der} \NFolio{MB3}{358}\emph{Begegnungen wegfällt. Nicht mehr ist aber dies jederzeit möglich, wenn sie sich in \(6(n-1)\) oder noch mehreren Puncten treffen.}

So haben wir bereits oben (\Go{or-1.2-s193}{§. 193}) bemerkt, dass zwei Körper, die sich in fünf oder weniger Puncten berühren, immer aneinander verschoben werden können, im Allgemeinen aber nicht mehr bei sechs oder mehreren Berührungen. Auf gleiche Art findet Verschiebbarkeit im Allgemeinen nicht mehr statt, wenn sechs Ecken des einen Körpers die Fläche des anderen treffen, oder wenn eine Curve in sechs Puncten eine Fläche berührt, oder wenn zwei Curven (von doppelter Krümmung) in sechs Puncten über einander weggehen. --- Letztere sechs Puncte können auch paarweise zusammenfallen, sodass die beiden Curven in drei Puncten einander einfach berühren. Auch kann man die sechs Puncte zu dreien zusammenfallen lassen, sodass sich die Curven in zwei Puncten berühren und in jedem derselben eine gemeinschaftliche Krümmungsebene haben, u. s. w. In keinem dieser Fälle lassen sich die Curven an einander verschieben, ohne dass die Arten der Berührung aufgehoben würden.

Sind sechs Puncte des einen Körpers mit sechs Puncten des anderen nicht unmittelbar, sondern durch sechs Gerade von unveränderlicher Länge verbunden, so kann gleichfalls die gegenseitige Lage der beiden Körper im Allgemeinen nicht mehr geändert werden. Denn da beim Gleichgewichte des Ganzen jede der sechs Geraden an ihren zwei Endpuncten zwei einander entgegengesetzte aber gleiche Pressungen ausübt, so sind hier nur die Intensitäten der sechs Pressungen unbekannt, und, diese aus den zweimal sechs Gleichungen für das Gleichgewicht der beiden Körper eliminirt, bleiben sechs Bedingungsgleichungen zurück.

\SecKey{1.2-s240}§. 240. \emph{Dass die gegenseitige Lage zweier Körper im Allgemeinen nicht mehr veränderlich ist, wenn in der Oberfläche \(O\) des einen sechs Ecken, oder überhaupt sechs bestimmte Punkte \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) des anderen \(k\) enthalten sein sollen, dies lässt sich auch durch folgende Betrachtung einsehen.}

1) Sollen nur \(A\), \(B\) und \(C\) sich in der Fläche \(O\) befinden, so kann der Ort von \(A\) beliebig in \(O\) genommen werden; \(B\) ist dann irgend ein Punct in dem Durchschnitte von \(O\) und der um \(A\) mit \(AB\), als Halbmesser, beschriebenen Kugelfläche, und \(C\) der Durchschnitt von \(O\) und den zwei Kugelflächen, welche um \(A\) und \(B\) mit den Halbmessern \(AC\) und \(BC\) erzeugt werden. Wird alsdann der Körper \(k\) so um \(A\) gedreht, dass \(B\) und \(C\) in \(O\) bleiben, so beschreibt der vierte Punct \(D\) eine bestimmte Curve, und wenn \(D\) in dieser \NFolio{MB3}{359}Curve bis dahin gekommen ist, wo sie von \(O\) geschnitten wird, so liegen nunmehr

2) die vier Puncte \(A\), \(B\), \(C\), \(D\) zugleich in \(O\). Für jeden beliebigen Ort des \(A\) in \(O\) gibt es daher im Allgemeinen eine oder auch etliche Lagen des Körpers \(k\), wo nächst \(A\) auch \(B\), \(C\), \(D\) sich in \(O\) befinden, so dass, wenn irgend eine Curve \(a\) in \(O\) gegeben ist, in welcher \(A\) sich bewegen soll, die Puncte \(B\), \(C\), \(D\) in mit \(a\) zugleich gegebenen und in \(O\) liegenden Curven sich bewegen können. Hat nun bei dieser Bewegung des Körpers \(k\) der fünfte Punct \(E\) desselben die Fläche \(O\) erreicht, so sind jetzt

3) die fünf Puncte \(A\), \(B\), \(C\), \(D\), \(E\) zugleich in \(O\). Für jede Curve \(a_0\) in \(O\) gibt es demnach einen in ihr liegenden Punct \(A_0\) (oder etliche, oder auch keine) von der Beschaffenheit, dass wenn \(A\) mit ihm coïncidirt, auch \(B\), \(C\), \(D\), \(E\) in \(O\) gebracht werden können. Heissen ähnlicher Weise \(A_1\), \(A_2\), \(\ldots\) diese Oerter von \(A\) für irgend andere Curven \(a_1\), \(a_2\), \(\ldots\) in \(O\). Denkt man sich nun \(a_0\), \(a_1\), \(a_2\), \(\ldots\) als unmittelbar neben einander liegende Curven, etwa als solche, in denen \(O\) von unmittelbar auf einander folgenden Parallelebenen geschnitten wird, so sind \(A_0\), \(A_1\), \(A_2\), \(\ldots\) die zunächst aufeinander folgenden Puncte einer bestimmten Curve \(\alpha\). Sollen folglich die fünf Puncte \(A\), \(B\), \(C\), \(D\), \(E\) zugleich in \(O\) sein und bei der Bewegung von \(k\) darin bleiben, so muss \(A\) in der Curve \(\alpha\) liegen und darin fortgehen, wobei auch die übrigen Puncte \(B\), \(C\), \(D\), \(E\) nicht mehr beliebige, sondern, ebenso wie \(A\), von der Gestalt der Fläche \(O\) und der gegenseitigen Lage der fünf Puncte \(A\), \(B\), \(C\), \(D\), \(E\) abhängige Curven beschreiben werden.

4) Ist endlich bei dieser bestimmten Bewegung von \(k\) der sechste Punct \(F\) in \(O\) getreten, so hört mit der Bedingung, dass auch \(F\) in \(O\) bleiben soll, die Beweglichkeit von \(k\) völlig auf.

\SecKey{1.2-s241}§. 241. \emph{Aus den vorstehenden Betrachtungen ergeben sich leicht einige Fälle, in denen einem Systeme von weniger als sechs Puncten, die in unabänderlichen Entfernungen von einander sind, im Allgemeinen keine Bewegung mehr gestattet ist.}

Diese Fälle sind:

1) bei einem Systeme von drei Puncten, wenn ein Punct unbeweglich, ein zweiter in einer gegebenen Linie und der dritte in einer gegebenen Fläche beweglich ist, oder

2) wenn die drei Puncte in gegebenen Linien beweglich sind (vergl. \Go{or-1.2-s203}{§. 203});

3) bei einem Systeme von vier Puncten, wenn ein Punct unbeweglich und die drei anderen in gegebenen Flächen beweglich sind, oder

\NFolio{MB3}{360}4) wenn zwei Puncte in gegebenen Linien und die zwei übrigen in gegebenen Flächen beweglich sind;

5) bei einem Systeme von fünf Puncten, wenn ein Punct in einer gegebenen Linie und die vier anderen in gegebenen Flächen beweglich sind.

Die zwei ersten dieser Fälle erhellen aus 1), der dritte und vierte aus 2) und der fünfte aus 3) des \Go{or-1.2-s240}{§. 240}.

\SecKey{1.2-s242}§. 242. Wenn bei einem Systeme von \(n\) durch Berührung miteinander verbundenen Körpern, deren jeder an sich frei beweglich ist, die gegenseitige Lage der Körper unveränderlich sein soll, so müssen sie sich in wenigstens \(6(n-1)\) Puncten berühren (\Go{or-1.2-s238}{§. 238}). Ob diese Unveränderlichkeit der Lage in irgend einem bestimmten Falle wirklich stattfindet, oder nicht, lässt sich im Allgemeinen wohl nicht anders beurtheilen, als dass man die \(6(n-1)\) in den Berührungen vorkommenden Pressungen aus den \(6n\) ursprünglichen Gleichungen des Gleichgewichtes eliminirt. Denn jenachdem dann sechs oder mehr als sechs Gleichungen übrig bleiben, ist die gegenseitige Lage constant oder veränderlich. Indessen gibt es, so lange nicht dergleichen Umstände, wie in \Go{or-1.2-s193}{§. 193} bemerkt worden, eintreten, mehrere specielle Fälle, in denen man über die gegenseitige Beweglichkeit ohne vorangegangene Rechnung entscheiden kann. So müssen sich z. B. drei Körper in wenigstens \(6\times 2=12\) Puncten berühren, wenn sie nicht mehr aneinander sollen verschoben werden können. Auch findet in der That gegenseitige Unbeweglichkeit, im Allgemeinen wenigstens, statt, wenn der erste dem zweiten in sechs, und der zweite dem dritten ebenfalls in sechs Puncten begegnet; nicht mehr aber, wenn der erste den zweiten in sieben, und der zweite den dritten in fünf Puncten berührt. Denn hängen dann auch der erste und zweite Körper fest zusammen, so ist doch der dritte an dem zweiten verschiebbar.

Ueberhaupt leuchtet ein, dass, je gleichmässiger die \(6(n-1)\) oder mehreren Berührungen unter den \(n\) Körpern vertheilt sind, um so mehr zu erwarten steht, dass die Körper unbeweglich gegen einander sein werden. Im Allgemeinen wird man sich daher immer von der gegenseitigen Unbeweglichkeit versichert halten können, wenn von den \(n\) sich in \(6(n-1)\) oder mehreren Puncten berührenden Körpern je zwei sich in gleichviel Puncten berühren.

Wenn von \(n\) Körpern je zwei sich in \(m\) Puncten berühren, so ist die Anzahl aller Berührungen \(=\frac{1}{2}mn(n-1)\). Ist folglich bei diesem Systeme \(\frac{1}{2}mn(n-1)=\) oder \(>6(n-1)\) und daher \(mn=\) oder \(>12\), so ist die gegenseitige Lage der Körper unveränderlich.
\NFolio{MB3}{361}\[\begin{array}{rcccccccccccl} \emph{Wenn demnach} & \emph{von} & 12 & \emph{oder} & \emph{mehr} & \emph{Körpern} & \emph{je} & \emph{zwei} & \emph{sich} & \emph{in} & 1 & \emph{Puncte} \\ \emph{oder} & \text{-} & 6 & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & 2 & \emph{Puncten} \\ \text{-} & \text{-} & 4 & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & 3 & \text{-} \\ \text{-} & \text{-} & 3 & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & 4 & \text{-} \\ \text{-} & \text{-} & 2 & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & 6 & \text{-} \end{array}\]
\emph{berühren, so kann, ohne dass Berührungen wegfallen, die gegenseitige Lage der Körper nicht geändert werden.}

\SecKey{1.2-s243}§. 243. Aehnliche Betrachtungen lassen sich bei einem Systeme von \Sp{Curven}, die in einer \Sp{Ebene} beweglich sind, anstellen. Das Gleichgewicht zwischen Kräften, die in einer Ebene auf ein darin bewegliches System fest mit einander verbundener Puncte, oder auf eine in der Ebene bewegliche Curve von unveränderlicher Gestalt wirken, erfordert die Erfüllung von drei Gleichungen. Bei einem Systeme von \(n\) Curven, die sich in \(p\) Puncten berühren, hat man daher \(3n\) Gleichungen, worin \(p\) unbekannte Pressungen vorkommen. Aus diesen \(3n\) Gleichungen lassen sich zuerst drei Gleichungen folgern, welche dem Gleichgewichte aller \(n\) Curven, als wären sie fest miteinander verbunden, angehören; und wenn sich ausser diesen drei noch andere von Pressungen freie Gleichungen finden lassen, so sind dies die Bedingungen des Gleichgewichtes wegen stattfindender gegenseitiger Beweglichkeit der Curven in der Ebene. Eine solche Beweglichkeit gibt es daher immer, wenn \(3n-p>3\), also \(p<3(n-1)\), d. h. wenn sich die \(n\) Curven in weniger als \(3(n-1)\) Puncten berühren. Bei \(3(n-1)\) und mehreren Berührungen dagegen, und wenn je zwei Curven sich in gleichviel Puncten berühren, herrscht im Allgemeinen, nach ähnlichen Schlüssen, wie im \Go{or-1.2-s242}{§. 242}, gegenseitige Unbeweglichkeit. Berühren sich daher je zwei Curven in \(m\) Puncten, und ist folglich die Zahl aller Berührungen gleich \(\frac{1}{2}mn(n-1)\), so gibt es keine gegenseitige Beweglichkeit mehr, wenn \(\frac{1}{2}mn(n-1)=\) oder \(>3(n-1)\), d. i. wenn \(mn=\) oder \(>6\), und wir ziehen daraus den Schluss:

\emph{Wenn in einer Ebene von sechs Curven je zwei sich in einem Puncte, oder von drei Curven je zwei sich in zwei Puncten, oder wenn zwei Curven sich in drei Puncten berühren, so können weder die sechs, noch die drei, noch die zwei Curven in der Ebene dergestalt an einander verschoben werden, dass sie einander in ebenso viel Puncten, als anfänglich, zu berühren fortfahren, --- jedoch mit Ausnahme besonderer Formen der Curven.}

Ist z. B. die eine von zwei Curven ein Kreis, so bleibt gegenseitige Beweglichkeit, in wieviel Puncten sie auch von der anderen berührt werden mag.

\SecKey{1.2-s244}\NFolio{MB3}{362}§. 244. Die Art und Weise, über die gegenseitige Beweglichkeit mit einander verbundener Körper zu entscheiden, kann insbesondere dazu nützen, um bei irgend einer geometrischen Figur zu bestimmen, wie viele Stücke derselben gegeben sein müssen, um daraus alle übrigen finden zu können. Denn nur dann, wenn von einander unabhängige Stücke der Figur in so grosser Anzahl vorhanden sind, dass daraus die übrigen sich bestimmen lassen, haben sie auch eine bestimmte, also unveränderliche Lage gegen einander. Reicht aber die Anzahl der gegebenen Stücke zur Bestimmung der übrigen noch nicht hin, so bleibt auch ihre gegenseitige Lage, zum Theil wenigstens, unbestimmt und veränderlich.

\emph{Finden sich daher, indem man Kräfte auf die Figur wirken lässt und die gegebenen Stücke von unveränderlicher Grösse und Form annimmt, nur sechs Bedingungen des Gleichgewichtes oder drei, jenachdem die Figur einen Raum von drei Dimensionen einnimmt, oder auf eine Ebene beschränkt ist, so sind diese Stücke zur Ermittelung der übrigen hinreichend.}

\SecKey{1.2-s245}§. 245. Um dieses durch einige \Sp{Beispiele} zu erläutern, wollen wir zuerst von einem Polyëder sämmtliche Kanten ihren Längen nach gegeben sein lassen. Die Anzahl derselben heisse \(k\), die der Ecken \(e\) und die der Flächen \(f\). Wir denken uns demnach das Polyëder als ein System von an sich frei beweglichen \(e\) Puncten, \(k\) Linien und \(f\) Ebenen, die dergestalt mit einander verbunden sind, dass jeder der \(e\) Puncte in gewissen drei oder mehreren der \(f\) Ebenen zugleich zu bleiben genöthigt ist, jede der \(k\) Linien aber von gegebener Länge ist und gewisse zwei der \(e\) Puncte, die sich an ihren Enden befinden, in unabänderlicher Entfernung von einander hält. Lassen wir nun auf die \(e\) Ecken Kräfte wirken, und ist das Ganze im Gleichgewichte, so muss auch jede Ecke, jede Kante und jede Fläche besonders im Gleichgewichte sein.

Auf jede Ecke wirken die unmittelbar an ihr angebrachten Kräfte, die Pressungen von den angrenzenden Kanten und die Pressungen von den Flächen, in denen sie zugleich sich befindet. Das Gleichgewicht an jeder Ecke zwischen allen diesen Kräften wird durch drei Gleichungen ausgedrückt, also an allen \(e\) Ecken durch \(3e\) Gleichungen.

Das Gleichgewicht an jeder Kante ist schon dargestellt, wenn wir die zwei Pressungen, die jede Kante auf die zwei Ecken an ihren Enden ausübt, einander gleich und entgegengesetzt annehmen.

Das Gleichgewicht an jeder Fläche endlich zwischen den Pressungen, welche sie von den in ihr befindlichen Ecken erleidet, führt \NFolio{MB3}{363}zu drei Gleichungen (\Go{or-1.1-s73}{§. 73}), da diese Pressungen auf der Fläche normal und daher unter sich parallel sind, also das Gleichgewicht an allen \(f\) Flächen zu \(3f\) Gleichungen.

Man hat demnach in Allem \(3e+3f\) Gleichungen, aus denen aber noch die darin vorkommenden Pressungen eliminirt werden müssen. Diese sind erstlich die \(k\) Pressungen der ebenso viel Kanten und zweitens \(2k\) Pressungen der Flächen. Denn jede Fläche erleidet so viele Pressungen, als sie Ecken, also auch so viele, als sie Kanten hat, und da jede Kante zweien Flächen gemeinschaftlich zugehört, so ist die Anzahl aller Pressungen der Flächen gleich der doppelten Anzahl der Kanten. In Allem sind es daher \(3k\) Pressungen. Die Zahl der nach Elimination der Pressungen übrig bleibenden Gleichungen ist folglich
\[3e+3f-3k=6,\]
da nach \Sp{Euler's} Theorem
\[e+f-k=2\]
ist. Die Theile des Systems haben mithin keine gegenseitige Beweglichkeit, und wir schliessen hieraus den übrigens schon bekannten Satz:

\emph{Sind sämmtliche Kanten eines Polyëders gegeben, so lassen sich damit alle übrigen Stücke desselben bestimmen.}

Doch finden von jener Unbeweglichkeit und mithin auch von diesem Satze in speciellen Fällen Ausnahmen statt. Eine solche macht z. B. ein Prisma; denn sind bloss die Kanten desselben unveränderlich, so kann, wenn die eine Grundfläche unbeweglich angenommen wird, die Richtung der einander parallelen Seitenkanten jede beliebige sein.

\SecKey{1.2-s246}§. 246. Ein Polyëder ist ein System zusammenhängender ebener Vielecke im Raume. Projiciren wir jetzt ein dergleichen System auf eine Ebene, oder, was dasselbe ist, construiren wir in einer Ebene ein System von Vielecken, bei welchem, ebenso wie beim Polyëder, jede Kante zwei Vielecken immer zugleich angehört, so ist wiederum
\[e+f-k=2.\]
Dabei wird aber nur in besonderen Fällen durch die Kanten allein alles Uebrige bestimmt sein. Denn nimmt man die Kanten wiederum von unveränderlicher Länge an, und sollen Kräfte, die man in der Ebene an den Ecken anbringt, im Gleichgewichte sein, so hat man für jede Ecke zwischen den unmittelbar auf sie wirkenden Kräften und den Pressungen von den angrenzenden Kanten zwei Gleichungen, also zusammen \(2e\) Gleichungen, wenn man die zwei Pressungen, die \NFolio{MB3}{364}jede Kante auf die zwei an sie stossenden Ecken ausübt, schon von vorn herein einander gleich und entgegengesetzt annimmt. Aus diesen \(2e\) Gleichungen die \(k\) Pressungen der Kanten eliminirt, müssen daher drei Gleichungen übrig bleiben, und es muss folglich
\[2e-k=3\]
sein, wenn die Theile der Figur keine gegenseitige Beweglichkeit haben sollen. Dieses fliesst auch schon daraus, dass bei einem Systeme von \(e\) Puncten in einer Ebene \(2e-3\) von einander unabhängige Stücke zur Bestimmung der übrigen hinreichen\Fn{Bei einem Systeme von \(e\) Puncten im Raume sind \(3e-6\) Stücke höchstens von einander unabhängig, und von ihnen alle übrigen abhängig. Ob aber gleich, wie eben gezeigt worden, die Kantenlängen eines Polyëders zur Bestimmung aller übrigen hinreichen, so ist dennoch nicht im Allgemeinen \(3e-6=k\). Denn hat ein Polyëder nicht bloss Dreiecke, sondern auch Vierecke, Fünfecke etc. zu Grenzflächen, so sind noch die Bedingungen, dass die vierte Ecke jedes Vierecks, die vierte und fünfte jedes Fünfecks etc. in der Ebene der ersten, zweiten und dritten Ecke liegen, als gegebene Stücke zu betrachten. Die Gleichung \(3e-6=k\), also auch die damit identischen \(2k=3f\) und \(2e=f+4\), gelten daher nur für Polyëder, welche bloss von Dreiecken begrenzt sind,}.

Weil
\[e+f-k=2,\]
so kann man die Bedingung
\[2e-k=3\]
auch ausdrücken durch:
\[e=f+1\text{ und }2f=k+1,\]
d. h.

\emph{Sollen bei einem Systeme zusammenhängender Vielecke in einer Ebene sämmtliche Kanten von einander unabhängig, von ihnen aber alle übrigen Stücke abhängig sein, so muss die Eckenzahl um eins grösser als die Flächenzahl sein; oder, was auf dasselbe hinauskommt: die Kantenzahl muss um eins geringer als die doppelte Flächenzahl sein.}

Besteht das System in der Ebene aus \(\gamma\) Dreiecken, \(\delta\) Vierecken, \(\varepsilon\) Fünfecken, u. s. w., so ist offenbar
\[f=\gamma+\delta+\varepsilon+\ldots\text{ und }2k=3\gamma+4\delta+5\varepsilon+\ldots\]
Hiermit verwandelt sich die Gleichung \(2f=k+1\) in
\[\gamma=2+\varepsilon+2\zeta+3\eta+\ldots,\]
woraus wir schliessen, dass bei derselben Forderung unter den Flächen des Systems wenigstens zwei Dreiecke sein müssen, und zwar dann nicht mehr als zwei Dreiecke, wenn die übrigen Flächen bloss Vierecke sind. Dies ist z. B. der Fall, wenn man aus sechs Puncten \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) zwei Dreiecke \(ABC\), \(DEF\) und drei Vierecke \(ABDE\), \NFolio{MB3}{365}\(BCEF\), \(CAFD\) construirt, wobei \(e=6\), \(k=9\) und \(f=5\) ist. Zwei Dreiecke \(ABC\) und \(DEF\) in einer Ebene, deren Ecken durch drei Gerade \(AD\), \(BE\) und \(CF\) von unveränderlicher Länge verbunden sind, haben demnach eine unveränderliche Lage gegen einander; oder allgemeiner noch ausgedrückt:

Werden von zwei in einer Ebene enthaltenen und darin beweglichen Figuren drei Puncte der einen mit drei Puncten der anderen durch drei Gerade von unveränderlicher Länge verbunden, so ist damit ihre gegenseitige Beweglichkeit aufgehoben. --- Bei zwei Figuren im Raume geschah dieses erst durch sechs Verbindungslinien (\Go{or-1.2-s239}{§. 239}, zu Ende).

Ein anderes Beispiel dieser Art ist folgendes: Von zwei Vierecken \(ABCD\) und \(FGHI\) (vergl. \Go{or-fig-MB3_365.64}{Fig. 64}) in einer Ebene verbinde man die Ecken des einen mit denen des anderen durch die vier Geraden \(AF\), \(BG\), \(CH\), \(DI\). Hierdurch entstehen vier neue Vierecke \(AG\), \(BH\), \(CI\), \(DF\), welche in Verbindung mit den zwei anfänglichen Vierecken und unter der Voraussetzung, dass sämmtliche zwölf Linien von unveränderlicher Länge sind, ein noch veränderliches System bilden, weil Dreiecke fehlen. Fügt man aber noch eine Diagonale eines dieser Vierecke, als eine Linie von constanter Länge, hinzu, z. B. die Diagonale \(AC\) des Viereckes \(ABCD\), so verwandelt sich dieses Viereck in zwei Dreiecke und es tritt Unveränderlichkeit ein. Da hierdurch schon das System der vier Puncte \(A\), \(B\), \(C\), \(D\) unveränderlich wird, so werden, wenn wir dieses System unbeweglich setzen, auch die vier Puncte \(F\), \(G\), \(H\), \(I\) unbeweglich, welches folgenden Satz gibt:

\Figs{\OneFig{MB3_365.64}{64}}
\emph{Hat man in einer Ebene ein bewegliches Viereck mit constanten Seitenlängen und verbindet die vier Ecken desselben durch vier Linien von gleichfalls constanten Längen mit vier unbeweglichen Puncten der Ebene, so wird damit das Viereck selbst unbeweglich.}

Dass dieser Satz auch vom Dreiecke gilt, fliesst unmittelbar aus dem Vorhergehenden. Er gilt aber, wie man sich leicht überzeugen kann, auch von jedem mehrseitigen Vielecke.

\SecKey{1.2-s247}§. 247. Wenn, wie wir in dem letzten Beispiele setzten, das zu untersuchende System unbewegliche Puncte mit enthält, und zwar wenigstens zwei oder drei solcher Puncte, je nachdem das System in einer Ebene begriffen ist, oder nicht, so wird die gegenseitige Unbeweglichkeit seiner Theile zu einer \Sp{absoluten Unbeweglichkeit}.

\NFolio{MB3}{366}Bei der statischen Untersuchung der absoluten Unbeweglichkeit fallen die sechs Gleichungen für das Gleichgewicht des Systems, als eines festen Ganzen, weg, und man hat bloss darauf zu achten, ob sich aus den Gleichungen für das Gleichgewicht der nicht unmittelbar unbeweglich angenommenen Theile die Pressungen eliminiren lassen, oder nicht. Denn im ersten Falle, wo man, nach Elimination der Pressungen, die beim Gleichgewichte zu erfüllenden Bedingungen erhält, muss noch Beweglichkeit stattfinden; im zweiten Falle dagegen, also wenn die Anzahl der Pressungen eben so gross oder grösser, als die der Gleichungen ist, ist das System unbeweglich.

Berühren sich z. B. zwei Körper in mehreren Puncten, und ist der eine Körper unbeweglich, so hat man bloss die sechs Gleichungen des Gleichgewichtes für den anderen, und so viel Pressungen, als es Berührungen gibt. Bei sechs und mehreren Berührungen wird folglich auch der andere Körper unbeweglich.

Oder hat man, wie in \Go{or-1.2-s246}{§. 246}, in einer Ebene ein Vieleck \(ABC\ldots\) mit constanten Seitenlängen und veränderlichen Winkeln, und verbindet jede Ecke durch eine Linie von constanter Länge mit einem unbeweglichen Puncte der Ebene, \(A\) mit \(A'\), \(B\) mit \(B'\), u. s. w., so gibt es, wenn an jeder Ecke eine Kraft angebracht wird, für das Gleichgewicht jeder Ecke, z. B. der Ecke \(B\), zwei Gleichungen zwischen der angebrachten Kraft und den Pressungen auf \(B\) von den Linien \(AB\), \(BC\) und \(BB'\). Damit ferner die Seiten \(AB\), \(BC\), \(\ldots\) im Gleichgewichte sind, müssen die zwei Pressungen, welche jede auf die an ihren Enden befindlichen Ecken ausübt, einander gleich und entgegengesetzt sein, also die Richtungen der Seiten selbst haben, und wegen des Gleichgewichtes der Linien \(AA'\), \(BB'\), \(\ldots\) müssen ihre Pressungen gleicher Weise in sie selbst fallen. Es gibt daher, wenn das Vieleck \(n\) Ecken hat, in Allem \(2n\) Gleichungen, und eben so viel unbekannte Pressungen, nämlich die der \(n\) Seiten und die der \(n\) Linien von den Ecken nach den unbeweglichen Puncten. Das System ist mithin unbeweglich.

Hätte es noch Beweglichkeit, so würden sich \(A\), \(B\), \(\ldots\) in Kreisen um \(A'\), \(B'\), \(\ldots\) als Mittelpuncte bewegen.

\emph{Ein Vieleck in einer Ebene, dessen Seiten von constanter Länge sind, ist daher unbeweglich, wenn seine Ecken in unbeweglichen Kreisen beweglich sind, also auch überhaupt in unbeweglichen Linien der Ebene, da die Elemente der Linien, in denen sich die Ecken gerade befinden, immer als Elemente von Kreisen angesehen werden können.}

Auch folgt dieses unmittelbar schon daraus, dass, wenn Puncte in gegebenen Linien so fortgerückt werden, dass der erste von dem zweiten, der zweite von dem dritten, etc. und der vorletzte von dem \NFolio{MB3}{367}letzten in ungeändertem Abstande bleibt, im Allgemeinen nicht auch der Abstand des letzten von dem ersten constant bleiben wird.

\Sp{Zusatz}. Aus demselben Grunde fliesst auch die Unbeweglichkeit eines ebenen Vielecks von gerader Seitenzahl, dessen Seiten von unveränderlicher Länge sind, und von denen die eine um die andere, also etwa die erste, dritte, fünfte etc., einen unbeweglichen Punct enthält, so dass jede dieser Seiten um ihren unbeweglichen Punct in der Ebene gedreht, jedoch nicht auch an ihm verschoben werden kann. Denn auch hier sind die Ecken des Vielecks in unbeweglichen Linien beweglich, in Kreisen, welche jene unbeweglichen Puncte zu Mittelpuncten haben.

\SecKey{1.2-s248}§. 248. \emph{Auf ähnliche Weise erhellt die Unbeweglichkeit eines Vielecks \(ABC\ldots\), dessen Ecken in unbeweglichen Geraden \(l\), \(m\), \(n\), \(\ldots\) einer Ebene beweglich, und dessen Seiten von veränderlicher Länge und durch unbewegliche Puncte \(F\), \(G\), \(\ldots\) der Ebene zu gehen genöthigt sind.}

Diese Unbeweglichkeit findet auch noch statt, wenn die Figur nicht mehr eben ist, sondern die Geraden \(l\), \(m\), \(n\), \(\ldots\) irgend ein Vieleck im Raume bilden, und jeder der Puncte \(F\), \(G\), \(H\), \(\ldots\) in die Ebene der zwei auf einander folgenden Seiten des Vielecks \(lmn\ldots\) fällt, in welchen die Ecken der durch den Punct gehenden Seite des Vielecks \(ABC\ldots\) sich bewegen können.

Als ein besonderer Fall hiervon ist der zu betrachten, wenn die Geraden \(l\), \(m\), \(n\), \(\ldots\) einander parallel sind. Man denke sich dieselben vertical und nehme grösserer Einfachheit willen die Puncte \(F\), \(G\), \(H\), \(\ldots\) in einer und derselben horizontalen Ebene \(\mu\) enthalten an, so dass sie in den Durchschnitten von \(\mu\) mit den verticalen Ebenen \(lm\), \(mn\), etc. liegen, mit welchen Durchschnitten Anfangs auch die Seiten des Vielecks \(ABC\ldots\) coïncidiren mögen. Um für diesen Fall die Unbeweglichkeit der Figur statisch zu beweisen, lasse man auf die Seiten des Vielecks Kräfte nach gleichfalls verticalen Richtungen wirken. Alsdann gibt es für jede Seite des Vielecks zwei Gleichungen, also überhaupt \(2n\) Gleichungen, und ebenso gross ist die Zahl der verticalen Pressungen, nämlich \(n\) Pressungen, welche die Seiten von den unbeweglichen Puncten erleiden, und eben so viel Pressungen an den \(n\) Ecken. Mithin ist die Figur unbeweglich.

\SecKey{1.2-s249}§. 249. In den \Go{or-1.2-s247}{§§. 247}. \Go{or-1.2-s248}{248} liessen wir die Ecken eines Vielecks in unbeweglichen Geraden beweglich sein, und nahmen überdies an, das einemal, dass die Seiten des Vielecks von constanter \NFolio{MB3}{368}Länge seien, das anderemal, dass die Seiten durch unbewegliche Puncte gehen.

\emph{Beseitigen wir jetzt die unbeweglichen Geraden und lassen letztere zwei Bedingungen zugleich stattfinden, so dass die Seiten eines Vielecks von unveränderlicher Länge sind und unbeweglichen Puncten zu begegnen genöthigt sind, so ist das Vieleck, wenn es auf eine Ebene beschränkt ist, gleichfalls unbeweglich.}

Denn für das Gleichgewicht jeder Seite hat man zwischen den Kräften, die man an ihr in der Ebene des Vielecks anbringt, und den drei Pressungen, welche sie dann von dem unbeweglichen Puncte, dem sie begegnen muss, und an ihren beiden Enden von den anstossenden Seiten erleidet, drei Gleichungen. Erstere, von dem unbeweglichen Puncte bewirkte Pressung ist auf der Seite normal und nur ihrer Intensität nach unbekannt. Letztere zwei Pressungen kennt man aber auch ihrer Richtung nach nicht. Die Gesammtzahl aller der von letzteren Pressungen herrührenden Stücke ist daher gleich \(2n\), die Zahl der von ersteren Pressungen herrührenden gleich \(n\), die Zahl der Gleichungen aber gleich \(3n\). Mithin herrscht Unbeweglichkeit.

Ist ferner das Vieleck nicht in einer Ebene enthalten, so ist die Anzahl der unbekannten Stücke (Intensitäten und Winkel) wegen der Pressungen der unbeweglichen Puncte auf die an ihnen beweglichen Seiten ersichtlich gleich \(2n\), und die wegen der Pressungen an den Ecken gleich \(3n\); die Anzahl der Gleichungen aber ist gleich \(5n\), nämlich fünf für jede Seite, da, wie sich leicht zeigen lässt, das Gleichgewicht zwischen Kräften im Raume, welche auf Puncte wirken, die in einer Geraden liegen, schon durch fünf Gleichungen bedingt ist. Das Vieleck ist daher auch in diesem Falle unbeweglich.

\ShortRule
\Head{\HeadMark{1.2-h1750}{Fünftes Kapitel. Von der unendlich kleinen Beweglichkeit}Fünftes Kapitel.\NL Von der unendlich kleinen Beweglichkeit.}
\SecKey{1.2-s250}§. 250. Wenn bei einem Systeme mit einander verbundener Körper, oder überhaupt bei einer Figur, deren Theile einzeln gegen einander beweglich sind, aus den Gleichungen des Gleichgewichtes, welche für die einzelnen Theile zwischen an ihnen angebrachten Kräften und den dadurch entstehenden Pressungen sich aufstellen \NFolio{MB3}{369}lassen, entweder gar keine von Pressungen freie Gleichungen, oder nur diejenigen sechs oder drei Gleichungen gefunden werden können, welche für das Gleichgewicht der Figur, als eines fest zusammenhängenden Ganzen erforderlich sind, so ist, wie wir im vierten Kapitel gesehen haben, die Figur entweder ganz unbeweglich, oder doch die gegenseitige Lage ihrer Theile unveränderlich. Nichtsdestoweniger lassen sich in jedem solchen Falle specielle Bedingungen für das Verhalten der Theile zu einander ausfindig machen, unter denen die Unbeweglichkeit aufhört, Bedingungen, die nicht selten zu noch anderen sehr bemerkenswerthen Eigenschaften der Figur hinführen und daher einer näheren Erörterung nicht unwerth sein möchten.

Um die Untersuchung nicht zu weit auszudehnen, wollen wir bloss den Fall in Betracht ziehen, wo die Anzahl der von den Pressungen herrührenden unbekannten Grössen ebenso gross als die Zahl der Gleichungen ist, und wo daher, damit Unbeweglichkeit herrsche, jede der Unbekannten aus den Gleichungen sich bestimmen, keine aber von den Unbekannten ganz freie Gleichung sich finden lässt.

Ist eine Pressung nicht bloss ihrer Intensität, sondern auch ihrer Richtung nach unbekannt, so treten einer oder zwei Winkel, wodurch die Richtung in einer gegebenen Ebene oder im Raume überhaupt bestimmt wird, als Unbekannte mit auf. Um aber grösserer Gleichförmigkeit willen es bloss mit unbekannten Intensitäten zu thun zu haben, wollen wir statt einer Pressung, deren unbekannte Richtung in eine gegebene Ebene fällt, zwei setzen, die, an demselben Puncte, wie die erstere, angebracht, nach zwei beliebig angenommenen Richtungen in der Ebene wirken; und wenn auch keine Ebene gegeben ist, in welcher die Richtung begriffen ist, so wollen wir uns die Pressung nach drei willkürlichen Richtungen zerlegt denken und daher statt der einen Pressung drei setzen, welche nach gegebenen Richtungen thätig sind. Die Anzahl der Unbekannten bleibt dabei gehörigermaassen unverändert.

Seien demnach, wie wir uns dieser Bemerkung zufolge ausdrücken können, eben so viel Pressungen als Gleichungen vorhanden, und aus den Gleichungen alle Pressungen bis auf eine eliminirbar. Man führe eine solche Elimination aus. Da alle anfänglichen Gleichungen hinsichtlich der Pressungen sowohl, als der unmittelbaren Kräfte, von linearer Form sind, so wird es auch die durch die Elimination erhaltene sein. Man setze in dieser Gleichung den Coëfficienten der einzigen darin noch vorkommenden Pressung, welcher mit \(\alpha\) bezeichnet werde, gleich Null, so bleiben in der Gleichung nur noch Kräfte, aber keine Pressungen zurück. Da also jetzt die an der \NFolio{MB3}{370}Figur angebrachten Kräfte nur dann sich das Gleichgewicht halten, wenn dieser zwischen ihnen allein bestehenden Gleichung Genüge geschieht, so schliessen wir:

\emph{Unter der Voraussetzung, dass zwischen den Theilen der Figur die Gleichung \(\alpha=0\) stattfindet, ist die ohnedies unbewegliche Figur beweglich.}

\SecKey{1.2-s251}§. 251. \Sp{Um die Natur der Bedingungsgleichung} \(\alpha=0\) für die Beweglichkeit und der dann nöthig werdenden Gleichung für das Gleichgewicht näher zu untersuchen, wollen wir annehmen, dass in dem Systeme nur drei Pressungen \(p\), \(q\), \(r\) vorkommen. Die ebenso vielen Gleichungen für das Gleichgewicht der einzelnen Theile der Figur seien:
\[\EqKey{or-eq-1756-1}\left\{\begin{aligned} S+ap+bq+cr&=0, \\ S'+a'p+b'q+c'r&=0, \\ S''+a''p+b''q+c''r&=0, \end{aligned}\right. \tag{1}\]
wo \(S\), \(S'\), \(S''\) lineare Functionen der auf die Figur wirkenden Kräfte vorstellen, und \(a\), \(b\), \(\ldots\), \(c''\) gegebene Coëfficienten der Pressungen sind. Um nun zwei der drei Pressungen, etwa \(q\) und \(r\), zu eliminiren, multiplicire man die drei Gleichungen resp. mit \(f\), \(g\), \(h\), addire sie und setze zur Bestimmung der Verhältnisse zwischen \(f\), \(g\), \(h\):
\[\EqKey{or-eq-1756-2}\EqKey{or-eq-1756-3}\text{(2)}\quad bf+b'g+b''h=0, \qquad \text{(3)}\quad cf+c'g+c''h=0.\]
Hiermit wird
\[\EqKey{or-eq-1756-4}Sf+S'g+S''h+(af+a'g+a''h)p=0, \tag{4}\]
worin nur noch die einzige Pressung \(p\) enthalten ist. Setzen wir den Coëfficienten derselben gleich Null, so kommt:
\[\EqKey{or-eq-1756-5}af+a'g+a''h=0, \tag{5}\]
und damit
\[\EqKey{or-eq-1756-6}Sf+S'g+S''h=0, \tag{6}\]
von welchen zwei Gleichungen die erstere die Bedingung \(\alpha=0\) für die Beweglichkeit der Figur, die letztere aber die Bedingung für das bei dieser Beweglichkeit stattfinden sollende Gleichgewicht ist. Die Gleichung \(\alpha=0\) kann daher auch als das Resultat der Elimination von \(f\), \(g\), \(h\) aus \Go{or-eq-1756-2}{(2)}, \Go{or-eq-1756-3}{(3)} und \Go{or-eq-1756-5}{(5)} angesehen werden, und man muss folglich immer zu der nämlichen Gleichung \(\alpha=0\) gelangen, welches auch nach Elimination der übrigen Pressungen die noch rückständige ist. Dasselbe folgt auch noch daraus, dass man \(\alpha=0\) als die Bedingung betrachten kann, unter welcher sich \(p\), \(q\), \(r\) aus den drei Gleichungen \Go{or-eq-1756-1}{(1)} zugleich eliminiren lassen, so wie auch daraus, dass, weil \(\alpha\) bloss aus den Coëfficienten \(a\), \(b\), \(\ldots\), \(c''\) von \(p\), \(q\), \(r\) zusammengesetzt \NFolio{MB3}{371}ist, die Gleichung \(\alpha=0\) aus den drei Gleichungen \Go{or-eq-1756-1}{(1)} hervorgehen muss, wenn man in diesen die Kräfte, und damit \(S\), \(S'\), \(S''\) Null setzt und hierauf die zwei Verhältnisse zwischen den drei Pressungen aus \Go{or-eq-1756-1}{(1)} eliminirt.

Man bemerke noch, dass durch Zerlegung von \Go{or-eq-1756-4}{(4)} in die zwei Gleichungen \Go{or-eq-1756-5}{(5)} und \Go{or-eq-1756-6}{(6)}, also durch Annahme von \(\alpha=0\), der aus \Go{or-eq-1756-4}{(4)} zu folgernde Werth von \(p\), und damit auch die Werthe der beiden anderen Pressungen \(q\) und \(r\) unbestimmt werden.

Dieselben Schlüsse lassen sich nun offenbar auch auf jede grössere Anzahl anfänglicher Gleichungen, worin eben so viele Pressungen vorkommen, anwenden, und man gelangt demnach immer zu derselben Bedingungsgleichung für die Beweglichkeit und der dann zu erfüllenden Bedingungsgleichung für das Gleichgewicht, welches auch die Pressung ist, bis auf welche alle übrigen Pressungen aus den Gleichungen eliminirt werden. Beabsichtigt man bloss die Bedingung für die Beweglichkeit zu finden, so kann man die Rechnung dadurch noch vereinfachen, dass man die Glieder, welche nicht Pressungen, sondern Kräfte enthalten, gleich Anfangs weglässt und aus den somit abgekürzten Gleichungen die Pressungen, oder vielmehr die Verhältnisse zwischen denselben, eliminirt. Die Pressungen selbst endlich werden beim Gleichgewichte der beweglich gewordenen Figur jederzeit unbestimmt.

\SecKey{1.2-s252}§. 252. Die Unbeweglichkeit, welche stattfindet, wenn die Anzahl der in den Gleichungen vorkommenden Pressungen ebenso gross, als die der Gleichungen selbst ist, ist von der Beschaffenheit, dass sie sogleich aufhört, wenn nur eines der unveränderlich gesetzten Stücke der Figur, es heisse \(a\), veränderlich angenommen wird. Denkt man sich nun die Figur in die Bewegung versetzt, die durch die Annahme, dass \(a\) veränderlich sein soll, möglich wird, so werden dabei je zwei zunächst aufeinander folgende Werthe von \(a\) im Allgemeinen von einander verschieden, und nur dann einander gleich sein, wenn \(a\) ein \Sp{Maximum} oder \Sp{Minimum} geworden ist. Es wird folglich, wenn man das \(a\), sobald es diesen seinen grössten oder kleinsten Werth erreicht hat, wieder unveränderlich werden lässt, der Figur eine, obwohl unendlich kleine, Beweglichkeit übrig bleiben.

\emph{Die Bedingungsgleichung \(\alpha=0\), bei welcher die ohnedies unbewegliche Figur Beweglichkeit erhalten soll, kann daher, im Allgemeinen wenigstens, keine andere Relation zwischen den Theilen der Figur ausdrücken, als diejenige, bei welcher \(a\) seinen grössten oder kleinsten Werth hat, und wobei die Figur noch um ein unendlich Geringes verrückbar ist.}

\NFolio{MB3}{372}Die bei \(\alpha=0\) stattfindende Beweglichkeit der Figur ist daher im Allgemeinen unendlich klein, und jedes von den unveränderlich gesetzten Stücken der Figur, wie \(a\), hat, wenn man es veränderlich werden, die übrigen aber constant bleiben lässt, bei der Relation \(\alpha=0\) seinen grössten oder kleinsten Werth. Man sieht hieraus, wie die Statik nicht selten mit Vortheil angewendet werden kann, um geometrische Aufgaben über Maxima und Minima zu lösen. Vorausgesetzt, dass je zwei veränderliche Stücke der Figur von einander abhängig sind, dass also, wenn irgend ein Werth eines der veränderlichen Stücke gegeben ist, damit die gleichzeitigen Werthe der übrigen veränderlichen bestimmt sind, nehme man das veränderliche Stück, dessen grösster oder kleinster Werth gesucht wird, als unveränderlich an und lasse, nachdem die Figur in einer Ebene oder im Raume überhaupt enthalten ist, zwei oder drei Puncte derselben unbeweglich werden, wenn anders nicht schon unbewegliche Puncte in der angegebenen oder in noch grösserer Zahl darin vorkommen. Durch Ersteres wird die Figur selbst unveränderlich und durch Letzteres unbeweglich. Man bringe nun an der Figur Kräfte an, entwickele die Gleichungen für das Gleichgewicht ihrer einzelnen Theile und eliminire alle darin enthaltenen Pressungen, die immer mit den Gleichungen selbst in gleicher Zahl vorhanden sein werden, bis auf eine, so wird der Coëfficient dieser noch übrigen Pressung, gleich Null gesetzt, die Bedingung anzeigen, unter welcher jenes veränderliche Stück ein Maximum oder Minimum wird.

Nachfolgende Beispiele werden, diese Betrachtungen zu erläutern, dienen.

\SecKey{1.2-s253}§. 253. \Sp{Aufgabe}. \emph{Die Bedingung zu finden, unter welcher ein Winkel \(C\) eines ebenen Vierecks \(ABCD\)} (vergl. \Go{or-fig-MB3_372.65}{Fig. 65}), \emph{dessen Seiten unveränderliche Längen haben, seinen grössten oder kleinsten Werth erreicht.}

\Sp{Auflösung}. Man nehme den Winkel \(C\) unveränderlich an, lasse die Ecken \(C\) und \(D\), und somit auch \(B\), unbeweglich werden, und untersuche nun, in welchem speciellen Falle der Ecke \(A\) Beweglichkeit noch übrig bleibt. Zu dem Ende bringe man an \(A\) eine Kraft \(P\) nach einer beliebigen Richtung \(AE\) in der Ebene des Vierecks an. Die Pressungen, welche dabei die Ecke \(A\) von den Seiten \(AB\) und \(AD\) erfährt, seien \(b\) und \(d\), so hat man für das Gleichgewicht von \(A\) die zwei Gleichungen:
\NFolio{MB3}{373}\[P.\sin DAE=b.\sin BAD, \quad P.\sin EAB=d.\sin BAD.\]

\Figs{\OneFig{MB3_372.65}{65}}
Aus diesen können aber die Pressungen \(b\) und \(d\) nur dann herausgehen, wenn \(\sin BAD=0\) ist, also wenn \(A\) mit \(B\) und \(D\) in gerader Linie liegt. Dies ist demnach die Bedingung, unter welcher die Ecke \(A\) noch eine, wiewohl unendlich kleine, Beweglichkeit hat, und wo folglich der Winkel \(C\), wenn er veränderlich betrachtet wird, seinen grössten oder kleinsten Werth erreicht. Man gewahrt übrigens leicht, dass \(C\) ein Maximum oder Minimum ist, je nachdem \(A\) in der Geraden \(BD\) zwischen oder ausserhalb \(B\) und \(D\) liegt.

Man bemerke noch, dass, wenn \(\sin BAD=0\), jede der zwei Gleichungen des Gleichgewichtes sich auf \(P=0\) reducirt; d. h. ist ein beweglicher Punct \(A\) mit zwei unbeweglichen \(B\) und \(D\) durch Linien von constanten Längen verbunden, und liegt \(A\) mit \(B\) und \(D\) in einer Geraden, so reicht schon die kleinste Kraft hin, um \(A\) aus der Geraden \(BD\), jedoch nur um ein unendlich Weniges, zu entfernen.

\SecKey{1.2-s254}§. 254. \Sp{Aufgabe}. \emph{Die Ecken eines ebenen Vierecks \(ABCD\)} (vergl. \Go{or-fig-MB3_373.66}{Fig. 66}), \emph{welches Seiten von constanter Länge, aber veränderliche Winkel hat, sind in unbeweglichen in der Ebene des Vierecks enthaltenen Linien \(f\), \(g\), \(h\), \(i\) beweglich, und daher das Viereck selbst im Allgemeinen unbeweglich} (\Go{or-1.2-s247}{§. 247}). \emph{Die Bedingung, unter welcher es beweglich wird, und damit die Bedingung zu finden, unter welcher, wenn eine Seite des Vierecks veränderlich gesetzt wird, dieselbe ihren grössten oder kleinsten Werth erhält.}

\Sp{Auflösung}. Man bringe an den Ecken \(A\), \(B\), \(C\), \(D\) resp. die Kräfte \(P\), \(Q\), \(R\), \(S\) an und nenne \(p\), \(q\), \(r\), \(s\) ihre Richtungen. Die Pressungen, welche dann die Ecken von den Linien, in denen sie beweglich sind, erleiden, und welche daher auf den Linien selbst normal sind, heissen \(T\), \(U\), \(V\), \(W\), ihre Richtungen \(t\), \(u\), \(v\), \(w\). Werden nun die Seiten \(AB\), \(BC\), \(CD\), \(DA\) des Vierecks resp. mit \(a\), \(b\), \(c\), \(d\) bezeichnet, so hat man (\Go{or-1.2-s220}{§. 220} zu Ende) für das Gleichgewicht zwischen den auf die Ecken wirkenden Kräften und Pressungen die Gleichungen:
\[\frac{P.\sin dp+T.\sin dt}{\sin da}=\frac{Q.\sin bq+U.\sin bu}{\sin ab},\]
oder, weil \(t\), \(u\), \(v\), \(w\) auf \(f\), \(g\), \(h\), \(i\) normal sind:
\NFolio{MB3}{374}\[\frac{P.\sin dp+T.\cos df}{\sin da}=\frac{Q.\sin bq+U.\cos bg}{\sin ab},\]
und ebenso
\[\begin{gathered} \frac{Q.\sin aq+U.\cos ag}{\sin ab}=\frac{R.\sin cr+V.\cos ch}{\sin bc}, \\ \frac{R.\sin br+V.\cos bh}{\sin bc}=\frac{S.\sin ds+W.\cos di}{\sin cd}, \\ \frac{S.\sin cs+W.\cos ci}{\sin cd}=\frac{P.\sin ap+T.\cos af}{\sin da}. \end{gathered}\]

\Figs{\OneFig{MB3_373.66}{66}}
Setzt man nun in diesen vier Gleichungen, der in \Go{or-1.2-s251}{§. 251} gegebenen Vorschrift gemäss, die Kräfte \(P\), \(Q\), \(R\), \(S\) gleich Null und eliminirt hierauf die Pressungen \(T\), \(U\), \(V\), \(W\), so kommt
\[\frac{\cos af}{\cos ag}\cdot\frac{\cos bg}{\cos bh}\cdot\frac{\cos ch}{\cos ci}\cdot\frac{\cos di}{\cos df}=1, \tag{\emph{a}}\]
als die gesuchte Bedingung.

\SecKey{1.2-s255}§. 255. \Sp{Zusätze}. \emph{a}) Man errichte in \(A\), \(B\), \(C\), \(D\) auf \(f\), \(g\), \(h\), \(i\) die vier Normalen \(AK\), \(BL\), \(CM\), \(DN\). Begegne die erste derselben der zweiten in \(L\), die zweite der dritten in \(M\), die dritte der vierten in \(N\) und die vierte der ersten in \(K\) (vergl. wieder \Go{or-fig-MB3_373.66}{Fig. 66}), so ist
\[\cos af=\sin LAB, \quad \cos ag=\sin ABL,\]
und es verhält sich daher
\[\cos af:\cos ag=BL:AL,\]
und ebenso
\[\cos bg:\cos bh=CM:BM,\]
u. s. w. Hiermit wird die erhaltene Bedingungsgleichung:
\[\frac{AK}{AL}\cdot\frac{BL}{BM}\cdot\frac{CM}{CN}\cdot\frac{DN}{DK}=1,\]
\emph{d. h.: Beschreibt man um das Viereck \(ABCD\) ein zweites \(KLMN\), dessen Seiten auf den Linien, in denen die Ecken des ersten beweglich sind, normal stehen, so muss das Product aus den Verhältnissen, nach denen die Seiten des zweiten von den Ecken des ersten getheilt werden, der Einheit gleich sein.}

\emph{b}) Die Richtigkeit dieser Gleichung lässt sich auch leicht auf rein geometrischem Wege darthun. Man nehme in \(f\), \(g\), \(h\), \(i\) unendlich nahe bei \(A\), \(B\), \(C\), \(D\) die Puncte \(A'\), \(B'\), \(C'\), \(D'\) dergestalt, dass
\[\begin{gathered} \text{I.}\quad A'B'=AB, \qquad \text{II.}\quad B'C'=BC, \\ \text{III.}\quad C'D'=CD, \end{gathered}\] \NFolio{MB3}{375}so muss, wenn das Viereck \(ABCD\) mit constanten Seitenlängen unendlich wenig im Vierecke \(fghi\) verrückbar sein soll, auch
\[\text{IV.}\quad D'A'=DA\]
sein. Da alo\Sic{74}
\[A'B'=AB,\]
und weil, wegen der rechten Winkel \(A'AL\) und \(B'BL\),
\[A'L=AL \text{ und } B'L=BL\]
ist, so ist der Winkel \(A'LB'=ALB\), folglich der Winkel
\[ALA'=BLB',\]
und es verhält sich daher
\[AA':BB'=AL:BL.\]

Ebenso fliessen aus II, III und IV die Proportionen:
\[\begin{aligned} BB':CC'&=BM:CM, \\ CC':DD'&=CN:DN, \\ DD':AA'&=DK:AK. \end{aligned}\]
Zur Beweglichkeit ist aber das Zusammenbestehen der vier Gleichungen I---IV erforderlich, folglich auch das Zusammenbestehen der vier daraus abgeleiteten Proportionen; diese aber, mit einander verbunden, führen zu der in \emph{a}) erhaltenen Gleichung.

\emph{c}) Der Winkel \(A'B'C'\), in welchen bei Verrückung des Vierecks der Winkel \(ABC\) übergeht, ist
\[A'B'C'=A'B'L+LB'M+MB'C'.\]
Nach \emph{b}) sind aber die Dreiecke \(A'B'L\) und \(MB'C'\) den Dreiecken \(ABL\) und \(MBC\) gleich und ähnlich. Hiermit wird der Winkel
\[A'B'C'=ABL+LB'M+MBC=ABC+LB'M.\]
Der Winkel \(ABC\) erhält daher bei der Verrückung das Increment \(LB'M\), und bleibt folglich nur dann ungeändert, wenn \(M\) mit \(L\) zusammenfällt. Ebenso wird bewiesen, dass der Winkel \(BCD\) nur dann sich nicht ändert, wenn \(N\) mit \(M\) zusammenfällt; u. s. w. Soll folglich das Viereck ohne Aenderung seiner Winkel verrückbar sein, so müssen die vier auf \(f\), \(g\), \(h\), \(i\) in \(A\), \(B\), \(C\), \(D\) errichteten Perpendikel sich in einem Puncte, er heisse \(O\), schneiden. Dass umgekehrt, wenn diese Bedingung erfüllt ist, jederzeit auch Beweglichkeit stattfindet, erhellt sogleich aus der Formel in \emph{a}), in welcher für diesen Fall
\[AL=AK, \quad BM=BL, \quad CN=CM, \quad DK=DN\]
ist, aber auch schon daraus, dass, wenn das Viereck mit constant bleibenden Winkeln um den Punct \(O\) um ein unendlich Geringes gedreht wird, die Ecken \(AB\), \(BC\)\Sic{75}, \(\ldots\) Normalen auf \(OA\), \(OB\), \(\ldots\) beschreiben und folglich in \(f\), \(g\), \(\ldots\) fortrücken.

\NFolio{MB3}{376}\emph{d}) Analoge Resultate, wie wir jetzt für ein Viereck gefunden haben, ergeben sich auch für jedes andere Vieleck. Soll insbesondere ein Dreieck \(ABC\), dessen Seitenlängen constant sind, mit seinen Ecken in den Seiten \(f\), \(g\), \(h\) eines unbeweglichen Dreiecks beweglich sein, so müssen, weil mit den constant gesetzten Seitenlängen eines Dreiecks auch die Winkel desselben unveränderlich werden, die drei in \(A\), \(B\), \(C\) auf \(f\), \(g\), \(h\) errichteten Perpendikel sich in einem Puncte \(O\) schneiden. Das Dreieck \(ABC\) ist alsdann um \(O\) ein unendlich Weniges drehbar.

Aehnlicher Weise zeigt sich, dass, wenn in einer Ebene zwei Curven in drei Puncten einander berühren und daher unbeweglich gegen einander sind (\Go{or-1.2-s243}{§. 243}), eine unendlich kleine Beweglichkeit in dem Falle eintritt, wenn die Normalen in den drei Berührungspuncten in einem Puncte zusammentreffen.

\SecKey{1.2-s256}§. 256. \emph{Auf die jetzt behandelte Aufgabe reducirt sich auch der in} \Go{or-1.2-s247}{§. 247} \emph{gedachte Fall, wenn die Ecken eines ebenen Vielecks, dessen Winkel sich ändern können, durch Linien von unveränderlicher Länge mit unbeweglichen Puncten in seiner Ebene verbunden sind}, z. B. die Ecken \(ABCD\) des Vierecks \(AC\) (vergl. \Go{or-fig-MB3_365.64}{Fig. 64} auf p. 365) mit den Puncten \(F\), \(G\), \(H\), \(I\). Denn alsdann sind \(A\), \(B\), \(C\), \(D\) an sich in Kreisen beweglich, deren Mittelpuncte \(F\), \(G\), \(H\), \(I\) sind, und die unendlich kleine Beweglichkeit, wenn sie anders möglich ist, besteht darin, dass \(A\), \(B\), \(\ldots\) in Linien fortrücken, welche auf den Verbindungslinien \(AF\), \(BG\), \(\ldots\) normal sind. Diese Beweglichkeit findet aber nach \Go{or-1.2-s255}{§. 255}, \emph{a} dann statt, wenn das Product aus den Verhältnissen, nach welchen die Seiten des von den Verbindungslinien in ihrer Folge gebildeten Vielecks in den darin liegenden Ecken des beweglichen Vielecks geschnitten werden, der Einheit gleich ist.

Wenn die Verbindungslinien verlängert in einem Puncte \(O\) zusammentreffen, so wird das Vieleck um \(O\) um ein unendlich Weniges drehbar, und seine Winkel bleiben dabei ungeändert. Fallen aber die unbeweglichen Puncte selbst in einem einzigen \(O\) zusammen, so kann das Vieleck um \(O\) völlig herumgedreht werden, und die unendlich kleine Beweglichkeit wird eine endliche.

Sind die Ecken eines Dreiecks mit drei unbeweglichen Puncten verbunden, so müssen sich, wenn das Dreieck noch um ein unendlich Weniges verrückbar sein soll, die drei Verbindungslinien in einem Puncte schneiden. Hat man daher überhaupt zwei in einer Ebene bewegliche Figuren und verbindet drei bestimmte Puncte der einen mit drei bestimmten Puncten der anderen durch drei gerade Linien von unveränderlicher Länge (\Go{or-1.2-s246}{§. 246}), so bleibt nur in dem \NFolio{MB3}{377}Falle eine unendlich kleine gegenseitige Beweglichkeit noch übrig, wenn die drei Linien oder ihre Verlängerungen sich in einem Puncte begegnen.

\SecKey{1.2-s257}§. 257. \Sp{Aufgabe}. \emph{Vier gerade Linien \(a\), \(b\), \(c\), \(d\)} (vergl. \Go{or-fig-MB3_377.67}{Fig. 67}) \emph{von unbestimmter Länge, von denen jede der nächstfolgenden und die letzte der ersten zu begegnen genöthigt ist, liegen in einer horizontalen Ebene und sind resp. um die unbeweglichen Puncte \(F\), \(G\), \(H\), \(I\) dieser Ebenen\Sic{76} drehbar. Man soll für dieses System, welches im Allgemeinen unbeweglich ist} (\Go{or-1.2-s248}{§. 248}), \emph{die Bedingung der Beweglichkeit und die dann nöthige Bedingung des Gleichgewichtes finden.}

\Sp{Auflösung}. Seien resp. \(A\), \(B\), \(C\), \(D\) die Begegnungspuncte von \(a\) und \(b\), \(b\) und \(c\), \(c\) und \(d\), \(d\) und \(a\). Weil \(a\), \(b\), \(c\), \(d\) in verticalen Ebenen beweglich sind, so rücken diese Puncte, wenn das System beweglich ist, in verticalen Linien fort. Auf beliebige Puncte \(P\), \(Q\), \(R\), \(S\) der Linien \(a\), \(b\), \(c\), \(d\) lasse man Kräfte \(p\), \(q\), \(r\), \(s\) nach verticalen Richtungen wirken. Dabei seien \(t\), \(u\), \(v\), \(w\) die Pressungen, welche in \(A\), \(B\), \(C\), \(D\) auf die Linien \(a\), \(b\), \(c\), \(d\) von den Linien \(b\), \(c\), \(d\), \(a\) (nach verticalen Richtungen) ausgeübt werden, also \(-t\), \(-u\), \(-v\), \(-w\) die Pressungen in \(A\), \(B\), \(C\), \(D\) von \(a\), \(b\), \(c\), \(d\) auf \(b\), \(c\), \(d\), \(a\). Die Gleichungen für das Gleichgewicht der um \(F\), \(G\), \(H\), \(I\) beweglichen Linien \(a\), \(b\), \(c\), \(d\) sind alsdann:
\[\begin{aligned} FP.p-FD.w+FA.t&=0, \\ GQ.q-GA.t+GB.u&=0, \\ HR.r-HB.u+HC.v&=0, \\ IS.s-IC.v+ID.w&=0. \end{aligned}\]

\Figs{\OneFig{MB3_377.67}{67}}
Eliminirt man hieraus die Pressungen \(t\), \(u\), \(v\), indem man in der ersten Gleichung für \(t\) seinen Werth aus der zweiten, hierauf in der resultirenden Gleichung für \(u\) seinen Werth aus der dritten substituirt, u. s. w. und bezeichnet man noch der Kürze willen die Momente \(FP.p\), \(GQ.q\), \(\ldots\) der Kräfte \(p\), \(q\), \(\ldots\) mit \(p_1\), \(q_1\), \(r_1\), \(s_1\), so kommt:
\[p_1-FD.w+\frac{FA}{GA}\left(q_1+\frac{GB}{HB}\left(r_1+\frac{HC}{IC}\left(s_1+ID.w\right)\right)\right)=0.\]

Hierin den Coëfficienten der noch übrigen Pressung \(w=0\) gesetzt, ergibt sich die Bedingung der Beweglichkeit:
\[\frac{FA}{GA}\cdot\frac{GB}{HB}\cdot\frac{HC}{IC}\cdot\frac{ID}{FD}=1, \tag{\emph{A}}\] \NFolio{MB3}{378}und die rückständige Gleichung:
\[p_1+\frac{FA}{GA}\left(q_1+\frac{GB}{HB}\left(r_1+\frac{HC}{IC}s_1\right)\right)=0,\]
oder
\[f.p.FP+g.q.GQ+h.r.HR+i.s.IS=0, \tag{\emph{B}}\]
wo
\[f:g=GA:FA, \quad g:h=HB:GB, \quad h:i=IC:HC,\]
ist die alsdann nöthige Bedingung für das Gleichgewicht.

\SecKey{1.2-s258}§. 258. \Sp{Zusätze}. \emph{a}) Die Bedingungsgleichung für die Beweglichkeit des Vierecks \(ABCD\) kann man noch einfacher, als im Vorigen, auf folgende Weise finden. Kommen durch Drehung der Linien \(a\), \(b\), \(c\) um \(F\), \(G\), \(H\) die Puncte \(A\), \(B\), \(C\), \(D\) in den verticalen Linien, worin sie beweglich sind, nach \(A'\), \(B'\), \(C'\), \(D'\), so verhält sich offenbar
\[\begin{aligned} DD':AA'&=FD:FA, \\ AA':BB'&=GA:GB, \\ BB':CC'&=HB:HC. \end{aligned}\]

Damit nun auch die um \(I\) drehbare Linie \(d\) durch \(C'\) und \(D'\) gehen könne, muss sich verhalten:
\[CC':DD'=IC:ID.\]

Hieraus aber folgt in Verbindung mit den drei vorhergehenden Proportionen die obige Bedingungsgleichung. --- Man bemerke noch, dass die nachherigen Oerter \(A'\), \(B'\), \(C'\), \(D'\) von \(A\), \(B\), \(C\), \(D\) abwechselnd über und unter die horizontale Ebene fallen, wenn, wie in der Figur, die unbeweglichen Puncte \(F\), \(G\), \(H\), \(I\) in den Linien \(a\), \(b\), \(c\), \(d\) zwischen den Begegnungspuncten \(A\), \(B\), \(C\), \(D\) dieser Linien, nicht ausserhalb derselben, liegen. Uebrigens sieht man leicht, dass die Beweglichkeit, wenn eine solche stattfindet, hier nicht eine unendlich kleine ist, sondern dass bei der vorausgesetzten unbestimmten Länge der Linien \(a\), \(b\), \(c\), \(d\) die Puncte \(A\), \(B\), \(C\), \(D\) jeden beliebigen Abstand von der horizontalen Ebene erreichen können.

\emph{b}) Die Bedingungsgleichung für das Gleichgewicht lässt sich auch durch das \Sp{Princip der virtuellen Geschwindigkeiten} entwickeln. Sind nämlich \(P'\), \(Q'\), \(R'\), \(S'\) die Oerter, welche die Angriffspuncte \(P\), \(Q\), \(R\), \(S\) der Kräfte \(p\), \(q\), \(r\), \(s\) nach einer unendlich kleinen Verrückung des Systems einnehmen, so sind \(PP'\), \(QQ'\), \(RR'\), \(SS'\) vertical, fallen daher mit den Richtungen von \(p\), \(q\), \(r\), \(s\) zusammen, und es ist folglich beim Gleichgewichte:
\[PP'.p+QQ'.q+RR'.r+SS'.s=0.\]

\NFolio{MB3}{379}Nun verhält sich
\[\begin{aligned} PP':AA'&=FP:FA, \\ AA':QQ'&=GA:GQ, \end{aligned}\]
mithin
\[PP':QQ'=GA.FP:FA.GQ,\]
u. s. w., übereinstimmend mit dem bereits Gefundenen.

\emph{c}) Zu ganz analogen Resultaten wird man geführt, wenn statt vier Linien, drei oder mehr als vier Linien auf die vorige Weise mit einander verbunden sind und um unbewegliche Puncte gedreht werden können. Für drei Linien insbesondere, \(BC\), \(CA\), \(AB\), welche resp. um die Puncte \(F\), \(G\), \(H\) drehbar sind, ergibt sich als Bedingung der Beweglichkeit:
\[\frac{FB}{FC}\cdot\frac{GC}{GA}\cdot\frac{HA}{HB}=1.\]

Nur also, wenn \(F\), \(G\), \(H\) in gerader Linie liegen (vergl. \Go{or-1.2-s232}{§. 232}, \emph{c}), ist das Dreieck \(ABC\) beweglich. Und in der That lässt es sich dann um die Gerade \(FGH\), als um eine Axe drehen. Die virtuellen Geschwindigkeiten \(PP'\), \(QQ'\), \(RR'\) sind alsdann den Abständen der Puncte \(P\), \(Q\), \(R\) von dieser Axe proportional, und die Gleichung
\[PP'.p+QQ'.q+RR'.r=0,\]
d. i. die Bedingungsgleichung für das Gleichgewicht, drückt, wie zu erwarten stand, aus, dass das Moment der Kräfte in Bezug auf die Gerade, um welche das Dreieck drehbar ist, Null sein muss.

\emph{d}) Ebenso wie das Dreieck wird auch das Viereck und jedes andere Vieleck, sobald die unbeweglichen Puncte ihrer Seiten in einer Geraden liegen, um diese Gerade drehbar. Dasselbe gibt auch die Bedingungsgleichung zu erkennen, da immer das Product aus den Verhältnissen, nach welchen die Seiten eines ebenen Vielecks von einer beliebigen Geraden geschnitten werden, der (negativen) Einheit gleich ist. Indessen ist diese Beweglichkeit bei Vielecken von mehr als drei Seiten nur als ein specieller Fall zu betrachten, der sich dadurch noch auszeichnet, dass das anfänglich ebene Vieleck ein solches auch während der Bewegung bleibt, und bei einer nur unendlich kleinen Bewegung seine Form nicht ändert.

\emph{e}) Zwischen der jetzigen Aufgabe und der vorhergehenden findet in gewissem Sinne ein \Sp{duales Verhältniss} statt. Denn so wie dort die Ecken eines Vielecks in unbeweglichen Geraden beweglich waren, so sind hier die Seiten eines Vielecks um unbewegliche Puncte drehbar. Diese Dualität der beiden Aufgaben gibt sich auch in der Aehnlichkeit der Bedingungsgleichungen (\emph{a}) und (\emph{A}) zu erkennen. \NFolio{MB3}{380}Denn aus der letzteren Gleichung erhält man die erstere, wenn man die grossen Buchstaben in die entsprechenden kleinen verwandelt und von den durch \(af\), \(ag\), \(\ldots\) ausgedrückten Winkeln die Cosinus nimmt.

Auf gleiche Art lässt sich aus der Gleichung (\emph{B}) für das Gleichgewicht der auf beliebige Puncte \(P\), \(Q\), \(\ldots\) der Linien \(a\), \(b\), \(\ldots\) und rechtwinklig auf der Ebene der letzteren wirkenden Kräfte \(p\), \(q\), \(\ldots\) die Gleichung für das Gleichgewicht der nach beliebigen Richtungen \(p\), \(q\), \(\ldots\) auf die Puncte \(A\), \(B\), \(\ldots\) und in der Ebene der letzteren wirkenden Kräfte \(P\), \(Q\), \(\ldots\) herleiten. Es ist nämlich diese Gleichung:
\[F.P\cos fp+G.Q\cos gq+H.R\cos hr+I.S\cos is=0, \tag{\emph{b}}\]
wo \(F:G=\cos ga:\cos fa\), \(G:H=\cos hb:\cos gb\), \(\ldots\). Den Beweis dafür wird man sich leicht selbst entwickeln.

Noch eine Betrachtung, die auf beide Aufgaben gleich anwendbar ist, die ich aber der Kürze wegen nur in Bezug auf die letztere anstellen will, enthält \Go{or-1.2-s259}{§. 259}.

\SecKey{1.2-s259}§. 259. Sei \(ABC\) (vergl. \Go{or-fig-MB3_380.68}{Fig. 68}) das vorhin betrachtete, von den Linien \(a\), \(b\), \(c\) gebildete Dreieck mit den unbeweglichen Puncten \(F\), \(G\), \(H\) in \(a\), \(b\), \(c\). Diese Puncte sollen nicht in einer Geraden liegen, und daher das Dreieck, welches man sich horizontal denke, unbeweglich sein. Sind nun \(p\), \(q\), \(r\) die an den Puncten \(P\), \(Q\), \(R\) der \(a\), \(b\), \(c\) angebrachten Kräfte; \(t\), \(u\), \(v\) die dadurch in \(A\), \(B\), \(C\) erzeugten Pressungen von \(b\), \(c\), \(a\) auf \(c\), \(a\), \(b\), und setzt man noch
\[\begin{array}{lll} \frac{FB}{FC}=f, & \frac{GC}{GA}=g, & \frac{HA}{HB}=h, \\[7pt] \frac{FP}{FC}=f', & \frac{GQ}{GA}=g', & \frac{HR}{HB}=h', \end{array}\]
so hat man, wie in \Go{or-1.2-s257}{§. 257}, die Gleichungen:
\[f'p-v+fu=0, \quad g'q-t+gv=0, \quad h'r-u+ht=0.\]
Hieraus folgt:
\[g'q-t+g(f'p+f(h'r+ht))=0,\]
d. i.
\[\left.\begin{aligned} gf'p+g'q+fgh'r&=(1-m)t, \\ \text{wo } m=fgh\text{, und ebenso}& \\ hg'q+h'r+ghf'p&=(1-m)u, \\ fh'r+f'p+hfg'q&=(1-m)v. \end{aligned}\right\} \tag{M}\]

\Figs{\OneFig{MB3_380.68}{68}}
Wir wollen uns nun über die Art und Weise, wie sich nach diesen Formeln die von den Kräften \(p\), \(q\), \(r\) entstehenden Pressungen \NFolio{MB3}{381}\(t\), \(u\), \(v\) in \(A\), \(B\), \(C\) vertheilen, näher zu belehren suchen. Um unsere Aufmerksamkeit auf einen bestimmten Fall zu richten, wollen wir annehmen, dass, wie in der Figur, die Puncte \(F\), \(G\), \(H\) ausserhalb \(B\) und \(C\), \(C\) und \(A\), \(A\) und \(B\) auf der Seite von \(B\), \(C\), \(A\) liegen. Alsdann sind \(f\), \(g\), \(h\), folglich auch \(m\), zwischen \(0\) und \(1\) enthalten, und daher \(f\), \(g\), \(h\) und \(1-m\) positiv. Wir wollen ferner die Puncte \(P\), \(Q\), \(R\) mit \(B\) und \(C\), \(C\) und \(A\), \(A\) und \(B\) auf einerlei Seite von \(F\), \(G\), \(H\) liegend annehmen, so dass \(f'\), \(g'\), \(h'\) positiv werden. Endlich wollen wir noch die Kräfte \(p\), \(q\), \(r\) mit einerlei Zeichen behaftet, sie selbst also nach einerlei Seite gerichtet, etwa von oben nach unten, annehmen. Zufolge der Gleichungen (M) werden dann auch die Pressungen \(t\), \(u\), \(v\) nach unten gerichtet sein.

In \Go{or-fig-MB3_380.68}{Fig. 68} sind für diesen Fall die Linien \(a\), \(b\), \(c\) als Stäbe gezeichnet worden, die in \(A\), \(B\), \(C\) dergestalt über einander weggehen, dass sie daselbst, bei den nach unten gerichteten Pressungen \(t\), \(u\), \(v\), gegen einander drücken, nicht von einander sich zu trennen streben, und wir somit nicht nöthig haben, sie unzertrennlich mit einander verbunden anzunehmen (\Go{or-1.2-s189}{§. 189}).

Sei nun zuerst \(p=0\), \(r=0\), \(g'=1\), und wirke daher nur auf den Stab \(b\) im Puncte \(A\) eine Kraft gleich \(q\). Hiermit werden die Gleichungen (M):
\[q=(1-m)t, \quad hq=(1-m)u, \quad hfq=(1-m)v,\]
also \(t>q\). Diese Verschiedenheit der Pressung \(t\) von der Kraft \(q\) scheint einen Widerspruch zu enthalten. Denn man sollte meinen, dass, wenn an dem Puncte \(A\) des Stabes \(b\), und sonst nirgend wo anders am Systeme, eine Kraft \(q\) wirkt, die dadurch bei \(A\) von \(b\) auf \(c\) hervorgebrachte Pressung, sowie die von \(c\) auf \(b\) rückwärts ausgeübte Pressung, eben so gross als \(q\) selbst sein müssten. Dieser Schluss wäre nun allerdings richtig, sobald die Stäbe \(b\) und \(c\) bloss in \(A\) mit einander verbunden wären. Allein sie sind es noch durch den Stab \(a\), welcher \(b\) und \(c\) in \(C\) und \(B\) berührt, und hierdurch geschieht es, dass die in \(A\) von \(b\) auf \(c\) zunächst erzeugte und daher gleich \(q\) zu setzende Pressung \(t'\) in \(B\) eine Pressung \(u'\) von \(c\) auf \(a\), diese in \(C\) eine Pressung \(v'\) von \(a\) auf \(b\), diese in \(A\) eine neue Pressung \(t''\) von \(b\) auf \(c\) hervorbringt, und so fort im Kreise herum ohne Ende. Die wirklichen Pressungen \(t\), \(u\), \(v\) in \(A\), \(B\), \(C\) werden alsdann die Summen jener partiellen Pressungen in denselben Puncten sein.

Die Richtigkeit dieser Vorstellung bewährt sich durch die Uebereinstimmung der hiernach sich ergebenden Totalwerthe für \(t\), \(u\), \(v\) mit den vorhin gefundenen. In der That hat man
\NFolio{MB3}{382}\[\begin{gathered} \begin{array}{lll} u'=ht', & v'=fu', & t''=gv', \\ u''=ht'', & v''=fu'', & t'''=gv'', \\ u'''=ht''', & v'''=fu''', & t''''=gv''', \end{array} \\ \text{u. s. w.} \end{gathered}\]
folglich
\[\begin{gathered} t''=fght'=mt', \quad t'''=mt''=m^{2}t', \quad t''''=m^{3}t', \quad \text{etc.} \\ \begin{aligned} t&=t'+t''+t'''+\ldots=t'(1+m+m^{2}+\ldots)=\frac{t'}{1-m}, \\ u&=u'+u''+u'''+\ldots=h(t'+t''+t'''+\ldots)=ht, \\ v&=v'+v''+v'''+\ldots=f(u'+u'\Sic{77}+u'''+\ldots)=fht, \end{aligned} \end{gathered}\]
und wenn wir nach dem vorhin Bemerkten noch \(t'=q\) setzen:
\[t=\frac{q}{1-m}, \quad u=\frac{hq}{1-m}, \quad v=\frac{fhq}{1-m},\]
welches die bereits oben erhaltenen Werthe der Pressungen sind.

Lassen wir z. B. \(A\), \(B\), \(C\) die Mittelpuncte von \(HB\), \(FC\), \(GA\) sein und drücken auf \(b\) in \(A\) mit einer Kraft gleich \(1\), so ist auch der Druck von \(b\) auf \(c\) zunächst gleich \(1\), der dadurch erzeugte Druck von \(c\) auf \(a\) gleich \(\frac{1}{2}\); von \(a\) auf \(b\) gleich \(\frac{1}{4}\); der somit entstehende neue Druck von \(b\) auf \(c\) gleich \(\frac{1}{8}\); von \(c\) auf \(a\) gleich \(\frac{1}{16}\), u. s. w.; also der vollständige Druck von \(b\) auf \(c\) gleich \(1+\frac{1}{8}+\frac{1}{64}+\ldots=\frac{8}{7}\), mithin um \(\frac{1}{7}\) grösser, als der unmittelbare Druck auf \(a\Sic{78}\); der vollständige Druck von \(c\) auf \(a\) halb so gross, als der vorhergehende, folglich gleich \(\frac{4}{7}\), und der von \(a\) auf \(b\) abermals die Hälfte des von \(c\) auf \(a\), also gleich \(\frac{2}{7}\).

Ist die Kraft \(q\) nicht in \(A\) selbst, sondern in irgend einem anderen Puncte \(Q\) des Stabes \(b\) angebracht, so ist sie gleichwirkend mit einer Kraft \(\frac{GQ}{GA}q=g'q\), deren Angriffspunct \(A\) ist, und die Pressungen sind alsdann die vorigen \(\frac{q}{1-m}\), etc., nachdem sie vorher noch mit \(g'\) multiplicirt worden. Auf ähnliche Art ergeben sich die Pressungen in \(A\), \(B\), \(C\), wenn auf einen Punct \(P\) des Stabes \(a\) eine Kraft \(p\), oder auf einen Punct \(R\) des Stabes \(c\) eine Kraft \(r\) wirkt. Wenn folglich auf alle drei Stäbe zugleich Kräfte wirken, so hat man nur für jeden der Puncte \(A\), \(B\), \(C\) die von jeder Kraft besonders herrührenden Pressungen zu addiren, um die daselbst stattfindende Totalpressung zu erhalten, und man kommt somit zu den Gleichungen (M) zurück.

Wie sich ähnliche Betrachtungen bei Vierecken, Fünfecken, etc. anstellen lassen, sieht Jeder von selbst.

\SecKey{1.2-s260}\NFolio{MB3}{383}§. 260. \Sp{Aufgabe}. \emph{Drei Gerade \(a\), \(b\), \(c\) von unbestimmter Länge sind in einer Ebene an drei unbeweglichen Puncten \(F\), \(G\), \(H\) (vergl. Fig.} 62 \emph{auf p.} 346) \emph{verschiebbar, ihre gegenseitigen Durchschnitte \(A\), \(B\), \(C\) aber können nur in den Seiten \(l\), \(m\), \(n\) des unbeweglichen Dreiecks \(LMN\) sich bewegen. Die Bedingung zu finden, unter welcher dieses im Allgemeinen unbewegliche System} (\Go{or-1.2-s248}{§. 248}) \emph{eine unendlich kleine Beweglichkeit erlangt.}

\Sp{Auflösung}. Die gesuchte Bedingung ist offenbar einerlei mit derjenigen, unter welcher die Seiten des Dreiecks \(ABC\) sich um die Puncte \(F\), \(G\), \(H\) drehen, und die Ecken desselben in Curven fortgehen, deren Tangenten \(l\), \(m\), \(n\) sind. Letztere Bedingung aber, und folglich auch die erstere, besteht nach \Go{or-1.2-s232}{§. 232} C) in der Erfüllung der Gleichung:
\[\frac{BF}{FC}\cdot\frac{CG}{GA}\cdot\frac{AH}{HB}=\frac{MA}{AN}\cdot\frac{NB}{BL}\cdot\frac{LC}{CM}.\]

\SecKey{1.2-s261}§. 261. \Sp{Aufgabe}. \emph{Man hat ein in einer Ebene bewegliches Viereck \(ABCD\)} (vergl. \Go{or-fig-MB3_383.69}{Fig. 69}) \emph{mit constanten Seitenlängen und veränderlichen Winkeln. Zwei Puncte \(F\) und \(H\) in zwei einander gegenüberliegenden Seiten \(AB\) und \(CD\) sind unbeweglich, und damit das Viereck selbst im Allgemeinen unbeweglich} (\Go{or-1.2-s247}{§. 247}, \emph{Zus.}). \emph{Die Lage der Puncte \(F\) und \(H\) so zu bestimmen, dass dem Vierecke noch eine unendlich kleine Beweglichkeit übrig bleibt.}

\Sp{Auflösung}. Man lasse auf beliebige Puncte der Seite \(AB\) Kräfte wirken, deren Moment in Bezug auf \(F\) gleich \(p_1\) sei; desgleichen bringe man irgendwo an \(CD\) Kräfte an, deren Moment in Bezug auf \(H\), \(r_1\) heisse. Die Pressungen, welche deshalb die Seite \(DA\) in \(D\) und \(A\) auf die Seiten \(CD\) und \(AB\) ausübt, und welche in der Richtung von \(DA\) einander gleich und entgegengesetzt sind, nenne man \(t\) und \(-t\); die Pressungen von \(BC\) auf die Enden \(B\) und \(C\) von \(AB\) und \(CD\) seien ebenso gleich \(v\) und \(-v\). Alsdann hat man für das Gleichgewicht
\[\begin{aligned} \text{der Seite }AB:p_1-FA.t.\sin A+FB.v.\sin B&=0, \\ \text{der Seite }CD:r_1-HC.v.\sin C+HD.t.\sin D&=0. \end{aligned}\]

\Figs{\OneFig{MB3_383.69}{69}}
Aus diesen zwei Gleichungen, durch welche das Gleichgewicht des ganzen Systems ausgedrückt ist, eliminire man die eine der \NFolio{MB3}{384}beiden Pressungen \(t\) und \(v\), und setze den Coëfficienten der anderen gleich Null, oder setze \(p_1\) und \(r_1\) Null und eliminire hierauf das Verhältniss \(t:v\), so kommt:
\[FA.HC.\sin A.\sin C=FB.HD.\sin B.\sin D,\]
als die gesuchte Bedingung der Beweglichkeit.

\SecKey{1.2-s262}§. 262. \Sp{Zusätze}. \emph{a}) Die gefundene Bedingung lässt sich noch ungleich einfacher darstellen. Wird nämlich \(FH\) von \(DA\) in \(K\) und von \(BC\) in \(L\) geschnitten, so ist
\[\begin{array}{ll} FA.\sin A=FK.\sin K, & FB.\sin B=FL.\sin L, \\ HC.\sin C=HL.\sin L, & HD.\sin D=HK.\sin K. \end{array}\]
Hiermit wird die Bedingungsgleichung:
\[FK.HL=FL.HK,\]
mithin
\[FK:HK=FL:HL;\]
die Puncte \(K\) und \(L\) müssen folglich identisch sein, d. h. die zwei Seiten \(DA\), \(BC\) und die Gerade \(FH\) durch die zwei unbeweglichen Puncte müssen sich in einem Puncte \(K\) schneiden.

\emph{b}) Dass nur unter dieser Bedingung das Viereck um ein unendlich Weniges beweglich wird, kann auch aus dem im \Go{or-1.2-s228}{§. 228}, \emph{b} bewiesenen Satze gefolgert werden, wonach, wenn \(C\) und \(D\) statt \(F\) und \(H\) unbeweglich angenommen werden, bei einer unendlich kleinen Verrückung des Vierecks jeder Punct \(F\) der Seite \(AB\) ein Linienelement beschreibt, welches auf der von \(F\) nach dem Durchschnitte \(K\) der beiden anderen Seiten geführten Geraden normal ist. Denn soll das Viereck um \(F\) und \(H\) bewegt werden können, so muss es auch, wenn \(F\) frei gelassen wird, um \(C\) und \(D\), als unbewegliche Puncte, so beweglich sein, dass die Länge von \(HF\) unverändert bleibt, dass folglich \(F\) ein auf \(HF\) normales Element beschreibt; und da dieses Element zufolge des angeführten Satzes auch auf \(FK\) normal ist, so müssen \(H\), \(F\) und \(K\) in einer Geraden liegen.

\emph{c}) Das Viereck \(ABCD\) mit den zwei Puncten \(F\), \(H\) in den Seiten \(AB\), \(CD\) ist vollkommen bestimmt und kann construirt werden, wenn die Längen der sieben Linien \(AB\), \(BC\), \(CD\), \(DA\), \(AF\), \(DH\), \(FH\) gegeben sind. Lässt man nur sechs dieser Längen gegeben sein und construirt mit ihnen das Viereck so, dass sich \(DA\), \(BC\), \(FH\) in einem Puncte schneiden, so hat dabei die siebente unbestimmt gelassene Länge ihren grössten oder kleinsten Werth (\Go{or-1.2-s252}{§. 252}). Dies führt uns zu folgenden zwei Sätzen:

1) \emph{Bei einem Vierecke \(FBCH\) mit constanten Seitenlängen und veränderlichen Winkeln ist der gegenseitige Abstand \(AD\) zweier gegebenen \NFolio{MB3}{385}Puncte \(A\) und \(D\) in zwei gegenüberliegenden Seiten \(FB\) und \(CH\) ein Maximum oder Minimum, wenn die Gerade \(AD\) den Durchschnitt \(K\) des anderen Paares gegenüberliegender Seiten \(BC\) und \(HF\) trifft.}

2) \emph{Hat man ein Viereck \(FBCH\) mit constanten Seitenlängen und veränderlichen Winkeln, und bewegt sich bei Veränderung der Winkel ein Punct \(D\) in der Seite \(CH\) so, dass sein Abstand \(AD\) von einem bestimmten Puncte \(A\) in der gegenüberliegenden Seite \(FB\) unveränderlich bleibt, so ist \(HD\), sowie auch \(CD\), ein Maximum oder Minimum, wenn \(AD\), \(BC\) und \(HF\) sich in einem Puncte begegnen.}

\SecKey{1.2-s263}§. 263. Bei dem um \(F\) und \(H\) beweglichen Vierecke \(ABCD\) wollen wir jetzt noch die Bedingung des Gleichgewichtes untersuchen.

1) Wirken auf \(AB\) und \(CD\) Kräfte, und sind ihre Momente rücksichtlich der Puncte \(F\) und \(H\) gleich \(p_1\) und \(r_1\), so ist nach \Go{or-1.2-s261}{§. 261} bei stattfindender Beweglichkeit zum Gleichgewichte nöthig, dass
\[p_1.HD.\sin D+r_1.FA.\sin A=0,\]
oder kürzer, dass
\[p_1.HK+r_1.FK=0.\]

Es folgt hieraus zunächst, dass, wenn von den zwei Momenten \(p_1\) und \(r_1\) das eine Null ist, auch das andere Null sein muss. Wirkt daher auf die eine der beiden Linien \(AB\) und \(CD\), etwa auf \(CD\), gar keine Kraft, so muss das Moment der an \(AB\) angebrachten Kräfte in Bezug auf den unbeweglichen Punct \(F\) von \(AB\) Null sein. Dasselbe erhellt auch schon daraus, dass die unendlich kleine Bewegung von \(AB\) um \(F\) durch den übrigen Theil des Systems nicht gehindert wird, und dass folglich, wenn bloss auf \(AB\) Kräfte wirken, diese unter denselben Bedingungen im Gleichgewichte sind, als wenn die übrigen Seiten des Vierecks gar nicht vorhanden wären.

Umgekehrt lässt sich mittelst dieser einfachen Bemerkung sehr leicht die Bedingung für die Beweglichkeit des Vierecks herleiten. Denn ist es beweglich, und bringt man an \(AB\) in \(A\) und \(B\) nach den Richtungen \(AD\) und \(BC\) zwei Kräfte \(p\) und \(p'\) an, welche im Gleichgewichte sind, so müssen sie sich wie die von \(F\) auf \(BC\) und \(AD\) gefällten Perpendikel, also wie \(FB.\sin B\) zu \(FA.\sin A\) verhalten. Die Kräfte \(p\) und \(p'\) werden aber noch im Gleichgewichte sein, wenn man sie nach denselben Richtungen \(AD\) und \(BC\) in \(D\) und \(C\) anbringt. Da sie nun alsdann aus demselben Grunde, wie vorhin, in dem Verhältnisse von \(HC.\sin C\) zu \(HD.\sin D\) stehen müssen, so muss sich verhalten
\NFolio{MB3}{386}\[FB.\sin B:FA\sin.A\Sic{79}=HC.\sin C:HD.\sin D,\]
welches die zu Ende des \Go{or-1.2-s261}{§. 261} gefundene Gleichung gibt.

2) Ist an einer der beiden Seiten \(DA\) und \(BC\) des Vierecks, z. B. an \(BC\), in einem beliebigen Puncte \(Q\) nach der Richtung \(QT\) eine Kraft \(q\) angebracht, so zerlege man dieselbe, um ihre Wirkung zu schätzen, in zwei andere \(q'\) und \(q''\) nach den Richtungen \(BC\) und \(QO\), wo \(O\) der Durchschnitt von \(AB\) mit \(CD\) ist. Die Kraft \(q''\) nach der Richtung \(QO\) lässt sich ferner in zwei andere auf \(B\) und \(C\) nach \(BO\) und \(CO\) wirkende zerlegen, und ist daher von gar keiner Wirkung, weil in \(BO\) und \(CO\) die unbeweglichen Puncte \(F\) und \(H\) liegen. Die nach \(QT\) gerichtete Kraft \(q\) ist folglich gleichwirkend mit der nach \(BC\) gerichteten Kraft \(q'=q\frac{\sin TQO}{\sin CQO}\).

3) In dem besonderen Falle, wenn \(AB\) und \(CD\) parallel sind, wird es auch \(QO\) mit \(AB\), und daher \(q'=q.\sin(AB^{\wedge}q):\sin B\). Alsdann ist folglich die Intensität von \(q'\) bloss von der Intensität von \(q\) und von dem Winkel \(AB^{\wedge}q\) abhängig, d. h. die Wirkung einer an \(BC\) im Puncte \(Q\) angebrachten Kraft \(q\) bleibt ungeändert, wenn die Kraft parallel mit ihrer Richtung an irgend einen anderen Punct von \(BC\) verlegt wird.

Dasselbe folgt auch unmittelbar aus der Theorie der Kräftepaare. Denn wirken auf zwei Puncte der Seite \(BC\), oder überhaupt auf zwei Puncte in der Ebene des Vierecks, die mit dieser Seite in fester Verbindung stehen, zwei Kräfte \(q\) und \(q_1\), welche ein Paar ausmachen, so kann man statt desselben ein zweites Paar setzen, dessen Moment dem des ersten gleich ist, und dessen Kräfte, in \(B\) und \(C\) angebracht, in die Parallelen \(AB\) und \(CD\) fallen. Letzteres Paar aber ist von keiner Wirkung, weil \(AB\) und \(CD\) die unbeweglichen Puncte \(F\) und \(H\) enthalten. Mithin kann auch das erstere Paar keine Bewegung hervorbringen, und es ist folglich \(q\) mit \(-q_1\) gleichwirkend.

Ebenso wird bewiesen, dass zwei parallele Kräfte, deren Angriffspuncte mit \(AD\) fest verbunden sind, einander gleiche Wirkungen haben. --- Zum Gleichgewichte zwischen Kräften, deren Angriffspuncte zum Theil mit \(BC\) und zum Theil mit \(AD\) fest verbunden sind, wird daher nur erfordert, dass, nachdem man sie parallel mit ihren Richtungen, die einen an \(B\), die anderen an \(A\), verlegt hat, ihrer aller Moment in Bezug auf \(F\) Null ist.

4) Wenn nicht allein \(AB\) mit \(CD\), sondern auch \(BC\) mit \(DA\) parallel ist, so geht das Viereck in ein Parallelogramm über, und wird beweglich, wenn die Linie durch die unbeweglichen Puncte gleichfalls mit \(BC\) und \(DA\) parallel ist. Diese Beweglichkeit ist \NFolio{MB3}{387}aber nicht mehr unendlich klein, sondern endlich, weil nach einer unendlich kleinen Drehung um \(F\) und \(H\) die Vierecke \(AC\), \(AH\) und \(FC\) noch Parallelogramme sind, und daher die Bedingung der Beweglichkeit durch die Drehung nicht verloren geht.

Zwei auf \(A\) und \(B\) nach \(AD\) und \(BC\) wirkende Kräfte, also auch zwei Kräfte, die parallel mit jenen auf zwei fest mit \(AD\) und \(BC\) verbundene Puncte wirken, sind hierbei im Gleichgewichte, wenn sie sich wie \(BF\) zu \(FA\) verhalten. Bringt man daher \(FH\) und damit auch die Seiten \(DA\) und \(BC\) in verticale Lage, befestigt an diese Seiten irgendwo, in \(S\) und \(Q\), zwei horizontale Arme und hängt an dieselben zwei resp. mit \(BF\) und \(FA\) proportionale Gewichte, so halten sich letztere das Gleichgewicht und können ohne Störung desselben an den Armen hin und her geschoben werden (vgl. \Go{or-fig-MB3_387.70}{Fig. 70}). Man nennt diese Einrichtung die \Sp{Roberval'sche Wage}, nach ihrem Erfinder \Sp{Roberval}, einem französischen Mathematiker des 17. Jahrhunderts. Da an ihr zwei Gewichte, wenn sie einmal im Gleichgewichte sind, in jeden beliebigen Entfernungen von den unbeweglichen Puncten darin verharren, während bei der gewöhnlichen Wage Gleichgewicht nur dann stattfindet, wenn sich die Gewichte umgekehrt, wie ihre Entfernungen vom Drehungspuncte verhalten, so hat man diese Maschine als ein \Sp{statisches Paradoxon} aufgestellt.

\Figs{\OneFig{MB3_387.70}{70}}
Am einfachsten lässt sich das Gesetz des Gleichgewichts an derselben mit Hülfe des Princips der virtuellen Geschwindigkeiten erklären. Denn jeder mit der Seite \(AD\) oder \(BC\) fest verbundene Punct beschreibt bei der Drehung des Parallelogramms \(AC\) um \(F\) und \(H\) einen Weg, der dem Wege von resp. \(A\) oder \(B\) gleich und parallel ist. Wird daher für zwei an \(A\) und \(B\) angebrachte Kräfte die Gleichung der virtuellen Geschwindigkeiten erfüllt, so geschieht ihr auch Genüge, wenn man die Kräfte parallel mit ihren anfänglichen Richtungen an beliebige andere Puncte verlegt, die gegen \(AD\) und \(BC\) eine unveränderliche Lage haben.

\SecKey{1.2-s264}§. 264. \Sp{Aufgabe}. \emph{Die Bedingung für die unendlich kleine Beweglichkeit eines ebenen Sechsecks mit constanten Seitenlängen und veränderlichen Winkeln zu finden, bei welchem eine Seite um die andere einen unbeweglichen Punct enthält.}

\NFolio{MB3}{388}\Sp{Auflösung}. Sei \(ABCDEF\) (vergl. \Go{or-fig-MB3_388.71}{Fig. 71}) das Sechseck. Die Puncte \(G\), \(H\), \(I\) der Seiten \(AB\), \(CD\), \(EF\) seien unbeweglich, und damit das Sechseck selbst im Allgemeinen unbeweglich (\Go{or-1.2-s247}{§. 247}, Zus.). An willkürlichen anderen Puncten derselben drei Seiten bringe man Kräfte in der Ebene an. Die Momente derselben in Bezug auf \(G\), \(H\), \(I\) seien \(p_1\), \(q_1\), \(r_1\); nämlich \(p_1\) das Moment der auf \(AB\) wirkenden Kräfte in Bezug auf \(G\), u. s. w. Die Pressungen, welche die Zwischenseiten \(BC\), \(DE\), \(FA\) in ihren Endpuncten auf jene ersteren Seiten ausüben, seien \(t\), \(u\), \(v\) in \(B\), \(D\), \(F\), und daher \(-t\), \(-u\), \(-v\) in \(C\), \(E\), \(A\). Die Gleichungen für das Gleichgewicht der Seiten \(AB\), \(CD\), \(EF\) sind alsdann
\[\begin{aligned} p_1-v.GA.\sin A+t.GB.\sin B&=0, \\ q_1-t.HC.\sin C+u.HD.\sin D&=0, \\ r_1-u.IE.\sin E+v.IF.\sin F&=0; \end{aligned}\]
und hieraus ergibt sich sogleich die gesuchte Bedingung der Beweglichkeit, wenn man \(p_1\), \(q_1\), \(r_1\) Null setzt und sodann die zwei Verhältnisse zwischen \(t\), \(u\), \(v\) eliminirt, nämlich:
\[\frac{GA}{GB}\cdot\frac{HC}{HD}\cdot\frac{IE}{IF}=\frac{\sin B}{\sin A}\cdot\frac{\sin D}{\sin C}\cdot\frac{\sin F}{\sin E}.\]

\Figs{\OneFig{MB3_388.71}{71}}
\SecKey{1.2-s265}§. 265. \Sp{Zusätze}. \emph{a}) Nimmt man die Seite \(FA\) hinweg, so wird die Fignr\Sic{80} vollkommen beweglich, und die erhaltene Gleichung ist nunmehr die Bedingung, unter welcher der gegenseitige Abstand der Puncte \(F\) und \(A\) am grössten oder kleinsten wird. Fügt man die Linie \(FA\) von constanter Länge wieder hinzu, lässt aber ihren Endpunct \(A\) nicht mehr mit der Linie \(BG\) in \(A\) fest verbunden, sondern darin beweglich sein, so erhält die Figur gleichfalls Beweglichkeit, und die Linie \(AG\), sowie \(AB\), wird unter derselben Bedingungsgleichung ein \Sp{Maximum} oder \Sp{Minimum}.

\emph{b}) Sind \(K\), \(L\), \(M\) die gegenseitigen Durchschnitte von \(AB\), \(CD\), \(EF\), so ist:
\[\frac{\sin F}{\sin A}=\frac{AK}{FK}, \quad \frac{\sin B}{\sin C}=\frac{CL}{BL}, \quad \frac{\sin D}{\sin E}=\frac{EM}{DM},\] \NFolio{MB3}{389}und man kann damit die Bedingungsgleichung auf folgende Weise darstellen:
\[\frac{KA}{AG}\cdot\frac{GB}{BL}\cdot\frac{LC}{CH}\cdot\frac{HD}{DM}\cdot\frac{ME}{EI}\cdot\frac{IF}{FK}=1.\]

Bestimmt man daher in \(AB\), \(CD\), \(EF\) drei Puncte \(G_1\), \(H_1\), \(I_1\), von denen \(G_1\) mit \(K\), \(A\), \(G\), \(B\), \(L\); \(H_1\) mit \(L\), \(C\), \(H\), \(D\), \(M\); \(I_1\) mit \(M\), \(E\), \(I\), \(F\), \(K\) eine sogenannte geometrische Involution bildet, d. h. welche so liegen, dass
\[\begin{gathered} \frac{KA}{AG}\cdot\frac{GB}{BL}\cdot\frac{LG_1}{G_1K}=-1, \quad \frac{LC}{CH}\cdot\frac{HD}{DM}\cdot\frac{MH_1}{H_1L}=-1, \\ \frac{ME}{EI}\cdot\frac{IF}{FK}\cdot\frac{KI_1}{I_1M}=-1, \end{gathered}\]
so zieht sich die Bedingungsgleichung zusammen in:
\[\frac{KG_1}{G_1L}\cdot\frac{LH_1}{H_1M}\cdot\frac{MI_1}{I_1K}=-1,\]
und gibt somit zu erkennen, dass \(G_1\), \(H_1\), \(I_1\) in einer Geraden liegen müssen\Fn{Die drei Puncte \(G_1\), \(H_1\), \(I_1\) können durch folgende Construction gefunden werden. Seien \(N\) und \(O\) die Durchschnitte von \(BC\) mit \(FA\) und \(FG\), und \(P\) der Durchschnitt von \(EF\) mit \(LO\), so ergibt sich \(G_1\) als der Durchschnitt von \(AB\) mit \(NP\). Denn die Seiten des Dreiecks \(OPF\) schneiden \(AB\) in \(K\), \(G\), \(L\), und die drei Geraden von \(N\) nach den drei Ecken \(O\), \(P\), \(F\) desselben treffen \(AB\) in \(B\), \(G_1\), \(A\) (Baryc. Calcul, \GoV{I}{or-1.3-s291}{§. 291}, p. 380 des ersten Bandes der vorliegenden Ausgabe). Aehnlicher Weise lassen sich auch \(H_1\) und \(I_1\) finden. \NPar Umgekehrt kann man, wenn \(G_1\) gegeben ist, den Punct \(G\) durch Ziehung der Geraden \(G_1NP\), \(POL\) und \(OGF\) bestimmen. Sind daher von den drei unbeweglichen Puncten \(G\), \(H\), \(I\) irgend zwei, etwa \(H\) und \(I\), gegeben, und soll der dritte so bestimmt werden, dass das Sechseck beweglich wird, so bestimme man mit \(H\) und \(I\) die Puncte \(H_1\) und \(I_1\), verbinde letztere durch eine Gerade, welche \(AB\) in \(G_1\) schneide, und suche mit \(G_1\) den Punct \(G\).}.

\SecKey{1.2-s266}§. 266. \Sp{Aufgabe}. \(ABCD\) (vergl. \Go{or-fig-MB3_389.72_a}{Fig. 72}, \emph{a}) \emph{ist ein in einer Ebene bewegliches Viereck mit constanten Seitenlängen und veränderlichen Winkeln. \(F\), \(G\), \(H\), \(I\) sind vier unbewegliche Puncte in der Ebene, denen resp. die Seiten \(AB\), \(BC\), \(CD\), \(DA\) zu begegnen genöthigt sind, so dass jede Seite um den ihr zugehörigen Punct sowohl gedreht, als an ihm verschoben werden kann. Hiermit ist das Viereck selbst im Allgemeinen unbeweglich} (\Go{or-1.2-s249}{§. 249}). \emph{Die Bedingung zu finden, unter welcher es einer unendlich kleinen Bewegung fähig wird.}

\Figs{\OneFig{MB3_389.72_a}{72, a}}
\Sp{Auflösung}. Heissen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) die Winkel, welche die Seiten \NFolio{MB3}{390}\(AB\), \(BC\), \(CD\), \(DA\) nach den damit zugleich ausgedrückten Richtungen mit einer willkürlich in der Ebene gezogenen festen Axe machen. Auf die vier Ecken \(A\), \(B\), \(C\), \(D\) lasse man in der Ebene resp. die Kräfte \(p\), \(q\), \(r\), \(s\) wirken. Hierdurch erleiden die Seiten \(AB\), \(BC\), \(CD\), \(DA\) in \(F\), \(G\), \(H\), \(I\) von den daselbst befindlichen unbeweglichen Puncten Pressungen, welche auf den Seiten selbst normal sind und daher mit der festen Axe die Winkel \(90^{\circ}+\alpha\), \(90^{\circ}+\beta\), \(90^{\circ}-\gamma\), \(90^{\circ}-\delta\)\Sic{81} machen. Man bezeichne diese Pressungen resp. mit \(2t\), \(2u\), \(2v\), \(2w\), so dass die Pressung \(2t\) positiv zu nehmen ist, wenn ihre Richtung in der That durch \(90^{\circ}+\alpha\) bestimmt wird, negativ, wenn sie die entgegengesetzte ist, u. s. w.

Das Gleichgewicht dauert nun fort, wenn wir die unbeweglichen Puncte \(F\), \(G\), \(\ldots\) weglassen und dafür den Pressungen \(2t\), \(2u\), \(\ldots\) gleiche Kräfte nach den Richtungen \(90^{\circ}+\alpha\), \(90^{\circ}+\beta\), \(\ldots\) an denselben Stellen \(F\), \(G\), \(\ldots\) der Seiten anbringen; es dauert noch fort, wenn wir jede dieser Kräfte in zwei mit ihr parallele zerlegen, welche auf die Endpuncte der jedesmaligen Seite wirken. Wir zerlegen daher \(2t\) in die zwei damit parallelen Kräfte an \(A\) und \(B\):
\[\frac{FB}{AB}\cdot 2t=(1+a)t \text{ und } \frac{AF}{AB}\cdot 2t=(1-a)t,\]
wenn
\[\frac{FB}{AB}=\frac{1}{2}(1+a), \text{ folglich } \frac{AF}{AB}=\frac{1}{2}(1-a)\]
gesetzt wird, und wo daher
\[\frac{FB-AF}{BA}\Sic{82}=a\]
ist. Setzen wir ebenso
\[\frac{GC-BG}{BC}=b, \quad \frac{HD-CH}{CD}=c, \quad \frac{IA-DI}{DA}=d,\]
so ist die Kraft \(2u\) gleichwirkend mit den zwei ihr parallelen Kräften \((1+b)u\) und \((1-b)u\) an \(B\) und \(C\), u. s. w.

Hiernach haben wir es jetzt mit einem Vierecke zu thun, dessen Ecken allein der Wirkung von Kräften ausgesetzt sind; nämlich auf \(A\) wirken die Kräfte \(p\), \((1-d)w\), \((1+a)t\); auf \(B\) die Kräfte \(q\), \((1-a)t\), \((1+b)u\); u. s. w., und es sind nunmehr die Gleichungen für das Gleichgewicht dieses Systems zu entwickeln. Da wir aber nur die Bedingung der unendlich kleinen Beweglichkeit suchen wollen, so können wir in diesen Gleichungen die ursprünglichen Kräfte \(p\), \(q\), \(r\), \(s\) auch weglassen und somit auf \(A\) bloss die Kräfte \((1-d)w\) und \((1+a)t\) nach den Richtungen \(90^{\circ}+\delta\) und \(90^{\circ}+\alpha\); an \(B\) bloss die Kräfte \((1-a)t\) und \((1+b)u\) nach den Richtungen \(90^{\circ}+\alpha\) und \(90^{\circ}+\beta\); u. s. w. wirkend annehmen. Die Elimination \NFolio{MB3}{391}von \(t\), \(u\), \(v\), \(w\) aus den Gleichungen für das Gleichgewicht dieser Kräfte wird uns hierauf zu der gesuchten Bedingung hinführen. Die Gleichungen selbst sind nach \Go{or-1.2-s220}{§. 220} zu Ende:
\[\begin{gathered} \left((1-d)w\sin(90^{\circ}+\delta-\delta)+(1+a)t\sin(90^{\circ}+\alpha-\delta)\right)\sin(\beta-\alpha) \\ = \\ \left((1-a)t\sin(90^{\circ}+\alpha-\beta)+(1+b)u\sin(90^{\circ}+\beta-\beta)\right)\sin(\alpha-\delta), \end{gathered}\]

\Center{d. i.}
\begingroup\predisplaypenalty=10000\noindent \[\EqKey{or-eq-1841-1}\begin{gathered} t[\sin(\beta-2\alpha+\delta)+a\sin(\beta-\delta)] \\ =(1+b)u\sin(\alpha-\delta)-(1-d)w\sin(\beta-\alpha), \end{gathered} \tag{1}\]
und eben so noch drei andere Gleichungen, die sich schon aus \Go{or-eq-1841-1}{(1)} durch gehörige Vertauschung der Buchstaben ergeben, nämlich:
\[\EqKey{or-eq-1841-2}\begin{gathered} u[(\sin\gamma-2\beta+\alpha)\Sic{83}+b\sin(\gamma-\alpha)] \\ =(1+c)v\sin(\beta-\alpha)-(1-a)t\sin(\gamma-\beta), \end{gathered} \tag{2}\]
u. s. w. Statt der dritten und vierten Gleichung aber wollen wir diejenigen zwei bei weitem einfacheren Gleichungen gebrauchen, welche ausdrücken, dass die acht Kräfte \((1\pm a)t\), \((1\pm b)u\), etc., wenn sie parallel mit ihren Richtungen \(90^{\circ}+\alpha\), \(90^{\circ}+\beta\), etc. an einen und denselben Punct getragen werden, einander, --- obwohl eigentlich den Kräften \(p\), \(q\), \(r\), \(s\), --- das Gleichgewicht halten. Diese zwei Gleichungen, die aus jenen vier Gleichungen durch gehörige Verbindung derselben ebenfalls hervorgehen müssen, sind:
\[\begin{aligned} t\sin\alpha+u\sin\beta+v\sin\gamma+w\sin\delta&=0, \\ t\cos\alpha+u\cos\beta+v\cos\gamma+w\cos\delta&=0, \end{aligned}\]
wofür wir, das einemal \(w\), das anderemal \(v\) eliminirend, auch setzen können:
\[\EqKey{or-eq-1841-3}\EqKey{or-eq-1841-4}\begin{aligned} \text{(3)}\quad v\sin(\delta-\gamma)&=t\sin(\alpha-\delta)+u\sin(\beta-\delta), \\ \text{(4)}\quad w\sin(\delta-\gamma)&=t\sin(\gamma-\alpha)+u\sin(\gamma-\beta). \end{aligned}\]\par\endgroup

Es ist nun noch übrig, aus \Go{or-eq-1841-1}{(1)}, \Go{or-eq-1841-2}{(2)}, \Go{or-eq-1841-3}{(3)}, \Go{or-eq-1841-4}{(4)} die drei Verhältnisse zwischen \(t\), \(u\), \(v\), \(w\) wegzuschaffen. Die Substitution der Werthe von \(w\) und \(v\) aus \Go{or-eq-1841-4}{(4)} und \Go{or-eq-1841-3}{(3)} in \Go{or-eq-1841-1}{(1)} und \Go{or-eq-1841-2}{(2)} verwandelt letztere zwei Gleichungen in:
\[\EqKey{or-eq-1842-5}\EqKey{or-eq-1842-6}\text{(5)}\quad Tt+Uu=0, \qquad \text{(6)}\quad T't+U'u=0,\]
wo
\[\begin{gathered} T=[\sin(\beta-2\alpha+\delta)+a\sin(\beta-\delta)]\sin(\delta-\gamma) \\ +(1-d)\sin(\gamma-\alpha)\sin(\beta-\alpha), \\ U=-(1+b)\sin(\alpha-\delta)\sin(\delta-\gamma)+(1-d)\sin(\gamma-\beta)\sin(\beta-\alpha), \\ T'=-(1+c)\sin(\alpha-\delta)\sin(\beta-\alpha)+(1-a)\sin(\gamma-\beta)\sin(\delta-\gamma), \\ U'=[\sin(\gamma-2\beta+\alpha)+b\sin(\gamma-\alpha)]\sin(\delta-\gamma) \\ -(1+c)\sin(\beta-\delta)\sin(\beta-\alpha). \end{gathered}\] \NFolio{MB3}{392}Zufolge der bekannten Formel
\[\EqKey{or-eq-1842-S}\sin f\sin(g-h)+\sin g\sin(h-f)=\sin h\sin(g-f) \tag{*}\]
ist aber
\[\begin{aligned} &\sin(\gamma-\alpha)\sin(\beta-\alpha)+\sin(\beta-2\alpha+\delta)\sin(\delta-\gamma) \\ &\quad=\sin(\delta-\alpha)\sin(\beta-\alpha+\delta-\gamma), \\ &\sin(\gamma-\beta)\sin(\beta-\alpha)+\sin(\gamma-\delta)\sin(\alpha-\delta) \\ &\quad=\sin(\alpha-\delta+\gamma-\beta)\sin(\beta-\delta), \\ &\sin(\delta-\gamma)\sin(\gamma-\beta)+\sin(\delta-\alpha)\sin(\beta-\alpha) \\ &\quad=\sin(\beta-\alpha+\delta-\gamma)\sin(\gamma-\alpha), \\ &\sin(\delta-\gamma)\sin(\gamma-2\beta+\alpha)+\sin(\delta-\beta)\sin(\beta-\alpha) \\ &\quad=\sin(\beta-\alpha+\delta-\gamma)\sin(\gamma-\beta). \end{aligned}\]

Setzen wir daher zur Abkürzung:
\[\begin{aligned} &\sin(\alpha-\beta)=A, \quad \sin(\beta-\gamma)=B, \quad \sin(\gamma-\delta)=C, \quad \sin(\delta-\alpha)=D, \\ &\sin(\alpha-\gamma)=F, \quad \sin(\beta-\delta)=G, \quad \sin(\alpha-\beta+\gamma-\delta)=M, \end{aligned}\]
so wird
\[\begin{aligned} T&=-MD-aCG-dAF, \\ U&=MG-bCD-dAB, \\ T'&=MF-aBD\Sic{84}-cAD, \\ U'&=MB+bCF+cAG. \end{aligned}\]
Aus \Go{or-eq-1842-5}{(5)} und \Go{or-eq-1842-6}{(6)} folgt nun nach Elimination des Verhältnisses \(t:u\)
\[\EqKey{or-eq-1843-7}T'U-TU'=0. \tag{7}\]

Vermöge der eben aufgestellten Werthe von \(T\), \(U\), \(T'\), \(U'\) aber ergibt sich
\[\begin{gathered} T'U-TU'=(M^{2}+ab.C^{2}+cd.A^{2})(FG+BD) \\ +(ac.G^{2}+ad.B^{2}+bc.D^{2}+bd.F^{2})AC; \end{gathered}\]
und da, wie man mit Hülfe der Formel \Go{or-eq-1842-S}{(*)} leicht findet,
\[FG+BD=CA\]
ist, so reducirt sich die Gleichung \Go{or-eq-1843-7}{(7)} auf:
\[0=M^{2}+cd.A^{2}+ad.B^{2}+ab.C^{2}+bc.D^{2}+bd.F^{2}+ac.G^{2}.\]

Dividirt man noch mit \(abcd\) und setzt für \(M\), \(A\), \(B\), \(\ldots\) die damit bezeichneten Sinus, so erhält man folgende durch ihre Form in der That merkwürdige Gleichung:
\[\begin{gathered} 0=\frac{\sin(\alpha-\beta+\gamma-\delta)^{2}}{abcd}+\frac{\sin(\alpha-\beta)^{2}}{ab}+\frac{\sin(\beta-\gamma)^{2}}{bc}+\frac{\sin(\gamma-\delta)^{2}}{cd} \\ +\frac{\sin(\delta-\alpha)^{2}}{da}+\frac{\sin(\alpha-\gamma)^{2}}{ac}+\frac{\sin(\beta-\delta)^{2}}{bd}, \end{gathered}\]
als die Bedingung, unter welcher das Viereck um ein unendlich Weniges beweglich wird.

\SecKey{1.2-s267}\NFolio{MB3}{393}§. 267. \Sp{Zusätze}. \emph{a}) Ist das Viereck ein Parallelogramm, so hat man \(\gamma=180^{\circ}+\alpha\), \(\delta=180^{\circ}+\beta\), und die Gleichung wird
\[0=\frac{\sin 2(\alpha-\beta)^{2}}{abcd}+\left(\frac{1}{ab}+\frac{1}{bc}+\frac{1}{cd}+\frac{1}{da}\right)\sin(\alpha-\beta)^{2},\]
d. i.
\[0=4\cos(\alpha-\beta)^{2}+(a+c)(b+d).\]

Ist das Parallelogramm ein Rechteck, so ist noch \(\alpha-\beta=90^{\circ}\), also
\[0=(a+c)(b+d)\]
die Bedingung der Beweglichkeit, und es muss folglich entweder \(a+c=0\), oder \(b+d=0\) sein.

\emph{b}) Weil
\[a=\frac{FB-AF}{AB}=\frac{AB-2AF}{AB} \text{ und } c=\frac{2HD-CD}{CD},\]
so ist
\[a+c=\frac{2HD}{CD}-\frac{2AF}{AB}.\]
Nimmt man nun die Linien \(AB\) und \(CD\) nach den ebenso ausgedrückten Richtungen mit einerlei Zeichen, so sind beim Rechtecke (so wie beim Parallelogramm) \(AB\) und \(CD\) einander gleich, auch dem Zeichen nach. Die Gleichung für die Beweglichkeit: \(a+c=0\), wird hiernach identisch mit \(HD=AF\), und zeigt dadurch an, dass die Gerade \(FH\) mit den Seiten \(BC\) und \(DA\) parallel sein muss (vergl. \Go{or-fig-MB3_389.72_a}{Fig. 72}, \emph{b}). Dass unter dieser Bedingung das Rechteck sich um ein unendlich Weniges verrücken lässt, ist leicht einzusehen. Dreht man nämlich die Seite \(AB\) um einen unendlich kleinen Winkel um den Punct \(F\), so verschieben sich \(BC\) und \(DA\) an \(G\) und \(I\), ohne sich zu drehen, rücken also in sich selbst fort, und die Seite \(CD\) dreht sich um \(H\) um denselben Winkel und nach derselben Richtung, wie \(AB\).

\Figs{\OneFig{MB3_393.72_b}{72, b}}
Ebenso wird durch die Gleichung \(b+d=0\) der Parallelismus von \(GI\) mit \(AB\) und \(CD\) ausgedrückt. In diesem Falle besteht die Verrückung des Vierecks darin, dass sich \(BC\) und \(DA\) um \(G\) und \(I\) drehen, während sich \(AB\) und \(CD\) an \(F\) und \(G\Sic{85}\) verschieben.

\emph{c}) Sind \(F\), \(G\), \(H\), \(I\) die Mittelpuncte der Seiten \(AB\), \(BC\), \(CD\), \(DA\) so sind
\[a=0, \quad b=0, \quad c=0, \quad d=0.\]
In diesem Falle reducirt sich die allgemeine Gleichung auf
\[\sin(\alpha-\beta+\gamma-\delta)=0,\] \NFolio{MB3}{394}und gibt damit zu erkennen, dass die Summe zweier gegenüberliegender Winkel des Vierecks zwei oder vier rechten Winkeln gleich sein muss, dass also um das Viereck ein Kreis beschrieben werden können muss. Und in der That, ist \(ABCD\) ein in einem Kreise beschriebenes Viereck, und nimmt man in dem Kreise nach einerlei Seite zu die Bögen \(AA'\), \(BB'\), \(CC'\), \(DD'\) einander gleich und unendlich klein, so sind die Geraden \(AB\) und \(A'B'\), \(BC\) und \(B'C'\), etc. paarweise einander gleich und halbiren sich gegenseitig.

\ShortRule
\Head{\HeadMark{1.2-h1853}{Sechstes Kapitel. Vom Gleichgewichte an Ketten und an vollkommen biegsamen Fäden}Sechstes Kapitel.\NL Vom Gleichgewichte an Ketten und an vollkommen biegsamen Fäden.}
\SecKey{1.2-s268}§. 268. Die einfachste Art, auf welche mehrere Körper mit einander verbunden sein können, besteht darin, dass von ihnen, in einer gewissen Ordnung genommen, jeder mit dem nächstvorhergehenden und dem nächstfolgenden, keiner also mit mehr als zweien der übrigen, verbunden ist. Ein solches System, bei welchem übrigens noch vorauszusetzen ist, dass je zwei mit einander verbundene Körper noch gegenseitige Beweglichkeit haben, indem sie sonst als ein einziger Körper zu betrachten wären, nennt man eine \Sp{Kette}, die einzelnen Körper selbst die \Sp{Glieder} der Kette. Ist der letzte Körper noch mit dem ersten verbunden, so heisst die Kette \Sp{geschlossen}.

In dem Vorhergehenden sind dergleichen Systeme schon oft in Betracht gezogen worden. Denn jedes Vieleck, als ein System in gewisser Folge paarweise mit einander verbundener gerader Linien, ist eine solche Kette. Von diesen Betrachtungen werden sich die nun folgenden hauptsächlich dadurch unterscheiden, dass wir jetzt die Glieder einer Kette nach allen Dimensionen unendlich klein und in unendlicher Zahl annehmen, und somit die Kette in einen unendlich dünnen und vollkommen biegsamen \Sp{Faden} übergehen lassen.

\SecKey{1.2-s269}§. 269. \Sp{Aufgabe}. \emph{Man hat eine Reihe frei beweglicher Körper, von denen jeder mit dem nächstvorhergehenden und dem nächstfolgenden in einem Puncte verbunden ist. Die Bedingungen des Gleichgewichtes \NFolio{MB3}{395}zu finden, wenn auf den ersten Körper der Reihe eine Kraft \(P\) und auf den letzten eine Kraft \(Q\) wirkt.}

\Sp{Auflösung}. Seien \(m_{\prime}\), \(m\), \(m'\), \(m''\), \(\ldots\) (vergl. \Go{or-fig-MB3_395.73}{Fig. 73}) unmittelbar auf einander folgende Körper der Reihe; \(A\), \(A'\), \(A''\), \(\ldots\) die Berührungspuncte von \(m_{\prime}\) mit \(m\), von \(m\) mit \(m'\), \(\ldots\). Man setze in \(A\) an \(m_{\prime}\) und \(m\) die Pressungen oder Gegenkräfte \(T\) und \(-T\), in \(A'\) an \(m\) und \(m'\) die Gegenkräfte \(T'\) und \(-T'\), in \(A'\Sic{86}\) an \(m'\) und \(m''\) die Gegenkräfte \(T''\) und \(-T''\), u. s. w. Da nun auf \(m\) ausser den Pressungen \(-T\) und \(T'\) keine weitere Kraft wirkt, so müssen sich \(-T\) und \(T'\) allein das Gleichgewicht halten und daher einander gleich und direct entgegengesetzt sein. Dasselbe gilt auch von den Pressungen \(-T'\) und \(T''\), welche \(m'\) erleidet, desgleichen von den auf \(m''\) wirkenden Pressungen, u. s. w. Sämmtliche Pressungen \(T\), \(T'\), \(T''\), \(\ldots\) sind daher einander gleich, und ihre Richtungen fallen nebst den Berührungspuncten \(A\), \(A'\), \(A''\), \(\ldots\) in eine und dieselbe Gerade. Ist nun etwa \(m_{\prime}\) der erste und \(m''\) der letzte Körper der Reihe, so muss an \(m_{\prime}\) die Pressung \(T\) mit der Kraft \(P\), und an \(m''\) die Pressung \(-T''\) mit der Kraft \(Q\) im Gleichgewichte sein. Dies führt zu folgenden zwei Bedingungen für das Gleichgewicht des ganzen Systems:

\Figs{\OneFig{MB3_395.73}{73}}
1) Die Berührungspuncte der Körper müssen in einer Geraden liegen.

2) Die zwei Kräfte \(P\) und \(Q\) müssen in dieser Geraden nach entgegengesetzten Richtungen wirken und einander gleich sein.

\SecKey{1.2-s270}§. 270. Das Gleichgewicht jedes einzelnen Gliedes der eben betrachteten Kette, und mithin das Gleichgewicht der ganzen Kette selbst, ist sicher, oder unsicher, jenachdem die zwei Kräfte am Anfang und Ende derselben die Glieder von einander zu entfernen streben, oder sie gegen einander drücken. Im letzteren Falle wächst die Unsicherheit des Gleichgewichtes mit der Anzahl der Glieder, so dass bei physischen Körpern, obschon sich diese nicht in mathematischen Puncten, sondern in kleinen Flächen berühren, auch gegenseitigen Reibungen unterworfen sind, ein solches Gleichgewicht nur dann noch erhalten werden kann, wenn die Anzahl derselben sehr gering ist. Bei einer Reihe unendlich vieler und unendlich kleiner Körper, d. i. bei einem vollkommen biegsamen Faden, kann daher von einem unsicheren Gleichgewichte nicht mehr die Rede sein.

\NFolio{MB3}{396}\emph{Die Bedingungen für das Gleichgewicht eines vollkommen biegsamen und frei beweglichen Fadens, auf dessen Enden zwei Kräfte wirken, sind demnach}

1) \emph{dass der Faden eine gerade Linie bildet, und}

2) \emph{dass die Kräfte einander gleich sind und, nach entgegengesetzten in die Fadenlinie fallenden Richtungen wirkend, die Enden der Linie von einander zu entfernen streben.}

Die Pressungen oder die Kräfte, mit denen bei diesem Gleichgewichte je zwei nächstfolgende Elemente des Fadens auf einander wirken, sind zufolge des \Go{or-1.2-s269}{§. 269} den Kräften an den Enden des Fadens gleich und so gerichtet, dass die Elemente nicht gegen einander drücken, sondern in der Richtung der Fadenlinie sich von einander zu trennen suchen; es sind daher keine eigentlichen Pressungen, sondern Spannungen (\Go{or-1.2-s200}{§. 200}) --- so wie auch bei jedem anderen Systeme von Kräften, welche an einem Faden im Gleichgewichte sind, die Elemente des Fadens, wegen der Unmöglichkeit eines unsicheren Gleichgewichtes, nur spannend auf einander wirken können.

\emph{Beim Gleichgewichte zwischen zwei Kräften, welche an den Enden eines freien und vollkommen biegsamen Fadens angebracht sind, herrscht also in jedem Puncte des Fadens eine Spannung, deren Richtung in die Fadenlinie fällt, und deren Intensität der gemeinschaftlichen Intensität der beiden Kräfte gleich ist.}

\SecKey{1.2-s271}§. 271. Wir wollen jetzt die in \Go{or-1.2-s269}{§. 269} untersuchte Kette \Sp{nicht mehr vollkommen frei beweglich}, sondern der Bedingung unterworfen sein lassen, dass ihre Glieder \Sp{eine unbewegliche Fläche berühren}. Mit Beibehaltung der obigen Bezeichnungen seien noch \(B\), \(B'\), \(\ldots\) (vergl. \Go{or-fig-MB3_396.74}{Fig. 74}) die Berührungspuncte der Glieder \(m\), \(m'\), \(\ldots\) mit der Fläche, und \(R\), \(R'\), \(\ldots\) die daselbst von letzterer auf erstere ausgeübten Pressungen. Halten sich nun zwei auf das erste und letzte Glied wirkende Kräfte das Gleichgewicht, so müssen an jedem Mittelgliede besonders die Spannungen, welche es von dem vorhergehenden und folgenden Gliede erleidet, und die von der Fläche auf dasselbe erzeugte Pressung im Gleichgewichte mit einander sein. Die drei auf der Oberfläche von \(m\) in \(A\), \(A'\) und \(B\) zu errichtenden Normalen, als die Richtungen der auf \(m\) wirkenden Kräfte \(T\), \(T'\) und \(R\), müssen sich folglich in einem Puncte \(C\) schneiden und in einer Ebene liegen, und es muss sich verhalten
\[T:T':R=\sin BCA':\sin ACB:\sin ACA'.\] \NFolio{MB3}{397}Auf gleiche Art treffen wegen des Gleichgewichtes von \(m'\) die drei in \(A'\), \(A''\) und \(B'\) auf \(m'\) zu errichtenden Normalen in einem Puncte \(C'\) zusammen und liegen in einer Ebene, und man hat
\[T':T'':R'=\sin B'C'A'':\sin A'C'B':\sin A'C'A'',\]
folglich in Verbindung mit dem Verhältnisse zwischen \(T\) und \(T'\):
\[\frac{T}{T''}=\frac{\sin BCA'}{\sin ACB}\cdot\frac{\sin B'C'A''}{\sin A'C'B'}\]
und ähnlicher Weise:
\[\frac{T}{T'''}=\frac{\sin BCA'}{\sin ACB}\cdot\frac{\sin B'C'A''}{\sin A'C'B'}\cdot\frac{\sin B''C''A'''}{\sin A''C''B''};\]
und ebenso ergibt sich das Verhältniss auch zwischen irgend zwei anderen Spannungen, folglich auch das Verhältniss zwischen \(P\) und \(Q\), indem die Spannung des ersten Gliedes der Kette durch ein vorhergehendes Glied die Kraft \(P\), und die Spannung des letzten Gliedes durch ein folgendes die Kraft \(Q\) vertritt. Ist folglich \(m\) das erste Glied und \(m^{(\mathrm{n})}\) das letzte, \(CA\) die Richtung von \(P\) und \(C^{(\mathrm{n})}A^{(\mathrm{n}+1)}\) die Richtung von \(Q\), so hat man:
\[\frac{P}{Q}=\frac{\sin BCA'}{\sin ACB}\cdot\frac{\sin B'C'A''}{\sin A'C'B'}\cdots\frac{\sin B^{(\mathrm{n})}C^{(\mathrm{n})}A^{(\mathrm{n}+1)}}{\sin A^{(\mathrm{n})}C^{(\mathrm{n})}B^{(\mathrm{n})}}.\]

\Figs{\OneFig{MB3_396.74}{74}}
\emph{Die Bedingungen des Gleichgewichtes bestehen daher gegenwärtig darin:}

1) \emph{dass die Normalen in der Berührung des ersten (letzten) Gliedes mit der unbeweglichen Fläche und mit dem zweiten (vorletzten) Gliede und die Richtung der Kraft \(P\) (\(Q\)) in einer Ebene liegen und sich in einem Puncte schneiden;}

2) \emph{dass ebenso die Normalen in der Berührung jedes Mittelgliedes mit dem vorhergehenden und folgenden Gliede und mit der Fläche in einer Ebene liegen und in einem Puncte zusammentreffen, und}

3) \emph{dass zwischen den Intensitäten von \(P\) und \(Q\) das eben gefundene Verhältniss zwischen den Sinus der von den Normalen und den Richtungen von \(P\) und \(Q\) gebildeten Winkel stattfindet.}

\SecKey{1.2-s272}§. 272. Um jetzt von der eben betrachteten Kette zu \Sp{einem über eine unbewegliche Fläche gelegten und an seinen Enden durch Kräfte gespannten Faden} überzugehen, wird es am einfachsten sein, uns die Glieder der Kette als \Sp{unendlich kleine einander gleiche Kugeln} zu denken. Denn sind die Glieder kugelförmig, so braucht die Bedingung, dass bei jedem Gliede die Normalen in den drei Berührungen mit der Fläche und den zwei angrenzenden Gliedern sich in einem Puncte schneiden, nicht \NFolio{MB3}{398}ausdrücklich erwähnt zu werden, da sämmtliche Normalen auf der Oberfläche einer Kugel in ihrem Mittelpuncte zusammentreffen. Rücksichtlich der gegenseitigen Lage der Kugeln bleibt daher bloss die Bedingung übrig, dass bei jeder die gedachten drei Normalen in einer Ebene liegen, oder, was auf dasselbe hinauskommt, dass die Mittelpunkte \(C\), \(C'\), \(C''\) von je drei auf einander folgenden Kugeln \(m\), \(m'\), \(m''\) mit dem Puncte \(B'\), in welchem die mittlere Kugel \(m'\) die Fläche berührt, in einer Ebene enthalten sind.

Indem wir nun die Kugeln unendlich klein und einander gleich annehmen, lassen sich \(CC'\), \(C'C''\), \(\ldots\) als Elemente einer von der Fläche überall um den Halbmesser der Kugeln abstehenden Curve, d. i. eines über die Fläche gelegten Fadens, ansehen, und die letztere Bedingung drückt dann aus, dass je zwei nächstfolgende Elemente des Fadens, und die Normale der Fläche an derselben Stelle in einer Ebene liegen, d. h. dass in jedem Puncte der von dem Faden gebildeten Curve die Krümmungsebene derselben auf der Fläche rechtwinklig steht. Bekanntlich ist dieses die charakteristische Eigenschaft der kürzesten Linie, welche auf einer gegebenen Fläche zwischen zwei gegebenen Puncten derselben sich ziehen lässt\Fn{Dies gilt wenigstens im Allgemeinen. In jedem Falle aber wird man eine Curve, die jene charakteristische Eigenschaft besitzt, in Theile zerlegen können, deren jeder ein Minimum zwischen seinen Endpuncten ist, sollte auch nicht die ganze Curve die möglichst kleinste zwischen ihren Endpuncten sein. Zerlegt man z. B. den Bogen eines grössten Kreises auf einer Kugel, der grösser als ein Halbkreis ist, in Theile, deren jeder kleiner als ein Halbkreis ist, so ist jeder dieser Theile die kürzeste Linie auf der Kugel zwischen ihren Endpuncten. Dagegen ist der ganze Bogen unter allen einfach gekrümmten Linien, die sich auf der Kugel zwischen seinen Enden ziehen lassen, die längste, und die Ergänzung dieses Bogens zu einem ganzen Kreise die kürzeste auf der Kugel. \NPar Dass bei der kürzesten Curve, die sich auf einer gegebenen Fläche zwischen zwei Puncten der letzteren ziehen lässt, die Krümmungsebene der Curve überall rechtwinklig auf der Fläche steht, lässt sich folgendergestalt geometrisch darthun. Seien \(AB\), \(BC\) (vergl. \Go{or-fig-MB3_398.75}{Fig. 75}) zwei nächstfolgende Elemente der Curve, und \(MO\), \(MP\) die Elemente der Fläche, in denen erstere Elemente enthalten sind. Die Elemente der Curve wollen wir uns geradlinig und die der Fläche eben denken, und \(MN\) sei die Gerade, in welcher sich die letzteren schneiden. Da nun die ganze Curve die kürzeste Linie sein soll, welche zwischen ihren Endpuncten auf der Fläche gezogen werden kann, so muss auch der Theil \(ABC\) derselben die kürzeste Linie unter allen sein, welche von \(A\) geradlinig nach einem Puncte der \(MN\) und von da geradlinig nach \(C\) sich ziehen lassen. Da ferner die Länge dieser gebrochenen Linie sich nicht ändert, wenn das eine der beiden Flächenelemente \(MO\) und \(MP\), oder beide zugleich, mit den Linienelementen \(AB\) und \(BC\), welche sie enthalten, um \(MN\) als Axe gedreht werden, so wird diejenige Linie \(ABC\) die kürzeste sein, welche nach einer Drehung, wodurch \(MP\) in die erweiterte Ebene von \(MO\) fällt, zu einer ungebrochenen Geraden, als der kürzesten Linie zwischen zwei Puncten in einer Ebene, wird. Kommt daher \(C\) nach dieser Drehung nach \(C'\), so muss \(B\) in die Gerade \(AC'\) fallen. Nun beschreibt bei dieser Drehung die Gerade \(BC\) die Fläche eines geraden Kegels, von welchem \(MN\) die Axe ist. Ein Element dieser Kegelfläche ist der Winkel \(CBC'\); die durch die Axe gehenden Ebenen \(MBC\) und \(MBC'\) müssen folglich mit der Ebene des Winkels \(CBC'\) unendlich nahe rechte Winkel machen, d. h., weil \(BC'\) die geradlinige Verlängerung von \(AB\) ist: die Berührungsebenen \(MO\) und \(MP\) der Fläche müssen auf der Krümmungsebene \(ABC\) der Curve rechtwinklig sein.}.

\Figs{\OneFig{MB3_398.75}{75}}
\NFolio{MB3}{399}\emph{Mithin muss der Faden zwischen seinen beiden Endpuncten so liegen, dass er die kürzeste Linie ist, die auf der Fläche von dem einen Endpuncte desselben zum anderen gezogen werden kann, oder doch so, dass genugsam kleine Theile desselben die kürzesten Linien zwischen ihren Endpuncten sind.}

Dies ist die erste Bedingung des Gleichgewichtes.

Sodann sind wegen der Gleichheit und unendlichen Kleinheit der Kugeln die Winkel \(ACB\), \(BCA'\), \(A'C'B'\), etc. unendlich wenig von rechten Winkeln, mithin ihre Sinus um unendlich kleine Grössen der zweiten Ordnung von der Einheit verschieden. Zufolge der Proportion: \(T:T'=\sin BCA':\sin ACB\), ist daher der Unterschied je zweier nächstfolgenden Spannungen nur ein unendlich Kleines der zweiten Ordnung, also erst der Unterschied zweier Spannungen, zwischen welche eine unendliche Menge anderer fallen, d. i. der Spannungen an zwei um einen endlichen Theil des Fadens von einander entfernten Stellen, von der ersten Ordnung, d. h. \emph{die Spannung des Fadens ist überall von gleicher Grösse; ihre Richtung aber ist die der Tangente der Fadencurve.}

Da nun am ersten (letzten) Elemente die Kraft \(P\) (\(Q\)) mit der vom zweiten (vorletzten) Elemente auf dasselbe hervorgebrachten Spannung das Gleichgewicht halten muss, und dieses Element, gleich den übrigen, an der unbeweglichen Fläche beweglich ist, so ergibt sich als zweite Bedingung für das Gleichgewicht des Fadens:

\emph{Jede der beiden Kräfte, welche auf den Anfang und das Ende des Fadens wirken, muss mit der Normale der Fläche und der Tangente des Fadens daselbst in einer Ebene liegen, und wenn man die Kräfte nach diesen Richtungen zerlegt, müssen die tangentialen Kräfte einander (und der Spannung des Fadens) gleich sein und den Faden nach entgegengesetzten Seiten zu ziehen suchen.}

\SecKey{1.2-s273}§. 273. Noch verdient \Sp{die vom Faden auf die Fläche ausgeübte Pressung} näher betrachtet zu werden. Die Pressung, \NFolio{MB3}{400}welche die Fläche von einem der unendlich kleinen einander gleichen Kügelchen erleidet, aus denen wir uns den Faden zusammengesetzt vorstellen, ist nach \Go{or-1.2-s271}{§. 271}:
\[R=T\frac{\sin ACA'}{\sin BCA'}=T\sin ACA',\]
(vergl. \Go{or-fig-MB3_396.74}{Fig. 74} auf p. 396), weil \(BCA'\) unendlich nahe \(=90^{\circ}\). Es ist aber
\[\sin ACA'=\sin C_{\prime}C^{\wedge}CC',\]
und der Sinus des Winkels, den zwei einander gleiche Elemente \(C_{\prime}C\) und \(CC'\) der Curve mit einander machen, ist gleich dem einen der Elemente, dividirt durch den Krümmungshalbmesser der Curve. Mithin ist \(R=Tk:r\), wenn \(r\) den Krümmungshalbmesser und \(k\) die Länge eines der Elemente, oder, was dasselbe ist, den Durchmesser einer der Kugeln bezeichnet.

Von \(n\) auf einander folgenden Kugeln, die einen so kleinen Theil (gleich \(nk\)) des Fadens einnehmen, dass der Krümmungshalbmesser von einem Puncte des Theiles zum anderen unveränderlich angesehen werden kann, und dass die Pressungen, welche die Kugeln einzeln erzeugen, sowohl ihrer Grösse, als ihrer Richtung nach, nicht merklich von einander verschieden sind, von \(n\) solchen Kugeln ist daher nach dem Princip der Zusammensetzung paralleler Kräfte, die Gesammtpressung
\[nTk:r=T\frac{ds}{r},\]
wenn wir die Länge des Fadentheils gleich \(ds\) setzen. Dieses Resultat ist um so richtiger, je kleiner wir \(ds\) annehmen, und hängt nur noch insofern von \(k\) ab, als \(ds\) ein gewisses Vielfache von \(k\) ist. Da uns aber nichts hindert, \(k\) noch unendlich kleiner als \(ds\), also von der zweiten Ordnung zu nehmen, während wir \(ds\) als eine unendlich kleine Linie der ersten Ordnung betrachten, so kann \(ds\), als solche, jede beliebige Länge haben.

\emph{Die von einem Elemente des Fadens hervorgebrachte Pressung steht demnach zu der Spannung des Fadens in demselben Verhältnisse, wie die Länge des Elements zu seinem Krümmungshalbmesser.}

\SecKey{1.2-s274}§. 274. \Sp{Zusätze}. \emph{a}) Zu dem eben erhaltenen Resultate kann man auch durch folgende einfache Betrachtung gelangen. Auf jedes Element \(AB\) (vergl. \Go{or-fig-MB3_401.76}{Fig. 76}) des über eine Fläche gespannten Fadens wirken an seinen Enden nach den tangentialen Richtungen \(AC\) und \(BD\) die einander gleichen Spannungen \(T\), und die Resultante derselben muss mit den Pressungen im Gleichgewichte sein, welche das Element von der Fläche erleidet. Betrachten wir nun \(AB\) als einen \NFolio{MB3}{401}unendlich kleinen Bogen eines Kreises, und ist \(M\) der Mittelpunct des letzteren und \(N\) der Durchschnitt der Tangenten, so halbirt die Gerade \(NM\) den Winkel \(CND\), ist folglich die Richtung jener Resultante, und die Intensität derselben ist
\[\begin{aligned} T\cdot\frac{\sin CND}{\sin CNM}&=T\sin AMB \\ &=T\frac{ds}{r}, \end{aligned}\]
wenn wiederum \(ds\) die Länge des Elementes \(AB\), und \(r\) seinen Krümmungshalbmesser \(MA\) bezeichnet. Eben so gross, nur von entgegengesetzter Richtung, ist also auch die Resultante der auf das Element ausgeübten Pressungen.

\Figs{\OneFig{MB3_401.76}{76}}
\emph{b}) Der Coëfficient von \(ds\) in dem Ausdrucke für die Pressung dieses Elementes ist nichts anderes, als die \Sp{Gesammtpressung} einer der Längeneinheit gleichen Linie, wenn je zwei gleiche Theile derselben nach parallelen Richtungen gleich grosse Pressungen, und zwar jedes dem Fadenelemente \(ds\) gleiche Linienelement dieselbe Pressung, wie das Fadenelement, erfahren. Dieser Coëfficient, den wir die Pressung für einen dem Elemente \(ds\) zugehörigen Punct des Fadens nennen können, ist von einem Puncte des Fadens zum anderen veränderlich, und das Product aus derselben in ein den Punct mit begreifendes Fadenelement gibt die Pressung dieses letzteren, --- ebenso, wie man bei einem ungleichförmig dichten Körper durch Multiplication der Dichtigkeit an einer gewissen Stelle in ein daselbst befindliches Raumelement die Masse dieses Elementes, oder bei einem mit veränderlicher Geschwindigkeit sich bewegenden Puncte durch Multiplication der in einem gewissen Zeitpuncte stattfindenden Geschwindigkeit in ein diesen Zeitpunct mit enthaltendes Zeitelement das während dessen beschriebene Raumelement erhält.

\emph{c}) \emph{Da die Spannung des Fadens überall von gleicher Grösse ist, so verhalten sich die Pressungen für verschiedene Puncte des Fadens umgekehrt, wie die Krümmungshalbmesser, also direct wie die Krümmungen selbst, so dass, wenn der Faden sich geradlinig fortzieht, er eine Pressung weder erleidet noch ausübt.}

\emph{d}) Ist die Krümmung des Fadens überall gleich gross, so ist auch seine Pressung von einer Stelle zur anderen dieselbe. Dies ereignet sich z. B. bei einem Faden, welcher über eine Kugel, oder \NFolio{MB3}{402}über einen geraden Cylinder mit kreisförmiger Basis gespannt ist. Denn im ersteren Falle ist die Curve ein grösster Kreis der Kugel, im letzteren im Allgemeinen eine cylindrische Spirale (Schraubenlinie). Da, wie sich leicht zeigen lässt, der Krümmungshalbmesser einer solchen Spirale gefunden wird, wenn man den Halbmesser des Cylinders durch das Quadrat des Sinus des Winkels dividirt, den die Elemente der Spirale mit der Axe des Cylinders machen, so ist bei gleicher Spannung die Pressung des spiralförmigen Fadens diesem Quadrate proportional, mithin desto stärker, je mehr sich der Winkel der Spirale mit der Axe einem rechten nähert; am stärksten, wenn dieser Winkel ein rechter ist, und damit die Spirale in einen auf der Axe normalen Kreis übergeht; am schwächsten dagegen, oder vielmehr Null, wenn der Faden parallel mit der Axe und daher geradlinig ist.

\emph{e}) Die zwei Kräfte am Anfange und Ende des Fadens müssen dergestalt gerichtet sein, dass sie den Faden spannen, d. h. die Elemente desselben von einander zu trennen, nicht sie gegen einander zu drücken streben, indem sonst wegen der Unsicherheit des Gleichgewichtes jedes Elementes das Gleichgewicht des Ganzen keinen Bestand haben könnte. Da ferner in der Wirklichkeit der Faden über die Fläche nur gelegt, nicht unzertrennlich mit ihr verbunden ist, so muss die Pressung, welche Faden und Fläche auf einander ausüben, ein gegenseitiger Druck sein, und der Faden muss daher der Fläche seine hohle Seite zukehren. --- Wäre der Faden gegen die Fläche erhaben und würde er von den Kräften gespannt, so würde er sich von der Fläche trennen, sein Gleichgewicht aber würde ein sicheres sein, wenn die Trennung auf irgend eine Weise verhindert werden könnte. --- Wenn dagegen der gegen die Fläche erhabene Faden von den Kräften an beiden Enden gedrückt würde, so würde er damit auch gegen die Fläche angedrückt, das Gleichgewicht aber wegen der Unsicherheit nicht bestehen können. --- Wäre endlich der Faden gegen die Fläche hohl, und drückten ihn die Kräfte an beiden Enden, so würde Trennung von der Fläche und Unsicherheit des Gleichgewichtes zugleich die Folge sein. --- Es gibt daher hinsichtlich der Richtungen der Kräfte und der Lage des Fadens gegen die Fläche in Allem vier denkbare Fälle, von denen aber der ersterwähnte allein in der Wirklichkeit vorkommen kann.

\SecKey{1.2-s275}§. 275. Sollen zwei auf die Enden \(C\) und \(D\) (vergl. \Go{or-fig-MB3_401.76}{Fig. 76}) eines Fadens \(CABD\) wirkende Kräfte \(P\) und \(Q\) sich das Gleichgewicht halten, und ist \Sp{nur der Theil} \(AB\) des Fadens \Sp{über eine Fläche gelegt}, sind aber die Theile \(CA\) und \(BD\) \Sp{frei}, so muss \NFolio{MB3}{403}nach dem allgemeinen Gesetze, dass die einzelnen Theile für sich im Gleichgewichte sind, der Theil \(AB\) die kürzeste Linie bilden, welche auf der Fläche von \(A\) bis \(B\) gezogen werden kann; die Theile \(CA\) und \(BD\) aber müssen geradlinig sein, und die in \(C\), \(D\) angebrachten Kräfte \(P\), \(Q\) müssen die Richtungen \(AC\), \(BD\) haben. Es müssen ferner unter der Voraussetzung, dass die Fläche bloss vermöge ihrer Undurchdringlichkeit auf den Faden wirkt, \(CA\), \(BD\) Tangenten der Curve \(AB\) in \(A\), \(B\) sein, und die Kräfte \(P\), \(Q\) müssen einander gleich sein. --- Denn heisst \(T\) die Spannung des Theiles \(AB\), und wäre \(AC\) nicht die Fortsetzung der Tangente \(NA\) von \(AB\), so müsste doch, wegen des Gleichgewichtes der nach \(AC\) und \(AN\) gerichteten Spannungen \(P\) und \(T\) am Endpuncte \(A\) von \(AB\), die Richtung \(AC\) mit der Tangente \(AN\) und der Normale \(AM\) der Fläche in einer Ebene liegen, und es müsste, wenn man die Spannung \(P\) in \(A\) nach tangentialer und normaler Richtung zerlegte, die tangentiale Kraft der Spannung \(T\) gleich und entgegengesetzt sein (\Go{or-1.2-s272}{§. 272}). Weil aber die Richtung \(AC\) nicht in das Innere des von der Fläche begrenzten Körpers gehen kann, so würde auch die normale Kraft nach aussen zu gerichtet sein, folglich den Punct \(A\) vom Körper abwärts treiben und damit das Gleichgewicht aufheben. Die normale Kraft muss folglich Null, und daher die Spannung \(P\) der Spannung \(T\) in \(A\) gleich und entgegengesetzt sein. Aehnliches wird rücksichtlich der Spannungen \(T\) und \(Q\) des Punctes \(B\) bewiesen. Mithin sind \(CA\) und \(BD\) die Tangenten an \(AB\) in \(A\) und \(B\), und \(P=T=Q\).

\SecKey{1.2-s276}§. 276. Wir haben bisher die Fläche, über welche ein Faden gespannt ist, als \Sp{unbeweglich} betrachtet. Ist sie dieses \Sp{nicht}, sondern entweder \Sp{zum Theil}, oder \Sp{vollkommen frei beweglich}, so muss man noch das Gleichgewicht berücksichtigen, welches am Körper, dem die Fläche zur Grenze dient, die vom Faden auf ihn ausgeübte Pressung mit den übrigen auf ihn wirkenden Kräften hält. Da aber am Faden die Pressung, welche er von der Fläche erleidet, mit den Spannungen der zwei Puncte des Fadens im Gleichgewichte ist, in denen er nach tangentialer Richtung von der Fläche abgeht, so kann man statt der Pressung des Fadens gegen die Fläche auch diese zwei Spannungen, d. h. zwei einander und der Spannung gleiche Kräfte, setzen, welche in den besagten zwei Puncten nach den geradlinig fortgehenden Richtungen des Fadens wirken. Auch erhellt dieses sogleich daraus, dass man, unbeschadet des Gleichgewichtes des Ganzen, den auf der Fläche liegenden Theil des Fadens sich mit der Fläche fest vereinigen lassen kann. Denn alsdann ist \NFolio{MB3}{404}von Pressungen nicht mehr die Rede, sondern es kommen nur die zwei erwähnten Spannungen in Betracht. Zu mehrerer Erläuterung mag folgende Aufgabe dienen.

\SecKey{1.2-s277}§. 277. \Sp{Aufgabe}. \emph{Ein in sich zurücklaufender Faden \(ABCDEF\)} (vergl. \Go{or-fig-MB3_404.77}{Fig. 77}) \emph{ist um drei frei bewegliche Körper \(l\), \(m\), \(n\) gelegt. Die Bedingungen des Gleichgewichtes zwischen drei auf diese Körper wirkenden Kräften \(P\), \(Q\), \(R\) zu finden.}

\Sp{Auflösung}. Seien \(BC\), \(DE\), \(FA\) die freien und daher geradlinigen Theile des Fadens, welche zwischen den Körpern \(l\) und \(m\), \(m\) und \(n\), \(n\) und \(l\) liegen und sie resp. berühren; \(T\) die constante Spannung des Fadens; \(p\), \(q\), \(r\) die Richtungen der Kräfte \(P\), \(Q\), \(R\). Hiernach sind am Körper \(l\) zwei Kräfte, jede gleich \(T\), nach den Richtungen \(AF\), \(BC\) wirkend, im Gleichgewichte mit der nach \(p\) gerichteten Kraft \(P\); mithin müssen die drei Geraden \(AF\), \(BC\), \(p\) in einer Ebene liegen und sich in einem Puncte schneiden, und der von den zwei ersteren gebildete Winkel muss von der dritten halbirt werden. Gleiches findet statt in Bezug auf die zwei übrigen Körper \(m\) und \(n\). Sämmtliche drei geradlinige Theile des Fadens müssen daher in einer Ebene liegen, also ein Dreieck \(GHI\) bilden, und die Richtungen der Kräfte müssen durch die Ecken dieses Dreiecks gehen und die Winkel daselbst halbiren. Die Verhältnisse aber, in welchen die Kräfte zu der Spannung des Fadens und zu einander stehen müssen, sind:
\[\begin{gathered} P:T=\sin G:\sin\frac{1}{2}G=2\cos\frac{1}{2}G:1, \\ Q:T=2\cos\frac{1}{2}H:1, \quad R:T=2\cos\frac{1}{2}I:1. \end{gathered}\]

\Figs{\OneFig{MB3_404.77}{77}}
Damit übrigens der Faden durch die Kräfte wirklich gespannt werde, müssen sie von dem Inneren des Dreiecks \(GHI\) nach aussen gerichtet sein.

\SecKey{1.2-s278}§. 278. \Sp{Zusätze}. \emph{a}) Da das Gleichgewicht noch fortbesteht, wenn die gegenseitige Lage der Theile des Systems unveränderlich angenommen wird, so müssen sich \(p\), \(q\), \(r\) in einem Puncte schneiden, welches zu dem bekannten Satze der Elementargeometrie führt, dass die drei Geraden, welche die Winkel eines Dreiecks halbiren, in einem Puncte zusammentreffen.

\NFolio{MB3}{405}\emph{b}) Untersuchen wir ähnlicher Weise das Gleichgewicht zwischen vier Kräften, welche auf vier frei bewegliche mit einem Faden umschlungene Körper wirken, so müssen von den vier freien und daher geradlinigen Theilen des Fadens je zwei auf einander folgende in einer Ebene liegen, und der von ihnen gebildete Winkel muss von der Richtung der Kraft, welche auf den dazwischen begriffenen Körper wirkt, halbirt werden. Da hiernach diese vier Theile des Fadens, in ihrer Aufeinanderfolge und genugsam verlängert, ein im Allgemeinen nicht in einer Ebene enthaltenes Viereck bilden, dessen Winkel von den Richtungen der Kräfte halbirt werden, und da vier Kräfte, die sich an einem freien Körper das Gleichgewicht halten, falls sie nicht in einer Ebene sind, eine hyperboloidische Lage haben (\Go{or-1.1-s99}{§. 99}, \emph{a}), so gewinnen wir folgenden Satz:

\emph{Die vier Geraden, welche die Winkel eines nicht in einer Ebene enthaltenen Vierecks halbiren, haben eine solche Lage gegen einander, dass jede Gerade, welche dreien derselben begegnet, auch die vierte trifft.}

\SecKey{1.2-s279}§. 279. Das Gleichgewicht eines über eine Fläche gespannten Fadens wird \Sp{nicht unterbrochen}, wenn man die Fläche \Sp{wegnimmt} und statt der \Sp{Pressungen}, welche sie auf den Faden ausübte, \Sp{Kräfte} nach denselben Richtungen und von denselben Intensitäten auf ihn wirken lässt, Kräfte also, deren Richtungen überall normal auf dem Faden sind, in seiner Krümmungsebene liegen und von seiner hohlen Seite nach der erhabenen zu gehen, deren Intensität aber für jeden einzelnen Punct des Fadens als verschwindend zu betrachten ist, indem die Resultante aller der auf einen unendlich kleinen Theil \(ds\) des Fadens wirkenden Kräfte ebenfalls unendlich klein, gleich \(Pds\) ist, wo \(P\) die Spannung, dividirt durch den Krümmungshalbmesser, bedeutet (\Go{or-1.2-s273}{§. 273}).

Soll umgekehrt ein frei beweglicher Faden im Gleichgewichte sein, wenn dessen Anfangs- und Endpunct unbeweglich sind, und wenn normal auf jedes seiner Elemente \(ds\) eine Kraft \(Pds\) wirkt, wo \(P\) eine von einem Puncte des Fadens zum anderen nach einem noch zu bestimmenden Gesetze veränderliche Grösse ist, so muss die Richtung der Kraft in der Krümmungsebene des Elementes liegen, und \(P\) dem Krümmungshalbmesser umgekehrt proportional sein. Denn am Elemente \(ds\) oder \(AB\) (vergl. \Go{or-fig-MB3_401.76}{Fig. 76} auf p. 401) halten sich die Kraft \(Pds\) und die zwei Spannungen an den Endpuncten \(A\) und \(B\) des Elementes das Gleichgewicht. Die Kraft \(Pds\) muss daher mit den an die Fadencurve in \(A\) und \(B\) gelegten Tangenten \(AC\) und \(BD\), als den Richtungen der Spannungen, in einer Ebene, also \NFolio{MB3}{406}in der Krümmungsebene des Elementes, liegen. Sie muss ferner durch den Durchschnitt \(N\) dieser Tangenten, und weil sie zugleich auf dem Elemente normal sein soll, durch den Mittelpunct \(M\) seiner Krümmung gehen. Da hiernach die Richtung von \(Pds\) den Winkel \(CND\) halbirt, so sind die Spannungen in \(A\) und \(B\), und ebenso in je zwei anderen unendlich nahe auf einander folgenden Puncten gleich gross, also die Spannung in allen Puncten des Fadens von constanter Grösse. Diese Spannung aber verhält sich zur Kraft \(Pds\) wie \(\sin ANM\) zu \(\sin AMB\) (\Go{or-1.2-s274}{§. 274}, \emph{a}), d. i. wie \(AM\) oder der Krümmungshalbmesser zu \(AB=ds\), woraus das Uebrige von selbst folgt.

\ShortRule
\SecKey{1.2-s280}§. 280. Die so eben angestellte Betrachtung über das Gleichgewicht eines Fadens, auf welchen überall normale Kräfte wirken, wollen wir jetzt verallgemeinern.

\emph{Wir wollen die Bedingungen des Gleichgewichtes zu bestimmen suchen, wenn auf jedes Element \(ds\) eines vollkommen biegsamen und bis auf seine zwei befestigten Endpuncte frei bewegliehen\Sic{87} Fadens eine der Länge des Elementes proportionale, übrigens aber ihrer Intensität und Richtung nach beliebig gegebene Kraft \(Pds\) wirkt.}

Sei demnach in Bezug auf ein rechtwinkliges Coordinatensystem die Kraft \(P\) aus den drei mit den Coordinatenaxen parallelen Kräften \(X\), \(Y\), \(Z\) zusammengesetzt, und diese Kräfte irgend welche Functionen der Coordinaten \(x\), \(y\), \(z\), welche einem Puncte des Elementes \(ds\) zugehören. Den Faden wollen wir uns, wie im Obigen, aus einander sich berührenden, einander gleichen Kugeln gebildet vorstellen, deren jede einen Durchmesser gleich \(ds\) hat. Sei \(m\) (vergl. \Go{or-fig-MB3_406.78}{Fig. 78}) eine dieser Kugeln, welche die vorhergehende \(m_{\prime}\) in \(A\) und die folgende \(m'\) in \(A'\) berühre. Die Mittelpuncte von \(m_{\prime}\), \(m\), \(m'\), seien \(C_{\prime}\), \(C\), \(C'\), so ist
\[AA'=C_{\prime}C=CC'=ds,\]
und wenn \(x\), \(y\), \(z\) die Coordinaten von \(C\) bezeichnen, so sind \(x+dx\), \(y+dy\), \(z+dz\) die Coordinaten von \(C'\). Die auf den Fadentheil \(AA'=ds\), also bei der gegenwärtigen Vorstellung, auf die Kugel \(m\), wirkende Kraft \(Pds\) haben wir uns am Mittelpuncte \(C\) der Kugel angebracht zu denken. Sie muss im Gleichgewichte sein mit den Spannungen, welche die Kugel \(m\) von den anliegenden \(m_{\prime}\) und \(m'\) in \(A\) und \(A'\) erleidet. Man setze deshalb die von \(m\) auf \(m_{\prime}\) in \(A\) \NFolio{MB3}{407}nach der Richtung \(C_{\prime}C\) ausgeübte Spannung gleich \(T\), und die von \(m'\) auf \(m\) in \(A'\) nach der Richtung \(CC'\) ausgeübte gleich \(T'\). Diese Spannungen werden bei der Allgemeinheit der jetzigen Untersuchung nicht mehr, wie im Vorigen, einander gleich, sondern als Functionen der Coordinaten von \(A\) und \(A'\) anzusehen sein, sodass, weil \(AA'=ds\) ist, \(T'\) ebenso von \(x+dx\), \(y+dy\), \(z+dz\), wie \(T\) von \(x\), \(y\), \(z\), abhängt, und daher \(T'=T+dT\) ist. Die Spannung \(T\), nach den Coordinatenaxen zerlegt, gebe die Kräfte \(U\), \(V\), \(W\); sie sind, weil \(T\) die Richtung des Elementes \(C_{\prime}C\) hat:
\[\EqKey{or-eq-1904-1}U=T\frac{dx}{ds}, \quad V=T\frac{dy}{ds}, \quad W=T\frac{dz}{ds}, \tag{1}\]
sind also gleichfalls Functionen von \(x\), \(y\), \(z\). Die Spannung \(T'\), nach denselben Axen zerlegt, wird daher die Kräfte \(U+dU\), \(V+dV\), \(W+dW\) geben.

\Figs{\OneFig{MB3_406.78}{78}}
Die an der Kugel \(m\) sich das Gleichgewicht haltenden Kräfte sind demnach: erstens die Kraft \(Pds\) oder \((Xds, Yds, Zds)\); zweitens die von \(m'\) ausgeübte, nach \(CC'\) gerichtete Spannung \(T'\) oder \((U+dU, V+dV, W+dW)\), und drittens die von \(m_{\prime}\) nach der Richtung \(CC_{\prime}\) ausgeübte und durch \((-U, -V, -W)\) auszudrückende Spannung, da sie der Spannung \(T\) oder \((U, V, W)\) gleich und entgegengesetzt ist. Sämmtliche drei Kräfte schneiden sich, wie gehörig, in einem Puncte \(C\), und wir haben somit nach \Go{or-1.1-s67}{§. 67}, Zus. die drei Bedingungungsgleichungen\Sic{88}:
\[Xds+U+dU-U=0, \ldots,\]
d. i.
\[\EqKey{or-eq-1906-2}Xds+dU=0, \quad Yds+dV=0, \quad Zds+dW=0, \tag{2}\]
oder
\[\begin{gathered} Xds+d\left(T\frac{dx}{ds}\right)=0, \quad Yds+d\left(T\frac{dy}{ds}\right)=0, \\ Zds+d\left(T\frac{dz}{ds}\right)=0. \end{gathered}\]

Aus den Gleichungen \Go{or-eq-1906-2}{(2)} und den vorigen \Go{or-eq-1904-1}{(1)} sind nun, wie bei jedem anderen Problem der Statik, welches ein System mit einander verbundener Körper betrifft, noch die Spannungen zu eliminiren; dies aber kann hier nur durch Infinitesimalrechnung geschehen. In der That folgt aus \Go{or-eq-1906-2}{(2)} durch Integration:
\[\int Xds+U=0, \quad \int Yds+V=0, \quad \int Zds+W=0, \tag{3}\]
wo die noch hinzuzufügenden Constanten unter dem Zeichen \(\int\) mit begriffen sind. Hieraus aber fliessen in Verbindung mit \Go{or-eq-1904-1}{(1)} die zwei Bedingungen des Gleichgewichtes:
\[\EqKey{or-eq-1907-4}\frac{dx}{\int Xds}=\frac{dy}{\int Yds}=\frac{dz}{\int Zds}. \tag{4}\]

\SecKey{1.2-s281}\NFolio{MB3}{408}§. 281. \Sp{Zusätze}. \emph{a}) Die gemachte Voraussetzung, dass die Elemente \(ds\) von gleicher Länge seien, braucht bei den erhaltenen Gleichungen nicht mehr beachtet zu werden, da in ihnen nur Differentiale der ersten Ordnung vorkommen. Es kann daher, statt \(ds\), auch von einer der übrigen veränderlichen Grössen das erste Differential constant gesetzt werden, so dass je zwei nächstfolgende \(ds\) um ein unendlich Kleines der zweiten Ordnung von einander verschieden sind. Auch sieht man leicht, dass die zu Anfange des \Go{or-1.2-s280}{§. 280} gemachten Schlüsse an Richtigkeit nicht verlieren, wenn man die Durchmesser je zweier an einander liegenden Kügelchen um die zweite Ordnung von einander verschieden sein lässt.

\emph{b}) Den Gleichungen \Go{or-eq-1907-4}{(4)} kann man nach Wegschaffung der Bruchform, und wenn man von Neuem integrirt, auch die Gestalt der drei Integralgleichungen geben:
\[\EqKey{or-eq-1909-4S}\left\{\begin{aligned} \int dz\int Yds-\int dy\int Zds&=0, \\ \int dx\int Zds-\int dz\int Xds&=0, \\ \int dy\int Xds-\int dx\int Yds&=0, \end{aligned}\right. \tag{4*}\]
von denen jede eine Folge der beiden übrigen ist, und wo die neu hinzuzufügenden Constanten unter den neuen Integrationszeichen mit begriffen sind.

Diese Gleichungen lassen sich noch unter einer besonderen Bedeutung auffassen. Man kann nämlich, mit Anwendung der bekannten Reductionsformel \(\int udv=uv-\int vdu\), statt der dritten Gleichung z. B., --- die, wenn die Kräfte, und mithin auch die Fadencurve, in einer einzigen Ebene (der \(x\), \(y\)) enthalten sind, die alleinige Bedingung des Gleichgewichtes ist, --- auch schreiben:
\[y\int Xds-\int yXds-x\int Yds+\int xYds=0. \tag{\emph{a}}\]

Hierin gehören die Coordinaten \(x\), \(y\), welche ausserhalb des Zeichens \(\int\) stehen, dem Puncte der Fadencurve an, bis zu welchem man integrirt, während die unter dem Zeichen befindlichen \(x\), \(y\) sich auf alle vom Anfangspuncte bis dahin liegenden Zwischenpuncte der Curve beziehen. Bezeichnet man daher erstere Coordinaten, um sie von den letzteren zu unterscheiden, durch \(x'\), \(y'\), so kann man für (\emph{a}) auch setzen:
\[\int[(x-x')Yds-(y-y')Xds]=0.\]

Da nun \(x\), \(y\) die Coordinaten des Elementes \(ds\) sind, und daher das in Klammern Eingeschlossene nichts anderes, als das Moment der auf \(ds\) wirkenden Kraft \((Xds, Yds)\) in Bezug auf den Punct \((x', y')\) ist, so drückt die Gleichung unter dieser Form aus, dass das \Sp{Moment aller auf den Faden von seinem Anfange bis zum} \NFolio{MB3}{409}\Sp{Puncte \((x', y')\) wirkenden Kräfte} in Bezug auf den letzteren Punct Null ist.

Ist die Curve nicht in einer Ebene, oder doch nicht in der Ebene der \(x\), \(y\), begriffen, so zeigt dieselbe Gleichung an, dass das Moment der Kräfte, welche auf den Faden von seinem Anfange bis zum Puncte \((x', y', z')\), bis zu welchen\Sic{89} man die Integration erstreckt, wirken, in Bezug auf eine durch den letzteren Punct parallel mit der Axe der \(z\) gelegte Axe Null ist. Analoge Bedeutung haben die zwei ersten Gleichungen in \Go{or-eq-1909-4S}{(4*)} rücksichtlich der Axen der \(x\) und der \(y\).

\emph{Der unmittelbare Grund dieses Ergebnisses liegt offenbar darin, dass, wenn der Faden im Gleichgewichte ist, an jedem Theile desselben die auf die Elemente des Theils wirkenden Kräfte und die Spannungen am Anfange und Ende des Theils ebenso, wie an einem frei beweglichen festen Körper, im Gleichgewichte mit einander sein müssen.}

Zugleich folgt hieraus, dass man zu den drei Integralen \(\int Xds\), \(\int Yds\), \(\int Zds\) die nach den drei Coordinatenaxen zerlegte Spannung in dem Puncte, von welchem man die Integrale anfangen lässt, als Constanten hinzuzufügen hat.

\emph{c}) Umgekehrt kann man mit Hülfe des Princips, dass bei jedem vom Anfange des Fadens an gerechneten Theile desselben die Kräfte an den Elementen mit den Spannungen am Anfange und Ende des Theils das Gleichgewicht halten, ganz leicht die Bedingungsgleichungen \Go{or-eq-1909-4S}{(4*)} herleiten. Denn, um dieses nur für den Fall zu zeigen, wenn die Kräfte in einer und derselben Ebene wirken, so wird das gedachte Gleichgewicht nach \Go{or-1.1-s38}{§. 38} durch die drei Gleichungen bedingt:
\[\begin{gathered} \int Xds+U=0, \quad \int Yds+V=0, \\ \int xYds+xV-\int yXds-yU=0, \end{gathered}\]
wo \((U, V)\) die Spannung am unbestimmten Ende \((x, y)\) des Theils ist, die Spannung am bestimmten Anfange aber unter dem Zeichen \(\int\) mit begriffen ist. Werden nun hieraus \(U\) und \(V\) eliminirt, so kommt nach gehöriger Reduction die bereits erhaltene Gleichung:
\[\int dy\int Xds-\int dx\int Yds=0.\]

Dass die Spannung \((U, V)\) im Puncte \((x, y)\) in tangentialer Richtung wirkt, ist eine unmittelbare Folge aus diesen Gleichungen. Denn es verhält sich nach ihnen:
\[dx:dy=\int Xdx\Sic{90}:\int Yds=U:V.\]

\emph{d}) Jedes der drei Integrale \(\int Xds\), \(\int Yds\), \(\int Zds\) enthält eine willkürliche Constante. Die Gleichung für die Fadencurve in einer \NFolio{MB3}{410}Ebene enthält daher drei willkürliche Constanten, und die zwei von einander unabhängigen Gleichungen für die Curve im Raume begreifen fünf Constanten in sich.

Jene drei Constanten bei einer Curve in einer Ebene, so wie diese fünf bei einer Curve im Raume, lassen sich unter anderen dadurch bestimmen, dass man zwei Puncte, durch welche die Curve gehen soll, und die Länge des dazwischen begriffenen Stückes der Curve gegeben sein lässt. Denn soll eine Curve einen gegebenen Punct enthalten, so müssen, je nachdem die Curve eben ist, oder nicht, zwischen den Coordinaten des Punctes und den Constanten in der einen oder den zwei Gleichungen der Curve eine oder zwei Bedingungsgleichungen erfüllt sein; und die Forderung, dass der zwischen zwei gegebenen Puncten der Curve enthaltene Theil derselben von gegebener Länge sei, führt, die Curve mag eben sein, oder nicht, zu einer einzigen Gleichung zwischen der gegebenen Länge und den Constanten der Curve. Man hat daher in jedem der beiden Fälle eben so viel Gleichungen, als zu bestimmende Constanten.

\SecKey{1.2-s282}§. 282. Die Gleichungen für das Gleichgewicht am Faden wurden in \Go{or-1.2-s280}{§. 280} aus den Gleichungen \Go{or-eq-1904-1}{(1)} und \Go{or-eq-1906-2}{(2)} durch Elimination der Spannung hergeleitet. Diese Elimination kann aber nicht allein, wie dort geschah, durch Integration, sondern auch durch Differentiation bewerkstelligt werden. Setzt man zu diesem Ende die Differentialquotienten
\[\EqKey{or-eq-1920-5}\frac{dx}{ds}=\xi, \quad \frac{dy}{ds}=\eta, \quad \frac{dz}{ds}=\zeta, \tag{5}\]
wo daher
\[\EqKey{or-eq-1920-6}\left\{\begin{aligned} &\xi^{2}+\eta^{2}+\zeta^{2}=0\Sic{91}, \\ &\xi d\xi+\eta d\eta+\zeta d\zeta=0, \end{aligned}\right. \tag{6}\]
so folgt aus \Go{or-eq-1904-1}{(1)} durch Differentiation: \(dU=Td\xi+\xi dT\), etc., und wenn man diese Werthe von \(dU\), \(dV\), \(dW\) in \Go{or-eq-1906-2}{(2)} substituirt:
\[\EqKey{or-eq-1920-2S}\left\{\begin{aligned} &Xds+Td\xi+\xi dT=0, \\ &Yds+Td\eta+\eta dT=0, \\ &Zds+Td\zeta+\zeta dT=0. \end{aligned}\right. \tag{2*}\]

Um nun zuerst aus diesen Gleichungen \(T\) und \(dT\) mit einem Male zu eliminiren, multiplicire man sie resp. mit den Coëfficienten \(l\), \(m\), \(n\), addire sie und bestimme die Coëfficienten so, dass
\[\left\{\begin{aligned} &l\xi+m\eta+n\zeta=0, \\ &ld\xi+md\eta+nd\zeta=0, \end{aligned}\right. \tag{\emph{a}}\]
so ist auch
\[lX+mY+nZ=0. \tag{\emph{b}}\] \NFolio{MB3}{411}Aus (\emph{a}) aber folgt
\[l:m:n=\eta d\zeta-\zeta d\eta:\zeta d\xi-\xi d\zeta:\xi d\eta-\eta d\xi,\]
mithin
\[\EqKey{or-eq-1921-7}X(\eta d\zeta-\zeta d\eta)+Y(\zeta d\xi-\xi d\zeta)+Z(\xi d\eta-\eta d\xi)=0, \tag{7}\]
eine von der Spannung freie Gleichung, welche zu erkennen gibt, \emph{dass die Richtung der Kraft \((X, Y, Z)\) oder \(P\) in der Krümmungsebene der Fadencurve liegen muss.} Denn nehmen wir den Punct \((x, y, z)\) zum Anfangspuncte der Coordinaten, so geht diese Ebene durch die drei auf einander folgenden Puncte der Curve: \((0, 0, 0)\), \((dx, dy, dz)\) oder \((\xi ds, \eta ds, \zeta ds)\) und \((2dx+d^{2}x, 2dy+d^{2}y, 2dz+d^{2}z)\) oder \((2\xi ds+d\xi ds+\xi d^{2}s, \ldots)\). Setzen wir daher die Gleichung der durch den jetzigen Anfangspunct gehenden Krümmungsebene:
\[lu+mv+nw=0,\]
wo \(u\), \(v\), \(w\) die Coordinaten bezeichnen, so muss sein:
\[\begin{gathered} l\xi ds+m\eta ds+n\zeta ds=0, \\ l[\xi(2ds+d^{2}s)+d\xi ds]+\ldots=0; \end{gathered}\]
und diese zwei Gleichungen lassen sich, wie man augenblicklich wahrnimmt, auf die Gleichungen (\emph{a}) reduciren. Der Gleichung (\emph{b}) zufolge ist aber auch die Richtung von \((X, Y, Z)\) in dieser Ebene begriffen.

Der statische Grund, aus welchem die Kraft \(P\) in der Krümmungsebene enthalten sein muss, liegt begreiflich darin, dass die Krümmungsebene des Elementes \(ds\) durch die zwei an den Anfangs- und Endpunct des Elementes gelegten Tangenten bestimmt wird, und dass mit den zwei nach diesen Tangenten wirkenden Spannungen des Elementes die Kraft \(Pds\) das Gleichgewicht hält.

Ausser der Gleichung \Go{or-eq-1921-7}{(7)} kann man aus \Go{or-eq-1920-2S}{(2*)} noch eine von \(T\) und \(dT\) freie Gleichung erhalten, indem man daraus \(T\) und \(dT\) einzeln bestimmt und alsdann den Werth von \(dT\) dem Differentiale des Werthes von \(T\) gleich setzt. Die auf diese Weise sich ergebende Gleichung enthält daher noch die Differentiale von \(X\), \(Y\), \(Z\); sie vertritt in Verbindung mit \Go{or-eq-1921-7}{(7)} die Stelle der zwei Integralgleichungen \Go{or-eq-1907-4}{(4)}.

\SecKey{1.2-s283}§. 283. \Sp{Zusätze}. \emph{a}) Um die Werthe von \(T\) und \(dT\) aus den drei Gleichungen \Go{or-eq-1920-2S}{(2*)} zu finden, hat man jedesmal nur zwei der letzteren zu berücksichtigen nöthig. Sollen aber diese Werthe zugleich eine symmetrische Form haben, so kann man folgendergestalt verfahren. Man multiplicire die Gleichungen \Go{or-eq-1920-2S}{(2*)} resp. mit \(\xi\), \(\eta\), \(\zeta\) und addire sie, so kommt mit Anwendung von \Go{or-eq-1920-5}{(5)} und \Go{or-eq-1920-6}{(6)}:
\[\EqKey{or-eq-1924-8}Xdx+Ydy+Zdz+dT=0. \tag{8}\]

\NFolio{MB3}{412}Ebenso findet sich durch Addition derselben Gleichungen, nachdem man sie zuvor mit \(d\xi\), \(d\eta\), \(d\zeta\) multiplicirt hat:
\[(Xd\xi+Yd\eta+Zd\zeta)ds+T(d\xi^{2}+d\eta^{2}+d\zeta^{2})=0,\]
oder wenn \(r\) den Krümmungshalbmesser bezeichnet:
\[Xd\xi+Yd\eta+Zd\zeta+T\frac{ds}{r^{2}}=0; \tag{9}\]
denn bekanntlich ist
\[r=\frac{ds}{\sqrt{d\xi^{2}+d\eta^{2}+d\zeta^{2}}}\text{ \FnM{or4}}.\]\par\nobreak \FnT{or4}{Diese Formel für den Krümmungshalbmesser dürfte sich am Einfachsten also beweisen lassen. --- Seien \(ds\) und \(ds'\) zwei nächstfolgende, und daher ihrer Länge nach höchstens um ein unendlich Kleines der zweiten Ordnung verschiedene Curvenelemente. Man denke sich dieselben als geradlinig und nenne \(\omega\) den unendlich kleinen Winkel, den \(ds'\) mit der Verlängerung von \(ds\) macht, so ist, wie man weiss, \(r=\frac{ds}{\omega}\). Man beschreibe hierauf um den Anfangspunct der Coordinaten, als Mittelpunct, mit einem Halbmesser \(=1\), eine Kugel und lege durch ihren Mittelpunct mit \(ds\) und \(ds'\) zwei Parallelen, welche die Kugelfläche in \(S\) und \(S'\) treffen, so ist \(SS'=\omega\). Da nun nach Gleichung \text{\Go{or-eq-1920-5}{(5)}} des \text{\Go{or-1.2-s282}{§. 282}} \(\xi\), \(\eta\), \(\zeta\) die Cosinus der Winkel sind, welche das Element \(ds\) mit den Coordinatenaxen bildet, so sind \(\xi\), \(\eta\), \(\zeta\) zugleich die Coordinaten von \(S\), und ebenso \(\xi+d\xi\), \(\eta+d\eta\), \(\zeta+d\zeta\) die Coordinaten von \(S'\), folglich \(\omega=SS'=\sqrt{d\xi^{2}+d\eta^{2}+d\zeta^{2}}\), woraus obenstehender Ausdruck für \(r\) hervorgeht.}

\emph{b}) Berechnet man aus \Go{or-eq-1920-2S}{(2*)} noch die Quadrate von \(X\), \(Y\), \(Z\) und addirt sie, so kommt:
\[(X^{2}+Y^{2}+Z^{2})ds^{2}=T^{2}(d\xi^{2}+d\eta^{2}+d\zeta^{2})+dT^{2},\]
oder einfacher, weil \(X^{2}+Y^{2}+Z^{2}=P^{2}\), und mit Einführung von \(r\):
\[\EqKey{or-eq-1926-10}P^{2}=\frac{T^{2}}{r^{2}}+\frac{dT^{2}}{ds^{2}}. \tag{10}\]

\emph{c}) Weil \(X\), \(Y\), \(Z\) gleich \(P\) resp. multiplicirt in die Cosinus der Winkel, welche die Richtung von \(P\) mit den Coordinatenaxen macht, und weil \(dx\), \(dy\), \(dz\) gleich \(ds\) resp. multiplicirt in die Cosinus der Winkel von \(ds\) mit denselben Axen, so ist, wenn \(\varphi\) den Winkel von \(P\) mit \(ds\) bezeichnet: \(Xdx+Ydy+Zdz=P\cos\varphi ds\). Hiermit reducirt sich die Gleichung \Go{or-eq-1924-8}{(8)} auf
\[\EqKey{or-eq-1927-11}P\cos\varphi ds+dT=0, \tag{11}\]
und wenn wir den hieraus fliessenden Werth von \(dT\) in \Go{or-eq-1926-10}{(10)} substituiren und die Wurzel ausziehen:
\[\EqKey{or-eq-1927-12}P\sin\varphi=\frac{T}{r}. \tag{12}\]

\emph{d}) Aus \Go{or-eq-1927-11}{(11)} und \Go{or-eq-1927-12}{(12)} folgt nach Wegschaffung von \(T\):
\NFolio{MB3}{413}\[Pr\sin\varphi+\int P\cos\varphi ds=0. \tag{13}\]

\emph{Diese Gleichung und die Gleichung \Go{or-eq-1921-7}{(7)}, oder der Satz, dass die Richtung der Kraft überall in der Krümmungsebene der Fadencurve liegen muss, enthalten demnach ebenfalls sämmtliche Bedingungen für das Gleichgewicht des Fadens.}

\emph{e}) Man sieht leicht, wie man zu den sehr einfachen Gleichungen \Go{or-eq-1927-11}{(11)} und \Go{or-eq-1927-12}{(12)} auch unmittelbar gelangen kann. Sind nämlich \(C_{\prime}C\) und \(CC'\) (vergl. \Go{or-fig-MB3_406.78}{Fig. 78} auf p. 406) zwei auf einander folgende Elemente des Fadens und bezeichnet man den unendlich kleinen Winkel von \(C_{\prime}C\) mit \(CC'\) durch \(\omega\), so müssen an \(C\) in der Ebene \(C_{\prime}CC'\) die drei Kräfte \(Pds\), \(T\), \(T'\), deren Richtungen mit \(CC'\) resp. die Winkel \(\varphi\), \(180^{\circ}+\omega\), \(0\) machen, im Gleichgewichte sein. Dies führt zu den zwei Gleichungen:
\[\begin{aligned} &P\cos\varphi ds-T\cos\omega+T'=0, \\ &P\sin\varphi ds-T\sin\omega=0, \end{aligned}\]
welche mit der Bemerkung, dass \(T\cos\omega\) von \(T\) nur um ein unendlich Kleines der zweiten Ordnung verschieden ist, und dass
\[ds:\sin\omega=ds:\omega=r,\]
in \Go{or-eq-1927-11}{(11)} und \Go{or-eq-1927-12}{(12)} übergehen.

\emph{f}) In dem besonderen Falle, wenn jede Kraft \(Pds\) auf ihrem Elemente normal, also \(\varphi\) immer gleich \(90^{\circ}\) ist, wird nach \Go{or-eq-1927-11}{(11)}
\[dT=0,\]
und nach \Go{or-eq-1927-12}{(12)}
\[P=T:r,\]
also \(T\) constant, und \(P\) umgekehrt dem \(r\) proportional, --- beides übereinstimmend mit den schon oben (\Go{or-1.2-s279}{§. 279}) für diesen Fall erhaltenen Resultaten.

Setzen wir umgekehrt \(dT=0\), so folgt aus \Go{or-eq-1927-11}{(11)} \(\varphi=90^{\circ}\), und aus \Go{or-eq-1927-12}{(12)} \(P=T:r\), d. h. \(P\) ist auf der Fadencurve normal und im umgekehrten Verhältnisse mit \(r\). Hieraus fliesst folgender für die analytische Geometrie bemerkenswerthe Lehrsatz:

\emph{Sind \(x\), \(y\), \(z\) die rechtwinkligen Coordinaten einer Curve im Raume, und \(X\), \(Y\), \(Z\) solche Functionen von \(x\), \(y\), \(z\), dass den Gleichungen}
\[\begin{gathered} Xdx+Ydy+Zdz=0, \\ \frac{dx}{\int Xds}=\frac{dy}{\int Yds}=\frac{dz}{\int Zds} \end{gathered}\]
\emph{Genüge geschieht, so hat eine durch den Punct \((x, y, z)\) der Curve gelegte gerade Linie, von welcher \(X\), \(Y\), \(Z\) die rechtwinkligen Projectionen auf die drei Coordinatenebenen\Sic{92} sind, die Richtung des Krümmungshalbmessers \NFolio{MB3}{414}daselbst und ist ihrer Länge nach demselben umgekehrt proportional, welche daher, wenn \(a\) eine gewisse, noch zu bestimmende Constante bezeichnet, \(=a:\sqrt{X^{2}+Y^{2}+Z^{2}}\) ist.}

Ist die Curve in einer Ebene enthalten, und lässt man diese die Ebene der \(x\), \(y\) sein, so werden \(z\) und \(Z\) Null, und die vorigen Gleichungen reduciren sich auf
\[\begin{gathered} Xdx+Ydy=0, \\ dx\int Yds=dy\int Xds. \end{gathered}\]

Man setze nun \(X=-P\frac{dy}{ds}\), so wird wegen der ersteren dieser Gleichungen \(Y=P\frac{dx}{ds}\), mithin \(P=\sqrt{X^{2}+Y^{2}}\), und die letztere verwandelt sich in:
\[dx\int Pdx+dy\int Pdx\Sic{93}=0.\]

Diese einfache Gleichung besitzt demnach die merkwürdige Eigenschaft, dass der durch sie bestimmte Werth von \(P\) umgekehrt dem Krümmungshalbmesser der ebenen Curve proportional ist, von welcher \(x\) und \(y\) die rechtwinkligen Coordinaten sind\Fn{Dies lässt sich auch leicht geradezu darthun. Sei zu dem Ende \(dy=pdx\), so wird die Gleichung \[-\int Pdx=p\int Ppdx\] und wenn man differentiirt: \[-Pdx=dp\int Ppdx+Pp^{2}dx.\] Bringt man diese Gleichung unter die Form \[\frac{Ppdx}{\int Ppdx}=-\frac{pdp}{1+p^{2}}\] und integrirt dann wiederum, so kommt: \[\log\int Ppdx=\log C-\frac{1}{2}\log(1+p^{2}),\] wo \(\log C\) die hinzuzufügende Constante ist. Eine abermalige Differentiation der letzteren Gleichung, nachdem sie vorher auf die Form \[\int Ppdx=\frac{C}{\sqrt{1+p^{2}}}\] gebracht worden, gibt endlich \[-\frac{C}{P}=(1+p^{2})^{\frac{3}{2}}\frac{dx}{dp}.\] \NPar Dieser dem \(P\) umgekehrt proportionale Ausdruck ist aber bekanntlich der des Krümmungshalbmessers.}.

\SecKey{1.2-s284}§. 284. Untersuchen wir noch die Bedingungen des Gleichgewichtes, wenn der in allen seinen Theilen der Wirkung von Kräften unterworfene Faden \Sp{nicht mehr frei}, wie in den vorigen §§., \NFolio{MB3}{415}sondern \Sp{auf einer gegebenen Fläche beweglich} ist. Alsdann wirkt auf jedes Element \(ds\) desselben ausser der Kraft \(Pds\) noch der Druck der Fläche. Dieser Druck ist auf der Fläche rechtwinklig, und kann, da er der Länge des Elementes gleichfalls proportional ist, gleich \(Rds\) gesetzt werden. Man kann daher aus den obigen für das Gleichgewicht eines freien Fadens gegebenen Formeln sogleich die für den jetzigen Fall herleiten, indem man statt \(Pds\) die Resultante von \(Pds\) und \(Rds\) setzt.

Ist nun \(F=0\) die Gleichung für die gegebene Fläche, so sind \(\frac{dF}{dx}\), \(\frac{dF}{dy}\), \(\frac{dF}{dz}\) den Cosinus der Winkel, welche die Normale der Fläche, also die Richtung von \(Rds\), mit den Axen der \(x\), \(y\), \(z\) macht, proportional. Diese partiellen Differentialquotienten, dividirt durch die Quadratwurzel aus der Summe ihrer Quadrate, sind mithin die Cosinus selbst, welche wir, als durch \(F\) bestimmte Functionen von \(x\), \(y\), \(z\), resp. gleich \(u\), \(v\), \(w\) setzen wollen. Die Kraft \(Rds\), nach den drei Axen zerlegt, gibt daher die Kräfte \(Ruds\), \(Rvds\), \(Rwds\) und die Gleichungen \Go{or-eq-1906-2}{(2)} in \Go{or-1.2-s280}{§. 280} werden damit:
\[\EqKey{or-eq-1938-14}\left\{\begin{aligned} &Xds+Ruds+d\left(T\frac{dx}{ds}\right)=0, \\ &Yds+Rvds+d\left(T\frac{dy}{ds}\right)=0, \\ &Zds+Rwds+d\left(T\frac{dz}{ds}\right)=0. \end{aligned}\right. \tag{14}\]

Eliminirt man aus diesen drei Gleichungen \(R\) und \(T\), --- am Vortheilhaftesten aber ist es, diese Elimination in jedem speciellen Falle besonders zu verrichten, --- so erhält man die Bedingungsgleichung des Gleichgewichtes. Sind \(X\), \(Y\), \(Z\) gegebene Functionen von \(x\), \(y\), \(z\), so lässt diese Gleichung in Verbindung mit der Gleichung für die Fläche die zum Gleichgewichte nöthige Curve des Fadens erkennen.

\SecKey{1.2-s285}§. 285. \Sp{Zusatz}. Aus der Gleichung für die Fläche: \(F=0\), folgt:
\[\frac{dF}{dx}dx+\frac{dF}{dy}dy+\frac{dF}{dz}dz=0,\]
mithin auch, weil \(u\), \(v\), \(w\) den partiellen Differentialquotienten von \(F\) nach \(x\), \(y\), \(z\) proportional sind:
\[udx+vdy+wdz=0.\]

Multiplicirt man daher die Gleichungen \Go{or-eq-1938-14}{(14)} resp. mit \(dx\), \(dy\), \(dz\) \NFolio{MB3}{416}und addirt sie hierauf, so kommt, wie in \Go{or-1.2-s283}{§. 283}, \emph{a}, bei einem freien Faden:
\[Xdx+Ydy+Zdz+dT=0.\]

Wenn folglich nur auf den Anfang und das Ende des über die Fläche gelegten Fadens ihn spannende Kräfte wirken, und daher \(X\), \(Y\), \(Z\) gleich Null sind, so ist auch \(dT=0\), d. h. \emph{die Spannung ist von einem Puncte des Fadens zum anderen constant.} In diesem Falle lassen sich die Gleichungen \Go{or-eq-1938-14}{(14)} also schreiben:
\[\EqKey{or-eq-1942-14S}Ruds=-Td\xi, \quad Rvds=-Td\eta, \quad Rwds=-Td\zeta, \tag{14*}\]
wo \(\xi\), \(\eta\), \(\zeta\) die in \Go{or-1.2-s282}{§. 282} angegebene Bedeutung haben. Es folgt hieraus:
\[u(\eta d\zeta-\zeta d\eta)+v(\zeta d\xi-\xi d\zeta)+w(\xi d\eta-\eta d\xi)=0.\]

Die durch den Punct \((x, y, z)\) gehende Gerade, deren Projectionen auf die Axen der \(x\), \(y\), \(z\) sich wie \(u\), \(v\), \(w\) verhalten, d. i. die Normale der Fläche im Puncte \((x, y, z)\), ist demnach in der Krümmungsebene der Fadencurve enthalten (\Go{or-1.2-s282}{§. 282}), oder mit anderen Worten: \emph{In jedem Puncte des Fadens ist seine Krümmungsebene auf der Fläche normal.}

Addirt man endlich die Quadrate der Gleichungen \Go{or-eq-1942-14S}{(14*)}, so erhält man, weil \(u\), \(v\), \(w\) die Cosinus der drei Winkel einer Geraden mit den Coordinatenaxen sind, und daher \(u^{2}+v^{2}+w^{2}=1\) ist:
\[R^{2}=\frac{T^{2}(d\xi^{2}+d\eta^{2}+d\zeta^{2})}{ds^{2}}=\frac{T^{2}}{r^{2}}\text{ (§. 283, \emph{a})},\]
d. h. \emph{der Druck der Fläche ist der Spannung, dividirt durch den Krümmungshalbmesser, gleich}, --- Alles übereinstimmend mit den schon in \Go{or-1.2-s272}{§. 272} und \Go{or-1.2-s273}{§. 273} gefundenen Resultaten.

\SecKey{1.2-s286}§. 286. Die Kraft \(P\) in dem Ausdrucke \(Pds\) ist, wie bereits erinnert worden (\Go{or-1.2-s274}{§. 274}, \emph{b}), die Resultante von Kräften, welche auf eine Linie, deren Länge gleich \(1\), nach parallelen Richtungen wirken, dergestalt, dass jedes Element der Linie, welches mit dem Elemente \(ds\) des Fadens gleiche Länge hat, von derselben Kraft, wie dieses \(ds\), afficirt wird. Da aber in der Wirklichkeit jedes Element des Fadens ein kleiner \Sp{physischer Körper} ist und, als solcher, eine gewisse \Sp{Masse} hat, und da die Schwerkraft und die anderen in der Natur vorkommenden Kräfte sich über alle Theilchen eines Körpers, der Masse der Theilchen proportional, verbreiten, so pflegt man die auf ein Fadenelement wirkende Kraft dadurch zu bestimmen, dass man die Stärke der Kraft bei einer Masse gleich \(1\) angibt, also annimmt, dass an einem Körper, dessen Masse gleich \(1\), auf jedes Theilchen, dessen Masse der des Fadenelementes gleich ist, eine \NFolio{MB3}{417}eben so grosse Kraft, als auf dieses Element, nach paralleler Richtung wirke, und von allen diesen parallelen Kräften die Resultante bestimmt.

Hat nun die Kraft \(P\) diese letztere Bedeutung, so muss man sie, um ihre Wirkung auf das Element \(ds\) zu erhalten, in die Masse des Elements multipliciren. Letztere ist, wenn die \Sp{Dichtigkeit} des Elements gleich \(\varrho\), und der auf seiner Länge rechtwinklige Durchschnitt gleich \(\varepsilon\) gesetzt wird, gleich \(\varrho\varepsilon ds\), und folglich \(P\varrho\varepsilon ds\) der dann statt des vorigen \(Pds\) zu substituirende Ausdruck. Auf gleiche Art hat man statt der vorigen \(X\), \(Y\), \(Z\) dieselben Grössen, noch mit \(\varrho\varepsilon\) multiplicirt, zu setzen. Dabei sind \(\varrho\) und \(\varepsilon\), als von einem Puncte des Fadens zum anderen im Allgemeinen veränderliche Grössen, Functionen der von seinem Anfangspuncte bis zum Puncte \((x, y, z)\) gerechneten Länge \(s\) des Fadens, also auch Functionen von \(x\), \(y\), \(z\) selbst.

\ShortRule
\Head{\HeadMark{1.2-h1948}{Von der Kettenlinie}Von der Kettenlinie.}
\SecKey{1.2-s287}§. 287. Die bisher vorgetragene allgemeine Theorie des Gleichgewichtes an einem vollkommen biegsamen Faden wollen wir jetzt auf den einfachen Fall anwenden, \emph{wenn sämmtliche auf die Elemente des Fadens wirkende Kräfte einander parallel sind, der Faden selbst aber nur mit seinen beiden Endpuncten befestigt, sonst frei beweglich ist.} Man lege zu dem Ende das Coordinatensystem so, dass die Axe der \(y\) parallel mit den Kräften wird, so ist durchweg \(X=0\), \(Z=0\), folglich \(\int Xds=A\), \(\int Zds=C\), wo \(A\) und \(C\) noch zu bestimmende Constanten bedeuten, und man erhält nach den Formeln \Go{or-eq-1907-4}{(4)} in \Go{or-1.2-s280}{§. 280}:
\[\frac{dx}{A}=\frac{dy}{\int Yds}=\frac{dz}{C}.\]
Hieraus fliesst durch nochmalige Integration
\[Az=Cx+D,\]
d. h. \emph{die Fadencurve ist in einer mit der Axe der \(y\), also mit den Kräften parallelen Ebene enthalten.} Werde diese Ebene zu der Ebene der \(x\), \(y\) genommen. Weil \(z=0\) die Gleichung der letzteren ist, so werden damit \(C=0\) und \(D=0\), und wir haben nur noch die Gleichung
\[\frac{dx}{A}=\frac{dy}{\int Yds}\text{ oder }\int Yds=Ap,\text{ wo }p=\frac{dy}{dx},\]
zu berücksichtigen, woraus sich, wenn \(Y\), als Function von \(x\) und \(y\), gegeben ist, die Gleichung für die Fadencurve, und umgekehrt, wenn letztere gegeben ist, die Function \(Y\) finden lässt.

\NFolio{MB3}{418}Die Spannung \(T\) des Fadens im Puncte \((x, y)\) ist aus den zwei mit den Axen der \(x\) und \(y\) parallelen Theilen \(U=-\int Xds=-A\) und \(V=-\int Yds=-Ap\) zusammengesetzt (\Go{or-1.2-s280}{§. 280}), mithin
\[T=-A\sqrt{1+p^{2}}=-A\frac{ds}{dx}.\]

Die Spannung ist daher in jedem Puncte umgekehrt dem Sinus des Winkels proportional, den die den Faden daselbst Berührende mit der Axe der \(y\), d. i. mit der Richtung der Kräfte macht.

Sind demnach \(NK\) und \(N'K'\) (vergl. \Go{or-fig-MB3_418.79}{Fig. 79}) zwei an zwei Puncte \(N\) und \(N'\) des Fadens gelegte Tangenten und schneiden dieselben eine mit den Kräften parallel gezogene Gerade \(IKK'\) in \(K\) und \(K'\), sich selbst aber in \(L\), so verhalten sich die Spannungen in \(N\) und \(N'\), wie die Sinus von \(IK'N'\) und \(IKN\), also auch wie \(KL\) und \(K'L\), d. h.:

\emph{Zwei einen Faden, der unter Einwirkung paralleler Kräfte im Gleichgewichte ist, berührende Seiten eines Dreiecks, dessen dritte Seite mit den Kräften parallel ist, verhalten sich wie die Spannungen des Fadens in den Berührungspuncten.}

\Figs{\OneFig{MB3_418.79}{79}}
\SecKey{1.2-s288}§. 288. Der in der Wirklichkeit am häufigsten vorkommende und am meisten interessirende Fall ist derjenige, wenn der Faden überall gleiche Dicke und Dichtigkeit hat, und wenn die auf ihn wirkende Kraft die Schwerkraft ist. Die unter diesen Umständen vom Faden gebildete Curve heisst vorzugsweise \Sp{die Kettenlinie}. Da die Schwerkraft nach verticaler Richtung von oben nach unten auf gleiche Massen gleiche Wirkung ausübt, so ist, wenn wir ihre Wirkung auf einen Fadentheil, dessen Länge gleich \(1\) ist, oder das Gewicht dieses Theils, \(g\) nennen, \(g\) eine constante Grösse, und wir haben, wenn wir die positive Richtung der Axe der \(y\) vertical, von unten nach oben gehend, annehmen, \(Y=-g\) zu setzen. Hiermit wird \(\int Yds=-gs+B\), und die obige Bedingungsgleichung geht über in:
\[-gs+B=Ap.\]

Von welchem Puncte aus die Fadenlänge, nach der einen Seite zu positiv, nach der anderen negativ, gerechnet wird, ist noch willkürlich. Werde hierzu derjenige Punct \(S\) (vergl. \Go{or-fig-MB3_419.80}{Fig. 80}) genommen, in welchem die Tangente der Curve horizontal, also \(p=0\) ist. \NFolio{MB3}{419}Weil hiernach \(s\) und \(p\) zugleich Null werden sollen, so wird auch die Constante \(B=0\), und die Gleichung reducirt sich auf
\[hs=p,\]
wenn man noch \(-\frac{g}{A}=h\) setzt.

Dies ist demnach die Gleichung der Kettenlinie, und zwar in der möglich einfachsten Form. Sie besteht zwischen den\Sic{94} von \(S\) aus gerechneten Bogen \(s\) und der trigonometrischen Tangente \(p\) des Winkels, den die an die Curve gelegte Berührende mit der horizontalen Axe der \(x\) macht. Da der Gleichung zufolge je zwei einander gleichen, aber entgegengesetzten Werthen von \(s\) auch gleiche und entgegengesetzte Werthe von \(p\) zugehören, so leuchtet ein, dass die Curve von einer durch \(S\) gelegten Verticale in zwei symmetrische Hälften getheilt wird, und dass daher \(S\) in derselben Bedeutung, wie bei anderen geometrischen Curven, der \Sp{Scheitel} der Kettenlinie ist.

\Figs{\OneFig{MB3_419.80}{80}}
Durch Worte ausgedrückt, würde hiernach die Gleichung \(hs=p\) also lauten:

\emph{Jeder von dem Scheitel an gerechnete Bogen einer Kettenlinie ist der trigonometrischen Tangente des Winkels proportional, welchen die an den Endpunct des Bogens gelegte Berührende mit der Berührenden am Scheitel macht.}

Da übrigens die Curve eines im Gleichgewichte befindlichen Fadens der Richtung, nach welcher die Kräfte wirken, stets ihre erhabene Seite zukehrt (vergl. \Go{or-1.2-s274}{§. 274}, \emph{e}), so ist die Kettenlinie nach unten zu erhaben, und der Scheitel \(S\), in welchem die Tangente horizontal liegt, muss der tiefste Punct der Linie sein.

\SecKey{1.2-s289}§. 289. Um die Kettenlinie construiren zu können, wollen wir noch ihre Gleichung zwischen den rechtwinkligen Coordinaten \(x\) und \(y\) entwickeln. Sei deshalb der Winkel der an die Curve im Puncte \((x, y)\) gelegten Tangente mit der Axe der \(y\) gleich \(\psi\), so ist
\[dx=ds.\sin\psi, \quad dy=ds.\cos\psi, \quad p=\operatorname{cotg}\psi.\]

Die Differentialgleichung \(hds=dp\) der vorigen Gleichung: \(hs=p\), wird damit:
\NFolio{MB3}{420}\[\frac{hdx}{\sin\psi}=\frac{hdy}{\cos\psi}=-\frac{d\psi}{\sin\psi^{2}},\]
folglich
\[hdx=-\frac{d\psi}{\sin\psi}, \quad hdy=-\frac{d\sin\psi}{\sin\psi^{2}},\]
woraus durch Integration
\[hx=-\log\operatorname{tang}\frac{1}{2}\psi+c, \quad hy=\frac{1}{\sin\psi}+c'\]
fliesst. Die Werthe der Constanten \(c\) und \(c'\) hängen von der Wahl des Anfangspunctes der Coordinaten ab. Man bestimme diesen, der Einfachheit willen, so, dass \(c\) und \(c'\) Null werden, dass also für \(\psi=90^{\circ}\), d. h. für den Scheitel, \(x=0\) und \(y=1:h\) wird, dass folglich der Anfangspunct \(O\) vertical unter dem Scheitel und von ihm um einen Abstand \(OS=1:h\) entfernt liegt. Hiermit werden die vorigen zwei Gleichungen:
\[hx=-\log\operatorname{tang}\frac{1}{2}\psi\text{ oder }\operatorname{tang}\frac{1}{2}\psi=e^{-hx},\]
wo \(e\) die Basis der natürlichen Logarithmen bedeutet, und
\[hy=1:\sin\psi=\frac{1}{2}(\operatorname{cotg}\frac{1}{2}\psi+\operatorname{tang}\frac{1}{2}\psi),\]
mithin, wenn man \(\psi\) eliminirt:
\[hy=\frac{1}{2}\left(e^{hx}+e^{-hx}\right),\]
oder in noch einfacherer Form:
\[hy=\cos(hx\sqrt{-1}).\]

Dies ist demnach die gesuchte Gleichung der Kettenlinie zwischen \(x\) und \(y\). Die Linie \(1:h\), --- denn \(h\) ist von der Dimension \(-1\) ---, drückt den \Sp{Parameter} der Curve aus. Die jetzige Axe der \(x\), also die Horizontale, welche um einen dem Parameter gleichen Abstand unter dem Scheitel liegt, wollen wir die \Sp{Directrix} der Kettenlinie nennen.

\SecKey{1.2-s290}§. 290. \Sp{Zusätze}. \emph{a}) Da sich in der erhaltenen Gleichung der Werth von \(y\) nicht ändert, wenn man den von \(x\) in den entgegengesetzten verwandelt, so bestätigt sich damit die obige Bemerkung (\Go{or-1.2-s288}{§. 288}), dass durch die Axe der \(y\) die Curve symmetrisch getheilt wird.

\emph{b}) Die Kettenlinie ist eine rectificirbare Curve. Denn man hat für den vom Scheitel anfangenden Bogen \(s\):
\[hs=p=\operatorname{cotg}\psi=\frac{1}{2}(\operatorname{cotg}\frac{1}{2}\psi-\operatorname{tang}\frac{1}{2}\psi),\]
also
\[hs=\frac{1}{2}\left(e^{hx}-e^{-hx}\right),\] \NFolio{MB3}{421}oder
\[hs=-\sqrt{-1}.\sin(hx\sqrt{-1}).\]

So wie daher, wenn man den Parameter zur Linieneinheit nimmt, die Ordinate \(y\) der Cosinus der imaginär genommenen Abscisse ist, so ist von derselben imaginären Grösse der Bogen \(s\) der imaginär und negativ genommene Sinus\Fn{Diese Bemerkung führt zu einer unzähligen Menge von Relationen bei der Kettenlinie; denn jede goniometrische Formel lässt sich damit in eine solche umwandeln. So folgt z. B. aus den Formeln, welche den Sinus und Cosinus des Unterschiedes zweier Bögen durch die Sinus und Cosinus der Bögen selbst ausdrücken, der Satz: \NPar Ist \(O\) (vergl. \Go{or-fig-MB3_419.80}{Fig. 80}) der unter dem Scheitel \(S\) liegende Punct der Directrix, \(M_1\) und \(N_1\) zwei beliebige andere Puncte der Directrix und \(P_1\) ein dritter Punct derselben, welcher so liegt, dass \(OP_1=M_1N_1\); sind ferner \(M\), \(N\), \(P\) die über \(M_1\), \(N_1\), \(P_1\) befindlichen Puncte der Kettenlinie, so ist: \[\begin{aligned} SO.SP&=SN.MM_1-SM.NN_1, \\ SO.PP_1&=MM_1.NN_1-SM.SN. \end{aligned}\] \NPar Ebenso entspricht der goniometrischen Formel: \(\cos a^{2}+\sin a^{2}=1\), die Gleichung: \(MM_1^{2}-SM^{2}=SO^{2}\), u. s. w.}.

Aus den durch \(x\) ausgedrückten Werthen von \(y\) und \(s\) folgt ferner:
\[h(y+s)=e^{hx}, \quad h(y-s)=e^{-hx},\]
und hieraus:
\[h^{2}(y^{2}-s^{2})=1,\]
d. h.

\emph{Das Quadrat eines vom Scheitel an gerechneten Bogens einer Kettenlinie ist dem Quadrate der Entfernung des Endpunctes des Bogens von der Directrix, vermindert um das Quadrat des Parameters, gleich.}

\emph{c}) Die Differentiation der letzterhaltenen Gleichung gibt:
\[ydy=sds\]
und weil
\[hsdx=dy\text{ (§. 288)},\]
so ist auch
\[hydx=ds\]
und
\[h\int ydx=s,\]
d. h.

\emph{Das Flächenstück, welches von einem Bogen einer Kettenlinie, den von den Endpuncten des Bogens auf die Directrix gefällten Perpendikeln und dem dazwischen enthaltenen Theile der Directrix begrenzt wird, ist dem Producte aus dem Bogen in den Parameter gleich, und daher dem Bogen selbst proportional.}

\SecKey{1.2-s291}\NFolio{MB3}{422}§. 291. Die Spannung \(T\) der Kettenlinie im Puncte \((x, y)\) ist \(=-A\sqrt{1+p^{2}}\) (\Go{or-1.2-s287}{§. 287}). Nach \Go{or-1.2-s288}{§. 288} ist aber \(A=-g:h\), und \(p=hs=\operatorname{cotg}\psi\) (\Go{or-1.2-s289}{§. 289}), folglich
\[T=\frac{g}{h}\sqrt{1+h^{2}s^{2}}=\frac{g}{h\sin\psi}=gy.\]

Im Scheitel ist \(s=0\), und daher die Spannung daselbst \(=g:h\). Bezeichnen wir sie mit \(\tau\), so wird
\[T^{2}=\tau^{2}+g^{2}s^{2}.\]

\emph{Die Spannung ist demnach im Scheitel am kleinsten, und der Unterschied der Quadrate der Spannungen im Scheitel und in irgend einem anderen Puncte der Kettenlinie ist dem Quadrate des Gewichtes des zwischen beiden Puncten begriffenen Theiles der Kette gleich.}

Die Richtigkeit dieser Gleichung erhellt auch schon daraus, dass alle Kräfte, welche auf einen vom Scheitel \(S\) (vergl. \Go{or-fig-MB3_419.80}{Fig. 80} auf p. 419) anfangenden Theil \(SM\) der Kettenlinie wirken, auch dann noch sich das Gleichgewicht halten, wenn sie parallel mit ihren Richtungen an einen und denselben Punct getragen werden. Diese Kräfte sind die Spannungen \(\tau\) und \(T\) in \(S\) und \(M\) und die Resultante \(gs\) aller Wirkungen der Schwerkraft auf den zwischen \(S\) und \(M\) enthaltenen Theil des Fadens. Die Richtungen von \(\tau\) und \(gs\) schneiden sich aber rechtwinklig; folglich etc.

Die andere Gleichung für die Spannung, \(T=gy\), gibt zu erkennen, \emph{dass die Spannung in irgend einem Puncte \(M\) der Kettenlinie dem Gewichte eines Theiles des Fadens gleich ist, welcher den Abstand des Punctes \(M\) von der Directrix zur Länge hat. Das Gleichgewicht des die Kettenlinie bildenden Fadens wird daher nicht unterbrochen, wenn man letzteren in \(M\) über eine unendlich kleine daselbst angebrachte Rolle führt und bis zu der Directrix frei herabhängen lässt.}

\emph{Ist folglich}, --- so können wir umgekehrt schliessen, --- \emph{ein über zwei unendlich kleine Rollen gelegter und mit beiden Enden frei herabhängender Faden im Gleichgewichte, so liegen die beiden Enden in einer Horizontalen, nämlich in der Directrix der vom mittleren Theile des Fadens zwischen den Rollen gebildeten Kettenlinie.}

\SecKey{1.2-s292}§. 292. \Sp{Zusätze}. \emph{a}) Eine unmittelbare Folgerung aus letzterem Satze ist, \emph{dass, wenn man einen in sich zurücklaufenden Faden über zwei unendlich kleine Rollen \(A\) und \(B\)} (vergl. \Go{or-fig-MB3_423.81}{Fig. 81}) \emph{hängt, die zwei Kettenlinien \(ASB\) und \(AS'B\), welche er somit bildet, eine gemeinschaftliche Directrix haben.} Denn lässt man von einer der beiden Rollen, \(A\), einen Faden frei herabhängen, von solcher Länge \NFolio{MB3}{423}\(AC\), dass sein Gewicht der Spannung im Puncte \(A\) des in sich zurücklaufenden Fadens gleich ist, so wird, weil \(A\) als gemeinschaftlicher Punct der beiden Kettenlinien zu betrachten ist, die durch \(C\) gelegte Horizontale \(CD\) sowohl der einen, als der anderen Kettenlinie, als Directrix zugehören.

\emph{b}) Sei \(D\) der Fusspunct des von der anderen Rolle \(B\) auf die gemeinschaftliche Directrix gefällten Perpendikels, und \(S\), \(S'\) die Scheitel der beiden Kettenlinien, so ist
\[CA^{2}-AS^{2}=DB^{2}-SB^{2}\]
gleich dem Quadrate des Parameters der Kettenlinie \(ASB\) (\Go{or-1.2-s290}{§. 290}, \emph{b}), und ebenso
\[CA^{2}-AS'^{2}=DB^{2}-S'B^{2};\]
folglich
\[(SB+AS)(SB-AS)=(S'B+AS')(S'B-AS').\]

\Figs{\OneFig{MB3_423.81}{81}}
Legt man nun durch die tiefere der beiden Rollen, welche \(A\) sei, eine Horizontale, die den Kettenlinien \(ASB\) und \(AS'B\) in \(U\) und \(U'\) begegne, so ist der Bogen \(AS=SU\) und \(AS'=S'U'\). Hiermit wird die letzterhaltene Gleichung:
\[ASB.UB=AS'B.U'B,\]
d. h.

\emph{Wird ein in sich selbst zurücklaufender Faden über zwei unendlich kleine Rollen gehängt, so verhalten sich die zwei von ihm gebildeten Kettenlinien ihrer Länge nach umgekehrt, wie die Theile derselben, welche oberhalb der durch die tiefere der beiden Rollen gezogenen Horizontale liegen.}

\emph{c}) So wie im Puncte \((x, y)\) der Kettenlinie die Spannung \(T=gy\) ist, so ist sie in irgend einem anderen Puncte \((x', y')\) der Linie, gleich \(gy'\), und daher, wenn letztere Spannung \(T'\) genannt wird:
\[T'-T=g(y'-y),\]
eine Gleichung, welche auch unmittelbar durch Integration der Gleichung \Go{or-eq-1924-8}{(8)} in \Go{or-1.2-s283}{§. 283} hervorgeht, wenn man darin, wie es hier der Fall ist, \(X=0\), \(Y=-g\), \(Z=0\) setzt. Sie drückt den Satz aus, dass der Unterschied zwischen den Spannungen in zwei Puncten des die Kettenlinie bildenden Fadens dem Gewichte eines Theiles desselben Fadens gleich ist, dessen Länge die Höhe des einen Punctes über den anderen misst.

\NFolio{MB3}{424}Dieser Satz lässt sich übrigens auch ohne Anwendung der bisher vorgetragenen Theorie durch folgende einfache Betrachtung darthun. --- Seien \(M\) und \(N\) (vergl. \Go{or-fig-MB3_419.80}{Fig. 80} auf p. 419) zwei Puncte einer Kettenlinie, \(M\) der tiefere, \(N\) der höhere, und \(L\) ein dritter Punct, welcher mit \(M\) in einer Verticalen und mit \(N\) in einer Horizontalen liegt. Man befestige in \(M\), \(N\) und \(L\) drei unendlich kleine Rollen und lege von \(L\) bis \(N\) einen geraden horizontalen Steg. Man führe hierauf den über \(N\) hinausgehenden Theil des Fadens über die Rolle \(N\) und den Steg \(NL\) bis \(L\), und den über \(M\) hinaus sich erstreckenden Theil des Fadens unter der Rolle \(M\) weg in verticaler Richtung gleichfalls bis \(L\) und verknüpfe ihn über der in \(L\) angebrachten Rolle mit dem ersten Theile, so dass man einen über drei Rollen gelegten, in sich zurücklaufenden Faden erhält. Ist nun dieser Faden, sich selbst überlassen, in Ruhe, --- denn eine continuirliche Bewegung desselben anzunehmen, streitet gegen die Unmöglichkeit einer solchen, --- so wird jeder seiner drei Theile noch die vorige Form haben. Vom Theile \(LN\) ist dieses für sich klar. Wäre ferner der frei von \(L\) bis \(M\) herabgehende Theil nicht geradlinig, sondern gekrümmt, so müsste, weil \(L\) und \(M\) in einer Verticalen liegen, ein Theil von \(LM\) seine hohle Seite nach unten zu kehren, welches wegen der nach unten zu gerichteten Schwerkraft nicht möglich ist. Der frei von \(M\) bis \(N\) sich erstreckende Theil wird daher noch die anfängliche Länge und damit auch die anfängliche Gestalt haben. Denn es darf wohl als Grundsatz zugestanden werden, dass es für einen schweren Faden von gegebener Länge, der mit seinen Enden in zwei Puncten aufgehängt wird, nur eine einzige Form gibt, unter welcher er im Gleichgewichte ist.

Da also der Fadentheil \(MN\) noch die anfängliche Form hat, so sind auch seine Spannungen in \(M\) und \(N\), welche \(T\) und \(T'\) heissen, dieselben geblieben. Nach \Go{or-1.2-s270}{§. 270} ist nun die Spannung in jedem Puncte von \(LN\), also auch in \(L\), eben so gross, als in \(N\) selbst, folglich gleich \(T'\). Denn die auf den Theil \(NL\) wirkende Schwerkraft wird von dem horizontalen Stege, auf welchem er liegt, aufgehoben und kann daher auf die Spannung keinen Einfluss äussern. Von der anderen Seite würde die Spannung in \(L\), so wie in jedem anderen Puncte von \(ML\), eben so gross, als in \(M\), mithin gleich \(T\) sein, wenn der Fadentheil \(ML\) keine Schwere hätte. Weil aber die Schwerkraft auf ihn gleichfalls einwirkt, so ist die Spannung in \(L\) der um das Gewicht von \(ML\) vermehrten Spannung in \(M\) gleich, also \(T'=T+g.ML\), wie zu erweisen war.

\emph{d}) Ist, wie in \Go{or-1.2-s291}{§. 291}, \(\tau\) die Spannung im Scheitel \(S\), \(T\) die Spannung in irgend einem anderen Puncte \(M\), und sind in Bezug auf \NFolio{MB3}{425}eine beliebige unterhalb \(S\) in der Ebene der Kettenlinie gezogene Horizontale, als Axe der \(x\), die Ordinaten von \(S\) und \(M\) gleich \(f\) und \(y\), so ist \(T-\tau=g(y-f)\). Es ist ferner, wenn der Bogen \(SM=s\) gesetzt wird: \(T^{2}=\tau^{2}+g^{2}s^{2}\). Die Elimination von \(T\) aus diesen zwei Gleichungen gibt:
\[[\tau+g(y-f)]^{2}=\tau^{2}+g^{2}s^{2},\]
oder einfacher, wenn man die horizontale Abscissenlinie so legt, dass \(gf=\tau\) wird:
\[y^{2}=f^{2}+s^{2}.\]

Da nun, wie soeben und in \Go{or-1.2-s291}{§. 291} gezeigt worden, die zwei Gleichungen für \(T\) sich geradezu aus der Natur der Kettenlinie, ohne Anwendung der Rechnung des Unendlichen, herleiten lassen, so sind wir damit eben so einfach zu der zwischen \(y\) und \(s\) bestehenden Gleichung der Kettenlinie selbst gelangt. Dass dabei \(f\) der im Obigen durch \(1:h\) ausgedrückte Parameter ist, bedarf keiner Erinnerung.

\emph{e}) Auch die Fundamentalgleichung \(hs=p\) (\Go{or-1.2-s288}{§. 288}) kann auf ganz elementare Weise hergeleitet werden. Da nämlich die Spannung \(T\), welche mit der Axe der \(y\) den Winkel \(\psi\) macht, die Resultante der Spannung \(\tau\) und der Kraft \(gs\) ist, wenn letztere beide nach den positiven Richtungen der Axen der \(x\) und der \(y\) wirkend angenommen werden, so hat man
\[T\sin\psi=\tau, \quad T\cos\psi=gs,\]
folglich
\[\cot\psi=\frac{gs}{\tau},\text{ d. i. }p=\frac{s}{f}=hs.\]

\emph{f}) Nach der Gleichung \Go{or-eq-1927-12}{(12)} in \Go{or-1.2-s283}{§. 283}, und weil \(P=-g\), \(\varphi=-\psi\) und \(T\sin\psi=\tau\) ist, hat man:
\[r=\frac{T}{P\sin\varphi}=\frac{T^{2}}{g\tau}=\frac{T^{2}}{h\tau^{2}}.\]

\emph{Die Kettenlinie besitzt daher noch die merkwürdige Eigenschaft, dass in jedem ihrer Puncte der Krümmungshalbmesser dem Quadrate der Spannung proportional ist.}

\emph{Im Scheitel, wo \(T=\tau\) ist, wird \(r=1:h\)}, d. h. \emph{der Krümmungshalbmesser im Scheitel ist dem Parameter gleich.}

\SecKey{1.2-s293}§. 293. \Sp{Aufgabe}. \emph{Ein gleichförmig schwerer Faden von gegebener Länge \(l\) wird mit seinen Enden an zwei gegebenen unbeweglichen Puncten \(M\) und \(N\)} (vergl. \Go{or-fig-MB3_419.80}{Fig. 80} auf p. 419) \emph{befestigt. Die Elemente der von ihm gebildeten Kettenlinie zu bestimmen.}

\Sp{Auflösung}. Die Linie ist in der durch \(M\) und \(N\) zu legenden Verticalebene enthalten. In Bezug auf ein rechtwinkliges Coordinatensystem in dieser Ebene, von welchem die Directrix der Kettenlinie \NFolio{MB3}{426}die Abscissenlinie, und der Punct \(O\) der Directrix, welcher vertical unter dem Scheitel \(S\) liegt, der Anfangspunct der Abscissen ist, in Bezug auf dieses System seien \(x\), \(y\) die Coordinaten von \(M\), und \(x+a\), \(y+b\) die Coordinaten von \(N\); sei ferner der Parameter der Kettenlinie gleich \(1:h\), und der Bogen \(SM=s\), also der Bogen \(SN=s+l\), wo die Bögen \(s\) und \(l\) positiv zu nehmen sind, wenn es ihre Projectionen auf die Axe der \(x\) sind. Alsdann ist nach \Go{or-1.2-s290}{§. 290}, \emph{b}, für den Punct \(M\):
\[\left\{\begin{aligned} &h(y+s)=e^{hx}, \\ &h(y-s)=e^{-hx}; \end{aligned}\right. \tag{\emph{a}}\]
und ebenso für den Punct \(N\):
\[\left\{\begin{aligned} &h(y+b+s+l)=e^{h(x+a)}, \\ &h(y+b-s-l)=e^{-h(x+a)}. \end{aligned}\right. \tag{\emph{b}}\]

Durch die gegebene gegenseitige Lage von \(M\) und \(N\) sind nun \(a\) und \(b\) gegeben; es sind nämlich die Coordinaten von \(N\) in Bezug auf ein System, dessen Anfangspunct \(M\), und dessen Abscissenlinie die durch \(M\) gelegte Horizontale in der durch \(MN\) gelegten Verticalebene ist. In Beziehung auf dasselbe System sind \(-x\) und \(-y\) die Coordinaten von \(O\), also \(-x\) und \(-y+(1:h)\) die Coordinaten des Scheitels. Indem wir daher aus den vier Gleichungen (\emph{a}) und (\emph{b}) den Bogen \(s\) eliminiren und die drei Unbekannten \(h\), \(x\), \(y\) durch die Gegebenen \(l\), \(a\), \(b\) ausdrücken, wird sich die Grösse und Lage der Kettenlinie bestimmen lassen, und damit unsere Aufgabe gelöst sein. Die hierzu nöthige Rechnung ist folgende.

Durch Subtraction der Gleichungen (\emph{a}) von (\emph{b}) folgt:
\[\left\{\begin{aligned} &h(b+l)=e^{hx}(e^{ha}-1), \\ &h(b-l)=e^{-hx}(e^{-ha}-1), \end{aligned}\right. \tag{\emph{c}}\]
und hieraus
\[h^{2}(l^{2}-b^{2})=e^{-ha}(e^{ha}-1)^{2},\]
oder wenn man
\[\text{(\emph{d})}\quad \frac{\sqrt{l^{2}-b^{2}}}{a}=c\text{ und }\text{(\emph{e})}\quad ah=z\]
setzt:
\[c=\frac{1}{z}(e^{\frac{1}{2}z}-e^{-\frac{1}{2}z}). \tag{\emph{f}}\]

Um hiernach die Unbekannte \(z\) aus der durch \(l\), \(a\), \(b\) gegebenen Grösse \(c\) zu finden, muss man entweder versuchsweise verfahren, oder eine Tafel construiren, welche für jeden Werth von \(c\) den zugehörigen für \(z\) gibt.

Hat man somit die transcendente Gleichung (\emph{f}) aufgelöst, so macht die Bestimmung der Gesuchten \(h\), \(x\) und \(y\) keine Schwierigkeit \NFolio{MB3}{427}mehr. Denn \(h\) findet sich alsdann aus (\emph{e}), \(x\) aus einer der Gleichungen (\emph{c}), und \(y\) aus der Gleichung \(2hy=e^{hx}+e^{-hx}\) (\Go{or-1.2-s289}{§. 289}), welche durch Addition der Gleichungen (\emph{a}) hervorgeht.

\SecKey{1.2-s294}§. 294. \Sp{Zusätze}. \emph{a}) Die Entwickelung der transcendenten Function von \(z\) in eine Reihe gibt:
\[1+\frac{z^{2}}{1.2.3.2^{2}}+\frac{z^{4}}{1.2.3.4.5.2^{4}}+\ldots\]

Zufolge der Gleichung (\emph{f}) muss daher \(c>1\), und mithin, wegen (\emph{d}), \(l^{2}>a^{2}+b^{2}\) sein, was auch schon daraus fliesst, dass \(\sqrt{a^{2}+b^{2}}\) die Sehne des Bogens \(l\) ist.

\emph{b}) Setzt man \(b=0\) und \(a=1\), so wird nach (\emph{d}) und (\emph{e}) \(l=c\) und \(h=z\). Die nach (\emph{f}) zu construirende Tafel gibt daher zunächst und unmittelbar den Parameter \(1:z\) einer Kettenlinie, deren Länge gleich \(c\) ist, und deren Aufhängepuncte, wegen \(b=0\), in einer Horizontalen sind und in einem Abstande \(a=1\) von einander liegen. Die Bestimmung des Parameters einer in irgend zwei Puncten aufgehängten Kette wird folglich immer auf den einfachen Fall zurückgebracht, wenn die Gerade durch die zwei Aufhängepuncte eine Horizontale ist.

\emph{c}) Ueberhaupt ersieht man aus den Gleichungen (\emph{d}), (\emph{e}) und (\emph{f}), dass der gesuchte Parameter \(1:h\) bloss von \(a\) und \(\sqrt{l^{2}-b^{2}}\) abhängig ist, und dass mithin die durch \(l\), \(a\), \(b\) bestimmte Kettenlinie denselben Parameter, als eine andere hat, deren Aufhängepuncte in einer Horizontalen um einen Abstand gleich \(a\) von einander entfernt liegen, und deren Länge gleich \(\sqrt{l^{2}-b^{2}}\) ist.

Werden daher mehrere gleichförmig schwere Fäden in einem Puncte \(P\) (vergl. \Go{or-fig-MB3_427.82}{Fig. 82}) befestigt und von da geradlinig bis zu Puncten \(\ldots\) \(N_{\prime}\), \(N\), \(N'\), \(N''\) \(\ldots\), die in einer Verticalen liegen, fortgeführt, und wird hierauf der Punct \(P\) in einer horizontalen Ebene näher an diese Verticale, etwa bis \(M\), gerückt, so haben die Kettenlinien, zu welchen sich nunmehr die Fäden krümmen, einander \Sp{gleiche Parameter} und sind daher, in unendlicher Ausdehnung gedacht, einander \Sp{gleich und ähnlich}. Denn schneidet die Horizontalebene, in welcher \(P\) und \(M\) liegen, die Verticale in \NFolio{MB3}{428}\(N\), so ist für die verschiedenen Kettenlinien \(a=MN\) und \(l^{2}-b^{2}=PN_{\prime}^{2}-NN_{\prime}^{2}=PN^{2}=PN'^{2}-NN'^{2}=\ldots\)

\Figs{\OneFig{MB3_427.82}{82}}
Von allen diesen Kettenlinien liegen übrigens die Scheitel gleichfalls in einer Kettenlinie, welche \(M\) zum Scheitel und denselben Parameter, wie die vorigen, aber eine umgekehrte Lage hat, so dass \(M\) die höchste Stelle einnimmt. Hiervon kann man sich durch eine sehr einfache, von der Natur der Kettenlinie ganz unabhängige, Betrachtung überzeugen. Wird nämlich der Bogen \(S_{\prime}TM\) einer Kettenlinie, von welcher \(S_{\prime}\) der Scheitel ist, in seiner Ebene um den Mittelpunct seiner Sehne \(S_{\prime}M\) halb herumgedreht, bis er in die Lage \(MSS_{\prime}\) kommt, so vertauschen \(S_{\prime}\) und \(M\) ihre Stellen, und der Scheitel ist nunmehr in \(M\). Beschreibt man folglich in der Ebene einer Kettenlinie \(S_{\prime}TM\) mit demselben Parameter eine zweite, welche die umgekehrte Lage der ersteren und irgend einen Punct \(M\) der ersteren zum Scheitel hat, so geht diese zweite durch den Scheitel \(S_{\prime}\) der ersteren.

\SecKey{1.2-s295}§. 295. Bei der im Obigen entwickelten allgemeinen Theorie des Gleichgewichtes eines Fadens wurde in \Go{or-1.2-s284}{§. 284} noch der Fall in Betracht gezogen, wenn der Faden nicht vollkommen frei beweglich ist, sondern auf einer unbeweglichen Fläche liegt. Um von den für diesen Fall entwickelten Formeln die Anwendung an einem leichten Beispiele zu zeigen, wollen wir einen gleichförmig schweren Faden auf einer gegen den Horizont geneigten Ebene liegend annehmen. Einfacherer Rechnung willen lasse man diese Ebene die Ebene der \(x\), \(y\) sein. Die Axe der \(x\) sei darin horizontal, also die Ebene der \(y\), \(z\) vertical, und der Winkel einer Verticalen mit der Fadenebene gleich dem Winkel der Verticalen mit der Axe der \(y\). Heisse \(\alpha\) dieser Winkel, wenn die verticale Richtung nach oben zu positiv genommen wird, und bezeichne \(-g\), wie im Vorigen, die Schwerkraft.

Die Schwerkraft, nach den Axen der \(x\), \(y\), \(z\) zerlegt, gibt hiernach die drei Kräfte: \(X=0\), \(Y=-g\cos\alpha\), \(Z=-g\sin\alpha\). Nun ist die Gleichung der Ebene der \(x\), \(y\), also der Fadenebene: \(z=0\), mithin (\Go{or-1.2-s284}{§. 284}) \(F=z\) und \(u=0\), \(v=0\), \(w=1\). Mit diesen Werthen für \(X\), \(Y\), \(Z\), \(u\), \(v\), \(w\) werden die dortigen Gleichungen:
\[\begin{gathered} d\left(T\frac{dx}{ds}\right)=0, \quad -g\cos\alpha.ds+d\left(T\frac{dy}{ds}\right)=0, \\ -g\sin\alpha.ds+Rds=0. \end{gathered}\]

Die zwei ersteren derselben sind einerlei mit denen, welche man findet, wenn der Faden nicht auf einer Fläche liegt, sondern frei ist, und die Axe der \(y\) eine verticale Lage hat, nur dass die Constante \NFolio{MB3}{429}\(g\) hier noch von dem Factor \(\cos\alpha\) begleitet ist. Von dem Werthe dieser Constanten ist aber nach \Go{or-1.2-s293}{§. 293} die Curvenform eines in zwei Puncten frei aufgehängten Fadens unabhängig, und wir schliessen daher:

\emph{Wird ein auf einer schiefen Ebene liegender gleichförmig schwerer Faden mit seinen Enden an zwei Puncten der Ebene befestigt, so ist die von ihm auf der Ebene gebildete Curve dieselbe Kettenlinie, welche er annimmt, wenn die Ebene durch Drehung um eine in ihr enthaltene Horizontale in eine verticale Lage gebracht, und damit ihre Einwirkung auf den Faden aufgehoben wird.}

Durch Drehung der Ebene um eine in ihr gezogene horizontale Axe wird also die Fadencurve nicht geändert, was auch schon daraus einleuchtet, dass in jedem Augenblicke der Drehung auf gleiche Elemente \(ds\) des Fadens gleiche und auf der Drehungsaxe normale Kräfte \(-g\cos\alpha.ds\) in der Ebene wirken. Aus demselben Grunde erhellt, dass bei jeder durch die Drehung hervorgebrachten Neigung der Ebene die (bei der verticalen Lage durch \(gy\) bestimmten) Spannungen in den verschiedenen Puncten des Fadens in den nämlichen Verhältnissen zu einander stehen, dass aber die Spannung in einem und demselben Puncte von einer Neigung zur anderen dem Sinus der Neigung gegen den Horizont, \((90^{\circ}-\alpha)\), proportional ist, und daher bei horizontaler Lage ganz verschwindet.

Endlich bemerke man noch, dass zufolge der dritten Gleichung die schiefe Ebene von jedem Curvenelemente \(ds\) einen auf ihr normalen Druck gleich dem Gewichte \(gds\) des Elementes, multiplicirt in den Cosinus der Neigung, erleidet.

\ShortRule
\Head{\HeadMark{1.2-h2012}{Siebentes Kapitel. Analogie zwischen dem Gleichgewichte an einem Faden und der Bewegung eines Punctes}Siebentes Kapitel.\NL Analogie zwischen dem Gleichgewichte an einem Faden und der Bewegung eines Punctes.}
\SecKey{1.2-s296}§. 296. Es dürfte gewiss schon von Manchem bemerkt worden sein, dass \Sp{zwischen dem Gleichgewichte an einem Faden und der Bewegung eines materiellen Punctes} in mehrfacher Beziehung Aehnlichkeit stattfindet; dass z. B. ebenso, wie ein Faden, auf den nur an seinen Enden Kräfte wirken, sich geradlinig \NFolio{MB3}{430}ausdehnt, auch ein Punct, auf den nur ein anfänglicher Stoss wirkt, geradlinig fortgeht; dass auf gleiche Art, wie ein über eine krumme Fläche gespannter Faden die kürzeste Linie bildet, die sich auf der Fläche von einem Puncte zum anderen ziehen lässt, auch ein auf einer Fläche durch einen Stoss in Bewegung gesetzter Punct die kürzeste Linie bei seiner Bewegung wählt, und dass, wie dort die Spannung, so hier die Geschwindigkeit von einem Puncte zum anderen constant ist; u. s. w. Gleichwohl erinnere ich mich nicht, eine Vergleichung dieser Theorien des Gleichgewichtes und der Bewegung irgendwo angestellt gefunden zu haben. Da indessen eine solche Vergleichung nicht nur an sich interessant ist, sondern auch die eine Theorie durch die andere, und namentlich die des Gleichgewichtes durch die der Bewegung, mir Gewinn zu ziehen scheint, so will ich in diesem Kapitel den zwischen beiden Theorien obwaltenden Zusammenhang näher entwickeln und zeigen, wie jeder Satz der einen seinen entsprechenden in der anderen hat.

\SecKey{1.2-s297}§. 297. Seien \(A_{\prime}A\), \(AA'\), \(A'A''\), \(\ldots\) (vergl. \Go{or-fig-MB3_430.83}{Fig. 83}) mehrere auf einander folgende Elemente eines Fadens, an welchem Kräfte sich das Gleichgewicht halten. Die auf die genannten Elemente wirkenden Kräfte seien resp. \(P_{\prime}.A_{\prime}A\), \(P.AA'\), \(P'.A'A''\), \(\ldots\) (\Go{or-1.2-s280}{§. 280}). Wegen der unendlichen Kleinheit der Elemente kann man sich diese Kräfte an beliebigen Puncten derselben angebracht vorstellen. Seien daher resp. \(A_{\prime}\), \(A\), \(A'\), \(\ldots\) die Angriffspuncte der Kräfte und \(A_{\prime}B_{\prime}\), \(AB\), \(A'B'\), \(\ldots\) ihre Richtungen. Endlich seien \(T_{\prime}\), \(T\), \(T'\), \(\ldots\) die Spannungen der Elemente \(A_{\prime}A\), \(AA'\), \(A'A''\), \(\ldots\).

\Figs{\OneFig{MB3_430.83}{83}}
Hiernach sind am Puncte \(A\) die Kräfte \(T_{\prime}\), \(P.AA'\) und \(T\) nach den Richtungen \(AA_{\prime}\), \(AB\) und \(AA'\) im Gleichgewichte, folglich die ersten zwei Kräfte nach den Richtungen \(A_{\prime}A\), \(BA\) gleichwirkend mit der dritten nach der Richtung \(AA'\). Bewegt sich daher ein als materieller Punct zu denkender Körper nach der Richtung \(A_{\prime}A\), und erhält er in \(A\) einen Stoss, welcher ihm nach der Richtung \(BA\) eine Geschwindigkeit ertheilt, die sich zu seiner Geschwindigkeit in \(A_{\prime}A\), wie \(T_{\prime}\) zu \(P.AA'\)\Sic{95} verhält, so wird er nach \(AA'\) mit einer der Spannung \(T\) proportionalen Geschwindigkeit fortgehen. Auf gleiche Art wird ihn ein neuer Stoss, den er in \(A'\) empfängt, und der ihm nach der Richtung \(B'A'\) eine Geschwindigkeit beibringt, die in demselben Verhältnisse, wie vorhin, mit \(P'.A'A''\) proportional ist, sich \NFolio{MB3}{431}nach \(A'A''\) mit einer der Spannung \(T'\) proportionalen Geschwindigkeit zu bewegen nöthigen u. s. w., so dass der Punct, wenn immer neue Stösse nach demselben Gesetze, wie die vorigen, auf ihn einwirken, ein Fadenelement nach dem anderen mit einer der Spannung überall proportionalen Geschwindigkeit beschreiben wird.

In welchen Verhältnissen die Längen der Elemente zu einander stehen sollen, hängt von unserer Willkür ab und hat auf das Endresultat keinen Einfluss. Zur Vereinfachung der Betrachtung wollen wir jedes Element der in ihm herrschenden Spannung, also auch der Geschwindigkeit, mit welcher es von dem Puncte beschrieben wird, proportional setzen. Alsdann sind die Zeitelemente, in denen sie beschrieben werden, einander gleich, gleich \(dt\), und die Stösse, welche jetzt proportional mit \(P.T\), \(P'.T'\), \(\ldots\) werden, folgen in gleichen Zeitintervallen, gleich \(dt\), auf einander, und lassen sich daher als die Wirkungen einer beschleunigenden, mit \(P.T\) proportionalen, Kraft ansehen.

Es ist aber, wenn \(Q\) diese beschleunigende Kraft in \(A\) genannt wird, \(Qdt\) die von ihr in dem ersten Zeitelemente ihrer Wirkung erzeugte Geschwindigkeit, und diese verhält sich nach dem Obigen zu der Geschwindigkeit des Körpers in \(A_{\prime}A\), welche \(v\) heisse, wie \(P.AA'=Pds\) zu \(T_{\prime}\) oder \(T\). Man hat daher:
\[\frac{Qdt}{v}=\frac{Pds}{T},\]
also, weil \(\frac{ds}{dt}=v\) ist,
\[Q=\frac{Pv^{2}}{T},\]
und
\[\frac{Q}{v}:P=v:T,\]
wonach aus der Kraft am Faden und seiner Spannung und aus der Geschwindigkeit des in der Fadencurve sich bewegenden Körpers die den letzteren beschleunigende Kraft gefunden werden kann.

Da nun, wenn die anfängliche Richtung und Geschwindigkeit der Bewegung eines Körpers und die beschleunigende Kraft gegeben sind, seine fernere Bahn und seine Geschwindigkeit in derselben vollkommen bestimmt sind, so schliessen wir:

\emph{Sind Kräfte, welche auf einen Faden seiner ganzen Länge nach wirken, im Gleichgewichte, so wird ein Körper, der sich in der Fadencurve zu bewegen anfängt, darin fortgehen, und seine Geschwindigkeit wird an jeder Stelle der Spannung daselbst proportional sein, wenn auf ihn nach einer der Kraft am Faden entgegengesetzten Richtung} \NFolio{MB3}{432}\emph{eine beschleunigende Kraft wirkt, die, durch die Geschwindigkeit dividirt, sich zur Kraft am Faden, wie die Geschwindigkeit zur Spannung verhält.}

\Sp{Zusatz}. Letztere Proportion lässt sich auch also ausdrücken: \emph{Es muss sich die beschleunigende Kraft zum Quadrate der Geschwindigkeit, wie die Kraft am Faden zur Spannung verhalten.} Je grösser also die Geschwindigkeit sein soll, desto grösser, und zwar im doppelten Verhältnisse grösser, muss die beschleunigende Kraft sein, --- so wie überhaupt der Satz gilt: dass, wenn ein Körper \(b\) sich in derselben Curve, wie ein anderer \(a\), bewegt, seine Geschwindigkeit aber in jedem Puncte das \(m\)-fache der Geschwindigkeit ist, welche \(a\) daselbst hat, die beschleunigende Kraft, welche \(b\) treibt, das \(mm\)-fache der auf \(a\) wirkenden Kraft ist.

\SecKey{1.2-s298}§. 298. Aus jedem Gleichgewichte zwischen Kräften, welche auf einen Faden wirken, lässt sich daher auf die Bewegung eines Körpers ein Schluss machen, indem man für die Curve des Fadens die Bahn des Körpers, für die Spannung des ersteren die Geschwindigkeit des letzteren und für die Kraft am ersteren die den letzteren beschleunigende Kraft, dividirt durch die Geschwindigkeit, setzt.

Das einfachste hierher gehörige Beispiel ist ein Faden, auf den nur an seinen Enden sich das Gleichgewicht haltende Kräfte wirken. So wie ein solcher die Gestalt einer geraden Linie annimmt, und seine Spannung in jedem Puncte von gleicher Grösse ist, so geht auch ein Körper, durch einen momentanen Stoss getrieben, in gerader Linie und mit constanter Geschwindigkeit fort.

So wie ferner ein Faden in jeder beliebigen Curvenform im Gleichgewichte ist und überall dieselbe Spannung \(T\) hat, wenn auf jeden seiner Puncte in der Richtung des Krümmungshalbmessers \(r\) von der hohlen nach der erhabenen Seite der Curve eine Kraft \(P=T:r\) wirkt (\Go{or-1.2-s279}{§. 279}), so bewegt sich auch ein Körper in irgend einer gegebenen Curve mit constanter Geschwindigkeit \(v\), wenn ihn in der Richtung des Krümmungshalbmessers \(r\) von der erhabenen nach der hohlen Seite eine beschleunigende Kraft \(Q\) treibt, von der Grösse, dass \(Q:v=v:r\), also \(Q=v^{2}:r\) ist.

Ein merkwürdiges Beispiel gewährt noch die vorzugsweise so genannte Kettenlinie. Da bei dieser die auf die einzelnen Puncte wirkenden Kräfte von gleicher Grösse und einander parallel sind, so wird sich ein Körper in einer Kettenlinie bewegen, wenn die beschleunigende Kraft \(Q\) sich parallel bleibt, und \(Q:v\) constant, also \(Q\) proportional mit \(v\) ist. Hieraus und aus den übrigen beim Gleichgewichte einer Kette vorkommenden Umständen folgern wir:

\NFolio{MB3}{433}\emph{Wird ein Körper von einer vertical nach oben gerichteten und seiner jedesmaligen Geschwindigkeit proportionalen beschleunigenden Kraft getrieben, so beschreibt er eine verticale Kettenlinie, deren Scheitel ihr tiefster Punct ist. Dabei ist die Geschwindigkeit des Körpers der Spannung der Kette, also der Secante des Winkels proportional, den eine die Curve Berührende mit dem Horizonte macht} (\Go{or-1.2-s287}{§. 287}).

Weil übrigens im Scheitel \(T=g:h\) ist (\Go{or-1.2-s291}{§. 291}), wo \(g\) die jetzt constante Kraft \(P\) ausdrückt, so ist im Scheitel der durch Bewegung erzeugten Kettenlinie: \(v=Q:vh\), folglich \(v^{2}:Q=1:h\), d. h. \emph{das Quadrat der Geschwindigkeit im Scheitel, dividirt durch die beschleunigende Kraft daselbst, gibt den Parameter der Kettenlinie.}

Sehr leicht kann man sich von diesen Resultaten auch durch unmittelbare Rechnung überzeugen. Man hat nämlich für die vorausgesetzte Kraft, wenn man ihre Richtung mit der Axe der \(y\) parallel annimmt, die Grundgleichungen:
\[\frac{d^{2}x}{dt^{2}}=0, \quad \frac{d^{2}y}{dt^{2}}=av=\frac{ads}{dt};\]
folglich, wenn man integrirt:
\[\frac{dx}{dt}=b, \quad \frac{dy}{dt}=as+c,\text{ und daher }v=\frac{bds}{dx},\]
woraus die Proportionalität der Geschwindigkeit mit der Secante der Neigung der Berührenden fliesst. Setzt man ferner \(c=0\), rechnet also den Bogen \(s\) von dem Puncte an, in welchem \(dy=0\), mithin die Berührende horizontal ist, so kommt:
\[\frac{dy}{dx}=\frac{as}{b}.\]

Dieses ist aber die Differentialgleichung einer Kettenlinie, deren Parameter gleich \(b:a\), und deren Scheitel ihr tiefster Punct ist (\Go{or-1.2-s288}{§. 288}). Weil daselbst \(dy=0\), und daher \(ds=dx\), also \(v=b\), so ist im Scheitel \(Q=a\frac{ds}{dt}=ab\), mithin \(v^{2}:Q=b:a\), also gleich dem Parameter, --- gleichfalls übereinstimmend mit dem Obigen.

\SecKey{1.2-s299}§. 299. Auf eben die Art, wie man vom Gleichgewichte eines Fadens zur Bewegung eines Körpers übergehen kann, lässt sich auch immer aus irgend einer krummlinigen Bewegung eines Körpers auf das Gleichgewicht eines ebenso gekrümmten Fadens schliessen. Denn so wie in \Go{or-1.2-s297}{§. 297} aus dem Gleichgewichte der auf den Punct \(A\) (vergl. \Go{or-fig-MB3_430.83}{Fig. 83} auf p. 430) nach den Richtungen \(AA_{\prime}\), \(AB\) und \(AA'\) wirkenden Kräfte \(T_{\prime}\), \(P.AA'\) und \(T\) gefolgert wurde, dass ein Körper, der sich nach \(A_{\prime}A\) mit einer Geschwindigkeit \(v_{\prime}=cT_{\prime}\) bewegt, und dem in \NFolio{MB3}{434}\(A\) nach der Richtung \(BA\) eine Geschwindigkeit \(Qdt=cP.AA'\) mitgetheilt wird, nach \(AA'\) mit einer Geschwindigkeit \(v=cT\) fortgeht, wo \(c\) eine Constante und \(dt\) das Zeitelement bezeichnet, in welchem der Körper das Raumelement \(AA'\) \((=vdt)\) zurücklegt: so kann auch umgekehrt daraus, dass \(v\) die Resultante der Geschwindigkeiten \(v_{\prime}\) und \(Qdt\) ist, auf das Gleichgewicht zwischen \(T_{\prime}\), \(P.AA'\) und \(T\) geschlossen werden. So wie ferner die Bewegung eines Körpers durch ihre anfängliche Richtung und Geschwindigkeit und durch die beschleunigende Kraft vollkommen bestimmt ist, so ist es auch die Gestalt eines Fadens und die Spannung in jedem Puncte desselben, wenn für eines seiner Elemente die Lage und die Spannung desselben, für alle aber die auf sie wirkenden Kräfte gegeben sind. Hiernach lässt sich der in \Go{or-1.2-s297}{§. 297} erhaltene Satz folgendergestalt umkehren:

\emph{Bewegt sich ein Körper, durch eine beschleunigende Kraft getrieben, so ist ein Faden in der vom Körper beschriebenen Curve im Gleichgewichte und seine Spannung an jeder Stelle der Geschwindigkeit des Körpers proportional, wenn ein Element des Fadens mit einem Elemente der Bahn des Körpers zusammenfällt, wenn die Kraft am Faden überall die entgegengesetzte Richtung der beschleunigenden Kraft hat, und wenn (\(PT:Q=T^{2}:v^{2}\), d. h.) das Product aus der Kraft am Faden in die Spannung zu der beschleunigenden Kraft in einem constanten Verhältnisse steht, welches dem Doppelten des constanten Verhältnisses der Spannung zur Geschwindigkeit gleich ist.}

So wissen wir z. B., dass ein Körper unter Einwirkung der constanten und vertical nach unten gerichteten Schwerkraft eine Parabel beschreibt, deren Scheitel ihr oberster Punct ist, dass die Geschwindigkeit in jedem Puncte der Parabel der Secante des Winkels proportional ist, den die daselbst an sie gezogene Berührende mit dem Horizonte macht, und dass das Quadrat der Geschwindigkeit im Scheitel, dividirt durch die Schwerkraft, dem halben Parameter der Parabel gleich ist.

\emph{Mithin wird auch ein Faden in der Gestalt einer verticalen Parabel, deren Scheitel ihr oberster Punct ist, im Gleichgewichte sein, wenn auf jeden seiner Puncte eine vertical nach oben gerichtete, der Spannung umgekehrt proportionale, Kraft wirkt. Dabei wird die Spannung jedes Elements proportional der Secante des Winkels des Elements mit dem Horizonte sein, und die Spannung im Scheitel, dividirt durch die Kraft im Scheitel, (\(T:P=v^{2}:Q\)), wird den halben Parameter geben.}

Wollen wir uns von diesen Resultaten unmittelbar überzeugen, so dürfen wir nur zu den Formeln in \Go{or-1.2-s287}{§. 287}
\NFolio{MB3}{435}\[\int Yds=A\frac{dy}{dx}\text{ und }T=-A\frac{ds}{dx}\]
zurückgehen, welche sich auf das Gleichgewicht eines Fadens beziehen, auf dessen Puncte mit der Axe der \(y\) parallele Kräfte \(Y\) wirken. Hiervon drückt schon die zweite Gleichung das Gesetz der Spannung aus. Da ferner nach der jetzigen Hypothese \(Y\) umgekehrt proportional mit \(T\) sein soll, so kommt, wenn wir demgemäss \(Y=a:T\) setzen:
\[A\frac{dy}{dx}=a\int\frac{ds}{T}=-\frac{a}{A}\int dx=-\frac{ax}{A}+B,\]
und nach nochmaliger Integration:
\[A^{2}y=C+ABx-\frac{1}{2}ax^{2},\]
oder
\[A^{2}y=-\frac{1}{2}ax^{2},\]
wenn wir den Punct der Curve, in welchem \(dy:dx=0\) ist, zum Anfangspuncte der Coordinaten nehmen. Dieses ist aber die Gleichung für eine Parabel, welche einen Parameter gleich \(2A^{2}:a\) und eine mit der Axe der \(y\) parallele Axe hat, und deren Schenkel nach der negativen Seite der Axe der \(y\) gerichtet sind, wenn \(a\) positiv, d. h. wenn die Kräfte nach der positiven Seite derselben Axe gerichtet sind.

Weil endlich im Scheitel \(ds=dx\), und folglich daselbst die Spannung \(T=-A\) und die beschleunigende Kraft \(Y=-a:A\) ist, so findet sich der halbe Parameter gleich \(A:(a:A)\), d. i. gleich der Spannung im Scheitel, dividirt durch die beschleunigende Kraft daselbst, wie vorhin.

\SecKey{1.2-s300}§. 300. Wenn in dem Bisherigen die auf das Element des Fadens \(ds\) wirkende Kraft gleich \(Pds\) gesetzt wurde, und wenn, wie es gewöhnlich ist, unter \(P\) die Gesammtwirkung auf eine Masse gleich \(1\) verstanden wird (\Go{or-1.2-s286}{§. 286}), so hat man sich die Masse des Fadens seiner Länge nach gleichförmig vertheilt zu denken, so dass Theile von gleicher Länge auch der Masse nach einander gleich sind. Ist aber die Masse ungleichförmig vertheilt, so ist, bei gleicher Bedeutung von \(P\), die auf das Element \(ds\) wirkende Kraft gleich \(P\varrho\varepsilon ds\) zu setzen, wo \(\varrho\varepsilon ds\) die Masse des Elements ausdrückt (ebendas.).

Mit Anwendung eines solchen Fadens von ungleichförmig vertheilter Masse lässt sich der in \Go{or-1.2-s299}{§. 299} von der Bewegung auf das Gleichgewicht gemachte Schluss auf eine etwas andere Weise bilden. \NFolio{MB3}{436}Denn weil jetzt \(P\varrho\varepsilon ds\) mit \(Qdt\) in constantem Verhältnisse sein muss (\Go{or-1.2-s299}{§. 299}), so können wir geradezu \(P\) mit \(Q\) proportional setzen, wenn wir noch \(\varrho\varepsilon ds\) mit \(dt\), d. h. die Masse des Fadenelements mit dem Zeitelemente, also überhaupt die Masse jedes Theiles des Fadens mit der Zeit, in welcher dieser Theil vom Körper beschrieben worden, proportional annehmen, und wir erhalten damit den Satz:

\emph{Aus jeder Bewegung eines durch eine beschleunigende Kraft getriebenen Körpers kann man ein Gleichgewicht an einem Faden ableiten, indem man die vom Körper beschriebene Curve die Fadencurve sein lässt, die Masse jedes Fadentheils der Zeit, in welcher er vom Körper durchlaufen wird, proportional annimmt und auf jeden Punct des Fadens eine der den Körper daselbst beschleunigenden Kraft proportionale Kraft nach entgegengesetzter Richtung wirken lässt. Dabei ist die Spannung des Fadens in constantem Verhältnisse mit der Geschwindigkeit des Körpers.}

\emph{Wenn daher ein in zwei Puncten aufgehängter Faden die Gestalt einer verticalen mit ihrem Scheitel nach unten gekehrten Parabel hat, und}, (weil bei der parabolischen Wurfbewegung die Zeiten sich wie die horizontalen Projectionen der durchlaufenen Bögen verhalten), \emph{wenn das Gewicht jedes Fadentheiles in constantem Verhältnisse zur horizontalen Projection des Theiles steht, so ist der Faden unter der Einwirkung der Schwerkraft im Gleichgewichte.}

Zu noch einem Beispiele mögen uns die um die Sonne laufenden Planeten dienen. Jeder Planet bewegt sich in einer Ellipse, in deren einem Brennpuncte sich die Sonne befindet; und diese Bewegung geht dergestalt vor sich, dass die von der Sonne bis zum Planeten gezogene gerade Linie in gleichen Zeiten gleiche Flächen der Ellipse überstreicht. Hieraus folgerte \Sp{Newton}, dass die Sonne den Planet mit einer dem Quadrate der Entfernung umgekehrt proportionalen Kraft anzieht, und wir können daher schliessen:

\emph{Hat ein in sich zurücklaufender Faden eine elliptische Form, und ist die Masse jedes seiner Theile der Fläche proportional, welche von dem Theile und den von seinen Endpuncten nach dem einen Brennpuncte der Ellipse gezogenen Geraden begrenzt wird, und wirkt abwärts von demselben Brennpuncte auf jeden Punct des Fadens eine Kraft, die sich umgekehrt wie das Quadrat der Entfernung des Fadenpunctes vom Brennpuncte verhält, so herrscht Gleichgewicht. Dabei ist die Spannung des Fadens in jedem Puncte umgekehrt dem Perpendikel proportional, welches auf eine die Ellipse in dem Puncte Berührende von dem Brennpuncte gefällt wird.}

\SecKey{1.2-s301}\NFolio{MB3}{437}§. 301. Untersuchen wir zuletzt noch den Fall, wenn der im Gleichgewichte befindliche Faden und der sich bewegende Körper \Sp{nicht vollkommen frei}, sondern \Sp{auf einer gegebenen Fläche} beweglich sind. Ist ein Faden auf einer unbeweglichen Fläche zu verharren genöthigt, und ist er dabei unter dem Einflusse der Kräfte \(P\) im Gleichgewichte, so kann man ihn auch als einen frei beweglichen ansehen, auf welchen überall noch eine dem Drucke der Fläche gleiche Kraft \(R\), normal auf der Fläche, wirkt. Dieses Gleichgewicht zwischen allen \(P\) und \(R\) kann aber dynamisch durch eine in der Fadencurve frei vor sich gehende Bewegung dargestellt werden, welche eine mit der Spannung \(T\) des Fadens proportionale Geschwindigkeit \(v\) hat und durch zwei beschleunigende mit \(PT\) und \(RT\) proportionale Kräfte \(-Pv^{2}:T\) und \(-Rv^{2}:T\) erzeugt wird. Setzen wir nun bei dieser Bewegung die unbewegliche Fläche wieder hinzu, so wird damit einerseits die Bewegung nicht gehindert, weil die Fläche die Curve des Fadens enthält, und mit dieser die Bahn des Körpers identisch ist. Andererseits aber können wir die auf der Fläche normale Kraft \(-Rv^{2}:T\) weglassen, und es leuchtet somit ein, dass der Satz in \Go{or-1.2-s297}{§. 297} auch dann noch vollkommene Anwendung erleidet, wenn die Beweglichkeit des Fadens und die des Körpers auf eine unbewegliche Fläche beschränkt sind.

Mittelst derselben Schlüsse, nur in umgekehrter Folge geordnet, erhellt, dass unter der Beschränkung der Beweglichkeit durch eine Fläche auch die Sätze in \Go{or-1.2-s299}{§. 299} und \Go{or-1.2-s300}{§. 300}, wo von der Bewegung auf das Gleichgewicht geschlossen wird, noch ihre Richtigkeit haben. Nur ist hinsichtlich dieses Falles sowohl, als des vorigen, noch zu bemerken, dass ebenso, wie die Kraft am Faden die entgegengesetzte Richtung der den Körper beschleunigenden Kraft haben muss, auch der Druck der Fläche auf den Faden und der auf den sich bewegenden Körper einander entgegengesetzt sein, und folglich Faden und Körper auf entgegengesetzten Seiten der Fläche sich befinden müssen.

So wie daher z. B. ein über eine erhabene Fläche gespannter Faden, auf welchen keine anderen Kräfte, als die einander gleichen Spannungen an seinen Enden wirken, auch in jedem anderen Puncte eine diesen Spannungen gleiche Spannung hat und auf solche Weise liegt, dass er selbst, oder doch genugsam kleine Theile desselben, die kürzesten Linien sind, die sich zwischen ihren Endpuncten auf der Fläche ziehen lassen (\Go{or-1.2-s272}{§. 272}), so geht auch auf einer hohlen Fläche ein durch keine beschleunigende Kräfte, sondern bloss durch einen anfänglichen Stoss in Bewegung gesetzter Körper mit constanter Geschwindigkeit und auf dem kürzesten Wege fort.

\NFolio{MB3}{438}Sei, um auch ein Beispiel für den umgekehrten Fall zu geben, der Weg bekannt, den ein durch die Schwerkraft getriebener Körper auf der oberen Seite einer krummen Fläche durchläuft. Seine anfängliche Geschwindigkeit sei gleich Null, wonach seine Geschwindigkeit in jedem anderen Puncte der Quadratwurzel aus dem durchlaufenen, in verticaler Richtung geschätzten Wege proportional ist. Dreht man nun die Fläche um eine horizontale Axe halb herum und legt auf der jetzt nach oben zu gewendeten Seite über die Bahn des Körpers einen gleichförmig dicken Faden, dessen Dichtigkeit in jedem Puncte sich umgekehrt wie die Quadratwurzel aus dem Abstande des Punctes von einer durch den Anfangspunct der Bewegung gelegten horizontalen Ebene verhält\Fn{Denn weil bei dieser Vergleichung \(dt\) proportional mit \(\varrho\varepsilon ds\) gesetzt wird (\Go{or-1.2-s300}{§. 300}), und weil der Faden gleichförmig dick, also \(\varepsilon\) constant sein soll, so wird \(\varrho\) oder die Dichtigkeit proportional mit \(dt:ds\), d. i. umgekehrt proportional mit der Geschwindigkeit.}, so wird der Faden, nachdem zuvor sein oberster Punct festgemacht worden, unter Einwirkung der Schwerkraft im Gleichgewichte sein, und seine Spannung wird sich überall umgekehrt wie seine Dichtigkeit verhalten.

\SecKey{1.2-s302}§. 302. Der Zusammenhang zwischen dem Gleichgewichte eines Fadens und der Bewegung eines Körpers, dessen Grund wir im Vorigen durch \Sp{geometrische} Betrachtungen uns verdeutlichten, kann auch sehr einfach mit Hülfe der \Sp{Analysis} dargestellt werden.

Die Gleichungen für das Gleichgewicht eines Fadens, wenn auf jedes Element \(ds\) desselben die Kraft \(Pds\) oder \((Xds, Yds, Zds)\) wirkt, und \(T\) die Spannung des Elements ist, sind nach \Go{or-1.2-s280}{§. 280}:
\[\int Xds+T\frac{dx}{ds}=0, \quad \int Yds+T\frac{dy}{ds}=0, \ldots\]
Dagegen sind die Gleichungen für die Bewegung eines Körpers, auf welchen die beschleunigende Kraft \(Q\) oder \((X', Y', Z')\) wirkt:
\[\frac{d^{2}x}{dt^{2}}=X', \ldots\text{ oder }\frac{dx}{dt}=\int X'dt, \ldots\]
d. i.
\[-\int X'dt+v\frac{dx}{ds}=0, \ldots,\]
wenn \(v\) die Geschwindigkeit, gleich \(ds:dt\), bezeichnet.

So wie daher beim Gleichgewichte eines Fadens die stets nach der Tangente der Fadencurve gerichtete Spannung, wenn man sie nach den drei Coordinatenaxen zerlegt, durch die Integrale \(-\int Xds\), \(-\int Yds\), \(-\int Zds\) ausgedrückt wird, so führt bei der Bewegung eines \NFolio{MB3}{439}Körpers die Zerlegung der Geschwindigkeit, welche ihrer Natur nach die tangentiale Richtung der vom Körper beschriebenen Curve hat, zu den drei Integralen: \(\int X'dt\), \(\ldots\). Ist folglich die Fadencurve einerlei mit der vom Körper beschriebenen, so ist für einen und denselben Punct der Curve und bei gehöriger Bestimmung der durch die Integration hinzukommenden Constanten:
\[\frac{\int Xds}{\int X'dt}=\frac{\int Yds}{\int Y'dt}=\frac{\int Zds}{\int Z'dt}=-\frac{T}{v}.\]

Setzen wir daher noch für jeden Punct die Geschwindigkeit auf der einen der Spannung auf der anderen Seite proportional, also \(v=cT\), so wird auch
\[\int X'dt=-c\int Xds, \ldots,\]
folglich
\[X'dt=-cXds, \ldots,\]
d. i.
\[X'=-cXv, \ldots.\]
Die Richtungen von \((X, Y, Z)\) und \((X', Y', Z')\), d. i. von \(P\) und \(Q\), fallen mithin in dieselbe Gerade, und es ist \(Q=-cPv\), also \(Q:v\) mit \(P\), und \(Pv\) oder \(PT\) mit \(Q\) proportional. Endlich erhält man durch Elimination von \(c\) aus den Gleichungen \(v=cT\) und \(Q=-cPv\) die Proportion:
\[Q:v^{2}=-P:T.\]

Ebenso lässt sich analytisch auch der Fall behandeln, wenn die Beweglichkeit des Fadens und die des Körpers auf eine Fläche beschränkt sind, was ich aber weiter zu erörtern für überflüssig halte, da der hier zu nehmende Gang dem vorigen ganz ähnlich ist.

\ShortRule
\SecKey{1.2-s303}§. 303. In Bezug auf die Bewegung eines Systems von Körpern gibt es in der Dynamik einige Sätze, die unmittelbar aus den allgemeinen Gleichungen der Bewegung folgen und unter den Namen \Sp{des Princips der Flächen, des Princips der lebendigen Kräfte} und \Sp{des Princips der kleinsten Wirkung} bekannt sind. Diese Sätze können, wenn es sich um \Sp{eines} Körpers Bewegung handelt, folgendergestalt ausgesprochen werden:

I. \emph{Ist die einen Körper beschleunigende Kraft nach einem unbeweglichen Puncte oder Centrum gerichtet, so bewegt sich der Körper in einer das Centrum enthaltenden Ebene, und die vom Centrum bis} \NFolio{MB3}{440}\emph{zum Körper gezogene Gerade beschreibt der Zeit proportionale Flächen, oder, was auf dasselbe hinauskommt: die Geschwindigkeit verhält sich in jedem Puncte der Bahn umgekehrt wie das Perpendikel, welches vom Centrum auf die durch den Punct an die Bahn gelegte Tangente gefällt wird.}

II. \emph{Ist \((X, Y, Z)\) die beschleunigende Kraft im Puncte \((x, y, z)\), und \(Xdx+Ydy+Zdz\), d. h. das Product aus dem Elemente der Bahn in die nach der Richtung des Elements geschätzte beschleunigende Kraft, ein vollständiges Differential, so kann mit Hülfe des Integrals davon, und wenn man zwei Puncte der Bahn kennt, die Differenz der Quadrate der Geschwindigkeiten in diesen Puncten, ohne weitere Kenntniss der Bahn selbst, angegeben werden.}

III. \emph{Unter derselben Bedingung, dass \(Xdx+Ydy+Zdz\) ein vollständiges Differential ist, ist das Integral des Productes aus dem Quadrate der Geschwindigkeit in das Differential der Zeit, oder, was dasselbe ausdrückt, das Integral des Productes aus der Geschwindigkeit in das Differential des Weges, für den wirklich vom Körper beschriebenen Weg ein Minimum.}

Letztere zwei Sätze gelten übrigens auch dann, wenn die Bewegung des Körpers auf eine unbewegliche Fläche beschränkt ist.

Zufolge des Zusammenhanges, den wir jetzt zwischen der Bewegung eines Körpers und dem Gleichgewichte eines Fadens kennen gelernt haben, müssen nun analoge Sätze aus den allgemeinen Gleichungen für das Fadengleichgewicht hergeleitet werden können.

\SecKey{1.2-s304}§. 304. Die Bedingungsgleichungen für das Gleichgewicht eines frei beweglichen Fadens sind nach \Go{or-eq-1920-2S}{(2*)} in \Go{or-1.2-s282}{§. 282}
\[\begin{aligned} &Xds+Td\xi+\xi dT=0, \\ &Yds+Td\eta+\eta dT=0, \\ &Zds+Td\zeta+\zeta dT=0, \end{aligned}\]
wo \(\xi\), \(\eta\), \(\zeta\) die ebendaselbst angegebene Bedeutung haben.

Lassen wir nun zuerst die Kräfte \((X, Y, Z)\) nach einem und demselben Puncte \(O\), etwa nach dem Anfangspuncte der Coordinaten, gerichtet sein und setzen daher \(X:Y:Z=x:y:z\), mithin
\[yZ-zY=0, \quad zX-xZ=0, \quad xY-yX=0,\]
so kommt, wenn wir in diesen drei Gleichungen für \(X\), \(Y\), \(Z\) ihre Werthe aus den vorhergehenden substituiren:
\[T(yd\zeta-zd\eta)+(y\zeta-z\eta)dT=0,\]
d. i., weil \(\zeta dy=\eta dz\):
\[d[T(y\zeta-z\eta)]=0,\] \NFolio{MB3}{441}folglich
\[T(y\zeta-z\eta)=\text{ einer Constante }a,\]
und ebenso
\[T(z\xi-x\zeta)=b, \quad T(x\eta-y\xi)=c,\]
folglich
\[ax+by+cz=0,\]
d. h. der Faden ist in einer durch den Punct \(O\) gehenden Ebene enthalten. Da ferner durch
\[\begin{gathered} \sqrt{(ydz-zdy)^{2}+(zdx-xdz)^{2}+(xdy-ydx)^{2}} \\ =\sqrt{(y\zeta-z\eta)^{2}+(z\xi-x\zeta)^{2}+(x\eta-y\xi)^{2}}.ds \end{gathered}\]
das Doppelte der Dreiecksfläche ausgedrückt wird, welche \(O\) zur Spitze und das Curvenelement \(ds\) zur Basis hat, so kommt, wenn man diese Dreiecksfläche gleich \(\frac{1}{2}qds\) setzt, wo daher \(q\) das von \(O\) auf die Verlängerung von \(ds\) gefällte Perpendikel bezeichnet:
\[Tq=\sqrt{a^{2}+b^{2}+c^{2}}.\]

Dies gibt folgendes, dem Satze I entsprechende Theorem:

\emph{Wird ein Faden durch Centralkräfte im Gleichgewichte erhalten, so liegt er in einer durch das Centrum gehenden Ebene, und seine Spannung verhält sich in jedem Puncte umgekehrt wie das Perpendikel, das vom Centrum auf die durch den Punct an den Faden gelegte Tangente gefällt wird.}

\Sp{Zusatz}. Die Spannung im Puncte \(M\) des Fadens ist daher auch umgekehrt proportional mit \(OM.\sin\varphi\), wo \(\varphi\) den Winkel von \(OM\) mit der Berührenden an \(M\) bezeichnet.

Ist das Centrum \(O\) unendlich entfernt, so werden die Kräfte einander parallel. \(OM\) ist alsdann von einem Puncte des Fadens zum anderen als constant zu betrachten, und daher die Spannung bloss proportional mit \(1:\sin\varphi\). Hiermit kommen wir zu den schon in \Go{or-1.2-s287}{§. 287} für den Fall paralleler Kräfte erwiesenen Sätzen zurück: dass der Faden in einer Ebene enthalten ist, und dass die Spannung jedes seiner Elemente umgekehrt dem Sinus des Winkels proportional ist, den das Element mit den Kräften bildet.

\SecKey{1.2-s305}§. 305. Was noch die Uebertragung der zwei anderen dynamischen Sätze auf das Fadengleichgewicht anlangt, so haben wir bereits in \Go{or-1.2-s283}{§. 283}, \emph{a} gefunden, dass
\[Xdx+Ydy+Zdz+dT=0.\]

Ist daher \(Xdx+Ydy+Zdz\) \Sp{das vollständige Differential einer Function} \(V\) von \(x\), \(y\), \(z\), und sind \(V_1\) und \(V_2\) dieselben Functionen der Coordinaten \(x_1\), \(y_1\), \(z_1\), und \(x_2\), \(y_2\), \(z_2\) irgend zweier \NFolio{MB3}{442}Puncte \(M_1\) und \(M_2\) der Fadencurve, \(T_1\) und \(T_2\) die Spannungen daselbst, so kommt, wenn man von \(M_1\) bis \(M_2\) integrirt:
\[V_2-V_1+T_2-T_1=0.\]

\emph{Man kann daher, wenn man die Function \(V\) und von irgend zwei Puncten der Fadencurve die Coordinaten kennt, die Differenz zwischen den daselbst herrschenden Spannungen bestimmen.}

Dies ist demnach der entsprechende Satz von II. Ein dazu gehöriges Beispiel gibt uns die Kettenlinie, bei welcher die Differenz der Spannungen der Differenz der verticalen Coordinaten proportional ist (\Go{or-1.2-s292}{§. 292}, \emph{c}).

Man ziehe jetzt von \(M_1\) bis \(M_2\) eine beliebige Curve \(l\) und bestimme für jeden Punct \((x, y, z)\) derselben den Werth von \(V\Sic{96}\) nach der nämlichen Gleichung
\[V-V_1+T-T_1=0, \tag{\emph{a}}\]
nach welcher beim Faden selbst aus der Spannung \(T_1\) in \(M_1\) die jedes anderen seiner Puncte gefunden werden kann. Mit diesen Werthen von \(T\), welche in \(M_1\) und \(M_2\), so wie in jedem anderen Puncte, den die Curve \(l\) mit der des Fadens zufällig gemein hat, für beide Curven gleich gross sein werden, berechne man für die Curve \(l\) von \(M_1\) bis \(M_2\) das Integral \(\int Tds\), so wird dieses, wenn die Curve die des im Gleichgewichte befindlichen Fadens selbst ist, seinen grössten oder kleinsten Werth haben.

Der Beweis hiervon ist ebenso, wie der des entsprechenden Satzes III, durch Variationsrechnung zu führen. Man lässt nämlich die willkürlich von \(M_1\) bis \(M_2\) gezogene Curve \(l\), ohne dass diese zwei Puncte ihre Grenzen zu sein aufhören, sich um ein unendlich Weniges ändern und zeigt nun, dass die dadurch entstehende Aenderung \(\delta\int Tds\) des Integrals dann gleich Null ist, wenn diese Curve mit der des Fadens zusammenfällt. Die Rechnung steht also.~---

Zuerst ist:
\[\delta\int Tds=\int\delta.Tds, \tag{\emph{b}}\]
und
\[\delta.Tds=\delta T.ds+T\delta ds.\]

Wegen (\emph{a}) aber hat man:
\[\delta T=-\delta V=-\frac{dV}{dx}\delta x-\frac{dV}{dy}\delta y-\frac{dV}{dz}\delta z,\]
und weil
\[\begin{gathered} \frac{dV}{dx}=X, \quad \frac{dV}{dy}=Y, \quad \frac{dV}{dz}=Z, \\ \delta T=-X\delta x-Y\delta y-Z\delta z. \end{gathered}\]

\NFolio{MB3}{443}Ferner ist
\[ds^{2}=dx^{2}+dy^{2}+dz^{2},\]
und daher
\[ds\delta ds=dx\delta dx+dy\delta dy+dz\delta dz,\]
d. i.
\[\begin{gathered} \delta ds=\xi\delta dx+\eta\delta dy+\zeta\delta dz\text{ (§. 282)}, \\ \delta ds=\xi d\delta s\Sic{97}+\eta d\delta y+\zeta d\delta z. \end{gathered}\]
Hiermit wird
\[\delta.Tds=-Xds\delta x-\ldots+T\xi d\delta x+\ldots. \tag{\emph{c}}\]

Ist nun die zu variirende Curve die Fadencurve, so ist
\[Xds=-d(T\xi), \ldots\]
und daher in diesem Falle
\[\delta.Tds=d(T\xi)\delta x+\ldots+T\xi d\delta x+\ldots=d(T\xi\delta x)+\ldots. \tag{\emph{d}}\]

Hieraus folgt nach (\emph{b}) durch Integration:
\[\delta\int Tds=T\xi\delta x+T\eta\delta y+T\zeta\delta z+\text{Const.},\]
und wenn man das Integral von \(M_1\) bis \(M_2\) erstreckt und die Werthe von \(T\xi\), \(T\eta\), \(T\zeta\) in \(M_1\) und \(M_2\) resp. durch \(A_1\), \(B_1\), \(C_1\) und \(A_2\), \(B_2\), \(C_2\) bezeichnet:
\[\delta\int Tdx\Sic{98}=A_2\delta x_2-A_1\delta x_1+B_2\delta y_2-B_1\delta y_1+C_2\delta z_2-C_1\delta z_1.\]

Dieses Aggregat ist aber gleich Null, weil die Puncte \(M_1\) und \(M_2\) unveränderlich sein sollen und daher \(\delta x_1\), \(\delta x_2\), \(\delta y_1\), \(\ldots\) gleich Null sind. \emph{Mithin ist das Integral \(\int Tds\), wenn die Grenzen desselben zwei bestimmte Puncte der Fadencurve sind, und wenn die Curve, auf welche es bezogen wird, die Fadencurve selbst ist, ein Maximum oder Minimum.}

\SecKey{1.2-s306}§. 306. Ebenso, wie das Princip der lebendigen Kräfte und das Princip der kleinsten Wirkung nicht bloss für einen sich frei bewegenden Körper gelten, sondern auch dann noch Anwendung leiden, wenn die Bewegung des Körpers \Sp{auf eine gegebene Fläche beschränkt} ist, so behalten die in \Go{or-1.2-s305}{§. 305} bewiesenen, jenen Principien analogen Sätze auch dann noch ihre Gültigkeit, wenn der Faden über eine Fläche gespannt ist.

Für den ersten derselben geht dieses unmittelbar daraus hervor, dass die Gleichung
\[Xdx+Ydy+Zdz+dT=0,\]
aus welcher gefolgert wurde, nach \Go{or-1.2-s285}{§. 285} auch bei einem auf einer Fläche beweglichen Faden stattfindet.

Rücksichtlich des zweiten, das Maximum und Minimum von \(\int Tds\) betreffenden Satzes ist zu bemerken, dass bei seiner Anwendung auf einen über eine Fläche gespannten Faden die von einem \NFolio{MB3}{444}Puncte \(A\) der Fadencurve bis zu einem anderen \(B\) derselben beliebig zu ziehenden Curven nur solche sein dürfen, die in der Fläche selbst enthalten sind. Ist nun, wie in \Go{or-1.2-s284}{§. 284}, \(F=0\) die Gleichung der Fläche, sind \(u\), \(v\), \(w\) die partiellen Differentialquotienten von \(F\) nach \(x\), \(y\), \(z\), dividirt durch die Quadratwurzel aus der Summe ihrer Quadrate, und bezeichnet \(R\) den Druck der Fläche auf den Faden, so hat man gegenwärtig in der Gleichung (\emph{c}) des \Go{or-1.2-s305}{§. 305}, wenn die zu variirende Curve die Fadencurve selbst sein soll, \(-Ruds-d(T\xi)\) für \(Xds\), u. s. w. zu setzen (\Go{or-1.2-s284}{§. 284}). Hierdurch kommen in der Gleichung (\emph{d}) rechter Hand noch die Glieder \(Rds(u\delta x+v\delta y+w\delta z)\) hinzu, die sich aber gegenseitig aufheben, weil die Variation in der Fläche selbst geschehen soll, und folglich
\[u\delta x+v\delta y+w\delta z=0\]
ist (\Go{or-1.2-s285}{§. 285}). Die Gleichung (\emph{d}) bleibt daher unverändert, und es wird mithin auch im jetzigen Falle
\[\delta\int Tds=0;\]
d. h. unter allen Werthen, die das Integral \(\int Tds\) für die verschiedenen auf der Fläche von \(A\) bis \(B\) zu ziehenden Curven erhält, ist der für die Fadencurve selbst der grösste oder kleinste.

Specielle Folgerungen aus diesen Sätzen sind, dass, wenn auf den über die Fläche gelegten Faden keine anderen Kräfte, als die Spannungen an beiden Enden wirken, die Spannung überall gleich gross und die Fadencurve die kürzeste Linie ist, die von dem einen Ende zum anderen auf der Fläche gezogen werden kann. Denn alsdann sind \(X\), \(Y\), \(Z\) Null, folglich \(T\) constant. Hiermit aber wird das Integral \(\int Tds\) der Länge der von einem zum anderen Ende gezogenen Curve selbst proportional.

\SecKey{1.2-s307}§. 307. Es dürfte nicht überflüssig sein, uns noch den Satz, welcher \Sp{den grössten oder kleinsten Werth des Integrals von} \(Tds\) betrifft, an einem Beispiele deutlich zu machen. Wir wählen hierzu die Kettenlinie, die uns bereits in \Go{or-1.2-s305}{§. 305} zur Erläuterung des Gesetzes von den Differenzen der Spannungen diente.

Beziehen wir eine in zwei Puncten \(A\) und \(B\) aufgehängte schwere Kette auf ein rechtwinkliges Coordinatensystem, dessen Axe der \(y\) vertical nach oben gerichtet ist, und dessen horizontale Ebene der \(x\), \(z\) die Directrix der von der Kette gebildeten Linie enthält, so ist in jedem Puncte \((x, y, z)\) dieser Linie die Spannung \(T\) mit \(y\), also \(Tds\) mit \(yds\) proportional. \emph{Sind folglich eine horizontale Ebene, als Ebene der \(x\), \(z\), und zwei darüber liegende Puncte \(A\) und \(B\) gegeben, so ist es unter allen von \(A\) bis \(B\) zu ziehenden Curven die Kettenlinie, \NFolio{MB3}{445}deren Directrix in die Ebene fällt, für welche das Integral \(\int yds\), von \(A\) bis \(B\) genommen}, d. h. \emph{das Product aus der Länge \((\int ds)\) der Curve in den Abstand \(\left(\frac{\int yds}{\int ds}\right)\) ihres Schwerpunctes von der Ebene, seinen grössten oder kleinsten Werth hat.}

Dasselbe ergibt sich auch, wie gehörig, durch Variation des Integrals von \(yds\). Es ist nämlich
\[\begin{aligned} \delta\int yds&=\int ds\delta y+\int y(\xi d\delta x+\eta d\delta y+\zeta d\delta z) \\ &=\int ds\delta y+y(\xi\delta x+\eta\delta y+\zeta\delta z) \\ &-\int[d(y\xi)\delta x+d(y\eta)\delta y+d(y\zeta)\delta z]. \end{aligned}\]
Soll mithin das Integral \(\int yds\) ein Maximum oder ein Minimum sein, so hat man nach den bekannten Regeln
\[\EqKey{or-eq-2082-1}d(y\xi)=0, \quad d(y\eta)-ds=0, \quad d(y\zeta)=0 \tag{1}\]
zu setzen. Hieraus fliesst durch Integration:
\[\EqKey{or-eq-2082-2}ydx=ads, \quad ydy=(b+s)ds, \quad ydz=cds, \tag{2}\]
folglich
\[adz=cdx,\]
welches, von Neuem integrirt,
\[\EqKey{or-eq-2082-3}az=cx+c' \tag{3}\]
gibt. Addirt man ferner die Quadrate der drei Gleichungen \Go{or-eq-2082-2}{(2)}, so kommt die endliche Gleichung
\[y^{2}=a^{2}+(b+s)^{2}+c^{2},\]
oder einfacher, wenn man \(a^{2}+b^{2}+c^{2}=f^{2}\) setzt und den Bogen \(s\) von dem Puncte an rechnet, in welchem die Tangente horizontal, also \(dy:ds=0\) ist:
\[\EqKey{or-eq-2082-4}y^{2}=f^{2}+s^{2}. \tag{4}\]
Man multiplicire noch die drei Gleichungen \Go{or-eq-2082-1}{(1)} resp. mit \(\xi\), \(\eta\), \(\zeta\) und addire sie, so findet sich, weil \(\xi^{2}+\eta^{2}+\zeta^{2}=1\) und \(\xi d\xi+\eta d\eta+\zeta d\zeta=0\) ist:
\[dy=\eta ds,\]
d. i. eine identische Gleichung. Von den drei Gleichungen \Go{or-eq-2082-1}{(1)} ist daher jede eine Folge der beiden übrigen, und es können mithin irgend zwei von einander unabhängige aus \Go{or-eq-2082-1}{(1)} fliessende Gleichungen die Stelle dieser drei vertreten und als das Resultat der Rechnung angesehen werden. Man wähle nun \Go{or-eq-2082-3}{(3)} und \Go{or-eq-2082-4}{(4)} zu solchen zwei Gleichungen. Die erstere derselben gibt zu erkennen, dass die gesuchte Curve in einer auf der Ebene der \(x\), \(z\) normalen, also in einer verticalen, Ebene enthalten sein muss. Hiermit in Verbindung zeigt die letztere Gleichung \Go{or-eq-2082-4}{(4)} an, dass die Curve eine Kettenlinie ist, deren Directrix in der horizontalen Ebene der \(x\), \(z\) liegt (\Go{or-1.2-s290}{§. 290}, \emph{b}).

\NFolio{MB3}{446}Man gewahrt leicht, wie aus der hiermit bewiesenen Eigenschaft der Kettenlinie der bekannte Satz, dass der Schwerpunct einer mit ihren Endpuncten befestigten Kette am tiefsten liegt, wenn sie, frei hängend, im Gleichgewichte ist, als specielle Folgerung hergeleitet werden kann. Denn für dieselbe Curve, für welche unter allen von \(A\) bis \(B\) gezogenen Curven das Integral \(\int yds\) ein Maximum oder Minimum ist, muss auch unter allen Curven von \(A\) bis \(B\), welche mit ihr gleiche Länge gleich \(l\) haben, dasselbe Integral, folglich auch \(\int yds:l\), ein Maximum oder Minimum sein; d. h. für eine mit ihren Enden in \(A\) und \(B\) aufgehängte schwere Kette ist unter allen Linien von \(A\) bis \(B\), welche mit der Kette gleiche Länge haben, die Höhe des Schwerpunctes über der horizontalen Ebene, welche die Directrix der Kette enthält, mithin auch die Höhe über irgend einer anderen horizontalen Ebene, ein Maximnm\Sic{99} oder Minimum. Die Höhe des Schwerpunctes der Kettenlinie über einer horizontalen Ebene kann aber nur ein Minimum sein. Denn wird ein auch noch so kleiner Theil der Kettenlinie um die Gerade, welche seine Endpuncte verbindet, um etwas gedreht, so steigt ersichtlich sein Schwerpunct, folglich auch der Schwerpunct der ganzen Linie, während die Länge der Linie unverändert bleibt.

\emph{Unter allen Curven von gleicher Länge, die von einem gegebenen Puncte zu einem anderen gegebenen gezogen werden, ist demnach die Kettenlinie diejenige, deren Schwerpunct am tiefsten liegt.}

Bei dieser Gelegenheit mag noch eine möglichst einfache Herleitung der Ausdrücke für die Coordinaten des Schwerpunctes der Kettenlinie eine Stelle finden.

Bezeichnet \(f\) den Parameter der Linie, und wird der Bogen \(s\) vom Scheitel an gerechnet, so ist nach \Go{or-1.2-s290}{§. 290}, \emph{b} und \emph{c}:
\[y^{2}-f^{2}=s^{2}\text{ und }sdx=fdy,\]
folglich
\[\begin{gathered} ydy=sds, \quad ydx=fds, \\ sydy=s^{2}ds=(y^{2}-f^{2})ds=y^{2}ds-fydx, \\ sdy=yds-fdx\text{ und }d(sy)=2yds-fdx. \end{gathered}\]

Heissen daher \(x_1\) und \(y_1\) die Coordinaten des Schwerpunctes von \(s\), so ist (\Go{or-1.1-s111}{§. 111}), wenn wir bei den Integrationen die Constanten für einen vom Scheitel anfangenden Bogen \(s\) bestimmen:
\[\begin{aligned} &sx_1=\int xds=sx-\int sdx=sx-fy+f^{2}, \\ &sy_1=\int yds=\frac{1}{2}(sy+fx). \end{aligned}\]

Hiermit kann aber nach \Go{or-1.1-s111}{§. 111} auch jedes anderen Bogens Schwerpunct ohne Mühe gefunden werden.

\SecKey{1.2-s308}\NFolio{MB3}{447}§. 308. Die Lösung der Aufgabe, von einem gegebenen Puncte\Sic{100} (vergl. \Go{or-fig-MB3_447.84}{Fig. 84}) bis zu einem anderen gegebenen \(B\) eine Curve zu ziehen, für welche in Bezug auf eine gegebene, mit \(A\) und \(B\) in einer Ebene liegende Gerade \(CD\), als Axe der \(x\), das Integral \(\int yds\) ein Maximum oder Minimum ist, kommt nach \Go{or-1.2-s307}{§. 307} auf die Construction einer Kettenlinie hinaus, welche durch \(A\) und \(B\) geht und \(CD\) zur Directrix hat. Am leichtesten lässt sich diese Construction in dem besonderen Falle ausführen, wenn \(A\) und \(B\) gleichweit von \(CD\) entfernt sind.

\Figs{\OneFig{MB3_447.84}{84}}
Man denke sich zu dem Ende die Kettenlinie in ihrer natürlichen Lage, also die Ebene \(ABCD\) vertical, und die Gerade \(CD\), so wie auch \(AB\), horizontal, und letztere Gerade oberhalb der ersteren. Durch den Mittelpunct \(E\) der \(AB\) lege man eine Verticale, welche \(CD\) in \(F\) treffe und den Scheitel der zu construirenden Kettenlinie enthalten wird.

Man beschreibe nun mit einem Parameter von beliebiger Grösse und zu einer willkürlich gezogenen Horizontalen \(OX\), als Directrix, eine Kettenlinie \(SN\). Es sei \(S\) der Scheitel derselben, und \(O\) der unter \(S\) liegende Punct der Directrix, also \(OS\) der Parameter. Von \(O\) ziehe man eine Tangente an die Kettenlinie, und \(N\) sei der Berührungspunct. Man ziehe ferner \(FA\) und lege durch \(O\) auf derselben Seite von \(OS\), auf welcher \(N\) liegt, eine Gerade \(OP\), welche mit \(OS\) einen Winkel gleich \(EFA\) mache.

Ist nun erstens dieser Winkel kleiner als \(SON\), so wird \(OP\) die Kettenlinie in zwei Puncten schneiden, von denen der eine \(M_1\) zwischen \(S\) und \(N\), der andere \(M_2\) ausserhalb \(SN\) auf der Seite von \(N\) liegt. Man trage alsdann von \(F\) nach \(E\) zu eine Linie \(FS_1\), die sich zu \(FA\), wie \(OS\) zu \(OM_1\), verhält, und ziehe von \(S_1\) bis \(A\) eine dem Bogen \(SM_1\) ähnliche Curve. Hiernach sind die mit Bögen begrenzten Winkel \(SOM_1\) und \(S_1FA\) einander ähnliche Figuren, und weil \(SM_1\) der Bogen einer Kettenlinie ist, welche \(S\) zum Scheitel und \(OS\) zum Parameter hat, so wird auch \(S_1A\) der Bogen einer Kettenlinie, \(S_1\) der Scheitel derselben und \(FS_1\) ihr Parameter sein. Dass dieser Bogen, über \(S_1\) hinaus verlängert, durch \(B\) gehen wird, ist von selbst klar. Auf gleiche Weise erhellt, dass, wenn man auf \(FE\) von \(F\) nach \(S_2\) die vierte Proportionallinie zu \(OM_2\), \(OS\) und \NFolio{MB3}{448}\(FA\) trägt, auch die durch \(S_2\), als Scheitel, und mit \(FS_2\), als Parameter, zu beschreibende Kettenlinie den Puncten \(A\) und \(B\) begegnen wird. Es gibt demnach im gegenwärtigen Falle zwei Kettenlinien; welche durch \(A\) und \(B\) gehen und \(CD\) zur Directrix haben.

Ist zweitens der Winkel \(EFA\) dem \(SON\) gleich, so fällt die Gerade \(OP\) mit der Tangente, also die Puncte \(M_1\) und \(M_2\) mit \(N\), zusammen, und es gibt nur \Sp{eine} die Bedingung der Aufgabe erfüllende Kettenlinie, deren Parameter die vierte Proportionale zu \(ON\), \(OS\) und \(FA\) ist.

Findet sich aber drittens \(EFA\) grösser als \(SON\), so wird die Kettenlinie \(SN\) von \(OP\) in keinem Puncte getroffen, und die Lösung der Aufgabe ist unmöglich.

Die Richtigkeit dieser Schlüsse beruht darauf, dass die Kettenlinie zu den Curven gehört, welche nur \Sp{einen} Parameter haben, und dass daher alle Kettenlinien einander ähnlich sind. Eben deswegen muss auch der Winkel \(SON\), auf welchen es hier besonders ankommt, einen für alle Kettenlinien constanten Werth haben. Um ihn numerisch zu bestimmen, erinnere man sich, dass \(p\) oder die trigonometrische Tangente des Winkels, den eine an den Endpunct \((x, y)\) des Bogens \(s\) gelegte Berührende mit der Axe der \(x\) macht, gleich \(hs\) ist (\Go{or-1.2-s288}{§. 288}). Geht diese Berührende zugleich durch den Anfangspunct \(O\) der Coordinaten, wie \(ON\), so ist auch \(p=y:x\), und man hat daher für den Punct \(N\) die Gleichung: \(y=hxs\), oder, wenn man \(y\) und \(s\) durch \(x\) ausdrückt (\Go{or-1.2-s289}{§. 289} und \Go{or-1.2-s290}{§. 290}, \emph{b}):
\[e^{hx}+e^{-hx}=hx(e^{hx}-e^{-hx}),\]
und wenn man \(hx=u\) setzt:
\[(u+1)e^{-u}=(u-1)e^{u},\]
oder
\[\log(u+1)-\log(u-1)=2u.\]
Hieraus aber findet sich \(u=1,19969\),
\[\operatorname{tang}XON=hs=\frac{e^{u}-e^{-u}}{2}=1,5088=\operatorname{tang}56^{\circ}\,28',\]
also \(SON=33^{\circ}\,32'\). Man kann daher durch \(A\) und \(B\) entweder zwei, oder nur eine, oder keine Kettenlinie legen, welche \(CD\) zur Directrix hat, jenachdem der Winkel \(EFA\) kleiner, gleich oder grösser \(33^{\circ}\,32'\), oder, was dasselbe ausdrückt, jenachdem \(FE\), d. i. der Abstand der Horizontalen \(AB\) von der Directrix, grösser, gleich oder kleiner \(0,7544\) \(AB\) \((=\frac{1}{2}.1,5088AB)\) ist.

\SecKey{1.2-s309}§. 309. Ohne die Untersuchung auf den Fall auszudehnen, wenn die zwei Puncte \(A\) und \(B\), durch welche die Kettenlinie geführt \NFolio{MB3}{449}werden soll, nicht in einer Horizontalen liegen, wollen wir nur noch \Sp{die Maxima und Minima} näher betrachten, welche die so eben construirten zwei Kettenlinien unter der einfachen Annahme darstellen, dass alle von \(A\) bis \(B\) zu ziehenden Curven gleichfalls Kettenlinien in ihrer natürlichen Lage sind, d. h. Kettenlinien, deren Scheitel sämmtlich in der Verticalen \(EF\) und in deren Verlängerung über \(F\) hinaus liegen.

Tritt nun, dieses vorausgesetzt, der erste jener drei Fälle ein, und können daher von \(A\) bis \(B\) zwei verschiedene Kettenlinien \(AS_1B\) und \(AS_2B\) gezogen werden, welche \(CD\) zur Directrix haben, so wird unter allen von \(A\) bis \(B\) möglichen Kettenlinien die eine jener beiden es sein, für welche das Integral \(\int yds\) ein Maximum, und die andere, für welche es ein Minimum ist, indem sonst, wenn für jede von beiden Linien das Integral ein Maximum (Minimum) wäre, zwischen \(S_1\) und \(S_2\) noch der Scheitel einer dritten Kettenlinie liegen müsste, für welche das Integral einen kleinsten (grössten) Werth hätte, also einer dritten, deren Directrix gleichfalls \(CD\) wäre; diese dritte ist aber nicht möglich, weil die Gerade \(OP\) die Kettenlinie \(SN\) in nicht mehr als zwei Puncten schneiden kann.

Es ist ferner leicht einzusehen, dass jenes Integral, oder das ihm gleiche Product aus der Länge der Kettenlinie in den Abstand ihres Schwerpunctes von \(CD\), für die tiefer hängende Kettenlinie \(AS_2B\) ein Maximum, und mithin für die höhere \(AS_1B\) ein Minimum ist. Denn je tiefer der Scheitel einer von \(A\) bis \(B\) gehenden Kettenlinie liegt, desto tiefer, und dieses ohne angebbare Grenze, liegt offenbar auch der Schwerpunct derselben. Bei einem genugsam tief unter \(CD\) liegenden Scheitel \(S\) wird daher der Schwerpunct in \(CD\) selbst fallen, und mithin jenes Product gleich Null sein. Lässt man nun diese Kettenlinie in Gedanken immer kürzer werden, so steigen ihr Scheitel \(S\) und ihr Schwerpunct, letzterer von \(CD\) an, in die Höhe; das Product muss folglich positiv werden, also wachsen, und, wenn \(S\) bis \(S_2\) gekommen ist, seinen grössten Werth erreichen. --- Steigt \(S\) noch höher, so nimmt das Product wieder ab, wird, wenn \(S\) mit \(S_1\) zusammenfällt, ein Minimum, und wächst daher von Neuem, wenn \(S\) von \(S_1\) bis \(E\) zu steigen fortfährt.

Fallen \(S_1\) und \(S_2\) zusammen, und gibt es mithin nur \Sp{eine} durch \(A\) und \(B\) zu legende Kettenlinie, welche von \(CD\) um ihren Parameter absteht, so folgt auf die Zunahme des Productes, wenn der Scheitel \(S\) von \(F\) bis \(S_2\) rückt, unmittelbar die weitere Zunahme bei der Bewegung des Scheitels von \(S_1\) bis \(E\), und das Maximum und Minimum fallen daher weg.

\NFolio{MB3}{450}Auf gleiche Art endlich wächst das Product fortwährend, wenn \(A\) und \(B\) der \(CD\) so nahe liegen, dass auch jene \Sp{eine} Kettenlinie nicht mehr construirt werden kann.

\ShortRule
\Head{\HeadMark{1.2-h2103}{Achtes Kapitel. Vom Gleichgewichte an elastischen Fäden}Achtes Kapitel.\NL Vom Gleichgewichte an elastischen Fäden.}
\SecKey{1.2-s310}§. 310. Wie gleich am Anfange dieses Werkes erinnert worden, gibt es in der Natur keinen Körper, dessen Theilchen vollkommen fest mit einander verbunden wären. Vielmehr ist jeder Körper, den wir fest nennen, zugleich \Sp{elastisch}, d. h. er besitzt die Eigenschaft, dass, wenn Kräfte auf ihn einwirken, seine Gestalt in etwas verändert wird, eben dadurch aber neue Kräfte erzeugt werden, welche die anfängliche Lage der Theilchen gegen einander zurückzuführen streben, und dieses mit desto grösserer Intensität, je mehr die gegenseitigen Entfernungen der Theilchen geändert worden sind. Uebrigens halten diese neu entstehenden Kräfte einander das Gleichgewicht, indem sonst, wenn die Theilchen des Körpers in ihrer neuen Lage durch unelastische Bänder mit einander verbunden und die äusseren Kräfte entfernt würden, die damit nicht aufgehobenen elastischen Kräfte den Körper in eine continuirliche Bewegung setzen würden, welches nicht möglich ist. Eine unmittelbare Folge hiervon ist, dass die Bedingungen für das Gleichgewicht zwischen den äusseren Kräften bei elastischen Körpern dieselben, als wie bei unelastischen Körpern sind.

Bei einem Systeme von nur zwei Puncten wird demnach die Elasticität darin bestehen, dass, wenn die gegenseitige Entfernung der Puncte durch Einwirkung äusserer Kräfte vergrössert oder verringert wird, zwei auf sie gleich Pressungen wirkende, und daher einander gleiche und direct entgegengesetzte Kräfte erzeugt werden, welche sie im ersteren Falle gegen einander treiben, im letzteren von einander zu entfernen streben. Und wenn Kräfte, welche auf die beiden Puncte wirken, im Gleichgewichte sind, so muss an jedem \NFolio{MB3}{451}Puncte besonders zwischen den an ihn angebrachten Kräften und der ihn treibenden elastischen Kraft Gleichgewicht herrschen.

Eine \Sp{elastische Linie}, \Sp{Fläche} oder \Sp{Körper} kann man sich als ein Aggregat von physischen einander unendlich nahe liegenden Puncten vorstellen, von denen jeder mit jedem der übrigen, oder doch mit allen um ihn herum bis auf eine gewisse Entfernung liegenden, auf die eben besagte Weise elastisch verbunden ist. Wirken nun auf ein solches System äussere Kräfte, und sind diese, nachdem sich die ursprünglichen Entfernungen der Puncte von einander dem Gesetze der Elasticität gemäss geändert haben, im Gleichgewichte, so müssen ebenso, wie bei dem vorigen Systeme von nur zwei Puncten, an jedem Puncte besonders die äusseren Kräfte den elastischen das Gleichgewicht halten.

\SecKey{1.2-s311}§. 311. Von der \Sp{Function}, welche die \Sp{elastische Kraft} von einer Aenderung \(x\) des Abstandes zweier elastisch verbundener Puncte ist, lässt sich im Allgemeinen nur soviel bestimmen, dass sie für \(x=0\) ebenfalls Null sein und mit \(x\) gleichzeitig das Zeichen wechseln muss. Die einfachste Hypothese, die wir hinsichtlich dieser Function machen können, ist daher, dass wir sie der Aenderung \(x\) einfach proportional setzen. Auch stimmt diese Annahme, so lange \(x\) nur klein ist, sehr wohl mit der Erfahrung überein. Wie übrigens diese Function von der anfänglichen Entfernung der beiden Puncte selbst mit abhängt, lassen wir unentschieden.

Seien nun \(A\) und \(B\) die beiden Puncte; auf \(A\) wirke die Kraft \(P\), auf \(B\) die Kraft \(Q\), und halte die eine der anderen das Gleichgewicht. Die Entfernung \(AB\) erhalte dadurch das Increment \(x\), und die damit erzeugten auf \(A\) und \(B\) in \(AB\) wirkenden elastischen Kräfte seien resp. \(ex\) und \(-ex\), wobei, wenn die Richtung von \(A\) nach \(B\) für die positive genommen wird, \(e\) eine positive constante Grösse ist. Alsdann müssen an \(A\) die Kräfte \(P\) und \(ex\), und an \(B\) die Kräfte \(Q\) und \(-ex\) einander das Gleichgewicht halten. Die Kräfte \(P\) und \(Q\) müssen folglich ebenso, als wenn die gegenseitige Entfernung der Puncte unveränderlich wäre, einander gleich und direct entgegengesetzt sein. Das Increment \(x\) aber findet sich gleich \(-P:e=Q:e\), ist also desto grösser, je grösser die Kräfte \(P\) und \(Q\) sind, und ist entweder ein wirkliches Increment, oder eine Verkürzung der Linie \(AB\), jenachdem \(P\) negativ oder positiv ist, d. h. jenachdem die Kräfte \(P\) und \(Q\) die Puncte \(A\) und \(B\) von einander zu entfernen, oder einander zu nähern streben.

Seien ferner \(A\), \(B\), \(C\) \Sp{drei} in einer Geraden, \(B\) zwischen \(A\) und \(C\), liegende Puncte, von denen je zwei elastisch mit einander \NFolio{MB3}{452}verbunden sind. Auf sie wirken nach Richtungen, die mit derselben Geraden zusammenfallen, die sich das Gleichgewicht haltenden Kräfte \(P\), \(Q\), \(R\). Die dadurch bewirkten Incremente der Abstände \(AB\), \(BC\) und \(AC\) seien \(x\), \(y\) und \(z=x+y\), weil die Puncte in der anfänglichen Geraden bleiben. Die diesen Incrementen proportionalen elastischen Kräfte setze man gleich \(fx\), \(gy\), \(hz\), so dass auf \(A\) und \(B\) nach der Richtung \(AB\) die Kräfte \(fx\) und \(-fx\) wirken, u. s. w. Hiernach hat man für das Gleichgewicht an \(A\), \(B\) und \(C\) resp. die Gleichungen:
\[P+fx+hz=0, \quad Q-fx+gy=0, \quad R-gy-hz=0,\]
oder, weil \(z=x+y\) ist:
\[P+(f+h)x+hy=0, \quad Q-fx+gy=0, \quad R-hx-(g+h)y=0.\]

Hieraus folgt zuerst die schon bekannte Bedingungsgleichung für das Gleichgewicht des ganzen Systems:
\[P+Q+R=0,\]
und sodann die Werthe der Incremente:
\[x=\frac{Qh-Pg}{fg+gh+hf}, \quad y=\frac{Rf-Qh}{fg+gh+hf},\]
und
\[z=x+y=\frac{Rf-Pg}{fg+gh+hf}.\]

Indem man also nächst den Kräften \(P\), \(Q\), \(R\) noch die Grössen \(f\), \(g\), \(h\), welche die Stärke der Elasticität für die Linien \(AB\), \(BC\), \(AC\) ausdrücken, als gegeben voraussetzt, kann man die Aenderungen \(x\), \(y\), \(z\) dieser Linien und damit zugleich die Pressungen \(fx\), \(gy\), \(hz\) derselben einzeln berechnen.

Man bemerke hierbei, dass diese drei Pressungen unbestimmt geblieben sein würden, wenn man die Puncte \(A\), \(B\), \(C\) fest, nicht elastisch mit einander verbunden, angenommen hätte, indem zur Bestimmung der gegenseitigen Lage dreier Puncte \(A\), \(B\), \(C\) in einer Geraden schon zwei Abstände, wie \(AB\) und \(BC\), hinreichen, der dritte \(AC\) aber überflüssig ist.

Auf ähnliche Weise verhält es sich auch bei jedem anderen Systeme mit einander verbundener Puncte, wenn die Anzahl der Verbindungslinien mehr als hinreichend ist, um die gegenseitige Lage der Puncte zu bestimmen. So lange man diese Linien von unveränderlicher Länge annimmt, bleiben ihre Pressungen zum Theil unbestimmt; sie lassen sich aber insgesammt einzeln angeben, wenn man die Linien elastisch veränderlich setzt.

So hat man für das Gleichgewicht zwischen Kräften, welche an \(n\) in einer Geraden liegende und elastisch mit einander verbundene \NFolio{MB3}{453}Puncte angebracht sind, und deren Richtungen in dieselbe Gerade fallen, \(n\) Gleichungen, für jeden der \(n\) Puncte nämlich eine. Aus diesen \(n\) Gleichungen wird sich zuerst die Bedingung des Gleichgewichtes herleiten lassen, welche ausdrückt, dass die Summe der angebrachten Kräfte Null ist. Die \(n-1\) übrigen davon unabhängigen Gleichungen enthalten nächst jenen äusseren Kräften noch die elastischen Kräfte und damit die den letzteren proportionalen Aenderungen der Entfernungen der Puncte. Da nun bei einem Systeme von \(n\) Puncten in einer Geraden aus \(n-1\) solchen Aenderungen, welche von einander unabhängig sind, alle übrigen gefunden werden können, so wird man mittelst jener \(n-1\) Gleichungen alle in dem Systeme vorkommenden Aenderungen, und damit die elastischen Kräfte selbst oder die Pressungen berechnen können.

Sind die \(n\) Puncte und die auf sie wirkenden äusseren Kräfte in einer und derselben Ebene begriffen, so hat man für das Gleichgewicht jedes Punctes zwei Gleichungen, also zusammen \(2n\) Gleichungen. Hieraus müssen sich nach Elimination der elastischen Kräfte die drei bekannten Gleichungen für das Gleichgewicht eines Systems von Puncten in einer Ebene ergeben. Es bleiben daher \(2n-3\) davon unabhängige Gleichungen übrig, welche die elastischen Kräfte, d. i. den Abstandsänderungen der Puncte proportionale Grössen enthalten. Mithin lassen sich auch hier alle diese Aenderungen und damit die elastischen Kräfte oder Pressungen bestimmen, da bei einem Systeme von \(n\) Puncten in einer Ebene die Anzahl der von einander unabhängigen Entfernungen, also auch ihrer Aenderungen, aus denen sich alle übrigen herleiten lassen, gleichfalls gleich \(2n-3\) ist.

Bei einem Systeme von Kräften, welche auf \(n\) Puncte im Raume wirken, hat man zunächst drei Gleichungen für das Gleichgewicht jedes Punctes, also im Ganzen \(3n\) Gleichungen, und nach Absonderung der sechs Bedingungen für das Gleichgewicht des ganzen Systemes noch \(3n-6\) Gleichungen. Ebenso gross aber ist bei \(n\) Puncten im Raume die Anzahl der von einander unabhängigen Aenderungen der Entfernungen; folglich u. s. w.

\SecKey{1.2-s312}§. 312. Kehren wir jetzt zu dem in \Go{or-1.2-s311}{§. 311} näher betrachteten \Sp{Systeme von drei elastisch mit einander verbundenen Puncten} \(A\), \(B\), \(C\) zurück und setzen, dass bloss \(A\) mit \(B\) und \(B\) mit \(C\), nicht aber auch \(A\) mit \(C\), elastisch verbunden seien, und dass nur auf \(A\) und \(C\) die Kräfte \(P\) und \(R\) wirken. Die drei Gleichungen für das Gleichgewicht werden damit:
\[P+fx=0, \quad -fx+gy=0, \quad R-gy=0,\] \NFolio{MB3}{454}woraus, ebenso wie in \Go{or-1.2-s269}{§. 269}, zu schliessen, dass, wenn auch die drei Puncte in einer Geraden zu liegen ursprünglich nicht genöthigt sind, sie doch beim Gleichgewichte der auf \(A\) und \(C\) wirkenden Kräfte \(P\) und \(R\) in einer solchen liegen, und dass alsdann diese zwei Kräfte einander gleich und direct entgegengesetzt sein müssen. Die Incremente der Entfernungen \(AB\) und \(BC\) sind resp. \(x=-P:f\) und \(y=-P:g\).

Zu einem ganz analogen Resultate gelangt man bei einer Reihe von \Sp{vier} oder \Sp{mehreren} Puncten \(A\), \(B\), \(C\), \(D\), \(\ldots\), von denen jeder mit dem nächstfolgenden elastisch verbunden ist, so dass, wenn \(AB\), \(BC\), \(CD\), \(\ldots\) sich resp. um \(x\), \(y\), \(z\), \(\ldots\), ändern, die elastischen Kräfte \(fx\), \(gy\), \(hz\), \(\ldots\) erzeugt werden. Sollen nämlich zwei auf den ersten und letzten Punct der Reihe wirkende Kräfte \(P\) und \(Q\) im Gleichgewichte sein, so müssen sämmtliche Puncte in einer Geraden liegen und die zwei Kräfte einander gleich und direct entgegengesetzt sein. Die Incremente der einzelnen Abstände aber werden:
\[x=-\frac{P}{f},\quad y=-\frac{P}{g},\quad z=-\frac{P}{h},\ldots,\]
folglich die Längenzunahme der ganzen Reihe
\[=-P\left(\frac{1}{f}+\frac{1}{g}+\frac{1}{h}+\ldots\right).\]

Nehmen wir sämmtliche Abstände \(AB\), \(BC\), \(CD\), \(\ldots\) gleich gross an und setzen auch alle die constanten \(f\), \(g\), \(h\), \(\ldots\) einander gleich, so ist, wenn \(n\) die Zahl der Abstände, und daher \(n.AB\) die anfängliche Länge der Reihe ausdrückt, das Wachsthum ihrer Länge gleich \(-nP:f=nQ:g\), also der anfänglichen Länge und den äusseren Kräften, welche am Anfang und Ende angebracht sind, proportional.

\ShortRule
\Head{\HeadMark{1.2-h2121}{Gleichgewicht an einem elastisch dehnbaren Faden}Gleichgewicht an einem elastisch dehnbaren Faden.}
\SecKey{1.2-s313}§. 313. Je kleiner man bei der eben betrachteten Reihe elastisch verbundener Puncte die einander gleichen Abstände derselben werden lässt, desto mehr nähert man sich dem Begriffe eines \Sp{gleichförmig dichten und seiner Länge nach gleichförmig elastischen Fadens}. Wenn demnach ein solcher Faden eine Länge gleich \(1\) hat, und von zwei an seinen Enden angebrachten Kräften, deren jede gleich \(1\), um eine Länge gleich \(E\) ausgedehnt wird, so wird, zufolge des vorhin von der Reihe Erwiesenen, ein Faden von derselben physischen Beschaffenheit und von einer Länge gleich \(a\) durch \NFolio{MB3}{455}zwei ihn spannende Kräfte, deren jede gleich \(P\) ist, eine Längenzunahme gleich \(aPE\) erhalten, und man ersieht zugleich, dass, indem auf diese Weise die anfängliche Länge des Fadens \(a\) sich in \(a(1+PE)\) verwandelt, seine anfängliche Dichtigkeit sich im Verhältniss \(1+PE:1\) vermindern muss.

Mit Hülfe dieser Principien können wir jetzt leicht das Gleichgewicht eines elastisch dehnbaren Fadens in Untersuchung nehmen, wenn nicht bloss an seinem Anfang und Ende, sondern auch in allen seinen übrigen Puncten \((x, y, z)\) äussere Kräfte \((X, Y, Z)\) thätig sind. Ist nämlich beim Zustande des Gleichgewichts \(\varrho\) die Dichtigkeit des Fadenelements \(ds\), mithin \(\varrho ds\) seine Masse, und bezeichnet \(T\) die Spannung des Elements, so hat man für das Gleichgewicht desselben, mag es elastisch sein, oder nicht, die drei Gleichungen (\Go{or-1.2-s280}{§. 280} und \Go{or-1.2-s286}{§. 286}):
\[\begin{gathered} X\varrho ds+d\left(T\frac{dx}{ds}\right)=0,\quad Y\varrho ds+d\left(T\frac{dy}{ds}\right)=0,\\ Z\varrho ds+d\left(T\frac{dz}{ds}\right)=0. \end{gathered}\]

Unter der Voraussetzung nun, dass der Faden vor Einwirkung der Kräfte eine gleichförmige Dichtigkeit gleich \(1\) gehabt habe und seiner Länge nach eine gleichförmige durch \(E\) bestimmte Elasticität besitze, ist die nachherige Dichtigkeit des Elements \(ds\) gleich \(1:(1+ET)\), und die drei Gleichungen für das Gleichgewicht werden damit:
\[\begin{aligned} Xds+(1+ET)d\left(T\frac{dx}{ds}\right)&=0,\\ Yds+(1+ET)d\left(T\frac{dy}{ds}\right)&=0,\\ Zds+(1+ET)d\left(T\frac{dz}{ds}\right)&=0, \end{aligned}\]
aus denen, wenn \(X\), \(Y\), \(Z\) als Functionen von \(x\), \(y\), \(z\) gegeben sind, durch Elimination von \(T\) und durch Integration die zwei Gleichungen für die Fadencurve gefunden werden können.

Ist ferner \(d\sigma\) die ursprüngliche Länge des Elements \(ds\), so hat man
\[d\sigma=\frac{ds}{1+ET},\]
woraus sich mit Hülfe des aus den vorigen Gleichungen sich ergebenden Werthes von \(T\) die durch die Kräfte bewirkte Ausdehnung \NFolio{MB3}{456}\(s-\sigma\) des ganzen Fadens oder irgend eines Theiles desselben berechnen lässt.

Man kann in dieser Hinsicht bemerken, dass, wenn man vorige drei Gleichungen resp. mit \(\frac{dx}{ds}\), \(\frac{dy}{ds}\), \(\frac{dz}{ds}\) multiplicirt und hierauf addirt, die Gleichung
\[Xdx+Ydy+Zdz+(1+ET)dT=0\]
hervorgeht (\Go{or-1.2-s283}{§. 283}, \emph{a}). Hierin \(T\) und \(dT\) durch das Verhältniss \(ds:d\sigma\) und dessen Differential ausgedrückt, kommt
\[Xdx+Ydy+Zdz+\frac{1}{2E}d\left(\frac{ds^{2}}{d\sigma^{2}}\right)=0,\]
eine Formel, wodurch sich die Ausdehnung des Fadens unmittelbar bestimmen lässt.

\SecKey{1.2-s314}§. 314. Lassen wir, um die Theorie des \Go{or-1.2-s313}{§. 313} durch ein Beispiel zu erläutern, die \Sp{Schwerkraft} \(g\) es sein, welche auf den Faden wirkt, so ist der Faden, wie im Früheren die unelastische Kettenlinie, in einer verticalen Ebene enthalten, und es sind, wenn diese zur Ebene der \(x\), \(y\) genommen wird, bloss die zwei ersten der drei Hauptgleichungen zu berücksichtigen. Hierin werden, wenn man die Axe der \(y\) vertical, nach oben zu positiv, sein lässt: \(X=0\) und \(Y=-g\), und die zwei Gleichungen selbst reduciren sich damit auf:
\[d\left(T\frac{dx}{ds}\right)=0,\quad gds=(1+ET)d\left(T\frac{dy}{ds}\right).\]

Aus der ersten dieser Gleichungen folgt, wie in \Go{or-1.2-s287}{§. 287}:
\[T=A\frac{ds}{dx},\]
und die zweite wird damit, wenn man noch, wie in \Go{or-1.2-s289}{§. 289}, den von der Tangente der Curve mit der Axe der \(y\) gebildeten Winkel gleich \(\psi\) setzt:
\[gds=\left(1+\frac{AE}{\sin\psi}\right)d.A\operatorname{cotg}\psi.\]

Hieraus folgt weiter:
\[\begin{aligned} gdx&=gds.\sin\psi=(\sin\psi+AE)d.A\operatorname{cotg}\psi,\\ gdy&=gds.\cos\psi=(\cos\psi+AE\operatorname{cotg}\psi)d.A\operatorname{cotg}\psi, \end{aligned}\]
und wenn man integrirt und \(Ah\) für \(g\) schreibt:
\[\begin{aligned} hx&=-\log\operatorname{tang}\frac{1}{2}\psi+AE.\operatorname{cotg}\psi,\\ hy&=\frac{1}{\sin\psi}+\frac{1}{2}AE.\operatorname{cotg}\psi^{2}. \end{aligned}\]

\NFolio{MB3}{457}Die Constanten sind bei diesen zwei Integrationen Null gesetzt worden, wodurch es geschieht, dass hier ebenso, wie bei der unelastischen Kettenlinie, für \(\psi=90^{\circ}\), d. i. für den tiefsten Punct oder den Scheitel der Curve, \(x=0\) und \(hy=1\) wird.

Die Elimination von \(\psi\) aus den zuletzt erhaltenen zwei Gleichungen gibt die Gleichung der Curve zwischen \(x\) und \(y\). Wir wollen aber diese Elimination nur für den Fall ausführen, wenn die Elasticität des Fadens so gering und damit \(E\) so klein ist, dass die zweite und die höheren Potenzen von \(E\) vernachlässigt werden können. Werde nun
\[AE.\operatorname{cotg}\psi=-i,\quad \frac{1}{2}AE.\operatorname{cotg}\psi^{2}=-k \tag{\emph{a}}\]
gesetzt, wo daher \(i\) und \(k\) kleine Grössen von derselben Ordnung, wie \(E\), sind. Hiermit werden jene zwei Gleichungen:
\[hx+i=-\log\operatorname{tang}\frac{1}{2}\psi,\quad hy+k=\frac{1}{\sin\psi}, \tag{\emph{b}}\]
woraus, wie in \Go{or-1.2-s289}{§. 289}:
\[2(hy+k)=e^{hx+i}+e^{-hx-i},\]
also
\[2hy=e^{hx}+e^{-hx}+i\left(e^{hx}-e^{-hx}\right)-2k \tag{\emph{c}}\]
folgt. Ferner fliesst aus (\emph{b}):
\[\operatorname{cotg}\psi=\frac{1}{2}(\operatorname{cotg}\frac{1}{2}\psi-\operatorname{tang}\frac{1}{2}\psi)=\frac{1}{2}\left(e^{hx}-e^{-hx}\right),\]
wenn man bloss das von \(i\) freie Glied beibehält. Substituirt man nun diesen Werth von \(\operatorname{cotg}\psi\) in (\emph{a}) und setzt die damit hervorgehenden Werthe von \(i\) und \(k\) in (\emph{c}), so findet sich
\[2hy=e^{hx}+e^{-hx}-\frac{1}{4}AE\left(e^{hx}-e^{-hx}\right)^{2},\]
als Gleichung der elastischen Kettenlinie.

Was hierbei noch die Ausdehnung des Fadens anlangt, so ist unter derselben Annahme, dass die höheren Potenzen von \(E\) vernachlässigt werden können, und zufolge des obigen Werthes von \(T\):
\[\begin{aligned} d\sigma&=\frac{ds}{1+ET}=ds-ETds=ds-AE\frac{ds^{2}}{dx}\\ &=ds-AEhyds=ds-Egyds, \end{aligned}\]
weil \(hydx=ds\) (\Go{or-1.2-s290}{§. 290}, \emph{c}) und \(Ah=g\).

Die Ausdehnung des Bogens \(\sigma\) ist daher
\[s-\sigma=Eg.\int yds.\]

\emph{Hiernach, und weil \((\int yds):s\) gleich dem Abstande des Schwerpunctes des Bogens \(s\) von der Directrix, ist die Ausdehnung eines Bogens \NFolio{MB3}{458}seiner Länge und dem Abstande seines Schwerpunctes von der Directrix proportional.}

\SecKey{1.2-s315}§. 315. In dem besonderen Falle, wenn von dem elastisch dehnbaren Faden \Sp{nur das eine Ende} \(B\) befestigt ist, das andere \(A\) aber frei herabhängt, und daher der Faden selbst eine Verticale bildet, ist die Spannung in jedem Puncte \(P\) des Fadens dem Gewichte des unter \(P\) befindlichen Theiles \(AP\) gleich. Setzen wir daher \(AP\) gleich \(s\), und die ursprüngliche Länge von \(AP\) gleich \(\sigma\), so haben wir \(T=g\sigma\) und
\[ds=(1+ET)d\sigma=(1+Eg\sigma)d\sigma,\]
und wenn wir von \(A\) bis \(P\) integriren:
\[s=\sigma+\frac{1}{2}Eg\sigma^{2},\]
wo \(\sigma\) und \(s\) auch die ursprüngliche und nachherige Länge des ganzen Fadens \(AB\) bedeuten können.

Ist an dem herabhängenden Ende \(A\) ein Gewicht befestigt, dessen Masse gleich \(M\), so ist \(T=g(M+\sigma)\), und es findet sich damit auf gleiche Weise
\[s=\sigma+Eg\sigma(M+\frac{1}{2}\sigma).\]

Hierauf gründet sich eine von \Sp{John Herschel}\Fn{A Treatise on Astronomy, Chap. III, Art. 189.} vorgeschlagene Methode, um das Verhältniss, in welchem die Schwerkraft auf der Oberfläche der Erde vom Aequator nach den Polen zunimmt, statt durch die bisherigen Pendelbeobachtungen, auf statischem Wege mit Hülfe eines ausdehnbaren Fadens oder einer seine Stelle vertretenden schraubenförmig gewundenen Feder zu messen. Durch kleine versuchsweise zu bestimmende Zusätze oder Verminderungen der Masse \(M\), welche an dem Faden, dessen ursprüngliche Länge gleich \(\sigma\) ist, angehängt wird, sucht man es nämlich zu bewirken, dass bei der von einem Orte zum anderen sich nicht ganz gleich bleibenden Schwerkraft, der Faden doch immer zu derselben Länge \(s\) ausgedehnt wird. Da nun alsdann in dem obigen Ausdrucke für \(s\), nächst \(\sigma\) und \(E\), noch \(s\) constant ist, so ergibt sich von einem Orte der Erde zum anderen die Schwerkraft \(g\) umgekehrt der jedesmal angehängten Masse, vermehrt um die halbe Masse des Fadens, proportional.

\ShortRule
\NFolio{MB3}{459}\Head{\HeadMark{1.2-h2139}{Gleichgewicht an einem elastisch biegsamen Faden}Gleichgewicht an einem elastisch biegsamen Faden.}
\SecKey{1.2-s316}§. 316. Die Kraft der Elasticität kann sich an einem Faden ausserdem, dass sie die \Sp{Ausdehnung} desselben zu verhindern strebt, auch dadurch äussern, dass sie der \Sp{Biegung} des Fadens, d. i. den Kräften, welche seine ursprüngliche Krümmung zu ändern suchen, sich widersetzt. Um auch diese Aeusserung der Elasticität zu untersuchen und dabei auf das Einfachste zu Werke zu gehen, wollen wir die erstere Art von Elasticität jetzt unwirksam sein lassen, also die Elemente des Fadens von unveränderlicher Länge setzen und für die anfängliche Form des Fadens eine Gerade annehmen.

Sind demnach \(AB\) und \(BC\) (vergl. \Go{or-fig-MB3_459.85}{Fig. 85}) zwei nächstfolgende Elemente des Fadens, so sollen sich, sobald \(BC\) nicht mehr die geradlinige Fortsetzung von \(AB\) ist, sondern mit \(AB\) einen Winkel macht, elastische Kräfte erzeugen, welche die anfängliche geradlinige Lage wieder herzustellen streben. Diese elastischen Kräfte werden ohne Wirkung sein, sobald man irgend zwei Puncte \(D\) und \(E\) des einen und anderen Schenkels in ihrer jetzigen Lage durch eine Linie \(DE\) von unveränderlicher Länge mit einander verbindet; sie werden daher mit den Spannungen dieser Linie in \(D\) und \(E\) das Gleichgewicht halten und folglich als zwei einander gleiche Kräfte anzusehen sein, welche auf zwei beliebige Puncte \(D\) und \(E\) der Schenkel nach direct entgegengesetzten Richtungen wirken.

\Figs{\OneFig{MB3_459.85}{85}}
Die Elasticität des Winkels \(ABC\) wird hiernach gegeben sein, wenn man für irgend zwei Puncte seiner Schenkel die gemeinschaftliche Grösse dieser zwei einander direct entgegengesetzten Kräfte kennt, und es muss sich daraus die gemeinschaftliche Grösse an\Sic{101} irgend zwei anderen Puncten der Schenkel nach direct entgegengesetzten Richtungen anzubringenden mit der Elasticität gleichwirkenden Kräfte bestimmen lassen.

In der That, sollen zwei an den Puncten \(D\) und \(E\) der Schenkel eines beliebig veränderlichen und frei beweglichen Winkels \(ABC\) nach direct entgegengesetzten Richtungen angebrachte einander gleiche Kräfte \(Dd\) und \(Ee\) mit zwei anderen an den Puncten \(F\) und \(G\) der Schenkel angebrachten Kräften \(Ff\) und \(Gg\) gleiche Wirkung \NFolio{MB3}{460}haben, also mit \(fF\) und \(gG\) im Gleichgewichte sein, so müssen auch letztere einander gleich und direct entgegengesetzt sein, indem sonst, wenn die gegenseitige Entfernung der Puncte \(D\) und \(E\) unveränderlich gemacht und damit die Wirkung der Kräfte \(Dd\) und \(Ee\) aufgehoben würde, das Gleichgewicht nicht bestehen könnte. Es müssen ferner die Kräfte \(Dd\) und \(fF\) in Bezug auf den Punct \(B\) einander gleiche und entgegengesetzte Momente haben, damit sie, wenn der Punct \(B\) unbeweglich gemacht wird, den Schenkel \(AB\) nicht zu drehen vermögen. Dasselbe gilt von den Kräften \(Ee\) und \(gG\) am anderen Schenkel \(BC\).

Und umgekehrt: Sind \(Dd\) und \(Ee\) sowohl, als \(fF\) und \(gG\), einander gleich und direct entgegengesetzt, und haben \(Dd\) und \(fF\), folglich auch \(Ee\) und \(gG\), in Bezug auf \(B\) einander gleiche und entgegengesetzte Momente, so herrscht Gleichgewicht. Denn wegen der gleichen Momente haben \(Dd\) und \(fF\) sowohl, als \(Ee\) und \(gG\), eine durch \(B\) gehende Resultante. Beide Resultanten aber sind einander gleich und entgegengesetzt, weil in derselben Beziehung \(Dd\) und \(fF\) zu \(Ee\) und \(gG\) stehen.

Kann demnach die Elasticität des Winkels \(ABC\) durch die Kräfte \(Dd\) und \(Ee\) dargestellt werden, so kann sie es auch durch die Kräfte \(Ff\) und \(Gg\), wenn anders das Moment jeder der letzteren Kräfte dem Moment jeder der ersteren in Bezug auf die Spitze \(B\) des Winkels gleich ist. Die Elasticität des Winkels \(ABC\) ist folglich durch dieses Moment vollkommen gegeben, indem damit für je zwei beliebig in den Schenkeln angenommene Puncte \(D\) und \(E\) die daselbst anzubringenden mit der Elasticität gleichwirkenden Kräfte gefunden werden können. Man hat nämlich, wenn \(u\) das Moment der am Schenkel \(BC\) anzubringenden Kraft, also \(-u\) das Moment der Kraft am Schenkel \(AB\), bezeichnet:
\[dD=Ee=\frac{BEe}{BDE}\cdot DE=\frac{u.DE}{2BDE}=\frac{u}{DB.\sin EDB}.\]

Uebrigens müssen die zwei Kräfte so gerichtet sein, dass, wenn ihre Angriffspuncte beide in die Schenkel des Winkels selbst, oder beide in ihre Verlängerungen über die Spitze hinaus fallen, sie die Puncte von einander zu entfernen streben, dagegen die Puncte einander zu nähern suchen, wenn der eine in den einen Schenkel und der andere in die Verlängerung des anderen Schenkels über die Spitze fällt.

\SecKey{1.2-s317}§. 317. Durch die angestellten Betrachtungen sind wir in den Stand gesetzt, aus den im Früheren entwickelten Gleichungen für \NFolio{MB3}{461}das Gleichgewicht zwischen Kräften an einem vollkommen biegsamen Faden die \Sp{Gleichungen für das Gleichgewicht an einem elastisch biegsamen Faden} herzuleiten. Ist nämlich ein solcher, der ursprünglich geradlinig war, durch äussere Kräfte zu der Curve \(A\ldots IKLMN\) (vergl. \Go{or-fig-MB3_461.86}{Fig. 86}), gebogen worden, so können wir uns das Streben je zweier nächstfolgenden Elemente desselben, wie \(IK\) und \(KL\), sich geradlinig neben einander zu legen, durch zwei einander gleiche Kräfte hervorgebracht denken, welche auf zwei beliebige Puncte der Elemente selbst, etwa auf \(I\) und \(L\), nach den direct entgegengesetzten Richtungen \(LI\) und \(IL\) wirken. Indem wir daher solche Paare von Kräften für die Elasticität der von je zwei nächstfolgenden Elementen gebildeten Winkel substituiren, haben wir es wiederum mit einem vollkommen biegsamen Faden zu thun, auf dessen Elemente ausser den äusseren Kräften noch andere durch die Elasticität bestimmte Kräfte, gleich den äusseren, wirken, und wir können nun die im Obigen für das Gleichgewicht zwischen bloss äusseren Kräften erhaltenen Gleichungen auch auf den gegenwärtigen Fall anwenden.

\Figs{\OneFig{MB3_461.86}{86}}
Am Geeignetsten hierzu sind die in \Go{or-1.2-s281}{§. 281}, \emph{b} gegebenen Momentengleichungen. Sind nämlich, wie wir für's erste annehmen wollen, der Faden und die auf ihn wirkenden äusseren Kräfte in einer und derselben Ebene enthalten, so hat man nur auszudrücken, dass das Moment aller auf den Faden von seinem Anfange \(A\) bis zu irgend einem anderen Puncte \(M\) desselben wirkenden Kräfte in Bezug auf letzteren Punct Null ist. Es ist aber dieses Moment, wenn zur Ebene des Fadens die der \(x\), \(y\) genommen wird, wenn auf jedes seiner Elemente \(ds\) die äussere Kraft \((Xds, Yds)\) wirkt, und wenn \(x\), \(y\) die Coordinaten von \(M\) sind,
\[=\int dy\int Xds-\int dx\int Yds.\]

Mit diesem Momente ist daher jetzt das auf \(M\) bezogene Moment aller von \(A\) bis \(M\) für die Elasticität substituirten Kräfte zu einer Summe zu vereinigen und diese Summe gleich Null setzen\Sic{102}. Das Moment der letzteren Kräfte reducirt sich aber auf das Moment der Kraft allein, welche auf das letzte Element \(LM\) wirkt und mit einer ihr gleichen und direct entgegengesetzten Kraft an dem nicht mehr zum Bogen \(AM\) gehörigen Elemente \(MN\) die Stelle der Elasticität des Winkels \(LMN\) vertritt. Denn alle übrigen von \(A\) bis \(M\) für die Elasticität zu substituirenden Kräfte sind paarweise einander \NFolio{MB3}{462}gleich und direct entgegengesetzt, und es ist folglich ihr Moment in Bezug auf \(M\), oder auf irgend einen anderen Punct der Ebene, gleich Null. Setzen wir daher noch von den zwei die Elasticität des Winkels \(LMN\) darstellenden Kräften das auf \(M\) bezogene Moment der auf den Schenkel \(MN\) wirkenden gleich \(u\), also das Moment der auf \(LM\) wirkenden gleich \(-u\), so ist
\[\int dy\int Xds-\int dx\int Yds=u \tag{\emph{A}}\]
die verlangte Gleichung des Gleichgewichtes.

\SecKey{1.2-s318}§. 318. \Sp{Zusätze}. \emph{a}) Werden für die zwei elastischen Kräfte am Winkel \(LMN\) die Puncte \(L\) und \(N\) zu Angriffspuncten genommen, so sind resp. \(NL\) und \(LN\) die Richtungen dieser Kräfte. Das Moment \(u\) hat folglich einerlei Zeichen mit der Dreiecksfläche \(MLN\), also auch mit dem unendlich kleinen Winkel \(MN^{\wedge}LM\), um welchen das Element \(MN\) gedreht werden muss, bis es in die Richtung des Elementes \(LM\) fällt, also das entgegengesetzte Zeichen des Winkels \(LM^{\wedge}MN\) oder \(d\psi\), wenn \(\psi\) den Winkel von \(LM\) mit der Axe der \(x\), und folglich \(\psi+d\psi\) den Winkel von \(MN\) mit derselben Axe bezeichnet. Das Moment \(u\) ist daher positiv oder negativ, jenachdem dieser Winkel \(\psi\) ab- oder zunimmt.

\emph{b}) Unter derselben Annahme, dass \(L\) und \(N\) die Angriffspuncte der zwei elastischen Kräfte des Winkels \(LMN\) sind, ist die gemeinschaftliche Intensität dieser Kräfte gleich \(u:LM.\sin NLM\) (\Go{or-1.2-s316}{§. 316}), also unendlich gross von der zweiten Ordnung, weil \(u\) nach der letzten Gleichung in \Go{or-1.2-s317}{§. 317} eine endliche Grösse ist.

Will man die Elasticität des Winkels durch endliche Kräfte darstellen, so nehme man zum Angriffe der auf \(LM\) wirkenden Kraft einen Punct \(l\), der in der geradlinigen Verlängerung von \(LM\) in endlicher Entfernung von \(M\) liegt, lege durch \(l\) unter einem endlichen Winkel mit \(LM\) eine Gerade, welche die Verlängerung von \(MN\) in \(n\) treffe, und lasse \(n\) den Angriffspunct der Kraft an \(MN\) sein. Die beiden Kräfte haben alsdann die Richtungen \(ln\) und \(nl\), und ihre gemeinschaftliche Grösse ist gleich \(u:Ml.\sin Mln\), also endlich.

\emph{c}) Wird von dem im Gleichgewichte befindlichen elastischen Faden \(AMO\) ein Theil \(MO\) getrennt, und soll der übrig bleibende Theil \(AM\) im Gleichgewichte verharren, so ist es hier nicht, wie beim vollkommen biegsamen Faden, hinreichend, den Endpunct \(M\) dieses Theiles unbeweglich zu machen. Denn auf den Theil \(AM\) wirkt der Theil \(MO\) nicht allein durch die in \(M\) ausgeübte Pressung, sondern auch durch die eine der zwei elastischen Kräfte des Winkels \(LMN\), welche irgendwo in \(LM\), etwa in \(L\), nur nicht in \NFolio{MB3}{463}\(M\) selbst, ihren Angriffspunct hat. Soll daher der Theil \(AM\) nach Wegnahme des Theiles \(MO\) im Gleichgewichte noch bleiben, so müssen entweder zwei, die Stelle jener Pressung und dieser elastischen Kraft vertretende Kräfte hinzugefügt werden, oder man muss die Angriffspuncte \(M\) und \(L\) dieser zwei Kräfte, und somit das Element \(LM\) selbst, unbeweglich machen.

\emph{d}) Die zwei an dem Elemente \(LM\) hinzuzufügenden Kräfte lassen sich im Allgemeinen zu einer einzigen Kraft zusammensetzen, und es reicht dann zur Erhaltung des Gleichgewichtes hin, diese eine Kraft, welche \(R\) heisse, an irgend einem Puncte ihrer Richtung, der aber mit dem Elemente \(LM\) fest verbunden sein muss, anzubringen, oder einen solchen Punct unbeweglich zu machen. Da das Gleichgewicht noch am Fadentheile \(AM\) fortdauern muss, wenn derselbe steif angenommen wird, so muss die Kraft \(R\) mit den äusseren Kräften an \(AM\) ebenso, wie an einem festen Körper, im Gleichgewichte sein. Der Ausdruck von \(R\) ist daher \((-\int Xds, -\int Yds)\), und das Moment von \(R\) in Bezug auf \(M\), gleich \(-u\), da das Moment der äusseren Kräfte in Bezug auf denselben Punct gleich \(u\) war. Hiermit ist die Grösse und Richtung von \(R\) vollkommen bestimmt.

\emph{e}) Man denke sich die Kraft \(R\) in demjenigen Puncte \(m\) ihrer Richtung angebracht, in welchem sie die Verlängerung des Elementes \(LM\), d. i. die in \(M\) an die Curve gelegte Tangente, schneidet, und zerlege sie hier in zwei Kräfte \(T\) und \(V\), von denen \(T\) in die Richtung der Tangente fällt, und \(V\) mit dieser Richtung \(90^{\circ}\) macht. Sei zu dem Ende noch der Winkel von \(R\) mit der Axe der \(x\) gleich \(\varphi\), und der Winkel des Elementes \(ds\) mit derselben Axe gleich \(\psi\), so hat man
\[\begin{aligned} R\cos\varphi&=-\int Xds,\quad & R\sin\varphi&=-\int Yds,\\ ds\cos\psi&=dx,\quad & ds\sin\psi&=dy, \end{aligned}\]
und daher:
\[\begin{gathered} T=R\cos(\varphi-\psi)=-\frac{dx}{ds}\int Xds-\frac{dy}{ds}\int Yds,\\ V=R\sin(\varphi-\psi)=-\frac{dx}{ds}\int Yds+\frac{dy}{ds}\int Xds=\frac{du}{ds}. \end{gathered}\]

Nun ist in Bezug auf den Punct \(M\) das Moment von \(T\) gleich Null und das Moment von \(V\) gleich \(Mm.V\), folglich auch das Moment der Resultante \(R\) von \(T\) und \(V\) gleich \(Mm.V\). Das Moment von \(R\) ist aber nach \emph{d}) gleich \(-u\), folglich ist
\[Mm=-\frac{u}{V}=-\frac{ds(\int dy\int Xds-\int dx\int Yds)}{dy\int Xds-dx\int Yds}=-\frac{uds}{du},\] \NFolio{MB3}{464}wodurch der Punct \(m\) in der Richtung von \(R\) bestimmt ist. --- Statt das Element \(LM\) unbeweglich anzunehmen, reicht es daher auch hin, den in der geradlinigen Verlängerung von \(LM\) liegenden Punct \(m\) unbeweglich sein zu lassen.

\emph{f}) Ist der Faden nicht elastisch, so genügt zur Erhaltung des Gleichgewichtes des in \(M\) unterbrochenen Theils \(AM\) eine auf \(M\) nach der Richtung der Tangente wirkende Kraft, welche im Obigen die Spannung des Fadens genannt wurde. Bei dem elastischen Faden aber ist zur Bewahrung des Gleichgewichtes die Kraft \(T\), deren Richtung in die Tangente fällt, und für deren Angriffspunct \(M\) selbst genommen werden kann, noch nicht hinreichend, sondern es muss noch die auf der Tangente in \(m\) normale Kraft \(V\) hinzugefügt werden, oder, was auf dasselbe hinauskommt, es muss das Element \(LM\) durch irgend welche Mittel, --- etwa durch zwei unbewegliche Puncte, an denen es verschiebbar ist, --- nur in sich selbst beweglich gemacht werden. Wollen wir daher auf analoge Weise, wie beim vollkommen biegsamen Faden, auch bei dem \Sp{elastischen} von der \Sp{Spannung} sprechen, so haben wir sie als \Sp{die Kraft zu definiren}, die, wenn der Faden irgendwo unterbrochen und das letzte Element daselbst bloss in der Richtung der Tangente beweglich gemacht wird, zur Erhaltung des Gleichgewichtes nach derselben Richtung am letzten Puncte angebracht werden muss.

Die Kraft \(T\) ist daher die Spannung der elastischen Linie, und zwar eine wirkliche Spannung, wie bei vollkommen biegsamen Fäden, oder eine Pressung, jenachdem sich \(T\) positiv oder negativ findet.

Uebrigens ergibt sich derselbe Ausdruck, den wir jetzt für die Spannung am elastischen Faden gefunden haben, auch für die Spannung am vollkommen biegsamen Faden, wenn man die für letzteren geltenden Gleichungen
\[\int Xds+T\xi=0,\text{ und }\int Yds+T\eta=0\quad\text{(§. 280)},\]
wo \(\xi=dx:ds\) und \(\eta=dy:ds\), resp. mit \(\xi\) und \(\eta\) multiplicirt und hierauf addirt.

\SecKey{1.2-s319}§. 319. In der am Ende des \Go{or-1.2-s317}{§. 317} erhaltenen Gleichung (\emph{A}) für das Gleichgewicht des elastischen Fadens ist noch der von einem Puncte des Fadens zum anderen veränderliche Werth des \Sp{Moments} \(u\) zu bestimmen übrig. In dieser Hinsicht erwäge man zuerst, dass unter der Voraussetzung eines gleichförmig elastischen Fadens, und wenn man alle Elemente des Fadens von gleicher Länge annimmt, die Veränderlichkeit des Momentes \(u\) von einem Puncte \(M\) des Fadens zum anderen bloss von der Veränderlichkeit des Winkels \(d\psi\), um welchen das Element \(MN\) von der Richtung des vorhergehenden \NFolio{MB3}{465}\(LM\) abgelenkt worden, abhängig sein kann. Von dieser Abhängigkeit ist aber im Allgemeinen gewiss, dass mit der Zunahme des Winkels \(d\psi\) auch das Moment \(u\) wachsen muss. Lässt man nämlich von den zwei Elementen \(LM\) und \(MN\) das eine \(LM\) unbeweglich werden und normal auf das andere \(MN\) in einem bestimmten Puncte \(N'\) eine Kraft \(p\) wirken, welche dieses Element in der geneigten Lage, die es gegen das erstere haben soll, zu erhalten im Stande ist, so muss die Kraft \(p\), folglich auch ihr auf \(M\) bezogenes Moment, d. i. \(MN'.p\), um so grösser sein, je grösser die Neigung \(d\psi\) von \(MN\) gegen \(LM\) ist.

Am Einfachsten ist es nun, und stimmt auch sehr wohl mit der Erfahrung überein, die Kraft \(p\) bei unverändertem Angriffspuncte \(N'\), und somit ihr Moment, welches nach \Go{or-1.2-s316}{§. 316} mit dem Momente \(u\) der Elasticität des Winkels \(LMN\) einerlei ist, dem Winkel \(d\psi\) proportional anzunehmen. Hiernach, und weil \(u\) zufolge der Gleichung (\emph{A}) eine endliche Grösse ist, die mit \(-d\psi\) einerlei Zeichen hat (\Go{or-1.2-s318}{§. 318}, \emph{a}), und weil \(ds\) constant angenommen worden, haben wir
\[u=-\frac{\varepsilon d\psi}{ds}\]
zu setzen, wo \(\varepsilon\) eine positive von der Elasticität des Fadens abhängende constante Grösse bedeutet, und wobei die Unveränderlichkeit von \(ds\) nicht mehr in Betracht kommt, da es sich nunmehr bloss um das Verhältniss von \(d\psi\) zu \(ds\) handelt.

Noch andere Ausdrücke für \(u\) sind:
\[u=-\frac{2\varepsilon\Delta}{ds^{3}}=\frac{\varepsilon}{r}=\varepsilon\frac{dyd^{2}x-dxd^{2}y}{ds^{3}}.\]

Hierin bezeichnet \(\Delta\) das Elementardreieck \(LMN=\frac{1}{2}ds^{2}d\psi\) und \(r\) den Krümmungshalbmesser in \(M\) (\Go{or-1.2-s273}{§. 273}), der positiv oder negativ zu rechnen ist, jenachdem der Winkel \(\psi\) ab- oder zunimmt. Der vierte Ausdruck für \(u\) ergibt sich unmittelbar aus dem ersten durch Differentation\Sic{103} der Gleichung \(\operatorname{tang}\psi=dy:dx\).

Wird der vierte Ausdruck für \(u\) in der Gleichung (\emph{A}) substituirt, so kommt:
\[\int dy\int Xds-\int dx\int Yds=\varepsilon\frac{dyd^{2}x-dxd^{2}y}{ds^{3}} \tag{\emph{B}}\]
als die Differentialgleichung für das Gleichgewicht am elastisch biegsamen Faden in einer Ebene; sie drückt aus, \emph{dass das auf irgend welchen Punct des Fadens bezogene Moment aller äusseren auf den Faden von seinem Anfange bis zu diesem Puncte wirkenden Kräfte der Krümmung des Fadens in demselben Puncte proportional ist.}

Mit Hülfe dieser Gleichung lässt sich, wenn \(X\) und \(Y\) gegebene \NFolio{MB3}{466}Functionen von \(x\) und \(y\) sind, und daher auf jeden Punct des Fadens eine Kraft wirkt, deren Grösse und Richtung von dem Orte des Punctes in der Ebene auf gegebene Weise abhängt, die Gleichung für die Fadencurve herleiten. Bei den deshalb nöthigen Integrationen kommen fünf willkürliche Constanten hinzu, nämlich drei von der rechten\Sic{104} Seite der Gleichung, wie beim vollkommen biegsamen Faden (\Go{or-1.2-s281}{§. 281}, \emph{d}), und zwei von der linken\Sic{105} Seite, weil diese noch Differentiale der zweiten Ordnung enthält. Von diesen fünf Constanten lassen sich, wie beim nicht elastischen Faden in \Go{or-1.2-s281}{§. 281}, drei dadurch bestimmen, dass der Faden durch zwei gegebene Puncte gehen, und dass der dazwischen enthaltene Theil des Fadens von gegebener Länge sein soll; die vierte und fünfte Constante können durch gegebene Richtungen der Elemente des Fadens in den beiden Puncten bestimmt werden.

Bei einem elastisch biegsamen Faden in einer Ebene, an welchem in der Ebene wirkende Kräfte sich das Gleichgewicht halten sollen, können daher zwei Puncte, durch welche der Faden gehen soll, die Richtungen der Tangenten des Fadens in diesen Puncten und die Länge des Fadens von dem einen Puncte zum anderen nach Belieben genommen werden. Sind aber diese Stücke bestimmt, so ist damit auch die Gestalt des Fadens beim Gleichgewichte vollkommen bestimmt.

\SecKey{1.2-s320}§. 320. Die \Go{or-1.2-s319}{§. 319} erhaltene Gleichung (\emph{B}) wollen wir jetzt auf den einfachst möglichen Fall anwenden, wenn nicht auf die einzelnen Elemente des Fadens Kräfte wirken, sondern bloss der Anfangs- und Endpunct des Fadens gegebene Oerter einnehmen und der Faden daselbst gegebene Linien zu berühren genöthigt ist, oder, was auf dasselbe hinauskommt: wenn das erste und letzte Element des Fadens in gegebenen Lagen befestigt sind. Die unter dieser Bedingung von einem elastisch biegsamen, gleichförmig elastischen und ursprünglich geradlinigen Faden gebildete Curve wird vorzugsweise \Sp{die elastische Linie} genannt.

Statt das eine oder das andere der beiden Grenzelemente unbeweglich anzunehmen, kann man auf zwei Puncte des Elementes selbst zwei Kräfte wirken lassen, oder auch eine einzige Kraft, als die Resultante jener, an einem mit dem Elemente fest verbundenen Puncte anbringen (\Go{or-1.2-s318}{§. 318}, \emph{d}). Zufolge des \Go{or-1.2-s319}{§. 319} ist alsdann auszudrücken, dass das Moment der zwei Kräfte am ersten Elemente, also auch das Moment ihrer Resultante, wenn es auf den Punct \((x, y)\) der Curve bezogen wird, dem Krümmungshalbmesser an diesem Puncte umgekehrt proportional ist.

\NFolio{MB3}{467}Ist demnach \((A, B)\) die Resultante der auf das erste Element wirkenden Kräfte und \((a, b)\) ein Punct der Resultante, der mit dem Elemente in fester Verbindung steht, so hat man für die elastische Linie die Gleichung
\[B(a-x)-A(b-y)=\frac{\varepsilon}{r},\]
eine Gleichung, die auch unmittelbar aus der allgemeinen Gleichung (\emph{B}) hätte hergeleitet werden können, wenn man \(X=0\), \(Y=0\), die hiernach constanten Grössen \(\int Xds\), \(\int Yds\) resp. gleich \(A\), \(B\) und die nach der letzten Integration links noch hinzuzufügende Constante gleich \(Ba-Ab\) gesetzt hätte.

Die Kraft \((A, B)\), welche auf einen mit dem ersten Elemente verbundenen Punct wirkt, und die Resultante der das letzte Element afficirenden Kräfte müssen, weil sie die einzigen auf den Faden wirkenden äusseren Kräfte sind, einander gleich und direct entgegengesetzt sein. Die Gerade, in welcher ihre Richtungen gemeinschaftlich enthalten sind, heisse \Sp{die Axe} der elastischen Linie. Lassen wir mit dieser Axe die Axe der \(x\) zusammenfallen, so werden \(B=0\), \(b=0\), und die Gleichung gewinnt die höchst einfache Gestalt:
\[Ay=\frac{\varepsilon}{r}.\]

\emph{Die elastische Linie besitzt hiernach die charakteristische Eigenschaft, dass ihre Krümmung in jedem ihrer Puncte dem Abstande des Punctes von der Axe proportional ist.}

An gleichweit von der Axe abstehenden Puncten ist daher auch die Krümmung gleich gross, und an ungleich entfernten verschieden: an dem entfernteren grösser und an dem näheren geringer. An den Stellen, wo die Curve von der einen auf die andere Seite der Axe sich wendet, geht die Krümmung durch Null aus dem Positiven ins Negative, oder umgekehrt, über, d. h. die Curve hat an jeder Stelle, wo sie die Axe schneidet, einen Wendepunct. Auch kann sie nirgendwo anders einen solchen haben, da nur für \(y=0\) der Krümmungshalbmesser \(r\) unendlich gross werden kann.

Endlich erhellt, dass wenn der erste oder letzte Punct des Fadens in die Axe fällt, die mit dem Elemente daselbst in Verbindung zu setzende Kraft \(A\) an ihm selbst, nicht erst an einem anderen mit ihm verbundenen Puncte, angebracht werden kann. So ist z. B. bei einem durch eine Sehne gespannten elastischen Bogen die Sehne selbst die Axe, und die Spannung der Sehne gleich der mit \(A\) bezeichneten Kraft. Die Krümmung des Bogens ist daher an seinen beiden Enden Null und in dem von der Sehne entferntesten Puncte \NFolio{MB3}{468}am stärksten. Ebenso ist bei einem elastischen Stabe, dessen erstes Element in irgend einer Lage unbeweglich gemacht wird, und an dessen letztes Element ein Faden mit einem angehängten Gewichte befestigt wird, die verticale Linie des Fadens die Axe der von dem Stabe gebildeten elastischen Curve.

\SecKey{1.2-s321}§. 321. Um aus der Gleichung der Curve zwischen \(y\) und \(r\) eine Gleichung zwischen \(x\) und \(y\) herzuleiten, führe man zunächst statt \(r\) den Winkel \(\psi\) ein, den das Element \(ds\) mit der Axe macht, und es wird (\Go{or-1.2-s319}{§. 319}):
\[Ay=\frac{\varepsilon}{r}=-\frac{\varepsilon d\psi}{ds}.\]
Die Differentiation dieser Gleichung gibt:
\[Ady=A\sin\psi ds=-\varepsilon d\left(\frac{d\psi}{ds}\right).\]
Multiplicirt man hierein \(\frac{d\psi}{ds}\) und integrirt dann, so kommt:
\[A\cos\psi+C=\frac{1}{2}\varepsilon\left(\frac{d\psi}{ds}\right)^{2}=\frac{A^{2}y^{2}}{2\varepsilon}.\]

Die Constante \(C\) kann man unter anderen durch die grösste Abweichung der Curve von der Axe, d. i. durch den grössten Werth von \(y\), welcher \(h\) heisse, bestimmen. Er findet statt für \(\psi=0\), oder für \(\psi=180^{\circ}\), jenachdem man die Axe der \(x\), d. i. die Axe der elastischen Linie, nach der einen oder nach der anderen Seite zu positiv sein lässt. Man wähle diejenige Richtung dieser Axe zur positiven, bei welcher für den grössten Werth von \(y\), \(\psi\) gleich Null wird, und man hat:
\[A+C=\frac{A^{2}}{2\varepsilon}h^{2},\]
folglich
\[2\varepsilon(1-\cos\psi)=A(h^{2}-y^{2}),\]
woraus zugleich ersichtlich, dass die Richtung der auf den Anfang der Curve in der Axe wirkenden Kraft \(A\) mit der für die Axe festgesetzten positiven Richtung übereinstimmt; denn \(\varepsilon\) sowohl, als \(h^{2}-y^{2}\), ist positiv.

Setzt man nun noch
\[\frac{A}{2\varepsilon}(h^{2}-y^{2})=z^{2},\]
so wird
\[\frac{dx}{ds}=\cos\psi=1-z^{2},\]
und
\NFolio{MB3}{469}\[\frac{dx}{dy}=\frac{\cos\psi}{\sin\psi}=\frac{\cos\psi}{\sqrt{1-\cos\psi}\sqrt{1+\cos\psi}},\]
d. i.
\[dz\Sic{106}=\frac{1-z^{2}}{z\sqrt{2-z^{2}}}dy.\]

Weil \(z\) eine bekannte Function von \(y\) ist, so sind in dieser Gleichung die Veränderlichen getrennt, und die dadurch mögliche Integration gibt die verlangte Gleichung zwischen \(x\) und \(y\). Indessen hängt diese Integration von der Rectification der Kegelschnitte ab und ist daher durch einen geschlossenen Ausdruck nicht ausführbar.

Was noch die Spannung der elastischen Linie anlangt, so ist hier wegen \(\int Xds=A\) und \(\int Yds=B=0\):
\[T=-A\frac{dx}{ds}=-A\cos\psi\quad\text{(§. 318, \emph{e})}.\]

\emph{Die Spannung in irgend einem Puncte der elastischen Linie ist demnach dem Cosinus des Winkels proportional, den die Berührende daselbst mit der Axe macht, und ist eine Pressung oder eine wirkliche Spannung, jenachdem \(dx\) positiv oder negativ ist, d. h. jenachdem, wenn man in der Curve vom Anfange zum Ende fortgeht, die Richtung dieses Weges, wenn sie nach der Richtung der am Anfange wirkenden Kraft \(A\) geschätzt wird, mit dieser Richtung, als der positiven Richtung der Axe der \(x\), übereinstimmt, oder ihr entgegengesetzt ist.}

In dem von der Axe entferntesten Puncte, wo \(dx=ds\), ist daher die Spannung stets eine Pressung und hat unter allen Pressungen und eigentlichen Spannungen den absolut grössten Werth gleich \(A\).

Bei der elastischen Linie \(PRSTQ\) (vergl. \Go{or-fig-MB3_469.87_a}{Fig. 87}, \emph{a} und \emph{b}) z. B., auf deren Anfangspunct \(P\) und Endpunct \(Q\) gleiche und entgegengesetzte Kräfte nach den Richtungen \(MP\) und \(NQ\) wirken, wo daher \(PQ\) die Axe und \(MP\) die positive Richtung derselben ist, und wo die in \(R\) und \(T\) an die Curve gelegten Tangenten die Axe rechtwinklig treffen, nimmt \(x\) von \(P\) bis \(R\) ab, von \(R\) bis \(T\) zu und von \(T\) bis \(Q\) \NFolio{MB3}{470}wieder ab. Mithin findet von \(P\) bis \(R\) und von \(T\) bis \(Q\) wirkliche Spannung, von \(R\) bis \(T\) aber Pressung statt. In \(R\) und \(T\), wo \(dx=0\), geht die eine in die andere durch Null über.

\Figs{\OneFig{MB3_469.87_a}{87, a}}
\Figs{\OneFig{MB3_469.87_b}{87, b}}
Bei der weniger gekrümmten Linie \(PSQ\) (vergl. \Go{or-fig-MB3_470.88}{Fig. 88}) nimmt \(x\) von \(P\) bis \(Q\) fortwährend zu, und es herrscht folglich hier überall Pressung. In beiderlei Curven aber bezeichnet \(S\) den von der Axe entlegensten Punct, wo die Pressung am stärksten ist.

\Figs{\OneFig{MB3_470.88}{88}}
\SecKey{1.2-s322}§. 322. Entwickelt man in der in \Go{or-1.2-s321}{§. 321} erhaltenen Differentialgleichung den Coëfficienten von \(dy\) in eine nach wachsenden Potenzen von \(x\Sic{107}\) fortlaufende Reihe, so wird diese, wenn die Curve nur wenig von ihrer Axe abweicht, wenn also \(h\), und folglich auch \(z\) nur klein ist, schnell convergiren. Für eine sehr geringe Abweichung kann es hinreichen, nur das erste Glied dieser Reihe beizubehalten; man hat alsdann:
\[dx=\frac{dy}{\sqrt{2.z}}\Sic{108}=\sqrt{\frac{\varepsilon}{A}}\cdot\frac{dy}{\sqrt{h^{2}-y^{2}}},\]
und wenn man integrirt:
\[y=h\sin\left(\sqrt{\frac{A}{\varepsilon}}\cdot x\right),\]
wo die neue Constante unter der Voraussetzung, dass \(y\) mit \(x\) zugleich verschwinden soll, weggelassen ist. Die hierdurch ausgedrückte Linie läuft wellenförmig über und unter der Axe hin (vergl. \Go{or-fig-MB3_470.89}{Fig. 89}) und schneidet sie in Puncten \(F\), \(H\), \(K\), \(M\), deren jeder von dem nächstfolgenden um ein Intervall gleich \(\pi\sqrt{\varepsilon:A}\) entfernt ist, wo \(\pi\) gleich der halben Peripherie eines Kreises ist, dessen Halbmesser gleich \(1\). Mitten zwischen je zwei solchen Puncten ist die Abweichung der Curve von der Axe am grössten, nämlich gleich \(h\).

\Figs{\OneFig{MB3_470.89}{89}}
Setzt man den Bogen \(FGH\) der Curve, der zwischen zwei nächstfolgende Durchschnitte derselben mit der Axe fällt, gleich \(l\), so ist \(l\) grösser als der davon überspannte Theil \(\pi\sqrt{\varepsilon:A}\) der Axe, mithin:
\NFolio{MB3}{471}\[A>\frac{\pi^{2}\varepsilon}{l^{2}}.\]

Da nun, wenn der Bogen \(FGH\) für sich im Gleichgewichte sein soll, die zwei einander gleichen und direct entgegengesetzten Kräfte \(A\) unmittelbar an dem Anfangs- und Endpuncte des Bogens angebracht werden müssen, so ziehen wir hieraus den merkwürdigen Schluss:

\emph{Soll eine elastische Gerade durch zwei an ihren Enden angebrachte einander gleiche und entgegenwirkende Kräfte zu einem Bogen gekrümmt werden, so muss die gemeinschaftliche Intensität der Kräfte ein gewisses Minimum überschreiten. Dieses Minimum von Intensität, welches man auch \Sp{die elastische Kraft der Geraden} nennt, ist im directen Verhältnisse des Coëfficienten der Elasticität \(\varepsilon\) und im umgekehrten quadratischen Verhältnisse der Länge \(l\) der Geraden.}

So ist z. B. die geringste Kraft, welche zur Krümmung einer zwei- oder dreimal so langen Geraden erfordert wird, nur der vierte oder neunte Theil der geringsten Kraft, welche zur Krümmung der Geraden von einfacher Länge nöthig ist.

Verlängert man die elastische Linie \(FGH\) über \(H\) hinaus, bis sie der Axe weiterhin in \(K\), \(M\), \(\ldots\) begegnet, so sind nicht nur die Geraden \(FH\), \(HK\), \(KM\), \(\ldots\) unter sich, sondern auch die Bögen \(FGH\), \(HIK\), \(\ldots\) unter sich gleich, und man kann die der \(A\) gleiche und entgegengesetzte Kraft, statt in \(H\), auch in \(K\), oder in \(M\), \(\ldots\) anbringen. Es wird folglich auch die geringste Kraft, um eine Gerade gleich \(2l\), oder \(3l\), \(\ldots\) oder \(il=k\) zu einem doppelten Bogen, wie \(FK\), oder zu einem dreifachen, wie \(FM\), \(\ldots\), oder zu einem \(i\)fachen zu krümmen, ebenso gross sein müssen, als die geringste Kraft, welche nöthig ist, um eine Gerade \(=l=k:i\) in einen einfachen Bogen \(FGH\) zu verwandeln; die Kraft wird folglich proportional mit \(i^{2}:k^{2}\) sein müssen, d. h. direct proportional dem Quadrate der Zahl der Bögen, in welche die Gerade sich theilen soll, und umgekehrt proportional dem Quadrate der Länge der Geraden.

\SecKey{1.2-s323}§. 323. Unter den mannigfachen Formen, welche die elastische Linie haben kann\Fn{\Sp{Euler} zählt neun Species dieser Formen. Siehe dessen Methodus inveniendi lineas curvas etc. Additam. I., de curvis elasticis.}, ist auch die \Sp{Kreisform} enthalten. Denn stellt man sich vor, dass eine geschlossene Kreislinie gleichförmig elastisch wird, und sich in eine Gerade auszudehnen strebt, so ist bei der überall gleichen Krümmung des Kreises kein Grund vorhanden, \NFolio{MB3}{472}warum irgend ein Theil desselben seine Krümmung, falls er sie ändert, mehr oder weniger, als ein anderer Theil ändern sollte. Durch eine gleichförmige Aenderung der Krümmung würde aber der Kreis selbst entweder grösser oder kleiner, welches nicht sein kann, da die Linie von unveränderlicher Länge sein soll. Mithin bleibt der Kreis unverändert.

\emph{Als Axe der elastischen Kreislinie ist eine in der Kreisebene unendlich entfernte Gerade anzunehmen.} Denn nur bei dieser Annahme kann die Entfernung jedes Punctes der Kreislinie von der Axe als proportional der von einem Puncte zum anderen constanten Krümmung des Kreises angesehen werden.

Soll daher ein Theil des elastischen Kreises, getrennt von dem übrigen, seine Kreisbogenform unverändert behalten, so hat man entweder das erste und letzte Element des Bogens unbeweglich zu machen, oder, wenn man das eine dieser Elemente, oder auch beide, beweglich bleiben lässt, an einem unendlich entfernten Puncte, der mit dem beweglichen Elemente in fester Verbindung steht, eine Kraft anzubringen, deren Moment in Bezug auf den beweglich gelassenen Endpunct dem endlichen Momente der Elasticität gleich ist, also eine unendlich kleine Kraft, indem sonst, wäre die Kraft endlich, ihr Moment unendlich gross sein würde. Wir wissen aber aus \Go{or-1.1-s26}{§. 26}, \emph{b}, dass eine unendlich kleine auf einen unendlich entfernten Punct wirkende Kraft die Wirkung eines Kräftepaares hat. Mithin hat man an zwei Puncten, die mit dem beweglichen Endelemente des Bogens in fester Verbindung stehen, zwei einander gleiche, parallele und entgegengesetzte Kräfte anzubringen, deren Moment, welches rücksichtlich aller Puncte der Ebene gleiche Grösse hat (\Go{or-1.1-s31}{§. 31}), dem Momente der Elasticität gleich ist.

Kann umgekehrt das freie Ende der elastischen Linie nur durch ein Kräftepaar im Gleichgewichte erhalten werden, so ist die Linie ein Kreisbogen. Denn da in jedem Puncte \(M\) der elastischen Linie das auf ihn bezogene Moment der mit dem freien Endelemente in Verbindung gebrachten Kräfte der Krümmung in \(M\) proportional ist, und da ein Paar, rücksichtlich aller Puncte seiner Ebene, gleich grosse Momente hat, so muss unter der gemachten Voraussetzung die Krümmung von einem Puncte der Curve zum anderen constant, und folglich die Curve ein Kreis sein.

Da übrigens ein Kräftepaar in seiner Ebene willkürlich verlegt werden kann (\Go{or-1.1-s17}{§. 17}), so erhellt noch, indem man die Richtungen der Kräfte jenes Paares normal der Tangente am Ende des Bogens sein lässt, \emph{dass bei einem elastischen Kreise oder Kreisbogen die Spannung Null ist.}

\SecKey{1.2-s324}\NFolio{MB3}{473}§. 324. Wir gehen jetzt zum Gleichgewichte eines \Sp{elastisch biegsamen Fadens im Raume} über. --- Für das Gleichgewicht eines vollkommen biegsamen Fadens, wenn auf jedes Element \(ds\) desselben eine Kraft \(Xds\), \(Yds\), \(Zds\) wirkt, hat man nach \Go{or-1.2-s281}{§. 281}, \emph{b}, die drei Gleichungen:
\[\begin{aligned} \int dz\int Yds-\int dy\int Zds&=0,\\ \int dx\int Zds-\int dz\int Xds&=0,\\ \int dy\int Xds-\int dx\int Yds&=0, \end{aligned}\]
von denen jede eine Folge der beiden übrigen ist, und von denen die letzte z. B. ausdrückt, dass, wenn man die Fadencurve und die auf sie wirkenden Kräfte auf die Ebene der \(x\), \(y\) projicirt, in Bezug auf die Projection \((x, y)\) des Punctes \((x, y, z)\) das Moment aller projicirten Kräfte, welche vom Anfangspuncte der Curve bis zum Puncte \((x, y, z)\) auf sie wirken, Null ist.

Ist der Faden nicht vollkommen biegsam, sondern stellt sich der Biegung die Elasticität als Hinderniss entgegen, so können wir nach der Vorstellungsweise in \Go{or-1.2-s317}{§. 317} an je zwei nächstfolgenden Elementen der Curve, wie \(LM\) und \(MN\) (vergl. \Go{or-fig-MB3_461.86}{Fig. 86} auf p. 461), zwei einander gleiche und direct entgegengesetzte Kräfte hinzugefügt denken, welche die Biegung \(LMN\) aufzuheben streben, und von welchen die auf \(MN\) wirkende in Bezug auf \(M\) ein Moment
\[u=-2\varepsilon.LMN:LM^{3}\quad\text{(§. 319)}\]
hat, wo \(\varepsilon\) wiederum den constanten Coëfficienten der Elasticität ausdrückt; das Moment der auf \(LM\) wirkenden Kraft ist in Bezug auf denselben Punct \(M\) gleich \(-u\). Je zwei auf diese Art zusammengehörige Kräfte sind nun auch in jeder Projection einander gleich und direct entgegengesetzt. Ist daher \(A\) der Anfangspunct des Fadens, \(M\) der Punct \((x, y, z)\), und sind \(A'\), \(L'\), \(M'\), \(N'\) die Projectionen von \(A\), \(L\), \(M\), \(N\) auf eine der drei Coordinatenebenen, so reducirt sich ebenso, wie in \Go{or-1.2-s317}{§. 317}, das auf \(M'\) bezogene Moment aller in der Projection von \(A'\) bis \(M'\) wirkenden elastischen Kräfte auf das Moment der auf das Element \(L'M'\) vom Elemente \(M'N'\) her wirkenden Kraft allein, und dieses Moment, es sei gleich \(-u'\), ist, wenn wir für die Coordinatenebene successive die der \(yz\), der \(zx\) und der \(xy\) wählen, der ersten, zweiten und dritten obiger Gleichungen linker Hand noch hinzuzusetzen.

Ist aber \(p\) irgend eine Kraft in der Ebene \(LMN\), und \(p'\) die Projection dieser Kraft auf die Ebene \(L'M'N'\), so verhält sich das Moment von \(p\) in Bezug auf \(M\) zum Momente von \(p'\) in Bezug auf \(M'\), wie das durch \(p\) und \(M\) bestimmte Dreieck zu dem durch \(p'\) \NFolio{MB3}{474}und \(M'\) bestimmten, also auch wie \(LMN\) zu \(L'M'N'\), da jedes Dreieck der einen Ebene zu seiner Projection auf die andere in einem und demselben Verhältnisse steht. Es verhält sich daher auch \(u:u'=LMN:L'M'N'\), und es ist mithin
\[u'=-2\varepsilon.L'M'N':LM^{3}.\]

Setzen wir folglich die Projectionen der Dreiecksfläche \(LMN\) auf die Ebenen der \(yz\), \(zx\) und \(xy\) resp. gleich \(\Delta_1\), \(\Delta_2\) und \(\Delta_3\), so sind
\[\frac{2\varepsilon\Delta_1}{ds^{3}},\quad \frac{2\varepsilon\Delta_2}{ds^{3}},\quad \frac{2\varepsilon\Delta_3}{ds^{3}}\]
die in den drei Gleichungen links noch hinzuzufügenden Grössen. Da endlich nach \Go{or-1.2-s319}{§. 319}
\[2\Delta_3=dxd^{2}y-dyd^{2}x,\]
und ebenso
\[\begin{aligned} 2\Delta_1&=dyd^{2}z-dzd^{2}y,\\ 2\Delta_2&=dzd^{2}x-dxd^{2}z \end{aligned}\]
ist, so werden die Gleichungen für das Gleichgewicht an einem elastisch biegsamen Faden im Raume, wenn auf jedes Element \(ds\) desselben eine Kraft \((Xds, Yds, Zds)\) wirkt:
\[\begin{aligned} \int dz\int Yds-\int dy\int Zds&=\varepsilon\frac{dzd^{2}y-dyd^{2}z}{ds^{3}},\\ \int dx\int Zds-\int dz\int Xds&=\varepsilon\frac{dxd^{2}z-dzd^{2}x}{ds^{3}},\\ \int dy\int Xds-\int dx\int Yds&=\varepsilon\frac{dyd^{2}x-dxd^{2}y}{ds^{3}}, \end{aligned}\]
drei Gleichungen, deren jede, wie bei denen für die unelastische Linie, aus den beiden übrigen folgen muss. Dies bestätigt sich auch sogleich, wenn man die Gleichungen differentiirt, sie hierauf resp. mit \(dx\), \(dy\), \(dz\) multiplicirt und endlich addirt: denn man gelangt damit zu der identischen Gleichung: \(0=0\).

\SecKey{1.2-s325}§. 325. \Sp{Zusätze}. \emph{a}) Da jede der drei eben aufgestellten Gleichungen eine Folge der beiden übrigen ist, so reichen schon zwei derselben, die man beliebig wählen kann, hin, um, wenn \(X\), \(Y\), \(Z\) als Functionen von \(x\), \(y\), \(z\) gegeben sind, die Gestalt des Fadens beim Gleichgewichte zu bestimmen. Bei der hierzu nöthigen Rechnung führen die in den zwei gewählten Gleichungen linker Hand befindlichen Integralausdrücke zu fünf Constanten, wie schon in \Go{or-1.2-s281}{§. 281}, \emph{d} bei der nicht elastischen Linie bemerkt worden. Hierzu kommen, wegen der rechter Hand in den zwei Gleichungen stehenden \NFolio{MB3}{475}Differentialen der zweiten Ordnung noch vier Constanten, so dass die zwei Gleichungen, vollständig integrirt, \Sp{neun Constanten} in sich fassen.

Um diese Constanten zu bestimmen, kann man, wie a. a. O., die Werthe von fünf derselben dadurch festsetzen, dass man die Coordinaten des Anfangs- und Endpunctes des Fadens und seine Länge gegeben sein lässt. Und da die Bedingung, dass eine durch ihre zwei Gleichungen ausgedrückte Curve im Raume in einem ihrer Puncte eine durch ihn gehende gegebene Gerade zur Tangente hat, von der Erfüllung zweier Gleichungen zwischen den Coordinaten des Punctes und den die Richtung der Geraden bestimmenden Winkeln abhängt, so kann man zur Bestimmung der vier übrigen Constanten die Richtungen der Tangenten im Anfangs- und Endpuncte des Fadens gegeben annehmen.

Derselbe Satz, den wir in \Go{or-1.2-s319}{§. 319} für die elastische Curve in einer Ebene aufgestellt haben, gilt daher auch für diese Curve im Raume. Wenn nämlich zwei Puncte eines elastisch biegsamen Fadens gegebene Oerter einnehmen und seine Elemente daselbst gegebene Richtungen haben, und wenn überdies auf alle Elemente des Fadens Kräfte wirken, deren Intensitäten und Richtungen gegebene Functionen ihrer Angriffspuncte sind, so ist damit die Form des Fadens vollkommen bestimmt.

\emph{b}) Wird der elastische Faden im Raume in irgend einem Puncte \(M\) unterbrochen, so kann das Gleichgewicht, ebenso wie in \Go{or-1.2-s318}{§. 318}, \emph{c} entweder dadurch, dass man das letzte noch übrige Element \(LM\) unbeweglich macht, oder dadurch, dass man an ihm gewisse Kräfte anbringt, gesichert werden. Das Moment dieser Kräfte in Bezug auf \(LM\) als Axe ist daher Null, mithin muss auch das auf \(LM\) bezogene Moment aller auf den Faden bis \(M\) wirkenden äusseren Kräfte, da sie den an \(LM\) anzubringenden Kräften das Gleichgewicht halten, Null sein. --- Dasselbe erhellt auch mittelst der drei Hauptgleichungen. Denn die in ihnen linker Hand stehenden Momente der Projectionen der äusseren Kräfte in Bezug auf die Projectionen von \(M\) kann man zugleich als die Momente dieser Kräfte selbst in Bezug auf drei durch \(M\) mit den Axen der \(x\), \(y\), \(z\) gelegte Parallelen betrachten (\Go{or-1.2-s281}{§. 281}, \emph{b}). Mit diesen Parallelen macht das letzte Element \(LM\) Winkel, deren Cosinus gleich \(\frac{dx}{ds}\), \(\frac{dy}{ds}\), \(\frac{dz}{ds}\) sind. Multiplicirt man mit diesen Cosinus die drei Momente und addirt sie hierauf, so erhält man das Moment der äusseren Kräfte in Bezug auf \(LM\) (\Go{or-1.1-s90}{§. 90}). Letzteres Moment reducirt sich aber auf Null, wenn man \NFolio{MB3}{476}für die drei ersteren ihre in den Gleichungen rechter Hand stehenden Werthe setzt.

\emph{c}) Die an dem letzten Elemente \(LM\) oder \(ds\) anzubringenden Kräfte lassen sich bei dem elastisch biegsamen Faden im Raume im Allgemeinen nicht auf eine einzige Kraft zurückführen. Zerlegt man jede derselben in zwei Kräfte, von denen die eine auf \(ds\) normal ist und die andere mit \(ds\) zusammenfällt, so ist zufolge des in \Go{or-1.2-s318}{§. 318}, \emph{f} von der Spannung gegebenen Begriffes die Summe der mit \(ds\) zusammenfallenden Kräfte die \Sp{Spannung} des Elementes \(ds\). Da nun, bei dieser Zusammensetzung der Kräfte zur Spannung, ihre Angriffspuncte nicht in Betracht kommen und da die an \(ds\) anzubringenden Kräfte mit den auf den Faden von seinem Anfange bis zum Elemente \(ds\) wirkenden äusseren Kräften im Gleichgewichte sind, so wird man die Spannung auch erhalten, wenn man letztere Kräfte parallel mit einer, ihrer ursprünglichen Richtung entgegengesetzten Richtung an einen und denselben Punct trägt und hierauf ihre Resultante, welche \((-\int Xds, -\int Yds, -\int Zds)\) ist, auf die Richtung des Elementes \(ds\) projicirt, d. i. mit dem Cosinus des Winkels multiplicirt, den die Richtung der Resultante mit dem Elemente \(ds\) bildet. Auf diese Weise findet sich die Spannung
\[T=-\frac{dx}{ds}\int Xds-\frac{dy}{ds}\int Yds-\frac{dz}{ds}\int Zds,\]
und ist wie in \Go{or-1.2-s318}{§. 318}, \emph{f} eine wirkliche Spannung oder Pressung, jenachdem sich für \(T\) ein positiver oder negativer Werth ergibt.

Man nimmt übrigens leicht wahr, dass dieselben Betrachtungen, welche uns jetzt zu dem Ausdrucke für \(T\) bei dem elastischen Faden leiteten, zu dem nämlichen Ausdrucke für \(T\) auch bei dem nicht elastischen Faden führen, und dass auch in der That dieser Ausdruck durch Verbindung der Gleichungen \Go{or-eq-1904-1}{(1)} und \Go{or-eq-1906-2}{(2)} in \Go{or-1.2-s280}{§. 280} hervorgeht.

\SecKey{1.2-s326}§. 326. Nach diesen allgemeinen Betrachtungen über den elastisch biegsamen Faden im Raume wollen wir noch den speciellen Fall näher untersuchen, wenn auf den Faden \Sp{keine äusseren Kräfte} wirken, sondern bloss das erste und letzte Element desselben an gegebenen Oertern und in gegebenen Richtungen \Sp{befestigt} sind.

Wird die Unbeweglichkeit des einen der beiden äussersten Elemente aufgehoben, und soll dabei die Gestalt des Fadens unverändert bleiben, so müssen an Puncten dieses Elementes, oder auch an Puncten, die mit ihm fest verbunden sind, Kräfte von gewisser \NFolio{MB3}{477}Richtung und Intensität angebracht werden. Ebenso kann auch die Unbeweglichkeit des anderen Grenzelementes durch Kräfte ersetzt werden, und letztere Kräfte müssen den ersteren ebenso, wie an einem festen Körper, das Gleichgewicht halten.

Die auf solche Weise an dem beweglich gemachten ersten Elemente anzubringenden Kräfte wollen wir, wie dies im Allgemeinen immer möglich ist, auf eine einfache Kraft \(A\) und ein Paar reduciren, und zwar so, dass die einfache Kraft auf der Ebene des Paares normal steht. Werde nun die Richtung von \(A\) zur Axe der \(x\), und folglich die Ebene des Paares, oder eine mit ihr parallele, zur Ebene der \(y\), \(z\) genommen. Alsdann ist, wenn das Moment des Paares in Bezug auf einen Punct seiner Ebene gleich \(m\) gesetzt wird, sein Moment auch rücksichtlich der Axe der \(x\), so wie jeder damit parallelen Axe, gleich \(m\); rücksichtlich der Axe der \(y\) aber, oder der Axe der \(z\), oder irgend einer damit parallelen Axe ist es gleich Null. Ferner sind von der Kraft \(A\) in Bezug auf drei durch den Punct \((x, y, z)\) der Curve mit den Axen der \(x\), \(y\), \(z\) parallel gelegte Axen die Momente resp. gleich \(0\), \(-Az\), \(+Ay\)\Fn{Ueberhaupt nämlich sind in Beziehung auf dieselben drei Axen die Momente einer Kraft \((A, B, C)\), deren Angriffspunct \((a, b, c)\) ist: \[\begin{gathered} C(b-y)-B(c-z),\quad A(c-z)-C(a-x),\\ B(a-x)-A(b-y) \end{gathered}\] (\Go{or-1.1-s65}{§§. 65} und \Go{or-1.1-s66}{66}).}. In Bezug auf diese drei Axen sind daher die Momente aller auf das erste Element des Fadens wirkenden Kräfte resp. gleich
\[m,\quad -Az,\quad +Ay;\]
und da bis zum Puncte \((x, y, z)\) ausser ihnen keine anderen Kräfte auf den Faden wirken sollen, so haben wir diese drei Momente in den drei Hauptgleichungen für die Integralausdrücke linker Hand zu substituiren, und wir erhalten damit, wenn wir noch, grösserer Einfachheit willen, \(dx\) constant setzen, die drei Gleichungen:
\[\left\{\begin{gathered} m=\varepsilon\frac{dzd^{2}y-dyd^{2}z}{ds^{3}},\\ -Az=\varepsilon\frac{dxd^{2}z}{ds^{3}},\quad Ay=-\varepsilon\frac{dxd^{2}y}{ds^{3}}, \end{gathered}\right. \tag{\emph{A}}\]
oder auch
\[m=-\frac{2\varepsilon\Delta_1}{ds^{3}},\quad -Az=-\frac{2\varepsilon\Delta_2}{ds^{3}},\quad Ay=-\frac{2\varepsilon\Delta_3}{ds^{3}},\]
wo \(\Delta_1\), \(\Delta_2\), \(\Delta_3\) die Projectionen des Elementardreiecks \(LMN\) auf die drei coordinirten Ebenen sind (\Go{or-1.2-s324}{§. 324}). Es ist aber, wenn wir \NFolio{MB3}{478}dieses Dreieck \(LMN\) gleich \(\Delta\) setzen, und wenn \(r\) den Krümmungshalbmesser der Curve in \(M\) bedeutet: \(r=-ds^{3}:2\Delta\) (\Go{or-1.2-s319}{§. 319}), und wir können daher letztere drei Gleichungen auch also schreiben:
\[m=\frac{\varepsilon}{r}\frac{\Delta_1}{\Delta},\quad -Az=\frac{\varepsilon}{r}\frac{\Delta_2}{\Delta},\quad Ay=\frac{\varepsilon}{r}\frac{\Delta_3}{\Delta}. \tag{\emph{B}}\]

Aus ihnen lassen sich nachstehende merkwürdige Eigenschaften \Sp{der elastischen Linie im Raume} (vergl. \Go{or-1.2-s320}{§. 320}) herleiten. --- Die jetzige Axe der \(x\) oder diejenige Gerade, welche rücksichtlich der auf das erste Element der Curve wirkenden Kräfte die Hauptlinie des Systems ist (\Go{or-1.1-s82}{§. 82}), heisse vorzugsweise \Sp{die Axe} der Curve. Nur\Sic{109} ist \(\Delta_1\) die Projection des Dreiecks \(\Delta\) auf die Ebene der \(y\), \(z\), folglich \(\Delta_1:\Delta\) gleich dem Cosinus des Winkels, den die Ebene des Dreiecks \(\Delta\) mit der Ebene der \(y\), \(z\) macht, gleich \(\sin\chi\), wenn \(\chi\) der\Sic{110} Winkel der Ebene von \(\Delta\), d. i. der Krümmungsebene, mit der Axe der Curve bedeutet. Statt der ersten der Gleichungen (\emph{B}) können wir daher auch schreiben:
\[m=\frac{\varepsilon}{r}\sin\chi. \tag{\emph{a}}\]

Ferner ist zu Folge der Eigenschaft rechtwinkliger Projectionen: \(\Delta_1^{2}+\Delta_2^{2}+\Delta_3^{2}=\Delta^{2}\), und daher, wenn man die Quadrate der drei Gleichungen (\emph{B}) addirt:
\[m^{2}+A^{2}(y^{2}+z^{2})=\frac{\varepsilon^{2}}{r^{2}}, \tag{\emph{b}}\]
woraus in Verbindung mit (\emph{a})
\[A\sqrt{y^{2}+z^{2}}=\frac{\varepsilon}{r}\cos\chi \tag{\emph{c}}\]
und
\[A\sqrt{y^{2}+z^{2}}=m\operatorname{cotg}\chi \tag{\emph{d}}\]
folgt.

Die erste (\emph{a}) dieser Gleichungen lehrt nun, \emph{dass die Krümmung der elastischen Linie umgekehrt dem Sinus des Winkels proportional ist, den die Krümmungsebene mit der Axe der Linie bildet.}

Die zweite Gleichung (\emph{b}) ist die\Sic{111} Gleichung \(Ay=\varepsilon:r\) für die elastische Linie in einer Ebene (\Go{or-1.2-s320}{§. 320}) analog und drückt aus, \emph{dass die Krümmung in jedem Puncte proportional der Hypotenuse eines rechtwinkligen Dreiecks ist, dessen eine Kathete von constanter Länge (\(=m:A\)), und dessen andere Kathete dem Abstande des Punctes von der Axe gleich ist.}

Auch hier also wird, wie in \Go{or-1.2-s320}{§. 320}, die Krümmung desto schwächer, je näher die Curve der Axe kommt; und weil mit wachsendem \(r\) nach (\emph{a}) auch \(\sin\chi\) wächst, so nähert sich dabei die \NFolio{MB3}{479}Krümmungsebene immer mehr der auf der Axe normalen Lage. Begegnet die Curve irgendwo der Axe, so ist daselbst die Krümmung am schwächsten (jedoch nicht Null, wie in \Go{or-1.2-s320}{§. 320}), und die Krümmungsebene, folglich auch die Curve selbst, auf der Axe normal. --- Parallel mit der Axe kann die Curve erst in unendlicher Entfernung von der Axe werden. Denn wird es die Curve, so wird auch die Krümmungsebene mit der Axe parallel, folglich \(\chi=0\), folglich nach (\emph{a}) \(r=0\) und nach (\emph{b}) \(y^{2}+z^{2}=\infty\).

Dasselbe fliesst auch unmittelbar aus der Gleichung (\emph{d}), welche zu erkennen gibt, \emph{dass der Abstand eines Punctes der Curve von der Axe der Cotangente des Winkels der Krümmungsebene mit der Axe proportional ist.}

Man multiplicire noch die drei Gleichungen (\emph{A}) resp. mit \(dx\), \(dy\), \(dz\) und addire sie, so erhält man:
\[mdx+A(ydz-zdy)=0. \tag{\emph{e}}\]

Sind nun \(F\), \(G\) zwei Puncte der Curve, \(F'\), \(G'\) ihre Projectionen auf die Axe der \(x\), und \(F_1\), \(G_1\) ihre Projectionen auf die Ebene der \(y\), \(z\), und ist \(O\) der Durchschnitt jener Axe mit dieser Ebene, so kommt, wenn man die Gleichung (\emph{e}) von \(F\) bis \(G\) integrirt:
\[m.F'G'+A.OF_1G_1=0,\]
wo \(OF_1G_1\) die Fläche in der Ebene der \(y\), \(z\) vorstellt, welche von den Geraden \(OF_1\), \(OG_1\) und der Projection \(F_1G_1\) des Bogens \(FG\) der Curve begrenzt wird. Indem wir uns daher die Curve durch den einen Endpunct \(F\) einer sich an der Axe rechtwinklig fortbewegenden und um sie sich zugleich drehenden Geraden \(F'F\) erzeugt denken und diese Gerade den \Sp{Radius Vector} nennen, können wir die erhaltene Gleichung also aussprechen:

\emph{Jeder Theil der Axe, um welchen sich der Radius Vector an ihr fortbewegt, steht zu der Fläche, welche die Projection des Radius auf eine die Axe rechtwinklig treffende Ebene beschreibt, in einem constanten Verhältnisse, --- in dem nämlichen, welches die Cotangente des Winkels, den die Krümmungsebene in irgend einem Puncte mit der Axe bildet, zu dem Abstande des Punctes von der Axe hat.}

In dem besonderen Falle, wenn \(m=0\), und wenn daher die auf das erste Element wirkenden Kräfte auf eine einzige Kraft \(A\) zurückgeführt werden können, wird zu Folge der Gleichung (\emph{e}): \(ydz-zdy=0\), und daher \(y=az\), d. h. die Curve ist in einer die Axe und somit die Richtung der Kraft \(A\) enthaltenden Ebene begriffen. Ihre Krümmung im Puncte \((x, y, z)\) ist alsdann, wie die Gleichung (\emph{b}) lehrt, und wie wir bereits aus \Go{or-1.2-s320}{§. 320} wissen, proportional mit \(\sqrt{y^{2}+z^{2}}\), d. h. mit dem Abstande des Punctes von der Axe.

\NFolio{MB3}{480}Wenn dagegen die am ersten Elemente anzubringenden Kräfte auf ein Paar reducirbar sind, und somit \(A=0\) ist, so gehen die Gleichungen (\emph{b}) und (\emph{e}) über in \(m=\varepsilon:r\) und \(mdx=0\) oder \(x=\text{Const.}\), d. h. die Curve liegt in einer mit der Ebene des Paares parallelen oder zusammenfallenden Ebene, was nach \Go{or-1.1-s50}{§. 50} auf eines und dasselbe hinauskommt, und die Krümmung ist unveränderlich, die Curve selbst also ein Kreis, --- übereinstimmend mit dem bereits in \Go{or-1.2-s323}{§. 323} Gefundenen.

\SecKey{1.2-s327}§. 327. Statt der drei Gleichungen (\emph{A}) können auch die zwei (\emph{b}) und (\emph{e}) als die Gleichungen der elastischen Linie im Raume angesehen werden. Kennt man daher eine Linie, welche diesen zwei Gleichungen Genüge leistet, so wird sie eine elastische sein und die Axe der \(x\) zu ihrer Axe haben.

So wird unter anderen hierher \Sp{die cylindrische Spirale} oder die \Sp{Schraubenlinie} gehören, und \Sp{die Axe des Cylinders} wird \Sp{die Axe der Curve} sein. Denn erstens ist der Abstand jedes Punctes dieser Spirale von der Axe von gleicher Grösse, desgleichen auch die Krümmung constant, und hiermit wird die Gleichung (\emph{b}) erfüllt. Da ferner eine cylindrische Spirale von dem Endpuncte eines auf der Axe normal stehenden Radius beschrieben wird, wenn derselbe um die Axe gedreht und zugleich längs der Axe fortgerückt wird, so dass seine Fortrückung der gleichzeitigen Drehung immer proportional ist, so geschieht auch der durch die Gleichung (\emph{e}) ausgedrückten Bedingung Genüge.

Ist eine Spirale ihrer Form und Grösse nach gegeben und sollen die zu ihrer Erhaltung nöthigen Kräfte gefunden werden, oder soll umgekehrt aus den Kräften die Form und Grösse der Spirale bestimmt werden, so hat man nur die Gleichungen (\emph{A}) der elastischen Linie mit denen der Spirale in Verbindung zu setzen. Sei zu dem Ende \(a\) der Halbmesser des Cylinders der Spirale oder die Länge des vorhin gedachten Radius Vector, und \(b\) der Weg, um welchen derselbe an der Axe während einer ganzen Umdrehung fortrückt. Wird nun diese Axe zur Axe der \(x\) genommen, und geschieht bei einem Fortrücken nach der positiven Seite dieser Axe die gleichzeitige Drehung in dem Sinne, nach welchem die Axe der \(z\) mit der der \(y\) einen Winkel gleich \(90^{\circ}\), nicht gleich \(270^{\circ}\), macht, so sind die Gleichungen der Spirale:
\[y=a\cos\frac{2\pi x}{b},\quad z=a\sin\frac{2\pi x}{b}.\]
Hieraus fliesst durch Differentiation
\NFolio{MB3}{481}\[dy=-\frac{2\pi z}{b}dx,\quad dz=\frac{2\pi y}{b}dx,\]
folglich
\[ds=\frac{l}{b}dx,\text{ wo }l=\sqrt{b^{2}+4\pi^{2}a^{2}},\]
d. i. gleich dem während einer ganzen Umdrehung des Radius erzeugten Theile der Spirale.

Durch nochmalige Differentiation, wobei wir \(dx\), wie bei den Gleichungen (\emph{A}), constant setzen, erhalten wir:
\[d^{2}y=-\frac{4\pi^{2}y}{b^{2}}dx^{2},\quad d^{2}z=-\frac{4\pi^{2}z}{b^{2}}dx^{2}.\]

Substituiren wir nun diese Werthe von \(y\) und \(z\) und ihren Differentialen in den drei Gleichungen (\emph{A}), so gibt die erste derselben:
\[m=-\frac{8\pi^{3}\varepsilon a^{2}}{l^{3}};\]
jede der beiden anderen aber gibt:
\[A=\frac{4\pi^{2}\varepsilon b}{l^{3}};\]
und hiermit sind die Relationen zwischen den Kräften und den Parametern der Curve gefunden.

Der hierbei sich negativ ergebende Werth von \(m\) zeigt an, dass der Sinn dieses Momentes dem Sinne, nach welchem der Winkel der Axe der \(z\) mit der der \(y\) gleich \(90^{\circ}\) ist, also auch dem Sinne, nach welchem die Drehung des Radius bei einem positiven Fortrücken an der Axe der \(x\) geschieht, entgegengesetzt sein muss. Denken wir uns daher diese Axe etwa vertical, und windet sich die Spirale nach oben zu von rechts nach links um die Axe, und wird ihr unterstes Element als das erste betrachtet, als dasjenige also, mit welchem die einfache Kraft \(A\) und die Kräfte des Paares in Verbindung gesetzt sind, so muss die mit der Axe zusammenfallende Kraft \(A\) nach oben, und der Sinn des horizontalen Paares von der Linken nach der Rechten gerichtet sein.

Aus den für \(A\) und \(m\) erhaltenen Werthen fliesst die Proportion:
\[-m:A=2\pi a^{2}:b.\]

Sie gibt zu erkennen, dass, wenn man die in der Axe wirkende Kraft \(A\) geometrisch durch den vom Radius \(a\) während einer Umdrehung längs der Axe zurückgelegten Weg \(b\) ausdrückt, das Moment \(m\) des normal auf der Axe wirkenden Paares durch das Doppelte der auf der Axe normalen Basis des Cylinders vorgestellt wird.

\NFolio{MB3}{482}Macht man die Breite des Paares gleich \(a\) und setzt \(m:a=B\), so dass \(+B\) und \(-B\) die Kräfte des Paares sind, so wird
\[-B:A=2\pi a:b=\sqrt{dy^{2}+dz^{2}}:dx.\]

Man kann alsdann dem Paare eine solche Lage geben, dass seine Kräfte auf einem Radius in den zwei Endpuncten desselben perpendicular stehen, dass also die eine Kraft \(+B\) irgend einem Elemente der Curve und die andere \(-B\) der Axe, also auch der Kraft \(A\), begegnet. Zufolge der letzteren Proportion werden sich dann \(-B\) und \(A\) zu einer mit dem Elemente parallelen Kraft zusammensetzen lassen, also zu einer Kraft, deren Moment in Bezug auf das Element Null ist. Da nun auch die dem Elemente begegnende Kraft \(+B\) rücksichtlich desselben ein Moment gleich Null hat, so erhellt auf diese Weise ganz einfach, dass, wie wir bereits aus \Go{or-1.2-s325}{§. 325}, \emph{b} schliessen können, das Moment der Kräfte \(A\), \(B\), \(-B\) in Bezug auf jedes Element der Curve gleich Null ist.

Um endlich noch der Spannung der Spirale zu gedenken, so ist sie, weil \(\int Xds=A\), \(\int Yds=0\) und \(\int Zds=0\) sind,
\[T=-A\frac{dx}{ds}=-A\frac{b}{l},\]
also von einem Puncte der Curve zum anderen constant und wegen des negativen Zeichens keine eigentliche Spannung, sondern eine Pressung.

\ShortRule
\SecKey{1.2-s328}§. 328. Ehe ich die Lehre vom Gleichgewichte an einem elastisch biegsamen Faden verlasse, will ich noch zeigen, wie die Sätze, welche in der Dynamik \Sp{das Princip der lebendigen Kräfte} und \Sp{das Princip der kleinsten Wirkung} heissen und in \Go{or-1.2-s305}{§. 305} auf das Gleichgewicht an einem vollkommen biegsamen Faden übergetragen wurden, mit gehöriger Modification \Sp{auch auf einen elastisch biegsamen Faden} angewendet werden können, wobei ich mich aber, um nicht eine allzulange Rechnung herbeizuführen, auf den Fall beschränken werde, wenn der Faden und die auf ihn wirkenden Kräfte in einer Ebene enthalten sind.

Für diesen Fall ist die Gleichung für das Gleichgewicht:
\[\int dy\int Xds-\int dx\int Yds=\varepsilon p\quad\text{(§. 319)},\]
wo \(p\) das Reciproke des Krümmungshalbmessers \(r\) bedeutet; die Gleichung für die Spannung aber ist:
\[dx\int Xds+dy\int Yds=-Tds\quad\text{(§. 318, \emph{e})}.\] \NFolio{MB3}{483}Man setze
\[\EqKey{or-eq-2237-1}dx=\xi ds,\quad dy=\eta ds,\quad dp=\varrho ds, \tag{1}\]
wo daher
\[\xi^{2}+\eta^{2}=1\text{ und }\xi d\xi+\eta d\eta=0,\]
so werden die beiden Gleichungen, nachdem man zuvor die erstere differentiirt hat:
\[\begin{aligned} \eta\int Xds-\xi\int Yds&=\varepsilon\varrho,\\ \xi\int Xds+\eta\int Yds&=-T. \end{aligned}\]
Hieraus folgt:
\[\EqKey{or-eq-2237-2}\left\{\begin{aligned} \int Xds&=-T\xi+\varepsilon\varrho\eta,\\ \int Yds&=-T\eta-\varepsilon\varrho\xi; \end{aligned}\right. \tag{2}\]
und wenn man diese zwei Gleichungen abermals differentiirt, sie dann resp. mit \(\xi\) und \(\eta\) multiplicirt und hierauf addirt:
\[Xdx+Ydy=-dT+\varepsilon\varrho(\xi d\eta-\eta d\xi).\]

Es ist aber, wenn \(\psi\), wie im Vorigen, den Winkel der Tangente der Curve mit der Axe der \(x\) bezeichnet:
\[\EqKey{or-eq-2238-3}dx=\cos\psi.ds,\quad dy=\sin\psi.ds, \tag{3}\]
folglich
\[\xi=\cos\psi,\quad \eta=\sin\psi, \tag{3}\]
und daher
\[\xi d\eta-\eta d\xi=d\psi;\]
ferner ist
\[\EqKey{or-eq-2238-4}\frac{d\psi}{ds}=-\frac{1}{r}\text{ (§. 319) }=-p. \tag{4}\]
Hiermit wird:
\[Xdx+Ydy=-dT-\varepsilon pdp.\]

Ist demnach \(Xdx+Ydy\) \Sp{das vollständige Differential einer Function \(V\) von \(x\) und \(y\)}, \(V'\) dieselbe Function der Coordinaten des Punctes \((x', y')\) der Fadencurve, \(T'\) die Spannung und \(p'\) das Reciproke des Krümmungshalbmessers daselbst, so kommt, wenn man letztere Gleichung vom Puncte \((x', y')\) bis zum Puncte \((x, y)\) der Curve integrirt:
\[V-V'+T-T'+\frac{1}{2}\varepsilon(p^{2}-p'^{2})=0. \tag*{I.}\]

\emph{Man kann folglich, wenn man die Function \(V\) für irgend zwei Puncte der Fadencurve die Coordinaten und die Krümmungshalbmesser und in dem einen Puncte die Spannung kennt, die Spannung in dem anderen ohne Weiteres berechnen.}

Dies ist der \Sp{erste} der hier zu beweisenden Sätze. Um den \Sp{zweiten} zu entwickeln, welcher dem Princip der kleinsten Wirkung entspricht, denke man sich in der Ebene des Fadens von einem beliebigen \NFolio{MB3}{484}Puncte \(M_1\) der Ebene bis zu einem anderen beliebigen Puncte \(M_2\) irgend eine Curve gezogen. Unter der abermaligen Voraussetzung, dass \(Xdx+Ydy\) das Differential einer gegebenen Function \(V\) von \(x\) und \(y\) ist, werde für jeden Punct \((x, y)\) dieser Curve mit Hülfe ihres Krümmungshalbmessers \(1:p\) in \((x, y)\) der Werth von \(T\) nach der Gleichung I., in welcher man die auf den Punct \((x', y')\) des Fadens sich beziehenden Grössen \(V'\), \(T'\), \(p'\) als gegebene Constanten ansehe, berechnet, und damit das Integral \(\int Tds\) von \(M_1\) bis \(M_2\) gebildet. Man lasse nun die Curve sich um ein unendlich Weniges ändern und untersuche die Aenderung \(\delta\int Tds\), welche dadurch das Integral erfährt.

Nach I. ist
\[\begin{aligned} \delta T&=-\delta V-\varepsilon p\delta p\\ &=-X\delta x-Y\delta y-\varepsilon p\delta p\quad\text{(vergl. §. 305)} \end{aligned}\]
und daher
\[\begin{aligned} \delta(Tds)&=\delta T.ds+T.\delta ds\\ &=-Xds\delta x-Yds\delta y-\varepsilon pds\delta p\\ &\quad+T\xi d\delta x+T\eta d\delta y\quad\text{(ebendaselbst)}. \end{aligned}\]

Hiervon das Integral von \(M_1\) bis \(M_2\) genommen, gibt, weil \(\int\delta(Tds)=\delta\int Tds\) ist, die gesuchte Aenderung.

Nehmen wir jetzt an, die zu variirende Curve sei der im Gleichgewichte befindliche elastische Faden selbst, also \(M_1\) und \(M_2\) zwei Puncte desselben. Für den Faden haben \(Xds\) und \(Yds\) die aus \Go{or-eq-2237-2}{(2)} durch Differentation\Sic{112} sich ergebenden Werthe, und es wird damit
\[\begin{aligned} \delta(Tds)&=d(T\xi-\varepsilon\varrho\eta).\delta x+d(T\eta+\varepsilon\varrho\xi).\delta y\\ &\quad-\varepsilon pds\delta p+T\xi d\delta x+T\eta d\delta y\\ &=d(T\xi\delta x)+d(T\eta\delta y)+\varepsilon\Omega, \end{aligned}\]
wo
\[\begin{aligned} \Omega&=-d(\varrho\eta)\delta x+d(\varrho\xi)\delta y-pds\delta p\\ &=-d(\varrho\eta\delta x)+d(\varrho\xi\delta y)+\Psi, \end{aligned}\]
wo
\[\Psi=\varrho\eta\delta dx-\varrho\xi\delta dy-pds\delta p.\]

Nach den Formeln \Go{or-eq-2238-3}{(3)} ist aber
\[\begin{aligned} \eta\delta dx-\xi\delta dy&=\sin\psi.\delta(\cos\psi.ds)-\cos\psi.\delta(\sin\psi.ds)\\ &=-ds.\delta\psi; \end{aligned}\]
folglich nach \Go{or-eq-2237-1}{(1)} und \Go{or-eq-2238-4}{(4)}
\[\begin{aligned} \Psi&=-dp\delta\psi+d\psi\delta p=-d(p\delta\psi)+\delta(pd\psi)\\ &=-d(p\delta\psi)-\delta(p^{2}ds). \end{aligned}\]

\NFolio{MB3}{485}Hiermit wird, wenn man
\[T\xi-\varepsilon\varrho\eta=F\text{ und }T\eta+\varepsilon\varrho\xi=G\]
setzt:
\[\delta(Tds)=d(F\delta x)+d(G\delta y)-\varepsilon d(p\delta\psi)-\varepsilon\delta(p^{2}ds);\]
und wenn man vom Puncte \(M_1\) bis zum Puncte \(M_2\) der Fadencurve integrirt und den Werth von
\[F\delta x+G\delta y-\varepsilon p\delta\psi\]
in \(M_1\) gleich \(A_1\) und in \(M_2\) gleich \(A_2\) setzt:
\[\delta\int(Tds+\varepsilon p^{2}ds)=A_2-A_1.\]

Werde nun angenommen, dass bei der Variation des Stückes \(M_1M_2\) der Fadencurve die Puncte \(M_1\) und \(M_2\) ihre Oerter unverändert behalten, und dass daher \(\delta x\) und \(\delta y\) für jeden der beiden Puncte Null sind. Werde ferner gesetzt, dass die variirte Curve mit der ursprünglichen in \(M_1\) und \(M_2\) einerlei Tangenten habe, so ist auch \(\delta\psi\), als die Variation des Winkels der Tangente mit der Axe der \(x\), an beiden Orten Null. Hiermit werden die Grössen \(A_1\) und \(A_2\), welche von den Werthen der Variationen \(\delta x\), \(\delta y\) und \(\delta\psi\) in \(M_1\) und \(M_2\) abhängen, gleichfalls Null, und die zuletzt erhaltene Gleichung reducirt sich auf
\[\delta\int(Tds+\varepsilon p^{2}ds)=0, \tag*{II.}\]
d. h.

\emph{Sind Kräfte \((X, Y)\) an einem elastisch biegsamen Faden im Gleichgewichte, und ist \(Xdx+Ydy\) das vollständige Differential einer Function \(V\) von \(x\) und \(y\), so ist es unter allen Curven, welche von einem beliebigen Puncte \(M_1\) des Fadens bis zu einem beliebigen anderen \(M_2\) desselben gezogen werden und in \(M_1\) und \(M_2\) den Faden zugleich berühren, die zwischen \(M_1\) und \(M_2\) enthaltene Fadencurve selbst, für welche das von \(M_1\) bis \(M_2\) ausgedehnte Integral}
\[\int\left(Tds+\varepsilon\frac{ds}{r^{2}}\right)\]
\emph{seinen grössten oder kleinsten Werth hat. Dabei ist \(T\) mit Hülfe der Gleichung}
\[V-V'+T-T'+\frac{1}{2}\varepsilon\left(\frac{1}{r^{2}}-\frac{1}{r'^{2}}\right)=0\]
\emph{zu berechnen, wo \(V'\), \(T'\) und \(r'\) die irgend einem Puncte der Fadencurve zugehörigen Werthe der Function \(V\), der Spannung und des Krümmungshalbmessers bedeuten.}

\SecKey{1.2-s329}§. 329. \Sp{Zusätze}. \emph{a}) Sind \(X\) und \(Y\) Null, wirken also auf den Faden keine Kräfte, sondern sind bloss das erste und letzte \NFolio{MB3}{486}Element in gegebenen Lagen befestigt, so ist \(V\) constant, also \(V=V'\) und
\[T-T'+\frac{1}{2}\varepsilon(p^{2}-p'^{2})=0,\]
d. h.

\emph{Bei der elastischen Linie} (\Go{or-1.2-s320}{§. 320}) \emph{ist der Unterschied der Spannungen in irgend zwei Puncten dem Unterschiede der Quadrate der Reciproken der Krümmungshalbmesser in den beiden Puncten proportional.}

\emph{b}) Substituirt man den aus letzterer Gleichung sich ergebenden Werth von \(T\) in dem Integrale, welches ein Maximum oder Mimimum\Sic{113} ist, so wird dasselbe
\[=\int[T'+\frac{1}{2}\varepsilon(p^{2}+p'^{2})]ds=C.l+\frac{1}{2}\varepsilon\int p^{2}ds,\]
wo \(C\) gleich der constanten Grösse \(T'+\frac{1}{2}\varepsilon p'^{2}\), und \(l\) gleich der Länge der von \(M_1\) bis \(M_2\) gezogenen Curve. Wird folglich noch die Bedingung hinzugefügt, dass \(l\) constant, dass also alle von \(M_1\) bis \(M_2\) gezogenen Curven von gleicher Länge sein sollen, so wird \(\int p^{2}ds\) selbst ein Minimum, --- nicht ein Maximum, weil hier das Integral mit der Länge der Curve offenbar über jede Grenze hinaus wachsen kann. --- Wir gelangen hiermit zu dem merkwürdigen schon von \Sp{Daniel Bernoulli}\Fn{Siehe den Eingang zu der bereits in \Go{or-1.2-s323}{§. 323} angeführten \Sp{Euler}'schen Abhandlung de curvis elasticis. Euler berichtet daselbst, wie Bernoulli ihm mitgetheilt habe, dass er die gesammte in einem elastischen Bleche (lamina) enthaltene Kraft in dem einfachen Ausdrucke \(\int(ds:r^{2})\) zusammenfassen könne, und dass dieser Ausdruck, welchen er die vis potentialis des Bleches nennt, für die elastische Linie ein Minimum sein müsse.} entdeckten Satze:

\emph{Unter allen Linien von gleicher Länge, welche von einem gegebenen Puncte zu einem anderen gegebenen gezogen werden und in diesen Puncten von Geraden, die ihrer Lage nach gegeben sind, berührt werden, ist es die elastische Linie, für welche das von dem einen zum anderen Puncte ausgedehnte Integral des durch das Quadrat des Krümmungshalbmessers dividirten Linienelements seinen kleinsten Werth hat.}

\emph{c}) In den bisherigen Untersuchungen über den elastisch biegsamen Faden ist in Uebereinstimmung mit Allen, welche über diesen Gegenstand geschrieben haben, das Moment der Elasticität \(u\) an jeder Stelle des Fadens der Krümmung daselbst proportional gesetzt worden, indem dieses nicht allein die einfachste, sondern auch eine mit der Erfahrung gut harmonirende Hypothese ist (\Go{or-1.2-s319}{§. 319}). Ohne die Erfahrung näher zu befragen, kann man bloss behaupten, dass das Moment \(u\) eine Function der Krümmung ist, und zwar eine solche, die mit der Krümmung zugleich wächst und abnimmt und durch \NFolio{MB3}{487}Null in das Entgegengesetzte übergeht. Denn unter der Annahme, dass alle Elemente des Fadens von gleicher Länge sind, kann das Moment \(u\) des von den Richtungen zweier nächstfolgenden Elemente gebildeten Winkels \(d\psi\) von diesem Winkel allein abhängig sein, und da \(u\) eine endliche Grösse, \(ds\) aber constant gesetzt worden ist, so muss \(u\) eine Function von \(d\psi:du\Sic{114}\), d. i. von der Krümmung, sein. Dass aber \(u\) mit der Krümmung zugleich ab- und zunehmen muss u. s. w., folgt aus der Natur der Sache selbst.

Ich mache diese Bemerkung hier um deswillen, weil, wie ich noch hinzufügen will, die in \Go{or-1.2-s328}{§. 328} angestellte Rechnung auch unter der Voraussetzung, dass das Moment \(u\) überhaupt eine Function der Krümmung, also von \(r\) oder von \(p\) (\(=1:r\)) ist, geführt werden kann.

In der That stelle \(P\) irgend eine gegebene Function von \(p\) vor, und sei dem gemäss die allgemeinere Gleichung für das Gleichgewicht am elastischen Faden:
\[\int dy\int Xds-\int dx\int Yds=P.\]

Alsdann werden, wenn man \(dP=\Pi dp\) setzt, die Gleichungen \Go{or-eq-2237-2}{(2)}:
\[\begin{aligned} \int Xds&=-T\xi+\Pi\varrho\eta,\\ \int Yds&=-T\eta-\Pi\varrho\xi. \end{aligned}\]

Verbindet man diese Gleichungen auf die oben angezeigte Weise und setzt \(\int\Pi pdp=Q\), und den Werth, welchen \(Q\) für \(x=x'\) und \(y=y'\) erlangt, gleich \(Q'\), so erhält man statt der Gleichung I.:
\[V-V'+T-T'+Q-Q'=0,\]
und man kann daher auch jetzt noch die Spannung \(T\) schon durch die Function \(V\) und durch den Krümmungshalbmesser, von welchem \(Q\) eine gegebene Function ist, bestimmen.

Eine weitere analoge Durchführung der Rechnung gibt mit der Bemerkung, dass \(\delta Q=\Pi p\delta p\) und \(\delta P=\Pi\delta p\) ist:
\[\begin{aligned} \Psi&=-dP.\delta\psi+\delta P.d\psi=-d(P\delta\psi)+\delta(Pd\psi)\\ &=-d(P\delta\psi)-\delta(Ppds), \end{aligned}\]
und man gelangt damit zu dem Integrale
\[\int(Tds+Ppds),\]
welches unter den nämlichen Voraussetzungen, welche in \Go{or-1.2-s328}{§. 328} gemacht wurden, ein Maximum oder Minimum sein muss.

\ShortRule
\NFolio{MB3}{488}\Head{\HeadMark{1.2-h2260}{Gleichgewicht an einem elastisch drehbaren Faden}Gleichgewicht an einem elastisch drehbaren Faden.}
\SecKey{1.2-s330}§. 330. Eine krumme Linie im Raume können wir ihrer Grösse und Form nach als gegeben ansehen, wenn die Längen ihrer Elemente, die Winkel je zweier nächstfolgenden Elemente und die Winkel, welche die Ebenen von je zwei nächstfolgenden der ersteren Winkel mit einander machen, gegeben sind. Von diesen drei, zur Bestimmung einer Linie von doppelter Krümmung dienenden Arten von Grössen setzten wir in diesem Kapitel zuerst alle drei veränderlich und liessen durch die \Sp{Veränderung der Längen} der Elemente elastische Kräfte entstehen (\Go{or-1.2-s313}{§. 313}--\Go{or-1.2-s315}{315}). Wir setzten zweitens die Längen der Elemente constant, und nur die beiden Arten von Winkeln veränderlich, und liessen durch die \Sp{Aenderung der Winkel der ersten Art} elastische Kräfte erzeugt werden (\Go{or-1.2-s316}{§. 316} bis \Go{or-1.2-s329}{§. 329}).

Auf diesem Wege fortgehend, wollen wir nun drittens und letztens die Längen der Elemente sowohl, als die Winkel der ersten Art, constant und nur \Sp{die der zweiten Art} als veränderlich annehmen und durch ihre Veränderung elastische Kräfte hervorgehen lassen. So wie wir aber bei der zuletzt geführten Untersuchung der Einfachheit willen die Winkel der ersten Art beim anfänglichen Zustande der Linie sämmtlich Null setzten und damit die Linie eine Gerade sein liessen, so wollen wir auch jetzt, so lange auf die Linie noch keine Kräfte wirken, die Winkel der zweiten Art Null annehmen und somit eine Curve von einfacher Krümmung voraussetzen.

Sind demnach \(L\), \(M\), \(N\), \(O\) irgend vier zunächst auf einander folgende Puncte der Curve, also \(LM\), \(MN\), \(NO\) drei nächstfolgende Elemente derselben und \(LMN\), \(MNO\) zwei nächstfolgende Winkel der ersten Art, so sollen die ursprünglich zusammenfallenden Ebenen derselben, wenn sie, durch äussere Kräfte genöthigt, an ihrem gemeinschaftlichen Elemente \(MN\) einen Winkel (der zweiten Art) mit einander machen, durch elastische Kräfte zur Wiedervereinigung getrieben werden. Entfernt man die äusseren Kräfte und soll nichtsdestoweniger der Ebenenwinkel unverändert erhalten werden, so kann dieses dadurch geschehen, dass man irgend zwei Puncte, etwa \(L\) und \(O\), der einen und anderen Ebene, von denen keiner in dem gemeinschaftlichen Elemente \(MN\) liegt, durch eine steife gerade Linie \NFolio{MB3}{489}\(LO\) von unveränderlicher Länge mit einander verbindet; denn hierdurch werden die beiden Ebenen in eine unveränderliche Lage gegen einander gebracht. Den elastischen Kräften halten daher die Pressungen der Linie \(LO\) das Gleichgewicht, und man kann sich folglich die elastischen Kräfte als zwei einander gleiche, nach den Richtungen \(LO\) und \(OL\) auf die Ebenen \(LMN\) und \(MNO\) wirkende, Kräfte vorstellen, und ebenso als zwei nach \(L'O'\) und \(O'L'\) gerichtete Kräfte, wenn \(L'\) und \(O'\) irgend zwei andere Puncte in den Ebenen \(LMN\) und \(MNO\) sind. Heissen nun \(p\) und \(-p\) die beiden ersteren und \(p'\) und \(-p'\) die beiden letzteren Kräfte, so müssen nach demselben Schlusse, wie in \Go{or-1.2-s316}{§. 316}, wenn das Element \(MN\) unbeweglich angenommen wird, die Kräfte \(p\) und \(p'\), welche nach den Richtungen \(LO\) und \(L'O'\) auf die um \(MN\) drehbare Ebene \(LMN\) wirken, gleichwirkend sein; es müssen folglich die Momente von \(p\) und \(p'\) in Bezug auf \(MN\) als Axe einander gleich sein. Die gemeinschaftliche Grösse dieser Momente wollen wir das Moment der Elasticität des Ebenenwinkels \(LMN^{\wedge}MNO\) nennen und, wenn die Länge der Axe gleich \(1\) ist, mit \(v\) bezeichnen. Kennt man dieses Moment, so kann man für jede gegebene Richtung der Kraft \(p\) oder \(p'\) die Intensität der letzteren finden. Denn das Moment einer ihrer Grösse und Richtung nach durch \(LO\) ausgedrückten Kraft in Bezug auf die Linie \(MN\), als Axe, ist gleich dem sechsfachen der Pyramide \(MNLO\) (\Go{or-1.1-s59}{§. 59}), gleich \(LMNO\) (\Go{or-1.1-s63}{§. 63}, 1), und daher nach \Go{or-1.1-s91}{§. 91} das Moment einer nach \(LO\) gerichteten Kraft \(p\) in Bezug auf eine Axe, welche die Richtung \(MN\) und eine Länge gleich \(1\) hat:
\[v=\frac{6.LMNO}{LO.MN}p,\text{ folglich }p=\frac{LO.MN}{6.LMNO}\cdot v.\]
Ebenso, wie bei dem Linienwinkel in \Go{or-1.2-s316}{§. 316}, ist demnach auch hier mit dem Momente der Elasticität die Wirkung derselben vollkommen bestimmt.

Was zuletzt noch die Grösse des Moments \(v\) anlangt, so ist wohl auch hier die naturgemässeste Hypothese, dasselbe bei einem gleichförmig elastischen Faden, sobald die Elemente desselben einander gleich angenommen werden, dem mehrgedachten Ebenenwinkel proportional zu setzen, also überhaupt, --- mag \(ds\) constant angenommen werden, oder nicht ---
\[v=\vartheta\frac{d\chi}{ds}\]
zu setzen, wenn \(d\chi\) den unendlich kleinen Ebenenwinkel und \(\vartheta\) eine von der Elasticität des Fadens abhängige Constante bezeichnet.

\NFolio{MB3}{490}Weil endlich
\[\begin{aligned} 6LMNO&=2LMN\cdot\frac{2MNO}{MN}\cdot\sin LMN^{\wedge}MNO\\ &=4\frac{LMN^{2}}{ds}d\chi=4LMN^{2}\cdot\frac{v}{\vartheta}, \end{aligned}\]
so kann nach derselben Hypothese das Moment \(v\) auch gleich
\[\vartheta\cdot 6LMNO:4LMN^{2}\]
gesetzt werden. Dabei ist \(\vartheta\) eine positive Grösse, weil das Moment \(\vartheta\Sic{115}\) mit der Pyramide \(LMNO\) einerlei Zeichen hat.

\SecKey{1.2-s331}§. 331. Dieses vorausgeschickt, gehen wir jetzt zur Entwickelung der unser Problem in Rechnung setzenden \Sp{Differentialgleichungen} über. Hierbei wollen wir, wie bei der vorigen Untersuchung, die in \Go{or-1.2-s281}{§. 281}, \emph{b} aufgestellten Gleichungen für das Gleichgewicht eines vollkommen biegsamen Fadens zu Grunde legen. Diese vollkommene Biegsamkeit wird gegenwärtig durch die zwei Bedingungen beschränkt, dass die in \Go{or-1.2-s330}{§. 330} sogenannten Winkel der ersten Art unveränderlich und dass die der zweiten Art elastisch sein sollen, und wir haben deshalb zu den in jenen Gleichungen bereits vorkommenden Kräften noch zweierlei andere Kräfte hinzuzufügen. Damit aber diese neuen Kräfte, gleich den bereits vorkommenden, den Faden selbst afficiren und somit auf eben die Art, wie jene, in Rechnung genommen werden können, wollen wir die Unveränderlichkeit der Winkel der ersten Art uns dadurch bewerkstelligt denken, dass von je drei nächstfolgenden Puncten des Fadens, wie \(L\), \(M\), \(N\), der erste mit dem dritten durch eine gerade Linie \(LN\) von unveränderlicher Länge verbunden ist. Die Elasticität der Winkel der zweiten Art oder der Ebenenwinkel wollen wir, den vorangegangenen Erläuterungen gemäss, als darin bestehend uns vorstellen, dass auf den ersten und vierten von je vier nächstfolgenden Puncten, wie \(L\), \(M\), \(N\), \(O\), zwei einander gleiche und direct entgegengesetzte Kräfte wirken. Die Kräfte, welche gegenwärtig am Faden sich das Gleichgewicht halten sollen, sind demnach:

1) Die äusseren Kräfte \((Xds, Yds, Zds)\), welche auf die einzelnen Elemente \(LM\), \(MN\), \(NO\), \(\ldots\) wirken, und wohin auch die endlichen Kräfte gehören, die am Anfang und Ende des Fadens thätig sind;

2) die Pressungen, welche von den steifen Geraden \(LN\), \(MO\), \(\ldots\) auf die sie begrenzenden Puncte des Fadens hervorgebracht werden;

3) die elastischen Kräfte, deren Richtungen in \(LO\), \(\ldots\) fallen.

\NFolio{MB3}{491}Den allgemeinen Gleichungen in \Go{or-1.2-s281}{§. 281} zufolge ist nun zunächst analytisch auszudrücken, dass in Bezug auf jede der drei Axen, welche durch irgend einen Punct \((x, y, z)\) oder \(M\) des Fadens parallel mit den Coordinatenaxen gelegt werden, das Moment aller jener vom Anfangspuncte \(A\) bis zum Puncte \(M\) auf den Faden wirkenden Kräfte Null ist. Auf solche Weise erhalten wir drei Gleichungen, oder vielmehr nur zwei, da aus je zweien derselben, nachdem sie differentiirt worden, die dritte folgt.

Von allen auf den Faden von \(A\) bis \(M\) wirkenden Pressungen sind aber zwei und zwei einander gleich und direct entgegengesetzt, die zwei ausgenommen, welche die Puncte \(L\) und \(M\) nach den Richtungen \(LN\) und \(MO\) treiben, indem die ihnen entgegengesetzten auf die nicht mehr zum Theil \(AM\) des Fadens gehörigen Puncte \(N\) und \(O\) wirken; und weil die nach \(MO\) gerichtete Pressung jeder durch \(M\) gelegten Axe begegnet, so reducirt sich in Bezug auf eine solche Axe das Moment aller jener Pressungen auf das Moment der nach \(LN\) gerichteten Pressung allein. Wir wollen die Momente dieser Pressung in Bezug auf die drei durch \(M\) mit den Axen der \(x\), \(y\), \(z\) parallel gelegten Axen resp. gleich \(p\), \(q\), \(r\) setzen.

Ganz auf dieselbe Weise kommen, wenn \(K\) der dem \(L\) nächstvorangehende Punct ist, die Momente aller elastischen Kräfte von \(A\) bis \(M\) auf die Momente der zwei auf \(K\) und \(L\) nach \(KN\) und \(LO\) gerichteten Kräfte zurück. Heissen rücksichtlich jener drei Axen die Momente der ersteren dieser zwei Kräfte; \(f_{\prime}\), \(g_{\prime}\), \(h_{\prime}\), der letzteren: \(f\), \(g\), \(h\). Alsdann sind, wenn wir noch die Momente der äusseren Kräfte von \(A\) bis \(M\) rücksichtlich derselben drei Axen kurz mit \((X)\), \((Y)\), \((Z)\) bezeichnen, die vorhin gedachten drei Gleichungen:
\[\left\{\begin{aligned} (X)+p+f_{\prime}+f&=0,\\ (Y)+q+g_{\prime}+g&=0,\\ (Z)+r+h_{\prime}+h&=0, \end{aligned}\right. \tag{\emph{a}}\]
und es ist nur noch übrig, aus diesen Gleichungen die die Werthe von \(p\), \(q\), \(r\) bestimmende Pressung zu eliminiren. Die zwei Gleichungen, welche dadurch hervorgehen, findet man am leichtesten, wenn man jene drei addirt, nachdem man sie das einemal mit den Cosinus \(\xi_{\prime}\), \(\eta_{\prime}\), \(\zeta_{\prime}\) der Winkel multiplicirt hat, welche das Element \(LM\) mit den Coordinatenaxen macht, und das anderemal mit den Cosinus \(\xi\), \(\eta\), \(\zeta\) der Winkel des Elementes \(MN\) mit denselben drei Axen. Man erhält auf diese Weise:
\[\left\{\begin{aligned} (X)\xi_{\prime}+(Y)\eta_{\prime}+(Z)\zeta_{\prime}+f_{\prime}\xi_{\prime}+g_{\prime}\eta_{\prime}+h_{\prime}\zeta_{\prime}&=0,\\ (X)\xi+(Y)\eta+(Z)\zeta+f\xi+g\eta+h\zeta&=0. \end{aligned}\right. \tag{\emph{b}}\] \NFolio{MB3}{492}Denn die Aggregate \(p\xi_{\prime}+q\eta_{\prime}+r\zeta_{\prime}\) und \(f\xi_{\prime}+g\eta_{\prime}+h\zeta_{\prime}\) sind nach \Go{or-1.1-s90}{§. 90} die auf \(LM\), als Axe, bezogenen Momente der nach \(LN\) gerichteten Pressung und der elastischen nach \(LO\) gerichteten Kraft, und jedes dieser beiden Momente ist Null, weil die Axe \(LM\) den Richtungen der Pressung und der elastischen Kraft, in \(L\), begegnet, und ebenso erhellt, dass auch \(p\xi+q\eta+r\zeta\) und \(f_{\prime}\xi+g_{\prime}\eta+h_{\prime}\zeta\), als die Momente der Pressung nach \(LN\) und der elastischen nach \(KN\) gerichteten Kraft, in Bezug auf \(MN\), als Axe, Null sind.

Von den zwei Gleichungen (\emph{b}) selbst drückt die erste aus, dass das Moment aller auf den Faden von \(A\) bis \(L\) (oder \(M\)) wirkenden Kräfte rücksichtlich des Elementes \(LM\), als Axe, Null ist, und die zweite, dass das Moment aller Kräfte von \(A\) bis \(M\) (oder \(N\)) rücksichtlich der Axe \(MN\) Null ist. Beide Gleichungen drücken daher eines und dasselbe, nur in Bezug auf zwei verschiedene Puncte der Curve, aus, und da diese zwei Puncte einander unendlich nahe liegen, so muss sich die eine dieser Gleichungen durch Differentiation der anderen ergeben. Durch die Elimination der Pressung aus (\emph{a}) haben wir daher, genau betrachtet, nur eine Gleichung erhalten; auch war dieses leicht vorauszusehen, da von den drei Gleichungen (\emph{a}), nachdem sie differentiirt worden, eine jede eine Folge der beiden anderen ist.

Es bleibt uns jetzt noch übrig, in einer der beiden Gleichungen (\emph{b}), wozu wir die zweite wählen, für die darin vorkommenden Momente ihre uns schon bekannten Werthe zu substituiren. Es ist nämlich (vergl. \Go{or-1.2-s281}{§. 281}, \emph{b})
\[\begin{aligned} (X)&=\int dz\int Yds-\int dy\int Zds,\\ (Y)&=\int dx\int Zds-\int dz\int Xds,\\ (Z)&=\int dy\int Xds-\int dx\int Yds. \end{aligned}\]

Ferner ist \(f\xi+g\eta+h\zeta\) gleich dem Momente \(v\) der elastischen nach \(LO\) gerichteten Kraft in Bezug auf eine nach \(MN\) gerichtete Axe, gleich
\[\vartheta.6LMNO:4LMN^{2}\quad\text{(§. 330)}.\]

Aus der analytischen Geometrie weiss man aber, dass
\[\begin{aligned} 6LMNO&=(dyd^{2}z-dzd^{2}y)d^{3}x+(dzd^{2}x-dxd^{2}z)d^{3}y\\ &\quad+(dxd^{2}y-dyd^{2}x)d^{3}z\FnM{or5} \end{aligned}\]\par\nobreak \FnT{or5}{Auch kann dieser Ausdruck leicht aus dem in \Go{or-1.1-s64}{§. 64} durch die Coordinaten ihrer Ecken ausgedrückten Werthe einer Pyramide hergeleitet werden.}

\noindent und
\[\begin{gathered} 4LMN^{2}=4(\Delta_1^{2}+\Delta_2^{2}+\Delta_3^{2})^{2}\Sic{116}\quad\text{(§. 324)}\\ =(dyd^{2}z-dzd^{2}y)^{2}+(dzd^{2}x-dxd^{2}z)^{2}+(dxd^{2}y-dyd^{2}x)^{2}. \end{gathered}\]
Endlich ist \(\xi=dx:ds\), \(\ldots\) und es wird daher, wenn man noch der \NFolio{MB3}{493}Einfachheit willen \(dx\) constant annimmt, die gesuchte Gleichung für das Gleichgewicht:
\[\begin{gathered} dx(\int dz\int Yds-\int dy\int Zds)+dy(\int dx\int Zds-\int dz\int Xds)\\ +dz(\int dy\int Xds-\int dx\int Yds)\\ =\vartheta ds\frac{dx(d^{2}zd^{3}y-d^{2}yd^{3}z)}{(dzd^{2}y+dyd^{2}z)^{2}+dx^{2}(d^{2}y^{2}+d^{2}z^{2})}\Sic{117}. \end{gathered}\]

Mit dieser Gleichung ist aber noch die Bedingung zu verbinden, dass die Curve von doppelter Krümmung, zu welcher die ebene Curve gedreht worden, in jedem ihrer Puncte denselben Krümmungshalbmesser \(r\) hat, als die ebene Curve in dem entsprechenden Puncte; d. h. man hat zu der letzteren Gleichung noch die zwischen \(r\) und \(s\) bei der ebenen Curve stattfindende Gleichung, als eine auch bei der doppelt gekrümmten geltende, hinzuzufügen. Zu dem Ende bestimme man, wenn \(y=f(x)\) die Gleichung der ebenen Curve ist, aus dieser Gleichung das Verhältniss \(ds:dx\) und \(r\), als Functionen von \(x\). Hiermit findet sich auch das Verhältniss \(\frac{dr}{ds}=\frac{dr}{dx}:\frac{ds}{dx}\) als Function von \(x\). Man eliminire hierauf \(x\) aus den Werthen von \(r\) und \(dr:ds\), so erhält man die gesuchte Gleichung zwischen \(r\) und \(dr:ds\), in welcher nur noch für \(ds\), \(r\) und \(dr\) ihre allgemeinen Werthe, durch die ersten, zweiten und dritten Differentiale von \(x\), \(y\), \(z\) ausgedrückt, zu substituiren sind.

Ist z. B. die gegebene Curve ein Kreis, dessen Halbmesser gleich \(a\), so hat man die Bedingungsgleichung
\[a=\frac{ds^{3}}{\sqrt{(dzd^{2}y-dyd^{2}z)^{2}+(dxd^{2}z-dzd^{2}x)^{2}+(dyd^{2}x-dxd^{2}y)^{2}}}.\]

Durch diese zweite Gleichung, in Verbindung mit der vorhin entwickelten Momentengleichung, ist aber, sobald noch \(X\), \(Y\), \(Z\) gegebene Functionen von \(x\), \(y\), \(z\) sind, die Beschaffenheit der Curve bestimmt.

\SecKey{1.2-s332}§. 332. \Sp{Zusätze}. \emph{a}) Die Herleitung der zwei endlichen Gleichungen zwischen \(x\), \(y\), \(z\) aus den zwei Differentialgleichungen des \Go{or-1.2-s331}{§. 331} erfordert zwölf Integrationen und führt damit \Sp{zwölf willkürliche Constanten} herbei. Denn zuerst hat man die drei Integrale \(\int Xds\), \(\int Yds\), \(\int Zds\) mit drei willkürlichen Constanten. Hierzu kommen durch Integration der drei Ausdrücke: \(dz\int Yds-dy\int Zds\Sic{118}\), drei neue Constanten; und da von den Integralen dieser Ausdrücke, nachdem sie resp. mit \(dx\), \(dy\), \(dz\) multiplicirt worden, \NFolio{MB3}{494}die Summe einem Ausdrucke gleich zu setzen ist, welcher Differentiale der ersten bis dritten Ordnung enthält, so kommen bei vollständiger Integration dieser ersten Differentialgleichung noch drei neue Constanten hinzu. Diese neun Constanten werden aber durch Integration der zweiten Gleichung, welche von der dritten Ordnung im Allgemeinen ist, (nur für den Kreis von der zweiten), noch um drei vermehrt, so dass die Anzahl sämmtlicher Constanten auf zwölf steigt.

Sind demnach eine ebene Curve, zwei Puncte \(A'\) und \(B'\) in derselben und die Oerter \(A\) und \(B\) gegeben, welche diese Puncte im Raume einnehmen, nachdem die Curve unter dem Einflusse äusserer Kräfte und ihrer eigenen mit der zweiten Krümmung verbundenen Elasticität eine zweite Krümmung erhalten hat, sind ferner in diesen zwei Oertern noch die Tangenten und die Krümmungsebenen der doppelt gekrümmten Curve gegeben, so ist damit letztere Curve selbst vollkommen bestimmt. --- Denn eben so gross, als die Zahl (zwölf) der willkürlichen Constanten, ist auch die Zahl der Gleichungen, welche zwischen den Constanten in den zwei Gleichungen der Curve erfüllt sein müssen, wenn diese die eben aufgestellten Bedingungen erfüllen soll.

In der That gibt die Bedingung, dass die Curve durch den Punct \(A\) gehen soll, zwei Gleichungen, die bestimmte Richtung ihrer Tangente in \(A\) führt zu einer dritten und vierten Gleichung (\Go{or-1.2-s325}{§. 325}, \emph{a}), die bestimmte Lage der diese Tangente enthaltenden Krümmungsebene zu einer fünften Gleichung, und die Bedingung, dass der Punct \(A\) der doppelt gekrümmten Curve ursprünglich der Punct \(A'\) der ebenen Curve gewesen, dass also erstere Curve in \(A\) und letztere in \(A'\) einander gleiche Krümmungshalbmesser haben, leitet zu einer sechsten Gleichung. Auf gleiche Art ergeben sich auch für den Punct \(B\) und für die Tangente, die Krümmungsebene und den Krümmungshalbmesser daselbst sechs Gleichungen. Man hat daher in Allem zwölf Gleichungen zwischen den zwölf Constanten und kann damit letztere vollkommen bestimmen.

Statt der einen der zwei Gleichungen für die Krümmungshalbmesser in \(A\) und \(B\) kann auch die Gleichung gesetzt werden, welche ausdrückt, dass die Länge der doppelt gekrümmten Curve von \(A\) bis \(B\) eben so gross, als die der ursprünglichen, einfach gekrümmten von \(A'\) bis \(B'\) ist.

In dem besonderen Falle, wenn die ursprüngliche Curve ein Kreis ist, hat man von diesen zwei Gleichungen für den einen Krümmungshalbmesser und die Länge von \(A\) bis \(B\) nur die letztere beizubehalten, da der alsdann constante Krümmungshalbmesser in \NFolio{MB3}{495}der zweiten Differentialgleichung selbst mit vorkommt. Die Anzahl der Bedingungsgleichungen reducirt sich daher in diesem Falle auf elf. Von der anderen Seite ist dann, wie gehörig, auch die Zahl der durch Integration entstehenden Constanten um eins geringer, als im allgemeinen Falle, da beim Kreise die zweite Differentialgleichung sich nur bis zur zweiten Ordnung erhebt.

\emph{b}) Wird die Curve in einem Puncte \(M\) unterbrochen, und soll nichtsdestoweniger das Gleichgewicht fortdauern, so genügt es hier nicht, wie in \Go{or-1.2-s318}{§. 318}, \emph{c} und \Go{or-1.2-s325}{§. 325}, \emph{b}, bloss das letzte Element \(LM\) fest zu machen, sondern es müssen, um die zwei durch die Unterbrechung in \(M\) verloren gehenden, nach \(KN\) und \(LO\) gerichteten, elastischen Kräfte zu ersetzen, die \Sp{zwei} letzten Elemente \(KL\) und \(LM\), oder, was dasselbe ist, die letzte Tangente und die letzte Krümmungsebene, unbeweglich gemacht werden.

\SecKey{1.2-s333}§. 333. Ziehen wir zum Schlusse noch den einfachsten Fall in Betracht, wenn \(X\), \(Y\), \(Z\) Null sind, und daher nur durch Kräfte, welche am \Sp{Anfang} und \Sp{Ende des Fadens} angebracht sind, die zweite Krümmung desselben erzeugt wird. Die Kräfte am Anfange, d. h. die endlichen Kräfte, welche auf Puncte wirken, die mit den beiden ersten Elementen in unveränderlicher Verbindung stehen, seien, wie in \Go{or-1.2-s326}{§. 326}, auf eine einfache Kraft \(A\) und ein Paar reducirt, dessen Moment gleich \(m\), und dessen Ebene auf \(A\) normal stehe; auch werde, wie dort, die Richtung von \(A\) zur Axe der \(x\) genommen. Die Momente dieser Kräfte in Bezug auf drei Axen, die man durch den Punct \((x, y, z)\) parallel mit den Axen der \(x\), \(y\), \(z\) gelegt hat, sind alsdann:
\[(X)=m,\quad (Y)=-Az,\quad (Z)=Ay,\]
und die erste Differentialgleichung der Curve wird damit:
\[mdx+A(ydz-zdy)=-vds=-\vartheta d\chi.\]

\emph{Wir ersehen hieraus unter anderen, dass, wenn auf den Anfang des Fadens bloss ein Kräftepaar wirkt, die zweite Krümmung, gleich \(d\chi:ds\), in jedem Puncte proportional mit \(dx:ds\), d. i. mit dem Cosinus des Winkels ist, den die Tangente der Curve mit der Axe der \(x\) macht, also mit dem Sinus des Winkels, den die Tangente mit der Ebene des Paares macht, dass folglich an den Stellen der Curve, wo ihre Tangente mit der Ebene des Paares parallel läuft, die zweite Krümmung verschwindet, und an den Stellen am grössten ist, wo die Tangente auf der Ebene des Paares normal steht.}

\NFolio{MB3}{496}\Sp{Zusatz}. Ist die Gestalt des Fadens, auf welchen nur am Anfang und Ende Kräfte wirken, \Sp{ursprünglich kreisförmig}, so kann seine nachherige Gestalt auch die einer \Sp{cylindrischen Spirale} sein, deren Axe, wenn die Kräfte am Anfange, wie vorhin, auf eine einfache Kraft \(A\) und ein auf der Richtung von \(A\) normales Paar reducirt worden, mit der Richtung von \(A\) zusammenfällt. Denn erstens hat diese Spirale ebenso, wie ein Kreis, einen constanten Krümmungshalbmesser, der hier dem des ursprünglichen Kreises gleich sein muss; und zweitens wird auch der Momentengleichung durch die Gleichungen einer cylindrischen Spirale, deren Axe die Axe der \(x\) ist, Genüge geleistet. Diese Gleichungen sind nämlich (\Go{or-1.2-s327}{§. 327}), wenn \(a\) den Halbmesser des Cylinders der Spirale und \(b\) die Weite ihrer Gänge bedeutet, und wenn man der Kürze willen \(2\pi:b=h\) setzt:
\[y=a\cos hx,\quad z=a\sin hx.\]

Die Differentiation dieser Gleichungen gibt unter der Annahme, dass \(dx\) constant ist:
\[\begin{aligned} dy&=-hzdx, & dz&=+hydx,\\ d^{2}y&=-h^{2}ydx^{2}, & d^{2}z&=-h^{2}zdx^{2},\\ d^{3}y&=+h^{3}zdx^{3}, & d^{3}z&=-h^{3}ydx^{3}; \end{aligned}\]
folglich
\[ds^{2}=(1+h^{2}a^{2})dx^{2},\]
und wenn man
\[\begin{gathered} ydz-zdy=t,\quad dyd^{2}z-dzd^{2}y=t',\\ d^{2}y\,d^{3}z-d^{2}z\,d^{3}y=t''\text{ und }d^{2}y^{2}+d^{2}z^{2}=u \end{gathered}\]
setzt:
\[t=ha^{2}dx,\quad t'=h^{3}a^{2}dx^{3},\quad t''=h^{5}a^{2}dx^{5},\quad u=h^{4}a^{2}dx^{4}.\]

Die Momentengleichung aber, welche sich mit den jetzt angenommenen Zeichen also schreiben lässt:
\[mdx+At=-\vartheta ds\frac{t''dx}{t'^{2}+udx^{2}},\]
wird dadurch
\[m+Aha^{2}=-\frac{\vartheta h}{\sqrt{1+h^{2}a^{2}}}=-\frac{2\pi\vartheta}{l},\]
wo \(l\) die Länge eines Ganges der Spirale ausdrückt (\Go{or-1.2-s327}{§. 327}). Diese Gleichung enthält nun bloss Constanten und gibt eben damit zu erkennen, dass unter den vorausgesetzten Umständen der Faden die Spiralform annehmen kann. Hiernach sind wir berechtigt zu schliessen:

\NFolio{MB3}{497}\emph{Wird, wie dies immer möglich ist, ein elastisch drehbarer und ursprünglich kreisförmiger Faden in die Gestalt einer cylindrischen Spirale gebracht, und werden die zwei ersten, so wie die zwei letzten Elemente des Fadens in der dadurch erhaltenen Lage unbeweglich gemacht, so wird der dazwischen begriffene Faden von selbst in der Spiralform verharren.}

Noch kann man bemerken, dass der Krümmungshalbmesser der Spirale, also auch der Halbmesser des ursprünglichen Kreises,
\[r=\frac{ds^{3}}{\sqrt{t'^{2}+udx^{2}}}=\frac{1+h^{2}a^{2}}{h^{2}a}=\frac{l^{2}}{4\pi^{2}a}\]
ist.

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{2}{Abhandlungen}
\UnitStart{2}{No. 2}{2. Beweis eines neuen, von Herrn Chasles in der Statik entdeckten Satzes, nebst einigen Zusätzen (1829)}
\Source{\emph{Crelle’s Journal}~4 (1829). \emph{Gesammelte Werke}~III (1886), pp.~499--506}
\PaperTitle{\NFolio{MB3}{499}Beweis eines neuen, von Herrn Chasles in der Statik entdeckten Satzes, nebst einigen Zusätzen.}
\Center{[Crelle's Journal, 1829, Band 4, p. 179--184.]}
\SecKey{2-s1}\NFolio{MB3}{501}§. 1. \emph{Wie auch die Kräfte, welche auf ein freies und seiner Form nach unveränderliches System wirken, auf zwei Kräfte reducirt werden mögen, so ist das Tetraëder, welches zu gegenüberliegenden Kanten die Geraden hat, wodurch die zwei resultirenden Kräfte ihrer Stärke und Richtung nach vorgestellt werden, immer von demselben Inhalte.}

Diesen merkwürdigen Satz der Statik habe ich bei de Férussac, Bulletin des sciences mathématiques etc., September 1828, p. 187, in der Anzeige von Gergonne, Annales mathématiques pures et appliquées, Tome XVIII, p. 372, aufgeführt gefunden mit der Bemerkung, dass Herr Gergonne, dem dieses Theorem von Herrn Chasles ohne Beweis mitgetheilt worden sei, es daselbst bewiesen habe.

Ohne diesen Beweis zu kennen, indem jenes Heft der Gergonne'schen Annalen mir noch nicht zu Gesicht gekommen ist, habe ich selbst einen solchen aufzufinden gesucht, den ich, da er durch eine neue dabei angewendete Ansicht der statischen Momente und durch die damit bewirkte Kürze einige Aufmerksamkeit verdienen dürfte, hier mittheilen will.

\SecKey{2-s2}§. 2. Wie bekannt, erhält man das Moment einer Kraft in Bezug auf eine gewisse Axe, wenn man die Kraft auf eine die Axe rechtwinklig schneidende Ebene projicirt, und diese Projection mit ihrem Abstande von der Axe multiplicirt. Werde daher durch die Gerade \(PQ\) (vergl. \Go{or-fig-MB3_501.1}{Fig. 1}) eine Kraft, ihrer Stärke und Richtung nach, vorgestellt. Durch einen beliebigen Punct \(A\) der Axe \(AB\) lege man eine Ebene rechtwinklig auf die Axe, und seien \(P'\) und \(Q'\) die Fusspuncte der auf diese Ebene von \(P\) und \(Q\) gefällten Perpendikel, so ist das Moment der Kraft \(P\Sic{119}\) dem doppelten Inhalte des Dreiecks \(AP'Q'\) gleich. \NFolio{MB3}{502}Es ist aber, wo auch der Punct \(B\) in der Axe angenommen werden mag, das Product \(AP'Q'.AB\) gleich dem dreifachen Inhalte des Tetraëders \(ABP'Q'\), und \(ABP'Q'=ABP'Q\), weil beide Tetraëder eine gemeinschaftliche Basis \(ABP'\) haben und ihre Spitzen \(Q'\), \(Q\) in einer Parallele mit dieser Basis liegen. Ebenso ist ferner \(ABP'Q=ABPQ\), weil die Linie durch die Spitzen \(P'P\) dieser zwei Tetraëder parallel mit ihrer gemeinschaftlichen Grundfläche \(ABQ\) läuft.

\Figs{\OneFig{MB3_501.1}{1}}
Man hat daher \(AP'Q'.AB=3.ABQP\), und folglich das Moment der Kraft \(PQ\) in Bezug auf die Axe \(AB\) dargestellt durch:
\[2.AP'Q'=6\frac{ABPQ}{AB};\]
und ebenso das Moment einer anderen Kraft \(RS\), in Bezug auf dieselbe Axe dargestellt durch
\[6\frac{ABRS}{AB}.\]
Da es aber bei den Momenten nicht sowohl auf ihre absolute Grösse, als vielmehr auf ihr gegenseitiges Verhältniss ankommt, so kann man die Momente von \(PQ\), \(RS\) in Bezug auf \(AB\) geradezu den Tetraëdern \(ABPQ\), \(ABRS\) gleich setzen. Auf eben die Art werden die Momente derselben Kräfte in Bezug auf irgend eine andere Axe \(CD\) durch die Tetraëder \(CDPQ\), \(CDRS\) ausgedrückt werden können, wobei man noch den Abschnitt \(CD\) in der anderen Axe dem Abschnitte \(AB\) in der ersten gleich anzunehmen hat, wenn man die letzten Momente nicht bloss unter sich, sondern auch mit den ersten vergleichen will.

\emph{So wie also bei einem Systeme von Kräften in einer Ebene die Momente derselben in Bezug auf einen gewissen Punct der Ebene durch die Dreiecke dargestellt werden, welche diesen Punct zur gemeinschaftlichen Spitze und die Kräfte selbst zu Grundlinien haben, so lassen sich bei einem Systeme von Kräften im Raume die Momente derselben in Bezug auf eine gewisse Axe durch die Tetraëder ausdrücken, welche einen beliebigen, aber von unveränderlicher Länge zu nehmenden Abschnitt dieser Axe zur gemeinschaftlichen Kante, die Kräfte selbst aber zu gegenüberliegenden Kanten haben.}

\SecKey{2-s3}§. 3. Wenn daher bei einem Systeme von Kräften, \(PQ\), \(RS\), \(TU\), \(\ldots\), die auf einen freien, festen Körper wirken, Gleichgewicht stattfindet, so muss immer, wie auch die zwei Puncte \(A\) und \(B\) genommen werden, die algebraische Summe der Tetraëder
\[ABPQ+ABRS+ABTU+\ldots=0\] \NFolio{MB3}{503}sein, weil unter der Voraussetzung des Gleichgewichtes die Summe der Momente für jede Axe gleich Null sein muss.

Was die Vorzeichen anlangt, mit denen diese Tetraëder zu nehmen sind, so kann man sich jedes derselben, wie \(ABPQ\) oder \(ABRS\) erzeugt denken, indem ein Dreieck, dessen Grundlinie \(AB\), und dessen Spitze veränderlich ist, um \(AB\), als Axe, so gedreht wird, dass seine Spitze, von \(P\) nach \(Q\) gehend, die Gerade \(PQ\), oder, von \(R\) nach \(S\) gehend, die Gerade \(RS\) beschreibt. Hiernach sind je zwei Tetraëder, wie \(ABPQ\) und \(ABRS\), mit einerlei oder entgegengesetzten Zeichen zu nehmen, jenachdem die Drehungen, durch welche sie auf die besagte Weise erzeugt werden, einerlei oder entgegengesetzte Richtung haben.

Sind ferner die Kräfte \(PQ\), \(RS\), \(\ldots\) gleichwirkend mit den Kräften \(P'Q'\), \(R'S'\), \(\ldots\), so ist für jede beliebige Lage der Axe die Summe der Momente der ersteren Kräfte gleich der Summe der Momente der letzteren, und man hat folglich für jede Lage der Puncte \(A\) und \(B\) die Gleichung:
\[ABPQ+ABRS+\ldots=ABP'Q'+ABR'S'+\ldots,\]
wo rücksichtlich der Vorzeichen dasselbe wie vorhin zu bemerken ist.

Die Untersuchungen, welche ich mit Hilfe dieser neuen Ansicht der Momente, als Tetraëder, schon seit längerer Zeit angestellt habe, und die damit gewonnenen, zum Theil neuen Resultate werde ich bei einer anderen Gelegenheit mittheilen\Fn{Man vergl. das Lehrbuch der Statik, Theil I, Kap. V (p. 81 ff. des vorliegenden Bandes).}, und jetzt nur noch die Anwendung dieser Ansicht auf das Theorem des Herrn Chasles zeigen, das, wie man schon im Voraus wahrnimmt, sich hiermit sehr einfach darthun lässt.

\SecKey{2-s4}§. 4. Ein System von Kräften, welche auf einen freien, festen Körper wirken, sei das eine Mal auf die zwei Kräfte \(PQ\) und \(RS\), das andere Mal auf die zwei Kräfte \(P'Q'\) und \(R'S'\) reducirt worden, so ist zu beweisen, dass die zwei Tetraëder \(PQRS\) und \(P'Q'R'S'\) gleichen Inhalt haben.

Weil die ersteren zwei Kräfte mit den zwei letzteren gleichwirkend sind, so hat man für jede Lage und Grösse der Axe \(AB\) die Gleichung:
\[ABPQ+ABRS=ABP'Q'+ABR'S'.\]

Man lasse nun die willkürlichen zwei Puncte \(A\) und \(B\) resp. \NFolio{MB3}{504}mit \(P\) und \(Q\) zusammenfallen, so wird das Tetraëder \(ABPQ\) gleich Null und man erhält
\[\EqKey{or-eq-2308-1}PQRS=PQP'Q'+PQR'S'.\tag{1}\]
Ebenso ergibt sich, wenn man \(AB\) nach und nach mit \(RS\), \(P'Q'\), \(R'S'\) coïncidiren lässt:
\[RSPQ=RSP'Q'+RSR'S',\tag{2}\]
\[P'Q'PQ+P'Q'RS=P'Q'R'S',\tag{3}\]
\[\EqKey{or-eq-2308-4}R'S'PQ+R'S'RS=R'S'P'Q'.\tag{4}\]
Man überzeugt sich aber leicht, dass den zwei nur durch die Folge der Buchstaben verschiedenen Ausdrücken \(PQRS\) und \(RSPQ\) desselben Tetraëders einerlei Vorzeichen zukommen. Wird nämlich das eine Mal \(PQ\) zur Axe genommen, die man sich in verticaler Lage denke, \(P\) oben, \(Q\) unten, --- und geschieht alsdann die Drehung des, das Tetraëder \(PQRS\) erzeugenden Dreiecks, indem es sich aus der Lage \(PQR\) in die Lage \(PQS\) begibt, von der Rechten nach der Linken, so wird auch, wie die Anschauung lehrt, wenn zufolge des Ausdruckes \(RSPQ\), \(RS\) zur Axe, \(R\) oben, \(S\) unten genommen wird, das nunmehr erzeugende und um \(RS\) sich drehende Dreieck, um mit seiner Spitze von \(P\) nach \(Q\) zu kommen, sich gleichfalls von der Rechten nach der Linken drehen müssen. --- Dasselbe gilt auch von den übrigen in den Gleichungen \Go{or-eq-2308-1}{(1)} bis \Go{or-eq-2308-4}{(4)} vorkommenden Paaren von Ausdrücken, in denen die zwei ersten und die zwei letzten Buchstaben miteinander vertauscht sind. (Vergl. Baryc. Calcul, \GoV{I}{or-1.1-s20}{§. 20}, \emph{a}.)\Fn{Vergl. p. 42 des I. Bandes der vorliegenden Ausgabe.}

Addirt man daher jene vier Gleichungen, und lässt die zu beiden Seiten des Gleichheitszeichens einander gleichen Glieder weg, so kommt:
\[2.PQRS=2.P'Q'R'S'\]
und somit
\[PQRS=P'Q'R'S',\]
wie zu erweisen war.

\ShortRule
\SecKey{2-s5}§. 5. \Sp{Zusätze}. Weil \(PQ\) und \(RS\) mit \(P'Q'\) und \(R'S'\) gleichwirkend sind, so halten die vier Kräfte \(PQ\), \(RS\), \(Q'P'\), \(S'R'\) einander das Gleichgewicht. Dieses vorausgesetzt, ist also
\[PQRS=P'Q'R'S'=Q'P'S'R',\] \NFolio{MB3}{505}auch dem Zeichen nach, wie sich auf eine der vorigen ganz ähnliche Weise zeigen lässt. Hiernach kann der Satz des Herrn Chasles auch so ausgedrückt werden:

\emph{Hat man vier Kräfte, die mit einander im Gleichgewicht sind, so ist das aus irgend zweien derselben gebildete Tetraëder dem Tetraëder aus den beiden anderen gleich.}

Um die vorige Rechnung bequemer und damit noch auf mehrere Kräfte leicht ausdehnbar zu machen, will ich die Kräfte, oder vielmehr die Linien, wodurch sie vorgestellt werden, mit \(p\), \(q\), \(r\), \(\ldots\), die Axe \(AB\), worauf ihre Momente bezogen werden, mit \(a\), und die Tetraëder, welche \(a\) und \(p\), \(a\) und \(q\), \(p\) und \(q\), u. s. w. zu gegenüberstehenden Seiten haben, mit \(ap\), \(aq\), \(pq\) u. s. w. bezeichnen. Alsdann ist beim Gleichgewicht zwischen den vier Kräften \(p\), \(q\), \(r\), \(s\):
\[ap+aq+ar+as=0,\]
und, wenn man \(a\) nach und nach mit \(p\), \(q\), \(r\), \(s\) zusammenfallen lässt:
\[pq+pr+ps=0,\tag{1}\]
\[pq+qr+qs=0,\tag{2}\]
\[\EqKey{or-eq-2313-3}pr+qr+rs=0,\tag{3}\]
\[\EqKey{or-eq-2313-4}ps+qs+rs=0,\tag{4}\]
weil die Tetraëder \(pp\), \(qq\), \(rr\), \(ss\) gleich Null sind. Die halbe Summe dieser vier Gleichungen gibt:
\[\EqKey{or-eq-2313-I}pq+pr+ps+qr+qs+rs=0,\tag{I}\]
d. h.: \emph{Sind vier Kräfte im Gleichgewicht, so ist die Summe der sechs Tetraëder, welche durch paarweise Verbindung der Kräfte hervorgehen, gleich Null.}

Zieht man von \Go{or-eq-2313-I}{(I)} die Gleichung \Go{or-eq-2313-4}{(4)} ab, so kommt:
\[\EqKey{or-eq-2314-II}pq+pr+qr=0;\tag{II}\]
d. h.: \emph{Haben drei Kräfte (\(p\), \(q\), \(r\)) eine einzige Resultante (\(-s\)), so ist die Summe der drei Tetraëder, welche durch paarweise Verbindung der drei Kräfte erhalten werden, gleich Null.}

Wird endlich von \Go{or-eq-2314-II}{(II)} die Gleichung \Go{or-eq-2313-3}{(3)} abgezogen, so kommt:
\[pq-rs=0,\tag{III}\]
welches der Satz des Herrn Chasles, auf die kurz vorhin gedachte Weise ausgedrückt, ist.

Auf ähnliche Art wollen wir jetzt ein System von fünf Kräften \(p\), \(q\), \(r\), \(s\), \(t\), die im Gleichgewicht mit einander stehen, behandeln. --- Aus der Gleichung
\[ap+aq+ar+as+at=0\] \NFolio{MB3}{506}folgt durch successives Zusammenfallen der Axe \(a\) mit \(p\), \(q\), \(r\), \(s\), \(t\):
\[pq+pr+ps+pt=0,\tag{1}\]
\[pq+qr+qs+qt=0,\tag{2}\]
\[pr+qr+rs+rt=0,\tag{3}\]
\[\EqKey{or-eq-2316-4}ps+qs+rs+st=0,\tag{4}\]
\[\EqKey{or-eq-2316-5}pt+qt+rt+st=0;\tag{5}\]
die halbe Summe dieser fünf Gleichungen ist:
\[pq+pr+ps+pt+qr+qs+qt+rs+rt+st=0.\tag{I}\]

Hiervon die Gleichung \Go{or-eq-2316-5}{(5)} abgezogen, kommt:
\[pq+pr+ps+qr+qs+rs=0,\tag{II}\]
und, wenn man davon noch die Gleichung \Go{or-eq-2316-4}{(4)} abzieht:
\[pq+pr+qr=st.\tag{III}\]

Man erkennt hieraus zur Genüge, welches die Formeln bei einer noch grösseren Anzahl von Kräften sein werden, und kann damit ohne weitere Rechnung folgendes allgemeine Theorem aufstellen:

\emph{Hat man eine beliebige Anzahl \(n\) von Kräften, welche auf einen freien, festen Körper wirken und sind diese Kräfte im Gleichgewicht (wie die fünf Kräfte in\Sic{120} \(p\), \(q\), \(r\), \(s\), \(t\) in} I), \emph{oder lassen sie sich auf eine einzige Kraft reduciren (wie die vier Kräfte \(p\), \(q\), \(r\), \(s\) in} II \emph{auf die Kraft \(-t\)), so ist die algebraische Summe der \(\frac{1}{2}n(n-1)\) Tetraëder, welche hervorgehen, indem man die Kräfte durch Linien ausdrückt, und je zwei derselben zu gegenüberliegenden Seiten eines Tetraëders nimmt, gleich Null. Im allgemeinen Falle aber, wo die \(n\) Kräfte sieh\Sic{121} nicht auf eine, jedoch immer auf zwei Kräfte zurückführen lassen (wie die drei Kräfte \(p\), \(q\), \(r\) in} III, \emph{deren Resultanten \(-s\) und \(-t\) sind) ist jene Summe von Tetraëdern dem aus den zwei resultirenden Kräften gebildeten Tetraëder selbst gleich.}

Letzteres ist daher von constanter Grösse, wie auch die \(n\) Kräfte auf zwei reducirt werden mögen, welches wiederum der Chasles'sche Satz ist.

\selectlanguage{german}\frenchspacing
\UnitStart{3}{No. 3}{3. Entwickelung der Bedingungen des Gleichgewichtes zwischen Kräften, die auf einen freien, festen … (1831)}
\Source{\emph{Crelle’s Journal}~7 (1831). \emph{Gesammelte Werke}~III (1886), pp.~507--522}
\PaperTitle{\NFolio{MB3}{507}Entwickelung der Bedingungen des Gleichgewichtes zwischen Kräften, die auf einen freien, festen Körper wirken.}
\Center{[Crelle's Journal, 1831. Band 7, p. 205--216.]}
\SecKey{3-s1}\NFolio{MB3}{509}§. 1. Im zweiten Hefte des IV. Bandes dieses Journals\Fn{Beweis eines neuen, von Herrn Chasles in der Statik entdeckten Satzes, nebst einigen Zusätzen, \Go{or-2-s2}{§. 2} (p. 501 des vorliegenden Bandes).} habe ich eine neue Art angegeben, das Moment einer Kraft in Bezug auf eine gewisse Axe auszudrücken, durch die dreiseitige Pyramide nämlich, von welcher die Axe und die ihrer Richtung und Intensität nach durch eine Linie vorgestellte Kraft zwei gegenüberliegende Seiten sind. Ist daher ein System von Kräften, welche auf einen freien festen Körper wirken, im Gleichgewicht, so ist die algebraische Summe der Pyramiden, welche eine gemeinschaftliche Kante und die Kräfte der Reihe nach zu gegenüberliegenden Kanten haben, immer gleich Null, welches auch die Lage und Grösse der gemeinschaftlichen Kante oder Axe sein mag; und umgekehrt: findet sich diese Summe für jede Axe gleich Null, so herrscht Gleichgewicht. Diesen Satz, aus welchem sich, wie leicht zu erachten, als aus einer gemeinschaftlichen Quelle alle übrigen hierher gehörigen Gesetze des Gleichgewichtes ergeben müssen, habe ich in vorliegenden Blättern aus den ersten Principien der Statik zu entwickeln gesucht. Das Mittel, dessen ich mich dazu bedient habe, sind die von \Sp{Poinsot} schon seit längerer Zeit in die Elemente der Statik mit grossem Vortheil eingeführten \Sp{Couples}, oder Systeme von je zwei einander gleichen, nach parallelen aber entgegengesetzten Richtungen wirkenden Kräften, \Sp{Kräftepaare} in dem Folgenden genannt.

Poinsot gründet in seinen Elementen der Statik seine schöne, die zusammengesetzteren Untersuchungen dieser Wissenschaft überaus vereinfachende Theorie der Kräftepaare auf die derselben vorausgeschickte Lehre der Zusammensetzung von parallelen Kräften und von Kräften, die auf einen Punct wirken. Es scheint mir aber noch vortheilhafter zu sein, wenn man die Elemente der Statik nach Auseinandersetzung der Fundamentalbegriffe von Kraft, Gleichgewicht, gleichwirkenden Kräften, u. s. w. mit der Theorie der Kräftepaare \NFolio{MB3}{510}sogleich beginnen lässt; und ich hoffe diese Behauptung durch die einfache Weise, mit welcher sich die Paare gleich beim Eingang in die Statik wie von selbst, darbieten, und durch die Kürze, mit welcher ich hier die vorzüglichsten Eigenschaften der Paare bewiesen, und damit zu dem vorhin angeführten allgemeinen Satze des Gleichgewichtes gelangt bin, genugsam gerechtfertigt zu haben. Mit Hülfe dieses Satzes und mittelst des bekannten analytischen Ausdrucks für den Inhalt einer Pyramide habe ich hierauf die sechs bekannten allgemeinen Bedingungsgleichungen, als den endlichen Zweck dieser kleinen Abhandlung, hergeleitet.

Ich bemerke nur noch, dass, um möglichst kurz zu sein, mehrere Eigenschaften der Paare, die, obschon an sich keineswegs unwichtig, doch zu dem genannten Endzweck nicht weiter förderlich waren, weggelassen worden sind. Auch erwähne ich noch für Diejenigen, welche Poinsot's Elemente der Statik nicht näher kennen, dass die Betrachtung im letzten Abschnitte, aus welcher hervorgeht, dass ein System von Kräften im Raume im Allgemeinen auf eine einfache Kraft und ein Paar zurückgeführt werden kann, nicht mir, sondern Poinsot zugehört.

\ShortRule
\Head{\HeadMark{3-h2326}{Begriff der Kräftepaare und Haupteigenschaften derselben}Begriff der Kräftepaare und Haupteigenschaften derselben.}
\SecKey{3-s2}§. 2. Auf den Punct \(A\) (vergl. \Go{or-fig-MB3_510.1}{Fig. 1}) wirken zwei einander gleiche Kräfte \(P\), \(Q\) nach den Richtungen \(AB\), \(AD\); die Resultante dieser Kräfte, welche mit ihnen in einer Ebene liegt, und den Winkel \(BAD\) halbirt, habe die Richtung \(AC\). Da nun die Intensität der Resultante nur von den Intensitäten der Kräfte selbst und von dem Winkel, den sie mit einander bilden, abhängig sein kann, so wird, wenn man in einem beliebigen anderen Puncte \(C\) der nach \(AC\) gerichteten Resultante von \(P\), \(Q\) zwei andere diesen Kräften gleiche und mit ihnen parallele, nach \(CE\), \(CF\) gerichtete Kräfte \(R\), \(S\) anbringt, die Resultante der letzteren mit der Resultante der ersteren einerlei Richtung und Intensität haben, und es werden folglich die Kräfte \(R\), \(S\) mit den Kräften \(P\), \(Q\) gleichwirkend sein. Man verlängere noch die Richtungen \(CE\), \(CF\) rückwärts bis zum Zusammentreffen \NFolio{MB3}{511}mit \(AD\), \(AB\), so ist, weil \(AC\) die Winkel \(BAD\), \(BCD\) halbirt, das dadurch entstehende Parallelogramm ein Rhombus, und wir haben somit folgenden Satz:

\Figs{\OneFig{MB3_510.1}{1}}
\emph{Sind \(A\), \(B\), \(C\), \(D\) die vier auf einander folgenden Spitzen eines Rhombus, so sind von vier einander gleichen Kräften \(P\), \(Q\), \(R\), \(S\), welche resp. die Richtungen \(AB\), \(AD\), \(DC\), \(BC\) haben, \(P\) und \(Q\) gleichwirkend mit \(R\) und \(S\).}

Dieser höchst einfache, aus den allerersten Principien der Statik hervorgehende Satz wird uns nun, etwas anders nur dargestellt, zur Basis aller folgenden Untersuchungen dienen. Sind nämlich \(P\), \(Q\) gleichwirkend mit \(R\), \(S\), so sind es auch \(P\) und \(-R\) mit \(-Q\) und \(S\); d. h. von vier einander gleichen, und, wenn \(ABCD\) wieder einen Rhombus vorstellt, nach \(AB\), \(CD\), \(DA\), \(BC\) gerichteten Kräften, haben die zwei ersten mit den zwei letzteren einerlei Wirkung.

Um diesen Satz bequemer ausdrücken und somit besser benutzen zu können, wollen wir zwei sich gleiche Kräfte, die, wie \(P\) und \(-R\), nach zwei einander parallelen aber entgegengesetzten Richtungen \(AB\) und \(CD\) wirken, ein \Sp{Kräftepaar}, oder schlechthin ein \Sp{Paar} nennen; der gegenseitige Abstand ihrer parallelen Richtungen heisse die \Sp{Breite} des Paares; und wenn wir uns für einen Augenblick vorstellen, dass die Ebene, in welcher die zwei Kräfte wirken, in irgend einem zwischen ihnen liegenden Puncte befestigt sei, so heisse der Sinn, nach welchem die eine, wie die andere Kraft, die Ebene um diesen Punct drehen würde, der \Sp{Sinn} des Paares. So hat in unserer Figur jedes der beiden Paare \(P\), \(-R\), und \(-Q\), \(S\) einen Sinn von der Rechten nach der Linken; sie sind also beide von einerlei, nicht von entgegengesetztem Sinne.

Da nun zwei Paare, in einer Ebene, die einander gleiche Breiten haben, mit den Richtungen ihrer vier Kräfte offenbar immer einen Rhombus bilden, den einzigen Fall ausgenommen, wo die Kräfte des einen Paares mit denen des anderen parallel sind, so können wir mit einstweiliger Beseitigung dieses Falles den obigen Satz kurz so ausdrücken:

\emph{Zwei Paare in einer Ebene, die einander gleiche Kräfte und Breiten und einerlei Sinn haben, sind gleichwirkend;}

oder noch kürzer:

\emph{Ebenso, wie die Wirkung einer einfachen Kraft unverändert bleibt, welcher Punct ihrer Richtung auch zum Angriffspuncte genommen wird, so kann auch ein Kräftepaar in seiner Ebene, wohin man will, verlegt werden.}

Was noch den dabei beseitigten Fall anlangt, wo die Kräfte der zwei einander gleichen Paare einander parallele Richtung haben, so \NFolio{MB3}{512}denke man sich noch ein drittes Paar hinzu, das mit jenen zweien in einer Ebene liegt, jedem derselben gleich ist, mit ihnen einerlei Sinn hat, und dessen Kräfte die Kräfte der ersteren unter einem beliebigen Winkel schneiden. Vermöge des eben Erwiesenen ist nun dieses Paar mit jedem der beiden ersten gleichwirkend, mithin sind auch die beiden ersteren selbst von gleicher Wirkung, und unser Satz gilt daher ohne alle Beschränkung.

\ShortRule
\Head{\HeadMark{3-h2338}{Zusammensetzung von Kräftepaaren in einer Ebene}Zusammensetzung von Kräftepaaren in einer Ebene.}
\SecKey{3-s3}§. 3. Indem wir jede Kraft ihrer Intensität und Richtung nach durch die Länge und Richtung einer geraden Linie vorstellen, seien \(AB\), \(A'B'\) und \(CD\), \(C'D'\) (vergl. \Go{or-fig-MB3_512.2}{Fig. 2}) zwei Paare in einer Ebene von einander gleichen Breiten und einerlei Sinne. Man mache in den Verlängerungen von \(AB\) und \(A'B'\) über \(B\) und \(B'\) hinaus, \(BE=B'E'=CD=C'D'\), so ist nach dem Vorigen das Paar \(CD\), \(C'D'\) gleichwirkend mit dem Paare \(BE\), \(B'E'\), und folglich die zwei Paare \(AB\), \(A'B'\) und \(CD\), \(C'D'\) gleichwirkend mit \(AB\), \(BE\), \(A'B'\), \(B'E'\), d. i. mit dem Paare \(AE\), \(A'E'\), welches denselben Sinn und dieselbe Breite, wie jedes der zwei ersteren hat, dessen Kräfte aber die Summen der Kräfte der ersteren sind.

\Figs{\OneFig{MB3_512.2}{2}}
\Figs{\OneFig{MB3_512.3}{3}}
Seien zweitens \(AB\), \(A'B'\) und \(CD\), \(C'D'\) (vergl. \Go{or-fig-MB3_512.3}{Fig. 3}) zwei Paare in einer Ebene, die einerlei Sinn und einander gleiche Kräfte haben. Man ziehe auf der Seite von \(A'B'\), auf welcher \(AB\) nicht \NFolio{MB3}{513}liegt, mit \(A'B'\) eine ihr gleiche Parallele \(EF\), welche eben so weit von \(A'B'\), als \(D'C'\) von \(CD\), entfernt liegt. Alsdann ist das Paar \(CD\), \(C'D'\) gleichwirkend mit dem Paare \(B'A'\), \(EF\), und folglich die beiden Paare \(AB\), \(A'B'\) und \(CD\), \(C'D'\) gleichwirkend mit \(AB\), \(A'B'\), \(B'A'\), \(EF\), d. i. mit dem Paare \(AB\), \(EF\), welches denselben Sinn und dieselben Kräfte, wie die zwei ersteren, aber eine Breite hat, die der Summe der Breiten der ersteren gleich ist.

Man sieht nun leicht, wie das von der Zusammensetzung zweier Paare Gesagte auf die Zusammensetzung jeder grösseren Anzahl ausgedehnt werden kann, so dass immer ein System von Paaren, die in einer Ebene liegen, von einerlei Sinn sind, und entweder insgesammt einerlei Breite, oder sämmtlich dieselben Kräfte haben, gleichwirkend mit einem einzigen in derselben Ebene liegenden und nach demselben Sinne gerichteten Paare ist, welches im ersteren Falle mit den zusammenzusetzenden Paaren einerlei Breite hat, und dessen Kräfte den Summen der Kräfte dieser Paare gleich sind, im letzteren Falle aber mit den Paaren des Systems einerlei Kräfte und eine Breite hat, die der Summe der Breiten aller dieser Paare gleich ist.

Hat man demnach ein System von \(m\) einander gleichen Paaren, die einerlei Sinn haben, von deren Kräften jede gleich \(P\), die Breite eines jeden aber gleich \(p\) ist, so ist dieses System gleichwirkend mit einem Paare, von dessen Kräften jede gleich \(mP\), und dessen Breite gleich \(p\) ist, so wie auch gleichwirkend mit einem Paare, dessen Kräfte einzeln gleich \(P\), und dessen Breite gleich \(mp\).

Umgekehrt wird sich daher ein Paar, dessen Kräfte gleich \(mP\), und dessen Breite gleich \(np\) ist, in \(m\) andere Paare zerlegen lassen, von deren jedem die Kräfte gleich \(P\), die Breite gleich \(np\); und jedes dieser \(m\) Paare wird in \(n\) andere zerlegbar sein, von deren jedem die Kräfte gleich \(P\), die Breite gleich \(p\). Das Paar mit den Kräften \(mP\) und der Breite \(np\) ist folglich gleichwirkend mit \(m.n\) Paaren, deren jedes die Kräfte \(P\) und die Breite \(p\) hat, folglich auch gleichwirkend mit einem Paare, dessen Kräfte gleich \(nP\) sind, und dessen Breite gleich \(mp\) ist; d. h.

\emph{Wenn von zwei Paaren, die in einerlei Ebene liegen und einerlei Sinn haben, die Kräfte sich umgekehrt wie die Breiten verhalten, so sind die Paare gleichwirkend.}

Allerdings ist dieser Satz durch das Vorhergehende nur für commensurable Verhältnisse der Kräfte und Breiten bewiesen. Um ihn, will man streng sein, auch für incommensurable Verhältnisse darzuthun, bedarf man noch einiger anderer, nicht schwer zu erweisender Sätze, dass nämlich mit zwei Kräften, welche ein Paar \NFolio{MB3}{514}ausmachen, eine dritte Kraft nicht gleichwirkend sein kann, dass aber, wenn die dritte in der Ebene des Paares liegt, es immer möglich ist, eine vierte Kraft in dieser Ebene hinzuzufügen, welche mit der dritten ein zweites, dem ersteren gleichwirkendes Paar bildet; und dass von zwei gleichwirkenden Paaren demjenigen, welches die grösseren Kräfte hat, die kleinere Breite zukommt. Doch will ich dieses nicht weiter ausführen und nur noch bemerken, dass der auch späterhin noch anzuwendende Satz, mit einem Paare könne eine dritte einfache Kraft nicht von gleicher Wirkung sein, ganz leicht daraus erhellt, dass sich immer wenigstens noch \Sp{eine} vierte Kraft angeben lässt, welche von der dritten der Richtung nach verschieden, doch einerlei Lage mit der dritten gegen das Paar hat; dass folglich, wenn diese vierte Kraft die Intensität der dritten erhielte, sie gleichfalls mit dem Paare, also auch mit der dritten Kraft selbst, von gleicher Wirkung sein müsste, was aber bei Kräften, deren Richtungen nicht identisch sind, nicht möglich ist.

Mittelst derselben Principien lässt sich auch der umgekehrte Satz des vorigen darthun: \emph{Wenn zwei Paare in einer Ebene gleichwirkend sind, so stehen ihre Kräfte in dem umgekehrten Verhältnisse ihrer Breiten.}

\SecKey{3-s4}§. 4. Es gibt noch eine andere, sehr anschauliche Art, diese Sätze auszudrücken. Bezeichnen nämlich, wie im Vorigen, die Linien \(AB\), \(A'B'\) die zwei Kräfte eines Paares, so sind \(A\), \(B\), \(A'\), \(B'\) die vier auf einander folgenden Spitzen eines Parallelogramms, wovon, wenn eine der beiden Kräfte zur Grundlinie genommen wird, die Breite des Paares die Höhe ist. Vermöge der bekannten Eigenschaften des Parallelogramms können wir daher auch sagen:

\emph{Zwei Paare \(AB\), \(A'B'\) und \(CD\), \(C'D'\), die in einer Ebene liegen, und einerlei Sinn haben, sind gleichwirkend, wenn die Parallelogramme \(ABA'B'\) und \(CDC'D'\) von gleichem Inhalte sind; und umgekehrt: sind zwei Kräftepaare in einer Ebene gleichwirkend, so haben die durch sie gebildeten Parallelogramme gleichen Inhalt.}

Hiernach ist es immer ganz leicht, zwei, und also auch mehrere, in einer Ebene liegende Paare zu einem Paare zusammenzusetzen. Denn, vorausgesetzt, dass die zwei zu verbindenden Paare \(AB\), \(A'B'\) und \(CD\), \(C'D'\) (vergl. \Go{or-fig-MB3_515.4}{Fig. 4}) einerlei Sinn haben, construire man in der Ebene derselben ein Parallelogramm \(EFE'F'\), welches der Summe der Parallelogramme \(AA'\) und \(CC'\) gleich ist, und es wird das Paar \(EF\), \(E'F'\), von dem ich annehme, dass es mit ersteren einerlei Sinn hat, mit ihnen auch gleiche Wirkung haben. Denn \NFolio{MB3}{515}theilt man das Parallelogramm \(EE'\) durch eine mit \(EF\) gezogene Parallele \(GH\) in zwei Parallelogramme \(EH\) und \(GE'\), so dass \(EH=AA'\), und folglich \(GE'=CC'\), so sind die Paare \(AB\), \(A'B'\) und \(CD\), \(C'D'\) resp. gleichwirkend mit den Paaren \(EF\), \(HG\) und \(GH\), \(E'F'\), d. i. mit dem Paare \(EF\), \(E'F'\).

Jedes andere Paar, dessen Parallelogramme\Sic{122} nicht gleich \(EE'\), also auch nicht gleich \(AA'+CC'\), kann nicht mit dem Paare \(EF\), \(E'F'\), also auch nicht mit den Paaren \(AB\), \(A'B'\) und \(CD\), \(C'D'\) gleiche Wirkung haben, woraus wir umgekehrt schliessen: \emph{Haben zwei Paare in einer Ebene einerlei Sinn, so ist das Parallelogramm eines dritten mit ihnen gleichwirkenden Paares der Summe ihrer Parallelogramme gleich.}

\Figs{\OneFig{MB3_515.4}{4}}
Sind die zwei zu verbindenden Paare von einander entgegengesetztem Sinne, so sieht man ohne Schwierigkeit, dass statt der Summe die Differenz ihrer Parallelogramme zu nehmen ist, und dass das resultirende Paar mit demjenigen der beiden ersten einerlei Sinn hat, dessen Parallelogramm dass\Sic{123} grössere ist.

\ShortRule
\Head{\HeadMark{3-h2356}{Zusammensetzung von Paaren, die in verschiedenen Ebenen liegen}Zusammensetzung von Paaren, die in verschiedenen Ebenen liegen.}
\SecKey{3-s5}§. 5. Seien \(NB\), \(ND\) (vergl. \Go{or-fig-MB3_515.5}{Fig. 5}) die Ebenen zweier zusammenzusetzenden Paare \(p\) und \(p'\). \(N\) und \(A\) seien zwei beliebige Puncte in der Durchschnittslinie beider Ebenen, und \(NC\), \(NE\) zwei in letzteren nach beliebigen Richtungen durch \(N\) gezogene grade Linien, deren Längen man so bestimme, dass die Parallelogramme \(ANCB\) und \(ANED\) resp. den Parallelogrammen von \(p\) und \(p'\) gleich werden, und man daher die Paare \(NC\), \(BA\) und \(NE\), \(DA\) den zusammenzusetzenden Paaren \(p\) und \(p'\) substituiren kann.

\Figs{\OneFig{MB3_515.5}{5}}
Sei nun von \(NC\), \(NE\) die Resultante gleich \(NG\) und von \(BA\), \NFolio{MB3}{516}\(DA\) die Resultante gleich \(FA\), so sind, weil \(BA\) gleich und parallel mit \(NC\) ist, u. s. w., \(NG\), \(FA\) zwei in den parallelen Ebenen \(CNE\), \(BAD\) liegende, einander gleiche, parallele und nach entgegengesetzten Richtungen wirkende Kräfte. Sie bilden mithin ein Paar, welches \(r\) heisse, das resultirende aus den gegebenen Paaren, und wir schliessen daher: \emph{Zwei Paare, die in zwei sich schneidenden Ebenen liegen, lassen sich zu einem Paare zusammensetzen, dessen Ebene durch die Durchschnittslinie der ersteren Ebenen geht.}

Man nehme noch in der Ebene \(CNE\) willkürlich einen Punct \(M\) und ziehe durch ihn \(MH\), \(MI\), \(MK\) resp. gleich und parallel mit \(NC\), \(NE\), \(NG\), so ist, weil \(NG\) die Resultante von \(NC\) und \(NE\) war, \(KM\) die Resultante von \(HM\) und \(IM\); folglich sind die Paare \(NC\), \(HM\) und \(NE\), \(IM\) gleichwirkend mit dem Paare \(NG\), \(KM\); und da diese drei Paare in einer Ebene liegen, so sind die Parallelogramme
\[\EqKey{or-eq-2360-1}MNCH+MNEI=MNGK,\tag{1}\]
also auch ihre Hälften, oder die Dreiecke
\[MNC+MNE=MNG,\tag{2}\]
folglich auch die Pyramiden, welche diese in einer Ebene liegenden Dreiecke zu Grundflächen, und den Punct \(A\) zur gemeinschaftlichen Spitze haben:
\[\EqKey{or-eq-2360-3}MNCA+MNEA=MNGA.\tag{3}\]
Diese drei Pyramiden lassen sich aber auch als solche betrachten, deren gemeinschaftliche Spitze \(M\) ist, und deren Grundflächen die Dreiecke \(NCA\), \(NEA\), \(NGA\) sind, oder mit anderen Worten: als drei Pyramiden, welche den Punct \(M\) zur gemeinschaftlichen Spitze haben, und deren Grundflächen in den Ebenen der Paare \(p\), \(p'\), \(r\) liegen und den halben Parallelogrammen der letzteren gleich sind. Der Punct \(M\) ist aber ein willkürlicher Punct im Raume überhaupt, weil er in der beliebig zu legenden Ebene \(CNE\) nach Willkür genommen werden konnte.

Bezeichnen wir daher eine Pyramide, deren Spitze \(M\), und deren Grundfläche ihrer Lage und Grösse nach das Parallelogramm eines Paares \(p\) ist, der Kürze willen durch \(Mp\), so haben wir:
\[\EqKey{or-eq-2361-4}Mp+Mp'=Mr,\tag{4}\]
wo auch \(M\) liegen mag, wenn nur die Zeichen gehörig berücksichtigt werden. Denn da in der Gleichung \Go{or-eq-2360-1}{(1)} je zwei Parallelogramme nur dann einerlei Zeichen bekommen, wenn die Paare, zu denen sie gehören, von einerlei Sinn sind, und da offenbar, nachdem je zwei dieser Paare, wie \(NC\), \(HM\) und \(NE\), \(IM\) einerlei oder entgegengesetzten \NFolio{MB3}{517}Sinn haben, die Paare \(NC\), \(BA\) und \(NE\), \(DA\), von \(M\) aus gesehen, mit einerlei oder entgegengesetztem Sinne erscheinen, so werden sich auch die Vorzeichen der Pyramiden in \Go{or-eq-2360-3}{(3)} und \Go{or-eq-2361-4}{(4)} nach dem Sinne richten, mit welchem die Paare \(p\), \(p'\), \(r\), von \(M\) aus betrachtet, sich zeigen.

Sei \(p''\) irgend ein anderes Paar, dessen Ebene gleichfalls durch den Punct \(N\) gehe; das resultirende Paar von \(r\) und \(p''\), dessen Ebene durch den Durchschnitt der Ebenen von \(r\) und \(p''\) und daher ebenfalls durch \(N\) geht, heisse \(r'\), so ist \(r'\) auch das resultirende Paar von \(p\), \(p'\), \(p''\), und man hat
\[Mr+Mp''=Mr',\]
folglich in Verbindung mit voriger Gleichung
\[Mp+Mp'+Mp''=Mr',\]
und so fort bei noch mehreren durch denselben Punct \(N\) gelegten Paaren, wenn auch hier je zwei Pyramiden mit einerlei oder entgegengesetzten Zeichen genommen werden, jenachdem die Paare, zu denen sie gehören, von \(M\) aus gesehen, einerlei oder entgegengesetzten Sinn haben.

Haben die Paare, \(p\), \(p'\), \(p''\) \(\ldots\) kein resultirendes Paar, sondern halten sie einander das Gleichgewicht, so ist die Summe
\[Mp+Mp'+Mp''+\ldots=0.\]
Denn alsdann ist jedes der Paare, wie \(p\), sobald man es nach einem, dem anfänglichen entgegengesetzten Sinne wirken lässt, das resultirende von den jedesmal übrigen, und daher
\[Mp'+Mp''+\ldots=-Mp;\]
folglich u. s. w.

\emph{Hat man also ein System von Paaren, die mit einander im Gleichgewichte sind, und deren Ebenen sich in einem und demselben Puncte \(N\) schneiden, so ist die algebraische Summe der Pyramiden, welche einen beliebigen anderen Punct zur gemeinschaftlichen Spitze, und die Parallelogramme der Paare zu Grundflächen haben, immer gleich Null.}

\NFolio{MB3}{518}\Head{\HeadMark{3-h2365}{Vom Gleichgewichte zwischen Kräften, die nach beliebigen Richtungen wirken}Vom Gleichgewichte zwischen Kräften, die nach beliebigen Richtungen wirken.}
\SecKey{3-s6}§. 6. Seien die Kräfte, wie bisher, durch gerade Linien vorgestellt: \(AB\), \(CD\), \(EF\) \(\ldots\); das von ihnen gebildete System heisse \(S\). Durch einen willkürlichen Punct \(N\) lege man \(A'B'\), \(C'D'\), \(E'F'\) \(\ldots\) resp. den \(AB\), \(CD\), \(EF\) \(\ldots\) parallel und gleich, aber von entgegengesetzter Richtung. Alsdann ist das System \(S\) gleichwirkend mit dem System der Paare \(AB\), \(A'B'\); \(CD\), \(C'D'\); \(\ldots\), deren Ebenen insgesammt durch den Punct \(N\) gehen, in Verbindung mit dem System der einfachen, sich in \(N\) schneidenden Kräfte \(B'A'\), \(D'C'\), \(F'E'\), \(\ldots\). Man bezeichne letzteres System mit \(V\), und das System der Paare mit \(W\).

Nun ist \(V\) entweder im Gleichgewicht oder hat eine einfache Kraft zur Resultante; ebenso ist \(W\) entweder im Gleichgewicht oder reducirt sich auf ein Paar. Folglich ist das System \(S\), welches mit \(V\) und \(W\) in Verbindung gleiche Wirkung hat, entweder im Gleichgewicht, oder lässt sich auf eine einfache Kraft oder auf ein Paar, oder auf eine einfache Kraft und ein Paar zusammen zurückführen. Da nun, wie bereits oben gezeigt worden, eine einfache Kraft mit einem Paare nicht gleichwirkend sein kann, folglich zwischen der einen und dem anderen kein Gleichgewicht möglich ist, so muss, wenn \(S\) im Gleichgewicht sein soll, jedes der beiden Systeme \(V\) und \(W\) für sich im Gleichgewicht sein. Ist aber \(W\) im Gleichgewicht, so ist nach dem Vorigen die Summe der Pyramiden
\[MNAB+MNCD+\ldots=0,\]
wo auch \(M\) liegen mag. Denn \(NAB\), \(NCD\) sind offenbar die halben Parallelogramme der Paare \(AB\), \(A'B'\); \(CD\), \(C'D'\); \(\ldots\), aus denen \(W\) zusammengesetzt ist.

Es ist aber \(N\) eben sowohl, als \(M\), ein von dem System unabhängiger Punct, und wir schliessen daher:

\emph{Wenn zwischen mehreren auf einen freien Körper wirkenden Kräften Gleichgewicht herrscht, so ist die algebraische Summe der Pyramiden, welche eine Gerade \(MN\) von beliebiger Lage und Länge zur gemeinschaftlichen Kante, und die Kräfte, durch gerade Linien vorgestellt, zu gegenüberstehenden Kanten haben, immer gleich Null.}

Die Vorzeichen der Pyramiden können hier entweder ebenso, wie im Vorigen, bestimmt werden, oder auch für gegenwärtigen Zweck \NFolio{MB3}{519}noch passender also, dass man je zwei Pyramiden mit einerlei oder entgegengesetzten Zeichen nimmt, jenachdem die ihnen zugehörigen Kräfte den Körper um die Gerade \(MN\), falls er an dieser befestigt wäre, nach einerlei oder entgegengesetzten Seiten drehen würden.

Ist ein System von Kräften nicht im Gleichgewicht, sondern gleichwirkend mit einem zweiten System, folglich im Gleichgewicht mit den nach entgegengesetzter Richtung genommenen Kräften des zweiten Systems, so ist für eine und dieselbe Axe \(MN\) die Summe der Pyramiden des einen Systems der Summe der Pyramiden des anderen gleich. Ist daher ein System von Kräften nicht im Gleichgewicht, so ist auch die Summe der Pyramiden, welche \(\pi\) heisse, nicht für jede Lage von \(MN\) gleich Null. Denn ein solches System ist entweder gleichwirkend mit einer einzigen Kraft \(p\), oder mit einem Paare \(q\), \(q'\), oder mit einem Paare \(q\), \(q'\) und einer einfachen Kraft \(p\), welche nicht in der Ebene des Paares liegt, indem sonst \(p\), \(q\), \(q'\) auf eine einzige Kraft reducirbar wären. Es ist demnach entweder
\[\pi=mp,\]
oder
\[\pi=mq+mq',\]
oder
\[\pi=mp+mq+mq',\]
wo \(m\) für \(MN\) gesetzt worden, und wo \(mp\) die Pyramide bezeichnet, welche \(m\) und \(p\) zu gegenüberliegenden Seiten hat. Hieraus sieht man nun leicht, dass der Axe \(m\) immer und auf unendlich viele Arten eine solche Lage gegeben werden kann, wobei \(\pi\) nicht gleich Null ist. Legt man im dritten Falle z. B. \(m\) in die Ebene des Paares \(q\), \(q'\), jedoch so, dass \(m\) nicht auch mit \(p\) in einer Ebene ist, so werden \(mq\) und \(mq'\) gleich Null, und \(\pi\) reducirt sich auf \(mp\), welches nicht gleich Null ist.

Jenachdem also in einem System von Kräften Gleichgewicht herrscht, oder nicht, ist die Summe der Pyramiden für alle, oder nicht für alle, Lagen der Axe \(m\) gleich Null. Wir schliessen folglich umgekehrt:

\emph{Ist die algebraische Summe der Pyramiden, welche eine gemeinschaftliche Kante und die Kräfte zu gegenüberliegenden Kanten haben, für jede beliebige Lage der gemeinschaftlichen Kante oder Axe gleich Null, so halten sich die Kräfte das Gleichgewicht.}

\SecKey{3-s7}§. 7. Wir wollen jetzt diese Bedingung des Gleichgewichtes analytisch auszudrücken suchen und zu dem Ende das System der \NFolio{MB3}{520}Kräfte \(AB\), \(CD\) \(\ldots\) auf ein System paralleler Coordinaten beziehen. --- Seien bei der Kraft \(AB\) die Coordinaten des Punctes \(A\) \(x\), \(y\), \(z\); die Coordinaten von \(B\) \(x+X\), \(y+Y\), \(z+Z\); also \(x\), \(y\), \(z\) die Coordinaten eines beliebigen Punctes in der Richtung der Kraft, und \(X\), \(Y\), \(Z\) die Projectionen von \(AB\) auf die Axen der \(x\), \(y\), \(z\), oder vielmehr drei Kräfte, die sich ihrer Intensität nach ebenso zu der durch \(AB\) vorgestellten Kraft verhalten, wie die Projectionen von \(AB\) zu \(AB\) selbst. Seien ferner \(f\), \(g\), \(h\) die Coordinaten von \(M\), und \(f+F\), \(g+G\), \(h+H\) die Coordinaten von \(N\); endlich bezeichne man durch \(r\) den sechsten Theil des Products aus dem Sinus des Winkels, den die Axe der \(y\) mit der Axe der \(x\) macht, in den Sinus des Winkels der Axe der \(z\) mit der Ebene der \(x\), \(y\): so ist der Inhalt der Pyramide \(MNAB\):
\[\begin{aligned} MNAB&=r[(gH-hG)X+(hF-fH)Y+(fG-gF)Z\\ &+F(yZ-zY)+G(zX-xZ)+H(xY-yX)]. \end{aligned}\]
Wird daher, wie die Kraft \(AB\) durch \(x\), \(y\), \(z\), \(X\), \(Y\), \(Z\), so die folgende Kraft \(CD\) durch \(x'\), \(y'\), \(z'\), \(X'\), \(Y'\), \(Z'\), u. s. w. bestimmt, so ist mit Anwendung des Summationszeichens \(\sum\) die Summe der Pyramiden \(MNAB\), \(MNCD\), \(\ldots\)
\[\begin{aligned} MNAB+MNCD+\ldots&=r[(gH-hG)\sum X+(hF-fH)\sum Y\\ &+(fG-gF)\sum Z+F.\sum(yZ-zY)+G.\sum(zX-xZ)\\ &+H.\sum(xY-yX)]. \end{aligned}\]

Sollen nun die Kräfte einander das Gleichgewicht halten, so muss die Summe für jede beliebige Lage von \(MN\), mithin für alle beliebigen Werthe der sechs Grössen \(f\), \(g\), \(h\), \(F\), \(G\), \(H\) gleich Null sein. Dieses ist aber nicht anders möglich, als wenn
\[\EqKey{or-eq-2375-I}\begin{gathered} \sum X=0,\quad \sum Y=0,\quad \sum Z=0,\\ \sum(yZ-zY)=0,\quad \sum(zX-xZ)=0,\quad \sum(xY-yX)=0. \end{gathered}\tag{I}\]
Und da umgekehrt, wenn diese sechs Gleichungen erfüllt werden, die Summe der Pyramiden für alle möglichen Werthe von \(f\), \(g\), \(h\), \(F\), \(G\), \(H\), also für jede Lage von \(MN\) gleich Null ist, und mithin Gleichgewicht herrscht, so folgt:

\emph{Die Gleichungen} \Go{or-eq-2375-I}{(I)} \emph{sind die nothwendigen und hinreichenden Bedingungen des Gleichgewichtes.}

\SecKey{3-s8}§. 8. \Sp{Zusätze}. 1) Sind sämmtliche Kräfte auf einen Punct gerichtet, und nimmt man diesen zum Anfangspuncte der Coordinaten, so kann man \(x\), \(y\), \(z\), \(x'\), \(y'\), \(z'\) \(\ldots\), insgesammt gleich Null \NFolio{MB3}{521}setzen. Hiermit werden von den sechs Gleichungen die drei letzten identisch, und es bleiben bloss die drei ersten
\[\sum X=0,\quad \sum Y=0,\quad \sum Z=0,\]
als Bedingungen des Gleichgewichtes übrig.

Angenommen, dass ein solches System nur aus vier Kräften \(P\), \(Q\), \(R\), \(S\) bestehe, von denen \(P\), \(Q\), \(R\) resp. nach den Axen der \(x\), \(y\), \(z\) wirken, \(S\) aber eine beliebige andere Richtung und \(X\), \(Y\), \(Z\) zu Projectionen habe, so werden die Bedingungen, unter denen \(P\), \(Q\), \(R\), \(S\) im Gleichgewicht sind:
\[P+X=0,\quad Q+Y=0,\quad R+Z=0;\]
oder
\[P=-X,\quad Q=-Y,\quad R=-Z.\]
Die Kraft \(S\) ist folglich im Gleichgewicht mit \(-X\), \(-Y\), \(-Z\), und daher gleichwirkend mit ihren Projectionen auf die drei Coordinatenaxen, wenn diese Projectionen parallel mit den Axen in irgend einem Puncte der Richtung der Kraft angebracht werden ---, der bekannte Satz vom \Sp{Parallelepipedum der Kräfte}.

Dass man durch die Annahme von \(Z=0\) auf gleiche Weise zu dem \Sp{Parallelogramm der Kräfte} geführt wird, bedarf keiner Erinnerung.

2) Ohne erst die allgemeinen Bedingungen des Gleichgewichtes entwickelt zu haben, kann man das Parallelogramm der Kräfte aus der Theorie der Paare auch unmittelbar ableiten. --- Seien \(EF\), \(EG\) (vergl. \Go{or-fig-MB3_515.4}{Fig. 4} auf pag. 515) zwei auf einen Punct \(E\) wirkende Kräfte. Man vollende das Parallelogramm \(GEFH\), so sind die Paare \(EF\), \(HG\) und \(FH\), \(GE\) gleichwirkend, indem sie beide einerlei Sinn haben und demselben Parallelogramm angehören. Mithin sind auch die Kräfte \(EF\), \(EG\) gleichwirkend mit \(FH\), \(GH\), und es haben daher erstere zwei in \(E\) angebrachte Kräfte mit den zwei letzteren auf \(H\) wirkenden einerlei Resultante, deren Richtung folglich \(EH\) ist. Wie aber daraus, dass die Diagonale \(EH\) die Richtung der Resultante angibt, sich weiter folgern lässt, dass sie auch die Grösse der Resultante vorstellt, ist aus den Lehrbüchern der Statik bekannt genug.

\selectlanguage{german}\frenchspacing
\UnitStart{4}{No. 4}{4. Ueber den Mittelpunct nicht paralleler Kräfte (1837)}
\Source{\emph{Crelle’s Journal}~16 (1837). \emph{Gesammelte Werke}~III (1886), pp.~523--534}
\PaperTitle{\NFolio{MB3}{523}Ueber den Mittelpunct nicht paralleler Kräfte.}
\Center{[Crelle's Journal, 1837, Band 16, p. 1--10.]}
\SecKey{4-s1}\NFolio{MB3}{525}§. 1. Herr Dr. \Sp{Minding} hat in einer sehr scharfsinnigen Abhandlung, im vierten Hefte des 14. Bandes dieses Journals, die Lehre vom Mittelpuncte paralleler Kräfte auf ein System nicht paralleler Kräfte auszudehnen gesucht. Da ich gleichfalls --- bei Gelegenheit statischer Untersuchungen, mit denen ich mich seit längerer Zeit beschäftige --- diesen Gegenstand in Betracht gezogen habe, so dürfte es dem Herrn Dr. Minding und den Lesern seines Aufsatzes vielleicht nicht unangenehm sein, wenn ich ihnen die Ergebnisse meiner Untersuchungen hier kürzlich vorlege. Eine ausführlichere Darstellung verspare ich für eine Statik fester Körper, die ich mit Nächstem herauszugeben beabsichtige.

\ShortRule
Die Hauptaufgabe, um welche es sich hier handelt, lässt sich folgendermaassen in Worte fassen:

\emph{Ein frei beweglicher fester Körper ist der Wirkung vvn\Sic{124} Kräften unterworfen. Die Veränderung dieser Wirkung zu bestimmen, wenn der Körper beliebig aus seiner Lage gerückt wird, und dabei jede Kraft mit unveränderlicher Intensität, und parallel mit ihrer anfänglichen Richtung, auf ihren Angriffspunct zu wirken fortfährt.}

Die auf den Körper wirkenden Kräfte können nun entweder sich das Gleichgewicht halten, oder auf eine, oder auf zwei Kräfte reducirbar sein. Sie können ferner ihrer Lage nach entweder parallel, oder nicht parallel, und dann in einer Ebene oder im Raume überhaupt enthalten sein. Die Fälle, welche sich hieraus zusammensetzen lassen, will ich jetzt einzeln durchgehen, und zuvor nur noch erinnern, dass die überall vorauszusetzende Bedingung, dass jede Kraft ihren Angriffspunct und ihre Intensität behalte, und ihrer anfänglichen Richtung parallel bleibe, um der Kürze willen nicht wieder besonders erwähnt, sondern überall bei der Verrückung mit hinzu gedacht werden soll.

\SecKey{4-s2}\NFolio{MB3}{526}§. 2. Betrachten wir nun zunächst \Sp{ein System paralleler Kräfte}.

\emph{a}) Haben die parallelen Kräfte eine einzelne Kraft zur Resultante, so ist diese ihnen parallel; sie selbst bleiben bei jeder Verrückung des Körpers auf eine Resultante von der nämlichen Intensität und Richtung reducirbar, und es lässt sich ein mit ihren Angriffspuncten in fester Verbindung stehender Punct angeben, der \Sp{Mittelpunct der parallelen Kräfte}, welchem die Resultante stets begegnet. Die parallelen Kräfte sind daher bei allen Verrückungen des Körpers gleichwirkend einer und derselben, mit ihnen parallelen, an diesem Mittelpuncte anzubringenden Kraft.

\emph{b}) Halten die parallelen Kräfte einander das Gleichgewicht, und ist \(A\) der Mittelpunct eines Theiles derselben und \(R\) die Resultante dieses Theiles, \(B\) der Mittelpunct und \(S\) die Resultante der übrigen, so sind die Kräfte \(R\) und \(S\) einander gleich und direct entgegengesetzt, wirken also in der Geraden \(AB\), die mit den Kräften des Systems selbst parallel ist. Wird hierauf der Körper verrückt, so bilden die Kräfte \(R\) und \(S\) \((=-R)\) ein sogenanntes Kräftepaar; die Fälle ausgenommen, wenn erstens die nachherige Lage der anfänglichen parallel ist, oder zweitens die Verrückung des Körpers in einer Drehung um eine mit den Kräften parallele Axe besteht, oder endlich drittens, wenn \(A\) und \(B\) coïncidiren, als in welchem Falle der Angriffspunct jeder Kraft des Systems der Mittelpunct der jedesmal übrigen Kräfte ist.

Bei Verrückung eines Körpers, an welchem parallele Kräfte im Gleichgewicht sind, geht demnach, mit Ausnahme der eben gedachten drei Fälle, das Gleichgewicht verloren, und die Kräfte werden gleichwirkend mit einem Paare, dessen Kräfte mit den ersteren parallele Richtung haben und auf zwei bestimmte Puncte des Körpers wirken. --- Auch kann man diesen Satz folgendergestalt ausdrücken:

\emph{Sind an einem Körper parallele Kräfte im Gleichgewicht, so kann man immer an zwei Puncten des Körpers, die mit den Kräften in einer Parallele liegen, zwei neue mit den Kräften ebenfalls parallele, sich das Gleichgewicht haltende, und daher das vorige Gleichgewicht nicht störende Kräfte (\(-R\) an \(A\) und \(+R\) an \(B\)) hinzufügen; wodurch es geschieht, dass, wie auch die Lage des Körpers geändert werden mag, das Anfangs bestehende Gleichgewicht nicht unterbrochen wird.}

Uebrigens erhellt aus der Theorie der Kräftepaare, dass man, statt der an \(A\) und \(B\) anzubringenden Kräfte \(R\) auch in irgend zwei anderen Puncten des Körpers, die in einer Parallele mit den \NFolio{MB3}{527}ursprünglichen Kräften enthalten sind, zwei einander gleiche und direct entgegengesetzte Kräfte \(R'\) anbringen kann, wenn nur \(A'B'.R'=AB.R\) ist, und die Kräfte \(R'\) die Puncte \(A'\) und \(B'\) einander zu nähern oder von einander zu entfernen streben, jenachdem das eine oder das andere bei den Kräften \(R\) in Bezug auf die Puncte \(A\) und \(B\) der Fall ist.

\emph{c}) Da die Kräfte, wenn sie Anfangs im Gleichgewichte sind, sich nach der Verrückung des Körpers im Allgemeinen auf ein Paar reduciren, so ist der dritte mögliche Fall, wenn die Kräfte schon bei der anfänglichen Lage des Körpers einem Paare gleichwirkend sind, von dem vorigen nicht wesentlich verschieden und bedarf daher keiner weiteren Erörterung.

\SecKey{4-s3}§. 3. Betrachten wir ferner ein \Sp{System von Kräften, die in einer Ebene enthalten sind}.

\emph{a}) Bei jedem System von Kräften in einer Ebene lässt sich, wenn sie eine Resultante haben, in der Richtung derselben ein \Sp{Mittelpunct}, d. h. ein Punct des Körpers angeben, welchem die Resultante bei jeder Verrückung des Körpers, wobei die Ebene sich selbst parallel bleibt, also bei jeder parallelen Fortbewegung und bei jeder Drehung um eine auf der Ebene normale Axe, immer begegnet. Das System bleibt also nach jeder solcher Verrückung gleichwirkend einer einzigen, an einem bestimmten Puncte des Körpers anzubringenden Kraft.

Besteht das System nur aus zwei Kräften, so findet sich der Mittelpunct, als der zweite Durchschnitt ihrer Resultante mit dem durch die Angriffspuncte und den Durchschnitt der Richtungen der beiden Kräfte zu beschreibenden Kreise. (Der erste Durchschnitt der Resultante mit dem Kreise ist der Durchschnitt der Richtungen selbst.)

Durch wiederholte Anwendung dieser Regel lässt sich auch bei einem System von mehr als zwei Kräften der Mittelpunct bestimmen. Denn zuerst kann man statt irgend zweier Kräfte des Systems und ihrer Angriffspuncte eine einzige Kraft und deren Angriffspunct setzen, von denen erstere die Resultante und letzterer der Mittelpunct jener beiden ist. Auf diese Art ist das System, wenn es Anfangs aus \(n\) Kräften bestand, auf \(n-1\) reducirt worden; dieses System von \(n-1\) Kräften kann man gleicherweise auf \(n-2\) reduciren, und so fort, bis man zuletzt auf die Resultante und den Mittelpunct des ganzen Systems kommt. Da das System nur einen einzigen Mittelpunct hat, so ist es gleichgültig, in welcher Ordnung man die Kräfte nach und nach mit einander verbindet. Dies gibt \NFolio{MB3}{528}zu einigen eleganten geometrischen Sätzen Veranlassung, bei denen ich mich aber hier nicht aufhalten will.

\emph{b}) Aus dem jetzt betrachteten Falle, wenn die in einer Ebene wirkenden Kräfte eine Resultante haben, lassen sich die Umstände für den zweiten Fall, wenn sie einander das Gleichgewicht halten, ganz ebenso herleiten, wie vorhin bei parallelen Kräften, und wir gelangen damit zu folgendem Satze:

\emph{Ein System von Kräften in einer Ebene, welche sich das Gleichgewicht halten, wird bei Drehung der Ebene in sich selbst im Allgemeinen gleichwirkend mit einem Paare, dessen Kräfte, ebenso wie die des Systems, fortwährend auf dieselben zwei Puncte der Ebene wirkend sich annehmen lassen. Dabei können die eine Kraft und deren Angriffspunct, oder, wenn man statt dessen lieber will, die Angriffspuncte beider Kräfte, nach Willkür bestimmt werden, indem nur das Product aus der gegenseitigen Entfernung der beiden Angriffspuncte in die gemeinschaftliche Intensität der beiden Kräfte eine durch die Beschaffenheit des Systems gegebene Grösse ist.}

Oder mit anderen Worten:

\emph{Zu einem in einer Ebene enthaltenen und im Gleichgewicht befindlichen Systeme von Kräften lassen sich immer an zwei beliebigen Puncten der Ebene zwei sich ebenfalls das Gleichgewicht haltende Kräfte von solcher Intensität hinzusetzen, dass das Gleichgewicht bei Drehung der Ebene in sich selbst fortdauert.}

Findet eine solche Fortdauer des Gleichgewichtes statt, ohne dass man zwei Kräfte hinzuzufügen genöthigt ist, so ist der Angriffspunct jeder Kraft der Mittelpunct der jedesmal übrigen Kräfte.

\emph{c}) Der dritte Fall, wenn die Kräfte mit einem Paare gleiche Wirkung haben, reducirt sich hier ebenso, wie vorhin bei den parallelen Kräften, auf den vorhergehenden zweiten.

\SecKey{4-s4}§. 4. Betrachten wir endlich ein \Sp{System von Kräften im Raume überhaupt}.

Wir wollen hier zuerst die Sätze aufstellen, welche ein im Zustande des Gleichgewichtes befindliches System betreffen. Es sind folgende:

\emph{A}, 1) Zu zwei einander nicht parallelen Lagen eines Körpers lässt sich immer eine solche Richtung finden, dass der Körper durch Drehung um eine mit dieser Richtung parallele Axe aus der einen Lage in eine mit der anderen parallele Lage gebracht werden kann; und wenn der Körper unter Einwirkung von Kräften, die beliebige Richtungen im Raume haben, in jeder dieser Lagen im Gleichgewichte \NFolio{MB3}{529}ist, so ist er es auch in jeder dritten, in welche er durch weitere Drehung um jene Axe und durch parallele Fortbewegung versetzt wird.

Wenn das Gleichgewicht durch Drehung des Körpers um eine Axe nicht aufgehoben wird, so wollen wir die Axe eine \Sp{Axe des Gleichgewichtes}\Fn{Vergl. Lehrbuch der Statik, Theil I, Kap. VIII (p. 185 ff. des vorliegenden Bandes).} nennen. Jede andere mit einer solchen parallele Axe ist ebenfalls eine Axe des Gleichgewichtes. --- So ist es z. B. bei einem System paralleler Kräfte, welche sich das Gleichgewicht halten, jede Gerade, welche mit den Kräften parallel läuft (vergl. \Go{or-4-s2}{§. 2}, \emph{b}).

\emph{A}, 2) Damit eine Axe des Körpers eine solche Gleichgewichtsaxe sei, ist es nöthig und hinreichend, dass, erstens, wenn die Kräfte und ihre Angriffspuncte auf eine die Axe rechtwinklig schneidende Ebene projicirt werden, das Gleichgewicht zwischen den projicirten Kräften bei der Drehung des Körpers um die Axe nicht aufhöre, und dass zweitens die Projectionen der Kräfte auf Linien, welche man parallel mit der Axe durch die Angriffspuncte der Kräfte legt, für sich im Gleichgewichte sind\Fn{Wird jede Kraft des Systems parallel mit drei Axen eines rechtwinkligen Coordinatensystems in drei andere \(X\), \(Y\), \(Z\) zerlegt, und sind \(x\), \(y\), \(z\) die Coordinaten des Angriffspunctes der Kraft, so ist, wegen des vorausgesetzten Gleichgewichtes: \[\sum Yz-\sum Zy=0,\quad \sum Zx-\sum Xz=0,\quad \sum Xy-\sum Yx=0.\] Setzt man nun: \[\sum Yz=\sum Zy=F,\quad \sum Zx=\sum Xz=G,\quad \sum Xy=\sum Yx=H\] und \[\sum Yy+\sum Zz=f,\quad \sum Zz+\sum Xx=g,\quad \sum Xx+\sum Yy=h,\] so ist \[2FGH+FFf+GGg+HHh-fgh=0\] die Bedingung, unter welcher das System eine Gleichgewichtsaxe hat. \NPar Wird diese Gleichung erfüllt, so ergeben sich die Cosinus \(p\), \(q\), \(r\) der Winkel, welche die Gleichgewichtsaxe mit den Axen \(x\), \(y\), \(z\) bildet, durch Verbindung zweier der drei Gleichungen: \[Gr+Hq=fp,\quad Hp+Fr=gq,\quad Fq+Gp=hr,\] aus denen, wenn \(p\), \(q\), \(r\) sämmtlich eliminirt werden, jene Bedingungsgleichung hervorgeht.}.

\emph{A}, 3) Sind bei einem System zwei einander nicht parallele Axen des Gleichgewichtes vorhanden, so ist es auch noch jede dritte, welche mit den beiden ersteren einer und derselben Ebene parallel läuft.

\NFolio{MB3}{530}Hieraus ist leicht weiter zu folgern, dass, wenn ein System drei Gleichgewichtsaxen hat, welche nicht einer und derselben Ebene parallel sind, auch jede vierte Axe eine solche ist, oder mit anderen Worten: Ist ein Körper im Gleichgewicht, und wird dieses durch drei verschiedene Verrückungen des Körpers nicht aufgehoben, so dauert es im Allgemeinen auch nach jeder vierten Verrückung fort; oder noch anders ausgedrückt: Ist ein Körper in vier verschiedenen Lagen im Gleichgewicht, so ist er es im Allgemeinen auch in jeder fünften.

\emph{A}, 4) Ein im Gleichgewicht befindliches System hat im Allgemeinen keine Axe des Gleichgewichtes. Indessen ist es immer möglich, zu den sich anfangs das Gleichgewicht haltenden Kräften zwei neue, einander gleiche und direct entgegengesetzte, also das Gleichgewicht nicht störende Kräfte hinzuzufügen, welche ebenso, wie die schon vorhandenen, auf bestimmte Puncte des Körpers, nach sich parallel bleibenden Richtungen wirken, und wodurch es geschieht, dass der Körper eine Gleichgewichtsaxe von gegebener Richtung erhält.

Da die zwei neuen, sich das Gleichgewicht haltenden Kräfte bei Drehung des Körpers nicht mehr einander direct entgegengesetzt sind, sondern parallel werden und in ein Paar übergehen, so kann man den vorigen Satz auch also ausdrücken:

Wird ein Körper, auf welchen mehrere sich das Gleichgewicht haltende Kräfte wirken, um eine Axe gedreht, so hört das Gleichgewicht im Allgemeinen auf, und die Wirkung der Kräfte reducirt sich auf die eines Paares, dessen Kräfte \(R\) und \(-R\) man ebenso, wie die ersteren Kräfte, auf zwei gewisse Puncte \(A\), \(B\) des Körpers mit unveränderter Richtung und Intensität wirkend, setzen kann.

Dabei bleibt, wie in \Go{or-4-s2}{§. 2}, \emph{b}, der eine dieser Puncte \(A\), \(B\) und ihre Entfernung \(AB\) der Willkür überlassen, indem durch die Beschaffenheit des Systems und die Richtung der Gleichgewichtsaxe nur die Richtung, mit welcher \(AB\) parallel sein muss, und das Product \(AB.R\) bestimmt werden.

\emph{B}, 1) Der zweite Fall, den wir jetzt in Betrachtung ziehen, ist der, wenn die auf den Körper wirkenden Kräfte nicht im Gleichgewichte sind, sondern nur durch Hinzufügung zweier neuer, nicht in einer Ebene liegender Kräfte in's Gleichgewicht gebracht werden können. Diese zwei Kräfte lassen sich nun immer und auf unendlich viele Arten, so bestimmen, dass ein, auch bei der Drehung um eine gegebene Axe fortdauerndes Gleichgewicht zu Wege gebracht wird. Es lässt sich nämlich ein, durch die Beschaffenheit des Systems und die Lage der Drehungsaxe bestimmtes hyperbolisches \NFolio{MB3}{531}Hyperboloid angeben, von dessen zwei die Fläche erzeugenden Geraden die eine die Eigenschaft besitzt, dass die Angriffspuncte der zwei Kräfte willkürlich in irgend einer der Lagen dieser Geraden genommen werden können.

\emph{B}, 2) Die zwei, zu einem solchen Systeme hinzuzusetzenden Kräfte, damit dasselbe in's Gleichgewicht komme, lassen sich, nebst ihren Angriffspuncten, entweder auf doppelte Weise, oder gar nicht, so bestimmen, dass die Gerade durch die beiden Angriffspuncte selbst eine Gleichgewichtsaxe wird, und dass daher, wenn man diese Axe unbeweglich und den Körper mit ihr fest verbunden annimmt, ein auch während der Drehung um die Axe dauerndes Gleichgewicht hervorgebracht wird, und ohne dass man zwei Kräfte hinzuzufügen nöthig hat; und dass die Pressungen, welche die Axe erleidet, ihrer Richtung und Stärke nach, bei der Drehung unverändert bleiben. Eine solche Axe mag eine \Sp{Hauptaxe des Gleichgewichtes} heissen.

So geht z. B. bei einem Systeme von zwei Kräften, welche nicht in einer Ebene liegen, die eine der beiden Hauptaxen durch die zwei Angriffspuncte selbst; die andere ist auf der Ebene, welche mit beiden Kräften parallel läuft, normal und trifft diese Ebene in dem Mittelpuncte der auf sie projicirten Kräfte. Dasselbe gilt auch, wenn die zwei Kräfte einander nicht parallel, aber in derselben Ebene enthalten sind, und nicht blos die Drehungen der Ebene in sich selbst, (wie in \Go{or-4-s3}{§. 3}), sondern auch alle übrigen Drehungen berücksichtigt werden.

Auf solch ein einfaches System von nur zwei Kräften reducirt sich auch jedes andere, dessen Kräfte einer Ebene parallel sind, oder in einer Ebene selbst wirken. Denn zieht man in der Ebene zwei beliebige Geraden \(a\) und \(b\), zerlegt jede Kraft \(P\) des Systems, an ihrem Angriffspuncte, in zwei andere \(X\) und \(Y\), welche diesen Geraden parallel sind, und bestimmt von den parallelen Kräften \(X\) die Resultante, welche \(X_1\), und den Mittelpunct, welcher \(A\) sei, und von den parallelen Kräften \(Y\) die Resultante \(Y_1\) und den Mittelpunct \(B\): so ist das System bei jeder Verrückung gleichwirkend den auf \(A\) und \(B\) wirkenden Kräften \(X_1\) und \(Y_1\), und hat folglich zwei Hauptaxen, von denen die eine die Verbindungslinie von \(A\) mit \(B\) ist und die andere die Ebene in dem Mittelpuncte der auf sie projicirten Kräfte \(X_1\) und \(Y_1\), wenn sie nicht schon in der Ebene selbst liegen, rechtwinklig schneidet. Da nun das System nicht mehr als zwei Hauptaxen haben kann, und gleichwohl die Geraden \(a\) und \(b\) in der Ebene ganz nach Willkür gelegt werden können, so ziehen wir den merkwürdigen Schluss:

\NFolio{MB3}{532}\(\alpha\)) Hat man ein System von Kräften, welche mit einer und derselben Ebene parallel sind und sich weder das Gleichgewicht halten, noch mit einem Paare gleiche Wirkung haben, und zerlegt man jede Kraft an ihrem Angriffspuncte in zwei andere \(X\) und \(Y\), welche parallel mit zwei sich schneidenden Geraden \(a\) und \(b\) der Ebene sind: so sind der Mittelpunct der parallelen Kräfte \(X\) und der Mittelpunct der parallelen Kräfte \(Y\) in einer von der Lage der Linien \(a\) und \(b\) unabhängigen Geraden enthalten. Sie heisse die \Sp{Centrallinie} des Systems paralleler\Sic{125} Kräfte. Oder mit anderen Worten:

Werden durch die Angriffspuncte parallel mit einer Ebene wirkender Kräfte Parallelen mit irgend einer Geraden der Ebene gezogen, und auf diese Parallelen die Kräfte durch Parallelen mit irgend einer anderen Geraden der Ebene projicirt: so ist der Ort des Mittelpunctes der projicirten Kräfte, wenn sie anders einen solchen haben, eine gerade Linie, --- die Centrallinie.

Dieser, auch ohne die vorhergehende Theorie leicht erweisliche Satz lässt sich auch auf ein System im Raume ausdehnen, und lautet dann also:

\(\beta\)) Hat man ein System von Kräften im Raume, welche sich weder das Gleichgewicht halten, noch auf ein Paar reducirbar sind, und zerlegt man jede Kraft, an ihrem Angriffspuncte, parallel mit drei beliebigen Geraden \(a\), \(b\), \(c\), welche nicht einer und derselben Ebene parallel sind, in drei andere, \(X\), \(Y\), \(Z\): so liegen der Mittelpunct der Kräfte \(X\), der Mittelpunct der \(Y\) und der der \(Z\) in einer von der Lage der Geraden \(a\), \(b\), \(c\) unabhängigen Ebene, welche die \Sp{Centralebene} des Systems genannt werde. Oder:

Zieht man durch die Angriffspuncte nach beliebigen Richtungen im Raume wirkender Kräfte Parallelen mit irgend einer Geraden \(a\) und projicirt auf diese Parallelen die Kräfte durch Linien, welche einer beliebig angenommenen, die Gerade \(a\) schneidenden Ebene parallel sind; so ist der Ort des Mittelpunctes der projicirten Kräfte, wenn anders ein solcher stattfindet, eine Ebene, --- die Centralebene.

Haben die vorigen drei Geraden \(a\), \(b\), \(c\) gegen die Centralebene eine solche Lage, dass \(a\) und \(b\) mit ihr parallel sind, und \(c\) auf ihr normal steht, so liegen die Mittelpuncte der Kräfte \(X\) und der Kräfte \(Y\) nach \(\alpha\)) in einer bestimmten Geraden, welche nach \(\beta\)) in der Centralebene selbst enthalten ist. Sie heisse die \Sp{Centrallinie des Systems beliebig im Raume wirkender Kräfte}. Wenn überdies bei derselben Lage von \(a\), \(b\), \(c\) gegen die Centralebene, die Gerade \(a\) mit der Centrallinie parallel läuft und \(b\) auf \(a\) normal ist, so wollen wir auf gleiche Weise den Mittelpunct der mit \(a\) parallelen \NFolio{MB3}{533}Kräfte \(X\), welcher nach \(\alpha\)) in die Centrallinie selbst fällt, den \Sp{Centralpunct des Systems} nennen.

In Bezug auf die eben bestimmten Centralpunct, Centrallinie und Centralebene, haben nun die beiden Hauptaxen folgende merkwürdige Lage:

\emph{B}, 3) Die zwei Hauptaxen des Gleichgewichtes, wenn solche anders möglich sind, und die Centrallinie des Systems, sind einer und derselben Ebene parallel. Die Puncte, in denen die zwei Hauptaxen die Centralebene schneiden, liegen mit dem Centralpuncte in einer Geraden, und diese Gerade ist normal auf der Resultante aller Kräfte, wenn diese, parallel mit ihren Richtungen, an einen und denselben Punct getragen werden.

\emph{C}, 1) Wird ein System von Kräften im Raume, das eine einzelne Kraft zur Resultante hat, um eine Axe gedreht, so wird es im Allgemeinen ebenso, wie die bisher betrachteten Systeme, gleichwirkend mit zwei Kräften, die man mit unveränderter Intensität und Richtung auf zwei bestimmte Puncte des Körpers wirkend setzen kann, und die nur in der anfänglichen Lage des Körpers und nach einer halben Umdrehung sich auf eine einzelne Kraft --- auf die anfängliche Resultante --- reduciren lassen.

\emph{C}, 2) Bei einem auf eine einzelne Kraft reducirbaren Systeme im Raume sind die zwei Hauptaxen immer möglich. Es lassen sich nämlich zwei die Richtung dieser Kraft schneidende Axen angeben, von der Beschaffenheit, dass wenn der Körper um die eine oder die andere Axe gedreht wird, das System nicht aufhört, sich auf eine einzige, mit der anfänglichen Resultante der Lage und Intensität nach identische Kraft zu reduciren; dass folglich, wenn der Körper in dem Durchschnittspuncte der einen oder der anderen Axe mit der Resultante befestigt wird, ein auch bei Drehung des Körpers um die bezügliche Axe fortdauerndes Gleichgewicht entsteht, und dass somit diese beiden Durchschnitte als wahrhafte Mittelpuncte des Systems, obwohl jeder nur rücksichtlich der Drehung um eine bestimmte Axe, betrachtet werden können.

Diese zwei Hauptaxen haben übrigens eine solche Lage, dass 1) ihre Projectionen auf eine die Resultante normal treffende Ebene, sowie 2) ihre Projectionen auf die Centralebene sich rechtwinklig schneiden; dass 3) eine mit den beiden Axen parallele Ebene zugleich der Centrallinie parallel ist, und dass 4) die zwei Puncte, in denen die Centralebene von den Axen getroffen wird, mit dem Centralpuncte in einer Geraden liegen, welche 5) mit der Resultante rechte Winkel bildet.

\emph{d\Sic{126}}) Ein System im Raume, welches auf ein Paar reducirbar ist, \NFolio{MB3}{534}hat im Allgemeinen keine Hauptaxen. Sind aber dergleichen vorhanden, so sind sie es in unendlicher Zahl, indem dann jede mit einer gewissen Richtung parallele Axe eine Hauptaxe abgibt.

\SecKey{4-s5}§. 5. Zum Schlusse noch folgende Bemerkung. Wird ein Körper, auf welchen Kräfte wirken, an einer unbeweglichen Axe befestigt, und soll er bei Drehung um die Axe fortwährend im Gleichgewichte sein; wird aber nicht zugleich gefordert, dass die Axe, wie eine Hauptaxe des Gleichgewichtes, während der Drehung einen seiner Richtung und Intensität nach \Sp{unveränderlichen Druck} erleide: so kann, wenn die Kräfte auf eine einzelne Kraft, oder auf zwei nicht in einer Ebene liegende Kräfte reducirbar sind, die Axe jeder gegebenen Richtung parallel sein. Man projicire nämlich die Kräfte auf eine die gegebene Richtung rechtwinklig schneidende Ebene, und bestimme von den projicirten Kräften den Mittelpunct (\Go{or-4-s3}{§. 3}, \emph{a}), so wird eine durch letzteren mit der Richtung parallel gelegte Axe die verlangte Eigenschaft besitzen. Eine Ausnahme hiervon macht der Fall, wenn die Kräfte eine einzelne Kraft zur Resultante haben, die Axe mit der Resultante parallel sein soll, und wenn nicht von den, auf eine die Resultante rechtwinklig schneidende Ebene projicirten Kräften der Angriffspunct einer jeden der Mittelpunct der jedesmal übrigen ist. Wird aber letztere Bedingung erfüllt, so kann hinwiederum jede mit der Resultante parallele Gerade zu der in Rede stehenden Axe genommen werden.

\selectlanguage{german}\frenchspacing
\UnitStart{5}{No. 5}{5. Anwendungen der Statik auf die Lehre von den geometrischen Verwandtschaften (1840)}
\Source{\emph{Crelle’s Journal}~21 (1840). \emph{Gesammelte Werke}~III (1886), pp.~535--566}
\PaperTitle{\NFolio{MB3}{535}Anwendungen der Statik auf die Lehre von den geometrischen Verwandtschaften.}
\Center{[Crelle's Journal, 1840, Band 21, p. 64--73; p. 156--176.]}
\NFolio{MB3}{537}Unter den Aufgaben der elementaren Statik ist die wichtigste unstreitig diejenige, welche die Bedingungen des Gleichgewichtes zwischen Kräften verlangt, die nach gegebenen Richtungen auf gegebene Puncte eines freibeweglichen festen Körpers wirken: zwischen Kräften also, deren Angriffspuncte in unveränderlichen Entfernungen von einander stehen. Diese Bedingung für die Angriffspuncte lässt sich auch dadurch ausdrücken, dass sie eine sich immer gleich und ähnlich bleibende Figur bilden sollen; und man kann hierdurch veranlasst werden, nach den Bedingungen des Gleichgewichtes zu fragen, wenn die Angriffspuncte nur dergestalt mit einander verbunden sind, dass sie auch in jede andere der anfänglichen bloss ähnliche Figur gebracht werden können.

Die hierdurch sich bildende Aufgabe habe ich für den Fall, wenn die Puncte und die auf sie wirkenden Kräfte in einer Ebene enthalten sind, bereits in meinem Lehrbuch der Statik\Fn{Zweiter Theil, Kap. III. (vergl. p. 351 des vorliegenden Bandes).} zu lösen gesucht. Ich dachte mir nämlich ein System von Geraden, welche sich unter unveränderlichen Winkeln in einem beweglichen Puncte treffen, mit einem anderen Systeme von derselben Beschaffenheit dergestalt verbunden, dass eine Gerade des einen Systems mit einer Geraden des anderen zusammenfiel und längs derselben verschiebbar war, und suchte nun die Bedingungen des Gleichgewischtes\Sic{127} zwischen Kräften, welche ich auf die gegenseitigen Durchschnitte der Geraden des einen und anderen Systems wirken liess; denn offenbar mussten diese Puncte bei der angenommenen Beweglichkeit eine sich ähnlich bleibende Figur bilden.

Es gibt aber, wie ich in meinem Barycentrischen Calcul gezeigt habe, ausser der Gleichheit und Aehnlichkeit und der blossen Aehnlichkeit noch einige andere Verwandtschaften, in denen Figuren zu einander stehen können, und welche gleichfalls in das Gebiet der niederen Geometrie gehören; namentlich die blosse \Sp{Gleichheit}, die \Sp{Affinität} und die Verwandtschaft der \Sp{Collineation}. Man kann daher auf analoge Weise die Bedingungen des Gleichgewichtes zu erforschen \NFolio{MB3}{538}suchen, wenn die Beweglichkeit der Angriffspuncte der Kräfte dadurch bestimmt wird, dass sie eine sich immer bloss gleich, oder affin, oder collinear verwandt bleibende Figur bilden sollen. Da je zwei einander gleiche und ähnliche Figuren auch in jeder entfernteren Verwandtschaft zu einander stehen, so werden die bekannten Bedingungen des Gleichgewichtes, welche bei Unveränderlichkeit der gegenseitigen Entfernungen der Angriffspuncte stattfinden, auch bei jeder entfernteren Verwandtschaft, an welche die Beweglichkeit der Angriffspuncte gebunden wird, wiederkehren, zu ihnen aber neue, von der Natur der jedesmaligen Verwandtschaft abhängige, hinzutreten, und dieses in desto grösserer Zahl, je entfernter die Verwandtschaft, und je grösser folglich die Beweglichkeit der Puncte ist.

Die im Obigen gedachte Untersuchung in Betreff sich ähnlich bleibender ebener Figuren habe ich daher späterhin noch auf die Aehnlichkeit im Raume und auf die entfernteren Verwandtschaften ausgedehnt, und dieses vorzüglich mit aus dem Grunde, weil zu erwarten stand, auf diesem Wege zu einigen neuen Eigenschaften der Verwandtschaften selbst zu gelangen. Ich veröffentliche jetzt diese Untersuchungen in der Hoffnung, dass es vielleicht auch Anderen angenehm sein dürfte, die Gleichgewichtsbedingungen, welche bei den entfernteren Verwandtschaften hinzutreten, und die etwaigen daraus gezogenen geometrischen Folgerungen kennen zu lernen. Uebrigens habe ich mich hier stets des Princips der virtuellen Geschwindigkeiten, als des einfachsten dabei anzuwendenden Mittels, bedient und mit Hülfe desselben die frühere Untersuchung sich ähnlich bleibender Figuren von Neuem angestellt.

\ShortRule
\Head{\HeadMark{5-h2438}{I. Bedingungen des Gleichgewichtes bei sich ähnlich bleibenden Figuren}I. Bedingungen des Gleichgewichtes bei sich ähnlich bleibenden Figuren.}
\SecKey{5-s1}§. 1. In Bezug auf zwei rechtwinklige Coordinatensysteme in einer Ebene seien \(x\), \(y\) und \(t\), \(u\) die Coordinaten eines Punctes der Ebene. Man hat alsdann:
\[\begin{aligned} x&=f+t\cos\alpha-u\sin\alpha,\\ y&=g+t\sin\alpha+u\cos\alpha, \end{aligned}\]
wo \(f\) und \(g\) die Coordinaten des Anfangspunctes des Systems der \(t\) und \(u\) in Bezug auf das System der \(x\) und \(y\) sind, \(\alpha\) aber der Winkel der Axe der \(t\) mit der Axe der \(x\) ist.

Setzen wir nun, dass auf gleiche Weise noch mehrere andere Puncte der Ebene auf beide Coordinatensysteme bezogen seien, dass \NFolio{MB3}{539}diese Puncte gegen das System der Axen \(t\) und \(u\) eine unveränderliche Lage haben, dass aber dieses Axensystem sammt den Puncten seine Lage gegen das in der Ebene ruhig bleibende System der Axen \(x\) und \(y\) beliebig ändern könne: so sind in den obigen Gleichungen \(t\) und \(u\) constant, dagegen \(f\), \(g\), \(\alpha\) beliebig veränderlich, und damit auch \(x\) und \(y\) veränderlich.

Wir wollen jetzt die Lage der Puncte gegen die Axen der \(t\) und \(u\) nicht mehr constant, jedoch nur dergestalt veränderlich annehmen, dass die von ihnen mit den Axen gebildete Figur sich immer ähnlich bleibt. Zu dem Ende haben wir nur für \(t\) und \(u\) bezüglich \(\frac{t}{n}\) und \(\frac{u}{n}\) zu schreiben, wo \(n\), ebenso wie \(f\), \(g\) und \(\alpha\), von einem Puncte zum anderen gleich gross, aber mit der Zeit beliebig veränderlich ist. Hiermit werden die obigen Gleichungen, wenn wir noch \(a\) und \(b\) für \(nf\) und \(ng\) setzen:
\[\left\{\begin{aligned} nx&=a+t\cos\alpha-u\sin\alpha,\\ ny&=b+t\sin\alpha+u\cos\alpha. \end{aligned}\right.\tag{1}\]
Durch diese Gleichungen, in denen nur \(t\) und \(u\) constant sind, werden daher Puncte \((x, y)\) in der Ebene bestimmt, die ihre Lage dergestalt auf jede Weise ändern können, dass die von ihnen gebildete Figur sich immer ähnlich bleibt.

Die Differentiation dieser Gleichungen gibt:
\[\EqKey{or-eq-2442-2}\left\{\begin{aligned} ndx+xdn&=da-(ny-b)d\alpha,\\ ndy+ydn&=db+(nx-a)d\alpha. \end{aligned}\right.\tag{2}\]
Wirkt nun auf jeden Punct \((x, y)\) des Systems eine Kraft \((X, Y)\), d. h. eine Kraft, welche, nach den Axen der \(x\), \(y\) zerlegt, die Kräfte \(X\) und \(Y\) gibt, so hat man nach dem Princip der virtuellen Geschwindigkeiten als Bedingung des Gleichgewichtes zwischen allen Kräften die Gleichung \(\sum(Xdx+Ydy)=0\), und wenn man darin für \(dx\) und \(dy\) ihre Werthe aus \Go{or-eq-2442-2}{(2)} substituirt:
\[\begin{gathered} (da+bd\alpha)\sum X+(db-ad\alpha)\sum Y+nd\alpha\sum(Yx-Xy)\\ -dn\sum(Xx+Yy)=0. \end{gathered}\]
Da aber die Differentiale \(da\), \(db\), \(d\alpha\) und \(dn\) von einander ganz unabhängig sind, so zerfällt diese Gleichung in folgende vier einzelne:
\[\sum X=0,\quad \sum Y=0,\quad \sum(Yx-Xy)=0,\quad \sum(Xx+Yy)=0.\]
Die drei ersten derselben sind die bekannten Bedingungen des Gleichgewichtes, wenn die gegenseitige Lage der Angriffspuncte der Kräfte unveränderlich ist. Die vierte kommt wegen der gemachten Voraussetzung hinzu, dass die gegenseitige Lage der Puncte zwar veränderlich sein soll, jedoch nur so, dass die von ihnen gebildete Figur sich immer ähnlich bleibt.

\SecKey{5-s2}\NFolio{MB3}{540}§. 2. \Sp{Zusatz}. Nach dem \Go{or-1.1-s122}{§. 122} meines Lehrbuches der Statik ergeben sich diese vier Gleichungen als Bedingungen des Gleichgewichtes zwischen Kräften, welche auf Puncte in einer Ebene wirken, auch in dem Falle, wenn die gegenseitige Lage der Puncte unveränderlich ist und wenn das Gleichgewicht nicht bloss bei einer bestimmten Lage des Systems der Puncte in der Ebene stattfindet, sondern auch noch bei jeder beliebigen Drehung in der Ebene, während die Kräfte mit parallel bleibenden Richtungen und unveränderten Intensitäten auf dieselben Puncte zu wirken fortfahren, noch besteht. Hiernach kann man folgende zwei Sätze (ebend. \Go{or-1.2-s235}{§§. 235} und \Go{or-1.2-s236}{236}) aufstellen:

\emph{Sind mehrere Puncte in einer Ebene dergestalt beweglich, dass die von ihnen gebildete Figur sich immer ähnlich bleibt, und halten sich Kräfte, welche auf sie in der Ebene wirken, das Gleichgewicht, so herrscht auch noch Gleichgewicht bei jeder anderen Lage, welche man den Puncten zufolge ihrer Beweglichkeit geben kann, wenn nur die Kräfte ihren anfänglichen Richtungen parallel bleiben;}

\noindent und umgekehrt:

\emph{Sind Kräfte, welche auf fest miteinander verbundene Puncte in einer Ebene wirken, im Gleichgewichte, und dauert dasselbe noch fort, wenn das System der Puncte in seiner Ebene beliebig verschoben wird, die Kräfte aber parallel mit ihren anfänglichen Richtungen fortwirken, so wird das Gleichgewicht auch nicht unterbrochen, wenn man den Puncten eine solche gegenseitige Beweglichkeit noch beilegt, bei welcher die von ihnen gebildete Figur sich immer ähnlich bleibt.}

\SecKey{5-s3}§. 3. Um von dieser Theorie eine Anwendung auf die einfachsten Fälle zu machen, wollen wir zuerst setzen, das System bestehe nur aus zwei Puncten \((x, y)\) und \((x_1, y_1)\), auf welche resp. die Kräfte \((X, Y)\) und \((X_1, Y_1)\) wirken. Die vier Bedingungen des Gleichgewichtes sind alsdann:
\[\begin{gathered} X+X_1=0,\quad Y+Y_1=0,\quad Yx-Xy+Y_1x_1-X_1y_1=0, \\ Xx+Yy+X_1x_1+Y_1y_1=0. \end{gathered}\]
Die Elimination von \(X_1\) und \(Y_1\) aus diesen Gleichungen gibt:
\[Y(x-x_1)-X(y-y_1)=0,\quad X(x-x_1)+Y(y-y_1)=0;\]
und wenn wir hieraus noch \(X\) und \(Y\) wegschaffen:
\[(x-x_1)^2+(y-y_1)^2=0,\]
folglich \(x_1=x\) und \(y_1=y\); d. h. die beiden Angriffspuncte müssen zusammenfallen. Auch folgt dieses schon aus der Natur der Sache selbst. Denn ein System von zwei nicht zusammenfallenden Puncten \NFolio{MB3}{541}bleibt bei jeder Aenderung ihrer gegenseitigen Lage sich ähnlich. Zwei Kräfte aber, angebracht an zwei Puncten, deren gegenseitige Lage beliebig veränderlich ist, können nicht im Gleichgewichte sein.

Anders verhält es sich, wenn zu den zwei Puncten ein dritter \((x_2, y_2)\), getrieben von der Kraft \((X_2, Y_2)\) hinzukommt. Die vier Gleichungsbedingungen\Sic{128} sind in diesem Falle:
\[\EqKey{or-eq-2448-3}\left\{\begin{aligned} &X+X_1+X_2=0,\quad Y+Y_1+Y_2=0, \\ &Yx-Xy+Y_1x_1-X_1y_1+Y_2x_2-X_2y_2=0, \\ &Xx+Yy+X_1x_1+Y_1y_1+X_2x_2+Y_2y_2=0. \end{aligned}\right. \tag{3}\]

Man multiplicire von diesen Gleichungen die erste, zweite und vierte resp. mit \(-f\), \(-g\) und \(1\), addire sie hierauf und setze zur Bestimmung von \(f\) und \(g\):
\[\EqKey{or-eq-2449-4}X(x-f)+Y(y-g)=0,\quad X_1(x_1-f)+Y_1(y_1-g)=0, \tag{4}\]
so ist auch
\[\EqKey{or-eq-2449-5}X_2(x_2-f)+Y_2(y_2-g)=0. \tag{5}\]
Betrachtet man \(f\), \(g\) nun als die Coordinaten eines Punctes und bezeichnet die Puncte \((x, y)\), \((x_1, y_1)\), \((x_2\ y_2)\), \((f, g)\) mit \(A\), \(A_1\), \(A_2\), \(F\) und die drei Kräfte \((X, Y)\), \((X_1, Y_1)\), \((X_2, Y_2)\) mit \(P\), \(P_1\), \(P_2\), so sind nach \Go{or-eq-2449-4}{(4)} die Linien \(FA\) und \(FA_1\) resp. auf \(P\) und \(P_1\) rechtwinklig, d. h. \(F\) ist der Durchschnitt der auf \(P\) und \(P_1\) in \(A\) und \(A_1\) errichteten Perpendikel. Den so bestimmten Punct \(F\) muss aber nach \Go{or-eq-2449-5}{(5)} auch das auf \(P_2\) in \(A_2\) errichtete Perpendikel treffen, und die Bedingung wegen der dauernden Aehnlichkeit besteht hiernach darin, dass sich die drei auf den Kräften in ihren Angriffspuncten errichteten Perpendikel in einem Puncte \(F\) schneiden.

Noch anders kann diese Bedingung ausgedrückt werden, wenn man sich erinnert, dass die Richtungen dreier sich das Gleichgewicht haltender Kräfte sich in einem Puncte begegnen (eine Eigenschaft, welche auch unmittelbar aus den drei ersten der obigen vier Gleichungen \Go{or-eq-2448-3}{(3)} hergeleitet werden kann). Ist nun \(K\) dieser gemeinschaftliche Punct der Richtungen von \(P\), \(P_1\), \(P_2\), so sind dem Vorigen zufolge \(FAK\), \(FA_1K\), \(FA_2K\) rechte Winkel und \(K\) liegt folglich mit \(A\), \(A_1\), \(A_2\) in einem Kreise.

\emph{Sollen demnach in einer Ebene drei Kräfte an drei Puncten, welche ein sich ähnlich bleibendes Dreieck zu bilden genöthigt sind, im Gleichgewichte sein, so muss, nächst den Bedingungen des Gleichgewichtes für den Fall, wenn die Puncte in unabänderlicher Entfernung von einander sind, auch noch die erfüllt werden, dass die drei Puncte mit demjenigen, in welchem sich die Richtungen der drei Kräfte schneiden, in einem Kreise liegen.}

\NFolio{MB3}{542}Eine leichte Folgerung hieraus ist, dass die Winkel, welche die Kräfte mit einander bilden, den Supplementen der Winkel des Dreiecks \(AA_1A_2\) gleich sind, nämlich der Winkel der Kräfte an \(A_1\) und \(A_2\) gleich \(180^{\circ}-A_1AA_2\), etc. und dass deshalb, und weil beim Gleichgewichte zwischen drei Kräften jede Kraft dem Sinus des von den beiden anderen Kräften gebildeten Winkels proportional ist, die Kräfte sich wie die ihren Angriffspuncten \(A\), \(A_1\), \(A_2\) gegenüber liegenden Seiten des Dreiecks \(AA_1A_2\) verhalten.

Man bemerke hierbei noch, wie von dem Umstande, dass der gegenseitige Durchschnitt der drei Kräfte mit ihren Angriffspuncten in einem Kreise liegt, die Fortdauer des Gleichgewichtes bei der Drehung des Dreiecks \(AA_1A_2\) in seiner Ebene eine unmittelbare Folge ist. Ob nämlich das Dreieck gedreht wird, während jede Kraft ihrer anfänglichen Richtung parallel bleibt, oder ob das Dreieck in Ruhe bleibt und jede Kraft um einen gleich grossen Winkel um ihren Anfangspunct gedreht wird, kommt hier, wo es sich nur um die gegenseitige Lage handelt, offenbar auf dasselbe hinaus. Wenn aber drei von \(A\), \(A_1\), \(A_2\) ausgehende Geraden um diese Puncte um gleich grosse Winkel gedreht werden, so rücken ihre Durchschnitte mit dem durch \(A\), \(A_1\), \(A_2\) zu beschreibenden Kreise um gleich grosse Bogen fort. Wenn folglich diese drei Geraden sich Anfangs in einem Puncte \(K\) des Kreises schnitten, so wird dieses auch nach der Drehung noch der Fall sein; folglich u. s. w.

\SecKey{5-s4}§. 4. Die im Vorigen für eine Ebene angestellten Untersuchungen wollen wir jetzt auf den Raum ausdehnen. Seien daher bei einem System von Puncten im Raume die Coordinaten eines derselben in Bezug auf zwei rechtwinklige Axensysteme \(x\), \(y\), \(z\) und \(t\), \(u\), \(v\), so kann man setzen:
\[\begin{aligned} x&=f+\alpha t+\alpha'u+\alpha''v, \\ y&=g+\beta t+\beta'u+\beta''v, \\ z&=h+\gamma t+\gamma'u+\gamma''v, \end{aligned}\]
wo \(\alpha=\cos x^{\wedge}t\), \(\alpha'=\cos x^{\wedge}u\), etc. und \(f\), \(g\), \(h\) die Coordinaten des Anfangspunctes des Systems der \(t\), \(u\), \(v\) in Bezug auf das System der \(x\), \(y\), \(z\) sind.

Hieraus lässt sich, wie im Obigen, weiter folgern, dass, wenn man
\[\EqKey{or-eq-2455-1}\left\{\begin{aligned} nx&=a+\alpha t+\alpha'u+\alpha''v, \\ ny&=b+\beta t+\beta'u+\beta''v, \\ nz&=c+\gamma t+\gamma'u+\gamma''v \end{aligned}\right. \tag{1}\]
setzt und dabei \(t\), \(u\), \(v\) constant, \(n\), \(a\), \(b\), \(c\) aber und \(\alpha\), \(\beta'\), \(\gamma''\), wovon die übrigen \(\alpha'\), \(\alpha''\), \(\beta\), \(\ldots\) auf bekannte Weise abhängen, veränderlich \NFolio{MB3}{543}annimmt: dass dann das System der Puncte, zu welchem \(x\), \(y\), \(z\) gehört, bei beliebiger Aenderung von \(n\), \(a\), \(b\), \(c\), \(\alpha\), \(\beta'\), \(\gamma''\) seine Lage sowohl als Grösse beliebig ändert, sich dabei aber stets ähnlich bleibt.

Ist nun \((X, Y, Z)\) die auf den Punct \((x, y, z)\) wirkende Kraft, und soll zwischen ihr und den an den übrigen Puncten des Systems angebrachten Kräften Gleichgewicht herrschen, so muss bei allen Verrückungen, deren das System fähig ist,
\[\sum(Xdx+Ydy+Zdz)=0\]
sein. Es findet sich aber, wenn man hierin für \(dx\), \(dy\), \(dz\) ihre aus der Differentiation von \Go{or-eq-2455-1}{(1)} fliessenden Werthe setzt:
\[\EqKey{or-eq-2456-2}\begin{gathered} \sum(Xx+Yy+Zz)dn-\sum X(da+td\alpha+ud\alpha'+vd\alpha'') \\ -\sum Y(db+td\beta+ud\beta'+vd\beta'')-\sum Z(dc+td\gamma+ud\gamma'+vd\gamma'')=0. \end{gathered} \tag{2}\]

Da das Differential \(dn\) von den übrigen hierin vorkommenden Differentialen unabhängig ist, so ergibt sich, als erste Bedingung des Gleichgewichtes:
\[\sum(Xx+Yy+Zz)=0.\]

Um die übrigen Bedingungsgleichungen zu erhalten, hat man in dem übrigen Theile der Gleichung \Go{or-eq-2456-2}{(2)} die Coordinaten \(t\), \(u\), \(v\) mittelst \Go{or-eq-2455-1}{(1)} durch \(x\), \(y\), \(z\) auszudrücken und dann noch die neun Differentiale \(d\alpha\), \(d\alpha'\), \(\ldots\), \(d\gamma''\) auf drei von einander unabhängige zu reduciren. Ohne aber diese etwas weitläufige Rechnung anzustellen, sieht man schon im Voraus, dass die auf solche Weise zu erhaltenden Bedingungsgleichungen keine anderen als die bekannten sechs sein können, welche stattfinden müssen, wenn die gegenseitige Lage der Angriffspuncte unveränderlich ist. Denn da der übrige Theil der Gleichung \Go{or-eq-2456-2}{(2)} von \(n\) unabhängig ist, so müssen die aus ihm zu folgernden Gleichungen einerlei sein mit denen, welche man erhält, wenn man \(n\) constant setzt. Ist aber \(n\) constant, so bleibt sich das System der Puncte \((x, y, z)\) nicht bloss ähnlich, sondern auch gleich; folglich u. s. w.

Der Bedingungsgleichungen für das Gleichgewicht an einem sich ähnlich bleibenden Systeme von Puncten im Raume gibt es demnach in Allem sieben: nämlich die bekannten sechs
\[\begin{array}{lll} \sum X=0, & \sum Y=0, & \sum Z=0, \\[9pt] \sum(Yz-Zy)=0, & \sum(Zx-Xz)=0, & \sum(Xy-Yx)=0, \end{array}\]
und die vorhin zuerst gefundene:
\[\sum(Xx+Yy+Zz)=0.\]

\SecKey{5-s5}§. 5. \Sp{Zusätze}. \emph{a}) Bezeichnet \(A\) den Punct \((x, y, z)\) des Systems, \(P\) die auf ihn wirkende Kraft \((X, Y, Z)\), und \(O\) den Anfangspunct \NFolio{MB3}{544}der Coordinaten, so ist der summatorische Ausdruck
\[\sum(Xx+Yy+Zz)=\sum OA.P.\cos OA^{\wedge}P;\]
er ist folglich unabhängig von dem durch \(O\) gelegten Systeme der Coordinatenaxen, was auch für Kräfte \(P\) auf die Puncte \(A\) wirken mögen. Gegenwärtig aber, wo zugleich \(\sum X=0\), \(\sum Y=0\), \(\sum Z=0\) sein soll, ist jener Ausdruck auch von dem Anfangspuncte der Coordinaten unabhängig. Denn für einen neuen Anfangspunct, dessen Coordinaten in Bezug auf den alten gleich \(a\), \(b\), \(c\) sind, wird der Ausdruck gleich
\[\sum[X(x-a)+Y(y-b)+Z(z-c)];\]
und dieser ist von dem vorigen Ausdrucke \(\sum(Xx+Yy+Zz)\) um \(a.\sum X+b.\sum Y+c.\sum Z\), das heisst um nichts verschieden.

Die specielle Bedingung, unter welcher Kräfte an einem Systeme von Puncten, welches sich immer ähnlich bleiben soll, im Gleichgewichte sind, kann hiernach folgendergestalt ausgedrückt werden:

\emph{Wählt man beliebig einen Punct (\(O\)) und multiplicirt jede Kraft (\(P\)) in den Abstand \(OA.\cos OA^{\wedge}P\) ihres Angriffspunctes (\(A\)) von einer durch den ersteren Punct (\(O\)) perpendiculär auf die Richtung der Kraft gelegten Ebene, so muss die Summe dieser Producte Null sein.}

\emph{b}) Sind sämmtliche Kräfte mit einander parallel, und nimmt man mit ihnen die Axe der \(z\) parallel an, so werden \(X\) und \(Y\) Null, und die obigen sieben Bedingungsgleichungen reduciren sich auf folgende vier:
\[\sum Z=0,\quad \sum Zx=0,\quad \sum Zy=0,\quad \sum Zz=0;\]
d. h. der Angriffspunct jeder Kraft ist der Mittelpunct der jedesmal übrigen.

Denn sind ausser \(Z\) die übrigen Kräfte \(Z_1\), \(Z_2\), \(\ldots\) und \((x_1, y_1, z_1)\), \((x_2, y_2, z_2)\), \(\ldots\) ihre Angriffspuncte, so kann man statt der letzten vier Gleichungen auch schreiben:
\[\begin{gathered} Z+\sum Z_1=0,\quad Zx+\sum Z_1x_1=0,\quad Zy+\sum Z_1y_1=0, \\ Zz+\sum Z_1z_1=0. \end{gathered}\]

Hieraus folgt:
\[x=\frac{\sum Z_1x_1}{\sum Z_1},\quad y=\frac{\sum Z_1y_1}{\sum Z_1},\quad z=\frac{\sum Z_1z_1}{\sum Z_1}.\]

Die so bestimmten Werthe von \(x\), \(y\), \(z\) sind aber die Coordinaten des Mittelpunctes der Kräfte \(Z_1\), \(Z_2\), \(\ldots\).

\emph{c}) Liegen daher die Angriffspuncte aller parallelen Kräfte, bis auf einen, in einer Ebene, so muss auch der letztere in dieser Ebene enthalten sein, wenn das System unter der Bedingung bleibender \NFolio{MB3}{545}Aehnlichkeit im Gleichgewichte verharren soll. Denn der Mittelpunct eines Systems paralleler Kräfte, deren Angriffspuncte in einer Ebene liegen, ist gleichfalls in dieser Ebene begriffen.

Uebrigens sieht man von selbst, wie die jetzt gemachten Schlüsse mit gehöriger Modification auf den früher behandelten Fall anwendbar sind, wo die Puncte und die auf sie wirkenden Kräfte in einer und derselben Ebene enthalten waren.

\SecKey{5-s6}§. 6. Eine besondere Betrachtung wollen wir noch dem einfachen Falle widmen, wenn das System aus vier Kräften \(P\), \(P_1\), \(P_2\), \(P_3\) besteht, welche auf vier nicht in einer Ebene liegende Puncte \(A\), \(A_1\), \(A_2\), \(A_3\) wirken. Durch einen beliebigen fünften Punct \(O\) lege man vier Ebenen perpendiculär auf die Richtungen von \(P\), \(P_1\), \(P_2\), \(P_3\) und nenne \(D\), \(D_1\), \(D_2\), \(D_3\) die Dnrchschnitte\Sic{129} dieser Ebenen mit den Richtungen von \(P\), \(P_1\), \(P_2\), \(P_3\). Alsdann ist nach \Go{or-5-s5}{§. 5}, \emph{a} die specielle Bedingung des Gleichgewichtes, welche bei der Annahme dauernder Aehnlichkeit des Systems der Angriffspuncte erfüllt werden muss:
\[DA.P+D_1A_1.P_1+D_2A_2.P_2+D_3A_3.P_3=0.\]

Man wähle nun zum Puncte \(O\) denjenigen, in welchem sich drei auf \(P\), \(P_1\), \(P_2\) resp. in \(A\), \(A_1\), \(A_2\) perpendiculär gelegte Ebenen schneiden, so sind \(DA\), \(D_1A_1\), \(D_2A_2\) einzeln Null. Zufolge der Bedingungsgleichung muss daher bei dem also bestimmten \(O\) auch \(D_3A_3\) gleich Null sein, d. h. die durch \(O\) perpendiculär auf \(P_3\) gesetzte Ebene muss \(P_3\) in \(A_3\) treffen, und wir schliessen hieraus:

\emph{Sind vier Puncte im Raume dergestalt beweglich, dass die von ihnen gebildete Figur sich immer ähnlich bleibt, und sollen vier auf sie wirkende Kräfte sich das Gleichgewicht halten, so muss ausser den zum Gleichgewichte nöthigen Erfordernissen, wenn die Puncte fest mit einander verbunden sind, auch noch die Bedingung erfüllt werden, dass die vier Ebenen, welche durch die vier Puncte, jede perpendiculär auf der Richtung der den Punct treibenden Kraft, gelegt werden, sich in einem Puncte (\(O\)) schneiden.}

Zum Gleichgewichte zwischen vier Kräften, deren Angriffspuncte fest mit einander verbunden sind, ist unter anderen erforderlich, dass jede Gerade, welche die Richtungen dreier der vier Kräfte schneidet, auch der Richtung der vierten begegnet (Lehrbuch der Statik, \Go{or-1.1-s99}{§. 99}, \emph{a}). Wenn daher drei Richtungen, welche nicht in einer Ebene enthalten sind, sich in einem Puncte \(K\) schneiden, so muss auch die vierte Richtung den Punct \(K\) treffen. Bei dieser speciellen Lage der Richtungen lässt sich die besondere Bedingung des Gleichgewichtes, \NFolio{MB3}{546}wegen der Aehnlichkeit, auf analoge Weise als wie oben beim Gleichgewichte zwischen drei Kräften ausdrücken. Es müssen nämlich die vier Winkel \(OAK\), \(OA_1K\), \(OA_2K\), \(OA_3K\) rechte Winkel sein, d. h. \emph{Es muss der gemeinschaftliche Durchschnitt der vier Richtungen in der durch die vier Angriffspuncte zu beschreibenden Kugelfläche liegen.}

\ShortRule
\Head{\HeadMark{5-h2474}{II. Vom Gleichgewichte bei sich gleichbleibenden Figuren}II. Vom Gleichgewichte bei sich gleichbleibenden Figuren.}
\SecKey{5-s7}§. 7. Zwei Systeme von Puncten in Ebenen heissen einander gleich, wenn jedem Puncte des einen Systems ein Punct des anderen auf eine solche Weise entspricht, dass je zwei geradlinige Figuren, deren Spitzen sich entsprechende Puncte sind, einerlei Flächeninhalt haben.

Soll hiernach zu dem Systeme von Puncten \(F\), \(G\), \(H\), \(A\), \(A_1\), \(\ldots\) in der einen Ebene ein entsprechendes \(F'\), \(G'\), \(H'\), \(A'\), \(A_1'\), \(\ldots\) in der anderen construirt werden, so nehme man \(F'\) und \(G'\) ganz willkürlich und \(H'\) von \(F'G'\) in solchem Abstande, dass das Dreieck \(F'G'H'\) mit \(FGH\) gleichen Inhalt hat. Der dem \(A\) entsprechende Punct \(A'\) wird hierauf dadurch bestimmt, dass die Dreiecke \(A'F'G'\) und \(A'G'H'\) resp. den Dreiecken \(AFG\) und \(AGH\) dem Inhalte nach gleich werden. Auf dieselbe Weise lässt sich der dem \(A_1\) entsprechen sollende Punct \(A_1'\) finden u. s. w., und es werden alsdann ausser den einander gleich gemachten Dreiecken auch je zwei andere, deren Ecken sich entsprechende Puncte sind, gleichen Inhalt haben, und mithin die beiden Figuren einander gleich sein.

Um dieses zu zeigen, beziehe man in jeder der beiden Ebenen die Puncte derselben auf zwei in ihr beliebig gezogene, sich unter rechten Winkeln schneidende Axen und bezeichne hiernach die Coordinaten von \(A\) mit \(x\), \(y\); die von \(A'\) mit \(t\), \(u\). Die Bedingung dass die Dreiecke \(AFG\) und \(A'F'G'\) gleichen Inhalt haben sollen, führt zu einer Gleichung von der Form
\[\alpha+\beta x+\gamma y+\delta t+\varepsilon u=0,\]
deren Coëfficienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) Functionen der Coordinaten von \(F\), \(G\), \(F'\), \(G'\) sind. Eine ebenso geformte Gleichung mit Coëfficienten, welche Functionen der Coordinaten von \(G\), \(H\), \(G'\), \(H'\) sind, erhält, man aus der Gleichheit der Dreiecke \(AGH\) und \(A'G'H'\). Eliminirt \NFolio{MB3}{547}man aus diesen zwei Gleichungen das einemal \(y\), das anderemal \(x\), so kommen zwei Gleichungen von der Form
\[\EqKey{or-eq-2477-1}\left\{\begin{aligned} x&=at+bu+f, \\ y&=a't+b'u+f', \end{aligned}\right. \tag{1}\]
deren Coëfficienten \(a\), \(b\), \(f\), \(a'\), \(b'\), \(f'\) von den Coordinaten von \(F\), \(G\), \(H\), \(F'\), \(G'\), \(H'\) abhängen, und zwischen welchen wegen der Gleichheit der Dreiecke \(FGH\) und \(F'G'H'\) noch eine gewisse Relation stattfinden muss.

Sind nun \(x_1\), \(y_1\); \(x_2\), \(y_2\); \(t_1\), \(u_1\); \(t_2\), \(u_2\) resp. die Coordinaten der Puncte \(A_1\), \(A_2\) und der ihnen entsprechenden \(A_1'\), \(A_2'\), so hat man auf gleiche Weise
\[\begin{array}{ll} x_1=at_1+bu_1+f, & x_2=at_2+bu_2+f, \\ y_1=a't_1+b'u_1+f', & y_2=a't_2+b'u_2+f'. \end{array}\]
Substituirt man diese Werthe von \(x\), \(y\), \(x_1\), \(y_1\), \(x_2\), \(y_2\) in
\[x(y_1-y_2)+x_1(y_2-y)+x_2(y-y_1),\]
als dem Ausdrucke für den doppelten Inhalt des Dreiecks \(AA_1A_2\), so kommt nach gehöriger Reduction:
\[\begin{gathered} x(y_1-y_2)+x_1(y_2-y)+x_2(y-y_1) \\ =(ab'-a'b)\{t(u_1-u_2)+t_1(u_2-u)+t_2(u-u_1)\}, \end{gathered}\]
d. i.
\[AA_1A_2=(ab'-a'b)A'A_1'A_2'.\]

Indem man daher jedem Puncte \((t, u)\) der einen Ebene nach dem durch die Gleichungen \Go{or-eq-2477-1}{(1)} ausgedrückten Gesetze einen Punct \(\Sic{130}x, y)\) in der anderen entsprechen lässt, werden je zwei einander entsprechende Dreiecke in einem constanten Verhältnisse stehen: und wenn man zwischen den Coëfficienten der Gleichungen \Go{or-eq-2477-1}{(1)} noch die Relation
\[\EqKey{or-eq-2479-2}ab'-a'b=1 \tag{2}\]
festsetzt, so werden je zwei einander entsprechende Figuren einander gleich sein.

Die Puncte \((t, u)\) einer Ebene als gegeben angenommen, wird man demnach irgend ein diesem Systeme von Puncten gleiches System von Puncten \((x, y)\) erhalten, wenn man letztere aus ersteren mittelst der Gleichungen \Go{or-eq-2477-1}{(1)} bestimmt und dabei den Coëfficienten \(a\), \(b\), \(f\), \(a'\), \(b'\), \(f'\) mit Berücksichtigung der Relation \Go{or-eq-2479-2}{(2)} beliebige constante Werthe beilegt; oder mit anderen Worten: nimmt man die Coordinaten der Puncte \((t, u)\) constant an, und die Coëfficienten \(a\), \(b\), \(f\), \(a'\), \(b'\), \(f'\) von einem dieser Puncte zum anderen in einem und demselben Zeitpuncte ebenfalls constant, aber von einem Zeitpuncte zum anderen beliebig veränderlich, nur dass die Function \NFolio{MB3}{548}\(ab'-a'b=1\) bleibt, oder doch einen constanten Werth behält, so sind die durch die Gleichungen \Go{or-eq-2477-1}{(1)} bestimmten Puncte \((x, y)\) auf jede beliebige Weise so beweglich, dass die von ihnen gebildete Figur sich immer gleich bleibt.

\SecKey{5-s8}§. 8. Wir wollen nun auf die solchergestalt in einer Ebene beweglichen Puncte \((x, y)\) Kräfte \((X, Y)\) wirken lassen, deren Richtungen in derselben Ebene begriffen sind, und wollen die Bedingungen des Gleichgewichtes zwischen denselben untersuchen. Diese Bedingungen ergeben sich sofort durch Entwickelung der Gleichung \(\sum(Xdx+Ydy)=0\), wenn man darin für \(dx\) und \(dy\) ihre aus der Differentiation von \Go{or-eq-2477-1}{(1)} folgenden Werthe setzt, bei dieser Differentiation aber \(t\) und \(u\) constant und \(a\), \(\ldots\), \(f'\) dergestalt veränderlich nimmt, dass \(ab'-a'b\) constant bleibt. Dies gibt:
\[\begin{aligned} dx&=df+tda+udb, \\ dy&=df'+tda'+udb', \end{aligned}\]
oder, weil aus \Go{or-eq-2477-1}{(1)} in Verbindung mit \Go{or-eq-2479-2}{(2)}
\[\begin{aligned} t&=b'(x-f)-b(y-f') \\ u&=a(y-f')-a'(x-f) \end{aligned}\]
folgt:
\[\begin{aligned} dx&=df-(x-f)(a'db-b'da)+(y-f')(adb-bda), \\ dy&=df'-(x-f)(a'db'-b'da')+(y-f')(adb'-bda'); \end{aligned}\]
und wenn man noch wegen \Go{or-eq-2479-2}{(2)}:
\[adb'-bda'=a'db-b'da=dp\]
und überdies
\[adb-bda=dq,\quad a'db'-b'da'=dq'\]
setzt:
\[\begin{aligned} dx&=df-(x-f)dp+(y-f')dq, \\ dy&=df'-(x-f)dq'+(y-f')dp, \end{aligned}\]
wo \(df\), \(df'\), \(dp\), \(dq\), \(dq'\) fünf von einander unabhängige Differentiale sind. Hiermit wird:
\[\begin{gathered} \sum(Xdx+Ydy)=(df+fdp-f'dq)\sum X+(df'-f'dp+fdq')\sum Y \\ -dp.\sum(Xx-Yy)+dq.\sum Xy-dq'.\sum Yx, \end{gathered}\]
woraus, wegen der Unabhängigkeit zwischen den Differentialen \(df\), \(df'\) \(dp\), \(dq\), \(dq'\), folgende fünf Bedingungen des Gleichgewichtes fliessen:
\[\begin{gathered} \sum X=0,\quad \sum Y=0,\quad \sum Xy=0,\quad \sum Yx=0, \\ \sum(Xx-Yy)=0. \end{gathered}\]

Wie gehörig, sind hierunter die drei Bedingungen mit begriffen, \NFolio{MB3}{549}wenn die gegenseitigen Entfernungen der Angriffspuncte unveränderlich sind, die Bedingungen nämlich: \(\sum X=0\), \(\sum Y=0\), \(\sum(Xy-Yx)=0\). Ausserdem aber müssen noch die zwei Bedingungen \(\sum Xy=0\), oder \(\sum Yx=0\) und \(\sum(Xx-Yy)=0\) erfüllt werden.

Ferner sieht man schon im Voraus, dass die fünf erhaltenen Gleichungen unabhängig von der Lage der Coordinaten-Axen sein müssen. Dies bestätigt sich auch leicht durch Rechnung. Denn gehen \(x\), \(y\), \(X\), \(Y\) für ein anderes Axensystem über in \(x'\), \(y'\), \(X'\), \(Y'\), und macht die Axe der \(x'\) mit der Axe der \(x\) einen Winkel \(\alpha\), so hat man, bei unverändert bleibendem Anfangspuncte:
\[\begin{array}{ll} x'=x\cos\alpha+y\sin\alpha, & X'=X\cos\alpha+Y\sin\alpha, \\ y'=-x\sin\alpha+y\cos\alpha, & Y'=-X\sin\alpha+Y\cos\alpha; \end{array}\]
woraus folgt:
\[\begin{aligned} &\sum X'y'=-\sin\alpha.\cos\alpha.\sum(Xx-Yy)+\cos\alpha^2.\sum Xy-\sin\alpha^2.\sum Yx, \\ &\sum Y'x'=-\sin\alpha.\cos\alpha.\sum(Xx-Yy)-\sin\alpha^2.\sum Xy+\cos\alpha^2.\sum Yx, \\ &\sum(X'x'-Y'y')=\cos 2\alpha.\sum(Xx-Yy)+\sin 2\alpha.(\sum Xy+\sum Yx). \end{aligned}\]
Vermöge der drei letzten unter den fünf Bedingungsgleichungen sind daher auch
\[\sum X'y'=0,\quad \sum Y'x'=0,\quad \sum(X'x'-Y'y')=0.\]
Dass endlich auch \(\sum X'=0\) und \(\sum Y'=0\) und dass die Veränderung des Anfangspunctes der Coordinaten an der Form der Bedingungsgleichungen nichts ändert, bedarf keiner Erörterung.

\SecKey{5-s9}§. 9. Das einfachste Beispiel, auf welches wir die jetzt vorgetragene Theorie anwenden können, ist ein System von drei Puncten, da bei nur zwei Puncten von Gleichheit der Figuren in der hier festgesetzten Bedeutung des Wortes noch nicht die Rede sein kann.

Bei drei Puncten werden die fünf Bedingungen des Gleichgewichtes:
\[\begin{gathered} X+X_1+X_2=0,\quad Y+Y_1+Y_2=0, \\ Xy+X_1y_1+X_2y_2=0,\quad Yx+Y_1x_1+Y_2x_2=0, \\ Xx-Yy+X_1x_1-Y_1y_1+X_2x_2-Y_2y_2=0. \end{gathered}\]

Aus diesen Gleichungen mittelst der zwei ersten \(X_2\) und \(Y_2\) eliminirt, erhält man:
\[\begin{gathered} X(y-y_2)+X_1(y_1-y_2)=0,\quad Y(x-x_2)+Y_1(x_1-x_2)=0, \\ X(x-x_2)-Y(y-y_2)+X_1(x_1-x_2)-Y_1(y_1-y_2)=0; \end{gathered}\]
und wenn man hieraus noch \(X_1\) und \(Y_1\) wegschafft:
\[X(x_1-x_2)+Y(y_1-y_2)=0,\]
eine Gleichung, welche zu erkennen gibt, dass die Richtung der am Puncte \((x, y)\) angebrachten Kraft \((X, Y)\) auf der Geraden, welche \NFolio{MB3}{550}die beiden anderen Puncte \((x_1, y_1)\) und \((x_2, y_2)\) verbindet, perpendiculär sein muss. Da nun dasselbe auf analoge Weise auch für jede der beiden anderen Kräfte gelten muss, so schliessen wir Folgendes:

\emph{Sind drei Puncte in einer Ebene dergestalt beweglich, dass der Inhalt des von ihnen gebildeten Dreiecks immer derselbe bleibt, und sollen drei auf sie in der Ebene wirkende Kräfte sich das Gleichgewicht halten, so muss ausser den Bedingungen, welche nöthig sind, wenn die gegenseitige Lage der Puncte unveränderlich ist, auch noch die erfüllt werden, dass jede Kraft die ihrem Angriffspuncte gegenüberliegende Seite des Dreiecks rechtwinklig schneidet.}

\SecKey{5-s10}§. 10. \Sp{Zusätze}. \emph{a}) Da drei sich das Gleichgewicht haltende Kräfte sich in einem Puncte schneiden, so folgt hieraus der bekannte Satz, dass die drei von den Ecken auf die gegenüberliegenden Seiten eines Dreiecks gefällten Perpendikel sich in einem Puncte treffen.

\emph{b}) Die Nothwendigkeit der Bedingung, dass jede Kraft auf der ihrem Angriffspuncte gegenüberliegenden Seite des Dreiecks normal ist, lässt sich auch folgendergestalt ohne alle Rechnung darthun. Nennen wir \(A\), \(B\), \(C\) die drei Puncte und \(P\), \(Q\), \(R\) die an ihnen sich das Gleichgewicht haltenden Kräfte. Man lasse zwei der Puncte, etwa \(B\) und \(C\), unbeweglich werden. Hierdurch wird das vorausgesetzte Gleichgewicht nicht gestört, die Kräfte \(Q\) und \(R\) verlieren ihre Wirkung, und die Kraft \(P\) muss so beschaffen sein, dass sie ihren allein noch beweglichen Angriffspunct \(A\) nicht in Bewegung setzen kann. Da aber das Dreieck \(ABC\) sich immer gleich bleiben soll, und \(B\) und \(C\) jetzt fest sind, so ist \(A\) in einer Parallele mit \(BC\) beweglich. Mithin muss die Richtung von \(P\) auf dieser Parallele, folglich auch auf \(BC\) selbst, perpendiculär sein.

\emph{c}) Sind die Richtungen von \(P\), \(Q\), \(R\) resp. auf \(BC\), \(CA\), \(AB\) perpendiculär, so ergänzen die Winkel \(Q^{\wedge}R\), \(R^{\wedge}P\), \(P^{\wedge}Q\) die Dreieckswinkel \(A\), \(B\), \(C\) zu \(180^{\circ}\). Da nun beim Gleichgewichte die Kräfte \(P\), \(Q\), \(R\) sich wie die Sinus von \(Q^{\wedge}R\), \(R^{\wedge}P\), \(P^{\wedge}Q\) verhalten, und da die Sinus von \(A\), \(B\), \(C\) den Dreieckseiten \(BC\), \(CA\), \(AB\) proportional sind, so ersieht man, dass im vorliegenden Falle die Kräfte den ihren Angriffspuncten gegenüberliegenden Seiten proportional sind.

\emph{d}) Die im obigen Satze angegebenen Bedingungen des Gleichgewichtes sind nicht allein nothwendig, sondern auch hinreichend. Denn die Bedingungen, unter welchen die Kräfte bei Unveränderlichkeit der gegenseitigen Lage der drei Puncte im Gleichgewichte \NFolio{MB3}{551}sind, werden durch drei Gleichungen ausgedrückt; und die Bedingung, dass zwei der Kräfte, mithin auch die dritte, auf den ihren Anfangspuncten gegenüberliegenden Seiten perpendiculär sind, führt zu zwei Gleichungen. Man hat daher in Allem fünf Gleichungen, wie erforderlich.

\SecKey{5-s11}§. 11. Sind bei einem Systeme von \(n\) Puncten die Oerter derselben durch ihre Coordinaten gegeben, so können von den \(2n\) Bestimmungsstücken \(X\), \(Y\), \(X_1\), \(Y_1\), \(\ldots\) der auf die \(n\) Puncte wirkenden \(n\) Kräfte noch irgend \(2n-5\) nach Belieben bestimmt werden. Die fünf übrigen ergeben sich mit Hülfe der fünf Bedingungsgleichungen. Es können daher auch von den \(n\) Kräften \((X, Y)\), \((X_1, Y_1)\), \(\ldots\) \(n-3\) ihrer Stärke und Richtung nach ganz willkürlich und von der \((n-2)^{\text{ten}}\) die Stärke oder die Richtung gegeben sein, und es werden sich daraus die \(n^{\text{te}}\) und \((n-1)^{\text{te}}\) Kraft und von der \((n-2)^{\text{ten}}\) die noch unbekannte Richtung oder Stärke bestimmen lassen.

So lassen sich z. B. bei einem Systeme von vier Puncten \(A\), \(B\), \(C\), \(D\), an welchem die Kräfte \(P\), \(Q\), \(R\), \(S\) mit einander im Gleichgewichte sein sollen, die Kraft \(P\) ganz und von \(Q\) etwa die Richtung nach Willkür annehmen und daraus die Stärke von \(Q\) und die Kräfte \(R\) und \(S\) finden. Dies kann durch wiederholte Anwendung des Satzes in \Go{or-5-s10}{§. 10} folgendergestalt geschehen.

Man bringe an \(A\), \(B\), \(C\) drei Kräfte \(P'\), \(Q'\), \(R'\) an, welche für sich mit einander im Gleichgewichte sind, also drei Kräfte, deren Richtungen resp. auf \(BC\), \(CA\), \(AB\) rechtwinklig und deren Intensitäten diesen Linien proportional sind. Ebenso bringe man an \(A\), \(B\), \(D\) die für sich im Gleichgewichte stehenden Kräfte \(P''\), \(Q''\), \(S''\), und an \(B\), \(C\), \(D\) die für sich das Gleichgewicht sich haltenden Kräfte \(Q'''\), \(R'''\), \(S'''\) an. Es werden daher auch alle diese Kräfte zusammen an \(A\), \(B\), \(C\), \(D\) im Gleichgewichte sein. Bei jeder dieser drei Ternionen von Kräften kann aber die Intensität einer Kraft nach Willkür bestimmt werden. Man bestimme demnach, was immer möglich ist, die Intensitäten von \(P'\) und \(P''\) so, dass ihre Resultante die Intensität und Richtung einer gegebenen Kraft \(P\) erhält. Hiermit sind auch die Intensitäten von \(Q'\), \(R'\), \(Q''\), \(S''\) bestimmt, also auch die Resultante von \(Q'\) und \(Q''\), welche \(Q_1\) heissen mag. Man gebe endlich, was gleichfalls immer möglich ist, der Kraft \(Q'''\) eine solche Intensität, dass sie, mit \(Q_1\) verbunden, eine Kraft \(Q\) von gegebener Richtung erzeugt. Hiermit erhalten auch die Intensitäten von \(R'''\) und \(S'''\) bestimmte Werthe; und wenn man jetzt noch \(R'\), \(R'''\) zu einer Kraft \(R\), und \(S''\), \(S'''\) zu einer Kraft \(S\) vereinigt, so ist die Aufgabe gelöst.

\SecKey{5-s12}\NFolio{MB3}{552}§. 12. Man sieht leicht, wie dasselbe Verfahren auch auf ein System von fünf und mehreren Puncten angewendet werden kann, und es würde überflüssig sein, hierbei länger zu verweilen. Dagegen wird man zu einigen bemerkenswerthen Resultaten geführt, wenn man die Aufgabe für vier und mehrere Puncte auf ähnliche Art, wie oben bei drei Puncten geschah, analytisch behandelt.

In dieser Absicht wollen wir zunächst bei einem System von vier Puncten die fünf Bedingungsgleichungen zwischen \(x\), \(y\), \(\ldots\), \(x_3\), \(y_3\) und \(X\), \(Y\), \(\ldots\), \(X_3\), \(Y_3\) aufstellen und die aus ihnen durch Elimination von \(X\), \(Y\), \(X_1\), \(Y_1\) sich ergebende Gleichung suchen. Um die Rechnung möglichst zu vereinfachen, wollen wir zum Anfangspuncte der Coordinaten den Punct \((x, y)\) nehmen und die Axe der \(x\) durch den Punct \((x_1, y_1)\) legen, also \(x\), \(y\) und \(y_1\) gleich Null setzen. Dies ist gestattet, weil nach \Go{or-5-s8}{§. 8} die fünf Gleichungen unabhängig von der Lage der Coordinatenaxen sind. Die fünf Gleichungen werden damit:
\[\begin{gathered} X+X_1+X_2+X_3=0,\quad Y+Y_1+Y_2+Y_3=0, \\ X_2y_2+X_3y_3=0,\quad Y_1x_1+Y_2x_2+Y_3x_3=0, \\ X_1x_1+X_2x_2-Y_2y_2+X_3x_3-Y_3y_3=0. \end{gathered}\]
Hiervon ist aber bereits die dritte Gleichung: \(X_2y_2+X_3y_3=0\) als durch Elimination von \(X\), \(Y\), \(X_1\), \(Y_1\) hervorgegangen anzusehen und wir sind damit weiterer Rechnung überhoben. Bezeichnen wir die Puncte \((x, y)\), \((x_1, y_1)\), \(\ldots\) und die Kräfte \((X, Y)\), \((X_1, Y_1)\), \(\ldots\) kurz durch \(A\), \(B\), \(C\), \(D\) und \(P\), \(Q\), \(R\), \(S\), so drückt diese Gleichung aus, dass, wenn man von den zwei auf \(C\) und \(D\) wirkenden Kräften \(R\) und \(S\) jede in zwei zerlegt, von denen die eine mit \(AB\) parallel, die andere auf \(AB\) perpendiculär ist, und man die zwei mit \(AB\) parallelen Kräfte in die Abstände ihrer Angriffspuncte \(C\) und \(D\) von \(AB\) multiplicirt, die Summe dieser Producte Null ist.

Es hat keine Schwierigkeit, sich von der Wahrheit dieses Satzes unmittelbar zu überzeugen. Man lasse nämlich ähnlicherweise, wie vorhin bei einem Systeme von drei Puncten, die zwei Puncte \(A\) und \(B\) unbeweglich werden. Wegen der Unveränderlichkeit des Inhaltes der Dreiecke \(ABC\) und \(ABD\) bleiben alsdann \(C\) und \(D\) nur noch in Parallelen mit \(AB\) beweglich. Nach der Zerlegung der jetzt allein zu berücksichtigenden Kräfte \(R\) und \(S\) nach Richtungen, die auf \(AB\) perpendiculär und mit \(AB\) parallel sind, können daher die auf \(AB\) perpendiculären Kräfte von beliebiger Grösse sein. Zwischen den mit \(AB\) parallelen Kräften aber, welche resp. \(R'\) und \(S'\) heissen, muss eine Relation stattfinden, welche dadurch bestimmt wird, dass das Dreieck \(ABC\Sic{131}\) seinen Inhalt nicht ändert, wobei auch das Dreieck \NFolio{MB3}{553}\(BCD\), wegen der Beständigkeit des Inhalts von \(ABC\), \(ABD\) seinem Inhalte nach unverändert bleiben wird. Es ist aber der Inhalt des Dreiecks \(ACD\):
\[ACD=\frac{1}{2}(x_2y_3-x_3y_2).\]
Soll nun derselbe constant bleiben, während \(C\) und \(D\) sich in Parallelen mit \(AB\), d. i. mit der Axe der \(x\) bewegen, während also \(y_2\) und \(y_3\) constant bleiben und \(x_2\) und \(x_3\) sich etwa um \(c\) und \(d\) ändern, so muss \(cy_3-dy_2=0\) sein; die mit \(AB\) parallelen Wege \(c\) und \(d\) der Puncte \(C\) und \(D\) müssen sich daher wie die Entfernungen \(y_2\) und \(y_3\) derselben von \(AB\) verhalten. Nach dem Princip der virtuellen Geschwindigkeiten müssen aber die Wege \(c\) und \(d\), welche \(C\) und \(D\) vermöge ihrer Verbindung gleichzeitig beschreiben können, multiplicirt in die nach diesen Wegen wirkenden Kräfte \(X_2\) und \(X_3\), eine Summe gleich Null geben; es muss folglich \(X_2c+X_3d=0\) sein; wie zu erweisen war.

\SecKey{5-s13}§. 13. Verfährt man auf ähnliche Weise bei einem Systeme von fünf Puncten \(A\), \(B\), \(C\), \(D\), \(E\), nimmt den ersten derselben, \(A\) oder \((x, y)\), zum Anfangspuncte der Coordinaten und legt die Axe der \(x\) durch den zweiten, \(B\) oder \((x_1, y_1)\), so ist es die Gleichung:
\[X_2y_2+X_3y_3+X_4y_4=0,\]
welche aus der Elimination von \(X\), \(Y\), \(X_1\), \(Y_1\) hervorgegangen zu betrachten ist. Sie zeigt an, dass, wenn man die auf \(C\), \(D\), \(E\) wirkenden Kräfte \(Q\), \(R\), \(S\)\Sic{132} auf \(AB\) projicirt, und diese Projectionen resp. in die Abstände der Puncte \(C\), \(D\), \(E\) von \(AB\) multiplicirt, die Summe dieser Producte Null sein muss.

Um sich auch hiervon den Grund unmittelbar aus dem Princip der virtuellen Geschwindigkeiten deutlich zu machen, nehme man wiederum \(A\) und \(B\) unbeweglich an. Da die Figur \(ABCDE\), und folglich auch jedes der beiden Vierecke \(ABCD\) und \(ABDE\), sich immer gleich bleiben sollen, so sind nach dem Vorigen die Puncte \(CDE\) nur in Parallelen mit \(AB\) beweglich, und wenn \(c\), \(d\), \(e\) die gleichzeitig von ihnen beschriebenen Wege bedeuten, so verhalten sich \(c:d=y_2:y_3\) und \(d:e=y_3:y_4\); d. h. die von \(C\), \(D\), \(E\) parallel mit \(AB\) beschriebenen Wege sind den Abständen dieser Puncte von \(AB\) proportional, und es muss folglich, da die auf \(C\), \(D\), \(E\) wirkenden Kräfte, nach den Richtungen dieser Wege geschätzt, gleich \(X_2\), \(X_3\), \(X_4\) sind, beim Gleichgewichte \(X_2y_2+X_3y_3+X_4y_4=0\) sein.

\emph{Ueberhaupt also} --- denn dieselben Schlüsse lassen sich auch auf jedes System von mehreren Puncten ausdehnen --- \emph{müssen bei} \NFolio{MB3}{554}\emph{einem Systeme von \(n\) Puncten, die Abstände von \(n-2\) derselben von der Geraden, welche die zwei übrigen Puncte verbindet, multiplicirt mit den resp. auf die Puncte wirkenden und parallel mit jener Geraden geschätzten Kräften, eine Summe gleich Null geben.} Der Grund hiervon aber kann unmittelbar in der Anwendung des Princips der virtuellen Geschwindigkeiten auf den Satz nachgewiesen werden, dass bei einem Systeme von Puncten in einer Ebene, welches sich immer gleich bleiben soll, sobald zwei der Puncte unbeweglich gesetzt werden, die übrigen in Parallelen mit der jene zwei Puncte verbindenden Geraden beweglich bleiben, und dass die gleichzeitig von ihnen beschriebenen Wege sich wie ihre Entfernungen von der Geraden verhalten.

\SecKey{5-s14}§. 14. Werden in der Ebene ausser dem Systeme der rechtwinkligen Coordinaten \(x\) und \(y\) noch zwei dergleichen beliebig angenommen, und sind in Bezug auf sie \(x'\), \(y'\) und \(x''\), \(y''\) die Coordinaten des Punctes \((x, y)\), sowie \((X', Y')\) und \((X'', Y'')\) die Ausdrücke der auf diese neuen Systeme bezogenen Kraft \((X, Y)\); sind endlich \(\alpha\) und \(\alpha'\) die Winkel der Axen der \(x'\) und \(x''\) mit der Axe der \(x\), so hat man nach \Go{or-5-s8}{§. 8}:
\[\begin{aligned} \sum X'y'&=-\sin\alpha.\cos\alpha.\sum(Xx-Yy)+\cos\alpha^2.\sum Xy-\sin\alpha^2.\sum Yx, \\ \sum X''y''&=-\sin\alpha'.\cos\alpha'.\sum(Xx-Yy)+\cos\alpha'^2.\sum Xy-\sin\alpha'^2.\sum Yx. \end{aligned}\]

Es folgt hieraus, wenn man \(\sum Xy=0\), \(\sum X'y'=0\) und \(\sum X''y''=0\) setzt:
\[\begin{aligned} 0&=\sin\alpha.\cos\alpha.\sum(Xx-Yy)+\sin\alpha^2.\sum Yx, \\ 0&=\sin\alpha'.\cos\alpha'.\sum(Xx-Yy)+\sin\alpha'^2.\sum Yx, \end{aligned}\]
und hieraus:
\[\begin{aligned} 0&=\sin\alpha.\sin\alpha'.\sin(\alpha'-\alpha).\sum Yx, \\ 0&=\sin\alpha.\sin\alpha'.\sin(\alpha'-\alpha).\sum(Xx-Yy); \end{aligned}\]
folglich \(\sum Yx=0\) und \(\sum(Xx-Yy)=0\), wofern weder \(\alpha\), noch \(\alpha'\), noch \(\alpha'-\alpha\), einem Vielfachen von \(180^{\circ}\) gleich ist, d. h. wofern von den drei Axen der \(x\), der \(x'\) und der \(x''\) keine zwei mit einander parallel sind. Statt der obigen fünf Bedingungen des Gleichgewichtes kann man daher auch folgende fünf setzen:
\[\sum X=0,\quad \sum Y=0,\quad \sum Xy=0,\quad \sum X'y'=0,\quad \sum X''y''=0;\]
d. h. \emph{Bei einem in einer Ebene enthaltenen Systeme von Kräften, welche auf Puncte der Ebene wirken, die dergestalt beweglich sind, dass die von ihnen gebildete Figur sich immer gleich bleibt, ist es zum Gleichgewichte nothwendig und hinreichend: erstens, dass die Kräfte, wenn sie parallel mit ihren Richtungen an einen und denselben Punct getragen \NFolio{MB3}{555}werden, sich das Gleichgewicht halten, und dass zweitens für jede von drei in der Ebene liegenden Axen, von denen keine zwei mit einander parallel sind, die Summe der Entfernungen der Puncte von der Axe, jede Entfernung vorher mit der auf den Punct wirkenden und nach der Richtung der Axe geschätzten Kraft multiplicirt, Null ist.}

\Sp{Zusätze}. \emph{a}) Sind diese Bedingungen erfüllt, so gilt die Relation, welche für jede der drei Axen stattfindet, auch für jede vierte.

\emph{b}) Die Nothwendigkeit dieser Relation für jede Axe der Ebene lässt sich auf ähnliche Art wie im Obigen unmittelbar dadurch beweisen, dass man die Axe als mit zu dem Systeme der Puncte gehörig betrachtet und unbeweglich annimmt, als wodurch die Puncte nur parallel mit dieser Axe beweglich bleiben, und ihre gleichzeitigen Geschwindigkeiten sich wie ihre Entfernungen von der Axe verhalten.

\emph{c}) Hat das System in der That eine unbewegliche Axe, oder, was dasselbe ist, zwei unbewegliche Puncte, so ist es zum Gleichgewichte schon hinreichend, wenn hinsichtlich dieser Axe allein die vorhin gedachte Relation besteht.

\SecKey{5-s15}§. 15. Ein System von vier oder mehreren Puncten \Sp{im Raume} bleibt sich gleich, wenn jede von je vier Puncten gebildete Pyramide ihren Inhalt nicht ändert. Es entsteht daher noch die Frage nach den Bedingungen des Gleichgewichtes zwischen Kräften, welche auf dergestalt im Raume bewegliche Puncte wirken, dass jede von je vier Puncten gebildete Pyramide von gleichem Inhalte bleibt. Die deshalb anzustellende Rechnung ist der für den eben betrachteten Fall, wo das System in einer Ebene enthalten war, ganz ähnlich, daher wir dieselbe nur kurz andeuten wollen.

Ist das System der Puncte \((x, y, z)\) dem System der Puncte \((t, u, v)\) gleich, so finden zwischen den Coordinaten jedes Punctes des einen Systems und den Coordinaten des entsprechenden Punctes im anderen System Gleichungen von der Form statt:
\[\begin{aligned} x&=at+bu+cv+f, \\ y&=a't+b'u+c'v+f', \\ z&=a''t+b''u+c''v+f''. \end{aligned}\]
Zwischen den von einem Puncte zum anderen constanten Zahlen \(a\), \(b\), \(\ldots\), \(c''\) aber besteht die Relation:
\[\EqKey{or-eq-2507-1}a(b'c''-b''c')+b(c'a''-c''a')+c(a'b''-a''b')=1. \tag{1}\]
Wir nehmen nun an, dass die Puncte \((t, u, v)\) ungeändert bleiben, die Puncte \((x, y, z)\) aber ihre Lage um ein unendlich Geringes so \NFolio{MB3}{556}ändern, dass die von ihnen gebildete Figur der Figur der Puncte \((t, u, v)\), und folglich auch sich selbst, gleich bleibt. Die dadurch entstehenden Aenderungen von \(x\), \(y\), \(z\) ergeben sich durch Differentiation der obigen Werthe dieser Coordinaten, indem man dabei blos \(t\), \(u\), \(v\) constant annimmt und zwischen den Differentialen von \(a\), \(b\), \(\ldots\), \(c''\), die aus der Differentiation von \Go{or-eq-2507-1}{(1)} entspringende Gleichung bestehen lässt. Substituirt man in diesen Werthen von \(dx\), \(dy\), \(dz\) für \(t\), \(u\), \(v\) ihre durch \(x\), \(y\), \(z\) ausgedrückten Werthe, so kommt:
\[\begin{aligned} dx&=df+(x-f)d\alpha+(y-f')d\beta+(z-f'')d\gamma, \\ dy&=df'+(x-f)d\alpha'+(y-f')d\beta'+(z-f'')d\gamma', \\ dz&=df''+(x-f)d\alpha''+(y-f')d\beta''+(z-f'')d\gamma'', \end{aligned}\]
wo \(d\alpha\), \(d\beta\), \(\ldots\), \(d\gamma''\) Functionen von \(a\), \(b\), \(\ldots\), \(c''\) und deren Differentialen sind, die ausserdem, dass zwischen \(d\alpha\), \(d\beta'\) und \(d\gamma''\) wegen \Go{or-eq-2507-1}{(1)} die Relation
\[\EqKey{or-eq-2507-2}d\alpha+d\beta'+d\gamma''=0 \tag{2}\]
besteht, von einander ganz unabhängig sind.

Sei nun \((X, Y, Z)\) die auf den Punct \((x, y, z)\) wirkende Kraft. Man entwickele \(\sum(Xdx+Ydy+Zdz)\), indem man für \(dx\), \(dy\), \(dz\) ihre vorhin angegebenen Werthe setzt. Da dieses Aggregat bei jeder möglichen Verrückung der Puncte \((x, y, z)\) Null sein muss, so ergeben sich mit Berücksichtigung von \Go{or-eq-2507-2}{(2)} und wegen der übrigens von einander unabhängigen Differentiale \(d\alpha\), \(d\beta\), \(\ldots\) \(d\gamma''\), folgende elf Gleichungen als Bedingungen des Gleichgewichtes:
\[\begin{gathered} \begin{array}{lll} \sum X=0, & \sum Y=0, & \sum Z=0, \\[9pt] \sum Yz=0, & \sum Zx=0, & \sum Xy=0, \\[9pt] \sum Zy=0, & \sum Xz=0, & \sum Yx=0, \end{array} \\ \sum Xx=\sum Yy=\sum Zz. \end{gathered}\]
Ganz wie bei einem Systeme von Puncten in einer Ebene, und wie auch schon aus der Natur der Sache folgt, lässt sich auch hier zeigen, dass diese Gleichungen von der Lage des Coordinatensystems unabhängig sind. Legt man die Ebene der \(x\), \(y\) durch die Puncte \((x, y, z)\), \((x_1, y_1, z_1)\), \((x_2, y_2, z_2)\), so werden \(z\), \(z_1\), \(z_2\) gleich Null, und die Gleichungen \(\sum Xz=0\) und \(\sum Yz=0\) reduciren sich auf
\[\EqKey{or-eq-2508-3}X_3z_3+X_4z_4+\ldots=0\text{ und }Y_3z_3+Y_4z_4+\ldots=0. \tag{3}\]
Sie sind als das Resultat der Elimination der neun Kräfte \(X\), \(Y\), \(Z\), \(X_1\), \(Y_1\), \(Z_1\), \(X_2\), \(Y_2\), \(Z_2\) aus den elf Gleichungen zu betrachten.

\SecKey{5-s16}§. 16. Besteht das System nur aus vier Puncten, so ist zufolge letzterer zwei Gleichungen \(X_3=0\) und \(Y_3=0\), d. h. die Kraft am Puncte \((x_3, y_3, z_3)\) muss auf der Ebene der \(x\), \(y\), also auf der \NFolio{MB3}{557}durch die drei übrigen Puncte zu legenden Ebene, perpendiculär sein. Heissen daher \(A\), \(B\), \(C\), \(D\) die vier Puncte und \(P\), \(Q\), \(R\), \(S\) die auf sie wirkenden Kräfte, so muss \(R\Sic{133}\) auf der Ebene \(ABC\), und aus gleichem Grunde \(P\) auf \(BCD\), \(Q\) auf \(CDA\), \(R\) auf \(DAB\) perpendiculär sein. Jede dieser vier Bedingungen gibt zwei Gleichungen, mit denen die drei davon unabhängigen Gleichungen \(\sum X=0\), \(\sum Y=0\), \(\sum Z=0\) zusammen elf machen, wie erforderlich.

\emph{Zum Gleichgewichte zwischen vier Kräften, deren Angriffspuncte eine sich ihrem Inhalte nach immer gleich bleibende Pyramide bilden, ist es daher nothwendig und hinreichend, dass die Richtung jeder Kraft auf der dem Angriffspuncte der letzteren gegenüberliegenden Seitenfläche der Pyramide senkrecht ist, und dass alle vier Kräfte, wenn sie parallel mit ihren Richtungen an einen Punct getragen werden, sich das Gleichgewicht halten.}

Die Nothwendigkeit der ersten dieser drei\Sic{134} Bedingungen erhellt ebenso, wie im Obigen beim Dreieck, auch dadurch, dass man drei oder\Sic{135} vier Puncte unbeweglich werden lässt. Denn alsdann ist der vierte Punct nur in einer Ebene beweglich, welche mit der durch die drei ersteren Puncte zu führenden Ebene parallel liegt; folglich u. s. w.

\Sp{Zusatz}. Unter den elf Bedingungsgleichungen sind offenbar auch die bekannten sechs: \(\sum X=0\), \(\ldots\), \(\sum(Yz-Zy)=0\), \(\ldots\) mit enthalten, welche allein erfüllt sein müssen, wenn die gegenseitige Lage der Angriffspuncte unveränderlich ist. Da nun in diesem Falle zum Gleichgewichte zwischen vier Kräften erfordert wird, dass jede Gerade, welche die Richtungen dreier Kräfte schneidet, auch der Richtung der vierten begegnet, so erlangen wir damit folgenden geometrischen Satz:

\emph{Werden von den Ecken einer dreiseitigen Pyramide Perpendikel auf die gegenüberliegenden Seiten gefällt, so schneidet jede Gerade, welche drei dieser Perpendikel trifft, auch das vierte. Wie bekannt nämlich, schneidet von diesen vier Perpendikeln im Allgemeinen keines das andere.}

\SecKey{5-s17}§. 17. Bei einem Systeme von fünf Puncten reduciren sich die Gleichungen \Go{or-eq-2508-3}{(3)} auf:
\[X_3z_3+X_4z_4=0,\quad Y_3z_3+Y_4z_4=0,\]
folglich
\[X_3:X_4=Y_3:Y_4=-z_4:z_3.\]

Sind demnach \(A\), \(B\), \(C\), \(D\), \(E\) die fünf Puncte, \(P\), \(Q\), \(R\), \(S\), \(T\) die auf sie resp. wirkenden Kräfte, und \(S'\) \(T'\) die parallel mit der \NFolio{MB3}{558}Ebene \(ABC\) geschätzten Kräfte \(S\), \(T\), so müssen \(S'\), \(T'\) mit einander parallel, und es muss \(S'z_3+T'z_4=0\) sein, wo \(z_3\), \(z_4\) die Abstände der Puncte \(D\), \(E\) von der Ebene \(ABC\) sind.

Wir wollen den Grund hiervon durch ähnliche geometrische Betrachtungen, wie bei Puncten in einer Ebene, uns deutlich zu machen suchen. Seien \(A\), \(B\), \(C\), \(D\), \(E\) fünf Puncte im Raume, \(A\), \(B\), \(C\) unbeweglich, \(D\), \(E\) aber dergestalt beweglich, dass das System der fünf Puncte sich immer gleich bleibt, und daher jede der aus ihnen zu bildenden Pyramiden ihren Inhalt unverändert behält. Sind nun \(D'\), \(E'\) zwei andere Oerter, welche die Puncte \(D\), \(E\) zufolge ihrer Beweglichkeit einnehmen können, so ersieht man zuerst, dass wegen der Unveränderlichkeit des Inhalts der Pyramiden \(ABCD\), \(ABCE\) die Geraden \(DD'\), \(EE'\) der Ebene \(ABC\) parallel sein müssen. Man denke sich ferner die Geraden \(DE\), \(D'E'\) gezogen, welche die Ebene \(ABC\) in \(K\), \(K'\) schneiden, so sind \(K\) und \(K'\) in den zwei einander gleichen Systemen \(A\), \(B\), \(C\), \(D\), \(E\) und \(A\), \(B\), \(C\), \(D'\), \(E'\) einander entsprechende Puncte, und es ist folglich die Pyramide \(ABKD=ABK'D'=ABK'D\), folglich das Dreieck \(ABK=ABK'\), und aus ähnlichem Grunde \(BCK=BCK'\); welches nicht anders möglich ist, als wenn \(K'\) mit \(K\) zusammenfällt. Die Geraden \(DE\) und \(D'E'\) treffen mithin die Ebene \(ABC\) in einem und demselben Puncte; woraus wir weiter schliessen, dass die Puncte \(K\), \(D\), \(E\), \(D'\), \(E'\) in einer Ebene liegen, dass folglich die Wege \(DD'\) und \(EE'\), welche \(D\) und \(E\) gleichzeitig beschreiben können, nicht nur mit der Ebene \(ABC\), sondern auch mit einander parallel sind und sich wie \(KD\) und \(KE\), also auch wie ihre Abstände \(z_3\) und \(z_4\) von der Ebene \(ABC\) verhalten.

Hiernach kann, wenn von den zwei Wegen \(DD'\) und \(EE'\) der eine gegeben ist, der andere sogleich gefunden werden. Setzt man nämlich die Projectionen von \(DD'\) auf die Axen der \(x\) und \(y\) resp. gleich \(mz_3\) und \(nz_3\), wo \(m\) und \(n\) zwei beliebige Zahlen sind, so sind die Projectionen von \(EE'\) auf dieselben Axen gleich \(mz_4\) und \(nz_4\). Die Projectionen auf die Axe der \(z\) aber sind beiderseits gleich Null.

Wirken nun auf \(D\) und \(E\) die Kräfte \((X_3, Y_3, Z_3)\) und \((X_4, Y_4, Z_4)\), so hat man nach dem Princip der virtuellen Geschwindigkeiten für das Gleichgewicht:
\[X_3.mz_3+Y_3.nz_3+X_4.mz_4+Y_4.nz_4=0,\]
folglich, wegen der gegenseitigen Unabhängigkeit der Zahlen \(m\) und \(n\),
\[X_3z_3+X_4z_4=0,\quad Y_3z_3+Y_4z_4=0,\]
wie vorhin.

\SecKey{5-s18}\NFolio{MB3}{559}§. 18. Kommt zu \(D\) und \(E\) noch ein dritter, nach dem Gesetze der Gleichheit beweglicher Punct \(F\) hinzu, so dass jetzt das System der sechs Puncte \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), in welchem \(A\), \(B\), \(C\) unbeweglich sind, sich immer gleich bleibt, so müssen, weil dann auch jedes der beiden Systeme \(ABCDE\) und \(ABCEF\) besonders sich gleich bleiben muss, die Wege von \(D\) und \(E\), wie vorhin, mit der Ebene \(ABC\) und mit einander parallel sein und sich wie ihre Abstände von dieser Ebene verhalten, und dasselbe muss von den Wegen von \(E\) und \(F\) gelten. Die gleichzeitig von sämmtlichen drei Puncten \(D\), \(E\), \(F\) beschriebenen Wege müssen daher mit einander und mit der Ebene \(ABC\) parallel und ihren Abständen von dieser Ebene proportional sein. Diese Bedingungen sind aber nicht allein nothwendig, sondern auch hinreichend, weil durch sie mit dem willkürlich angenommenen Wege eines der drei Puncte, \(D\), (nur muss er parallel mit \(ABC\) sein) die Wege der beiden übrigen Puncte vollkommen bestimmt werden, und weil, wenn zwei Systeme von vier Puncten \(A\), \(B\), \(C\), \(D\) und \(A\), \(B\), \(C\), \(D'\) einander gleich sind, zu jedem fünften Puncte in dem einen Systeme ein entsprechender im anderen unzweideutig gefunden werden kann.

\SecKey{5-s19}§. 19. Man sieht von selbst, wie diese Betrachtungen auf Systeme von noch mehreren Puncten ausgedehnt werden können. Ueberhaupt nämlich:

Hat man ein System, bestehend aus einer unbeweglichen Ebene und mehreren Puncten, die dergestalt beweglich sind, dass das System sich immer gleich bleibt, so sind die Wege der Puncte mit einander und mit der Ebene parallel und verhalten sich wie ihre Abstände von der Ebene; und umgekehrt: werden diese Bedingungen bei der Bewegung der Puncte erfüllt, so bleibt sich das System gleich.

Sollen nun Kräfte, an den also beweglichen Puncten angebracht, sich das Gleichgewicht halten, so muss, wenn jede Kraft, geschätzt nach einer und derselben, mit der unbeweglichen Ebene parallelen, sonst willkürlichen Richtung, in den Abstand ihres Angriffspunctes von der Ebene multiplicirt wird, die Summe dieser Producte Null sein. Und wenn diese Summe für irgend zwei solcher Richtungen Null ist, so ist sie es auch für jede dritte mit der Ebene parallele Richtung, und es herrscht Gleichgewicht.

Hat das System keine unbewegliche Ebene, so muss beim Gleichgewichte die jetzt für die unbewegliche Ebene angegebene Bedingung in Bezug auf jede von vier willkürlichen Ebenen erfüllt werden, und ausserdem müssen die Kräfte, an einen und denselben Punct verlegt, sich das Gleichgewicht halten.

\NFolio{MB3}{560}Denn wegen des ersteren hat man viermal zwei und wegen des letzteren drei Gleichungen, also zusammen elf; wie zum Gleichgewicht erforderlich ist. Nur dürfen von den vier Ebenen keine zwei einander parallel und keine drei mit einer und derselben Geraden parallel liegen; oder kürzer: die vier Ebenen müssen mit den Flächen einer dreiseitigen Pyramide parallel sein.

\ShortRule
\Head{\HeadMark{5-h2526}{III. Vom Gleichgewichte bei sich affin bleibenden Figuren}III. Vom Gleichgewichte bei sich affin bleibenden Figuren.}
\SecKey{5-s20}§. 20. Zwei Systeme von Puncten in Ebenen stehen in der Verwandtschaft der Affinität, wenn die Fläche jedes aus den Puncten des einen Systems zu bildenden Dreiecks zu der entsprechenden Dreiecksfläche des anderen Systems ein constantes Verhältniss hat. Ist daher von drei ebenen Figuren die erste der zweiten gleich, als wobei dieses constante Verhältniss das der Gleichheit ist, und die zweite der dritten ähnlich, so ist die erste der dritten affin verwandt; und man kann umgekehrt zu zwei affinen Figuren immer eine dritte construiren, welche der einen von beiden gleich und der anderen ähnlich ist. Sind demnach Puncte in einer Ebene dergestalt beweglich, dass die von ihnen gebildete Figur sowohl zu jeder anderen ihr ähnlichen, als zu jeder anderen ihr gleichen Figur übergehen kann, so kann sich die anfängliche Figur auch in jede andere ihr affine verwandeln, und alle Figuren, welche ein mit solch einer doppelten Beweglichkeit begabtes System von Puncten annehmen kann, sind einander, wo nicht ähnlich oder gleich, doch affin. Auf eben diese Weise werden daher auch die Bedingungen für das Gleichgewicht eines solchen Systems aus den Bedingungen, welche wir bei der Aehnlichkeit und bei der Gleichheit fanden, zusammengesetzt sein.

Die Bedingungen für das Gleichgewicht zwischen Kräften an Puncten in einer Ebene, die eine sich immer affin bleibende Figur bilden, sind hiernach folgende sechs:
\[\begin{gathered} \sum X=0,\quad \sum Y=0,\quad \sum Xy=0,\quad \sum Yx=0, \\ \sum(Xx-Yy)=0,\quad \sum(Xx+Yy)=0, \end{gathered}\]
wo wir statt der zwei letzten noch einfacher setzen können:
\[\sum Xx=\sum Yy=0.\]

\SecKey{5-s21}\NFolio{MB3}{561}§. 21. Da alle Dreiecke einander affin sind, so kann hier zwischen drei Kräften noch kein Gleichgewicht bestehen, wohl aber zwischen vier Kräften. In diesem Falle, und wenn wir grösserer Einfachheit willen die Axe der \(x\) durch die Puncte \((x, y)\) und \((x_1, y_1)\) legen, gehen die dritte und sechste der sechs Gleichungen über in
\[X_2y_2+X_3y_3=0\text{ und }Y_2y_2+Y_3y_3=0,\]
folglich
\[X_2:X_3=Y_2:Y_3,\]
d. h. die zwei Kräfte \((X_2, Y_2)\) und \((X_3, Y_3)\) sind einander parallel, und ebenso müssen auch je zwei andere der vier Kräfte, also alle vier Kräfte überhaupt, einander parallel sein. Nehmen wir daher jetzt die Axe der \(x\) mit den Kräften parallel an, so werden alle \(Y\) Null, die zweite, vierte und sechste der sechs Gleichungen werden damit identisch, und es bleiben nur noch die erste, dritte und fünfte:
\[\sum X=0,\quad \sum Xy=0,\quad \sum Xx=0\]
zu berücksichtigen. Von diesen sind die zwei ersten die bekannten Bedingungsgleichungen für das Gleichgewicht paralleler Kräfte, wenn sie auf fest mit einander verbundene Puncte wirken. Die dritte gibt in Verbindung mit den zwei ersten zu erkennen, dass der Mittelpunct je dreier der vier Kräfte zugleich der Angriffspunct der jedesmal vierten Kraft ist (vergl. \Go{or-5-s5}{§. 5}, \emph{b}).

\emph{Sollen daher in einer Ebene an vier Puncten, die dergestalt beweglich sind, dass die von ihnen gebildete Figur sich immer affin bleibt, Kräfte sich das Gleichgewicht halten, so müssen die vier Kräfte sämmtlich einander parallel sein, und ausser den zwei Bedingungen, welche zum Gleichgewichte zwischen parallelen Kräften an fest mit einander verbundenen Puncten erforderlich sind, muss noch die erfüllt werden, dass der Mittelpunct irgend dreier der vier Kräfte der Angriffspunct der vierten Kraft ist; wo dann auch der Mittelpunct von je drei anderen der vier Kräfte der Angriffspunct der jedesmal übrigen Kraft sein wird.}

\SecKey{5-s22}§. 22. Wenn dem Systeme von Puncten in einer Ebene, welche nach dem Gesetze der Affinität beweglich sind, eine unbewegliche Gerade, oder, was dasselbe ist, zwei unbewegliche Puncte hinzugefügt werden, so reducirt sich die Anzahl der Bedingungsgleichungen für das Gleichgewicht auf zwei. Nehmen wir z. B. an, die Axe der \(x\) solle unbeweglich werden, und fügen zu dem Ende zwei in ihr liegende unbewegliche Puncte \((x', 0)\) und \((x'', 0)\) hinzu. Findet nun Gleichgewicht statt, so wird dasselbe noch bestehen, wenn wir letztere zwei Puncte in Verbindung mit den Puncten des Systems nach \NFolio{MB3}{562}dem Gesetz der Affinität beweglich sein lassen und an ihnen zwei Kräfte \((X', Y')\) und \((X'', Y'')\) anbringen, welche in Verbindung mit den Kräften \((X, Y)\) u. s. w. den obigen sechs Gleichungen Genüge thun, so dass man also hat:
\[\begin{array}{rr} X'+X''+\sum X=0, & Y'+Y''+\sum Y=0, \\[9pt] \sum Xy=0, & Y'x'+Y''x''+\sum Yx=0, \\[9pt] \sum Yy=0, & X'x'+X''x''+\sum Xx=0. \end{array}\]

Sind aber die Puncte \((x', 0)\) und \((x'', 0)\) unbeweglich, so kommen die an ihnen angebrachten Kräfte nicht mehr in Betracht und die Bedingungsgleichungen für das Gleichgewicht sind diejenigen zwei, welche nach Elimination von \(X'\), \(Y'\), \(X''\), \(Y''\) aus letzteren sechs Gleichungen übrig bleiben, also:
\[\sum Xy=0,\quad \sum Yy=0.\]

Sie zeigen an, dass wenn man jede Kraft, geschätzt nach einer und derselben, aber beliebigen Richtung, in den Abstand ihres Angriffspunctes von der unbeweglichen Linie multiplicirt, die Summe dieser Producte Null sein muss. Man kann nämlich statt letzterer zwei Gleichungen auch die einzige
\[\cos\alpha.\sum Xy+\sin\alpha.\sum Yy=0\]
schreiben, wo \(\alpha\) einen constanten, aber beliebig zu nehmenden Winkel bedeutet. Setzt man nun noch \(X=P\cos\varphi\), \(Y=P\sin\varphi\), wo daher \(P\) die Intensität der Kraft \((X, Y)\) und \(\varphi\) den Winkel ihrer Richtung mit der Axe der \(x\) bedeutet, so wird jene Gleichung:
\[\sum P\cos(\varphi-\alpha).y=0,\]
und drückt unter dieser Form die ausgesprochene Bedingung aus.

Hat das System keine unbewegliche Linie, so muss diese Bedingung in Bezug auf drei gerade Linien der Ebene erfüllt werden, wenn Gleichgewicht stattfinden soll. Nur dürfen diese drei sich nicht in einem Puncte schneiden und auch nicht alle drei mit einander parallel sein. Man wird nämlich somit zu dreimal zwei Gleichungen geführt, welche in ihrer einfachsten Form keine anderen als die sechs vorhin aufgestellten sind.

\SecKey{5-s23}§. 23. Den umgekehrten Weg von demjenigen einschlagend, welchen wir bei einem nach dem Gesetze der Gleichheit beweglichen Systeme von Puncten befolgten, wollen wir noch aus der jetzt erhaltenen Bedingung des Gleichgewichtes an einem sich affin bleibenden Systeme von beweglichen Puncten und einer unbeweglichen Geraden, welche sämmtlich in derselben Ebene begriffen sind, die Art der Beweglichkeit selbst zu bestimmen suchen.

\NFolio{MB3}{563}Zu dem Ende haben wir nur die jetzt gefundene Gleichung
\[\sum Xy.\cos\alpha+\sum Yy.\sin\alpha=0\]
mit der aus dem Princip der virtuellen Geschwindigkeiten folgenden
\[\sum Xdx+\sum Ydy=0\]
zu vergleichen. Hiernach muss, wenn man \(dx=iy.\cos\alpha\) setzt, unter \(i\) einen Proportionalitätsfactor verstanden, \(dy=iy.\sin\alpha\), \(dx_1=iy_1.\cos\alpha\), \(dy_1=iy_1\sin\alpha\), u. s. w., folglich \(\sqrt{dx^2+dy^2}=iy\), u. s. w. und \(\frac{dy}{dx}=\operatorname{tang}\alpha\), u. s. w. sein.

\emph{Sind demnach zwei oder mehrere Puncte in einer Ebene dergestalt beweglich, dass sie in Verbindung mit einer unbeweglichen Geraden der Ebene (der Axe der \(x\)) eine sich affin bleibende Figur bilden, so sind die von ihnen gleichzeitig beschriebenen Wege (\(\sqrt{dx^2+dy^2}\)) ihren Abständen (\(y\)) von der Geraden proportional und einander parallel (indem jeder mit der Axe der \(x\) den von einem Puncte zum anderen constanten Winkel \(\alpha\) bildet).}

Um dieses geometrisch darzuthun, darf nur bewiesen werden, dass wenn zwei Vierecke \(ABCD\) und \(ABC'D'\) in einer Ebene, welche eine gemeinschaftliche Seite \(AB\) haben, einander affin sind, die Linien \(CC'\) und \(DD'\) einander parallel sind und sich wie die Abstände ihrer entsprechenden Endpuncte, \(C\) und \(D\) oder \(C'\) und \(D'\) von der gemeinschaftlichen Seite \(AB\) verhalten. Ich übergehe aber den Beweis hiervon, da er dem im Obigen geführten Beweise für den analogen Satz bei einander gleichen Figuren ganz ähnlich ist.

Daraus endlich, dass, wenn das System keine unbewegliche Linie hat, die Bedingung für das Gleichgewicht, welche beim Vorhandensein einer unbeweglichen Linie stattfindet, in Bezug auf drei Linien der Ebene erfüllt sein muss, können wir folgendes Porisma schliessen:

\emph{Hat man in einer Ebene zwei einander affine Systeme von Puncten und drei gerade Linien, welche sich nicht in einem Puncte schneiden und auch nicht alle drei mit einander parallel sind, so ist es immer möglich, die Puncte des einen Systems mit den entsprechenden des anderen dadurch zur Coïncidenz zu bringen, dass man sie parallel mit einander um Linien fortbewegt, welche ihren (der Puncte) Entfernungen von der einen der drei Geraden proportional sind, und dass man dieselbe Operation in Bezug auf jede der beiden anderen Geraden wiederholt.}

\SecKey{5-s24}§. 24. Aus demselben Grunde, wie bei einem Systeme von Puncten in einer Ebene, sind auch bei einem Systeme von Puncten \NFolio{MB3}{564}\Sp{im Raume}, wenn sich dasselbe affin bleiben soll, d. h. wenn bei der Bewegung der Puncte die Verhältnisse zwischen den aus ihnen zu bildenden Pyramiden sich nicht ändern sollen, die Bedingungen des Gleichgewichtes aus denen zusammengesetzt, welche stattfinden müssen, wenn das System sich ähnlich und wenn es sich gleich bleiben soll. Die Bedingungen des Gleichgewichtes bei einem sich affin bleibenden Systeme von Puncten im Raume sind demnach (vergl. \Go{or-5-s4}{§. 4} und \Go{or-5-s15}{§. 15}) folgende zwölf:
\[\begin{array}{llll} \sum X=0, & \sum Xy=0, & \sum Xz=0, & \sum Xx=0, \\[9pt] \sum Y=0, & \sum Yz=0, & \sum Yx=0, & \sum Yy=0, \\[9pt] \sum Z=0, & \sum Zx=0, & \sum Zy=0, & \sum Zz=0. \end{array}\]

Hieraus folgt zunächst ebenso, wie bei einem Systeme von vier Puncten in einer Ebene, dass, wenn das System im Raume nur aus fünf Puncten besteht, die Richtungen der auf sie wirkenden Kräfte einander parallel sein müssen; dass zweitens die Bedingungen erfüllt sein müssen, welche zum Gleichgewichte erforderlich sind, sobald die gegenseitigen Entfernungen der Puncte unveränderlich angenommen werden; und dass drittens der Mittelpunct von irgend vier der fünf parallelen Kräfte mit dem Angriffspuncte der fünften Kraft zusammenfallen muss.

Man kann hierbei noch bemerken, dass, wenn bei einem Systeme paralleler Kräfte, sei es in einer Ebene oder im Raume, von zwei Angriffspuncten jeder der Mittelpunct der jedesmal übrigen Kräfte ist, dasselbe auch von jedem dritten Angriffspuncte gilt, und dass die Kräfte, nicht nur wenn ihre Angriffspuncte fest mit einander verbunden sind, sondern auch dann, wenn sie nach dem Gesetze der Affinität beweglich sind, sich das Gleichgewicht halten.

Denn ist --- um den Satz nur von einem ebenen Systeme zu beweisen --- der Angriffspunct \((x, y)\) der Kraft \((X, Y)\) der Mittelpunct der übrigen Kräfte, und werden die Kräfte parallel mit der Axe der \(x\), also \(Y\), \(Y_1\), \(\ldots\) gleich Null angenommen, so hat man
\[x=\frac{X_1x_1+X_2x_2+\ldots}{X_1+X_2+\ldots}=\frac{-Xx+\sum Xx}{-X+\sum X},\]
folglich
\[\EqKey{or-eq-2544-1}\left.\begin{aligned} &x\sum X=\sum Xx, \\ \text{und ebenso }& \\ &y\sum X=\sum Xy. \end{aligned}\right\} \tag{1}\]

Ist ferner auch der Angriffspunct \((x_1, y_1)\) der Kraft \(X_1\) der Mittelpunct der übrigen Kräfte, so hat man auf gleiche Weise:
\[\EqKey{or-eq-2545-2}x_1\sum X=\sum Xx\text{ und }y_1\sum X=\sum Xy. \tag{2}\]

\NFolio{MB3}{565}Aus \Go{or-eq-2544-1}{(1)} und \Go{or-eq-2545-2}{(2)} aber folgt:
\[(x_1-x)\sum X=0,\quad (y_1-y)\sum X=0.\]

Da nun \(x_1-x\) und \(y_1-y\) nicht zugleich Null sein können, so muss \(\sum X=0\) sein, mithin auch \(\sum Yy\Sic{136}=0\) und \(\sum Xx=0\); woraus das Uebrige von selbst folgt.

Statt der zwei letzten der obigen drei Bedingungen für das Gleichgewicht an einem Systeme von fünf in affiner Lage bleibenden Puncten im Raume (oder von vier Puncten in einer Ebene) kann man daher auch die eine setzen, dass von zweien der Puncte jeder der Mittelpunct der auf die jedesmal übrigen Puncte wirkenden parallelen Kräfte sein muss.

\SecKey{5-s25}§. 25. Demjenigen endlich analog, was wir bei einem affin bleibenden Systeme von einer beliebigen Anzahl von Puncten in einer Ebene fanden, können wir, wenn das System im Raume enthalten ist, folgende Sätze aufstellen:

\emph{Herrscht in einem solchen Systeme Gleichgewicht, so ist die Summe der Producte Null, welche man erhält, wenn man jede Kraft, geschätzt nach einer und derselben, aber beliebigen Richtung, in den Abstand ihres Angriffspunctes von einer und derselben, aber beliebigen Ebene multiplicirt. --- Ist diese Summe gleich Null, in Bezug auf dieselbe Ebene, für irgend drei nicht einer und derselben Ebene parallele Richtungen, nach welchen man die Kräfte schätzt, so ist sie es auch für jede vierte Richtung. --- Und wenn dasselbe auch noch in Bezug auf drei andere Ebenen gilt, welche mit der ersteren eine Pyramide bilden, so gilt es auch für jede fünfte Ebene, und es herrscht Gleichgewicht. --- Enthält das System eine unbewegliche Ebene, so braucht diese Bedingung bloss in Bezug auf diese Ebene erfüllt zu sein, wenn Gleichgewicht stattfinden soll.}

Hinzufügen können wir noch die weiteren Sätze:

Wenn das System eine unbewegliche Linie oder einen unbeweglichen Punct enthält, so muss die erwähnte Bedingung in Bezug auf jede von zwei Ebenen, welche sich in der Linie schneiden, oder in Bezug auf jede von drei Ebenen, welche in dem Puncte zusammenstossen, beim Gleichgewichte erfüllt sein.

Bei einem sich affin bleibenden Systeme von Puncten, welches zugleich eine unbewegliche Ebene hat, sind die Puncte dergestalt beweglich, dass die von ihnen gleichzeitig beschriebenen Wege einander parallel und ihren Abständen von der Ebene proportional sind.

Dadurch, dass man alle Puncte eines Systems parallel fortbewegt um Linien, welche sich wie die Abstände der Puncte von einer unbewegt \NFolio{MB3}{566}bleibenden Ebene verhalten, kann man das System mit jedem anderen Systeme zur Congruenz bringen, welches dem ersten affin ist und mit ihm die gedachte Ebene gemein hat.

Dadurch, dass man dieselbe Operation in Bezug auf zwei Ebenen, oder auf drei Ebenen, welche sich nicht in einer und derselben Geraden, auch nicht in einer unendlich entfernten schneiden, oder in Bezug auf vier Ebenen wiederholt, welche nicht einen und denselben Punct, auch nicht einen unendlich entfernten, mit einander gemein haben, --- dadurch kann man das gegebene System mit jedem anderen ihm affinen Systeme zur Congruenz bringen, welches im ersten Falle die Durchschnittslinie der beiden Ebenen, im zweiten Falle den Durchschnittspunct der drei Ebenen mit dem gegebenen Systeme gemein hat, im dritten Falle aber jede beliebige Lage zu dem gegebenen Systeme haben kann.

Eine Untersuchung über das Gleichgewicht bei der noch entfernteren Verwandtschaft der Collineation anzustellen, behalte ich mir für ein anderes Mal vor und bemerke hier nur, dass unter den Bedingungsgleichungen bei dieser Verwandtschaft alle diejenigen mit vorkommen, welche wir bei der Affinität fanden, --- denn je zwei einander affine Figuren stehen auch in der Verwandtschaft der Collineation, --- dass aber die übrigen Bedingungsgleichungen von den Coordinaten der Angriffspuncte die Quadrate und Producte der zweiten Dimension enthalten.

\selectlanguage{german}\frenchspacing
\UnitStart{6}{No. 6}{6. Einfacher Beweis des vom Herrn Geh. Hofrath Schweins im 32. Bande dieses Journals Nr. 25 … (1848)}
\Source{\emph{Crelle’s Journal}~36 (1848). \emph{Gesammelte Werke}~III (1886), pp.~567--570}
\PaperTitle{\NFolio{MB3}{567}Einfacher Beweis des vom Herrn Geh. Hofrath Schweins im 32. Bande dieses Journals Nr. 25 mitgetheilten statischen Satzes.}
\Center{[Crelle's Journal, 1848, Band 36, p. 89--90.]}
\SecKey{6-s1}\NFolio{MB3}{569}§. 1. Zwei nicht in einer Ebene wirkende Kräfte \(p\), \(q\) lassen sich in ein Kräftepaar und in eine einzelne nicht in der Ebene des Paares enthaltene Kraft verwandeln. Heisse \(t\) die einzelne Kraft, und \(u\), \(v\) seien die Kräfte des Paares. Weil hiernach \(p\), \(q\) mit \(t\), \(u\), \(v\) gleiche Wirkung haben sollen, so muss die Summe der auf irgend eine Axe bezogenen Momente von \(p\), \(q\) der Summe der auf dieselbe Axe bezogenen Momente von \(t\), \(u\), \(v\) gleich sein. Schneide nun eine mit der Ebene des Paares \(u\), \(v\) parallel gelegte Ebene die Richtungen \(p\), \(q\), \(t\) resp. in den Puncten \(P\), \(Q\), \(T\) und werde die Gerade \(PQ\) zur Axe genommen, so sind die Momente von \(p\) und \(q\) einzeln Null, weil \(p\) sowohl als \(q\) von \(PQ\) geschnitten wird. Da ferner ein Kräftepaar in der Ebene, in welcher es wirkt, ohne Aenderung seiner Wirkung beliebig verlegt werden kann, und weil \(PQ\), als eine Gerade, die in einer mit der Ebene des Paares parallelen Ebene liegt, mit ersterer Ebene gleichfalls parallel ist, so können wir die Kräfte \(u\), \(v\) des Paares parallel mit \(PQ\) annehmen. Alsdann aber sind die auf \(PQ\) bezogenen Momente von \(u\) und \(v\), jedes für sich, ebenfalls Null. Mithin muss auch das auf \(PQ\) bezogene Moment von \(t\) Null sein; folglich muss \(t\) mit \(PQ\) in einer Ebene liegen, und folglich \(T\) ein Punct der Geraden \(PQ\) sein.

\emph{Werden demnach zwei nicht in einer Ebene wirkende Kräfte \(p\), \(q\) in ein Kräftepaar \(u\), \(v\) und eine einzelne Kraft \(t\) verwandelt, so liegen die Puncte \(P\), \(Q\), \(T\), in welchen \(p\), \(q\), \(t\) von irgend einer mit der Ebene des Paares \(u\), \(v\) parallelen Ebene geschnitten werden, in einer Geraden.}

\SecKey{6-s2}§. 2. Unter den unendlich vielen Arten, auf welche diese Verwandlung möglich, gibt es bekanntlich eine, bei welcher die Ebene des Paares \(u\), \(v\) auf \(t\) normal ist. Die Lage, welche alsdann \(t\) hat, werde mit \(\tau\) bezeichnet und heisse, wie in dem Aufsatze des Herrn \Sp{Schweins}, die \Sp{Hauptdrehlinie} des Systems der Kräfte \(p\), \(q\) \NFolio{MB3}{570}(sowie jedes anderen Systems von Kräften, welches auf \(p\), \(q\) reducirbar ist). Für diesen besonderen Fall lautet der vorige Satz also:

\emph{Die Puncte \(T\), \(P\), \(Q\), in denen die Hauptdrehlinie \(\tau\) eines Systems von Kräften und die zwei Kräfte \(p\), \(q\), auf welche das System reducirbar ist, von einer auf \(\tau\) normalen Ebene geschnitten werden, liegen in einer Geraden; oder mit anderen Worten: eine die Richtungen \(p\) und \(q\) schneidende und auf \(\tau\) normale Gerade schneidet auch die Richtung \(\tau\).}

\SecKey{6-s3}§. 3. Von hier bis zu dem Satze des Herrn Schweins ist jetzt nur ein Schritt noch übrig. Diejenige Gerade nämlich, welche \(p\) und \(q\) zugleich rechtwinklig schneidet und folglich auf jeder mit \(p\) und \(q\) zugleich parallelen Ebene normal ist, ist auch auf \(\tau\) normal, weil \(p\), \(q\), \(\tau\) einer und derselben Ebene parallel sind. Wir schliessen daher:

\emph{Hat ein System von Kräften zwei nicht in einer Ebene wirkende Kräfte zu Resultanten, so wird von der Geraden, welche diese zwei Kräfte rechtwinklig schneidet, auch die Hauptdrehlinie des Systems rechtwinklig geschnitten.}

Dass übrigens \(p\), \(q\) und \(\tau\) oder die Richtung von \(t\) einer und derselben Ebene parallel sind, erhellt sogleich daraus, dass die Gleichheit der Wirkung von \(p\), \(q\) einerseits und \(t\), \(u\), \(v\) andererseits auch noch bestehen muss, wenn die fünf Kräfte, parallel mit ihren Richtungen, an einen und denselben Punct getragen werden. Denn alsdann heben sich \(u\) und \(v\), als zwei einander gleiche und direct entgegengesetzte Kräfte, gegen einander auf, und es müssen folglich \(p\) und \(q\) mit \(t\) gleiche Wirkung haben, folglich \(p\), \(q\), \(t\) in einer Ebene begriffen sein, folglich u. s. w.

\selectlanguage{german}\frenchspacing
\UnitStart{7}{No. 7}{7. Ueber einen Beweis des Satzes vom Parallelogramme der Kräfte (1850)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~2 (1850). \emph{Gesammelte Werke}~III (1886), pp.~571--580}
\PaperTitle{\NFolio{MB3}{571}Ueber einen Beweis des Satzes vom Parallelogramme der Kräfte.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1850, Bd. II, p. 10--15\Fn{Abgedruckt in Grunert's Archiv der Mathematik und Physik, 1851, Th. XVII, p. 475--480. Abgedruckt und mit einer Nachschrift (vergl. weiter unten) versehen in Crelle's Journal für die Mathematik, 1851, Bd. 42, p. 179--184.}.]}
\NFolio{MB3}{573}Abgesehen von den als ungenügend anerkannten Beweisen dieses Satzes, welche man auf die Zusammensetzung der Bewegungen zu gründen bemüht gewesen ist, lassen sich die übrigen Beweise in zwei Klassen theilen. Bringt man nämlich den Satz unter die Form der Aufgabe: zu zwei auf einen frei beweglichen Punct wirkenden Kräften eine dritte zu finden, welche, an demselben Puncte --- wir wollen ihn \(D\) nennen --- angebracht, dieselbe Wirkung, wie erstere zwei in Vereinigung, erzeugt, so umfasst die eine Klasse von Beweisen für die bekannte Lösung dieser Aufgabe alle diejenigen, bei denen alle noch in Betracht gezogenen Hülfskräfte denselben Punct \(D\) zum Angriffspuncte haben. Bei der anderen Klasse von Beweisen lässt man Hülfskräfte auch noch auf andere mit dem Puncte \(D\) und unter sich in unabänderlichen Entfernungen sich befindende Puncte wirken.

Wenn nun auch die Zuhülfenahme noch anderer Angriffspuncte von Kräften der Schärfe des Beweises keinen Eintrag thun kann, da das hierbei in Betracht kommende Princip von der Verlegung der Kräfte ebenso evident wie jeder der übrigen Grundsätze der Statik ist und auch im weiteren Fortgange dieser Wissenschaft nicht entbehrt werden kann: so pflegt man doch Beweise der ersteren Klasse denen der letzteren vorzuziehen, indem jene von \(D\) verschiedenen Angriffspuncte von der Natur der Sache nicht geboten erscheinen. Von der anderen Seite ist nicht zu verkennen, dass die Beweise der zweiten Klasse durchschnittlich eine ungleich elementarere Haltung haben, als die Beweise der ersteren, bei denen man nicht selten ziemlich tief gehende Betrachtungen aus der höheren Analysis in Anwendung bringt. Man denke nur an die von französischen Mathematikern, namentlich von d'Alembert, Laplace, Poisson und Pontécoulant\Fn{In dessen Théorie analytique du système du monde, Tome I. p. 4 u. folg.} gegebenen an sich trefflichen Beweise des Satzes. Ich muss aber offen bekennen, dass für einen so elementaren Gegenstand, als um welchen es sich hier handelt, aus der höheren Analysis \NFolio{MB3}{574}entlehnte Kunstgriffe mir noch weit fremdartiger und damit unstatthafter, als jene zu Hülfe genommenen Angriffspuncte, zu sein scheinen.

Unter so bewandten Umständen hielt ich es für nicht ganz überflüssig, einen von mir gefundenen Beweis für das Parallelogramm der Kräfte zu veröffentlichen, der weder fremdartige Hülfspuncte, noch der Elementarmathematik fremdartige Methoden in Anspruch nimmt, sondern unmittelbar auf die Natur des Parallelogramms gegründet ist und sich von den meisten übrigen Beweisen des Satzes auch noch dadurch unterscheidet, dass sich bei ihm die Grösse und die Richtung der Diagonalkraft nicht hinter einander, sondern gleichzeitig ergeben. Ich habe diesen Beweis bereits in meinem vor 13 Jahren herausgegebenen Lehrbuche der Statik (1. Theil, \Go{or-1.1-s80}{§. 80}\Fn{Vergl. p. 109 des vorliegenden Bandes.}) mitgetheilt. Indessen lässt er sich, wie ich später bemerkt habe, um ein Beträchtliches einfacher und übersichtlicher gestalten, als es dort geschehen. Möge ihm daher hiesigen Orts eine nochmalige Veröffentlichung, und zwar in der einfachsten Form, deren er fähig sein dürfte, gestattet sein.

Vorläufig erinnere ich nur noch, dass man sich alle im Folgenden in Betracht kommenden Linien und Puncte in einer und derselben Ebene enthalten zu denken hat.

\ShortRule
\SecKey{7-s1}§. 1. Seien \(DB\) und \(AC\) (vergl. \Go{or-fig-MB3_574.1}{Fig. 1}) zwei gleichgerichtetete\Sic{137} und gleich lange gerade Linien, und \(A'\), \(B'\), \(C'\) die rechtwinkligen Projectionen der Puncte \(A\), \(B\), \(C\) auf eine durch \(D\) beliebig gezogene Gerade, die wir in der Kürze \(x\) nennen wollen. Alsdann haben auch die Abschnitte \(DB'\) und \(A'C'\) dieser Geraden \(x\), als die rechtwinkligen Projectionen von \(DB\) und \(AC\) auf \(x\), einerlei (nicht entgegengesetzte) Richtung und gleiche Länge, und es ist folglich
\[DC'=DA'+A'C'=DA'+DB',\]
d. h.: Werden zwei von derselben Ecke \(D\) ausgehende Seiten \(DA\), \(DB\) und die von derselben Ecke ausgehende Diagonale \(DC\) eines Parallelogramms auf eine beliebig durch \(D\) gelegte Gerade rechtwinklig \NFolio{MB3}{575}projicirt, so ist immer die Summe der Projectionen der beiden Seiten der Projection der Diagonale gleich.

\Figs{\OneFig{MB3_574.1}{1}}
Diese Relation gilt übrigens stets, was auch die durch \(D\) gezogene Gerade \(x\) gegen das Parallelogramm für eine Lage haben mag, dafern nur je zwei Abschnitte von \(x\) mit einerlei oder verschiedenen Zeichen genommen werden, jenachdem ihre durch die Aufeinanderfolge der Buchstaben ausgedrückten Richtungen einerlei oder einander entgegengesetzt sind. Denn alsdann ist immer auch den Zeichen nach:
\[DB'=A'C'\text{ und }DC'=DA'+A'C',\]
mag \(A'\) zwischen \(D\) und \(C'\) liegen, wie in \Go{or-fig-MB3_574.1}{Fig. 1}, oder nicht.

\SecKey{7-s2}§. 2. Nehmen wir noch an, dass jeder der beiden Winkel, welche die Diagonale mit den beiden Seiten macht, zu einem rechten Winkel in einem rationalen Verhältnisse stehe, und setzen wir hiernach die zwei Verhältnisse
\[\begin{aligned} ADC:180^{\circ}&=a:m, \\ CDB:180^{\circ}&=b:m, \end{aligned}\]
wo \(a\), \(b\) und \(m\) ganze positive Zahlen bedeuten. Man ziehe durch \(D\) \(m\) gerade Linien, welche gleiche Winkel mit einander machen, so dass um \(D\) herum \(2m\) Winkel, jeder gleich \(180^{\circ}:m\), entstehen. Dabei falle \(DC\) in eine der \(m\) Linien. Alsdann werden auch \(DA\) und \(DB\) in dergleichen fallen, nämlich \(DA\) in die \(a^{\text{te}}\) auf der einen und \(DB\) in die \(b^{\text{te}}\) auf der anderen Seite von \(DC\) liegende Linie. Man projicire endlich jeden der drei Abschnitte \(DA\), \(DB\), \(DC\) rechtwinklig auf jede der \(m\) Linien und betrachte alle diese Projectionen ihrer Richtung und Grösse nach als auf den Punct \(D\) wirkende Kräfte, so dass in jeder der \(m\) Linien drei Kräfte wirken, z. B. in der obigen Linie \(x\), wenn anders \(x\) eine dieser Linien ist, die drei durch \(DA'\), \(DB'\), \(DC'\) vorgestellten Kräfte. Da nun nach vorigem Satze (in \Go{or-7-s1}{§. 1})
\[DA'+DB'=DC'\]
ist, so werden immer von den drei in einer und derselben der \(m\) Linien enthaltenen Kräften diejenigen zwei, welche durch die Projectionen von \(DA\) und \(DB\) ausgedrückt werden, gleiche Wirkung mit der durch die Projection von \(DC\) ausgedrückten Kraft haben. Es werden daher auch, --- wenn wir das System aller der Kräfte, welche durch die Projectionen von \(DA\) auf die \(m\) Linien vorgestellt werden, und wozu \(DA\) selbst mit gehört, mit \(S(DA')\) bezeichnen und Aehnliches unter \(S(DB')\) und \(S(DC')\) verstehen, --- es werden dann auch die Systeme \(S(DA')\) und \(S(DB')\) in Vereinigung gleichwirkend \NFolio{MB3}{576}mit dem Systeme \(S(DC')\) sein; oder kürzer, wenn wir die gleichfalls in \(D\) anzubringenden Resultanten dieser drei Systeme beziehungsweise \(\alpha\), \(\beta\), \(\gamma\) nennen: es wird \(\gamma\) die Resultante von \(\alpha\) und \(\beta\) sein.

\SecKey{7-s3}§. 3. Wie bekannt, lässt sich aus den ersten Principien der Statik leicht darthun, dass, wenn von zwei oder auch mehreren auf einen Punct wirkenden Kräften eine jede mit Beibehaltung ihrer Richtung ihre Grösse in gleichem Verhältnisse ändert, in demselben Verhältnisse auch die Resultante der Kräfte ihre Grösse ändert, während ihre Richtung unverändert bleibt.

Nun sind die drei Systeme \(S(DA')\), \(S(DB')\), \(S(DC')\), als geometrische Figuren betrachtet, einander ähnlich, indem jedes derselben dadurch entsteht, dass man auf eine der \(m\) Linien, welche sich in \(D\) unter gleichen Winkeln schneiden, von \(D\) aus einen Abschnitt von gewisser Länge trägt und hierauf denselben auf die \(m-1\) übrigen Linien rechtwinklig projicirt. Aus dem Systeme der Kräfte \(S(DA')\) wird folglich das System \(S(DB')\) hervorgehen, wenn man, die Richtungen der Kräfte des ersteren Anfangs unverändert lassend, die Grösse einer jeden in dem Verhältnisse \(DA:DB\) ändert und sodann das ganze System um \(D\) um einen Winkel gleich \(ADB\) nach links (in \Go{or-fig-MB3_574.1}{Fig. 1}) dreht. Setzen wir daher noch, dass die Resultante \(\alpha\) des Systems \(S(DA')\) ihrer Grösse und Richtung nach gegeben ist, so werden wir damit nach dem angezogenen Satze die Grösse und die Richtung der Resultante \(\beta\) des Systems \(S(DB')\) erhalten, wenn wir die Grösse von \(\alpha\) in dem Verhältnisse \(DA:DB\) sich ändern und die Richtung von \(\alpha\) um \(D\) um einen Winkel gleich \(ADB\) nach links sich drehen lassen. Auf gleiche Art wird die Grösse von \(\gamma\) gleich \(\alpha\cdot DC:DA\) sein, und die Richtung von \(\gamma\) wird dadurch gefunden werden, dass man den Winkel von \(\gamma\) mit \(\alpha\) gleich dem Winkel von \(DC\) mit \(DA\) nach der Linken von \(\alpha\) hin macht.

Ueberhaupt also werden sich die Grössen der Kräfte \(\alpha\), \(\beta\), \(\gamma\) wie die Längen \(DA\), \(DB\), \(DC\) verhalten, und die gegenseitige Lage der Richtungen der drei ersteren wird dieselbe wie die der drei letzteren sein, so dass, wenn die Kräfte \(\alpha\), \(\beta\), \(\gamma\) ihren Grössen und Richtungen nach durch die Linien \(DA_1\), \(DB_1\), \(DC_1\) vorgestellt werden, die Figur \(DA_1C_1B_1\) der Figur \(DACB\) ähnlich und somit ebenfalls ein Parallelogramm ist, in welchem die Winkel der Diagonale \(DC_1\) mit den Seiten zu einem Rechten in rationalen Verhältnissen stehen.

Nun war \(\gamma\) die Resultante von \(\alpha\) und \(\beta\), und wir schliessen daher: Soll zu zwei auf einen Punct \(D\) wirkenden und ihrer Grösse und Richtung nach durch die Linien \(DA_1\) und \(DB_1\) vorgestellten \NFolio{MB3}{577}Kräften die Resultante gefunden werden, so vollende man den Winkel \(A_1DB_1\) zu einem Parallelogramm, und es wird die Diagonale \(DC_1\) desselben die gesuchte Resultante ihrer Grösse und Richtung nach ausdrücken, --- dafern die Verhältnisse der Winkel \(A_1DC_1\) und \(C_1DB_1\) zu einem rechten Winkel rational sind. --- Dieselbe Construction muss aber auch bei irrationalen Winkelverhältnissen gelten, da durch genugsam grosse Annahme der Zahl \(m\) rationale Verhältnisse gefunden werden können, die den irrationalen so nahe, als man will, kommen. Der in diesem Falle durch die deductio ad absurdum zu führende schärfere Beweis dürfte hier nicht am Orte sein.

\ShortRule
\SecKey{7-s4}§. 4. \Sp{Zusätze}. \emph{a}) Die Richtungen von \(\alpha\), \(\beta\), \(\gamma\) bilden nicht bloss dieselben Winkel mit einander, wie die Richtungen von \(DA\), \(DB\), \(DC\), sondern sind mit den letzteren vollkommen identisch. Denn da die Projectionen von \(DA\) auf zwei der \(m\) Linien, welche, auf verschiedenen Seiten von \(DA\) liegend, mit \(DA\) gleiche Winkel machen, offenbar einander gleich sind, so hat die Resultante dieser zwei Projectionen \(DA\) selbst zur Richtung; und da das System \(S(DA')\) aus \(DA\) und aus solchen Paaren von Projectionen zusammengesetzt ist, so ist die Richtung der Resultante \(\alpha\) dieses Systems gleichfalls \(DA\). Ebenso zeigt sich, dass \(DB\) und \(DC\) die Richtungen von \(\beta\) und \(\gamma\) sind.

\emph{b}) Weil der Winkel \(DA'A\) ein rechter ist, so ist \(A'\) ein Punct des um \(DA\), als Durchmesser, beschriebenen Kreises. Auf gleiche Art ist die Projection von \(B\) (oder \(C\)) auf eine willkürlich durch \(D\) gelegte Gerade der Durchschnitt dieser Geraden mit einem Kreise, welcher \(DB\) (oder \(DC\)) zum Durchmesser hat. Beschreibt man daher um die Seiten \(DA\), \(DB\) und die Diagonale \(DC\) eines Parallelogramms \(DACB\), als um drei Durchmesser, Kreise, so ist immer, wenn eine durch \(D\) glegte\Sic{138} Gerade diese drei Kreise resp. noch in \(A'\), \(B'\), \(C'\) schneidet, \(DC'\) der Summe von \(DA'\) und \(DB'\) gleich. Und umgekehrt: Zieht man durch den einen Durchschnittspunct \(D\) zweier sich schneidender Kreise beliebig eine Gerade, welche die zwei Kreise noch in \(A'\) und \(B'\) treffe, und bestimmt man in dieser Geraden einen vierten Punct \(C'\) so, dass
\[DC'=DA'+DB',\]
so ist der geometrische Ort von \(C'\) ein dritter durch \(D\) gehender Kreis von solcher Grösse und Lage, dass sein Durchmesser \(DC\) die \NFolio{MB3}{578}Diagonale eines Parallelogramms ist, welches die Durchmesser \(DA\) und \(DB\) der beiden ersteren Kreise zu anliegenden Seiten hat.

Da hiernach von je drei von \(D\) ausgehenden und in derselben Geraden liegenden Sehnen der drei Kreise die Sehne des dritten stets aus den Sehnen der zwei ersteren zusammengesetzt ist, so kann man den dritten Kreis zusammengesetzt aus den zwei ersteren nennen. Und ebenso, wie zwei, lassen sich auch drei und mehrere durch einen und denselben Punct \(D\) gehende Kreise zu einem neuen zusammensetzen. Dabei ist der von \(D\) ausgehende Durchmesser des neuen Kreises, statisch ausgedrückt, die Resultante der von \(D\) ausgehenden Durchmesser der gegebenen Kreise.

Werde nur noch bemerkt, dass das von der Zusammensetzung von Kreisen Gesagte vollkommen auch auf die Zusammensetzung zweier oder mehrerer durch einen und denselben Punct gehender Kugelflächen Anwendung leidet (vergl. mein Lehrbuch der Statik, 1. Theil, \Go{or-1.1-s79}{§. 79}).

\ShortRule
\Head{\HeadMark{7-h2585}{Nachschrift zu der vorstehenden Abhandlung}Nachschrift zu der vorstehenden Abhandlung.}
\Center{[Crelle's Journal für die Mathematik, 1851, Bd. 42, p. 184--186.]}
\SecKey{7-s5}§. 5. Der Satz vom Parallelogramm der Kräfte ist im Vorigen, und so auch in meinem Lehrbuch der Statik, nur für den Fall streng bewiesen worden, wenn die Winkel, welche die Resultante zweier Kräfte mit den letzteren macht, \Sp{rational}, d. i. mit einem Rechten commensurabel sind. Sind sie irrational, so kann der obige Beweis etwa folgendergestalt ergänzt werden.

Es sei wiederum \(ADBC\) (vergl. \Go{or-fig-MB3_578.2}{Fig. 2}) das Parallelogramm der Kräfte, und es werde für's erste angenommen, dass zwar jeder Winkel \(ADC\) und \(CDB\) einzeln \Sp{irrational}, aber ihre Summe \(ADB\) \Sp{rational} sei. Wäre dann nicht \(DC\) die Richtung der Resultante von \(DA\) und \(DB\), sondern fiele diese Richtung, wie \(DE\), in den Winkel \(ADC\), schnitte sie also die \(BC\) in einem in der Verlängerung dieser Linie über \(C\) hinaus liegenden Puncte \(E\), so bestimme man, was immer geschehen kann, in dieser Linie zwischen \(C\) \NFolio{MB3}{579}und \(E\) einen Punct \(F\) so, dass der Winkel \(ADF\), und mithin auch \(FDB\), rational ist. Eine durch \(F\) mit \(BD\) gezogene Parallele schneide \(DA\) in \(G\), so ist nach dem Erwiesenen \(DF\) die Resultante von \(DB\) und \(DG\), d. i. von \(DB\), \(DA\) und \(AG\), d. h. von einer nach \(DE\) gerichteten Kraft und einer nach \(DA\) gerichteten Kraft gleich \(AG\). Dieses ist aber nicht möglich, weil die Richtung der Resultante zweier Kräfte stets \Sp{innerhalb} des von diesen gebildeten Winkels liegt. Auf ähnliche Weise zeigt sich, dass die Richtung der Resultante von \(DA\) und \(DB\) auch nicht innerhalb des Winkels \(CDB\) fallen kann. Mithin ist \(DC\) selbst ihre Richtung.

\Figs{\OneFig{MB3_578.2}{2}}
Setzen wir nun zweitens, dass die Summe \(ADB\) der Winkel \(ADC\) und \(CDB\) irrational sei. Dass dann, wenn die Kräfte \(DA\) und \(DB\) einander gleich sind und folglich das Parallelogramm ein Rhombus ist, die Diagonale \(DC\) desselben die Richtung der Resultante hat, bedarf hier keines Beweises. Sind aber die Kräfte ungleich, etwa \(DB\) (vergl. \Go{or-fig-MB3_579.3}{Fig. 3}) die grössere, und sollte die in den Winkel \(ADC\) fallende Richtung \(DE\) die Richtung der Resultante sein, so beschreibe man um \(A\) als Mittelpunct, mit \(AC\) als Halbmesser einen Kreis und bestimme, was immer möglich ist, in dem innerhalb des Winkels \(CDE\) fallenden Bogen dieses Kreises einen Punct \(G\) so, dass der Winkel \(DAG\), mithin auch, wenn man ihn zu einem Parallelogramm \(DAGF\) ergänzt, der Winkel \(ADF\) rational ist. Von den Kräften \(DA\) und \(DF\) ist alsdann, nach dem Vorigen, \(DG\) die Richtung der Resultante. Mittels des schon gedachten Satzes, dass die Resultante zweier Kräfte innerhalb des Winkels der Kräfte liegt, lässt sich aber leicht zeigen, dass, weil von den zwei, der Construction zufolge einander gleichen Kräften \(DB\) und \(DF\) die erstere mit der kleineren Kraft \(DA\) einen grösseren Winkel als die letztere macht, mit derselben Kraft \(DA\) die Resultante von \(DB\) und \(DA\) einen grösseren Winkel, und die Resultante \(DG\) von \(DF\) und \(DA\) einen kleineren Winkel bilden muss. Mithin kann \(DE\) nicht die Richtung der Resultante von \(DA\) und \(DB\) sein. Und da, wie sich durch \NFolio{MB3}{580}ähnliche Schlüsse darthun lässt, diese Richtung auch nicht innerhalb des Winkels \(CDB\) liegen kann, so muss sie \(DC\) selbst sein.

\Figs{\OneFig{MB3_579.3}{3}}
\Figs{\OneFig{MB3_579.4}{4}}
Nachdem somit bewiesen worden, dass die Resultante stets die Richtung der Diagonale hat, ergibt sich nun ohne Weiteres und auf das Leichteste, dass dieselbe Diagonale auch die Grösse der Resultante in jedem Falle darstellt. In der That werde die Resultante ihrer Richtung und Grösse nach durch \(DC'\) ausgedrückt, wo \(C'\) einen von \(D\) nach \(C\) hin liegenden Punct bezeichnet. Man nehme in der Linie \(BC\) willkürlich einen Punct \(H\) (vergl. \Go{or-fig-MB3_579.4}{Fig. 4} auf pag. 579), lege durch ihn mit \(BD\) eine Parallele, welche \(DA\) in \(J\) schneide, und mache in \(DA\) den Abschnitt \(DK\) gleich und gleichgerichtet mit \(AJ\): so ist nach dem Erwiesenen \(DH\) die Richtung der Resultante von \(DJ\) und \(BD\Sic{139}\), d. i. von \(DK\), \(DA\) und \(DB\), d. h. von \(DK\) und \(DC'\). Dieses ist aber nicht anders möglich, als wenn \(C'\) mit \(C\) zusammenfällt. Denn wäre \(C'\) von \(C\) verschieden, und schnitte eine durch \(C'\) mit \(DA\) gelegte Parallele die Linie \(KH\) in \(H'\), so würde, weil in Folge der Construction \(KH\) mit \(DC\) parallel und daher \(DKH'C'\) ein Parallelogramm ist, nicht \(DH\), sondern \(DH'\) die Richtung der Resultante von \(DK\) und \(DC'\) sein. Mithin wird durch \(DC\) auch die Grösse der Resultante von \(DA\) und \(DB\) ausgedrückt.

\ShortRule
\Center{Druck von Breitkopf \& Härtel in Leipzig.}

\Volume{IV}{1}
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-top}\BookStart{Vierter Band}{IV. Band (1887)}
\UnitStart{P}{FRONT MATTER}{Titelblatt, Vorwort und Inhalt}
\Source{\emph{Gesammelte Werke}~IV (1887), pp.~V--XII}
\PaperTitle{\NFolio{MB4}{V}AUGUST FERDINAND MÖBIUS GESAMMELTE WERKE.}
\Center{HERAUSGEGEBEN AUF VERANLASSUNG DER KÖNIGLICH SÄCHSISCHEN GESELLSCHAFT DER WISSENSCHAFTEN.}
\Center{VIERTER BAND}
\Center{HERAUSGEGEBEN}
\Center{VON}
\Center{W. SCHEIBNER.}
\Center{MIT EINEM NACHTRAGE}
\Center{HERAUSGEGEBEN VON}
\Center{F. KLEIN.}
\Center{LEIPZIG}
\Center{VERLAG VON S. HIRZEL}
\Center{1887.}
\NFolio{MB4}{VII}\Head{\HeadMark{P-h2724}{Vorwort}Vorwort.}
Der vorliegende vierte und letzte Band der gesammelten Werke von \Sp{Möbius} enthält ausser den \emph{Elementen der Mechanik des Himmels} eine Reihe von Abhandlungen theils astronomischen und dioptrischen, theils mathematischen Inhalts, in deutscher wie lateinischer Sprache, in letzterer sind namentlich verschiedene Universitätsprogramme verfasst. Die Reihenfolge dieser Abhandlungen ist nicht ohne eine gewisse Willkür gewählt, wenn auch die Zeitfolge einerseits und die Verwandtschaft des Inhalts andererseits nicht ausser Berücksichtigung geblieben sind. Bei einzelnen Stellen hat sich der Herausgeber (als solche bezeichnete) Anmerkungen hinzuzufügen gestattet, hauptsächlich in den \emph{Elementen der Mechanik des Himmels}, wo dergleichen Anmerkungen leicht hätten vervielfältigt werden können. In der That sind durch die Fortschritte der Astronomie seit dem Erscheinen des Werkes im Jahre 1843 eine Anzahl namentlich numerischer und literarischer Daten der Verbesserung oder Vervollständigung fähig geworden, so dass sich der Herausgeber die Frage vorgelegt hat, ob nicht eine durchgängige Umarbeitung, bez. Umrechnung solcher Daten nach den neueren Forschungen und bez. Maassbestimmungen wünschenswerth wäre. Wenn derselbe gleichwohl von einer solchen Umarbeitung abgesehen und sich nur auf die nothwendigsten Andeutungen resp. Hinweise auf neuere Resultate beschränkt hat, so hat dabei eine doppelte Erwägung den Ausschlag gegeben. Einmal wird Niemand das Buch zur Hand nehmen, um die neuesten und genauesten astronomischen \NFolio{MB4}{VIII}Werthbestimmungen daselbst aufzusuchen oder daraus kennen zu lernen; wo es wesentlich nur auf die Erläuterung der Methoden und den Nachweis ihrer Anwendbarkeit ankommt, reichen die von \Sp{Möbius} selbst gewählten Zahlen vollständig aus. Zum Anderen würden, wenn die vor 50 Jahren gebrauchten numerischen Werthe durch die jetzt als die genauesten geltenden ersetzt würden, nach abermals 50 Jahren die neuen Daten eben so antiquirt und verbesserungsbedürftig sein, wie heute die \Sp{Möbius}'schen Zahlen.

Da im Uebrigen die bei der Herausgabe befolgten Grundsätze dieselben geblieben sind, wie bei den früheren Bänden, so bleibt hier wenig hinzuzufügen. Die Figuren sind wiederum allenthalben in den Text aufgenommen und hätten hier und da etwas correcter ausfallen können. Die Habilitationsschrift des Verfassers aus dem Jahre 1815 konnte einen Zusatz dreier Paragraphen aus dem Originalmanuscript erhalten, welches sich in \Sp{Möbius}' hinterlassenen Papieren vorgefunden hat. Ausserdem ist dem Nachlasse nur die Bearbeitung einer akustischen Aufgabe entlehnt, welche zu einer Correspondenz zwischen \Sp{Möbius} und \Sp{Grassmann} Anlass gegeben hat, deren Mittheilung nicht ohne Interesse zu sein schien. --- Aus der kleinen Schrift über die \emph{Leipziger Universitätssternwarte} aus dem Jahre 1823 findet sich der Anhang geometrischen Inhalts bereits im I. Bande abgedruckt, derselbe ist mithin hier S. 476 weggeblieben. --- Von den beiden für ein grösseres Publicum bestimmten astronomischen Schriften \Sp{Möbius}' über den \emph{Halley'schen Kometen} und die \emph{Hauptsätze der Astronomie} sind mit Rücksicht auf den populären Charakter am Schlusse des Bandes bloss die Titel und einige Inhaltsangaben aufgenommen worden. Nicht wieder abgedruckt endlich wurden ein paar gelegentlich in astronomischen Zeitschriften publicirte, isolirte Beobachtungen, sowie eine auf den Werth \(0^{0}\) bezügliche Notiz (\emph{Beweis der Gleichung \(0^{0}=1\), nach J. F. Pfaff}, \Sp{Crelle}'s Journal, Bd. XII, S. 134--136, wozu die in demselben Journale Bd. XI, S. 272 und Bd. XII, S. 292 enthaltenen Bemerkungen zweier Ungenannten zu vergleichen sind), und eine in den \emph{Leipziger Berichten} vom 1. Juli 1856, S. 113--115 abgedruckte, die Wurzeln biquadratischer Gleichungen betreffende Bemerkung zu einem Aufsatze von \Sp{Drobisch} \emph{über die im fünften Buche der Conica des Apollonius behandelte Aufgabe.}

\NFolio{MB4}{IX}Bei der Correctur dieses Bandes bin ich in eingehender Weise von Herrn Dr. C. \Sp{Reinhardt}, jetzt Oberlehrer an der Fürstenschule in Meissen, unterstützt worden, wofür ich demselben zu aufrichtigem Danke verpflichtet bin.

\Sp{Leipzig}, Weihnachten 1886.

\Right{Wilh. Scheibner.}
Dem vorliegenden Bande sind nach Beschluss der K. Sächsischen Gesellschaft der Wissenschaften noch verschiedene Mittheilungen und Zusammenstellungen, die Herr Dr. \Sp{Reinhardt} redigirte, als Nachtrag hinzugefügt worden. Dieselben bringen zunächst aus Möbius' Nachlass Bruchstücke von zwei bisher unbekannten Abhandlungen, die in mehrfachem Betracht interessant scheinen, dann vor allem den schon in der Vorrede zum zweiten Bande der gesammelten Werke in Aussicht genommenen Bericht über die Entstehung und den Zusammenhang von Möbius' hauptsächlichen Arbeiten, endlich ein chronologisch geordnetes Verzeichniss der in den Bänden I--IV nach sachlichen Gesichtspunkten angeordneten Schriften und Abhandlungen.

\Sp{Göttingen}, im November 1887.

\Right{F. Klein.}
\NFolio{MB4}{XI}\Head{\HeadMark{P-h2733}{Inhalt des vierten Bandes}Inhalt des vierten Bandes.}
Die Elemente der Mechanik des Himmels. Leipzig 1843, 1--318

Elementare Herleitung des Newton'schen Gesetzes aus den Kepler'schen Gesetzen der Planetenbewegung 1845. [Crelle's Journal Band 31], 319--324

Variationum quas elementa motus perturbati planetarum subeunt nova et facilis evolutio. Lipsiae 1844. [Crelle's Journal Band 32], 325--342

De computandis occultationibus fixarum per planetas. Lipsiae 1815., 343--379

Beitrag zu der Lehre von der Auflösung numerischer Gleichungen 1852. [Leipziger Sitzungsberichte, math.-phys. Classe Band 4], 381--386

De peculiaribus quibusdam aequationum trigonometricarum affectionibus disquisitio analytica. Lipsiae 1815., 387--415

De minima variatione azimuthi stellarum circulos\Sic{1} uniformiter describentium commentatio. Lipsiae 1816., 417--434

Selbstanzeige der vorstehenden Abhandlung 1817. [Zeitschrift für Astronomie von Lindenau und Bohnenberger, Band 3], 435--440

Beobachtungen auf der Königlichen Universitäts-Sternwarte. Leipzig 1823., 441--476

Kurze Darstellung der Haupteigenschaften eines Systems von Linsengläsern 1829. [Crelle's Journal Band 5], 477--501

Beiträge zu der Lehre von den Kettenbrüchen, nebst einem Anhange dioptrischen Inhalts 1831. [Crelle's Journal Band 6], 503--539

Entwickelung der Lehre von dioptrischen Bildern mit Hülfe der Collineationsverwandtschaft 1855. [Leipziger Sitzungsberichte, mathem.-phys. Classe Band 7], 541--568

Geometrische Entwickelung der Eigenschaften unendlich dünner Strahlenbündel 1862. [Leipziger Sitzungsberichte, math.-phys. Classe Band 14], 569--588

Ueber eine besondere Art von Umkehrung der Reihen 1831. [Crelle's Journal Band 9], 589--612

Geometrische Eigenschaften einer Factorentafel 1841. [Crelle's Journal Band 22], 613--624

\NFolio{MB4}{XII}Ueber die phoronomische Deutung des Taylor'schen Theorems 1846. [Leipziger Sitzungsberichte Band 1, Crelle's Journal Band 36], 625--630

Ueber eine akustische Aufgabe. [Aus den nachgelassenen Papieren], 631--639

Die wahre und die scheinbare Bahn des Halley'schen Kometen. Leipzig 1834. [Inhaltsangabe], 641--642

Die Hauptsätze der Astronomie. Fünf Auflagen, Leipzig 1836--1868. [Inhaltsangabe], 643--644

\ShortRule
\Head{\HeadMark{P-h2754}{NACHTRAG}NACHTRAG.}
Ueber die Berechnung des Reservefonds einer Lebensversicherungsgesellschaft. [Aus den nachgelassenen Papieren], 647--658

Ueber geometrische Addition und Multiplication. [Aus den nachgelassenen Papieren], 659--697

Ueber die Entstehungszeit und den Zusammenhang der wichtigsten Schriften und Abhandlungen von Möbius. [Von Dr. C. Reinhardt], 699--728

Chronologisch geordnetes Verzeichniss der in Band I--IV von Möbius Gesammelten Werken veröffentlichten Schriften und Abhandlungen, 729--731

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{1}{Die Elemente der Mechanik des Himmels, 1843}
\UnitStart{1}{No. 1}{1. Die Elemente der Mechanik des Himmels}
\Source{Leipzig: Weidmann, 1843. \emph{Gesammelte Werke}~IV (1887), pp.~1--318}
\PaperTitle{\NFolio{MB4}{1}DIE ELEMENTE DER MECHANIK DES HIMMELS}
\Center{AUF NEUEM WEGE OHNE HÜLFE HÖHERER RECHNUNGSARTEN DARGESTELLT}
\Center{VON}
\Center{AUGUST FERDINAND MÖBIUS}
\Center{PROFESSOR DER ASTRONOMIE ZU LEIPZIG, CORRESPONDENTEN DER KÖNIGL. AKADEMIE DER WISSENSCHAFTEN IN BERLIN UND MITGLIEDE DER NATURFORSCHENDEN GESELLSCHAFT IN LEIPZIG.}
\Center{LEIPZIG}
\Center{WEIDMANN'SCHE BUCHHANDLUNG}
\Center{1843.}
\NFolio{MB4}{3}\Head{\HeadMark{1-h7}{Vorrede}Vorrede.}
Die vorliegende Schrift hat die fortschreitende Bewegung der Himmelskörper und die Kräfte, durch welche diese Bewegung erzeugt wird, zu ihrem Gegenstande, und behandelt somit den durch \Sp{Newton} begründeten und von den vorzüglichsten Mathematikern und Astronomen der späteren Zeit bis in das feinste Detail ausgebildeten Theil der Naturforschung. Gewiss war es jederzeit vielen Freunden der Astronomie und der Naturwissenschaften wünschenswerth, nicht bloss die höchst interessanten Resultate dieser Untersuchungen, sondern auch ihren inneren Zusammenhang und ihre Entwickelung aus den ersten Principien, und diese Entwickelung nicht bloss durch eine übersichtliche Erläuterung, sondern streng mathematisch begründet, kennen zu lernen. Allein nur Wenigen unter ihnen war es möglich, diesen Wunsch zu befriedigen, weil das Studium der Werke, in denen die gedachten Forschungen niedergelegt sind, nicht wenig Zeit und beträchtliche Vorkenntnisse aus der höheren Analysis erfordert. Ich glaube daher Vielen einen angenehmen Dienst zu erweisen, wenn ich ihnen in dieser Schrift einen Weg zeige, auf welchem sie, ohne andere mathematische Kenntnisse, als die, welche schon auf den Schulen erlernt werden, zu besitzen, mit den Geheimnissen der planetarischen Bewegungen sich in Kurzem vertraut machen können.

Die Schrift zerfällt in vier Abschnitte.

Der \Sp{erste} enthält die zum Verständnisse des Folgenden erforderlichen Lehren der Dynamik, und dürfte sich von den bisherigen Darstellungsweisen dieser Wissenschaft besonders dadurch unterscheiden, dass ich mehr als gewöhnlich nach Veranschaulichung der Begriffe und Sätze mit Hülfe einfacher geometrischer Betrachtungen gestrebt habe; und nächstdem dadurch, dass ich die in der Dynamik \NFolio{MB4}{4}unentbehrlichen Elemente der Differentialrechnung so weit, als es für den nächsten Bedarf nöthig war, aus dem Begriffe der Bewegung selbst erst entwickelt und sie demgemäss als eine Rechnung mit den Geschwindigkeiten hingestellt habe, mit denen sich von der Zeit abhängige Grössen ändern.

Bei dieser Darstellung der Dynamik spielt besonders die gleich zu Anfang behandelte Lehre von der Zusammensetzung gerader Linien eine wichtige Rolle. Weil Geschwindigkeiten und Kräfte ihrer Richtung und Grösse nach als gerade Linien sich darstellen lassen, so ist mit der Zusammensetzung gerader Linien zugleich die von Geschwindigkeiten und Kräften erklärt; auch die Zusammensetzung irgend welcher Bewegungen von Punkten wird sehr einfach auf die von geraden Linien zurückgeführt; späterhin wird auf dieselbe Lehre die Theorie des Schwerpunktes gegründet, und endlich wird eben daraus noch die Zusammensetzung ebener Flächen abgeleitet. --- Somit erscheinen die Hauptgegenstände der Dynamik durch den Begriff der geometrischen Zusammensetzung, wie durch einen Faden, mit einander verbunden, und ich glaube, dass die hier und da neuen Darstellungsweisen, zu denen ich durch diesen Faden geleitet worden, wegen ihrer Einfachheit und Anschaulichkeit einige Berücksichtigung verdienen.

Mit Hülfe des \Sp{Fourier}'schen Satzes, dass jede Function einer veränderlichen Grösse in eine nach den Sinus oder Cosinus der Vielfachen der Veränderlichen fortlaufende Reihe entwickelt werden kann, lässt sich leicht zeigen, dass jede Bewegung eines Punktes durch Zusammensetzung gleichförmiger Kreisbewegungen so nahe, als man will, dargestellt werden kann. Insbesondere wird hiernach die nahe kreis- und gleichförmige Planetenbewegung ausgedrückt werden können durch Zusammensetzung einer gleichförmigen Kreisbewegung, welche die mittlere Bewegung des Planeten darstellt, mit anderen Bewegungen derselben Art, nur dass bei letzteren die Halbmesser der Kreise ungleich kleiner, als bei der ersteren, sind. Als Vorbereitung zu der Lehre von der Planetenbewegung habe ich daher am Ende des ersten Abschnittes die --- obwohl nur dem Scheine nach --- in der Astronomie veraltete und verachtete \Sp{Theorie der Epicykeln} wieder in's Leben gerufen, und, wie ich glaube, nicht ohne guten Erfolg. Denn die ganz leicht sich ergebenden Formeln für die Kräfte, durch welche eine epicyklische Bewegung hervorgebracht wird, sind späterhin das Mittel, durch welches umgekehrt die von den störenden Kräften in den planetarischen Bewegungen bewirkten Ungleichheiten ohne Anwendung weiterer Kunstgriffe bestimmt werden.

\NFolio{MB4}{5}Im \Sp{zweiten} Abschnitte werden die im ersten entwickelten Grundlehren der Dynamik auf den nach \Sp{Kepler}'s Gesetzen geregelten Lauf der Planeten um die Sonne, und der Nebenplaneten um ihre Hauptplaneten, angewendet und die Kräfte bestimmt, durch welche diese Bewegungen hervorgebracht werden. Das \Sp{Newton}'sche Gesetz der allgemeinen Anziehung ist das endliche Resultat dieser Untersuchung. Es würde überflüssig sein, hier in das Einzelne näher einzugehen; nur auf die anderswo vielleicht noch nicht gemachte Bemerkung in \Go{or-1-s43}{§. 43} will ich noch hinweisen, dass nämlich die elliptische Ungleichheit der Planetenbewegung von \Sp{Ptolemäus} sowohl, als von \Sp{Copernicus}, bis auf die erste Potenz der Excentricität richtig dargestellt worden ist.

Den Beschluss dieses Abschnittes bilden die drei für jedes System sich anziehender oder abstossender Körper geltenden Principien der Erhaltung des Schwerpunktes, der Flächen und der lebendigen Kräfte, von denen ich die beiden ersten Principien, sowie auch die mit dem zweiten verbundene Theorie der unveränderlichen Ebene, ohne die sonst hierbei gewöhnliche Infinitesimalrechnung, durch geometrische Betrachtungen zu entwickeln gesucht habe.

Die noch folgenden zwei Abschnitte enthalten den interessantesten Theil der physischen Astronomie, die Theorie der Störungen oder der kleinen von den \Sp{Kepler}'schen Gesetzen sich zeigenden und dadurch erklärbaren Abweichungen, dass jeder Planet nicht bloss von der Sonne und jeder Trabant nicht bloss von seinem Hauptplaneten, sondern zugleich von allen übrigen Körpern des Systems angezogen wird. Ich habe diese Theorie im \Sp{dritten} Abschnitte mit den Störungen des Mondes durch die Sonne eingeleitet, theils deshalb, weil hier, so lange man bei einer ersten Näherung stehen bleibt, fast gar keine Reihenentwickelung erfordert wird, und damit die ganze Rechnung sehr einfach ausfällt; theils, weil die wenigen Störungen des Mondes, sowohl die von dem jedesmaligen Stande desselben abhängigen (Variation, jährliche Gleichung und Evection), als die davon unabhängigen (die vorwärtsgehende Bewegung der Apsiden und die rückgängige der Knoten), als treue Vorbilder von eben so viel verschiedenen Arten von Störungen der Planeten angesehen werden können. Des Mittels, dessen ich mich zur Entwickelung der Störungen bedient habe, ist bereits Erwähnung geschehen. --- Der Umstand, dass bei einem ersten Versuche, die Bewegung der Mondsapsiden zu bestimmen, diese sich nur halb so gross als in der Wirklichkeit findet, wird Veranlassung, etwas Näheres über die Schärfung der Resultate durch Berücksichtigung der anfangs vernachlässigten höheren Potenzen der störenden Masse hinzuzufügen. \NFolio{MB4}{6}Die Anwendung hiervon auf den vorliegenden Fall giebt mir die Apsidenbewegung bis auf den 13ten Theil der wahren richtig.

Im \Sp{vierten} Abschnitte werden die von den ersten Potenzen der störenden Masse, der Excentricitäten und der Neigung abhängigen Störungen, welche die Planeten auf einander ausüben, ganz auf dieselbe Art, wie die Störungen des Mondes durch die Sonne, entwickelt, nur dass ich hier nicht länger Anstand genommen habe, von der Differentialrechnung in ihrer gewöhnlichen Form Gebrauch zu machen. Die etwas grössere Mühe, die vielleicht deshalb und wegen der nöthigen Reihenentwickelungen das Studium dieses Abschnittes dem weniger geübten Leser verursachen mag, wird in den Aufschlüssen, welche diese Rechnungen über die Stabilität unseres Planetensystems und seine pendelartigen Schwingungen im Laufe der Jahrhunderte geben, hinreichende Entschädigung finden. --- Dass die Endresultate, sowohl hinsichtlich der periodischen als der säcularen Störungen, mit den bekannten Formeln im zweiten Buche der \emph{Mécanique céleste} übereinstimmen, braucht nicht besonders bemerkt zu werden.

In einem Anhange sind zwei Aufsätze hinzugefügt worden, welche insofern mit einander in Verbindung stehen, als in ihnen die gestörte Bewegung eines Planeten, als eine vollkommen elliptische mit sich stetig ändernden Elementen, betrachtet wird. Mit Hülfe dieser Betrachtungsweise, deren sich, wie bekannt, zuerst \Sp{Euler} bedient hat, und mit Anwendung des von \Sp{Lagrange} erfundenen unter dem Namen der störenden Function bekannten Kunstgriffes, wird im ersten Aufsatze das schöne Theorem \Sp{Lagrange}'s von der Unveränderlichkeit der grossen Axen bewiesen.

Der zweite Aufsatz sucht von der Berechnung der sogenannten speciellen Störungen, als wovon hauptsächlich bei den sehr excentrischen und unter allen Winkeln gegen die Ekliptik geneigten Kometenbahnen Gebrauch gemacht wird, einen allgemeinen Begriff zu geben.

Den damit zusammenhängenden am Schlusse hingestellten Satz, welcher die Verrückung des Mittelpunktes der Bahn und damit die Aenderung ihrer Elemente erkennen lässt, wenn der Planet einen fremdartigen kleinen Stoss erhält, diesen Satz fand ich, als ich bei Lesung der kleinen, aber inhaltsreichen und geistvollen Schrift \Sp{Airy}'s: \emph{Gravitation}\Fn{Der vollständigere Titel ist: \emph{Gravitation, an elementary explanation of the principal perturbations in the solar system \ldots{} London} 1834. Durch K. L. v. \Sp{Littrow} ist hiervon eine deutsche Uebersetzung besorgt worden: \emph{Airy's populäre physische Astronomie \ldots{} Stuttgart} 1839.} die darin auf ganz populäre Weise bestimmten Aenderungen, \NFolio{MB4}{7}welche die Elemente des gestörten Planeten, nach Verschiedenheit seines Bahnortes und der Richtung der störenden Kraft, erleiden, mit einander verglich und sie in Einem Resultate zusammenzufassen suchte.

Wie ich bei dieser Gelegenheit noch bemerken möchte, scheint durch die \Sp{Airy}'sche Schrift der Wunsch in Erfüllung gegangen zu sein, welchen der \Sp{Freiherr von Lindenau} bereits im Jahre 1815 in der von ihm in Vereinigung mit \Sp{Bohnenberger} herausgegebenen \emph{Zeitschrift für Astronomie}\Fn{I. Band, Seite 33 und 34.} ausgesprochen hat, »dass nämlich, obschon das Detail der Störungs-Entwickelungen anders als analytisch-numerisch nicht geschehen könne, doch der Gang der Untersuchung, hervorspringende Resultate, und das Bezeichnen der Punkte, wo die Wirkungen ein Grösstes werden, Sache des Raisonnements und der Construction sein sollte, \ldots{} und dass es daher der Beurtheilung der Geometer anheim gegeben sein möchte, ob sich nicht für die möglichen Combinationen der Lage zweier Planeten Constructionen ersinnen liessen, welche eine Uebersicht der Hauptmomente ihrer gegenseitigen Störungen gewährten.«

In der That hat \Sp{Airy} in der genannten Schrift die Störungen ohne allen Calcul, bloss durch einfache auf das Princip der Variation der Elemente gegründete Betrachtungen, erklärt und damit seinen Lesern eine Einsicht in den Mechanismus des Ganzen verschafft, welche der in anderer Beziehung allerdings bei Weitem überlegenere Calcul nicht zu gewähren vermag.

Auch im vorliegenden Buche habe ich in einigen besonders einfachen Fällen, von vorher durch Rechnung gefundenen Störungen die Nothwendigkeit ihres Vorhandenseins und ihre allgemeine Beschaffenheit durch blosse Betrachtung der Natur der störenden Kraft darzuthun gesucht; auch ist dahin noch die am Schlusse des Ganzen mit Hülfe des vorhin gedachten Satzes untersuchte Bewegung eines Planeten in einem widerstehenden Mittel zu rechnen. Mehreres dieser Art hinzuzufügen war gegen den Plan des Buches.

\NFolio{MB4}{8}\Head{\HeadMark{1-h23}{Inhalt. Erster Abschnitt. Die Grundlehren der Dynamik. Erstes Kapitel. Von der Bewegung der Punkte}Inhalt.\NL Erster Abschnitt.\NL Die Grundlehren der Dynamik.\NL Erstes Kapitel.\NL Von der Bewegung der Punkte.}
\Go{or-1-s1}{§. 1}. Sätze, die gegenseitige Lage von Punkten betreffend. --- \Go{or-1-s2}{§. 2}. Zusammensetzung gerader Linien. --- \Go{or-1-s3}{§. 3}. Zerlegung einer geraden Linie in zwei oder mehrere; bestimmte hierbei mögliche Aufgaben. --- \Go{or-1-s4}{§. 4}. Erklärungen und Sätze, die gegenseitige Bewegung von Punkten betreffend. \Go{or-1-s5}{§. 5}. Zusammensetzung von zwei und --- \Go{or-1-s6}{§. 6}. mehreren Bewegungen. --- \Go{or-1-s7}{§. 7}. Zerlegung einer Bewegung in zwei oder mehrere.

\Sp{Von der Geschwindigkeit.} \Go{or-1-s8}{§§. 8}. \Go{or-1-s9}{9}. Bestimmung der Geschwindigkeit bei sich gleichförmig und geradlinig bewegenden Punkten; --- \Go{or-1-s10}{§. 10}. bei einer ungleichförmigen Bewegung. --- Von der gleichförmig beschleunigten Bewegung. --- \Go{or-1-s11}{§. 11}. Bestimmung der Geschwindigkeit bei einer mit der Zeit sich ändernden Grösse überhaupt. Erste Sätze der Fluxionen- oder Differentialrechnung. --- \Go{or-1-s12}{§. 12}. Die Geschwindigkeit betreffende Sätze bei Zusammensetzung, Zerlegung und Projection von Bewegungen. --- \Go{or-1-s13}{§. 13}. Wie von der Geschwindigkeit eines sich bewegenden Punktes auf seine Bewegung selbst geschlossen werden kann. --- \Go{or-1-s14}{§. 14}. Projection einer gleichförmigen Kreisbewegung auf einen Durchmesser des Kreises.

\Head{\HeadMark{1-h26}{Zweites Kapitel. Von den Wirkungen der Kräfte}Zweites Kapitel.\NL Von den Wirkungen der Kräfte.}
\Go{or-1-s15}{§. 15}. Ueber die Natur der nun folgenden Untersuchungen. Gesetz der Trägheit. --- \Go{or-1-s16}{§. 16}. Aus der Statik entlehnte Definitionen und Sätze. --- \Go{or-1-s17}{§. 17}. Dynamischer Grundsatz. --- \Go{or-1-s18}{§§. 18}. \Go{or-1-s19}{19}. Folgerungen aus demselben bei stossweise wirkenden Kräften. --- \Go{or-1-s20}{§§. 20}. \Go{or-1-s21}{21}. Von beschleunigenden Kräften, insbesondere bei der geradlinigen Bewegung; --- \Go{or-1-s22}{§. 22}. bei der krummlinigen. Ausdruck der beschleunigenden Kraft durch die Geschwindigkeit, mit welcher sich die Geschwindigkeit des sich bewegenden Körpers ändert. --- \Go{or-1-s23}{§. 23}. Kraft bei einer gleichförmigen Kreisbewegung; bei einer gleichförmigen Bewegung überhaupt; Normalkraft, Tangentialkraft; allgemeiner Satz. --- \Go{or-1-s24}{§. 24}. Die Kraft betreffende Sätze bei Zusammensetzung, Zerlegung und Projection von Bewegungen. Beispiel einer elliptischen Bewegung, bei welcher der vom Mittelpunkte der Ellipse ausgehende Radius der Zeit proportionale Flächen überstreicht. --- \Go{or-1-s25}{§. 25}. Wie \NFolio{MB4}{9}aus der einen Körper beschleunigenden Kraft rückwärts seine Bewegung bestimmt werden kann. Anwendung hiervon auf den Fall, wenn die Kraft dem Abstande des Körpers von einem festen Punkte proportional ist. --- \Go{or-1-s26}{§. 26}. Hieraus abgeleitete Theorie des einfachen Pendels. --- \Go{or-1-s27}{§. 27}. Parabolische Bewegung eines Körpers, wenn die ihn beschleunigende Kraft ihre Richtung und Grösse nicht ändert. Merkwürdige dabei stattfindende Relationen.

\Head{\HeadMark{1-h28}{Drittes Kapitel. Theorie der epicyklischen Bewegung}Drittes Kapitel.\NL Theorie der epicyklischen Bewegung.}
\Go{or-1-s28}{§§. 28}--\Go{or-1-s30}{30}. Begriff der epicyklischen Bewegung. Formeln für die rechtwinkligen Coordinaten eines sich epicyklisch in einer Ebene bewegenden Körpers und für die Kräfte, welche diese Bewegung hervorbringen. --- \Go{or-1-s31}{§§. 31}. \Go{or-1-s32}{32}. Transformation dieser Formeln bei Anwendung von Polarcoordinaten. --- \Go{or-1-s33}{§§. 33}. \Go{or-1-s34}{34}. Näherungsformeln für den Fall, wenn die Bewegung sehr nahe kreis- und gleichförmig ist. Geometrische Erörterungen. --- \Go{or-1-s35}{§. 35}. Formeln für die Geschwindigkeiten, mit denen sich die Polarcoordinaten ändern, für die Flächengeschwindigkeit des Radius und für die Geschwindigkeit des sich bewegenden Körpers selbst. --- \Go{or-1-s36}{§. 36}. Streng richtige Formeln für die Kräfte, durch welche eine durch Polarcoordinaten gegebene Bewegung in einer Ebene hervorgebracht wird. --- \Go{or-1-s37}{§. 37}. Einfache Relation zwischen der auf dem Radius perpendikularen Kraft und der Geschwindigkeit der Flächengeschwindigkeit. Betrachtung des Falles, wenn die Geschwindigkeit der Flächengeschwindigkeit Null ist, und folglich der Radius der Zeit proportionale Flächen beschreibt. Geometrischer Beweis der Formeln in \Go{or-1-s36}{§. 36}. --- \Go{or-1-s38}{§. 38}. Bestimmung der Kräfte bei einem sich nicht in einer Ebene bewegenden Körper.

\ShortRule
\Head{\HeadMark{1-h31}{Zweiter Abschnitt. Von den Kräften, durch welche die Bewegungen der Himmelskörper hervorgebracht werden. Erstes Kapitel. Von der elliptischen Bewegung der Planeten}Zweiter Abschnitt.\NL Von den Kräften, durch welche die Bewegungen der Himmelskörper hervorgebracht werden.\NL Erstes Kapitel.\NL Von der elliptischen Bewegung der Planeten.}
\Go{or-1-s39}{§. 39}. Die drei \Sp{Kepler}'schen Gesetze. --- \Go{or-1-s40}{§§. 40}. \Go{or-1-s41}{41}. Erklärung von Kunstausdrücken. --- \Go{or-1-s42}{§. 42}. Geringe Excentricität der Planetenbahnen. --- \Go{or-1-s43}{§§. 43}--\Go{or-1-s45}{45}. Polarcoordinaten eines Planeten in seiner Bahnebene, wenn bloss die erste Potenz der Excentricität berücksichtigt wird. Mit dieser Genauigkeit ist die Planetenbewegung bereits von \Sp{Ptolemäus} und \Sp{Copernicus} dargestellt worden. Relation zwischen der mittleren Entfernung und der mittleren Bewegung. --- \Go{or-1-s46}{§. 46}. Kleinheit der gegenseitigen Neigung der Bahnebenen. --- \Go{or-1-s47}{§§. 47}. \Go{or-1-s48}{48}. Formeln zur Berechnung der drei Polarcoordinaten eines Planeten im Raume: Länge, Breite und Radius Vector. Hierzu hat man sechs Stücke, die Elemente der Bewegung, zu wissen nöthig. Reduction der Länge eines Planeten in seiner Bahn auf die Grundebene.

\Go{or-1-s49}{§. 49}. Die vollkommene elliptische Bewegung betreffende Formeln und \NFolio{MB4}{10}Sätze. Polargleichung der Ellipse. --- \Go{or-1-s50}{§. 50}. Aus der wahren Anomalie die mittlere zu finden. --- \Go{or-1-s51}{§. 51}. Das umgekehrte Problem; Lösung desselben durch Reihen. --- \Go{or-1-s52}{§. 52}. Bestimmung der Geschwindigkeiten der veränderlichen Grössen, welche bei der Bewegung eines Planeten in Betracht kommen. --- \Go{or-1-s53}{§. 53}. Die sechs Elemente der Bewegung eines Planeten zu finden, wenn für einen gewissen Zeitpunkt sein Ort und seine Geschwindigkeit gegeben sind.

\Head{\HeadMark{1-h34}{Zweites Kapitel. Bestimmung der Kräfte, durch welche die elliptische Bewegung der Planeten erzeugt wird}Zweites Kapitel.\NL Bestimmung der Kräfte, durch welche die elliptische Bewegung der Planeten erzeugt wird.}
\Go{or-1-s54}{§. 54}. Bestimmung dieser Kräfte unter der Voraussetzung, dass die Planetenbahnen Kreise sind, in deren Mitte sich die Sonne befindet. --- \Go{or-1-s55}{§. 55}. Bestimmung der Kräfte bei der elliptischen Bewegung und bei der Bewegung in einem Kegelschnitte überhaupt. Umgekehrte Folgerung. --- \Go{or-1-s56}{§. 56}. Einige Planeten werden von Trabanten begleitet, welche in ihren Bewegungen um erstere gleichfalls die Kepler'schen Gesetze befolgen. --- \Go{or-1-s57}{§. 57}. Bestimmung der auf die Trabanten wirkenden Kräfte.

\Head{\HeadMark{1-h36}{Drittes Kapitel. Von der allgemeinen Anziehungskraft}Drittes Kapitel.\NL Von der allgemeinen Anziehungskraft.}
\Go{or-1-s58}{§. 58}. Anziehende Kraft der Sonne und der von Trabanten begleiteten Planeten, geschlossen aus den Bewegungen der um sie laufenden Körper. --- \Go{or-1-s59}{§. 59}. Bei zwei Körpern kann nie eine bloss einseitige Bewegung stattfinden, sondern sie ist immer gegenseitig. --- \Go{or-1-s60}{§. 60}. Nicht je zwei Körper werden durch Kräfte, welche nach der Definition in der Statik einander gleich sind, auch in gleiche Geschwindigkeiten versetzt. --- \Go{or-1-s61}{§. 61}. Entstehung des Begriffs der Masse. Unterschied zwischen beschleunigender und bewegender Kraft; Anwendung hiervon auf einander anziehende Körper. --- \Go{or-1-s62}{§. 62}. Je zwei Himmelskörper ziehen einander an; Gesetz, nach welchem dieses geschieht. --- \Go{or-1-s63}{§. 63}. Die Kraft, mit welcher ein Himmelskörper den anderen anzieht, erstreckt sich auf alle einzelnen Theilchen der Körper. Auch je zwei Theilchen desselben Körpers ziehen einander an. --- \Go{or-1-s64}{§. 64}. Von \Sp{Newton} entdecktes Gesetz der allgemeinen Anziehung.

\Head{\HeadMark{1-h38}{Viertes Kapitel. Nächste Folgen aus dem Gesetze der allgemeinen Anziehung}Viertes Kapitel.\NL Nächste Folgen aus dem Gesetze der allgemeinen Anziehung.}
\Go{or-1-s65}{§. 65}. Proportion zwischen mittleren Entfernungen, Umlaufszeiten und Massen von verschiedenen Paaren sich um einander bewegender Körper. --- \Go{or-1-s66}{§ 66}. Anwendung dieser Proportion, um für diejenigen Körper des Planetensystems, welche Begleiter haben, das Verhältniss zwischen ihren Massen zu finden. Berechnung der Massen der Erde und des Jupiter im Verhältnisse zur Sonnenmasse. Angabe der übrigen Planetenmassen. --- \Go{or-1-s67}{§. 67}. Von der Dichtigkeit. --- \Go{or-1-s68}{§. 68}. Dichtigkeiten der Sonne und der Planeten im Verhältnisse zur Dichtigkeit der Erde. Neueste Bestimmung der Masse und der Dichtigkeit des Merkur.

\Go{or-1-s69}{§. 69}. Anziehung einer materiellen gleichförmig dichten Kugelfläche auf einen ausser ihr gelegenen materiellen Punkt. --- \Go{or-1-s70}{§. 70}. Zusätze. Die \NFolio{MB4}{11}Anziehung der Kugelfläche auf einen irgendwo innerhalb derselben befindlichen Punkt ist Null. --- \Go{or-1-s71}{§. 71}. Anziehung einer Kugel, welche in gleicher Entfernung von ihrem Mittelpunkte gleiche Dichtigkeit hat, auf einen ausserhalb derselben gelegenen Punkt. Gegenseitige Anziehung zweier solcher Kugeln. Anwendung hiervon auf die Himmelskörper. --- \Go{or-1-s72}{§. 72}. Berechnung des Fallraumes eines Körpers auf der Oberfläche der Erde aus der Bewegung des Mondes. Uebereinstimmung des Resultates mit dem unmittelbar beobachteten Fallraume. Allgemeine Schwere. Fallräume und Gewichte von Körpern auf den Oberflächen des Mondes und der Sonne.

\Head{\HeadMark{1-h41}{Fünftes Kapitel. Allgemeine Gesetze der Bewegung bei einem System sich anziehender Körper}Fünftes Kapitel.\NL Allgemeine Gesetze der Bewegung bei einem System sich anziehender Körper.}
\Go{or-1-s73}{§. 73}. Einleitung. --- I. \Sp{Das Princip der Erhaltung des Schwerpunktes.} \Go{or-1-s74}{§. 74}. Vom Mittelpunkte eines Systems von Punkten. Haupteigenschaften desselben. --- \Go{or-1-s75}{§. 75}. Methoden den Mittelpunkt zu bestimmen; Eigenschaft desselben in Bezug auf Projectionen. --- \Go{or-1-s76}{§. 76}. Bewegung des Mittelpunktes bei einem System sich bewegender Punkte; Abhängigkeit der Geschwindigkeit des ersteren und der ihn beschleunigenden Kraft von den Geschwindigkeiten der letzteren und den sie beschleunigenden Kräften. --- \Go{or-1-s77}{§. 77}. Zusätze von Vervielfachung der Bewegungen; von einander ähnlichen Bewegungen. Wie auf den Begriff der Bewegung die vier Species der Rechenkunst angewendet werden können. --- \Go{or-1-s78}{§. 78}. Uebergang vom Mittelpunkte zum Schwerpunkte. Schwerpunkt eines einzelnen Körpers. Methoden den Schwerpunkt eines Systems von Körpern zu finden. --- \Go{or-1-s79}{§. 79}. Bewegung des Schwerpunktes bei einem System sich bewegender Körper, und insonderheit bei einem System, auf dessen Körper bloss ihre gegenseitigen Anziehungen wirken; allgemeines Princip. Anwendung auf das Planetensystem. --- \Go{or-1-s80}{§§. 80}. \Go{or-1-s81}{81}. Erläuterung des Princips vom Schwerpunkte an einem System von nur zwei Körpern; hieraus gefolgerte Grundeigenschaften des hyperbolischen Paraboloids.

II. \Sp{Das Princip der Erhaltung der Flächen.} \Go{or-1-s82}{§§. 82}. \Go{or-1-s83}{83}. Entwickelung des Princips bei einem System von zwei und --- \Go{or-1-s84}{§. 84}. mehreren sich in einer Ebene bewegenden und einander anziehenden Körpern; --- \Go{or-1-s85}{§. 85}. bei einem System sich anziehender Körper im Raume überhaupt. --- \Go{or-1-s86}{§. 86}. Kurzer Ausdruck des Princips durch Einführung des Begriffs des Moments. Wie das Moment eines Systems sich bewegender Körper sich ändert, wenn der Punkt, oder --- \Go{or-1-s87}{§. 87}. die Ebene, worauf man das System bezieht, geändert wird. Zusammensetzung von Flächen. --- \Go{or-1-s88}{§. 88}. Unveränderliche Ebene des Systems, wenn der Schwerpunkt desselben ruht; --- \Go{or-1-s89}{§. 89}. wenn er sich bewegt. Lage der unveränderlichen Ebene des Planetensystems. --- \Go{or-1-s90}{§. 90}. Bestimmung der unveränderlichen Ebene eines Systems aus den relativen Bewegungen seiner Körper.

III. \Sp{Das Princip der Erhaltung der lebendigen Kräfte.} \Go{or-1-s91}{§. 91}. Erklärung des Princips; Beweis desselben bei einem System von nur zwei sich anziehenden Körpern. Zusatz, die Ausdehnung des Princips auf ein System von mehreren Körpern betreffend.

\ShortRule
\NFolio{MB4}{12}\Head{\HeadMark{1-h46}{Dritter Abschnitt. Von den Störungen des Mondes durch die Sonne. Erstes Kapitel. Das Problem der drei Körper}Dritter Abschnitt.\NL Von den Störungen des Mondes durch die Sonne.\NL Erstes Kapitel.\NL Das Problem der drei Körper.}
\Go{or-1-s92}{§. 92}. Von Störungen im Allgemeinen. --- \Go{or-1-s93}{§. 93}. Bei jeder die Störungen betreffenden Aufgabe kommen zum wenigsten drei einander anziehende Körper in Betracht. --- \Go{or-1-s94}{§. 94}. Bestimmung der Kräfte, durch welche die Bewegung des einen der drei Körper in Bezug auf einen der beiden übrigen erzeugt wird. --- \Go{or-1-s95}{§§. 95}. \Go{or-1-s96}{96}. Reduction dieser Kräfte auf drei rechtwinklig coordinirte Kräfte. --- \Go{or-1-s97}{§. 97}. Uebergang zur Mondstheorie.

\Head{\HeadMark{1-h48}{Zweites Kapitel. Von den Kräften, durch welche die Bewegung des Mondes um die Erde gestört wird}Zweites Kapitel.\NL Von den Kräften, durch welche die Bewegung des Mondes um die Erde gestört wird.}
\Go{or-1-s98}{§. 98}. Die Störungen des Mondes werden fast ausschliesslich durch die Sonne hervorgebracht. Warum dieselben, ungeachtet der sehr grossen Masse der Sonne, doch nicht allzubedeutend sein können. --- \Go{or-1-s99}{§. 99}. Entwickelung der Ausdrücke für die drei rechtwinklig coordinirten, den Mond störenden Kräfte. --- \Go{or-1-s100}{§. 100}. Ueber die verschiedenen Ordnungen der in diesen Ausdrücken vorkommenden Zahlen. --- \Go{or-1-s101}{§. 101}. Grösse und Richtung der den Mond in seiner Bahnebene störenden Kraft, nach Maassgabe seines Standes gegen die Sonne. --- \Go{or-1-s102}{§. 102}. Wie durch die Störung die mittlere Entfernung und die mittlere Bewegung des Mondes geändert wird. --- \Go{or-1-s103}{§. 103}. Herleitung der in \Go{or-1-s101}{§. 101} erhaltenen Resultate aus geometrischen Betrachtungen.

\Head{\HeadMark{1-h50}{Drittes Kapitel. Von den vorzüglichsten Störungen des Mondlaufs und insbesondere von der Variation}Drittes Kapitel.\NL Von den vorzüglichsten Störungen des Mondlaufs und insbesondere von der Variation.}
\Go{or-1-s104}{§. 104}. Ungefähre Angabe der Methode, nach welcher die Störungen im Folgenden entwickelt werden sollen. --- \Go{or-1-s105}{§§. 105}. \Go{or-1-s106}{106}. Entwickelung der Störungen des Radius Vector und der Länge des Mondes, wenn die Excentricitäten der Monds- und der Sonnenbahn unberücksichtigt gelassen werden. --- \Go{or-1-s107}{§. 107}. Nähere Betrachtung der erhaltenen Störungen. --- \Go{or-1-s108}{§. 108}. Wie man sich von diesen Resultaten im Allgemeinen auch ohne Rechnung überzeugen kann. --- \Go{or-1-s109}{§. 109}. Störungsgleichungen; Coefficient, Argument und Periode einer Gleichung. Die jetzt gefundene Gleichung der Länge heisst die Variation. --- \Go{or-1-s110}{§. 110}. Aus der Gleichung des Radius Vector abgeleitete Gleichung der Horizontalparallaxe. --- \Go{or-1-s111}{§. 111}. Angabe der von den Excentricitäten unabhängigen Gleichungen nach \Sp{Damoiseau}. Die parallaktische Gleichung.

\Head{\HeadMark{1-h52}{Viertes Kapitel. Von der jährlichen Gleichung}Viertes Kapitel.\NL Von der jährlichen Gleichung.}
\Go{or-1-s112}{§. 112}. Allgemeine Formeln, um aus den in der Bahnebene störenden Kräften die gestörte Bewegung selbst zu finden. --- \Go{or-1-s113}{§§. 113}. \Go{or-1-s114}{114}. Anwendung \NFolio{MB4}{13}dieser Formeln auf Entwickelung der von der Excentricität der Sonnenbahn herrührenden Störungen. --- \Go{or-1-s115}{§. 115}. Die beträchtlichste unter ihnen heisst die jährliche Gleichung. Wie diese Gleichung sich in der Bewegung des Mondes zu erkennen giebt. --- \Go{or-1-s116}{§. 116}. Erklärung dieser Erscheinung im Allgemeinen.

\Head{\HeadMark{1-h54}{Fünftes Kapitel. Von der Evection}Fünftes Kapitel.\NL Von der Evection.}
\Go{or-1-s117}{§. 117}. Einleitende Bemerkungen. --- \Go{or-1-s118}{§§. 118}--\Go{or-1-s121}{121}. Entwickelung der periodischen Störungen, welche in der Excentricität der Mondsbahn ihren Grund haben. Hierbei kann man nicht mehr von den Näherungsformeln in \Go{or-1-s112}{§. 112}. Gebrauch machen, sondern muss zu den streng gültigen in \Go{or-1-s36}{§. 36}. zurückgehen. --- \Go{or-1-s122}{§. 122}. Die grösste unter den erhaltenen Störungen wird die Evection genannt; Wirkungsart derselben; ihre Entdeckung durch \Sp{Ptolemäus}. --- \Go{or-1-s123}{§. 123}. Die Evection lässt sich als eine zweite Mittelpunktsgleichung ansehen und hiernach --- \Go{or-1-s124}{§. 124}. durch eine kreisförmige Bewegung des Mittelpunkts der Mondsbahn erklären.

\Head{\HeadMark{1-h56}{Sechstes Kapitel. Von dem Vorwärtsgehen der Apsiden der Mondsbahn}Sechstes Kapitel.\NL Von dem Vorwärtsgehen der Apsiden der Mondsbahn.}
\Go{or-1-s125}{§. 125}. Zu Folge der im vorigen Kapitel erhaltenen Störungsglieder, welche die mittlere Anomalie des Mondes zum Argumente haben, müssen der Radius Vector und die Länge des Mondes mit verschiedenen Excentricitäten berechnet werden. Eine in denselben Gliedern noch vorkommende Constante lässt auf ein Vorwärtsgehen der Apsiden schliessen. --- \Go{or-1-s126}{§. 126}. Eigenthümliche Art, auf welche sich diese zwei Ergebnisse vereinigt darstellen lassen. --- \Go{or-1-s127}{§. 127}. \Sp{Newton}'s Verfahren die Apsidenbewegung zu bestimmen.

\Go{or-1-s128}{§. 128}. Die jetzt gefundene Apsidenbewegung ist nur halb so gross, als in der Wirklichkeit; Geschichtliches. --- \Go{or-1-s129}{§. 129}. Wie die Störungsglieder höherer Ordnungen aus den schon entwickelten der vorhergehenden niederern Ordnungen gefunden werden können. --- \Go{or-1-s130}{§§. 130}. \Go{or-1-s131}{131}. Anwendung hiervon, um die Grösse der Apsidenbewegung durch Rücksichtnahme auf die Evection zu verbessern. Nahe Uebereinstimmung des Resultats mit der Natur.

\Head{\HeadMark{1-h59}{Siebentes Kapitel. Von der Säculargleichung des Mondes}Siebentes Kapitel.\NL Von der Säculargleichung des Mondes.}
\Go{or-1-s132}{§. 132}. Sie besteht in einer Beschleunigung der mittleren Bewegung des Mondes und hat in der sich vermindernden Excentricität der Erdbahn ihren Grund. --- \Go{or-1-s133}{§. 133}. Analytische und numerische Entwickelung dieser Gleichung. --- \Go{or-1-s134}{§. 134}. Veranschaulichung ihrer Wirkung. Die jetzige Beschleunigung wird einst in eine Verzögerung übergehen. Aehnliche Säculargleichungen in Bezug auf die Bewegung der Apsiden und der Knoten des Mondes.

\Head{\HeadMark{1-h61}{Achtes Kapitel. Von den Störungen der Breite des Mondes}Achtes Kapitel.\NL Von den Störungen der Breite des Mondes.}
\Go{or-1-s135}{§. 135}. Wirkungsart der auf der Bahnebene perpendikularen Kraft. --- \Go{or-1-s136}{§. 136}. Bestimmung der auf der mittleren Ebene der Mondsbahn perpendikularen \NFolio{MB4}{14}Kraft. --- \Go{or-1-s137}{§. 137}. Untersuchung der dadurch bewirkten Breite oder Ablenkung des Mondes von der mittleren Ebene. --- \Go{or-1-s138}{§§. 138}. \Go{or-1-s139}{139}. Periodische Aenderung dieser Breite, während die Knotenlinie der mittleren Ebene mit der Ekliptik, bei unveränderter Neigung beider Ebenen, sich in der Ekliptik gleichförmig rückwärts dreht. --- \Go{or-1-s140}{§. 140}. Breite des Mondes in Bezug auf die Ekliptik. --- \Go{or-1-s141}{§. 141}. Die Ursache der Knotenbewegung erklärt sich am einfachsten, wenn man die Bewegung des Mondes auf die Ekliptik unmittelbar bezieht. --- \Go{or-1-s142}{§. 142}. Wie die periodische Breitenstörung durch periodische Aenderungen der Neigung und der Knotenlänge erklärt, und diese Aenderungen durch eine kreisförmige Bewegung der Pole der Mondsbahn dargestellt werden können.

\Head{\HeadMark{1-h63}{Neuntes Kapitel. Von der Bestimmung der Elemente der Mondsbewegung}Neuntes Kapitel.\NL Von der Bestimmung der Elemente der Mondsbewegung.}
\Go{or-1-s143}{§. 143}. Einleitung. --- \Go{or-1-s144}{§. 144}. Zusammenstellung der Gründe für die Richtigkeit der im Bisherigen für die gestörte Mondsbewegung entwickelten Formeln. --- \Go{or-1-s145}{§. 145}. Methode, nach welcher die Elemente der gestörten Bewegung bestimmt werden können. --- \Go{or-1-s146}{§. 146}. Hinzuzufügende Bemerkungen. --- \Go{or-1-s147}{§. 147}. Die Länge des Perihels und die Länge der Knoten ausgenommen, sind alle übrigen Elemente constant. --- \Go{or-1-s148}{§. 148}. Kurze Uebersicht der vorzüglichsten bisher erschienenen Tafeln und Theorieen des Mondes. --- \Go{or-1-s149}{§. 149}. Angabe der Elemente und der vorzüglicheren Gleichungen der Mondsbewegung nach \Sp{Damoiseau}. Anmerkung über die Gleichungen, welche von der abgeplatteten Gestalt der Erde herrühren.

\ShortRule
\Head{\HeadMark{1-h66}{Vierter Abschnitt. Von den gegenseitigen Störungen der Planeten. Erstes Kapitel. Von den Störungen, welche von den Excentricitäten und der Neigung unabhängig sind}Vierter Abschnitt.\NL Von den gegenseitigen Störungen der Planeten.\NL Erstes Kapitel.\NL Von den Störungen, welche von den Excentricitäten und der Neigung unabhängig sind.}
\Go{or-1-s150}{§. 150}. Das Verfahren, um die Planetenstörungen zu berechnen, wird dasselbe sein, welches im Vorhergehenden beim Monde angewendet wurde. --- \Go{or-1-s151}{§§. 151}. \Go{or-1-s152}{152}. Formeln für die auf den gestörten Planeten wirkenden Kräfte. --- \Go{or-1-s153}{§. 153}. Gestaltung dieser Formeln, wenn die Excentricitäten unberücksichtigt gelassen werden. --- \Go{or-1-s154}{§. 154}. Entwickelung einer negativen Potenz der gegenseitigen Entfernung zweier Planeten in eine Reihe, welche nach den Cosinus der Vielfachen des Längenunterschiedes beider Planeten fortgeht. --- \Go{or-1-s155}{§. 155}. Einzuschaltende goniometrische Formeln und Sätze. --- \Go{or-1-s156}{§. 156}. Gesetz, nach welchem die Coefficienten jener Reihe im Allgemeinen und --- \Go{or-1-s157}{§. 157}. in den speciellen hier zu beachtenden Fällen von einander abhängen. Bestimmung der Differentialquotienten der Coefficienten. --- \Go{or-1-s158}{§. 158}. Darstellung der störenden Kräfte mit Hülfe der entwickelten Reihen; die von den Excentricitäten unabhängigen Störungen des Radius Vector und der Länge, aus diesen Reihen mit Anwendung der Formeln in \Go{or-1-s112}{§. 112} abgeleitet.

\NFolio{MB4}{15}\Head{\HeadMark{1-h68}{Zweites Kapitel. Entwickelung der von den Excentricitäten und der Neigung abhängigen Störungen}Zweites Kapitel.\NL Entwickelung der von den Excentricitäten und der Neigung abhängigen Störungen.}
\Go{or-1-s159}{§§. 159}--\Go{or-1-s161}{161}. Die von den Excentricitäten des gestörten und des störenden Planeten abhängigen periodischen Störungen, mittelst der Formeln in \Go{or-1-s36}{§. 36} entwickelt. --- \Go{or-1-s162}{§. 162}. Entwickelung der periodischen Breitenstörungen. --- \Go{or-1-s163}{§. 163}. Wie die auf einen Planeten von zwei oder mehreren anderen gleichzeitig ausgeübte Störung zu berechnen ist.

\Head{\HeadMark{1-h70}{Drittes Kapitel. Theorie der Säcularstörungen}Drittes Kapitel.\NL Theorie der Säcularstörungen.}
\Go{or-1-s164}{§§. 164}. \Go{or-1-s165}{165}. Unbestimmbarkeit der Coefficienten der Anfangsglieder in den für die Coordinaten des Planeten vorhin erhaltenen Reihen. Die Unbestimmbarkeit wird beim Radius Vector und der Länge aufgehoben, wenn man die Länge des Perihels und die Excentricität veränderlich annimmt. Geschwindigkeit dieser Aenderungen. --- \Go{or-1-s166}{§. 166}. Unterschied zwischen den Excentricitäten und den Längen des Perihels, mit denen das eine Mal der Radius Vector, das andere Mal die Länge des Planeten zu berechnen ist. --- \Go{or-1-s167}{§. 167}. Zur Bestimmung des Anfangsgliedes für die Breite wird angenommen, dass sich die Bahnebene des gestörten Planeten an der des störenden unter constanter Neigung gleichförmig fortbewegt. Geschwindigkeit dieser Bewegung. --- \Go{or-1-s168}{§. 168}. Geschwindigkeiten, mit denen sich die Neigung und die Knotenlänge in Bezug auf eine beliebig angenommene feste Ebene ändern. --- \Go{or-1-s169}{§. 169}. Säculare Störungen im Gegensatze zu den periodischen. Die Säcularstörung der mittleren Entfernung ist Null. Inwiefern der mittleren Länge in der Epoche eine säculare Aenderung beigelegt werden kann. --- \Go{or-1-s170}{§§. 170}. \Go{or-1-s171}{171}. Säculare Bewegung der Pole der Bahnen zweier sich störenden Planeten, aus einer geometrischen Betrachtung hergeleitet. --- \Go{or-1-s172}{§. 172}. Analytische Entwickelung dieser Bewegung. --- \Go{or-1-s173}{§. 173}. Anwendung der Formeln auf Jupiter und Saturn. --- \Go{or-1-s174}{§. 174}. Die Säcularänderungen der Excentricitäten und der Perihelien zweier sich störenden Planeten, durch eine ähnliche Analysis entwickelt. --- \Go{or-1-s175}{§. 175}. Anwendung auf Jupiter und Saturn. Bewegung der Mittelpunkte ihrer Bahnen. --- \Go{or-1-s176}{§. 176}. Merkwürdige Relation zwischen den Quadraten der Excentricitäten aller Planeten. --- \Go{or-1-s177}{§. 177}. Aehnliche Relation zwischen den Quadraten der Neigungen; hierin ist zugleich der Satz von der unveränderlichen Ebene begriffen.

\Head{\HeadMark{1-h72}{Viertes Kapitel. Von der Stabilität des Planetensystems}Viertes Kapitel.\NL Von der Stabilität des Planetensystems.}
\Go{or-1-s178}{§. 178}. Sie beruht auf der Unveränderlichkeit der mittleren Entfernungen und auf der fortwährenden Kleinheit der Excentricitäten und der Neigungen der Bahnen gegen die unveränderliche Ebene. Die Fortdauer dieser Kleinheit hat darin ihren Grund, dass alle Planeten sich nach einerlei Richtung um die Sonne bewegen. --- \Go{or-1-s179}{§. 179}. Warum keine periodische Störung einen allzugrossen Werth erreichen kann. --- \Go{or-1-s180}{§. 180}. Die grossen Gleichungen Jupiters und Saturns nach \Sp{Bouvard}. --- \Go{or-1-s181}{§. 181}. Beweis, dass \NFolio{MB4}{16}durch die Wechselwirkung zweier Planeten die mittlere Bewegung des einen sich verringert, wenn die des anderen grösser wird, und umgekehrt. Näherungsweise ausgedrücktes Verhältniss zwischen den Coefficienten der grossen Gleichungen Jupiters und Saturns. --- \Go{or-1-s182}{§. 182}. Störungen von langer Dauer bei anderen Planetenpaaren. --- \Go{or-1-s183}{§. 183}. Bestimmung der Elemente eines gestörten Planeten.

\ShortRule
\Head{\HeadMark{1-h75}{Anhang. I. Beweis der Unveränderlichkeit der mittleren Entfernungen, nach Lagrange}Anhang.\NL I. Beweis der Unveränderlichkeit der mittleren Entfernungen, nach Lagrange.}
Aenderung der Elemente der elliptischen Bewegung eines Planeten, wenn seine Geschwindigkeit durch einen Stoss geändert wird. --- Die gestörte Bewegung kann man sich als eine elliptische vorstellen, deren Elemente sich fortwährend ändern. --- \Sp{Lagrange}'s Verfahren, um die nach einer beliebigen Richtung geschätzte störende Kraft zu finden. Die störende Function; Entwickelung derselben. Die hieraus gefolgerte Geschwindigkeit, mit welcher sich die mittlere Entfernung ändert, ist aus bloss periodischen Gliedern zusammengesetzt, weshalb die mittlere Entfernung selbst bloss periodische Störungen erleidet.

\Head{\HeadMark{1-h77}{II. Ueber die Methode der speciellen Störungen}II. Ueber die Methode der speciellen Störungen.}
Allgemeiner Begriff dieser Methode; sie geht zunächst auf die Berechnung der Geschwindigkeiten aus, mit denen sich die Elemente ändern; die Geschwindigkeit der Aenderung des Parameters als Beispiel. --- Neuer Satz, durch welchen man von den Aenderungen, welche die Elemente durch einen kleinen Stoss erleiden, eine anschauliche Uebersicht gewinnt. Erläuterung dieses Satzes durch die Bewegung eines Planeten in einem widerstehenden Mittel.

\ShortRule
\NFolio{MB4}{17}\Head{\HeadMark{1-h80}{Erster Abschnitt. Die Grundlehren der Dynamik}Erster Abschnitt.\NL Die Grundlehren der Dynamik.}
\NFolio{MB4}{19}\Head{\HeadMark{1-h81}{Erstes Kapitel. Von der Bewegung der Punkte}Erstes Kapitel.\NL Von der Bewegung der Punkte.}
\SecKey{1-s1}§. 1. Die Lage eines Punktes \(B\) (\Go{or-fig-MB4_019.1}{Fig. 1}) gegen einen anderen \(A\) ist gegeben, wenn sein Abstand von \(A\) und die Richtung der Abstandslinie \(AB\) gegeben sind. Ein dritter Punkt \(B'\) hat demnach gegen einen vierten \(A'\) dieselbe Lage, welche \(B\) gegen \(A\) hat, wenn die zwei geraden Linien \(AB\) und \(A'B'\) gleich lang sind und einerlei Richtung haben.

Dass zwei gerade Linien \(AB\) und \(A'B'\) gleiche Länge und einerlei (nicht entgegengesetzte) Richtung haben, werde hier kurz durch
\[AB\equiv A'B'\]
ausgedrückt. Mit dieser Bezeichnung können wir sogleich folgende aus den ersten Elementen der Geometrie fliessende Sätze aufstellen:

\Figs{\OneFig{MB4_019.1}{1}}
I. Ist
\[AB\equiv A'B',\]
so ist auch
\[AA'\equiv BB'.\]

II. Ist
\[AA'\equiv BB'\text{ und }BB'\equiv CC',\]
so ist auch
\[AA'\equiv CC'.\]

\NFolio{MB4}{20}III. Ist
\[AB\equiv A'B'\text{ und }BC\equiv B'C',\]
so ist auch
\[AC\equiv A'C';\]
und eben so \(AD\equiv A'D'\), wenn noch \(CD\equiv C'D'\) ist; u. s. w.

Versteht man analoger Weise unter der Formel
\[AB\equiv m.A'B',\]
dass die Linien \(AB\) und \(A'B'\) einerlei Richtung haben, und dass die Länge der ersteren das \(m\)-fache der Länge der letzteren ist, wo \(m\) jede ganze oder gebrochene positive Zahl sein kann, so kann man den Satz III. folgendergestalt verallgemeinern:

IV. Ist
\[AB\equiv m.A'B',\quad BC\equiv m.B'C',\quad CD\equiv m.C'D',\quad \text{etc.,}\]
so ist auch
\[\begin{aligned}AC&\equiv m.A'C',\\ AD&\equiv m.A'D',\quad \text{etc.}\end{aligned}\]
(Siehe \Go{or-fig-MB4_020.2}{Fig. 2}, wo \(m=3\) ist.) Alsdann nämlich sind die Figuren \(ABCD..\) und \(A'B'C'D'..\) einander bloss ähnlich, in dem Verhältnisse von \(m:1\), während sie in III. einander gleich und ähnlich waren. In beiden Fällen aber haben sie eine direct ähnliche Lage. --- Wir können noch hinzusetzen:

\Figs{\OneFig{MB4_020.2}{2}}
V. Ist
\[AB\equiv m.B_1A_1,\quad BC\equiv m.C_1B_1,\quad CD\equiv m.D_1C_1,\quad \text{etc.,}\]
so ist auch
\[AC\equiv m.C_1A_1,\quad AD\equiv m.D_1A_1,\quad \text{etc.}\]
Auch hier sind die Figuren \(ABC\ldots\) und \(A_1B_1C_1\ldots\) in dem Verhältnisse \(m:1\) einander ähnlich, haben aber eine verkehrt ähnliche Lage.

\SecKey{1-s2}§. 2. Sind mehrere gerade Linien \(AB\), \(CD\), \(EF\) (\Go{or-fig-MB4_021.3_und_3*}{Fig. 3}) ihrer Grösse und Richtung nach gegeben, und trägt man dieselben, von einem beliebigen Punkte \(O\) ausgehend, parallel mit ihren Richtungen an einander, macht man also
\[OP\equiv AB,\quad PQ\equiv CD,\quad QR\equiv EF,\]
so heisst die gerade Linie \(OR\), welche den Anfangspunkt mit dem Endpunkte der dadurch entstandenen gebrochenen Linie \(OPQR\) \NFolio{MB4}{21}verbindet, aus den Linien \(AB\), \(CD\), \(EF\) \Sp{zusammengesetzt}, --- oder auch die \Sp{Lage} von \(R\) gegen \(O\) \Sp{zusammengesetzt} aus den \Sp{Lagen} von \(B\) gegen \(A\), von \(D\) gegen \(C\) und von \(F\) gegen \(E\).

\Sp{Folgerungen}. \emph{a}) Die Linie \(OR\) bleibt dieselbe, wenn statt der Linien \(AB\), \(CD\), \(EF\) irgend andere ihnen gleiche und parallele genommen werden (\Go{or-1-s1}{§. 1}, II). Man kann daher \(OR\) auch als zusammengesetzt aus \(OP\), \(PQ\), \(QR\) selbst, und überhaupt jede Seite eines Vielecks als zusammengesetzt aus den jedesmal übrigen ansehen, dafern man nur jede der letzteren nach der Richtung nimmt, nach welcher sie von einem den Perimeter des Vielecks beschreibenden Punkte durchlaufen wird, die Richtung der ersteren aber die entgegengesetzte sein lässt. --- So ist z. B. von den drei Seiten \(BC\), \(CA\), \(AB\) eines Dreiecks, \(CB\) aus \(CA\) und \(AB\); \(AC\) aus \(AB\) und \(BC\); \(BA\) aus \(BC\) und \(CA\) zusammengesetzt.

\Figs{\OneFig{MB4_021.3_und_3*}{3 und 3*}}
\emph{b}) Wenn man, statt von \(O\), von irgend einem anderen Punkte \(O'\) ausgehend, die gegebenen Linien \(AB\), \(CD\), \(EF\) parallel mit ihren Richtungen an einander trägt und damit die gebrochene Linie \(O'P'Q'R'\) bildet, so ist
\[O'R'\equiv OR\quad \text{(§. 1, III)}.\]

\emph{c}) Hat man, von \(O\) ausgehend,
\[OP\equiv AB,\quad PQ\equiv CD,\quad QR\equiv EF\]
gemacht, so wird man zu demselben Punkte \(R\) auch gelangen, wenn man z. B. von \(P\) aus parallel mit sich zuerst \(EF\) und sodann \(CD\) abträgt. Denn macht man \(PQ'\equiv EF\), so ist auch
\[PQ'\equiv QR\]
und daher (\Go{or-1-s1}{§. 1}, I)
\[Q'R\equiv PQ\equiv CD.\]
Je zwei nächstfolgende der zusammenzusetzenden Linien können daher mit einander vertauscht werden. Da sich nun aus einer gegebenen Folge mehrerer Elemente durch successive Vertauschung je zweier nächstfolgenden alle anderen Folgen ableiten lassen, --- aus der Folge \(abc\) z. B. die Folgen \(acb\), \(cab\), \(cba\), etc. --- so kann die Ordnung, in welcher man die gegebenen Linien nach und nach zusammensetzt, jede beliebige sein.

Weil endlich nach \emph{b}) eine veränderte Annahme des Ausgangspunktes \NFolio{MB4}{22}\(O\) keinen Einfluss auf die Grösse und Richtung der zusammengesetzten Linie hat, so schliessen wir:

\emph{Die aus mehreren geraden Linien zusammengesetzte Linie bleibt ihrer Grösse und Richtung nach dieselbe, welches auch der Ausgangspunkt und welches die Ordnung ist, in welcher die ersteren Linien an einander gesetzt werden.}

\emph{d}) Ist \(AB\) aus \(CD\) und \(EF\) zusammengesetzt, so ist es \(CD\) aus \(AB\) und \(FE\); \(EF\) aus \(AB\) und \(DC\); \(BA\) aus \(DC\) und \(FE\); u. s. w. Die Richtigkeit hiervon erhellet durch Ansicht von \Go{or-fig-MB4_021.3_und_3*}{Fig. 3}*, und man sieht von selbst, wie Analoges auch bei Systemen von noch mehreren Linien stattfinden muss.

\emph{e}) Noch können wir aus \Go{or-1-s1}{§. 1}, IV folgern: Ist eine Linie aus mehreren anderen (\(A'D'\) aus \(A'B'\), \(B'C'\), \(C'D'\)) zusammengesetzt, so ist auch das \(m\)-fache der ersteren aus den \(m\)-fachen der letzteren (\(AD\) aus \(AB\), \(BC\), \(CD\)) zusammengesetzt.

\SecKey{1-s3}§. 3. Eine gerade Linie in zwei oder mehrere gerade Linien \Sp{zerlegen}, heisst Linien angeben, durch deren Zusammensetzung die erstere Linie wieder erhalten wird. Offenbar gehört diese Aufgabe zu den unbestimmten und kann nur durch Hinzufügung gewisser Bedingungen eine bestimmte werden. Die einfachsten unter dergleichen bestimmten Aufgaben sind folgende drei:

I. Eine Linie \(AB\) (\Go{or-fig-MB4_022.4}{Fig. 4}) in zwei andere zu zerlegen, welche parallel mit zwei Geraden \(a\) und \(b\) sind, die in einer mit \(AB\) parallelen Ebene liegen und sich darin schneiden.

\Sp{Auflösung}. Man ziehe durch \(A\) eine Parallele \(AE\) zu \(a\) und durch \(B\) eine Parallele \(BF\) zu \(b\), welche die \(AE\) schneiden wird. Geschehe dieses in \(C\), so sind \(AC\) und \(CB\) die gesuchten Linien. Es kann aber \(AB\) nicht noch in zwei andere mit \(a\) und \(b\) parallele, aber von \(AC\) und \(CB\) der Länge nach verschiedene Linien zerlegt werden, indem es sonst ausser \(C\) noch einen Punkt geben müsste, der so läge, dass die von ihm nach \(A\) und \(B\) gezogenen Linien resp. mit \(a\) und \(b\) parallel wären.

\Figs{\OneFig{MB4_022.4}{4}}
II. Eine Linie \(AD\) in zwei zu zerlegen, von denen die eine parallel mit einer Ebene \(\varepsilon\) und die andere parallel mit einer die Ebene \(\varepsilon\) schneidenden Geraden \(c\) ist.

\NFolio{MB4}{23}\Sp{Auflösung}. Man lege durch \(A\) eine mit \(\varepsilon\) parallele Ebene und durch \(D\) eine mit \(c\) parallele Gerade, welche jene Ebene in \(B\) treffe, so sind \(AB\) und \(BD\) die gesuchten Linien. --- Dass auch hier die Zerlegung nicht noch auf andere Art möglich ist, erhellet aus ähnlichem Grunde, wie vorhin.

III. Eine Linie \(AD\) in drei zu zerlegen, welche parallel mit drei sich in einem Punkte schneidenden und nicht in derselben Ebene enthaltenen Geraden \(a\), \(b\), \(c\) sind.

\Sp{Auflösung}. Man zerlege nach II. die Linie \(AD\) in zwei andere \(AB\) und \(BD\), welche resp. mit der durch die Geraden \(a\) und \(b\) bestimmten Ebene und mit der Geraden \(c\) parallel sind. Man zerlege hierauf nach I. die Linie \(AB\) in zwei mit \(a\) und \(b\) parallele Linien \(AC\) und \(CB\), und es werden \(AC\), \(CB\) und \(BD\) die verlangten sein. --- Da jede dieser zwei Zerlegungen nur auf Eine Weise möglich ist, so können auch hier statt der drei erhaltenen Linien nicht noch andere von denselben Richtungen, aber anderen Längen gefunden werden.

\Sp{Zusatz}. Liegt die Linie \(AB\) in der durch die Geraden \(a\) und \(b\) bestimmten Ebene selbst, so kann man sie nach \(a\) und \(b\) auch dadurch zerlegen, dass man ihre Endpunkte \(A\), \(B\) durch Parallellinien mit \(b\) und mit \(a\) auf \(a\) und auf \(b\) projicirt (\Go{or-fig-MB4_023.5}{Fig. 5}). Denn die somit sich ergebenden Projectionen \(A'B'\) und \(A''B''\) von \(AB\) auf \(a\) und \(b\) sind, wie die Figur zeigt, resp. \(\equiv\) den vorigen \(AC\) und \(CB\), und daher die gesuchten Linien.

Aehnlicher Weise wird eine Linie nach der Ebene \(\varepsilon\) und der Geraden \(c\) dadurch zerlegt, das\Sic{2} man ihre Endpunkte durch Parallellinien mit \(c\) auf die Ebene \(\varepsilon\) und durch Parallelebenen mit \(\varepsilon\) auf die Gerade \(c\) projicirt. --- Eben so wird man endlich eine Linie nach den drei Geraden \(a\), \(b\), \(c\) zerlegen, wenn man ihre Endpunkte auf jede der drei Geraden (z. B. auf \(c\)) durch Ebenen projicirt, welche mit der durch die jedesmal zwei übrigen Geraden (\(a\) und \(b\)) bestimmten Ebene parallel sind.

\Figs{\OneFig{MB4_023.5}{5}}
\SecKey{1-s4}§. 4. \Sp{Die Bewegung eines Punktes} ist gegeben, wenn für jeden Zeitpunkt sein Ort im Raume gegeben ist. --- Im Folgenden werden wir durch \(T_0\), \(T_1\), \(T_2\), \(\ldots\) in unbestimmten Intervallen auf einander folgende Zeitpunkte, und durch \(A_0\), \(A_1\), \(A_2\), \(\ldots\); \(B_0\), \(B_1\), \NFolio{MB4}{24}\(B_2\), \(\ldots\); etc. die Oerter bezeichnen, welche die sich bewegenden Punkte \(A\), \(B\), etc. in jenen Zeitpunkten einnehmen.

Die Bewegung eines Punktes \Sp{gegen einen anderen} ist gegeben, wenn für jeden Zeitpunkt die Lage des einen gegen den anderen (\Go{or-1-s1}{§. 1}) gegeben ist.

Von zwei Punkten \(A\) und \(B\) sagt man, dass sie einander \Sp{gleiche} Bewegungen haben, wenn die Lage des einen gegen den anderen unverändert bleibt, --- also wenn (\Go{or-fig-MB4_024.6}{Fig. 6})
\[A_0B_0\equiv A_1B_1\equiv A_2B_2\equiv \text{etc.}\]
Es folgt also hieraus
\[A_0A_1\equiv B_0B_1,\quad A_1A_2\equiv B_1B_2,\quad \text{etc.,}\]
und man kann daher die Gleichheit der Bewegungen von \(A\) und \(B\) auch dadurch definiren, dass immer die Lage des Ortes \(A_0\), welchen der Punkt \(A\) in irgend einem Zeitpunkte \(T_0\) einnimmt, zu seinem Orte \(A_1\) in irgend einem anderen Zeitpunkte \(T_1\) dieselbe ist, wie die Lage, welche der Ort \(B_0\) des Punktes \(B\) im ersteren Zeitpunkte zu seinem Orte \(B_1\) im letzteren hat.

\Figs{\OneFig{MB4_024.6}{6}}
Man sagt, dass ein Punkt \(D\) gegen einen anderen \(C\) \Sp{dieselbe} Bewegung habe, welche ein dritter \(B\) gegen einen vierten \(A\) hat, wenn stets \(D\) gegen \(C\) dieselbe Lage, wie \(B\) gegen \(A\), hat, also wenn
\[C_0D_0\equiv A_0B_0,\quad C_1D_1\equiv A_1B_1,\quad \text{etc.}\quad \text{(Fig. 7)}\]
und überhaupt
\[CD\equiv AB\]
ist. Es folgt hieraus
\[CA\equiv DB;\]
mithin hat dann auch \(D\) gegen \(B\) dieselbe Bewegung, wie \(C\) gegen \(A\). Die vier Punkte \(A\), \(B\), \(D\), \(C\) bilden dann immer ein Parallelogramm.

\Sp{Folgerungen}. \emph{a}) Haben zwei Punkte einander gleiche Bewegungen und fallen sie in irgend einem Zeitpunkte zusammen, so thun sie dies auch in jedem anderen.

\Figs{\OneFig{MB4_024.7}{7}}
\emph{b}) Hat \(D\) gegen \(C\) dieselbe Bewegung, wie \(B\) gegen \(A\), und sind \(A\) und \(C\) ruhende Punkte, oder ihre Bewegungen einander gleich, so sind auch die Bewegungen von \(B\) und \(D\) einander gleich. \NFolio{MB4}{25}Denn alsdann ist \(BD\equiv AC\equiv\) einer Linie, deren Grösse und Richtung sich nicht ändert.

\SecKey{1-s5}§. 5. Die Bewegung eines Punktes \(P\) (\Go{or-fig-MB4_025.8}{Fig. 8}) heisst aus denen zweier anderer Punkte \(A\) und \(B\) \Sp{zusammengesetzt}, wenn die Lage von \(P\) gegen einen beliebig wo angenommenen festen Punkt \(F\) stets aus den Lagen von \(A\) und \(B\) gegen \(F\) zusammengesetzt ist, oder --- was auf dasselbe hinauskommt --- wenn der vierte Punkt \(F\), mit welchem die sich bewegenden \(A\), \(P\), \(B\) in dieser Folge ein Parallelogramm bilden, ein ruhender ist. Denn weil \(FP\) aus \(FA\) und \(FB\) zusammengesetzt sein soll, und es \(FP\) immer aus \(FA\) und \(AP\) ist, so muss
\[AP\equiv FB,\]
und folglich \(APBF\) ein Parallelogramm sein.

\Figs{\OneFig{MB4_025.8}{8}}
Sind hiernach für verschiedene Zeitpunkte \(T_0\), \(T_1\), \(T_2\), \(\ldots\) die Oerter von \(A\) und \(B\), und für einen derselben, \(T_0\), der Ort \(P_0\) von \(P\) gegeben, so findet man die Oerter von \(P\) für die übrigen, wenn man zuerst
\[B_0F\equiv P_0A_0,\]
und, nachdem somit \(F\) bestimmt worden,
\[A_1P_1\equiv FB_1,\quad A_2P_2\equiv FB_2,\quad \text{etc.}\]
macht.

Ohne zu \(F\) zurückzugehen, kann man aus \(P_0\) jeden der übrigen Oerter von \(P\), wie \(P_1\), auch dadurch finden, dass man
\[P_0X\equiv A_0A_1\text{ und }XP_1\equiv B_0B_1\]
macht, dass man also \(P_0P_1\) aus \(A_0A_1\) und \(B_0B_1\) zusammensetzt. In der That ist nach dieser Construction
\[A_1X\equiv A_0P_0\equiv FB_0,\]
zugleich aber
\[XP_1\equiv B_0B_1,\]
folglich (\Go{or-1-s1}{§. 1}, III)
\[A_1P_1\equiv FB_1,\]
wie vorhin. Auf gleiche Weise lässt sich \(P_2\) finden, indem man \NFolio{MB4}{26}\(P_0P_2\) aus \(A_0A_2\) und \(B_0B_2\), oder auch \(P_1P_2\) aus \(A_1A_2\) und \(B_1B_2\) zusammensetzt; u. s. w.

Die Lage von \(P\) gegen \(P_0\) ist hiernach aus den gleichzeitigen Lagen von \(A\) gegen \(A_0\) und von \(B\) gegen \(B_0\) stets vollkommen bestimmt, und es müssen daher alle Bewegungen von \(P\), die man für verschiedene Annahmen von \(P_0\), mithin auch von \(F\), erhält, also alle aus den Bewegungen von \(A\) und \(B\) zusammengesetzten Bewegungen, einander gleich sein.

\Sp{Zusätze}. \emph{a}) Nach der Formel
\[AP\equiv FB\]
kann man die aus den Bewegungen von \(A\) und \(B\) zusammengesetzte Bewegung von \(P\) auch als diejenige erklären, bei welcher die Bewegung von \(P\) gegen den einen (\(A\)) der beiden Punkte \(A\) und \(B\) dieselbe ist, welche der andere (\(B\)) gegen einen festen Punkt \(F\) hat. Um sich dieses noch anschaulicher zu machen, stelle man sich vor, dass, während \(B\) seine Bewegung gegen \(F\) unverändert behält, dem \(F\) die Bewegung von \(A\) ertheilt wird; oder auch dass, während \(B\) in seiner ursprünglichen Bahn fortgeht, diese Bahn selbst in paralleler Lage so fortgeführt wird, dass einer ihrer Punkte, und damit auch alle übrigen, eine der Bewegung von \(A\) gleiche Bewegung erhalten. Denn dadurch wird \(B\) in eine aus seiner ursprünglichen und aus der Bewegung von \(A\) zusammengesetzte Bewegung gebracht.

\emph{b}) Sind die Bewegungen von \(A\) und \(P\) gegeben, so kann man daraus umgekehrt die Bewegung von \(B\) gegen einen beliebig wo angenommenen festen Punkt construiren. Von beliebigen Bewegungen zweier Punkte \(A\) und \(P\) kann man daher immer die Bewegung des einen \(P\) als zusammengesetzt betrachten aus der des anderen \(A\) und aus der von \(P\) gegen \(A\), d. i. aus der Bewegung (von \(B\)), welche \(P\) haben würde, wenn bei seiner Bewegung gegen \(A\) letzterer Punkt in Ruhe wäre. So ist z. B. die Bewegung des Mondes zusammengesetzt aus der Bewegung der Erde und aus seiner Bewegung gegen die Erde.

\SecKey{1-s6}§. 6. Eben so, wie von zwei, können die Bewegungen auch von drei und mehreren Punkten \(A\), \(B\), \(C\), \(\ldots\) (\Go{or-fig-MB4_027.9}{Fig. 9}) zusammengesetzt werden. Man beziehe nämlich den zweiten und die folgenden auf willkürliche feste Punkte \(F\), \(G\), \(\ldots\) und lasse hierauf die Punkte \(P\), \(Q\), \(\ldots\) sich so bewegen, dass \(P\) gegen \(A\) dieselbe Bewegung, wie \(B\) gegen \(F\); \(Q\) gegen \(P\) dieselbe, wie \(C\) gegen \(G\); u. s. w. hat. Denn damit ist die Bewegung von \(P\) aus denen von \(A\) und \(B\), die Bewegung von \(Q\) aus denen von \(P\) und \(C\), d. i. aus denen von \(A\), \(B\) \NFolio{MB4}{27}und \(C\), u. s. w. zusammengesetzt. Dabei ist, wie vorhin, für je zwei Zeitpunkte \(T_0\) und \(T_1\) die Linie \(P_0P_1\) aus \(A_0A_1\) und \(B_0B_1\), und so auch \(Q_0Q_1\) aus \(P_0P_1\) und \(C_0C_1\), d. i. aus \(A_0A_1\), \(B_0B_1\) und \(C_0C_1\) zusammengesetzt, u. s. w.

Letztere Eigenschaft der zusammengesetzten Bewegung kann man auch geradezu als Definition derselben gebrauchen, und hiernach \emph{die Bewegung von \(X\) aus denen von \(A\), \(B\), \(C\), \(\ldots\) \Sp{zusammengesetzt} nennen, wenn für je zwei Zeitpunkte die Lage des Ortes des Punktes \(X\) in dem einen gegen seinen Ort in dem anderen Zeitpunkte zusammengesetzt ist aus den Lagen, welche die Oerter der Punkte \(A\), \(B\), \(C\), \(\ldots\) im ersteren Zeitpunkte resp. gegen die Oerter derselben im letzteren haben.}

\Figs{\OneFig{MB4_027.9}{9}}
Will man nach dieser Definition die Bewegung von \(X\) construiren, so bleibt der Ort von \(X\) für einen gewissen Zeitpunkt der Willkür überlassen; die Oerter von \(X\) für alle anderen Zeitpunkte sind damit vollkommen bestimmt, und alle bei verschiedener Annahme jenes willkürlichen Ortes sich ergebenden Bewegungen sind einander gleich. Auch giebt diese Definition noch zu erkennen, dass eben so, wie bei mehreren geraden Linien (\Go{or-1-s2}{§. 2}), so auch bei mehreren Bewegungen die Ordnung, in welcher man sie nach und nach zusammensetzt, ganz willkürlich ist.

Da endlich nach \Go{or-1-s5}{§. 5}, \emph{b}) die Bewegung von \(P\) aus der von \(A\) und aus der von \(P\) gegen \(A\), und eben so die von \(Q\) aus der von \(P\) und aus der von \(Q\) gegen \(P\) zusammengesetzt ist, so ist es auch die Bewegung von \(Q\) aus der von \(A\) und aus denen von \(P\) gegen \(A\) und von \(Q\) gegen \(P\); und ähnlicherweise bei noch mehreren Bewegungen, welches auch dieselben sein mögen.

\SecKey{1-s7}§. 7. \emph{Die Bewegung eines Punktes \(P\) in zwei oder mehrere Bewegungen \Sp{zerlegen}, heisst Bewegungen von Punkten \(A\), \(B\), \(C\), \(\ldots\) finden, durch deren Zusammensetzung die Bewegung von \(P\) wieder hervorgeht.} Aus den Oertern \(A_0\), \(B_0\), \(\ldots\), welche \(A\), \(B\), \(\ldots\) in irgend einem Zeitpunkte \(T_0\) einnehmen, müssen hiernach die Oerter \(A_1\), \(B_1\), \(\ldots\) für irgend einen anderen Zeitpunkt \(T_1\) so bestimmt werden, dass die Linien \(A_0A_1\), \(B_0B_1\), \(\ldots\), zusammengesetzt, die Linie \(P_0P_1\) geben (\Go{or-1-s6}{§. 6}), d. h. man muss \(P_0P_1\) in \(A_0A_1\), \(B_0B_1\), \(\ldots\) zerlegen (\Go{or-1-s3}{§. 3}). Die Aufgabe der Zerlegung einer gegebenen Bewegung \NFolio{MB4}{28}wird daher eben so, wie die Aufgabe für die Zerlegung einer geraden Linie, im Allgemeinen unbestimmt sein, und durch Beifügung derselben Bedingungen, unter denen die letztere Aufgabe in eine bestimmte überging, wird auch die erstere eine solche werden.

Hiernach kann erstens eine in einer Ebene enthaltene Bewegung des Punktes \(P\) immer und nur auf Eine Weise in zwei geradlinige Bewegungen zerlegt werden, deren Richtungen \(a\) und \(b\) in derselben Ebene enthalten und nicht mit einander parallel sind. --- In der That, sind \(A\) und \(B\) die Projectionen von \(P\) auf \(a\) und \(b\) durch Parallelen mit \(b\) und \(a\), so sind mit der Bewegung von \(P\) auch die von \(A\) und \(B\) gegeben; und da hierbei für je zwei Zeitpunkte \(T_0\), \(T_1\) die Linie \(P_0P_1\) aus \(A_0A_1\) und \(B_0B_1\) zusammengesetzt ist (\Go{or-1-s3}{§. 3}, Zus.), so sind die Bewegungen von \(A\) und \(B\) die gesuchten.

Eben so wird ferner die Bewegung eines Punktes im Raume überhaupt in zwei zerlegt, von denen die eine in einer Ebene \(\varepsilon\), die andere in einer mit \(\varepsilon\) nicht parallelen Geraden \(c\) geschieht, oder in drei Bewegungen, welche in drei sich in einem Punkte schneidenden und nicht in einer Ebene liegenden Geraden \(a\), \(b\), \(c\) vor sich gehen, wenn man den Punkt auf die in \Go{or-1-s3}{§. 3}, Zus. besagte Art im ersteren Falle auf \(\varepsilon\) und \(c\), im letzteren auf \(a\), \(b\) und \(c\) projicirt. Denn wie vorhin, werden auch hier diese Projectionen die gesuchten und nur auf Eine Weise bestimmbaren Bewegungen haben.

\ShortRule
\Head{\HeadMark{1-h136}{Von der Geschwindigkeit}Von der Geschwindigkeit.}
\SecKey{1-s8}§. 8. \emph{Die Bewegung eines Punktes wird \Sp{gleichförmig} genannt, wenn je zwei Theile des von ihm beschriebenen Weges sich wie die Zeiten verhalten, in denen sie beschrieben werden.}

Wenn zwei sich gleichförmig bewegende Punkte \(A\) und \(B\) in derselben Zeit gleich lange Wege durchlaufen, so sagt man, dass sie sich mit gleicher \Sp{Geschwindigkeit} bewegen. Ist aber der von \(A\) durchlaufene Weg das \(m\)-fache des Weges, den \(B\) in derselben Zeit zurücklegt, so sagt man, dass \(A\) eine \(m\)-mal so grosse Geschwindigkeit, als \(B\), habe, und versteht hiernach unter dem Verhältnisse der Geschwindigkeiten der beiden Punkte das Verhältniss der von ihnen in derselben Zeit beschriebenen Wege. Indem man daher einer gewissen gleichförmigen Bewegung eine Geschwindigkeit gleich \(1\) \NFolio{MB4}{29}beilegt, kann man die Geschwindigkeit jeder anderen gleichförmigen Bewegung durch eine Zahl ausdrücken. Man pflegt aber, nach Festsetzung der Maasseinheiten für Zeit und Raum, diejenige Geschwindigkeit \(=1\) zu setzen, mit welcher in jeder Zeitlänge \(=1\) ein Weg \(=1\) beschrieben wird.

Ein Punkt, der in jeder Zeiteinheit einen Weg \(=c\) beschreibt, hat hiernach eine Geschwindigkeit \(=c\), und legt in jeder Zeit \(=t\) einen Weg
\[s=ct\]
zurück; woraus noch folgt, dass die Geschwindigkeit \(c\) eines sich gleichförmig bewegenden Punktes erhalten wird, wenn man die Zahl \(s\), welche irgend einen vom Punkte beschriebenen Weg ausdrückt, durch die Zahl \(t\) dividirt, welche die Zeit ausdrückt, in der dieser Raum beschrieben worden.

Da die Geschwindigkeit und der in der Zeiteinheit beschriebene Weg durch einerlei Zahl ausgedrückt werden, so pflegt man die Geschwindigkeit auch geradezu durch die Länge dieses Weges, also durch eine benannte Zahl, anzugeben, z. B. eine Geschwindigkeit von Einem Meter, von \(30\) Fuss, von \(4\) Meilen, u. s. w.

\SecKey{1-s9}§. 9. \emph{Die einfachste unter allen Bewegungen ist die gleichförmige und geradlinige.} Sind die Oerter \(A_0\) und \(A_1\) gegeben, welche ein sich auf solche Weise bewegender Punkt \(A\) in den Zeitpunkten \(T_0\) und \(T_1\) einnimmt, so kann man damit seinen Ort \(A_2\) für jeden dritten Zeitpunkt \(T_2\) finden. Denn es liegt \(A_2\) mit \(A_0\) und \(A_1\) in gerader Linie, und es verhält sich
\[A_0A_1:A_1A_2=T_0T_1:T_1T_2\]
(wo \(T_0T_1\) die von den Zeitpunkten \(T_0\) und \(T_1\) begrenzte Zeitlänge bedeutet). Beides zugleich wird durch die Formel
\[T_1T_2.A_0A_1\equiv T_0T_1.A_1A_2\]
dargestellt, welche daher der charakteristische Ausdruck für die geradlinige und gleichförmige Bewegung des Punktes \(A\) ist, sobald darin die drei Zeitpunkte \(T_0\), \(T_1\) und \(T_2\) ganz beliebig angenommen werden können.

Im Folgenden wollen wir in den Begriff der Geschwindigkeit eines sich geradlinig und gleichförmig bewegenden Punktes, ausser ihrer Grösse, stets noch die Richtung mit aufnehmen, nach welcher sich der Punkt bewegt, und daher die Geschwindigkeit durch eine gerade Linie ausdrücken, welche die Richtung der Bewegung hat, und deren Länge dem in der Zeiteinheit beschriebenen Wege gleich ist. Hiernach werden wir eine Geschwindigkeit aus zwei oder \NFolio{MB4}{30}mehreren Geschwindigkeiten \Sp{zusammengesetzt} nennen, wenn die Linie, welche die erstere ausdrückt, aus den die letzteren ausdrückenden Linien zusammengesetzt ist.

\SecKey{1-s10}§. 10. Ist die Bewegung eines Punktes \(A\) nicht gleichförmig, oder nicht geradlinig, oder keines von beiden, so kann man doch immer die Zeit in so kleine Theile getheilt annehmen, dass die Bewegung während jedes dieser Theilchen oder Zeitelemente, wie man sie nennt, einzeln als geradlinig und gleichförmig betrachtet werden kann; und man wird daher unter der Geschwindigkeit des Punktes \(A\) zur Zeit \(T_0\) diejenige zu verstehen haben, mit welcher er in dem auf \(T_0\) nächstfolgenden oder in dem nächstvorhergehenden Zeitelemente geradlinig und gleichförmig fortgeht. Ist also \(T_0T_1\) solch ein Zeitelement, so ist \(A_0A_1\) die Richtung der Geschwindigkeit von \(A\) zur Zeit \(T_0\), und ihre Grösse (\Go{or-1-s8}{§. 8})
\[=\frac{A_0A_1}{T_0T_1},\quad \text{oder auch }=m.A_0A_1,\]
wenn \(m\) die (unendlich grosse) Anzahl der in der Zeiteinheit enthaltenen und dem \(T_0T_1\) gleichen Elemente bedeutet.

Mit anderen Worten und schärfer: Je näher einem bestimmten Zeitpunkte \(T_0\) ein anderer \(T_1\) genommen wird, und je näher damit der Ort \(A_1\) dem \(A_0\) zu liegen kommt, desto mehr und über alle Grenzen hinaus nähert sich der Quotient \(A_0A_1:T_0T_1\) einem bestimmten Werthe und die Gerade \(A_0A_1\) einer bestimmten Richtung. Es sind dies die Grösse und die Richtung der Geschwindigkeit des Punktes \(A\) zur Zeit \(T_0\). --- Zugleich sieht man daraus, dass die Richtung der Geschwindigkeit einerlei mit der Richtung der in \(A_0\) an die Bahn von \(A\) gelegten geradlinigen Tangente ist.

Um die Bestimmung der Grösse der Geschwindigkeit durch ein Beispiel zu erläutern, wollen wir eine geradlinige Bewegung betrachten, bei welcher der von einem gewissen Zeitpunkte \(\Theta\) bis zu irgend einem anderen \(T_0\) zurückgelegte Weg \(s\) stets dem Quadrate der seit \(\Theta\) verflossenen Zeit \(\Theta T_0\), welche \(t\) heisse, proportional ist, also
\[s=at^{2},\]
wo daher \(a\) den Weg bezeichnet, der in der ersten auf \(\Theta\) folgenden Zeiteinheit beschrieben wird. Setzen wir nun zur Abkürzung den Zeitraum \(T_0T_1=\tau\), so ist der während \(\Theta T_1\) oder \(t+\tau\) beschriebene Weg gleich \(a(t+\tau)^{2}\), folglich der während \(T_0T_1\) oder \(\tau\) beschriebene
\[A_0A_1=a(t+\tau)^{2}-at^{2}=2at\tau+a\tau^{2}.\]
Die Division desselben durch \(\tau\) giebt \(2at+a\tau\), als die Geschwindigkeit des Punktes, wenn er den Weg \(A_0A_1\) während \(\tau\) gleichförmig \NFolio{MB4}{31}beschrieben hätte. Ihr Werth nähert sich desto mehr dem \(2at\), je kleiner der Zeittheil \(\tau\) genommen wird, und geht für ein unendlich kleines oder verschwindendes \(\tau\) in \(2at\) selbst über, welches daher die Geschwindigkeit im Zeitpunkte \(T_0\) ist. Sie ist hiernach der seit \(\Theta\) verflossenen Zeit proportional, also in \(\Theta\) selbst gleich Null, und am Ende der ersten Zeiteinheit nach \(\Theta\), gleich \(2a\), d. h. doppelt so gross, als der während derselben beschriebene Weg.

Man nennt eine solche Bewegung, bei welcher die Geschwindigkeit im Verhältnisse der Zeit, also in gleichen Zeiten um gleich viel (in jeder Zeiteinheit um \(2a\)) zunimmt, eine \Sp{gleichförmig beschleunigte} Bewegung. Jeder frei fallende Körper zeigt eine solche. Seine Geschwindigkeit am Ende der ersten Secunde nach dem Anfange des Falls ist gleich \(30\) paris. Fuss (nahe wenigstens\Fn{Genauer ist diese Geschwindigkeit \(g\) im luftleeren Raume unter dem Aequator gleich \(30\cdot 108\), unter den Polen gleich \(30\cdot 264\) paris. Fuss. \emph{Allgemeine Uebersicht des Sonnensystems} in \Sp{Schumacher}'s \emph{Jahrbuch für} 1837, Seite 97. Aus diesem Aufsatze \Sp{Hansen}'s sind auch die meisten der später folgenden numerischen Angaben genommen. [Nach \Sp{Helmert} (\emph{Geodäsie}, Bd. II, S. 241) ist unter der Breite \(B\) in Metern \(g=9^{\text{m}}7800(1+0\cdot 005310\sin B^{2})\). Vergl. das Vorwort des Herausgebers.]}), am Ende der zweiten gleich \(60\) Fuss, am Ende der dritten gleich \(90\) Fuss, etc. Der Fallraum aber in der ersten Secunde beträgt \(\frac{1}{2}.30=15\) Fuss, der Fallraum in den zwei ersten Secunden \(2.2.15=60\) Fuss, in den drei ersten \(3.3.15=135\) Fuss, u. s. w.

\Sp{Zusatz}. Auf ganz ähnliche Weise, nach welcher wir bei der durch die Formel \(s=at^{2}\) dargestellten Bewegung verfuhren, lässt sich auch in jedem anderen Falle die Geschwindigkeit finden, wenn das Stück \(s\) der von einem Punkte \(A\) beschriebenen Bahn, welches sich von einem beliebig darin gewählten Anfangspunkte bis zu dem Orte erstreckt, wo sich \(A\) am Ende der Zeit \(t\) befindet, als eine analytische Function von \(t\) gegeben ist.

Die einfachste Function von \(t\) ist \(a+bt\). Setzen wir
\[s=a+bt,\]
so wächst \(s\) um \(b\tau\), wenn \(t\) um \(\tau\) zunimmt. Die Geschwindigkeit ist daher gleich \(b\), also constant; die andere Constante \(a\) ist der Werth von \(s\) für \(t=0\).

Bei der zusammengesetzteren, durch
\[s=a+bt+ct^{2}\]
ausgedrückten Bewegung ist das Wachsthum von \(s\) während des auf \(t\) folgenden \(\tau\), gleich
\[b\tau+2ct\tau+c\tau^{2}=(b+2ct+c\tau)\tau,\] \NFolio{MB4}{32}mithin die Geschwindigkeit gleich dem Grenzwerthe von \(b+2ct+c\tau\) für ein verschwindendes \(\tau\), d. i.
\[=b+2ct.\]
Hier nimmt also die Geschwindigkeit der Zeit proportional zu, in jeder Zeiteinheit um \(2c\), wie oben; ihr Werth für \(t=0\) ist gleich \(b\), und die Constante \(a\) ist der Werth von \(s\) zu derselben Zeit.

Eben so findet sich für
\[s=a+bt+ct^{2}+dt^{3}\]
die Geschwindigkeit
\[=b+2ct+3dt^{2};\]
u. s. w.

\Sp{Anmerkung}. Wie man leicht im Voraus übersieht, muss sich die Form \(s=a+bt+ct^{2}\) auf die einfachere \(s_1=ct_1^{2}\) reduciren lassen, wo \(s_1\) und \(t_1\) gleichfalls den Raum und die Zeit, nur von anderen Punkten angefangen, bedeuten; \(t_1\) nämlich von dem Zeitpunkte, wo die Geschwindigkeit, gleich \(b+2ct\), Null ist, und \(s_1\) von dem Punkte des Raumes, wo sich der bewegende Punkt für \(t_1=0\) befindet. In der That geht die erstere Form in die letztere über, wenn man
\[s=s_1+a-\frac{b^{2}}{4c}\text{ und }t=t_1-\frac{b}{2c}\]
setzt.

\SecKey{1-s11}§. 11. Nicht bloss bei der Bewegung eines Punktes, sondern überhaupt bei jeder mit der Zeit sich ändernden und daher als Function von \(t\) darstellbaren Grösse \(x\), kann nach der Geschwindigkeit ihrer Aenderung gefragt werden. Aendert sich \(x\) gleichförmig, d. h. in gleichen Zeiten um gleich viel, so wird man unter der Geschwindigkeit von \(x\) die Aenderung in der Zeiteinheit zu verstehen haben und ihren constanten Werth finden, wenn man die irgend einem Zeitraume \(T_0T_1=\Delta t\) zugehörige Aenderung von \(x\), gleich \(\Delta x\), durch \(\Delta t\) dividirt. Aendert sich \(x\) ungleichförmig, so hat dieser Quotient nach verschiedener Annahme der Zeitpunkte \(T_0\) und \(T_1\) verschiedene Werthe. Er wird sich aber, wenn man \(T_0\) unverändert behält und \(T_1\) dem \(T_0\) immer näher, also \(\Delta t\) immer keiner\Sic{3}, annimmt, immer mehr einem von \(\Delta t\) unabhängigen Grenzwerthe nähern, und dieser wird als die Geschwindigkeit zur Zeit \(T_0\) zu betrachten sein.

Bedeuten \(x\), \(y\), \(z\), \(\ldots\) die Werthe mehrerer veränderlicher Grössen zur Zeit \(t\), und \(x'\), \(y'\), \(z'\), \(\ldots\) die gleichzeitigen Werthe ihrer Geschwindigkeiten. \NFolio{MB4}{33}Sind nun \(x\), \(y\), \(z\), \(\ldots\) durch eine für jeden Werth von \(t\) bestehende algebraische Gleichung mit einander verbunden, so kann daraus stets ohne Schwierigkeit eine Gleichung zwischen \(x'\), \(y'\), \(z'\), \(\ldots\) hergeleitet werden. Seien zu dem Ende \(\Delta x\), \(\Delta y\), \(\ldots\) die Incremente von \(x\), \(y\), \(\ldots\), wenn \(t\) um \(\Delta t\) wächst. Die gegebene Gleichung wird daher noch bestehen, wenn man darin für \(x\), \(y\), \(\ldots\) resp. \(x+\Delta x\), \(y+\Delta y\), \(\ldots\) setzt und damit von der Zeit \(t\) zur Zeit \(t+\Delta t\) übergeht. Von der solchergestalt geänderten Gleichung ziehe man die ursprüngliche ab und dividire die restirende durch \(\Delta t\). Indem man nun das Increment \(\Delta t\) über alle Grenzen klein werdend annimmt, und deshalb alle mit dieser Annahme verschwindenden Glieder weglässt und für \(\frac{\Delta x}{\Delta t}\), \(\frac{\Delta y}{\Delta t}\), \(\ldots\) resp. \(x'\), \(y'\), \(\ldots\) schreibt, hat man die Gleichung zwischen den Geschwindigkeiten gefunden.

\Sp{Beispiele}. Sei zwischen \(x\), \(y\), \(z\), \(\ldots\) die Gleichung
\[\EqKey{or-eq-154-1}z=a+bx+cy+\ldots \tag{1}\]
gegeben. Hieraus folgen der Reihe nach die Gleichungen
\[\begin{gathered}z+\Delta z=a+b(x+\Delta x)+c(y+\Delta y)+\ldots,\\ \Delta z=b\Delta x+c\Delta y+\ldots,\quad \frac{\Delta z}{\Delta t}=b\frac{\Delta x}{\Delta t}+c\frac{\Delta y}{\Delta t}+\ldots,\end{gathered}\]
also zuletzt
\[\EqKey{or-eq-154-1S}z'=bx'+cy'+\ldots \tag{1*}\]

Eben so findet sich aus der Gleichung
\[\EqKey{or-eq-155-2}z=xy, \tag{2}\]
nachdem man die gedachten Operationen vorgenommen hat:
\[\frac{\Delta z}{\Delta t}=x\frac{\Delta y}{\Delta t}+y\frac{\Delta x}{\Delta t}+\frac{\Delta x}{\Delta t}\Delta y.\]

Lässt man nun \(\Delta t\) unendlich klein werden, so verschwindet das letzte Glied gegen die übrigen, und es kommt:
\[\EqKey{or-eq-156-2S}z'=xy'+yx'; \tag{2*}\]
oder, wie wir dieses Resultat noch ausdrücken können: Sind \(x'\) und \(y'\) die Geschwindigkeiten, mit denen sich \(x\) und \(y\) ändern, oder kurz die Geschwindigkeiten von \(x\) und \(y\), so ist \(xy'+yx'\) die Geschwindigkeit des Productes \(xy\).

Setzt man in \Go{or-eq-155-2}{(2)} \(y=x\), so wird \(z=x^{2}\), und \Go{or-eq-156-2S}{(2*)} geht über in
\[z'=2xx',\]
d. h. \(2xx'\) ist die Geschwindigkeit von \(x^{2}\).

\NFolio{MB4}{34}Ist \(1=xy\) die vorgegebene Gleichung, also das vorige \(z\) constant, gleich \(1\), so wird \(z'=0\), mithin
\[xy'+yx'=0\text{ und }y'=-\frac{yx'}{x}=-\frac{x'}{x^{2}},\]
wegen \(y=\frac{1}{x}\); d. h. \(-\frac{x'}{x^{2}}\) ist die Geschwindigkeit von \(\frac{1}{x}\).

Die weitere Entwickelung dieses Gegenstandes gehört, wie die meisten meiner Leser schon wissen werden, in das Gebiet der Differentialrechnung. \Sp{Newton}, welcher diese Wissenschaft ähnlicherweise, wie hier, auf die Begriffe von Zeit und Bewegung gründete, nannte die Function von \(t\), welche die Geschwindigkeit einer anderen Function von \(t\) ausdrückt, die \Sp{Fluxion} der anderen; die neueren Geometer nennen sie schlechthin die aus der anderen \Sp{abgeleitete Function} [ihren ersten Differentialquotienten].

\SecKey{1-s12}§. 12. \Sp{Lehrsatz}. \emph{Ist die Bewegung eines Punktes \(P\) aus den Bewegungen mehrerer anderer Punkte \(A\), \(B\), \(\ldots\) zusammengesetzt, so ist auch in jedem Zeitpunkte \(T_0\) die Geschwindigkeit von \(P\) aus den Geschwindigkeiten von \(A\), \(B\), \(\ldots\) zusammengesetzt.}

\Sp{Beweis}. Nach \Go{or-1-s6}{§. 6} ist die gerade Linie \(P_0P_1\) aus den geraden \(A_0A_1\), \(B_0B_1\), \(\ldots\), folglich auch (\Go{or-1-s2}{§. 2}, \emph{e})
\[m.P_0P_1\text{ aus }m.A_0A_1,\quad m.B_0B_1,\quad \ldots\]
zusammengesetzt. Es ist aber, wenn \(T_0T_1\) als Zeitelement genommen wird, und \(m\), wie in \Go{or-1-s10}{§. 10}, die Anzahl der in der Zeiteinheit enthaltenen Elemente bedeutet, \(m.A_0A_1\equiv\) der Geschwindigkeit von \(A\) zur Zeit \(T_0\), \(m.B_0B_1\equiv\) der Geschwindigkeit von \(B\) zu derselben Zeit, etc.; folglich u. s. w.

\Sp{Folgerungen}. \emph{a}) Wenn die Geschwindigkeiten von \(A\), \(B\), \(\ldots\) im Verlauf der Zeit weder ihre Richtung noch ihre Grösse ändern, so wird auch die Geschwindigkeit von \(P\) eine constante Richtung und Grösse haben, d. h.:

\emph{Bewegen sich mehrere Punkte geradlinig und gleichförmig, so ist auch die aus ihnen zusammengesetzte Bewegung geradlinig und gleichförmig.}

\emph{b}) Wird eine in einer Ebene vor sich gehende Bewegung nach zwei in der Ebene sich schneidenden Geraden \(a\) und \(b\) zerlegt, so finden sich die Geschwindigkeiten der Bewegungen in \(a\) und \(b\), wenn man die Geschwindigkeit der ersteren Bewegung nach denselben Geraden zerlegt. --- Denn nach dem obigen Satze müssen die Geschwindigkeiten der zwei durch Zerlegung erhaltenen Bewegungen, wenn sie zusammengesetzt werden, die Geschwindigkeit der ursprünglichen \NFolio{MB4}{35}Bewegung wieder geben. Letztere Geschwindigkeit muss folglich in die zwei ersteren zerlegt werden können. Eine gerade Linie in der Ebene, und folglich auch die durch sie ausgedrückte Geschwindigkeit, kann aber nach den zwei Geraden \(a\) und \(b\) der Ebene nur auf Eine Weise zerlegt werden (\Go{or-1-s3}{§. 3}).

Eben so zeigt sich, dass auch bei Zerlegung einer Bewegung nach einer Ebene und einer sie schneidenden Geraden, oder nach drei sich in einem Punkte schneidenden und nicht in einer Ebene liegenden Geraden, die Geschwindigkeiten der somit entstehenden Bewegungen gefunden werden, wenn man die Geschwindigkeit der gegebenen Bewegung nach derselben Ebene und Geraden, oder nach denselben drei Geraden zerlegt.

\emph{c}) Da die Zerlegung einer Bewegung sowohl, als einer geraden Linie, in jedem der gedachten drei Fälle durch Projection bewerkstelligt werden kann (\Go{or-1-s3}{§§. 3} und \Go{or-1-s7}{7}), so lässt sich die eben gemachte Folgerung auch also aussprechen: Wird eine Bewegung auf eine Gerade oder eine Ebene projicirt, so findet sich die Geschwindigkeit der projicirten Bewegung, wenn man die Geschwindigkeit der ursprünglichen Bewegung auf dieselbe Gerade oder Ebene projicirt; oder kurz:

\emph{Die Geschwindigkeit der projicirten Bewegung ist der Projection der Geschwindigkeit der ursprünglichen Bewegung gleich.}

Dasselbe erhellet unmittelbar und noch einfacher folgendergestalt: Ist der Punkt \(A\) die Projection des Punktes \(P\), so ist auch für je zwei Zeitpunkte \(T_0\) und \(T_1\), \(A_0A_1\) von \(P_0P_1\), und \(m.A_0A_1\) von \(m.P_0P_1\) die Projection. Es sind aber letztere Linien, wenn \(T_0T_1\) als Zeitelement und \(m\) in der obigen Bedeutung genommen wird, \(\equiv\) den Geschwindigkeiten von \(A\) und \(P\) zur Zeit \(T_0\); folglich u. s. w.

\SecKey{1-s13}§. 13. \Sp{Lehrsatz}. \emph{Wenn von zwei sich bewegenden Punkten \(A\) und \(B\) die Geschwindigkeiten (sowohl der Richtung, als der Grösse nach} (\Go{or-1-s9}{§. 9})\emph{) stets einander gleich sind, so sind die Bewegungen selbst einander gleich.}

\Sp{Beweis}. Seien \(T_0T_1\), \(T_1T_2\), \(\ldots\) mehrere auf einander folgende Zeitelemente, so sind während des ersten die Geschwindigkeiten von \(A\) und \(B\), \(\equiv\frac{A_0A_1}{T_0T_1}\) und \(\equiv\frac{B_0B_1}{T_0T_1}\). Da diese einander gleich und gleichgerichtet sein sollen, so müssen \(A_0A_1\) und \(B_0B_1\) selbst einander gleich sein und einerlei Richtung haben, also
\[A_0A_1\equiv B_0B_1,\quad \text{folglich }A_0B_0\equiv A_1B_1.\]
Eben so wird bewiesen, dass \(A_1B_1\equiv A_2B_2\), u. s. w. Die Linie \(AB\) \NFolio{MB4}{36}bleibt sich daher stets gleich und parallel, und die Bewegungen von \(A\) und \(B\) sind folglich einander gleich (\Go{or-1-s4}{§. 4}).

\Sp{Folgerung}. Haben zwei Punkte stets einander gleiche Geschwindigkeiten und fallen sie in irgend einem Zeitpunkte zusammen, so werden sie dies auch in jedem anderen (\Go{or-1-s4}{§. 4}).

\Sp{Beispiel}. Bewege sich \(A\) in einer Geraden nach dem Gesetz, dass
\[\EqKey{or-eq-172-1}s=a+bt+ct^{2}. \tag{1}\]
Der Punkt \(B\) bewege sich in derselben Geraden und sei für \(t=0\) vom Anfangspunkte der Geraden um \(a\) entfernt; seine Geschwindigkeit in demselben Zeitpunkte sei gleich \(b\) und wachse in jeder Zeiteinheit um \(2c\). Nach dem, was über die durch \Go{or-eq-172-1}{(1)} ausgedrückte Bewegung in \Go{or-1-s10}{§. 10} gesagt worden, fallen daher \(A\) und \(B\) für \(t=0\) zusammen, haben für \(t=0\) gleiche Geschwindigkeiten, und so auch zu jeder anderen Zeit, weil auch die Geschwindigkeit von \(A\) in jeder Zeiteinheit um \(2c\) wächst. Die Bewegungen von \(A\) und \(B\) sind mithin identisch, und wir folgern hieraus umgekehrt: Bewegt sich ein Punkt in einer Geraden so, dass er für \(t=0\) vom Anfangspunkte der Geraden um \(a\) entfernt ist und eine Geschwindigkeit gleich \(b\) hat, und dass letztere in jeder Zeiteinheit um \(2c\) wächst, so ist seine Entfernung vom Anfangspunkte zur Zeit \(t\),
\[=a+bt+ct^{2}.\]

\SecKey{1-s14}§. 14. Nach der geradlinigen und gleichförmigen Bewegung sind die einfachsten Bewegungen die geradlinige, bei welcher sich die Grösse der Geschwindigkeit proportional der Zeit ändert, und die gleichförmige, bei welcher sich die Richtung der Geschwindigkeit proportional der Zeit, in gleichen Zeiten um gleiche Winkel, ändert. Erstere Bewegung haben wir bereits in den \Go{or-1-s10}{§§. 10} und \Go{or-1-s13}{13} betrachtet; letztere, oder die \Sp{gleichförmige Kreisbewegung}, soll uns zur Erläuterung dessen, was in \Go{or-1-s12}{§. 12} über die Projection einer Bewegung gesagt worden, dienen.

Bewege sich demnach \(P\) (\Go{or-fig-MB4_036.10}{Fig. 10}) um den festen Punkt \(O\) in einem Kreise, dessen Halbmesser \(OP=a\), von der Rechten nach der Linken mit der constanten Geschwindigkeit \(c\). Ist die Umlaufszeit im Kreise, gleich \(2U\), gegeben, so findet sich
\[c=\frac{\pi a}{U},\]
wo \(\pi\) die Ludolph'sche Zahl bezeichnet.

\Figs{\OneFig{MB4_036.10}{10}}
\NFolio{MB4}{37}Man projicire nun diese Bewegung rechtwinklig auf einen Durchmesser \(MN\) des Kreises und nenne \(A\) den Punkt, welcher die projicirte Bewegung hat. \(A\) ist hiernach der Fusspunkt des von \(P\) auf \(MN\) gefällten Perpendikels, bewegt sich zwischen \(M\) und \(N\) hin und her und gebraucht zu jedem Hin- oder Hergange die halbe Umlaufszeit \(U\).

Die Richtung, nach welcher sich \(P\) bewegt, ist die Richtung der an den Kreis in \(P\) nach der Linken hin gezogenen (auf \(OP\) perpendikularen) Tangente. Setzt man daher nach derselben Seite hin eine Linie \(OH=c\) perpendikular auf \(OP\), und fällt von \(H\) auf \(MN\) das Perpendikel \(HF\), so wird durch \(OH\) die Geschwindigkeit von \(P\) ihrer Grösse und Richtung nach dargestellt, durch \(OF\) aber, als die Projection von \(OH\) auf \(MN\), die Geschwindigkeit von \(A\). Weil die Dreiecke \(OPA\) und \(HOF\) gleichwinklig sind, so verhält sich
\[AP:OF=OP:OH=a:c.\]
Die Geschwindigkeit von \(A\) ist hiernach gleich \(AP.c:a\), also dem Perpendikel \(AP\) proportional, und daher Null, wenn \(A\) in \(M\) oder in \(N\) ist, am grössten aber, gleich \(c\), wenn \(A\) auf der Mitte \(O\) seines Weges ist.

Die Bewegung und die Geschwindigkeit von \(A\) lassen sich auch leicht durch trigonometrische Functionen ausdrücken. Zu dem Ende werde die Zahl \(\frac{c}{a}=\frac{\pi}{U}\) kurz mit \(n\) bezeichnet. Sie ist der in Theilen des Halbmessers ausgedrückte Bogen, um welchen \(P\) in der Zeiteinheit fortgeht. Nimmt man daher den Winkel von
\[57^{\circ}\,17'\,44''8=206264''8,\]
der durch einen dem Halbmesser gleichen Bogen gemessen wird, zur Maasseinheit der Winkel, so bedeutet dieselbe Zahl \(n\) auch den Winkel, um welchen sich der Halbmesser \(OP\) in der Zeiteinheit dreht, und wird deshalb die \Sp{Winkelgeschwindigkeit} von \(P\) genannt. Indem man nun alle Winkel von der Rechten nach der Linken rechnet, sei \(\alpha\) der Winkel, den der sich drehende Halbmesser \(OP\) mit dem festen \(OM\) zur Zeit \(t=0\) macht; am Ende von \(t\) ist daher dieser Winkel gleich \(\alpha+nt\), und zu eben der Zeit
\[OA=OP.\cos MOP=a\cos(\alpha+nt)\]
und
\[OF=OH\cos MOH,\]
oder, weil
\[OH=c=na\text{ und }MOH=MOP+POH=\alpha+nt+90^{\circ}\]
ist,
\[OF=-na\sin(\alpha+nt).\] \NFolio{MB4}{38}Wenn man daher für die Zeit \(t\) den Werth von \(OA\) gleich \(x\) und die Geschwindigkeit von \(A\) gleich \(x'\) setzt, und die Richtung von \(N\) nach \(M\) für die positive nimmt, so hat man die Formeln:
\[x=a\cos(\alpha+nt)\text{ und }x'=-na\sin(\alpha+nt), \tag*{I.}\]
wodurch sich für jeden Zeitpunkt der Ort des Punktes \(A\) und seine Geschwindigkeit bestimmen lassen. Je nachdem sich dabei die Werthe von \(x\) und \(x'\) positiv oder negativ finden, sind die Richtung \(OA\) und die der Geschwindigkeit von \(A\) mit der Richtung \(NM\) einerlei oder ihr entgegengesetzt.

Projicirt man gleicherweise die Bewegung von \(P\) auf den Durchmesser \(RS\), welcher den vorigen \(MN\) rechtwinklig schneidet, und fällt deshalb von \(P\) und \(H\) auf \(RS\) die Perpendikel \(PB\) und \(HG\), so ist \(B\) der Punkt, welcher die projicirte Bewegung hat, und \(OG\) seine Geschwindigkeit. Nimmt man ferner diejenige Richtung des neuen Durchmessers, welche mit \(NM\) einen Winkel von \(90^{\circ}\), nicht von \(270^{\circ}\), macht, also die Richtung \(SR\), für die positive, so ist
\[OB=OP\cos POR\text{ und }OG=OH\cos ROH,\]
oder, weil
\[POR=90^{\circ}-MOP\text{ und }ROH=MOP=\alpha+nt\]
ist, wenn man, analog mit dem Vorigen, \(OB=y\) und \(OG=y'\) setzt:
\[y=a\sin(\alpha+nt)\text{ und }y'=na\cos(\alpha+nt), \tag*{II.}\]
Formeln, welche in die vorigen übergehen, wenn man \(y\) und \(y'\) in \(x\) und \(x'\) verwandelt und \(\alpha\) um \(90^{\circ}\) wachsen lässt.

Man bemerke nur noch, dass durch die zwei rechtwinkligen Projectionen der Bewegung von \(P\) auf zwei sich rechtwinklig schneidende Gerade, sie zugleich nach diesen zwei Geraden zerlegt worden ist.

\Sp{Zusatz}. Ganz ähnliche Formeln finden statt, wenn \(P\) sich im Kreise nicht gleichförmig bewegt. Ist überhaupt \(l\) die Function von \(t\), welche den Werth des Winkels \(MOP\) am Ende der Zeit \(t\) angiebt, und \(l'\) die Geschwindigkeit dieser Function (\Go{or-1-s11}{§. 11}), so ist zu eben der Zeit der Bogen \(MP=al\), also die Geschwindigkeit, mit der er sich ändert, oder die Geschwindigkeit von \(P\), gleich \(al'\), und die in \(P\) an den Kreis gezogene Tangente ist ihre Richtung. Macht man daher, wie vorhin, \(OH\) parallel mit dieser Richtung und gleich \(al'\), und projicirt \(P\) sowohl als \(H\) rechtwinklig auf \(MN\) und \(RS\), so sind \(OF\) und \(OG\) die Geschwindigkeiten von \(A\) und \(B\), und man erhält für die Bewegung dieser Punkte, wenn man wiederum \NFolio{MB4}{39}\(OA=x\) und \(OB=y\) und ihre Geschwindigkeiten gleich \(x'\) und \(y'\) setzt:
\[\begin{aligned} x&=a\cos l, & x'&=-al'\sin l, \\ y&=a\sin l, & y'&=al'\cos l. \end{aligned}\]

Ziehen wir hieraus noch den Schluss, dass überhaupt, wenn \(l\) eine veränderliche Zahl und \(l'\) ihre Geschwindigkeit bezeichnet, die Geschwindigkeiten der trigonometrischen Functionen \(\cos l\) und \(\sin l\) resp. gleich \(-l'\sin l\) und \(l'\cos l\) sind, --- zwei Resultate, von denen das eine in das andere übergeht, wenn man \(l\) in \(90^{\circ}-l\) und damit \(l'\) in \(-l'\) verwandelt.

\ShortRule
\Head{\HeadMark{1-h184}{Zweites Kapitel. Von den Wirkungen der Kräfte}Zweites Kapitel.\NL Von den Wirkungen der Kräfte.}
\SecKey{1-s15}§. 15. Unsere bisher rein mathematischen Untersuchungen über die Bewegung wollen wir jetzt auf die uns umgebende Körperwelt anwenden, und statt der sich bewegenden mathematischen Punkte die Bewegung physischer Körper in Betrachtung ziehen, die wir aber, vor der Hand wenigstens, gleichfalls nur als Punkte, oder doch so klein annehmen wollen, dass ihre Dimensionen ganz ausser Acht gelassen werden können.

Hier tritt uns nun sogleich die der reinen Mathematik fremde Relation zwischen Ursache und Wirkung entgegen. Es ist nämlich nicht möglich, dass ein physischer Körper, welcher in Ruhe ist, ohne äussere Ursache sich zu bewegen anfange, und eben so wenig, dass ein sich bewegender Körper ohne äussere Ursache die Richtung und Geschwindigkeit seiner Bewegung ändere. Ohne eine fremde Einwirkung wird ein ruhender Körper fortwährend in Ruhe bleiben, und ein sich bewegender ohne Aufhören in gerader Linie und mit unveränderter Geschwindigkeit fortgehen. Diese allgemeine Eigenschaft der Körper, der zufolge sie ihren Zustand, er bestehe in Ruhe oder Bewegung, nicht selbstthätig zu ändern im Stande sind, wird die \Sp{Trägheit} der Körper genannt.

Welches die den Zustand der Körper ändernden Ursachen sind, untersuchen wir hier nicht näher, sondern ziehen bloss die Wirkungen derselben in Betracht, und legen uns daher Fragen von etwa \NFolio{MB4}{40}folgender Art zur Beantwortung vor: Es sind zwei oder mehrere Bewegungen gegeben; welches wird die Bewegung eines Körpers sein, wenn die Ursachen, welche einzeln ihm die gegebenen Bewegungen mittheilen, gleichzeitig auf ihn einwirken? --- Oder: ein Körper, der sich bisher geradlinig und gleichförmig bewegte, ändert plötzlich seine Richtung und seine Geschwindigkeit; nach welcher Richtung und mit welcher Geschwindigkeit wird er sich bewegen, wenn die Ursache, welche jene Aenderungen hervorbrachte, auf denselben in Ruhe sich befindenden, oder sich irgendwie anders bewegenden, Körper wirkt?

Es leuchtet ein, dass die Lösung dieser und ähnlicher Aufgaben ohne die Zuhülfenahme eines neuen Grundsatzes nicht möglich ist, eines Grundsatzes, der aus der Erfahrung geschöpft ist und die Lösung der einfachsten unter diesen Aufgaben in sich schliesst. Die Entwickelung dieses Grundsatzes und seiner unmittelbaren Folgen wird der Gegenstand der nächsten Paragraphen sein.

\SecKey{1-s16}§. 16. Die Ursache, welche einen ruhenden Körper in Bewegung setzt und die Richtung und Geschwindigkeit eines sich bewegenden zu ändern vermag, nennt man \Sp{Kraft}. Die Richtung, nach welcher ein vorher ruhender Körper, durch eine Kraft getrieben, sich zu bewegen anfängt, heisst die \Sp{Richtung} der Kraft.

Zwei Kräfte heissen einander gleich, wenn sie, nach entgegengesetzten Richtungen auf einen Körper wirkend, mit einander im Gleichgewichte sind. Von zwei Kräften nennt man die eine das \(n\)-fache der anderen, wenn \(n\) der anderen gleiche und nach einerlei Richtung auf einen Körper wirkende Kräfte der ersteren Kraft, sobald diese nach entgegengesetzter Richtung am Körper angebracht wird, das Gleichgewicht halten.

Hiernach kann man das Verhältniss zwischen Kräften immer durch Zahlen, so nahe als man will, ausdrücken; denn man wird von zwei Kräften sagen, dass sie sich wie die Zahlen \(m\) und \(n\) verhalten, wenn es eine dritte Kraft giebt, von welcher die eine jener beiden das \(m\)-fache, die andere das \(n\)-fache ist. Kräfte können daher sehr passend auch durch gerade Linien ausgedrückt werden, welche die Richtungen der Kräfte haben, und deren Längen den Zahlenwerthen der Kräfte proportional sind. Eine Kraft wird man hiernach aus zwei oder mehreren anderen Kräften \Sp{zusammengesetzt} nennen, wenn die Linie, welche die erstere ausdrückt, aus den die letzteren darstellenden Linien zusammengesetzt ist.

Dieses vorausgeschickt, zeigt nun die Statik, dass, wenn Kräfte in beliebiger Anzahl sich an einem Körper \(A\) das Gleichgewicht \NFolio{MB4}{41}halten, man, ohne das Gleichgewicht aufzuheben, statt zweier oder mehrerer derselben die aus ihnen zusammengesetzte substituiren kann; --- also statt zweier Kräfte, welche nach einerlei, oder nach entgegengesetzter Richtung wirken, eine Kraft, welche im ersteren Falle der Summe, im letzteren der Differenz jener zwei Kräfte gleich ist und die Richtung der grösseren hat. Machen aber zwei der auf \(A\) wirkenden Kräfte, \(AB\) und \(AC\) (\Go{or-fig-MB4_041.11}{Fig. 11}), einen Winkel mit einander, so ergänze man denselben zu einem Parallelogramm \(BACD\), und es wird die aus \(A\) zu ziehende Diagonale \(AD\) des letzteren die statt \(AB\) und \(AC\) zu setzende Kraft darstellen. Denn es ist \(AD\) aus \(AB\) und \(BD\), folglich auch, weil \(BD\equiv AC\), aus \(AB\) und \(AC\) zusammengesetzt [Satz vom Parallelogramm der Kräfte].

Noch folgt hieraus, dass eine Kraft \(AE\), welche mit \(AB\) und \(AC\) das Gleichgewicht halten soll, der Kraft \(AD\) gleich und entgegengesetzt sein muss; und überhaupt: Sollen mehrere auf einen Körper wirkende Kräfte sich das Gleichgewicht halten, so muss jede derselben der aus den jedesmal übrigen zusammengesetzten gleich und entgegengesetzt sein, oder, was dasselbe ist, die Zusammensetzung aller Kräfte muss Null geben.

\Figs{\OneFig{MB4_041.11}{11}}
Sind mehrere auf einen Körper \(A\) wirkende Kräfte nicht im Gleichgewichte, sondern bewegen sie ihn, und sind \(AB\), \(AC\) irgend zwei derselben, so füge man noch die aus letzteren beiden zusammengesetzte Kraft und die dieser gleiche und entgegengesetzte \(AE\) hinzu. Weil \(AD\) und \(AE\) für sich im Gleichgewichte sind, so wird durch diese Hinzufügung die Bewegung von \(A\) nicht geändert. Eben so wenig aber wird dieses geschehen, wenn man \(AB\), \(AC\) und \(AE\), als drei für sich im Gleichgewichte stehende Kräfte, entfernt, so dass \(AD\) anstatt der anfänglichen \(AB\) und \(AC\) zurückbleibt. So wie vorhin das Gleichgewicht, bleibt daher auch die von mehreren Kräften hervorgebrachte Bewegung eines Körpers ungeändert, wenn man statt zweier, oder statt dreier, etc. oder auch statt aller, die aus ihnen zusammengesetzte Kraft substituirt.

\SecKey{1-s17}§. 17. Jede Kraft wirkt auf einen Körper längere oder kürzere Zeit ununterbrochen fort. Zur Erleichterung der Untersuchung wollen wir uns aber fürs Erste jede Kraft nur augenblicklich oder stossweise wirkend denken. Ein vorher ruhender Körper wird daher von dem Zeitpunkte an, in welchem er einen solchen Stoss empfängt, nach der Richtung desselben mit einer von dessen Stärke abhängenden \NFolio{MB4}{42}constanten Geschwindigkeit fortgehen, und dieses so lange, bis ein anderer Stoss seine Bewegung ändert, oder ganz aufhebt.

Ob nun die einem Körper durch einen Stoss ertheilte Geschwindigkeit dem Stosse geradezu proportional ist, so dass z. B. ein Stoss, doppelt so gross als ein anderer, oder zwei dem anderen gleiche und nach einerlei Richtung erfolgende Stösse, eine doppelt so grosse Geschwindigkeit als der andere hervorbringen, oder ob die Geschwindigkeit nach irgend einem anderen weniger einfachen Gesetze von der Stärke des Stosses abhängt, darüber können wir nicht a priori, sondern erst durch Erfahrung entscheiden. Diese aber stimmt in der That mit allen Resultaten überein, welche sich theoretisch unter Annahme jenes einfachsten Verhältnisses zwischen Stoss und Geschwindigkeit ergeben. Wir stellen daher, als wahres Naturgesetz, und zugleich als das nach \Go{or-1-s15}{§. 15} noch nöthige \Sp{Axiom}, den Satz auf:

\emph{Die von verschiedenen Kräften einem Körper ertheilten Geschwindigkeiten sind den Kräften selbst proportional.}

\SecKey{1-s18}§. 18. \Sp{Folgerungen}. \emph{a}) Empfängt ein ruhender Körper gleichzeitig mehrere Stösse \(a\), \(b\), \(c\), \(\ldots\), sei es nach einerlei oder nach verschiedenen Richtungen, so ist die Geschwindigkeit, mit welcher er sich zu bewegen anfängt, aus den Geschwindigkeiten, welche ihm die Stösse einzeln ertheilen, zusammengesetzt. Denn die Stösse \(a\), \(b\), \(c\), \(\ldots\) sind (\Go{or-1-s16}{§. 16} zu Ende) gleichwirkend mit einem einzigen aus ihnen zusammengesetzten Stosse \(x\), und dem Grundsatze zufolge sind die von \(a\), \(b\), \(c\), \(\ldots\) und \(x\) erzeugten Geschwindigkeiten den Stössen \(a\), \(b\), \(c\), \(\ldots\) und \(x\) selbst proportional; folglich u. s. w.

\emph{b}) Empfängt ein anfangs ruhender Körper nicht gleichzeitig, sondern in auf einander folgenden Zeitpunkten \(T_0\), \(T_1\), \(T_2\), \(\ldots\) Stösse, welche einzeln dem ruhenden die (ihrer Grösse und Richtung nach gegebenen) Geschwindigkeiten \(c_0\), \(c_1\), \(c_2\), \(\ldots\) resp. ertheilen würden, so wird er sich während des Zeitraumes \(T_0T_1\) mit der Geschwindigkeit \(c_0\) bewegen. Für seine fernere Bewegung ist es nun offenbar gleichgültig, wie lange vor \(T_1\) er die Geschwindigkeit \(c_0\) gehabt hat, und man kann daher in dieser Hinsicht auch annehmen, dass er erst zur Zeit \(T_1\) diese Geschwindigkeit erhält. Hiermit verbindet sich die ihm zu derselben Zeit mitgetheilte Geschwindigkeit \(c_1\), und er bewegt sich daher während \(T_1T_2\) mit der aus \(c_0\) und \(c_1\) zusammengesetzten Geschwindigkeit. Eben so ist seine Geschwindigkeit während \(T_2T_3\) aus \(c_0\), \(c_1\), \(c_2\) zusammengesetzt, u. s. w. Die Bahn, die der Körper somit beschreibt, ist im Allgemeinen eine gebrochene gerade Linie, und nur dann eine einfache Gerade, wenn \NFolio{MB4}{43}die Stösse nach einerlei Richtung, oder auch zum Theil nach entgegengesetzter Richtung, geschehen. Die Geschwindigkeiten während \(T_0T_1\), \(T_1T_2\), \(T_2T_3\), etc. sind in diesem Falle
\[c_0,\quad c_0+c_1,\quad c_0+c_1+c_2,\quad\text{etc.},\]
wo diejenigen \(c\), welche von entgegengesetzten Stössen hervorgebracht werden, mit negativen Zeichen zu nehmen sind. --- Haben alle Stösse nicht nur einerlei Richtung, sondern auch einerlei Stärke, so ist \(c_0=c_1=c_2=\text{etc.}\), und die successiven Geschwindigkeiten sind gleich \(c_0\), \(2c_0\), \(3c_0\), \(4c_0\), etc.

\SecKey{1-s19}§. 19. Suchen wir jetzt die umgekehrte Aufgabe zu lösen und den Stoss zu bestimmen, welcher erfolgen muss, wenn ein anfänglich in der Geraden \(MB\) (\Go{or-fig-MB4_043.12}{Fig. 12}) mit einer Geschwindigkeit gleich \(AB\) sich bewegender Körper von \(B\) aus in der Richtung \(BN\) mit einer Geschwindigkeit gleich \(BC\) fortgeht. Nach dem Vorigen muss der gesuchte Stoss dem Körper, wenn er in \(B\) ist, eine Geschwindigkeit beibringen, welche, mit der Geschwindigkeit \(AB\) zusammengesetzt, die \(BC\) giebt. Man mache deshalb in der Verlängerung von \(MB\) das Stück \(BD=AB\), und es wird die Linie \(DC\), weil sie, mit \(AB\equiv BD\) zusammengesetzt, die \(BC\) giebt, die von dem Stoss zu erzeugende Geschwindigkeit ihrer Grösse und Richtung nach darstellen; oder: man mache \(AE\equiv BC\), so ist \(BC\) aus \(AB\) und \(BE\) zusammengesetzt, und daher \(BE\) (\(\equiv DC\)) die gesuchte Geschwindigkeit.

\Figs{\OneFig{MB4_043.12}{12}}
Die letztere Construction lässt sich auch durch die Vorstellung begründen, der Körper erhalte, in \(B\) angelangt, einen Stoss \(BA\), welcher die anfängliche Geschwindigkeit aufhebt, und einen Stoss \(BC\), welcher ihm die nachherige ertheilt. Der gesuchte Stoss wird folglich aus diesen beiden zusammengesetzt und mithin die Diagonale \(BE\) des zu einem Parallelogramm ergänzten Winkels \(ABC\) sein.

In dem besonderen Falle, wenn \(MB\) und \(BN\) eine Gerade ausmachen, liegen auch \(D\) und \(E\) in dieser Geraden, und es ist die Geschwindigkeit, welche der Stoss in \(B\) dem Körper beibringt, gleich
\[DC=BE=BC-AB,\]
und nach \(N\) oder \(M\) gerichtet, je nachdem \(BC\) oder \(AB\) die grössere Geschwindigkeit ist.

\SecKey{1-s20}\NFolio{MB4}{44}§. 20. Bei den in der Folge zu betrachtenden Bewegungen ändern sich die Richtung und die Geschwindigkeit nicht, wie vorhin, mit einem Male, sondern stetig. Wie aber schon bemerkt worden, kann man auch die Aenderungen einer stetigen Bewegung als plötzlich eintretend sich vorstellen, wenn man nur die Zeitpunkte ihres Eintrittes unendlich nahe auf einander folgend annimmt. Wir denken uns demnach die Zeit in einander gleiche Elemente \(T_0T_1\), \(T_1T_2\), \(T_2T_3\), \(\ldots\) getheilt, deren stets eine und dieselbe Anzahl, gleich \(m\), auf die Zeiteinheit gehen, und substituiren für die wirkliche Bewegung eines Körpers \(A\) eine andere, bei welcher \(A\) in den Zeitpunkten \(T_0\), \(T_1\), \(T_2\), \(\ldots\) dieselben Oerter \(A_0\), \(A_1\), \(A_2\), \(\ldots\) (\Go{or-fig-MB4_044.13}{Fig. 13}), wie bei der wirklichen, einnimmt, von jedem derselben aber zum nächstfolgenden sich geradlinig und gleichförmig bewegt. Hiernach sind die Geschwindigkeiten von \(A\) während \(T_0T_1\), \(T_1T_2\), etc. \(\equiv m.A_0A_1\), \(m.A_1A_2\), etc. Man mache nun
\[\begin{aligned} A_0B_1&\equiv A_1A_2, \\ A_1B_2&\equiv A_2A_3, \\ A_2B_3&\equiv A_3A_4,\quad\text{etc.} \end{aligned}\]
so ist (\Go{or-1-s19}{§. 19}) \(m.A_1B_1\) die Geschwindigkeit, die dem Körper in \(A_1\), also zur Zeit \(T_1\), durch einen Stoss ertheilt werden muss, damit sich seine vorhergehende Geschwindigkeit \(m.A_0A_1\) in die nachfolgende \(m.A_1A_2\) umwandelt. Eben so muss der Körper in \(A_2\), \(A_3\), \(\ldots\) Stösse erhalten, die ihm die Geschwindigkeiten \(m.A_2B_2\), \(m.A_3B_3\), \(\ldots\) beibringen.

\Figs{\OneFig{MB4_044.13}{13}}
Nehmen wir nun zuvörderst an, dass alle diese Geschwindigkeiten, und folglich auch die zu Anfang jedes der einander gleichen Zeitelemente erfolgenden Stösse, einander gleich und gleichgerichtet seien. Man sagt alsdann, dass auf den Körper nach derselben Richtung eine \Sp{constante beschleunigende Kraft} wirke. Der Körper wird dann, wenn er anfangs in Ruhe war, nach der Richtung der Kraft geradlinig fortgehen, und seine Geschwindigkeit während des zweiten, dritten, \(\ldots\) \(m\)-ten Zeitelements wird gleich \(2\gamma\), \(3\gamma\), \(\ldots\) \(m\gamma\) sein, wenn \(\gamma\) die Geschwindigkeit während des ersten Elementes oder diejenige bedeutet, welche ein einzelner Stoss ertheilt (\Go{or-1-s18}{§. 18}). Die Geschwindigkeit wird mithin der Zeit proportional, in jeder Zeiteinheit um \(m\gamma\), wachsen, und die Bewegung des Körpers wird eine gleichförmig beschleunigte sein (\Go{or-1-s10}{§. 10}).

\NFolio{MB4}{45}Zwei constante beschleunigende Kräfte haben wir einander gleich zu nennen, wenn jeder Stoss der einen Kraft jedem Stosse der anderen gleich ist. Der anfangs ruhende Körper wird hiernach, unter dem Einflusse der einen, dieselbe gleichförmig beschleunigte Bewegung, wie unter dem Einflusse der anderen, annehmen, d. h. seine Geschwindigkeit wird in jeder Zeiteinheit das eine Mal um eben so viel, als das andere Mal, wachsen.

Eine constante beschleunigende Kraft \(P\) ist nach \Go{or-1-s16}{§. 16} das \(p\)-fache einer anderen Kraft \(Q\) derselben Art zu nennen, wenn \(p\) der anderen gleiche und nach einerlei Richtung wirkende Kräfte dieselbe Bewegung, wie \(P\) allein, hervorbringen. Wirken aber die \(p\) Kräfte zusammen, so empfängt der Körper zu Anfang jedes Zeitelementes \(p\) Stösse, welche in Vereinigung ihm eine \(p\)-mal so grosse Geschwindigkeit, als jeder Stoss einzeln, beibringen. Es wird daher unter der Wirkung der Kraft \(P\), wenn sie das \(p\)-fache von \(Q\) ist, und wenn der Körper, wie vorhin, jedesmal ruhend vorausgesetzt wird, die constante Zunahme der Geschwindigkeit in jeder Zeiteinheit \(p\)-mal so gross sein, als wenn die Kraft \(Q\) wirkt. Constante beschleunigende Kräfte verhalten sich hiernach, wie die von ihnen in der Zeiteinheit (oder überhaupt in gleicher Zeit) erzeugten Incremente der Geschwindigkeit; und wenn man daher, wie es gebräuchlich ist, und auch hier geschehen soll, diejenige constante Kraft \(=1\) setzt, unter deren Wirkung das Increment der Geschwindigkeit in jeder Zeiteinheit \(=1\) ist, so wird man jede andere constante Kraft durch dieselbe Zahl auszudrücken haben, welche das von der Kraft in jeder Zeiteinheit bewirkte Increment der Geschwindigkeit ausdrückt, --- also durch \(m\gamma\), wenn \(\gamma\) die von einem einzelnen Stosse erzeugte Geschwindigkeit ist, --- oder durch \(mm.A_1B_1\), wo \(A_1B_1\) den Weg vorstellt, den der von einem einzelnen Stosse getriebene Körper (mit der Geschwindigkeit \(\gamma=m.A_1B_1\)) in jedem Zeitelemente zurücklegt.

So ist z. B. beim freien Falle der Körper, als einer geradlinigen nach unten gerichteten Bewegung, deren Geschwindigkeit in jeder Secunde um \(30\) Fuss wächst, eine nach unten gerichtete constante Kraft, gleich \(30\), thätig, wenn die Secunde zur Zeiteinheit und der Fuss zur Linieneinheit genommen wird. Man nennt diese Kraft die \Sp{Schwerkraft}.

\SecKey{1-s21}§. 21. Im Allgemeinen sind bei einer gegebenen Bewegung \(A_0A_1A_2\ldots\) die Geschwindigkeiten \(m.A_1B_1\), \(m.A_2B_2\), \(\ldots\), und mithin auch die in gleichen Zeitelementen auf einander folgenden Stösse, welche zur Erzeugung jener Bewegung dem Körper ertheilt werden \NFolio{MB4}{46}müssen, von einem Elemente zum anderen entweder ihrer Richtung, oder ihrer Grösse nach, oder in beiderlei Hinsicht, verschieden. Man sagt alsdann, dass der Körper von einer \Sp{veränderlichen beschleunigenden Kraft} getrieben werde, und bestimmt deren Richtung und Grösse zu einer gewissen Zeit aus dem gleichzeitig stattfindenden Stosse eben so, als wie die Richtung und Grösse einer constanten Kraft aus einem der einander dann gleichen und gleichgerichteten Stösse bestimmt wird. Die den Körper \(A\) treibende veränderliche Kraft hat hiernach in den Zeitpunkten \(T_1\), \(T_2\), \(\ldots\) die Richtungen \(A_1B_1\), \(A_2B_2\), \(\ldots\) und die Werthe \(mm.A_1B_1\), \(mm.A_2B_2\), \(\ldots\).

In dem Falle, wenn die Bewegung von \(A\) geradlinig ist, liegen \(A_0\), \(A_1\), \(A_2\), \(\ldots\), mithin auch \(B_1\), \(B_2\), \(\ldots\) in derselben Geraden, und es ist
\[A_1B_1=A_1A_2-A_0A_1.\]
Die beschleunigende Kraft hat dann folglich dieselbe Linie, in welcher sich der Körper bewegt, zu ihrer Richtung, und ihre Grösse zur Zeit \(T_1\) ist gleich
\[mm.A_1B_1=m(m.A_1A_2-m.A_0A_1),\]
gleich dem \(m\)-fachen des Wachsthums von \(m.A_0A_1\) während des Elements \(T_0T_1\), also gleich der Geschwindigkeit, mit welcher \(m.A_0A_1\) wächst (\Go{or-1-s11}{§. 11}), d. h.:

\emph{Bei der Bewegung eines Körpers in gerader Linie ist die beschleunigende Kraft stets der Geschwindigkeit gleich, mit welcher sich die Geschwindigkeit des Körpers ändert.}

Ist daher die Entfernung \(x\) des Körpers zur Zeit \(t\) von einem beliebig gewählten Anfangspunkte der Linie, als eine Function von \(t\) gegeben, und heisst \(x'\), wie in \Go{or-1-s11}{§. 11}, die daraus abzuleitende Geschwindigkeit von \(x\), sowie \(x''\) die Geschwindigkeit von \(x'\), so ist \(x'\) die Geschwindigkeit des Körpers zur Zeit \(t\), und \(x''\) die ihn zu derselben Zeit beschleunigende Kraft.

\Sp{Beispiele}. 1) Sei
\[x=a+bt+ct^{2},\]
so ist
\[x'=b+2ct\text{ und }x''=2c,\]
also die Kraft constant und der Zunahme von \(x'\) in der Zeiteinheit gleich, wie uns schon bekannt war.

2) Bewegt sich ein Körper \(A\) (\Go{or-fig-MB4_036.10}{Fig. 10}) zwischen den Punkten \(M\) und \(N\) nach dem in \Go{or-1-s14}{§. 14} geometrisch dargestellten und durch die Formel
\[x=a\cos(\alpha+nt)\] \NFolio{MB4}{47}ausgedrückten Gesetze hin und zurück, so ist
\[x'=-na\sin(\alpha+nt),\]
und da nach den Formeln II. ebds. von \(a\sin(\alpha+nt)\) die Geschwindigkeit gleich \(na\cos(\alpha+nt)\) ist, so wird
\[x''=-nna\cos(\alpha+nt)=-nnx=-nn.OA=nn.AO.\]
Die Kraft treibt daher den Körper \(A\) stets nach dem Mittelpunkte \(O\) hin und ist dem Abstande des \(A\) von \(O\) proportional.

Dasselbe folgt aus der Formel
\[y=a\sin(\alpha+nt)\]
für den zwischen \(R\) und \(S\) sich bewegenden Körper \(B\). Denn seine Geschwindigkeit ist
\[y'=na\cos(\alpha+nt),\]
und mithin die ihn beschleunigende Kraft
\[y''=-nna\sin(\alpha+nt)=-nny=nn.BO.\]

\Figs{\OneFig{MB4_047.10}{10}}
\SecKey{1-s22}§. 22. Ein Resultat, welches dem im vorigen Paragraphen für die geradlinige Bewegung erhaltenen ganz analog ist, ergiebt sich auch für die krummlinige. Zu dem Ende lasse man einen Punkt \(H\) (\Go{or-fig-MB4_044.13}{Fig. 13}) sich so bewegen, dass sein Abstand \(OH\) von einem festen Punkte \(O\) stets gleich und gleichgerichtet der Linie ist, welche die Geschwindigkeit des Körpers \(A\) ausdrückt, dass also
\[\begin{gathered} OH_0\equiv m.A_0A_1, \\ OH_1\equiv m.A_1A_2\equiv m.A_0B_1,\quad\text{etc.} \end{gathered}\]

Es folgt hieraus (\Go{or-1-s1}{§. 1}, IV)
\[H_0H_1\equiv m.A_1B_1\]
und
\[m.H_0H_1\equiv mm.A_1B_1,\]
d. h. \emph{die einen beliebig sich bewegenden Körper beschleunigende Kraft wird ihrer Grösse und Richtung nach durch die Geschwindigkeit eines Punktes \(H\) ausgedrückt, der sich so bewegt, dass sein Abstand von einem festen Punkte \(O\) stets gleich und gleichgerichtet der Geschwindigkeit des Körpers ist.}

\Figs{\OneFig{MB4_047.13}{13}}
So hatten wir in \Go{or-1-s14}{§. 14} bei dem sich gleichförmig um \(O\) (\Go{or-fig-MB4_036.10}{Fig. 10}) in einem Kreise nach der Linken bewegenden Körper \(P\) die Linie \NFolio{MB4}{48}\(OH\equiv\) der constanten Geschwindigkeit von \(P\) gemacht, also den Winkel \(POH=90^{\circ}\) und \(OH=c\). Bei der gleichförmigen Kreisbewegung von \(P\) wird sich daher der Punkt \(H\) in derselben Zeit, wie \(P\), gleichförmig um \(O\) nach der Linken in einem Kreise bewegen, dessen Halbmesser gleich \(c\) ist. Da sich bei gleichen Umlaufszeiten die Geschwindigkeiten gleichförmiger Kreisbewegungen (von \(P\) und \(H\)) offenbar wie die Halbmesser der Kreise (\(a\) und \(c\)) verhalten, und da die Geschwindigkeit von \(P\) gleich \(c\) ist, so ist die von \(H\) gleich \(cc:a\); die Richtung derselben ist perpendikular auf \(OH\) nach der Linken zu, also parallel mit \(PO\). Nach dem vorigen Satze wird daher die Bewegung eines Körpers mit der constanten Geschwindigkeit \(c\) in einem Kreise, dessen Halbmesser \(a\) ist, durch eine Kraft gleich
\[\frac{cc}{a}=\frac{\pi\pi}{UU}a=nna\quad\text{(§. 14)}\]
hervorgebracht, welche den Körper stets nach dem Mittelpunkte des Kreises treibt.

\Sp{Anmerkung}. Wie aus den \Go{or-1-s10}{§§. 10} und \Go{or-1-s11}{11} hervorgeht, ist die Geschwindigkeit einer sich mit der Zeit ändernden Grösse \(x\) das \(m\)-fache der Aenderung von \(x\) während eines Zeitelementes. Ist nun das sich Aendernde eine gerade Linie \(OH\), die nicht bloss ihre Grösse, sondern auch ihre Richtung ändert, zur Zeit \(T_0\), \(\equiv OH_0\), und zur Zeit \(T_1\), \(\equiv OH_1\) ist, so wird man unter ihrer Aenderung während des Elementes \(T_0T_1\), wenn man dabei die Grösse und Richtung zugleich berücksichtigt, nicht den bloss arithmetisch zu bestimmenden Ueberschuss von \(OH_1\) über \(OH_0\), sondern die Linie \(H_0H_1\) zu verstehen haben, als welche, mit \(OH_0\) geometrisch zusammengesetzt, \(OH_1\) giebt. Die Geschwindigkeit, mit der sich die Linie \(OH\) (zur Zeit \(T_0\) oder \(T_1\)) ändert, wird folglich \(\equiv m.H_0H_1\), also eine Linie sein, die wiederum nicht bloss ihrer Grösse, sondern auch ihrer Richtung nach, im Allgemeinen sich ändert. Es ist aber \(OH\equiv\) der Geschwindigkeit von \(A\), und
\[m.H_0H_1\equiv\text{ der auf }A\text{ wirkenden Kraft;}\]
mithin können wir in dem erklärten Sinne, wie bei jeder geradlinigen, so auch bei jeder krummlinigen Bewegung sagen, \emph{dass die beschleunigende Kraft, welche sie hervorbringt, gleich und gleichgerichtet der Geschwindigkeit ist, mit welcher sich die Geschwindigkeit des Körpers ändert.}

\SecKey{1-s23}§. 23. \Sp{Zusätze}. \emph{a}) Der vorhin erhaltene und für die ganze Folge sehr wichtige Satz,

\emph{dass bei einer gleichförmigen Kreisbewegung die beschleunigende Kraft stets nach dem Mittelpunkte des Kreises gerichtet und dem Quadrate der Geschwindigkeit \(c\), dividirt durch den Halbmesser \(a\) des Kreises, gleich ist,}

\noindent lässt sich folgendergestalt noch etwas anschaulicher darthun. --- Wegen der Gleichförmigkeit der Bewegung sind \(A_0A_1\), \(A_1A_2\), \(\ldots\) von \NFolio{MB4}{49}gleicher Länge, und es lässt sich daher die Bahn \(A_0A_1A_2\ldots\) als ein in den Kreis (\Go{or-fig-MB4_049.14}{Fig. 14}) beschriebenes reguläres Vieleck betrachten; die Linie \(A_1O\) nach dem Mittelpunkte \(O\) des Kreises halbirt folglich den Winkel \(A_0A_1A_2\). Ferner ist hier das Parallelogramm \(A_0A_1A_2B_1\) ein Rhombus; die Diagonale \(A_1B_1\), oder die Richtung der Kraft, halbirt mithin gleichfalls den Winkel \(A_0A_1A_2\) und ist daher nach dem Mittelpunkte \(O\) gerichtet. Dabei sind die Dreiecke \(A_1A_0B_1\) und \(A_0OA_1\) einander ähnlich, weil sie gleichschenklig sind und den Winkel \(A_0A_1B_1\) gemein haben. Es verhält sich daher
\[OA_0:A_0A_1=A_0A_1:A_1B_1,\]
mithin auch
\[OA_0:m.A_0A_1=m.A_0A_1:mm.A_1B_1,\]
folglich etc.

\Figs{\OneFig{MB4_049.14}{14}}
\emph{b}) Ganz durch dieselben Schlüsse zeigt sich, dass auch bei jeder anderen krummlinigen Bewegung, wenn sie gleichförmig, und daher \(A_0A_1=A_1A_2=\ldots\) ist, die Kraft in \(A_1\) nach dem Mittelpunkte \(O\) des durch \(A_0\), \(A_1\), \(A_2\) zu beschreibenden Kreises gerichtet und
\[=mm\cdot\frac{A_0A_1^{2}}{OA_0}\]
ist; d. h. bei einer gleichförmigen krummlinigen Bewegung ist die beschleunigende Kraft nach dem Mittelpunkte des an die Bahn durch den jedesmaligen Ort des Körpers beschriebenen Krümmungskreises gerichtet, also in der Krümmungsebene enthalten und darin, normal auf der Bahn, von der erhabenen nach der hohlen Seite gerichtet; ihre Stärke aber ist dem Quadrate der Geschwindigkeit, dividirt durch den Krümmungshalbmesser, gleich, und daher der Krümmung selbst proportional.

\emph{c}) Ist die krummlinige Bewegung ungleichförmig, so muss, ausser der eben so wie vorhin im Punkte \(A_1\) bestimmten Kraft, noch eine zweite thätig sein. Denn erstere würde zwar bewirken, dass der Körper in dem nächstfolgenden Zeitelemente nach der veränderten Richtung \(A_1A_2\) fortginge; allein die Grösse der Geschwindigkeit würde unverändert gleich \(m.A_0A_1\) geblieben sein. Mithin muss noch in der Richtung \(A_1A_2\), d. h. in tangentieller Richtung, eine Kraft wirken, welche die Veränderung der Grösse der Geschwindigkeit in \(m.A_1A_2\) hervorbringt, also eine Kraft
\[=mm(A_1A_2-A_0A_1).\] \NFolio{MB4}{50}Dies führt uns zu folgendem Resultate:

\emph{Die beschleunigende Kraft, durch welche eine sich stetig ändernde Bewegung hervorgebracht wird, ist stets in der Krümmungsebene der Bahn enthalten. Zerlegt man diese Kraft, wie sie zu einer gewissen Zeit \(T_1\) statt hat, in zwei Kräfte, von denen die eine normal auf der Bahn ist und daher \Sp{Normalkraft} heisst, die andere in tangentieller Richtung wirkt und daher \Sp{Tangentialkraft} genannt wird, so ist die Normalkraft eben so gross, als wenn von \(T_1\) an sich nicht mehr die Geschwindigkeit, sondern bloss die Richtung änderte, also eben so gross, als bei einer Bewegung mit derselben Geschwindigkeit in einem Kreise, der dieselbe Krümmung hat, wie die Bahn zur Zeit \(T_1\); die Tangentialkraft aber ist eben so gross, als wenn von \(T_1\) an sich nicht mehr die Richtung, sondern bloss die Geschwindigkeit änderte, also eben so gross, als bei einer geradlinigen Bewegung, deren Geschwindigkeit sich nach demselben Gesetze, wie bei der krummlinigen, ändert.}

\SecKey{1-s24}§. 24. \Sp{Lehrsatz}. \emph{Ist eine Bewegung (von \(A\)) aus zwei oder mehreren Bewegungen (von \(C\), \(D\), \(\ldots\)) zusammengesetzt, so ist auch in jedem Zeitpunkte die Kraft, durch welche die erstere Bewegung hervorgebracht wird, zusammengesetzt aus den Kräften, welche die letzteren hervorbringen.}

\Sp{Beweis}. Die auf \(A\) zur Zeit \(T_1\) wirkende Kraft ist \(\equiv mm.A_1B_1\equiv\) dem \(mm\)-fachen einer Linie, sie heisse \(a\), welche aus \(A_1A_0\) und \(A_0B_1\) oder \(A_1A_2\) zusammengesetzt ist (\Go{or-1-s21}{§. 21}); und eben so sind die gleichzeitig auf \(C\), \(D\), \(\ldots\) wirkenden Kräfte \(\equiv\) den \(mm\)-fachen von Linien \(c\), \(d\), \(\ldots\), von denen \(c\) aus \(C_1C_0\) und \(C_1C_2\), \(d\) aus \(D_1D_0\) und \(D_1D_2\) zusammengesetzt ist. Es ist daher nur zu beweisen, dass die aus \(A_1A_0\) und \(A_1A_2\) zusammengesetzte Linie \(a\) durch Zusammensetzung von \(c\), \(d\), \(\ldots\) d. i. von \(C_1C_0\), \(C_1C_2\), \(D_1D_0\), \(D_1D_2\), \(\ldots\) gefunden wird. Dies folgt aber sogleich daraus, dass nach der Voraussetzung \(A_1A_0\) aus \(C_1C_0\), \(D_1D_0\), \(\ldots\) und \(A_1A_2\) aus \(C_1C_2\), \(D_1D_2\), \(\ldots\) zusammengesetzt ist (\Go{or-1-s6}{§. 6}).

\Sp{Anderer Beweis}. Weil die Bewegung von \(A\) aus denen von \(C\), \(D\), \(\ldots\) zusammengesetzt ist, so ist es auch die Geschwindigkeit von \(A\) aus den Geschwindigkeiten von \(C\), \(D\), \(\ldots\) (\Go{or-1-s12}{§. 12}). Lässt man daher die Punkte \(H\), \(K\), \(L\), \(\ldots\) sich so bewegen, dass ihre Abstände von einem festen Punkte \(O\) resp. den Geschwindigkeiten von \(A\), \(C\), \(D\), \(\ldots\) stets gleich und gleichgerichtet sind, so ist stets \(OH\) aus \(OK\), \(OL\), \(\ldots\), folglich die Bewegung von \(H\) aus denen von \(K\), \(L\), \(\ldots\), folglich auch stets die Geschwindigkeit von \(H\) aus denen von \(K\), \(L\), \(\ldots\) (\Go{or-1-s12}{§. 12}), d. i. (\Go{or-1-s22}{§. 22}) die auf \(A\) wirkende Kraft aus denen, welche auf \(C\), \(D\), \(\ldots\) wirken, zusammengesetzt.

\NFolio{MB4}{51}\Sp{Folgerungen}. \emph{a}) Hat \(B\) (\Go{or-fig-MB4_025.8}{Fig. 8}, S. 25) gegen einen festen Punkt \(F\) dieselbe Bewegung, welche \(P\) gegen \(A\) hat, so ist (\Go{or-1-s5}{§. 5}) die Bewegung von \(P\) aus denen von \(A\) und \(B\), folglich auch \(p\) aus \(a\) und \(b\) zusammengesetzt, wenn \(a\), \(b\), \(p\) die Kräfte bezeichnen, welche die Bewegungen von \(A\), \(B\), \(P\) hervorbringen; folglich ist \(b\) aus \(p\) und der nach entgegengesetzter Richtung genommenen Kraft \(a\) zusammengesetzt (\Go{or-1-s2}{§. 2}, \emph{d}). Aus den Kräften \(a\) und \(p\), durch welche die Bewegungen zweier Körper \(A\) und \(P\) erzeugt werden, wird demnach, wenn man, die Bewegung von \(P\) gegen \(A\) unverändert lassend, \(A\) ruhend annimmt, die Kraft, welche dann auf \(P\) wirken muss, gefunden, wenn man \(p\) mit der nach entgegengesetzter Richtung genommenen Kraft \(a\) zusammensetzt.

\emph{b}) Wird eine Bewegung auf eine der drei in \Go{or-1-s12}{§. 12}, \emph{b}) gedachten Arten in zwei oder drei zerlegt, so ergeben sich die Kräfte, welche die letzteren Bewegungen hervorbringen, wenn man die zur ersteren nöthige Kraft auf dieselbe Art zerlegt. --- Der Beweis hiervon wird mittelst des obigen Lehrsatzes ähnlicherweise geführt, wie in \Go{or-1-s12}{§. 12} der entsprechende Satz von der Zerlegung der Geschwindigkeit dargethan wurde.

Eben so können wir mit Anwendung des Begriffes der Projection schliessen: \emph{die Kraft bei einer auf eine Gerade oder eine Ebene projicirten Bewegung ist der auf dieselbe Gerade oder Ebene projicirten Kraft bei der ursprünglichen Bewegung gleich.}

\Sp{Beispiele}. 1) Ein sich gleichförmig in einem Kreise bewegender Körper \(P\) (\Go{or-fig-MB4_036.10}{Fig. 10}, S. 53) wird von der ihn beschleunigenden Kraft stets nach dem Mittelpunkte \(O\) des Kreises getrieben. Drücken wir daher diese Kraft geradezu durch \(PO\) aus, so ist \(AO\), als die rechtwinklige Projection von \(PO\) auf den Durchmesser \(MN\), die Kraft, von welcher der Körper \(A\) bei seiner in \Go{or-1-s14}{§. 14} betrachteten Bewegung zwischen \(M\) und \(N\) getrieben wird. Es war aber die erstere Kraft gleich \(nn.PO\) (\Go{or-1-s22}{§. 22}); mithin ist die letztere gleich \(nn.AO\), wie schon in \Go{or-1-s21}{§. 21}, 2) auf andere Weise gefunden worden.

2) Projiciren wir dieselbe gleichförmige Kreisbewegung von \(P\) rechtwinklig, statt auf \(MN\), auf eine durch \(MN\) gelegte und mit der Ebene des Kreises einen schiefen Winkel \(=i\) machende Ebene, so bewegt sich die Projection von \(P\), die wiederum \(A\) heisse, in einer Ellipse, deren Mittelpunkt \(O\), deren grosse Axe
\[MN=2a,\quad\text{und deren kleine }=2a\cos i\]
ist. Die auf \(A\) wirkende Kraft ist, wie vorhin,
\[=nn.AO=\pi\pi\cdot\frac{AO}{UU}.\]

\NFolio{MB4}{52}Das Gesetz, nach welchem \(A\) in der Ellipse fortgeht, lässt sich hier auf eine eigenthümliche Weise bestimmen. Weil nämlich \(P\) im Kreise sich gleichförmig bewegt, so werden auch die vom Halbmesser \(OP\) in gleichen Zeiten überstrichenen Theile der Kreisfläche einander gleich sein. Da ferner, wenn irgend zwei einander gleiche Theile einer Ebene auf eine andere Ebene projicirt werden, auch die Theile in der Projection einander gleich sind, so wird von \(A\) die Ellipse dergestalt beschrieben werden, dass die Gerade \(OA\) in gleichen Zeiten gleiche Flächen überstreicht. --- Hiernach, und weil sich jede Ellipse als die rechtwinklige Projection eines Kreises betrachten lässt, können wir folgenden Satz aufstellen:

\emph{Bewegt sich ein Körper \(A\) in einer Ellipse dergestalt, dass die vom Mittelpunkte \(O\) der Ellipse bis zu ihm gezogene Gerade \(OA\) in gleichen Zeiten gleiche Flächen überstreicht, so ist die auf den Körper wirkende Kraft stets nach \(O\) gerichtet und seinem Abstande von \(O\) proportional, nämlich gleich \(\pi\pi.AO:UU\), wo \(U\) die halbe Umlaufszeit (im Kreise und daher auch) in der Ellipse bedeutet.}

\SecKey{1-s25}§. 25. \Sp{Lehrsatz}. \emph{Ist für einen gewissen Zeitpunkt \(T_0\) der Ort \(A_0\) eines sich bewegenden Körpers \(A\) und seine Geschwindigkeit gegeben, für jeden Zeitpunkt aber die ihn beschleunigende Kraft ihrer Stärke und Richtung nach, sei es als eine unmittelbar von der Zeit, oder als eine von seinem jedesmaligen Orte, oder von seiner Geschwindigkeit abhängige Grösse, gegeben, so ist die Bewegung des Körpers vollkommen bestimmt.}

\Sp{Beweis}. Mit dem Orte \(A_0\) und der Geschwindigkeit des Körpers zur Zeit \(T_0\) ist sein Weg \(A_0A_1\) während des Elementes \(T_0T_1\), also auch sein Ort \(A_1\) zur Zeit \(T_1\), vollkommen bestimmt. Der Voraussetzung zufolge ist ferner für die Zeit \(T_1\) die Grösse und Richtung der Kraft, also auch der Diagonale \(A_1B_1\) des Parallelogramms \(A_0A_1A_2B_1\) (\Go{or-fig-MB4_044.13}{Fig. 13}), gegeben. Man kann daher dasselbe construiren und damit den Weg \(A_1A_2\) während \(T_1T_2\) finden. Gleicherweise lässt sich hieraus und aus der dann gegebenen Kraft zur Zeit \(T_2\) der Weg während \(T_2T_3\), u. s. w. bestimmen.

\Figs{\OneFig{MB4_052.13}{13}}
\NFolio{MB4}{53}\Sp{Folgerung}. Hat man aus der gegebenen Bewegung eines Körpers das Gesetz bestimmt, nach welchem die ihn beschleunigende Kraft wirkt, so kann man umgekehrt schliessen, dass, wenn den Körper eine Kraft nach dem gefundenen Gesetze treibt, und er zu irgend einer Zeit \(T_0\) die Geschwindigkeit hat, welche ihm der gegebenen Bewegung gemäss zukommt, seine jetzige Bewegung der gegebenen gleich ist.

\Sp{Beispiele}. 1) Aus der Theorie der gleichförmigen Kreisbewegung, wo die beschleunigende Kraft \(p=cc:a\) und stets nach dem Mittelpunkte gerichtet war (\Go{or-1-s22}{§. 22}), folgern wir: Wirkt auf einen Körper eine nach einem festen Punkte \(O\) gerichtete Kraft von constanter Grösse gleich \(p\), und ist die Richtung der anfänglichen Geschwindigkeit perpendikular auf der Geraden, welche den anfänglichen Ort \(A_0\) des Körpers mit \(O\) verbindet, die Geschwindigkeit selbst aber
\[=\sqrt{p.OA_0},\]
so beschreibt der Körper mit sich gleich bleibender Geschwindigkeit um \(O\) als Mittelpunkt einen Kreis.

Weil der Körper von \(O\) stets in derselben Entfernung bleibt, so kann man hierbei, statt die Kraft constant zu setzen, auch annehmen, dass sie einen von der Entfernung des Körpers von \(O\) beliebig abhängigen Werth habe, d. i. irgend eine Function dieser Entfernung sei.

2) Die in \Go{or-1-s14}{§. 14} und \Go{or-1-s24}{§. 24}, 1) betrachtete Projection einer gleichförmigen Kreisbewegung auf einen Durchmesser des Kreises führt uns zu folgendem Satze:

\emph{Wird ein Körper \(A\) von einer Kraft getrieben, welche stets nach einem festen Punkte \(O\)} (\Go{or-fig-MB4_036.10}{Fig. 10}) \emph{gerichtet und dem Abstande des \(A\) von \(O\) proportional ist, also \(=nn.AO\) gesetzt werden kann, wo \(n=\pi:U\) eine constante Zahl bedeutet, so bewegt sich der Körper, wenn er anfangs in \(M\) in Ruhe war, in gerader Linie nach \(O\) zu, sodann eben so weit über \(O\) hinaus bis \(N\), hierauf durch \(O\) wieder zurück bis \(M\), und fährt auf diese Weise fort zwischen \(M\) und \(N\) hin und her zu schwingen. Die Schwingungsdauer, d. i. die Dauer eines solchen Hin- oder Herganges, ist}
\[=U=\frac{\pi}{n}\] \NFolio{MB4}{54}\emph{und daher unabhängig von der Schwingungsweite \(MN\). Dabei ist die Geschwindigkeit von \(A\) gleich}
\[n.AP=n\sqrt{OM^{2}-OA^{2}},\]
\emph{also Null, wenn \(A\) in \(M\) oder \(N\) selbst sich befindet, am grössten aber, und \(=n.OM\), wenn \(A\) in \(O\) ist.}

\Figs{\OneFig{MB4_053.10}{10}}
3) Ist der Körper \(A\), auf welchen die nach \(O\) gerichtete Kraft \(nn.AO\) wirkt, anfangs in \(A\) nicht in Ruhe, sondern hat er eine Geschwindigkeit \(\equiv AC\), so wird er, wenn die Richtung derselben durch \(O\) geht, nach demselben Gesetze, wie vorhin, geradlinige Schwingungen, jede in einer Zeit \(=\pi:n\), machen, und sich dabei von \(O\) zu beiden Seiten um eine Weite
\[=\sqrt{OA^{2}+\frac{AC^{2}}{nn}}\]
entfernen. Trifft aber die Richtung der anfänglichen Geschwindigkeit \(AC\) den Punkt \(O\) nicht, so wird der Körper, wie sich aus \Go{or-1-s24}{§. 24}, 2) folgern lässt, nach dem dort angegebenen Gesetze sich in einer Ellipse bewegen, welche \(O\) zum Mittelpunkte hat und, durch \(A\) gehend, von \(AC\) daselbst berührt wird\Fn{Es lässt sich diese elliptische Bewegung, wie in \Go{or-1-s24}{§. 24}, als die Projection einer gleichförmigen Kreisbewegung betrachten. Der Kreis selbst hat \(O\) zum Mittelpunkte, schneidet das in \(A\) auf der Ebene \(OAC\) errichtete Perpendikel, es geschehe in \(Z\), und berührt daselbst die auf \(OAC\) perpendikulare Ebene \(ZAC\). Die zur Construction dieses Kreises, und damit auch der Ellipse, noch zu wissen nöthige Linie \(AZ\) findet sich durch die Gleichung: \[n^{2}z^{2}(z^{2}+r^{2})=c^{2}(z^{2}+r^{2}\cos\alpha^{2}),\] worin \[z=AZ,\quad r=OA,\quad c=AC\text{ und }\alpha=OAC.\] Diese Gleichung hat, nach \(z^{2}\) aufgelöst, zwei reelle Wurzeln, von denen die eine positiv, die andere aber negativ ist und daher keinen reellen Werth für \(z\) selbst giebt. Die zwei einander gleichen und entgegengesetzten Werthe von \(z\), welche aus dem positiven \(z^{2}\) entspringen, führen aber ersichtlich zu einer und derselben Ellipse.}. Die Umlaufszeit in der Ellipse ist \(=2\pi:n\).

\SecKey{1-s26}§. 26. Die in \Go{or-1-s25}{§. 25} hinzugefügten Beispiele enthalten die ersten Gründe der für die Naturlehre so wichtigen Theorie der \Sp{Pendelbewegung}. --- Denkt man sich einen schweren Körper durch eine nicht schwere gerade Linie von unveränderlicher Länge mit einem festen Punkte \(F\) (\Go{or-fig-MB4_055.15}{Fig. 15}) verbunden, so dass sich der Körper auf der Oberfläche einer Kugel, welche \(F\) zum Mittelpunkte und die Länge der Linie, welche \(l\) heisse, zum Halbmesser hat, frei bewegen kann, so erhält man den Begriff eines \Sp{mathematischen} oder \Sp{einfachen \NFolio{MB4}{55}Pendels}. Vermöge der auf den Körper wirkenden Schwerkraft wird derselbe nur dann in stabiler Ruhe sein, wenn er sich in dem vertical unter \(F\) gelegenen Punkte \(O\) der Kugelfläche befindet. Ist er aber in irgend einem anderen Punkte \(M\) der Fläche, so wird er durch die Schwerkraft in dem aus \(F\) zu beschreibenden Bogen \(MO\) nach \(O\) zurückgetrieben. Es giebt nämlich diese constante Kraft, sie heisse \(g\), wenn man sie nach der Richtung \(FM\) und nach der in \(M\) an den Bogen \(MO\) zu ziehenden Tangente zerlegt, die Kräfte
\[g'=g\cos MFO\text{ und }g''=g\sin MFO.\]
Da nun der Körper nach ersterer Richtung gar nicht, und nach letzterer vollkommen frei beweglich ist, so ist \(g'\) ganz unwirksam; dagegen wirkt die Kraft \(g''\) in ihrer vollen Stärke auf die Bewegung des Körpers.

\Figs{\OneFig{MB4_055.15}{15}}
Nehmen wir jetzt noch den Winkel \(MFO\) so klein an, dass der Bogen \(MO\) als eine gerade Linie betrachtet werden kann, so wird
\[\sin MFO=\frac{MO}{l},\]
und es wirkt daher auf den Körper, wenn er in \(M\) ist, nach der Richtung \(MO\) eine Kraft gleich \(g.MO:l\), also eine seinem Abstande von \(O\) proportionale Kraft, und dasselbe geschieht auch in jedem anderen Orte, den er in der Nähe von \(O\) einnehmen kann. Der Körper wird folglich, wenn er nach \(M\) gebracht und hierauf sich selbst überlassen wird, nach dem vorhin beschriebenen Gesetze Schwingungen zu machen anfangen, deren Weite gleich \(2OM=NM\), und deren Dauer
\[U=\pi\sqrt{\frac{l}{g}},\]
indem das vorige \(nn\) hier \(g:l\) ist. Wegen des Widerstandes der Luft und, wenn wir an die Stelle der mathematischen Linie etwa einen feinen Faden setzen, wegen der Steifheit desselben, welche sich seiner Biegung am Aufhängepunkte \(F\) fortwährend entgegensetzt, wird die Weite dieser Schwingungen immer kleiner werden, und der Körper zuletzt in \(O\) zur Ruhe kommen. Die Dauer der Schwingungen aber wird bis zuletzt unverändert bleiben, weil diese von der Weite unabhängig ist.

Man sieht hieraus, wie man mit Hülfe eines solchen Pendels die Grösse und\Sic{4} Schwerkraft \(g\) mit ausserordentlicher Schärfe bestimmen \NFolio{MB4}{56}kann. Hat man nämlich seine Länge \(l\) gemessen und die Dauer \(U\) einer seiner Schwingungen durch Beobachtung der Zeit, welche über einer sehr grossen Anzahl auf einander folgender Schwingungen verstreicht, bestimmt, so findet sich
\[g=\frac{\pi\pi l}{UU}.\]

So ist z. B. nach \Sp{Bessel}'s Messungen die Länge des Secundenpendels, d. h. eines Pendels, dessen Schwingungsdauer \(1\) Secunde beträgt, auf der Königsberger Sternwarte \(440\cdot8147\) pariser Linien\Fn{\Sp{Bessel}, \emph{Untersuchungen über die Länge des einfachen Secundenpendels}, Seite 55.} oder \(3\cdot0612\) Fuss. Nimmt man daher die Secunde zur Zeiteinheit, so wird \(U=1\), und es findet sich damit für Königsberg:
\[g=(3\cdot14159)^{2}.3\cdot0162\Sic{5}=30\cdot213\text{ Fuss.}\]

Man kann noch bemerken, dass der in \(F\) aufgehängte Körper, wenn man ihn nach einer kleinen Ablenkung von \(O\) nicht sich selbst überlässt, sondern ihm einen kleinen horizontalen Seitenstoss giebt, in der horizontalen Fläche\Fn{natürlich mit Rücksicht auf die Kleinheit der Schwingungen, vermöge deren \(MO\) als gerade Linie betrachtet worden ist. d. H.}, in welcher er um \(O\) herum frei beweglich ist, um \(O\) als Mittelpunkt eine Ellipse, oder auch einen Kreis, nach dem in \Go{or-1-s25}{§. 25} erklärten Gesetze zu beschreiben anfangen wird. Die Umlaufszeit in der Ellipse wird doppelt so gross als die Dauer einer einfachen Schwingung sein, so dass z. B. ein Secundenpendel zur Beschreibung seiner Ellipse zweier Secunden bedarf.

\SecKey{1-s27}§. 27. Dass zufolge des \Go{or-1-s25}{§. 25} die Bewegung eines Körpers \(A\) vollkommen bestimmt ist, wenn es für jeden Zeitpunkt die beschleunigende Kraft, und für einen gewissen Zeitpunkt \(T_0\) die Geschwindigkeit und der Ort von \(A\) ist, dies lässt sich, wenn die Kraft unmittelbar als Function der Zeit gegeben ist und daher schon im Voraus für jeden Zeitpunkt bestimmt werden kann, geradezu mittelst des entsprechenden Satzes in \Go{or-1-s13}{§. 13} darthun. Denn denkt man sich, wie in \Go{or-1-s22}{§. 22}, einen Punkt \(H\) (\Go{or-fig-MB4_044.13}{Fig. 13}, S. 52) hinzu, der sich dergestalt bewegt, dass sein Abstand von einem festen Punkte \(O\) der Geschwindigkeit von \(A\) gleich ist, so ist die Geschwindigkeit von \(H\equiv\) der auf \(A\) wirkenden Kraft, und daher nach der Voraussetzung für jeden Zeitpunkt gegeben. Ferner ist die Linie \(OH_0\equiv\) der Geschwindigkeit von \(A\) zur Zeit \(T_0\), und daher ebenfalls gegeben. Nach \Go{or-1-s13}{§. 13} ist folglich die Bewegung von \(H\) gegen \(O\), oder die Grösse und Richtung \NFolio{MB4}{57}von \(OH\) für jeden Zeitpunkt, vollkommen bestimmt; mithin ist es auch die Geschwindigkeit von \(A\). Und da noch der Ort von \(A\) zur Zeit \(T_0\) als gegeben vorausgesetzt wird, so ist nach dem nämlichen Satze die Bewegung von \(A\) selbst vollkommen bestimmt.

Nehmen wir z. B. an, dass die Kraft, also auch die Geschwindigkeit von \(H\), ihrer Richtung und Grösse nach constant sei, und dass sich daher \(H\) gleichförmig in einer Geraden \(h\) (\Go{or-fig-MB4_057.16}{Fig. 16}) bewege. Sind alsdann \(H_0\) und \(H_1\), als die Oerter von \(H\) in zwei beliebigen Zeitpunkten \(T_0\) und \(T_1\), und ausserdem noch die Oerter von \(O\) und \(A_0\) gegeben, so ist damit die Bewegung von \(A\) vollkommen bestimmt. Liege nämlich, um hier nur den allgemeineren Fall in Betracht zu ziehen, \(O\) ausserhalb \(h\). Man ziehe durch \(A_0\) mit \(h\) und mit \(OH_0\) die Parallelen \(x\) und \(y\), so bewegt sich \(A\) in der Ebene \(xy\), weil \(OH\), \(\equiv\) der Geschwindigkeit von \(A\), in der damit parallelen Ebene \(OH_0\), \(h\) liegt. Man denke sich nun \(A\) durch Parallelen mit \(y\) und \(x\) auf \(x\) und \(y\) projicirt und nenne \(B\) und \(C\) diese Projectionen, so sind die Geschwindigkeiten von \(B\) und \(C\equiv\) der auf \(x\) und \(y\) projicirten Geschwindigkeit \(OH\) von \(A\), also \(\equiv H_0H\) und \(OH_0\). Weil \(H_0H\) sich der Zeit proportional ändert, so wird, wenn man die Zeit \(t\) von \(T_0\) an rechnet und \(T_0T_1\) zur Zeiteinheit nimmt, \(H_0H\) oder die Geschwindigkeit von \(B\), gleich \(H_0H_1.t\); und weil für \(t=0\) diese Geschwindigkeit Null wird und \(B\) mit \(A_0\) zusammenfällt, so kommt (\Go{or-1-s13}{§. 13})
\[\EqKey{or-eq-258-1}A_0B=\frac{1}{2}H_0H_1.t^{2}. \tag{1}\]

\Figs{\OneFig{MB4_057.16}{16}}
Die Geschwindigkeit von \(C\) ist constant, \(\equiv OH_0\), und weil auch \(C\) für \(t=0\) mit \(A_0\) zusammenfällt, so hat man
\[\EqKey{or-eq-260-2}A_0C=OH_0.t. \tag{2}\]

Durch diese zwei Gleichungen sind aber die Bewegungen von \(B\) und \(C\), und damit auch die von \(A\), bestimmt. Eliminirt man aus ihnen \(t\), so findet sich:
\[A_0C^{2}=2\frac{OH_0^{2}}{H_0H_1}\cdot A_0B, \tag{3}\] \NFolio{MB4}{58}als die Gleichung zwischen den Coordinaten \(A_0B\) und \(A_0C\) der von \(A\) beschriebenen Curve.

\emph{Ein Körper, auf den eine constante beschleunigende Kraft \(\equiv H_0H_1\), z. B. die Schwerkraft, wirkt, und dessen anfängliche Geschwindigkeit, \(\equiv OH_0\), mit der Kraft nicht parallel ist, bewegt sich demnach in einer \Sp{Parabel}, welche eine mit der Richtung der Kraft parallele Axe und im Anfangspunkte der Bewegung die Richtung der anfänglichen Geschwindigkeit zur Tangente hat, und deren Parameter, für den Anfangspunkt als Scheitel,}
\[=\frac{2OH_0^{2}}{H_0H_1}.\]

\Sp{Zusätze}. \emph{a}) Da der Anfangspunkt der Zeit willkürlich genommen werden kann, so erhellet, dass, wenn man für \(A_0\) irgend einen anderen Punkt der von \(A\) beschriebenen Curve wählt, durch ihn eine Gerade \(x\), parallel mit \(h\), und eine die Curve daselbst berührende Gerade \(y\) zieht und die Bewegung von \(A\) nach diesen \(x\) und \(y\) in die Bewegungen von \(B\) und \(C\) zerlegt, auch in diesem neuen Systeme die Linie \(A_0B\) dem Quadrate der seit dem Durchgange des Körpers durch \(A_0\) verflossenen Zeit, und die Linie \(A_0C\) dieser Zeit selbst, folglich wie vorhin die Abscisse \(A_0B\) dem Quadrate der Ordinate \(A_0C\) proportional sein wird, --- eine bekannte Eigenschaft der Parabel, die somit sehr einfach sich dargethan findet.

\emph{b}) Man ziehe in \(A\) an die Parabel eine Tangente, welche \(A_0B\) in \(D\) und \(A_0C\) in \(E\) schneide. Weil die Geschwindigkeit in \(A\equiv OH\) ist, so ist \(DA\) parallel mit \(OH\), und daher die Seiten der Dreiecke \(ABD\) und \(OH_0H\) parallel mit einander; mithin verhält sich
\[DB:BA=H_0H:OH_0=H_0H_1.t:OH_0\]
oder zufolge \Go{or-eq-258-1}{(1)} und \Go{or-eq-260-2}{(2)}
\[DB:BA=2A_0B:A_0C=2A_0B:BA,\]
und daher
\[DB=2A_0B,\]
was ebenfalls eine bekannte Eigenschaft der Parabel ist. --- Es folgt hieraus weiter, dass, so wie \(DB\) in \(A_0\), auch \(DA\) in \(E\) und \(A_0C\) in \(E\) halbirt wird.

\emph{c}) Die Geschwindigkeiten in \(A_0\) und \(A\) verhalten sich wie
\[OH_0:OH=BA:DA=A_0E:DE=A_0E:EA,\]
also wie die Theile der in \(A_0\) und \(A\) gezogenen Tangenten zwischen diesen Punkten und dem gemeinschaftlichen Durchschnitte der Tangenten.

\emph{d}) Bezeichnen \(A_1\), \(B_1\), \(C_1\), \(E_1\) die Oerter von \(A\), \(B\), \(C\), \(E\) für \(t=1\), so hat man zufolge der Gleichung \Go{or-eq-260-2}{(2)}
\NFolio{MB4}{59}\[A_0C_1=OH_0,\text{ also }A_0E_1=E_1C_1=\frac{1}{2}OH_0\]
und, wegen der Aehnlichkeit der Dreiecke \(E_1C_1A_1\) und \(OH_0H_1\),
\[E_1A_1=\frac{1}{2}OH_1.\]
Macht man daher in der Linie \(h\) (\Go{or-fig-MB4_059.17}{Fig. 17})
\[H_0H_1=H_1H_2=H_2H_3=\ldots,\]
wo \(H_0\), \(H_1\), \(H_2\), \(\ldots\) die Oerter von \(H\) für \(t=0\), \(1\), \(2\), \(\ldots\) sind, und legt man durch \(A_0\), \(A_1\), \(A_2\), \(\ldots\), als die entsprechenden Oerter von \(A\), Tangenten, von denen sich die erste und zweite in \(E_1\), die zweite und dritte in \(E_2\), die dritte und vierte in \(E_3\), etc. schneiden, so ist
\[A_0E_1\equiv\frac{1}{2}OH_0,\quad E_1A_1\equiv\frac{1}{2}OH_1,\]
und eben so
\[A_1E_2\equiv\frac{1}{2}OH_1,\quad E_2A_2\equiv\frac{1}{2}OH_2,\]
u. s. w., folglich
\[E_1E_2\equiv OH_1,\text{ und eben so }E_2E_3\equiv OH_2,\text{ etc.},\]
welches nachstehenden Satz giebt:

\emph{Sind \(H_0\), \(H_1\), \(H_2\), \(\ldots\)} (\Go{or-fig-MB4_059.17}{Fig. 17}) \emph{eine Reihe von Punkten in einer Geraden \(h\), welche in gleichen Zwischenräumen auf einander folgen, und \(O\) ein Punkt ausserhalb dieser Geraden, so berühren die Linien \(OH_0\), \(OH_1\), \(OH_2\), \(\ldots\), wenn man sie in ihrer Folge parallel mit sich an einander setzt und desshalb}
\[\begin{gathered} E_0E_1\equiv OH_0, \\ E_1E_2\equiv OH_1, \\ E_2E_3\equiv OH_2, \\ \ldots \end{gathered}\]
\emph{macht, in ihren Mittelpunkten \(A_0\), \(A_1\), \(A_2\), \(\ldots\) eine Parabel, deren Axe mit \(h\) parallel ist. --- Ein Körper, der, von einer constanten mit \(h\) parallelen Kraft getrieben, diese Parabel beschreibt, legt die Abschnitte \(A_0A_1\), \(A_1A_2\), \(\ldots\) derselben in gleichen Zeiträumen zurück, und wenn ein solcher Zeitraum zur Zeiteinheit genommen wird, so werden durch die Linien \(E_0E_1\), \(E_1E_2\), \(\ldots\) die Geschwindigkeiten in \(A_0\), \(A_1\), \(\ldots\) und durch \(H_0H_1\) die beschleunigende Kraft dargestellt.}

\Figs{\OneFig{MB4_059.17}{17}}
\ShortRule
\NFolio{MB4}{60}\Head{\HeadMark{1-h270}{Drittes Kapitel. Theorie der epicyklischen Bewegung}Drittes Kapitel.\NL Theorie der epicyklischen Bewegung.}
\SecKey{1-s28}§. 28. \Sp{Aufgabe}. Um einen festen Punkt \(O\) (\Go{or-fig-MB4_060.18}{Fig. 18}), als Mittelpunkt, bewege sich ein Körper \(A\) gleichförmig in einem Kreise; zu gleicher Zeit bewege sich in der Ebene dieses Kreises ein zweiter Körper \(A_1\) gleichförmig um \(A\), als Mittelpunkt, in einem Kreise; eben so ein dritter Körper \(A_2\) um den zweiten, ein vierter \(A_3\) um den dritten, u. s. w. Es seien die Halbmesser
\[\begin{aligned} OA&=a, \\ AA_1&=a_1, \\ A_1A_2&=a_2,\quad\text{etc.} \end{aligned}\]
dieser Kreise, die constanten Winkelgeschwindigkeiten \(n\), \(n_1\), \(n_2\), \(\ldots\) der Körper \(A\), \(A_1\), \(A_2\), \(\ldots\) bei ihren Kreisbewegungen und nächstdem die Winkel \(\alpha\), \(\alpha_1\), \(\alpha_2\), \(\ldots\) gegeben, welche die Halbmesser \(OA\), \(AA_1\), \(A_1A_2\), \(\ldots\) in einem gewissen Zeitpunkte \(T\) mit einer in der Ebene durch \(O\) gelegten festen Geraden \(OR\) bilden. Man soll in Bezug auf ein rechtwinkliges Axensystem, dessen \(x\)-Axe \(OR\) ist, die Coordinaten \(x\), \(y\); \(x_1\), \(y_1\); \(\ldots\) der Körper \(A\), \(A_1\), \(\ldots\) am Ende einer seit \(T\) verflossenen Zeitlänge \(t\) finden.

\Figs{\OneFig{MB4_060.18}{18}}
\Sp{Auflösung}. Unter der Voraussetzung, dass alle Winkel in der Ebene nach einerlei Sinne, etwa von der Rechten nach der Linken, gerechnet werden, und dass hiernach jede der Winkelgeschwindigkeiten \(n\), \(n_1\), \(\ldots\) als positiv oder negativ angesehen werde, je nachdem die Kreisbewegung, zu welcher sie gehört, nach links oder rechts um den Mittelpunkt des Kreises vor sich geht, sind die Winkel von \(OA\), \(AA_1\), \(A_1A_2\), \(\ldots\) mit \(OR\), welche zur Zeit \(T\) gleich \(\alpha\), \(\alpha_1\), \(\alpha_2\), \(\ldots\) waren, am Ende der Zeit \(t\) gleich
\[\alpha+nt,\quad\alpha_1+n_1t,\quad\alpha_2+n_2t,\quad\ldots\]
Man setze die letzteren, der Kürze willen, gleich \(\lambda\), \(\lambda_1\), \(\lambda_2\), \(\ldots\)

Seien nun \(B\), \(B_1\), \(B_2\), \(\ldots\) die Projectionen der Oerter, in denen sich \(A\), \(A_1\), \(A_2\), \(\ldots\) zur Zeit \(t\) befinden, auf \(OR\) oder die Axe der \(x\), und \(C\), \(C_1\), \(C_2\), \(\ldots\) die Projectionen derselben Oerter auf die Axe der \(y\), deren positive Richtung übrigens so bestimmt sei, dass sie mit \NFolio{MB4}{61}der Axe der \(x\) einen Winkel von \(90^{\circ}\), nicht von \(270^{\circ}\), bilde. Alsdann ist ersichtlich
\[\begin{aligned} OB&=a\cos\lambda, & BB_1&=a_1\cos\lambda_1, & B_1B_2&=a_2\cos\lambda_2, & &\ldots \\ OC&=a\sin\lambda, & CC_1&=a_1\sin\lambda_1, & C_1C_2&=a_2\sin\lambda_2, & &\ldots \end{aligned}\]

Hiermit aber sind zugleich die gesuchten Coordinaten von \(A\), \(A_1\), \(A_2\), \(\ldots\) gefunden. Es ist nämlich bei gehöriger Rücksicht auf die Vorzeichen der trigonometrischen Functionen:
\[\begin{gathered} \begin{aligned} x&=OB=a\cos\lambda, \\ y&=OC=a\sin\lambda; \\ x_1&=OB_1=OB+BB_1=a\cos\lambda+a_1\cos\lambda_1, \\ y_1&=OC_1=OC+CC_1=a\sin\lambda+a_1\sin\lambda_1; \\ x_2&=OB_2=OB_1+B_1B_2=a\cos\lambda+a_1\cos\lambda_1+a_2\cos\lambda_2, \\ y_2&=OC_2=OC_1+C_1C_2=a\sin\lambda+a_1\sin\lambda_1+a_2\sin\lambda_2; \end{aligned} \\ \text{u. s. w., u. s. w.} \end{gathered}\]

\Sp{Zusätze}. \emph{a}) Durch die erhaltenen Formeln wird zugleich die Bewegung der Körper dargestellt, da man nach ihnen, nachdem darin für \(\lambda\), \(\lambda_1\), \(\lambda_2\), \(\ldots\) ihre durch \(t\) ausgedrückten Werthe substituirt worden, die Oerter der Körper für jeden Zeitpunkt berechnen kann.

Eliminirt man \(t\) aus den Formeln für die zwei Coordinaten eines Körpers, so erhält man die Gleichung für die vom Körper beschriebene Bahn. So führt die Elimination von \(t\) aus den Gleichungen
\[x=a\cos(\alpha+nt)\text{ und }y=a\sin(\alpha+nt)\]
zu der Gleichung
\[xx+yy=aa,\]
die, wie gehörig, dem Kreise zukömmt, der von \(A\) um \(O\) beschrieben wird.

Ein anderes nicht minder einfaches Beispiel gewährt die Annahme, dass sich der Körper \(A_1\) um \(A\) mit einer Winkelgeschwindigkeit bewege, die derjenigen, mit welcher sich \(A\) um \(O\) bewegt, gleich und entgegengesetzt ist, dass also \(n_1=-n\) sei. Da bei einer solchen Bewegung der Winkel \(OAA_1\) nach und nach alle möglichen Werthe annimmt, so wollen wir der Einfachheit willen setzen, dass für \(t=0\) \(OA\) und \(AA_1\) einerlei Richtung, und zwar die der festen Linie \(OR\), haben. Dies giebt \(\alpha=\alpha_1=0\), folglich \(\lambda=nt\), \(\lambda_1=-nt\) und
\[\begin{aligned} x_1&=a\cos nt+a_1\cos nt, \\ y_1&=a\sin nt-a_1\sin nt. \end{aligned}\]

Hieraus fliesst nach Elimination von \(t\):
\[\frac{x_1^{2}}{(a+a_1)^{2}}+\frac{y_1^{2}}{(a-a_1)^{2}}=1.\]

\NFolio{MB4}{62}\emph{\(A_1\) beschreibt demnach unter der gemachten Annahme eine \Sp{Ellipse}, welche \(O\) zum Mittelpunkte hat, und von welcher die halbe grosse Axe gleich \(a+a_1\), die halbe kleine gleich \(a-a_1\) ist.}

\emph{b}) Die zu dem von \(A\) beschriebenen Kreise hinzugesetzten Kreise, in denen sich die folgenden Körper \(A_1\), \(A_2\), \(\ldots\), jeder um den vorhergehenden, als Mittelpunkt, bewegen, nennt man \Sp{Epicykeln}, und hiernach die absoluten Bahnen dieser Körper \Sp{Epicykloiden}. Je mehr Kreisbewegungen man zu einer solchen epicyklischen Bewegung zusammensetzt, desto grösser wird die Anzahl der von einander unabhängigen constanten Grössen, und desto mehr wird man die Bewegung des den letzten Kreis beschreibenden Körpers nach seiner Willkür bestimmen können, wenn es frei steht, jene Grössen nach Belieben anzunehmen. Auch lässt sich in der That zeigen, dass auf solche Weise jede beliebige Bewegung, wenigstens jeder innerhalb eines endlichen Zeitraumes vor sich gehende Theil derselben, so nahe, als man will, dargestellt werden kann.

\SecKey{1-s29}§. 29. \Sp{Aufgabe}. \emph{Die beschleunigenden Kräfte zu bestimmen, durch welche die epicyklischen Bewegungen der Körper \(A_1\), \(A_2\), \(\ldots\) hervorgebracht werden.}

\Sp{Auflösung}. Die auf den Körper \(A\) bei seiner Kreisbewegung um \(O\) wirkende Kraft ist gleich \(n^{2}a\) und hat die Richtung \(AO\) (\Go{or-1-s22}{§. 22}). Eben so würde auf den Körper \(A_1\) zufolge seiner relativen Bewegung um \(A\), wenn \(A\) in Ruhe wäre, eine Kraft gleich \(n_1^{2}a_1\) nach der Richtung \(A_1A\) wirken. Es ist aber die absolute Bewegung von \(A_1\) aus der absoluten Bewegung von \(A\) und aus der relativen von \(A_1\) gegen \(A\) zusammengesetzt (\Go{or-1-s5}{§. 5}, \emph{b}), und wird daher (\Go{or-1-s24}{§. 24}) von einer mit \(AO\) parallelen Kraft \(n^{2}a\) und der nach \(A_1A\) gerichteten Kraft \(n_1^{2}a_1\) in Vereinigung hervorgebracht. Auf gleiche Art sind es diese zwei auf \(A_1\) wirkenden Kräfte, parallel mit sich an den dritten Körper \(A_2\) verlegt, und ausserdem noch die zur relativen Bewegung von \(A_2\) um \(A_1\) nöthige, nach \(A_1\) gerichtete Kraft \(n_2^{2}a_2\), wodurch die absolute Bewegung von \(A_2\) erzeugt wird; u. s. w.

Man substituire nun für jede dieser Kräfte die beiden, welche man erhält, wenn man sie parallel mit den Axen der \(x\) und der \(y\) zerlegt. Auf solche Weise reduciren sich alle auf einen der Körper wirkenden Kräfte auf zwei, mit den beiden Axen parallele, indem man für alle nach einer und derselben Axe wirkende Kräfte eine einzige setzen kann, welche ihrer Summe gleich ist.

Es sind aber zur Zeit \(t\) die Winkel von \(OA\), \(AA_1\), \(\ldots\) mit der Axe der \(x\) gleich \(\lambda\), \(\lambda_1\), \(\ldots\); also die Winkel der entgegengesetzten \NFolio{MB4}{63}Richtungen \(AO\), \(A_1A\), \(\ldots\) mit derselben Axe, gleich \(\lambda+180^{\circ}\), \(\lambda_1+180^{\circ}\), etc. Wenn man daher die Kräfte \(n^{2}a\), \(n_1^{2}a_1\), \(\ldots\), welche zur Zeit \(t\) die letztgedachten Richtungen haben, nach den Axen der \(x\) und der \(y\) zerlegt, so erhält man:
\[n^{2}a\cos(\lambda+180^{\circ})\text{ und }n^{2}a\sin(\lambda+180^{\circ}),\]
d. i.
\[\begin{aligned} -n^{2}a\cos\lambda&\text{ und }-n^{2}a\sin\lambda; \\ -n_1^{2}a_1\cos\lambda_1&\text{ und }-n_1^{2}a_1\sin\lambda_1;\quad\text{u. s. w.} \end{aligned}\]
Setzt man also noch die gesuchten Kräfte, welche zur Zeit \(t\) auf die Körper \(A\), \(A_1\), \(A_2\), \(\ldots\) nach den Richtungen der beiden Axen wirken, resp. gleich \(X\) und \(Y\), \(X_1\) und \(Y_1\), \(X_2\) und \(Y_2\), etc., so ist
\[\begin{gathered} \begin{aligned} X&=-n^{2}a\cos\lambda, \\ Y&=-n^{2}a\sin\lambda; \\ X_1&=-n^{2}a\cos\lambda-n_1^{2}a_1\cos\lambda_1, \\ Y_1&=-n^{2}a\sin\lambda-n_1^{2}a_1\sin\lambda_1; \\ X_2&=-n^{2}a\cos\lambda-n_1^{2}a_1\cos\lambda_1-n_2^{2}a_2\cos\lambda_2, \\ Y_2&=-n^{2}a\sin\lambda-n_1^{2}a_1\sin\lambda_1-n_2^{2}a_2\sin\lambda_2; \end{aligned} \\ \text{u. s. w., u. s. w.} \end{gathered}\]

\SecKey{1-s30}§. 30. Die in den zwei vorigen Paragraphen erhaltenen Resultate lassen sich folgendergestalt zusammenfassen:

Bewegt sich ein Körper \(M\) in einer Ebene dergestalt, dass in Bezug auf zwei sich rechtwinklig schneidende Axen seine Coordinaten
\[\begin{aligned} x&=a\cos\lambda+a_1\cos\lambda_1+a_2\cos\lambda_2+\ldots, \\ y&=a\sin\lambda+a_1\sin\lambda_1+a_2\sin\lambda_2+\ldots \end{aligned}\]
sind, wo \(a\), \(a_1\), \(a_2\), \(\ldots\) Linien von constanter Länge und \(\lambda\), \(\lambda_1\), \(\lambda_2\), \(\ldots\) der Zeit proportional sich ändernde Winkel bedeuten, so ist die ihn beschleunigende Kraft aus den zwei mit den Axen der \(x\) und der \(y\) parallelen Kräften
\[\begin{aligned} X&=-n^{2}a\cos\lambda-n_1^{2}a_1\cos\lambda_1-n_2^{2}a_2\cos\lambda_2-\ldots, \\ Y&=-n^{2}a\sin\lambda-n_1^{2}a_1\sin\lambda_1-n_2^{2}a_2\sin\lambda_2-\ldots \end{aligned}\]
zusammengesetzt, wobei \(n\), \(n_1\), \(n_2\), \(\ldots\) die Geschwindigkeiten sind, mit denen sich die Winkel \(\lambda\), \(\lambda_1\), \(\lambda_2\), \(\ldots\) ändern.

Sehr einfach gelangt man zu diesem Resultate auch durch die Betrachtung, dass die Bewegung des Körpers aus den beiden durch die Formeln für \(x\) und \(y\) dargestellten, in den Axen der \(x\) und \(y\) vor sich gehenden, Bewegungen zusammengesetzt ist, dass die Bewegung in der einen, wie in der anderen Axe, aus den Bewegungen, welche durch die einzelnen Glieder \(a\cos\lambda\), \(\ldots\) und \(a\sin\lambda\), \(\ldots\) ausgedrückt \NFolio{MB4}{64}werden, zusammengesetzt ist, und dass die Kräfte, welche die letzteren Bewegungen erzeugen, nach \Go{or-1-s21}{§. 21}, 2) resp.
\[=-nna\cos\lambda,\quad\ldots\text{ und }=-nna\sin\lambda,\quad\ldots\]
sind.

\SecKey{1-s31}§. 31. Wegen der bald folgenden astronomischen Anwendungen wollen wir den Ort des sich in einer Ebene bewegenden Körpers \(M\), statt ihn, wie vorhin, durch rechtwinklige Coordinaten anzugeben, durch Polarcoordinaten bestimmen, nämlich durch seinen Abstand \(r=OM\) von dem festen Punkte \(O\) und durch den Winkel \(l=ROM\) dieser Abstandslinie mit der festen Linie \(OR\), von welcher an die Winkel \(\alpha\), \(\alpha_1\), \(\ldots\), \(\lambda\), \(\lambda_1\), \(\ldots\) gerechnet wurden. Hiermit wird
\[x=r\cos l\text{ und }y=r\sin l.\]
Eben so kommt, wenn wir statt der Kräfte \(X\) und \(Y\) die aus ihnen zusammengesetzte Kraft selbst einführen, dieselbe gleich \(P\) und den Winkel ihrer Richtung mit \(OR\) gleich \(\varphi\) setzen:
\[X=P\cos\varphi\text{ und }Y=P\sin\varphi.\]
Die Formeln für die Bewegung und für die sie erzeugende Kraft werden damit:
\[\EqKey{or-eq-289-1}r\cos l=a\cos\lambda+a_1\cos\lambda_1+\ldots, \tag{1}\]
\[\EqKey{or-eq-289-2}r\sin l=a\sin\lambda+a_1\sin\lambda_1+\ldots, \tag{2}\]
\[\EqKey{or-eq-289-3}P\cos\varphi=-n^{2}a\cos\lambda-n_1^{2}a_1\cos\lambda_1-\ldots, \tag{3}\]
\[\EqKey{or-eq-289-4}P\sin\varphi=-n^{2}a\sin\lambda-n_1^{2}a_1\sin\lambda_1-\ldots. \tag{4}\]

Wenden wir diese Formeln auf das in \Go{or-1-s28}{§. 28}, \emph{a}) beigebrachte Beispiel einer elliptischen Bewegung an, welche aus zwei einander entgegengesetzten Kreisbewegungen zusammengesetzt war, so kommt, weil dabei \(n_1=-n\) und \(a_2\), \(a_3\), \(\ldots=0\) sind:
\[\begin{aligned} P\cos\varphi&=-n^{2}(a\cos\lambda+a_1\cos\lambda_1)=-n^{2}r\cos l, \\ P\sin\varphi&=-n^{2}(a\sin\lambda+a_1\sin\lambda_1)=-n^{2}r\sin l, \end{aligned}\]
folglich
\[\varphi=l\text{ und }P=-n^{2}r,\]
d. h. die Kraft ist nach dem Mittelpunkte \(O\) der Ellipse gerichtet und dem Abstande des Körpers von demselben proportional.

\SecKey{1-s32}§. 32. Um die Gleichungen \Go{or-eq-289-1}{(1)}, .. \Go{or-eq-289-4}{(4)} auf eine für ihren ferneren Gebrauch noch passendere Form zu bringen, addire man \Go{or-eq-289-1}{(1)} und \Go{or-eq-289-2}{(2)}, nachdem man vorher \Go{or-eq-289-1}{(1)} mit \(\cos l\) und \Go{or-eq-289-2}{(2)} mit \(\sin l\) multiplicirt hat. Man subtrahire hierauf \Go{or-eq-289-1}{(1)} von \Go{or-eq-289-2}{(2)}, nachdem \Go{or-eq-289-1}{(1)} mit \(\sin l\) und \Go{or-eq-289-2}{(2)} mit \(\cos l\) multiplicirt worden. Dies giebt an Stelle von \Go{or-eq-289-1}{(1)} und \Go{or-eq-289-2}{(2)} die Gleichungen:
\NFolio{MB4}{65}\[\EqKey{or-eq-291-a}r=a\cos(\lambda-l)+a_1\cos(\lambda_1-l)+\ldots, \tag{\(a\)}\]
\[\EqKey{or-eq-291-b}0=a\sin(\lambda-l)+a_1\sin(\lambda_1-l)+\ldots. \tag{\(b\)}\]

Behandelt man ganz auf dieselbe Weise die Gleichungen \Go{or-eq-289-3}{(3)} und \Go{or-eq-289-4}{(4)}, so kommt an deren Statt:
\[\EqKey{or-eq-292-c}T=-n^{2}a\cos(\lambda-l)-n_1^{2}a_1\cos(\lambda_1-l)-\ldots, \tag{\(c\)}\]
\[\EqKey{or-eq-292-d}V=-n^{2}a\sin(\lambda-l)-n_1^{2}a_1\sin(\lambda_1-l)-\ldots, \tag{\(d\)}\]
wo \(T\) und \(V\) für \(P\cos(\varphi-l)\) und \(P\sin(\varphi-l)\) geschrieben worden. Weil \(\varphi-l\) ersichtlich der Winkel ist, den die Kraft \(P\) mit dem Radius \(r\) macht, so sind \(T\) und \(V\) die Projectionen von \(P\) auf \(r\) und auf eine Linie, welche in der Ebene der Bewegung mit \(r\) einen Winkel von \(90^{\circ}\) bildet, oder es sind die zwei Kräfte, welche durch Zerlegung von \(P\) nach diesen zwei Richtungen erhalten werden.

Uebrigens kann man die Gleichungen \Go{or-eq-291-a}{(\(a\))} .. \Go{or-eq-292-d}{(\(d\))} aus \Go{or-eq-289-1}{(1)} .. \Go{or-eq-289-4}{(4)} sehr einfach auch dadurch ableiten, dass man die willkürlich durch \(O\) zu legende Axe der \(x\), welche vorher mit der festen Linie \(OR\) zusammenfiel, jetzt mit derselben einen Winkel gleich \(l\) machen lässt. Denn dadurch werden die Winkel, welche \(r\), \(a\), \(a_1\), \(\ldots\) und die Richtung von \(P\) mit der Axe der \(x\) bilden, sämmtlich um \(l\) kleiner, gehen also aus \(l\), \(\lambda\), \(\lambda_1\), \(\ldots\), \(\varphi\) über in \(0\), \(\lambda-l\), \(\lambda_1-l\), \(\ldots\), \(\varphi-l\), und die Gleichungen \Go{or-eq-289-1}{(1)} .. \Go{or-eq-289-4}{(4)} verwandeln sich in \Go{or-eq-291-a}{(\(a\))} .. \Go{or-eq-292-d}{(\(d\))}.

\SecKey{1-s33}§. 33. Die himmlischen Bewegungen, mit denen wir uns beschäftigen werden, sind insgesammt sehr nahe kreisförmig und sehr nahe gleichförmig. Die bisher betrachtete epicyklische Bewegung des Körpers \(M\) wird aber eine solche sein, wenn gegen den einen der Halbmesser \(a\), \(a_1\), \(a_2\), \(\ldots\), --- es sei \(a\) ---, alle übrigen sehr klein, und damit \(\frac{a_1}{a}\), \(\frac{a_2}{a}\), \(\ldots\) sehr kleine Brüche sind. Denn alsdann wird sich der Körper \(M\) vom Punkte \(A\), der um \(O\) in der Entfernung \(a\) mit der constanten Winkelgeschwindigkeit \(n\) einen Kreis beschreibt, nie weit entfernen können, --- höchstens um \(a_1+a_2+\ldots\) ---, und es werden daher die Coordinaten \(r\) und \(l\) des Körpers \(M\) von denen \(a\) und \(\lambda\) des Punktes \(A\) nie sehr verschieden sein.

Für unsere nächsten Bedürfnisse können und wollen wir jene Brüche so klein annehmen, dass ihre Quadrate und höheren Potenzen, so wie ihre Producte in einander, ganz vernachlässigt werden können. Bezeichnen wir die Brüche der Reihe nach mit \(f_1\), \(f_2\), \(\ldots\), setzen also \(a_1=af_1\), \(a_2=af_2\), \(\ldots\) und eliminiren damit \(a_1\), \(a_2\), \(\ldots\) zunächst aus den Gleichungen \Go{or-eq-291-a}{(\(a\))} und \Go{or-eq-291-b}{(\(b\))} für die Bewegung des Körpers, so kommt:
\NFolio{MB4}{66}\[\begin{aligned} r&=a\cos(\lambda-l)+af_1\cos(\lambda_1-l)+af_2\cos(\lambda_2-l)+\ldots, \\ 0&=\sin(\lambda-l)+f_1\sin(\lambda_1-l)+f_2\sin(\lambda_2-l)+\ldots. \end{aligned}\]

Zufolge der zweiten dieser Gleichungen ist \(\sin(\lambda-l)\) ein Bruch von derselben Kleinheit, wie \(f_1\), \(f_2\), \(\ldots\). Man kann daher, mit Vernachlässigung von \(\sin(\lambda-l)^{2}\), \(\sin(\lambda-l)^{3}\), \(\ldots\), statt \(\sin(\lambda-l)\) und \(\cos(\lambda-l)\) resp. \(\lambda-l\) und \(1\) schlechthin setzen. Da es ferner auch gestattet sein muss, die Producte aus \(\lambda-l\) in \(f_1\), \(f_2\), \(\ldots\) wegzulassen, so darf man, unter Berücksichtigung der Gleichung
\[\begin{aligned} f_1\sin(\lambda_1-l)&=f_1\sin[\lambda_1-\lambda+(\lambda-l)] \\ &=f_1\sin(\lambda_1-\lambda)\cos(\lambda-l)+f_1\cos(\lambda_1-\lambda)\sin(\lambda-l), \end{aligned}\]
\(f_1\sin(\lambda_1-\lambda)\) statt \(f_1\sin(\lambda_1-l)\) setzen, und eben so auch in den übrigen Producten \(f_1\cos(\lambda_1-l)\), \(f_2\sin(\lambda_2-l)\), etc. statt \(l\) überall \(\lambda\) schreiben. Man erhält somit:
\[\EqKey{or-eq-296-aP}r=a+af_1\cos(\lambda_1-\lambda)+af_2\cos(\lambda_2-\lambda)+\ldots, \tag{\(a'\)}\]
\[\EqKey{or-eq-296-bP}l=\lambda+f_1\sin(\lambda_1-\lambda)+f_2\sin(\lambda_2-\lambda)+\ldots, \tag{\(b'\)}\]
zwei Gleichungen, welche die Polarcoordinaten \(r\) und \(l\) des Körpers, unmittelbar durch die Constanten \(a\), \(f_1\), \(f_2\), \(\ldots\) und durch die der Zeit proportional wachsenden Winkel \(\lambda\), \(\lambda_1\), \(\lambda_2\), \(\ldots\) ausgedrückt, geben.

Auf dieselbe Art, wie \Go{or-eq-291-a}{(\(a\))} und \Go{or-eq-291-b}{(\(b\))}, reduciren sich die Formeln \Go{or-eq-292-c}{(\(c\))} und \Go{or-eq-292-d}{(\(d\))} für die beschleunigende Kraft auf:
\[T=-n^{2}a-n_1^{2}af_1\cos(\lambda_1-\lambda)-n_2^{2}af_2\cos(\lambda_2-\lambda)-\ldots, \tag{\(c'\)}\]
\[V=-n^{2}a(\lambda-l)-n_1^{2}af_1\sin(\lambda_1-\lambda)\Sic{6}\ldots,\]
oder, wenn man für die Differenz \(\lambda-l\) ihren Werth aus \Go{or-eq-296-bP}{(\(b'\))} substituirt:
\[\EqKey{or-eq-297-dP}V=-(n_1^{2}-n^{2})af_1\sin(\lambda_1-\lambda)-(n_2^{2}-n^{2})af_2\sin(\lambda_2-\lambda)-\ldots \tag{\(d'\)}\]

Um diese Formeln etwas einfacher darzustellen, setze man die Winkeldifferenzen
\[\lambda_1-\lambda=\lambda',\quad\lambda_2-\lambda=\lambda'',\quad\text{etc.}\]
Diese neuen Winkel \(\lambda'\), \(\lambda''\), \(\ldots\) verändern sich gleichfalls der Zeit proportional, und zwar mit den Geschwindigkeiten \(n_1-n\), \(n_2-n\), etc., welche man gleich \(n'\), \(n''\), \(\ldots\) setze. Mit Einführung dieser neuen Winkel und ihrer Geschwindigkeiten verwandeln sich \Go{or-eq-296-aP}{(\(a'\))} \(\ldots\) \Go{or-eq-297-dP}{(\(d'\))} in:
\[\EqKey{or-eq-298-aPP}r=a+af_1\cos\lambda'+af_2\cos\lambda''+\ldots, \tag{\(a''\)}\]
\[l=\lambda+f_1\sin\lambda'+f_2\sin\lambda''+\ldots, \tag{\(b''\)}\]
\[T=-n^{2}a-(n+n')^{2}af_1\cos\lambda'-(n+n'')^{2}af_2\cos\lambda''-\ldots, \tag{\(c''\)}\]
\[\EqKey{or-eq-298-dPP}V=-(2nn'+n'^{2})af_1\sin\lambda'-(2nn''+n''^{2})af_2\sin\lambda''-\ldots. \tag{\(d''\)}\]

\SecKey{1-s34}\NFolio{MB4}{67}§. 34. Die zuletzt erhaltenen Formeln \Go{or-eq-298-aPP}{(\(a''\))} \(\ldots\) \Go{or-eq-298-dPP}{(\(d''\))} können folgendergestalt auf eine noch etwas allgemeinere Form gebracht werden. Man setze
\[\lambda''=-\lambda',\quad\text{also auch }n''=-n'.\]
Dies giebt:
\[\begin{aligned} r&=a+a(f_1+f_2)\cos\lambda'+\ldots, \\ l&=\lambda+(f_1-f_2)\sin\lambda'+\ldots, \\ T&=-n^{2}a-[(n+n')^{2}f_1+(n-n')^{2}f_2]a\cos\lambda'-\ldots, \\ V&=-[(2nn'+n'^{2})f_1+(2nn'-n'^{2})f_2]a\sin\lambda'-\ldots; \end{aligned}\]
folglich, wenn man noch
\[f_1+f_2=f'\text{ und }f_1-f_2=g'\]
setzt:
\[\left\{\begin{aligned} r&=a+af'\cos\lambda'+\ldots, \\ l&=\lambda+g'\sin\lambda'+\ldots, \end{aligned}\right. \tag{\(A\)}\]
\[\left\{\begin{aligned} T&=-n^{2}a-[(n^{2}+n'^{2})f'+2nn'g']a\cos\lambda'-\ldots, \\ V&=-[2nn'f'+n'^{2}g']a\sin\lambda'-\ldots. \end{aligned}\right. \tag{\(B\)}\]

Auf dieselbe Weise kann man in den Reihen \Go{or-eq-298-aPP}{(\(a''\))} .. \Go{or-eq-298-dPP}{(\(d''\))} die weiter folgenden Glieder paarweise vereinigen und gelangt dadurch zu dem Resultate: dass eine nahe kreis- und gleichförmige, durch die Polarcoordinaten
\[\begin{aligned} r&=a+af'\cos\lambda'+af''\cos\lambda''+\ldots, \\ l&=\lambda+g'\sin\lambda'+g''\sin\lambda''+\ldots \end{aligned}\]
gegebene Bewegung durch eine Kraft erzeugt wird, die, wenn man sie nach der Richtung von \(r\) und perpendikular darauf im Sinne der Bewegung zerlegt, bis auf die ersten Potenzen der kleinen Brüche \(f'\), \(g'\), \(f''\), \(g''\), \(\ldots\) genau die Kräfte
\[\begin{aligned} T&=-n^{2}a-F'a\cos\lambda'-F''a\cos\lambda''-\ldots, \\ V&=-G'a\sin\lambda'-G''a\sin\lambda''-\ldots \end{aligned}\]
giebt, worin \(F''\) und \(G''\) eben so von \(f''\), \(g''\), \(n\) und \(n''\) (der Geschwindigkeit, mit der sich der Winkel \(\lambda''\) ändert), wie \(F'\) und \(G'\) zufolge der Formeln (\(B\)) von \(f'\), \(g'\), \(n\) und \(n'\), abhängen; u. s. w.

\Sp{Zusatz}. Die in den Reihen für \(r\) und \(l\) vorangestellten Glieder \(a\) und \(\lambda\) drücken eine gleichförmige Kreisbewegung aus. Während von diesen ersten Gliedern, welche zugleich die bei weitem beträchtlichsten sind, das eine \(a\) constant bleibt und das andere \(\lambda\) der Zeit proportional wächst, nehmen die beiderseits hinzugesetzten Glieder im Verlaufe der Zeit periodisch ab und zu. Insbesondere wird durch die auf \(a\) folgenden Glieder die Abweichung von der Kreisform und durch die auf \(\lambda\) folgenden die Ungleichförmigkeit der Bewegung \NFolio{MB4}{68}dargestellt. So kann sich der Körper zufolge des Gliedes \(af'\cos\lambda'\) bis zu einer Strecke \(=af'\) auf die eine und die andere Seite vom Kreise entfernen, und erscheint von \(O\) aus zufolge des Gliedes \(g'\sin\lambda'\) bis auf einen Winkel \(=g'\) bald vor bald hinter dem Orte, den er bei einer gleichförmigen Bewegung in seiner Bahn einnehmen würde. Beiderlei Abweichungen aber hängen dergestalt zusammen, dass, wenn die eine von ihnen ihren grössten Werth hat, die andere am kleinsten ist, und umgekehrt. Vermöge der Glieder \(af'\cos\lambda'\) und \(g'\sin\lambda'\) bewegt sich daher der Körper um den durch \(a\) und \(\lambda\) allein bestimmten sogenannten \Sp{mittleren} Ort in einer kleinen \Sp{Ellipse}, von deren zwei Hauptaxen die eine, gleich \(2af'\), in die jedesmalige Lage des Halbmessers \(a\) fällt, die andere, gleich \(2ag'\), perpendikular auf demselben ist. Die Zeit, in welcher diese Ellipse beschrieben wird, oder die \Sp{Periode} der durch die genannten Glieder bewirkten \Sp{Ungleichheit}, beträgt \(2\pi:n'\). Mit dieser Ungleichheit verbindet sich eine zweite von derselben Natur, welche durch die nächstfolgenden Glieder \(af''\cos\lambda''\) und \(g''\sin\lambda''\) dargestellt wird; mit dieser eine dritte, u. s. w.

Hinsichtlich der Reihen für \(T\) und \(V\) kann man bemerken, dass für \(f'\), \(g'\), \(\ldots=0\), d. i. bei der gleichförmigen Kreisbewegung, sich \(T\) und \(V\) auf \(-n^{2}a\) und \(0\) reduciren und damit, wie gehörig, eine constante nach dem Mittelpunkte des Kreises gerichtete Kraft ausdrücken; und dass, wenn \(f'\), \(g'\), \(\ldots\) nicht Null sind, wegen jedes Paares zusammengehöriger Glieder in den Reihen für \(r\) und \(l\) ein entsprechendes Paar von Gliedern in den Reihen für \(T\) und \(V\) hinzutritt, wodurch jene constante Kraft sowohl ihrer Richtung als ihrer Stärke nach in Perioden von derselben Dauer, wie bei der periodisch ungleichen Bewegung, um etwas Weniges geändert wird.

\SecKey{1-s35}§. 35. Die Geschwindigkeiten von
\[\cos\lambda',\quad\sin\lambda',\quad\cos\lambda'',\quad\ldots\]
sind nach \Go{or-1-s14}{§. 14}, I) und II) resp. gleich
\[-n'\sin\lambda',\quad n'\cos\lambda',\quad -n''\sin\lambda'',\quad\ldots,\]
und folglich nach den Formeln \Go{or-eq-154-1}{(1)} und \Go{or-eq-154-1S}{(1*)} in \Go{or-1-s11}{§. 11} die Geschwindigkeiten, mit denen sich die Polarcoordinaten
\[r=a+af'\cos\lambda'+\ldots\text{ und }l=\lambda+g'\sin\lambda'+\ldots\]
ändern:
\[\left\{\begin{aligned} r'&=-a[n'f'\sin\lambda'+n''f''\sin\lambda''+\ldots] \\ l'&=n+n'g'\cos\lambda'+n''g''\cos\lambda''+\ldots \end{aligned}\right. \tag{\(C\)}\]

\NFolio{MB4}{69}Nicht selten wird auch die Geschwindigkeit in Betracht gezogen, mit welcher sich die vom Radius \(r\) beschriebene Fläche ändert. Um diese Geschwindigkeit --- wir wollen sie gleich \(\frac{1}{2}c\) setzen --- ganz allgemein, nicht bloss für eine nahe kreis- und gleichförmige Bewegung, zu bestimmen, sei \(AB\) (\Go{or-fig-MB4_069.19}{Fig. 19}) der vom Körper während des auf \(t\) folgenden Zeitelementes durchlaufene Weg. Weil gleichzeitig die von \(r=OA\) beschriebene Fläche um das Dreieck \(OAB\) wächst, so ist, wenn \(m\) Zeitelemente die Zeiteinheit ausmachen, die Flächengeschwindigkeit
\[\frac{1}{2}c=m.OAB,\]
eben so wie das \(m\)-fache des Winkels \(AOB\) die Winkelgeschwindigkeit \(l'\) ausdrückt.

\Figs{\OneFig{MB4_069.19}{19}}
Man beschreibe aus \(O\) mit \(OA\) und \(OB\) Kreisbögen, welche \(OB\) und \(OA\) in \(C\) und \(D\) schneiden, so ist \(AC\) gleich dem mit \(OA\) oder \(r\) multiplicirten Winkel \(AOB\), also
\[m.AC=rl'.\]
Wegen der unendlichen Kleinheit von \(AOB\) kann aber das Viereck \(ACBD\) als ein geradliniges Rechteck angesehen werden, und es ist folglich das Dreieck
\[OAB=\frac{1}{2}OA.DB=\frac{1}{2}r.AC,\]
mithin \(m.OAB=\frac{1}{2}r.m.AC\), d. i.
\[c=rrl'.\]

Die Geschwindigkeit endlich, mit welcher der Körper in der Bahn selbst fortgeht, und welche \(u\) heisse, ist gleich
\[m.AB=\sqrt{m^{2}.CB^{2}+m^{2}.AC^{2}}.\]
Es ist aber
\[m.CB=m(OB-OA)=r',\]
gleich der Geschwindigkeit, mit welcher sich \(r\) ändert, und
\[m.AC=rl';\]
folglich
\[u=\sqrt{r'^{2}+r^{2}l'^{2}}.\]

\SecKey{1-s36}§. 36. Im Folgenden wird es einigemal nöthig sein, bei Herleitung der Kräfte \(T\) und \(V\) aus den für \(r\) und \(l\) gegebenen Reihen auch noch die Quadrate der kleinen Brüche \(f'\), \(g'\), \(f''\), \(g''\), \(\ldots\) und ihre Producte in einander zu berücksichtigen. In solchen Fällen, wo die in \Go{or-1-s34}{§. 34} gegebenen Formeln (\(B\)) nicht ausreichen, besteht das \NFolio{MB4}{70}einfachste Verfahren darin, dass man zuerst aus den Reihen für \(r\) und \(l\) ihre Geschwindigkeiten \(r'\) und \(l'\), und von \(r'\) und \(l'\) abermals die Geschwindigkeiten \(r''\) und \(l''\) entwickelt, indem von diesen Geschwindigkeiten die Kräfte \(T\) und \(V\) auf eine sehr einfache Weise abhängen, welches auch die Bewegung des Körpers sein mag.

Um diese Abhängigkeit zu finden, gehen wir zu den streng richtigen Formeln in \Go{or-1-s32}{§. 32}
\[\EqKey{or-eq-309-a}r=a\cos(\lambda-l)+a_1\cos(\lambda_1-l)+\ldots, \tag{\(a\)}\]
\[\EqKey{or-eq-309-b}0=a\sin(\lambda-l)+a_1\sin(\lambda_1-l)+\ldots, \tag{\(b\)}\]
\[\EqKey{or-eq-309-c}T=-n^{2}a\cos(\lambda-l)-n_1^{2}a_1\cos(\lambda_1-l)-\ldots, \tag{\(c\)}\]
\[\EqKey{or-eq-309-d}V=-n^{2}a\sin(\lambda-l)-n_1^{2}a_1\sin(\lambda_1-l)-\ldots \tag{\(d\)}\]
zurück. Weil \(n\) die Geschwindigkeit von \(\lambda\), \(l'\) die von \(l\), also \(n-l'\) die von \(\lambda-l\), und folglich (\Go{or-1-s14}{§. 14}, Zus.)
\[\Sic{7}(n-l')\sin(\lambda-l)\text{ die von }\cos(\lambda-l),\quad\text{etc.}\]
ist, so ist die aus \Go{or-eq-309-a}{(\(a\))} abgeleitete Gleichung zwischen den Geschwindigkeiten der darin enthaltenen Veränderlichen:
\[r'=-(n-l')a\sin(\lambda-l)-(n_1-l')a_1\sin(\lambda_1-l)-\ldots,\]
welche sich wegen \Go{or-eq-309-b}{(\(b\))} auf
\[\EqKey{or-eq-309-e}r'=-na\sin(\lambda-l)-n_1a_1\sin(\lambda_1-l)-\ldots \tag{\(e\)}\]
reducirt. Eben so folgt aus \Go{or-eq-309-b}{(\(b\))}:
\[0=(n-l')a\cos(\lambda-l)+(n_1-l')a_1\cos(\lambda_1-l)+\ldots,\]
d. i.
\[\EqKey{or-eq-309-f}rl'=na\cos(\lambda-l)+n_1a_1\cos(\lambda_1-l)+\ldots, \tag{\(f\)}\]
wegen \Go{or-eq-309-a}{(\(a\))}. Verfährt man auf gleiche Weise mit \Go{or-eq-309-e}{(\(e\))} und \Go{or-eq-309-f}{(\(f\))}, so kommt, wegen \Go{or-eq-309-c}{(\(c\))} und \Go{or-eq-309-f}{(\(f\))}:
\[\begin{aligned} r''&=-n(n-l')a\cos(\lambda-l)-n_1(n_1-l')a_1\cos(\lambda_1-l)-\ldots \\ &=T+rl'^{2}, \end{aligned}\]
sowie wegen \Go{or-eq-309-d}{(\(d\))} und \Go{or-eq-309-e}{(\(e\))}:
\[\begin{aligned} (rl')'&=-n(n-l')a\sin(\lambda-l)-n_1(n_1-l')a_1\sin(\lambda_1-l)-\ldots \\ &=V-r'l'. \end{aligned} \tag{\(\alpha\)}\]

Hiernach, und weil \((rl')'\), oder die Geschwindigkeit von \(rl'\),
\[=r'l'+rl''\quad\text{(§. 11, 2*)}\]
ist, hat man zuletzt
\[T=r''-rl'^{2}\text{ und }V=2r'l'+rl'', \tag{\(D\)}\]
als die gesuchten Ausdrücke von \(T\) und \(V\). Auch werden diese Formeln, obschon bloss aus der Theorie der zusammengesetzten Kreisbewegung \NFolio{MB4}{71}hergeleitet, dennoch allgemeine Gültigkeit haben, da jede Bewegung in einer Ebene als aus gleichförmigen Kreisbewegungen zusammengesetzt angesehen werden kann (\Go{or-1-s28}{§. 28}, \emph{b}).

\SecKey{1-s37}§. 37. \Sp{Zusätze}. \emph{a}) Zwischen der auf dem Radius \(r\) perpendikularen Kraft \(V\) und der Geschwindigkeit \(\frac{1}{2}c'\) der Flächengeschwindigkeit \(\frac{1}{2}c\) findet eine sehr einfache Beziehung statt. Nach \Go{or-1-s35}{§. 35} ist nämlich
\[c=r.rl';\]
von \(r.rl'\) ist aber die Geschwindigkeit gleich
\[r(rl')'+r'.rl'=rV\quad\text{(§. 36, Gl. \(\alpha\)),}\]
mithin
\[c'=rV.\]

Es folgt hieraus weiter, dass, wenn \(c'=0\) ist, also die Flächengeschwindigkeit \(\frac{1}{2}c\) constant bleibt, dann auch \(V=0\) ist, und sich somit die Kraft \(P\) auf \(T\) allein reducirt, und umgekehrt; oder deutlicher:

\emph{Bewegt sich ein Körper \(M\) in einer Ebene dergestalt, dass der Radius \(OM\) der Zeit proportionale Flächen beschreibt, so wirkt die Kraft in der Richtung des Radius; und umgekehrt: Wenn die Richtung der auf \(M\) wirkenden Kraft stets denselben festen Punkt \(O\) trifft, so (bewegt sich \(M\) in einer Ebene und es) beschreibt der Radius \(OM\) in gleichen Zeiten gleiche Flächen.}

So muss z. B. bei der aus zwei Kreisbewegungen zusammengesetzten elliptischen Bewegung (\Go{or-1-s28}{§. 28}, \emph{a}), weil bei ihr die Kraft stets nach dem Mittelpunkte der Ellipse gerichtet ist (\Go{or-1-s31}{§. 31}), die Flächengeschwindigkeit in Bezug auf denselben Punkt constant sein. Es geschieht daher diese Bewegung nach dem nämlichen Gesetze, wie die in \Go{or-1-s24}{§. 24}, 2) betrachtete, so wie auch bei beiden Bewegungen die Kraft nach einem und demselben Gesetze wirkt.

\emph{b}) Die Relation \(c'=rV\) und die daraus gezogene merkwürdige Folgerung lassen sich auch leicht durch Construction erweisen. --- Seien \(AB\) und \(BC\) (\Go{or-fig-MB4_072.20*}{Fig. 20}) die in zwei auf einander folgenden und einander gleichen Zeitelementen, deren \(m\) auf die Zeiteinheit gehen, vom Körper beschriebenen Wege. Man vollende das Parallelogramm \(ABCD\), so ist die in \(B\) den Körper treibende Kraft \(\equiv mm.BD\); und wenn man von \(D\) auf \(OB\) das Perpendikel \(DE\) fällt, so ist
\[T\equiv mm.BE\text{ und }V\equiv mm.ED.\] \NFolio{MB4}{72}Ferner ist die Flächengeschwindigkeit
\[\frac{1}{2}c=m.OAB,\]
und die Geschwindigkeit \(\frac{1}{2}c'\), mit der sich dieselbe ändert, gleich
\[m(m.OBC-m.OAB).\]

Es ist aber, wenn \(AD\) von \(BO\) in \(F\) und von einer durch \(C\) mit \(BO\) gezogenen Parallelen in \(G\) getroffen wird,
\[DG=AF,\]
und daher das Dreieck
\[\begin{aligned} OBC&=OBG \\ &=OBD+ODG+DBG, \\ OAB&=OAF+ABF \\ &=ODG+DBG, \end{aligned}\]
folglich
\[OBC-OAB=OBD\FnM{or1}\]\FnT{or1}{Wird von mehreren Dreiecken, welche in einer Ebene liegen und durch Nebeneinanderstellung der ihre Ecken bezeichnenden Buchstaben ausgedrückt sind, jedes derselben, wie \(OAB\), seinem Inhalte nach positiv oder negativ genommen, je nachdem, von der in seinem Ausdrucke zuerst gesetzten Ecke \(O\) aus, die Richtung von der zweiten \(A\) nach der dritten \(B\) nach links z. B. oder nach rechts gehend erscheint, so gilt obige Gleichung, was auch der Punkt \(O\) für eine Lage gegen das Parallelogramm \(ABCD\) haben mag, und kann, wenn man will, auch also geschrieben werden: \[OBC+OBA=OBD.\] \NPar Sie drückt unter dieser Form den bemerkenswerthen Satz aus: \emph{Von drei Dreiecken in einer Ebene, welche eine gemeinschaftliche Ecke \(O\) und zu gegenüberstehenden Seiten zwei anstossende Seiten \(BC\) und \(BA\), und die durch deren gemeinschaftliche Ecke gehende Diagonale \(BD\) eines Parallelogramms haben, ist die Summe der beiden ersten Dreiecke dem dritten gleich.} \NPar Siehe des Verf. \emph{Lehrbuch der Statik}, \GoV{III}{or-1.1-s34}{§. 34} [\GoV{III}{or-f-MB3-51}{Ges. Werke Bd. III, S. 51}].}und damit
\[\frac{1}{2}c'=mm.OBD=\frac{1}{2}mm.ED.OB=\frac{1}{2}Vr,\]
wie zu beweisen war.

\Figs{\OneFig{MB4_072.20*}{20*}}
\Figs{\OneFig{MB4_072.20}{20}}
Bleibt die Flächengeschwindigkeit ungeändert, ist also
\[OAB=OBC,\]
so wird \(OBD=0\), und es fällt der Punkt \(D\), mithin auch die \NFolio{MB4}{73}Richtung der Kraft, in den Radius. --- Noch unmittelbarer erhellet dieses, wenn man in der Verlängerung von \(AB\) (\Go{or-fig-MB4_072.20*}{Fig. 20}*)
\[BH=AB\]
macht, wodurch
\[OAB=OBH\]
wird. Alsdann ist \(HC\) parallel mit der Richtung der Kraft in \(B\) (\Go{or-1-s19}{§. 19}), und bei constanter Flächengeschwindigkeit
\[OBC=OAB,\]
folglich auch gleich \(OBH\), mithin \(HC\) mit \(BO\) parallel.

\emph{c}) Die für \(T\) und \(V\) gefundenen allgemeinen Ausdrücke lassen sich noch auf mehrere andere Arten als richtig darthun. Folgender Beweis, den ich aber der Kürze wegen mehr nur andeuten, als ausführen will, beruht auf einer geometrischen Betrachtung und scheint mir deshalb der Mittheilung werth, weil sich dadurch zugleich die Bedeutung der einzelnen Glieder von \(T\) und \(V\) zu erkennen giebt.

Haben \(O\), \(A\), \(B\), \(C\) (\Go{or-fig-MB4_073.21}{Fig. 21}) dieselbe Bedeutung, wie vorhin. Man trage \(OA\) auf \(OB\) und \(OC\) von \(O\) bis \(D\) und \(E\) ab, und mache, von einem beliebigen Punkte \(F\) ausgehend,
\[FG\equiv DB\text{ und }FH\equiv EC.\]
Die Bewegung \(ABC\) ist somit in zwei, nämlich \(ADE\) und \(FGH\) zerlegt, von denen die erstere in einem Kreise um \(O\) geschieht und die letztere auf der ersteren normal ist. Heissen nun \(N\) und \(M\) die Normalkraft und die Tangentialkraft bei der Bewegung \(ADE\); \(N_1\) und \(M_1\) dasselbe bei der Bewegung \(FGH\), so sind es auch diese vier Kräfte, durch welche die aus \(ADE\) und \(FGH\) zusammengesetzte Bewegung \(ABC\) erzeugt wird; und zwar wird
\[T=N+M_1\text{ und }V=M+N_1\]
sein. Es ist aber
\[N=-rl'^{2},\quad M_1=r'',\quad M=rl'',\quad N_1=2r'l'.\]

\Figs{\OneFig{MB4_073.21}{21}}
Von der Richtigkeit der drei ersten dieser vier Gleichungen wird man sich ohne Schwierigkeit aus \Go{or-1-s23}{§. 23} überzeugen. Die vierte beruht auf dem leicht erweislichen Satze, dass bei jeder Bewegung die Normalkraft gleich der Geschwindigkeit des Körpers, multiplicirt mit der Winkelgeschwindigkeit der durch ihn an die Bahn gelegten Tangente, ist. Bei der Bewegung \(FGH\) ist aber die Geschwindigkeit gleich
\[m.FG=m.DB=r',\] \NFolio{MB4}{74}und die Winkelgeschwindigkeit der Tangente gleich
\[m.FG^{\wedge}GH=2m.BOC=2l';\]
denn es ist unendlich nahe
\[OC-OB=OB-OA,\]
folglich
\[EC=2DB,\quad\text{d. i. }FH=2FG,\]
also
\[FG^{\wedge}GH=KGH=2F=2BOC.\]

\SecKey{1-s38}§. 38. Bis jetzt haben wir in diesem Kapitel nur solche Bewegungen in Betracht gezogen, welche in einer und derselben Ebene vor sich gehen. Wir wollen daher schliesslich noch bei einem sich beliebig im Raume bewegenden Körper die ihn treibende Kraft zu bestimmen suchen. Die vorigen Coordinaten \(x\) und \(y\) oder \(r\) und \(l\) mögen alsdann die Coordinaten des auf eine unbewegliche Ebene projicirten Körpers bedeuten. Sein Abstand von der Ebene zur Zeit \(t\) sei, analog mit den vorhergehenden Coordinatenausdrücken:
\[z=h'\sin\beta'+h''\sin\beta''+h'''\sin\beta'''+\ldots,\]
wo \(h'\), \(h''\), \(h'''\), \(\ldots\) Linien von constanter Länge und \(\beta'\), \(\beta''\), \(\beta'''\), \(\ldots\) der Zeit proportional sich ändernde Winkel vorstellen. Hiermit haben wir die Bewegung des Körpers in zwei zerlegt, von denen die eine in der unbeweglichen Ebene, die andere in einer diese Ebene rechtwinklig schneidenden Geraden geschieht. Nach \Go{or-1-s24}{§. 24} wird folglich die beschleunigende Kraft zusammengesetzt sein aus zwei Kräften, parallel und gleich den Kräften \(X\) und \(Y\) oder \(T\) und \(V\), welche die Bewegung in der Ebene hervorbringen, und aus einer auf der Ebene perpendikularen Kraft, welche die durch \(z\) ausgedrückte geradlinige Bewegung erzeugt. Es ist daher nur noch übrig, diese letztere Kraft, welche \(W\) heisse, zu bestimmen. Sie findet sich, wenn wir die Geschwindigkeiten, mit denen sich die Winkel \(\beta'\), \(\beta''\), \(\ldots\) ändern, resp. gleich \(p'\), \(p''\), \(\ldots\) setzen, nach der zu Ende des \Go{or-1-s30}{§. 30} gemachten Bemerkung:
\[W=-p'^{2}h'\sin\beta'-p''^{2}h''\sin\beta''-\ldots.\]

\Needspace{13\baselineskip}
\NFolio{MB4}{75}\Head{\HeadMark{1-h325}{Zweiter Abschnitt}Zweiter Abschnitt.}
\ShortRule
\Head{\HeadMark{1-h327}{Von den Kräften, durch welche die Bewegungen der Himmelskörper hervorgebracht werden}Von den Kräften, durch welche die Bewegungen der Himmelskörper hervorgebracht werden.}
\NFolio{MB4}{77}\Head{\HeadMark{1-h328}{Erstes Kapitel. Von der elliptischen Bewegung der Planeten}Erstes Kapitel.\NL Von der elliptischen Bewegung der Planeten.}
\SecKey{1-s39}§. 39. Nachdem wir uns im vorigen Abschnitte mit den Grundlehren der Dynamik so weit, als es vor der Hand nöthig schien, bekannt gemacht haben, gehen wir zu dem Hauptgegenstande unserer Untersuchungen, zu der Anwendung jener Lehren auf die Bewegung der Himmelskörper, über. Die Gesetze, nach denen sich diese Bewegungen richten, sind, wenn wir einstweilen kleine dabei vorkommende Anomalieen unberücksichtigt lassen, sehr einfach und überall die nämlichen, was darauf hindeutet, dass auch die bei diesen Bewegungen thätigen Kräfte ein ganz einfaches und überall auf gleiche Weise stattfindendes Gesetz befolgen werden. Die Entwickelung dieses Gesetzes und seiner nächsten Folgen ist der Zweck des gegenwärtigen Abschnittes.

Betrachten wir deshalb zuerst die Bewegungen der Planeten um die Sonne. Durch Beobachtungen und darauf gestützte Rechnungen hat KEPLER (geb. 1571, gest. 1630) gefunden:

1) \Sp{dass jeder Planet eine Ellipse beschreibt, in deren einem Brennpunkte sich die Sonne befindet};

2) \Sp{dass jeder Planet in der Ellipse dergestalt fortgeht, dass die von der Sonne bis zu ihm zu ziehende Gerade der Zeit proportionale Flächen überstreicht, und}

3) \Sp{dass die Quadrate der Umlaufszeiten je zweier Planeten sich wie die Würfel ihrer mittleren Entfernungen von der Sonne verhalten}.

Diese drei Gesetze, welche die Grundlage der gesammten physischen Astronomie bilden, werden nach ihrem Entdecker die \Sp{Kepler'schen Gesetze} genannt.

\NFolio{MB4}{78}\Sp{Anmerkung}. Die Sonne und die Planeten sind sehr nahe kugelförmig, und das jetzt von der gegenseitigen Bewegung dieser Kugeln Ausgesprochene ist, streng genommen, von der Bewegung ihrer Mittelpunkte zu verstehen. Indessen sind die Durchmesser dieser Kugeln gegen ihre Abstände von einander so gering, dass man erstere im Vergleich zu letzteren beinahe als physische Punkte ansehen kann. So ist der Durchmesser der Sonne \(10\)-mal grösser als der des grössten Planeten, des Jupiter, und doch nur etwa der \(42^{\text{ste}}\) Theil ihrer Entfernung von dem ihr nächsten Planeten, Merkur; er ist aber kleiner als der \(2000^{\text{ste}}\) Theil des Abstandes der Sonne von dem Planeten Uranus\Fn{Der erst 1846 entdeckte Planet Neptun ist mehr als \(3200\) Sonnendurchmesser von der Sonne entfernt. A. d. H.}.

\SecKey{1-s40}§. 40. Die zwei Brennpunkte \(F\) und \(S\) (\Go{or-fig-MB4_078.22}{Fig. 22}) einer Ellipse sind bekanntlich in der grossen Axe \(AP\) derselben auf entgegengesetzten Seiten und gleich weit vom Mittelpunkte \(M\) liegende, und von den Endpunkten der kleinen Axe \(CD\) um die halbe grosse Axe entfernte Punkte, so dass z. B.
\[SC=MP\]
ist. Sie besitzen die merkwürdige Eigenschaft, dass die Summe ihrer Abstände von irgend einem Punkte der Ellipse stets der grossen Axe gleich ist, --- wie dies in Bezug auf die vier Endpunkte der beiden Axen aus der gegebenen Definition auf den ersten Blick folgt.

\Figs{\OneFig{MB4_078.22}{22}}
\Figs{\OneFig{MB4_078.22*}{22*}}
Der Bruch, welcher angiebt, der wievielte Theil der halben grossen Axe der Abstand eines der beiden Brennpunkte vom Mittelpunkte ist, heisst die \Sp{Excentricität}. Bezeichnen wir dieselbe mit \(e\) und die halbe grosse Axe mit \(a\), so ist
\[MS=ae,\]
und die halbe kleine Axe
\[\begin{aligned} MC=\sqrt{SC^{2}-MS^{2}}=\sqrt{a^{2}-a^{2}e^{2}}&=a\sqrt{1-e^{2}} \\ &=a(1-\frac{1}{2}e^{2}-\frac{1}{8}e^{4}-\ldots), \end{aligned}\]
folglich der Unterschied zwischen beiden Axen, d. i. der Unterschied zwischen dem grössten und dem kleinsten Durchmesser der Ellipse,
\[=a(e^{2}+\frac{1}{4}e^{4}+\ldots).\]

Alle Ellipsen, für welche die Excentricität \(e\) gleichen Werth hat, sind einander ähnlich; durch \(e\) wird daher die Form der Ellipse bestimmt. \NFolio{MB4}{79}Je weniger \(e\) von \(1\) verschieden ist, desto länglicher ist die Ellipse, und je kleiner \(e\) ist, desto mehr nähert sie sich einem Kreise, in den sie für \(e=0\) selbst übergeht.

\SecKey{1-s41}§. 41. Stelle die Ellipse der Figur die Bahn eines Planeten vor; im Brennpunkte \(S\) sei die Sonne. Von den zwei Endpunkten der grossen Axe ist alsdann der dem \(S\) näher liegende Punkt \(P\) zugleich derjenige Punkt der Bahn, in welchem der Planet der Sonne am nächsten kommt, und wird daher das \Sp{Perihelium} oder die \Sp{Sonnennähe} genannt. Befindet sich der Planet im anderen Endpunkte \(A\), so ist er am weitesten von der Sonne entfernt, weshalb der Punkt \(A\) das \Sp{Aphelium} oder die \Sp{Sonnenferne} heisst. Beide Punkte begreift man auch unter dem Namen der \Sp{Apsiden} und nennt die Linie \(AP\), sobald man bloss ihre Lage, nicht ihre Länge berücksichtigt, die \Sp{Apsidenlinie}.

Die kleinste Entfernung des Planeten von der Sonne ist hiernach
\[SP=MP-MS=a(1-e),\]
die grösste
\[SA=MA+SM=a(1+e),\]
und daher die mittlere \(=a=\) der halben grossen Axe. Zufolge des \Go{or-1-s40}{§. 40} befindet sich der Planet in dieser mittleren Entfernung, wenn er durch den einen oder anderen Endpunkt der kleinen Axe geht.

\SecKey{1-s42}§. 42. Die Bahnen der Planeten sind so wenig excentrisch, dass die meisten von ihnen beim ersten Anblicke Kreise zu sein scheinen. Unter den Bahnen der älteren Planeten haben die des Merkur und des Mars die grösste Excentricität, nämlich \(\frac{1}{5}\) und \(\frac{1}{11}\); die grösste nach diesen, \(=\frac{1}{18}\), hat die Bahn des Saturn. Hierauf folgen die Excentricitäten der Bahnen des Jupiter (und die ihr nahezu gleiche des Uranus), der Erde und der Venus, \(=\frac{1}{21}\), \(\frac{1}{60}\) und \(\frac{1}{146}\). Durchschnittlich grösser sind sie bei den erst in diesem Jahrhunderte entdeckten sogenannten kleinen Planeten oder Asteroiden\Fn{deren Excentricitäten sogar bis \(0,4\) steigen, dagegen beträgt die Excentricität des Neptun nur \(\frac{1}{118}\). A. d. H.}.

Bei dieser Kleinheit der Excentricitäten \(e\) wird es als erste Annäherung an die planetarischen Bewegungen hinreichen, wenn wir bloss die erste Potenz von \(e\) berücksichtigen, die zweite und höheren aber vernachlässigen. Zunächst werden wir daher den Unterschied zwischen dem grössten und dem kleinsten Durchmesser einer elliptischen Bahn, \(=ae^{2}+\ldots\) (\Go{or-1-s40}{§. 40}), unbeachtet lassen, und hiernach \NFolio{MB4}{80}die Bahn als einen Kreis betrachten, welcher \(MA\) oder \(MC\), gleich \(a\), zum Halbmesser und \(M\) zum Mittelpunkte hat, von dem die Sonne \(S\) um die gegen \(a\) nur geringe Entfernung \(ae\) absteht. Dabei wird, wie im Vorigen, die Gerade \(MS\) die Bahn in den der Sonne am nächsten und am fernsten liegenden Punkten, \(P\) und \(A\), treffen.

\SecKey{1-s43}§. 43. Befinde sich der Planet in einem beliebigen Punkte \(L\) seiner Bahn. Die von der Sonne bis zu ihm gezogene Gerade \(SL\) heisst der \Sp{Radius Vector}, und der Winkel \(PSL\), um welchen die von der Sonne nach dem Perihel zu ziehende Gerade \(SP\) nach dem Sinne der Bewegung des Planeten (in der Figur nach links) gedreht werden muss, bis sie mit dem Radius Vector zusammenfällt, die \Sp{wahre Anomalie} des Planeten. Diese beiden Stücke, die Polarcoordinaten des Planeten in Bezug auf die Sonne als Anfangspunkt und die Apsidenlinie als Grundlinie, wollen wir jetzt mit Weglassung der zweiten und höheren Potenzen von \(e\) (\Go{or-1-s42}{§. 42}) durch die Zeit \(t\) zu bestimmen suchen, die seit dem letzten Durchgange des Planeten durchs Perihel verflossen ist.

Man setze den Radius Vector \(SL=r\), die wahre Anomalie \(PSL=v\) und den Winkel \(SLM=i\), und fälle von \(M\) auf \(SL\) das Perpendikel \(MN\), so ist im Dreieck \(MNS\)
\[MS=ae,\quad MSN=v,\]
folglich
\[NM=ae\sin v,\quad NS=ae\cos v\]

Im Dreieck \(MNL\) aber, wo \(ML=MP=a\) ist, hat man
\[NM=a\sin i,\quad NL=a\cos i;\]
folglich
\[\sin i=e\sin v\text{ und }a\cos i=ae\cos v+r.\]

Wegen der ersteren dieser Gleichungen ist aber \(\sin i\), eben so wie \(e\), eine sehr kleine Zahl, deren zweite und höhere Potenzen vernachlässigt werden können. Deshalb, und wenn man hier, wie im Folgenden, zur Einheit der Winkel denjenigen (\(=57^{\circ}296\), \Go{or-1-s14}{§. 14}) wählt, der von einem dem Halbmesser gleichen Bogen gemessen wird, kann man statt jener zwei Gleichungen auch schreiben:
\[i=e\sin v\text{ und }a=ae\cos v+r,\]
d. i.
\[r=a(1-e\cos v).\]

Nun überstreicht der Radius Vector während der Zeit \(t\) die Fläche \(SPL\) und während der Umlaufszeit, welche \(U\) heisse, die ganze Fläche der Bahn, d. i. die mit einem Halbmesser \(=a\) beschriebene Kreisfläche \NFolio{MB4}{81}\(=\pi aa\). Nach dem zweiten Kepler'schen Gesetze muss sich daher verhalten
\[\text{Fläche }SPL:\pi aa=t:U.\]

Es ist aber der Winkel
\[PML=v-i=v-e\sin v;\]
folglich die Fläche
\[MPL=\frac{1}{2}aa(v-e\sin v).\]
Ferner ist
\[MSL=\frac{1}{2}NM.SL=\frac{1}{2}ae\sin v.a(1-e\cos v)=\frac{1}{2}aae\sin v,\]
und daher die Fläche
\[SPL=MPL-MSL=\frac{1}{2}aa(v-2e\sin v).\]
Hiermit wird die obige Proportion:
\[v-2e\sin v:2\pi=t:U.\]

Setzt man daher noch \(2\pi:U=n\), wo also \(n\) die \Sp{mittlere Bewegung} des Planeten, d. i. die Winkelgeschwindigkeit des Radius Vector bedeutet, welche er haben würde, wenn er sich \Sp{gleichförmig}, in der Zeit \(U\) ein Mal, um die Sonne drehte, so wird
\[v-2e\sin v=nt;\]
und hiermit lässt sich aus dem Winkel \(v\) die Zeit \(t\) finden, in welcher er beschrieben worden. Soll aber umgekehrt, wie gefordert wurde, aus der Zeit der Winkel berechnet werden, so hat man
\[v=nt+2e\sin v=nt+2e\sin(nt+2e\sin v),\]
d. i.
\[\EqKey{or-eq-351-1}v=nt+2e\sin nt.\tag{1}\]

Eben so findet sich, durch \(t\) ausgedrückt,
\[r=a[1-e\cos(nt+2e\sin v)]\]
d. i.
\[\EqKey{or-eq-352-2}r=a(1-e\cos nt).\tag{2}\]

Dabei ist \(nt\) der Winkel, den der Radius Vector mit mittlerer Bewegung während der Zeit \(t\) beschreibt. Er wird, wenn, wie hier, die Zeit vom Durchgange durchs Perihel an gerechnet wird, die \Sp{mittlere Anomalie} und der dadurch bestimmte Ort der \Sp{mittlere Ort} des Planeten genannt.

Der Unterschied zwischen der mittleren und wahren Anomalie, oder der Unterschied zwischen dem mittleren und wahren Orte, also der Winkel
\[v-nt=2e\sin nt,\]
heisst die \Sp{Mittelpunktsgleichung}. Ihr grösster Werth ist gleich \(\pm 2e\) und findet für \(nt=90^{\circ}\) und \(=270^{\circ}\), also in den beiden Mitten \NFolio{MB4}{82}zwischen Perihel und Aphel, statt. Im Perihel und Aphel selbst aber fällt der wahre Ort mit dem mittleren zusammen, und die Mittelpunktsgleichung ist Null.

\Sp{Zusätze}. \emph{a}) Bei der gestatteten Vernachlässigung von \(e^{2},\ldots\) kann man auch setzen:
\[i=e\sin(v-i),\quad\text{d. i. der Winkel }MLS=e\sin SML;\]
und eben so ist, wenn man noch \(FL\) zieht:
\[MLF=e\sin FML;\quad\text{folglich }FLM=MLS=i\]
und
\[\begin{aligned}PFL=v-FLS=v-2i&=v-2e\sin v\\=nt&=\text{der mittleren Anomalie.}\end{aligned}\]
Der Winkel \(PFL\) wächst folglich der Zeit proportional, d. h.

\emph{Die Bewegung, aus dem Brennpunkte betrachtet, in welchem die Sonne nicht steht, erscheint gleichförmig, sehr nahe wenigstens.}

Eine von \(S\) aus parallel mit \(FL\) gezogene Linie \(\Lambda S\) ist daher nach dem mittleren Orte gerichtet, und der Winkel \(\Lambda SL=FLS\) gleich der Mittelpunktsgleichung.

\emph{b}) Damit der Planet, von \(F\) aus betrachtet, sich gleichförmig zu bewegen scheine, muss seine wahre Geschwindigkeit in demselben Verhältnisse ab- und zunehmen, in welchem er sich dem \(F\) nähert und von \(F\) entfernt. Sie ist folglich im Perihel am grössten, im Aphel am kleinsten, und ihr grösster Werth verhält sich zu ihrem kleinsten wie \(FP\) zu \(FA\), d. i. wie \(1+e\) zu \(1-e\).

\Sp{Anmerkung}. Den Gleichungen \Go{or-eq-352-2}{(2)} und \Go{or-eq-351-1}{(1)} kann man auch die Formen geben:
\[\begin{aligned}r&=a+\frac{3}{2}ae\cos(180^{\circ}-\lambda)+\frac{1}{2}ae\cos(2\lambda-\lambda),\\v&=\lambda+\frac{3}{2}e\sin(180^{\circ}-\lambda)+\frac{1}{2}e\sin(2\lambda-\lambda),\end{aligned}\]
wo \(\lambda=nt\). Vergleicht man diese Formen mit den Gleichungen für \(r\) und \(l\) in \Go{or-1-s33}{§. 33} \Go{or-eq-296-aP}{(\(a'\))} u. \Go{or-eq-296-bP}{(\(b'\))}, so sieht man, dass die Bewegung von \(L\) um \(S\) folgendergestalt sich epicyklisch darstellen lässt. Man lasse (\Go{or-fig-MB4_078.22}{Fig. 22}*) \(Q\) um \(S\), \(O\) um \(Q\) und \(L\) um \(O\) in den Abständen
\[SQ=a,\quad QO=\frac{3}{2}ae\]
und
\[OL=\frac{1}{2}ae\]
sich also drehen, dass zur Zeit \(t\) die Winkel dieser Linien mit \(SP\) resp. gleich \(nt\), \(180^{\circ}\) und \(2nt\) sind; oder, was auf dasselbe hinauskommt: Man trage über \(M\) hinaus eine Linie
\[SR(\equiv QO)=\frac{3}{2}SM\]
ab, und lasse um \(R\) einen Punkt \(O\) in der mittleren Entfernung \(a\) mit der mittleren \NFolio{MB4}{83}Bewegung \(n\), und um \(O\) den Planeten \(L\) in einer Entfernung gleich \(\frac{1}{3}SR\) mit dem Doppelten der mittleren Bewegung Kreise beschreiben, und dieses so, dass, wenn \(RO\) mit \(RP\), auch \(OL\) mit \(RP\) einerlei Richtung hat.

\Figs{\OneFig{MB4_082.22}{22}}
\Figs{\OneFig{MB4_082.22_*}{22.*}}
Es ist dies genau dieselbe Construction, nach welcher \Sp{Copernicus} die Planeten sich um die Sonne bewegen lässt. \emph{Copern. de revolut. orbium coelest.} lib. V. cap. 4.\Fn{Ich erlaube mir hier nachträglich die Bemerkung hinzuzufügen, dass die oben erklärte Hypothese des \Sp{Copernicus} etwas einfacher ausfällt, wenn man die zwei von ihm angewendeten Kreisbewegungen mit einander vertauscht. Ist nämlich \(S\) (\Go{or-fig-MB4_078.22}{Fig. 22}) die Sonne, \(M\) der Mittelpunkt der Bahn und zugleich der Mittelpunkt von \(FS\), so lasse man einen Punkt \(G\) gleichförmig in der halben Umlaufszeit des Planeten \(L\) und nach derselben Richtung, wie \(L\), den Kreis beschreiben, dessen Durchmesser \(FM\) ist, und lasse \(G\) durch \(M\) gehen, wenn \(L\) im Perihel oder im Aphel ist. \(L\) selbst beschreibt alsdann gleichförmig um \(G\), als Mittelpunkt, einen Kreis, dessen Durchmesser\Sic{8} gleich der mittleren Entfernung des \(L\) von \(S\) ist. \NPar Die den Planeten treibende Kraft ist nach dieser Construction zusammengesetzt aus den beiden Kräften, welche die Kreisbewegungen von \(G\) und \(L\) hervorbringen. Führt man diese Zusammensetzung wirklich aus, sei es mit Anwendung der Formeln (\(A\)) und (\(B\)) in \Go{or-1-s34}{§. 34}, oder auf geometrischem Wege, so wird man finden, dass die Kraft, sehr nahe wenigstens, nach \(S\) gerichtet und dem Quadrate von \(SL\) umgekehrt proportional ist. [Im Original ist dieser nachträgliche Zusatz als Anmerkung zu Seite VI. der Vorrede enthalten. D. H.]} Die im vorigen Zusatz angegebene Construction, nach welcher \(L\) um \(M\) sich in einem Abstande gleich \(a\) so bewegt, dass die Bewegung von \(F\) aus gleichförmig erscheint, gehört dem \Sp{Ptolemäus} an, nur dass dieser in \(S\) nicht die Sonne, sondern die Erde, ruhend annimmt. \emph{Almagest.} lib. IX. cap. 5. --- Beide Astronomen haben daher die in Rede stehende Bewegung bis auf die erste Potenz der Excentricität genau dargestellt.

\SecKey{1-s44}§. 44. Die siderische Umlaufszeit der Erde um die Sonne beträgt \(365\cdot256\) Tage mittlere Zeit. Wird ein solcher Tag zur Messung der Zeit, und die mittlere Entfernung der Erde von der Sonne, wie es gewöhnlich ist, zur Messung von Raumlängen genommen, so verhält sich nach dem dritten Kepler'schen Gesetze, wenn wir die Erde mit einem anderen Planeten vergleichen, dessen mittlere tägliche Bewegung, in Theilen des Halbmessers ausgedrückt, gleich \(n\), dessen Umlaufszeit folglich gleich \(2.\frac{3\cdot14159}{n}\) Tagen, und dessen mittlere Entfernung von der Sonne gleich \(a\) ist:
\[(365\cdot256)^{2}:\left(2.\frac{3\cdot14159}{n}\right)^{2}=1:a^{3}.\]

Setzt man daher noch die Zahl
\[2.\frac{3\cdot14159}{365\cdot256}=0\cdot017202=k,\]
so wird
\[a^{3}n^{2}=k^{2},\] \NFolio{MB4}{84}wodurch man für jeden Planeten aus der einen der beiden Grössen \(a\) und \(n\) die andere finden kann.

\SecKey{1-s45}§. 45. Zur Grundlinie der Polarcoordinaten wollen wir jetzt, statt der in \Go{or-1-s43}{§. 43} hierzu angewendeten Apsidenlinie, eine beliebige andere in der Ebene der Bahn durch die Sonne \(S\) gelegte Gerade \(SB\) nehmen. Der Winkel, den die von \(S\) nach irgend einem Punkte in der Ebene der Bahn gezogene Gerade mit dieser neuen Grundlinie macht, heisse die \Sp{Länge} des Punktes und werde, wie im Vorigen, im Sinne der Bewegung des Planeten gerechnet. Hiernach ist \(BSP\) die \Sp{Länge des Perihels}, \(BSL\) die Länge des wahren Orts des Planeten oder die \Sp{wahre Länge} und, wenn \(\Lambda\) den mittleren Ort bezeichnet, \(BS\Lambda\) die \Sp{mittlere Länge} des Planeten. Setzt man diese drei Längen resp. gleich \(\omega\), \(l\) und \(\lambda\), so ist
\[\begin{aligned}l&=BSP+PSL=\omega+\text{ der wahren Anomalie,}\\\lambda&=BSP+PS\Lambda=\omega+\text{ der mittleren Anomalie.}\end{aligned}\]

Die mittlere Länge wächst daher eben so, wie die mittlere Anomalie, der Zeit proportional, in jeder Zeiteinheit um einen Winkel gleich \(n\).

Rechnet man ferner die Zeit \(t\) nicht von dem Durchgange des Planeten durch das Perihel, sondern von einem beliebigen anderen Zeitpunkte an, welcher die \Sp{Epoche} heisst, und setzt man die \Sp{mittlere Länge in der Epoche} gleich \(\varepsilon\), so ist, dem eben Bemerkten zufolge, die mittlere Länge zur Zeit \(t\)
\[\lambda=\varepsilon+nt,\]
folglich die mittlere Anomalie gleich \(\varepsilon+nt-\omega\), und damit die wahre (\Go{or-1-s43}{§. 43})
\[v=\varepsilon+nt-\omega+2e\sin(\varepsilon+nt-\omega).\]

Dies giebt für die Coordinaten die Ausdrücke:
\[\begin{aligned}r&=a[1-e\cos(\varepsilon+nt-\omega)],\\l&=\omega+v=\varepsilon+nt+2e\sin(\varepsilon+nt-\omega),\end{aligned}\]
Formeln, nach denen die Bewegungen aller Planeten auf einen gemeinsamen Anfangspunkt der Zeit und, dafern sie in einer und derselben Ebene geschehen, auf eine gemeinsame Grundlinie bezogen werden. Die Constanten, die deshalb für jeden Planeten besonders gegeben sein müssen, sind \(a\), \(\varepsilon\), \(e\) und \(\omega\), indem die Constante \(n\) auf die in \Go{or-1-s44}{§. 44} besagte Weise durch \(a\) bestimmt ist.

\SecKey{1-s46}§. 46. Da jeder Planet sich in einer die Sonne mit enthaltenden Ebene bewegt, so werden die Ebenen je zweier Planetenbahnen, wenn sie nicht zusammenfallen, sich in einer durch die Sonne gehenden \NFolio{MB4}{85}Geraden schneiden. Die Beobachtungen lehren, dass die Winkel, unter denen dieses geschieht, oder die gegenseitigen \Sp{Neigungen} der Bahnebenen, nur wenige Grade enthalten. Die Neigungen, welche gegen die Ebene der Erdbahn die Bahnen der älteren Planeten haben, sind am grössten bei Merkur und Venus, nämlich \(7^{\circ}0\) und \(3^{\circ}4\); bei Mars, Jupiter und Saturn sind sie \(1^{\circ}9\); \(1^{\circ}3\) und \(2^{\circ}5\); bei Uranus nur \(0^{\circ}8\)\Fn{[bei Neptun \(1^{\circ}8\).]}. Bei den kleinen Planeten dagegen sind eben so, wie die Excentricitäten, auch die Neigungen gegen die Erdbahn bedeutend grösser, als bei den übrigen; sie betragen z. B. für Ceres, Pallas, Juno und Vesta resp. \(10^{\circ}6\); \(34^{\circ}6\); \(13^{\circ}0\) und \(7^{\circ}1\).

Ausserdem, dass die Bewegungen der Planeten insgesammt nahe kreisförmig sind und in nur wenig gegen einander geneigten Ebenen geschehen, haben sie auch noch dieses mit einander gemein, dass alle Planeten die Sonne nach einer und derselben Richtung umkreisen, einer Richtung, die, von der Nordseite der Bahnebenen beobachtet, von rechts nach links gehend erscheint.

\SecKey{1-s47}§. 47. Um die Verschiedenheit der Ebenen, in denen sich die verschiedenen Planeten um die Sonne bewegen, mit in Rechnung nehmen zu können, wollen wir alle diese Bewegungen auf eine und dieselbe, beliebig durch die Sonne gelegte Grundebene, und auf eine und dieselbe, in dieser Ebene von der Sonne aus beliebig gezogene Grundlinie beziehen. Hiernach wird der Ort eines Planeten bestimmt sein, wenn nächst der Länge des Radius Vector der Winkel desselben mit der Grundebene oder, was dasselbe ist, mit seiner Projection auf die Grundebene, und der Winkel dieser Projection mit der Grundlinie gegeben sind. Letzteren Winkel nennt man die \Sp{Länge} des Planeten \Sp{in der Grundebene}; sie wird eben so, wie in \Go{or-1-s45}{§. 45} die \Sp{Länge in der Bahn}, im Sinne der Bewegung des Planeten gezählt. Der Winkel, den der Radius Vector mit der Grundebene macht, heisst die \Sp{Breite} des Planeten; sie ist \Sp{nördlich} oder \Sp{südlich}, je nachdem der Planet nord- oder südwärts von der Grundebene absteht.

Um nun für eine gegebene Zeit \(t\) die Länge in der Grundebene und die Breite des Planeten berechnen zu können, muss vor Allem die Lage seiner Bahnebene gegen die Grundebene, also der Winkel oder die \Sp{Neigung} der ersteren Ebene gegen die letztere, und die Lage der \Sp{Knotenlinie}, d. i. des gegenseitigen Durchschnitts beider Ebenen, gegeben sein. Man nennt nämlich die zwei Punkte einer Planetenbahn, in denen sie von der Grundebene geschnitten wird, die \Sp{Knoten} der Bahn; denjenigen, in welchem der Planet von der \NFolio{MB4}{86}südlichen auf die nördliche Seite der Bahn übergeht, den \Sp{aufsteigenden}, den anderen den \Sp{niedersteigenden} Knoten. Beide Knoten, und die Sonne zwischen ihnen, liegen in dem Durchschnitte der Bahnebene und der Grundebene, der deshalb die Knotenlinie heisst, und dessen Lage in der Grundebene durch die Länge des einen oder des anderen Knoten --- beide Längen sind um \(180^{\circ}\) verschieden --- bestimmt ist.

Grösserer Anschaulichkeit willen denke man sich um die Sonne als Mittelpunkt mit einem beliebigen Halbmesser eine Kugelfläche beschrieben. Seien \(BC\) und \(B'L\) (\Go{or-fig-MB4_086.23}{Fig. 23}) die zwei grössten Kreise dieser Fläche, in denen sie von der Grundebene und der Bahnebene geschnitten wird. Die beiden Punkte, in denen diese Kreise einander schneiden, sind einerlei mit denen, in welchen die Knotenlinie die Kugelfläche trifft, sind also die von der Sonne aus auf die Fläche projicirten Knoten oder die sphärischen Oerter der Knoten. Sei \(K\) der sphärische Ort des aufsteigenden Knotens. Trifft nun die in der Grundebene von der Sonne aus gezogene Grundlinie die Fläche im Punkte \(B\) des Kreises \(BC\), so wird durch den Bogen \(BK\) die Länge des aufsteigenden Knotens vorgestellt. Die Neigung der Bahn aber ist der Winkel \(CKL\).

\Figs{\OneFig{MB4_086.23}{23}}
Sei endlich der Punkt \(L\) des Kreises \(KL\) der sphärische Ort des Planeten, so ist das von \(L\) auf den Kreis \(AC\Sic{9}\) gefällte sphärische Perpendikel \(LH\) die Breite, und der Bogen \(BH\) die Länge des Planeten in der Grundebene. Die Längen in der Bahn werden von einem Punkte \(B'\) der letzteren an gerechnet, der eben so weit, als \(B\), hinter \(K\) zurückliegt. Die Länge des Knotens, mag sie in der Bahn, oder in der Grundebene gezählt werden, ist hiernach von gleicher Grösse. Die Länge des Planeten in der Bahn aber ist der Bogen
\[B'L=BK+KL.\FnM{or2}\]\par\nobreak \FnT{or2}{[Da der Bogen \(KL\) auch wohl das \Sp{Argument der Breite} genannt wird, so erhält man die Länge in der Bahn als die Summe der Knotenlänge und des Arguments der Breite.]}

Sind nun nächst den obigen vier Stücken \(a\) oder \(n\), \(\varepsilon\), \(e\) und \(\omega\) (\Go{or-1-s45}{§. 45}), von denen die Längen \(\varepsilon\) und \(\omega\) jetzt von \(B'\) an gerechnet werden, noch die \Sp{Länge des aufsteigenden Knotens}
\[BK=B'K=\vartheta\]
und die \Sp{Neigung}
\[CKL=\iota\] \NFolio{MB4}{87}gegeben, so sieht man leicht, wie daraus für eine beliebige, von der Epoche an gerechnete, Zeit \(t\) die Länge \(BH\) des Planeten in der Grundebene und seine Breite \(HL\) berechnet werden können. Zuerst hat man nämlich die wahre Länge in der Bahn (\Go{or-1-s45}{§. 45})
\[B'L=l=\varepsilon+nt+2e\sin(\varepsilon+nt-\omega).\]

Hieraus folgt \(KL=l-\vartheta\), und durch die Formeln für das bei \(H\) rechtwinkelige sphärische Dreieck \(KHL\):
\[\begin{aligned}\operatorname{tang}KH&=\operatorname{tang}(l-\vartheta)\cos\iota,\\\sin HL&=\sin(l-\vartheta)\sin\iota,\end{aligned}\]
ergeben sich die Bögen \(KH\) und \(HL\), von denen, wenn \(\iota<90^{\circ}\) ist, \(KH\) mit \(KL\) in einerlei Quadranten fällt, \(HL\) aber positiv oder negativ ist, und daher \(L\) nördlich oder südlich von \(BC\) absteht, je nachdem \(l-\vartheta\) kleiner oder grösser als \(180^{\circ}\) ist. Hiermit aber sind die Länge in der Grundebene, \(BH=\vartheta+KH\), und die Breite \(HL\) gefunden.

Was noch den Radius Vector anlangt, so wird dieser, wie im Vorigen, nach der Formel
\[r=a[1-e\cos(\varepsilon+nt-\omega)]\]
berechnet; und hiermit hat man Alles, was zur Bestimmung des Orts des Planeten im Raume gehört. Die sechs zu dieser Bestimmung nöthigen Stücke: \emph{die mittlere Entfernung \(a\)} und \emph{die mittlere Länge in der Epoche \(\varepsilon\), die Excentricität \(e\)} und \emph{die Länge des Perihels \(\omega\), die Neigung \(\iota\)} und \emph{die Länge des aufsteigenden Knoten \(\vartheta\)}, nennt man die sechs \Sp{Elemente} der Planetenbewegung.

\SecKey{1-s48}§. 48. Da die gegenseitigen Neigungen der Bahnebenen nur wenige Grade enthalten, so können wir die Grundebene immer dergestalt wählen, dass die Neigungen der Bahnebenen gegen diese Ebene ebenfalls sehr gering sind. Indem wir uns alsdann gestatten, von den Neigungen eben so, wie früher von den Excentricitäten, bloss die erste Potenz beizubehalten und daher statt \(\sin\iota\) und \(\cos\iota\) resp. \(\iota\) und \(1\) zu setzen, wird zufolge der obigen Formeln:
\[\operatorname{tang}KH=\operatorname{tang}(l-\vartheta),\quad\text{also }KH=l-\vartheta,\]
und die Länge in der Grundebene
\[\begin{aligned}BH=\vartheta+KH=l&=\text{der Länge in der Bahn}\\&=\varepsilon+nt+2e\sin(\varepsilon+nt-\omega).\end{aligned}\]

Die Breite aber wird:
\[HL=\iota\sin(l-\vartheta)=\iota\sin(\varepsilon+nt-\vartheta),\]
weil auch noch das Produkt \(\iota e\) weggelassen werden kann.

\NFolio{MB4}{88}\Sp{Anmerkung}. Wenn aus der Länge in der Bahn die Länge in der Grundebene gefunden werden soll, so wird es wegen der Kleinheit von \(\iota\) auch bei einer schärferen Rechnung immer hinreichen, von \(\iota\) nur noch die zweite Potenz zu berücksichtigen. --- Man setze die Länge \(BH\) in der Grundebene gleich \(L\), so ist
\[\operatorname{tang}(L-\vartheta)=\cos\iota\operatorname{tang}(l-\vartheta),\]
folglich
\[\begin{aligned}\operatorname{tang}(L-l)&=\frac{\operatorname{tang}(L-\vartheta)-\operatorname{tang}(l-\vartheta)}{1+\operatorname{tang}(L-\vartheta)\operatorname{tang}(l-\vartheta)}\\&=-\frac{(1-\cos\iota)\operatorname{tang}(l-\vartheta)}{1+\cos\iota\operatorname{tang}(l-\vartheta)^{2}},\end{aligned}\]
und daher, wenn man bei der zweiten Potenz von \(\iota\) stehen bleibt:
\[\begin{aligned}L-l&=-\frac{2\sin\frac{1}{2}\iota^{2}\operatorname{tang}(l-\vartheta)}{1+\operatorname{tang}(l-\vartheta)^{2}}\\&=-\sin\frac{1}{2}\iota^{2}\sin 2(l-\vartheta),\end{aligned}\]
wo die zweite Seite der Gleichung noch durch \(\sin 1''\) dividirt werden muss, wenn \(L-l\) in Secunden ausgedrückt angenommen wird. Alsdann ist mithin
\[L=l-\frac{\sin\frac{1}{2}\iota^{2}\sin 2(l-\vartheta)}{\sin 1''}.\]

Das Glied, welches hiernach zu \(l\) hinzugefügt werden muss, um \(l\) in \(L\) zu verwandeln, \Sp{wird die Reduction auf die Grundebene} genannt.

So ist z. B. die Neigung der Mondsbahn gegen die Ekliptik
\[\iota=5^{\circ}\,8'\,47''9.\]
Mit diesem Werthe von \(\iota\) findet sich \(\frac{\sin\frac{1}{2}\iota^{2}}{\sin 1''}=415''8\), und es ist daher die Länge des Mondes in der Ekliptik
\[L=l-6'\,55''8\sin 2(l-\vartheta),\]
wenn \(l\) die Länge desselben in seiner Bahn, und \(\vartheta\) die Länge des aufsteigenden Knotens dieser Bahn in der Ekliptik bezeichnet.

\SecKey{1-s49}§. 49. Theils einiger im Folgenden vorkommender Fälle willen, wo die bisher nur \emph{näherungsweise} entwickelten Formeln für die elliptische Bewegung nicht ausreichen, theils wegen der Wichtigkeit und des Anziehenden, welches der Gegenstand an sich hat, sollen am Schlusse dieses Kapitels die vorzüglichsten, die \emph{vollkommene elliptische Bewegung} betreffenden, Formeln und Sätze noch mitgetheilt werden.

\Figs{\OneFig{MB4_088.22}{22}}
\Figs{\OneFig{MB4_088.22_*}{22.*}}
Im Dreieck \(FSL\) (\Go{or-fig-MB4_078.22}{Fig. 22}) hat man
\[FL^{2}=FS^{2}+SL^{2}-2FS.SL\cos FSL.\] \NFolio{MB4}{89}Es ist aber
\[FSL=180^{\circ}-v,\quad FS=2ae,\quad SL=r,\]
und nach der in \Go{or-1-s40}{§. 40} bemerkten Eigenschaft der Brennpunkte,
\[FL=2a-r.\]
Hiermit wird die voranstehende Gleichung:
\[(2a-r)^{2}=4a^{2}e^{2}+r^{2}+4aer\cos v,\]
und nach gehöriger Reduction:
\[\EqKey{or-eq-387-1S}a(1-e^{2})=r+er\cos v,\tag{1*}\]
oder, wenn man
\[\EqKey{or-eq-387-2}a(1-e^{2})=p\tag{2}\]
setzt:
\[\EqKey{or-eq-387-1}\frac{p}{r}=1+e\cos v,\tag{1}\]
die Polargleichung der Ellipse, wenn der eine Brennpunkt zum Pol und die grosse Axe zur Grundlinie genommen wird; nur muss dabei \(e<1\) sein. Für \(e=1\) ist es die Polargleichung der Parabel, und für \(e>1\) die der Hyperbel, also in jedem Falle die Polargleichung eines Kegelschnitts. Die Constante \(2p\) heisst der \Sp{Parameter} des Kegelschnitts. Rechnet man dieselbe stets positiv, so ist nach \Go{or-eq-387-2}{(2)} die Constante \(a\) bei der Ellipse positiv, bei der Parabel unendlich gross und bei der Hyperbel negativ.

\SecKey{1-s50}§. 50. \Sp{Aufgabe}. Aus der wahren Anomalie \(v=PSL\) (\Go{or-fig-MB4_089.24}{Fig. 24}) die Zeit \(t\), in welcher sie vom Planeten beschrieben wird, zu finden.

\Sp{Auflösung}. Es verhält sich \(t\) zur Umlaufszeit \(U\), wie das Flächenstück \(SPL\) zur Fläche der ganzen Ellipse. Um das letztere Verhältniss zu berechnen, bedient man sich des sogenannten excentrischen Kreises, eines Kreises, welcher in der Ebene der Ellipse über der grossen Axe \(AP\), als Durchmesser, beschrieben wird. Ein von \(L\) auf \(AP\) gefälltes Perpendikel \(LI\) treffe den Kreis in \(K\). Der Winkel \(PMK\) am Mittelpunkte \(M\) heisst die \Sp{excentrische Anomalie} und werde mit \(E\) bezeichnet; es wird dann sein
\[SI=MI-MS,\]
d. i.
\NFolio{MB4}{90}\[r\cos v=a\cos E-ae.\tag{3}\]

\Figs{\OneFig{MB4_089.24}{24}}
Substituirt man hierin für \(r\cos v\) seinen aus der Polargleichung \Go{or-eq-387-1S}{(1*)} fliessenden Werth, so kommt nach gehöriger Reduction:
\[r=a-ae\cos E.\tag{4}\]

Diese zwei Gleichungen, das eine Mal addirt, das andere Mal von einander subtrahirt, geben:
\[\begin{aligned}r(1+\cos v)&=a(1-e)(1+\cos E),\\r(1-\cos v)&=a(1+e)(1-\cos E).\end{aligned}\]

Aus letzteren beiden Gleichungen aber fliesst, wenn man sie das eine Mal in einander dividirt und das andere Mal mit einander multiplicirt, und dann jedes Mal die Wurzel auszieht:
\[\EqKey{or-eq-393-5}\operatorname{tang}\frac{1}{2}v=\sqrt{\frac{1+e}{1-e}}\operatorname{tang}\frac{1}{2}E,\tag{5}\]
\[\EqKey{or-eq-393-6}r\sin v=a\sqrt{1-e^{2}}\sin E.\tag{6}\]

Aus \Go{or-eq-393-6}{(6)} folgt die bekannte Proportionalität zwischen den Ordinaten einer Ellipse und eines um ihre grosse (oder kleine) Axe beschriebenen Kreises; denn es verhält sich nach \Go{or-eq-393-6}{(6)}
\[r\sin v:a\sin E=\sqrt{1-e^{2}}:1,\]
d. i. \(IL\) zu \(IK\), wie die kleine Axe zur grossen (\Go{or-1-s40}{§. 40}). Denkt man sich daher den Kreis um \(AP\) gedreht, bis die rechtwinklige Projection seines auf \(AP\) perpendikularen Durchmessers auf die unbewegt bleibende Ebene der Ellipse mit der kleinen Axe der letzteren identisch wird, so wird \(L\) die Projection von \(K\), und eben so jeder andere Punkt der Ellipse die Projection eines Punktes des Kreises, mithin die ganze Ellipsenfläche, welche \(G\) heisse, die Projection der ganzen Kreisfläche \(=\pi a^{2}\), so wie der Theil \(SPL\) der ersteren die Projection des Theiles \(SPK\) der letzteren. Da sich nun je zwei Theile einer Ebene wie ihre Projectionen auf eine andere Ebene verhalten, so wird sein
\[U:t=G:SPL=\pi a^{2}:SPK.\]

Es ist aber
\[\begin{aligned}SPK&=MPK-MSK=\frac{1}{2}MP.PK-\frac{1}{2}MS.IK\\&=\frac{1}{2}a.aE-\frac{1}{2}ae.a\sin E,\end{aligned}\]
folglich
\[U:t=2\pi:E-e\sin E,\]
oder weil \(2\pi:U=n\),
\[\EqKey{or-eq-395-7}nt=E-e\sin E.\tag{7}\]

\NFolio{MB4}{91}Aus \(v\) oder der wahren Anomalie wird demnach \(t\) gefunden, wenn man zuerst aus \(v\) nach \Go{or-eq-393-5}{(5)} die excentrische Anomalie \(E\), und hierauf aus \(E\) nach \Go{or-eq-395-7}{(7)} die mittlere Anomalie \(nt\) (\Go{or-1-s43}{§. 43}) berechnet, deren Division mit \(n\) das gesuchte \(t\) giebt.

\SecKey{1-s51}§. 51. \Sp{Zusätze}. \emph{a}) Soll aus \(t\) oder der damit proportionalen mittleren Anomalie die wahre gefunden werden, so hat man den umgekehrten Weg einzuschlagen, wobei jedoch die Berechnung von \(E\) aus \(nt\) wegen der transscendenten Form der Gleichung \Go{or-eq-395-7}{(7)} nur indirect sich bewerkstelligen lässt [Kepler'sches Problem]. Statt dessen kann man \(v\), so wie \(r\), durch \(nt\) auch vermittelst Reihen ausdrücken, welche nach den Potenzen von \(e\) fortgehen, und bei den Planeten, wo \(e\) ein kleiner Bruch ist, schnell convergiren werden. Die Anfänge dieser Reihen haben wir bereits kennen gelernt (\Go{or-1-s43}{§. 43}, Gl. \Go{or-eq-351-1}{(1)} u. \Go{or-eq-352-2}{(2)}). Mit Hülfe der jetzt erhaltenen strengen Formeln muss es möglich sein, jene Anfänge so weit, als man will, fortzusetzen.

Ohne diese Entwickelungen hier anstellen zu wollen, bemerke ich nur, dass man zu dem Anfange der Reihe für \(r\), mittelst der Polargleichung der Ellipse allein, das von \(e^{2}\) abhängige Glied noch finden kann. Es folgt nämlich aus \Go{or-eq-387-1S}{(1*)} bis auf die zweite Potenz von \(e\) genau:
\[\begin{aligned}r=\frac{a(1-e^{2})}{1+e\cos v}&=a(1-e^{2})(1-e\cos v+e^{2}\cos v^{2})\\&=a(1-e\cos v-e^{2}\sin v^{2}).\end{aligned}\]

Es war aber, wenn man die mittlere Anomalie
\[nt=\alpha\text{ und }2\sin\alpha=x\]
setzt, bis zur ersten Potenz von \(e\) genau (\Go{or-1-s43}{§. 43}):
\[v=\alpha+ex.\]
Mithin ist, wie vorhin, bis zur zweiten genau:
\[r=a[1-e\cos(\alpha+ex)-e^{2}\sin\alpha^{2}],\]
worin für \(\cos(\alpha+ex)\) sein bis zur ersten Potenz genauer Werth
\[=\cos\alpha-ex\sin\alpha=\cos\alpha-2e\sin\alpha^{2}\]
zu substituiren ist. Dies giebt:
\[\begin{aligned}r&=a(1-e\cos\alpha+e^{2}\sin\alpha^{2})\\&=a(1+\frac{1}{2}e^{2}-e\cos\alpha-\frac{1}{2}e^{2}\cos 2\alpha).\FnM{or3}\end{aligned}\]\par\nobreak \FnT{or3}{Ueberhaupt lassen sich \(r\) und \(v\) durch Reihen darstellen, die nach den Cosinus und Sinus der Vielfachen von \(\alpha\) fortlaufen, und die, wenn sie bis zur \(n\)-ten Potenz von \(e\) genau sein sollen, noch die Cosinus und Sinus der \(n\)-fachen von \(\alpha\) enthalten müssen. --- Bis zur dritten Potenz genau sind diese Reihen: \[\begin{aligned}r&=a(1+\frac{1}{2}e^{2}-(e-\frac{3}{8}e^{3})\cos\alpha-\frac{1}{2}e^{2}\cos 2\alpha-\frac{3}{8}e^{3}\cos 3\alpha),\\v&=\alpha+(2e-\frac{1}{4}e^{3})\sin\alpha+\frac{5}{4}e^{2}\sin 2\alpha+\frac{13}{12}e^{3}\sin 3\alpha,\end{aligned}\] [wo also der Werth der Differenz \(v-\alpha\) die Mittelpunktsgleichung giebt].}

\NFolio{MB4}{92}\emph{b}) Bei der geneigten Lage, die wir im Vorigen der Ebene des excentrischen Kreises gegen die Ebene der Ellipse gaben, ist das constante Verhältniss zwischen irgend einem Theile der ersteren Ebene und seiner Projection auf die letztere,
\[=IK:IL=1:\sqrt{1-e^{2}}=\sqrt{a}:\sqrt{p},\]
nach \Go{or-eq-387-2}{(2)}. In demselben Verhältnisse steht mithin auch die Fläche des excentrischen Kreises selbst, oder \(\pi a^{2}\), zur Ellipsenfläche; letztere ist daher
\[=\pi a\sqrt{ap}.\]

\SecKey{1-s52}§. 52. Suchen wir jetzt die Geschwindigkeiten der verschiedenen veränderlichen Grössen zu bestimmen, welche bei der Bewegung des Planeten in Betracht kommen.

Die Flächengeschwindigkeit \(\frac{1}{2}c\) oder die vom Radius Vector in der Zeiteinheit überstrichene Fläche ist nach Kepler's zweitem Gesetze constant und daher gleich der Fläche der Ellipse, dividirt durch die Umlaufszeit, also
\[=\frac{\pi a\sqrt{ap}}{U},\]
d. i. (\Go{or-1-s44}{§. 44})
\[c=na^{\frac{3}{2}}\sqrt{p}=k\sqrt{p}.\tag{8}\]

Zufolge des dritten Kepler'schen Gesetzes ist demnach \emph{die Flächengeschwindigkeit von einer Planetenbahn zur anderen der Quadratwurzel aus dem Parameter proportional.}

Nach \Go{or-1-s35}{§. 35} ist allgemein
\[c=rrv'.\]
Dies giebt, in Verbindung mit dem jetzt erhaltenen Werthe von \(c\), die Geschwindigkeit der wahren Anomalie
\[\EqKey{or-eq-404-9}v'=\frac{k\sqrt{p}}{rr}.\tag{9}\]

Da ferner von \(\frac{1}{r}\) und \(\cos v\) nach \Go{or-1-s11}{§. 11} und \Go{or-1-s14}{§. 14}, Zus. die Geschwindigkeiten resp.
\[=-\frac{r'}{rr}\text{ und }=-v'\sin v\]
sind, so folgt aus der zwischen \(r\) und \(v\) bestehenden Gleichung \Go{or-eq-387-1}{(1)} die Gleichung zwischen den Geschwindigkeiten von \(r\) und \(v\):
\NFolio{MB4}{93}\[\frac{pr'}{rr}=ev'\sin v.\]

Hierin für \(v'\) seinen Werth aus \Go{or-eq-404-9}{(9)} substituirt, erhält man die Geschwindigkeit des Radius Vector
\[\EqKey{or-eq-406-10}r'=\frac{ke}{\sqrt{p}}\sin v.\tag{10}\]

Mit \Go{or-eq-404-9}{(9)} und \Go{or-eq-406-10}{(10)} ergiebt sich endlich das Quadrat der Geschwindigkeit in der Bahn (\Go{or-1-s35}{§. 35})
\[u^{2}=r^{2}v'^{2}+r'^{2}=\frac{k^{2}}{pr^{2}}(p^{2}+e^{2}r^{2}\sin v^{2}).\]

Nach \Go{or-eq-387-1}{(1)} ist aber
\[er\cos v=p-r,\]
folglich
\[\begin{aligned}p^{2}+e^{2}r^{2}\sin v^{2}&=p^{2}+e^{2}r^{2}-(p-r)^{2}=2pr-(1-e^{2})r^{2}\\&=pr\left(2-\frac{r}{a}\right)\end{aligned}\]
und
\[\EqKey{or-eq-408-11}u^{2}=\frac{k^{2}}{a}.\frac{2a-r}{r}=k^{2}\left(\frac{2}{r}-\frac{1}{a}\right).\tag{11}\]

\emph{Das Quadrat der Geschwindigkeit eines Planeten ist demnach umgekehrt dem Abstande \(r\) des Planeten von der Sonne und direct seinem Abstande \(2a-r\) vom anderen Brennpunkte proportional.}

\SecKey{1-s53}§. 53. \Sp{Aufgabe}. Die mittlere Entfernung der Erde von der Sonne und ein Tag mittlerer Zeit als Einheiten des Raumes und der Zeit genommen, seien für einen gegebenen Zeitpunkt \(T\) der Radius Vector \(r\), die Länge \(L\) in der Grundebene und die Breite \(b\) eines Planeten, so wie die Geschwindigkeiten \(r'\), \(L'\), \(b'\), mit denen sich \(r\), \(L\), \(b\) zu derselben Zeit ändern, gegeben. Man soll aus diesen sechs Stücken die sechs Elemente \(a\), \(\varepsilon\), \(e\), \(\omega\), \(\iota\) und \(\vartheta\) der Bewegung des Planeten bestimmen.

\Sp{Auflösung}. 1) In dem bei \(H\) rechtwinkligen sphärischen Dreieck \(KHL\) (\Go{or-fig-MB4_086.23}{Fig. 23}) ist (\Go{or-1-s47}{§. 47}):
\[\begin{aligned}KH&=L-\vartheta,&\quad HL&=b,\\KL&=l-\vartheta,&\quad HKL&=\iota,\end{aligned}\]
und man hat daher
\[\EqKey{or-eq-411-alpha}\operatorname{tang}b=\operatorname{tang}\iota\sin(L-\vartheta),\tag{\(\alpha\)}\] \NFolio{MB4}{94}folglich\Fn{weil von \(\operatorname{tang}b\) die Geschwindigkeit \(=b':\cos b^{2}\) ist. Denn setzt man \(\operatorname{tang}b=x\), so ist \(\sin b=x\cos b\), mithin \[b'\cos b=x'\cos b-xb'\sin b,\] woraus nach leichter Reduction der eben bemerkte Werth von \(x'\) hervorgeht.}
\[\frac{b'}{\cos b^{2}}=\operatorname{tang}\iota.L'\cos(L-\vartheta),\]
und nach Elimination von \(\operatorname{tang}\iota\)
\[\operatorname{tang}(L-\vartheta)=\frac{L'}{b'}\sin b\cos b.\]

\Figs{\OneFig{MB4_093.23}{23}}
Hiermit ergeben sich für \(L-\vartheta\) zwei um \(180^{\circ}\) von einander verschiedene Werthe, von denen, wegen \Go{or-eq-411-alpha}{(\(\alpha\))}, der in den ersten oder der in den zweiten Halbkreis fallende zu nehmen ist, je nachdem \(b\) positiv oder negativ (nördlich oder südlich) ist. Die Knotenlänge \(\vartheta\) findet sich alsdann durch die Differenz \(L-(L-\vartheta)\), und die immer positiv gerechnete Neigung \(\iota\) durch die Formel
\[\operatorname{cotg}\iota=\operatorname{cotg}b\sin(L-\vartheta).\]

2) Im Dreieck \(KHL\) ist ferner
\[\operatorname{tang}(L-\vartheta)=\cos\iota\operatorname{tang}(l-\vartheta),\]
folglich
\[\frac{L'}{\cos(L-\vartheta)^{2}}=\frac{l'\cos\iota}{\cos(l-\vartheta)^{2}},\]
oder
\[L'\cos b^{2}=l'\cos\iota,\]
wegen der Relation
\[\cos(l-\vartheta)=\cos b\cos(L-\vartheta).\]
Somit hat man zur Bestimmung der Länge \(l\) in der Bahn und der Geschwindigkeit \(l'\) dieser Länge die Formeln:
\[\operatorname{cotg}(l-\vartheta)=\cos\iota\operatorname{cotg}(L-\vartheta)\]
und
\[l'=\frac{L'\cos b^{2}}{\cos\iota},\]
wobei, wie schon bemerkt (\Go{or-1-s47}{§. 47}), \(l-\vartheta\) mit \(L-\vartheta\) in einen und denselben Quadranten fällt.

3) Mit \(l'\) und den gegebenen \(r\) und \(r'\) findet sich das Quadrat der Geschwindigkeit in der Bahn (\Go{or-1-s35}{§. 35})
\[u^{2}=r^{2}l'^{2}+r'^{2}.\]
Damit wird nach \Go{or-eq-408-11}{(11)} die halbe grosse Axe
\[a=1:\left(\frac{2}{r}-\frac{u^{2}}{k^{2}}\right),\quad\text{wo }k=0\cdot017202\text{ (§. 44)}.\]

Merkwürdiger Weise ist also \emph{die Länge der grossen Axe schon} \NFolio{MB4}{95}\emph{durch den Radius Vector und die Grösse der Geschwindigkeit des Planeten bestimmt, und bleibt dieselbe, welches auch die Richtung dieser Geschwindigkeit sein mag.}

4) Mit \(l'\) und \(a\) ergeben sich nach \Go{or-eq-404-9}{(9)} und \Go{or-eq-387-2}{(2)} der halbe Parameter und die Excentricität
\[p=\frac{r^{4}l'^{2}}{k^{2}}\text{ und }e=\sqrt{1-\frac{p}{a}};\]
denn wegen \(v=l-\omega\) ist \(v'=l'\).

Hiermit berechne man \(v\) nach der aus \Go{or-eq-387-1}{(1)} fliessenden Formel
\[\cos v=\frac{p-r}{er},\]
wo \(v\) im ersten oder im zweiten Halbkreise zu nehmen ist, je nachdem \(r'\) positiv oder negativ ist; denn nach \Go{or-eq-406-10}{(10)} muss \(\sin v\) mit \(r'\) einerlei Zeichen haben. Auch kann man sich der Formel \Go{or-eq-406-10}{(10)} zugleich als Controle bei der Berechnung von \(v\) bedienen. --- Die Länge des Perihels findet sich alsdann:
\[\omega=l-v.\]

5) Mit \(e\) und \(v\) berechne man nach \Go{or-eq-393-5}{(5)} und \Go{or-eq-395-7}{(7)} die mittlere Anomalie und addire \(\omega\) zu derselben. Dies giebt die mittlere Länge \(\lambda\) zur Zeit \(T\), woraus sich \(\varepsilon\) oder die mittlere Länge in der Epoche findet, wenn man die seit der Epoche bis \(T\) verstrichene Zeit mit \(n=ka^{-\frac{3}{2}}\) multiplicirt und dieses Product von \(\lambda\) abzieht.

\Sp{Zusatz}. Wendet man die voranstehende Aufgabe auf keinen fingirten Fall, sondern auf die Planeten selbst an, so wird man, da diese sich in Ellipsen bewegen, die grosse Axe \(2a\) immer positiv (\Go{or-1-s49}{§. 49}), also
\[ru^{2}<2k^{2}\]
erhalten. Wollte man dagegen die sechs Stücke \(r\), \(L\), \(b\), \(r'\), \(L'\), \(b'\) willkürlich gegeben sein lassen, so könnte sich \(ru^{2}\) eben so gut auch gleich oder grösser als \(2k^{2}\) finden. Man sieht aber bald, dass sich auch diesen letzteren Fällen die Lösung der Aufgabe anpassen lässt, sobald man nur die allgemeinere Voraussetzung macht, \emph{dass sich die Planeten in Kegelschnitten um die Sonne, als den einen Brennpunkt, jeder mit constanter Flächengeschwindigkeit, bewegen, und dass diese Geschwindigkeit von einer Bahn zur anderen der Quadratwurzel aus dem Parameter proportional ist.} Letzteres, oder die Formel (\Go{or-1-s52}{§. 52})
\[c=k\sqrt{p},\]
ist nämlich dem dritten Kepler'schen Gesetze zu substituiren, da bei einer parabolischen oder einer hyperbolischen Bahn von einer Umlaufszeit --- folglich auch von einer mittleren Bewegung und einer mittleren Länge --- nicht die Rede sein kann.

\NFolio{MB4}{96}Dieses vorausgesetzt, ist die Bahn selbst eine Ellipse, Parabel oder Hyperbel, je nachdem \(a\) positiv, unendlich gross, oder negativ ist, je nachdem sich also \(ru^{2}\) kleiner, gleich, oder grösser als \(2k^{2}\) findet. Die Lage und die Dimensionen der Bahn, also die fünf Elemente \(a\), \(e\), \(\omega\), \(\iota\), \(\vartheta\), werden in jedem Falle nach denselben Formeln, wie vorhin, bestimmt. Und wenn auch die Bewegung in der somit gefundenen Bahn, sobald diese eine Parabel oder eine Hyperbel ist, durchaus nicht auf dieselbe Weise, wie bei der Ellipse, berechnet werden kann, so erhellet doch wenigstens die Möglichkeit einer solchen Berechnung aus den gegebenen Stücken. Denn dadurch, dass der Planet zur Zeit \(T\) den durch \(r\), \(L\) und \(b\) bestimmten Ort einnimmt, und dass sein Radius Vector in jeder Zeiteinheit eine Fläche gleich \(\frac{1}{2}k\sqrt{p}\) überstreicht, ist sein Ort in der Bahn für jeden anderen Zeitpunkt, und damit seine Bewegung, vollkommen bestimmt.

Wie daher auch durch die sechs Stücke \(r\), \(L\), \(\ldots\), \(b'\) der Ort eines Planeten und die Grösse und Richtung seiner Geschwindigkeit für einen gegebenen Zeitpunkt bestimmt sein mögen, so lässt sich daraus immer, und nur auf Eine Weise, eine nach den letztgedachten Gesetzen in einem Kegelschnitte vor sich gehende Bewegung ableiten.

\ShortRule
\Head{\HeadMark{1-h424}{Zweites Kapitel. Bestimmung der Kräfte, durch welche die elliptische Bewegung der Planeten erzeugt wird}Zweites Kapitel.\NL Bestimmung der Kräfte, durch welche die elliptische Bewegung der Planeten erzeugt wird.}
\SecKey{1-s54}§. 54. Da sich ein Kreis als eine Ellipse ansehen lässt, deren Brennpunkte mit dem Mittelpunkte zusammenfallen, so kann nach dem ersten der drei Kepler'schen Gesetze ein Planet auch einen Kreis beschreiben, in dessen Mittelpunkte die Sonne steht. Und weil bei der Bewegung eines Punktes in einem Kreise die Fläche, welche der vom Mittelpunkte aus gezogene Radius Vector überstreicht, dem vom Punkte beschriebenen Bogen proportional ist, so wird zufolge des zweiten Kepler'schen Gesetzes der Planet bei einer kreisförmigen Bewegung der Zeit proportionale Bögen beschreiben, d. h. gleichförmig im Kreise fortgehen.

Die Kräfte, durch welche diese in der Natur möglichen, und von der Wirklichkeit wegen der Kleinheit der Excentricitäten nicht sehr \NFolio{MB4}{97}abweichenden Kreisbewegungen hervorgebracht werden, ergeben sich unmittelbar aus \Go{or-1-s22}{§. 22}. Es ist dann nämlich die auf jeden Planeten wirkende Kraft nach dem Mittelpunkte seines Kreises, also nach der Sonne, gerichtet und gleich \(nna\), wenn \(a\) die Entfernung des Planeten von der Sonne und \(n\) seine constante Winkelgeschwindigkeit bezeichnet. Nach dem dritten Kepler'schen Gesetze ist aber \(nna^{3}\) gleich dem von einem Planeten zum anderen constanten \(kk\) (\Go{or-1-s44}{§. 44}). Damit wird die Kraft
\[=kk:aa,\]
so dass unter der Hypothese gleichförmiger Kreisbewegung jeder Planet nach der Sonne hin von einer Kraft getrieben wird, die dem Quadrate seiner Entfernung von der Sonne umgekehrt proportional ist.

\SecKey{1-s55}§. 55. Untersuchen wir jetzt, ob und wie sich das im Vorhergehenden unter der möglich einfachsten Annahme erhaltene Resultat im Falle der Natur modificirt, wo die Bahnen der Planeten Ellipsen sind. Wir wollen deshalb die allgemeinen Formeln (\(D\)) in \Go{or-1-s36}{§. 36} für die Kräfte \(T\) und \(V\) bei einer durch ihre Polarcoordinaten gegebenen Bewegung zu Hülfe nehmen, und sie mit den zu Ende des vorigen Kapitels entwickelten strengen Formeln der elliptischen Bewegung in Verbindung bringen.

Weil die Flächengeschwindigkeit des Radius \(r\) constant ist (\Go{or-1-s52}{§. 52}), so wird \(V=0\), d. h. die gesuchte Kraft wirkt in der Richtung von \(r\) (\Go{or-1-s37}{§. 37}, \emph{a}) und reducirt sich auf
\[T=r''-rv'^{2}\]
allein, wo \(v'\) eben so, wie \(l'\) in \Go{or-1-s36}{§. 36}, die Winkelgeschwindigkeit von \(r\) bedeutet. Nun ist nach den Formeln \Go{or-eq-404-9}{(9)} und \Go{or-eq-406-10}{(10)} in \Go{or-1-s52}{§. 52}:
\[v'=\frac{k\sqrt{p}}{rr}\text{ und }r'=\frac{ke}{\sqrt{p}}\sin v,\]
folglich
\[r''=\frac{ke}{\sqrt{p}}v'\cos v=\frac{kke}{rr}\cos v=\frac{kk(p-r)}{r^{3}},\]
weil nach \Go{or-eq-387-1}{(1)} in \Go{or-1-s49}{§. 49}
\[e\cos v=\frac{p-r}{r}\]
ist. Mit diesen Werthen für \(r''\) und \(v'\) ergiebt sich aber:
\[T=\frac{kk(p-r)}{r^{3}}-\frac{kkp}{r^{3}}=-\frac{kk}{rr}=-\frac{n^{2}a^{3}}{rr}=-\frac{cc}{prr}.\]

Wir schliessen hieraus:

1) \emph{dass die einen Planeten treibende Kraft stets nach der Sonne zu gerichtet ist}, --- nicht abwärts von derselben, wegen des negativen Werthes von \(T\);~---

\NFolio{MB4}{98}2) \emph{dass diese Kraft für verschiedene Entfernungen eines und desselben Planeten von der Sonne dem Quadrate der Entfernung umgekehrt proportional ist;}

3) \emph{dass aber auch}, weil das Product \(n^{2}a^{3}\) oder \(kk\) für alle Planeten denselben Werth hat, \emph{die Kräfte, mit denen verschiedene Planeten nach der Sonne getrieben werden, im umgekehrten Verhältnisse der Quadrate der Entfernungen von der Sonne stehen, und dass daher für zwei gleich weit von der Sonne entfernte Planeten auch diese Kräfte einander gleich sind.}\Fn{Man vergleiche die Abhandlung: \emph{Elementare Herleitung des Newton'schen Gesetzes aus den Kepler'schen Gesetzen der Planetenbewegung}, welche in diesem Bande abgedruckt ist. A. d. H.}

\Sp{Zusätze}. \emph{a}) Weil die Polargleichung der Curve, aus welcher der Werth von \(T\) hergeleitet worden, nicht bloss der Ellipse, sondern auch der Parabel und der Hyperbel angehört (\Go{or-1-s49}{§. 49}), so müssen die jetzt gemachten drei Schlüsse auch dann gelten, wenn sich die Planeten überhaupt in Kegelschnitten nach den in \Go{or-1-s53}{§. 53}, Zus. ausgesprochenen Gesetzen bewegen.

\emph{b}) Aber auch umgekehrt können wir behaupten: \emph{Werden die Planeten nach der Sonne von Kräften getrieben, die sich umgekehrt wie die Quadrate ihrer Entfernungen von der Sonne verhalten, so müssen sie mit constanten Flächengeschwindigkeiten um die Sonne, als den einen Brennpunkt, Kegelschnitte beschreiben, deren Parameter den Quadraten der Flächengeschwindigkeiten proportional sind.}

Um dieses zu beweisen, wollen wir setzen, dass ein Planet zu der gegebenen Zeit \(T\) den gegebenen Ort \(L\) einnehme und die ihrer Grösse und Richtung nach gegebene Geschwindigkeit \(u\) habe. Mit diesen Stücken und mit dem Gesetze der auf ihn wirkenden Kraft ist seine Bewegung vollkommen bestimmt (\Go{or-1-s25}{§. 25}). Kennt man daher eine Bewegung, bei welcher der Planet zur Zeit \(T\) den Ort \(L\) und die Geschwindigkeit \(u\) hat, und wobei die ihn treibende Kraft stets nach der Sonne gerichtet und gleich \(kk:rr\) ist, so kann es nicht noch eine zweite Bewegung geben, bei welcher die Umstände zur Zeit \(T\) dieselben wären und die Kraft nach dem nämlichen Gesetze wirkte. Nun wissen wir aus \Go{or-1-s53}{§. 53}, Zus., dass, welches auch zur Zeit \(T\) der Ort \(L\) und die Geschwindigkeit \(u\) sein mögen, sich immer Eine und nicht mehr als eine, diese Bedingungen zur Zeit \(T\) erfüllende und nach den daselbst bemerkten Gesetzen sich richtende, Bewegung in einem Kegelschnitte angeben lässt. Wir wissen ferner, dass die aus dieser Bewegung zu folgernde Kraft nach der Sonne gerichtet und gleich \(kk:rr\) ist. Mithin kann der Planet unter dem Einflusse einer \NFolio{MB4}{99}solchen Kraft keine andere, als die durch die gegebenen Grössen \(T\), \(L\), \(u\) und \(k\) vollkommen bestimmte, Bewegung in einem Kegelschnitte befolgen.

\SecKey{1-s56}§. 56. Einige Planeten werden auf ihren Wegen um die Sonne von kleinen Nebenplaneten, auch Monde oder Trabanten genannt, begleitet. Diese richten sich bei ihren Bewegungen um ihre Hauptplaneten gleichfalls nach den Kepler'schen Gesetzen. Denn jeder von ihnen beschreibt um seinen Planeten eine Ellipse, in deren einem Brennpunkte der letztere steht; die von dem Planeten nach dem Trabanten gezogene Gerade überstreicht der Zeit proportionale Flächen, und in den Fällen, wo mehrere Trabanten um denselben Planeten laufen, verhalten sich die Quadrate der Umlaufszeiten, wie die Würfel der mittleren Entfernungen. Uebrigens sind die Bahnen der Trabanten, gleich denen der Planeten selbst, nur sehr wenig excentrisch, und auch ihre Neigungen gegen die Bahnen ihrer Planeten scheinen, mit Ausnahme des Systems der Uranustrabanten\Fn{Der Neptunsmond ist gleich den Uranustrabanten rückläufig, da seine Neigung gegen die Ekliptik \(145^{\circ}\) (beim Uranus \(98^{\circ}\)) beträgt. A. d. H.}, nicht beträchtlich zu sein. Die Entfernung jedes Trabanten von seinem Planeten ist aber durchweg gegen die Entfernung des letzteren von der Sonne eine sehr geringe Grösse.\Fn{Die mittlere Entfernung des Erdenmondes von der Erde z. B. ist der \(399\)-ste Theil, --- des vierten Jupitermondes vom Jupiter der \(413\)-te, --- des siebenten Saturnmondes vom Saturn der \(395\)-ste --- und des sechsten Uranusmondes vom Uranus der \(1167\)-ste Theil der mittleren Entfernung des jedesmaligen Hauptplaneten von der Sonne.}

\SecKey{1-s57}§. 57. Die Sonne als ruhend angenommen, ist die absolute Bewegung eines Trabanten aus seiner relativen Bewegung um seinen Hauptplaneten und aus der Bewegung des letzteren um die Sonne zusammengesetzt (\Go{or-1-s6}{§. 6}). Es ist daher auch die auf einen Trabanten wirkende Kraft als aus zwei Kräften zusammengesetzt zu betrachten, von denen die \emph{eine} die Bewegung um den Hauptplaneten erzeugt, die \emph{andere} aber der Kraft gleich und parallel ist, welche die Bewegung des Planeten um die Sonne hervorbringt. --- Ist die Sonne nicht in Ruhe, so muss nach demselben Princip auf den Planeten sowohl, als auf seinen Trabanten, eine dritte Kraft wirken, die derjenigen, welche die Bewegung der Sonne erzeugt, gleich und parallel ist.~---

Da nun die Trabanten in den Bewegungen um ihre Planeten die nämlichen Gesetze, wie die Planeten in ihren Bewegungen um die Sonne, befolgen, so wird nach denselben Schlüssen, welche wir \NFolio{MB4}{100}in \Go{or-1-s55}{§. 55} in Bezug auf die Planetenbewegungen machten, die erstere jener zwei Kräfte nach dem Hauptplaneten gerichtet, und sowohl für einen und denselben Trabanten, als auch von einem zum anderen, wenn sich mehrere um denselben Planeten bewegen, dem Quadrate der Entfernung vom Planeten umgekehrt proportional sein. Da ferner, wegen der immer sehr geringen Entfernungen der Trabanten von ihren Planeten gegen die Entfernungen der letzteren von der Sonne, die zwei von einem Trabanten und seinem Planeten nach der Sonne gezogenen Linien, sowohl ihrer Richtung, als ihrer Grösse nach, nur wenig von einander verschieden sind, so wird die letztere jener zwei Kräfte stets nahe nach der Sonne gerichtet sein, und sich nahe umgekehrt wie das Quadrat der Entfernung des Trabanten von der Sonne verhalten, und dieses sowohl für einen und denselben Trabanten, als auch von einem Trabanten zu irgend einem anderen, oder auch zu irgend einem Planeten. In Betracht mehrerer kleiner Abweichungen von den Kepler'schen Gesetzen, die insbesondere beim Laufe des Mondes um die Erde sich zeigen, könnte es auch vielleicht sein, dass sich die auf einen Trabanten wirkende Kraft in zwei Kräfte zerlegen liesse, von denen die eine nach dem Hauptplaneten, die andere nach der Sonne gerichtet wäre, und welche die angegebenen Verhältnisse vollkommen genau befolgten.

\ShortRule
\Head{\HeadMark{1-h440}{Drittes Kapitel. Von der allgemeinen Anziehungskraft}Drittes Kapitel.\NL Von der allgemeinen Anziehungskraft.}
\SecKey{1-s58}§. 58. Wie wir im vorigen Kapitel erkannt haben, werden die Bewegungen der Planeten und ihrer Trabanten um die Sonne durch Kräfte hervorgebracht, die --- wenigstens bei den Planeten --- stets genau nach der Sonne gerichtet sind. Wir können hiernach nicht umhin, die Sonne selbst als die Ursache dieser Bewegungen anzusehen, so dass, wenn die Sonne vernichtet würde, damit auch die Bewegungen der Planeten und ihrer Trabanten um den von der Sonne eingenommenen Punkt aufgehoben würden. Wir legen daher der Sonne eine \Sp{anziehende Kraft} bei, die sich auf alle sie umkreisenden Körper erstreckt, und welche in demselben Verhältniss abnimmt, in welchem das Quadrat der Entfernung des angezogenen Körpers zunimmt.

\NFolio{MB4}{101}Und da nach demselben Gesetze, wie die Planeten nach der Sonne, so auch jeder Trabant nach seinem Planeten hingetrieben wird, so sind wir genöthigt, auch jedem Planeten, der von Trabanten begleitet wird, eine anziehende Kraft zuzuschreiben, welche im Verhältnisse des Quadrats der Entfernung abnimmt; und wir können hieraus der Analogie nach schliessen, dass auch die übrigen Planeten, um welche keine Trabanten laufen, anziehende Kräfte besitzen.

\SecKey{1-s59}§. 59. Die anziehende Kraft der Planeten giebt sich noch durch eine andere Betrachtung zu erkennen, die von der Trabantenbewegung ganz unabhängig ist. --- Man denke sich zwischen die Sonne \(S\) und einen Planeten \(P\) eine unbiegsame Stange von der Länge \(SP\) gebracht, und beide Körper an die Enden der Stange befestigt. Würde nun bloss \(P\) von \(S\) angezogen, wirkten also auf \(P\) nach der Richtung \(PS\) unausgesetzt sich wiederholende Stösse, so würde sich das System der beiden Körper, die nach ihrer Verbindung durch die Stange einen einzigen ausmachen, nicht durch eine äussere Veranlassung, sondern durch eine von dem Theile \(S\) des Systems selbst ausgehende Kraft, nach der Richtung \(PS\) bewegen, was gegen den Grundsatz in \Go{or-1-s15}{§. 15} streitet, dass ein ruhender Körper sich nicht von selbst in Bewegung setzen kann. Mithin muss auf \(S\) eine Kraft wirken, welche der Kraft auf \(P\) das Gleichgewicht hält und daher die Richtung \(SP\) hat, d. h. \(S\) wird hinwiederum von \(P\) angezogen.

Auf gleiche Art wird geschlossen, dass, weil jeder Trabant von seinem Hauptplaneten und von der Sonne angezogen wird, auch umgekehrt jeder Trabant seinen Planeten und die Sonne anzieht.

Ueberhaupt also kann bei zwei Körpern nie eine bloss einseitige Anziehung --- und eben so wenig eine bloss einseitige Abstossung --- stattfinden, sondern sie ist immer gegenseitig. Die beiden Kräfte aber, mit denen die Körper auf einander wirken, müssen, wenn die gegenseitige Entfernung der Körper unveränderlich gemacht wird, sich das Gleichgewicht halten.

\SecKey{1-s60}§. 60. Im Bisherigen haben wir die Kräfte bloss nach den von ihnen erzeugten Geschwindigkeiten geschätzt. Nach dem Grundsatze in \Go{or-1-s17}{§. 17} sind wir hierzu ohne Weiteres nur dann berechtigt, wenn die in Betracht kommenden Kräfte an einem und demselben Körper angebracht sind; nicht aber mehr bei Vergleichung von Kräften, welche auf verschiedene Körper wirken, indem sonst, was doch nicht der Fall ist, je zwei Körper durch Kräfte, die nach der in \Go{or-1-s16}{§. 16} aus der Statik entlehnten Definition einander gleich sind, in gleiche Geschwindigkeit versetzt werden müssten. Indessen wird \NFolio{MB4}{102}man dadurch, dass man auch bei verschiedenen Körpern die Kräfte einfach den Geschwindigkeiten proportional setzt, nicht zu Fehlschlüssen verleitet werden, dafern man nur dessen immer eingedenk bleibt, dass unter dem Verhältnisse der Kräfte das Verhältniss der von ihnen erzeugten Geschwindigkeiten, nicht aber ihr statisches Verhältniss, gemeint ist.

Wenn es daher z. B. hiess, dass zwei gleich weit von der Sonne entfernte Planeten mit gleichen Kräften nach der Sonne getrieben werden, so sollte dieses eigentlich bloss ausdrücken, dass die beiden Planeten mit gleichen Geschwindigkeiten nach der Sonne zu fallen anfangen, ohne dass man damit behaupten wollte, dass die Kräfte, welche diese einander gleichen Geschwindigkeiten hervorbringen, auch statisch einander gleich, d. i. solche seien, die sich das Gleichgewicht halten können.

Anders verhält es sich bei der in \Go{or-1-s59}{§. 60}\Sic{10} angestellten Betrachtung, nach der wir schon im Voraus wissen, dass die auf die Sonne und einen Planeten wirkenden Kräfte statisch einander gleich sind. Untersuchen wir dabei zuerst, was aus dem, obschon vor der Hand noch unbekannten, Verhältnisse zwischen den Geschwindigkeiten, welche diese zwei Kräfte der Sonne und dem Planeten mittheilen, auf die Beschaffenheit der beiden Körper selbst geschlossen werden kann.

\SecKey{1-s61}§. 61. Um kurz auszudrücken, dass zwei Körper durch zwei statisch einander gleiche Kräfte in gleiche Geschwindigkeiten versetzt werden, sagt man, dass die beiden Körper gleiche \Sp{Masse} haben. Von einem Körper, welcher aus zwei, drei etc. an Masse einander gleichen Körpern zusammengesetzt ist, sagt man, dass seine Masse das Doppelte, Dreifache etc. der Masse jedes der einzelnen Körper ist; und somit ist klar, wie das Verhältniss der Massen zweier Körper immer durch Zahlen ausgedrückt werden kann.

Man denke sich jetzt ein System von \(m\) vollkommen frei beweglichen und hinsichtlich ihrer Massen einander gleichen Körpern. Jeder dieser Körper erhalte gleichzeitig einen Stoss, und alle diese Stosskräfte seien einander statisch gleich und ihre Richtungen einander parallel, so werden sich die \(m\) Körper in Parallellinien mit gleichen Geschwindigkeiten zu bewegen anfangen und folglich ihre gegenseitige Lage nicht ändern. Dasselbe wird daher noch geschehen, wenn die \(m\) Körper gleich vom Anfange an ihre Lage gegen einander nicht ändern können und mithin einen einzigen festen bilden, der nun, ohne sich zu drehen, nach derselben Richtung und mit derselben Geschwindigkeit, wie jeder einzelne, fortgehen wird. Alsdann aber \NFolio{MB4}{103}lässt sich nach einem bekannten Satze der Statik statt der \(m\) Kräfte eine einzige setzen, deren Richtung, parallel den Richtungen der \(m\) einzelnen, den Schwerpunkt der verbundenen \(m\) Körper trifft, und welche das \(m\)-fache (\Go{or-1-s16}{§. 16}) jeder der \(m\) einzelnen Kräfte ist.

Wird demnach das Verhältniss der Kräfte in statischem Sinne oder nach den von ihnen einem und demselben Körper ertheilten Geschwindigkeiten geschätzt, so wird, um zwei Körper, deren Massen gleich \(1\) und gleich \(m\) sind, in gleiche Geschwindigkeit zu versetzen, beim letzteren Körper eine \(m\)-mal grössere Kraft, als beim ersteren, erfordert, d. h. bei gleichen Geschwindigkeiten zweier an Masse verschiedener Körper verhalten sich die dazu nöthigen Kräfte wie die Massen. Sind aber auch die Geschwindigkeiten verschieden, so verhalten sich die Kräfte wie die Producte aus den Massen in die Geschwindigkeiten, weil, um derselben Masse eine \(n\)-mal grössere Geschwindigkeit beizubringen, eine \(n\)-mal grössere Kraft erfordert wird.

Das jetzt von Stosskräften Gesagte muss nach \Go{or-1-s20}{§§. 20} und \Go{or-1-s21}{21} auch auf Kräfte anwendbar sein, die, wie es in der Natur geschieht, stetig wirken. In dieser Hinsicht ist noch zu bemerken, dass man den bisher dafür gebrauchten Ausdruck \Sp{beschleunigende Kraft} für den Fall beibehält, wenn man eine stetige Kraft bloss nach der von ihr bewirkten Geschwindigkeit beurtheilt, und dass eine stetige Kraft, wenn man sie zugleich nach der von ihr bewegten Masse schätzt, eine \Sp{bewegende Kraft} genannt wird. Das Verhältniss der bewegenden Kräfte ist daher aus dem Verhältnisse der Geschwindigkeiten, d. i. der beschleunigenden Kräfte, und aus dem der Massen zusammengesetzt. Nimmt man also, wie in \Go{or-1-s20}{§. 20}, diejenige beschleunigende Kraft zur Einheit, welche in der Zeiteinheit eine Geschwindigkeit \(=1\) erzeugt, und setzt man diejenige bewegende Kraft \(=1\), welche einer Masse \(=1\) während einer Zeit \(=1\) eine Geschwindigkeit \(=1\) beibringt, so ist bei einer vorgegebenen Bewegung \emph{die bewegende Kraft dem Producte aus der beschleunigenden Kraft in die bewegte Masse gleich.}

Uebrigens soll in der Folge, wenn von einer stetigen Kraft ohne weiteren Zusatz die Rede ist, wie bisher, immer die beschleunigende, nicht die bewegende Kraft, gemeint sein.

Nach diesen Erörterungen ist es nun leicht, die am Ende des \Go{or-1-s60}{§. 61}\Sic{11} aufgeworfene, die gegenseitige Anziehung der Sonne \(S\) und eines Planeten \(P\) betreffende, Frage zu beantworten. Da nämlich \(S\) und \(P\) von zwei Kräften, welche sich das Gleichgewicht halten, also von zwei einander gleichen bewegenden Kräften, gegen einander getrieben werden, so ist das Product aus der beschleunigenden Kraft, welche auf \(S\) wirkt, in die Masse von \(S\) gleich dem Producte aus \NFolio{MB4}{104}der den Körper \(P\) beschleunigenden Kraft in die Masse von \(P\), und es verhalten sich daher in diesem Falle die beschleunigenden Kräfte umgekehrt wie die Massen, auf welche sie wirken; oder, wie man auch sagen kann: \emph{die Kraft, mit welcher jeder der beiden Körper \(S\) und \(P\) den anderen anzieht, ist direct der Masse des anziehenden Körpers proportional.}

\Sp{Folgerung}. Wird ein Körper \(P\) von einem anderen \(S\) nach dem umgekehrten Verhältnisse des Quadrats der gegenseitigen Entfernung, oder nach irgend einem anderen von der Entfernung abhängenden Verhältnisse, angezogen, so wird nach demselben Verhältnisse auch \(S\) von \(P\) angezogen.

\SecKey{1-s62}§. 62. Sammeln wir jetzt die in den vorhergehenden Paragraphen gemachten Schlüsse, so wird jeder Planet und jeder Trabant von der Sonne, und jeder Trabant von seinem Planeten angezogen, und umgekehrt zieht jeder Planet und jeder Trabant die Sonne, und jeder Trabant seinen Planeten an. Die (beschleunigende) Kraft aber, mit welcher dieses geschieht, und soweit wir dieselbe beurtheilen können, richtet sich nach den zwei Gesetzen, dass sie bei einem und demselben anziehenden Körper sich umgekehrt wie das Quadrat der Entfernung des angezogenen Körpers verhält, und dass sie bei zwei sich gegenseitig anziehenden Körpern der Masse des anziehenden proportional ist. Bei einer so grossen Anzahl von Fällen, in denen sich die Anziehung zu erkennen giebt, ist es nun in sehr hohem Grade wahrscheinlich, dass je zwei Körper unseres Sonnensystems überhaupt, also auch je zwei Planeten, oder ein Planet und ein nicht zu ihm gehörender Trabant, u. s. w. nach denselben zwei Gesetzen auf einander Einfluss üben, einen Einfluss, der sich zwar nicht so augenfällig und nicht durch so einfache Schlüsse, wie in den vorhin betrachteten Fällen, zu erkennen giebt, dennoch aber aus mancherlei zu beobachtenden kleinen Abweichungen der Planetenbewegungen von den Kepler'schen Gesetzen sich wenigstens ahnen lässt. Wir wollen daher, so lange wir nicht auf Erscheinungen stossen, welche deutlich dagegen sprechen, die gegenseitige Anziehung der Himmelskörper als allgemein herrschend betrachten.

Uebrigens ist es nicht schwer, die eben gedachten zwei Gesetze der Anziehung zu Einem zu verbinden. Da nämlich die beschleunigende Kraft, mit welcher die Sonne einen in der Enfernung\Sic{12} \(r\) befindlichen Planeten oder Trabanten anzieht, gleich \(kk:rr\) ist (\Go{or-1-s55}{§. 55} und \Go{or-1-s57}{§. 57}), so ist hinwiederum, wenn wir, die Masse der Sonne zur Einheit nehmend, die Masse des letzteren Körpers gleich \(m\) setzen, die Kraft, mit welcher von diesem Körper die Sonne, also auch jeder \NFolio{MB4}{105}andere in der Entfernung \(r\) von ihm befindliche Körper des Systems angezogen wird,
\[=\frac{kkm}{rr},\]
d. h. \emph{die anziehende Kraft eines Himmelskörpers verhält sich direct wie seine Masse und umgekehrt wie das Quadrat der Entfernung des angezogenen Körpers.}

\SecKey{1-s63}§. 63. Die Kraft, mit welcher ein Himmelskörper den anderen anzieht, wirkt aber nicht bloss im Ganzen, sondern erstreckt sich auf alle einzelnen Theile der Körper, wie sich durch folgende Schlüsse erhärten lässt.

Bedeuten \(A\) und \(B\) zwei Planeten, welche sich in gleichen Entfernungen von der Sonne \(S\) befinden. Man denke sich \(A\) aus \(a\) Theilchen zusammengesetzt, die sämmtlich an Masse einander gleich sind. Eben so bestehe \(B\) aus \(b\) Theilchen, die unter sich und mit den vorigen einerlei Masse haben. Die Massen von \(A\) und \(B\) selbst verhalten sich daher wie die Zahlen \(a\) und \(b\).

Werden nun alle diese \(a\) und \(b\) Theilchen, die, wegen der Kleinheit der Dimensionen von \(A\) und \(B\) gegen die sich gleichen Entfernungen \(SA\) und \(SB\), als sämmtlich gleich weit von \(S\) entfernt angesehen werden können, mit statisch einander gleichen Kräften nach \(S\) getrieben, so sind --- übereinstimmend mit \Go{or-1-s55}{§. 55} --- die Geschwindigkeiten, mit denen \(A\) und \(B\) nach \(S\) sich zu bewegen anfangen, einander gleich (vergl. \Go{or-1-s61}{§. 61}).

Wollte man dagegen setzen, dass unmittelbar nur eines der \(a\) Theilchen von \(A\), es heisse \(\alpha\), und nur eines der \(b\) Theilchen von \(B\), es heisse \(\beta\), von \(S\) angezogen würde, und dass die übrigen Theile in Folge ihres Zusammenhanges mit \(\alpha\) und \(\beta\) nach \(S\) getrieben würden, so müssten, wegen der gleichen Geschwindigkeiten von \(A\) und \(B\), die auf \(\alpha\) und \(\beta\) wirkenden Kräfte, statisch geschätzt, in dem Verhältnisse der Massen von \(A\) und \(B\) oder der Zahlen \(a\) und \(b\) stehen. Es liesse sich aber dann nicht einsehen, warum die übrigen Theile von \(A\) und \(B\) einen Einfluss auf die Kräfte haben sollten, durch welche \(\alpha\) und \(\beta\) in Bewegung gesetzt werden. Auf ähnliche Unbegreiflichkeiten stösst man, wenn man die anziehende Kraft von \(S\) auf einige der \(a\) und \(b\) Theilchen stärker, auf andere schwächer wirkend setzt. Wir sehen uns daher zu der Hypothese gedrungen, dass je zwei auch noch so kleine Theile von \(A\) und \(B\), dafern sie nur gleiche Masse haben, von \(S\) mit statisch gleicher Kraft angezogen werden.

\NFolio{MB4}{106}Zieht aber \(S\) jedes Theilchen von \(A\), wie \(\alpha\), an, so wird auch hinwiederum \(S\) von \(\alpha\) mit einer so vielmal schwächeren beschleunigenden Kraft, als \(\alpha\) weniger Masse denn \(S\) hat, angezogen. Mit derselben beschleunigenden Kraft wird aber von \(\alpha\) auch jeder andere Körper \(T\) angezogen, der mit \(S\) gleiche Entfernung von \(\alpha\) hat, woraus wir nach derselben Weise wie vorhin schliessen, dass mit der nämlichen Kraft auch jedes Theilchen des \(S\) und des \(T\) von \(\alpha\) angezogen wird. Von je zwei Körpern \(A\) und \(S\) wirkt demnach jedes Theilchen des einen auf jedes Theilchen des anderen mit einer anziehenden beschleunigenden Kraft, welche der Masse des anziehenden Theilchens proportional ist.

Die sphärische Gestalt der Himmelskörper, so wie Erscheinungen auf unserer Erde, von denen im folgenden Kapitel die Rede sein wird, führen uns endlich zu dem Schlusse, dass nicht bloss je zwei Theilchen, die zwei verschiedenen Himmelskörpern angehören, sondern auch je zwei Theilchen eines und desselben Körpers sich anziehen. Denn war der Körper, wie es wenigstens von unserer Erde höchst wahrscheinlich ist, anfangs in einem flüssigen Zustande, und bildeten seine Theile irgend eine von der Kugel abweichende Form, oder waren sie gar im Raume zerstreut, so konnte es nur durch ihre gegenseitige Anziehung geschehen, dass sie so nahe als möglich auf einander zugingen und sich so lange bewegten und vertheilten, bis ein von allen Seiten gleichförmiger Körper, also eine Kugel, entstand.

\SecKey{1-s64}§. 64. Nach diesem Allen sind wir veranlasst anzunehmen, \emph{\Sp{dass je zwei Theilchen der Materie überhaupt sich gegenseitig anziehen, und dieses nach dem Gesetze, dass die anziehende Kraft eines Theilchens direct der Masse desselben und umgekehrt dem Quadrate seiner Entfernung vom angezogenen Theilchen proportional ist.}}

Allerdings können beim Rückblick auf das Vorhergehende an der völlig allgemeinen Gültigkeit dieses Satzes noch Zweifel übrig bleiben, da wir mehrere der obigen Schlüsse nur der Analogie nach machten, da wir nur die augenfälligsten Gesetze der Bewegung in unserem Sonnensysteme, nicht auch die kleinen Abweichungen von denselben, berücksichtigten, und noch manche Erscheinungen, die gleichfalls zur Prüfung jenes Satzes hätten dienen können, ganz unbeachtet liessen. Wenn aber schon die grosse Einfachheit des Satzes es höchst wahrscheinlich macht, dass er ein wahres Naturgesetz aufstellt, so werden noch mehr die bald folgenden Untersuchungen jene Zweifel zu beseitigen dienen. Wir werden nämlich, den umgekehrten Weg einschlagend, das Gesetz der allgemeinen Anziehung als Naturgesetz \NFolio{MB4}{107}zum Grunde legen und die Erscheinungen, wie sie ihm zufolge statt finden müssen, bestimmen und bis in ihre kleineren Details zu erforschen suchen. Die Uebereinstimmung der so erhaltenen Resultate mit den Erscheinungen wird uns dann immer mehr überzeugen, dass durch das Gesetz in der Allgemeinheit und Bestimmtheit, wie es vorhin ausgesprochen wurde, und wie es von NEWTON (geb. 1642, gest. 1727), dem Entdecker desselben, in seinem unsterblichen Werke »\emph{\Sp{Principia philosophiae naturalis}}« (Londini 1687) veröffentlicht worden, alle am Himmel zu beobachtende Bewegungen auf das Befriedigendste erklärt werden können.

\ShortRule
\Head{\HeadMark{1-h467}{Viertes Kapitel. Nächste Folgen aus dem Gesetze der allgemeinen Anziehung}Viertes Kapitel.\NL Nächste Folgen aus dem Gesetze der allgemeinen Anziehung.}
\SecKey{1-s65}§. 65. Bei der Bewegung eines Planeten um die Sonne ist nach dem Gesetze der allgemeinen Anziehung nicht bloss die anziehende Kraft, welche die Sonne auf den Planeten äussert, sondern auch die des Planeten auf die Sonne thätig. Um die vereinte Wirkung dieser Kräfte in Rechnung zu nehmen, seien \(M\) und \(m\) irgend zwei sich anziehende Massen, \(r\) ihre gegenseitige Entfernung und \(K\) die Kraft, mit welcher eine Masse \(=1\) einen von ihr in einer Entfernung \(=1\) befindlichen Körper anzieht. Alsdann sind die auf \(m\) und \(M\) wirkenden Kräfte
\[=\frac{KM}{rr}\text{ und }=\frac{Km}{rr}\]
und resp. von \(m\) nach \(M\) und von \(M\) nach \(m\) gerichtet. Bei den dadurch bewirkten Bewegungen von \(M\) und \(m\) ist aber (\Go{or-1-s24}{§. 24}, \emph{a}) die Kraft, welche die Bewegung von \(m\) gegen \(M\) erzeugt, zusammengesetzt aus der auf \(m\) wirkenden Kraft und der auf \(M\) wirkenden, aber nach entgegengesetzter Richtung genommenen Kraft, also zusammengesetzt aus den nach der gemeinschaftlichen Richtung \(mM\) wirkenden Kräften \(KM:rr\) und \(Km:rr\); d. h. die Bewegung von \(m\) gegen \(M\), wie sie statt finden würde, wenn \(M\) in Ruhe wäre, wird von einer nach \(M\) gerichteten Kraft
\[=\frac{K(M+m)}{rr}\] \NFolio{MB4}{108}hervorgebracht. Die Bewegung selbst geschieht in einem Kegelschnitte (\Go{or-1-s55}{§. 55}, \emph{b}); und wenn dieser eine Ellipse ist, \(a\) die halbe grosse Axe derselben und \(n\) die mittlere Bewegung bedeutet, so ist (\Go{or-1-s55}{§. 55}) \(n^{2}a^{3}:rr\) der Ausdruck der Kraft, welche, nach \(M\) gerichtet, die relative Bewegung von \(m\) um \(M\) hervorbringt. Man hat folglich:
\[K(M+m)=n^{2}a^{3},\]
und eben so ist für je zwei andere sich nach dem Newton'schen Gesetz anziehende und um einander bewegende Körper, für welche \(M'\), \(m'\), \(a'\), \(n'\) dieselbe Bedeutung haben, welche \(M\), \(m\), \(a\), \(n\) für das erstere Paar hatten:
\[K(M'+m')=n'^{2}a'^{3};\]
mithin verhält sich
\[n^{2}a^{3}:n'^{2}a'^{3}=M+m:M'+m',\]
oder, wenn \(U\) und \(U'\) die Umlaufszeiten in beiden Systemen bezeichnen:
\[\EqKey{or-eq-468-alpha}a^{3}:a'^{3}=(M+m)U^{2}:(M'+m')U'^{2},\tag{\(\alpha\)}\]
d. h.

\emph{Bei verschiedenen Paaren sich um einander bewegender Körper verhalten sich die Würfel der mittleren Entfernungen wie die Quadrate der Umlaufszeiten, multiplicirt mit den Summen der Massen.}

Wenden wir diesen aus dem Gesetze der allgemeinen Anziehung fliessenden Satz zunächst auf die um die Sonne \(M\) laufenden Planeten \(m\), \(m'\), \(\ldots\) an, so ist der Würfel der mittleren Entfernung eines Planeten von der Sonne nicht bloss dem Quadrate der Umlaufszeit, wie es das Kepler'sche Gesetz will, sondern auch noch der Summe der Massen der Sonne und des Planeten proportional. Sollen daher die beiden Gesetze einander nicht widersprechen, so müssen wir entweder annehmen, dass die Summen \(M+m\), \(M+m'\), \(\ldots\) einander gleich, also auch die Massen \(m\), \(m'\), \(\ldots\) der einzelnen Planeten einander gleich sind, oder dass diese Massen gegen die der Sonne überaus klein sind, und daher die Verhältnisse zwischen \(M+m\), \(M+m'\), \(\ldots\) vom Verhältnisse der Gleichheit äusserst wenig abweichen, um einen Unterschied, der bei der Vergleichung der beobachteten Umlaufszeiten und der, überdies nur mit grosser Mühe aus Beobachtungen zu bestimmenden, mittleren Entfernungen ganz unmerkbar bleibt. Schon wegen der sehr grossen Verschiedenheit des körperlichen Inhalts der einzelnen Planeten, und wegen der ausserordentlichen Kleinheit dieser Körper gegen den Sonnenkörper, ist die letztere Hypothese die bei weitem wahrscheinlichere und wird noch auf andere Weise, wie wir sogleich sehen werden, als die richtige bestätigt.

\SecKey{1-s66}\NFolio{MB4}{109}§. 66. Eben so, wie die Planeten gegen die Sonne, sind auch die Trabanten gegen ihre Planeten dem Inhalte, und daher sehr wahrscheinlich auch der Masse nach sehr klein. Diese Einrichtung der Natur giebt uns ein Mittel an die Hand, um für die Körper unseres Sonnensystems, welche Begleiter haben, die Verhältnisse zwischen ihren Massen näherungsweise zu finden. Denn es folgt aus der Proportion \Go{or-eq-468-alpha}{(\(\alpha\))}, wenn wir \(m\) gegen \(M\) und \(m'\) gegen \(M'\) vernachlässigen:
\[M:M'=\frac{a^{3}}{U^{2}}:\frac{a'^{3}}{U'^{2}}.\FnM{or4}\]\par\nobreak \FnT{or4}{Unter der Annahme, dass \(m\) um \(M\) und \(m'\) um \(M'\) sich kreisförmig bewegen, geht diese Proportion schon daraus hervor, dass die Kräfte, mit denen \(m\) und \(m'\) nach \(M\) und \(M'\) hingetrieben werden, zufolge des Newton'schen Gesetzes sich wie \(\frac{M}{a^{2}}\) und \(\frac{M'}{a'^{2}}\), nach der Theorie der Kreisbewegung aber sich wie \(\frac{a}{U^{2}}\) und \(\frac{a'}{U'^{2}}\) (\Go{or-1-s22}{§. 22}) verhalten.}

Wir wollen uns dieses an einigen Beispielen erläutern und dabei, wie in \Go{or-1-s44}{§. 44}, die mittlere Entfernung der Erde von der Sonne zur Längeneinheit und einen Tag mittlerer Zeit zur Zeiteinheit nehmen.

Da die Länge des siderischen Jahres \(365\cdot256\) Tage beträgt, so ist erstens für die Bewegung der Erde um die Sonne:
\[\frac{a^{3}}{U^{2}}=\frac{1}{(365\cdot256)^{2}}=\mu.\]
Die mittleren Werthe der Horizontalparallaxen\Fn{d. h. der Winkel, unter welchen in der mittleren Entfernung der Sonne und des Mondes der Erdhalbmesser erscheint. \NPar Wegen der angewandten numerischen Werthe vergl. das Vorwort; der oben gegebene (\Sp{Encke}'sche) Werth der Sonnenparallaxe ist um \emph{c.} \(0''3\) zu vergrössern. Im Uebrigen möge hier namentlich auf die in den Artt. 127, 159 und 266--70 seiner Mondstheorie (1862--64) enthaltenen numerischen Resultate \Sp{Hansen's} hingewiesen werden, wo u. A. der mittlere Abstand des Mondes zu \(\frac{1}{381\cdot31}\) angegeben wird. A. d. H.} der Sonne und des Mondes unter dem Aequator sind \(8''5776\) und \(57'\,1''\), und daher die mittlere Entfernung des Mondes von der Erde
\[=\frac{8\cdot5776\sin 1''}{\sin 57'\,1''}=\frac{1}{398\cdot811}.\]
Da ferner der siderische Monat \(27\cdot3217\) Tage enthält, so ist für die Bewegung des Mondes um die Erde:
\[\frac{a^{3}}{U^{2}}=\frac{1}{(398\cdot811)^{3}(273\cdot217)^{2}}\Sic{13}=\mu'.\]

\NFolio{MB4}{110}Die mittlere Entfernung Jupiters von der Sonne ist \(=5\cdot20277\), und der Halbmesser der Bahn seines vierten Trabanten, wie er von der Sonne aus erscheint, im Mittel gleich \(8'\,18''\), folglich die mittlere Entfernung dieses Trabanten vom Jupiter
\[=5\cdot20277\sin 8'\,18''.\]
Der siderische Umlauf desselben beträgt \(16\cdot6890\) Tage. Mithin ist für seine Bewegung um den Jupiter:
\[\frac{a^{3}}{U^{2}}=\frac{(5\cdot20277\sin 8'\,18'')^{3}}{(16\cdot6890)^{2}}=\mu''.\]

Es verhalten sich demnach die Massen der Sonne, der Erde und des Jupiter wie \(\mu\), \(\mu'\) und \(\mu''\), oder es ist, die Masse der Sonne gleich \(1\) gesetzt, die Masse der Erde
\[=\frac{\mu'}{\mu}=\left(\frac{365\cdot256}{27\cdot3217}\right)^{2}\frac{1}{(398\cdot811)^{3}}=\frac{1}{354912},\]
die Masse Jupiters
\[=\frac{\mu''}{\mu}=\left(\frac{365\cdot256}{16\cdot689}\right)^{2}(5\cdot20277\sin 8'\,18'')^{3}=\frac{1}{1053},\]
wenigstens sehr nahe. Streng genommen, sind nach der Proportion \Go{or-eq-468-alpha}{(\(\alpha\))} des \Go{or-1-s65}{§. 65}, wenn wir die Massen der Sonne, der Erde, des Mondes, des Jupiter und seines vierten Trabanten resp. mit \(S\), \(T\), \(L\), \(J\) und \(j\) bezeichnen, die Zahlen \(\mu\), \(\mu'\), \(\mu''\) den Summen \(S+T\), \(T+L\), \(J+j\) proportional, folglich:
\[\begin{aligned}\frac{\mu'}{\mu}&=\frac{T+L}{S+T}=\frac{1}{354912},\\\frac{\mu''}{\mu}&=\frac{J+j}{S+T}=\frac{1}{1053}.\end{aligned}\]

Die erste dieser Gleichungen bedarf aber noch einer kleinen Correction wegen der Störung, welche die Sonne in der Bewegung des Mondes um die Erde hervorbringt, und wodurch die gegenseitige Anziehung von Erde und Mond durchschnittlich in dem Verhältnisse \(358\cdot45:357\cdot45\) verringert wird (\Go{or-1-s101}{§. 101}). Die aus dieser Bewegung geschlossene, der gegenseitigen Anziehung proportionale, Massensumme \(T+L\) ist folglich in demselben Verhältnisse zu klein und muss daher im umgekehrten Verhältnisse vergrössert werden. Dies giebt:
\[\frac{T+L}{S+T}=\frac{1}{353922}.\]

Nun ist \(L\) oder die Masse des Mondes, wie sie der Freiherr \Sp{von Lindenau} aus dem von ihr erzeugten Schwanken der Erdaxe bestimmt hat, der \(88\cdot448\)-te Theil der Erdmasse \(T\). Hiermit wird letztere
\NFolio{MB4}{111}\[\frac{T}{S}=\frac{1}{353921}.\frac{88\cdot448}{89\cdot448}=\frac{1}{357922}.\]

Was die Masse Jupiters, gleich \(J:S\), anlangt, so ist wegen der Kleinheit von \(T\) gegen \(S\), so wie auch von \(j\) gegen \(J\), --- man hat \(j=\frac{1}{23442}J\) aus den gegenseitigen Störungen der Trabanten gefunden, auch bringt die Sonne keine merkbaren Störungen in diesem System hervor, --- so ist \(J:S\) von \(J+j:S+T=\frac{1}{1053}\) nicht merkbar verschieden.

\Sp{Zusatz}. Eben so, wie die Massen der Erde und des Jupiter, lassen sich auch die des Saturn und des Uranus aus den Bewegungen ihrer Trabanten ermitteln. Man hat auf diese Weise die Masse
\[\text{des Saturn}=\frac{1}{3500},\quad\text{des Uranus}=\frac{1}{17918}\FnM{or5}\]\par\nobreak \FnT{or5}{\Sp{Bessel} findet für Jupiter und Saturn resp. \(\frac{1}{1048}\) und \(\frac{1}{3502}\), \Sp{Newcomb} dagegen für Uranus \(\frac{1}{22600}\), für Neptun \(\frac{1}{19380}\). Mittelst der neuentdeckten Marsmonde ist die Masse dieses Planeten als ein Dreimilliontel der Sonnenmasse, seine Dichtigkeit als etwa drei Viertel der Erddichte bestimmt worden. Auch haben die Untersuchungen von \Sp{Hansen} und \Sp{Leverrier} die Massen von Venus und Erde resp. zu \(\frac{1}{410000}\) und \(\frac{1}{320000}\) ergeben, während das Verhältniss der Massen von Mond und Erde von \(\frac{1}{80}\) nicht wesentlich abweichen kann. A. d. H.}

\noindent erhalten. Die Massen der übrigen Planeten, welche von keinen Trabanten begleitet werden, hat man aus den kleinen Störungen, welche ihre anziehende Kraft in der Bewegung der ihnen am nächsten kommenden Planeten erzeugt, zu bestimmen gesucht. So haben sich aus den Störungen der Erde durch Venus und Mars die Massen
\[\text{der Venus}=\frac{1}{401847},\quad\text{des Mars}=\frac{1}{2680337}\]
ergeben. Dagegen ist die in dem Verzeichnisse der Planetenmassen bisher vorkommende Merkursmasse \(=\frac{1}{2025810}\) nur eine hypothetische, und nicht wie die übrigen aus Beobachtungen hergeleitet.

\SecKey{1-s67}§. 67. Ein Körper heisst \Sp{gleichförmig dicht}, wenn je zwei ihrem räumlichen Inhalte nach gleiche Theile desselben auch gleiche Masse haben. Von zwei Körpern \(A\) und \(B\), deren jeder gleichförmig dicht ist, nennt man die Dichtigkeit des \(A\) das \(m\)-fache der Dichtigkeit von \(B\), wenn von zwei ihrem Inhalte nach gleichen Theilen von \(A\) und \(B\) die Masse des Theils von \(A\) dem \(m\)-fachen \NFolio{MB4}{112}der Masse des Theils von \(B\) gleich ist. Setzt man daher von einem Körper, bei welchem jeder Theil, dessen Inhalt \(=1\), eine Masse \(=1\) hat, auch die Dichtigkeit \(=1\), so ist von einem gleichförmig dichten Körper, wenn seine Masse \(=m\) und sein Inhalt \(=1\) ist, seine Dichtigkeit \(=m\); ist aber der Inhalt \(=v\), so ist die Dichtigkeit gleich der Masse eines Theils des Körpers, dessen Inhalt \(=1\) ist, also gleich \(m:v\); d. h. \emph{die Dichtigkeit wird gefunden, wenn man die Masse durch den Inhalt dividirt; und umgekehrt ist die Masse dem Product aus der Dichtigkeit in den Inhalt gleich.}

Ist ein Körper nicht gleichförmig dicht, so nennt man den Quotienten, welcher durch Division der Masse des Körpers mit seinem Inhalte gefunden wird, seine \Sp{mittlere Dichtigkeit}, die daher auch einerlei ist mit der Dichtigkeit eines gleichförmig dichten Körpers, welcher, der Masse und dem Inhalte nach, dem ersteren Körper gleich ist.

\SecKey{1-s68}§. 68. Kugeln verhalten sich ihrem Inhalte nach wie die Würfel ihrer Halbmesser. Die mittleren Dichtigkeiten der Himmelskörper verhalten sich daher wie die Massen, dividirt durch die Würfel der Halbmesser dieser Körper. So verhält sich z. B. die Dichtigkeit der Sonne zur Dichtigkeit der Erde wie
\[\frac{357922}{(\sin 16'\,1'')^{3}}:\frac{1}{(\sin 8''5682)^{3}}.\]

Denn der scheinbare Halbmesser der Sonne in der mittleren Entfernung derselben von der Erde ist \(16'\,1''\), und von der Sonne aus erscheint in der nämlichen Entfernung der Halbmesser einer Kugel, welche mit der in dem Verhältnisse von \(301:302=p:1\) abgeplatteten Erde gleichen Inhalt hat, unter dem Winkel von
\[\sqrt[3]{p}.8''5776=\frac{8''5776}{1\cdot0011}=8''5682\text{\FnM{or6}}.\]\par\nobreak \FnT{or6}{Ein Ellipsoid, dessen drei Hauptaxen gleich \(2a\), \(2b\), \(2c\) sind, hat den Inhalt einer Kugel, deren Halbmesser \(=\sqrt[3]{abc}\) ist. Die Erde ist ein Ellipsoid, bei welchem die zwei grössten Hauptaxen, sie seien \(2a\) und \(2b\), einander gleich sind. Mithin ist die Erde einer Kugel gleich, deren Halbmesser gleich \(\sqrt[3]{a^{2}c}=a\sqrt[3]{p}\), wenn \(c:a=p\) gesetzt wird. --- Man bemerke nur noch, dass \(8''5776\) der Winkel ist, unter welchem \(a\) oder der Halbmesser des Erdäquators von der Sonne erscheint (\text{\Go{or-1-s66}{§. 66}}).}

Die mittlere Dichtigkeit der Erde \(=1\) gesetzt, ist demnach die mittlere Dichtigkeit der Sonne
\NFolio{MB4}{113}\[=357922\left(\frac{8\cdot5682\sin 1''}{\sin 16'\,1''}\right)^{3}=0\cdot2537,\]
also beiläufig ein Viertel von der Dichtigkeit der Erde.\Fn{Dieselbe beträgt im \Sp{Mittel} bekanntlich das \(5\cdot6\)-fache von der Dichte des Wassers, während die durchschnittliche Dichtigkeit der \Sp{obersten} (festen) Erdschichten kaum die Hälfte jenes Betrags erreicht (vgl. \Sp{Reich} im ersten Bande der \emph{Abhandlungen der K. Sächs. Gesellschaft der Wissenschaften}, Leipzig 1852, oder \Sp{Helmert}, \emph{Geodäsie} Bd. II, S. 277). A. d. H.}

Eben so hat man aus den Massen und Halbmessern der übrigen Planeten ihre Dichtigkeiten berechnet und die
\[\begin{aligned}\text{des Mondes}&=0\cdot619,&\quad\text{des Jupiter}&=0\cdot238,\\\text{der Venus}&=0\cdot923,&\quad\text{des Saturn}&=0\cdot138,\\\text{des Mars}&=0\cdot948,&\quad\text{des Uranus}&=0\cdot242\end{aligned}\]
gefunden, also sämmtlich kleiner, als die Dichtigkeit der Erde, die hierbei, wie vorhin, \(=1\) angenommen wird. Insbesondere ist die geringe Dichtigkeit der drei von der Sonne entferntesten und zugleich grössten Planeten auffallend\Fn{Auch die Dichtigkeit des Neptun scheint von \(0\cdot2\) wenig verschieden (\Sp{Newcomb}, \emph{Astronomy}). A. d. H.}, während Venus und Mars nicht viel weniger dicht, als die Erde selbst, sind.

Vergleicht man die Dichtigkeiten der Erde, des Jupiter und des Saturn mit einander, so zeigt sich, dass sie nahe in dem umgekehrten Verhältnisse der mittleren Entfernungen dieser Körper von der Sonne stehen. Nach diesem Gesetze, was jedoch nicht auch bei Venus, Mars und Uranus sich bestätigt findet, hat \Sp{Laplace} die Dichtigkeit des Merkur \(=2\cdot94\) geschlossen und hiernach die oben bemerkte Masse dieses Planeten bestimmt. Erst vor wenigen Jahren ist es den Astronomen möglich geworden, diese Massenbestimmung einer Prüfung zu unterwerfen. Es kam nämlich gegen Ende des Jahres 1838 der nach \Sp{Encke} seinen Namen führende Komet dem Merkur so nahe, dass letzterer einen sehr merkbaren Einfluss auf die Bewegung des Kometen äusserte, einen Einfluss, der für uns bei der damals nicht sehr beträchtlichen Entfernung des Kometen von der Erde um so augenfälliger werden musste. Aus den zu jener Zeit in Berlin angestellten Beobachtungen des Kometen hat sich nun ergeben, dass die Laplace'sche Masse und Dichtigkeit mit \(\frac{4}{7}\) multiplicirt werden müssen. „Dieses Resultat kann jedoch nur als eine durch einen rohen Ueberschlag gewonnene erste Näherung angesehen werden“\Fn{\emph{Astronomische Nachrichten}, XVI. Band, Seite 244. [Nach \Sp{Leverrier's} Untersuchungen beträgt die Masse des Merkur \(\frac{1}{5310000}\) und ist auf etwa den fünften Theil ihres Betrags als genau zu schätzen. Damit würde sich die Dichtigkeit auf \emph{c.} \(1\cdot2\) reduciren. A. d. H.]}.

\SecKey{1-s69}\NFolio{MB4}{114}§. 69. Im Bisherigen haben wir die gegenseitige Anziehung der Himmelskörper bloss aus den gegenseitigen Entfernungen ihrer Mittelpunkte und aus ihren Massen bestimmt, also eben so, als ob die Masse eines jeden in seinem Mittelpunkte vereinigt wäre. Da aber die Gesammtanziehung zweier Körper aus den Partialanziehungen ihrer einzelnen Theilchen zusammengesetzt ist (\Go{or-1-s63}{§. 63}), so entsteht die Frage, ob nicht jene Bestimmung der Anziehung zweier Himmelskörper noch einer kleinen Berichtigung bedarf, sobald wir die Anziehungen ihrer einzelnen Theilchen berücksichtigen, und deshalb noch die Gestalt und Grösse eines jeden und die Vertheilung seiner Masse mit in Rechnung nehmen.

Die Himmelskörper weichen von der Kugelgestalt nur sehr wenig, mehrere durchaus unmerklich, ab, und nach dem, was in \Go{or-1-s63}{§. 63} über die muthmaassliche Bildung dieser Kugeln gesagt worden, ist es nicht wohl anders denkbar, als dass bei jeder derselben für sich in gleicher Entfernung vom Mittelpunkte auch gleiche Dichtigkeit statt findet. Stellen wir uns daher eine solche Kugel durch concentrische Kugelflächen in genugsam dünne Schalen zerlegt vor, so wird jede dieser Schalen für sich --- gegen das Ganze unbedeutende Irregularitäten abgerechnet --- gleichförmig dicht sein, wenn auch die Dichtigkeit von einer Schale zur anderen wechselt und, wie es am wahrscheinlichsten ist, von der Oberfläche der Kugel nach ihrem Mittelpunkte zunimmt.

Um daher die gegenseitige Anziehung zweier Himmelskugeln genau zu bestimmen, wollen wir zuerst die Anziehung einer gleichförmig dichten Kugelschale, deren Dicke unendlich klein ist, oder vielmehr geradezu die Anziehung einer gleichförmig dichten materiellen Kugelfläche, auf einen ausser ihr gelegenen materiellen Punkt zu ermitteln suchen. Ohne höheren Calcul anzuwenden, dürfte dieses folgendergestalt am einfachsten geschehen.

1) Sei \(P\) (\Go{or-fig-MB4_115.25}{Fig. 25}) der materielle Punkt und \(C\) der Mittelpunkt der materiellen Kugelfläche. Die Gerade \(PC\) treffe die Fläche in \(A\) und \(B\), und eine durch \(PC\) gelegte Ebene schneide sie in dem grössten Kreise \(ATB\). Sei \(FF'\) ein Element dieses Kreises. Während der Halbkreis \(AFB\), wenn er um \(AB\) gedreht wird, die Kugelfläche erzeugt, beschreiben die Punkte \(F\) und \(F'\) zwei Parallelkreise und das Element \(FF'\) eine von diesen Kreisen begrenzte Zone. Man theile diese Zone durch Linien, die, wie \(FF'\), auf den zwei Kreisen perpendikular sind, in einander gleiche Elemente. Jedes derselben \NFolio{MB4}{115}ist hiernach ein Rechteck, dessen Höhe gleich \(FF'\) und dessen Breite gleich dem \(2n\)-ten Theile des von \(F\) oder \(F'\) beschriebenen Kreises ist, wenn \(2n\) die unendliche Anzahl der Elemente bezeichnet. Fällt man daher von \(F\) auf \(AB\) das Perpendikel \(FE\) und setzt die Dichtigkeit der Kugelfläche \(=e\), so ist
\[\frac{\pi.EF}{n}.FF'=i\]
der Inhalt und \(ei\) die Masse jedes Elements (\Go{or-1-s67}{§. 67}).

\Figs{\OneFig{MB4_115.25}{25}}
2) Da der Punkt \(P\) von jedem dieser Elemente gleich weit, nämlich um eine Linie gleich \(PF\) absteht, so wird er von jedem Elemente mit einer Kraft
\[v=\frac{Kei}{PF^{2}}\]
angezogen, deren Richtung mit \(PC\) einen Winkel \(=CPF\) macht. Man zerlege jede dieser \(2n\) Kräfte in zwei, von denen die eine die Richtung \(PC\) hat, die andere auf \(PC\) normal ist. Jede der ersteren ist gleich \(v.PE:PF\), und daher ihre gleichfalls nach \(PC\) gerichtete Resultante
\[\begin{aligned}V&=2nv.\frac{PE}{PF}=\frac{2nKei.PE}{PF^{3}}\\&=\frac{2\pi Ke.PE.EF.FF'}{PF^{3}}.\end{aligned}\]

Jede der letzteren Kräfte ist gleich \(v.EF:PF\), und ihre Richtungen sind parallel mit den \(2n\) Radien, durch welche der von \(F\) beschriebene Kreis in \(2n\) gleiche Theile getheilt wird. Diese Kräfte heben sich daher paarweise auf, nämlich je zwei, deren Richtungen parallel mit zwei einander entgegengesetzten Radien sind. Mithin reducirt sich die Anziehung der ganzen Zone auf die nach \(PC\) gerichtete Kraft \(V\) allein.

3) Man fälle von \(C\) auf \(PF\) das Perpendikel \(CD\), so ist
\NFolio{MB4}{116}\[\frac{PE}{PF}=\frac{PD}{PC}\text{ und }\frac{EF}{PF}=\frac{CD}{PC},\]
wodurch
\[V=2\pi Ke.\frac{PD.CD.FF'}{PC^{2}.PF}\]
wird.

Man trage ferner \(PF\) auf \(PF'\) von \(P\) bis \(G\) ab, so sind \(DFG\) und \(FGF'\) unendlich nahe rechte Winkel, so wie auch \(CFF'\) ein rechter. Mithin sind die Dreiecke \(FGF'\) und \(FDC\) gleichwinklig, und es verhält sich
\[FF':GF'=CF:CD,\]
folglich ist
\[CD.FF'=r.GF',\]
wenn man den Halbmesser des Kreises \(ATB\) gleich \(r\) setzt. Dies giebt:
\[V=2N.\frac{PD.GF'}{PF},\quad\text{wo }N=\frac{\pi Ker}{PC^{2}}.\]

4) Man verlängere die Linien \(PF\) und \(PF'\), bis sie den Kreis \(ATB\) zum zweiten Male, in \(f\) und \(f'\), schneiden, und trage \(Pf\) auf \(Pf'\) von \(P\) bis \(g\) ab, so sind die Winkel \(FF'G\) und \(ff'g\) einander gleich, mithin die gleichnamigen Dreiecke gleichwinklig, und es verhält sich
\[PF:Pf=FG:fg=GF':f'g,\]
folglich
\[PF:GF'=PF+Pf:GF'+f'g=2PD:Ff-F'f',\]
weil \(D\) der Mittelpunkt der Sehne \(Ff\), und \(Ff=Gg\) ist. Hierdurch wird
\[V=N(Ff-F'f').\]

5) Auf dieselbe Art wird bewiesen, dass die Anziehung des Punktes \(P\) von der Zone, welche bei Drehung des Halbkreises \(ATB\) von \(ff'\) erzeugt wird, ebenfalls
\[=N(Ff-F'f')\]
ist und die Richtung \(PC\) hat. Auch folgt dieses schon daraus, dass \(N\) eine von den Elementen \(FF'\) und \(ff'\) unabhängige Grösse ist, und die Differenz \(Ff-F'f'\) von ihnen auf gleiche Weise abhängt.

6) Seien \(F'F''\), \(F''F'''\), \(\ldots\) mehrere auf \(FF'\) im Kreise \(ATB\) folgende Elemente, und seien \(f''\), \(f'''\), \(\ldots\) die Punkte, in denen der Kreis von den Geraden \(PF''\), \(PF'''\), \(\ldots\) zum zweiten Male geschnitten wird, so zieht jede der beiden Zonen \([F'F'']\) und \([f'f'']\), d. i. der \NFolio{MB4}{117}Zonen, welche von den Elementen \(F'F''\) und \(f'f''\) erzeugt werden, den Punkt \(P\) mit einer Kraft
\[V'=N(F'f'-F''f'')\]
an; jede der beiden Zonen \([F''F''']\) und \([f''f''']\) mit einer Kraft
\[V''=N(F''f''-F'''f'''),\]
u. s. w. Hieraus folgt weiter die Anziehungskraft jeder der beiden Zonen \([FF'']\) und \([ff'']\)
\[=V+V'=N(Ff-F''f'');\]
die Anziehungskraft jeder der beiden Zonen \([FF''']\) und \([ff''']\)
\[=V+V'+V''=N(Ff-F'''f''');\]
und so fort bei der Zusammensetzung noch mehrerer Elementarzonen, wie nahe auch von den Linien \(PFf\), \(PF'f'\), \(\ldots\) \(PF^{(\mathrm{m})}f^{(\mathrm{m})}\) die erste der Linie \(PAB\) und die letzte der von \(P\) an den Kreis gezogenen Tangente \(PT\) liegt. Geht man bis zu diesen beiden Grenzen selbst fort, so findet sich, weil für die Tangente die Sehne \(F^{(\mathrm{m})}f^{(\mathrm{m})}\) Null wird, die Anziehung jeder der beiden Zonen \([AT]\) und \([BT]\)
\[=N.AB,\]
und da diese zwei Zonen die ganze Kugelfläche ausmachen, so ist die von derselben auf \(P\) ausgeübte Anziehung
\[=2N.AB=4Nr=\frac{4\pi Ker^{2}}{PC^{2}}.\]

Es ist aber \(4\pi r^{2}\) der Inhalt der Kugelfläche, mithin \(4\pi er^{2}\) ihre Masse. Setzen wir diese \(=m\), so wird die erhaltene Anziehung
\[=\frac{Km}{PC^{2}},\]
und wir folgern daraus den merkwürdigen Satz, \emph{dass eine gleichförmig dichte Kugelfläche einen ausser ihr befindlichen Punkt \(P\) eben so anzieht, als wenn ihre Masse \(m\) in ihrem Mittelpunkte \(C\) vereinigt wäre.}

\SecKey{1-s70}§. 70. \Sp{Zusätze}. \emph{a}) Ist \(FF'\) das Element eines Kreises, \(P\) ein Punkt in der Ebene des Kreises, und wird letzterer von den Geraden \(PF\) und \(PF'\) noch in \(f\) und \(f'\) geschnitten, so sind die Dreiecke \(PFF'\) und \(Pf'f\) gleichwinklig, und es verhält sich daher
\[FF':ff'=PF:Pf'\text{ oder }Pf.\]
Dasselbe wird auch gelten, wenn \(P\) ein Punkt im Raume und \(F\), \(F'\) zwei einander unendlich nahe Punkte auf einer Kugelfläche sind, weil diese Fläche von der Ebene \(PFF'\) in einem Kreise geschnitten \NFolio{MB4}{118}wird. Ist daher \(ABC\) (\Go{or-fig-MB4_118.26}{Fig. 26}) ein Elementardreieck auf einer Kugelfläche, \(P\) ein Punkt im Raume, und wird die Fläche von \(PA\), \(PB\), \(PC\) noch in \(a\), \(b\), \(c\) geschnitten, so bilden \(a\), \(b\), \(c\) ein zweites Elementardreieck, von welchem jede Seite zu der entsprechenden Seite des Dreiecks \(ABC\) sich wie die Entfernung des Dreiecks \(abc\) von \(P\) zu der Entfernung des Dreiecks \(ABC\) von \(P\) verhält. Mithin sind die Dreiecke \(ABC\) und \(abc\) einander ähnlich, und ihre Flächen verhalten sich wie
\[AB^{2}:ab^{2}=PA^{2}:Pa^{2},\]
d. i. wie die Quadrate ihrer Entfernungen von \(P\). Der Punkt \(P\) wird folglich, wenn die Kugelfläche gleichförmig dicht ist, von den beiden Dreiecksflächen gleich stark angezogen.

\Figs{\OneFig{MB4_118.26}{26}}
\emph{b}) Man sieht hieraus, wie das vorhin erhaltene Resultat der gleich starken Anziehung von Zonen, wie \([FF']\) und \([ff']\), sich verallgemeinern lässt. Zerlegt man nämlich irgend einen endlichen Theil \(Z\) der Kugelfläche in Elementardreiecke und bestimmt zu jedem derselben, wie \(ABC\), ein zweites \(abc\) auf der Kugelfläche so, dass \(Aa\), \(Bb\), \(Cc\) sich in \(P\) treffen, so werden die Fläche \(Z\) und das Aggregat \(z\) der Dreiecke \(abc\), d. h. je zwei Theile \(Z\) und \(z\) der Kugelfläche, deren Perimeter in einer und derselben, den Punkt \(P\) zur Spitze habenden Kegelfläche liegen, diesen Punkt gleich stark anziehen.

\emph{c}) Der in \emph{a}) vorangestellte Satz ist auch dann richtig, wenn der Punkt \(P\) nicht, wie in der Figur, ausserhalb, sondern innerhalb des Kreises liegt; und eben so wird der daraus gezogene Schluss gleicher Anziehungskraft der Theile \(Z\) und \(z\) einer Kugelfläche auch dann bestehen, wenn \(P\) innerhalb der Kugelfläche ist. Nur unterscheidet sich letzterer Fall von ersterem dadurch, dass die Anziehungskräfte von \(Z\) und \(z\) im ersteren Falle eine und dieselbe Richtung haben und daher einander verdoppeln, im letzteren Falle nach entgegengesetzten Richtungen wirken und sich daher aufheben. Zugleich geht daraus hervor, \emph{dass die Wirkung der ganzen Kugelfläche auf einen irgendwo innerhalb derselben befindlichen Punkt \(P\) Null sein muss}, da sich die ganze Fläche in Theile, die, wie \(Z\) und \(z\), in Bezug auf \(P\) einander gegenüber stehen, zerlegen lässt, und folglich der Punkt nach allen Seiten gleich stark angezogen wird.

\SecKey{1-s71}§. 71. \Sp{Folgerungen}. \emph{a}) Was in \Go{or-1-s69}{§. 69} von einer gleichförmig dichten Kugelfläche bewiesen worden, wird offenbar auch von einer \NFolio{MB4}{119}gleichförmig dichten unendlich dünnen Kugelschale gelten. Und da jede Kugel in unendlich dünne mit ihr concentrische Kugelschalen zerlegt werden kann, so wird auch eine Kugel, wenn sie gleichförmig dicht ist, oder auch, wenn nur je zwei gleich weit vom Mittelpunkte entfernte Theilchen derselben gleiche Dichtigkeit haben, einen ausser ihr befindlichen Punkt eben so anziehen, als wenn ihre Masse in ihrem Mittelpunkte vereinigt wäre. Bezeichnet daher \(M\) die Masse einer solchen Kugel und \(C\) ihren Mittelpunkt, so wird von ihr der materielle Punkt \(P\) mit einer Kraft
\[=\frac{K.M}{PC^{2}}\]
angezogen\Fn{Ist \(P\) ein Punkt innerhalb der Kugel, so zerlege man sie durch eine durch \(P\) beschriebene concentrische Kugelfläche in eine kleinere Kugel und eine Kugelschale. Weil \(P\) auf der Oberfläche der kleineren Kugel und daher ausserhalb dieser Kugel liegt, so wird er von ihr eben so angezogen, als ob ihre Masse in \(C\) vereinigt wäre. Und dieses ist auch die Anziehung der ganzen Kugel, weil die Anziehung jeder der unendlich dünnen concentrischen Schalen, in welche man die ganze Schale zerlegen kann, nach \Go{or-1-s70}{§. 70}, \emph{c}) Null ist.}.

\emph{b}) Heisst \(p\) die Masse des materiellen Punktes \(P\), so ist die bewegende Kraft, mit welcher \(P\) nach der Kugel hingetrieben wird, gleich dem Producte aus \(p\) in die beschleunigende Kraft (\Go{or-1-s61}{§. 61}), also
\[=\frac{K.M.p}{PC^{2}},\]
und nach \(PC\) gerichtet. Sie ist zusammengesetzt aus den bewegenden Kräften, mit denen \(P\) nach den einzelnen Massentheilchen der Kugel getrieben wird. Da aber die Anziehung immer gegenseitig ist, und da bei zwei sich anziehenden Theilchen die bewegenden Kräfte, mit denen sie gegen einander getrieben werden, sich gleich sind (ebendas.), so ist auch die Resultante der bewegenden Kräfte, mit denen die Theilchen der Kugel nach \(P\) hin getrieben werden, gleich \(KMp:PC^{2}\) und nach \(CP\) gerichtet. Zufolge der Anziehung von \(P\) wirkt demnach auf die Kugel eine nach \(CP\) gerichtete beschleunigende Kraft
\[=\frac{K.p}{CP^{2}}.\]

\emph{c}) Wird die Kugel, ausser von \(P\), noch von mehreren anderen Punkten \(P'\), \(P''\), \(\ldots\), deren Massen \(=p'\), \(p''\), \(\ldots\) sind, angezogen, so wirken auf die Kugel gleichzeitig nach \(CP\), \(CP'\), \(CP''\), \(\ldots\) gerichtete Kräfte, welche resp.
\NFolio{MB4}{120}\[=\frac{Kp}{CP^{2}},\quad\frac{Kp'}{CP'^{2}},\quad\frac{Kp''}{CP''^{2}},\ldots\]
sind. Nehmen wir nun an, dass alle diese materiellen Punkte eine zweite Kugel bilden, bei welcher, wie bei der ersten, in gleicher Entfernung vom Mittelpunkte gleiche Dichtigkeit statt findet, und bezeichnen wir die Masse dieser zweiten Kugel, \(=p+p'+p''+\ldots\), mit \(M_1\) und ihren Mittelpunkt mit \(C_1\), so lassen sich, nach dem in \emph{a}) Bemerkten, alle jene Kräfte, deren Richtungen in \(C\) zusammentreffen, zu einer einzigen
\[=\frac{K.M_1}{CC_1^{2}}\]
verbinden, deren Richtung \(CC_1\) ist; d. h. die erste Kugel wird von der zweiten --- und folglich auch die zweite von der ersten --- eben so angezogen, als ob die Massen beider Kugeln in ihren Mittelpunkten vereinigt wären.

\emph{Wenn demnach auf zwei oder auch mehrere Kugeln, deren jede in gleicher Entfernung von ihrem Mittelpunkte gleiche Dichtigkeit hat, keine anderen Kräfte, als ihre gegenseitige Anziehung, wirken, so bewegen sich die Mittelpunkte eben so, als ob sie allein vorhanden und in ihnen die Massen der Kugeln vereinigt wären.}

Man sieht, wie dieses Resultat unmittelbare Anwendung auf die Bewegung der Himmelskörper leidet, und dass wir bei Berechnung der Bahnen ihrer Mittelpunkte, wie bisher, so auch fernerhin die Dimensionen dieser Körper ganz unberücksichtigt lassen können.

Allerdings zeigen einige derselben eine kleine Abweichung von der Kugelgestalt. Der Einfluss dieser Abweichung auf die Bewegung der von ihnen angezogenen Körper ist aber bei ihren grossen Entfernungen von einander so gering, dass er jeder Beobachtung entgehen muss, --- mit Ausnahme der noch wahrnehmbaren Störungen, welche die abgeplattete Gestalt Jupiters in den Bewegungen seiner Trabanten hervorbringt, und mit Ausnahme des kleinen Einflusses der Abplattung der Erde auf die Bewegung des Mondes.

\SecKey{1-s72}§. 72. Die Kraft, mit welcher ein Himmelskörper einen anderen Körper anzieht, ist nach \Go{or-1-s71}{§. 71} umgekehrt proportional dem Quadrate der Entfernung des anderen vom Mittelpunkte des ersteren, und dieses nicht bloss bei grösseren Entfernungen, sondern auch dann noch, wenn beide Körper bis zur Berührung einander nahe sind. Es wird hiernach von besonderem Interesse für uns sein, aus der Kraft, mit welcher die Erde den um sie laufenden Mond anzieht, die Anziehungskraft der Erde auf Körper in der Nähe ihrer Oberfläche zu \NFolio{MB4}{121}berechnen, indem die Wirkungen der letzteren Kraft sich unmittelbar beobachten lassen.

Bedeutet \(a\) die mittlere Entfernung des Mondes von der Erde und \(n\) seine mittlere Bewegung, so ist die Kraft, mit welcher der Mond in der Entfernung \(a\) nach der als ruhend gedachten Erde hingetrieben wird, oder der doppelte Raum (\Go{or-1-s10}{§. 10}), um welchen der Mond in der ersten Zeiteinheit gegen die Erde fällt, gleich \(nna\); es ist der Werth von \(T\) in \Go{or-1-s55}{§. 55} für \(r=a\). Nun ist (\Go{or-1-s66}{§. 66})
\[\begin{aligned} a=\frac{1}{\sin 57'\,1''} &= 60\cdot 296 \text{ Halbmessern des Erdäquators} \\ &= 60\cdot 296\times 19 630638 \text{ Pariser Fuss,} \end{aligned}\]
und wenn wir zur Zeiteinheit die Minute wählen:
\[n=\frac{2\pi}{27\cdot 3217\times 24\times 60}.\]

Hiermit findet sich der Fallraum des Mondes in der ersten Minute:
\[\frac{1}{2}nna=15\cdot 094 \text{ Fuss}.\]

Wegen der gegenseitigen Anziehung von Erde und Mond fällt aber sowohl letzterer gegen die erstere, als erstere gegen den letzteren, und zwar mit Geschwindigkeiten, die sich umgekehrt wie ihre Massen, also wie \(88:1\), verhalten. Der Theil des Fallraumes, welcher auf den Mond allein kommt, oder der Fallraum eines Körpers, der um die mittlere Entfernung des Mondes absteht und eine gegen die Erde ganz zu vernachlässigende Masse hat, ist folglich der \(\frac{88}{89}\)-ste Theil des ganzen. Dieser muss aber noch mit \(\frac{358}{357}\) multiplicirt werden, um ihn von dem störenden Einflusse der Sonne zu befreien, als wodurch die gegenseitige Anziehung von Erde und Mond im Verhältnisse von \(358:357\) geschwächt wird (\Go{or-1-s66}{§. 66}). Wir erhalten somit den verbesserten Fallraum
\[=\frac{88}{89}\times\frac{358}{357}\times 15\cdot 094=14\cdot 966 \text{ Fuss}.\]

Um hieraus einen durchschnittlichen Werth für den Fallraum auf der Oberfläche der Erde abzuleiten, wollen wir für die abgeplattete Erde eine ihr an Inhalt und Masse gleiche Kugel substituiren. Vom Mittelpunkte dieser Erdkugel ist der Mond um
\[1\cdot 0011\times 60\cdot 296=60\cdot 363\]
ihrer Halbmesser entfernt (\Go{or-1-s68}{§. 68}), und es ist folglich auf der Oberfläche dieser Kugel der Fallraum in der ersten Minute
\NFolio{MB4}{122}\[=60\cdot 363^{2}\times 14\cdot 966 \text{ Fuss,}\]
folglich in der ersten Secunde:
\[=\frac{60\cdot 363^{2}}{60^{2}}\times 14\cdot 966=15\cdot 148 \text{ Fuss}.\]

Es beträgt aber (\Go{or-1-s10}{§. 10}), einer sehr grossen Anzahl an den verschiedensten Orten der Erde angestellter Pendelbeobachtungen zufolge (\Go{or-1-s26}{§. 26}), der Fallraum in der ersten Secunde unter den Polen \(15\cdot 132\) Fuss und unter dem Aequator \(15\cdot 054\), oder vielmehr
\[\frac{288}{287}\times 15\cdot 054=15\cdot 106 \text{ Fuss},\]
weil durch die Schwungkraft, welche durch die Axendrehung der Erde erzeugt wird, und deren Wirkung hier ausser Acht bleiben muss, die Schwerkraft unter dem Aequator um ihren \(288\)-sten Theil verringert wird. Die grosse Uebereinstimmung zwischen diesen Zahlen und dem vorhin aus der Bewegung des Mondes gefolgerten Resultate\Fn{Eine noch bessere Uebereinstimmung erhält man, wenn man in obiger Rechnung die \Sp{Laplace}'sche Bestimmung der Mondsmasse, gleich \(\frac{1}{75}\) der Erdmasse [nach \Sp{Hansen} \(\frac{1}{80}\), \Go{or-1-s66}{§. 67}\Sic{14}], anwendet. Denn damit finden sich \(15\cdot 119\) statt der obigen \(15\cdot 148\) Fuss. Den Pendelbeobachtungen zufolge ist aber auf einer der Erde an Inhalt und Masse gleichen, sich nicht drehenden Kugel der Fallraum in der ersten Secunde gleich \(15\cdot 106\) Fuss.} zeigt nun auf das deutlichste, dass die Kraft, welche die Erscheinung des freien Falles der Körper, ihren Druck auf untergelegte Flächen u. s. w. hervorbringt, und welche die Schwerkraft genannt wird, völlig einerlei mit derjenigen ist, mit welcher die Erde auf den Mond und noch entferntere Himmelskörper wirkt. Diese sich über alle Grenzen erstreckende Kraft der Erde, sowie die ähnliche Kraft jedes anderen Himmelskörpers, und die gegenseitige Anziehung der Materie überhaupt, hat man daher auch \Sp{die allgemeine Schwere} genannt.

\Sp{Zusatz}. Aus dem Fallraume auf der Oberfläche der Erde kann man leicht den Fallraum auf einem anderen Himmelskörper mittelst der Verhältnisse zwischen den Massen und den Halbmessern beider Körper herleiten. Denn zufolge des Ausdrucks für die anziehende Kraft ist er direct der Masse und umgekehrt dem Quadrate des Halbmessers proportional. Bezeichnen daher \(M\), \(R\), \(F\) die Masse der Erdkugel, ihren Halbmesser und den Fallraum in der ersten Secunde auf der Oberfläche der Erde, und bedeuten \(M'\), \(R'\), \(F'\) dasselbe für irgend einen anderen Himmelskörper, so hat man
\NFolio{MB4}{123}\[F'=\frac{M'}{M}.\frac{R^{2}}{R'^{2}}.F.\]

So ist z. B. für den Mond nahe
\[\frac{M'}{M}=\frac{1}{88},\quad \frac{R}{R'}=\frac{11}{3},\]
woraus
\[F'=\frac{11}{72}.F=\frac{1}{6\cdot 55}.F\]
folgt.

Für die Sonne ist \(\frac{M'}{M}=357922\), \(\frac{R}{R'}=\frac{1}{112}\), und daher
\[F'=28\cdot 53.F.\]

Auf dem Monde fällt daher ein Körper in der ersten Secunde \(\frac{15\cdot 12}{6\cdot 55}=2\cdot 31\) Fuss, auf der Sonne \(28\cdot 53\times 15\cdot 12=431\cdot 4\) Fuss. --- Ein Körper, der bei uns \(6\frac{1}{2}\) Pfund wiegt, drückt auf dem Monde nicht stärker, als ein Gewicht von \(1\) Pfund bei uns; und ein Gewicht von \(1\) Pfund lastet auf der Sonne eben so stark, als ein Gewicht von \(28\frac{1}{2}\) Pfund bei uns.

\ShortRule
\Head{\HeadMark{1-h522}{Fünftes Kapitel. Allgemeine Gesetze der Bewegung bei einem System sich anziehender Körper}Fünftes Kapitel.\NL Allgemeine Gesetze der Bewegung bei einem System sich anziehender Körper.}
\SecKey{1-s73}§. 73. Es ist schon erinnert worden, dass wegen der gegenseitigen Anziehung aller Körper die Planeten in ihren Bewegungen um die Sonne sich nicht vollkommen genau nach den von Kepler gefundenen Gesetzen bewegen. Dies würde nur dann geschehen können, wenn die Masse jedes Planeten gegen die Masse der Sonne unendlich klein wäre. Denn alsdann würden die Wirkungen der Planeten auf die Sonne und auf einander als verschwindend gegen die Wirkung der Sonne auf die Planeten zu betrachten sein. Abgesehen von einer muthmaasslich stattfindenden gemeinsamen Bewegung des ganzen Systems, würde dann die Sonne in Ruhe verharren und die Planeten würden sich um sie in vollkommenen Ellipsen bewegen. Da \NFolio{MB4}{124}aber die Massen der Planeten, wenn auch sehr klein, doch nicht ganz unmerklich gegen die Masse der Sonne sind, so kann weder die Sonne in Ruhe bleiben, noch kann der Planetenlauf genau elliptisch sein.

So zusammengesetzt aber auch die in aller Schärfe genommenen Bewegungen der Sonne und der Planeten, so wie der die letzteren begleitenden Nebenplaneten, in der That sein mögen, so lassen sich doch mit Hülfe der Mechanik einige allgemeine Gesetze angeben, wonach sich diese Bewegungen stets auf das genaueste richten, Gesetze, die selbst dann befolgt werden würden, wenn die anziehende Kraft nicht dem Quadrate der Entfernung umgekehrt proportional, sondern auf irgend eine andere Weise von der Entfernung abhängig wäre. Die folgenden Paragraphen sollen uns diese Gesetze kennen lehren.

\Head{\HeadMark{1-h525}{I. Das Princip der Erhaltung des Schwerpunktes}I. Das Princip der Erhaltung des Schwerpunktes.}
\SecKey{1-s74}§. 74. Der Begriff und die Haupteigenschaften des Schwerpunktes lassen sich sehr einfach aus der Theorie von der Zusammensetzung gerader Linien ableiten. Da aus derselben Theorie die im ersten Abschnitte vorangestellten Sätze der Dynamik entwickelt worden sind, so halte ich es für angemessen, ehe ich zu dem in der Ueberschrift genannten Princip selbst fortgehe, zu zeigen, wie auf jene Theorie auch die Lehre vom Schwerpunkte gegründet werden kann, wenn ich auch die Hauptsätze dieser Lehre als meinen Lesern schon bekannt annehmen darf.

1) Ist \(S\) der Mittelpunkt zwischen zwei Punkten \(A\) und \(B\), so sind die geraden Linien \(SA\) und \(SB\) einander gleich und entgegengesetzt, und folglich die aus ihnen zusammengesetzte Linie Null. Und umgekehrt: Hat ein Punkt \(S\) gegen zwei andere \(A\) und \(B\) eine solche Lage, dass die Zusammensetzung von \(SA\) und \(SB\) Null giebt, so ist er der Mittelpunkt von \(AB\).

Auf analoge Art kann man einen Punkt \(S\) den \Sp{Mittelpunkt eines Systems} von drei oder mehreren Punkten \(A\), \(B\), \(C\), \(\ldots\) nennen, wenn er gegen diese also liegt, dass die aus den Linien \(SA\), \(SB\), \(SC\), \(\ldots\) zusammengesetzte Linie Null ist, d. h. dass von der gebrochenen Linie, welche durch diese Zusammensetzung sich bildet (\Go{or-1-s2}{§. 2}), der Endpunkt mit dem Anfangspunkte zusammenfällt, und somit ein geschlossenes Vieleck entsteht.

2) \emph{Eben so, wie ein System von nur zwei Punkten, kann auch ein System von mehreren Punkten nicht mehr als Einen Mittelpunkt haben.} Denn sei, wenn es möglich wäre, von den \(n\) Punkten \(A\), \(B\), \(C\), \(\ldots\) nächst \(S\) noch \(S'\) ein Mittelpunkt. Nun ist \(S'A\) aus \(S'S\) und \(SA\) \NFolio{MB4}{125}zusammengesetzt (\Go{or-1-s2}{§. 2}, \emph{a}), oder, wie wir dieses der Kürze und leichteren Uebersicht wegen schreiben wollen:
\[S'A\equiv S'S+SA,\]
wo das statt (\(=\)) gesetzte Zeichen (\(\equiv\)) andeutet, dass die durch (\(+\)) angezeigte Addition oder Zusammensetzung nicht in arithmetischem, sondern in geometrischem Sinne, d. h. auch mit Rücksicht auf die Lage der zusammenzusetzenden Linien (vergl. \Go{or-1-s22}{§. 22}, Anm.), ausgeführt werden soll. Eben so ist
\[S'B\equiv S'S+SB,\quad S'C\equiv S'S+SC,\quad \text{etc.}\]

Addirt man alle diese Formeln, was nach der Natur der geometrischen Zusammensetzung gestattet ist, so kommt:
\[S'A+S'B+\ldots\equiv n.S'S+SA+SB+\ldots.\]

Weil aber \(S\) der Mittelpunkt von \(A\), \(B\), \(\ldots\) sein soll, so ist die aus \(SA\), \(SB\), \(\ldots\) zusammengesetzte Linie Null, oder
\[SA+SB+SC+\ldots\equiv 0.\]

Hiermit reducirt sich die vorige Formel auf
\[\EqKey{or-eq-532-n}S'A+S'B+\ldots\equiv n.S'S,\tag{\(n\)}\]
d. h. die Zusammensetzung der von \(S'\) nach den Punkten des Systems gezogenen Linien giebt das \(n\)-fache der von \(S'\) nach dem Mittelpunkte \(S\) des Systems gezogenen Linie, also nicht Null, wie es doch sein müsste, wenn auch \(S'\) ein Mittelpunkt wäre.

3) Zu den \(n\) Punkten \(A\), \(B\), \(\ldots\), deren Mittelpunkt \(S\) ist, mögen jetzt noch irgend andere \(A'\), \(B'\), \(\ldots\) hinzutreten, und von allen diesen Punkten \(A\), \(B\), \(\ldots\), \(A'\), \(B'\), \(\ldots\) sei \(S'\) der Mittelpunkt, so besteht zuerst in Bezug auf die Punkte \(A\), \(B\), \(\ldots\) allein die Relation \Go{or-eq-532-n}{(\(n\))}, und nächstdem ist
\[S'A+S'B+\ldots+S'A'+S'B'+\ldots\equiv 0,\]
was sich vermöge \Go{or-eq-532-n}{(\(n\))} auf
\[n.S'S+S'A'+S'B'+\ldots\equiv 0\]
reducirt. Denkt man sich in dieser Formel statt \(n.S'S\) das aus \(n\) Gliedern bestehende Aggregat \(S'S+S'S+\ldots\) geschrieben, so wird durch sie ausgedrückt, dass \(S'\) auch der Mittelpunkt von \(A'\), \(B'\), \(\ldots\) und von \(n\) in \(S\) vereinigten Punkten ist; d. h.

\emph{Der Mittelpunkt eines Systems von Punkten bleibt unverändert, wenn man einen Theil der Punkte in dem Mittelpunkte, den diese für sich haben, sich vereinigen lässt.}

4) Besteht das System aus \(p+q\) Punkten, von denen \(p\) in \(P\) \NFolio{MB4}{126}und \(q\) in \(Q\) vereinigt sind, und ist \(S\) der Mittelpunkt des Systems, so muss
\[p.SP+q.SQ\equiv 0\]
sein, d. h. das \(p\)-fache der Linie \(SP\) und das \(q\)-fache der Linie \(SQ\) müssen einander gleich und entgegengesetzt sein. Sind daher die Punkte \(P\), \(Q\) und die Zahlen \(p\), \(q\) gegeben, so wird man \(S\) finden, wenn man die Linie \(PQ\) in \(S\) so theilt, dass
\[PS:SQ=q:p.\]

\SecKey{1-s75}§. 75. Mit Hülfe der zwei letzten Sätze des vorigen Paragraphen ist es immer leicht, von einer beliebigen Anzahl von Punkten den Mittelpunkt zu bestimmen. Soll von drei Punkten \(A\), \(B\), \(C\) (\Go{or-fig-MB4_126.27}{Fig. 27}) der Mittelpunkt gefunden werden, so halbire man zuerst \(AB\) in \(S'\). Der Mittelpunkt \(S''\) von \(A\), \(B\), \(C\) ist alsdann einerlei mit dem von \(C\) und von zwei in \(S'\) vereinigten Punkten; er wird daher gefunden, wenn man \(S'C\) in \(S''\) in dem Verhältnisse von \(1:2\) theilt.

Kommt zu \(A\), \(B\), \(C\) noch ein vierter Punkt \(D\), so ist der Mittelpunkt von allen vieren einerlei mit dem von \(D\) und von drei in \(S''\) zusammenfallenden Punkten und ergiebt sich daher, wenn man \(S''D\) in dem Verhältnisse von \(1:3\) theilt; und so fort bei noch mehreren Punkten.

\Figs{\OneFig{MB4_126.27}{27}}
Die Ordnung übrigens, nach welcher man die Punkte eines Systems, um dessen Mittelpunkt zu finden, nach und nach in Betrachtung zieht, ist willkürlich, weil das System nicht mehr als Einen Mittelpunkt hat.

Der Mittelpunkt eines Systems kann auch sehr einfach durch Anwendung von Coordinaten gefunden werden. Zum Verständnisse dieses Verfahrens müssen aber zuvor einige Sätze aus der Lehre von den Projectionen eingeschaltet werden.

Seien \(A\), \(B\), \(C\), \(\ldots\) mehrere Punkte im Raume. Man projicire sie, sei es durch Parallellinien auf eine Ebene, oder durch Parallelebenen auf eine gerade Linie, und nenne \(A'\), \(B'\), \(C'\), \(\ldots\) die projicirten Punkte. Alsdann erhellet aus den ersten Elementen, dass in dem einen, wie in dem anderen Falle, wenn \(AB\equiv CD\), auch \(A'B'\equiv C'D'\) ist; d. h. \emph{Sind zwei gerade Linien einander gleich und parallel, so sind es auch ihre Projectionen.}

\emph{Ist ferner eine Linie \(GH\) aus mehreren anderen \(AB\), \(CD\), \(EF\) zusammengesetzt, so ist auch die Projection der ersteren aus den Projectionen \NFolio{MB4}{127}der letzteren zusammengesetzt.} Denn denkt man sich jede der Linien \(AB\), \(CD\), \(EF\) parallel mit sich fortgetragen, bis \(A\) mit \(G\), \(C\) mit \(B\), \(E\) mit \(D\) zusammenfällt, so muss zufolge der Voraussetzung auch \(F\) mit \(H\) zusammenfallen. Bei dieser Lage der vier Linien, wo sie ein geschlossenes Viereck bilden, thun dasselbe auch ihre Projectionen, und es ist folglich die Projection von \(GH\) aus den Projectionen der drei übrigen zusammengesetzt. Dieselbe Relation zwischen den Projectionen muss daher auch bei der anfänglichen Lage der Linien stattgefunden haben, weil nach dem vorigen Satze durch die parallele Fortbewegung der Linien die Richtung und Grösse ihrer Projectionen sich nicht geändert hat.

Eine unmittelbare Folge hiervon ist, dass, wenn die Zusammensetzung mehrerer Linien Null giebt, sich auch die Zusammensetzung ihrer Projectionen auf Null reducirt. Ist daher
\[SA+SB+SC+\ldots\equiv 0,\]
so ist auch
\[S'A'+S'B'+S'C'+\ldots\equiv 0,\]
d. h. \emph{die Projection \(S'\) des Mittelpunktes \(S\) mehrerer Punkte \(A\), \(B\), \(C\), \(\ldots\) ist zugleich der Mittelpunkt der Projectionen \(A'\), \(B'\), \(C'\), \(\ldots\) dieser Punkte.}

Man füge nun ein System dreier coordinirter Axen \(X\), \(Y\), \(Z\) hinzu und setze in Bezug auf dasselbe die Coordinaten von \(S\) gleich \(\sigma\), \(\sigma'\), \(\sigma''\); die von \(A\) gleich \(\alpha\), \(\alpha'\), \(\alpha''\); die von \(B\) gleich \(\beta\), \(\beta'\), \(\beta''\); etc. Man betrachte ferner \(S'\), \(A'\), \(B'\), \(\ldots\) als die Projectionen von \(S\), \(A\), \(B\), \(\ldots\) auf \(X\) durch Parallelebenen mit \(YZ\), so ist, wenn \(O\) den Anfangspunkt der Coordinaten oder den gemeinsamen Durchschnitt von \(X\), \(Y\), \(Z\) bezeichnet:
\[OS'=\sigma,\quad OA'=\alpha,\quad OB'=\beta,\quad \text{etc.;}\]
folglich
\[S'A'=\alpha-\sigma,\quad S'B'=\beta-\sigma,\quad \text{etc.}\]
Da letztere Linien alle in derselben Geraden \(X\) liegen, so ist die aus ihnen zusammengesetzte gleich ihrer algebraischen Summe, also
\[=(\alpha+\beta+\ldots)-n\sigma,\]
wo \(n\), wie im Vorigen, der Anzahl der Punkte \(A\), \(B\), \(\ldots\) gleich ist; und weil diese Summe Null sein soll, so wird
\[\sigma=\frac{1}{n}(\alpha+\beta+\ldots).\]

Ganz dieselbe Relation muss aber auch zwischen den Coordinaten in Bezug auf jede der beiden anderen Axen statthaben, also:
\NFolio{MB4}{128}\[\sigma'=\frac{1}{n}(\alpha'+\beta'+\ldots)\text{ und }\sigma''=\frac{1}{n}(\alpha''+\beta''+\ldots),\]
wodurch die Coordinaten des Mittelpunktes gefunden sind.

Besteht das System aus \(a+b+\ldots\) Punkten, von denen \(a\) in \(A\), \(b\) in \(B\), etc. vereinigt sind, so sind nach denselben Formeln die Coordinaten des Mittelpunktes \(S\)
\[\begin{gathered} \sigma=\frac{a\alpha+b\beta+\ldots}{a+b+\ldots},\quad \sigma'=\frac{a\alpha'+b\beta'+\ldots}{a+b+\ldots}, \\ \sigma''=\frac{a\alpha''+b\beta''+\ldots}{a+b+\ldots}. \end{gathered}\]

Man bemerke noch, dass bei diesem System die geometrische Relation zwischen \(S\), \(A\), \(B\), \(\ldots\) durch die Formel
\[a.SA+b.SB+\ldots\equiv 0\]
ausgedrückt wird.

\SecKey{1-s76}§. 76. Lassen wir jetzt die \(n\) Punkte \(A\), \(B\), \(C\), \(\ldots\) sich beliebig zu bewegen anfangen und suchen die Art und Weise zu bestimmen, auf welche von ihren Bewegungen die Bewegung ihres Mittelpunktes \(S\) abhängt. Seien zu dem Ende \(S_0\), \(A_0\), \(B_0\), \(C_0\), \(\ldots\) und \(S_1\), \(A_1\), \(B_1\), \(C_1\), \(\ldots\) die Oerter, welche \(S\), \(A\), \(B\), \(C\), \(\ldots\) in zwei beliebigen Zeitpunkten \(T_0\) und \(T_1\) einnehmen. Nun ist (\Go{or-1-s2}{§. 2}, \emph{a}), wie auch die vier Punkte \(A_0\), \(S_0\), \(S_1\), \(A_1\) liegen mögen:
\[A_0A_1\equiv A_0S_0+S_0S_1+S_1A_1,\]
und eben so
\[\begin{gathered} B_0B_1\equiv B_0S_0+S_0S_1+S_1B_1, \\ C_0C_1\equiv C_0S_0+S_0S_1+S_1C_1, \\ \text{u. s. w.} \end{gathered}\]

Addirt man diese \(n\) Formeln und berücksichtigt dabei, dass, weil \(S\) in jedem Zeitpunkte der Mittelpunkt von \(A\), \(B\), \(C\), \(\ldots\) sein soll,
\[S_1A_1+S_1B_1+S_1C_1+\ldots\equiv 0\text{ und }S_0A_0+S_0B_0+\ldots\equiv 0,\]
also auch
\[A_0S_0+B_0S_0+C_0S_0+\ldots\equiv 0\]
ist, so kommt:
\[\EqKey{or-eq-549-a}A_0A_1+B_0B_1+C_0C_1+\ldots\equiv n.S_0S_1.\tag{\(a\)}\]

Um die Bedeutung dieses Resultats zu verstehen, denke man sich einen Punkt \(P\) hinzu, dessen Bewegung aus denen der Punkte \(A\), \(B\), \(C\), \(\ldots\) zusammengesetzt sei. Nach der in \Go{or-1-s6}{§. 6} von der zusammengesetzten Bewegung gegebenen Definition ist dann für die Zeitpunkte \(T_0\) und \(T_1\):
\NFolio{MB4}{129}\[P_0P_1\equiv A_0A_1+B_0B_1+C_0C_1+\ldots,\]
folglich wegen \Go{or-eq-549-a}{(\(a\))} auch
\[P_0P_1\equiv n.S_0S_1\equiv S_0S_1+S_0S_1+\ldots.\]

Die aus den Bewegungen der \(n\) Punkte \(A\), \(B\), \(C\), \(\ldots\) zusammengesetzte Bewegung und diejenige, welche erhalten wird, wenn man die Bewegung des Mittelpunkts \(S\) der \(n\) Punkte \(n\)-mal mit ihr selbst zusammensetzt, sind daher einander gleich, indem jede von beiden gleich der Bewegung von \(P\) ist; oder kurz: die \(n\)-fache Bewegung von \(S\) ist aus den Bewegungen von \(A\), \(B\), \(C\), \(\ldots\) zusammengesetzt.

Es folgt hieraus weiter, dass in jedem Zeitpunkte die aus den Geschwindigkeiten von \(A\), \(B\), \(C\), \(\ldots\) zusammengesetzte Geschwindigkeit und die \(n\)-fache Geschwindigkeit von \(S\) einerlei Richtung und Grösse haben, nämlich die gleichzeitige Richtung und Grösse der Geschwindigkeit von \(P\) (\Go{or-1-s12}{§. 12}); d. h. die \(n\)-fache Geschwindigkeit von \(S\) ist aus den Geschwindigkeiten von \(A\), \(B\), \(C\), \(\ldots\) zusammengesetzt; und dasselbe gilt wörtlich auch von den beschleunigenden Kräften, durch welche die Bewegungen von \(S\), \(A\), \(B\), \(C\), \(\ldots\) hervorgebracht werden (\Go{or-1-s24}{§. 24}).

Wir wollen uns jetzt \(A\), \(B\), \(C\), \(\ldots\) nicht mehr als einzelne Punkte des Systems, sondern als die Mittelpunkte von Partialsystemen von resp. \(a\), \(b\), \(c\), \(\ldots\) Punkten denken, aus denen das ganze System, dessen Mittelpunkt, wie vorhin, \(S\) heisse, zusammengesetzt sei. Erhalten nun alle diese \(a+b+c+\ldots\) Punkte irgend beliebige Bewegungen, und fangen damit auch \(A\), \(B\), \(C\), \(\ldots\) und \(S\) sich zu bewegen an, so wird die Bewegung des \(S\) von den Bewegungen der \(A\), \(B\), \(C\), \(\ldots\) dergestalt abhängen, dass für je zwei Zeitpunkte \(T_0\) und \(T_1\)
\[\EqKey{or-eq-553-aS}a.A_0A_1+b.B_0B_1+\ldots=(a\Sic{15}+b+\ldots)S_0S_1\tag{\(a^{*}\)}\]
ist.

Es erhellet dieses sogleich daraus, dass man nach \Go{or-1-s74}{§. 74}, 3) für \(S\) denselben Ort und folglich auch dieselbe Bewegung findet, wenn man annimmt, dass die \(a\) Punkte, von denen \(A\) der Mittelpunkt ist, in \(A\), eben so die folgenden \(b\) Punkte in ihrem Mittelpunkte \(B\), u. s. w. vereinigt werden und in dieser Vereinigung mit \(A\), \(B\), \(\ldots\) fortgehen. Denn unter dieser Annahme wird durch \Go{or-eq-553-aS}{(\(a^{*}\))} in Bezug auf das System von \(a+b+c+\ldots\) Punkten dieselbe Relation, wie vorhin durch \Go{or-eq-549-a}{(\(a\))} rücksichtlich des Systems von \(n\) Punkten, ausgedrückt.

Aus \Go{or-eq-553-aS}{(\(a^{*}\))} ist aber auf gleiche Art, wie vorhin aus \Go{or-eq-549-a}{(\(a\))}, zu schliessen, dass die \((a+b+\ldots)\)-fache Bewegung von \(S\) aus der \(a\)-fachen Bewegung von \(A\), der \(b\)-fachen von \(B\), u. s. w. zusammengesetzt ist, und dass dieselbe Beziehung zwischen den Ebensovielfachen der Geschwindigkeiten \NFolio{MB4}{130}von \(S\), \(A\), \(B\), \(\ldots\), so wie auch der Kräfte, durch welche diese Bewegungen hervorgebracht werden, statt hat.

\SecKey{1-s77}§. 77. \Sp{Zusätze}. \emph{a}) Die Bewegung eines Punktes \(P\) wird nach dem Vorigen das \(a\)-fache der Bewegung eines anderen Punktes \(A\) genannt, wenn sie aus \(a\) einander und der Bewegung von \(A\) gleichen Bewegungen zusammengesetzt ist, und wenn daher für je zwei Zeitpunkte \(T_0\) und \(T_1\)
\[P_0P_1\equiv a.A_0A_1\]
ist. Die Zahl \(a\) ist hierbei eine ganze positive Zahl. Man sieht aber bald, dass die durch letztere Formel gegebene Definition sich ohne Widerspruch auch dann anwenden lässt, wenn \(a\) irgend eine gebrochene positive, ja selbst eine ganze oder gebrochene negative Zahl ist, in welchem letzteren Falle die Linien \(A_0A_1\) und \(P_0P_1\) stets einander entgegengesetzte Richtung haben müssen.

Sei in diesem allgemeineren Sinne das \(a\)-fache der Bewegung von \(A\) dem \(b\)-fachen der Bewegung von \(B\) gleich. Für irgend drei Zeitpunkte \(T_0\), \(T_1\) und \(T_2\) wird dann sein:
\[a.A_0A_1\equiv b.B_0B_1\text{ und }a.A_1A_2\equiv b.B_1B_2.\]

Die Dreiecke \(A_0A_1A_2\) und \(B_0B_1B_2\) (\Go{or-fig-MB4_130.28}{Fig. 28}) sind hiernach in dem Verhältnisse von \(b:a\) einander ähnlich, und in direct oder verkehrt ähnlicher Lage, je nachdem der Exponent \(b:a\) positiv oder negativ ist. Da dieses auch für je drei andere Zeitpunkte gilt, so schliessen wir:

\emph{Dass, wenn das \(a\)-fache der Bewegung von \(A\) dem \(b\)-fachen der Bewegung von \(B\) gleich ist, die Bahnen von \(A\) und \(B\) selbst in dem Verhältnisse von \(b:a\) einander ähnlich sind und direct oder verkehrt ähnlich liegen, je nachdem \(b:a\) positiv oder negativ ist, und dass \(A\) und \(B\) in jedem Zeitpunkte sich an ähnlich liegenden Stellen ihrer Bahnen befinden.}

\Figs{\OneFig{MB4_130.28}{28}}
Eine weitere Folge hiervon ist, \emph{dass auch die Geschwindigkeiten von \(A\) und \(B\) sich wie \(b\) und \(a\) verhalten, und einerlei oder entgegengesetzte Richtungen haben, je nachdem \(b:a\) positiv oder negativ ist. Und dasselbe gilt auch von den Kräften, durch welche die Bewegungen von \(A\) und \(B\) erzeugt werden.} Denn indem man \(T_0T_1\) und \(T_1T_2\) als zwei einander gleiche Zeitelemente annimmt, sind die zur Zeit \(T_1\) \NFolio{MB4}{131}stattfindenden Kräfte sowohl, als die Geschwindigkeiten, nichts Anderes als Linien, welche aus den in dem Verhältnisse von \(b:a\) einander ähnlichen und ähnlich liegenden Figuren \(A_0A_1A_2\) und \(B_0B_1B_2\) auf gleiche Weise bestimmt werden, und welche daher ebenfalls in dem Verhältnisse \(b:a\) zu einander stehen und eine ähnliche, d. i. parallele, Lage haben müssen.

\emph{b}) Sind die Bewegungen zweier Punkte \(A\) und \(B\) in dem Verhältnisse von \(1:-1\), also einander gleich und entgegengesetzt, ist also für je zwei Zeitpunkte \(A_0A_1\equiv B_1B_0\), so ist die aus ihnen zusammengesetzte Bewegung, folglich auch die des Mittelpunktes von \(A\) und \(B\), Null, d. h. der Mittelpunkt ruht.

Sind \(a\) und \(b\) ganze positive Zahlen, und ist das \(a\)-fache der Bewegung von \(A\) dem \(b\)-fachen der Bewegung von \(B\) gleich und entgegengesetzt, so muss aus gleichem Grunde der Mittelpunkt von \(A\) und \(B\), wenn dabei \(A\) als ein \(a\)-facher und \(B\) als ein \(b\)-facher Punkt genommen wird, in Ruhe sein; d. h.

\emph{Stehen die Bewegungen zweier Punkte \(A\) und \(B\) in dem numerischen Verhältnisse von \(-b:a\), so schneiden sich alle successiven Lagen der Linie \(AB\) in einem und demselben Punkte \(S\), und theilen sich daselbst in dem Verhältnisse von \(a:b\Sic{16}\).}

Man gewahrt leicht, dass dieser Satz auch dann gilt, wenn das Verhältniss \(-b:a\) irrational, so wie auch dann, wenn es positiv ist, in welchem Falle \(S\) ausserhalb \(A\) und \(B\) liegt; und dass dieser Punkt \(S\) in jedem Falle gegen die zwei von \(A\) und \(B\) beschriebenen Curven eine ähnliche Lage hat.

\emph{c}) Von zwei \Sp{Bewegungen}, die nach der jetzt erklärten Weise in einem numerischen Verhältnisse zu einander stehen, kann man bezeichnender sagen, dass sie in diesem Verhältnisse einander \Sp{ähnlich} sind. So wie ferner nach \Go{or-1-s4}{§. 4} \(A\) gegen \(F\) dieselbe Bewegung hat, wie \(B\) gegen \(G\), wenn stets \(FA\equiv GB\) ist, so kann man die \Sp{relativen Bewegungen} von \(A\) gegen \(F\) und von \(B\) gegen \(G\) in dem Verhältnisse von \(b:a\) \Sp{einander ähnlich} nennen, wenn stets
\[a.FA\equiv b.GB\]
ist. Sind \(F\) und \(G\) feste Punkte, so sind in demselben Verhältnisse auch die absoluten Bewegungen von \(A\) und \(B\) einander ähnlich.

Hiernach sind z. B. die Bewegungen eines \(a\)-fachen und eines \(b\)-fachen Punktes um ihren Mittelpunkt stets in dem Verhältnisse von \(-b:a\) einander ähnlich; ruht aber der Mittelpunkt, so sind es auch die absoluten Bewegungen.

\NFolio{MB4}{132}\Sp{Anmerkung}. Aus dem Bisherigen geht hervor, wie auf den Begriff der Bewegung alle vier Species der Rechenkunst angewendet werden können. Die \Sp{Addition} oder Zusammensetzung der Bewegungen ist bereits in \Go{or-1-s6}{§. 6} erklärt worden. Von der Bewegung eines Punktes \(A\) die Bewegung eines anderen \(B\) \Sp{subtrahiren} wird nichts Anderes heissen, als die Bewegung eines Punktes \(C\) bestimmen, welche, zu der letzteren addirt, die erstere giebt. Es wird daher für je zwei Zeitpunkte
\[A_0A_1\equiv B_0B_1+C_0C_1\]
sein müssen, wofür man auch
\[A_0A_1-B_0B_1\equiv C_0C_1\text{ oder }A_0A_1+B_1B_0\equiv C_0C_1\]
schreiben kann. --- Die \Sp{Multiplication} einer Bewegung mit irgend einer reellen Zahl ist im Vorstehenden erklärt worden. Eine Bewegung aber mit einer Zahl \(a\) \Sp{dividiren}, ist eben so viel, als sie mit der Zahl \(\frac{1}{a}\) multipliciren.

\SecKey{1-s78}§. 78. Der Mittelpunkt eines Systems materieller Punkte, deren Massen insgesammt einander gleich sind, wird der \Sp{Schwerpunkt des Systems} genannt.

Einen materiellen Körper von endlicher Ausdehnung kann man sich immer als ein Aggregat von Theilchen denken, die an Masse sämmtlich einander gleich und so klein sind, dass ihre Dimensionen gegen die des Körpers nicht in Betracht kommen, dass also sie selbst als materielle Punkte angesehen werden können. Der Mittelpunkt aller dieser Theilchen wird \Sp{der Schwerpunkt des Körpers} zu nennen sein.

Bei einer Kugel, die in gleicher Entfernung von ihrem Mittelpunkte gleiche Dichtigkeit hat, fällt der Schwerpunkt mit dem Mittelpunkte zusammen. Denn man kann die Theilchen von gleicher Masse, in welche man sich eine solche Kugel zerlegt denkt, paarweise so zusammennehmen, dass die zwei Theilchen jedes Paares den Mittelpunkt der Kugel in der Mitte zwischen sich liegen haben; es wird daher auch von allen Paaren in Vereinigung der Mittelpunkt identisch mit dem Mittelpunkte der Kugel sein. --- Auf gleiche Art wird auch jeder andere Körper, der einen Mittelpunkt der Figur hat, und dessen Masse in Bezug auf diesen Punkt symmetrisch vertheilt ist, denselben Punkt zu seinem Schwerpunkte haben. Insbesondere müssen daher bei jedem Himmelskörper (\Go{or-1-s69}{§. 69}) sein geometrischer Mittelpunkt und sein Schwerpunkt identische Punkte sein.

Seien \(A\), \(B\), \(C\), \(\ldots\) die Schwerpunkte mehrerer Körper. Man denke sich diese Körper in unendlich kleine, an Masse einander gleiche Theilchen zerlegt; bestehe der erste aus \(a\), der zweite aus \(b\), der dritte aus \(c\), etc. solcher Theilchen, und verhalten sich daher die Zahlen \(a\), \(b\), \(c\), \(\ldots\) wie die Massen der Körper. Soll nun der Schwerpunkt \(S'\) aller Theilchen der zwei ersten Körper, oder kurz: der gemeinschaftliche \NFolio{MB4}{133}Schwerpunkt dieser Körper, gefunden werden, so hat man nach \Go{or-1-s74}{§. 74}, 3) und 4) die Linie \(AB\) in \(S'\) im Verhältnisse von \(b:a\) zu theilen; d. h. \emph{der gemeinschaftliche Schwerpunkt zweier Körper liegt mit den Schwerpunkten der einzelnen in gerader Linie, und theilt dieselbe im umgekehrten Verhältnisse der Massen der Körper.}

Man kann nun die zwei ersten Körper als einen einzigen betrachten, dessen Schwerpunkt \(S'\) ist, und dessen Masse aus \(a+b\) Theilchen besteht, und wird hiernach den gemeinschaftlichen Schwerpunkt \(S''\) der drei ersten Körper finden, wenn man \(S'C\) in \(S''\) im Verhältnisse von \(c:a+b\), d. i. im Verhältnisse der Masse des dritten Körpers zur Summe der Massen der beiden ersten, theilt; und so fort bei noch mehreren Körpern. Der somit erhaltene Schwerpunkt wird aber stets derselbe sein, welches auch die Ordnung sei, in welcher man die Körper nach und nach berücksichtigt. Denn eben so wenig, als ein System von Punkten mehr als einen Mittelpunkt haben kann, kann auch ein einzelner Körper, oder ein System von Körpern mehr als einen Schwerpunkt haben.

\Sp{Zusatz}. Statt dieses graphischen Verfahrens, den Schwerpunkt \(S\) zu finden, kann man auch die in \Go{or-1-s75}{§. 75} entwickelten Formeln zur Berechnung der Coordinaten von \(S\) aus denen von \(A\), \(B\), \(\ldots\) anwenden. Dass man in diesen Formeln die Coëfficienten \(a\), \(b\), \(\ldots\) jetzt als die Massen der Körper zu nehmen hat, bedarf keiner Erörterung.

Eben so erhellet von selbst, dass, \(a\), \(b\), \(\ldots\) in derselben Bedeutung genommen, die in \Go{or-1-s75}{§. 57}\Sic{17} für den Mittelpunkt aufgestellte Formel
\[a.SA+b.SB+\ldots\equiv 0\]
für den Schwerpunkt gilt, und dass auf gleiche Art, wie wir dort in Bezug auf den Mittelpunkt fanden, die Projection des Schwerpunktes eines Systems von Körpern, sei es auf eine Ebene, oder auf eine Gerade, einerlei mit dem Schwerpunkte der projicirten Körper ist.

\SecKey{1-s79}§. 79. Bedeuten wiederum \(A\), \(B\), \(C\), \(\ldots\) die Schwerpunkte mehrerer Körper, die aus resp. \(a\), \(b\), \(c\), \(\ldots\) der Masse nach sämmtlich einander gleichen Theilchen bestehen, so ist bei beliebigen Bewegungen dieser Körper die \((a+b+c+\ldots)\)-fache Bewegung ihres gemeinschaftlichen Schwerpunktes \(S\) aus der \(a\)-fachen Bewegung von \(A\), der \(b\)-fachen von \(B\), der \(c\)-fachen von \(C\), etc. zusammengesetzt (\Go{or-1-s76}{§. 76}), oder, weil es hierbei nur auf die gegenseitigen Verhältnisse der Zahlen \(a\), \(b\), \(c\), \(\ldots\) ankommt, und diese sich wie die Massen der Körper verhalten:

\emph{Bei einem System sich beliebig bewegender Körper ist die mit der} \NFolio{MB4}{134}\emph{Summe ihrer Massen multiplicirte Bewegung ihres gemeinschaftlichen Schwerpunktes zusammengesetzt aus den mit den resp. Massen multiplicirten Bewegungen der Schwerpunkte der einzelnen Körper.}

Und dieselbe Relation, wie zwischen den Bewegungen der Schwerpunkte, findet auch zwischen ihren Geschwindigkeiten und den beschleunigenden Kräften statt. Da aber das Product aus der Masse in die beschleunigende Kraft die bewegende Kraft genannt wird (\Go{or-1-s61}{§. 61}), so können wir unseren Satz, insofern er die Kräfte betrifft, auch also ausdrücken:

\emph{Der Schwerpunkt eines Systems sich irgendwie bewegender Körper bewegt sich eben so, als wenn in ihm die Massen der Körper vereinigt wären, und auf diese vereinigte Masse eine bewegende Kraft wirkte, zusammengesetzt aus denen, welche die Bewegungen der Körper selbst hervorbringen}; oder --- was dasselbe ist --- \emph{der Schwerpunkt bewegt sich eben so, als wenn den bewegenden Kräften der Körper gleiche und parallele Kräfte auf die in ihm vereinigte Masse wirkten.}

\Sp{Folgerungen}. \emph{a}) \emph{Von mehreren sich geradlinig und gleichförmig bewegenden Körpern bewegt sich auch der Schwerpunkt geradlinig und gleichförmig, oder ist in Ruhe.} Denn da die Geschwindigkeit jedes Körpers stets dieselbe Richtung und Grösse haben soll, so muss auch die, aus diesen mit den resp. Massen multiplicirten Geschwindigkeiten, zusammengesetzte Geschwindigkeit der Richtung und Grösse nach constant sein. In dem besonderen Falle, wenn die Zusammensetzung Null giebt, ruht der Schwerpunkt.

\emph{b}) Da bei einem System sich anziehender Körper die bewegenden Kräfte, mit denen je zwei derselben gegen einander getrieben werden, einander gleich und entgegengesetzt sind (\Go{or-1-s61}{§. 61}), so wird durch sie die Bewegung des Schwerpunktes nicht geändert, und wir schliessen daher:

\emph{Der Schwerpunkt eines Systems von Körpern, auf welche keine anderen Kräfte, als ihre gegenseitigen Anziehungen, wirken, bewegt sich geradlinig und gleichförmig, oder ist in Ruhe.}

Man nennt diesen Satz, der übrigens, wie von sich anziehenden, gleicherweise auch von sich abstossenden Körpern gelten muss, \Sp{das Princip der Erhaltung des Schwerpunktes}. Ihm zufolge können wir die Bewegung des Schwerpunktes aller zu unserem Sonnensystem gehörigen Körper als geradlinig und gleichförmig, wenigstens auf lange Zeit hinaus, ansehen. Denn die Kräfte, mit denen diese Körper von anderen Sonnen angezogen werden mögen, sind wegen der unermesslichen Entfernungen jener Sonnen von uns so gering, dass ihre Wirkungen vielleicht erst nach Jahrtausenden \NFolio{MB4}{135}für uns merkbar werden. Bis jetzt wenigstens hat man kaum erst eine Spur von der Richtung, nach welcher sich unser Sonnensystem bewegt, wahrnehmen können.

\emph{c}) Sind mehrere sich anziehende Körper, und folglich auch ihr Schwerpunkt, Anfangs in Ruhe, so wird letzterer auch bei den darauf folgenden durch die Anziehung bewirkten Bewegungen der Körper in Ruhe verharren, und die Körper werden, durch ihre Anziehung einander immer näher gebracht, zuletzt gleichzeitig in ihm zusammentreffen.

\SecKey{1-s80}§. 80. Es wird nicht überflüssig sein, das Princip vom Schwerpunkte uns an dem möglich einfachsten Falle, an einem System von nur zwei Körpern, zu erläutern. Setzen wir zuerst voraus, dass dieselben einander nicht anziehen, und dass daher ihre Schwerpunkte, welche \(A\) und \(B\) heissen, sich geradlinig und gleichförmig bewegen. In Bezug auf einen beliebig wo angenommenen festen Punkt \(C\) (\Go{or-fig-MB4_135.29}{Fig. 29}) habe ein anderer \(D\) dieselbe Bewegung, welche \(B\) gegen \(A\) hat; sei also stets \(CD\equiv AB\) (\Go{or-1-s4}{§. 4}). Weil auf \(A\) und \(B\) keine Kräfte wirken sollen, so ist auch bei der Bewegung von \(D\) die Kraft gleich Null (\Go{or-1-s24}{§. 24}, \emph{a}), und daher diese Bewegung ebenfalls geradlinig und gleichförmig. Es beschreibt mithin die Linie \(CD\) eine Ebene, und dieser Ebene ist die Linie \(AB\equiv CD\) stets parallel; also:

\Figs{\OneFig{MB4_135.29}{29}}
\emph{Bewegen sich zwei Punkte \(A\) und \(B\) geradlinig und gleichförmig, so ist die sie verbindende Gerade stets einer und derselben Ebene parallel.}

Um die Lage dieser Ebene zu bestimmen, seien \(A_0\), \(B_0\) und \(A_1\), \(B_1\) die Oerter von \(A\), \(B\) in irgend zwei Zeitpunkten \(T_0\) und \(T_1\). Die gesuchte Ebene muss so liegen, dass sie mit \(A_0B_0\) und \(A_1B_1\), als zwei successiven Lagen der \(AB\), zugleich parallel ist.

Setzt man \(T_0T_1\) gleich der Zeiteinheit, so werden durch \(A_0A_1\) und \(B_0B_1\) die Geschwindigkeiten von \(A\) und \(B\) dargestellt; und wenn man noch \(CD_0\equiv A_0B_0\) und \(CD_1\equiv A_1B_1\) macht, so ist \(D_0D_1\) die Geschwindigkeit von \(D\), oder auch von \(B\) bei der relativen Bewegung dieses Punktes gegen \(A\).

Seien \(a\) und \(b\) die Massen der beiden Körper und \(S\) ihr gemeinschaftlicher Schwerpunkt. Theilt man daher \(A_0B_0\) in \(S_0\), \(A_1B_1\) in \NFolio{MB4}{136}\(S_1\), etc. in dem Verhältnisse von \(b:a\), so sind \(S_0\), \(S_1\), etc. die Oerter von \(S\) in den Zeitpunkten \(T_0\), \(T_1\), etc. Wegen der geradlinigen und gleichförmigen Bewegungen von \(A\) und \(B\) bewegt sich auch \(S\) geradlinig und gleichförmig (\Go{or-1-s79}{§. 79}, \emph{a}), welches, in Verbindung mit dem Vorigen, die nachstehenden geometrischen Sätze giebt:

\emph{Werden zwei gerade Linien \(A_0A_2\) und \(B_0B_2\) in \(A_1\) und \(B_1\) in gleichen Verhältnissen (\(=T_0T_1:T_1T_2\)) getheilt, so sind die drei geraden Linien \(A_0B_0\), \(A_1B_1\), \(A_2B_2\) einer und derselben Ebene parallel.}

\emph{Je drei Punkte \(S_0\), \(S_1\), \(S_2\), durch welche diese drei Linien in gleichen Verhältnissen (\(=b:a\)) getheilt werden, liegen in gerader Linie, und dieses so, dass \(S_0S_2\) in \(S_1\) in demselben Verhältnisse, wie \(A_0A_2\) in \(A_1\) oder \(B_0B_2\) in \(B_1\), getheilt wird.}

\emph{Die drei Linien \(A_0A_2\), \(B_0B_2\) und \(S_0S_2\) sind gleichfalls einer und derselben Ebene parallel.}

Der dritte Satz folgt aus dem ersten, weil \(A_0B_0\) und \(A_2B_2\) in \(S_0\) und \(S_2\) in gleichen Verhältnissen getheilt werden\Fn{In diesen aus der geradlinigen und gleichförmigen Bewegung zweier Körper und ihres Schwerpunktes entspringenden Sätzen sind, wie man sieht, zugleich die Grundeigenschaften des hyperbolischen Paraboloids oder der Fläche enthalten, welche von einer Geraden erzeugt wird, die, stets dieselben zwei Geraden schneidend, sich parallel mit einer Ebene fortbewegt.}.

\SecKey{1-s81}§. 81. Nehmen wir jetzt an, dass die zwei Körper, deren Schwerpunkte \(A\) und \(B\), und deren Massen \(a\) und \(b\) sind, nach dem Newton'schen Gesetze einander anziehen, und dass daher auf \(A\) und \(B\) die resp. nach \(B\) und \(A\) gerichteten Kräfte
\[\frac{Kb}{AB^{2}}\text{ und }\frac{Ka}{AB^{2}}\]
wirken. Zur Zeit \(T_0\) seien \(A_0\) und \(B_0\) die Oerter von \(A\) und \(B\), und \(A_0A_1\) und \(B_0B_1\) ihre Geschwindigkeiten. Um hieraus (\Go{or-1-s25}{§. 25}) die Bewegungen von \(A\) und \(B\) zu bestimmen, setze man wie vorhin voraus, dass um einen festen Punkt \(C\) ein anderer \(D\) dieselbe Bewegung, wie \(B\) gegen \(A\), habe, und bestimme \(D_0\) und \(D_1\), indem man
\[CD_0\equiv A_0B_0\text{ und }CD_1\equiv A_1B_1\]
macht. Hiernach ist zur Zeit \(T_0\), \(D_0\) der Ort und \(D_0D_1\) die Geschwindigkeit von \(D\); die auf \(D\) wirkende Kraft aber ist (\Go{or-1-s65}{§. 65})
\[=\frac{K(a+b)}{AB^{2}}=\frac{K(a+b)}{CD^{2}},\] \NFolio{MB4}{137}und nach \(C\) gerichtet. Der Punkt \(D\) beschreibt demnach mit constanter Flächengeschwindigkeit gleich \(CD_0D_1\) um \(C\), als den einen Brennpunkt, einen Kegelschnitt, der von \(D_0D_1\) in \(D_0\), wo sich \(D\) zur Zeit \(T_0\) befindet, berührt wird, und dessen halber Parameter (\Go{or-1-s55}{§. 55})
\[=\frac{cc}{Trr}=\frac{cc}{K(a+b)}=\frac{(2.CD_0D_1)^{2}}{K(a+b)}\]
ist.

Hiernach kann der Ort von \(D\) für jeden Zeitpunkt als bekannt angesehen werden. Dasselbe gilt auch von dem Orte des Schwerpunkts \(S\) der beiden Körper. Denn die Bewegung von \(S\) ist geradlinig und gleichförmig und wird aus den Oertern \(A_0\), \(B_0\) der Punkte \(A\), \(B\) und ihren Geschwindigkeiten \(A_0A_1\), \(B_0B_1\) zur Zeit \(T_0\) eben so, wie in \Go{or-1-s80}{§. 80}, gefunden, weil die gegenseitige Anziehung der Körper auf seine Bewegung keinen Einfluss hat.

Mit den Oertern von \(D\) und \(S\) sind aber auch sogleich die von \(A\) und \(B\) gefunden. Denn weil die Linie \(AB\equiv CD\) ist und von \(S\) in dem Verhältnisse von \(b:a\) getheilt wird, so hat man nur
\[SA\equiv\frac{b}{a+b}DC\text{ und }SB\equiv\frac{a}{a+b}CD\]
zu machen.

Die Bewegungen von \(A\) und \(B\) gegen \(S\) sind demnach einander, sowie der Bewegung von \(D\) gegen \(C\) oder von \(B\) gegen \(A\), in den Verhältnissen von \(-b:a:a+b\) ähnlich (\Go{or-1-s77}{§. 77}, \emph{c}). Um sich von diesen Bewegungen eine anschauliche Vorstellung zu machen, denke man sich durch \(S\) eine mit \(CD_0D_1\) parallele Ebene gelegt. Indem dieselbe, sich parallel bleibend, mit \(S\) geradlinig und gleichförmig fortgeht, bewegen sich in ihr \(A\) und \(B\) um den zwischen ihnen liegenden Punkt \(S\), als den gemeinschaftlichen Brennpunkt, in einander ähnlichen, aber verkehrt liegenden Kegelschnitten, deren Dimensionen sich umgekehrt wie die Massen von \(A\) und \(B\) verhalten.

\Head{\HeadMark{1-h599}{II. Das Princip der Erhaltung der Flächen}II. Das Princip der Erhaltung der Flächen.}
\SecKey{1-s82}§. 82. Es ist dieses Princip eine Verallgemeinerung des schon in \Go{or-1-s37}{§. 37} bewiesenen Satzes, dass die Flächengeschwindigkeit des Radius Vector eines Körpers durch eine Kraft, welche in der Richtung des Radius wirkt, nicht geändert wird. Um das Princip jetzt in seiner Allgemeinheit zu entwickeln, wollen wir uns zuerst einen sich geradlinig und gleichförmig bewegenden Körper \(A\) denken und diese Bewegung \NFolio{MB4}{138}auf einen irgendwo angenommenen festen Punkt \(O\) (\Go{or-fig-MB4_138.30}{Fig. 30}) beziehen. Weil Dreiecke von gleicher Höhe sich wie ihre Grundlinien verhalten, so wird bei der gedachten Bewegung der nach dem Körper von \(O\) aus gezogene Radius \(OA\) der Zeit proportionale Flächen beschreiben, in jeder Zeiteinheit eine Fläche gleich \(OFG\), wenn \(FG\) der von \(A\) in einer Zeiteinheit beschriebene Weg ist; mit anderen Worten: es wird \(OFG\) die constante Flächengeschwindigkeit des Radius sein, wenn \(FG\) die constante Geschwindigkeit des Körpers ist.

\Figs{\OneFig{MB4_138.30}{30}}
Erhalte nun der Körper, in \(F\) angelangt, einen Stoss, welcher ihm eine in der Ebene \(OFG\) begriffene Geschwindigkeit \(\equiv FH\) ertheile. Man construire das Parallelogramm \(HFGI\), so ist vom Zeitpunkte des Stosses an \(FI\) die Geschwindigkeit des Körpers und \(OFI\) die Flächengeschwindigkeit des Radius. Nach \Go{or-1-s37}{§. 37}, \emph{b}) ist aber \emph{mit gehöriger Rücksicht auf die Zeichen} --- eine Rücksicht, die auch im später Folgenden nie vernachlässigt werden darf --- das Dreieck
\[OFI=OFG+OFH,\]
d. h. die neue Flächengeschwindigkeit ist die Summe der anfänglichen und derjenigen, welche in Folge des Stosses allein statt haben würde.

\Sp{Zusatz}. Man ziehe in der Ebene \(OFG\) von \(F\) aus noch beliebig die Linie \(FK\) und construire das Parallelogramm \(IFKL\), so ist das Dreieck
\[OFL=OFI+OFK=OFG+OFH+OFK.\]
Dabei ist \(FL\) aus \(FI\) und \(FK\), d. i. aus \(FG\), \(FH\) und \(FK\) zusammengesetzt, weil es \(FI\) aus \(FG\) und \(FH\) ist. Ist daher von mehreren, von einem Punkte \(F\) ausgehenden und in einer Ebene enthaltenen, geraden Linien die eine \(FL\) aus den übrigen \(FG\), \(FH\), \(FK\) zusammengesetzt, so ist auch von den Dreiecken, welche diese Linien zu Grundlinien und einen beliebigen Punkt \(O\) der Ebene zur gemeinschaftlichen Spitze haben, das Dreieck über der ersteren Linie der Summe der Dreiecke über den letzteren gleich. --- Giebt die Zusammensetzung der Linien \(FG\), \(FH\), \(\ldots\) Null, so ist auch die Summe der Dreiecke \(OFG\), \(OFH\), \(\ldots\) gleich Null.

\SecKey{1-s83}\NFolio{MB4}{139}§. 83. Betrachten wir jetzt zwei sich in einer Ebene geradlinig und gleichförmig bewegende Körper \(A\) und \(B\); seien \(FG\) und \(PQ\) (\Go{or-fig-MB4_139.31}{Fig. 31}) die Geschwindigkeiten derselben, also \(OFG\) und \(OPQ\) die Flächengeschwindigkeiten in Bezug auf den beliebigen Punkt \(O\) der Ebene. Seien ferner \(F\) und \(P\) zwei gleichzeitige Oerter der Körper. In diesen angelangt, sollen sie nach direct entgegengesetzten Richtungen zwei einander (statisch) gleiche Stösse erhalten, also Stösse, welche ihnen nach \(FP\) und \(PF\) gerichtete Geschwindigkeiten \(FH\) und \(PR\) ertheilen, die sich umgekehrt wie die Massen \(a\) und \(b\) von \(A\) und \(B\) verhalten. Vom Zeitpunkte der Stösse an werden nach \Go{or-1-s82}{§. 82} die Flächengeschwindigkeiten
\[=OFG+OFH\text{ und }=OPQ+OPR\]
sein. Es verhalten sich aber die Dreiecke \(OFH\) und \(OPR\) ihren absoluten Werthen nach wie
\[FH:PR=b:a\]
und haben entgegengesetzte Zeichen, weil die Richtungen von \(FH\) und \(PR\) einander entgegengesetzt sind. Mithin ist
\[a.OFH+b.OPR=0,\]
und folglich
\[a(OFG+OFH)+b(OPQ+OPR)=a.OFG+b.OPQ,\]
d. h. die Summe der Flächengeschwindigkeiten, jede multiplicirt mit der Masse des Körpers, dem sie zugehört, ist durch die Stösse nicht geändert worden.

\Figs{\OneFig{MB4_139.31}{31}}
Eben so wenig wird diese Summe sich ändern, wenn die Körper noch mehrere Male, jedesmal gleichzeitig, zwei einander gleiche und direct entgegengesetzte Stösse erhalten; also auch nicht, wenn sie sich anziehen (vergl. \Go{or-1-s61}{§. 61}). Hat man demnach zwei sich in einer Ebene bewegende Körper, auf welche keine anderen stetigen Kräfte, als ihre gegenseitige Anziehung, wirken, und multiplicirt man die auf irgend einen festen Punkt der Ebene bezogene Flächengeschwindigkeit eines jeden mit seiner Masse, so ist, wie auch die Anziehung von der gegenseitigen Entfernung der Körper abhängen mag, die Summe dieser Producte eine während der ganzen Bewegung constant bleibende Grösse; oder mit anderen Worten, da jede mit constanter Geschwindigkeit sich ändernde Grösse der Zeit proportional zu- oder abnimmt:

\NFolio{MB4}{140}\emph{Die Summe der von irgend einer Zeit an von den Radien der beiden Körper beschriebenen und mit ihren Massen multiplicirten Flächen wächst der Zeit proportional.}

\SecKey{1-s84}§. 84. Das in \Go{or-1-s83}{§. 83} erhaltene Resultat lässt sich leicht auf drei und mehrere sich in einer Ebene bewegende Körper ausdehnen. Denn setzen wir zuerst voraus, dass die drei Körper \(A\), \(B\), \(C\) sich nicht anziehen, und sich daher jeder geradlinig und gleichförmig bewege, so ist von den Flächengeschwindigkeiten der Radien \(OA\), \(OB\), \(OC\) jede für sich constant, also auch die Summe der Producte aus ihnen in die resp. Massen der Körper. Auch wird diese Summe nach \Go{or-1-s83}{§. 83} unverändert bleiben, wenn irgend zweien der drei Körper gleichzeitig zwei einander gleiche und direct entgegengesetzte Stösse ertheilt werden; also auch dann, wenn sich Stösse dieser Art, sei es an demselben Körperpaare, oder abwechselnd an verschiedenen Paaren, wiederholen; also auch dann, wenn sich die drei Körper anziehen. Denn man kann sich die gegenseitige Anziehung von \(A\), \(B\) und \(C\) offenbar auch so vorstellen, dass in unendlich kleinen Intervallen hinter einander zuerst etwa \(A\) und \(B\), hierauf \(A\) und \(C\), hierauf \(B\) und \(C\), dann wiederum \(A\) und \(B\), und in dieser Ordnung fort, durch gleiche Stösse gegen einander getrieben werden.

Auf ähnliche Art ist der Beweis bei noch mehreren sich anziehenden Körpern zu führen.

\SecKey{1-s85}§. 85. Bewegen sich die einander anziehenden Körper \(A\), \(B\), \(C\), \(\ldots\) nicht in einer Ebene, so seien \(A'\), \(B'\), \(C'\), \(\ldots\) ihnen an Masse gleiche Körper, die sich in einer beliebig gewählten Ebene, als die rechtwinkligen Projectionen von \(A\), \(B\), \(C\), \(\ldots\) auf diese Ebene, bewegen. Die Kräfte, wodurch diese letzteren Bewegungen erzeugt werden, sind nach \Go{or-1-s24}{§. 24}, \emph{b}) den auf \(A\), \(B\), \(C\), \(\ldots\) wirkenden und auf die Ebene projicirten Kräften gleich. Da nun wegen der gegenseitigen Anziehung, von \(A\) und \(B\) z. B., auf \(A\) und \(B\) nach den Richtungen \(AB\) und \(BA\) zwei einander gleiche bewegende Kräfte wirken, so werden auch \(A'\) und \(B'\) von zwei einander gleichen bewegenden Kräften gegen einander getrieben, nämlich von Kräften, die den auf \(A\) und \(B\) wirkenden und mit dem Cosinus der Neigung der Linie \(AB\) gegen die Ebene multiplicirten Kräften gleich sind. Die Körper \(A'\), \(B'\), \(C'\), \(\ldots\) bewegen sich daher in der Ebene gleichfalls als einander anziehend, mithin nach dem vorhin entwickelten Gesetze, und wir schliessen daraus:

\emph{Hat man ein System sich bewegender Körper, auf welche bloss ihre gegenseitigen Anziehungen wirken, zieht man von einem beliebigen} \NFolio{MB4}{141}\emph{festen Punkte nach den einzelnen Körpern Radien und projicirt dieselben auf eine beliebig durch den Punkt gelegte feste Ebene, so ist die Summe der Producte aus der Masse jedes Körpers in die Flächengeschwindigkeit der Projection seines Radius constant}, oder:

\emph{Es wächst die Summe der Producte aus der Masse jedes Körpers in die von der Projection seines Radius in der Ebene beschriebene Fläche der Zeit proportional.}

Dies ist der Satz, welchen man das \Sp{Princip der Erhaltung der Flächen} nennt.

\SecKey{1-s86}§. 86. Die nach diesem Princip bei jedem Systeme sich anziehender Körper von einem Zeitpunkte zum anderen constante Summe von Producten --- wir wollen sie kurz das \Sp{Moment des Systems} nennen --- hängt von der Wahl der festen Ebene und des darin liegenden festen Punktes \(O\) ab, und wird für verschiedene Annahmen jener Ebene und dieses Punktes im Allgemeinen verschiedene Werthe erhalten.

Untersuchen wir zuerst, wie sich das Moment ändert, wenn es bei unverändert bleibender Ebene auf verschiedene Punkte derselben bezogen wird. Seien zu dem Ende \(A_0\), \(B_0\), \(\ldots\) und \(S_0\) (\Go{or-fig-MB4_141.32}{Fig. 32}) die rechtwinkligen Projectionen der sich anziehenden Körper \(A\), \(B\), \(\ldots\) und ihres Schwerpunktes \(S\) auf die Ebene zu einer gewissen Zeit; \(A_0A_1\), \(B_0B_1\), \(\ldots\), \(S_0S_1\) die Projectionen der gleichzeitig statthabenden Geschwindigkeiten von \(A\), \(B\), \(\ldots\) und \(S\). Nun ist, wo auch der Punkt \(O\) in der Ebene liegen mag, die Fläche des Vierecks
\[A_0A_1S_1S_0=OA_0A_1+OA_1S_1+OS_1S_0+OS_0A_0.\]

\Figs{\OneFig{MB4_141.32}{32}}
Die Richtigkeit dieser Gleichung erhellet augenblicklich, sobald die zwei Diagonalen \(A_0S_1\) und \(A_1S_0\) des Vierecks sich innerhalb ihrer Endpunkte schneiden, und der Punkt \(O\) innerhalb des Vierecks liegt; sie gilt aber, mit gehöriger Rücksicht auf die Zeichen, auch für jede andere Lage der Punkte \(A_0\), \(A_1\), \(\ldots\) und \(O\).

Auf gleiche Art ist die Vierecksfläche
\[B_0B_1S_1S_0=OB_0B_1+OB_1S_1+OS_1S_0+OS_0B_0,\]
u. s. w. Man multiplicire diese Gleichungen resp. mit den Massen \(a\), \(b\), \(\ldots\) der Körper, addire sie hierauf und setze
\[a.A_0A_1S_1S_0+b.B_0B_1S_1S_0+\ldots=Q\] \NFolio{MB4}{142}und
\[a.OA_0A_1+b.OB_0B_1+\ldots=M,\]
wo also \(M\) das Moment des Systems in Bezug auf den Punkt \(O\) der Ebene ausdrückt, so kommt:
\[Q=M+(a+b+\ldots)OS_1S_0.\]

Denn weil \(S\) der Schwerpunkt der Massen \(a\), \(b\), \(\ldots\) in \(A\), \(B\), \(\ldots\) ist, so ist auch in der Projection \(S_0\) der Schwerpunkt der in \(A_0\), \(B_0\), \(\ldots\) befindlichen Massen (\Go{or-1-s78}{§. 78}, Zus.), folglich
\[a.S_0A_0+b.S_0B_0+\ldots\equiv 0,\]
mithin (\Go{or-1-s82}{§. 82}, Zus.)
\[a.OS_0A_0+b.OS_0B_0+\ldots=0,\]
und eben so
\[a.OS_1A_1+b.OS_1B_1+\ldots=0.\]

Beziehen wir jetzt das System auf den Punkt \(O'\) der Ebene und setzen rücksichtlich desselben das Moment gleich \(M'\), so findet sich ähnlicherweise:
\[Q=M'+(a+b+\ldots)O'S_1S_0;\]
folglich
\[\begin{aligned} M'-M &= (a+b+\ldots)(OS_1S_0-O'S_1S_0) \\ &= s(OS_1S_0+O'S_0S_1)=s.OS_1O'S_0, \end{aligned}\]
wo \(s=a+b+\ldots\). Es wird hierdurch der merkwürdige Satz ausgedrückt, \emph{dass für je zwei Punkte derselben Ebene der Unterschied der darauf bezogenen Momente des Systems dem mit der Massensumme multiplicirten Viereck gleich ist, welches die Linie von dem einen Punkte zum anderen und die Linie, welche die Geschwindigkeit des Schwerpunkts darstellt, zu Diagonalen hat.}

\Sp{Folgerung}. Für \(S_0S_1=0\) wird \(M=M'\); d. h.

\emph{Ruht der Schwerpunkt, so hat das Moment für alle Punkte einer und derselben Ebene gleiche Werthe.}

\SecKey{1-s87}§. 87. Behalten wir jetzt den Punkt \(O\) ungeändert bei, lassen aber die ihn enthaltende Ebene ihre Lage ändern und suchen die Abhängigkeit zwischen den auf diese verschiedenen Ebenen bezogenen Momenten zu bestimmen.

Wir wollen deshalb zuvor ein System ihrer Richtung und Grösse nach bestimmter gerader Linien \(f\), \(g\), \(h\), \(\ldots\) in Betrachtung ziehen, von denen die erste \(f\) aus den übrigen \(g\), \(h\), \(\ldots\) zusammengesetzt sei, und die wir uns insgesammt, besserer Anschaulichkeit wegen, von \NFolio{MB4}{143}einem und demselben Punkte \(O\) ausgehend denken. Diese Linien wollen wir rechtwinklig auf eine beliebig durch \(O\) gelegte Gerade \(\gamma\) projiciren und \(f_1\), \(g_1\), \(h_1\), \(\ldots\) die Projectionen nennen, so ist der Voraussetzung zufolge und nach \Go{or-1-s75}{§. 75}
\[\EqKey{or-eq-624-a}f_1=g_1+h_1+\ldots\tag{\(a\)}\]

Werde nun zu diesem System von Linien \(\gamma\), \(f\), \(g\), \(h\), \(\ldots\) ein System durch \(O\) gelegter Ebenen \(\Gamma\), \(F\), \(G\), \(H\), \(\ldots\) hinzugefügt, welche auf den gleichnamigen Linien perpendikular stehen, und von denen man sich \(F\), \(G\), \(H\), \(\ldots\) als begrenzte, den Längen von \(f\), \(g\), \(h\), \(\ldots\) proportionale Flächen denke, so dass, wenn die Strecke \(F:f\) zur Linieneinheit genommen und daher \(F=f\) gesetzt wird, man auch \(G=g\), \(H=h\), \(\ldots\) habe.

So wie vorhin \(f\), \(g\), \(h\), \(\ldots\) auf \(\gamma\), projicire man jetzt die Flächen \(F\), \(G\), \(H\), \(\ldots\) auf die Ebene \(\Gamma\) und nenne \(F_1\), \(G_1\), \(H_1\), \(\ldots\) diese Projectionen. Weil \(f\) auf \(F\) und \(\gamma\) auf \(\Gamma\) oder \(f_1\) auf \(F_1\) perpendikular steht, so sind die Winkel von \(f\) mit \(f_1\) und von \(F\) mit \(F_1\) einander gleich; es verhält sich daher die Linie \(f\) zu ihrer Projection \(f_1\), wie die Fläche \(F\) zu der ihrigen \(F_1\), und da \(F=f\) gemacht worden, so ist auch \(F_1=f_1\), und aus gleichem Grunde \(G_1=g_1\), \(H_1=h_1\), etc., folglich wegen \Go{or-eq-624-a}{(\(a\))}
\[F_1=G_1+H_1+\ldots.\]

\emph{Sind demnach} --- so schliessen wir hieraus umgekehrt --- \emph{mehrere begrenzte Ebenen \(G\), \(H\), \(\ldots\) gegeben, errichtet man auf denselben ihnen proportionale Perpendikel \(g\), \(h\), \(\ldots\) und bestimmt die aus diesen zusammengesetzte Linie \(f\), so hat eine auf \(f\) perpendikulare ebene Fläche \(F\), welche mit \(f\) in demselben Verhältnisse, wie \(G\) mit \(g\), etc. proportional ist, die Eigenschaft, dass die Summe der Projectionen der gegebenen Flächen \(G\), \(H\), \(\ldots\) auf eine beliebige Ebene \(\Gamma\) stets der Projection von \(F\) auf dieselbe Ebene gleich ist.}

Man kann diese Fläche \(F\) die aus den Flächen \(G\), \(H\), \(\ldots\) \Sp{zusammengesetzte Fläche} nennen, da sie in Bezug auf \(G\), \(H\), \(\ldots\) dieselbe Eigenschaft hat, wie in Bezug auf die Linien \(g\), \(h\), \(\ldots\) die aus ihnen zusammengesetzte Linie \(f\).

Werden nun --- um diese Betrachtung auf die Bestimmung der Momente anzuwenden --- durch \(A^{0}A^{1}\), \(B^{0}B^{1}\), \(\ldots\) die zu einer gewissen Zeit statthabenden Geschwindigkeiten der Körper \(A\), \(B\), \(\ldots\) im Raume dargestellt, so hat man nur die Flächen \(OA^{0}A^{1}\), \(OB^{0}B^{1}\), \(\ldots\), nachdem sie vorher resp. mit Zahlen \(a\), \(b\), \(\ldots\) multiplicirt worden, welche den Massen von \(A\), \(B\), \(\ldots\) proportional sind, zu einer einzigen Fläche \(F\) zusammenzusetzen. Die Summe \(\Sigma\) der Projectionen von \(a.OA^{0}A^{1}\), \NFolio{MB4}{144}\(b.OB^{0}B^{1}\), \(\ldots\) auf irgend eine durch \(O\) gelegte Ebene \(\Gamma\), oder das Moment des Systems in Bezug auf diese Ebene, wird dann stets der Projection von \(F\) auf dieselbe Ebene gleich sein, also
\[\Sigma=F\cos\Gamma^{\wedge}F.\]

Unter allen auf denselben Punkt \(O\) bezogenen Momenten ist daher dasjenige, dessen Ebene mit \(F\) zusammenfällt, am grössten, nämlich gleich \(F\) selbst, weshalb wir \(F\) das \Sp{Hauptmoment} für den Punkt \(O\) nennen wollen. Für jede Ebene, welche auf \(F\) perpendikular steht, und wo daher \(\Gamma^{\wedge}F=90^{\circ}\), ist das Moment Null. Eben so leuchtet ein, das\Sic{18} für alle Ebenen, welche mit \(F\) gleiche Winkel machen, die Momente gleiche Werthe haben.

Nachträglich ist noch zu zeigen, wie bei der Zusammensetzung der Flächen der nöthigen Rücksicht auf die Zeichen noch Genüge geschehen muss, was im Vorigen, um die Auffassung der Hauptsache desto leichter zu machen, übergangen wurde. --- Seien \(OQ\), \(OR\), \(\ldots\) den Flächen \(a.OA^{0}A^{1}\), \(b.OB^{0}B^{1}\), \(\ldots\) proportionale und auf ihnen perpendikulare (vorhin mit \(g\), \(h\), \(\ldots\) bezeichnete) Linien, und zwar jede derselben auf derjenigen Seite ihrer Fläche stehend, bei welcher, wenn die Richtung von den Füssen nach dem Kopfe nach und nach in die Lagen \(OQ\), \(OR\), \(\ldots\) gebracht wird, die darauf resp. perpendikularen Linien \(A^{0}A^{1}\), \(B^{0}B^{1}\), \(\ldots\) jedesmal nach derselben Seite, es sei von der Rechten nach der Linken, gerichtet erscheinen. Ist nun \(OP\) (vorhin \(f\)) die aus \(OQ\), \(OR\), \(\ldots\) zusammengesetzte Linie, so lege man durch \(O\) eine zu ihr perpendikulare Ebene und ziehe darin eine Linie \(K^{0}K^{1}\) so, dass, den Kopf nach \(P\) und die Füsse nach \(O\) gebracht, ihre Richtung nach links gehend erscheint, und von solcher Länge, dass für das Dreieck \(OK^{0}K^{1}\)
\[OK^{0}K^{1}:a.OA^{0}A^{1}:\ldots=OP:OQ:\ldots\]
Dieses Dreieck wird die gesuchte Fläche \(F\) sein; es wird nämlich, wenn \(A_0A_1\), \(B_0B_1\), \(\ldots\) und \(K_0K_1\) die Projectionen von \(A^{0}A^{1}\), \(B^{0}B^{1}\), \(\ldots\) und \(K^{0}K^{1}\) auf irgend eine durch \(O\) gelegte Ebene \(\Gamma\) sind, mit gehöriger Rücksicht auf die Zeichen (\Go{or-1-s37}{§. 37}, Anm.)
\[a.OA_0A_1+b.OB_0B_1+\ldots=OK_0K_1.\]

\SecKey{1-s88}§. 88. Seien \(\Gamma\) und \(\Gamma'\) zwei einander parallele Ebenen, \(O\) ein Punkt in der ersteren, \(O'\) in der letzteren, und die Linie \(OO'\) auf ihnen perpendikular. Die zwei Momente des Systems, wenn dieses das eine Mal auf \(\Gamma\) und \(O\), das andere Mal auf \(\Gamma'\) und \(O'\) bezogen wird, sind dann einander gleich, weil unter der gemachten Voraussetzung von jeder Linie des Systems, wie von \(A^{0}A^{1}\), die zwei Projectionen \NFolio{MB4}{145}auf \(\Gamma\) und \(\Gamma'\) offenbar einander gleich und parallel sind und resp. gegen \(O\) und \(O'\) einerlei Lage haben.

Bei ruhendem Schwerpunkte, wo (\Go{or-1-s86}{§. 86}, Folgerung) das Moment für eine Ebene \(\Gamma\) unabhängig von dem Orte des Punktes \(O\) in derselben ist und mithin allein schon durch \(\Gamma\) bestimmt wird, --- bei einem solchen System sind folglich die Momente für je zwei parallele Ebenen einander gleich, und wenn das Moment für eine gewisse Ebene seinen grössten Werth hat, so hat es denselben auch für jede andere ihr parallele Ebene. Die aus den Flächen \(a.OA^{0}A^{1}\), etc. zusammengesetzte Fläche \(F\) wird daher, wenn der Schwerpunkt ruht, immer von derselben Grösse und Lage gefunden, wo auch im Raume der Punkt \(O\) angenommen werden mag, und --- setzen wir nach \Go{or-1-s85}{§. 85} hinzu --- welches auch der Zeitpunkt sein mag, auf welchen sich die zur Bestimmung von \(F\) angewendeten Geschwindigkeiten beziehen. Die Ebene von \(F\), oder vielmehr die Reihe von Parallelebenen, in deren jeder \(F\) liegen kann, wird deshalb \Sp{die unveränderliche Ebene des Systems} genannt.

\SecKey{1-s89}§. 89. Ruht der Schwerpunkt nicht und bewegt sich daher geradlinig und gleichförmig, so ändert sich bei Annahme eines anderen \(O\) im Allgemeinen auch die Lage und Grösse des darauf bezogenen Hauptmoments \(F\). Indessen lässt sich auch in diesem Falle eine von \(O\) unabhängige unveränderliche Ebene leicht angeben. Denn da ein System mit fortrückendem Schwerpunkte in Bezug auf einen Raum, der nach derselben Richtung und mit derselben Geschwindigkeit fortrückt, als ein System mit ruhendem Schwerpunkte angesehen werden kann, so wird von den Momenten eines Systems der ersteren Art alles Das gelten, was so eben von den Momenten eines Systems der letzteren Art gezeigt worden, dafern man nur jene Momente auf Ebenen bezieht, welche, sich parallel bleibend, so fortrücken, dass jeder ihrer Punkte dieselbe Bewegung wie der Schwerpunkt hat, oder, was dasselbe ist: wenn man statt der wahren Bewegungen der Körper ihre relativen in Bezug auf den Schwerpunkt in Rechnung nimmt.

Bei einem System von nur zwei Körpern ist hiernach die durch den Schwerpunkt gelegte und von ihm parallel fortgeführte Ebene, in welcher sich die zwei Körper selbst bewegen (\Go{or-1-s81}{§. 81}), als die unveränderliche Ebene zu betrachten.

Da bei unserem Sonnensystem von Einwirkungen fremder Sonnen auf dasselbe, bis jetzt wenigstens, keine Spur sich gezeigt hat, so muss sich auch bei ihm eine unveränderliche Ebene nachweisen \NFolio{MB4}{146}lassen, also eine Ebene, die sich immerfort parallel bleibt, während die Ebenen, in denen sich die Planeten und Kometen um die Sonne und die Monde um ihre Planeten bewegen, zufolge der gegenseitigen Störungen aller dieser Körper, stets, wenn auch nur sehr langsam, ihre Lage ändern. Da man die Lage dieser Ebene zu jeder Zeit verhältnissmässig leicht wieder finden kann, so eignet sie sich ganz besonders zu einer Grundebene, auf welche man die Bahnebenen jener Körper bezieht und die allmählichen Aenderungen derselben bestimmt.

In Bezug auf die Lage, welche die Ekliptik zu Anfange des Jahres 1750 hatte, ist die vom damaligen Frühlingsäquinoctium an gerechnete Länge des aufsteigenden Knotens der unveränderlichen Ebene \(=102^{\circ}\,57'\,30''\) und die Neigung derselben \(=1^{\circ}\,35'\,31''\). (\Sp{Laplace} \emph{Mécanique céleste}, Tome III, pag. 163.)\Fn{Bekannt ist die Controverse, welche sich an die \Sp{Laplace}'sche Bestimmung der invariabeln Ebene unseres Sonnensystems geknüpft hat, nachdem \Sp{Poinsot} im Jahre 1828 darauf aufmerksam machte, dass streng genommen auch die bei der Bewegung der Satelliten um ihre Hauptplaneten, so wie die infolge der Rotationsbewegung der Himmelskörper um ihre eigenen Axen beschriebenen Flächen, bei der Bestimmung der invariabeln Ebene mit in Rechnung gezogen werden müssen. Vergl. z. B. im Anhange zu \Sp{Poinsot's} Statik, dessen \emph{Théorie et détermination de l'équateur du système solaire} (\emph{Éléments de Statique}, 9. édit. 1848, p. 381--420). A. d. H.}

\SecKey{1-s90}§. 90. Um von unserem Sonnensystem und überhaupt von einem System sich anziehender Körper, deren Schwerpunkt fortrückt, die unveränderliche Ebene zu finden, hätte man nach dem Obigen vor Allem die Bewegung des Schwerpunkts zu bestimmen, indem auf diesen die Bewegungen der Körper bezogen werden müssen. Es lässt sich aber dem Ausdrucke für das Moment noch eine andere Form geben, bei welcher wir der Bestimmung des Schwerpunktes ganz überhoben sind.

Bedeuten wiederum \(A_0A_1\), \(B_0B_1\), \(C_0C_1\), \(\ldots\) die auf die Ebene selbst, für welche das Moment gesucht wird, projicirten Geschwindigkeiten der Massen \(a\), \(b\), \(c\), \(\ldots\) zu einer gewissen Zeit, so ist das Moment für den Punkt \(O\) der Ebene:
\[M=a.OA_0A_1+b.OB_0B_1+c.OC_0C_1+\ldots.\]

Setzen wir nun zuerst den Fall, dass der Schwerpunkt des Systems ruhe, so ist \(M\) unabhängig von \(O\), und daher auch, wenn wir \(O\) nach und nach mit \(A_0\), \(B_0\), \(C_0\), \(\ldots\) zusammenfallen lassen:
\NFolio{MB4}{147}\[\begin{aligned} M &= b.A_0B_0B_1+c.A_0C_0C_1+\ldots, \\ M &= a.B_0A_0A_1+c.B_0C_0C_1+\ldots, \\ M &= a.C_0A_0A_1+b.C_0B_0B_1+\ldots, \end{aligned}\]
u. s. w., weil die Dreiecke \(A_0A_0A_1\), \(B_0B_0B_1\), \(\ldots\) Null sind. Man multiplicire diese Gleichungen der Reihe nach mit \(a\), \(b\), \(c\), \(\ldots\) und addire sie hierauf, so kommt:
\[\begin{gathered} (a+b+c+\ldots)M=ab(A_0B_0B_1+B_0A_0A_1)+ \\ +ac(A_0C_0C_1+C_0A_0A_1)+bc(B_0C_0C_1+C_0B_0B_1)+\ldots \end{gathered}\]

Es ist aber, wenn man \(A_0Q\equiv A_1B_1\) (\Go{or-fig-MB4_147.33}{Fig. 33}) macht, \(A_0A_1B_1Q\) ein Parallelogramm, und daher (\Go{or-1-s37}{§. 37}, Anmerk.)
\[B_0A_0B_1=B_0A_0Q+B_0A_0A_1,\]
oder was dasselbe ist:
\[A_0B_0Q=A_0B_0B_1+B_0A_0A_1,\]
d. i. gleich der in der voranstehenden Gleichung mit \(ab\) multiplicirten Fläche. Weil nach dieser Construction \(B_0Q\) die auf die Ebene projicirte Geschwindigkeit von \(B\) ist, wenn \(A\) ruhend und die Bewegung von \(B\) gegen \(A\) unverändert angenommen wird (vergl. \Go{or-1-s81}{§. 81}), so ist diese Fläche \(A_0B_0Q\) die unter denselben Bedingungen statthabende, auf die Ebene projicirte Flächengeschwindigkeit des Radius \(AB\). Aehnliches gilt von den übrigen Gliedern auf der rechten Seite der Gleichung, und wir erhalten somit für den Fall, wenn der Schwerpunkt ruht, zur Berechnung des Moments des Systems in Bezug auf eine gegebene Ebene die nachstehende Regel:

\Figs{\OneFig{MB4_147.33}{33}}
\emph{Man verbinde je zwei Körper des Systems durch einen Radius, bestimme die Flächengeschwindigkeit desselben, indem man bei unveränderter relativer Bewegung der beiden Körper den einen ruhend annimmt, und multiplicire diese Flächengeschwindigkeit mit dem Producte aus den Massen der beiden Körper. Die Summe der Projectionen dieser multiplicirten Flächen auf die gegebene Ebene, dividirt durch die Summe aller Massen, giebt das gesuchte Moment.}

\emph{Die aus den multiplicirten Flächen zusammengesetzte Fläche aber} (\Go{or-1-s88}{§. 88}) \emph{wird, nachdem sie noch durch die Summe der Massen dividirt worden, das Hauptmoment, und die Ebene, in welcher sie liegt, die unveränderliche Ebene des Systems sein.}

Bewegt sich der Schwerpunkt, so gelten dieselben Vorschriften \NFolio{MB4}{148}unter der Voraussetzung, dass die Ebene, auf welche projicirt wird, und so auch die Ebene des Hauptmoments, sich parallel bleibend, mit dem Schwerpunkte fortrückt, und man erhält folglich das in \Go{or-1-s89}{§. 89} Gesuchte --- aus dem Grunde, weil bei diesen Vorschriften bloss die relativen Bewegungen der Körper in Rechnung kommen, und die absolute Bewegung des Schwerpunktes ausser allem Betracht bleibt.

\Head{\HeadMark{1-h646}{III. Das Princip der Erhaltung der lebendigen Kräfte}III. Das Princip der Erhaltung der lebendigen Kräfte.}
\SecKey{1-s91}§. 91. Unter der \Sp{lebendigen Kraft} eines sich bewegenden Körpers versteht man das Product seiner Masse in das Quadrat seiner Geschwindigkeit. Bei einem System von Körpern, auf welche keine anderen Kräfte als ihre gegenseitige Anziehung wirken, und wo diese Anziehung je zweier Körper eine Function ihrer gegenseitigen Entfernung ist, besteht nun das in der Ueberschrift genannte Princip darin, dass sich immer eine gewisse von den Massen und den gegenseitigen Entfernungen der Körper abhängige Function angeben lässt, von welcher die Summe aller lebendigen Kräfte des Systems, oder kürzer, von welcher die lebendige Kraft des Systems selbst, stets um dieselbe Grösse verschieden ist; dass also, wenn man die Massen der Körper und ihre gegenseitige Lage in irgend zwei Zeitpunkten kennt, man damit ohne Weiteres den Unterschied der Werthe der lebendigen Kraft des Systems in dem einen und dem anderen Zeitpunkte zu bestimmen im Stande ist.

Da von diesem Princip in der Folge kein Gebrauch gemacht werden wird, obschon es bei tiefer in die Mechanik des Himmels eingehenden Untersuchungen grossen Nutzen zu leisten vermag, so will ich es hier bloss für ein System zweier nach dem Newton'schen Gesetze sich anziehender Körper \(A\) und \(B\), deren Massen \(a\) und \(b\) seien, beweisen.

Seien (\Go{or-fig-MB4_147.33}{Fig. 33}*) \(A_0A_1\) und \(B_0B_1\) die Wege von \(A\) und \(B\) während des Zeitelements \(T_0T_1\). Nun ist \(A_0B_0\) gleich der Summe der Projectionen von \(A_0A_1\), \(A_1B_1\) und \(B_1B_0\) auf \(A_0B_0\). Setzt man daher
\[\cos B_0A_0A_1=P,\quad \cos A_0B_0B_1=Q,\]
und bemerkt, dass der Cosinus des Winkels von \(A_1B_1\) mit \(A_0B_0\), wegen der unendlichen Kleinheit des letzteren, gleich \(1\) ist, so hat man:
\[A_0B_0=P.A_0A_1+A_1B_1+Q.B_0B_1.\]

\Figs{\OneFig{MB4_148.33*}{33*}}
\NFolio{MB4}{149}Man setze noch \(A_0B_0=r\), die Geschwindigkeiten von \(A\) und \(B\) zur Zeit \(T_0\) gleich \(v\) und \(w\), und \(m.T_0T_1=1\) (\Go{or-1-s10}{§. 10}), so ist
\[m.A_0A_1=v,\quad m.B_0B_1=w,\]
und
\[m(A_1B_1-A_0A_0\Sic{19})=r',\]
gleich der Geschwindigkeit mit welcher \(r\) seine Länge ändert. Die vorige Gleichung wird damit
\[\EqKey{or-eq-651-1}Pv+Qw=-r'.\tag{1}\]

Die Kraft, mit welcher \(a\) von \(b\) angezogen wird, ist gleich \(Kb:rr\); folglich die nach \(A_0B_0\Sic{20}\) gerichtete Tangentialkraft \(=KPb:rr\). Letztere ist aber auch der Kraft bei einer geradlinigen Bewegung gleich, deren Geschwindigkeit sich nach demselben Gesetze, wie bei der krummlinigen, ändert (\Go{or-1-s23}{§. 23}, \emph{c}), also gleich \(v'\) (\Go{or-1-s21}{§. 21}), folglich
\[\EqKey{or-eq-652-2}\frac{PKb}{rr}=v',\tag{2}\]
und eben so
\[\EqKey{or-eq-652-3}\frac{QKa}{rr}=w',\tag{3}\]
gleich der auf \(B\) wirkenden Tangentialkraft.

Man multiplicire \Go{or-eq-652-2}{(2)} mit \(av\), \Go{or-eq-652-3}{(3)} mit \(bw\), und addire hierauf diese Gleichungen, so kommt in Verbindung mit \Go{or-eq-651-1}{(1)}:
\[avv'+bww'+Kab\frac{r'}{rr}=0.\]

Die linke Seite dieser Gleichung ist aber (\Go{or-1-s11}{§. 11}) die Geschwindigkeit von
\[\frac{1}{2}avv+\frac{1}{2}bww-K\frac{ab}{r},\]
und diese Geschwindigkeit, infolge derselben Gleichung, gleich Null; mithin
\[\EqKey{or-eq-654-4}avv+bww-2K\frac{ab}{r}=\text{ einer unveränderlichen Grösse;}\tag{4}\]
d. h. die lebendige Kraft des Systems ist von der Function \(2Kab:r\) stets um dieselbe Grösse verschieden.

\Sp{Zusätze}. \emph{a}) Ruht der Schwerpunkt des Systems, so haben \(v\) und \(w\) entgegengesetzte Richtungen, und es ist \(av=bw\) (\Go{or-1-s77}{§. 77}); die Geschwindigkeit des einen Körpers gegen den anderen ist aber gleich \(v+w\), welche \(u\) heisse. Es folgt hieraus
\[v=\frac{b}{a+b}u\text{ und }w=\frac{a}{a+b}u,\]
womit \Go{or-eq-654-4}{(4)} in
\NFolio{MB4}{150}\[uu-2K\frac{a+b}{r}=\text{ einer constanten Grösse}\]
übergeht. Da in dieser Gleichung keine die absoluten Bewegungen der beiden Körper betreffenden Grössen vorkommen, so muss sie auch für den Fall gelten, wenn der Schwerpunkt sich bewegt. Sie ist übrigens mit der schon in \Go{or-1-s52}{§. 52} gefundenen Gleichung \Go{or-eq-408-11}{(11)} identisch, indem (\Go{or-1-s44}{§. 44} u. \Go{or-1-s65}{§. 65}) das dortige
\[k^{2}=a^{3}n^{2}=K(M+m)\]
ist. Die constante Grösse in der hier erhaltenen Gleichung ist nach \Go{or-1-s52}{§. 52} gleich \(-K(a+b)\), dividirt durch die halbe grosse Axe des Kegelschnitts, welchen der eine Körper um den anderen beschreibt.

\emph{b}) Durch Betrachtungen, die ganz auf denselben Gründen, wie die vorigen, beruhen, findet man die lebendige Kraft eines Systems von drei oder mehreren, nach dem Newton'schen Gesetze sich anziehenden Körpern \(A\), \(B\), \(C\), \(\ldots\), deren Massen gleich \(a\), \(b\), \(c\), \(\ldots\) sind,
\[=2K\left(\frac{a.b}{AB}+\frac{a.c}{AC}+\frac{b.c}{BC}+\ldots\right)+\text{ einer constanten Grösse.}\]

\emph{c}) Von einem beliebigen Punkte \(\mathrm{O}\) ausgehend, mache man \(\mathrm{OA}\), \(\mathrm{OB}\), \(\mathrm{OC}\), \(\ldots\) \(\equiv\) den Geschwindigkeiten von \(A\), \(B\), \(C\), \(\ldots\) und \(\mathrm{OS}\equiv\) der Geschwindigkeit des Schwerpunktes \(S\) von \(A\), \(B\), \(C\), \(\ldots\), so ist nach \Go{or-1-s79}{§. 97}\Sic{21} \((a+b+c+\ldots)\mathrm{OS}\) aus \(a.\mathrm{OA}\), \(b.\mathrm{OB}\), \(c.\mathrm{OC}\), \(\ldots\) zusammengesetzt, also (\Go{or-1-s74}{§. 74})
\[\begin{aligned} (a+b+\ldots)\mathrm{OS} &\equiv a.\mathrm{OA}+b.\mathrm{OB}+\ldots \\ &\equiv a(\mathrm{OS}+\mathrm{SA})+b(\mathrm{OS}+\mathrm{SB})+\ldots, \end{aligned}\]
folglich
\[0\equiv a.\mathrm{SA}+b.\mathrm{SB}+\ldots;\]
d. h. \(\mathrm{S}\) ist der Schwerpunkt der in \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\ldots\) befindlichen Massen \(a\), \(b\), \(c\), \(\ldots\) (\Go{or-1-s78}{§. 78}, Zusatz).

Nach einem bekannten Satze in der Lehre vom Schwerpunkte ist aber, wo auch der Punkt \(\mathrm{O}\) angenommen werden mag:
\[\EqKey{or-eq-658-alpha}\begin{aligned} a.\mathrm{OA}^{2}+b.\mathrm{OB}^{2}+\ldots &= (a+b+\ldots)\mathrm{OS}^{2} \\ &+a.\mathrm{SA}^{2}+b.\mathrm{SB}^{2}+\ldots \end{aligned}\tag{\(\alpha\)}\]

Lässt man hierin \(\mathrm{O}\) nach und nach mit \(\mathrm{A}\), \(\mathrm{B}\), \(\ldots\) zusammenfallen, multiplicirt die dadurch entstehenden Gleichungen resp. mit \(a\), \(b\), \(\ldots\), addirt sie alsdann, dividirt mit \(2\) und setzt
\[\EqKey{or-eq-659-beta}\frac{ab.\mathrm{AB}^{2}+ac.\mathrm{AC}^{2}+bc.\mathrm{BC}^{2}+\ldots}{a+b+c+\ldots}=\mathrm{L},\tag{\(\beta\)}\]
so kommt:
\NFolio{MB4}{151}\[\mathrm{L}=a.\mathrm{SA}^{2}+b.\mathrm{SB}^{2}+c.\mathrm{SC}^{2}+\ldots,\]
und hieraus in Verbindung mit \Go{or-eq-658-alpha}{(\(\alpha\))}:
\[a.\mathrm{OA}^{2}+b.\mathrm{OB}^{2}+\ldots=(a+b+\ldots)\mathrm{OS}^{2}+\mathrm{L}.\]

Der gemachten Construction gemäss ist nun die linke Seite dieser Gleichung gleich der lebendigen Kraft des Systems der Körper \(A\), \(B\), \(C\), \(\ldots\); die auf der rechten Seite in \(\mathrm{L}\), zufolge von \Go{or-eq-659-beta}{(\(\beta\))}, enthaltenen Linien \(\mathrm{AB}\), \(\mathrm{AC}\), \(\mathrm{BC}\), \(\ldots\) drücken aber die relativen Geschwindigkeiten von \(B\) gegen \(A\), von \(C\) gegen \(A\), von \(C\) gegen \(B\), \(\ldots\) aus, und man sieht somit, wie die lebendige Kraft eines Systems durch die Geschwindigkeit \(\mathrm{OS}\) seines Schwerpunktes, und durch die Geschwindigkeiten, welche die Körper des Systems gegen einander haben, dargestellt werden kann.

Bei einem System nach dem Newton'schen Gesetze sich anziehender Körper ist hiernach
\[\begin{gathered} \frac{ab.\mathrm{AB}^{2}+ac.\mathrm{AC}^{2}+bc.\mathrm{BC}^{2}+\ldots}{a+b+c+\ldots}=2K\left(\frac{ab}{AB}+\frac{ac}{AC}+\frac{bc}{BC}+\ldots\right) \\ +\text{ einer constanten Grösse,} \end{gathered}\]
indem wegen der gegenseitigen Anziehung die Linie \(\mathrm{OS}\) constant ist, und folglich das Glied \((a+b+\ldots)\mathrm{OS}^{2}\) mit der zu Ende gesetzten constanten Grösse zusammenfliesst.

\Needspace{13\baselineskip}
\NFolio{MB4}{153}\Head{\HeadMark{1-h662}{Dritter Abschnitt. Von den Störungen des Mondes durch die Sonne}Dritter Abschnitt.\NL Von den Störungen des Mondes durch die Sonne.}
\ShortRule
\NFolio{MB4}{155}\Head{\HeadMark{1-h664}{Erstes Kapitel. Das Problem der drei Körper}Erstes Kapitel.\NL Das Problem der drei Körper.}
\SecKey{1-s92}§. 92. Das Hauptgeschäft der auf den Himmel angewendeten Mechanik besteht darin, die kleinen Abweichungen oder \Sp{Störungen} zu bestimmen, welche in dem ohne solche Abweichungen elliptischen Laufe der Planeten um die Sonne, und der Trabanten um ihre Hauptplaneten, dadurch entstehen müssen, dass jeder dieser Körper nicht bloss von demjenigen, um welchen er sich bewegt, sondern immer zugleich von allen übrigen Körpern angezogen wird. Eine vollständige Lösung dieser verwickelten Aufgabe ist bei dem gegenwärtigen Zustande der Analysis schlechthin unmöglich. Indessen hat man zum praktischen Bedarf vollkommen hinreichende Methoden gefunden, welche die Aufgabe durch Näherung lösen. Die Möglichkeit einer solchen Näherung ist hauptsächlich darin begründet, dass die Kräfte, durch welche die rein elliptische Bewegung eines Planeten um die Sonne oder eines Trabanten um seinen Planeten gestört wird, theils wegen der Kleinheit der Massen der störenden Körper gegen die Masse der Sonne oder des Hauptplaneten, theils wegen der sehr grossen Entfernung jener Körper, immer nur sehr gering gegen die Kräfte sind, welche die elliptischen Bewegungen selbst erzeugen. Auch wird die genäherte Lösung der Aufgabe dadurch noch besonders begünstigt, dass die Bahnen, in denen sich die Planeten und ihre Trabanten bewegen, von der Kreisform nur wenig abweichen, und dass die Ebenen dieser Bahnen nur kleine Winkel mit einander machen.

\SecKey{1-s93}§. 93. Bei jeder die Störungen betreffenden Aufgabe kommen demnach gleichzeitig zum wenigsten drei Körper in Betracht: ein Hauptkörper \(S\), ein ihn umkreisender Körper \(P\) und ein diese Bewegung störender Körper \(P'\).

\NFolio{MB4}{156}Sind bloss zwei Körper, \(S\) und \(P\), vorhanden, welche sich nach dem Newton'schen Gesetze anziehen, so beschreibt \(P\) um \(S\) einen Kegelschnitt, dessen einen Brennpunkt \(S\) einnimmt, und der Radius Vector \(SP\) überstreicht den Zeiten proportionale Flächen. Durch das Hinzukommen des dritten Körpers \(P'\), welcher die beiden ersteren nach demselben Gesetz anzieht, wird aber die Bewegung von \(P\) um \(S\) gestört, so dass die Bahn von \(P\) um \(S\) nicht mehr ein vollkommener Kegelschnitt ist, und auch die vom Radius \(SP\) beschriebene Fläche nicht mehr genau der Zeit proportional zunimmt. Die Aufgabe, welche diese nur von Einem Körper hervorgebrachten Störungen zu entwickeln verlangt, heisst \Sp{das Problem der drei Körper}. Aber auch hiervon ist die Auflösung noch mit solchen Schwierigkeiten verknüpft, dass man sich dabei nur mit Näherungsmethoden begnügen muss.

\SecKey{1-s94}§. 94. Den Anfang der hierzu nöthigen Untersuchungen macht eine nähere Bestimmung der dabei thätigen Kräfte. Man setze die Massen der Körper \(S\), \(P\), \(P'\) resp. gleich \(M\), \(m\), \(m'\); seien ferner die Entfernungen
\[SP=r,\quad SP'=r',\quad PP'=\varrho,\]
wobei \(S\), \(P\), \(P'\) nur die Mittelpunkte der dadurch ausgedrückten Körper bedeuten; endlich sei \(K\) die Kraft, mit welcher ein Körper, dessen Masse \(=1\), einen anderen in einer Entfernung \(=1\) von ihm befindlichen Körper anzieht. Alsdann wirken nach dem Gesetze der allgemeinen Schwere und nach dem Satze von sich anziehenden Kugeln (\Go{or-1-s71}{§. 71}, \emph{c})
\[\begin{aligned} &\text{auf }S\text{ die Kräfte }\frac{Km}{r^{2}}\text{ und }\frac{Km'}{r'^{2}}\text{ nach }SP\text{ und }SP', \\ &\text{auf }P\text{ die Kräfte }\frac{KM}{r^{2}}\text{ und }\frac{Km'}{\varrho^{2}}\text{ nach }PS\text{ und }PP', \\ &\text{auf }P'\text{ die Kräfte }\frac{KM}{r'^{2}}\text{ und }\frac{Km}{\varrho^{2}}\text{ nach }P'S\text{ und }P'P. \end{aligned}\]

Da es sich aber nicht um die absoluten Bewegungen von \(S\), \(P\) und \(P'\), sondern nur um die relativen, und zwar von \(P\) und \(P'\) um \(S\), handelt, so wollen wir uns den Körper \(S\) ruhend vorstellen und demgemäss die auf ihn wirkenden Kräfte nach entgegengesetzten Richtungen auf \(P\) und \(P'\) übertragen (\Go{or-1-s24}{§. 24}, \emph{a}). Auf \(P\) wirken alsdann ausser den zwei nach \(PS\) und \(PP'\) gerichteten Kräften \(KM:r^{2}\) und \(Km':\varrho^{2}\) noch die zwei Kräfte \(Km:r^{2}\) und \(Km':r'^{2}\) nach \(PS\) und nach einer mit \(P'S\) parallelen Richtung, d. i. die drei Kräfte
\NFolio{MB4}{157}\[\frac{K(M+m)}{r^{2}},\quad \frac{Km'}{\varrho^{2}}\text{ und }\frac{Km'}{r'^{2}}\text{ nach }PS,\quad PP'\text{ und parallel mit }P'S,\]
und eben so auf \(P'\) die drei Kräfte
\[\frac{K(M+m')}{r'^{2}},\quad \frac{Km}{\varrho^{2}}\text{ und }\frac{Km}{r^{2}}\text{ nach }P'S,\quad P'P\text{ und parallel mit }PS.\]

Unsere Aufgabe ist hiermit darauf zurückgebracht, die von den drei auf \(P\) wirkenden Kräften erzeugte Bewegung dieses Körpers um den als ruhend zu betrachtenden Körper \(S\) zu bestimmen.

Offenbar wird hierzu die Bewegung von \(P'\) als bekannt vorausgesetzt, zu deren Bestimmung aber aus gleichem Grunde die Kenntniss der Bewegung von \(P\) erforderlich ist. Da aber die Wirkungen von \(P'\) auf \(P\) oder die Störungen, welche \(P'\) in dem Laufe von \(P\) hervorbringt, verhältnissmässig nur schwach sind, so hat man die Bewegung von \(P'\) nicht mit der äussersten Schärfe zu wissen nöthig. Insbesondere können daher die von \(P\) in der Bewegung von \(P'\) erzeugten Störungen, wenigstens bei einer ersten Annäherung, häufig aber gänzlich, ohne Furcht eines für die Beobachtungen merkbaren Fehlers, vernachlässigt werden. Man kann folglich die Bewegung von \(P'\), als allein durch die Kraft \(K(M+m'):r'^{2}\) bewirkt, d. i. als eine rein elliptische um \(S\) ansehen.

\SecKey{1-s95}§. 95. Es kommt nunmehr darauf an, aus den drei vorhin gefundenen auf \(P\) wirkenden Kräften die Bewegung von \(P\), oder vielmehr die Störungen zu bestimmen, welche die zweite und dritte dieser Kräfte in der, von der ersten ungleich stärkeren Kraft erzeugten, elliptischen Bewegung von \(P\) hervorbringen. Die Mittel hierzu liegen in den in \Go{or-1-s34}{§§. 34}, \Go{or-1-s36}{36} u. \Go{or-1-s38}{38} erhaltenen allgemeinen Relationen zwischen Bewegungen und den sie bewirkenden Kräften. Zu dem Ende haben wir zuerst die gedachten drei Kräfte in drei andere \(T\), \(V\), \(W\) umzuwandeln, von denen \(T\) in der Richtung des Radius Vector \(SP\), \(V\) normal auf dem Radius in der Ebene, in welcher sich \(P\) um \(S\) bewegt, und \(W\) normal auf dieser Ebene wirkt. Die erste dieser Kräfte, \(T\), ist positiv, wenn sie \(P\) von \(S\) zu entfernen sucht; die zweite \(V\) ist es, wenn sie in der Ebene nach derselben Seite von \(PS\) hin gerichtet ist, nach welcher sich \(P\) bewegt; die dritte \(W\) sei es, wenn sie \(P\) über die nördliche Seite der Ebene zu erheben strebt.

Von den oben erhaltenen drei Kräften \(K(M+m):r^{2}\), etc. ist hiernach die erste ein Theil von \(T\). Man fälle ferner von \(P'\) auf die Ebene der Bewegung ein Perpendikel \(P'Q\) (\Go{or-fig-MB4_158.34}{Fig. 34}) und von \(Q\) auf \(SP\) ein Perpendikel \(QR\), so zerlegt sich die zweite nach \(PP'\) \NFolio{MB4}{158}gerichtete Kraft \(Km':\varrho^{2}\) in drei nach \(PR\), \(RQ\), \(QP'\) gerichtete und daher resp. zu \(T\), \(V\), \(W\) gehörige Kräfte
\[\frac{Km'}{\varrho^{2}}\cdot\frac{PR}{\varrho},\quad \frac{Km'}{\varrho^{2}}\cdot\frac{RQ}{\varrho},\quad \frac{Km'}{\varrho^{2}}\cdot\frac{QP'}{\varrho}.\]

Eben so zerfällt die dritte nach \(P'S\) gerichtete Kraft \(Km':r'^{2}\), oder die nach \(SP'\) gerichtete Kraft \(-Km':r'^{2}\), in die drei Kräfte
\[-\frac{Km'}{r'^{2}}\cdot\frac{SR}{r'},\quad -\frac{Km'}{r'^{2}}\cdot\frac{RQ}{r'},\quad -\frac{Km'}{r'^{2}}\cdot\frac{QP'}{r'},\]
welche die Richtungen \(SR\), \(RQ\), \(QP'\) haben und mithin gleichfalls Theile von \(T\), \(V\), \(W\) sind. Es ist demnach vollständig:
\[\begin{aligned} T &= -\frac{K(M+m)}{r^{2}}+\frac{Km'}{\varrho^{3}}\cdot PR \\ &\quad -\frac{Km'}{r'^{3}}\cdot SR, \\ V &= \frac{Km'}{\varrho^{3}}\cdot RQ-\frac{Km'}{r'^{3}}\cdot RQ, \\ W &= \frac{Km'}{\varrho^{3}}\cdot QP'-\frac{Km'}{r'^{3}}\cdot QP'. \end{aligned}\]

\Figs{\OneFig{MB4_158.34}{34}}
Sei nun \(SO\) die Linie, von welcher an in der Ebene der Bewegung von \(P\), die Längen gerechnet werden (\Go{or-1-s45}{§. 45}). Man setze die Winkel \(OSP\), \(OSQ\), als die Längen von \(P\), \(P'\), resp. gleich \(l\), \(l'\), also \(PSQ=l'-l\), und noch den Winkel \(QSP'\), als die Breite von \(P'\), gleich \(b'\). Hiermit wird
\[\begin{aligned} QP' &= r'\sin b',\quad SQ=r'\cos b', \\ RQ &= SQ\sin(l'-l)=-r'\cos b'\sin(l-l'), \\ SR &= SQ\cos(l'-l)=r'\cos b'\cos(l-l'), \\ PR &= r'\cos b'\cos(l-l')-r, \end{aligned}\]
und die Werthe von \(T\), \(V\), \(W\) gehen damit über in
\[\begin{aligned} T &= -\frac{K(M+m)}{r^{2}}+Km'\left(\frac{1}{\varrho^{3}}-\frac{1}{r'^{3}}\right)r'\cos b'\cos(l-l')-\frac{Km'}{\varrho^{3}}r, \\ V &= -Km'\left(\frac{1}{\varrho^{3}}-\frac{1}{r'^{3}}\right)r'\cos b'\sin(l-l'), \\ W &= Km'\left(\frac{1}{\varrho^{3}}-\frac{1}{r'^{3}}\right)r'\sin b'. \end{aligned}\]

Wie man sieht, ist es das erste Glied der Kraft \(T\), welches die rein elliptische Bewegung erzeugt, während durch die zwei übrigen \NFolio{MB4}{159}Glieder von \(T\), so wie durch die Kräfte \(V\) und \(W\), weil sie insgesammt \(m'\) zum Factor haben, die Störungen hervorgebracht werden, und zwar durch \(T\) und \(V\) in Verbindung die Störungen des Radius Vector und der Länge, durch \(W\) aber die Störungen der Breite.

\SecKey{1-s96}§. 96. Da durch \(r\) und \(l\) der Ort von \(P\) und durch \(r'\), \(l'\), \(b'\) der Ort von \(P'\) bestimmt ist, so wird durch diese Grössen auch der gegenseitige Abstand von \(P\) und \(P'\) bestimmt sein. In der That hat man
\[\varrho^{2}=PQ^{2}+QP'^{2}=PR^{2}+RQ^{2}+QP'^{2},\]
und wenn man für \(PR\), \(RQ\), \(QP'\) ihre vorhin bemerkten Werthe setzt, nach gehöriger Reduction:
\[\varrho=\sqrt{[r^{2}-2rr'\cos b'\cos(l-l')+r'^{2}]}.\]

Dieser Ausdruck für \(\varrho\) ist demnach in den Formeln für \(T\), \(V\), \(W\) noch zu substituiren, ehe man mit ihnen weitere Rechnungen anstellt.

Ferner werde hier noch bemerkt, dass der in \(T\), \(V\), \(W\) und \(\varrho\) vorkommende Cosinus von \(b'\) in dem Folgenden stets gleich \(1\) gesetzt werden wird. Wegen der Kleinheit der gegenseitigen Neigungen der Bahnen werden wir nämlich bei Berechnung der Störungen bloss die ersten Potenzen der Neigungen berücksichtigen. Es ist aber der grösstmögliche Werth von \(b'\) gleich der Neigung \(\iota\) der Bahn von \(P'\) gegen die Bahn von \(P\), also auch der grösstmögliche Werth von \(1-\cos b'\) gleich
\[1-\cos\iota=2\sin\frac{1}{2}\iota^{2}<\frac{1}{2}\iota^{2};\]
folglich u. s. w.

Indem man aber das Quadrat der Neigung vernachlässigt und damit \(\cos b'=1\) setzt, werden \(T\) und \(V\) von der Neigung offenbar ganz unabhängig; mithin auch die durch \(T\) und \(V\) bewirkten Störungen des Radius Vector und der Länge; d. h. bei Berechnung dieser Störungen kann man ohne merklichen Fehler die schon an sich wenig gegen einander geneigten Bahnebenen des störenden und des gestörten Körpers als zusammenfallend betrachten.

Anders verhält es sich mit den durch \(W\) erzeugten Störungen der Breite. Denn weil \(W\) den Factor \(\sin b'\) enthält, so sind diese schon von der ersten Potenz der Neigung abhängig.

\SecKey{1-s97}§. 97. Die Ausdrücke für \(T\), \(V\) und \(W\), wie sie nach der Substitution des Werthes für \(\varrho\) hervorgehen, lassen sich in dieser Gestalt \NFolio{MB4}{160}zur Bestimmung der Störungen noch nicht unmittelbar anwenden, sondern müssen deshalb auf zweckdienliche Weise umgeformt werden. Diese Umformung ist aber eines der mühevollsten Geschäfte bei der ganzen Störungsrechnung, selbst wenn man mit einer ersten Annäherung sich begnügen will. Nur die Berechnung der Störungen, welche der Mond bei seiner Bewegung um die Erde von der Sonne erleidet, bedarf jener mühevollen Entwickelung nicht, sobald man nämlich bei einer ersten Näherung stehen bleibt. Denn im Gegentheil erfordert die Berechnung der Mondsstörungen, wenn sie mit einer den Beobachtungen genügenden Genauigkeit verlangt werden, ungleich mehr Arbeit und Umsicht, als irgend eine andere Störungsrechnung.

Wegen dieser Leichtigkeit der Entwickelung von \(T\), \(V\) und \(W\) bei der Mondstheorie, wenn man bloss die ersten Glieder beibehält, und weil die hiermit sich ergebenden Mondsstörungen so beträchtlich sind, dass sie schon von den älteren Astronomen wahrgenommen wurden, und daher noch ein historisches Interesse haben: aus diesen Gründen wollen wir auch gegenwärtig, um uns von den Störungsrechnungen zuerst einen übersichtlichen Begriff zu verschaffen, mit der Mondstheorie den Anfang machen.

\ShortRule
\Head{\HeadMark{1-h686}{Zweites Kapitel. Von den Kräften, durch welche die Bewegung des Mondes um die Erde gestört wird}Zweites Kapitel.\NL Von den Kräften, durch welche die Bewegung des Mondes um die Erde gestört wird.}
\SecKey{1-s98}§. 98. Bei den Störungen, welche die Sonne im Laufe des Mondes um die Erde hervorbringt\Fn{Die Störungen, welche der Mond von den Planeten erleidet, sind höchst unbedeutend. Nach \Sp{Damoiseau's} Mondstafeln kann die Störung der Länge des Mondes durch Venus, als denjenigen Planeten, welcher ihm am nächsten kommen kann, nur bis auf \(1''3\) und die Störung durch Jupiter, als den massenreichsten Planeten, nur bis auf \(0''8\) steigen. [In \Sp{Hansen's} Mondtafeln finden sich noch zwei von der Venus herrührende Störungsglieder sehr langer Periode, welche bis \(15''\) resp. \(21''\) steigen, doch ist der letztere Coefficient nur empirisch bestimmt worden. Siehe die Einleitung zu \Sp{Hansen's} „\emph{Darlegung der theoretischen Berechnung der in den Mondtafeln angewandten Störungen}“, 1. Abhandlung. S. 99. A. d. H.]}, tritt der eigenthümliche Fall ein, dass die Masse der Sonne, als des störenden Körpers, mehr als \NFolio{MB4}{161}\(300000\)-mal grösser ist als die Masse der Erde (\Go{or-1-s66}{§. 66}), welche die Stelle des Hauptkörpers einnimmt, während bei den Planetenstörungen die Masse der Sonne, als des Hauptkörpers, die Masse des störenden Planeten bei weitem überwiegt. Weil aber die Sonne gegen \(400\)-mal weiter, als der Mond, von der Erde entfernt ist und sie folglich auf Erde und Mond nahe mit gleicher Kraft wirkt, so sieht man schon im Voraus, dass die zu entwickelnden Störungen, als welche nur in dem Unterschiede jener Wirkungen bestehen, der Grösse der störenden Masse ungeachtet, doch nicht allzu bedeutend sein können. Die nachfolgende Rechnung wird dieses bestätigen.

\SecKey{1-s99}§. 99. Zu diesem Ende haben wir zunächst die im Vorigen für das Problem der drei Körper hergeleiteten allgemeinen Formeln dem gegenwärtigen Falle anzupassen. Sie gründeten sich auf die Voraussetzung, dass die absolute Bewegung des Hauptkörpers nach entgegengesetzter Richtung auf die beiden anderen übertragen ist, und wir haben uns daher im Folgenden die Erde, als den jetzigen Hauptkörper, als ruhend, und --- ganz dem sinnlichen Scheine gemäss --- den Mond und die Sonne in den Zeiträumen eines Monats und eines Jahres, in nahe kreisförmigen und nahezu in derselben Ebene liegenden Bahnen, sich um die Erde bewegend zu denken.

Weil die vorhin mit \(S\), \(P\) und \(P'\) bezeichneten Körper jetzt die Erde, der Mond und die Sonne sind, so bedeuten nunmehr in jenen Formeln

\(M\), \(m\), \(m'\) die Massen von Erde, Mond und Sonne,

\(r\), \(r'\) die Entfernungen des Mondes und der Sonne von der Erde,

\(\varrho\) die Entfernung der Sonne vom Monde,

\(l\), \(l'\) die in der Mondsbahn gerechneten Längen von Mond und Sonne,

\(b'\) die Breite der Sonne in Bezug auf die Mondsbahn,

\(T\), \(V\), \(W\) die auf den Mond wirkenden rechtwinklig coordinirten Kräfte, von denen \(T\), \(V\) in der Ebene der Mondsbahn selbst, \(T\) nach der Richtung des Radius Vector des Mondes, wirken.

Der Umstand, durch welchen die weitere Entwickelung jener Formeln bei der Mondstheorie vorzugsweise begünstigt wird, ist die Kleinheit des Verhältnisses \(r:r'\). Denn da dieses nahezu nur \(1:400\) \NFolio{MB4}{162}ist, so können davon die zweiten und höheren Potenzen, vor der Hand wenigstens, ganz vernachlässigt werden. Hiernach, und wenn wir immer \(\cos b'=1\) setzen (\Go{or-1-s96}{§. 96}), ergiebt sich
\[\begin{gathered} \varrho=r'\sqrt{\left[1-2\frac{r}{r'}\cos(l-l')+\frac{r^{2}}{r'^{2}}\right]} \\ =r'\sqrt{\left[1-2\frac{r}{r'}\cos(l-l')\right]}=r'\left[1-\frac{r}{r'}\cos(l-l')\right],\FnM{or7} \end{gathered}\]\par\nobreak \FnT{or7}{\(=r'-r\cos(l-l')\). Dieser Werth von \(\varrho\) kann, wie man leicht wahrnimmt, auch schon dadurch gefunden werden, dass man von \(P\) (\Go{or-fig-MB4_158.34}{Fig. 34}, S. 158) auf \(SP'\) ein Perpendikel \(Pp\) fällt und wegen des sehr kleinen Winkels \(SP'P\) an der Sonne die Linien \(pP'\) und \(PP'\) als gleich lang betrachtet.}

\noindent folglich
\[\varrho^{-3}=r'^{-3}\left[1+3\frac{r}{r'}\cos(l-l')\right]\]
und
\[\frac{1}{\varrho^{3}}-\frac{1}{r'^{3}}=3\frac{r}{r'^{4}}\cos(l-l').\]

Die Substitution hiervon in den Ausdrücken für \(T\), \(V\), \(W\) (\Go{or-1-s95}{§. 95}) giebt:
\[\begin{aligned} T &= -\frac{K(M+m)}{r^{2}}+3\frac{Km'r}{r'^{3}}\cos(l-l')^{2}-\frac{Km'r}{r'^{3}} \\ &\quad -3\frac{Km'r}{r'^{3}}.\frac{r}{r'}\cos(l-l'), \\ V &= -3\frac{Km'r}{r'^{3}}\cos(l-l')\sin(l-l'), \\ W &= 3\frac{Km'r}{r'^{3}}\cos(l-l')\sin b'; \end{aligned}\]
oder nach bekannten trigonometrischen Umformungen, und weil im Ausdrucke für \(T\) das vierte Glied gegen das zweite und dritte wegzulassen ist:
\[\begin{aligned} T &= -\frac{K(M+m)}{r^{2}}+\frac{1}{2}\frac{Km'r}{r'^{3}}[1+3\cos 2(l-l')], \\ V &= -\frac{3}{2}\frac{Km'r}{r'^{3}}\sin 2(l-l'). \end{aligned}\]

Seien endlich \(n\) und \(n'\) die mittleren Bewegungen von Mond und Sonne, wie selbige durch Beobachtungen gefunden werden; \(a\) und \(a'\) die daraus nach der elliptischen Theorie folgenden mittleren Entfernungen des Mondes und der Sonne von der Erde, so ist (\Go{or-1-s65}{§. 65})
\[K(M+m)=n^{2}a^{3}\]
und sehr nahe
\[K(m'+M)=n'^{2}a'^{3}=Km'\] \NFolio{MB4}{163}weil \(M\) noch nicht der \(300000\)-ste Theil von \(m'\) ist (\Go{or-1-s66}{§. 66}); also, wenn wir noch
\[n'^{2}=n^{2}w\]
setzen:
\[Km'=n^{2}a'^{3}w.\]

Mit Einführung dieser Werthe von \(K(M+m)\) und \(Km'\) in den Gleichungen für \(T\), \(V\), \(W\), und nachdem man noch jede von ihnen mit \(n^{2}a\) dividirt und der Kürze willen die mit \(T\), \(V\), \(W\) proportionalen Quotienten
\[\frac{T}{n^{2}a}=T_1,\quad \frac{V}{n^{2}a}=V_1,\quad \frac{W}{n^{2}a}=W_1\]
gesetzt hat, findet sich:
\[\begin{aligned} T_1 &= -\frac{a^{2}}{r^{2}}+\frac{1}{2}.\frac{r}{a}.\frac{a'^{3}}{r'^{3}}w[1+3\cos 2(l-l')], \\ V_1 &= -\frac{3}{2}.\frac{r}{a}.\frac{a'^{3}}{r'^{3}}w\sin 2(l-l'), \\ W_1 &= 3\frac{r}{a}.\frac{a'^{3}}{r'^{3}}w\cos(l-l')\sin b'. \end{aligned}\]

\SecKey{1-s100}§. 100. Die letzterhaltenen Ausdrücke geben eine sehr klare Uebersicht von dem gegenseitigen Verhalten der Kräfte und ihrer Theile. Es kommen nämlich darin, ausser den trigonometrischen Functionen, noch drei Zahlen \(\frac{a}{r}\), \(\frac{a'}{r'}\) und \(w\) vor. Von diesen sind die beiden ersten nur wenig von der Einheit verschieden; die letzte aber, mit welcher die störenden Kräfte multiplicirt sind, ist sehr klein. Denn es verhält sich (\Go{or-1-s66}{§. 66})
\[n:n'=365\cdot 256:27\cdot 322=13\cdot 36875:1=1:0\cdot 074801,\]
woraus
\[w=\frac{n'^{2}}{n^{2}}=\frac{1}{178\cdot 72}\]
folgt.

Der Unterschied der Zahlen \(\frac{a}{r}\) und \(\frac{a'}{r'}\) von der Einheit rührt hauptsächlich von den Excentricitäten \(e\) und \(e'\) der Mondsbahn und der Sonnenbahn her. Wir werden diese Excentricitäten (beiläufig gleich \(\frac{1}{18}\) und \(\frac{1}{60}\)), so wie die gegenseitige Neigung der Bahnen \(\iota=5^{\circ}\,9'\) (\(=\frac{1}{11}\) in Theilen des Halbmessers) und den Exponenten des Verhältnisses \(n':n=\frac{1}{13}\), als kleine Zahlen der ersten Ordnung \NFolio{MB4}{164}betrachten. Hiernach werden auch die Unterschiede zwischen irgend welchen Potenzen der Zahlen \(\frac{a}{r}\) und \(\frac{a'}{r'}\) und der Einheit zur ersten Ordnung, dagegen \(w\) zur zweiten Ordnung gehören. Alle von der Störung herrührenden Glieder werden mithin, weil sie \(w\) zum Factor haben, gleichfalls von der zweiten, oder einer höheren Ordnung sein.

Wegen der nöthigen Schranken unserer Untersuchung wollen wir aber --- einige besondere Fälle ausnehmend --- im Folgenden nur noch die Störungsglieder der \Sp{dritten} Ordnung berücksichtigen, also überhaupt nur diejenigen, welche entweder \(w\) allein, oder \(ew\), \(e'w\), \(\iota w\) zum Factor haben, --- nicht etwa die mit \(\iota^{2}w\) multiplicirten Glieder, was damit zusammenstimmt, dass im Vorigen \(\cos b'=1\) gesetzt wurde.

Insonderheit können deshalb in der Gleichung für \(W_1\), weil \(\sin b'\) mit \(\iota\) von einerlei Ordnung ist (\Go{or-1-s96}{§. 96}), die Factoren \(\frac{r}{a}\) und \(\frac{a'^{3}}{r'^{3}}\) unbeachtet bleiben, wodurch diese Gleichung sich in
\[W_1=3w\cos(l-l')\sin b'\]
zusammenzieht.

\SecKey{1-s101}§. 101. Im Folgenden werden wir zunächst die Störungen des Radius Vector und der Länge, also die von den Kräften \(T\) und \(V\) herrührenden Störungen zu entwickeln suchen. Weil hierbei die kleine gegenseitige Neigung der Monds- und der Sonnenbahn nicht in Betracht kommt (\Go{or-1-s96}{§. 96}), so werden wir uns bei diesen Rechnungen beide Körper, als in einer und derselben Ebene um die Erde sich bewegend, vorstellen. Ehe wir aber die Rechnungen beginnen, wird es gut sein, wenn wir uns von der Art, wie die störenden Kräfte nach der verschiedenen Stellung des Mondes gegen die Sonne ihre Werthe ändern, einen übersichtlichen Begriff zu verschaffen suchen.

Nehmen wir dabei die Kraft, mit welcher der Mond, ohne die Störung durch die Sonne, nach der Erde getrieben wird, zur Einheit, so sind, nach \Go{or-1-s99}{§. 99} und wegen der geringen Abweichung der Verhältnisse \(a:r\) und \(a':r'\) von \(1:1\), die störenden Kräfte in der Richtung des Radius Vector und in der darauf perpendikularen Richtung nahe
\[=\frac{1}{2}w[1+3\cos 2(l-l')]\text{ und }=-\frac{3}{2}w\sin 2(l-l').\]

Die erstere dieser Kräfte besteht aus einem constanten und einem veränderlichen Theile. Der constante Theil, welcher zugleich den mittleren Werth dieser Kraft darstellt, ist gleich \(\frac{1}{2}w=\frac{1}{357}\). Weil \NFolio{MB4}{165}die im Radius wirkende Kraft als positiv angesehen wird, wenn sie den Mond von der Erde zu entfernen und daher seine Schwere gegen die Erde zu vermindern strebt, so schliessen wir hieraus, \emph{dass die Schwere des Mondes gegen die Erde durch die Sonne durchschnittlich um ihren \(357\)-sten Theil vermindert wird.}

Der veränderliche Theil kann bis zum Dreifachen des constanten nach der einen und anderen Seite anwachsen, wodurch das eine Mal eine Verminderung der Schwere, vier Mal so gross als die mittlere, entsteht, das andere Mal aber eine Verstärkung der Schwere erzeugt wird, welche dem Doppelten der mittleren Verminderung gleich kommt. Ersteres ist der Fall, wenn \(\cos 2(l-l')=1\), also für
\[l-l'=0\text{ und }=180^{\circ},\]
d. h. im Neu- und im Vollmonde oder in den \Sp{Syzygien}; letzteres geschieht, wenn \(\cos 2(l-l')=-1\), also wenn
\[l-l'=90^{\circ}\text{ und }=270^{\circ},\]
d. h. im ersten und im letzten Viertel oder in den \Sp{Quadraturen}. Der mittlere Werth hat statt für \(\cos 2(l-l')=0\), also für
\[l-l'=45^{\circ},\quad 135^{\circ},\quad 225^{\circ},\quad 315^{\circ},\]
d. i. in den zwischen den Syzygien und den Quadraturen mitten inne liegenden Punkten oder in den \Sp{Octanten}.

Was ferner die auf dem Radius Vector perpendikulare Kraft
\[=-\frac{3}{2}w\sin 2(l-l')\]
anlangt, so ist sie in den Syzygien und Quadraturen Null, weil daselbst \(\sin 2(l-l')=0\) ist. Ihren grössten Werth gleich \(\frac{3}{2}w=\frac{1}{119}\) erreicht sie in den Octanten, und dieser ist abwechselnd negativ und positiv, d. h. dem Sinne der Bewegung des Mondes entgegen gerichtet und mit ihm übereinstimmend (\Go{or-1-s95}{§. 95}), weil \(-\sin 2(l-l')\) für
\[l-l'=45^{\circ},\quad 135^{\circ},\quad 225^{\circ},\quad 315^{\circ},\]
resp.
\[=-1,\quad +1,\quad -1,\quad +1\]
wird. Die auf dem Radius perpendikulare Kraft strebt hiernach den Mond derjenigen Syzygie, welcher er am nächsten ist, noch näher zu bringen, nämlich vom letzten bis zum ersten Viertel dem Neumondspunkte und vom ersten bis zum letzten Viertel dem Vollmondspunkte. Dieses Streben ist am grössten in den Octanten, wo es dem Dreifachen des mittleren Werthes der in der Richtung des Radius störenden Kraft gleich kommt.

\NFolio{MB4}{166}Was wir jetzt über die beiden störenden Kräfte besonders bemerkt haben, lässt sich leicht in Einem Satze vereinigt darstellen. Wir haben deshalb nur die zwei Kräfte zu Einer zusammenzusetzen, von deren Richtung und Stärke Folgendes gelten wird:

\emph{Während jedes synodischen Umlaufs des Mondes um die Erde dreht sich auch die Richtung der störenden Kraft einmal um ihn herum, nur nach entgegengesetztem Sinne (von der Linken nach der Rechten), so dass sie in den Syzygien abwärts von der Erde, in den Quadraturen nach ihr zu gerichtet ist. Dabei hat sie in den Syzygien ihren grössten Werth \(=\frac{4}{2}w\), in den Quadraturen ihren kleinsten \(=\frac{2}{2}w\); in den Octanten ist sie nahe \(=\frac{3}{2}w\), genauer \(=\frac{1}{2}\sqrt{10}.w\).}

Man sehe \Go{or-fig-MB4_166.35}{Fig. 35}, worin \(N\), \(V\), \(E\), \(L\) die Punkte des Neu- und Vollmondes und des ersten und letzten Viertels sind, und wo die Richtung und Stärke der störenden Kraft durch die Richtung und Länge kleiner Pfeile angedeutet ist.

\Figs{\OneFig{MB4_166.35}{35}}
\SecKey{1-s102}§. 102. \Sp{Zusätze}. \emph{a}) Dass durch die Sonne die Schwere des Mondes gegen die Erde um ihren \(357\)-sten Theil geschwächt wird, ist eben so viel, als ob die Summe der Massen \(M+m\), welcher diese Schwere proportional ist, um ihren ebensovielten Theil verringert worden wäre. Das Product aus dem Quadrate der mittleren Bewegung des Mondes in den Würfel seiner mittleren Entfernung von der Erde wird folglich beim gestörten Monde nicht gleich \(K(M+m)\) (\Go{or-1-s65}{§. 65}), sondern
\[=K(M+m)(1-\frac{1}{2}w),\]
also in dem Verhältnisse von \(1\) zu \(1-\frac{1}{2}w\) kleiner sein. Wenn wir daher die mittlere Bewegung beim gestörten Monde von derselben Grösse \(n\), wie beim ungestörten, annehmen (\Go{or-1-s99}{§. 99}), und die mittlere Entfernung des ungestörten gleich \(a\), des gestörten gleich \(a_{\prime}\) setzen, so wird sein:
\[n^{2}a_{\prime}^{3}=(1-\frac{1}{2}w)n^{2}a^{3},\]
woraus
\[a_{\prime}=(1-\frac{1}{6}w)a=\frac{1071}{1072}\cdot a\]
folgt.

Diese kleine Verminderung der mittleren Entfernung werden wir bald noch auf andere Weise bestätigt finden.

\emph{b}) Ob wir uns die Verminderung des Productes \(n^{2}a^{3}\) durch eine \NFolio{MB4}{167}Verminderung von \(a\) allein, oder von \(n\) allein, oder durch eine gleichzeitige Aenderung von \(a\) und \(n\) erklären, ist offenbar gleichgültig. Ueberhaupt wird sein, wenn wir die mittlere Bewegung und die mittlere Entfernung beim gestörten Monde \(n_{\prime}\) und \(a_{\prime}\) nennen:
\[n_{\prime}^{2}a_{\prime}^{3}=(1-\frac{1}{2}w)n^{2}a^{3},\]
oder, wenn wir die Verhältnisse \(n_{\prime}:n\) und \(a_{\prime}:a\) nur sehr wenig von der Einheit abweichend annehmen und deshalb
\[n_{\prime}=(1+pw)n\text{ und }a_{\prime}=(1+cw)a\]
setzen:
\[(1+pw)^{2}(1+cw)^{3}=1-\frac{1}{2}w,\]
d. i.
\[2p+3c=-\frac{1}{2}.\tag{$\alpha$}\]

Hieraus folgt, wie vorhin, bei der Annahme, dass \(n_{\prime}\) mit \(n\) gleichen Werth hat, und daher \(p=0\) ist: \(c=-\frac{1}{6}\) und damit
\[a_{\prime}=(1-\frac{1}{6}w)a.\]

Wollte man dagegen die mittleren Entfernungen \(a\) und \(a_{\prime}\) bei beiden Bewegungen gleich gross annehmen, so würde \(c=0\), folglich \(p=-\frac{1}{4}\) und
\[n_{\prime}=(1-\frac{1}{4}w)n\]
sein.

Um auch ein Beispiel einer gleichzeitigen Aenderung von \(n\) und \(a\) zu geben, wollen wir festsetzen, dass die vom Radius beschriebene Fläche bei der gestörten Bewegung stets eben so gross, als bei der ungestörten, sei. Weil bei der durch \(a\) und \(n\) bestimmten Bewegung die vom Radius in der Zeiteinheit beschriebene Fläche gleich \(\frac{1}{2}na^{2}\) ist, so wird unter der gemachten Voraussetzung:
\[na^{2}=n_{\prime}a_{\prime}^{2}=(1+pw)n.(1+2cw)a^{2},\]
mithin \(p+2c=0\), woraus in Verbindung mit der Relation \((\alpha)\) \(p=-1\) und \(c=\frac{1}{2}\), folglich
\[n_{\prime}=(1-w)n\text{ und }a_{\prime}=(1+\frac{1}{2}w)a\]
hervorgeht.

Wir können hieraus noch schliessen, dass, wenn die den Mond störende Kraft bloss aus ihrem mittleren, ihn von der Erde direct abziehenden und daher die Flächengeschwindigkeit nicht ändernden, Theile bestände, ohne den Hinzutritt dieser Störung seine mittlere Entfernung um ihren \(357\)-sten Theil kleiner, und seine mittlere Bewegung um ihren \(179\)-sten Theil grösser sein würde.

\SecKey{1-s103}\NFolio{MB4}{168}§. 103. Zu noch besserer Einsicht in die Natur der störenden Kräfte wollen wir uns die in \Go{or-1-s101}{§. 101} aus den analytischen Ausdrücken für \(T\) und \(V\) abgeleiteten Resultate durch geometrische Betrachtungen aus den Grundbedingungen der Aufgabe unmittelbar zu beweisen suchen.

Man bezeichne Sonne, Erde und Mond mit \(S\), \(T\) und \(L\); die Kraft, mit welcher \(T\) von \(S\) angezogen wird, setze man gleich \(A\), und die Linien
\[ST=1,\quad TL=\alpha,\]
wo daher \(\alpha\) nahe gleich \(\frac{1}{400}\). Sei nun \(L\) zuerst zwischen \(S\) und \(T\) (\Go{or-fig-MB4_168.36_a}{Fig. 36}, \emph{a}), also im Neumonde, so ist
\[SL=1-\alpha,\]
und folglich die Kraft, mit welcher \(L\) von \(S\) angezogen wird
\[=\frac{A}{(1-\alpha)^{2}}=(1+2\alpha+3\alpha^{2}+\ldots)A.\]

\Figs{\OneFig{MB4_168.36_a}{36 a}}
\Figs{\OneFig{MB4_168.b}{36 b}}
Die Kräfte, mit denen \(T\) und \(L\) von \(S\) angezogen werden, haben demnach im Neumonde einerlei Richtung, und wenn sie auch gleiche Stärke hätten, so würde durch sie die relative Lage von \(T\) und \(L\) nicht geändert, und \(L\) in seiner Bewegung um \(T\) nicht gestört werden. Es ist aber die auf \(L\) wirkende Kraft um \((2\alpha+3\alpha^{2}+\ldots)A\) grösser als die auf \(T\) wirkende Kraft \(A\). Dieser Ueberschuss, welcher etwas mehr als \(2\alpha A=\frac{1}{200}A\) beträgt, strebt \(L\) von \(T\) nach \(S\) hin zu entfernen, und ist eben deshalb die den Mond zur Neumondszeit störende Kraft der Sonne.

Wenn zweitens \(L\) im Vollmonde ist, also wiederum mit \(S\) und \(T\) in gerader Linie, aber ausserhalb \(S\) und \(T\) auf der Seite von \(T\) sich befindet (\Go{or-fig-MB4_168.36_a}{Fig. 36}, \emph{b}), so ist
\[SL=1+\alpha.\]
Die Kraft, womit \(L\) von \(S\) angezogen wird, ist daher
\[=\frac{A}{(1+\alpha)^{2}}=(1-2\alpha+3\alpha^{2}-\ldots)A,\]
also kleiner, als die Kraft, mit welcher \(T\) nach derselben Richtung getrieben wird. Es wird folglich \(T\) von \(L\) weggezogen, oder vielmehr, weil es hier nur auf die relative Bewegung von \(L\) gegen die als ruhend zu denkende Erde ankommt, \(L\) von \(T\) weggezogen, und \NFolio{MB4}{169}dieses mit einer Kraft, welche dem Unterschiede jener Kräfte gleich, d. h. \(=(2\alpha-3\alpha^{2}+\ldots)A\), also etwas kleiner als \(\frac{1}{200}A\) ist.

Die Sonne sucht also im Vollmonde sowohl, als im Neumonde, den Mond von der Erde zu entfernen. In beiden Fällen wirkt diese störende Kraft nahe mit derselben Stärke, mit dem \(200\)-sten Theile der ganzen Kraft \(A\), mit welcher die Sonne die Erde anzieht. Doch ist die störende Kraft im Neumonde um \(6\alpha^{2}A\), d. i. um \(\frac{3}{80000}A\), stärker als im Vollmonde.

Hat \(L\) irgend eine andere Stellung gegen \(T\) und \(S\), so trage man (\Go{or-fig-MB4_169.37_und_37*}{Fig. 37}) von \(T\) nach \(S\) zu eine Linie \(TU=A\) und von \(L\) nach \(S\) zu eine Linie \(LM\) ab, die sich zu \(TU\) wie \(TS^{2}\) zu \(LS^{2}\) verhält, und die folglich grösser, gleich oder kleiner als \(TU\) wird, je nachdem \(TS\) grösser, gleich oder kleiner als \(LS\) ist. Die Linien \(TU\) und \(LM\) stellen alsdann die Kräfte vor, mit denen \(T\) und \(L\) von \(S\) angezogen werden. Man mache nun
\[TN\equiv UM\text{ und }LO\equiv NM\equiv TU,\]
und zerlege somit die Kraft \(LM\) in \(LN\) und \(LO\). Die auf \(T\) und \(L\) wirkenden, einander gleichen und parallelen Kräfte \(TU\) und \(LO\) bringen aber keine Aenderung in der gegenseitigen Lage von \(T\) und \(L\) hervor, und es ist mithin die noch übrige Kraft \(LN\) allein, welche auf \(L\) störend wirkt.

\Figs{\OneFig{MB4_169.37_und_37*}{37 und 37*}}
Nehmen wir nun erstens an, dass \(T\) und \(L\) gleich weit von \(S\) entfernt sind, welches, sehr nahe wenigstens, in den Quadraturen der Fall ist. Alsdann ist auch \(TU=LM\), folglich \(UM\) parallel mit \(TL\), und \(N\) ein Punkt in \(TL\) (\Go{or-fig-MB4_169.37_und_37*}{Fig. 37}*). Es verhält sich daher
\[1:\alpha=TS:TL=NM:NL=A:NL,\]
woraus
\[NL=\alpha A\]
folgt. Uebereinstimmend mit dem Obigen ist demnach in den Quadraturen die störende Kraft \(LN\) nach der Erde gerichtet, und halb so gross, als die den Mond in den Syzygien von der Erde entfernende Kraft oder \(2\alpha A\).

Ist nicht \(LS=TS\), so liegt der Punkt \(N\) nicht in \(TL\), aber doch in der Ebene \(TLS\), und zwar mit \(S\) auf einerlei Seite von \(TL\), \NFolio{MB4}{170}oder auf der entgegengesetzten, je nachdem \(LS<\) oder \(>TS\). Denn ist \(TS>LS\) (\Go{or-fig-MB4_169.37_und_37*}{Fig. 37}), und wäre dann \(UM\) parallel mit \(TL\), so würde \(LM<TU\) sein. Es ist aber alsdann \(LM>TU\); mithin müssen \(TL\) und \(UM\) divergiren, und \(N\) muss mit \(S\) auf einerlei Seite von \(TL\) fallen. --- Aehnlicher Weise wird der Satz für den zweiten Fall bewiesen, und es erhellet somit, wie sich --- übereinstimmend mit dem Obigen --- die Kraft \(LN\) um \(L\) nach rechts dreht, während sich \(L\) nach links um \(T\) bewegt.

Weil endlich die Kräfte, mit denen \(T\) von \(S\) und \(L\) von \(T\) angezogen werden, sich im Mittel wie (\Go{or-1-s22}{§. 22})
\[n'^{2}a':n^{2}a=w:\alpha\]
verhalten, so ist, wenn wir, wie in \Go{or-1-s101}{§. 101}, die von \(T\) auf \(L\) ausgeübte Anziehung zur Einheit der Kraft wählen:
\[A=w:\alpha,\]
wodurch, wie gehörig, die zuletzt erhaltenen Ausdrücke \(2\alpha A\) und \(\alpha A\) für die störende Kraft in den Syzygien und den Quadraturen, sich in die vorher gefundenen Ausdrücke \(2w\) und \(w\) derselben Kraft verwandeln.

Da die Kräfte, mit denen \(S\) auf \(T\) und \(L\) wirkt, einander nahe gleich sind, so folgt hieraus noch, dass auch die Kräfte, mit denen \(L\) von \(S\) und \(T\) angezogen wird, sich nahe wie
\[w:\alpha=400:179=2\frac{1}{4}:1\]
verhalten, und dass daher der Mond mit einer mehr als doppelt stärkeren Kraft nach der Sonne, als nach der Erde hin, gezogen wird. Dass dessen ungeachtet der Mond nicht die Erde verlässt und der Sonne zueilt, kann für uns kein Paradoxon mehr sein.

\ShortRule
\Head{\HeadMark{1-h735}{Drittes Kapitel. Von den vorzüglichsten Störungen des Mondlaufs und insbesondere von der Variation}Drittes Kapitel.\NL Von den vorzüglichsten Störungen des Mondlaufs und insbesondere von der Variation.}
\SecKey{1-s104}§. 104. Die vorzüglichsten Störungen des Radius Vector und der Länge des Mondes, zu deren Entwickelung wir jetzt übergehen, sind von dreierlei Art, indem sie entweder von den Excentricitäten der Sonnen- und der Mondsbahn ganz unabhängig sind, oder von der ersteren, oder von der letzteren Excentricität abhängen; sie führen \NFolio{MB4}{171}hiernach resp. die Namen der \Sp{Variation}, der \Sp{jährlichen Gleichung} und der \Sp{Evection}. Da bei diesen von den Kräften \(T\) und \(V\) erzeugten Störungen Sonne und Mond als in derselben Ebene sich bewegend angenommen werden (\Go{or-1-s101}{§. 101}), so wollen wir zu ihrer Entwickelung zunächst von den in \Go{or-1-s34}{§. 34} gefundenen Formeln Gebrauch machen, durch welche für eine durch die Polarcoordinaten \(r\) und \(l\) gegebene, nahe kreisförmige und gleichförmige Bewegung eines Körpers in einer Ebene die Kräfte \(T\) und \(V\) bestimmt werden, welche die Bewegung hervorbringen. Waren nämlich \(r\) und \(l\) von der Form
\[\begin{aligned}r&=a(1+f'\cos\lambda'+f''\cos\lambda''+\ldots),\\ l&=\lambda+g'\sin\lambda'+g''\sin\lambda''+\ldots,\end{aligned}\]
wo \(a\) und \(\lambda\) die mittleren Werthe von \(r\) und \(l\); \(f'\), \(g'\), \(\ldots\) kleine Brüche, deren Quadrate vernachlässigt werden konnten, und \(\lambda\), \(\lambda'\), \(\lambda''\), \(\ldots\) der Zeit proportional wachsende Winkel bedeuten, so ergaben sich \(T\) und \(V\) von der Form
\[\begin{aligned}T&=-a(n^{2}+F'\cos\lambda'+F''\cos\lambda''+\ldots),\\ V&=-a(G'\sin\lambda'+G''\sin\lambda''+\ldots),\end{aligned}\]
wo \(F'\), \(G'\), \(\ldots\) kleine von \(f'\), \(g'\), \(\ldots\) und von den Geschwindigkeiten \(n\), \(n'\), \(n''\), \(\ldots\), mit denen sich \(\lambda\), \(\lambda'\), \(\lambda''\), \(\ldots\) ändern, abhängige Brüche vorstellen.

Obschon nun im Gegenwärtigen umgekehrt aus den Kräften \(T\) und \(V\) die Coordinaten \(r\) und \(l\) gefunden werden sollen, so sieht man doch bald, wie auch zur Lösung dieser umgekehrten Aufgabe jene Formeln benutzt werden können. Da nämlich die Reihen für \(r\) und \(T\), so wie die für \(l\) und \(V\), von einerlei Form sind und sich im Ganzen nur durch die constanten Coefficienten unterscheiden, so hat man wegen je zweier Glieder in \(T\) und \(V\), von denen das Glied in \(T\) den Cosinus eines der Zeit proportional wachsenden Winkels, das Glied in \(V\) den Sinus desselben Winkels zum Factor hat, auf zwei Glieder mit demselben Cosinus und Sinus in \(r\) und \(l\) zu schliessen. Auf solche Weise sind die Formen von \(r\) und \(l\) bestimmt. Die darin noch unbekannten Coefficienten der Cosinus und der Sinus ergeben sich aber dadurch, dass man nach jenen Formeln aus den angenommenen Formen für \(r\) und \(l\) die Kräfte \(T\) und \(V\) herleitet, und diese mit den gegebenen Werthen von \(T\) und \(V\) in Vergleichung bringt. Das Uebrige, was hierbei noch zu bemerken ist, wird sich am besten aus den nun folgenden Rechnungen selbst erkennen lassen.

\SecKey{1-s105}§. 105. Um uns den Anfang unserer Untersuchungen möglichst leicht zu machen, wollen wir für's Erste nicht die Bewegung, welche \NFolio{MB4}{172}der von der Sonne gestörte Mond wirklich hat, sondern unter allen Bahnen, welche er bei dieser Störung möglicher Weise haben kann, diejenige zu bestimmen suchen, welche von der Kreisform und der Gleichförmigkeit am wenigsten abweicht, so dass die Grössen, um welche \(r\) und \(l\) von ihren mittleren Werthen unterschieden sind, nur von der Störung herrühren und daher den kleinen Störungscoefficienten \(w\) zum Factor haben.

Heisse \(\lambda\) der mittlere Werth von \(l\). Die constante Geschwindigkeit, mit welcher sich \(\lambda\) ändert, ist gleich \(n\), und der hieraus nach der elliptischen Theorie folgende mittlere Werth von \(r\) ist in \Go{or-1-s99}{§. 99} mit \(a\) bezeichnet worden. Wie wir bereits aus \Go{or-1-s102}{§. 102} wissen, ist hiervon der mittlere Werth von \(r\) bei der gestörten Bewegung um etwas Weniges verschieden; werde letzterer, wie dort, gleich \(a_{\prime}\), und sein Unterschied von \(a\), als von der Störung herrührend, gleich \(acw\), also
\[a_{\prime}=a(1+cw)\]
gesetzt, wo \(c\) eine noch zu bestimmende constante Zahl (nach \Go{or-1-s102}{§. 102} gleich \(-\frac{1}{6}\)) ist.

Ferner wollen wir um möglichster Einfachheit willen die Excentricität der Sonnenbahn für den Anfang unberücksichtigt lassen, und daher \(r'=a'\) und die Länge \(l'\) ihrem mittleren Werthe, welcher \(\lambda'\) sei, gleichsetzen.

Erwägen wir nun noch, dass hier bloss die erste Potenz von \(w\) in Betracht kommen soll, und dass daher in den mit \(w\) multiplicirten Gliedern statt \(r\) und \(l\) ihre mittleren Werthe \(a(1+cw)\) und \(\lambda\), oder auch schlechthin \(a\) und \(\lambda\), gesetzt werden können, so reduciren sich die in \Go{or-1-s99}{§. 99} für \(T_{1}\) und \(V_{1}\) erhaltenen Werthe auf
\[\EqKey{or-eq-741-1}\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{1}{2}w[1+3\cos 2(\lambda-\lambda')],\\ V_{1}&=-\frac{3}{2}w\sin 2(\lambda-\lambda').\end{aligned}\tag{1}\]

Nach der in \Go{or-1-s104}{§. 104} gemachten Bemerkung können wir nun erwarten, dass, eben so wie in \(T_{1}\) und \(V_{1}\), auch in \(r\) und \(l\) resp. mit \(w\cos 2(\lambda-\lambda')\) und \(w\sin 2(\lambda-\lambda')\) multiplicirte Glieder vorkommen, und dass daher \(r\) und \(l\) ihren mittleren, um solche Glieder vermehrten Werthen gleich sein werden. Wir setzen demnach
\[\EqKey{or-eq-742-2}\begin{aligned}r&=a(1+cw)[1+fw\cos\lambda_{1}],\\ l&=\lambda+gw\sin\lambda_{1},\end{aligned}\tag{2}\]
wo \(f\) und \(g\) endliche constante Zahlen sind, und zur Abkürzung \(\lambda_{1}\) statt \(2(\lambda-\lambda')\) geschrieben worden. Hieraus folgt zunächst
\NFolio{MB4}{173}\[\frac{a^{2}}{r^{2}}=1-2cw-2fw\cos\lambda_{1},\]
und nach Substitution dieses Werthes in \Go{or-eq-741-1}{(1)}:
\[\EqKey{or-eq-742-3}\begin{aligned}T_{1}&=-1+(\frac{1}{2}+2c)w+(\frac{3}{2}+2f)w\cos\lambda_{1},\\ V_{1}&=-\frac{3}{2}w\sin\lambda_{1}.\end{aligned}\tag{3}\]

Aus \Go{or-eq-742-2}{(2)} aber fliesst nach den Formeln in \Go{or-1-s34}{§. 34}:
\[\begin{aligned}T&=-a(1+cw)\{n^{2}+[(n^{2}+n_{1}^{2})f+2nn_{1}g]w\cos\lambda_{1}\},\\ V&=-a(1+cw)[2nn_{1}f+n_{1}^{2}g]w\sin\lambda_{1},\end{aligned}\]
wo \(n_{1}\) die Geschwindigkeit von \(\lambda_{1}\) bedeutet; und wenn wir mit \(n^{2}a\) dividiren (\Go{or-1-s99}{§. 99}) und \(n_{1}=kn\) setzen:
\[\EqKey{or-eq-743-4}\begin{aligned}T_{1}&=-1-cw-[(1+k^{2})f+2kg]w\cos\lambda_{1},\\ V_{1}&=-[2kf+k^{2}g]w\sin\lambda_{1}.\end{aligned}\tag{4}\]

Diese unmittelbar aus \Go{or-eq-742-2}{(2)} gefolgerten Werthe von \(T_{1}\) und \(V_{1}\) müssen nun, wenn anders die Voraussetzung \Go{or-eq-742-2}{(2)} richtig war, mit den Werthen \Go{or-eq-742-3}{(3)} derselben Grössen durch gehörige Bestimmung der Constanten \(c\), \(f\) und \(g\) identisch gemacht werden können, so dass die Coefficienten von \(\cos\lambda_{1}\) und \(\sin\lambda_{1}\) und das noch übrige constante Glied in \Go{or-eq-743-4}{(4)} den entsprechenden Grössen in \Go{or-eq-742-3}{(3)} gleich werden, dass also
\[\begin{gathered}-c=\frac{1}{2}+2c,\\ -(1+k^{2})f-2kg=\frac{3}{2}+2f,\\ 2kf+k^{2}g=\frac{3}{2}.\end{gathered}\]

In der That lassen sich aus diesen Gleichungen \(c\), \(f\) und \(g\) ohne Widerspruch bestimmen, nämlich
\[c=-\frac{1}{6},\]
wie schon in \Go{or-1-s102}{§. 102}, \emph{a}) gefunden wurde;
\[\begin{aligned}f&=-\frac{3}{2}.\frac{k+2}{k(k^{2}-1)},\\ g&=\frac{3}{2}.\frac{k^{2}+2k+3}{k^{2}(k^{2}-1)}.\end{aligned}\]

Die in \Go{or-eq-742-2}{(2)} angenommene Form von \(r\) und \(l\) ist demnach die richtige, und die darin eingeführten Constanten \(c\), \(f\) und \(g\) müssen die jetzt gefundenen Werthe haben, wenn die aus \Go{or-eq-742-2}{(2)} herzuleitenden Kräfte mit den in \Go{or-eq-741-1}{(1)} gegebenen, wie verlangt wird, übereinstimmen sollen.

\SecKey{1-s106}\NFolio{MB4}{174}§. 106. Es bleibt uns noch übrig, die Werthe von \(fw\) und \(gw\) numerisch zu entwickeln. --- Die Geschwindigkeit, mit welcher sich \(\lambda_{1}=2(\lambda-\lambda')\) ändert, ist
\[n_{1}=2(n-n');\]
folglich (\Go{or-1-s100}{§. 100})
\[\begin{aligned}k&=\frac{n_{1}}{n}=2\frac{n-n'}{n}=2\cdot\frac{12\cdot 36875}{13\cdot 36875}\\ &=1\cdot 8504.\end{aligned}\]

Hiermit findet sich
\[f=-1\cdot 2876,\quad g=1\cdot 8297,\]
also (\Go{or-1-s100}{§. 100})
\[\begin{aligned}fw&=-\frac{1\cdot 2876}{178\cdot 72}=-\frac{1}{138\cdot 80}=-0\cdot 007204,\\ gw&=\frac{1\cdot 8297}{178\cdot 72}=\frac{1}{97\cdot 677}=0\cdot 010238.\end{aligned}\]

Bei diesem Werthe von \(gw\) wird die Länge \(l\), in welcher er vorkommt, in Theilen des Halbmessers ausgedrückt vorausgesetzt. Soll aber, wie gewöhnlich, \(l\) in Graden, Minuten und Secunden bestimmt werden, so muss dieses auch mit \(gw\) geschehen. Nun ist, in Secunden ausgedrückt,
\[w=\frac{1}{178\cdot 72}\cdot\frac{1''}{\sin 1''}=1154''1=19'\,14''1,\]
und daher
\[gw=1\cdot 8297\times 1154''1=35'\,12''.\]

Nach diesem Allen wird
\[\begin{aligned}r&=a_{\prime}[1-0\cdot 007204\cos 2(\lambda-\lambda')],\\ l&=\lambda+35'\,12''\sin 2(\lambda-\lambda').\end{aligned}\]

\SecKey{1-s107}§. 107. Die somit gefundene Bewegung des Mondes weicht von seiner mittleren gleichförmigen Kreisbewegung dergestalt ab, dass seine wahre Entfernung von der Erde um den \(139\)-sten Theil der mittleren bald grösser, bald kleiner ist, als die mittlere, und dass, von der Erde aus gesehen, der wahre Ort des Mondes bis auf \(35'\) dem mittleren bald vorauseilt, bald hinter ihm zurückbleibt.

Am grössten ist die Entfernung, nämlich gleich \(\frac{140}{139}a_{\prime}\), für \(\cos 2(\lambda-\lambda')=-1\), also in den Quadraturen (\Go{or-1-s101}{§. 101}); am kleinsten, gleich \(\frac{138}{139}a_{\prime}\), für \(\cos 2(\lambda-\lambda')=1\), also in den Syzygien, und der Mond beschreibt hiernach eine Art Ellipse, in deren Mittelpunkte die Erde steht, und deren kleinster Durchmesser in die Linie der Syzygien fällt (siehe \Go{or-fig-MB4_175.38}{Fig. 38}).

\NFolio{MB4}{175}Hinsichtlich der Länge fällt der wahre Mondsort mit dem mittleren zusammen für \(\sin 2(\lambda-\lambda')=0\), also in den Syzygien und Quadraturen; dagegen ist der wahre Ort \(W\) dem mittleren \(M\) am weitesten, nämlich um \(35'\), voraus für \(\sin 2(\lambda-\lambda')=1\), d. i. in den Mitten \(A\) und \(C\) des ersten und des dritten Quadranten; und um ebensoviel hinter dem mittleren Orte zurück für \(\sin 2(\lambda-\lambda')=-1\), d. i. in den Mitten \(B\) und \(D\) des zweiten und vierten Quadranten. Von \(D\) bis \(A\) und von \(B\) bis \(C\) ist folglich die wahre Geschwindigkeit des Mondes grösser als die mittlere; dagegen von \(A\) bis \(B\) und von \(C\) bis \(D\) kleiner als die mittlere.

Dasselbe ergiebt sich auch, wenn man aus der Gleichung für \(l\) die Geschwindigkeit, mit welcher \(l\) wächst, bestimmt. Nach \Go{or-1-s35}{§. 35} \((C)\) findet sich dieselbe
\[\begin{aligned}&=n+n_{1}gw\cos\lambda_{1}\\ &=n[1+kgw\cos 2(\lambda-\lambda')],\end{aligned}\]
wo
\[kgw=\frac{1\cdot 8504}{97\cdot 677}=\frac{1}{52\cdot 8}.\]
Der grösste und der kleinste Werth dieser Geschwindigkeit ist hiernach von ihrem mittleren Werthe \(n\) um den \(53\)-sten Theil des mittleren verschieden. Am grössten ist sie in den Syzygien, am kleinsten in den Quadraturen; in den Octanten hat sie ihren mittleren Werth. Uebereinstimmend mit dem Vorigen, nimmt sie daher im ersten Quadranten ab, im zweiten zu, und so fort abwechselnd.

\Figs{\OneFig{MB4_175.38}{38}}
\SecKey{1-s108}§. 108. Es ist nicht schwer, sich von der Richtigkeit dieser Resultate im Allgemeinen auch ohne Rechnung zu überzeugen. Zuerst erklärt sich die von einem Quadranten zum anderen abwechselnd ab- und zunehmende Geschwindigkeit des Mondes sogleich dadurch, dass der auf dem Radius Vector perpendikulare, und daher nahe in der Richtung der Bahn wirkende, Theil der störenden Kraft den Mond derjenigen der beiden Syzygien, welcher er am nächsten ist, noch näher zu bringen strebt (\Go{or-1-s101}{§. 101}). Wäre ferner die Kraft, welche den Mond nach der Erde treibt, überall gleich gross, so würde schon deshalb, weil die Geschwindigkeit in den Syzygien am grössten und in den Quadraturen am kleinsten ist, die Bahn in den ersteren Punkten am schwächsten, in den letzteren am stärksten gekrümmt sein; denn je grösser die Geschwindigkeit eines Körpers ist, desto weniger wird er durch eine auf seiner Bahn perpendikulare Kraft von der Bahn \NFolio{MB4}{176}abgelenkt. Da aber die den Mond nach der Erde ziehende Kraft durch die Sonne in den Syzygien geschwächt und in den Quadraturen verstärkt wird, so muss um so mehr die Krümmung in den Syzygien schwächer, als in den Quadraturen sein. Dieses ist aber nicht anders möglich, als wenn sich der Mond in den Quadraturen weiter als in den Syzygien von der Erde entfernt; --- auf ähnliche Art, als wie bei der in \Go{or-1-s24}{§. 24}, 2) betrachteten elliptischen Bewegung eines Körpers, die nach dem Mittelpunkte der Ellipse gerichtete Kraft am stärksten bei der grössten Entfernung des Körpers vom Mittelpunkte und am schwächsten bei der kleinsten Entfernung war.

\SecKey{1-s109}§. 109. Die Glieder, welche zu den mittleren Werthen des Radius Vector und der Länge addirt werden müssen, um die wahren Werthe dieser Grössen zu erhalten, nennt man \Sp{Gleichungen}\Fn{[auch wohl \Sp{Ungleichheiten} (\emph{inégalités})].}. Sie sind in der Regel Producte aus Constanten in die Cosinus (beim Radius) und in die Sinus (bei der Länge) von Winkeln, welche vom mittleren Stande des gestörten und des störenden Körpers gegen einander und gegen ihre Apsiden abhängen, und folglich der Zeit proportional wachsen. Es sind daher diese Gleichungen periodischer Natur, und die durch sie ausgedrückten Störungen \Sp{periodische Störungen}. Die Zeit, in welcher der Winkel um \(360^{\circ}\) wächst, ist die \Sp{Periode} der Gleichung oder Störung und wird gefunden, wenn man die Geschwindigkeit seines Wachsthums in \(360^{\circ}\) dividirt (\Go{or-1-s34}{§. 34}, Zus.). Der Winkel selbst heisst das \Sp{Argument}, und die in seinen Cosinus oder Sinus multiplicirte Constante der \Sp{Coefficient} der Gleichung. Letzterer giebt zugleich den grössten Werth an, bis zu welchem die Gleichung nach der positiven und der negativen Seite anwachsen kann.

Mit den in \Go{or-1-s105}{§§. 105} und \Go{or-1-s106}{106} entwickelten Werthen von \(r\) und \(l\) haben wir demnach zwei Gleichungen, die eine für \(r\), die andere für \(l\), gefunden, deren jede zu ihrem Argumente die doppelte Winkelentfernung des Mondes von der Sonne, und folglich zu ihrer Periode einen halben synodischen Monat hat. Die Coefficienten dieser Gleichungen aber sind \(-0\cdot 007204a_{\prime}\) und \(35'\,12''\). Die Folge wird lehren, dass, ungeachtet die Mondsbewegung nicht so einfach ist, als wie sie durch die jetzt für \(r\) und \(l\) erhaltenen Werthe dargestellt wird, unter den vielen zu den mittleren Werthen von \(r\) und \(l\) hinzuzufügenden Gleichungen immer auch die zwei jetzt gefundenen mit vorkommen. Von diesen ist besonders die Gleichung der Länge für die Beobachtungen sehr merkbar, da ihr Werth bis über einen halben Grad anwachsen \NFolio{MB4}{177}kann. Sie wird die \Sp{Variation} genannt und ist von \Sp{Tycho de Brahe} (geb. 1546, gest. 1601) durch Beobachtungen entdeckt worden.

\SecKey{1-s110}§. 110. Die Veränderungen des Radius Vector des Mondes geben sich durch Beobachtung seines scheinbaren Halbmessers und seiner Horizontalparallaxe zu erkennen, indem diese letzteren dem Radius Vector umgekehrt proportional sind. Eben deshalb wird auch jede Gleichung des Radius Vector eine Gleichung des scheinbaren Halbmessers und der Horizontalparallaxe zur Folge haben. In der That sei \(p\) die Horizontalparallaxe oder der Winkel, unter welchem der Halbmesser des Erdäquators vom Mittelpunkte des Mondes aus bei einer Entfernung des Mondes von der Erde gleich \(r\) erscheint. Der mittlere Werth dieses Winkels oder derjenige, welcher für \(r=a_{\prime}\) statt hat, beträgt \(57'\,1''\). Mithin ist
\[p=\frac{a_{\prime}}{r}.57'\,1''.\]

Substituirt man hierin für \(r\) seinen in \Go{or-1-s106}{§. 106} gefundenen Werth, so wird
\[\begin{aligned}p&=[1+0\cdot 007204\cos 2(\lambda-\lambda')].57'\,1''\\ &=57'\,1''+24''6\cos 2(\lambda-\lambda'),\end{aligned}\]
und man hat somit das Glied \(24''6\cos 2(\lambda-\lambda')\), als Gleichung der Horizontalparallaxe, erhalten.

Eben so findet sich der scheinbare Halbmesser des Mondes
\[\begin{aligned}&=[1+0\cdot 007204\cos 2(\lambda-\lambda')].15'\,33''5\\ &=15'\,33''5+6''7\cos 2(\lambda-\lambda''\Sic{22});\end{aligned}\]
denn \(15'\,33''5\) ist der scheinbare Halbmesser des Mondes in seiner mittleren Entfernung von der Erde.

Weil bei astronomischen Rechnungen die Horizontalparallaxe des Mondes häufiger, als sein Radius Vector, gebraucht wird, so geben die Tafeln, die man zur Berechnung des Mondlaufs construirt hat, unmittelbar die Horizontalparallaxe \(p\), aus der man, wenn es nöthig ist, den Radius nach der Formel \(r=a_{\prime}\cdot\frac{57'\,1''}{p}\) herleiten kann.

\SecKey{1-s111}§. 111. Bei der Vernachlässigung der höheren Potenzen von \(\frac{r}{r'}\) und \(w\), die wir uns hier gestatten (\Go{or-1-s99}{§§. 99} und \Go{or-1-s100}{100}), können wir nicht erwarten, dass die Coefficienten der erhaltenen Gleichungen und derer, welche wir noch entwickeln werden, mit den Coefficienten, welche bei Berücksichtigung jener Potenzen sich finden, ganz übereinstimmen werden, so wie aus demselben Grunde bei einer schärfer \NFolio{MB4}{178}geführten Rechnung eine bei weitem grössere Anzahl von Gleichungen, als hier, sich ergeben müssen. In \Sp{Damoiseau's} Mondstafeln, welche von den Beobachtungen sich nur um wenige Secunden entfernen, sind von den Gleichungen für die Länge und die Horizontalparallaxe, welche \(2(\lambda-\lambda')\) zum Argumente haben, die Coefficienten \(39'\,29''7\) und \(28''5\) statt der hier gefundenen \(35'\,12''\) und \(24''6\). Ueberhaupt aber sind in diesen Tafeln die von den Excentricitäten der Monds- und Sonnenbahn unabhängigen Gleichungen
\[\begin{aligned}\text{der Länge: }&-2'\,2''1\sin\delta+39'\,29''7\sin 2\delta\\ &+0''4\sin 3\delta+14''2\sin 4\delta,\\ \text{der Horizontalparallaxe: }&-1''0\cos\delta+28''5\cos 2\delta\\ &+0''2\cos 4\delta,\end{aligned}\]
wo \(\delta=\lambda-\lambda'\).\Fn{Genauere Werthe der Mondstörungen sind von \Sp{Hansen} gegeben, vergl. die Anmerkungen zu \Go{or-1-s148}{§§. 148} und \Go{or-1-s149}{149}. A. d. H.}

Historisch werde hierbei noch bemerkt, dass die erste dieser Gleichungen mit dem nicht unbeträchtlichen Coefficienten von \(122''\) daher rührt, dass der Mond im Neumonde etwas stärker als im Vollmonde von der Erde abgezogen wird. Das Verhältniss zwischen diesen Abziehungen hängt von dem Verhältnisse zwischen den Entfernungen des Mondes und der Sonne von der Erde ab (\Go{or-1-s103}{§. 103}); und da letzteres Verhältniss einerlei mit dem zwischen den Horizontalparallaxen der Sonne und des Mondes ist, so wird jene Gleichung auch die \Sp{parallaktische Gleichung} genannt.

\ShortRule
\Head{\HeadMark{1-h766}{Viertes Kapitel. Von der jährlichen Gleichung}Viertes Kapitel.\NL Von der jährlichen Gleichung.}
\SecKey{1-s112}§. 112. Eben so, wie uns im Vorigen das Vorhandensein von Störungsgleichungen, deren Argument \(2(\lambda-\lambda')\) war, durch die in \(w\) multiplicirten Glieder von \(T\) und \(V\), welche dasselbe Argument hatten, angedeutet wurde, so können sich auch die Argumente aller übrigen Gleichungen durch nichts Anderes, als die weitere Entwickelung dieser in \(w\) multiplicirten Glieder, zu erkennen geben. Auch wird uns dieselbe Methode, nach welcher wir die Coefficienten der Gleichungen, deren Argument \(2(\lambda-\lambda')\) war, bestimmten, zur Ermittelung \NFolio{MB4}{179}der Coefficienten der übrigen Gleichungen dienen können, so lange wir noch, wie in \Go{or-1-s105}{§. 105}, voraussetzen, dass die Bewegung des Mondes von einer vollkommen kreisförmigen und gleichförmigen Bewegung bloss wegen der Störung durch die Sonne abweicht.

In der That sei durch weitere Entwickelung der in \(w\) multiplicirten Glieder
\[\EqKey{or-eq-768-1}\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{1}{2}w+F_{1}w\cos\lambda_{1}+F_{2}w\cos\lambda_{2}+\ldots\\ V_{1}&=G_{1}w\sin\lambda_{1}+G_{2}w\sin\lambda_{2}+\ldots\end{aligned}\tag{1}\]
gefunden worden, wo \(F_{1}\), \(G_{1}\), \(F_{2}\), \(G_{2}\), \(\ldots\) endliche Constanten, und \(\lambda_{1}\), \(\lambda_{2}\), \(\ldots\) mit den constanten Geschwindigkeiten \(n_{1}\), \(n_{2}\), \(\ldots\) sich ändernde Winkel bedeuten. Hiernach werden auch die Coordinaten \(r\) und \(l\) mit \(w\) behaftete periodische Glieder, deren Argumente \(\lambda_{1}\), \(\lambda_{2}\), \(\ldots\) sind, und keine anderen, enthalten. Wir setzen deshalb, und wegen der zu erwarten stehenden Aenderung der elliptischen Relation zwischen \(n\) und \(a\) (\Go{or-1-s102}{§. 102}):
\[\EqKey{or-eq-768-2}\begin{aligned}r&=a(1+cw)[1+f_{1}w\cos\lambda_{1}+f_{2}w\cos\lambda_{2}+\ldots],\\ l&=\lambda+g_{1}w\sin\lambda_{1}+g_{2}w\sin\lambda_{2}+\ldots\end{aligned}\tag{2}\]

Aus der ersten dieser Gleichungen folgt:
\[\frac{a^{2}}{r^{2}}=1-2cw-2f_{1}w\cos\lambda_{1}-2f_{2}w\cos\lambda_{2}-\ldots,\]
und es wird damit
\[\EqKey{or-eq-769-3}\begin{aligned}T_{1}&=-1+(\frac{1}{2}+2c)w+(F_{1}+2f_{1})w\cos\lambda_{1}+\ldots,\\ V_{1}&=G_{1}w\sin\lambda_{1}+G_{2}w\sin\lambda_{2}+\ldots\end{aligned}\tag{3}\]

Entwickelt man aber nach \Go{or-1-s34}{§. 34} die Kräfte, von welchen die durch \Go{or-eq-768-2}{(2)} ausgedrückte Bewegung hervorgebracht wird, dividirt dieselben durch \(n^{2}a\) und setzt zur Abkürzung
\[n_{1}=k_{1}n,\quad n_{2}=k_{2}n,\quad\text{etc.},\]
so kommt (vergl. \Go{or-1-s105}{§. 105}):
\[\EqKey{or-eq-770-4}\begin{aligned}T_{1}&=-1-cw-[(1+k_{1}^{2})f_{1}+2k_{1}g_{1}]w\cos\lambda_{1}-\ldots\\ V_{1}&=-[2k_{1}f_{1}+k_{1}^{2}g_{1}]w\sin\lambda_{1}-[2k_{2}f_{2}+k_{2}^{2}g_{2}]w\sin\lambda_{2}-\ldots\end{aligned}\tag{4}\]

Da nun diese Werthe von \(T_{1}\) und \(V_{1}\) mit denen in \Go{or-eq-769-3}{(3)} von einerlei Form sind, so wird die durch \Go{or-eq-768-2}{(2)} dargestellte Bewegung, eben so, wie sie eine Folge der Kräfte \Go{or-eq-770-4}{(4)} ist, auch als eine Folge der Kräfte \Go{or-eq-769-3}{(3)} oder \Go{or-eq-768-1}{(1)} angesehen werden können, wenn wir die Coefficienten in \Go{or-eq-768-2}{(2)} so bestimmen, dass die in \Go{or-eq-769-3}{(3)} und \Go{or-eq-770-4}{(4)} entsprechenden \NFolio{MB4}{180}Gliedern zugehörigen Coefficienten einander gleich werden, dass also
\[\begin{aligned}-c&=\frac{1}{2}+2c_{1}\Sic{23}\\ -(1+k_{1}^{2})f_{1}-2k_{1}g_{1}&=F_{1}+2f_{1},\\ -2k_{1}f_{1}-k_{1}^{2}g_{1}&=G_{1},\\ -(1+k_{2}^{2})f_{2}-2k_{2}g_{2}&=F_{2}+2f_{2},\\ -2k_{2}f_{2}-k_{2}^{2}g_{2}&=G_{2},\end{aligned}\]
u. s. w. Aus der ersten dieser Gleichungen fliesst aber, wie in \Go{or-1-s105}{§. 105},
\[c=-\frac{1}{6},\]
aus den zwei folgenden:
\[f_{1}=-\frac{k_{1}F_{1}-2G_{1}}{k_{1}(k_{1}^{2}-1)},\quad g_{1}=\frac{2k_{1}F_{1}-(3+k_{1}^{2})G_{1}}{k_{1}^{2}(k_{1}^{2}-1)};\]
aus den zwei nächstfolgenden:
\[f_{2}=-\frac{k_{2}F_{2}-2G_{2}}{k_{2}(k_{2}^{2}-1)},\quad g_{2}=\frac{2k_{2}F_{2}-(3+k_{2}^{2})G_{2}}{k_{2}^{2}(k_{2}^{2}-1)};\]
u. s. w., wodurch die Coefficienten in \Go{or-eq-768-2}{(2)}, und damit die gesuchte Bewegung, vollkommen bestimmt sind.

\SecKey{1-s113}§. 113. Im vorigen Kapitel haben wir bei Bestimmung der einfachsten Bahn, welche der von der Sonne gestörte Mond beschreiben kann, die Bewegung der Sonne genau kreis- und gleichförmig angenommen. Wir wollen aber jetzt die in der Natur von dieser Hypothese stattfindende Abweichung nicht mehr unberücksichtigt lassen und den Einfluss untersuchen, den die Excentricität \(e'\) der Sonnenbahn auf die Mondsbewegung ausübt.

Weil auch jetzt noch \(r\) und \(l\) von ihren mittleren Werthen \(a\) und \(\lambda\) nur um Glieder verschieden sein sollen, welche von der Störung herrühren und daher \(w\) zum Factor haben, und weil von \(w\) immer nur die erste Potenz berücksichtigt werden soll, so haben wir:
\[\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{a'^{3}}{2r'^{3}}w[1+3\cos 2(\lambda-l')],\\ V_{1}&=-\frac{3a'^{3}}{2r'^{3}}w\sin 2(\lambda-l'),\end{aligned}\]
worin für \(r'\) und \(l'\) ihre elliptischen Werthe zu substituiren sind. Diese sind, wenn \(\alpha'\) die mittlere Anomalie der Sonne bezeichnet (\Go{or-1-s43}{§. 43}):
\[r'=a'(1-e'\cos\alpha')\text{ und }l'=\lambda'+2e'\sin\alpha'.\]

Hieraus folgt:
\[\frac{a'^{3}}{r'^{3}}=1+3e'\cos\alpha',\]
\NFolio{MB4}{181}\[2(\lambda-l')=\lambda_{1}-4e'\sin\alpha',\]
wenn wiederum \(2(\lambda-\lambda')=\lambda_{1}\) gesetzt wird; mithin
\[\begin{aligned}\cos 2(\lambda-l')&=\cos\lambda_{1}+4e'\sin\alpha'\sin\lambda_{1}\text{\FnM{or8}}\\ &=\cos\lambda_{1}+2e'\cos(\lambda_{1}-\alpha')-2e'\cos(\lambda_{1}+\alpha'),\\ \sin 2(\lambda-l')&=\sin\lambda_{1}-4e'\sin\alpha'\cos\lambda_{1}\text{*)}\\ &=\sin\lambda_{1}+2e'\sin(\lambda_{1}-\alpha')-2e'\sin(\lambda_{1}+\alpha'),\\ \frac{a'^{3}}{r'^{3}}\cos 2(\lambda-l')&=\cos\lambda_{1}+2e'\cos(\lambda_{1}-\alpha')-2e'\cos(\lambda_{1}+\alpha')\\ &\quad+3e'\cos\alpha'\cos\lambda_{1}\\ &=\cos\lambda_{1}+\frac{7}{2}e'\cos(\lambda_{1}-\alpha')-\frac{1}{2}e'\cos(\lambda_{1}+\alpha')\end{aligned}\]\FnT{or8}{Nach den Formeln \[\cos(x-\xi)=\cos x+\xi\sin x\] und \[\sin(x-\xi)=\sin x-\xi\cos x,\] wenn von \(\xi\) nur die erste Potenz beibehalten wird.}
und eben so
\[\frac{a'^{3}}{r'^{3}}\sin 2(\lambda-l')=\sin\lambda_{1}+\frac{7}{2}e'\sin(\lambda_{1}-\alpha')-\frac{1}{2}e'\sin(\lambda_{1}+\alpha').\]

Die Subsitution\Sic{24} hiervon in den obigen Werthen von \(T_{1}\) und \(V_{1}\) giebt:
\[\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{1}{2}w+\frac{3}{2}w\cos\lambda_{1}+\frac{3}{2}e'w\cos\alpha'\\ &\quad+\frac{21}{4}e'w\cos(\lambda_{1}-\alpha')-\frac{3}{4}e'w\cos(\lambda_{1}+\alpha'),\\ V_{1}&=-\frac{3}{2}w\sin\lambda_{1}-\frac{21}{4}e'w\sin(\lambda_{1}-\alpha')+\frac{3}{4}e'w\sin(\lambda_{1}+\alpha').\end{aligned}\]

Hiermit sind die Ausdrücke für \(T_{1}\) und \(V_{1}\) auf die in \Go{or-1-s112}{§. 112} angenommene Form \Go{or-eq-768-1}{(1)} gebracht, und es wird sich nun die aus ihnen folgende Bewegung nach den daselbst entwickelten Formeln leicht bestimmen lassen.

Zuerst sind die dortigen Argumente
\[\lambda_{1}=\lambda_{1},\quad\lambda_{2}=\alpha',\quad\lambda_{3}=\lambda_{1}-\alpha',\quad\lambda_{4}=\lambda_{1}+\alpha',\]
also (\Go{or-1-s106}{§. 106})
\[n_{1}=2(n-n'),\quad n_{2}=n',\]
weil \(\alpha'=\lambda'-\omega'\) (\Go{or-1-s45}{§. 45}), und weil die Länge des Perigäums der Sonnenbahn \(\omega'\) constant ist, wenigstens hier als constant angesehen werden kann,
\[n_{3}=n_{1}-n_{2},\quad n_{4}=n_{1}+n_{2}.\] \NFolio{MB4}{182}Ferner sind die dortigen Coefficienten
\[\begin{array}{llll}F_{1}=\frac{3}{2},&F_{2}=\frac{3}{2}e',&F_{3}=\frac{21}{4}e',&F_{4}=-\frac{3}{4}e',\\[7pt] G_{1}=-\frac{3}{2},&G_{2}=0,&G_{3}=-\frac{21}{4}e',&G_{4}=\frac{3}{4}e'.\end{array}\]

Mit diesen Werthen von \(F_{1}\), \(G_{1}\), \(F_{2}\), \(G_{2}\), \(\ldots\) und den aus \(n_{1}\), \(n_{2}\), \(\ldots\) fliessenden Werthen von
\[k_{1}=2\left(1-\frac{n'}{n}\right),\quad k_{2}=\frac{n'}{n},\quad k_{3}=k_{1}-k_{2},\quad k_{4}=k_{1}+k_{2}\]
finden sich nun für \(f_{1}\) und \(g_{1}\) die bereits in \Go{or-1-s105}{§. 105} erhaltenen Ausdrücke und nächstdem
\[\begin{array}{ll}f_{2}=\frac{3}{2}e'\cdot\frac{1}{1-k_{2}^{2}},&g_{2}=-3e'\cdot\frac{1}{k_{2}(1-k_{2}^{2})},\\[7pt] f_{3}=-\frac{21}{4}e'\cdot\frac{2+k_{3}}{k_{3}(k_{3}^{2}-1)},&g_{3}=\frac{21}{4}e'\cdot\frac{3+2k_{3}+k_{3}^{2}}{k_{3}^{2}(k_{3}^{2}-1)},\\[7pt] f_{4}=\frac{3}{4}e'\cdot\frac{2+k_{4}}{k_{4}(k_{4}^{2}-1)},&g_{4}=-\frac{3}{4}e'\cdot\frac{3+2k_{4}+k_{4}^{2}}{k_{4}^{2}(k_{4}^{2}-1)};\end{array}\]
und hiermit die gesuchten Coordinaten:
\[\begin{aligned}r&=a_{\prime}[1+f_{1}w\cos\lambda_{1}+f_{2}w\cos\alpha'\\ &\quad+f_{3}w\cos(\lambda_{1}-\alpha')+f_{4}w\cos(\lambda_{1}+\alpha')],\\ l&=\lambda+g_{1}w\sin\lambda_{1}+g_{2}w\sin\alpha'\\ &\quad+g_{3}w\sin(\lambda_{1}-\alpha')+g_{4}w\sin(\lambda_{1}+\alpha').\end{aligned}\]

\SecKey{1-s114}§. 114. Wegen der Excentricität der Sonnenbahn kommen demnach sowohl für den Radius Vector, als für die Länge, drei Gleichungen hinzu, welche die Anomalie der Sonne und den doppelten Winkelabstand des Mondes von der Sonne, das eine Mal um die Anomalie der Sonne vermindert, das andere Mal um dieselbe vermehrt, zu Argumenten haben, und deren Coefficienten Producte aus der Excentricität \(e'\) der Sonnenbahn in gewisse Functionen des Verhältnisses \(n':n\) zwischen den mittleren Bewegungen von Sonne und Mond sind. Um diese Coefficienten jetzt numerisch zu bestimmen, so ist
\[e'=0\cdot 016792,\quad k_{2}=\frac{n'}{n}=0\cdot 074801,\]
folglich
\[\begin{aligned}k_{1}&=2(1-k_{2})=1\cdot 8504,\\ k_{3}&=k_{1}-k_{2}=1\cdot 7756,\\ k_{4}&=k_{1}+k_{2}=1\cdot 9252.\end{aligned}\]

\NFolio{MB4}{183}Mit diesen Werthen für \(e'\), \(k_{2}\), \(\ldots\) und mit \(w=k_{2}^{2}=0\cdot 005595\) finden sich die Werthe von
\[f_{2}w=0\cdot 000142,\quad f_{3}w=-0\cdot 000487,\quad f_{4}w=0\cdot 000053.\]

Ferner ergeben sich, wenn man für \(w\) seinen in Secunden ausgedrückten Werth \(=1154''1\) (\Go{or-1-s106}{§. 106}) nimmt:
\[g_{2}w=-13'\,2'',\quad g_{3}w=2'\,25'',\quad g_{4}w=-15'';\]
und es wird daher und nach \Go{or-1-s106}{§. 106}:
\[\begin{aligned}\frac{r}{a_{\prime}}&=1-0\cdot 007204\cos\lambda_{1}+0\cdot 000142\cos\alpha'\\ &\quad-0\cdot 000487\cos(\lambda_{1}-\alpha')+0\cdot 000053\cos(\lambda_{1}+\alpha'),\\ l&=\lambda+35'\,12''\sin\lambda_{1}-13'\,2''\sin\alpha'\\ &\quad+2'\,25''\sin(\lambda_{1}-\alpha')-15''\sin(\lambda_{1}+\alpha').\end{aligned}\]

Aus dem Werthe für \(r\) fliesst noch die Horizontalparallaxe (\Go{or-1-s110}{§. 110}) oder \(\frac{a_{\prime}}{r}.57'\,1''\)
\[\begin{aligned}&=57'\,1''+24''6\cos\lambda_{1}-0''5\cos\alpha'\\ &\quad+1''7\cos(\lambda_{1}-\alpha')-0''2\cos(\lambda_{1}+\alpha').\end{aligned}\]

Nach \Sp{Damoiseau} sind die Coefficienten der drei letzten Glieder für die Länge
\[-11'\,13''0;\quad+2'\,45''5;\quad-24''6;\]
für die Horizontalparallaxe:
\[-0''3;\quad+1''9;\quad-0''3.\]

\SecKey{1-s115}§. 115. Unter den jetzt gefundenen, von der Excentricität der Sonnenbahn herrührenden Gleichungen ist die bei weitem beträchtlichste die Gleichung für die Länge, deren Argument die mittlere Anomalie der Sonne, und deren Coefficient nach unserer Rechnung \(-13'\), richtiger \(-11'\), ist. Sie ist eben so, wie die Variation, von \Sp{Tycho de Brahe} entdeckt worden, und wird, weil sie zu ihrer Periode ein (anomalistisches) Jahr hat, die \Sp{jährliche Gleichung} genannt.

Das Argument dieser Gleichung ist dasselbe, welches die Mittelpunktsgleichung der Sonne, \(+2e'\sin\alpha'\), hat, nur das Zeichen das entgegengesetzte. Lassen wir daher die übrigen Gleichungen unberücksichtigt, so ist zufolge der jährlichen Gleichung der wahre Mondsort desto mehr --- bis auf \(11'\) --- dem mittleren voraus oder hinter ihm zurück, je mehr der wahre Sonnenort hinter dem mittleren \NFolio{MB4}{184}zurück oder ihm voraus ist. Es wird mithin auch die wahre Winkelgeschwindigkeit des Mondes grösser oder kleiner als die mittlere sein, je nachdem die wahre Winkelgeschwindigkeit der Sonne kleiner oder grösser als ihre mittlere ist.

Dasselbe giebt auch geradezu die aus der Länge \(\lambda-11'\,13''\sin\alpha'\) nach \Go{or-1-s35}{§. 35} gefolgerte Geschwindigkeit
\[=n-11'\,13''.\sin 1''.n'\cos\alpha'=n(1-0\cdot 000244\cos\alpha')\]
zu erkennen, wonach die grössten und kleinsten Werthe der wahren Geschwindigkeit \(=1\pm 0\cdot 000244\) der mittleren sind und für \(\alpha'=180^{\circ}\) und \(=0^{\circ}\), also dann stattfinden, wenn die Sonne in der Erdferne und in der Erdnähe ist und daher ihre kleinste und ihre grösste Geschwindigkeit hat.

Auf ähnliche Weise verhält es sich auch mit dem Radius Vector des Mondes. Denn die Gleichung für denselben, welche mit der jährlichen Gleichung einerlei Argument hat, ist \(+0\cdot 000142\cos\alpha'\), und folglich der Radius des Mondes am grössten, wenn \(\alpha'=0^{\circ}\) und mithin der Radius der Sonne am kleinsten ist; dagegen ist der Radius des Mondes am kleinsten für \(\alpha'=180^{\circ}\), wo der Radius der Sonne am grössten ist.

\emph{In dem Halbjahre also, in welchem sich die Sonne von der Erde entfernt und ihre Geschwindigkeit sich verringert (vom 1. Januar bis 2. Juli), kommt der Mond der Erde näher und seine Geschwindigkeit wächst. In dem folgenden Halbjahre aber, in welchem sich die Sonne der Erde wieder nähert und ihre Geschwindigkeit zunimmt, entfernt sich der Mond von der Erde und seine Geschwindigkeit nimmt ab.}

\SecKey{1-s116}§. 116. Um uns den Grund dieser Erscheinung unmittelbar aus der Natur der störenden Kraft deutlich zu machen, dürfen wir nur erwägen, dass diese Kraft, abgesehen von einem bestimmten Orte des Mondes in seiner Bahn, den Mond von der Erde zu entfernen strebt (\Go{or-1-s102}{§. 102}), und dieses offenbar desto stärker, je näher die Sonne der Erde ist. Das Glied, welches diese von einem bestimmten Orte des Mondes unabhängige Kraft darstellt, ist das in \(T_{1}\) vorkommende Glied \(\frac{a'^{3}}{2r'^{3}}w\) (\Go{or-1-s113}{§. 113}) und giebt damit zu erkennen, dass diese Kraft dem Würfel der Entfernung der Sonne von der Erde umgekehrt proportional ist.

Je nachdem sich daher die Sonne der Erde nähert oder von ihr entfernt, muss der Radius des Mondes wachsen oder abnehmen; und da die Kraft selbst, welche dieses bewirkt, in der Richtung des Radius wirkt, mithin seine Flächengeschwindigkeit unverändert lässt, \NFolio{MB4}{185}so wird im ersteren Falle seine Winkelgeschwindigkeit kleiner, im letzteren grösser werden.

\Sp{Zusatz}. Dass sich bei der jetzt in Rede stehenden Ungleichheit die Flächengeschwindigkeit nicht ändert, geht auch leicht aus den diese gestörte Bewegung ausdrückenden Formeln
\[r=a_{\prime}[1+f_{2}w\cos\alpha']\text{ und }l=\lambda+g_{2}w\sin\alpha'\]
hervor. Bedeutet nämlich, wie in \Go{or-1-s35}{§. 35}, \(l'\) die Geschwindigkeit von \(l\), so ist
\[l'=n+n'g_{2}w\cos\alpha'=n(1+k_{2}g_{2}w\cos\alpha'),\]
und damit die doppelte Flächengeschwindigkeit (ebendas.)
\[\begin{aligned}=rrl'&=a_{\prime}^{2}n(1+2f_{2}w\cos\alpha')(1+k_{2}g_{2}w\cos\alpha')\\ &=a_{\prime}^{2}n[1+(2f_{2}+k_{2}g_{2})w\cos\alpha']=a_{\prime}^{2}n,\end{aligned}\]
also constant, weil nach den in \Go{or-1-s113}{§. 113} für \(f_{2}\) und \(g_{2}\) gefundenen Werthen \(2f_{2}+k_{2}g_{2}=0\) ist.

\ShortRule
\Head{\HeadMark{1-h793}{Fünftes Kapitel. Von der Evection}Fünftes Kapitel.\NL Von der Evection.}
\SecKey{1-s117}§. 117. Wir haben in dem Vorhergehenden eine sehr nahe kreis- und gleichförmige Bewegung gefunden, welche der in seinem Laufe um die Erde von der Sonne gestörte Mond möglicher Weise haben kann, und in dem Falle auch wirklich haben würde, wenn irgend einmal seinem Radius Vector und seiner Länge, so wie den Geschwindigkeiten, mit denen sich beide ändern, diejenigen Werthe zugekommen wären, welche aus den vorhin (\Go{or-1-s114}{§. 114}) für \(r\) und \(l\) erhaltenen Ausdrücken fliessen (\Go{or-1-s25}{§. 25}).

Statt dieser Bewegung, die sich von einer vollkommen kreis- und gleichförmigen nur durch die mit \(w\) behafteten Glieder unterscheidet, geben aber die Beobachtungen deutlich genug eine Ellipse als Grundform der Mondsbahn zu erkennen. Die Excentricität dieser Ellipse ist \(=\frac{1}{18}\), und die daraus folgende Mittelpunktsgleichung (\Go{or-1-s43}{§. 43}) hat einen Coefficienten, \(=6^{\circ}\,17'\), der bedeutend grösser als \NFolio{MB4}{186}der Coefficient jeder Störungsgleichung ist. Wir wollen daher in dem Folgenden statt der vorigen Kreisform diese elliptische der Rechnung zum Grunde legen und untersuchen, ob und was für neue Ungleichheiten bei dieser Hypothese zum Vorschein kommen; denn nur auf solche Weise können wir hoffen, die Formeln der Theorie mit den Beobachtungen in die zu wünschende Uebereinstimmung zu bringen.

\SecKey{1-s118}§. 118. Bezeichnet \(e\) die Excentricität der Mondsbahn und \(\alpha\) die mittlere Anomalie des Mondes, so wird sein elliptischer Ort, mit Weglassung der zweiten und höheren Potenzen von \(e\), durch
\[r=a(1-e\cos\alpha)\text{ und }l=\lambda+2e\sin\alpha\]
bestimmt. Um daher die bei dem elliptischen Laufe des Mondes statt habenden Störungen zu finden, wollen wir zunächst diese elliptischen Werthe von \(r\) und \(l\) in den mit \(w\) multiplicirten Gliedern von \(T\) und \(V\) substituiren. Denn damit werden \(T\) und \(V\) noch immer bis auf die erste Potenz von \(w\) genau, und somit alle die Störungen zu liefern im Stande sein, welche \(w\) und \(ew\), so wie \(e'w\), zu Factoren haben. Weil ferner das Glied mit dem Factor \(ee'w\), als einer höheren Ordnung angehörig, hier ausser Betracht bleibt (\Go{or-1-s100}{§. 100}), und wir daher auch jetzt mit Berücksichtigung von \(e'\) keine anderen Glieder, als die schon in \Go{or-1-s113}{§§. 113} und \Go{or-1-s114}{114} entwickelten, finden würden, so nehmen wir gegenwärtig für die Sonnencoordinaten \(r'\) und \(l'\) schlechthin ihre mittleren Werthe \(a'\) und \(\lambda'\) und schreiben demnach statt der in \Go{or-1-s99}{§. 99} für \(T_{1}\) und \(V_{1}\) aufgestellten Formeln:
\[\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{r}{2a}w[1+3\cos 2(l-\lambda')],\\ V_{1}&=-\frac{3r}{2a}w\sin 2(l-\lambda').\end{aligned}\]

Nun ist mit Anwendung der elliptischen Werthe von \(r\) und \(l\) (vergl. \Go{or-1-s113}{§. 113}):
\[\begin{aligned}2(l-\lambda')&=\lambda_{1}+4e\sin\alpha,\quad\text{wo }\lambda_{1}=2(\lambda-\lambda'),\\ \cos 2(l-\lambda')&=\cos\lambda_{1}-2e\cos(\lambda_{1}-\alpha)+2e\cos(\lambda_{1}+\alpha),\\ \sin 2(l-\lambda')&=\sin\lambda_{1}-2e\sin(\lambda_{1}-\alpha)+2e\sin(\lambda_{1}+\alpha),\\ \frac{r}{a}\cos 2(l-\lambda')&=\cos\lambda_{1}-\frac{5}{2}e\cos(\lambda_{1}-\alpha)+\frac{3}{2}e\cos(\lambda_{1}+\alpha),\\ \frac{r}{a}\sin 2(l-\lambda')&=\sin\lambda_{1}-\frac{5}{2}e\sin(\lambda_{1}-\alpha)+\frac{3}{2}e\sin(\lambda_{1}+\alpha).\end{aligned}\]

\NFolio{MB4}{187}Hiermit wird
\[\EqKey{or-eq-798-1}\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{1}{2}w-\frac{1}{2}ew\cos\alpha+\frac{3}{2}w\cos\lambda_{1}\\ &\quad-\frac{15}{4}ew\cos(\lambda_{1}-\alpha)+\frac{9}{4}ew\cos(\lambda_{1}+\alpha),\end{aligned}\tag{1}\]
\[\EqKey{or-eq-798-2}V_{1}=-\frac{3}{2}w\sin\lambda_{1}+\frac{15}{4}ew\sin(\lambda_{1}-\alpha)-\frac{9}{4}ew\sin(\lambda_{1}+\alpha).\tag{2}\]

Wir erkennen hieraus, dass \(r\) und \(l\), bei Berücksichtigung der Excentricität der Mondsbahn, ausser den uns schon bekannten Gliedern, welche \(\lambda_{1}\) zum Argument und \(w\) zum Factor haben, noch mit \(ew\) multiplicirte Störungsglieder erhalten, deren Argumente \(\alpha\), \(\lambda_{1}-\alpha\) und \(\lambda_{1}+\alpha\) sind. Indem wir daher alle diese Glieder zu den elliptischen Werthen von \(r\) und \(l\) hinzufügen und den mittleren Werth von \(r\) um die Constante \(acw\) vergrössern (\Go{or-1-s105}{§. 105}), setzen wir:
\[\EqKey{or-eq-799-3}\begin{aligned}\frac{r}{a}&=1-e\cos\alpha+cw+f_{0}ew\cos\alpha+f_{1}w\cos\lambda_{1}\\ &\quad+f_{5}ew\cos(\lambda_{1}-\alpha)+f_{6}ew\cos(\lambda_{1}+\alpha),\end{aligned}\tag{3}\]
\[\EqKey{or-eq-799-4}\begin{aligned}l&=\lambda+2e\sin\alpha+g_{0}ew\sin\alpha+g_{1}w\sin\lambda_{1}\\ &\quad+g_{5}ew\sin(\lambda_{1}-\alpha)+g_{6}ew\sin(\lambda_{1}+\alpha),\end{aligned}\tag{4}\]
und suchen nun die Zahlen \(c\), \(f_{0}\), \(g_{0}\), \(\ldots\) so zu bestimmen, dass die aus \Go{or-eq-799-3}{(3)} und \Go{or-eq-799-4}{(4)} zu folgernden Kräfte mit \Go{or-eq-798-1}{(1)} und \Go{or-eq-798-2}{(2)} identisch werden. Hierzu sind aber die in \Go{or-1-s34}{§. 34} entwickelten und bisher benutzten Formeln nicht mehr ausreichend, weil jetzt nicht mehr, wie dort vorausgesetzt wurde, alle die zu den mittleren Werthen von \(r\) und \(l\) hinzugefügten Glieder so klein sind, dass ihre Producte in einander vernachlässigt werden können. Es ist nämlich \(r\) sowohl, als \(l\), von der Form
\[A+Be+Cw+Dew,\]
und es kann daher das Product aus den Gliedern \(Be\) und \(Cw\) gegen das letzte Glied \(Dew\) nicht unbeachtet bleiben. Auch würde, weil nach der Annahme in \Go{or-1-s100}{§. 100}, \(e\) von der ersten und \(w\) von der zweiten, also \(ew\) von der dritten Ordnung ist, noch das Quadrat und der Cubus von \(Be\) mit zu berücksichtigen sein. Da aber die Glieder ohne \(w\) zur rein elliptischen Bewegung gehören, und wir es hier nur mit der Entwickelung der von der Störung herrührenden und daher in \(w\) multiplicirten Glieder zu thun haben, so brauchen wir auf die höheren Potenzen von \(e\) keine Rücksicht zu nehmen.

Um, diesen Bemerkungen gemäss, zuerst das in \Go{or-eq-798-1}{(1)} vorkommende Glied \(-\frac{a^{2}}{r^{2}}\) zu entwickeln, setzen wir:
\[-e\cos\alpha+cw+f_{0}ew\cos\alpha+f_{1}w\cos\lambda_{1}+\ldots=x\] \NFolio{MB4}{188}und damit
\[\frac{r}{a}=1+x.\]

Hieraus folgt, bis auf die zweite Potenz von \(x\) genau:
\[\frac{a^{2}}{r^{2}}=1-2x+3x^{2}.\]
Es ist aber mit Weglassung der zweiten Potenzen von \(e\) und \(w\):
\[\begin{aligned}3x^{2}&=-6e\cos\alpha(cw+f_{1}w\cos\lambda_{1})\\ &=-6cew\cos\alpha-3f_{1}ew[\cos(\lambda_{1}-\alpha)+\cos(\lambda_{1}+\alpha)],\end{aligned}\]
folglich
\[\begin{aligned}\frac{a^{2}}{r^{2}}&=1+2e\cos\alpha-2cw-(6c+2f_{0})ew\cos\alpha-2f_{1}w\cos\lambda_{1}\\ &\quad-(3f_{1}+2f_{5})ew\cos(\lambda_{1}-\alpha)-(3f_{1}+2f_{6})ew\cos(\lambda_{1}+\alpha).\end{aligned}\]

Dieses in \Go{or-eq-798-1}{(1)} substituirt und der Kürze willen \(\lambda_{1}-\alpha=\lambda_{5}\) und \(\lambda_{1}+\alpha=\lambda_{6}\) gesetzt, erhalten wir:
\[\EqKey{or-eq-802-1S}\begin{aligned}T_{1}&=-1+(2c+\frac{1}{2})w-2e\cos\alpha+(6c+2f_{0}-\frac{1}{2})ew\cos\alpha\\ &\quad+(2f_{1}+\frac{3}{2})w\cos\lambda_{1}+(3f_{1}+2f_{5}-\frac{15}{4})ew\cos\lambda_{5}\\ &\quad+(3f_{1}+2f_{6}+\frac{9}{4})ew\cos\lambda_{6},\end{aligned}\tag{1*}\]
\[\EqKey{or-eq-802-2S}V_{1}=-\frac{3}{2}w\sin\lambda_{1}+\frac{15}{4}ew\sin\lambda_{5}-\frac{9}{4}ew\sin\lambda_{6}.\tag{2*}\]

\SecKey{1-s119}§. 119. Wir haben nunmehr \(T_{1}\) und \(V_{1}\) aus den in \Go{or-eq-799-3}{(3)} und \Go{or-eq-799-4}{(4)} für \(r\) und \(l\) angenommenen Werthen herzuleiten. Da aus den angegebenen Gründen von der Methode in \Go{or-1-s112}{§. 112} hier kein Gebrauch gemacht werden kann, so wollen wir die allgemein gültigen Formeln \((D)\) in \Go{or-1-s36}{§. 36} anwenden. Bedeuten demnach im jetzigen Paragraphen, wie dort, \(r'\) und \(l'\) die Geschwindigkeiten von \(r\) und \(l\), \(r''\) und \(l''\) die von \(r'\) und \(l'\), und setzen wir die constanten Geschwindigkeiten, mit denen sich die Argumente
\[\lambda,\quad\alpha,\quad\lambda_{1},\quad\lambda_{5},\quad\lambda_{6}\]
ändern, resp.
\[=n,\quad k_{0}n,\quad k_{1}n,\quad k_{5}n,\quad k_{6}n,\]
wobei noch zu bemerken, dass \(k_{0}\) entweder \(=1\), oder von \(1\) doch nur sehr wenig verschieden ist. Denn bezeichnet \(\omega\) die Länge des Perigäums des Mondes, so ist (\Go{or-1-s45}{§. 45})
\[\alpha=\lambda-\omega.\]
In der elliptischen Theorie ist aber \(\omega\) von constanter Länge, folglich \NFolio{MB4}{189}die Geschwindigkeiten \(n\) und \(k_{0}n\) von \(\lambda\) und \(\alpha\) einander gleich, folglich \(k_{0}=1\). Sollte daher \(k_{0}\) von \(1\) abweichen, also \(\omega\) sich ändern, so könnte dieses nur in Folge der Störung geschehen, und es muss mithin der Unterschied zwischen \(k_{0}\) und \(1\), wenn anders ein solcher stattfindet, von gleicher Ordnung mit \(w\) sein; woraus noch folgt, dass in allen den Gliedern, welche bereits \(w\) als Factor enthalten, \(k_{0}\) geradezu \(=1\) gesetzt werden kann.

Es findet sich somit:
\[\begin{aligned}\frac{r'}{na}&=k_{0}e\sin\alpha-f_{0}ew\sin\alpha-k_{1}f_{1}w\sin\lambda_{1}\\ &\quad-k_{5}f_{5}ew\sin\lambda_{5}-k_{6}f_{6}ew\sin\lambda_{6},\\ \frac{r''}{nna}&=k_{0}^{2}e\cos\alpha-f_{0}ew\cos\alpha-k_{1}^{2}f_{1}w\cos\lambda_{1}\\ &\quad-k_{5}^{2}f_{5}ew\cos\lambda_{5}-k_{6}^{2}f_{6}ew\cos\lambda_{6},\\ \frac{l'}{n}&=1+2k_{0}e\cos\alpha+g_{0}ew\cos\alpha+k_{1}g_{1}w\cos\lambda_{1}\\ &\quad+k_{5}g_{5}ew\cos\lambda_{5}+k_{6}g_{6}ew\cos\lambda_{6},\\ \frac{l''}{nn}&=-2k_{0}^{2}e\sin\alpha-g_{0}ew\sin\alpha-k_{1}^{2}g_{1}w\sin\lambda_{1}\\ &\quad-k_{5}^{2}g_{5}ew\sin\lambda_{5}-k_{6}^{2}g_{6}ew\sin\lambda_{6}.\end{aligned}\]

Hieraus folgt weiter mit der Berücksichtigung, dass
\[\begin{aligned}\cos\alpha\cos\lambda_{1}&=\frac{1}{2}\cos\lambda_{5}+\frac{1}{2}\cos\lambda_{6},\\ \sin\alpha\cos\lambda_{1}&=-\frac{1}{2}\sin\lambda_{5}+\frac{1}{2}\sin\lambda_{6},\\ \cos\alpha\sin\lambda_{1}&=\frac{1}{2}\sin\lambda_{5}+\frac{1}{2}\sin\lambda_{6}\end{aligned}\]
ist:
\[\begin{aligned}\frac{l'^{2}}{nn}&=1+4k_{0}e\cos\alpha+2g_{0}ew\cos\alpha+2k_{1}g_{1}w\cos\lambda_{1}\\ &\quad+2(k_{1}g_{1}+k_{5}g_{5})ew\cos\lambda_{5}+2(k_{1}g_{1}+k_{6}g_{6})ew\cos\lambda_{6},\\ \frac{rl'^{2}}{nna}&=1+cw+(4k_{0}-1)e\cos\alpha+(4c+f_{0}+2g_{0})ew\cos\alpha\\ &\quad+(f_{1}+2k_{1}g_{1})w\cos\lambda_{1}+(f_{5}+2f_{1}+k_{1}g_{1}+2k_{5}g_{5})ew\cos\lambda_{5}\\ &\quad+(f_{6}+2f_{1}+k_{1}g_{1}+2k_{6}g_{6})ew\cos\lambda_{6};\end{aligned}\]
folglich
\[\EqKey{or-eq-805-5}\begin{aligned}T_{1}=\frac{r''-rl'^{2}}{nna}&=-1-cw+F_{0}e\cos\alpha+F_{1}w\cos\lambda_{1}\\ &\quad+F_{5}ew\cos\lambda_{5}+F_{6}ew\cos\lambda_{6},\end{aligned}\tag{5}\]
wo
\[\begin{aligned}F_{0}&=-4k_{0}+1+k_{0}^{2}-2(2c+f_{0}+g_{0})w,\\ F_{1}&=-(1+k_{1}^{2})f_{1}-2k_{1}g_{1},\\ F_{5}&=-2f_{1}-k_{1}g_{1}-(1+k_{5}^{2})f_{5}-2k_{5}g_{5},\\ F_{6}&=-2f_{1}-k_{1}g_{1}-(1+k_{6}^{2})f_{6}-2k_{6}g_{6};\end{aligned}\] \NFolio{MB4}{190}und nachdem man ähnlicher Weise \(\frac{rl''}{nna}\) und \(\frac{r'l'}{nna}\) entwickelt hat:
\[\EqKey{or-eq-805-6}\begin{aligned}V_{1}=\frac{2r'l'+rl''}{nna}&=G_{0}e\sin\alpha+G_{1}w\sin\lambda_{1}\\ &\quad+G_{5}ew\sin\lambda_{5}+G_{6}ew\sin\lambda_{6},\end{aligned}\tag{6}\]
wo
\[\begin{aligned}G_{0}&=2k_{0}-2f_{0}w-2k_{0}^{2}-g_{0}w-2cw,\\ G_{1}&=-2k_{1}f_{1}-k_{1}^{2}g_{1},\\ G_{5}&=-2k_{5}f_{5}-2k_{1}f_{1}-k_{1}g_{1}-k_{5}^{2}g_{5}+\frac{1}{2}k_{1}^{2}g_{1}+f_{1},\\ G_{6}&=-2k_{6}f_{6}-2k_{1}f_{1}+k_{1}g_{1}-k_{6}^{2}g_{6}+\frac{1}{2}k_{1}^{2}g_{1}-f_{1}.\end{aligned}\]

\SecKey{1-s120}§. 120. Um nun, was das Ziel unserer Aufgabe ist, die Werthe der Coefficienten in den Ausdrücken \Go{or-eq-799-3}{(3)} und \Go{or-eq-799-4}{(4)} für \(r\) und \(l\) zu bestimmen und uns überhaupt zu vergewissern, dass die für \(r\) und \(l\) angenommenen Formen die richtigen sind, müssen wir die jetzt auf doppelte Weise ausgedrückten Werthe von \(T_{1}\) und \(V_{1}\) in Bezug auf die einzelnen Argumente \(\alpha\), \(\lambda_{1}\), \(\lambda_{5}\), \(\lambda_{6}\) mit einander vergleichen.

Es giebt aber die Vergleichung der zwei Werthe von \(T_{1}\) in \Go{or-eq-802-1S}{(1*)} und \Go{or-eq-805-5}{(5)}:
\[-c=2c+\frac{1}{2},\tag*{[1]}\]
\[F_{0}=-2+(6c+2f_{0}-\frac{1}{2})w,\tag*{[2]}\]
\[F_{1}=2f_{1}+\frac{3}{2},\tag*{[3]}\]
\[F_{5}=3f_{1}+2f_{5}-\frac{15}{4},\tag*{[4]}\]
\[F_{6}=3f_{1}+2f_{6}+\frac{9}{4};\tag*{[5]}\]
und die Vergleichung der zwei Werthe von \(V_{1}\) in \Go{or-eq-802-2S}{(2*)} und \Go{or-eq-805-6}{(6)}:
\[\begin{array}{llll}\text{[6]}&G_{0}=0,&\text{[8]}&G_{5}=\frac{15}{4},\\[7pt] \text{[7]}&G_{1}=-\frac{3}{2},&\text{[9]}&G_{6}=-\frac{9}{4}.\end{array}\]

Aus der ersten dieser neun Gleichungen folgt \(c=-\frac{1}{6}\), wie schon früher gefunden worden. Von den acht übrigen Gleichungen, in denen man sich für \(F_{0}\), \(\ldots\) \(G_{0}\), \(\ldots\) ihre Werthe aus \Go{or-1-s119}{§. 119} substituirt denken muss, geben [3] und [7] die schon in \Go{or-1-s105}{§. 105} entwickelten Coefficienten \(f_{1}\) und \(g_{1}\) der Variation. Die Gleichungen [2] und [6] werden im folgenden Kapitel näher betrachtet werden. Für jetzt wollen wir aus den noch übrigen vier Gleichungen die Coefficienten der Argumente \(\lambda_{5}\) und \(\lambda_{6}\) zu bestimmen suchen. Dieses \NFolio{MB4}{191}ist aber ganz leicht; denn es werden nach der eben gedachten Substitution, und wenn man die Zahlen
\[\left.\begin{aligned}\frac{15}{4}-5f_{1}-k_{1}g_{1}&=p_{5},\\ -\frac{15}{4}+f_{1}-2k_{1}f_{1}-k_{1}g_{1}+\frac{1}{2}k_{1}^{2}g_{1}&=q_{5},\\ -\frac{9}{4}-5f_{1}-k_{1}g_{1}&=p_{6},\\ \frac{9}{4}-f_{1}-2k_{1}f_{1}+k_{1}g_{1}+\frac{1}{2}k_{1}^{2}g_{1}&=q_{6}\end{aligned}\right\}\tag{M}\]
setzt, die Gleichungen erhalten:
\[p_{5}=(3+k_{5}^{2})f_{5}+2k_{5}g_{5},\tag*{[4]}\]
\[q_{5}=2k_{5}f_{5}+k_{5}^{2}g_{5},\tag*{[8]}\]
\[p_{6}=(3+k_{6}^{2})f_{6}+2k_{6}g_{6},\tag*{[5]}\]
\[q_{6}=2k_{6}f_{6}+k_{6}^{2}g_{6}.\tag*{[9]}\]

Aus den zwei ersten derselben ergeben sich:
\[\left.\begin{aligned}&f_{5}=-\frac{k_{5}p_{5}-2q_{5}}{k_{5}(1-k_{5}^{2})},\quad g_{5}=\frac{2k_{5}p_{5}-(3+k_{5}^{2})q_{5}}{k_{5}^{2}(1-k_{5}^{2})},\\ &\text{und aus den zwei letzten:}\\ &f_{6}=-\frac{k_{6}p_{6}-2q_{6}}{k_{6}(1-k_{6}^{2})},\quad g_{6}=\frac{2k_{6}p_{6}-(3+k_{6}^{2})q_{6}}{k_{6}^{2}(1-k_{6}^{2})}.\end{aligned}\right\}\tag{N}\]

\SecKey{1-s121}§. 121. Um nach den jetzt erhaltenen Formeln die Werthe von \(f_{5}\), \(g_{5}\), \(f_{6}\), \(g_{6}\) numerisch zu bestimmen, haben wir die Zahlenwerthe von \(f_{1}\), \(g_{1}\), \(k_{1}\), \(k_{5}\), \(k_{6}\) zu wissen nöthig. Von diesen sind die drei ersten schon in \Go{or-1-s106}{§. 106} berechnet worden, nämlich:
\[f_{1}=-1\cdot 2876,\quad g_{1}=1\cdot 8297,\quad k_{1}=1\cdot 8504\]

Da ferner \(\lambda_{5}=\lambda_{1}-\alpha\), \(\lambda_{6}=\lambda_{1}+\alpha\), und hier \(k_{0}=1\) ist, so haben wir
\[k_{5}=k_{1}-1=0\cdot 8504,\quad k_{6}=k_{1}+1=2\cdot 8504.\]
Hiermit finden sich nach \((M)\) die Zahlen
\[\begin{array}{ll}p_{5}=6\cdot 8023,&p_{6}=p_{5}-6=0\cdot 8023,\\ q_{5}=-0\cdot 5257,&q_{6}=14\cdot 8209.\end{array}\]
Mit diesen Werthen für \(k\), \(p\), \(q\) ergeben sich nach \((N)\)
\[\begin{array}{ll}f_{5}=-29\cdot 039,&f_{6}=-1\cdot 3469,\\ g_{5}=67\cdot 568,&g_{6}=2\cdot 7692.\end{array}\]

Nun ist die Excentricität der Mondsbahn
\NFolio{MB4}{192}\[e=0\cdot 054844\]
und \(w=0\cdot 0055952\), oder in Secunden (\Go{or-1-s106}{§. 106}) gleich \(1154''1\); folglich
\[\begin{array}{ll}f_{5}ew=-0\cdot 008911,&f_{6}ew=-0\cdot 000413\\ g_{5}ew=1^{\circ}\,11'\,17'',&g_{6}ew=2'\,55''.\end{array}\]

Mit Berücksichtigung der Excentricität der Mondsbahn erhalten wir demnach zu den bereits gefundenen folgende neue Störungsgleichungen
\[\begin{aligned}&\text{für die Länge: }&&+1^{\circ}\,11'\,17''\sin\lambda_{5}+2'\,55''\sin\lambda_{6},\\ &\text{für den Radius Vector: }&&-0\cdot 008911\cos\lambda_{5}-0\cdot 000413\cos\lambda_{6}.\end{aligned}\]

Endlich ist, um die Parallaxe zu bestimmen (\Go{or-1-s118}{§. 118}):
\[\frac{a}{r}=\frac{1}{1+x}=1-x+x^{2}.\]
Es ist aber, wenn wir in \(x\) und \(x^{2}\) bloss die Glieder, deren Argumente \(\lambda_{5}\) und \(\lambda_{6}\) sind, berücksichtigen:
\[\begin{aligned}x&=f_{5}ew\cos\lambda_{5}+f_{6}ew\cos\lambda_{6},\\ x^{2}&=-f_{1}ew\cos\lambda_{5}-f_{1}ew\cos\lambda_{6}.\end{aligned}\]

Die hierher gehörigen Gleichungen der Parallaxe sind demnach:
\[\begin{aligned}&-57'\,1''.ew[(f_{5}+f_{1})\cos\lambda_{5}+(f_{6}+f_{1})\cos\lambda_{6}]\\ &\quad=+31''9\cos\lambda_{5}+2''8\cos\lambda_{6},\end{aligned}\]
wo
\[\lambda_{5}=2(\lambda-\lambda')-\alpha\text{ und }\lambda_{6}=2(\lambda-\lambda')+\alpha.\]

Bei \Sp{Damoiseau} sind die Coefficienten dieser Gleichungen
\[\begin{array}{lrr}\text{für die Länge:}&+1^{\circ}\,16'\,28''2,&+3'\,12''2,\\ \text{für die Parallaxe:}&+34''4,&+3''1.\end{array}\]

\SecKey{1-s122}§. 122. Die grösste unter den somit gefundenen Gleichungen, so wie unter allen Störungsgleichungen überhaupt, ist die Gleichung für die Länge, welche \(2(\lambda-\lambda')-\alpha\), d. i. das Doppelte der mittleren Winkelentfernung des Mondes von der Sonne, vermindert um die mittlere Anomalie des Mondes, zum Argumente hat. Sie wird die \Sp{Evection} genannt und kann die Länge des Mondes bis auf \(1^{\circ}\,16'\,28''\) (nach \Sp{Damoiseau}) ändern.

Im Neu- und Vollmonde ist \(2(\lambda-\lambda')=0\) und \(=360^{\circ}\), folglich \(\sin\lambda_{5}=-\sin\alpha\), und die Evection
\[=-1^{\circ}\,16'\sin\alpha.\] \NFolio{MB4}{193}Letztere vermengt sich daher in den Syzygien mit der Mittelpunktsgleichung \(=6^{\circ}\,17'\sin\alpha\), die dadurch auf \(5^{\circ}\,1'\sin\alpha\) herabgeht, also um den ganzen Werth der Evection kleiner wird. In den Quadraturen dagegen, wo \(2(\lambda-\lambda')=180^{\circ}\) und \(=360^{\circ}+180^{\circ}\), wird die Evection
\[=+1^{\circ}\,16'\sin\alpha,\]
und die Mittelpunktsgleichung scheint dadurch in \(7^{\circ}\,33'\sin\alpha\) übergegangen, also um die ganze Evection vergrössert zu sein.

In den frühesten Zeiten bestimmten die Astronomen den Mondlauf nur aus Finsternissen, also aus Beobachtungen von Neu- und Vollmonden, und fanden hiernach die Mittelpunktsgleichung um den ganzen Betrag der Evection zu klein. \Sp{Hipparch}, Astronom der Alexandrinischen Schule im zweiten Jahrhunderte vor unserer Zeitrechnung, scheint der Erste gewesen zu sein, welcher den Mond auch in den Quadraturen beobachtete und dabei grosse Abweichungen von der bis dahin angenommenen Theorie fand. \Sp{Ptolemäus}, Astronom derselben Schule im zweiten Jahrhunderte nach Christus, bestimmte das Gesetz und die Grösse dieser Abweichungen und ward dadurch der Entdecker der Evection.

\SecKey{1-s123}§. 123. So wie die Evection die grösste unter den Störungsgleichungen der Länge ist, so zeichnet sich auch die Gleichung des Radius Vector, welche mit der Evection dasselbe Argument hat, als die grösste unter den Gleichungen des Radius aus. Die Wirkung, welche diese beiden Gleichungen in Vereinigung hervorbringen, lässt sich, wie ich noch zeigen will, durch eine nach einem sehr einfachen Gesetz erfolgende Aenderung der Form und Lage der Mondsellipse vorstellig machen.

Weil \(\alpha=\lambda-\omega\), so ist das Argument
\[2(\lambda-\lambda')-\alpha=\lambda-(2\lambda'-\omega).\]
Nun hat \(2\lambda'-\omega\), welches wir gleich \(\omega_{\prime}\) setzen wollen, im Vergleich mit \(\lambda\) eine nicht sehr beträchtliche Geschwindigkeit. Es ist ferner nach unserer Rechnung das Verhältniss
\[g_{5}:f_{5}=-2\cdot 33:1,\]
also nicht sehr vom Verhältnisse \(-2:1\) verschieden; um eben so viel nach \Sp{Damoiseau}, wo
\[f_{5}ew=-\frac{32''8}{57'\,1''}=-\frac{1}{104\cdot 3}\]
und
\NFolio{MB4}{194}\[g_{5}ew=1^{\circ}\,16'\,28''2.\sin 1''=\frac{1}{45\cdot 0},\]
also
\[g_{5}:f_{5}=-2\cdot 32:1\]
ist. Setzen wir daher
\[g_{5}ew=2e_{\prime},\text{ so ist nahe }f_{5}ew=-e_{\prime},\]
und die zwei in Rede stehenden Gleichungen der Länge und des Radius werden
\[2e_{\prime}\sin(\lambda-\omega_{\prime})\text{ und }-e_{\prime}\cos(\lambda-\omega_{\prime}),\]
also von derselben Form, wie bei einer rein elliptischen Bewegung, wo die Excentricität \(=e_{\prime}\) und die Länge des Perigäums \(=\omega_{\prime}\) ist.

Abgesehen von allen übrigen Störungen, ist demnach
\[\begin{aligned}\frac{r}{a_{\prime}}&=1-e\cos(\lambda-\omega)-e_{\prime}\cos(\lambda-\omega_{\prime}),\\ l&=\lambda+2e\sin(\lambda-\omega)+2e_{\prime}\sin(\lambda-\omega_{\prime});\end{aligned}\]
d. h. zu der elliptischen Ungleichheit, welche \(e\) zur Excentricität und \(\omega\) zur Länge des Perigäums hat, tritt wegen der Evection eine zweite hinzu, deren Elemente
\[e_{\prime}=\frac{1}{90}=\frac{1}{5}\cdot\frac{1}{18}=\frac{1}{5}e,\text{ und }\omega_{\prime}=2\lambda'-\omega\]
sind.

Diese zwei elliptischen Ungleichheiten lassen sich aber leicht zu einer einzigen verbinden. Denn löst man die Cosinus und Sinus auf bekannte Weise auf und setzt alsdann
\[\begin{aligned}e\cos\omega+e_{\prime}\cos\omega_{\prime}&=E\cos\Omega,\\ e\sin\omega+e_{\prime}\sin\omega_{\prime}&=E\sin\Omega,\end{aligned}\tag{$\alpha$}\]
so wird
\[\frac{r}{a_{\prime}}=1-E\cos(\lambda-\Omega)\text{ und }l=\lambda+2E\sin(\lambda-\Omega).\]

Die Evection, in Verbindung mit der ursprünglichen durch \(e\) und \(\omega\) bestimmten elliptischen Bewegung des Mondes, erzeugt daher wiederum eine elliptische Bewegung, welche durch \(E\) und \(\Omega\) bestimmt ist, nur dass letztere zwei Elemente sich ziemlich schnell und ungleichförmig ändern, während \(e\) constant ist, und \(\omega\), wie das folgende Kapitel lehren wird, langsam und der Zeit proportional zunimmt.

\SecKey{1-s124}§. 124. Das durch die Formeln \((\alpha)\) ausgedrückte Gesetz der Aenderung von \(E\) und \(\Omega\) lässt sich leicht graphisch veranschaulichen. \NFolio{MB4}{195}Sei in \(T\) (\Go{or-fig-MB4_195.39}{Fig. 39}) die Erde, \(TX\) die in der Ebene der Bewegung gezogene feste Linie, von welcher an die Längen gerechnet werden, und \(c\) der Mittelpunkt der Ellipse, welche der Mond ohne den Einfluss der Evection um \(T\) beschreibt, so ist \(XTc=180^{\circ}+\omega\) und, wenn man \(a_{\prime}=1\) setzt, \(Tc=e\). Sei ferner
\[TX^{\wedge}cC=180^{\circ}+\omega\Sic{25},\]
und
\[cC=e_{\prime},\]
so ist, wenn man die Seiten des Dreiecks \(TcC\) das eine Mal auf \(TX\), das andere Mal auf eine die \(TX\) rechtwinklig schneidende Linie projicirt:
\[\begin{aligned}TC\cos XTC&=-e\cos\omega-e_{\prime}\cos\omega_{\prime}=-E\cos\Omega,\\ TC\sin XTC&=-e\sin\omega-e_{\prime}\sin\omega_{\prime}=-E\sin\Omega,\end{aligned}\]
folglich
\[TC=E\text{ und }XTC=180^{\circ}+\Omega,\]
mithin \(C\) der Mittelpunkt der durch die Evection geänderten Ellipse.

\Figs{\OneFig{MB4_195.39}{39}}
Es ist aber
\[cC=e_{\prime}=\frac{1}{5}e=\frac{1}{5}Tc\]
und
\[Tc^{\wedge}cC=TX^{\wedge}cC-XTc=\omega_{\prime}-\omega=2(\lambda'-\omega),\]
wegen \(\omega_{\prime}=2\lambda'-\omega\); und wir schliessen daher:

\emph{Die Ellipse, welche der Mond um die in dem einen ihrer Brennpunkte befindliche Erde \(T\) beschreibt, erscheint durch die Wirkung der Evection ihrer Form und Lage nach dergestalt veränderlich, dass ihr Mittelpunkt \(C\) um den Mittelpunkt \(c\) der Ellipse, welche ohne den Einfluss der Evection statthaben würde, in einer Entfernung \(cC=\frac{1}{5}Tc\) einen Kreis beschreibt, und dieses auf solche Weise, dass der Winkel, welchen \(cC\) mit \(Tc\) macht, stets doppelt so gross ist, als der Winkel \((\lambda'-\omega)\) des Radius Vector der Sonne mit \(Tc\), und dass daher in Bezug auf \(Tc\) der Kreis während jedes Sonnenumlaufs zwei Mal von \(C\) beschrieben wird.}

Um die vorzüglicheren Fälle, welche hiernach während eines Sonnenumlaufs eintreten können, näher zu betrachten, nenne man \(C_{0}\) den Punkt, in welchem von der über \(c\) hinaus verlängerten Linie \(Tc\) der gedachte Kreis geschnitten wird, und theile letzteren von \(C_{0}\) aus nach der Linken herum in den Punkten \(C_{1}\), \(C_{2}\), \(C_{3}\) in vier \NFolio{MB4}{196}gleiche Theile. Heisse überdies \(S\) der Ort der Sonne, so ist allgemein
\[C_{0}cC=2cTS.\]
Wenn daher

1) \(cTS=0\) oder \(=180^{\circ}\), wenn also \(S\) in der Apsidenlinie des Mondes \(Tc\) steht, und folglich die Zeiten der Erdnähe und Erdferne des Mondes mit den Zeiten der Syzygien zusammenfallen, so ist \(C\) in \(C_{0}\). Die Excentricität \(TC\) hat dann folglich ihren grössten Werth
\[=TC_{0}=\frac{6}{5}\cdot\frac{1}{18}=\frac{1}{15},\]
und die Apsidenlinie hat ihre mittlere Lage \(Tc\). Ist aber

2) \(cTS=90^{\circ}\) oder \(=270^{\circ}\), also \(TS\) auf \(Tc\) perpendikular, und fallen mithin die Zeiten der Erdnähe und der Erdferne in die Zeiten der Quadraturen, so ist \(C_{2}\) der Ort von \(C\), also die Excentricität am kleinsten, nämlich
\[=TC_{2}=\frac{4}{5}\cdot\frac{1}{18}=\frac{1}{22\cdot 5},\]
und die Apsidenlinie ist abermals in ihrer mittleren Lage.

3) Wenn \(cTS\) dem \(1\)-, \(3\)-, \(5\)- oder \(7\)-fachen von \(45^{\circ}\) gleich wird, also zu den Zeiten, wo die Erdnähe und Erdferne in die Mitte zwischen die Syzygien und Quadraturen fallen, so ist \(C\) abwechselnd in \(C_{1}\) und \(C_{3}\). Die Excentricität, gleich \(TC_{1}=TC_{3}\), hat alsdann, nahe wenigstens, ihren mittleren Werth \(=\frac{1}{18}\), die Apsidenlinie aber ist von ihrer mittleren Lage \(Tc\) nach der einen oder anderen Seite am weitesten entfernt. --- Von dem Winkel, bis zu welchem sie sich von \(Tc\) entfernen kann, ist der Sinus gleich \(cC:Tc=\frac{1}{5}\), und daher der Winkel selbst \(=11\frac{1}{2}^{\circ}\).

Noch folgt aus der rechtläufigen Kreisbewegung von \(C\), dass, wenn die Excentricität am grössten (kleinsten) ist, die Apsidenlinie am schnellsten vorwärts (rückwärts) geht, und dass, wenn die Apsidenlinie sich von ihrer mittleren Lage am weitesten vorwärts (rückwärts) entfernt hat, die Excentricität am schnellsten abnimmt (zunimmt).

Mit diesem periodischen Vor- und Rückwärtsgehen der Apsidenlinie ist noch das sogleich näher zu behandelnde gleichförmige Vorrücken derselben zu verbinden, welches in einem siderischen Monate \(3^{\circ}\,3'\) beträgt, und wodurch es geschieht, dass in Bezug auf \(Tc\) die Sonne ihren Umlauf erst in \(411\cdot 78\) Tagen vollendet, und folglich der Punkt \(C\) seinen Kreis in \(205\cdot 89\) Tagen, also in einem siderischen Monat einen Bogen von \(47^{\circ}77\) beschreibt. Von \(T\) aus gesehen, erscheint dieser Bogen, wenn \(C_{0}\) seine Mitte ist, unter einem Winkel \NFolio{MB4}{197}von \(7\frac{3}{4}^{\circ}\), und, wenn \(C_{2}\) seine Mitte ist, unter einem Winkel von \(11^{\circ}\). In Bezug auf \(Tc\) beträgt daher das Vorwärtsgehen der Linie \(TC\), wenn es am schnellsten ist, in einem siderischen Monate \(7\frac{3}{4}^{\circ}\), und das schnellste Rückwärtsgehen während desselben Zeitraums \(11^{\circ}\). Da aber in dieser Zeit die Linie \(Tc\) um \(3^{\circ}\) unter den Sternen vorrückt, so beträgt in Bezug auf die Sterne die grösste rechtläufige Bewegung der Apsiden \(10\frac{3}{4}^{\circ}\), und \(103\) Tage später die grösste rückläufige Bewegung \(8^{\circ}\) in einem siderischen Monate.

\ShortRule
\Head{\HeadMark{1-h836}{Sechstes Kapitel. Von dem Vorwärtsgehen der Apsiden der Mondsbahn}Sechstes Kapitel.\NL Von dem Vorwärtsgehen der Apsiden der Mondsbahn.}
\SecKey{1-s125}§. 125. Als wir im vorigen Kapitel, die Excentricität der Mondsbahn berücksichtigend, die elliptischen Werthe von \(r\) und \(l\) in die mit \(w\) multiplicirten Glieder von \(T_{1}\) und \(V_{1}\) substituirten, gab uns die Analyse das Vorhandensein von drei neuen Ungleichheiten, deren Argumente
\[\alpha,\quad 2(\lambda-\lambda')-\alpha\text{ und }2(\lambda-\lambda')+\alpha\]
waren, zu erkennen. Von diesen Ungleichheiten haben wir bis jetzt bloss die den zwei letzteren Argumenten zugehörigen in Untersuchung genommen und ihre Coefficienten berechnet. Es bleibt uns daher noch übrig, die Coefficienten \(f_{0}\) und \(g_{0}\) der Glieder, welche \(\alpha\) oder die mittlere Anomalie des Mondes selbst zum Argumente haben, zu bestimmen.

Die hierzu dienenden Gleichungen sind [2] und [6] in \Go{or-1-s120}{§. 120}. Sie werden, nachdem man in ihnen für \(F_{0}\) und \(G_{0}\) ihre Werthe aus \Go{or-1-s119}{§. 119} substituirt und \(c=-\frac{1}{6}\) gesetzt hat:
\[-4k_{0}+3+k_{0}^{2}-(4f_{0}+2g_{0}-\frac{13}{6})w=0,\tag*{[2]}\]
\[2k_{0}-2k_{0}^{2}-(2f_{0}+g_{0}-\frac{1}{3})w=0.\tag*{[6]}\]

Hieraus lassen sich aber \(f_{0}\) und \(g_{0}\) nicht einzeln, sondern nur das Aggregat \(2f_{0}+g_{0}\), welches \(h\) heisse, bestimmen Dass dieses \NFolio{MB4}{198}so kommen musste, hätte man auch leicht vorhersehen können. Man setze zu dem Ende
\[e-f_{0}ew=e_{\prime}\text{ und }2e+g_{0}ew=2e_{\prime\prime},\]
wodurch die Gleichungen \Go{or-eq-799-3}{(3)} und \Go{or-eq-799-4}{(4)} in \Go{or-1-s118}{§. 118}:
\[\frac{r}{a}=1-e_{\prime}\cos\alpha+\ldots\text{ und }l=\lambda+2e_{\prime\prime}\sin\alpha+\ldots\]
werden. Den Gliedern \(-e\cos\alpha\) und \(2e\sin\alpha\) in den Formeln für \(r\) und \(l\) die Glieder \(f_{0}ew\cos\alpha\) und \(g_{0}ew\sin\alpha\) hinzufügen, ist daher eben so viel, als eine andere Excentricität \(e_{\prime}\) zur Berechnung von \(r\), eine andere \(e_{\prime\prime}\) zur Berechnung von \(l\) anwenden. Durch die Theorie der Störungen kann aber nichts weiter, als der Unterschied zwischen diesen Excentricitäten, welcher
\[e_{\prime\prime}-e_{\prime}=(f_{0}+\frac{1}{2}g_{0})ew=\frac{1}{2}hew\]
beträgt, ermittelt werden. Mit anderen Worten: in den Formeln für \(r\) und \(l\) ist der zu bestimmenden Constanten eine zu viel (\(e\), \(f_{0}\), \(g_{0}\) statt \(e_{\prime}\), \(e_{\prime\prime}\)) angenommen worden, und es kann folglich eine der Zahlen \(f_{0}\) und \(g_{0}\) nach Belieben bestimmt werden, z. B. \(f_{0}=0\), wodurch die beiden Excentricitäten \(=e\) und \(=e+\frac{1}{2}g_{0}ew\) werden, und wo daher \(\frac{1}{2}g_{0}ew\) ihr zu ermittelnder Unterschied ist.

Was ferner die in den Gleichungen [2] und [6] noch enthaltene Zahl \(k_{0}\) anlangt, so erhellet augenblicklich, dass diese nicht, wie bei der elliptischen Bewegung, der Einheit gleich sein kann, indem sich damit die Gleichungen auf die einander widersprechenden
\[-(2h-\frac{13}{6})w=0\text{ und }(h-\frac{1}{3})w=0\]
reduciren würden. Mithin ist \(k_{0}\) von \(1\) verschieden, und die zwei Gleichungen, aus denen wir anfangs \(f_{0}\) und \(g_{0}\) bestimmen zu können erwarteten, werden uns statt dessen zur Bestimmung des Aggregats \(2f_{0}+g_{0}=h\) und der Differenz \(k_{0}-1\) dienen.

In der That, setzt man letztere, weil sie nur von der Störung herrührt, gleich \(pw\), also
\[k_{0}=1+pw,\]
so wird
\[-4k_{0}+3+k_{0}^{2}=-2pw\text{ und }2k_{0}-2k_{0}^{2}=-2pw,\]
und die Gleichungen [2] und [6] gehen damit über in
\[-(2p+2h-\frac{13}{6})w=0,\tag*{[2*]}\]
\[-(2p+h-\frac{1}{3})w=0,\tag*{[6*]}\] \NFolio{MB4}{199}woraus \(h=\frac{11}{6}\) und \(p=-\frac{3}{4}\), also
\[e_{\prime\prime}=e_{\prime}(1+\frac{11}{12}w)\text{ und }k_{0}=1-\frac{3}{4}w\]
folgt. Es ist aber \(\omega=\lambda-\alpha\), und daher die Geschwindigkeit des Winkels \(\omega\), oder der Apsidenlinie, gleich der Geschwindigkeit von \(\lambda-\alpha\), d. i.
\[=n-k_{0}n=\frac{3}{4}nw.\]
Die Apsiden haben demnach eine gleichförmige und positive, d. i. vorwärtsgehende, Bewegung und ihre Umlaufszeit ist (\Go{or-1-s99}{§. 99})
\[\begin{aligned}&=360^{\circ}:\frac{3}{4}nw=\frac{4}{3}\cdot\frac{360^{\circ}}{n}\cdot\frac{n^{2}}{n'^{2}}=\frac{4}{3}\cdot\frac{n}{n'}\cdot\frac{360^{\circ}}{n'}\\ &=\frac{4}{3}\cdot\frac{n}{n'}\text{ siderischen Jahren }=17\cdot 825\text{ siderischen Jahren},\end{aligned}\]
weil \(\frac{360^{\circ}}{n'}\) die siderische Umlaufszeit der Sonne und \(\frac{n}{n'}=13\cdot 369\) ist (\Go{or-1-s100}{§. 100}).

\SecKey{1-s126}§. 126. Abgesehen von den Ungleichheiten, welche vom scheinbaren Stande des Mondes gegen die Sonne oder dem Winkel \(\lambda-\lambda'\) abhängen, ist nach \Go{or-1-s125}{§. 125} und nach \Go{or-1-s118}{§. 118}:
\[\begin{aligned}r&=a(1-\frac{1}{6}w-e_{\prime}\cos\alpha),\\ l&=\lambda+2e_{\prime}(1+\frac{11}{12}w)\sin\alpha;\end{aligned}\]
oder, wenn man
\[e_{\prime}=e_{0}(1-\frac{1}{6}w),\]
und damit
\[e_{\prime}(1+\frac{11}{12}w)=e_{0}(1-\frac{1}{6}w)(1+\frac{11}{12}w)=e_{0}(1+\frac{3}{4}w)\]
setzt:
\[r=a(1-\frac{1}{6}w)(1-e_{0}\cos\alpha),\tag{a}\]
\[l=\lambda+2e_{0}(1+\frac{3}{4}w)\sin\alpha;\]
wozu noch, wegen der Excentricität der Sonnenbahn, die wir aber jetzt unberücksichtigt lassen, in \(r\) sowohl, als in \(l\), ein Glied mit dem Argumente \(\alpha'\) hinzutritt (\Go{or-1-s114}{§. 114}). So wie jene Ungleichheiten in den vom Winkel \(l-l'\) abhängigen Theilen der störenden Kraft ihren Ursprung haben, so sind die mit \(w\) multiplicirten Glieder, welche in den jetzt hingeschriebenen Ausdrücken für \(r\) und \(l\) vorkommen, aus dem von jenem Winkel freien Theile der Kraft, dem Gliede \(\frac{r}{2a}\cdot\frac{a'^{3}}{r'^{3}}w\) in \(T_{1}\) (\Go{or-1-s99}{§. 99}), entstanden.

\NFolio{MB4}{200}Der von der gegenseitigen Stellung der Sonne und des Mondes unabhängige Theil der störenden Kraft bewirkt demnach: erstens eine Verringerung, in dem Verhältnisse von \(1\) zu \(1-\frac{1}{6}w\), der mittleren Entfernung \(a\) des Mondes, welche aus seiner mittleren Bewegung \(n\) folgt; zweitens eine Verschiedenheit, gleich \(\frac{3}{4}e_{0}w\), der Excentricitäten, mit denen der Radius Vector und die Länge des Mondes zu berechnen sind, und drittens ein mit der Geschwindigkeit \(\frac{3}{4}nw\) erfolgendes Vorrücken der Apsiden der Mondsbahn.

Es lassen sich aber die zwei letzteren Wirkungen auf eigenthümliche Art vereinigt darstellen. Weil nämlich \(\lambda=\varepsilon+nt\) (\Go{or-1-s45}{§. 45}) und \(k_{0}=1-\frac{3}{4}w\) ist, so wird
\[l=\varepsilon+\frac{1}{k_{0}}[k_{0}nt+2e_{0}\sin\alpha].\tag{b}\]

Nun ist \(k_{0}n\) die Geschwindigkeit von \(\alpha\) (\Go{or-1-s119}{§. 119}), und es wird folglich durch die Gleichung (\emph{a}) und durch
\[l_{0}=\varepsilon+k_{0}nt+2e_{0}\sin\alpha\tag{c}\]
eine rein elliptische Bewegung dargestellt. Ersichtlich stehen aber die Geschwindigkeiten, mit denen sich \(l\) und \(l_{0}\) ändern, in dem constanten Verhältnisse von \(1:k_{0}\). Die Verschiedenheit der Geschwindigkeiten von \(\lambda\) und \(\alpha\), oder die gleichförmige Drehung der Apsidenlinie, und die Verschiedenheit der Excentricitäten für \(r\) und \(l\) in der rein elliptischen Bewegung, können wir uns daher mit einem Male dadurch erzeugt denken, dass bei der durch (\emph{a}) und (\emph{c}) ausgedrückten elliptischen Bewegung die Winkelgeschwindigkeit des Radius Vector in dem Verhältnisse von
\[k_{0}:1=1:1+\frac{3}{4}w\]
vergrössert wird, und folglich in \(l_{0}'+\frac{3}{4}wl_{0}'\) übergeht, wo \(l_{0}'\) die Winkelgeschwindigkeit bei der elliptischen Bewegung bezeichnet.

Wir können uns daher auch vorstellen, dass während der Mond nach den Formeln (\emph{a}) und (\emph{c}) elliptisch um die Erde läuft, die Ellipse selbst mit einer der Geschwindigkeit \(l_{0}'\) des Radius stets proportionalen Geschwindigkeit \(\frac{3}{4}wl_{0}'\) nach derselben Richtung um die Erde gedreht wird.

\SecKey{1-s127}§. 127. \Sp{Zusätze}. \emph{a}) Betrachten wir überhaupt zwei Körper \(A_{0}\) und \(A\), welche sich in einer Ebene um einen festen Punkt \(O\) derselben dergestalt bewegen, dass ihre Radien \(OA_{0}\) und \(OA\) stets einander gleich sind und sich mit constanten Flächengeschwindigkeiten \NFolio{MB4}{201}\(\frac{1}{2}c_{0}\) und \(\frac{1}{2}c\) um \(O\) drehen. Sei \(r\) der gemeinschaftliche Werth der Radien, und \(l_{0}'\) und \(l'\) ihre Winkelgeschwindigkeiten, so ist (\Go{or-1-s35}{§. 35})
\[c_{0}=rrl_{0}'\text{ und }c=rrl';\tag{$\alpha$}\]
mithin stehen auch die Winkelgeschwindigkeiten in dem constanten Verhältnisse der Flächengeschwindigkeiten, welches \(=k_{0}:1\) gesetzt werde, und man kann sich die Bewegung des einen Körpers \(A\) aus der des anderen \(A_{0}\) dadurch entstehend denken, dass die Bahn, in welcher \(A_{0}\) fortgeht, mit einer Winkelgeschwindigkeit um \(O\) gedreht wird, welche sich zu der von \(A_{0}\) wie \(1-k_{0}\) zu \(k_{0}\) verhält.

Heissen noch \(T_{0}\) und \(T\) die Kräfte, durch welche die Bewegungen von \(A_{0}\) und \(A\) erzeugt werden; sie sind nach \(O\) gerichtet (\Go{or-1-s37}{§. 37}), und es ist (\Go{or-1-s36}{§. 36})
\[T_{0}=r''-rl_{0}'^{2}=r''-\frac{c_{0}^{2}}{r^{3}},\]
wegen \((\alpha)\), und eben so \(T=r''-\frac{c^{2}}{r^{3}}\), folglich
\[T-T_{0}=-\frac{c^{2}-c_{0}^{2}}{r^{3}}.\tag{A}\]

»\emph{Bewegt sich demnach ein Körper \(A_{0}\) in einer Ebene um einen festen Punkt \(O\) derselben mit constanter Flächengeschwindigkeit, und wird aus dieser Bewegung eine zweite hergeleitet, indem man, während \(A_{0}\) in seiner Bahn fortgeht, die Bahn selbst mit einer Winkelgeschwindigkeit, welche der von \(A_{0}\) proportional ist, um \(O\) sich drehen lässt, so ist von den zwei Kräften, durch welche diese zwei Bewegungen von \(A_{0}\) hervorgebracht werden, und welche beide nach \(O\) gerichtet sind, der Unterschied dem Würfel des Radius \(OA_{0}\) umgekehrt proportional.}« --- \emph{Princ. philos. nat.}, lib. I. propos. 44.

\emph{b}) Man sieht leicht, dass sich mit Hülfe der Relation \((A)\) die Bewegung der Mondsapsiden gleichfalls ermitteln lassen muss. Es ist nämlich bei der wirklichen Mondsbahn, also bei der sich drehenden Ellipse des \Go{or-1-s126}{§. 126}, die doppelte Flächengeschwindigkeit
\[c=na_{\prime}^{2};\text{\FnM{or9}}\]\FnT{or9}{Eigentlich \(c=na_{\prime}^{2}\sqrt{\frac{p}{a_{\prime}}}\) (\text{\Go{or-1-s52}{§. 52}}). Der Factor \(\sqrt{\frac{p}{a_{\prime}}}\) kann aber hier weggelassen werden, weil er von der Einheit nur um \(\frac{1}{2}e^{2}\) unterschieden ist (\text{\Go{or-1-s49}{§ 49}}).}
dagegen ist bei der ruhenden Ellipse
\[c_{0}=k_{0}c=k_{0}na_{\prime}^{2},\]
und die zur Bewegung in dieser Ellipse nöthige Kraft (\Go{or-1-s55}{§. 55})
\[T_{0}=-\frac{k_{0}^{2}n^{2}a_{\prime}^{3}}{r^{2}}.\] \NFolio{MB4}{202}Hieraus folgt nach \((A)\) die Kraft bei der sich drehenden Ellipse, also die den Mond treibende Kraft,
\[T=-\frac{k_{0}^{2}n^{2}a_{\prime}^{3}}{r^{2}}+(k_{0}^{2}-1)\frac{n^{2}a_{\prime}^{4}}{r^{3}},\]
oder wenn, wie in \Go{or-1-s125}{§. 125}, \(k_{0}=1+pw\) gesetzt wird:
\[T=-(1+2pw)\frac{n^{2}a_{\prime}^{3}}{r^{2}}+2pw\frac{n^{2}a_{\prime}^{4}}{r^{3}}.\]

Dieselbe Kraft ist aber nach \Go{or-1-s99}{§. 99}:
\[T=-\frac{K(M+m)}{r^{2}}+\frac{Km'r}{2a'^{3}},\]
oder weil \(\frac{m'}{M+m}=\frac{a'^{3}}{a_{\prime}^{3}}w\) ist (ebendas.):
\[T=-K(M+m)\left(\frac{1}{r^{2}}-\frac{r}{2a_{\prime}^{3}}w\right).\]

Dies giebt die Gleichung:
\[n^{2}a_{\prime}^{3}\left[1+2pw\left(1-\frac{a_{\prime}}{r}\right)\right]=K(M+m)\left(1-\frac{r^{3}}{2a_{\prime}^{3}}w\right),\tag{a}\]
welche unabhängig von einem bestimmten Werthe von \(r\) bestehen muss. Für \(r=a_{\prime}\) wird sie:
\[n^{2}a_{\prime}^{3}=K(M+m)(1-\frac{1}{2}w),\tag{b}\]
was mit dem schon in \Go{or-1-s102}{§. 102} Bemerkten übereinstimmt.

Man dividire nun (\emph{a}) durch (\emph{b}), so findet sich
\[1+2pw\left(1-\frac{a_{\prime}}{r}\right)=1+\frac{1}{2}w\left(1-\frac{r^{3}}{a_{\prime}^{3}}\right)\]
und hieraus
\[p=-\frac{r}{4a_{\prime}^{3}}\cdot\frac{r^{3}-a_{\prime}^{3}}{r-a_{\prime}}=-\frac{r^{3}+a_{\prime}r^{2}+a_{\prime}^{2}r}{4a_{\prime}^{3}},\]
oder, weil die Bewegung nahe kreisförmig, und daher nahe \(r=a_{\prime}\) ist: \(p=-\frac{3}{4}\), woraus das Uebrige, wie in \Go{or-1-s125}{§. 125}, fliesst.

Es ist dieses eine ungefähre Angabe des höchst sinnreichen Verfahrens, durch welches \Sp{Newton} die Bewegung der Apsiden zu bestimmen gesucht hat. \emph{Princ. philos. nat.}, lib. I, sect. IX.

\SecKey{1-s128}§. 128. Die vorwärtsgehende Bewegung der Mondsapsiden ist eine schon seit den ältesten Zeiten beobachtete Thatsache. Allein merkwürdiger Weise beträgt die aus den Beobachtungen folgende Umlaufszeit der Apsiden nur \(8\cdot 850\) siderische Jahre, ist also nahe nur halb so gross, als diejenige, welche sich uns im Vorigen ergab, und \NFolio{MB4}{203}welche auch \Sp{Newton} und späterhin die zu ihrer Zeit ausgezeichnetsten Geometer \Sp{Clairaut}, \Sp{Euler} und \Sp{d'Alembert} fanden, als sie diesen Gegenstand theoretisch zu untersuchen anfingen. \Sp{Clairaut}, der erste, welcher (im Jahre 1743) die Mondsstörungen mit Hülfe der Analysis zu entwickeln unternahm, wurde durch diesen so auffallenden Unterschied zwischen der Theorie und den Beobachtungen zu der Vermuthung geleitet, dass das Gesetz der Anziehung nicht so einfach sei, als man es seit \Sp{Newton} angenommen habe, und dass in seinem Ausdrucke dem Gliede, welches dem Quadrate der Entfernung umgekehrt proportional ist, ein zweites hinzugefügt werden müsse, welches, nur für die Bewegung der Apsiden von beträchtlicher Wirkung, auf die übrigen Ungleichheiten des Mondes und auf die Bewegungen der Planeten keinen merkbaren Einfluss habe. Als er aber, um dieses Glied näher zu bestimmen, alle Rechnungen mit noch grösserer Schärfe, als früher, von Neuem unternahm, machte er die wichtige Entdeckung, dass, wenn nur die Entwickelung weit genug fortgesetzt wird, und Grössen nicht vernachlässigt werden, die man wegen ihrer Kleinheit anfangs fast für einflusslos zu halten geneigt ist, die Apsidenbewegung des Mondes sich eben so gross als in der Natur findet.

Von dieser schärferen Rechnung werden die folgenden Paragraphen einen ungefähren Begriff zu geben suchen.

\SecKey{1-s129}§. 129. Die durch die bisherige Rechnung gefundenen Werthe der Coordinaten \(r\) und \(l\) sind bis auf die erste Potenz des Störungscoefficienten \(w\), und damit bis zu den Störungsgliedern der dritten Ordnung (\Go{or-1-s100}{§. 100}), richtig. Um diese Werthe zu erhalten, fingen wir damit an, in den mit \(w\) multiplicirten Gliedern von \(T_{1}\) und \(V_{1}\), oder in \(P\) und \(Q\), wenn
\[T_{1}=-\frac{a^{2}}{r^{2}}+wP\text{ und }V_{1}=wQ\]
gesetzt wird, für \(r\), \(l\), \(r'\), \(l'\), wovon \(P\) und \(Q\) Functionen sind, die bis zur ersten Ordnung richtigen Werthe dieser Coordinaten, also ihre bis zur ersten Potenz der Excentricitäten \(e\) und \(e'\) richtigen Werthe zu substituiren. Denn somit erhielten \(T_{1}\) und \(V_{1}\) selbst eine bis zu \(ew\) und \(e'w\), also bis zur dritten Potenz gehende Genauigkeit.

So wie nun auf solche Weise aus den bloss bis zur ersten Ordnung richtigen Werthen von \(r\) und \(l\) ihre bis zur dritten Ordnung richtigen Werthe gefunden wurden, so wird man durch Wiederholung desselben Verfahrens mit letzteren Werthen von \(r\) und \(l\), und mit den bis zur dritten Ordnung genauen Werthen von \(r'\) und \(l'\), \NFolio{MB4}{204}indem man nämlich dieselben in \(P\) und \(Q\) substituirt, eine bis zur fünften Ordnung gehende Genauigkeit erreichen.

Ehe man aber diese Substitution unternimmt, müssen \(P\) und \(Q\) selbst genauer, als in \Go{or-1-s99}{§. 99} geschehen, nämlich bis zur dritten Ordnung genau, entwickelt werden. Zu den dort erhaltenen Werthen von \(P\) und \(Q\) muss deshalb erstens ein aus der weiteren Entwickelung von \(\varrho\) entstehendes, mit \(\frac{a}{a'}=\frac{1}{399}\) multiplicirtes Glied, und zweitens, wegen des Factors \(\cos b'\) in \(T\), \(V\) und \(\varrho\) (\Go{or-1-s96}{§. 96}), ein mit \(\iota^{2}=\frac{1}{121}\) multiplicirtes Glied hinzukommen; denn \(\frac{a}{a'}\) und \(\iota^{2}\) sind als Grössen der zweiten Ordnung zu betrachten. Endlich müssen bei der Substitution von \(r\), \(l\), \(r'\), \(l'\) in \(P\) und \(Q\), von den elliptischen Theilen dieser Coordinaten, d. i. von den nach den Potenzen der Excentricitäten geordneten Reihen, welche \(r\), \(l\), etc. durch die mittleren Anomalieen ausdrücken (\Go{or-1-s51}{§. 51}), noch die Glieder der zweiten und dritten Ordnung berücksichtigt werden.

Schon diese Substitutionen und Entwickelungen machen, wie man sieht, eine etwas lange Rechnung nothwendig. Allein noch viel weitläufiger und verwickelter ist die Rechnung, welche erfordert wird, um aus den somit bis zur fünften Ordnung genau bestimmten Werthen von \(wP\) und \(wQ\) die bis zu derselben Ordnung, also bis zur zweiten Potenz von \(w\), genauen Werthe von \(r\) und \(l\) selbst herzuleiten. Gleichwohl kann eine so weit und wohl noch weiter fortgesetzte Rechnung nicht abgewiesen werden, wenn das endliche Ziel derselben, eine mit den Beobachtungen gleichen Schritt haltende Genauigkeit, erreicht werden soll.

Eine besondere Schwierigkeit erwächst diesen Rechnungen noch durch den Umstand, dass zwar im Allgemeinen der Coefficient eines Störungsgliedes desto kleiner ist, je höher die Ordnung ist, zu welcher er seinem analytischen Ausdrucke nach gehört, dass aber diese Regel nicht selten Ausnahmen erleidet, und man daher bei der Beurtheilung der wegen ihrer hohen Ordnung wegzulassenden Glieder mit grösster Vorsicht zu Werke gehen muss.

Ein Beispiel von einer solchen Ausnahme giebt uns schon die im Vorigen entwickelte Evection. Denn der Coefficient derselben, den wir \(=1^{\circ}\,11'\,17''\) fanden, gehört wegen seines Factors \(ew\) zur dritten Ordnung, ist aber nahe doppelt so gross, als der in \Go{or-1-s106}{§. 106} erhaltene Coefficient der Variation \(=35'\,12''\), obschon letzterer, weil er bloss \(w\) zum Factor hat, von der zweiten Ordnung ist.

\SecKey{1-s130}\NFolio{MB4}{205}§. 130. Die Evection, die grösste unter allen Störungsgleichungen, ist es nun auch, durch welche die Geschwindigkeit der Apsidenbewegung so beträchtlich vermehrt wird. In der That sind die Coefficienten der Evection ihrem Zahlenwerthe nach nahe von derselben Ordnung wie \(e\). Denn setzen wir diese Coefficienten
\[f_{5}ew=Fe\text{ und }g_{5}ew=Ge,\]
so werden
\[\begin{aligned}F&=f_{5}w=-\frac{29\cdot 039}{178\cdot 72}=-0\cdot 16248=-\frac{1}{6\cdot 15}\text{ sehr nahe},\\ G&=g_{5}w=+\frac{67\cdot 568}{178\cdot 72}=+0\cdot 37806=+\frac{1}{2\cdot 64}\text{ sehr nahe},\end{aligned}\]
und hiernach etwa erst \(FF\), \(GG\) und \(FG\) von gleicher Ordnung mit \(e=\frac{1}{18}\). Es lässt sich daher erwarten, dass wir uns schon dadurch der wahren Mondsbewegung um ein Bedeutendes nähern und insbesondere die Apsidenbewegung um Vieles richtiger erhalten werden, wenn wir bei einer zweiten Näherungsrechnung, als wodurch die Glieder von der Ordnung \(w^{2}\) gefunden werden sollen, die in \(P\) und \(Q\) zu substituirenden elliptischen Werthe von \(r\) und \(l\) durch keine anderen von \(w\) abhängigen Glieder, als durch die Evection allein, gleichsam als durch eine zweite Mittelpunktsgleichung, verbessern und dann die Rechnung eben so fortführen, als wollten wir nur die Glieder der Ordnung \(w\) ermitteln.

Wir setzen demnach
\[\begin{aligned}\frac{r}{a}&=1-e\cos\alpha+Fe\cos(\lambda_{1}-\alpha),\\ l&=\lambda+2e\sin\alpha+Ge\sin(\lambda_{1}-\alpha).\end{aligned}\]

Hieraus folgt
\[\begin{aligned}2(l-\lambda')&=\lambda_{1}+4e\sin\alpha+2Ge\sin(\lambda_{1}-\alpha),\\ \cos 2(l-\lambda')&=\cos\lambda_{1}-2e\cos(\lambda_{1}-\alpha)+2e\cos(\lambda_{1}+\alpha)\\ &\quad-Ge\cos\alpha+Ge\cos(2\lambda_{1}-\alpha);\end{aligned}\]
und daher, wenn wir von jetzt an bloss diejenigen Glieder beachten, deren Argument \(\alpha\) ist:
\[\frac{r}{a}\cos 2(l-\lambda')=-(G-\frac{1}{2}F)e\cos\alpha,\]
und eben so
\[\frac{r}{a}\sin 2(l-\lambda')=-(G-\frac{1}{2}F)e\sin\alpha,\]
folglich (\Go{or-1-s99}{§. 99})
\NFolio{MB4}{206}\[\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{1}{2}w-\frac{1}{2}ew\cos\alpha-\frac{3}{2}(G-\frac{1}{2}F)ew\cos\alpha,\\ V_{1}&=\frac{3}{2}(G-\frac{1}{2}F)ew\sin\alpha.\end{aligned}\]

Wir sehen hieraus, dass wir auf der rechten Seite der Gleichungen [2] und [6] in \Go{or-1-s120}{§. 120}, welche aus der Vergleichung der auf doppelte Weise ausgedrückten Werthe von \(T_{1}\) und \(V_{1}\) in Bezug auf das Argument \(\alpha\) entsprangen, resp.
\[-\frac{3}{2}(G-\frac{1}{2}F)w\text{ und }+\frac{3}{2}(G-\frac{1}{2}F)w\]
hinzufügen müssen. Dieselben Zusätze sind daher auch bei den Gleichungen [2*] und [6*] in \Go{or-1-s125}{§. 125} zu machen. Letztere verwandeln sich dadurch in
\[-(2p+2h-\frac{13}{6})w=-\frac{3}{2}(G-\frac{1}{2}F)w,\tag*{[2**]}\]
\[-(2p+h-\frac{1}{3})w=\frac{3}{2}(G-\frac{1}{2}F)w,\tag*{[6**]}\]
woraus nach Elimination von \(h\)
\[p=-\frac{3}{4}-\frac{9}{4}(G-\frac{1}{2}F)=-1\cdot 7834\]
folgt. Dies giebt (\Go{or-1-s125}{§. 125}) eine Umlaufszeit der Apsiden von
\[\frac{13\cdot 369}{1\cdot 7834}=7\cdot 496\text{ siderischen Jahren},\]
welche von der wahren Umlaufszeit, \(=8\cdot 850\) Jahren (\Go{or-1-s128}{§. 128}), noch nicht um den sechsten Theil der letzteren verschieden ist.

\SecKey{1-s131}§. 131. Aus der so eben geführten Rechnung geht wenigstens der mächtige Einfluss hervor, den die Evection auf die Vergrösserung der Apsidenbewegung ausüben kann. Denn die Genauigkeit, mit welcher wir diese Bewegung jetzt gefunden haben, ist fast eine bloss zufällige zu nennen, da wir nur den auf \(P\) und \(Q\) statthabenden Einfluss der Evection in Rechnung genommen, dagegen die in \Go{or-1-s119}{§§. 119} und \Go{or-1-s118}{118} gemachten Entwickelungen von \(r''-rl'^{2}\), \(2r'l'+rl''\) und die des Gliedes \(-a^{2}:r^{2}\) von \(T_{1}\) unverändert beibehalten haben, obschon auch in diesen Entwickelungen, bei Berücksichtigung der jetzt als eine Ungleichheit der ersten Ordnung anzusehenden Evection, neue Glieder mit dem Argumente \(\alpha\) sich bilden müssen. Wie man bald sieht, können diese neuen Glieder nicht anders, als durch Multiplication der Evection mit der Variation, entstehen. Um daher die in den gedachten Entwickelungen wegen der Evection noch hinzukommenden Glieder zu finden und damit die Apsidenbewegung noch genauer zu bestimmen, wird es hinreichen,
\NFolio{MB4}{207}\[\begin{aligned} \frac{r}{a}&=1+f_1w\cos\lambda_1+Fe\cos(\lambda_1-\alpha)=1+x, \\ l&=\lambda+g_1w\sin\lambda_1+Ge\sin(\lambda_1-\alpha) \end{aligned}\]
zu setzen. Hieraus folgt zuerst
\[x^{2}=\ldots+2Ff_1ew\cos(\lambda_1-\alpha)\cos\lambda_1=\ldots+Ff_1ew\cos\alpha,\]
und daher
\[\frac{a^{2}}{r^{2}}=1-2x+3x^{2}=\ldots+3Ff_1ew\cos\alpha.\]

Ferner wird:
\[\begin{aligned} \frac{r'}{na}&=-k_1f_1w\sin\lambda_1-k_5Fe\sin(\lambda_1-\alpha), \\ \frac{l'}{n}&=1+k_1g_1w\cos\lambda_1+k_5Ge\cos(\lambda_1-\alpha), \\ \frac{l''}{nn}&=-k_1^{2}g_1w\sin\lambda_1-k_5^{2}Ge\sin(\lambda_1-\alpha), \\ \frac{l'^{2}}{nn}&=1+2k_1g_1w\cos\lambda_1+2k_5Ge\cos(\lambda_1-\alpha)-k_1\Sic{26}k_5Gg_1ew\cos\alpha, \\ \frac{rl'^{2}}{nna}&=\ldots+(k_1Fg_1+k_5Gf_1+k_1k_5Gg_1)ew\cos\alpha, \\ \frac{r'l'}{nna}&=\ldots+\frac{1}{2}k_1k_5(Fg_1-Gf_1)ew\sin\alpha, \\ \frac{rl''}{nna}&=\ldots-\frac{1}{2}(k_1^{2}Fg_1-k_5^{2}Gf_1)ew\sin\alpha. \end{aligned}\]

Hiermit, und weil \(r''\) kein Glied mit dem Argumente \(\alpha\) enthält, findet sich
\[\begin{aligned} T_1&=\frac{r''-rl'^{2}}{nna}=\ldots-Aew\cos\alpha, \\ V_1&=\frac{2r'l'+rl''}{nna}=\ldots-Bew\sin\alpha, \end{aligned}\]
wo
\[A=k_1Fg_1+k_5Gf_1+k_1k_5Gg_1\]
und
\[\begin{aligned} B&=(\frac{1}{2}k_1-k_5)k_1Fg_1+(k_1-\frac{1}{2}k_5)k_5Gf_1 \\ &=\frac{1}{2}(1-k_5)k_1Fg_1+\frac{1}{2}(1+k_1)k_5Gf_1, \end{aligned}\]
wegen \(k_1-k_5=1\) (\Go{or-1-s121}{§. 121}). Man hat demnach zu den Gleichungen [2] und [6] in \Go{or-1-s120}{§. 120}, also auch zu [2*] und [6*] in \Go{or-1-s125}{§. 125}, mithin auch zu den schon durch die Evection, wiewohl nur unvollständig, verbesserten Gleichungen [2**] und [6**] in \Go{or-1-s130}{§. 130}, linker Hand \NFolio{MB4}{208}resp. \(-Aw\) und \(-Bw\), rechter Hand resp. \(-3Ff_1w\) (wegen \(T_1=-a^{2}r^{-2}+\ldots\)) und 0 hinzuzufügen. Letztere Gleichungen gehen dadurch über in
\[\begin{aligned} -2p-2h+\frac{13}{6}-A&=-\frac{3}{2}(G-\frac{1}{2}F)-3Ff_1, \\ -2p-h+\frac{1}{3}-B&=\frac{3}{2}(G-\frac{1}{2}F), \end{aligned}\]
und wenn man hieraus \(h\) eliminirt, so ergiebt sich
\[p=-\frac{3}{4}-\frac{9}{4}(G-\frac{1}{4}\Sic{27}F)+\frac{1}{2}A-B-\frac{3}{2}Ff_1;\]
d. h. zu dem in \Go{or-1-s130}{§. 130} berechneten Werthe von \(p\) muss noch die Correction
\[\frac{1}{2}A-B-\frac{3}{2}Ff_1=\frac{1}{2}k_1k_5[G(g_1-f_1)+Fg_1]-\frac{3}{2}Ff_1\]
addirt werden. Mit den in \Go{or-1-s106}{§§. 106}, \Go{or-1-s121}{121} und \Go{or-1-s130}{130} erhaltenen Werthen von
\[\begin{aligned} k_1&=1\cdot8504, & k_5&=0\cdot8504, \\ f_1&=-1\cdot2876, & F&=-0\cdot1625, \\ g_1&=1\cdot8297, & G&=0\cdot3781, \end{aligned}\]
findet sich aber diese Correction \(=0\cdot3795\), und damit
\[p=-1\cdot7834+0\cdot3795=-1\cdot4039,\]
woraus die Umlaufszeit der Apsiden \(=9\cdot522\) Jahren folgt, welche die wahre von \(8\cdot850\) Jahren nur um den dreizehnten Theil der letzteren übertrifft\Fn{\Sp{Hansen} setzt die jährliche Bewegung der Apsidenlinie (für 1800) \(=146435\cdot6016\) Secunden, mit einer Umlaufszeit von \(3232\cdot574\) Tagen. A. d. H.}.

\ShortRule
\Head{\HeadMark{1-h871}{Siebentes Kapitel. Von der Säculargleichung des Mondes}Siebentes Kapitel.\NL Von der Säculargleichung des Mondes.}
\SecKey{1-s132}§. 132. Zum Schlusse Dessen, was über die Ungleichheiten des Radius Vector und der Länge des Mondes hier füglich mitgetheilt werden konnte, mag noch in Kurzem die Theorie einer dahin gehörigen \NFolio{MB4}{209}Ungleichheit gegeben werden, die zwar an sich eine der am wenigsten bemerkbaren ist, die aber dadurch, dass sie, so lange Beobachtungen existiren, immer nach einerlei Seite hin gewirkt hat, und dass die Geometer lange Zeit sich vergeblich bemüht haben, sie aus dem Gesetze der allgemeinen Schwere zu erklären, ein grosses Interesse gewonnen hat. Bei Vergleichung von Beobachtungen, die um mehrere Jahrhunderte von einander entfernt liegen, hat man nämlich gefunden, dass der Mond in jedem folgenden Jahrhunderte einen Bogen von etwa 21 Secunden mehr beschreibt, als in dem vorhergehenden. Der englische Astronom \Sp{Halley} (geb. 1656, gest. 1742) war der Erste, welcher auf diese Beschleunigung der Mondsbewegung aufmerksam machte (im Jahre 1693). Allein erst den Bemühungen eines \Sp{Laplace} (geb. 1749, gest. 1827) gelang es (im Jahre 1787), auch diese Erscheinung auf das Gesetz der Schwere zurückzuführen und ihren Grund in der durch die Einwirkung der Planeten sich allmählich ändernden Excentricität der Erdbahn nachzuweisen.

In der That ist, sobald man noch die zweite Potenz dieser Excentricität mit berücksichtigt, der Radius Vector der Sonne (\Go{or-1-s51}{§. 51})
\[r'=a'(1-e'\cos\alpha'+e'^{2}\sin\alpha'^{2})=a'(1+x),\]
folglich
\[\begin{aligned} \frac{a'^{3}}{r'^{3}}&=(1+x)^{-3}=1-3x+6x^{2} \\ &=1+3e'\cos\alpha'-3e'^{2}\sin\alpha'^{2}+6e'^{2}\cos\alpha'^{2} \\ &=1+3e'\cos\alpha'+\frac{3}{2}e'^{2}(1+3\cos2\alpha'). \end{aligned}\]

Hiermit wird, wenn man in
\[T_1=-\frac{a^{2}}{r^{2}}+wP\text{ und }V_1=wQ\]
bloss die nicht periodischen Glieder von \(P\) und \(Q\) in Betracht zieht (\Go{or-1-s99}{§. 99}):
\[P=\frac{r}{2a}\cdot\frac{a'^{3}}{r'^{3}}=\frac{1}{2}(1+\frac{3}{2}e'^{2})\text{ und }Q=0.\]

Wegen der Excentricität der Erdbahn wird demnach der mittlere Werth der störenden Kraft, welche den Mond von der Erde zu entfernen sucht, um \(\frac{3}{4}e'^{2}w\) vergrössert; der mittlere Werth der auf dem Radius Vector in der Bahnebene perpendikular wirkenden Kraft bleibt aber, wie vorher, Null. Wenn folglich diese Excentricität nicht constant ist, sondern, wie es bisher geschehen, sich allmählich vermindert, so wird auch die störende Kraft, als welche im Mittel den Mond von der Erde abzuziehen strebt, immer kleiner werden, mithin auch die \NFolio{MB4}{210}Entfernung des Mondes von der Erde sich allmählich verringern, seine Winkelgeschwindigkeit aber zunehmen (vergl. \Go{or-1-s116}{§. 116}).

\SecKey{1-s133}§. 133. Der Werth von \(e'\) zu Anfange des Jahres 1800 war
\[=0\cdot01679226=C,\]
und die Abnahme von \(e'\) in je hundert Jahren ist
\[=0\cdot00004299=N;\]
also, wenn der Anfang von 1800 zur Epoche genommen wird, und \(t\) die Zahl der seitdem verflossenen Jahrhunderte bedeutet:
\[e'=C-Nt.\]

Mit Vernachlässigung des Quadrats und der höheren Potenzen von \(N\) können wir alsdann
\[\begin{aligned} e'^{2}&=C^{2}-2CNt=C^{2}-2C\sin Nt \\ &=C^{2}+2C\cos(90^{\circ}+Nt) \end{aligned}\]
setzen, wodurch (\Go{or-1-s132}{§. 132})
\[T_1=-\frac{a^{2}}{r^{2}}+\frac{1}{2}w(1+\frac{3}{2}C^{2})+\frac{3}{2}Cw\cos(90^{\circ}+Nt),\quad V_1=0\]
wird.

Aus der somit dem Ausdrucke für \(T_1\) gegebenen Form lässt sich nun die gesuchte Bewegung ganz auf dieselbe Weise folgern, als wie in \Go{or-1-s113}{§. 113} aus dem Gliede \(\frac{3}{2}e'w\cos\alpha'\) in \(T_1\) --- der Coefficient von \(\sin\alpha'\) in \(V_1\) war Null --- die Glieder mit dem Argumente \(\alpha\Sic{28}\) in \(r\) und \(l\) hergeleitet wurden. Es wird nämlich
\[\begin{aligned} r&=a_{\prime}[1+fw\cos(90^{\circ}+Nt)], \\ l&=\lambda+gw\sin(90^{\circ}+Nt), \end{aligned}\]
wo
\[f=\frac{3}{2}C\frac{1}{1-K^{2}},\quad g=-3C\frac{1}{K(1-K^{2})},\quad K=\frac{N}{n}\]
ist.

Mit Weglassung der zweiten und höheren Potenzen von \(N\), und folglich auch von \(K\), wird aber
\[\begin{aligned} f\cos(90^{\circ}+Nt)&=-f\sin Nt=-\frac{3}{2}CNt, \\ g\sin(90^{\circ}+Nt)&=g\cos Nt=-\frac{3Cn}{N}\left(1+\frac{N^{2}}{n^{2}}-\frac{1}{2}N^{2}t^{2}\right), \end{aligned}\]
und damit
\[\begin{aligned} r&=a_{\prime}[1-\frac{3}{2}CNwt], \\ l&=\lambda-\frac{3Cn}{N}w-\frac{3CN}{n}w+\frac{3}{2}CNnw.t^{2}. \end{aligned}\]

\NFolio{MB4}{211}Infolge der ersteren dieser Gleichungen nimmt \(r\) in jeder Zeiteinheit um \(\frac{3}{2}CNw.a_{\prime}\) ab. Infolge der letzteren ist die Geschwindigkeit, mit welcher sich \(l\) ändert (\Go{or-1-s10}{§. 10}),
\[=n+3CNnw.t,\]
und nimmt folglich in jeder Zeiteinheit um \(3CNnw\) zu. Die Abnahme von \(r\) ist für die Beobachtungen nicht merklich, wohl aber die Zunahme der Geschwindigkeit von \(l\). Weil die Zeiteinheit im Gegenwärtigen ein Jahrhundert ist, und daher \(n\) die mittlere Bewegung des Mondes in 100 julianischen Jahren oder 36525 Tagen bedeutet, so ist (\Go{or-1-s66}{§. 66})
\[n=\frac{360\times60\times60}{27\cdot3217}\times36525\text{ Secunden.}\]

Mit diesem Werthe von \(n\) und mit den oben bemerkten Werthen von \(C\) und \(N\) findet sich das hundertjährige Wachsthum der Mondsbewegung
\[3CNnw=21''00.\]

\Sp{Zusatz}. Zu demselben Resultate kann man auch schon durch den Satz gelangen, dass, wenn die den Mond nach der Erde treibende Kraft in dem Verhältnisse von \(1:1\mp\frac{1}{2}w\) ab- oder zunimmt, die mittlere Entfernung und die mittlere Bewegung in den Verhältnissen von \(1:1\pm\frac{1}{2}w\) und \(1:1\mp w\) sich ändern (\Go{or-1-s102}{§. 102}, \emph{b}). Denn da in jedem Jahrhunderte \(e'^{2}\) um \(2CN\) kleiner, folglich
\[-T_1=\frac{a^{2}}{r^{2}}-\frac{1}{2}w(1+\frac{3}{2}e'^{2}),\]
um \(\frac{3}{2}CNw\) grösser, und mithin jene Kraft in dem Verhältnisse von \(1:1+\frac{3}{2}CNw\) grösser wird, so muss in jedem Jahrhunderte \(a_{\prime}\) um \(\frac{3}{2}a_{\prime}CNw\) abnehmen und \(n\) um \(3nCNw\) wachsen.

\SecKey{1-s134}§. 134. Das stets positive Glied
\[\frac{3}{2}CNnwt^{2}=10''50.t^{2},\]
womit nach \Go{or-1-s133}{§. 133} die mittlere Länge des Mondes verbessert werden muss, wird die \Sp{Säculargleichung des Mondes} genannt. Sie ist am Ende des ersten, zweiten, dritten, etc. Jahrhunderts nach der Epoche und am Anfange des ebensovielten vor derselben gleich \(10''5\), \(42''0\), \(1'\,34''5\), etc. Setzt man sie \(=1^{\circ}\), so wird \(t=\sqrt{\frac{3600}{10\cdot50}}=18\cdot5\), d. h. zu der mittleren Länge des Mondes, welche mit den zur Zeit der Epoche stattfindenden Elementen für einen Zeitpunkt berechnet \NFolio{MB4}{212}worden ist, der \(18\frac{1}{2}\) Jahrhunderte vor oder nach der Epoche liegt, muss ein ganzer Grad addirt werden.

Um sich die Wirkung dieser Gleichung zu noch klarerer Anschauung zu bringen, denke man sich den mittleren Weg des Mondes während mehrerer Jahrhunderte in eine gerade Linie ausgedehnt. Zur Zeit der Epoche sei der Mond in \(A\) (\Go{or-fig-MB4_212.40}{Fig. 40}). Seien ferner \(A_1\), \(A_2\), \(A_3\), \(\ldots\) und \({}_1A\), \({}_2A\), \({}_3A\), \(\ldots\) seine Oerter, erstere 1, 2, 3, \(\ldots\) Jahrhunderte nach der Epoche, letztere eben so lange vorher, wenn er stets dieselbe Geschwindigkeit, wie in der Epoche selbst, hätte, so dass die Theile, in welche die Gerade durch diese Punkte getheilt wird, sämmtlich von gleicher Länge sind. Man mache nun in der Richtung der Bewegung
\[\begin{gathered} A_1B_1={}_1A_1B=x,\quad A_2B_2={}_2A_2B=4x, \\ A_3B_3={}_3A_3B=9x,\text{ etc., wo }x=10''5, \end{gathered}\]
so sind \(\ldots{}_2B\), \({}_1B\), \(A\), \(B_1\), \(B_2\), \(\ldots\) die Oerter des Mondes bei der durch die Säculargleichung beschleunigten Bewegung, und man sieht leicht, wie von den alsdann in den einzelnen Jahrhunderten durchlaufenen Wegen
\[\ldots{}_3B_2B,\quad{}_2B_1B,\quad{}_1BA,\quad AB_1,\quad B_1B_2,\quad B_2B_3,\ldots\]
jeder folgende um \(2x\) grösser als der nächstvorhergehende ist.

Die Theorie der Planetenstörungen lehrt übrigens, dass die Excentricität der Erdbahn zwar mehrere Jahrhunderte hindurch als der Zeit proportional sich ändernd angesehen werden kann, dass aber bei längeren Zeiträumen das Quadrat und noch höhere Potenzen der Zeit mit in Rechnung genommen werden müssen, indem die Excentricität innerhalb gewisser ziemlich enger Grenzen in Perioden, deren Dauer viele Jahrtausende beträgt, abwechselnd grösser und kleiner wird. Dasselbe wird daher auch von der Aenderung der mittleren Mondsbewegung gelten, in welcher sich jene Aenderung der Excentricität gleichsam wie in einem vielfach vergrössernden Spiegel abbildet, und die jetzige Beschleunigung dieser Bewegung wird einst in eine Verzögerung übergehen.

Nach \Sp{Damoiseau} ist die Säculargleichung bis zur dritten Potenz der Zeit genau und für den Anfang des Jahres 1801 als Epoche:
\NFolio{MB4}{213}\[10''8786.t^{2}+0''015981.t^{3},\]
wovon das zweite Glied für Zeitpunkte, welche vor die Epoche fallen, seiner Natur nach negativ ist, und dessen Berücksichtigung nothwendig wird, wenn man z. B. bis zu der von den Chaldäern 720 Jahre vor Chr. beobachteten und von Ptolemäus uns aufbewahrten Mondfinsterniss zurückgehen will.

\Figs{\OneFig{MB4_212.40}{40}}
Es mag noch bemerkt werden, dass nach \Sp{Laplace's} weiteren Forschungen (\emph{Mécan. cél.}, Tome III, pag. 175) auch die Länge der Apsiden und die der Knoten des Mondes durch die Verminderung der Excentricität der Erdbahn säculare Aenderungen erfahren, wodurch die vorwärtsgehende Bewegung der Apsiden und die rückwärtsgehende der Knoten verzögert werden, während die des Mondes selbst beschleunigt wird, und dass die Säculargleichungen dieser drei Bewegungen in den Verhältnissen von \(3:0\cdot74:1\) zu einander stehen.

\Sp{Anmerkung des Herausgebers}. Die Säcularänderung der mittleren Länge des Mondes hat nicht allein vor hundert Jahren, sondern auch in den letzten Decennien Anlass zu sehr interessanten Controversen unter den Astronomen gegeben. \Sp{Hansen} hat in seinen Mondtafeln für dieselbe den Werth
\[+12''180t^{2}+0\cdot013473\Sic{29}t^{3}\FnM{or10}\]\FnT{or10}{in seiner späteren „\emph{Darlegung der theoretischen Berechnung der in den Mondtafeln angewandten Störungen}“ berechnet er \[+12''557t^{2}+0''012561t^{3}\] nebst den zugehörigen Säculargliedern resp. für die Bewegung der Apsiden- und Knotenlinie \[-38''577t^{2}-0''038590t^{3}\] und \[+6''623t^{2}+0''006625t^{3}.\]}zu Grunde gelegt und gezeigt, dass hierbei die chronologischen Sonnenfinsternisse des Alterthums vortrefflich dargestellt werden. \Sp{Adams} und \Sp{Delaunay} sind zu dem Resultate gelangt, dass der \Sp{Hansen}'sche, mit den Rechnungen von \Sp{Laplace} und \Sp{Damoiseau} nahe übereinkommende Werth des Coefficienten von \(t^{2}\) um \emph{c.} \(6''\), also nahe auf die Hälfte, zu verkleinern sei, und \Sp{Hansen} selbst hat sich überzeugt, dass eine solche Reduction in der That eintrete, sobald die von ihm in den Mondtafeln übergangenen Glieder dritter Ordnung aus dem Element \(\Xi\) (Art. 298 der „\emph{Darlegung}“) in Rechnung gezogen werden (das Ergebniss der umfangreichen Rechnung \Sp{Hansen's} hat der Herausgeber zu Anfang des Jahres 1863 vor Augen gehabt). Da jedoch der Einfluss dieser Reduction, wenigstens in Bezug auf die chronologischen Finsternisse, welche sonst nicht befriedigend dargestellt werden können, durch andere Störungsglieder wieder compensirt werden muss, so bleibt die Frage nach dem Ursprunge solcher Störungsglieder offen. \Sp{Hansen} hat selbst darauf hingewiesen, dass die Annahme einer minimalen Verzögerung der Rotationsdauer der Erde, durch welche seit dem Zeitalter \Sp{Hipparch's} bis jetzt, also in 2000 Jahren, die Dauer des Sterntags um den 84-sten Theil einer Zeitsecunde zugenommen habe --- ausreiche, um die besprochenen Differenzen \NFolio{MB4}{214}zu compensiren (siehe den Aufsatz „\emph{Einige Bemerkungen über die Säcularänderung der mittleren Länge des Mondes}“ in den \emph{Berichten der mathem.-physischen Classe der Sächs. Gesellschaft der Wiss.} vom 15. April 1863). Dass Einflüsse existiren, welche in dem angedeuteten Sinne wirksam sein können, ist nicht in Abrede zu stellen und in dieser Beziehung z. B. an die Bewegung der Ebbe und Fluth, sowie einen etwaigen Reibungswiderstand des Aethers zu erinnern.

\ShortRule
\Head{\HeadMark{1-h891}{Achtes Kapitel. Von den Störungen der Breite des Mondes}Achtes Kapitel.\NL Von den Störungen der Breite des Mondes.}
\SecKey{1-s135}§. 135. In dem Bisherigen, wo wir die hauptsächlichsten Störungen der Länge und des Radius Vector des Mondes zu bestimmen suchten, nahmen wir den Mond und die Sonne in derselben Ebene sich bewegend an, da bei der hier beabsichtigten Genauigkeit die kleine Neigung, welche die Bahnebenen von Sonne und Mond gegen einander haben, auf diese Störungen keinen Einfluss hatte. Die Neigung der beiden Bahnen kann aber durchaus nicht mehr unberücksichtigt bleiben, sobald wir die Störungen in der Breite des Mondes bestimmen wollen, als welche eben daher rühren, dass die Sonne bei ihrem jährlichen Umlauf um die Erde in dem einen Halbjahr über, in dem anderen unter der Ebene der Mondsbahn steht, und wodurch zu den zwei in der Ebene selbst wirkenden Kräften \(T\) und \(V\) eine dritte auf ihr perpendikulare Kraft \(W\) hinzukommt, welche den Mond bald nach der einen, bald nach der anderen Seite hin von der Ebene zu entfernen strebt.

Der Werth dieser Kraft, so genau, als wir seiner hier bedürfen, und nachdem er mit \(n^{2}a\) dividirt worden, ist (\Go{or-1-s100}{§. 100})
\[W_1=3w\cos(l-l')\sin b',\]
worin \(b'\) die Breite der Sonne in Bezug auf die Mondsbahn bedeutet. Da \(\cos(l-l')\) von \(l-l'=90^{\circ}\) bis \(270^{\circ}\), also vom ersten bis zum letzten Viertel, negativ ist, so hat während dieser Zeit \(W_1\) das entgegengesetzte Zeichen von \(b'\), d. h. der Mond wird in der von der Sonne entfernteren Hälfte seiner Bahn nach derjenigen Seite seiner Bahnebene getrieben, auf welcher die Sonne nicht steht. Vom letzten bis zum ersten Viertel dagegen, wo er sich in der der Sonne näheren Bahnhälfte bewegt, treibt ihn die Kraft \(W\) nach der Seite der Sonne hin.

\NFolio{MB4}{215}Um den Grund hiervon unmittelbar einzusehen, denke man sich die Bahnebene horizontal und die Sonne über derselben stehend. Von den nach verticalen Richtungen geschätzten Kräften, womit irgend zwei in der Ebene befindliche Körper \(A\) und \(B\) von der Sonne \(S\) angezogen werden, wird alsdann die Kraft für den der Sonne näheren Körper, welcher \(A\) sei, die grössere sein, und dieses nicht allein deswegen, weil \(A\) mit einer grösseren Kraft, als \(B\), nach \(S\) direct gezogen wird, sondern auch, weil von den Richtungen \(AS\) und \(BS\) die erstere einen kleineren Winkel, als die letztere, mit der Verticalen macht. Da nun vom ersten bis letzten Viertel die Erde, und vom letzten bis ersten der Mond der Sonne näher steht, so wird im ersteren Zeitraume die Erde, im letzteren der Mond stärker nach oben getrieben. Die störende Kraft \(W\) ist aber der Unterschied dieser zwei verticalen Kräfte (vgl. \Go{or-1-s103}{§. 103}), und treibt folglich den Mond nur im letzteren Zeitraume nach oben, im ersteren dagegen nach unten\Fn{Analytisch werden diese Schlüsse durch den in \Go{or-1-s95}{§. 95} für \(W\) erhaltenen Ausdruck \[W=Km'\left(\frac{1}{\varrho^{3}}-\frac{1}{r'^{3}}\right)z\] dargestellt, worin \(z\), einerlei mit dem dortigen \(QP'\), der Abstand der Sonne von der Ebene der Mondsbahn, \(\varrho\) und \(r'\) die Entfernungen des Mondes und der Erde von der Sonne, und damit \(\frac{Km'}{\varrho^{2}}.\frac{z}{\varrho}\) und \(\frac{Km'}{r'^{2}}.\frac{z}{r'}\) die nach der Richtung von \(z\) geschätzten Kräfte sind, mit denen der Mond und die Erde von der Sonne angezogen werden. \(W\), als der Unterschied dieser Kräfte, hat hiernach mit \(z\) einerlei Zeichen, oder das entgegengesetzte, je nachdem \(\varrho\) kleiner oder grösser als \(r'\) ist.}.

Dasselbe ergiebt sich auch leicht aus dem in \Go{or-1-s103}{§. 103} gefundenen Resultate, dass die ganze den Mond \(L\) störende Kraft \(LN\) (\Go{or-fig-MB4_169.37_und_37*}{Fig. 37}) in der Ebene \(TLS\) wirkt und den Mond von seinem Radius \(TL\) nach der Seite zu, auf welcher die Sonne \(S\) steht, oder nach der entgegengesetzten, zu entfernen sucht, je nachdem \(T\) oder \(L\) der von \(S\) entferntere Körper ist. Denn denken wir uns noch durch \(TL\) die Ebene der Mondsbahn gelegt, so wird \(L\) im ersteren Falle von dieser Ebene weg nach derjenigen Seite zu getrieben, auf welcher sich \(S\) befindet, folglich u. s. w.

\Figs{\OneFig{MB4_215.37_und_37*}{37 und 37*}}
\SecKey{1-s136}\NFolio{MB4}{216}§. 136. Ehe wir zu den von der Kraft \(W\) erzeugten Wirkungen übergehen, müssen wir dem analytischen Ausdrucke von \(W\) eine zu diesem Zwecke dienlichere Gestalt zu geben suchen.

Heisst, wie im Früheren, \(\iota\) die gegenseitige Neigung der Bahnebenen von Sonne und Mond, und \(\vartheta'\) die Länge des aufsteigenden Knotens der Sonnenbahn auf der Mondsbahn, so ist
\[\sin b'=\sin\iota\sin(l'-\vartheta')\]
(\Go{or-1-s47}{§. 47}) und damit
\[W_1=3w\sin\iota\cos(l-l')\sin(l'-\vartheta').\]

Da aber \(\iota w\) von der dritten Ordnung ist, und hier über Grössen der dritten Ordnung hinaus nicht gegangen werden soll, so können wir in dieser Formel \(\iota\) statt \(\sin\iota\), und statt \(l\) und \(l'\) ihre mittleren Werthe \(\lambda\) und \(\lambda'\) setzen. Hierdurch wird
\[\begin{aligned} W_1&=3\iota w\cos(\lambda-\lambda')\sin(\lambda'-\vartheta') \\ &=\frac{3}{2}\iota w(\sin\Lambda_1-\sin\Lambda_2), \end{aligned}\]
wo der Kürze willen \(\Lambda_1\) und \(\Lambda_2\) für \(\lambda-\vartheta'\) und \(\lambda-2\lambda'+\vartheta'\) geschrieben worden.

Durch die Kraft \(W\) wird nun der Mond von der Ebene, in welcher er in jedem Augenblicke fortgehen will, und deren Lage durch die Richtung seiner jedesmaligen Geschwindigkeit und den Ort der Erde bestimmt wird, bald auf die eine, bald auf die andere Seite getrieben und damit die Lage der Ebene selbst fortwährend geändert. Unter allen den verschiedenen Ebenen, in welche die Mondsbahn auf solche Weise nach und nach gebracht wird, wird es aber eine gewisse mittlere geben, die, wie es wenigstens für den Anfang scheint, unverändert bleibt, und von welcher sich der Mond um periodisch ab- und zunehmende Grössen entfernt, die nur von der Ordnung \(\iota w\) sind, so dass sowohl seine auf diese Ebene bezogene Breite, welche man \(b\) nenne, als der Winkel, den mit ihr seine jedesmalige Bahnebene macht, und welcher \(I\) heisse, \(\iota w\) zum Factor haben. Um daher die Wirkung der Kraft \(W\) zu ermitteln, wollen wir die Bewegung des Mondes auf diese mittlere Ebene als Grundebene beziehen, und seine rücksichtlich derselben stattfindende Breite \(b\) zu bestimmen suchen.

Die Kraft, welche diese Breite erzeugt, ist perpendikular auf der Grundebene und werde mit \(U\) bezeichnet. Weil die ganze auf den Mond wirkende Kraft aus \(T\), \(V\), \(W\) zusammengesetzt ist, so ist \(U\) gleich der Summe der Projectionen von \(T\), \(V\), \(W\) auf ein auf die Grundebene gesetztes Perpendikel, d. i. gleich der Summe von \(T\), \(V\), \(W\), nachdem jede dieser Kräfte mit dem Sinus des Winkels multiplicirt worden, den ihre Richtung mit der Grundebene macht.

\NFolio{MB4}{217}Für die in der Richtung des Radius wirkende Kraft \(T\) ist dieser Winkel \(=b\). Für die Kraft \(V\) sei er \(=I'\); er ist kleiner als \(I\), weil die Richtung von \(V\) in der Ebene der Mondsbahn liegt, und der grösste Winkel, den eine Linie dieser Ebene mit der Grundebene machen kann, gleich \(I\) ist. Die Kraft \(W\) endlich ist auf der Ebene der Mondsbahn perpendikular und macht daher mit der Grundebene einen Winkel \(=90^{\circ}+I\). Hiernach wird
\[U=T\sin b+V\sin I'+W\cos I,\]
folglich auch, wenn man
\[\frac{U}{n^{2}a}=U_1\]
setzt:
\[U_1=T_1\sin b+V_1\sin I'+W_1\cos I.\]

Es ist aber (\Go{or-1-s118}{§. 118})
\[T_1=-a^{2}r^{-2}+\ldots=-1-2e\cos\alpha+\ldots.\]
Da ferner \(e\) von der ersten, \(V_1\) von der zweiten, \(W_1\) aber, so wie \(b\), \(I\) und \(I'\), von der dritten Ordnung sind, und alle Grössen von der vierten Ordnung an vernachlässigt werden sollen, so zieht sich die Formel zusammen in
\[U_1=-b+W_1,\]
wo also das zu \(W_1\) noch hinzugefügte Glied \(-b\) von der den Mond anziehenden und damit nach der Grundebene zurücktreibenden Kraft der Erde herrührt. Substituirt man darin für \(W_1\) seinen obigen Werth, so kömmt:
\[\EqKey{or-eq-903-1}U_1=-b+\frac{3}{2}\iota w(\sin\Lambda_1-\sin\Lambda_2),\tag{1}\]
worin man jetzt unter dem Winkel \(\iota\) und dem Bogen \(\vartheta'\), von welchem \(\Lambda_1\) und \(\Lambda_2\) Functionen sind, die Neigung und die Knotenlänge der Sonnenbahn in Bezug auf die Grundebene oder die mittlere Mondsbahn verstehe, indem davon dieselben auf die wirkliche Bahn bezogenen Elemente, oder \(\iota\) und \(\vartheta'\) in ihrer anfangs festgesetzten Bedeutung, ersichtlich nur um Grössen von der Ordnung \(\iota w\) abweichen können.

\SecKey{1-s137}§. 137. Zufolge des letzterhaltenen Ausdrucks für \(U_1\) und nach Schlüssen, ganz denen ähnlich, durch welche aus den Ausdrücken für \(T_1\) und \(V_1\) die Störungen im Radius Vector und in der Länge gefunden wurden, wird der Ausdruck für die durch die Kraft \(U\) erzeugte Bewegung, mithin auch die Breite \(b\), aus Gliedern bestehen, welche \(\Lambda_1\) und \(\Lambda_2\) zu Argumenten und \(\iota w\) zum Factor haben. \NFolio{MB4}{218}Wir setzen daher:
\[\EqKey{or-eq-904-2}b=h_1\iota w\sin\Lambda_1+h_2\iota w\sin\Lambda_2.\tag{2}\]

Hiermit wird einerseits
\[\EqKey{or-eq-905-3}U_1=(\frac{3}{2}-h_1)\iota w\sin\Lambda_1-(\frac{3}{2}+h_2)\iota w\sin\Lambda_2.\tag{3}\]

Andererseits folgt daraus für den Abstand des Mondes von der Grundebene
\[r\sin b=ab=ah_1\iota w\sin\Lambda_1+ah_2\iota w\sin\Lambda_2,\]
und hieraus nach \Go{or-1-s38}{§. 38} die auf der Ebene perpendikulare Kraft, welche die dadurch ausgedrückte Bewegung hervorbringt:
\[U=-n^{2}q_1^{2}ah_1\iota w\sin\Lambda_1-n^{2}q_2^{2}ah_2\iota w\sin\Lambda_2,\]
wo \(nq_1\) und \(nq_2\) die Geschwindigkeiten bezeichnen, mit denen sich die Argumente \(\Lambda_1\) und \(\Lambda_2\) ändern; folglich
\[U_1=-q_1^{2}h_1\iota w\sin\Lambda_1-q_2^{2}h_2\iota w\sin\Lambda_2.\tag{4}\]

Durch Vergleichung dieses Ausdruckes für \(U_1\) mit dem obigen \Go{or-eq-905-3}{(3)} ergiebt sich aber
\[\EqKey{or-eq-907-5}\frac{3}{2}-h_1=-q_1^{2}h_1,\tag{5}\]
\[\EqKey{or-eq-907-6}\frac{3}{2}+h_2=+q_2^{2}h_2,\tag{6}\]
woraus nun \(h_1\) und \(h_2\) zu bestimmen sind.

\SecKey{1-s138}§. 138. Unter der Hypothese, dass die zur Grundebene genommene mittlere Lage der Mondsbahn ungeändert bleibt, und weil die Ebene der Sonnenbahn, oder vielmehr der Erdbahn, ihre Lage nur äusserst langsam ändert, sind die Knoten der Sonnenbahn auf der Grundebene gleichfalls als fest, und daher der Bogen \(\vartheta'\) als constant zu betrachten. Hiernach sind die Geschwindigkeiten von \(\lambda-\vartheta'\) und \(\lambda-2\lambda'+\vartheta'\), oder von \(\Lambda_1\) und \(\Lambda_2\), gleich \(n\) und \(n-2n'\); mithin (\Go{or-1-s100}{§. 100})
\[q_1=1\text{ und }q_2=1-\frac{2n'}{n}=0\cdot85040.\]

Es ist daher, der Gleichung \Go{or-eq-907-6}{(6)} zufolge:
\[h_2=-\frac{3}{2(1-q_2^{2})}=-5\cdot4185,\]
und weil nach den Beobachtungen der mittlere Werth der Neigung \(\iota=5^{\circ}\,8'\,48''=18528''\), und \(w=0\cdot005595\) ist:
\[h_2\iota w=-562''=-9'\,22'',\] \NFolio{MB4}{219}folglich das zweite Glied im Ausdrucke \Go{or-eq-904-2}{(2)} für \(b\):
\[-9'\,22''\sin(\lambda-2\lambda\Sic{30}+\vartheta').\]

Dagegen wird mit \(q_1=1\) die Gleichung \Go{or-eq-907-5}{(5)}:
\[\frac{3}{2}-h_1=-h_1,\]
was einen Widerspruch enthält, der, wie wir schon ahnen können, eine Folge der naturwidrigen, aber hier zu Grunde gelegten Hypothese ist, dass die mittlere Lage der Mondsbahn ungeändert bleibt. Denn im Gegentheile haben schon die alten Chaldäer die Beobachtung gemacht, dass, während die Neigung der Mondsbahn gegen die Sonnenbahn durchschnittlich sich nicht ändert, die Knoten der ersteren Bahn auf der letzteren eine rückgängige Bewegung haben, mit welcher sie beiläufig aller 19 Jahre einen Umlauf vollenden.

Sei daher, um diese Bewegung jetzt mit in Rechnung zu nehmen, \(KE\) (\Go{or-fig-MB4_219.41}{Fig. 41}) die Ekliptik, \(K_0L_0\) die mittlere Lage der Mondsbahn in der Epoche, \(KL\) ihre mittlere Lage in einem späteren von der Epoche um die Zeit \(t\) entfernten Zeitpunkte. Hiernach ist
\[L_0K_0E=LKE=\iota\]
und \(K_0K\) die (in der Figur rechtläufig angenommene) Bewegung des Mondsknotens in der Ekliptik während der Zeit \(t\). Die Geschwindigkeit dieser Bewegung setzen wir, da letztere von der Störung durch die Sonne herrührt und mithin vom Coefficienten \(w\) abhängen muss, gleich \(Qnw\), folglich
\[K_0K=Qnwt.\]

\Figs{\OneFig{MB4_219.41}{41}}
Werde nun die mittlere Lage der Mondsbahn in der Epoche zur Grundebene gewählt, und werde der Zeitraum \(t\), der über alle Grenzen wachsen kann, vor der Hand nur so gross genommen, dass \(Qntw\) oder \(K_0K\) von gleicher Ordnung mit \(w\) bleibt. Abgesehen von allen periodischen Störungen der Breite wird sich der Mond am Ende von \(t\) in einem Punkte \(L\) der dann statthabenden mittleren Lage \(KL\) seiner Bahn befinden. Man errichte daselbst auf \(KL\) ein sphärisches Perpendikel \(LE\), das wegen der Kleinheit von \(K_0K\) sehr nahe auch \(K_0L_0\) in \(L_0\) rechtwinklig schneiden wird. Alsdann ist bis auf Grössen der zweiten Ordnung genau
\[\begin{gathered} L_0E=\iota\sin K_0E, \\ LE=\iota\sin KE=\iota\sin(K_0E-K_0K), \end{gathered}\] \NFolio{MB4}{220}folglich wird die von periodischen Störungen freie Breite \(L_0L\), welche in der Knotenbewegung ihren Ursprung hat,
\[L_0L=\iota\sin K_0E-\iota\sin(K_0E-K_0K),\]
oder, weil hierin statt \(K_0E\) auch der davon um eine Grösse der zweiten Ordnung verschiedene Bogen
\[K_0L_0=\lambda-\vartheta'=\Lambda_1\]
gesetzt werden kann:
\[L_0L=\iota\sin\Lambda_1-\iota\sin(\Lambda_1-Qntw),\]
und damit
\[\EqKey{or-eq-913-2S}\begin{aligned} b&=h_1\iota w\sin\Lambda_1+\iota\sin\Lambda_1-\iota\sin(\Lambda_1-Qntw) \\ &=h_1\iota w\sin\Lambda_1+Qnt\iota w\cos\Lambda_1, \end{aligned}\tag{2*}\]
wenn das Glied mit dem Argumente \(\Lambda_2\) jetzt ausser Betracht gelassen wird.

Mit diesem Werthe für \(b\) kann nun in der That der Gleichung \Go{or-eq-903-1}{(1)} vollkommen Genüge geleistet werden. Denn erstens wird damit die Gleichung selbst:
\[\EqKey{or-eq-914-3S}U_1=(\frac{3}{2}-h_1)\iota w\sin\Lambda_1-Qnt\iota w\cos\Lambda_1.\tag{3*}\]

Da ferner die Quadrate der Geschwindigkeiten, mit denen sich die Bögen \(\Lambda_1\) und \(\Lambda_1-Qntw\) ändern,
\[n^{2}\text{ und }(n-Qnw)^{2}=n^{2}(1-2Qw),\]
sind, so ist die aus \Go{or-eq-913-2S}{(2*)} unmittelbar folgende Kraft, nachdem sie mit \(n^{2}a\) dividirt worden:
\[U_1=-(\iota+h_1\iota w)\sin\Lambda_1+\iota(1-2Qw)\sin(\Lambda_1-Qntw)\]
d. i.
\[\EqKey{or-eq-915-4S}U_1=-(2Q+h_1)\iota w\sin\Lambda_1-Qnt\iota w\cos\Lambda_1.\tag{4*}\]

Dieser Werth von \(U_1\) wird aber mit dem vorhergehenden \Go{or-eq-914-3S}{(3*)} identisch, sobald wir noch
\[-2Q=\frac{3}{2},\text{ also }Q=-\frac{3}{4}\]
setzen und damit den Mondsknoten eine Geschwindigkeit gleich \(-\frac{3}{4}nw\) beilegen. Es ist diese Geschwindigkeit ihrem absoluten Werthe nach eben so gross als diejenige, welche wir anfänglich (\Go{or-1-s125}{§. 125}) für die Apsiden gefunden hatten. Die Umlaufszeit der Knoten beträgt hiernach \(17\cdot825\) siderische Jahre (ebendas.), was von dem aus den Beobachtungen sich ergebenden Umlaufe von \(6793\cdot3911\) Tagen oder \NFolio{MB4}{221}\(18\cdot599\) siderischen Jahren nicht beträchtlich abweicht\Fn{\Sp{Hansen} setzt für die Epoche 1800 die jährliche Knotenbewegung \(=-69679\cdot6191\) Secunden, mit einer Umlaufszeit von \(6793\cdot436\) Tagen. A. d. H.}. Endlich ist wegen des negativen Zeichens der Geschwindigkeit die Bewegung der Knoten rückläufig, was ebenfalls mit der Natur übereinstimmt.

Was noch den Coefficienten \(h_1\) anlangt, so bleibt dieser bei der Vergleichung von \Go{or-eq-915-4S}{(4*)} mit \Go{or-eq-914-3S}{(3*)} unbestimmt. Auch hätten wir dieses schon voraussehen können, da das Glied \(h_1\iota w\sin\Lambda_1\) seiner Natur nach für keine Störung zu achten ist. Wäre nämlich dasselbe allein vorhanden, also
\[b=h_1\iota w\sin\Lambda_1,\]
so würde sich der Mond in einem grössten Kreise bewegen, welcher mit dem durch die Knoten gelegten Kreise, auf welchen seine Bewegung bezogen wird, einen Winkel gleich \(h_1\iota w\) macht, so dass, weil \(\iota\) der Winkel der Sonnenbahn mit dem letzteren Kreise ist, nunmehr \(\iota-h_1\iota w\) den die Neigung zu nennenden und schlechthin mit \(\iota\) zu bezeichnenden Winkel ausdrücken würde. Wir können daher \(h_1\) geradezu gleich Null setzen.

\Sp{Zusatz}. Die mit der Epoche anfangende Zeit \(t\) darf nach dem Vorigen nur so lange wachsen, als die Grösse \(Qnwt\) von einerlei Ordnung mit \(w\) bleibt, --- also etwa einen Monat lang. Denn für \(t=1\) Monat ist \(nt\) oder der während \(t\) vom Monde durchlaufene mittlere scheinbare Weg einem ganzen Kreise gleich, also \(nt=3\cdot14\), und daher
\[Qnwt=-\frac{3}{4}.3\cdot14.w=-2\cdot36w.\]
Diese kurze Dauer von \(t\) kann aber dem vorhin gemachten Schlusse auf eine ununterbrochen und gleichförmig dauernde Knotenbewegung keinen Eintrag thun. Um nämlich den Lauf des Mondes länger als einen Monat zu verfolgen, dürfen wir nur den Anfang des folgenden Monats zu einer neuen Epoche, den Anfang des darauf folgenden dritten Monats abermals zu einer neuen Epoche u. s. w. nehmen. So wie nun von der ersten bis zur zweiten Epoche, oder während des ersten Monats, die Geschwindigkeit der Knoten gleich \(-\frac{3}{4}nw\) gefunden wurde, so wird sie auch während des zweiten, dritten, etc. Monats von derselben Grösse sein.

\SecKey{1-s139}§. 139. Dem Ausdrucke \Go{or-eq-903-1}{(1)} für \(U_1\) geschieht demnach vollkommen Genüge, wenn man den sphärischen Abstand des Mondes von der Grundebene zur Zeit \(t\) nach der Epoche, oder seine Breite,
\NFolio{MB4}{222}\[b=Qnt\iota w\cos(\lambda-\vartheta')+h_2\iota w\sin(\lambda-2\lambda'+\vartheta')\]
setzt, worin
\[Q=-\frac{3}{4}\text{ und }h_2w=-\frac{3n^{2}w}{8n'(n-n')}=-\frac{3n'}{8(n-n')}.\]

Das erste Glied hiervon, zu dessen Berechnung die Epoche etwa aller Monate erneuert werden muss, ist von dem Stande des Mondes gegen die Sonne unabhängig, und drückt ein bei unveränderter Neigung gleichförmiges Rückwärtsgehen der mittleren Mondsbahn an der Sonnenbahn aus.

Das zweite Glied, welches rein periodischer Natur ist, kann als die Breite des Mondes in Bezug auf die Lage, welche die mittlere Bahn zur Zeit \(t\) hat, angesehen werden. Das darin vorkommende \(\vartheta'\) ist nach dem Obigen die Knotenlänge der Sonnenbahn auf der mittleren Mondsbahn in der Epoche. Da aber die Rechnung offenbar desto genauer wird, je öfter man die Epoche erneuert, so wird man unter \(\vartheta'\) noch besser die Knotenlänge der Zeit \(t\) selbst zu verstehen haben.

\Sp{Zusätze}. \emph{a}) Man verlängere (\Go{or-fig-MB4_219.41}{Fig. 41}, S. 219) die Bögen \(K_0L_0\) und \(KL\) zu beiden Seiten bis zu ihren gegenseitigen Durchschnitten \(M\) und \(N\), so ist der Winkel
\[MK_0K=\iota=MKE=K_0KN,\]
folglich auch
\[MKK_0=NK_0K.\]
Die sphärischen Dreiecke \(K_0KM\) und \(KK_0N\) sind daher einander gleich, folglich
\[K_0M=NK\text{ und }KM=NK_0,\]
ferner
\[K_0M+KM=NK+KM=180^{\circ}.\]
Ist folglich \(K_0K\) sehr klein, und sind daher die Bögen \(K_0M\) und \(KM\) nahe einander gleich, so ist jeder von ihnen nahe gleich \(90^{\circ}\). Die Punkte, in denen sich zwei nächstfolgende Lagen der mittleren Mondsbahn schneiden, sind daher von den Knoten um \(90^{\circ}\) entfernt.

\emph{b}) Fällt man von \(K\) auf \(K_0L_0\) das Perpendikel \(KO\), so ist
\[OK=K_0K\sin\iota=\iota.Qntw,\]
und es verhält sich
\[OK:L_0L=\sin OM:\sin L_0M=1:\cos K_0L_0,\]
mithin
\[L_0L=OK\cos K_0L_0=Qnt\iota w\cos\Lambda_1,\]
wie vorhin auf andere Weise gefolgert wurde.

\SecKey{1-s140}\NFolio{MB4}{223}§. 140. Der aufsteigende Knoten \(K\) der Sonnenbahn auf der Mondsbahn und der aufsteigende Knoten der Mondsbahn auf der Sonnenbahn sind offenbar zwei um \(180^{\circ}\) von einander entfernte Punkte. Setzt man daher die Länge des letzteren Knotens gleich \(\vartheta\), so ist
\[\vartheta'=\vartheta+180^{\circ},\]
und die in \Go{or-1-s138}{§. 138} gefundene periodische Ungleichheit in der Breite wird
\[=+9'\,22''\sin(\lambda-2\lambda'+\vartheta).\]

Auch kann man diese Ungleichheit, wegen der Kleinheit von \(\iota\), statt auf die Mondsbahn, auf die Sonnenbahn selbst beziehen, d. h. man kann um eben so viel den sphärischen Abstand von der Ekliptik, welchen der Mond bei der gleichförmigen Bewegung seiner Knoten haben würde, geändert ansehen.

Bedeuten demnach \(\vartheta_0\) und \(\vartheta\) die in der Ekliptik gezählten mittleren Längen des aufsteigenden Mondsknotens in der Epoche und zur Zeit \(t\), und sind für letztere Zeit und in Bezug auf die Ekliptik \(\beta\) die Breite des Mondes, wenn er sich in seiner mittleren Bahn bewegte, \(b\) die wahre oder gestörte Breite, \(l\) die wahre Länge des Mondes in seiner Bahn (\Go{or-1-s47}{§. 47}), so hat man
\[\vartheta=\vartheta_0+Qnw.t,\tag{1}\]
wo der Zeitraum \(t\) von jeder beliebigen Länge sein kann, und wo, wenn er in Tagen ausgedrückt ist,
\[Qnw=-\frac{360^{\circ}}{6793\cdot3911}=-3'\,10''744\Sic{31}\]
ist; ferner
\[\EqKey{or-eq-926-2}\sin\beta=\sin\iota\sin(l-\vartheta),\tag{2}\]
wofür auch mit einer hier hinreichenden Genauigkeit
\[\beta=\iota\sin(l-\vartheta)=5^{\circ}\,8'\,48''\sin(l-\vartheta)\]
geschrieben werden kann\Fn{Es folgt nämlich aus \Go{or-eq-926-2}{(2)} bis zum Würfel von \(\iota\) genau, und wenn \(\iota\) und \(\beta\) in Secunden ausgedrückt sind: \[\begin{aligned} \beta&=\iota\sin(l-\vartheta)-\frac{1}{24}\iota^{3}(\sin1'')^{2}[\sin(l-\vartheta)+\sin3(l-\vartheta)] \\ &=5^{\circ}\,8'\,41''7\sin(l-\vartheta)-6''2\sin3(l-\vartheta). \end{aligned}\] \NPar Eben so ist, wenn \(L\) die Länge des Mondes in der Ekliptik bedeutet, \[\operatorname{tang}\beta=\operatorname{tang}\iota\sin(L-\vartheta),\] woraus \[\begin{aligned} \beta&=\iota\sin(L-\vartheta)+\frac{1}{12}\iota^{3}(\sin1'')^{2}[\sin(L-\vartheta)+\sin3(L-\vartheta)] \\ &=5^{\circ}\,9'\,0''3\sin(L-\vartheta)+12''4\sin3(L-\vartheta) \end{aligned}\] folgt.}, und damit nach \Sp{Damoiseau}
\NFolio{MB4}{224}\[b=\beta+8'\,47''8\sin(l-2\lambda'+\vartheta),\tag{3}\]
mit Weglassung der Gleichungen, welche zur vierten und höheren Ordnungen gehören, und deren grösste nur bis \(26''\) steigt. Die hier entwickelte Gleichung, welche den doppelten Abstand des Mondes von der Sonne, weniger dem Abstande des Mondes von seinem aufsteigenden Knoten, zum Argumente hat, ist daher unter allen Gleichungen der Breite bei weitem die grösste; sie ist eben so, wie die Variation und die jährliche Gleichung, von \Sp{Tycho de Brahe} entdeckt worden.

\SecKey{1-s141}§. 141. Da sich die mittlere Mondsbahn bei unveränderter Neigung gegen die Sonnenbahn an letzterer gleichförmig fortbewegt, so scheint es, dass sich die Theorie dieser Bewegung, wenn auch nicht die der periodischen Breitenstörungen, etwas einfacher entwickeln lassen werde, wenn man die unbewegliche Ebene der Sonnenbahn selbst zur Grundebene wählt.

Zu dem Ende wollen wir zu den ursprünglich auf den Mond wirkenden Kräften zurückgehen. Diese sind (\Go{or-1-s94}{§. 94}) erstens eine ihn nach der Erde treibende Kraft \(=K(M+m):r^{2}\), zweitens eine ihn nach der Sonne treibende Kraft \(=Km':\varrho^{2}\), und drittens eine Kraft \(=Km':r'^{2}\), deren Richtung parallel mit der Richtung von der Sonne nach der Erde ist. Jede dieser Kräfte zerlegen wir in zwei, von denen die eine parallel mit der Ebene der Ekliptik, die andere zu dieser Ebene perpendikular ist und daher hier allein in Betracht kommt. Sei nun die Entfernung des Mondes von dieser Ebene gleich \(z\), und zwar positiv, wenn er nördlich von der Ebene absteht, so sind jene drei Kräfte, nach einer auf derselben perpendikularen Richtung geschätzt und positiv genommen, wenn sie den Mond nach Norden treiben:
\[-\frac{K(M+m)}{r^{2}}\cdot\frac{z}{r},\quad-\frac{Km'}{\varrho^{2}}\cdot\frac{z}{\varrho},\text{ und }0.\]

Bezeichnen wir daher die Totalkraft, welche auf den Mond nach derselben Richtung wirkt, mit \(Z\), so wird
\[Z=-K(M+m)\frac{z}{r^{3}}-Km'\frac{z}{\varrho^{3}},\]
oder, weil \(m'=(M+m)\frac{a'^{3}}{a^{3}}w\), und weil der Unterschied zwischen dem Quotienten \(a'^{3}:\varrho^{3}\) und der Einheit nur von der zweiten Ordnung ist (\Go{or-1-s99}{§. 99}):
\[Z=-K(M+m)\left(\frac{z}{r^{3}}+\frac{z}{a^{3}}w\right),\tag{\emph{A}}\] \NFolio{MB4}{225}woraus die Bewegung des Mondes in Breite sich eben so genau, wie vorhin, ermitteln lassen muss.

Es ist aber (\Go{or-1-s118}{§. 118})
\[r=a(1-\frac{1}{6}w)+\text{ einem Aggregat von periodischen Gliedern.}\]
Da aus diesen letzteren keine anderen Glieder, als ebenfalls periodische, in dem für die Breite gesuchten Ausdrucke hervorgehen können, so ist, weil wir die periodischen Breitenstörungen jetzt unberücksichtigt lassen wollen, schlechthin
\[r=a(1-\frac{1}{6}w)=a_{\prime}\]
zu setzen, woraus
\[Z=-K(M+m)(1+w)\frac{z}{a_{\prime}^{3}}\tag{\emph{a}}\]
folgt.

Gesetzt nun, dass der Mond, in der Entfernung \(a_{\prime}\) von der Erde, gar nicht gestört würde, und dass daher \(w=0\) wäre, so würde seine gegen die Ekliptik geneigte Bahnebene ungeändert bleiben, und folglich die Periode \(P\) seiner auf der Ekliptik perpendikularen, durch \(Z\) erzeugten Bewegung, seiner Umlaufszeit \(U\) in der Bahnebene, oder auch entlang der Ekliptik, gleich sein, und man würde für \(U\) und \(P\) die Gleichung haben (\Go{or-1-s65}{§. 65}):
\[\EqKey{or-eq-931-1}K(M+m)=n^{2}a_{\prime}^{3}=\frac{4\pi^{2}a_{\prime}^{3}}{U^{2}}=\frac{4\pi^{2}a_{\prime}^{3}}{P^{2}}.\tag{1}\]

Wirkt demnach auf den in der Entfernung \(a_{\prime}\) von der Erde befindlichen Mond eine ihn perpendikular gegen die Ekliptik treibende Kraft
\[Z=-K(M+m)\frac{z}{a_{\prime}^{3}},\tag{\emph{b}}\]
so hat seine in derselben Richtung geschätzte Bewegung eine durch die Gleichung \Go{or-eq-931-1}{(1)} bestimmte Periode \(P\). --- Auch kann dieses unmittelbar aus der in \Go{or-1-s25}{§. 25} gegebenen Theorie der schwingenden Bewegung gefolgert werden.

Die Kraft \(Z\) in (\emph{a}) ist aber in dem Verhältnisse von \(1+w:1\) grösser als die Kraft \(Z\) in (\emph{b}), und die Sonne wirkt daher in dieser Beziehung eben so, als wenn die Summe der sich anziehenden Massen \(M\) und \(m\) sich in demselben Verhältnisse vergrössert hätte. Mithin wird für die Periode \(P\) bei der durch die Sonne gestörten Bewegung
\[K(M+m)(1+w)=\frac{4\pi^{2}a_{\prime}^{3}}{P^{2}}\]
sein.

\NFolio{MB4}{226}Von der anderen Seite ist für die Umlaufszeit \(U\) bei der nach der Ekliptik selbst geschätzten und durch die Sonne gestörten Bewegung (\Go{or-1-s102}{§. 102})
\[K(M+m)(1-\frac{1}{2}w)=n^{2}a_{\prime}^{3}=\frac{4^{2}\pi a_{\prime}^{3}}{U^{2}}\Sic{32}.\]

Beim Hinzutritt der Sonnenstörung findet demnach zwischen \(U\) und \(P\) die Proportion statt:
\[U^{2}:P^{2}=1+w:1-\frac{1}{2}w=1:1-\frac{3}{2}w,\]
also
\[U:P=1:1-\frac{3}{4}w;\]
d. h. die Periode \(P\) oder die Umlaufszeit des Mondes in Bezug auf die Knoten ist in dem Verhältnisse von \(1-\frac{3}{4}w:1\) kleiner als seine Umlaufszeit in Bezug auf einen festen Punkt der Ekliptik. Die Knoten müssen folglich eine der Bewegung des Mondes entgegenkommende Bewegung haben, deren Geschwindigkeit sich zu der des Mondes wie \(\frac{3}{4}w\) zu 1 verhält.

Ohne Rechnung dürfte sich das Rückwärtsgehen der Knoten auf folgende Weise, der die eben gemachten Schlüsse gleichfalls zum Grunde liegen, am einfachsten erklären lassen: Die nahe kreisförmige Bewegung des Mondes in einer gegen die Ekliptik geneigten Ebene ist, wenn sie nach einer auf der Ebene der Ekliptik perpendikularen Richtung geschätzt wird, Pendelschwingungen vergleichbar, deren Dauer, so lange die Lage der Bahnebene unverändert bleibt, einer halben siderischen Umlaufszeit des Mondes gleich ist. Diese Schwingungen werden durch die, nach derselben perpendikularen Richtung geschätzte, anziehende Kraft der Erde erzeugt. Durch die Anziehungskraft der Sonne, die, wenn sie gleichfalls nach dieser Richtung geschätzt wird, den Mond stets nach der Ebene der Ekliptik hintreibt, wird aber jene Kraft vergrössert und folglich die Schwingungsdauer vermindert, eben so wie die Schwingungen eines Pendels bei zunehmender Schwerkraft schneller werden. Der Mond muss folglich eher wieder zu demselben Knoten, als zu demselben Sterne zurückkehren; folglich u. s. w.

\Sp{Anmerkung}. Um vermittelst der Gleichung (\emph{A}) die periodischen Störungen der Breite zu finden, hat man, wie schon erinnert worden, die periodischen in \(r\) enthaltenen Glieder zu berücksichtigen. Die hierzu erforderliche Rechnung ist aber ungleich grösser, als bei der zu demselben Zwecke in \Go{or-1-s137}{§. 137} angewendeten Methode. Ohne hier näher darauf eingehen zu wollen, bemerke ich nur, dass die periodische Störung, deren Argument
\[2(\lambda-\lambda')-(\lambda-\vartheta)\] \NFolio{MB4}{227}ist, aus der Variation oder derjenigen Störung der Länge und des Radius Vector entspringt, welche \(2(\lambda-\lambda')\) zum Argumente hat.

\SecKey{1-s142}§. 142. Die Neigung \(\iota\) und die Knotenlänge \(\vartheta\) sind dasselbe in Bezug auf die Breite, was die Excentricität \(e\) und die Länge des Perigäums hinsichtlich der Länge waren. Denn so wie die mittlere Länge \(\lambda\) wegen der Excentricität durch die Mittelpunktsgleichung
\[=2e\sin(\lambda-\omega)\]
verbessert werden musste, so erhält der Ort des Mondes, der ohne Neigung der Bahn stets in die Ekliptik fallen würde, eine Breite
\[=\iota\sin(l-\vartheta).\]
Auf gleiche Art sind rücksichtlich der Länge und der Breite das Vorwärtsgehen der Apsiden und das Rückwärtsgehen der Knoten einander entsprechende Bewegungen; denn beide sind von dem Stande des Mondes gegen die Sonne unabhängig und geschehen gleichförmig. Gleicher Weise ist endlich die vorhin gefundene Gleichung der Breite dasselbe für die Breite, was die Evection für die Länge war. Denn das Argument der ersteren Gleichung ist
\[2(\lambda-\lambda')-(\lambda-\vartheta),\]
das der letzteren
\[2(\lambda-\lambda')-(\lambda-\omega),\]
und \(\iota w\) Factor der ersteren, \(ew\) der letzteren Gleichung. So wie nun die letztere auch durch eine fortdauernde Aenderung der Excentricität und der Lage der Apsidenlinie, oder kurz durch eine Bewegung des Mittelpunktes der Ellipse, dargestellt werden konnte (\Go{or-1-s123}{§§. 123} u. \Go{or-1-s124}{124}), so wird durch ähnliche Mittel auch die erstere Gleichung durch eine Aenderung der Neigung und der Knotenlänge, und somit durch eine Bewegung der Ebene der Mondsbahn sich erklären lassen.

In der That ist die durch erstere Gleichung gestörte Breite (\Go{or-1-s140}{§. 140})
\[b=\iota\sin(l-\vartheta)+h_2\iota w\sin(l-2\lambda'+\vartheta).\]

Sie wird, wenn man
\[\EqKey{or-eq-940-alpha}\begin{aligned} \iota\cos\vartheta+h_2\iota w\cos(2\lambda'-\vartheta)&=J\cos\Theta, \\ \iota\sin\vartheta+h_2\iota w\sin(2\lambda'-\vartheta)&=J\sin\Theta \end{aligned}\tag{\(\alpha\)}\]
setzt:
\[b=J\sin(l-\Theta).\]

Man wird daher die gestörte Breite geradezu finden, wenn man sie wie die ungestörte, aber nicht mit den Elementen \(\iota\) und \(\vartheta\), sondern mit \(J\) und \(\Theta\) berechnet, und man kann sich mithin die \NFolio{MB4}{228}Störung in der Breite auch dadurch erzeugt vorstellen, dass die Neigung \(J\) und die Knotenlänge \(\Theta\) nach dem durch \Go{or-eq-940-alpha}{(\(\alpha\))} ausgedrückten Gesetze veränderlich sind.

Um uns dieses Gesetz zur Anschauung zu bringen, wollen wir die nach ihm bewirkte Aenderung der Lage der Mondsbahn, oder, was auf dasselbe hinauskommt, die Aenderung der Lage ihrer Pole, zu erforschen suchen. Sei bei der Projection auf die Kugelfläche der Kreis \(OKF\) (\Go{or-fig-MB4_228.42}{Fig. 42}) die Ekliptik, \(O\) der Anfangspunkt derselben, \(E\) ihr Nordpol, \(p\) der Nordpol der mittleren Mondsbahn, \(KGK'\) die nördliche Hälfte dieser Bahn, also \(K\) der aufsteigende Knoten derselben. Durch die Mittelpunkte \(F\) und \(G\) der Halbkreise \(KFK'\) und \(KGK'\) lege man einen grössten Kreis \(FGH\); dieser wird mit seinem Bogen \(FG\) den Winkel \(FKG\) oder die Neigung \(\iota\) messen und durch \(E\) und \(p\) gehen, so dass \(FE=Gp=90^{\circ}\), mithin auch
\[Ep=FG=\iota,\]
und der nach links gerechnete Winkel
\[OEp=OK+KF+FK'H=\vartheta+270^{\circ}\]
ist.

\Figs{\OneFig{MB4_228.42}{42}}
Eben so hat man, wenn \(P\) den Pol der gestörten oder wahren Mondsbahn bezeichnet:
\[EP=J\text{ und }OEP=270^{\circ}+\Theta.\]

Nun ist das sphärische Dreieck \(EpP\) so klein, dass es hier als eben betrachtet werden kann. Macht man daher noch den Winkel \(OEX=270^{\circ}\), wodurch
\[XEp=\vartheta\text{ und }XEP=\Theta\]
wird, und projicirt jenes Dreieck rechtwinklig das eine Mal auf \(EX\), das andere Mal auf \(EO\), so kommt:
\[\begin{aligned} \iota\cos\vartheta+pP\cos EX^{\wedge}pP&=J\cos\Theta, \\ \iota\sin\vartheta+pP\sin EX^{\wedge}pP&=J\sin\Theta. \end{aligned}\]

Die Vergleichung dieser Formeln mit \Go{or-eq-940-alpha}{(\(\alpha\))} giebt aber:
\[pP=h_2\iota w=8'\,48''=\frac{5^{\circ}\,8'\,48''}{35\cdot091}\] \NFolio{MB4}{229}und
\[EX^{\wedge}pP=2\lambda'-\vartheta,\]
also
\[EX^{\wedge}pP-EX^{\wedge}Ep=2\lambda'-2\vartheta,\]
d. i.
\[Ep^{\wedge}pP=HpP=2(\lambda'-\vartheta)=2KS,\]
wenn \(S\) der mittlere Ort der Sonne in der Ekliptik ist.

\emph{Es beschreibt demnach der wahre Pol \(P\) der Mondsbahn um den mittleren \(p\) einen Kreis mit einem Halbmesser, welcher der 35-ste Theil der Entfernung des mittleren Poles \(p\) vom Pole \(E\) der Ekliptik ist, und mit einer Winkelgeschwindigkeit in Bezug auf die Knotenlinie, welche doppelt so gross als die der Sonne in Bezug auf dieselbe Linie ist. Die auf diese Linie bezogene Umlaufszeit von \(P\) um \(p\) beträgt daher \(173\cdot31\) Tage, als die halbe Umlaufszeit der Sonne rücksichtlich der Knoten. Dabei liegt \(P\) von \(p\) auf der entgegengesetzten Seite von derjenigen, auf welcher \(E\) liegt, also nach \(H\) hin, wenn die Sonne durch den einen oder den anderen Knoten geht.}

Denn für \(KS=0\) oder \(=180^{\circ}\) wird \(HpP=0\). In diesen Zeitpunkten hat die wahre Neigung \(EP\) ersichtlich ihren grössten Werth
\[=5^{\circ}\,8'\,48''+8'\,48''=5^{\circ}\,17'\,36''.\]

Eben so erhellet, dass, wenn die Sonne zwischen den beiden Knoten in der Mitte, also in \(F\) oder in \(H\) ist, die wahre Neigung am kleinsten
\[=5^{\circ}\,8'\,48''-8'\,48''=5^{\circ}\,0'\,0''\]
ist.

In beiden Fällen ist der Winkel \(pEP=0\), und es coincidirt daher der wahre Knoten mit dem mittleren. Dagegen erreicht dieser Winkel seinen grössten Werth
\[=\frac{pP}{Ep\sin1''}=\frac{8'\,48''}{5^{\circ}\,8'\,48''.\sin1''}=1^{\circ}\,37'\,58'',\]
und es ist folglich der wahre Knoten dem mittleren am weitesten, um \(1^{\circ}\,38'\), voraus (hinter ihm zurück), wenn die Sonne dem einen oder dem anderen Knoten um \(45^{\circ}\) vorausgeeilt (hinter ihm um \(45^{\circ}\) zurück) ist. In diesen letzteren Fällen hat die Neigung ihren mittleren Werth.

\Sp{Zusatz}. Aus den Gleichungen \Go{or-eq-940-alpha}{(\(\alpha\))} folgt, wenn man sie ähnlicher Weise, wie die Gleichungen \Go{or-eq-289-1}{(1)} \(\ldots\) \Go{or-eq-289-4}{(4)} in \Go{or-1-s32}{§. 32} behandelt:
\[\begin{aligned} \iota+h_2\iota w\cos2(\lambda'-\vartheta)&=J\cos(\Theta-\vartheta), \\ h_2\iota w\sin2(\lambda'-\vartheta)&=J\sin(\Theta-\vartheta). \end{aligned}\]

\NFolio{MB4}{230}Weil nach der ersten dieser Gleichungen \(J\) mit \(\iota\), und nach der zweiten \(J\sin(\Theta-\vartheta)\) mit \(\iota w\), folglich \(\Theta-\vartheta\) mit \(w\), von einerlei Ordnung ist, so kann man statt derselben auch schreiben:
\[\begin{aligned} J-\iota&=h_2\iota w\cos2(\lambda'-\vartheta), \\ \Theta-\vartheta&=h_2w\sin2(\lambda'-\vartheta). \end{aligned}\]

Hiernach ändern sich die Neigung und die Knotenlänge dergestalt, dass die Ungleichheit der ersteren dem Cosinus, die der letzteren dem Sinus des doppelten Abstandes der Sonne vom aufsteigenden Knoten proportional ist, und dass die erstere Ungleichheit bis \(8'\,48''\), die letztere bis \(1^{\circ}\,37'\,58''\) anwachsen kann.

Dasselbe fliesst auch leicht aus der obigen Construction. Denn fällt man von \(P\) auf \(Ep\) das Perpendikel \(PQ\), so ist die Ungleichheit der Neigung gleich
\[EP-Ep=pQ=pP\cos HpP,\]
und die Ungleichheit in der Bewegung der Knotenlinie oder der darauf perpendikularen \(EP\) gleich
\[\begin{aligned} \angle HEP&=QP:EQ \\ \text{d. i. sehr nahe }&=QP:Ep=pP\sin HpP:Ep. \end{aligned}\]
Es war aber \(HpP=2KS\), folglich u. s. w.

\ShortRule
\Head{\HeadMark{1-h956}{Neuntes Kapitel. Von der Bestimmung der Elemente der Mondsbewegung}Neuntes Kapitel.\NL Von der Bestimmung der Elemente der Mondsbewegung.}
\SecKey{1-s143}§. 143. Im Bisherigen haben wir die Befriedigung gehabt zu sehen, wie mit zu Grunde Legung des Newton'schen Attractionsgesetzes, und wenn wir von dem Störungscoefficienten \(w\) auch nur die erste Potenz beibehielten, doch alle schon vor \Sp{Newton} aus Beobachtungen erkannten Mondsstörungen mit ziemlicher Genauigkeit sich entwickeln liessen. Wir nahmen hierbei die elliptischen Elemente des Monds- und des Sonnenlaufes als historisch gegeben an, und substituirten sie in den durch die Theorie erhaltenen Ausdrücken für die Coordinaten des Mondes.

\NFolio{MB4}{231}Wie die Elemente einer rein elliptischen Bewegung aus Beobachtungen gefunden werden können, ist in \Go{or-1-s53}{§. 53} gezeigt worden. Offenbar aber kann jene Methode nicht ohne Weiteres auch auf den Mond, eben seiner beträchtlichen Störungen wegen, angewendet werden. Um daher Nichts übrig zu lassen, was nicht unmittelbar, sei es aus der Theorie, oder aus Beobachtungen, geschöpft werden könnte, und somit eine möglichst vollständige Einsicht in die Berechnung der Mondsbewegung zu erlangen, haben wir noch zu lernen, wie die elliptischen Elemente der infolge der Störungen nicht mehr genau elliptischen Bewegung des Mondes durch Beobachtungen sich ermitteln lassen. Ehe dieses aber geschieht, wird es gut sein, die Gründe übersichtlich zusammenzustellen, auf denen unsere Ueberzeugung von der Richtigkeit der analytischen Formeln beruht, die wir, von dem Newton'schen Gesetz ausgehend, für den gestörten Mondslauf gefunden haben.

\SecKey{1-s144}§. 144. Wenn bei einem sich bewegenden Körper das Gesetz gegeben ist, nach welchem die ihn treibenden Kräfte von seinem jedesmaligen Orte, oder von der Zeit, oder von beiden zugleich abhängen, und wenn nächstdem sein Ort und die Grösse und Richtung seiner Geschwindigkeit für einen gewissen Zeitpunkt gegeben sind, so ist damit sein Ort für jeden Zeitpunkt vollkommen bestimmt (\Go{or-1-s25}{§. 25}). Sind daher die Bewegung der Sonne um die Erde und für einen gewissen Zeitpunkt der Ort und die Geschwindigkeit des Mondes, und überdies die Verhältnisse zwischen den Massen von Sonne, Mond und Erde gegeben, so ist damit, und unter der Voraussetzung der Richtigkeit des Newton'schen Gesetzes, die Bewegung des Mondes um die Erde vollkommen bestimmt, und es müssen sich die drei Coordinaten des Mondes als Functionen der Zeit, und dieses nur auf Eine Weise, darstellen lassen. Sind folglich umgekehrt drei Functionen der Zeit, als die Coordinaten des Mondes, gegeben, und besitzen diese erstens die Eigenschaft, dass die aus ihnen nach bekannter Weise herzuleitenden Kräfte einerlei sind mit denen, welche dem Newton'schen Gesetze zufolge stattfinden müssen; lassen sich aber auch zweitens den in den Functionen vorkommenden Constanten solche numerische Werthe beilegen, dass die damit für einen gewissen Zeitpunkt gemachte Bestimmung des Orts und der Geschwindigkeit des Mondes mit derjenigen, welche für denselben Zeitpunkt die Beobachtung unmittelbar giebt, zusammenfällt: so kann man versichert sein, dass diese Functionen, und keine anderen, die richtigen Coordinaten des Mondes sind.

\NFolio{MB4}{232}Beiden Forderungen wird nun durch die im Vorigen entwickelten Werthe der Coordinaten \(r\), \(l\) und \(b\), und unter der postulirten Beschränkung auf die ersten Potenzen von \(w\), \(e\), \(e'\) und \(\iota\), Genüge geleistet. Dass die erste Forderung erfüllt ist, geht aus der Vergleichung hervor, welche bei jenen Rechnungen, um die Coefficienten in den angenommenen Formen der Coordinaten zu bestimmen, zwischen den Werthen der Kräfte, welche aus diesen Formen geradezu folgen, und denen, welche das Newton'sche Gesetz giebt, jederzeit angestellt wurde. Die Erfüllbarkeit der zweiten Forderung erhellet daraus, dass, wenn man in den Coordinaten die Störungsglieder weglässt, die Constanten in den übrig bleibenden, eine rein elliptische Bewegung darstellenden Gliedern numerisch immer so bestimmt werden können, dass der Ort und die Geschwindigkeit des Mondes, welche für einen gewissen Zeitpunkt aus den Coordinaten durch Rechnung fliessen, einerlei sind mit denen, welche den Beobachtungen zufolge in demselben Zeitpunkte stattfinden. Es wird daher auch mit Berücksichtigung der Störungsglieder, als welche die nämlichen Constanten enthalten, eine solche Uebereinstimmung zwischen Beobachtung und Rechnung durch Annahme etwas veränderter Werthe der Constanten, oder der Mondselemente, immer zu Stande gebracht werden können.

\SecKey{1-s145}§. 145. Was nun die Methode selbst anlangt, durch welche die Elemente der gestörten Mondsbewegung zu bestimmen sind, so geht aus dem eben Gesagten hervor, dass hierzu eben so, wie bei der rein elliptischen Bewegung, die für einen gewissen Zeitpunkt \(T_0\) durch Beobachtung gefundenen Werthe der drei Coordinaten \(r\), \(l\), \(b\) und die Werthe der Geschwindigkeiten \(r'\), \(l'\), \(b'\), mit denen sie sich zu dieser Zeit ändern, hinreichen. Man hat alsdann sechs Gleichungen von der Form:
\[\begin{aligned} r&=R+\delta R, & l&=L+\delta L, & b&=B+\delta B, \\ r'&=R'+\delta R', & l'&=L'+\delta L', & b'&=B'+\delta B', \end{aligned}\]
wo \(R\), \(L\), \(B\), \(R'\), \(L'\), \(B'\) die für die Zeit \(T_0\) mit den Elementen des Mondes zu berechnenden elliptischen Theile von \(r\), \(l\), \(\ldots\) \(b'\); \(\delta R\), \(\delta L\), \(\ldots\) \(\delta B'\) aber die Aggregate der hinzukommenden Störungen, und daher durch die Theorie bekannte Functionen von der seit der Epoche bis \(T_0\) verflossenen Zeit, von den Mondselementen und von den als bekannt vorauszusetzenden Elementen der Sonnenbewegung sind.

Man berechne nun zuerst mit \(r\), \(l\), \(\ldots\) \(b'\), wie bei einer rein elliptischen Bewegung, nach der Methode in \Go{or-1-s53}{§. 53} die sechs Elemente des Mondes. Da man hierzu die Grössen \(R\), \(L\), \(\ldots\) \(B'\) hätte \NFolio{MB4}{233}nehmen sollen, und diese von \(r\), \(l\), \(\ldots\) \(b'\) um \(\delta R\), \(\delta L\), \(\ldots\) \(\delta B'\) unterschieden sind, so werden die gefundenen Elemente kleine Fehler von der Ordnung \(w\) enthalten. Mit diesen Elementen berechne man die Störungen \(\delta R\), \(\delta L\), \(\ldots\). Die somit sich ergebenden Werthe, welche \(\delta R_1\), \(\delta L_1\), \(\ldots\) heissen mögen, werden bis auf die erste Potenz von \(w\) incl. richtig sein, und wenn man daher mit \(r-\delta R_1\), \(l-\delta L_1\), \(\ldots\), statt mit \(r-\delta R\), \(l-\delta L\), \(\ldots\) oder \(R\), \(L\), \(\ldots\), die Elemente nach der gedachten Methode von Neuem berechnet, so werden die Fehler derselben nur noch von der Ordnung \(w^{2}\) sein. Durch Wiederholung desselben Verfahrens und unter der Voraussetzung, dass \(\delta R\), \(\delta L\), \(\ldots\) selbst bis zur Ordnung \(w^{2}\) genau entwickelt sind, wird man hierauf die Elemente nur noch mit Fehlern von der Ordnung \(w^{3}\) behaftet finden. Eine abermalige Wiederholung der Rechnung giebt die Elemente bis auf Abweichungen von der Ordnung \(w^{4}\) genau, u. s. w.

\SecKey{1-s146}§. 146. Zu diesem Verfahren, die Elemente des Mondslaufes zu bestimmen, ist es aber nöthig noch folgende Bemerkungen hinzuzufügen.

1) Bei der in \Go{or-1-s53}{§. 53} erklärten und hier zu Grunde gelegten Methode, die Elemente eines Planeten zu bestimmen, wurde die Formel \(k^{2}=n^{2}a^{3}\) mit angewendet, worin \(k^{2}\) eine von einem Planeten zum anderen so gut als constante Zahl bezeichnet. Es ist nämlich (\Go{or-1-s62}{§§. 62} und \Go{or-1-s65}{65})
\[k^{2}=K(M+m),\]
wo \(K\) eine für jedes Paar sich anziehender Körper gleich grosse Zahl, und \(M\) und \(m\) die Massen dieser zwei Körper im Vergleich zur Sonnenmasse bedeuten, wenn letztere als Einheit der Masse bei Bestimmung der Zahl \(K\) zum Grunde gelegt worden ist. In \Go{or-1-s53}{§. 53} ist daher \(M+m\) eine die Einheit äusserst wenig übertreffende Zahl. Im Gegenwärtigen aber sind \(M\) und \(m\) die Massen von Erde und Mond, und es muss daher ausser den drei Coordinaten und ihren Geschwindigkeiten noch ein siebentes Stück, nämlich die Summe der Massen von Erde und Mond im Vergleich zur Sonnenmasse, gegeben sein. Statt auf die Ermittelung dieser Massensumme auszugehen, wird es aber einfacher sein, beim Gebrauch der Methode des \Go{or-1-s53}{§. 53} die Formel
\[k^{2}=n^{2}a^{3}\]
ganz zu beseitigen und dafür den Werth von \(n\) geradezu durch Beobachtungen zu bestimmen zu suchen, was mit einem vorläufig hinreichenden Grade von Genauigkeit schon dadurch geschehen kann, \NFolio{MB4}{234}dass man zwei der Zeit nach sehr weit, um ein Jahrzehnt oder Jahrhundert, von einander entfernte Beobachtungen der wahren Länge des Mondes mit einander vergleicht, und den ganzen während dessen durchlaufenen Weg durch die Zwischenzeit dividirt. Mit der so bestimmten mittleren Bewegung \(n\) findet sich hierauf \(a\) durch Auflösung der cubischen Gleichung:
\[\frac{1}{a}=\frac{2}{r}-\frac{u^{2}}{n^{2}a^{3}}.\]

2) Die bei diesen Rechnungen sich ergebenden Werthe der mit der Zeit proportional sich ändernden Elemente \(\omega\) und \(\vartheta\) gehören dem Zeitpunkte \(T_0\) an. Die Geschwindigkeiten, mit denen diese Aenderungen vor sich gehen, sind gegebene Functionen des Verhältnisses \(n':n\), und man wird somit die zwei wahren Längen, die man zur Bestimmung von \(n\) angewendet hat, in mittlere, die man statt der wahren hätte brauchen sollen, näherungsweise verwandeln und damit einen genaueren Werth von \(n\) finden können. Ueberhaupt sieht man hieraus, wie mit der allmählichen Verbesserung der sechs Elemente \(\alpha\Sic{33}\), \(\varepsilon\), \(\ldots\) \(\vartheta\) gleichzeitig auch die als siebentes Element zu betrachtende Grösse \(n\) sich berichtigen lässt.

Wenn übrigens das jetzt zur Elementenbestimmung angewendete Verfahren für die Praxis auch nicht das geeignetste ist, und man insbesondere wegen der kleinen Fehler, womit alle Beobachtungen behaftet sind, ausser der hier vorausgesetzten Beobachtung zur Zeit \(T_0\) und den zwei Beobachtungen, welche zur Bestimmung von \(n\) dienen sollen, noch eine möglichst grosse Anzahl zu anderen Zeitpunkten gehöriger Beobachtungen benutzen wird, so wird das Gesagte doch hinreichen, um von der Möglichkeit solcher Rechnungen und ihrer Beschaffenheit im Allgemeinen einen Begriff zu verschaffen.

\SecKey{1-s147}§. 147. Ganz besonders ist noch hervorzuheben, dass nach den für die drei Coordinaten des Mondes hier entwickelten Ausdrücken, und selbst nach den viel weiter gehenden Entwickelungen von \Sp{Laplace} und Anderen, bloss die Länge des Perihels\Sic{34} und die Länge des aufsteigenden Knotens der Zeit proportionalen Aenderungen unterworfen sind, während die übrigen Elemente constant bleiben, --- abgesehen von den kleinen Variationen, welche durch die Aenderung der Excentricität der Erdbahn in der mittleren Bewegung des Mondes und seiner davon abhängenden mittleren Entfernung, sowie in der gleichförmigen Bewegung seiner Apsiden und Knoten, hervorgebracht werden (\Go{or-1-s134}{§. 134}). --- Namentlich ist daher die Neigung der Mondsbahn gegen die Erdbahn vollkommen constant, \NFolio{MB4}{235}obgleich man vermuthen möchte, dass diese Neigung wegen der nicht ganz constanten Lage der Erdbahn gleichfalls kleine Aenderungen erlitte; allein, wie \Sp{Laplace} durch die Theorie, übereinstimmend mit den Beobachtungen aller Zeiten, gezeigt hat, wird bei sich ändernder Lage der Erdbahn die Mondsbahn durch die Wirkung der Sonne unaufhörlich zu derselben Neigung gegen die Erdbahn zurückgebracht.

\SecKey{1-s148}§. 148. Es ist schon in \Go{or-1-s129}{§. 129} auf die Schwierigkeiten aufmerksam gemacht worden, welche mit einer den Beobachtungen genügenden theoretischen Entwickelung der Coefficienten für die einzelnen Störungsgleichungen verbunden sind. Als man daher nach den ersten von \Sp{Clairaut}, \Sp{Euler} und \Sp{d'Alembert} angestellten Versuchen, die Ungleichheiten des Mondslaufes bloss durch die Theorie zu bestimmen, die Erfahrung gemacht hatte, dass die hiernach berechneten Tafeln von den Beobachtungen zu Zeiten noch bedeutend abwichen, so begnügte man sich, die Theorie mehr zur Entwickelung der Argumente der Gleichungen zu benutzen, die Coefficienten aber durch Vergleichung der somit bloss ihrer Form nach bekannten Gleichungen mit so viel als möglich Beobachtungen zu bestimmen. Auf solche Weise entstanden die vortrefflichen Mondstafeln von \Sp{Tobias Mayer},\Fn{nach dem Tode des Verfassers vom englischen Parlamente mit einem Preise von 3000 \pounds{} gekrönt. A. d. H.} \Sp{Mason}, \Sp{Bürg} und \Sp{Burckhardt}, von denen die des letzteren noch gegenwärtig\Fn{d. h. bis zum Erscheinen der \Sp{Hansen}'schen Mondstafeln im Jahre 1857. A. d. H.} zur Vorausberechnung des Mondslaufes in den \emph{Berliner astronomischen Jahrbüchern} und in der \emph{Connaissance des Temps} des Pariser Längenbureau gebraucht werden.

Ungeachtet der grossen Vollkommenheit dieser Tafeln musste aber die Theorie des Mondes so lange noch unvollkommen erscheinen, als man der Beobachtungen zu etwas Weiterem als den sechs oder sieben Elementen der Bewegung benöthigt war. Die Akademie der Wissenschaften zu Paris setzte daher im Jahre 1820 einen Preis auf eine Mondstheorie, bei welcher nur jene Elemente aus den Beobachtungen, alles Uebrige aber aus dem Gesetze der allgemeinen Schwere hergeleitet wäre. Zwei Theorieen erhielten den Preis: die eine von \Sp{Plana} und \Sp{Carlini}, die andere von \Sp{Damoiseau}. Letztere hat ihr Verfasser mit den hier zu Grunde gelegten Tafeln\Fn{[\Sp{Plana}, \emph{Théorie du mouvement de la Lune}, 3 Tomes, Turin 1832. \Sp{Damoiseau}, \emph{Mémoire sur la théorie de la Lune}, in den \emph{Mémoires des Savans étrangers}, Bd. I. 1827.] \emph{Tables de la Lune, formées par la seule théorie de l'attraction}, \(\ldots\) par \Sp{Damoiseau}, \(\ldots\) Paris 1828.} begleitet, \NFolio{MB4}{236}die zu ihrer gänzlichen Vollendung nur wenig zu wünschen übrig lassen.

Noch eine Mondstheorie ist im Jahre 1838 von \Sp{Hansen} erschienen: \emph{Fundamenta nova investigationis orbitae verae, quam luna perlustrat}, etc. Ihr Verfasser hat sich darin höchst scharfsinniger und von den früheren ganz verschiedener Methoden bedient, um die so mühevolle Rechnung zu vereinfachen. Auch hat er nach diesen Methoden berechnete Tafeln versprochen, die aber bis jetzt noch erwartet werden.\Fn{\emph{Tables de la Lune, construites d'après le principe Newtonien de la gravitation universelle, par P. A. \Sp{Hansen} (imprimées aux frais du gouvernement Britannique)}. Londres 1857. \emph{Darlegung der theoretischen Berechnung der in den Mondtafeln angewandten Störungen}, von P. A. \Sp{Hansen}. Zwei Abhandlungen in den \emph{Schriften der K. Sächs. Gesellschaft der Wiss.} Leipzig 1862 u. 1864. Eine weitere umfangreiche Mondtheorie rührt von \Sp{Delaunay} her, welcher in den \emph{Memoiren der Pariser Akademie} T. 28 u. 29, 1860 u. 1867, seine \emph{Théorie du Mouvement de la Lune} hat erscheinen lassen. Leider ist die Vollendung des Werkes durch den Tod des Verfassers vereitelt worden. A. d. H.}

Eine nähere Angabe der Eigenthümlichkeiten dieser verschiedenen Methoden würde hier nicht am Orte sein, da sie auf Kunstgriffen der höheren Analysis beruhen, die ich bei meinen Lesern nicht habe voraussetzen wollen. Statt dessen will ich zum Schlusse dieses Abschnittes die Elemente, nach denen \Sp{Damoiseau} seine Mondstafeln berechnet hat, und die vorzüglicheren Gleichungen der Länge, der Horizontalparallaxe unter dem Aequator und der Breite nach denselben Tafeln hier noch zusammenstellen.

\SecKey{1-s149}§. 149. Bezeichnet, wie im Obigen, \(\lambda\) die mittlere Länge des Mondes, \(\alpha\) seine mittlere Anomalie und \(\vartheta\) die Länge seines aufsteigenden Knotens, und wird jede Länge vom mittleren Frühlingsäquinoctialpunkte an gerechnet, so ist nach \Sp{Damoiseau's} Tafeln für die mittlere Pariser Mitternacht, welche den 31. December vom 1. Januar 1801 trennt, als Epoche:
\[\begin{array}{rrrl} \lambda=&111^{\circ}&36'&42''8, \\ \alpha=&205&29&58\cdot4, \\ \vartheta=&13&54&54\cdot2. \end{array}\]

In 100 julianischen Jahren, d. i. in 36525 Tagen, beträgt das Wachsthum
\[\begin{array}{lrlrrl} \text{von }\lambda\ldots&1336&\text{Umkreise }+&307^{\circ}&52'&41''6, \\ \text{von }\alpha\ldots&1325&\text{Umkreise }+&198&49&55\cdot0; \end{array}\]
\(\vartheta\) aber nimmt ab, oder die Knoten gehen rückwärts, um
\[5\text{ Umkreise }+134^{\circ}\,9'\,57''5.\]

\NFolio{MB4}{237}Hierzu kommen noch die Säculargleichungen
\[\begin{array}{lrl} \text{von }\lambda\ldots&10''8786.t^{2}&+0''015981.t^{3}, \\ \text{von }\alpha\ldots&50\cdot0592.t^{2}&+0\cdot073539.t^{3}, \\ \text{von }\vartheta\ldots&6\cdot6690.t^{2}&+0\cdot009797.t^{3}, \end{array}\]
wo \(t\) die Anzahl der seit der Epoche verflossenen Jahrhunderte ist.

Endlich sind, wenn \(\lambda'\) und \(\alpha'\) die mittlere Länge und die mittlere Anomalie der Sonne bedeuten, zur Zeit der Epoche:
\[\begin{array}{rrrr} \lambda'=&280^{\circ}&9'&32''0, \\ \alpha'=&0&39&7\cdot0, \end{array}\]
und es beträgt das hundertjährige Wachsthum
\[\begin{array}{lrlrrl} \text{von }\lambda'\ldots&100&\text{Umkreise }+&0^{\circ}&45'&53''0, \\ \text{von }\alpha'\ldots&99&\text{Umkreise }+&359&2&43\cdot0. \end{array}\]

Hiermit kann man die Werthe von \(\lambda\), \(\alpha\), \(\vartheta\), \(\lambda'\) und \(\alpha'\) für jeden gegebenen Zeitpunkt berechnen. Die wahre in der Ekliptik gezählte Länge des Mondes ist alsdann, wenn man der Kürze willen
\[\lambda-\lambda'=\delta\text{ und }\lambda-\vartheta=\zeta\]
setzt:
\[\begin{array}{rrrrl} \lambda+&6^{\circ}&17'&19''7&\sin\alpha \\ +&&12&48\cdot8&\sin2\alpha \\ +&&&36\cdot1&\sin3\alpha \\ +&1&16&28\cdot2&\sin(2\delta-\alpha) \\ +&&&31\cdot0&\sin(4\delta-2\alpha) \\ -&&2&2\cdot1&\sin\delta \\ +&&39&29\cdot7&\sin2\delta \\ -&&11&13\cdot0&\sin\alpha' \\ -&&6&51\cdot8&\sin2\zeta \\ -&&3&31\cdot9&\sin(2\alpha-2\delta) \\ +&&3&12\cdot2&\sin(2\delta+\alpha) \\ +&&3&26\cdot7&\sin(2\delta-\alpha'-\alpha) \\ +&&2&45\cdot5&\sin(2\delta-\alpha') \\ +&&2&28\cdot0&\sin(\alpha-\alpha') \\ -&&1&49\cdot4&\sin(\alpha+\alpha') \\ -&&&45\cdot2&\sin(2\zeta+\alpha) \\ -&&&39\cdot4&\sin(2\zeta-\alpha) \\ -&&&56\cdot5&\sin(2\zeta-2\delta) \\ +&&&38\cdot5&\sin(4\delta-\alpha) \\ -&&&29\cdot0&\sin(2\delta+\alpha'-\alpha) \\ -&&&24\cdot6&\sin(2\delta+\alpha'), \end{array}\] \NFolio{MB4}{238}wozu noch 65 andere Gleichungen kommen, nämlich 6, deren Coefficienten zwischen \(20''\) und \(10''\) fallen, und 59, deren Coefficienten kleiner als \(10''\) sind. Die hier mitgetheilten 21 Gleichungen reichen daher nur hin, um die wahre Länge bis auf etwa eine halbe Minute genau zu finden. Die drei ersten derselben machen die Mittelpunktsgleichung aus, die vierte und fünfte die Evection; die sechste ist die parallaktische Gleichung (\Go{or-1-s111}{§. 111}), die siebente die Variation, die achte die jährliche Gleichung. Die neunte Gleichung ist die vorzüglichste unter denen, durch welche die Länge des Mondes in seiner Bahn auf die Ekliptik reducirt wird (\Go{or-1-s48}{§. 48}, Anm.).

Die Horizontalparallaxe ist nach denselben Tafeln:
\[\begin{array}{rrrl} 57'\,0''9+&3'&6''5&\cos\alpha \\ +&&10\cdot2&\cos2\alpha\text{ (Mittelpunktsgleichung)} \\ +&&34\cdot4&\cos(2\delta-\alpha) \\ +&&3\cdot1&\cos(2\delta+\alpha)\text{ (§. 121)} \\ -&&1\cdot0&\cos\delta \\ +&&28\cdot5&\cos2\delta\text{ (§. 111)} \\ +&&1\cdot9&\cos(2\delta-\alpha')\text{ (§. 114)} \\ +&&1\cdot4&\cos(2\delta-\alpha'-\alpha) \\ +&&1\cdot2&\cos(\alpha-\alpha') \end{array}\]
\(+\) noch 13 anderen Gleichungen, deren Coefficienten \(<1''\).

Bezeichnet man endlich mit \(A\), \(\Delta\), \(Z\) die Werthe von \(\alpha\), \(\delta\), \(\zeta\), nachdem man zu jedem der letzteren die Summe der Gleichungen der Länge hinzugefügt hat, so ist die Breite des Mondes
\[\begin{array}{rrrrl} &5^{\circ}&8'&59''8&\sin Z \\ +&&8&47\cdot8&\sin(2\Delta-Z)\text{ (§. 140)} \\ +&&&25\cdot8&\sin(2A-Z) \\ +&&&22\cdot0&\sin(2\Delta-Z-\alpha') \\ +&&&23\cdot8&\sin(Z+\alpha') \\ -&&&25\cdot1&\sin(Z-\alpha') \end{array}\]
\(+\) 13 Gleichungen, deren Coefficienten \(<20''\).

\Sp{Anmerkung}. Unter den wegen ihrer Kleinheit hier weggelassenen Gleichungen sind besonders zwei merkwürdig, welche von der abgeplatteten Gestalt der Erde herrühren (\Go{or-1-s71}{§. 71}, zu Ende). Die eine, welche die Länge betrifft, ist gleich \(7''3\), multiplicirt in den Sinus der Länge des aufsteigenden Knotens; die andere, eine Gleichung der Breite, ist gleich \(-8''6\), multiplicirt in den Sinus der wahren Länge des Mondes. Die Coefficienten dieser Gleichungen, und zwar jeder von ihnen für sich, können, wenn sie geradezu aus Beobachtungen bestimmt werden, zur Ermittelung der Abplattung dienen. \NFolio{MB4}{239}\Sp{Bürg} fand aus einer grossen Anzahl von Beobachtungen die Coefficienten \(=6''8\) und \(=-8''0\), woraus \Sp{Laplace} die Abplattung resp. \(=\frac{1}{305\cdot05}\) und \(=\frac{1}{304\cdot6}\) folgerte, zwei Resultate, die nicht nur sehr nahe unter sich, sondern auch mit der aus Gradmessungen geschlossenen Abplattung übereinstimmen. \Sp{Damoiseau}, welcher seine Coefficienten theoretisch bestimmt hat, muss hiernach eine grössere Abplattung, \(=\frac{1}{294}\), wie ich sie aus seinen Coefficienten nach den Formeln in der \emph{Méc. cél.} Tome III, pag. 251 etc. finde, zu Grunde gelegt haben.

\Sp{Anmerkung des Herausgebers}. Den \Sp{Hansen}'schen Mondtafeln entnehmen wir die folgenden numerischen Werthe, welche für 1800 Jan. 0.0 mittl. Zeit Greenwich, d. h. für den Mittag des 31. Decbr. 1799 gelten:
\[\begin{aligned} \lambda&=335^{\circ}\,43'\,26''70+(13\times360^{\circ}+477644''1961)100t+13''301t^{2}+0''013473t^{3}, \\ \alpha&=110^{\circ}\,19'\,33''64+(13\times360^{\circ}+331158''3715)100t+49''435t^{2}+0''050073t^{3}, \\ \vartheta&=33^{\circ}\,16'\,31''15-69629''3961\times100t+8''189t^{2}+0''007159t^{3}, \\ \lambda'&=279^{\circ}\,54'\,49''65+(360^{\circ}+27''6630)100t+1''1098t^{2}, \\ \alpha'&=0^{\circ}\,24'\,28''22+(360^{\circ}-33''9218)100t-0''5612t^{2}. \end{aligned}\]

Zur Reduction auf die Epoche der \Sp{Damoiseau}'schen Tafeln ist folglich \(t=\frac{365\cdot4935}{36525}\) zu substituiren. Für Excentricität und Neigung des Mondes setzt \Sp{Hansen}
\[e=0\cdot05490807,\quad J=5^{\circ}\,8'\,39''96,\]
für die in den obigen Längen enthaltene allgemeine Präcession:
\[+50''2230\times100t+1''121t^{2}.\]

Um die gestörten Werthe der Mondcoordinaten bei \Sp{Hansen} und \Sp{Damoiseau} bequem vergleichen zu können\Fn{\Sp{Hansen} hat selbst eine derartige Vergleichung in §. 10 seiner »\emph{Darlegung}« vorgenommen.}, bedienen wir uns des in den \emph{Berichten der Sächs. Gesellschaft der Wissenschaften} vom 12. Decbr. 1863 (\Sp{Hansen}, \emph{Analyse der ecliptischen Tafeln}, S. 144 flg.) enthaltenen Ausdruckes für die gestörte Länge \(l\) in der Bahn, in welchem alle Glieder \(<2''\), nebst den Ungleichheiten sehr langer Periode, weggelassen worden sind:
\[\begin{array}{rrl} l=\lambda+&8''&\sin\vartheta \\ +&22639&\sin\alpha \\ +&770&\sin2\alpha \\ +&36&\sin3\alpha \\ +&2&\sin4\alpha \\ -&8&\sin(2\alpha+\alpha') \\ -&110&\sin(\alpha+\alpha') \\ -&668&\sin\alpha' \\ +&148&\sin(\alpha-\alpha') \\ +&10&\sin(2\alpha-\alpha') \\ -&8&\sin2\alpha' \\ +&3&\sin(\alpha-2\alpha') \end{array}\]
\NFolio{MB4}{240}\[\begin{array}{rrl} -&2''&\sin(2\delta-\alpha+2\alpha') \\ +&3&\sin(2\delta-2\alpha+\alpha') \\ -&29&\sin(2\delta-\alpha+\alpha') \\ -&25&\sin(2\delta+\alpha') \\ -&3&\sin(2\delta+\alpha+\alpha') \\ +&13&\sin(2\delta-3\alpha) \\ +&212&\sin(2\delta-2\alpha) \\ +&4583&\sin(2\delta-\alpha) \\ +&2393&\sin2\delta \\ +&195&\sin(2\delta+\alpha) \\ +&15&\sin(2\delta+2\alpha) \\ +&9&\sin(2\delta-2\alpha-\alpha') \\ +&206&\sin(2\delta-\alpha-\alpha') \\ +&167&\sin(2\delta-\alpha') \\ +&15&\sin(2\delta+\alpha-\alpha') \\ +&7&\sin(2\delta-\alpha-2\alpha') \\ +&8&\sin(2\delta-2\alpha') \\ +&31&\sin(4\delta-2\alpha) \\ +&39&\sin(4\delta-\alpha) \\ +&14&\sin4\delta \\ +&2&\sin(4\delta+\alpha) \\ +&3&\sin(4\delta-2\alpha-\alpha') \\ +&4&\sin(4\delta-\alpha-\alpha') \\ +&18&\sin(\delta+\alpha') \\ -&19&\sin(\delta-\alpha) \\ -&126&\sin\delta \\ -&9&\sin(\delta+\alpha) \\ -&3&\sin(3\delta-\alpha) \\ -&84&\sin(2\zeta-\alpha) \\ -&3&\sin(2\zeta-2\delta+\alpha') \\ +&7&\sin(2\zeta-2\delta-\alpha) \\ -&81&\sin(2\zeta-2\delta) \\ -&9&\sin(2\zeta-2\delta+\alpha) \\ +&2&\sin(2\zeta-2\delta-\alpha'). \end{array}\]

Die in der Ekliptik gezählte wahre Länge \(L\) des Mondes ergiebt sich hieraus durch die Gleichung
\[L=l+R,\]
wo
\[\begin{array}{rrl} R=-&2''&\sin\alpha' \\ +&3&\sin(2\delta-\alpha) \\ -&23&\sin2\delta \\ -&3&\sin(2\delta+\alpha) \end{array}\]
\NFolio{MB4}{241}\[\begin{array}{rrl} +&45''&\sin(2\zeta-\alpha) \\ -&410&\sin2\zeta \\ -&45&\sin(2\zeta+\alpha) \\ -&4&\sin(2\zeta+2\alpha) \\ +&26&\sin(2\zeta-2\delta) \\ +&9&\sin(2\zeta-2\delta+\alpha) \\ -&9&\sin(2\zeta+2\delta-\alpha) \\ -&6&\sin(2\zeta+2\delta) \end{array}\]
die sogenannte Reduction auf die Ekliptik bezeichnet.

Die Breite \(B\) des Mondes erhält \Sp{Hansen} mittelst der Formel
\[\sin B=\sin J\sin(l-\vartheta)+s\]
und bestimmt die Störungen \(s\) durch (\emph{Mondtafeln} S. 12, \emph{Darlegung} Art. 141):
\[\begin{array}{rrl} s=-&8''8&\sin(l-10^{\circ}\,9') \\ -&0\cdot6&\sin(\zeta-\alpha+\alpha') \\ +&23\cdot6&\sin(\zeta+\alpha') \\ +&1\cdot3&\sin(\zeta+\alpha+\alpha') \\ -&1\cdot3&\sin(\zeta-3\alpha) \\ -&24\cdot8&\sin(\zeta-2\alpha) \\ +&21\cdot8&\sin(\zeta-\alpha) \\ +&6\cdot4&\sin\zeta \\ -&1\cdot1&\sin(\zeta+\alpha) \\ +&1\cdot8&\sin(\zeta-\alpha+\alpha'\Sic{35}) \\ -&24\cdot8&\sin(\zeta-\alpha') \\ -&1\cdot4&\sin(\zeta+\alpha-\alpha') \\ +&0\cdot8&\sin(\zeta-2\delta-\alpha-\alpha') \\ +&11\cdot2&\sin(\zeta-2\delta-\alpha') \\ -&2\cdot0&\sin(\zeta-2\delta-2\alpha) \\ -&30\cdot6&\sin(\zeta-2\delta-\alpha) \\ -&522\cdot6&\sin(\zeta-2\delta) \\ +&44\cdot0&\sin(\zeta-2\delta+\alpha) \\ +&5\cdot5&\sin(\zeta-2\delta+2\alpha) \\ -&1\cdot6&\sin(\zeta-2\delta-\alpha+\alpha') \\ -&22\cdot8&\sin(\zeta-2\delta+\alpha') \\ +&1\cdot8&\sin(\zeta-2\delta+\alpha+\alpha') \\ -&0\cdot8&\sin(\zeta-2\delta+2\alpha') \\ +&0\cdot8&\sin(3\zeta-2\delta) \\ -&3\cdot5&\sin(\zeta-4\delta) \\ -&6\cdot0&\sin(\zeta-4\delta+\alpha) \\ +&0\cdot5&\sin(\zeta-\delta-\alpha) \\ -&0\cdot8&\sin(\zeta-\delta) \\ -&0\cdot8&\sin(\zeta-\delta+\alpha) \\ +&0\cdot6&\sin(\zeta+\delta-\alpha), \end{array}\]
wenn die Glieder \(<0''5\) vernachlässigt werden.

\NFolio{MB4}{242}Die Aequatoreal-Horizontalparallaxe des Mondes endlich wird (\emph{Berichte} S. 165):
\[\begin{array}{rrl} \pi=+&3422''3& \\ +&186\cdot5&\cos\alpha \\ +&10\cdot2&\cos2\alpha \\ +&0\cdot6&\cos3\alpha \\ -&1\cdot0&\cos(\alpha+\alpha') \\ -&0\cdot4&\cos\alpha' \\ +&1\cdot2&\cos(\alpha-\alpha') \\ -&0\cdot2&\cos(2\delta-\alpha+\alpha') \\ -&0\cdot3&\cos(2\delta+\alpha') \\ -&0\cdot1&\cos(2\delta-3\alpha) \\ -&0\cdot3&\cos(2\delta-2\alpha) \\ +&34\cdot3&\cos(2\delta-\alpha) \\ +&28\cdot4&\cos2\delta \\ +&3\cdot1&\cos(2\delta+\alpha) \\ +&0\cdot3&\cos(2\delta+2\alpha) \\ +&1\cdot5&\cos(2\delta-\alpha-\alpha') \\ +&1\cdot9&\cos(2\delta-\alpha') \\ +&0\cdot2&\cos(2\delta+\alpha-\alpha') \\ +&0\cdot4&\cos(4\delta-2\alpha) \\ +&0\cdot6&\cos(4\delta-\alpha) \\ +&0\cdot3&\cos4\delta \\ +&0\cdot1&\cos(\delta+\alpha') \\ -&1\cdot0&\cos\delta \\ -&0\cdot1&\cos(\delta+\alpha) \\ -&0\cdot7&\cos(2\zeta-\alpha) \\ -&0\cdot1&\cos(2\zeta-2\delta); \end{array}\]
während die Sonnenparallaxe durch
\[\pi'=8''9+0''2\cos\alpha'\]
gegeben ist.

Die beiden Glieder \(+8''\sin\vartheta\) in der Länge und \(-8''8\sin(l-10^{\circ}\,9')\) in der Breite, welche von der Abplattung der Erde abhängen, finden sich in den §§. 11 und 21 der »\emph{Darlegung}« ausführlich behandelt (wozu Art. 14 und 15 zu vergleichen sind): sie entsprechen nach \Sp{Hansen} einer Abplattung von \(\frac{1}{296}\). Vergl. \Sp{Helmert}, \emph{Geodäsie} Bd. II, Cap. 6, §§. 6 und 7. Eine neuere Arbeit von G. W. \Sp{Hill} über die in Rede stehenden Ungleichheiten führt den Titel: \emph{Determination of the inequalities of the Moon's motion which are produced by the figure of the earth: a supplement to Delaunay's lunar theory}, Washington 1884 (\emph{Astronom. Papers} III, 2). A. d. H.

\ShortRule
\NFolio{MB4}{243}\Head{\HeadMark{1-h988}{Vierter Abschnitt. Von den gegenseitigen Störungen der Planeten}Vierter Abschnitt.\NL Von den gegenseitigen Störungen der Planeten.}
\NFolio{MB4}{245}\Head{\HeadMark{1-h989}{Erstes Kapitel. Von den Störungen, welche von den Excentricitäten und der Neigung unabhängig sind}Erstes Kapitel.\NL Von den Störungen, welche von den Excentricitäten und der Neigung unabhängig sind.}
\SecKey{1-s150}§. 150. Fast keine Aufgabe hat den Astronomen grössere Schwierigkeiten entgegengestellt, als die Entwickelung der Störungen, welche der Mond durch die Sonne erleidet. Der Grund hiervon ist hauptsächlich die Grösse der störenden Kraft, die bis zum 89-sten Theile der Hauptkraft, welche den Mond nach der Erde zieht, anwachsen kann (\Go{or-1-s103}{§. 103}). Ungleich geringer sind die störenden Kräfte, welche die Planeten auf einander ausüben, im Vergleich zu den Kräften, welche sie um die Sonne zu kreisen nöthigen. Obgleich daher das im Vorigen angewendete Verfahren, um die Mondsstörungen zu berechnen, für die wirkliche Ausführung, wo eine die Beobachtungen befriedigende Genauigkeit erzielt werden soll, keineswegs das geeignetste ist und nur deshalb befolgt wurde, weil es am leichtesten verständlich war, so wird doch dasselbe Verfahren bei den Störungen der Planeten, wenigstens der älteren, deren Excentricitäten und Neigungen durchschnittlich nur gering sind, fast vollkommen Genüge leisten und uns alle wahrnehmbaren kleinen Abweichungen von der elliptischen Bewegung leicht finden lassen, --- mit Ausnahme einiger weniger, zu deren Erforschung eine tiefer gehende Rechnung nöthig ist.

\SecKey{1-s151}§. 151. Auch bei der Theorie der Planeten werden uns die drei für das Problem der drei Körper in \Go{or-1-s95}{§. 95} gefundenen Grundformeln
\[\begin{gathered} T=-\frac{K(M+m)}{r^{2}}+Km'.P, \\ V=Km'.Q,\quad W=Km'.R \end{gathered}\]
als Ausgangspunkt dienen. In ihnen bedeuten jetzt \(M\), \(m\) und \(m'\) die Massen der Sonne, des gestörten Planeten und des störenden; \NFolio{MB4}{246}\(P\), \(Q\) und \(R\) sind Grössen, die auf eine aus \Go{or-1-s95}{§. 95} zu ersehende Weise von den Radien Vectoren \(r\), \(r'\) der Planeten \(m\), \(m'\), ihren heliocentrischen Längen \(l\), \(l'\), beide in der Bahn von \(m\) gerechnet, und der heliocentrischen Breite \(b'\) von \(m'\) in Bezug auf dieselbe Bahn abhängen; \(T\), \(V\) und \(W\) endlich sind die drei auf \(m\) nach den ebendaselbst angegebenen Richtungen wirkenden Kräfte. Die in ihren Ausdrücken mit \(m'\) multiplicirten Glieder sind die störenden Kräfte, und das Glied von \(T\), welches \(M+m\) zum Factor hat, ist die den Planeten \(m\) nach der Sonne treibende Kraft. Der Grund, aus welchem die ersteren gegen diese letztere jetzt sehr gering sind, ist die ausserordentliche Kleinheit von \(m'\) gegen \(M\), während bei der Störung des Mondes durch die Sonne die, im Verhältnisse zur Entfernung des Mondes von der Erde, sehr grosse gegenseitige Entfernung beider Körper die Ursache war, weshalb die störende Kraft gegen die Hauptkraft, welche die Bewegung des Mondes regulirte, so gering ausfiel.

\SecKey{1-s152}§. 152. Bezeichne \(n\) die mittlere Bewegung von \(m\), und zwar zur Zeit der Epoche, dafern sich diese Bewegung nicht völlig constant finden sollte. Die zu \(n\) nach der elliptischen Theorie gehörige mittlere Entfernung des Planeten \(m\) von der Sonne sei \(a\), also
\[K(M+m)=n^{2}a^{3}.\]

Die Substitution des hieraus folgenden Werthes von \(K\) in die Gleichungen für \(T\), \(V\), \(W\) giebt:
\[\begin{aligned} T&=-\frac{n^{2}a^{3}}{r^{2}}+\frac{m'}{M+m}\cdot n^{2}a^{3}P, \\ V&=\frac{m'}{M+m}\cdot n^{2}a^{3}Q, \\ W&=\frac{m'}{M+m}\cdot n^{2}a^{3}R. \end{aligned}\]

Nun sind \(\frac{m}{M}\) und \(\frac{m'}{M}\) sehr kleine Brüche, von denen, besondere Fälle ausgenommen, ihr Product, so wie die zweite und die höheren Potenzen immer vernachlässigt werden können. Setzt man daher noch die Masse der Sonne \(M=1\), so kann man für \(\frac{m'}{M+m}\) schlechthin \(m'\) schreiben, und die Formeln werden, wenn man sie noch, wie in \Go{or-1-s99}{§. 99}, mit \(n^{2}a\) dividirt und
\[\frac{T}{n^{2}a}=T_1,\quad\frac{V}{n^{2}a}=V_1,\quad\frac{W}{n^{2}a}=W_1\] \NFolio{MB4}{247}setzt, d. h. diejenige Kraft (\(=n^{2}a\)) zur Einheit nimmt, welche einen in der Entfernung \(a\) von der Sonne befindlichen Körper um letztere einen Kreis mit der Winkelgeschwindigkeit \(n\) zu beschreiben nöthigt:
\[T_1=-\frac{a^{2}}{r^{2}}+m'a^{2}P,\quad V_1=m'a^{2}Q,\quad W_1=m'a^{2}R.\]

\SecKey{1-s153}§. 153. Zunächst sind nun in diesen Formeln für \(P\), \(Q\), \(R\) ihre durch die Coordinaten \(r\), \(l\), \(r'\), \(l'\), \(b'\) ausgedrückten Werthe zu setzen. Es besteht aber jede dieser Coordinaten aus zwei Theilen, von denen der eine rein elliptisch ist, der andere die Störungen enthält und daher \(m'\) zum Factor hat. Da nun von \(m'\) bloss die erste Potenz beibehalten werden soll, so reicht es hin, in \(P\), \(Q\), \(R\) bloss die elliptischen Theile der Coordinaten zu substituiren.

Wir wollen aber für's Erste auch noch die Excentricitäten der beiden Bahnen unberücksichtigt lassen, also annehmen, dass \(m'\) sich in einem Kreise um die Sonne bewege, und dass die Bahn von \(m\), wenn keine Störung stattfände, gleichfalls kreisförmig wäre. Wir wollen ferner wegen der Kleinheit der gegenseitigen Neigung beider Bahnen die zweite und die höheren Potenzen der Neigung unbeachtet lassen. Alsdann ist, wenn die mittlere Entfernung des Planeten \(m'\) von der Sonne gleich \(a'\), und die mittleren Längen von \(m\) und \(m'\) gleich \(\lambda\) und \(\lambda'\) gesetzt werden:
\[r=a,\quad l=\lambda,\quad r'=a',\quad l'=\lambda',\]
und es kommt, wenn man noch der Kürze halber \(u\) statt \(\lambda-\lambda'\) schreibt:
\[\begin{aligned} P&=\left(\frac{1}{\varrho^{3}}-\frac{1}{a'^{3}}\right)a'\cos u-\frac{a}{\varrho^{3}}=\frac{a'\cos u-a}{\varrho^{3}}-\frac{\cos u}{a'^{2}}, \\ Q&=-\left(\frac{1}{\varrho^{3}}-\frac{1}{a'^{3}}\right)a'\sin u, \\ R&=\left(\frac{1}{\varrho^{3}}-\frac{1}{a'^{3}}\right)a'\sin b', \end{aligned}\]
wo
\[\frac{1}{\varrho^{3}}=(a^{2}-2aa'\cos u+a'^{2})^{-\frac{3}{2}}\]
ist (\Go{or-1-s96}{§. 96}).

Letzterer Ausdruck ist nun, um ihn für die folgenden Rechnungen brauchbar zu machen, in eine Reihe zu entwickeln, deren Glieder die Vielfachen von \(u\) zu Argumenten haben.

Bei der Mondstheorie, wo \(\frac{a}{a'}\) ein sehr kleiner Bruch \(=\frac{1}{399}\) war, convergirte diese Reihe so schnell, dass für unseren Zweck die zwei ersten Glieder derselben vollkommen hinreichten. Anders verhält es \NFolio{MB4}{248}sich gegenwärtig, wo je nach den beiden Planeten, die zugleich in Betracht kommen, und nach den damit bald grösseren, bald geringeren Abweichungen des Verhältnisses \(a:a'\) von der Einheit, die Reihe bald ebenfalls ziemlich schnell, bald aber so langsam convergirt, dass man, um ein sattsam genaues Resultat zu erhalten, eine ziemlich grosse Anzahl von Gliedern entwickeln muss. Diese Entwickelung ist nun allerdings einer der mühsamsten, zugleich aber auch, wegen der merkwürdigen dabei vorkommenden Relationen, einer der interessantesten Theile der Störungsrechnungen. --- Folgendes wird uns die nöthigen Begriffe davon verschaffen.

\SecKey{1-s154}§. 154. Werde
\[a^{2}-2aa'\cos u+a'^{2}=U\]
gesetzt und zuerst ganz allgemein die Entwickelung der Function \(U^{-s}\) verlangt.

Man setze \(a=a'b\) und damit
\[U=a'^{2}(1-2b\cos u+b^{2}),\]
und denke sich nun das Trinomium \(1-2b\cos u+b^{2}\) nach \(b\) in die zwei Factoren \(1-bx\) und \(1-by\) aufgelöst, so dass
\[1-2b\cos u+b^{2}=1-b(x+y)+b^{2}xy.\]

Dies giebt
\[x+y=2\cos u\text{ und }xy=1,\text{ also }y=\frac{1}{x},\tag{\emph{a}}\]
und es wird
\[U^{-s}=a'^{-2s}(1-bx)^{-s}(1-by)^{-s}.\]

Es ist aber
\[(1-bx)^{-s}=1+\alpha bx+\beta b^{2}x^{2}+\gamma b^{3}x^{3}+\ldots,\]
wo
\[\alpha=s,\quad\beta=\frac{s.s+1}{1.2},\quad\gamma=\frac{s.s+1.s+2}{1.2.3},\quad\text{etc.}\]
und eben so
\[(1-by)^{-s}=1+\frac{\alpha b}{x}+\frac{\beta b^{2}}{x^{2}}+\frac{\gamma b^{3}}{x^{3}}+\ldots;\]
folglich
\[\begin{aligned} a'^{2s}U^{-s}=1&+\alpha^{2}b^{2}+\beta^{2}b^{4}+\gamma^{2}b^{6}+\ldots \\ &+(\alpha b+\alpha\beta b^{3}+\beta\gamma b^{5}+\ldots)\left(x+\frac{1}{x}\right) \\ &+(\beta b^{2}+\alpha\gamma b^{4}+\ldots)\left(x^{2}+\frac{1}{x^{2}}\right) \\ &+(\gamma b^{3}+\ldots)\left(x^{3}+\frac{1}{x^{3}}\right)+\ldots. \end{aligned}\tag{\emph{b}}\]

\NFolio{MB4}{249}Nun ist nach (\emph{a})
\[x+\frac{1}{x}=2\cos u\]
und mithin
\[\begin{aligned} x^{2}+\frac{1}{x^{2}}&=\left(x+\frac{1}{x}\right)^{2}-2=4\cos u^{2}-2=2\cos2u, \\ x^{3}+\frac{1}{x^{3}}&=\left(x^{2}+\frac{1}{x^{2}}\right)\left(x+\frac{1}{x}\right)-x-\frac{1}{x} \\ &=4\cos2u\cos u-2\cos u=2\cos3u, \\ x^{4}+\frac{1}{x^{4}}&=\left(x^{3}+\frac{1}{x^{3}}\right)\left(x+\frac{1}{x}\right)-x^{2}-\frac{1}{x^{2}} \\ &=4\cos3u\cos u-\cos\Sic{36}2u=2\cos4u, \end{aligned}\]
u. s. w. Denkt man sich daher in (\emph{b}) für \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) ihre durch \(s\) ausgedrückten Werthe substituirt und setzt dann
\[\begin{aligned} &2a'^{-2s}\left[1+s^{2}b^{2}+\left(\frac{s.s+1}{1.2}\right)^{2}b^{4}+\left(\frac{s.s+1.s+2}{1.2.3}\right)^{2}b^{6}+\ldots\right]=\mathfrak{A}_0, \\ &2a'^{-2s}\left[sb+\frac{s}{1}\cdot\frac{s.s+1}{1.2}b^{3}+\frac{s.s+1}{1.2}\cdot\frac{s.s+1.s+2}{1.2.3}b^{5}+\ldots\right]=\mathfrak{A}_1, \\ &2a'^{-2s}\left[\frac{s.s+1}{1.2}b^{2}+\frac{s}{1}\cdot\frac{s.s+1.s+2}{1.2.3}b^{4}+\ldots\right]=\mathfrak{A}_2, \\ &2a'^{-2s}\left[\frac{s.s+1.s+2}{1.2.3}b^{3}+\ldots\right]=\mathfrak{A}_3, \end{aligned}\]
u. s. w., so wird:
\[\frac{1}{U^{s}}=\frac{1}{2}\mathfrak{A}_0+\mathfrak{A}_1\cos u+\mathfrak{A}_2\cos2u+\mathfrak{A}_3\cos3u+\ldots,\]
oder, wenn man noch annimmt, dass
\[\mathfrak{A}_{-1}=\mathfrak{A}_1,\quad\mathfrak{A}_{-2}=\mathfrak{A}_2,\quad\text{etc.:}\]
\[\begin{aligned} \frac{1}{U^{s}}=\ldots&+\frac{1}{2}\mathfrak{A}_{-2}\cos(-2u)+\frac{1}{2}\mathfrak{A}_{-1}\cos(-u) \\ &+\frac{1}{2}\mathfrak{A}_0+\frac{1}{2}\mathfrak{A}_1\cos u+\frac{1}{2}\mathfrak{A}_2\cos2u+\ldots, \end{aligned}\]
also mit Anwendung des Summenzeichens \(\sum\):
\[U^{-s}=\frac{1}{2}\sum\mathfrak{A}_i\cos iu,\]
worin für \(i\) nach und nach alle positiven und negativen ganzen Zahlen, Null nicht ausgeschlossen, zu setzen sind.

\SecKey{1-s155}§. 155. Um in dem Folgenden mit Leichtigkeit operiren zu können, wird es gut sein, einige goniometrische Formeln und dahin \NFolio{MB4}{250}gehörige Sätze, welche Summen von der eben erhaltenen Form betreffen, hier einzuschalten.

I. Sind \(A_i\), \(B_i\), \(\ldots\) beliebige Functionen von \(i\), und bezeichnen \(l\), \(m\), \(\ldots\) beliebige constante Zahlen, \(k\) eine constante ganze Zahl, so ist, wenn für \(i\) nach und nach alle Zahlen der Reihe \(\ldots\) \(-2\), \(-1\), 0, 1, 2, 3, \(\ldots\) gesetzt werden:
\[\sum A_{i+l}B_{i+m}\ldots=\sum A_{i+k+l}B_{i+k+m}\ldots.\]
Denn jeder der beiden Ausdrücke stellt eine nach beiden Seiten unendlich fortgesetzte Reihe vor, von welcher \(A_lB_m\ldots\) ein Glied ist, und wo jedes folgende Glied aus dem vorhergehenden dadurch erhalten wird, dass man die Indices von \(A\), \(B\), \(\ldots\) um 1 vergrössert.

II. Ist \(F_i\) eine ungerade Function von \(i\), wie z. B. \(ai+bi^{3}\), so ist
\[F_{-i}=-F_i,\text{ und daher }\sum F_i=0,\]
mithin auch z. B.
\[\sum F_i\cos iu=0,\]
weil \(\cos iu\) eine gerade Function von \(i\) ist.

Von jetzt an sollen unter \(A_i\), \(B_i\), \(C_i\), \(\ldots\) ohne weiteren Zusatz nur gerade Functionen von \(i\) verstanden werden, so dass
\[A_{-i}=A_i,\quad B_{-i}=B_i,\quad\text{etc.}\]
Alsdann sind z. B. \(iA_i\) und \(A_i\sin iu\) ungerade Functionen von \(i\), und daher
\[\sum iA_i=0\text{ und }\sum A_i\sin iu=0.\]

III. Man hat
\[\cos(iu+v)=\cos iu\cos v-\sin iu\sin v,\]
mithin auch
\[\sum A_i\cos(iu+v)=\cos v\sum A_i\cos iu-\sin v\sum A_i\sin iu\]
und
\[\sum iA_i\cos(iu+v)=\cos v\sum iA_i\cos iu-\sin v\sum iA_i\sin iu.\]
Es ist aber nach II.
\[\sum A_i\sin iu=0\text{ und }\sum iA_i\cos iu=0,\]
folglich
\[\cos v\sum A_i\cos iu=\sum A_i\cos(iu+v),\tag{\emph{a}}\]
\[\sin v\sum iA_i\sin iu=-\sum iA_i\cos(iu+v).\tag{\emph{b}}\]

\NFolio{MB4}{251}Auf gleiche Weise findet sich durch Entwickelung von \(\sin(iu+v)\):
\[\sin v\sum A_i\cos iu=\sum A_i\sin(iu+v).\tag{\emph{c}}\]
\[\cos v\sum iA_i\sin iu=\sum iA_i\sin(iu+v).\tag{\emph{d}}\]

IV. Ist \(u\) eine veränderliche, und \(A_i\) für einen bestimmten Werth von \(i\) eine constante Grösse, und findet sich
\[\sum A_i\cos iu=0,\]
so hat man daraus zu schliessen:
\[A_0=0,\quad A_1=0,\quad A_2=0,\quad A_3=0,\quad\text{etc.}\]
Aus
\[\sum iA_i\sin iu=0\]
aber folgt
\[A_1=0,\quad A_2=0,\quad\text{etc.,}\quad\text{nicht auch }A_0=0.\]

Unter denselben Voraussetzungen, und wenn \(k\) eine constante Zahl bedeutet, hat man aus
\[\sum A_{k+i}\cos iu=0\]
zu folgern:
\[A_k=0,\quad A_{k+1}+A_{k-1}=0,\quad A_{k+2}+A_{k-2}=0,\ldots\]
und überhaupt \(A_{k+i}+A_{k-i}=0\), oder was dasselbe ist:
\[A_{i+k}+A_{i-k}=0.\]
Denn die durch \(\sum A_{k+i}\cos iu\) ausgedrückte Reihe ist:
\[A_k+(A_{k+1}+A_{k-1})\cos u+(A_{k+2}+A_{k-2})\cos2u+\ldots.\]

Dasselbe folgt auch aus
\[\sum iA_{k+i}\sin iu=0,\]
ausgenommen, dass nicht nothwendig auch \(A_k=0\) ist.

Aus \(\sum A_{k+i}\sin iu=0\) sowohl, als aus \(\sum iA_{k+i}\cos iu=0\), folgt
\[A_{k+i}-A_{k-i}=0,\]
für jeden Werth von \(i\).

Aus
\[\sum A_i\cos iu=\sum B_{i+l}\cos iu\quad\text{folgt:}\]
\[2A_i=B_{i+l}+B_{i-l};\]
aus
\[\sum iA_i\sin iu=\sum B_{i+l}\sin iu\quad\text{folgt:}\]
\[2iA_i=B_{i+l}-B_{i-l};\]
u. s. w.

\SecKey{1-s156}\NFolio{MB4}{252}§. 156. Wir wollen jetzt zu der in \Go{or-1-s154}{§. 154} entwickelten Formel
\[\EqKey{or-eq-1015-1}U^{-s}=\frac{1}{2}\sum\mathfrak{A}_{i}\cos iu, \tag{1}\]
wo
\[\EqKey{or-eq-1015-2}U=a^{2}-2aa'\cos u+a'^{2} \tag{2}\]
ist, zurückkehren und das Gesetz zu bestimmen suchen, nach welchem die Coefficienten \(\mathfrak{A}\) derselben von einander abhängen. Zu dem Ende werde, wenn \(s\) in \(s+1\) übergeht, \(\mathfrak{B}_{i}\) statt \(\mathfrak{A}_{i}\) gesetzt, so dass
\[U^{-s-1}=\frac{1}{2}\sum\mathfrak{B}_{i}\cos iu. \tag{3}\]

Es folgt hieraus
\[\begin{gathered}\frac{1}{2}\sum\mathfrak{A}_{i}\cos iu=\frac{1}{2}U\sum\mathfrak{B}_{i}\cos iu \\ =\frac{1}{2}(a^{2}+a'^{2}-2aa'\cos u)\sum\mathfrak{B}_{i}\cos iu.\end{gathered}\]

Nun ist nach \Go{or-1-s155}{§. 155}, III. (\emph{a})
\[\begin{aligned}\cos u\sum\mathfrak{B}_{i}\cos iu&=\sum\mathfrak{B}_{i}\cos(i+1)u \\ &=\sum\mathfrak{B}_{i-1}\cos iu\end{aligned}\]
nach I., und daher
\[\frac{1}{2}\sum\mathfrak{A}_{i}\cos iu=\frac{1}{2}\sum[(a^{2}+a'^{2})\mathfrak{B}_{i}-2aa'\mathfrak{B}_{i-1}]\cos iu;\]
folglich nach IV.
\[\EqKey{or-eq-1017-4}\mathfrak{A}_{i}=(a^{2}+a'^{2})\mathfrak{B}_{i}-aa'(\mathfrak{B}_{i-1}+\mathfrak{B}_{i+1}). \tag{4}\]

Man hat ferner durch Differentiation
\[\EqKey{or-eq-1018-5}d.U^{-s}=-sdU.U^{-s-1}, \tag{5}\]
und wenn man \Go{or-eq-1015-1}{(1)} und \Go{or-eq-1015-2}{(2)} nach \(u\) differentiirt:
\[\frac{d.U^{-s}}{du}=-\frac{1}{2}\sum i\mathfrak{A}_{i}\sin iu,\quad \frac{dU}{du}=2aa'\sin u;\]
folglich
\[\frac{1}{2}\sum i\mathfrak{A}_{i}\sin iu=saa'\sin u\sum\mathfrak{B}_{i}\cos iu,\]
oder wegen III. (\emph{c}) und I.
\[\frac{1}{2}\sum i\mathfrak{A}_{i}\sin iu=saa'\sum\mathfrak{B}_{i}\sin(i+1)u=saa'\sum\mathfrak{B}_{i-1}\sin iu;\]
folglich nach IV.:
\[\EqKey{or-eq-1018-6}i\mathfrak{A}_{i}=saa'(\mathfrak{B}_{i-1}-\mathfrak{B}_{i+1}). \tag{6}\]

Durch Elimination von \(\mathfrak{A}_{i}\) aus \Go{or-eq-1017-4}{(4)} und \Go{or-eq-1018-6}{(6)} erhält man nun eine Gleichung zwischen den Coefficienten \(\mathfrak{B}\) allein:
\[\EqKey{or-eq-1019-7}(i+s)aa'\mathfrak{B}_{i-1}+(i-s)aa'\mathfrak{B}_{i+1}=i(a^{2}+a'^{2})\mathfrak{B}_{i}, \tag{7}\] \NFolio{MB4}{253}und weil \(\mathfrak{A}_{i}\) auf dieselbe Weise von \(a\), \(a'\), \(i\) und \(s\) abhängt, wie \(\mathfrak{B}_{i}\) von \(a\), \(a'\), \(i\) und \(s+1\):
\[\EqKey{or-eq-1019-8}(i+s-1)aa'\mathfrak{A}_{i-1}+(i-s+1)aa'\mathfrak{A}_{i+1}=i(a^{2}+a'^{2})\mathfrak{A}_{i}, \tag{8}\]
welches die gesuchte Relation zwischen den Coefficienten \(\mathfrak{A}\) ist.

\Sp{Zusätze}. \emph{a}) Eben so, wie in \Go{or-eq-1017-4}{(4)} und \Go{or-eq-1018-6}{(6)} die Coefficienten \(\mathfrak{A}\) durch die Coefficienten \(\mathfrak{B}\), so können auch umgekehrt letztere durch erstere ausgedrückt werden. Denn aus \Go{or-eq-1018-6}{(6)} und \Go{or-eq-1017-4}{(4)} in Verbindung folgt:
\[\EqKey{or-eq-1020-9}(i+s)\mathfrak{A}_{i}=s(a^{2}+a'^{2})\mathfrak{B}_{i}-2saa'\mathfrak{B}_{i+1}, \tag{9}\]
\[\EqKey{or-eq-1020-10}(i-s)\mathfrak{A}_{i}=-s(a^{2}+a'^{2})\mathfrak{B}_{i}+2saa'\mathfrak{B}_{i-1}, \tag{10}\]
oder, wenn man in \Go{or-eq-1020-10}{(10)} \(i+1\) statt \(i\) setzt:
\[\EqKey{or-eq-1020-11}(i-s+1)\mathfrak{A}_{i+1}=-s(a^{2}+a'^{2})\mathfrak{B}_{i+1}+2saa'\mathfrak{B}_{i}, \tag{11}\]
und nach Elimination von \(\mathfrak{B}_{i+1}\) aus \Go{or-eq-1020-9}{(9)} und \Go{or-eq-1020-11}{(11)}:
\[\EqKey{or-eq-1020-12}(i+s)(a^{2}+a'^{2})\mathfrak{A}_{i}-(i-s+1)2aa'\mathfrak{A}_{i+1}=s(a'^{2}-a^{2})^{2}\mathfrak{B}_{i}, \tag{12}\]
oder, wenn man \(i\) in \(-i\) verwandelt, nach \Go{or-1-s155}{§. 155}, II.:
\[\EqKey{or-eq-1020-13}-(i-s)(a^{2}+a'^{2})\mathfrak{A}_{i}+(i+s-1)2aa'\mathfrak{A}_{i-1}=s(a'^{2}-a^{2})^{2}\mathfrak{B}_{i}. \tag{13}\]

\emph{b}) Differentiirt man \Go{or-eq-1015-1}{(1)} und \Go{or-eq-1015-2}{(2)} noch partiell nach \(a\), so kommt:
\[\begin{gathered}\frac{\partial.U^{-s}}{\partial a}=\frac{1}{2}\sum\frac{\partial\mathfrak{A}_{i}}{\partial a}\cos iu, \\ \frac{\partial U}{\partial a}=2(a-a'\cos u),\end{gathered}\]
und die Gleichung \Go{or-eq-1018-5}{(5)} wird:
\[\begin{aligned}\frac{1}{2}\sum\frac{\partial\mathfrak{A}_{i}}{\partial a}\cos iu&=-s(a-a'\cos u)\sum\mathfrak{B}_{i}\cos iu \\ &=-sa\sum\mathfrak{B}_{i}\cos iu+sa'\sum\mathfrak{B}_{i-1}\cos iu;\end{aligned}\]
folglich nach IV.:
\[\EqKey{or-eq-1021-14}\frac{\partial\mathfrak{A}_{i}}{\partial a}=-2sa\mathfrak{B}_{i}+sa'(\mathfrak{B}_{i-1}+\mathfrak{B}_{i+1}). \tag{14}\]

Es folgt hieraus, das eine Mal in Verbindung mit \Go{or-eq-1018-6}{(6)}:
\[\EqKey{or-eq-1022-15}\frac{i\mathfrak{A}_{i}}{a}+\frac{\partial\mathfrak{A}_{i}}{\partial a}=2sa'\mathfrak{B}_{i-1}-2sa\mathfrak{B}_{i}, \tag{15}\]
und das andere Mal in Verbindung mit \Go{or-eq-1017-4}{(4)}:
\[s\mathfrak{A}_{i}+\frac{a\partial\mathfrak{A}_{i}}{\partial a}=s(a'^{2}-a^{2})\mathfrak{B}_{i},\]
also wenn man in letzterer Formel für \(\mathfrak{B}_{i}\) seinen Werth aus \Go{or-eq-1020-13}{(13)} setzt:
\[\EqKey{or-eq-1022-16}a(a'^{2}-a^{2})\frac{\partial\mathfrak{A}_{i}}{\partial a}=2(i+s-1)aa'\mathfrak{A}_{i-1}-[(i-2s)a^{2}+ia'^{2}]\mathfrak{A}_{i}. \tag{16}\]

\NFolio{MB4}{254}\emph{c}) Auf gleiche Art, wie \Go{or-eq-1021-14}{(14)}, findet sich, wenn man \Go{or-eq-1015-1}{(1)} und \Go{or-eq-1015-2}{(2)} nach \(a'\) differentiirt:
\[\EqKey{or-eq-1023-17}\frac{\partial\mathfrak{A}_{i}}{\partial a'}=-2sa'\mathfrak{B}_{i}+sa(\mathfrak{B}_{i-1}+\mathfrak{B}_{i+1}). \tag{17}\]

Aus \Go{or-eq-1021-14}{(14)} und \Go{or-eq-1023-17}{(17)} aber folgt mit Berücksichtigung von \Go{or-eq-1017-4}{(4)}:
\[\EqKey{or-eq-1024-18}a\frac{\partial\mathfrak{A}_{i}}{\partial a}+a'\frac{\partial\mathfrak{A}_{i}}{\partial a'}=-2s\mathfrak{A}_{i}, \tag{18}\]
eine Gleichung, die auch schon aus einer bekannten Eigenschaft der homogenen Functionen fliesst, indem, zufolge der Gleichungen \Go{or-eq-1015-1}{(1)} und \Go{or-eq-1015-2}{(2)}, \(\mathfrak{A}_{i}\) eine homogene Function der Grössen \(a\) und \(a'\) von der Dimension \(-2s\) ist.

\SecKey{1-s157}§. 157. Man setze jetzt \(s=\frac{1}{2}\) und schreibe für diesen speciellen Werth von \(s\), \(\mathrm{A}\) und \(\mathrm{B}\) statt der vorigen \(\mathfrak{A}\) und \(\mathfrak{B}\). Die Gleichungen \Go{or-eq-1019-7}{(7)}, \Go{or-eq-1019-8}{(8)}, \Go{or-eq-1020-12}{(12)} und \Go{or-eq-1020-13}{(13)} des vorigen Paragraphen gehen damit über in:
\[(2i+1)aa'\mathrm{B}_{i-1}+(2i-1)aa'\mathrm{B}_{i+1}=2i(a^{2}+a'^{2})\mathrm{B}_{i}, \tag*{[1]}\]
\[(2i-1)aa'\mathrm{A}_{i-1}+(2i+1)aa'\mathrm{A}_{i+1}=2i(a^{2}+a'^{2})\mathrm{A}_{i}, \tag*{[2]}\]
\[(2i+1)[(a^{2}+a'^{2})\mathrm{A}_{i}-2aa'\mathrm{A}_{i+1}]=(a'^{2}-a^{2})^{2}\mathrm{B}_{i}, \tag*{[3]}\]
\[(2i-1)[2aa'\mathrm{A}_{i-1}-(a^{2}+a'^{2})\mathrm{A}_{i}]=(a'^{2}-a^{2})^{2}\mathrm{B}_{i}. \tag*{[4]}\]

Ferner folgt aus \Go{or-1-s154}{§. 154} für \(s=\frac{1}{2}\):
\[\begin{aligned}\mathrm{A}_{0}&=\frac{2}{a'}\left[1+\left(\frac{1}{2}\right)^{2}b^{2}+\left(\frac{1.3}{2.4}\right)^{2}b^{4}+\left(\frac{1.3.5}{2.4.6}\right)^{2}b^{6}+\ldots\right], \\ \mathrm{A}_{1}&=\frac{2b}{a'}\left[\frac{1}{2}+\left(\frac{1}{2}\right)^{2}\frac{3}{4}b^{2}+\left(\frac{1.3}{2.4}\right)^{2}\frac{5}{6}b^{4}+\left(\frac{1.3.5}{2.4.6}\right)^{2}\frac{7}{9}\Sic{37}b^{6}+\ldots\right].\end{aligned}\]

Beide Reihen sind convergent, also summirbar, wenn \(b=\frac{a}{a'}\) ein ächter Bruch ist. Man lasse daher bei Summirung dieser Reihen \(a\) die mittlere Entfernung des der Sonne näheren, \(a'\) die des entfernteren der beiden Planeten \(m\) und \(m'\) bedeuten.

Hat man somit die Werthe von \(\mathrm{A}_{0}\) und \(\mathrm{A}_{1}\) berechnet, so finden sich die von \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) ohne Schwierigkeit durch [2]. Denn setzt man darin \(i=1\), \(2\), \(\ldots\), so kommt
\[\begin{gathered}\mathrm{A}_{2}=\frac{2(a^{2}+a'^{2})\mathrm{A}_{1}-aa'\mathrm{A}_{0}}{3aa'}, \\ \mathrm{A}_{3}=\frac{4(a^{2}+a'^{2})\mathrm{A}_{2}-3aa'\mathrm{A}_{1}}{5aa'},\end{gathered}\]
u. s. w.

Hiermit kann man weiter durch Anwendung der Formel [3] oder [4] die Coefficienten \(\mathrm{B}\) berechnen, und man hat nach diesem Allen:
\NFolio{MB4}{255}\[\begin{aligned}\frac{1}{\varrho}&=U^{-\frac{1}{2}}=\frac{1}{2}\sum\mathrm{A}_{i}\cos iu=\frac{1}{2}\mathrm{A}_{0}+\mathrm{A}_{1}\cos u+\mathrm{A}_{2}\cos 2u+\ldots, \\ \frac{1}{\varrho^{3}}&=U^{-\frac{3}{2}}=\frac{1}{2}\sum\mathrm{B}_{i}\cos iu=\frac{1}{2}\mathrm{B}_{0}+\mathrm{B}_{1}\cos u+\mathrm{B}_{2}\cos 2u+\ldots.\end{aligned}\]

Dass auch die Reihe \(\mathrm{A}_{0}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) convergirt, erhellet leicht aus der in \Go{or-1-s154}{§. 154} für \(U^{-s}\) gegebenen Entwickelung. Langsamer, als diese, convergirt die Reihe \(\mathrm{B}_{0}\), \(\mathrm{B}_{1}\), \(\mathrm{B}_{2}\), \(\ldots\), und jede der beiden Reihen desto langsamer, je weniger der Bruch \(b\) von der Einheit übertroffen wird.

Man findet diese Reihen bereits berechnet in \Sp{Laplace} \emph{Mécan. cél.}, Tome III, pag. 66--85\Fn{Vergl. \Sp{Leverrier}, \emph{Recherches astronomiques}, Chap. VIII, im 2. Bande der \emph{Annales de l'Observatoire de Paris}, p. 67--86 (1856), sowie die \emph{New Tables} ... by \Sp{John D. Runkle} in den \emph{Smithsonian Contributions to knowledge}, 1855 (nebst Supplement für die kleinen Planeten). A. d. H.}. Hiernach sind z. B. für Venus und Erde, als für welche zwei Planeten der Bruch
\[b=0\cdot723\]
der Einheit am nächsten kommt, die mit der mittleren Entfernung der Erde von der Sonne multiplicirten Werthe von \(\mathrm{A}_{0}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\)
\[\begin{aligned}=\;&2\cdot386;\quad 0\cdot942;\quad 0\cdot528;\quad 0\cdot323;\quad 0\cdot207; \\ &0\cdot136;\quad 0\cdot090;\quad 0\cdot061;\quad 0\cdot042;\quad \text{etc.}\end{aligned}\]
Dagegen sind für Merkur und Saturn, wo
\[b=0\cdot041\]
ist, die in die Entfernung des Saturn multiplicirten Werthe von \(\mathrm{A}_{0}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\)
\[=2\cdot001;\quad 0\cdot041;\quad 0\cdot001.\]

\Sp{Zusatz}. In dem Folgenden haben wir noch die Werthe der Differentialquotienten \(\frac{\partial\mathrm{A}_{i}}{\partial a}\), \(\frac{\partial\mathrm{A}_{i}}{\partial a'}\) und \(\frac{\partial^{2}\mathrm{A}_{i}}{\partial a^{2}}\) zu wissen nöthig. Unter der Voraussetzung, dass die Werthe von \(\mathrm{A}_{i}\) und \(\mathrm{B}_{i}\) gefunden worden, ergeben sich die beiden ersteren, wenn man in \Go{or-eq-1021-14}{(14)}, \Go{or-eq-1022-15}{(15)} oder \Go{or-eq-1022-16}{(16)}, und in \Go{or-eq-1024-18}{(18)} des \Go{or-1-s156}{§. 156} \(s=\frac{1}{2}\) setzt, nämlich
\[\frac{\partial\mathrm{A}_{i}}{\partial a}=-a\mathrm{B}_{i}+\frac{1}{2}a'(\mathrm{B}_{i-1}+\mathrm{B}_{i+1}), \tag*{[5]}\]
\[\frac{i\mathrm{A}_{i}}{a}+\frac{\partial\mathrm{A}_{i}}{\partial a}=a'\mathrm{B}_{i-1}-a\mathrm{B}_{i}; \tag*{[6]}\]
\[a\frac{\partial\mathrm{A}_{i}}{\partial a}+a'\frac{\partial\mathrm{A}_{i}}{\partial a'}=-\mathrm{A}_{i}. \tag*{[7]}\]

\NFolio{MB4}{256}Ferner kommt, wenn man in \Go{or-eq-1022-16}{(16)} \(s=\frac{3}{2}\) und damit \(\mathfrak{A}=\mathrm{B}\) setzt:
\[a(a'^{2}-a^{2})\frac{\partial\mathrm{B}_{i}}{\partial a}=(2i+1)aa'\mathrm{B}_{i-1}-[(i-3)a^{2}+ia'^{2}]\mathrm{B}_{i}. \tag*{[8]}\]

Hiernach kann man \(\frac{\partial^{2}\mathrm{A}_{i}}{\partial a^{2}}\) dadurch finden, dass man [5] noch einmal nach \(a\) differentiirt, und für die dadurch entstehenden Differentialquotienten von \(\mathrm{B}\) nach \(a\) ihre Werthe aus [8] substituirt.

So wird für \(i=0\)
\[\frac{\partial\mathrm{A}_{0}}{\partial a}=-a\mathrm{B}_{0}+a'\mathrm{B}_{1},\]
folglich
\[\frac{\partial^{2}\mathrm{A}_{0}}{\partial a^{2}}=-\mathrm{B}_{0}-a\frac{\partial\mathrm{B}_{0}}{\partial a}+a'\frac{\partial\mathrm{B}_{1}}{\partial a}.\]
Nach [8] ist aber
\[\begin{gathered}a(a'^{2}-a^{2})\frac{\partial\mathrm{B}_{0}}{\partial a}=aa'\mathrm{B}_{1}+3a^{2}\mathrm{B}_{0}, \\ a(a'^{2}-a^{2})\frac{\partial\mathrm{B}_{1}}{\partial a}=3aa'\mathrm{B}_{0}+(2a^{2}-a'^{2})\mathrm{B}_{1}.\end{gathered}\]
Hiermit findet sich
\[a'\frac{\partial\mathrm{B}_{1}}{\partial a}-a\frac{\partial\mathrm{B}_{0}}{\partial a}=3\mathrm{B}_{0}-\frac{a'}{a}\mathrm{B}_{1} \tag*{[9]}\]
und folglich
\[\frac{\partial^{2}\mathrm{A}_{0}}{\partial a^{2}}=2\mathrm{B}_{0}-\frac{a'}{a}\mathrm{B}_{1}. \tag*{[10]}\]

Für \(i=1\) wird ferner
\[\frac{\partial\mathrm{A}_{1}}{\partial a}=-a\mathrm{B}_{1}+\frac{1}{2}a'(\mathrm{B}_{0}+\mathrm{B}_{2}),\]
oder weil nach [1]
\[aa'\mathrm{B}_{2}=2(a^{2}+a'^{2})\mathrm{B}_{1}-3aa'\mathrm{B}_{0} \tag*{[1*]}\]
ist:
\[\frac{\partial\mathrm{A}_{1}}{\partial a}=\frac{a'^{2}}{a}\mathrm{B}_{1}-a'\mathrm{B}_{0},\]
und daher
\[\begin{aligned}\frac{\partial^{2}\mathrm{A}_{1}}{\partial a^{2}}&=\frac{a'}{a}\left(a'\frac{\partial\mathrm{B}_{1}}{\partial a}-a\frac{\partial\mathrm{B}_{0}}{\partial a}\right)-\frac{a'^{2}}{a^{2}}\mathrm{B}_{1}, \\ &=3\frac{a'}{a}\mathrm{B}_{0}-2\frac{a'^{2}}{a^{2}}\mathrm{B}_{1}\end{aligned}\]
nach [9], welches sich mit [1*] auf
\[\frac{\partial^{2}\mathrm{A}_{1}}{\partial a^{2}}=2\mathrm{B}_{1}-\frac{a'}{a}\mathrm{B}_{2} \tag*{[11]}\]
reducirt.

\NFolio{MB4}{257}Die numerischen Werthe dieser und noch höherer Differentialquotienten sind a. a. O. der \emph{Mécan. cél.} gleichfalls angegeben.

\SecKey{1-s158}§. 158. Wir nehmen jetzt den in \Go{or-1-s153}{§. 153} verlassenen Faden unserer Untersuchung, die von den Excentricitäten unabhängigen Störungen betreffend, wieder auf und substituiren, um zunächst die Störungen des Radius Vector und der Länge zu erhalten, in den dortigen Ausdrücken für \(P\) und \(Q\) die in \Go{or-1-s157}{§. 157} für \(\varrho^{-3}\) gefundene Reihe. Dies giebt:
\[\begin{aligned}P&=\frac{1}{2}(a'\cos u-a)\sum\mathrm{B}_{i}\cos iu-\frac{1}{a'^{2}}\cos u \\ &=\frac{1}{2}\sum(a'\mathrm{B}_{i-1}-a\mathrm{B}_{i})\cos iu-\frac{1}{a'^{2}}\cos u, \\ Q&=-\frac{1}{2}a'\sin u\sum\mathrm{B}_{i}\cos iu+\frac{1}{a'^{2}}\sin u \\ &=-\frac{1}{2}\sum a'\mathrm{B}_{i-1}\sin iu+\frac{1}{a'^{2}}\sin u,\end{aligned}\]
(vergl. \Go{or-1-s156}{§. 156}), und mit Anwendung der Formel [6]:
\[\begin{aligned}P&=\frac{1}{2}\sum\left(\frac{i\mathrm{A}_{i}}{a}+\frac{\partial\mathrm{A}_{i}}{\partial a}\right)\cos iu-\frac{1}{a'^{2}}\cos u, \\ Q&=-\frac{1}{2}\sum\left(a\mathrm{B}_{i}+\frac{i\mathrm{A}_{i}}{a}+\frac{\partial\mathrm{A}_{i}}{\partial u}\Sic{38}\right)\sin iu+\frac{1}{a'^{2}}\sin u;\end{aligned}\]
oder, weil
\[\sum i\mathrm{A}_{i}\cos iu,\quad \sum\mathrm{B}_{i}\sin iu\text{ und }\sum\frac{\partial\mathrm{A}_{i}}{\partial a}\sin iu\]
Null sind (\Go{or-1-s155}{§. 155}, II):
\[\begin{aligned}P&=\frac{1}{2}\sum\frac{\partial\mathrm{A}_{i}}{\partial a}\cos iu-\frac{1}{a'^{2}}\cos u, \\ Q&=-\frac{1}{2}\sum\frac{i\mathrm{A}_{i}}{a}\sin iu+\frac{1}{a'^{2}}\sin u,\end{aligned}\]
d. i.
\[\begin{aligned}P&=\frac{1}{2}\frac{\partial\mathrm{A}_{0}}{\partial a}+\left(\frac{\partial\mathrm{A}_{1}}{\partial a}-\frac{1}{a'^{2}}\right)\cos u+\frac{\partial\mathrm{A}_{2}}{\partial a}\cos 2u+\ldots, \\ Q&=-\left(\frac{\mathrm{A}_{1}}{a}-\frac{1}{a'^{2}}\right)\sin u-\frac{2\mathrm{A}_{2}}{a}\sin 2u-\frac{3\mathrm{A}_{3}}{a}\sin 3u+\ldots\end{aligned}\]

Man setze daher, um diese Ausdrücke noch etwas mehr zu vereinfachen:
\[\mathrm{A}_{0}=A_{0},\quad \mathrm{A}_{1}-\frac{a}{a'^{2}}=A_{1},\quad \mathrm{A}_{2}=A_{2},\quad \mathrm{A}_{3}=A_{3},\text{ etc.},\]
also auch
\[\frac{\partial\mathrm{A}_{0}}{\partial a}=\frac{\partial A_{0}}{\partial a},\quad \frac{\partial\mathrm{A}_{1}}{\partial a}-\frac{1}{a'^{2}}=\frac{\partial A_{1}}{\partial a},\quad \frac{\partial\mathrm{A}_{2}}{\partial a}=\frac{\partial A_{2}}{\partial a},\quad \text{etc.}\] \NFolio{MB4}{258}Denn hiermit wird
\[P=\frac{1}{2}\sum\frac{\partial A_{i}}{\partial a}\cos iu,\quad Q=-\frac{1}{2}\sum\frac{iA_{i}}{a}\sin iu,\]
und man hat zuletzt (\Go{or-1-s152}{§. 152}):
\[\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{1}{2}m'a^{2}\sum\frac{\partial A_{i}}{\partial a}\cos iu, \\ V_{1}&=-\frac{1}{2}m'a\sum iA_{i}\sin iu,\end{aligned}\]
oder, wenn von jetzt an für \(i\) bloss alle \Sp{positiven} ganzen Zahlen \(1\), \(2\), \(3\), \(\ldots\) genommen werden:
\[\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{1}{2}m'a^{2}\frac{\partial A_{0}}{\partial a}+m'a^{2}\sum\frac{\partial A_{i}}{\partial a}\cos iu, \\ V_{1}&=-m'a\sum iA_{i}\sin iu.\end{aligned}\]

Aus diesen Ausdrücken für die Kräfte, welche auf den Planeten \(m\) in der Ebene seiner Bahn wirken, lassen sich aber seine Coordinaten \(r\) und \(l\) unmittelbar durch die bereits in \Go{or-1-s112}{§. 112} entwickelten allgemeinen Formeln ableiten, nach denen bei einer sehr nahe kreis- und gleichförmigen, durch die Kräfte
\[T_{1}=-\frac{a^{2}}{r^{2}}+\frac{1}{2}w+w\sum F_{i}\cos\lambda_{i}\]
und
\[V_{1}=w\sum G_{i}\sin\lambda_{i}\]
erzeugten Bewegung die Coordinaten
\[\frac{r}{a}=1-\frac{1}{6}w+w\sum f_{i}\cos\lambda_{i}\]
und
\[l=\lambda+w\sum g_{i}\sin\lambda_{i}\]
sind, wo
\[f_{i}=-\frac{k_{i}F_{i}-2G_{i}}{k_{i}(k_{i}^{2}-1)}\text{ und }g_{i}=\frac{2k_{i}F_{i}-(3+k_{i}^{2})G_{i}}{k_{i}^{2}(k_{i}^{2}-1)}\]
ist.

Denn vergleichen wir die letzteren Ausdrücke von \(T_{1}\) und \(V_{1}\) mit den vorhergehenden, so sind die in denselben vorkommenden Factoren
\[\begin{gathered}w=m'a^{2}\frac{\partial A_{0}}{\partial a},\quad wF_{i}=m'a^{2}\frac{\partial A_{i}}{\partial a}, \\ wG_{i}=-m'aiA_{i},\quad \lambda_{i}=iu.\end{gathered}\]

Heisst ferner \(n'\) die mittlere Bewegung von \(m'\) und wird
\[n-n'=kn\] \NFolio{MB4}{259}gesetzt, so ist von \(\lambda-\lambda'\) oder \(u\) die Geschwindigkeit \(=n-n'=kn\), also die von \(iu=ikn\), und folglich, weil in \Go{or-1-s112}{§. 112} von \(\lambda_{i}\) die Geschwindigkeit \(=k_{i}n\) gesetzt wurde, das dortige
\[k_{i}=ik.\]
Endlich werde statt der dortigen \(wf_{i}\) und \(wg_{i}\) hier
\[m'C_{i}\text{ und }m'F_{i}\]
geschrieben.

Nach Substitution dieser Werthe von \(w\), \(wF_{i}\), \(wG_{i}\), \(\lambda_{i}\), \(k_{i}\), \(wf_{i}\) und \(wg_{i}\) in den dortigen Ausdrücken für \(r\) und \(l\), erhält man als endliches Resultat für die von der Excentricität unabhängigen Störungen des Radius Vector und der Länge:
\[\begin{gathered}\frac{r}{a}=1-\frac{1}{6}m'a^{2}\frac{\partial A_{0}}{\partial a}+m'\sum C_{i}\cos iu, \\ l=\lambda+m'\sum F_{i}\sin iu,\end{gathered}\]
wo
\[C_{i}=-\frac{2aA_{i}+ka^{2}\frac{\partial A_{i}}{\partial a}}{k(i^{2}k^{2}-1)}\]
und
\[F_{i}=\frac{(i^{2}k^{2}+3)aA_{i}+2ka^{2}\frac{\partial A_{i}}{\partial a}}{ik^{2}(i^{2}k^{2}-1)}\]
ist; oder, wenn für \(i\) wieder sowohl alle negativen, als alle positiven ganzen Zahlen genommen werden:
\[\frac{r}{a}=1+\frac{1}{2}m'\sum C_{i}\cos iu\]
und
\[l=\lambda+\frac{1}{2}m'\sum F_{i}\sin iu,\]
mit der Erinnerung, dass \(C_{0}\) nicht aus dem allgemeinen Ausdrucke für \(C_{i}\) zu bestimmen, sondern dass
\[C_{0}=-\frac{1}{3}a^{2}\frac{\partial A_{0}}{\partial a}\]
zu setzen ist.

Des Folgenden halber werde noch bemerkt, dass die Formel in \Go{or-1-s112}{§. 112}
\[-2k_{i}f_{i}-k_{i}^{2}g_{i}=G_{i},\]
in die jetzigen Zeichen übersetzt, die Relation
\[2kC_{i}+ik^{2}F_{i}=aA_{i}\]
giebt.

\ShortRule
\NFolio{MB4}{260}\Head{\HeadMark{1-h1046}{Zweites Kapitel. Entwickelung der von den Excentricitäten und der Neigung abhängigen Störungen}Zweites Kapitel.\NL Entwickelung der von den Excentricitäten und der Neigung abhängigen Störungen.}
\SecKey{1-s159}§. 159. Die Entwickelung der Störungen, welche \(m'\) auf \(m\) ausübt, fängt nach der in \Go{or-1-s153}{§. 153} gemachten Bemerkung damit an, dass in den Formeln, welche in \Go{or-1-s152}{§. 152} für die Kräfte \(T_{1}\), \(V_{1}\), \(W_{1}\) aufgestellt wurden, die Grössen \(P\), \(Q\), \(R\), welche Functionen der Coordinaten von \(m\) und \(m'\) sind, durch die elliptischen Werthe dieser Coordinaten ausgedrückt werden. Statt dieser elliptischen Werthe wurden im vorigen Kapitel die mittleren Werthe \(a\), \(\lambda\), \(a'\), \(\lambda'\) der Coordinaten \(r\), \(l\), \(r'\), \(l'\) angewendet und damit
\[\EqKey{or-eq-1047-1}\begin{aligned}P&=\frac{1}{2}\sum\frac{\partial A_{i}}{\partial a}\cos iu \\ Q&=-\frac{1}{2}\sum\frac{iA_{i}}{a}\sin iu\end{aligned} \tag{1}\]
gefunden, worin \(A_{i}\) eine Function von \(a\), \(a'\) und der Stellenzahl \(i\), und \(u=\lambda-\lambda'\) gesetzt worden ist.

Bezeichnet man nun die Grössen \(P\) und \(Q\), wenn sie Functionen der elliptischen Coordinaten sind, durch \((P)\) und \((Q)\) und gebraucht \(P\) und \(Q\) selbst in der ihnen durch die Gleichungen \Go{or-eq-1047-1}{(1)} angewiesenen Bedeutung, so ist zuerst klar, dass \((P)\) und \((Q)\) in \(P\) und \(Q\) übergehen, wenn man in ersteren statt der elliptischen Coordinaten ihre mittleren Werthe setzt. Da aber die Coordinaten \(r\), \(l\), \(r'\), \(l'\) von einander unabhängig sind, so wird man auch umgekehrt die jetzt zu wissen nöthigen \((P)\) und \((Q)\) aus \(P\) und \(Q\) erhalten, wenn man in letzteren die mittleren Werthe der Coordinaten in ihre elliptischen verwandelt. Die deshalb nöthige Rechnung lässt sich folgendergestalt am einfachsten ausführen.

Heissen \(e\) und \(e'\) die Excentricitäten und \(\omega\) und \(\omega'\) die Längen der Perihelien von \(m\) und \(m'\), und setzt man
\[\lambda-\omega=\alpha\text{ und }\lambda'-\omega'=\alpha',\]
so sind bis auf die ersten Potenzen von \(e\) und \(e'\) genau die elliptischen Werthe der Coordinaten
\[\begin{aligned}r&=a(1-e\cos\alpha),&\quad l&=\lambda+2e\sin\alpha, \\ r'&=a'(1-e'\cos\alpha'),&\quad l'&=\lambda'+2e'\sin\alpha',\end{aligned}\] \NFolio{MB4}{261}oder wenn man
\[\begin{aligned}-ae\cos\alpha&=x,&\quad 2e\sin\alpha&=y, \\ -a'e'\cos\alpha'&=x',&\quad 2e'\sin\alpha'&=y'\end{aligned}\]
setzt:
\[r=a+x,\quad l=\lambda+y,\quad r'=a'+x',\quad l'=\lambda'+y'.\]

Hiernach wird man \((P)\) und \((Q)\) finden, wenn man in den durch \Go{or-eq-1047-1}{(1)} bestimmten \(P\) und \(Q\) die mittleren Werthe \(a\), \(\lambda\), \(a'\), \(\lambda'\) resp. um \(x\), \(y\), \(x'\), \(y'\) wachsen lässt. Dies giebt:
\[\begin{aligned}(P)&=P+x\frac{\partial P}{\partial a}+y\frac{\partial P}{\partial\lambda}+x'\frac{\partial P}{\partial a'}+y'\frac{\partial P}{\partial\lambda'}, \\ (Q)&=Q+x\frac{\partial Q}{\partial a}+y\frac{\partial Q}{\partial\lambda}+x'\frac{\partial Q}{\partial a'}+y'\frac{\partial Q}{\partial\lambda'}.\end{aligned}\]
Aus \Go{or-eq-1047-1}{(1)} folgt aber
\[\begin{aligned}\frac{\partial P}{\partial a}&=\frac{1}{2}\sum\frac{\partial^{2}A_{i}}{\partial a^{2}}\cos iu,&\quad \frac{\partial P}{\partial\lambda}&=-\frac{1}{2}\sum i\frac{\partial A_{i}}{\partial a}\sin iu, \\ \frac{\partial P}{\partial a'}&=\frac{1}{2}\sum\frac{\partial^{2}A_{i}}{\partial a\partial a'}\cos iu,&\quad \frac{\partial P}{\partial\lambda'}&=\frac{1}{2}\sum i\frac{\partial A_{i}}{\partial a}\sin iu.\end{aligned}\]
Mithin ist (\Go{or-1-s155}{§. 155}, III)
\[\begin{aligned}x\frac{\partial P}{\partial a}&=-\frac{1}{2}ae\sum\frac{\partial^{2}A_{i}}{\partial a^{2}}\cos(iu+\alpha), \\ y\frac{\partial P}{\partial\lambda}&=e\sum i\frac{\partial A_{i}}{\partial a}\cos(iu+\alpha), \\ x'\frac{\partial P}{\partial a'}&=-\frac{1}{2}a'e'\sum\frac{\partial^{2}A_{i}}{\partial a\partial a'}\cos(iu+\alpha'), \\ y'\frac{\partial P}{\partial\lambda'}&=-e'\sum i\frac{\partial A_{i}}{\partial a}\cos(iu+\alpha').\end{aligned}\]

Setzt man daher zur Abkürzung
\[\EqKey{or-eq-1051-2}\begin{gathered}(2i+1)A_{i}-a\frac{\partial A_{i}}{\partial a}=M_{i} \\ \text{und} \\ -2iA_{i}-a'\frac{\partial A_{i}}{\partial a'}=N_{i-1},\end{gathered} \tag{2}\]
woraus
\[\EqKey{or-eq-1051-2S}\begin{gathered}2i\frac{\partial A_{i}}{\partial a}-a\frac{\partial^{2}A_{i}}{\partial a^{2}}=\frac{\partial M_{i}}{\partial a} \\ \text{und} \\ -2i\frac{\partial A_{i}}{\partial a}-a'\frac{\partial^{2}A_{i}}{\partial a\partial a'}=\frac{\partial N_{i-1}}{\partial a}\end{gathered} \tag{2*}\]
folgt, so wird
\[(P)=\frac{1}{2}\sum\left\{\frac{\partial A_{i}}{\partial a}\cos iu+e\frac{\partial M_{i}}{\partial a}\cos(iu+\alpha)+e'\frac{\partial N_{i-1}}{\partial a}\cos(iu+\alpha')\right\}.\]

\NFolio{MB4}{262}Auf ähnliche Weise wird man mit Hülfe der partiellen Differentialquotienten von \(Q\)
\[\frac{\partial Q}{\partial a}=\frac{1}{2}\sum i\left(\frac{A_{i}}{a^{2}}-\frac{\partial A_{i}}{a\partial a}\right)\sin iu,\quad \text{u. s. w.}\]
erhalten:
\[(Q)=-\frac{1}{2a}\sum i\{A_{i}\sin iu+eM_{i}\sin(iu+\alpha)+e'N_{i-1}\sin(iu+\alpha')\}.\]

Um des Folgenden willen setze man noch
\[u+\alpha'=(\lambda-\lambda')+(\lambda'-\omega')=\lambda-\omega'=\beta.\]
Das Glied \(\frac{1}{2}\sum e'\frac{\partial N_{i-1}}{\partial a}\cos(iu+\alpha')\) in \((P)\) wird dadurch
\[\begin{aligned}&=\frac{1}{2}\sum e'\frac{\partial N_{i-1}}{\partial a}\cos[(i-1)u+\beta] \\ &=\frac{1}{2}\sum e'\frac{\partial N_{i}}{\partial a}\cos(iu+\beta),\end{aligned}\]
und eben so das entsprechende Glied in \((Q)\)
\[=-\frac{1}{2a}\sum(i+1)e'N_{i}\sin(iu+\beta).\]

Man erhält somit zuletzt:
\[\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+m'a^{2}(P) \\ &=-\frac{a^{2}}{r^{2}}+\frac{1}{2}m'a^{2}\sum\left\{\frac{\partial A_{i}}{\partial a}\cos iu+e\frac{\partial M_{i}}{\partial a}\cos(iu+\alpha)+\right. \\ &\qquad\left.+e'\frac{\partial N_{i}}{\partial a}\cos(iu+\beta)\right\},\end{aligned} \tag{3}\]
\[\EqKey{or-eq-1054-4}\begin{aligned}V_{1}=m'a^{2}(Q)&=-\frac{1}{2}m'a\sum\{iA_{i}\sin iu+eiM_{i}\sin(iu+\alpha)+ \\ &\qquad+e'(i+1)N_{i}\sin(iu+\beta)\}.\end{aligned} \tag{4}\]

\SecKey{1-s160}§. 160. Den jetzt gefundenen Werthen von \(T_{1}\) und \(V_{1}\) gemäss können wir die gestörten elliptischen Werthe des Radius Vector und der Länge von \(m\) setzen (vergl. \Go{or-1-s158}{§. 158} und \Go{or-1-s118}{§. 118}):
\[r=a(1+z),\]
nebst
\[\begin{aligned}z&=-e\cos\alpha+m'\sum\left\{\frac{1}{2}C_{i}\cos iu+eD_{i}\cos(iu+\alpha)+\right. \\ &\qquad\left.+e'E_{i}\cos(iu+\beta)\right\}, \\ l&=\lambda+2e\sin\alpha+m'\sum\left\{\frac{1}{2}F_{i}\sin iu+eG_{i}\sin(iu+\alpha)+\right. \\ &\qquad\left.+e'H_{i}\sin(iu+\beta)\right\},\end{aligned}\] \NFolio{MB4}{263}wo \(C_{i}\), \(D_{i}\), \(E_{i}\), \(F_{i}\), \(G_{i}\), \(H_{i}\) zu bestimmende Functionen von \(a\), \(a'\) und der Stellenzahl \(i\) sind.

Zunächst folgt hieraus
\[z^{2}=-m'e\cos\alpha\sum C_{i}\cos iu=-m'e\sum C_{i}\cos(iu+\alpha),\]
also
\[\begin{gathered}\frac{a^{2}}{r^{2}}=1-2z+3z^{2}=1+2e\cos\alpha \\ -m'\sum\{C_{i}\cos iu+e(3C_{i}+2D_{i})\cos(iu+\alpha)+2e'E_{i}\cos(iu+\beta)\},\end{gathered}\]
und damit
\[\EqKey{or-eq-1056-3S}\begin{aligned}T_{1}=-1-2e\cos\alpha&+m'\sum\left\{\left(\frac{1}{2}a^{2}\frac{\partial A_{i}}{\partial a}+C_{i}\right)\cos iu+\right. \\ &+e\left(\frac{1}{2}a^{2}\frac{\partial M_{i}}{\partial a}+3C_{i}+2D_{i}\right)\cos(iu+\alpha)+ \\ &\left.+e'\left(\frac{1}{2}a^{2}\frac{\partial N_{i}}{\partial a}+2E_{i}\right)\cos(iu+\beta)\right\}.\end{aligned} \tag{3*}\]

Sodann kommt durch Differentiation von \(r\) und \(l\), wenn wir die Geschwindigkeiten \(\frac{dr}{dt}\), \(\frac{dl}{dt}\), \(\frac{d^{2}r}{dt^{2}}\), \(\frac{d^{2}l}{dt^{2}}\), wie früher, mit \(r'\), \(l'\), \(r''\), \(l''\) bezeichnen und, wie in \Go{or-1-s158}{§. 158},
\[n-n'=kn\text{ und überdies }ik+1=g\]
setzen, wodurch
\[\frac{diu}{dt}=ikn\]
und, wegen \(\frac{d\alpha}{dt}=\frac{d\beta}{dt}=n\),
\[\frac{d(iu+\alpha)}{dt}=\frac{d(iu+\beta)}{dt}=gn\]
wird:
\[\begin{aligned}\frac{r'}{na}&=e\sin\alpha-m'\sum\left\{\frac{1}{2}ikC_{i}\sin iu+egD_{i}\sin(iu+\alpha)+\right. \\ &\qquad\left.+e'gE_{i}\sin(iu+\beta)\right\}, \\ \frac{l'}{n}&=1+2e\cos\alpha+m'\sum\left\{\frac{1}{2}ikF_{i}\cos iu+egG_{i}\cos(iu+\alpha)+\right. \\ &\qquad\left.+e'gH_{i}\cos(iu+\beta)\right\}, \\ \frac{l'^{2}}{n^{2}}&=1+4e\cos\alpha+m'\sum\{ikF_{i}\cos iu+2e(ikF_{i}+gG_{i})\cos(iu+\alpha)+ \\ &\qquad+2e'gH_{i}\cos(iu+\beta)\}, \\ \frac{l''}{n^{2}}&=-2e\sin\alpha-m'\sum\left\{\frac{1}{2}i^{2}k^{2}F_{i}\sin iu+eg^{2}G_{i}\sin(iu+\alpha)+\right. \\ &\qquad\left.+e'g^{2}H_{i}\sin(iu+\beta)\right\};\end{aligned}\]
\NFolio{MB4}{264}\[\begin{aligned}\frac{r''}{n^{2}a}&=e\cos\alpha-m'\sum\left\{\frac{1}{2}i^{2}k^{2}C_{i}\cos iu+\right. \\ &\qquad\left.+eg^{2}D_{i}\cos(iu+\alpha)+e'g^{2}E_{i}\cos(iu+\beta)\right\}, \\ \frac{rl'^{2}}{n^{2}a}&=1+3e\cos\alpha+m'\sum\left\{(\frac{1}{2}C_{i}+ikF_{i})\cos iu+\right. \\ &\qquad\left.+e(2C_{i}+D_{i}+ikF_{i}+2gG_{i})\cos(iu+\alpha)+e'(E_{i}+2gH_{i})\cos(iu+\beta)\right\}, \\ \frac{rl''}{n^{2}a}&=-2e\sin\alpha-m'\sum\left\{\frac{1}{2}i^{2}k^{2}F_{i}\sin iu+\right. \\ &\qquad\left.+e(C_{i}-\frac{1}{2}i^{2}k^{2}F_{i}+g^{2}G_{i})\sin(iu+\alpha)+e'g^{2}H_{i}\sin(iu+\beta)\right\}, \\ \frac{r'l'}{n^{2}a}&=e\sin\alpha-m'\sum\left\{\frac{1}{2}ikC_{i}\sin iu+\right. \\ &\qquad\left.+e(ikC_{i}+gD_{i}-\frac{1}{2}ikF_{i})\sin(iu+\alpha)+e'gE_{i}\sin(iu+\beta)\right\}.\end{aligned}\]

Die Kräfte, wie sie aus den für \(r\) und \(l\) angenommenen Formen folgen, sind hiernach (vergl. \Go{or-1-s119}{§. 119}):
\[\EqKey{or-eq-1058-5}\begin{aligned}T_{1}&=\frac{r''-rl'^{2}}{n^{2}a}=-1-2e\cos\alpha-m'\sum[\frac{1}{2}(i^{2}k^{2}+1)C_{i}+ikF_{i}]\cos iu \\ &\quad-m'e\sum[2C_{i}+(g^{2}+1)D_{i}+ikF_{i}+2gG_{i}]\cos(iu+\alpha) \\ &\quad-m'e'\sum[(g^{2}+1)E_{i}+2gH_{i}]\cos(iu+\beta), \\ V_{1}&=\frac{rl''+2r'l'}{n^{2}a}=-m'\sum[ikC_{i}+\frac{1}{2}i^{2}k^{2}F_{i}]\sin iu \\ &\quad-m'e\sum[(2ik+1)C_{i}+2gD_{i}-ik(\frac{1}{2}ik+1)F_{i}+g^{2}G_{i}]\sin(iu+\alpha) \\ &\quad-m'e'\sum(2gE_{i}+g^{2}H_{i})\sin(iu+\beta).\end{aligned} \tag{5}\]

\SecKey{1-s161}§. 161. Vergleichen wir nun diese Werthe von \(T_{1}\) und \(V_{1}\) mit denen in \Go{or-eq-1056-3S}{(3*)} und \Go{or-eq-1054-4}{(4)}, so werden sich erstens aus den von \(e\) und \(e'\) unabhängigen Gliedern die zur Bestimmung von \(C_{i}\) und \(F_{i}\) nöthigen Gleichungen finden, wobei wir uns aber nicht aufhalten, da diese Coefficienten bereits in \Go{or-1-s158}{§. 158} entwickelt worden sind. Zur Bestimmung der Coefficienten \(D_{i}\), \(E_{i}\), \(G_{i}\), \(H_{i}\), welche die in \(e\) und \(e'\) multiplicirten Glieder von \(r\) und \(l\) enthalten, ergeben sich folgende vier Gleichungen:
\[\frac{1}{2}a^{2}\frac{\partial M_{i}}{\partial a}=-5C_{i}-(g^{2}+3)D_{i}-ikF_{i}-2gG_{i}, \tag*{[1]}\]
\[\frac{1}{2}iaM_{i}=(2ik+1)C_{i}+2gD_{i}-ik(\frac{1}{2}ik+1)F_{i}+g^{2}G_{i}, \tag*{[2]}\]
\[\frac{1}{2}a^{2}\frac{\partial N_{i}}{\partial a}=-(g^{2}+3)E_{i}-2gH_{i}, \tag*{[3]}\]
\[\frac{1}{2}(i+1)aN_{i}=2gE_{i}+g^{2}H_{i}. \tag*{[4]}\]

\NFolio{MB4}{265}Um hieraus zuerst die mit \(e\) multiplicirten Coefficienten \(D_{i}\) und \(G_{i}\) zu finden, setze man in [1] und [2] die als bekannt anzusehenden Grössen
\[\EqKey{or-eq-1060-alpha}\begin{gathered}\frac{1}{2}a^{2}\frac{\partial M_{i}}{\partial a}+5C_{i}+ikF_{i}=K, \\ \frac{1}{2}iaM_{i}-(2ik+1)C_{i}+ik(\frac{1}{2}ik+1)F_{i}=L,\end{gathered} \tag{\(\alpha\)}\]
und es werden jene Gleichungen
\[K=-(g^{2}+3)D_{i}-2gG_{i}, \tag*{[1*]}\]
\[L=2gD_{i}+g^{2}G_{i}, \tag*{[2*]}\]
wo
\[g=ik+1.\]

Es ist aber, wenn man in den Gleichungen \Go{or-eq-1051-2}{(2)} und \Go{or-eq-1051-2S}{(2*)} in \Go{or-1-s159}{§. 159} statt \(a\frac{\partial A_{i}}{\partial a}\) seinen aus der Gleichung für \(C_{i}\) in \Go{or-1-s158}{§. 158} fliessenden Werth
\[a\frac{\partial A_{i}}{\partial a}=-\frac{2}{k}A_{i}-\frac{(i^{2}k^{2}-1)C_{i}}{a}\]
setzt:
\[\begin{gathered}M_{i}=\frac{2(ik+1)+k}{k}A_{i}+\frac{i^{2}k^{2}-1}{a}C_{i}, \\ \frac{\partial M_{i}}{\partial a}=-\frac{4i}{ka}A_{i}-\frac{2i(i^{2}k^{2}-1)}{a^{2}}C_{i}-a\frac{\partial^{2}A_{i}}{\partial a^{2}}.\end{gathered}\]
Ferner ist nach \Go{or-1-s158}{§. 158} zu Ende:
\[ik^{2}F_{i}=aA_{i}-2kC_{i}.\]

Hiermit werden die Gleichungen \Go{or-eq-1060-alpha}{(\(\alpha\))}:
\[\begin{aligned}K&=-\frac{2i-1}{k}aA_{i}-(i^{3}k^{2}-i-3)C_{i}-\frac{1}{2}a^{3}\frac{\partial^{2}A_{i}}{\partial a^{2}}, \\ \frac{L}{ik+1}&=\frac{i+1}{k}aA_{i}+\frac{1}{2}(i^{2}k-i-6)C_{i},\end{aligned}\]
und man hat alsdann zufolge der Gleichungen [1*] und [2*]:
\[\begin{aligned}{}[(ik+1)^{2}-1]D_{i}&=-K-\frac{2L}{ik+1} \\ &=-\frac{3a}{k}A_{i}+[i^{2}k(ik-1)+3]C_{i}+\frac{1}{2}a^{3}\frac{\partial^{2}A_{i}}{\partial a^{2}},\end{aligned} \tag*{I.}\]
\[(ik+1)G_{i}=\frac{i+1}{k}aA_{i}+\frac{1}{2}[i(ik-1)-6]C_{i}-2D_{i}; \tag*{II.}\]
wodurch \(D_{i}\) und \(G_{i}\) bestimmt sind.

Was noch die Bestimmung der Coefficienten \(E_{i}\) und \(H_{i}\) anlangt, so folgt aus den Gleichungen [3] und [4]:
\[[(ik+1)^{2}-1]E_{i}=-\frac{i+1}{ik+1}aN_{i}-\frac{1}{2}a^{2}\frac{\partial N_{i}}{\partial a}.\] \NFolio{MB4}{266}Es war aber (\Go{or-1-s159}{§. 159}, \Go{or-eq-1051-2}{(2)})
\[N_{i}=-2(i+1)A_{i+1}-a'\frac{\partial A_{i+1}}{\partial a'},\]
und nach \Go{or-1-s157}{§. 157}, [7]
\[a'\frac{\partial\mathrm{A}_{i+1}}{\partial a'}+a\frac{\partial\mathrm{A}_{i+1}}{\partial a}=-\mathrm{A}_{i+1}.\]
Auch ist, wenn man vorübergehend \(\frac{a}{a'^{2}}=\mathfrak{A}\) setzt, wodurch
\[A_{1}=\mathrm{A}_{1}-\mathfrak{A}\]
wird (\Go{or-1-s158}{§. 158}):
\[a'\frac{\partial\mathfrak{A}}{\partial a'}+a\frac{\partial\mathfrak{A}}{\partial a}=-\mathfrak{A}.\]
Mithin ist auch für jeden Werth von \(i\) (ebendas.)
\[a'\frac{\partial A_{i+1}}{\partial a'}+a\frac{\partial A_{i+1}}{\partial a}=-A_{i+1}.\]
Dies giebt
\[N_{i}=-(2i+1)A_{i+1}+a\frac{\partial A_{i+1}}{\partial a}\]
und
\[\frac{\partial N_{i}}{\partial a}=-2i\frac{\partial A_{i+1}}{\partial a}+a\frac{\partial^{2}A_{i+1}}{\partial a^{2}}.\]

Hiermit aber findet sich
\[\begin{gathered}{}[(ik+1)^{2}-1]E_{i}=\frac{(i+1)(2i+1)}{ik+1}aA_{i+1} \\ +\frac{i^{2}k-1}{ik+1}a^{2}\frac{\partial A_{i+1}}{\partial a}-\frac{1}{2}a^{3}\frac{\partial^{2}A_{i+1}}{\partial a^{2}},\end{gathered} \tag*{III.}\]
und nach der Gleichung [4] wird
\[(ik+1)H_{i}=-\frac{(i+1)a}{2(ik+1)}\left[(2i+1)A_{i+1}-a\frac{\partial A_{i+1}}{\partial a}\right]-2E_{i}. \tag*{IV.}\]

Mit diesen Formeln I, \(\ldots\) IV lassen sich die Werthe von \(D_{i}\), \(\ldots\) \(H_{i}\) für \(i=1\), \(2\), \(3\), \(\ldots\) und \(i=-1\), \(-2\), \(-3\), \(\ldots\) berechnen, und man hat alsdann die von den Excentricitäten abhängigen \Sp{Störungen des Radius Vector}
\[\begin{aligned}&=m'e[D_{1}\cos(u+\alpha)+D_{2}\cos(2u+\alpha)+\ldots \\ &\qquad+D_{-1}\cos(u-\alpha)+D_{-2}\cos(2u-\alpha)+\ldots] \\ &\quad+m'e'[E_{1}\cos(u+\beta)+\ldots+E_{-1}\cos(u-\beta)+\ldots]\end{aligned}\]
und die \Sp{Störungen der Länge}
\[\begin{aligned}&=m'e[G_{1}\sin(u+\alpha)+G_{2}\sin(2u+\alpha)+\ldots \\ &\qquad-G_{-1}\sin(u-\alpha)-G_{-2}\sin(2u-\alpha)-\ldots] \\ &\quad+m'e'[H_{1}\sin(u+\beta)+\ldots-H_{-1}\sin(u-\beta)-\ldots].\end{aligned}\]

\NFolio{MB4}{267}Die Bestimmung der Glieder, für welche \(i=0\) ist, macht eine besondere, dem folgenden Kapitel vorbehaltene Untersuchung nöthig, da nach den Formeln I, \(\ldots\) IV die Coefficienten \(D_{i}\), \(\ldots\) \(H_{i}\) durch Brüche ausgedrückt werden, deren Nenner, gleich \((ik+1)^{2}-1\), für \(i=0\) ebenfalls Null werden.

\SecKey{1-s162}§. 162. Es bleibt uns noch übrig die Wirkung der Kraft \(W\) zu bestimmen, welche eine auf der Bahnebene von \(m\) perpendikulare Richtung hat und daher rührt, dass \(m\) und \(m'\) sich nicht in derselben Ebene um die Sonne bewegen. Die Wirkung dieser Kraft besteht im Allgemeinen darin, dass die Bahnebene von \(m\) in eine schwankende Bewegung gesetzt wird, oder, was dasselbe ist, dass der Planet von einer gewissen mittleren durch die Sonne gehenden Ebene sich bald auf die eine, bald auf die andere Seite entfernt. Indem wir nun ähnlicher Weise, wie beim Monde in \Go{or-1-s136}{§. 136}, die letztere Ebene zur Grundebene wählen, setzen wir in Bezug auf sie die Neigung und die Länge des aufsteigenden Knotens von \(m'\) gleich \(\iota\) und \(\vartheta\). Seien ferner die auf dieselbe Ebene bezogenen Breiten von \(m\) und \(m'\) gleich \(b\) und \(b'\), von denen erstere, weil sie sowohl für \(m'=0\), als für \(\iota=0\) verschwindet, von der Ordnung \(m'\iota\) sein muss. Für die Breite \(b'\) hat man
\[\sin b'=\sin\iota\sin(l'-\vartheta),\]
und wenn man mit \(m'\) multiplicirt und Grössen nicht mehr beachtet, die über die Ordnung von \(m'\iota\) hinausliegen:
\[m'\sin b'=m'\iota\sin(\lambda'-\vartheta),\]
worin unter \(b'\) auch die auf die wirkliche Bahnebene von \(m\) bezogene Breite verstanden werden kann, weil der Unterschied zwischen letzterer und der auf die Grundebene bezogenen Breite von \(m'\) offenbar von der Ordnung \(m'\iota\) ist.

Man setze jetzt noch, wie bei der Mondstheorie in \Go{or-1-s136}{§. 136}, die perpendikular zur Grundebene auf \(m\) wirkende Kraft, nachdem sie mit \(n^{2}a\) dividirt worden, gleich \(U_{1}\), so ist nach den ebendaselbst gemachten Schlüssen und nach \Go{or-1-s152}{§. 152}
\[U_{1}=-b+W_{1}=-b+m'a^{2}R,\]
also (\Go{or-1-s153}{§. 153})
\[\begin{aligned}U_{1}&=-b+m'a^{2}\left(\frac{1}{\varrho^{3}}-\frac{1}{a'^{3}}\right)a'\sin b' \\ &=-b+m'\iota a^{2}a'\left(\frac{1}{2}\sum B_{i}\Sic{39}\cos iu-\frac{1}{a'^{3}}\right)\sin(\lambda'-\vartheta)\end{aligned}\]
(\Go{or-1-s157}{§. 157}), oder wenn man
\NFolio{MB4}{268}\[\frac{1}{2}\mathrm{B}_{0}-\frac{1}{a'^{3}}=\frac{1}{2}B_{0},\quad \mathrm{B}_{1}=B_{1},\quad \mathrm{B}_{2}=B_{2},\quad \text{etc.}\]
setzt (vergl. \Go{or-1-s158}{§. 158}):
\[U_{1}=-b+\frac{1}{2}m'\iota a^{2}a'\sin(\lambda'-\vartheta)\sum B_{i}\cos iu.\]

Es ist aber
\[\begin{aligned}\sin(\lambda'-\vartheta)&\sum B_{i}\cos iu=\sum B_{i}\sin(iu+\lambda'-\vartheta) \\ &=\sum B_{i}\sin[(i-1)u+\lambda-\vartheta]=\sum B_{i+1}\sin(iu+\gamma),\end{aligned}\]
wenn man
\[\lambda-\vartheta=\gamma\]
setzt; folglich
\[U_{1}=-b+\frac{1}{2}m'\iota a^{2}a'\sum B_{i+1}\sin(iu+\gamma).\]
Man ersieht hieraus, dass \(b\) von der Form
\[b=m'\iota\sum K_{i}\sin(iu+\gamma)\]
anzunehmen ist. Dadurch wird das vorige
\[U_{1}=m'\iota\sum(\frac{1}{2}a^{2}a'B_{i+1}-K_{i})\sin(iu+\gamma).\]

Geradezu aber folgt aus dieser Form für \(b\) die Kraft, welche den Planeten, in perpendikularer Richtung auf der Grundebene, treibt, gleich \(a\frac{d^{2}b}{dt^{2}}\), und damit
\[U_{1}=\frac{d^{2}b}{n^{2}dt^{2}}=-m'\iota\sum(ik+1)^{2}K_{i}\sin(iu+\gamma).\]

Die Vergleichung beider Ausdrücke ergiebt
\[\frac{1}{2}a^{2}a'B_{i+1}-K_{i}=-(ik+1)^{2}K_{i},\]
folglich
\[[(ik+1)^{2}-1]K_{i}=-\frac{1}{2}a^{2}a'B_{i+1}, \tag*{V.}\]
und es ist, nachdem man damit die Werthe von \(K_{i}\) für \(i=1\), \(2\), \(3\), \(\ldots\) und \(-1\), \(-2\), \(-3\), \(\ldots\) berechnet hat:
\[\begin{aligned}b&=m'\iota[K_{1}\sin(u+\gamma)+K_{2}\sin(2u+\gamma)+\ldots \\ &\qquad-K_{-1}\sin(u-\gamma)-K_{-2}\sin(2u-\gamma)-\ldots].\end{aligned}\]

Für \(i=0\) wird \(K_{i}\) nach V. unendlich gross, welches nicht sein kann. Die Untersuchung der Modification, welche deshalb die für \(b\) angenommene Form erleiden muss, bleibt für das folgende Kapitel aufgespart.

\SecKey{1-s163}§. 163. Wir haben in dem Vorhergehenden die Störungen zu berechnen gelernt, welche ein einzelner Planet im Laufe eines anderen hervorbringt, während doch in der Natur jeder Planet von jedem \NFolio{MB4}{269}der übrigen zugleich gestört wird. Indessen haben wir deshalb keine neuen Formeln zu entwickeln nöthig, so lange wir uns, wie im Bisherigen, nur auf die erste Potenz der störenden Massen beschränken. Denn so wie man, um den durch \(m'\) gestörten Lauf von \(m\) zu berechnen, die elliptische Bewegung von \(m\) zu Grunde legt und die mit \(m'\) multiplicirten Glieder zu bestimmen sucht, die wegen der Störung durch \(m'\) zu den elliptischen Coordinaten von \(m\) hinzuzufügen sind, so wird man, um die durch \(m'\) und \(m''\) gleichzeitig gestörte Bewegung von \(m\) zu finden, statt der elliptischen, die durch \(m'\) gestörte Bewegung von \(m\) als Basis nehmen und die wegen der Störung durch \(m''\) hinzuzufügenden und daher mit \(m''\) multiplicirten Glieder zu berechnen suchen. Vernachlässigt man nun dabei die höheren Potenzen von \(m'\) und \(m''\), und damit auch das Product \(m'm''\), so können diese letzteren Glieder keine anderen sein, als welche sich aus der Störung der elliptischen Bewegung von \(m\) durch \(m''\) allein ergeben. Dasselbe gilt auch bei jeder grösseren Anzahl störender Massen.

Ueberhaupt also wird man, um den gestörten Lauf eines Planeten zu berechnen, die Störungen, welche jeder der übrigen Planeten für sich hervorbringt, nach den vorhin entwickelten Formeln zu bestimmen und die Summe aller dieser Störungen zu dem elliptischen Orte des ersteren hinzuzufügen haben.

\ShortRule
\Head{\HeadMark{1-h1076}{Drittes Kapitel. Theorie der Säcularstörungen}Drittes Kapitel.\NL Theorie der Säcularstörungen.}
\SecKey{1-s164}§. 164. Die Schwierigkeiten, auf welche wir im vorigen Kapitel stiessen, als bei Bestimmung der Ungleichheiten des Radius Vector, der Länge und der Breite die Coefficienten derjenigen Glieder, für welche \(i=0\) ist, und deren Argumente daher \(\alpha\), \(\beta\) (\Go{or-1-s161}{§. 161}) und \(\gamma\) (\Go{or-1-s162}{§. 162}) sind, sich unendlich gross fanden, welches doch nicht sein kann, --- diese Schwierigkeiten sind denen ganz ähnlich, welchen wir in der Mondstheorie in \Go{or-1-s125}{§. 125} und \Go{or-1-s138}{§. 138} begegneten, indem wir dort gleichfalls die Coefficienten der Störungsglieder, welche die vom Perigäum und die vom Knoten an gerechnete Länge des Mondes zu Argumenten haben, nicht ohne Weiteres zu bestimmen vermochten. \NFolio{MB4}{270}Wir wollen daher versuchen, ob wir die jetzigen Schwierigkeiten auf ähnliche Weise, wie beim Monde, also dadurch werden beseitigen können, dass wir die Apsiden und die Knoten nicht mehr, wie bisher, ruhend, sondern mit constanten Geschwindigkeiten sich bewegend annehmen. Wir wollen mit der Bewegung der Apsiden den Anfang machen, und zuerst die zu dieser Bewegung nöthigen Kräfte zu bestimmen suchen.

Werde zu dem Ende
\[\EqKey{or-eq-1078-1}e\cos\omega=f\text{ und }e\sin\omega=g \tag{1}\]
gesetzt. Hierdurch werden bei der rein elliptischen Bewegung, --- denn wir abstrahiren jetzt von allen übrigen Störungen, --- die Coordinaten:
\[\begin{aligned}\frac{r}{a}&=1-e\cos(\lambda-\omega)=1-f\cos\lambda-g\sin\lambda, \\ l&=\lambda+2e\sin(\lambda-\omega)=\lambda+2f\sin\lambda-2g\cos\lambda,\end{aligned}\]
worin jetzt nicht mehr \(\lambda\) allein, sondern, wegen der Apsidenbewegung, auch noch \(f\) und \(g\) veränderlich zu nehmen sind. Die Geschwindigkeiten letzterer Aenderungen werden, weil sie sowohl für \(m'=0\), als für \(e=0\) verschwinden, die kleinen Grössen \(m'\) und \(e\) zu Factoren haben, also von der Ordnung \(m'e\) sein.

Indem wir nun diese Geschwindigkeiten, nachdem sie mit \(n\) dividirt worden, oder \(\frac{df}{ndt}\) und \(\frac{dg}{ndt}\), resp. gleich \(f_{1}\) und \(g_{1}\) setzen, erhalten wir durch Differentiation von \(r\) und \(l\):
\[\begin{aligned}\frac{dr}{nadt}&=(f-g_{1})\sin\lambda-(g+f_{1})\cos\lambda, \\ \frac{dl}{ndt}&=1+2(f-g_{1})\cos\lambda+2(g+f_{1})\sin\lambda.\end{aligned}\]

Weil \(f_{1}\) und \(g_{1}\) von der Ordnung \(m'e\) sind, so werden die Geschwindigkeiten ihrer Aenderungen, oder \(\frac{df_{1}}{dt}\) und \(\frac{dg_{1}}{dt}\), da diese Aenderungen ebenfalls nur durch \(m'\) bewirkt werden können, von der Ordnung \(m'^{2}e\) und folglich hier zu vernachlässigen sein. Es kommt daher, wenn man letztere Gleichungen abermals differentiirt:
\[\begin{aligned}\frac{d^{2}r}{n^{2}adt^{2}}&=(f-2g_{1})\cos\lambda+(g+2f_{1})\sin\lambda, \\ \frac{d^{2}l}{n^{2}dt^{2}}&=-2(f-2g_{1})\sin\lambda+2(g+2f_{1})\cos\lambda.\end{aligned}\]

Hieraus folgt, wenn bloss die von der Störung herrührenden, also mit \(f_{1}\) und \(g_{1}\) multiplicirten, Glieder berücksichtigt und Producte, wie \(fg_{1}\) etc., als von der Ordnung \(e^{2}m'\), weggelassen werden:
\NFolio{MB4}{271}\[\begin{aligned}T_{1}&=\frac{-rdl^{2}+d^{2}r}{n^{2}adt^{2}}=2g_{1}\cos\lambda-2f_{1}\sin\lambda, \\ V_{1}&=\frac{2drdl+rd^{2}l}{n^{2}adt^{2}}=2g_{1}\sin\lambda+2f_{1}\cos\lambda.\end{aligned}\]

Dies sind also die Grössen, die man, wegen der Veränderlichkeit von \(f\) und \(g\), auf der rechten Seite der Gleichungen \Go{or-eq-1058-5}{(5)} in \Go{or-1-s160}{§. 160} noch hinzuzufügen hat. Hierdurch werden jene Gleichungen, wenn man von ihnen bloss die Glieder, in denen \(i=0\) (mithin das dortige \(g=1\)) ist, als die hier allein in Betracht kommenden, beibehält:
\[\begin{aligned}T_{1}&=-2m'e(C_{0}+D_{0}+G_{0})\cos\alpha-2m'e'(E_{0}+H_{0})\cos\beta \\ &\qquad+2g_{1}\cos\lambda-2f_{1}\sin\lambda, \\ V_{1}&=-m'e(C_{0}+2D_{0}+G_{0})\sin\alpha-m'e'(2E_{0}+H_{0})\sin\beta \\ &\qquad+2g_{1}\sin\lambda+2f_{1}\cos\lambda.\end{aligned}\]

Die damit zu vergleichenden Werthe von \(T_{1}\) und \(V_{1}\), \Go{or-eq-1056-3S}{(3*)} in \Go{or-1-s160}{§. 160} und \Go{or-eq-1054-4}{(4)} in \Go{or-1-s159}{§. 159}, reduciren sich ähnlicher Weise auf
\[\begin{aligned}T_{1}&=m'e\left(\frac{1}{2}a^{2}\frac{\partial M_{0}}{\partial a}+3C_{0}+2D_{0}\right)\cos\alpha+m'e'\left(\frac{1}{2}a^{2}\frac{\partial N_{0}}{\partial a}+2E_{0}\right)\cos\beta, \\ V_{1}&=-\frac{1}{2}m'e'aN_{0}\sin\beta.\end{aligned}\]

Die Gleichsetzung dieser doppelten Ausdrücke für \(T_{1}\) und \(V_{1}\), --- denn alle übrigen hier weggelassenen Glieder sind bereits ausgeglichen worden, --- giebt, wenn man zur Abkürzung
\[\EqKey{or-eq-1084-2}\begin{aligned}D&=\frac{1}{2}a^{2}\frac{\partial M_{0}}{\partial a}+5C_{0}+4D_{0}+2G_{0}, \\ E&=\frac{1}{2}a^{2}\frac{\partial N_{0}}{\partial a}+4E_{0}+2H_{0}, \\ G&=C_{0}+2D_{0}+G_{0}, \\ H&=-\frac{1}{2}aN_{0}+2E_{0}+H_{0}\end{aligned} \tag{2}\]
setzt und für \(\alpha\) und \(\beta\) ihre Werthe \(\lambda-\omega\) und \(\lambda-\omega'\) schreibt:
\[\begin{aligned}m'eD\cos(\lambda-\omega)+m'e'E\cos(\lambda-\omega')&=2g_{1}\cos\lambda-2f_{1}\sin\lambda, \\ m'eG\sin(\lambda-\omega)+m'e'H\sin(\lambda-\omega')&=2g_{1}\sin\lambda+2f_{1}\cos\lambda.\end{aligned}\]

Jede dieser beiden Gleichungen kann auf die Form
\[A\cos\lambda=B\sin\lambda\]
gebracht werden, worin \(A\) und \(B\) Functionen der Elemente der Bahnen von \(m\) und \(m'\) sind. Da hiernach \(A\) und \(B\), wenigstens während Eines Umlaufs von \(m\), also während \(\lambda\) von \(0\) bis \(360^{\circ}\) \NFolio{MB4}{272}wächst, als constant angesehen werden können, so muss die Gleichung \(A\cos\lambda=B\sin\lambda\) unabhängig von \(\lambda\) bestehen, und es müssen daher \(A\) und \(B\) einzeln Null sein. Jede der beiden Gleichungen zerfällt daher in zwei, die man erhält, wenn man das eine Mal \(\lambda=0\), das andere Mal \(\lambda=90^{\circ}\) sein lässt. Somit ergeben sich, wenn man noch \(f\) und \(g\) statt \(e\cos\omega\) und \(e\sin\omega\), und eben so
\[\EqKey{or-eq-1085-1S}e'\cos\omega'=f'\text{ und }e'\sin\omega'=g' \tag{1*}\]
setzt, die vier Gleichungen:
\[\EqKey{or-eq-1085-3}m'Df+m'Ef'=2g_{1},\quad m'Dg+m'Eg'=-2f_{1}, \tag{3}\]
\[m'Gf+m'Hf'=2g_{1},\quad m'Gg+m'Hg'=-2f_{1}. \tag{4}\]

Es folgt hieraus zunächst:
\[\begin{gathered}(D-G)f+(E-H)f'=0, \\ (D-G)g+(E-H)g'=0,\end{gathered}\]
mithin
\[(D-G)(fg'-f'g)=0.\]
Weil aber
\[fg'-f'g=ee'\sin(\omega'-\omega),\]
wenigstens im Allgemeinen, nicht Null ist, so ist
\[D=G,\quad \text{folglich auch}\quad E=H,\]
und wenn wir hierin für \(D\), \(\ldots\) \(H\) aus \Go{or-eq-1084-2}{(2)} ihre Werthe substituiren:
\[\EqKey{or-eq-1086-5}\begin{aligned}2D_{0}+G_{0}&=-\frac{1}{2}a^{2}\frac{\partial M_{0}}{\partial a}-4C_{0}, \\ 2E_{0}+H_{0}&=-\frac{1}{2}a^{2}\frac{\partial N_{0}}{\partial a}-\frac{1}{2}aN_{0}.\end{aligned} \tag{5}\]

Somit hat uns die Annahme der Veränderlichkeit von \(f\) und \(g\) zu den vier Gleichungen \Go{or-eq-1085-3}{(3)} und \Go{or-eq-1086-5}{(5)} geführt, in deren zwei ersteren \(D\) und \(E\) die aus \Go{or-eq-1084-2}{(2)} in Verbindung mit \Go{or-eq-1086-5}{(5)} fliessenden Werthe
\[\begin{aligned}D&=-\frac{1}{2}a^{2}\frac{\partial M_{0}}{\partial a}-3C_{0}, \\ E&=-\frac{1}{2}a^{2}\frac{\partial N_{0}}{\partial a}-aN_{0}\end{aligned}\]
haben.

\SecKey{1-s165}§. 165. Die zuletzt gefundenen Werthe von \(D\) und \(E\) lassen sich auf sehr einfache Formen reduciren. Aus \Go{or-eq-1051-2S}{(2*)} in \Go{or-1-s159}{§. 159} folgt
\[\frac{\partial M_{0}}{\partial a}=-a\frac{\partial^{2}A_{0}}{\partial a^{2}},\] \NFolio{MB4}{273}und nach \Go{or-1-s158}{§. 158} zu Ende ist
\[C_{0}=-\frac{1}{3}a^{2}\frac{\partial A_{0}}{\partial a}.\]
Da nun \(A_{0}=\mathrm{A}_{0}\) (\Go{or-1-s158}{§. 158}), so wird
\[D=\frac{1}{2}a^{3}\frac{\partial^{2}\mathrm{A}_{0}}{\partial a^{2}}+a^{2}\frac{\partial\mathrm{A}_{0}}{\partial a},\]
und wenn man darin für die Differentialquotienten von \(\mathrm{A}_{0}\) aus \Go{or-1-s157}{§. 157} ihre Werthe setzt:
\[D=\frac{1}{2}a^{2}a'\mathrm{B}_{1}.\]

Ferner ist nach \Go{or-1-s161}{§. 161}
\[N_{0}=-A_{1}+a\frac{\partial A_{1}}{\partial a},\]
und wegen \(A_{1}=\mathrm{A}_{1}-\frac{a}{a'^{2}}\)
\[\begin{aligned}N_{0}&=-\mathrm{A}_{1}+a\frac{\partial\mathrm{A}_{1}}{\partial a} \\ &=aa'\mathrm{B}_{2}-a^{2}\mathrm{B}_{1},\end{aligned}\]
wenn man in [6] des \Go{or-1-s157}{§. 157} \(i=-1\) setzt; folglich
\[\frac{\partial N_{0}}{\partial a}=a\frac{\partial^{2}\mathrm{A}_{1}}{\partial a^{2}}=2a\mathrm{B}_{1}-a'\mathrm{B}_{2}\]
nach [11] ebendas. Hiermit aber wird
\[E=-\frac{1}{2}a^{2}a'\mathrm{B}_{2}.\]

Nun haben wir im vorigen Paragraphen die Veränderlichkeit von \(f\) und \(g\) als lediglich von der Veränderlichkeit der Länge des Perihels herrührend angenommen. Bei dieser Voraussetzung folgt aus \Go{or-eq-1078-1}{(1)} durch Differentiation:
\[\begin{aligned}f_{1}ndt&=-e\sin\omega d\omega=-gd\omega, \\ g_{1}ndt&=e\cos\omega d\omega=fd\omega,\end{aligned}\]
folglich
\[ff_{1}+gg_{1}=0.\]
Nach \Go{or-eq-1085-3}{(3)} ist aber diese Summe
\[=\frac{1}{2}m'E(gf'-fg'),\]
also nicht Null, weil \(\mathrm{B}_{2}\), und daher auch \(E\), nicht verschwindet. Mithin sind wir genöthigt, ausser \(\omega\) auch noch die Excentricität \(e\) veränderlich zu setzen. Unter dieser Hypothese erhalten wir
\[\begin{aligned}f_{1}ndt&=\cos\omega.de-\sin\omega.ed\omega, \\ g_{1}ndt&=\sin\omega.de+\cos\omega.ed\omega.\end{aligned}\]

\NFolio{MB4}{274}Hiermit werden die Gleichungen \Go{or-eq-1085-3}{(3)}, nachdem in ihnen für \(f\), \(\ldots\) \(g'\) ihre Werthe aus \Go{or-eq-1078-1}{(1)} und \Go{or-eq-1085-1S}{(1*)} substituirt worden:
\[\begin{aligned}\sin\omega.de+\cos\omega.ed\omega&=\frac{1}{2}m'ndt(De\cos\omega+Ee'\cos\omega'), \\ -\cos\omega.de+\sin\omega.ed\omega&=\frac{1}{2}m'ndt(De\sin\omega+Ee'\sin\omega');\end{aligned}\]
folglich
\[\begin{aligned}de&=\frac{1}{2}m'ndt.Ee'\sin(\omega-\omega'), \\ ed\omega&=\frac{1}{2}m'ndt[De+Ee'\cos(\omega-\omega')],\end{aligned}\]
wodurch, wenn man noch für \(D\) und \(E\) ihre so eben erhaltenen Werthe setzt, die Geschwindigkeiten \(\frac{de}{dt}\) und \(\frac{d\omega}{dt}\), mit denen sich \(e\) und \(\omega\) ändern, gefunden sind.

\SecKey{1-s166}§. 166. Zur Bestimmung der vier Coefficienten \(D_{0}\), \(E_{0}\), \(G_{0}\), \(H_{0}\) in den Störungsgliedern von \(r\) und \(l\), deren Argumente \(\alpha\) und \(\beta\) oder \(\lambda-\omega\) und \(\lambda-\omega'\) sind, sind uns nur die Gleichungen \Go{or-eq-1086-5}{(5)} übrig, die nach Substitution der im vorigen Paragraphen für
\[C_{0},\quad \frac{dM_{0}}{da},\quad N_{0}\text{ und }\frac{dN_{0}}{da}\]
bemerkten Werthe sich verwandeln in
\[\EqKey{or-eq-1092-5S}\begin{aligned}2D_{0}+G_{0}&=\frac{4}{3}a^{2}\frac{\partial A_{0}}{\partial a}+\frac{1}{2}a^{3}\frac{\partial^{2}A_{0}}{\partial a^{2}}, \\ 2E_{0}+H_{0}&=\frac{1}{2}aA_{1}-\frac{1}{2}a^{2}\frac{\partial A_{1}}{\partial a}-\frac{1}{2}a^{3}\frac{\partial^{2}A_{1}}{\partial a^{2}}.\end{aligned} \tag{5*}\]

Dass somit die vier Coefficienten sich nicht einzeln, sondern nur die zwei Aggregate
\[2D_{0}+G_{0}\text{ und }2E_{0}+H_{0}\]
sich bestimmen lassen, und dass daher einer der beiden Coefficienten \(D_{0}\) und \(G_{0}\), so wie einer der beiden \(E_{0}\) und \(H_{0}\), nach Willkür genommen werden kann, liegt ähnlicher Weise, wie dies beim Monde in \Go{or-1-s125}{§. 125} gezeigt worden, in der Natur der Sache. Es ist nämlich, wenn man in den für \(r\) und \(l\) in \Go{or-1-s160}{§. 160} angenommenen Formen bloss die Glieder berücksichtigt, welche \(\lambda-\omega\) und \(\lambda-\omega'\) zu Argumenten haben:
\[\begin{aligned}\frac{r}{a}&=1-(e-m'eD_{0})\cos(\lambda-\omega)+m'e'E_{0}\cos(\lambda-\omega'), \\ l&=\lambda+(2e+m'eG_{0})\sin(\lambda-\omega)+m'e'H_{0}\sin(\lambda-\omega').\end{aligned} \tag{\emph{a}}\]

Setzt man nun
\NFolio{MB4}{275}\[\begin{aligned}(2e+m'eG_{0})\cos\omega+m'e'H_{0}\cos\omega'&=2e_{\prime}\cos\omega_{\prime}, \\ (2e+m'eG_{0})\sin\omega+m'e'H_{0}\sin\omega'&=2e_{\prime}\sin\omega_{\prime},\end{aligned} \tag{\emph{b}}\]
\[\begin{aligned}(e-m'eD_{0})\cos\omega-m'e'E_{0}\cos\omega'&=e_{\prime\prime}\cos\omega_{\prime\prime}, \\ (e-m'eD_{0})\sin\omega-m'e'E_{0}\sin\omega'&=e_{\prime\prime}\sin\omega_{\prime\prime},\end{aligned} \tag{\emph{c}}\]
wo \(e_{\prime}\) und \(\omega_{\prime}\), eben so wie \(e_{\prime\prime}\) und \(\omega_{\prime\prime}\), von \(e\) und \(\omega\) nur um Grössen von der Ordnung \(m'e\) oder \(m'e'\) verschieden sein werden, so wird
\[\begin{aligned}l&=\lambda+2e_{\prime}\sin(\lambda-\omega_{\prime}), \\ \frac{r}{a}&=1-e_{\prime\prime}\cos(\lambda-\omega_{\prime\prime}).\end{aligned} \tag{\emph{d}}\]

Zu den rein elliptischen Werthen von \(r\) und \(l\) Glieder mit den Argumenten \(\lambda-\omega\) und \(\lambda-\omega'\) hinzuzufügen, kommt daher darauf hinaus, die beiden Elemente \(e_{\prime}\) und \(\omega_{\prime}\), oder \(e_{\prime}\cos\omega_{\prime}\) und \(e_{\prime}\sin\omega_{\prime}\), mit denen man die Länge berechnet hat, um etwas geändert bei der Berechnung des Radius Vector anzunehmen. Die Theorie der Gravitation kann mithin nur diese beiden Aenderungen zu bestimmen lehren, und wir haben folglich, indem wir vier durch die Theorie zu ermittelnde Constanten \(D_{0}\), \(\ldots\) \(H_{0}\) einführten, zwei zu viel angenommen.

Die Aenderungen selbst ergeben sich aus (\emph{b}) und (\emph{c}):
\[\begin{aligned}e_{\prime\prime}\cos\omega_{\prime\prime}-e_{\prime}\cos\omega_{\prime}&=-m'e(D_{0}+\frac{1}{2}G_{0})\cos\omega-m'e'(E_{0}+\frac{1}{2}H_{0})\cos\omega', \\ e_{\prime\prime}\sin\omega_{\prime\prime}-e_{\prime}\sin\omega_{\prime}&=-m'e(D_{0}+\frac{1}{2}G_{0})\sin\omega-m'e'(E_{0}+\frac{1}{2}H_{0})\sin\omega',\end{aligned} \tag{\emph{e}}\]
worin, wegen der Vernachlässigung des Quadrates von \(m'\), statt \(e\) und \(\omega\) auch \(e_{\prime}\) und \(\omega_{\prime}\) oder \(e_{\prime\prime}\) und \(\omega_{\prime\prime}\) gesetzt werden können. In Uebereinstimmung mit \Go{or-eq-1092-5S}{(5*)} geht hieraus hervor, dass \(2D_{0}+G_{0}\) und \(2E_{0}+H_{0}\) die allein durch die Theorie bestimmbaren Constanten sind.

Für den astronomischen Zweck ist es am bequemsten, \(e_{\prime}\) und \(\omega_{\prime}\) als Elemente der Bahn anzunehmen und daher bei der Länge die Störungsglieder, deren Argumente \(\lambda-\omega\) und \(\lambda-\omega'\) sind, wegzulassen. Für den Radius Vector ist alsdann, wenn man \(e_{\prime\prime}\cos\omega_{\prime\prime}\) und \(e_{\prime\prime}\sin\omega_{\prime\prime}\) mittelst (\emph{e}) aus (\emph{d}) eliminirt:
\[\begin{aligned}\frac{r}{a}&=1-[e_{\prime}-m'e_{\prime}(D_{0}+\frac{1}{2}G_{0})]\cos(\lambda-\omega_{\prime}) \\ &\qquad+m'e'(E_{0}+\frac{1}{2}H_{0})\cos(\lambda-\omega'),\end{aligned}\]
ein Resultat, zu dem man auch unmittelbar gelangt, wenn man bei der Unbestimmtheit zwischen den vier Grössen \(D_{0}\), \(\ldots\) \(H_{0}\) die Coefficienten \(G_{0}\) und \(H_{0}\) in \Go{or-eq-1092-5S}{(5*)} und (\emph{a}) geradezu Null setzt.

\SecKey{1-s167}\NFolio{MB4}{276}§. 167. Eben so, wie beim Radius Vector und der Länge, wurde im vorigen Kapitel auch bei der Entwickelung der Störungen der Breite der Coefficient des Gliedes, für welches \(i=0\), und dessen Argument daher \(\lambda-\vartheta\) war, unendlich gross gefunden. Zur Beseitigung dieses der Natur der Sache widersprechenden Ergebnisses wollen wir, wie in dem ganz ähnlichen Falle beim Monde, annehmen, dass die mittlere Bahnebene des Planeten \(m\) nicht fest sei, sondern dass bei unveränderter Neigung derselben gegen die Bahn von \(m'\), ihre Knoten mit dieser Bahn sich gleichförmig an letzterer fortbewegen. Indem wir alsdann die Breite auf die Lage, welche die mittlere Bahn von \(m\) in der Epoche hat, beziehen, haben wir nach \Go{or-1-s138}{§. 138} zu dem für die Breite in \Go{or-1-s162}{§. 162} angenommenen Ausdrucke noch ein Glied von der Form
\[m'\iota Hnt\cos(\lambda-\vartheta)\]
hinzuzufügen, worin \(m'Hn\) die constante Geschwindigkeit der Knoten ausdrückt. Mit Weglassung der Störungsglieder, in denen \(i\) nicht Null ist, setzen wir demnach:
\[b=m'\iota Hnt\cos(\lambda-\vartheta)+m'\iota K_{0}\sin(\lambda-\vartheta).\]

Hieraus folgen für die Kraft \(U_{1}\) die zwei Ausdrücke (\Go{or-1-s162}{§. 162}):
\[\begin{aligned}U_{1}&=-b+\frac{1}{2}m'\iota a^{2}a'\mathrm{B}_{1}\sin(\lambda-\vartheta) \\ &=-m'\iota Hnt\cos(\lambda-\vartheta)+m'\iota(\frac{1}{2}a^{2}a'\mathrm{B}_{1}-K_{0})\sin(\lambda-\vartheta), \\ U_{1}&=\frac{ad^{2}b}{an^{2}dt^{2}}=-m'\iota Hnt\cos(\lambda-\vartheta)-m'\iota(2H+K_{0})\sin(\lambda-\vartheta).\end{aligned}\]

Damit nun dieselben identisch werden, haben wir nur
\[H=-\frac{1}{4}a^{2}a'\mathrm{B}_{1}\]
zu setzen, woraus die Geschwindigkeit der Knotenbewegung
\[m'Hn=-\frac{1}{4}m'na^{2}a'\mathrm{B}_{1}\]
folgt. Da, wie aus den in \Go{or-1-s154}{§. 154} entwickelten Reihen hervorgeht, \(\mathrm{B}_{1}\) für jedes Planetenpaar eine positive Grösse ist, so ist die Bewegung selbst rückgängig. --- Die Constante \(K_{0}\) bleibt --- aus demselben Grunde wie \(h_{1}\) in \Go{or-1-s138}{§. 138} --- unbestimmt und kann gleich Null gesetzt werden.

\SecKey{1-s168}§. 168. Obschon die Bahn von \(m\) ihre Neigung gegen die Bahn von \(m'\) nicht ändert, so wird doch, wegen des Rückwärtsgehens der Knoten der ersteren Bahn auf der letzteren, die Neigung der ersteren \NFolio{MB4}{277}gegen irgend eine andere feste Ebene veränderlich sein. Um dieses näher zu untersuchen, seien auf der Oberfläche der Himmelskugel \(P\) und \(P'\) (\Go{or-fig-MB4_277.43}{Fig. 43}) die Nordpole der Bahnen von \(m\) und \(m'\), also der Bogen \(PP'=\iota\) (vergl. \Go{or-1-s142}{§. 142}). Der Nordpol der festen Ebene oder des grössten Kreises, in welchem die Kugelfläche von dieser Ebene geschnitten wird, sei \(E\); er werde den Polen \(P\) und \(P'\) so nahe liegend angenommen, dass seine Abstände von ihnen mit \(PP'\) von gleicher Ordnung sind, und dass daher das sphärische Dreieck \(EPP'\) als ein ebenes betrachtet werden kann. Sei \(O\) der Punkt, von welchem an in dem festen Kreise die Längen gerechnet werden, \(O_{1}\) der Anfangspunkt der in der Bahn von \(m\) gezählten Längen und \(K\) der eine der beiden Knoten dieser Bahn auf dem festen Kreise. Nach der in \Go{or-1-s47}{§. 47} gemachten Bestimmung ist
\[O_{1}K=OK\]
zu nehmen; wegen der Kleinheit des Winkels \(OKO_{1}=EP\), und weil \(EOK=90^{\circ}\), wird \(O_{1}\) einerlei mit dem Durchschnitte von \(EO\) mit der Bahn von \(m\) sein.

\Figs{\OneFig{MB4_277.43}{43}}
Werden nun in Bezug auf die feste Ebene die Neigungen der Bahnen von \(m\) und \(m'\) gleich \(J\) und \(J'\), und die Längen ihrer aufsteigenden Knoten gleich \(\Theta\) und \(\Theta'\) gesetzt, so ist
\[EP=J,\quad EP'=J'\]
und (\Go{or-1-s142}{§. 142})
\[\begin{gathered}OEP=270^{\circ}+\Theta=\Theta-90^{\circ}, \\ OEP'=\Theta'-90^{\circ},\quad \text{so wie}\quad O_{1}PP'=\vartheta-90^{\circ}.\end{gathered}\]
Bezieht man daher \(P\) und \(P'\) auf ein in der Ebene \(EPP'\) gelegenes rechtwinkliges Coordinatensystem, dessen Anfangspunkt \(E\) ist, und dessen Abscissenaxe die Richtung \(EO\) hat, und nennt \(p\), \(q\) und \(p'\), \(q'\) ihre Coordinaten, so ist
\[p=J\cos(\Theta-90^{\circ}),\quad q=J\sin(\Theta-90^{\circ}),\]
d. i.
\[\begin{gathered}p=J\sin\Theta,\quad q=-J\cos\Theta, \\ \text{und eben so} \\ p'=J'\sin\Theta'\quad q'=-J'\cos\Theta'.\end{gathered} \tag{\emph{a}}\]

Da ferner \(PO_{1}\) als parallel mit \(EO\) betrachtet werden kann, so \NFolio{MB4}{278}sind die Projectionen von \(PP'\) auf die beiden Axen
\[p'-p=\iota\cos(\vartheta-90^{\circ}),\quad q'-q=\iota\sin(\vartheta-90^{\circ}),\]
d. i.
\[p'-p=\iota\sin\vartheta,\quad q'-q=-\iota\cos\vartheta. \tag{\emph{b}}\]

Die Frage ist nun nach den Aenderungen von \(J\) und \(\Theta\) oder \(p\) und \(q\), als den Elementen, wodurch die Lage der Bahn von \(m\) gegen die feste Ebene bestimmt wird, wenn, bei constant bleibender Neigung \(\iota\) der Bahn von \(m\) gegen die von \(m'\), erstere an letzterer um \(d\vartheta\) fortrückt. Es kommt aber, wenn man die Gleichungen (\emph{b}) nach \(p\), \(q\) und \(\vartheta\) differentiirt:
\[\begin{aligned}dp&=-\iota\cos\vartheta d\vartheta=(q'-q)d\vartheta, \\ dq&=-\iota\sin\vartheta d\vartheta=-(p'-p)d\vartheta,\end{aligned} \tag{\emph{c}}\]
und wenn man hierin für \(p\), \(q\) und \(p'\), \(q'\) und die Differentiale von \(p\), \(q\) ihre aus (\emph{a}) fliessenden Werthe substituirt:
\[\begin{aligned}dJ.\sin\Theta+Jd\Theta.\cos\Theta&=(J\cos\Theta-J'\cos\Theta')d\vartheta, \\ -dJ.\cos\Theta+Jd\Theta.\sin\Theta&=(J\sin\Theta-J'\sin\Theta')d\vartheta.\end{aligned}\]

Hieraus erhält man
\[\begin{aligned}dJ&=-J'd\vartheta.\sin(\Theta-\Theta'), \\ Jd\Theta&=Jd\vartheta-J'd\vartheta.\cos(\Theta-\Theta'),\end{aligned}\]
und damit die Geschwindigkeiten \(\frac{dJ}{dt}\) und \(\frac{d\Theta}{dt}\), mit denen sich \(J\) und \(\Theta\) ändern, wenn man diese Gleichungen noch mit \(dt\) dividirt und für \(\frac{d\vartheta}{dt}\) seinen in \Go{or-1-s167}{§. 167} gefundenen Werth
\[\frac{d\vartheta}{dt}=-\frac{1}{4}m'na^{2}a'\mathrm{B}_{1}\]
setzt.

\SecKey{1-s169}§. 169. Die in den \Go{or-1-s165}{§§. 165} und \Go{or-1-s168}{168} erhaltenen Aenderungen, welche die Elemente \(e\), \(\omega\), \(J\) und \(\Theta\) durch \(m'\) erleiden, nennt man wegen der Langsamkeit, mit der sie vor sich gehen, \Sp{Säcularstörungen}. Ihr charakteristisches Merkmal besteht darin, dass sie bloss von den Elementen der Bahnen von \(m\) und \(m'\) abhängen, nicht aber von den Oertern dieser Planeten in ihren Bahnen, wie dies bei den in den beiden vorigen Kapiteln entwickelten Störungen der Fall war, als welche so oft zu denselben Werthen zurückkehren, als die beiden Planeten wieder dieselbe Stellung gegen einander, oder auch gegen ihre Perihelien und Knoten, einnehmen, und die deshalb \NFolio{MB4}{279}\Sp{periodische Störungen} genannt werden (\Go{or-1-s109}{§. 109}). Während diese letzteren nur von kurzer Dauer und vorübergehender Wirkung sind, werden durch die säcularen Störungen die Elemente selbst und damit die Gestalt der Bahnen und ihre Lage im Raume allmählich geändert. Allerdings sind, streng genommen, auch die Säcularstörungen von periodischer Natur; allein ihre Perioden umfassen nicht selten Zehntausende, ja Hunderttausende von Jahren, und ihre Wirkungen können daher auf lange hinaus der Zeit proportional angesehen und nach den in \Go{or-1-s165}{§§. 165} und \Go{or-1-s168}{168} erhaltenen Formeln berechnet werden.

Was die beiden noch übrigen Elemente \(a\) und \(\varepsilon\) betrifft, so sind nach denselben Schlüssen, wie bei der Mondstheorie (\Go{or-1-s144}{§§. 144} und \Go{or-1-s147}{147}), so lange wenigstens die Quadrate und höheren Potenzen der Excentricitäten und der Massen unberücksichtigt bleiben, die Säcularstörungen von \(a\) und \(\varepsilon\) Null. Indessen kann die nach \Go{or-1-s158}{§. 158} zu \(a\) zu setzende Constante
\[\frac{1}{2}m'aC_{0}=-\frac{1}{6}m'a^{3}\frac{\partial A_{0}}{\partial a}\]
ganz oder zum Theil in eine säculare Störung des Elementes \(\varepsilon\) verwandelt werden. Da nämlich
\[\lambda=nt+\varepsilon=n_{1}t+\varepsilon+(n-n_{1})t,\]
so ist es einerlei, ob \(n\) zur mittleren Bewegung und \(\varepsilon\) constant, oder ob \(n_{1}\) zur mittleren Bewegung genommen, und dem Elemente \(\varepsilon\) der der Zeit proportionale Zusatz \((n-n_{1})t\) gegeben wird. Verwandelt man aber \(n\) in \(n_{1}\), und bedeutet \(a_{1}\) die zu \(n_{1}\) gehörende mittlere Entfernung, ist also
\[a_{1}^{3}n_{1}^{2}=a^{3}n^{2}=K(M+m),\]
so ist, wenn man \(n-n_{1}\) und \(a-a_{1}\) als kleine Grössen von der Ordnung \(m'\) betrachtet:
\[3n_{1}(a-a_{1})+2a_{1}(n-n_{1})=0,\]
folglich, wenn man
\[n-n_{1}=-3m'n_{1}g\]
setzt:
\[a-a_{1}=2m'a_{1}g.\]
Die durch
\[r=a+\frac{1}{2}m'aC_{0}\text{ und }l=nt+\varepsilon\]
ausgedrückte Bewegung ist daher identisch mit der durch
\[r=a_{1}+2m'ga_{1}+\frac{1}{2}m'a_{1}C_{0}\text{ und }l=n_{1}t+\varepsilon-3m'gn_{1}t\]
ausgedrückten, wo \(g\) eine willkürliche Zahl ist, nach deren Bestimmung \NFolio{MB4}{280}sich der Werth von \(a_{1}\) richtet. Setzt man sie \(=-\frac{1}{4}C_{0}\), so wird
\[r=a_{1}\text{ und }l=n_{1}t+\varepsilon+\frac{3}{4}m'C_{0}n_{1}t,\]
wobei das letzte Glied von \(l\) als die säculare Aenderung von \(\varepsilon\) betrachtet werden kann.

\SecKey{1-s170}§. 170. Wie schon bemerkt worden, lassen sich die Geschwindigkeiten, mit denen sich die Elemente \(e\), \(\omega\), \(J\) und \(\Theta\) ändern, als constant, wenigstens auf lange Zeit hinaus, ansehen. Da aber in den Ausdrücken für diese Geschwindigkeiten die sich ändernden Elemente selbst und ausserdem noch die Elemente des störenden Planeten \(m'\) vorkommen, welche letztere durch Einwirkung von \(m\) auf \(m'\) gleichfalls säculare Aenderungen erleiden, so werden auch die Geschwindigkeiten mit der Zeit andere und andere Werthe erhalten. Am leichtesten lässt sich diese zusammengesetzte Wirkung bei den Elementen \(J\) und \(\Theta\) übersehen.

Sind, wie in \Go{or-1-s168}{§. 168}, \(P\) und \(P'\) (\Go{or-fig-MB4_280.44}{Fig. 44}) die Nordpole der Bahnen von \(m\) und \(m'\), so ist nach \Go{or-1-s167}{§. 167} die Neigung \(PP'=\iota\) constant, und die Knoten der Bahn von \(m\) gehen auf der von \(m'\) mit der constanten Geschwindigkeit \(\frac{1}{4}m'na^{2}a'\mathrm{B}_{1}\), welche \(C\) heisse, rückwärts, so dass, wenn \(Q\) den Ort von \(P\) am Ende des nächstfolgenden Zeitelements \(dt\) vorstellt, \(PQ\) auf \(PP'\) normal und der Winkel
\[PP'Q=Cdt\]
ist. Bliebe demnach die Lage der Bahnebene von \(m'\), und damit \(P'\), unverändert, so würde \(P\) mit der Winkelgeschwindigkeit \(C\) rückwärts einen Kreis beschreiben, dessen Mittelpunkt \(P'\) wäre. Allein wegen der Störung, welche \(m'\) durch \(m\) erleidet, bewegt sich auch \(P'\) um \(P\) rückwärts mit einer Winkelgeschwindigkeit \(C'\), die aus \(C\) durch Vertauschung der Elemente von \(m\) und \(m'\) sich ergiebt und daher gleich \(\frac{1}{4}mn'a'^{2}a\mathrm{B}_{1}\) ist, weil \(\mathrm{B}_{1}\), als der Coefficient eines Gliedes in der nach den Cosinus der Vielfachen von \(u\) entwickelten Function \(U^{-\frac{3}{2}}\) (\Go{or-1-s157}{§. 157}), eben so wie \(U\) selbst, von \(a\) und \(a'\) auf gleiche Weise abhängen muss. \(P'\) rückt daher normal auf \(PP'\) während des nächsten Zeittheilchens \(dt\) um eine Linie \(P'Q'\) fort, so dass der Winkel
\[P'PQ'=C'dt\]
ist.

\Figs{\OneFig{MB4_280.44}{44}}
\NFolio{MB4}{281}Hiernach kann man sich die beiden Pole aus ihrer ersten Lage \(P\), \(P'\) in die nachherige \(Q\), \(Q'\) dadurch gekommen denken, dass sich die Linie \(PP'\) um ihren Durchschnitt \(N\) mit \(QQ'\) gedreht hat. Weil \(Q\) und \(Q'\) auf entgegengesetzten Seiten von \(PP'\) liegen, so fällt \(N\) zwischen \(P\) und \(P'\), und dieses so, dass
\[PN:NP'=PQ:P'Q'=C:C'=m'na:mn'a'=m'\sqrt{a'}:m\sqrt{a},\]
weil, bei der Vernachlässigung der Planetenmassen gegen die Sonnenmasse, \(n^{2}a^{3}=n'^{2}a'^{3}\) (\Go{or-1-s65}{§. 65}) und daher
\[na:n'a'=\sqrt{a'}:\sqrt{a}\]
ist; der Drehungswinkel aber ist
\[PNQ=PP'Q+P'QQ'=(C+C')dt.\]

Dieselbe Betrachtung lässt sich nun für jedes folgende \(dt\) wiederholen, und wir gewinnen damit das merkwürdige Resultat,

\emph{dass die Pole der Bahnen von \(m\) und \(m'\) mit gleichen Winkelgeschwindigkeiten, \(=C+C'\), Kreise rückwärts um einen ruhenden Punkt \(N\) beschreiben, von welchem sie nach entgegengesetzten Seiten in Entfernungen abstehen, die sich wie \(C\) und \(C'\), d. i. umgekehrt wie die Producte aus den Massen in die Quadratwurzeln der grossen Axen, verhalten;}

\noindent oder mit anderen Worten:

\emph{dass sich die gemeinschaftliche Knotenlinie beider Bahnen mit der Winkelgeschwindigkeit \(C+C'\) rückwärts in einer ruhenden Ebene (deren Pol \(N\) ist) dreht, mit welcher die beiden Bahnen nach entgegengesetzten Seiten hin unveränderliche, in dem Verhältnisse von \(C\) zu \(C'\) stehende Winkel machen.}

\SecKey{1-s171}§. 171. \Sp{Zusätze}. \emph{a}) Sei \(E\), wie in \Go{or-1-s168}{§. 168}, ein von \(P\) und \(P'\) in geringer Entfernung liegender fester Punkt der Himmelskugel, auf welchen die Bewegungen von \(P\) und \(P'\) bezogen werden, und
\[EP=J,\quad EP'=J'.\]
Nach einem bekannten Satze der Geometrie hat man:
\[NP'.EP^{2}+PN.EP'^{2}=PP'.EN^{2}+PP'.PN.NP'.\]

Weil auf der rechten Seite dieser Gleichung, infolge der Kreisbewegungen von \(P\) und \(P'\) um den festen Punkt \(N\), sich bloss constante Grössen vorfinden, so muss auch die linke Seite constant sein. Berücksichtigen wir daher noch, dass die constanten Linien \(NP'\) und \(PN\) in dem Verhältnisse
\[C':C=m\sqrt{a}:m'\sqrt{a'}\] \NFolio{MB4}{282}stehen, so ergiebt sich folgende zwischen den Neigungen \(J\) und \(J'\) bestehende merkwürdige Relation:
\[m\sqrt{a}.J^{2}+m'\sqrt{a'}.J'^{2}=\text{ einer beständigen Grösse.}\]

\emph{Die Neigungen \(J\) und \(J'\) können hiernach nicht über gewisse Grenzen wachsen, und wenn die eine abnimmt, muss die andere zunehmen}, --- welches beides aber auch schon aus den Kreisbewegungen von \(P\) und \(P'\) folgt.

\emph{b}) \emph{Die ruhende Ebene, welche \(N\) zum Pole hat, ist die unveränderliche Ebene des Systems der drei Körper \(M\) (Sonne), \(m\) und \(m'\).} Denn bedeuten \(F\), \(F'\) und \(f\) die Flächengeschwindigkeiten der Radien \(Mm\), \(Mm'\) und \(mm'\), wenn man bei unveränderter relativer Bewegung je zweier zu einem Radius gehörender Körper den einen ruhend annimmt, so wird die unveränderliche Ebene ihrer Lage nach durch Zusammensetzung der Flächen \(M.m.F\), \(M.m'.F'\) und \(m.m'.f\) gefunden (\Go{or-1-s90}{§. 90}), oder --- weil es hier nur auf das gegenseitige Verhältniss dieser Flächen ankommt, und die dritte gegen die zwei ersten fast verschwindet --- durch Zusammensetzung der zwei Flächen \(m.F\) und \(m'.F'\). Die Axe der unveränderlichen Ebene wird folglich gefunden, wenn man zwei auf den Flächen \(F\) und \(F'\) perpendikulare Linien, die sich wie \(m.F\) und \(m'.F'\) verhalten, zusammensetzt (\Go{or-1-s87}{§. 87}).

Nun sind \(P\) und \(P'\) ersichtlich die Pole der Flächen \(F\) und \(F'\). Heisst daher \(Z\) das Centrum der Himmelskugel, so haben die zwei zusammenzusetzenden Linien die Richtungen \(ZP\) und \(ZP'\). Die durch \(Z\) gelegte Axe der unveränderlichen Ebene muss folglich mit \(ZP\) und \(ZP'\) in einer Ebene liegen, und die Sinus der Winkel der Axe mit \(ZP\) und \(ZP'\), oder auch die Winkel selbst, wegen der Kleinheit von \(PP'\), müssen sich --- eben so wie bei zwei zusammenzusetzenden Kräften --- wie \(m'.F'\) und \(m.F\) verhalten. Es ist aber
\[F=\frac{1}{2}na^{2},\quad F'=\frac{1}{2}n'a'^{2}\]
(\Go{or-1-s127}{§. 127}, \emph{b}) und daher
\[\begin{gathered}m'F':mF=m'n'a'^{2}:mna^{2}=m'\sqrt{a'}:m\sqrt{a} \\ =C:C'=PN:NP'.\end{gathered}\]
Mithin ist \(N\) selbst der Pol der unveränderlichen Ebene.

\SecKey{1-s172}§. 172. Das in \Go{or-1-s170}{§. 170} durch geometrische Betrachtung erhaltene Resultat lässt sich ohne Schwierigkeit auch durch Analysis finden. --- Man hat für die Bewegung des Pols \(P\) oder \((p, q)\) die Gleichungen (\emph{c}) in \Go{or-1-s168}{§. 168}, oder wenn man \(-Cdt\) statt \(d\vartheta\) schreibt:
\NFolio{MB4}{283}\[\EqKey{or-eq-1122-alpha}dp=-(q'-q)Cdt,\quad dq=(p'-p)Cdt; \tag{\(\alpha\)}\]
und eben so für die Bewegung des Pols \(P'\) oder \((p', q')\), wenn man in \Go{or-eq-1122-alpha}{(\(\alpha\))} die auf \(m\) und \(m'\) bezüglichen Grössen mit einander verwechselt:
\[\EqKey{or-eq-1122-beta}dp'=(q'-q)C'dt,\quad dq'=-(p'-p)C'dt. \tag{\(\beta\)}\]

Aus diesen vier Gleichungen folgt:
\[C'dp+Cdp'=0,\quad C'dq+Cdq'=0.\]
Setzt man daher:
\[\EqKey{or-eq-1123-gamma}C'p+Cp'=(C+C')p_{1},\quad C'q+Cq'=(C+C')q_{1}, \tag{\(\gamma\)}\]
so sind \(dp_{1}\) und \(dq_{1}\) gleich Null, also \(p_{1}\) und \(q_{1}\) constant.

Ferner fliesst aus \Go{or-eq-1122-alpha}{(\(\alpha\))} und \Go{or-eq-1122-beta}{(\(\beta\))}:
\[\EqKey{or-eq-1124-delta}\begin{aligned}dp'-dp&=(q'-q)(C+C')dt, \\ dq'-dq&=-(p'-p)(C+C')dt,\end{aligned} \tag{\(\delta\)}\]
folglich
\[\begin{aligned}&(p'-p)d(p'-p)+(q'-q)d(q'-q)= \\ &=\frac{1}{2}d[(p'-p)^{2}+(q'-q)^{2}]=\frac{1}{2}d.PP'^{2}=0.\end{aligned}\]

Mithin bleibt \(PP'\) oder \(\iota\) constant, und es wird folglich, wenn man
\[\EqKey{or-eq-1125-varepsilon}p'-p=\iota\cos\varphi,\quad \text{also}\quad q'-q=\iota\sin\varphi \tag{\(\varepsilon\)}\]
setzt:
\[dp'-dp=-\iota\sin\varphi d\varphi,\quad dq'-dq=\iota\cos\varphi d\varphi.\]

Hiermit geht die eine, wie die andere, der beiden Gleichungen \Go{or-eq-1124-delta}{(\(\delta\))} über in
\[d\varphi=-(C+C')dt,\]
und man kann daher
\[\EqKey{or-eq-1126-deltaP}\varphi=-(C+C')t+D \tag{\(\delta'\)}\]
setzen, wo \(D\) einen constanten Winkel bedeutet.

Es folgt aber aus \Go{or-eq-1125-varepsilon}{(\(\varepsilon\))} in Verbindung mit \Go{or-eq-1123-gamma}{(\(\gamma\))}:
\[\EqKey{or-eq-1127-zeta}\begin{aligned}p&=p_{1}-\frac{C}{C+C'}\iota\cos\varphi,&\quad p'&=p_{1}+\frac{C'}{C+C'}\iota\cos\varphi, \\ q&=q_{1}-\frac{C}{C+C'}\iota\sin\varphi,&\quad q'&=q_{1}+\frac{C'}{C+C'}\iota\sin\varphi,\end{aligned} \tag{\(\zeta\)}\]
worin noch für \(\varphi\) sein Werth aus \Go{or-eq-1126-deltaP}{(\(\delta'\))} zu substituiren ist.

Uebereinstimmend mit \Go{or-1-s170}{§. 170} beschreiben demnach die Pole \((p, q)\) und \((p', q')\), oder \(P\) und \(P'\), um den ruhenden und immer zwischen ihnen liegenden Pol \((p_{1}, q_{1})\) oder \(N\), Kreise mit den Halbmessern \NFolio{MB4}{284}\(\frac{C}{C+C'}\iota\) und \(\frac{C'}{C+C'}\iota\) mit der gemeinschaftlichen constanten Winkelgeschwindigkeit \(-(C+C')\). Zugleich sieht man, wie mittelst der letzteren Formeln die Oerter von \(P\) und \(P'\) für jede Zeit \(t\) durch die sechs Constanten \(C\), \(C'\), \(p_{1}\), \(q_{1}\), \(\iota\), \(D\) bestimmt werden können, von denen die vier letzteren aus den Oertern, welche \(P\) und \(P'\) in der Epoche einnehmen, sich immer leicht finden lassen.

\SecKey{1-s173}§. 173. Um von den zuletzt erhaltenen Formeln eine Anwendung zu zeigen, wollen wir nach ihnen die Säcularbewegungen der Pole der Bahnen des Jupiter und des Saturn zu berechnen suchen. Es sind diese beiden Planeten die bei weitem massenreichsten in unserem System. Die Störungen, welche sie von den übrigen Planeten erleiden, sind daher nur unbedeutend gegen diejenigen, welche sie auf einander ausüben, und man wird folglich ihre Bewegungen schon nahe richtig erhalten, wenn man bloss ihre gegenseitigen Störungen in Rechnung nimmt.

Beziehen sich die Buchstaben ohne Accent auf den Jupiter und die accentuirten auf den Saturn, so ist
\[m=\frac{1}{1053\cdot9},\quad m'=\frac{1}{3500\cdot2}.\]
Ferner ist nach der \emph{Mécan. cél.} Tom. III, pag. 82:
\[\begin{gathered}(a'^{2}-2aa'\cos u+a^{2})^{-\frac{3}{2}}= \\ =\frac{1}{a'^{3}}(2\cdot179193+3\cdot185493\cos u+2\cdot082131\cos 2u+\ldots),\end{gathered}\]
also, wenn man \(a'\) zur Längeneinheit nimmt:
\[\frac{1}{2}\mathrm{B}_{0}=2\cdot179193,\quad \mathrm{B}_{1}=3\cdot185493,\quad \mathrm{B}_{2}=2\cdot082131.\]
Sodann ist a. a. O. pag. 81
\[\frac{a}{a'}=a=0\cdot54531725,\]
und pag. 64 die jährlichen Bewegungen in Decimalsecunden:
\[n=337210''78,\quad n'=135792''34.\]

Hiermit findet sich
\[\begin{gathered}C=\frac{1}{4}m'na^{2}\mathrm{B}_{1}=22''816,\quad C'=\frac{1}{4}mn'a\mathrm{B}_{1}=55''955, \\ C+C'=78\cdot771\text{ Dec. sec. }=25\cdot522\text{ Sex. sec.},\end{gathered}\]
und damit die Umlaufszeit der Pole \(P\) und \(P'\) um \(N\), oder die Umlaufszeit \NFolio{MB4}{285}der gemeinsamen Knotenlinie beider Bahnen in der unveränderlichen Ebene,
\[=\frac{400.100.100}{78\cdot771}=50780\text{ Jahren.}\]

Nun waren den 1. Januar 1800 die Neigungen beider Bahnen gegen die Ekliptik in Sexagesimalmaass
\[J=1^{\circ}\,18'\,51''6,\quad J'=2^{\circ}\,29'\,35''9,\]
und die Längen ihrer aufsteigenden Knoten in derselben
\[\Theta=98^{\circ}\,25'\,45'',\quad \Theta'=111^{\circ}\,56'\,7''.\]

Hieraus folgen für jenen Zeitpunkt, als Epoche, die rechtwinkligen Coordinaten von \(P\) und \(P'\), wenn der Pol der Ekliptik und der Frühlingsnachtgleichenpunkt in der Epoche zu den Punkten \(E\) und \(O\) genommen werden (\Go{or-1-s168}{§. 168}):
\[\begin{aligned}p=J\sin\Theta&=4680''5,&\quad q=-J\cos\Theta&=693''6, \\ p'&=8326\cdot1,&\quad q'&=3353\cdot1,\end{aligned}\]
und damit nach \Go{or-eq-1125-varepsilon}{(\(\varepsilon\))} für die Epoche, als wo \(\varphi=D\) ist:
\[\begin{aligned}\iota\cos D&=p'-p=3645''6, \\ \iota\sin D&=q'-q=2659\cdot5,\end{aligned}\]
woraus die Constanten
\[D=36^{\circ}\,6'\,40''\]
und
\[\iota=4512''6=1^{\circ}\,15'\,12''6\]
hervorgehen.

Weiter folgen hieraus die Halbmesser
\[\begin{aligned}NP&=\frac{C}{C+C'}\cdot\iota=1307''0=21'\,47''0, \\ NP'&=\frac{C'}{C+C'}\cdot\iota=3205\cdot5=53\,25\cdot5,\end{aligned}\]
und nach \Go{or-eq-1127-zeta}{(\(\zeta\))} die Coordinaten von \(N\):
\[\begin{aligned}p_{1}&=p+NP.\cos D=5736''4, \\ q_{1}&=q+NP.\sin D=1463\cdot9.\end{aligned}\]

Die Coordinaten von \(P\) und \(P'\) nach \(t\) seit 1800 verflossenen Jahren sind alsdann nach \Go{or-eq-1127-zeta}{(\(\zeta\))}:
\[\begin{aligned}p&=5736''4-1307''0\cos\varphi, \\ q&=1463\cdot9-1307\cdot0\sin\varphi, \\ p'&=5736\cdot4+3205\cdot5\cos\varphi, \\ q'&=1463\cdot9+3205\cdot5\sin\varphi,\end{aligned}\] \NFolio{MB4}{286}wo
\[\varphi=36^{\circ}\,6'\,40''-25''522t.\]

\Sp{Zusätze}. \emph{a}) Werden von der Ebene, deren Pol \(N\) ist, oder der unveränderlichen Ebene des Systems von Sonne, Jupiter und Saturn, die Neigung und die Knotenlänge rücksichtlich der Ekliptik mit \(J_{1}\) und \(\Theta_{1}\) bezeichnet, so hat man
\[J_{1}\sin\Theta_{1}=p_{1},\quad J_{1}\cos\Theta_{1}=-q_{1},\]
woraus sich mit den obigen Werthen von \(p_{1}\) und \(q_{1}\)
\[J_{1}=EN=1^{\circ}\,38'\,40''2\text{ und }\Theta_{1}=104^{\circ}\,18'\,58''\]
finden, --- Bestimmungen, welche von den in \Go{or-1-s89}{§. 89} für die unveränderliche Ebene aller Körper unseres Sonnensystems angegebenen Bestimmungen, wegen der überwiegenden Massen des Jupiter und Saturn, nicht sehr abweichen.

\emph{b}) Die grösste und die kleinste Neigung gegen die Ekliptik ist
\[\begin{aligned}\text{für Jupiter: }EN\pm NP&=2^{\circ}\,0'\,27''&\text{ und }&1^{\circ}\,16'\,53'', \\ \text{für Saturn: }EN\pm NP'&=2\,32\,6&\text{ und }&0\,45\,15.\end{aligned}\]

Ist die Neigung der einen Bahn am grössten, so ist die der anderen am kleinsten. Die Linie \(PP'\) geht alsdann verlängert durch \(E\), und die Knoten beider Bahnen fallen zusammen.

\SecKey{1-s174}§. 174. Einer ähnlichen Analysis, wie in \Go{or-1-s172}{§. 172}, wollen wir jetzt auch die Säcularänderungen der Excentricitäten und der Perihelien von \(m\) und \(m'\), oder der durch sie bestimmten Grössen \(f\), \(g\), \(f'\), \(g'\), unterwerfen.

In \Go{or-1-s164}{§. 164}, \Go{or-eq-1085-3}{(3)} haben wir gefunden:
\[2f_{1}=-m'Dg-m'Eg',\quad 2g_{1}=m'Df+m'Ef',\]
d. i. (\Go{or-1-s165}{§. 165})
\[\begin{aligned}df&=-\frac{1}{4}m'a^{2}a'n(\mathrm{B}_{1}g-\mathrm{B}_{2}g')dt, \\ dg&=\frac{1}{4}m'a^{2}a'n(\mathrm{B}_{1}f-\mathrm{B}_{2}f')dt;\end{aligned}\]
und eben so ist für die durch \(m\) erzeugten Säcularänderungen von \(f'\) und \(g'\), weil \(\mathrm{B}_{2}\) sowohl als \(\mathrm{B}_{1}\) eine symmetrische Function von \(a\) und \(a'\) ist,
\[\begin{aligned}df'&=-\frac{1}{4}ma'^{2}an'(\mathrm{B}_{1}g'-\mathrm{B}_{2}g)dt, \\ dg'&=\frac{1}{4}ma'^{2}an'(\mathrm{B}_{1}f'-\mathrm{B}_{2}f)dt;\end{aligned}\]
oder, wenn wir zur Abkürzung die Constanten
\NFolio{MB4}{287}\[\begin{aligned}\frac{1}{4}m'a^{2}a'n\mathrm{B}_{1}&=Gbh,&\quad \frac{1}{4}m'a^{2}a'n\mathrm{B}_{2}&=Gh, \\ \frac{1}{4}ma'^{2}an'\mathrm{B}_{1}&=Gb,&\quad \frac{1}{4}ma'^{2}an'\mathrm{B}_{2}&=G,\end{aligned}\]
wo daher
\[\EqKey{or-eq-1140-alpha}b=\frac{\mathrm{B}_{1}}{\mathrm{B}_{2}}\text{ und }h=\frac{m'an}{ma'n'}=\frac{m'\sqrt{a'}}{m\sqrt{a}} \tag{\(\alpha\)}\]
ist, setzen:
\[\begin{aligned}df&=-Gh(bg-g')dt,&\quad df'&=-G(bg'-g)dt, \\ dg&=Gh(bf-f')dt,&\quad dg'&=G(bf'-f)dt.\end{aligned}\]

Es folgt hieraus:
\[\begin{aligned}df+idf'&=-Gg(bh-i)dt+Gg'(h-bi)dt, \\ dg+idg'&=Gf(bh-i)dt-Gf'(h-bi)dt.\end{aligned}\]
Man setze nun
\[\EqKey{or-eq-1141-beta}G(bh-i)=H\text{ und }G(h-bi)=-Hi, \tag{\(\beta\)}\]
durch welche zwei Gleichungen die vorhin unbestimmt gelassene Grösse \(i\) und überdies \(H\) bestimmt werden. Man erhält damit
\[\EqKey{or-eq-1141-gamma}\begin{aligned}df+idf'&=-H(g+ig')dt, \\ dg+idg'&=H(f+if')dt,\end{aligned} \tag{\(\gamma\)}\]
zwei Gleichungen, aus denen sich ähnlicher Weise, wie aus den ähnlich geformten Gleichungen \Go{or-eq-1124-delta}{(\(\delta\))} in \Go{or-1-s172}{§. 172}, die Lösung des Problems ergeben wird.

Es folgt aber aus \Go{or-eq-1141-beta}{(\(\beta\))} nach Elimination von \(H\):
\[\EqKey{or-eq-1142-delta}i^{2}+b(1-h)i-h=0. \tag{\(\delta\)}\]

Dieser Gleichung zufolge hat \(i\) \Sp{zwei} durch die Constanten \(b\) und \(h\) bestimmte Werthe, welche man \(i_{1}\) und \(i_{2}\) nenne; die ihnen zugehörigen Werthe von \(H\) seien
\[H_{1}=G(bh-i_{1})\text{ und }H_{2}=G(bh-i_{2}).\]
Indem man nun den ersten dieser zwei Werthe von \(i\) in den Gleichungen \Go{or-eq-1141-gamma}{(\(\gamma\))} einführt und
\[f+i_{1}f'=x,\quad g+i_{1}g'=y\]
setzt, kommt:
\[\EqKey{or-eq-1143-varepsilon}dx=-H_{1}ydt,\quad dy=H_{1}xdt, \tag{\(\varepsilon\)}\]
folglich
\[xdx+ydy=\frac{1}{2}d(x^{2}+y^{2})=0.\]
Mithin ist \(x^{2}+y^{2}\) eine Constante, welche man gleich \(l_{1}^{2}\), und hiernach
\NFolio{MB4}{288}\[x=l_{1}\cos\psi_{1},\quad y=l_{1}\sin\psi_{1}\]
setze, woraus
\[dx=-yd\psi_{1},\quad dy=xd\psi_{1}\]
folgt. Die Substitution hiervon in der einen oder anderen der Gleichungen \Go{or-eq-1143-varepsilon}{(\(\varepsilon\))} giebt
\[d\psi_{1}=H_{1}dt\text{ und damit }\psi_{1}=H_{1}t+L_{1},\]
wo \(L_{1}\) den Werth von \(\psi_{1}\) für \(t=0\) bezeichnet. Es ist demnach
\[\begin{aligned}f+i_{1}f'&=x=l_{1}\cos\psi_{1}=l_{1}\cos(H_{1}t+L_{1}), \\ g+i_{1}g'&=y=l_{1}\sin\psi_{1}=l_{1}\sin(H_{1}t+L_{1}).\end{aligned} \tag{\(\zeta_{1}\)}\]

Auf gleiche Weise erhält man aus \Go{or-eq-1141-gamma}{(\(\gamma\))} mit Anwendung des zweiten aus \Go{or-eq-1142-delta}{(\(\delta\))} fliessenden Werthes von \(i\):
\[\begin{aligned}f+i_{2}f'&=l_{2}\cos(H_{2}t+L_{2}), \\ g+i_{2}g'&=l_{2}\sin(H_{2}t+L_{2}),\end{aligned} \tag{\(\zeta_{2}\)}\]
wo \(l_{2}\) und \(L_{2}\), eben so wie \(l_{1}\) und \(L_{1}\), Constanten sind, die man aus den Werthen von \(f\), \(f'\), \(g\), \(g'\), wie solche zu einer gewissen Zeit stattfinden, zu bestimmen hat. Bezeichnet man nämlich diese Werthe für \(t=0\) mit \(f_{0}\), \(f_{0}'\), .., so ist
\[\EqKey{or-eq-1144-eta}\begin{aligned}f_{0}+i_{1}f_{0}'&=l_{1}\cos L_{1},&\quad f_{0}+i_{2}f_{0}'&=l_{2}\cos L_{2}, \\ g_{0}+i_{1}g_{0}'&=l_{1}\sin L_{1},&\quad g_{0}+i_{2}g_{0}'&=l_{2}\sin L_{2},\end{aligned} \tag{\(\eta\)}\]
woraus sich \(l_{1}\), \(\ldots\) \(L_{2}\) auf bekannte Weise finden lassen. Die Werthe von \(f\), \(\ldots\) \(g'\) zur Zeit \(t\) ergeben sich alsdann durch die Verbindung von (\(\zeta_{1}\)) mit (\(\zeta_{2}\)) und sind hiernach, wenn man, so wie
\[H_{1}t+L_{1}=\psi_{1},\quad \text{auch noch}\quad H_{2}t+L_{2}=\psi_{2},\]
und die Constanten
\[\frac{l_{1}}{i_{2}-i_{1}}=k_{1},\quad \frac{l_{2}}{i_{2}-i_{1}}=k_{2}\]
setzt:
\[\EqKey{or-eq-1144-vartheta}\begin{aligned}f&=i_{2}k_{1}\cos\psi_{1}-i_{1}k_{2}\cos\psi_{2}, \\ g&=i_{2}k_{1}\sin\psi_{1}-i_{1}k_{2}\sin\psi_{2}, \\ f'&=-k_{1}\cos\psi_{1}+k_{2}\cos\psi_{2}, \\ g'&=-k_{1}\sin\psi_{1}+k_{2}\sin\psi_{2}.\end{aligned} \tag{\(\vartheta\)}\]

\SecKey{1-s175}§. 175. Berechnen wir nach diesen Formeln die Säcularstörungen, welche Jupiter und Saturn gegenseitig auf ihre Perihelien und Excentricitäten ausüben.

Mit den in \Go{or-1-s173}{§. 173} für \(m\), \(m'\), \(a\), \(a'=1\), \(n\), \(n'\), \(\mathrm{B}_{1}\), \(\mathrm{B}_{2}\) angegebenen Werthen findet sich
\NFolio{MB4}{289}\[b=\frac{\mathrm{B}_{1}}{\mathrm{B}_{2}}=1\cdot52993,\quad h=\frac{m'}{m\sqrt{a}}=0\cdot40776,\]
und damit die Gleichung \Go{or-eq-1142-delta}{(\(\delta\))}
\[i^{2}+0\cdot90609i-0\cdot40776=0,\]
woraus
\[i_{1}=0\cdot32990,\quad i_{2}=-1\cdot23598\]
folgt.

Ferner erhält man in Sexagesimalsecunden
\[\begin{aligned}\log G&=\log\frac{1}{4}man'\mathrm{B}_{2}=1\cdot07371, \\ H_{1}&=Gbh-Gi_{1}=3''483, \\ H_{2}&=Gbh-Gi_{2}=22''038.\end{aligned}\]
Nun war am \(1\). Januar \(1800\)
\[\begin{aligned}e&=0\cdot048162,&\quad \omega&=11^{\circ}\,7'\,38'', \\ e'&=0\cdot056150,&\quad \omega'&=89\,8\,20,\end{aligned}\]
folglich
\[\begin{aligned}f_{0}=e\cos\omega&=0\cdot047257,&\quad g_{0}=e\sin\omega&=0\cdot009295, \\ \log f_{0}'&=6\cdot92627-10,&\quad \log g_{0}'&=8\cdot74930-10,\end{aligned}\]
und daher nach \Go{or-eq-1144-eta}{(\(\eta\))}
\[\begin{aligned}l_{1}\cos L_{1}&=0\cdot047535,&\quad l_{2}\cos L_{2}&=0\cdot046214, \\ l_{1}\sin L_{1}&=0\cdot027817,&\quad l_{2}\sin L_{2}&=-0\cdot060097.\end{aligned}\]

Hieraus folgt
\[\begin{gathered}\begin{aligned}L_{1}&=30^{\circ}\,20'\,10'',&\quad \log l_{1}&=8\cdot74096-10, \\ L_{2}&=307\,33\,34,&\quad \log l_{2}&=8\cdot87973-10,\end{aligned} \\ k_{1}=\frac{l_{1}}{i_{2}-i_{1}}=-0\cdot035172, \\ k_{2}=\frac{l_{2}}{i_{2}-i_{1}}=-0\cdot048414,\end{gathered}\]
also zuletzt nach \Go{or-eq-1144-vartheta}{(\(\vartheta\))}
\[\begin{aligned}f&=0\cdot043472\cos\psi_{1}+0\cdot015972\cos\psi_{2}, \\ g&=0\cdot043472\sin\psi_{1}+0\cdot015972\sin\psi_{2}, \\ f'&=0\cdot035172\cos\psi_{1}-0\cdot048414\cos\psi_{2}, \\ g'&=0\cdot035172\sin\psi_{1}-0\cdot048414\sin\psi_{2},\end{aligned}\]
wo
\[\begin{aligned}\psi_{1}&=30^{\circ}\,20'\,10''+3''483t, \\ \psi_{2}&=307\,33\,34+22\cdot038t,\end{aligned}\] \NFolio{MB4}{290}worin \(t\) die seit dem 1. Januar 1800 verflossene Zeit, in Jahren ausgedrückt, bedeutet.

\Sp{Zusätze}. \emph{a}) Die rechtwinkligen Coordinaten des Mittelpunkts der Ellipse, welche Jupiter um die Sonne beschreibt, sind
\[ae\cos(\omega+180^{\circ})=-af,\quad ae\sin(\omega+180^{\circ})=-ag,\]
und dieselben Coordinaten für Saturn gleich \(-a'f'\), \(-a'g'\). Aus den Ausdrücken für \(f\), \(\ldots\) \(g'\) findet sich aber
\[\begin{aligned}-af&=p\cos\chi_{1}+q\cos\chi_{2}, \\ -ag&=p\sin\chi_{1}+q\sin\chi_{2}, \\ -a'f'&=p'\cos\chi_{1}-q'\cos\chi_{2}, \\ -a'g'&=p'\sin\chi_{1}-q'\sin\chi_{2},\end{aligned}\]
wo, wenn man wiederum \(a'\) zur Längeneinheit nimmt (\Go{or-1-s173}{§. 173}),
\[\begin{gathered}p=0\cdot545317\times0\cdot043472=0\cdot023706, \\ q=0\cdot545317\times0\cdot015972=0\cdot008710, \\ p'=0\cdot035172,\quad q'=0\cdot048414,\end{gathered}\]
und überdies
\[\begin{aligned}\chi_{1}&=\psi_{1}+180^{\circ}=210^{\circ}\,20'\,10''+3''483t, \\ \chi_{2}&=\psi_{2}+180^{\circ}=127\,33\,34+22\cdot038t.\end{aligned}\]

Zieht man daher von der Sonne \(S\) aus (\Go{or-fig-MB4_290.45}{Fig. 45}) in der Ebene der Ekliptik, mit welcher man sich gegenwärtig die Bahnebenen von Jupiter und Saturn zusammenfallend denken kann, eine Linie \(SQ=q\), welche mit der Abscissenaxe, d. i. mit der Linie von \(S\) nach dem Frühlingsäquinoctium am 1. Januar 1800, einen Winkel \(=\chi_{2}\) macht, und nach der entgegengesetzten Richtung von \(SQ\) eine Linie \(SQ'=q'\); zieht man ferner, unter einem Winkel \(=\chi_{1}\) mit der Abscissenaxe, die Linien \(QP=p\) und \(Q'P'=p'\): so sind \(P\) und \(P'\) die Oerter der Mittelpunkte der vom Jupiter und Saturn beschriebenen Ellipsen zur Zeit \(t\). Im Verlauf der Zeit werden sich daher die gleich lang bleibenden Linien \(SQ\) und \(SQ'\) um \(S\), \(QP\) um \(Q\) und \(Q'P'\) um \(Q'\) gleichförmig und nach derselben Richtung, wie die Planeten um die Sonne, drehen, so dass \(Q\) und \(Q'\) mit \(S\) stets in gerader Linie und \(QP\) \NFolio{MB4}{291}und \(Q'P'\) sich stets parallel bleiben. Dabei werden die Umdrehungszeiten der Linie \(Q'SQ\) und der Linien \(QP\) und \(Q'P'\) resp.
\[\frac{360^{\circ}}{22''038}\text{ und }\frac{360^{\circ}}{3''483},\text{ d. i. beiläufig }58800\text{ und }372000\text{ Jahre}\]
betragen.

\Figs{\OneFig{MB4_290.45}{45}}
\emph{b}) Dieselbe Relation, die wir in \Go{or-1-s171}{§. 171}, \emph{a}) zwischen den Quadraten der Neigungen zweier sich störender Planeten fanden, hat auch zwischen den Quadraten ihrer Excentricitäten statt. Denn aus den Formeln \Go{or-eq-1144-vartheta}{(\(\vartheta\))} des \Go{or-1-s174}{§. 174} folgt:
\[\begin{aligned}e^{2}&=f^{2}+g^{2}=i_{2}^{2}k_{1}^{2}+i_{1}^{2}k_{2}^{2}-2i_{1}i_{2}k_{1}k_{2}\cos(\psi_{2}-\psi_{1}), \\ e'^{2}&=f'^{2}+g'^{2}=k_{1}^{2}+k_{2}^{2}-2k_{1}k_{2}\cos(\psi_{2}-\psi_{1}),\end{aligned}\]
und daher
\[e^{2}-i_{1}i_{2}e'^{2}=\text{ einer von der Zeit unabhängigen Grösse.}\]
Zufolge der Gleichungen \Go{or-eq-1142-delta}{(\(\delta\))} und \Go{or-eq-1140-alpha}{(\(\alpha\))} ist aber
\[-i_{1}i_{2}=h=\frac{m'\sqrt{a'}}{m\sqrt{a}}.\]
Mithin ist auch
\[m\sqrt{a}.e^{2}+m'\sqrt{a'}.e'^{2}=\text{ einer beständigen Grösse.}\]

\emph{Wie die Neigungen, können daher auch die Excentricitäten der Bahnen zweier einander störender Planeten gewisse Grenzen nicht überschreiten, und wenn die eine wächst, muss die andere abnehmen.}

\SecKey{1-s176}§. 176. Die in \Go{or-1-s163}{§. 163} in Bezug auf periodische Störungen gemachte Bemerkung, dass die Störung eines Planeten durch mehrere andere der Summe der Störungen, welche jeder der letzteren einzeln hervorbringt, gleich ist, sobald die Quadrate und höheren Potenzen der störenden Massen vernachlässigt werden: diese Bemerkung leidet offenbar auch auf die Säcularungleichheiten Anwendung.

So wurde in \Go{or-1-s165}{§. 165} für die säculare Geschwindigkeit, mit welcher die Excentricität der Bahn von \(m\) durch Einwirkung von \(m'\) geändert wird,
\[de=-\frac{1}{4}m'na^{2}a'\mathrm{B}_{2}e'dt.\sin(\omega-\omega')\]
gefunden. Hierin ist \(\mathrm{B}_{2}\), folglich auch \(-\frac{1}{4}aa'\mathrm{B}_{2}\), eine von den constant bleibenden Elementen \(a\) und \(a'\) symmetrisch abhängige Function, die wir jetzt mit \((0,1)\), und die auf gleiche Weise aus \(a\) und \(a''\), aus \(a'\) und \(a''\), etc. gebildeten Functionen mit \((0,2)\), \((1,2)\), etc. bezeichnen wollen.

\NFolio{MB4}{292}Wenn daher \(m\), ausser durch \(m'\), noch durch die Planeten \(m''\), etc. gestört wird, deren Elemente zur Zeit \(t\ldots a''\), \(e''\), \(\omega''\), etc. heissen, so wird sein:
\[de=andt\{m'e'(0,1)\sin(\omega-\omega')+m''e''(0,2)\sin(\omega-\omega'')+\ldots\}.\]

Eben so hat man für die gleichnamigen Störungen der Planeten \(m'\), \(m''\), \(\ldots\) durch die jedesmal übrigen:
\[\begin{aligned} de'&=a'n'dt\{me(1,0)\sin(\omega'-\omega)+m''e''(1,2)\sin(\omega'-\omega'')+\ldots\}, \\ de''&=a''n''dt\{me(2,0)\sin(\omega''-\omega)+m'e'(2,1)\sin(\omega''-\omega')+\ldots\}, \end{aligned}\]
u. s. w. Aus diesen Gleichungen, in Verbindung mit den entsprechenden für \(d\omega\), \(d\omega'\), \(d\omega''\), \(\ldots\) können durch ähnliche Kunstgriffe, wie in \Go{or-1-s174}{§. 174}, die Säcularungleichheiten selbst, denen \(e\), \(e'\), \(\ldots\) und \(\omega\), \(\omega'\), \(\ldots\) unterworfen sind, gefunden werden. Statt aber diese etwas weitläufige Rechnung hier anzustellen, mag nur noch gezeigt werden, wie mit Hülfe der für \(de\), \(de'\), \(\ldots\) erhaltenen Gleichungen die merkwürdige Relation, die wir vorhin zwischen den Quadraten der Excentricitäten \Sp{zweier} sich störender Planeten fanden, auf das System \Sp{aller} ausgedehnt werden kann.

Es kommt nämlich, wenn man diese Gleichungen resp. mit \(\frac{me}{an}\), \(\frac{m'e'}{a'n'}\), \(\frac{m''e''}{a''n''}\), \(\cdots\) multiplicirt, sie hierauf addirt und noch bemerkt, dass die Function \((0,1)\) wegen ihrer Symmetrie auch \(=(1,0)\), und eben so
\[(0,2)=(2,0),\quad (1,2)=(2,1),\]
etc. ist:
\[\frac{m}{an}ede+\frac{m'}{a'n'}e'de'+\frac{m''}{a''n''}e''de''+\ldots=0,\]
oder weil
\[a\sqrt{a}.n=a'\sqrt{a'}.n'=a''\sqrt{a''}.n''=\text{etc.}\tag{a}\]
ist:
\[m\sqrt{a}.ede+m'\sqrt{a'}.e'de'+\ldots=0.\]

Hieraus aber folgt:
\[\begin{gathered} m\sqrt{a}.e^{2}+m'\sqrt{a'}.e'^{2}+m''\sqrt{a''}.e''^{2}+\ldots= \\ \text{einer constanten Grösse }C. \end{gathered}\tag{A}\]

Weil alle Planeten sich nach derselben Richtung um die Sonne bewegen, und daher \(n\), \(n'\), \(n''\), \(\ldots\) einerlei Zeichen haben, so müssen in den Gleichungen (\emph{a}), folglich auch in (\emph{A}), die Wurzelgrössen \(\sqrt{a}\), \(\sqrt{a'}\), \(\ldots\) mit einerlei Zeichen, es sei mit dem positiven, genommen werden. Die Glieder auf der linken Seite von (\emph{A}) sind dann \NFolio{MB4}{293}insgesammt positiv; keines von ihnen kann folglich grösser werden, als die ebenfalls positive Constante \(C\) auf der Rechten, und wenn die Excentricitäten einiger Planeten wachsen, so müssen die von anderen gleichzeitig abnehmen. Da ferner die Excentricitäten aller Planeten gegenwärtig sehr klein sind, und es daher auch \(C\) ist, so werden wenigstens die Excentricitäten des Jupiter, Saturn und Uranus, als derjenigen Planeten, denen die grössten Massen und grössten Entfernungen, und folglich in (\emph{A}) die grössten Glieder zugehören, stets sehr klein bleiben. Anderweitige Untersuchungen haben gelehrt, dass dasselbe auch von den Excentricitäten der übrigen Planeten gilt. \emph{Mécan. cél.} Tome I, pag. 305.

\SecKey{1-s177}§. 177. Der Ausdruck für die säculare Geschwindigkeit, mit welcher sich die Neigung der Bahn von \(m\) durch die Störung von \(m'\) ändert (\Go{or-1-s168}{§. 168}):
\[\frac{dJ}{dt}=\frac{1}{4}m'na^{2}a'\mathrm{B}_{1}J'\sin(\Theta-\Theta'),\]
ist dem für die Excentricität ganz ähnlich. Die in Betreff der letzteren so eben gemachten Rechnungen und Schlüsse werden daher auch auf die Neigung Anwendung finden. Es wird mithin auch die in \Go{or-1-s171}{§. 171}, \emph{a}) erhaltene Relation zwischen den Quadraten der Neigungen zweier Planetenbahnen gegen eine feste Ebene auf das System aller Planeten erstreckt werden können und
\[\begin{gathered} m\sqrt{a}.J^{2}+m'\sqrt{a'}.J'^{2}+m''\sqrt{a''}.J''^{2}+\ldots= \\ \text{einer constanten Grösse }C' \end{gathered}\tag{B}\]
sein. Die Neigungen werden folglich, so wie sie es jetzt sind, auch fortwährend sehr klein bleiben.

Auffallend hierbei ist der Umstand, dass die feste Ebene, auf welche in (\emph{B}) die Neigungen bezogen werden, dafern sie nur mit Einer, und folglich auch mit den übrigen Bahnen, sehr kleine Winkel macht, sonst jede beliebige sein kann; und es wird daher durch die Formel (\emph{B}) noch eine andere merkwürdige Relation ausgedrückt sein. Um diese zu ermitteln, bezeichne man, wie in \Go{or-1-s168}{§. 168}, die Nordpole der Bahnen von \(m\), \(m'\), \(m''\), \(\ldots\) mit \(P\), \(P'\), \(P''\), \(\ldots\) und den Nordpol der festen Ebene mit \(E\). Man setze ferner der Kürze halber
\[m\sqrt{a}=c,\quad m'\sqrt{a'}=c',\quad \text{etc.},\]
so wird die Formel (\emph{B}):
\[c.EP^{2}+c'.EP'^{2}+c''.EP''^{2}+\ldots=C'.\]

Sei nun \(A\) irgend ein Punkt in dem kleinen Stück der Kugelfläche, \NFolio{MB4}{294}in welchem die Punkte \(E\), \(P\), \(P'\), \(\ldots\) enthalten sind, und welches wir hier als eben betrachten können, und werden in Bezug auf ein rechtwinkliges Axensystem in dieser Ebene, welches \(A\) zum Anfangspunkte hat, die Coordinaten von \(E\), \(P\), \(P'\), \(\ldots\) resp. gleich \(f\), \(g\); \(x\), \(y\); \(x'\), \(y'\); \(\ldots\) gesetzt, so wird
\[\begin{aligned} EP^{2}&=(x-f)^{2}+(y-g)^{2}, \\ EP'^{2}&=(x'-f)^{2}+(y'-g)^{2},\quad \text{etc.} \end{aligned}\]
und damit
\[\begin{aligned} &c[(x-f)^{2}+(y-g)^{2}]+c'[(x'-f)^{2}+(y'-g)^{2}]+\ldots \\ &=c(x^{2}+y^{2})+c'(x'^{2}+y'^{2})+\ldots+(c+c'+\ldots)(f^{2}+g^{2}) \\ &\quad -2f(cx+c'x'+\ldots)-2g(cy+c'y'+\ldots)=C' \end{aligned}\tag{b}\]
d. h. gleich einer für alle Zeit beständigen Grösse, was man auch für Werthe den Constanten \(f\) und \(g\) beilegen mag.

Die hierzu nöthige und hinreichende Bedingung ist, dass jede der drei Summen
\[\begin{gathered} c(x^{2}+y^{2})+c'(x'^{2}+y'^{2})+\ldots, \\ cx+c'x'+\ldots,\quad cy+c'y'+\ldots \end{gathered}\]
für sich constant sei. Nun sind (\Go{or-1-s75}{§. 75})
\[\frac{cx+c'x'+\ldots}{c+c'+\ldots}\text{ und }\frac{cy+c'y'+\ldots}{c+c'+\ldots}\]
die Coordinaten des Schwerpunktes der Punkte \(P\), \(P'\), \(\ldots\), wenn den letzteren die Massen \(c\), \(c'\), \(\ldots\) beigelegt werden. Dieser Schwerpunkt, und folglich auch die Ebene, welcher er als Pol zugehört, müssen daher bei allen Bewegungen der Pole \(P\), \(P'\), \(\ldots\) in Ruhe bleiben.

In der Formel (\emph{B}) für die Neigungen ist mithin zugleich der Beweis für das Vorhandensein einer ihre Lage nicht ändernden Ebene enthalten, --- und zwar derselben, welche nach \Go{or-1-s89}{§. 89} vorzugsweise die \Sp{unveränderliche} oder \Sp{invariable Ebene} genannt wird. Denn heisst \(Z\) der Mittelpunkt der Himmelskugel, so findet sich die Axe der letzteren Ebene durch die Zusammensetzung von Linien, welche die Richtungen \(ZP\), \(ZP'\), \(\ldots\) haben und sich, ihren Längen nach, wie \(m\sqrt{a}\), \(m'\sqrt{a'}\), \(\ldots\), d. i. wie \(c\), \(c'\), \(\ldots\) verhalten, also durch Zusammensetzung der Linien \(c.ZP\), \(c'.ZP'\), \(\ldots\) (\Go{or-1-s171}{§. 171}, \emph{b}). Man hat aber nach \Go{or-1-s74}{§. 74}, 2), wenn \(S\) der Schwerpunkt der \(n\) gleich schweren Punkte \(P\), \(P'\), \(\ldots\) ist:
\[ZP+ZP'+\ldots\equiv n.ZS,\] \NFolio{MB4}{295}wo auch \(Z\) liegen mag; also auch, wenn \(c\) gleich schwere Punkte in \(P\), \(c'\) eben so schwere in \(P'\), etc. vereinigt sind, d. h. wenn sich die Massen in \(P\), \(P'\), \(\ldots\) wie \(c\), \(c'\), \(\ldots\) verhalten, und \(S\) auch hier den Schwerpunkt bezeichnet:
\[c.ZP+c'.ZP'+\ldots\equiv(c+c'+\ldots)ZS.\]

Die aus \(c.ZP\), \(c'.ZP'\), \(\ldots\) zusammengesetzte Linie, also die Axe der unveränderlichen Ebene, wenn für \(Z\) wiederum der Kugelmittelpunkt genommen wird, hat demnach \(ZS\) zur Richtung und folglich den Schwerpunkt \(S\) der Massen \(c\), \(c'\), \(\ldots\) zum Pole, --- wie zu erweisen stand.

\Sp{Zusatz}. Wählt man \(S\) zum Anfangspunkte der Coordinaten, so werden
\[cx+c'x'+\ldots=0\text{ und }cy+c'y'+\ldots=0,\]
und die Gleichung (\emph{b}) reducirt sich auf
\[c.EP^{2}+c'.EP'^{2}+\ldots=c.SP^{2}+c'.SP'^{2}+\ldots+(c+c'+\ldots)SE^{2},\]
eine schon in \Go{or-1-s91}{§. 91}, \emph{c}) bemerkte Relation zwischen den Quadraten der Entfernungen der Massen \(c\), \(c'\), \(\ldots\) von ihrem Schwerpunkte \(S\) und einem anderen willkürlichen Punkte \(E\). Zugleich geht daraus hervor, dass die Constante \(C'=c.EP^{2}+\ldots\) am kleinsten wird, wenn man \(E\) mit \(S\) zusammenfallen lässt, d. h. wenn man die Neigungen der Bahnen auf die unveränderliche Ebene selbst bezieht.

\ShortRule
\Head{\HeadMark{1-h1169}{Viertes Kapitel. Von der Stabilität des Planetensystems}Viertes Kapitel.\NL Von der Stabilität des Planetensystems.}
\SecKey{1-s178}§. 178. Im vorigen Kapitel sind wir zu den für die Dauer des Planetensystems höchst wichtigen Resultaten gelangt:

\emph{dass \Sp{erstens} die mittleren Entfernungen der Planeten von der Sonne, und folglich auch ihre Umlaufszeiten, durch alle Zeit unverändert bleiben; dass \Sp{zweitens} die Excentricitäten ihrer Bahnen stets kleine Brüche und mithin die Bahnen selbst immer nahe kreisförmig bleiben, und dass es \Sp{drittens} eine Ebene von unveränderlicher Lage giebt, mit welcher die Bahnen stets nur kleine Winkel machen.}

\NFolio{MB4}{296}Können daher auch die Apsidenlinien, so wie die Knotenlinien mit jener Ebene, bedeutend ihre Lage ändern, ja sich um ganze Kreise drehen, so wird doch das ganze System sich von einem gewissen mittleren Zustande nie beträchtlich entfernen, sondern nur geringe Schwankungen um denselben machen.

Der bedeutendste unter den drei genannten Gründen für die stabile Dauer des Systems ist unstreitig der erste, oder die Beständigkeit der mittleren Entfernungen. Im Obigen (\Go{or-1-s169}{§. 169}) haben wir uns von dieser Beständigkeit allerdings nur durch indirecte Schlüsse überzeugt und dabei nur die ersten Potenzen der störenden Massen, so wie der Excentricitäten und Neigungen, berücksichtigt. Allein \Sp{Laplace}, der Entdecker dieser wichtigen Wahrheit, zeigte schon bei ihrer ersten Bekanntmachung im Jahre 1773, dass sie noch bei Rücksichtnahme auf die zweite und dritte Potenz der Excentricitäten und Neigungen Gültigkeit hat. Wenige Jahre später (1776) bewies \Sp{Lagrange}, dass sich für die mittleren Entfernungen selbst dann keine säcularen Störungen zu erkennen geben, wenn man zwar nur die erste Potenz der Massen, aber noch alle höheren Potenzen der Excentricitäten und Neigungen in Rechnung nimmt. Endlich hat \Sp{Poisson} (1808) dasselbe auch noch bei Berücksichtigung der Quadrate der Massen dargethan.

Dass die Excentricitäten und die Neigungen immer klein bleiben, hat hauptsächlich darin seinen Grund, dass alle Planeten sich nach einerlei Richtung um die Sonne bewegen, indem bei dieser Einrichtung in den Gleichungen (\emph{A}) und (\emph{B}) (\Go{or-1-s176}{§§. 176} und \Go{or-1-s177}{177}) alle Glieder auf der linken Seite einerlei Zeichen haben. Wäre dagegen, um nur die Störungen ins Auge zu fassen, welche zwei Planeten wechselseitig auf ihre Excentricitäten \(e\) und \(e'\) ausüben, die Bewegung des einen der des anderen entgegengesetzt, so hätten in der Gleichung:
\[m\sqrt{a}.e^{2}+m'\sqrt{a'}.e'^{2}=\text{einer constanten Grösse},\]
die beiden Glieder auf der linken Seite entgegengesetzte Zeichen, und \(e\) und \(e'\) würden gleichzeitig abnehmen und gleichzeitig wachsen. Auch würde unter leicht angebbaren Bedingungen ein Wachsthum ohne Grenzen eintreten können. Sind nämlich die zwei Bewegungen einander entgegengesetzt, so wird in \Go{or-1-s174}{§. 174} der Werth des Verhältnisses
\[m'\sqrt{a'}:m\sqrt{a}=h\]
negativ, und es können dann die Wurzeln \(i_{1}\) und \(i_{2}\) der Gleichung \Go{or-eq-1142-delta}{(\(\delta\))},
\[=-\frac{1}{2}b(1-h)\pm\sqrt{[h+\frac{1}{4}b^{2}(1-h)^{2}]}\] \NFolio{MB4}{297}auch imaginär werden. Mit solchen Werthen von \(i_{1}\) und \(i_{2}\) finden sich aber die Grössen \(f\), \(g\), \(f'\), \(g'\), mithin auch die Excentricitäten \(\sqrt{(f^{2}+g^{2})}\) und \(\sqrt{(f'^{2}+g'^{2})}\), nicht mehr durch trigonometrische, sondern durch Exponentialfunctionen der Zeit, wie \(A.\alpha^{t}\), ausgedrückt und können daher mit der Zeit ohne Ende zunehmen.

\SecKey{1-s179}§. 179. Noch müssen wir eines dem ersten Blicke nach sehr zufällig scheinenden Umstandes gedenken, der ganz besonders dazu beiträgt, dass sich das System von einem mittleren Zustande nie bedeutend entfernen kann, und dass namentlich die periodischen Störungen nie eine allzubeträchtliche Grösse erreichen können. Es ist dies die Einrichtung, dass die Umlaufszeiten, und folglich auch die mittleren Bewegungen der Planeten, in incommensurabeln Verhältnissen zu einander stehen, von denen keines einem einfachen commensurabeln Verhältnisse nicht einmal sehr nahe kommt.

Um dieses so weit, als es hier thunlich ist, zu erläutern, wollen wir zu den in \Go{or-1-s158}{§. 158} gefundenen, von den Excentricitäten unabhängigen Störungen der Länge und des Radius Vector zurückgehen. Von beiderlei Störungen hat der Coefficient des allgemeinen Gliedes den Divisor
\[i^{2}k^{2}-1=[(i+1)n-in'][(i-1)n-in']:n^{2},\]
weil \(k=(n-n'):n\). Da nun für \(i\) nach und nach alle ganzen Zahlen zu setzen sind, so würde, wenn das Verhältniss der mittleren Bewegungen \(n:n'\) einem der Verhältnisse \(i:i+1\) oder \(i:i-1\), d. i. \(1:2\), \(2:3\), \(3:4\), etc. oder \(2:1\), \(3:2\), \(4:3\), etc. sehr nahe gleich käme, der entsprechende Coefficient sehr gross und damit eine sehr bedeutende Störung erzeugt werden.

Eben so erhellet, dass unter den von den ersten Potenzen der Excentricitäten und der Neigung abhängigen Störungen, deren allgemeiner Coefficient (\Go{or-1-s161}{§§. 161}, \Go{or-1-s162}{162}) die Grösse
\[(ik+1)^{2}-1=i(n-n')[(i+2)n-in']:n^{2}\]
zum Divisor hat, beträchtliche entstehen müssen, wenn das Verhältniss \(n:n'\) von \(i:i+2\), also von einem der Verhältnisse \(\ldots\) \(5:3\), \(4:2\), \(3:1\), \(1:3\), \(2:4\), \(3:5\), \(\ldots\) wenig abweicht. Indessen sind hiervon die in der Natur vorkommenden Verhältnisse zwischen den mittleren Bewegungen viel zu sehr verschieden, als dass von dieser Seite her eine nur einigermaassen beträchtliche Störung zu befürchten stände.

\SecKey{1-s180}§. 180. Unter allen Verhältnissen zwischen den mittleren Bewegungen der Planeten nähert sich einem einfachen rationalen Verhältniss \NFolio{MB4}{298}am meisten das zwischen den Bewegungen des Jupiter und Saturn, also merkwürdiger Weise das zwischen den Bewegungen der zwei grössten Planeten unseres Systems. Denn heissen \(U\) und \(U'\) die Umlaufszeiten und \(n\) und \(n'\) die mittleren Bewegungen des Jupiter und Saturn, so ist
\[U=11\cdot 86197\text{ und }U'=29\cdot 45714\text{ jul. Jahren},\]
woraus
\[\frac{U}{U'}=\frac{n'}{n}\text{ überaus nahe }=\frac{60}{149},\text{ und schon sehr nahe }=\frac{2}{5}\]
folgt, so dass die fünffache Bewegung des Saturn von der doppelten des Jupiter nur um einen geringen Theil der einen oder der anderen Bewegung selbst verschieden ist. Es kommt nämlich mit Anwendung des fast vollkommen richtigen Verhältnisses \(60:149\),
\[\frac{5U}{2U'}=\frac{5n'}{2n}=\frac{150}{149}\text{ und }5n'-2n=\frac{1}{74\cdot 5}n=\frac{1}{30}n'.\]

Auch finden sich in der That, wenn man in der Entwickelung der gegenseitigen periodischen Störungen des Jupiter und Saturn bis zur dritten Potenz der Excentricitäten incl. fortgeht, Glieder, deren Coefficienten das Quadrat von \(5n'-2n\) zum Divisor haben und daher ungeachtet der hohen Potenz der Excentricitäten noch sehr gross, grösser als jede andere periodische Störung im ganzen Planetensystem\Fn{Die grösste periodische Längenstörung erleidet (\emph{Méc. cél.}, Tome III, pag. 95--146) \[\begin{array}{lccr} \text{Merkur durch Venus;} & \text{sie} & \text{beträgt} & 8''5, \\ \text{Venus durch Erde;} & \text{-} & \text{-} & 11\cdot 4, \\ \text{Erde durch Jupiter;} & \text{-} & \text{-} & 6\cdot 8, \\ \text{Mars durch Jupiter;} & \text{-} & \text{-} & 25\cdot 0, \\ \text{Uranus durch Saturn;} & \text{-} & \text{-} & 149\cdot 7. \end{array}\] \NPar Die Störungen des Jupiter und Saturn, welche ihrer Grösse nach unmittelbar auf die im Texte angegebenen folgen, sind \[\begin{array}{lrr} \text{für Jupiter durch Saturn:} & 3' & 29''0, \\ \text{für Saturn durch Jupiter:} & 11 & 9\cdot 4. \end{array}\]}, ausfallen.

Nach \Sp{Bouvard's} astronomischen Tafeln (Paris, 1821) werden diese zwei sogenannten \Sp{grossen Gleichungen} des Jupiter und Saturn folgendergestalt berechnet. Zuerst sind für die mittlere Pariser Mitternacht, womit der 1. Januar 1800 anfängt, als Epoche, die stets vom mittleren Frühlingsäquinoctialpunkte in der Epoche an gerechneten mittleren Längen \(\lambda\) und \(\lambda'\) des Jupiter und Saturn:
\NFolio{MB4}{299}\[\begin{aligned} \lambda&=81^{\circ}\,52'\,19''3+30^{\circ}\,20'\,56''718.t, \\ \lambda'&=123\quad 5\quad 29\cdot 4+12\quad 13\quad 16\cdot 127.t, \end{aligned}\]
wo \(t\) die seit der Epoche verflossene Zeit, in julianischen Jahren ausgedrückt, bedeutet. Hiermit bestimmt man die Argumente
\[\begin{aligned} \Lambda&=5\lambda'-2\lambda+4^{\circ}\,10'\,4''8-1'\,16''403.t+0''013.t^{2} \\ &=95^{\circ}\,52'\,53''0+23'\,10''795.t+0''013.t^{2}, \\ \Lambda'&=\Lambda-29''8-0''270.t; \end{aligned}\]
und es sind dann die Gleichungen für die Länge
\[\begin{aligned} \text{des Jupiter: }&+(19'\,46''619-0''0347.t+0''000033.t^{2})\sin\Lambda \\ &\quad -12''014\sin 2\Lambda, \\ \text{des Saturn: }&-(47'\,52''649-0''0803.t+0''000082.t^{2})\sin\Lambda' \\ &\quad +(30''504-0''0017.t)\sin 2\Lambda'. \end{aligned}\]

Die Periode jeder dieser beiden Gleichungen beträgt (\Go{or-1-s109}{§. 109})
\[\frac{360^{\circ}}{23'\,11''}=932\text{ Jahre}.\]

Der Anfang einer solchen Periode, d. i. einer der Zeitpunkte, wo die Argumente der Gleichungen gleich Null, mithin, zufolge dieser Gleichungen allein, die Geschwindigkeit des Jupiter am grössten und die des Saturn am kleinsten gewesen, ist
\[\frac{95^{\circ}\,52'\,53''}{23'\,11''}=248\text{ Jahre}\]
vor der Epoche, also um das Jahr 1552, eingetreten. Von da an nimmt 466 Jahre hindurch, also bis zum Jahre 2018, die Geschwindigkeit des Jupiter ab und die des Saturn zu. Die Astronomen der letztverflossenen Jahrhunderte hatten diese Verzögerung des einen und Beschleunigung des anderen Planeten aus Beobachtungen kennen gelernt, und mussten diese Anomalieen bei Unkenntniss ihrer Periode um so auffallender finden, als von allen anderen Planeten die Umlaufszeiten sich durchaus constant gezeigt hatten. Nach mehreren vergeblichen Versuchen, den Grund dieser sonderbaren Erscheinung zu ermitteln, gelang es \Sp{Laplace} (im Jahre 1786), auch sie dem Gesetze der allgemeinen Schwere anzupassen und die oben angedeutete theoretische Erklärung ausfindig zu machen.\Fn{Die Theorie des Jupiter und Saturn ist von \Sp{Hansen} in seiner Preisschrift »\emph{Untersuchungen über die gegenseitigen Störungen des Jupiters und Saturns}« Berlin 1831, und später in seiner posthumen Abhandlung »\emph{Ueber die Störungen der grossen Planeten, insbesondere des Jupiter}« Leipzig 1875, bearbeitet worden. \Sp{Leverrier} behandelt die Bewegung des Jupiter und des Saturn in den \emph{Annales de l'Observatoire de Paris}, welche die Theorie der sämmtlichen grossen Planeten, nebst Tafeln, enthalten. Für die Sonne (Erde) sind ausserdem 1853 Tafeln von \Sp{Hansen} und \Sp{Olufsen}, für den Uranus und Neptun von \Sp{Newcomb} in Washington erschienen. A. d. H.}

\SecKey{1-s181}\NFolio{MB4}{300}§. 181. \Sp{Zusätze}. \emph{a}) Dass durch die gegenseitige Einwirkung zweier Planeten die mittlere Geschwindigkeit des einen sich verringert, wenn die des anderen grösser wird, und umgekehrt, dies lässt sich leicht mit Hülfe des Princips der Erhaltung der lebendigen Kräfte darthun. Bedeuten nämlich die in \Go{or-1-s91}{§. 91}, \emph{b}) mit \(A\), \(B\), \(C\) bezeichneten Körper die Sonne und die beiden Planeten, und setzen wir demgemäss ihre Massen \(a=1\), \(b=m\), \(c=m'\), die Radien \(AB=r\), \(AC=r'\), und die durch \(\mathrm{AB}\) und \(\mathrm{AC}\) ausgedrückten relativen Geschwindigkeiten von \(B\) und \(C\), wenn \(A\) ruhend angenommen wird, gleich \(u\) und \(u'\), so verwandelt sich bei Weglassung der Quadrate und des Productes der Massen \(m\) und \(m'\) die Gleichung am Schlusse von \Go{or-1-s91}{§. 91}, \emph{c}) in
\[mu^{2}+m'u'^{2}=2K\left(\frac{m}{r}+\frac{m'}{r'}\right)+\text{Const}.\]

Nach \Go{or-eq-408-11}{(11)} in \Go{or-1-s52}{§. 52} ist aber, wenn \(a\) und \(a'\) die \Sp{momentanen}, d. i. die aus den jedesmaligen Werthen von \(r\), \(u\) und \(r'\), \(u'\) abgeleiteten, und daher wegen der gegenseitigen Störung von einem Zeitpunkte zum anderen sich ändernden, halben grossen Axen der Bahnen von \(m\) und \(m'\) bedeuten:
\[u^{2}=K\left(\frac{2}{r}-\frac{1}{a}\right)\text{ und }u'^{2}=K\left(\frac{2}{r'}-\frac{1}{a'}\right)\]
(vergl. \Go{or-1-s146}{§. 146}). Hierdurch wird die vorige Gleichung:
\[\frac{m}{a}+\frac{m'}{a'}=\text{Const.},\]
und wegen \(n^{2}a^{3}=n'^{2}a'^{3}=K\):
\[m.n^{\frac{2}{3}}+m'.n'^{\frac{2}{3}}=\text{Const.}\]

Wenn daher \(n\) wächst, muss \(n'\) abnehmen, und umgekehrt.

\emph{b}) In der letzten Gleichung sind \(n\) und \(n'\) die momentanen mittleren Bewegungen. Weil sie, eben so wie \(a\) und \(a'\), frei von säcularen Störungen sind, so kann man \(n=\nu+x\) und \(n'=\nu'+x'\) setzen, wo \(\nu\) und \(\nu'\) durch alle Zeit constant, \(x\) und \(x'\) aber kleine Grössen von periodischer Natur bedeuten. Die vorige Gleichung wird damit:
\[m(\nu+x)^{\frac{2}{3}}+m'(\nu'+x')^{\frac{2}{3}}=\text{Const.},\] \NFolio{MB4}{301}folglich mit Weglassung der höheren Potenzen von \(x\) und \(x'\):
\[m.\nu^{-\frac{1}{3}}x+m'.\nu'^{-\frac{1}{3}}x'=m.n^{-\frac{1}{3}}x+m'.n'^{-\frac{1}{3}}x'=\text{Const.}\]
oder
\[\EqKey{or-eq-1186-alpha}m\sqrt{a}.x+m'\sqrt{a'}.x'=\text{Const.}\tag{\(\alpha\)}\]

Wenden wir dieses auf Jupiter und Saturn an, wo die durch die grossen Gleichungen \(+19'\,47''\sin\Lambda\) und \(-47'\,53''\sin\Lambda\) verbesserten mittleren Längen, wegen der langen Periode der ersteren, als die momentanen mittleren Längen selbst erscheinen, und wo folglich die Geschwindigkeiten, mit denen sich diese Gleichungen ändern:
\[(5n'-2n)19'8\cos\Lambda\text{ und }-(5n'-2n)47'9\cos\Lambda,\]
die periodischen Glieder \(x\) und \(x'\) der mittleren Bewegungen, oder doch die vorzüglichsten unter diesen Gliedern, sein werden. Die Gleichung \Go{or-eq-1186-alpha}{(\(\alpha\))} geht damit über in:
\[(m\sqrt{a}.19'8-m'\sqrt{a'}.47'9)\cos\Lambda=\text{Const.}\]

Dieses ist aber nicht anders möglich, als wenn die in \(\cos\Lambda\) multiplicirte Grösse gleich Null, und damit
\[m\sqrt{a}.19'8=m'\sqrt{a'}.47'9\]
ist.

Die Coefficienten der grossen Gleichungen von Jupiter und Saturn müssen daher, nahe wenigstens, im umgekehrten Verhältnisse der Massen und der Quadratwurzeln aus den mittleren Entfernungen stehen; was sich auch bestätigt findet, indem (\Go{or-1-s175}{§. 175})
\[\frac{m'\sqrt{a'}}{m\sqrt{a}}=h=0\cdot 408\text{ und }\frac{19'\,47''}{47'\,53''}=0\cdot 413\]
ist.

\SecKey{1-s182}§. 182. Ausser der jetzt besprochenen Störung zwischen Jupiter und Saturn giebt es noch einige andere, deren Perioden wegen des von einem einfachen rationalen Verhältnisse nicht allzu entfernten Verhältnisses zweier mittleren Bewegungen \(n\) und \(n'\) von langer Dauer sind. Jede periodische Störung der Länge, welche der Planet \(m'\) auf den Planeten \(m\) ausübt, ist nämlich von der Form
\[\EqKey{or-eq-1190-p}A\sin(int-i'n't+\alpha),\tag{p}\]
wo \(i\) und \(i'\) zwei ganze Zahlen bedeuten; und jede dieser Störungen hat ihre entsprechende unter den von \(m\) auf \(m'\) ausgeübten Störungen:
\[\EqKey{or-eq-1190-pP}A'\sin(i'n't-int+\alpha')=-A'\sin(int-i'n't-\alpha'),\tag{$p'$}\] \NFolio{MB4}{302}wo \(i\) und \(i'\) dieselben Zahlen wie vorhin bezeichnen. Die Periode jeder dieser beiden Störungen ist
\[=\pm\frac{360^{\circ}}{in-i'n'}=\pm\frac{UU'}{iU'-i'U},\]
und daher gegen die Umlaufszeiten \(U\) und \(U'\) sehr lang, wenn \(iU'-i'U\) gegen \(U\) und \(U'\) sehr klein ist.

Beziehen sich z. B. \(n\) und \(n'\) auf Venus und Erde, so ist \(U=0\cdot 6152\) Jahre und \(U'=1\) Jahr, folglich
\[\begin{aligned} \frac{UU'}{2U'-3U}&=\frac{0\cdot 6152}{0\cdot 1544}=4\cdot 0\text{ Jahren}, \\ \frac{UU'}{5U-3U'}&=\frac{0\cdot 6152}{0\cdot 0760}=8\cdot 1\text{ Jahren}. \end{aligned}\]
Unter den gegenseitigen Störungen von Venus und Erde kommen daher zwei Paare mit den langen Perioden von 4 und von 8 Jahren vor, von denen das erstere \((2n-3n')t\), das letztere \((5n'-3n)t\) zum veränderlichen Theile seines Arguments hat.

Eben so entspringt daraus, dass die Umlaufszeit des Mars, von \(1\cdot 8808\) Jahren, der doppelten Umlaufszeit der Erde nahe gleich kommt, in dem Laufe der Erde und des Mars ein Paar von Störungen mit einer Periode von nahe 16 Jahren; u. s. w.

Von zwei so zusammengehörigen Störungen \Go{or-eq-1190-p}{(\(p\))} und \Go{or-eq-1190-pP}{(\(p'\))} von langer Periode gilt übrigens eben so, wie dies bei Jupiter und Saturn gezeigt worden, der Satz, dass sich immer nahe
\[A:A'=m'\sqrt{a'}:m\sqrt{a}\]
verhält.

Endlich zeichnen sich, wie die des Jupiter und Saturn, so auch alle anderen Störungen von langer Periode, durch die Grösse ihrer Coefficienten merklich vor den übrigen aus.

\SecKey{1-s183}§. 183. \Sp{Schlussbemerkung}. Was in \Go{or-1-s145}{§. 145} über die Bestimmung der mittleren Elemente der Mondsbewegung gesagt worden, ist im Ganzen auch auf die Planeten anwendbar, nur dass hier als unbekannte Grössen noch die störenden Massen mit auftreten, --- den Fall ausgenommen, wenn der störende Planet einer von denen ist, welche Begleiter haben, und wo seine Masse auf die in \Go{or-1-s66}{§. 66} gezeigte Weise bestimmt werden kann.

Weil die Planetenstörungen verhältnissmässig sehr gering sind, so wird man die Elemente der Bewegung schon unter der Voraussetzung, \NFolio{MB4}{303}dass sie rein elliptisch ist, sehr nahe richtig bestimmen können. Man setze daher jedes Element gleich diesem seinem nahe richtigen Werthe \(+\) einer noch unbekannten, von der Ordnung der Massen zu betrachtenden Correction, und berechne mit diesen so zusammengesetzten Elementen des Planeten, so wie mit denen der Erde, für die Zeit, wo der Planet beobachtet worden, nach den gegebenen Formeln für die gestörte Bewegung die heliocentrischen Coordinaten des Planeten und der Erde, wobei in den Störungsgliedern die Massen, und in dem elliptischen Theile die Correctionen der Elemente als Unbekannte vorkommen werden. Aus diesen heliocentrischen Coordinaten berechne man weiter die geocentrische Länge und Breite des Planeten und setze sie der beobachteten Länge und Breite gleich. Dies giebt zwei Gleichungen, in denen die Correctionen der Elemente und die Massen, von welchen beiden man immer nur die ersten Potenzen beibehält, die unbekannten Grössen sind. Jede andere Beobachtung giebt ein neues Paar solcher Gleichungen, und je mehr man derselben bildet, mit desto grösserer Schärfe wird man, die Methode der kleinsten Quadrate anwendend, jene Unbekannten zu bestimmen im Stande sein.

\NFolio{MB4}{304}\Head{\HeadMark{1-h1197}{Anhang. I. Beweis der Unveränderlichkeit der mittleren Entfernungen, nach LAGRANGE}Anhang.\NL I. Beweis der Unveränderlichkeit der mittleren Entfernungen, nach LAGRANGE.}
Der Satz, dass die mittleren Entfernungen der Planeten von der Sonne keine säcularen Aenderungen erleiden, ist für die Astronomie von hoher Wichtigkeit, und der in dem Falle, wenn bloss die ersten Potenzen der Massen berücksichtigt werden, von \Sp{Lagrange} für diesen Satz gegebene Beweis so einfach und elegant, dass ich nicht umhin kann zu versuchen, diesen Beweis meinen Lesern verständlich zu machen. Auch wird sich dabei Gelegenheit zur Erörterung noch einiger die Störungsrechnungen betreffender, sehr fruchtbarer Ansichten und Begriffe finden, welche im Vorigen unberührt geblieben sind.

1) Setzen wir, dass auf einen Planeten \(m\) ausser der Sonne \(M\) kein anderer Körper anziehend wirke, und dass er sich daher vollkommen elliptisch bewege. Im Zeitpunkte \(T\), wo seine Coordinaten gleich \(r\), \(l\), \(b\), und die Geschwindigkeiten derselben gleich \(r'\), \(l'\), \(b'\) seien, empfange er irgend woher einen Stoss, wodurch die Geschwindigkeiten die resp. Incremente \(\Delta r'\), \(\Delta l'\), \(\Delta b'\), erhalten. Die Folge hiervon wird sein, dass er von \(T\) an in einer anderen Ellipse, als vorher, fortgeht. So wie nämlich die Elemente seiner vorherigen elliptischen Bewegung nach der in \Go{or-1-s53}{§. 53} erklärten Methode aus \(r\), \(l\), \(b\) und \(r'\), \(l'\), \(b'\) zu bestimmen sind, so sind es die Elemente der nachherigen Bewegung aus \(r\), \(l\), \(b\) und \(r'+\Delta r'\), \(l'+\Delta l'\), \(b'+\Delta b'\).

2) Um das Gesagte nur auf das Element \(a\) anzuwenden, heisse \(u\) die Geschwindigkeit des Planeten in seiner Bahn zur Zeit \(T\) vor dem Stosse, \(u+\Delta u\) die durch den Stoss in demselben Zeitpunkte \NFolio{MB4}{305}geänderte Geschwindigkeit, und \(a+\Delta a\) der dadurch geänderte Werth von \(a\). Alsdann wird sein (\Go{or-1-s53}{§. 53}, 3)
\[\frac{1}{a}=\frac{2}{r}-\frac{u^{2}}{\mu},\tag{a}\]
wo \(\mu=k^{2}=K(M+m)\);
\[\frac{1}{a+\Delta a}=\frac{2}{r}-\frac{(u+\Delta u)^{2}}{\mu};\tag{b}\]
und wenn man (\emph{b}) von (\emph{a}) abzieht:
\[\frac{\Delta a}{a^{2}}-\frac{(\Delta a)^{2}}{a^{3}}+\ldots=\frac{2u\Delta u+(\Delta u)^{2}}{\mu}.\tag{c}\]

Nehmen wir an, dass der Stoss, und folglich \(\Delta u\), also auch \(\Delta a\), unendlich klein, gleich \(du\) und \(da\), sind, so wird die Relation (\emph{c}) zwischen diesen Incrementen:
\[\frac{da}{a^{2}}=\frac{2udu}{\mu},\tag{d}\]
und ergiebt sich daher unmittelbar, wenn man (\emph{a}) nach \(a\) und \(u\) differentiirt, \(r\) aber als constant ansieht.

3) Seien \(A_{0}\), \(A_{1}\), \(A_{2}\), \(\ldots\) die Oerter eines Planeten in Zeitpunkten, welche in unendlich kleinen einander gleichen Intervallen, deren \(m\) die Zeiteinheit ausmachen, auf einander folgen; also \(m.A_{0}A_{1}\), \(m.A_{1}A_{2}\), etc. seine Geschwindigkeiten in diesen Zeitpunkten (\Go{or-1-s10}{§. 10}). Wird nun der Planet bloss von der Sonne angezogen, und bewegt er sich daher rein elliptisch, so wird man stets dieselben sechs Elemente seiner Bewegung finden, mag man sie aus dem Orte \(A_{0}\) und der Geschwindigkeit \(m.A_{0}A_{1}\), oder aus dem Orte \(A_{1}\) und der Geschwindigkeit \(m.A_{1}A_{2}\), u. s. w. nach den in \Go{or-1-s53}{§. 53} gegebenen Vorschriften ableiten. Wird aber die Bewegung des Planeten um die Sonne durch die Anziehung eines oder mehrerer anderer Körper gestört, so werden diese Systeme von Elementen von einem Zeitpunkte zum anderen etwas Weniges von einander verschieden ausfallen, und man kann sich daher die gestörte Bewegung auch als eine elliptische vorstellen, bei welcher die Elemente sich fortwährend ändern. Wir wollen diese Elemente, zum Unterschiede von den bisher gebrauchten, bloss von den Säcularstörungen afficirten \Sp{mittleren Elementen}, die \Sp{momentanen Elemente} nennen.

4) Sei die Bewegung des Planeten eine gestörte, und die ihn zur Zeit \(T\) störende Kraft \(=X\). Es ist dieses \(X\) gleich dem Incremente der Geschwindigkeit des Planeten, wenn die Kraft eine Zeiteinheit hindurch, ohne sich zu ändern, auf ihn gewirkt hat. Denkt man sich daher die störende Kraft den Planeten durch Stösse treibend, \NFolio{MB4}{306}welche sich in jedem Zeitelemente \(dt\) wiederholen (\Go{or-1-s20}{§§. 20} und \Go{or-1-s21}{21}), so ist \(Xdt\) die Geschwindigkeit, welche dem Planeten durch den Stoss im Zeitpunkte \(T\) mitgetheilt wird; \(X_{1}dt\) die Geschwindigkeit durch den nächstfolgenden, ein Zeitelement später eintretenden Stoss, wenn \(X_{1}\) die störende Kraft in diesem späteren Zeitpunkte bezeichnet; u. s. w. Durch jeden dieser Stösse werden aber gleichzeitig die momentanen Elemente um ein unendlich Weniges geändert.

Um insbesondere die Aenderung von \(a\) zu finden, zerlege man die Kraft \(X\) in zwei, von denen \(U\) die Richtung der Bewegung hat, die andere \(V\) darauf perpendikular ist. Hierdurch zerlegt sich die durch den Stoss \(T\) erzeugte Geschwindigkeit \(Xdt\) in die Geschwindigkeit \(Udt\) und \(Vdt\) nach denselben Richtungen, und die Geschwindigkeit \(u\) in der Bahn gewinnt damit das Increment
\[du=Udt.\]
Durch diese von einem fremden Stoss bewirkte Aenderung von \(u\) erhält aber nach 2) die mittlere Entfernung, wenn sie zur Zeit \(T\) gleich \(a\) war, das Increment
\[da=\frac{2a^{2}}{\mu}udu=\frac{2a^{2}}{\mu}uUdt;\]
und eine ähnliche Aenderung erleidet \(a\) zu Anfange jedes neuen Zeitelements \(dt\). Die Geschwindigkeit, mit welcher sich \(a\) zur Zeit \(T\) ändert, ist hiernach
\[=\frac{da}{dt}=\frac{2a^{2}}{\mu}uU.\]

5) Um diese Geschwindigkeit von \(a\) berechnen zu können, muss zuvor noch die nach der Richtung der Bewegung geschätzte störende Kraft \(U\) bestimmt werden. Wir wollen das hierzu von \Sp{Lagrange} angegebene Verfahren gebrauchen, ein Verfahren, welches in seiner Allgemeinheit der ganzen höheren Mechanik zu grossem Nutzen gereicht hat, und welches sich für den vorliegenden Fall folgendergestalt am einfachsten und fasslichsten darstellen lassen möchte.

Befindet sich in \(S\) (\Go{or-fig-MB4_306.46}{Fig. 46}) die Sonne, in \(P\) der gestörte Planet, in \(P'\) der störende, dessen Masse, wie früher, \(m'\) heisse, so ist die störende Kraft aus zwei Componenten zusammengesetzt, von denen die eine, gleich \(Km':PP'^{2}\), die Richtung \(PP'\), die andere, gleich \(Km':SP'^{2}\), eine mit \(P'S\) parallele Richtung hat (\Go{or-1-s94}{§. 94}). Die nach einer beliebigen Richtung \(PQ\) geschätzte störende Kraft ist hiernach gleich der Summe dieser \NFolio{MB4}{307}beiden, nachdem man die erstere mit \(\cos PQ^{\wedge}PP'\), die letztere mit
\[\cos PQ^{\wedge}P'S=-\cos PQ^{\wedge}SP'\]
multiplicirt hat, also
\[=\frac{Km'}{PP'^{2}}\cdot\frac{PF}{PQ}-\frac{Km'}{SP'^{2}}\cdot\frac{GH}{PQ}=Z,\]
wenn \(F\), \(G\), \(H\) die Fusspunkte der von \(Q\) auf \(PP'\) und von \(P\), \(Q\) auf \(SP'\) gefällten Perpendikel sind.

\Figs{\OneFig{MB4_306.46}{46}}
Man nehme nun \(PQ\) unendlich klein an, so wird:
\[\frac{PF}{PP'^{2}}=\frac{1}{FP'}-\frac{1}{PP'}=\frac{1}{QP'}-\frac{1}{PP'},\]
und damit
\[Z=\frac{Km'}{PQ}\left(\frac{1}{QP'}-\frac{1}{PP'}-\frac{1}{SP'^{2}}(SH-SG)\right)\]

Es drückt aber \(Km'(\ldots)\) das Increment der Grösse
\[Km'\left(\frac{1}{PP'}-\frac{1}{SP'^{2}}\cdot SG\right)\]
aus, wenn \(P\) nach \(Q\) fortrückt. Man nennt diese Grösse die \Sp{störende Function} [Störungsfunction]. Um aus ihr die nach einer beliebigen Richtung geschätzte störende Kraft zu finden, hat man also ihr Increment zu bestimmen, wenn \(P\) um einen unendlich kleinen Raum \(PQ\) nach dieser Richtung fortbewegt wird, und das Increment durch diesen Raum zu dividiren.

Man setze, wie in \Go{or-1-s95}{§. 95},
\[SP=r,\quad SP'=r',\quad PP'=\varrho,\]
so ist
\[\cos S=\frac{r^{2}+r'^{2}-\varrho^{2}}{2rr'},\quad SG=r\cos S=\frac{r^{2}+r'^{2}-\varrho^{2}}{2r'},\]
und damit die störende Function, welche \(\Omega\) heisse:
\[\Omega=Km'\left(\frac{1}{\varrho}-\frac{r^{2}+r'^{2}-\varrho^{2}}{2r'^{3}}\right).\]

6) Werde nun für \(PQ\) der Weg selbst genommen, welchen der Planet in dem auf \(T\) folgenden Zeittheilchen \(dt\) zurücklegt, so ist die nach der Richtung dieses Weges geschätzte, vorhin mit \(U\) bezeichnete, störende Kraft
\[=\frac{(d\Omega)}{PQ},\]
wo \((d\Omega)\) die Aenderung bedeuten soll, welche die Function \(\Omega\) durch die wirkliche Ortsveränderung des Planeten \(P\) während des auf \(T\) \NFolio{MB4}{308}folgenden Elementes \(dt\) erfährt. Zugleich aber ist die Geschwindigkeit \(u=PQ:dt\), und folglich
\[\frac{da}{dt}=\frac{2a^{2}}{\mu}\cdot\frac{PQ}{dt}\cdot\frac{(d\Omega)}{PQ}=\frac{2a^{2}}{\mu}\cdot\frac{(d\Omega)}{dt}.\]

7) Es kommt nun zunächst auf die Berechnung der Function \(\Omega\) für die Zeit \(T\) an. Bezeichnen für diese Zeit \(l\) und \(l'\) die in der Bahn von \(P\) gerechneten Längen von \(P\) und \(P'\), und \(b'\) die Breite von \(P'\) in Bezug auf dieselbe Bahn, so ist (\Go{or-1-s96}{§. 96})
\[\varrho^{2}=r^{2}+r'^{2}-2rr'\cos b'\cos(l-l'),\]
und damit
\[\Omega=Km'\left(\frac{1}{\varrho}-\frac{r}{r'^{2}}\cos b'\cos(l-l')\right),\FnM{or11}\]\par\nobreak \FnT{or11}{Man sieht bald, wie man aus dieser Formel die in \Go{or-1-s95}{§. 95} erhaltenen Ausdrücke für die drei rechtwinklig coordinirten störenden Kräfte ableiten kann. Denn zuerst ist die nach der Richtung von \(r\) geschätzte Kraft gleich dem partiellen Differentialquotienten \[\frac{\partial\Omega}{\partial r}=-Km'\left(\frac{1}{\varrho^{2}}\frac{\partial\varrho}{\partial r}+\frac{1}{r'^{2}}\cos b'\cos(l-l')\right).\] \NPar Substituirt man hierin den aus der Gleichung für \(\varrho\) fliessenden Werth von \[\frac{\partial\varrho}{\partial r}=\frac{r}{\varrho}-\frac{r'}{\varrho}\cos b'\cos(l-l'),\] so findet sich der mit \(m'\) multiplicirte Theil der Kraft \(T\) in \Go{or-1-s95}{§. 95}. \NPar Ebenso erhält man die dort mit \(V\) bezeichnete Kraft durch eine Verrückung des Planeten um \(rdl\), während \(r\) ungeändert bleibt, also \[V=\frac{\partial\Omega}{r\partial l}.\] \NPar Um endlich die Kraft \(W\) zu finden, lege man dem Planeten eine Breite \(b\) in Bezug auf seine Bahn bei, wodurch \[\varrho^{2}=r^{2}+r'^{2}-2rr'[\sin b\sin b'+\cos b\cos b'\cos(l-l')]\] wird, und man bekommt \[W=\frac{\partial\Omega}{r\partial b},\] nachdem man in der Entwickelung dieses partiellen Differentialquotienten \(b=0\) gesetzt hat.}

\noindent worin noch für die Coordinaten \(r\), \(l\), \(r'\), \(l'\), \(b'\) ihre elliptischen Werthe, durch die zur Zeit \(T\) stattfindenden Elemente beider Bahnen ausgedrückt, zu setzen sind.

Lassen wir für's Erste die Excentricitäten und die gegenseitige Neigung beider Bahnen unberücksichtigt, so wird
\[\varrho^{2}=a^{2}+a'^{2}-2aa'\cos(\lambda-\lambda'),\]
\NFolio{MB4}{309}\[\Omega=Km'\left(\frac{1}{\varrho}-\frac{a}{a'^{2}}\cos(\lambda-\lambda')\right)=\frac{1}{2}Km'\sum A_{i}\cos i(\lambda-\lambda'),\FnM{or12}\]\par\nobreak \FnT{or12}{Aus diesem mittleren Werthe von \(\Omega\) ergeben sich nach voriger Anmerkung die von den Excentricitäten unabhängigen störenden Kräfte in der Richtung des Radius \[\frac{\partial\Omega}{\partial a}=\frac{1}{2}Km'\sum\frac{\partial A_{i}}{\partial a}\cos i(\lambda-\lambda'),\] und perpendikular darauf in der Bahnebene \[\frac{\partial\Omega}{a\partial\lambda}=-\frac{1}{2}Km'\sum iA_{i}\sin i(\lambda-\lambda'),\] Ausdrücke, welche mit den auf ganz andere Weise in \Go{or-1-s158}{§. 158} gefundenen vollkommen übereinstimmen.}

\noindent worin \(A_{i}\) eine Function von \(a\), \(a'\) und der Stellenzahl \(i\) ist (\Go{or-1-s157}{§§. 157} und \Go{or-1-s158}{158}).

Um hieraus den Werth von \(\Omega\), insofern er von den Excentricitäten abhängig ist, zu ermitteln, hat man statt der mittleren Werthe der beiden Radien und der beiden Längen ihre elliptischen
\[r=a+x,\quad l=\lambda+y,\quad r'=a'+x',\quad l'=\lambda'+y'\]
zu setzen (\Go{or-1-s159}{§. 159}), wo
\[\begin{aligned} x&=-ae\cos(\lambda-\omega)+\frac{1}{2}ae^{2}[1-\cos 2(\lambda-\omega)]+\ldots, \\ y&=2e\sin(\lambda-\omega)+\frac{5}{4}e^{2}\sin 2(\lambda-\omega)+\ldots, \\ x'&=-a'e'\cos(\lambda'-\omega')+\frac{1}{2}a'e'^{2}[1-\cos 2(\lambda'-\omega')]+\ldots, \\ y'&=2e'\sin(\lambda'-\omega')+\frac{5}{4}e'^{2}\sin 2(\lambda'-\omega')+\ldots \end{aligned}\]
ist (\Go{or-1-s51}{§. 51}). Der Anfang der dazu nöthigen Rechnung ist der in \Go{or-1-s159}{§. 159} geführten ähnlich. Es wird nämlich, wenn man jenen mittleren Werth von \(\Omega\) gleich \(O\) setzt, der elliptische
\[\begin{aligned} \Omega=O&+x\frac{\partial O}{\partial a}+y\frac{\partial O}{\partial\lambda}+x'\frac{\partial O}{\partial a'}+y'\frac{\partial O}{\partial\lambda'} \\ &+\frac{1}{2}x^{2}\frac{\partial^{2}O}{\partial a^{2}}+xy\frac{\partial^{2}O}{\partial a\partial\lambda}+xx'\frac{\partial^{2}O}{\partial a\partial a'}+\ldots+\frac{1}{6}x^{3}\frac{\partial^{3}O}{\partial a^{3}}+\ldots \end{aligned}\]

Ohne aber diese Rechnung hier anfangen, und noch weniger sie weiter ausführen zu wollen, so erhellet schon aus der dortigen und aus früheren ähnlichen Rechnungen, dass, bis zu welcher Ordnung der Excentricitäten man auch fortgehen mag, alle Glieder in der Reihenentwickelung von \(\Omega\) von der Form
\NFolio{MB4}{310}\[Km'.C\cos(i\lambda-i'\lambda'+\gamma)\]
sein werden, wo \(C\) und \(\gamma\) Functionen der Elemente beider Bahnen sind, \(i\) und \(i'\) aber ganze Zahlen bedeuten, die alle positiven und negativen Werthe, Null nicht ausgeschlossen, annehmen können.

Endlich ist klar, dass eine Reihe von derselben Form für \(\Omega\) auch dann sich ergeben muss, wenn noch auf den vorhin weggelassenen Factor \(\cos b'\) mit Rücksicht genommen wird. Denn es ist
\[\begin{aligned} \cos b'&=1-\frac{1}{2}\sin b'^{2}+\ldots=1-\frac{1}{2}\sin\iota^{2}\sin(\lambda'-\vartheta)^{2}+\ldots \\ &=1-\frac{1}{4}\iota^{2}[1-\cos 2(\lambda'-\vartheta)]+\ldots, \end{aligned}\]
mit welcher nach den geraden Potenzen der Neigung fortgehenden Reihe ein Theil der Glieder in der vorigen Entwickelung von \(\Omega\) multiplicirt werden muss. Offenbar aber können dadurch keine Glieder von anderer Form, als der schon bemerkten, zum Vorschein kommen.

Nach diesem Allen kann die für \(\Omega\) sich bildende Reihe ausgedrückt werden durch
\[\Omega=Km'[A+\sum C\cos(i\lambda-i'\lambda'+\gamma)],\]
mit der Erinnerung, dass in dem summatorischen Gliede \(i\) und \(i'\) nicht zugleich \(=0\) anzunehmen sind, indem das dadurch entstehende, von \(\lambda\) und \(\lambda'\) freie und bloss von den Elementen abhängige Glied schon durch \(A\) sich dargestellt findet.

8) In der Reihe für \(\Omega\) sind, streng genommen, nicht bloss die mittleren Längen \(\lambda\) und \(\lambda'\), sondern auch \(A\), \(C\) und \(\gamma\), als Functionen der zur Zeit \(T\) stattfindenden Elemente beider Planeten, mit \(T\) selbst veränderlich. Da aber die Aenderungen der Elemente, als von den gegenseitigen Störungen herrührend, \(m'\) oder \(m\) zum Factor haben, und \(\Omega\) eine mit \(m'\) multiplicirte Grösse ist, so sind, wenn wir bloss die erste Potenz der Massen berücksichtigen, \(A\), \(C\) und \(\gamma\) als constant zu betrachten.

Unter dieser Annahme, die von jetzt an fest gehalten werden soll, ist \(\lambda\) die einzige in \(\Omega\) vorkommende Grösse, welche sich bei der Bewegung des Planeten \(P\) ändert, und man wird folglich die durch diese Bewegung während \(dt\) entstehende Aenderung von \(\Omega\) finden, wenn man \(\Omega\) bloss nach \(\lambda\) differentiirt, also:
\[(d\Omega)=-Km'd\lambda\sum iC\sin(i\lambda-i'\lambda'+\gamma).\]

Hiermit und weil
\NFolio{MB4}{311}\[d\lambda=ndt\text{ und }\mu=K(M+m)\]
ist, findet sich nach 6) die Geschwindigkeit von \(a\):
\[\frac{da}{dt}=-\frac{m'}{M+m}.2a^{2}n\sum iC\sin(i\lambda-i'\lambda'+\gamma).\]

Es sind aber \(n\) und \(n'\) die Geschwindigkeiten von \(\lambda\) und \(\lambda'\), und daher
\[\sin(i\lambda-i'\lambda'+\gamma)\text{ die Geschwindigkeit von }-\frac{\cos(i\lambda-i'\lambda'+\gamma)}{in-i'n'};\]
mithin muss
\[a=\frac{m'}{M+m}\cdot 2a^{2}\sum\frac{in}{in-i'n'}C\cos(i\lambda-i'\lambda'+\gamma)+\text{Const.}\]
sein. Der mit \(T\) sich ändernde Theil von \(a\) besteht demnach aus periodischen Gliedern, welche von dem jedesmaligen Stande der beiden Planeten gegen einander und gegen ihre Apsiden und Knoten abhängen. Auch kann keines dieser Glieder die unbestimmte Form \(\frac{0}{0}\) annehmen, oder unendlich gross werden, weil \(i\) und \(i'\) nie zugleich Null sind, und das Verhältnis \(n:n'\) incommensurabel ist.

\emph{Die von der ersten Potenz der störenden Masse abhängigen Störungen der mittleren Entfernung sind demnach, wie weit man auch die Approximation in Beziehung auf die Excentricitäten und die Neigung treiben mag, keine säcularen, sondern bloss periodische Störungen.}

Da endlich bei zwei oder mehreren störenden Planeten die Totalstörung, so lange nur die ersten Potenzen der Massen berücksichtigt werden, einfach der Summe der von den einzelnen Planeten bewirkten Störungen gleich ist (\Go{or-1-s163}{§. 163}), \emph{so muss der bloss für Einen störenden Planeten bewiesene Satz auch bei jeder beliebigen Anzahl solcher Körper in Richtigkeit sein.}

\Head{\HeadMark{1-h1226}{II. Ueber die Methode der speciellen Störungen}II. Ueber die Methode der speciellen Störungen.}
Die im dritten und vierten Abschnitte dargestellte Methode, die Störungen zu berechnen, welche ein Himmelskörper in dem Laufe eines anderen hervorbringt, beruht auf der Entwickelung von Reihen, welche nach den Potenzen der Excentricitäten und der gegenseitigen Neigung der Bahnen beider Körper fortgehen. Soll daher diese Methode angewendet werden können, so müssen, damit die Reihen \NFolio{MB4}{312}schnell genug convergiren, die Excentricitäten und die Neigung nur klein sein. Werden diese Bedingungen nicht erfüllt, was namentlich bei den Kometen und mehr oder weniger bei den kleinen Planeten der Fall ist, so muss man auf eine andere Methode bedacht sein, welche von Reihenentwickelungen frei ist. Eine solche andere Methode ist die der \Sp{speciellen Störungen}. Sie besteht im Wesentlichen darin, dass man, wenn die momentanen Elemente des gestörten Planeten für einen gewissen Zeitpunkt (Anh. I. 3) gegeben sind, einen von diesem Punkte anfangenden Zeitraum, innerhalb dessen auf die Geschwindigkeiten, mit denen sich die Elemente ändern, die Aenderungen selbst noch keinen merkbaren Einfluss haben, durch einander nahe genug liegende Zeitpunkte in gleiche Theile theilt; dass man mit den Elementen im Anfangspunkte, die Geschwindigkeiten berechnet, mit denen sich die Elemente in diesem und den folgenden Theilpunkten ändern, und dass man hierauf aus diesen Geschwindigkeiten und aus den Werthen der Elemente im Anfangspunkte, nach einem unter dem Namen der \Sp{mechanischen Quadratur} bekannten Verfahren, ihre Werthe für jeden der übrigen Theilpunkte ableitet, um somit durch Interpolation ihre Werthe für irgend einen dazwischen fallenden Zeitpunkt, und aus diesen nach bekannten Regeln die Coordinaten des gestörten Körpers für denselben Zeitpunkt, berechnen zu können.

Während daher die erstere Methode allgemeine Formeln für die Zusätze aufstellt, welche an den mit gewissen mittleren Elementen nach der elliptischen Theorie berechneten Coordinaten der Störungen wegen anzubringen sind, und wonach diese Zusätze für jeden Zeitpunkt ohne Weiteres berechnet werden können, vermag die letztere Methode bloss die Geschwindigkeiten der Elemente durch allgemeine Formeln auszudrücken, und kann aus den für einen gewissen Zeitpunkt gegebenen Elementen zu denen eines späteren Zeitpunktes nicht auf einmal, sondern nur schrittweise durch Berechnung der nach und nach eintretenden Aenderungen gelangen.

Es ist nicht meine Absicht, hier eine nähere Anleitung zur Berechnung dieser speciellen Störungen zu geben. Man findet alles deshalb zu wissen Nöthige zusammengestellt in zwei in den \emph{Berliner Jahrbüchern} für 1837 und 1838 enthaltenen Abhandlungen \Sp{Encke's}: \emph{Ueber mechanische Quadratur} und \emph{Ueber die Berechnung der speciellen Störungen}, worin ihr Verfasser die ihm früher von \Sp{Gauss} über diese Gegenstände mitgetheilten und später von ihm selbst bei Kometen und den kleinen Planeten so häufig angewendeten Formeln und Methoden veröffentlicht und mit einer reichen Anzahl die practische \NFolio{MB4}{313}Anwendung betreffender Bemerkungen, so wie mit einem ausführlichen Beispiele, begleitet hat.\Fn{Einen Nachtrag zu der oben angeführten Abhandlung bildet der Aufsatz von \Sp{Encke}, \emph{Ueber die Variation der Constanten bei der Planetenbewegung}, im \emph{Berliner Jahrbuche} für 1855. In neuerer Zeit zieht man in der Regel vor, direct die Störungen der drei Coordinaten an Stelle der Störungen der sechs Bahnelemente zu berechnen. Die einschlagenden Vorschriften sind für rechtwinklige Coordinaten zuerst von \Sp{Encke} (\emph{Berliner Monatsbericht} vom Novbr. 1851 und \emph{Berliner Jahrbuch} für 1858) und von G. P. \Sp{Bond}, \emph{On some applications of the method of mechanical Quadratures}, May 1849 (in den \emph{Memoirs of the American Academy of arts and sciences}, Vol. IV), für Polarcoordinaten von \Sp{Brünnow} (\emph{Astronomische Nachrichten} Nr. 808), und in der ihm eigenthümlichen Form von \Sp{Hansen} (\emph{Astron. Nachrichten} Nr. 799--801, ferner Nr. 823--826) entwickelt worden. A. d. H.}

Für gegenwärtigen Zweck setze ich nur hinzu, dass man zu den Formeln für die Geschwindigkeiten, mit denen sich die momentanen Elemente des gestörten Planeten ändern, mit Hülfe desselben Principes gelangen kann, dessen wir uns im Obigen bei der Bestimmung der Geschwindigkeit der mittleren Entfernung bedienten. Es wird nämlich jede der Gleichungen, welche die Elemente, durch die Coordinaten und deren Geschwindigkeiten ausgedrückt, darstellen (\Go{or-1-s53}{§. 53}), nach den Elementen und den Geschwindigkeiten differentiirt, und sodann für das Differential jeder Geschwindigkeit die mit dem Differential der Zeit multiplicirte Kraft gesetzt, welche nach der Richtung der Geschwindigkeit wirkt, worauf, wenn man noch jede dieser Gleichungen mit letzterem Differential dividirt, die gesuchten Ausdrücke für die Geschwindigkeiten der Elemente hervorgehen.

So ist z. B. die Geschwindigkeit, mit welcher sich die Länge \(l\) des Planeten ändert,
\[=l'=\frac{\sqrt{\mu p}}{rr},\]
folglich die Geschwindigkeit, mit welcher der Planet in perpendikularer Richtung auf dem Radius in der Ebene der Bahn fortgeht,
\[=rl'=\frac{\sqrt{\mu p}}{r}.\]
Das Differential dieser Geschwindigkeit ist gleich \(\frac{1}{2}\sqrt{\frac{\mu}{p}}.\frac{dp}{r}\). Setzen wir daher die nach derselben Richtung wirkende, im Früheren mit \(V\) bezeichnete Kraft gleich \(Km'Q\), wo \(Q\) eine aus \Go{or-1-s95}{§. 95} bekannte Function der Coordinaten des gestörten und des störenden Planeten ist, so wird
\[\frac{1}{2}\sqrt{\frac{\mu}{p}}\cdot\frac{dp}{r}=Km'Qdt,\] \NFolio{MB4}{314}und somit die Geschwindigkeit der Aenderung des halben Parameters:
\[\frac{dp}{dt}=2Km'\sqrt{\frac{p}{\mu}}.rQ=\frac{m'}{M+m}.2n\sqrt{a^{3}p}.rQ,\]
weil \(\mu=K(M+m)=n^{2}a^{3}\) ist.

Statt einer weiteren Ausführung dieses Gegenstandes will ich zum Schlusse des Ganzen noch einen Satz entwickeln, durch den man, sollte er auch nicht bei der wirklichen Berechnung von Nutzen sein, von den Aenderungen, welche die verschiedenen Elemente eines Planeten durch eine augenblickliche Störung erleiden, wenigstens eine sehr anschauliche Uebersicht gewinnt.

1) Befindet sich die Sonne in \(S\) und der Planet zu einer gewissen Zeit \(T\) in \(P\), so ist seine elliptische Bewegung gegeben, wenn noch der zweite Brennpunkt \(F\) der Ellipse, oder ihr zwischen \(S\) und \(F\) mitten inne liegender Mittelpunkt \(M\) gegeben ist. Denn erstens ist die Ebene der Ellipse einerlei mit der Ebene des Dreieckes \(SPF\), und daher ihrer Lage nach gegeben. Sodann ist ihre grosse Axe gleich \(SP+FP\), ihre Excentricität gleich \(SF:(SP+FP)\), und ihr Perihel liegt von \(S\) aus nach der Richtung \(FS\), wodurch ihre Grösse, Form und Lage in der Ebene \(SPF\) gegeben sind. Endlich ist mit der grossen Axe auch die Umlaufszeit bekannt; hierdurch aber und daraus, dass der Planet zur Zeit \(T\) sich in \(P\) befindet, lässt sich sein Ort in der Ellipse für jeden anderen Zeitpunkt ermitteln.

2) Empfängt nun der Planet in \(P\), bis wohin er in der durch \(S\), \(P\) und \(F\) bestimmten Ellipse fortgegangen ist, einen fremdartigen Stoss, so wird er eine andere Ellipse zu beschreiben anfangen, deren zweiter Brennpunkt \(F'\) und deren Mittelpunkt \(M'\) sei. Die Elemente der letzteren Ellipse werden eben so durch \(S\), \(P\) und \(F'\), wie die der ersteren durch \(S\), \(P\) und \(F\), bestimmt sein, und man wird die durch den Stoss bewirkte Aenderung der Elemente des Planeten vollständig anzugeben vermögen, wenn man die Aenderung des Ortes des zweiten Brennpunktes, oder auch die damit parallele und halb so grosse Ortsänderung des Mittelpunktes der Ellipse zu bestimmen im Stande ist. So wird z. B. die grosse Axe um \(F'P-FP\) sich ändern, und die Apsidenlinie wird aus der Richtung \(FS\) in \(F'S\) übergehen.

3) Um die Verrückung von \(F\) oder \(M\) jetzt näher zu bestimmen, stelle die in der Ebene \(SPM\) enthaltene Linie \(PQ\) (\Go{or-fig-MB4_315.47}{Fig. 47}) die Geschwindigkeit des Planeten in \(P\) vor dem Stosse dar. Die ihm durch den Stoss ertheilte Geschwindigkeit sei gegen erstere sehr klein und \(\equiv QR\), folglich \(PR\) die Geschwindigkeit unmittelbar nach \NFolio{MB4}{315}demselben. Werde ferner die Excentricität der Ellipse so klein angenommen, dass ihr Quadrat vernachlässigt, und mithin die Ellipse selbst als ein Kreis angesehen werden kann (\Go{or-1-s42}{§. 42}), dessen Mittelpunkt vor dem Stosse \(M\) ist, und dessen Halbmesser \(MP\) nach der Natur des Kreises in der Ebene \(SPQ\) auf \(PQ\) perpendikular steht. Aus gleichem Grunde wird nach dem Stosse der Mittelpunkt \(M'\) in der Ebene \(SPR\) in einer auf \(PR\) perpendikularen Linie liegen.

4) Man kennt somit die Richtung, nach welcher hin der Punkt \(M'\) von \(P\) aus liegt, und es ist nur noch übrig die Länge von \(PM'\) zu bestimmen. Zu dem Ende erinnere man sich des Satzes, dass die Flächengeschwindigkeit von einer Planetenbahn zur anderen der Quadratwurzel aus dem Parameter proportional ist (\Go{or-1-s52}{§. 52}). Nun sind die Flächengeschwindigkeiten vor und nach dem Stosse gleich den Dreiecksflächen \(SPQ\) und \(SPR\), und die halben Parameter gleich den mittleren Entfernungen \(MP\) und \(M'P\) oder den Halbmessern der beiden Kreise, wegen Vernachlässigung des Quadrats der Excentricität (\Go{or-1-s49}{§. 49}). Es verhält sich demnach
\[\sqrt{MP}:\sqrt{M'P}=SPQ:SPR.\]

\Figs{\OneFig{MB4_315.47}{47}}
Es ist aber
\[SPQ=\frac{1}{2}SP.PQ.\sin SPQ\]
und
\[SPR=\frac{1}{2}SP.PR.\sin SPR.\]

Weil ferner die Winkel \(SPQ\) und \(SPR\) nur sehr wenig von einander verschieden sind und überdies wegen der geringen Excentricität nur wenig von \(90^{\circ}\) abweichen, so sind ihre Sinus einander gleich zu achten, und es verhält sich daher
\[\sqrt{MP}:\sqrt{M'P}=PQ:PR,\]
oder, wenn man auf \(PM'\) ein Stück \(PN\) von solcher Länge abschneidet, dass sich
\[PM:PN=PQ:PR\tag{a}\]
verhält:
\NFolio{MB4}{316}\[\sqrt{PM}:\sqrt{PM'}=PM:PN,\]
folglich
\[PM:PN=PN:PM';\]
und wenn man noch auf \(PM'\) eine Linie \(PO=PM\) abträgt:
\[PO:ON=PN:NM',\]
also \(ON=NM'\), weil \(PO\) und \(PN\) nur sehr wenig von einander verschieden sind.

5) Nehmen wir noch an, dass die Richtung \(QR\) des Stosses, und somit auch \(M'\), in der Ebene \(SPQM\) enthalten sei. Wegen der rechten Winkel \(MPQ\) und \(NPR\) sind alsdann die Winkel \(MPN\) und \(QPR\) einander gleich, und deshalb und wegen (\emph{a}) die Dreiecke \(MPN\) und \(QPR\) einander ähnlich, folglich auch \(MN\) auf \(QR\) perpendikular.

\emph{Sind demnach der Mittelpunkt \(M\) einer nahe kreisförmigen Planetenbahn, der Ort \(P\) des Planeten, seine auf \(MP\) sehr nahe perpendikulare Geschwindigkeit \(PQ\), und eine ihm durch einen Stoss in \(P\) in der Ebene der Bahn mitgetheilte gegen \(PQ\) sehr kleine Geschwindigkeit \(QR\) gegeben, so findet man die durch den Stoss bewirkte Verrückung des Mittelpunktes von \(M\) nach \(M'\) dadurch, dass man in der Bahnebene durch \(P\) und \(M\) zwei resp. auf \(PR\) und \(QR\) perpendikulare Linien zieht, und dass man, wenn diese sich in \(N\) schneiden, von \(P\) nach \(N\) zu eine Linie \(PO=PM\) abträgt und \(NM'=ON\) macht, so dass \(M'\) und \(O\) auf entgegengesetzte Seiten von \(N\) fallen.}

6) Ist die Richtung \(QR\) des Stosses auf der Bahnebene \(SPQ\) perpendikular, so ändert diese ihre Lage und wird \(SPR\), in welcher der neue Mittelpunkt \(M'\) dieselbe Lage, wie \(M\), gegen \(S\) und \(P\) hat.

\Sp{Zusätze}. \emph{a}) Setzen wir in dem noch Folgenden fest, dass der Stoss, wie in 5), in der Bahnebene selbst geschehe, und nehmen wir zuerst den speciellen Fall an, dass seine Richtung in dieser Ebene auf \(PQ\) perpendikular sei, so ist es auch \(MN\) auf \(PM\). Alsdann fallen \(O\) und \(M'\) mit \(N\) zusammen, und es steht daher auch \(MM'\) auf \(QR\) rechtwinklig.

\emph{b}) Fällt \(QR\) in \(PQ\) selbst, sei es nach \(P\) zu, oder nach der entgegengesetzten Seite, so haben \(PQ\) und \(PR\), folglich auch \(PM\) und \(PM'\), einerlei Richtung, und es ist daher auch in diesem Falle \(MM'\) auf \(QR\) rechtwinklig.

\emph{c}) In allen übrigen Fällen weicht \(MM'\) von der auf \(QR\) perpendikularen Lage \(MN\) ab. Indessen kann die grösste Abweichung \NFolio{MB4}{317}nur \(19^{\circ}\,28'\) (\(=\operatorname{arc}\operatorname{tang}\frac{1}{2}\sqrt{\frac{1}{2}}\)) betragen. So gross findet sich nämlich das Maximum des Winkels an der Spitze \(M\) eines Dreieckes \(NMM'\), welches die Eigenschaft hat, dass der Fusspunkt \(O\) eines von der Spitze auf die Basis \(NM'\) gefällten Perpendikels ausserhalb der Basis fällt, während zugleich \(ON=NM'\) ist.

\emph{d}) Wird das Dreieck \(PQR\) um \(P\) im Sinne der Bewegung des Planeten (nach links) um \(90^{\circ}\) gedreht, so fällt es in das Dreieck \(PMN\), und \(QR\) erhält einerlei Richtung mit \(MN\). Man kann daher auch sagen: \emph{die Richtung, nach welcher \(M\) fortrückt, weiche von der Richtung des Stosses, nachdem diese um \(90^{\circ}\) im Sinne der Planetenbewegung gedreht worden, nie allzu bedeutend, höchstens um \(19\frac{1}{2}^{\circ}\), ab.}

Mit Hülfe des so ausgedrückten Satzes kann man sich von der Beschaffenheit der Aenderungen der Elemente im Allgemeinen, ob und welche von ihnen wachsen, welche abnehmen, immer leicht Rechenschaft geben.

Bewegt sich z. B. der Planet \(P\) in einem widerstehenden Mittel, und wirkt daher auf ihn unausgesetzt eine störende Kraft nach der entgegengesetzten Richtung seiner Bewegung, so rückt nach jenem Satze der Mittelpunkt \(M\) stetig nach \(P\) hin; die mittlere Entfernung \(MP\) wird folglich immer kleiner, und damit auch die Umlaufszeit. Wenn daher, um diesen Gegenstand noch etwas näher in's Auge zu fassen, \(M_{0}\), \(M_{1}\), \(M_{2}\), \(\ldots\) (\Go{or-fig-MB4_317.48}{Fig. 48}) die Oerter von \(M\) in Zeitpunkten, die um einander gleiche Zeitelemente getrennt sind, und \(P_{0}\), \(P_{1}\), \(P_{2}\), \(\ldots\) die gleichzeitigen Oerter von \(P\) bezeichnen, so liegt \(M_{1}\) von \(M_{0}\) nach \(P_{0}\) hin, \(M_{2}\) von \(M_{1}\) nach \(P_{1}\) hin, u. s. w.; und da zugleich \(P_{0}P_{1}\), \(P_{1}P_{2}\), \(\ldots\) Bogenelemente sind, welche \(M_{0}\), \(M_{1}\), \(\ldots\) zu Mittelpunkten haben, so ist die Bewegung von \(P\) der Bewegung des Endpunktes eines gespannten, sich über der Curve \(M_{0}M_{1}M_{2}\ldots\) aufwickelnden und damit immer kürzer werdenden Fadens vergleichbar.

\Figs{\OneFig{MB4_317.48}{48}}
Weil ferner bei der nahe constanten Geschwindigkeit von \(P\) die davon abhängige störende Kraft nahe constant bleibt, so werden auch die von letzterer abhängigen Verrückungen des Mittelpunktes \(M_{0}M_{1}\), \(M_{1}M_{2}\), \(\ldots\) nahezu einander gleich sein; und weil überdies die Richtung, nach welcher sich \(M\) bewegt, auf der des Planeten \(P\) perpendikular ist, so wird die Bewegung von \(M\) der von \(P\) in dem Verhältnisse von \(M_{0}M_{1}\) zu \(P_{0}P_{1}\) nahe ähnlich sein. Der Mittelpunkt der Bahn eines in einem widerstehenden Mittel sich bewegenden Planeten \NFolio{MB4}{318}wird daher während jedes Umlaufes des Planeten einen kleinen Kreis beschreiben, und darin stets um \(90^{\circ}\) hinter dem gleichzeitigen Orte des Planeten in seiner Bahn zurück sein; dabei wird während jedes Umlaufes die mittlere Entfernung \(MP\) um die Peripherie des kleinen Kreises kleiner werden, indem sich um eben so viel der vorhin gedachte Faden aufwickelt. --- Man sehe \Go{or-fig-MB4_318.49}{Fig. 49}, wo \(A\), \(B\), \(C\), \(D\) und \(a\), \(b\), \(c\), \(d\) gleichzeitige Oerter von \(P\) und \(M\) vorstellen.

Noch erhellet aus dieser Kreisbewegung von \(M\), dass die Apsidenlinie \(MS\), während der Planet vom Perihel \(A\) zum Aphel \(C\) fortgeht, aus der Lage \(aS\) in \(cS\) übergehend, sich rückwärts dreht, und während der anderen Hälfte der Umlaufszeit sich wieder vorwärts bewegt; dass endlich die Excentricität, gleich \(MS:MP\), am kleinsten gleich \(bS:bB\), und am grössten gleich \(dS:dD\) ist, wenn sich der Planet zwischen Perihel und Aphel in der Mitte, resp. in \(B\) und \(D\), befindet.

\Figs{\OneFig{MB4_318.49}{49}}
\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{2}{Abhandlungen}
\UnitStart{2}{No. 2}{2. Elementare Herleitung des Newton’schen Gesetzes aus den Kepler’schen Gesetzen der Planetenbewegung (1845)}
\Source{\emph{Crelle’s Journal}~31 (1846). \emph{Gesammelte Werke}~IV (1887), pp.~319--324}
\PaperTitle{\NFolio{MB4}{319}Elementare Herleitung des Newton'schen Gesetzes aus den Kepler'schen Gesetzen der Planetenbewegung.}
\Center{[Crelle's Journal, Band 31, Seite 174--177. 1845.]}
\NFolio{MB4}{321}Eine Ellipse kann als die rechtwinklige Projection eines Kreises auf eine Ebene betrachtet werden, und folglich die Bewegung eines Planeten \(P\) in einer Ellipse als die Projection der Bewegung eines anderen Körpers \(Q\) in einem Kreise auf die Ebene der Planetenbahn. Nach einem bekannten Satze der Mechanik wird alsdann auch die beschleunigende Kraft \(V\), welche die elliptische Bewegung von \(P\) bewirkt, die Projection der beschleunigenden, die Kreisbewegung von \(Q\) erzeugenden Kraft \(W\) auf die Ebene der Planetenbahn sein.

Diese Betrachtung giebt uns ein leichtes Mittel an die Hand, um mit Hülfe ganz elementarer Sätze die einen Planeten \(P\) treibende Kraft \(V\) zu bestimmen. Es sei (\Go{or-fig-MB4_322.1}{Fig. 1}) \(AB\) die grosse Axe gleich \(2a\), \(C\) der Mittelpunkt, \(CD\) die halbe kleine Axe, \(e\) die Excentricität und \(p\) der halbe Parameter der Ellipse, in welcher sich der Planet \(P\) um die in dem einen Brennpunkte \(S\) ruhende Sonne bewegt. Man beschreibe über \(AB\) als Durchmesser einen Kreis und gebe diesem eine solche Neigung, gleich \(i\), gegen die Ebene der Ellipse, dass die rechtwinklige Projection des auf \(AB\) normalen Halbmessers \(CE\) auf diese Ebene identisch mit \(CD\) wird; denn somit wird die Projection des Kreises auf dieselbe Ebene die Ellipse selbst sein. Da hiernach \(CDE\) ein rechter Winkel, und
\[CE=CB=SD\]
zufolge der Haupteigenschaften der Brennpunkte ist, so sind die Dreiecke \(CDE\) und \(DCS\) einander gleich und ähnlich, mithin
\[DE=CS,\text{ und }\frac{DE}{CE}=\frac{CS}{CB}\text{ oder }\sin i=e,\]
d. h. \emph{dem über die grosse Axe einer Ellipse beschriebenen Kreise muss, wenn von ihm die Ellipse als rechtwinklige Projection soll betrachtet werden können, eine solche Neigung gegen die Ebene der Ellipse gegeben werden, dass der Sinus dieser Neigung der Excentricität der Ellipse gleich ist.}

\NFolio{MB4}{322}Ueberdies hat man
\[\cos i^{2}=\frac{CD^{2}}{CE^{2}}=\frac{CD^{2}}{CB}\cdot\frac{1}{CB}=\frac{p}{a}.\]

\Figs{\OneFig{MB4_322.1}{1}}
Bei der Bewegung von \(P\) in der Ellipse und von \(Q\) im Kreise soll nun immer \(P\) die Projection von \(Q\) und mithin die Linie \(SP\) die Projection der Linie \(SQ\) sein. Die Flächengeschwindigkeit von \(SP\), oder die Fläche, welche \(SP\) in der Zeiteinheit überstreicht, setze man gleich \(\frac{1}{2}c\), und die Flächengeschwindigkeit von \(SQ\) gleich \(\frac{1}{2}k\), so ist die Fläche \(c\) die Projection der Fläche \(k\), folglich
\[c=k\cos i,\quad k^{2}=\frac{c^{2}}{\cos i^{2}}=\frac{a}{p}c^{2},\text{ also }\frac{k^{2}}{a}=\frac{c^{2}}{p}.\]

Da nach Kepler's zweitem Gesetze \(c\) constant, und daher nach der allbekannten Schlussweise die auf \(P\) wirkende Kraft \(V\) nach \(S\) gerichtet ist, so wird auch \(k\) constant sein; die auf \(Q\) wirkende Kraft \(W\) wird die Richtung \(QS\) haben, und es wird \(V\), als die Projection von \(W\), gleich \(\frac{SP}{SQ}\cdot W\) sein.

Wir wollen nun zunächst die Kraft \(W\) zu bestimmen suchen und deshalb durch die den Kreis in \(Q\) berührende Linie \(QR\) die Geschwindigkeit von \(Q\) ausdrücken. Damit wird \(k\) gleich dem Doppelten des Dreiecks \(SQR\) sein, also, wenn \(L\) den Fusspunkt des von \(S\) auf \(CQ\) gefällten Perpendikels bezeichnet,
\[k=LQ\cdot QR,\text{ folglich }QR=\frac{k}{LQ}.\]

\NFolio{MB4}{323}Es ist aber, wenn bei einem beliebig sich in einer Curve bewegenden Körper die Kraft, welche die Bewegung erzeugt, in eine Tangential- und eine Normalkraft zerlegt wird, letztere stets dem Quadrate der Geschwindigkeit, dividirt durch den Halbmesser der Krümmung, gleich. Hiernach ist die auf \(Q\) nach der Richtung \(QC\) wirkende Normalkraft
\[N=\frac{QR^{2}}{a}=\frac{k^{2}}{a\cdot LQ^{2}}=\frac{c^{2}}{p\cdot LQ^{2}}.\]
Zugleich aber ist \(N\), als die nach der Richtung \(QC\) geschätzte Kraft \(W\), gleich \(\frac{LQ}{SQ}\cdot W\), und daher
\[W=\frac{SQ}{LQ}\cdot N=\frac{c^{2}}{p}\cdot\frac{SQ}{LQ^{3}},\]
und somit endlich die gesuchte, auf \(P\) wirkende Kraft
\[V=\frac{SP}{SQ}\cdot W=\frac{c^{2}}{p}\cdot\frac{SP}{LQ^{3}}.\]

Es lässt sich aber leicht zeigen, dass \(LQ=SP\) ist. Denn fällt man von \(Q\) auf \(AB\) das Perpendikel \(QM\), so verhält sich
\[MQ:LS=CQ:CS=CE:DE=MQ:PQ;\]
folglich ist \(LS=PQ\). Die bei \(L\) und \(P\) rechtwinkligen Dreiecke \(QLS\) und \(SPQ\) sind daher einander gleich und ähnlich; folglich ist
\[LQ=SP.\]
Hierdurch wird
\[V=\frac{c^{2}}{p}\cdot\frac{1}{SP^{2}}.\]

\emph{Die Kraft, welche einen Planeten nach der Sonne treibt, ist daher umgekehrt dem Quadrate seiner Entfernung von der Sonne proportional, und dieses nicht bloss für einen und denselben Planeten, sondern auch von einem zum anderen}, weil das Verhältniss \(c^{2}:p\) zufolge des dritten Kepler'schen Gesetzes von einer Planetenbahn zur anderen constant ist.

\Sp{Zusatz}. Die eben gemachte Construction ist in so fern noch merkwürdig, als sich aus ihr für die Ellipse, wenn diese als die rechtwinklige Projection eines Kreises auf eine Ebene definirt wird, ein sehr einfacher synthetischer Beweis der Haupteigenschaften ihrer Brennpunkte ableiten lässt.

Ist nämlich \(S\) ein fester Punkt in der Ebene eines Kreises und \(Q\) ein beliebiger Punkt in der Peripherie desselben, und fällt man von \(Q\) und \(S\) auf die durch \(S\) und \(Q\) zu legenden Durchmesser des Kreises die Perpendikel \(QM\) und \(LS\), so verhalten sich dieselben
\NFolio{MB4}{324}\[MQ:LS=CQ:CS,\]
wenn \(C\) des Kreises Mittelpunkt bezeichnet; d. h. die Entfernungen der Punkte \(Q\) und \(S\) von den durch \(S\) und \(Q\) zu legenden Durchmessern stehen in einem constanten Verhältnisse.

Es werde nun der Kreis auf eine durch \(CS\) zu legende Ebene rechtwinklig projicirt, und es sei dabei \(P\) die Projection von \(Q\), und \(D\) die Projection von \(E\), als dem Endpunkte des auf \(CS\) perpendikularen Halbmessers, so verhält sich
\[PQ:MQ=DE:CE,\]
und wenn man diese Proportion mit der vorigen zusammensetzt:
\[PQ:LS=DE:CS;\]
d. h. die Entfernungen eines beliebigen Punktes \(Q\) in der Peripherie und eines festen Punktes \(S\) in der Ebene eines Kreises, und zwar die Entfernung des Punktes \(Q\) von einer durch \(S\) und den Mittelpunkt \(C\) des Kreises gelegten festen Ebene, die des Punktes \(S\) von einer durch \(Q\) und \(C\) gelegten Geraden, stehen in einem constanten Verhältnisse.

Bestimmt man folglich die Lage der Projectionsebene so, dass \(DE=CS\) wird, oder vielmehr umgekehrt: bestimmt man im Durchmesser \(AB\), in welchem die Projectionsebene den Kreis schneidet, den Punkt \(S\) solchergestalt, dass
\[CS=DE\]
und mithin, wegen der dann congruenten Dreiecke \(CDE\) und \(DCS\)
\[SD=CE=\frac{1}{2}AB\]
wird, so wird \(PQ=LS\); woraus, weil alsdann die Dreiecke \(SPQ\) und \(QLS\) congruiren,
\[SP=LQ\]
folgt.

Auf gleiche Weise zeigt sich, wenn man in \(AB\) die Linie \(DE\) von \(C\) nach \(F\) auf die andere Seite von \(C\) trägt, oder auch
\[FD=\frac{1}{2}AB\]
macht und von \(F\) auf \(CQ\) das Perpendikel \(FK\) fällt, dass dann \(FP=KQ\) ist. Wegen \(FC=CS\) ist aber auch \(KC=CL\) und daher
\[FP+SP=KQ+LQ=2CQ=AB,\]
welches die zu beweisende Eigenschaft der Brennpunkte \(F\) und \(S\) ist.

\selectlanguage{latin}\frenchspacing
\UnitStart{3}{No. 3}{3. Variationum quas elementa motus perturbati planetarum subeunt nova et facilis evolutio (1844)}
\Source{Leipzig, 1844; \emph{Crelle’s Journal}~32 (1846). \emph{Gesammelte Werke}~IV (1887), pp.~325--342}
\PaperTitle{\NFolio{MB4}{325}Variationum quas elementa motus perturbati planetarum subeunt nova et facilis evolutio.}
\Center{[Crelle's Journal, Band 32, S. 106--118. 1844.]}
\NFolio{MB4}{326}Programma quo ad lectionem publicam \emph{de structura systematis nostri solaris} muneris professionis ordinariae adeundi caussa hora XI. die XXIV. m. octobris a. MDCCCXLIV in aula academica Lipsiensi patrio sermone habendam observantissime invitat \Sp{Augustus Ferdinandus Mœbius}, professor ordinarius designatus. Lipsiae typis excudit C. P. Melzerus.

\ShortRule
\NFolio{MB4}{327}Cuivis astronomicorum calculorum perito notum est, duas esse methodos, quibus mutuae corporum coelestium perturbationes in computum vocentur. Una, quae \emph{methodus perturbationum absolutarum} vocatur, formulas proponit, quibus corporis perturbati coordinatae polares, i. e. longitudo, latitudo et radius vector, tempore et quantitatibus constantibus exprimuntur, ita ut ad locum corporis pro dato tempore inveniendum sola substitutio hujus specialis valoris temporis in formulis istis generalibus requiratur. Verum enim vero quum ejusmodi formulas tunc tantum ea, qua sufficit, acie evolvere liceat, si excentricitas et inclinatio orbitae corporis perturbati parvae sunt, quod solummodo in planetis majoribus eorumque satellitibus accidit: pro planetis minoribus et pro cometis alia sub nomine \emph{methodi perturbationum specialium} cognita adhiberi solet methodus, --- quamquam horum quoque corporum perturbationes priori methodo subjicere vir ill. \Name{Hansen} nostris temporibus feliciter conatus est\Fn{\Sp{Hansen}, \emph{Ermittelung der absoluten Störungen in Ellipsen von beliebiger Excentricität und Neigung}. Gotha 1843. [\emph{Mémoire sur le calcul des perturbations qu'éprouvent les comètes}, Pariser Preisschrift 1846, ferner drei Abhandlungen \emph{über die Berechnung der absoluten Störungen der kleinen Planeten} 1856, 57, 59 nebst \emph{Tafeln der Egeria} 1867, in den \emph{Schriften der K. Sächs. Gesellschaft der Wissenschaften zu Leipzig}.]}.

Methodus haec altera in consideratione nititur, corpus perturbatum circa corpus primarium, puta planetam circa solem, si vis perturbatrix subito cesset, secundum Kepleri leges motu elliptico progressurum esse ultima prioris orbitae particula perfecte determinando; quum autem illius vis impulsus continuo iterentur, elementa motus elliptici, quem corpus quovis temporis momento sequi studeat, continuo mutari. Hinc altera methodus eo tendit, ut ex elementis ellipticis, quae temporis quodam momento locum habuerunt, elliptica alius momenti elementa derivet, quippe ex quibus locus corporis ad hoc posterius tempus pertinens secundum regulas, quae elliptico motui \NFolio{MB4}{328}competunt, notissimas calculari possit. Jam si haec duo temporis momenta perparum inter se distarent, evolutione tantum formularum differentialium opus esset, quibus variationes elementorum motus elliptici, singulo, ut ita dicam, vis perturbatricis impulsu productae, exprimuntur. Quum vero istud temporis intervallum haud raro annos, imo longam interdum annorum seriem complectatur, formulae illae differentiales a priori momento usque ad posterius integrandae sunt. Haec autem integratio ob nimiam formularum complicationem directe institui nequit et idcirco ope quadraturae, quam vocant, mechanicae absolvenda est.

Utriusque harum methodorum prima fundamenta geometra summus \Name{Eulerus} posuit; et formulas quidem differentiales, quibus elementorum variationes secundum methodum posteriorem calculantur, in dissertatione enucleavit, quae tomo XII. \emph{Nov. Comment. Petrop.} anni 1768 inserta est: \emph{Methodus facilis motus corporum coelestium utcunque perturbatos ad rationem calculi astronomici revocandi}. Eaedem formulae, licet sub forma paulum mutata, exhinc diversimodo ab aliis evolutae sunt, ut a \Name{Lagrangio}, a \Name{Laplacio}, a \Name{Besselio}; ultimo denique tempore ab \Name{Enckio} in \emph{Ephemeridibus Berolinensibus} anni 1837, et quidem ea sub forma, sub qua a \Name{Gaussio} quondam cum eo hae formulae communicatae fuerant. Jam si, oblata mihi nunc scribendi occasione, earundem formularum explicationem rursus in medium protuli, id propterea a me factum est, quod in elaborando libro anno praeterlapso a me edito (\emph{Die Elemente der Mechanik des Himmels etc.}) in modum incidi, quo ad istas formulas, ut mihi saltem videtur, simplicius et facilius, quam, quas alii secuti sunt, rationibus pervenire licet.

His formulis evolutis, epilogi instar in variationem inquisivi, cui locus centri ellipseos perturbatae subjectus est. Quum enim, ut in fine istius libri ostendi, ex variatione centri variationes elementorum motus facillime derivari possint, et in orbitis paulum excentricis inter directionem vis perturbantis et directionem, secundum quam centrum progreditur, memorabilis nexus intercedat, operae mihi pretium visum est, variationem centri, quam l. c. geometriae tantum elementaris ope et ratione approximativa exploravi, nunc formularum analyticarum adjumento accuratius determinare. Sed rem ipsam aggrediar eamque ita exponam, ut etiam ab iis, qui in calculis physico-astronomicis minus versati sunt, facile intelligi queat.

\SecKey{3-s1}§. 1. Vocentur \(S\) et \(P\) loca solis et planetae, quem initio a perturbationibus liberum ideoque in ellipsi progredientem statuimus, \NFolio{MB4}{329}cujus unum focum sol occupat; focus alter designetur per \(F\). Ponendo igitur ellipseos semiaxem majorem \(=a\), excentricitatem \(=e\), longitudinem perihelii in orbitae plano numeratam \(=\omega\) et dehinc puncti \(F\) longitudinem \(=\omega+180^{\circ}\), longitudinem planetae in orbita veram \(=l\) et radium vectorem planetae \(=r\), erunt in triangulo \(SFP\) latera
\[SF=2ae,\quad SP=r,\quad FP=2a-r\]
secundum notissimam ellipseos proprietatem, et angulus
\[PSF=\omega+180^{\circ}-l;\]
ergo
\[(2a-r)^{2}=4aaee+rr-4aer\cos(\omega+180^{\circ}-l),\]
quae aequatio facile contrahitur in
\[\EqKey{or-eq-1276-1}a(1-ee)=r+er\cos(l-\omega),\tag{1}\]
sive ponendo
\[\EqKey{or-eq-1276-2}a(1-ee)=p,\tag{2}\]
quae linea \(p\) tertia proportionalis ad semiaxem majorem et minorem est et semiparameter ellipseos vocatur:
\[\EqKey{or-eq-1276-1S}\frac{p}{r}=1+e\cos(l-\omega).\tag{1*}\]

Ponatur adhuc brevitatis gratia
\[\EqKey{or-eq-1277-3}e\cos(\omega+180^{\circ}-l)=-e\cos(l-\omega)=x,\tag{3}\]
\[\EqKey{or-eq-1277-4}e\sin(\omega+180^{\circ}-l)=+e\sin(l-\omega)=y,\tag{4}\]
ita ut \(ax\) et \(ay\) projectiones sint lineae \(ae\) a sole usque ad centrum ellipseos ductae, una in radium vectorem, altera in lineam radio normalem. Dehinc formula \Go{or-eq-1276-1S}{(1*)}, quae aequationem ellipseos polarem sistit, mutatur in
\[\EqKey{or-eq-1277-1SS}\frac{p}{r}=1-x.\tag{1**}\]

\SecKey{3-s2}§. 2. Relatione inter coordinatas planetae polares \(r\) et \(l\) eruta, quotientes differentiales \(\frac{dr}{dt}\) et \(\frac{dl}{dt}\) sive celeritates indagemus, quibus coordinatae istae temporis \(t\) decursu variantur. Ac primum quidem relatio inter has celeritates, quae \(r_{\prime}\) et \(l_{\prime}\) appellentur\Fn{in \emph{Elementis mech. coel.} \Go{or-1-s43}{§. 43} scripsimus \(r'\) et \(l'\).}, protinus fluit ex differentiatione formulae \Go{or-eq-1276-1S}{(1*)}:
\[\EqKey{or-eq-1278-5}\frac{pr_{\prime}}{rr}=e\sin(l-\omega).l_{\prime}=yl_{\prime}.\tag{5}\]

Ut autem celeritatum unamquamque seorsim noscamus, secunda lex Kepleri adhuc in usum vocanda est, quae areas a radio vectore \NFolio{MB4}{330}descriptas tempori proportionales esse enunciat. Constat nimirum ex elementis geometriae, sectorem a radio per tempusculum \(dt\) descriptum esse \(=\frac{1}{2}rrdl\). Denotando igitur rationem peripheriae ad diametrum per \(\pi\) et motum planetae medium per \(n\), quibus area ellipseos fit \(=\pi a\sqrt{ap}\), et tempus revolutionis planetae \(=\frac{2\pi}{n}\), lex illa Kepleri ad hanc nos proportionem ducit:
\[\frac{1}{2}rrdl:\pi a\sqrt{ap}=dt:\frac{2\pi}{n},\]
ex qua
\[rrl_{\prime}=na\sqrt{ap}\]
sequitur, et si praeterea
\[\EqKey{or-eq-1279-6}\mu=nna^{3}\tag{6}\]
ponimus:
\[\EqKey{or-eq-1279-7}l_{\prime}=\frac{\sqrt{\mu p}}{rr},\tag{7}\]
et hoc valore ipsius \(l_{\prime}\) in \Go{or-eq-1278-5}{(5)} substituto:
\[\EqKey{or-eq-1279-8}r_{\prime}=\sqrt{\frac{\mu}{p}}.y.\tag{8}\]

Caeterum ex physices coelestis elementis notum est, esse
\[\EqKey{or-eq-1280-9}nna^{3}=K(M+m),\tag{9}\]
ubi \(M\) et \(m\) massas solis et planetae et \(K\) vim acceleratricem significant, qua a corpore, cujus massa \(=1\), aliud corpus in distantia \(=1\) ab illo dissitum attrahitur.

\SecKey{3-s3}§. 3. Ut ex formulis hucusque evolutis, si elementa motus \(a\), \(n\), \(e\), \(\omega\), et una coordinatarum \(r\) et \(l\) data sunt, coordinata altera et celeritates \(r_{\prime}\) et \(l_{\prime}\) computari possunt, ita vicissim earundem formularum ope elementa motus determinare licet, si temporis quodam momento coordinatarum utraque et earum celeritates datae sunt et quantitas \(\mu\) cognita supponitur. Tunc enim invenitur \(p\) ex \Go{or-eq-1279-7}{(7)}, \(x\) ex \Go{or-eq-1277-1SS}{(1**)}, \(y\) ex \Go{or-eq-1278-5}{(5)} vel \Go{or-eq-1279-8}{(8)}, \(e\) et \(\omega\) ex \Go{or-eq-1277-3}{(3)} et \Go{or-eq-1277-4}{(4)} conjunctim, \(a\) ex \Go{or-eq-1276-2}{(2)} et \(n\) ex \Go{or-eq-1279-6}{(6)}.

Inprimis notatu digna est formula, qua elementum \(a\) per \(r\), \(r_{\prime}\) et \(l_{\prime}\) exhibetur. Prodit enim ex formulis \Go{or-eq-1276-2}{(2)}, \Go{or-eq-1277-3}{(3)}, \Go{or-eq-1277-4}{(4)} et \Go{or-eq-1277-1SS}{(1**)}:
\[\frac{p}{a}=1-ee=1-xx-yy=1-\left(1-\frac{p}{r}\right)^{2}-yy,\]
et divisione per \(p\) facta:
\[\EqKey{or-eq-1282-10}\frac{1}{a}=\frac{2}{r}-\frac{p}{rr}-\frac{yy}{p},\tag{10}\] \NFolio{MB4}{331}et formulis \Go{or-eq-1279-7}{(7)} et \Go{or-eq-1279-8}{(8)} in usum vocatis:
\[\EqKey{or-eq-1282-11}\frac{1}{a}=\frac{2}{r}-\frac{rrl_{\prime}^{2}+r_{\prime}^{2}}{\mu};\tag{11}\]
ex quo theorema illud memorabile sequitur:

\emph{Ad determinandum semiaxem majorem sive distantiam planetae a sole mediam sufficere radium vectorem et quantitatem celeritatis, qua planeta in orbita progreditur, neutiquam vero hujus celeritatis etiam directionem requiri.}

Planetae enim celeritatem si in duas alias resolvimus, quarum una directionem radii habet, altera huic directioni normalis est, manifesto habemus celeritates \(r_{\prime}\) et \(rl_{\prime}\); quapropter celeritas planetae ipsa est \(=\sqrt{(r_{\prime}^{2}+rrl_{\prime}^{2})}\), a qua et ab \(r\) elementum \(a\) pendere formula \Go{or-eq-1282-11}{(11)} nos docet.

Caeterum quoniam vi acceleratrice, cujus directio in orbitam corporis normalis est, quantitas celeritatis corporis non mutatur, ex theoremate modo allato adhuc concludere licet:

\emph{Axem majorem ellipseos, qua planeta perturbatus ingreditur, quantitatem immutatam servaturum esse, si vis perturbans orbitae planetae semper normalis insistat.}

\SecKey{3-s4}§. 4. Supponamus jam, planetam temporis momento, quo locum per coordinatas \(r\) et \(l\) datum occupat et celeritate quoad quantitatem et directionem per \(r_{\prime}\) et \(l_{\prime}\) plane definita incedit, ictu infinite parvo alicunde oriundo secundum directionem in plano orbitae contentam pulsari, quo celeritates \(r_{\prime}\) et \(l_{\prime}\) incrementa infinite parva \(dr_{\prime}\) et \(dl_{\prime}\) capiant. Hinc planeta, qui ante istud momentum in ellipsi movebatur, cujus elementa ex \(r\), \(l\), \(r_{\prime}\) et \(l_{\prime}\) ratione modo exposita computari possunt, post ictum in ellipsi paululum ab illa diversa procedere incipiet, quippe cujus elementa ex quantitatibus \(r\), \(l\), \(r_{\prime}+dr_{\prime}\) et \(l_{\prime}+dl_{\prime}\) ad idem momentum spectantibus calculanda sunt.

Variationes igitur, quas elementa motus ob ictum subeunt, inveniemus, si formulas, quae inter elementa et \(r\), \(l\), \(r_{\prime}\), \(l_{\prime}\) locum tenent, secundum elementa et celeritates \(r_{\prime}\), \(l_{\prime}\) differentiamus, coordinatas \(r\), \(l\) vero et quantitatem \(\mu\), quae natura sua constans est, immutatas linquimus. Efficitur hoc modo ex \Go{or-eq-1279-7}{(7)}, \Go{or-eq-1277-1SS}{(1**)}, \Go{or-eq-1279-8}{(8)} et \Go{or-eq-1282-11}{(11)}:
\[\EqKey{or-eq-1288-12}\sqrt{\frac{\mu}{p}}dp=2rrdl_{\prime},\tag{12}\]
\[\begin{gathered} dx=-\frac{dp}{r},\quad dr_{\prime}=\sqrt{\frac{\mu}{p}}dy-\frac{1}{2}\sqrt{\frac{\mu}{p^{3}}}\cdot ydp, \\ \frac{\mu da}{aa}=2rrl_{\prime}dl_{\prime}+2r_{\prime}dr_{\prime}; \end{gathered}\] \NFolio{MB4}{332}et si in his formulis pro \(dp\), \(l_{\prime}\) et \(r_{\prime}\) valores ex \Go{or-eq-1288-12}{(12)}, \Go{or-eq-1279-7}{(7)} et \Go{or-eq-1279-8}{(8)} substituuntur:
\[\EqKey{or-eq-1288-13}\sqrt{\frac{\mu}{p}}dx=-2rdl_{\prime},\tag{13}\]
\[\sqrt{\frac{\mu}{p}}dy=dr_{\prime}+\frac{rry}{p}dl_{\prime},\tag{14}\]
\[\sqrt{\frac{\mu}{p}}da=2\frac{aa}{p}ydr_{\prime}+2aadl_{\prime}.\tag{15}\]

Inventis \(dx\) et \(dy\) sine mora variationes elementorum \(e\) et \(\omega\) exhiberi possunt. Est enim secundum \Go{or-eq-1277-3}{(3)} et \Go{or-eq-1277-4}{(4)}
\[ee=xx+yy,\quad \operatorname{tang}(l-\omega)=-\frac{y}{x},\]
et dehinc differentiando:
\[ede=xdx+ydy,\tag{16}\]
\[\frac{d\omega}{\cos(l-\omega)^{2}}=\frac{xdy-ydx}{xx},\]
sive
\[\EqKey{or-eq-1289-17}eed\omega=xdy-ydx.\tag{17}\]

\SecKey{3-s5}§. 5. Investigemus nunc effectum ictus, qui planetae celeritatem infinite parvam plano orbitae normalem tribuit, quae \(dw\) vocetur et positiva accipiatur, si sursum, i. e. versus boream, directa est. Combinatione hujus celeritatis cum celeritate \(rl_{\prime}\), quae in plano orbitae radio vectori normaliter insistit, nova oritur \(=rl_{\prime}\), quae itidem radio normalis est et cum priori \(rl_{\prime}\) angulum facit \(=\frac{dw}{rl_{\prime}}\) brevitatis caussa per \(d\sigma\) designandum. Ejusmodi igitur ictu planum orbitae circa radium vectorem tanquam axem per angulum eundem \(d\sigma\) volvitur, dum celeritates \(rl_{\prime}\) et \(r_{\prime}\) et dehinc etiam motus in plano omnino non mutantur.

Notissima est ratio, qua situs plani orbitae versus planum aliquod fundamentale, puta versus planum ecliptices, \emph{inclinatione} et \emph{longitudine nodi ascendentis} determinatur. Videamus igitur, quantum haec duo elementa, quae \(\iota\) et \(\vartheta\) dicam, rotatione orbitae per angulum \(d\sigma\) varientur. Projiciantur in hunc finem planetae et nodi ascendentis ante et post ictum loca in sphaeram coelestem ex sole, utpote centro, in \(P\), \(N\) et \(N'\), et ducantur tres circuli maximi \(NN'\), \(NP\) et \(N'P\), qui erunt ii, in quibus sphaera planum fundamentale, planum orbitae ante ictum idemque postea secat. Hinc anguli, quos circuli \NFolio{MB4}{333}\(NP\) et \(N'P\) cum circulo \(NN'\) faciunt, erunt
\[=\iota\text{ et }\iota+d\iota,\text{ angulus }NPN'=d\sigma;\]
denique si punctum circuli fundamentalis \(NN'\), a quo in hoc circulo longitudines numerantur, vocaveris \(A\), erunt arcus
\[AN=\vartheta,\quad AN'=\vartheta+d\vartheta,\text{ ergo }NN'=d\vartheta;\]
arcus fractus \(AN+NP=l\), ideoque \(NP=l-\vartheta\).

In triangulo sphaerico \(NN'P\) sunt igitur latera
\[NN'=d\vartheta,\quad NP=\lambda\Sic{40}-\vartheta,\]
anguli iis oppositi
\[=d\sigma,\quad 180^{\circ}-\iota-d\iota,\]
et tertius angulus \(=\iota\); ergo
\[\cos(\iota+d\iota)=\cos(d\sigma)\cos\iota-\sin(d\sigma)\sin\iota\cos(\lambda\Sic{41}-\vartheta)\]
et
\[\sin(\iota+d\iota):\sin(d\sigma)=\sin(\lambda\Sic{42}-\vartheta):\sin(d\vartheta);\]
unde sequitur neglectis, ut par est, altioribus potestatibus differentialium \(d\iota\) et \(d\vartheta\):
\[\EqKey{or-eq-1292-18}d\iota=\cos(\lambda\Sic{43}-\vartheta)d\sigma\text{ et }d\vartheta=\frac{\sin(\lambda-\vartheta)}{\sin\iota}\Sic{44}d\sigma.\tag{18}\]
Atque his formulis variationes, quas elementa \(\iota\) et \(\vartheta\) ob rotationem orbitae per angulum \(d\sigma\) sive propter ictum in orbita\Sic{45} normalem experiuntur, determinatae sunt.

Probe vero adhuc notandum est, variatione situs orbitae variari etiam longitudinem \(l\). Haec enim, quum per arcum fractum \(AN+NP\) repraesentetur, progrediente nodo ex \(N\) in \(N'\) mutatur in \(AN'+N'P\) et idcirco incrementum capit
\[dl=AN'-AN-(NP-N'P),\]
vel si ex \(N'\) in \(NP\) perpendiculum \(N'R\) demittitur:
\[dl=NN'-NR.\]
Est autem
\[NR=NN'\cos N'NP=d\vartheta.\cos\iota;\]
ergo
\[dl=(1-\cos\iota)d\vartheta.\]
Denique per se patet, eodem incremento longitudinem non solum planetae, sed etiam cujusvis alius puncti in orbitae plano, ergo etiam longitudinem \(\omega\) perihelii, augendam esse.

\SecKey{3-s6}§. 6. Postquam ostensum est, quantum elementa motus elliptici variantur, si temporis quopiam momento celeritas planetae caussa \NFolio{MB4}{334}aliqua externa, quam ictum appellavimus, infinite parum variatur, facile est videre, quomodo effectus, quem vis aliqua planetam continuo perturbans producit, explorari possit. Ejusmodi enim vis eodem modo, ut quaelibet alia vis acceleratrix, in eo se exserere censenda est, ut initio cujusvis elementi temporis celeritas planetae secundum quamlibet directionem aestimata incrementum capiat, quod vi secundum eandem directionem aestimatae et per temporis elementum multiplicatae aequale est.

Statuamus, ut antea, locum, quem planeta temporis quodam momento occupat, per \(r\) et \(l\), et celeritatem, quam hoc momento adeptus est, per \(r_{\prime}\) et \(l_{\prime}\) definiri. Jam si vis, quae eodem momento planetam perturbat, secundum radium vectorem, secundum directionem, quae in plano per radium et directionem celeritatis ducendo ipsi radio normalis est, et secundum directionem eidem plano normalem in tres vires resolvitur per \(P\), \(Q\), \(R\) nuncupandas: celeritates, quae ex resolutione celeritatis planetae secundum easdem directiones oriuntur, et quae sunt \(=r_{\prime}\), \(rl_{\prime}\) et \(0\), incrementa \(Pdt\), \(Qdt\) et \(Rdt\) accipient ideoque mutabuntur in \(r_{\prime}+Pdt\), \(rl_{\prime}+Qdt\) et \(Rdt\), --- dummodo adhuc vires \(P\), \(Q\), \(R\) positivae vel negativae iisdem sub conditionibus numerentur, sub quibus celeritates \(r_{\prime}\), \(rl_{\prime}\) et \(dw\) (\Go{or-3-s5}{art. 5}) vel positivas vel negativas aestimavimus.

Planeta igitur, qui per elementum \(dt\), quod momentum memoratum proxime praecedebat, in ellipsi movebatur ope quantitatum \(r\), \(l\), \(r_{\prime}\) et \(l_{\prime}\) determinanda, per elementum \(dt\) proxime sequens in ellipsi incedet, cujus elementa ex
\[r,\quad l,\quad r_{\prime}+Pdt,\quad l_{\prime}+\frac{Q}{r}dt\]
prodeunt, et cujus planum a plano prioris ellipseos in radio vectore sub angulo
\[d\sigma=\frac{dw}{rl_{\prime}}=\frac{Rdt}{rl_{\prime}}\]
secatur. Hinc prioris ellipseos elementis et quantitatibus auxiliaribus ab iis pendentibus per \(p\), \(x\), \(y\), \(a\), \(e\), \(\omega\), \(\iota\), \(\vartheta\), posterioris per \(p+dp\), \(x+dx\), \(\ldots\) expressis, incrementa \(dp\), \(dx\), \(\ldots\) reperientur, si in formulis \Go{or-eq-1288-12}{(12)}, \Go{or-eq-1288-13}{(13)}, \(\ldots\) \Go{or-eq-1289-17}{(17)}
\[Pdt\text{ et }\frac{Q}{r}dt\text{ pro }dr_{\prime}\text{ et }dl_{\prime},\]
et in \Go{or-eq-1292-18}{(18)}
\[\frac{R}{rl_{\prime}}dt=\frac{rR}{\sqrt{\mu p}}dt\text{ pro }d\sigma\]
substituuntur.

\NFolio{MB4}{335}Quo facto, et si praeterea brevitatis gratia
\[\EqKey{or-eq-1297-19}\sqrt{\frac{p}{\mu}}\cdot P=P_{1},\quad \sqrt{\frac{p}{\mu}}\cdot Q=Q_{1},\quad \sqrt{\frac{p}{\mu}}\cdot R=R_{1}\tag{19}\]
positum fuerit, efficietur
\[dp=2rQ_{1}dt,\quad dx=-2Q_{1}dt,\quad dy=P_{1}dt+\frac{ry}{p}Q_{1}dt,\]
\[\EqKey{or-eq-1297-20}da=2\frac{aa}{p}yP_{1}dt+\frac{2aa}{r}Q_{1}dt,\tag{20}\]
\[\EqKey{or-eq-1297-21}ede=xdx+ydy=yP_{1}dt+\left(\frac{ryy}{p}-2x\right)Q_{1}dt,\tag{21}\]
\[\EqKey{or-eq-1297-22}eed\omega=xdy-ydx=xP_{1}dt+\left(\frac{rx}{p}+2\right)yQ_{1}dt.\tag{22}\]

Ex \Go{or-eq-1282-10}{(10)} et \Go{or-eq-1277-1SS}{(1**)} autem fluit
\[\begin{gathered} \frac{ryy}{p}-2x=2-\frac{p}{r}-2x-\frac{r}{a}=\frac{p}{r}-\frac{r}{a}, \\ \frac{rx}{p}+2=\frac{r}{p}+1. \end{gathered}\]

Harum transformationum ope, et si anomaliam veram
\[l-\omega=v\]
ponimus, unde
\[x=-e\cos v\text{ et }y=e\sin v\]
sequuntur, prodit:
\[da=2\frac{aae}{p}\sin v.P_{1}dt+2\frac{aa}{r}Q_{1}dt,\tag*{I.}\]
\[de=\sin v.P_{1}dt+\frac{1}{e}\left(\frac{p}{r}-\frac{r}{a}\right)Q_{1}dt,\tag*{II.}\]
\[d\omega=-\frac{1}{e}\cos v.P_{1}dt+\frac{p+r}{pe}\sin v.Q_{1}dt+(1-\cos\iota)d\vartheta,\tag*{III.}\]
(confer \Go{or-3-s5}{art. 5}). Denique formulae \Go{or-eq-1292-18}{(18)} nobis suppeditant:
\[d\iota=\frac{r}{p}\cdot\cos(\lambda\Sic{46}-\vartheta).R_{1}dt,\tag*{IV.}\]
\[d\vartheta=\frac{r}{p}\cdot\frac{\sin(\lambda-\vartheta)}{\sin\iota}\Sic{47}\cdot R_{1}dt.\tag*{V.}\]

\SecKey{3-s7}§. 7. Pauca de computatione virium perturbantium \(P\), \(Q\), \(R\), quae in his formulis occurrunt, addenda sunt. Quae vires, quum, aeque ac vis perturbans integra, massae planetae perturbantis proportionales sint, caeteroquin a mutuo situ solis, planetae perturbati et perturbantis dependeant, necessario productis \(Km'P_{0}\), \(Km'Q_{0}\), \(Km'R_{0}\) aequiparari poterunt, in quibus \(m'\) istam massam, \(K\), ut supra, vim attractivam unitatis massae in corpus unitate lineari ab ea distans, et \NFolio{MB4}{336}\(P_{0}\), \(Q_{0}\), \(R_{0}\) quantitates exprimunt, quae solummodo a coordinatis planetarum perturbati et perturbantis pendent. Has functiones pro datis assumentes\Fn{Ponendo planetae perturbantis radium vectorem \(=r'\), ejusdem longitudinem in orbita planetae perturbati numeratam \(=l'\), latitudinem ad eandem orbitam relatam \(=b'\) et \[\sqrt{[r^{2}+r'^{2}-2rr'\cos b'\cos(l-l')]}=\varrho,\] quae est distantia duorum planetarum a se invicem, tunc erit: \[\begin{aligned} P_{0}&=\left(\frac{1}{\varrho^{3}}-\frac{1}{r'^{3}}\right)r'\cos b'\cos(l-l')-\frac{r}{\varrho^{3}}, \\ Q_{0}&=-\left(\frac{1}{\varrho^{3}}-\frac{1}{r'^{3}}\right)r'\cos b'\sin(l-l'), \\ R_{0}&=\left(\frac{1}{\varrho^{3}}-\frac{1}{r'^{3}}\right)r'\sin b'. \end{aligned}\]} habebimus:
\[P_{1}=\sqrt{\frac{p}{\mu}}\cdot P=\sqrt{\frac{p}{\mu}}\cdot Km'P_{0},\]
sive, quum ex \Go{or-eq-1279-6}{(6)} et \Go{or-eq-1280-9}{(9)} sequatur
\[\frac{K}{\sqrt{\mu}}=\frac{na\sqrt{a}}{M+m}:\]
\[P_{1}=\frac{m'}{M+m}na\sqrt{ap}.P_{0},\]
et eodem modo
\[\begin{aligned} Q_{1}&=\frac{m'}{M+m}na\sqrt{ap}.Q_{0}, \\ R_{1}&=\frac{m'}{M+m}na\sqrt{ap}.R_{0}. \end{aligned}\]

\SecKey{3-s8}§. 8. Unius adhuc elementi determinanda restat variatio, longitudinis puta mediae in epocha, vel si mavis temporis, quo planeta perihelium transit. In hunc finem formulae prius evolvendae sunt, quibus pro dato temporis momento locus planetae ellipticus inveniri potest. Hoc vero facillime succedet inquirendo in relationem inter \(r\) et \(r_{\prime}=\frac{dr}{dt}\) exsistentem, quippe quae, si integrata fuerit, relationem inter \(r\) et \(t\) quaesitam suppeditabit.

Relatio, quae inter \(r\) et \(r_{\prime}\) locum habet, illico combinatione formularum \Go{or-eq-1279-8}{(8)} et \Go{or-eq-1282-10}{(10)} reperitur
\[\frac{r_{\prime}^{2}}{\mu}=\frac{2}{r}-\frac{p}{rr}-\frac{1}{a},\]
et si pro \(\mu\) et \(p\) valores ex \Go{or-eq-1279-6}{(6)} et \Go{or-eq-1276-2}{(2)} substituuntur:
\[\EqKey{or-eq-1302-23}\frac{rrr_{\prime}^{2}}{nnaa}=2ar-aa(1-ee)-rr=aaee-(a-r)^{2}.\tag{23}\]

\NFolio{MB4}{337}Loco ipsius \(r\) aliam nunc introducamus variabilem \(E\) ita, ut sit:
\[\EqKey{or-eq-1303-24}a-r=ae\cos E, \tag{24}\]
ergo
\[\EqKey{or-eq-1303-25}aaee-(a-r)^{2}=aaee\sin E^{2} \tag{25}\]
et
\[r_{\prime}=\frac{dr}{dt}=ae\sin E\frac{dE}{dt}.\]

Hac ratione formula \Go{or-eq-1302-23}{(23)} mutatur in
\[\frac{nnaa}{rr}\Sic{48}\frac{dE^{2}}{dt^{2}}=1,\]
sive \Go{or-eq-1303-24}{(24)}
\[ndt=\frac{r}{a}dE=(1-e\cos E)dE,\]
ex qua, peracta integratione, sequitur:
\[n(t-t_0)=E-e\sin E,\]
\(t_0\) denotante valorem temporis \(t\), quo
\[E=0,\quad \text{ergo}\quad r=a(1-e)\quad \text{et}\quad l=\omega,\]
uti ex \Go{or-eq-1303-24}{(24)} et \Go{or-eq-1276-1}{(1)} colligere licet; itaque \(t_0\) significat tempus, quo planeta perihelium permeat, et \(n(t-t_0)\) est motus medius planetae inde a transitu per perihelium usque ad finem temporis \(t\). Vocatur hic motus \emph{anomalia media}, quae cum longitudine perihelii in summam collecta dat \emph{longitudinem} planetae sic dictam \emph{mediam}. Quamobrem designando planetae tempore \(t\) anomaliam mediam et longitudinem mediam per \(M\) et \(\lambda\), et longitudinem mediam tempore epochae, i. e. pro \(t=0\), per \(\varepsilon\), erit
\[\EqKey{or-eq-1304-26}\begin{aligned} &\omega+M=\omega+n(t-t_0)=\lambda, \\ &\omega-nt_0=\varepsilon, \end{aligned} \tag{26}\]
ergo
\[\EqKey{or-eq-1304-27}\lambda=\varepsilon+nt, \tag{27}\]
et
\[\EqKey{or-eq-1304-28}M=E-e\sin E=\varepsilon+nt-\omega. \tag{28}\]

Secundum hanc formulam, si elementa \(n\), \(e\), \(\varepsilon\) et \(\omega\) nota fuerint, pro quovis tempore \(t\) angulum \(E\), qui \emph{anomalia excentrica} dicitur, computare valebimus. Inventa autem hac anomalia ope formularum \Go{or-eq-1303-24}{(24)} et \Go{or-eq-1276-1}{(1)} coordinatae \(r\) et \(l\), quibus planetae locus in orbita determinatur, innotescent.

\SecKey{3-s9}§. 9. Jam ut variatio elementi \(\varepsilon\) sive longitudinis mediae in epocha eliciatur, videamus antea, quantum anomalia media \(M\), quae per \(E\) et \(e\), ideoque ob \Go{or-eq-1303-24}{(24)} per \(r\), \(a\) et \(e\) definita est, propter variationes elementorum \(a\) et \(e\) mutetur.

\NFolio{MB4}{338}Differentiatione formularum \Go{or-eq-1304-28}{(28)} et \Go{or-eq-1303-24}{(24)} secundum \(M\), \(E\), \(e\) et \(a\) nanciscimur:
\[\begin{gathered} dM=(1-e\cos E)dE-\sin Ede, \\ (1-e\cos E)da=a\cos Ede-ae\sin EdE; \end{gathered}\]
ergo post eliminationem ipsius \(dE\):
\[ae\sin EdM+(1-e\cos E)^{2}da=a(\cos E-e)de.\]

Ex \Go{or-eq-1303-24}{(24)} autem fluit:
\[1-e\cos E=\frac{r}{a},\]
\[\cos E-e=\frac{a-r}{ae}-e=\frac{p-r}{ae}=-\frac{rx}{ae}, \tag{1**}\]
et ex \Go{or-eq-1303-25}{(25)} et \Go{or-eq-1302-23}{(23)} conjunctim:
\[aaee\sin E^{2}=\frac{rrr_{\prime}^{2}}{nnaa}=\frac{arryy}{p}\]
propter \Go{or-eq-1279-6}{(6)} et \Go{or-eq-1279-8}{(8)}; ergo
\[\sqrt{\frac{a}{p}}\cdot ydM+\frac{r}{aa}da=-\frac{x}{e}de.\]

Substituendo in hac formula pro \(da\) et \(de\) valores ex \Go{or-eq-1297-20}{(20)} et \Go{or-eq-1297-21}{(21)} prodit
\[\sqrt{\frac{a}{p}}.ydM=-\left(\frac{2r}{p}+\frac{x}{ee}\right)yP_1dt-\left[2+\frac{x}{ee}\left(\frac{ryy}{p}-2x\right)\right]Q_1dt,\]
vel paullo simplicius, si in coefficiente ipsius \(Q_1\) \(ee-yy\) pro \(xx\), ac deinde \(\frac{r}{p}+1\) pro \(\frac{rx}{p}+2\) (\Go{or-3-s6}{art. 6}) ponimus:
\[dM=-\sqrt{\frac{p}{a}}\cdot\left(\frac{2r}{p}+\frac{x}{ee}\right)P_1dt-\sqrt{\frac{p}{a}}\cdot\frac{y}{ee}\left(\frac{r}{p}+1\right)Q_1dt.\]

\SecKey{3-s10}§. 10. Quum sit \Go{or-eq-1304-26}{(26)}
\[M+\omega=\lambda,\]
si variationi anomaliae mediae modo erutae addimus variationem longitudinis perihelii in \Go{or-eq-1297-22}{(22)} exhibitam, assequemur variationem longitudinis mediae
\[=\left[\frac{x}{ee}-\sqrt{\frac{p}{a}}\cdot\left(\frac{2r}{p}+\frac{x}{ee}\right)\right]P_1dt+\frac{y}{ee}\left(1-\sqrt{\frac{p}{a}}\right)\left(\frac{r}{p}+1\right)Q_1dt.\]

Atque haec est variatio, quam longitudo media per temporis elementum \(dt\) subit non ob planetae progressum medium per idem tempusculum, qui est \(=ndt\), sed propter simultaneas variationes elementorum \(a\), \(e\), \(\omega\), ex quibus et ex \(r\) longitudo media derivari potest \NFolio{MB4}{339}(confer \Go{or-3-s8}{art. 8}). Erit igitur, si hanc partialem ipsius \(\lambda\) variationem per \((d\lambda)\) et totalem per \(d\lambda\) exprimimus:
\[\EqKey{or-eq-1311-29}d\lambda=(d\lambda)+ndt. \tag{29}\]

Haec vero partialis variatio \((d\lambda)\) erit simul variatio \(d\varepsilon\) longitudinis mediae in epocha, dummodo hanc longitudinem non per \(\varepsilon=\lambda-nt\), ut in \Go{or-eq-1304-27}{(27)}, sed, respectu habito continuae variationis motus medii \(n\), per
\[\varepsilon=\lambda-\int_{0}^{t}ndt \tag{30}\]
definimus. Ex hac enim formula, quae, si planeta non perturbatur, ideoque \(n\) constans est, cum priori omnino congruit, ex hac inquam formula differentiando efficitur
\[d\varepsilon=d\lambda-ndt=(d\lambda)\]
propter \Go{or-eq-1311-29}{(29)}, dum ex priori concludendum fuisset
\[d\varepsilon=d\lambda-ndt-tdn=(d\lambda)-tdn.\]

Hac posteriori igitur definitione utentes secundum formulam ipsius \((d\lambda)\) valorem exhibentem habebimus
\[\begin{aligned} d\varepsilon=&-\left[\left(1-\sqrt{\frac{p}{a}}\right)\frac{\cos v}{e}+2\sqrt{\frac{p}{a}}\cdot\frac{r}{p}\right]P_1dt \\ &+\left(1-\sqrt{\frac{p}{a}}\right)\left(\frac{r}{p}+1\right)\frac{\sin v}{e}Q_1dt, \end{aligned} \tag*{VI.}\]
cui supradictis de caussis addendus est terminus \((1-\cos\iota)d\vartheta\).

\SecKey{3-s11}§. 11. Methodi perturbationum, de qua hic agitur, problema principale versatur in eo, ut ex datis pro tempore quodam \(t_0\) sex elementis planetae ellipticis, quae sint \(a_0\), \(e_0\), \(\omega_0\), \(\iota_0\), \(\vartheta_0\), \(\varepsilon_0\), et quae dehinc pendent \(p_0\), \(n_0\), inveniantur pro alio quopiam tempore \(t_1\) elementa elliptica \(a_1\), \(e_1\), \(\omega_1\), etc.; et ut his inventis locus planetae pro tempore \(t_1\) calculetur. Solvitur hoc problema integrando primum expressiones I, II, \(\ldots\) VI, quas pro \(da\), \(de\), \(\ldots\) \(d\varepsilon\) evolvimus, inde a \(t=t_0\) usque ad \(t=t_1\); hinc enim prodeunt differentiae \(a_1-a_0\), \(e_1-e_0\), etc.

Jam ut ex elementis \(a_1\), \(e_1\), \(\ldots\), quae sic innotuerunt, locus planetae pro tempore \(t_1\) reperiatur, primum longitudo media \(\lambda_1\) pro eodem tempore investiganda est. Quae quum sit
\[\lambda_1=\varepsilon_1+\int_{t_0}^{t_1}ndt,\]
duplex adhuc integratio peragatur necesse est; habetur enim
\NFolio{MB4}{340}\[n=n_0+\int_{t_0}^{t}\frac{dn}{dt}dt,\]
ergo
\[\int_{t_0}^{t_1}ndt=n_0(t_1-t_0)+\int_{t_0}^{t_1}dt\int_{t_0}^{t}\frac{dn}{dt}dt.\]

Quae autem ad hunc scopum requiritur expressio ipsius \(dn\), protinus ex formula \Go{or-eq-1279-6}{(6)} differentiata et ex I. demanat:
\[dn=-\frac{3}{2}\frac{n}{a}da=-3\frac{ane}{p}\sin v.P_1dt-3\frac{an}{r}Q_1dt.\]

Longitudine media \(\lambda_1\) hoc modo reperta radius vector et longitudo vera ratione in \Go{or-3-s8}{art. 8} jam significata elici queunt. Indicatae autem integrationes, quum reapse institui nequeant, quomodo mechanice per quadraturas absolvendae sint, non hujus loci est dicere.

\SecKey{3-s12}§. 12. Ut iis, quae de elementorum variationibus hucusque disserui, nunc finem imponam, nonnulla addere liceat de relationibus, quae inter has variationes locum habent. Quanquam enim sex elementorum motus elliptici nullum a reliquis pendet, tamen inter variationes eorum ab ictu aliquo exortas relationes exsistunt, et ea quidem de caussa, quod duabus ellipsibus, in quibus planeta ante et post ictum movetur, non modo sol communis focus, sed etiam locus, quem planeta momento ictus occupat, commune punctum est.

Ad quod ulterius disquirendum meminisse primum juvat lemmatis ex descriptione ellipseos immediate fluentis: ellipsin perfecte datam esse, si duo ejus foci \(S\) et \(F\) et quodpiam peripheriae punctum \(P\) pro datis haberi queant. Quamobrem sole exsistente in \(S\) et planeta momento ictus in \(P\), foco altero ante ictum in \(F\), post ictum in \(F'\), orbita ante ictum ex \(S\), \(P\), \(F\), post eum ex \(S\), \(P\), \(F'\) cognoscetur, et idcirco variatio orbitae variatione foci ex \(F\) in \(F'\) progredientis, ergo variationibus trium coordinatarum data erit, quibus punctum \(F\) in spatio determinatur. Ex his igitur tribus variationibus variationes sex elementorum derivare licebit; unde tandem concludimus, a tribus sex elementorum variationibus, quamvis non a qualibuscunque tribus, tres reliquas pendere. --- Caeterum idem ex eo quoque colligi potest, quod variationes \(da\), \(de\), \(d\omega\), \(d\varepsilon\) solummodo a \(dr_{\prime}\), \(dl_{\prime}\) et variationes \(d\iota\), \(d\vartheta\) ab unico \(d\sigma\) pendent.

\SecKey{3-s13}§. 13. Quum variationes sex elementorum ex variationibus coordinatarum foci \(F\) inveniri possint, haud abs re erit, expressiones harum trium variationum investigare, vel etiam variationum, quas \NFolio{MB4}{341}coordinatae centri ellipseos subeunt et quae semissibus priorum manifesto aequales sunt. Respectu trium axium coordinatorum, quorum origo communis in solem cadit, et quorum primus directionem radii vectoris habet, secundus in plano orbitae radio normalis, tertius plano ipsi normalis est, coordinatae tres centri orbitae sunt \(ax\), \(ay\), \(0\) (confer \Go{or-3-s1}{art. 1}). Hinc variationes centri orbitae in directione primi et secundi axis sunt
\[adx+xda\quad \text{et}\quad ady+yda,\]
vel substitutis pro \(dx\), \(dy\), \(da\) valoribus ex \Go{or-3-s6}{art. 6}:
\[\begin{aligned} d.ax&=2\frac{ax.ay}{p}P_1dt-2a\left(1-\frac{ax}{r}\right)Q_1dt, \\ d.ay&=\left(a+2\frac{ay.ay}{p}\right)P_1dt+\left(\frac{2a}{r}+\frac{r}{p}\right)ayQ_1dt. \end{aligned}\]

Variatio tertio axi parallela ex \Go{or-3-s5}{art. 5} sine difficultate eruitur. Quum enim planum orbitae tempusculo \(dt\) per angulum \(d\sigma\) circa radium vectorem rotetur, et quum orbitae centri distantia a radio sit \(=ay\), orbitae centrum durante hoc \(dt\) per spatiolum \(=ayd\sigma\) in directione ad planum normali promovebitur. Ergo, si hoc spatiolum symmetriae caussa per \(d.az\) exprimimus, et quum sit
\[d\sigma=\frac{Rr}{\sqrt{\mu p}}dt=\frac{r}{p}R_1dt\]
(\Go{or-3-s6}{art. 6}), erit:
\[d.az=\frac{r}{p}ayR_1dt.\]

\SecKey{3-s14}§. 14. Valores pro \(d.ax\) et \(d.ay\) modo exhibiti, quando excentricitas orbitae perparva est, ad consectaria quaedam satis memorabilia deducunt. Excentricitate enim plane neglecta hi valores coeunt in formas simplicissimas:
\[d.ax=-2aQ_1dt,\quad d.ay=aP_1dt,\]
vel quia \Go{or-eq-1297-19}{(19)}
\[P_1=\sqrt{\frac{p}{\mu}}.P,\quad Q_1=\sqrt{\frac{p}{\mu}}.Q,\]
et neglecta excentricitate \Go{or-eq-1279-6}{(6)}
\[\sqrt{\frac{p}{\mu}}=\sqrt{\frac{a}{\mu}}=\frac{1}{na}\]
est:
\[nd.ax=-2Qdt,\quad nd.ay=Pdt.\]

\NFolio{MB4}{342}Ut, quid hae formulae indicent, eo facilius intelligatur, ponamus celeritatem, qua centrum ellipseos progreditur, \(=u\), vim perturbantem \(=T\), angulos, quos directiones ipsarum \(u\) et \(T\) cum radio vectore faciunt, \(=v\) et \(\tau\); denique vis perturbantis ideoque etiam celeritatis \(u\) directionem in plano orbitae ipso contentam assumamus. Quo pacto erit
\[\begin{gathered} d.ax=u\cos v.dt,\quad d.ay=u\sin v.dt, \\ P=T\cos\tau,\quad Q=T\sin\tau, \end{gathered}\]
et formulae istae mutabuntur in
\[nu\cos v=-2T\sin\tau,\quad nu\sin v=T\cos\tau,\]
vel si \(\tau+90^{\circ}=\tau'\) statuimus:
\[nu\cos v=2T\cos\tau',\quad nu\sin v=T\sin\tau'.\]

Ex his videmus primum, si angulus \(\tau'\) sit \(=0\), vel \(=90^{\circ}\), \(180^{\circ}\), \(270^{\circ}\), eundem valorem etiam angulum \(v\) habiturum esse; pro quovis alio valore ipsius \(\tau'\) valorem ipsius \(v\) ab eo discrepaturum, ita tamen, ut ambo anguli in eundem quadrantem cadant, et ut eorum differentia non superet \(19^{\circ}\,28'=\operatorname{arc}(\operatorname{tang}=\frac{1}{2}\sqrt{\frac{1}{2}})\); is enim est maximus valor, quem differentia angulorum \(\tau'\) et \(v\) aequatione
\[2\operatorname{tang} v=\operatorname{tang}\tau'\]
inter se junctorum adipisci potest. Sequitur ex his theorema illud, quod in »\emph{Elementis mechanicae coelestis}« pag. 315 proposui:

\emph{Directionem, secundum quam centrum orbitae paulum excentricae procedat, a directione vis perturbantis per quadrantem ulterius promotae non admodum declinare, ad summum angulo undeviginti et semissis graduum.}

Eaedem denique formulae docent:

\emph{Celeritatem, qua centrum promoveatur, maximum valorem adipisci}, \(=\frac{2T}{n}\), pro \(\tau=90^{\circ}\) \emph{et} \(270^{\circ}\), h. e. \emph{si vis perturbans radio vectori normaliter insistat; minimum contra valorem, dimidio maximi aequalem}, \(=\frac{T}{n}\), pro \(\tau=0\) et \(180^{\circ}\), h. e. \emph{si directio vis perturbantis in radium cadat; et hunc minimum valorem ad vim perturbantem rationem eandem tenere, quam planetae a sole distantia \((a)\) ad planetae celeritatem \((na)\).}

Lipsiae, 1844.

\selectlanguage{latin}\frenchspacing
\UnitStart{4}{No. 4}{4. De computandis occultationibus fixarum per planetas (1815)}
\Source{Leipzig, 1815. \emph{Gesammelte Werke}~IV (1887), pp.~343--379}
\PaperTitle{\NFolio{MB4}{343}De computandis occultationibus fixarum per planetas.}
\Center{[Dissertatio astronomica, quam exhibuit \Sp{Augustus Ferdinandus Mœbius} Philos. Dr. Ll. Aa. Mag. Lipsiae, apud C. H. Reclam, 1815.]}
\NFolio{MB4}{344}Felicissimo casu mihi contigit, ut, quod \Sp{Kregelius de Sternbach} liberalissimus mathematicarum et inprimis astronomicarum litterarum adjutor earundem ipsa caussa legavit, stipendium in me conferretur. Praeterlapsis jam annis, per quos illius liberalitatis fructus percepi, et quorum unum ex voluntate generosissimi testatoris itineri astronomico destinatum Gottingae transegi, celeb. \Sp{Gaussio}, Viro mihi maxime venerando studia mea moderante, (a. 1813), nunc mihi injunctum est officium, ut libellum, quo progressuum meorum redderem rationem, in publicum emitterem.

Academiae Lipsiensis amplissimo Philosophorum ordini hunc libellum gratissimi animi documentum esse voluit

\Right{\Sp{auctor}.}
\SecKey{4-s1}\NFolio{MB4}{345}§. 1. Occultationes fixarum per planetas iisdem manifesto annumerandae sunt phaenomenis coelestibus, quibus occultationes fixarum per lunam, transitus lunae et planetarum inferiorum per solis discum et similia, quippe quum in omnibus hisce apparitionibus duo corpora coelestia ex terrae superficie observata in unum eundemque coeli locum pervenire videantur. Licebit igitur ex illarum occultationum observationibus eadem quoque exspectare commoda, quae ab hisce praeberi jamdudum constat, longitudinum nimirum locorum terrestrium determinationem, correctionem planetae occultantis elementorum et cognitionem inprimis parallaxium planetarium, quarum quantum in tota astronomia intersit, quantumque satis rigorosa earum determinatione adhuc destituamur, omnibus hujus scientiae cultoribus est notissimum. Fixarum igitur per planetas occultationes, quum ob exiguum et simul exacte terminatum planetarum discum longe certissime observari possint, praecipua sane cura atque attentione astronomorum dignae censeri queunt; eoque magis videri possit mirum, quod hucusque, licet plurimae fixarum et planetarum conjunctiones, occultationes vero ipsae, ex quibus solis maxima omnium commoda hauriri possunt, nusquam, quod nos quidem sciamus, observatae inveniantur; nisi, quod rarissime occurrunt, speciosa ista negligentia prorsus fere excusetur. Hinc ob plurima, quibus istiusmodi occultationes sese commendant commoda, et ne forte, quae in posterum acciderint, occultationes observantium oculos subterfugiant, is certo laborem valde laudabilem suscepisse aestimandus est, qui pro singulis planetis singulisque fixis, certe principalioribus, occultationum tempora conetur investigare. Qua quidem de re ut nos, saltem ex aliqua parte, mereremur, opportuna hacce, quae nobis se obtulit, scribendi occasione ad generaliorem dictarum occultationum evolvendam theoriam usi sumus, et inprimis ad exponendam methodum, datae fixae per datum planetam occultationum tempora inveniendi. Cujus denique methodi adjectis quibusdam fixarum per Venerem occultandarum exemplis usum ostendimus.

\SecKey{4-s2}\NFolio{MB4}{346}§. 2. Perspicuum autem est, non quamvis fixam a dato planeta posse occultari. Suus enim cuique planetae est zodiacus sive zona in sphaera coelesti, cuius limites ipse ex terra observatus ultra citraque nunquam transgreditur. Ne igitur in eligendis fixis incerti simus, utrum eae revera per datum planetam unquam occultentur, nec ne, --- quod quamvis per se ostenderet satis continuata computatio, tamen ejus initium saepius frustra futurum fuisset, --- ante omnia disquirendi erunt limites occultantis planetae, sive maximae et minimae pro data quavis ejus longitudine geocentrica latitudines. Exhibita est ad hunc finem a Viro summo \Sp{Gaussio} formula aeque brevis atque elegans (\emph{Monatl. Corresp. Bd. X. Ueber die Grenzen der geometrischen Oerter der Planeten}). Designatis scilicet orbitae terrae excentricitate, semiparametro, distantia heliocentrica aphelii a nodo ascendente per \(e'\), \(k'\), \(g'\) et iisdem elementis planetae per \(e\), \(k\), \(g\): ex distantiis heliocentricis terrae a nodo ascendente \(=t'\), distantiae planetae ab eodem nodo \(=t\), vel vice versa, hac formula eruuntur:
\[\frac{k'}{\cos t'-e'\cos g'}=\frac{k}{\cos t-e\cos g},\]
ita ut combinatis his terrae et planetae locis heliocentricis, quae dehinc sequuntur latitudines planetae geocentricae, maximae et minimae sint respondentium longitudinum geocentricarum.

\SecKey{4-s3}§. 3. Hoc igitur modo limitibus planetae inventis, fixisque stellis, quae intra eos cadunt, rite electis, ad methodum ipsam earum occultationes computandi nunc progrediamur. Et primum quidem, quum tempora occultationum adhuc ignorentur, observatorem in centro terrae collocemus, removeamus orbitarum perturbationes, removeamus et omnes deviationes lucis, ita ut centra terrae et planetae perfectas ellipses circa solem describant et describere videantur. His stabilitis continuo intelligitur, si unquam fixa post planetam ex terra observata fuerit, eandem occultationem iterum locum habituram, quoties terra et planeta iisdem orbitarum locis simul observantur, quibus prior occultatio accidit. Primum igitur erit necessarium, ut mutuam istam terrae et planetae in orbitis suis positionem definiamus, ac deinde, ut investigemus tempora, quibus haec corpora in locis priori modo repertis simul occurrunt. Atque haec sunt, quae in duabus, quae nunc sequuntur, sectionibus declarare studebimus.

\ShortRule
\NFolio{MB4}{347}\Head{\HeadMark{4-h1337}{Sectio prima. Determinatio locorum terrae et planetae ad occultationem fixae efficiendam necessariorum}Sectio prima.\NL Determinatio locorum terrae et planetae ad occultationem fixae efficiendam necessariorum.}
\SecKey{4-s4}§. 4. Concipiatur conus, cujus basis sit orbita planetae, vertex vero centrum stellae fixae; superficies hujus coni planum orbitae terrestris sive ecliptices vel una in recta linea, vel in duabus, vel in ellipsi sive etiam circulo secabit, prouti stella vel in dilatato orbitae planetae plano, quo casu conus ipse in planum abit, vel in orbitae terrestris plano, vel alibi sita fuerit. Alia enim sectio conica propterea oriri nequit, quia ob immensam fixae a systemate nostro solari distantiam conus pro cylindro omnino est habendus. Ipsam vero orbitam terrestrem hae lineae vel nusquam, vel in duobus, vel in quatuor punctis secabunt, uti ex theoria sectionum conicarum satis constat. Jam quum tam ad conjunctionem quam ad oppositionem fixae et planetae requiratur, ut tria puncta, nimirum centra terrae, fixae et planetae in una eademque recta jaceant, et quidem ad conjunctionem, ut centrum planetae, ad oppositionem vero, ut centrum terrae inter duo reliqua situm sit, quumque eandem ob caussam coni illius latera conjunctionum et oppositionum sint loci geometrici: sequitur, si terrae orbita a superficie conica nusquam secetur, nunquam neque conjunctionem neque oppositionem locum habere; sin autem secetur, has apparitiones revera posse observari, modo terra in uno sectionis punctorum occurrat, planeta vero in coni latere situs sit eo, quod sectionis punctum transit. Caeterum requiretur ad conjunctionem, ut latitudines fixae et planetae sint utraeque vel septentrionales vel australes, ad oppositionem, ut ad diversas ecliptices partes jaceant.

\SecKey{4-s5}§. 5. Ommissis casibus, quibus fixa in plano dilatato orbitae vel terrae vel planetae obversatur et quos infra separatim tractabimus, de elliptica orbitae planetaris in planum ecliptices projectione per coni superficiem facta in praesenti nonnulla addere liceat, quippe quae calculos geometricis his disquisitionibus mox superstruendos haud parum sublevare poterunt. Linea nodorum quum planetae orbitam in duas partes ita dissecet, ut planeta in earum una commorans borealem in altera australem habeat latitudinem, eadem quoque linea \NFolio{MB4}{348}in plano ecliptices pro quavis fixa puncta conjunctionum separabit ab iis, quae ad oppositiones faciunt. Ut autem de situ, quem haec puncta inter se obtinent, perfectiores adhuc nobis comparemus notiones, fingamus id quod parum a veritate recedit, orbitas terrae et planetae esse circulos, quorum centrum commune obtineat sol. Projectio igitur orbitae planetae in planum ecliptices per conum sive potius cylindrum facta tunc erit ellipsis, cuius centrum cum centro solis itidem coincidet. Cum circulari autem orbita terrae haec ellipsis vel nullum punctum habebit commune, vel in duobus punctis semiperipheria inter se distantibus eam tanget, vel in quatuor punctis, quorum iterum bina e diametro sibi sunt opposita, eam secabit. Idem contingere, si orbita terrae simili modo in planetae orbitae planum projiciatur, sponte apparet. Qua de re etiam admissis excentricitatibus terrae et planetae quatuor sectionis puncta ita inter se erunt disposita, ut in utraque orbita bina quaevis semiperipheria circiter inter se distent, quorum in uno si datur conjunctio, in altero oppositio locum habet: ut igitur ad unam lineae nodorum partem duo cadant puncta conjunctionum, ad alteram duo oppositionum. Sin vero duo vel conjunctionum vel oppositionum puncta in unum coeunt, quae reliqua sunt duo vel simul coincident, vel plane deficient, vel parum inter se distabunt. Punctum denique conjunctionis cum puncto oppositionis coincidere non poterit, nisi in linea nodorum ipsa, quo casu duo reliqua in eadem linea coincidant, erit necessarium.

\SecKey{4-s6}§. 6. His de locis, quae terra et planeta ad occultandam fixam occupare debent, generaliter praemonitis nunc videamus quomodo ista loca ex datis orbitarum terrae et planetae elementis datisque fixae longitudine et latitudine ope calculi possint determinari. Assumatur in hunc finem systema trium axium in solis centro sub rectis angulis se secantium, quorum duo, qui dicantur \(x\), \(y\) in plano ecliptices jaceant, tertii \(z\) positiva pars polum ecliptices borealem, negativa australem transeat. Vocentur jam stellae fixae coordinatae his axibus parallelae: \(X\), \(Y\), \(Z\); coordinatae orbitae planetae: \(x\), \(y\), \(z\); coordinatae tandem ejusdem orbitae per conum in eclipticam projectae: \(\xi\), \(\eta\): hae posteriores ex prioribus ita definientur, ut sit:
\[\xi=\frac{xZ-zX}{Z-z},\quad \eta=\frac{yZ-zY}{Z-z},\]
sive potius, quia \(z\) respectu ipsius \(Z\) ob immensam fixae a sole distantiam plane evanescit:
\[\xi=x-z\frac{X}{Z},\quad \eta=y-z\frac{Y}{Z}.\] \NFolio{MB4}{349}Vocatis igitur coordinatis orbitae terrae \(x'\), \(y'\), puncta, in quibus haec orbita a priori projecta secatur, determinabuntur aequationibus \(x'=\xi\), \(y'=\eta\), sive:
\[\EqKey{or-eq-1340-1}x'=x-z\frac{X}{Z},\quad y'=y-z\frac{Y}{Z}, \tag{1}\]
in quibus, quum duae tantum lateant quantitates incognitae, nimirum argumentum loci terrae in coordinatis \(x'\), \(y'\), et argumentum loci planetae in \(x\), \(y\), \(z\), haec loca a terra et a planeta occupanda, ut conjunctio vel oppositio accidat, resolutione illarum aequationum inveniri poterunt.

\SecKey{4-s7}§. 7. Aptissime autem pro locorum argumentis eligentur anomaliae excentricae, quippe quibus coordinatae loci in orbita forma perquam concinna exhiberi possunt. Positis enim:
\[\begin{array}{ll} \text{semiaxi orbitae terrae majori} & =1, \\ \text{excentricitate} & =\sin\varphi', \\ \text{anomalia excentrica terrae} & =E'; \end{array}\]
posito praeterea, ut terrae coordinatae in formam brevissimam redigantur, coordinatas \(x\) positivas transire perihelium orbitae terrestris, cujus longitudo vocetur \(\pi'\), coordinatas \(y\) positivas ad punctum \(90^{\circ}\) secundum ordinem signorum a priori dissitum tendere, manifesto erit:
\[\EqKey{or-eq-1341-2}\begin{aligned} x'&=\cos E'-\sin\varphi', \\ y'&=\cos\varphi'\sin E'. \end{aligned} \tag{2}\]
Planetae vero coordinatae, anomalia ejus excentrica littera \(E\) designata, in hunc modum poterunt exprimi:
\[\EqKey{or-eq-1341-3}\begin{aligned} x&=\alpha\sin E+\alpha'\cos E-\alpha'', \\ y&=\beta\sin E+\beta'\cos E-\beta'', \\ z&=\gamma\sin E+\gamma'\cos E-\gamma'', \end{aligned} \tag{3}\]
ubi quantitates \(\alpha\), \(\alpha'\), \(\alpha''\), \(\beta\), \(\ldots\) a longitudine perihelii terrae \(=\pi'\) et orbitae planetaris elementis dependent, et quidem hoc modo, ut, si ponatur:
\[\begin{array}{ll} \text{semiaxis major orbitae planetae} & =a, \\ \text{excentricitas} & =\sin\varphi, \\ \text{longitudo perihelii} & =\pi, \\ \text{longitudo nodi ascendentis} & =\ascnode, \\ \text{inclinatio orbitae versus eclipticam} & =i, \end{array}\] \NFolio{MB4}{350}emergat\Fn{Facile obtinentur hae expressiones, in formulis, quas celeb. \Sp{Gauss} in \emph{Theoria mot. corp. coel.} art. 53 pro iisdem coordinatis exhibuit: \[\begin{aligned} x&=r\cos(N-\ascnode)\cos u+r\cos i\sin(N-\ascnode)\sin u, \\ y&=r\cos i\cos(N-\ascnode)\sin u-r\sin(N-\ascnode)\cos u, \\ z&=r\sin i\sin u, \end{aligned}\] loco \(N\) et \(u\) substituendo \(\pi'\) et \(v+\pi-\ascnode\) (\(v\) denotante anomaliam veram), ac dein pro \(r\sin v\) et \(r\cos v\) ponendo \(a\cos\varphi\sin E\) et \(a\cos E-a\sin\varphi\). Conferatur art. 58 operis citati.}:
\[\EqKey{or-eq-1341-4}\begin{aligned} \alpha&=a\cos\varphi\{\sin(\pi'-\ascnode)\cos(\pi-\ascnode)\cos i-\cos(\pi'-\ascnode)\sin(\pi-\ascnode)\}, \\ \alpha'&=a\{\sin(\pi'-\ascnode)\sin(\pi-\ascnode)\cos i+\cos(\pi'-\ascnode)\cos(\pi-\ascnode)\}, \\ \alpha''&=a\sin\varphi\{\sin(\pi'-\ascnode)\sin(\pi-\ascnode)\cos i+\cos(\pi'-\ascnode)\cos(\pi-\ascnode)\}, \\ \beta&=a\cos\varphi\{\cos(\pi'-\ascnode)\cos(\pi-\ascnode)\cos i+\sin(\pi'-\ascnode)\sin(\pi-\ascnode)\}, \\ \beta'&=a\{\cos(\pi'-\ascnode)\sin(\pi-\ascnode)\cos i-\sin(\pi'-\ascnode)\cos(\pi-\ascnode)\}, \\ \beta''&=a\sin\varphi\{\cos(\pi'-\ascnode)\sin(\pi-\ascnode)\cos i-\sin(\pi'-\ascnode)\cos(\pi-\ascnode)\}, \\ \gamma&=a\cos\varphi\cos(\pi-\ascnode)\sin i, \\ \gamma'&=a\sin(\pi-\ascnode)\sin i, \\ \gamma''&=a\sin\varphi\sin(\pi-\ascnode)\sin i. \end{aligned} \tag{4}\]
Fixae denique longitudo a perihelio terrae incepta si vocatur \(l\), latitudo \(b\), fiet:
\[\begin{aligned} \frac{X}{Z}&=\cot b\cos l, \\ \frac{Y}{Z}&=\cot b\sin l. \end{aligned} \tag{5}\]

\SecKey{4-s8}§. 8. His igitur coordinatarum valoribus in aequationibus \Go{or-eq-1340-1}{(1)} substitutis, prodibit:
\[\begin{aligned} \cos E'-\sin\varphi'&=\alpha\sin E+\alpha'\cos E-\alpha'' \\ &-\{\gamma\sin E+\gamma'\cos E-\gamma''\}\cot b\cos l, \\ \cos\varphi'\sin E'&=\beta\sin E+\beta'\cos E-\beta'' \\ &-\{\gamma\sin E+\gamma'\cos E-\gamma''\}\cot b\sin l, \end{aligned}\]
quae aequationes in has formas commode redigentur:
\[\EqKey{or-eq-1342-6}\begin{aligned} \cos E'&=A\sin E+A'\cos E-A'', \\ \sin E'&=B\sin E+B'\cos E-B'', \end{aligned} \tag{6}\]
positis
\NFolio{MB4}{351}\[\EqKey{or-eq-1342-7}\begin{aligned} A&=\alpha-\gamma\cot b\cos l, \\ A'&=\alpha'-\gamma'\cot b\cos l, \\ A''&=\alpha''-\gamma''\cot b\cos l-\sin\varphi', \\ B&=\frac{\beta}{\cos\varphi'}-\frac{\gamma}{\cos\varphi'}\cot b\sin l, \\ B'&=\frac{\beta'}{\cos\varphi'}-\frac{\gamma'}{\cos\varphi'}\cot b\sin l, \\ B''&=\frac{\beta''}{\cos\varphi'}-\frac{\gamma''}{\cos\varphi'}\cot b\sin l. \end{aligned} \tag{7}\]

\SecKey{4-s9}§. 9. Si plurium fixarum per eundem planetam occultationes investigandae sunt, coefficientium \(A\), \(A'\), \(A''\), \(B\), \(B'\), \(B''\), quibus aequationes \Go{or-eq-1342-6}{(6)} afficiuntur, computatio ope formularum \Go{or-eq-1342-7}{(7)} facile sane poterit absolvi, quippe quum quantitates \(\alpha\), \(\alpha'\), \(\ldots\) pro eodem planeta eosdem retineant valores. Sin vero his valoribus nondum erutis unius tantum aut paucarum fixarum per planetam quaeruntur occultationes, satius erit, coefficientium \(A\), \(A'\), \(\ldots\) valores, ommissis quantitatibus auxiliaribus \(\alpha\), \(\alpha'\), \(\ldots\), ex terrae et planetae elementis immediate derivare. Quod fiet ope formularum sequentium:
\[\begin{aligned} \cot b\cos l&=m\sin\mu, \\ \sin(\pi'-\ascnode)&=m\cos\mu, \\ \cos(\pi'-\ascnode)&=s\sin\sigma, \\ m\cos(i+\mu)&=s\cos\sigma, \\ \cot b\sin l&=n\sin\nu, \\ \cos(\pi'-\ascnode)&=n\cos\nu, \\ \sin(\pi'-\ascnode)&=t\sin\tau, \\ n\cos(i+\nu)&=t\cos\tau. \end{aligned}\]
Inventis enim hoc modo \(s\), \(\sigma\), \(t\), \(\tau\), continuo erit:
\[\begin{aligned} A&=as\cos\varphi\cos(\pi-\ascnode+\sigma), \\ A'&=as\sin(\pi-\ascnode+\sigma), \\ A''&=as\sin\varphi\sin(\pi-\ascnode+\sigma)-\sin\varphi', \\ B&=\frac{a}{\cos\varphi'}t\cos\varphi\cos(\pi-\ascnode-\tau), \\ B'&=\frac{a}{\cos\varphi'}t\sin(\pi-\ascnode-\tau), \\ B''&=\frac{a}{\cos\varphi'}t\sin\varphi\sin(\pi-\ascnode-\tau). \end{aligned}\] \NFolio{MB4}{352}Praeterea ad calculi recte instituti confirmationem adhiberi poterit formula:
\[st\sin(\sigma+\tau)=\cos i-\cot b\sin i\sin(l+\pi'-\ascnode).\]
Obtinentur hae formulae facta valorum quantitatum \(\alpha\), \(\alpha'\ldots\)\Go{or-eq-1341-4}{(4)} in aequationibus \Go{or-eq-1342-7}{(7)} substitutione. Quae quum nullis omnino difficultatibus sit obnoxia, in ulteriori formularum illustratione h. l. commorari omnino superfluum foret.

\SecKey{4-s10}§. 10. Aggrediamur jam negotium in toto hoc occultationum calculo longe gravissimum, investigationem valorum anomaliarum excentricarum \(E\) et \(E'\) ex aequationibus modo exhibitis \Go{or-eq-1342-6}{(6)}. Prima autem, quae ad harum aequationum resolutionem sese offert methodus, haec est, ut earum combinatione anomalia vel terrae vel planetae eliminetur. Quo facto alterius, quae remanet, anomaliae sinus vel cosinus aequatione gradus quarti involutus obtinebitur, cui levibus quibusdam adhibitis operationibus trigonometricis forma ad instituendum calculum aptior tribui potest haecce:
\[\cos(2E-\zeta)-g\cos(E-\eta)+h=0.\]
Hac igitur aequatione biquadratica resoluta, quatuor vel duo reales, qui exinde ipsius \(E\) vel \(E'\) valores resultant, in aequationibus \Go{or-eq-1342-6}{(6)} substituti quatuor vel duos alterius anomaliae valores respondentes suppeditabunt.

Verumenimvero ob coefficientes aequationis biquadraticae nimium compositos eorumque computationem non admodum expeditam, praestat aequationes \Go{or-eq-1342-6}{(6)} sejunctas retinere ex iisque approximando valores ipsarum \(E\) et \(E'\) una elicere. Hanc igitur methodum alteram diligentius nunc explicare studebimus.

\SecKey{4-s11}§. 11. Jam \Go{or-4-s5}{paragraphus quinta} nos docet modum, quo primos valores approximatos ipsarum \(E\) et \(E'\) invenire liceat. Quum enim neglectis excentricitatibus orbita terrae abeat in circulum et orbita planetae projecta in ellipsin circulum istum secantem in quatuor punctis, quorum bina e diametro sibi sunt opposita, haec quatuor puncta anomalias quaesitas determinantia resolutione aequationis tantummodo quadraticae inveniri poterunt. Ponantur igitur \(\sin\varphi'\) et \(\sin\varphi=0\), quo fient etiam \(\alpha''\), \(\beta''\), \(\gamma''\), \(A''\), \(B''\), nihilo aequalia. Aequationes vero \Go{or-eq-1342-6}{(6)} transibunt in has:
\[\begin{aligned} \cos E'&=A\sin E+A'\cos E, \\ \sin E'&=B\sin E+B'\cos E, \end{aligned}\] \NFolio{MB4}{353}quarum quadratis additis reperietur:
\[\begin{aligned} (A'^{2}+B'^{2}-A^{2}-B^{2})\cos 2E&+2(AA'+BB')\sin 2E \\ &=2-A'^{2}-B'^{2}-A^{2}-B^{2}. \end{aligned}\]
Positis igitur:
\[\begin{aligned} A'^{2}+B'^{2}-A^{2}-B^{2}&=f\cos\zeta, \\ 2(AA'+BB')&=f\sin\zeta, \\ 2-A'^{2}-B'^{2}-A^{2}-B^{2}&=g, \end{aligned} \tag{8}\]
erit
\[\cos(2E-\zeta)=\frac{g}{f},\]
unde, si statuitur
\[\operatorname{arc}\cos\frac{g}{f}=\psi,\]
quatuor ipsius \(E\) valores approximati prodibunt sequentes:
\[\frac{1}{2}(\zeta+\psi),\quad \frac{1}{2}(\zeta+\psi)+180^{\circ},\quad \frac{1}{2}(\zeta-\psi),\quad \frac{1}{2}(\zeta-\psi)+180^{\circ}. \tag{9}\]

Caeterum haec prima ipsarum \(E\) indagatio facili negotio poterit absolvi, quum tantum absit, ut perquam diligenter instituatur, ut logarithmi ad quinque notas decimales extensi abunde sufficiant.

\SecKey{4-s12}§. 12. Jam vero continuo poterit dijudicari, quinam valorum ipsius \(E\) pertineant ad conjunctionem, qui ad oppositionem. Quum enim, ut supra (\Go{or-4-s4}{§. 4}) vidimus, in conjunctione latitudines stellae fixae et planetae debeant esse homogeneae, planetae autem latitudo, utrum sit borealis an australis, ex argumento, quod vocant latitudinis (\(=\) anomal. ver. \(+\pi-\ascnode\)), dignoscatur: in locum anomaliae verae substituta excentrica, istud criterium pro seligendis planetae locis ad occultationem facientibus fere semper sufficiet:

\emph{Si latitudo fixae est borealis, requiritur ad occultationem, ut sit \(E+\pi-\ascnode<180^{\circ}\), sin australis, ut sit \(E+\pi-\ascnode>180^{\circ}\).}

Fallere quidem nos potest haec regula si \(E+\pi-\ascnode\) a \(0^{\circ}\) vel a \(180^{\circ}\) parum distat, h. e. si planeta nodi vel ascendentis vel descendentis vicinum locum occupat. Tunc ope formularum \Go{or-eq-1342-6}{(6)} terrae quoque anomalia \(E'\) obiter eruatur. Quo facto in conjunctione arcus \(E'+\pi'-\ascnode\), \(l+\pi'-\ascnode\) ad oppositas diametri partes debent cadere, quod intelligetur ex iis, quae mox (\Go{or-4-s16}{§. 16}) eo de casu disserentur, quo fixa in ecliptices plano sita occurrit. Sin vero etiam hi arcus in vicinia nodorum obversantur, id indicio erit, fixam haud procul a nodorum linea distare, quo de casu conferatur infra \Go{or-4-s17}{§. 17}.

\SecKey{4-s13}\NFolio{MB4}{354}§. 13. Inventis hoc modo valoribus approximatis primis ipsius \(E\), iisque, qui ad occultationem faciunt, rite electis, ex his quomodo per ulteriorem approximationem veri sint investigandi, nunc ostendamus. Determinentur in hunc finem quantitates \(m\), \(\mu\), \(\mu'\), \(n\), \(\nu\), \(\nu'\), ope aequationum:
\[\begin{array}{ll} A=m\cos\mu, & B=n\cos\nu, \\ A'=m\sin\mu, & B'=n\sin\nu, \\ A''=m\sin\mu', & B''=n\sin\nu', \end{array} \tag{10}\]
quo facto aequationes \Go{or-eq-1342-6}{(6)} ad calculum logarithmicum formam commodiorem induant hanc:
\[\EqKey{or-eq-1351-11}\begin{aligned} m\sin(E+\mu)&-m\sin\mu'= \\ &=2m\sin\frac{1}{2}(E+\mu-\mu')\cos\frac{1}{2}(E+\mu+\mu')=\cos E', \\ n\sin(E+\nu)&-n\sin\nu'= \\ &=2n\sin\frac{1}{2}(E+\nu-\nu')\cos\frac{1}{2}(E+\nu+\nu')=\sin E'. \end{aligned} \tag{11}\]
Substituatur in his aequationibus valor ipsius \(E\) approximatus primus, qui audiat \(e\), et qui dehinc ipsius \(E'\) diversi valores emergunt, --- alias enim aequationibus esset satisfactum, --- designentur litteris \(e'\) et \(\varepsilon'\), ita ut habeatur:
\[\EqKey{or-eq-1351-12}\begin{aligned} m\sin(e+\mu)-m\sin\mu'&=\cos e', \\ n\sin(e+\nu)-n\sin\nu'&=\sin\varepsilon'. \end{aligned} \tag{12}\]
Incident autem hae anomaliae terrestres, quum a quaesita \(E'\) non multum discrepent, in eundem fere semper circuli quadrantem ex datis una sinu et cosinu definiendum.

Subtrahantur jam ab aequationibus \Go{or-eq-1351-11}{(11)} hoc modo exhibitis:
\[\begin{aligned} m\sin(e+\mu+E-e)-m\sin\mu'&=\cos(e'+E'-e'), \\ n\sin(e+\nu+E-e)-n\sin\nu'&=\sin(\varepsilon'+E'-\varepsilon'), \end{aligned}\]
respective aequationes \Go{or-eq-1351-12}{(12)}, negligantur altiores differentiarum \(E-e\), \(E'-e'\), \(E'-\varepsilon'\) potestates, prodibuntque aequationes differentiales hae:
\[\begin{aligned} m(E-e)\cos(e+\mu)&=-(E'-e')\sin e', \\ n(E-e)\cos(e+\nu)&=(E'-\varepsilon')\cos\varepsilon', \end{aligned}\]
quarum ex conjunctione valor ipsius \(E\) approximatus secundus reperietur
\[E=e+\frac{e'-\varepsilon'}{m\cos(e+\mu)\operatorname{cosec}e'+n\cos(e+\nu)\sec\varepsilon'}. \tag{13}\] \NFolio{MB4}{355}Differentia igitur anomaliarum terrae \(e'-\varepsilon'\) quantitate
\[m\cos(e+\mu)\operatorname{cosec}e'+n\cos(e+\nu)\sec\varepsilon'=c\]
divisa dabit correctionem valoris approximati primi anomaliae planetae: similique modo secundi, qui dehinc nascitur, tertii etc. valorum correctiones inveniri poterunt, donec earum aliqua nihilo aequalis evaserit, sive anomaliae terrae ex eadem planetae anomalia per aequationes \Go{or-eq-1351-11}{(11)} oriundae prodierint aequales.

\SecKey{4-s14}§. 14. Patet, si quantitas \(c\) admodum parva reperiatur, vel adeo evanescat, approximationis negotium vel aegre tantum vel plane non posse succedere. Quod quidem accidit tum, quum fixa vel in limitum zodiaci planetaris vicinia, vel in limitibus ipsis sita occurrit. His enim casibus, quum orbita planetaris projecta terrae orbitam vel in punctis parum inter se distantibus secet, vel eam tangat, quumque tangentes angulorum, quos lineae tangentes orbitae terrestris orbitaeque planetaris projectae\Sic{49} cum axi \(x\) faciunt, sint respective (\Go{or-4-s25}{§. 25}):
\[\frac{n\cos\varphi'\cos(E+\nu)}{m\cos(E+\mu)},\quad -\cos\varphi'\cot E';\]
erit, si hae orbitarum lineae tangentes coincidunt:
\[\frac{n\cos\varphi'\cos(E+\nu)}{m\cos(E+\mu)}=-\cos\varphi'\cot E',\]
sive:
\[m\cos(E+\mu)\operatorname{cosec}E'+n\cos(E+\nu)\sec E'=0.\]

Quum igitur, si sit \(c=0\), methodus illa plane reddatur inutilis, sin vero \(c\) exiguum teneat valorem, modica ejus variatio correctionem anomaliae planetaris vehementer immutare possit, quumque et alias divisor iste pro insequentibus valoribus approximatis bis saltem de novo foret computandus, qui calculus, quamvis per se levis, pluries tamen repetitus aliquam molestiam facesseret: primo et secundo, uti ostensum est, eruto valore approximato ipsius \(E\), ad ulteriorum investigationem sequenti ratione praestabit procedere.

\SecKey{4-s15}§. 15. Positis anomaliarum terrestrium anomaliae planetari \(e\) respondentium differentia \(e'-\varepsilon'=\delta\), valore ipsius \(E\) approximato secundo \(=f\), et quae huic respondet ipsarum \(E'\) differentia \(=\delta'\), ea quaeratur interpolando planetae anomalia \(g\), pro qua differentia ista evanescit, invenieturque
\[g=f+(f-e)\frac{\delta'}{\delta-\delta'},\]
qui erit tertius ipsius \(E\) valor approximatus. Cui porro si respondet \NFolio{MB4}{356}terrae anomaliarum differentia \(=\delta''\), quartus valor approximatus prodibit eodem modo
\[h=g+(g-f)\frac{\delta''}{\delta'-\delta''},\]
vel, si prima differentia \(\delta\) simul in usum vocetur, accuratius adhuc:
\[\begin{aligned} h&=g+(g-f)\left\{\frac{\delta''}{\delta'-\delta''}+\frac{\delta''^{2}}{(\delta-\delta'')(\delta'-\delta'')}\right\} \\ &=g+(g-f)\frac{\delta''\delta}{(\delta'-\delta'')(\delta-\delta'')}; \end{aligned}\]
valor approximatus quintus:
\[i=h+(h-g)\left\{\frac{\delta'''\delta'\delta}{(\delta''-\delta''')(\delta'-\delta''')(\delta-\delta''')}+\frac{\delta'''\delta''}{(\delta'-\delta''')(\delta-\delta''')}\right\},\]
et sic deinceps\Fn{[Conferas commentationem subsequentem intit. \emph{Beitrag zu der Lehre von der Auflösung numerischer Gleichungen.}]}. Rarissime tamen ultra quartum progredi unquam erit necessarium. Quum enim elementa planetarum continuo varientur, neque tempora, quibus occultationes accidant, adhuc sint cognita, anomaliae ex epochae elementis ad singula minuta secunda computatae abunde sufficient. Neque etiam interpolationis formularum coefficientes alii, nisi simplices: \(\frac{\delta}{\delta-\delta'}\Sic{50}\), \(\frac{\delta''}{\delta'-\delta''}\), \(\cdots\) adhibeantur necesse erit, excepto forte casu, omnium ad computum difficillimo, quo fixa in zodiaci limitum vicinia versante duo occultationum puncta fere coincidunt. Tunc etiam divisor \(c\) majori, quam quae alias requiritur, diligentia erit indagandus; qui vero si nimium parvus vel adeo nihilo aequalis emergit, nihil restat, quam ut pro pluribus anomaliis planetae a primis approximatis parum distantibus terrae anomaliarum ex aequationibus \Go{or-eq-1351-11}{(11)} quaeramus differentias, atque ex his vulgari interpolandi methodo duas vel unicam, si fixa in limitibus ipsis occurrit, anomalias terrestres computemus eas, pro quibus differentiae in nihilum abeunt.

\SecKey{4-s16}§. 16. Sed satis jam dictum putamus de resolutione aequationis biquadraticae, qua loca terrae et planetae ad occultationem necessaria in genere contineri ostensum est. Consideremus adhuc casus duos speciales, in quibus loco aequationis biquadraticae quadratica solum quaesitas anomalias nobis exhibet. Jam enim supra vidimus, fixis in terrestris vel planetaris orbitae plano obversantibus projectiones orbitae \NFolio{MB4}{357}planetaris in planum ecliptices esse lineas rectas, quarum cum ellipsi sectiones quadraticae aequationis solutione inveniri posse constat.

Ponamus igitur primum, fixam in ecliptices plano occurrere, sive ejus latitudinem esse nullam. Hinc, ut occultatio accidat, planeta in eodem plano ideoque in linea nodorum obversari debebit. Locis igitur planetae jam cognitis terrae adhuc loca invenienda restant. Quod quidem fieri posset facillime ope formularum \Go{or-eq-1342-6}{(6)} vel \Go{or-eq-1351-11}{(11)}, nisi earum coefficientes omnes \(A\), \(A'\), \(A''\), \(B\), \(B'\), \(B''\) cotangente latitudinis fixae hoc loco infinite magna essent affecti eamque ob caussam \(\cos E'\) et \(\sin E'\) emergerent indefiniti. Ut igitur \(\cot b\) ex coordinatae \(Z\) valore oriundam evitemus, eliminetur ex aequationibus \Go{or-eq-1340-1}{(1)} ipsa \(Z\), eritque
\[y'-x'\frac{Y}{X}=y-x\frac{Y}{X},\]
ubi \(x'\), \(y'\), \(\frac{Y}{X}\), quos prius obtinuerant, etiam nunc retinent valores analyticos. Planetae vero coordinatae \(x\), \(y\) ex longitudine \(=\ascnode-\pi'\), si ipse in nodo ascendente, vel \(=\ascnode-\pi'+180^{\circ}\), si in descendente versatur, et radiis vectoribus \(r\) his locis respondentibus ita determinantur, ut sit
\[x=\pm r\cos(\ascnode-\pi'),\quad y=\pm r\sin(\ascnode-\pi').\]

Aequatio igitur praecedens, si coordinatis valores modo indicati substituuntur, in hanc transmutabitur:
\[\begin{gathered} \cos\varphi'\sin E'-\operatorname{tang}l\cos E'+\sin\varphi'\operatorname{tang}l \\ =\pm r\sin(\ascnode-\pi')\mp r\cos(\ascnode-\pi')\operatorname{tang}l=\pm\frac{r\sin(\ascnode-l-\pi')}{\cos l}, \end{gathered}\]
et quum generaliter sit
\[r=\frac{a\cos\varphi^{2}}{1+\sin\varphi\cos v},\]
designante hoc loco \(v=\ascnode-\pi-90^{\circ}\pm 90^{\circ}\) anomaliam veram planetae; facta substitutione obtinebimus:
\[\begin{gathered} \sin E'\cos\varphi'-\cos E'\operatorname{tang}l+ \\ +\frac{a\cos\varphi^{2}\sin(l-\ascnode+\pi')}{[\sin\varphi\cos(\pi-\ascnode)\pm 1]\cos l}+\sin\varphi'\operatorname{tang}l=0. \end{gathered}\]
Hinc ponendo
\[\begin{gathered} \cos\varphi'=t\cos\tau,\quad \operatorname{tang}l=t\sin\tau, \\ \frac{a\cos\varphi^{2}\sin(l-\ascnode+\pi')}{[\sin\varphi\cos(\pi-\ascnode)\pm 1]\cos l}+\sin\varphi'\operatorname{tang}l=u, \end{gathered}\] \NFolio{MB4}{358}aequatio ista induet hanc formam:
\[t\sin(E'-\tau)+u=0,\]
unde statim fiet
\[E'=\tau-\operatorname{arc}\sin\frac{u}{t}.\]

Quae vero terrae anomaliarum \(E'\) hoc modo inventarum quatuor, --- duplici enim gaudet \(u\), duplicique arc. sin. valore, --- quae earum ad conjunctionem spectent, quae ad oppositionem, ex eo facile poterit discerni, quod in conjunctione terra et fixa ad diversas, in oppositione ad easdem lineae nodorum partes sitae esse debent. Nam denotatis centris solis, terrae, planetae et fixae per \(S\), \(T\), \(P\), \(F\), trium posteriorum punctorum in recta linea jacentium ordo erit in conjunctione \(T\), \(P\), \(F\), in oppositione \(P\), \(T\), \(F\). Hinc ubicunque assumatur \(S\), in conjunctione lineas \(ST\), \(SF\) ad diversas partes, in oppositione ad easdem lineae \(SP\) in utrumque prolongatae cadere elucet. Ex quo, quum hoc loco \(SP\) sit linea nodorum, praecedens positio vera esse statim intelligitur.

\SecKey{4-s17}§. 17. Secundo loco, si fixa in planetaris orbitae plano reperitur, terra simili modo, ut antea planeta, in linea nodorum sita esse debebit, eritque ejus anomalia vera \(=\ascnode-\pi'-90^{\circ}\pm 90^{\circ}\). Iam quum non sit \(b=0\), ad planetae loca invenienda formulae \Go{or-eq-1351-11}{(11)} revera nunc in usum possunt vocari. Nihilominus tamen calculus institui poterit similis ei, quem in casu antecedente adhibere fuimus coacti. Fingatur nempe, systema orbitae terrestris, planetaris et stellae fixae volvi circa lineam nodorum tanquam axem, donec orbita planetaris in planum ecliptices inciderit: quo facto patet, orbitam planetae repraesentaturam orbitam terrae et vice versa, nodum, qui antea fuit ascendens aut descendens, in nodum descendentem aut ascendentem fore mutatum, pro longitudine denique fixae in ecliptica substituendam esse longitudinem ejus in orbita planetae, ita ut, si haec posterior denotetur per \(l'\), sit
\[l'=\ascnode-\pi+\operatorname{arc}\operatorname{tang}\frac{\operatorname{tang}(l+\pi'-\ascnode)}{\cos i}.\]
His omnibus rite perpensis facile intelligetur, formulam praecedentem hocce loco abituram in hanc:
\[\begin{gathered} \sin E\cos\varphi-\cos E\operatorname{tang}l'+ \\ +\frac{\cos\varphi'^{2}\sin(l'-\ascnode+\pi)}{a[\sin\varphi'\cos(\pi'-\ascnode)\pm 1]\cos l'}+\sin\varphi\operatorname{tang}l'=0, \end{gathered}\]
ex qua eodem modo, ut supra planetae, anomaliae excentricae terrae\Sic{51} invenientur. Harum vero quae ad occultationem pertineant, quum in \NFolio{MB4}{359}casu praesenti sit \(ST\) linea nodorum, ita dijudicabitur, ut planeta et fixa ad easdem lineae nodorum partes siti esse debeant.

Ne denique casum omnium facillimum praetereamus, quo fixa, cujus occultatio quaeritur, in ipsa linea nodorum occurrit, manifestum est, terram et planetam simul in linea nodorum versari debere et quidem, si planeta fuerit inferior, terram in nodo opposito ei, quo fixa sita reperitur; si superior, planetam in eodem cum fixa nodo.

\ShortRule
\Head{\HeadMark{4-h1363}{Sectio secunda. De inveniendis occultationum temporibus}Sectio secunda.\NL De inveniendis occultationum temporibus.}
\SecKey{4-s18}§. 18. Explicata hucusque methodo, qua ex datis pro certa epocha terrae et planetae elementis fixaeque longitudine et latitudine mutua terrae et planetae in orbitis suis positio occultationi fixae inserviens definiri possit, nunc transeamus ad investigationem temporum, quibus terra et planeta in istis locis simul obversantur. Jam quidem ob incommensurabilitatem numerorum, quibus ratio terrae et planetae revolutionum exprimitur, et a quibus tempora ista pendere facile intelliguntur, si calculum instantem accuratissime absolvere vellemus, tempora prorsus nulla, vel immensis paene intervallis invicem remota nancisceremur. Atenimvero quum propter continuam elementorum variationem loca inventa pro exacte determinatis haberi neutiquam possint, quumque terrae et planetae centrorum loco, quae in praecedentibus simplicitatis caussa adoptavimus, puncta in superficie horum corporum jacentia reapse substitui debeant: ejusmodi temporum momenta ab initio invenisse sufficiet, quorum quovis terra et planeta a locis computatis nonnisi parum distant.

\SecKey{4-s19}§. 19. Sint in hunc finem anomaliae mediae excentricis \(E'\), \(E\) respondentes \(M'\), \(M\), quas ex illis formula
\[M=E-\sin\varphi\sin E\]
deduci constat. Sint porro anomaliae mediae epocha locum habentes \(N'\), \(N\); motus siderei diurni medii \(m'\), \(m\); numerus denique dierum ab epocha usque ad momentum temporis, quo terra in loco occupando versatur, \(=t'\), idemque numerus pro planeta, \(=t\), manifesto erit:
\NFolio{MB4}{360}\[\begin{aligned} t'&=\frac{M'-N'}{m'}+\frac{360^{\circ}}{m'}x', \\ t&=\frac{M-N}{m}+\frac{360^{\circ}}{m}x, \end{aligned}\]
\(x'\), \(x\) denotantibus quoscunque numeros integros. Ut igitur haec tempora aequalia reddantur, \(x'\) et \(x\) ita erunt definiendi, ut satisfafaciant\Sic{52} aequationi arithmeticae:
\[\frac{360^{\circ}}{m'}x'-\frac{360^{\circ}}{m}x=\frac{M-N}{m}-\frac{M'-N'}{m'},\]
sive positis revolutionum temporibus
\[\frac{360^{\circ}}{m'}=P',\quad \frac{360^{\circ}}{m}=P,\]
et praeterea
\[\frac{M-N}{m}-\frac{M'-N'}{m'}=Q,\]
aequationi:
\[P'x'-Px=Q,\]
cujus resolutionem, postquam relatio ipsorum \(P'\), \(P\), \(Q\) numeris integris expressa fuerit, a resolutione aequationis:
\[P'\xi'-P\xi=\pm 1\]
pendere constat. Inventis enim \(\xi'\), \(\xi\) erit
\[x'=\pm\xi'Q,\quad x=\pm\xi Q.\]

Huic igitur aequationi alteri ut quam proxime satisfiat, quaerantur methodo fractionum continuarum valores rationis incommensurabilis \(P':P\) approximati, qui sint successive:
\[p':p,\quad p_1':p_1,\quad p_2':p_2,\quad \text{etc.}\]
et qui eam inter se tenent relationem notissimam, ut sit:
\[p_1'p-p_1p'=\pm 1,\quad p_2'p_1-p_2p_1'=\mp 1,\quad \text{etc.}\]
Harum ergo rationum una, puta \(p_1':p_1\), loco rationis \(P':P\) substituta, statim habebimus \(\xi'=p\), \(\xi=p'\), ideoque quum pro \(Q\) ponendus jam sit numerus fractionibus \(\frac{p_1'}{P'}Q\) vel \(\frac{p_1}{P}Q\) maxime contiguus, qui appelletur \(q\), erit
\[x'=\pm pq+np_1,\quad x=\pm p'q+np_1',\]
\(n\) denotante numerum integrum ita assumendum, ut numeri \(x'\), \(x\) quam minimi prodeant. Quaerantur ope praecedentium aequationum his ipsis \(x'\), \(x\) respondentes valores ipsorum \(t'\), \(t\), qui quo minus inter se differunt, eo minus planeta a fixa tunc temporis distabit.

\SecKey{4-s20}\NFolio{MB4}{361}§. 20. Jam ut ex his temporibus \(t'\), \(t\) inveniantur alia, quae, si differentia \(t-t'\) non satis parva visa fuerit, minus adhuc inter se differant, facile intelligitur, quum \(p':p\) a ratione \(P':P\) non multum discrepet, ideoque \(p\) revolutiones terrae fere sint aequales \(p'\) revolutionibus planetae, fieri posse, ut tempus \(t'+pP'\) fere aequale evadat tempori \(t+p'P\), vel etiam \(t'+\alpha pP'\) ipsi \(t+\alpha p'P\), \(\alpha\) designante numerum integrum non admodum magnum, sive ut sit
\[t-t'+\alpha d=0,\]
posita differentia
\[p'P-pP'=d.\]
Quod vero si perfici non potuerit, adhibeatur ultro ratio magis approximata \(p_1':p_1\), vocetur differentia praecedenti minor eique opposita
\[p_1'P-p_1P'=d_1,\]
ponaturque
\[t-t'+\alpha d+\beta d_1=0,\]
cui aequationi quam proxime satisfaciendae numeri integri \(\alpha\) et \(\beta\) tentando facile determinabuntur. Quot autem hoc modis exigi poterit, tot prodibunt tempora
\[t'+(\alpha p+\beta p_1)P'\quad \text{fere aequalia}\quad t+(\alpha p'+\beta p_1')P,\]
quibus planeta fixam etiamsi non occultare, parum tamen ab ea distare observabitur. Facilem diximus numerorum \(\alpha\) et \(\beta\) determinationem propterea, quod nisi ipsi paucis tantummodo unitatibus continerentur, tempora ab epocha nimium remota emergerent, quam quibus epochae elementa ad occultationum inventionem adhiberi adhuc possent. Eandem igitur ob caussam non opus erit, binomio \(\alpha d+\beta d_1\) plures adjungere terminos \(\gamma d_2\), \(\delta d_3\) etc., qui propter hanc quoque rationem tuto ommittuntur, quod omnes insequentes differentiae \(d_2\), \(d_3\), etc. ad formam \(md+nd_1\), \(m\) et \(n\) designantibus numeros integros reduci possunt. Nam quum haec sit natura fractionum continuarum, ut habeatur:
\[p_{\varkappa}'=mp'+np_1',\quad p_{\varkappa}=mp+np_1,\]
erit etiam
\[d_{\varkappa}=p_{\varkappa}'P-p_{\varkappa}P'=(mp'+np_1')P-(mp+np_1)P'=md+nd_1.\]

\SecKey{4-s21}§. 21. Singulis conjunctionum temporibus hoc modo approximate erutis restat, ut tempora ipsa, quibus planeta a fixa minime distat, atque hae minimae distantiae adhibitis elementorum variationibus et aberratione lucis accurate determinentur. Cujus vero calculi ope tabularum astronomicarum institutioni quum plane similis in eclipsibus \NFolio{MB4}{362}solaribus et occultationibus fixarum per lunam obveniat, ulterius eam hoc loco explicare nolumus.

Sit jam terrae a sole distantia media pro unitate accepta,
\[\begin{gathered} \text{semidiameter terrae}=\varrho',\quad \text{planetae}=\varrho, \\ \text{distantia planetae a terra tempore minimae distantiae}=\Delta; \end{gathered}\]
elucet futurum fore \(\frac{\varrho+\varrho'}{\Delta}=\nabla\) omnium maximam ex centro terrae apparentem centri planetae a fixa distantiam, qua quidem ex terrae superficiei loco planetaris disci contactum observare licet. Hoc igitur maximo distantiae valore si computata distantia minima fuerit minor, certi erimus, occultationem revera locum habituram: sin contra major, ex quovis terrae loco planeta et fixa a se invicem distare videbuntur.

\SecKey{4-s22}§. 22. Ommissis adhuc elementorum variationibus minima distantia ejusque tempus immediate quoque ex differentia temporum \(t'\), \(t\), quibus terra et planeta definita prius loca occupant, inveniri poterunt. Quum enim perinde sit, quicquid momentum temporis pro epocha acceptum fuerit, patet, quaesitas illas quantitates a nulla alia temporum \(t'\), \(t\) functione, nisi earum differentia pendere posse, ideoque, si distantia minima ejusque tempus inde ab epocha inceptum vocentur \(\delta\) et \(\tau\), esse \(\delta\), \(\tau-t'\), \(\tau-t\) functiones ipsius \(t-t'\). Hinc, quia evanescente \(t-t'\) evanescant quoque \(\delta\), \(\tau-t'\), \(\tau-t\), et quum praeterea \(t-t'\) sit quantitas admodum parva, functionum istarum forma poni poterit: \(k(t-t')^{m}\). Semel igitur coefficientibus \(k\), qui nonnisi ab orbitarum elementis fixaeque loco pendent, erutis pro quovis conjunctionis tempore per duo momenta \(t'\), \(t\) obiter assignato, minima fixae a planeta apparens distantia ejusque tempus illico poterunt exhiberi. Quae quamvis determinationes ob neglectam elementorum variabilitatem pro exactis haberi neutiquam possint, praeclare tamen praeviae apparitionum cognitioni inservient. Ipsos autem coefficientes differentiae \(t-t'\) ex terrae et planetae elementis fixaeque loco hac ratione deduximus.

\SecKey{4-s23}§. 23. Vocentur
\[\begin{array}{rl} \text{coordinatae terrae tempore }t' & \ldots x', y', \\ \text{tempore }\tau & \ldots \xi', \eta', \\ \text{coordinatae planetae tempore }t & \ldots x, y, z, \\ \text{tempore }\tau & \ldots \xi, \eta, \zeta. \end{array}\]
Hinc, quum partes orbitarum terrae et planetae intervallis \(\tau-t'\), \(\tau-t\) descriptae pro rectilineis omnino haberi possint, statuere licebit:
\NFolio{MB4}{363}\[\begin{aligned} \xi'&=x'+(\tau-t')\frac{dx'}{d\tau}, \\ \eta'&=y'+(\tau-t')\frac{dy'}{d\tau}, \\ \xi&=x+(\tau-t)\frac{dx}{d\tau}, \\ \eta&=y+(\tau-t)\frac{dy}{d\tau}, \\ \zeta&=z+(\tau-t)\frac{dz}{d\tau}. \end{aligned}\]
Positis igitur
\[\EqKey{or-eq-1371-1}\begin{aligned} (\tau-t)\frac{dx}{d\tau}-(\tau-t')\frac{dx'}{d\tau}&=\mathfrak{a}, \\ (\tau-t)\frac{dy}{d\tau}-(\tau-t')\frac{dy'}{d\tau}&=\mathfrak{b}, \\ (\tau-t)\frac{dz}{d\tau}&=\mathfrak{c}, \end{aligned} \tag{1}\]
erit
\[\EqKey{or-eq-1371-2}\begin{aligned} \xi-\xi'&=x-x'+\mathfrak{a}, \\ \eta-\eta'&=y-y'+\mathfrak{b}, \\ \zeta&=z+\mathfrak{c}. \end{aligned} \tag{2}\]

Vocatis jam fixae longitudine a terrae perihelio incepta \(l\), latitudine \(b\), planetae longitudine geocentrica tempore \(\tau\) ab eodem ecliptices puncto numerata \(\lambda\), latitudine \(\beta\), minimaque distantia \(\delta\); designata porro distantia terrae tempore \(t'\) a planeta tempore \(t\) per \(D\), terrae vero a planeta distantia tempore \(\tau\) per \(\Delta\), erit:
\[\EqKey{or-eq-1372-3}\begin{aligned} x-x'&=D\cos b\cos l, \\ y-y'&=D\cos b\sin l, \\ z&=D\sin b, \end{aligned} \tag{3}\]
\[\begin{aligned} \xi-\xi'&=\Delta\cos\beta\cos\lambda, \\ \eta-\eta'&=\Delta\cos\beta\sin\lambda, \\ \zeta&=\Delta\sin\beta, \end{aligned} \tag{4}\]
et secundum aequationes \Go{or-eq-1371-2}{(2)}:
\[\EqKey{or-eq-1372-5}\begin{aligned} \Delta\cos\beta\cos\lambda&=D\cos b\cos l+\mathfrak{a}, \\ \Delta\cos\beta\sin\lambda&=D\cos b\sin l+\mathfrak{b}, \\ \Delta\sin\beta&=D\sin b+\mathfrak{c}. \end{aligned} \tag{5}\]

Multiplicetur harum aequationum prima per \(\sin l\), secunda per \(\cos l\), eritque facta tunc subtractione:
\NFolio{MB4}{364}\[\EqKey{or-eq-1373-6}\Delta\sin(l-\lambda)\cos\beta=\mathfrak{a}\sin l-\mathfrak{b}\cos l. \tag{6}\]
Ex tertia autem sequitur:
\[\Delta(\sin b-\sin\beta)=(\Delta-D)\sin b-\mathfrak{c}.\]

Jam si aequationum \Go{or-eq-1372-5}{(5)} quadrata adduntur, neglectis ipsorum \(\tau-t\), \(\tau-t'\), ideoque \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), sicuti brevi post \(l-\lambda\), \(b-\beta\), \(\delta\), utpote infinite parvorum, prima altioribus potestatibus, et ponendo
\[\EqKey{or-eq-1374-7}\mathfrak{a}\cos b\cos l+\mathfrak{b}\cos b\sin l+\mathfrak{c}\sin b=u, \tag{7}\]
erit:
\[\Delta=D+u,\]
et consequenter:
\[\EqKey{or-eq-1374-8}\Delta(b-\beta)\cos b=u\sin b-\mathfrak{c}. \tag{8}\]
Statuatur jam:
\[\EqKey{or-eq-1374-9}\begin{aligned} \frac{dx}{d\tau}-\frac{dz}{d\tau}\cot b\cos l&=v\cos\psi, \\ \frac{dy}{d\tau}-\frac{dz}{d\tau}\cot b\sin l&=v\sin\psi, \\ \frac{dx'}{d\tau}&=v'\cos\psi', \\ \frac{dy'}{d\tau}&=v'\sin\psi', \end{aligned} \tag{9}\]
unde fiet ex \Go{or-eq-1371-1}{(1)}
\[\begin{aligned} \mathfrak{a}&=(\tau-t)\{v\cos\psi+\frac{dz}{d\tau}\cot b\cos l\}-(\tau-t')v'\cos\psi', \\ \mathfrak{b}&=(\tau-t)\{v\sin\psi+\frac{dz}{d\tau}\cot b\sin l\}-(\tau-t')v'\sin\psi', \end{aligned}\]
qui valores in aequationibus \Go{or-eq-1374-7}{(7)}, \Go{or-eq-1373-6}{(6)} et \Go{or-eq-1374-8}{(8)} substituti dabunt:
\[u=(\tau-t)v\cos b\cos(l-\psi)-(\tau-t')v'\cos b\cos(l-\psi')+\frac{\tau-t}{\sin b}\frac{dz}{d\tau},\]
\[\EqKey{or-eq-1374-10}\begin{aligned} &\Delta(l-\lambda)\cos b=(\tau-t)v\sin(l-\psi)-(\tau-t')v'\sin(l-\psi'), \\ &\Delta(b-\beta)=\{(\tau-t)v\cos(l-\psi)-(\tau-t')v'\cos(l-\psi')\}\sin b. \end{aligned} \tag{10}\]

Positis igitur:
\[\EqKey{or-eq-1375-11}\begin{aligned} \cos\chi&=\cos b\cos(l-\psi), \\ \cos\chi'&=\cos b\cos(l-\psi'), \end{aligned} \tag{11}\]
\[\EqKey{or-eq-1375-12}\begin{aligned} v\sin\chi&=c, \\ v'\sin\chi'&=c', \end{aligned} \tag{12}\]
\NFolio{MB4}{365}\[\EqKey{or-eq-1375-13}\frac{\cos(\psi-\psi')-\cos\chi\cos\chi'}{\sin\chi\sin\chi'}=\cos\omega, \tag{13}\]
omnibus rite reductis obtinebimus:
\[\EqKey{or-eq-1375-14}\begin{aligned} \Delta^{2}\delta^{2}&=\Delta^{2}\{(l-\lambda)^{2}\cos b^{2}+(b-\beta)^{2}\} \\ &=(\tau-t)^{2}c^{2}+(\tau-t')^{2}c'^{2}-2(\tau-t)(\tau-t')cc'\cos\omega. \end{aligned} \tag{14}\]

Hinc ut \(\delta\) fiat minimum, ejus differentiale secundum \(\tau\) annihilandum erit, ideoque etiam differentiale ipsius \(\Delta^{2}\delta^{2}\), quippe quum altera hujus differentialis pars \(2\delta^{2}\Delta\frac{d\Delta}{d\tau}\) ob \(\delta^{2}\) infinite parvum secundi ordinis per se evanescat. Differentiata igitur aequatione \Go{or-eq-1375-14}{(14)} prodit:
\[0=(\tau-t)c^{2}+(\tau-t')c'^{2}-(2\tau-t-t')cc'\cos\omega,\]
unde sequitur tempus minimae distantiae:
\[\EqKey{or-eq-1376-15}\begin{aligned} \tau&=t'+(t-t')\frac{c^{2}-cc'\cos\omega}{c^{2}+c'^{2}-2cc'\cos\omega} \\ &=t-(t-t')\frac{c'^{2}-cc'\cos\omega}{c^{2}+c'^{2}-2cc'\cos\omega}, \end{aligned} \tag{15}\]
quod in \Go{or-eq-1375-14}{(14)} substitutum dabit minimam distantiam ipsam:
\[\EqKey{or-eq-1376-16}\delta=\frac{(t-t')cc'\sin\omega}{D\sqrt{c^{2}+c'^{2}-2cc'\cos\omega}}. \tag{16}\]
Si denique hi ipsorum \(\tau-t'\), et \(\tau-t\) valores ex \Go{or-eq-1376-15}{(15)} in aequationibus \Go{or-eq-1374-10}{(10)} substituuntur, emerget:
\[\EqKey{or-eq-1376-17}\begin{aligned} l-\lambda&=(t-t')\frac{vv'\sin b^{2}\sin(\psi-\psi')[v'\cos(l-\psi')-v\cos(l-\psi)]}{D\cos b(c^{2}+c'^{2}-2cc'\cos\omega)}, \\ b-\beta&=(t-t')\frac{vv'\sin b\sin(\psi-\psi')[v\sin(l-\psi)-v'\sin(l-\psi')]}{D(c^{2}+c'^{2}-2cc'\cos\omega)}, \end{aligned} \tag{17}\]
quae igitur formulae mutuam planetae et fixae apparentem positionem versus eclipticam tempore minimae distantiae determinare valent.

Praeterea combinatione aequationum \Go{or-eq-1375-11}{(11)} et \Go{or-eq-1375-13}{(13)} non difficile sequens adhuc elicitur formula:
\[\EqKey{or-eq-1377-18}\sin\omega=\frac{\sin b\sin(\psi-\psi')}{\sin\chi\sin\chi'}, \tag{18}\]
quae quamvis signum ipsius \(\cos\omega\) ambiguum relinquat, bene tamen ad confirmandum calculum in usum poterit vocari.

\SecKey{4-s24}§. 24. Formulae \Go{or-eq-1374-10}{(10)} adhiberi etiam poterunt ad inveniendum tempus, quo fixa et planeta eandem habent longitudinem, sive tempus \NFolio{MB4}{366}vulgo dictae conjunctionis, et differentiam, quam tunc servant, latitudinum. Ponendo enim \(l=\lambda\), sequitur ex aequationum \Go{or-eq-1374-10}{(10)} priori:
\[\EqKey{or-eq-1378-19}\begin{aligned} \tau&=t'+\frac{(t-t')v\sin(l-\psi)}{v\sin(l-\psi)-v'\sin(l-\psi')} \\ &=t+\frac{(t-t')v'\sin(l-\psi')}{v\sin(l-\psi)-v'\sin(l-\psi')}, \end{aligned} \tag{19}\]
et ex posteriori, facta substitutione:
\[\EqKey{or-eq-1378-20}b-\beta=\frac{(t-t')vv'\sin(\psi-\psi')\sin b}{D[v\sin(l-\psi)-v'\sin(l-\psi')]}, \tag{20}\]
quos valores, quum anguli, quos circuli latitudinum cum orbitis apparentibus planetarum faciunt, a rectis plerumque perparum differant, simul valores approximatos temporis minimae distantiae distantiaeque ipsius exhibere manifestum est. --- Caeterum ex omnibus his quantitatum ad minimam distantiam spectantium: \(\tau-t'\), \(\tau-t\), \(l-\lambda\), \(b-\beta\), \(\delta\), expressionibus earum cum \(t-t'\), quam supra innuimus, proportionalitas ultro cognoscitur.

\SecKey{4-s25}§. 25. Superest, ut quantitates \(v'\), \(v\), \(\psi'\), \(\psi\), quae supra \Go{or-eq-1374-9}{(9)} per coordinatarum differentialia exhibebantur, nunc, quomodo ex ipsis elementis et anomaliis deducendae sint, ostendamus. Patet autem, \(v'\) et \(v\) exprimere velocitates terrae et planetae in projecta ad eclipticam orbita se moventium, \(\psi'\) et \(\psi\) vero angulos, quos directiones harum velocitatum cum abscissarum linea faciunt. Instituta jam collatione formularum \Go{or-eq-1340-1}{(1)}, \Go{or-eq-1341-2}{(2)} et \Go{or-eq-1342-6}{(6)} primae sectionis emanat (\Go{or-4-s13}{§. 13}):
\[\begin{aligned} \frac{dx}{d\tau}-\frac{dz}{d\tau}\cot b\cos l&=\{A\cos E-A'\sin E\}\frac{dE}{d\tau} \\ &=m\cos(E+\mu)\frac{dE}{d\tau}, \\ \frac{dy}{d\tau}-\frac{dz}{d\tau}\cot b\sin l&=\{B\cos E-B'\sin E\}\cos\varphi'\frac{dE}{d\tau} \\ &=n\cos(E+\nu)\cos\varphi'\frac{dE}{d\tau}, \\ \frac{dx'}{d\tau}&=-\sin E'\frac{dE'}{d\tau}, \\ \frac{dy'}{d\tau}&=\cos E'\cos\varphi'\frac{dE'}{d\tau}. \end{aligned}\]

Constat autem inter tempus a transitu planetae per perihelium incipiens \(\tau\) et anomaliam excentricam \(E\) haec relatio:
\NFolio{MB4}{367}\[\tau=\frac{a^{\frac{3}{2}}}{k}(E-\sin\varphi\sin E),\]
\(k\) designante numerum pro omnibus planetis, si massae eorum respectu massae solis negliguntur, constantem, cuius logarithmus \(=8\cdot 2355814-10\) (\Sp{Gauss}, \emph{Theoria motus corp. coelest.} art. 1 et 6). Unde sequitur differentiando:
\[\frac{dE}{d\tau}=\frac{k}{a^{\frac{3}{2}}(1-\sin\varphi\cos E)},\]
et quum terrae a sole distantiam mediam pro unitate sumserimus:
\[\frac{dE'}{d\tau}=\frac{k}{1-\sin\varphi'\cos E'}.\]
Haec igitur si in antecedentibus \Go{or-eq-1374-9}{(9)} substituuntur, fiet:
\[\EqKey{or-eq-1380-21}\begin{aligned} v\cos\psi&=\frac{km\cos(E+\mu)}{a^{\frac{3}{2}}(1-\sin\varphi\cos E)}, \\ v\sin\psi&=\frac{kn\cos\varphi'\cos(E+\nu)}{a^{\frac{3}{2}}(1-\sin\varphi\cos E)}, \end{aligned} \tag{21}\]
\[\EqKey{or-eq-1380-22}\begin{aligned} v'\cos\psi'&=\frac{-k\sin E'}{1-\sin\varphi'\cos E'}, \\ v'\sin\psi'&=\frac{k\cos\varphi'\cos E'}{1-\sin\varphi'\cos E'}. \end{aligned} \tag{22}\]

\SecKey{4-s26}§. 26. Quod tandem attinet ad computationem distantiae \(D\) planetae a terra, quae ad inveniendam apparentem distantiam \(\delta\) requiritur, in usum poterit vocari vel una formularum \Go{or-eq-1372-3}{(3)}, quum coordinatae \(x\), \(y\), \(z\), \(x'\), \(y'\) ex formulis \Go{or-eq-1341-2}{(2)} et \Go{or-eq-1341-3}{(3)} primae sectionis inventis anomaliis simul innotescant, vel certius analytica evolutio ipsius
\[D^{2}=(x-x')^{2}+(y-y')^{2}+z^{2}\]
ex iisdem formulis in hanc formam:
\[\begin{gathered} I+K\cos(E'+\varkappa)+L\cos(E+\lambda)+M\cos(E+E'+\mu) \\ +N\cos(E-E'+\nu)+P\cos 2E'+Q\cos 2E \end{gathered}\]
in qua \(I\), \(K\), \(L\), \(\ldots\) \(\varkappa\), \(\lambda\), \(\ldots\) pro eodem planeta constantes tenent valores ita quidem, ut sit:
\NFolio{MB4}{368}\[\begin{aligned} I&=1+\frac{1}{2}\sin\varphi'^{2}+a^{2}(1+\frac{1}{2}\sin\varphi^{2})-2\alpha''\sin\varphi', \\ K\cos\varkappa&=2\alpha''-2\sin\varphi', \\ K\sin\varkappa&=-2\beta''\cos\varphi', \\ L\cos\lambda&=2\alpha'\sin\varphi'-2a^{2}\sin\varphi, \\ L\sin\lambda&=-2\alpha\sin\varphi', \\ M\cos\mu&=\beta\cos\varphi'-\alpha', \\ M\sin\mu&=\beta'\cos\varphi'+\alpha, \\ N\cos\nu&=-\alpha'-\beta\cos\varphi', \\ N\sin\nu&=\alpha-\beta'\cos\varphi', \\ P&=\frac{1}{2}\sin\varphi'^{2}, \\ Q&=\frac{1}{2}a^{2}\sin\varphi^{2}. \end{aligned}\]

\SecKey{4-s27}§. 27. Hoc igitur modo distantia planetae a terra inventa, reliquarum formularum ad computandos valores ipsorum \(\tau\) et \(\delta\) ordo erit hic:

\noindent \Go{or-eq-1380-21}{(21)}, \Go{or-eq-1380-22}{(22)}, [\Go{or-eq-1375-11}{(11)}, \Go{or-eq-1375-13}{(13)}, \Go{or-eq-1377-18}{(18)}, \Go{or-eq-1375-12}{(12)}, \Go{or-eq-1376-15}{(15)}, \Go{or-eq-1376-16}{(16)}, vel approximate \Go{or-eq-1378-19}{(19)}, \Go{or-eq-1378-20}{(20)}].

\noindent Jam quum sit maximus distantiae apparentis minimae valor (\Go{or-4-s21}{§. 21}):
\[\nabla=\frac{\varrho+\varrho'}{\Delta}\]
ut occultatio locum habeat, debebit esse:
\[\pm\frac{(t-t')cc'\sin\omega}{\sqrt{c^{2}+c'^{2}-2cc'\cos\omega}}<\varrho+\varrho',\]
sive
\[(t-t')<\pm(\varrho+\varrho')\frac{\sqrt{c^{2}+c'^{2}-2cc'\cos\omega}}{cc'\sin\omega},\]
unde ex temporum differentia ipsa, cujus hac ratione maximum sive limites innotescunt, jam satis certo de occultationum exsistentia poterimus judicare.

\SecKey{4-s28}§. 28. Apprime autem horum limitum cognitio utilis erit ad obiter aestimandas temporis periodos, quibus eandem occultationem reverti probabile est. Generaliter perspicitur, si elapso tempore \(T\) terra post \(P'\), planeta post \(P\) integras revolutiones in iisdem orbitarum locis \(A'\), \(A\) iterum inveniantur, quibus initio illius temporis occurrerunt, planetam intra tempus \(T\) et iis quidem momentis, quibus terra punctum \(A'\) occupat, in aequalibus anomaliae, quam describit, mediae arcubus ob numeros \(P'\), \(P\) infinite magnos aequalibus vicibus obversaturum \NFolio{MB4}{369}esse. Unde porro sequitur, si sint duo arcus anomaliae planetaris mediae \(\alpha\) et \(\beta\) in ratione numerorum integrorum \(a\) et \(b\), iisdem momentis fore multitudines vicium, quibus planeta in arcus \(\alpha\) et \(\beta\) incidit, respective ut \(a:b\). Quamobrem si statuitur \(\alpha=\) toti peripheriae ideoque \(a=P'\), quia intra tempus \(T\) terra \(P'\)-ties in puncto \(A'\) occurrit, erit
\[b=\frac{\beta P'}{360^{\circ}}.\]

Haec vero omnia nonnisi probabiliter evenient, si loco temporis infiniti \(T\) aliud finitum, eamque ob caussam pro \(P'\), \(P\) numeri fracti substituantur. Ponendo igitur
\[b=1,\quad \text{cum fiat }P'=\frac{360^{\circ}}{\beta},\]
et per consequens \(T\) aequale \(\frac{360^{\circ}}{\beta}\) annis, intra spatium \(\frac{360^{\circ}}{\beta}\) annorum probabile erit, terra in \(A'\) commorante, planetam semel intra fines arcus \(\beta\) futurum esse obvium. Jam, quum quaeratur, quoties accidat, ut, dum terra in \(A'\) sita sit, planeta a puncto \(A\) non plus arcu \(\pm(t-t')m\) distet (\(t-t'\) exhibente valorem illum limitivum et \(m\), uti supra (\Go{or-4-s19}{§. 19}), motum planetae diurnum), erit casu praesenti
\[\text{arcus }\beta=2(t-t')m,\]
et numerus annorum, intra quos probabile est, occultationem denuo locum habituram:
\[=\frac{180^{\circ}}{(t-t')m}.\]

\Head{\HeadMark{4-h1387}{Occultationes fixarum sex principaliorum per Venerem}Occultationes fixarum sex principaliorum per Venerem.}
Orbitarum Terrae et Veneris elementa ex \Sp{Laplace}, \emph{Exposition du système du monde}, troisième edit. pag. 116, divisione, quam adhibuit Vir illustr. circuli centesimali in sexagesimalem transversa, desumta sunt haec:

\Center{Epocha: 1800 Decbr. 31, \(12^{\text{h}}\) temp. med. Parisin.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{lrrrrrr} & \multicolumn{3}{c}{\text{Terrae}} & \multicolumn{3}{c}{\text{Veneris}} \\ \text{Revolutio siderea} & \multicolumn{3}{r}{365^{\text{d}}25638350} & \multicolumn{3}{r}{224^{\text{d}}70082399} \\ \text{Semiaxis maior} & \multicolumn{3}{r}{1\cdot 0000000} & \multicolumn{3}{r}{0\cdot 7233323} \\ \text{Excentricitas} & \multicolumn{3}{r}{0\cdot 0168532} & \multicolumn{3}{r}{0\cdot 0068530} \\ \text{Longit. med. epoch.} & 100^{\circ} & 9' & 13''0 & 10^{\circ} & 44' & 34''7 \\ \text{Longit. perihelii} & 99 & 30 & 5\cdot 0 & 128 & 37 & 0\cdot 9 \\ \text{Longit. nodi asc.} & & & & 74 & 52 & 39 \\ \text{Inclinatio} & & & & 3 & 23 & 33. \end{array}\]\par\endgroup

\NFolio{MB4}{370}Ex his primum computatus est secundum formulam \Go{or-4-s2}{§. 2} allatam Veneris zodiacus, quem in usum eorum, qui plures per Venerem occultandas fixas ad calculum sibi forte eligere volunt, pro denis longitudinis geocentricae gradibus apponendum curavimus in tabula sequenti, cujus columnae litteris \(B\) et \(A\) designatae limites boreales et australes latitudinum geocentricarum exhibent.

\Head{\HeadMark{4-h1392}{Zodiacus Veneris}Zodiacus Veneris.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{|r|rr|rr|r|rr|rr|} \hline \text{Long.} & & & & & \text{Long.} & & & & \\ \text{geoc.} & \multicolumn{2}{c|}{B} & \multicolumn{2}{c|}{A} & \text{geoc.} & \multicolumn{2}{c|}{B} & \multicolumn{2}{c|}{A} \\ \hline 0^{\circ} & 8^{\circ} & 37' & 1^{\circ} & 34' & 180^{\circ} & 1^{\circ} & 33' & 8^{\circ} & 36' \\ 10 & 8 & 22 & 1 & 47 & 190 & 1 & 47 & 8 & 25 \\ 20 & 8 & 1 & 2 & 4 & 200 & 2 & 8 & 8 & 9 \\ 30 & 7 & 35 & 2 & 28 & 210 & 2 & 34 & 7 & 47 \\ 40 & 7 & 4 & 2 & 57 & 220 & 3 & 5 & 7 & 20 \\ 50 & 6 & 30 & 3 & 30 & 230 & 3 & 40 & 6 & 49 \\ 60 & 5 & 54 & 4 & 4 & 240 & 4 & 18 & 6 & 14 \\ 70 & 5 & 16 & 4 & 40 & 250 & 4 & 58 & 5 & 37 \\ 80 & 4 & 38 & 5 & 17 & 260 & 5 & 37 & 4 & 58 \\ 90 & 4 & 1 & 5 & 54 & 270 & 6 & 15 & 4 & 19 \\ 100 & 3 & 26 & 6 & 30 & 280 & 6 & 51 & 3 & 41 \\ 110 & 2 & 54 & 7 & 3 & 290 & 7 & 24 & 3 & 6 \\ 120 & 2 & 26 & 7 & 32 & 300 & 7 & 53 & 2 & 35 \\ 130 & 2 & 2 & 7 & 57 & 310 & 8 & 16 & 2 & 9 \\ 140 & 1 & 44 & 8 & 17 & 320 & 8 & 33 & 1 & 49 \\ 150 & 1 & 32 & 8 & 32 & 330 & 8 & 44 & 1 & 35 \\ 160 & 1 & 26 & 8 & 40 & 340 & 8 & 48 & 1 & 27 \\ 170 & 1 & 26 & 8 & 41 & 350 & 8 & 45 & 1 & 27 \\ 180 & 1 & 33 & 8 & 36 & 360 & 8 & 37 & 1 & 34 \\ \hline \end{array}\]\par\endgroup

Intra hos zodiaci limites cadunt fixae primae magnitudinis: Regulus, Spica et Antares; secundae: \(\alpha\) Librae et \(\beta\) Scorpionis. Atque hae sunt, addita tertiae magnitudinis Alcyone multis minoribus eam circumsistentibus fixis prae ceteris insigni, quibus per Venerem occultandis praecedentem methodum illustrare nobis proposuimus. Fusius autem hunc occultationum calculum in Antare explicabimus, reliquarum fixarum nonnisi calculi summas tradituri.

Ex elementis terrae et Veneris ante propositis quantitatum constantium \(\alpha\), \(\alpha'\), \(\ldots\) auxilio formularum (\Go{or-4-s7}{§. 7}, 4) valores inveniuntur hi:
\NFolio{MB4}{371}\[\begin{aligned} \alpha&=-0\cdot 3522578 \\ \frac{\beta}{\cos\varphi'}&=+0\cdot 6313253 \\ \log\gamma&=8\cdot 4033952 \\ \alpha'&=+0\cdot 6315061 \\ \frac{\beta'}{\cos\varphi'}&=+0\cdot 3510743 \\ \log\gamma'&=8\cdot 5379972 \\ \alpha''-\sin\varphi'&=-0\cdot 0125255 \\ \frac{\beta''}{\cos\varphi'}&=+0\cdot 0024059 \\ \log\gamma''&=6\cdot 3738779 \\ \log\cos\varphi'&=9\cdot 9999383. \end{aligned}\]
Est autem Antaris longitudo tempore epochae
\[\begin{gathered} l+\pi'=246^{\circ}\,59'\,6'',\quad \text{ideoque}\quad l=147^{\circ}\,29'\,1'', \\ \text{latitudo }b=-4^{\circ}\,32'\,32''. \end{gathered}\]

Hinc facili secundum formulas (\Go{or-4-s8}{§. 8}, 7) instituto calculo emergent:
\[\begin{array}{ll} A=-0\cdot 6209706, & B=+0\cdot 8026467, \\ A'=+0\cdot 2651611, & B'=+0\cdot 5846424, \\ A''=-0\cdot 0150361, & B''=+0\cdot 0040065. \end{array}\]
Ex quibus quum sequatur (\Go{or-4-s13}{§. 13}, 10):
\[\begin{array}{rlrl} \log m & =9\cdot 8294418, & \log n & =9\cdot 9969491, \\ \mu & =156^{\circ}\,52'\,37''2, & \nu & =36^{\circ}\,4'\,9''6, \\ \mu' & =-1\,16\,33\cdot 6, & \nu' & =+0\,13\,52\cdot 2, \end{array}\]
aequationes resolvendas (\Go{or-4-s13}{§. 13}, 11) obtinebimus has:
\[\begin{aligned} \text{num }\log 0\cdot 1304718\sin(\frac{1}{2}E+79^{\circ}\,4'\,35''4)&\times \\ \cos(\frac{1}{2}E+77^{\circ}\,48'\,1''8)&=\cos E', \\ \text{num }\log 0\cdot 2979791\sin(\frac{1}{2}E+17^{\circ}\,55'\,8''7)&\times \\ \cos(\frac{1}{2}E+18^{\circ}\,9'\,0''9)&=\sin E'. \end{aligned}\]

Jam primi valores approximati ipsius \(E\) ope formularum (\Go{or-4-s11}{§. 11}, 8, 9) eruentur hi:
\[42^{\circ}\,43',\quad 92^{\circ}\,41',\quad 222^{\circ}\,43',\quad 272^{\circ}\,41',\]
quibus si additur
\NFolio{MB4}{372}\[\pi-\ascnode=53^{\circ}\,44',\]
duo priores \(180\) gradibus minores, duo posteriores majores evadent. Hinc, quum sit latitudo Antaris australis, priores ommittendi ad oppositiones pertinebunt, ad conjunctiones posteriores, quorum igitur correctiones nunc ulterius erunt investigandae (\Go{or-4-s12}{§. 12}). Statuatur ergo primum (\Go{or-4-s13}{§. 13}):
\[e=222^{\circ}\,43',\quad \text{ideoque}\quad \frac{1}{2}e=111^{\circ}\,21'5,\]
quo valore in aequationibus resolvendis substituto prodit:
\[e'=283^{\circ}\,58',\quad \varepsilon'=282^{\circ}\,1',\quad \delta=e'-\varepsilon'=1^{\circ}\,57'.\]

Invenitur jam divisor corrigens ex (\Go{or-4-s13}{§. 13}, 13):
\[c=-1\cdot 58,\]
unde sequitur valor approximatus secundus:
\[f=e+\frac{\delta}{c}=222^{\circ}\,43'-1^{\circ}\,13'=221^{\circ}\,30',\]
quo iterum substituto, adhibitis logarithmis ad septem notas decimales, emanant anomaliae terrae:
\[283^{\circ}\,10'\,26''5,\quad 283^{\circ}\,9'\,45''8,\quad \text{ideoque}\quad \delta'=+40''7,\]
unde valor ipsius \(E\) approximatus tertius:
\[g=f+(f-e)\frac{\delta'}{\delta-\delta'}=221^{\circ}\,30'-25''6=221^{\circ}\,29'\,34''4,\]
cui respondent anomaliae terrae:
\[283^{\circ}\,10'\,9''7,\quad 283^{\circ}\,10'\,9''8,\]
quae quum nonnisi decima parte minuti secundi inter se differant, neglectis secundi decimalibus statuere licebit:
\[E'=283^{\circ}\,10'\,10'',\quad E=221^{\circ}\,29'\,34''.\]

Notasse juvat, quum valor approximatus secundus plerumque paucis tantum minutis primis a vero aberret, calculum paullo commodius absolvi posse, si logarithmorum sinuum et cosinuum incrementa, puta pro uno minuto secundo, ex tabulis simul excerpantur. Ita enim fiet, ut, quae restant, correctiones absque ulteriori tabularum auxilio possint inveniri. Quin imo his solis logarithmorum differentiis approximationis istud negotium peragi poterit. In genere enim perspicitur, si fuerit
\[\log\sin\alpha=A\]
et incrementum ipsius \(A\) pro uno minuto secundo \(=a\), fore
\NFolio{MB4}{373}\[\log\sin(\alpha+x'')=A+ax,\]
et vice versa, si datus fuerit sinus alicujus logarithmus \(=A+bx\), arcum ipsi respondentem fore \(=\alpha+\frac{bx''}{a}\).

Ponatur igitur, ut hanc methodum alteram eodem exemplo illustremus, correctio anomaliae \(222^{\circ}\,43'\) aequalis \(2x\) minutis primis, ita ut sit
\[E=222^{\circ}\,43'+2x',\quad \frac{1}{2}E=111^{\circ}\,21'5+x',\]
atque calculus orietur hic;
\[\begin{array}{l|l|llr} \multicolumn{1}{l}{111^{\circ}\,21'5+x'} & \multicolumn{1}{l}{} & & 0\cdot 13047 & \\ \cline{1-1} 79\,4\cdot 5 & 190^{\circ}\,26'+x' & \log\sin & 9\cdot 25790n & +68x\FnM{or13} \\ 77\,48 & 189\,9\cdot 5+x' & \log\cos & 9\cdot 99443n & -2x \\ \cline{3-5} & & \log\cos E' & 9\cdot 38280 & +66x \\ 17\,55 & 129\,16\cdot 5+x' & \log\sin & 9\cdot 88881 & -10x \\ 18\,9 & 129\,30\cdot 5+x' & \log\cos & 9\cdot 80359n & +15x \\ \multicolumn{1}{l}{} & \multicolumn{1}{l}{} & & 0\cdot 29798 & \\ \cline{3-5} \multicolumn{1}{l}{} & \multicolumn{1}{l}{} & \log\sin E' & 9\cdot 99038n & +5x \end{array}\]\FnT{or13}{\(n\) indicante logarithmum numeri negativi.}
unde habetur
\[\begin{aligned} \text{ex }\cos E',\ E'&=283^{\circ}\,58'+(\frac{66}{+51}=1\cdot 29)x, \\ \text{ex }\sin E',\ E'&=282^{\circ}\,1'+(\frac{5}{-3}=-1\cdot 67)x, \end{aligned}\]
qui arcus quum debeant esse aequales, prodit aequatio:
\[1^{\circ}\,57'+2\cdot 96x=0,\]
hinc
\[x=-0^{\circ}\,39'5,\quad \frac{1}{2}E=110^{\circ}\,42'.\]

Addita jam huic secundo valori approximato correctione \(x\) minutorum secundorum, calculo ope majorum tabularum repetito:
\[\begin{array}{l|l|llr} \multicolumn{1}{l}{110^{\circ}\,42'+x''} & \multicolumn{1}{l}{} & & 0\cdot 1304718 & \\ \cline{1-1} 79\,4\,35\cdot 4 & 189^{\circ}\,46'\,35''4+x'' & \log\sin & 9\cdot 2299513n & +122\cdot 2x \\ 77\,48\,1\cdot 8 & 188\,30\,1\,8+x'' & \log\cos & 9\cdot 9952027n & -3\cdot 2x \\ \cline{3-5} & & \log\cos E' & 9\cdot 3556258 & +119\cdot 0x \\ 17\,55\,8\cdot 7 & 128\,37\,8\,7+x'' & \log\sin & 9\cdot 8928249 & -16\cdot 8x \\ 18\,9\,0\cdot 9 & 128\,51\,0\,9+x'' & \log\cos & 9\cdot 7974663n & +26\cdot 1x \\ \multicolumn{1}{l}{} & \multicolumn{1}{l}{} & & 0\cdot 2979791 & \\ \cline{3-5} \multicolumn{1}{l}{} & \multicolumn{1}{l}{} & \log\sin E' & 9\cdot 9882703n & +9\cdot 3x \end{array}\] \NFolio{MB4}{374}invenitur:
\[\begin{gathered} E'=283^{\circ}\,6'\,29''6+\frac{1190}{905}x. \\ E'=283\,15\,23\cdot 8-\frac{93}{50}x, \\ 0=8'\,54''2-3\cdot 19x,\quad x=3'\Sic{53}\,47''5, \end{gathered}\]
ex quo
\[\begin{aligned} E'&=283^{\circ}\,6'\,29''6+3'\,40''2=283^{\circ}\,10'\,9''8, \\ E&=221^{\circ}\,24'+5'\,35''0=221\,29\,35\cdot 0, \end{aligned}\]
qui valores a prius inventis vix notabiliter discrepant.

Investigandae nunc essent alterius quoque anomaliarum paris correctiones, cui tamen calculo, quum ejus ratio eadem sit, qualem pro primo pari exposuimus, hoc loco diutius inhaerere foret superfluum. Transeamus igitur ad inventionem temporum, quibus terra et Venus in locis modo erutis simul obveniunt.

Ex anomaliis excentricis derivantur mediae (\Go{or-4-s19}{§. 19}):
\[M'=284^{\circ}\,6'\,35'',\quad M=221^{\circ}\,45'\,11'',\]
atque ex his ope constantium
\[\begin{array}{ll} N'=0^{\circ}\,39'\,8'', & \log m'=3\cdot 5500072, \\ N=242\,7\,34, & \log m=3\cdot 7610003, \end{array}\]
invenientur:
\[\frac{M'-N'}{m'}=287\cdot 596,\quad \frac{M-N}{m}=211\cdot 985,\quad Q=-75\cdot 611.\]

Resoluta jam fractione
\[\frac{P'}{P}=\frac{365\cdot 256\,38350}{224\cdot 700\,82399}\]
in fractionem continuam, pro duobus ejus valoribus approximatis immediate sese excipientibus assumantur hi:
\[p':p=13:8,\quad p_1':p_1=382:235,\]
unde cum sit:
\[p_1'p-p_1p'=+1,\]
pro omnibus a Venere occultandis fixis habebimus:
\[\begin{gathered} x'=8q+n.235, \\ x=13q+n.382, \\ \log\left(\frac{p_1'}{P'}\text{ vel }\frac{p_1}{P}\right)=0\cdot 01946, \\ d=p'P-pP'=-0\cdot 940, \\ d_1=p_1'P-p_1P'=+0\cdot 465, \end{gathered}\] \NFolio{MB4}{375}et dehinc (\Go{or-4-s20}{§. 20}):
\[t-t'-0\cdot 940\alpha+0\cdot 465\beta=0;\]
quae generalis omnium per Venerem occultationum aequatio quo commodius pro dato quovis singulo ipsius \(t-t'\) valore in usum vocari possit, tabulam construximus sequentem, quae pro pluribus ipsorum \(\alpha\) et \(\beta\) (\(\beta\) semper positivi) valoribus in prima columna suppositis, valores quantitatis
\[T=-0\cdot 940\alpha+0\cdot 465\beta\]
dehinc oriundos in secunda columna exhibet, in tertia autem numeros revolutionum terrae:
\[R=8\alpha+235\beta\]
complectitur.
\[\begin{array}{|rr|r|r|rr|r|r|} \hline \alpha, & \beta & \multicolumn{1}{c|}{T} & \multicolumn{1}{c|}{R} & \alpha, & \beta & \multicolumn{1}{c|}{T} & \multicolumn{1}{c|}{R} \\ \hline +1 & 0 & -0\cdot 940 & 8 & +3 & +2 & -1\cdot 890 & 494 \\ +2 & 0 & -1\cdot 880 & 16 & 0 & +3 & +1\cdot 395 & 705 \\ -1 & +1 & +1\cdot 405 & 227 & +1 & +3 & +0\cdot 455 & 713 \\ 0 & +1 & +0\cdot 465 & 235 & +2 & +3 & -0\cdot 485 & 721 \\ +1 & +1 & -0\cdot 475 & 243 & +3 & +3 & -1\cdot 425 & 729 \\ +2 & +1 & -1\cdot 415 & 251 & 0 & +4 & +1\cdot 860 & 940 \\ -1 & +2 & +1\cdot 870 & 462 & +1 & +4 & +0\cdot 920 & 948 \\ 0 & +2 & +0\cdot 930 & 470 & +2 & +4 & -0\cdot 020 & 956 \\ +1 & +2 & -0\cdot 010 & 478 & +3 & +4 & -0\cdot 960 & 964 \\ +2 & +2 & -0\cdot 950 & 486 & +4 & +4 & -1\cdot 900 & 972 \\ \hline \end{array}\]

Ut jam redeamus ad Antarem nostrum, ex \(Q\) invenietur, ommissa fractione decimali \(0\cdot 075\),
\[q=-79,\]
unde, si statuitur \(n=3\), prodibunt:
\[\begin{gathered} x'=73,\quad x=119, \\ t'=287^{\text{d}}596+73\times 365^{\text{d}}256..=26951^{\text{d}}312, \\ t=211\cdot 985+119\times 224\cdot 700..=26951\cdot 383, \\ t-t'=+0^{\text{d}}071. \end{gathered}\]
Ex his igitur temporibus \(t'\), \(t\), quorum in vicinia ob parvam eorum differentiam Veneris et Antaris conjunctio locum habebit, ut ejusmodi resultent alia, addantur vel subtrahantur tempori
\[t'=73^{\text{r}}287^{\text{d}}596\]
(\(r\) denotante revolutiones terrae sidereas) revolutionum numeri ex tabulae praecedentis columna tertia, eodemque modo differentiae \(0\cdot 071\) jungantur numeri respondentes ex columna secunda: quo facto priora \NFolio{MB4}{376}aggregata exhibebunt valores ipsius \(t'\), posteriora differentias \(t-t'\), quae quo inveniuntur minores, eo magis planetam ad fixam accedere generaliter perspicuum est. Hinc obtinentur:
\[\begin{array}{r|rr||r|r} 73^{\text{r}} & \multicolumn{2}{c||}{t'} & 0\cdot 071 & t-t' \\ \hline\hline -478 & -405^{\text{r}} & +287^{\text{d}}596 & +0\cdot 010 & +0\cdot 081 \\ -243 & -170 & +287\cdot 596 & +0\cdot 475 & +0\cdot 546 \\ -235 & -162 & +287\cdot 596 & -0\cdot 465 & -0\cdot 394 \\ +235 & +308 & +287\cdot 596 & +0\cdot 465 & +0\cdot 536 \\ +243 & +316 & +287\cdot 596 & -0\cdot 475 & -0\cdot 404 \\ +478 & +551 & +287\cdot 596 & -0\cdot 010 & +0\cdot 061 \end{array}\]

Quam parvae autem hae differentiae debeant esse, ut revera accidat occultatio, et quae sint ipsa occultationum tempora, nonnisi ex earum coefficientibus (\Go{or-4-s22}{§. 22}) poterit dignosci, quorum ad computationem nunc progredimur. Quaeratur hunc in finem primo ex anomaliis excentricis planetae a terra distantia, secundum formulam paragrapho \Go{or-4-s26}{26}. exhibitam, quae constantibus pro Venere computatis ita se habet:
\[\begin{aligned} D^{2}=1\cdot 5232181&+\text{num }\log 0\cdot 1599511\cos(E-E'+209^{\circ}\,6'\,56'') \\ &+\text{num }\log 8\cdot 4066881\cos(E'+190\,52\,12) \\ &+\text{num }\log 8\cdot 2658661\cos(E+40\,4\,15) \\ &+\text{num }\log 7\cdot 1247550\cos(E+E'+254\,19\,18) \\ &+\text{num }\log 6\cdot 15233\cos 2E' \\ &+\text{num }\log 5\cdot 08941\cos 2E. \end{aligned}\]
Hinc invenitur
\[\log D=9\cdot 73338,\]
et quum sint semidiametri terrae et planetae minutis secundis expressae
\[\varrho'=8''6,\quad \varrho=8''0,\]
erit maxima ex centro terrae apparens fixae a planetae centro distantia (\Go{or-4-s21}{§. 21}):
\[\nabla=30''7.\]

Sunt jam logarithmi constantes ad coefficientium calculum necessarii:
\[\begin{array}{llll} \multicolumn{2}{c}{\text{in usum forml. (21):}} & \multicolumn{2}{c}{\text{in usum forml. (22):}} \\ \log(ka^{-\frac{3}{2}}) & =8\cdot 4465747, & \log k & =8\cdot 2355814, \\[7pt] \log(k\cos\varphi'a^{-\frac{3}{2}}) & =8\cdot 4465130, & \log(k\cos\varphi') & =8\cdot 2355197, \\[7pt] \log\sin\varphi & =7\cdot 8358807, & \log\sin\varphi' & =8\cdot 2266824. \end{array}\]

\NFolio{MB4}{377}Hinc pro Antare elicitur:
\[\begin{array}{llll} \text{(21)} & \log v=8\cdot 27400, & \text{(22)} & \log v'=8\cdot 23725, \\ & \psi=341^{\circ}\,32'\,46'', & & \psi'=13^{\circ}\,10'\,3'', \\ \text{(11)} & \chi=165\ 13\ 10, & & \chi'=134\ 8\ 26, \\ \text{(13) et (18)} & \omega=13^{\circ}\,7'\,24'', & & \\ \text{(12)} & \log c=7\cdot 68027, & & \log c'=8\cdot 09315, \end{array}\]
ex quibus tandem prodit secundum formulas \Go{or-eq-1376-15}{(15)} et\Sic{54} \Go{or-eq-1376-16}{16)}:
\[\tau=t'-(t-t')\,0\cdot 572, \quad \delta=(t\Sic{55}-t')\,10'\,58''.\]
Differentiae autem longitudinum et latitudinum ex formulis \Go{or-eq-1376-17}{(17)} sequuntur:
\[l-\lambda=-(t-t')\,41'', \quad b-\beta=-(t-t')\,10'\,57''.\]

Tempus conjunctionis obtinctur\Sic{56} ex formula \Go{or-eq-1378-19}{(19)}:
\[\tau=t'-(t-t')\,0\cdot 586,\]
et differentia tunc latitudinum ex \Go{or-eq-1378-20}{(20)}:
\[b-\beta=-(t-t')\,10'\,59''.\]

Multiplicatis igitur differentiis ante repertis per \(10'\,58''\) et \(0\cdot 572\), minimae distantiae eorumque tempora prodibunt haecce:
\[\begin{array}{rcrr} & & \overbrace{\hphantom{-405^{\mathrm{r}}+287^{\mathrm{d}}550}}^{\tau} & \overbrace{\hphantom{-0'\,53''}}^{\delta} \\ -405^{\mathrm{r}}+287^{\mathrm{d}}596-0\cdot 046 & = & -405^{\mathrm{r}}+287^{\mathrm{d}}550 & -0'\,53'' \\ -170+287\cdot 596-0\cdot 313 & = & -170+287\cdot 283 & -5'\,59 \\ -162+287\cdot 596+0\cdot 226 & = & -162+287\cdot 822 & +4\ 19 \\ +73+287\cdot 596-0\cdot 041 & = & +73+287\cdot 555 & -0\ 47 \\ +308+287\cdot 596-0\cdot 307 & = & +308+287\cdot 289 & -5\ 53 \\ +316+287\cdot 596+0\cdot 231 & = & +316+287\cdot 827 & +4\ 26 \\ +551+287\cdot 596-0\cdot 035 & = & +551+287\cdot 561 & -0\ 40 \end{array}\]
Ex quibus perspicitur, quum hi omnes ipsius \(\delta\) valores maximo ante invento adhuc majores emerserint, intra hoc mille fere annorum spatium, si elementa Veneris invariata retinentur, nullam Antaris per Venerem occultationem locum habere. Pro periodo autem harum occultationum secundum \Go{or-4-s28}{§. 28} inveniuntur circiter 2400 anni.

Jam quum et hujus fixae occultationum, quae elicuimus elementa, et quae ex altero anomaliarum pari evolvenda adhuc restant, tum et reliquarum, quas supra indicavimus, occultandarum elementa una in tabula placuit comprehendere hunc in modum composita. \NFolio{MB4}{378}Fixas in prima serie collocatas sequuntur primum longitudines mediae terrae et Veneris \(L'\), \(L\) ad fixarum occultationes necessariae, logarithmi deinde distantiae Veneris a terra, posthinc tempora, quibus terra locos assignatos occupat, quibus si adduntur differentiae \(t-t'\), tempora Veneris prodeunt. Cuivis autem terrae et Veneris positioni ea tantummodo adjunximus tempora \(t'\), \(t\), quae ab epocha quam minime distant et parvam simul inter se tenent differentiam, quippe quum ex his alia tot, quot quisque voluerit, modo in praecedenti exemplo declarato facile derivari possint. Sequuntur jam columnis per \(\mathrm{C}\delta\) et \(\mathrm{C}\tau\) designatis coefficientes ipsius \(t-t'\), ut quibus differentiae latitudinum \(b-\beta\) in conjunctione et differentiae temporum \(\tau-t'\), \(\tau\) exhibente tempus conjunctionis, inveniantur. Computati sunt hi coefficientes ope formularum \Go{or-4-s24}{§. 24}, \Go{or-eq-1378-19}{(19)}, \Go{or-eq-1378-20}{(20)}, in quibus quum altiores ipsorum \(t-t'\) et \(b-\beta\) potestates neglectae fuerint, coefficientes isti, quo sunt majores, eo minus pro exactis haberi possunt. Arcus denique et tempora, quae reperiuntur in columnis \(M\delta\) et \(M(t-t')\), maximos ipsorum \(\delta\) et \(t-t'\) valores (\Go{or-4-s27}{§. 27}) produnt, quorum igitur ope ex inventis differentiis \(t-t'\), utrum occultatio revera locum habeat, an sola conjunctio, satis certo discernere licebit.
\NFolio{MB4}{379}\Wide{\fontsize{8}{10}\selectfont}{1.7pt}{\[\begin{array}{|c|r|r|r|c|r|r|r|r|r|r|} \hline & \text{long. et lat. fix.} & L' & L & \log D & t' & t-t' & C\delta & C\tau & M\delta & M(t-t') \\ \hline \eta\,\Taurus & 57^{\circ}\,12'\,48'' & 190^{\circ}\,7'\,44'' & 155^{\circ}\,37'\,5'' & 9\cdot 77659 & -8^{\mathrm{r}}+91^{\mathrm{d}}289 & +0^{\mathrm{d}}077 & +0^{\circ}\,10'\,40'' & -0\cdot 343 & 27''8 & 0^{\mathrm{d}}043 \\ & +4\ 1\ 53 & 227\ 57\ 53 & 225\ 31\ 43 & & & & & & & \\ \hline \alpha\,\Leo & 147\ 4\ 1 & 7\ 22\ 18 & 87\ 52\ 45 & 0\cdot 05973 & +16+271\cdot 120 & -0\cdot 154 & +0\ 1\ 38 & +0\cdot 437 & 14\cdot 5 & 0\cdot 148 \\ & +0\ 27\ 35 & 282\ 48\ 44 & 247\ 57\ 49 & 9\cdot 76429 & -77+185\cdot 326 & -0\cdot 121 & -0\ 9\ 15 & -0\cdot 478 & 28\cdot 6 & 0\cdot 051 \\ \hline \alpha\,\Virgo & 201\ 3\ 57 & 49\ 34\ 15 & 60\ 17\ 12 & 9\cdot 50127 & -18+313\cdot 935 & -0\cdot 019 & -9\ 34\ 32 & +41\cdot 131 & 52\cdot 3 & 0\cdot 002 \\ & -2\ 2\ 20 & 336\ 32\ 42 & 290\ 20\ 28 & 9\cdot 84927 & +161+239\cdot 843 & +0\cdot 011 & -0\ 8\ 5 & +0\cdot 016 & 23\cdot 5 & 0\cdot 048 \\ \hline \alpha\,\Libra & 222\ 18\ 25 & 30\ 39\ 55 & 240\ 9\ 43 & 0\cdot 21856 & -67+294\cdot 753 & +0\cdot 283 & -0\ 1\ 4 & +0\cdot 531 & 10\cdot 0 & 0\cdot 157 \\ & +0\ 21\ 34 & 68\ 11\ 55 & 78\ 3\ 44 & 9\cdot 48480 & +153+332\cdot 835 & +0\cdot 163 & -4\ 37\ 56 & +21\cdot 962 & 54\cdot 4 & 0\cdot 003 \\ \hline \beta\,\Scorpio & 240\ 24\ 39 & 80\ 33\ 12 & 212\ 31\ 23 & 0\cdot 19621 & +283+345\cdot 370 & +0\cdot 099 & -0\ 1\ 14 & +0\cdot 522 & 10\cdot 6 & 0\cdot 143 \\ & +1\ 2\ 7 & 76\ 32\ 13 & 82\ 13\ 44 & 9\cdot 44165 & +105+341\cdot 295 & -0\cdot 054 & -1\ 56\ 47 & +9\cdot 187 & 59\cdot 6 & 0\cdot 009 \\ \hline \alpha\,\Scorpio & 246\ 59\ 6 & 51\ 13\ 57 & 43\ 49\ 45 & 9\cdot 45470 & +121+315\cdot 621 & -0\cdot 229 & -1\ 28\ 37 & +10\cdot 044 & 58\cdot 3 & 0\cdot 011 \\ & -4\ 32\ 32 & 23\ 56\ 40 & 350\ 22\ 12 & 9\cdot 73338 & +73+287\cdot 596 & +0\cdot 071 & -0\ 10\ 59 & -0\cdot 586 & 30\cdot 7 & 0\cdot 047 \\ \hline \end{array}\]}

Altero longitudinum pari terrae et Veneris pro \(\eta\) tauri nonnisi \(2^{\circ}\,26'\) inter se differente, Veneris a sole distantia apparens minor est, quam ut fixae ab ea occultandae observari possint. Quamobrem reliqua harum occultationum elementa ommisimus.

Quum \(\eta\,\Taurus\) magna stellarum minorum ordinum copia circumdata sit, planeta in ejus vicinia versante fere semper plures accident occultationes observatu dignissimae. Licet igitur maximam h. l. distantiam apparentem multo majorem assumere, puta \(\pm 30'\), quo facto maximum \(t-t'\) pro priori longitudinum pari ad tres circiter dies assurget.

Quum pro Regulo tempore apposito \(+16^{\mathrm{r}}\,271^{\mathrm{d}}120\) differentia \(t-t'=-0^{\mathrm{d}}154\) paullulum tantum maximum istius differentiae \(0^{\mathrm{d}}148\) excedat, hanc Reguli et Veneris conjunctionem diligentius computavi ratione habita perturbationum et aberrationis lucis ex tabb. sol. recentissimis Clr. \Name{de Zach} et tabb. Veneris Clr. \Name{de Lindenau}, atque inveni minimam distantiam \(18''8\), ejusque tempus pro meridiano Seebergensi: 1817 Sept. 29, \(4^{\mathrm{h}}\,4'\,6''\) ante meridiem. Ex ipsa autem hac tabula inveniuntur numeri: \(15''1\); 1817 Sept. 29, \(4^{\mathrm{h}}\,17\).

\selectlanguage{german}\frenchspacing
\UnitStart{5}{No. 5}{5. Beitrag zu der Lehre von der Auflösung numerischer Gleichungen (1852)}
\Source{\emph{Leipziger Sitzungsberichte, math.-phys. Classe}~4 (1852). \emph{Gesammelte Werke}~IV (1887), pp.~381--386}
\PaperTitle{\NFolio{MB4}{381}Beitrag zu der Lehre von der Auflösung numerischer Gleichungen.}
\Center{[Berichte über die Verhandlungen der K. S. Gesellschaft der Wissenschaften zu Leipzig, Mathem.-physische Classe, Bd. 4; S. 1--4. Sitzung am 21. Februar 1852.]}
\NFolio{MB4}{383}Bezeichnet \(X\) eine gegebene reelle Function von \(x\), und soll für \(x\) ein reeller Werth gefunden werden, welcher der Gleichung
\[X=0\]
Genüge thut, so weiss man, dass, wenn für \(x\) bereits zwei nur wenig von einander verschiedene Werthe \(a\) und \(b\) bekannt sind, für welche \(X\) zwei wenig von Null abweichende Werthe \(A\) und \(B\) erhält, die Differenzen zwischen \(a\), \(b\) und dem gesuchten Werthe von \(x\), welcher \(c\) heisse, den entsprechenden Differenzen zwischen \(A\), \(B\) und \(0\) sehr nahe proportional sind, dass also sehr nahe
\[a-c:b-c:a-b=A:B:A-B,\]
und damit
\[\EqKey{or-eq-1416-1}c=b+(b-a)\frac{B}{A-B}\tag{1}\]
sein wird.

Findet sich für den solchergestalt berechneten Werth \(c\) von \(x\), \(X\) nicht gleich Null, sondern gleich \(C\), so ist auf dieselbe Weise ein dem gesuchten bedeutend näher liegender Werth von \(x\),
\[\EqKey{or-eq-1417-2}d=c+(c-b)\frac{C}{B-C};\tag{2}\]
und auf gleiche Art, wenn für \(x=d\), \(X=D\) wird, ein abermals um einen Grad genauerer Werth von \(x\),
\[\EqKey{or-eq-1417-3}e=d+(d-c)\frac{D}{C-D};\tag{3}\]
u. s. w. Es lassen sich aber der vierte Näherungswerth \(d\) und die folgenden \(e\), u. s. w. noch um ein Beträchtliches genauer, als durch die Formeln \Go{or-eq-1417-2}{(2)}, \Go{or-eq-1417-3}{(3)} u. s. w., ermitteln. Denn da man, wenn \(d\) berechnet werden soll, bereits drei Paare zusammengehöriger Werthe von \(x\) und \(X\), nämlich \(a\) und \(A\), \(b\) und \(B\), \(c\) und \(C\), kennt, so wird man \(d\) noch um einen guten Theil schärfer finden, wenn man bei seiner Berechnung nicht bloss das zweite und das dritte Paar, wie vorhin, sondern auch noch das erste mit berücksichtigt. Eben so \NFolio{MB4}{384}wird man den fünften Näherungswerth \(e\) ungleich genauer, als durch \Go{or-eq-1417-3}{(3)} erhalten, wenn man, ausser \(d\) und \(D\), \(c\) und \(C\), auch noch das Paar \(b\) und \(B\), oder selbst noch das Paar \(a\) und \(A\), mit in Rechnung zieht, u. s. w.

Bemerkenswerth ist hierbei die sehr einfache Gestalt, auf welche sich die zu dieser schärferen Rechnung nöthigen Formeln bringen lassen. Bereits in der von mir im Jahre 1815 herausgegebenen Gelegenheitsschrift: \emph{De computandis occultationibus fixarum per planetas}, \Go{or-4-s15}{§. 15},\Fn{[Seite 355 dieses Bandes.]} habe ich diese einfachen Formeln zusammengestellt, und wenn ich mir jetzt erlaube auf dieselben zurückzukommen, so geschieht dieses besonders deshalb, weil sie an jenem Orte, wenigstens auf den ersten Blick, nicht die allgemeine Anwendbarkeit zu haben scheinen, deren sie doch fähig sind, und weil sie dort ohne ihre Entwickelung mitgetheilt sind, die ich aber jetzt beifügen werde.

Man betrachte, um zunächst den schärferen Werth von \(d\) zu ermitteln, umgekehrt \(x\) als eine Function von \(X\), welche für \(X=A\), \(B\), \(C\) resp. die Werthe \(a\), \(b\), \(c\) annimmt. Der irgend einem anderen Werthe von \(X\) zukommende Werth von \(x\) ist alsdann nach der bekannten von \Sp{Lagrange} gegebenen Interpolationsformel:
\[x=a\frac{(X-B)(X-C)}{(A-B)(A-C)}+b\frac{(X-A)(X-C)}{(B-A)(B-C)}+c\frac{(X-A)(X-B)}{(C-A)(C-B)};\]
und daher, wenn man \(X=0\) setzt, als wofür \(x=d\) werden soll:
\[\EqKey{or-eq-1419-4}d=a\frac{BC}{(A-B)(A-C)}+b\frac{AC}{(B-A)(B-C)}+c\frac{AB}{(C-A)(C-B)}.\tag{4}\]
Es hat aber zwischen \(A\), \(B\), \(C\) die identische Gleichung statt:
\[\EqKey{or-eq-1419-5}1=\frac{BC}{(A-B)(A-C)}+\frac{AC}{(B-A)(B-C)}+\frac{AB}{(C-A)(C-B)}.\tag{5}\]

Diese Gleichung, mit \(c\) multiplicirt und von \Go{or-eq-1419-4}{(4)} abgezogen, giebt die für die Berechnung von \(d\) etwas einfachere Formel:
\[\EqKey{or-eq-1420-6}d=c+(a-c)\frac{BC}{(A-B)(A-C)}+(b-c)\frac{AC}{(B-A)(B-C)},\tag{6}\]
die sich aber noch mehr vereinfachen lässt, wenn man die zwischen \(a\), \(b\), \(c\) und \(A\), \(B\) bereits obwaltende Relation \Go{or-eq-1416-1}{(1)} berücksichtigt. In der That reducirt sich mit dieser Gleichung, die sich auch also schreiben lässt:
\NFolio{MB4}{385}\[a-c=(b-c)\frac{A}{B},\tag{7}\]
die Gleichung \Go{or-eq-1420-6}{(6)} auf
\[d=c+(b-c)AC\left[\frac{1}{(A-B)(A-C)}+\frac{1}{(B-A)(B-C)}\right],\]
d. i.
\[\EqKey{or-eq-1420-2S}d=c+(c-b)\frac{C}{B-C}\cdot\frac{A}{A-C},\tag{2*}\]
wegen der identischen Gleichung
\[\frac{1}{(A-B)(A-C)}+\frac{1}{(B-A)(B-C)}+\frac{1}{(C-A)(C-B)}=0.\]

Wie man sieht, entsteht dieser genauere Werth von \(d\) aus dem früheren \Go{or-eq-1417-2}{(2)}, wenn man das dortige zweite Glied von \(d\) noch mit dem Bruche \(\frac{A}{A-C}\) multiplicirt, --- einem Bruche, der, wegen der Kleinheit von \(C\) gegen \(A\), von der Einheit nur wenig verschieden sein wird.

Aehnlicherweise erhält man als fünften Näherungswerth, wenn man dabei nächst den Paaren \(d\) und \(D\), \(c\) und \(C\) noch das Paar \(b\) und \(B\) in Rechnung zieht:
\[e=d+(d-c)\frac{D}{C-D}\cdot\frac{B}{B-D}.\tag{3*}\]

Indessen wird dieser sich noch verschärfen lassen, wenn man auch noch das erste Paar \(a\) und \(A\) mit berücksichtigt, und es dürfte, wenn auch nicht um der Praxis willen, doch in theoretischer Hinsicht der Mühe nicht unwerth sein, die deshalb erforderliche Rechnung noch anzustellen.

Zuerst folgt nach \Sp{Lagrange} aus den vier Paaren zusammengehöriger Werthe \(a\) und \(A\), \(\ldots\), \(d\) und \(D\), für irgend ein fünftes Paar \(x\) und \(X\):
\[x=a\frac{(X-B)(X-C)(X-D)}{(A-B)(A-C)(A-D)}+\ldots+d\frac{(X-A)(X-B)(X-C)}{(D-A)(D-B)(D-C)};\]
mithin für \(X=0\):
\[\EqKey{or-eq-1424-8}e=-a\frac{BCD}{(A-B)(A-C)(A-D)}-\ldots-d\frac{ABC}{(D-A)(D-B)(D-C)}.\tag{8}\]

Setzt man hierin \(a=b=c=d=e=1\), so erhält man eine identische Gleichung zwischen \(A\), \(B\), \(C\), \(D\), und es kommt, wenn man dieselbe mit \(d\) multiplicirt und von \Go{or-eq-1424-8}{(8)} abzieht:
\NFolio{MB4}{386}\[\EqKey{or-eq-1425-9}\begin{aligned} e=d&-(a-d)\frac{BCD}{(A-B)(A-C)(A-D)} \\ &-(b-d)\frac{ACD}{(B-A)(B-C)(B-D)}-(c-d)\frac{ABD}{(C-A)(C-B)(C-D)}. \end{aligned}\tag{9}\]

Auf ähnliche Art, wie vorhin, wollen wir nun hieraus mittelst der zwischen \(a\), \(b\), \(c\), \(d\) bereits stattfindenden Relationen \Go{or-eq-1419-4}{(4)} und \Go{or-eq-1420-2S}{(2*)} die Differenzen \(a-d\) und \(b-d\) eliminiren.

Von der Gleichung \Go{or-eq-1419-4}{(4)} die mit \(d\) multiplicirte Gleichung \Go{or-eq-1419-5}{(5)} abgezogen bleibt:
\[\begin{aligned} 0=(a-d)\frac{BC}{(A-B)(A-C)}&+(b-d)\frac{AC}{(B-A)(B-C)} \\ &+(c-d)\frac{AB}{(C-A)(C-B)}, \end{aligned}\]
und hiermit reducirt sich \Go{or-eq-1425-9}{(9)} auf
\[\EqKey{or-eq-1427-10}\begin{aligned} e=d&+(b-d)\frac{ACD}{(B-C)(A-D)(B-D)} \\ &-(c-d)\frac{ABD}{(B-C)(A-D)(C-D)}. \end{aligned}\tag{10}\]
Ferner ist nach \Go{or-eq-1420-2S}{(2*)}
\[\begin{aligned} b-d=b-c+c-d&=(c-d)\frac{(B-C)(A-C)}{CA}+c-d \\ &=(c-d)\left[\frac{B}{C}-\frac{B-C}{A}\right], \end{aligned}\]
und mit diesem Werthe von \(b-d\) verwandelt sich \Go{or-eq-1427-10}{(10)} nach leichter Reduction in
\[e=d+(d-c)\left[\frac{D}{C-D}\cdot\frac{B}{B-D}\cdot\frac{A}{A-D}+\frac{DC}{(B-D)(A-D)}\right],\tag{3**}\]
welches die gesuchte Formel ist.

\selectlanguage{latin}\frenchspacing
\UnitStart{6}{No. 6}{6. De peculiaribus quibusdam aequationum trigonometricarum affectionibus disquisitio analytica (1815)}
\Source{Leipzig, 1815. \emph{Gesammelte Werke}~IV (1887), pp.~387--415}
\PaperTitle{\NFolio{MB4}{387}De peculiaribus quibusdam aequationum trigonometricarum affectionibus disquisitio analytica.}
\Center{Lipsiae, 1815.}
\Center{\emph{Mit handschriftlichem Zusatz aus dem Nachlasse des Verfassers.}}
\NFolio{MB4}{388}Dissertatio quam auctoritate amplissimi Philosophorum Lipsiensium ordinis die XIX. m. aprilis a. MDCCCXV publice defendet \Sp{Augustus Ferdinandus Moebius}, Philos. Dr. Aa. ll. Mag. Socio \Sp{Augusto Langio}, Collmena Fribergae propinqua oriundo jur. stud.

\ShortRule
\Head{\HeadMark{6-h1432}{Theses}Theses.}
I. Nulla datur alia generalis et absoluta potentiarum definitio, nisi quae innititur evolutioni analyticae quantitatis \(e^{x}\) in seriem, \(e\) designante basin logarithmorum naturalium.

II. Errant, qui contendunt, logarithmos quantitatum formae \(a^{m}\) aequales esse \(m\)-tuplis logarithmis ipsius \(a\).

III. Anguli contactus licet cum angulis rectilineis comparari nequeant, eorumque respectu omnino evanescant, inter se tamen rationes quascunque assignabiles habere possunt.

IV. Doctrina de motu corporum mathesi purae jure annumeratur.

V. False definitur axioma, quod sit enunciatio, quam, simulac perceperis, etiam pro vera agnoscere debeas.

VI. Definitionum divisio in verbales et reales omni caret sensu.

VII. Jurisprudentiae hodie magis prodest solida matheseos quam profunda antiquitatum Romanarum cognitio.

VIII. Haud destituitur argumentis sententia celeber. \Sp{Jacobi Bernoullii}, omnes disciplinas Mathesi indigere, Mathesin nulla, sed per se solam sibi sufficere.

\NFolio{MB4}{389}\Head{\HeadMark{6-h1441}{De aequationibus trigonometricis in genere}De aequationibus trigonometricis in genere.}
\SecKey{6-s1}§. 1. Mirari aliquis possit, qui acciderit, ut, quum Algebram definierint scientiam, quae valores quantitatum incognitarum ex relationibus inter has aliasque cognitas quantitates intercedentibus generaliter invenire doceat, functionem contra algebraicam quantitatis variabilis vocaverint eam, quae si nihilo aequalis posita fuerit, nonnisi limitatum numerum valorum illius quantitatis admittat. Orta autem est haecce in definitionibus repugnantia ex imbecillitate Algebrae ipsius, quae, dum omnium aequationum solutionem ab initio gloriose promittit, tantummodo ad proprietates sese extendit inquirendas earum, quae finitum radicum habent numerum, atque ne harum quidem generalem solutionis methodum nobis suppeditare valet. Nam etiamsi aequationes, quae ex infinita radicum multitudine sunt constructae, iisdem gaudeant necesse est proprietatibus, quibus illae, quas Algebra tractare solet: verum tamen si leges certae assumuntur locum habere inter radices numero infinitas, --- alias enim aequatio ex infinita terminorum multitudine conflata neque concipi neque solvi ullo modo posset, --- quantitas incognita necessario involuta obtinebitur transcendentibus functionibus, quae, etiamsi plures earum sublimioris Analyseos ope accuratius sint investigatae, tanta tamen varietate inter se connexae atque complicatae esse possunt, ut de ejusmodi aequationum natura generalius quiddam proponere, Algebrae vires eo, quo nunc versatur, statu longe superare videatur.

Si tamen nihilominus visum fuerit facere periculum, transcendentes simul functiones Algebrae imperio subjiciendi, initium capiendum esse ducimus ab aequationibus trigonometricis, quippe quae tum, quum radices numero quidem infinitae certis tamen legibus obstrictae assumuntur, sponte se nobis offerunt.

Ponendo enim generalem seriei cujusdam terminum \(=y=f(x)\), ex quo deducantur singulae aequationis radices, si loco ipsius \(x\) \NFolio{MB4}{390}numeri integri successive substituuntur, aequatio inde proditura erit:
\[\EqKey{or-eq-1444-1}\ldots[y-f(-2)][y-f(-1)][y-f(0)][y-f(1)][y-f(2)]\ldots=0.\tag{1}\]

Introducendo jam loco functionis \(f\) ejus inversam, quam littera \(\mathrm{F}\) designabimus, ita ut aequationes
\[y=f(x), \quad \mathrm{F}(y)=x\]
pro identicis haberi queant, aequationem \Go{or-eq-1444-1}{(1)} sic exhibere licebit:
\[\ldots[\mathrm{F}(y)+2][\mathrm{F}(y)+1]\mathrm{F}(y)[\mathrm{F}(y)-1][\mathrm{F}(y)-2]\ldots=0,\tag{2}\]
vel etiam sub hac forma:
\[\pi\mathrm{F}(y)\left(1-\frac{\pi\mathrm{F}(y)}{\pi}\right)\left(1+\frac{\pi\mathrm{F}(y)}{\pi}\right)\left(1-\frac{\pi\mathrm{F}(y)}{2\pi}\right)\left(1+\frac{\pi\mathrm{F}(y)}{2\pi}\right)\ldots=0,\]
\(\pi\) denotante semiperipheriam circuli, cujus radius unitati aequalis est. Hoc vero productum quum exprimat sinum arcus \(\pi\mathrm{F}(y)\), aequatio in hanc formam brevissimam redigi poterit:
\[\sin[\pi\mathrm{F}(y)]=0.\]

Jam si aequationis radices sunt termini plurium serierum, quarum termini generales vocentur \(f(x)\), \(f'(x)\), \(f''(x)\), \(\ldots\); fingantur eodem modo, ut antea, singulae aequationes:
\[\sin[\pi\mathrm{F}(y)]=0, \quad \sin[\pi\mathrm{F}'(y)]=0, \quad \sin[\pi\mathrm{F}''(y)]=0, \quad \text{etc.}\]
Datas igitur radices omnes singularum aequationum complectitur productum:
\[\sin[\pi\mathrm{F}(y)]\sin[\pi\mathrm{F}'(y)]\sin[\pi\mathrm{F}''(y)]\ldots=0,\]
quod secundum notissima trigonometriae praecepta in hanc tandem formam redigi poterit:
\[\EqKey{or-eq-1446-3}a\sin Y+b\sin Y'+c\sin Y''+\ldots=0,\tag{3}\]
\(Y\), \(Y'\), \(Y''\), \(\ldots\) designantibus functiones quantitatis incognitae \(y\), ex prioribus \(\mathrm{F}(y)\), \(\mathrm{F}'(y)\), \(\mathrm{F}''(y)\), \(\ldots\) facile derivandas.

\SecKey{6-s2}§. 2. Haud abs re erit ad praecedentium illustrationem exempla nonnulla adjecisse.

\SecKey{6-i1448}1) Sit invenienda aequatio, cujus radices constituant seriem arithmeticam hanc:
\[\ldots, a-2b, \quad a-b, \quad a, \quad a+b, \quad a+2b, \ldots\]

Cujus quum sit terminus generalis
\[y=a+bx, \quad \text{habetur illico} \quad x=\frac{y-a}{b},\] \NFolio{MB4}{391}ideoque
\[\sin\left(\pi\frac{y-a}{b}\right)=0\]
quaesita erit aequatio.

2) Sit \(y=x^{2}\); aequationis
\[\sin(\pi\sqrt{y})=0\]
radices erunt omnes numeri quadrati: \(0\), \(1\), \(4\), \(9\), \(16\), \(\ldots\)

3) Si aequatio esset construenda, cujus radices essent numeri trigonales omnes, haberetur:
\[y=\frac{x.x-1}{2}, \quad \text{et consequenter} \quad x=\frac{1\pm\sqrt{1+8y}}{2}.\]
Hinc aequatio ipsa:
\[\sin\frac{\pi}{2}\left(1\pm\sqrt{1+8y}\right)=\cos\left(\frac{\pi}{2}\sqrt{1+8y}\right)=0.\]

4) Aequatio, cujus radices sunt termini progressionis geometricae, cujus terminus generalis \(y=a^{x}\), erit haec:
\[\sin\left(\pi\frac{ly}{la}\right)=0.\]

5) Si propositi sunt radicum termini generales:
\[\frac{x+2}{x}, \quad \frac{x+3}{x}, \quad \frac{x+5}{x},\]
singulae ex iis formabuntur aequationes hae:
\[\sin\frac{2\pi}{1-y}=0, \quad \sin\frac{3\pi}{1-y}=0, \quad \sin\frac{5\pi}{1-y}=0,\]
quarum productum:
\[\sin\frac{10\pi}{1-y}+\sin\frac{6\pi}{1-y}+\sin\frac{4\pi}{1-y}=0,\]
vel
\[\sin\frac{10\pi y}{1-y}+\sin\frac{6\pi y}{1-y}+\sin\frac{4\pi y}{1-y}=0,\]
quaesitam nobis exhibebit aequationem.

\SecKey{6-s3}§. 3. Omnium, quae in forma \Go{or-eq-1446-3}{(3)} \Go{or-6-s1}{art. 1} comprehendi possunt, aequationum simplicissimae sane sunt, quarum radices series constituunt arithmeticas. Quum enim ejusmodi aequationes oriantur multiplicatione factorum:
\[\sin\frac{\pi(y-a)}{b}, \quad \sin\frac{\pi(y-a')}{b'}, \quad \sin\frac{\pi(y-a'')}{b''}, \quad \text{etc.}\] \NFolio{MB4}{392}functiones, quas supra litteris \(Y\), \(Y'\), \(Y''\), \(\ldots\) designavimus, omnes formam habebunt: \(my+\mathrm{A}\), ubi \(m\) erit quantitas numerica ex combinatione fractionum \(\frac{\pi}{b}\), \(\frac{\pi}{b'}\), \(\frac{\pi}{b''}\), \(\ldots\) per additionem et subtractionem orta, et similiter \(\mathrm{A}\) ex fractionum \(\frac{a\pi}{b}\), \(\frac{a'\pi}{b'}\), \(\frac{a''\pi}{b''}\), \(\ldots\) combinatione. Ponendo igitur, ut summam adipiscatur aequatio simplicitatem, quantitatum \(b\), \(b'\), \(b''\), \(\ldots\) sive exponentium serierum arithmeticarum esse singulum quemvis toti circuli peripheriae aequalem, numerus \(m\) vel integer evadet, vel integer unitatis dimidio auctus, prout factorum multitudo est vel par vel impar. Factores autem singuli nanciscentur formas:
\[\sin\frac{1}{2}(\varphi-\alpha), \quad \sin\frac{1}{2}(\varphi-\beta), \ldots\]
si loco ipsius \(y\) litteram \(\varphi\) ad arcus circulares designandos magis usitatam introducimus. Generales tandem serierum termini exhiberi poterunt expressionibus:
\[\alpha+2\varkappa\pi, \quad \beta+2\varkappa\pi, \quad \ldots\]
in quibus si pro littera \(\varkappa\) numeri omnes integri substituuntur, omnes, quae insunt aequationi radices, successive prodibunt.

Atque hae sunt aequationes, quarum proprietates sequentibus hujus libelli paginis accuratius investigare nobis proposuimus. Ut a reliquis distinguantur aequationibus trigonometricis, tribuimus iis nomen \Sp{periodicarum} petitum ex natura radicum, quas intra quosvis numeros aequalibus intervallis \(=2\pi\) a se dissitos eodem semper ordine reverti, ex prioribus facile intelligitur.

\ShortRule
\Head{\HeadMark{6-h1457}{De relationibus inter coefficientes atque radices aequationum periodicarum locum tenentibus}De relationibus inter coefficientes atque radices aequationum periodicarum locum tenentibus.}
\SecKey{6-s4}§. 4. \Sp{Problema}. \emph{Evolutionem instituere aequationis periodicae, cujus radices sint: \(\alpha+2\varkappa\pi\), \(\beta+2\varkappa\pi\), \(\gamma+2\varkappa\pi\), \(\ldots\) \(\mu+2\varkappa\pi\).}

Ex antea dictis patet, fore eam productum ex singulis aequationibus
\[\sin\frac{1}{2}(\varphi-\alpha)=0, \quad \sin\frac{1}{2}(\varphi-\beta)=0, \quad \ldots \quad \sin\frac{1}{2}(\varphi-\mu)=0.\]
Restabit igitur, ut evolvatur productum:
\NFolio{MB4}{393}\[\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi-\beta)\ldots\sin\frac{1}{2}(\varphi-\mu)\]
in seriem secundum sinus vel cosinus multiplorum ipsius \(\frac{1}{2}\varphi\) progredientem. Fieri quidem hoc posset successiva applicatione regularum notissimarum de multiplicatione sinuum et cosinuum. Multo tamen commodius et generalius rem ad finem perducendam censuimus in subsidium vocatis quantitatibus imaginariis. Est nimirum, si brevitatis gratia \(\sqrt{-1}\) designatur littera \(i\):
\[\begin{aligned} 2i\sin\frac{1}{2}(\varphi-\alpha)&=\cos\frac{1}{2}(\varphi-\alpha)+i\sin\frac{1}{2}(\varphi-\alpha)-\cos\frac{1}{2}(\alpha-\varphi)-i\sin\frac{1}{2}(\alpha-\varphi) \\ &=\frac{\cos\frac{1}{2}\varphi+i\sin\frac{1}{2}\varphi}{\cos\frac{1}{2}\alpha+i\sin\frac{1}{2}\alpha}-\frac{\cos\frac{1}{2}\alpha+i\sin\frac{1}{2}\alpha}{\cos\frac{1}{2}\varphi+i\sin\frac{1}{2}\varphi}. \end{aligned}\]
Ponendo igitur:
\[\cos\frac{1}{2}\varphi+i\sin\frac{1}{2}\varphi=x, \quad \cos\frac{1}{2}\alpha+i\sin\frac{1}{2}\alpha=\mathfrak{a},\]
eodemque modo
\[\cos\frac{1}{2}\beta+i\sin\frac{1}{2}\beta=\mathfrak{b}, \quad \cos\frac{1}{2}\gamma+i\sin\frac{1}{2}\gamma=\mathfrak{c}, \ldots \quad \cos\frac{1}{2}\mu+i\sin\frac{1}{2}\mu=\mathfrak{m},\]
et numerum quantitatum \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\mu\) aequalem \(m\), erit
\Wide{\footnotesize}{2.6pt}{\[\begin{aligned} &2^{m}i^{m}\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi-\beta)\ldots\sin\frac{1}{2}(\varphi-\mu)=\left(\frac{x}{\mathfrak{a}}-\frac{\mathfrak{a}}{x}\right)\left(\frac{x}{\mathfrak{b}}-\frac{\mathfrak{b}}{x}\right)\cdots\left(\frac{x}{\mathfrak{m}}-\frac{\mathfrak{m}}{x}\right) \\ &=\frac{x^{2m}-(\mathfrak{a}^{2}+\mathfrak{b}^{2}+\mathfrak{c}^{2}+\ldots)x^{2m-2}+(\mathfrak{a}^{2}\mathfrak{b}^{2}+\mathfrak{a}^{2}\mathfrak{c}^{2}+\mathfrak{b}^{2}\mathfrak{c}^{2}+\ldots)x^{2m-4}-(\mathfrak{a}^{2}\mathfrak{b}^{2}\mathfrak{c}^{2}+\ldots)x^{2m-6}+\ldots\pm\mathfrak{a}^{2}\mathfrak{b}^{2}\mathfrak{c}^{2}..\mathfrak{m}^{2}}{\mathfrak{a}\mathfrak{b}\mathfrak{c}..\mathfrak{m}\,x^{m}} \\ &=\frac{x^{m}}{\mathfrak{a}\mathfrak{b}\mathfrak{c}..\mathfrak{m}} \\ &-x^{m-2}\left[\frac{1}{\mathfrak{a}^{-1}\mathfrak{b}\mathfrak{c}..\mathfrak{m}}+\frac{1}{\mathfrak{a}\mathfrak{b}^{-1}\mathfrak{c}..\mathfrak{m}}+\frac{1}{\mathfrak{a}\mathfrak{b}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}}+\ldots\right] \\ &+x^{m-4}\left[\frac{1}{\mathfrak{a}^{-1}\mathfrak{b}^{-1}\mathfrak{c}..\mathfrak{m}}+\frac{1}{\mathfrak{a}^{-1}\mathfrak{b}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}}+\frac{1}{\mathfrak{a}\mathfrak{b}^{-1}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}}+\ldots\right] \\ &-x^{m-6}\left[\frac{1}{\mathfrak{a}^{-1}\mathfrak{b}^{-1}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}}+\ldots\right] \\ &\text{etc.} \quad \text{etc.} \\ &\mp\frac{1}{x^{m-6}}\left[\mathfrak{a}^{-1}\mathfrak{b}^{-1}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}+\ldots\right] \\ &\pm\frac{1}{x^{m-4}}\left[\mathfrak{a}^{-1}\mathfrak{b}^{-1}\mathfrak{c}..\mathfrak{m}+\mathfrak{a}^{-1}\mathfrak{b}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}+\mathfrak{a}\mathfrak{b}^{-1}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}+\ldots\right] \\ &\mp\frac{1}{x^{m-2}}\left[\mathfrak{a}^{-1}\mathfrak{b}\mathfrak{c}..\mathfrak{m}+\mathfrak{a}\mathfrak{b}^{-1}\mathfrak{c}..\mathfrak{m}+\mathfrak{a}\mathfrak{b}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}+\ldots\right] \\ &\pm\frac{1}{x^{m}}\mathfrak{a}\mathfrak{b}\mathfrak{c}..\mathfrak{m} \end{aligned}\]}
\NFolio{MB4}{394}\[\begin{aligned} &=\frac{x^{m}}{\mathfrak{a}\mathfrak{b}\mathfrak{c}..\mathfrak{m}}\pm\frac{\mathfrak{a}\mathfrak{b}\mathfrak{c}..\mathfrak{m}}{x^{m}} \\ &-\left[\frac{x^{m-2}}{\mathfrak{a}^{-1}\mathfrak{b}\mathfrak{c}..\mathfrak{m}}\pm\frac{\mathfrak{a}^{-1}\mathfrak{b}\mathfrak{c}..\mathfrak{m}}{x^{m-2}}\right]-\left[\frac{x^{m-2}}{\mathfrak{a}\mathfrak{b}^{-1}\mathfrak{c}..\mathfrak{m}}\pm\frac{\mathfrak{a}\mathfrak{b}^{-1}\mathfrak{c}..\mathfrak{m}}{x^{m-2}}\right]-\ldots \\ &+\left[\frac{x^{m-4}}{\mathfrak{a}^{-1}\mathfrak{b}^{-1}\mathfrak{c}..\mathfrak{m}}\pm\frac{\mathfrak{a}^{-1}\mathfrak{b}^{-1}\mathfrak{c}..\mathfrak{m}}{x^{m-4}}\right]+\left[\frac{x^{m-4}}{\mathfrak{a}^{-1}\mathfrak{b}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}}\pm\frac{\mathfrak{a}^{-1}\mathfrak{b}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}}{x^{m-4}}\right]+\ldots \\ &-\left[\frac{x^{m-6}}{\mathfrak{a}^{-1}\mathfrak{b}^{-1}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}}\pm\frac{\mathfrak{a}^{-1}\mathfrak{b}^{-1}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}}{x^{m-6}}\right]-\ldots \\ &+\text{ etc.} \end{aligned}\]
ubi signa valent superiora, si \(m\) est numerus par, inferiora si impar.

Introducendo jam loco ipsorum \(x\), \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{m}\), quantitates \(\varphi\), \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\mu\), reperietur:
\[\begin{aligned} &2^{m}i^{m}\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi-\beta)\ldots\sin\frac{1}{2}(\varphi-\mu)= \\ &=\left\{\begin{aligned} &\cos\frac{1}{2}[m\varphi-(\alpha+\beta+\ldots\mu)]+i\sin\frac{1}{2}[m\varphi-(\alpha+\beta+\ldots\mu)] \\ &\pm\cos\frac{1}{2}[\alpha+\beta+\ldots+\mu-m\varphi]\pm i\sin\frac{1}{2}[\alpha+\beta+\ldots+\mu-m\varphi] \end{aligned}\right\} \\ &-\left\{\begin{aligned} &\cos\frac{1}{2}[(m-2)\varphi-(-\alpha+\beta+\ldots\mu)]+i\sin\frac{1}{2}[(m-2)\varphi-(-\alpha+\beta+\ldots\mu)] \\ &\pm\cos\frac{1}{2}[-\alpha+\beta+\ldots+\mu-(m-2)\varphi]\pm i\sin\frac{1}{2}[-\alpha+\beta+\ldots+\mu-(m-2)\varphi] \end{aligned}\right\}-\ldots \\ &+\left\{\begin{aligned} &\cos\frac{1}{2}[(m-4)\varphi-(-\alpha-\beta+\gamma+\ldots\mu)]+i\sin\frac{1}{2}[(m-4)\varphi-(-\alpha-\beta+\gamma+\ldots\mu)] \\ &\pm\cos\frac{1}{2}[-\alpha-\beta+\gamma+\ldots+\mu-(m-4)\varphi]\pm i\sin\frac{1}{2}[-\alpha-\beta+\gamma+\ldots+\mu-(m-4)\varphi] \end{aligned}\right\}+\ldots \\ &-\text{ etc.} \quad \text{etc.} \end{aligned}\]
Hinc ponendo primum \(m\) numerum parem \(=2n\), resultabit:
\[\begin{aligned} &\pm 2^{2n-1}\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi-\beta)\ldots\sin\frac{1}{2}(\varphi-\mu)= \\ &=\cos[n\varphi-\frac{1}{2}(\alpha+\beta+\gamma+\ldots+\mu)] \\ &-\cos[(n-1)\varphi-\frac{1}{2}(-\alpha+\beta+\ldots+\mu)]-\cos[(n-1)\varphi-\frac{1}{2}(\alpha-\beta+\ldots+\mu)]-\ldots \\ &+\cos[(n-2)\varphi-\frac{1}{2}(-\alpha-\beta+\gamma+\ldots+\mu)]+\cos[(n-2)\varphi-\frac{1}{2}(\alpha-\beta-\gamma+\ldots+\mu)]+\ldots \\ &-\cos[(n-3)\varphi-\frac{1}{2}(-\alpha-\beta-\gamma+\ldots+\mu)]-\ldots \\ &+\text{ etc.} \\ &\mp\cos[\varphi-\frac{1}{2}(-\alpha-\beta-\ldots-\varepsilon+\zeta+\ldots+\mu)]\mp\ldots \\ &\pm\frac{1}{2}\cos\frac{1}{2}[-\alpha-\beta-\ldots-\zeta+\ldots+\mu]\pm\ldots\pm\frac{1}{2}\cos\frac{1}{2}[\alpha+\beta+\ldots+\zeta-\ldots-\mu], \end{aligned}\]
si quantitatum \(\alpha\), \(\beta\), \(\ldots\) \(\mu\) \((n-1)^{\text{ta}}\) et \(n^{\text{ta}}\) vocentur \(\varepsilon\), \(\zeta\).

Secundo si \(m\) assumatur esse numerus impar, et quantitatum \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\mu\) \(\frac{m-1}{2}\) priores sint \(\alpha\), \(\beta\), \(\ldots\) \(\varepsilon\), \(\zeta\); simili modo invenietur:
\NFolio{MB4}{395}\[\begin{aligned} &\pm 2^{m-1}\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi-\beta)\ldots\sin\frac{1}{2}(\varphi-\mu)= \\ &=\sin\frac{1}{2}[m\varphi-(\alpha+\beta+\gamma+\ldots+\mu)] \\ &-\sin\frac{1}{2}[(m-2)\varphi-(-\alpha+\beta+\ldots+\mu)]-\sin\frac{1}{2}[(m-2)\varphi-(\alpha-\beta+\ldots+\mu)]-\ldots \\ &+\sin\frac{1}{2}[(m-4)\varphi-(-\alpha-\beta+\gamma+\ldots+\mu)]+\sin\frac{1}{2}[(m-4)\varphi-(-\alpha+\beta-\gamma+\ldots+\mu)]+\ldots \\ &-\text{ etc.} \\ &\mp\sin\frac{1}{2}[3\varphi-(-\alpha-\beta-\ldots-\varepsilon+\zeta+\ldots+\mu)]\mp\ldots \\ &\pm\sin\frac{1}{2}[\varphi-(-\alpha-\beta-\ldots-\zeta+\ldots+\mu)]\pm\ldots\pm\sin\frac{1}{2}[\varphi-(\alpha+\beta+\ldots+\zeta+\eta-\ldots-\mu)]. \end{aligned}\]

Ponendo igitur
\[\begin{aligned} \sin\Sigma&=\sin\frac{1}{2}(\alpha+\beta+\gamma+\ldots+\mu) \\ \cos\Sigma&=\cos\frac{1}{2}(\alpha+\beta+\gamma+\ldots+\mu) \\ a\sin A&=\sin\frac{1}{2}(-\alpha+\beta+\gamma+\ldots+\mu)+\sin\frac{1}{2}(\alpha-\beta+\gamma+\ldots+\mu) \\ &\quad+\sin\frac{1}{2}(\alpha+\beta-\gamma+\ldots+\mu)+\ldots \\ a\cos A&=\cos\frac{1}{2}(-\alpha+\beta+\gamma+\ldots+\mu)+\cos\frac{1}{2}(\alpha-\beta+\gamma+\ldots+\mu) \\ &\quad+\cos\frac{1}{2}(\alpha+\beta-\gamma+\ldots+\mu)+\ldots \\ b\sin B&=\sin\frac{1}{2}(-\alpha-\beta+\gamma+\ldots+\mu)+\sin\frac{1}{2}(-\alpha+\beta-\gamma+\ldots+\mu) \\ &\quad+\sin\frac{1}{2}(\alpha-\beta-\gamma+\ldots+\mu)+\ldots \\ b\cos B&=\cos\frac{1}{2}(-\alpha-\beta+\gamma+\ldots+\mu)+\cos\frac{1}{2}(-\alpha+\beta-\gamma+\ldots+\mu) \\ &\quad+\cos\frac{1}{2}(\alpha-\beta-\gamma+\ldots+\mu)+\ldots \\ c\sin C&=\sin\frac{1}{2}(-\alpha-\beta-\gamma+\ldots+\mu)+\ldots \\ c\cos C&=\cos\frac{1}{2}(-\alpha-\beta-\gamma+\ldots+\mu)+\ldots \end{aligned}\]
vel, quod eodem redit:
\[\begin{aligned} a\sin(\Sigma-A)&=\sin\alpha+\sin\beta+\sin\gamma+\ldots+\sin\mu \\ a\cos(\Sigma-A)&=\cos\alpha+\cos\beta+\cos\gamma+\ldots+\cos\mu \\ b\sin(\Sigma-B)&=\sin(\alpha+\beta)+\sin(\alpha+\gamma)+\sin(\beta+\gamma)+\ldots \\ b\cos(\Sigma-B)&=\cos(\alpha+\beta)+\cos(\alpha+\gamma)+\cos(\beta+\gamma)+\ldots \\ c\sin(\Sigma-C)&=\sin(\alpha+\beta+\gamma)+\ldots \\ c\cos(\Sigma-C)&=\cos(\alpha+\beta+\gamma)+\ldots \\ &\quad\text{etc.} \quad \text{etc.} \\ e\sin(\Sigma-E)&=\sin(\alpha+\beta+\gamma+\ldots+\varepsilon)+\ldots \\ e\cos(\Sigma-E)&=\cos(\alpha+\beta+\gamma+\ldots+\varepsilon)+\ldots \end{aligned}\]
eoque in casu, quo \(m\) est numerus impar:
\NFolio{MB4}{396}\[\begin{aligned} f\sin(\Sigma-F)&=\sin(\alpha+\beta+\gamma+\ldots+\zeta)+\ldots, \\ f\cos(\Sigma-F)&=\cos(\alpha+\beta+\gamma+\ldots+\zeta)+\ldots, \end{aligned}\]
quo vero \(m\) est numerus par:
\[\begin{aligned} f\sin\Sigma&=\frac{1}{2}\sin(\alpha+\beta+\gamma+\ldots+\zeta)+\ldots+\frac{1}{2}\sin(\eta+\ldots+\mu), \\ f\cos\Sigma&=\frac{1}{2}\cos(\alpha+\beta+\gamma+\ldots+\zeta)+\ldots+\frac{1}{2}\cos(\eta+\ldots+\mu), \end{aligned}\]
aequatio quaesita alterutra harum formarum exhiberi poterit:
\[\begin{aligned} \cos[n\varphi-\Sigma]-a\cos[(n-1)\varphi-A]+b\cos[(n-2)\varphi-B]-\ldots \\ \mp e\cos[\varphi-E]\pm f=0, \end{aligned}\tag{$\Sun$}\]
\[\begin{aligned} \sin[\frac{1}{2}m\varphi-\Sigma]-a\sin[\frac{1}{2}(m-2)\varphi-A]+b\sin[\frac{1}{2}(m-4)\varphi-B]-\ldots \\ \mp e\sin[\frac{3}{2}\varphi-E]\pm f\sin[\frac{1}{2}\varphi-F]=0, \end{aligned}\tag{$\Moon$}\]
prouti \(m\) est vel numerus par \(=2n\), vel impar.

\SecKey{6-s5}§. 5. \Sp{Theorema}. \emph{Quaevis functio ipsius \(\varphi\) sub una vel altera formarum} (\(\Sun\)), (\(\Moon\)) \emph{contenta resolvi potest, et unico quidem modo, in tot factores formae \(\sin\frac{1}{2}(\varphi-\alpha)\), \(\sin\frac{1}{2}(\varphi-\beta)\), \(\ldots\) quot summus ipsius \(\varphi\) coefficiens duplicatus continet unitates.}

Posito enim, uti antea:
\[\cos\frac{1}{2}\varphi+i\sin\frac{1}{2}\varphi=x, \quad \cos\frac{1}{2}\alpha+i\sin\frac{1}{2}\alpha=\mathfrak{a}, \quad \cos\frac{1}{2}\beta+i\sin\frac{1}{2}\beta=\mathfrak{b}, \ldots\]
et praeterea
\[\begin{gathered} \cos\Sigma+i\sin\Sigma=\mathfrak{S}, \quad \cos A+i\sin A=\mathfrak{A}, \quad \cos B+i\sin B=\mathfrak{B}, \ldots \\ \cos E+i\sin E=\mathfrak{E}, \end{gathered}\]
ut a priori forma (\(\Sun\)) faciamus initium, demonstrandum erit, functionem ipsius \(x\)
\[\begin{gathered} \frac{x^{2n}}{\mathfrak{S}}+\frac{\mathfrak{S}}{x^{2n}}-a\left(\frac{x^{2n-2}}{\mathfrak{A}}+\frac{\mathfrak{A}}{x^{2n-2}}\right)+b\left(\frac{x^{2n-4}}{\mathfrak{B}}+\frac{\mathfrak{B}}{x^{2n-4}}\right)-\ldots \\ \mp e\left(\frac{x^{2}}{\mathfrak{E}}+\frac{\mathfrak{E}}{x^{2}}\right)\pm 2f \end{gathered}\]
spectari posse tanquam productum ex \(2n\) factoribus
\[\pm\left(\frac{x}{\mathfrak{a}}-\frac{\mathfrak{a}}{x}\right)\left(\frac{x}{\mathfrak{b}}-\frac{\mathfrak{b}}{x}\right)\cdots\left(\frac{x}{\mathfrak{m}}-\frac{\mathfrak{m}}{x}\right),\]
sive multiplicata utraque expressione per \(x^{2n}\), esse
\NFolio{MB4}{397}\[\begin{aligned} \frac{1}{\mathfrak{S}}x^{4n}-\frac{a}{\mathfrak{A}}x^{4n-2}+\frac{\mathfrak{b}}{\mathfrak{B}}\Sic{57}x^{4n-4}-\ldots+b\mathfrak{B}x^{4}-a\mathfrak{A}x^{2}+\mathfrak{S}= \\ =\pm\frac{(x^{2}-\mathfrak{a}^{2})(x^{2}-\mathfrak{b}^{2})\ldots(x^{2}-\mathfrak{m}^{2})}{\mathfrak{a}\mathfrak{b}..\mathfrak{m}}, \end{aligned}\]
seu, cum exinde sequatur \(\mathfrak{S}=\pm\mathfrak{a}\mathfrak{b}\ldots\mathfrak{m}\), seriem
\[x^{4n}-\mathfrak{S}\frac{a}{\mathfrak{A}}x^{4n-2}+\mathfrak{S}\frac{b}{\mathfrak{B}}x^{4n-4}-\ldots+\mathfrak{S}b\mathfrak{B}x^{4}-\mathfrak{S}a\mathfrak{A}x^{2}+\mathfrak{S}^{2}\]
unico tantum modo resolvi posse in \(2n\) factores:
\[(x^{2}-\mathfrak{a}^{2})(x^{2}-\mathfrak{b}^{2})\ldots(x^{2}-\mathfrak{m}^{2}).\]
Hoc vero ex elementis Algebrae certissime constat.

Similibus plane ratiociniis alterius quoque formae (\(\Moon\)) in factores resolutio demonstrabitur.

\SecKey{6-s6}§. 6. \Sp{Theorema}. \emph{Si positis \(\sin\Sigma\), \(\cos\Sigma\), \(a\sin A\), \(a\cos A\), \(\ldots\), \(f\), \(\sin\Sigma'\), \(\cos\Sigma'\), \(a'\sin A'\), \(a'\cos A'\), \(\ldots\) \(f'\) invariabilibus, pro quovis ipsius \(\varphi\) valore habeatur:}
\[\begin{aligned} &\cos[n\varphi-\Sigma]-a\cos[(n-1)\varphi-A]+\ldots\pm f= \\ &=\cos[n\varphi-\Sigma']-a'\cos[(n-1)\varphi-A']+\ldots\pm f', \end{aligned}\]
\emph{erit:}
\[\begin{gathered} \sin\Sigma=\sin\Sigma', \quad \cos\Sigma=\cos\Sigma', \quad a\sin A=a'\sin A', \\ a\cos A=a'\cos A', \quad \ldots \quad f=f'. \end{gathered}\]

Ponendo iterum
\[\begin{gathered} \cos\frac{1}{2}\varphi+i\sin\frac{1}{2}\varphi=x, \quad \cos\Sigma+i\sin\Sigma=\mathfrak{S}, \quad \cos A+i\sin A=\mathfrak{A}, \ldots \\ \cos\Sigma'+i\sin\Sigma'=\mathfrak{S}', \quad \cos A'+i\sin A'=\mathfrak{A}', \ldots \end{gathered}\]
substitutione rite peracta aequatio periodica in propositione occurrens mutabitur in sequentem:
\[\frac{x^{4n}}{\mathfrak{S}}-\frac{a}{\mathfrak{A}}x^{4n-2}+\ldots-a\mathfrak{A}x^{2}+\mathfrak{S}=\frac{x^{4n}}{\mathfrak{S}'}-\frac{a'}{\mathfrak{A}'}x^{4n-2}+\ldots-a'\mathfrak{A}'x^{2}+\mathfrak{S}',\]
unde secundum notissimum Analyseos ratiocinium concluditur fore:
\[\mathfrak{S}=\mathfrak{S}', \quad \frac{a}{\mathfrak{A}}=\frac{a'}{\mathfrak{A}'}, \quad a\mathfrak{A}=a'\mathfrak{A}', \ldots\]
ideoque aut
\[a=a' \quad \text{et} \quad \mathfrak{A}=\mathfrak{A}',\]
aut
\[a=-a' \quad \text{et} \quad \mathfrak{A}=-\mathfrak{A}'.\]
Ex aequalitate vero ipsorum \(\mathfrak{S}\), \(\mathfrak{S}'\) colligitur
\[\cos\Sigma-\cos\Sigma'=i(\sin\Sigma'-\sin\Sigma),\] \NFolio{MB4}{398}et utraque parte aequationis elevata ad quadratum levique adhibita transpositione:
\[1=\cos(\Sigma'-\Sigma); \quad \text{ergo} \quad \Sigma'=\Sigma+2\varkappa\pi,\]
et dehinc
\[\sin\Sigma=\sin\Sigma', \quad \cos\Sigma=\cos\Sigma'.\]

Simili modo aequationes
\[\mathfrak{A}=\mathfrak{A}' \quad \text{vel} \quad \mathfrak{A}=-\mathfrak{A}'\]
dabunt
\[\cos A=\cos A', \quad \sin A=\sin A'\]
vel
\[\cos A=-\cos A', \quad \sin A=-\sin A',\]
et consequenter
\[a\sin A=a'\sin A', \quad a\cos A=a'\cos A',\]
etc. Id ipsum theorema etiam valere, si loco formae (\(\Sun\)) ponatur altera (\(\Moon\)), iisdem prorsus argumentis evincetur.

\SecKey{6-s7}§. 7. Praestructis his de aequationibus periodicis theorematis, eodem modo ut in theoria aequationum algebraicarum demonstrari etiam poterunt sequentia:

\emph{Si \(\alpha\) est una radicum aequationis periodicae, ea per \(\sin\frac{1}{2}(\varphi-\alpha)\) divisibilis sit, necesse est;}

\noindent et vice versa:

\emph{Si una vel altera expressionum} (\(\Sun\)), (\(\Moon\)) \emph{divisibilis est per \(\sin\frac{1}{2}(\varphi-\alpha)\), ea ad nihilum redigetur, si loco ipsius \(\varphi\) ponitur \(\alpha\).}

Horum igitur ulteriorem hoc loco attulisse explicationem superfluum omnino judicavimus.

Divisio autem ipsa aequationis periodicae per \(\sin\frac{1}{2}(\varphi-\alpha)\), si \(\alpha\) una radicum supponitur, quomodo commodissime possit institui, pluribus jamjam videamus. Et primum quidem manifestum est, quum numerus serierum \(\alpha+2\varkappa\pi\), \(\beta+2\varkappa\pi\), \(\ldots\) \(\mu+2\varkappa\pi\) per divisionem evadat una minor, eamque ob caussam ex impari reddatur par, ex pari vero impar, aequationem ex una formarum (\(\Sun\)), (\(\Moon\)) in alteram peracta divisione abituram. Quodsi igitur quantitates \(\Sigma'\), \(a'\sin A'\), \(a'\cos A'\), \(b'\sin B'\), \(b'\cos B'\), \(\ldots\) eadem ratione ex radicibus \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) derivatae ponuntur, qua supra \(\Sigma\), \(a\sin A\), \(a\cos A\), \(b\sin B\), \(b\cos B\), \(\ldots\) ex radicibus \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) componendas esse docuimus, aequatio
\NFolio{MB4}{399}\[\cos[n\varphi-\Sigma]-a\cos[(n-1)\varphi-A]+b\cos[(n-2)\varphi-B]-\ldots=0\tag{1}\]
divisa per \(\sin\frac{1}{2}(\varphi-\alpha)\) formam adipiscetur sequentem:
\[\EqKey{or-eq-1474-2}\sin[\frac{1}{2}(2n-1)\varphi-\Sigma']-a'\sin[\frac{1}{2}(2n-3)\varphi-A']+b'\sin[\frac{1}{2}(2n-5)\varphi-B']-\ldots=0,\tag{2}\]
et eodem modo aequatio, ubi \(m\) est numerus impar,
\[\EqKey{or-eq-1474-3}\sin[\frac{1}{2}m\varphi-\Sigma]-a\sin[\frac{1}{2}(m-2)\varphi-A]+b\sin[\frac{1}{2}(m-4)\varphi-B]-\ldots=0,\tag{3}\]
si dividatur per \(\sin\frac{1}{2}(\varphi-\alpha)\) transibit in hanc:
\[\EqKey{or-eq-1474-4}\cos[\frac{1}{2}(m-1)\varphi-\Sigma']-a'\cos[\frac{1}{2}(m-3)\varphi-A']+b'\cos[\frac{1}{2}(m-5)\varphi-B']-\ldots=0.\tag{4}\]

Jam ut relationes detegantur, quibus incognitae adhuc quantitates \(\Sigma'\), \(a'\sin A'\), \(a'\cos A'\), \(\ldots\) ex datis \(\alpha\), \(\Sigma\), \(a\sin A\), \(a\cos A\), \(\ldots\) possint determinari, multiplicetur quotiens forma datus per divisorem. Quo facto erit
\[\begin{gathered} -2\sin\frac{1}{2}(\varphi-\alpha)\Big[\sin[\frac{1}{2}(2n-1)\varphi-\Sigma']-a'\sin[\frac{1}{2}(2n-3)\varphi-A']+ \\ +b'\sin[\frac{1}{2}(2n-5)\varphi-B']-\ldots\Big]= \\ =\cos[n\varphi-\Sigma'-\frac{1}{2}\alpha]-\cos[(n-1)\varphi-\Sigma'+\frac{1}{2}\alpha] \\ -a'\cos[(n-1)\varphi-A'-\frac{1}{2}\alpha]+a'\cos[(n-2)\varphi-A'+\frac{1}{2}\alpha] \\ +b'\cos[(n-2)\varphi-B'-\frac{1}{2}\alpha]-\ldots, \end{gathered}\]
quod quum congruere debeat cum aequatione prius supposita:
\[\cos[n\varphi-\Sigma]-a\cos[(n-1)\varphi-A]+b\cos[(n-2)\varphi-B]-\ldots=0,\]
instituta comparatione secundum \Go{or-6-s6}{art. 6}, sequentes prodibunt relationes:
\[\EqKey{or-eq-1475-5}\begin{aligned} \sin\Sigma&=\sin(\Sigma'+\frac{1}{2}\alpha) \\ \cos\Sigma&=\cos(\Sigma'+\frac{1}{2}\alpha) \\ a\sin A&=\sin(\Sigma'-\frac{1}{2}\alpha)+a'\sin(A'+\frac{1}{2}\alpha) \\ a\cos A&=\cos(\Sigma'-\frac{1}{2}\alpha)+a'\cos(A'+\frac{1}{2}\alpha) \\ b\sin B&=a'\sin(A'-\frac{1}{2}\alpha)+b'\sin(B'+\frac{1}{2}\alpha) \\ b\cos B&=a'\cos(A'-\frac{1}{2}\alpha)+b'\cos(B'+\frac{1}{2}\alpha) \end{aligned}\tag{5}\]
eademque ratione
\[\begin{aligned} c\sin C&=b'\sin(B'-\frac{1}{2}\alpha)+c'\sin(C'+\frac{1}{2}\alpha) \\ c\cos C&=b'\cos(B'-\frac{1}{2}\alpha)+c'\cos(C'+\frac{1}{2}\alpha) \\ &\text{etc.} \quad \text{etc.} \end{aligned}\]

\NFolio{MB4}{400}Ex his vero, ope lemmatis ex primis trigonometriae elementis petiti, si fuerit:
\[0=p\sin P+q\sin Q+\ldots+z\sin Z,\]
et simul
\[0=p\cos P+q\cos Q+\ldots+z\cos Z,\]
quod in posterum hoc modo breviter indicasse licebit:
\[0=p\operatorname{sc}P+q\operatorname{sc}Q+\ldots+z\operatorname{sc}Z,\]
fore tunc etiam
\[0=p\operatorname{sc}(P+\omega)+q\operatorname{sc}(Q+\omega)+\ldots+z\operatorname{sc}(Z+\omega),\]
quemcunque \(\omega\) teneat valorem; hoc, inquam, lemmate facili negotio deducentur determinationes sequentes:
\[\EqKey{or-eq-1476-6}\begin{aligned} \operatorname{sc}\Sigma'&=\operatorname{sc}(\Sigma-\frac{1}{2}\alpha) \\ a'\operatorname{sc}A'&=a\operatorname{sc}(A-\frac{1}{2}\alpha)-\operatorname{sc}(\Sigma-\frac{3}{2}\alpha) \\ b'\operatorname{sc}B'&=b\operatorname{sc}(B-\frac{1}{2}\alpha)-a\operatorname{sc}(A-\frac{3}{2}\alpha)+\operatorname{sc}(\Sigma-\frac{5}{2}\alpha) \\ c'\operatorname{sc}C'&=c\operatorname{sc}(C-\frac{1}{2}\alpha)-b\operatorname{sc}(B-\frac{3}{2}\alpha)+a\operatorname{sc}(A-\frac{5}{2}\alpha)-\operatorname{sc}(\Sigma-\frac{7}{2}\alpha) \\ &\text{etc.} \quad \text{etc.} \end{aligned}\tag{6}\]
His igitur valoribus in aequationibus \Go{or-eq-1474-2}{(2)} vel \Go{or-eq-1474-4}{(4)} substitutis, quaesiti quotientes illico obtinebuntur. Caeterum easdem prodituras fuisse relationes, si aequationem \Go{or-eq-1474-4}{(4)} per \(2\sin\frac{1}{2}(\varphi-\alpha)\) multiplicatam comparassemus aequationi \Go{or-eq-1474-3}{(3)}, et rei ratio suadet et calculi probabunt.

\ShortRule
\Head{\HeadMark{6-h1478}{De singularibus quibusdam formis aequationum periodicarum}De singularibus quibusdam formis aequationum periodicarum.}
\SecKey{6-s8}§. 8. \Sp{Problema}. \emph{Invenire formam aequationis periodicae, cujus radicum binae sibi sint aequales et oppositae.}

Posita una radicum \(=\alpha\), altera erit \(=-\alpha\), eodemque modo caeterae per \(\beta\), \(-\beta\), \(\gamma\), \(-\gamma\), \(\ldots\) exprimi poterunt. Quaesita igitur aequatio orietur multiplicatione factorum numero parium:
\[\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi+\alpha)\sin\frac{1}{2}(\varphi-\beta)\sin\frac{1}{2}(\varphi+\beta)\sin\frac{1}{2}(\varphi-\gamma)\sin\frac{1}{2}(\varphi+\gamma)\ldots\] \NFolio{MB4}{401}Cujus producti quum valor non mutetur, si ubique loco \(+\varphi\) scribatur \(-\varphi\), ejus evolutio eadem proprietate gaudeat, necesse est. Evolutio igitur ipsius posita
\[=\cos[n\varphi-\Sigma]-a\cos[(n-1)\varphi-A]+b\cos[(n-2)\varphi-B]-\ldots\pm f\]
etiam debebit esse
\[=\cos[n\varphi+\Sigma]-a\cos[(n-1)\varphi+A]+b\cos[(n-2)\varphi+B]-\ldots\pm f,\]
unde secundum \Go{or-6-s6}{art. 6} concluditur fore:
\[\sin\Sigma=-\sin\Sigma, \quad a\sin A=-a\sin A, \quad b\sin B=-b\sin B, \ldots\]
ideoque
\[\sin\Sigma=0, \quad a=0\text{ vel }\sin A=0, \quad b=0\text{ vel }\sin B=0, \quad \text{etc.}\]
Aequationis igitur quaesitae forma erit:
\[\cos n\varphi-a\cos(n-1)\varphi+b\cos(n-2)\varphi-\ldots\pm f=0.\]

\SecKey{6-s9}§. 9. \Sp{Problema}. \emph{Invenire aequationem periodicam, cujus radices sint:}
\[\alpha+2\varkappa\pi, \quad \alpha+\frac{2\pi}{p}+2\varkappa\pi, \quad \alpha+\frac{4\pi}{p}+2\varkappa\pi, \ldots \alpha+\frac{2(p-1)\pi}{p}+2\varkappa\pi,\]
\emph{\(p\) designante datum numerum integrum.}

Manifestum est, radices omnes unicam constituere seriem arithmeticam, cujus terminus generalis \(=\alpha+\frac{2\varkappa\pi}{p}\); hinc secundum \Go{or-6-s2}{art. 2}, \Go{or-6-i1448}{(1)} quaesita aequatio erit:
\[\sin\frac{1}{2}p(\varphi-\alpha)=0.\]

\Sp{Corollarium}. Quia radices
\[\alpha+2\varkappa\pi, \quad \alpha+\frac{2\pi}{p}+2\varkappa\pi, \ldots, \quad \alpha+\frac{2(p-1)\pi}{p}+2\varkappa\pi,\]
quas omnes inter se diversas esse facile apparet, suppeditant respective aequationes:
\[\sin\frac{1}{2}(\varphi-\alpha)=0, \quad \sin\frac{1}{2}\left(\varphi-\alpha-\frac{2\pi}{p}\right)=0, \ldots, \quad \sin\frac{1}{2}\left(\varphi-\alpha-\frac{2(p-1)\pi}{p}\right)=0,\]
sequitur, \(\sin\frac{1}{2}p(\varphi-\alpha)\) per singulum quemvis sinuum: \(\sin\frac{1}{2}(\varphi-\alpha)\), \(\ldots\) \(\sin\frac{1}{2}\left(\varphi-\alpha-\frac{2(p-1)\pi}{p}\right)\) dividi posse et simul per eorum productum, ita ut ponere liceat:
\NFolio{MB4}{402}\[\begin{gathered} \sin\frac{1}{2}p(\varphi-\alpha)= \\ A\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}\left(\varphi-\alpha-\frac{2\pi}{p}\right)\ldots\sin\frac{1}{2}\left(\varphi-\alpha-\frac{2(p-1)\pi}{p}\right), \end{gathered}\]
\(A\) denotante factorem numericum, qui ex \Go{or-6-s4}{art. 4} invenitur
\[=\pm 2^{p-1}\FnM{or14}.\]\par\nobreak \FnT{or14}{Eadem formula legitur in \Sp{Euleri} \emph{Introd. in anal. infin.} Tom. I, cap. 14, §. 240, quo in capite et multae aliae relationes maxime memorabiles et nostram in caussam trahendae occurrunt.}

\SecKey{6-s10}§. 10. \Sp{Problema}. \emph{Investigare naturam radicum, quae continentur aequationibus hujus formae:}
\[\EqKey{or-eq-1484-1}a-b\cos(p\varphi-B)+c\cos(2p\varphi-C)-d\cos(3p\varphi-D)\pm\ldots=0,\tag{1}\]
\[\EqKey{or-eq-1484-2}\sin(\frac{1}{2}p\varphi-A)-b\sin(\frac{3}{2}p\varphi-B)+c\sin(\frac{5}{2}p\varphi-C)\mp\ldots=0,\tag{2}\]
\emph{\(p\) designante datum numerum integrum.}

Ex \Go{or-6-s5}{art. 5} perspicitur, utramvis earum resolvi posse in factores formae:
\[\sin\frac{1}{2}(p\varphi-\alpha)=\sin\frac{1}{2}p\left(\varphi-\frac{\alpha}{p}\right).\]
Quum vero aequationis \(\sin\frac{1}{2}p\left(\varphi-\frac{\alpha}{p}\right)=0\) radices, uti articulo praecedenti vidimus, seriem efficiant arithmeticam, cujus exponens \(=\frac{2\pi}{p}\), sequitur, radices omnes aequationis \Go{or-eq-1484-1}{(1)} vel \Go{or-eq-1484-2}{(2)} fore terminos tot ejusmodi serierum, quot summus ipsius \(p\varphi\) coefficiens duplicatus continet unitates.

\SecKey{6-s11}§. 11. \Sp{Problema}. \emph{Ex datis coefficientibus aequationis periodicae, cujus radices sint:}
\[\alpha+2\varkappa\pi, \quad \beta+2\varkappa\pi, \ldots, \quad \mu+2\varkappa\pi,\]
\emph{invenire coefficientes alius, cujus radices habeantur:}
\[p\alpha+2\varkappa\pi, \quad p\beta+2\varkappa\pi, \ldots, \quad p\mu+2\varkappa\pi,\]
\emph{\(p\) designante datum numerum integrum.}

Data igitur aequatio producetur multiplicatione sinuum:
\[\EqKey{or-eq-1487-1}\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi-\beta)\ldots\sin\frac{1}{2}(\varphi-\mu),\tag{1}\]
quaesita vero, sinuum
\NFolio{MB4}{403}\[\EqKey{or-eq-1487-2}\sin\frac{1}{2}(\psi-p\alpha)\sin\frac{1}{2}(\psi-p\beta)\ldots\sin\frac{1}{2}(\psi-p\mu).\tag{2}\]
Liquet autem ex \Go{or-6-s9}{art. 9}, \(\sin\frac{1}{2}(\psi-p\alpha)\) resolvi posse in factores:
\[\sin\frac{1}{2}\left(\frac{\psi}{p}-\alpha\right)\sin\frac{1}{2}\left(\frac{\psi}{p}-\alpha-\frac{2\pi}{p}\right)\ldots\sin\frac{1}{2}\left(\psi\Sic{58}-\alpha-\frac{2(p-1)\pi}{p}\right).\]
Reliquis igitur factoribus \(\sin\frac{1}{2}(\psi-p\beta)\), \(\ldots\) \(\sin\frac{1}{2}(\psi-p\mu)\) similiter resolutis, productum \Go{or-eq-1487-2}{(2)} in hunc modum poterit transformari:
\[\begin{gathered} \sin\frac{1}{2}\left(\frac{\psi}{p}-\alpha\right)\sin\frac{1}{2}\left(\frac{\psi}{p}-\beta\right)\ldots\sin\frac{1}{2}\left(\frac{\psi}{p}-\mu\right) \\ \times\sin\frac{1}{2}\left(\frac{\psi}{p}-\alpha-\frac{2\pi}{p}\right)\sin\frac{1}{2}\left(\frac{\psi}{p}-\beta-\frac{2\pi}{p}\right)\ldots\sin\frac{1}{2}\left(\frac{\psi}{p}-\mu-\frac{2\pi}{p}\right) \\ \text{etc.} \quad \text{etc.} \\ \times\sin\frac{1}{2}\left(\frac{\psi}{p}-\alpha-\frac{2(p-1)\pi}{p}\right)\sin\frac{1}{2}\left(\frac{\psi}{p}-\beta-\frac{2(p-1)\pi}{p}\right)\cdots\sin\frac{1}{2}\left(\frac{\psi}{p}-\mu-\frac{2(p-1)\pi}{p}\right), \end{gathered}\]
cujus producti quum qui in singulis lineis horizontalibus occurrunt factores obtineantur, si in \Go{or-eq-1487-1}{(1)} loco ipsius \(\varphi\) successive substituantur \(\frac{\psi}{p}\), \(\frac{\psi}{p}-\frac{2\pi}{p}\), \(\ldots\) \(\frac{\psi}{p}-\frac{2(p-1)\pi}{p}\), iisdem valoribus pro \(\varphi\) in aequatione data substitutis, omnium aequationum hoc modo confectarum productum quaesitam aequationem exhibebit.

Ut rem exemplis illustremus, sit

1) ex datis coefficientibus aequationis
\[\cos(\varphi-\Sigma)-a=0,\]
cujus radices \(\alpha+2\varkappa\pi\), \(\beta+2\varkappa\pi\) incognitae adhuc supponuntur, derivanda aequatio, cujus radices: \(3\alpha+2\varkappa\pi\), \(3\beta+2\varkappa\pi\).

Habebitur ergo aequatio
\[0=\sin\frac{1}{2}(\psi-3\alpha)\sin\frac{1}{2}(\psi-3\beta),\]
sive
\[\begin{gathered} 0=\sin\frac{1}{2}\left(\frac{\psi}{3}-\alpha\right)\sin\frac{1}{2}\left(\frac{\psi}{3}-\beta\right)\sin\frac{1}{2}\left(\frac{\psi}{3}-\alpha-\frac{2\pi}{3}\right)\sin\frac{1}{2}\left(\frac{\psi}{3}-\beta-\frac{2\pi}{3}\right) \\ \times\sin\frac{1}{2}\left(\frac{\psi}{3}-\alpha-\frac{4\pi}{3}\right)\sin\frac{1}{2}\left(\frac{\psi}{3}-\beta-\frac{4\pi}{3}\right), \end{gathered}\]
et quum aequatio \(\cos(\varphi-\Sigma)-a=0\) aequivaleat isti:
\[\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi-\beta)=0,\] \NFolio{MB4}{404}quaesita formula erit productum ex factoribus:
\[\left[\cos\left(\frac{\psi}{3}-\Sigma\right)-a\right]\left[\cos\left(\frac{\psi}{3}-\frac{2}{3}\pi-\Sigma\right)-a\right]\left[\cos\left(\frac{\psi}{3}-\frac{4}{3}\pi-\Sigma\right)-a\right],\]
quod reapse evolutum sequentem nobis suppeditat aequationem:
\[\cos(\psi-3\Sigma)-4a^{3}+3a=0.\]

2) Aequatio, cujus radices \(2\alpha+2\varkappa\pi\), \(2\beta+2\varkappa\pi\), \(2\gamma+2\varkappa\pi\), \(2\delta+2\varkappa\pi\), positis \(\alpha+2\varkappa\pi\), \(\beta+2\varkappa\pi\), \(\gamma+2\varkappa\pi\), \(\delta+2\varkappa\pi\) radicibus aequationis
\[\cos(2\varphi-\Sigma)-a\cos(\varphi-A)+b=0,\]
invenietur haec:
\[[\cos(\psi-\Sigma)-a\cos(\frac{1}{2}\psi-A)+b][\cos(\psi-\Sigma)+a\cos(\frac{1}{2}\psi-A)+b]=0,\]
sive multiplicatione revera peracta:
\[\cos(2\psi-2\Sigma)-a^{2}\cos(\psi-2A)+4b\cos(\psi-\Sigma)+2b^{2}-a^{2}+1=0.\]

\SecKey{6-s12}§. 12. Coefficientes aequationis, cui insunt radices \(p\alpha+2\varkappa\pi\), \(p\beta+2\varkappa\pi\), \(\ldots\) designentur per
\[\sin\Sigma_{\prime}, \quad \cos\Sigma_{\prime}, \quad a_{\prime}\sin A_{\prime}, \quad a_{\prime}\cos A_{\prime}, \quad b_{\prime}\sin B_{\prime}, \quad b_{\prime}\cos B_{\prime}, \ldots\]
qui quomodo ex datis coefficientibus
\[\sin\Sigma, \quad \cos\Sigma, \quad a\sin A, \quad a\cos A, \quad b\sin B, \quad b\cos B, \ldots\]
aequationis, cujus radices sunt \(\alpha+2\varkappa\pi\), \(\beta+2\varkappa\pi\), \(\ldots\) inveniri possint, articulo praecedenti clare ostendimus. Jam quum sit (\Go{or-6-s4}{art. 4}):
\[\begin{gathered} a\operatorname{sc}(\Sigma-A)=\operatorname{sc}\alpha+\operatorname{sc}\beta+\operatorname{sc}\gamma+\ldots, \\ b\operatorname{sc}(\Sigma-B)=\operatorname{sc}(\alpha+\beta)+\operatorname{sc}(\alpha+\gamma)+\ldots, \\ \text{etc.} \quad \text{etc.} \end{gathered}\]
eademque ratione
\[\begin{gathered} a_{\prime}\operatorname{sc}(\Sigma_{\prime}-A_{\prime})=\operatorname{sc}p\alpha+\operatorname{sc}p\beta+\operatorname{sc}p\gamma+\ldots, \\ b_{\prime}\operatorname{sc}(\Sigma_{\prime}-B_{\prime})=\operatorname{sc}p(\alpha+\beta)+\operatorname{sc}p(\alpha+\gamma)+\ldots, \\ \text{etc.} \quad \text{etc.} \end{gathered}\]
solutione problematis praecedentis simul nacti sumus methodum, ex datis summis, qui\Sic{59} conficiuntur sinubus et cosinubus plurium quantitatum earumque binionum, ternionum etc., easdem summas pro aequimultiplis istarum quantitatum derivandi.

\NFolio{MB4}{405}Instituta v. g. comparatione aequationum
\[\begin{gathered} \cos(2\psi-2\Sigma)-a^{2}\cos(\psi-2A)+4b\cos(\psi-\Sigma)+2b^{2}-a^{2}+1=0, \\ \cos(2\psi-\Sigma_{\prime})-a_{\prime}\cos(\psi-A_{\prime})+b_{\prime}=0, \end{gathered}\]
resultabunt relationes sequentes:
\[\begin{gathered} \sin\Sigma_{\prime}=\sin 2\Sigma, \quad \cos\Sigma_{\prime}=\cos 2\Sigma, \\ a_{\prime}\sin A_{\prime}=a^{2}\sin 2A-4b\sin\Sigma, \\ a_{\prime}\cos A_{\prime}=a^{2}\cos 2A-4b\cos\Sigma, \\ b_{\prime}=2b^{2}-a^{2}+1, \end{gathered}\]
quas ope lemmatis \Go{or-6-s7}{art. 7} commemorati sic transformare licebit:
\[\begin{aligned} a_{\prime}\sin(\Sigma_{\prime}-A_{\prime})&=a^{2}\sin 2(\Sigma-A)-4b\sin\Sigma \\ &=2.a\sin(\Sigma-A).a\cos(\Sigma-A)-4b\sin\Sigma, \\ a_{\prime}\cos(\Sigma_{\prime}-A_{\prime})&=a^{2}\cos 2(\Sigma-A)-4b\cos\Sigma \\ &=[a\cos(\Sigma-A)]^{2}-[a\sin(\Sigma-A)]^{2}-4b\cos\Sigma, \\ b_{\prime}\sin\Sigma_{\prime}&=2b^{2}\sin 2\Sigma+(1-a^{2})\sin 2\Sigma \\ &=4.b\sin\Sigma.b\cos\Sigma+\left(1-[a\sin(\Sigma-A)]^{2}-[a\cos(\Sigma-A)]^{2}\right)\sin 2\Sigma, \\ b_{\prime}\cos\Sigma_{\prime}&=2b^{2}\cos 2\Sigma+(1-a^{2})\cos 2\Sigma \\ &=2(b\cos\Sigma)^{2}-2(b\sin\Sigma)^{2}+\left(1-[a\sin(\Sigma-A)]^{2}-[a\cos(\Sigma-A)]^{2}\right)\cos 2\Sigma. \end{aligned}\]

Hinc introductis quantitatibus \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) obtinebimus tandem:
\[\begin{gathered} \sin 2\alpha+\sin 2\beta+\sin 2\gamma+\sin 2\delta= \\ =2[\sin\alpha+\sin\beta+\sin\gamma+\sin\delta][\cos\alpha+\cos\beta+\cos\gamma+\cos\delta] \\ -2[\sin(\alpha+\beta)+\sin(\alpha+\gamma)+\sin(\alpha+\delta)+\sin(\beta+\gamma)+\sin(\beta+\delta)+\sin(\gamma+\delta)], \\ \cos 2\alpha+\cos 2\beta+\cos 2\gamma+\cos 2\delta= \\ =[\cos\alpha+\cos\beta+\ldots]^{2}-[\sin\alpha+\sin\beta+\ldots]^{2}-2[\cos(\alpha+\beta)+\ldots], \\ \sin 2(\alpha+\beta)+\ldots=2[\sin(\alpha+\beta)+\ldots][\cos(\alpha+\beta)+\ldots] \\ +2[1-(\sin\alpha+\sin\beta+\ldots)^{2}-(\cos\alpha+\cos\beta+\ldots)^{2}]\sin(\alpha+\beta+\gamma+\delta), \\ \cos 2(\alpha+\beta)+\ldots=[\cos(\alpha+\beta)+\ldots]^{2}-[\sin(\alpha+\beta)+\ldots]^{2} \\ +2[1-(\sin\alpha+\sin\beta+\ldots)^{2}-(\cos\alpha+\cos\beta+\ldots)^{2}]\cos(\alpha+\beta+\gamma+\delta). \end{gathered}\]

\SecKey{6-s13}\NFolio{MB4}{406}§. 13. Ponendo, ut jam supra factum est:
\[\cos\frac{1}{2}\varphi+i\sin\frac{1}{2}\varphi=x, \quad \cos\frac{1}{2}\alpha+i\sin\frac{1}{2}\alpha=\mathfrak{a},\]
et praeterea
\[\cos\frac{1}{2}\psi+i\sin\frac{1}{2}\psi=y,\]
habemus
\[2i\sin\frac{1}{2}(\varphi-\alpha)=\frac{x}{\mathfrak{a}}-\frac{\mathfrak{a}}{x}, \quad 2i\sin\frac{1}{2}(\psi-p\alpha)=\frac{y}{\mathfrak{a}^{p}}-\frac{\mathfrak{a}^{p}}{y};\]
unde facile colligitur, problema \Go{or-6-s11}{art. 11} tractatum nonnisi forma differre a problemate illo notissimo in algebraicarum aequationum theoria, quod aequationem invenire postulat pro \(p\)-tis datae alius aequationis radicum potentiis. Aderit ergo etiam methodus hujus problematis solutioni inserviens similis plane illi, quam exposuimus \Go{or-6-s11}{art. 11} pro aequationibus periodicis. Nimirum si sint aequationis algebraicae datae radices \(a\), \(b\), \(c\), \(\ldots\), quaesitae vero \(a^{p}\), \(b^{p}\), \(c^{p}\), \(\ldots\), illa multiplicatione factorum \((x-a)(x-b)(x-c)\ldots\), haec factorum \((y-a^{p})(y-b^{p})(y-c^{p})\ldots\) orietur. Jam vero quum sit \(y-a^{p}\) resolubilis in \(p\) factores
\[\begin{gathered} y^{\frac{1}{p}}-a, \quad y^{\frac{1}{p}}-a\left(\cos\frac{2\pi}{p}+i\sin\frac{2\pi}{p}\right), \quad y^{\frac{1}{p}}-a\left(\cos\frac{4\pi}{p}+i\sin\frac{4\pi}{p}\right), \ldots \\ y^{\frac{1}{p}}-a\left(\cos\frac{2(p-1)\pi}{p}+i\sin\frac{2(p-1)\pi}{p}\right), \end{gathered}\]
ponantur successive in aequatione data
\[\begin{gathered} y^{\frac{1}{p}}, \quad \frac{y^{\frac{1}{p}}}{\cos\frac{2\pi}{p}+i\sin\frac{2\pi}{p}}=y^{\frac{1}{p}}\left(\cos\frac{2\pi}{p}-i\sin\frac{2\pi}{p}\right), \ldots \\ y^{\frac{1}{p}}\left(\cos\frac{2(p-1)\pi}{p}-i\sin\frac{2(p-1)\pi}{p}\right), \end{gathered}\]
loco ipsius \(x\); quo facto omnium, quae sic prodierunt, aequationum productum quaesita erit aequatio.

Idcirco etiam hoc modo poterunt ex summa quotvis datarum quantitatum earumque binionum, ternionum, etc. summis independenter derivari summae earundem combinationum pro \(p\)-tis illarum quantitatum potentiis. Quum vero, si tantummodo potentiarum summae requiruntur, eae, quae hucusque ab analystis adhiberi solitae sunt methodi, multo facilius celeriusque ad optatum finem perducere nobis videantur, neque spatium his pagellis circumscriptum copiosiorem illam disquisitionem dilucide exponere permittat, ex his notioribus \NFolio{MB4}{407}methodis unam in praesenti seligere, eamque aequationibus periodicis pro inveniendis summis sinuum et cosinuum arcuum multiplorum accommodare juvabit.

\SecKey{6-s14}§. 14. Ex formulis \Go{or-eq-1476-6}{(6)} articuli \Go{or-6-s7}{7}, divisioni aequationis per \(\sin\frac{1}{2}(\varphi-\alpha)\) inservientibus, levi adhibita mutatione deducuntur sequentes:
\[\begin{aligned} \operatorname{sc}(\Sigma'-\frac{1}{2}\alpha)&=\operatorname{sc}(\Sigma-\alpha) \\ a'\operatorname{sc}(A'-\frac{1}{2}\alpha)&=a\operatorname{sc}(A-\alpha)-\operatorname{sc}(\Sigma-2\alpha) \\ b'\operatorname{sc}(B'-\frac{1}{2}\alpha)&=b\operatorname{sc}(B-\alpha)-a\operatorname{sc}(A-2\alpha)+\operatorname{sc}(\Sigma-3\alpha) \\ &\text{etc.} \quad \text{etc.} \end{aligned}\]

Eodem modo divisione successive instituta per \(\sin\frac{1}{2}(\varphi-\beta)\), \(\sin\frac{1}{2}(\varphi-\gamma)\), \(\ldots\) \(\sin\frac{1}{2}(\varphi-\mu)\) prodibunt relationes:
\[\begin{aligned} \operatorname{sc}(\Sigma''-\frac{1}{2}\beta)&=\operatorname{sc}(\Sigma-\beta) \\ a''\operatorname{sc}(A''-\frac{1}{2}\beta)&=a\operatorname{sc}(A-\beta)-\operatorname{sc}(\Sigma-2\beta) \\ &\text{etc.} \quad \text{etc.} \\ \operatorname{sc}(\Sigma'''-\frac{1}{2}\gamma)&=\operatorname{sc}(\Sigma-\gamma) \\ a'''\operatorname{sc}(A'''-\frac{1}{2}\gamma)&=a\operatorname{sc}(A-\gamma)-\operatorname{sc}(\Sigma-2\gamma) \\ &\text{etc.} \quad \text{etc.} \end{aligned}\]
\(\operatorname{sc}\Sigma''\), \(a''\operatorname{sc}A''\), \(b''\operatorname{sc}B''\), \(\ldots\); \(\operatorname{sc}\Sigma'''\), \(a'''\operatorname{sc}A'''\), \(b'''\operatorname{sc}B'''\), \(\ldots\); etc. respective eadem ratione ex \(\alpha\), \(\gamma\), \(\delta\), \(\ldots\) \(\mu\); \(\alpha\), \(\beta\), \(\delta\), \(\ldots\) \(\mu\); etc. compositis, qua \(\operatorname{sc}\Sigma'\), \(a'\operatorname{sc}A'\), \(b'\operatorname{sc}B'\), \(\ldots\) ex \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) \(\mu\). Additione igitur facta erit:
\[\begin{gathered} \operatorname{sc}(\Sigma'-\frac{1}{2}\alpha)+\operatorname{sc}(\Sigma''-\frac{1}{2}\beta)+\operatorname{sc}(\Sigma'''-\frac{1}{2}\gamma)+\ldots= \\ =\operatorname{sc}(\Sigma-\alpha)+\operatorname{sc}(\Sigma-\beta)+\operatorname{sc}(\Sigma-\gamma)+\ldots, \\ a'\operatorname{sc}(A'-\frac{1}{2}\alpha)+a''\operatorname{sc}(A''-\frac{1}{2}\beta)+\ldots= \\ =a[\operatorname{sc}(A-\alpha)+\operatorname{sc}(A-\beta)+\ldots]-\operatorname{sc}(\Sigma-2\alpha)-\operatorname{sc}(\Sigma-2\beta)-\ldots, \\ \text{etc.} \quad \text{etc.} \end{gathered}\] \NFolio{MB4}{408}quas formulas brevitatis gratia sic exhibebimus:
\[\begin{aligned} S\operatorname{sc}(\Sigma'-\frac{1}{2}\alpha)&=S\operatorname{sc}(\Sigma-\alpha) \\ Sa'\operatorname{sc}(A'-\frac{1}{2}\alpha)&=aS\operatorname{sc}(A-\alpha)-S\operatorname{sc}(\Sigma-2\alpha) \\ Sb'\operatorname{sc}(B'-\frac{1}{2}\alpha)&=bS\operatorname{sc}(B-\alpha)-aS\operatorname{sc}(A-2\alpha)+S\operatorname{sc}(\Sigma-3\alpha) \\ &\text{etc.} \quad \text{etc.} \end{aligned}\]

Jam vero reapse instituta evolutione summarum
\[S\operatorname{sc}(\Sigma'-\frac{1}{2}\alpha), \quad Sa'\operatorname{sc}(A'-\frac{1}{2}\alpha), \quad Sb'\operatorname{sc}(B'-\frac{1}{2}\alpha), \ldots\]
in singulos terminos formae \(\operatorname{sc}\frac{1}{2}(\pm\alpha\pm\beta\pm\gamma\pm\ldots)\), facile est intelligere:

1) in summis istis nullos alios occurrere terminos, nisi qui respective in \(a\operatorname{sc}A\), \(b\operatorname{sc}B\), \(c\operatorname{sc}C\) inveniantur;

2) terminos summae \(S\operatorname{sc}(\Sigma'-\frac{1}{2}\alpha)\) omnes inter se esse diversos; terminorum summam \(a'S\Sic{60}\operatorname{sc}(A'-\frac{1}{2}\alpha)\) ingredientium quemvis occurrere bis, uti v. g. terminus \(\sin\frac{1}{2}(-\alpha+\beta-\gamma+\delta+\ldots)\), qui tam evolutioni ipsius \(a'\sin(A'-\frac{1}{2}\alpha)\) quam \(a'''\sin(A'''-\frac{1}{2}\gamma)\) inest; eadem ratione quemvis terminum summae \(Sb'\operatorname{sc}(B'-\frac{1}{2}\alpha)\), v. g. \(\sin\frac{1}{2}(-\alpha-\beta-\gamma+\delta+\ldots)\), occurrere ter, quia trium terminorum \(b'\sin(B'-\frac{1}{2}\alpha)\), \(b''\sin(B''-\frac{1}{2}\beta)\), \(b'''\sin(B'''-\frac{1}{2}\gamma)\) partem facit; et sic porro.

Habemus idcirco:
\[\begin{gathered} S\operatorname{sc}(\Sigma'-\frac{1}{2}\alpha)=a\operatorname{sc}A, \quad Sa'\operatorname{sc}(A'-\frac{1}{2}\alpha)=2b\operatorname{sc}B, \\ Sb'\operatorname{sc}(B'-\frac{1}{2}\alpha)=3c\operatorname{sc}C, \quad \text{etc.} \end{gathered}\]
His igitur in prioribus formulis substitutis, erit:
\[\begin{aligned} a\operatorname{sc}A&=S\operatorname{sc}(\Sigma-\alpha) \\ 2b\operatorname{sc}B&=aS\operatorname{sc}(A-\alpha)-S\operatorname{sc}(\Sigma-2\alpha) \\ 3c\operatorname{sc}C&=bS\operatorname{sc}(B-\alpha)-aS\operatorname{sc}(A-2\alpha)+S\operatorname{sc}(\Sigma-3\alpha) \\ &\text{etc.} \quad \text{etc.} \end{aligned}\] \NFolio{MB4}{409}unde recurrentes relationes inter summas sinuum cosinuumque multiplorum arcuum prodibunt hae:
\[\begin{aligned} S\operatorname{sc}\alpha&=a\operatorname{sc}(\Sigma-A) \\ S\operatorname{sc}2\alpha&=a\operatorname{sc}(\Sigma-A)S\cos\alpha+a\operatorname{sc}\Sic{61}(A-\Sigma)S\sin\alpha-2b\operatorname{sc}(\Sigma-B) \\ S\operatorname{sc}3\alpha&=a\operatorname{sc}(\Sigma-A)S\cos 2\alpha+a\operatorname{sc}\Sic{62}(A-\Sigma)S\sin 2\alpha \\ &-b\operatorname{sc}(\Sigma-B)S\cos\alpha-b\operatorname{sc}\Sic{63}(B-\Sigma)S\sin\alpha+3c\operatorname{sc}(\Sigma-C) \\ S\operatorname{sc}4\alpha&=a\operatorname{sc}(\Sigma-A)S\cos 3\alpha+a\operatorname{sc}\Sic{64}(A-\Sigma)S\sin 3\alpha \\ &-b\operatorname{sc}(\Sigma-B)S\cos 2\alpha-b\operatorname{sc}\Sic{65}(B-\Sigma)S\sin 2\alpha \\ &+c\operatorname{sc}(\Sigma-C)S\cos\alpha+c\operatorname{sc}\Sic{66}(C-\Sigma)S\sin\alpha-4d\operatorname{sc}(\Sigma-D) \\ &\text{etc.} \quad \text{etc.} \end{aligned}\]

Independentes vero ex his derivantur formulae sequentes:
\[\begin{aligned} S\operatorname{sc}\alpha&=a\operatorname{sc}(\Sigma-A) \\ S\operatorname{sc}2\alpha&=a^{2}\operatorname{sc}(2\Sigma-2A)-2b\operatorname{sc}(\Sigma-B) \\ S\operatorname{sc}3\alpha&=a^{3}\operatorname{sc}(3\Sigma-3A)-3ab\operatorname{sc}(2\Sigma-A-B)+3c\operatorname{sc}(\Sigma-C) \\ S\operatorname{sc}4\alpha&=a^{4}\operatorname{sc}(4\Sigma-4A)-4a^{2}b\operatorname{sc}(3\Sigma-2A-B) \\ &+2b^{2}\operatorname{sc}(2\Sigma-2B)+4ac\operatorname{sc}(2\Sigma-A-C)-4d\operatorname{sc}(\Sigma-D) \\ &\text{etc.} \quad \text{etc.} \end{aligned}\]

Similitudo harum formularum cum iis, quibus summae potentiarum in aequationibus algebraicis exhibentur, primo patet adspectu. Ommissis enim sinubus et cosinubus, quae restant expressiones \(a\), \(a^{2}-2b\), \(a^{3}-3ab+3c\), etc. summas dabunt radicum earumque quadratorum, cuborum, etc. aequationis:
\[x^{m}-ax^{m-1}+bx^{m-2}-\ldots=0.\]

Sinuum autem et cosinuum has expressiones ingredientium ea lex est, ut generaliter termino \(a^{p}b^{q}c^{r}\ldots\) adjiciatur:
\[\operatorname{sc}\{(p+q+r+\ldots)\Sigma-pA-qB-rC-\ldots\}.\]

\SecKey{6-s15}§. 15. Interea tamen cavendum est, ne latiorem his formulis tribuamus usum, quam quem ipsa earum natura iis permisit. Primum enim in aequationibus formae (\(\Sun\)) loco termini ultimi \(f\) (\Go{or-6-s4}{art. 4}), duplex ejus valor in formulis istis est substituendus. Deinde si numerus \NFolio{MB4}{410}serierum \(\alpha+2\varkappa\pi\), \(\beta+2\varkappa\pi\), \(\ldots\) est vel \(=2n\), vel \(=2n+1\), formulae usque ad evolutionem summae \(S\operatorname{sc}n\alpha\) in usum vocari possunt. Si vero ulterius exhibendae sunt \(S\operatorname{sc}(n+1)\alpha\), \(S\operatorname{sc}(n+2)\alpha\), etc., ob defectum terminorum aequationis, qui tamen in formulis requiruntur, rem paullo aliter aggrediamur necesse est.

Multiplicetur aequatio formae (\(\Sun\))
\[\cos[n\varphi-\Sigma]-a\cos[(n-1)\varphi-A]+b\cos[(n-2)\varphi-B]-\ldots=0\]
per \(\operatorname{sc}(p\varphi+\Sigma)\). Quo facto habetur:
\[\begin{aligned} 0=\operatorname{sc}(p+n)\varphi&+\operatorname{sc}[(p-n)\varphi+2\Sigma] \\ -a\operatorname{sc}[(p+n-1)\varphi+\Sigma-A]&-a\operatorname{sc}[(p-n+1)\varphi+\Sigma+A] \\ +b\operatorname{sc}[(p+n-2)\varphi+\Sigma-B]&+b\operatorname{sc}[(p-n+2)\varphi+\Sigma+B] \\ \text{etc.}& \quad \text{etc.} \end{aligned}\]
et dehinc, si loco ipsius \(\varphi\) successive substituuntur \(\alpha\), \(\beta\), \(\gamma\) \(\ldots\) \(\mu\), facta additione,
\[\begin{gathered} S\operatorname{sc}(p+n)\alpha= \\ =a\operatorname{sc}(\Sigma-A)S\cos(p+n-1)\alpha+a\operatorname{sc}\Sic{67}(A-\Sigma)S\sin(p+n-1)\alpha-\ldots \\ -\operatorname{sc}2\Sigma S\cos(p-n)\alpha-\operatorname{sc}\Sic{68}(-2\Sigma)S\sin(p-n)\alpha+\ldots \end{gathered}\]
Ponentes igitur successive \(p=1\), \(2\), \(3\), \(\ldots\), formulas recurrentes pro \(S\operatorname{sc}(n+1)\alpha\), \(S\operatorname{sc}(n+2)\alpha\), \(\ldots\) illico obtinebimus, ex quibus ope praecedentium formularum totidem relationes independentes produci poterunt.

Si aequatio data sit formae (\(\Moon\)), multiplicetur ea per \(\operatorname{sc}[(p-\frac{1}{2})\varphi+\Sigma]\), unde simili modo, ut antea, recurrentes formulae et independentes poterunt derivari.

\SecKey{6-s16}§. 16. Juvabit hoc loco attentos fecisse lectores in casum singularem jam supra commemoratum, quo datae aequationis radicum binae sibi sunt aequales et oppositae. Tunc enim, quum \(\sin\Sigma\), \(a\sin A\), \(b\sin B\), \(\ldots\) evanescant, erit:
\[\begin{gathered} S\cos\alpha=a, \quad S\cos 2\alpha=a^{2}-2b, \quad S\cos 3\alpha=a^{3}-3ab+3c, \quad \text{etc.} \\ S\sin\alpha=S\sin 2\alpha=S\sin 3\alpha=\text{ etc. }=0. \end{gathered}\]

Suppositis igitur duabus aequationibus periodica et algebraica:
\[\begin{gathered} \cos n\varphi-a\cos(n-1)\varphi+b\cos(n-2)\varphi-\ldots\pm f=0, \\ x^{n}-ax^{n-1}+bx^{n-2}-\ldots\pm 2f=0, \end{gathered}\] \NFolio{MB4}{411}quarum prioris cosinus iisdem sint affecti coefficientibus, quibus in posteriori potentiae ipsius \(x\), ultimis terminis \(f\) et \(2f\) exceptis; positis praeterea \(2n\) radicibus periodicae: \(\pm\alpha\), \(\pm\beta\), \(\ldots\) \(\pm\nu\); \(n\) vero radicibus algebraicae \(\alpha'\), \(\beta'\), \(\ldots\) \(\nu'\); habebimus:
\[\begin{aligned} 2(\cos\alpha+\cos\beta+\ldots+\cos\nu)&=\alpha'+\beta'+\ldots+\nu' \\ 2(\cos 2\alpha+\cos 2\beta+\ldots+\cos 2\nu)&=\alpha'^{2}+\beta'^{2}+\ldots+\nu'^{2} \\ 2(\cos 3\alpha+\cos 3\beta+\ldots+\cos 3\nu)&=\alpha'^{3}+\beta'^{3}+\ldots+\nu'^{3} \\ \text{etc.}& \quad \text{etc.} \\ 2(\cos n\alpha+\cos n\beta+\ldots+\cos n\nu)&=\alpha'^{n}+\beta'^{n}+\ldots+\nu'^{n}. \end{aligned}\]

Sed jam finem imponamus disquisitionibus nostris. Quamvis enim plura adhuc de ejusmodi aequationibus fuerimus perscrutati et magna formularum, quibus goniometria haud mediocriter locupletari videtur, restiterit copia, urgente tamen tempore consultius duximus brevitati studere et in aliam potius occasionem, si qua forte sese praebuerit, ista rejicere.\Fn{In \Sp{Möbius}' hinterlassenen Papieren hat sich noch das Originalmanuscript seiner Habilitationsschrift aus dem Jahre 1815 vorgefunden. Dasselbe enthält im Anschlusse an den damals gedruckten Theil einen weiteren Abschnitt über die zugehörigen Differentialausdrücke (als Artt. 17--19), welcher hier zuerst veröffentlicht wird. A. d. H.}

\ShortRule
\Head{\HeadMark{6-h1513}{De relationibus inter variationes differentiales radicum et coefficientium aequationis periodicae}De relationibus inter variationes differentiales radicum et coefficientium aequationis periodicae.}
\SecKey{6-s17}§. 17. \Sp{Problema}. \emph{Ex datis radicum differentialibus invenire differentialia coefficientium.}

Differentiatione formularum \Go{or-6-s7}{art. 7}, \Go{or-eq-1475-5}{(5)} secundum radices \(\alpha+2\varkappa\pi\) illico habetur:
\[\begin{aligned} \frac{\partial\Sigma}{\partial\alpha}&=\frac{1}{2}, \\ \frac{\partial.a\operatorname{sc}A}{\partial\alpha}&=-\frac{1}{2}\operatorname{cs}(\frac{1}{2}\alpha-\Sigma')+\frac{1}{2}a'\operatorname{cs}(-\frac{1}{2}\alpha-A'), \\ \frac{\partial.b\operatorname{sc}B}{\partial\alpha}&=-\frac{1}{2}a'\operatorname{cs}(\frac{1}{2}\alpha-A')+\frac{1}{2}b'\operatorname{cs}(-\frac{1}{2}\alpha-B'), \\ \frac{\partial.c\operatorname{sc}C}{\partial\alpha}&=-\frac{1}{2}b'\operatorname{cs}(\frac{1}{2}\alpha-B')+\frac{1}{2}c'\operatorname{cs}(-\frac{1}{2}\alpha-C'), \\ &\text{etc.} \quad \text{etc.} \end{aligned}\tag{1}\] \NFolio{MB4}{412}et dehinc, eliminatis \(\operatorname{cs}\Sigma'\), \(a'\operatorname{cs}A'\), \(b'\operatorname{cs}B'\), \(c'\operatorname{cs}C'\), etc. ope formularum \Go{or-6-s7}{art. 7}, \Go{or-eq-1476-6}{(6)},
\[\begin{aligned} \frac{\partial.a\operatorname{sc}A}{\partial\alpha}&=\frac{1}{2}a\operatorname{cs}(-A)-\operatorname{cs}(\alpha-\Sigma), \\ \frac{\partial.b\operatorname{sc}B}{\partial\alpha}&=\frac{1}{2}b\operatorname{cs}(-B)-a\operatorname{cs}(\alpha-A)+\operatorname{cs}(2\alpha-\Sigma), \\ \frac{\partial.c\operatorname{sc}C}{\partial\alpha}&=\frac{1}{2}c\operatorname{cs}(-C)-b\operatorname{cs}(\alpha-B)+a\operatorname{cs}(2\alpha-A)-\operatorname{sc}\Sic{69}(3\alpha-\Sigma), \\ &\text{etc.} \quad \text{etc.} \end{aligned}\tag{2}\]
Patet autem, easdem formulas non minus valituras esse, si pro \(\alpha\) substituantur successive \(\beta\), \(\gamma\), \(\ldots\) \(\mu\).

Hinc facta earum omnium collectione obtinebimus:
\[\EqKey{or-eq-1516-3}\begin{aligned} d\Sigma&=\frac{1}{2}(d\alpha+d\beta+d\gamma+\ldots+d\mu), \\ d.a\operatorname{sc}A&=\{\frac{1}{2}a\operatorname{cs}(-A)-\operatorname{cs}(\alpha-\Sigma)\}d\alpha+\{\frac{1}{2}a\operatorname{cs}(-A)-\operatorname{cs}(\beta-\Sigma)\}d\beta+\ldots \\ d.b\operatorname{sc}B&=\{\frac{1}{2}b\operatorname{cs}(-B)-a\operatorname{cs}(\alpha-A)+\operatorname{cs}(2\alpha-\Sigma)\}d\alpha \\ &+\{\frac{1}{2}b\operatorname{cs}(-B)-a\operatorname{cs}(\beta-A)+\operatorname{cs}(2\beta-\Sigma)\}d\beta+\ldots \\ &\text{etc.} \quad \text{etc.} \end{aligned}\tag{3}\]

\SecKey{6-s18}§. 18. \Sp{Problema}. \emph{Datis differentialibus coefficientium invenire differentialia radicum.}

Aequationem formae (\(\Sun\)) (\Go{or-6-s4}{art. 4})
\[\begin{aligned} &\cos(n\varphi-\Sigma)-a[\cos(n-1)\varphi-A]\Sic{70}+b\cos[(n-2)\varphi-B]-\ldots \\ &\mp e\cos(\varphi-E)\pm f=\pm 2^{2n-1}\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi-\beta)\ldots\sin\frac{1}{2}(\varphi-\mu) \end{aligned}\]
secundum omnes ejus coefficientes atque radices differentiando ac deinde pro \(\varphi\) successive substituendo \(\alpha\), \(\beta\), \(\ldots\) \(\mu\), resultabit:
\[\EqKey{or-eq-1518-1}\begin{aligned} &\sin(n\alpha-\Sigma)d\Sigma-\cos(n-1)\alpha\,d.a\cos A-\sin(n-1)\alpha\,d.a\sin A+\ldots\pm df \\ &\quad=\mp 2^{2n-2}\sin\frac{1}{2}(\alpha-\beta)\sin\frac{1}{2}(\alpha-\gamma)\ldots\sin\frac{1}{2}(\alpha-\mu)d\alpha, \\ &\sin(n\beta-\Sigma)d\Sigma-\cos(n-1)\beta\,d.a\cos A-\sin(n-1)\beta\,d.a\sin A+\ldots\pm df \\ &\quad=\mp 2^{2n-2}\sin\frac{1}{2}(\beta-\alpha)\sin\frac{1}{2}(\beta-\gamma)\ldots\sin\frac{1}{2}(\beta-\mu)d\beta, \\ &\text{etc.} \quad \text{etc.} \end{aligned}\tag{1}\]
Quum vero \(\mp 2^{2n-2}\sin\frac{1}{2}(\alpha-\beta)\sin\frac{1}{2}(\alpha-\gamma)\ldots\sin\frac{1}{2}(\alpha-\mu)\) etiam obtineatur, si proposita aequatio differentietur secundum \(\varphi\), et deinde loco ipsius \(\varphi\) substituatur \(\alpha\), prodibit tandem
\NFolio{MB4}{413}\[d\alpha=\frac{\sin(n\alpha-\Sigma)d\Sigma-\cos(n-1)\alpha\,d.a\cos A-\sin(n-1)\alpha\,d.a\sin A+\ldots\pm df}{n\sin(n\alpha-\Sigma)-(n-1)a\sin[(n-1)\alpha-A]+(n-2)b\sin[(n-2)\alpha-B]-\ldots\mp e\sin(\alpha-E)},\tag{2}\]
qua in formula, si pro \(\alpha\) reliquae ponuntur radices \(\beta\), \(\gamma\), \(\ldots\) \(\mu\), reliquarum valores differentiales eliciuntur.

Aequationem (\(\Moon\)) simili modo tractantes habebimus:
\[\EqKey{or-eq-1519-3}\begin{aligned} &\pm 2^{m-2}\sin\frac{1}{2}(\alpha-\beta)\sin\frac{1}{2}(\alpha-\gamma)\ldots\sin\frac{1}{2}(\alpha-\mu)d\alpha= \\ &=\cos(\frac{1}{2}m\alpha-\Sigma)d\Sigma+\sin\frac{1}{2}(m-2)\alpha\,d.a\cos A-\cos\frac{1}{2}(m-2)\alpha\,d.a\sin A \\ &\quad-\ldots\mp\sin\frac{1}{2}\alpha\,d.f\cos F\pm\cos\frac{1}{2}\alpha\,d.f\sin F, \end{aligned}\tag{3}\]
sive
\[d\alpha=\frac{\cos(\frac{1}{2}m\alpha-\Sigma)d\Sigma+\ldots\pm\cos\frac{1}{2}\alpha\,d.f\sin F}{\frac{1}{2}m\cos(\frac{1}{2}m\alpha-\Sigma)-\frac{1}{2}(m-2)\cos[\frac{1}{2}(m-2)\alpha-A]+\ldots\pm\frac{1}{2}f\cos(\frac{1}{2}\alpha-F)}\Sic{71},\tag{4}\]
et similiter \(d\beta\), \(d\gamma\), \(\ldots\) \(d\mu\) exhibentur, pro \(\alpha\) substituendo successive \(\beta\), \(\gamma\), \(\ldots\) \(\mu\).

\SecKey{6-s19}§. 19. Apta combinatione relationum, quas inter differentialia radicum et coefficientium aequationis periodicae exsistere praecedentibus problematis (\Go{or-6-s17}{art. 17}, \Go{or-6-s18}{18}) ostendimus, magna sane ac paene miranda novarum formularum trigonometricarum profluit multitudo. Quamvis enim silentio praeterire non possumus, alias jamjam ab \Sp{Eulero} detectas esse formulas, quae a sequentibus nonnisi eo differunt, quod sint destitutae functionibus trigonometricis; tamen non solum eam ipsam ad has functiones translationem, verum etiam modum, quo eas derivandas statim docebimus, et qui non minori facilitate Eulerianis quoque formulis potest adaptari, nobis vindicare nos posse, parum abest quin credamus.

Ex formulis \Go{or-6-s18}{art. 18}, \Go{or-eq-1518-1}{(1)} prodeunt quotientes differentiales partiales:
\[\begin{aligned} \frac{\partial\alpha}{\partial f}&=\frac{1}{-2^{2n-2}\sin\frac{1}{2}(\alpha-\beta)\sin\frac{1}{2}(\alpha-\gamma)\ldots\sin\frac{1}{2}(\alpha-\mu)} \\ \frac{\partial\beta}{\partial f}&=\frac{1}{-2^{2n-2}\sin\frac{1}{2}(\beta-\alpha)\sin\frac{1}{2}(\beta-\gamma)\ldots\sin\frac{1}{2}(\beta-\mu)} \\ &\text{etc.} \quad \text{etc.} \\ \frac{\partial\mu}{\partial f}&=\frac{1}{-2^{2n-2}\sin\frac{1}{2}(\mu-\alpha)\sin\frac{1}{2}(\mu-\beta)\ldots\sin\frac{1}{2}(\mu-\lambda)}. \end{aligned}\]
His aequationibus additis, quum sit secundum \Go{or-6-s17}{art. 17}, \Go{or-eq-1516-3}{(3)}:
\[\frac{\partial\alpha}{\partial f}+\frac{\partial\beta}{\partial f}+\ldots+\frac{\partial\mu}{\partial f}=\frac{2\partial\Sigma}{\partial f} \quad \text{et} \quad d\Sigma=0,\] \NFolio{MB4}{414}quia in differentiatione radicum \(\alpha\), \(\beta\), \(\ldots\) \(\mu\) nonnisi coefficiens \(f\), non ergo \(\Sigma\), variabilis spectabatur, habetur pro pari numero quarumvis quantitatum \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\mu\):
\[\begin{gathered} \frac{1}{\sin\frac{1}{2}(\alpha-\beta)\sin\frac{1}{2}(\alpha-\gamma)\ldots\sin\frac{1}{2}(\alpha-\mu)}+\frac{1}{\sin\frac{1}{2}(\beta-\alpha)\sin\frac{1}{2}(\beta-\gamma)\ldots\sin\frac{1}{2}(\beta-\mu)} \\ +\ldots+\frac{1}{\sin\frac{1}{2}(\mu-\alpha)\sin\frac{1}{2}(\mu-\beta)\ldots\sin\frac{1}{2}(\mu-\lambda)}=0. \end{gathered}\]

Similiter additione aequationum
\[\begin{aligned} \frac{\partial\alpha}{\partial.e\operatorname{sc}E}&=\frac{\operatorname{sc}\alpha}{2^{2n-2}\sin\frac{1}{2}(\alpha-\beta)\sin\frac{1}{2}(\alpha-\gamma)\ldots\sin\frac{1}{2}(\alpha-\mu)} \\ \frac{\partial\beta}{\partial.e\operatorname{sc}E}&=\frac{\operatorname{sc}\beta}{2^{2n-2}\sin\frac{1}{2}(\beta-\alpha)\sin\frac{1}{2}(\beta-\gamma)\ldots\sin\frac{1}{2}(\beta-\mu)} \\ &\text{etc.} \quad \text{etc.} \\ \frac{\partial\mu}{\partial.e\operatorname{sc}E}&=\frac{\operatorname{sc}\mu}{2^{2n-2}\sin\frac{1}{2}(\mu-\alpha)\sin\frac{1}{2}(\mu-\beta)\ldots\sin\frac{1}{2}(\mu-\lambda)}, \end{aligned}\]
quum iterum habeatur:
\[\frac{\partial\alpha}{\partial.e\operatorname{sc}E}+\frac{\partial\beta}{\partial.e\operatorname{sc}E}+\ldots+\frac{\partial\mu}{\partial.e\operatorname{sc}E}=\frac{2\partial\Sigma}{\partial.e\operatorname{sc}E}=0,\]
prodit
\[\begin{aligned} \frac{\operatorname{sc}\alpha}{\sin\frac{1}{2}(\alpha-\beta)\ldots\sin\frac{1}{2}(\alpha-\mu)}&+\frac{\operatorname{sc}\beta}{\sin\frac{1}{2}(\beta-\alpha)\ldots\sin\frac{1}{2}(\beta-\mu)} \\ &+\ldots+\frac{\operatorname{sc}\mu}{\sin\frac{1}{2}(\mu-\alpha)\ldots\sin\frac{1}{2}(\mu-\lambda)}=0, \end{aligned}\]
ideoque etiam
\[\begin{aligned} \frac{\cos(\alpha-A)}{\sin\frac{1}{2}(\alpha-\beta)\ldots\sin\frac{1}{2}(\alpha-\mu)}&+\frac{\cos(\beta-A)}{\sin\frac{1}{2}(\beta-\alpha)\ldots\sin\frac{1}{2}(\beta-\mu)} \\ &+\ldots+\frac{\cos(\mu-A)}{\sin\frac{1}{2}(\mu-\alpha)\ldots\sin\frac{1}{2}(\mu-\lambda)}=0, \end{aligned}\]
\(A\) denotante quantitatem pro lubitu determinandam.

Ulterius autem hac via progrediendo generatim invenietur esse:
\[\begin{aligned} \frac{\cos(p\alpha-P)}{\sin\frac{1}{2}(\alpha-\beta)\ldots\sin\frac{1}{2}(\alpha-\mu)}&+\frac{\cos(p\beta-P)}{\sin\frac{1}{2}(\beta-\alpha)\ldots\sin\frac{1}{2}(\beta-\mu)} \\ &+\ldots+\frac{\cos(p\mu-P)}{\sin\frac{1}{2}(\mu-\alpha)\ldots\sin\frac{1}{2}(\mu-\lambda)}=0, \end{aligned}\]
dummodo sit \(p\) numerus integer ipso \(n\) minor.

\NFolio{MB4}{415}Omnes vero has formulas si addendo conjungimus, multiplicatas antea respective per factores arbitrarios \(z\), \(a\), \(b\), \(\ldots\), formulam multo adhuc generaliorem consequimur hanc:
\[\begin{aligned} &\frac{z+a\cos(\alpha-A)+b\cos(2\alpha-B)+\ldots+\cos(p\alpha-P)}{\sin\frac{1}{2}(\alpha-\beta)\sin\frac{1}{2}(\alpha-\gamma)\ldots\sin\frac{1}{2}(\alpha-\mu)} \\ +&\frac{z+a\cos(\beta-A)+b\cos(2\beta-B)+\ldots+\cos(p\beta-P)}{\sin\frac{1}{2}(\beta-\alpha)\sin\frac{1}{2}(\beta-\gamma)\ldots\sin\frac{1}{2}(\beta-\mu)} \\ &\text{etc.} \quad \text{etc.} \\ +&\frac{z+a\cos(\mu-A)+b\cos(2\mu-B)+\ldots+\cos(p\mu-P)}{\sin\frac{1}{2}(\mu-\alpha)\sin\frac{1}{2}(\mu-\beta)\ldots\sin\frac{1}{2}(\mu-\lambda)}=0, \end{aligned}\]
vel resolutis harum fractionum numeratoribus singulis in \(2p\) factores formae \(\sin\frac{1}{2}(\alpha-a)\) (\Go{or-6-s5}{art. 5}), ac dein quovis arcu duplicato:
\[\begin{aligned} &\frac{\sin(\alpha-a)\sin(\alpha-b)\sin(\alpha-c)\ldots\sin(\alpha-q)}{\sin(\alpha-\beta)\sin(\alpha-\gamma)\sin(\alpha-\delta)\ldots\sin(\alpha-\mu)} \\ +&\frac{\sin(\beta-a)\sin(\beta-b)\sin(\beta-c)\ldots\sin(\beta-q)}{\sin(\beta-\alpha)\sin(\beta-\gamma)\sin(\beta-\delta)\ldots\sin(\beta-\mu)} \\ &\text{etc.} \quad \text{etc.} \\ +&\frac{\sin(\mu-a)\sin(\mu-b)\sin(\mu-c)\ldots\sin(\mu-q)}{\sin(\mu-\alpha)\sin(\mu-\beta)\sin(\mu-\gamma)\ldots\sin(\mu-\lambda)}=0, \end{aligned}\]
dummodo elementorum \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\mu\) et \(a\), \(b\), \(c\), \(\ldots\) \(q\) numeri sint pares et prior major posteriori.

Eandem vero formulam non minus valituram, si uterque elementorum numerus sit impar et prior posteriori major, intelligitur ope aequationis differentialis \Go{or-6-s18}{art. 18}, \Go{or-eq-1519-3}{(3)} eodem modo in usum vocatae, quo supra tractabantur aequationes \Go{or-6-s18}{art. 18}, \Go{or-eq-1518-1}{(1)}.

\selectlanguage{latin}\frenchspacing
\UnitStart{7}{No. 7}{7. De minima variatione azimuthi stellarum circulos parallelos uniformiter describentium commentatio (1816)}
\Source{Leipzig, 1816. \emph{Gesammelte Werke}~IV (1887), pp.~417--434}
\PaperTitle{\NFolio{MB4}{417}De minima variatione azimuthi stellarum circulos parallelos uniformiter describentium commentatio.}
\Center{Lipsiae, 1816.}
\Center{\emph{Nebst der Selbstanzeige des Verfassers im dritten Bande der \Sp{Lindenau}-\Sp{Bohnenberger}'schen Zeitschrift für Astronomie, Tübingen 1817 S. 82--87.}}
\NFolio{MB4}{418}\Center{Commentatio qua ad audiendam orationem munus Professoris Astronomiae extraordinarii adeundi caussa \emph{de incrementis Analyseos per Astronomiam subortis} habendam cal. majis a. MDCCCXVI observantissime invitat}
\Center{M. \Sp{Augustus Ferdinandus Moebius} Astr. Prof. extraord. design.}
\SecKey{7-s1}\NFolio{MB4}{419}§. 1. Inter varias, quae recentiori tempore ad accuratiorem terrae dimensionem in usum vocatae sunt, operationes haud ultimum sibi locum vindicat determinatio azimuthi objecti terrestris ex observata ejus a sole vel stella aliqua distantia. Cognito enim simul observationis hujus tempore et dehinc computatis stellae a zenitho apparenti distantia et azimutho, observata denique objecti zenithali distantia, in triangulo sphaerico inter zenithum, stellae locum apparentem et objectum concepto tria innotescunt latera, ex quibus angulus ad zenithum inventus et stellae azimutho additus vel ab eo subtractus quaesitum objecti terrestris azimuthum nobis exhibet. Momentum autem his observationibus inprimis opportunum generaliter id esse intelligitur, quo stellae azimuthum minimas variationes subit. Ita enim fiet, ut etiam objecti azimuthum minoribus, quam, quibus alias, erroribus sit obnoxium.

Satis fuse de stellae loco ad determinationem azimuthi objecti terrestris aptissime eligendo disseruit celeb. \Sp{Delambre} in \emph{Base du Système métrique} pag. 151--156. Designatis polo, zenitho, stellae loco vero et objecto terrestri respective per \(P\), \(Z\), \(S\), \(G\), azimuthum objecti a meridiani parte boreali inceptum erit
\[PZG=PZS\pm SZG.\]
Jam errores, quibus azimuthum stellae \(PZS\) adfectum esse potest, \Sp{Delambre} invenit differentiatione aequationis:
\[\EqKey{or-eq-1531-A}\begin{gathered} \sin ZS.\sin PZS=\sin ZPS.\sin PS, \\ dPZS=dZPS.\cot ZPS.\operatorname{tang}PZS \\ -dZS.\cot ZS.\operatorname{tang}PZS+dPS.\cot PS.\operatorname{tang}PZS. \end{gathered}\tag{A}\]

His, et erroribus, qui in angulum \(SZG\) redundant, in summam collectis ita deinde argumentatur:

\emph{Le terme le plus important est celui qui dépend de l'angle horaire \(P\): or, la seule inspection du terme \(dP.\cot P.\operatorname{tang}Z\) fait voir qu'il} \NFolio{MB4}{420}\emph{faut éviter les observations aux environs du premier vertical; car alors \(Z\) différant peu de \(90^{\circ}\) le facteur \(\operatorname{tang}Z\) seroit très-considérable et la moindre erreur \(dP\) deviendroit très sensible; \(\ldots\) Quand l'angle \(P\) diffère peu de \(90^{\circ}\), ce terme doit être fort petit, et comme il change de signe à \(6^{h}\), on voit que dans les observations voisines du cercle de \(6^{h}\), les erreurs de la pendule sont très-petites et de signes contraires avant et après, en sorte qu'elles doivent se compenser et s'anéantir.}

At non animadvertisse videtur Vir celeb., quum distantia zenithalis \(ZS\) ex horario \(ZPS\) computetur, etiam harum quantitatum differentialia a se invicem pendeant, necesse esse. Quae quidem mutua relatio invenitur differentiatione aequationis:
\[\begin{gathered} \cos ZS=\cos ZPS.\sin ZP.\sin SP+\cos ZP.\cos SP, \\ dZS.\sin ZS=dZPS.\sin ZPS.\sin ZP.\sin SP, \\ dZS=dZPS.\sin ZP.\sin PZS, \end{gathered}\]
et facta in \Go{or-eq-1531-A}{(A)} substitutione:
\[dPZS=dZPS.\operatorname{tang}PZS\{\cot ZPS-\cot ZS.\sin PZS.\sin ZP\}+\cdots\]
Hic autem ipsius \(dZPS\) coefficiens, qui relationem variationis azimuthi ad variationem anguli horarii exprimit, neque pro \(PZS=90^{\circ}\) infinitus fieri, --- hoc enim casu expressio uncis inclusa ad nihilum reducitur, --- neque pro \(ZPS=90^{\circ}\) minimum semper valorem, ut ex sequentibus patebit, tenere dici potest.

Simile quiddam contendit etiam celeb. \Sp{Biot} in \emph{Astronomie physique}, Tom. I, pag. 318. Ibi enim operationem illam geodaeticam explicans addit, momentum, quo stellae angulus horarius sit \(=90^{\circ}\), observandae objecti a stella distantiae maxime opportunum esse. Tunc enim azimuthum stellae parum variari, propterea quod hoc loco stella a plano meridiani sit remotissima. Cui vero hujus argumentationis tenuitas non cadit in oculos? Verum quidem est, nostris regionibus angulum horarium, cui minima azimuthi variatio respondet, pro stellis non ultra quadraginta circiter gradus ab aequatore dissitis, paucis tantum gradibus quadrante majorem vel minorem esse. Quod tamen non idem valet pro terrae locis in vicinia aequatoris vel polorum sitis. Praeterea si declinatio stellae ab elevatione poli nonnisi parum superatur, angulus iste horarius admodum parvus evadit adeoque in nihilum abit, si declinatio elevationi aequalis fit.

De minima igitur azimuthi variatione quum non satis omnibus constare animadvertissem, in hanc rem paullo accuratius inquirere apud me constitui, eoque minus has disquisitiones publici juris facere \NFolio{MB4}{421}dubitavi, quo majorem elegantium relationum et formularum copiam id ipsum argumentum subministrabat.

\SecKey{7-s2}§. 2. \Sp{Problema}. \emph{Data elevatione poli dataque circuli paralleli declinatione, ea in parallelo invenire loca, in quibus stellae parallelum uniformiter describentis azimuthum tardissime variatur sive aequalibus temporis elementis minima incrementa capit.}

Vocentur
\[\begin{array}{llc} \text{elevatio poli} & & \varphi \\ \text{stellae} & \text{declinatio} & \delta \\ \text{»} & \text{altitudo} & \eta \\ \text{»} & \text{angulus horarius} & \tau \\ \text{»} & \text{azimuthum a meridie directione motus diurni numeratum} & \alpha \\ \text{»} & \text{angulus parallacticus} & \pi \end{array}\]
erit in triangulo sphaerico, cujus latera
\[90^{\circ}-\varphi, \quad 90^{\circ}-\delta, \quad 90^{\circ}-\eta,\]
et anguli his lateribus respective oppositi
\[\pi, \quad 180^{\circ}-\alpha, \quad \tau:\]
\[\EqKey{or-eq-1538-I}\sin\varphi\cos\tau=\operatorname{tang}\delta\cos\varphi+\cot\alpha\sin\tau,\tag{I}\]
\[\EqKey{or-eq-1538-II}\cos\pi=\sin\varphi\sin\alpha\sin\tau+\cos\alpha\cos\tau,\tag{II}\]
\[\EqKey{or-eq-1538-III}\sin\alpha\cos\eta=\cos\delta\sin\tau,\tag{III}\]
\[\EqKey{or-eq-1538-IV}\sin\varphi=\cos\pi\cos\eta\cos\delta+\sin\eta\sin\delta,\tag{IV}\]
\[\EqKey{or-eq-1538-V}\sin\eta=\cos\tau\cos\varphi\cos\delta+\sin\varphi\sin\delta.\tag{V}\]

Assumtis jam \(\delta\) et \(\varphi\) constantibus, \(\tau\) variabili, et \(\alpha\), \(\eta\), \(\pi\) a variabili \(\tau\), cujus differentiale primum constans ponendum est, dependentibus, erit differentiata formula \Go{or-eq-1538-I}{(I)} et in usum vocatis \Go{or-eq-1538-II}{(II)}, \Go{or-eq-1538-III}{(III)}, \Go{or-eq-1538-IV}{(IV)}:
\[\begin{aligned} d\alpha&=\frac{\sin\alpha}{\sin\tau}(\sin\varphi\sin\alpha\sin\tau+\cos\alpha\cos\tau)d\tau \\ &=\frac{\sin\alpha}{\sin\tau}\cos\pi d\tau \\ &=\frac{\cos\delta}{\cos\eta}\cos\pi d\tau \\ &=\frac{\sin\varphi-\sin\delta\sin\eta}{\cos\eta^{2}}d\tau \end{aligned}\]
et reiterata differentiatione:
\NFolio{MB4}{422}\[d^{2}\alpha=\frac{2\sin\varphi\sin\eta-\sin\delta-\sin\delta\sin\eta^{2}}{\cos\eta^{4}}\cos\eta d\eta d\tau.\]
Invenitur autem differentiata formula \Go{or-eq-1538-V}{(V)}:
\[\cos\eta d\eta=-\sin\tau\cos\varphi\cos\delta d\tau,\]
quo in praecedenti substituto prodit tandem quotiens differentialis secundus:
\[\frac{d^{2}\alpha}{d\tau^{2}}=\frac{\sin\delta\sin\eta^{2}-2\sin\varphi\sin\eta+\sin\delta}{\cos\eta^{4}}\sin\tau\cos\varphi\cos\delta,\]
quem si variatio azimuthalis \(d\alpha\) maximum vel minimum valorem obtinet, nihilo aequalem fieri constat. Hunc igitur quotientem annullando erit vel \(\sin\tau=0\), vel
\[\EqKey{or-eq-1539-1}\sin\delta\sin\eta^{2}-2\sin\varphi\sin\eta+\sin\delta=0,\tag{1}\]
quarum aequationum prior stellam in meridiano positam exhibet, ubi variationem azimuthalem maximam esse, omnibus notum. Altera suppeditat sinum altitudinis, quae minimae variationi respondet:
\[\EqKey{or-eq-1539-2}\sin\eta=\frac{\sin\varphi}{\sin\delta}\left\{1\pm\sqrt{1-\frac{\sin\delta^{2}}{\sin\varphi^{2}}}\right\}.\tag{2}\]

\SecKey{7-s3}§. 3. Jam vero ut valor ipsius \(\sin\eta\) ex hac formula realis emergat, debebit esse absolute
\[\sin\varphi>\sin\delta, \quad \text{sive} \quad \varphi>\delta.\]
Ex quo porro sequitur, ne \(\sin\eta\) limites \(\pm 1\) superet, signorum quantitati radicali praefixorum nonnisi negativum accipi posse. Neutiquam vero limites isti hoc loco sufficiunt. Arctioribus \(\sin\eta\) continetur, iis scilicet, quos in meridiano valores assequitur:
\[\sin(\delta+90^{\circ}-\varphi)=\cos(\varphi-\delta)\text{ et }\sin[\delta-(90^{\circ}-\varphi)]=-\cos(\varphi+\delta);\FnM{or15}\]\FnT{or15}{Idem ex eo quoque deduci potest, quod trium trianguli laterum, \(90^{\circ}-\varphi\), \(90^{\circ}-\delta\), \(90^{\circ}-\eta\), binorum summa tertio major esse debet.}
ita ut habeatur:
\[\sin\eta<\cos(\varphi-\delta), \quad \sin\eta>-\cos(\varphi+\delta).\]

Videamus igitur, quae novae exinde inter \(\varphi\) et \(\delta\) relationes intercedere debeant, ne \(\sin\eta\) hos terminos transgredi possit. Quum differentiae
\[\sin\eta-\cos(\varphi-\delta), \quad \sin\eta+\cos(\varphi+\delta)\] \NFolio{MB4}{423}oppositis signis adfectae esse debeant, earum productum erit:
\[\{\sin\eta-\cos(\varphi-\delta)\}\{\sin\eta+\cos(\varphi+\delta)\}<0,\]
et multiplicatione peracta:
\[\sin\eta^{2}-2\sin\varphi\sin\delta\sin\eta-\cos\varphi^{2}+\sin\delta^{2}<0.\]
Atqui liquet ex \Go{or-7-s2}{§. 2}, \Go{or-eq-1539-1}{(1)}:
\[\sin\delta^{2}\sin\eta^{2}-2\sin\varphi\sin\delta\sin\eta+\sin\delta^{2}=0,\]
qua aequatione a praecedenti subtracta reperitur:
\[\cos\delta^{2}\sin\eta^{2}-\cos\varphi^{2}<0.\]

Hinc duos alias\Sic{72} ipsius \(\sin\eta\) limites cognoscimus:
\[\sin\eta<\frac{\cos\varphi}{\cos\delta}, \quad \sin\eta>-\frac{\cos\varphi}{\cos\delta},\]
quibus comparatis cum limitibus prioribus, prodit:
\[\frac{\cos\varphi}{\cos\delta}>-\cos(\varphi+\delta), \quad -\frac{\cos\varphi}{\cos\delta}<\cos(\varphi-\delta),\]
vel
\[\frac{\cos\varphi}{\cos\delta}+\cos(\varphi+\delta)>0, \quad \frac{\cos\varphi}{\cos\delta}+\cos(\varphi-\delta)>0,\]
et dividendo per \(\cos\varphi\cos\delta\):
\[\operatorname{tang}\delta^{2}+2-\operatorname{tang}\varphi\operatorname{tang}\delta>0, \quad \operatorname{tang}\delta^{2}+2+\operatorname{tang}\varphi\operatorname{tang}\delta>0,\]
ergo:
\[(\operatorname{tang}\varphi\operatorname{tang}\delta-2-\operatorname{tang}\delta^{2})(\operatorname{tang}\varphi\operatorname{tang}\delta+2+\operatorname{tang}\delta^{2})<0,\]
et dividendo utrumque factorem per \(\operatorname{tang}\delta\):
\[(\operatorname{tang}\varphi-2\cot\delta-\operatorname{tang}\delta)(\operatorname{tang}\varphi+2\cot\delta+\operatorname{tang}\delta)<0.\]

Unde concludimus, si \(\eta\) intra limites \(\delta\pm(90^{\circ}-\varphi)\) occurrat, \(\operatorname{tang}\varphi\) intra limites \(\pm(2\cot\delta+\operatorname{tang}\delta)\) contineri. Simili autem ratiocinandi modo evincitur, si \(\eta\) limites illos superet, ideoque sit \(\sin\eta\) cosinuum \(-\cos(\varphi+\delta)\), \(\cos(\varphi-\delta)\) utroque vel major vel minor, fore tunc
\[(\operatorname{tang}\varphi-2\cot\delta-\operatorname{tang}\delta)(\operatorname{tang}\varphi+2\cot\delta+\operatorname{tang}\delta)>0,\]
et hanc ob rem \(\operatorname{tang}\varphi\) extra limites \(\pm(2\cot\delta+\operatorname{tang}\delta)\) obversaturam. Quibus tandem conficitur, quo pro datis \(\varphi\) et \(\delta\) minima azimuthi variatio locum habeat, requiri, ut sit absolute:
\[\varphi>\delta \quad \text{et} \quad \operatorname{tang}\varphi<2\cot\delta+\operatorname{tang}\delta.\]

\SecKey{7-s4}\NFolio{MB4}{424}§. 4. Ponendo
\[2\cot\delta+\operatorname{tang}\delta=\operatorname{tang}\psi,\]
patet, \(\psi\) pro positivo \(\delta\) eosdem positivos valores nancisci, quos pro negativo \(\delta\) negativos accipit, nunquam autem ad nihilum reduci posse. Habet igitur \(\operatorname{tang}\psi\) valores duos minimos sibi aequales et oppositos, qui inveniuntur resolutione aequationis
\[\operatorname{tang}\delta^{2}-\operatorname{tang}\delta\operatorname{tang}\psi+2=0.\]
Hinc enim cum prodeat
\[2\operatorname{tang}\delta=\operatorname{tang}\psi\pm\sqrt{\operatorname{tang}\psi^{2}-8},\]
sequitur minimus valor ipsius
\[\operatorname{tang}\psi=\sqrt{8},\quad\text{ unde }\quad\psi=70^{\circ}\,31'\,44'',\]
cui respondet
\[\operatorname{tang}\delta=\sqrt{2},\quad\delta=54^{\circ}\,44'\,8''.\]
Quum igitur generaliter debeat esse
\[\operatorname{tang}\varphi<\operatorname{tang}\psi,\]
elucet, si \(\varphi\) minimo isto ipsius \(\psi\) valore minor sit, pro quavis stella, quae ipso \(\varphi\) minorem declinationem habet, minimam azimuthi variationem revera adfore.

Sin vero est \(\varphi>70^{\circ}\,31'\,44''\), resolvatur primum expressio:
\[\operatorname{tang}\delta^{2}-\operatorname{tang}\delta\operatorname{tang}\varphi+2\]
in factores
\[(\operatorname{tang}\delta-\operatorname{tang}\delta')(\operatorname{tang}\delta-\operatorname{tang}\delta'').\]
Quo facto pro declinationibus, quae extra \(\delta'\) et \(\delta''\) cadunt, modo elevationem poli non superent, minima azimuthi variatio locum tenebit, neutiquam vero pro iis, quae intra hos limites obversantur. Sit enim primum declinatio \(D\) utraque \(\delta'\), \(\delta''\) vel major vel minor, differentiae
\[\operatorname{tang}D-\operatorname{tang}\delta',\quad\operatorname{tang}D-\operatorname{tang}\delta''\]
iisdem gaudebunt signis eamque ob caussam earum productum
\[\operatorname{tang}D^{2}-\operatorname{tang}D\operatorname{tang}\varphi+2>0,\]
ergo
\[\operatorname{tang}\varphi<2\cot D+\operatorname{tang}D.\]
At si \(D\) intra \(\delta'\) et \(\delta''\) cadit, differentiae istae diversis signis adfectae erunt, itaque productum
\[\operatorname{tang}D^{2}-\operatorname{tang}D\operatorname{tang}\varphi+2<0,\]
ex quo conficitur
\[\operatorname{tang}\varphi>\operatorname{tang}D+2\cot D.\] \NFolio{MB4}{425}Caeterum haec ratiocinia absolutos ipsorum \(\varphi\), \(\delta'\), \(\delta''\), \(D\) valores spectare, vix opus est, ut moneatur.

Ad numerice resolvendam aequationem
\[\operatorname{tang}\delta^{2}-\operatorname{tang}\delta\operatorname{tang}\varphi+2=0,\]
praestat, eam in hanc formam redigere calculo logarithmico magis adaptatam:
\[3\cos\varphi=-\cos(\varphi+2\delta)=\cos[180^{\circ}-(\varphi+2\delta)]=\cos(\varphi+2\delta-180^{\circ}).\]
Ponendo enim
\[3\cos\varphi=\cos\chi,\]
duo valores ipsius \(\delta\) statim eliciuntur:
\[\delta'=90^{\circ}-\frac{1}{2}(\varphi+\chi),\quad\delta''=90^{\circ}-\frac{1}{2}(\varphi-\chi).\FnM{or16}\]\par\nobreak \FnT{or16}{Prodit exinde horum valorum summa: \(\delta'+\delta''=180^{\circ}-\varphi\). Idem et hoc modo intelligitur, quod ex natura aequationis quadraticae sit: \[\operatorname{tang}\delta'+\operatorname{tang}\delta''=\operatorname{tang}\varphi,\quad\operatorname{tang}\delta'\operatorname{tang}\delta''=2.\] Ergo \[\operatorname{tang}(\delta'+\delta'')=\frac{\operatorname{tang}\delta'+\operatorname{tang}\delta''}{1-\operatorname{tang}\delta'\operatorname{tang}\delta''}=-\operatorname{tang}\varphi=\operatorname{tang}(180^{\circ}-\varphi).\]}

\noindent Ope hujus formulae adjectam tabulam computavimus, quae pro \(\varphi\) a \(70^{\circ}\,32'\) usque ad \(90^{\circ}\) binis gradibus accrescente, valores declinationum \(\delta'\), \(\delta''\), intra quas nulla datur minima azimuthi variatio, exhibet.
\[\begin{array}{|rr|rr|rr|}\hline \varphi & & \delta' & & \delta'' & \\ \hline 70^{\circ} & 32' & 54^{\circ} & 44' & 54^{\circ} & 44' \\ 72 & 0 & 43 & 0 & 65 & 0 \\ 74 & 0 & 35 & 54 & 70 & 6 \\ 76 & 0 & 30 & 16 & 73 & 44 \\ 78 & 0 & 25 & 18 & 76 & 42 \\ 80 & 0 & 20 & 42 & 79 & 18 \\ 82 & 0 & 16 & 21 & 81 & 39 \\ 84 & 0 & 12 & 9 & 83 & 51 \\ 86 & 0 & 8 & 3 & 85 & 57 \\ 88 & 0 & 4 & 1 & 87 & 59 \\ 90 & 0 & 0 & 0 & 90 & 0 \\ \hline\end{array}\]

\SecKey{7-s5}§. 5. Postquam, quomodo altitudo, cui minima azimuthi variatio respondet, inveniri possit, ostensum est, transeamus jam ad reliquarum trianguli partium, puta, anguli horarii, azimuthi et anguli parallactici determinationes. Quamvis enim inventa ista altitudine tria latera cognita sint, ex quibus anguli solitis trigonometriae praeceptis computari possint, tamen relatio ipsa ex natura minimae azimuthi \NFolio{MB4}{426}variationis inter trianguli partes intercedens formulas ad hanc ejus solutionem multo concinniores nobis suppeditat.

Introducantur in hunc finem altitudo stellae in primo verticali, quae audiat \(H\), et angulus tunc temporis horarius \(T\). Quae quidem quantitates per \(\varphi\) et \(\delta\) solutione trianguli rectanguli inter polum, zenithum et stellam in primo verticali positam hunc in modum definiuntur:
\[\EqKey{or-eq-1549-I}\sin H=\frac{\sin\delta}{\sin\varphi},\tag{I}\]
\[\cos T=\operatorname{tang}\delta\cot\varphi,\tag{II}\]
nec non praeterea habetur:
\[\EqKey{or-eq-1549-III}\cos H=\cos\delta\sin T,\tag{III}\]
\[\EqKey{or-eq-1549-IV}\sin H=\frac{\cos\delta}{\cos\varphi}\cos T.\tag{IV}\]

\SecKey{7-s6}§. 6. Hinc primum pro \(\sin\eta\) ex \Go{or-7-s2}{§. 2}, \Go{or-eq-1539-2}{(2)} accipiemus simplicissimam omnium relationem:
\[\sin\eta=\frac{1-\cos H}{\sin H}=\operatorname{tang}\frac{1}{2}H.\tag{1}\]

\emph{Est igitur sinus altitudinis, cui minima azimuthi variatio respondet, aequalis tangenti altitudinis dimidiae in primo verticali.}

Deinde pro \(\tau\) haberi constat:
\[\cos\tau=\frac{\sin\eta-\sin\varphi\sin\delta}{\cos\varphi\cos\delta},\]
et si expressiones
\[\sin\eta=\frac{1-\cos H}{\sin H},\quad\sin\varphi\sin\delta=\frac{\sin\delta^{2}}{\sin H},\]
substituuntur ac dein loco \(\cos H\), \(\sin H\) valores eorum ex \Go{or-7-s5}{§. 5}, \Go{or-eq-1549-III}{(III)}, \Go{or-eq-1549-IV}{(IV)} ponuntur:
\[\begin{aligned}\cos\tau&=\frac{\cos\delta-\sin T}{\cos\delta\cos T}=\frac{\cos\delta-\sin T}{\sin\delta}\operatorname{tang}\varphi\\ &=\frac{2\sin[45^{\circ}-\frac{1}{2}(T-\delta)]\sin[45^{\circ}-\frac{1}{2}(T+\delta)]\operatorname{tang}\varphi}{\sin\delta}.\end{aligned}\tag{2}\]
Porro invenitur azimuthi cosinus:
\NFolio{MB4}{427}\[\EqKey{or-eq-1552-3}\begin{aligned}\cos\alpha&=\frac{\sin\varphi\sin\eta-\sin\delta}{\cos\varphi\cos\eta}=\frac{\sin\eta-\sin H}{\cos\eta}\operatorname{tang}\varphi\\ &=\frac{\cos H(\cos H-1)}{\sin H\cos\eta}\operatorname{tang}\varphi=-\cos H\operatorname{tang}\eta\operatorname{tang}\varphi\\ &=\frac{-\operatorname{tang}\eta\operatorname{tang}\varphi}{1+2\operatorname{tang}\eta^{2}}=-\sin\frac{1}{2}H\sqrt{\cos H}\operatorname{tang}\varphi,\end{aligned}\tag{3}\]
ac denique cosinus anguli parallactici:
\[\EqKey{or-eq-1552-4}\begin{aligned}\cos\pi&=\frac{\sin\varphi-\sin\eta\sin\delta}{\cos\eta\cos\delta}=\frac{1-\sin\eta\sin H}{\cos\eta\sin H}\operatorname{tang}\delta\\ &=\frac{\operatorname{tang}\delta}{\cos\eta\operatorname{tang}H}=\frac{1}{2}\operatorname{tang}\delta\cot\eta=\frac{\sqrt{\cos H}}{2\sin\frac{1}{2}H}\operatorname{tang}\delta.\end{aligned}\tag{4}\]

\SecKey{7-s7}§. 7. Eadem fere concinnitate \(\eta\), \(\tau\), \(\alpha\), \(\pi\) auxiliari angulo parallactico primi verticalis exprimi possunt. Sed omissa harum expressionum evolutione, omnino nullis difficultatibus laborante, in praesenti sufficiat, nonnullas adhuc formulas ex prioribus derivare, quae tum per se inprimis dignae memoratu videbantur, tum etiam examini calculi prioribus superstructi commode inservire possunt.

E formula \Go{or-eq-1552-3}{(3)} habetur:
\[\EqKey{or-eq-1554-5}\begin{aligned}\cot\alpha&=-\frac{\cos H\sin\eta\operatorname{tang}\varphi}{\sin\alpha\cos\eta}=-\frac{\cos H\sin\eta\operatorname{tang}\varphi}{\cos\delta\sin\tau}\\ &=-\frac{\sin T}{\sin\tau}\sin\eta\operatorname{tang}\varphi,\end{aligned}\tag{5}\]
[\Go{or-7-s5}{§. 5}, \Go{or-eq-1549-III}{(III)}], nec non e formula \Go{or-eq-1552-4}{(4)}:
\[\EqKey{or-eq-1554-6}\begin{aligned}\cot\pi&=\frac{\operatorname{tang}\delta}{\sin\pi\cos\eta\operatorname{tang}H}=\frac{\operatorname{tang}\delta}{\sin\tau\cos\varphi\operatorname{tang}H}\\ &=\frac{\sin T}{\sin\tau}\operatorname{tang}\varphi\end{aligned}\tag{6}\]
[\Go{or-7-s5}{§. 5}, \Go{or-eq-1549-I}{(I)}, \Go{or-eq-1549-III}{(III)}], unde dividendo \Go{or-eq-1554-5}{(5)} per \Go{or-eq-1554-6}{(6)}:
\[\operatorname{tang}\pi\cot\alpha=-\sin\eta.\tag{7}\]
Aliam pro \(\cot\alpha\) expressionem nanciscimur ex \Go{or-7-s2}{§. 2}, \Go{or-eq-1538-I}{(I)}:
\[\cot\alpha=(\cos\tau-\operatorname{tang}\delta\cot\varphi)\frac{\sin\varphi}{\sin\tau}=\frac{\cos\tau-\cos T}{\sin\tau}\sin\varphi,\tag{8}\]
cui simillima pro \(\sin\eta\) ex \Go{or-eq-1554-5}{(5)} obtinetur haec:
\NFolio{MB4}{428}\[\sin\eta=\frac{\cos T-\cos\tau}{\sin T}\cos\varphi.\tag{9}\]

\SecKey{7-s8}§. 8. Ad majorem eorum, quae hucusque de minimae variationis azimuthi locis exposita sunt, dilucidationem visum est, paucis adhuc de curva disserere, quae pro data poli elevatione per ista parallelorum puncta ducitur. Aptissime autem in locum coordinatarum curvae eliguntur azimuthum et altitudo, quippe inter quas hanc aequationem locum habere vidimus:
\[\EqKey{or-eq-1555-1}\cos\alpha=\frac{-\operatorname{tang}\eta}{1+2\operatorname{tang}\eta^{2}}\operatorname{tang}\varphi=\frac{-\operatorname{tang}\varphi}{\cot\eta+2\operatorname{tang}\eta},\tag{1}\]
qua resoluta
\[\EqKey{or-eq-1555-2}\operatorname{tang}\eta=-\frac{\operatorname{tang}\varphi}{4\cos\alpha}\left\{1\pm\sqrt{1-\frac{8\cos\alpha^{2}}{\operatorname{tang}\varphi^{2}}}\right\}.\tag{2}\]

Differentiata deinde aequatione \Go{or-eq-1555-1}{(1)} habetur pro angulo \(\omega\), quo circulus verticalis curvam incidit:
\[\EqKey{or-eq-1556-3}\begin{aligned}\operatorname{tang}\omega&=\cos\eta\frac{d\alpha}{d\eta}=\frac{1-2\operatorname{tang}\eta^{2}}{(1+2\operatorname{tang}\eta^{2})^{2}}\cdot\frac{\operatorname{tang}\varphi}{\sin\alpha\cos\eta}\\ &=\frac{3\cos\eta^{2}-2}{(2-\cos\eta^{2})^{2}}\cdot\frac{\cos\eta\operatorname{tang}\varphi}{\sin\alpha}.\end{aligned}\tag{3}\]

Jam primum ope aequationis \Go{or-eq-1555-1}{(1)} facile est intelligere, curvam a singulis circulis horizonte, meridiano et verticali primo in duas partes aequales et similes dividi. Deinde patet, si elevationem poli borealem statuimus, pro altitudine positiva azimuthum in horizontis quadrantes boreales, pro negativa in australes incidere, curvam igitur hemisphaerii superioris nonnisi partem borealem, inferioris nonnisi australem occupare. Designatis porro horizontis punctis orientali, boreali et occidentali per \(O\), \(N\), \(W\), zenitho per \(Z\), quum pro \(\eta=0\) et \(\eta=90^{\circ}\) fiat \(\cos\alpha=0\), curvae pars supra horizontem posita, quam solam hic considerare sufficiet, transibit puncta \(O\), \(Z\), \(W\). Atqui pro \(\eta=0\) et \(\alpha=\pm90^{\circ}\) emergit ex \Go{or-eq-1556-3}{(3)}:
\[\operatorname{tang}\omega=\pm\operatorname{tang}\varphi,\]
et pro \(\eta=90^{\circ}\) et \(\alpha=\pm90^{\circ}\) fit
\[\operatorname{tang}\omega=0;\]
ergo primus verticalis \(OZW\) curvam in punctis \(O\) et \(W\) sub angulo poli elevationi aequali secat, et in puncto \(Z\) eam tangit.

His de curva in genere demonstratis, ad ejus formam penitius \NFolio{MB4}{429}cognoscendam necessarium erit, quinque casus distinguere, prouti scilicet
\[\operatorname{tang}\varphi=0,\quad<\sqrt{8},\quad=\sqrt{8},\quad>\sqrt{8},\quad=\infty.\]

\emph{A}) Si \(\operatorname{tang}\varphi=0\), h. e. sub aequatore, pro quovis \(\eta\) fit \(\cos\alpha=0\), ergo curva cum verticali \(OZW\) coincidit.

\emph{B}) Si
\[\operatorname{tang}\varphi<\sqrt{8},\quad\text{ sive }\quad\varphi<70^{\circ}\,31'\,44'',\]
maximus negativus valor ipsius \(\cos\alpha\) ex \Go{or-eq-1555-2}{(2)} apparet esse
\[=-\frac{\operatorname{tang}\varphi}{\sqrt{8}},\]
cui azimutho unicus ipsius \(\operatorname{tang}\eta\) valor respondet a poli elevatione independens:
\[\operatorname{tang}\eta=\sqrt{\frac{1}{2}},\quad\eta=35^{\circ}\,15'\,52''.\]
Substituto hoc valore in \Go{or-eq-1556-3}{(3)} prodit \(\operatorname{tang}\omega=0\); ergo curva in duobus punctis designatis per \(M\), \(M'\), quorum utriusque altitudo \(=35^{\circ}\,15'\,52''\), et quae a circulo \(ZN\) ad utramque partem aequaliter distant, a circulis verticalibus per \(M\), \(M'\) ductis tangetur. Hanc vero punctorum \(M\), \(M'\) a \(ZN\) distantiam, quoniam pro ea sit
\[\cos\alpha=-\frac{\operatorname{tang}\varphi}{\sqrt{8}},\]
eo minorem esse patet, quo magis \(\varphi\) ad limitem \(70^{\circ}\,31'\,44''\) adpropinquat. Pro quovis alio negativo ipsius \(\cos\alpha\) valore, qui maximo isto \(-\frac{\operatorname{tang}\varphi}{\sqrt{8}}\) minor est, aequatio \Go{or-eq-1555-2}{(2)} duos ipsius \(\operatorname{tang}\eta\) valores positivos exhibet, alterum \(<\sqrt{\frac{1}{2}}\), alterum \(>\sqrt{\frac{1}{2}}\).

Curva igitur, postquam horizontem in puncto \(O\) sub angulo aequatoris altitudini aequali transgressa est, primum versus boream tendere incipit. Maximam deinde a primo verticali distantiam in puncto \(M\) nacta, cursum versus zenithum dirigit, ad primum verticalem iterum adpropinquat, eumque in zenitho ipso tangendo assequitur. Quo facto inversa ratione per punctum \(M'\) ad horizontis punctum \(W\) revertitur.

\emph{C}) Si
\[\operatorname{tang}\varphi=\sqrt{8},\]
maximus ipsius \(\cos\alpha\) negativus valor hoc casu est \(=-1\), cui, ut supra, respondet
\NFolio{MB4}{430}\[\operatorname{tang}\eta=\sqrt{\frac{1}{2}}.\]
His vero valoribus in \Go{or-eq-1556-3}{(3)} substitutis, expressio pro \(\operatorname{tang}\omega\), quia ejus numeratori inest factor \(1-2\operatorname{tang}\eta^{2}\), denominatori factor \(\sin\alpha\), hinc indeterminata redditur. Ut igitur verus valor quantitatis
\[\frac{1-2\operatorname{tang}\eta^{2}}{\sin\alpha},\]
quam \(z\) vocabimus, eruatur, eliminetur \(\operatorname{tang}\eta\) combinatione aequationum:
\[\frac{1-2\operatorname{tang}\eta^{2}}{\sin\alpha}=z,\quad\cos\alpha=\frac{-\operatorname{tang}\eta}{1+2\operatorname{tang}\eta^{2}}\sqrt{8},\]
invenieturque omnibus rite reductis et dividendo denique per \(\sin\alpha^{2}\).
\[z^{2}\cos\alpha^{2}+4z\sin\alpha-4=0,\]
unde pro \(\alpha=180^{\circ}\) demanat
\[z=\pm2,\]
et facta in \Go{or-eq-1556-3}{(3)} substitutione:
\[\operatorname{tang}\omega=\pm\sqrt{3},\quad\omega=60^{\circ}\text{ et }120^{\circ}.\]

Liquet exinde, curvae puncta \(M\), \(M'\) hoc casu in verticali \(ZN\) in unum coire, cujus altitudo itidem \(=35^{\circ}\,15'\,52''\): in hoc autem puncto curvam cuspides nancisci, ita ut ejus rami, \(ZM\), \(OM\), \(ZM'\), \(WM'\) inter se et cum meridiano \(ZN\) sex angulos aequales circum hoc punctum faciant.

\emph{D}) Poli elevatione jam ultra \(70^{\circ}\,31'\,44''\) accrescente, \(\eta\) pro \(\alpha=180^{\circ}\) duos valores sortitur:
\[\eta'<35^{\circ}\,15'\,52''<\eta''.\]
Valorum autem, quos \(\eta\) pro quovis alio azimutho induit, alter erit \(>\eta''\), alter \(<\eta'\). Punctis igitur meridiani, quae his altitudinibus respondent, denotatis per \(m\), \(m'\), ita ut sit
\[Nm=\eta',\quad Nm'=\eta'',\]
curva, quae praecedenti casu etiam ex partibus una \(OMW\) et altera in se ipsam redeunte \(ZMZ\) constans spectari poterat, nunc separatis his partibus antea in \(M\) contiguis, in partes \(OmW\), et \(Zm'Z\) discessit. Deinde pro \(\alpha=180^{\circ}\), quum hoc casu non sit simul \(\operatorname{tang}\eta^{2}=\frac{1}{2}\), fit
\[\operatorname{tang}\omega=\infty,\] \NFolio{MB4}{431}eaque de re meridianus \(NZ\) curvam in punctis \(m\), \(m'\) sub rectis angulis secat. Omnes igitur paralleli intra puncta \(m\), \(m'\) obvii minima azimuthi variatione destituti sunt.

Congruunt haec cum iis, quae supra (\Go{or-7-s4}{§. 4}) de hoc casu disseruimus, minimam azimuthi variationem non pertinere ad parallelos, quorum declinatio \(>\delta'\) et \(<\delta''\). Deberet igitur esse:
\[\eta'=\delta'+\varphi-90^{\circ},\quad\eta''=\delta''+\varphi-90^{\circ},\]
ergo
\[\eta'+\delta''=\eta''+\delta'=\delta'+\delta''+\varphi-90^{\circ}=90^{\circ}\]
(vide notam ad \Go{or-7-s4}{§. 4}), et dehinc
\[\cot\eta'=\operatorname{tang}\delta''\text{ et }\cot\eta''=\operatorname{tang}\delta'.\]
Haec autem revera ita se habere, illico demonstrant, quae hic locum tenent, aequationes:
\[\begin{gathered}\operatorname{tang}\delta^{2}-\operatorname{tang}\delta\operatorname{tang}\varphi+2=0,\\ \cot\eta^{2}-\cot\eta\operatorname{tang}\varphi+2=0.\end{gathered}\]
Jam quo magis elevatio poli ad \(90^{\circ}\) accedit, eo magis punctum \(m'\) ad zenithum et punctum \(m\) ad horizontem adpropinquat, donec

\emph{E}) sub polo ipso curvae pars circularis \(Zm'Z\) in zenithum seu polum contrahatur, altera pars \(OmW\) cum horizonte coincidat.

\SecKey{7-s9}§. 9. Superest, ut minimae azimuthi variationis, cujus de loco in sphaera determinando satis dictum arbitramur, nunc quantitatem ipsam, puta intra minutum secundum temporis, investigemus.

Generaliter autem variationem azimuthi intra elementum temporis \(d\tau\) (\Go{or-7-s2}{§. 2}) vidimus esse
\[d\alpha=\frac{\cos\delta\cos\pi}{\cos\eta}d\tau.\]
Hinc ut eruatur variatio minima et maxima, cujus hoc loco simul rationem habebimus, pro \(\pi\) et \(\eta\) valores harum variationum loca spectantes in formula ista substituendi erunt. Et primum quidem pro maxima variatione, quae in meridiano locum habet, erit
\[\pi=0,\quad\eta=\delta\pm(90^{\circ}-\varphi),\]
unde
\NFolio{MB4}{432}\[\EqKey{or-eq-1568-1}\text{in culminatione superiori: }\quad d\alpha=\frac{\cos\delta}{\sin(\varphi-\delta)}d\tau,\tag{1}\]
\[\text{in culminatione inferiori: }\quad d\alpha=\frac{\cos\delta}{\sin(\varphi+\delta)}d\tau.\tag{2}\]

Pro minima contra variatione quum sit \Go{or-7-s6}{§. 6}, \Go{or-eq-1552-4}{(4)}:
\[\cos\pi=\frac{1}{2}\operatorname{tang}\delta\cot\eta,\]
prodibit:
\[d\alpha=\frac{\sin\delta}{2\sin\eta}d\tau=\frac{\sin\delta}{2\operatorname{tang}\frac{1}{2}H}d\tau.\tag{3}\]

Maximum jam functio
\[\frac{\sin\delta}{\sin\eta}=\sin\varphi\left(1+\sqrt{1-\frac{\sin\delta^{2}}{\sin\varphi^{2}}}\right),\]
constante poli elevatione, valorem assequitur pro \(\delta=0\), quo casu fit:
\[\frac{\sin\delta}{\sin\eta}=2\sin\varphi\text{ et }d\alpha=\sin\varphi d\tau.\]
Notari autem meretur hanc azimuthi variationem, quae in punctis horizontis orientali et occidentali locum tenet, eandem esse pro cujusvis alius stellae ortu et occasu. Statuendo enim \(\eta=0\) emergit (\Go{or-7-s2}{§. 2}, \Go{or-eq-1538-IV}{(IV)})
\[\cos\pi=\frac{\sin\varphi}{\cos\delta},\]
et dehinc variatio azimuthi
\[d\alpha=\cos\delta\cos\pi\sec\eta d\tau=\sin\varphi d\tau\]
a declinatione independens.

Minimus ipsius \(\frac{\sin\delta}{\sin\eta}\) valor intelligitur esse
\[=\sin\varphi\text{ pro }\delta=\varphi\text{ et }\eta=90^{\circ}.\]
Minima igitur minimarum variationum est
\[d\alpha=\frac{1}{2}\sin\varphi d\tau,\]
zenithum occupat, ideoque eundem locum, quem variatio azimuthi ejusdem paralleli maxima. Haec vero e formula \Go{or-eq-1568-1}{(1)} reperitur \(=\infty d\tau\). Cujus quidem dissensus ratio in eo consistit, quod, si de \NFolio{MB4}{433}maxima variatione quaeritur, zenithum pro meridiani puncto habendum est, ideoque ejus azimuthum \(=0\), vel \(=180^{\circ}\) ponendum. Pro minima contra variatione zenithum primi verticalis punctum esse vidimus (\Go{or-7-s8}{§. 8}), et dehinc ejus azimuthum \(=90^{\circ}\) vel \(=270^{\circ}\). Ex quo consequitur maximam hoc loco variationem et minimam toto quadrante inter se differre, verum igitur ipsius \(\infty d\tau\) valorem esse:
\[=90^{\circ}\pm\frac{1}{2}\sin\varphi d\tau.\]

\SecKey{7-s10}§. 10. Finem huic commentationi tabula imponat, exhibens pro elevatione poli Lipsiensi \(\varphi=51^{\circ}\,19'\,14''\), et quinis declinationum gradibus, maximas et minimas azimuthi intra temporis minutum secundum variationes. Divisimus hanc tabulam in tres partes, quarum prima pro australibus sive negativis declinationibus complectitur maximas variationes, minimis infra horizontem obversantibus. Secunda pars pro declinationibus positivis et altitudine poli minoribus maximas et minimas variationes continet una cum angulis \(\eta\), \(\tau\), \(\alpha\), \(\pi\), qui variationum minimarum in parallelis loca definiunt. Tertia denique exhibet variationes maximas azimuthi stellarum, quarum declinationes elevationem poli superant, et quibus minimas variationes deesse supra ostensum est.

Maximae variationes in culminatione superiori ab iis, quae in inferiori obveniunt, distinctae sunt litteris \(S\), \(I\). Hinc inde a maxima negativa, quae Lipsiae adhuc observari potest, declinatione usque ad positivam illi aequalem inferiores transitus, quandoquidem infra horizontem locum tenent, in tabula omissae sunt. Facillime tamen supplentur, quum pro \(\pm\delta\) variatio in transitu superiori aequalis sit variationi pro \(\mp\delta\) in transitu inferiori. Sic paralleli \(10^{\circ}\) ab aequatore distantis maximae variationes sunt \(22''4\), \(16''8\), minima \(11''6\).

Caeterum variationibus pro \(\delta>\varphi\) maximis in superiori culminatione signum negativum tributum est, quoniam his in locis azimuthum decrescit. Ad parallelum enim, qui intra polum et zenithum transit, duo circuli verticales tangentes duci possunt, eritque in paralleli parte ab his tangentibus intercepta inferiori azimuthi variatio positiva, in superiori negativa. In ipsis igitur tactionis punctis variatio nihilo aequalis est, et quamvis absolute, non tamen algebraice pro minima habenda. Algebraice enim minima horum parallelorum variatio est maxima negativa in culminatione superiori.

\NFolio{MB4}{434}\Head{\HeadMark{7-h1575}{Tabula pro φ = 51° 19′ 14′′}Tabula pro \(\varphi=51^{\circ}\,19'\,14''\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{|r|r|r|r|rr|rr|rr|rr|}\hline  & \multicolumn{2}{c|}{\text{Maximum}} & & & & & & & & & \\ \cline{2-3} \delta & \text{S.} & \text{I.} & & & & & & & & & \\ \hline -35^{\circ} & +12''3 & + & & & & & & & & & \\ 30 & 13\cdot1 & \text{infra horizontem} & & & & & & & & & \\ 25 & 14\cdot0 & & & & & & & & & & \\ 20 & 14\cdot9 & & & & & & & & & & \\ 15 & 15\cdot8 & & & & & & & & & & \\ 10 & 16\cdot8 & & & & & & & & & & \\ 5 & 18\cdot0 & & & & & & & & & & \\ 0 & 19\cdot2 & & \text{Min.} & \tau & & \eta & & \alpha & & \pi & \\ \hline +0^{\circ} & +19''2 & \text{infra horizontem} & +11''7 & 90^{\circ} & 0' & 0^{\circ} & 0' & 90^{\circ} & 0' & 38^{\circ} & 41' \\ 5 & 20\cdot7 & & 11\cdot7 & 91 & 6 & 3 & 13 & 94 & 0 & 38 & 44 \\ 10 & 22\cdot4 & & 11\cdot6 & 92 & 8 & 6 & 28 & 97 & 56 & 38 & 56 \\ 15 & 24\cdot5 & & 11\cdot4 & 92 & 52 & 9 & 49 & 101 & 46 & 39 & 18 \\ 20 & 27\cdot1 & & 11\cdot1 & 93 & 32 & 13 & 20 & 105 & 26 & 39 & 52 \\ 25 & 30\cdot7 & & 10\cdot8 & 93 & 38 & 17 & 6 & 108 & 51 & 40 & 44 \\ 30 & 35\cdot7 & & 10\cdot4 & 92 & 58 & 21 & 14 & 111 & 53 & 42 & 2 \\ 35 & 43\cdot7 & & 9\cdot8 & 91 & 7 & 25 & 58 & 114 & 22 & 44 & 1 \\ 40 & 58\cdot5 & +11''5 & 9\cdot2 & 87 & 11 & 31 & 41 & 115 & 57 & 47 & 11 \\ 45 & 96\cdot4 & 10\cdot7 & 8\cdot3 & 79 & 1 & 39 & 30 & 115 & 53 & 52 & 40 \\ 50 & 418\cdot4 & 9\cdot8 & 7\cdot0 & 55 & 58 & 55 & 22 & 110 & 23 & 65 & 42 \\ \varphi & & 9\cdot6 & 5\cdot8 & 0 & 0 & 90 & 0 & 90 & 0 & 90 & 0 \\ \hline +55^{\circ} & -134''1 & +9''0 & & & & & & & & & \\ 60 & 49\cdot7 & 8\cdot1 & & & & & & & & & \\ 65 & 26\cdot8 & 7\cdot1 & & & & & & & & & \\ 70 & 16\cdot0 & 6\cdot0 & & & & & & & & & \\ 75 & 9\cdot7 & 4\cdot8 & & & & & & & & & \\ 80 & 5\cdot4 & 3\cdot5 & & & & & & & & & \\ 85 & 2\cdot4 & 1\cdot9 & & & & & & & & & \\ 90 & 0\cdot0 & 0\cdot0 & & & & & & & & & \\ \hline\end{array}\]\par\endgroup

\selectlanguage{german}\frenchspacing
\UnitStart{8}{No. 8}{8. Selbstanzeige der vorstehenden Abhandlung von A. F. Möbius über die kleinsten Azimuthsänderungen (1817)}
\Source{\emph{Zeitschrift für Astronomie von Lindenau und Bohnenberger}~3 (1817). \emph{Gesammelte Werke}~IV (1887), pp.~435--440}
\PaperTitle{\NFolio{MB4}{435}Selbstanzeige der vorstehenden Abhandlung von A. F. Möbius über die kleinsten Azimuthsänderungen}
\Center{im dritten Bande der \emph{Zeitschrift für Astronomie und verwandte Wissenschaften}, herausgegeben von B. von \Sp{Lindenau} und J. G. F. \Sp{Bohnenberger}, Tübingen 1817. (Heft 1, S. 82--87.)}
Veranlassung zur Bearbeitung des in der kleinen Schrift \emph{De minima variatione Azimuthi commentatio}, \emph{Lipsiae} 1816, behandelten Gegenstandes gaben mir die nicht ganz richtigen Angaben der Herren \Sp{Delambre} und \Sp{Biot}, welche bei Auseinandersetzung der Methode, das Azimuth eines irdischen Objects durch Beobachtungen der Entfernung desselben von einem Himmelskörper zu bestimmen, die langsamste Veränderung des Azimuths desselben, welche hierzu am vortheilhaftesten ist, bei seinem Durchgang durch den Stundenkreis von \(90^{\circ}\) annehmen\Fn{\Sp{Delambre}, \emph{Base du système métrique}, p. 151--156; \Sp{Biot}, \emph{Astronomie physique}, Tome I, p. 318.}. Ich wählte daher die von mir darüber angestellten Untersuchungen als Stoff zur obigen kleinen Gelegenheitsschrift, zeigte darin die Ungründlichkeit jener Behauptungen über den Ort der kleinsten Azimuthsänderungen, gab sodann Formeln zur exacten Bestimmung dieses Ortes und der in ihm stattfindenden langsamsten Aenderung des Azimuths, und fügte zuletzt noch eine Tafel dieser Bestimmungen für die Leipziger Polhöhe bei.

Aufgemuntert durch die hochgeehrten Herren Herausgeber dieser Zeitschrift, denen ich im vorigen Jahre diese Abhandlung vorzulegen die Ehre hatte, theile ich die Resultate derselben und ihre nähere Entwickelung hier kürzlich mit.

Offenbar ergeben sich die Bestimmungen der kleinsten Azimuthsänderung für gegebene Polhöhe und Declination, wenn man Polhöhe, Declination und das erste Differential des Stundenwinkels constant, und das zweite Differential des Stundenwinkels\Sic{73} Null setzt. Die Entwickelung dieses zweiten Differentials findet sich, auf ähnliche Weise ausgeführt, schon in der, mir zur Zeit, als ich jenen Aufsatz schrieb, noch unbekannten, trefflichen Abhandlung des Herrn Steuerrath \NFolio{MB4}{436}\Sp{Soldner}: \emph{Neue Methode beobachtete Azimuthe zu reduciren}, nur dass ich zur Abkürzung der Rechnung noch den parallaktischen Winkel zu Hülfe nahm. Bedeuten nämlich \(\varphi\) die Polhöhe, \(\delta\), \(\eta\), \(\tau\), \(\alpha\), \(\pi\) Declination, Höhe, Stundenwinkel, Azimuth (vom Südpunkt an gerechnet) und parallaktischen Winkel des Sternes, so ist
\[\operatorname{tang}\delta\cos\varphi+\cot\alpha\sin\tau=\sin\varphi\cos\tau.\]

Diese Formel nach \(\tau\) und \(\alpha\) differentiirt giebt:
\[d\alpha=\frac{\sin\alpha}{\sin\tau}(\sin\varphi\sin\alpha\sin\tau+\cos\alpha\cos\tau)d\tau,\]
und wenn man darin
\[\frac{\sin\alpha}{\sin\tau}=\frac{\cos\delta}{\cos\eta}\]
setzt und für
\[\sin\varphi\sin\alpha\sin\tau+\cos\alpha\cos\tau\]
den ihm gleichen
\[\cos\pi=\frac{\sin\varphi-\sin\eta\sin\delta}{\cos\eta\cos\delta}\]
substituirt:
\[d\alpha=\frac{\sin\varphi-\sin\delta\sin\eta}{\cos\eta^{2}}d\tau.\]

Hieraus findet sich durch eine zweite Differentiation:
\[d^{2}\alpha=-\frac{\sin\delta\sin\eta^{2}-2\sin\varphi\sin\eta+\sin\delta}{\cos\eta^{4}}\cos\eta d\eta d\tau,\]
also, wenn man für \(\cos\eta d\eta\) seinen aus der Differentiation der Formel
\[\sin\eta=\cos\tau\cos\varphi\cos\delta+\sin\varphi\sin\delta\]
hergeleiteten Werth
\[\cos\eta d\eta=-\sin\tau\cos\varphi\cos\delta d\tau\]
setzt:
\[\frac{d^{2}\alpha}{d\tau^{2}}=\frac{\sin\delta\sin\eta^{2}-2\sin\varphi\sin\eta+\sin\delta}{\cos\eta^{4}}\sin\tau\cos\varphi\cos\delta.\]

Annullirt man nun diesen zweiten Differentialquotienten, so erhält man entweder \(\sin\tau=0\), also den Stern im Meridian, wo die Aenderung des Azimuths bekanntlich ein Maximum ist, oder
\[\sin\delta\sin\eta^{2}-2\sin\varphi\sin\eta+\sin\delta=0,\tag{\(\Sun\)}\]
eine Formel, die zur Bestimmung des Ortes der langsamsten Aenderung dient und den übrigen Untersuchungen zu Grunde gelegt wurde.

\NFolio{MB4}{437}Zuerst folgt hieraus, nach einigen leichten Transformationen, für die Berechnung der Höhe:
\[\operatorname{tang}(45^{\circ}-\frac{1}{2}\eta)=\sqrt[4]{\operatorname{tang}\frac{1}{2}(\varphi-\delta)\cot\frac{1}{2}(\varphi+\delta)},\tag{1}\]
und noch kürzer, wenn man die Höhe des Sternes im ersten Vertical, gleich \(H\), einführt, wo \(\sin H=\frac{\sin\delta}{\sin\varphi}\):
\[\sin\eta=\operatorname{tang}\frac{1}{2}H,\tag{2}\]
oder
\[\EqKey{or-eq-1584-3}\operatorname{tang}(45^{\circ}-\frac{1}{2}\eta)=\sqrt{\operatorname{tang}(45^{\circ}-\frac{1}{2}H)}.\tag{3}\]

Zur leichten Berechnung der Winkel des parallaktischen Dreiecks, ohne mich, wie dort geschah, auf die weitere Einführung der Hülfswinkel dieses Dreiecks, wenn der Stern im ersten Vertical steht, einzulassen, gebe man der Gleichung (\(\Sun\)) folgende Formen:
\[\EqKey{or-eq-1585-A}\sin\eta(\sin\varphi-\sin\eta\sin\delta)+\sin\varphi\sin\eta-\sin\delta=0,\tag{A}\]
\[\EqKey{or-eq-1585-B}\sin\delta\cos\eta^{2}+2(\sin\varphi\sin\eta-\sin\delta)=0.\tag{B}\]
Hierin für
\[\sin\varphi-\sin\eta\sin\delta\text{ und }\sin\varphi\sin\eta-\sin\delta\]
die bekannten Werthe
\[\cos\pi\cos\eta\cos\delta\text{ und }\cos\alpha\cos\varphi\cos\eta\]
substituirt, erhält man aus \Go{or-eq-1585-A}{(A)} resp. \Go{or-eq-1585-B}{(B)}
\[\EqKey{or-eq-1585-4}\sin\eta\cos\pi\cos\delta+\cos\alpha\cos\varphi=0,\tag{4}\]
\[\EqKey{or-eq-1585-5}\sin\delta\cos\eta+2\cos\alpha\cos\varphi=0,\tag{5}\]
folglich, wenn man \Go{or-eq-1585-5}{(5)} durch \Go{or-eq-1585-4}{(4)} dividirt:
\[\EqKey{or-eq-1585-6}\operatorname{tang}\delta=2\cos\pi\operatorname{tang}\eta,\tag{6}\]
und wenn man in \Go{or-eq-1585-4}{(4)} und \Go{or-eq-1585-5}{(5)} resp.
\[\frac{\cos\delta}{\cos\varphi}=\frac{\sin\alpha}{\sin\pi}\text{ und }\frac{\cos\eta}{\cos\varphi}=\frac{\sin\tau}{\sin\pi}\]
setzt:
\[\sin\eta\operatorname{tang}\alpha+\operatorname{tang}\pi=0,\tag{7}\]
\[\sin\delta\sin\tau+2\cos\alpha\sin\pi=0.\tag{8}\]

Anlangend die Relationen, welche zwischen \(\varphi\) und \(\delta\) stattfinden müssen, damit die aus ihnen nach den gegebenen Formeln zu berechnenden Grössen \(\eta\), \(\tau\), \(\alpha\), \(\pi\) reelle Werthe erhalten, so ist erstens \NFolio{MB4}{438}aus (\(\Sun\)) klar, dass für die Realität des Werthes von \(\eta\) nur erfordert wird, dass \(\sin\varphi^{2}>\sin\delta^{2}\), oder dass die Polhöhe absolut grösser als die Declination ist. Was zweitens die Bedingung für die Realität der Winkel \(\tau\), \(\alpha\), \(\pi\) des parallaktischen Dreiecks betrifft, so ist es hinreichend, diese Bedingung nur für einen Winkel, z. B. für \(\alpha\), zu entwickeln, indem sie für die beiden übrigen nothwendig dieselbe sein muss.

Man substituire in dieser Absicht in der bekannten Gleichung
\[\cos\alpha=\frac{\sin\varphi\sin\eta-\sin\delta}{\cos\varphi\cos\eta}\]
für \(\sin\delta\) seinen Werth aus der Formel (\(\Sun\)), so erhält man:
\[\cos\alpha=-\frac{\operatorname{tang}\varphi}{\cot\eta+2\operatorname{tang}\eta}.\]

Mithin muss \(\operatorname{tang}\varphi\) zwischen den beiden sich gleichen, aber entgegengesetzten Grenzen \(\pm(\cot\eta+2\operatorname{tang}\eta)\) enthalten sein. Erreicht \(\operatorname{tang}\varphi\) dieselben, so wird \(\cos\alpha=\pm1\), folglich \(\cos\pi=\pm1\), mithin nach der Formel \Go{or-eq-1585-6}{(6)}
\[\cot\eta=\pm2\cot\delta.\]
Dies substituirt, werden jene Grenzen
\[\pm(\operatorname{tang}\delta+2\cot\delta),\]
so dass also \(\operatorname{tang}\varphi\) absolut kleiner als \((\operatorname{tang}\delta+2\cot\delta)\) sein muss, wenn die Winkel des Dreiecks mögliche Werthe erhalten sollen.

Es ergiebt sich hieraus, dass für
\[\operatorname{tang}\varphi<\sqrt{8}\text{ oder }\varphi<70^{\circ}\,31'\,44''\]
diese Bedingung immer erfüllt wird; dass dagegen für Polhöhen, welche die angegebene Grenze überschreiten, je nachdem die Declinationen ausserhalb oder innerhalb der Wurzeln der Gleichung
\[\operatorname{tang}\delta^{2}-\operatorname{tang}\delta\operatorname{tang}\varphi+2=0\text{\FnM{or17}},\]\FnT{or17}{Heissen die Wurzeln dieser Gleichung \(\operatorname{tang}\delta'\) und \(\operatorname{tang}\delta''\), so findet sich \(\delta'+\delta''=180^{\circ}-\varphi\). Bezeichnet man ferner die diesen Declinationen zugehörigen Höhen mit \(\eta'\), \(\eta''\), so hat man in diesem Falle, wo \[\alpha=180^{\circ},\quad\eta'=\delta'+\varphi-90^{\circ},\quad\eta''=\delta''+\varphi-90^{\circ},\] auch \[\eta'+\delta''=\eta''+\delta'=\delta'+\delta''+\varphi-90^{\circ}=90^{\circ},\] also \[\cot\eta'=\operatorname{tang}\delta'',\quad\cot\eta''=\operatorname{tang}\delta',\] woraus ebenfalls die Identität der beiden Bedingungen \[\operatorname{tang}\varphi<\cot\eta+2\operatorname{tang}\eta\text{ und }\operatorname{tang}\varphi<\operatorname{tang}\delta+2\cot\delta\] erhellet.} \NFolio{MB4}{439}absolut genommen, enthalten sind, eine langsamste Aenderung des Azimuths stattfindet oder wegfällt.

Was endlich den Werth der langsamsten Aenderung selbst betrifft, so ist ihr allgemeiner Ausdruck
\[d\alpha=\cos\delta\cos\pi\sec\eta d\tau.\]
Setzt man hierin für \(\cos\pi\) nach \Go{or-eq-1585-6}{(6)} seinen Werth
\[\cos\pi=\frac{1}{2}\operatorname{tang}\delta\cot\eta,\]
so wird
\[d\alpha=\frac{\sin\delta}{2\sin\eta}d\tau,\]
und wenn man für \(\sin\eta\) den aus der Gleichung (\(\Sun\)) entnommenen Werth substituirt:
\[d\alpha=\frac{1}{2}\sin\varphi\left\{1+\sqrt{1-\frac{\sin\delta^{2}}{\sin\varphi^{2}}}\right\}d\tau.\]

Der grösste Werth dieses \(d\alpha\) ist daher gleich \(\sin\varphi d\tau\) für \(\delta=0\), und der kleinste gleich \(\frac{1}{2}\sin\varphi d\tau\) für \(\delta=\varphi\).

Um jetzt nach vollständiger Auseinandersetzung alles Dessen, was zur Bestimmung der kleinsten Azimuthsänderung nöthig ist, über die grössere oder geringere Unrichtigkeit der Annahme des Ortes derselben im Stundenkreis von \(90^{\circ}\), wie \Sp{Delambre} und \Sp{Biot} a. a. O. thaten, ein Urtheil zu fällen, so ergiebt sich in der That aus dem Vorigen, dass für \(\delta=0\), und wenn \(\cos\delta=\cot\varphi\) (also bei der Leipziger Polhöhe \(\varphi=51^{\circ}\,19'\) für \(\delta=36^{\circ}\,49'\)), der Ort der langsamsten Aenderung im Stundenkreis von \(90^{\circ}\) selbst liegt, dass ferner für dazwischen fallende Declinationen der Ort von diesem Stundenkreise in unseren Gegenden nur wenige Grade nordwärts abliegt\Fn{Die Declination für den am meisten nach Norden entfernt liegenden Ort findet sich für eine gegebene Polhöhe durch Auflösung der Gleichung: \[\operatorname{tang}\delta^{6}-3\Sic{74}\operatorname{tang}\delta^{2}\operatorname{tang}\varphi^{2}+\operatorname{tang}\varphi^{2}-\operatorname{tang}\varphi^{4}=0,\] und sodann der Stundenwinkel selbst aus der Formel \[\cos\tau=\frac{\operatorname{tang}\delta^{3}}{\operatorname{tang}\varphi}\Sic{75}.\] Für \(\varphi=51^{\circ}\,19'\) wird \(\delta=23^{\circ}\,19'\) und \(\tau=93^{\circ}\,40'\).}. Dagegen nimmt der Stundenwinkel des Ortes für Declinationen, welche den letzteren Werth übertreffen, fortwährend ab, und verschwindet zuletzt, wenn die Declination der Polhöhe selbst gleich wird. Und sodann findet auch jene geringe Entfernung des Orts vom Stundenwinkel \NFolio{MB4}{440}von \(90^{\circ}\) bei nicht allzugrossen Declinationen, in Ländern, die dem Aequator oder den Polen nahe liegen, durchaus nicht mehr statt.

Noch muss ich bemerken, dass, wie ich erst kürzlich gegen mein Vermuthen belehrt wurde, schon \Sp{Moivre} den Ort der langsamsten Azimuthsänderung in Untersuchung genommen hat, nämlich in seinen \emph{Miscellan. analyt.} libr. VII, cap. 2, probl. 3. Er bedient sich dabei einer stereographischen Projection, und sein Resultat ist die obige Formel \Go{or-eq-1584-3}{(3)}.

\selectlanguage{german}\frenchspacing
\UnitStart{9}{No. 9}{9. Beobachtungen auf der Königlichen Universitäts-Sternwarte zu Leipzig (1823)}
\Source{Leipzig, 1823. \emph{Gesammelte Werke}~IV (1887), pp.~441--476}
\PaperTitle{\NFolio{MB4}{441}Beobachtungen auf der Königlichen Universitäts-Sternwarte zu Leipzig}
\Center{mit vorausgeschickter Beschreibung der jetzigen Einrichtung dieser Sternwarte}
\Center{und einem Anhange geometrischen Inhalts}
\Center{von}
\Center{August Ferdinand Möbius}
\Center{ausserordentl. Professor der Astronomie und Observator.}
\Center{Mit einem Kupfer.}
\Center{Leipzig}
\Center{bei Carl Cnobloch}
\Center{1823.}
\NFolio{MB4}{442}\Center{Der geometrische Anhang findet sich im ersten Bande der \Sp{Gesammelten Werke} S. 389--398 abgedruckt.}
\NFolio{MB4}{443}Eines der vielen glänzenden Denkmäler, welche unser erhabener König seiner weisen Fürsorge und Freigebigkeit für die Wissenschaften gesetzt hat, ist die Leipziger Universitätssternwarte. Sie wurde in den Jahren 1787 bis 1790 auf dem, am südwestlichen Ende der Stadt gelegenen, Thurme des Schlosses \Sp{Pleissenburg} erbauet\Fn{Schon im Jahre 1711 hatte die philosophische Facultät auf die Erbauung eines \emph{Observatorii mathematici} angetragen. Da man aber keinen tauglichen Ort hierzu ausmitteln konnte, so verzögerte sich die Ausführung. \NPar Die erste Idee, auf dem Thurme der Pleissenburg eine Sternwarte aufzuführen, verdanken wir dem berühmten Astronomen, Abbé \Sp{Hell}, welcher bei seiner Durchreise durch Leipzig im Jahre 1769 den Thurm bestiegen und den Ausspruch gethan hatte, dass er noch keinen schicklicheren Ort zur Errichtung einer Sternwarte gesehen habe. \NPar Siehe darüber mit mehreren: \Sp{Schulze}, \emph{Abriss einer Geschichte der Leipziger Universität}. Leipz. 1802, S. 106. \Sp{Dolz}, \emph{Versuch einer Geschichte Leipzigs}. Leipz. 1818, S. 433.}. Die Höhe dieses Thurmes über dem Schlosshof, das Gebäude der Sternwarte nicht mit gerechnet, beträgt \(63\frac{1}{2}\) Leipziger Ellen. Noch vor der Mitte dieser Höhe erhebt er sich über die angrenzenden Gebäude als ein vollkommener Cylinder mit einem Durchmesser von 30, und einer Mauerstärke von \(4\frac{1}{2}\) Ellen.

Auf diesem Thurme wurde nun die Sternwarte selbst angelegt als ein runder Saal von 23 Ellen 14 Zoll Durchmesser und 11 Ellen 17 Zoll Höhe, mit acht, nach den vier Haupt- und vier ersten Nebengegenden gerichteten, Ausgängen, welche auf die mit einem eisernen Geländer versehene, 3 Ellen 8 Zoll breite Galerie führen. Im Umkreise des Saales wurden sechs kleine Cabinete eingerichtet, je zwei nach Mittag, Morgen und Abend, von denen die letzteren vier die grösseren astronomischen Instrumente, als einen nördlichen und einen südlichen Mauerquadranten, einen Zenithsector und ein Mittagsfernrohr erhalten sollten. --- Der Saal wurde mit einer Kuppel geschlossen und auf diese noch ein kleinerer, mehr zum Genuss der Aussicht als zu astronomischen Beobachtungen bestimmter, Saal von ebenfalls cylindrischer Form gesetzt, dessen Plattform, als der höchste, bequem \NFolio{MB4}{444}zugängliche Punkt Leipzigs, 94 Ellen über dem Niveau des Schlosshofes erhaben liegt.

Der Entwurf zu diesem Baue war von den Professoren \Sp{Borz} und \Sp{Hindenburg} gemacht, und die Ausführung von dem Baudirector \Sp{Dauthe} besorgt worden.

Mit Anfange des Jahres 1794 ward die Sternwarte der Universität übergeben und dabei der Professor \Sp{Rüdiger} als Observator, ingleichen zwei Studiosi als Gehülfen, von denen der eine, H. \Sp{Wechsler}, noch jetzt dieses Amt mit Eifer begleitet, und ein Aufwärter angestellt\Fn{Ausführlichere Nachricht über die ganze Einrichtung findet man in \Sp{Hindenburg}'s \emph{Archiv der reinen und angewandten Mathem.} 1. Band, S. 119 u. folgg.}.

Das nächste Erforderniss der neuen Sternwarte waren gute Instrumente. Der Ankauf der gedachten Meridianinstrumente erfolgte nicht, unter Anderem wahrscheinlich aus dem Grunde, weil man in den nächstfolgenden Jahren die Vorzüge ganzer Kreise vor Quadranten und anderen Sectoren immer mehr einsehen lernte. Statt deren wurde daher ein 17-zölliger Kreis von \Sp{Troughton} und nächstdem ein Spiegelsextant von demselben Künstler, eine Pendeluhr von \Sp{Vulliamy}, Achromate von \Sp{Cary} und \Sp{Berge}, ein Cometensucher von \Sp{Ramsden}, und andere Instrumente angeschafft. Auch wurde die Sternwarte durch den mathematischen Salon zu Dresden mit mehreren Instrumenten, vorzüglich Fernröhren, bereichert.

Eine ausgezeichnet glückliche Epoche für die Leipziger Sternwarte war das Jahr 1803, wo ihr der, als Sächsischer Gesandter in London angestellte, Geheime Rath und Graf \Sp{Hanns Moritz von Brühl} einen grossen Theil seiner trefflichen Sammlung astronomischer Instrumente und Bücher, von zweien ihm zugehörigen Observatorien in England, noch bei seinem Leben auf die grossmüthigste Art als Geschenk zueignete\Fn{Vergl. \emph{Monatl. Corresp.} VII. Band, Seite 167 und VIII. Bd., S. 270.}. Die vorzüglichsten unter diesen Instrumenten sind ein vierfüssiges Mittagsfernrohr von \Sp{Ramsden} und ein zweifüssiger Kreis von \Sp{Troughton}, und es war zur vollendeten Einrichtung unserer Sternwarte nur noch nöthig, diesen Instrumenten eine solide Aufstellung zu verschaffen.

Allein bald darauf erfolgten die insbesondere für Leipzig so verhängnissvollen Jahre des Krieges, und die unglücklichen dadurch herbeigeführten Verhältnisse traten auch hier hemmend in den Weg, so dass die trefflichen Instrumente noch lange Zeit ungenutzt bleiben mussten, und weder der (1809) verewigte \Sp{Rüdiger}, noch auch mein verdienstvoller Vorgänger (1811--1816) und verehrter Freund, der \NFolio{MB4}{445}jetzige Professor der Mathematik \Sp{Mollweide}, die Freude hatten, die Sternwarte in den erwünschten Stand gesetzt zu sehen.

Erst im Jahre 1817 konnten zu dem für die Aufstellung der Instrumente erforderlichen Baue thätige Anstalten getroffen werden. Nachdem ich das Jahr vorher als Professor und Observator angestellt worden war, wurde ich durch ein Rescript vom 22. Januar 1817 beauftragt, Vorschläge einzureichen, »wie nunmehr die Sternwarte zu mehrerer Gangbarkeit zu bringen und für ihren Zweck nutzbarer zu machen sein möchte.« Es begünstigten mich hierbei die Erfahrungen und Beobachtungen, die ich während einer, auf allerhöchste Veranlassung und königliche Kosten im J. 1816 unternommenen, astronomischen Reise gemacht hatte. Dadurch war mir zugleich das seltene Glück zu Theil geworden, die meisten ausgezeichneten Mathematiker und Astronomen Deutschlands persönlich kennen zu lernen, und ich freue mich, ihnen bei dieser Gelegenheit für die so mannigfachen von ihnen erhaltenen Belehrungen und praktischen Winke meine dankbaren Gesinnungen öffentlich bezeigen zu können.

Wie schon erinnert, waren dauerhafte Aufstellung des \Sp{Ramsden}schen Mittagsfernrohres und des \Sp{Troughton}'schen Kreises die Hauptpunkte, welche bei den zu machenden Vorschlägen berücksichtigt werden mussten. Die zwei Pfeiler für das erstere und die Säule für den letzteren mussten nothwendig ohne alle Verbindung mit dem Fussboden des Saales in die Thurmmauer selbst eingesetzt werden und, damit die Meridianspalten ununterbrochen fortgeführt werden konnten, entweder auf die Morgen- oder die Abendseite der Mauer zu stehen kommen. Schon früher hatte man daher den Vorschlag gethan, das Mittagsfernrohr auf der Morgen- und den Kreis auf der Abendseite aufzustellen, weil die Thurmmauer nicht breit genug ist, um, wie sonst gewöhnlich, beide Instrumente neben einander zu setzen. Allein diese Trennung der beiden Meridianinstrumente um den ganzen Durchmesser des Thurmes musste Nachtheile von mancherlei Art herbeiführen. Ich hielt es daher für gerathener, beide Instrumente auf einer Seite allein, und zwar auf der Ostseite wegen der häufigen Stürme von Abend her, schief hinter einander aufzustellen, so dass jedes seine eigene Meridianspalte erhielt.

Ich theilte meine Ideen über dieses und noch mancherlei Abänderungen, die an dem Gebäude der Sternwarte vorzunehmen mir nöthig schien, mehreren Astronomen mit. Unter den mir darauf bereitwilligst zugesendeten belehrenden Erwiederungen war mir insbesondere der Vorschlag des Herrn Steuerrath \Sp{Soldner}, Director der Sternwarte zu Bogenhausen bei München, sehr willkommen, nach welchem gedachte zwei Hauptinstrumente statt schief, gerade hinter \NFolio{MB4}{446}einander gestellt werden sollten. Die Folge hat die Trefflichkeit dieses Vorschlags vollkommen bewährt, indem der von mir vor \Sp{Soldner}'s Versicherung befürchtete Nachtheil, als ob bei Beobachtungen in der Nähe des Horizonts das eine Instrument dem anderen oft hinderlich fallen müsste, nur selten eintritt und durch den Vortheil, dass beide Instrumente nunmehr eine gemeinschaftliche Meridianspalte erhielten, gar sehr überwogen wird. Dir. \Sp{Soldner} hatte noch die Güte, die umständliche Darlegung seines Vorschlags mit mehreren praktischen Bemerkungen zu begleiten, wofür ich mich ihm, so wie den anderen Herren Astronomen, welche mich mit ihrem schätzbaren Rath unterstützten, stets dankbar verbunden achten werde.

Mein, durch des Director \Sp{Soldner} Vorschlag verbesserter, Plan fand Genehmigung und wurde in den darauf folgenden Jahren 1818 bis 1821 unter Leitung der Hrn. Oberlandbaumeister \Sp{Barth} und Landbauconducteur \Sp{Königsdörfer} wirklich ausgeführt, so wie auch in dieser Zeit die ganze Sternwarte wegen des, an nicht wenigen Stellen durch die Witterung erlittenen, Schadens einer sehr bedeutenden Reparatur unterworfen wurde.

\Figs{\OneFig{MB4_446.unnumbered}{}}
Um eine deutliche Vorstellung von dem zu den Meridianbeobachtungen eingerichteten Cabinet zu geben, habe ich den Grundriss desselben beigefügt. In diesem sind \(A\) und \(B\) die Theile der östlichen Wand des Gebäudes, welche vordem bis \(a\) und \(b\) sich \NFolio{MB4}{447}näherten und daselbst den östlichen Ausgang auf die Galerie bildeten. \(C\) und \(D\) waren zwei Cabinete, in \(c\) und \(d\) die Eingänge zu denselben, von denen \(C\) für einen nördlichen Mauerquadranten und \(D\) für ein Mittagsfernrohr, freilich nur in der südlichen Hälfte des Meridians zu gebrauchen, bestimmt waren. Diese beiden Cabinete wurden nun durch Wegnahme der Wände bei \(c\) und \(d\) in Eines umgeschaffen, welches in \(E\) seinen Eingang erhielt und durch Zufügung der Wände \(F\), \(G\), \(H\), über die Galerie hinweg bis an das eiserne Geländer in \(G\) fortgeführt wurde. Damit der Stand der Instrumente um so weniger von dem Hin- und Hergehen gefährdet wäre, wurde 8 Zoll hoch über dem steinernen Fussboden der Thurmmauer ein gedielter angelegt. Die Höhe des vorderen Theils \(CD\) des Cabinets über diesem breternen Fussboden beträgt \(6\frac{3}{4}\) Ellen. Die 13 Ellen hohe, von \(A\) bis \(B\) durchbrochene, östliche Hauptwand des Gebäudes wurde in der Höhe von \(3\frac{5}{8}\) Ellen durch einen gedrückten Bogen wieder vereinigt. Der neu angebaute Theil ist in der Mitte \(6\frac{1}{6}\) Ellen hoch und von da nach den Seiten etwas abgeflacht. In \(n\) und \(s\) erhebt sich \(2\frac{1}{2}\) Ellen hoch über dem breternen Fussboden die Meridianspalte und geht ohne Unterbrechung durch die Decke fort. Sie zu verschliessen, dienen zwei verticale und zwei Dach-Klappen, von denen letztere durch einen über der Decke angebrachten Hebelmechanismus, mittelst zweier Kurbeln bei \(k\) und \(l\) auf- und niedergewunden werden können. In \(G\) ist ein dreitheiliges Fenster, das aber für gewöhnlich mit Wachsleinwand verhangen ist. Auch kann noch durch die beiden auf den Saal gehenden, mit Laden verschliessbaren Fenster \(K\) und \(L\) das Cabinet erhellt werden.

In \(P\) und \(Q\) stehen die Pfeiler für das Mittagsfernrohr und in \(R\) die Säule für den Kreis. Erstere sind zwei abgestumpfte Pyramiden mit quadratförmiger Basis. Die Seiten der unteren Flächen betragen 19 Zoll und die der oberen 12 Zoll. Die Höhe der Pyramiden ist \(4\frac{1}{2}\) Ellen, wovon 3 Ellen über dem gedielten Fussboden hervorragen und folglich \(1\frac{1}{6}\) Ellen in die Thurmmauer eingelassen sind. Der Cylinder hat \(1\frac{1}{2}\) Ellen im Durchmesser, seine ganze Höhe beträgt \(2\frac{1}{2}\) Ellen und die Höhe seiner oberen Fläche über dem Fussboden 1 Elle 14 Zoll. Sämmtliche drei Säulen sind aus gutem, festem Sandstein von Mannsdorf (unweit Zeitz), und wurden in die Thurmmauer, welche sich von dem Kreis durch \(G\) bis an den Kreis \(CD\) erstreckt, mit aller möglichen Sorgfalt eingesenkt. --- In der Nische \(B\) ist die Uhr aufgestellt, deren Rückwand durch Schrauben mit der Wand des Gebäudes auf das Festeste verbunden wurde.

Noch eine Veränderung liess ich an der Mittagsseite der Sternwarte vornehmen. Hier waren rechts und links von dem Hauptausgange \NFolio{MB4}{448}auf die Galerie zwei Cabinete, von der Lage und Grösse, wie die vorhin gedachten \(C\) und \(D\). Von diesen wurde das Cabinet rechter Hand mit dem mittleren Raum zwischen beiden zu einem grösseren Zimmer vereinigt, in welchem Beobachtungen am südlichen Himmel, zu denen keine Instrumente von unveränderlichem Stand nöthig sind, als Beobachtungen von Finsternissen, Sternbedeckungen, u. s. w., angestellt werden können. Das Cabinet linker Hand, in welchem ein kleiner Windofen befindlich ist, wurde, als Arbeitszimmer für den Astronomen bei längerem Aufenthalt auf dem Thurme, beibehalten.

\ShortRule
Ich komme nunmehr zu den Instrumenten selbst, von denen ich diejenigen, welche in dem östlichen Cabinet aufgestellt sind, als die vorzüglichsten zuerst beschreiben will.

\Sp{Das Mittagsfernrohr von Ramsden}. (B.)\Fn{Dieses und die folgenden mit (B.) bezeichneten Instrumente gehören zu dem Geschenk des Grafen \Sp{Brühl}.}. Das Objectiv desselben hat 3 Zoll im Durchmesser und \(45\cdot3\) Zoll Brennweite. In dem Deckel des Objectivs ist eine kleinere ebenfalls verschliessbare Oeffnung von \(\frac{6}{8}\) Zoll Durchmesser. Ich brauche sie Nachts bei Sternen der ersten bis dritten Grösse, wodurch ihnen das zu starke und nicht völlig concentrirte Licht benommen wird, und die Fädenantritte sich schärfer beobachten lassen. Das im Brennpunkte des Objectivs befindliche Fadennetz besteht aus einem horizontalen und drei verticalen Silberfäden, deren gegenseitige Abstände in runder Zahl \(39''\) in Zeit für Sterne im Aequator betragen. Ich sah mich mehrmals genöthigt, neue Fäden einspannen zu lassen.

Von den beiden zum Fernrohr gehörigen Ocularen vergrössert das eine 40-, und das andere 73-mal\Fn{Ich fand diese Vergrösserungszahlen, so wie die weiter hin anzugebenden, nach einer ähnlichen Methode, wie die, welche \Sp{Littrow} im ersten Theile seiner \emph{Astronomie}, Seite 356, als von H. \Sp{Hebel}, einem jungen Mathematiker in Wien, erfunden anführt. Da dieses Lehrbuch wohl nicht allen Lesern dieser Blätter zur Hand ist, und jenes Verfahren seiner Einfachheit und Genauigkeit wegen Empfehlung verdient, so dürfte eine kurze Mittheilung desselben Mehreren willkommen sein. \NPar Man richte das Fernrohr nach einem entfernten Gegenstand des Horizonts, und stelle gleich vor das Ocular ein unbelegtes Spiegelglas vertical und gegen die Axe des Rohrs unter einem Winkel von ungefähr \(45^{\circ}\) geneigt, so wird man mit dem, nahe zwischen das Ocular und den Spiegel gebrachten, Auge das durch das Rohr auf den Spiegel fallende und von diesem zurückgeworfene, Bild des Gegenstandes nothwendig unter eben dem vergrösserten Winkel, wie durch das Rohr unmittelbar, erblicken. Die Grösse dieses Winkels kann man nun leicht bestimmen, indem man, durch das Spiegelglas sehend, auf einer, in einiger Entfernung dahinter gestellten, verticalen und mit dem Fernrohr parallelen Tafel die Endpunkte der Projection des Bildes bemerkt. Die Hälfte des gegenseitigen Abstandes dieser Punkte auf der Tafel, dividirt durch die Entfernung der Tafel vom Ocular, giebt die Tangente der Hälfte des gesuchten Winkels, und diese Tangente dividirt durch die Tangente des halben Winkels, unter welchem der Gegenstand dem blossen Auge erscheint, die Vergrösserungszahl. --- Am besten ist es, wie auch \Sp{Littrow} bemerkt, für diesen Gegenstand den Durchmesser des scheinbaren Feldes des Rohres selbst zu nehmen.}. Doch brauche ich nur die \NFolio{MB4}{449}schwächere Vergrösserung, weil bei Anwendung der stärkeren die beiden Seitenfäden gegen ihre Enden hin vom mittleren abwärts gekrümmt und farbig erscheinen, auch die Sterne am Tage bei weitem nicht mit der Deutlichkeit (oft auch gar nicht) sich zeigen, welche die schwächere gewährt. Bei dieser schwächeren Vergrösserung beträgt der Durchmesser des Sehfeldes einen Grad. Die optische Kraft des Rohres ist so stark, dass ich den Polaris auch zur Mittagszeit ziemlich gut sehen kann. Den Stern von der 3--4-ten Grösse, \(\beta\) Aquilae, habe ich noch den 28. November vorigen Winters in seiner Culmination, also 3 U. 19 Min. Nachmittags beobachtet. Vergl. \emph{Königsberger Beobachtungen}, erste Abtheil., Seite III.

Die horizontale Axe des Rohrs ist 34 Zoll lang, die Zapfen \(0\cdot8\) Zoll dick. Die Zapfen sind von Rothguss, so wie auch die Pfannen. Um die Friction möglichst zu schwächen, wird die Axe durch zwei vom Inspector \Sp{Blochmann} gefertigte Gegengewichte gehoben. Demungeachtet sind die Pfannen schon etwas ausgelaufen, was bei Anfang meiner Beobachtungen nicht der Fall war, und es dürfte bald nöthig sein, sie mit Steinen auslegen zu lassen.

An dem westlichen Pfeiler ist der eingetheilte Halbkreis angebracht, auf welchem man die Polarabstände mit Hülfe des Vernier bis auf \(1'\) ablesen kann. Die Fadenerleuchtung geschieht mittelst einer Lampe durch den östlichen Pfeiler und den östlichen Theil der Axe.

Zur Prüfung der Horizontalität der Axe wird eine Wasserwaage angehängt, bei welcher ein Theil der Scale \(0\cdot054\) Zoll gross ist. Um den, einem solchen Theile entsprechenden Winkel zu finden, beobachtete ich mehrmals den Polaris bei jedesmal vorher verstellter Axe und erhielt die Werthe:
\[0''38,\quad0''36,\quad0''40,\quad0''41,\quad0''39,\quad0''39,\]
wovon das Mittel: \(0''39\) in Zeit, oder \(5''8\) in Bogen ist.

Es wird in der ersten Abtheilung der \emph{Königsberger Beobachtungen} gelehrt, wie man mit Hülfe der Libelle die Gleichheit der Durchmesser der Zapfen prüfen kann. Ich habe diese Methode auch hier \NFolio{MB4}{450}angewendet, aber so gut als gar keinen Unterschied zwischen ihnen gefunden.

\Sp{Der astronomische Kreis von Trougthon\Sic{76}} (B.), das bei weitem schönste und vollendetste Instrument unserer Sternwarte\Fn{Einiges über diesen Kreis findet sich in \Sp{Hindenburg}'s \emph{Archiv der reinen und angewandten Mathematik}, III. Hft. 1795: \emph{Ueber die Untersuchung astronomischer Kreise; vom Herrn Grafen \Sp{von Brühl} \(\ldots\) Aus dem Englischen übersetzt, und mit einem Anhange und Anmerkungen begleitet, vom Herrn Obristwachtmeister \Sp{von Zach}.}}.

Das Gestell desselben ist ein horizontal stehender, massiver Ring von 6 Zoll Durchmesser, von welchem drei sehr starke Doppelradien auslaufen. Durch die vom Mittelpunkt des Ringes 15 Zoll entfernten Enden derselben gehen drei Schrauben, welche die Füsse des Instrumentes abgeben.

Auf diesem Gestell und fest mit ihm verbunden ruht eine horizontale Scheibe von 20 Zoll Durchmesser, mit einer jenem Ring entsprechenden Oeffnung. Der aufrecht stehende Rand der Scheibe trägt einen von 10 zu 10 Minuten eingetheilten Limbus, den Azimuthalkreis.

Innerhalb des Limbus bewegt sich um eine verticale Axe eine Scheibe mit zwei gegenüberstehenden Verniers, wodurch der Limbus von 10 zu 10 Secunden getheilt wird. Die verticale Axe ist ein mit der unteren Fläche der Scheibe verbundener, 15 Zoll langer, umgekehrter Kegel, der in dem erwähnten Ring und einer, unten am Ring befestigten, conischen Hülse spielt.

Auf dieser beweglichen Scheibe stehen vier, 20 Zoll hohe Säulen. Denken wir uns jetzt und in dem Verfolg der Beschreibung die Scheibe so gestellt, dass die eingetheilte Seite des Verticalkreises nach Morgen sieht, so fallen die Fusspunkte der Säulen in den westöstlichen Durchmesser der Scheibe.

Auf den beiden äusseren Säulen sind die Zapfenlager für den Verticalkreis befindlich, welche aus zwei unter einem rechten Winkel zusammenstossenden Ebenen bestehen. An der westlichen Säule ist ferner eine Röhre befestigt, in welcher ein 25 Zoll langes Bleiloth herabhängt, das in einem mit Weingeist zu füllenden Gefässe spielt und dessen Stand mittelst zweier Mikroskope unter rechtem Winkel beobachtet wird. Noch ist an dieser Säule das Gestell für die Lampe zur Erleuchtung des Sehfeldes durch die Axe angebracht.

Aus den oberen Enden der beiden inneren Säulen ragen zwei Rollen hervor, die durch Federn aufwärts gedrückt werden und, indem \NFolio{MB4}{451}sie die horizontale Axe des Kreises unterstützen, zur Verminderung des Drucks der Zapfen auf die Lager dienen.

Das Hauptstück des ganzen Instrumentes, der Verticalkreis, besteht aus zwei, \(3\frac{1}{4}\) Zoll von einander abstehenden Ringen, von denen jeder durch sechs Radien, die aus den Flächen der Ringe selbst gearbeitet sind, mit der horizontalen Axe verbunden ist. Unter sich sind diese Kreise durch 34, zwischen die Ringe und ihre Radien gesetzte Stäbchen vereinigt. Die Axe ist zwischen den Ringen cylindrisch und läuft von da nach beiden Enden conisch zu. Ihre Länge beträgt 16 Zoll und die Dicke ihrer Zapfen \(\frac{3}{4}\) Zoll. Durch die Axe zwischen den Ringen und mit beiden auf das Solideste verbunden geht das Fernrohr von 33 Zoll Brennweite und \(2\cdot2\) Zoll Oeffnung. Es gehören zu ihm drei Oculare von 100-, 57- und 43-maliger Vergrösserung. Das letztere Ocular ist prismatisch. Im Brennpunkt des Objectivs steht ein Netz von drei verticalen und eben so viel horizontalen Fäden. Ohnerachtet der Kleinheit des Objectivs habe ich mit diesem Fernrohr den Polaris zu jeder Stunde des Tages finden können. Die Nettigkeit seiner Bilder ist vorzüglicher als beim Mittagsfernrohr.

Die Eintheilung des Verticalkreises, welche nach der oben angenommenen Stellung des Instruments auf den östlichen Ring getragen ist, geht von \(90^{\circ}\) zu \(90^{\circ}\) in unverändertem Sinne von der Rechten nach der Linken fort, so dass je zwei entgegengesetzte Punkte des Kreises zu demselben zwischen 0 und 90 liegenden Grade gehören. Jeder Grad ist von 10 zu 10 Minuten getheilt.

An der inneren östlichen Säule, nahe bei dem untersten Punkt des Kreises, ist ein Index angebracht, verbunden mit der Vorrichtung zur Arretirung und sanften Bewegung des Kreises. Ist die Collimationslinie des Fernrohrs horizontal, so zeigt der Index auf \(0^{\circ}\) oder \(90^{\circ}\), und giebt überhaupt, wie aus der eben beschriebenen Eintheilung hervorgeht, bis auf 10 Minuten unmittelbar Zenithabstand oder Höhe an, je nachdem die eingetheilte Seite des Kreises zur Rechten oder Linken des Beobachters ist.

Um noch die einzelnen Minuten und Secunden ablesen zu können, befindet sich innerhalb jener Eintheilung ein zweiter, aus sehr feinen, \(5'\) von einander entfernten Punkten gebildeter Kreis. Ferner ruht auf der inneren östlichen Säule ein Aufsatz mit zwei horizontalen Armen, die an ihren Enden zwei mikroskopische Mikrometer tragen, und zur grösseren Festigkeit noch durch schief von der Säule ausgehende Stangen unterstützt sind. Durch diese Mikroskope sieht man Nichts von den Zahlen oder Strichen der erst erwähnten Eintheilung, sondern bloss die feinen Punkte, die hier um etwa \(\frac{3}{8}\) Zoll \NFolio{MB4}{452}von einander abzustehen scheinen. Im Brennpunkte jedes Mikroskops ist nun ein fester horizontaler Faden befindlich, der so zu berichtigen ist, dass er, wenn der Index auf einen Theilstrich, oder gerade mitten zwischen zwei Theilstriche fällt, einen Theilpunkt deckt. Zeigt aber, was im Allgemeinen der Fall ist, der Index anders, und deckt also der Faden keinen Theilpunkt, so wird der Abstand des, im rechten Mikroskop zunächst oberhalb, und im linken zunächst unterhalb des festen Fadens scheinbar liegenden, Punktes von ihm durch einen zweiten beweglichen Faden gemessen, der mittelst einer Schraube mit diesem Punkt zur Deckung gebracht wird. Ein in jedem Mikroskop seitwärts stehender, gezahnter Streifen giebt dann durch die Anzahl seiner zwischen beide Fäden fallenden Zähne die dem, was der Index am Limbus zeigt, zuzufügenden Minuten, und ein Index am Kopfe jeder Schraube, an einer mit der Schraube sich drehenden und in 60 gleiche Theile eingetheilten Scheibe, die Secunden. Die Schraubengänge sind von vollkommener Gleichheit unter sich, und die Schrauben selbst nach der \Sp{Ramsden}'schen Einrichtung mittelst einer Feder und Kette von allem todten Gange frei.\Fn{Von dem mikroskopischen Mikrometer, einer Erfindung \Sp{Ramsden}'s, hat die erste ausführliche Beschreibung der General \Sp{Roy} im 80-sten Bande der philosophischen Transactionen gegeben: \emph{An Account of the Trigonometrical Operation, whereby the Distance between the Meridians of the Royal Observatories of \Sp{Greenwich} and \Sp{Paris} has been determined. By Major-General \Sp{William Roy}}, \(\ldots\) Das zum Behuf der Winkelmessung bei dieser Triangulation von \Sp{Ramsden} construirte Instrument hatte dergleichen Mikrometer. Vergl. \Sp{Vince}, \emph{Treatise on practical Astronomy}, pag. 170. --- Wie der Graf \Sp{Brühl} in vorhin gedachter Schrift bezeugt, ist \Sp{Troughton} bei Verfertigung der mikroskopischen Mikrometer der Beschreibung von \Sp{Roy} gefolgt. Bei allen übrigen Theilen des Kreises hat er von anderen Künstlern Nichts entlehnt.}

Schon der Name des Verfertigers ist Bürge dafür, dass der Kreis mit keinen groben Theilungsfehlern behaftet ist. Dahin gehörige allgemeine Untersuchungen habe ich noch nicht angestellt. Dass er indess nicht ganz frei von Theilungsfehlern ist, geht daraus hervor, dass, wie mich wiederholte Messungen mit dem beweglichen Faden gelehrt haben, nicht alle Intervalle zwischen den Theilpunkten (\(5'\)) von ganz gleicher Grösse sind. Es zeigten sich dabei bis auf 4 Secunden gehende Unterschiede.

Auch sind nicht alle Punkte gleich gross; ihre Durchmesser wechseln zwischen 34 und 12 Secunden. Der wahrscheinliche Fehler, welcher bei Stellung des Fadens über einen Theilpunkt begangen werden kann, ist bei mir über eine halbe Secunde gross. Ich erhielt \NFolio{MB4}{453}ihn, indem ich bei festgestelltem Limbus den Faden zu mehreren Malen über denselben Punkt führte, und die verschiedenen Ablesungen unter einander verglich. Noch geringer, scheint es mir, würde dieser Fehler sein, wenn, wie es bei anderen Kreisen der Fall ist, statt der Theilpunkte Striche wären. Hat gegen diese der Faden eine sehr kleine Neigung, so kann man sicherlich schärfer und auch mit weniger Anstrengung des Auges den Faden so stellen, dass er immer an derselben Stelle von dem Theilstrich geschnitten wird.

Bekanntlich müssen der bewegliche Faden, und das zwischen ihm und dem Limbus befindliche Objectivglas des Mikroskops, eine solche Lage gegen einander haben, dass nicht nur das Bild des Limbus in die mit letzterem durch den Faden parallel gelegte Ebene fällt, sondern auch fünf Schraubenumdrehungen dem Intervall zweier auf einander folgender Theilpunkte des Limbus entsprechen. Letzteres genau für alle Intervalle zu erhalten, ist wegen der schon bemerkten, nicht überall stattfindenden vollkommenen Gleichheit der Intervalle unmöglich. Ich habe dabei keinen anderen Ausweg zu treffen gewusst, als dass ich gedachte Correction, so viel es sich thun liess, näherungsweise bewerkstelligte, bei den Beobachtungen den beweglichen Faden meistens über \Sp{beide}, dem unbeweglichen nächstliegende, Punkte führte, und den Ueberschuss über, oder das Deficit des somit gemessenen Intervalls an fünf Minuten, auf beide Abstände vom unbeweglichen Faden nach Verhältniss vertheilte.

Die Excentricität des Kreises habe ich \(4''\) gross gefunden. Indessen ist ihre Kenntniss zur Berechnung der Beobachtungen nicht weiter nöthig, da sie durch Zusammennahme der Ablesungen an beiden Mikrometern von selbst herausfällt. Dasselbe gilt auch von dem Collimationsfehler, indem ich jeden Stern zweimal, einmal vor seiner Culmination in der einen Lage des Kreises, das andere Mal nach der Culmination in der entgegengesetzten Lage, zu beobachten pflege.

Noch gehören zu dem Instrument zwei Libellen. Die eine derselben dient hauptsächlich, die Axe des Verticalkreises zu berichtigen. Zu diesem Zweck wird sie mit ihren beiden rechtwinklig ausgeschnittenen Füssen auf die Enden der Zapfen gestellt. Nächstdem ist sie auch so eingerichtet, dass man sie auf die horizontale Scheibe stellen und somit die Lage der verticalen Axe berichtigen kann. Die andere Libelle hängt an den beiden Trägern der Mikrometer und ist von vorzüglicher Güte. 70 Theile ihrer Scale gehen auf einen Zoll und ein solcher Theil entspricht \(1\cdot18\) Secunden. Sie erspart mir die Mühe, vor jeder Reihe von Beobachtungen die verticale Axe genau einzustellen, indem ihre Ablesungen, in den entgegengesetzten Lagen \NFolio{MB4}{454}des Kreises mit einander verglichen, die Abweichung der Axe von der Verticallinie geben, und hiermit sodann die beobachteten Zenithabstände corrigirt werden.

\Sp{Die Pendeluhr von Vulliamy}. Sie hat die \Sp{Graham}'sche ruhende Hemmung. Die Bahnen und Zapfenlöcher des Ankers, so wie auch die Zapfenlöcher des Steigrades sind mit Chalcedon ausgelegt. Das Pendel ist rostförmig, und besteht aus drei Stahl- und zwei Zinkstangen. Diese Uhr zeigte früher mittlere Zeit; seit ihrer nunmehrigen Aufstellung ist sie nach Sternzeit regulirt worden. Nach dem Aufzuge geht sie fünf Wochen fort, und ich habe alle Ursache, mit ihrem Gange zufrieden zu sein, indem die Differenzen des täglichen Ganges ein bis zwei Zehntheile Secunden, nur selten mehr betragen.

Diese drei bisher beschriebenen Instrumente, die vorzüglichsten und wichtigsten unserer Sternwarte, wurden zu Ende des Jahres 1820 aufgestellt, der Kreis und das Mittagsfernrohr durch Hrn. \Sp{Blochmann}, Inspector des mathematischen Salons zu Dresden, die Uhr durch Hrn. \Sp{Zademach}, hiesigen Rathsuhrmacher. Wie schon erinnert, sind die Gegengewichte am Mittagsfernrohr nebst dem dazu Gehörigen \Sp{Blochmann}'s Arbeit. Derselbe hat ferner für das Fernrohr am Kreis ein sehr schönes Mikrometer mit beweglichem Faden gefertigt. Die Peripherie der Schraube ist in 100 Theile getheilt und auf eine Umdrehung gehen \(42''3\). Der todte Gang der Schraube ist hier nicht nach \Sp{Ramsden}'s Einrichtung durch eine Uhrfeder und Kette, sondern nach einer Erfindung \Sp{Reichenbach}'s bloss durch ein federndes Blech gehoben.

Um die \Sp{Vulliamy}'sche Uhr hat sich Hr. \Sp{Zademach} noch dadurch verdient gemacht, dass er das Lager für die Pendelaufhängung mit der Rückwand des Gehäuses in Verbindung setzte, und ihm dadurch eine bedeutend grössere Festigkeit verschaffte. Auch habe ich die Geschicklichkeit dieses Künstlers späterhin mehrmals bei den anderen Instrumenten in Anspruch genommen, da er bei Aufstellung derselben zugegen gewesen und dadurch mit ihrer inneren Einrichtung und Behandlung bekannt geworden war. Die mannigfachen Dienste, die er dadurch der Sternwarte und mir, als Observator, erzeigt hat, verdienen dankbare Anerkennung.

In demselben östlichen Cabinet befinden sich noch:

\Sp{Ein Barometer von Troughton} (B.) nebst einem daran befestigten Thermometer. Den Stand des Quecksilbers in der Röhre des ersteren giebt ein Vernier bis auf \(0\cdot002\) eines engl. Zolls an. Der \NFolio{MB4}{455}Stand im Gefäss wird durch eine dabei angebrachte Spalte beobachtet und mittelst einer Schraube corrigirt.

\Sp{Zwei Thermometer}, das eine in der nördlichen verticalen Meridianspalte, das andere in der Uhr.

\Sp{Ein Secundenzähler}, den ich vorzüglich bei Beobachtungen im nördlichen Meridian gebrauche, wo mir die Uhr im Rücken steht.

Gehen wir jetzt in das Cabinet nach Süden. Hier ist auf

\Sp{einer parallaktischen Maschine von Dollond} (B.), welche die Declination und den Stundenwinkel bis \(30''\) genau angiebt,

\Sp{ein vierfüssiges Fernrohr}, ebenfalls von \Sp{Dollond} (B.), aufgestellt. Ursprünglich gehörte dieses Rohr nicht zu der Maschine, sondern ein anderes von etwas geringerem Werthe. Ich machte diese Umtauschung auf Hrn. \Sp{Blochmann}'s Anrathen, der noch ein Mikrometer, auf ähnliche Art, wie das vorhin beschriebene, nur in grösserem Maassstab construirt, hierzu lieferte. Eine Umdrehung der in 100 Theile getheilten Schraubenperipherie beträgt \(28''7\). --- Bei dem gegenwärtig mit der Maschine verbundenen Fernrohr, dem besten, welches die Sternwarte besitzt, ist der Durchmesser des Objectivs 4 Zoll. Es hat, nächst einer terrestrischen Ocularröhre, drei astronomische Oculare, die eine 70-, 150- und 260-malige Vergrösserung bewirken.

\Sp{Eine Pendeluhr von Naumann}. Sie ist nach mittlerer Zeit regulirt, hat ein Pendel von Holz und geht sehr regelmässig, obschon die Wand, an welcher sie befestigt ist, weit mehr dem Einfluss der Witterung frei steht, als dies bei der Uhr im östlichen Cabinet der Fall ist.

\ShortRule
Ausser den bisher beschriebenen Instrumenten besitzt die Sternwarte noch eine bedeutende Anzahl anderer. Unter ihnen zeichnen sich aus:

\Sp{Ein 17-zölliger Kreis von Troughton}. Er ist dem obigen grösseren im Ganzen ähnlich; nur hat der Verticalkreis statt der Mikrometer Verniers, mit denen man bis auf \(10''\) unmittelbar ablesen kann. Eben so geben die Verniers des Azimuthalkreises den zu messenden Bogen bis auf \(10''\) an.

\Sp{Ein Aequatorial von Ramsden} (B.), sehr schön und genau gearbeitet. Das Objectiv des dazu gehörigen Fernrohrs hat \(2\frac{1}{2}\) Zoll im Durchmesser und nur \(16\frac{1}{4}\) Zoll Focallänge. Der Declinationskreis, Aequator und Horizont haben alle 12 Zoll im Durchmesser.

\Sp{Ein 11-zölliger Spiegelsextant von Troughton} nebst mehreren künstlichen Horizonten.

\NFolio{MB4}{456}\Sp{Zwei achromatische Fernröhre von Cary und Berge}. Ihre Längen sind resp. \(45\cdot3\) und 46 Zoll.

\Sp{Drei zweifüssige Gregory'sche Spiegelteleskope}. Das eine derselben (B.) ist von \Sp{Mudge}, dem Bruder des berühmten Uhrmachers \Sp{Thomas Mudge}, seines Amts ein Chirurgus. (\emph{Monatl. Corresp.} VII, 169.) Die Verfertiger der beiden anderen sind mir unbekannt.

\Sp{Ein zweifüssiges Newton'sches Spiegelteleskop}.

\Sp{Zwei Ramsden'sche zweifüssige Cometensucher}, der eine von Gr. \Sp{Brühl}.

\Sp{Zwei Reisebarometer von Haas}. (B.)

\Sp{Eine Himmelskugel von Bode und eine Erdkugel von Sotzmann} entworfen, beide 13 Zoll im Durchmesser.

\Sp{Ein Declinatorium von Weikhardt}.

Es würde überflüssig sein, wenn ich alle die übrigen Instrumente, welche sich hier vorfinden, noch namhaft machen wollte. Die meisten derselben gehören einer früheren Zeit an, als zwei bewegliche Quadranten, mehrere nicht achromatische Fernröhre von beträchtlicher Länge, u. s. w., und sind in so fern wenigstens für die Geschichte der Astronomie interessant. Andere sind mehr für den Unterricht bestimmt, als zu eigentlichen Beobachtungen brauchbar. Schon aus den vorhin angezeigten geht zur Genüge hervor, wie reichhaltig die Leipziger Sternwarte mit Werkzeugen ausgerüstet ist, und dass, wenn ihr auch noch die Producte eines \Sp{Reichenbach} mangeln, sie doch bei ihrer nunmehrigen Einrichtung dem Fortgange der Wissenschaft auf sehr mannigfaltige Art nützlich werden kann.

Schliesslich muss ich noch mit einem Worte der ihr zugehörigen, sehr vollständigen astronomischen und mathematischen Bibliothek gedenken. Zu Ende des Jahres 1821 war sie zu 1436 Bänden angewachsen. Sie enthält beinahe alle vorzüglicheren Werke der neueren, und auch sehr viele, oft ganz seltene der älteren Zeit. Ein nicht unbeträchtlicher Theil derselben (365), worunter besonders viele kostbare englische Werke sich befinden, ist Geschenk des Grafen \Sp{von Brühl}. Mehrere andere treffliche Bücher wurden ihr durch ein Vermächtniss des Landkammerrath \Sp{Kregel von Sternbach}, durch den Appellationsrath D. \Sp{Trier}, und andere edeldenkende Freunde und Beförderer der Wissenschaft zu Theil. Ich bemerke nur noch, dass für die Vermehrung dieser Bibliothek, so wie für Anschaffung und Reparatur der Instrumente ein Jahrgeld von mehr als 200 Thlr. ausgesetzt ist.

\ShortRule
\NFolio{MB4}{457}\Head{\HeadMark{9-h1669}{Beobachtungen}Beobachtungen.}
Nicht ohne einiges Bedenken wage ich es, die ersten Früchte meiner astronomischen Thätigkeit dem Publicum vorzulegen, da ich vor meiner hiesigen Anstellung nur selten Gelegenheit hatte, mich in dem praktischen Theile der Wissenschaft zu vervollkommnen, und mir daher noch manche Erfahrung und manche Geschicklichkeit in der jetzt so hoch gesteigerten Beobachtungskunst abgehen mag. Was mich dieses Bedenken überwinden lässt, ist hauptsächlich der Wunsch, die schon einigemal von Astronomen geäusserten Klagen über Nichtbenutzung der schönen \Sp{Brühl}'schen Instrumente, nunmehr durch die That zu beschwichtigen, und die Hoffnung, gegenwärtige Probe, als Anfang hierzu, mit Nachsicht aufgenommen zu sehen. --- Dem durch diese Instrumente erreichbaren Grad von Genauigkeit mich immer mehr zu nähern, den Forderungen, welche die Wissenschaft an die Sternwarte jetzt thun kann, und somit den Absichten des erhabenen Begründers der Anstalt auf das Thätigste Genüge zu leisten, wird mein angelegentlichstes Bestreben sein.

\Head{\HeadMark{9-h1671}{I. Bestimmung der Mittagslinie}I. Bestimmung der Mittagslinie.}
Schon die vier Hauptwände des Gebäudes der Sternwarte liegen ziemlich richtig nach den vier Weltgegenden. Bei der Aufstellung des Mittagsfernrohres wurde, grösserer Genauigkeit willen, das, durch den Major \Sp{Aster} von dem Mittelpunkt der Sternwarte aus beobachtete, Azimuth des Kirchthurms zu Cröbern, einem \(\frac{5}{4}\) Meilen entfernten Dorfe (\(13^{\circ}\,21'\,38''\) östl.), zu Hülfe genommen. Als ich hierauf zu beobachten angefangen hatte, liess ich, als einstweiliges Meridianzeichen, an einem, in der Mittagslinie liegenden, Hause in Connewitz, \(\frac{1}{2}\) Meile von Leipzig entfernt, ein 17 Zoll hohes und 30 Zoll langes weisses Bret mit einem diagonalen und vier verticalen schwarzen Strichen befestigen. Auf diesem Brete wurde durch viele Beobachtungen des Polaris und anderer Sterne die Lage der Mittagslinie möglichst genau auszumitteln gesucht, und hierauf zu Ende October 1821, in geringer Entfernung vor jenem Hause, ein bleibendes Meridianzeichen \NFolio{MB4}{458}errichtet. Dieses besteht aus einer \(3\frac{1}{2}\) Ellen hohen abgestumpften quadratförmigen Pyramide. Die Seite des unteren Quadrats beträgt \(1\frac{1}{4}\), und die des oberen \(\frac{3}{4}\) Ellen. Die Pyramide ruht auf einer, \(\frac{1}{2}\) Elle über einem kleinen Hügel hervorragenden, quadratförmigen Basis, \(1\frac{1}{2}\) Ellen die Seite. An ihrem oberen Ende ist die Pyramide mit einer Bedachung versehen. Unmittelbar unter derselben ist an der, nach der Sternwarte zu liegenden, Seite ein 19 Zoll hohes Feld perpendikular ausgehauen, auf welchem rechts und links zwei schwarze Streifen, als Begrenzungen gezogen sind. Der dazwischen befindliche Raum bildet ein Rechteck von \(13\frac{1}{4}\) Zoll Breite, die von dem Ort des Mittagsrohres aus unter einem Winkel von \(19''2\) erscheint. Auf dieses Rechteck wird nun der mittlere Faden des Mittagsfernrohrs gerichtet, und seine Abweichung von der Mitte des Rechtecks aus dem Verhältniss der beiden durch ihn gemachten Abschnitte beurtheilt.

Ein zu dieser Schätzung nöthiges Element ist noch die Fadendicke. Um sie zu erhalten, spannte ich von dem nämlichen Draht zwei Fäden in das Blochmann'sche Mikrometer am Dollond'schen Fernrohr, und brachte mittelst der Schraube den dadurch beweglichen Faden mit dem anderen unbeweglichen zur Berührung. Ich drehte hierauf die Schraube weiter, bis jener mit diesem an den entgegengesetzten Rändern zur Berührung kam. Auf diese Weise gab die Differenz zwischen den Ablesungen bei der ersten und zweiten Berührung das Doppelte der scheinbaren Fadendicke bei dem Dollond, die sodann auf das Mittagsfernrohr nach dem Satz reducirt wurde, dass sich die scheinbaren Dicken desselben Fadens in zwei verschiedenen Fernröhren umgekehrt wie die Focallängen verhalten. Ich erhielt somit durch mehrmals wiederholte, und gut unter einander stimmende Messungen die scheinbare Fadendicke beim Mittagsfernrohr \(=7''1\).

Um nun das Verhältniss der beiden, durch den Faden gemachten Abschnitte des Feldes mit möglichster Schärfe und Leichtigkeit schätzen zu können, habe ich auf ein Blatt Papier das weisse Rechteck mit seinen schwarzen Begrenzungen, etwa 2 Zoll breit, gezeichnet und verschiebe diese Zeichnung auf einer Tafel, unter einem mit beiden Enden an der Tafel befestigten, den Faden vorstellenden, Streifen von schwarzem Papier, (dessen Breite sich also zu der des Rechtecks wie \(7\cdot1:19\cdot2\) verhält), bis dass dieses Bild dem durch das Fernrohr gesehenen vollkommen ähnlich ist. Ein Index an der Tafel giebt mir sodann an einer, auf dem Blatte gezeichneten, Scale unmittelbar die Abweichung des Fadens von der Mitte des Zeichens in Zehntheilen einer Zeitsecunde, und durch Schätzung bis auf \NFolio{MB4}{459}Hunderttheile zu erkennen, womit ich aber keineswegs auch die vollkommene Richtigkeit dieser Hunderttheile behaupten will.

Dass der bei Setzung des Meridianzeichens begangene Fehler, oder das Azimuth der verticalen Mittellinie des weissen Feldes, sehr klein sein müsse, davon hatten mich schon mannigfache Beobachtungen überzeugt, und es war nun noch übrig, die Grösse dieses Fehlers ausfindig zu machen. Eine nicht ganz leichte Aufgabe! Denn zu den Schwierigkeiten, welche der Natur der Sache nach mit der genauen Bestimmung eines sehr kleinen Fehlers verbunden sind, kommt hier noch dieses, dass an heiteren, dem Beobachten günstigen Tagen nur um die Zeit des Sonnenuntergangs, und auch dann nicht immer, das Zeichen deutlich und ohne Wallung gesehen werden kann, zu jeder anderen Tageszeit aber, und hauptsächlich früh, unruhig und nicht mit der zu Beobachtungen dieser Art erforderlichen Deutlichkeit erscheint. Nur bei bewölktem Himmel, und vorzüglich nach vorangegangenem Regen, lässt sich die Lage des Fadens gegen das Zeichen mit Schärfe bestimmen. Ferner habe ich bemerkt, dass an heiteren Tagen diese Lage kleinen Veränderungen unterworfen ist, indem Abends der Faden um ein Geringes scheinbar östlicher, als früh sich zeigt. Wahrscheinlich rührt dies von der ungleichen Ausdehnung des Thurmes durch die Sonnenwärme her, ein Umstand, dem ich in der Folge noch eine besondere Aufmerksamkeit zu widmen gedenke.

Unter solchen Verhältnissen konnte ich daher Originalbeobachtungen, ich meine Beobachtungen von Circumpolarsternen in ihrer oberen und unteren Culmination, zu einer genauen Bestimmung des gedachten Fehlers nicht anwenden, sondern musste mich mit der Methode der Rectascensionsdifferenzen begnügen. Ich wählte hierzu den Polarstern in seiner unteren Culmination, und \(\alpha\) Virginis, nicht nur weil diese Culminationen bloss um \(19'\) verschieden sind, und folglich eine kleine Abweichung des Ganges der Uhr von der Sternzeit keinen bedeutenden Einfluss hat, sondern auch, weil der eine Stern nahe beim Pol und der andere nicht weit vom Aequator entfernt ist. Auch habe ich noch einige Beobachtungen von \(\alpha\) Cassiopejae in der unteren Culmination, welche der des Polaris um \(27'\) vorangeht, damit verbunden.

Ich nahm nun zu diesen Beobachtungen, dem oben Bemerkten gemäss, die Jahreszeit, wo diese Sterne in den Abendstunden durch den Meridian gehen, und machte damit den 15. April, wo dieses gegen \(10\frac{1}{2}\) Uhr Ab. geschieht, den Anfang. Allein ich konnte die Beobachtungen nur bis gegen Ende Mai fortsetzen, weil später das Getreide auf den zwischen der Sternwarte und dem Zeichen gelegenen \NFolio{MB4}{460}Feldern so hoch gewachsen war, dass das Zeichen nicht gut mehr gesehen werden konnte.

Mein Verfahren war dabei folgendes. Heisse \(z\) das Azimuth des Zeichens, \(a\) das Azimuth des Instruments, oder der Winkel einer auf der Rotationsaxe senkrechten Ebene mit der Ebene des Meridians, \(c\) der Collimationsfehler, oder der Winkel der Collimationslinie mit jener Ebene. Alle drei Fehler seien übrigens in Zeitsecunden ausgedrückt, und positiv, wenn sie von Süden nach Osten fallen. Alsdann ist leicht einzusehen, dass die zu beobachtende Abweichung des Fadens von der Mittellinie des Zeichens in der gewöhnlichen Lage des Instruments \(=a+c-z\), dagegen nach Umlegung desselben \(=a-c-z\) sein wird. Die halbe Differenz dieser Abweichungen giebt den Collimationsfehler. Auf diese Weise wurde \(c\) Nachmittags bei bewölktem Himmel einigemal bestimmt.
\[\begin{array}{lr}\text{Den 19. April 1822} & a+c-z=-0''07 \\ \text{nach Umlegung des Instruments:} & a-c-z=+0\cdot17 \\ \text{und dann wieder in der gewöhnl. Lage:} & a+c-z=-0\cdot05\end{array}\]
woraus
\[c=-0''11\]
folgt.
\[\text{Den 24. April: }\left.\begin{aligned}a+c-z&=-0''19\\ a-c-z&=+0\cdot03\\ a+c-z&=-0\cdot16\end{aligned}\right\}c=-0''10.\]

Den 29. April fiel kurz vor Beobachtung des Polaris der Deckel vor dem Objectivglas zu und klemmte sich so, dass einige Gewalt nöthig war, um ihn zurückzuschieben. Hierdurch war die Lage der Rotationsaxe und folglich \(a\) wahrscheinlich ungestört geblieben; wohl aber hatte sich, wie zu erwarten, \(c\) geändert. Denn ich fand:
\[\text{den 1. Mai: }\left.\begin{aligned}a+c-z&=+0''05\\ a-c-z&=+0\cdot06\\ a+c-z&=+0\cdot07\end{aligned}\right\}c=0''00,\]
\[\text{den 11. Mai: }\left.\begin{aligned}a+c-z&=+0\cdot03\\ a-c-z&=+0\cdot03\\ a+c-z&=+0\cdot03\end{aligned}\right\}c=0''00,\]

den 23. Mai, wo aber die Luft etwas wallte:
\[\left.\begin{aligned}a+c-z&=-0''05\\ a-c-z&=+0\cdot03\end{aligned}\right\}c=-0''04.\]

Die zur Reduction der Seitenfäden auf den mittleren gebrauchten Abstände waren für Sterne im Aequator \(39''017\) und \(38''315\). Nachdem \NFolio{MB4}{461}ich hiermit die beobachteten Culminationszeiten der oben genannten Sterne verbessert hatte, so zog ich diese Zeiten nebst den, wegen Nichthorizontalität der Axe und wegen des Collimationsfehlers nöthigen, Correctionen von den, in den \Sp{Schumacher}'schen \emph{Hülfstafeln} angegebenen, geraden Aufsteigungen ab. Die Reste, welche mithin die Correction der Uhr und die Correction wegen des Azimuths des Instruments in sich begreifen, sind in folgender Tafel enthalten.
\[\begin{array}{r|r|r|r}1822 & \alpha\text{ Cassiop.} & \text{Polar.} & \alpha\text{ Virg.} \\ \hline\hline 15.\text{ Apr.} & & -53''7 & \\ 18.\phantom{\text{ Apr.}} & & -53\cdot3 & \\ 25.\text{\FnM{or18}} & & -1\cdot5 & +5''53 \\ 29.\phantom{\text{ Apr.}} & & +5\cdot1 & +2\cdot76 \\ 2.\text{ Mai} & -1''84 & -3\cdot4 & -1\cdot52 \\ 3.\phantom{\text{ Mai}} & -3\cdot02 & -6\cdot3 & -2\cdot63 \\ 5.\phantom{\text{ Mai}} & -5\cdot37 & -8\cdot5 & -5\cdot15 \\ 16.\phantom{\text{ Mai}} & -12\cdot56 & -15\cdot6 & -12\cdot38 \\ 21.\phantom{\text{ Mai}} & -15\cdot67 & -18\cdot3 & -14\cdot94 \\ 22.\phantom{\text{ Mai}} & -15\cdot16 & -16\cdot9 & -14\cdot97\end{array}\]\par\nobreak \FnT{or18}{Den 24. April ward die Uhr um \(1'\) zurückgestellt.}

Den 15. und 18. April war die Correction der Uhr \(-46''1\) und \(-49''2\). Heissen nun \(C\), \(P\), \(V\) die für irgend einen Tag zusammengehörigen Zahlen dieser Tafel, und \(u\) die dabei statthabende Correction der Uhr, so ist:
\[C=u+1\cdot69a,\quad P=u+22\cdot60a,\quad V=u+0\cdot89a,\]
folglich
\[a=\frac{P-V}{21\cdot7},\quad a=\frac{P-C}{20\cdot9},\quad a=\frac{C-V}{0\cdot80}.\]

Auf diese Weise suchte ich zuerst durch den Polaris und, die beiden ersten Tage ausgenommen, durch \(\alpha\) Virg. die Werthe von \(a\). Addirt man hierzu \(c\) und zieht von der Summe die, jeden Beobachtungstag gegen Abend beobachtete, Abweichung des Fadens \(=a+c-z\) ab, so bleibt \(z\) übrig. Nachstehende Tafel giebt die Resultate dieser Rechnung:
\[\begin{array}{r|r|r|r|r}1822 & a & c & a+c-z & z \\ \hline\hline 15.\text{ Apr.} & -0''34 & -0''11 & -0''40 & -0''05 \\ 18.\phantom{\text{ Apr.}} & -0\cdot18 & -0\cdot11 & -0\cdot18 & -0\cdot11 \\ 25.\phantom{\text{ Apr.}} & -0\cdot32 & -0\cdot10 & -0\cdot30 & -0\cdot12 \\ 29.\phantom{\text{ Apr.}} & +0\cdot10 & 0\cdot00 & +0\cdot22 & -0\cdot12 \\ 2.\text{ Mai} & -0\cdot09 & 0\cdot00 & -0\cdot07 & -0\cdot02 \\ 3.\phantom{\text{ Mai}} & -0\cdot17 & 0\cdot00 & 0\cdot00 & -0\cdot17 \\ 5.\phantom{\text{ Mai}} & -0\cdot16 & 0\cdot00 & +0\cdot09 & -0\cdot25 \\ 16.\phantom{\text{ Mai}} & -0\cdot15 & 0\cdot00 & -0\cdot11 & -0\cdot04 \\ 21.\phantom{\text{ Mai}} & -0\cdot16 & 0\cdot00 & +0\cdot05 & -0\cdot21 \\ 22.\phantom{\text{ Mai}} & -0\cdot09 & 0\cdot00 & +0\cdot13 & -0\cdot21\end{array}\]

\NFolio{MB4}{462}Die Verschiedenheit der somit für \(z\) erhaltenen Werthe ist grösser, als ich erwartet hatte, wovon wohl der Grund hauptsächlich in der Unruhe liegen mag, womit bei heiterem Himmel das Bild des Zeichens erscheint, und seine Lage gegen den Faden oft unter den Augen verändert. Das Mittel aus allen Werthen ist \(=-0''13\).

Die sechs Beobachtungen von \(\alpha\) Cassiop., auf eben die Weise mit den zugehörigen des Polaris verbunden, geben für \(z\) die Werthe:
\[-0\cdot01,\quad-0\cdot16,\quad-0\cdot24,\quad-0\cdot03,\quad-0\cdot17,\quad-0\cdot21,\]
woraus dasselbe Mittel \(-0''14\) folgt, wie zu vermuthen war. Dagegen kommen durch Verbindung von \(\alpha\) Virg. mit \(\alpha\) Cassiop., mit Ausschluss der zu sehr von einander abweichenden Beobachtungen vom 21. Mai, für \(z\) die Werthe:
\[-0\cdot33,\quad-0\cdot49,\quad-0\cdot36,\quad-0\cdot11,\quad-0\cdot37,\]
wovon das Mittel \(-0''33\) ist.

Wenn ich die zu Hülfe genommenen Tafeln für die geraden Aufsteigungen als richtig voraussetzen darf, so möchte die starke Abweichung dieses Werthes von \(z\) von dem vorigen vielleicht von einiger Unregelmässigkeit in der Figur der Zapfen herrühren. Darauf mit Rücksicht genommen, dass sich die Fädenantritte bei \(\alpha\) Cassiop. und \(\alpha\) Virg. viel schärfer als bei dem Polaris beobachten lassen, will ich einstweilen der ersteren Bestimmung \(-0\cdot13\) den doppelten Werth der letzteren \(-0\cdot33\) beilegen, und folglich im Mittel
\[z=-0''20\]
setzen, wonach also das Meridianzeichen um \(0\cdot20\) Zeitsecunden, d. h. um 2 Zoll zu weit westlich stände.

Zum Schlusse dieses Abschnitts noch folgende Bemerkungen über das Mittagsfernrohr.

Den Collimationsfehler kann ich lange Zeit unverändert beibehalten. Dies bestätigen auch die vorhin darüber angeführten Beobachtungen, --- welche zugleich als Beweis von der Genauigkeit meines Verfahrens, die Lage des Fadens gegen das Zeichen zu schätzen, dienen können. --- Die Aenderungen des Fehlers im Azimuth sind gering, und nur sehr selten geschieht es, dass sich der Faden von der Mitte des Feldes bis an die schwarzen Begrenzungen entfernt. Ist die Unveränderlichkeit des Collimationsfehlers ein Beweis von dem soliden Bau des Instruments, so folgt aus den geringen Abweichungen im Sinne des Azimuths, dass auch die Aufstellung des Instruments, ungeachtet der 63-elligen Höhe über dem Erdboden, als sehr solid betrachtet werden darf. Bedeutender sind die Aenderungen der Lage der Axe gegen den Horizont, so dass ich fast vor je zwei, um ein Paar Stunden von einander liegenden, Beobachtungen sie zu untersuchen genöthigt bin.

\NFolio{MB4}{463}\Head{\HeadMark{9-h1689}{II. Bestimmung der Polhöhe}II. Bestimmung der Polhöhe.}
Es dürfte, wenigstens in geschichtlicher Hinsicht, nicht uninteressant sein, wenn ich der Darlegung der von mir in dieser Absicht angestellten Beobachtungen die früheren, mir zu Gesicht gekommenen Angaben der Leipziger Polhöhe vorangehen lasse. Grosse Uebereinstimmung ist dabei freilich nicht zu finden, abgesehen auch davon, dass bei den meisten die Stelle der Beobachtung nicht angegeben ist, und der Durchmesser der eigentlichen Stadt, die Vorstädte nicht mitgerechnet, in der Richtung des Meridians etwa eine halbe Minute beträgt.

Die älteste Bestimmung der Leipziger Polhöhe ist wahrscheinlich diejenige, welche uns \Sp{Tycho} in seinen \emph{Progymnasmatis} aufbewahrt hat. Er sagt daselbst Libr. I, cap. IX, pag. 380 der 1648 zu Frankfurt erschienenen Ausgabe, wo er von den zu Wittenberg gemachten Beobachtungen des neuen Sternes in der Cassiopeja handelt, und die Wittenberger Polhöhe aus der Leipziger durch die Entfernung beider Städte und ihren Positionswinkel zu bestimmen sucht: »\emph{Elevationem Poli Lipsensem praestantiss. olim ejus Academiae Mathematicus Johannes Homelius}\Fn{\Sp{Joh. Hommel}, den man den Euklides seiner Zeit nannte, war ein Schwiegersohn des berühmten \Sp{Joachim Camerarius}. Er (\dag\ 1564) und \Sp{Moriz Steinmetz} (\dag\ 1584) waren die ersten Professoren der Mathematik zu Leipzig und lehrten zu gleicher Zeit öffentlich. \Sp{Schulze}, \emph{Abriss einer Geschichte der Leipz. Univ.} S. 302 und 48.} \emph{adinvenit esse P. 51. I. 17.}« Und bald nachher: »\emph{Esse autem cum Homeliana Lipsensi elevatione \(\ldots\) standum, magna diligentia, quam idem Homelius in fabricandis et tractandis Organis Mathematicis Mechanicè adhibuit \(\ldots\) probabile reddit; et is per Solis Altitudinem maximam atque minimam hanc sedulò perscrutatus est, ut ipsemet cognovi, cum ante annos plus minus} 25\Fn{1562 bis 65.}, \emph{Lipsiae studiorum gratia commemorarer\Sic{77} \(\ldots\) Altitudinem Solis maximam in Solstitio aestivo adinvenit P. 62. I. 11. Minimam in hyberno P. 15. I. 15 \(\ldots\)}« Hieraus folgt mit Vernachlässigung der Parallaxe und Refraction die schon erwähnte Polhöhe von \(51^{\circ}\,17'\). \Sp{Tycho} leitet dann allein aus der grössten Sonnenhöhe, wozu er \(1\frac{1}{3}\) Min. als Sonnenparallaxe addirt, und aus der von ihm selbst gefundenen grössten Abweichung der Sonne, \(23^{\circ}\,31\frac{1}{2}'\), die Leipziger Polhöhe \(=51^{\circ}\,19'\) ab. Er setzt nämlich (pag. 40) die Horizontalparallaxe der Sonne im Apogäum auf \(2^{\circ}\,54'\Sic{78}\); dagegen lässt er für die Sonne, nach der pag. 39 stehenden Tafel, über \(45^{\circ}\) Höhe (bei Sternen über \(19^{\circ}\), pag. 216) keine \NFolio{MB4}{464}Refraction mehr stattfinden. Vergl. \Sp{Kästner's} \emph{Geschichte der Mathematik}, 2. Band, S. 620.

Ob nun schon diese Annahmen gar sehr von der Wahrheit abweichen, so kommt doch eben das Resultat \(51^{\circ}\,19'\) heraus, wenn man beide Beobachtungen \Sp{Hommel's} mit der richtigen Refraction berechnet. Die Schiefe der Ekliptik ergiebt sich dabei zu \(23^{\circ}\,29'5\), welche der wahren, die damals stattfinden musste, \(23^{\circ}\,30'0\), näher kommt, als die von \Sp{Tycho} angewendete.

Um vieles unrichtiger findet sich die Polhöhe in den von \Sp{Tycho} begründeten, aber erst nach seinem 1601 erfolgten Tode von \Sp{Kepler} im Jahre 1627 herausgegebenen \emph{Rudolphinischen Tafeln}, wo sie \(=51^{\circ}\,24'\) angegeben ist.

\Sp{Riccioli} legt in seiner \emph{Geographia reformata} (Venetiis 1672, pag. 301) \Sp{Hommel's} Beobachtung der grössten Sonnenhöhe, die er als im Jahre 1560 gemacht angiebt, zum Grunde, und schliesst daraus mit einer Höhenparallaxe von \(6''\) und der Schiefe der Ekliptik von \(23^{\circ}\,30'\,20''\), die Polhöhe \(=51^{\circ}\,19'\,14''\).

Dieser \Sp{Hommel-Riccioli}'schen Bestimmung sind die meisten Astronomen lange Zeit hindurch gefolgt. So findet sie sich in den astronomischen Tafeln von \Sp{de la Hire} (1. Ausg. 1702, 2. Ausg. 1727) und \Sp{Cassini} (1740). Ja, in dem Längen- und Breiten-Catalog der \emph{Connaissance des tems} ist sie von dem Jahrgang für 1764, als in welchem dieser Catalog zum ersten Mal vorkommt, selbst bis zu dem \emph{pour l'an} X (1802) unverändert beibehalten worden.

\Sp{Heinsius}, Professor der Mathematik in Leipzig von 1745 bis 1769 (\dag), war zugleich ein sehr fleissiger Beobachter. Aus dem Sommersolstitium von 1746 und den Mittagshöhen einiger Sterne fand er die Polhöhe im Mittel \(=51^{\circ}\,22'\,10''\). \emph{Nov. Comment. Acad. sc. Petrop.}, Tom. I. (ad ann. 1747 et 48), pag. 468. Aus dem Sommer- und Wintersolstitium von 1748 erhielt er sie \(=51^{\circ}\,22'\,34''\). Ebds. Tom. III. (ad ann. 1750 et 51), pag. 437.

Mehrere Angaben der Leipziger Polhöhe finden sich in dem sehr vollständigen und kritisch gesonderten, geographischen Verzeichniss im ersten Bande der \emph{Sammlung astronomischer Tafeln}, Berlin 1776. Sie sind:

\(51^{\circ}\,20'\,0''\), nach dem in \Sp{Doppelmayr's} \emph{Atlas coelestis}, tab. 15, gegebenen Verzeichniss. \Sp{Rivinus}, \Sp{Junius}, Beobachter.

\(51^{\circ}\,19'\,41''\) und \(51^{\circ}\,22'\,15''\), nach neueren Beobachtungen. Der letzteren Angabe ist \Sp{Heinsius} als Beobachter, beigesetzt.

\(51^{\circ}\,19'\), aus \Sp{Mayer's} \emph{Mappa Germaniae critica}.

\(51^{\circ}\,21'\,32''\), aus geographischen Vermessungen von Hessen bis Schlesien.

\NFolio{MB4}{465}Ich komme jetzt zu neueren Bestimmungen, welche nur um wenige Secunden unter sich verschieden sind, und sich auf das Local der Sternwarte selbst beziehen.

Dahin scheint mir zuerst die in der \emph{Connaissance des tems pour l'an XI} (1803, herausgekommen im Jahr 1800) abgeänderte, und bis jetzt darin beibehaltene Bestimmung: \(51^{\circ}\,20'\,16''\) zu gehören, wiewohl ich den Urheber dieser Angabe nicht habe ausfindig machen können.

Im Jahre 1804 d. 1. April nahm der hier anwesende Baron \Sp{von Zach} mit einem \Sp{Lenoir}'schen Multiplicationskreise 50 Sonnenhöhen, jedoch nicht auf der Sternwarte, weil er hier keinen soliden Ort zur Aufstellung finden konnte, sondern in einem Garten am Petersthore. Die daraus berechnete und auf die Sternwarte reducirte Polhöhe ist: \(51^{\circ}\,20'\,14''2\). Siehe \emph{Monatl. Corresp.} B. X, S. 391. Doch wird hinzugefügt, dass diese Bestimmung theils wegen unstäter Witterung, theils wegen einiger Ungewissheit in der Zeitbestimmung ein Paar Secunden zweifelhaft sein könne.

Eben daselbst S. 392 stehen noch folgende zwei Angaben: Mit einem zehnzölligen \Sp{Borda}'schen Kreise fand \Sp{Goldbach} durch Beobachtungen der Sonne und etlicher Sterne in den Jahren 1802 bis 1804: \(51^{\circ}\,20'\,10''6\).

Prof. \Sp{Rüdiger} fand aus Sonnenbeobachtungen mit dem \Sp{Troughton}'schen Sextanten: \(51^{\circ}\,20'\,44''\).

Die neueste Breitenbestimmung haben wir dem Major \Sp{Aster} zu verdanken. Er erhielt aus acht, den 20. März 1816 mit einem Spiegelsextanten genommenen, Circummeridianhöhen der Sonne: \(51^{\circ}\,20'\,21''6\). \emph{Zeitschrift für Astronomie}, III. Band, S. 346.

\ShortRule
Ich lasse nun die, zur Bestimmung des für eine Sternwarte so wichtigen Elements, von mir am zweifüssigen \Sp{Troughton}'schen Kreise angestellten Beobachtungen folgen. Das dabei angewendete Verfahren, welches unabänderlich dasselbe war, will ich durch nachstehendes Beispiel einer vollständig berechneten Beobachtung auseinandersetzen.

Beobachtungen von \(\alpha\) \emph{Ursae minoris} bei seiner oberen Culmination den 1. Februar 1822.

Vor der Culmination, um \(t=0^{\text{h}}\,50'\,56''\) Sternzeit, wurde Höhe beobachtet:
\[\begin{array}{c|c} \text{am linken Mikrom.} & \text{am rechten Mikrom.} \\ 53^{\circ}\,0'\,10''3 & 52^{\circ}\,59'\,54''4 \end{array}\]

\NFolio{MB4}{466}Nach der Culmination und nach halber Wendung des Instruments, um \(t''=1^{\text{h}}\,3'\,36''\), erhielt ich für den Zenithabstand resp.:
\[\begin{array}{c|c} 37^{\circ}\,1'\,56''0 & 37^{\circ}\,1'\,43''0. \end{array}\]

Das Mittel aus den beiden Ablesungen der Höhe ist \(53^{\circ}\,0'\,2''35\), und hiervon das Complement zu \(90^{\circ}\):
\[z'=36^{\circ}\,59'\,57''65.\]

Das Mittel aus den abgelesenen Zenithabständen giebt:
\[z''=37^{\circ}\,1'\,49''50,\]
mithin
\[\frac{1}{2}(z'+z'')=37^{\circ}\,0'\,53''57=z.\]

\Sp{Erste Correction}, oder Reduction auf den Meridian. Die zwischen den Zeiten \(t\) und \(t''\) am Mittagsfernrohr beobachtete Culmination des Polaris geschah um \(t'=0^{\text{h}}\,56'\,59''\).

Folglich
\[t'-t=6'\,3'',\quad t''-t'=6'\,37''.\]

Diesen Differenzen entsprechen in den Reductionstafeln (\emph{Hülfstafeln für Zeit- und Breitenbestimmung} von \Sp{Schumacher}, 1820) die Zahlen: \(71\cdot9\) und \(86\cdot0\) (die Quadrate der in Secunden ausgedrückten Differenzen mit \(\frac{1}{2}.15^{2}\cdot\sin 1''\) multiplicirt). Die halbe Summe derselben \(=78\cdot95\), multiplicirt mit \(\frac{\cos\varphi\cos\delta}{\sin(\varphi-\delta)}=-0\cdot0296\), (wo die Polhöhe \(\varphi=51^{\circ}\,20'\), die Declination \(\delta=88^{\circ}\,22'\),) giebt \(-2''34\) als die gesuchte Reduction.

Will man zugleich den Collimationsfehler erfahren, so müssen \(z'\) und \(z''\) einzeln auf den Meridian reducirt, und von der Differenz der so reducirten Abstände die Hälfte genommen werden. In unserem Beispiel finden sich die Reductionen von \(z'\) und \(z''\) resp. \(-2''13\) und \(-2''54\), also die reducirten Werthe \(z'=36^{\circ}\,59'\,55''52\) und \(z''=37^{\circ}\,1'\,46''96\), wovon die halbe Differenz \(=55''7\) dem Collimationsfehler gleich ist, als um welchen der Kreis die Höhe und den Zenithabstand zu gross angegeben hat.

Bei den nachfolgenden Beobachtungen des Polaris habe ich diesen Fehler mit beigefügt. Man ersieht daraus, dass er bis zum Januar ziemlich constant geblieben ist. Seine beträchtlichen Veränderungen im Februar rühren davon her, dass diese Beobachtungen noch bei Tage gemacht wurden, wo ich den Stern nicht mehr biseciren konnte, sondern ihn mit dem Faden nur in Berührung brachte \NFolio{MB4}{467}(bei je zwei zusammengehörigen Beobachtungen an derselben Seite des Fadens).

\Sp{Zweite Correction} wegen der Strahlenbrechung. Ich bediene mich hierzu der ebenfalls in den \Sp{Schumacher}'schen \emph{Hülfstafeln} gegebenen \Sp{Brinkley}'schen Refractionstafeln, wo die Berechnung nach der Formel:
\[b\,t\operatorname{tang} z-c\]
geschieht. Nun war der Stand
\[\begin{array}{ll} \text{des Barometers} & 29\cdot759\text{ engl. Zoll} \\ \begin{array}{l} \text{des am Kreise befestigten Thermometers} \\ \text{des Thermometers in der Meridianspalte} \\ \text{also im Mittel} \end{array} & \left.\begin{array}{l} 37^{\circ}5 \\ 37\cdot0 \\ 37\cdot25 \end{array}\right\}\text{ Fahrenheit}, \end{array}\]
\[\begin{array}{lr} & \log\operatorname{tang} z=9\cdot8773 \\ \text{wegen des Barometers:} & \log b=1\cdot4736 \\ \text{wegen des Thermometers:} & \log t=0\cdot3018 \\ \hline & 1\cdot6527 \end{array}\]
also \(b\,t\operatorname{tang} z=44''95\) gleich der Refraction, weil \(c=0\).

\Sp{Dritte Correction}, wegen Abweichung der verticalen Axe. Bei der einen Lage des Instruments im Meridian standen die Enden der Luftblase in der Hängelibelle auf
\[57\text{ Südl.},\quad 56\text{ Nördl.};\]
bei der entgegengesetzten Lage auf
\[53\text{ Nördl.},\quad 60\text{ Südl.}\]

Die Summe dieser vier Ablesungen, nördlich und südlich als entgegengesetzte Grössen genommen, ist 8 südlich, welche mit \(\frac{1''18}{4}\) multiplicirt, \(2''36\) südlich giebt. Um so viel wich nämlich die Axe vom Nadir nach Süden und mithin vom Zenith nach Norden zu ab. Die Correction ist daher \(=+2''36\).

Der wahre Zenithabstand ist folglich:
\[37^{\circ}\,0'\,53''57-2''34+44''95+2''36=37^{\circ}\,1'\,38''54.\]

Für dieselbe Zeit war aber, nach den \emph{Hülfstafeln} für 1822, die Declination des Polaris
\[\delta=88^{\circ}\,21'\,58''49,\]
folglich die Polhöhe der Sternwarte
\[\varphi=51^{\circ}\,20'\,19''95.\]

\ShortRule
\NFolio{MB4}{468}\Head{\HeadMark{9-h1726}{α Ursae minoris. A) In der oberen Culmination}\(\alpha\) Ursae minoris.\NL A) In der oberen Culmination.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|r|r|r|r|r} \text{Tage.} & \text{Zenithabst.} & \text{Declinat.} & \text{Polhöhe} & \text{Abw. v. Mittel} & \text{Coll.-Fehler} \\ \hline\hline 1821 & 37^{\circ}\,1' & 88^{\circ}\,21' & 51^{\circ}\,20' & & \\ 30.\text{ Nov.} & 31''6 & 53''3 & 21''7 & +1''0 & 44''0 \\ 4.\text{ Dec.} & 33\cdot9 & 54\cdot2 & 20\cdot3 & -0\cdot4 & 45\cdot8 \\ 10.\text{ - } & 36\cdot2 & 55\cdot6 & 19\cdot4 & -1\cdot3 & 41\cdot5 \\ 13.\text{ - } & 37\cdot0 & 56\cdot3 & 19\cdot3 & -1\cdot4 & 43\cdot7 \\ 14.\text{ - } & 34\cdot3 & 56\cdot5 & 22\cdot2 & +1\cdot5 & 46\cdot2 \\ 15.\text{ - } & 37\cdot6 & 56\cdot7 & 19\cdot1 & -1\cdot6 & 45\cdot7 \\ 16.\text{ - } & 37\cdot8 & 56\cdot8 & 19\cdot0 & -1\cdot7 & 47\cdot5 \\ 17.\text{ - } & 38\cdot3 & 57\cdot0 & 18\cdot7 & -2\cdot0 & 45\cdot5 \\ 27.\text{ - } & 37\cdot7 & 58\cdot5 & 20\cdot8 & +0\cdot1 & 47\cdot3 \\ 28.\text{ - } & 37\cdot2 & 58\cdot7 & 21\cdot5 & +0\cdot8 & 44\cdot5 \\ 29.\text{ - } & 35\cdot9 & 58\cdot8 & 22\cdot9 & +2\cdot2 & 46\cdot7 \\ 1822 & & & & & \\ 1.\text{ Jan.} & 36\cdot7 & 58\cdot9 & 22\cdot2 & +1\cdot5 & 46\cdot1 \\ 2.\text{ - } & 38\cdot9 & 59\cdot0 & 20\cdot1 & -0\cdot6 & 44\cdot6 \\ 4.\text{ - } & 38\cdot1 & 59\cdot1 & 21\cdot0 & +0\cdot3 & 46\cdot1 \\ 6.\text{ - } & 36\cdot0 & 59\cdot3 & 23\cdot3 & +2\cdot6 & 47\cdot2 \\ 1.\text{ Febr.} & 38\cdot6 & 58\cdot5 & 19\cdot9 & -0\cdot8 & 55\cdot7 \\ 8.\text{ - } & 38\cdot9 & 57\cdot7 & 18\cdot8 & -1\cdot9 & 58\cdot8 \\ 10.\text{ - } & 36\cdot4 & 57\cdot3 & 20\cdot9 & +0\cdot2 & 48\cdot2 \\ 14.\text{ - } & 34\cdot3 & 56\cdot5 & 22\cdot2 & +1\cdot5 & 48\cdot2 \\ 16.\text{ - } & 36\cdot3 & 56\cdot2 & 19\cdot9 & -0\cdot8 & 58\cdot3 \\ \cline{2-4} \end{array}\]
\[\text{Mittel }\varphi=51^{\circ}\,20'\,20''7\]\par\endgroup

\Head{\HeadMark{9-h1728}{B) In der unteren Culmination}B) In der unteren Culmination.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|r|r|r|r|r} 1821 & 40^{\circ}\,17' & 88^{\circ}\,21' & 51^{\circ}\,20' & & \\ 2.\text{ Dec.} & 44''4 & 53''9 & 21''6 & +0''9 & 41''0 \\ 6.\text{ - } & 43\cdot9 & 54\cdot7 & 21\cdot4 & +0\cdot7 & 42\cdot4 \\ 9.\text{ - } & 44\cdot2 & 55\cdot5 & 20\cdot3 & -0\cdot4 & 45\cdot5 \\ 10.\text{ - } & 42\cdot6 & 55\cdot7 & 21\cdot7 & +1\cdot0 & 50\cdot9 \\ 14.\text{ - } & 43\cdot3 & 56\cdot6 & 20\cdot1 & -0\cdot6 & 46\cdot5 \\ 16.\text{ - } & 43\cdot5 & 56\cdot9 & 19\cdot6 & -1\cdot1 & 45\cdot6 \\ 17.\text{ - } & 42\cdot4 & 57\cdot1 & 20\cdot5 & -0\cdot2 & 47\cdot4 \\ \cline{2-4} \end{array}\]
\[\text{Mittel }\varphi=51^{\circ}\,20'\,20''7\]\par\endgroup

\NFolio{MB4}{469}\Head{\HeadMark{9-h1730}{ϰ Draconis}\(\varkappa\) Draconis.}
Die hier und bei dem folgenden Circumpolarstern in der Columne \Sp{Reduct}. stehenden Secunden sind der Inbegriff der Correctionen wegen Präcession, Aberration, Lunar- und Solar-Nutation, wodurch die scheinbare Declination und folglich auch der scheinbare Zenithabstand auf den mittleren für den Anfang des Jahres 1822 gebracht wird.

\Head{\HeadMark{9-h1732}{A) In der oberen Culmination}A) In der oberen Culmination.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|r|r|r|r} \text{Tage} & \text{Zenithabst.} & \text{Reduct.} & \text{mittl. Zenithabst.} & \text{Abw. v. Mittel} \\ \hline\hline 1821 & 19^{\circ}\,25' & & 19^{\circ}\,25' & \\ 9.\text{ Dec.} & 35''1 & +20''4 & 55''5 & -1''0 \\ 14.\text{ - } & 35\cdot5 & 21\cdot5 & 57\cdot0 & +0\cdot5 \\ 15.\text{ - } & 35\cdot9 & 21\cdot7 & 57\cdot6 & +1\cdot1 \\ 16.\text{ - } & 33\cdot5 & 21\cdot9 & 55\cdot4 & -1\cdot1 \\ 17.\text{ - } & 34\cdot9 & 22\cdot0 & 56\cdot9 & +0\cdot4 \\ \cline{2-4} \end{array}\]
\[\text{Mittel }z=19^{\circ}\,25'\,56''5\]\par\endgroup

\Head{\HeadMark{9-h1734}{B) In der unteren Culmination}B) In der unteren Culmination.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|r|r|r|r} 1821 & 57^{\circ}\,53' & & 57^{\circ}\,53' & \\ 10.\text{ Dec.} & 49''3 & -20''6 & 28''7 & -0\cdot6 \\ 13.\text{ - } & 50\cdot6 & 21\cdot3 & 29\cdot3 & -0\cdot0 \\ 14.\text{ - } & 51\cdot5 & 21\cdot4 & 30\cdot1 & +0\cdot8 \\ 15.\text{ - } & 51\cdot1 & 21\cdot7 & 29\cdot4 & +0\cdot1 \\ 16.\text{ - } & 49\cdot8 & 21\cdot8 & 28\cdot0 & -1\cdot3 \\ 17.\text{ - } & 52\cdot7 & 22\cdot1 & 30\cdot6 & +1\cdot3 \\ 27.\text{ - } & 51\cdot8 & 23\cdot6 & 28\cdot2 & -1\cdot1 \\ 28.\text{ - } & 54\cdot6 & 23\cdot7 & 30\cdot9 & +1\cdot6 \\ 1822 & & & & \\ 1.\text{ Jan.} & 50\cdot1 & 24\cdot1 & 26\cdot0\text{\FnM{or19}} & \\ 2.\text{ - } & 52\cdot8 & 24\cdot2 & 28\cdot6 & -0\cdot7 \\ \cline{2-4} \end{array}\]\FnT{or19}{Diese Beobachtung wurde beim Berechnen des Mittels weggelassen.}
\[\text{Mittel }z=57^{\circ}\,53'\,29''3\]\par\endgroup

Für den 1. Januar 1822 war demnach
\[\begin{array}{rrrr} \text{mittlerer Zenithabstand in der oberen Culmination} & =19^{\circ} & 25' & 56\cdot5 \\ \text{-\quad -\quad -\quad -\quad unteren\quad -} & =57 & 53 & 29\cdot3 \\ \cline{2-4} \text{halbe Summe oder Aequatorhöhe} & =38 & 39 & 42\cdot9 \\ \text{Polhöhe} & =51 & 20 & 17\cdot1 \\ \text{Declination} & =70 & 46 & 13\cdot6 \end{array}\]

\NFolio{MB4}{470}Nach dem Catalog von \Sp{Bradley's} und \Sp{Piazzi's} Sternen in den \emph{Hülfstafeln} für 1821 ist die Declination \(=70^{\circ}\,46'\,13''0\), also nur um \(0''6\) kleiner als die vorige.

\Head{\HeadMark{9-h1738}{ε Cassiopejae. A) In der oberen Culmination}\(\varepsilon\) Cassiopejae.\NL A) In der oberen Culmination.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|r|r|r|r} \text{Tage} & \text{Zenithabst.} & \text{Reduct.} & \text{mittl. Zenithabst.} & \text{Abw. v. Mittel} \\ \hline\hline 1821 & 11^{\circ}\,27' & & 11^{\circ}\,26' & \\ 29.\text{ Dec.} & 20''6 & -22''8 & 57''8 & +0''4 \\ 1822 & & & & \\ 1.\text{ Jan.} & 19\cdot2 & 23\cdot1 & 56\cdot1 & -1\cdot3 \\ 2.\text{ - } & 21\cdot1 & 23\cdot1 & 58\cdot0 & +0\cdot6 \\ 1.\text{ Febr.} & 20\cdot4 & 22\cdot8 & 57\cdot6 & +0\cdot2 \\ \cline{2-4} \end{array}\]
\[\text{Mittel }z=11^{\circ}\,26'\,57''4\]\par\endgroup

\Head{\HeadMark{9-h1740}{B) In der unteren Culmination}B) In der unteren Culmination.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|r|r|r|r} 1822 & 65^{\circ}\,52' & & 65^{\circ}\,52' & \\ 1.\text{ Jan.} & 6''5 & +23''1 & 29''6 & +2''0 \\ 3.\text{ - } & 4\cdot7 & 23\cdot0 & 27\cdot7 & +0\cdot1 \\ 10.\text{ Apr.} & 13\cdot9 & 9\cdot0 & 22\cdot9 & \\ 12.\text{ - } & 19\cdot0 & 8\cdot5 & 27\cdot5 & -0\cdot1 \\ 15.\text{ - } & 18\cdot5 & 7\cdot8 & 26\cdot3 & -1\cdot3 \\ 18.\text{ - } & 19\cdot9 & 7\cdot2 & 27\cdot1 & -0\cdot5 \\ \cline{2-4} \end{array}\]
\[\text{Mittel\FnM{or20} }z=65^{\circ}\,52'\,27''6\]\par\nobreak \FnT{or20}{Mit Weglassung des zu abweichenden Zenithabstandes vom 10. April.}\par\endgroup

Den 1. Januar 1822 war demnach
\[\begin{array}{rrrr} \text{mittl. Zenithabstand in der oberen Culmination} & =11^{\circ} & 26' & 57''4 \\ \text{-\quad -\quad -\quad -\quad unteren\quad -} & =65 & 52 & 27\cdot6 \\ \cline{2-4} \text{folglich die Aequatorhöhe} & =38 & 39 & 42\cdot5 \\ \text{Polhöhe} & =51 & 20 & 17\cdot5 \\ \text{Declination} & =62 & 47 & 14\cdot9 \\ \text{Declination nach \Sp{Bradley} und \Sp{Piazzi}} & =62 & 47 & 15\cdot1 \\ \cline{2-4} \text{Unterschied} & = & & 0''2 \end{array}\]

\NFolio{MB4}{471}\Head{\HeadMark{9-h1743}{α Leonis}\(\alpha\) Leonis.}
Ich beobachtete diesen Stern zum Behuf der diesjährigen Opposition des Mars. Die scheinbaren Declinationen sind aus der Ephemeride in den \emph{Hülfstafeln} für 1822 entlehnt.
\[\begin{array}{r|r|r|r|r} \text{Tage} & \text{Zenithabst.} & \text{Declinat.} & \text{Polhöhe} & \text{Abw. v. Mittel} \\ \hline\hline 1822 & 38^{\circ}\,30' & 12^{\circ}\,49' & 51^{\circ}\,20' & \\ 6.\text{ Febr.} & 23''7 & 53''3 & 17''0 & 0''0 \\ 8.\text{ - } & 22\cdot8 & 53\cdot2 & 16\cdot0 & -1\cdot0 \\ 9.\text{ - } & 24\cdot5 & 53\cdot1 & 17\cdot6 & +0\cdot6 \\ 10.\text{ - } & 22\cdot6 & 53\cdot1 & 15\cdot7 & -1\cdot3 \\ 14.\text{ - } & 25\cdot0 & 53\cdot0 & 18\cdot0 & +1\cdot0 \\ 15.\text{ - } & 25\cdot0 & 52\cdot9 & 17\cdot9 & +0\cdot9 \\ \cline{2-5} \end{array}\]
\[\text{Mittel }\varphi=51^{\circ}\,20'\,17''0\]

\Head{\HeadMark{9-h1745}{Uebersicht der Resultate}Uebersicht der Resultate.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{l|l|r} \alpha\text{ Ursae min.}\left\{\begin{array}{l} \text{A} \\ \text{B} \end{array}\right. & \begin{array}{l} 20\text{ Beob.} \\ \phantom{2}7 \end{array} & \begin{array}{r} 51^{\circ}\,20'\,20''7 \\ \ldots 20\cdot7 \end{array} \\ \varkappa\text{ Draconis}\left\{\begin{array}{l} \text{A} \\ \text{B} \end{array}\right. & \begin{array}{r} 5 \\ 9 \end{array} & \left.\begin{array}{l} \\ \\ \end{array}\right\}\ldots 17\cdot1 \\ \varepsilon\text{ Cassiop.}\left\{\begin{array}{l} \text{A} \\ \text{B} \end{array}\right. & \begin{array}{r} 4 \\ 5 \end{array} & \left.\begin{array}{l} \\ \\ \end{array}\right\}\ldots 17\cdot5 \\ \alpha\text{ Leonis} & 6 & \ldots 17\cdot0 \\ \cline{2-2} & 56 & \end{array}\]\par\endgroup

Ein Mittel aus allen diesen Bestimmungen dürfte wohl nicht zu nehmen sein. Die sonderbare Uebereinstimmung der, aus jeder der beiden Culminationen des Polaris abgeleiteten, Polhöhen unter sich, gegenüber der mehr als 3 Secunden betragenden Abweichung derselben von den ebenfalls gut unter sich stimmenden der drei anderen Sterne, scheint auf Theilungsfehler an den Stellen des Kreises, wo beim Polaris abgelesen wurde, hinzudeuten. Doch ist die Anzahl der beobachteten Sterne noch zu klein, um etwas Bestimmteres darüber sagen zu können. Viele andere Beobachtungen, die ich zu diesem Zweck, theils schon gemacht, aber noch nicht berechnet habe, theils noch anzustellen gedenke, werde ich in der Folge mittheilen.

\NFolio{MB4}{472}\Head{\HeadMark{9-h1748}{III. Beobachtung und Berechnung der Opposition des Mars im Jahre 1822}III. Beobachtung und Berechnung der Opposition des Mars im Jahre 1822.}
Die hierbei zum Grunde gelegte Polhöhe ist die aus den gleichzeitigen Beobachtungen des Regulus abgeleitete: \(\varphi=51^{\circ}\,20'\,17''0\), da bei diesem Stern der Mars ziemlich nahe vorüber ging. Die Berechnung wurde mit den \Sp{Lindenau}'schen Marstafeln und den \Sp{Carlini}'schen Sonnentafeln geführt. Aus diesen berechnete ich die geocentrischen Rectascensionen und Declinationen des Mars von vier zu vier Tagen, und leitete daraus die Oerter für die Beobachtungszeiten durch sorgfältige Interpolation her.
\[\begin{array}{rrrr|rrr|r|rrr|r} \multicolumn{4}{c|}{\text{Mittl. Leipz. Zeit.}} & \multicolumn{3}{c|}{\text{Beob. AR.}} & d\mathrm{AR}. & \multicolumn{3}{c|}{\text{Beob. Decl.}} & d\mathrm{D} \\ \hline\hline 6.\text{ Febr.} & 13^{\text{h}} & 26' & 44''0 & 158^{\circ} & 15' & 15''6 & +3''6 & 13^{\circ} & 51' & 58''9 & +6''4 \\ 8.\text{ - } & 13 & 16 & 16\cdot1 & 157 & 36 & 8\cdot2 & -0\cdot6 & 14 & 8 & 52\cdot2 & +4\cdot3 \\ 9.\text{ - } & 13 & 10 & 58\cdot9 & 157 & 15 & 45\cdot4 & +1\cdot5 & 14 & 17 & 23\cdot0 & +5\cdot5 \\ 10.\text{ - } & 13 & 5 & 39\cdot7 & 156 & 54 & 53\cdot2 & +5\cdot6 & & & & \\ 14.\text{ - } & 12 & 44 & 9\cdot3 & 155 & 27 & 57\cdot6 & -2\cdot2 & 15 & 0 & 22\cdot0 & +4\cdot4 \\ 15.\text{ - } & 12 & 38 & 43\cdot2 & 155 & 5 & 19\cdot9 & +3\cdot4 & 15 & 8 & 53\cdot4 & +4\cdot5 \\ 22.\text{ - } & 12 & 0 & 27\cdot1 & 152 & 23 & 42\cdot7 & +2\cdot3 & 16 & 5 & 45\cdot7 & +6\cdot3 \\ 23.\text{ - } & 11 & 54 & 58\cdot7 & 152 & 0 & 32\cdot2 & +6\cdot8 & 16 & 13 & 16\cdot5 & +6\cdot9 \\ 28.\text{ - } & 11 & 27 & 50\cdot5 & 150 & 8 & 4\cdot5 & +1\cdot3 & 16 & 47 & 41\cdot6 & +6\cdot3 \\ 1.\text{ März} & 11 & 22 & 28\cdot6 & 149 & 46 & 30\cdot1 & -1\cdot9 & 16 & 53 & 55\cdot8 & +2\cdot3 \\ 2.\text{ - } & 11 & 17 & 8\cdot1 & 149 & 25 & 18\cdot4 & -4\cdot4 & 16 & 59 & 48\cdot9 & +3\cdot3 \\ 4.\text{ - } & 11 & 6 & 31\cdot7 & 148 & 44 & 3\cdot0 & +0\cdot4 & 17 & 10 & 46\cdot4 & +5\cdot5 \\ 5.\text{ - } & 11 & 1 & 16\cdot4 & 148 & 24 & 8\cdot0 & +3\cdot7 & 17 & 15 & 51\cdot6 & +5\cdot0 \end{array}\]

\(d\mathrm{AR}\) und \(d\mathrm{D}\) sind die Fehler der Tafeln in Rectascension und Declination. Erstere laufen etwas irregulär, welches nicht sowohl von schlecht bestimmter Zeit, als vielmehr davon herrühren mag, dass es mir nicht immer gelang, die Momente genau zu schätzen, in welchen der Mittelpunkt der Marsscheibe hinter den Fäden des Mittagsrohrs stand. Mit Ausschliessung der zu sehr abweichenden Beobachtungen vom 23. Februar und 2. März ist im Mittel:
\[d\mathrm{AR}=+1''37\Sic{79}.\]

Besser stimmen die Fehler in Declination überein. Das Mittel aus allen ist:
\[d\mathrm{D}=+5''06.\]

\NFolio{MB4}{473}Hieraus folgt weiter der Fehler der Tafeln:
\[\begin{array}{lll} \text{in geocentrischer} & \text{Länge} & =-0''59 \\ \text{-\quad -} & \text{Breite} & =+5\cdot19 \\ \text{in heliocentrischer} & \text{Länge} & =-0\cdot24 \\ \text{-\quad -} & \text{Breite} & =+2\cdot12 \end{array}\]

Hiermit die Opposition selbst berechnet, erhalte ich:
\[\begin{array}{l} \text{Zeit der Opposition: }1822,\text{ Febr. }18,\ 19^{\text{h}}\,23'\,33''1\text{ mittl. Leipz. Zeit.} \\ \text{Wahre Länge des Mars (ohne Aberration und Nutation)}=5^{\text{s}}\,0^{\circ}\,6'\,28''9 \end{array}\]
\[\begin{array}{lrrr} \text{Wahre heliocentrische Breite} & =1^{\circ} & 48' & 39''5 \\ \text{-\quad geocentrische\quad -} & =4 & 27 & 18\cdot7. \end{array}\]

\Head{\HeadMark{9-h1754}{IV. Eine Cometenbeobachtung}IV. Eine Cometenbeobachtung.}
Der dritte Comet des Jahres 1822, welchen \Sp{Pons} in Marlia den 13. Juli in der Cassiopeja entdeckte, wurde auf hiesiger Sternwarte zuerst den 4. Septbr. gesehen. Ich beobachtete ihn von da mehrere Abende hinter einander mit einem Kreismikrometer. Allein ich unterdrücke diese Beobachtungen, weil ich nicht alle Vorsicht für solide Aufstellung des Instruments angewendet zu haben glaube. Ein Paar Wochen später versuchte ich eine andere Methode, die in der \emph{Monatl. Corresp.} XXIV, 528 vom Freiherrn v. \Sp{Zach} sehr anempfohlene der Höhen und Azimuthe. Der 17-zöllige \Sp{Troughton}'sche Kreis, wodurch man beide Elemente bis \(5''\) genau erhalten kann, schien mir hierzu sehr brauchbar zu sein. Weil der Comet zu lichtschwach war, als dass er die Erleuchtung des Sehfeldes vertragen hätte, so liess ich statt der Silberfäden zwei zarte Stanniolstreifen, den einen vertical, den andern horizontal, einspannen, hinter welchen der Kern des Cometen oder ein Stern mehrere Secunden lang unsichtbar bleiben musste. Der Durchmesser des Sehfeldes beträgt \(1^{\circ}\,27'\), und die Breite der Streifen \(4'\,42''\).

Die gewöhnliche Beobachtungsart der Höhen und Azimuthe besteht nun darin, dass man abwechselnd die einen und die anderen nimmt, und sie sodann insgesammt auf ein und dasselbe Zeitmoment reducirt. Um geschwinder von Statten zu kommen und sich die mühsamen Reductionsrechnungen zu ersparen, änderte v. \Sp{Zach} a. a. O. diese Methode dahin ab, dass er selbst an einem Verticalkreise die Höhen, und, weil der mit diesem Instrumente verbundene Azimuthalkreis nur einzelne Minuten gab, sein Gehülfe an einem Theodoliten auf ein gegebenes Signal gleichzeitig die Azimuthe \NFolio{MB4}{474}beobachtete. Offenbar aber ist die hierdurch zu erreichende Genauigkeit wenigstens nicht grösser, als wenn blos Ein Beobachter an Einem Instrumente, welches beide Winkel mit gleicher Schärfe anzugeben im Stande ist, den Stern in den Durchschnittspunkt der Fäden zu bringen sucht; und dieses bleibt immer eine schwierige Sache. Ich habe daher ein noch anderes Verfahren in Anwendung gebracht, welches eben so schnell, als die Methode der gleichzeitigen Höhen und Azimuthe fördert, und eine nur geringfügige Reductionsrechnung nöthig macht. Da dieses Verfahren anderswo mir noch nicht vorgekommen ist, so will ich es hier kürzlich mittheilen.

Nachdem der Stern in das Feld eingetreten ist, stelle man das Rohr so, dass er ziemlich nahe bei dem Durchschnitt der Fäden vorübergehen muss. Man beobachte nun die beiden Zeitpunkte, in denen der Stern an den horizontalen und an den verticalen Faden tritt. Die am Verticalkreise abgelesene Höhe wird alsdann dem ersterwähnten Zeitpunkt, so wie das am Azimuthalkreise abgelesene Azimuth dem letzteren zugehören. Sei nun das Intervall zwischen beiden Zeitpunkten \(=t\), Declination, Variationswinkel und Höhe des Gestirns \(=\delta\), \(v\), \(h\), so ist während \(t\):
\[\begin{aligned} \text{die Höhenänderung}&=15\,t\cos\delta\sin v, \\ \text{die Aenderung im Azimuthe}&=15\,t\cos\delta\cos v\sec h. \end{aligned}\]

Das eine der beiden Elemente wird hierauf durch Hinzufügung seiner Aenderung mit dem gehörigen Zeichen auf den dem anderen Elemente entsprechenden Zeitpunkt reducirt.

Offenbar ist es am sichersten, wenn man dasjenige Element reducirt, dessen Aenderung die kleinste von beiden ist. Zur trigonometrischen Berechnung derselben wird man nie mehr als vier Decimalstellen bedürfen. --- Die speciellen Fälle, wenn der Stern in der Nähe des Pols oder des Zeniths steht, und wo man noch andere Correctionen anzubringen hat, übergehe ich hier.

Gebraucht man statt der Fäden die vorhin gedachten Streifen, so kann man, wenn anders der Weg des Sterns durch das Sehfeld mit dem einen oder dem anderen Streifen einen nicht zu kleinen Winkel bildet, die Ein- und Austritte an beiden Streifen beobachten. Die Mittel aus je zwei zusammengehörigen geben sodann die Zeiten, in welchen sich der Stern hinter den, hier die Stelle der Fäden vertretenden, Mittellinien der Streifen befand. Auch lässt sich dann \(v\) aus der Beobachtung unmittelbar ableiten, indem die Tangente dieses Winkels der Zeit, während welcher der Stern hinter dem verticalen Streifen verweilte, dividirt durch die Zeit, welche er hinter dem horizontalen zubrachte, gleich ist. Kann oder will man nicht alle vier \NFolio{MB4}{475}Zeitpunkte bemerken, so geben schon zwei Beobachtungen, an der einen Seite des einen und an der einen des anderen Streifens, ein befriedigendes Resultat, indem dann diese Seiten selbst für die Fäden genommen werden.

Dieses ist die Methode, nach welcher ich nun den Cometen weiter zu verfolgen mir vornahm; indessen bin ich dabei nicht glücklich gewesen. Den ersten Versuch, bei welchem es auch blieb, machte ich den 21. Septbr. Um die Collimationsfehler des Instruments zu erhalten, beobachtete ich zugleich \(\alpha\) Ophiuchi, fing aber mit dem Cometen an, weil nahe Wolkenstreifen ihn bald zu verdecken drohten. Die Beobachtungen sind folgende:
\[\begin{array}{rrr|rrr|rrr|c} \multicolumn{3}{c|}{\text{mittl. Zeit.}} & \multicolumn{3}{c|}{\text{Höhen.}} & \multicolumn{3}{c|}{\text{Azimuthe.}} & \\ \hline \multicolumn{3}{c|}{21.\text{ Septbr.}} & & & & & & & \\ 8^{\text{h}} & 13' & 18'' & 22^{\circ} & 6' & 15'' & & & & \text{Comet} \\ & 14 & 2 & & & & 134^{\circ} & 28' & 30'' & \\ \hline & 20 & 6 & 21 & 7 & 15 & & & & \text{Comet} \\ & 20 & 49 & & & & 135 & 58 & 10 & \\ \hline & 29 & 46 & 35 & 30 & 30 & & & & \alpha\text{ Oph.} \\ & 30 & 23 & & & & 127 & 34 & 0 & \\ \hline & 36 & 40 & 34 & 33 & 55 & & & & \alpha\text{ Oph.} \\ & 36 & 45 & & & & 129 & 9 & 55 & \\ \hline & 44 & & \multicolumn{6}{c|}{\text{hinter Wolken zu undeutl.}} & \text{Comet} \\ \hline & 49 & 32 & 32 & 45 & 15 & & & & \alpha\text{ Oph.} \\ & 50 & 16 & & & & 132 & 27 & 0 & \end{array}\]

Der Comet war hinter den Wolken verschwunden.

Ich berechnete nun für die Beobachtungszeiten von \(\alpha\) Oph. aus dessen Rectascension und Declination, wie sie in der Ephemeride der \emph{Hülfstafeln} angegeben stehen, die scheinbaren Höhen und Azimuthe, und fand als Correctionen der
\[\begin{array}{lrrrrrr} & \multicolumn{3}{c}{\text{Höhen:}} & \multicolumn{3}{c}{\text{Azimuthe:}} \\ & +1^{\circ} & 5' & 42'' & -66^{\circ} & 43' & 2'' \\ & 1 & 5 & 24 & 66 & 43 & 27 \\ & 1 & 5 & 24 & 66 & 43 & 23 \\ \cline{2-4}\cline{5-7} \text{im Mittel} & +1 & 5 & 30 & -66 & 43 & 17 \end{array}\]

Mit diesen Mitteln die beobachteten Höhen und Azimuthe des Cometen verbessert, zu ersteren noch die Refraction (\(-2'\,12''\), \(-2'\,19''\)), und zu letzteren die Reductionen auf die Beobachtungszeiten der \NFolio{MB4}{476}Höhen (\(-9'\,32''\), \(-9'\,13''\)) hinzugefügt, ergaben sich des Cometen wahre
\[\begin{array}{rrr|rrr|rrr} & & & \multicolumn{3}{c}{\text{Höhen:}} & \multicolumn{3}{c}{\text{Azimuthe:}} \\ 8^{\text{h}} & 13' & 18'' & 23^{\circ} & 9' & 33'' & 67^{\circ} & 35' & 41'' \\ & 20 & 6 & 22 & 10 & 26 & 69 & 5 & 40 \end{array}\]
und hieraus durch weitere Rechnung:
\[\begin{array}{rrr|rrr|rrr} & & & \multicolumn{3}{c}{\text{Rectasc.}} & \multicolumn{3}{c}{\text{Declin.}} \\ 8 & 13 & 18 & 244 & 50 & 51 & +5 & 3 & 30 \\ & 20 & 6 & 244 & 50 & 48 & 5 & 3 & 52 \end{array}\]
also im Mittel und als endliches Resultat:
\[\begin{array}{r|r|r} 8^{\text{h}}\,16'\,42'' & 244^{\circ}\,50'\,50'' & +5^{\circ}\,3'\,41''. \end{array}\]

Die folgenden Abende traten zufällige Störungen ein, und späterhin, wo der Comet immer niedriger im Westen stand, und der Mondschein immer mehr zunahm, musste ich die Beobachtungen gänzlich aufgeben, da das Licht des Cometen für das kleine Fernrohr des Kreises nicht stark genug war.

\selectlanguage{german}\frenchspacing
\UnitStart{10}{No. 10}{10. Kurze Darstellung der Haupteigenschaften eines Systems von Linsengläsern (1829)}
\Source{\emph{Crelle’s Journal}~5 (1830). \emph{Gesammelte Werke}~IV (1887), pp.~477--501}
\PaperTitle{\NFolio{MB4}{477}Kurze Darstellung der Haupteigenschaften eines Systems von Linsengläsern.}
\Center{[Crelle's Journal für Mathematik, V. Band, S. 113--132. 1829.]}
\NFolio{MB4}{479}Unter den Haupteigenschaften eines Systems von Linsengläsern werden hier diejenigen verstanden, welche einem solchen Systeme, abgesehen von den Abweichungen wegen der Kugelgestalt und der Farbenzerstreuung, zukommen. Schon früher hatte ich mit diesem interessanten Gegenstande mich zu beschäftigen angefangen, als ich eine Abhandlung darüber von \Sp{Gabrio Piola} in den \emph{Mailänder Ephemeriden} für 1822: \emph{Sulla Teorica dei Cannocchiali}, kennen lernte, wozu der Verfasser, wie er im Eingange bemerkt, durch das Studium zweier Abhandlungen ähnlichen Inhalts von \Sp{Lagrange} in den \emph{Berliner Memoiren} für 1778 und 1803 veranlasst worden war, und wovon sich sein Aufsatz hauptsächlich dadurch unterscheidet, dass er die durch \Sp{Lagrange's} Calcul erhaltenen Gleichungen als lineare Gleichungen mit endlichen Differenzen behandelt, und dadurch zu einer nicht geringen Anzahl neuer Relationen geführt wird. Durch Lesung dieser Abhandlung von \Sp{Piola}, mit den von \Sp{Lagrange} angewendeten Methoden und mit den von \Sp{Piola} fortgesetzten Untersuchungen bekannt gemacht, gelang es mir nun leicht, den von mir früher gefundenen Resultaten eine allgemeinere und einfachere Form zu geben, unter der ich sie im vorliegenden Aufsatze mitzutheilen mir erlaube. Es werden darin zuerst aus der bekannten Formel für eine einfache Linse die allgemeinen, für ein beliebiges System von Gläsern geltenden Gleichungen durch Bildung eines Kettenbruches und durch Benutzung der bekannten, den Kettenbrüchen zukommenden Eigenschaften hergeleitet; eine Herleitung, welche neu sein und durch ihre Einfachheit sich vielleicht empfehlen dürfte. Mit Hülfe der erhaltenen Relationen werden sodann mehrere mir neu scheinende Vergleichungen zwischen einfachen Linsen und daraus zusammengesetzten Systemen angestellt, wonach die Erscheinungen bei letzteren sich ganz nach den bei ersteren stattfindenden Gesetzen richten. Den \Sp{Fernröhren}, als einer merkwürdigen, speciellen Art von Linsensystemen, ist zum Schlusse ein besonderer Abschnitt gewidmet.

\NFolio{MB4}{480}Figuren beizufügen, habe ich nicht für nöthig erachtet, obgleich sehr oft Buchstaben zur Bezeichnung einzelner Punkte angewendet worden sind. In dieser Hinsicht erinnere ich nur noch, dass durchgehends beim Ausdruck einer Linie durch die zwei an ihre Endpunkte gesetzten Buchstaben, die Aufeinanderfolge dieser Buchstaben mit berücksichtigt werden muss, so dass, wenn \(A\), \(B\), \(C\), \(\ldots\) beliebig in einer Geraden gelegene Punkte sind, man stets
\[AB+BA=0,\quad AB+BC=AB-CB=AC,\]
u. s. w. hat.

\ShortRule
\SecKey{10-s1}§. 1. Man denke sich ein System von \(n\) Linsengläsern, deren Axen in eine und dieselbe Gerade fallen. Das Glas, auf welches der Strahl zuerst trifft, heisse das erste; das unmittelbar folgende, das zweite; u. s. w., und nach dieser Ordnung seien
\[P_1,\ P_2,\ P_3,\ \ldots\ P_n\]
die in der gemeinschaftlichen Axe liegenden Mittelpunkte der Gläser.

Sei ferner \(A\) der Vereinigungspunkt der auf das erste Glas fallenden Strahlen, die, je nachdem \(A\) vor oder hinter dem Glase liegt, von \(A\) wirklich ausgehen, oder so das Glas treffen, dass sie ohne den Dazwischentritt desselben sich in \(A\) vereinigen würden. Nach ihrer Brechung durch das erste Glas sei \(A_1\) ihr Vereinigungspunkt, so dass sie entweder nach \(A_1\) zu wirklich convergiren, oder so divergiren, als ob sie von einem vor dem Glase gelegenen Punkte \(A_1\) herkämen. Auf gleiche Weise seien \(A_2\), \(A_3\), \(\ldots\) \(A_n\) die Vereinigungspunkte der Strahlen nach ihrer Brechung durch das zweite, dritte, \(\ldots\) \(n^{\text{te}}\) Glas. Uebrigens wollen wir für den Anfang den Punkt \(A\) und damit auch alle übrigen \(A_1\), \(\ldots\) \(A_n\) in der Axe selbst liegend annehmen.

Die hierbei zu lösende Aufgabe ist nun folgende:

\emph{Das System der Gläser, d. h. ihre gegenseitigen Abstände und ihre Brennweiten sind gegeben. Es soll für einen beliebig in der Axe angenommenen Ort des Vereinigungspunktes \(A\) der auf das erste Glas fallenden Strahlen, der Ort der Vereinigung \(A_n\) nach ihrer Brechung durch das letzte Glas gefunden werden.}

\SecKey{10-s2}§. 2. Man setze die Abstände der Gläser von einander:
\[P_1P_2=h_1,\quad P_2P_3=h_2,\quad \ldots\quad P_{n-1}P_n=h_{n-1};\] \NFolio{MB4}{481}die reciproken Werthe ihrer Brennweiten, positiv bei erhabenen Gläsern, negativ bei hohlen:
\[g_1,\ g_2,\ g_3,\ \cdots\ g_n.\]
Endlich sei:
\[\begin{array}{llll} AP_1=a_1, & A_1P_2=a_2, & \ldots & A_{n-1}P_n=a_n, \\ P_1A_1=b_1, & P_2A_2=b_2, & \ldots & P_nA_n=b_n, \end{array}\]
welche Linien positiv oder negativ zu nehmen sind, je nachdem in ihren Ausdrücken die Aufeinanderfolge der zwei ihre Endpunkte bezeichnenden Buchstaben (wie \(P_2\) auf \(A_1\) folgend, in dem Ausdrucke \(A_1P_2=a_2\)), mit der Richtung des Lichtes übereinstimmt, oder ihr entgegengesetzt ist. Hiernach sind \(h_1\), \(h_2\), \(\ldots\) \(h_{n-1}\) insgesammt positiv.

Um nun, wie es die Aufgabe fordert, aus den gegebenen \(h_1\), \(h_2\), \(\ldots\) und \(g_1\), \(g_2\), \(\ldots\) für ein beliebiges \(a_1\) das zugehörige \(b_n\) zu finden, hat man die Gleichungen aufzulösen:
\[\begin{array}{c} \frac{1}{a_1}+\frac{1}{b_1}=g_1, \\[7pt] \frac{1}{a_2}+\frac{1}{b_2}=g_2, \\[7pt] \frac{1}{a_3}+\frac{1}{b_3}=g_3, \\[7pt] \ldots \\ \frac{1}{a_n}+\frac{1}{b_n}=g_n, \end{array}\quad \begin{array}{c} b_1+a_2=h_1, \\ b_2+a_3=h_2, \\ \ldots \\ b_{n-1}+a_n=h_{n-1}, \end{array}\]
von denen die Gleichungen zur Rechten von selbst einleuchten, die linker Hand stehenden aber aus den Elementen der Dioptrik bekannt sind. Mittelst eines beliebig gegebenen \(a_1\) kann man daraus nach und nach \(b_1\), \(a_2\), \(b_2\), \(a_3\), \(b_3\), \(\ldots\) \(b_{n-1}\), \(a_n\), und damit endlich \(b_n\) selbst berechnen. Da aber diese ziemlich weitläufige Rechnung für jeden anders gewählten Werth \(a_1\) wiederholt werden müsste, und gleichwohl, im Allgemeinen wenigstens, die Werthe von \(b_1\), \(a_2\), \(\ldots\) \(a_n\) nicht weiter zu wissen verlangt werden, so wollen wir durch Elimination dieser Grössen eine Gleichung zwischen \(a_1\) und \(b_n\) unmittelbar abzuleiten suchen.

\SecKey{10-s3}§. 3. Aus den obigen Gleichungen folgt:
\[b_1=\frac{1}{g_1-\frac{1}{a_1}},\]
\NFolio{MB4}{482}\[\begin{aligned} b_2&=\frac{1}{g_2-\frac{1}{a_2}}=\frac{1}{g_2-\frac{1}{h_1-b_1}}=\frac{1}{g_2-\frac{1}{h_1-\frac{1}{g_1-\frac{1}{a_1}}}} \\ b_3&=\frac{1}{g_3-\frac{1}{h_2-b_2}}=\frac{1}{g_3-\frac{1}{h_2-\frac{1}{g_2-\frac{1}{h_1-\frac{1}{g_1-\frac{1}{a_1}}}}}} \end{aligned}\]
u. s. w. Aus der Natur der Kettenbrüche erhellet aber leicht, dass, wenn man aus den Elementen \(a\), \(b\), \(c\), \(d\), \(\ldots\) die Zusammensetzungen bildet:
\[\begin{aligned}{} [a,\ b]&=ab-1, \\{} [a,\ b,\ c]&=[a,\ b]\,c-a, \\{} [a,\ b,\ c,\ d]&=[a,\ b,\ c]\,d-[a,\ b], \\{} [a,\ b,\ c,\ d,\ e]&=[a,\ b,\ c,\ d]\,e-[a,\ b,\ c], \end{aligned}\]
etc. und eben so
\[\begin{aligned}{} [b,\ c]&=bc-1, \\{} [b,\ c,\ d]&=[b,\ c]\,d-b, \end{aligned}\]
u. s. w. setzt, der Kettenbruch
\[\frac{1}{a-\frac{1}{b-\frac{1}{c-\text{etc.}\frac{}{-\frac{1}{k}}}}}=\frac{[b,\ c,\ \ldots\ k]}{[a,\ b,\ c,\ \ldots\ k]}\]
ist.

Auch besitzen diese Ausdrücke die nicht schwer zu erweisenden Eigenschaften, dass
\[[a,\ b,\ \ldots\ i]\,[b,\ c,\ \ldots\ i,\ k]-[a,\ b,\ \ldots\ i,\ k]\,[b,\ c,\ \ldots\ i]=1,\]
und dass
\[[a,\ b,\ \ldots\ i,\ k]=[k,\ i,\ \ldots\ b,\ a],\]
so dass die Elemente, ohne den Werth des Ausdrucks zu verändern, auch in umgekehrter Folge genommen werden können\Fn{Vergl. \Sp{Euler}: \emph{Specimen algorithmi singularis} in \emph{Nov. Comment. Petropol.} Tom. IX.}.

\NFolio{MB4}{483}Hiernach ist nun:
\[\begin{aligned} b_1&=\frac{a_1}{[g_1,\ a_1]}, \\ b_2&=\frac{[h_1,\ g_1,\ a_1]}{[g_2,\ h_1,\ g_1,\ a_1]}, \\ b_3&=\frac{[h_2,\ g_2,\ h_1,\ g_1,\ a_1]}{[g_3,\ h_2,\ g_2,\ h_1,\ g_1,\ a_1]}, \end{aligned}\]
und überhaupt:
\[\begin{aligned} b_n&=\frac{[h_{n-1},\ g_{n-1},\ h_{n-2},\ \ldots\ h_1,\ g_1,\ a_1]}{[g_n,\ h_{n-1},\ g_{n-1},\ h_{n-2},\ \ldots\ h_1,\ g_1,\ a_1]} \\ &=\frac{[h_{n-1},\ \ldots\ h_1,\ g_1,]\,a_1-[h_{n-1},\ \ldots\ h_1]}{[g_n,\ h_{n-1}\ \ldots\ h_1,\ g_1]\,a_1-[g_n,\ h_{n-1}\ \ldots\ h_1]} \\ &=\frac{[g_1,\ \ldots\ h_{n-1}]\,a_1-[h_1,\ \ldots\ h_{n-1}]}{[g_1,\ \ldots\ h_{n-1},\ g_n]\,a_1-[h_1,\ \ldots\ h_{n-1},\ g_n]}. \end{aligned}\]

Setzt man daher, um die \Sp{Lagrange}'sche Bezeichnungsart beizubehalten:
\[\begin{array}{ll}{} [g_1,\ h_1,\ \ldots\ h_{i-1}]=H_i; & -[h_1,\ g_2,\ \ldots\ h_{i-1}]=L_i, \\ {[g_1,\ h_1,\ \ldots\ g_{i-1}]}=M_i; & -[h_1,\ g_2,\ \ldots\ g_{i-1}]=N_i, \end{array}\]
so wird:
\[b_n=\frac{H_na_1+L_n}{M_{n+1}a_1+N_{n+1}},\]
wonach man, wenn einmal die vier, bloss von der Structur des Linsensystems abhängigen Grössen \(H_n\), \(\ldots\) \(N_{n+1}\) berechnet sind, für jedes gegebene \(a_1\) das zugehörige \(b_n\) leicht finden kann.

\SecKey{10-s4}§. 4. Die Berechnung der vier Grössen \(H_n\), \(\ldots\) \(N_{n+1}\) lässt sich leicht auf verschiedene Arten anstellen, von denen folgende zwei die vorzüglichsten sein möchten.

Man hat:
\[H_{i+1}=[g_1,\ \ldots\ h_{i-1},\ g_i,\ h_i]=[g_1,\ \ldots\ h_{i-1},\ g_i]\,h_i-[g_1,\ \ldots\ h_{i-1}],\]
d. i.
\[H_{i+1}=h_iM_{i+1}-H_i,\]
und eben so ergeben sich:
\[\begin{aligned} L_{i+1}&=h_iN_{i+1}-L_i, \\ M_{i+1}&=g_iH_i-M_i, \\ N_{i+1}&=g_iL_i-N_i. \end{aligned}\]

\NFolio{MB4}{484}Hiernach ist bei einem System von zwei Gläsern:
\[\begin{gathered} H_2=[g_1,\ h_1]=g_1h_1-1,\quad L_2=-[h_1]=-h_1, \\ M_3=g_2H_2-M_2,\quad \text{wo}\quad M_2=[g_1]=g_1, \\ N_3=-[h_1,\ g_2]=1-h_1g_2; \end{gathered}\]
bei einem System von drei Gläsern:
\[\begin{array}{ll} H_3=h_2M_3-H_2, & L_3=h_2N_3-L_2, \\ M_4=g_3H_3-M_3, & N_4=g_3L_3-N_3, \end{array}\]
u. s. w. Noch bemerke man, dass nach diesen Formeln rückwärts:
\[\begin{gathered} H_1=h_1M_2-H_2=1,\quad M_1=g_1H_1-M_2=0, \\ N_2=g_2L_2-N_3=-1,\quad L_1=h_1N_2-L_2=0, \\ N_1=g_1L_1-N_2=1 \end{gathered}\]
sich findet.

\SecKey{10-s5}§. 5. Eine andere Methode, die Werthe von \(H\), \(\ldots\) \(N\) zu berechnen, und welche \Sp{Piola} in der Eingangs erwähnten Abhandlung, wiewohl auf andere Weise, als es jetzt geschehen soll, entwickelt, besteht in Folgendem. Es ist:
\[\begin{aligned} H_{i+1}&=[h_i,\ g_i,\ h_{i-1},\ \ldots\ g_2,\ h_1,\ g_1] \\ &=\frac{[h_i,\ g_i,\ \ldots\ g_1]}{[g_i\ \ldots\ g_1]}\cdot\frac{[g_i,\ h_{i-1},\ \ldots\ g_1]}{[h_{i-1},\ \ldots\ g_1]}\ldots\frac{[g_2,\ h_1,\ g_1]}{[h_1,\ g_1]}\cdot\frac{[h_1,\ g_1]}{g_1}\cdot g_1 \\ &=(h_i,\ g_i,\ \ldots\ g_1)\,(g_i,\ h_{i-1},\ \ldots\ g_1)\ldots(g_2,\ h_1,\ g_1)\,(h_1,\ g_1)\,g_1, \end{aligned}\]
wenn man den Bruch
\[\frac{[a,\ b,\ c,\ \ldots\ k]}{[b,\ c,\ \ldots\ k]}=(a,\ b,\ c,\ \ldots\ k)\]
setzt. Nach \Go{or-10-s3}{§. 3} ist aber dieser Bruch dem Kettenbruche
\[a-\frac{1}{b-\frac{1}{c-\text{etc.}}}\]
gleich; folglich:
\[(a,\ b,\ c,\ \ldots\ k)=a-\frac{1}{(b,\ c,\ \ldots\ k)},\]
und hiernach lassen sich die Factoren, aus welchen wir \(H_i\) zusammengesetzt dargestellt haben, ein jeder aus dem nächstvorhergehenden sehr leicht berechnen, nämlich:
\[(h_1,\ g_1)=h_1-\frac{1}{g_1},\quad (g_2,\ h_1,\ g_1)=g_2-\frac{1}{(h_1,\ g_1)},\text{ u. s. w.}\]

\NFolio{MB4}{485}Setzt man daher
\[h_1-\frac{1}{g_1}=\alpha,\quad g_2-\frac{1}{\alpha}=\beta,\quad h_2-\frac{1}{\beta}=\gamma,\quad g_3-\frac{1}{\gamma}=\delta,\text{ u. s. w.},\]
so wird:
\[H_2=\alpha g_1,\quad H_3=\gamma\beta\alpha g_1,\quad \text{u. s. w.}\]

Mit Weglassung des ersten Factors von \(H_{i+1}\) erhält man \(M_{i+1}\) und daher ist
\[M_2=g_1,\quad M_3=\beta\alpha g_1,\quad \text{u. s. w.}\]

Auf ähnliche Art ergiebt sich
\[\begin{gathered} -N_3=\mu h_1,\quad -N_4=\pi\nu\mu h_1,\quad \text{u. s. w.} \\ -L_2=h_1,\quad -L_3=\nu\mu h_1,\quad -L_4=\varrho\pi\nu\mu h_1,\text{ u. s. w.}, \end{gathered}\]
wenn
\[g_2-\frac{1}{h_1}=\mu,\quad h_2-\frac{1}{\mu}=\nu,\quad g_3-\frac{1}{\nu}=\pi,\quad \text{u. s. w.}\]
gesetzt wird.

\SecKey{10-s6}§. 6. Statt, wie bisher, den Vereinigungspunkt der Strahlen vor der Brechung durch das erste Glas, in die Axe selbst fallen zu lassen, wollen wir ihn jetzt ausserhalb der Axe annehmen und ihn mit \(C\) bezeichnen. Mit ihm werden auch alle übrigen Vereinigungspunkte, welche der Reihe nach
\[C_1,\ C_2,\ \ldots\ C_n\]
heissen mögen, ausserhalb der Axe sein und zwar so, dass \(C\) und \(C_1\) mit \(P_1\), \(C_1\) und \(C_2\) mit \(P_2\), u. s. w. in einer Geraden liegen (nach dem aus der Dioptrik bekannten Satze, dass Object, Bild und Mittelpunkt der Linse immer in einer Geraden enthalten sind). Nehmen wir ferner an, dass \(C\) mit \(A\) gleich weit von der ersten Linse entfernt sei, dass also \(CA\) auf der Axe perpendikular steht, so werden auch \(A_1C_1\), \(A_2C_2\), u. s. w. perpendikular auf der Axe sein. Heissen diese Perpendikel \(AC\), \(A_1C_1\), \(\ldots\) \(A_nC_n\) resp. \(c\), \(c_1\), \(c_2\), \(\ldots\) \(c_n\). Sie sind insgesammt in einer durch die Axe gehenden Ebene enthalten, und positiv oder negativ zu nehmen, je nachdem sie in dieser Ebene auf der einen oder der anderen Seite der Axe liegen.

Zur vollständigen Lösung der Aufgabe, wie aus dem durch \(a_1\) und \(c\) bestimmten Orte von \(C\) der durch \(b_n\) und \(c_n\) bestimmte Ort von \(C_n\) (oder, was dasselbe ist, aus dem Ort und der Grösse des Objectes \(AC\) der Ort und die Grösse des durch alle Gläser gemachten \NFolio{MB4}{486}Bildes \(A_nC_n\)) gefunden werden kann, hierzu ist nur noch übrig, die Abhängigkeit des \(c_n\) von \(a_1\) und \(c\) zu zeigen, indem wir die Relation zwischen \(a_1\) und \(b_n\) schon kennen gelernt haben.

\SecKey{10-s7}§. 7. Weil \(AC\), \(A_1C_1\) mit einander parallel sind, und \(AA_1\), \(CC_1\) sich in \(P_1\) schneiden, so verhält sich:
\[AC:A_1C_1=AP_1:A_1P_1=AP_1:-P_1A_1\]
d. i.
\[c:c_1=a_1:-b_1\text{ und eben so }c_1:c_2=a_2:-b_2,\]
u. s. w., und man bekommt durch Zusammensetzung aller dieser \(n\) Verhältnisse:
\[\frac{c}{c_n}=(-1)^{n}\frac{a_1a_2\ldots a_n}{b_1b_2\ldots b_n}.\]

Es ist aber allgemein (\Go{or-10-s3}{§. 3}):
\[b_i=\frac{H_ia_1+L_i}{M_{i+1}a_1+N_{i+1}},\]
folglich:
\[\begin{aligned} a_{i+1}=h_i-b_i&=\frac{(h_iM_{i+1}-H_i)a_1+h_iN_{i+1}-L_i}{M_{i+1}a_1+N_{i+1}} \\ &=\frac{H_{i+1}a_1+L_{i+1}}{M_{i+1}a_1+N_{i+1}} \end{aligned}\]
(\Go{or-10-s4}{§. 4}), und eben so
\[a_i=\frac{H_ia_1+L_i}{M_ia_1+N_i},\]
folglich
\[\frac{a_i}{b_i}=\frac{M_{i+1}a_1+N_{i+1}}{M_ia_1+N_i},\]
und eben so
\[\frac{a_{i-1}}{b_{i-1}}=\frac{M_ia_1+N_i}{M_{i-1}a_1+N_{i-1}},\]
u. s. w.; folglich
\[\frac{a_i}{b_i}\cdot\frac{a_{i-1}}{b_{i-1}}\cdots\frac{a_1}{b_1}=\frac{M_{i+1}a_1+N_{i+1}}{M_1a_1+N_1}=M_{i+1}a_1+N_{i+1},\]
weil \(M_1=0\) und \(N_1=1\) (\Go{or-10-s4}{§. 4}). Hiernach wird:
\[c_n=\frac{(-1)^{n}c}{M_{n+1}a_1+N_{n+1}},\]
wodurch man, wenn schon wegen \(b_n\) der Nenner dieses Ausdruckes berechnet worden, den Werth von \(c_n\) zugleich erhält, und welcher, je nachdem er positiv oder negativ ist, ein aufrechtes oder verkehrtes Bild zu erkennen giebt.

\SecKey{10-s8}\NFolio{MB4}{487}§. 8. Wiewohl die Bestimmung des Ortes und der Grösse des Objectes\Sic{80} bei einem aus mehreren Gläsern bestehenden Systeme ungleich zusammengesetzter, als bei einem einfachen Glase ist, so lassen sich doch zwischen den Erscheinungen bei Einem Glase und denen bei der Verbindung mehrerer, einige sehr merkwürdige Analogieen aufstellen, wodurch man die bei einem solchen Systeme statthabenden Gesetze sehr leicht übersehen kann.

Sei \(P\) der Mittelpunkt eines Linsenglases, und in der Axe desselben \(A\) der Ort des Objectes, \(B\) der des Bildes, sei ferner
\[AP=a,\quad PB=b,\quad \text{die \Sp{Brennweite} des Glases gleich }f,\]
so ist
\[\frac{1}{a}+\frac{1}{b}=\frac{1}{f},\text{ oder }(a+b)f=ab,\]
d. i.
\[(a-f)(b-f)=f^{2},\]
und \(a:b\) gleich dem Verhältniss zwischen den Durchmessern von Object und Bild. Man setze nun:
\[\alpha=a-f,\quad \beta=b-f,\]
so kommt nach Elimination von \(a\) und \(b\):
\[\alpha\beta=f^{2}\text{ und }a:b=\alpha:f=f:\beta=\sqrt{\alpha}:\sqrt{\beta}.\]

Man bestimme demnach in der Axe zwei Punkte \(F\) und \(G\) so, dass \(FP=PG=f\), dass also \(F\) und \(G\) die beiden Brennpunkte sind, und zwar \(F\) auf der das Licht empfangenden oder vorderen Seite der Linse, und \(G\) auf der hinteren Seite liegt, oder umgekehrt, je nachdem \(f\) positiv oder negativ, d. i. die Linse erhaben oder hohl ist. Alsdann ist:
\[AF=AP-FP=a-f=\alpha,\]
und
\[GB=PB-PG=b-f=\beta,\]
mithin
\[AF\cdot GB=f^{2}\]
und
\[AP:PB=AF:FP=PG:GB=\sqrt{AF}:\sqrt{GB}.\]

Nennt man daher (weil für \(AF=0\), \(GB=\infty\) und für \(GB=0\), \(AF=\infty\) wird,) den Ort \(F\), wo das Object sich befinden muss, wenn das Bild unendlich entfernt sein soll, den \Sp{ersten Brennpunkt}, und den Ort \(G\) des Bildes, wenn das Object unendlich fern ist, den \Sp{zweiten Brennpunkt}, so kann man die gefundenen Formeln in folgendem Satze aussprechen:

\NFolio{MB4}{488}\emph{Die mittlere Proportionallinie zwischen dem Abstande des Objectes vom ersten und dem Abstande des Bildes vom zweiten Brennpunkte ist der Brennweite gleich. Dabei liegt} (weil \(AF\) und \(GB\) zugleich positiv oder zugleich negativ sein müssen) \emph{das Bild rechts vom zweiten Brennpunkte, wenn das Object links vom ersten absteht, und umgekehrt. Auch verhalten sich die Durchmesser von Object und Bild, wie die Quadratwurzeln aus diesen Abständen.}

\SecKey{10-s9}§. 9. Dieser Satz lässt sich nun auch Wort für Wort auf jedes aus \Sp{mehreren} Gläsern bestehende System anwenden. Um dieses zu zeigen, wollen wir für's Erste die in \Go{or-10-s3}{§. 3} enthaltene Relation zwischen \(a_1\) und \(b_n\) auf die Form \(\alpha\beta=f^{2}\) zu bringen suchen. Sei zu dem Ende:
\[a_1=p+\alpha,\quad b_n=q+\beta,\]
wo \(\alpha\) und \(\beta\), eben so wie \(a_1\) und \(b_n\), mit dem Orte des Objects und des Bildes veränderlich, \(p\) und \(q\) von der Structur des Systems abhängige und daher constante Grössen sein sollen. Substituirt man diese Werthe für \(a_1\) und \(b_n\) in der gedachten Relation:
\[M_{n+1}a_1b_n-H_na_1+N_{n+1}b_n=L_n,\]
so kommt:
\[\begin{gathered} M_{n+1}\alpha\beta+(M_{n+1}q-H_n)\alpha+(M_{n+1}p+N_{n+1})\beta= \\ =L_n-M_{n+1}pq+H_np-N_{n+1}q. \end{gathered}\]

Bestimmt man demnach \(p\) und \(q\) so, dass
\[M_{n+1}p+N_{n+1}=0\text{ und }M_{n+1}q-H_n=0,\]
so zieht sich unsere Gleichung zusammen in:
\[M_{n+1}\alpha\beta=L_n+H_np,\]
und wird nach Elimination von \(p\):
\[\begin{gathered} M_{n+1}^{2}\alpha\beta=L_nM_{n+1}-H_nN_{n+1} \\ =-[h_1,\ \ldots\ h_{n-1}][g_1,\ h_1,\ \ldots\ h_{n-1},\ g_n]+[g_1,\ h_1,\ \ldots\ h_{n-1}][h_1,\ \ldots\ h_{n-1},\ g_n] \\ =1 \end{gathered}\]
(\Go{or-10-s3}{§. 3}), oder
\[\alpha\beta=f^{2},\quad \text{wenn}\quad \frac{1}{M_{n+1}}=f\]
gesetzt wird. Bezeichnen daher, wie in \Go{or-10-s1}{§. 1}, \(P_1\) und \(P_n\) die Mittelpunkte des ersten und letzten Glases, und macht man in der Axe
\[FP_1=p=-\frac{N_{n+1}}{M_{n+1}},\quad P_nG=q=\frac{H_n}{M_{n+1}},\] \NFolio{MB4}{489}so wird
\[\begin{gathered} AF=AP_1-FP_1=a_1-p=\alpha, \\ GA_n=P_nA_n-P_nG=b_n-q=\beta, \end{gathered}\]
folglich
\[AF.GA_n=f^{2}.\]

Nennt man also wiederum \(F\) und \(G\), als diejenigen zwei Punkte, in deren erstem das Object, im zweiten das Bild sich befindet, wenn das andere von beiden unendlich weit entfernt ist, den \Sp{ersten} und \Sp{zweiten Brennpunkt}, so ist auch \emph{bei jedem System von Gläsern die mittlere Proportionallinie zwischen den Abständen des Objectes und Bildes vom ersten und vom zweiten Brennpunkt von constanter Länge \(=f\)}, die man, analog dem Vorigen, \Sp{die Brennweite des Systems} genannt hat, und deren reciproker Werth
\[=g=[g_1,\ h_1,\ \ldots\ h_{n-1},\ g_n]\]
ist.

Was ferner das Verhältniss zwischen den Durchmessern des Objectes und des Bildes anlangt, so ist dieses (\Go{or-10-s7}{§. 7})
\[\begin{aligned} =(-1)^{n}c:c_n&=M_{n+1}a_1+N_{n+1}:1 \\ &=M_{n+1}(\alpha+p)+N_{n+1}:1 \\ &=M_{n+1}\alpha:1,\quad \text{weil}\quad M_{n+1}p+N_{n+1}=0, \\ &=\alpha:f=f:\beta=\sqrt{\alpha}:\sqrt{\beta} \\ &=\sqrt{AF}:\sqrt{GA_n}, \end{aligned}\]
eben so wie im vorigen Paragraphen bei der einfachen Linse.

Man kann sich nach diesen Formeln leicht eine übersichtliche Vorstellung verschaffen von dem Gange des Bildes und der Veränderung seiner Grösse, während das Object längs der Axe hin bewegt wird. Heissen \(X\) und \(Y\) zwei unendlich entfernte Punkte der Axe, \(X\) nach der Seite zu liegend, von welcher das Licht herkommt, \(Y\) nach der Seite zu, nach welcher es geht. Ist nun das Object \(A\) in \(X\), so befindet sich das Bild \(B\) (statt \(A_n\)) in \(G\) und ist unendlich klein. Wird hierauf \(A\) von \(X\) nach \(F\) bewegt, so geht \(B\) mit immer wachsendem Durchmesser von \(G\) nach \(Y\), wo es unendlich gross wird. Es macht darauf \(B\) einen Sprung durch das Unendliche von \(Y\) nach \(X\), verkehrt dabei seine Lage und geht mit abnehmender Geschwindigkeit und abnehmendem Durchmesser von \(X\) nach \(G\) zurück, während \(A\) von \(F\) nach \(Y\) fortgeführt wird.

\NFolio{MB4}{490}Allerdings ist der bei weitem grösste Theil des letzteren Weges von \(A\), wo \(A\) hinter dem ersten Glase sich befindet (auch wohl ein Theil des ersteren Weges von \(A\), wenn \(F\) hinter dem ersten Glase liegt), nicht unmittelbar möglich, weil die von \(A\) herkommenden Strahlen in der Richtung von \(X\) nach \(Y\) zunächst das erste Glas treffen sollen. Man sieht aber von selbst, dass man, um dieser scheinbaren Unmöglichkeit zu begegnen, nur die Strahlen des vor das erste Glas gestellten Objects mittelst anderer Gläser oder auch Spiegel, convergirend auffallen lassen darf, welche Strahlen erst hinter dem ersten Glase zu einem die Stelle des Objects nunmehr vertretenden Bilde sich vereinigen würden. Uebrigens bemerke man noch das aus dem Vorigen leicht zu entnehmende allgemeine Gesetz, dass die Bewegung von Object und Bild längs der Axe immer nach einerlei Richtung geschieht.

\SecKey{10-s10}§. 10. Ausser den zwei Brennpunkten \(F\), \(G\) giebt es bei jedem Linsensystem noch vier andere merkwürdige Punkte\Fn{Die hier eingeführten Fundamentalpunkte, für welche \(c=c_n\), sind bekanntlich von \Sp{Gauss} (\emph{Dioptrische Untersuchungen} S. 13, 1841) als \Sp{Hauptpunkte} bezeichnet worden. Die Punkte, für welche \(c=-c_n\), sind dagegen mit den \Sp{Listing-Moser}'schen \Sp{Knotenpunkten} (\emph{Beitrag zur physiologischen Optik} S. 10, 1845, \emph{Dove's Repertorium} Bd. V, S. 372, 1844) nicht identisch. A. d. H} --- \(Q\), \(Q'\), \(R\), \(R'\) will ich sie bezeichnen, --- welche paarweise von den beiden Brennpunkten um die Brennweite des Systems abstehen, so dass:
\[Q'F=FQ=RG=GR'=f.\]

Da hiernach
\[QF.GR=Q'F.GR'=f^{2},\]
so sind nach \Go{or-10-s9}{§. 9} \(R\) und \(R'\) die Oerter des Bildes, wenn das Object sich resp. in \(Q\), \(Q'\) befindet. Auch ist dann beide Male das Bild mit dem Object von gleicher Grösse, nur das eine Mal aufrecht, das andere Mal verkehrt. Man hat nämlich, wenn das Object in \(Q\) ist:
\[c:c_n=(-1)^{n}(\alpha=QF):f=(-1)^{n}\Sic{81}:1,\]
und wenn das Object in \(Q'\) ist:
\[c:c_n=(-1)^{n}Q'F:f=(-1)^{n}:1.\]
Befindet sich also das Object in \(Q\), (\(Q'\)), so ist das Bild aufrecht oder verkehrt, je nachdem die Zahl der Gläser ungerade oder gerade (gerade oder ungerade) ist.

Will man zwei beliebige zusammengehörige Oerter von Object \(A\) und Bild \(B\) durch ihre Abstände von diesen Punkten bestimmen, \NFolio{MB4}{491}so hat man:
\[f^{2}=AF.GB=(AQ+QF)(GR+RB)=(AQ-f)(RB-f),\]
woraus
\[\frac{1}{AQ}+\frac{1}{RB}=\frac{1}{f}\]
folgt; und eben so erhält man in Bezug auf \(Q'\) und \(R'\):
\[\frac{1}{Q'A}+\frac{1}{BR'}=\frac{1}{f}.\]
Noch fliesst aus der ersten dieser zwei Gleichungen:
\[\frac{AQ}{RB}=\frac{AQ-f}{f}=\frac{AF}{f},\]
und aus der zweiten:
\[\frac{Q'A}{BR'}=-\frac{AF}{f},\]
folglich:
\[\frac{AQ}{RB}=-\frac{Q'A}{BR'}=\frac{\alpha}{f}=\frac{(-1)^{n}c}{c_n}\]
und
\[\frac{QA}{AQ'}=-\frac{RB}{BR'}.\]

Die Linien \(QQ'\) und \(RR'\) werden daher, erstere durch das Object, letztere durch das Bild, nach Verhältnissen getheilt, die einander gleiche und entgegengesetzte Exponenten haben, so dass, je nachdem das Object innerhalb oder ausserhalb \(QQ'\) liegt, das Bild ausserhalb oder innerhalb \(RR'\) fällt. Nächstdem verhalten sich die Durchmesser von Object und Bild, wie ihre resp. Abstände von \(Q\) und \(R\), oder von \(Q'\) und \(R'\).

Hat man es nur mit einem Glase zu thun, so fallen, weil hier \(FG=2f\) ist, die Punkte \(Q\) und \(R\) mit dem Mittelpunkt \(P\) des Glases zusammen. Schreibt man demnach in dem Vorigen, \(P\) für \(Q\) sowohl als für \(R\), so erhält man die aus den Elementen der Dioptrik schon bekannten Formeln:
\[\begin{gathered} \frac{1}{AP}-\frac{1}{PB}\Sic{82}\left(=\frac{1}{Q'A}+\frac{1}{BR'}\right)=\frac{1}{f}, \\ -\frac{c}{c_1}=\frac{AP}{PB}=-\frac{Q'A}{BR'}, \end{gathered}\]
wo
\[Q'P=PR'=2f.\]

Man sieht daher, wie auch diese nur für Ein Glas geltenden Formeln auf jedes beliebige System von Gläsern ausgedehnt werden können.

\ShortRule
\NFolio{MB4}{492}\Head{\HeadMark{10-h1809}{Von den Fernröhren}Von den Fernröhren.}
\SecKey{10-s11}§. 11. Unter einem Fernrohr soll hier überhaupt ein System von Gläsern verstanden werden, bei welchem parallel auf das erste Glas fallende Strahlen von dem letzten Glase auch parallel wieder ausgehen, oder, was dasselbe ist, wo für ein unendlich entferntes Object auch das Bild unendlich entfernt liegt, wo also beide Brennpunkte des Systems unendlich entfernt sind, mithin die Brennweite \(f\) unendlich gross, also \(M_{n+1}=0\) ist. Und in der That geht die allgemeine Gleichung zwischen \(a_1\) und \(b_n\) (\Go{or-10-s3}{§. 3}), für \(M_{n+1}=0\) über in:
\[b_n=\frac{H_na_1+L_n}{N_{n+1}},\]
wo für \(a_1=\infty\) auch \(b_n=\infty\) wird. \emph{Die Gleichung}
\[M_{n+1}=0\]
\emph{ist daher die nothwendige und hinreichende Bedingung, bei weleher\Sic{83} ein System von Gläsern als Fernrohr dienen kann.}

\SecKey{10-s12}§. 12. Die Gleichung zwischen den Elementen \(a_1\) und \(b_n\), wodurch die Oerter des Objects und seines Bildes bestimmt werden, ist demnach bei dem Fernrohr vom ersten Grade oder linear, während sie bei jedem anderen System von Gläsern vom zweiten Grade, oder, um mich bestimmter auszudrücken, hyperbolisch war, indem die Gleichung zwischen diesen Elementen (\(a_1\) und \(b_n\) \Go{or-10-s3}{§. 3}, oder \(\alpha\) und \(\beta\) \Go{or-10-s9}{§. 9}, oder \(AQ\) und \(RB\) \Go{or-10-s10}{§. 10}), als Abscissen und Ordinaten betrachtet, einer Hyperbel angehörte.

Stellt man sich daher das Object längs der Axe sich bewegend vor, so ist bei dem Fernrohr die Geschwindigkeit des Bildes der des Objectes proportional. Sind nämlich \(A\) und \(B\), \(A'\) und \(B'\) zwei Paare zusammengehöriger Oerter von Object und Bild, so hat man:
\[\begin{aligned} N_{n+1}.P_nB&=H_n.AP_1+L_n, \\ N_{n+1}.P_nB'&=H_n.A'P_1+L_n, \end{aligned}\]
folglich, nach Abzug der unteren Gleichung von der oberen:
\[N_{n+1}.B'B=H_n.AA'\]
oder
\[AA':BB'=-N_{n+1}:H_n=N_{n+1}^{2}:1=1:H_n^{2},\] \NFolio{MB4}{493}indem die Gleichung des \Go{or-10-s9}{§. 9}:
\[L_nM_{n+1}-H_nN_{n+1}=M_{n+1}^{2}f^{2}=1,\]
für das Fernrohr in
\[-H_nN_{n+1}=1\]
übergeht. Zugleich sieht man daraus, dass, eben so wie bei einem Linsensystem überhaupt (\Go{or-10-s9}{§. 9}), auch beim Fernrohr die Bewegung von Object und Bild immer nach einerlei Richtung geschieht.

Dasselbe Verhältniss findet auch zwischen den Abständen des Objects und des Bildes vom Fernrohre statt, wenn das eine, und folglich auch das andere, unendlich entfernt ist. Denn je mehr diese Abstände zunehmen, um so näher wird:
\[N_{n+1}:H_n=AP_1:P_nB=AD:DB=AD:-BD,\]
und daher
\[AD:BD=N_{n+1}^{2}:1=1:H_n^{2},\]
wo \(D\) irgend einen Punkt des Fernrohrs selbst, oder in dessen Nähe, bezeichnet.

\SecKey{10-s13}§. 13. Die Gleichung zwischen den Durchmessern des Objects und des Bildes (\Go{or-10-s7}{§. 7}) wird für das Fernrohr:
\[N_{n+1}c_n=(-1)^{n}c,\]
woraus wir schliessen, \emph{dass, welches auch der Abstand des Objectes vom Fernrohr sein mag, sein Bild doch immer dieselbe Grösse behält.}

Liegen Object und Bild unendlich entfernt, so ist das Verhältniss ihrer \Sp{scheinbaren} Durchmesser:
\[=\frac{c}{AD}:\frac{c_n}{BD}=\frac{c}{c_n}\cdot\frac{BD}{AD}=\frac{N_{n+1}}{(-1)^{n}}\cdot\frac{1}{N_{n+1}^{2}}=1:(-1)^{n}N_{n+1}.\]

Ist also \(N_{n+1}\) absolut grösser als 1, so wird das Fernrohr entlegene Gegenstände nicht nur deutlich, sondern auch, wie es sein praktischer Zweck erfordert, vergrössert zeigen, und diese Vergrösserung durch die Zahl \(N_{n+1}\) gegeben sein. Dabei ist das Bild aufrecht oder umgekehrt, je nachdem bei einer geraden (ungeraden) Anzahl von Gläsern die Zahl \(N_{n+1}\) positiv oder negativ (negativ oder positiv) gefunden wird.

Versteht man unter \Sp{Vergrösserung} im weiteren Sinne den Exponenten des Verhältnisses zwischen den scheinbaren Durchmessern von Bild und Object, wenn beide unendlich entfernt sind, so lässt sich das Bisherige in folgendem Satze zusammenfassen:

\NFolio{MB4}{494}\emph{Die Geschwindigkeit des Objects, dividirt durch die Geschwindigkeit des Bildes, ist, wenn beide Geschwindigkeiten auf die Axe des Fernrohrs bezogen werden, dem Quadrate der Vergrösserung gleich. Werden sie aber nach einer auf der Axe normalen Richtung geschätzt, so ist dieser Quotient der Vergrösserung selbst gleich.} Oder:

\emph{Der Durchmesser des Objects dividirt durch den Durchmesser des Bildes, giebt, wenn beide Durchmesser parallel mit der Axe sind, das Quadrat der Vergrösserung, die Vergrösserung selbst aber, wenn die auf der Axe normalen Durchmesser genommen werden.}

Es bedarf wohl keiner Erinnerung, dass im Vorigen unter den Durchmessern bloss die auf der Axe normalen, als die allein gut wahrnehmbaren, gemeint sind. Wiewohl also von diesen Durchmessern der des Bildes immer \(N_{n+1}\)-mal kleiner ist, als der des Objectes, auch wenn das Object sehr weit entfernt liegt, so erscheint doch in diesem Falle der erstere Durchmesser \(N_{n+1}\)-mal grösser als der letztere, weil dann das Bild \(N_{n+1}^{2}\)-mal näher ist, als das Object.

Der Satz, dass der Durchmesser des Objects, dividirt durch den Durchmesser des Bildes, die Vergrösserung giebt, liegt übrigens dem von \Sp{Adams} erfundenen \Sp{Auzometer} zu Grunde, wo zum Objecte das Objectivglas selbst, oder vielmehr dessen Einfassung, dient.\Fn{In \Sp{Gehler's} \emph{Physikalischen Wörterbuche}, Art. \Sp{Auzometer}, findet sich bei Erklärung des Princips, worauf dieses Instrument beruht, eine kleine Unrichtigkeit, die auch in die \Sp{neue} Bearbeitung dieses Wörterbuches übergegangen ist, und welche darin besteht, dass bei dem astronomischen Fernrohr mit zwei Gläsern, als auf welches daselbst bei Erläuterung des Princips allein Rücksicht genommen wird, das Bild der Objectivfassung auf das Ocular selbst fallen soll, da es doch, wie dort später ebenfalls bemerkt wird, dahin fällt, wo sonst das Auge hingehalten werden muss.}

\SecKey{10-s14}§. 14. Es ist im Obigen gezeigt worden, wie die Haupteigenschaften eines beliebigen Systems von Gläsern ganz analog denen sind, welche schon jedes einfache erhabene oder hohle Glas besitzt; wie die Bestimmung von Ort und Grösse des Bildes aus dem Ort und der Grösse des Objects mittelst der Brennweite und der Brennpunkte, nach einerlei Formeln bei einfachen Linsen und bei ganzen Systemen geschehen kann. Auf gleiche Art wird nun auch der jetzt betrachtete specielle Fall, wo die Brennweite des Systems unendlich gross ist, sein Analogon unter den einfachen Gläsern haben: --- ein Glas mit einer ebenfalls unendlich grossen Brennweite, d. h. ein Glas, dessen zwei Seiten einander parallel sind. Was daher ein solches Glas unter den einfachen Linsen ist, dieselbe Stelle nimmt das Fernrohr unter den Systemen von Linsen ein. So wie bei einem \NFolio{MB4}{495}Fernrohr das Bild für jeden Ort des Objects einerlei Grösse hat, und sich gleichförmig bewegt, wenn das Object um gleiche Räume fortgerückt wird, so finden sich dieselben Eigenschaften auch bei dem Glase mit parallelen Seiten vor, indem hier das Bild und Object immer zusammenfallen, und wobei folglich die Vergrösserungszahl \(=1\) wird.

Es werde hier noch bemerkt, dass bloss aus Hohlgläsern ein Fernrohr zu construiren unmöglich ist. Sind nämlich \(g_1\), \(g_2\), \(g_3\), \(\ldots\) insgesammt negativ (\(h_1\), \(h_2\), \(\ldots\) sind ihrer Natur nach immer positiv), so findet sich aus den Formeln, sowohl in \Go{or-10-s4}{§. 4} als in \Go{or-10-s5}{§. 5}, \(M_2\) negativ, \(M_3\) positiv, \(M_4\) negativ und so fort abwechselnd, also \((-1)^{n}M_{n+1}\) immer positiv und niemals Null.

\SecKey{10-s15}§. 15. Der Vollständigkeit wegen ist es noch übrig, zu zeigen, wie bei einem Fernrohr die für ein angenommenes Gesichtsfeld erforderlichen Oeffnungen der Gläser und der vortheilhafteste Ort des Auges bestimmt werden können. Zu diesem Ende wollen wir für's Erste bei einem System von Gläsern überhaupt den Weg eines, vor seiner Brechung durch das erste Glas, die Axe in \(A\) treffenden Strahles näher untersuchen. Es begegne dieser Strahl dem \(1^{\text{sten}}\), \(2^{\text{ten}}\), \(\ldots\) \(n^{\text{ten}}\) Glase resp. in \(S_1\), \(S_2\), \(\ldots\) \(S_n\).

Weil alle vom Punkte \(A\) der Axe ausgehenden Strahlen nach ihrer Brechung durch das erste Glas, den Punkt \(A_1\) der Axe zum Vereinigungspunkte haben, so muss auch \(S_1S_2\) durch \(A_1\) gehen, indem \(S_1S_2\) der Weg unseres von \(A\) kommenden Strahles unmittelbar nach seinem Durchgange durch das erste Glas ist. Aus ähnlichem Grunde müssen \(S_2\) und \(S_3\) mit \(A_2\), u. s. w. in einer Geraden liegen, und der Strahl wird, nach seiner Brechung durch das letzte Glas, der Axe in \(A_n\) begegnen. Wenn also die mit einander parallelen Linien \(P_1S_1\), \(P_2S_2\), \(P_3S_3\), \(\ldots\) positiv oder negativ genommen werden, je nachdem die Punkte \(S_1\), \(S_2\), \(S_3\), \(\ldots\) auf der einen oder der anderen Seite der Axe liegen, so muss sich verhalten:
\[P_1S_1:P_2S_2=A_1P_1:A_1P_2=-P_1A_1:A_1P_2,\]
also wenn wir noch
\[P_1S_1=s_1,\quad P_2S_2=s_2,\quad \text{u. s. w.}\]
setzen:
\[s_1:s_2=-b_1:a_2,\]
und ebenso
\[s_2:s_3=-b_2:a_3,\quad \text{u. s. w. bis}\quad s_{n-1}:s_n=-b_{n-1}:a_n.\]

\NFolio{MB4}{496}Werden diese \(n-1\) Proportionen in einander multiplicirt, so kommt:
\[s_1:s_n=(-1)^{n-1}b_1b_2\ldots b_{n-1}:a_2a_3\ldots a_n,\]
und
\[\begin{aligned} b_ns_1:a_1s_n&=(-1)^{n-1}b_1\ldots b_n:a_1\ldots a_n \\ &=(-1)^{n-1}:M_{n+1}a_1+N_{n+1} \end{aligned}\]
(\Go{or-10-s7}{§. 7}), und wenn man darin noch für \(b_n\) seinen Werth aus \Go{or-10-s3}{§. 3} substituirt:
\[(-1)^{n-1}a_1s_n=(H_na_1+L_n)s_1,\]
woraus man, wenn \(a_1\) und \(s_1\) gegeben sind, die Werthe von \(s_2\), \(s_3\), \(\ldots\) \(s_n\) unabhängig von einander finden kann, indem man nur \(n\) nach und nach \(=2\), \(3\), \(\ldots\) zu setzen hat.

Seien endlich noch
\[t,\quad t_1,\quad t_2,\quad \ldots\quad t_{n-1},\quad t_n\]
die Winkel, welche die Theile des Strahles:
\[AS_1,\quad S_1S_2,\quad S_2S_3,\quad \ldots\quad S_{n-1}S_n,\quad S_nA_n\]
mit der Axe machen, und jeder der Winkel, \(t_1\) z. B., positiv oder negativ, je nachdem die Linie \(S_1S_2\) in ihrer geradlinigen Verlängerung über \(S_2\) hinaus nach \Sp{der} Seite zu von der Axe divergirt, wo die positiven oder negativen \(s\) liegen. Alsdann ist wegen der Kleinheit dieser Winkel:
\[\begin{gathered} t=\frac{P_1S_1}{AP_1}=\frac{s_1}{a_1},\quad t_1=\frac{P_1S_1}{A_1P_1}=\frac{P_2S_2}{A_1P_2}=-\frac{s_1}{b_1}=\frac{s_2}{a_2}, \\ t_2=-\frac{s_2}{b_2}=\frac{s_3}{a_3},\quad \text{u. s. w.},\quad t_{n-1}=-\frac{s_{n-1}}{b_{n-1}}=\frac{s_n}{a_n},\quad t_n=-\frac{s_n}{b_n}, \end{gathered}\]
und man erhält, wenn man die hieraus folgenden Werthe für \(a_1\) und \(b_n\) in die obigen Gleichungen substituirt:
\[\begin{aligned} (-1)^{n}t_n&=M_{n+1}s_1+N_{n+1}t, \\ (-1)^{n-1}s_n&=H_ns_1+L_nt. \end{aligned}\]

Die erste dieser zwei Formeln wird für das Fernrohr:
\[(-1)^{n}t_n=N_{n+1}t,\]
und giebt damit zu erkennen, dass Parallelstrahlen, welche vor dem Eintritt in das erste Glas die Axe unter einem Winkel \(=t\) schneiden, nach der letzten Brechung wieder parallel ausfahren und mit der Axe einen Winkel \(=N_{n+1}t\) machen, dass also \(N_{n+1}\) die Vergrösserungszahl ist, wie schon in \Go{or-10-s13}{§. 13} auf andere Weise gezeigt wurde.

\NFolio{MB4}{497}Die zweite Formel lehrt, wenn der Strahl, welcher \Sp{vor} dem Eintritte in das erste Glas die Axe unter einem Winkel \(=t\) schneidet und dieses Glas in einer Entfernung \(=s_1\) von der Axe trifft, auch den übrigen Gläsern soll begegnen können, dass dann die Halbmesser des zweiten, dritten, u. s. w. Glases nicht kleiner sein dürfen als:
\[H_2s_1+L_2t,\quad H_3s_1+L_3t,\quad \text{u. s. w.}\]

Würde aber der Strahl erst \Sp{nach} seinem Eintritt in das erste Glas, ohne von diesem gebrochen zu werden, die Axe unter dem Winkel \(t\) schneiden, so sind die kleinstmöglichen Halbmesser:
\[-H_2s_1+L_2t,\quad -H_3s_1+L_3t,\quad \text{u. s. w.}\]

Für einen mit der Axe parallel einfallenden, und das erste Glas in einem Abstande \(=s_1\) von der Axe treffenden, Strahl werden diese Halbmesser resp.:
\[H_2s_1,\quad H_3s_1,\quad H_4s_1,\quad \text{u. s. w.},\]
und für einen Strahl, welcher durch den Mittelpunkt des ersten Glases selbst geht und mit der Axe einen Winkel \(=t\) macht:
\[L_2t,\quad L_3t,\quad L_4t,\quad \text{u. s. w.}\]

\SecKey{10-s16}§. 16. Wenden wir diese für jedes System von Linsengläsern geltenden Bestimmungen auf das Fernrohr an. Da hier alle von einem und demselben Punkte des Objects ausgehenden Strahlen als parallel mit einander anzusehen sind, und daher die Axe unter gleichem Winkel, welcher \(=t\) sei, schneiden, so darf unter der Voraussetzung, dass alle auf das erste Glas, dessen Halbmesser \(=s_1\), fallenden Strahlen auch das zweite treffen sollen, der Halbmesser des zweiten nicht kleiner sein, als die absolut grössere der beiden Grössen:
\[H_2s_1+L_2t,\quad -H_2s_1+L_2t,\]
und so fort bei den folgenden Gläsern. Da aber unter allen den das erste Glas treffenden Strahlen sich diejenigen am vollkommensten in einem Punkte des Bildes vereinigen, welche nahe um den Mittelpunkt des Glases einfallen, so ist man zufrieden, wenn nur die Axe des auf das erste Glas stossenden Strahlencylinders, oder der \Sp{Hauptstrahl}, die folgenden Gläser ungehindert durchgehen kann. Soll also ein von der Axe des Rohrs um den Winkel \(t\) abliegender Punkt durch dasselbe noch gut gesehen werden können, d. h. \(t\) der scheinbare Halbmesser des Gesichtsfeldes sein, so müssen die Halbmesser \NFolio{MB4}{498}des zweiten, dritten, u. s. w. Glases, unabhängig vom Halbmesser des ersten, die Werthe
\[L_2t,\quad L_3t,\quad \ldots\quad L_nt\]
haben.

\SecKey{10-s17}§. 17. Alle Hauptstrahlen haben als Strahlen, welche von einem und demselben Punkte, nämlich dem Mittelpunkte des ersten Glases, herkommen, nach ihrer Brechung durch das letzte Glas, einen Vereinigungspunkt, dessen Abstand vom letzten Glase \(=b_n\) gefunden wird, wenn man in der Gleichung zwischen \(a_1\) und \(b_n\) (\Go{or-10-s3}{§. 3}) \(a_1=0\) setzt. Dies giebt:
\[b_n=\frac{L_n}{N_{n+1}}.\]
Findet sich hieraus \(b_n\) positiv, so liegt der Vereinigungspunkt, oder das Bild des ersten Glases, \Sp{hinter} dem letzten Glase, und das Auge wird, dahin gebracht, seine vortheilhafteste Stellung haben, indem es nur hier alle Hauptstrahlen zugleich empfangen kann, und in grösserer sowohl, als geringerer Entfernung vom letzten Glase, einen durch die Einfassungen der Gläser verminderten Gesichtskreis hat. Erhält man \(b_n\) negativ, so liegt der Vereinigungspunkt der Hauptstrahlen \Sp{vor} dem letzten Glase, und es bleibt Nichts übrig, als das Auge demselben möglichst nahe zu bringen, wo es allerdings nur noch Hauptstrahlen von Objecten empfangen kann, deren Winkelabstand von der Axe gleich dem Halbmesser der Pupille, dividirt durch \(b_n\), ist.

Ist das Fernrohr bloss aus erhabenen Gläsern zusammengesetzt, sind also, eben so wie \(h_1\), \(h_2\), \(\ldots\), auch \(g_1\), \(g_2\), \(\ldots\) insgesammt positiv, so liegt der Vereinigungspunkt aller Hauptstrahlen stets hinter dem letzten Glase, oder es ist für \(a_1=0\), \(b_n\) immer positiv. Dies lässt sich auf folgende Weise darthun:

Mit Anwendung der in \Go{or-10-s5}{§. 5} gebrauchten Bezeichnung \((a,\penalty300 \ b,\penalty300 \ c,\penalty300 \ \ldots)\) für den Kettenbruch \(a-\frac{1}{b-\text{etc.}}\), und vorausgesetzt, dass \(a\), \(b\), \(c\), \(d\), \(\ldots\) insgesammt positive Grössen sind, hat man:
\[a>a-\frac{1}{b}=(a,\ b),\text{ und eben so }b>(b,\ a\Sic{84}),\]
folglich
\[(a,\ b)=a-\frac{1}{b}>a-\frac{1}{(b,\ c)}=(a,\ b,\ c),\text{ und eben so }(b,\ c)>(b,\ c,\ d),\] \NFolio{MB4}{499}folglich
\[(a,\ b,\ c)=a-\frac{1}{(b,\ c)}>a-\frac{1}{(b,\ c,\ d)}=(a,\ b,\ c,\ d),\text{ u. s. w.},\]
also:
\[a>(a,\ b)>(a,\ b,\ c)>(a,\ b,\ c,\ d)>\ldots\]

Nun ist beim Fernrohr
\[M_{n+1}=[g_n,\ h_{n-1},\ \ldots\ h_1,\ g_1]=0,\]
also auch
\[\frac{[g_n,\ h_{n-1},\ \ldots\ h_1,\ g_1]}{[h_{n-1},\ \ldots\ h_1,\ g_1]}=(g_n,\ h_{n-1},\ \ldots\ h_1,\ g_1)=0.\]
Zugleich ist aber, weil alle Grössen \(g_1\), \(h_1\), \(g_2\), \(\ldots\) positiv sind, dem oben Erwiesenen zufolge:
\[(g_n,\ h_{n-1},\ \ldots\ h_1)>(g_n,\ \ldots\ h_1,\ g_1),\]
mithin \((g_n,\ h_{n-1},\ \ldots\ h_1)\) positiv, d. i.
\[\frac{[g_n,\ h_{n-1},\ \ldots\ h_1]}{[h_{n-1},\ \ldots\ h_1]}=\frac{N_{n+1}}{L_n}=\frac{1}{b_n}\]
eine positive Grösse.

\SecKey{10-s18}§. 18. Es bietet sich uns hier noch eine merkwürdige Form der Bedingungsgleichung dar, unter welcher ein System von Gläsern ein Fernrohr abgiebt. \emph{Soll nämlich aus den Gläsern, von deren Brennweiten die Reciproken \(=g_1\), \(g_2\), \(\ldots\) \(g_n\) sind, ein Fernrohr construirt werden, so müssen sie in solche Abstände, \(=h_1\), \(h_2\), \(\ldots\) \(h_{n-1}\) von einander gestellt werden, dass \((g_n,\ \ldots\ h_1,\ g_1)=0\), oder, was wegen \([g_n,\ \ldots\ g_1]=[g_1,\ \ldots\ g_n]\) auf dasselbe hinauskommt, dass \((g_1,\ h_1,\ \ldots\ g_n)=0\), dass also}
\[0=g_n-\frac{1}{h_{n-1}-\frac{1}{g_{n-1}-\text{etc.}-\frac{1}{h_1-\frac{1}{g_1}}}}\]
\emph{oder}
\[0=g_1-\frac{1}{h_1-\frac{1}{g_2-\text{etc.}-\frac{1}{h_{n1-}-\frac{1}{g_n}}}}\Sic{85}\] \NFolio{MB4}{500}zwei mit einander identische Gleichungen, von denen die erstere auch unmittelbar aus den Kettenbrüchen in \Go{or-10-s3}{§. 3} folgt, wenn man darin \(a_1\) sowohl als \(b_n\) gleich unendlich setzt.

Auch die Vergrösserungszahl eines Fernrohres lässt sich leicht in Kettenbruchform darstellen. Es ist nämlich, wegen
\[-H_nN_{n+1}=1,\]
das Quadrat der Vergrösserung
\[\begin{gathered} =N_{n+1}^{2}=-\frac{N_{n+1}}{H_n}=-\frac{N_{n+1}}{L_n}:\frac{H_n}{L_n} \\ =\frac{[g_n,\ h_{n-1},\ \ldots\ h_1]}{[h_{n-1},\ \ldots\ h_1]}:\frac{[g_1,\ h_1,\ \ldots\ h_{n-1}]}{[h_1,\ \ldots\ h_{n-1}]}=(g_n,\ \ldots\ h_1):(g_1,\ \ldots\ h_{n-1}). \end{gathered}\]

\emph{Die Vergrösserung ist daher die mittlere Proportionalzahl zwischen den beiden Kettenbrüchen:}
\[g_n-\frac{1}{h_{n-1}-\text{etc.}-\frac{1}{g_2-\frac{1}{h_1}}}\quad \text{\emph{und}}\quad \frac{1}{g_1-\frac{1}{h_1-\text{etc.}-\frac{1}{g_{n-1}-\frac{1}{h_{n-1}}}}}\]
\emph{deren ersterer zugleich den reciproken Werth der Entfernung des Auges vom letzten Glase angiebt.}

\SecKey{10-s19}§. 19. Die Identität der beiden Bedingungsgleichungen für das Fernrohr:
\[(g_n,\ h_{n-1},\ \ldots\ g_1)=0\text{ und }(g_1,\ h_1,\ \ldots\ g_n)=0,\]
von denen die eine aus der anderen durch Umkehrung der Aufeinanderfolge der Elemente hervorgeht, hängt damit zusammen, dass jedes zu einem Fernrohr geordnete System von Gläsern auf doppelte Art als Fernrohr dienen kann, je nachdem man das Licht von der einen oder der anderen Seite her durchgehen lässt; so wie bei einem System von Gläsern überhaupt der Ort und die Grösse des Objects mit Ort und Grösse des Bildes sich gegenseitig vertauscht, wenn die Richtung der Strahlen in die entgegengesetzte verwandelt wird. Der Grund dieser Erscheinungen liegt in dem bekannten Satze, dass der gebrochene Weg eines Strahles aus einem durchsichtigen Mittel in ein anderes zugleich als Weg einem Strahle aus dem letzteren Mittel in das erstere dienen kann. Auch stimmen damit, wie gehörig, die im Obigen entwickelten Formeln überein: so muss die Gleichung \NFolio{MB4}{501}in \Go{or-10-s3}{§. 3} zwischen \(a_1\) und \(b_n\) dieselbe bleiben, wenn man darin \(g_1\), \(h_1\), \(\ldots\) \(g_n\) mit \(g_n\), \(\ldots\) \(h_1\), \(g_1\), so wie \(a_1\) und \(b_n\) gegenseitig vertauscht.

In der That geht durch diese Vertauschung
\[H_n=[g_1,\ \ldots\ h_{n-1}]\text{ in }[g_n,\ \ldots\ h_1]=-N_{n+1}\]
über und umgekehrt. \(L_n\) und \(M_{n+1}\) bleiben ungeändert, und die Gleichung wird damit:
\[a_1=\frac{-N_{n+1}b_n+L_n}{M_{n+1}b_n-H_n},\]
die, wie man leicht sieht, mit dem dortigen Ausdrucke für \(b_n\) identisch ist.

Auf gleiche Art muss die Relation in \Go{or-10-s7}{§. 7} zwischen \(c_n\), \(c\), \(a_1\) zu einer gleichbedeutenden führen, wenn man diese Grössen in \(c\), \(c_n\), \(b_n\) und \(g_1\), \(\ldots\) \(g_n\) in \(g_n\), \(\ldots\) \(g_1\) verwandelt. Man erhält damit:
\[(M_{n+1}b_n-H_n)c=(-1)^{n}c_n,\]
und durch die Verbindung dieser Gleichung mit der dortigen:
\[(M_{n+1}a_1+N_{n+1})(M_{n+1}b_n-H_n)=1,\]
welches eine neue Form der Gleichung zwischen \(a_1\) und \(b_n\) im \Go{or-10-s3}{§. 3} ist, und wovon sich die eine in die andere, mit Hülfe der Gleichung
\[L_nM_{n+1}-H_nN_{n+1}=1,\]
verwandelt.

Dass bei einer Umkehrung des Systems die beiden Brennpunkte desselben (\Go{or-10-s9}{§. 9}) ihre relative Lage gegen die Gläser behalten, nur ihre Namen verwechseln, so dass der vorige erste nun zum zweiten, und umgekehrt, wird: dies folgt leicht aus der dortigen Definition dieser Punkte, so wie auch aus den daselbst für ihre Abstände vom ersten und letzten Glase gegebenen Werthen.

Endlich leuchtet ein, dass durch Umkehrung eines Systems \(H_n\) in \(-N_{n+1}\), und umgekehrt, übergeht, und da beim Fernrohr \(-H_nN_{n+1}=1\), und \((-1)^{n}N_{n+1}\) die Vergrösserungszahl ist (\Go{or-10-s12}{§§. 12}, \Go{or-10-s13}{13}), dass durch Umkehrung eines Fernrohrs die Vergrösserung desselben in eine eben so vielmalige Verkleinerung, und umgekehrt, verwandelt wird, dass aber beide Male die Bilder sich in derselben (aufrechten oder verkehrten) Stellung zeigen müssen. Auch folgt der erste Theil dieses Satzes unmittelbar aus der Betrachtung der durch zwei Kettenbrüche ausgedrückten Vergrösserung, von denen ein jeder durch Vertauschung von \(g_1\), \(\ldots\) \(g_n\) mit \(g_n\), \(\ldots\) \(g_1\) in den reciproken Werth des anderen verwandelt wird.

\selectlanguage{german}\frenchspacing
\UnitStart{11}{No. 11}{11. Beiträge zu der Lehre von den Kettenbrüchen, nebst einem Anhange dioptrischen Inhalts (1831)}
\Source{\emph{Crelle’s Journal}~6 (1830). \emph{Gesammelte Werke}~IV (1887), pp.~503--539}
\PaperTitle{\NFolio{MB4}{503}Beiträge zu der Lehre von den Kettenbrüchen, nebst einem Anhange dioptrischen Inhalts.}
\Center{[Crelle's Journal für die reine und angewandte Mathematik, Band VI, pag. 215--243. 1830.]}
\NFolio{MB4}{505}Bei Abfassung des vorstehenden, im zweiten Heft des fünften Bandes des \Sp{Crelle}'schen Journals abgedruckten Aufsatzes über die Haupteigenschaften eines Systems von Linsengläsern, wo ich diese Eigenschaften aus denen der Kettenbrüche zu entwickeln suchte, führte mich der innige Zusammenhang der Lehre von den Kettenbrüchen mit den Eigenschaften der Linsensysteme zu verschiedenen Bemerkungen über die ersteren, welche mir neu, und, wenn auch nur den Elementen angehörend, einer späteren Mittheilung nicht ganz unwerth schienen. Der in der erwähnten Abhandlung erwiesene Satz, dass die Wirkung jedes Systems von Gläsern, eben so wie die jedes einzelnen Glases, durch zwei gegebene Punkte (die Brennpunkte) und durch eine Linie von gegebener Länge (die Brennweite) vollkommen bestimmt ist, und die leicht auszumittelnde Art, nach der, wenn ein Gläsersystem in mehrere einzelne Systeme zertheilt wird, aus den Wirkungen und der gegenseitigen Lage der einzelnen die Wirkung des ganzen beurtheilt werden kann, veranlassten mich, auf analoge Weise einen Kettenbruch in mehrere einzelne zu zerlegen, um somit nach Berechnung dieser einzelnen und ihrer Wiedervereinigung zu einer kürzeren Form des anfänglichen, so wie zu merkwürdigen Eigenschaften der Kettenbrüche überhaupt zu gelangen.

Die Ergebnisse dieser Untersuchungen sind in den nachfolgenden Blättern enthalten. Voran geht die Entwickelung der Haupteigenschaften der Kettenbrüche, so wie der für diese Lehre besonders wichtigen, aus beliebigen Elementen gebildeten ganzen rationalen Zusammensetzungen (sie sind hier, so wie in dem oben gedachten Aufsatze, durch Einschliessung der Elemente mit Klammern angedeutet), deren gegenseitige Relationen schon \Sp{Euler} in einer besonderen Abhandlung (\emph{Specimen algorithmi singularis} in \emph{Nov. comment. Petrop.} Tom. IX) untersucht hat. Doch glaube ich hier (\Go{or-11-s5}{§§. 5}--\Go{or-11-s7}{7}) diese Relationen etwas schärfer, als \Sp{Euler}, der sich oft \NFolio{MB4}{506}nur der Induction bedient, erwiesen zu haben. Dies gelang mir theils durch die vorhin erwähnte Zerlegung eines Kettenbruches in zwei oder mehrere Theile, theils dadurch, dass ich, ähnlicher Weise wie \Sp{Euler} für jene Zusammensetzungen, einen Algorithmus für die Kettenbrüche selbst zu bilden suchte, womit aber nicht bloss dem Erweis jener von \Sp{Euler} entdeckten Relationen, sondern der Elementarlehre von den Kettenbrüchen überhaupt einiger Nutzen gebracht sein dürfte.

Zum Schlusse habe ich noch die oben gedachten Sätze von den bei jedem Gläsersystem im Allgemeinen angebbaren zwei Brennpunkten und Brennweiten, und von den daraus zu berechnenden Wirkungen des Systems, so wie auch die Haupteigenschaften der Fernröhre auf eine neue, der Einfachheit dieser Sätze entsprechende, ganz elementare Weise dargethan.

\ShortRule
\SecKey{11-s1}§. 1. Ein Kettenbruch entsteht, wenn man von einer Reihe auf einander folgender Brüche zu dem Nenner des ersten Bruches den zweiten addirt, sodann in diesem Aggregate den Nenner des zweiten um den dritten Bruch vermehrt, u. s. w. Hieraus folgt sogleich, dass ein Kettenbruch seinen Werth nicht ändert, wenn Zähler und Nenner irgend eines der einzelnen Brüche, so wie der Zähler des nächstfolgenden Bruchs, mit einer und derselben Zahl multiplicirt werden. Sind daher
\[\frac{\alpha}{a},\quad \frac{\beta}{b},\quad \frac{\gamma}{c},\quad \frac{\delta}{d},\ \ldots \tag{\emph{a}}\]
die einzelnen Brüche, welche den Kettenbruch ausmachen, so werden auch
\[\frac{p\alpha}{pa},\quad \frac{pq\beta}{qb},\quad \frac{qr\gamma}{rc},\quad \frac{rs\delta}{sd},\ \ldots \tag{\emph{b}}\]
in Verbindung denselben Kettenbruch erzeugen, was für Werthe auch \(p\), \(q\), \(r\), \(s\), \(\ldots\) haben mögen. Man kann hiernach die anfänglichen Brüche (\emph{a}) immer so umbilden, dass in den neuen Brüchen (\emph{b}) die Zähler (oder die Nenner) irgend gegebene Werthe \(A\), \(B\), \(C\), \(D\), \(\ldots\) haben, indem man die willkürlichen Factoren \(p\), \(q\), \(r\), \(\ldots\) aus den Gleichungen \(p\alpha=A\), \(pq\beta=B\), \(qr\gamma=C\), etc. (oder \(pa=A\), \(qb=B\), \(rc=C\), etc.) bestimmt.

Ohne daher der Allgemeinheit Abbruch zu thun, kann man immer die Zähler sämmtlicher einzelnen Brüche der positiven Einheit gleich setzen, wie dies auch bei Elementar-Untersuchungen \NFolio{MB4}{507}über Kettenbrüche zu geschehen pflegt. Im Gegenwärtigen sollen aber aus weiterhin sich ergebenden Gründen nur der Zähler des ersten Bruches \(=+1\), die der übrigen dagegen \(=-1\) gesetzt werden, so dass in der Reihe \((a)\):
\[\alpha=1,\quad \beta=\gamma=\delta=\cdots=-1.\]
Wird alsdann
\[p=1,\quad q=-1,\quad r=1,\quad s=-1,\]
und so fort abwechselnd genommen, so wird die umgeformte Reihe \((b)\):
\[\frac{1}{a},\quad \frac{1}{-b},\quad \frac{1}{c},\quad \frac{1}{-d},\ldots\]
woraus erhellet, dass man in der hier anzuwendenden Form mit negativen Zählern die Nenner des \(2^{\text{ten}}\), \(4^{\text{ten}}\), \(6^{\text{ten}}\), etc. Bruches negativ zu nehmen hat, um diese Form auf die gewöhnliche, wo jeder Zähler \(=+1\) ist, zu reduciren.

Der Raumersparniss halber mögen nun die Kettenbrüche von der besagten Form, wie
\[\frac{1}{a},\quad \frac{1}{a-\frac{1}{b}},\quad \frac{1}{a-\frac{1}{b-\frac{1}{c}}},\quad \frac{1}{a-\frac{1}{b-\frac{1}{c-\frac{1}{d}}}},\text{ u. s. w.}\]
durch \((a)\), \((a, b)\), \((a, b, c)\), \((a,\penalty300  b,\penalty300  c,\penalty300  d)\), u. s. w. ausgedrückt werden. Hiernach ist:
\[\EqKey{or-eq-1852-1}(a, b)=\frac{1}{a-(b)},\quad (a, b, c)=\frac{1}{a-(b, c)},\quad (a, b, c, d)=\frac{1}{a-(b, c, d)},\text{ u. s. w.},\tag{1}\]
so wie
\[a-(b)=\frac{1}{(a, b)},\quad a-(b, c)=\frac{1}{(a, b, c)},\text{ u. s. w.}\]
Eben so ist, wenn man \((c,\penalty300  d,\penalty300  e,\penalty300  \ldots)=p\) setzt:
\[\EqKey{or-eq-1852-2}\begin{gathered}(a, b, c, d, e, \ldots)=(a, b-p)=(a, b-(c, d, e, \ldots)),\\ \text{und auf gleiche Art:}\\ =(a, b, c-(d, e, \ldots))=(a, b, c, d-(e, \ldots)),\text{ u. s. w.}\end{gathered}\tag{2}\]

Ferner leuchtet ein, dass, wenn z. B. in \((a,\penalty300  b,\penalty300  c,\penalty300  d)\) das letzte Element \(d\) unendlich gross genommen wird, der Kettenbruch in \NFolio{MB4}{508}\((a, b, c)\) übergeht. Setzt man aber \(d=0\), so fällt nicht nur das letzte, sondern auch das vorletzte Element weg, d. h. es ist:
\[\EqKey{or-eq-1853-3}\begin{gathered}(a, b, c, 0)=(a, b),\text{ und eben so }(a, b, c, d, 0)=(a, b, c),\text{ u. s. w.}\\ \text{so wie}\\ (a, b, c, \infty)=(a, b, c),\quad (a, b, c, d, \infty)=(a, b, c, d),\text{ u. s. w.}\end{gathered}\tag{3}\]

\SecKey{11-s2}§. 2. \Sp{Aufgabe}. \emph{\(x\) ist durch \(y\) und die Constanten \(a\), \(b\), \(c\), \(d\), \(e\), mittelst des Kettenbruchs}
\[\EqKey{or-eq-1854-4}x=(a, b, c, d, e, y)\tag{4}\]
\emph{gegeben. Man soll umgekehrt \(y\), durch \(x\) ausgedrückt, finden.}

\Sp{Auflösung}. Aus \Go{or-eq-1854-4}{(4)} folgt nach \Go{or-eq-1852-1}{(1)}:
\[x=\frac{1}{a-(b, \ldots y)},\]
mithin
\[(b, \ldots y)=a-\frac{1}{x}=a-(x),\]
oder
\[\frac{1}{(a, x)}=(b, \ldots y)=\frac{1}{b-(c, \ldots y)},\]
folglich
\[(c, \ldots y)=b-(a, x),\]
oder
\[\frac{1}{(b, a, x)}=(c, \ldots y)=\frac{1}{c-(d, e, y)},\]
und hieraus eben so:
\[\frac{1}{(c, b, a, x)}=(d, e, y),\quad \frac{1}{(d, \ldots a, x)}=(e, y),\quad \frac{1}{(e, \ldots a, x)}=(y),\]
oder:
\[\EqKey{or-eq-1855-5}y=(e, d, c, b, a, x).\tag{5}\]

\SecKey{11-s3}§. 3. \Sp{Aufgabe}. \emph{Die im vorigen Paragraphen angenommene Relation zwischen \(x\) und \(y\) durch eine Gleichung darzustellen, in der weder \(x\) noch \(y\), in Kettenbrüchen enthalten, vorkommen.}

\Sp{Auflösung}. Da von den beiden identischen Gleichungen \Go{or-eq-1854-4}{(4)} u. \Go{or-eq-1855-5}{(5)}
\[x=(a, b, c, d, e, y)\text{ und }y=(e, d, c, b, a, x),\]
vermöge der ersten, jedem Werth von \(y\) nur Ein Werth von \(x\), und vermöge der zweiten, jedem \(x\) nur Ein \(y\) zukommt, so muss die gesuchte Gleichung zwischen \(x\) und \(y\) von der Form sein:
\[A+Bx+Cy+Dxy=0.\tag{\(a\)}\] \NFolio{MB4}{509}Nach \Go{or-eq-1853-3}{(3)} wird nun, wenn man in \Go{or-eq-1854-4}{(4)} \(y=\infty\) setzt: \(x=(a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e)\). Für denselben Werth von \(y\) reducirt sich aber \((a)\) auf:
\[C+Dx=0.\]
Mithin ist:
\[C:D=-(a, b, c, d, e).\tag{\(b\)}\]
Eben so wird für \(y=0\), wegen \Go{or-eq-1854-4}{(4)}, \(x=(a,\penalty300  b,\penalty300  c,\penalty300  d)\), und wegen \((a)\):
\[A+Bx=0;\]
folglich:
\[A:B=-(a, b, c, d).\tag{\(c\)}\]
Auf gleiche Art ergiebt sich, wenn man in \Go{or-eq-1855-5}{(5)} und \((a)\) das eine Mal \(x=\infty\), das andere Mal \(x=0\) setzt:
\[B:D=-(e, d, c, b, a),\tag{\(d\)}\]
\[A:C=-(e, d, c, b),\tag{\(e\)}\]
und wenn man \((b)\) mit \((e)\), so wie \((c)\) mit \((d)\) multiplicirt:
\[A:D=(a, \ldots e)(e, \ldots b)=(e, \ldots a)(a, \ldots d).\tag{\(f\)}\]

Hiermit haben wir zugleich eine der bemerkenswerthesten Relationen zwischen Kettenbrüchen:
\[\EqKey{or-eq-1858-6}(a, \ldots e)(e, \ldots b)=(e, \ldots a)(a, \ldots d)\tag{6}\]
erhalten, in welcher, wenn sie auf eine beliebige Anzahl von Elementen ausgedehnt wird, \(a\) und \(b\) das erste und zweite, \(e\) und \(d\) das letzte und vorletzte Element bezeichnen.

Substituiren wir jetzt die gefundenen Verhältnisswerthe von \(A\), \(B\), \(C\), \(D\) in \((a)\), so kommt:
\[\EqKey{or-eq-1859-7}\begin{gathered}(a, \ldots e)(e, \ldots b)-(e, \ldots a)x-(a, \ldots e)y+xy=0,\\ \text{oder}\\ (e, \ldots a)(a, \ldots d)-(e, \ldots a)x-(a, \ldots e)y+xy=0,\end{gathered}\tag{7}\]
zwei Gleichungen, denen man auch die Form:
\[\EqKey{or-eq-1859-7S}\begin{aligned}\{x-(a, \ldots e)\}\{y-(e, \ldots a)\}&=(a, \ldots e)\{(e, \ldots a)-(e, \ldots b)\}\\ &=(e, \ldots a)\{(a, \ldots e)-(a, \ldots d)\}\end{aligned}\tag{7*}\]
geben kann.

\SecKey{11-s4}§. 4. \Sp{Zusätze und Folgerungen.}

\emph{a}) Setzt man in \Go{or-eq-1859-7S}{(7*)} für \(x\) seinen Werth aus \Go{or-eq-1854-4}{(4)}, so kommt die identische Gleichung:
\NFolio{MB4}{510}\[\frac{(a, \ldots e, y)-(a, \ldots e)}{(y, e, \ldots a)}=(e, \ldots a)\{(a, \ldots e)-(a, \ldots d)\},\]
wo noch \(\frac{1}{(y, e, \ldots a)}\) für \(y-(e, \ldots a)\) gesetzt worden \Go{or-eq-1852-1}{(1)}.

Man schreibe jetzt \(f\) statt \(y\) und bezeichne die Differenzen:
\[(a, \ldots f)-(a, \ldots e),\quad (a, \ldots e)-(a, \ldots d),\text{ u. s. w.}\]
resp. mit \(\Delta(a, \ldots e)\), \(\Delta(a, \ldots d)\), u. s. w., so hat man:
\[\Delta(a, \ldots e)=(f, \ldots a)(e, \ldots a)\Delta(a, \ldots d),\]
und eben so:
\[\begin{aligned}\Delta(a, \ldots d)&=(e, \ldots a)(d, \ldots a)\Delta(a, b, c),\\ \Delta(a, b, c)&=(d, \ldots a)(c, b, a)\Delta(a, b),\\ \Delta(a, b)&=(c, b, a)(b, a)\Delta(a),\end{aligned}\]
folglich, weil
\[(a, b)=\frac{b}{ab-1},\quad (b, a)=\frac{a}{ab-1},\]
und daher
\[\Delta(a)=(a, b)-(a)=(b, a)(a)^{2}\]
wird:
\[\EqKey{or-eq-1862-8}\begin{gathered}\begin{aligned}\Delta(a, b)&=(c, b, a)(b, a)^{2}(a)^{2},\\ \Delta(a, b, c)&=(d, c, b, a)(c, b, a)^{2}(b, a)^{2}(a)^{2},\\ \Delta(a, \ldots d)&=(e, \ldots a)(d, \ldots a)^{2}(c, b, a)^{2}(b, a)^{2}(a)^{2},\end{aligned}\\ \text{u. s. w.}\end{gathered}\tag{8}\]

\emph{b}) Die Gleichung \Go{or-eq-1859-7S}{(7*)} lässt sich daher auch so darstellen:
\[\EqKey{or-eq-1863-9}\{x-(a, \ldots e)\}\{y-(e, \ldots a)\}=(e, \ldots a)^{2}(d, \ldots a)^{2}\ldots(a)^{2},\tag{9}\]
woraus wir den Schluss ziehen:

\emph{Wenn von zwei veränderlichen Grössen \(x\) und \(y\), die eine von der anderen so abhängt, dass \(x=(a, \ldots e, y)\), folglich auch \(y=(e, \ldots a, x)\), so ist, je nachdem \(x\) grösser oder kleiner als \((a, \ldots e)\) genommen wird, auch \(y\) grösser oder kleiner als \((e, \ldots a)\), indem das Product aus den Differenzen \(x-(a, \ldots e)\) und \(y-(e, \ldots a)\) einem von \(x\) oder \(y\) übrigens unabhängigen Quadrate gleich ist.}

\emph{c}) Von den beiden nach \Go{or-eq-1859-7S}{(7*)} identischen Ausdrücken:
\[(e, \ldots a)\{(a, \ldots e)-(a, \ldots d)\}\text{ und }(a, \ldots e)\{(e, \ldots a)-(e, \ldots b)\}\]
entsteht der eine aus dem anderen, indem man die Elemente \(a\), \(b\), \NFolio{MB4}{511}\(c\), \(d\), \(e\) in umgekehrter Folge nimmt. Es wird daher auch das dem ersteren dieser Ausdrücke gleich gefundene, aus Quadraten zusammengesetzte Product durch Vertauschung der Elemente \(a, \ldots e\) mit \(e, \ldots a\) seinen Werth nicht ändern, also, nach Ausziehung der Wurzeln,
\[(e, \ldots a)(d, \ldots a)\ldots(b, a)(a)=\pm(a, \ldots e)(b, \ldots e)\ldots(d, e)(e)\]
sein.

Um über das doppelte Vorzeichen zu entscheiden, so begreift man leicht, dass, wenn bald das eine, bald das andere stattfinden sollte, ein solcher Wechsel nur bei Aenderung der Elementenzahl eintreten könnte, nicht aber bei Aenderung der Werthe der Elemente, während ihre Anzahl dieselbe bleibt. Nimmt man nun alle Elemente einander gleich an, so wird
\[\begin{gathered}(e, \ldots a)=(a, \ldots e),\quad (d, \ldots a)=(b, \ldots e),\text{ u. s. w.}\\ \text{bis }(b, a)=(d, e),\quad (a)=(e),\end{gathered}\]
welches auch die Zahl der Elemente sein mag. Mithin kann immer nur das obere Zeichen in jener Gleichung statthaben, also:
\[\EqKey{or-eq-1866-10}(e, \ldots a)(d, \ldots a)\ldots(b, a)(a)=(a, \ldots e)(b, \ldots e)\ldots(d, e)(e).\tag{10}\]

\emph{d}) Dasselbe Resultat lässt sich auch unmittelbar aus der Gleichung \Go{or-eq-1858-6}{(6)} und den ihr analogen herleiten, wie Jeder ohne Schwierigkeit finden wird. Auch hätte man durch dieselbe Gleichung selbst zu den Gleichungen \Go{or-eq-1859-7}{(7)} und \Go{or-eq-1859-7S}{(7*)} geradezu gelangen können. Es ist nämlich nach \Go{or-eq-1858-6}{(6)}, wenn \(y\) als neues Element zu \(a, \ldots e\) hinzugefügt wird:
\[(a, \ldots e, y)(y, e, \ldots b)=(y, e, \ldots a)(a, \ldots e),\]
oder nach \Go{or-eq-1852-1}{(1)}:
\[\frac{(a, \ldots e, y)}{y-(e, \ldots b)}=\frac{(a, \ldots e)}{y-(e, \ldots a)}.\]

Setzt man hierin \(x\) für \((a, \ldots e, y)\), so hat man die erste der Gleichungen \Go{or-eq-1859-7}{(7)}, und damit auch zugleich die übrigen, gefunden.

\SecKey{11-s5}§. 5. Man setze die aus den Elementen \(a, \ldots e\) gebildete Function:
\[\EqKey{or-eq-1869-11}\frac{1}{(a, \ldots e)(b, \ldots e)(c, d, e)(d, e)(e)}=[a, b, c, d, e],\tag{11}\]
so ist zufolge der Gleichung \Go{or-eq-1866-10}{(10)}:
\NFolio{MB4}{512}\[\EqKey{or-eq-1869-12}[a, b, c, d, e]=[e, d, c, b, a],\tag{12}\]
und eben so bei jeder kleineren und grösseren Zahl von Elementen.

Diese neuen durch Klammern angedeuteten Zusammensetzungen der Elemente \(a\), \(b\), \(c\), \(\ldots\) spielen in der Lehre von den Kettenbrüchen eine sehr wichtige Rolle, und besitzen eine nicht geringe Anzahl merkwürdiger Eigenschaften.

Die aus dem Bisherigen unmittelbar fliessenden Eigenschaften derselben sind folgende.

\emph{a}) Der Werth einer solchen Function ändert sich nicht, wenn die Elemente in umgekehrter Folge genommen werden \Go{or-eq-1869-12}{(12)}.

\emph{b}) Weil nach \Go{or-eq-1869-11}{(11)}
\[\frac{1}{(b, \ldots e)\ldots(d, e)(e)}=[b, \ldots e]\]
ist, so kommt, wenn man diese Gleichung durch \Go{or-eq-1869-11}{(11)} dividirt:
\[\EqKey{or-eq-1873-13}(a, \ldots e)=\frac{[b, \ldots e]}{[a, \ldots e]},\tag{13}\]
so wie
\[(e, \ldots a)=\frac{[d, \ldots a]}{[e, \ldots a]}=\frac{[a, \ldots d]}{[a, \ldots e]},\]
wonach daher jeder Kettenbruch von der in \Go{or-11-s1}{§. 1} angenommenen Form als der Quotient zweier dergleichen in einander dividirter Functionen dargestellt werden kann.

\emph{c}) Eben so ist:
\[(d, \ldots a)=\frac{[a, \ldots c]}{[a, \ldots d]}.\]
Mit diesen Werthen für \((e, \ldots a)\) und \((d, \ldots a)\) verwandelt sich die Gleichung \Go{or-eq-1852-1}{(1)}
\[(e, \ldots a)=\frac{1}{e-(d, \ldots a)}\]
in:
\[\EqKey{or-eq-1874-14}[a, \ldots e]=[a, \ldots d]e-[a, \ldots c],\tag{14}\]
und auf gleiche Art hat man:
\[\begin{gathered}{}[a, \ldots d]=[a, b, c]d-[a, b],\\{} [a, b, c]=[a, b]c-[a],\text{ wo }[a]=\frac{1}{(a)}=a.\end{gathered}\]

Endlich ist
\[[a, b]=\frac{1}{(a, b)(b)}=ab-1,\] \NFolio{MB4}{513}so dass daher, weil analog mit den vorhergehenden Formeln
\[[a, b]=[a]b-[\,]\]
sein sollte, wir schliessen können, dass, wenn innerhalb der Klammern kein Element mehr vorkommt, ein solcher Ausdruck der Einheit selbst gleich ist.

Die neuen Functionen sind demnach insgesammt rationale und ganze Functionen ihrer Elemente, nämlich
\[[a]=a,\quad [a, b]=ab-1,\quad [a, b, c]=abc-a-c,\text{ u. s. w.},\]
und mit Hülfe derselben kann nach \Go{or-eq-1873-13}{(13)} jeder Kettenbruch in einen gewöhnlichen Bruch mit rationalem und ganzem Zähler und Nenner verwandelt werden.

\emph{d}) Werden in den Gleichungen \Go{or-eq-1862-8}{(8)} die eingeklammerten Ausdrücke statt der Kettenbrüche eingeführt, so erhält man:
\[\begin{gathered}(e, \ldots a)(d, \ldots a)^{2}\ldots(a)^{2}=\frac{(e, \ldots a)}{[d, \ldots a]^{2}}=\frac{1}{[a, \ldots d][a, \ldots e]}\\ =\Delta(a, \ldots d)=(a, \ldots e)-(a, \ldots d)=\frac{[b, \ldots e]}{[a, \ldots e]}-\frac{[b, \ldots d]}{[a, \ldots d]},\end{gathered}\]
und damit die merkwürdige Relation:
\[\EqKey{or-eq-1877-15}[a, \ldots d][b, \ldots e]-[a, \ldots e][b, \ldots d]=1\FnM{or21}.\tag{15}\]\par\nobreak \FnT{or21}{Bei \Sp{Euler}, welcher die einzelnen Brüche \(\frac{1}{a}\), \(\frac{1}{b}\), \(\frac{1}{c}\), \(\ldots\) nicht durch Subtraction, wie hier geschehen, sondern durch Addition zu einem Kettenbruche vereinigt, haben deshalb auch die Ausdrücke \([a,\penalty300  b,\penalty300  c,\penalty300  \ldots]\) eine etwas andere Bedeutung. Statt dass nämlich hier die Producte, in welche sich diese Ausdrücke auflösen lassen, durch Addition und Subtraction wechselsweise mit einander verbunden sind, sind sie es dort bloss durch Addition; und eben so werden sich auch die zwischen solchen Ausdrücken selbst hier aufgestellten Relationen von den dortigen rücksichtlich der Vorzeichen unterscheiden. So ist zwar die Formel \text{\Go{or-eq-1869-12}{(12)}} auch bei \Sp{Euler} ganz dieselbe. Dagegen müssen in den Formeln \text{\Go{or-eq-1874-14}{(14)}}, um sie in die \Sp{Euler}'schen zu übertragen, statt der Minuszeichen rechter Hand Pluszeichen gesetzt werden. In \text{\Go{or-eq-1877-15}{(15)}} aber ist statt der \(1\) zur Rechten, \(\pm 1\) zu setzen, \(+1\) bei einer ungeraden, \(-1\) bei einer geraden Anzahl der Elemente \(a, \ldots e\). Eben so muss auch in den später folgenden Formeln \text{\Go{or-eq-1887-20}{(20)}} und \text{\Go{or-eq-1890-24}{(24)}} das Glied zur Rechten, nach Beschaffenheit der Elementenzahl, bald positiv bald negativ genommen werden. \NPar Diese doppelten Vorzeichen fallen nun bei der von mir angenommenen Bildung der Kettenbrüche durch Subtraction überall hinweg, daher ich dieser Bildung, der dadurch für das Folgende bewirkten grösseren Einfachheit wegen, den Vorzug geben zu müssen geglaubt habe.}

Endlich kann der Gleichung \Go{or-eq-1863-9}{(9)} zwischen \(x\) und \(y\) die sehr einfache Form gegeben werden:
\NFolio{MB4}{514}\[\EqKey{or-eq-1878-16}\{x-(a, \ldots e)\}\{y-(e, \ldots a)\}=\frac{1}{[a, \ldots e]^{2}},\tag{16}\]
oder, wenn man die Kettenbrüche durch Functionen mit Klammern ausdrückt, und mit Anwendung von \Go{or-eq-1877-15}{(15)}:
\[\EqKey{or-eq-1878-16S}[a, \ldots e]xy-[a, \ldots d]x-[b, \ldots e]y+[b, \ldots d]=0.\tag{16*}\]

\SecKey{11-s6}§. 6. Um etwas verborgener liegende Eigenschaften der Kettenbrüche und der mit ihnen verwandten Functionen zu entdecken, wollen wir in der Gleichung \Go{or-eq-1854-4}{(4)}, wo eine beliebige Anzahl constanter Elemente und ein veränderliches Element \(y\), zu einem Kettenbruche verbunden, den Werth einer anderen Veränderlichen \(x\) bestimmten, die Reihe der Elemente als aus \Sp{zwei} Gruppen bestehend uns denken und demzufolge
\[x=(a, b, \ldots d, e, f, a', b', \ldots d', e', y)\tag{\(a\)}\]
schreiben. Hierbei sind nämlich \(a\), \(b\) und \(a'\), \(b'\) die zwei ersten Elemente, \(d\), \(e\), \(f\) und \(d'\), \(e'\), \(y\) die drei letzten Elemente der ersten und zweiten Gruppe. Die Anzahl der Elemente in jeder der beiden Gruppen ist willkürlich.

Man setze nun:
\[w=(a', \ldots e', y),\tag{\(b\)}\]
so wird nach \Go{or-eq-1852-2}{(2)}:
\[x=(a, \ldots e, f-w),\]
also wenn man
\[f=v+w\tag{\(c\)}\]
setzt:
\[x=(a, \ldots e, v).\tag{\(d\)}\]

Die Gleichung \((a)\) kann hiernach als durch Elimination von \(v\) und \(w\) aus \((b)\), \((c)\) und \((d)\) entstanden angesehen werden. Um diese Elimination jetzt auszuführen, setze man:
\[\begin{gathered}(a, \ldots e)=\alpha,\quad (e, \ldots a)=\beta,\quad \frac{1}{[a, \ldots e]}=\gamma,\\ (a', \ldots e')=\alpha',\quad (e', \ldots a')=\beta',\quad \frac{1}{[a', \ldots e']}=\gamma',\end{gathered}\]
so gehen die Gleichungen \((d)\) und \((b)\) nach \Go{or-eq-1878-16}{(16)} über in:
\[\{x-\alpha\}\{v-\beta\}=\gamma^{2},\quad \{w-\alpha'\}\{y-\beta'\}=\gamma'^{2},\]
und man erhält in Verbindung mit \((c)\)
\[\frac{\gamma^{2}}{x-\alpha}+\frac{\gamma'^{2}}{y-\beta'}=\delta,\text{ wo }\delta=f-\beta-\alpha',\tag{\(e\)}\]
als das gesuchte Resultat der Elimination.

\NFolio{MB4}{515}Zu einer Gleichung zwischen \(x\) und \(y\), wo keine dieser beiden Veränderlichen in einen Kettenbruch mehr verwickelt ist, führt aber \((a)\) unmittelbar, wenn man
\[(a, \ldots e')=\alpha'',\quad (e', \ldots a)=\beta'',\quad \frac{1}{[a, \ldots e']}=\gamma''\]
setzt, indem dann
\[\{x-\alpha''\}\{y-\beta''\}=\gamma''^{2}.\tag{\(f\)}\]
\((e)\) und \((f)\) müssen daher zwei identische Gleichungen sein. Es folgt aber aus \((f)\):
\[y=\infty\text{ für }x=\alpha'',\text{ und }x=\infty\text{ für }y=\beta''.\]
Substituirt man diese zwei Paare zusammengehöriger Werthe von \(x\) und \(y\) in \((e)\), so kommt:
\[\gamma^{2}=\{\alpha''-\alpha\}\delta,\quad \gamma'^{2}=\{\beta''-\beta'\}\delta.\tag{\(g\)}\]

Da ferner \(\alpha\) und \(\beta'\) zwei zusammengehörige Werthe von \(x\) und \(y\) in der Gleichung \((e)\) sind, so hat man wegen \((f)\):
\[\{\alpha-\alpha''\}\{\beta'-\beta''\}=\gamma''^{2}.\tag{\(h\)}\]

Mittelst der drei Gleichungen \((g)\) und \((h)\) werden die drei Constanten \(\alpha''\), \(\beta''\), \(\gamma''\) in \((f)\) durch die Constanten in \((e)\) bestimmt, und es können daher aus der Vergleichung von \((e)\) mit \((f)\) nicht noch andere, aus \((g)\) und \((h)\) nicht schon fliessende Gleichungen hervorgehen.

Durch Verbindung der drei Formeln \((g)\) und \((h)\) erhält man leicht folgende:
\[\{\alpha''-\alpha\}^{2}=\frac{\gamma^{2}\gamma''^{2}}{\gamma'^{2}},\quad \{\beta''-\beta'\}^{2}=\frac{\gamma'^{2}\gamma''^{2}}{\gamma^{2}},\quad \delta^{2}=\frac{\gamma^{2}\gamma'^{2}}{\gamma''^{2}}.\tag{\(i\)}\]

Zieht man aus diesen Ausdrücken die Quadratwurzeln, und behält, was bald nachher gerechtfertigt werden wird, bloss die positiven Vorzeichen bei, und setzt endlich für \(\alpha\), \(\alpha''\), \(\beta'\), \(\beta''\), \(\gamma\), \(\ldots\) \(\delta\) aus dem Vorigen ihre Werthe, so ergeben sich die Relationen:
\[\EqKey{or-eq-1886-17}(a, \ldots e')-(a, \ldots e)=\frac{[a', \ldots e']}{[a, \ldots e][a, \ldots e']},\tag{17}\]
\[(e', \ldots a)-(e', \ldots a')=\frac{[e, \ldots a]}{[e', \ldots a'][e', \ldots a]},\tag{18}\]
\[\EqKey{or-eq-1886-19}f-(e, \ldots a)-(a', \ldots e')=\frac{[a, \ldots e']}{[e, \ldots a][a', \ldots e']},\tag{19}\]
von denen sich die beiden ersten nur durch die entgegengesetzte \NFolio{MB4}{516}Folge ihrer Elemente, also nicht wesentlich von einander unterscheiden.

Drückt man die in \Go{or-eq-1886-17}{(17)} und \Go{or-eq-1886-19}{(19)} noch vorkommenden Kettenbrüche nach \Go{or-eq-1873-13}{(13)} durch Functionen mit Klammern aus, so kommt nach leichter Reduction:
\[\EqKey{or-eq-1887-20}[a, \ldots e][b, \ldots e']-[a, \ldots e'][b, \ldots e]=[a', \ldots e'],\tag{20}\]
\[\EqKey{or-eq-1887-21}\begin{gathered}{}[a, \ldots e]f[a', \ldots e']-[a, \ldots e, f, a', \ldots e']=\\ =[a, \ldots d][a', \ldots e']+[a, \ldots e][b', \ldots e'],\end{gathered}\tag{21}\]
oder noch einfacher, weil nach \Go{or-eq-1874-14}{(14)}
\[[a, \ldots e]f-[a, \ldots d]=[a, \ldots f]\]
ist:
\[\EqKey{or-eq-1887-22}[a, \ldots f][a', \ldots e']-[a, \ldots e']=[a, \ldots e][b', \ldots e'].\tag{22}\]

Um uns noch von der Richtigkeit der bei Ausziehung der Wurzeln angenommenen Vorzeichen zu überzeugen, so ist es, wie schon in \Go{or-11-s4}{§. 4} erinnert worden, hinreichend, diese Richtigkeit für bestimmte Werthe der Elemente, aber für eine unbestimmte Anzahl derselben, darzuthun. Man setze daher sämmtliche Elemente einander gleich, jedes gleich \(2\), so erhält man nach \Go{or-eq-1874-14}{(14)}:
\[[2]=2,\quad [2, 2]=3,\quad [2, 2, 2]=4,\quad [2, 2, 2, 2]=5,\text{ u. s. w.}\]
und nach \Go{or-eq-1873-13}{(13)}:
\[(2, 2, 2, \ldots)=\frac{m}{m+1},\]
wenn \(m\) die Anzahl der Elemente bezeichnet; also \((2,\penalty300  2,\penalty300  2,\penalty300  \ldots)\) gleich einem positiven echten Bruche, der sich desto mehr der Einheit nähert, je grösser die Elementenzahl ist. Hiermit übersieht man nun sogleich, dass (wenn jedes Element \(=2\) ist, wie gross übrigens auch ihre Anzahl sein mag,) das in jeder der Gleichungen \Go{or-eq-1886-17}{(17)} bis \Go{or-eq-1886-19}{(19)} zu beiden Seiten des Gleichheitszeichens Befindliche eine positive Grösse ist, dass folglich diese Gleichungen, mithin auch die daraus abgeleiteten \Go{or-eq-1887-20}{(20)} und \Go{or-eq-1887-21}{(21)}, hinsichtlich der Vorzeichen ihrer Glieder richtig sind.

\SecKey{11-s7}§. 7. Die Gleichung \Go{or-eq-1887-20}{(20)} kann als eine Verallgemeinerung von \Go{or-eq-1877-15}{(15)} angesehen werden, indem die erstere Gleichung in letztere übergeht, wenn man auf \(e\) unmittelbar \(e'\) folgen lässt. Man kann aber die Gleichung \Go{or-eq-1887-20}{(20)} selbst noch sehr verallgemeinern, wenn man die Reihe der Elemente in noch mehr als zwei Gruppen zerlegt.

\NFolio{MB4}{517}Bestehe sie zuerst aus \Sp{drei} Gruppen, und sei daher nach einer der vorigen analogen Bezeichnungsart die Reihenfolge:
\[a, \ldots e,\quad f,\quad a', \ldots e',\quad f',\quad a'', \ldots e'',\]
so ist wie in \Go{or-eq-1886-17}{(17)}:
\[\begin{aligned}(a, \ldots e')-(a, \ldots e)&=\frac{[a', \ldots e']}{[a, \ldots e][a, \ldots e']},\\ (a, \ldots e'')-(a, \ldots e')&=\frac{[a'', \ldots e'']}{[a, \ldots e'][a, \ldots e'']},\\ (a, \ldots e'')-(a, \ldots e)&=\frac{[a', \ldots e'']}{[a, \ldots e][a, \ldots e'']},\end{aligned}\]
folglich
\[\EqKey{or-eq-1890-23}\frac{[a', \ldots e']}{[a, \ldots e][a, \ldots e']}+\frac{[a'', \ldots e'']}{[a, \ldots e'][a, \ldots e'']}=\frac{[a', \ldots e'']}{[a, \ldots e][a, \ldots e'']},\tag{23}\]
oder
\[\EqKey{or-eq-1890-24}[a, \ldots e'][a', \ldots e'']-[a, \ldots e''][a', \ldots e']=[a, \ldots e][a'', \ldots e''],\tag{24}\]
eine Relation, deren Bildungsgesetz, wenn man sie mit der oben stehenden Reihenfolge der Elemente zusammenhält, sehr leicht erkannt wird, und daher keiner weiteren Erörterung bedarf.

Von dieser allgemeinen Relation kommt man auf \Go{or-eq-1887-20}{(20)} wieder zurück durch Weglassung der Elemente \(a, \ldots e\), so dass noch \(f\), \(a', \ldots e'\), \(f'\), \(a'', \ldots e''\) übrig bleiben. Hiermit wird
\[[a, \ldots e]=1\]
(vergl. \Go{or-11-s5}{§. 5}), und \Go{or-eq-1890-24}{(24)} geht über in:
\[[f, \ldots e'][a', \ldots e'']-[f, \ldots e''][a', \ldots e']=[a'', \ldots e''].\]

Eben so gelangt man wieder zu \Go{or-eq-1887-20}{(20)}, wenn man die letzten Elemente \(a'', \ldots e''\) streicht und die noch übrigen in umgekehrter Folge nimmt.

Vernichtet man aber die mittleren Elemente \(a', \ldots e'\) und lässt daher
\[a, \ldots e,\quad f,\quad f',\quad a'', \ldots e''\]
die Reihenfolge der Elemente sein, so ist
\[[a', \ldots e']=1\]
zu setzen, und \Go{or-eq-1890-24}{(24)} verwandelt sich in:
\[[a, \ldots f][f', \ldots e'']-[a, \ldots e'']=[a, \ldots e][a'', \ldots e''],\]
welches auf \Go{or-eq-1887-22}{(22)} hinauskommt.

\NFolio{MB4}{518}Die Gleichung \Go{or-eq-1887-22}{(22)} kann insbesondere dazu dienen, um Producte aus Functionen mit Klammern in Summen derselben aufzulösen, eben so, wie ein Product aus mehreren Sinus und Cosinus in eine aus diesen Functionen bestehende Summe verwandelt werden kann. So ist z. B.
\[\begin{aligned}{}[a, b, c][a', b', c']&=[a, b, c, a', b', c']+[a, b][b', c'],\\{} [a, b][b', c']&=[a, b, b', c']+[a][c'],\\{} [a][c']&=[a, c']+1,\end{aligned}\]
folglich
\[[a, b, c][a', b', c']=[a, b, c, a', b', c']+[a, b, b', c']+[a, c']+1.\]

Werde jetzt das System der Elemente in \Sp{vier} Gruppen zerlegt, und sei es daher
\[a, \ldots e,\quad f,\quad a', \ldots e',\quad f',\quad a'', \ldots e'',\quad f'',\quad a''', \ldots e''',\]
so erhalten wir auf ganz ähnliche Art, wie wir vorhin zu \Go{or-eq-1890-23}{(23)} gelangten, die Relation:
\[\begin{gathered}\frac{[a', \ldots e']}{[a, \ldots e][a, \ldots e']}+\frac{[a'', \ldots e'']}{[a, \ldots e'][a, \ldots e'']}+\frac{[a''', \ldots e''']}{[a, \ldots e''][a, \ldots e''']}=\\ =\frac{[a', \ldots e''']}{[a, \ldots e][a, \ldots e''']},\end{gathered}\tag{25}\]
woraus sich die bei noch mehreren Gruppen stattfindenden Gleichungen von selbst abnehmen lassen.

\SecKey{11-s8}§. 8. Nachdem in dem Bisherigen die merkwürdigsten Relationen zwischen Kettenbrüchen und den mit ihnen verwandten Functionen entwickelt worden sind, will ich noch zeigen, wie die Zerlegung der Elemente eines Kettenbruchs in mehrere Gruppen nicht selten zur Vereinfachung seiner Form und seiner Berechnung mit Nutzen angewendet werden kann.

Sei zu dem Ende, wie in \Go{or-eq-1854-4}{(4)}, \(x\) durch \(y\) und mehrere constante Elemente mittelst eines Kettenbruchs gegeben. Man bilde aus den Elementen mehrere, z. B. vier, Gruppen, und nehme daher an:
\[\EqKey{or-eq-1897-26}x=(a, \ldots e, f, a', \ldots e', f', a'', \ldots e'', f'', a''', \ldots e''', y).\tag{26}\]
Man setze nun:
\[\begin{aligned}(a', \ldots e', f', a'', \ldots y)&=x',\\ (a'', \ldots e'', f'', a''', \ldots y)&=x'',\\ (a''', \ldots e''', y)&=x''',\end{aligned}\] \NFolio{MB4}{519}so ist nach \Go{or-eq-1852-2}{(2)}:
\[x=(a, \ldots e, f-x'),\quad x'=(a', \ldots e', f'-x''),\quad x''=(a'', \ldots e'', f''-x'''),\]
und nach \Go{or-eq-1878-16}{(16)} wenn man noch
\[\begin{gathered}(a, \ldots e)=\alpha,\quad (e, \ldots a)=\beta,\quad \frac{1}{[a, \ldots e]}=\gamma,\\ (a', \ldots e')=\alpha',\quad (e' \ldots a')=\beta',\text{ u. s. w.}\end{gathered}\]
setzt:
\[\begin{gathered}\{x-\alpha\}\{f-x'-\beta\}=\gamma^{2},\quad \{x'-\alpha'\}\{f'-x''-\beta'\}=\gamma'^{2},\\ \{x''-\alpha''\}\{f''-x'''-\beta''\}=\gamma''^{2},\quad \{x'''-\alpha'''\}\{y-\beta'''\}=\gamma'''^{2},\end{gathered}\tag{\(a\)}\]
folglich
\[x=\alpha+\frac{\gamma^{2}}{f-\beta-x'},\quad x'=\alpha'+\frac{\gamma'^{2}}{f'-\beta'-x''},\text{ u. s. w.}\]
und wenn man daraus \(x'\), \(x''\), \(x'''\) successive eliminirt:
\[x=\alpha+\frac{\gamma^{2}}{f-\beta-\alpha'-\frac{\gamma'^{2}}{f'-\beta'-\alpha''-\frac{\gamma''^{2}}{f''-\beta''-\alpha'''-\frac{\gamma'''^{2}}{y-\beta'''}}}}.\]

Hiermit erscheint der Werth von \(x\) wieder in der Gestalt eines Kettenbruchs, der jedoch nur aus so vielen Gliedern besteht, als in wie viel Gruppen man die Elemente des anfänglichen vertheilt hatte.

Es lässt sich aber dieser neue Kettenbruch auf eine für die Berechnung noch bequemere Form bringen. Man setze
\[x-\alpha=z,\quad x'-\alpha'=z',\text{ u. s. w.},\]
so werden die Gleichungen \((a)\):
\[\begin{gathered}z\{f-\beta-\alpha'-z'\}=\gamma^{2},\quad z'\{f'-\beta'-\alpha''-z''\}=\gamma'^{2},\\ z''\{f''-\beta''-\alpha'''-z'''\}=\gamma''^{2},\quad z'''\{y-\beta'''\}=\gamma'''^{2}.\end{gathered}\tag{\(b\)}\]

Es ist aber nach \Go{or-eq-1886-19}{(19)}:
\[f-\beta-\alpha'=f-(e, \ldots a)-(a', \ldots e')=\frac{[a, \ldots e']}{[a, \ldots e][a', \ldots e']},\]
und eben so:
\[f'-\beta'-\alpha''=\frac{[a', \ldots e'']}{[a', \ldots e'][a'', \ldots e'']},\text{ u. s. w.}\]
Ferner war
\[\gamma^{2}=\frac{1}{[a, \ldots e]^{2}},\text{ u. s. w.},\quad \beta'''=(e''', \ldots a''')=\frac{[a''', \ldots d''']}{[a''', \ldots e''']}.\] \NFolio{MB4}{520}Substituirt man dieses Alles in \((b)\), und setzt hierauf noch der Kürze halber:
\[[a, \ldots e]z=v,\quad [a', \ldots e']z'=v',\text{ u. s. w.}\]
so verwandeln sich die Gleichungen \((b)\) in:
\[\begin{aligned}v\{[a, \ldots e']-[a, \ldots e]v'\}&=[a', \ldots e'],\\ v'\{[a', \ldots e'']-[a', \ldots e']v''\}&=[a'', \ldots e''],\\ v''\{[a'', \ldots e''']-[a'', \ldots e'']v'''\}&=[a''', \ldots e'''],\\ v'''\{[a''', \ldots e''']y-[a''', \ldots d''']\}&=1.\end{aligned}\]

Endlich ist
\[x=\alpha+z=\frac{1}{[a, \ldots e]}\{[b, \ldots e]+v\},\]
und wenn man darin den aus den vorhergehenden Gleichungen, nach Elimination von \(v'\), \(v''\), \(v'''\), fliessenden Werth von \(v\) substituirt:
\[\EqKey{or-eq-1901-27}\begin{gathered}x=\\ \frac{1}{[a, \ldots e]}\left\{[b, \ldots e]+\frac{[a', \ldots e']}{[a, \ldots e']-\frac{[a, \ldots e][a'', \ldots e'']}{[a', \ldots e'']-\frac{[a', \ldots e'][a''', \ldots e''']}{[a'', \ldots e''']-\frac{[a'', \ldots e'']}{[a''', \ldots e''']y-[a''', \ldots d''']}}}}\right..\end{gathered}\tag{27}\]

\SecKey{11-s9}§. 9. Von dieser Formel, deren Fortgang bei einer noch grösseren Anzahl von Gruppen von selbst erhellet, wird sich der Nutzen am besten durch Anwendung derselben auf einige besondere Fälle erörtern lassen. Nimmt man, was bisher unbestimmt blieb, die Anzahl der Elemente in jeder Gruppe gleich gross an, etwa \(=m\), so ist in \Go{or-eq-1901-27}{(27)} die Aufgabe gelöst: \emph{einen Kettenbruch von der in} \Go{or-11-s1}{§. 1} \emph{angenommenen Form in einen anderen zu verwandeln, der \(m\)-mal weniger Glieder hat.}

Soll daher z. B. der Kettenbruch
\[(a, f, a', f', a'', f'', a''', \ldots)\]
in einen anderen mit halb so viel Gliedern umgeformt werden, so hat man im Vergleich mit \Go{or-eq-1897-26}{(26)} die Elemente \(b, \ldots e\), \(b', \ldots e'\), \(b'', \ldots e''\), u. s. w. als weggelassen zu betrachten, und es wird
\[[b, \ldots e]=1,\quad [a, \ldots e]=a,\quad [a', \ldots e']=a',\text{ u. s. w.},\]
ferner vermöge \Go{or-11-s5}{§. 5}, \emph{c}):
\[\begin{aligned}{}[a, \ldots e']=[a, f, a']&=afa'-a-a',\\{} [a', \ldots e'']&=a'f'a''-a'-a'',\end{aligned}\] \NFolio{MB4}{521}u. s. w.; folglich nach \Go{or-eq-1901-27}{(27)}:
\[\EqKey{or-eq-1903-28}\frac{1}{a-\frac{1}{f-\frac{1}{a'-\frac{1}{f'-\text{ etc.}}}}}=\frac{1}{a}\left\{1+\frac{a'}{afa'-a-a'-\frac{aa''}{a'f'a''-a'-a''-\frac{a'a'''}{a''f''a'''-a''-a'''-\text{ etc.}}}}\right.\tag{28}\]
also auch, wenn man \(f\), \(f'\), \(f''\), \(\ldots\) mit den entgegengesetzten Zeichen nimmt:
\[\EqKey{or-eq-1903-29}\frac{1}{a+\frac{1}{f+\frac{1}{a'+\frac{1}{f'+\text{ etc.}}}}}=\frac{1}{a}\left\{1-\frac{a'}{afa'+a+a'-\frac{aa''}{a'f'a''+a'+a''-\text{ etc.}}}\right.\tag{29}\]

So ist z. B., wenn wir
\[a=f=a'=f'=\cdots=2\]
setzen, nach \Go{or-eq-1903-29}{(29)}:
\[\begin{gathered}\sqrt{2}=1+\frac{1}{2+\frac{1}{2+\frac{1}{2+\frac{1}{2+\text{ etc.}}}}}=1+\frac{1}{2}\left\{1-\frac{2}{12-\frac{4}{12-\frac{4}{12-\text{ etc.}}}}\right.\\ =1+\frac{1}{2}\left\{1-\frac{1}{6-\frac{1}{6-\frac{1}{6-\text{ etc.}}}}\right.\end{gathered}\]
wobei daher die Berechnung von \(\sqrt{2}\) durch den letzteren Kettenbruch nur halb so viel Glieder zu berücksichtigen erfordert, als wenn \(\sqrt{2}\) durch den ersteren berechnet werden soll. Da ferner nach \Go{or-eq-1903-28}{(28)}:
\[\frac{1}{6-\frac{1}{6-\frac{1}{6-\text{ etc.}}}}=\frac{1}{6}\left\{1+\frac{1}{34-\frac{1}{34-\frac{1}{34-\text{ etc.}}}}\right.\]
so ist
\[\sqrt{2}=1+\frac{1}{2}-\frac{1}{12}\left\{1+\frac{1}{34-\frac{1}{34-\text{ etc.}}}\right.\]
und damit von Neuem eine doppelt so schnelle Convergenz, also eine viermal schnellere, als bei dem anfänglichen Kettenbruche, bewirkt.

\NFolio{MB4}{522}Um einen Kettenbruch auf einen anderen mit einer dreimal geringeren Zahl von Gliedern zu reduciren, so kommt, wenn man in \Go{or-eq-1897-26}{(26)} und \Go{or-eq-1901-27}{(27)} die Elemente \(c, \ldots e\), \(c', \ldots e'\), u. s. w. weglässt und der Kürze wegen
\[\begin{gathered}{}[a, b]=ab-1=\alpha,\quad [a', b']=\alpha',\quad [a'', b'']=\alpha'',\text{ u. s. w.},\\{} [a, b, f, a', b']=abfa'b'-aa'b'-abb'-abf-fa'b'+a+f+b'=A,\\{} [a', b', f', a'', b'']=A',\quad [a'', \ldots b''']=A'',\text{ u. s. w.}\end{gathered}\]
setzt:
\[\frac{1}{a-\frac{1}{b-\frac{1}{f-\frac{1}{a'-\text{ etc.}}}}}=\frac{1}{\alpha}\left\{b+\frac{\alpha'}{A-\frac{\alpha\alpha''}{A'-\frac{\alpha'\alpha'''}{A''-\text{ etc.}}}}\right.\tag{30}\]

Will man in dem Kettenbruche zur Linken die einzelnen Brüche durch Addition verbunden haben, so nehme man die Elemente von gerader Stellenzahl, d. i. \(b\), \(a'\), \(f'\), \(b''\), \(a'''\), \(f'''\), \(\ldots\) mit entgegengesetzten Zeichen. Sei demnach
\[\begin{gathered}{}[a, -b]=-ab-1=-\beta,\\{} [-a', b']=[a', -b']=-\beta',\\{} [a'', -b'']=-\beta'',\text{ u. s. w.}\end{gathered}\]
Da ferner, wie leicht ersichtlich, die Entwickelungen von
\[[a, -b, f, -a', b']\text{ und }[-a, b, -f, a', -b']\]
gefunden werden, wenn man in obiger Entwickelung von \([a,\penalty300  b,\penalty300  f,\penalty300  a',\penalty300  b']\) alle Glieder das eine Mal mit positiven, das andere Mal mit negativen Zeichen nimmt, so setze man:
\[\begin{gathered}{}[a, -b, f, \ldots]=B,\quad [-a', b', \ldots]=-[a', -b', \ldots]=-B',\\{} [a'', -b'', \ldots]=B'',\text{ u. s. w.},\end{gathered}\]
und es wird die vorige Gleichung:
\[\EqKey{or-eq-1906-31}\begin{gathered}\frac{1}{a+\frac{1}{b+\frac{1}{f+\frac{1}{a'+\text{ etc.}}}}}=\frac{1}{-\beta}\left\{-b-\frac{\beta'}{B-\frac{\beta\beta''}{-B'-\frac{\beta'\beta'''}{B''-\frac{\beta''\beta^{\text{IV}}}{-B'''-\text{ etc.}}}}}\right.\\ =\frac{1}{\beta}\left\{b+\frac{\beta'}{B+\frac{\beta\beta''}{B'+\frac{\beta'\beta'''}{B''+\text{ etc.}}}}\right.\end{gathered}\tag{31}\]

\NFolio{MB4}{523}Mit Anwendung auf das obige numerische Beispiel, wo jedes der Elemente gleich \(2\) war, ergiebt sich
\[\beta=\beta'=\cdots=5,\quad B=B'=\cdots=70,\]
und daher:
\[\begin{gathered}\sqrt{2}=1+\frac{1}{2+\frac{1}{2+\frac{1}{2+\text{ etc.}}}}=1+\frac{1}{5}\left\{2+\frac{5}{70+\frac{25}{70+\frac{25}{70+\text{ etc.}}}}\right.\\ =1+\frac{1}{5}\left\{2+\frac{1}{14+\frac{1}{14+\frac{1}{14+\text{ etc.}}}}\right.\end{gathered}\]
wodurch wir einen Kettenbruch erhalten haben, von welchem die ersten \(m\) Glieder den Werth von \(\sqrt{2}\) mit derselben Genauigkeit darstellen, als ihn die ersten \(3m\) Glieder des anfänglichen geben.

\SecKey{11-s10}§. 10. Nicht selten tritt der Fall ein, dass in einem Kettenbruche, wie \Go{or-eq-1897-26}{(26)}, zwischen gewissen willkürlich zu nehmenden Elementen die anderen stets auf dieselbe Weise wiederkehren.

Seien \(f\), \(f'\), \(f''\), \(\ldots\) die ersteren Elemente, zwischen denen die übrigen sich periodisch wiederholen, so dass
\[a=a'=a''=\cdots,\quad b=b'=b''=\cdots,\text{ u. s. w.},\quad e=e'=e''=\cdots,\]
und daher
\[[a, \ldots e]=[a', \ldots e']=[a'', \ldots e'']=\cdots\]
In diesem Falle lässt sich der reducirte Kettenbruch \Go{or-eq-1901-27}{(27)}, bei welchem mit jeder neuen Periode ein neues Glied anhebt, noch etwas einfacher darstellen. Es wird nämlich nach \Go{or-eq-1887-21}{(21)}:
\[[a, \ldots e']=[a, \ldots e]^{2}f-\{[a, \ldots d]+[b, \ldots e]\}[a, \ldots e]=A\{Af-D-B\},\]
wenn wir
\[[a, \ldots e]=A,\quad [b, \ldots e]=B,\quad [a, \ldots d]=D\]
setzen; und eben so
\[[a', \ldots e'']=A[Af'-D-B],\text{ u. s. w.},\]
folglich nach leichter Reduction:
\NFolio{MB4}{524}\[\EqKey{or-eq-1909-32}\begin{gathered}(a, \ldots e, f, a, \ldots e, f', a, \ldots e, f'', a, \ldots)=\\ =\frac{1}{A}\left\{B+\frac{1}{Af-D-B-\frac{1}{Af'-D-B-\frac{1}{Af''-\text{ etc.}}}}\right.\end{gathered}\tag{32}\]

So fliesst z. B. schon aus \Go{or-eq-1903-28}{(28)} und \Go{or-eq-1903-29}{(29)}:
\[\frac{1}{a\mp\frac{1}{f\mp\frac{1}{a\mp\frac{1}{f'\mp\text{ etc.}}}}}=\frac{1}{a}\left\{1\pm\frac{1}{af\mp 2-\frac{1}{af'\mp 2-\frac{1}{af''\mp 2-\text{ etc.}}}}\right.\tag{33}\]
Ferner ist für die Entwickelung von \((a,\penalty300  b,\penalty300  f,\penalty300  a,\penalty300  b,\penalty300  f',\penalty300  a,\penalty300  b,\penalty300  f'',\penalty300  \ldots)\),
\[A=[a, b]=ab-1,\quad B=b,\quad D=a,\]
und mithin
\[\EqKey{or-eq-1910-34}\frac{1}{a-\frac{1}{b-\frac{1}{f-\frac{1}{a-\text{ etc.}}}}}=\frac{1}{ab-1}\left\{b+\frac{1}{(ab-1)f-a-b-\frac{1}{(ab-1)f'-a-b-\frac{1}{(ab-1)f''-\text{ etc.}}}}\right.\tag{34}\]

Sollen in dem Kettenbruche zur Linken bloss positive Zeichen vorkommen, soll also der Kettenbruch
\[(a, -b, f, -a, b, -f', a, -b, f'', \ldots)\]
reducirt werden, so scheint es wegen des Wechsels der Zeichen von \(a\) und \(b\) nöthig, zu der allgemeinen Formel \Go{or-eq-1906-31}{(31)} zurückzukehren, um damit zu erfahren, welche \(a\) und welche \(b\) in \Go{or-eq-1910-34}{(34)} zur Linken mit entgegengesetzten Zeichen zu nehmen sind. Indessen kann man das gesuchte Resultat auch aus \Go{or-eq-1910-34}{(34)} unmittelbar auf folgende Weise erhalten. Es ist, wie man leicht findet:
\[(a, b, c, d, e, \ldots)=i\left(ai, \frac{b}{i}, ci, \frac{d}{i}, ei, \ldots\right)\]
für jeden beliebigen Werth von \(i\). Setzt man nun erstlich \(i=\sqrt{-1}\), so wird \(\frac{1}{i}=-i\), und
\[(a, b, c, d, e, \ldots)=i(ai, -bi, ci, -di, ei, \ldots),\]
und wenn man \(b\), \(d\), \(f\), \(\ldots\) mit entgegengesetzten Zeichen nimmt:
\[(a, -b, c, -d, e, \ldots)=i(ai, bi, ci, di, ei, \ldots).\]

\NFolio{MB4}{525}Setzt man ferner \(i=-1\), so kommt:
\[(a, b, c, d, \ldots)=-(-a, -b, -c, -d, \ldots),\]
und bei negativen Werthen von \(b\), \(d\), \(f\), \(\ldots\):
\[(a, -b, c, -d, \ldots)=-(-a, b, -c, d, \ldots).\]

Man multiplicire daher die Gleichung \Go{or-eq-1910-34}{(34)} beiderseits mit \(i=\sqrt{-1}\) und schreibe darin \(ai\), \(bi\), \(fi\), \(f'i\), \(\ldots\), statt \(a\), \(b\), \(f\), \(f'\), \(\ldots\), so ergiebt sich mit Hülfe der eben aufgestellten Relationen:
\[\frac{1}{a+\frac{1}{b+\frac{1}{f+\frac{1}{a+\text{ etc.}}}}}=\frac{1}{ab+1}\left\{b+\frac{1}{(ab+1)f+a+b+\frac{1}{(ab+1)f'+a+b+\text{ etc.}}}\right.\tag{35}\]

\SecKey{11-s11}§. 11. Wenn in \Go{or-eq-1909-32}{(32)} die immer wiederkehrenden Elemente \(a, \ldots e\) in umgekehrter Folge genommen werden, so bleibt
\[A=[a, \ldots e]=[e, \ldots a]\]
ungeändert;
\[B=[b, \ldots e]\]
geht über in
\[[d, \ldots a]=[a, \ldots d]=D,\]
und eben so \(D\) in \(B\). So wie daher
\[(a, \ldots e, f, a, \ldots e, f', \ldots)=\frac{1}{A}\{B+(Af-D-B, Af'-D-B, \ldots)\},\]
so hat man auf gleiche Art:
\[(e, \ldots a, f, e, \ldots a, f', \ldots)=\frac{1}{A}\{D+(Af-B-D, Af'-B-D, \ldots)\};\]
folglich ist die Differenz:
\[\EqKey{or-eq-1914-36}\begin{gathered}(a, \ldots e, f, a, \ldots e, f', \ldots)-(e, \ldots a, f, e, \ldots a, f', \ldots)=\\ =\frac{B}{A}-\frac{D}{A}=(a, \ldots e)-(e, \ldots a),\end{gathered}\tag{36}\]
also bleibt diese Differenz merkwürdiger Weise ganz unabhängig von den Werthen der Elemente \(f\), \(f'\), \(f''\), \(\ldots\) Nur muss die Anzahl derselben, was wohl zu bemerken, unendlich sein; d. i. die zwei Kettenbrüche zur Linken dürfen nie abbrechen.

Sind auch die Elemente \(f\), \(f'\), \(f''\), \(\ldots\) in inf. einander gleich, ist also der Kettenbruch ein vollkommen periodischer, so lässt er sich, wie bekannt, als die Wurzel einer quadratischen Gleichung \NFolio{MB4}{526}betrachten, deren Coefficienten rationale Functionen seiner Elemente \(a, \ldots e\), \(f\) sind. Setzt man nämlich:
\[\EqKey{or-eq-1915-37}(a, \ldots e, f, a, \ldots e, f, a, \ldots)=x,\tag{37}\]
so ist nach \Go{or-eq-1852-2}{(2)} auch:
\[x=(a, \ldots e, f-x),\]
und daher nach \Go{or-eq-1878-16}{(16)}, wenn man \(f-x\) für das dortige \(y\) schreibt:
\[\EqKey{or-eq-1915-38}\{x-(a, \ldots e)\}\{f-x-(e, \ldots a)\}=\frac{1}{[a, \ldots e]^{2}},\tag{38}\]
oder weil
\[f-(e, \ldots a)=\frac{1}{(f, \ldots a)}=\frac{[a, \ldots f]}{[a, \ldots e]},\text{ und }(a, \ldots e)=\frac{[b, \ldots e]}{[a, \ldots e]}:\]
\[\EqKey{or-eq-1915-39}\{[a, \ldots e]x-[b, \ldots e]\}\{[a, \ldots f]-[a, \ldots e]x\}=1,\tag{39}\]
oder auch mit Hülfe der Relation \Go{or-eq-1877-15}{(15)}:
\[\EqKey{or-eq-1915-40}[a, \ldots e]x^{2}-\{[a, \ldots f]+[b, \ldots e]\}x+[b, \ldots f]=0,\tag{40}\]
eine quadratische Gleichung, woraus nach \Go{or-eq-1915-39}{(39)} rückwärts und übereinstimmend mit \Go{or-eq-1909-32}{(32)}:
\[\begin{aligned}{}[a, \ldots e]x&=[b, \ldots e]+\frac{1}{[a, \ldots f]-[a, \ldots e]x}\\ &=[b, \ldots e]+\frac{1}{[a, \ldots f]-[b, \ldots e]-\frac{1}{[a, \ldots f]-\text{ etc.}}}\end{aligned}\]
fliesst.

Die Summe der zwei Wurzeln ist zufolge \Go{or-eq-1915-38}{(38)}:
\[=(a, \ldots e)+f-(e, \ldots a).\]
Da nun die eine Wurzel \(=(a,\penalty300  \ldots e,\penalty300  f,\penalty300  a,\penalty300  \ldots)\), so ist die andere
\[=f+(a, \ldots e)-(e, \ldots a)-(a, \ldots e, f, a, \ldots),\]
also nach \Go{or-eq-1914-36}{(36)}:
\[=f-(e, \ldots a, f, e, \ldots a, f, \ldots)=\frac{1}{(f, e, \ldots a, f, e, \ldots a, f, \ldots)}.\]

Wir folgern hieraus: \emph{Die quadratische Gleichung, zu welcher ein periodischer Kettenbruch von der Form} \Go{or-eq-1915-37}{(37)} \emph{führt, von welcher also derselbe die eine Wurzel ist, hat zur anderen Wurzel den reciproken Werth des Kettenbruchs, welcher durch Umkehrung der Elemente des ersteren entsteht.}

\NFolio{MB4}{527}Dasselbe Theorem lässt sich auch unmittelbar aus der Betrachtung von \Go{or-eq-1915-40}{(40)} ableiten. Denn da von dieser Gleichung der Werth von \(x\) in \Go{or-eq-1915-37}{(37)} die eine Wurzel ist, so muss auch, wenn \(a, \ldots e\), \(f\) mit \(f\), \(e, \ldots a\) vertauscht werden, \((f,\penalty300  e,\penalty300  \ldots b,\penalty300  a,\penalty300  f,\penalty300  e,\penalty300  \ldots b,\penalty300  a,\penalty300  f,\penalty300  \ldots)\) die eine Wurzel der Gleichung
\[[b, \ldots f]y^{2}-\{[a, \ldots f]+[b, \ldots e]\}y+[a, \ldots e]=0\]
sein. Da aber, wie man sogleich sieht, die Wurzeln dieser Gleichung den reciproken Werthen der Wurzeln von \Go{or-eq-1915-40}{(40)} gleich sind, so muss auch das Reciproke von \((f,\penalty300  \ldots a,\penalty300  f,\penalty300  \ldots a,\penalty300  \ldots)\) eine Wurzel von \Go{or-eq-1915-40}{(40)} sein.

Das Product aus den beiden Wurzeln der Gleichung \Go{or-eq-1915-40}{(40)} ist
\[\frac{[b, \ldots f]}{[a, \ldots e]}=\frac{[b, \ldots f]}{[a, \ldots f]}\cdot\frac{[a, \ldots f]}{[a, \ldots e]}=\frac{(a, \ldots f)}{(f, \ldots a)},\]
und man hat daher die nicht minder merkwürdige Relation:
\[\frac{(a, \ldots f, a, \ldots f, a, \ldots f, a, \ldots)}{(f, \ldots a, f, \ldots a, f, \ldots a, f, \ldots)}=\frac{(a, \ldots f)}{(f, \ldots a)}.\tag{41}\]

Ist der Kettenbruch von der Form \((a,\penalty300  -b,\penalty300  c,\penalty300  -d,\penalty300  \ldots)\), sind also die einzelnen Brüche durch Addition mit den Nennern der jedesmal vorhergehenden verbunden, so unterscheide man, ob die Anzahl der die Perioden bildenden Elemente gerade oder ungerade ist. Im ersteren Falle kehren in gedachter Form die gleichnamigen Elemente immer mit denselben Zeichen zurück, und das letzte Element \(f\) jeder Periode hat das negative Zeichen. Zu \((a,\penalty300  -b,\penalty300  \ldots e,\penalty300  -f,\penalty300  a,\penalty300  -b,\penalty300  \ldots)\) gehört daher als zweite Wurzel:
\[\frac{1}{(-f, e, \ldots -b, a, -f, e, \ldots)}=\frac{-1}{(f, -e, \ldots b, -a, f, -e, \ldots)}.\]

Dasselbe findet aber auch statt, wenn zweitens die Anzahl der periodischen Glieder ungerade ist. Man muss nämlich alsdann immer zwei Perioden für eine rechnen, damit die Elemente nicht nur ihrem absoluten Werthe, sondern auch ihrem Vorzeichen nach periodisch wiederkehren.

Von der quadratischen Gleichung, zu welcher ein periodischer Kettenbruch mit bloss positiven Zeichen führt, wird daher die andere Wurzel gefunden, indem man die Elemente in umgekehrter Folge nimmt und hierauf den Kettenbruch in die negative Einheit dividirt. So sind z. B.
\NFolio{MB4}{528}\[x'=\frac{1}{a+\frac{1}{b+\frac{1}{c+\frac{1}{a+\frac{1}{b+\text{ etc.}}}}}}\text{ und }x''=-c-\frac{1}{b+\frac{1}{a+\frac{1}{c+\frac{1}{b+\text{ etc.}}}}}\]
die beiden Wurzeln der quadratischen Gleichung:
\[(ab+1)x^{2}+(abc+a-b+c)x-bc-1=0.\]

Werden für \(a\), \(b\), \(c\), wie gewöhnlich, positive ganze Zahlen genommen, so ist die Wurzel \(x'\) ein positiver echter Bruch, und \(x''\) negativ und absolut grösser als die Einheit.

Die reciproken Werthe von \(x'\) und \(x''\) sind:
\[y'=a+\frac{1}{b+\frac{1}{c+\text{ etc.}}}\text{ und }y''=\frac{-1}{c+\frac{1}{b+\frac{1}{a+\text{ etc.}}}}\]
und diese die Wurzeln der Gleichung:
\[(bc+1)y^{2}-(abc+a-b+c)y-ab-1=0.\]

Nimmt man auch hier für \(a\), \(b\), \(c\) positive ganze Zahlen, so ist \(y'\) grösser als \(1\), und \(y''\) zwischen \(0\) und \(-1\) enthalten.

\SecKey{11-s12}§. 12. Die hiermit erörterte Art und Weise, nach welcher zwei periodische Kettenbrüche als Wurzeln einer quadratischen Gleichung zusammengehören, ist von \Sp{Galois} entdeckt und in \Sp{Gergonne's} \emph{Annales}, Tom. XIX, bekannt gemacht worden. Doch ist mir davon nur die Anzeige in \Sp{de Férussac's} \emph{Bulletin des sciences mathém.} Avril 1829, pag. 254, zu Gesicht gekommen.

Wird die von \Sp{Galois} gemachte, wenn auch a. a. O. nicht ausdrücklich beigefügte Bedingung, dass \(a\), \(b\), \(c\), \(\ldots\) positive ganze Zahlen sind, weggelassen, so können die Wurzeln einer quadratischen Gleichung, wenn sie anders reell sind, stets durch zwei Kettenbrüche von der gedachten Form annäherungsweise gefunden werden.

So folgt, um dieses auf die möglich einfachste Weise zu bewerkstelligen, aus der quadratischen Gleichung:
\[x^{2}-px+q=0\]
unmittelbar:
\NFolio{MB4}{529}\[x=\frac{q}{p-x}=\frac{q}{p-\frac{q}{p-\frac{q}{p-\text{ etc.}}}}=\left(\frac{p}{q}, p, \frac{p}{q}, p, \ldots\right).\]
Hat nun die Gleichung zwei reelle Wurzeln, ist also \(p^{2}>4q\), so convergirt dieser Kettenbruch, und giebt so genau, als man will, die absolut \Sp{kleinere} der beiden Wurzeln. Die absolut \Sp{grössere} ist:
\[1:\left(p, \frac{p}{q}, p, \frac{p}{q}, \ldots\right)=p-\frac{q}{p-\frac{q}{p-\text{ etc.}}}\]

Um dieses Verhalten der Wurzeln --- welche wir \(a\) und \(b\) nennen wollen --- darzuthun, schreibe man
\[p=a+b,\quad q=ab,\]
und der erstere Kettenbruch wird:
\[\frac{ab}{a+b-\frac{ab}{a+b-\frac{ab}{a+b-\text{ etc.}}}}=\frac{am}{1+m-\frac{m}{1+m-\frac{m}{1+m-\text{ etc.}}}}=aM,\]
wenn man noch \(b=am\), und den Kettenbruch, durch \(a\) dividirt, gleich \(M\) setzt. Die angenäherten Werthe von \(M\) werden in ihrer Folge sein:
\[M'=\frac{m}{1+m},\quad M''=\frac{m}{1+m-M'},\quad M'''=\frac{m}{1+m-M''},\]
u. s. w., folglich, wenn man
\[M'=1-N',\quad M''=1-N'',\quad M'''=1-N''',\]
u. s. w., setzt:
\[N'=\frac{1}{1+m},\quad N''=\frac{N'}{m+N'},\quad N'''=\frac{N''}{m+N''},\]
u. s. w., woraus sich weiter ergiebt:
\[N'=\frac{1}{1+m},\quad N''=\frac{1}{1+m+m^{2}},\quad N'''=\frac{1}{1+m+m^{2}+m^{3}},\]
und nach diesem Gesetze weiter fort. Sei nun \(b\) die absolut grössere der beiden Wurzeln, also \(m\) absolut grösser als \(1\), so werden sich die \(N''^{\cdots}\) in ihrem Fortgange immer mehr und ohne Grenzen der Null, folglich die \(M''^{\cdots}\) der positiven Einheit nähern, so dass \(M\) selbst \NFolio{MB4}{530}gleich \(1\) ist. Der Grenzwerth, dem obiger Kettenbruch immer näher kommt, ist daher gleich \(aM=a=\) der absolut kleineren von beiden Wurzeln.

\SecKey{11-s13}§. 13. Unter den Kettenbrüchen mit wiederkehrenden Elementen dürften diejenigen noch einige Aufmerksamkeit verdienen, bei denen das wiederkehrende Element die Einheit selbst ist. Man findet leicht, dass:
\[(1, y)=\frac{y}{y-1},\quad (1, 1, y)=1-y,\quad (1, 1, 1, y)=\frac{1}{y},\quad (1, 1, 1, 1, y)=\frac{y}{y-1},\]
und so fort zu dreien abwechselnd. Es folgt hieraus:
\[(1, 1, a, 1, 1, b)=(1, 1, a-(1, 1, b))=(1, 1, a+b-1)=2-a-b,\]
und eben so:
\[(1, 1, a, 1, 1, b, 1, 1, c)=3-a-b-c,\text{ u. s. w.}\]
Man hat ferner:
\[\begin{gathered}(a, b, 1, 1, 1, c, d, e)=\left(a, b-(1, 1, 1, c-(d, e))\right)\\ =\left(a, b-\frac{1}{c-(d, e)}\right)=(a, b-(c, d, e))=(a, b, c, d, e).\end{gathered}\]

Kommen daher in dem Ausdrucke eines Kettenbruchs drei der Einheit gleiche Elemente unmittelbar hinter einander vor, so kann man sie, ohne den Werth des Kettenbruchs zu ändern, auch weglassen. So ist z. B.:
\[(1, 1, 1, a, 1, 1, 1, b, 1, 1, 1, c)=(a, b, c).\]

Dass mehrere auf einander folgende Elemente in dem Ausdrucke eines Kettenbruchs ohne Aenderung seines Werthes gestrichen werden können, ist noch auf unzählig viele andere Arten möglich. Denn, wie schon aus dem vorigen speciellen Falle erhellet, ist überhaupt zur Weglassung der Elemente \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\lambda\), \(\mu\), \(\nu\) in einem Kettenbruche, wie \((a,\penalty300  b,\penalty300  \alpha,\penalty300  \beta,\penalty300  \ldots \nu,\penalty300  c,\penalty300  d,\penalty300  \ldots)\), nur nöthig, dass für jeden Werth von \(y\)
\[(\alpha, \beta, \ldots \mu, \nu, y)=(y)=\frac{1}{y}\]
sei, also wenn diese Gleichung nach \Go{or-eq-1878-16S}{(16*)} entwickelt wird:
\[[\alpha, \ldots \nu]-[\alpha, \ldots \mu]\frac{1}{y}-[\beta, \ldots \nu]y+[\beta, \ldots \mu]=0;\]
woraus wegen der Unbestimmtheit von \(y\) die drei Bedingungsgleichungen:
\NFolio{MB4}{531}\[[\alpha, \ldots \nu]+[\beta, \ldots \mu]=0,\tag{\(a\)}\]
\[[\alpha, \ldots \mu]=0,\tag{\(b\)}\]
\[[\beta, \ldots \nu]=0\tag{\(c\)}\]
fliessen, die sich aber für die Anwendung folgendergestalt noch bequemer einrichten lassen. Nach \Go{or-eq-1877-15}{(15)} ist:
\[[\alpha, \ldots \mu][\beta, \ldots \nu]-[\alpha, \ldots \nu][\beta, \ldots \mu]=1,\]
folglich wegen \((a)\), \((b)\), \((c)\):
\[[\beta, \ldots \mu]=\pm 1.\tag{\(d\)}\]

Hiermit wird wegen \((b)\):
\[[\alpha, \ldots \mu]=\alpha[\beta, \ldots \mu]-[\gamma, \ldots \mu]=0,\]
folglich:
\[\alpha=\pm[\gamma, \ldots \mu],\tag{\(e\)}\]
und eben so wegen \((c)\):
\[\nu=\pm[\beta, \ldots \lambda].\tag{\(f\)}\]

Man wähle daher von den Elementen \(\beta, \ldots \mu\), eines ausgenommen, die übrigen nach Belieben, und bestimme dieses Eine mit Hülfe der Gleichung \((d)\), worauf sich dann \(\alpha\) und \(\nu\) durch \((e)\) und \((f)\) ergeben.

So ist z. B. bei fünf Elementen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), wenn man \(\beta\) und \(\delta\) willkürlich nimmt, und von den doppelten Zeichen bloss die oberen beibehält:
\[\gamma=\frac{1+\beta+\delta}{\beta\delta},\quad \alpha=\frac{1+\delta}{\beta},\quad \varepsilon=\frac{1+\beta}{\delta}.\]
Setzt man daher \(\beta=\delta=1\), so wird \(\gamma=3\), \(\alpha=\varepsilon=2\), und es ist:
\[(\ldots a, b, 2, 1, 3, 1, 2, c, d, \ldots)=(\ldots a, b, c, d, \ldots).\]

\Head{\HeadMark{11-h1936}{Anwendung der Lehre von den Kettenbrüchen auf die Dioptrik}Anwendung der Lehre von den Kettenbrüchen auf die Dioptrik.}
\SecKey{11-s14}§. 14. Bei einem System von drei Linsengläsern, welche eine gemeinschaftliche Axe haben, sei \(a\) das Reciproke der Brennweite des ersten, d. i. das Licht zuerst empfangenden Glases; \(c\) und \(e\) die reciproken Brennweiten des zweiten und dritten Glases; \(b\) der Abstand des zweiten Glases vom ersten; \(d\) der Abstand des dritten vom zweiten. Beide Abstände sind positiv, indem die positive Richtung der Axe \NFolio{MB4}{532}der Gläser diejenige sein soll, nach welcher das Licht fortgeht. \(a\), \(c\), \(e\) sind positiv oder negativ, je nachdem die Gläser, denen sie zugehören, erhaben oder hohl sind. Sei endlich noch \(x\) der Abstand des ersten Glases von einem Objecte, \(y\) der Abstand des durch die drei Gläser gemachten Bildes vom letzten Glase, so folgt aus den Grundformeln der Dioptrik (vergl. den Aufsatz\Fn{S. 479--501 dieses Bandes.} \emph{Ueber die Haupteigenschaften eines Systems von Linsengläsern}, \Go{or-10-s3}{§. 3}):
\[y=(e, d, c, b, a, x),\tag{5}\]
und auf ähnliche Weise verhält sich die Gleichung zwischen \(x\) und \(y\) bei jeder anderen Zahl von Gläsern. Man kann aber dieser Gleichung auch noch die Gestalt geben:
\[\EqKey{or-eq-1937-16}\{x-\alpha\}\{y-\beta\}=\gamma^{2},\tag{16}\]
wo
\[\alpha=(a, \ldots e),\quad \beta=(e, \ldots a),\quad \gamma=\frac{1}{[a, \ldots e]}.\]
Bezeichnet daher \(P\) den Mittelpunkt des ersten Glases, \(Q\) den Mittelpunkt des letzten, \(X\) den Ort des Objectes, \(Y\) den Ort des Bildes, und bestimmt man zwei Punkte \(F\), \(G\) in der Axe so, dass
\[FP=\alpha,\quad QG=\beta,\]
so wird
\[x-\alpha=XP-FP=XF,\quad y-\beta=QY-QG=GY,\]
und \Go{or-eq-1937-16}{(16)} geht über in:
\[XF.GY=\gamma^{2}.\]

Ist also \(X\) in \(F\), so liegt \(Y\) unendlich weit entfernt, und wird \(X\) in das Unendliche entfernt, so rückt \(Y\) nach \(G\).

\emph{Ueberhaupt aber ist das negative Product aus den Abständen des Objects und des Bildes von den Punkten \(F\) und \(G\)} (negativ, weil \(XF.GY=-FX.GY\)) \emph{einem constanten Quadrate gleich.}

Analog mit den Eigenschaften einer einzigen Linse hatte ich daher in jenem Aufsatze (\Go{or-10-s8}{§. 8}) \(F\) und \(G\) die \Sp{beiden Brennpunkte}, \(\gamma\) die \Sp{Brennweite} des Linsensystems genannt. Statt dass aber dort \(F\) der erste, \(G\) der zweite Brennpunkt geheissen hatte, möchte es wohl bezeichnender und daher angemessener sein, \(F\), als den Ort des Objects für ein unendlich entferntes Bild, \Sp{den Brennpunkt des Objects}, und eben so \(G\) den \Sp{Brennpunkt des Bildes} zu nennen.

Sei jetzt \(Q\) nicht mehr das letzte Glas, sondern folge darauf an derselben Axe ein zweites Gläsersystem, welches eben so durch die Constanten \(a', \ldots e'\), wie das erste System durch \(a, \ldots e\), bestimmt \NFolio{MB4}{533}werde. Die Mittelpunkte des ersten und letzten Glases des zweiten Systems nennen wir \(P'\) und \(Q'\), die Brennpunkte dieses Systems seien \(F'\), \(G'\), und die Brennweite \(=\gamma'\), so ist (\Go{or-fig-MB4_533.1}{Fig. 1}):
\[F'P'=(a', \ldots e')=\alpha',\quad Q'G'=(e', \ldots a')=\beta',\quad \gamma'=\frac{1}{[a', \ldots e']}.\]

\Figs{\OneFig{MB4_533.1}{1}}
Setzt man aber noch \(QP'\), oder den Abstand des ersten Glases des zweiten Systems vom letzten Glase des ersten, gleich \(f\), so sind \(a, \ldots e\), \(f\), \(a', \ldots e'\) die Constanten beider Systeme, als eines einzigen betrachtet, dessen Brennpunkte \(F''\), \(G''\) und Brennweite \(\gamma''\) durch die Gleichungen
\[F''P=(a, \ldots e')=\alpha'',\quad Q'G''=(e', \ldots a)=\beta'',\quad \gamma''=\frac{1}{[a, \ldots e']}\]
bestimmt werden.

Diese Brennpunkte und Brennweite des ganzen Systems lassen sich nun, sobald die Brennpunkte und Brennweiten der beiden einzelnen Systeme gegeben sind, mittelst der in \Go{or-11-s6}{§. 6} erhaltenen Relationen zwischen \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\ldots\) \(\gamma''\) sehr leicht finden. Man hat nämlich:
\[\begin{gathered}\delta=f-\beta-\alpha'=QP'-QG-F'P'=GF',\\ \alpha''-\alpha=F''P-FP=F''F,\quad \beta''-\beta'=Q'G''-Q'G'=G'G'',\end{gathered}\]
und hiermit werden die Gleichungen \((g)\) und \((h)\) in \Go{or-11-s6}{§. 6}:
\[F''F=\frac{\gamma^{2}}{GF'},\quad G'G''=\frac{\gamma'^{2}}{GF'},\quad \gamma''=\sqrt{F''F.G'G''}=\frac{\gamma\gamma'}{GF'},\]
wodurch der vorgesetzte Zweck erreicht wird.

\SecKey{11-s15}§. 15. Es sind diese Gleichungen so einfach, dass man wohl hoffen darf, sie auch ohne Zuhülfenahme jener aus der Theorie der Kettenbrüche entlehnten Relationen zu finden. In der That seien von einem einfachen Glase \(F\), \(G\) die beiden Brennpunkte, \(\gamma\) die Brennweite, in \(X\) das Object, in \(Y\) das Bild, so folgt ohne Schwierigkeit aus der für ein einfaches Glas bekannten Grundformel (\emph{Haupt-Eigensch.} \Go{or-10-s8}{§. 8}):
\[XF.GY=\gamma^{2}.\tag{\(a\)}\]

Dass bei einem einzigen Glase \(\gamma=\frac{1}{2}FG\) ist, braucht nicht berücksichtigt zu werden. Das von diesem Glase ausgehende Licht falle \NFolio{MB4}{534}auf ein zweites Glas, welches mit dem ersten eine gemeinschaftliche Axe hat, und dessen Brennpunkte und Brennweite durch \(F'\), \(G'\) und \(\gamma'\) bezeichnet werden sollen. Für dieses zweite Glas dient \(Y\) als Object; das durch das zweite von \(Y\), oder durch beide Gläser von \(X\) gemachte Bild sei \(Z\), so hat man:
\[YF'.G'Z=\gamma'^{2}.\tag{\(b\)}\]

Heissen nun für beide Gläser, als \Sp{ein} System betrachtet, die beiden Brennpunkte \(F''\), \(G''\), so muss nach der oben davon gegebenen Definition, wenn \(X\) in \(F''\) ist, \(Z\) unendlich entfernt liegen, also wegen \((b)\) \(Y\) mit \(F'\) zusammenfallen; folglich wegen \((a)\):
\[F''F.GF'=\gamma^{2}.\tag{\(c\)}\]

Ist zweitens \(X\) unendlich entfernt, kommt also, wegen \((a)\), \(Y\) nach \(G\), so muss \(Z\) in \(G''\) sein, und hiermit wird nach \((b)\):
\[GF'.G'G''=\gamma'^{2}.\tag{\(d\)}\]

Aus \((a)\) und \((c)\) in Verbindung folgt aber:
\[XF:GF'=F''F:GY=XF-F''F:GF'-GY=XF'':YF',\tag{\(e\)}\]
und eben so aus \((b)\) und \((d)\):
\[YF':G'G''=GF':G'Z=GF'-YF':G'Z-G'G''=GY:G''Z,\tag{\(f\)}\]
und daraus weiter:
\[F''F:XF''=GY:YF'=G''Z:G'G'',\]
folglich:
\[XF''.G''Z=F''F.G'G''=\frac{\gamma^{2}\gamma'^{2}}{GF'^{2}}.\tag{\(g\)}\]

Ein System von zwei Gläsern besitzt daher ebenfalls die Eigenschaft eines einzigen Glases, dass das negative Product aus den Abständen des Objects und Bildes von ihren Brennpunkten einem constanten Quadrate gleich ist. Nennen wir daher die Wurzel dieses Quadrats, der Analogie nach, die Brennweite des Systems, und bezeichnen sie mit \(\gamma''\), so ist
\[F''F.G'G''=\gamma''^{2}.\tag{\(h\)}\]

Hiermit ist aber unser Satz für ein System nicht bloss von zwei, sondern auch von jeder grösseren Anzahl von Gläsern dargethan. Denn nach dem von zwei Gläsern Erwiesenen können nunmehr \(F\), \(G\), \(\gamma\) in \((a)\) die Brennpunkte und Brennweite eines Systems von zwei Gläsern bezeichnen, und \(F'\), \(G'\), \(\gamma'\) einem dritten, auf erstere zwei folgenden Glase, oder einem dritten und vierten Glase in Vereinigung \NFolio{MB4}{535}angehören; und somit gilt der Satz auch für ein System von drei oder vier Gläsern; u. s. w.

Ueberhaupt also kann man \(F\), \(G\), \(\gamma\) auf ein System von Gläsern in beliebiger Anzahl beziehen, und eben so \(F'\), \(G'\), \(\gamma'\) auf ein dergleichen zweites, auf das erste folgendes System. Die Brennpunkte \(F''\), \(G''\) und die Brennweite \(\gamma''\) für beide Systeme in Verbindung werden sich alsdann mittelst der Formeln \((c)\) \((d)\) und \((h)\) ergeben, derselben, welche wir zu Ende des vorigen Paragraphen durch die Theorie der Kettenbrüche gefunden hatten.

Sollen drei auf einander folgende Systeme mit einander verbunden werden, so kann dies geschehen, indem man zuerst das erste mit dem zweiten verbindet und zu dieser Vereinigung das dritte setzt, oder auch, indem man mit der Verbindung des zweiten und dritten anfängt und mit der Hinzufügung des ersten schliesst. Auf beiden Wegen müssen für alle drei Systeme, als ein einziges betrachtet, dieselben Brennpunkte und dieselbe Brennweite gefunden werden. Sind der zu verbindenden Systeme noch mehrere, so mehrt sich auch die Anzahl der Wege, auf denen man zur Verknüpfung aller Systeme gelangen kann; nur darf dabei nicht ausser Acht gelassen werden, dass zwischen den zwei zu verbindenden Systemen niemals ein zu ihnen nicht gehöriges Glas liegen darf.

\SecKey{11-s16}§. 16. Es haben diese Zusammensetzungen von Systemen einige Aehnlichkeit mit der Art und Weise, nach welcher von einem Systeme gewichtiger Punkte der Schwerpunkt bestimmt wird. Was dort einzelne Punkte sind, sind hier Paare von Punkten, nämlich je zwei zusammengehörige Brennpunkte; den dortigen Gewichten der Punkte entsprechen hier die den Paaren von Brennpunkten zugehörigen Brennweiten, und so wie durch allmähliche Combination der gewichtigen Punkte, in welcher Ordnung sie auch vorgenommen werden mag, man doch immer denselben Schwerpunkt mit demselben Gewicht findet, so gelangt man auch hier bei den verschiedenen möglichen Arten der Verbindung stets zu denselben beiden Brennpunkten und zu derselben Brennweite. Dem Falle, in welchem die Summe der Gewichte, die sowohl negativ als positiv sein können, gleich Null ist, und wo daher der Schwerpunkt unendlich entfernt liegt, entspricht ein Fernrohr, indem von einem System von Gläsern, welche ein Fernrohr bilden, die beiden Brennpunkte ebenfalls unendlich entfernt sind. Mit dem noch specielleren Falle endlich, wo zwischen den positiven und den negativen Gewichten Gleichgewicht herrscht, kann ein Fernrohr verglichen werden, dessen Vergrösserungszahl gleich \(1\) ist, und welches daher nahe \NFolio{MB4}{536}und ferne Gegenstände in ihrer natürlichen Grösse zeigt, indem, eben so wie dort die Wirkungen der Kräfte, so hier die Wirkungen der Gläser sich gegenseitig aufheben.

Ein solches dioptrisches Gleichgewicht findet, wenn auch nicht ganz vollkommen, bei einem System zweier Gläser statt, welche gleiche positive Brennweiten haben und um das Doppelte dieser Brennweite von einander entfernt sind. Denn hier ist das Bild mit dem Object immer von gleicher Grösse, allein verkehrt und dem Auge stets um das Vierfache der Brennweite des einen oder anderen Glases näher, als das Object.

Ein vollkommneres Gleichgewicht, so dass Bild und Object nicht nur gleiche Grösse, sondern auch von dem Auge gleiche Entfernung haben, lässt sich hervorbringen, wenn man zwischen jene zwei Gläser in die Mitte ein drittes setzt, dessen Brennweite vier Mal kürzer als die Brennweite der ersteren ist; oder noch allgemeiner: Werden bei einem System von drei Linsen die Buchstaben \(a\), \(b\), \(c\), \(d\), \(e\), \(x\), \(y\) in derselben Bedeutung, wie in \Go{or-11-s14}{§. 14} genommen, so ist der Abstand des Bildes vom Object gleich \(x+b+d+y\). Giebt man daher der Gleichung \(x=(a, \ldots e, y)\) die Form \Go{or-eq-1878-16S}{(16*)} des \Go{or-11-s5}{§. 5}, und setzt darin, weil das Bild mit dem Object immer zusammenfallen soll,
\[y=-(b+d+x),\]
so kommt eine nach \(x\) quadratische Gleichung, aus der, weil sie für jeden Werth von \(x\) bestehen muss, die drei Bedingungsgleichungen hervorgehen:
\[[a, \ldots e]=0,\quad [a, \ldots d]-[b, \ldots e]=0,\quad [b, \ldots e](b+d)+[b, \ldots d]=0,\]
welche sich vermöge der Relation \Go{or-eq-1877-15}{(15)} auf:
\[[a, \ldots d]=[b, \ldots e]=\pm 1,\quad b+d\pm[b, \ldots d]=0\]
reduciren. Nimmt man darin die unteren Vorzeichen, indem die oberen, wie man leicht findet, auf ein System von drei Plangläsern führen, so erhält man, nach weiterer Entwickelung, die Brennweiten der drei Gläser durch ihre Entfernungen von einander ausgedrückt:
\[\frac{1}{a}=\frac{b(b+d)}{2d},\quad \frac{1}{c}=\frac{bd}{2(b+d)},\quad \frac{1}{e}=\frac{d(b+d)}{2b},\]
wodurch man, wenn die Entfernungen \(b\) und \(d\) gegeben sind, die Brennweiten \(\frac{1}{a}\), u. s. w. finden kann. Eliminirt man \(b\) und \(d\), so ergiebt sich zwischen den Brennweiten allein die nicht uninteressante Relation:
\NFolio{MB4}{537}\[\frac{1}{\sqrt{ae}}=\frac{1}{\sqrt{ac}}+\frac{1}{\sqrt{ce}}.\]

Dieses System von Gläsern ist, weil vermöge der Relation \(x+b+d+y=0\) für \(x=\infty\) auch \(y=\infty\) wird, ein Fernrohr, wie auch die Gleichung \([a, \ldots e]=0\) zu erkennen giebt (\emph{H.-E.} \Go{or-10-s11}{§. 11}). Das Verhältniss zwischen den Durchmessern des Objects und des Bildes ist bei einem aus den Elementen \(a, \ldots e\) construirten Fernrohr
\[=-[b, \ldots e]:(-1)^{3}\]
(\emph{H.-E.} \Go{or-10-s13}{§. 13}), also bei gegenwärtigem \(=1:-1\), d. h. das Bild ist mit dem Object von gleicher Grösse, aber verkehrt.

Sollen die Wirkungen der Gläser sich vollkommen aufheben, so dass das Bild mit dem Objecte stets nicht nur von gleicher Grösse und in gleicher Entfernung vom Auge, sondern auch in derselben Lage wie das Object erscheint, so werden, wenn anders keine der gegenseitigen Entfernungen der Gläser gleich Null sein soll, zum wenigsten vier Gläser erfordert.

\SecKey{11-s17}§. 17. Auch der (in \emph{H.-E.} \Go{or-10-s9}{§. 9} erwiesene) allgemeine Satz, \emph{dass bei einem System von Gläsern, welche kein Fernrohr bilden, die Durchmesser von Object und Bild sich wie die Quadratwurzeln aus den Entfernungen des Objects und Bildes von ihren Brennpunkten verhalten}, lässt sich mittelst des vorhin Entwickelten sehr einfach darthun.

Für ein einziges Glas fliesst er leicht aus den Grundformeln der Dioptrik (\emph{H.-E.} \Go{or-10-s8}{§. 8}). Sind also, wie vorhin, \(F\), \(G\) und \(F'\), \(G'\) die Brennpunkte zweier Gläser, \(x\), \(y\), \(z\) die resp. Durchmesser des Objects in \(X\), des vom ersten Glase in \(Y\), und des von beiden zugleich in \(Z\) gemachten Bildes, so hat man:
\[x:y=\sqrt{XF}:\sqrt{GY},\quad y:z=\sqrt{YF'}:\sqrt{G'Z},\]
folglich:
\[x:z=\sqrt{XF.YF'}:\sqrt{GY.G'Z}.\tag{\(i\)}\]

Sind aber \(F''\), \(G''\) die Brennpunkte des von den zwei Gläsern gebildeten Systems, so verhält sich zufolge \((e)\) und \((f)\) in \Go{or-11-s15}{§. 15}:
\[XF:GF':\Sic{86}=XF'':YF',\text{ und }GF':G'Z=GY:G''Z,\]
mithin
\[XF:G'Z=XF''.GY:YF'.G''Z,\]
und
\[x:z=\sqrt{XF''}:\sqrt{G''Z}.\tag{\(k\)}\] \NFolio{MB4}{538}Unser Satz ist daher auch für ein System von zwei Gläsern richtig, folglich auch für ein System von drei, vier, u. s. w. Gläsern, wenn man \(F\), \(G\) nach und nach als die Brennpunkte eines Systems von zwei, drei, u. s. w. Gläsern nimmt.

\SecKey{11-s18}§. 18. Sollen zwei Systeme von Gläsern, welche durch \(F\), \(G\), \(\gamma\) und \(F'\), \(G'\), \(\gamma'\) bestimmt werden, ein Fernrohr bilden, so muss, wenn das Object (Bild) unendlich entfernt ist, der Ort \(G''\) (\(F''\)) des Bildes (Objects) ebenfalls unendlich enfernt\Sic{87} sein. Die Brennpunkte \(F''\), \(G''\) eines Fernrohrs sind also zwei unendlich entfernte Punkte, und daher, vermöge \((c)\) oder \((d)\), \(GF'=0\), d. h.:

\emph{Von zwei Systemen, welche in ihrer Vereinigung ein Fernrohr ausmachen, fällt des Bildes Brennpunkt beim ersten System mit dem Brennpunkte des Objects beim zweiten System zusammen.}

Hiermit wird
\[YF'=YG=-GY,\]
und daher zufolge der Gleichungen \((a)\) und \((b)\):
\[XF:ZG'=\gamma^{2}:\gamma'^{2},\]
also auch, wenn \(X'\), \(Z'\) zwei andere zusammengehörige Oerter von Object und Bild sind:
\[XX':ZZ'=\gamma^{2}:\gamma'^{2}.\]
Die Proportion \((i)\) aber wird:
\[x:z=\sqrt{XF}:\sqrt{ZG'}=\pm\gamma:\gamma'.\]
Wir folgern hieraus die (in \emph{H.-E.} \Go{or-10-s13}{§. 13} bewiesenen) Sätze:

\emph{Beim Fernrohr ist das Verhältniss \(\gamma':\gamma\) zwischen den wahren} (nicht scheinbaren) \emph{Durchmessern des Bildes und Objects, so wie das Verhältniss \(\gamma'^{2}:\gamma^{2}\) zwischen den Geschwindigkeiten beider, wenn das Object längs der Axe bewegt wird, von constanter Grösse, und zwar ist letzteres Verhältniss dem Quadrate des ersteren gleich.}

Das Verhältniss zwischen den scheinbaren Durchmessern von Bild und Object ist zusammengesetzt aus dem Verhältniss der wahren Durchmesser und dem umgekehrten Verhältniss ihrer Entfernungen vom Auge, und daher die \Sp{Vergrösserung} des Fernrohrs, oder das Verhältniss der scheinbaren Durchmesser von Bild und Object in dem Falle, wenn beide unendlich entfernt sind, und wo daher die Entfernungen der Punkte \(F\), \(G'\) vom Auge gegen die Entfernungen der Punkte \(X\) und \(Z\) verschwinden:
\[=(\gamma':\gamma):(\gamma'^{2}:\gamma^{2})=\gamma:\gamma'.\]

\NFolio{MB4}{539}\emph{Die Vergrösserung eines Fernrohrs ist daher dem umgekehrten Verhältniss der wahren Durchmesser von Bild und Object gleich.}

\Sp{Zusätze}: \emph{a}) \emph{Denkt man sich ein System von Gläsern, welche ein Fernrohr bilden, in zwei Systeme zerlegt} (welches auf \(n-1\) Arten geschehen kann, wenn das Fernrohr aus \(n\) Gläsern besteht), \emph{so fällt immer des Bildes Brennpunkt beim ersten System mit dem Brennpunkte des Objects beim zweiten zusammen, und immer ist die Brennweite des ersten Systems, dividirt durch die Brennweite des zweiten, der Vergrösserung gleich}: --- zwei Eigenschaften, ganz denen analog, welche man schon längst bei einem nur aus zwei Gläsern bestehenden Fernrohr kannte. Es wird also auch bei einem Fernrohr mit zwei oder mehreren Oculargläsern die Vergrösserung gefunden, wenn man die Brennweite des Objectivs durch die Brennweite des Systems der Oculare dividirt.

\emph{b}) Ist die Vergrösserung eines Fernrohrs der Einheit gleich, so ist
\[\gamma=\gamma',\text{ also }x=z\text{ und }XF=ZG',\]
d. h. das Bild ist mit dem Object immer von gleicher Grösse und von ihm stets um einen Abstand \(=FG'\) entfernt. Soll daher überdies das Bild mit dem Object immer zusammenfallen, so muss \(FG'=0\) sein. Wird demnach ein solches Fernrohr (vergl. \Go{or-11-s16}{§. 16}) in zwei Systeme zerlegt, so haben diese immer einander gleiche Brennweiten, und die Brennpunkte des einen Systems coincidiren mit den ungleichnamigen des anderen, \(F'\) mit \(G\) und \(G'\) mit \(F\).

\selectlanguage{german}\frenchspacing
\UnitStart{12}{No. 12}{12. Entwickelung der Lehre von dioptrischen Bildern mit Hülfe der Collineationsverwandtschaft (1855)}
\Source{\emph{Leipziger Sitzungsberichte, mathem.-phys. Classe}~7 (1855). \emph{Gesammelte Werke}~IV (1887), pp.~541--568}
\PaperTitle{\NFolio{MB4}{541}Entwickelung der Lehre von dioptrischen Bildern mit Hülfe der Collineationsverwandtschaft.}
\Center{[Berichte der K. Sächs. Gesellschaft der Wissenschaften zu Leipzig, Math.-phys. Classe, Bd. 7, S. 8--32, Sitzung vom 10. Februar 1855.]}
\NFolio{MB4}{543}Im Jahre 1830 habe ich in einer im 5. Bande des \Sp{Crelle}'schen \emph{Journals für Mathematik} veröffentlichten Abhandlung die Haupteigenschaften eines Systems von Linsengläsern mit Anwendung von Kettenbrüchen entwickelt, und hierzu am Schlusse einer im 6. Bande desselben Journals erschienenen Abhandlung, die mehrere aus jenen dioptrischen Sätzen umgekehrt gefolgerte Eigenschaften und Transformationen der Kettenbrüche enthält, einen Nachtrag geliefert.

Wie ich mich aber in letzterer Zeit überzeugt habe, lassen sich die Haupteigenschaften eines Linsensystems und die Lehre von dioptrischen Bildern überhaupt, statt mit Anwendung von Kettenbrüchen, weit einfacher auf rein geometrischem Wege mittelst der Theorie der Collineationsverwandtschaft ableiten. Dieses zu zeigen ist der Zweck des vorliegenden Aufsatzes. Ich bin darin bis zu dem Brechungsgesetze selbst zurückgegangen, indem sich dieses also umgestalten lässt, dass aus seiner neuen Form nicht nur der Hauptsatz von dioptrischen Bildern als unmittelbare Folge entspringt, sondern auch die zwischen einer Reihe von Objecten und der zugehörigen Reihe von Bildern stattfindende collineare Verwandtschaft und der Nutzen augenfällig wird, der den dioptrischen Grundlehren überhaupt aus dieser Verwandtschaft erwachsen dürfte.

Uebrigens habe ich im Vorliegenden den Gegenstand ungleich allgemeiner, als in jenen früheren Arbeiten, behandelt. Denn während ich dort bloss Linsensysteme in Untersuchung nahm und die Dicken der Linsen verschwindend klein setzte, habe ich hier zuerst die Entstehung der Bilder aus einer Reihe von Objecten bei einem System in kugelförmigen Flächen an einander grenzender Mittel überhaupt betrachtet, und bin dann erst zu dem specielleren Falle, in welchem die Mittel abwechselnd Luft und Glas sind, d. i. zu einem Systeme von Linsengläsern von beliebiger Dicke, übergegangen. Die bei meinen früheren Untersuchungen erhaltenen Resultate sind durch \NFolio{MB4}{544}diese allgemeinere Auffassung der Sache im Ganzen nicht geändert worden, was sich auch schon aus den im Jahre 1841 von \Sp{Gauss} (\emph{Dioptrische Untersuchungen}) und \Sp{Bessel} (\emph{Astron. Nachr.} 18. Bd. S. 97) über denselben Gegenstand erschienenen trefflichen Arbeiten vorhersehen liess.

\ShortRule
\SecKey{12-s1}§. 1. Beim Uebergange eines Lichtstrahls aus einem durchsichtigen Mittel in ein anderes heisse \(p\) der einfallende Strahl, \(E\) der Einfallspunkt, \(c\) das Einfallsloth, \(p_1\) der gebrochene Strahl, so liegen die drei sich in \(E\) schneidenden Geraden \(c\), \(p\), \(p_1\) in einer Ebene, der \Sp{Brechungsebene}, und es ist nach beliebiger Annahme des positiven Sinnes der Drehung in dieser Ebene und der positiven Richtung von \(c\), wenn nur die positiven Richtungen von \(p\) und \(p_1\) übereinstimmend mit der Richtung des Lichts (oder beide ihr entgegengesetzt) genommen werden, und wenn \(m:1\) das Brechungsverhältniss bezeichnet:
\[\EqKey{or-eq-1975-1}\sin pc:\sin p_1c=m:1.\tag{1}\]

Werde noch in der Brechungsebene willkürlich eine nicht durch \(E\) gehende Gerade \(a\) gezogen, welche die \(c\), \(p\), \(p_1\) resp. in \(C\), \(P\), \(P_1\) schneide, so sind in dem Dreiecke, welches die Geraden
\[\begin{array}{l}p, a, c\text{ bilden, die gegenüberstehenden Ecken }C, E, P,\\ p_1, a, c\quad\text{-}\quad\text{-}\quad\text{-}\quad\text{-}\quad\text{-}\quad C, E, P_1,\end{array}\]
und es ist daher, nach willkürlicher Annahme der positiven Richtung von \(a\), auch den Zeichen nach
\[\frac{\sin pc}{\sin ca}=\frac{CP}{PE}\text{ und }\frac{\sin p_1c}{\sin ca}=\frac{CP_1}{P_1E},\]
woraus in Verbindung mit \Go{or-eq-1975-1}{(1)}
\[\EqKey{or-eq-1976-2}\frac{CP}{PE}:\frac{CP_1}{P_1E}=m:1\tag{2}\] \NFolio{MB4}{545}folgt, --- eine Proportion, welche, eben so wie \Go{or-eq-1975-1}{(1)}, als Ausdruck des \Sp{Brechungsgesetzes} angesehen werden kann.\Fn{Legt man die Gerade \(a\) in der Brechungsebene parallel mit \(c\), so rückt \(C\) in die Unendlichkeit, das Verhältniss \(CP:CP_1\) wird \(=1:1\), und \Go{or-eq-1976-2}{(2)} reducirt sich auf \[P_1E:PE=m:1,\] welches die von \Sp{Snellius} für das Brechungsgesetz gefundene Form ist.}

\Figs{\OneFig{MB4_544.unnumbered}{}}
\SecKey{12-s2}§. 2. Ziehen wir nun lediglich den Fall in Betracht, wenn \(\sin pc\), mithin auch \(\sin p_1c\), sehr klein ist, legen die willkürliche Gerade \(a\) so, dass auch \(\sin ca\) sehr klein wird, und nehmen, wie es dann am natürlichsten ist, die positiven Richtungen von \(a\) und \(c\) also an, dass sie mit der Richtung des Lichtes selbst, nicht mit der entgegengesetzten Richtung, sehr nahe übereinstimmen, so sind, wenn der Fusspunkt des von \(E\) auf \(a\) gefällten Perpendikels \(D\) heisst, die Linien \(PE\), \(P_1E\), \(CE\) von resp. \(PD\), \(P_1D\), \(CD\) nur um Grössen der zweiten Ordnung verschieden, und man kann mit Vernachlässigung derselben, statt \Go{or-eq-1976-2}{(2)}
\[\EqKey{or-eq-1978-3}\frac{CP}{PD}:\frac{CP_1}{P_1D}=m:1\tag{3}\]
schreiben.

\SecKey{12-s3}§. 3. Die Proportion \Go{or-eq-1978-3}{(3)} wird uns als Basis zu allen folgenden Untersuchungen dienen. Zunächst fliesst aus ihr, dass mit den Punkten \(P\), \(C\), \(D\) der Geraden \(a\) auch der Punkt \(P_1\) derselben gegeben ist, und dass daher, so lange erstere drei ihre Oerter behalten, auch letzterer an seinem Orte bleibt. Alle durch \(P\) gehenden und mit \(a\) sehr kleine Winkel bildenden Strahlen werden folglich nach ihrer Brechung die Gerade \(a\) in \(P_1\) treffen, dafern nur für jeden dieser Strahlen das Einfallsloth durch \(C\) geht, und der Abstand des Einfallspunktes von \(C\) stets gleich \(CE=CD\) ist, dafern also die Normale jedes Flächenelements, an welchem ein Strahl gebrochen wird, den Punkt \(C\) trifft, und jedes dieser Elemente von \(C\) um \(CD\) entfernt ist, d. h. dafern alle diese Elemente einer Kugelfläche angehören, deren Mittelpunkt \(C\), und deren Halbmesser \(CD\) ist.

\emph{Beim Uebergange des Lichtes aus einem durchsichtigen Mittel in ein anderes wird demnach, wenn die gemeinsame Grenze beider Mittel ein Stück einer Kugelfläche ist, ein Strahlenbüschel, dessen Mittelpunkt \(P\), und dessen Strahlen auf die Grenzfläche sehr nahe perpendikular fallen, in einen anderen Büschel verwandelt, dessen Mittelpunkt \(P_1\) mit \(P\) und mit dem Mittelpunkte \(C\) der Kugel in einer Geraden und zwar} \NFolio{MB4}{546}\emph{nach} \Go{or-eq-1978-3}{(3)} \emph{also liegt, dass, wenn diese Gerade die Grenzfläche in \(D\) trifft, das Verhältniss zwischen den Verhältnissen, nach welchen der Abschnitt \(CD\) das eine Mal in \(P\), das andere Mal in \(P_1\) getheilt wird, dem Brechungsverhältnisse gleich ist.}

\SecKey{12-s4}§. 4. Wie es in der Dioptrik gewöhnlich ist, wollen wir den Mittelpunkt des Büschels der einfallenden Strahlen \Sp{Object}, und den Mittelpunkt des Büschels der gebrochenen Strahlen \Sp{Bild} nennen. Hiernach und mit Beibehaltung der vorhin gemachten Voraussetzungen und Bezeichnungen, seien \(P\), \(Q\), \(R\), \(\ldots\) mehrere Objecte, welche mit \(C\) in einer Geraden \(a\) liegen, so liegen in \(a\) auch die Bilder \(P_1\), \(Q_1\), \(R_1\), \(\ldots\) der ersteren, und es verhält sich
\[\frac{CP}{PD}:\frac{CP_1}{P_1D}=\frac{CQ}{QD}:\frac{CQ_1}{Q_1D}=\frac{CR}{RD}:\frac{CR_1}{R_1D}=\text{ etc.}=m:1,\]
folglich auch
\[\frac{CP}{PD}:\frac{CQ}{QD}=\frac{CP_1}{P_1D}:\frac{CQ_1}{Q_1D},\quad \frac{CP}{PD}:\frac{CR}{RD}=\frac{CP_1}{P_1D}:\frac{CR_1}{R_1D},\text{ etc.}\]

Das Verhältniss zwischen den Verhältnissen, nach denen \(CD\) das einemal in \(P_1\), das anderemal in \(Q_1\) geschnitten wird, oder, wie wir der Kürze halber sagen wollen, das \Sp{Doppelverhältniss} zwischen \(C\), \(D\), \(P_1\), \(Q_1\), ist hiernach dem Doppelverhältnisse zwischen \(C\), \(D\), \(P\), \(Q\) gleich, das Doppelverhältniss zwischen \(C\), \(D\), \(P_1\), \(R_1\) dem zwischen \(C\), \(D\), \(P\), \(R\), u. s. w.; oder noch kürzer: die Doppelverhältnisse, welche die drei Punkte \(C\), \(D\), \(P_1\) der Reihe nach mit \(Q_1\), \(R_1\), \(\ldots\) bilden, sind resp. den Doppelverhältnissen von \(C\), \(D\), \(P\) mit \(R\), \(Q\)\Sic{88}, \(\ldots\) gleich.

\SecKey{12-s5}§. 5. Es ist bekannt, dass von vier in einer Ebene liegenden und sich in einem Punkte schneidenden Geraden jede andere Gerade der Ebene nach einem und demselben Doppelverhältnisse geschnitten wird, so dass, wenn von den vier ersteren Geraden eine fünfte in \(F\), \(G\), \(H\), \(I\) und eine sechste resp. in \(F_1\), \(G_1\), \(H_1\), \(I_1\) geschnitten wird, sich
\[\frac{FH}{HG}:\frac{FI}{IG}=\frac{F_1H_1}{H_1G_1}:\frac{F_1I_1}{I_1G_1}\]
verhält.

Eben so bekannt ist auch die Umkehrung dieses Satzes, dass nämlich, wenn zwischen vier Punkten \(F, \ldots I\) einer Geraden und vier Punkten \(F_1, \ldots I_1\) einer anderen Geraden die eben bemerkte Proportion besteht, und man die zwei Geraden in eine solche Lage gegen \NFolio{MB4}{547}einander bringt, dass zwei gleichnamige Punkte, etwa \(F\) und \(F_1\), zusammenfallen, --- dass dann die Geraden \(GG_1\), \(HH_1\), \(II_1\), welche die drei übrigen Paare gleichnamiger Punkte verbinden, sich stets in einem Punkte schneiden.

Hat man daher ein System von \(n\) Punkten \(F\), \(G\), \(H\), \(I\), \(K\), \(\ldots\) in einer Geraden, und entsprechen ihnen die gleichfalls in einer Geraden liegenden \(n\) Punkte \(F_1\), \(G_1\), \(H_1\), \(I_1\), \(K_1\), \(\ldots\) dergestalt, dass die \(n-3\) Doppelverhältnisse gewisser drei Punkte \(F\), \(G\), \(H\) des einen Systems mit jedem der \(n-3\) übrigen Punkte \(I\), \(K\), \(\ldots\) des Systems, den Doppelverhältnissen zwischen den entsprechenden Punkten des anderen Systems der Reihe nach gleich sind: so werden nach letzterem Satze bei solch' einer gegenseitigen Lage der beiden Geraden, bei welcher zwei einander entsprechende Punkte, wie \(F\) und \(F_1\), zusammenfallen, alle die Geraden \(GG_1\), \(HH_1\), \(II_1\), \(KK_1\), \(\ldots\) sich in einem Punkte schneiden; woraus wir mit Anwendung des ersteren Satzes weiter folgern, dass unter den gemachten Voraussetzungen auch jedes andere Doppelverhältniss zwischen vier Punkten des einen Systems, dem Doppelverhältnisse zwischen den entsprechenden Punkten des anderen, z. B. das zwischen \(K\), \(H\), \(I\), \(G\) dem zwischen \(K_1\), \(H_1\), \(I_1\), \(G_1\) gleich ist.

Die gemachten Voraussetzungen haben aber bei den zwei Systemen
\[C, D, P, Q, R, \ldots\text{ und }C, D, P_1, Q_1, R_1, \ldots\]
des vorigen Paragraphen statt; mithin werden z. B. die Doppelverhältnisse zwischen \(D\), \(P_1\), \(Q_1\), \(R_1\), zwischen \(R_1\), \(Q_1\), \(P_1\), \(S_1\), etc. resp. den Doppelverhältnissen zwischen \(D\), \(P\), \(Q\), \(R\), zwischen \(R\), \(Q\), \(P\), \(S\), etc. gleich sein.

\SecKey{12-s6}§. 6. Zwei Systeme von Punkten, deren jedes in einer Geraden enthalten ist, heissen einander \Sp{collinear verwandt}, wenn jedes Doppelverhältniss des einen Systems dem Doppelverhältnisse zwischen den entsprechenden Punkten des anderen gleich ist.

Nach dem eben Erwiesenen stehen daher diese zwei Systeme \(C\), \(D\), \(P\), \(Q\), \(R\), \(\ldots\) und \(C\), \(D\), \(P_1\), \(Q_1\), \(R_1\), \(\ldots\) in dieser Verwandtschaft; d. h.

\emph{Ist von zwei an einander stossenden durchsichtigen Mitteln die gemeinsame Grenze ein Stück einer Kugelfläche, so ist von einer Reihe von Objecten, welche mit dem Mittelpunkte \(C\) der Kugelfläche in einer Geraden \(a\) liegen, die Reihe der Bilder ebenfalls in \(a\) enthalten und mit der Reihe der Objecte collinear verwandt. Dabei sind \(C\) und der Punkt \(D\), in welchem die Grenzfläche von \(a\) getroffen wird, sich selbst} \NFolio{MB4}{548}\emph{entsprechende Punkte, so dass von einem in \(C\) oder in \(D\) befindlichen Objecte das Bild gleichfalls in \(C\) oder in \(D\) ist.}

\SecKey{12-s7}§. 7. Denken wir uns jetzt auf das zweite durchsichtige Mittel unmittelbar ein drittes, auf dieses eben so ein viertes, u. s. w. folgend; die gemeinsame Grenze des zweiten und dritten, die des dritten und vierten, u. s. w. seien eben so, wie die des ersten und zweiten, Stücke von Kugelflächen, und die Mittelpunkte aller dieser Kugelflächen sollen in der Geraden \(a\) liegen, die deshalb die \Sp{Axe der Mittel} genannt werde. Beim Fortgange des Lichts aus dem zweiten Mittel in das dritte vertreten nun die vorigen Bilder \(P_1\), \(Q_1\), \(R_1\), \(\ldots\) die Stelle von Objecten, und es entsteht eine Reihe von Bildern \(P_2\), \(Q_2\), \(R_2\), \(\ldots\), die, weil \(P_1\), \(Q_1\), \(\ldots\) und der Mittelpunkt der zweiten Kugelfläche in \(a\) begriffen sind, ebenfalls in \(a\) liegen und mit der Reihe \(P_1\), \(Q_1\), \(\ldots\) collinear verwandt sein wird. Aus der vorhin gegebenen Definition der Collineationsverwandtschaft zwischen zwei geradlinigen Systemen von Punkten erhellet aber ohne Weiteres, dass zwei solcher Systeme, deren jedes einem und demselben dritten collinear ist, einander selbst collinear sind; und es wird folglich auch die Bilderreihe \(P_2\), \(Q_2\), \(R_2\), \(\ldots\) der Reihe von Objecten \(P\), \(Q\), \(R\), \(\ldots\) collinear sein.

Analoges gilt für den Eintritt des Lichts in jedes der folgenden Mittel, und wir schliessen hiernach:

\emph{Alle die Reihen von Bildern, welche aus einer Reihe in der Axe enthaltener Objecte durch den successiven Uebergang des Lichts aus dem ersten in die folgenden Mittel erzeugt werden, liegen gleichfalls in der Axe und sind mit einander und mit der Reihe der Objecte collinear verwandt.}

\SecKey{12-s8}§. 8. In Bezug auf die Reihe von Objecten und irgend eine der darauf folgenden Bilderreihen heisse der Punkt der Axe, in welchem ein Object sich befinden muss, wenn sein Bild unendlich entfernt liegen soll, der \Sp{Brennpunkt der Objecte}, und der Ort des Bildes von einem in der Axe unendlich entfernten Objecte der \Sp{Brennpunkt der Bilder}. Bezeichnen wir den ersteren Brennpunkt mit \(F\), den letzteren mit \(G\), den unendlich entfernten Punkt der Axe mit \(U\), und sind von irgend zwei anderen in der Axe liegenden Punkten \(P\) und \(Q\), als Objecten, die Bilder in \(P_1\) und \(Q_1\), so sind \(P\) und \(P_1\), \(Q\) und \(Q_1\), \(F\) und \(U\), \(U\) und \(G\) vier Paare einander entsprechender Punkte beider Reihen, und es muss sich wegen der Collineationsverwandtschaft der Reihen und nach der in \Go{or-12-s6}{§. 6} gegebenen Definition dieser Verwandtschaft
\NFolio{MB4}{549}\[\frac{PF}{FQ}:\frac{PU}{UQ}=\frac{P_1U}{UQ_1}:\frac{P_1G}{GQ_1}\]
verhalten. Wegen der unendlichen Entfernung des Punktes \(U\) ist aber
\[\frac{PU}{UQ}=-1\text{ und }\frac{P_1U}{UQ_1}=-1,\]
folglich
\[FQ.GQ_1=PF.P_1G=FP.GP_1.\]

\emph{Das Product aus dem Abstande eines Objects \(P\) vom Brennpunkte \(F\) der Objecte in den Abstand seines Bildes \(P_1\) vom Brennpunkte \(G\) der Bilder ist demnach von einem Objecte \(P\) zum anderen \(Q\) von constanter Grösse.}

Werde diese Grösse, die, wie die Folge lehren wird, stets negativ ist, mit \(-f^{2}\) bezeichnet, und \(f^{2}\) das \Sp{Quadrat der Brennweite} genannt. Wir haben hiernach die Gleichung
\[\EqKey{or-eq-1995-4}PF.GP_1=f^{2},\tag{4}\]
wodurch, wenn in Bezug auf die Reihe der Objecte und irgend eine der Bilderreihen die beiden Brennpunkte und das Quadrat der Brennweite, oder \Sp{die drei Elemente des Reihenpaares}, wie wir diese drei Stücke im Folgenden nennen wollen, gegeben sind, für jeden Ort \(P\) eines Objects in der Axe der Ort \(P_1\) seines Bildes gefunden werden kann.

Auch gilt dieselbe Gleichung in Bezug auf irgend zwei Bilderreihen, indem sich die Bilder der früheren Reihe als die Objecte für die Bilder der späteren betrachten lassen.

\SecKey{12-s9}§. 9. Bei nur einmaliger Brechung, d. i. für zwei unmittelbar auf einander folgende Reihen, ist die Bestimmung ihrer drei Elemente sehr einfach. Denn die alsdann statthabende Proportion \Go{or-eq-1978-3}{(3)} wird, wenn wir darin für \(P\) und \(P_1\) das eine Mal \(F\) und \(U\), das andere Mal \(U\) und \(G\) setzen, und weil
\[CU:UD=-1\]
ist:
\[\frac{CF}{FD}=-m\text{ und }\frac{GD}{CG}=-m,\]
mithin
\[\frac{CD}{FD}=\frac{CF+FD}{FD}=1-m\text{ und }\frac{CD}{CG}=\frac{CG+GD}{CG}=1-m,\]
folglich
\NFolio{MB4}{550}\[\EqKey{or-eq-1997-5}FD=-\frac{1}{m-1}.CD,\quad GD=\frac{m}{m-1}.CD,\tag{5}\]
wodurch die Lage der beiden Brennpunkte gegen \(D\), und
\[\EqKey{or-eq-1997-6}CF=\frac{m}{m-1}.CD,\quad CG=-\frac{1}{m-1}.CD,\tag{6}\]
wodurch die Lage derselben gegen \(C\) bestimmt wird.

Auch folgen hieraus noch
\[FD=CG\text{ und }CF=GD,\tag{7}\]
zwei identische Gleichungen, indem jede derselben ausdrückt, dass die zwei Abschnitte \(FG\) und \(DC\) einen gemeinschaftlichen Mittelpunkt haben. Uebrigens ist, wie man leicht findet, das Verhältniss dieser Abschnitte
\[FG:DC=m+1:m-1.\tag{8}\]

Weil endlich in \(C\), so wie in \(D\), Object und Bild zusammenfallen (\Go{or-12-s6}{§. 6}), so ist nach \Go{or-eq-1995-4}{(4)}
\[CF.GC=f^{2},\]
und wenn man hierin für \(CF\) und \(GC\), oder \(-CG\), ihre Werthe aus \Go{or-eq-1997-6}{(6)} substituirt:
\[\EqKey{or-eq-1999-9}f^{2}=\frac{m}{(m-1)^{2}}CD^{2},\tag{9}\]
wodurch das Quadrat der Brennweite gefunden ist.

\SecKey{12-s10}§. 10. Hat man auf solche Weise für je zwei nächstfolgende Reihen die drei Elemente bestimmt, so kann man für irgend einen Punkt \(P\) der Axe als Object, die successiven Bilder \(P_1\), \(P_2\), \(\ldots\) desselben successive durch die Gleichungen
\[\EqKey{or-eq-2000-10}PF_1.G_1P_1=f_1^{2},\tag{10}\]
\[\EqKey{or-eq-2000-11}P_1F_2.G_2P_2=f_2^{2},\quad P_2F_3.G_3P_3=f_3^{2},\tag{11}\]
u. s. w. finden, worin, wenn jetzt und im Folgenden um der Kürze willen die Reihe von Objecten mit \(\varrho\), die erste Bilderreihe mit \(\varrho_1\), die zweite mit \(\varrho_2\), u. s. w. bezeichnet wird, \(F_1\), \(G_1\), \(f_1^{2}\) die drei Elemente in Bezug auf die Reihen \(\varrho\) und \(\varrho_1\); \(F_2\), \(G_2\), \(f_2^{2}\) die drei Elemente in Bezug auf \(\varrho_1\) und \(\varrho_2\); u. s. w. bedeuten.

\NFolio{MB4}{551}In dem Falle, wenn von einer grösseren Anzahl von Objecten die Bilder einer späteren Reihe, als der ersten, es sei zunächst von \(\varrho_2\), gefunden werden sollen, wird es vortheilhafter sein, vorher in Bezug auf die Reihe von Objecten und die spätere Bilderreihe (\(\varrho_2\)) die drei Elemente, welche man \(F\), \(G\), \(f^{2}\) setze, zu ermitteln. Denn alsdann wird von jedem Objecte \(P\) sein zweites Bild \(P_2\) unmittelbar durch die Gleichung
\[\EqKey{or-eq-2001-12}PF.GP_2=f^{2}\tag{12}\]
erhalten. Die drei neuen Elemente \(F\), \(G\), \(f^{2}\) aber ergeben sich aus den als berechnet vorausgesetzten früheren \(F_1\), \(G_1\), \(f_1^{2}\) und \(F_2\), \(G_2\), \(f_2^{2}\) durch folgende einfache Betrachtung.

Angenommen, dass \(P_2\) unendlich entfernt liegt, coincidirt \(P\) wegen \Go{or-eq-2001-12}{(12)} mit \(F\), und \(P_1\) wegen \Go{or-eq-2000-11}{(11)} mit \(F_2\). Es sind folglich \(F\) und \(F_2\) zwei zusammengehörige Oerter von \(P\) und \(P_1\), und daher wegen \Go{or-eq-2000-10}{(10)}:
\[\EqKey{or-eq-2002-13}FF_1.G_1F_2=f_1^{2}.\tag{13}\]

Eben so erhellet aus \Go{or-eq-2000-10}{(10)} und \Go{or-eq-2001-12}{(12)}, indem man \(P\) unendlich entfernt sein lässt, dass \(G_1\) und \(G\) zwei zusammengehörige Oerter von \(P_1\) und \(P_2\) sind, und dass mithin wegen \Go{or-eq-2000-11}{(11)}
\[\EqKey{or-eq-2003-14}G_1F_2.G_2G=f_2^{2}\tag{14}\]
ist.

Liegt ferner \(P_1\) unendlich entfernt, so coincidiren \(P\) mit \(F_1\) und \(P_2\) mit \(G_2\), wie man aus \Go{or-eq-2000-10}{(10)} und \Go{or-eq-2000-11}{(11)} ersieht, und es ist folglich wegen \Go{or-eq-2001-12}{(12)}
\[\EqKey{or-eq-2004-15}F_1F.GG_2=f^{2}.\tag{15}\]
Endlich fliesst aus \Go{or-eq-2002-13}{(13)}, \Go{or-eq-2003-14}{(14)} und \Go{or-eq-2004-15}{(15)} in Verbindung
\[\EqKey{or-eq-2004-16}(G_1F_2)^{2}.f^{2}=f_1^{2}f_2^{2}.\tag{16}\]

Hiermit aber ist unsere Aufgabe gelöst; denn mittelst \Go{or-eq-2002-13}{(13)}, \Go{or-eq-2003-14}{(14)} und \Go{or-eq-2004-16}{(16)} werden die gesuchten Elemente \(F\), \(G\) und \(f^{2}\) für \(\varrho\) und \(\varrho_2\) aus den als gegeben angenommenen Elementen für \(\varrho\) und \(\varrho_1\) und für \(\varrho_1\) und \(\varrho_2\) bestimmt.

Auf ähnliche Art lassen sich nun auch die Elemente für \(\varrho\) in Verbindung mit \(\varrho_3\), oder \(\varrho_4\), etc. finden. Denn die Gleichungen \Go{or-eq-2000-10}{(10)}, \Go{or-eq-2000-11}{(11)}, \Go{or-eq-2001-12}{(12)}, von welchen wir bei der vorigen Betrachtung ausgingen, sind zufolge des über die Gleichung \Go{or-eq-1995-4}{(4)} Bemerkten auch dann noch gültig, wenn \(P\), \(P_1\), \(P_2\) zu irgend drei verschiedenen Reihen gehören, und zwar \(P_1\), als Bild von \(P\), zu einer späteren als \(P\), und \(P_2\), als Bild von \(P_1\), zu einer noch späteren, und wenn demgemäss \NFolio{MB4}{552}die Elemente \(F_1\), \(G_1\), \(f_1^{2}\) auf die erste und zweite dieser drei Reihen, die Elemente \(F_2\), \(G_2\), \(f_2^{2}\) auf die zweite und dritte, und die Elemente \(F\), \(G\), \(f^{2}\) auf die erste und dritte bezogen werden. Hiernach wird man mit Hülfe derselben Gleichungen \Go{or-eq-2002-13}{(13)}, \Go{or-eq-2003-14}{(14)} und \Go{or-eq-2004-16}{(16)}, nur unter veränderter Bedeutung ihrer Buchstaben, aus den vorhin bestimmten Elementen für \(\varrho\) und \(\varrho_2\), und aus den als berechnet vorausgesetzten Elementen für \(\varrho_2\) und \(\varrho_3\) die Elemente für \(\varrho\) und \(\varrho_3\), u. s. w. bestimmen können.

\Sp{Zusätze}. \emph{a}) Dass, wenn \(F\), \(G\) die beiden Brennpunkte irgend eines Reihenpaars bezeichnen, das von einem Paare zusammengehöriger Punkte \(P\), \(P_1\) der beiden Reihen zum anderen constante Product \(PF.GP_1\) stets, wie schon in \Go{or-12-s8}{§. 8} vorläufig bemerkt wurde, einen positiven und daher durch ein Quadrat \(f^{2}\) auszudrückenden Werth hat, dies fliesst, wenn die zwei Reihen unmittelbar auf einander folgen, aus \Go{or-eq-1999-9}{(9)}, weil das Brechungsverhältniss \(m:1\) stets positiv ist. Bei zwei nicht unmittelbar auf einander folgenden Reihen erhellet dasselbe aus \Go{or-eq-2004-16}{(16)}, indem man darin \(f_1\) zunächst auf die \(n\)-te und die \((n+1)\)-ste Reihe, \(f_2\) auf die \((n+1)\)-ste und die \((n+2)\)-te, also \(f\) auf die \(n\)-te und die \((n+2)\)-te; sodann \(f_1\) auf die \(n\)-te und die \((n+2)\)-te Reihe, u. s. w. bezieht.

Uebrigens kann man aus dem positiven constanten Werthe von \(PF.GP_1\) noch schliessen:

\emph{Dass, wenn das Object, und damit auch jedes seiner Bilder, wie \(P_1\), in der Axe sich fortbewegt, alle diese Bewegungen nach einerlei Richtung erfolgen, und dass sich die Geschwindigkeiten je zweier dieser Punkte (\(P\) und \(P_1\)) wie die Abstände (\(PF\) und \(GP_1\)) dieser letzteren von den Brennpunkten des Reihenpaares verhalten, welchem sie zugehören.}

\emph{b}) Bei vier oder mehreren auf einander folgenden Reihen kann man aus den Elementen für je zwei nächstfolgende Reihen die Elemente für die erste und die letzte Reihe immer auf verschiedene Arten finden. Ist nämlich die Anzahl der Reihen gleich \(n+1\), so berechne man nach dem Vorigen aus den zwei Ternionen von Elementen für irgend drei nächstfolgende Reihen die drei Elemente in Bezug auf die erste und die dritte dieser Reihen. Hierdurch wird die zweite derselben eliminirt, und man hat nunmehr ein System von nur \(n\) Reihen, in welchem ebenfalls für je zwei nächstfolgende Reihen die Elemente bekannt sind. Dieses System kann man auf gleiche Weise durch Elimination einer der \(n\) Reihen, die erste und die letzte ausgenommen, auf ein System von \(n-1\) Reihen, dieses auf ein System von \(n-2\) Reihen, u. s. w. reduciren, bis nach \(n-1\) \NFolio{MB4}{553}solchen Operationen die Elemente in Bezug auf die erste und die letzte Reihe hervorgehen.\Fn{Auf die Analogie dieses Verfahrens mit demjenigen, mittelst dessen von drei oder mehreren gewichtigen Punkten der Schwerpunkt bestimmt wird, habe ich bereits in \Sp{Crelle's} \emph{Journal}, Bd. VI, S. 240 aufmerksam gemacht. [Siehe oben S. 535.]}

\SecKey{12-s11}§. 11. Die im vorigen Artikel behandelte Aufgabe: aus den Elementen für je zwei nächstfolgende Reihen die Elemente \(F\), \(G\), \(f^{2}\) für die erste und die letzte aller Reihen zu finden, lässt sich auch leicht mit Hülfe von Kettenbrüchen lösen. Setzt man nämlich die als bekannt anzusehenden Abschnitte der Axe
\[\EqKey{or-eq-2011-17}G_1F_2=g_1,\quad G_2F_3=g_2,\quad \text{etc.},\tag{17}\]
so ist auch
\[G_1P_1+P_1F_2=g_1,\quad G_2P_2+P_2F_3=g_2,\quad \text{etc.}\]
und es kommt, wenn man mittelst dieser Gleichungen und der Gleichungen \Go{or-eq-2000-10}{(10)}, \Go{or-eq-2000-11}{(11)}, etc. nach und nach \(G_1P_1\), \(P_1F_2\), \(P_2G_2\), \(P_2F_3\), etc. eliminirt und sich beispielsweise auf vier Bilderreihen beschränkt:
\[\EqKey{or-eq-2011-18}\begin{aligned}PF_1&=\frac{f_1^{2}}{g_1-P_1F_2}=\frac{f_1^{2}}{g_1-}\frac{f_2^{2}}{g_2-P_2F_3}\\&=\frac{f_1^{2}}{g_1-}\frac{f_2^{2}}{g_2-}\frac{f_3^{2}}{g_3-P_3F_4}\\&=\frac{f_1^{2}}{g_1-}\frac{f_2^{2}}{g_2-}\frac{f_3^{2}}{g_3-}\frac{f_4^{2}}{G_4P_4};\end{aligned}\tag{18}\]
und eben so, wenn man dieselbe Elimination in umgekehrter Ordnung ausführt:
\[\EqKey{or-eq-2011-19}G_4P_4=\frac{f_4^{2}}{g_3-}\frac{f_3^{2}}{g_2-}\frac{f_2^{2}}{g_1-}\frac{f_1^{2}}{PF_1}.\tag{19}\]

Diesen zwei Gleichungen zufolge und gemäss der Definition von \(F\) und \(G\), als den Oertern von \(P\) und \(P_4\), wenn das eine Mal \(P_4\) und das andere Mal \(P\) unendlich entfernt angenommen wird, ist aber
\[\EqKey{or-eq-2012-20}FF_1=\frac{f_1^{2}}{g_1-}\frac{f_2^{2}}{g_2-}\frac{f_3^{2}}{g_3},\tag{20}\]
\[\EqKey{or-eq-2012-21}G_4G=\frac{f_4^{2}}{g_3-}\frac{f_3^{2}}{g_2-}\frac{f_2^{2}}{g_1},\tag{21}\]
wodurch die Oerter von \(F\) und \(G\) bestimmt sind.

Mit ihnen findet sich dann \(f^{2}\) durch die Gleichung
\NFolio{MB4}{554}\[f^{2}=PF.GP_4,\]
wenn man darin für \(P\) und \(P_4\) irgend zwei nach \Go{or-eq-2011-18}{(18)} oder \Go{or-eq-2011-19}{(19)} zusammengehörige Oerter dieser Punkte setzt. Auch kann man den einen dieser Punkte, etwa \(P_4\), eliminiren und erhält auf solche Weise \(f^{2}\) durch die übrigen Elemente und den ganz willkürlich zu bestimmenden Punkt \(P\) allein ausgedrückt. In der That ist
\[PF.GP_4=(PF_1-FF_1)(G_4P_4-G_4G),\]
und damit, wenn man für \(G_4P_4\), \(FF_1\), \(G_4G\) ihre Werthe aus \Go{or-eq-2011-19}{(19)}, \Go{or-eq-2012-20}{(20)}, \Go{or-eq-2012-21}{(21)} setzt und \(x\) statt \(PF_1\) schreibt:
\[\EqKey{or-eq-2013-22}\begin{gathered}f^{2}=\\=\left(x-\frac{f_1^{2}}{g_1-}\frac{f_2^{2}}{g_2-}\frac{f_3^{2}}{g_3}\right)\left(\frac{f_4^{2}}{g_3-}\frac{f_3^{2}}{g_2-}\frac{f_2^{2}}{g_1-}\frac{f_1^{2}}{x}-\frac{f_4^{2}}{g_3-}\frac{f_3^{2}}{g_2-}\frac{f_2^{2}}{g_1}\right),\end{gathered}\tag{22}\]
ein von \(x\) unabhängiger Ausdruck für \(f^{2}\), der überdies, wie sich aus \Go{or-eq-2004-16}{(16)} schliessen lässt, von quadratischer Form sein muss. Auch kann man aus \Go{or-eq-2004-16}{(16)} geradezu noch einen anderen ungleich einfacheren und für die numerische Rechnung geschickteren Ausdruck für \(f^{2}\) ableiten. Denn hiernach ist, wenn man die Elemente der Reihenpaare, zu denen \(P\) und \(P_2\), \(P\) und \(P_3\), \(P\) und \(P_4\) gehören, resp. mit \(F''\), \(G''\), \(f''^{2}\); \(F'''\), \(\ldots\); \(F''''\), \(\ldots\) bezeichnet und die Vorzeichen einstweilen nicht berücksichtigt:
\[f''=\frac{f_1f_2}{G_1F_2},\quad f'''=\frac{f''f_3}{G''F_3},\quad f''''=\frac{f'''f_4}{G'''F_4};\]
folglich
\[f''''=\frac{f_1\cdot f_2\cdot f_3\cdot f_4}{G_1F_2.G''F_3.G'''F_4}.\]

Man hat ferner nach \Go{or-eq-2011-17}{(17)} \(G_1F_2=g_1\), und nach \Go{or-eq-2012-21}{(21)}
\[G''F_3=G_2F_3-G_2G''=g_2-\frac{f_2^{2}}{g_1},\]
\[G'''F_4=G_3F_4-G_3G'''=g_3-\frac{f_3^{2}}{g_2-}\frac{f_2^{2}}{g_1},\]
und es wird daher, wenn man noch zur Abkürzung
\[\EqKey{or-eq-2014-23}g_2-\frac{f_2^{2}}{g_1}=h_2,\quad g_3-\frac{f_3^{2}}{h_2}=h_3\tag{23}\]
setzt:
\[\EqKey{or-eq-2014-24}f''''=\frac{f_1f_2f_3f_4}{g_1h_2h_3},\tag{24}\] \NFolio{MB4}{555}eine Gleichung, die, nachdem sie noch zum Quadrat erhoben, mit der obigen \Go{or-eq-2013-22}{(22)} für \(f^{2}\), wie eine weitere Rechnung zeigt, identisch ist.

Man sieht übrigens von selbst, wie die jetzt für fünf auf einander folgende Reihen entwickelten Formeln für jede grössere oder geringere Anzahl von Reihen umzugestalten sind, und dass sie auch dann gelten müssen, wenn die Reihen, statt unmittelbar auf einander zu folgen, irgend beliebige sind, nur dass man sie stets in der Folge zu nehmen hat, in welcher sie nach einander sich bilden.

\SecKey{12-s12}§. 12. Suchen wir jetzt noch die Oerter der successiven Bilder \(p_1\), \(p_2\), \(\ldots\) für ein Object \(p\) zu bestimmen, welches \Sp{ausserhalb} der Axe, jedoch derselben sehr nahe liegt, so dass die Strahlen des \(p\), welche nahe perpendikular auf die erste brechende Fläche fallen, auch die folgenden Flächen nahe rechtwinklig treffen.

Heissen, dem Vorigen analog, \(C_1\), \(C_2\), \(\ldots\) die Mittelpunkte der Kugelflächen, von denen die erste, zweite, etc. brechende Fläche Stücke sind, so liegen nach dem Satze des \Go{or-12-s3}{§. 3} \(p\) und \(p_1\) mit \(C_1\), \(p_1\) und \(p_2\) mit \(C_2\), etc. in gerader Linie, also sämmtliche Bilder \(p_1\), \(p_2\), \(\ldots\) in der durch das Object \(p\) und die Axe \(C_1C_2\ldots\) bestimmten Ebene.

Sind ferner von einem Punkte \(P\) der Axe, als Object, \(P_1\), \(P_2\), \(\ldots\) die successiven Bilder, und wird die erste brechende Fläche von \(PC_1\) oder der Axe in \(D_1\) und von \(pC_1\) in \(d_1\) geschnitten, so verhält sich
\[\frac{C_1p}{pd_1}:\frac{C_1p_1}{p_1d_1}=\frac{C_1P}{PD_1}:\frac{C_1P_1}{P_1D_1},\]
indem nach demselben Satze jedes dieser beiden Verhältnisse dem Brechungsverhältnisse beim Uebergange aus dem ersten in das zweite Mittel gleich ist. Nehmen wir hierbei noch an, dass \(P\) eben so weit als \(p\) von der ersten brechenden Fläche entfernt ist und mit \(p\) auf einerlei Seite derselben liegt, dass also \(Pp\) als eine auf der Axe perpendikulare Linie betrachtet werden kann, so sind, wegen \(C_1d_1=C_1D_1\), das erste und das dritte Glied jener Proportion einander gleich; mithin ist auch das zweite gleich dem vierten, woraus umgekehrt folgt, dass \(P_1p_1\) ebenfalls auf der Axe perpendikular ist. \NFolio{MB4}{556}Hieraus aber wird auf gleiche Art weiter geschlossen, dass auch \(P_2p_2\), etc. rechtwinklig auf der Axe stehen.

\Figs{\OneFig{MB4_555.unnumbered}{}}
Um daher die successiven Bilder \(p_1\), \(p_2\), \(\ldots\) des nicht in der Axe begriffenen Objects \(p\) zu finden, bestimme man zuerst von dem Fusspunkte \(P\) des von \(p\) auf die Axe zu fällenden Perpendikels die successiven Bilder \(P_1\), \(P_2\), \(\ldots\), und errichte in diesen Punkten in der durch \(p\) und die Axe zu legenden Ebene Perpendikel auf der Axe. Der Durchschnitt des ersten dieser Perpendikel mit der Geraden \(pC_1\) giebt alsdann den Punkt \(p_1\), der Durchschnitt des zweiten mit \(p_1C_2\) giebt \(p_2\), der Durchschnitt des dritten mit \(p_2C_3\) giebt \(p_3\), u. s. w.

\SecKey{12-s13}§. 13. Der eben bemerkten Construction gemäss wollen wir noch die Verhältnisse, in denen die kleinen Linien \(P_1p_1\), \(P_2p_2\), etc. zu \(Pp\) stehen, durch den Ort von \(P\) und die Constanten, durch welche das System der brechenden Mittel bestimmt wird, auszudrücken suchen.

Indem wir diese Linien, von denen die ersteren als die successiven Bilder der letzteren Linie \(Pp\) zu betrachten sind, resp. mit \(x_1\), \(x_2\), etc. und \(x\) bezeichnen, verhält sich nach jener Construction:
\[x:x_1=C_1P:C_1P_1,\]
und dieses auch den Zeichen nach. Je nachdem nämlich die Richtungen von \(C_1P\) und \(C_1P_1\) einerlei, oder einander entgegengesetzt sind, haben \(x\) und \(x_1\) einerlei, oder verschiedene Zeichen, und es liegen \(p\) und \(p_1\) auf einerlei, oder verschiedenen Seiten der Axe.

Nach \Go{or-eq-2000-10}{(10)} ist aber
\[PF_1.G_1P_1=f_1^{2}=C_1F_1.G_1C_1,\]
weil mit einem in \(C_1\) befindlichen Objecte sein Bild zusammenfällt (\Go{or-12-s6}{§. 6}); folglich
\[\frac{G_1P_1-G_1C_1}{G_1C_1}=\frac{C_1F_1-PF_1}{PF_1},\quad \text{d. i.}\quad \frac{C_1P_1}{G_1C_1}=\frac{C_1P}{PF_1},\]
und daher
\[\EqKey{or-eq-2023-25}x:x_1=PF_1:G_1C_1,\tag{25}\]
und eben so
\[x_1:x_2=P_1F_2:G_2C_2,\tag{\(a\)}\]
\[x_2:x_3=P_2F_3:G_3C_3,\quad \text{u. s. w.}\tag{\(a^{*}\)}\]

\NFolio{MB4}{557}Es folgt ferner aus \Go{or-eq-2000-10}{(10)} und \Go{or-eq-2002-13}{(13)} und mit Anwendung der in \Go{or-12-s11}{§. 11} gebrauchten Bezeichnung:
\[PF_1.G_1P_1=F''F_1.G_1F_2;\]
mithin ist
\[\frac{G_1F_2-G_1P_1}{G_1F_2}=\frac{PF_1-F''F_1}{PF_1},\]
d. i.
\[\frac{P_1F_2}{G_1F_2}=\frac{PF''}{PF_1},\tag{\(b\)}\]
und ähnlicher Weise (vergl. die Bemerkung in \Go{or-12-s10}{§. 10}):
\[\frac{P_2F_3}{G''F_3}=\frac{PF'''}{PF''},\quad \text{etc.}\]
Hiernach giebt die Zusammensetzung der Proportionen \Go{or-eq-2023-25}{(25)} und (\emph{a}):
\[\EqKey{or-eq-2024-25S}x:x_2=PF''.G_1F_2:G_1C_1.G_2C_2;\tag{25*}\]
und wenn man hiermit die Proportion (\emph{a}*) verbindet:
\[\EqKey{or-eq-2024-25SS}x:x_3=PF'''\cdot G_1F_2\cdot G''F_3:G_1C_1\cdot G_2C_2\cdot G_3C_3,\text{ u. s. w.}\tag{25**}\]

\Sp{Zusatz}. Dass, wie diese Proportionen zu erkennen geben, der \emph{Exponent des Verhältnisses zwischen dem Object \(x\) und seinem \(n\)-ten Bilde \(x_n\) dem Abstande \(PF^{(n)}\) des Objects von dem zu der Reihe der Objecte und der \(n\)-ten Bilderreihe gehörigen Brennpunkte der Objecte proportional ist}, dies kann man auch aus folgender einfacher Betrachtung schliessen. --- Durch zwei beliebige Punkte \(P\) und \(Q\) der Axe lege man zwei in einer Ebene enthaltene und die Axe rechtwinklig schneidende Gerade und durch \(F^{(n)}\) in derselben Ebene und unter einem sehr kleinen Winkel mit der Axe eine dritte Gerade \(l\), welche die ersteren beiden resp. in \(p\) und \(q\) schneide. Hiernach verhält sich
\[Pp:Qq=PF^{(n)}:QF^{(n)}.\]

Nun wird ein Lichtstrahl, welcher, im ersten Mittel befindlich, mit \(l\) zusammenfällt und daher die Punkte \(p\), \(q\) und \(F^{(n)}\) trifft, nach \(n\) Brechungen durch die \(n\)-ten Bilder dieser Punkte, d. i. durch \(p_n\), \(q_n\) und den unendlich entfernten Punkt der Axe gehen. Mithin sind \(p_n\) und \(q_n\) gleich weit von der Axe entfernt, und man kann folglich statt voriger Proportion auch schreiben
\[\frac{Pp}{P_np_n}:\frac{Qq}{Q_nq_n}=PF^{(n)}:QF^{(n)}.\]

\NFolio{MB4}{558}Hierdurch aber, und wenn man noch bemerkt, dass das Verhältniss des Objects \(Pp\) zu seinem \(n\)-ten Bilde \(P_np_n\) bloss von seinem Orte \(P\) in der Axe, nicht aber von seiner Grösse \(Pp\) abhängt, ist die Proportionalität dieses Verhältnisses mit \(PF^{(n)}\) dargethan.

\SecKey{12-s14}§. 14. Die in \Go{or-12-s13}{§. 13} entwickelten Werthe der Verhältnisse von \(x\) zu \(x_1\), \(x_2\), etc. lassen sich durch Einführung der Brennweiten noch sehr vereinfachen. Zu dem Ende muss aber vorher eine, an sich willkürliche, Bestimmung über die Vorzeichen der Brennweiten gemacht werden, da im Bisherigen stets nur die Quadrate der Brennweiten in Rechnung kamen.

Werde demnach in Bezug auf zwei nächstfolgende Reihen, der Formel \Go{or-eq-1999-9}{(9)} gemäss, und indem man unter \(\sqrt{m}\) die \Sp{positive} Quadratwurzel aus \(m\) versteht, die Brennweite
\[=\frac{\sqrt{m}}{m-1}DC=-\frac{\sqrt{m}}{m-1}CD\]
gesetzt.

Sei ferner, nach \Go{or-eq-2004-16}{(16)}, bei drei Reihen, von denen die dritte unmittelbar auf die zweite folgt, und die erste, sei es unmittelbar, oder nicht, der zweiten vorangeht, die Brennweite in Bezug auf die erste und die dritte Reihe:
\[=\frac{f_1\cdot f_2}{F_2G_1}=-\frac{f_1\cdot f_2}{G_1F_2}.\]

Hiernach und mit Rücksicht auf \Go{or-eq-1997-6}{(6)} ist
\[\begin{gathered}G_1C_1=\frac{1}{m_1-1}C_1D_1=-\frac{1}{\sqrt{m_1}}f_1,\\G_2C_2=-\frac{1}{\sqrt{m_2}}f_2,\quad G_3C_3=-\frac{1}{\sqrt{m_3}}f_3,\quad \text{etc.}\\G_1F_2=-\frac{f_1\cdot f_2}{f''},\quad G''F_3=-\frac{f''\cdot f_3}{f'''},\quad \text{etc.}\end{gathered}\]
(vgl. \Go{or-12-s11}{§. 11}), wodurch, nachdem vorher die positive Richtung der Axe festgesetzt worden, die Vorzeichen der Abschnitte \(G_1C_1\), \(\ldots\) \(G_1F_2\), \(\ldots\) der Axe, und damit die der Brennweiten \(f_1\), \(\ldots\) \(f''\), \(\ldots\) bestimmt sind.

Hiermit, und wenn man noch um der Kürze willen
\[\frac{1}{\sqrt{m_1}}=\mu_1,\quad \frac{1}{\sqrt{m_2}}=\mu_2,\text{ etc.}\tag{26}\]
setzt, reduciren sich die Proportionen \Go{or-eq-2023-25}{(25)}, \Go{or-eq-2024-25S}{(25*)}, \Go{or-eq-2024-25SS}{(25**)} auf
\NFolio{MB4}{559}\[\begin{gathered}x:x_1=F_1P:\mu_1f_1,\quad x:x_2=F''P:\mu_1\mu_2f'',\\x:x_3=F'''P:\mu_1\mu_2\mu_3f''',\end{gathered}\]
und man hat allgemein:
\[\EqKey{or-eq-2032-27}x:x_n=F^{(n)}P:\mu_1\mu_2\ldots\mu_nf^{(n)},\tag{27}\]
eine zufolge der gemachten Bestimmungen auch hinsichtlich der Vorzeichen gültige Proportion. Es hat nämlich \(x_n\) mit \(x\) einerlei Lage, oder die entgegengesetzte, je nachdem \(F^{(n)}P\) und \(f^{(n)}\) einerlei Zeichen haben, oder nicht.

Weil nach \Go{or-eq-1995-4}{(4)}
\[PF^{(n)}.G^{(n)}P_n=f^{(n)}f^{(n)}\]
ist, so kann man statt \Go{or-eq-2032-27}{(27)} auch schreiben:
\[\EqKey{or-eq-2033-28}x:x_n=f^{(n)}:\mu_1\ldots\mu_n.P_nG^{(n)},\tag{28}\]
so wie
\[\EqKey{or-eq-2033-29}x:x_n=\sqrt{F^{(n)}P}:\mu_1\ldots\mu_n\sqrt{P_nG^{(n)}}.\tag{29}\]

\SecKey{12-s15}§. 15. Es ist ein Grundgesetz der Dioptrik, dass das Brechungsverhältniss \(m:1\) in Bezug auf zwei unmittelbar auf einander folgende durchsichtige Mittel sich in das reciproke \(1:m\) verwandelt, wenn die zwei Mittel in umgekehrter Folge vom Lichte durchgangen werden, und dass daher der gebrochene Weg eines durch zwei oder mehrere Mittel gehenden Strahles zugleich als Weg einem Strahle dienen kann, der die Mittel nach entgegengesetzter Richtung durchgeht.

Wenn daher bei \(n+1\) auf einander folgenden Mitteln von den noch im ersten Mittel befindlichen Strahlen ein Object \(x\) an der Stelle \(P\) der Axe formirt wird, und dadurch im letzten Mittel ein Bild \(x_n\) in \(P_n\) entsteht, so wird, wenn wir das Licht die \(n+1\) Mittel in umgekehrter Folge durchgehend annehmen, von Strahlen, welche, im letzten Mittel befindlich, ein Object \(x_n\) in \(P_n\) erzeugen, nach ihrer Ankunft im ersten Mittel ein Bild \(x\) in \(P\) hervorgebracht werden. Dabei werden die auf die zwei äussersten Mittel oder Reihen sich beziehenden Brennpunkte dieselben geblieben sein, nur mit Vertauschung ihrer Namen, nämlich \(G^{(n)}\) wird jetzt der Brennpunkt der Objecte, und \(F^{(n)}\) der der Bilder sein. Statt der Brechungsverhältnisse aber und der von ihnen abhängigen Zahlen \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_n\) wird man die Reciproken in umgekehrter Folge zu setzen haben. Bezeichnet man daher noch die Brennweite in Bezug auf die jetzige Reihe von Objecten im letzten Mittel und die letzte Bilderreihe im ersten Mittel schlechthin mit \(f\), so wird sich nach \Go{or-eq-2032-27}{(27)} verhalten:
\NFolio{MB4}{560}\[\EqKey{or-eq-2035-27S}x_n:x=G^{(n)}P_n:\frac{1}{\mu_n.\mu_{n-1}\ldots\mu}\Sic{89}\cdot f.\tag{27*}\]

Zunächst folgt hieraus in Verbindung mit \Go{or-eq-2033-28}{(28)}, dass \(f\) mit \(f^{(n)}\) einerlei absoluten Werth hat. Setzen wir ferner, dass das Licht auf seinem Wege vom ersten zum letzten Mittel etwa zuerst durch \(P_n\) und dann durch \(G^{(n)}\) gehe, und dass daher \(P_nG^{(n)}\) seine Richtung ausdrücke, also \(G^{(n)}P_n\) seine Richtung auf dem nachherigen entgegengesetzten Wege, und nehmen wir in dem einen Falle, wie im anderen, die positive Richtung der Axe übereinstimmend mit der des Lichtes an, so sind \(P_nG^{(n)}\) in \Go{or-eq-2033-28}{(28)} und \(G^{(n)}P_n\) in \Go{or-eq-2035-27S}{(27*)} beide positiv, \(f^{(n)}\) und \(f\) haben folglich einerlei Zeichen, und wir schliessen nach diesem Allen:

\emph{Die irgend zwei Mitteln oder Reihen zukommende Brennweite ist nicht allein ihrem absoluten Werthe, sondern auch ihrem Zeichen nach die nämliche, mag das Licht nach der einen oder der anderen Richtung die Mittel durchgehen, dafern nur zur positiven Richtung der Axe stets die Richtung des Lichts (oder stets die entgegengesetzte) genommen wird.}

\SecKey{12-s16}§. 16. Sind \(\varrho\), \(\varrho_1\), \(\varrho_2\) irgend drei Reihen in der Ordnung, in welcher sie nach einander, wenn auch nicht unmittelbar, gebildet werden, bezeichnet man die Bilder dieser drei Reihen und die Elemente für je zwei derselben eben so, wie in \Go{or-12-s10}{§. 10} und \Go{or-12-s11}{§. 11}, wo die drei Reihen unmittelbar auf einander folgten, und bedeuten \(M_1\) und \(M_2\) die Producte aus den Zahlen \(\mu\) in Bezug auf die von \(\varrho\) bis \(\varrho_1\) und von \(\varrho_1\) bis \(\varrho_2\) statthabenden Brechungen, so verhält sich nach \Go{or-eq-2032-27}{(27)}
\[x:x_1=F_1P:M_1.f_1,\quad x_1:x_2=F_2P_1:M_2.f_2\]
und
\[x:x_2=F''P:M_1.M_2.f'',\]
folglich
\[F_1P.F_2P_1:f_1.f_2=F''P:f''.\]

Mit Hülfe der Gleichung (\emph{b}) in \Go{or-12-s13}{§. 13}, welche zufolge ihrer Herleitung für irgend drei nach einander folgende Reihen \(\varrho\), \(\varrho_1\), \(\varrho_2\) gelten muss, reducirt sich aber die letztere Proportion auf
\[F_2G_1:f_1.f_2=1:f'',\]
und wir ersehen hieraus, dass die Gleichung
\[f''=\frac{f_1.f_2}{F_2G_1},\] \NFolio{MB4}{561}mittelst welcher in \Go{or-12-s14}{§. 14} unter der Voraussetzung, dass \(\varrho_2\) unmittelbar auf \(\varrho_1\) folgte, durch die Elemente der Reihenpaare \(\varrho\), \(\varrho_1\) und \(\varrho_1\), \(\varrho_2\) die Brennweite des Reihenpaares \(\varrho\), \(\varrho_2\) nicht bloss ihrem absoluten Werthe, sondern auch ihrem Zeichen nach definirt wurde, auch dann noch besteht, wenn \(\varrho_1\) und \(\varrho_2\) zwei nicht unmittelbar auf einander folgende Reihen sind.

Wir können hieraus weiter folgern, dass die Bemerkung, welche in \Go{or-12-s10}{§. 10} über die verschiedenen Arten hinzugefügt wurde, nach denen aus den Elementen für je zwei nächstfolgende Reihen die Elemente für die erste und die letzte Reihe gefunden werden können, wörtlich auch dann anwendbar ist, wenn als jedesmaliges drittes Element nicht das Quadrat der Brennweite, sondern sie selbst mit dem ihr gehörigen Zeichen genommen wird.

Um dieses noch an dem einfachsten Beispiele, an vier nächstfolgenden Reihen \(\varrho_0\), \(\varrho_1\), \(\varrho_2\), \(\varrho_3\) zu erläutern, so ist, wenn wir leichteren Verständnisses willen die drei Elemente in Bezug auf die Reihen \(\varrho_i\) und \(\varrho_k\) mit \(F_{ik}\), \(G_{ik}\), \(f_{ik}\) bezeichnen, das eine Mal
\[f_{02}=-\frac{f_{01}\cdot f_{12}}{G_{01}F_{12}},\]
und daher
\[f_{03}=-\frac{f_{02}\cdot f_{23}}{G_{02}F_{23}}=\frac{f_{01}\cdot f_{12}\cdot f_{23}}{G_{01}F_{12}.G_{02}F_{23}};\]
das andere Mal
\[f_{13}=-\frac{f_{12}\cdot f_{23}}{G_{12}F_{23}},\]
und daher
\[f_{03}=-\frac{f_{01}\cdot f_{13}}{G_{01}F_{13}}=\frac{f_{01}\cdot f_{12}\cdot f_{23}}{G_{01}F_{13}.G_{12}F_{23}};\]
woraus zugleich noch die Relation zwischen den Brennpunkten bei einem System von vier Reihen
\[G_{01}F_{12}.G_{02}F_{23}=G_{01}F_{13}.G_{12}F_{23}\]
hervorgeht.

\Head{\HeadMark{12-h2042}{Eigenschaften eines Systems von Linsengläsern}Eigenschaften eines Systems von Linsengläsern.}
\SecKey{12-s17}§. 17. In der Praxis kommt fast ausschliesslich nur der Fall in Betracht, dass das erste, dritte, fünfte, etc. Mittel atmosphärische Luft, das zweite, vierte, sechste, etc. aber durchsichtige feste Körper \NFolio{MB4}{562}sind, die man wegen ihrer von zwei Stücken von Kugelflächen begrenzten Form \Sp{Linsen} oder \Sp{Linsengläser} nennt. Weil bei einem solchen Systeme von Mitteln nur diejenigen Bilder wahrgenommen werden können, welche von Objecten der ersten Luftschicht in den folgenden Luftschichten, also im dritten, fünften, etc. Mittel, erzeugt werden, so wollen wir, um die Wirkungen eines solchen Systems zu berechnen, damit anfangen, dass wir das zweite, vierte, etc. Mittel zu eliminiren, d. h. (\Go{or-12-s10}{§. 10}, Zus. \emph{b}) die Elemente für je zwei nächstfolgende Luftschichten, welche im Folgenden die \Sp{Elemente der Linse} selbst heissen, die zwischen den zwei Luftschichten begriffen ist, zu bestimmen suchen. Wir stellen uns daher zunächst die Aufgabe:

\emph{Aus der Form und der Brechungskraft einer Linse die drei Elemente derselben zu finden.}

Seien \(C\) und \(C'\) die Mittelpunkte der Kugelflächen, von denen die vordere und die hintere Fläche der Linse Theile sind; \(D\) und \(D'\) die Durchschnitte der vorderen und der hinteren Fläche mit \(CC'\) oder der Axe der Linse; \(m:1\) und \(m':1=1:m\) die Brechungsverhältnisse beim Uebergange des Lichts aus der Luft in die Linse und aus der Linse in die Luft. Endlich seien die drei Elemente für die vordere Luftschicht und die Linsenmasse gleich \(F\), \(G\), \(f\); für die Linsenmasse und die hintere Luftschicht gleich \(F'\), \(G'\), \(f'\); und die gesuchten für die Linse selbst gleich \(F_1\), \(G_1\), \(f_1\). Nach den Formeln \Go{or-eq-1997-5}{(5)} und nach der Bestimmung in \Go{or-12-s14}{§. 14} ist alsdann:
\[\begin{aligned}FD&=-\frac{1}{m-1}CD,&\quad GD&=\frac{m}{m-1}CD,&\quad f&=-\frac{\sqrt{m}}{m-1}CD,\\F'D'&=-\frac{1}{m'-1}C'D',&\quad G'D'&=\frac{m'}{m'-1}C'D',&\quad f'&=-\frac{\sqrt{m'}}{m'-1}C'D',\\&=\frac{m}{m-1}C'D',&&=-\frac{1}{m-1}C'D',&&=\frac{\sqrt{m}}{m-1}C'D';\end{aligned}\]
und nach \Go{or-eq-2002-13}{(13)}, \Go{or-eq-2003-14}{(14)} und \Go{or-eq-2004-16}{(16)} mit Rücksicht auf \Go{or-12-s14}{§. 14}
\[F_1F.GF'=f^{2},\quad GF'.G'G_1=f'^{2},\quad f_1=\frac{ff'}{F'G}.\]

Hieraus folgt, wenn wir
\[DD'=d,\quad DC=r\text{ und }C'D'=r'\]
setzen, d. h. die Dicke der Linse mit \(d\) und die Krümmungshalbmesser ihrer vorderen und ihrer hinteren Fläche mit \(r\) und \(r'\) bezeichnen und diese Halbmesser positiv nehmen, wenn die Linse \NFolio{MB4}{563}convex-convex ist:
\[\begin{gathered}F'G=F'D'+D'D+DG=\frac{m}{m-1}r'-d+\frac{m}{m-1}r,\\f=\frac{\sqrt{m}}{m-1}r,\quad f'=\frac{\sqrt{m}}{m-1}r',\end{gathered}\]
\[\begin{gathered}F_1D=F_1F+FD=-\frac{f^{2}}{F'G}+\frac{r}{m-1}=\\=\frac{r}{m-1}\cdot\frac{mr'-(m-1)d}{m(r+r')-(m-1)d},\end{gathered}\tag{30}\]
\[\begin{gathered}D'G_1=D'G'+G'G_1=\frac{r'}{m-1}-\frac{f'^{2}}{F'G}=\\=\frac{r'}{m-1}\cdot\frac{mr-(m-1)d}{m(r+r')-(m-1)d},\end{gathered}\tag{31}\]
\[f_1=\frac{m}{m-1}\cdot\frac{rr'}{m(r+r')-(m-1)d}.\tag{32}\]

Hiermit aber sind die Abstände der beiden Brennpunkte \(F_1\) und \(G_1\) von resp. der vorderen und der hinteren Fläche der Linse und die Brennweite \(f_1\), also sämmtliche drei Elemente der Linse, durch die die Form der Linse bestimmenden Linien \(d\), \(r\), \(r'\) und durch das Brechungsverhältniss \(m:1\) ausgedrückt, wie verlangt wurde, gefunden.

\SecKey{12-s18}§. 18. Nachdem auf solche Weise für jede Linse des Systems einzeln die drei Elemente bestimmt worden, hat man, etwa nach den in \Go{or-12-s11}{§. 11} entwickelten Formen\Sic{90} \Go{or-eq-2011-17}{(17)}, \Go{or-eq-2012-20}{(20)}, \Go{or-eq-2012-21}{(21)}, \Go{or-eq-2014-23}{(23)}, \Go{or-eq-2014-24}{(24)}, worin jetzt \(F_1\), \(G_1\), \(f_1\) als die Elemente der ersten Linse; \(F_2\), \(G_2\), \(f_2\) als die der zweiten, u. s. w. zu nehmen sind, die Elemente \(F^{(n)}\), \(G^{(n)}\), \(f^{(n)}\) des ganzen Systems, d. i. die Elemente in Bezug auf die zwei Reihen in der ersten und der letzten Luftschicht, zu berechnen, worauf sich zuletzt für jedes seinem Orte \(P\) und seiner Grösse \(x\) nach gegebene Object der Ort \(P_n\) und die Grösse \(x_n\) des durch das Linsensystem hervorgebrachten Bildes mittelst der Proportionen \Go{or-eq-2032-27}{(27)}, \Go{or-eq-2033-28}{(28)}, \Go{or-eq-2033-29}{(29)}, welche sich gegenwärtig auf
\[\EqKey{or-eq-2048-33}F^{(n)}P:f^{(n)}=f^{(n)}:P_nG^{(n)}=\sqrt{F^{(n)}P}:\sqrt{P_nG^{(n)}}=x:x_n\tag{33}\]
reduciren, bestimmen lassen. Denn weil jetzt das erste, dritte, fünfte, etc. und letzte Mittel Luftschichten, also sämmtlich von gleicher Beschaffenheit \NFolio{MB4}{564}sind, so ist zufolge des in \Go{or-12-s15}{§. 15} gedachten Gesetzes in jenen Proportionen
\[\mu_1\mu_2=1,\quad \mu_3\mu_4=1,\quad \text{etc.},\]
mithin auch das Product
\[\mu_1\mu_2\mu_3\ldots=1,\]
da die Zahl seiner Factoren gleich der Zahl der Brechungen, gleich der doppelten Zahl der Linsen, und daher gerade ist.

\emph{Bei einem Systeme von Linsengläsern ist demnach das Verhältniss des Abstandes des Objects vom Brennpunkte der Objecte zur Brennweite, und das nach} \Go{or-12-s8}{§. 8} \emph{ihm gleiche Verhältniss der Brennweite zum Abstande des Brennpunkts der Bilder vom Bilde, also auch das diesen Verhältnissen gleiche zwischen den Quadratwurzeln aus den zwei genannten Abständen, dem Verhältnisse zwischen den auf der Axe normalen Dimensionen des Objects und des Bildes gleich.}

\Head{\HeadMark{12-h2050}{Von Fernröhren}Von Fernröhren.}
\SecKey{12-s19}§. 19. Eine besondere Betrachtung verdienen noch die Eigenschaften der \Sp{Fernröhre}, d. i. solcher Linsensysteme, bei welchen parallel auf die erste Linse fallende Strahlen von der letzten Linse parallel unter sich wieder ausfahren, und wo daher das Bild eines unendlich entfernten Objects gleichfalls unendlich entfernt liegt. Deshalb und dem Begriffe der Brennpunkte gemäss ist bei einem Fernrohr der eine Brennpunkt, und damit auch der andere, unendlich entfernt; seine Brennweite aber ist unendlich gross, indem nur dann zufolge der Grundformel \Go{or-eq-1995-4}{(4)} beide Brennpunkte unendlich entfernt liegen können.

Da hiernach bei einem Fernrohr die Brennpunkte und Brennweite desselben zur Rechnung nicht tauglich sind, so wollen wir uns seine Linsen in zwei Systeme zunächst auf einander folgender Linsen zerlegt denken, welches, wenn \(n\) die Anzahl aller Linsen ist, auf \(n-1\) verschiedene Arten geschehen kann. Dasjenige der beiden Systeme, welches vom Lichte zuerst durchgangen wird, heisse das \Sp{Objectivsystem}, das andere das \Sp{Ocularsystem}. Unter der Voraussetzung, dass nicht das eine, und damit auch nicht das andere von beiden, ein Fernrohr für sich ist, heissen \(F_1\), \(G_1\), \(f_1\) die Elemente des Objectivsystems und \(F_2\), \(G_2\), \(f_2\) die Elemente des Ocularsystems. Sei ferner das vom Objecte \(P\) durch das erstere System gemachte Bild \(P_1\), und das von \(P_1\) durch das letztere System, also auch das von \(P\) durch das Fernrohr selbst erzeugte Bild \(P_2\), so hat man
\NFolio{MB4}{565}\[PF_1.G_1P_1=f_1^{2},\quad P_1F_2.G_2P_2=f_2^{2},\tag{\(a\)}\]
und es verhält sich nach \Go{or-eq-2048-33}{(33)}, wenn \(x\), \(x_1\), \(x_2\) die auf der Axe normalen Durchmesser von \(P\), \(P_1\), \(P_2\) bedeuten:
\[x:x_1=F_1P:f_1,\quad x_1:x_2=f_2:P_2G_2.\tag{\(b\)}\]

Ist nun \(P\) unendlich entfernt, so fällt \(P_1\) in \(G_1\); und weil alsdann --- nach der Natur des Fernrohrs --- auch \(P_2\) unendlich entfernt liegt, so muss \(P_1\) gleichzeitig in \(F_2\) fallen. Mithin sind \(G_1\) und \(F_2\) zwei coincidirende Punkte, folglich
\[G_1P_1=-P_1F_2,\]
wodurch aus den Gleichungen (\emph{a}) in Verbindung die Proportion
\[\EqKey{or-eq-2053-34}F_1P:G_2P_2=f_1^{2}:f_2^{2}\tag{34}\]
fliesst. Es verhält sich daher auch, wenn \(Q\) und \(Q_2\) zwei andere als Object und Bild zusammengehörige Punkte der Axe sind:
\[\EqKey{or-eq-2053-35}PQ:P_2Q_2=f_1^{2}:f_2^{2}.\tag{35}\]

Die Proportion \Go{or-eq-2053-34}{(34)}, mit den zwei Proportionen (\emph{b}) zusammengesetzt, giebt
\[\EqKey{or-eq-2054-36}x:x_2=-f_1:f_2.\tag{36}\]

Ist das Object \(P\), und daher auch sein Bild \(P_2\), unendlich entfernt, so verhalten sich, wenn \(O\) den Ort des in die Axe hinter die letzte Linse gebrachten Auges bezeichnet, die scheinbaren Durchmesser beider
\[=\frac{x}{OP}:\frac{x_2}{OP_2}\text{ d. i. }=\frac{x}{F_1P}:\frac{x_2}{G_2P_2},\]
weil alsdann \(OF_1\) und \(OG_2\) gegen \(OP\) und \(OP_2\) verschwindend klein sind. Das letztere Verhältniss aber reducirt sich mittelst \Go{or-eq-2053-34}{(34)} und \Go{or-eq-2054-36}{(36)} auf \(-f_2:f_1\).

Die \Sp{Haupteigenschaften eines Fernrohrs} lassen sich hiernach in folgenden Sätzen zusammenfassen:

1) \emph{Wie auch das System von Linsen, welche ein Fernrohr bilden, in ein Objectiv- und ein Ocularsystem zerlegt werden mag, so coincidirt immer der Brennpunkt der Objecte des letzteren mit dem Brennpunkte der Bilder des ersteren Systems.}

2) \emph{Die Brennweiten beider Systeme stehen bei demselben Fernrohre stets in demselben Verhältnisse}, da das dem Quotienten \(-f_1:f_2\) nach \Go{or-eq-2054-36}{(36)} gleiche Verhältniss \(x:x_2\) von der Zerlegung unabhängig ist.

\NFolio{MB4}{566}3) \emph{Das hiernach constante Verhältniss der Brennweite des Objectivsystems zu der Brennweite des Ocularsystems \(=c:1\) gesetzt, sind die in der Axe begriffenen zwei Reihen von Objecten und deren letzten Bildern in dem Verhältnisse \(cc:1\)} \Go{or-eq-2053-35}{(35)} \emph{einander ähnlich und von einerlei Richtung. Dabei fällt das Bild in den Brennpunkt der Bilder eines der Ocularsysteme, wenn das Object im Brennpunkte der Objecte des zugehörigen Objectivsystems ist} \Go{or-eq-2053-34}{(34)}.

4) \emph{Die nach einer auf der Axe normalen Richtung geschätzten wahren Grössen des Objects und des Bildes verhalten sich wie \(-c:1\)} \Go{or-eq-2054-36}{(36)}. \emph{Bei einem Fernrohr ist daher die Grösse des Bildes bloss von der Grösse des Objects, nicht auch von dessen Orte in der Axe abhängig.}

Diese merkwürdige Eigenschaft eines Fernrohrs erklärt sich sehr einfach auch daraus, dass ein auf die erste Linse parallel mit der Axe fallender Strahl von der letzten Linse parallel mit der Axe wieder ausgeht. Denn sind \(p_2\) und \(q_2\) die letzten Bilder zweier ausserhalb der Axe befindlicher Objecte \(p\) und \(q\), so wird ein durch \(p\) und \(q\) zugleich gehender einfallender Strahl nach seiner letzten Brechung die Punkte \(p_2\) und \(q_2\) treffen, und es wird folglich, wenn \(pq\) parallel mit der Axe ist, dasselbe auch \(p_2q_2\) sein. Alsdann ist aber
\[Pp=Qq\text{ und }P_2p_2=Q_2q_2,\]
wo \(P\), \(\ldots\) \(Q_2\) die Fusspunkte der von \(p\), \(\ldots\) \(q_2\) auf die Axe gefällten Perpendikel bedeuten. Wird folglich das Object \(Pp\) parallel mit der Axe von \(P\) nach \(Q\) gerückt, so bewegt sich sein Bild \(P_2p_2\) parallel mit der Axe und ohne seine Grösse zu ändern von \(P_2\) nach \(Q_2\).

Man kann hierbei noch bemerken, dass sich in den zwei Rechtecken \(Pq\) und \(P_2q_2\) die Grundlinien
\[PQ:P_2Q_2=cc:1\]
und die Höhen
\[Pp:P_2p_2=-c:1,\]
also die Grundlinien wie die Quadrate der Höhen verhalten.

5) \emph{Die scheinbaren Grössen des Objects und des Bildes verhalten sich, wenn das eine, und damit auch das andere, unendlich entfernt ist, wie \(-1:c\). Die Constante \(c\) drückt daher zugleich die Vergrösserungszahl des Fernrohrs aus, wenn durch dasselbe ein unendlich fernes Object vergrössert erscheint.}

Im gegentheiligen Falle hat man nur das Fernrohr umzukehren als wodurch sich \(c\) in \(1:c\) und damit die vorherige Verkleinerung in eine eben so vielmalige Vergrösserung verwandelt. Vergl. \Go{or-12-s15}{§. 15}.

\SecKey{12-s20}\NFolio{MB4}{567}§. 20. \Sp{Schlussbemerkungen}. Nach \Go{or-12-s7}{§. 7} ist eine Reihe von Objecten, welche in der Axe liegen, mit jeder der darauf folgenden und gleichfalls in der Axe begriffenen Bilderreihen collinear verwandt. Dieselbe Verwandtschaft erstreckt sich aber auch auf alle ausser der Axe, jedoch ihr sehr nahe liegenden Objecte und deren Bilder, wie schon daraus gefolgert werden kann, dass, wenn drei Objecte in einer gegen die Axe nur wenig geneigten Geraden liegen, ein Lichtstrahl, welcher die Lage dieser Geraden hat, nach seiner ein- oder mehrmaligen Brechung immer auch die drei Bilder jener Objecte in jedem der nachfolgenden Bildersysteme treffen wird, und dass die Collineationsverwandtschaft zweier ebenen oder im Raume überhaupt enthaltenen Systeme von Punkten als darin bestehend sich definiren lässt, dass von je drei Punkten des einen Systems, welche in einer Geraden liegen, die entsprechenden Punkte des anderen gleichfalls in einer Geraden begriffen sind.

Bei der Collineationsverwandtschaft zwischen Objecten und deren Bildern tritt aber noch die aus \Go{or-12-s12}{§. 12} leicht zu erkennende Modification hinzu, dass von einem Systeme von Objecten, welches in einer auf der Axe normalen Ebene begriffen ist, auch jedes entsprechende Bildersystem sich in einer die Axe rechtwinklig schneidenden Ebene befindet, dem ersteren ähnlich ist und eine ähnliche Lage hat, so dass alle die Geraden, welche die als Object und Bild einander entsprechenden Punkte beider Systeme verbinden, sich in einem Punkte, dem Aehnlichkeitspunkte der Systeme, schneiden.

Bei einem Fernrohr findet zwischen den Objecten und deren letzten Bildern eine noch engere Verwandtschaft statt. Denn ausser der vorhin gedachten Aehnlichkeit und ähnlichen Lage zweier einander entsprechender ebener und auf der Axe normaler Systeme, sind hier die in der Axe selbst enthaltenen Reihen von Objecten und deren letzten Bildern einander ähnlich, was übrigens auch daraus erhellet, dass die Collineationsverwandtschaft zweier geradliniger Systeme in Aehnlichkeit übergeht, wenn, wie beim Fernrohr, dem unendlich entfernten Punkte des einen Systems der unendlich entfernte des anderen entspricht. Wegen dieser doppelten Aehnlichkeit aber, das eine Mal nach jeder auf der Axe perpendikularen Richtung, und das andere Mal nach der mit ihr parallelen Richtung, und weil die Exponenten der einen und der anderen Aehnlichkeit (\(-c\) und \(cc\)), im Allgemeinen wenigstens, von einander verschieden sind, besteht zwischen beiden Systemen die schon von \Sp{Euler} bemerkte und von ihm \Sp{Affinität} genannte Verwandtschaft (\emph{Baryc. Calc.} S. 195).\Fn{[Ges. Werke, I. Bd. S. 180.]}

\NFolio{MB4}{568}Als Anhang will ich noch eine auf die Proportionen \Go{or-eq-2048-33}{(33)} sich gründende Construction hinzufügen, mittelst welcher man, wenn bei einem Linsensystem in Bezug auf das System der Objecte und ein System der Bilder die Brennpunkte \(F\) und \(G\) der Objecte und der Bilder und die Brennweite \(f\) gegeben sind, für jedes Object sein Bild finden kann.

In einer durch die Gerade \(FG\) oder die Axe gelegten Ebene errichte man auf der Axe und auf einerlei Seite derselben die Perpendikel
\[FF'=GG'=f,\]
so ist von einem in der Axe gelegenen Objecte \(P\) sein Bild \(P_1\) der Durchschnitt der Axe mit dem von \(G'\) auf \(PF'\) gefällten Perpendikel; oder, was dasselbe sagt: man beschreibe um \(F'G'\) als Durchmesser einen Kreis, und es werden die von irgend einem Punkte \(X\) dieses Kreises nach \(F'\) und \(G'\) gezogenen Geraden die Axe in zusammengehörigen Oertern \(P\) und \(P_1\) treffen. --- Fällt \(P\) in einen der beiden Durchschnitte des Kreises mit der Axe, dafern anders diese Durchschnitte statthaben, so ist \(P_1\) mit \(P\) identisch.

\Figs{\OneFig{MB4_568.unnumbered}{}}
Indem wir ferner \(FG\) positiv, oder negativ nehmen, je nachdem \(FG\), oder \(GF\) die Richtung des Lichtes ist, sei \(H\) einer der beiden Endpunkte des auf \(FG\) perpendikularen Kreisdurchmessers, und zwar der der Axe näher liegende Endpunkt, oder der von ihr entferntere, je nachdem \(FG\) und \(f\) einerlei, oder verschiedene Zeichen haben. Alsdann wird die Gerade \(XH\) der Axe im Aehnlichkeitspunkte \(S\) des durch die Geraden \(XF'\) und \(XG'\) in der Axe bestimmten Objects \(P\) und Bildes \(P_1\) begegnen, so dass, wenn man durch \(P\) und \(P_1\) zwei die Axe rechtwinklig schneidende Ebenen legt, jede durch \(S\) gezogene Gerade diese Ebenen in zwei als Object und Bild zusammengehörigen Punkten \(p\) und \(p_1\) treffen wird.

\selectlanguage{german}\frenchspacing
\UnitStart{13}{No. 13}{13. Geometrische Entwickelung der Eigenschaften unendlich dünner Strahlenbündel (1862)}
\Source{\emph{Leipziger Sitzungsberichte, math.-phys. Classe}~14 (1862). \emph{Gesammelte Werke}~IV (1887), pp.~569--588}
\PaperTitle{\NFolio{MB4}{569}Geometrische Entwickelung der Eigenschaften unendlich dünner Strahlenbündel.}
\Center{[Berichte über die Verhandlungen der K. S. Gesellschaft der Wissenschaften zu Leipzig. Mathem.-physische Classe, Bd. 14, S. 1--16. Sitzung am 15. März 1862.]}
\NFolio{MB4}{571}Herr E. E. \Sp{Kummer} hat im 57. Bande des \emph{Borchardt-Crelleschen Journals} eine durch die Allgemeinheit der Darstellung und durch den Reichthum ihres Inhalts gleich ausgezeichnete Abhandlung über geradlinige Strahlensysteme veröffentlicht. Im Eingange zu derselben bemerkt er, dass zur Behandlung dieses Gegenstandes die Optik den ersten Anstoss gegeben habe, dass man sich deshalb bisher fast nur auf solche Strahlensysteme beschränkt habe, wo alle Strahlen als Normalen einer Fläche auftreten, und dass zuerst \Sp{Hamilton} in seiner im 16. Bande der \emph{Transactions of the Royal Irish Academy} erschienenen Abhandlung, obgleich noch immer von physikalischen Principien ausgehend, die allgemeineren geometrischen Eigenschaften der Strahlensysteme entwickelt habe. Diese von \Sp{Hamilton} gegebene Theorie habe er (Hr. \Sp{Kummer}) in seiner Abhandlung, durch eine neue Begründung, der analytischen Geometrie des Raumes anzueignen und in mehreren wesentlichen Punkten zu vervollständigen gesucht.

Der Calcul, dessen sich \Sp{Kummer} zu diesem Zwecke bedient, ist demjenigen nahe verwandt, welchen \Sp{Gauss} in der Abhandlung \emph{Disquisitiones generales circa superficies curvas} angewendet hat und dürfte hinsichtlich der analytischen Eleganz Nichts zu wünschen übrig lassen. Es scheint mir aber, dass sich der in Rede stehende Gegenstand, ohne dass seiner Allgemeinheit in etwas Abbruch geschieht, um einen guten Theil einfacher und anschaulicher behandeln lasse, wenn man statt des Calculs einige geometrische Betrachtungen zu Hülfe nimmt, und insbesondere von einer rein geometrischen Definition eines unendlich dünnen Strahlenbündels ausgeht. Die Darlegung dieser Betrachtungen und die damit zu bewerkstelligende Entwickelung der Eigenschaften unendlich dünner Strahlenbündel, als mit denen sich der grössere Theil der \Sp{Kummer}'schen Abhandlung beschäftigt, und aus welchen die Eigenschaften ganzer Strahlensysteme ohne weitere Rechnung fliessen, --- \NFolio{MB4}{572}dies bildet den Inhalt des vorliegenden Aufsatzes, welcher daher keine neuen Resultate enthält, sondern nur die Form der Darstellung, einige rein geometrische Folgerungen, und etwa noch die Gleichungen \Go{or-eq-2117-5}{(5)} und \Go{or-eq-2127-6}{(6)} in \Go{or-13-s9}{§. 9} und \Go{or-13-s11}{§. 11} als dem Verfasser gehörig beansprucht.

\SecKey{13-s1}§. 1. Soll ein Strahlensystem den ganzen Raum füllen, und soll dieses nach dem Gesetze der Stetigkeit geschehen, so muss jeder Punkt des Raumes von einem Strahle des Systems, und --- im Allgemeinen wenigstens --- nur von einem, getroffen werden, und es müssen alle Strahlen, welche eine beliebig im Raume gezogene stetige Linie \(p\) treffen, eine durch die Bewegung einer Geraden erzeugte stetige Fläche bilden. Wird diese Fläche von irgend einer anderen Fläche in der Linie \(p_1\) geschnitten, so wird, wenn \(p\) eine in sich zurücklaufende, sich nicht schneidende Linie ist, auch die Linie \(p_1\), ohne sich zu schneiden, in sich zurückkehren, und wenn in diesem Falle alle Sehnen der Linie \(p\) unendlich klein sind, so werden es auch alle Sehnen von \(p_1\) sein. Wir können alsdann die Linien \(p\) und \(p_1\), wegen ihrer unendlichen Kleinheit, als in zwei Ebenen \(\varepsilon\) und \(\varepsilon_1\) begriffen annehmen, und wenn \(e\) und \(e_1\) die von \(p\) und \(p_1\) umschlossenen Elementartheile dieser Ebenen bezeichnen, so wird jeder die Fläche \(e\) treffende Strahl auch die Fläche \(e_1\) schneiden.

Indem wir daher die zwei Durchschnitte eines Strahles mit den Ebenen \(\varepsilon\) und \(\varepsilon_1\) zwei einander entsprechende Punkte von \(\varepsilon\) und \(\varepsilon_1\) nennen, wird jedem Punkte der Curve \(p\) ein Punkt der Curve \(p_1\), jedem Punkte der Fläche \(e\) ein Punkt der Fläche \(e_1\), und jeder \Sp{geradlinigen} Sehne von \(p\) eine \Sp{geradlinige} Sehne von \(p_1\) entsprechen; letzteres deshalb, weil wir uns diese zwei Sehnen als entsprechende Elementartheile zweier in \(\varepsilon\) und \(\varepsilon_1\) begriffenen und einander entsprechenden Linien denken können, von denen, wenn die Krümmung der einen eine endliche ist, auch die andere im Allgemeinen eine endliche Krümmung haben wird. Von je drei in einer Geraden liegenden Punkten der Fläche \(e\) liegen daher auch die drei ihnen in \(e_1\) entsprechenden in einer Geraden, und es entsprechen sich daher die Punkte dieser zwei Flächenelemente nach dem Gesetze der \Sp{Collineation}.

Sie werden sich aber zugleich nach dem Gesetze der engeren Verwandtschaft der \Sp{Affinität} entsprechen, so dass, wenn \(P\), \(Q\), \(R\) drei in einer Geraden enthaltene Punkte des einen Flächenelements sind, die drei ihnen entsprechenden Punkte \(P_1\), \(Q_1\), \(R_1\) des anderen nicht nur ebenfalls in einer Geraden liegen, sondern dass sich auch
\NFolio{MB4}{573}\[P_1Q_1:Q_1R_1=PQ:QR\]
verhält (\emph{Baryc. Calc.} \GoV{I}{or-1.2-s149}{§. 149}, \emph{c}), \GoV{I}{or-f-MB1-183}{Werke Bd. I, S. 183}), --- weil überhaupt, wenn die Punkte einer Ebene zu denen einer anderen Ebene in der Verwandtschaft der Collineation stehen, von je zwei einander entsprechenden Elementartheilen der beiden Ebenen die Punkte des einen Theils und die entsprechenden des anderen immer auch zwei affine Systeme von Punkten sind.

\SecKey{13-s2}§. 2. Der Inbegriff aller derjenigen Strahlen des den ganzen Raum stetig ausfüllenden Systems, welche von der in sich zurücklaufenden Linie \(p\), und damit auch von \(p_1\), umfasst werden, dieses \Sp{unendlich dünne Bündel von Strahlen} ist der Gegenstand der nachfolgenden Untersuchungen. Um uns dieselben möglichst zu erleichtern, wollen wir die zwei Ebenen \(\varepsilon\) und \(\varepsilon_1\), in denen \(p\) und \(p_1\) enthalten sind, einander parallel annehmen; wir wollen ferner das zwischen den Punkten innerhalb \(p\) und denen innerhalb \(p_1\) herrschende Gesetz der Affinität auf die ganzen Ebenen \(\varepsilon\) und \(\varepsilon_1\) ausdehnen, d. h. statt jenes unendlich dünnen Bündels soll das den ganzen Raum erfüllende System in Untersuchung genommen werden, welches hervorgeht, wenn man die obige Relation zwischen den Ternionen \(P\), \(Q\), \(R\) und \(P_1\), \(Q_1\), \(R_1\) in \(\varepsilon\) und \(\varepsilon_1\) nicht bloss in dem Falle bestehend annimmt, wenn die Punkte der einen, und eben so die der anderen Ternion einander unendlich nahe sind, sondern auch dann, wenn diese Punkte in endlichen Entfernungen von einander liegen. Denn es ist von selbst klar, dass alle Eigenschaften eines solchen Systems auch einem unendlich dünnen Bündel zukommen müssen.

Ein Strahlensystem dieser Art ist aber gegeben, wenn nächst den zwei parallelen Ebenen \(\varepsilon\) und \(\varepsilon_1\) die Durchschnitte \(A\), \(B\), \(C\) und \(A_1\), \(B_1\), \(C_1\) derselben mit drei Strahlen des Systems gegeben sind, vorausgesetzt, dass weder die ersteren, noch die letzteren drei Durchschnitte in einer Geraden liegen. Denn um für irgend einen vierten Punkt \(D\) der Ebene \(\varepsilon\) den entsprechenden \(D_1\) in \(\varepsilon_1\), und damit den durch \(D\) zu legenden Strahl \(DD_1\) zu finden, bestimme man den Durchschnitt \(S\) der Geraden \(AD\) und \(BC\), und theile hierauf die Gerade \(B_1C_1\) in \(S_1\) in dem Verhältnisse
\[B_1S_1:S_1C_1=BS:SC,\]
und die Gerade \(A_1S_1\) in \(D_1\) in dem Verhältnisse
\[A_1D_1:D_1S_1=AD:DS,\]
wodurch \(D\Sic{91}\) gefunden ist.

\NFolio{MB4}{574}Es verhalten sich hiernach die Dreiecksflächen
\[ABC:A_1B_1C_1=BCD:B_1C_1D_1,\]
und eben so
\[=CDE:C_1D_1E_1=DEF:D_1E_1F_1,\]
wenn \(E\) und \(E_1\), \(F\) und \(F_1\) noch andere Paare einander entsprechender Punkte in \(\varepsilon\) und \(\varepsilon_1\) sind; und man kann daher das zwischen den Punkten der Ebenen \(\varepsilon\) und \(\varepsilon_1\) stattfinden sollende Gesetz der Affinität auch dadurch ausdrücken, dass je zwei in \(\varepsilon\) und \(\varepsilon_1\) einander entsprechende Dreiecksflächen in einem constanten Verhältnisse zu einander stehen (\emph{Baryc. Calcul}, \GoV{I}{or-1.2-s145}{§. 145}, \GoV{I}{or-f-MB1-179}{Werke Bd. I, S. 179}).

\SecKey{13-s3}§. 3. Eine Haupteigenschaft des jetzt in Betrachtung genommenen Strahlensystems besteht darin, dass von den Strahlen eines solchen auch jede andere mit \(\varepsilon\) und \(\varepsilon_1\) parallele Ebene \(\varepsilon_2\) in einem Systeme von Punkten geschnitten wird, welches den Systemen von Punkten in \(\varepsilon\) und \(\varepsilon_1\) affin ist. Es lässt sich dieses sehr leicht mit Hülfe des Satzes der Mechanik darthun, dass der Schwerpunkt zweier sich geradlinig und gleichförmig bewegender schwerer Punkte sich ebenfalls geradlinig und gleichförmig bewegt.

In der That, wenn von drei parallelen Ebenen \(\varepsilon\), \(\varepsilon_1\), \(\varepsilon_2\) zwei Gerade, die eine in \(A\), \(A_1\), \(A_2\), die andere in \(B\), \(B_1\), \(B_2\) geschnitten werden, so verhält sich
\[AA_1:A_1A_2=BB_1:B_1B_2,\]
und man kann daher \(A\) und \(B\), \(A_1\) und \(B_1\), \(A_2\) und \(B_2\) als drei Paare gleichzeitiger Oerter zweier sich geradlinig und gleichförmig bewegender Punkte betrachten. Werden nun \(AB\), \(A_1B_1\), \(A_2B_2\) in \(C\), \(C_1\), \(C_2\) nach gleichen Verhältnissen, wie \(\beta:\alpha\), getheilt, und denkt man sich die beiden sich bewegenden Punkte \(A\) und \(B\) als schwere Punkte, deren Massen sich wie \(\alpha\) und \(\beta\) verhalten, so sind \(C\), \(C_1\), \(C_2\) die Schwerpunkte von \(A\) und \(B\), von \(A_1\) und \(B_1\), von \(A_2\) und \(B_2\), und liegen zufolge jenes Satzes in einer Geraden; woraus wir weiter schliessen: Liegen \(A\), \(B\), \(C\) in einer Geraden der Ebene \(\varepsilon\), und \(A_1\), \(B_1\), \(C_1\) in einer Geraden einer mit \(\varepsilon\) parallelen Ebene \(\varepsilon_1\), und verhält sich
\[A_1B_1:B_1C_1=AB:BC,\]
so liegen auch die Durchschnitte \(A_2\), \(B_2\), \(C_2\) von \(AA_1\), \(BB_1\), \(CC_1\) mit irgend einer anderen zu \(\varepsilon\) parallelen Ebene \(\varepsilon_2\) in einer Geraden, und es verhält sich
\[A_2B_2:B_2C_2=AB:BC.\]

\NFolio{MB4}{575}Hieraus aber, und mit Anwendung der in \Go{or-13-s1}{§. 1} gegebenen Definition der Affinität, folgt ohne Weiteres der zu beweisende Satz, \emph{dass nämlich, wenn zwei der drei Systeme von Punkten, in welchen drei parallele Ebenen von Strahlen geschnitten werden, einander affin sind, diesen zweien auch das dritte affin ist.}

\SecKey{13-s4}§. 4. Sind \(a\), \(b\), \(c\) irgend drei Strahlen des Systems, deren Durchschnitte mit der Ebene \(\varepsilon\), die hinfür die \Sp{Grundebene} heissen mag, nicht in einer Geraden liegen, und legt man durch einen beliebigen Punkt \(Q\) drei ihnen parallele Strahlen, welche von einer Ebene \(\zeta\) von veränderlicher, aber stets mit \(\varepsilon\) paralleler Lage in \(F\), \(G\), \(H\) geschnitten werden, so bleibt sich für alle Lagen von \(\zeta\) das Dreieck \(FGH\) ähnlich und behält einerlei Sinn, letzteres auch für je zwei Ebenen \(\zeta\), welche auf entgegengesetzten Seiten von \(Q\) liegen. Sind ferner \(A\), \(B\), \(C\) die Durchschnitte von \(a\), \(b\), \(c\) mit \(\zeta\), so ist das Dreieck \(ABC\) im Allgemeinen erst für eine unendlich entfernte Lage von \(\zeta\) dem Dreiecke \(FGH\) ähnlich und hat mit diesem auch einerlei Sinn, so dass, wenn wir die zwei von \(\varepsilon\) zu verschiedenen Seiten unendlich weit entfernten Lagen von \(\zeta\) mit \(\zeta_u\) und \(\zeta_v\) bezeichnen, die zwei in \(\zeta_u\) und \(\zeta_v\) begriffenen Dreiecke \(ABC\) einerlei Sinnes sind. Indem wir daher die Ebene \(\zeta\) parallel mit sich aus der Lage \(\zeta_u\) in die Lage \(\zeta_v\) fortführen, wird das Dreieck \(ABC\) entweder gar nicht, oder eine gerade Anzahl Male seinen Sinn wechseln, und damit jedesmal der Werth des Inhalts von \(ABC\) durch Null in den entgegengesetzten übergehen. Es werden folglich bei dieser Bewegung von \(\zeta\) die drei Punkte \(A\), \(B\), \(C\) entweder gar nicht, oder eine gerade Anzahl Male in eine mit \(\varepsilon\) parallele Gerade zu liegen kommen. Diese gerade Zahl kann aber nur gleich \(2\) sein. Denn wären \(A\), \(B\), \(C\) bei drei Lagen von \(\zeta\) in einer Geraden, so müssten sie es bei allen sein. Alle diese Geraden \(ABC\) würden nämlich die Fläche eines hyperbolischen Paraboloids bilden, und es würden dann die Durchschnitte von \(a\), \(b\), \(c\) mit \(\varepsilon\) selbst in einer Geraden liegen, was gegen die Voraussetzung ist.

Seien nun \Sp{zwei} Lagen von \(\zeta\), die von der besagten Art sind, in der That vorhanden, so dass, wenn wir diese Lagen mit \(\zeta_1\) und \(\zeta_2\) bezeichnen, die Durchschnitte von \(a\), \(b\), \(c\) mit \(\zeta_1\) (mit \(\zeta_2\)) in einer Geraden \(f_1\) (in \(f_2\)) liegen. Alsdann wird auch jeder vierte Strahl \(d\) des Systems die Geraden \(f_1\) und \(f_2\) treffen. Denn heissen \(A_1\), \(\ldots\) \(D_1\) die Durchschnitte von \(a\), \(\ldots\) \(d\) mit \(\zeta_1\), und \(A\), \(\ldots\) \(D\) die Durchschnitte derselben Strahlen mit irgend einer anderen Lage von \(\zeta\), so müssen \NFolio{MB4}{576}sich, infolge der zwischen den Punkten der Ebene \(\zeta\) und den entsprechenden Punkten von \(\zeta_1\) herrschenden Affinität, die Flächen
\[ABC:BCD=A_1B_1C_1:B_1C_1D_1\]
verhalten. Es ist aber, der gemachten Annahme zufolge, \(A_1B_1C_1=0\), mithin auch \(B_1C_1D_1=0\); folglich u. s. w. Und eben so ist der Beweis auch hinsichtlich der Geraden \(f_2\) zu führen.

\emph{Bei dem in} \Go{or-13-s2}{§. 2} \emph{angenommenen Strahlensysteme giebt es demnach zwei mit der Grundebene \(\varepsilon\), aber nicht mit einander, parallele, reelle oder imaginäre, gerade Linien, deren jede von jedem Strahle des Systems geschnitten wird, und die wir deshalb die} \Sp{zwei Brennlinien} \emph{des Systems nennen wollen. Und umgekehrt ist jede Gerade, welche diese zwei Linien zugleich trifft, ein Strahl des Systems}, weil durch jeden Punkt des Raumes ein Strahl geht, und weil durch einen gegebenen Punkt stets Eine und nur Eine Gerade gelegt werden kann, welche zwei gegebenen, nicht in einer Ebene enthaltenen und den Punkt nicht treffenden Geraden zugleich begegnet.

Umgekehrt können wir hieraus noch den an sich nicht uninteressanten Satz folgern: \emph{Ein System von Geraden, deren jede zwei nicht in einer Ebene enthaltene Gerade trifft, schneidet je zwei Ebenen, deren jede mit den zwei Geraden zugleich parallel ist, in zwei affinen Systemen von Punkten.}

\SecKey{13-s5}§. 5. Es mag hier noch die analytische Entwickelung der im vorigen Paragraphen auf rein geometrischem Wege erhaltenen Resultate eine Stelle finden.

Seien \(O\) und \(O'\), \(A\) und \(A'\), \(M\) und \(M'\) die Durchschnitte dreier Strahlen des Systems mit der Ebene \(\varepsilon\) und einer ihr parallelen Ebene \(\varepsilon'\). Man nehme \(OO'\) zur Axe der \(z\), \(\varepsilon\) zur Ebene der \(x\), \(y\), und darin \(OA\) und \(OM\) zu den Axen der \(x\) und der \(y\) eines Systems paralleler Coordinaten, und setze demzufolge
\[\begin{aligned}O&=(0,0,0),&\quad O'&=(0,0,c')\\A&=(a,0,0),&\quad A'&=(a+a',b',c')\\M&=(0,n,0),&\quad M'&=(m',n+n',c').\end{aligned}\]

Es ergeben sich hiermit die Gleichungen des Strahles \(AA'\):
\[\frac{x-a}{a'}=\frac{y}{b'}=\frac{z}{c'},\]
und die Gleichungen des Strahles \(MM'\):
\[\frac{x}{m'}=\frac{y-n}{n'}=\frac{z}{c'}.\]

\NFolio{MB4}{577}Bezeichnen folglich \(O''\), \(A''\), \(M''\) die Durchschnitte der drei Strahlen mit einer dritten Ebene \(\varepsilon''\), deren Gleichung \(z=\gamma c'\) ist, und welche daher gleichfalls mit \(\varepsilon\) parallel liegt so hat man
\[O''=(0,0,\gamma c'),\quad A''=(a+\gamma a',\gamma b',\gamma c'),\quad M''=(\gamma m',n+\gamma n',\gamma c').\]

Hiermit findet sich, wenn man die Flächen der in \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\) begriffenen Dreiecke \(OAM\), \(O'A'M'\), \(O''A''M''\) resp. gleich \(\frac{1}{2}\Delta\), \(\frac{1}{2}\Delta'\), \(\frac{1}{2}\Delta''\) setzt:
\[\begin{gathered}\Delta=an,\quad \Delta'=(a+a')(n+n')-b'm',\\\Delta''=(a+\gamma a')(n+\gamma n')-\gamma^{2}b'm'.\end{gathered}\]

Sollen demnach von den drei durch ihre Durchschnitte mit den zwei parallelen Ebenen \(\varepsilon\) und \(\varepsilon'\) bestimmten Strahlen die Durchschnitte \(O''\), \(A''\), \(M''\) mit einer anderen der \(\varepsilon\) parallelen Ebene \(\varepsilon''\) in einer Geraden liegen, so muss \(\Delta''=0\), d. i.
\[an+(an'+a'n)\gamma+(a'n'-b'm')\gamma^{2}=0\]
sein.

Da diese Gleichung rücksichtlich der Zahl \(\gamma\), als wodurch die Lage von \(\varepsilon''\) bestimmt wird, vom zweiten Grade ist, so giebt es immer zwei solcher Ebenen, wie \(\varepsilon''\), die entweder beide reell, oder beide imaginär sind. Heissen nämlich \(\gamma_1\) und \(\gamma_2\) die beiden Wurzeln letzterer Gleichung, und macht man in der Axe der \(z\) die Abschnitte
\[OO_1=\gamma_1c'=\gamma_1.OO',\text{ und }OO_2=\gamma_2.OO',\]
so werden die Durchschnitte der drei Strahlen mit jeder der zwei durch \(O_1\) und \(O_2\) parallel mit \(\varepsilon\) zu legenden Ebenen \(\varepsilon_1\) und \(\varepsilon_2\) in einer Geraden enthalten sein. Es sind dies die beiden im Vorigen mit \(f_1\) und \(f_2\) bezeichneten Brennlinien des Strahlensystems.

\SecKey{13-s6}§. 6. Aus der jetzt erhaltenen quadratischen Gleichung lässt sich noch ein anderer merkwürdiger Schluss ziehen. Ihr zufolge ist nämlich, wenn man noch
\[a'n'-b'm'=d\]
setzt:
\[\gamma_1\gamma_2=\frac{an}{d}=\frac{\Delta}{d}\text{ und }\gamma_1+\gamma_2=-\frac{an'+a'n}{d}.\]

Es ist aber
\[\begin{aligned}an'+a'n&=(a+a')(n+n')-an-a'n'\\&=\Delta'+b'm'-\Delta-a'n'=\Delta'-\Delta-d,\end{aligned}\]
folglich
\NFolio{MB4}{578}\[\gamma_1+\gamma_2=1-\frac{\Delta'-\Delta}{d}=1-\frac{\Delta'-\Delta}{\Delta}\gamma_1\gamma_2,\]
d. i.
\[\frac{\Delta'}{\Delta}=\frac{(\gamma_1-1)(\gamma_2-1)}{\gamma_1\gamma_2}=\frac{O'O_1.O'O_2}{OO_1.OO_2},\]
wenn man für \(\gamma_1\) und \(\gamma_2\) ihre aus dem Ende des vorigen Paragraphen fliessenden Werthe substituirt.

\emph{Wird demnach von drei Strahlen} die eine der beiden Brennlinien in \(O_1\), \(A_1\), \(M_1\), die andere in \(O_2\), \(A_2\), \(M_2\), und \emph{irgend eine mit den zwei Brennlinien parallele Ebene \(\varepsilon\) in \(O\), \(A\), \(M\) geschnitten, so ist die Dreiecksfläche \(OAM\)} dem Producte \(OO_1.OO_2\), also \emph{dem Producte aus den Abständen der beiden Brennlinien von der Ebene des Dreiecks} (mithin auch den Producten \(AA_1.AA_2\), so wie \(MM_1.MM_2\)) \emph{proportional.}

\Sp{Zusatz}. Man kann aus diesem der Geometrie des Raumes angehörigen Satze ohne Mühe einen bemerkenswerthen planimetrischen Satz folgern. Man denke sich nämlich die eben genannten Punkte durch Parallellinien mit \(O_1O_2\) auf eine mit \(\varepsilon\) parallele Ebene projicirt, so fallen die Projectionen von \(O\), \(O_1\), \(O_2\) in einem Punkte, welcher \(\mathrm{O}\) sei, zusammen; und wenn man die Projectionen der übrigen Punkte \(A\), \(A_1\), \(\ldots\) \(M_2\) mit \(\mathrm{A}\), \(\mathrm{A}_1\), \(\ldots\) \(\mathrm{M}_2\) bezeichnet, so sind \(\mathrm{OA}_1\mathrm{M}_1\), \(\mathrm{OA}_2\mathrm{M}_2\), \(\mathrm{AA}_1\mathrm{A}_2\), \(\mathrm{MM}_1\mathrm{M}_2\) gerade Linien, es verhalten sich
\[\mathrm{A}_1\mathrm{A}:\mathrm{AA}_2=\mathrm{M}_1\mathrm{M}:\mathrm{MM}_2=A_1A:AA_2=M_1M:MM_2,\]
und das Dreieck \(\mathrm{OAM}\) ist dem Dreiecke \(OAM\) gleich und ähnlich. Dies giebt uns den Satz:

\emph{Ist \(\mathrm{A}_1\mathrm{M}_1\mathrm{M}_2\mathrm{A}_2\) ein ebenes Viereck, \(\mathrm{O}\) der gegenseitige Durchschnitt seiner Gegenseiten \(\mathrm{A}_1\mathrm{M}_1\) und \(\mathrm{A}_2\mathrm{M}_2\), und werden die zwei anderen Gegenseiten \(\mathrm{A}_1\mathrm{A}_2\) und \(\mathrm{M}_1\mathrm{M}_2\) in \(\mathrm{A}\) und \(\mathrm{M}\) nach einem und demselben beliebigen Verhältnisse getheilt, so ist die Fläche des Dreiecks \(\mathrm{OAM}\) dem Producte \(\mathrm{AA}_1.\mathrm{AA}_2\) (also auch dem Producte \(\mathrm{MM}_1.\mathrm{MM}_2\)) proportional.}

Es ist nicht schwer diesen planimetrischen Satz für sich zu beweisen, und man sieht von selbst, wie aus ihm umgekehrt der obige stereometrische Satz abgeleitet werden kann. Man wird übrigens bei dieser planimetrischen Untersuchung noch finden, dass die Dreiecksfläche
\[\mathrm{OAM}=\frac{\mathrm{A}_1\mathrm{A}.\mathrm{AA}_2}{(\mathrm{A}_1\mathrm{A}_2)^{2}}(\mathrm{OA}_1\mathrm{M}_2+\mathrm{OA}_2\mathrm{M}_1)\]
ist.

\SecKey{13-s7}\NFolio{MB4}{579}§. 7. Der im vorigen Paragraphen erwiesene Satz giebt uns zugleich Aufschluss über den Grad der Dichtigkeit, in welchem die Strahlen des Systems in verschiedenen Entfernungen von den beiden Brennlinien neben einander liegen.

Unter der Annahme, dass je zwei einander nächste Strahlen einander unendlich nahe sind, und dass überdies ihre Durchschnitte mit einer den zwei Brennlinien parallelen Ebene \(\varepsilon\) gleichmässig darin vertheilt sind, dass also je zwei gleiche Flächentheile \(g\) und \(h\) dieser Ebene gleich viel Durchschnitte enthalten, werden auch in jeder anderen mit \(\varepsilon\) parallelen Ebene \(\varepsilon'\) die Strahlendurchschnitte mit derselben gleichmässig vertheilt sein. Denn sind \(g'\) und \(h'\) die Flächen, innerhalb welcher die Ebene \(\varepsilon'\) von den innerhalb \(g\) und \(h\) in \(\varepsilon\) fallenden Strahlen geschnitten wird, so verhält sich, zufolge der zwischen entsprechenden Figuren beider Ebenen stattfindenden Affinität:
\[g':h'=g:h,\]
und daher ist \(g'=h'\), weil \(g=h\) sein sollte.

Nächstdem ist ersichtlich, dass, bei der gleichmässigen Vertheilung der Durchschnitte in \(\varepsilon\) für sich und in \(\varepsilon'\) für sich, die Dichtigkeiten dieser Systeme von Punkten sich umgekehrt wie \(g\) und \(g'\) verhalten. Hiernach aber, und wenn wir für \(g\) die vorhin betrachtete Dreiecksfläche \(OAM\) setzen, haben wir zu schliessen:

\emph{Dass bei einem Systeme einander unendlich naher Strahlen die Dichtigkeit ihrer Durchschnittspunkte mit einer den zwei Brennlinien parallelen Ebene dem Producte aus den Abständen der Brennlinien von dieser Ebene umgekehrt proportional ist.}

In den Brennlinien selbst ist demnach die Dichtigkeit unendlich gross, und unter allen Ebenen, die parallel mit beiden Brennlinien und zwischen ihnen liegen, hat die Mittelebene die kleinste Dichtigkeit. Sind die Brennlinien imaginär, so bleibt ihre Mittelebene nichtsdestoweniger reell, und es kommt ihr dann unter allen ihr parallelen Ebenen überhaupt die grösste Dichtigkeit zu.

\Sp{Zusatz}. Ein unendlich dünnes Strahlenbündel kann nach den verschiedenen Lagen, welche man der Grundebene \(\varepsilon\) gegen dasselbe giebt, auf unendlich viele Arten nach der in \Go{or-13-s2}{§. 2} bemerkten Weise zu einem den ganzen Raum füllenden Strahlensysteme erweitert werden. Wie aber auch die Ebene \(\varepsilon\) gelegt worden sein mag, so werden sich doch immer für die Oerter, in denen das unendlich dünne Bündel von den mit \(\varepsilon\) parallelen Brennlinien und der damit gleichfalls parallelen Mittelebene getroffen wird, stets dieselben Stellen \NFolio{MB4}{580}finden, indem an diesen Stellen die Dichtigkeit des Bündels ein Maximum oder Minimum ist.

\SecKey{13-s8}§. 8. Wir wollen jetzt von zwei Strahlen des wieder zu einem System erweitert gedachten unendlich dünnen Bündels ihren kleinsten gegenseitigen Abstand und die Lage dieser Abstandslinie zu bestimmen suchen. Zu dem Ende beziehen wir das System auf drei rechtwinklig coordinirte Axen der \(x\), \(y\), \(z\), von denen die Axe der \(z\) der eine jener zwei Strahlen selbst sei. Die auf \(z\) normale Ebene der \(x\), \(y\) lassen wir die Grundebene \(\varepsilon\) sein und legen dieselbe durch den Mittelpunkt \(O\) der Punkte \(O_1\) und \(O_2\), in denen die Axe der \(z\), also ein Strahl des Systems, von den zwei Brennlinien \(f_1\) und \(f_2\) getroffen wird. Bezeichnet man endlich die sich in \(O\) schneidenden rechtwinkligen Projectionen von \(f_1\) und \(f_2\) auf \(\varepsilon\), als die Ebene der \(x\), \(y\), mit \(g_1\) und \(g_2\), so werde, nach Vorausbestimmung der positiven Richtungen von \(f_1\) und \(f_2\) und damit auch von den ihnen parallelen \(g_1\) und \(g_2\), zur Axe der \(x\) die den Winkel \(g_1^{\wedge}g_2\) halbirende Gerade genommen. Die Lage von \(f_1\) und \(f_2\) gegen das Axensystem wird alsdann durch die Linie
\[OO_1=-OO_2=c,\]
und durch den Winkel
\[x^{\wedge}g_1=x^{\wedge}f_1=-x^{\wedge}f_2=\vartheta\]
bestimmt sein.

Sind nun \(L_1\) und \(L_2\) die zwei Durchschnitte irgend eines Strahles \(l\) des Systems mit \(f_1\) und \(f_2\), und setzt man noch
\[O_1L_1=r_1\text{ und }O_2L_2=r_2,\]
so hat man
\[L_1=(r_1\cos\vartheta,r_1\sin\vartheta,c),\quad L_2=(r_2\cos\vartheta,-r_2\sin\vartheta,-c),\]
und es verhält sich für jeden anderen Punkt \((x,y,z)\) von \(l\):
\[\begin{gathered}x-r_1\cos\vartheta:y-r_1\sin\vartheta:z-c=\\=(r_1-r_2)\cos\vartheta:(r_1+r_2)\sin\vartheta:2c.\end{gathered}\]

Die Gleichungen von \(l\) sind folglich
\[\frac{x-r_1\cos\vartheta}{(r_1-r_2)\cos\vartheta}=\frac{y-r_1\sin\vartheta}{(r_1+r_2)\sin\vartheta}=\frac{z-c}{2c}\]
oder
\NFolio{MB4}{581}\[\frac{2x-(r_1+r_2)\cos\vartheta}{(r_1-r_2)\cos\vartheta}=\frac{2y-(r_1-r_2)\sin\vartheta}{(r_1+r_2)\sin\vartheta}=\frac{z}{c}.\]

Sie gestalten sich noch einfacher, wenn man, \(z=0\) setzend, die Coordinaten des Durchschnitts von \(l\) mit der Ebene der \(x\), \(y\) bestimmt und diese Coordinaten, welche \(p\) und \(q\) heissen, statt \(r_1\) und \(r_2\) in den Gleichungen einführt. Man erhält auf solche Weise
\[2p=(r_1+r_2)\cos\vartheta,\quad 2q=(r_1-r_2)\sin\vartheta,\]
und damit die Gleichungen für \(l\)
\[\frac{x-p}{q}\operatorname{tang}\vartheta=\frac{y-q}{p}\operatorname{cotg}\vartheta=\frac{z}{c}.\]

Man bemerke hierzu noch, dass, wenn die zwei Brennlinien imaginär sind (\Go{or-13-s4}{§. 4}), dies auch die beiden ihre Lage bestimmenden Grössen \(c\) und \(\vartheta\) sind, dass aber, damit auch in diesem Falle die zwei Gleichungen eines Strahles ihre Realität behalten, die Werthe von \(c\operatorname{tang}\vartheta\) und \(c\operatorname{cotg}\vartheta\) reell sein, und folglich \(c\) sowohl, als \(\operatorname{tang}\vartheta\), von der Form \(m\sqrt{-1}\) sein müssen.

Die allgemeinen Gleichungen eines Strahles lassen sich daher immer unter der Form
\[a\frac{x-p}{q}=b\frac{y-q}{p}=z\]
darstellen, worin \(p\) und \(q\) von einem Strahle zum anderen eines und desselben Systems, \(a\) und \(b\) aber erst von einem Systeme zum anderen ihre Werthe ändern. Dabei sind die beiden Brennlinien reell oder imaginär, je nachdem \(a\) und \(b\) (d. i. \(c\operatorname{tang}\vartheta\) und \(c\operatorname{cotg}\vartheta\)) einerlei oder verschiedene Zeichen haben.

\SecKey{13-s9}§. 9. Um nun den kürzesten Abstand des Strahles \(l\) von dem Hauptstrahle oder der Axe der \(z\) zu bestimmen, projicire man \(l\) rechtwinklig auf die Ebene der \(x\), \(y\) oder die Grundebene, fälle von \(O\) auf diese Projection das Perpendikel \(OP\), und wenn \(Q\) der Punkt ist, in welchem das in \(P\) auf der Grundebene errichtete Perpendikel den Strahl \(l\) schneidet, so mache man in der Axe der \(z\) den Abschnitt
\[OR=PQ.\]
Hiernach ist \(OPQR\) ein Rechteck, \(R\) und \(Q\) sind die einander nächsten Punkte des Hauptstrahls und des Strahles \(l\), also der kürzeste Abstand beider \(=RQ=OP\), und die Entfernung dieser mit der Grundebene parallelen Abstandslinie \(RQ\) von letzterer Ebene \(=PQ=OR\).

\NFolio{MB4}{582}Nun ist (\Go{or-13-s8}{§. 8}) die Gleichung der Projection von \(l\):
\[ap(x-p)=bq(y-q),\]
oder wenn man zur Abkürzung
\[\EqKey{or-eq-2114-1}\frac{bq}{ap}=-t\tag{1}\]
setzt,
\[\EqKey{or-eq-2114-2}x-p=-t(y-q),\tag{2}\]
und daher die Gleichung des von \(O\) auf diese Projection gefällten Perpendikels \(OP\):
\[\EqKey{or-eq-2114-3}y=tx.\tag{3}\]

Aus \Go{or-eq-2114-2}{(2)} und \Go{or-eq-2114-3}{(3)} ergeben sich aber die Coordinaten des Fusspunktes \(P\) dieses Perpendikels
\[\EqKey{or-eq-2115-4}x=\frac{p+qt}{1+t^{2}},\quad y=\frac{t(p+qt)}{1+t^{2}},\tag{4}\]
und hieraus das Quadrat des kleinsten Abstandes des Strahles \(l\) vom Hauptstrahle:
\[OP^{2}=x^{2}+y^{2}=\frac{(p+qt)^{2}}{1+t^{2}}.\]

Die Entfernung \(PQ\) dieses kleinsten Abstandes von der Grundebene findet sich, wenn man in der Gleichung des \Go{or-13-s8}{§. 8},
\[z=a\frac{x-p}{q},\]
für \(x\) seinen Werth aus \Go{or-eq-2115-4}{(4)} setzt; und es ist daher
\[z=PQ=\frac{at(q-pt)}{q(1+t^{2})},\]
und wenn man hieraus mittelst \Go{or-eq-2114-1}{(1)} das Verhältniss \(p:q\) eliminirt:
\[PQ=(a+b)\frac{t}{1+t^{2}}.\]

Zufolge \Go{or-eq-2114-3}{(3)} ist aber \(t\) gleich der Tangente des Winkels, den das auf die Projection des Strahles \(l\) gefällte Perpendikel \(OP\) mit der Grundlinie, d. i. mit der Axe der \(x\), bildet. Bezeichnet man daher diesen Winkel mit \(\lambda\) und setzt demnach
\[t=\operatorname{tang}\lambda,\]
so wird
\[\EqKey{or-eq-2117-5}PQ=OR=\frac{1}{2}(a+b)\sin 2\lambda.\tag{5}\]

\NFolio{MB4}{583}Wir ersehen aus dieser einfachen Formel:

1) \emph{dass für alle Strahlen des Systems, deren Projectionen auf die Grundebene einander parallel sind, und für welche daher der Winkel \(\lambda\) von constanter Grösse ist, auch die Entfernungen der kürzesten Abstandslinien \(QR\) von der Grundebene einander gleich sind;}

2) \emph{dass diese Entfernungen von der einen, so wie von der anderen Seite der Grundebene die Grenze \(\frac{1}{2}(a+b)\) nicht überschreiten;}

3) \emph{dass diese Grenzwerthe von \(PQ\) oder \(OR\) bei denjenigen Strahlen stattfinden, für welche \(\lambda=\pm 45^{\circ}\) ist, d. h. deren Projectionen mit der Grundlinie auf der einen oder anderen Seite der letzteren einen halben rechten Winkel machen, und dass daher von zwei zu der einen und anderen Grenze gehörigen Strahlen die Projectionen sich rechtwinklig schneiden und damit zugleich symmetrisch gegen die Projectionen der beiden Brennlinien liegen;}

4) \emph{dass von zwei Strahlen überhaupt, deren Projectionen, also auch die auf diese gefällten Perpendikel \(OP\), sich rechtwinklig schneiden, die den Strahlen zugehörigen Entfernungen der kleinsten Abstände von der Grundebene einander entgegengesetzt gleich sind.}

\SecKey{13-s10}§. 10. Aus der Gleichung \Go{or-eq-2117-5}{(5)} des vorigen Paragraphen kann man ohne Mühe noch die von \Sp{Hamilton} aufgestellte Formel
\[r=r_1\cos\omega^{2}+r_2\sin\omega^{2}\]
(\Sp{Kummer} S. 199, [16]) ableiten.

Man setze
\[\lambda=45^{\circ}+\omega\text{ und }\frac{1}{2}(a+b)=m,\]
so geht \Go{or-eq-2117-5}{(5)} über in
\[OR=m\cos 2\omega.\]
Statt dessen kann man auch schreiben:
\[n+OR=(n+m)\cos\omega^{2}+(n-m)\sin\omega^{2},\]
wo \(n\) eine willkürliche Länge ist. Macht man nun im Hauptstrahle die Linien
\[SO=n\text{ und }OR_1=R_2O=m,\]
so wird letztere Gleichung
\[SR=SR_1\cos\omega^{2}+SR_2\sin\omega^{2},\tag{\(H\)}\]
welches die \Sp{Hamilton}'sche Formel ist. Hierin sind \(S\), \(R\), \(R_1\), \(R_2\) Punkte des Hauptstrahls, und zwar \(S\) ein willkürlicher; \(R\) ist der \NFolio{MB4}{584}dem Strahle \(l\) am nächsten liegende; \(R_1\) und \(R_2\) aber sind die Grenzpunkte, zwischen denen \(R\) stets enthalten ist.

Sind ferner, so wie der Strahl \(l\) dem Punkte \(R\) zugehört, \(l_1\) und \(l_2\) den Punkten \(R_1\) und \(R_2\) zugehörige Strahlen, und bezeichnen \(l'\), \(l_1'\), \(l_2'\) die Projectionen dieser Strahlen auf die Grundebene, so ist (\Go{or-13-s9}{§. 9}):
\[x^{\wedge}OP=\lambda\text{ und }OP^{\wedge}l'=90^{\circ},\]
folglich
\[x^{\wedge}l'=90^{\circ}+\lambda,\text{ und }\omega=\lambda-45^{\circ}=x^{\wedge}l'-135^{\circ}.\]

Für \(\omega=0\) coincidirt aber, nach (\(H\)), der Punkt \(R\) mit \(R_1\), und folglich \(l'\) mit \(l_1'\), und es ist daher \(0=x^{\wedge}l_1'-135^{\circ}\); folglich
\[\omega=x^{\wedge}l'-x^{\wedge}l_1'={l_1'}^{\wedge}l',\]
d. h. in der \Sp{Hamilton}'schen Formel ist der Winkel \(\omega\) gleich der Projection des von den Strahlen \(l_1\) und \(l\) gebildeten Winkels auf die Grundebene.

\SecKey{13-s11}§. 11. Eine bemerkenswerthe Form erhält noch die Gleichung \Go{or-eq-2117-5}{(5)}, wenn man in ihr, unter der Voraussetzung, dass die zwei Brennlinien \(f_1\) und \(f_2\) reell sind, für \(a\) und \(b\) resp. \(c\operatorname{tang}\vartheta\) und \(c\operatorname{cotg}\vartheta\) (\Go{or-13-s8}{§. 8} zu Ende) setzt. Denn es findet sich hiermit:
\[\EqKey{or-eq-2127-6}PQ=OR=c\frac{\sin 2\lambda}{\sin 2\vartheta}.\tag{6}\]

Ohne, wie vorhin, von der Gleichung des Strahles \(l\) auszugehen, kann man zu dieser Gleichung auch durch folgende einfache Construction gelangen. Sind, wie in \Go{or-13-s8}{§. 8}, \(L_1\), \(L_2\) die Durchschnitte von \(l\) mit \(f_1\), \(f_2\), und nennt man \(K_1\), \(K_2\) die Projectionen von \(L_1\), \(L_2\) auf die Grundebene, und \(C\) den Durchschnitt von \(l\) mit letzterer, so liegen \(L_1\), \(C\), \(L_2\) und \(Q\), desgleichen \(K_1\), \(C\), \(K_2\) und \(P\) in gerader Linie, und es sind \(K_1L_1\), \(K_2L_2\), \(PQ\), als Perpendikel auf der Grundebene, mit einander parallel. Mithin verhalten sich
\[K_1L_1:K_2L_2:PQ=CK_1:CK_2:CP.\]

\Figs{\OneFig{MB4_584.unnumbered}{}}
Es ist aber
\[K_1L_1=L_2K_2=OO_1=O_2O=c\] \NFolio{MB4}{585}(\Go{or-13-s8}{§. 8}); folglich ist \(C\) der Mittelpunkt von \(K_1K_2\) (sowie von \(L_1L_2\)), und man hat
\[PQ=OR=c\frac{CP}{CK_1}.\]

Nächstdem sind \(OK_1\), \(OK_2\), \(K_1K_2\) die Projectionen von \(f_1\), \(f_2\), \(l\) auf die Grundebene, und \(P\) der Fusspunkt des von \(O\) auf \(K_1K_2\) gefällten Perpendikels.

Man mache noch in \(K_1K_2\), den Abschnitt \(PK=K_1P\), so ist \(P\) der Mittelpunkt von \(K_1K\), sowie es \(C\) von \(K_2K_1\) war. Man hat daher
\[K_2K=2CP,\text{ sowie }K_2K_1=2CK_1,\]
und die vorige Gleichung wird damit
\[PQ=c\frac{K_2K}{K_2K_1}.\]

Nun verhalten sich
\[\begin{gathered}K_2K:KO=\sin K_2OK:\sin KK_2O,\\K_1O:K_2K_1=\sin K_1K_2O:\sin K_2OK_1,\end{gathered}\]
folglich, weil \(K_1O=KO\) ist:
\[\begin{aligned}K_2K:K_2K_1&=\sin K_2OK:\sin K_2OK_1,\\&=\sin 2XOP:\sin 2XOK_1,\end{aligned}\]
wo \(OX\) die den Winkel \(K_2OK_1\) halbirende Axe der \(x\) ist. Denn da gleichzeitig der Winkel \(KOK_1\) von \(OP\) halbirt wird, so ist \(K_2OK=2XOP\).

Weil endlich \(OK_1\) die Projection der Brennlinie \(f_1\) auf die ihr parallele Grundebene ist, so wird letzteres Verhältniss
\[=\sin 2.x^{\wedge}OP:\sin 2.x^{\wedge}f_1=\sin 2\lambda:\sin 2\vartheta;\]
folglich u. s. w.

Uebrigens folgt noch aus \Go{or-eq-2127-6}{(6)}, dass bei dem durch \(c\) und \(\vartheta\) gegebenen Strahlensysteme der grösstmögliche Werth von \(PQ\)
\[=OR=\frac{c}{\sin 2\vartheta}\]
ist. \emph{Die grösstmögliche Entfernung der kürzesten Abstandslinie eines Strahls von der Grundebene ist daher niemals kleiner, als die Entfernung der Brennlinien von der Grundebene}, so dass von den zwei \NFolio{MB4}{586}Linien \(R_1R_2\) (\Go{or-13-s10}{§. 10}) und \(O_1O_2\), welche, im Hauptstrahle begriffen, den gemeinschaftlichen Mittelpunkt \(O\) haben, --- dafern nicht (für \(\vartheta=45^{\circ}\)) die eine mit der anderen zusammenfällt, --- die Linie \(R_1R_2\) stets die grössere ist.

\SecKey{13-s12}§. 12. Schliesslich wollen wir noch ein unendlich dünnes Bündel in Betracht ziehen, dessen Strahlen Normalen einer krummen Fläche sind.

Ein Punkt \(O\) des unendlich kleinen Theils der Fläche, dessen Normalen das Bündel ausmachen sollen, werde zum Anfangspunkte eines rechtwinkligen Coordinatensystems genommen. Die Axe der \(z\) dieses Systems sei die durch \(O\) zu legende Normale, und daher die Ebene der \(x\), \(y\) die Berührungsebene der Fläche im Punkte \(O\). Für jeden dem Berührungspunkt unendlich nahen Punkt \((x',y',z')\) der Fläche ist alsdann
\[z'=.x'^{2}+.x'y'+.y'^{2}\]
durch eine Gleichung gegeben, die sich, durch gehörige Drehung des rechten Winkels \(x^{\wedge}y\) in seiner Ebene um den Punkt \(O\), im Allgemeinen auf die einfachere Form
\[\EqKey{or-eq-2137-m}z'=\frac{x'^{2}}{a}+\frac{y'^{2}}{b}\tag{\(m\)}\]
bringen lässt.

Es folgt hieraus
\[\frac{dz'}{dx'}=2\frac{x'}{a},\quad \frac{dz'}{dy'}=2\frac{y'}{b},\]
und die allgemeinen Gleichungen für die Normale einer Fläche im Punkte \((x',y',z')\) der Fläche:
\[\frac{x-x'}{z-z'}+\frac{dz'}{dx'}=0,\quad \frac{y-y'}{z-z'}+\frac{dz'}{dy'}=0\]
reduciren sich dadurch, und wenn \(z'\), als ein Unendlichkleines der zweiten Ordnung, gegen das im Allgemeinen endliche \(z\) weggelassen wird, auf
\[a(x-x')+2x'z=0,\quad b(y-y')+2y'z=0.\]

Setzt man hier das eine Mal \(x=0\), und das andere Mal \(y=0\), so erhält man resp. \(z=\frac{1}{2}a\), und \(z=\frac{1}{2}b\). Es sind aber
\[x=0\text{ und }z=\frac{1}{2}a\] \NFolio{MB4}{587}die Gleichungen einer Geraden, sie heisse \(f_1\), welche, durch den Punkt \((0,0,\frac{1}{2}a)=O_1\) gehend, mit der Axe der \(y\) parallel läuft, und eben so wird durch
\[y=0\text{ und }z=\frac{1}{2}b\]
eine zweite Gerade \(f_2\) ausgedrückt, welche mit der Axe der \(x\) parallel ist und durch den Punkt \((0,0,\frac{1}{2}b)=O_2\) geht. Jede dem Punkt \(O\) unendlich nahe Normale der Fläche wird folglich die Geraden \(f_1\) und \(f_2\) treffen, und man wird daher für jeden dem \(O\) unendlich nahen Punkt die Normale erhalten, wenn man durch ihn eine die \(f_1\) und \(f_2\) zugleich treffende Gerade legt. Alle diese Normalen bilden folglich ein unendlich dünnes Strahlenbündel, von welchem die Axe der \(z\) der Hauptstrahl, und die Linien \(f_1\) und \(f_2\), welche, als Parallelen mit den Axen der \(y\) und der \(x\), einen rechten Winkel mit einander bilden, die zwei Brennlinien sind.

\Sp{Folgerungen}. \emph{a}) Da die zwei Constanten \(a\) und \(b\) von einander unabhängig sind, so wird auch umgekehrt jedes unendlich dünne Strahlenbündel, dessen zwei Brennlinien reell und in rechtwinkliger Lage gegen einander sind, sich als ein System von Normalen eines unendlich kleinen Theils einer krummen Fläche betrachten lassen.

\emph{b}) Ist ein solches Bündel gegeben, so kann durch jeden Punkt \(O\) seines Hauptstrahls eine Fläche gelegt werden, von welcher die Strahlen des Bündels die Normalen sind. Zufolge der Gleichung \Go{or-eq-2137-m}{(\(m\))} ist die Krümmung dieser Fläche in unmittelbarer Nähe von \(O\) entweder eine elliptische, oder eine hyperbolische, je nachdem die Constanten \(a=2OO_1\) und \(b=2OO_2\) einerlei, oder verschiedene Zeichen haben, je nachdem also der Hauptstrahl von der Fläche entweder ausserhalb, oder zwischen den beiden Brennlinien getroffen wird.

\emph{c}) Für diejenige Curve, in welcher die Fläche von der Ebene der \(x\), \(z\) geschnitten wird, ist \(y'=0\), und die zwei Gleichungen der Normale, welche in irgend einem, dem \(O\) unendlich nahen Punkte dieser Curve auf der Fläche errichtet wird, sind daher
\[a(x-x')+2x'z=0,\quad y=0.\]

Diese Normale trifft folglich die Axe der \(z\) im Punkte \((0,0,\frac{1}{2}a)\) oder \(O_1\), d. h. \(O_1\) ist der Mittelpunkt der Krümmung jener Curve im Punkte \(O\); und eben so zeigt sich, dass in demselben Punkte \(O\) die Durchschnittscurve der Fläche mit der Ebene der \(y\), \(z\) den Punkt \(O_2\) zum Mittelpunkte der Krümmung hat.

\NFolio{MB4}{588}Uebrigens haben die Krümmungshalbmesser \(OO_1\) und \(OO_2\) dieser zwei Curven unter den dem Punkte \(O\) zugehörigen Krümmungshalbmessern aller Durchschnittscurven der Fläche mit Ebenen, die durch die Axe der \(z\) gelegt werden, den grössten oder kleinsten Werth, --- eben so wie von dem durch \Go{or-eq-2137-m}{(\(m\))} für einen constanten Werth von \(z'\) ausgedrückten Kegelschnitte unter allen Durchmessern desselben die zwei in die Axen der \(x\) und der \(y\) fallenden am grössten oder am kleinsten sind.

\emph{d}) Endlich bemerke man noch, dass bei dem von den Normalen einer Fläche gebildeten Strahlensysteme für zwei solche Strahlen, deren kürzeste Abstände vom Hauptstrahle von der einen und anderen Seite der Grundebene am weitesten entfernt sind, diese Abstandslinien in die zwei Brennlinien \(f_1\) und \(f_2\) fallen.

Denn in Bezug auf das in \Go{or-13-s8}{§. 8} angenommene Coordinatensystem ist jetzt \(\vartheta=45^{\circ}\), und die Gleichungen für \(f_1\) und \(f_2\) sind daher
\[\EqKey{or-eq-2146-n}z=c,\quad y=x\text{ und }z=-c,\quad y=-x.\tag{\(n\)}\]

Andererseits sind die Gleichungen der kürzesten Abstandslinie eines Strahls
\[z=c\frac{\sin 2\lambda}{\sin 2\vartheta},\quad y=x\operatorname{tang}\lambda,\]
und diese reduciren sich für die zwei Abstandslinien, welche am weitesten von der Grundebene entfernt sind, wo also \(\lambda=\pm 45^{\circ}\) ist, und für den jetzigen Werth von \(\vartheta=45^{\circ}\) auf die beiden vorigen Paare von Gleichungen \Go{or-eq-2146-n}{(\(n\))}.

\selectlanguage{german}\frenchspacing
\UnitStart{14}{No. 14}{14. Ueber eine besondere Art von Umkehrung der Reihen (1831)}
\Source{\emph{Crelle’s Journal}~9 (1832). \emph{Gesammelte Werke}~IV (1887), pp.~589--612}
\PaperTitle{\NFolio{MB4}{589}Ueber eine besondere Art von Umkehrung der Reihen.}
\Center{[\Sp{Crelle's} Journal für die reine und angewandte Mathematik, Band X\Sic{92}, S. 105--123. 1831.]}
\NFolio{MB4}{591}Das berühmte Problem der Umkehrung der Reihen besteht bekanntlich darin, dass, wenn eine Function einer Grösse durch eine nach Potenzen dieser Grösse fortlaufende Reihe gegeben ist, man umgekehrt die Grösse selbst, oder auch irgend eine andere Function derselben, durch eine nach Potenzen jener Function fortschreitende Reihe ausgedrückt verlangt. Man weiss, dass es keines geringen analytischen Scharfsinnes bedurfte, um das Gesetz, nach welchem die Coefficienten der zweiten Reihe von denen der ersteren abhängen, aufzufinden. Ungleich einfacher zu lösen ist folgende Aufgabe.

\SecKey{14-s1}§. 1. \Sp{Aufgabe}. \emph{Sei eine Function \(fx\) einer Grösse \(x\) durch eine nach den Potenzen von \(x\) geordnete Reihe gegeben}
\[\EqKey{or-eq-2150-1}fx=a_1x+a_2x^{2}+a_3x^{3}+a_4x^{4}+\ldots\tag{1}\]

\emph{Man soll \(x\) durch eine, nicht nach den Potenzen der Function \(fx\), sondern nach den Functionen \(f\) der Potenzen von \(x\) fortgehende Reihe darstellen:}
\[\EqKey{or-eq-2151-2}x=b_1fx+b_2f(x^{2})+b_3f(x^{3})+b_4f(x^{4})+\ldots\tag{2}\]

Wiewohl diese Aufgabe weder hinsichtlich der Schwierigkeit ihrer Lösung, noch hinsichtlich ihres Nutzens mit dem erst erwähnten eigentlichen Problem der Umkehrung der Reihen in Vergleich gestellt werden kann, indem aus dem Werthe von \(fx\) noch nicht die Werthe von \(f(x^{2})\), \(f(x^{3})\), \(\ldots\), also auch noch nicht \(x\) nach der Formel \Go{or-eq-2151-2}{(2)} sich berechnen lassen, und daher der eigentliche Zweck des Reversionsproblems hierbei unerfüllt bleibt, so wird uns doch die Lösung dieser neuen Aufgabe zu mehreren, für die Theorie der Reihen sowohl, als für die Combinationslehre, nicht ganz unwichtigen Resultaten führen.

Die Hauptforderung unseres Problems ist: die Coefficienten \(b_1\), \(b_2\), \(b_3\), \(\ldots\) der Reihe \Go{or-eq-2151-2}{(2)} als Functionen der Coefficienten \(a_1\), \(a_2\), \(a_3\), \(\ldots\) \NFolio{MB4}{592}der Reihe \Go{or-eq-2150-1}{(1)} auszudrücken; und dies geschieht durch folgende ganz leichte Rechnung. Aus \Go{or-eq-2150-1}{(1)} fliesst:
\[\begin{gathered}\begin{aligned}f(x^{2})&=a_1x^{2}+a_2x^{4}+a_3x^{6}+a_4x^{8}+\ldots\\f(x^{3})&=a_1x^{3}+a_2x^{6}+a_3x^{9}+\ldots\\f(x^{4})&=a_1x^{4}+a_2x^{8}+\ldots\\f(x^{5})&=a_1x^{5}+a_2x^{10}+\ldots\\f(x^{6})&=a_1x^{6}+a_2x^{12}+\ldots\end{aligned}\\\text{u. s. w.}\end{gathered}\]
Substituirt man diese Werthe von \(f(x^{2})\), \(f(x^{3})\), \(\ldots\) und von \(fx\) aus \Go{or-eq-2150-1}{(1)} selbst in die Gleichung \Go{or-eq-2151-2}{(2)}, so kommt:
\[\begin{array}{r|r|r|r|r|l}x=a_1b_1x+a_2b_1&x^{2}+a_3b_1&x^{3}+a_4b_1&x^{4}+a_5b_1&x^{5}+a_6b_1&x^{6}+\ldots\\+a_1b_2&+a_1b_3&+a_2b_2&+a_1b_5&+a_3b_2&\\&&+a_1b_4&&+a_2b_3&\\&&&&+a_1b_6&\end{array}\]

Das Fortgangsgesetz der Coefficienten dieser Reihe liegt am Tage. Ist nämlich der Coefficient von \(x^{m}\) zu bestimmen, so zerlege man die Zahl \(m\) auf alle möglichen Arten in zwei ganze positive Factoren. Jedes dieser Producte giebt dann ein Glied der gesuchten Coefficienten, indem man die zwei Factoren des Products als Indices der in einander zu multiplicirenden \(a\) und \(b\) nimmt.

Da die zuletzt erhaltene Gleichung für jeden Werth von \(x\) bestehen muss, so haben wir
\[\EqKey{or-eq-2155-3}\begin{gathered}\begin{aligned}&a_1b_1=1\\&a_2b_1+a_1b_2=0\\&a_3b_1+a_1b_3=0\\&a_4b_1+a_2b_2+a_1b_4=0\\&a_5b_1+a_1b_5=0\\&a_6b_1+a_3b_2+a_2b_3+a_1b_6=0\end{aligned}\\\text{u. s. w.}\end{gathered}\tag{3}\]
wodurch sich jedes \(b\) mit Hülfe der vorhergehenden \(b\) berechnen lässt.

Um hieraus die einzelnen \(b\) unabhängig von einander zu finden, setze man um grösserer Einfachheit willen \(a_1=1\), und es kommt:
\NFolio{MB4}{593}\[\EqKey{or-eq-2156-4}\begin{gathered}\begin{aligned}b_1&=1\\b_2&=-a_2\\b_3&=-a_3\\b_4&=-a_4+a_2a_2\\b_5&=-a_5\\b_6&=-a_6+a_3a_2+a_2a_3\\b_7&=-a_7\\b_8&=-a_8+a_4a_2+a_2a_4-a_2a_2a_2\end{aligned}\\\text{u. s. w.}\end{gathered}\tag{4}\]

\SecKey{14-s2}§. 2. Schon aus diesen wenigen Entwickelungen ist hinreichend abzunehmen, wie auch die Werthe der folgenden \(b\) aus \(a_2\), \(a_3\), \(\ldots\) zusammengesetzt sein werden. Man zerlege nämlich den Index \(m\) von \(b_m\) auf alle mögliche Arten in Factoren, indem man \(m\) selbst als höchsten Factor mitnimmt, die Einheit aber weglässt, und auch je zwei Zerlegungen, die sich nur durch die Folge ihrer Factoren unterscheiden, als zwei verschiedene betrachtet; oder wie man sich auch in der Sprache der Combinationslehre kurz ausdrücken kann: \Sp{Man bilde alle Variationen mit Wiederholungen zum Product \(m\)}. Aus jeder dieser Variationen ergiebt sich dann ein Glied in dem Werthe von \(b_m\) dadurch, dass man die Elemente der Variation zu den Indices von \(a\) nimmt, und dieses Glied erhält das positive oder negative Zeichen, je nachdem die Anzahl seiner Elemente gerade oder ungerade ist.

So sind z. B. alle Variationen zum Product \(12\):
\[12,\quad 2.6,\quad 3.4,\quad 4.3,\quad 6.2,\quad 2.2.3,\quad 2.3.2,\quad 3.2.2,\]
und daher
\[b_{12}=-a_{12}+2a_2a_6+2a_3a_4-3a_2a_2a_3.\]

Die allgemeine Richtigkeit dieses Gesetzes fliesst aus den recurrirenden Formeln \Go{or-eq-2155-3}{(3)} so leicht, dass es überflüssig sein würde, uns bei dem Beweise desselben aufzuhalten.

Dieselben Relationen zwischen den Coefficienten \(a\) und \(b\) würden übrigens auch dann erhalten worden sein, wenn man, so wie \Go{or-eq-2150-1}{(1)} und \Go{or-eq-2151-2}{(2)}, auf gleiche Art die allgemeineren Gleichungen
\[\begin{aligned}fx&=a_1Fx+a_2F(x^{2})+a_3F(x^{3})+\ldots\\Fx&=b_1fx+b_2f(x^{2})+b_3f(x^{3})+\ldots\end{aligned}\] \NFolio{MB4}{594}mit einander verglichen hätte. Finden daher zwischen den \(a\) und den \(b\) die Relationen \Go{or-eq-2155-3}{(3)} statt, so ist von diesen zwei Gleichungen die zweite eine Folge der ersten, und die erste eine Folge der zweiten, was auch im ersteren Falle \(Fx\), und im letzteren \(fx\), für eine Function von \(x\) sein mag.

Die Relationen \Go{or-eq-2155-3}{(3)} bestehen, wie man leicht wahrnimmt, auch dann noch, wenn man
\[\begin{aligned}&\text{für }a_2,\quad a_3,\quad a_4,\quad \ldots\text{ resp. }2^{n}a_2,\quad 3^{n}a_3,\quad 4^{n}a_4,\quad \ldots\text{ und}\\&\text{für }b_2,\quad b_3,\quad b_4,\quad \ldots\text{ resp. }2^{n}b_2,\quad 3^{n}b_3,\quad 4^{n}b_4,\quad \ldots\end{aligned}\]
substituirt, wo \(n\) eine beliebige positive oder negative, ganze oder gebrochene Zahl sein kann. Wenn daher
\[fx=a_1Fx+2^{n}a_2F(x^{2})+3^{n}a_3F(x^{3})+\ldots,\tag{\(A\)}\]
so ist auch
\[Fx=b_1fx+2^{n}b_2f(x^{2})+3^{n}b_3f(x^{3})+\ldots,\tag{\(A^{*}\)}\]
und umgekehrt.

Von noch grösserer Allgemeinheit als diese, sind folgende zwei zusammengehörige Gleichungen:
\[\begin{aligned}fx&=a_1Fx+c_2a_2F(x^{2})+c_3a_3F(x^{3})+\ldots\\Fx&=b_1fx+c_2b_2f(x^{3}\Sic{93})+c_3b_3f(x^{3})+\ldots\end{aligned}\tag{\(B\)}\]

In ihnen können die Coefficienten \(c_2\), \(c_3\), \(c_5\), \(\ldots\), deren Indices Primzahlen sind, nach Belieben bestimmt werden. Ein Coefficient \(c\), dessen Index eine zusammengesetzte Zahl ist, muss dann gleich genommen werden dem Producte aus den Coefficienten \(c\), deren Indices die einfachen Factoren jener zusammengesetzten Zahl sind, also
\[c_4=c_2^{2},\quad c_6=c_2.c_3,\quad \text{u. s. w.}\]
Die zwischen den \(a\) und den \(b\) erforderlichen Relationen sind dieselben, wie vorhin.

Um jetzt von dieser neuen Art der Reihenumkehrung ein sehr einfaches Beispiel zu geben, wollen wir
\[a_1=a_2=a_3=\ldots=1\]
setzen, also nach \Go{or-eq-2150-1}{(1)}
\[fx=x+x^{2}+x^{3}+\ldots,\text{ und daher }fx=\frac{x}{1-x}.\]
Mit diesen Werthen von \(a\) wird aber nach \Go{or-eq-2156-4}{(4)}:
\[\begin{gathered}b_1=1,\quad b_2=-1,\quad b_3=-1,\quad b_4=0,\\b_5=-1,\quad b_6=1,\quad b_7=-1,\quad b_8=0,\text{ u. s. w.}\end{gathered}\] \NFolio{MB4}{595}und daher nach \Go{or-eq-2151-2}{(2)}
\[\begin{aligned} x=\frac{x}{1-x}&-\frac{x^{2}}{1-x^{2}}-\frac{x^{3}}{1-x^{3}}-\frac{x^{5}}{1-x^{5}}+\frac{x^{6}}{1-x^{6}}-\frac{x^{7}}{1-x^{7}} \\ &+\frac{x^{10}}{1-x^{10}}-\frac{x^{11}}{1-x^{11}}-\frac{x^{13}}{1-x^{13}}+\ldots \end{aligned} \tag{C}\]

\SecKey{14-s3}§. 3. Man wird es gewiss sehr auffallend finden, dass die Coefficienten dieser Reihe, auch wenn man sie noch weiter fortsetzt, keine anderen als \(1\), \(0\), und \(-1\) sind. Der Grund dieses merkwürdigen Ergebnisses, und das Gesetz, nach welchem die Coefficienten \(1\), \(0\) und \(-1\) mit einander abwechseln, wird sich am leichtesten mit Hülfe der recurrirenden Formeln \Go{or-eq-2155-3}{(3)} entdecken lassen. Indem wir darin \(a_1\), \(a_2\), \(a_3\), \(\ldots=1\), und nächstdem, der ersten dieser Formeln zufolge, auch \(b_1=1\) setzen, werden dieselben:
\[\begin{gathered} 1+b_2=0, \quad 1+b_3=0, \quad 1+b_2+b_4=0, \quad 1+b_5=0, \\ 1+b_2+b_3+b_6=0, \quad 1+b_7=0, \quad \text{u. s. w.}, \end{gathered}\]
so dass überhaupt, wenn \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) alle von einander verschiedenen Factoren von \(m\) sind, man zur Bestimmung von \(b_m\) die Gleichung
\[1+b_{\alpha}+b_{\beta}+b_{\gamma}+\ldots+b_m=0\]
hat. Hieraus ist nun

1) ohne Weiteres ersichtlich, dass, wenn \(m\) eine Primzahl bedeutet, \(1+b_m=0\), und daher \(b_m=-1\) ist. Sei

2) \(m\) ein Product aus zwei einander nicht gleichen Primzahlen \(\alpha\) und \(\beta\), und habe also bloss \(\alpha\) und \(\beta\) zu Factoren, so gilt für \(b_{\alpha\beta}\) die Gleichung:
\[1+b_{\alpha}+b_{\beta}+b_{\alpha\beta}=0,\]
mithin
\[1+b_{\alpha}+b_{\beta}+b_{\alpha}\cdot b_{\beta}=b_{\alpha}\cdot b_{\beta}-b_{\alpha\beta}.\]

Es ist aber von den zwei Factoren \(1+b_{\alpha}\) und \(1+b_{\beta}\), in welche sich die linke Seite dieser Gleichung auflösen lässt, nach 1) jeder für sich gleich Null, folglich
\[b_{\alpha\beta}=b_{\alpha}\cdot b_{\beta}. \tag{a}\]

Von einer Zahl, welche ein Product aus drei verschiedenen Primzahlen \(\alpha\), \(\beta\), \(\gamma\) ist, erhält man sämmtliche Factoren durch Entwickelung des Products
\[(1+\alpha)(1+\beta)(1+\gamma),\] \NFolio{MB4}{596}und es ist daher
\[1+b_{\alpha}+b_{\beta}+b_{\gamma}+b_{\alpha\beta}+b_{\alpha\gamma}+b_{\beta\gamma}+b_{\alpha\beta\gamma}=0.\]
Setzt man darin, der Formel (\emph{a}) zufolge, statt \(b_{\alpha\beta}\), \(b_{\alpha\gamma}\), \(b_{\beta\gamma}\) resp. \(b_{\alpha}\cdot b_{\beta}\), \(b_{\alpha}\cdot b_{\gamma}\), \(b_{\beta}\cdot b_{\gamma}\), so kann man die Gleichung auch so schreiben:
\[(1+b_{\alpha})(1+b_{\beta})(1+b_{\gamma})=b_{\alpha}\cdot b_{\beta}\cdot b_{\gamma}-b_{\alpha\beta\gamma},\]
und da jeder der drei Factoren der linken Seite dieser Gleichung gleich Null ist, so hat man
\[b_{\alpha\beta\gamma}=b_{\alpha}\cdot b_{\beta}\cdot b_{\gamma}. \tag{b}\]

Hiermit lässt sich auf ganz ähnliche Art zeigen, dass, wenn \(\delta\) eine vierte, von \(\alpha\), \(\beta\), \(\gamma\) verschiedene Primzahl ist,
\[b_{\alpha\beta\gamma\delta}=b_{\alpha}\cdot b_{\beta}\cdot b_{\gamma}\cdot b_{\delta}, \tag{c}\]
u. s. w. Nun ist, nach 1), \(b_{\alpha}=b_{\beta}=b_{\gamma}=\text{ etc. }=-1\), und daher
\[b_{\alpha\beta}=+1, \quad b_{\alpha\beta\gamma}=-1, \quad b_{\alpha\beta\gamma\delta}=+1,\]
und so fort abwechselnd. Wenn demnach \(m\) das Product aus mehreren einander nicht gleichen Primzahlen ist, so ist \(b_m=\pm 1\), und zwar \(+1\) bei einer geraden, \(-1\) bei einer ungeraden Anzahl von Primzahlen.

3) Sei \(m=\alpha^{2}\), gleich dem Quadrat einer Primzahl, so hat \(m\) den Factor \(\alpha\), und es ist daher
\[1+b_{\alpha}+b_{\alpha^{2}}=0, \tag{d}\]
folglich, wegen \(1+b_{\alpha}=0\),
\[b_{\alpha^{2}}=0.\]

Eben so folgt, wenn \(m=\alpha^{3}\) ist, und daher \(\alpha\) und \(\alpha^{2}\) zu Factoren hat:
\[1+b_{\alpha}+b_{\alpha^{2}}+b_{\alpha^{3}}=0,\]
mithin, wegen (\emph{d}), \(b_{\alpha^{3}}=0\); und auf gleiche Art erhellet, dass überhaupt, wenn \(m\) die Potenz einer Primzahl ist,
\[b_m=0\]
ist.

\SecKey{14-s4}§. 4. Wir haben jetzt noch den allgemeinen Fall zu untersuchen, wo \(m\) aus mehreren, zum Theil einander gleichen, zum Theil verschiedenen Primzahlen zusammengesetzt ist. Sei daher
\[m=\alpha^{p}\beta^{q}\gamma^{r}\ldots\zeta^{z},\] \NFolio{MB4}{597}also \(p\), \(q\), \(r\), \(\ldots\) \(z\) positive ganze Zahlen, von denen wenigstens Eine grösser als \(1\) ist. Auch ist darunter der vorige Fall, wo \(m=\alpha^{p}\), als ein specieller mitbegriffen. Die Anzahl aller einfachen Factoren, in welche \(m\) aufgelöst werden kann, ist \(=p+q+r+\ldots+z\), und werde mit \(N\) bezeichnet. Ich behaupte nun, dass für ein \(m\) von der angegebenen Beschaffenheit immer \(b_m=0\) ist, und werde dies beweisen, indem ich zeige, dass wenn die Behauptung für alle Formen gilt, welche \(m\) bei allen Werthen von \(N\), die kleiner als eine gewisse Zahl \(M\) sind, haben kann, die Behauptung auch für \(N=M\) richtig ist.

Sämmtliche Factoren von \(\alpha^{p}\beta^{q}\gamma^{r}\ldots\zeta^{z}\) sind einerlei mit den Gliedern, welche durch Entwickelung des Products
\[(1+\alpha+\alpha^{2}+\ldots+\alpha^{p})(1+\beta+\beta^{2}+\ldots+\beta^{q})(1+\gamma+\gamma^{2}+\ldots+\gamma^{r})\ldots(1+\zeta+\ldots\Sic{94}\zeta^{z})\]
erhalten werden, und es ist folglich
\[\begin{gathered} 1+b_{\alpha}+b_{\beta}+\ldots+b_{\zeta}+b_{\alpha\beta}+b_{\alpha\gamma}+b_{\beta\gamma}+\ldots+b_{\alpha\beta\gamma}+\ldots \\ +b_{\alpha\beta\gamma\ldots\zeta}+S+b_{\alpha^{p}\beta^{q}\gamma^{r}\ldots\zeta^{z}}=0, \end{gathered}\]
wo \(S\) die Summe aller durch die angezeigte Entwickelung entstehenden Glieder von der Form \(b_n\) bedeutet, in denen \(n\) dieselbe Beschaffenheit, wie die vorhin von \(m\) bemerkte, hat, nur dass dabei die Summe der Exponenten der Primzahlen nie die Summe der Exponenten \(p\), \(q\), \(r\), \(\ldots\) \(z\) im letzten Gliede der Reihe erreicht. Nun sind von den ersten Gliedern der Reihe bis mit zum Gliede \(b_{\alpha\beta\gamma\ldots\zeta}\) die Indices sämmtliche Factoren des aus den nicht potenzirten Primzahlen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\zeta\) zusammengesetzten Products, und es ist mithin die Summe dieser Glieder nach 2) für sich gleich Null. Wenn folglich jedes der unter \(S\) begriffenen Glieder gleich Null ist, so muss auch das letzte Glied \(b_{\alpha^{p}\beta^{q}\ldots\zeta^{z}}\) selbst Null sein, wie zu erweisen war.

Aus dem in 3) gefundenen \(b_{\alpha^{2}}=0\) folgt daher
\[b_{\alpha^{2}\beta}=0,\]
und hieraus und aus \(b_{\alpha^{3}}=0\):
\[b_{\alpha^{3}\beta}=0, \quad b_{\alpha^{2}\beta^{2}}=0, \quad b_{\alpha^{2}\beta\gamma}=0,\]
und hieraus und aus \(b_{\alpha^{4}}=0\):
\[b_{\alpha^{4}\beta}, \quad b_{\alpha^{3}\beta^{2}}, \quad b_{\alpha^{3}\beta\gamma}, \quad b_{\alpha^{2}\beta^{2}\gamma}, \quad b_{\alpha^{2}\beta\gamma\delta}=0,\]
u. s. w.

In der Reihe (\(C\)) des \Go{or-14-s2}{§. 2}, deren allgemeines Glied \(\frac{x^{m}}{1-x^{m}}\) und deren Summe \(=x\) ist, herrscht demnach das Gesetz:

\NFolio{MB4}{598}\emph{Dass für \(m=1\) und für jedes \(m\), welches ein Product aus einer geraden Anzahl von einander verschiedener Primzahlen ist, der Coefficient des Gliedes gleich \(1\) ist, dass jedes Glied, dessen \(m\) eine Primzahl selbst, oder ein Product aus einer ungeraden Menge sich nicht gleicher Primzahlen ist, den Coefficienten \(-1\) hat, und dass endlich alle Glieder wegfallen, deren Exponenten Quadrate oder höhere Potenzen von Primzahlen zu Factoren haben.}

Wir entwickelten dieses Gesetz mit Hülfe der recurrirenden Formeln \Go{or-eq-2155-3}{(3)}. Indessen wird es nicht unnütz sein, hierbei auch den independenten Bestimmungen \Go{or-eq-2156-4}{(4)} Aufmerksamkeit zu schenken. Da gegenwärtig
\[a_2=a_3=a_4=\text{ etc. }=1\]
ist, so ist nach den Formeln \Go{or-eq-2156-4}{(4)} und nach dem, was zunächst über sie bemerkt worden:
\[\begin{aligned} b_m=-1+{}&\text{der Anzahl der Binionen oder der Variationen} \\ &\text{der zweiten Classe, }-\text{ der Anzahl der Ternionen, oder der} \\ &\text{Variationen der dritten Classe, }+\text{ u. s. w.}, \end{aligned}\]
welche mit Wiederholungen zum Product \(m\) gebildet werden können. Hieraus, und weil die erste Classe bloss aus der Zahl \(m\) besteht, mithin die Anzahl der Unionen \(=1\) ist, fliesst in Verbindung mit dem Vorhergehenden folgender bemerkenswerthe Satz:

\emph{Bildet man alle Variationen mit Wiederholungen zu einem bestimmten Producte \(m\), und ordnet diese Variationen nach Classen, wobei die Zahl \(m\) selbst die erste Classe ausmacht, die Einheit aber als Factor ausgeschlossen bleibt} (indem sonst die Menge der Variationen unendlich sein würde), \emph{so ist die Anzahl der Variationen in den geraden Classen der Anzahl der Variationen in den ungeraden entweder gleich, oder um \(1\) grösser, oder um \(1\) kleiner als die letztere, je nachdem von den einfachen Factoren von \(m\) einige, oder auch alle, einander gleich sind, oder \(m\) ein Product aus sämmtlich von einander verschiedenen Primzahlen ist, und dann die Menge dieser Primzahlen entweder gerade oder ungerade ist.}

\SecKey{14-s5}§. 5. Dieser Satz steht in nahem Zusammenhang mit dem analogen Satze bei Variationen mit Wiederholungen zu einer bestimmten \Sp{Summe} \(m\). Die erste Classe dieser Variationen hat bloss eine Complexion, nämlich \(m\) selbst, die zweite Classe besteht aus den Variationen:
\[1, m-1; \quad 2, m-2; \quad 3, m-3; \ldots \quad m-2, 2; \quad m-1, 1;\] \NFolio{MB4}{599}und die Anzahl derselben ist \(=m-1\); die Anzahl der Variationen der dritten Classe findet sich \(=\frac{m-1.m-2}{1.2}\); u. s. w.; und weil
\[1-(m-1)+\frac{m-1.m-2}{1.2}-\ldots=(1-1)^{m-1}=0,\]
\emph{so ist bei Variationen mit Wiederholungen zu einer bestimmten Summe, die Anzahl der Variationen in den geraden Classen der Variationszahl in den ungeraden Classen immer gleich}, --- statt dass bei Variationen zu einem bestimmten \Sp{Product} die eine Zahl bald der anderen gleich, bald um \(1\) grösser, bald um \(1\) kleiner als die andere war.

Die Variationen zu bestimmten Summen sind in den Schriften über die Combinationslehre zur Genüge behandelt worden, während über Variationen zu bestimmten Producten, wenigstens unter diesem Namen, noch keine Untersuchungen angestellt sein dürften. Gleichwohl ist aber auch von letzteren Variationen der Nutzen nicht zu verkennen, wie unter Anderem schon daraus hervorgeht, dass die Aufgabe, alle Variationen der \(n\)-ten Classe zum Product \(\alpha^{p}\beta^{q}\gamma^{r}\ldots\) zu finden, ganz einerlei ist mit der Aufgabe, \(p+q+r+\ldots\) Elemente, von denen \(p\) Elemente unter sich, \(q\) Elemente unter sich, u. s. w. gleich sind, auf alle mögliche Arten in \(n\) verschiedene Fächer zu vertheilen. Auf dieselbe Art ist auch die Bildung der \(n\)-ten Classe von Variationen zur Summe \(p\) offenbar nicht verschieden von der Forderung: \(p\) einander gleiche Elemente auf alle mögliche Arten in \(n\) Fächer zu vertheilen; woraus man zugleich ersieht, dass das Variiren zu einer bestimmten Summe als ein specieller Fall des Variirens zu einem bestimmten Producte betrachtet werden kann.

Der so eben erhaltene Satz von Variationen zu bestimmten Producten möchte vielleicht einer der merkwürdigsten in diesem noch nicht bebauten Felde der Combinationslehre sein. Obschon er nun durch die vorhergehenden Betrachtungen ganz bündig erwiesen ist, so will ich doch einen zweiten Beweis noch mittheilen, der in höherem Grade, als der vorige, auf der Natur der Variationen selbst beruht, und uns zugleich noch eine andere mit jener verwandte Eigenschaft dieser Variationen entdecken lassen wird.

\SecKey{14-s6}§. 6. Sei das Product, zu welchem man Variationen bilden will, zuerst eine Potenz einer Primzahl, also \(=\alpha^{p}\), wo \(p>1\). Irgend eine Classe der Variationen zu diesem Product wird man erhalten, wenn man die ebensovielte Classe von Variationen zur Summe \(p\) \NFolio{MB4}{600}entwickelt, und die Elemente dieser Variationen zu Exponenten von \(\alpha\) nimmt. So ergiebt sich z. B. die zweite Classe:
\[\alpha^{1}.\alpha^{p-1}, \quad \alpha^{2}.\alpha^{p-2}, \ldots \alpha^{p-2}.\alpha^{2}, \quad \alpha^{p-1}.\alpha^{1}.\]

Die Anzahl der Variationen in der \(n\)-ten Classe zum Product \(\alpha^{p}\) ist mithin der Variationenzahl der \(n\)-ten Classe zur Summe \(p\) gleich. Da nun, wie vorhin bemerkt worden, beim Variiren zu einer bestimmten Summe die Anzahl der Variationen in den geraden Classen der Anzahl der Variationen in den ungeraden gleich ist, so muss dasselbe auch beim Variiren zu einem Product gelten, welches eine Potenz einer Primzahl ist.

Werde jetzt die Anzahl von Variationen zu einem Product \(m\), welche resp. in der ersten, zweiten, dritten, \(\ldots\) \(n\)-ten Classe enthalten sind, durch \(A_m\), \(B_m\), \(C_m\), \(\ldots\) \(N_m\) bezeichnet. Sei \(n\) die Anzahl der einander sämmtlich oder nur theilweise gleichen, oder durchweg von einander verschiedenen Primzahlen, aus denen \(m\) zusammengesetzt ist; also die \(n\)-te Classe die höchste. Sei ferner \(\alpha\) eine in \(m\) nicht mit enthaltene Primzahl, und werden die Mengen der Variationen zum Product \(m\alpha\) nach den verschiedenen Classen, deren höchste die \((n+1)\)-ste ist, gleicherweise durch \(A_{m\alpha}\), \(B_{m\alpha}\), \(\ldots\) \(\overset{+1}{N}_{m\alpha}\) ausgedrückt. Alsdann wird sein
\[\begin{aligned} A_{m\alpha}&=A_m=1, \\ B_{m\alpha}&=2A_m+2B_m, \\ C_{m\alpha}&=3B_m+3C_m, \\ \hdotsfor{2} \\ N_{m\alpha}&=n\overset{-1}{N}_m+nN_m, \\ \overset{+1}{N}_{m\alpha}&=(n+1)N_m. \end{aligned}\]

Denn die zweite Classe zum Product \(m\alpha\) findet sich, indem man erstlich die erste Classe zum Product \(m\), d. i. \(m\) selbst nimmt, und diesem das eine Mal \(\alpha\) vor-, das andere Mal nachsetzt. Dies giebt:
\[2=2A_m \text{ Variationen: } \alpha, m \text{ und } m, \alpha.\]
Die übrigen Variationen der zweiten Classe zum Product \(m\alpha\) erhält man aus den Variationen derselben Classe zum Product \(m\), indem man von den zwei Elementen einer solchen Variation, --- sie seien \(f\), \(g\), und daher \(fg=m\), --- das eine Mal das eine, das andere Mal das andere Element mit \(\alpha\) verbindet: also \(f\alpha.g\) und \(f.g\alpha\). Jede dieser \(B_m\) Variationen giebt daher zwei, und sämmtliche \(B_m\) geben \(2B_m\) Variationen der zweiten Classe zum Product \(m\alpha\), so dass \NFolio{MB4}{601}die Anzahl aller dieser Variationen überhaupt
\[=2A_m+2B_m\]
ist. Eben so bekommt man aus jeder der \(B_m\) Variationen, wie \(f.g\), drei:
\[\alpha.f.g, \quad f.\alpha.g, \quad f.g.\alpha,\]
und aus jeder der \(C_m\) Variationen, wie \(h.i.k\), wenn \(hik=m\) ist, ebenfalls drei, nämlich
\[h\alpha.i.k, \quad h.i\alpha.k, \quad h.i.k\alpha,\]
der \(C_{m\alpha}\) Variationen; folglich u. s. w.

Addiren wir nun die obigen Gleichungen mit abwechselnden Zeichen und setzen das Aggregat, mit dessen Werthbestimmung wir uns jetzt beschäftigen:
\[A_m-B_m+C_m-\ldots\pm N_m=S_m,\]
und eben so
\[A_{m\alpha}-B_{m\alpha}+C_{m\alpha}-\ldots\mp\overset{+1}{N}_{m\alpha}=S_{m\alpha},\]
so kommt
\[S_{m\alpha}=-S_m.\]

Nun ist nach dem Vorigen, und wenn \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) von einander verschiedene Primzahlen bedeuten:
\[S_{\alpha^{p}}=0,\]
folglich auch
\[S_{\alpha^{p}\beta}=0, \quad \text{folglich } S_{\alpha^{p}\beta\gamma}=0, \quad S_{\alpha^{p}\beta\gamma\delta}=0, \quad \text{u. s. w.}\]

Ist ferner \(m\) eine Primzahl \(=\alpha\), so sind
\[B_m, C_m, \ldots=0,\]
folglich
\[S_{\alpha}=A_{\alpha}=1, \quad S_{\alpha\beta}=-S_{\alpha}=-1, \quad S_{\alpha\beta\gamma}=-S_{\alpha\beta}=1,\]
u. s. w. --- Alles übereinstimmend mit den schon oben auf andere Weise erhaltenen Resultaten.

\SecKey{14-s7}§. 7. Es bleiben uns daher noch diejenigen Werthe von \(S_m\) zu bestimmen übrig, bei welchen \(m\) zwei oder mehrere Potenzen von Primzahlen zu Factoren hat. Sei zu dem Ende \(m\) eine beliebige Zahl, \(\alpha\) eine in \(m\) nicht mit enthaltene Primzahl, und suchen wir \NFolio{MB4}{602}aus den Variationen zum Product \(m\) die Variationen zum Product \(m\alpha^{p}\) herzuleiten. Zuerst ist
\[\EqKey{or-eq-2190-1}A_{m\alpha^{p}}=A_m. \tag{1}\]

Die \Sp{zweite} Classe zum Product \(m\alpha^{p}\) wird sich ergeben:

\Sp{Erstens} aus der ersten Classe zum Product \(m\), d. i. aus \(m\) allein, indem wir daraus Variationen von den Formen
\[m\alpha^{q}.\alpha^{r} \text{ und } \alpha^{r}.m\alpha^{q}\]
ableiten, wo für \(q\) nach und nach die Werthe \(0\), \(1\), \(2\), \(\ldots\) \(p-1\), und für \(r\) die Werthe \(1\), \(2\), \(\ldots\) \(p\) zu setzen sind, jedoch so, dass immer \(q+r=p\). Die Anzahl dieser Variationen, welche \(a\) heisse, wird offenbar eine bloss von \(p\) abhängige Zahl sein.

\Sp{Zweitens} aus der zweiten Classe zum Product \(m\). Sei nämlich \(f.g\) irgend eine Variation dieser Classe, also \(fg=m\). Alle daraus fliessenden Variationen sind dann von der Form
\[f\alpha^{q}.g\alpha^{r}, \quad \text{wo } q=0, 1, 2, \ldots p, \quad r=0, 1, 2, \ldots p,\]
und immer \(q+r=p\) ist. Die Anzahl derselben wird mithin gleichfalls bloss von \(p\) abhängen, und heisse \(b\). Eben so viel Variationen der zweiten Classe zu \(m\alpha^{p}\) werden aber auch aus jeder anderen Variation der zweiten Classe zum Product \(m\) hervorgehen. Die Anzahl aller ersteren aus den letzteren entstehenden Variationen ist daher \(=bB_m\); und folglich überhaupt
\[\EqKey{or-eq-2193-2}B_{m\alpha^{p}}=aA_m+bB_m. \tag{2}\]

Auf gleiche Art werden alle Variationen der \Sp{dritten} Classe zum Product \(m\alpha^{p}\) aus den Variationen der drei ersten Classen zum Product \(m\) sich ergeben, und zwar aus jeder Variation einer und derselben Classe gleich viel, so dass wir setzen können:
\[\EqKey{or-eq-2194-3}C_{m\alpha^{p}}=a'A_m+b'B_m+c'C_m, \tag{3}\]
wo \(a'\), \(b'\), \(c'\) nur von \(p\) abhängige Zahlen sind; \(b'\) z. B. die Menge derjenigen Variationen der dritten Classe zu \(m\alpha^{p}\), welche aus einer und derselben, gleichviel welcher, Variation der zweiten Classe zum Product \(m\) fliessen.

Eben so wird sein:
\[\EqKey{or-eq-2195-4}D_{m\alpha^{p}}=a''A_m+b''B_m+c''C_m+d''D_m, \tag{4}\]
wo \(a''\), \(b''\), \(c''\), \(d''\) gleichfalls nur von \(p\) abhängen; u. s. w.

Man addire jetzt die Gleichungen \Go{or-eq-2190-1}{(1)}, \Go{or-eq-2193-2}{(2)}, \Go{or-eq-2194-3}{(3)}, \Go{or-eq-2195-4}{(4)}, u. s. w. mit abwechselnden Zeichen, und man erhält:
\NFolio{MB4}{603}\[\begin{aligned} S_{m\alpha^{p}}={}&(1-a+a'-a''+\ldots)A_m-(b-b'+b''-\ldots)B_m \\ &+(c'-c''+\ldots)C_m-(d''-\ldots)D_m+\text{etc.} \end{aligned}\]

Sei nun zuerst \(m\) eine Primzahl, so sind
\[A_m=1, \quad B_m, C_m, D_m, \ldots=0,\]
und, wie wir vorhin sahen, \(S_{m\alpha^{p}}=0\), folglich nach gegenwärtiger Formel:
\[1-a+a'-a''+\ldots=0,\]
und auch dann noch \(=0\), wenn \(m\) keine Primzahl ist, weil \(a\), \(a'\), \(a''\), \(\ldots\) bloss von \(p\) abhängen. Mithin ist allgemein:
\[S_{m\alpha^{p}}=-(b-b'+b''-\ldots)B_m+(c'-c''+\ldots)C_m-(d''-\ldots)D_m+\text{etc.}\]

Sei zweitens \(m\) ein Product aus zwei verschiedenen Primzahlen, so werden, \(B_m\) ausgenommen,
\[C_m, D_m, \ldots=0,\]
und da nach dem Vorigen auch für diesen Fall \(S_{m\alpha^{p}}=0\) ist, so muss die von \(m\) unabhängige Zahl
\[\Sic{95}-b'+b''-\ldots=0\]
sein.

Eben so wird bewiesen, indem man \(m\) aus drei, vier und mehreren von einander verschiedenen Primzahlen zusammengesetzt sein lässt, dass auch
\[c'-c''+\ldots=0, \quad \text{u. s. w.}\]
Folglich ist allgemein
\[S_{m\alpha^{p}}=0,\]
was auch \(m\) für eine ganze positive Zahl sein mag, und unser Satz ist somit von Neuem vollkommen dargethan.

\SecKey{14-s8}§. 8. Um den letzten Theil dieses Beweises noch durch ein Beispiel zu erläutern, wollen wir \(p=2\) setzen. Hiermit findet sich:
\[\begin{array}{rlrlrlrlrl} A_{m\alpha^{2}}={}&A_m, \\ B_{m\alpha^{2}}={}&4A_m&+&3B_m, \\ C_{m\alpha^{2}}={}&3A_m&+&9B_m&+&6C_m, \\ D_{m\alpha^{2}}={}&&&6B_m&+&16C_m&+&10D_m, \\ E_{m\alpha^{2}}={}&&&&&10C_m&+&25D_m&+&15E_m, \\ &&&\text{u. s. w.}&&\text{u. s. w.} \end{array}\]

\NFolio{MB4}{604}In der That erhält man aus der ersten Classe zu \(m\), d. i. aus \(m\) selbst, \(4=4A_m\) Variationen der zweiten Classe zu \(m\alpha^{2}\), nämlich:
\[m\alpha^{2}\Sic{96}, \quad \alpha^{2}.m, \quad m\alpha.\alpha, \quad \alpha.m\alpha,\]
und \(3=3A_m\) Variationen der dritten Classe zu \(m\alpha^{2}\), nämlich:
\[m.\alpha.\alpha, \quad \alpha.m.\alpha, \quad \alpha.\alpha.m,\]
keine Variationen aber der höheren Classen zu \(m\alpha^{2}\), indem hierzu eine höhere Potenz von \(\alpha\), als die zweite, erforderlich ist.

Ist ferner \(f.g\) eine der \(B_m\) Variationen, so bilden sich hieraus drei von den \(B_{m\alpha^{2}}\) Variationen:
\[f\alpha^{2}.g, \quad f.g\alpha^{2}, \quad f\alpha.g\alpha;\]
\(9\) von den \(C_{m\alpha^{2}}\) Variationen:
\[\begin{gathered} \alpha^{2}.f.g, \quad \alpha.f\alpha.g, \quad \alpha.f.g\alpha, \\ f.\alpha^{2}.g, \quad f\alpha.\alpha.g, \quad f.\alpha.g\alpha, \\ f.g.\alpha^{2}, \quad f\alpha.g.\alpha, \quad f.g\alpha.\alpha; \end{gathered}\]
\(6\) von den \(D_{m\alpha^{2}}\) Variationen:
\[\begin{gathered} \alpha.\alpha.f.g, \quad \alpha.f.\alpha.g, \quad f.\alpha.\alpha.g, \\ \alpha.f.g.\alpha, \quad f.\alpha.g.\alpha, \quad f.g.\alpha.\alpha; \end{gathered}\]
keine aber von den höheren Classen zu \(m\alpha^{2}\).

Aehnlicher Weise lassen sich auch die Coefficienten von \(C_m\), \(D_m\), \(\ldots\) in den obigen Gleichungen verificiren.

Die Anzahl dieser Gleichungen ist immer der Zahl der Variationen höchster Classe zum Product \(m\alpha^{p}\), also der Anzahl aller einfachen Factoren dieses Products gleich, mithin \(=p+q\), wenn \(m\) sich in \(q\) einfache Factoren auflösen lässt. Die \(q\)-te Classe ist die höchste, welche zum Product \(m\) gebildet werden kann, also die höchste, welche auf der rechten Seite der Gleichungen vorkommt. Sei z. B. wie vorhin \(p=2\), und enthalte \(m\) drei einfache Factoren, so reduciren sich die vorigen Gleichungen auf folgende fünf:
\[\begin{array}{rlrlrl} A_{m\alpha^{2}}={}&A_m, \\ B_{m\alpha^{2}}={}&4A_m&+&3B_m, \\ C_{m\alpha^{2}}={}&3A_m&+&9B_m&+&6C_m, \\ D_{m\alpha^{2}}={}&&&6B_m&+&16C_m, \\ E_{m\alpha^{2}}={}&&&&&10C_m. \end{array}\]

Addirt man dieselben mit abwechselnden Zeichen, so werden, übereinstimmend mit dem obigen allgemeinen Beweise, die Coefficienten von \(A_m\), \(B_m\), \(C_m\) einzeln gleich Null.

\NFolio{MB4}{605}Dieses sich Aufheben der Coefficienten von \(A_m\), \(\ldots\) kann uns zur Aufstellung eines neuen Satzes Gelegenheit geben. Denn um anfangs nur die Coefficienten \(3\), \(9\), \(6\) von \(B_m\) zu berücksichtigen, so erhielten wir diese Zahlen als die Mengen von Variationen in der \(2\)-ten, \(3\)-ten und \(4\)-ten Classe zum Product \(fg\alpha^{2}\), wobei jedoch die Elemente \(f\), \(g\) niemals in einem Factor mit einander verbunden vorkamen, auch ihre Folge, \(g\) nach \(f\), immer dieselbe blieb. Ziehen wir auf gleiche Weise auch die Coefficienten von \(C_m\), \(D_m\), etc. in Betracht, setzen die Potenz von \(\alpha\) allgemein \(=p\), und nehmen, was hier auf die Menge der Variationen keinen Einfluss hat, die Zahlen \(f\), \(g\), \(\ldots\) insgesammt einander gleich, jede \(=\beta\), ihre Menge \(=q\), so können wir den aus diesen Betrachtungen hervorgehenden Satz also ausdrücken:

\emph{Bildet man alle Variationen zum Product \(\alpha^{p}\beta^{q}\), so jedoch, dass in keinem Factor einer dieser Variationen \(\beta\) in einer höheren Potenz, als der ersten, vorkommt, und ordnet man die Variationen nach Classen, wobei also die \(q\)-te die niedrigste, und die \((p+q)\)-te die höchste Classe ist, so ist die Anzahl der Variationen in den geraden Classen der Anzahl in den ungeraden gleich.}

\SecKey{14-s9}§. 9. Aus der in \Go{or-14-s2}{§. 2}, (\(C\)) erhaltenen merkwürdigen Reihe
\[\EqKey{or-eq-2208-1}x=\frac{x}{1-x}-\frac{x^{2}}{1-x^{2}}-\frac{x^{3}}{1-x^{3}}-\frac{x^{5}}{1-x^{5}}+\frac{x^{6}}{1-x^{6}}-\ldots \tag{1}\]
lassen sich eine unzählige Menge anderer summirbarer Reihen ableiten, von denen ich hier nur diejenigen anführen will, die ihrer Einfachheit halber mir von Interesse zu sein geschienen haben.

Durch Division mit \(x\) wird die Reihe
\[\EqKey{or-eq-2209-1S}1=\frac{1}{1-x}-\frac{x}{1-x^{2}}-\frac{x^{2}}{1-x^{3}}-\frac{x^{4}}{1-x^{5}}+\ldots \tag{1*}\]
Hierin \(x\) negativ genommen, erhält man:
\[1=\frac{1}{1+x}+\frac{x}{1-x^{2}}-\frac{x^{2}}{1+x^{3}}-\frac{x^{4}}{1+x^{5}}+\ldots,\]
und wenn man diese Gleichung Glied für Glied zu der vorigen addirt, dann mit \(2\) dividirt und zuletzt \(y\) für \(x^{2}\) schreibt:
\[\EqKey{or-eq-2209-2}1=\frac{1}{1-y}-\frac{y}{1-y^{3}}-\frac{y^{2}}{1-y^{5}}-\frac{y^{3}}{1-y^{7}}-\frac{y^{5}}{1-y^{11}}-\frac{y^{6}}{1-y^{13}}+\ldots \tag{2}\]

Jedes Glied dieser Reihe hat die Form \(\pm\frac{y^{\frac{1}{2}(m-1)}}{1-y^{m}}\), wo \(m\) jede ungerade Zahl ist, die entweder eine Primzahl oder ein Product aus \NFolio{MB4}{606}mehreren verschiedenen Primzahlen ist. Das Vorzeichen bestimmt sich wie, im Vorigen, nach der geraden oder ungeraden Menge der Factoren von \(m\).

Setzt man \(-y\) für \(y\), so geht \Go{or-eq-2209-2}{(2)} über in:
\[\EqKey{or-eq-2211-3}1=\frac{1}{1+y}+\frac{y}{1+y^{3}}-\frac{y^{2}}{1+y^{5}}+\frac{y^{3}}{1+y^{7}}+\frac{y^{5}}{1+y^{11}}-\frac{y^{6}}{1+y^{13}}-\ldots, \tag{3}\]
wo die Glieder einerlei oder entgegengesetzte Vorzeichen mit den gleichstelligen Gliedern in \Go{or-eq-2209-2}{(2)} haben, je nachdem \(m\) von der Form \(4p+1\) oder \(4p-1\) ist.

Man addire \Go{or-eq-2209-2}{(2)} und \Go{or-eq-2211-3}{(3)}, dividire durch \(2\) und setze \(z\) für \(y^{2}\), so kommt:
\[\EqKey{or-eq-2212-4}1=\frac{1}{1-z}-\frac{z^{2}}{1-z^{3}}-\frac{z}{1-z^{5}}-\frac{z^{5}}{1-z^{7}}-\frac{z^{8}}{1-z^{11}}-\frac{z^{3}}{1-z^{13}}+\ldots \tag{4}\]
Die Nenner und die Vorzeichen sind hier dieselben wie in \Go{or-eq-2209-2}{(2)}, die Exponenten der Zähler aber \(=\frac{1}{4}(m-1)\) oder \(=\frac{1}{4}(3m-1)\), je nachdem \(m\) oder der Exponent im Nenner von der Form \(4p+1\) oder \(4p-1\) ist.

Nach demselben Verfahren, durch welches \Go{or-eq-2209-2}{(2)} aus \Go{or-eq-2209-1S}{(1*)}, und \Go{or-eq-2212-4}{(4)} aus \Go{or-eq-2209-2}{(2)} abgeleitet wurde, kann nun aus \Go{or-eq-2212-4}{(4)} eine neue Reihe, aus dieser abermals eine neue, und so fort ohne Ende, entwickelt werden.

Wir wollen jetzt in der Reihe \Go{or-eq-2208-1}{(1)}, von welcher wir ausgegangen sind, \(x^{2}\) für \(x\) schreiben, also:
\[x^{2}=\frac{x^{2}}{1-x^{2}}-\frac{x^{4}}{1-x^{4}}-\frac{x^{6}}{1-x^{6}}-\frac{x^{10}}{1-x^{10}}+\frac{x^{12}}{1-x^{12}}-\ldots \tag{a}\]
und dieses Ergebniss zu \Go{or-eq-2208-1}{(1)} addiren. Hiermit findet sich
\[\begin{gathered} x+x^{2}= \\ =\frac{x}{1-x}-\frac{x^{3}}{1-x^{3}}-\frac{x^{4}}{1-x^{4}}-\frac{x^{5}}{1-x^{5}}-\frac{x^{7}}{1-x^{7}}-\frac{x^{11}}{1-x^{11}}+\frac{x^{12}}{1-x^{12}}-\ldots, \end{gathered} \tag{5}\]
eine Reihe, die sogleich aus \Go{or-eq-2208-1}{(1)} hervorgeht, wenn man alle in \Go{or-eq-2208-1}{(1)} vorkommenden geraden Exponenten verdoppelt.

Subtrahirt man (\emph{a}) von \Go{or-eq-2208-1}{(1)} Glied für Glied, so kommt
\[x-x^{2}=\frac{x}{1-x^{2}}-\frac{x^{2}}{1-x^{4}}-\frac{x^{3}}{1-x^{6}}-\frac{x^{5}}{1-x^{10}}+\frac{x^{6}}{1-x^{12}}-\ldots, \tag{6}\]
und wenn man von \Go{or-eq-2208-1}{(1)} das Doppelte von (\emph{a}) abzieht:
\[x-2x^{2}=\frac{x}{1+x}-\frac{x^{2}}{1+x^{2}}-\frac{x^{3}}{1+x^{3}}-\frac{x^{5}}{1+x^{5}}+\frac{x^{6}}{1+x^{6}}-\ldots \tag{7}\]

In wiefern sich diese zwei Reihen von \Go{or-eq-2208-1}{(1)} unterscheiden, fällt in die Augen und bedarf keiner Erörterung.

\SecKey{14-s10}\NFolio{MB4}{607}§. 10. Eine Transformation von noch anderer Art wird dadurch bewerkstelligt, dass man in \Go{or-eq-2208-1}{(1)}
\[x=r(\cos\varphi+i\sin\varphi), \quad \text{wo } i=\sqrt{-1},\]
setzt. Hiermit wird
\[x^{m}=r^{m}(\cos m\varphi+i\sin m\varphi), \quad \frac{x^{m}}{1-x^{m}}=\frac{r^{m}(\cos m\varphi+i\sin m\varphi)-r^{2m}}{1-2r^{m}\cos m\varphi+r^{2m}},\]
und man erhält, nachdem man für \(x\) diese Functionen von \(r\) und \(\varphi\) in \Go{or-eq-2208-1}{(1)} substituirt und hierauf das Reelle vom Imaginären abgesondert hat, folgende zwei Gleichungen:
\[r\cos\varphi=\frac{r\cos\varphi-r^{2}}{1-2r\cos\varphi+r^{2}}-\frac{r^{2}\cos 2\varphi-r^{4}}{1-2r^{2}\cos 2\varphi+r^{4}}-\text{etc.} \tag{8}\]
\[r\sin\varphi=\frac{r\sin\varphi}{1-2r\cos\varphi+r^{2}}-\frac{r^{2}\sin 2\varphi}{1-2r^{2}\cos 2\varphi+r^{4}}-\text{etc.} \tag{9}\]

Eine neue reichhaltige Quelle summirbarer Reihen eröffnet sich, wenn wir die allgemeineren Gleichungen (\(A\)) u. (\(A\)*) des \Go{or-14-s2}{§. 2} zu Hülfe nehmen. Werden
\[a_1, a_2, a_3, \ldots=1\]
gesetzt, so sind
\[b_1=1, \quad b_2=-1, \quad b_3=-1, \quad b_4=0, \quad b_5=-1, \quad b_6=1, \quad \text{u. s. w.}\]
und man hat daher allgemein, wenn
\[\begin{aligned} &fx=Fx+2^{n}F(x^{2})+3^{n}F(x^{3})+4^{n}F(x^{4})+\ldots \\ &\text{ist,} \\ &Fx=fx-2^{n}f(x^{2})-3^{n}f(x^{3})-5^{n}f(x^{5})+6^{n}f(x^{6})-\ldots \end{aligned} \tag{I}\]

Setzt man hierin\Fn{Vergl. hierzu \Sp{Riemann} im Jahrgange 1859 der \emph{Berliner Monatsberichte} S. 679, und \Sp{Thoman} in den \emph{Comptes rendus} der Pariser Akademie, nebst Bericht von \Sp{Cauchy}, Bd. 30, S. 162. A. d. H.}
\[F(x)=x, \quad \text{und } n=-1,\]
so wird
\[f(x)=x+\frac{1}{2}x^{2}+\frac{1}{3}x^{3}+\ldots=-\log(1-x),\]
und daher
\[\EqKey{or-eq-2219-10}x=-\log(1-x)+\frac{1}{2}\log(1-x^{2})+\frac{1}{3}\log(1-x^{3})+\frac{1}{5}\log(1-x^{5})-\ldots \tag{10}\]
Setzt man ferner
\[Fx=x-x^{2} \text{ und } n=-1,\] \NFolio{MB4}{608}so wird
\[\begin{aligned} fx&=x-x^{2}+\frac{1}{2}(x^{2}-x^{4})+\frac{1}{3}(x^{3}-x^{6})+\ldots \\ &=x-\frac{1}{2}x^{2}+\frac{1}{3}x^{3}-\ldots=\log(1+x), \end{aligned}\]
folglich
\[\EqKey{or-eq-2219-11}x-x^{2}=\log(1+x)-\frac{1}{2}\log(1+x^{2})-\frac{1}{3}\log(1+x^{3})-\ldots \tag{11}\]
Eben so wie \Go{or-eq-2219-10}{(10)} ist auch
\[y=-\log(1-y)+\frac{1}{2}\log(1-y^{2})+\frac{1}{3}\log(1-y^{3})+\ldots\]
und wenn diese Gleichung zu \Go{or-eq-2219-10}{(10)} addirt wird:
\[x+y=-\log(1-x)(1-y)+\frac{1}{2}\log(1-x^{2})(1-y^{2})+\ldots\]

Man setze hierin
\[x=r(\cos\varphi+i\sin\varphi), \quad y=r(\cos\varphi-i\sin\varphi),\]
und es kommt:
\[\EqKey{or-eq-2220-12}2r\cos\varphi=-\log(1-2r\cos\varphi+r^{2})+\frac{1}{2}\log(1-2r^{2}\cos 2\varphi+r^{4})+\ldots \tag{12}\]

Aus \Go{or-eq-2219-10}{(10)}, \Go{or-eq-2219-11}{(11)}, \Go{or-eq-2220-12}{(12)} folgt noch, wenn \(e\) die Basis der natürlichen Logarithmen bedeutet:
\[\EqKey{or-eq-2221-13}e^{x}=(1-x)^{-1}(1-x^{2})^{\frac{1}{2}}(1-x^{3})^{\frac{1}{3}}(1-x^{5})^{\frac{1}{5}}(1-x^{6})^{-\frac{1}{6}}\ldots \tag{13}\]
\[e^{x-x^{2}}=(1+x)(1+x^{2})^{-\frac{1}{2}}(1+x^{3})^{-\frac{1}{3}}(1+x^{5})^{-\frac{1}{5}}\ldots \tag{14}\]
\[\EqKey{or-eq-2221-15}e^{2r\cos\varphi}=(1-2r\cos\varphi+r^{2})^{-1}(1-2r^{2}\cos 2\varphi+r^{4})^{\frac{1}{2}}\ldots \tag{15}\]

\SecKey{14-s11}§. 11. Man setze jetzt in \Go{or-eq-2209-2}{(2)} \(x^{2}\) statt \(y\) und multiplicire die Gleichung mit \(x\), so kommt:
\[x=\frac{x}{1-x^{2}}-\frac{x^{3}}{1-x^{6}}-\frac{x^{5}}{1-x^{10}}-\frac{x^{7}}{1-x^{14}}-\ldots\]

Man hat aber
\[\frac{x}{1-x^{2}}=x+x^{3}+x^{5}+x^{7}+\ldots\]
Wenn daher
\[a_1=1, \quad a_2=0, \quad a_3=1, \quad a_4=0, \quad a_5=1, \quad a_6=0, \quad \text{etc.},\]
so ist
\[b_1=1, \quad b_2=0, \quad b_3=-1, \quad b_4=0, \quad b_5=-1, \quad b_6=0, \quad \text{etc.},\]
und es ist mithin von den zwei Gleichungen
\NFolio{MB4}{609}\[\begin{aligned} fx&=Fx+3^{n}F(x^{3})+5^{n}F(x^{5})+7^{n}F(x^{7})+\ldots \\ Fx&=fx-3^{n}f(x^{3})-5^{n}f(x^{5})-7^{n}F\Sic{97}(x^{7})-11^{n}f(x^{11})-\ldots \end{aligned} \tag{II}\]
eine jede eine Folge der anderen. Eben so fliessen aus \Go{or-eq-2211-3}{(3)} die beiden zusammengehörigen Gleichungen:
\[\begin{aligned} fx&=Fx-3^{n}F(x^{3})+5^{n}F(x^{5})-7^{n}F(x^{7})+\ldots \\ Fx&=fx+3^{n}f(x^{3})-5^{n}f(x^{5})+7^{n}f(x^{7})+11^{n}f(x^{11})-\ldots \end{aligned} \tag{III}\]

Nimmt man darin
\[Fx=x \text{ und } n=-1,\]
so wird
\[fx=x-\frac{1}{3}x^{3}+\frac{1}{5}x^{5}-\ldots=\operatorname{arc}\operatorname{tang}x,\]
folglich
\[\EqKey{or-eq-2224-16}\begin{gathered} x=\operatorname{arc}\operatorname{tang}(x)+\frac{1}{3}\operatorname{arc}\operatorname{tang}(x^{3})-\frac{1}{5}\operatorname{arc}\operatorname{tang}(x^{5})+\frac{1}{7}\operatorname{arc}\operatorname{tang}(x^{7}) \\ +\frac{1}{11}\operatorname{arc}\operatorname{tang}(x^{11})-\ldots \end{gathered} \tag{16}\]
Die Zahlen \(3\), \(5\), \(7\), \(11\), \(\ldots\) sind hierbei alle ungeraden Zahlen, die entweder selbst Primzahlen oder Producte aus verschiedenen Primzahlen sind. Jedes Glied, dessen Zahl ein Product aus einer ungeraden Menge von Primzahlen und von der Form \(4p-1\), oder aus einer geraden Menge und von der Form \(4p+1\) ist, hat das positive Zeichen, die übrigen Glieder das negative.

Erwägt man dabei, dass wenn Zahlen, die zum Theil von der Form \(4p+1\), zum Theil von der Form \(4p-1\) sind, in einander multiplicirt werden, das Product entweder von der ersten oder der zweiten Form ist, je nachdem die Factoren der zweiten Form in gerader oder in ungerader Anzahl vorhanden sind; dass folglich sowohl ein Product von der Form \(4p-1\), welches eine ungerade Anzahl von Factoren hat, als ein Product von der Form \(4p+1\), dessen Factorenzahl gerade ist, eine gerade Zahl Factoren, jeden von der Form \(4p+1\), haben muss: so sieht man leicht, dass die Coefficienten der Reihe \Go{or-eq-2224-16}{(16)} nichts Anderes sind, als alle die einzelnen aus der Multiplication von
\[\left(1+\frac{1}{3}\right)\left(1-\frac{1}{5}\right)\left(1+\frac{1}{7}\right)\left(1+\frac{1}{11}\right)\left(1-\frac{1}{13}\right)\left(1-\frac{1}{17}\right)\ldots\]
hervorgehenden Producte, wo die Nenner der Brüche alle ungeraden Primzahlen sind, und die Brüche das positive oder negative Vorzeichen haben, je nachdem der Nenner von der Form \(4p-1\) oder \(4p+1\) ist.

Die jetzt erhaltenen Reihen \Go{or-eq-2219-10}{(10)}, \Go{or-eq-2219-11}{(11)}, \Go{or-eq-2220-12}{(12)} und \Go{or-eq-2224-16}{(16)} lassen sich auch sehr einfach durch Integration aus den vorhergehenden ableiten, \NFolio{MB4}{610}z. B. \Go{or-eq-2219-10}{(10)} aus \Go{or-eq-2208-1}{(1)}, wenn man \Go{or-eq-2208-1}{(1)} vorher durch \(x\) dividirt und mit \(dx\) multiplicirt. Indessen schien es mir zweckmässiger, statt der Integralrechnung ein auf der hier vorgetragenen Reversionsmethode selbst beruhendes Princip zu gebrauchen.

\SecKey{14-s12}§. 12. Den Schluss dieses Aufsatzes mögen einige numerische Anwendungen der entwickelten Reihen machen. Die Reihe \Go{or-eq-2208-1}{(1)} erhält, indem man \(\frac{1}{v}\) für \(x\) schreibt, die etwas einfachere Form:
\[\frac{1}{v}=\frac{1}{v-1}-\frac{1}{v^{2}-1}-\frac{1}{v^{3}-1}-\frac{1}{v^{5}-1}+\frac{1}{v^{6}-1}-\ldots\]
Setzt man hierin \(v=10\), so kommt:
\[\frac{1}{10}=\frac{1}{9}-\frac{1}{99}-\frac{1}{999}-\frac{1}{99999}+\frac{1}{999999}-\ldots, \tag{17}\]
folglich
\[\frac{9}{10}=1-\frac{1}{11}-\frac{1}{111}-\ldots, \quad 1-\frac{9}{10}=\frac{1}{11}+\frac{1}{111}+\ldots,\]
d. i.
\[\frac{1}{10}=\frac{1}{11}+\frac{1}{111}+\frac{1}{11111}-\frac{1}{111111}+\ldots \tag{18}\]

Hiermit ist die \Sp{doppelte Aufgabe} gelöst: \emph{den Bruch \(\frac{1}{10}\) als ein Aggregat von Brüchen darzustellen, deren Zähler \(=1\), und deren Nenner das eine Mal bloss mit der Ziffer \(9\), das andere Mal bloss mit der Ziffer \(1\) geschrieben werden.} Das in der einen und der anderen Reihe herrschende Gesetz geht unmittelbar aus \Go{or-eq-2208-1}{(1)} hervor. Auch ist es leicht, sich durch Rechnung zu überzeugen, dass keine der beiden Aufgaben noch auf andere Weise gelöst werden kann.

Man setze noch in der für \(\frac{1}{v}\) erhaltenen Reihe
\[v=1+w,\]
wo \(w\) eine unendlich kleine Grösse bedeute, so kommt, wenn man in der Entwickelung bloss die erste Potenz von \(w\) beibehält:
\[\frac{1}{1+w}=\frac{1}{w}-\frac{1}{2w}-\frac{1}{3w}-\frac{1}{5w}+\frac{1}{6w}-\ldots;\]
folglich, wenn man mit \(w\) multiplicirt:
\[0=1-\frac{1}{2}-\frac{1}{3}-\frac{1}{5}+\frac{1}{6}-\frac{1}{7}+\frac{1}{10}-\frac{1}{11}-\ldots \tag{19}\]

Aus der uns schon bekannten Beschaffenheit der Vorzeichen \NFolio{MB4}{611}und der Nenner dieser Reihe ersehen wir ohne Schwierigkeit, dass die Reihe sich auch als ein Product aus den Factoren
\[1-\frac{1}{2}, \quad 1-\frac{1}{3}, \quad 1-\frac{1}{5}, \quad 1-\frac{1}{7}, \quad \text{etc.}\]
darstellen lässt, wo \(2\), \(3\), \(5\), \(7\), \(\ldots\) die Reihe der sämmtlichen Primzahlen ist. Hiermit wird
\[0=\frac{1}{2}\cdot\frac{2}{3}\cdot\frac{4}{5}\cdot\frac{6}{7}\cdot\frac{10}{11}\cdot\frac{12}{13}\cdot\frac{16}{17}\cdots \tag{20}\]

\emph{Ein Product aus allen Brüchen, deren Nenner die sämmtlichen Primzahlen sind, und deren Zähler um \(1\) kleiner als die Nenner sind, hat daher Null zum Grenzwerth.} --- Dieses Resultat\Fn{[aus welchem sich beiläufig folgern lässt, dass es unendlich viele Primzahlen geben muss.]} findet sich auch in \Sp{Euler's} \emph{Introductio}, Tom. I, in dem Kapitel \emph{de seriebus ex evolutione factorum ortis}, §. 277, Exempl. I.

\SecKey{14-s13}§. 13. Setzt man auf gleiche Weise in \Go{or-eq-2221-13}{(13)}
\[x=1-w,\]
so kommt, mit Weglassung der höheren Potenzen von \(w\):
\[e^{1-w}=w^{-1}(2w)^{\frac{1}{2}}(3w)^{\frac{1}{3}}\ldots=w^{-1+\frac{1}{2}+\frac{1}{3}+\cdots}.2^{\frac{1}{2}}.3^{\frac{1}{3}}\ldots\]

Da nun das Product auf der rechten Seite dieser Gleichung dem Gliede mit der niedrigsten Potenz von \(w\) in der Entwickelung von \(e^{1-w}\) gleich sein muss, und
\[e^{1-w}=e\cdot e^{-w}=e(1-w+\ldots)\]
ist, so muss gedachtes Product \(=e\) selbst, also unabhängig von \(w\) sein. Dieses ist aber nicht anders möglich, als wenn
\[-1+\frac{1}{2}+\frac{1}{3}+\ldots=0,\]
wie schon vorhin gefunden wurde; folglich
\[e=2^{\frac{1}{2}}\cdot 3^{\frac{1}{3}}\cdot 5^{\frac{1}{5}}\cdot 6^{-\frac{1}{6}}\cdot 7^{\frac{1}{7}}\cdot 10^{-\frac{1}{10}}\cdot 11^{\frac{1}{11}}\ldots\]

\emph{Zieht man demnach aus jeder Zahl, welche eine Primzahl oder ein Product aus mehreren verschiedenen Primzahlen ist, die ebensovielte Wurzel, als die Zahl Einheiten hat, und multiplicirt die aus allen den Zahlen, welche Producte aus einer geraden Menge von Primzahlen sind, gezogenen Wurzeln in einander, desgleichen die Wurzeln aus allen den Zahlen, welche entweder Primzahlen selbst, oder Producte aus einer ungeraden Menge von Primzahlen sind: so giebt die Division des ersteren Products in das letztere die Basis der natürlichen Logarithmen.}

\NFolio{MB4}{612}Um mich einigermaassen über die Annäherung zu belehren, mit welcher man auf diese Weise \(e\) berechnen kann, bin ich in der Factorenreihe bis zu \(51^{-\frac{1}{51}}\) fortgegangen und habe damit \(e=2\cdot 7258\) gefunden. Der wahre Werth ist \(e=2\cdot 7183\), und daher das Product aus den von \(53^{-\frac{1}{53}}\Sic{98}\) an weggelassenen Factoren
\[=\frac{2\cdot 7183}{2\cdot 7258}=\frac{1}{1\cdot 0018}\Sic{99}.\]

Jener sonderbare Ausdruck für \(e\), und zugleich eine andere, noch merkwürdigere Formel, lässt sich auch aus \Go{or-eq-2221-15}{(15)} herleiten. Setzt man darin \(r=1\) und \(\varphi=2\psi\), so kommt:
\[\begin{aligned} e^{2\cos 2\psi}&=(2-2\cos 2\psi)^{-1}(2-2\cos 4\psi)^{\frac{1}{2}}\ldots \\ &=4^{-1+\frac{1}{2}+\cdots}(\sin\psi^{2})^{-1}(\sin 2\psi^{2})^{\frac{1}{2}}\ldots, \end{aligned}\]
folglich, weil \(-1+\frac{1}{2}+\ldots=0\), und wenn man beiderseits die Quadratwurzel auszieht:
\[e^{\cos 2\psi}=\sin\psi^{-1}\sin 2\psi^{\frac{1}{2}}\sin 3\psi^{\frac{1}{3}}\sin 5\psi^{\frac{1}{5}}\sin 6\psi^{-\frac{1}{6}}\ldots \tag{22}\]

Nimmt man nun hierin \(\psi\) unendlich klein, setzt also
\[\cos 2\psi=1 \text{ und } \sin\psi=\psi, \quad \sin 2\psi=2\psi, \quad \text{etc.},\]
so erhält man, weil
\[\psi^{-1+\frac{1}{2}+\frac{1}{3}+\cdots}=1\]
ist, denselben Ausdruck für \(e\), wie vorhin.

Noch folgt aus dieser Gleichung, wenn man von beiden Seiten die Logarithmen nimmt:
\[\cos 2\psi=-\log\sin\psi+\frac{1}{2}\log\sin 2\psi+\frac{1}{3}\log\sin 3\psi+\frac{1}{5}\log\sin 5\psi-\ldots \tag{23}\]

Endlich setze man in \Go{or-eq-2224-16}{(16)} \(x=1\); hierdurch wird
\[\operatorname{arc}\operatorname{tang}x=\operatorname{arc}\operatorname{tang}(x^{2}\Sic{100})=\text{ etc. }=\frac{1}{4}\pi,\]
\(\pi\) in der bekannten Bedeutung genommen, und damit
\[\frac{4}{\pi}=1+\frac{1}{3}-\frac{1}{5}+\frac{1}{7}+\frac{1}{11}-\frac{1}{13}-\frac{1}{15}-\frac{1}{17}+\text{etc.}, \tag{24}\]
eine Formel, welche, mit Berücksichtigung des oben zu \Go{or-eq-2224-16}{(16)} Bemerkten, ganz mit der von \Sp{Euler} in dem vorhin angeführten Kapitel der \emph{Introductio} §. 285 gegebenen Formel
\[\frac{4}{\pi}\Sic{101}=\frac{3}{4}\cdot\frac{5}{4}\cdot\frac{7}{8}\cdot\frac{11}{12}\cdot\frac{13}{12}\cdot\frac{17}{16}\cdot\frac{19}{20}\cdot\frac{23}{24}\cdots \tag{25}\]
identisch ist.

\selectlanguage{german}\frenchspacing
\UnitStart{15}{No. 15}{15. Geometrische Eigenschaften einer Factorentafel (1841)}
\Source{\emph{Crelle’s Journal}~22 (1841). \emph{Gesammelte Werke}~IV (1887), pp.~613--624}
\PaperTitle{\NFolio{MB4}{613}Geometrische Eigenschaften einer Factorentafel.}
\Center{[Crelle's Journal für die reine und angewandte Mathematik, Bd. XXII, S. 276--284. 1841.]}
\NFolio{MB4}{615}Man theile die Ebene des Papiers durch horizontale und verticale Linien in quadratförmige Fächer. In die oberste horizontale Fächerreihe schreibe man von der Rechten nach der Linken\Sic{102} die Zahlen \(0\), \(1\), \(2\), \(3\), \(\ldots\) in ihrer natürlichen Ordnung. Wir wollen diese Reihe die \Sp{Hauptreihe} nennen. In jedes Fach der darunter liegenden horizontalen Reihe schreibe man \(1\). In jedes Fach der nächstfolgenden Reihe, welches unter einer Zahl der Hauptreihe liegt, die durch \(2\) theilbar ist, setze man \(2\). Eben so schreibe man in alle Fächer der folgenden Reihe, welche unter den durch \(3\) theilbaren Zahlen der Hauptreihe liegen, die Zahl \(3\), u. s. w. (Siehe \Go{or-fig-MB4_616.1}{Fig. 1}.)

Auf solche Weise erhält man eine \Sp{Factorentafel}, indem unter jede Zahl der Hauptreihe in verticaler Linie keine anderen Zahlen, als die Factoren jener Zahl, sie selbst und die Einheit mit gerechnet, zu stehen kommen.

Eine solche Anordnung der Factoren, die für die Praxis allerdings nicht die geeignetste, in theoretischer Hinsicht aber die naturgemässeste sein dürfte, besitzt nun zugleich mehrere merkwürdige geometrische Eigenschaften. Die Entwickelung derselben ist der Zweck dieses Aufsatzes.

Es werde deshalb vorläufig bemerkt, dass, wenn im Folgenden gesagt wird, eine Linie gehe durch eine gewisse Zahl, oder eine Zahl liege in einer gewissen Linie, unter der Zahl immer nur der Mittelpunkt des Feldes verstanden werden soll, in welchem die Zahl sich befindet. Um ferner die unter sich gleichen Zahlen einer und derselben Horizontalreihe ihrem Orte nach von einander zu unterscheiden, soll hier im Texte an jede Zahl als Index noch die Zahl der Hauptreihe beigefügt werden, unter welcher erstere anzutreffen ist. Hiernach werden z. B. die Dreien in der \(3\)-ten Reihe unter der Hauptreihe charakterisirt durch \(3_0\), \(3_3\), \(3_6\), \(3_9\), u. s. w., und allgemein \NFolio{MB4}{616}die Zahl \(a\) in der \(a\)-ten Reihe durch
\[a_0, a_a, a_{2a}, a_{3a}, \ldots a_{ma}, \ldots\]
weil sie unter den Zahlen
\[0, a, 2a, 3a, \ldots ma, \ldots\]
der Hauptreihe stehen. Zugleich sieht man hieraus, wie der Index einer Zahl immer sie selbst zum Factor hat, und wie eine Zahl und ihr Index als Ordinate und Abscisse des Mittelpunktes des Feldes der Zahl gelten können, indem man die horizontale Mittellinie der Hauptreihe zur Abscissenlinie, den Mittelpunkt des Feldes, welches die Null enthält, zum Anfangspunkte eines rechtwinkligen Coordinatensystems, und die Seite eines der quadratischen Felder zur Linieneinheit wählt.

\Figs{\OneFig{MB4_616.1}{1}}
Die Grundeigenschaft der Factorentafel, aus welcher sich alle übrigen herleiten lassen, besteht nun darin, \emph{dass die Gerade durch zwei Zahlen \(a_{ma}\) und \(b_{nb}\) in verschiedenen Horizontallinien, und die Gerade durch die gleichvielten in diesen Reihen darauf folgenden} \NFolio{MB4}{617}\emph{Zahlen \(a_{(m+r)a}\) und \(b_{(n+r)b}\), die Abscissenlinie in demselben Punkte treffen.}

In der That haben die Zahlen \(a_{ma}\) und \(a_{(m+r)a}\) gleiche Ordinaten, gleich \(a\), und die Differenz ihrer Abscissen ist \(=ra\), d. h. jede von ihnen ist um eine Weite \(=a\) von der Abscissenlinie entfernt, und ihr gegenseitiger Abstand ist \(=ra\). Eben so ist jede der Zahlen \(b_{nb}\) und \(b_{(n+r)b}\) um \(b\) von der Abscissenlinie entfernt, und ihr gegenseitiger Abstand ist \(=rb\). Es verhalten sich daher ihre gegenseitigen Abstände \(ra\) und \(rb\) wie ihre Entfernungen \(a\) und \(b\) von der Abscissenlinie; woraus das Uebrige von selbst fliesst.

Eine unmittelbare Folge hiervon ist, dass, wenn drei oder mehrere an sich verschiedene Zahlen in einer Geraden sind, man wiederum auf Zahlen in einer Geraden kommen wird, wenn man von jeder der ersteren in ihrer Horizontalreihe um gleich viel Zahlen nach einerlei Seite zu weiter geht, und dass beide Gerade sich in der Abscissenlinie schneiden. So müssen z. B., weil die Zahlen \(1_0\), \(2_0\), \(3_0\), \(4_0\), \(\ldots\) in einer Verticalen unter dem Nullpunkte liegen, auch die Zahlen
\[1_1, \quad 2_2, \quad 3_3, \quad 4_4, \ldots\]
desgleichen
\[\begin{gathered} 1_2, \quad 2_4, \quad 3_6, \quad 4_8, \ldots \\ 1_3, \quad 2_6, \quad 3_9, \quad 4_{12}, \ldots \\ \text{u. s. w.} \end{gathered}\]
in Geraden liegen, welche sämmtlich auf den Nullpunkt treffen. Man sieht hieraus, wie alle Zahlen der Tafel in Reihen, deren jede die Zahlen \(1\), \(2\), \(3\), \(\ldots\) in der natürlichen Folge enthält, und welche vom Nullpunkte divergirend ausgehen, sich zusammennehmen lassen. Auch bieten sich diese Reihen beim ersten Anblicke der Tafel dar.

Die unter einer Zahl der Hauptreihe, etwa unter \(8\), stehenden Zahlen \(1_8\), \(2_8\), \(4_8\), \(8_8\), oder \(1_{8.1}\), \(2_{4.2}\), \(4_{2.4}\), \(8_{1.8}\) sind die Factoren jener Zahl \(8\). Es müssen daher mit \(8\) in gerader Linie auch die Zahlen
\[1_{(8+r)1}, \quad 2_{(4+r)2}, \quad 4_{(2+r)4}, \quad 8_{(1+r)8}\]
sein, und keine anderen; also, wenn wir \(r\) nach und nach gleich \(-2\), \(-1\), \(1\), \(2\), \(\ldots\) setzen, die Zahlen:
\[\begin{aligned} &1_6, \quad 2_4, \quad 4_0; & &1_7, \quad 2_6, \quad 4_4, \quad 8_0; \\ &1_9, \quad 2_{10}, \quad 4_{12}, \quad 8_{16}; & &1_{10}, \quad 2_{12}, \quad 4_{16}, \quad 8_{24}; \quad \text{u. s. w.} \end{aligned}\]

Eine Gerade, die man durch eine Zahl (\(8\)) der Hauptreihe und einen ihrer Factoren zieht, --- stehe dieser vertical unter ihr, oder \NFolio{MB4}{618}seitwärts (\(2_{12}\)), --- trifft daher auch die übrigen Factoren (\(1_{10}\), \(4_{16}\), \(8_{24}\)), und keine anderen Zahlen; oder, was zum Theil dasselbe sagt:

\emph{Eine Gerade, gelegt durch irgend eine Zahl \(a_{ma}\) der Tafel und durch eine der Zahlen der Hauptreihe, welche ein Vielfaches von \(a\) ist, wie \(a.b\), trifft die vervielfachende Zahl \(b_{nb}\).}

Der Coefficient \(n\) im Index \(nb\) von \(b\) ist offenbar eine von \(a\), \(b\) und \(m\) abhängige Zahl. Um diese Abhängigkeit zu bestimmen, erwäge man, dass mit der Zahl \(ab\) der Hauptreihe die Zahlen \(a_{ba}\) und \(b_{ab}\) ebenfalls in einer Geraden liegen, nämlich in einer Verticalen, weil die Indices letzterer Zahlen der Zahl \(ab\) der Hauptreihe selbst gleich sind. Es müssen daher in der horizontalen Reihe der \(a\) zwischen \(a_{ba}\) und \(a_{ma}\) eben so viele \(a\), als \(b\) in der Reihe der \(b\) zwischen \(b_{ab}\) und \(b_{nb}\), vorkommen, d. h. es muss
\[m-b=n-a \text{ sein,}\quad \text{wodurch } n=m+a-b\]
wird. Die Gerade durch die Zahl \(a_{ma}\) und durch ihr Vielfaches \(ab\) in der Hauptreihe, trifft demnach die vervielfachende Zahl \(b_{(m+a-b)b}\).

Die Geraden, welche die Zahl \(a_{ma}\) mit den Zahlen \(1a\), \(2a\), \(3a\), \(\ldots\) \(aa\), \(\ldots\) der Hauptreihe verbinden, treffen daher resp. die Zahlen
\[1_{m+a-1}, \quad 2_{(m+a-2)2}, \quad 3_{(m+a-3)3}, \ldots a_{ma}, \quad \text{etc.} \tag{A}\]

Man kann die somit nach ihrer Stellung in der Tafel bestimmten Zahlen \(1\), \(2\), \(3\), \(4\), \(\ldots\) \Sp{die zur Zahl \(a_{ma}\) gehörigen Zahlen} nennen. Sie gehören ihr aber nach dem Gesetze zu, dass eine Gerade, welche eine der ersteren mit der letzteren verbindet, die Hauptreihe in dem Producte beider trifft, wobei noch zu bemerken ist, dass die zu \(a_{ma}\) gehörige Zahl \(a\) auch dem Orte nach mit ersterer zusammenfällt.

Soll die Zahl \(b_{nb}\) zur Zahl \(a_{ma}\) gehören, so muss, dem Vorigen zufolge,
\[m+a=n+b\]
sein; und eben so muss, wenn \(a_{ma}\) und \(c_{pc}\) zusammengehörige Zahlen sein sollen,
\[m+a=p+c\]
sein. Gehört demnach jede von zwei Zahlen \(b_{nb}\) und \(c_{pc}\) zu einer und derselben dritten \(a_{ma}\), so ist auch
\[n+b=p+c,\]
und sie gehören folglich auch zu einander; oder mit anderen Worten: wenn die zwei Geraden, welche eine Zahl \(a\) der Tafel mit zwei anderen Zahlen \(b\) und \(c\) derselben verbinden, die Hauptreihe in den Producten \(ab\) und \(ac\) treffen, so begegnet auch die Gerade durch \(b\) und \(c\) der Hauptreihe in dem Producte \(bc\).

\NFolio{MB4}{619}Hiernach sind je zwei Zahlen der Reihe (\(A\)) zusammengehörige Zahlen, da jede von ihnen zu \(a_{ma}\) gehört, und die Reihe besitzt folglich die merkwürdige Eigenschaft, dass die Gerade, welche irgend zwei Zahlen derselben verbindet, die Hauptreihe stets in dem Producte der Zahlen trifft.

Dergleichen Reihen sind, wenn man \(m+a\) nach und nach gleich \(6\), \(7\), \(8\) setzt:
\[1_5, \quad 2_8, \quad 3_9, \quad 4_8, \quad 5_5, \quad 6_0; \tag{a}\]
\[1_6, \quad 2_{10}, \quad 3_{12}, \quad 4_{12}, \quad 5_{10}, \quad 6_6, \quad 7_0; \tag{b}\]
\[1_7, \quad 2_{12}, \quad 3_{15}, \quad 4_{16}, \quad 5_{15}, \quad 6_{12}, \quad 7_7, \quad 8_0. \tag{c}\]

Schon hieraus erhellet zur Genüge, dass man in solchen Reihen alle Zahlen der Tafel zusammenfassen kann, und dass dabei keine Zahl zwei oder mehreren Reihen gemeinschaftlich ist. Denn aus den Zahlen der Reihe (\emph{a}) ergeben sich die von (\emph{b}), und aus letzteren die von (\emph{c}), wenn man die Indices von \(1\), \(2\), \(3\), \(\ldots\) resp. um \(1\), \(2\), \(3\), \(\ldots\) vergrössert, d. h. wenn man statt jeder Zahl die ihr in der Horizontalreihe, worin sie steht, zunächstfolgende setzt.

Was noch die geometrische Gestalt der Reihe (\(A\)) anlangt, so lässt sich leicht zeigen, dass alle ihre Zahlen durch eine \Sp{Parabel} verbunden werden können. Da nämlich der Ort einer Zahl durch die Zahl selbst als Ordinate (\(y\)) und durch ihren Index als Abscisse (\(x\)) bestimmt wird, so hat man zufolge des allgemeinen Ausdruckes für eine Zahl der Reihe:
\[y=b, \quad x=(c-b)b,\]
wo der Kürze wegen \(c\) statt des vorigen \(m+a\) gesetzt worden ist. Hieraus folgt aber, nach Elimination des veränderlichen \(b\):
\[x=cy-yy \text{ oder } x-\frac{1}{4}cc=-\left(\frac{1}{2}c-y\right)^{2},\]
welches die Gleichung für eine Parabel ist, deren Parameter \(=1\), gleich der Seite eines der quadratförmigen Felder der Tafel ist, deren Axe parallel mit der Abscissenlinie, d. i. mit der Hauptreihe ist und nach der entgegengesetzten Richtung derselben läuft, und deren Scheitel die Coordinaten \(x=\frac{1}{4}cc\) und \(y=\frac{1}{2}c\) hat.

\emph{Alle Zahlen der Tafel lassen sich demnach in Parabeln zusammenfassen, deren jede die Zahlen von \(1\) an in ihrer natürlichen Folge enthält. Jede dieser Parabeln hat einen Parameter \(=1\) und eine der Hauptreihe parallele Axe, und geht durch den Nullpunkt der Hauptreihe. Alle zu einer und derselben Parabel gehörigen Zahlen sind aber so gestellt, dass die durch irgend zwei derselben gelegte} \NFolio{MB4}{620}\emph{Gerade die Hauptreihe in dem Producte beider trifft, und dass folglich, wenn man eine Zahl mit ihr selbst verbindet, d. h. in dem Punkte der Zahl an die Parabel eine Tangente legt, dieselbe der Hauptreihe in dem Quadrate der Zahl begegnet}\Fn{Man könnte hiernach eine Parabel in Verbindung mit einer Geraden, beide auf die oben beschriebene Weise eingetheilt, auch als \emph{Multiplicationsmaschine} benutzen. Ein Lineal, gelegt durch die Theilpunkte der Parabel, an welchen die Factoren stehen, würde die Gerade in dem Theilpunkte des Products treffen. \NPar Bei dieser Gelegenheit mag noch bemerkt werden, dass zu demselben Zwecke statt der Parabel auch zwei Gerade, die eine für den einen, die andere für den anderen Factor, angewendet werden könnten. Es gründet sich dieses darauf, dass man, wenn die drei Seiten \(BC\), \(CA\), \(AB\) eines Dreiecks von einer vierten Geraden resp. in \(F\), \(G\), \(H\) geschnitten werden und \[\frac{BF}{CF}=f, \quad \frac{CG}{AG}=g, \quad \frac{BH}{AH}=h\] gesetzt wird, \(fg=h\) hat. Schreibt man daher an jeden Punkt \(F\) der Linie \(BC\) die durch seine Lage gegen \(B\) und \(C\) bestimmte Zahl \(f\); eben so an jeden Punkt \(G\) der Linie \(CA\) die Zahl \(g\), und an jeden Punkt \(H\) der Linie \(AB\) die Zahl \(h\), so wird ein durch irgend zwei Zahlen der Linien \(BC\) und \(CA\) gelegtes Lineal die Linie \(AB\) stets in dem Producte dieser Zahlen schneiden.}.

Das letztere Resultat kann auch unmittelbar aus folgendem leicht erweislichen Satze hergeleitet werden. Zieht man in der Ebene einer Parabel zwei Gerade, von denen die eine parallel mit der Axe ist und daher die Parabel nur in einem Punkte \(C\) schneidet, die andere der Parabel in zwei Punkten \(A\) und \(B\), und der ersteren Geraden im Punkte \(D\) begegnet, so ist das Product aus den Entfernungen der Punkte \(A\) und \(B\) von der ersteren Geraden gleich dem Producte aus dem Abschnitte \(CD\) der ersteren in den Parameter.

Mit Hülfe dieses Satzes erhellet zugleich noch die Richtigkeit des folgenden, welcher als der duale Gegensatz des vorhin gewonnenen Resultats angesehen werden kann:

\emph{Alle Zahlen der Tafel lassen sich in gerade Linien zusammenfassen, deren jede die Zahlen von \(1\) an in ihrer natürlichen Folge enthält. Jede dieser Geraden geht durch den Nullpunkt der Hauptreihe. Alle zu einer und derselben Geraden gehörigen Zahlen sind aber so gestellt, dass eine durch irgend zwei derselben gelegte Parabel, welche einen Parameter \(=1\) und eine der Hauptreihe parallele Axe hat, die Hauptreihe in dem Producte beider trifft, und dass folglich, wenn man eine Parabel von derselben Grösse und Lage gegen die Hauptreihe, berührend an eine der geradlinigen Reihen legt, sie der Hauptreihe in dem Quadrate der Zahl begegnet, in welcher sie die geradlinige berührt.}

\NFolio{MB4}{621}\Sp{Zusätze}. \emph{a}) Da die Coordinaten des Scheitels einer der zuerst gedachten Parabeln
\[x=\frac{1}{4}cc \text{ und } y=\frac{1}{2}c\]
sind, so liegen die Scheitel aller dieser Parabeln wiederum in einer Parabel, deren Gleichung \(x=yy\) ist, also einer Parabel, deren Parameter ebenfalls \(=1\) ist, deren Axe mit der Abscissenlinie zusammenfällt und die positive Richtung, also die entgegengesetzte der Axen der vorigen Parabeln, hat, und deren Scheitel der Nullpunkt ist.

\emph{b}) Für die vorigen Parabeln hat \(c\) die Werthe \(1\), \(2\), \(3\), \(\ldots\), und es werden daher die Scheitel derjenigen unter ihnen auf Zahlen der Tafel fallen, für welche \(c\) eine gerade Zahl ist. Diese Tafelzahlen sind:
\[\EqKey{or-eq-2265-alpha}\begin{array}{rlllll} &0_0, &1_1, &2_4, &3_9, &4_{16}, \ldots \\ \text{für } c={}&0, &2, &4, &6, &8, \ldots \end{array} \tag{$\alpha$}\]

Hiermit haben wir zugleich eine neue Reihe \Go{or-eq-2265-alpha}{(\(\alpha\))} von Zahlen kennen gelernt, welche eine Parabel bilden.

\emph{c}) So wie aus den Zahlen einer der vorigen Parabeln die Zahlen der nächstfolgenden oder vorhergehenden gefunden wurden, indem der Index jeder Zahl um die Zahl selbst vermehrt oder vermindert wurde, so können wir auch aus der Reihe \Go{or-eq-2265-alpha}{(\(\alpha\))} neue Reihen in Parabeln liegender Zahlen ableiten. Die aus der Vermehrung der Indices entstehenden Reihen sind:
\[1_2, \quad 2_6, \quad 3_{12}, \quad 4_{20}, \ldots; \quad 1_3, \quad 2_8, \quad 3_{15}, \quad 4_{24}, \ldots; \quad \text{u. s. w.}\]
die aus der Verminderung entstehenden:
\[1_0, \quad 2_2, \quad 3_6, \quad 4_{12}, \ldots; \quad 2_0, \quad 3_3, \quad 4_8, \ldots; \quad \text{u. s. w.}\]
und allgemein:
\[\EqKey{or-eq-2267-beta}1_{c+1}, \quad 2_{(c+2)2}, \quad 3_{(c+3)3}, \ldots, \tag{$\beta$}\]
wo \(c\) auch negativ genommen werden kann; nur dürfen dadurch die Indices nicht negativ werden, so lange wir nicht die Grenzen der im Vorigen construirten Tafel überschreiten wollen.

Wie man sieht, werden auch durch diese Reihen alle Zahlen der Tafel erschöpft. Die allgemeine Gleichung ihrer Parabeln ist:
\[x=cy+yy \text{ oder } x+\frac{1}{4}cc=\left(\frac{1}{2}c+y\right)^{2}.\]

Von allen Parabeln dieses neuen Systems sind daher die Parameter gleichfalls \(=1\); die Axen sind mit der Abscissenlinie parallel und haben die positive Richtung derselben; von den Scheiteln sind die Coordinaten
\[x=-\frac{1}{4}cc, \quad y=-\frac{1}{2}c,\] \NFolio{MB4}{622}die Scheitel selbst liegen daher in einer Parabel, deren Gleichung \(yy=-x\) ist und fallen somit über die Grenze unserer Tafel hinaus; endlich gehen auch hier sämmtliche Parabeln, verlängert, durch den Nullpunkt.

\emph{d}) Um uns von der gegenseitigen Beziehung zwischen diesem neuen und dem vorigen Systeme von Parabeln eine anschaulichere Vorstellung zu verschaffen, wollen wir uns zwei Parabeln \(N\) und \(P\) denken, deren jede einen Parameter \(=1\) hat, deren Axen in die Abscissenlinie fallen, die der \(N\) in die negative Seite, die der \(P\) in die positive, und welche den Anfangspunkt der Abscissen zum gemeinschaftlichen Scheitel haben. Wird nun die Parabel \(N\) so fortbewegt, dass ihre Axe sich parallel bleibt, und ihr Scheitel in der Parabel \(P\) fortgeht, so kommt sie nach und nach in die Lage aller Parabeln des ersten Systems; wird aber die Parabel \(P\) parallel mit sich fortbewegt, so dass ihr Scheitel die Parabel \(N\) beschreibt, so coincidirt sie nach und nach mit allen Parabeln des zweiten Systems.

\emph{e}) Da die Parabeln des zweiten Systems eben so gegen die negative Seite der Abscissenlinie gelegen sind, wie die des ersten Systems gegen die positive Seite, so wird eine Gerade durch zwei Zahlen der Tafel, die zu einer Parabel des zweiten Systems gehören, der Abscissenlinie in ihrer Verlängerung über den Nullpunkt nach der Linken begegnen, und zwar ebenfalls in dem Producte der beiden Zahlen, wenn die Zahlen der Hauptreihe über Null hinaus nach der Linken weiter fortgesetzt werden.

\emph{f}) Ausser den bisher betrachteten beiden Systemen von Parabeln lassen sich die Zahlen der Tafel noch auf unzählig viele andere Arten in Parabeln von kleineren Parametern zusammenfassen. Dies zeigt sich am leichtesten, wenn man die geradlinige Reihe
\[\EqKey{or-eq-2272-0}0_0, \quad 1_c, \quad 2_{2c}, \quad 3_{3c}, \ldots a_{ac}, \ldots \tag{0}\]
mit der parabolischen Reihe
\[\EqKey{or-eq-2272-I}0_0, \quad 1_{c-1}, \quad 2_{2(c-2)}, \quad 3_{3(c-3)}, \ldots a_{a(c-a)}, \ldots \tag{I}\]
vergleicht. Man erkennt sogleich, dass man von den Zahlen \(1\), \(2\), \(3\), \(\ldots\) der Reihe \Go{or-eq-2272-0}{(0)} zu denselben Zahlen der Reihe \Go{or-eq-2272-I}{(I)} gelangt, wenn man in den horizontalen Reihen dieser Zahlen um \(1\), \(4\), \(9\), \(\ldots\) \(aa\), \(\ldots\) Felder weiter zurückgeht. Man kann nun nach demselben Gesetze aus der Reihe \Go{or-eq-2272-I}{(I)} eine dritte \Go{or-eq-2272-II}{(II)}, aus dieser eine vierte \Go{or-eq-2272-III}{(III)}, u. s. w. ableiten. Dies giebt die Reihen:
\[\EqKey{or-eq-2272-II}0_0, \quad 1_{c-2}, \quad 2_{2(c-4)}, \quad 3_{3(c-6)}, \ldots a_{a(c-2a)}, \ldots \tag{II}\]
\[\EqKey{or-eq-2272-III}0_0, \quad 1_{c-3}, \quad 2_{2(c-6)}, \quad 3_{3(c-9)}, \ldots a_{a(c-3a)}, \ldots \tag{III}\] \NFolio{MB4}{623}und überhaupt:
\[0_0, \quad 1_{c-m}, \quad 2_{2(c-2m)}, \quad 3_{3(c-3m)}, \ldots a_{a(c-am)}, \ldots \tag{M}\]

Es erhellet ferner ohne Weiteres, dass nicht bloss die erste und zweite Reihe, sondern auch jede der übrigen fähig ist, alle Zahlen der Tafel erschöpfend darzustellen, indem man nämlich für \(c\) nach und nach alle Zahlen setzt, für welche man positive Indices erhält.

Um die Curven zu bestimmen, die sich durch die Zahlen der Reihen \Go{or-eq-2272-II}{(II)}, \Go{or-eq-2272-III}{(III)}, \(\ldots\) ziehen lassen, nehme man das allgemeine Glied \(a_{a(c-am)}\) der \(m\)-ten Reihe, setze, wie im Vorigen, die Zahl desselben \(a=y\), seinen Index \(a(c-am)=x\), und eliminire hieraus \(a\). Dies giebt die Gleichung:
\[x=cy-myy \text{ oder } \frac{1}{m}\left(x-\frac{1}{4}\frac{cc}{m}\right)=-\left(y-\frac{1}{2}\frac{c}{m}\right)^{2}.\]

Von jeder der Reihen, die sich aus (M) für die verschiedenen Werthe von \(c\) ergeben, liegen demnach die Zahlen in einer Parabel, deren Axe, wie bei dem im Obigen zuerst betrachteten Systeme, der Abscissenlinie nach entgegengesetzter Richtung parallel ist. Der Parameter jeder dieser Parabeln ist dem \(m\)-ten Theile der Seite eines Feldes gleich, und die Coordinaten des Scheitels sind
\[x=\frac{1}{4}\frac{cc}{m} \text{ und } y=\frac{1}{2}\frac{c}{m}.\]
Hieraus folgt, nach Elimination von \(c\), \(yy=\frac{x}{m}\), als die Gleichung für die Curve der Scheitel. Die Scheitel sämmtlicher Parabeln liegen daher in einer Parabel, welche jenen gleich ist, aber die entgegengesetzte Lage hat, und deren Scheitel in den Anfangspunkt fällt.

Endlich ist nach dem oben angeführten Satze von der Parabel das Product aus zwei Zahlen der Reihe (M) gleich dem Producte aus dem Parameter in die Zahl der Hauptreihe, in welcher die Hauptreihe von einer durch erstere beiden Zahlen gelegten Geraden geschnitten wird; d. h. die Hauptreihe wird von dieser Geraden in dem \(m\)-fachen des Productes der beiden Zahlen geschnitten.

So liegen z. B. die Zahlen jeder der durch \Go{or-eq-2272-II}{(II)} dargestellten Reihen in einer Parabel, deren Parameter \(=\frac{1}{2}\) ist. Diejenige dieser Reihen, für welche \(c=11\) ist, besteht aus den Zahlen
\[0_0, \quad 1_9, \quad 2_{14}, \quad 3_{15}, \quad 4_{12}, \quad 5_5,\]
und es wird daher z. B. die Gerade durch \(2_{14}\) und \(3_{15}\) die Hauptreihe in dem doppelten Producte aus \(2\) in \(3\), d. i. in \(12\) treffen.

\NFolio{MB4}{624}\emph{g}) Eben so, wie jetzt aus den Reihen \Go{or-eq-2272-0}{(0)} und \Go{or-eq-2272-I}{(I)} die folgenden \Go{or-eq-2272-II}{(II)}, \(\ldots\) (M), \(\ldots\) hergeleitet wurden, kann man auch in entgegengesetzter Richtung zu neuen Reihen \Go{or-eq-2278-IS}{(I*)}, (II*), \(\ldots\) (M*), \(\ldots\) fortgehen, von denen jede aus der vorhergehenden, also \Go{or-eq-2278-IS}{(I*)} aus \Go{or-eq-2272-0}{(0)}, (II*) aus \Go{or-eq-2278-IS}{(I*)}, u. s. w. auf gleiche Art, wie \Go{or-eq-2272-0}{(0)} aus \Go{or-eq-2272-I}{(I)}, entspringt. Die Reihen \Go{or-eq-2278-IS}{(I*)} und (M*) werden hiernach sein:
\[\EqKey{or-eq-2278-IS}0_0, \quad 1_{c+1}, \quad 2_{2(c+2)}, \ldots a_{a(c+a)}, \ldots \tag{I*}\]
\[0_0, \quad 1_{c+m}, \quad 2_{2(c+2m)}, \ldots a_{a(c+am)}, \ldots \tag{M*}\]
Die Reihe \Go{or-eq-2278-IS}{(I*)} ist folglich einerlei mit der obigen \Go{or-eq-2267-beta}{(\(\beta\))}, so dass das System von Reihen, welches man aus \Go{or-eq-2278-IS}{(I*)} für die verschiedenen Werthe von \(c\) erhält, dasselbe ist, welches wir oben als das zweite bezeichneten. Hinsichtlich der übrigen Reihen reicht es hin, zu bemerken, dass (M*) zu (M) in derselben Beziehung wie \Go{or-eq-2278-IS}{(I*)} zu \Go{or-eq-2272-I}{(I)} steht.

\selectlanguage{german}\frenchspacing
\UnitStart{16}{No. 16}{16. Ueber die phoronomische Deutung des Taylor’schen Theorems (1846)}
\Source{\emph{Leipziger Sitzungsberichte}~1 (1847); \emph{Crelle’s Journal}~36 (1848). \emph{Gesammelte Werke}~IV (1887), pp.~625--630}
\PaperTitle{\NFolio{MB4}{625}Ueber die phoronomische Deutung des Taylor'schen Theorems.}
\Center{[Berichte über die Verhandlungen der K. Sächs. Gesellschaft der Wissenschaften zu Leipzig, I. Bd. S. 79--82, Sitzung vom 7. Nov. 1846, auch abgedruckt in Crelle's Journal für Mathematik, Band 36, S. 91--94.]}
\NFolio{MB4}{627}Bedeute \(Ft\) eine beliebige Function der Veränderlichen \(t\), und seien \(t_1\) und \(t_2\) zwei bestimmte Werthe von \(t\), so ist nach \Sp{Taylor}:
\[\begin{gathered} Ft_2-Ft_1=F(t_1+t_2-t_1)-F(t_1) \\ =(t_2-t_1)F't_1+\frac{1}{2}(t_2-t_1)^{2}F''t_1+\frac{1}{2.3}(t_2-t_1)^{3}F'''t_1+\ldots, \end{gathered}\]
worin \(F't_1\), \(F''t_1\), \(F'''t_1\), u. s. w. die Werthe von \(\frac{dFt}{dt}\), \(\frac{d^{2}Ft}{dt^{2}}\), \(\frac{d^{3}Ft}{dt^{3}}\), u. s. w. für \(t=t_1\) bezeichnen.

Sei nun \(t\) die von einer gewissen Epoche an gerechnete Zeit, also \(Ft\) irgend eine im Verlaufe der Zeit sich ändernde Grösse. Alsdann ist \(Ft_2-Ft_1\) die Aenderung von \(Ft\) während der von \(t=t_1\) bis \(t=t_2\) verfliessenden Zeit; \(F't_1\) aber, oder die durch \(dt\) dividirte Aenderung von \(Ft\) während des auf \(t_1\) folgenden Elementes \(dt\), ist nichts Anderes als die Geschwindigkeit, mit welcher sich \(Ft\) am Ende der Zeit \(t_1\) ändert. Ebenso ist \(F''t_1\), oder der Werth \(\frac{dF't}{dt}\) für \(t=t_1\), die Geschwindigkeit, mit welcher sich \(F't\) zu derselben Zeit ändert; \(F'''t_1\) die Geschwindigkeit der Aenderung von \(F''t\) zu derselben Zeit; u. s. w.

Wir wollen hiernach die aus \(Ft\) abgeleiteten Functionen \(F't\), \(F''t\), \(F'''t\), u. s. w. die erste, zweite, dritte, u. s. w. Geschwindigkeit von \(Ft\) nennen, so dass die \((m+1)\)-te Geschwindigkeit von \(Ft\) diejenige ist, mit welcher sich die \(m\)-te Geschwindigkeit ändert.

Das anschaulichste Beispiel giebt uns ein in einer geraden Linie nach einem gewissen Gesetze sich bewegender Punkt \(P\). Bestehe dieses Gesetz darin, dass am Ende der Zeit \(t\) der Abstand des Punktes \(P\) von dem zum Anfange der Linie genommenen Punkte, welcher \(A\) heisse, gleich \(Ft\) sei, und heissen \(P_1\), \(P_2\) die Oerter von \(P\) am Ende von \(t_1\) und von \(t_2\), so wird
\NFolio{MB4}{628}\[Ft_2-Ft_1=AP_2-AP_1=P_1P_2,\]
und daher, wenn wir die Endpunkte der Zeitlängen \(t_1\) und \(t_2\) mit \(T_1\) und \(T_2\) bezeichnen und die erste, zweite, dritte, u. s. w. Geschwindigkeit, mit welcher sich \(AP\) zur Zeit \(T_1\) ändert, \(v_1'\), \(v_1''\), \(v_1'''\), u. s. w. nennen:
\[P_1P_2=T_1T_2\cdot v_1'+\frac{1}{2}T_1T_2^{2}.v_1''+\frac{1}{2.3}T_1T_2^{3}.v_1'''+\ldots,\]
wobei nur noch zu bemerken ist, dass, weil die erste Geschwindigkeit, mit welcher sich \(AP\) ändert, offenbar mit der Geschwindigkeit von \(P\) selbst einerlei ist, auch die folgenden Geschwindigkeiten von \(AP\) mit den gleichvielten von \(P\) identisch sind.

Es ist leicht einzusehen, dass diese Formel für die Länge des während \(T_1T_2\) zurückgelegten Weges auch dann noch Gültigkeit behält, wenn der Punkt sich krummlinig bewegt, und wenn seine Geschwindigkeiten bloss aus der Grösse der von ihm in den einzelnen Zeitelementen durchlaufenen Wege, ohne Rücksicht auf deren sich alsdann fortwährend ändernde Richtung, bestimmt werden. Es lässt sich aber die Formel, wenn die Bewegung nicht geradlinig ist, noch auf eine andere Weise deuten: so nämlich, dass die Aenderung nicht bloss der Länge, sondern auch der Richtung des Weges mit in Betracht gezogen wird.

Bewege sich demnach der Punkt \(P\) krummlinig; \(P_1\) und \(P_2\) seien die Oerter von \(P\) in den Zeitpunkten \(T_1\) und \(T_2\), und \(A\) sei ein irgendwo angenommener ruhender Punkt. Die gerade Linie \(AP\) wird alsdann eine im Verlaufe der Zeit ihre Länge und Richtung zugleich ändernde Linie, wenigstens im Allgemeinen, sein. Die Aenderung von \(AP\) während \(T_1T_2\), als wodurch \(AP_1\) in \(AP_2\) übergeht, ist die gerade Linie \(P_1P_2\), indem dieselbe geometrisch, d. i. nicht bloss ihrer Länge, sondern auch ihrer Richtung nach, zu \(AP_1\) addirt, die Linie \(AP_2\) giebt. Um die Geschwindigkeit, mit welcher sich \(AP\) zur Zeit \(T_1\) ändert, zu finden, setze man den Zeittheil \(T_1T_2\) unendlich klein, das \(m\)-fache desselben gleich der Zeiteinheit, wo daher \(m\) eine unendlich grosse Zahl bezeichnet. Die Linie \(P_1P_2\) ist dann ebenfalls unendlich klein und giebt, wenn sie \(m\)-mal nach einerlei Richtung an einander gesetzt wird, die verlangte Geschwindigkeit. Letztere wird daher durch eine Linie dargestellt, welche die Richtung \(P_1P_2\) und eine Länge gleich \(m.P_1P_2\) hat, und ist folglich einerlei mit der Geschwindigkeit, welche \(P\) selbst zur Zeit \(T_1\) hat.

Von einer geraden, ihre Länge und Richtung stetig ändernden Linie \(AP\) ist demnach, wenn ihr Anfangspunkt \(A\) unverändert bleibt, \NFolio{MB4}{629}die Geschwindigkeit ihrer Aenderung, der Grösse und Richtung nach, einerlei mit der Geschwindigkeit ihres Endpunktes \(P\).

Es werden daher auch die zweite, dritte, u. s. w. Geschwindigkeit von \(AP\) einerlei mit der ebensovielten Geschwindigkeit von \(P\) sein. Um diese höheren Geschwindigkeiten zu finden, lasse man zunächst einen Punkt \(Q\) in Bezug auf einen ruhenden Punkt \(B\) sich also bewegen, dass die gerade Linie \(BQ\) stets gleich und gleichgerichtet mit der Geschwindigkeit von \(P\) ist; und es wird nach demselben Satze die Geschwindigkeit von \(Q\) ihrer Grösse und Richtung nach gleich der Geschwindigkeit, mit welcher sich \(BQ\), d. i. die Geschwindigkeit von \(P_1\Sic{103}\), ändert, also gleich der zweiten Geschwindigkeit von \(P\) sein. Eben so wird, wenn man einem dritten Punkte \(R\) gegen einen ruhenden \(C\) eine solche Bewegung giebt, dass die Linie \(CR\) stets gleich und gleichgerichtet mit der Geschwindigkeit von \(Q\) ist, die Geschwindigkeit von \(R\) gleich der zweiten Geschwindigkeit von \(Q\), gleich der dritten Geschwindigkeit von \(P\) sein, u. s. w.; wobei nur noch bemerkt werden mag, dass die zweite Geschwindigkeit von \(P\), sowohl ihrer Richtung, als Grösse nach, einerlei mit der sogenannten beschleunigenden Kraft ist, durch welche die Bewegung von \(P\) hervorgebracht wird.

Es lässt sich nun leicht zeigen, dass die \Sp{Taylor'}sche Reihe in der ihr vorhin für die geradlinige Bewegung eines Punktes \(P\) gegebenen Form
\[P_1P_2=T_1T_2.v_1'+\frac{1}{2}T_1T_2^{2}.v_1''+\frac{1}{2.3}T_1T_2^{3}.v_1'''+\ldots\]
auch für eine krummlinige Bewegung gilt, wenn man \(v_1'\), \(v_1''\), \(v_1'''\), \(\ldots\), d. i. die erste und die folgenden Geschwindigkeiten von \(P\) im Zeitpunkte \(T_1\), auf die eben gezeigte Weise bestimmt, und sie somit als gerade Linien von bestimmter Länge und Richtung darstellt. Wird nämlich die Zeitlänge \(T_1T_2\) nach der als Zeiteinheit festgesetzten Zeitlänge als reine Zahl ausgedrückt, werden die Linien \(v_1'\), \(v_1''\), \(\ldots\) resp. mit den Zahlen \(T_1T_2\), \(\frac{1}{2}T_1T_2^{2}\), \(\ldots\) multiplicirt, und sie somit in andere verwandelt, welche dieselben Richtungen, wie die ersteren haben, deren Längen aber resp. das \(T_1T_2\)-fache, das \(\frac{1}{2}T_1T_2^{2}\)-fache, u. s. w. von den Längen der ersteren sind, und werden diese neuen Linien geometrisch addirt, d. h. parallel mit ihren Richtungen an einander gesetzt, jede folgende mit ihrem Anfangspunkte an den Endpunkt der nächst vorhergehenden: so ist die geometrische Summe, oder die gerade Linie, welche vom Anfangspunkte bis zum Endpunkte der durch die Addition entstandenen gebrochenen Linie gezogen wird, \NFolio{MB4}{630}gleich und gleichgerichtet mit \(P_1P_2\); oder, was auf dasselbe hinauskommt: geht man bei der Bildung der gebrochenen Linie von \(P_1\) als Anfangspunkte aus, so erhält man \(P_2\) als ihren Endpunkt.

Um diesen Satz, dessen Beweis ich hier übergehe, noch durch ein ganz einfaches Beispiel zu erläutern, will ich die zweite Geschwindigkeit von \(P\), oder die beschleunigende Kraft, durch welche \(P\) getrieben wird, von constanter Grösse und Richtung annehmen; es sei die Schwerkraft. Alsdann sind die dritte und die folgenden Geschwindigkeiten von \(P\) Null; die zweite ist vertical nach unten gerichtet, hat, wenn die Secunde zur Zeiteinheit genommen wird, eine Grösse von dreissig Pariser Fuss, und es ist:
\[P_1P_2=T_1T_2.v_1'+\frac{1}{2}T_1T_2^{2}.v_1''.\]
Hierin ist \(T_1T_2.v_1'\) der Weg des Punktes \(P\), wenn letzterer von \(P_1\) aus, wo er sich im Zeitpunkte \(T_1\) befindet, ohne Aenderung der Grösse und Richtung der Geschwindigkeit \(v_1'\), welche er in \(T_1\) hat, die Zeitlänge \(T_1T_2\) hindurch fortgegangen wäre; es werde dieser Weg durch die Linie \(P_1O\) vorgestellt. Das folgende Glied, gleich \(T_1T_2^{2}.15\) Fuss, ist der Fallraum eines Körpers während der vom Anfange des Falles an gerechneten Zeit \(T_1T_2\), und man wird folglich den Ort \(P_2\) des Punktes zur Zeit \(T_2\) erhalten, wenn man an \(O\) eine diesem Fallraume gleiche, vertical nach unten gerichtete Linie \(OP_2\) setzt; --- ganz übereinstimmend mit der bekannten Construction, durch welche man bei einem geworfenen Körper, aus dem Orte und der Geschwindigkeit des Körpers am Anfange der Bewegung, seinen Ort in einem gegebenen späteren Zeitpunkte findet.

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{17}{Aus dem Nachlass}
\UnitStart{17}{No. 17}{17. Ueber eine akustische Aufgabe}
\Source{\emph{Gesammelte Werke}~IV (1887), pp.~631--639}
\PaperTitle{\NFolio{MB4}{631}Ueber eine akustische Aufgabe.}
\Center{Aus den nachgelassenen Papieren von A. F. Möbius, 1855, nebst einem Auszug aus der Correspondenz zwischen Möbius und Grassmann.}
\NFolio{MB4}{633}\Sp{Aufgabe}. \emph{Ein Tonsystem zu construiren von der Beschaffenheit, dass sich für jeden Ton desselben andere Töne in demselben vorfinden, welche sich --- der Schwingungszahl nach --- zu ersterem wie \(\frac{1}{5}\), \(\frac{1}{3}\), \(\frac{1}{2}\), \(2\), \(3\), \(5\) zu \(1\) entweder vollkommen, oder doch so nahe verhalten, dass der Unterschied vom vollkommenen Verhältnisse nicht leicht in die Ohren fällt, obgleich die Intervalle je zweier nächstfolgender Töne des Systems noch sehr gut wahrnehmbar sein sollen.}

Weil \(1:2\) und \(1:\frac{1}{2}\) die einfachsten unter den angenommenen Verhältnissen sind, und daher kleine Abweichungen von denselben mehr als bei jedem anderen Verhältnisse wahrnehmbar sein dürften, so wollen wir noch festsetzen, dass die Verhältnisse \(1:2\) und \(1:\frac{1}{2}\) stets vollkommen rein sich finden sollen.

\Sp{Auflösung}. 1) Indem wir für's Erste die Verhältnisse \(1:2\) und \(1:\frac{1}{2}\) unberücksichtigt lassen, müssen sich zu einem gewissen Tone, den wir als Grundton annehmen und \(=1\) setzen wollen, noch die Töne
\[\frac{1}{5}, \frac{1}{3}, 3, 5\]
vorfinden. Wegen des ersten dieser vier Töne, \(\frac{1}{5}\), müssen noch die vier Töne
\[\frac{1}{5}\cdot\frac{1}{5}=\frac{1}{25}, \quad \frac{1}{5}\cdot\frac{1}{3}=\frac{1}{15}, \quad \frac{1}{5}\cdot 3=\frac{3}{5}, \quad \frac{1}{5}\cdot 5=1\]
in der Reihe vorkommen. Ebenso führt der Ton
\[\begin{array}{ccccclllll} \frac{1}{3}&\text{zu}&\text{den}&\text{vier}&\text{Tönen:}&\frac{1}{15},&\frac{1}{9},&1,&\frac{5}{3}; \\[7pt] 3&\text{-}&\text{-}&\text{-}&\text{-}&\frac{3}{5},&1,&9,&15; \\[7pt] 5&\text{-}&\text{-}&\text{-}&\text{-}&1,&\frac{5}{3},&15,&25. \end{array}\]

\NFolio{MB4}{634}2) Somit haben wir bis jetzt folgende dreizehn Töne
\[1, \frac{1}{5}, \frac{1}{3}, 3, 5, \frac{1}{25}, \frac{1}{15}, \frac{3}{5}, \frac{1}{9}, \frac{5}{3}, 9, 15, 25,\]
die noch mit den Potenzen von \(2\) und \(\frac{1}{2}\) zu multipliciren, d. i. in den verschiedenen Octaven zu nehmen, sind. Zwischen \(1\) und \(2\) fallen alsdann die Töne
\[1, \frac{8}{5}, \frac{4}{3}, \frac{3}{2}, \frac{5}{4}, \frac{32}{25}, \frac{16}{15}, \frac{6}{5}, \frac{16}{9}, \frac{5}{3}, \frac{9}{8}, \frac{15}{8}, \frac{25}{16}, 2,\]
oder wenn man sie ihrer Grösse nach ordnet:
\[1, \frac{16}{15}, \frac{9}{8}, \frac{6}{5}, \frac{5}{4}, \frac{32}{25}, \frac{4}{3}, \frac{3}{2}, \frac{25}{16}, \frac{8}{5}, \frac{5}{3}, \frac{16}{9}, \frac{15}{8}, 2.\]

3) Das Verhältniss jedes dieser Töne (vom zweiten an) zum nächstvorhergehenden ist
\[\begin{array}{l|l|l} \frac{16}{15}:1=\frac{16}{15}=1+\frac{1}{15}&\frac{32}{25}:\frac{5}{4}=\frac{128}{125}=1+\frac{1}{42}&\frac{8}{5}:\frac{25}{16}=\frac{128}{125}=1+\frac{1}{42} \\[7pt] \frac{9}{8}:\frac{16}{15}=\frac{135}{128}=1+\frac{1}{18}&\frac{4}{3}:\frac{32}{25}=\frac{100}{96}=1+\frac{1}{24}&\frac{5}{3}:\frac{8}{5}=\frac{25}{24}=1+\frac{1}{24} \\[7pt] \frac{6}{5}:\frac{9}{8}=\frac{48}{45}=1+\frac{1}{15}&\frac{3}{2}:\frac{4}{3}=\frac{9}{8}=1+\frac{1}{8}&\frac{16}{9}:\frac{5}{3}=\frac{48}{45}=1+\frac{1}{15} \\[7pt] \frac{5}{4}:\frac{6}{5}=\frac{25}{24}=1+\frac{1}{24}&\frac{25}{16}:\frac{3}{2}=\frac{50}{48}=1+\frac{1}{24}&\frac{15}{8}:\frac{16}{9}=\frac{135}{128}=1+\frac{1}{18} \\[7pt] &&2:\frac{15}{8}=\frac{16}{15}=1+\frac{1}{15} \end{array}\]
Unter diesen Verhältnissen weichen die zwei (in der ersten Horizontalreihe)
\[\frac{32}{25}:\frac{5}{4} \text{ und } \frac{8}{5}:\frac{25}{16}\]
weit weniger als alle übrigen und auch an sich nur sehr wenig von dem Verhältnisse \(1:1\) ab, so dass wir die Töne \(\frac{32}{25}\) und \(\frac{5}{4}\), so wie die Töne \(\frac{8}{5}\) und \(\frac{25}{16}\) als einerlei unter sich betrachten und den einen Ton jedes dieser Paare weglassen können. Mit Weglassung der zusammengesetzteren \(\frac{32}{25}\) und \(\frac{25}{16}\) bleibt uns demnach zwischen \(1\) und \(2\) die Tonreihe übrig
\[\EqKey{or-eq-2295-A}1, \frac{16}{15}, \frac{9}{8}, \frac{6}{5}, \frac{5}{4}, \frac{4}{3}, \frac{3}{2}, \frac{8}{5}, \frac{5}{3}, \frac{16}{9}, \frac{15}{8}, 2. \tag{A}\]

4) Der Kürze willen mag ein Ton \(a\) des Systems \Sp{complet} heissen, wenn sich im System noch die Töne \(\frac{1}{5}a\), \(\frac{1}{3}a\), \(3a\), \(5a\) (mit ihren Octaven, so wie die Octaven von \(a\) selbst) oder doch die Töne \NFolio{MB4}{635}\(\frac{1}{5}ax\), \(\frac{1}{3}ay\), \(3az\), \(5at\) vorfinden, wo \(x\), \(y\), \(z\), \(t\) Brüche sind, die von der Einheit nur sehr wenig --- nur um \(\frac{1}{42}\), wie im Vorigen der Bruch \(\frac{135}{128}\Sic{104}\), oder noch weniger --- abweichen. Die Forderung unserer Aufgabe ist daher, \Sp{dass jeder Ton des Systems complet sein soll}.

In der Tonreihe \Go{or-eq-2295-A}{(A)} sind nun zufolge der Construction derselben die fünf Töne \(\frac{1}{5}\), \(\frac{1}{3}\), \(1\), \(3\), \(5\) complet, oder wenn sie in die Octave von \(1\) bis \(2\) transponirt und hier in ihrer Folge genommen werden, die fünf Töne
\[1, \frac{5}{4}, \frac{4}{3}, \frac{3}{2}, \frac{8}{5},\]
also ausser \(1\) noch die vier mittleren Töne der Reihe \Go{or-eq-2295-A}{(A)}.

Nächstdem sind noch complet \(\frac{6}{5}\) und \(\frac{5}{3}\), oder die Töne in \Go{or-eq-2295-A}{(A)}, welche jene vier mittleren einschliessen. Denn \(\frac{6}{5}\) wird complet durch \(\frac{1}{5}\cdot\frac{6}{5}\), \(\frac{1}{3}\cdot\frac{6}{5}\), \(3\cdot\frac{6}{5}\), \(5\cdot\frac{6}{5}\), oder in der Octave von \(1\) bis \(2\) durch
\[\frac{48}{25}=\frac{\mathbf{15}}{\mathbf{8}}\cdot\frac{128}{125}, \quad \frac{\mathbf{8}}{\mathbf{5}}, \quad \frac{9}{5}=\frac{\mathbf{16}}{\mathbf{9}}\cdot\frac{81}{80}, \quad \frac{\mathbf{3}}{\mathbf{2}}.\FnM{or22}\]\par\nobreak \FnT{or22}{Hierbei und so auch im Folgenden sind Töne, wenn sie in \Go{or-eq-2295-A}{(A)} sich vorfinden, fett gedruckt.}

Zweitens wird \(\frac{5}{3}\) complet gemacht durch \(\frac{1}{5}\cdot\frac{5}{3}\), \(\frac{1}{3}\cdot\frac{5}{3}\), \(3\cdot\frac{5}{3}\), \(5\cdot\frac{5}{3}\), also in der Octave von \(1\) bis \(2\) durch
\[\frac{\mathbf{4}}{\mathbf{3}}, \quad \frac{10}{9}=\frac{\mathbf{9}}{\mathbf{8}}\cdot\frac{80}{81}, \quad \frac{\mathbf{5}}{\mathbf{4}}, \quad \frac{25}{24}=\frac{\mathbf{16}}{\mathbf{25}}\Sic{105}\cdot\frac{125}{128}.\]

5) Von der Reihe \Go{or-eq-2295-A}{(A)} bleiben demnach noch vier Töne, zwei am Anfang und zwei am Ende der Reihe:
\[\frac{16}{15}, \frac{9}{8} \text{ und } \frac{16}{9}, \frac{15}{8}\]
zu untersuchen übrig.
\[\begin{array}{cccccrl} \text{Der}&\text{Ton}&\frac{16}{15}&\text{wird}&\text{complet}&\text{durch}&\frac{16}{75}, \frac{16}{45}, \frac{16}{5}, \frac{16}{3}, \\[7pt] &&&&&\text{d. i. durch}&\frac{128}{75}=\frac{\mathbf{5}}{\mathbf{3}}\cdot\frac{128}{125}, \frac{64}{45}, \frac{\mathbf{8}}{\mathbf{5}}, \frac{\mathbf{4}}{\mathbf{3}}. \\[7pt] \text{-}&\text{-}&\frac{9}{8}&\text{-}&\text{-}&\text{durch}&\frac{9}{40}, \frac{3}{8}, \frac{27}{8}, \frac{45}{8}, \\[7pt] &&&&&\text{d. i. durch}&\frac{9}{5}=\frac{\mathbf{16}}{\mathbf{9}}\cdot\frac{81}{80}, \frac{\mathbf{3}}{\mathbf{2}}, \frac{27}{16}=\frac{\mathbf{5}}{\mathbf{3}}\cdot\frac{81}{80}, \frac{45}{32}. \end{array}\]
\NFolio{MB4}{636}\[\begin{array}{cccccrl} \text{Der}&\text{Ton}&\frac{16}{9}&\text{wird}&\text{complet}&\text{durch}&\frac{16}{45}, \frac{16}{27}, \frac{16}{3}, \frac{80}{9}, \\[7pt] &&&&&\text{d. i. durch}&\frac{64}{45}, \frac{32}{27}=\frac{\mathbf{6}}{\mathbf{5}}\cdot\frac{80}{81}, \frac{\mathbf{4}}{\mathbf{3}}, \frac{10}{9}=\frac{\mathbf{9}}{\mathbf{8}}\cdot\frac{80}{81}. \\[7pt] \text{-}&\text{-}&\frac{15}{8}&\text{-}&\text{-}&\text{durch}&\frac{3}{8}, \frac{5}{8}, \frac{45}{8}, \frac{75}{8}, \\[7pt] &&&&&\text{d. i. durch}&\frac{\mathbf{3}}{\mathbf{2}}, \frac{\mathbf{5}}{\mathbf{4}}, \frac{45}{32}, \frac{75}{64}=\frac{\mathbf{6}}{\mathbf{5}}\cdot\frac{125}{128}. \end{array}\]

6) Von den vier Tönen, durch welche jeder der vier Töne \(\frac{16}{5}\Sic{106}\), \(\frac{9}{8}\), \(\frac{16}{9}\) und \(\frac{15}{8}\) complet wird, sind demnach immer \Sp{drei}, theils vollkommen, theils sehr nahe, in \Go{or-eq-2295-A}{(A)} schon enthalten. Der \Sp{vierte} ist abwechselnd \(\frac{64}{45}\) und \(\frac{45}{32}\), wofür wir aber einen einzigen nehmen können, da \(\frac{64}{45}:\frac{45}{32}=\frac{2048}{2025}=1+\frac{1}{88}\) ist. Dieser eine, er sei \(\frac{45}{32}\), fällt in \Go{or-eq-2295-A}{(A)} zwischen \(\frac{4}{3}\) und \(\frac{3}{2}\) (also in die Mitte der Reihe), kommt aber keinem von beiden so nahe, dass er als damit zusammenfallend angesehen werden könnte. Denn es ist
\[\frac{3}{2}:\frac{45}{32}=\frac{16}{15}=1+\frac{1}{15} \text{ und } \frac{45}{32}:\frac{4}{3}=\frac{135}{128}=1+\frac{1}{18}.\]

Wir sind daher genöthigt, \(\frac{45}{32}\) als neuen Ton in \Go{or-eq-2295-A}{(A)} aufzunehmen. Die vier ihn complet machenden Töne sind aber keine neuen, sondern die vier in 5) untersuchten und daher in \Go{or-eq-2295-A}{(A)} schon enthaltenen Töne \(\frac{16}{15}\), \(\frac{9}{8}\), \(\frac{16}{9}\), \(\frac{15}{8}\). Denn es war
\[\frac{1}{3}\cdot\frac{\mathbf{16}}{\mathbf{15}}=\frac{16}{45}=\frac{1}{4}\cdot\frac{64}{45}, \quad 5\cdot\frac{\mathbf{9}}{\mathbf{8}}=\frac{45}{8}=4\cdot\frac{45}{32}, \quad \frac{1}{5}\cdot\frac{\mathbf{16}}{\mathbf{9}}=\frac{1}{4}\cdot\frac{64}{45}, \quad 3\cdot\frac{\mathbf{15}}{\mathbf{8}}=4\cdot\frac{45}{32},\]
also auch umgekehrt
\[3\cdot\frac{64}{45}=4\cdot\frac{\mathbf{16}}{\mathbf{15}}, \quad \frac{1}{5}\cdot\frac{45}{32}=\frac{1}{4}\cdot\frac{\mathbf{9}}{\mathbf{8}}, \quad 5\cdot\frac{64}{45}=4\cdot\frac{\mathbf{16}}{\mathbf{9}}, \quad \frac{1}{3}\cdot\frac{45}{32}=\frac{1}{4}\cdot\frac{\mathbf{15}}{\mathbf{8}};\]
folglich u. s. w.

7) Mit dem Tone \(\frac{45}{32}\) und seinen Octaven ist demnach das Tonsystem geschlossen und die Aufgabe gelöst. Die zwischen \(1\) und \(2\) fallenden Töne sind nämlich, \(1\) mit gerechnet, folgende zwölf:
\[\EqKey{or-eq-2303-B}1, \frac{16}{15}, \frac{9}{8}, \frac{6}{5}, \frac{5}{4}, \frac{4}{3}, \frac{45}{32}, \frac{3}{2}, \frac{8}{5}, \frac{5}{3}, \frac{16}{9}, \frac{15}{8}. \tag{B}\]
Alle übrigen Töne entstehen aus diesen durch fortgesetzte Multipliplication \NFolio{MB4}{637}\Sic{107} und Division mit \(2\). Denken wir uns auf diese Weise die Reihe nach beiden Seiten hin fortgesetzt, so verhält sich jeder Ton entweder vollkommen oder doch sehr nahe
\[\begin{array}{ccccrl} \text{zu}&\text{dem}&\text{darauf}&\text{folgenden}&12^{\text{ten}}&\text{wie } 1:2 \text{ (hier vollkommen)} \\ \text{-}&\text{-}&\text{-}&\text{-}&7^{\text{ten}}&\text{wie } 2:3 \\ \text{-}&\text{-}&\text{-}&\text{-}&4^{\text{ten}}&\text{wie } 4:5. \end{array}\]

\Sp{Zusatz}. Die Reihe \Go{or-eq-2303-B}{(B)} der zwischen \(1\) und \(2\) fallenden Töne wird nach Weglassung der Potenzen von \(2\):
\[\frac{1}{3\cdot 5}, 3\cdot 3, \frac{3}{5}, 5, \frac{1}{3}, 3\cdot 3\cdot 5 \text{ oder } \frac{1}{3\cdot 3\cdot 5}, 3, \frac{1}{5}, \frac{5}{3}, \frac{1}{3\cdot 3}, 3\cdot 5.\]
Hierbei ist das Product aus dem ersten Tone in den letzten \(=1\), aus dem zweiten in den vorletzten \(=1\), aus dem dritten in den vorvorletzten \(=1\), u. s. f. Es ist daher auch, wenn man der Reihe \Go{or-eq-2303-B}{(B)} als letztes Glied \(2\) hinzufügt, das Product aus je zwei vom Anfang und Ende gleich weit nach der Mitte zu liegenden Gliedern \(=2\). Das mittelste mit sich selbst multiplicirt, giebt ebenfalls \(2\). Denn es ist nahe (siehe vorher) \(\frac{45}{32}\cdot\frac{45}{32}=\frac{45}{32}\cdot\frac{64}{45}\).

\ShortRule
Auf die vorstehende akustische Aufgabe beziehen sich die folgenden Stellen aus Briefen zwischen \Sp{Möbius} und H. \Sp{Grassmann}:

\Center{Möbius an Grassmann (Leipzig, 26. Februar 1855).}
»Durch die Lesung Ihrer Programmabhandlung\Fn{\emph{Uebersicht der Akustik und niederen Optik.} Programmabhandlung des Stettiner Gymnasiums, 1854. Im Jahre 1877 publicirte \Sp{Grassmann} (geb. 15. April 1809, gest. 26. Sept. 1877) in Wiedemann's Annalen eine akustische Abhandlung \emph{über die physikalische Natur der Sprachlaute.} A. d. H.} bin ich an einen schon vor fünfzehn oder noch mehreren Jahren von mir gemachten Versuch erinnert worden, die Töne der chromatischen Tonleiter durch die Forderung zu bestimmen, dass zu jedem Tone sich zugleich die Quinte auf- und abwärts, und die grosse Terz auf- und abwärts vorfinden, dass also, wenn \(a\) ein Ton der Leiter ist, auch die Töne \(\frac{1}{5}a\), \(\frac{1}{3}a\), \(3a\), \(5a\) nebst ihren Octaven in der Leiter vorkommen. Ich habe also die chromatische Tonleiter bloss mit den Primzahlen \(2\), \(3\), \(5\) zu construiren versucht. Ich erlaube mir von diesem Versuche, den ich nicht veröffentlicht, auch noch keinem Sachverständigen vorgelegt habe, Ihnen eine Abschrift hiermit zu übersenden. Vielleicht haben Sie später einmal die Güte, mir eine Bemerkung darüber zukommen zu lassen.« \(\ldots\)

\Center{Grassmann an Möbius (Stettin, 17. Mai 1855).}
»Ihre akustische Abhandlung habe ich mit grossem Interesse gelesen. Es ist eine solche chromatische Tonleiter, die nur vermittelst der Primzahlen \(2\), \(3\) \NFolio{MB4}{638}und \(5\) construirt ist, von nicht geringer Bedeutung, da sie in der That lauter vollkommen melodische Intervalle darbietet, d. h. solche Intervalle, wie sie in der Fortschreitung der Melodie in vollkommener Reinheit vorkommen können; wie z. B. der halbe Ton \(\frac{25}{24}\), wenn die Melodie aus der Durterz in die Mollterz, oder aus der kleinen None in die Octave übergeht, oder die Quinte \(\frac{40}{27}\), wenn die Melodie in der dorischen Tonart von \emph{d} nach \emph{a} fortschreitet, u. s. w.; manche der Intervalle würden freilich schon seltener, vielleicht nie in einer schönen Melodie vorkommen können.

»Der halbe Ton \(\frac{135}{128}\) möchte sich noch in Melodieen vorfinden, in welchen z. B. die Tonfolge \emph{f fis g} mit den Duraccorden über \emph{f d g} begleitet gedacht wird; vorausgesetzt, dass diese Basstöne der \emph{C}-durscala angehören, also Das unmelodischeste Intervall, das in Ihrer Tonleiter vorkommt, ist die unvermeidliche Quinte \(\frac{1024}{675}\), welche zwischen \emph{fis} und \emph{cis} liegt, und hier ist es unmöglich eine Melodie zu ersinnen, die dies Intervall in seiner Reinheit darstellte; freilich ist es nur um einen zehntel Ton (um \(\frac{2048}{2025}\)) grösser als die reine Quinte, entspricht also den gewöhnlichen Anforderungen angenäherter Reinheit.

\Figs{\OneFig{MB4_638.unnumbered}{}}
»Die Primzahl \(7\) haben Sie gewiss mit Recht ausgeschlossen, da sie keine anderen melodischen Intervalle liefert als \(\frac{8}{7}\), \(\frac{7}{6}\), \(\frac{15}{14}\) und allenfalls \(\frac{7}{5}\).

»Was nun die Ausführung Ihrer Idee betrifft, so könnte man über zwei Töne zweifelhaft sein; nämlich wenn man \emph{fis} \(=\frac{64}{45}\) statt \(\frac{45}{32}\) setzte, so würde die Reinheit der Intervalle dieselbe bleiben; die Quinte \(\frac{1024}{675}\) würde zwischen \emph{h} und \emph{fis} statt zwischen \emph{fis} und \emph{cis} liegen, und eben so würden die Terzen von \emph{d} nach \emph{fis} und von \emph{fis} nach \emph{ais} sich vertauschen. Man hätte aber dabei den Vortheil grösserer Symmetrie, indem die chromatische Fortschreitung innerhalb der ersten Quarte von \emph{c} nach \emph{f} genau dieselbe wäre, wie innerhalb der daran sich anschliessenden Quarte von \emph{f} nach \emph{b}, während bei beiden Tonleitern die Fortschreitung in der Quarte von \emph{c} abwärts nach \emph{g} genau eben so erfolgt, wie die aufwärts von \emph{c} nach \emph{f}. Dies tritt besonders anschaulich hervor, wenn man die drei halben Töne \(\frac{16}{15}\), \(\frac{135}{128}\), \(\frac{25}{24}\) beziehlich mit \(\alpha\), \(\beta\), \(\gamma\) bezeichnet, und die halben Töne der chromatischen Scala neben einander hinschreibt. Man erhält so
\[\begin{array}{ccccccccccccccc} |&\alpha\ \beta&|&\alpha\ \gamma&|&\alpha&|&\alpha\ \beta&|&\alpha\ \gamma&|&\alpha\ \beta&|&\alpha&| \\ c&&d&&e&&f&&g&&a&&h&&c \end{array}\]
Bei Ihrer Tonleiter sind dann nur die halben Töne zwischen \emph{f} und \emph{g} vertauscht

\NFolio{MB4}{639}»Ferner könnte man \emph{fis} nehmen, wie in Ihrer Tonleiter, aber \emph{b} \(=\frac{9}{5}\) setzen statt \(\frac{16}{9}\). Dadurch würde noch eine Terz mehr, nämlich die von \emph{b} zu \emph{d} rein werden, während die Quinten denselben Grad der Reinheit behalten. Freilich würde dabei die oben erwähnte Symmetrie verloren gehen, dafür aber eine neue Art der Symmetrie hervortreten, welche sich besonders bei der Quintenfortschreitung zeigt. Nämlich in dem untenstehenden Quintencirkel haben dann die Quinten die dabei stehende Grösse
\[\begin{array}{ccccccccccccccccccccccccc} f&&c&&g&&d&&a&&e&&h&&\text{\emph{fis}}&&\text{\emph{cis}}&&\text{\emph{gis}}&&\text{\emph{dis}}&&b&&f \\ &\frac{3}{2}&&\frac{3}{2}&&\frac{3}{2}&&\frac{40}{27}&&\frac{3}{2}&&\frac{3}{2}&&\frac{3}{2}&&\frac{1024}{675}&&\frac{3}{2}&&\frac{3}{2}&&\frac{3}{2}&&\frac{40}{27}& \end{array}\]
so dass also immer drei reine Quinten auf einander folgen, und diese Folgen durch die drei unreinen Quinten unterbrochen werden.

»Es kommt bei dieser chromatischen Scala dann freilich noch ein vierter halber Ton \(\frac{27}{25}\) vor, welcher zwischen \emph{a} und \emph{b} liegt und noch um ein Komma \(\left(\frac{81}{80}\right)\) grösser ist als \(\frac{16}{15}\). Welcher von diesen drei Tonleitern der Vorzug zu geben wäre, möchte schwer zu entscheiden sein; ich würde mich am meisten zu der letztgenannten hinneigen, weil sie die meisten consonirenden Intervalle enthält und durch die kleinsten Zahlen ausdrückbar ist.« \(\ldots\)\Fn{Der Rest des interessanten Schreibens von \Sp{Grassmann} bezieht sich auf Untersuchungen über die physikalische Natur der Sprachlaute und Verwandtes.}.

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{18}{Abhandlungen}
\UnitStart{18}{No. 18}{18. Die wahre und die scheinbare Bahn des HALLEY’SCHEN KOMETEN bei seiner Wiederkunft im Jahre 1835 (1834)}
\Source{Leipzig, 1834. \emph{Gesammelte Werke}~IV (1887), pp.~641--642}
\PaperTitle{\NFolio{MB4}{641}Die wahre und die scheinbare Bahn des HALLEY'SCHEN KOMETEN bei seiner Wiederkunft im Jahre 1835}
\Center{anschaulich dargestellt und allgemein fasslich erklärt}
\Center{von}
\Center{August Ferdinand Möbius}
\Center{Professor der Astronomie zu Leipzig.}
\Center{Mit einer Kupfertafel.}
\Center{Leipzig 1834.}
\Center{Bei Georg Joachim Göschen.}
\NFolio{MB4}{642}\Head{\HeadMark{18-h2324}{Inhaltsangabe}Inhaltsangabe.}
Einleitung, S. 3--5.

Erklärung der ersten Figur, S. 5--17.

Erklärung der zweiten Figur, S. 18--24.

Erklärung der dritten Figur nebst Ephemeride, S. 25--35.

\selectlanguage{german}\frenchspacing
\UnitStart{19}{No. 19}{19. Die Hauptsätze der ASTRONOMIE zum Gebrauche bei seinen Vorlesungen für Gebildete (1860)}
\Source{Leipzig: Göschen, fourth edition, 1860. \emph{Gesammelte Werke}~IV (1887), pp.~643--644}
\PaperTitle{\NFolio{MB4}{643}Die Hauptsätze der ASTRONOMIE zum Gebrauche bei seinen Vorlesungen für Gebildete}
\Center{zusammengestellt}
\Center{von}
\Center{August Ferdinand Möbius.}
\Center{Vierte, verbesserte und vermehrte Auflage.}
\Center{Leipzig}
\Center{bei Georg Joachim Göschen}
\Center{1860.}
\NFolio{MB4}{644}\Head{\HeadMark{19-h2336}{Inhaltsangabe}Inhaltsangabe.}
Von der Erde, S. 3--7.

Von der Sonne, S. 7--10.

Von dem Monde, S. 11--14.

Von den Planeten, S. 14--23.

Von den Kometen, S. 24--28.

Von den Fixsternen, S. 28--33.

Von dieser populären Schrift erschien die erste Auflage im Jahre 1836, die zweite 1844, die dritte 1853, die vierte 1860, die fünfte 1868, die sechste nach \Sp{Möbius}' Ableben bei der G. J. \Sp{Göschen}'schen Verlagshandlung in Stuttgart 1874.

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{20}{Aus dem Nachlass}
\UnitStart{20}{No. 20}{20. Reservefonds einer Lebensversicherung}
\Source{\emph{Gesammelte Werke}~IV (1887), pp.~647--658}
\PaperTitle{\NFolio{MB4}{645}NACHTRAG.}
\NFolio{MB4}{647}\Head{\HeadMark{20-h2344}{I. Ueber die Berechnung des Reservefonds einer Lebensversicherungs-Gesellschaft}I. Ueber die Berechnung des Reservefonds einer Lebensversicherungs-Gesellschaft.}
\NFolio{MB4}{649}\Head{\HeadMark{20-h2345}{Vorbemerkung}Vorbemerkung.}
Nicht lange nach der im Jahre 1830 erfolgten Gründung der \Sp{Leipziger Lebensversicherungs-Gesellschaft} nahm die Direction derselben Möbius' Hilfe in Anspruch, indem sie sich von ihm auf mathematischen Principien beruhende Vorschriften und Tabellen zur Berechnung des Reservefonds erbat. Er gab dieselben im Jahre 1831 in der Form von 6 Aufgaben und 4 Tabellen, bei deren Bearbeitung er die Sterblichkeitstafel von \Sp{Babbage} und die der Abhandlung von L. A. \Sp{Scheibner} »\emph{Ueber das Rechnungswesen bei Lebensversicherungs-Gesellschaften}« zu Grunde liegenden Hauptideen benutzte. Späterhin, im Jahre 1835, unterzog er, mit Rücksicht auf eine besondere statutarische Bestimmung der Gesellschaft, jene Tabellen einer Revision und Correctur und theilte ferner im Jahre 1838 die Entwickelung der Formeln mit, nach denen die im Jahre 1831 eingereichten Tabellen berechnet worden waren. Diese Theorie des Reservefonds, die Möbius nach seinem eigenen Urtheil mit grösserer Schärfe und Klarheit als L. A. Scheibner entwickelt zu haben glaubt, während er in anderen Schriften über Lebensversicherungs-Anstalten wenig oder nichts für seinen Zweck Brauchbares gefunden, wird im Folgenden veröffentlicht. Das Manuscript dazu ist auch im Nachlass vorhanden und stimmt in allem Wesentlichen mit der bei den Acten der Leipziger Lebensversicherungs-Gesellschaft befindlichen Originalabhandlung überein. Von letzterer ist durch Vermittelung des Herrn Prof. Dr. \Sp{Heym} in Leipzig, eines Schülers von Möbius und ehemaligen Amanuensis an der Sternwarte, eine Abschrift genommen worden, welche Herr Commerzienrath \Sp{Kummer}, der derzeitige Director der Leipziger Lebensversicherungs-Gesellschaft, \NFolio{MB4}{650}dem Möbius'schen Nachlass überlassen hat. Beiden Herren sei hierdurch für ihre Unterstützung der verbindlichste Dank ausgesprochen.

Auf besonderen Wunsch des Herrn Commerzienrath Kummer füge ich hinzu, dass die Leipziger Lebensversicherungs-Gesellschaft die von Möbius aufgestellten Tabellen bei ihren Berechnungen schon seit längerer Zeit nicht mehr benutzt.

\Right{Dr. Curt Reinhardt.}
\NFolio{MB4}{651}Die Anzahl der Personen, welche zufolge der Sterblichkeitstabelle, deren man sich bedienen will, von einer gewissen Menge gleichzeitig Geborner nach Verlauf von \(m\) Jahren noch am Leben sind, werde mit \(A_m\) bezeichnet. Nach Verlauf von \(h\) Jahren seien Alle gestorben, und daher \(A_h=0\). --- Nach Babbage's Tabelle ist dieses höchste Lebensalter \(h=99\).

Seien nun \(A_m\) Personen, jede \(m\) Jahre alt, gleichzeitig zu einer Lebensversicherungsanstalt getreten; jede derselben habe ihr Leben auf ein Capital \(=C\) versichert und deshalb jährlich eine (reine) Prämie \(=p\) zu entrichten. Indem diese Prämien zu Anfang jedes neuen Jahres von den jedesmal noch lebenden Mitgliedern an die Anstalt gezahlt und von dieser jährlich zu Interessen nach einem bestimmten Zinsfusse ausgeliehen werden, zugleich aber auch nach dem Ableben jedes Mitgliedes die Summe \(C\) von der Anstalt gezahlt wird, bildet sich für die Anstalt ein Fonds, der \Sp{Reservefonds}, der anfänglich immer mehr wachsen, nachher wieder abnehmen wird, und zuletzt, wenn alle Mitglieder gestorben sind, nach dem Princip der Gegenseitigkeit sich auf Null reduciren muss. Es soll die wahrscheinliche Grösse dieses Reservefonds nach dem Verlauf von \(n\) Jahren seit dem Antritte der Mitglieder bestimmt werden.

Um diese Aufgabe zu lösen, wollen wir aus der Grösse \(R\) des Reservefonds nach \(n\) Jahren seit dem Antritt, also zu der Zeit, wo jedes der noch lebenden Mitglieder \(m+n\) Jahre alt ist, die Grösse \(R_1\) desselben für das nächstfolgende \((m+n+1)^{\text{te}}\) Jahr des Alters, hieraus seine Grösse \(R_2\) für das \((m+n+2)^{\text{te}}\) Altersjahr und so fort bis zum \(h^{\text{ten}}\) Jahre zu bestimmen suchen. Wir wissen aber schon voraus, dass er am Ende des \(h^{\text{ten}}\) Jahres Null ist. Indem wir daher den aus \(R\) für das \(h^{\text{te}}\) Jahr berechneten Reservefonds \(=0\) setzen, werden wir eine Gleichung erhalten, durch deren Auflösung sich der gesuchte Werth von \(R\) ergeben wird.

Um nun erstens aus dem Reservefonds \(R\) am Ende des \((m+n)^{\text{ten}}\) Altersjahres den Reservefonds \(R_1\) am Ende des \((m+n+1)^{\text{ten}}\) Jahres \NFolio{MB4}{652}zu finden, erwäge man zuvörderst, dass von den anfänglichen \(A_m\) Mitgliedern am Ende des \((m+n)^{\text{ten}}\) Jahres noch \(A_{m+n}\) übrig sind. Jedes derselben zahlt am Anfang des nächstfolgenden \((m+n+1)^{\text{ten}}\) Jahres die Prämie \(p\), und hierdurch wächst der Reservefonds \(R\) zu \(R+A_{m+n}\cdot p\) an.

Dieser vergrösserte Reservefonds wird am Ende des letztgenannten Jahres noch durch die Zinsen vermehrt, die er das Jahr über getragen hat. Heisse \(z\) der Zinsfuss, so dass ein Capital \(C\), nach diesem Fusse ein Jahr ausgeliehen, sich in \(zC\) verwandelt. (Bei Zinsen zu 3 pro Cent wäre daher \(z=1,03\).) Hiermit wird der Reservefonds \(=zR+zA_{m+n}\cdot p\), wovon aber noch die Capitalzahlungen wegen der im \((m+n+1)^{\text{ten}}\) Jahre verstorbenen Mitglieder abgehen. Nun sind von den am Anfang dieses Jahres lebenden \(A_{m+n}\) Mitgliedern am Ende desselben noch \(A_{m+n+1}\) übrig, also \(A_{m+n}-A_{m+n+1}\) gestorben; und da wegen jedes derselben eine Summe \(=C\) aus dem Reservefonds gezahlt werden muss, so erhält man endlich:
\[R_1=zR+zA_{m+n}\cdot p-(A_{m+n}-A_{m+n+1})C.\]
Ganz durch dieselben Betrachtungen findet sich für das nun folgende \((m+n+2)^{\text{te}}\) Altersjahr:
\[R_2=zR_1+zA_{m+n+1}\cdot p-(A_{m+n+1}-A_{m+n+2})\cdot C,\]
und eben so ferner
\[\begin{array}{llll} R_3 & =zR_2 & +zA_{m+n+2}\cdot p & -(A_{m+n+2}-A_{m+n+3})\cdot C, \\ \hdotsfor{4} \\ R_{i-1} & =zR_{i-2} & +zA_{m+n+i-2}\cdot p & -(A_{m+n+i-2}-A_{m+n+i-1})\cdot C, \\ R_i & =zR_{i-1} & +zA_{m+n+i-1}\cdot p & -(A_{m+n+i-1}-A_{m+n+i})\cdot C. \end{array}\]

Aus diesen Gleichungen, \(i\) an der Zahl, lässt sich nun sogleich \(R_i\) oder der Reservefonds am Ende des \((m+n+i)^{\text{ten}}\) Altersjahres durch \(R\) ausgedrückt finden. Man addire nämlich alle diese \(i\) Gleichungen, nachdem man sie vorher in ihrer Folge mit \(z^{i-1}\), \(z^{i-2}\), \(z^{i-3}\), \(\ldots\) \(z\), \(1\) multiplicirt hat, und es kommt:
\[\begin{array}{lll} R_i=z^iR & +z^i\cdot A_{m+n}\cdot p & -z^{i-1}(A_{m+n}-A_{m+n+1})\cdot C \\ & +z^{i-1}A_{m+n+1}\cdot p & -z^{i-2}(A_{m+n+1}-A_{m+n+2})\cdot C \\ & +z^{i-2}A_{m+n+2}\cdot p & -z^{i-3}(A_{m+n+2}-A_{m+n+3})\cdot C \\ & \hdotsfor{2} \\ & +z^2\cdot A_{m+n+i-2}\cdot p & -z\cdot(A_{m+n+i-2}-A_{m+n+i-1})\cdot C \\ & +z\cdot A_{m+n+i-1}\cdot p & -(A_{m+n+i-1}-A_{m+n+i})\cdot C. \end{array}\]

Man setze jetzt \(i=h-m-n\), also \(m+n+i=h\), so findet sich der Reservefonds für das Ende des \(h^{\text{ten}}\) Altersjahres. Für diesen \NFolio{MB4}{653}Zeitpunkt ist aber der Reservefonds \(=0\), und man hat daher die Gleichung:
\[\begin{array}{l} 0=z^{h-m-n}R+z^{h-m-n}A_{m+n}\cdot p-z^{h-m-n-1}(A_{m+n}-A_{m+n+1})C \\ \quad +z^{h-m-n-1}A_{m+n+1}\cdot p-z^{h-m-n-2}(A_{m+n+1}-A_{m+n+2})C \\ \quad +\ldots \\ \quad +z^2A_{h-2}\cdot p-z(A_{h-2}-A_{h-1})C \\ \quad +zA_{h-1}\cdot p-(A_{h-1}-A_h)C, \end{array}\tag{\(\Theta\)}\]
wo \(A_h=0\) (siehe oben).

Um aus dieser Gleichung den Werth von \(R\) bequem abzuleiten, berechne man zuvor die Grössen:
\[\EqKey{or-eq-2356-1}\begin{array}{ll} B_{h-1} & =A_{h-1}, \\ B_{h-2} & =A_{h-1}+zA_{h-2}, \\ B_{h-3} & =A_{h-1}+zA_{h-2}+z^2A_{h-3}, \\ \hdotsfor{2} \\ B_{m+n+1} & =A_{h-1}+zA_{h-2}+z^2A_{h-3}+\ldots+z^{h-m-n-2}A_{m+n+1}, \\ B_{m+n} & =A_{h-1}+zA_{h-2}+\ldots+z^{h-m-n-2}A_{m+n+1}+z^{h-m-n-1}A_{m+n}. \end{array}\tag{1}\]
Hiermit zieht sich die Gleichung \((\Theta)\) zusammen in
\[\EqKey{or-eq-2356-2}0=z^{h-m-n}\cdot R+z\cdot B_{m+n}\cdot p_m-(B_{m+n}-z\cdot B_{m+n+1})C,\tag{2}\]
wo noch \(p_m\) statt des vorigen die Prämie bezeichnenden einfachen Buchstabens \(p\) geschrieben worden, um nämlich zugleich auszudrücken, dass diejenige Prämie gemeint ist, welche Mitglieder, die bei ihrem Eintritte \(m\) Jahre alt waren, zu zahlen haben.

Aus \Go{or-eq-2356-2}{(2)} folgt aber:
\[\EqKey{or-eq-2357-3}R=\frac{(B_{m+n}-zB_{m+n+1})C-zB_{m+n}\cdot p_m}{z^{h-m-n}}.\tag{3}\]

\Sp{Weitere Folgerungen}. \emph{a}) Der somit gefundene Reservefonds \(R\) gilt für das Ende des \((m+n)^{\text{ten}}\) Altersjahres, d. i. für das Ende des \(n^{\text{ten}}\) Jahres nach dem Eintritte der damals \(m\) Jahre alten Personen, und zwar ohne dass noch die Prämien für das \((m+n+1)^{\text{te}}\) Jahr gezahlt worden sind. Setzt man daher \(n=0\), so erhält man den Reservefonds für das Ende des \(m^{\text{ten}}\) Altersjahres, d. i. für den Zeitpunkt des Eintritts selbst, vor Entrichtung der Prämien für das nächstfolgende Jahr. Da nun früher noch gar keine Prämien entrichtet worden sind, so muss für \(n=0\) auch \(R=0\) sein, und es ist daher zufolge der Gleichung \Go{or-eq-2356-2}{(2)}:
\[\EqKey{or-eq-2358-4}0=zB_mp_m-(B_m-zB_{m+1})C,\tag{4}\]
eine vom Reservefonds ganz freie Gleichung, welche dazu dient, um die von jedem der Mitglieder alljährlich zu zahlende (reine) Prämie selbst zu bestimmen; denn man hat nach dieser Gleichung:
\NFolio{MB4}{654}\[\EqKey{or-eq-2358-5}p_m=\frac{B_m-zB_{m+1}}{zB_m}\cdot C.\tag{5}\]

\emph{b}) Die solchergestalt bestimmte Prämie ist von Mitgliedern zu entrichten, welche bei ihrem Eintritte \(m\) Jahre alt sind. Verlangt man die Prämie zu wissen, welche Mitglieder zahlen müssen, die beim Eintritte ein Alter von \(m+n\) Jahren haben, und welche daher analoger Weise durch \(p_{m+n}\) auszudrücken ist, so hat man nur in \Go{or-eq-2358-4}{(4)} \(m+n\) statt \(m\) zu setzen, und es kommt:
\[0=zB_{m+n}p_{m+n}-(B_{m+n}-zB_{m+n+1})C.\]
Mit Hülfe dieser Formel lässt sich der gesuchte Reservefonds \(R\) nochmals etwas einfacher ausdrücken. Zieht man sie nämlich von \Go{or-eq-2356-2}{(2)} ab, so erhält man
\[0=z^{h-m-n}R+zB_{m+n}(p_m-p_{m+n}),\]
und hieraus
\[\EqKey{or-eq-2359-6}R=\frac{B_{m+n}(p_{m+n}-p_m)}{z^{h-m-n-1}}.\tag{6}\]

\emph{c}) Der durch \Go{or-eq-2357-3}{(3)} und \Go{or-eq-2359-6}{(6)} bestimmte Reservefonds \(R\) drückt aus, wie viel die Anstalt wegen aller \(A_{m+n}\) Personen, die von den in ihrem \(m^{\text{ten}}\) Jahre eingetretenen \(A_m\) Personen nach \(n\) seitdem verflossenen Jahren noch am Leben sind, in der Casse haben muss. Setzt man daher den Betrag, der wegen jeder einzelnen dieser \(A_{m+n}\) Personen im Reservefonds sein muss, \(=R'\), so ist
\[\EqKey{or-eq-2360-7}R'=\frac{R}{A_{m+n}}=\frac{B_{m+n}}{A_{m+n}}\cdot\frac{p_{m+n}-p_m}{z^{h-m-n-1}}.\tag{7}\]

\ShortRule
Der hiermit gefundene Werth von \(R'\) lässt sich noch auf eine andere sehr bemerkenswerthe Art herleiten. Zu dem Ende wollen wir vorher untersuchen, wie gross die Mise \(M\) sein muss, die eine Person von \(m\) Jahren an eine Rentenanstalt zu zahlen hat, um bis an ihr Ableben eine jährliche Rente \(r\), das erste Mal gleich nach Entrichtung der Mise, zu beziehen. Dabei machen wir zugleich die Voraussetzung, dass diese Anstalt, eben so wie die vorige, die von ihr innegehabten Gelder nach dem Zinsfusse \(z\) auf Interessen ausleihe.

Wenn nicht eine, sondern \(A_m\) Personen, jede \(m\) Jahre alt, zur Anstalt treten, von denen jede eine jährliche Rente \(=r\) unter den gemachten Bedingungen beziehen will, so bildet sich zuerst, nach Einzahlung der Misen, für die Anstalt ein Fonds \(=A_m\cdot M\), und weil unmittelbar nachher die Renten das erste Mal ausgezahlt werden sollen, so vermindert sich der Fonds um \(A_m\cdot r\) und wird damit \(=A_m\cdot M-A_m\cdot r\).

\NFolio{MB4}{655}Dieser Fonds, den man mit \(F\) bezeichne, wird für das nun folgende \((m+1)^{\text{te}}\) Altersjahr auf Interessen ausgeliehen und erhebt sich damit zu dem Werthe \(zF\). Am Ende des \((m+1)^{\text{ten}}\) Jahres wird aus ihm an jedes der noch lebenden \(A_{m+1}\) Mitglieder die Rente \(r\) bezahlt, und er reducirt sich damit auf \(zF-A_{m+1}\cdot r\). Heisse \(F_1\) dieser Bestand des Fonds am Ende des \((m+1)^{\text{ten}}\) Jahres, und eben so \(F_2\) sein Bestand am Ende des \((m+2)^{\text{ten}}\) Jahres u. s. w., so hat man, weil die vorigen Schlüsse auch auf jedes folgende Jahr anzuwenden sind, die Gleichungen:
\[\begin{aligned} F&=A_m\cdot M-A_m\cdot r, \\ F_1&=zF-A_{m+1}\cdot r=zA_m\cdot M-zA_m\cdot r-A_{m+1}\cdot r, \\ F_2&=zF_1-A_{m+2}\cdot r=z^2A_m\cdot M-z^2A_m\cdot r-zA_{m+1}\cdot r-A_{m+2}\cdot r, \end{aligned}\]
und eben so
\[\begin{array}{c} F_3= \\ =z^3A_m\cdot M-z^3A_m\cdot r-z^2A_{m+1}\cdot r-zA_{m+2}\cdot r-A_{m+3}\cdot r, \\ \hdotsfor{1} \\ F_{h-m-1}= \\ =z^{h-m-1}A_m\cdot M-z^{h-m-1}A_m\cdot r-z^{h-m-2}A_{m+1}\cdot r-\ldots-zA_{h-2}\cdot r-A_{h-1}\cdot r \\ =z^{h-m-1}A_m\cdot M-B_m\cdot r, \end{array}\]
nach den Formeln \Go{or-eq-2356-1}{(1)}.

So wie nun \(F\), \(F_1\), \(F_2\), \(F_3\) die Werthe des Fonds am Ende des \(m^{\text{ten}}\), \((m+1)^{\text{ten}}\), \((m+2)^{\text{ten}}\), \((m+3)^{\text{ten}}\) Altersjahres sind, so ist \(F_{h-m-1}\) der Bestand desselben am Ende des \((h-1)^{\text{ten}}\) Jahres; und da am Ende des \(h^{\text{ten}}\) Jahres, als des höchsten erreichbaren, keine der zur Anstalt getretenen Personen mehr am Leben ist, folglich auch keine Rente mehr gezahlt wird, so muss nach dem Princip der Gegenseitigkeit \(F_{h-m-1}=0\) sein. Hiernach hat man die Gleichung:
\[0=z^{h-m-1}A_m\cdot M-B_m\cdot r,\]
woraus der gesuchte Werth der Mise folgt:
\[\EqKey{or-eq-2365-8}M=\frac{B_m}{A_m}\cdot\frac{r}{z^{h-m-1}},\tag{8}\]
oder geradezu
\[M=\frac{B_m}{z^{h-m-1}\cdot A_m},\]
wenn, wie es bei den Leibrententafeln geschieht, die jährliche Rente \(=1\) gesetzt wird.

Um nun mit Hülfe dieser Theorie von den Leibrenten die Aufgabe, den Reservefonds einer Lebensversicherungsanstalt betreffend, zu lösen, stelle ich folgende Betrachtungen an.

Eine Person ist am Ende ihres \(m^{\text{ten}}\) Jahres zu der Lebensversicherungsanstalt \NFolio{MB4}{656}getreten und hat seitdem die erforderliche Prämie \(p_m\) \(n\) Jahre hindurch entrichtet. Von jetzt an, wo das Mitglied \(m+n\) Jahre alt ist, hat es diese Prämien noch bis zu seinem Ableben alljährlich zu zahlen; die Anstalt aber hat an das Mitglied (oder vielmehr an dessen Erben) bei seinem Ableben die Summe \(C\) zu zahlen. Beide Zahlungen können nun auch gleich nach Ablauf des \((m+n)^{\text{ten}}\) Jahres des Mitgliedes vollzogen werden; nämlich von dem Mitgliede an die Casse der jetzige Werth aller noch zu zahlenden Prämien \(p_m\), und von der Casse an das Mitglied der jetzige Werth des einst zu zahlenden Capitals \(C\). Sind diese beiden Zahlungen jetzt geschehen, so ist alle Verbindlichkeit zwischen beiden Theilen aufgehoben und es wird folglich auch nichts mehr im Reservefonds wegen des in Rede stehenden Mitgliedes vorhanden sein. \emph{Der wegen des \((m+n)\)-jährigen Mitgliedes nöthige Theil \(R'\) des Reservefonds wird daher so gross sein müssen, dass er, vermehrt um den jetzigen Werth aller der noch zu entrichtenden Prämien, eben hinreicht, um an das Mitglied den jetzigen Werth des nach dem Ableben fälligen Capitals zu zahlen.}

Nun ist der jetzige Werth aller der noch zu entrichtenden Prämien, deren jede \(=p_m\), offenbar gleich einer Mise, welche eine \((m+n)\)-jährige Person an eine Rentenanstalt zu zahlen hat, um eine jährliche Rente \(=p_m\) zu beziehen, also nach \Go{or-eq-2365-8}{(8)}
\[=\frac{B_{m+n}}{A_{m+n}}\cdot\frac{p_m}{z^{h-m-n-1}}.\]

Ferner ist der jetzige Werth des beim Ableben der jetzt \((m+n)\)-jährigen Person zu zahlenden Capitals \(C\) gleich dem jetzigen Werthe aller der Prämien, welche die Person entrichten müsste, wenn sie jetzt erst zur Anstalt träte, und jede dieser Prämien ist \(=p_{m+n}\). Der jetzige Werth des Capitals \(C\) ist daher auch gleich einer Mise, welche eine \((m+n)\)-jährige Person an eine Rentenanstalt zu zahlen hat, um eine jährliche Rente \(=p_{m+n}\) zu erhalten, und diese Mise ist
\[=\frac{B_{m+n}}{A_{m+n}}\cdot\frac{p_{m+n}}{z^{h-m-n-1}}.\]

Hiernach haben wir die Gleichung
\[R'+\frac{B_{m+n}}{A_{m+n}}\cdot\frac{p_m}{z^{h-m-n-1}}=\frac{B_{m+n}}{A_{m+n}}\cdot\frac{p_{m+n}}{z^{h-m-n-1}},\]
und hieraus folgt derselbe Werth von \(R'\), wie in \Go{or-eq-2360-7}{(7)}:
\[R'=\frac{B_{m+n}}{z^{h-m-n-1}\cdot A_{m+n}}(p_{m+n}-p_m).\]

\NFolio{MB4}{657}Man erhält demnach den gesuchten Theil \(R'\) des Reservefonds, wenn man

1) die Prämie \(p_m\) für das Eintrittsalter von der Prämie \(p_{m+n}\) für das jetzige Alter des Mitglieds abzieht und

2) den Rest \(p_{m+n}-p_m\) in die Mise
\[\frac{B_{m+n}}{z^{h-m-n-1}\cdot A_{m+n}},\]
welche dem jetzigen Alter für eine Rente \(=1\) zukommt, multiplicirt.

\ShortRule
Einer näheren Untersuchung ist jetzt noch die Bestimmung des Reservefonds zu unterwerfen, wenn die Voraussetzung gemacht wird, dass die Mitglieder vom \(85^{\text{ten}}\) Jahre an von der Prämienzahlung frei sein sollen. Wir wollen deshalb zu der für die Bestimmung des Reservefonds zuerst erhaltenen Gleichung \((\Theta)\) wieder zurückkehren. Ausser dem Gliede \(z^{h-m-n}R\), welches den gesuchten Reservefonds selbst enthält, zerfallen alle übrigen darin vorkommenden Glieder in zwei Gruppen. Die Glieder der einen Gruppe haben \(p\) zum gemeinschaftlichen Factor und entstehen aus den Prämienzahlungen, welche die in ihrem \(m^{\text{ten}}\) Jahre eingetretenen und jetzt \((m+n)\)-jährigen Mitglieder von jetzt an bis an ihr dereinstiges Ableben zu entrichten haben. Die Glieder der anderen Gruppe haben den gemeinschaftlichen Factor \(C\) und bilden sich dadurch, dass wegen jedes von jetzt an sterbenden Mitgliedes ein Capital \(=C\) von der Anstalt ausgezahlt werden muss. Unter der gegenwärtigen Voraussetzung, dass die Mitglieder, welche \(85\) Jahre und darüber alt sind, keine Prämien mehr zahlen sollen, bleiben nun die Glieder der letzteren Gruppe offenbar unverändert. Dagegen sind von den Gliedern der ersteren Gruppe die letzten \(h-85\)
\[z^{h-85}A_{85}\cdot p+z^{h-86}A_{86}\cdot p+\ldots+z^2A_{h-2}\cdot p+zA_{h-1}\cdot p\]
jetzt wegzulassen. Denn diese Glieder entstehen aus den Prämien, welche nach dem Ende des \(85^{\text{ten}}\), \(86^{\text{ten}}\) u. s. w. Lebensjahres, also mit dem Anfang des \(86^{\text{ten}}\), \(87^{\text{ten}}\), \(88^{\text{ten}}\) u. s. w., \(h^{\text{ten}}\) oder letzten Jahres, in welchem das nach der Tabelle einzige noch übrige Mitglied stirbt, zu entrichten sind. Zufolge der in \Go{or-eq-2356-1}{(1)} festgesetzten Bezeichnung ist die Summe dieser Glieder \(=zB_{85}p_m\) (\(p_m\) statt des einfachen \(p\) geschrieben; siehe oben). Ob aber diese \(h-85\) Glieder in der Gleichung \((\Theta)\) ausgestrichen werden, oder ob ihre Summe von \NFolio{MB4}{658}der rechten Seite der mit \((\Theta)\) identischen Gleichung \Go{or-eq-2356-2}{(2)} abgezogen wird, kommt ersichtlich auf Eins heraus. Das letztere giebt:
\[\EqKey{or-eq-2375-9}0=z^{h-m-n}R+z(B_{m+n}-B_{85})p_m-(B_{m+n}-zB_{m+n+1})C,\tag{9}\]
und in dieser Formel ist Alles enthalten, was zur Lösung der jetzigen Aufgabe dient.

Zuerst leuchtet ein, dass hier eben so, wie im Vorigen, für \(n=0\) auch \(R=0\) werden muss, dass folglich
\[\EqKey{or-eq-2376-10}0=z(B_m-B_{85})p_m-(B_m-zB_{m+1})C.\tag{10}\]
Hieraus ergiebt sich zunächst die von einem beim Eintritte \(m\) Jahre alten Mitgliede zu zahlende Prämie
\[\EqKey{or-eq-2376-11}p_m=\frac{B_m-zB_{m+1}}{z(B_m-B_{85})}\cdot C,\tag{11}\]
die, wie die Vergleichung mit \Go{or-eq-2358-5}{(5)} lehrt, hier um etwas grösser ausfällt, als in dem vorigen Falle, wenn die Mitglieder bis zum höchsten Lebensalter Prämien zu entrichten haben.

Ferner folgt aus \Go{or-eq-2376-10}{(10)}, wenn man \(m+n\) für \(m\) schreibt:
\[0=z(B_{m+n}-B_{85})p_{m+n}-(B_{m+n}-zB_{m+n+1})C,\]
und, wenn man diese Gleichung von \Go{or-eq-2375-9}{(9)} abzieht:
\[0=z^{h-m-n}R+z(B_{m+n}-B_{85})(p_m-p_{m+n}),\]
mithin
\[R=\frac{(B_{m+n}-B_{85})(p_{m+n}-p_m)}{z^{h-m-n-1}},\]
und folglich der Antheil des Reservefonds, welcher auf jedes der jetzt \(m+n\) Jahre alten Mitglieder kommt:
\[\EqKey{or-eq-2377-12}R'=\frac{(B_{m+n}-B_{85})(p_{m+n}-p_m)}{z^{h-m-n-1}A_{m+n}}.\tag{12}\]
Hat man also nach \Go{or-eq-2376-11}{(11)} die unter der jetzigen Voraussetzung jedem Lebensalter (\(m\) Jahre) zugehörige Prämie \(p_m\) berechnet, so lässt sich nach \Go{or-eq-2377-12}{(12)} der wegen jedes Mitgliedes, das im \(m^{\text{ten}}\) Jahre angetreten und \(n\) Jahre bei der Anstalt verblieben ist, nöthige Theil \(R'\) des Reservefonds ausfindig machen.

\selectlanguage{german}\frenchspacing
\UnitStart{21}{No. 21}{21. Geometrische Addition und Multiplication}
\Source{\emph{Gesammelte Werke}~IV (1887), pp.~659--697}
\PaperTitle{\NFolio{MB4}{659}II. Ueber geometrische Addition und Multiplication.}
\NFolio{MB4}{661}\Head{\HeadMark{21-h2378}{Vorbemerkung}Vorbemerkung.}
Die folgende in Möbius' wissenschaftlichem Nachlass vorgefundene Abhandlung »\emph{Ueber geometrische Addition und Multiplication}« stammt aus dem Jahre 1862. Dass Möbius dieselbe zu veröffentlichen beabsichtigte, lässt sich mit Bestimmtheit nicht nachweisen, wohl aber, dass er noch im Jahre 1865 sein Manuscript einer Revision unterzogen hat, durch welche der erste Entwurf an vielen Stellen zum Theil sehr tiefgehende Umwandlungen erfuhr. Dadurch wird es in hohem Grade wahrscheinlich gemacht, dass Möbius seinen Aufsatz zur Publication bestimmt hatte.

Diese erfolgt nun hier, übereinstimmend mit dem Texte des betreffenden Manuscripts. Nur die beiden letzten Paragraphen sind dem Diarium \(\mathrm{D}_{10}\) entnommen. (Vergl. bezüglich dieser Diarien die Bemerkungen auf pag. 517 des II. Bandes.)

Ueber die Entstehung der folgenden Abhandlung und ihren Zusammenhang mit anderen wissenschaftlichen Arbeiten von Möbius wird in dem den Schluss dieses Bandes bildenden allgemeinen Bericht über Möbius' litterarische Thätigkeit Näheres mitgetheilt werden.

\Right{Dr. Curt Reinhardt.}
\NFolio{MB4}{663}\Head{\HeadMark{21-h2383}{I. Von der geometrischen Addition gerader Linien}I. Von der geometrischen Addition gerader Linien.}
\SecKey{21-s1}§. 1. Eine gerade Linie ist ihrer \Sp{Länge} und \Sp{Lage} nach gegeben, wenn ihre zwei Grenzpunkte gegeben sind. Sie ist aber noch ihrer \Sp{Richtung} nach gegeben, wenn man weiss, welcher von ihren zwei Grenzpunkten der Anfangspunkt, oder welcher der Endpunkt sein soll. Eine Linie, deren Anfangspunkt \(A\), und deren Endpunkt \(B\) ist, werde mit \(AB\) bezeichnet, so dass man den Anfangspunkt zuerst schreibt und den Endpunkt darauf folgen lässt.

\SecKey{21-s2}§. 2. Dass zwei Linien \(AB\) und \(CD\) von gleicher Länge sind und einerlei Richtung haben, werde ausgedrückt durch
\[AB\equiv CD.\]

Ist daher
\[AB\equiv CD\text{ und }CD\equiv EF,\]
so ist auch
\[AB\equiv EF.\]

\SecKey{21-s3}§. 3. Sind \(AB\) und \(CD\) zwei beliebige Linien, \(O\) und \(O'\) zwei beliebige Punkte, und macht man
\[\begin{aligned} OP&\equiv AB, & PQ&\equiv CD, \\ O'P'&\equiv AB, & P'Q'&\equiv CD, \end{aligned}\]
so ist
\[OQ\equiv O'Q'.\]

Wo daher auch der Punkt \(O\) angenommen werden mag, so ist, wenn man \(OP\equiv AB\), \(PQ\equiv CD\) macht, die Länge und Richtung von \(OQ\) bloss von den Längen und Richtungen der Linien \(AB\) und \(CD\), nicht aber von dem Orte des \(O\) abhängig.

Man nennt diese Linie \(OQ\) die \Sp{geometrische Summe der Linien} \(AB\) und \(CD\) oder der ihnen gleichen und gleichgerichteten \(OP\) und \(PQ\), und drückt dieses aus durch
\NFolio{MB4}{664}\[AB+CD\equiv OQ\]
oder
\[OP+PQ\equiv OQ.\]

Die Construction, durch welche \(OQ\) aus \(AB\) und \(CD\) gefunden wird, heisst die \Sp{geometrische Addition der Linien} \(AB\) und \(CD\).

\SecKey{21-s4}§. 4. Eben so, wie zwei, können auch drei und mehrere ihrer Länge und Richtung nach gegebene Linien zu einer Summe vereinigt werden. Immer aber hat die Linie, welche die Summe darstellt, die nämliche Länge und Richtung, welches auch die Ordnung ist, in welcher man die zu addirenden Linien nach und nach an einander setzt.

Wenn bei der gebrochenen Linie, welche durch Aneinandersetzung der zu addirenden Linien entsteht, der Anfangspunkt der ersten dieser Linien und der Endpunkt der letzten derselben zusammenfallen, so wird man sagen müssen, dass ihre Summe Null ist.

Die Summe zweier Linien ist daher nur dann \(=0\), wenn sie von gleicher Länge und entgegengesetzten Richtungen sind.

Wenn alle zu addirenden Linien einer und derselben Geraden parallel sind, so fällt die geometrische Addition derselben mit der sogenannten algebraischen Addition zusammen, sobald man nur je zwei Linien, je nachdem ihre Richtungen einerlei oder einander entgegengesetzt sind, als Grössen mit einerlei oder entgegengesetzten Zeichen nimmt. Die geometrische Addition ist also als eine Verallgemeinerung der algebraischen Addition zu betrachten.

\ShortRule
\Head{\HeadMark{21-h2396}{II. Von der geometrischen Multiplication gerader Linien}II. Von der geometrischen Multiplication gerader Linien.}
\SecKey{21-s5}§. 5. Sind \(AB\) und \(CD\) zwei ihrer Länge und Richtung nach gegebene gerade Linien, und macht man, wie in \Go{or-21-s3}{§. 3},
\[OP\equiv AB\text{ und }PQ\equiv CD,\]
so heisst der Inhalt des Parallelogramms, von welchem \(OP\) und \(PQ\) zwei auf einander folgende Seiten sind, das \Sp{geometrische Product} von \(OP\) in \(PQ\) oder von \(AB\) in \(CD\), und werde durch
\[\overline{OP\cdot PQ}\text{ oder durch }\overline{AB\cdot CD}\]
ausgedrückt, so dass auch dem Zeichen nach
\[\overline{AB\cdot CD}=2\cdot OPQ=OPQR,\]
wenn \(R\) die vierte Ecke des zu einem Parallelogramm ergänzten Dreiecks \(OPQ\) ist. Ein solches Product ist positiv oder negativ zu \NFolio{MB4}{665}nehmen, je nachdem das eine oder das andere der durch die Folge \(OPQ\) ausgedrückte Sinn einer mit den Linien \(AB\) und \(CD\) zugleich parallelen Ebene ist.

\SecKey{21-s6}§. 6. \Sp{Folgerungen}. \emph{a}) Es ist
\[\overline{OP\cdot PQ}=2\cdot OPQ=OP\cdot PQ\cdot\sin OP^{\wedge}PQ,\]
folglich, weil nach der vorigen Construction \(\overline{AB\cdot CD}=2\cdot OPQ\) war,
\[\overline{AB\cdot CD}=AB\cdot CD\cdot\sin AB^{\wedge}CD.\]
Dann und nur dann ist \(\overline{AB\cdot CD}=0\), wenn entweder \(AB=0\), oder \(CD=0\), oder wenn \(AB\) und \(CD\) Theile derselben Geraden oder Parallellinien sind.

\emph{b}) Das Product \(\overline{AB\cdot CD}\) erhält einen seinem anfänglichen entgegengesetzt gleichen Werth, wenn man seine zwei Factoren in umgekehrter Folge nimmt, so wie auch, wenn man die zwei Grenzpunkte des einen oder des anderen Factors mit einander vertauscht; und es ist daher
\[\overline{CD\cdot AB}=-\overline{AB\cdot CD},\]
desgleichen
\[\overline{BA\cdot CD}=\overline{AB\cdot DC}=-\overline{AB\cdot CD}.\]

\emph{c}) Weil
\[ABC=BCA=CAB,\]
so ist
\[\overline{AB\cdot BC}=\overline{BC\cdot CA}=\overline{CA\cdot AB}.\]

\emph{d}) Bedeuten \(m\), \(a\), \(b\), \(c\), \(d\), \(\ldots\) in einer Ebene enthaltene Linien von gegebener Länge und Richtung, und bestimmt man hieraus die Längen und Richtungen der Linien \(b_1\), \(c_1\), \(d_1\), \(\ldots\) also, dass
\[\begin{aligned} b_1&\equiv a+b, \\ c_1&\equiv b_1+c\equiv a+b+c, \\ d_1&\equiv c_1+d\equiv a+b+c+d, \end{aligned}\]
u. s. w., so sind \(b_1\), \(c_1\), \(d_1\), \(\ldots\) gleichfalls in jener Ebene enthalten oder doch derselben parallel, und man hat
\[\begin{aligned} \overline{mb_1}&=\overline{ma}+\overline{mb}, \\ \overline{mc_1}&=\overline{mb_1}+\overline{mc}=\overline{ma}+\overline{mb}+\overline{mc}, \end{aligned}\]
u. s. w. Nun ist
\[\overline{ma}=-\overline{am},\]
und wenn man noch \(m\equiv f+g\) setzt:
\NFolio{MB4}{666}\[\overline{am}=\overline{af}+\overline{ag}=-\overline{fa}-\overline{ga},\]
folglich
\[\overline{ma}=\overline{fa}+\overline{ga},\]
und eben so
\[\begin{aligned} \overline{mb}&=\overline{fb}+\overline{gb}, \\ \overline{mc}&=\overline{fc}+\overline{gc}; \end{aligned}\]
damit verwandelt sich die Gleichung
\[\overline{mc_1}=\overline{ma}+\overline{mb}+\overline{mc}\]
in
\[\overline{(f+g)(a+b+c)}=\overline{fa}+\overline{ga}+\overline{fb}+\overline{gb}+\overline{fc}+\overline{gc},\]
welches auch die Längen und Richtungen der Linien \(f\), \(g\) und \(a\), \(b\), \(c\), sind; und eine analoge Gleichung wird für jede andere Anzahl dieser Linien bestehen.

\SecKey{21-s7}§. 7. \Sp{Anwendungen}. \emph{a}) Seien \(A\), \(B\), \(C\), \(M\) vier Punkte einer Ebene. Man mache noch
\[AD\equiv BC,\]
so wird
\[AC\equiv AB+BC\equiv AB+AD;\]
folglich
\[\overline{MA\cdot AC}=\overline{MA.AB}+\overline{MA\cdot AD},\]
d. i. (\Go{or-21-s6}{§. 6}, \emph{b\Sic{108}})
\[MAC=MAB+MAD,\]
eine Gleichung, welche daher immer besteht, wenn \(ABCD\) ein Parallelogramm und \(M\) ein beliebiger Punkt in dessen Ebene ist.

\emph{b}) Sind \(A\), \(B\), \(C\), \(D\) vier beliebige Punkte einer Ebene, so ist die doppelte Fläche des Vierecks \(ABCD\)
\[\begin{aligned} 2\,ABCD&=2\,ABC+2\,CDA \\ &=\overline{BC\cdot CA}+\overline{AC\cdot CD} \\ &=\overline{AC\cdot BC}+\overline{AC\cdot CD} \end{aligned}\]
nach \Go{or-21-s6}{§. 6}, \emph{b}, und daher nach \Go{or-21-s6}{§. 6}, \emph{d}:
\[2\,ABCD=\overline{AC\cdot(BC+CD)}=\overline{AC\cdot BD}\]
d. i.
\[2\,ABCD=AC\cdot BD\cdot\sin AC^{\wedge}BD.\]

\emph{c}) Beweis des pythagoräischen Lehrsatzes\Fn{Nach einer Randbemerkung im Manuscript sollte dieser einem Briefe an Apelt (5. Jan. 1846) entnommene Beweis hier eingeschaltet werden. R.}. Sei \(ABC\) ein bei \NFolio{MB4}{667}\(B\) rechtwinkliges Dreieck und werde dasselbe, um \(90^{\circ}\) gedreht, in die Lage \(FGH\) gebracht, so dass
\[\begin{gathered} FG=AB,\quad GH=BC, \\ FH=AC, \end{gathered}\]
\(FG\), \(GH\), \(FH\) resp. auf \(AB\), \(BC\), \(AC\) senkrecht und demnach \(FG\) und \(GH\) resp. zu \(BC\) und \(AB\) parallel sind. Dann ist
\[\begin{aligned} AC&\equiv AB+BC, \\ FH&\equiv FG+GH, \end{aligned}\]
folglich (\Go{or-21-s6}{§. 6}, \emph{d})
\[\begin{aligned} \overline{FH\cdot AC}&=\overline{(FG+GH)\cdot(AB+BC)} \\ &=\overline{FG\cdot AB}+\overline{GH\cdot AB}+\overline{FG\cdot BC}+\overline{GH\cdot BC}. \end{aligned}\]
Nun ist aber (\Go{or-21-s6}{§. 6}, \emph{a})
\[\begin{aligned} \overline{GH\cdot AB}&=0, \\ \overline{FG\cdot BC}&=0. \end{aligned}\]
demnach ergiebt sich
\[\overline{FH\cdot AC}=\overline{FG\cdot AB}+\overline{GH\cdot BC},\]
oder
\[AC^2=AB^2+BC^2.\]

\Figs{\OneFig{MB4_667.1}{1}}
\ShortRule
\Head{\HeadMark{21-h2407}{III. Geometrische Addition ebener Flächen}III. Geometrische Addition ebener Flächen.}
\SecKey{21-s8}§. 8. Sind \(a\), \(b\) und \(m\) drei in einer Ebene enthaltene, oder doch mit einer Ebene parallele gerade Linien von gegebenen Längen und Richtungen, wird die geometrische Summe \(a+b\equiv b_1\) gesetzt und wird unter \(\overline{ma}\) die Fläche eines Parallelogramms verstanden, in welchem zwei nächstfolgende Seiten \(\equiv m\) und \(a\) sind, so ist nach \Go{or-21-s6}{§. 6}, \emph{c\Sic{109}}
\[\overline{ma}+\overline{mb}=\overline{mb_1},\]
woraus ebendaselbst, wenn die Linien \(f\), \(g\), \(\ldots\) und \(a\), \(b\), \(\ldots\) insgesammt in einer Ebene enthalten, oder einer und derselben Ebene parallel waren, ohne Weiteres die noch allgemeinere Formel
\NFolio{MB4}{668}\[\overline{(f+g+\cdots)(a+b+\cdots)}=\overline{fa}+\overline{fb}+\cdots+\overline{ga}+\overline{gb}+\cdots\]
abgeleitet wurde.

Wenn wir daher die Formel \(\overline{ma}+\overline{mb}=\overline{mb}_1\) auch in dem Falle als gültig annehmen, wenn \(a\), \(b\) und \(m\) nicht einer Ebene parallel sind, sondern beliebige Richtungen haben, so wird auch die Entwickelung von \(\overline{(f+g+\cdots)(a+b+\cdots)}\) für irgend welche Richtungen der darin enthaltenen Linien Richtigkeit haben.

Diese allgemeiner aufgefasste Addition zweier oder mehrerer ebener Flächen ist vollkommen der geometrischen Addition gerader Linien analog und werde daher die \Sp{geometrische Addition ebener Flächen} genannt.

In der That, macht man (\Go{or-fig-MB4_668.2}{Fig. 2}) von einem beliebigen Punkte \(M\) ausgehend,
\[MN\equiv m,\quad NO\equiv a,\quad OQ\equiv b,\]
so ist
\[b_1\equiv a+b\equiv NO+OQ\equiv NQ,\]
und wenn man noch
\[OO_1\equiv QQ_1\equiv NM\]
macht, so wird
\[\begin{aligned} \overline{ma}&\equiv MNOO_1, \\ \overline{mb}&\equiv O_1OQQ_1, \\ \overline{mb}_1&\equiv MNQQ_1, \end{aligned}\]
und man hat zufolge der Formel \(\overline{ma}+\overline{mb}=\overline{mb}_1\), oder vielmehr \(\equiv\overline{mb}_1\), weil unter \(\overline{mb}_1\) jetzt nicht mehr die algebraische, sondern die geometrische Summe gemeint ist, die Formel
\[MNOO_1+O_1OQQ_1\equiv MNQQ_1,\]
deren Analogie mit der Formel \(NO+OQ\equiv NQ\) in die Augen springt.

\Figs{\OneFig{MB4_668.2}{2}}
Sollen daher zwei ebene Flächen \(\alpha\) und \(\beta\), deren Ebenen sich schneiden, geometrisch addirt werden, so nehme man (\Go{or-fig-MB4_668.2}{Fig. 2}) in der Durchschnittslinie beliebig einen Abschnitt \(OO_1\), construire in der Ebene von \(\alpha\) ein Parallelogramm \(OO_1MN=\alpha\), in der Ebene von \(\beta\) ein Parallelogramm \(O_1OQQ_1=\beta\), und es wird das Parallelogramm \(MNQQ_1\equiv\alpha+\beta\) sein.

\SecKey{21-s9}§. 9. \Sp{Zusätze}. \emph{a}) Bei der Addition ebener Flächen werden zwei Flächen als identisch betrachtet, wenn sie gleichen Inhalts sind, in einander parallelen Ebenen liegen und darin einerlei Sinnes sind. \NFolio{MB4}{669}Wird daher (vergl. \Go{or-fig-MB4_668.2}{Fig. 2}) in der vorigen Construction noch \(PP_1\equiv NM\) gemacht, so ist \(O_1OQQ_1\equiv MNPP_1\), und daher
\[MNOO_1+MNPP_1\equiv MNQQ_1,\]
also auch
\[MNO+MNP\equiv MNQ,\]
eben so wie \(NO+NP\equiv NQ\) war.

\emph{b}) Die geometrische Summe zweier oder mehrerer ebener Flächen ist unabhängig von der Folge, in welcher man die Flächen nach und nach zu einander addirt (\(\alpha+\beta\equiv\beta+\alpha\)).

\emph{c}) Die geometrische Summe zweier oder mehrerer ebener Flächen ist mit der algebraischen Summe dann und nur dann identisch, wenn die Flächen in einer und derselben Ebene oder in Parallelebenen liegen.

\SecKey{21-s10}§. 10. Sind \(M\), \(N\), \(O\), \(P\) irgend vier Punkte im Raume, so ist
\[MNO-NOP+OPM-PMN\equiv 0.\tag{\(\alpha\)}\]

\Sp{Beweis}. Es ist
\[2\,MNO=2\,OMN=\overline{OM\cdot MN}\]
und
\[2\,OPM=2\,PMO=\overline{PM\cdot MO}=-\overline{MO\cdot PM}=\overline{OM\cdot PM};\]
folglich
\[2\,MNO+2\,OPM\equiv\overline{OM(MN+PM)}\equiv\overline{OM\cdot PN};\]
und auf gleiche Weise, wenn man \(M\), \(N\), \(O\), \(P\) resp. in \(N\), \(O\), \(P\), \(M\) verwandelt:
\[2\,NOP+2\,PMN\equiv\overline{PN\cdot MO}\equiv\overline{OM\cdot PN};\]
folglich u. s. w.

\SecKey{21-s11}§. 11. \Sp{Zusätze}. \emph{a}) Liegen \(M\), \(N\), \(O\), \(P\) in einer Ebene, so ist (\Go{or-21-s9}{§. 9}, \emph{c})
\[MNO-NOP+OPM-PMN=0,\]
wie auch auf andere Weise leicht erwiesen werden kann.

\emph{b}) Die in \Go{or-21-s10}{§. 10} erwiesene Formel \((\alpha)\) lässt sich auch also ausdrücken:
\[MNO\equiv NOP+OMP+MNP,\tag{\(\beta\)}\]
d. h. die Grundfläche \(MNO\) eines Tetraëders \(MNOP\) ist der geometrischen Summe seiner drei Seitenflächen gleich, wenn diese so geschrieben werden, dass jede ihrer Kanten, welche zugleich Kante \NFolio{MB4}{670}der Grundfläche ist, dieselbe Richtung erhält, welche sie im Ausdruck der Grundfläche hat.

Die Formel \((\beta)\) ist analog der Formel für das Dreieck \(ABC\):
\[AB+BC\equiv AC,\]
indem \(A\) und \(C\) auf beiden Seiten von \(\equiv\) die gleichen Rollen spielen: beiderseits ist \(A\) Anfangspunkt, \(C\) Endpunkt.

\emph{c}) Noch eine andere Gestalt, die man der Formel \((\alpha)\) geben kann, ist:
\[MNO+NPO+OPM+PNM\equiv 0.\tag{\(\gamma\)}\]
Hierin kommt, wie in \((\alpha)\) und \((\beta)\), jede Kante eines jeden der vier Dreiecke zweimal vor. Es unterscheidet sich aber \((\gamma)\) von \((\alpha)\) und \((\beta)\) dadurch, dass in \((\gamma)\) die zwei Ausdrücke derselben Kante stets entgegengesetzte Richtungen haben.

\SecKey{21-s12}§. 12. Bei einem Polyeder ist jede seiner Kanten zweien und nicht mehreren der dasselbe umgrenzenden Vielecksflächen gemein. Ist das Polyeder ein gewöhnliches d. h. schneidet sich die dasselbe begrenzende Totalfläche nicht selbst, ist daher in analogem Sinne auch jedes Vieleck des Polyeders ein gewöhnliches, und wird alsdann jedes dieser Vielecke durch die Aufeinanderfolge der Ecken im Perimeter des Vielecks ausgedrückt, so kann man in jedem dieser Ausdrücke die Ecken in solcher Ordnung auf einander folgen lassen, dass für jede Kante die Richtungen, welche ihr in den Ausdrücken der zwei ihr gemeinsamen Vielecke zukommen, einander entgegengesetzt sind\Fn{Zum Beweis werden am Rande die §§. 3 und 4 des Manuscripts zu der Abhandlung »\emph{Ueber die Bestimmung des Inhalts eines Polyeders}« citirt. (Vergl. Bd. II pag. 477 und 478.) R.}.

\SecKey{21-s13}§. 13. Wird, wie dieses bei einem gewöhnlichen Polyeder immer möglich ist, jede Fläche desselben durch eine solche Aufeinanderfolge seiner Ecken ausgedrückt, dass für jede Kante des Polyeders die zwei Richtungen, welche derselben, als der gemeinsamen Kante zweier Polyederflächen, in Bezug auf die Eckenfolgen bei der einen und der anderen dieser zwei Flächen zukommen, einander entgegengesetzt sind, so wollen wir sagen, dass das System der Flächenausdrücke des Polyeders nach dem \Sp{Gesetz der Kanten} geschrieben sei.

\emph{Bei einem gewöhnlichen Polyeder ist die geometrische Summe aller seiner nach dem Kantengesetze geschriebenen Vielecksflächen \(\equiv 0\)}\Fn{Eine Randnotiz hebt die Analogie dieses Satzes mit dem Satze \[AB+BC+\ldots+MN+NA\equiv 0\] für ein Polygon \(ABC\ldots MN\) hervor. R.}.

\NFolio{MB4}{671}Wir wollen diesen Satz zuerst für Trigonalpolyeder, d. i. für solche Polyeder darthun, deren Seitenflächen insgesammt Dreiecke sind. Sei \(BC\) eine Kante des Trigonalpolyeders, und \(A\) und \(D\) die Spitzen der zwei Dreiecke des Polyeders, welche in \(BC\) an einander stossen. Wird das eine dieser zwei Dreiecke durch \(ABC\) ausgedrückt, so muss das andere, um dem Kantengesetze zu genügen, einen der gleichgeltenden Ausdrücke \(CBD\), \(BDC\), \(DCB\) erhalten, und man hat demnach, wenn die geometrische Summe aller nach dem Kantengesetze ausgedrückten Dreiecke des Polyeders mit \(\Sigma\) bezeichnet wird:
\[\Sigma\equiv ABC+CBD+\cdots.\]
Nun ist nach der Formel \((\beta)\) in \Go{or-21-s11}{§. 11}, wenn \(Z\) einen beliebigwo angenommenen Punkt bedeutet:
\[\begin{aligned} ABC&\equiv BCZ+CAZ+ABZ, \\ CBD&\equiv BDZ+DCZ+CBZ, \end{aligned}\]
u. s. w.; folglich
\[\Sigma\equiv BCZ+CAZ+ABZ+BDZ+DCZ+CBZ+\cdots.\]
Hierin ist aber
\[BCZ+CBZ=0,\]
und auf gleiche Weise müssen sich bei der vollständigen Entwickelung von \(\Sigma\), als einer Summe von Dreiecken, welche \(Z\) zur gemeinschaftlichen Spitze haben, auch je zwei andere Glieder dieser Summe aufheben, z. B. \(CAZ\) und \(ACZ\), indem \(ACZ\) aus demjenigen Dreiecke des Polyeders entspringt, welches mit \(ABC\) die Kante \(CA\) gemein hat, und welches, wenn \(E\) seine dritte Ecke ist, in der Reihe \(ABC+CBD+\ldots\equiv\Sigma\) durch \(ACE\) auszudrücken und hierauf in \(ACZ+CEZ+EAZ\) zu verwandeln ist. Mithin muss \(\Sigma\equiv 0\) sein.

Derselbe Satz ist aber auch dann noch gültig, wenn das Polyeder nicht bloss von Dreiecken, sondern auch von mehrseitigen Vielecken oder bloss von solchen begrenzt ist, weil jedes gewöhnliche mehrseitige Vieleck durch Ziehung von Diagonalen als eine Summe von Dreiecken dargestellt und damit ein gewöhnliches Polyeder selbst als ein Trigonalpolyeder betrachet\Sic{110} werden kann.

\Go{or-21-s13}{§. 13}a. \Sp{Nachtrag}. Seien (vergl. \Go{or-fig-MB4_672.3}{Fig. 3} auf pag. 672) \(a\), \(b\), \(c\) drei in einer Ebene enthaltene und sich nicht in Einem Punkt schneidende Gerade; \(a'\), \(b'\), \(c'\) drei Gerade derselben Ebene, welche resp. auf \(a\), \(b\), \(c\) perpendikulär sind. Die Dreiecke \(abc\) und \(a'b'c'\) \NFolio{MB4}{672}sind hiernach einander ähnlich und von einerlei Sinn, indem durch Drehung des einen Dreiecks in seiner Ebene um einen rechten Winkel seine Seiten den entsprechenden Seiten des anderen parallel werden. Setzt man daher die Schnittpunkte
\[\begin{array}{lll} b\cdot c=A, & c\cdot a=B, & a\cdot b=C, \\ b'\cdot c'=A', & c'\cdot a'=B', & a'\cdot b'=C', \end{array}\]
so verhalten sich
\[BC:CA:AB=B'C':C'A':A'B'.\]

Auf der Ebene der Figur errichte man noch die gleichlangen und gleichgerichteten Perpendikel \(AF\), \(BG\), \(CH\), so sind \(ABGF\), \(BCHG\), \(CAFH\) drei Rechtecke, die sich ihrem Inhalte nach wie \(AB\), \(BC\), \(CA\), also auch wie \(A'B'\), \(B'C'\), \(C'A'\) verhalten und auf deren Flächen die drei letzten Linien perpendikulär sind. Es gehen aber die Richtungen \(A'B'\), \(B'C'\), \(C'A'\) entweder insgesammt von der inneren auf die äussere, oder insgesammt von der äusseren auf die innere Seite der drei Linien \(AB\), \(BC\), \(CA\); und dasselbe findet statt, wenn man statt der Linien \(AB\), \(BC\), \(CA\) die drei Rechtecke \(ABGF\), \(BCHG\), \(CAFH\) setzt, dieselben als die drei Seitenflächen eines dreikantigen Prismas betrachtet und hiernach ihre äusseren Seiten von ihren inneren unterscheidet.

\Figs{\OneFig{MB4_672.3}{3}}
Nun ist
\[ABGF+BCHG+CAFH\equiv 0,\]
und desgleichen
\[A'B'+B'C'+C'A'\equiv 0.\]

Nennen wir daher eine gerade Linie \(A'B'\), welche auf einer nach ihrer Lage, nach ihrem Inhalte und nach dem Sinne ihres Perimeters gegebenen ebenen Fläche \(ABGF\) perpendikulär ist, eine dem Inhalte der Fläche proportionale Länge, d. i. eine solche Länge hat, dass, nach beliebig vorher festgesetzten Einheiten der Länge und der Fläche, \(A'B'\) und \(ABGF\) durch dieselbe Zahl ausgedrückt wird, und deren Richtung von \(A'\) nach \(B'\) dadurch bestimmt wird, dass, die Füsse nach \(A'\) und der Kopf nach \(B'\), der Sinn des Perimeters etwa zur Rechten gehend erscheint, --- nennen wir eine solche Linie die \Sp{Repräsentante der Fläche} \(ABGF\), so können wir nach dem Voranstehenden schliessen:

\emph{Ist die geometrische Summe dreier Flächen \(\equiv 0\), so ist es auch die geometrische Summe ihrer Repräsentanten, und umgekehrt,}

\noindent woraus wir weiter folgern:

\NFolio{MB4}{673}\emph{Ist eine ebene Fläche die geometrische Summe zweier anderen Flächen, so ist auch von ihren drei Repräsentanten die erste die geometrische Summe der zweiten und dritten, und umgekehrt.}

Sollen daher drei oder mehrere ebene Flächen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) geometrisch addirt werden, so erhält man zur Summe dieselbe Fläche \(\sigma\), mag man nach \Go{or-21-s8}{§. 8} zuerst die Fläche \(\alpha\) und \(\beta\) zur Fläche \(\beta'\), hierauf \(\beta'\) und \(\gamma\) zur Fläche \(\gamma'\), sodann \(\gamma'\) und \(\delta\) zur Fläche \(\delta'\), etc. vereinigen, oder mag man, wenn \(a\), \(b\), \(c\), \(d\), \(\ldots\) die Repräsentanten von \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) bezeichnen, successive die geometrischen Summen
\[a+b\equiv b',\quad b'+c\equiv c',\quad c'+d\equiv d',\quad\text{etc.}\]
bestimmen, indem \(b'\) die Repräsentante von \(\beta'\) d. i. von \(\alpha+\beta\), \(c'\) die Repräsentante von \(\gamma'\) d. i. von \(\alpha+\beta+\gamma\), u. s. w. und zuletzt die geometrische Summe \(s\) aller Linien \(a\), \(b\), \(c\), \(\ldots\) die Repräsentante der geometrischen Summe \(\sigma\) aller Flächen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) sein wird, so dass man damit die Fläche \(\sigma\) ihrer Stellung, ihrem Sinne und ihrem Inhalte nach construiren kann.

Da aber nach \Go{or-21-s4}{§. 4} die geometrische Summe der Linien \(a\), \(b\), \(c\), \(\ldots\) unabhängig von der Folge ist, in welcher man sie nach und nach zusammensetzt, so muss eine gleiche Unabhängigkeit von der Folge auch bei der nach \Go{or-21-s8}{§. 8} zu bewerkstelligenden successiven Addition beliebig vieler ebener Flächen statt haben, so dass zum Beispiel \(\alpha+\beta+\gamma+\delta=\delta+\beta+\gamma+\alpha\) ist.

\ShortRule
\Head{\HeadMark{21-h2439}{IV. Geometrische Multiplication gerader Linien in ebene Flächen}IV. Geometrische Multiplication gerader Linien in ebene Flächen.}
\SecKey{21-s14}§. 14. Unter dem \Sp{geometrischen Producte einer geraden Linie \(a\) in eine ebene Fläche} \(\alpha\) soll der Inhalt des Körpers verstanden werden, welcher durch eine solche Bewegung der Fläche \(\alpha\) erzeugt wird, dass jeder Punkt derselben eine der Linie \(a\) gleiche und gleichgerichtete Linie beschreibt. Man bezeichne dieses Product mit \(\overline{a\cdot\alpha}\) und nehme dasselbe positiv (negativ), wenn, den Kopf an den Anfangspunkt von \(a\) und die Füsse an den Endpunkt von \(a\) gebracht, der Sinn des Perimeters von \(\alpha\) etwa nach der Rechten (Linken) gehend erscheint.

Dieses Product ist dann und nur dann \(=0\), wenn \(a\) in \(\alpha\) enthalten oder mit \(\alpha\) parallel ist.

Macht man das Parallelogramm \(ABEC\equiv\) der Fläche \(\alpha\) und \(FG\equiv\) der Linie \(a\) und überdies \(DA\equiv FG\), so ist \(\overline{a\cdot\alpha}\) gleich dem \NFolio{MB4}{674}Parallelepipedum, dessen Grundfläche \(ABEC\) und dessen Gegenfläche durch \(D\) geht, gleich dem Sechsfachen des Tetraeders \(DABC\), positiv (negativ) genommen, wenn, den Kopf nach \(D\) und die Füsse nach \(A\) gebracht, beim Hinsehen nach der Linie \(BC\) die Richtung von \(B\) nach \(C\) nach der Rechten (Linken) geht.

Es ist hiernach
\[\begin{gathered} DABC=DBCA=DCAB \\ =-DCBA=-DACB=-DBAC \\ =-ADBC=-ABCD=-ACDB=+ACBD=\ldots \end{gathered}\]

\emph{Der Inhalt des Tetraeders, welches durch eine Nebeneinanderstellung der seine vier Ecken bezeichnenden Buchstaben ausgedrückt ist, ändert demzufolge jedesmal sein Zeichen, wenn zwei der vier Buchstaben gegenseitig vertauscht werden.}

Man hat folglich, wenn \(ABEC\) ein Parallelogramm ist,
\[\overline{DA\cdot ABEC}=2\cdot\overline{DA\cdot ABC}=6\cdot DABC,\]
so wie
\[\overline{DA\cdot ABC}=3\cdot DABC.\]

\emph{Alle geometrischen Producte aus einer Kante eines Tetraeders in eine der zwei Seitenflächen desselben, welche von der Kante nicht mit begrenzt werden, sind daher, abgesehen vom Zeichen, einander gleich, indem sie alle dem Dreifachen des positiven oder negativen Inhalts des Tetraeders gleich sind.}

So ist z. B., mit Rücksicht auf die Zeichen,
\[\begin{gathered} \overline{DA\cdot ABC}=\overline{DB\cdot ABC}=\overline{DC\cdot ABC}=3\cdot DABC; \\ \overline{AB\cdot BCD}=3\cdot ABCD=-3\cdot DABC=-\overline{DA\cdot ABC}=\overline{AD\cdot ABC}. \end{gathered}\]

\Sp{Zusatz}. Nach \Go{or-21-s5}{§. 5} ist
\[2\cdot ABC=\overline{AB\cdot AC},\]
und man kann daher statt
\[2\cdot\overline{AD\cdot ABC}=-6\cdot DABC\]
auch schreiben:
\[\overline{AD\cdot AB\cdot AC}=-6\cdot DABC=6\cdot ADBC,\]
so wie auch
\[\overline{AB\cdot AC\cdot AD}=6\cdot ABCD.\]

Auf gleiche Art ergiebt sich, weil
\[\overline{AB\cdot BC}=2\cdot ABC\]
ist:
\NFolio{MB4}{675}\[\overline{DA\cdot AB\cdot BC}=2\,\overline{DA\cdot ABC}=6\cdot DABC,\]
und eben so
\[\overline{AB\cdot BC\cdot CD}=2\cdot\overline{AB\cdot BCD}=6\cdot ABCD.\]

Noch geht hieraus hervor, dass \emph{das geometrische Product dreier Linien sein Zeichen ändert, wenn zwei der Linien gegenseitig vertauscht werden.}

\SecKey{21-s15}§. 15. Ist von drei ihrer Länge und Richtung nach gegebenen geraden Linien \(a\), \(b\), \(c\) die dritte \(c\equiv a+b\), so ist auch, wenn \(\zeta\) eine ihrem Inhalte, ihrem Sinne und ihrer Stellung nach gegebene Fläche bedeutet,
\[\overline{c\cdot\zeta}=\overline{a\cdot\zeta}+\overline{b\cdot\zeta}.\]

\Sp{Beweis}. Man mache
\[a\equiv AB,\quad b\equiv BC,\]
so ist
\[c\equiv AC,\]
und daher zu beweisen, dass
\[\overline{AB\cdot\zeta}+\overline{BC\cdot\zeta}=\overline{AC\cdot\zeta}.\]

Zu dem Ende lege man durch \(A\), \(B\), \(C\) drei mit \(\zeta\) parallele Ebenen \(\alpha\), \(\beta\), \(\gamma\) und füge eine Gerade hinzu, welche die Ebenen \(\alpha\), \(\beta\), \(\gamma\) in \(A'\), \(B'\), \(C'\) rechtwinklig schneide. Denkt man sich nun die Fläche \(\zeta\) als ein beliebiges Vieleck dargestellt, so ist \(\overline{AB\cdot\zeta}\) gleich einem Prisma, dessen Grundfläche \(\zeta\) in \(\alpha\) und deren Gegenfläche in \(\beta\) liegt, folglich gleich einem Prisma \(A'B'\cdot\zeta\), dessen Grundfläche \(\zeta\) und dessen Höhe \(A'B'\) ist. Eben so sind \(\overline{BC\cdot\zeta}\) und \(\overline{AC\cdot\zeta}\) den Prismen \(B'C'\cdot\zeta\) und \(A'B'\Sic{111}\cdot\zeta\) gleich, welche \(\zeta\) zur Grundfläche und resp. \(B'C'\) und \(A'C'\) zu Höhen haben. Es verhalten sich aber die drei Prismen \(A'B'\cdot\zeta\), \(B'C'\cdot\zeta\), \(A'C'\cdot\zeta\) auch ihrem Zeichen nach wie \(A'B'\), \(B'C'\), \(A'C'\); und da
\[A'B'+B'C'=A'C'\]
ist, so ist auch
\[A'B'\cdot\zeta+B'C'\cdot\zeta=A'C'\cdot\zeta,\]
folglich auch
\[\overline{AB\cdot\zeta}+\overline{BC\cdot\zeta}=\overline{AC\cdot\zeta}.\]

\Sp{Zusätze}: \emph{a}) Man setze die ebene Fläche \(\zeta\) dem geometrischen Producte der zwei geraden Linien \(f\) und \(g\) gleich, so verwandelt sich die Gleichung
\[\overline{a\cdot\zeta}+\overline{b\cdot\zeta}=\overline{c\cdot\zeta}\] \NFolio{MB4}{676}in die Gleichung
\[\overline{afg}+\overline{bfg}=\overline{cfg}.\]

Letztere Gleichung ist aber nach \Go{or-21-s14}{§. 14}, Zusatz gleichgeltend mit
\[\overline{fga}+\overline{fgb}=\overline{fgc},\]
weil
\[\overline{afg}=-\overline{fag}=\overline{fga},\quad\text{u. s. w.;}\]
und man kann daher statt
\[\overline{a\cdot\zeta}+\overline{b\cdot\zeta}=\overline{c\cdot\zeta}\]
auch schreiben
\[\overline{\zeta\cdot a}+\overline{\zeta\cdot b}=\overline{\zeta\cdot c}.\]

\emph{b}) Auf dieselbe Art hat man, wenn von irgend drei Strecken \(a\), \(b\), \(c\) die geometrische Summe die Strecke \(d\) ist:
\[\overline{a\cdot\zeta}+\overline{b\cdot\zeta}+\overline{c\cdot\zeta}=\overline{d\cdot\zeta},\]
so wie
\[\overline{\zeta\cdot a}+\overline{\zeta\cdot b}+\overline{\zeta\cdot c}=\overline{\zeta\cdot d}.\]

Denn setzt man \(a+b\equiv b'\) und daher \(b'+c\equiv d\), so wird
\[\overline{a\cdot\zeta}+\overline{b\cdot\zeta}=\overline{b'\cdot\zeta}\]
und
\[\overline{b'\cdot\zeta}+\overline{c\cdot\zeta}=\overline{d\cdot\zeta};\]
folglich u. s. w. Eben so ist überhaupt bei einer beliebigen Anzahl von Strecken \(a\), \(b\), \(c\), \(\ldots\)
\[\overline{a\cdot\zeta}+\overline{b\cdot\zeta}+\overline{c\cdot\zeta}+\ldots=\overline{(a+b+c+\ldots)\cdot\zeta}.\]

\SecKey{21-s16}§. 16. In der obigen aus \(a+b\equiv c\) entspringenden Gleichung
\[\overline{fga}+\overline{fgb}=\overline{fgc}\]
können wegen der gegenseitigen Unabhängigkeit von \(a\), \(b\), \(g\) die geometrischen Producte \(\overline{ga}\) und \(\overline{gb}\) als die Ausdrücke irgend zweier Flächen \(\alpha\) und \(\beta\) angesehen werden. Weil ferner \(a+b\equiv c\) ist, so ist (\Go{or-21-s8}{§. 6}\Sic{112})
\[\overline{ga}+\overline{gb}\equiv\overline{gc},\]
also die Fläche \(\overline{gc}\) die geometrische Summe von \(\alpha\) und \(\beta\), welche \(\gamma\) heisse.

Ist demnach von drei ebenen Flächen \(\alpha\), \(\beta\), \(\gamma\) die dritte die geometrische Summe der ersten und zweiten, so ist auch, wenn \(f\) eine begrenzte gerade Linie bedeutet,
\[\overline{f\alpha}+\overline{f\beta}=\overline{f\gamma},\] \NFolio{MB4}{677}oder, was dasselbe ist,
\[\overline{f\alpha}+\overline{f\beta}=\overline{f(\alpha+\beta)}.\]
Hieraus kann ähnlicherweise, wie im vorigen Paragraphen, weiter gefolgert werden, dass
\[\overline{f\alpha}+\overline{f\beta}+\overline{f\gamma}+\ldots=\overline{f(\alpha+\beta+\gamma+\ldots)}.\]
Auch können in jedem dieser Producte die zwei Factoren desselben mit einander vertauscht werden.

\SecKey{21-s17}§. 17. Seien \(a\), \(a'\), \(a''\), \(\ldots\), \(b\), \(b'\), \(b''\), \(\ldots\), \(c\), \(c'\), \(c''\), \(\ldots\) drei Reihen irgend welcher Strecken von beliebigen Längen und Richtungen. Man setze die geometrischen Summen dieser Reihen
\[\begin{aligned} a+a'+a''+\ldots&\equiv f, \\ b+b'+b''+\ldots&\equiv g, \\ c+c'+c''+\ldots&\equiv h, \end{aligned}\]
so ist nach \Go{or-21-s8}{§. 8}:
\[\overline{fg}\equiv\overline{ab}+\overline{ab'}+\overline{a'b}+\overline{a'b'}+\ldots.\]
Multiplicirt man diese Formel der Reihe nach mit \(c\), \(c'\), \(c''\), \(\ldots\), so kommt nach \Go{or-21-s16}{§. 16}
\[\begin{aligned} \overline{fgc}&=\overline{abc}+\overline{ab'c}+\overline{a'bc}+\overline{a'b'c}+\ldots, \\ \overline{fgc'}&=\overline{abc'}+\overline{ab'c'}+\overline{a'bc'}+\overline{a'b'c'}+\ldots, \\ \overline{fgc''}&=\overline{abc''}+\overline{ab'c''}+\overline{a'bc''}+\overline{a'b'c''}+\ldots. \end{aligned}\]

Addirt man jetzt alle diese Gleichungen, so erhält man linker Hand nach \Go{or-21-s15}{§. 15}
\[\begin{aligned} \overline{fgc}+\overline{fgc'}+\overline{fgc''}+\ldots&=\overline{fg(c+c'+c''+\ldots)} \\ &=\overline{fgh}, \end{aligned}\]
und es ist daher
\[\begin{aligned} \overline{fgh}&=\overline{(a+a'+\ldots)(b+b'+\ldots)(c+c'+\ldots)} \\ &=\overline{abc}+\overline{ab'c}+\overline{a'bc}+\overline{a'b'c}+\overline{abc'}+\ldots. \end{aligned}\]
Die algebraische Entwickelung des Products aus drei Summen \(f\), \(g\), \(h\) irgend welcher Grössen in eine Summe von Producten aus je drei Factoren, von denen der erste, zweite und dritte resp. Glieder der Summen \(f\), \(g\), \(h\) sind, diese Entwickelung ist darnach auch in geometrischer Bedeutung zulässig, sobald die Glieder von \(f\), \(g\), \(h\) irgend welche Strecken sind.

\ShortRule
\NFolio{MB4}{678}\Head{\HeadMark{21-h2463}{V. Von der projectiven Multiplication gerader Linien}V. Von der projectiven Multiplication gerader Linien.}
\SecKey{21-s18}§. 18. Unter der Projection werde hier nur die rechtwinklige verstanden. Hiernach ist die Projection eines Punktes auf eine gerade Linie der Fusspunkt des von dem Punkte auf die Linie gefällten Perpendikels, oder, was dasselbe ist, der Durchschnitt der Linie mit einer durch den Punkt gelegten und die Linie rechtwinklig schneidenden Ebene.

Ein Punkt und dessen Projectionen auf zwei oder mehrere parallele Gerade liegen daher insgesammt in einer die Linien rechtwinklig schneidenden Ebene.

Sind \(A'\) und \(B'\) die Projectionen zweier Punkte auf die Gerade \(g\), so heisst die Strecke \(A'B'\) die Projection der Strecke \(AB\) auf \(g\), und ist positiv oder negativ zu nehmen, je nachdem die Richtung von \(A'\) nach \(B'\) mit der vorher bestimmten positiven Richtung von \(g\) übereinstimmt, oder nicht.

Die Projectionen derselben Strecke auf zwei oder mehrere einander gleichgerichtete Gerade, so wie auch die Projectionen einander gleicher und gleichgerichteter Strecken auf eine und dieselbe Gerade sind einander gleich.

\SecKey{21-s19}§. 19. Unter dem \Sp{projectiven Product der Strecke} \(AB\) \Sp{in die Strecke} \(CD\) verstehe man die Zahl, welche hervorgeht, wenn man die Projection \(A'B'\) von \(AB\) auf die Gerade \(g\), in welcher \(C\) und \(D\) liegen, bestimmt, sodann nach Festsetzung einer gewissen Längeneinheit die zwei Zahlen, durch welche \(A'B'\) und \(CD\) hiernach ausgedrückt werden, mit einander multiplicirt, und diesem Producte das positive oder negative Zeichen giebt, je nachdem \(A'B'\) und \(CD\) in \(g\) einerlei oder entgegengesetzte Richtungen haben. --- Werde dieses Product von \(AB\) in \(CD\) mit \(\underline{AB\cdot CD}\) bezeichnet.

\Sp{Folgerungen}: \emph{a}) Das Product \(\underline{AB\cdot CD}\) bleibt ungeändert, wenn man statt \(AB\) und \(CD\) zwei ihnen gleiche und gleichgerichtete Strecken setzt.

\emph{b}) Man hat
\[\begin{gathered} \underline{AB\cdot CD}+\underline{BA\cdot CD}=0, \\ \underline{AB\cdot CD}+\underline{AB\cdot DC}=0, \\ \underline{AB\cdot CD}=\underline{BA\cdot DC}, \end{gathered}\]
und daher
\[\underline{AB\cdot CD}=-\underline{BA\cdot CD}=-\underline{AB\cdot DC}=\underline{BA\cdot DC}.\]

\NFolio{MB4}{679}\emph{c}) Es ist
\[\underline{AB\cdot CD}=\underline{CD\cdot AB}.\]
Denn macht man, von einem beliebigen Punkte \(F\) (\Go{or-fig-MB4_679.4}{Fig. 4}) ausgehend,
\[FG\equiv AB,\quad FH\equiv CD\]
und fällt von \(G\) und \(H\) auf \(FH\) und \(FG\) die Perpendikel \(GG'\) und \(HH'\), so ist
\[\underline{AB\cdot CD}=\underline{FG\cdot FH}=FG'\cdot FH\]
und
\[\underline{CD\cdot AB}=\underline{FH\cdot FG}=FH'\cdot FG.\]

\Figs{\OneFig{MB4_679.4}{4}}
Es verhält sich aber
\[FG':FG=FH':FH,\]
und es ist daher, auch dem Zeichen nach,
\[FG'\cdot FH=FH'\cdot FG,\]
d. i.
\[\underline{AB\cdot CD}=\underline{CD\cdot AB}.\]

\emph{d}) Sind die Strecken \(AB\) und \(CD\) einander parallel, so ist das projective Product \(\underline{AB\cdot CD}\) dem algebraischen Product \(AB\cdot CD\) gleich. Bilden aber \(AB\) und \(CD\) einen rechten Winkel, so ist \(\underline{AB\cdot CD}=0\).

\emph{e}) Bedeuten \(A'\) und \(B'\), wie oben, die Fusspunkte der von \(A\) und \(B\) auf \(CD\) gefällten Perpendikel, so ist
\[A'B'=AB\cdot\cos AB^{\wedge}CD,\]
und daher
\[\underline{AB\cdot CD}=AB\cdot CD\cdot\cos AB^{\wedge}CD,\]
und eben so
\[\underline{CD\cdot AB}=CD\cdot AB\cdot\cos CD^{\wedge}AB.\]

Es ist aber
\[\cos AB^{\wedge}CD=\cos CD^{\wedge}AB,\]
folglich, wie in \emph{c},
\[\underline{AB\cdot CD}=\underline{CD\cdot AB},\]
während
\[\overline{AB\cdot CD}=AB\cdot CD\cdot\sin AB^{\wedge}CD\]
und daher
\[\overline{AB\cdot CD}=-\overline{CD\cdot AB}\]
war.

\SecKey{21-s20}\NFolio{MB4}{680}§. 20. Sind \(a\), \(b\), \(f\) (\Go{or-fig-MB4_680.5}{Fig. 5}) irgend drei Strecken, und \(s\) die geometrische Summe von \(a\) und \(b\), so ist
\[\underline{af}+\underline{bf}=\underline{sf}.\]
Denn macht man, von \(A\) ausgehend,
\[AB\equiv a,\quad BC\equiv b,\]
so ist
\[s\equiv AB+BC\equiv AC.\]
Werde nun die Strecke \(f\) durch \(DE\) dargestellt, und werden von \(A\), \(B\) und \(C\) auf \(DE\) die Perpendikel \(AA'\), \(BB'\) und \(CC'\) gefällt, so sind \(A'B'\), \(B'C'\), \(A'C'\) die Projectionen von \(AB\), \(BC\), \(AC\) auf \(DE\), d. i. von \(a\), \(b\), \(s\) auf \(f\), und die zu beweisende Gleichung wird identisch sein mit der algebraischen Gleichung
\[A'B'\cdot DE+B'C'\cdot DE=A'C'\cdot DE.\]

\Figs{\OneFig{MB4_680.5}{5}}
Die Richtigkeit der letzteren aber folgt sogleich daraus, dass ihre fünf Punkte in einer Geraden liegen, dass mithin bei jeder Lage von \(A'\), \(B'\), \(C'\) die Gleichung
\[A'B'+B'C'=A'C'\]
in algebraischer Bedeutung genommen richtig ist.

\Sp{Folgerung}. Es ist demnach, wenn das Pluszeichen zwischen zwei Strecken immer nur die geometrische Addition der Strecken ausdrückt,
\[\underline{(a+b)f}=\underline{af}+\underline{bf}.\]
Hieraus aber kann man, wie in \Go{or-21-s6}{§. 6}, \emph{c\Sic{113}}, weiter schliessen, dass auch bei mehreren zu addirenden Strecken \(a\), \(b\), \(c\), \(\ldots\)
\[\underline{(a+b+c+\ldots)f}=\underline{af}+\underline{bf}+\underline{cf}+\ldots,\]
und dass, wenn man auch \(f\) als eine geometrische Summe von Strecken \(a'\), \(b'\), \(c'\), \(\ldots\) ausdrückt,
\[\underline{(a+b+c+\ldots)(a'+b'+c'+\ldots)}=\underline{aa'}+\underline{ab'}+\underline{ba'}+\underline{bb'}+\ldots\]
ist.

\SecKey{21-s21}§. 21. \Sp{Anwendungen}. 1) Beweis des pythagoräischen Lehrsatzes. Ist \(ABC\) ein rechtwinkliges Dreieck mit der Hypotenuse \(AB\), so ist
\[AB=A\Sic{114}C+CB,\]
folglich
\[\underline{AB}^2=\underline{(AC+CB)}^2\] \NFolio{MB4}{681}oder
\[\underline{AB}^2=\underline{AC}^2+2\,\underline{AC\cdot CB}+\underline{CB}^2.\tag{\(\alpha\)}\]

Nun ist
\[\underline{AB}^2=AB\cdot AB\cdot\cos AB^{\wedge}AB=AB^2,\]
eben so
\[\underline{AC}^2=AC^2,\quad\underline{CB}^2=CB^2\]
und
\[\underline{AC\cdot CB}=AC\cdot CB\cdot\cos AC^{\wedge}CB=0,\]
weil \(AC^{\wedge}CB=90^{\circ}\); demnach geht \((\alpha)\) über in
\[AB^2=AC^2+CB^2,\]
was zu beweisen war.

2) Auch für das nicht rechtwinklige Dreieck \(ABC\) gilt die Relation \((\alpha)\). Weil aber im Allgemeinen
\[2\,\underline{AC\cdot CB}=2\,AC\cdot CB\cdot\cos AC^{\wedge}CB\]
und nicht \(=0\) ist, so folgt
\[AB^2=AC^2+CB^2+2\,AC\cdot CB\cdot\cos AC^{\wedge}CB,\]
wobei \(AC^{\wedge}CB\) den Winkel bedeutet, den die in den Richtungen \(AC\) und \(CB\) genommenen Geraden mit einander einschliessen.

3) Ist \(ABCD\) ein Parallelogramm (\Go{or-fig-MB4_681.6}{Fig. 6}) und \(M\) ein Punkt in der Ebene desselben, so ist
\[\underline{AM\cdot AB}+\underline{AM\cdot AD}=\underline{AM\cdot AC}.\]
Nun ist
\[\begin{gathered} \underline{AM\cdot AB}= \\ AM\cdot AB\cdot\cos MAB=AB'\cdot AB, \end{gathered}\]
wenn \(B'\) der Fusspunkt des von \(M\) auf \(AB\) gefällten Perpendikels ist. Eben so hat man, wenn \(D'\), \(C'\) die Fusspunkte der von \(M\) auf \(AD\) und \(AC\) gefällten Perpendikel bezeichnen:
\[\begin{aligned} \underline{AM\cdot AD}&=AD'\cdot AD, \\ \underline{AM\cdot AC}&=AC'\cdot AC. \end{aligned}\]
Dies giebt uns, weil \(M\) ein willkürlicher Punkt ist, und weil \(MC'A\), \(MB'A\), \(MD'A\) rechte Winkel sind, den Satz:

\Figs{\OneFig{MB4_681.6}{6}}
\NFolio{MB4}{682}\emph{Wird in der Ebene eines Parallelogramms \(ABCD\) durch die eine Ecke \(A\) desselben ein Kreis beschrieben und trifft dieser die von \(A\) ausgehenden Seiten \(AB\) und \(AD\) und die Diagonale \(AC\) in \(B'\), \(D'\) und \(C'\), so ist}
\[AB\cdot AB'+AD\cdot AD'=AC\cdot AC'.\]

4) Seien \(A\), \(B\), \(C\), \(D\) vier Punkte im Raume. Man hat
\[AC\equiv AB+BC\equiv AD+DC,\]
folglich
\[\begin{aligned} 2\,\underline{AC\cdot BD}&=\underline{(AB+BC+AD+DC)\cdot BD} \\ &=\underline{(AB+AD)\cdot BD}+\underline{(BC+DC)\cdot BD}. \end{aligned}\]
Es ist aber
\[\begin{gathered} \underline{(AB+AD)\cdot BD} \\ =\underline{(AB+AD)(BA+AD)} \\ =\underline{AB\cdot BA}+\underline{AB\cdot AD}+\underline{AD\cdot BA}+\underline{AD\cdot AD} \\ =-AB^2+AD^2, \end{gathered}\]
weil nach \Go{or-21-s19}{§. 19}
\[\underline{AD\cdot BA}=\underline{BA\cdot AD}=-\underline{AB\cdot AD};\]
eben so ist
\[\begin{aligned} \underline{(BC+DC)\cdot BD}&=\underline{(BC+DC)(BC+CD)} \\ &=BC^2-CD^2, \end{aligned}\]
folglich
\[\begin{aligned} 2\,\underline{AC\cdot BD}&=2\,AC\cdot BD\cdot\cos AC^{\wedge}BD \\ &=-AB^2+BC^2-CD^2+DA^2. \end{aligned}\]

\ShortRule
\Head{\HeadMark{21-h2489}{VI. Relationen zwischen geometrischen und projectiven Producten von Strecken in einer Ebene}VI. Relationen zwischen geometrischen und projectiven Producten von Strecken in einer Ebene.}
\SecKey{21-s22}§. 22. Liegen vier Strecken \(u\), \(v\), \(a\), \(a'\) in einer Ebene, und sind \(u\) und \(v\) auf einander rechtwinklig, so ist:
\[\EqKey{or-eq-2490-I}\underline{au}\cdot\underline{a'v}+\overline{av}\cdot\overline{a'u}=0.\tag{I}\]

\Sp{Beweis}. Sei (\Go{or-fig-MB4_683.7}{Fig. 7}) \(a\equiv FG\). Man lege durch \(F\) eine Parallele mit \(u\), und durch \(G\) eine Parallele mit \(v\), nenne \(H\) den Durchschnitt \NFolio{MB4}{683}dieser Parallelen und setze die Exponenten der Verhältnisse
\[FH:u=\varkappa,\quad HG:v=\lambda,\]
so hat man
\[FG\equiv FH+HG,\]
d. i.
\[a\equiv\varkappa u+\lambda v;\]
und gleicherweise kann man die Strecke
\[a'\equiv\mu u+\nu v\]
setzen, wo \(\mu\) und \(\nu\) zwei von der Grösse und der gegenseitigen Lage der Strecken \(u\), \(v\), \(a'\) abhängige Zahlen sind. Es folgt hieraus, und weil der Winkel \(u^{\wedge}v=\pm 90^{\circ}\) sein soll,
\[\begin{aligned} \underline{au}&=\varkappa\cdot\underline{uu}+\lambda\cdot\underline{vu}=\varkappa\cdot\underline{uu}, \\ \overline{av}&=\varkappa\cdot\overline{uv}+\lambda\cdot\overline{vv}=\varkappa\cdot\overline{uv}, \\ \overline{a'u}&=\mu\cdot\overline{uu}+\nu\cdot\overline{vu}=\nu\cdot\overline{vu}, \\ \underline{a'v}&=\mu\cdot\underline{uv}+\nu\cdot\underline{vv}=\nu\cdot\underline{vv}, \end{aligned}\]
demnach
\[\begin{aligned} \overline{a'u}\cdot\overline{av}&=\nu\varkappa\cdot\overline{vu}\cdot\overline{uv}=-\nu\varkappa(\overline{uv})^2=-\nu\varkappa\cdot u^2v^2, \\ \underline{au}\cdot\underline{a'v}&=\varkappa\nu\cdot\underline{uu}\cdot\underline{vv}=\varkappa\nu\cdot u^2v^2, \end{aligned}\]
folglich
\[\underline{au}\cdot\underline{a'v}+\overline{av}\cdot\overline{a'u}=0.\]

\Figs{\OneFig{MB4_683.7}{7}}
\SecKey{21-s23}§. 23. Seien \(u\), \(v\), \(u'\), \(v'\), \(a\) fünf in einer Ebene liegende Strecken von solcher Lage, dass \(u^{\wedge}v=u'^{\wedge}v'=90^{\circ}\); dann kann man die Gleichung \Go{or-eq-2490-I}{(I)} des \Go{or-21-s22}{§. 22}, welche zwischen den Strecken \(u\), \(v\), \(a\), \(a'\) besteht, sowohl auf die vier Strecken \(u\), \(v\), \(a\), \(u'\), wie auf die vier Strecken \(u'\), \(v'\), \(a\), \(u\) anwenden:
\[\EqKey{or-eq-2493-I}\overline{av}\cdot\overline{u'u}=-\underline{au}\cdot\underline{u'v},\tag{I}\]
\[\EqKey{or-eq-2493-IS}\overline{av'}\cdot\overline{uu'}=-\underline{au'}\cdot\underline{uv'}.\tag{I*}\]
Wird \Go{or-eq-2493-I}{(I)} von \Go{or-eq-2493-IS}{(I*)} abgezogen, so kommt, weil \(\overline{u'u}=-\overline{uu'}\) ist:
\[\EqKey{or-eq-2493-II}\overline{uu'}(\overline{av}+\overline{av'})=\underline{au}\cdot\underline{u'v}-\underline{au'}\cdot\underline{uv'},\tag{II}\]
eine Gleichung zwischen fünf Strecken \(a\), \(u\), \(u'\), \(v\), \(v'\) in einer Ebene, von denen \(u\) und \(v\), so wie \(u'\) und \(v'\) rechte Winkel bilden.

\NFolio{MB4}{684}Man setze noch
\[v+v'\equiv b,\]
so wird
\[\begin{gathered} \overline{av}+\overline{av'}=\overline{a(v+v')}=\overline{ab}, \\ \underline{bu'}=\underline{(v+v')u'}=\underline{vu'}+\underline{v'u'}=\underline{vu'}=\underline{u'v}, \end{gathered}\]
weil \(v'^{\wedge}u'=\pm 90^{\circ}\) und daher \(\underline{v'u'}=0\) ist; eben so
\[\underline{bu}=\underline{(v+v')u}=\underline{v'u}=\underline{uv'},\]
weil \(v^{\wedge}u=\pm 90^{\circ}\). Hiermit geht die Gleichung \Go{or-eq-2493-II}{(II)} über in
\[\EqKey{or-eq-2494-III}\overline{ab}\cdot\overline{uu'}=\underline{au}\cdot\underline{bu'}-\underline{au'}\cdot\underline{bu},\tag{III}\]
eine Gleichung zwischen irgend vier in einer Ebene begriffenen Strecken \(a\), \(b\), \(u\), \(u'\). Denn durch Construction eines Parallelogramms um \(b\) als Diagonale kann \(b\) als die geometrische Summe zweier anderer Geraden \(v\) und \(v'\) dargestellt werden, welche mit \(b\) in einer Ebene liegen und darin in zwei gegebene gerade Linien (in die auf \(u\) und \(u'\) perpendikulären Linien) fallen.

\Sp{Zusätze}. \emph{a}) Die Gleichung \Go{or-eq-2494-III}{(III)} nimmt, wenn man zufolge der Definitionen des geometrischen und projectiven Products von Strecken \(\overline{ab}\) durch \(ab\sin ab\) und \(\underline{ab}\) durch \(ab\cos ab\) ersetzt, die folgende Form an:
\[\EqKey{or-eq-2495-IIIS}\sin ab\cdot\sin uu'=\cos au\cdot\cos bu'-\cos au'\cdot\cos bu.\tag{III*}\]

\emph{b}) Setzt man in Gleichung \Go{or-eq-2495-IIIS}{(III*)} \(a^{\wedge}u'=0\), oder, mit anderen Worten, setzt man voraus, dass \(a\) und \(u'\) einerlei Richtung haben, so wird
\[\begin{aligned} u^{\wedge}u'&=u^{\wedge}a+a^{\wedge}u'=u^{\wedge}a, \\ b^{\wedge}u'&=b^{\wedge}a+a^{\wedge}u'=b^{\wedge}a, \end{aligned}\]
und damit geht \Go{or-eq-2495-IIIS}{(III*)} über in
\[\sin ab\cdot\sin ua=\cos au\cdot\cos ba-\cos bu\]
oder
\[\begin{gathered} \cos bu= \\ \cos(ba+au)=\cos ba\cdot\cos au-\sin ba\cdot\sin au \end{gathered}\]

\ShortRule
\NFolio{MB4}{685}\Head{\HeadMark{21-h2498}{VII. Von der projectiven Multiplication ebener Flächen}VII. Von der projectiven Multiplication ebener Flächen.}
\SecKey{21-s24}§. 24. Das Product, welches hervorgeht, wenn man von zwei ebenen Flächen die rechtwinklige Projection der einen auf die Ebene der anderen in diese andere multiplicirt, heisse das \Sp{projective Product der beiden Flächen}.

Sind daher \(A'\), \(B'\), \(C'\), \(D'\), \(\ldots\) die rechtwinkligen Projectionen der Punkte \(A\), \(B\), \(C\), \(D\), \(\ldots\) auf die Ebene \(FGH\), so ist das projective Product der Vielecksflächen \(ABCD\ldots\) und \(FGHI\ldots\), welches man durch
\[\underline{ABCD\ldots\times FGHI\ldots}\]
ausdrücke, gleich \(A'B'C'D'\ldots\times FGHI\ldots\).

Weil hierbei --- man nehme jetzt als zu multiplicirende Flächen die Dreiecke \(ABC\) und \(FGH\) --- die Linien \(AA'\), \(BB'\), \(CC'\) Parallellinien sind, so sind \(ABB'A'\), \(BCC'B'\), \(CAA'C'\) ebene Vielecke, und man hat nach \Go{or-21-s13}{§. 13}
\[ABC\equiv A'B'C'+ABB'A'+BCC'B'+CAA'C'.\]

Sind nun von den vier Flächen \(A'B'C'\), \(ABB'A'\), etc. resp. die Strecken \(IK\), \(KL\), \(LM\), \(MN\) die Repräsentanten, so ist
\[IN\equiv IK+KL+LM+MN\]
die Repräsentante von \(ABC\). Denkt man sich ferner das Dreieck \(A'B'C'\) horizontal, so sind die drei Vierecke \(ABB'A'\), \(\ldots\) vertical, folglich \(IK\) vertical und \(KL\), \(LM\), \(MN\) horizontal, also auch \(KN\), \(\equiv KL+LM+MN\), horizontal. Das Dreieck \(IKN\) ist mithin bei \(K\) rechtwinklig und daher
\[IN:IK=1:\cos IN^{\wedge}IK.\]

Es verhalten sich aber \(IN\), \(IK\) wie die von ihnen repräsentirten Flächen \(ABC\), \(A'B'C'\), und es ist
\[IN^{\wedge}IK=ABC^{\wedge}A'B'C',\]
folglich
\[A'B'C'=ABC\cdot\cos ABC^{\wedge}A'B'C'.\]

\SecKey{21-s25}§. 25. \Sp{Folgerungen}.

\emph{a})
\[\begin{aligned} \underline{ABC\cdot FGH}&=A'B'C'\cdot FGH \\ &=ABC\cdot FGH\cdot\cos ABC^{\wedge}FGH. \end{aligned}\]

\emph{b}) \(\underline{ABC\cdot FGH}=\underline{FGH\cdot ABC}=-\underline{CBA\cdot FGH}\), etc.

\emph{c}) Ist \(ABCD\) ein ebenes Viereck, sind \(A'\), \(B'\), \(C'\), \(D'\) die rechtwinkligen Projectionen von \(A\), \(B\), \(C\), \(D\) auf die Ebene \(FGH\) und wird der Winkel \(ABCD^{\wedge}FGH=\varphi\) gesetzt, so ist
\NFolio{MB4}{686}\[\begin{aligned} A'B'C'&=ABC\cos\varphi, \\ C'B'D'&=CBD\cos\varphi, \end{aligned}\]
folglich
\[A'B'C'+C'B'D'=(ABC+CBD)\cos\varphi,\]
d. i.
\[A'B'C'D'=ABCD\cos\varphi,\]
folglich
\[\underline{ABCD\cdot FGH}=A'B'C'D'\cdot FGH=ABCD\cdot FGH\cdot\cos\varphi.\]

Eben so hat man, wenn \(I\) ein vierter Punkt der Ebene \(FGH\) ist:
\[A'B'C'D'\cdot GHI=ABCD\cdot GHI\cdot\cos\varphi,\]
demnach durch Addition
\[A'B'C'D'\cdot(FGH+HGI)=ABCD(FGH+HGI)\cos\varphi,\]
oder
\[\begin{aligned} A'B'C'D'\cdot FGHI&=\underline{ABCD\cdot FGHI} \\ &=ABCD\cdot FGHI\cdot\cos\varphi. \end{aligned}\]

\emph{Ueberhaupt wird das projective Product zweier ebener Vielecksflächen erhalten, wenn man das Product aus den Flächen selbst mit dem Cosinus des von ihren Ebenen gebildeten Winkels multiplicirt.}

\SecKey{21-s26}§. 26. Seien \(ABC\) und \(FGH\) zwei nicht in einer Ebene enthaltene Dreiecke. Die rechtwinkligen Projectionen von \(A\), \(B\), \(C\) auf die Ebene \(FGH\) nenne man \(A'\), \(B'\), \(C'\) und setze die vier in einer Ebene enthaltenen Strecken
\[C'A'=a,\quad C'B'=b,\quad HF=u,\quad HG=u',\]
so ist nach Gleichung \Go{or-eq-2494-III}{(III)} in \Go{or-21-s23}{§. 23}
\[\begin{gathered} \overline{C'A'\cdot C'B'}\cdot\overline{HF\cdot HG} \\ =\underline{C'A'\cdot HF}\cdot\underline{C'B'\cdot HG}-\underline{C'A'\cdot HG}\cdot\underline{C'B'\cdot HF}. \end{gathered}\tag{M}\]
Nun ist (\Go{or-21-s6}{§. 6}, c)
\[\begin{aligned} \overline{C'A'\cdot C'B'}&=2\,A'B'C' \\ \overline{HF\cdot HG}&=2\,FGH \end{aligned}\]
und daher
\[\overline{C'A'\cdot C'B'}\cdot\overline{HF\cdot HG}=4\,A'B'C'\cdot FGH=4\,\underline{ABC\cdot FGH}.\]
Ferner ist
\[C'A'=C'\Sic{115}C+CA+AA',\]
folglich
\[\underline{C'A'\cdot HF}=\underline{CA\cdot HF},\]
weil \(C'C^{\wedge}HF\) und \(AA'^{\wedge}HF\) rechte Winkel sind. Gleicherweise ist
\NFolio{MB4}{687}\[\begin{gathered} \underline{C'B'\cdot HG}=\underline{CB\cdot HG}, \\ \underline{C'A'\cdot HG}=\underline{CA\cdot HG}, \\ \underline{C'B'\cdot HF}=\underline{CB\cdot HF}, \end{gathered}\]
und deshalb zufolge (M)
\[4\underline{ABC\cdot FGH}=\underline{CA\cdot HF}\cdot\underline{CB\cdot HG}-\underline{CA\cdot HG}\cdot\underline{CB\cdot HF}, \tag{N}\]
wie auch die sechs Puncte \(A\), \(B\), \(C\), \(F\), \(G\), \(H\) im Raume liegen mögen.

Hierin ist aber nach \Go{or-21-s21}{§. 21}
\[\begin{aligned} -2\cdot\underline{CA\cdot HF}&=+CH^{2}-HA^{2}+AF^{2}-FC^{2}, \\ -2\cdot\underline{CB\cdot HG}&=+CH^{2}-HB^{2}+BG^{2}-GC^{2}, \end{aligned}\]
folglich
\[\begin{gathered} 4\underline{CA\cdot HF}\cdot\underline{CB\cdot HG} \\ =CH^{2}(CH^{2}-BH^{2}+BG^{2}-CG^{2})-AH^{2}(CH^{2}-BH^{2}+BG^{2}-CG^{2}) \\ +AF^{2}(CH^{2}-BH^{2}+BG^{2}-CG^{2})-CF^{2}(CH^{2}-BH^{2}+BG^{2}-CG^{2}) \end{gathered}\]
und eben so, wenn man \(F\) und \(G\) gegenseitig vertauscht,
\[\begin{gathered} 4\underline{CA\cdot HG}\cdot\underline{CB\cdot HF} \\ =CH^{2}(CH^{2}-BH^{2}+BF^{2}-CF^{2})-AH^{2}(CH^{2}-BH^{2}+BF^{2}-CF^{2}) \\ +AG^{2}(CH^{2}-BH^{2}+BF^{2}-CF^{2})-CG^{2}(CH^{2}-BH^{2}+BF^{2}-CF^{2}). \end{gathered}\]
Hiermit verwandelt sich (\(N\)) in
\[\begin{gathered} 16\underline{ABC\cdot FGH} \\ =AF^{2}\cdot BG^{2}-AG^{2}\cdot BF^{2}+AG^{2}\cdot BH^{2}-AH^{2}\cdot BG^{2}+AH^{2}\cdot BF^{2}-AF^{2}\cdot BH^{2} \\ +BF^{2}\cdot CG^{2}-BG^{2}\cdot CF^{2}+BG^{2}\cdot CH^{2}-BH^{2}\cdot CG^{2}+BH^{2}\cdot CF^{2}-BF^{2}\cdot CH^{2} \\ +CF^{2}\cdot AG^{2}-CG^{2}\cdot AF^{2}+CG^{2}\cdot AH^{2}-CH^{2}\cdot AG^{2}+CH^{2}\cdot AF^{2}-CF^{2}\cdot AH^{2}. \end{gathered}\]

Es lehrt diese Gleichung, \emph{dass das projective Product zweier Dreiecksflächen eine ganze rationale Function der Quadrate der Abstände der Ecken des einen Dreiecks von den Ecken des anderen ist.}

Um diese Function leicht zu entwickeln, bilde man zuerst das Product\Fn{Die Ausdrücke Summe und Product sind hier weder im arithmetischen noch im geometrischen Sinne zu verstehen. Es soll hier lediglich eine zweckmässige Symbolik zur leichteren Entwickelung des voranstehenden Aggregats von 32 Gliedern abgeleitet werden. R.} aus der Summe der drei Seiten des einen Dreiecks \(ABC\) in die Summe der drei Seiten des anderen \(FGH\). Dies giebt
\[\begin{gathered} (AB+BC+CA)(FG+GH+HF) \\ \begin{aligned} &=ABFG+ABGH+ABHF \\ &+BCFG+BCGH+BCHF \\ &+CAFG+CAGH+CAHF, \end{aligned} \end{gathered}\] \NFolio{MB4}{688}und es bleibt nur noch übrig, statt eines jeden dieser neun Glieder die Differenz zweier quadratischer Glieder zu setzen, nämlich \(AF^{2}\cdot BG^{2}-AG^{2}\cdot BF^{2}\) statt \(ABFG\), u. s. w.

\Sp{Zusatz}. Die durch \(ABFG\) symbolisch ausgedrückte Function besitzt die Eigenschaften, dass
\[ABFG=-BAFG=-ABGF=BAGF,\]
und dass
\[\begin{aligned} ABFA&=+AF^{2}\cdot AB^{2}, \\ ABFB&=-AB^{2}\cdot BF^{2}, \\ ABAB&=-AB^{4}, \\ ABBC&=+AB^{2}\cdot BC^{2}. \end{aligned}\]

\SecKey{21-s27}§. 27. Ist \(ABCD\) ein ebenes Viereck und \(\varphi\) die Neigung desselben gegen die Ebene des Dreiecks \(FGH\), so wird
\[\begin{gathered} 16\cdot\underline{ABCD\cdot FGH} \\ =16\cdot ABCD\cdot FGH\cos\varphi=16(ABC+ACD)FGH\cos\varphi \\ =(AB+BC+CA)(FG+GH+HF)+(AC+CD+DA)(FG+GH+HF) \\ =(AB+BC+CD+DA)(FG+GH+HF), \end{gathered}\]
indem die aus der Multiplication von \(CA\) und \(AC\) in \((FG+GH+HF)\) entspringenden Glieder \(CAFG\), \(ACFG\) u. s. w. sich gegen einander aufheben (\Go{or-21-s26}{§. 26}, Zus.). Die Entwickelung der hieraus folgenden zwölf einzelnen Producte und die Substitution der Differenz zweier quadratischer Glieder für jedes dieser Producte giebt alsdann das Gesuchte.

Eben so findet sich für ein ebenes Fünfeck \(ABCDE\) und ein gegen dasselbe um den Winkel \(\varphi\) geneigtes Dreieck \(FGH\)
\[\begin{gathered} 16\cdot\underline{ABCDE.FGH} \\ =16ABCDE\cdot FGH\cos\varphi=16(ABCD+ADE)FGH\cos\varphi \\ =(AB+BC+CD+DA)(FG+GH+HF)+(AD+DE+EA)(FG+GH+HF) \\ =(AB+BC+CD+DE+EA)(FG+GH+HF), \end{gathered}\]
gleich einer Summe von 15 einzelnen Producten, deren jedes, wie vorhin, in die Differenz zweier quadratischer Glieder zu verwandeln ist.

Analoges gilt von dem projectiven Producte, von dessen zwei Factoren der eine ein ebenes Sechseck oder Siebeneck u. s. w. und der andere ein Dreieck, oder ebenfalls ein mehrseitiges Vieleck ist. So wird z. B., wenn man für das Dreieck \(FGH\) das Viereck \(FGHI\) setzt:
\NFolio{MB4}{689}\[\begin{gathered} 16\cdot\underline{ABC\ldots\times FGHI} \\ =16\cdot\underline{ABC\ldots\times(FGH+FHI)} \\ =(AB+BC+\ldots)(FG+GH+HF)+(AB+BC+\ldots)(FH+HI+IF) \\ =(AB+BC+\ldots)(FG+GH+HI+IF), \end{gathered}\]
weil sich die mit \(HF\) und \(FH\) multiplicirten Glieder, welche aus den Producten \(HF(AB+BC+\ldots)\) und \(FH(AB+BC+\ldots)\) entstehen, aufheben.

Noch folgt hieraus, dass \emph{das projective Product irgend zweier ebener Vielecke, eben so wie in} \Go{or-21-s26}{§. 26} \emph{das zweier Dreiecke, eine ganze rationale Function der Quadrate der Abstände der Ecken des einen Vielecks von denen des anderen ist.}

\SecKey{21-s28}§. 28. Wenn man in der Entwickelung des projectiven Products zweier Dreiecke \(ABC\) und \(FGH\) die Ecken \(F\), \(G\), \(H\) des einen resp. mit den Ecken \(A\), \(B\), \(C\) des anderen zusammenfallen lässt, so kommt
\[\begin{gathered} 16\underline{ABC\cdot ABC}=16ABC^{2} \\ \begin{aligned} &=ABAB+ABBC+ABCA \\ &+BCAB+BCBC+BCCA \\ &+CAAB+CABC+CACA. \end{aligned} \end{gathered}\]
Mit Anwendung des Zusatzes zu \Go{or-21-s26}{§. 26} erhalten wir hieraus das \Sp{Quadrat des Inhalts eines Dreiecks} durch die Formel
\[\begin{gathered} 16ABC^{2} \\ =-AB^{4}-BC^{4}-CA^{4}+2AB^{2}\cdot BC^{2}+2BC^{2}\cdot CA^{2}+2CA^{2}\cdot AB^{2} \end{gathered}\]
oder, wenn die Seiten des Dreiecks mit \(a\), \(b\), \(c\) bezeichnet werden, durch die Formel
\[16ABC^{2}=-a^{4}-b^{4}-c^{4}+2b^{2}c^{2}+2c^{2}a^{2}+2a^{2}b^{2}.\]

Gleicherweise findet sich das \Sp{Quadrat des Inhalts eines ebenen Vierecks} \(ABCD\), durch die Quadrate seiner vier Seiten und zwei Diagonalen ausgedrückt, wenn man im projectiven Product der Vierecke \(ABCD\) und \(FGHI\) die Ecken \(F\), \(G\), \(H\), \(I\) des letzteren mit den Ecken \(A\), \(B\), \(C\), \(D\) des ersteren coincidiren lässt. Denn man erhält somit
\[\begin{gathered} 16ABCD^{2}=(AB+BC+CD+DA)(AB+BC+CD+DA) \\ =ABAB+BCBC+CDCD+DADA \\ +2ABBC+2BCCD+2CDDA+2DAAB+2ABCD+2BCDA \\ =-AB^{4}-BC^{4}-CD^{4}-DA^{4} \\ +2(AB^{2}\cdot BC^{2}+BC^{2}\cdot CD^{2}+CD^{2}\cdot DA^{2}+DA^{2}\cdot AB^{2}) \\ +2(2AC^{2}\cdot BD^{2}-AD^{2}\cdot BC^{2}-AB^{2}\cdot CD^{2}), \end{gathered}\] \NFolio{MB4}{690}oder kürzer, wenn man die vier Seiten
\[AB=a,\quad BC=b,\quad CD=c,\quad DA=d,\]
und die zwei Diagonalen
\[AC=f,\quad BD=g\]
setzt:
\[\begin{gathered} 16\cdot ABCD^{2} \\ =-a^{4}-b^{4}-c^{4}-d^{4}+2(a^{2}b^{2}+b^{2}c^{2}+c^{2}d^{2}+d^{2}a^{2}-a^{2}c^{2}-b^{2}d^{2})+4f^{2}g^{2}. \end{gathered}\]

Ueberhaupt besteht bei einem \(n\)-Eck \(ABC\ldots MN\) der durch die Quadrate seiner Seiten und Diagonalen ausgedrückte Werth von \(16\cdot(ABC\ldots MN)^{2}\)

1) aus den \(n\) Gliedern
\[-AB^{4}-BC^{4}-\ldots-MN^{4}-NA^{4};\]

2) aus den \(n\) Gliedern
\[+2AB^{2}\cdot BC^{2}+2BC^{2}\cdot CD^{2}+\ldots+2MN^{2}\cdot NA^{2}+2NA^{2}\cdot AB^{2}\]
gebildet aus je zwei auf einander folgenden Seiten;

3) aus \(n(n-3)\) Gliedern, von denen die eine Hälfte positiv, die andere negativ ist. Sie entspringen aus den Gliedern des Products \((AB+BC+\ldots)(AB+BC+\ldots)\), welche von zwei nicht an einander grenzenden Seiten gebildet werden. Denn da zu jeder Seite \((n-3)\) andere gehören, welche nicht an sie grenzen, so ist die Anzahl dieser letzteren Glieder \(n(n-3)\), oder vielmehr \(\frac{1}{2}n(n-3)\) von der Form \(2\cdot ABFG\), weil je zwei der \(n(n-3)\) Glieder, wie \(ABFG\) und \(FGAB\), einander gleich sind. Aus der symbolischen Form \(2\cdot ABFG\) entstehen aber die zwei wirklichen Glieder \(+2AF^{2}\cdot BG^{2}\) und \(-2AG^{2}\cdot BF^{2}\), folglich u. s. w.

\ShortRule
\Head{\HeadMark{21-h2526}{VIII. Von der Multiplication körperlicher Räume}VIII. Von der Multiplication körperlicher Räume.}
\SecKey{21-s29}§. 29. Die zwei mit einander zu multiplicirenden Räume seien die Tetraeder \(ABCD\) und \(FGHI\), deren Product wir ähnlicherweise, wie vorhin das projective Product der Dreiecke \(ABC\) und \(FGH\) durch die Quadrate der Abstände der Ecken des einen Tetraeders von den Ecken des anderen auszudrücken suchen wollen.

Man construire zu dem Ende (\Go{or-fig-MB4_691.8}{Fig. 8}) um \(DC\) als Diagonale ein Parallelepipedum, dessen von \(D\) ausgehende Kanten
\NFolio{MB4}{691}\[DF_{1},\quad DG_{1},\quad DH_{1}\]
auf den Ebenen
\[IGH,\quad IHF,\quad IFG\]
perpendikulär sind, und wo daher auch umgekehrt
\[IF,\quad IG,\quad IH\]
auf
\[DG_{1}H_{1},\quad DH_{1}F_{1},\quad DF_{1}G_{1}\]
rechtwinklig stehen werden. Man mache
\[DF'\equiv IF\text{ und }DG'\equiv IG,\]
so ist
\[DF'G'\equiv IFG\]
und demnach \(DH_{1}\), senkrecht zu \(IFG\), auch senkrecht auf \(DF'G'\); und wenn man von \(A\) und \(B\) auf \(DF'G'\) die Perpendikel \(AA'\) und \(BB'\) fällt, so sind diese parallel mit \(DH_{1}\). Es ist also
\[3\cdot DABH_{1}=3\cdot DA'B'H_{1}=DA'B'\cdot DH_{1},\]
folglich
\[\begin{gathered} 3\cdot DABH_{1}\cdot IFG=DA'B'\cdot DH_{1}\cdot DF'G' \\ =\underline{DAB\cdot DF'G'}\cdot DH_{1}=\underline{DAB\cdot IFG}\cdot DH_{1}. \end{gathered} \tag{\(\alpha\)}\]

\Figs{\OneFig{MB4_691.8}{8}}
Werde noch von \(H\) auf \(IFG\) das Perpendikel \(HK\) gefällt, so ist dieses parallel mit \(DH_{1}\), also \(IK\) senkrecht auf \(KH\) und \(DH_{1}\), folglich
\[\underline{IH\cdot DH_{1}}=\underline{(IK+KH)DH_{1}}=\underline{KH\cdot DH_{1}}=KH\cdot DH_{1}.\]

Ueberdies steht \(IH\) senkrecht auf \(DF_{1}G_{1}\), und wegen des um \(DC\) als Diagonale construirten Parallelepipedums \(DF_{1}G_{1}H_{1}\ldots C\) ist die Flächendiagonale \(CH_{1}\) parallel zur Ebene von \(DF_{1}G_{1}\), folglich senkrecht auf \(IH\), und daher
\[\underline{IH\cdot DH_{1}}=\underline{IH(DC+CH_{1})}=\underline{IH\cdot DC},\]
also unter Benutzung der vorhergehenden Gleichung:
\[KH\cdot DH_{1}=\underline{IH\cdot DC},\] \NFolio{MB4}{692}folglich
\[3.IFGH\cdot DH_{1}=IFG\cdot KH\cdot DH_{1}=IFG\cdot\underline{IH\cdot DC}. \tag{\(\beta\)}\]

Die Verbindung von \((\alpha)\) und \((\beta)\) giebt aber
\[9.DABH_{1}\cdot IFGH=\underline{DAB\cdot IFG}\cdot\underline{DC\cdot IH}, \tag{\(\gamma\)}\]
worin durch die sechs von einander unabhängigen Punkte \(D\), \(C\), \(I\), \(F\), \(G\), \(H\) der Punkt \(H_{1}\) also bestimmt wird, dass \(DH_{1}\) mit \(IFG\) und \(CH_{1}\) mit \(IH\) rechte Winkel bilden. Da nun gleicherweise \(DF_{1}\) auf \(IGH\) und \(CF_{1}\) auf \(IF\), ferner eben so \(DG_{1}\) auf \(IHF\) und \(CG_{1}\) auf \(IG\) senkrecht stehen, so muss die erhaltene Formel \((\gamma)\) auch noch bestehen, wenn man \(H_{1}\), \(F\), \(G\), \(H\) das eine Mal in \(F_{1}\), \(G\), \(H\), \(F\), das andere Mal in \(G_{1}\), \(H\), \(F\), \(G\) verwandelt, und man hat daher
\[9.DABF_{1}\cdot IGHF=\underline{DAB\cdot IGH}\cdot\underline{DC\cdot IF}, \tag{\(\delta\)}\]
\[9.DABG_{1}\cdot IHFG=\underline{DAB\cdot IHF}\cdot\underline{DC\cdot IG}. \tag{\(\varepsilon\)}\]

Weil nun das Parallelepipedum mit den drei von \(D\) ausgehenden Kanten \(DF_{1}\), \(DG_{1}\), \(DH_{1}\) die Diagonale \(DC\) hat, so ist
\[\begin{gathered} DF_{1}+DG_{1}+DH_{1}=D\Sic{116}C, \\ \overline{DA\cdot DB\cdot DF_{1}}+\overline{DA\cdot DB\cdot DG_{1}}+\overline{DA\cdot DB\cdot DH_{1}}=\overline{DA\cdot DB\cdot DC}, \end{gathered}\]
also nach \Go{or-21-s14}{§. 14}, Zus.
\[DABF_{1}+DABG_{1}+DABH_{1}=DABC.\]
Ferner ist (\Go{or-21-s14}{§. 14})
\[IFGH=IGHF=IHFG.\]

Es kommt daher durch Addition von \((\gamma)\), \((\delta)\), \((\varepsilon)\):
\[\begin{gathered} 9.DABC\cdot IFGH=9.ABCD\cdot FGHI=9.\Pi \\ =\underline{DAB\cdot IGH}\cdot\underline{DC\cdot IF}+\underline{DAB\cdot IHF}\cdot\underline{DC\cdot IG}+\underline{DAB\cdot IFG}\cdot\underline{DC\cdot IH}, \end{gathered} \tag{\(\zeta\)}\]
eine Gleichung, worin nur noch die Punkte \(A\), \(B\), \(C\), \(D\), \(F\), \(G\), \(H\), \(I\) enthalten sind.

Nach \Go{or-21-s26}{§. 26} ist aber
\[\begin{gathered} 16.\underline{DAB\cdot IGH}=(DA+AB+BD)(IG+GH+HI) \\ =DAIG+DAGH+\ldots \\ =DI^{2}\cdot AG^{2}-DG^{2}\cdot AI^{2}+DG^{2}\cdot AH^{2}-DH^{2}\cdot AG^{2}+\ldots, \end{gathered}\]
und nach \Go{or-21-s21}{§. 21}, 4:
\[2.\underline{DC.IF}=DF^{2}+CI^{2}-DI^{2}-CF^{2},\]
u. s. w., folglich
\NFolio{MB4}{693}\[\begin{gathered} 288.\Pi \\ =(DI^{2}\cdot AG^{2}-DG^{2}\cdot AI^{2}+DG^{2}\cdot AH^{2}-DH^{2}\cdot AG^{2}+\cdots)(DF^{2}+CI^{2}-DI^{2}-CF^{2}) \\ +(DI^{2}\cdot AH^{2}-DH^{2}\cdot AI^{2}+DH^{2}\cdot AF^{2}-DF^{2}\cdot AH^{2}+\cdots)(DG^{2}+CI^{2}-DI^{2}-CG^{2}) \\ +(DI^{2}\cdot AF^{2}-DF^{2}\cdot AI^{2}+DF^{2}\cdot AG^{2}-DG^{2}\cdot AF^{2}+\cdots)(DH^{2}+CI^{2}-DI^{2}-CH^{2}). \end{gathered}\]
Man ersieht hieraus, \emph{dass das Product \(\Pi\) zweier Tetraeder in der That als eine ganze rationale Function der Quadrate der Abstände der Ecken des einen Tetraeders von denen des anderen darstellbar ist, indem \(288.\Pi\) aus Gliedern besteht, deren jedes ein Product aus dreien dieser Quadrate ist.}

\SecKey{21-s30}§. 30. Wir wollen von diesen Gliedern zunächst nur diejenigen entwickeln, in denen die Ecken \(A\), \(B\), \(C\) des einen Tetraeders mit den Ecken \(F\), \(G\), \(H\) des anderen verbunden sind, die Ecken \(D\) und \(I\) aber nicht vorkommen, und wollen dieses Aggregat von Gliedern mit \(ABCFGH\) bezeichnen. Mit Weglassung der Glieder, welche \(D\) und \(I\) enthalten, reducirt sich aber
\[\begin{aligned} 16.\underline{DAB\cdot IGH}&\text{ auf }ABGH=AG^{2}\cdot BH^{2}-AH^{2}\cdot BG^{2}, \\ 2.\underline{DC\cdot IF}&\text{ auf }-CF^{2}, \\ 16.\underline{DAB\cdot IHF}&\text{ auf }ABHF=AH^{2}\cdot BF^{2}-AF^{2}\cdot BH^{2}, \\ 2.\underline{DC\cdot IG}&\text{ auf }-CG^{2}, \\ 16.\underline{DAB\cdot IFG}&\text{ auf }ABFG=AF^{2}\cdot BG^{2}-AG^{2}\cdot BF^{2}, \\ 2.\underline{DC\cdot IH}&\text{ auf }-CH^{2}. \end{aligned}\]

Hiermit wird
\[\begin{aligned} ABCFGH&=(AH^{2}\cdot BG^{2}-AG^{2}\cdot BH^{2})\cdot CF^{2} \\ &+(AF^{2}\cdot BH^{2}-AH^{2}\cdot BF^{2})\cdot CG^{2} \\ &+(AG^{2}\cdot BF^{2}-AF^{2}\cdot BG^{2})\cdot CH^{2}. \end{aligned} \tag{\(\eta\)}\]

Es ist demnach
\[288.ABCD\cdot FGHI=ABCFGH+\ldots,\]
worin unter \(+\ldots\) das Aggregat aller übrigen Verbindungen eines Dreiecks des Tetraeders \(ABCD\) mit einem Dreieck des anderen \(FGHI\) zu verstehen ist. Man kann daher schreiben, indem man die einzelnen Verbindungen durch verticale Striche sondert, und wenn man die drei Ecken jedes Dreiecks in solcher Folge schreibt, \NFolio{MB4}{694}dass für jedes der beiden Tetraeder die dadurch ausgedrückten Sinne seiner vier Dreiecke übereinstimmen, und man somit jedes der Dreiecke
\[ABC,\quad BDC,\quad CDA,\quad DBA\]
mit jedem der Dreiecke
\[FGH,\quad GIH,\quad HIF,\quad IGF\]
verbindet:
\[\begin{gathered} 288.ABCD\cdot FGHI \\ =ABCFGH|ABCGIH|ABCHIF|ABCIGF|BDCFGH|BDCGIH|\ldots \end{gathered}\]

Um die Vorzeichen dieser Verbindungen zu bestimmen, erwäge man, dass auf gleiche Weise
\[288.ABCD\cdot GIHF=ABCGIH+\ldots,\]
und
\[288.BDCA\cdot FGHI=BDCFGH+\ldots\]
sein muss. Es ist aber das Tetraeder
\[GIHF=-FGIH=+FGHI,\]
und das Tetraeder
\[BDCA=-ABDC=+ABCD.\]

In der Gleichung, welche den Werth von \(288.ABCD\cdot FGHI\) durch Dreiecksverbindungen darstellen soll, hat man daher die Glieder \(ABCGIH\) und \(BDCFGH\) mit demselben Zeichen, wie das Glied \(ABCFGH\) zu nehmen; und, wie man leicht ersieht, gilt dasselbe von den übrigen Gliedern jener Gleichung, die man daher, ähnlicherweise wie das projective Product zweier Dreiecke, folgendergestalt symbolisch ausdrücken kann:
\[\begin{gathered} 288\cdot ABCD\cdot FGHI \\ =(ABC+BDC+CDA+DBA)(FGH+GIH+HIF+IGF). \end{gathered} \tag{\(\vartheta\)}\]

Es bleibt alsdann noch übrig, die rechte Seite dieser Gleichung durch gewöhnliche Multiplication in ihre 16 Glieder \(ABCFGH\), \(ABCGIH\), \(\ldots\), \(DBAIGF\) zu entwickeln, für das erste derselben seinen durch \((\eta)\) geradezu bestimmten Werth, und für jedes der übrigen seinen aus \((\eta)\) durch gehörige Vertauschung der Buchstaben entspringenden Werth zu setzen.

\Sp{Zusatz}. Die Function \(ABCFGH\) hat folgende Eigenschaften. Durch Vertauschung der zwei Ternionen \(ABC\) und \(FGH\), ohne die cyklische Folge weder der einen noch der anderen zu ändern, \NFolio{MB4}{695}bleibt sie auch ihrem Zeichen nach ungeändert. Dagegen ändert sie ihr Zeichen, wenn auch nicht ihre Grösse, sobald man die cyklische Folge entweder der einen oder der anderen Ternion in die entgegengesetzte verwandelt.

\SecKey{21-s31}§. 31. Lässt man die Ecken des Tetraeders \(FGHI\) resp. mit den Ecken des Tetraeders \(ABCD\) coincidiren, so ergiebt die Entwickelung der Formel \((\vartheta)\) den Werth des \Sp{Quadrats des Tetraeders} \(ABCD\), \Sp{ausgedrückt durch die Kanten} desselben. Es wird nämlich
\[\begin{gathered} 288\cdot ABCD^{2} \\ =(ABC+BDC+CDA+DBA)(ABC+BDC+CDA+DBA) \\ =ABCABC+BDCBDC+CDACDA+DBADBA \\ +2ABCBDC+2ABCCDA+2ABCDBA \\ +2BDCCDA+2BDCDBA+2CDADBA. \end{gathered}\]

Man setze die Kanten des Tetraeders
\[\begin{aligned} DA&=a, & DB&=b, & DC&=c, \\ BC&=a', & CA&=b', & AB&=c', \end{aligned}\]
so kommt bei der Entwickelung der Functionen \(ABCABC\), \(\ldots\) nach \((\eta)\)
\[\begin{aligned} ABCABC&=-2AB^{2}\cdot BC^{2}\cdot CA^{2}=-2a'^{2}b'^{2}c'^{2}, \\ BDCBDC&=-2BC^{2}\cdot DB^{2}\cdot DC^{2}=-2a'^{2}b^{2}c^{2}, \\ CDACDA&=-2DA^{2}\cdot CA^{2}\cdot DC^{2}=-2a^{2}b'^{2}c^{2}, \\ DABDAB&=-2DA^{2}\cdot DB^{2}\cdot AB^{2}=-2a^{2}b^{2}c'^{2}, \\ 2ABCBDC&=2BC^{2}(DB^{2}\cdot CA^{2}+AB^{2}\cdot DC^{2}-DA^{2}\cdot BC^{2}) \\ &=2a'^{2}(b^{2}b'^{2}+c^{2}c'^{2}-a^{2}a'^{2}), \\ 2ABCCDA&=2CA^{2}(AB^{2}\cdot DC^{2}+DA^{2}\cdot BC^{2}-DB^{2}\cdot CA^{2}) \\ &=2b'^{2}(c^{2}c'^{2}+a^{2}a'^{2}-b^{2}b'^{2}), \\ 2ABCDBA&=2BA^{2}(DA^{2}\cdot BC^{2}+DB^{2}\cdot CA^{2}-DC^{2}\cdot AB^{2}) \\ &=2c'^{2}(a^{2}a'^{2}+b^{2}b'^{2}-c^{2}c'^{2}), \\ 2BDCCDA&=2DC^{2}(DA^{2}\cdot BC^{2}+DB^{2}\cdot CA^{2}-DC^{2}\cdot AB^{2}) \\ &=2c^{2}(a^{2}a'^{2}+b^{2}b'^{2}-c^{2}c'^{2}), \\ 2BDCDBA&=2DB^{2}(DC^{2}\cdot AB^{2}+DA^{2}\cdot BC^{2}-DB^{2}\cdot CA^{2}) \\ &=2b^{2}(c^{2}c'^{2}+a^{2}a'^{2}-b^{2}b'^{2}), \\ 2CDADBA&=2DA^{2}(DB^{2}\cdot CA^{2}+DC^{2}\cdot AB^{2}-DA^{2}\cdot BC^{2}) \\ &=2a^{2}(b^{2}b'^{2}+c^{2}c'^{2}-a^{2}a'^{2}). \end{aligned}\]

\NFolio{MB4}{696}Durch Addition dieser Gleichungen ergiebt sich
\[\begin{gathered} 144\cdot ABCD^{2} \\ \begin{aligned} &=-a'^{2}b'^{2}c'^{2}-a'^{2}b^{2}c^{2}-a^{2}b'^{2}c^{2}-a^{2}b^{2}c'^{2} \\ &+(a^{2}+a'^{2})(b^{2}b'^{2}+c^{2}c'^{2}-a^{2}a'^{2}) \\ &+(b^{2}+b'^{2})(c^{2}c'^{2}+a^{2}a'^{2}-b^{2}b'^{2}) \\ &+(c^{2}+c'^{2})(a^{2}a'^{2}+b^{2}b'^{2}-c^{2}c'^{2}), \end{aligned} \end{gathered}\]
oder
\[\begin{gathered} 144\cdot ABCD^{2} \\ \begin{aligned} &=a^{2}a'^{2}(b^{2}+b'^{2}+c^{2}+c'^{2}-a^{2}-a'^{2}) \\ &+b^{2}b'^{2}(c^{2}+c'^{2}+a^{2}+a'^{2}-b^{2}-b'^{2}) \\ &+c^{2}c'^{2}(a^{2}+a'^{2}+b^{2}+b'^{2}-c^{2}-c'^{2}) \\ &-a'^{2}b'^{2}c'^{2}-a'^{2}b^{2}c^{2}-a^{2}b'^{2}c^{2}-a^{2}b^{2}c'^{2}, \end{aligned} \end{gathered}\]
eine Gleichung, mit welcher die von \Sp{Carnot} in seiner \emph{Geometrie der Stellung} Bd. II. S. 263 gegebene, wie gehörig, übereinstimmt.

\SecKey{21-s32}§. 32. Auf Grund der Entwickelungen der \Go{or-21-s29}{§§. 29} und \Go{or-21-s30}{30}, welche das Product zweier Tetraeder zu bestimmen lehren, lässt sich nun leicht die \Sp{Multiplication eines Tetraeders} \(ABCD\) \Sp{in ein trigonales Polyeder} ausführen. Sei \(GH\) eine Kante des Polyeders und \(FGH\), \(HGI\) die in \(GH\) an einander stossenden Flächen desselben. Von einem beliebigen Punkte \(N\) ziehe man nach allen Ecken des Polyeders Linien, so ist das gesuchte Product
\[ABCD\cdot(\ldots+NFGH+NHGI+\ldots),\]
also, wenn \(ABCD=T\), das Polyeder \(=P\) gesetzt wird,
\[\begin{gathered} 288\cdot T\cdot P= \\ \ldots+288\cdot ABCD\cdot NFGH+288\cdot ABCD\cdot NHGI+\ldots \\ =(ABC+BDC+CDA+DBA)\cdot\left\{\begin{matrix} \hdotsfor{1} \\ +FGH+NHG+NFH+NGF \\ +HGI+NIG+NHI+NGH \\ \hdotsfor{1} \end{matrix}\right\}. \end{gathered}\]

Im zweiten Factor dieses Products kann man aber alle Dreiecke weglassen, welche \(N\) zu der einen Ecke haben. Denn es ist z. B.
\[ABC(NHG+NGH)=ABCNHG+ABCNGH=0,\]
weil von diesen zwei Functionen \(AB\ldots G\) und \(AB\ldots H\) die zweite aus der ersten entsteht, wenn man die cyklische Folge der Ternion \(NHG\) der ersten Function in die entgegengesetzte \(NGH\) verwandelt (\Go{or-21-s30}{§. 30}, Zus.). Eben so ist auch
\[BDC(NHG+NGH)=0\] \NFolio{MB4}{697}u. s. w. Auf gleiche Art wird ferner das Glied \(NFH\) des zweiten Factors des Products wegfallen, weil, wenn an die Kante \(FH\) des Polyeders nächst dem Dreiecke \(FGH\) noch das Dreieck \(FHK\) grenzt, wegen dieses letzteren im Ausdruck des Inhalts des Polyeders noch das Tetraeder \(NFHK\), und dieses Tetraeders wegen im zweiten Factor des besagten Products noch das Glied \(NHF\) vorkommen muss, u. s. w.

Hiermit aber reducirt sich der Werth des Products auf
\[\begin{gathered} 288\cdot T\cdot P= \\ (ABC+BDC+CDA+DBA)(\ldots+FGH+HGI+FHK+\ldots), \end{gathered}\]
welches nach \Go{or-21-s30}{§. 30} weiter entwickelt werden kann.

Analogerweise kann man endlich auch das \Sp{Product zweier Trigonalpolyeder} \(P\) und \(Q\) überhaupt ausdrücken. Es ist nämlich
\[288\cdot P\cdot Q=\Sigma\Sic{117} MABC\cdot\Sigma NFGH,\]
worin für \(ABC\) nach und nach alle Grenzdreiecke von \(P\), für \(FGH\) nach und nach alle Grenzdreiecke von \(Q\) zu nehmen sind, \(M\) und \(N\) aber zwei beliebige Punkte vorstellen, auf welche die Ecken resp. von \(P\) und von \(Q\) bezogen werden. Es ist daher, wenn \(P\) von den Dreiecken \(\ldots\), \(ABC\), \(CBD\), \(ACE\), \(\ldots\) und \(Q\) von den Dreiecken \(\ldots\), \(FGH\), \(HGI\), \(FHK\), \(\ldots\) begrenzt wird:
\[\begin{gathered} 288\cdot P\cdot Q \\ =(\cdots+ABC+CBD+ACE+\cdots)(\cdots+FGH+HGI+FHK+\cdots). \end{gathered}\]

Ist \(Q\) mit \(P\) identisch, so erhält man hieraus
\[\begin{gathered} 288\cdot P^{2}=(\cdots+ABC+CBD+ACE+\cdots)^{2} \\ =\cdots+ABCABC+CBDCBD+\cdots+2ABCCBD+2ABCACE+\cdots, \end{gathered}\]
also bei der Entwickelung dieser Functionen nach \Go{or-21-s30}{§. 30} das \Sp{Quadrat des Inhalts eines Trigonalpolyeders}, ausgedrückt durch die Kanten desselben.

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{22}{Von Curt Reinhardt}
\UnitStart{22}{No. 22}{22. Entstehung der Schriften, von C. Reinhardt}
\Source{\emph{Gesammelte Werke}~IV (1887), pp.~699--728}
\PaperTitle{\NFolio{MB4}{699}III. Ueber die Entstehungszeit und den Zusammenhang der wichtigsten Schriften und Abhandlungen von Möbius}
\Center{[von Dr. \Sp{Curt Reinhardt}].}
\NFolio{MB4}{701}Die Manuscripte, aus denen \Sp{Möbius' wissenschaftlicher Nachlass} besteht, befanden sich bis vor wenigen Jahren im Besitz seiner Söhne, der Herren Prof. Dr. \Sp{Theodor Möbius} in Kiel und Oberschulrath Dr. \Sp{Paul Möbius} in Gotha, welche dieselben mit dankenswerther Bereitwilligkeit für die Herausgabe der gesammelten Werke ihres Vaters zur Verfügung gestellt haben. Geordnet und katalogisirt werden die Manuscripte im Archiv der Universitätssternwarte zu Leipzig dauernde Verwahrung finden und in Verbindung mit dieser Ausgabe von \Sp{Möbius}' gesammelten Werken eine wichtige Quelle für den Geschichtsschreiber der Mathematik des 19. Jahrhunderts bilden.

Bei der Sichtung der Manuscripte wurde in erster Linie der Zweck verfolgt, eine solche Ordnung derselben herzustellen, dass es möglich werde, von der gesammten wissenschaftlichen Thätigkeit \Sp{Möbius}' ein klares Bild zu gewinnen. Der im Allgemeinen wohl erhaltene Zustand des handschriftlichen Nachlasses wie auch seine Vollständigkeit liessen diesen Zweck als erreichbar erscheinen. Ist \Sp{Möbius} selbst schon, seinem ganzen Wesen entsprechend, darauf bedacht gewesen, seine Concepte sorgfältig aufzubewahren, so haben auch nach seinem Tode seine Söhne in pietätvoller Erinnerung an das der Wissenschaft geweihte Schaffen des Vaters dafür gesorgt, dass kein Blatt, welches die Schriftzüge des Vaters trägt, der Vernichtung anheimfiel.

Die ältesten der vorhandenen Manuscripte stammen aus \Sp{Möbius}' Schülerzeit in Pforta (1803--1809). Sie haben für uns nur insoweit Interesse, als aus ihnen hervorgeht, wie er der Mathematik schon in dieser Periode seines Studiums seine Neigung zuwendete. Scripta, Elegieen, Commentationes, wie sie der Unterricht auf einer Fürstenschule zeitigte, wechseln in diesen Diarien ab mit mathematischen Aufgaben, namentlich aus der analytischen Theorie der Kegelschnitte, wobei ihm \Sp{Wolf's} Anfangsgründe der Mathematik zum Führer dienten.

\NFolio{MB4}{702}In welcher Weise und in welchem Umfange \Sp{Möbius} in Leipzig bei \Sp{Moritz v. Prasse} und \Sp{Mollweide} seine Studien betrieben, lässt sich aus dem Nachlass nicht ermitteln. Als er im Mai des Jahres 1813 nach Beendigung seiner Studien in Leipzig nach Naumburg zur Mutter zurückkehrte, wurden seine Koffer von plündernden französischen Soldaten erbrochen und ihres Inhalts beraubt. Wie in einigen im Nachlass aufgefundenen Concepten von Briefen an \Sp{Mollweide} und \Sp{Prasse} zu lesen ist, gingen dabei seine sämmtlichen Bücher und Manuscripte verloren.

Der eigentliche wissenschaftliche Nachlass enthält \Sp{Möbius}' handschriftliche Aufzeichnungen vom Jahre 1813 an, als er sich behufs Vollendung seiner Studien zu \Sp{Gauss} nach Göttingen begab. Diese Manuscripte sind in 7\Sic{118} Abtheilungen von verschiedenem Umfang eingeordnet worden, welche enthalten:

A. 11 wissenschaftliche Tagebücher aus den Jahren 1818--1865, bezeichnet mit \(\mathrm{D}_{1}\), \(\mathrm{D}_{2}\), \(\ldots\) \(\mathrm{D}_{11}\)\Fn{Diese mit D bezeichneten Bändchen wurden schon in den Vorbemerkungen zu den Mittheilungen aus dem Nachlass im 2. Bande der Werke erwähnt.},

B. die Entwürfe und Concepte derjenigen Publicationen \Sp{Möbius}', welche in den gesammelten Werken Aufnahme gefunden haben,

C. die Hefte zu den Vorlesungen aus den Gebieten der Mathematik, Astronomie und Mechanik,

D. handschriftliche Aufzeichnungen über astronomische Beobachtungen und Kalendermanuscripte,

E. Commentare zu wichtigeren Werken der mathematischen Litteratur,

F. Amtliches und Biographisches,

G. eine Sammlung von Briefen von und an \Sp{Möbius},

H. Verschiedenes.

Die Mehrzahl der in Abtheilung G vorhandenen an \Sp{Möbius} gerichteten Briefe war schon vor längerer Zeit der Universitätssternwarte zur Aufbewahrung übergeben worden. Die Erwägung, dass der Werth dieser Briefe sich wesentlich erhöhen müsse, wenn damit auch \Sp{Möbius}' eigenhändige Antwortschreiben vereinigt würden, bestimmte mich diese letzteren in Originalen oder in Abschriften, soweit es noch möglich war, zur Stelle zu schaffen. Es ist dies in der That in vielen Fällen gelungen\Fn{Für die bereitwillige Ueberlassung der Briefe \Sp{Möbius}' an \Sp{Ernst Apelt}, \Sp{Baltzer}, \Sp{Gauss}, \Sp{Gerling}, \Sp{Grassmann}, \Sp{W. Weber} drängt es mich, den Herren Prof. \Sp{Apelt} in Weimar, Prof. \Sp{Baltzer}, Prof. \Sp{Schering}, Prof. \Sp{E. Hess}, Dr. \Sp{H. Grassmann} in Halle, Prof. \Sp{W. Weber} auch hier meinen ganz besonderen Dank auszusprechen. --- Leider sind die Briefe an den Freiherrn \Sp{v. Lindenau}, \Sp{Möbius}' Freund und Gönner, dem er oft und ausführlich über seine Arbeiten Bericht erstattete, nicht zu erlangen gewesen.}. Vereinzelt ist es auch vorgekommen, \NFolio{MB4}{703}dass aus den Manuscripten Concepte von \Sp{Möbius}'schen Briefen ausgesondert und in die Briefsammlung eingereiht werden konnten.

Was sich, abgesehen von den Briefen, nicht in den Abtheilungen A bis F unterbringen liess --- \Sp{Möbius} pflegte am Arbeitstische ausser der Schiefertafel jedes ihm gerade zur Hand liegende leere Blatt, Quittungen, Formulare, Briefumschläge u. s. w. für seine Rechnungen und Textentwürfe zu benutzen, deren Zugehörigkeit zu einem bestimmten Manuscript sich nicht immer ermitteln liess ---, ist in Abtheilung H gesammelt worden.

Bei der Durchforschung des handschriftlichen Nachlasses eines jeden für die Entwickelung der Wissenschaft bedeutenden Autors erregt zunächst die Frage das meiste Interesse, ob es gelingen werde, unter seinen Papieren noch nicht veröffentlichte Manuscripte aufzufinden. Die in \Sp{Möbius}' Nachlass gemachten Funde sind im II. und IV. Bande der Werke bekannt gegeben worden. Obwohl die Formvollendung, in der \Sp{Möbius} seine Abhandlungen in die Oeffentlichkeit hinausgehen zu lassen pflegte, bei jenen Mittheilungen aus dem Nachlass noch lange nicht erreicht war, schien doch ihr Abdruck in den gesammelten Werken geboten, weil sie geeignet sind, das Bild der wissenschaftlichen Thätigkeit \Sp{Möbius}' wesentlich zu vervollständigen und er selbst ihre Veröffentlichung, wie bei mehreren nachgewiesen werden kann, vorbereitet hatte. Ausser diesen fanden sich keine Manuscripte, deren Form und Inhalt eine Publication gerechtfertigt hätte.

Nachdem die Bedeutung von \Sp{Möbius}' Leistungen für die Entwickelung der Mathematik im 19. Jahrhundert schon von berufener Seite im ersten Bande gekennzeichnet worden ist, kann die Aufgabe dieses Berichtes nur die sein, sich mit historischen Fragen über die Zeit der Entstehung und den Zusammenhang der in den gesammelten Werken vereinigten Schriften und Abhandlungen zu beschäftigen, wobei allerdings die den einzelnen Mittheilungen aus dem Nachlass beigegebenen Vorbemerkungen einen Theil des hierher gehörigen Materials schon vorweg genommen haben. Einige für die Geschichte der Mathematik wichtige Punkte sollen im Folgenden besonders eingehend besprochen werden.

Im Jahre 1813 ging \Sp{Möbius} nach Beendigung seiner Studien in Leipzig nach Göttingen, mit der Absicht, wie er an \Sp{Mollweide} schreibt, sich bei \Sp{Gauss} in der theoretischen Astronomie zu vervollkommnen. \NFolio{MB4}{704}Davon handeln denn auch in der Hauptsache die beiden umfangreichen Manuscripte, welche mit Sicherheit als aus der Göttinger Zeit herrührend erkannt werden können. Es sind dies ein mit »\Sp{Quodlibet Mathematicum, Gottingae 1813}« überschriebenes Tagebuch und ein Heft, welches \Sp{Möbius} im Wintersemester 1813/14 nach \Sp{Gauss}' Vorlesungen über praktische Astronomie geführt hat und das im Wesentlichen die Theorie der Interpolation enthält. Im Auftrage von \Sp{Gauss} beschäftigte er sich ferner mit ausgedehnten Rechnungen über die Pallas und Juno, deren Resultate im 28. Band von \Sp{Zach's} \emph{Monatlicher Correspondenz} Aufnahme fanden. Mehr jedoch als alles Andere förderten \Sp{Möbius}' mathematische Bildung, wie er in dem Gratulationsschreiben zu \Sp{Gauss}' fünfzigjährigem Doctorjubiläum selbst angiebt, die mündlichen Belehrungen, die ihm von seinem hochverehrten Lehrer zu Theil wurden. Dieser ist es auch, der ihm zu mehreren seiner schriftstellerischen Erstlingsleistungen das Thema gegeben. Das mathemathische\Sic{119} Specimen, welches \Sp{Möbius} als Empfänger des Kregel'schen Stipendiums zu liefern hatte, und das den Titel führt »\emph{De computandis occultationibus fixarum per planetas}«, (W. Bd. IV. pag. 343--379) ist zwar erst im Jahre 1814 in Halle, allein auf eine directe persönliche Anregung von \Sp{Gauss} hin entstanden. Die erste deutsch geschriebene Bearbeitung dieses Gegenstandes sandte \Sp{Möbius} am 29. December 1814 an \Sp{Gauss} mit dem Wunsche, noch vor der letzten Handanlegung von ihm nach seinem Versprechen einige Mittheilungen und Belehrungen über seine Arbeit zu erhalten. \Sp{Gauss} erfüllte diese Bitte, und mit Benutzung seiner Bemerkungen über Bedeckungsrechnungen erschien jene Abhandlung in der ersten Hälfte des Septembers des Jahres 1815 in der Form, wie sie im 4. Bande der gesammelten Werke wieder abgedruckt worden ist.

Eben dieselbe wurde \Sp{Möbius} auch die Veranlassung zu seiner Habilitationsschrift, die er bereits im Frühjahr 1815 veröffentlichte. Die biquadratische, in trigonometrische Form gekleidete Gleichung, auf welcher die Lösung des Problems der Sternbedeckungen durch Planeten beruht (Werke Band IV, »\emph{De computandis occultationibus} etc.« \Go{or-4-s10}{§. 10}), gab ihm Veranlassung zu allgemeinen Untersuchungen über trigonometrische Gleichungen, als deren Frucht die Abhandlung »\emph{De peculiaribus quibusdam aequationum trigonometricarum affectionibus disquisitio analytica}« (W. Bd. IV, pag. 387--415) anzusehen ist. Die Abfassung derselben fällt also gleichfalls in das Jahr 1814, als \Sp{Möbius} in Halle am Pädagogium die Stellung eines Lehrers der Mathematik und Physik bekleidete.

Noch älteren Ursprungs, als diese beiden eben besprochenen Schriften, ist die Abhandlung »\emph{De minima variatione azimuthi stellarum \NFolio{MB4}{705}circulos parallelos uniformiter describentium commentatio}« (W. Bd. IV, pag. 417--434), mit welcher \Sp{Möbius} am 1. Mai 1816 die ausserordentliche Professur der Astronomie in Leipzig antrat. Bereits auf den ersten Blättern des oben erwähnten aus dem Jahre 1813 stammenden Göttinger Tagebuchs »\Sp{Quodlibet Mathematicum}« finden sich Untersuchungen »über die schnellste und langsamste Aenderung des Azimuths«; und es geht aus diesem Manuscript unzweifelhaft hervor, dass eine Anregung von \Sp{Gauss} ihn zur Abfassung jener Abhandlung veranlasst hat.

Das genannte Tagebuch enthält ferner im Anschluss an eine Notiz über die independente Umkehrung der Reihen von \Sp{Gauss} schon klar ausgesprochen das Problem, dessen Lösung \Sp{Möbius} in dem Aufsatz »\emph{Ueber eine besondere Art der Umkehrung der Reihen}« im 9. Bande von \Sp{Crelle's} Journal (Werke Bd. IV, pag. 589--612) erst im Jahre 1831 gegeben hat.

So wurzelt \Sp{Möbius}' wissenschaftliche Thätigkeit zunächst allseitig in den Anregungen, die von \Sp{Gauss} ihm zu Theil wurden. Dieser ist es auch gewesen, der in \Sp{Möbius} die höhere mathematische Begabung erkannt hatte, und seinem Schüler den Eintritt in die academische Laufbahn erwirkte, in der allein seine schöpferische Kraft sich frei entwickeln konnte. Gleich bei der Meldung von \Sp{Prasse's} Tode forderte \Sp{Gauss} seinen jugendlichen Freund auf, sich um die erledigte Professur der Mathematik in Leipzig zu bewerben. Allein hierbei war \Sp{Mollweide} ihm schon zuvorgekommen, und so vermochte er auf \Sp{Gauss}' Empfehlungen gestützt nur die ausserordentliche Professur der Astronomie und die Observatorstelle in Leipzig zu erringen. Den von \Sp{Gauss} ausgehenden Empfehlungen hatte \Sp{Möbius} späterhin noch mehrfache Aufbesserungen seiner Stellung zu verdanken. Auch seine Ernennung zum correspondirenden Mitglied der Göttinger Gesellschaft der Wissenschaften ist auf \Sp{Gauss}' Antrag ausgesprochen worden. \Sp{Möbius} hat seinerseits nie aufgehört, seinen allverehrten Lehrer, den er in einem Briefe an \Sp{Gerling} mit dem schönen Beinamen ὁ πάνυ ehrt, für seinen Unterricht sowohl wie für das ihm auch später stets bewiesene Wohlwollen herzlich dankbar zu sein und hat nie verfehlt ihm, dessen Schüler er sich oft und gern zu nennen pflegte, als sichtbare Zeichen seiner Dankbarkeit regelmässig die Früchte seines Geistes mit dem Ausdruck tiefempfundener Hochachtung und Verehrung zu übersenden. Die in dem Nachlass in Abschrift vorhandenen Briefe an \Sp{Gauss} geben ein wohlthuendes Zeugniss von der Liebe des grossen Schülers zu dem noch grösseren Meister.

Und doch kann man \Sp{Möbius} nicht im eigentlichen Sinne als Schüler von \Sp{Gauss} bezeichnen. Wohl zehrte \Sp{Möbius}, wie gezeigt worden ist, in den ersten Jahren seiner Selbständigkeit noch von \NFolio{MB4}{706}seinen Göttinger Studien, allein seine Originalität liess es nicht dazu kommen, dass in ihm Gaussische Ideen sich in dem Maasse weiter entwickelten, dass sie für die Richtung seiner Forschungen bestimmend geworden wären. \Sp{Möbius} wendete sich vielmehr bei Beginn seines selbständigen Schaffens sofort der Geometrie zu.

Es ist bemerkenswerth, dass der Gegenstand, welchen er bei seinen ersten rein geometrischen Forschungen im Auge hatte, nicht weit verschieden ist von dem, welchen seine letzten Publicationen über die Bestimmung des Inhalts von Polygonen und Polyedern behandeln. Während des Jahres 1816 sehen wir \Sp{Möbius} mit der Lösung des Problems beschäftigt, aus den Seiten eines einem Kreise eingeschriebenen oder umgeschriebenen Polygons den Radius des Kreises und die Fläche des Vielecks zu berechnen. Hierbei zieht er von Anfang an auch die Vielecke mit in die Betrachtung herein, deren Perimeter sich selbst durchschneiden, und wir finden schon in Manuscripten aus dem Jahre 1816 die allgemeine Definition des Inhalts eines solchen aussergewöhnlichen Polygons vollkommen eben so ausgesprochen, wie \Sp{Möbius} sie zum ersten Male in seinem barycentrischen Calcul \GoV{I}{or-1.2-s165}{§. 165} Anm. aufstellte. Die wesentlichen Resultate des im Jahre 1828 im 3. Bande von \Sp{Crelle's} Journal veröffentlichten Aufsatzes über »\emph{Vielecke im Kreise}« (W. Bd. I, pag. 405--428) hatte \Sp{Möbius} schon im Jahre 1816 gefunden und die im 2. Bande des genannten Journals gestellte Aufgabe war somit für ihn nicht, wie man aus einer Bemerkung \Sp{Crelle's} (W. Bd. I, pag. 407) schliessen muss, die erste Veranlassung, sondern nur der äussere Anstoss, seine aus früheren Jahren stammenden Untersuchungen zum Zweck der Veröffentlichung zu bearbeiten.

Obgleich \Sp{Möbius} bereits im Frühling 1816 zum Observator ernannt worden war, sah er sich doch ausser Stande, sofort als praktischer Astronom zu wirken. Erst 1821 war der nothwendige Umbau der Sternwarte vollendet. Diese Zeit unfreiwilliger Musse war aber von massgebender Bedeutung für seine mathematischen Studien; denn es fällt in diese Periode die allmähliche Ausbildung der sämmtlichen grundlegenden Ideen, die schliesslich zur Abfassung des »\emph{Barycentrischen Calculs}« (W. Bd. I, pag. 1--388) führten.

Bezüglich der Zeit der Entstehung dieses Hauptwerkes von \Sp{Möbius}, das erst im Jahre 1827 im Druck erschien, konnte man bisher nur nach dem geometrischen Anhang (W. Bd. I, pag. 389--398) zu dem 1823 veröffentlichten Schriftchen »\emph{Beobachtungen auf der Königlichen Universitätssternwarte zu Leipzig}« (W. Bd. IV, pag. 441--476) vermuthen, dass \Sp{Möbius} in jenem Jahre bereits seine barycentrische Methode \NFolio{MB4}{707}gefunden gehabt habe und mit der Betrachtung der Lehre von den Verwandtschaften der Figuren beschäftigt gewesen sei. Aus dem Nachlass lässt sich hierüber Genaueres berichten. Die einigermassen befremdliche Anfügung rein geometrischer Aufgaben an eine Schrift astronomischen Inhalts hatte, wie \Sp{Möbius} in einem noch vorhandenen, aber nicht gedruckten Entwurf sagt, darin ihren Grund, dass er öffentlich zeigen wollte, wie er die geschäftsfreie Zeit während des Umbaues der Sternwarte für die Wissenschaft nicht ungenützt habe verstreichen lassen. Er berichtet, dass er sich \Sp{schon in den ersten Jahren seines Leipziger Aufenthalts} damit beschäftigt habe, den durch die Mechanik erzeugten Begriff des Schwerpunkts aus einem rein mathematischen Gesichtspunkt aufzufassen und ihn dadurch in das Gebiet der Mathematik, speciell in das der Geometrie zu verpflanzen. Von diesen Versuchen ist nichts anderes mehr vorhanden, als einige durch das Alter ziemlich mürbe gewordene Blätter, welche allem Anscheine nach \Sp{Möbius}' erste Ideen von der geometrischen Verwerthung des Begriffs vom Schwerpunkt wiedergeben und gerade deshalb wohl von ihrem Verfasser der Aufbewahrung werth befunden wurden. Eine solche pietätvolle Behandlung jener Blätter, aus denen der barycentrische Algorithmus hervorgegangen, erscheint bei \Sp{Möbius} nicht unwahrscheinlich, --- hat er ja doch auch, wie an einer Stelle der Manuscripte zu lesen ist, »aus Dankbarkeit gegen die Mechanik«, deren Schwerpunktsbegriff ihm die erste Veranlassung zu seiner barycentrischen Methode gegeben, sich nicht entschliessen können, den von allen mechanischen Eigenschaften befreiten geometrischen Schwerpunkt mit \Sp{Carnot} und \Sp{L'Huilier} als Punkt der mittleren Entfernungen zu bezeichnen.

Die Ansicht, dass jene Blätter, deren Inhalt des historischen Interesses wegen im Folgenden wiedergegeben wird, aus der Zeit \Sp{vor} 1818 stammen, erhält eine feste Stütze durch den Umstand, dass \Sp{Möbius} in diesen Aufzeichnungen sich des Princips der Zeichen bei Strecken noch nicht bedient.

»Durch den Punkt \(Z\) (\Go{or-fig-MB4_707.1}{Fig. 1}) im Dreieck \(ABC\) seien nach den Spitzen desselben gerade Linien gezogen, welche die Seiten in \(A'\), \(B'\), \(C'\) treffen.

\Figs{\OneFig{MB4_707.1}{1}}
Es verhalte sich
\[BA':A'C=c:b. \tag{1}\]

\(B\) sei der Schwerpunkt eines Systems von \(b\) Punkten, \(C\) der Schwerpunkt eines Systems von \(c\) Punkten; so ist \(A'\) der gemeinschaftliche \NFolio{MB4}{708}Schwerpunkt beider Systeme, in welchem man sich \(b+c\) Punkte vereinigt vorstellen kann.

Es verhalte sich ferner
\[AB':B'C=c:a, \tag{2}\]
\(A\) sei ein \(a\)-facher Punkt, also \(B'\), der Schwerpunkt von \(A\) und \(C\), ein \((c+a)\)-facher. Der Schwerpunkt von \(A\), \(B\) und \(C\) muss daher sowohl in \(AA'\) als \(BB'\) liegen und ist demnach kein anderer als \(Z\). Es verhält sich also
\[AZ:A'Z=b+c:a, \tag{3}\]
\[BZ:B'Z=a+c:b. \tag{4}\]
Der Schwerpunkt von \(A\), \(B\), \(C\) muss aber auch in der Linie liegen, welche den Schwerpunkt von \(A\) und \(B\) mit \(C\) verbindet. Diese Linie muss durch \(Z\) gehen, ist daher \(CC'\), also \(C'\) der Schwerpunkt von \(A\) und \(B\). Mithin
\[BC':AC'=a:b, \tag{5}\]
\[CZ:C'Z=a+b:c. \tag{6}\]
Man ziehe \(B'C'\), welche \(AA'\) in \(A''\) schneidet, und betrachte das Dreieck \(ABB'\), wo \(A\) ein \(a\)-facher, \(B\) ein \(b\)-facher, und \(B'\) ein \((a+c)\)-facher Punkt ist. Der Schwerpunkt von \(A\), \(B\), \(B'\) liegt daher in \(AZ\) und \(B'C'\), ist also \(A''\), und da \(C'\) ein \((a+b)\)-facher, \(Z\) ein \((a+b+c)\)-facher Punkt ist, so verhält sich
\[AA'':ZA''=a+b+c:a, \tag{7}\]
\[C'A'':B'A''=a+c:a+b. \tag{8}\]
Aehnliche Proportionen entstehen durch Ziehung der Linien \(C'A'\) und \(A'B'\). Durch Elimination von \(a\), \(b\), \(c\) aus diesen Verhältnissen ergeben sich eine Menge [von Beziehungen] zwischen den Linien der Figur allein. Unter anderen ist die Linie \(AA'\) in harmonischer Proportion geschnitten. Denn es verhält sich:
\[AZ:A'Z=b+c:a,\]
folglich
\[AA':A'Z=a+b+c:a=AA'':A''Z.\text{«}\]

Dasselbe Verfahren wendet Möbius an, indem er den Satz beweist:

»Zieht man von \(C\) (\Go{or-fig-MB4_708.2}{Fig. 2}) nach den Punkten einer harmonisch getheilten Linie \(ADEB\) die Geraden \(CA\), \(CD\), \(CE\), \(CB\), so wird die Gerade \(AB'\) in \(D'\) und \(E'\) auch harmonisch getheilt. Man setze
\[AE:EB=b:a,\]
nehme \(A\) als \(a\)-fachen, \(B\) als \(b\)-fachen Punkt, so ist \(E\) der Schwerpunkt \NFolio{MB4}{709}von \(A\) und \(B\) und daher \((a+b)\)-fach. Nun verhält sich
\[AD:DE=AB:BE=a+b:a,\]
folglich ist \(D\) der \((2a+b)\)-fache Schwerpunkt zwischen dem \(a\)-fachen \(A\) und dem \((a+b)\)-fachen \(E\). Es verhalte sich ferner
\[CB':BB'=b:c,\]
\(C\) sei ein \(c\)-facher Punkt; so ist \(B'\) der Schwerpunkt von \(B\) und \(C\), \(E'\) der Schwerpunkt von \(A\), \(B\), \(C\), also
\[AE':B'E'=b+c:a.\]
Ferner zeigt sich leicht, dass \(D'\) der Schwerpunkt von \(A\), \(E\), \(C\) ist, also
\[AD':E'D'=a+b+c:a=AB':B'E',\]
q. e. d.«

\Figs{\OneFig{MB4_708.2}{2}}
Dies der Inhalt jener Blätter. Die Leichtigkeit, mit der sich auf diese Weise \Sp{Möbius} durch Zuhilfenahme des Schwerpunkts geometrische Sätze zu beweisen in den Stand gesetzt sah, bewog ihn nun für seine Untersuchungen einen Algorithmus zu ersinnen. Die Zeit der Erfindung desselben lässt sich aus den Manuscripten mit Sicherheit bestimmen. Unter den nachgelassenen Papieren hat sich noch das Concept des Briefes vorgefunden, durch welchen \Sp{Möbius} im Jahre 1827 sein Erstlingswerk dem Freiherrn \Sp{von Lindenau} zueignete. Er schreibt darin über seinen barycentrischen Calcul:

»Die ersten Ideen dazu bildeten sich bei mir in den Jahren 1818--1819, wo die Sternwarte noch nicht eingerichtet war, und ich daher mehr Zeit zu Nebenbeschäftigungen übrig hatte. Späterhin wurde diese Arbeit durch die astronomischen Amtsgeschäfte oft unterbrochen und konnte daher nur langsam fortrücken. Nur in den letzten Jahren, seit \Sp{Mollweide's} Tod, suchte ich mit Eifer das Werk seinem Ende zuzuführen, weil ich mir mit der Hoffnung schmeichelte, durch Darlegung dieses Beweises meiner etwaigen Fähigkeiten die erledigte Professur der Mathematik auf mich übertragen zu sehen.«

In welcher Weise nun \Sp{Möbius} von 1818 an seine barycentrische Methode allmählich ausbildete und zur Verwendung für analytisch-geometrische Untersuchungen geschickt machte, darüber lässt sich aus den Manuscripten ein klares Bild gewinnen. \Sp{Möbius} pflegte, wie schon erwähnt, bei seinen wissenschaftlichen Arbeiten zur vorläufigen Fixirung seiner Ideen und Rechnungen zunächst jedes leere Blatt, das ihm gerade zur Hand war, zu benutzen, dann aber die Resultate in erster zusammenhängender Bearbeitung alltäglich in ein Diarium einzutragen. Auf diese Weise sind von 1818 bis 1865 jene schon erwähnten elf Tagebücher \(\mathrm{D}_{1}\), \(\mathrm{D}_{2}\), \(\ldots\) \(\mathrm{D}_{11}\) entstanden, welche von dem Fortgang der Vorarbeiten zu allen grösseren und wichtigeren Werken und Abhandlungen Zeugniss ablegen. Von diesen \NFolio{MB4}{710}Tagebüchern handeln \(\mathrm{D}_{1}\) (274 Seiten) und \(\mathrm{D}_{2}\) (181 Seiten) lediglich vom barycentrischen Calcul. \(\mathrm{D}_{1}\) umfasst die Untersuchungen von 1818 bis 1821, \(\mathrm{D}_{2}\) diejenigen der Jahre 1822--1824. Das Diarium \(\mathrm{D}_{1}\) beginnt mit der Bestimmung der Lage eines Punktes auf einer Geraden gegen zwei Fundamentalpunkte und auf einer Ebene gegen drei Fundamentalpunkte durch barycentrische Coordinaten. Es wird sodann die Anwendbarkeit dieser neuen analytisch-geometrischen Methode auf die Hauptaufgaben über gerade Linien und Kegelschnitte gezeigt und ihr Zusammenhang mit der Methode der Parallelcoordinaten untersucht. Ferner finden sich in \(\mathrm{D}_{1}\) die Grundlagen für die Lehre von den Verwandtschaften ebener und räumlicher Figuren, insbesondere die Theorie der Affinität und Collineation, der Algorithmus der Doppelschnittsverhältnisse, die Theorie der geometrischen Netze, endlich auch die Erweiterung des barycentrischen Calculs auf räumliche Figuren und seine Anwendung auf die analytische Behandlung der Flächen zweiter Ordnung und der Raumcurven doppelter Krümmung. Man kann daher mit Recht behaupten, dass die neuen Ideen, welche \Sp{Möbius}' barycentrischem Calcul sein specifisches Gepräge aufdrücken, bereits im Jahre 1821 vollkommen ausgebildet vorhanden gewesen sind, und wird dieses Jahr für das eigentliche Geburtsjahr jenes Werkes zu halten haben. In der That trug sich \Sp{Möbius} damals schon mit dem Gedanken, seine neuen Methoden und Entdeckungen in Buchform zu veröffentlichen, wie aus einigen in \(\mathrm{D}_{1}\) vorkommenden Entwürfen für Vorrede und Einleitung zu erkennen ist. Die Vollendung des Umbaues der Sternwarte und die Inanspruchnahme durch die Pflichten des praktischen Astronomen hielten \Sp{Möbius} zunächst hiervon ab, und er begnügte sich damit, einzelne Partien seiner geometrischen Untersuchungen eingehender zu bearbeiten, wie aus dem Diarium \(\mathrm{D}_{2}\) zu ersehen ist. Besonderen Werth legte er dabei auf die Ausbildung der Lehre von den geometrischen Verwandtschaften, die er später selbst als das Hauptverdienst seines Werkes bezeichnete.

Während der Jahre 1825 und 1826 hat nun \Sp{Möbius} seine in \(\mathrm{D}_{1}\) und \(\mathrm{D}_{2}\) entwickelten Resultate systematisch geordnet, von welcher Bearbeitung nur wenige Blätter übrig geblieben sind. Eine zweite Ueberarbeitung machte das Werk druckfertig; sie ist bis auf einige Bogen und die von \Sp{Möbius} selbst sauber gezeichneten Figurentafeln jedenfalls dem Setzer zum Opfer gefallen. Im Anfang Februar des Jahres 1827 verliess der barycentrische Calcul die Presse.

Recensionen desselben erschienen in der \emph{Leipziger Literaturzeitung} (Jahrgang 1827 Nr. 219 und 220) von einem Ungenannten und in den \emph{Jahrbüchern für wissenschaftliche Kritik} (Jahrgang 1828 Nr. 21 \NFolio{MB4}{711}bis 24) von \Sp{Spehr}. Auch \Sp{Gauss} hatte \Sp{Möbius}, wie aus einem seiner Briefe zu ersehen ist, Hoffnung gemacht, dass er selbst eine Anzeige des neuen Werkes in den Göttinger Nachrichten besorgen werde. \Sp{Möbius} schreibt deshalb am 2. December 1827 an \Sp{Gauss}, als er erfahren, dass derselbe sich anerkennend über sein Buch geäussert habe:

»Insbesondere ist es nicht sowohl der barycentrische Calcul selbst, als vielmehr die Lehre von den Verwandtschaften, worüber ich Ihre Ansicht gern hören möchte, weil ich glaube, dass unter dem etwaigen Neuen, was das Buch enthält, die aus den Verwandtschaften fliessenden allgemeinen Sätze über die verschiedenartigen Relationen, die zwischen den Theilen einer Figur stattfinden können, am ehesten noch der Wissenschaft einigen Nutzen leisten möchten.«

\Sp{Gauss} hat seine Absicht nicht ausgeführt; erst im Jahre 1843 sprach er sich in einem Briefe an \Sp{Schumacher} (vgl. hierzu Werke Bd. I, pag. \Name{xii}) über die Bedeutung und den Werth des barycentrischen Algorithmus näher aus.

Erwähnt sei noch des historischen Interesses wegen die, wie es scheint, bisher unbekannt gebliebene Thatsache, dass einige Zeit vor \Sp{Möbius} schon F. A. \Sp{Förstemann}, Lehrer am Danziger Gymnasium, in seiner Inauguraldissertation »\emph{Theoriae punctorum centralium primae lineae, Halae} 1817« gleichfalls den Schwerpunktsbegriff zu geometrischen Untersuchungen verwendete\Fn{Das Eigenthümliche der Abhandlung \Sp{Förstemann's} ist die Auflösung folgender Aufgaben (in den Zeichen des barycentrischen Calculs ausgedrückt): \NPar Gegeben sind in Bezug auf die drei Fundamentalpunkte \(A'\), \(A''\), \(A'''\) die Punkte \(B'\), \(B''\), \(B'''\) und \(C\) durch ihre Ausdrücke \[\EqKey{or-eq-2594-1}B'\equiv\beta'A'+\beta''A''+\beta'''A''', \tag{1}\] \[\EqKey{or-eq-2594-2}B''\equiv\gamma'A'+\gamma''A''+\gamma'''A''', \tag{2}\] \[\EqKey{or-eq-2594-3}B'''\equiv\delta'A'+\delta''A''+\delta'''A''', \tag{3}\] \[\EqKey{or-eq-2594-4}C\equiv n'A'+n''A''+n'''A'''; \tag{4}\] gesucht wird der Ausdruck des Punktes \(C\), wenn man \(B'\), \(B''\), \(B'''\) als Fundamentalpunkte wählt, also \[\EqKey{or-eq-2594-5}C\equiv p'B'+p''B''+p'''B'''. \tag{5}\] \NPar Umgekehrt soll man aus \Go{or-eq-2594-1}{(1)}, \Go{or-eq-2594-2}{(2)}, \Go{or-eq-2594-3}{(3)} und \Go{or-eq-2594-5}{(5)} den Ausdruck \Go{or-eq-2594-4}{(4)} finden. Die Darstellung der Punkte im Raume als Centralpunkte von vier Fundamentalpunkten hat \Sp{Förstemann} unterlassen, obwohl er von der Möglichkeit derselben überzeugt war.}. Seine Schrift, von der \Sp{Möbius} im Jahre 1822 durch ein Referat von \Sp{Buzengeiger} in der Leipziger Literaturzeitung vom 22. Mai 1822 Kenntniss erhielt, steht jedoch, so nahe sie dem barycentrischen Calcul gekommen ist, diesem an Ausdehnung und Erfolg weit nach.

Nach Vollendung seines Hauptwerkes lag es eine Zeit lang in \Sp{Möbius}' Absicht, die geometrischen Hefte des im Jahre 1825 in Halle \NFolio{MB4}{712}verstorbenen Professors \Sp{Joh. Friedr. Pfaff}, mit dem er seit 1814 in freundschaftlichen Beziehungen gestanden hatte, zum Zwecke der Veröffentlichung zu bearbeiten. Da er jedoch hierbei seiner Neigung, fremde Ideen in eine neue, seiner Geistesrichtung angepasste Form zu kleiden nicht folgen konnte, so vermochte er der von ihm übernommenen Aufgabe vermuthlich nur geringe innere Neigung entgegenzubringen. Er liess diesen Plan unausgeführt und wendete bald wieder eigenen Untersuchungen sich zu.

Das zweite Hauptwerk von \Sp{Möbius}, das \emph{Lehrbuch der Statik}, (W. Bd. III, pag. 1--497) ist im Jahre 1837 erschienen, und man war deshalb der Ansicht, dass die ihm vorausgehenden Abhandlungen aus dem Gebiete der Statik \Sp{Möbius} veranlasst haben, eine umfassende Bearbeitung der Statik zu unternehmen. Der Nachlass zeigt indess, dass \Sp{Möbius} diesen Plan viel früher gefasst und vorbereitet hatte.

Nachdem der der Statik entnommene Begriff des Schwerpunktes ihm auf dem Gebiete der Geometrie so wesentliche Dienste geleistet hatte, mochte ihm dieser Erfolg die Anregung gegeben haben, das ganze Gebiet der Statik vom geometrischen Gesichtspunkte aus zu durchforschen. Und so beginnen schon am 1. November 1827, also nicht lange nach dem Erscheinen des barycentrischen Calculs, in dem Diarium \(\mathrm{D}_{3}\) (168 Seiten) die Untersuchungen aus der Statik mit der Betrachtung des Gleichgewichts zwischen vier Kräften in einer Ebene. Der Inhalt von \(\mathrm{D}_{3}\), welches Tagebuch am 30. August 1828 geschlossen wurde, deckt sich ziemlich genau mit dem Inhalt des 3., 5. und 6. Capitels vom ersten Theile der Statik. Insbesondere gehört dieser Periode von \Sp{Möbius}' statischen Untersuchungen die Entdeckung der besonderen Art von Reciprocität an, bei welcher jedem Punkte des Raumes eine durch ihn hindurchgehende Ebene und jeder Ebene ein in ihr liegender Punkt entspricht. Am 5. Februar 1828 fand nämlich \Sp{Möbius}, dass in Bezug auf ein beliebig gegebenes Kräftesystem alle Axen einer Ebene, für welche das Moment des Systems Null ist, durch einen bestimmten Punkt der Ebene gehen, den er den Nullpunkt der Ebene nannte (das heute sogenannte Nullsystem). Er erkannte sofort, dass die geometrischen Sätze, welche aus dieser Lehre von den Axen einer Ebene fliessen, sich auch rein geometrisch, unabhängig von statischen Begriffen, herleiten lassen. Diese Bemerkung wurde die Veranlassung zu der allerdings erst im Jahre 1833 erschienenen Abhandlung »\emph{Ueber eine besondere Art dualer Verhältnisse zwischen Figuren im Raume}« (W. Bd. I, pag. 489--515). Eine Folge dieser Betrachtungen über die Nullpunkte der Ebenen war ferner die am 11. Februar 1828 gemachte Entdeckung, dass sich zwei Tetraëder \NFolio{MB4}{713}construiren lassen, von denen ein jedes dem anderen zugleich um- und eingeschrieben ist, eine Entdeckung, die er bereits in demselben Jahre veröffentlichte (W. Bd. I, pag. 439--446), ohne ihres Ursprungs aus statischen Untersuchungen Erwähnung zu thun.

Auch das Diarium \(\mathrm{D}_{4}\) (215 Seiten), welches am 15. September 1828 begonnen und im Januar 1830 geschlossen wurde, beschäftigt sich lediglich mit der Statik. Zunächst werden die grundlegenden Ideen über den Mittelpunkt nicht paralleler Kräfte im Raume, die Axen des Gleichgewichts, die Stabilität desselben und die Maxima und Minima beim Gleichgewicht entwickelt (Statik 1. Th. 7.--10. Cap.). Die hierauf folgenden Untersuchungen betreffen die ersten fünf Capitel des zweiten Theils der Statik. Die Lehre vom Gleichgewicht an Fäden, wie sie im 6., 7. und 8. Capitel dargestellt wird, rührt aus einer späteren Zeit her. Im Jahre 1831 finden wir \Sp{Möbius} mit der Ordnung der in \(\mathrm{D}_{3}\) und \(\mathrm{D}_{4}\) gefundenen Resultate beschäftigt. Diese erste Bearbeitung der Statik, von der nur noch einige Bogen im Nachlass vorhanden sind, welche auf die Theorie des Nullsystems Bezug haben, wurde späterhin mehrfach umgearbeitet und (insbesondere durch die Lehre von den Kräftepaaren und vom Gleichgewicht an Fäden) vervollständigt. Das druckfertige Manuscript der Statik, die im Sommer des Jahres 1837 im Buchhandel erschien, befindet sich nicht im Nachlass. --- Sonderbarer Weise hat dieses zweite Hauptwerk von \Sp{Möbius} seiner Zeit wenig Beachtung gefunden, sodass der Verleger gezwungen war, einen Theil der Auflage einstampfen zu lassen.

Während sich \Sp{Möbius} mit der Statik beschäftigte, veröffentlichte er mehrere Abhandlungen, die mit der Statik in keiner Beziehung stehen. Abgesehen von der ihrem Ursprung nach bereits oben besprochenen Abhandlung aus dem Jahre 1831 »\emph{Ueber eine besondere Art der Umkehrung der Reihen}« (W. Bd. IV, pag. 589--612) erschienen in \Sp{Crelle's} Journal zwei mit einander zusammenhängende Aufsätze »\emph{Kurze Darstellung der Haupteigenschaften eines Systems von Linsengläsern}« 1829 (W. Bd. IV, pag. 477--501) und »\emph{Beiträge zu der Lehre von den Kettenbrüchen}« 1830 (W. Bd. IV, pag. 503--539). Die Veranlassung hierzu bildeten die Vorlesungen über Katoptrik und Dioptrik im Sommersemester 1829 und über die Theorie der Fernröhre im Wintersemester 1829/30, welche Folge sich seit 1818 zum vierten Male wiederholte. Auch die Abhandlungen »\emph{Entwickelung der Lehre von den dioptrischen Bildern mit Hülfe der Collineationsverwandtschaft}« 1855 (W. Bd. IV, pag. 541--568) und »\emph{Geometrische Entwickelung der Eigenschaften unendlich dünner Strahlenbündel}« 1862 (W. Bd. IV, pag. 569--588) verdanken ihre Entstehung dem Interesse, \NFolio{MB4}{714}welches \Sp{Möbius} fortgesetzt dioptrischen Untersuchungen zum Zwecke seiner Vorlesungen über Fernröhre zuwendete.

Noch eine andere Arbeit, die weitab von \Sp{Möbius}' gewohntem Ideenkreise lag, zog ihn von seinen statisch-geometrischen Betrachtungen ab. Obwohl er sich sonst Anregungen, die ihm von Aussen kamen, ziemlich unzugänglich zeigte, so vermochte er sich doch einer Aufforderung, die von \Sp{Gauss} an ihn gestellt wurde, nicht zu verschliessen. Auf dessen Anregung errichtete \Sp{Möbius} auf seinem Observatorium eine magnetische Warte und betheiligte sich seit dem 22. Juni 1834 lebhaft an den nach \Sp{Gauss}' Plane anzustellenden magnetischen Beobachtungen. \Sp{Möbius} in Leipzig und \Sp{Encke} in Berlin waren ausserhalb Göttingens die ersten Beobachter, welche das neue Magnetometer zur Messung der Variationen der magnetischen Declination benutzten. \Sp{Möbius}' Beobachtungen stimmten mit denen in Göttingen vortrefflich überein, wie W. \Sp{Weber} in mehreren seiner Briefe erfreut berichtet. Auch an der von \Sp{Gauss} und \Sp{Weber} herausgegebenen periodischen Druckschrift »\emph{Resultate aus den Beobachtungen des magnetischen Vereins}«, die vom Jahre 1836 an erschien, nahm \Sp{Möbius} als Mitarbeiter theil; nur ist diese Betheiligung infolge besonderer Umstände bisher nicht bekannt geworden. Der zweite Band der »\emph{Resultate}« aus dem Jahre 1837 enthält einen Aufsatz »\emph{Ueber die Reduction der Magnetometerbeobachtungen auf absolute Declinationen}«, den man, weil er mit »W.« unterzeichnet ist, allgemein W. \Sp{Weber} zugeschrieben hat\Fn{Nach einer mir von Herrn Geh. Rath W. Weber zugegangenen Mittheilung ist er nicht der Verfasser bez. Bearbeiter des genannten Artikels. R.}. Allein der wesentliche Theil desselben rührt von \Sp{Möbius} her. Er schreibt hierüber an W. Weber am 10. März 1837:

»Gauss' Wunsch, dass mein die Theorie des magnetischen Apparats betreffender Aufsatz in Ihren Resultaten pp. aufgenommen werde, ist mir sehr schmeichelhaft gewesen. Ich übersende Ihnen daher denselben, wie er ist, jedoch unter Hinzufügung der zwei Bedingungen:

1) dass er vorher sorgfältig durchgegangen und, wo es für nöthig gefunden wird, verbessert werde. Ich bin mit jeder Verbesserung, die von Gauss oder Ihnen herrührt, wie von selbst sich versteht, zufrieden. Und dass solche Verbesserungen zum Theil nöthig sind, darauf hat mich Gauss bei meiner Anwesenheit in Göttingen bereits aufmerksam gemacht.

2) dass der Aufsatz oder der Theil desselben, welcher für gut befunden wird, mit Hinzufügung der für nöthig und zweckmässig erachteten Verbesserungen abgeschrieben, diese Abschrift der Druckerei \NFolio{MB4}{715}übergeben und mein eigenhändig geschriebener Aufsatz, ganz wie er ist, mir noch vor Ablauf künftigen Monats April zurückgeschickt werde.«

Und in einem Postscriptum zu diesem Briefe bemerkt er:

»Hätte ich jetzt Zeit, so würde ich den Aufsatz quaestionis noch einmal über- oder sogar umgearbeitet haben. Ich werde aber jetzt von den Buchdruckern wegen des Drucks meiner Statik, die sich jetzt dem Ende naht, und wegen der Fertigung von Kalendern gedrängt. Und mit der Ueber- oder Umarbeitung geht es bei mir etwas langsam.«

Das betreffende Manuscript mit der Aufschrift »\emph{Zur Theorie des magnetischen Apparats}« fand sich in der That im Nachlass vor. Da dasselbe nicht abgedruckt werden konnte, so mag hier (zugleich zum Nachweis seiner Identität mit dem wesentlichen Inhalt des III. Abschnitts der oben angeführten Abhandlung »\emph{Ueber die Reduction} etc.«) eine Inhaltsangabe Platz finden. \Sp{Möbius} behandelt die fünf Aufgaben:

1) Aus der Torsionskraft \(T\) des Fadens, an welchem der Magnetstab aufgehängt ist, und deren Verhältniss \(n\) zur magnetischen Drehungskraft für jedes beobachtete Azimuth \(A'\) des Magnetstabes das wahre Azimuth \(A\) zu finden. Es ergiebt sich
\[A=(1+n)A'-nT.\]

(»Ueber die Reduction etc.« III. Absch. §. 1).

2) Die Constante \(n\) oder das Verhältniss der Drehungskraft des Fadens zur magnetischen Drehungskraft zu bestimmen (a. a. O. §. 2).

3) Das Azimuth \(T\) des unmagnetisirten Stabes zu finden (a. a. O. §. 3).

4) Den Winkel zu bestimmen, den die Spiegelaxe mit der magnetischen Axe macht (a. a. O. §. 4).

5) Den Winkel (die absolute magnetische Declination) zu bestimmen, den die wahre magnetische Axe mit dem Meridian einschliesst, wenn der Magnetstab an einem von aller Torsion freien Faden hinge und bloss der erdmagnetischen Kraft folgte (a. a. O. §. 6).

Die Ergebnisse der Beobachtungen mit dem Magnetometer veröffentlichte \Sp{Möbius} gelegentlich in der Leipziger Zeitung unter der Rubrik »Wissenschaftliche und Kunst-Nachrichten«. An derselben Stelle pflegte er auch seit Beginn seiner Thätigkeit auf der Sternwarte von seinen astronomischen Beobachtungen des Oefteren zu berichten.

Den Abhandlungen aus dem dritten Decennium\Fn{Ueberhaupt ist \Sp{Möbius} während dieser Zeit sehr vielfach in Anspruch genommen. Eine Reihe von Jahren hielt er in jedem Winter zahlreich besuchte und sehr beifällig aufgenommene astronomische Vorlesungen für Gebildete. Als Leitfaden benutzte er hierbei, wie auch in seinen Vorlesungen an der Universität, ein von ihm verfasstes Werkchen »\emph{Die Hauptsätze der Astronomie zum Gebrauche bei seinen Vorlesungen für Gebildete}, Leipzig 1836«, welches 1874 zum 6. Male aufgelegt worden ist. Auch die Schrift »\emph{Die wahre und die scheinbare Bahn des Halley'schen Kometen bei seiner Wiederkunft im Jahre 1835}, Leipzig 1834« war zunächst für seine Zuhörer in jenen Vorlesungen bestimmt und daher populär gehalten. Deshalb sind in die Gesammelten Werke Bd. IV pag. 641--644 nur die Titel und Inhaltsangaben aufgenommen worden.} der wissenschaftlichen \NFolio{MB4}{716}Thätigkeit \Sp{Möbius}' ist endlich noch zuzuzählen der Aufsatz »\emph{Ueber die Berechnung des Reservefonds einer Lebensversicherungsgesellschaft}«, der im IV. Band der Gesammelten Werke abgedruckt und dort in einer Vorbemerkung besprochen worden ist (W. Bd. IV, pag. 647--658).

Bald nach Vollendung der Statik trat \Sp{Möbius} von Neuem an umfassende Untersuchungen heran, aus denen schliesslich seine »\emph{Elemente der Mechanik des Himmels}« (W. Bd. IV, pag. 1--318) und die astronomische Dissertation beim Antritt des Ordinariats »\emph{Variationum quas elementa motus perturbati planetarum subeunt facilis evolutio}« (W. Bd. IV, pag. 325--342) hervorwuchsen. In dem im Januar des Jahres 1838 begonnenen Diarium \(\mathrm{D}_{5}\) (256 Seiten) beschäftigt er sich zunächst mit dem Satze, dass eine jede Bewegung sich, so nahe als man will, aus gleichförmigen Kreisbewegungen zusammensetzen lässt, und benutzt dann diese Theorie für die Darstellung sowohl des elliptischen wie des gestörten Laufs der Planeten, sowie zur Bestimmung der störenden Kräfte. Das Diarium \(\mathrm{D}_{5}\) ist lediglich der Entwickelung der Störungstheorie gewidmet, an der \Sp{Möbius} mehr als 5 Jahre, bis zum Juli 1843, gearbeitet hat. Den Schluss von \(\mathrm{D}_{5}\) (11. Juli 1843) bildet der erst im Jahre 1845 publicirte Aufsatz »\emph{Elementare Bestimmung der Kraft, durch welche die elliptische Planetenbewegung hervorgebracht wird}« (W. Bd. IV, pag. 320--324). \Sp{Möbius} beschäftigte sich mit der Störungstheorie zunächst zu Vorlesungszwecken; erst im Verlauf seiner Arbeiten scheint ihm der Gedanke gekommen zu sein, seine Untersuchungen in Buchform zu veröffentlichen. Wie eine Bemerkung in einem Briefe des Freiherrn \Sp{von Lindenau} zu erkennen giebt, hatte \Sp{Möbius} bei der Abfassung seiner Mechanik des Himmels als Zweck im Auge die Erleichterung des Verständnisses der etwas tiefer gehenden Lehren der physischen Astronomie, insbesondere des schwierigsten Capitels derselben, der Perturbationslehre. Anfang November 1842 hatte er sein neues Werk vollendet, und im Sommer des Jahres 1843 erschien es im Buchhandel. \Sp{Möbius} machte, wie er in einem Briefe an seinen Freund \Sp{Apelt} klagt, die betrübende Erfahrung, dass Solche, bei denen er Liebe zur Sache und genugsame Vorkenntnisse voraussetzen konnte, \NFolio{MB4}{717}nach Durchlesung von etlichen Seiten das Buch wieder aus der Hand legten, abgeschreckt durch den fremdartigen Gang, den er im Eingange seines Werkes eingeschlagen hatte, obwohl er gerade dadurch das Verständniss der schwierigeren Partieen desselben erleichtert zu haben glaubte. Um so mehr war er überrascht und erfreut durch die freundliche Aufnahme, die \Sp{Gauss} der Mechanik des Himmels trotz ihrer elementaren Tendenz schenkte. »Fast möchte ich vermuthen«, schreibt \Sp{Möbius} am 25. October 1843 an ihn, »dass der Grund, aus welchem Sie nach einer ersten Ansicht des Buches dasselbe etwas näher kennen zu lernen gewünscht haben, die Art gewesen ist, auf welche ich gleich von vornherein die Lehre von der Zusammensetzung der Bewegungen zu behandeln gesucht habe. Denn ich erinnere mich wohl, dass Sie, als ich Ihnen mein Lehrbuch der Statik zu übersenden die Ehre gehabt hatte, unter Anderem mir schrieben, dass Ihnen die bisherige Behandlungsweise jener Lehre sehr ungenügend scheine, dass aber eine exacte Darstellung derselben dem grösseren Theile des Publicums zu abstract und spinös scheinen möchte.«

Ganz in derselben Weise, wie in der Mechanik des Himmels, hatte \Sp{Möbius} schon in einer Vorlesung über physische Astronomie im Wintersemester 1838/39, die er mit einem Capitel über die Grundlehren der Mechanik einleitete, die Lehre von der Zusammensetzung der Bewegungen auf Grund der Lehre von der Zusammensetzung gerader Linien vorgetragen, ohne jedoch weder hier noch dort geradezu den Begriff der geometrischen Summe einzuführen. Die geometrische Addition von Strecken verwendete \Sp{Möbius} zum ersten Male --- in einem Briefe an \Sp{Baltzer} gedenkt er selbst dieses Umstandes als einer Neuerung --- in einer Vorlesung über Dynamik im Wintersemester 1841/42 zu dem Zwecke einer geometrischen Darstellung der Phoronomie. Bei der Einführung des Begriffs der geometrischen Summe von Strecken, zu welchem \Sp{Möbius} durch die Mechanik gekommen ist, trifft er sich nun mit \Sp{Giusto Bellavitis}, mit dessen Aequipollenzenrechnung er durch ein Schreiben ihres Erfinders bekannt wurde. Dieser Brief, datirt Bassano den 23. Juni 1835, hat sich im Nachlass vorgefunden. \Sp{Bellavitis} berichtet darin, dass er aus einigen Referaten über den barycentrischen Calcul in dem \emph{Bulletin universel} von \Sp{Férussac} die grosse Aehnlichkeit desselben mit seiner Methode der Aequipollenzen erkannt und durch das Studium des \Sp{Möbius}'schen Werkes von dem inneren Zusammenhang beider Methoden sich überzeugt habe. Er erörtert zunächst, übereinstimmend mit \Sp{Möbius}, das Princip der Zeichen bei Strecken und erläutert dann Begriff und Symbol der Aequipollenz. Dann fährt er fort:

\NFolio{MB4}{718}»Vos formules (\GoV{I}{or-1.1-s1}{§. 1}.) \(BC+CA+AB\Libra 0\), \(AB+BC+CD\Libra AD\), etc. subsistent pour moi, quelques soient les points \(A\), \(B\), \(\cdots\) de l'espace quoique non situés en ligne droite: vous voyez par conséquence que je mets \(\Libra 0\) la somme des côtés d'un polygone quelconque plan ou gauche. --- Un équipollence ne change pas si à une droite on substitue un autre équipollente à la première.

A chaque droite \(AB\) je puis toujours substituer son équipollente \(AZ-BZ\), où \(Z\) est un point tout à fait arbitraire; et par abbréviation je puis sousentendre cette lettre commune \(Z\), dans ce cas mes équipollences déviennent identiques à vos Ausdrücke. Réciproquement le Ausdruck par exemple \(3G=A+B+C\) est la même chose de l'équipollence \(3\cdot GZ\Libra AZ+BZ+CZ\), dans laquelle on peut changer à plaisir la lettre arbitraire \(Z\) en écrivant p. ex. \(0\Libra AG+BG+CG\), ou \(3\cdot GA\Libra BA+CA\), d'où il résulterait \(2\cdot GA\Libra BA+CA-GA\Libra BA+CG\). --- Quand dans un équipollence on néglige un facteur d'un de ses membres on doit changer le signe \(\Libra\) dans le \(\LibraDots\); ainsi vos signes \(=\), \(\equiv\) correspondent respectivement aux miens \(\Libra\), \(\LibraDots\)«.

Aehnliche Ideen sind es, die \Sp{Möbius} in der Abhandlung vom Jahre 1844 »\emph{Ueber die Zusammensetzung gerader Linien und eine daraus entspringende neue Begründungsweise des barycentrischen Calculs}« (W. Bd. I, p. 601--612) eingehend behandelt und tiefer begründet, als es von \Sp{Bellavitis} in dem oben abgedruckten Theile seines Briefes geschehen ist. Ausgehend von dem schon in dem Vorlesungshefte über Dynamik (1841/42) enthaltenen Satze, dass für vier beliebige Punkte \(A\), \(B\), \(C\), \(D\)
\[AB+CD=AD+CB\]
ist, fand er (a. a. O. Art. 7), dass es zur Zusammensetzung zweier Linien schon hinreiche zu wissen, welches ihre Anfangspunkte (\(A\) und \(C\)) und welches ihre Endpunkte (\(B\) und \(D\)) sind, nicht aber, wie letztere zu ersteren gehören (ob \(B\) zu \(A\) und \(D\) zu \(C\), oder \(D\) zu \(A\) und \(B\) zu \(C\)), und konnte somit die Differenz \(A-B\) als Ausdruck der Strecke \(AB\) betrachten.

Zu gleicher Zeit wie \Sp{Möbius} hatte nun auch \Sp{Grassmann} sich mit der geometrischen Addition von Linien beschäftigt. Diese Lehre bildete den Anknüpfungspunkt des regen wissenschaftlichen Verkehrs zwischen beiden Männern. \Sp{Grassman\Sic{120}} hatte \Sp{Möbius} vor Vollendung des Druckes der ersten Ausgabe seiner Ausdehnungslehre in Leipzig besucht und in ihm einen Mathematiker von nahe verwandtem Ideenkreis gefunden. Kurz darauf schreibt er von Stettin aus an \Sp{Möbius} (10. October 1844):

\NFolio{MB4}{719}»Heute habe ich das letzte Heft des Crelle'schen Journals in die Hände bekommen und habe Ihren Aufsatz gelesen. In der That hat mich die Verwandtschaft der Ideen, die sich sogar zum Theil bis in die Bezeichnung und Benennung hinein erstreckt, sehr überrascht und erfreut, und ich bin dadurch in eine ähnliche Stimmung versetzt worden, wie sie in mir die erste Bekanntschaft mit ihrem\Sic{121} barycentrischen Kalkül erregte. Sogar die Benennung der geometrischen Summe habe ich Anfangs zur Unterscheidung von arithmetischer Summe stets gebraucht und sie in der Ausdehnungslehre überall da festgehalten, wo eine Verwechselung zu befürchten war. Eine Differenz tritt noch darin hervor, dass ich die Linie \(AB\), sobald an ihr Richtung und Länge und nichts weiter festgehalten werden soll, wirklich gleich \(B-A\) setze, und es ist diese Gleichsetzung dasjenige, was ich S. 146 meines Werks als die nothwendige Consequenz Ihres barycentrischen Kalküls bezeichnet hatte. Auch hätte jene Linie (Strecke) gleich \(A-B\) gesetzt werden können, wozu Sie mehr geneigt zu sein scheinen, indem sich mit Nothwendigkeit nur nachweisen lässt, dass sie dieser Differenz proportional gesetzt werden müsse; und die Wissenschaft fordert nur, dass dies auf die einfachste Weise geschehe. Beide Annahmen nun stehen sich in dieser Beziehung gleich, doch möchte ich der ersteren darum den Vorzug einräumen, weil dem Endpunkte, wie sich z. B. bei der Integration zwischen bestimmten Grenzen zeigt, mehr der positive, dem Anfangspunkte der negative Werth zuzukommen scheint.«

\Sp{Möbius} pflichtete dieser Auffassung bei und hat sie in einer späteren Vorlesung über den barycentrischen Calcul (1845/46) als die seinige adoptirt, indem er \(AB=ZB-ZA\) setzte und daraus jene symbolische Bezeichnung der Strecke \(AB\) durch die Differenz \(B-A\) ableitete. Er gedachte auch diese Symbolik weiter auszubauen und, wie er \Sp{Grassmann} im Jahre 1845 mittheilt, in einem Aufsatz in \Sp{Crelle's} Journal die Anwendung solcher Formeln auf die Phoronomie zu zeigen:

»Theils um irrige Ansichten\Fn{die in Recensionen über die Mechanik des Himmels bezüglich des phoronomischen Theils derselben aufgetaucht waren. R.} zu berichtigen, theils und hauptsächlich um mehreres andere auf Phoronomie Bezügliche, wozu eben in meinem Buche kein passender Ort war, weiter auszuführen, werde ich baldmöglichst den gedachten Aufsatz abzufassen suchen.«

Die Note »\emph{Ueber die phoronomische Deutung des Taylor'schen Theorems}« (W. Bd. IV, pag. 625--630) ist das Einzige, was \Sp{Möbius} davon veröffentlicht hat. Mit Sicherheit hat sich aber \NFolio{MB4}{720}ein Manuscript des Nachlasses, welches die Phoronomie behandelt, als zur Veröffentlichung bestimmt erkennen lassen. Dasselbe ist jedoch unvollendet geblieben; es behandelt auf 17 Seiten in 3 Capiteln und 18 Paragraphen mit Verweisen auf Figuren die Lehre von der Zusammensetzung gerader Linien, von der Zusammensetzung der Bewegungen und von der Geschwindigkeit. Da aber diese Capitel einem ersten Abschnitt mit der Ueberschrift »Elemente der Dynamik« angehören, so ist es sehr wahrscheinlich, dass das vorhandene Manuscript den Anfang einer zu grösserem Umfang angelegten Schrift über Phoronomie bilden sollte. Keine Stelle in den Manuscripten oder in den Briefen deutet an, warum \Sp{Möbius} an jener Schrift nicht weiter gearbeitet hat. Möglicherweise liegen die Gründe in der ihn noch nicht befriedigenden Art der Darstellung. Denn während \Sp{Möbius} hier noch durch die Formel \(AB\equiv CD\) ausdrückte, dass die Bewegung des Punktes \(A\) gegen einen anderen Punkt \(B\) dieselbe sein solle, wie die von \(C\) gegen \(D\), so brauchte er im Sommer 1854 in seiner Vorlesung über Phoronomie hierfür die Gleichung \(A-B=C-D\), in Anknüpfung an den Aufsatz aus dem Jahre 1844 »\emph{Ueber die Zusammensetzung gerader Linien u. s. w.}« Die sich seit 1841/42 oft wiederholenden Vorlesungen über Phoronomie\Fn{\Sp{Möbius} hielt im Ganzen sechsmal Vorlesungen über Phoronomie, nämlich in den Semestern 1841/42, 1846, 1854, 1857/58, 1860/61, 1863/64.} hielten aber \Sp{Möbius}' Interesse für die diesem Theile der Mechanik von ihm zu Grunde gelegte Lehre von der geometrischen Addition und die von \Sp{Grassmann} darauf gegründete geometrische Multiplication unausgesetzt wach. \Sp{Möbius} war es, auf dessen Anregung hin \Sp{Grassmann} sich (1845) an der Bewerbung um die Preisaufgabe der Jablonowsky'schen Gesellschaft über die von \Sp{Leibniz} erfundene geometrische Charakteristik betheiligte. Ueber diese Preisschrift gab er ein beifälliges Gutachten mit ausführlicher Begründung ab, wenn er freilich auch die ihm nicht sympathische Darstellung des Verfassers tadelte, als deren Ursache er die innige Verquickung philosophischer Ideen mit rein mathematischen Vorstellungen bezeichnete. Durch einen Commentar zu der \Sp{Grassmann}'schen Schrift, welcher derselben unter dem Titel »\emph{Die Grassmann'sche Lehre von Punktgrössen und den davon abhängigen Grössenformen}« (W. Bd. I, pag. 613--633) beigegeben wurde, hat \Sp{Möbius} das Verständniss der preisgekrönten Abhandlung zu erleichtern unternommen. Unausgesetzt suchte er ferner in seinen Briefen \Sp{Grassmann} zu einer Umarbeitung der Ausdehnungslehre zu bewegen. Die im Jahre 1861 erschienene zweite Ausgabe derselben genügte indess noch weniger als die erste \NFolio{MB4}{721}den Ansprüchen, die \Sp{Möbius} an eine anschauliche Darstellung stellte. Deshalb wohl hat er sich noch in den letzten Jahren seines Lebens mit einer Zusammenstellung seiner eigenen Untersuchungen über geometrische Addition und Multiplication beschäftigt, möglicher-, ja wahrscheinlicherweise zum Zwecke der Publication. Das betreffende Manuscript ist hier vorstehend in Bd. IV der Werke unter dem Titel »\emph{Ueber geometrische Addition und Multiplication}« als Mittheilung aus dem Nachlass zum ersten Male veröffentlicht worden.

Wir kehren zum Jahre 1843 zurück. Nachdem \Sp{Möbius} die Mechanik des Himmels und 1844 das mit ihr in enger Beziehung stehende Programm beim Antritt der ordentlichen Professur »\emph{Variationum quas elementa motus perturbati planetarum subeunt nova et facilis evolutio}« (W. Bd. IV, p. 325--342) vollendet hatte, wendete er sich wieder seinem eigentlichem\Sic{122} Schaffensgebiet, rein geometrischen Untersuchungen zu. Das am 15. September 1844 begonnene Diarium \(D_{6}\) (182 Seiten) beschäftigt sich zunächst mit der analytischen Sphärik. Auch für diese bildet die geometrische Addition von Strecken den Ausgangspunkt, indem die am Schluss der Sphärik (W. Bd. II, pag. 52) stehende nachträgliche Bemerkung über die Bedeutung sphärischer Gleichungen, welche den sphärischen Algorithmus mit der geometrischen Addition von Strecken verknüpft, in \(D_{6}\) die Untersuchungen eröffnet. Von seinen Resultaten hat \Sp{Möbius} durch die 1846 erschienene Abhandlung »\emph{Ueber eine neue Behandlungsweise der analytischen Sphärik}« (W. Bd. II, pag. 1--54) nur das Wichtigste bekannt gemacht. \(D_{6}\) enthält ausserdem noch Sätze über collinear verwandte Punktsysteme auf der Kugel und die allgemeine Theorie der sphärischen Linien der 2. Ordnung. In der Absicht, diese Untersuchungen auch auf sphärische Linien der 3. O. auszudehnen, beschäftigte sich \Sp{Möbius} seit Anfang des Jahres 1846 zunächst unter Anwendung des barycentrischen Calculs mit den ebenen Curven 3. O. (\(D_{6}\), pag. 129), deren Projectionen auf die Kugel die sphärischen Linien der 3. O. sind. Untersuchungen über die Gestalt der planen \(C_{3}\) und der höheren Curven überhaupt veranlassten ihn (Jan. 1847) dieselben aus dem Mittelpunkt einer Kugel auf ihre Oberfläche zu projiciren, weil sich auf dieser solche Betrachtungen leichter als in der Ebene bewerkstelligen lassen, so dass nunmehr, umgekehrt als es vorher beabsichtigt war, die sphärischen Linien für die Theorie der ebenen Linien, zu Hülfe genommen werden. In \(D_{7}\) (277 Seiten, begonnen am 22. März 1847) werden diese Untersuchungen, von denen man vorläufig durch den Aufsatz »\emph{Ueber die Gestalt sphärischer Curven, welche keine merkwürdigen Punkte haben}« (W. Bd. II, pag. 183--187) \NFolio{MB4}{722}Kenntniss erhielt, zu Ende geführt, und zwar noch in der ersten Hälfte des Jahres 1847. Die Frucht dieser Arbeiten bildet die Abhandlung »\emph{Ueber die Grundformen der Linien der} 3. \emph{Ordnung}« (W. Bd. II, pag. 89--176), die zwar erst im Jahre 1852 erschien, von deren Abfassung aber \Sp{Möbius} schon am 11. Februar 1848 durch eine Selbstanzeige derselben berichtet hatte (W. Bd. II, pag. 177--182). Wie von allen wichtigeren Arbeiten, so hat \Sp{Möbius} auch von dieser Abhandlung mehrere Ausarbeitungen verfasst, die aber nur zum Theil noch vorhanden sind.

In naher Beziehung zu der Sphärik stehen die \Sp{krystallographischen Studien}, die \Sp{Möbius} nach Vollendung der Vorarbeiten zu der Abhandlung über Curven dritter Ordnung in Angriff nahm (\(D_{7}\), pag. 43; 17. Juli 1848). Sie schliessen sich an \Sp{Miller's} \emph{Crystallography} (Cambridge 1839) an und beschäftigten \Sp{Möbius} bis zum Sommer des Jahres 1849. Die Anwendung der Sphärik besteht hierbei darin, dass er, wie \Sp{Miller}, nicht sowohl die Krystallgestalten selbst, als vielmehr ihre Projectionen auf die Kugel betrachtet, deren Mittelpunkt mit dem des Krystalls zusammenfällt. Da sich nun bei jedem Krystall drei im Mittelpunkt sich schneidende Axen angeben lassen, gegen welche die Flächen des Krystalls eine besonders einfache Beziehung haben, so werden drei der sechs Schnittpunkte der Axen mit der Kugelfläche, \(A\), \(B\), \(C\), als Fundamentalpunkte gewählt und die Eckpunkte des Kugelnetzes mit Hülfe des sphärischen Algorithmus durch Ausdrücke von der Form \(aA+bB+cC\) darzustellen gesucht und mit \((a,b,c)\) bezeichnet.

Aus diesen Untersuchungen entspringt nun die Theorie der symmetrischen Polyeder und der symmetrischen Figuren überhaupt, wie sie nach den im Nachlass vorgefundenen Manuscripten im II. Band der gesammelten Werke dargestellt worden ist. Was die hierzu gehörigen genaueren historischen Notizen anlangt, so sei auf die Vorbemerkung zu jener zweiten Mittheilung aus dem Nachlass »\emph{Theorie der symmetrischen Figuren}« (W. Bd. II, pag. 563--708) verwiesen. Die dort ausgesprochene Vermuthung, dass \Sp{Möbius} diese Abhandlung zur Veröffentlichung bestimmt habe, ist vollinhaltlich durch später erst bekannt gewordene Briefe \Sp{Möbius}' bestätigt worden. Am 10. April 1852 schrieb er an \Sp{Baltzer}:

»Ihre Schrift [über Gleichheit und Aehnlichkeit der Figuren] sorgfältiger zu studiren, wird mir jetzt um so mehr Vergnügen machen, als ich selbst in der letzten Zeit\Fn{Also 1852, nicht 1851, wie W. Bd. II, pag. 565 vermuthet wird.} durch die Abfassung \NFolio{MB4}{723}einer grösseren Abhandlung über symmetrische Figuren mich veranlasst gesehen habe, die Hauptsätze aus der Lehre von der Gleichheit und Aehnlichkeit der Figuren in der Einleitung zu dieser Abhandlung zusammenzustellen\Fn{Nur die \Sp{erste} Bearbeitung der Theorie der symmetrischen Figuren hat \Sp{Möbius} in dieser Weise eingeleitet; die zum Druck bestimmte \Sp{zweite} Bearbeitung beginnt so, wie sie im II. Bande veröffentlicht worden ist.}. --- Den Stoff zu dieser Abhandlung glaube ich jetzt vollständig zusammen zu haben; doch wird mir die Redaction desselben noch einige Mühe machen.«

Und am 9. Juni 1853 schrieb \Sp{Möbius} über denselben Gegenstand an \Sp{Grassmann}, nachdem er über \Sp{Bravais}' Abhandlung zur Theorie der regulären Punktsysteme referirt hatte:

»Ich selbst habe im vorigen Jahre eine etwas ausführlichere Abhandlung über symmetrische Figuren, basirt auf die Definition der Symmetrie und die Symbolik (z. B. \(ABC=ACB\)), die Sie aus meinem kleinen Aufsatz in Crelle's Journal kennen, auszuarbeiten angefangen, habe sie aber, nicht ganz zufrieden mit ihr, und weil mir interessantere Untersuchungen unter die Hand kamen, bis jetzt unvollendet liegen lassen.«

Diese interessanteren Untersuchungen sind keine anderen, als die über die Methode, um von geradlinigen Punktsystemen durch das Gebiet des Imaginären, das »Schattenreich der Geometrie«,\Fn{Ausdrucksweise von \Sp{Steiner}, deren sich \Sp{Möbius} in einem Briefe bedient.} zu Punktsystemen in der Ebene überzugehen. In welcher Verbindung die Abhandlung »\emph{Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen der Planimetrie zu gelangen}« (W. Bd. II, pag. 189--204) mit \Sp{Möbius}' bisherigen Arbeiten steht, ist nicht zu ermitteln gewesen. Jedenfalls hat er dieses Uebertragungsprincip erst im Sommer des Jahres 1852 gefunden. Das Concept des Vortrags, den er hierüber am 16. October 1852 in der Gesellschaft der Wissenschaften gehalten hat, ist noch vorhanden. Der hiervon veröffentlichte Bericht enthält mehr als jener Vortrag, insofern er durch die von \Sp{Möbius} erst im November 1852 gefundene »Reduction eines Vierecks auf ein Dreieck« (\(D_{8}\), pag. 113) vervollständigt wurde. Durch Anwendung jenes Uebertragungsprincips auf collinear verwandte Punktreihen erfolgte am 29. December 1852 die Entdeckung der \Sp{Kreisverwandtschaft} (\(D_{8}\), pag. 116). Sie wurde am 5. Februar 1853 der Gesellschaft der Wissenschaften bekannt gegeben und im April 1853 durch den Aufsatz »\emph{Ueber eine neue Verwandtschaft zwischen ebenen Figuren}« (W. Bd. II, pag. 205--218) veröffentlicht.

Die beiden letzterwähnten Abhandlungen sandte \Sp{Möbius} unter \NFolio{MB4}{724}Andern auch an \Sp{Grassmann}, dessen lebhaftestes Interesse sie erregten, weil beide mit früher von ihm bearbeiteten Ideen in innigstem Zusammenhange standen. Der vom 23. Januar 1854 datirte Brief \Sp{Grassmann's} an \Sp{Möbius} liefert einen merkwürdigen Beweis von der weitgehenden Verwandtschaft der Ideenkreise, in denen sich die Forschungen beider Männer bewegten. \Sp{Grassmann} hatte sich wiederholt mit der Uebertragung longimetrischer Gleichungen mittels des Imaginären auf die Planimetrie beschäftigt, ohne freilich, wie er sagt, zu so fruchtbaren Resultaten gekommen zu sein, wie \Sp{Möbius}. Auch die Kreisverwandtschaft stellte sich als ein Specialfall der von \Sp{Grassmann} schon im Jahre 1848 entdeckten syncyklischen Verwandtschaft heraus, welche er allerdings erst in der zweiten Ausgabe der Ausdehnungslehre (Nr. 392--409 daselbst) veröffentlicht hat.

\Sp{Möbius} wollte derselben in der zweiten Abhandlung über seine neue Verwandtschaft, deren Ableitung aus den Eigenschaften des Kreises ihn während des Jahres 1854 beschäftigte (\(D_{8}\), pag. 157--219), Erwähnung thun. Allein der Brief \Sp{Grassmann's}, der ihm hierzu die Berechtigung geben sollte, gelangte erst nach Vollendung des Drucks der Schrift »\emph{Theorie der Kreisverwandtschaft in rein geometrischer Darstellung}« (W. Bd. II, pag. 243--314) in seine Hände. Dieselbe erschien im Sommer des Jahres 1855, war aber im Manuscript bereits am Anfang desselben Jahres vollendet worden. Der Nachlass enthält noch die erste Bearbeitung derselben aus dem Jahre 1854.

\Sp{Möbius} geht hierauf zu Untersuchungen über Involutionen von Punkten einer Ebene über (\(D_{8}\), pag. 230--276). Die erste Hälfte des Jahres 1855 ist die Entstehungszeit der hierher gehörigen drei Abhandlungen »\emph{Ueber Erweiterungen des Begriffs der Involution von Punkten}« (W. Bd. II, pag. 373--382), »\emph{Ueber Involutionen höherer Ordnung}« (W. Bd. II, pag. 383--408) und »\emph{Theorie der collinearen Involution von Punktepaaren in einer Ebene und im Raume}« (W. Bd. II, pag. 409--432). In diesen Aufsätzen wird die collineare Involution von Punktepaaren einer Geraden in dreifacher Richtung verallgemeinert, indem erstens an die Stelle der Collineation andere Verwandtschaften treten, zweitens statt der geradlinigen Punktreihen ebene oder räumliche Punktsysteme betrachtet, drittens endlich statt der Punktepaare Ternionen, Quaternionen, etc. von Punkten gesetzt werden, welche einen ternären, quaternären, etc. Cykel (im Sinne der »Symmetrischen Figuren«) bilden. Hierdurch erscheinen diese Untersuchungen als Fortsetzungen der Theorie der symmetrischen Figuren, mit der \Sp{Möbius} früher schon beschäftigt gewesen war; umgekehrt wurde er durch die ersteren zur Wiederaufnahme der Bearbeitung \NFolio{MB4}{725}der letztgenannten Theorie veranlasst, ohne diese jedoch neuerdings zu Ende zu führen.

Aus dem Tagebuche \(D_{9}\) (begonnen am 19. September 1855, 278 Seiten) möge zunächst die Notiz mitgetheilt werden, dass \Sp{Möbius} daran dachte, einen dem barycentrischen analogen Calcul zu entwickeln, indem die Stelle der Punkte jetzt durch Geraden von bestimmter Lage und Richtung vertreten werden sollte:

»Diese Geraden denken wir uns als die Richtungen von Kräften, welche auf einen frei beweglichen festen Körper wirken. Bedeute hiernach \(\alpha a\) eine Kraft, deren Lage und Richtung einerlei mit der Lage und Richtung der Geraden \(a\), und deren Intensität \(=\alpha\) ist. Aehnliches bedeute \(\beta b\), u. s. w.

Durch die Gleichung
\[\alpha a+\beta b+\gamma c=0\]
werde ausgedrückt, dass sich die drei Kräfte \(\alpha a\), \(\beta b\), \(\gamma c\) das Gleichgewicht halten, dass mithin die Geraden \(a\), \(b\), \(c\) sich in einem Punkte der Ebene schneiden, und dass sich
\[\alpha:\beta:\gamma=\sin bc:\sin ca:\sin ab\]
verhält.

Eben so drücke
\[\alpha a+\beta b+\gamma c+\delta d=0\]
das Gleichgewicht zwischen \(\alpha a\), \(\cdots\) \(\delta d\) aus. Man setze, wie dies immer möglich ist,
\[\alpha a+\beta b-\varrho r=0,\]
so dass \(\varrho r\) die Resultante von \(\alpha a\) und \(\beta b\) vorstellt. Es folgt hieraus
\[\varrho r+\gamma c+\delta d=0.\]
Hiernach schneiden sich \(a\), \(b\), \(r\) in einem Punkte, und desgleichen auch \(c\), \(d\), \(r\), d. h. es ist
\[r=\overline{a\cdot b\quad c\cdot d}.\]
Dabei verhält sich
\[\alpha:\beta=\sin br:\sin ra.\text{«}\]

An dieser Stelle bricht \Sp{Möbius} ab; auch auf anderen Blättern des Nachlasses finden sich keine weitergehenden Erörterungen über das dualistische Seitenstück zum barycentrischen Calcul.

Den Inhalt der ersten Hälfte von \(D_{9}\) bilden Notizen und Zusätze zu \Sp{Chasles}' \emph{Géométrie supérieure}, auf deren Studium \Sp{Möbius} zwei Jahre verwendete. Insbesondere das 23. Kapitel des genannten Werkes veranlasste ihn eine frühere Idee wieder aufzunehmen, \NFolio{MB4}{726}welche auf die Repräsentation imaginärer Kreise einer Kugel durch reelle Punkte im Raume Bezug hatte. (Kreisverw. \GoV{II}{or-11-s31}{§ 31}, 11.) Am Ende des Jahres 1856 fasste er diese Untersuchungen in dem Aufsatz »\emph{Ueber imaginäre}« \emph{Kreise}« (W. Bd. II, pag. 315--328) zusammen, über den er am 21. Februar 1857 der Gesellschaft der Wissenschaften Bericht erstattete. In engem Zusammenhang damit entstand im Jahre 1857 die Abhandlung »\emph{Ueber conjugirte Kreise}« (W. Bd. II, pag. 329--348), welche gleichfalls in der Kreisverwandtschaft wurzelt. Vorträge hierüber hielt \Sp{Möbius} am 7. November 1857 und am 20. Februar 1858, worauf in demselben Jahre die Veröffentlichung in den Leipziger Sitzungsberichten erfolgte.

Aus dieser Zeit sei noch \Sp{Möbius}' Correspondenz mit \Sp{Siebeck} erwähnt, der ihm im Jahre 1857 das Manuscript einer Abhandlung über die geometrische Bedeutung der Zahlen zur Durchsicht und Beurtheilung zusendete. Diese erwarb sich \Sp{Möbius}' ungetheilten Beifall, wie aus dem im Nachlass aufgefundenen Concept eines Briefes an \Sp{Siebeck} zu ersehen ist. \Sp{Möbius} bespricht hierin eingehend \Sp{Siebeck's} Resultate und theilt ihm unter Anderen auch einen \Sp{geometrischen Beweis der Formel} \(e^{i\varphi}=\cos\varphi+i\sin\varphi\) mit:

»Einen Winkel \(x_{0}{}^{\wedge}x_{n}=\varphi\), dessen Spitze der Nullpunkt \(O\) und dessen Schenkel \(x_{0}\) die positive Axe der \(x\), theile man in \(n\) gleiche Theile und bezeichne die \((n-1)\) Theilungslinien in ihrer Folge mit \(x_{1}\), \(x_{2}\), \(x_{3}\), \(\cdots\) \(x_{n-1}\). Im Punkte \(A\Sic{123}\) der Linie \(x_{0}\) errichte man auf ihr ein Perpendikel, welches die \(x_{1}\) in \(A_{1}\) treffe; eben so errichte man auf \(x_{1}\) in \(A_{1}\) ein Perpendikel, welches \(x_{2}\) in \(A_{2}\) treffe, desgleichen auf \(x_{2}\) in \(A_{2}\) ein Perpendikel, welches \(x_{3}\) in \(A_{3}\) treffe u. s. f. Hiernach sind die Dreiecke \(OA_{0}A_{1}\), \(OA_{1}A_{2}\), \(OA_{2}A_{3}\), u. s. w. insgesammt einander ähnlich und von einerlei Sinn, und man hat daher
\[A_{0}:A_{1}=A_{1}:A_{2}=A_{2}:A_{3}=\text{u. s. w.},\]
folglich, wenn man noch \(OA_{0}\) gleich der Längeneinheit nimmt, wodurch \(A_{0}=1\) wird,
\[A_{2}=A_{1}^{2},\quad A_{3}=A_{1}^{3},\quad A_{4}=A_{1}^{4},\cdots\quad A_{n}=A_{1}^{n}.\]

Ferner ist der Winkel \(A_{0}OA_{1}=\frac{\varphi}{n}\), und daher
\[A_{0}A_{1}=\operatorname{tg}\frac{\varphi}{n},\]
folglich
\[A_{1}=1+i\operatorname{tg}\frac{\varphi}{n}\]
und
\[A_{n}=\left(1+i\operatorname{tg}\frac{\varphi}{n}\right)^{n}. \tag{a}\] \NFolio{MB4}{727}Je grösser nun die Zahl \(n\) der Theile des Winkels \(\varphi\) genommen wird, desto kleiner wird \(\operatorname{tg}\frac{\varphi}{n}\), desto weniger folglich verschieden von \(\frac{\varphi}{n}\), und desto weniger ist von den Linien \(OA_{0}\), \(OA_{1}\), \(OA_{2}\), \(\cdots\) \(OA_{n}\) jede folgende kleiner\Sic{124} als die vorhergehende, so dass für ein unendlich grosses \(n\) \(\operatorname{tg}\frac{\varphi}{n}\) unendlich klein und \(=\frac{\varphi}{n}\), und \(OA_{0}=OA_{1}=OA_{2}=\cdots=OA_{n}=1\) wird. Es ist nämlich
\[OA_{1}=\sec\frac{\varphi}{n},\quad OA_{2}=\left(\sec\frac{\varphi}{n}\right)^{2},\cdots\quad OA_{n}=\left(\sec\frac{\varphi}{n}\right)^{n}\]
und dieses \(=1\) für \(n=\infty\). Alsdann aber sind, weil der Winkel \(A_{0}OA_{n}=\varphi\) ist, die Coordinaten von \(A_{n}\) gleich \(\cos\varphi\) und \(\sin\varphi\), und die Gleichung (a) verwandelt sich damit in
\[\cos\varphi+i\sin\varphi=\left(1+i\frac{\varphi}{n}\right)^{n},\]
oder wenn man den unendlich kleinen Winkel \(\frac{\varphi}{n}=\omega\) setzt:
\[\begin{gathered} \cos\varphi+i\sin\varphi \\ =(1+i\omega)^{\frac{\varphi}{\omega}}=(1+i\omega)^{\frac{1}{i\omega}\cdot i\varphi} \\ =e^{i\varphi}, \end{gathered}\]
weil, wie sich streng zeigen lässt, \((1+i\omega)^{\frac{1}{i\omega}}\), eben so wie \((1+\omega)^{\frac{1}{\omega}}\), für ein verschwindendes \(\omega\) der Basis \(e\) der natürlichen Logarithmen gleich ist.«

Nachdem \Sp{Möbius} im Jahre 1858 nochmals die Ausarbeitung seiner Theorie der symmetrischen Figuren in Angriff genommen hatte, unterbrach er dieselbe bald wieder, als ihm die Preisaufgabe der Pariser Academie »Perfectionner en quelque point important la théorie géométrique des Polyèdres« bekannt wurde. \Sp{Möbius} scheint von vornherein seine Betheiligung an der Concurrenz in's Auge gefasst zu haben. Die Preisarbeit beschäftigte ihn von Anfang des Jahres 1858 bis zum Juni 1861 (vergl. hierzu den Inhalt von \(D_{9}\), \(D_{10}\), \(D_{11}\)). Unterbrochen wurden diese Studien, als \Sp{Möbius} schon die Grundzüge seiner Theorie der Polyeder festgelegt hatte, im Sommer 1859 durch die Abfassung der Abhandlung »\emph{Neuer Beweis des in Hamilton's Lectures on Quaternions aufgestellten associativen Princips bei der Zusammensetzung von Bögen grösster Kreise auf der Kugel}« (W. Bd. II, pag. 55--70, vergl. den Schluss von \(D_{9}\)), worauf \NFolio{MB4}{728}er im October 1859 den Aufsatz »\emph{Entwickelung der Grundformeln der sphärischen Trigonometrie in grösstmöglicher Allgemeinheit}« (W. Bd. II, pag. 71--88) folgen liess. Nach Vollendung der Preisarbeit, also in der zweiten Hälfte des Jahres 1861, trat er an neue Untersuchungen heran. \Sp{Möbius} studirte die Eigenschaften unendlich dünner Strahlenbündel, deren geometrische Entwickelung er 1862 in den Leipziger Berichten veröffentlichte (W. Bd. IV, pag. 569--588) und arbeitete an einer Zusammenstellung seiner Resultate aus der Lehre von der geometrischen Addition und Multiplication. Mittlerweile war in Paris die Entscheidung über den grossen mathematischen Preis erfolgt; keine von den acht eingesendeten Arbeiten wurde desselben für würdig befunden. \Sp{Möbius} veröffentlichte daher die wesentlichsten Resultate seiner der Pariser Academie eingesendeten Schrift nach Vervollständigung derselben und sorgfältiger Revision durch die beiden Abhandlungen »\emph{Theorie der elementaren Verwandtschaft}« (W. Bd. II, pag. 433--472) und »\emph{Ueber die Bestimmung des Inhalts eines Polyeders}« (W. Bd. II, pag. 473--512), mit welchen er seine litterarische Thätigkeit beschloss. Mehreres von dem, was \Sp{Möbius} bei dieser Zweitheilung seiner Preisarbeit ausgeschieden, ist in Verbindung mit hierher gehörigen Zusätzen aus den Diarien \(D_{9}\), \(D_{10}\), \(D_{11}\) in der ersten Mittheilung aus dem Nachlass »\emph{Zur Theorie der Polyeder und der Elementarverwandtschaft}« (W. Bd. II, pag. 513--560) gesammelt und veröffentlicht worden; die vorangehende Vorbemerkung giebt zugleich Genaueres über die Entstehung dieser letzten grösseren Arbeiten von \Sp{Möbius}. Den sonstigen Inhalt von \(D_{10}\) und \(D_{11}\) bilden im Wesentlichen Notizen und Zusätze zu \Sp{Hesse's} \emph{analytischer Geometrie}, \Sp{Delaunay's} \emph{Mécanique rationelle\Sic{125}} und \Sp{Hamilton's} \emph{Lectures on Quaternions}. Den Forschungen dieses ebengenannten, \Sp{Möbius} in hohem Grade geistesverwandten Mathematikers sind die letzten Aufzeichnungen in \(D_{11}\) gewidmet, deren unsichere Schriftzüge das hohe Alter und die schnell schwindende Kraft ihres Verfassers deutlich kund geben.

\selectlanguage{german}\frenchspacing
\UnitStart{23}{No. 23}{23. Chronologisches Verzeichniss}
\Source{\emph{Gesammelte Werke}~IV (1887), pp.~729--731}
\PaperTitle{\NFolio{MB4}{729}IV. Chronologisch geordnetes Verzeichniss von Möbius' Gesammelten Werken}
\Center{der in Band I--IV veröffentlichten Schriften und Abhandlungen.}
1815. De computandis occultationibus fixarum per planetas, \GoV{IV}{or-f-MB4-343}{IV. 343--379}

1815. De peculiaribus quibusdam aequationum trigonometricarum affectionibus disquisitio analytica, \GoV{IV}{or-f-MB4-387}{IV. 387--415}

1816. De minima variatione azimuthi stellarum circulos parallelos uniformiter describentium commentatio, \GoV{IV}{or-f-MB4-417}{IV. 417--434}

1817. Selbstanzeige der Abhandlung von A. F. Möbius über die kleinsten Azimuthsänderungen, \GoV{IV}{or-f-MB4-435}{IV. 435--440}

1823. Beobachtungen auf der Königlichen Universitätssternwarte zu Leipzig, \GoV{IV}{or-f-MB4-441}{IV. 441--476}

1823. Zwei geometrische Aufgaben (Anhang zu der vorerwähnten Schrift), \GoV{I}{or-f-MB1-389}{I. 389--398}

1824. Brief an Schumacher, \GoV{I}{or-f-MB1-399}{I. 399--404}

1827. Der barycentrische Calcul, \GoV{I}{or-f-MB1-1}{I. 1--388}

1828. Ueber die Gleichungen, mittelst welcher aus den Seiten eines in einen Kreis zu beschreibenden Vielecks der Halbmesser des Kreises und die Fläche des Vielecks gefunden werden kann, \GoV{I}{or-f-MB1-405}{I. 405--438}

1828. Kann von zwei dreiseitigen Pyramiden eine jede in Bezug auf die andere um- und eingeschrieben zugleich heissen?, \GoV{I}{or-f-MB1-439}{I. 439--446}

1829. Von den metrischen Relationen im Gebiete der Lineal-Geometrie, \GoV{I}{or-f-MB1-447}{I. 447--480}

1829. Beweis eines neuen, von Herrn Chasles in der Statik entdeckten Satzes, nebst einigen Zusätzen, \GoV{III}{or-f-MB3-499}{III. 499--506}

1829. Barycentrische Lösung der Aufgabe des Herrn Clausen, \GoV{I}{or-f-MB1-481}{I. 481--488}

1829. Kurze Darstellung der Haupteigenschaften eines Systems von Linsengläsern, \GoV{IV}{or-f-MB4-477}{IV. 477--501}

1830. Beiträge zu der Lehre von den Kettenbrüchen nebst einem Anhange dioptrischen Inhalts, \GoV{IV}{or-f-MB4-503}{IV. 503--539}

1831. Entwickelung der Bedingungen des Gleichgewichts zwischen Kräften, die auf einen freien festen Körper wirken, IV\Sic{126}. \GoV{III}{or-f-MB3-507}{507--522}

1831. Ueber eine besondere Art der Umkehrung der Reihen, \GoV{IV}{or-f-MB4-589}{IV. 589--612}

1833. Ueber eine besondere Art dualer Verhältnisse zwischen Figuren im Raume, \GoV{I}{or-f-MB1-489}{I. 489--515}

\NFolio{MB4}{730}1834. Ueber eine allgemeinere Art der Affinität geometrischer Figuren, \GoV{I}{or-f-MB1-517}{I. 517--544}

1834. Die wahre und die scheinbare Bahn des Halley'schen Kometen [Titel und Inhaltsangabe], \GoV{IV}{or-f-MB4-641}{IV. 641--642}

1837. Ueber den Mittelpunkt nicht paralleler Kräfte, \GoV{III}{or-f-MB3-523}{III. 523--534}

1837. Lehrbuch der Statik, \GoV{III}{or-f-MB3-1}{III. 1--497}

1838. Ueber die Zusammensetzung unendlich kleiner Drehungen, \GoV{I}{or-f-MB1-545}{I. 545--570}

1840. Anwendungen der Statik auf die Lehre von den geometrischen Verwandtschaften, \GoV{III}{or-f-MB3-535}{III. 535--566}

1841. Geometrische Eigenschaften einer Factorentafel, \GoV{IV}{or-f-MB4-613}{IV. 613--624}

1842. Entwickelung einiger trigonometrischer Formeln durch Hülfe der Lehre von den Doppelschnittsverhältnissen, \GoV{I}{or-f-MB1-571}{I. 571--580}

1843. Die vom Herrn Dr. Luchterhand am Schlusse des 23. Bandes mitgetheilte Bedingung, unter welcher fünf Punkte in einer Kugelfläche liegen, aus einem barycentrischen Princip abgeleitet, \GoV{I}{or-f-MB1-581}{I. 581--588}

1843. Die Elemente der Mechanik des Himmels, \GoV{IV}{or-f-MB4-1}{IV. 1--318}

1844. Ueber die Zusammensetzung gerader Linien und eine daraus entspringende neue Begründungsweise des barycentrischen Calculs, \GoV{I}{or-f-MB1-601}{I. 601--612}

1844. Variationum quas elementa motus perturbati planetarum subeunt nova et facilis evolutio, \GoV{IV}{or-f-MB4-325}{IV. 325--342}

1845. Elementare Ableitung des Newton'schen Gesetzes aus den Kepler'schen Gesetzen der Planetenbewegung, \GoV{IV}{or-f-MB4-319}{IV. 320}\Sic{127}--324

1846. Ueber eine neue Behandlungsweise der analytischen Sphärik, \GoV{II}{or-f-MB2-1}{II. 1--54}

1846. Ueber die phoronomische Deutung des Taylor'schen Theorems, \GoV{IV}{or-f-MB4-625}{IV. 635}\Sic{128}--630

1847. Verallgemeinerung des Pascal'schen Theorems, das in einen Kegelschnitt beschriebene Sechseck betreffend, \GoV{I}{or-f-MB1-589}{I. 589--595}

1847. Die Grassmann'sche Lehre von Punktgrössen und den davon abhängigen Grössenformen, \GoV{I}{or-f-MB1-613}{I. 613--633}

1848. Selbstanzeige zur Abhandlung: Ueber die Grundformen der Linien dritter Ordnung, \GoV{II}{or-f-MB2-177}{II. 177--182}

1848. Ueber die Gestalt sphärischer Curven, welche keine merkwürdigen Punkte haben, \GoV{II}{or-f-MB2-183}{II. 183--188}

1848. Einfacher Beweis des von Herrn Geh. Hofrath Schweins im 32. Bande dieses Journals Nr. 25 mitgetheilten statischen Satzes, \GoV{III}{or-f-MB3-567}{III. 567--570}

1849. Ueber das Gesetz der Symmetrie der Krystalle und die Anwendung dieses Gesetzes auf die Eintheilung der Krystalle in Systeme, \GoV{II}{or-f-MB2-349}{II. 349--360}

1850. Ueber einen Beweis des Satzes vom Parallelogramm der Kräfte, \GoV{III}{or-f-MB3-571}{III. 571--580}

1851. Ueber symmetrische Figuren, \GoV{II}{or-f-MB2-361}{II. 361--372}

1852. Ueber die Grundformen der Linien der dritten Ordnung, \GoV{II}{or-f-MB2-89}{II. 89--176}

1852. Beitrag zu der Lehre von der Auflösung numerischer Gleichungen, \GoV{IV}{or-f-MB4-381}{IV. 379}\Sic{129}--386

1852. Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen der Planimetrie zu gelangen, \GoV{II}{or-f-MB2-189}{II. 189--204}

\NFolio{MB4}{731}1853. Ueber eine neue Verwandtschaft zwischen ebenen Figuren, \GoV{II}{or-f-MB2-205}{II. 205--218}

1853. Ueber die Involution von Punkten in einer Ebene, \GoV{II}{or-f-MB2-219}{II. 219--236}

1854. Zwei rein geometrische Beweise des Bodenmiller'schen Satzes, \GoV{II}{or-f-MB2-237}{II. 237--242}

1855. Die Theorie der Kreisverwandtschaft in rein geometrischer Darstellung, \GoV{II}{or-f-MB2-243}{II. 243--314}

1855. Entwickelung der Lehre von den dioptrischen Bildern mit Hülfe der Collineationsverwandtschaft, \GoV{IV}{or-f-MB4-541}{IV. 541--568}

1855. Ueber Erweiterungen des Begriffs der Involution von Punkten, \GoV{II}{or-f-MB2-373}{II. 373--382}

1855. Ueber Involutionen höherer Ordnung, \GoV{II}{or-f-MB2-383}{II. 383--408}

1856. Zu dem Aufsatz des Herrn Dr. Baltzer im Jahrgang 1855 der Berichte S. 62, die Leibniz'sche Quadratur der Sectoren von Kegelschnitten betreffend, \GoV{I}{or-f-MB1-597}{I. 597--600}

1856. Theorie der collinearen Involution von Punktepaaren in einer Ebene und im Raume, \GoV{II}{or-f-MB2-409}{II. 409--432}

1857. Ueber imaginäre Kreise, \GoV{II}{or-f-MB2-315}{II. 315--328}

1858. Ueber conjugirte Kreise, \GoV{II}{or-f-MB2-329}{II. 329--348}

1859. Neuer Beweis des in Hamilton's Lectures on Quaternions aufgestellten associativen Princips bei der Zusammensetzung von Bogen grösster Kreise auf der Kugelfläche, \GoV{II}{or-f-MB2-55}{II. 55--70}

1860. Die Hauptsätze der Astronomie IV. Auflage [Titel und Inhaltsangabe], \GoV{IV}{or-f-MB4-643}{IV. 643--644}

1860. Entwickelung der Grundformeln der sphärischen Trigonometrie in grösstmöglicher Allgemeinheit, \GoV{II}{or-f-MB2-71}{II. 71--88}

1862. Geometrische Entwickelung der Eigenschaften unendlich dünner Strahlenbündel, \GoV{IV}{or-f-MB4-569}{IV. 569--588}

1863. Theorie der elementaren Verwandtschaft, \GoV{II}{or-f-MB2-433}{II. 433--472}

1865. Ueber die Bestimmung des Inhalts eines Polyeders, \GoV{II}{or-f-MB2-473}{II. 473--512}

\Head{\HeadMark{23-h2707}{Mittheilungen aus dem Nachlass}Mittheilungen aus dem Nachlass.}
1. Zur Theorie der Polyeder und der Elementarverwandtschaft, \GoV{II}{or-f-MB2-513}{II. 513--560}

2. Theorie der symmetrischen Figuren, \GoV{II}{or-f-MB2-561}{II. 561--708}

3. Ueber eine akustische Aufgabe, \GoV{IV}{or-f-MB4-631}{IV. 631--638}\Sic{130}

4. Ueber die Berechnung des Reservefonds einer Lebensversicherungsgesellschaft, \GoV{IV}{or-f-MB4-647}{IV. 647--658}

5. Ueber geometrische Addition und Multiplication, \GoV{IV}{or-f-MB4-659}{IV. 658}\Sic{131}--697

\clearpage

\endgroup
\begingroup\EnterLanguage{en}{or}{English}{Original}\EnModtrue
\bookmark[dest=Moebius-I.en-start,level=0]{English AI translation}
\Volume{I}{1}
\DefFig{MB1_026.1}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (19.170,114.602)--(19.170,61.538);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (35.006,111.963)--(35.006,60.843);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (59.037,113.491)--(59.037,59.176);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (18.197,54.314)--(18.197,2.084);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (45.285,51.119)--(45.285,8.196);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (62.510,53.342)--(62.510,1.945);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (9.446,90.358)--(69.872,97.428);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (9.585,102.042)--(69.456,81.567);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (9.724,86.159)--(67.789,66.301);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (9.724,54.037)--(73.345,15.864);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (7.918,5.332)--(70.289,24.792);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (6.529,30.458)--(72.234,50.958);\endgroup
\node at (16.392,94.043) {\footnotesize $A$};
\node at (61.538,99.599) {\footnotesize $B$};
\node at (21.392,51.536) {\footnotesize $A$};
\node at (47.786,35.145) {\footnotesize $B$};
\node at (22.226,101.544) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (62.232,87.514) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (37.506,96.543) {\color[HTML]{00586F}\footnotesize $P$};
\node at (65.288,25.699) {\color[HTML]{00586F}\footnotesize $P$};
\node at (21.531,11.946) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (48.341,21.115) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (15.697,79.596) {\color[HTML]{B25813}\footnotesize $A''$};
\node at (62.510,71.539) {\color[HTML]{B25813}\footnotesize $B''$};
\node at (38.478,80.569) {\color[HTML]{B25813}\footnotesize $P''$};
\node at (14.725,35.839) {\color[HTML]{B25813}\footnotesize $A''$};
\node at (48.758,46.396) {\color[HTML]{B25813}\footnotesize $B''$};
\node at (65.983,45.146) {\color[HTML]{B25813}\footnotesize $P''$};}
\DefFig{MB1_028.2}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (20.395,68.254)--(20.395,3.837);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (37.358,81.380)--(37.358,9.087);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (50.282,86.832)--(50.282,4.645);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (71.889,84.207)--(71.889,2.423);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (92.688,84.611)--(92.688,2.221);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (13.328,52.645)--(57.753,85.609);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (22.011,74.065)--(104.602,54.746);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (8.481,47.307)--(106.420,70.616);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (9.491,27.649)--(105.006,22.109);\endgroup
\node at (15.953,61.792) {\footnotesize $A$};
\node at (30.088,78.149) {\footnotesize $P$};
\node at (54.119,77.745) {\footnotesize $B$};
\node at (96.525,52.099) {\footnotesize $C$};
\node at (15.953,44.830) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (32.310,49.070) {\color[HTML]{00586F}\footnotesize $P'$};
\node at (54.724,53.311) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (75.928,68.052) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (97.131,73.302) {\color[HTML]{00586F}\footnotesize $C'$};
\node at (15.549,22.617) {\color[HTML]{B25813}\footnotesize $A''$};
\node at (32.310,22.011) {\color[HTML]{B25813}\footnotesize $P''$};
\node at (55.330,20.799) {\color[HTML]{B25813}\footnotesize $B''$};
\node at (76.937,18.982) {\color[HTML]{B25813}\footnotesize $Q''$};
\node at (97.736,17.972) {\color[HTML]{B25813}\footnotesize $C''$};}
\DefFig{MB1_030.3}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (20.477,72.665)--(20.477,2.174);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (49.107,74.839)--(49.107,3.443);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (59.799,77.376)--(59.799,5.799);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (79.913,63.604)--(79.913,7.430);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (96.584,63.423)--(96.584,9.966);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (115.067,80.638)--(115.067,4.530);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (94.772,63.604)--(98.396,63.604);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (94.772,38.235)--(98.396,38.235);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (113.255,80.638)--(116.879,80.638);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (10.329,45.884)--(68.678,75.001);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (10.510,63.493)--(124.128,47.359);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (9.785,10.091)--(120.503,21.052);\endgroup
\node at (15.765,53.638) {\footnotesize $A$};
\node at (52.732,71.396) {\footnotesize $P$};
\node at (63.604,76.651) {\footnotesize $B$};
\node at (101.295,38.235) {\footnotesize $C$};
\node at (120.141,78.644) {\footnotesize $D$};
\node at (15.946,67.047) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (44.396,54.362) {\color[HTML]{00586F}\footnotesize $P'$};
\node at (64.691,52.188) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (83.718,48.926) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (100.752,54.906) {\color[HTML]{00586F}\footnotesize $C'$};
\node at (119.235,52.369) {\color[HTML]{00586F}\footnotesize $D'$};
\node at (15.765,14.859) {\color[HTML]{B25813}\footnotesize $A''$};
\node at (44.396,17.758) {\color[HTML]{B25813}\footnotesize $P''$};
\node at (64.510,19.570) {\color[HTML]{B25813}\footnotesize $B''$};
\node at (84.443,21.020) {\color[HTML]{B25813}\footnotesize $Q''$};
\node at (101.295,22.832) {\color[HTML]{B25813}\footnotesize $C''$};
\node at (119.597,24.826) {\color[HTML]{B25813}\footnotesize $D''$};}
\DefFig{MB1_041.4}{%
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (68.533,75.001)--(72.545,39.630);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (68.533,75.001)--(64.985,106.279);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (72.545,39.630)--(76.056,8.679);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (68.533,75.001)--(38.975,29.477);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (68.533,75.001)--(87.778,104.642);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (38.975,29.477)--(25.259,8.352);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (68.533,75.001)--(95.471,29.477);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (68.533,75.001)--(52.641,101.858);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (95.471,29.477)--(108.456,7.533);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (72.545,39.630)--(38.975,29.477);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (72.545,39.630)--(106.443,49.882);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (38.975,29.477)--(14.411,22.047);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (72.545,39.630)--(95.471,29.477);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (72.545,39.630)--(32.260,57.470);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (95.471,29.477)--(121.018,18.163);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (38.975,29.477)--(95.471,29.477);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (38.975,29.477)--(9.334,29.477);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (95.471,29.477)--(123.474,29.477);\endgroup
\node at (63.375,74.510) {\color[HTML]{00586F}\footnotesize $A$};
\node at (37.501,33.734) {\color[HTML]{00586F}\footnotesize $C$};
\node at (98.419,33.407) {\color[HTML]{00586F}\footnotesize $D$};
\node at (76.639,44.215) {\color[HTML]{B25813}\footnotesize $B$};
\node at (64.848,109.882) {\color[HTML]{B25813}\footnotesize $a$};
\node at (76.803,5.240) {\color[HTML]{B25813}\footnotesize $a'$};
\node at (109.391,52.567) {\color[HTML]{B25813}\footnotesize $d$};
\node at (10.153,20.634) {\color[HTML]{B25813}\footnotesize $d'$};
\node at (28.494,58.953) {\color[HTML]{B25813}\footnotesize $e$};
\node at (125.275,17.686) {\color[HTML]{B25813}\footnotesize $e'$};
\node at (90.231,107.426) {\color[HTML]{00586F}\footnotesize $b$};
\node at (20.470,5.568) {\color[HTML]{00586F}\footnotesize $b'$};
\node at (50.601,105.133) {\color[HTML]{00586F}\footnotesize $c$};
\node at (111.683,3.766) {\color[HTML]{00586F}\footnotesize $c'$};
\node at (5.568,29.804) {\color[HTML]{00586F}\footnotesize $f$};
\node at (127.732,29.640) {\color[HTML]{00586F}\footnotesize $f'$};}
\DefFig{MB1_052.5}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (52.321,50.534)--(7.726,1.627);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (23.928,50.534)--(69.105,2.060);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (2.060,13.609)--(79.162,13.609);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (36.432,49.775)--(39.786,23.206);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (40.374,18.543)--(42.510,1.627);\endgroup
\node at (34.376,35.460) {\footnotesize $A$};
\node at (17.025,15.724) {\footnotesize $B$};
\node at (60.077,15.724) {\footnotesize $C$};
\node at (43.268,15.941) {\footnotesize $X$};
\node at (40.340,48.365) {\footnotesize $\overline{A}$};
\node at (20.387,31.014) {\footnotesize $\overline{AB}$};
\node at (60.077,31.014) {\footnotesize $\overline{CA}$};
\node at (40.015,20.821) {\footnotesize $\overline{ABC}$};
\node at (6.290,7.049) {\footnotesize $\overline{B}$};
\node at (37.629,5.856) {\footnotesize $\overline{BC}$};
\node at (72.656,7.374) {\footnotesize $\overline{C}$};}
\DefFig{MB1_056.6}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (80.259,74.798) .. controls (80.259,55.973) and (64.998,40.712) .. (46.173,40.712) .. controls (27.348,40.712) and (12.087,55.973) .. (12.087,74.798) .. controls (12.087,93.623) and (27.348,108.884) .. (46.173,108.884) .. controls (64.998,108.884) and (80.259,93.623) .. (80.259,74.798);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (126.389,74.514) .. controls (126.389,55.681) and (111.122,40.414) .. (92.289,40.414) .. controls (73.456,40.414) and (58.189,55.681) .. (58.189,74.514) .. controls (58.189,93.347) and (73.456,108.614) .. (92.289,108.614) .. controls (111.122,108.614) and (126.389,93.347) .. (126.389,74.514);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (103.353,35.977) .. controls (103.353,17.144) and (88.085,1.877) .. (69.252,1.877) .. controls (50.420,1.877) and (35.152,17.144) .. (35.152,35.977) .. controls (35.152,54.810) and (50.420,70.077) .. (69.252,70.077) .. controls (88.085,70.077) and (103.353,54.810) .. (103.353,35.977);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (95.304,62.000) .. controls (95.304,47.612) and (83.640,35.949) .. (69.252,35.949) .. controls (54.865,35.949) and (43.201,47.612) .. (43.201,62.000) .. controls (43.201,76.388) and (54.865,88.052) .. (69.252,88.052) .. controls (83.640,88.052) and (95.304,76.388) .. (95.304,62.000);\endgroup
\node at (69.679,63.849) {\footnotesize $\overline{\overline{A}}$};
\node at (69.395,92.005) {\footnotesize $\overline{\overline{B}}$};
\node at (42.661,47.211) {\footnotesize $\overline{\overline{C}}$};
\node at (95.418,46.500) {\footnotesize $\overline{\overline{D}}$};
\node at (68.968,80.060) {\color[HTML]{00586F}\footnotesize $\overline{\overline{AB}}$};
\node at (55.601,54.179) {\color[HTML]{00586F}\footnotesize $\overline{\overline{AC}}$};
\node at (82.477,53.752) {\color[HTML]{00586F}\footnotesize $\overline{\overline{AD}}$};
\node at (33.844,80.913) {\color[HTML]{00586F}\footnotesize $\overline{\overline{BC}}$};
\node at (108.216,81.197) {\color[HTML]{00586F}\footnotesize $\overline{\overline{BD}}$};
\node at (69.821,26.165) {\color[HTML]{00586F}\footnotesize $\overline{\overline{CD}}$};
\node at (52.188,71.243) {\color[HTML]{B25813}\footnotesize $\overline{\overline{ABC}}$};
\node at (86.175,71.528) {\color[HTML]{B25813}\footnotesize $\overline{\overline{DAB}}$};
\node at (68.968,41.807) {\color[HTML]{B25813}\footnotesize $\overline{\overline{CDA}}$};
\node at (70.532,113.335) {\color[HTML]{B25813}\footnotesize $\overline{\overline{BCD}}$};
\node at (27.161,38.679) {\color[HTML]{B25813}\footnotesize $\overline{\overline{BCD}}$};
\node at (115.326,39.532) {\color[HTML]{B25813}\footnotesize $\overline{\overline{BCD}}$};
\node at (74.514,49.629) {\footnotesize $a$};
\node at (76.078,99.399) {\footnotesize $a'$};
\node at (76.647,72.665) {\footnotesize $b$};
\node at (32.849,48.491) {\footnotesize $b'$};
\node at (56.170,63.280) {\footnotesize $c$};
\node at (99.399,37.257) {\footnotesize $c'$};
\node at (81.197,89.303) {\footnotesize $d$};
\node at (51.051,37.257) {\footnotesize $d'$};
\node at (57.307,89.303) {\footnotesize $e$};
\node at (87.028,36.973) {\footnotesize $e'$};
\node at (39.106,59.298) {\footnotesize $f$};
\node at (99.826,61.289) {\footnotesize $f'$};}
\DefFig{MB1_085.7}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (4.922,19.294)--(39.804,64.934);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (34.133,66.807)--(54.141,10.238);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (4.387,31.356)--(55.211,31.607);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.44pt] (24.396,2.514) .. controls (22.762,2.506) and (21.175,2.720) .. (19.687,3.149) .. controls (18.200,3.577) and (16.812,4.220) .. (15.572,5.056) .. controls (14.332,5.891) and (13.239,6.920) .. (12.330,8.106) .. controls (11.422,9.292) and (10.698,10.635) .. (10.183,12.091) .. controls (9.668,13.546) and (9.362,15.114) .. (9.276,16.740) .. controls (9.190,18.365) and (9.324,20.050) .. (9.672,21.735) .. controls (10.021,23.420) and (10.584,25.107) .. (11.344,26.737) .. controls (12.103,28.367) and (13.059,29.940) .. (14.177,31.404) .. controls (15.296,32.868) and (16.578,34.221) .. (17.979,35.419) .. controls (19.381,36.616) and (20.902,37.657) .. (22.491,38.507) .. controls (24.080,39.357) and (25.736,40.015) .. (27.404,40.459) .. controls (29.072,40.903) and (30.751,41.133) .. (32.385,41.141) .. controls (34.018,41.149) and (35.606,40.935) .. (37.093,40.507) .. controls (38.581,40.078) and (39.968,39.436) .. (41.209,38.600) .. controls (42.449,37.764) and (43.542,36.736) .. (44.451,35.550) .. controls (45.359,34.364) and (46.083,33.020) .. (46.598,31.565) .. controls (47.113,30.109) and (47.418,28.542) .. (47.504,26.916) .. controls (47.590,25.290) and (47.457,23.606) .. (47.108,21.920) .. controls (46.760,20.235) and (46.196,18.549) .. (45.437,16.919) .. controls (44.677,15.289) and (43.722,13.715) .. (42.603,12.251) .. controls (41.485,10.788) and (40.203,9.434) .. (38.801,8.237) .. controls (37.400,7.039) and (35.879,5.998) .. (34.290,5.148) .. controls (32.701,4.299) and (31.044,3.641) .. (29.376,3.197) .. controls (27.708,2.753) and (26.029,2.523) .. (24.396,2.514);\endgroup
\node at (11.877,33.491) {\color[HTML]{00586F}\footnotesize $A$};
\node at (39.376,60.133) {\color[HTML]{00586F}\footnotesize $B$};
\node at (49.219,33.598) {\color[HTML]{00586F}\footnotesize $C$};}
\DefFig{MB1_086.8}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (21.427,64.055)--(31.968,10.421);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (13.691,59.385)--(80.019,18.812);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (12.229,30.341)--(75.766,30.469);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (18.210,2.859)--(61.277,65.438);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.44pt] (17.398,4.879) .. controls (18.714,7.006) and (19.873,8.928) .. (20.899,10.684) .. controls (21.925,12.440) and (22.819,14.030) .. (23.598,15.487) .. controls (24.378,16.944) and (25.043,18.268) .. (25.608,19.486) .. controls (26.173,20.704) and (26.638,21.816) .. (27.011,22.845) .. controls (27.385,23.875) and (27.668,24.821) .. (27.866,25.704) .. controls (28.063,26.586) and (28.176,27.406) .. (28.206,28.179) .. controls (28.236,28.952) and (28.183,29.678) .. (28.047,30.373) .. controls (27.941,30.908) and (27.787,31.424) .. (27.580,31.928) .. controls (27.373,32.432) and (27.115,32.924) .. (26.802,33.409) .. controls (26.489,33.894) and (26.120,34.373) .. (25.693,34.851) .. controls (25.266,35.329) and (24.779,35.806) .. (24.227,36.289) .. controls (23.675,36.772) and (23.058,37.260) .. (22.368,37.759) .. controls (21.678,38.258) and (20.915,38.768) .. (20.070,39.296) .. controls (19.225,39.823) and (18.298,40.369) .. (17.277,40.938) .. controls (16.257,41.507) and (15.143,42.100) .. (13.922,42.725) .. controls (12.700,43.350) and (11.372,44.005) .. (9.921,44.701) .. controls (8.469,45.396) and (6.895,46.131) .. (5.178,46.914);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (6.114,48.533)--(77.095,20.454);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.44pt] (78.235,21.841) .. controls (77.074,22.359) and (75.972,22.857) .. (74.925,23.337) .. controls (73.878,23.817) and (72.884,24.279) .. (71.940,24.724) .. controls (70.997,25.169) and (70.102,25.599) .. (69.253,26.014) .. controls (68.404,26.429) and (67.601,26.831) .. (66.839,27.220) .. controls (66.076,27.609) and (65.356,27.986) .. (64.673,28.352) .. controls (63.991,28.719) and (63.346,29.075) .. (62.737,29.422) .. controls (62.128,29.769) and (61.553,30.108) .. (61.011,30.439) .. controls (59.695,31.244) and (58.570,32.007) .. (57.603,32.750) .. controls (56.636,33.492) and (55.829,34.214) .. (55.157,34.935) .. controls (54.486,35.656) and (53.951,36.376) .. (53.538,37.116) .. controls (53.124,37.856) and (52.833,38.616) .. (52.654,39.416) .. controls (52.476,40.216) and (52.411,41.057) .. (52.458,41.962) .. controls (52.505,42.867) and (52.663,43.836) .. (52.937,44.896) .. controls (53.212,45.956) and (53.602,47.107) .. (54.119,48.381) .. controls (54.637,49.655) and (55.281,51.053) .. (56.070,52.612) .. controls (56.859,54.172) and (57.793,55.893) .. (58.898,57.825) .. controls (60.003,59.756) and (61.278,61.898) .. (62.761,64.309);\endgroup
\node at (23.527,32.832) {\color[HTML]{00586F}\footnotesize $A$};
\node at (27.515,47.586) {\color[HTML]{00586F}\footnotesize $B$};
\node at (62.341,32.832) {\color[HTML]{00586F}\footnotesize $C$};}
\DefFig{MB1_086.9}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (10.091,2.106)--(42.237,64.200);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (34.308,63.519)--(78.131,4.657);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (5.766,24.995)--(76.545,24.747);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.44pt] (14.474,6.259) .. controls (16.818,13.662) and (19.297,19.889) .. (21.911,24.938) .. controls (33.155,46.657) and (46.898,46.609) .. (63.139,24.794) .. controls (66.955,19.668) and (70.910,13.339) .. (75.003,5.808);\endgroup
\node at (19.172,27.966) {\color[HTML]{00586F}\footnotesize $A$};
\node at (39.065,51.895) {\color[HTML]{00586F}\footnotesize $B$};
\node at (66.166,27.533) {\color[HTML]{00586F}\footnotesize $C$};}
\DefFig{MB1_089.10}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (7.918,7.054)--(34.119,62.048);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (34.119,62.048)--(69.821,7.558);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (69.821,7.558)--(7.918,7.054);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (7.918,7.054)--(55.076,30.062);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (69.821,7.558)--(26.521,46.099);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (7.918,7.054)--(44.625,46.014);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (69.821,7.558)--(18.870,30.041);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (34.119,62.048)--(39.188,7.309);\endgroup
\node at (6.910,4.319) {\footnotesize $A$};
\node at (34.119,65.071) {\footnotesize $B$};
\node at (71.405,5.183) {\footnotesize $C$};
\node at (23.610,47.651) {\color[HTML]{00586F}\footnotesize $H$};
\node at (57.729,31.528) {\color[HTML]{00586F}\footnotesize $G$};
\node at (47.507,46.788) {\color[HTML]{B25813}\footnotesize $X$};
\node at (39.158,4.607) {\color[HTML]{B25813}\footnotesize $Y$};
\node at (16.124,30.952) {\color[HTML]{B25813}\footnotesize $Z$};
\node at (40.021,37.142) {\footnotesize $R$};
\node at (35.990,17.995) {\footnotesize $Q$};
\node at (25.481,30.520) {\footnotesize $P$};}
\DefFig{MB1_094.11}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (39.685,8.604)--(87.447,9.131);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (87.447,9.131)--(105.709,60.932);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (105.709,60.932)--(50.396,89.905);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (50.396,89.905)--(11.238,62.150);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.38pt] (39.685,8.604)--(97.564,37.829);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (65.237,8.886)--(105.709,60.932);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.38pt] (65.237,8.886)--(74.180,77.446);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (81.395,29.665)--(50.396,89.905);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.38pt] (81.395,29.665)--(30.901,76.087);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (70.667,50.512)--(18.438,67.253);\endgroup
\node at (35.646,8.253) {\footnotesize $A$};
\node at (89.554,6.673) {\footnotesize $B$};
\node at (108.869,61.283) {\footnotesize $C$};
\node at (50.923,93.768) {\footnotesize $D$};
\node at (15.101,69.711) {\footnotesize $E$};
\node at (64.795,4.917) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (101.670,37.402) {\color[HTML]{00586F}\footnotesize $C'$};
\node at (76.911,80.774) {\color[HTML]{00586F}\footnotesize $D'$};
\node at (26.515,78.842) {\color[HTML]{00586F}\footnotesize $E'$};
\node at (84.988,25.286) {\color[HTML]{B25813}\footnotesize $C''$};
\node at (75.330,52.152) {\color[HTML]{B25813}\footnotesize $D''$};
\node at (54.961,60.580) {\color[HTML]{B25813}\footnotesize $E''$};}
\DefFig{MB1_097.12}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (11.455,8.395)--(128.231,7.997);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (29.910,8.332)--(61.570,68.570);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (61.570,68.570)--(100.389,8.092);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (34.394,16.864)--(94.821,57.911);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (94.821,57.911)--(92.971,15.910);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (65.388,8.211) .. controls (63.797,8.216) and (62.206,8.327) .. (60.616,8.442);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (60.616,8.442) .. controls (58.441,8.599) and (56.267,9.549) .. (54.093,10.182);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (54.093,10.182) .. controls (51.441,10.954) and (48.789,11.680) .. (46.138,12.569);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (46.138,12.569) .. controls (42.223,13.880) and (38.309,14.716) .. (34.394,16.864);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (34.394,16.864) .. controls (29.930,19.314) and (25.465,22.019) .. (21.001,24.978);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (65.388,8.211) .. controls (66.979,8.206) and (68.570,8.305) .. (70.161,8.702);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (70.161,8.702) .. controls (72.336,9.243) and (74.510,10.033) .. (76.684,10.659);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (76.684,10.659) .. controls (79.495,11.469) and (82.306,12.754) .. (85.116,14.160);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (85.116,14.160) .. controls (87.786,15.494) and (90.455,17.267) .. (93.125,19.410);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (93.125,19.410) .. controls (99.259,24.333) and (105.392,29.689) .. (111.526,35.478);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (65.388,8.211) .. controls (63.797,8.216) and (62.206,8.327) .. (60.616,8.734);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (60.616,8.734) .. controls (58.441,9.291) and (56.267,10.672) .. (54.093,11.455);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (54.093,11.455) .. controls (51.441,12.409) and (48.789,13.868) .. (46.138,15.273);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (46.138,15.273) .. controls (43.513,16.664) and (40.888,17.729) .. (38.263,19.492);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (38.263,19.492) .. controls (33.675,22.572) and (29.088,25.886) .. (24.501,29.433);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (65.388,8.211) .. controls (66.979,8.206) and (68.570,8.305) .. (70.161,8.409);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (70.161,8.409) .. controls (72.336,8.552) and (74.510,9.226) .. (76.684,9.705);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (76.684,9.705) .. controls (79.495,10.323) and (82.306,11.585) .. (85.116,12.569);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (85.116,12.569) .. controls (87.734,13.485) and (90.352,14.563) .. (92.971,15.910);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (92.971,15.910) .. controls (99.474,19.254) and (105.977,22.860) .. (112.481,26.728);\endgroup
\node at (8.114,9.705) {\footnotesize $\mathrm{I}$};
\node at (129.663,11.137) {\footnotesize $\mathrm{I}$};
\node at (15.432,25.774) {\color[HTML]{00586F}\footnotesize $\mathrm{II}$};
\node at (113.276,38.660) {\color[HTML]{00586F}\footnotesize $\mathrm{II}$};
\node at (21.796,33.410) {\color[HTML]{B25813}\footnotesize $\mathrm{III}$};
\node at (117.254,29.910) {\color[HTML]{B25813}\footnotesize $\mathrm{III}$};
\node at (64.434,4.136) {\footnotesize $\mathfrak{A}$};
\node at (121.390,11.932) {\footnotesize $\mathfrak{B}$};
\node at (66.184,68.729) {\footnotesize $\mathfrak{C}$};
\node at (95.935,61.570) {\footnotesize $\mathfrak{D}$};
\node at (29.115,3.659) {\footnotesize $\mathfrak{B}_{1}$};
\node at (103.731,12.409) {\footnotesize $\mathfrak{B}'$};
\node at (27.205,14.478) {\color[HTML]{00586F}\footnotesize $\mathfrak{C}_{1}$};
\node at (86.230,21.160) {\color[HTML]{00586F}\footnotesize $\mathfrak{C}'$};
\node at (43.225,19.509) {\color[HTML]{B25813}\footnotesize $\mathfrak{D}_{1}$};
\node at (91.480,10.978) {\color[HTML]{B25813}\footnotesize $\mathfrak{D}'$};}
\DefFig{MB1_100.13}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (5.468,11.450)--(68.185,11.108);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (36.912,62.204)--(22.557,9.484);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (35.374,11.287) .. controls (34.349,11.292) and (33.324,11.283) .. (32.298,11.191) .. controls (31.187,11.091) and (30.077,10.912) .. (28.966,10.721) .. controls (27.684,10.500) and (26.402,10.265) .. (25.121,10.016) .. controls (24.266,9.849) and (23.412,9.674) .. (22.557,9.484) .. controls (20.421,9.011) and (18.285,8.446) .. (16.149,7.800) .. controls (12.475,6.688) and (8.801,5.358) .. (5.127,3.930);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (36.912,62.204)--(49.387,13.842);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (35.374,11.287) .. controls (36.495,11.281) and (37.616,11.290) .. (38.737,11.404) .. controls (39.952,11.526) and (41.166,11.751) .. (42.381,12.009) .. controls (43.782,12.307) and (45.183,12.647) .. (46.585,13.025) .. controls (47.519,13.277) and (48.453,13.548) .. (49.387,13.842) .. controls (51.723,14.577) and (54.058,15.459) .. (56.394,16.455) .. controls (59.356,17.718) and (62.318,19.152) .. (65.280,20.678);\endgroup
\node at (35.887,7.690) {\footnotesize $\mathfrak{A}$};
\node at (68.869,7.690) {\footnotesize $\mathfrak{B}$};
\node at (18.456,14.867) {\footnotesize $\mathfrak{B}_1$};
\node at (50.413,7.519) {\footnotesize $\mathfrak{B}'$};
\node at (36.912,65.280) {\color[HTML]{B25813}\footnotesize $\mathfrak{D}$};
\node at (21.703,5.127) {\color[HTML]{00586F}\footnotesize $\mathfrak{D}_1$};
\node at (53.147,18.798) {\color[HTML]{00586F}\footnotesize $\mathfrak{D}'$};}
\DefFig{MB1_101.14}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (9.038,14.600)--(61.006,14.339);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (20.335,60.659)--(25.550,12.340);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (9.038,14.600) .. controls (9.038,14.600) and (10.371,14.558) .. (13.036,14.751) .. controls (15.701,14.944) and (19.698,15.302) .. (25.028,17.172) .. controls (27.693,18.107) and (30.692,19.443) .. (34.023,21.535) .. controls (36.915,23.351) and (40.058,25.737) .. (43.452,29.026);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (9.038,14.600) .. controls (9.038,14.600) and (10.414,14.627) .. (13.166,14.460) .. controls (15.918,14.292) and (20.046,13.999) .. (25.550,12.340) .. controls (28.302,11.511) and (31.398,10.318) .. (34.838,8.431) .. controls (37.301,7.079) and (39.941,5.369) .. (42.757,3.129);\endgroup
\node at (5.040,16.512) {\footnotesize $\mathfrak{A}$};
\node at (64.135,14.252) {\footnotesize $\mathfrak{C}$};
\node at (28.957,16.729) {\footnotesize $\mathfrak{C}'$};
\node at (19.640,64.135) {\color[HTML]{B25813}\footnotesize $\mathfrak{D}$};
\node at (24.159,8.169) {\color[HTML]{00586F}\footnotesize $\mathfrak{D}_1$};
\node at (28.504,22.247) {\color[HTML]{00586F}\footnotesize $\mathfrak{D}'$};}
\DefFig{MB1_101.15}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (4.703,7.838)--(79.254,8.012);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (51.907,7.949)--(43.720,48.423);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (27.695,42.153)--(52.429,18.572);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (7.490,7.845) .. controls (11.322,7.854) and (15.154,8.148) .. (18.986,8.776) .. controls (23.050,9.443) and (27.115,10.484) .. (31.179,11.971) .. controls (34.663,13.246) and (38.146,14.849) .. (41.630,16.837) .. controls (44.127,18.261) and (46.623,19.883) .. (49.120,21.727) .. controls (52.255,24.043) and (55.391,26.710) .. (58.526,29.785);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (7.490,7.845) .. controls (7.490,7.845) and (8.266,7.805) .. (9.820,7.952) .. controls (11.062,8.069) and (12.802,8.343) .. (15.038,8.892) .. controls (16.716,9.304) and (18.673,9.858) .. (20.909,10.600) .. controls (23.146,11.341) and (25.662,12.258) .. (28.457,13.563) .. controls (31.253,14.868) and (34.328,16.552) .. (37.683,19.155) .. controls (39.919,20.890) and (42.280,23.040) .. (44.765,25.879) .. controls (47.359,28.841) and (50.088,32.550) .. (52.952,37.450);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (7.490,7.845) .. controls (7.490,7.845) and (8.426,7.843) .. (10.299,7.875) .. controls (11.797,7.900) and (13.894,7.936) .. (16.590,8.096) .. controls (18.612,8.215) and (20.972,8.409) .. (23.668,8.779) .. controls (26.364,9.150) and (29.398,9.698) .. (32.768,10.565) .. controls (36.139,11.432) and (39.846,12.615) .. (43.891,14.329) .. controls (46.587,15.472) and (49.433,16.852) .. (52.429,18.572) .. controls (55.626,20.408) and (58.994,22.628) .. (62.532,25.431);\endgroup
\node at (8.535,4.529) {\footnotesize $\mathfrak{A}$};
\node at (77.164,4.529) {\footnotesize $\mathfrak{C}$};
\node at (52.778,4.529) {\footnotesize $\mathfrak{C}'$};
\node at (43.894,51.733) {\footnotesize $\mathfrak{E}$};
\node at (24.037,43.023) {\footnotesize $\mathfrak{F}$};
\node at (38.669,25.605) {\color[HTML]{00586F}\footnotesize $\mathfrak{F}_1$};
\node at (55.391,15.154) {\color[HTML]{00586F}\footnotesize $\mathfrak{F}'$};
\node at (50.962,25.044) {\color[HTML]{B25813}\footnotesize $\mathfrak{E}_{\prime}$};}
\DefFig{MB1_104.16}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (5.691,6.402)--(74.744,6.730);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (6.457,13.679) .. controls (8.317,11.814) and (10.177,10.479) .. (12.038,9.379) .. controls (14.190,8.108) and (16.342,7.178) .. (18.495,6.463) .. controls (21.413,5.492) and (24.331,4.921) .. (27.249,4.641) .. controls (30.313,4.347) and (33.378,4.379) .. (36.442,4.704) .. controls (39.506,5.030) and (42.570,5.650) .. (45.634,6.592) .. controls (48.772,7.556) and (51.909,8.852) .. (55.046,10.613) .. controls (57.453,11.964) and (59.861,13.580) .. (62.269,15.662) .. controls (64.348,17.461) and (66.427,19.547) .. (68.506,22.544) .. controls (69.236,23.595) and (69.965,24.761) .. (70.695,26.189) .. controls (71.096,26.975) and (71.498,27.837) .. (71.899,28.869) .. controls (72.191,29.620) and (72.482,30.450) .. (72.774,31.517);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (7.879,19.479) .. controls (10.834,14.445) and (14.445,9.302) .. (18.495,6.463) .. controls (26.593,0.875) and (34.144,1.204) .. (45.634,6.592) .. controls (55.046,10.943) and (63.472,17.838) .. (68.506,22.544) .. controls (71.352,25.170) and (73.759,27.796) .. (75.620,30.642);\endgroup
\node at (16.634,3.392) {\footnotesize $\mathfrak{A}$};
\node at (45.963,3.283) {\footnotesize $\mathfrak{A}'$};
\node at (70.804,19.261) {\footnotesize $\mathfrak{A}''$};
\node at (65.552,3.830) {\footnotesize $\mathfrak{B}$};
\node at (3.392,6.676) {\footnotesize $\mathrm{I}^{*}$};
\node at (78.793,7.442) {\footnotesize $\mathrm{I}^{*}$};
\node at (3.392,13.570) {\color[HTML]{00586F}\footnotesize $\mathrm{II}^{*}$};
\node at (69.053,32.502) {\color[HTML]{00586F}\footnotesize $\mathrm{II}^{*}$};
\node at (4.487,20.902) {\color[HTML]{B25813}\footnotesize $\mathrm{III}^{*}$};
\node at (79.231,29.438) {\color[HTML]{B25813}\footnotesize $\mathrm{III}^{*}$};}
\DefFig{MB1_107.17}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (5.108,9.025)--(78.500,8.940);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (15.666,3.406) .. controls (18.901,5.619) and (21.626,7.322) .. (25.031,9.002) .. controls (30.140,11.920) and (35.078,12.260) .. (40.357,8.984) .. controls (45.465,5.960) and (49.552,5.790) .. (55.852,8.966) .. controls (60.280,11.239) and (64.366,14.644) .. (67.942,17.709);\endgroup
\node at (21.966,12.601) {\footnotesize $\mathfrak{A}$};
\node at (43.592,12.601) {\footnotesize $\mathfrak{A}'$};
\node at (58.331,13.516) {\footnotesize $\mathfrak{A}''$};
\node at (82.113,5.842) {\footnotesize $\mathfrak{B}$};}
\DefFig{MB1_107.18}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (4.457,16.401)--(78.439,16.668);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (41.002,43.676)--(33.693,16.506);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (41.002,43.676)--(11.053,4.635);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (41.002,43.676)--(57.759,16.593);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (53.303,41.358) .. controls (47.954,31.732) and (42.428,24.958) .. (33.693,16.506) .. controls (25.136,8.557) and (17.114,6.596) .. (11.053,4.635) .. controls (17.470,9.448) and (26.206,13.905) .. (33.693,16.506) .. controls (41.537,19.253) and (46.707,19.431) .. (57.759,16.593) .. controls (65.247,13.370) and (70.595,10.874) .. (77.369,6.774);\endgroup
\node at (30.662,20.144) {\footnotesize $\mathfrak{A}$};
\node at (35.832,12.657) {\footnotesize $\mathfrak{A}'$};
\node at (56.868,12.657) {\footnotesize $\mathfrak{A}''$};
\node at (76.478,12.657) {\footnotesize $\mathfrak{C}$};
\node at (44.924,44.924) {\color[HTML]{B25813}\footnotesize $\mathfrak{D}$};}
\DefFig{MB1_108.19}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (3.864,10.123)--(78.199,10.200);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (35.700,29.982) .. controls (30.909,23.491) and (24.882,15.300) .. (19.009,10.138) .. controls (14.064,5.873) and (7.573,1.236) .. (6.336,3.400) .. controls (5.100,5.564) and (12.054,8.036) .. (19.009,10.138) .. controls (27.354,12.673) and (33.691,14.682) .. (40.336,10.161) .. controls (46.518,7.109) and (51.154,5.873) .. (59.190,10.180) .. controls (65.372,13.754) and (70.008,17.927) .. (75.572,22.873);\endgroup
\node at (15.609,13.445) {\footnotesize $\mathfrak{A}$};
\node at (20.400,6.491) {\footnotesize $\mathfrak{A}'$};
\node at (43.118,14.064) {\footnotesize $\mathfrak{A}''$};
\node at (57.181,13.909) {\footnotesize $\mathfrak{A}'''$};
\node at (78.199,13.600) {\footnotesize $\mathfrak{C}$};}
\DefFig{MB1_111.20}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (12.446,63.145)--(47.615,63.367);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.36pt,dash pattern=on 2.25pt off 1.50pt] (47.615,63.367)--(87.580,63.619);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (87.580,63.619)--(130.057,63.887);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.33pt] (12.104,49.671)--(37.339,64.755);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (37.339,64.755)--(52.982,74.106);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.33pt] (12.675,45.217)--(35.740,69.304);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (35.740,69.304)--(43.619,77.532);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.33pt] (129.486,61.203)--(82.214,74.710);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (82.214,74.710)--(72.736,77.418);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.33pt] (120.694,59.262)--(82.214,77.564);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (82.214,77.564)--(73.878,81.528);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (11.989,56.465) .. controls (14.273,56.465) and (19.297,56.408) .. (23.412,56.431) .. controls (28.889,55.837) and (36.425,55.152) .. (42.591,54.010);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (42.591,54.010) .. controls (44.647,53.633) and (46.702,53.325) .. (48.529,52.982);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (11.989,58.920) .. controls (14.844,58.920) and (21.581,58.691) .. (25.463,58.573) .. controls (31.401,58.235) and (38.709,57.664) .. (44.418,56.979);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (44.418,56.979) .. controls (47.159,56.636) and (49.785,56.522) .. (52.525,56.179);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (78.902,70.338) .. controls (84.840,70.452) and (90.777,70.452) .. (97.243,70.416) .. controls (102.653,70.567) and (109.047,70.567) .. (114.871,70.681);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (78.217,73.878) .. controls (82.328,73.650) and (87.009,73.421) .. (91.919,72.948) .. controls (98.656,72.850) and (107.334,72.850) .. (114.642,72.965);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (21.353,6.737)--(116.127,6.566);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (26.605,6.727)--(98.999,27.126);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (89.065,39.051)--(116.127,6.566);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (29.231,9.540)--(87.238,9.435);\endgroup
\node at (35.655,60.767) {\footnotesize $\mathfrak{B}_1$};
\node at (119.536,62.052) {\footnotesize $\mathfrak{B}'$};
\node at (56.293,77.075) {\footnotesize $\mathfrak{C}$};
\node at (69.082,75.933) {\footnotesize $\mathfrak{C}$};
\node at (43.505,80.729) {\footnotesize $\mathfrak{D}$};
\node at (70.338,84.269) {\footnotesize $\mathfrak{D}$};
\node at (23.491,53.349) {\color[HTML]{00586F}\footnotesize $\mathfrak{C}_1$};
\node at (92.376,66.913) {\color[HTML]{00586F}\footnotesize $\mathfrak{C}'$};
\node at (25.033,61.245) {\color[HTML]{B25813}\footnotesize $\mathfrak{D}_1$};
\node at (93.746,77.532) {\color[HTML]{B25813}\footnotesize $\mathfrak{D}'$};
\node at (7.422,64.743) {\footnotesize $\mathrm{I}$};
\node at (131.998,65.771) {\footnotesize $\mathrm{I}$};
\node at (6.623,54.238) {\color[HTML]{00586F}\footnotesize $\mathrm{II}$};
\node at (116.087,70.896) {\color[HTML]{00586F}\footnotesize $\mathrm{II}$};
\node at (6.737,59.719) {\color[HTML]{B25813}\footnotesize $\mathrm{III}$};
\node at (116.458,74.042) {\color[HTML]{B25813}\footnotesize $\mathrm{III}$};
\node at (23.979,3.540) {\footnotesize $A$};
\node at (103.452,29.688) {\footnotesize $M$};
\node at (117.511,6.952) {\footnotesize $N$};
\node at (35.169,13.360) {\color[HTML]{00586F}\footnotesize $B$};}
\DefFig{MB1_113.21}{%
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (4.880,9.522)--(43.573,8.660);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (43.573,8.660)--(72.753,8.010);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (72.753,8.010)--(111.766,7.142);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (4.999,3.452)--(29.604,19.525);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (29.604,19.525)--(43.445,28.566);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (111.885,2.976)--(88.941,15.682);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (88.941,15.682)--(74.273,23.805);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (5.594,14.164) .. controls (13.688,14.164) and (24.400,13.688) .. (27.852,14.164);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (27.852,14.164) .. controls (33.446,14.402) and (39.279,15.116) .. (43.921,16.188);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (72.725,15.950) .. controls (78.677,14.402) and (85.223,13.212) .. (90.341,12.617);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (90.341,12.617) .. controls (96.531,11.784) and (104.982,11.665) .. (111.766,11.665);\endgroup
\node at (47.135,29.043) {\footnotesize $\mathfrak{D}$};
\node at (74.749,27.019) {\footnotesize $\mathfrak{D}$};
\node at (22.009,17.11) {\color[HTML]{00586F}\footnotesize $\mathfrak{D}_1$};
\node at (99.863,15.831) {\color[HTML]{00586F}\footnotesize $\mathfrak{D}'$};
\node at (16.664,5.237) {\color[HTML]{B25813}\footnotesize $\mathfrak{B}_1$};
\node at (103.773,5.078) {\color[HTML]{B25813}\footnotesize $\mathfrak{B}'$};}
\DefFig{MB1_114.22}{%
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (6.435,20.145)--(83.976,20.405);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (83.976,20.405)--(131.501,20.565);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (5.876,3.917)--(48.633,32.321);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (48.633,32.321)--(85.056,56.517);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (6.715,25.181) .. controls (19.865,25.461) and (36.093,25.741) .. (46.165,26.300);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (46.165,26.300) .. controls (58.756,27.140) and (76.103,29.658) .. (87.294,31.336);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (5.876,14.549) .. controls (19.865,14.829) and (38.891,13.430) .. (52.321,12.870);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (52.321,12.870) .. controls (64.352,12.311) and (75.823,10.912) .. (87.294,9.233);\endgroup
\node at (89.253,56.238) {\footnotesize $\mathfrak{D}$};
\node at (36.093,31.896) {\color[HTML]{00586F}\footnotesize $\mathfrak{D}'$};
\node at (23.877,7.183) {\color[HTML]{00586F}\footnotesize $\mathfrak{D}_1$};
\node at (31.600,17.200) {\color[HTML]{B25813}\footnotesize $\mathfrak{C}'$};
\node at (125.905,25.461) {\color[HTML]{B25813}\footnotesize $\mathfrak{C}$};}
\DefFig{MB1_114.23}{%
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (4.043,8.520)--(57.587,8.104);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (57.587,8.104)--(78.410,7.942);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (3.466,3.321)--(51.443,24.657);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (51.443,24.657)--(67.435,31.768);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (16.462,2.455)--(47.023,30.665);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (47.023,30.665)--(57.761,40.577);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (19.494,19.783) .. controls (27.292,20.072) and (37.833,20.216) .. (43.176,20.361);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (43.176,20.361) .. controls (49.385,20.649) and (56.316,20.938) .. (62.237,21.083);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (8.953,11.552) .. controls (19.350,11.841) and (34.512,12.130) .. (41.732,12.274);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (41.732,12.274) .. controls (49.241,12.419) and (57.616,12.707) .. (62.237,12.707);\endgroup
\node at (70.035,31.913) {\footnotesize $\mathfrak{E}$};
\node at (60.215,40.577) {\footnotesize $\mathfrak{F}$};
\node at (31.842,13.911) {\footnotesize $\mathfrak{E}'$};
\node at (33.068,23.104) {\color[HTML]{00586F}\footnotesize $\mathfrak{F}'$};
\node at (26.714,4.621) {\color[HTML]{00586F}\footnotesize $\mathfrak{F}_1$};
\node at (17.48,6.244) {\color[HTML]{B25813}\footnotesize $\mathfrak{C}'$};
\node at (79.421,10.974) {\color[HTML]{B25813}\footnotesize $\mathfrak{C}$};}
\DefFig{MB1_115.24}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (17.053,5.430)--(28.893,5.356);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (28.893,5.356)--(51.662,5.213);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (51.662,5.213)--(62.592,5.145);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (17.053,5.430)--(14.824,17.987);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (14.824,17.987)--(10.588,41.844);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (10.588,41.844)--(5.907,68.213);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (62.592,5.145)--(60.028,19.584);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (60.028,19.584)--(55.458,45.325);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (55.458,45.325)--(51.445,67.927);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (8.098,60.972) .. controls (8.955,56.018) and (10.480,50.683) .. (11.813,46.968);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (51.064,61.829) .. controls (52.017,58.114) and (52.684,52.112) .. (52.779,48.968);\endgroup
\node at (3.715,66.021) {\color[HTML]{B25813}\footnotesize $\mathfrak{C}_1$};
\node at (55.065,65.259) {\color[HTML]{B25813}\footnotesize $\mathfrak{C}'$};
\node at (16.863,2.763) {\footnotesize $Q_{\prime}$};
\node at (63.354,2.763) {\footnotesize $Q'$};
\node at (39.441,2.668) {\footnotesize $\mathfrak{C}$};}
\DefFig{MB1_121.25}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (5.189,5.766)--(77.698,6.199);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (77.698,6.199)--(34.597,22.632);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (34.597,22.632)--(5.189,5.766);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (5.189,5.766)--(36.182,57.949);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (77.698,6.199)--(36.182,57.949);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (34.597,22.632)--(36.182,57.949);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (5.189,5.766) .. controls (8.080,5.783) and (11.014,5.857) .. (13.920,5.998) .. controls (16.826,6.140) and (19.704,6.349) .. (22.463,6.635) .. controls (25.222,6.921) and (27.862,7.284) .. (30.284,7.723) .. controls (32.707,8.162) and (34.911,8.679) .. (36.809,9.264) .. controls (38.707,9.848) and (40.298,10.501) .. (41.525,11.205) .. controls (42.752,11.909) and (43.614,12.663) .. (44.096,13.443) .. controls (44.579,14.224) and (44.683,15.031) .. (44.437,15.840) .. controls (44.190,16.649) and (43.595,17.459) .. (42.712,18.249) .. controls (41.829,19.039) and (40.660,19.809) .. (39.281,20.543) .. controls (37.902,21.278) and (36.315,21.977) .. (34.597,22.632);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (77.698,6.199) .. controls (74.807,7.301) and (72.071,8.464) .. (69.487,9.688) .. controls (66.903,10.912) and (64.472,12.198) .. (62.192,13.545) .. controls (59.912,14.892) and (57.784,16.300) .. (55.806,17.770) .. controls (53.827,19.241) and (52.000,20.773) .. (50.322,22.367) .. controls (48.643,23.962) and (47.115,25.619) .. (45.735,27.339) .. controls (44.355,29.059) and (43.124,30.841) .. (42.042,32.688) .. controls (40.960,34.534) and (40.026,36.444) .. (39.241,38.419) .. controls (38.456,40.393) and (37.819,42.432) .. (37.330,44.536) .. controls (36.842,46.640) and (36.502,48.809) .. (36.310,51.044) .. controls (36.119,53.279) and (36.076,55.581) .. (36.182,57.949);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.42pt,dash pattern=on 2.25pt off 1.50pt] (5.189,5.766) .. controls (8.527,5.786) and (11.837,5.862) .. (15.045,6.002) .. controls (18.253,6.142) and (21.358,6.346) .. (24.278,6.621) .. controls (27.198,6.896) and (29.933,7.240) .. (32.402,7.655) .. controls (34.871,8.070) and (37.073,8.555) .. (38.941,9.104) .. controls (40.810,9.653) and (42.345,10.266) .. (43.504,10.931) .. controls (44.664,11.596) and (45.448,12.313) .. (45.849,13.065) .. controls (46.249,13.818) and (46.266,14.605) .. (45.922,15.409) .. controls (45.578,16.213) and (44.875,17.034) .. (43.862,17.853) .. controls (42.848,18.672) and (41.525,19.489) .. (39.958,20.290) .. controls (38.391,21.091) and (36.581,21.875) .. (34.597,22.632);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.42pt,dash pattern=on 2.25pt off 1.50pt] (77.698,6.199) .. controls (74.360,7.471) and (71.324,8.748) .. (68.537,10.040) .. controls (65.750,11.333) and (63.212,12.641) .. (60.885,13.975) .. controls (58.558,15.309) and (56.442,16.670) .. (54.507,18.068) .. controls (52.573,19.466) and (50.821,20.901) .. (49.231,22.386) .. controls (47.641,23.870) and (46.213,25.404) .. (44.933,27.000) .. controls (43.653,28.596) and (42.520,30.254) .. (41.526,31.991) .. controls (40.532,33.727) and (39.677,35.541) .. (38.957,37.452) .. controls (38.236,39.363) and (37.651,41.371) .. (37.201,43.498) .. controls (36.751,45.626) and (36.436,47.873) .. (36.263,50.271) .. controls (36.091,52.668) and (36.059,55.214) .. (36.182,57.949);\endgroup
\node at (2.451,5.045) {\footnotesize $A$};
\node at (79.716,3.604) {\footnotesize $B$};
\node at (32.146,24.938) {\footnotesize $C$};
\node at (36.182,60.976) {\footnotesize $D$};
\node at (40.074,13.983) {\color[HTML]{00586F}\footnotesize $K$};
\node at (49.588,30.272) {\color[HTML]{00586F}\footnotesize $L$};
\node at (50.021,12.541) {\color[HTML]{B25813}\footnotesize $K'$};
\node at (40.363,26.956) {\color[HTML]{B25813}\footnotesize $L'$};}
\DefFig{MB1_133.26}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (1.146,21.834)--(79.366,23.086);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (41.865,44.165)--(42.538,2.121);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (65.352,22.861) .. controls (65.474,15.211) and (55.213,8.844) .. (42.433,8.640) .. controls (29.653,8.435) and (19.194,14.471) .. (19.072,22.121) .. controls (18.949,29.771) and (29.210,36.138) .. (41.990,36.343) .. controls (54.770,36.547) and (65.229,30.511) .. (65.352,22.861);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (7.316,43.703)--(72.498,4.081);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (26.112,32.278)--(36.165,15.243);\endgroup
\node at (16.787,24.610) {\color[HTML]{00586F}\footnotesize $P$};
\node at (67.962,25.099) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (44.493,40.093) {\color[HTML]{00586F}\footnotesize $R$};
\node at (44.982,5.215) {\color[HTML]{00586F}\footnotesize $S$};
\node at (44.819,25.425) {\footnotesize $A$};
\node at (25.914,35.855) {\footnotesize $T$};
\node at (36.979,12.635) {\color[HTML]{B25813}\footnotesize $N$};}
\DefFig{MB1_134.27}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (5.201,27.436)--(78.407,27.436);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (41.869,52.922)--(41.869,2.991);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (6.501,3.268)--(77.367,51.693);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (5.331,50.013) .. controls (8.075,47.939) and (10.443,46.098) .. (12.508,44.431) .. controls (14.574,42.765) and (16.337,41.274) .. (17.854,39.911) .. controls (19.370,38.548) and (20.639,37.314) .. (21.700,36.169) .. controls (22.761,35.024) and (23.615,33.970) .. (24.288,32.972) .. controls (24.961,31.974) and (25.453,31.033) .. (25.779,30.120) .. controls (26.105,29.207) and (26.266,28.322) .. (26.266,27.436) .. controls (26.266,26.550) and (26.105,25.665) .. (25.779,24.752) .. controls (25.453,23.839) and (24.961,22.898) .. (24.288,21.900) .. controls (23.615,20.902) and (22.761,19.848) .. (21.700,18.703) .. controls (20.639,17.558) and (19.370,16.324) .. (17.854,14.961) .. controls (16.337,13.598) and (14.574,12.107) .. (12.508,10.441) .. controls (10.443,8.774) and (8.075,6.933) .. (5.331,4.860);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (10.142,51.596) .. controls (13.007,49.840) and (15.561,48.320) .. (17.879,46.991) .. controls (20.198,45.663) and (22.282,44.527) .. (24.192,43.548) .. controls (26.103,42.569) and (27.840,41.748) .. (29.455,41.061) .. controls (31.071,40.374) and (32.565,39.820) .. (33.981,39.383) .. controls (35.398,38.947) and (36.737,38.627) .. (38.039,38.415) .. controls (39.341,38.203) and (40.605,38.098) .. (41.869,38.098) .. controls (43.133,38.098) and (44.398,38.203) .. (45.699,38.415) .. controls (47.001,38.627) and (48.340,38.947) .. (49.757,39.383) .. controls (51.174,39.820) and (52.668,40.374) .. (54.283,41.061) .. controls (55.899,41.748) and (57.636,42.569) .. (59.546,43.548) .. controls (61.457,44.527) and (63.540,45.663) .. (65.859,46.991) .. controls (68.178,48.320) and (70.731,49.840) .. (73.596,51.596);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (6.501,51.604)--(77.367,3.179);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (78.407,50.013) .. controls (75.663,47.939) and (73.296,46.098) .. (71.230,44.431) .. controls (69.164,42.765) and (67.401,41.274) .. (65.885,39.911) .. controls (64.369,38.548) and (63.100,37.314) .. (62.038,36.169) .. controls (60.977,35.024) and (60.123,33.970) .. (59.450,32.972) .. controls (58.777,31.974) and (58.286,31.033) .. (57.959,30.120) .. controls (57.633,29.207) and (57.473,28.322) .. (57.473,27.436) .. controls (57.473,26.550) and (57.633,25.665) .. (57.959,24.752) .. controls (58.286,23.839) and (58.777,22.898) .. (59.450,21.900) .. controls (60.123,20.902) and (60.977,19.848) .. (62.038,18.703) .. controls (63.100,17.558) and (64.369,16.324) .. (65.885,14.961) .. controls (67.401,13.598) and (69.164,12.107) .. (71.230,10.441) .. controls (73.296,8.774) and (75.663,6.933) .. (78.407,4.860);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (10.142,3.276) .. controls (13.007,5.033) and (15.561,6.552) .. (17.879,7.881) .. controls (20.198,9.209) and (22.282,10.345) .. (24.192,11.324) .. controls (26.103,12.303) and (27.840,13.124) .. (29.455,13.811) .. controls (31.071,14.498) and (32.565,15.052) .. (33.981,15.489) .. controls (35.398,15.925) and (36.737,16.245) .. (38.039,16.457) .. controls (39.341,16.669) and (40.605,16.774) .. (41.869,16.774) .. controls (43.133,16.774) and (44.398,16.669) .. (45.699,16.457) .. controls (47.001,16.245) and (48.340,15.925) .. (49.757,15.489) .. controls (51.174,15.052) and (52.668,14.498) .. (54.283,13.811) .. controls (55.899,13.124) and (57.636,12.303) .. (59.546,11.324) .. controls (61.457,10.345) and (63.540,9.209) .. (65.859,7.881) .. controls (68.178,6.552) and (70.731,5.033) .. (73.596,3.276);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (3.251,39.176)--(79.577,15.973);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (19.636,29.600)--(50.062,49.409);\endgroup
\node at (23.145,25.356) {\color[HTML]{00586F}\footnotesize $P$};
\node at (61.373,24.965) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (44.340,40.569) {\color[HTML]{00586F}\footnotesize $R$};
\node at (44.210,14.303) {\color[HTML]{00586F}\footnotesize $S$};
\node at (43.950,32.377) {\footnotesize $A$};
\node at (18.334,32.117) {\footnotesize $T$};
\node at (51.493,51.750) {\color[HTML]{B25813}\footnotesize $N$};}
\DefFig{MB1_154.28}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (7.758,31.273)--(50.674,98.650);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (31.152,68.002)--(49.577,31.395);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (7.758,31.273)--(49.577,31.395);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (50.674,98.650)--(24.126,2.303);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (45.321,96.851) .. controls (43.691,92.537) and (42.353,89.291) .. (41.159,86.563) .. controls (39.964,83.834) and (38.920,81.643) .. (37.962,79.748) .. controls (37.005,77.852) and (36.138,76.259) .. (35.332,74.844) .. controls (34.526,73.429) and (33.782,72.195) .. (33.088,71.073) .. controls (32.394,69.951) and (31.751,68.941) .. (31.152,68.002) .. controls (30.372,66.777) and (29.670,65.673) .. (29.044,64.633) .. controls (28.418,63.592) and (27.870,62.618) .. (27.401,61.678) .. controls (26.932,60.739) and (26.544,59.836) .. (26.238,58.954) .. controls (25.932,58.071) and (25.709,57.211) .. (25.566,56.366) .. controls (25.423,55.522) and (25.360,54.695) .. (25.371,53.885) .. controls (25.382,53.075) and (25.467,52.283) .. (25.614,51.513) .. controls (25.762,50.742) and (25.971,49.994) .. (26.230,49.271) .. controls (26.488,48.549) and (26.796,47.853) .. (27.138,47.186) .. controls (27.479,46.520) and (27.855,45.883) .. (28.253,45.278) .. controls (28.650,44.672) and (29.068,44.099) .. (29.496,43.557);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (29.496,43.557) .. controls (29.924,43.015) and (30.404,42.450) .. (30.946,41.867) .. controls (31.487,41.283) and (32.089,40.681) .. (32.756,40.068) .. controls (33.424,39.455) and (34.156,38.832) .. (34.950,38.212) .. controls (35.744,37.593) and (36.599,36.977) .. (37.499,36.384) .. controls (38.399,35.792) and (39.343,35.223) .. (40.299,34.701) .. controls (41.254,34.178) and (42.219,33.703) .. (43.147,33.293) .. controls (44.075,32.883) and (44.964,32.540) .. (45.762,32.270) .. controls (46.560,32.000) and (47.267,31.803) .. (47.840,31.670) .. controls (48.414,31.536) and (48.854,31.465) .. (49.145,31.430) .. controls (49.436,31.395) and (49.577,31.395) .. (49.577,31.395);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (49.577,31.395) .. controls (49.577,31.395) and (49.504,31.394) .. (49.366,31.380) .. controls (49.228,31.366) and (49.026,31.338) .. (48.771,31.283) .. controls (48.516,31.228) and (48.207,31.147) .. (47.857,31.028) .. controls (47.507,30.908) and (47.115,30.751) .. (46.690,30.546) .. controls (46.266,30.342) and (45.809,30.089) .. (45.328,29.778) .. controls (44.846,29.468) and (44.340,29.100) .. (43.813,28.664) .. controls (43.287,28.228) and (42.740,27.724) .. (42.175,27.140) .. controls (41.609,26.556) and (41.026,25.891) .. (40.423,25.130) .. controls (39.821,24.368) and (39.199,23.510) .. (38.553,22.533) .. controls (37.908,21.555) and (37.239,20.458) .. (36.539,19.210) .. controls (35.840,17.961) and (35.109,16.561) .. (34.334,14.961) .. controls (33.559,13.360) and (32.740,11.560) .. (31.856,9.483) .. controls (30.972,7.406) and (30.023,5.055) .. (28.975,2.303);\endgroup
\node at (28.728,68.487) {\footnotesize $A$};
\node at (6.667,29.092) {\footnotesize $B$};
\node at (52.122,31.031) {\footnotesize $C$};}
\DefFig{MB1_178.29}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (26.370,61.912)--(14.999,41.428);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (14.999,41.428)--(41.534,41.677);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (41.534,41.677)--(26.370,61.912);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (14.999,41.428)--(20.484,32.918);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (41.534,41.677)--(20.484,32.918);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (41.534,41.677)--(37.065,24.593);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (20.484,32.918)--(37.065,24.593);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (37.065,24.593)--(12.176,4.745);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (12.176,4.745)--(20.484,32.918);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (14.999,41.428)--(7.208,27.394);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (20.484,32.918)--(7.208,27.394);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (20.484,32.918)--(28.281,59.362);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (41.534,41.677)--(47.876,33.214);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (37.065,24.593)--(47.876,33.214);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (62.286,53.941)--(70.292,38.487);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (70.292,38.487)--(104.473,39.939);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (104.473,39.939)--(62.286,53.941);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (70.292,38.487)--(86.875,32.555);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (104.473,39.939)--(86.875,32.555);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (104.473,39.939)--(117.664,27.290);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (86.875,32.555)--(117.664,27.290);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (117.664,27.290)--(107.410,11.651);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (107.410,11.651)--(86.875,32.555);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (70.292,38.487)--(75.777,27.899);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (86.875,32.555)--(75.777,27.899);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (86.875,32.555)--(67.601,52.177);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (104.473,39.939)--(122.118,34.083);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (117.664,27.290)--(122.118,34.083);\endgroup
\node at (26.222,65.410) {\color[HTML]{00586F}\footnotesize $A$};
\node at (10.662,42.838) {\color[HTML]{00586F}\footnotesize $B$};
\node at (45.816,43.799) {\color[HTML]{00586F}\footnotesize $C$};
\node at (21.532,30.369) {\color[HTML]{00586F}\footnotesize $D$};
\node at (38.502,23.46) {\color[HTML]{00586F}\footnotesize $E$};
\node at (12.189,3.476) {\color[HTML]{00586F}\footnotesize $F$};
\node at (33.041,61.952) {\color[HTML]{00586F}\footnotesize $M$};
\node at (51.290,32.273) {\color[HTML]{00586F}\footnotesize $N$};
\node at (6.531,23.628) {\color[HTML]{00586F}\footnotesize $Z$};
\node at (60.731,54.414) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (68.104,38.134) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (106.999,44.183) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (86.319,30.008) {\color[HTML]{B25813}\footnotesize $D'$};
\node at (119.79,26.716) {\color[HTML]{B25813}\footnotesize $E'$};
\node at (109.796,11.157) {\color[HTML]{B25813}\footnotesize $F'$};
\node at (71.557,55.805) {\color[HTML]{B25813}\footnotesize $M'$};
\node at (124.023,34.031) {\color[HTML]{B25813}\footnotesize $N'$};
\node at (76.744,24.108) {\color[HTML]{B25813}\footnotesize $Z'$};}
\DefFig{MB1_190.30}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (14.053,56.035)--(34.689,3.558);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (15.476,21.525)--(78.983,52.655);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (6.582,45.362)--(61.194,17.433);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (24.015,4.981)--(74.358,56.035);\endgroup
\node at (35.934,10.318) {\footnotesize $A$};
\node at (23.304,22.058) {\footnotesize $B$};
\node at (34.155,35.044) {\footnotesize $C$};
\node at (49.987,27.039) {\footnotesize $D$};
\node at (18.501,35.222) {\footnotesize $E$};
\node at (60.838,47.852) {\footnotesize $F$};}
\DefFig{MB1_190.31}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.684,41.478)--(31.976,62.491);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (31.976,62.491)--(67.059,40.564);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (67.059,40.564)--(38.371,8.405);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (38.371,8.405)--(9.684,41.478);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.684,41.478)--(44.949,31.793);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (31.976,62.491)--(44.949,31.793);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (67.059,40.564)--(44.949,31.793);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (38.371,8.405)--(44.949,31.793);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (9.684,41.478)--(67.059,40.564);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (31.976,62.491)--(38.371,8.405);\endgroup
\node at (6.213,41.478) {\footnotesize $A$};
\node at (31.793,66.145) {\footnotesize $B$};
\node at (70.713,40.747) {\footnotesize $C$};
\node at (37.640,4.751) {\footnotesize $D$};
\node at (47.142,28.504) {\footnotesize $E$};}
\DefFig{MB1_193.32}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (34.880,17.690)--(9.513,5.507);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (34.880,17.690)--(70.427,5.174);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (34.880,17.690)--(33.711,62.416);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.513,5.507)--(70.427,5.174);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.513,5.507)--(33.711,62.416);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (70.427,5.174)--(33.711,62.416);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (34.880,17.690)--(39.393,27.765);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (40.230,27.389)--(38.555,28.140);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (9.513,5.507)--(44.737,29.246);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (45.250,28.485)--(44.225,30.007);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (70.427,5.174)--(28.161,30.685);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (28.635,31.471)--(27.686,29.899);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (33.711,62.416)--(39.667,10.464);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (38.755,10.359)--(40.579,10.568);\endgroup
\node at (32.543,13.685) {\footnotesize $A$};
\node at (6.175,5.340) {\footnotesize $B$};
\node at (73.097,5.340) {\footnotesize $C$};
\node at (33.378,65.754) {\footnotesize $D$};
\node at (41.388,19.693) {\color[HTML]{00586F}\footnotesize $E$};
\node at (41.221,33.378) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (48.397,29.873) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (25.200,32.042) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (40.220,7.510) {\color[HTML]{B25813}\footnotesize $D'$};}
\DefFig{MB1_194.33}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (36.802,56.989)--(33.473,7.882);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (9.290,7.682)--(51.840,37.347);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (74.140,8.218)--(22.182,30.788);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (36.802,56.989)--(9.290,7.682);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.290,7.682)--(74.140,8.218);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (74.140,8.218)--(36.802,56.989);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (33.473,7.882)--(51.840,37.347);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (51.840,37.347)--(22.182,30.788);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (22.182,30.788)--(33.473,7.882);\endgroup
\node at (36.445,60.384) {\footnotesize $A$};
\node at (5.895,7.682) {\footnotesize $B$};
\node at (77.356,7.503) {\footnotesize $C$};
\node at (37.159,21.438) {\color[HTML]{00586F}\footnotesize $D$};
\node at (32.514,4.288) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (55.560,39.303) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (18.937,32.336) {\color[HTML]{B25813}\footnotesize $C'$};}
\DefFig{MB1_199.34}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (35.936,60.557)--(25.844,8.716);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (69.579,46.794)--(10.704,40.065);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (57.039,9.022)--(35.936,60.557);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (25.844,8.716)--(69.579,46.794);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (10.704,40.065)--(57.039,9.022);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (10.704,40.065)--(35.936,60.557);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (35.936,60.557)--(69.579,46.794);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (69.579,46.794)--(57.039,9.022);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (57.039,9.022)--(25.844,8.716);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (25.844,8.716)--(10.704,40.065);\endgroup
\node at (35.783,64.227) {\footnotesize $A$};
\node at (73.096,47.253) {\footnotesize $B$};
\node at (57.192,5.352) {\footnotesize $C$};
\node at (25.079,5.352) {\footnotesize $D$};
\node at (7.034,39.912) {\footnotesize $E$};}
\DefFig{MB1_200.35}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (51.781,6.658)--(11.836,55.480);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (11.836,55.480)--(51.288,65.343);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (51.288,65.343)--(5.671,29.836);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (5.671,29.836)--(15.041,6.658);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (15.041,6.658)--(51.781,6.658);\endgroup}
\DefFig{MB1_200.36}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (77.497,17.357)--(6.112,16.868);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (6.112,16.868)--(21.024,46.449);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (21.024,46.449)--(43.760,6.601);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (43.760,6.601)--(72.363,29.825);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (72.363,29.825)--(77.497,17.357);\endgroup}
\DefFig{MB1_200.37}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (75.956,7.652)--(7.652,7.652);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (7.652,7.652)--(76.523,48.181);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (76.523,48.181)--(45.063,13.037);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (45.063,13.037)--(30.042,56.967);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (30.042,56.967)--(75.956,7.652);\endgroup}
\DefFig{MB1_200.38}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (57.987,22.589)--(6.055,22.822);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (6.055,22.822)--(52.398,65.206);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (52.398,65.206)--(27.946,3.027);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (27.946,3.027)--(6.055,57.754);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (6.055,57.754)--(57.987,22.589);\endgroup}
\DefFig{MB1_209.39}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (19.288,58.675)--(9.266,3.872);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (19.288,58.675)--(48.332,6.565);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (15.972,40.544)--(36.163,28.398);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (46.245,10.309)--(10.422,10.196);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (10.422,10.196)--(28.612,32.941);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (28.612,32.941)--(46.245,10.309);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.46pt] (9.423,4.030) .. controls (9.735,6.202) and (10.067,8.257) .. (10.422,10.196) .. controls (14.122,30.428) and (20.185,38.009) .. (28.612,32.941) .. controls (33.646,29.912) and (39.524,22.368) .. (46.245,10.309) .. controls (46.856,9.213) and (47.474,8.079) .. (48.099,6.908);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (116.831,43.476)--(62.069,3.948);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (116.831,43.476)--(126.820,2.560);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (99.839,31.211)--(121.795,23.144);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (124.760,10.997)--(71.398,10.681);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (71.398,10.681)--(113.583,26.161);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (113.583,26.161)--(124.760,10.997);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.46pt] (62.133,3.627) .. controls (65.341,6.187) and (68.430,8.539) .. (71.398,10.681) .. controls (90.359,24.368) and (104.420,29.528) .. (113.583,26.161) .. controls (119.058,24.150) and (122.783,19.095) .. (124.760,10.997) .. controls (125.368,8.507) and (125.811,5.729) .. (126.088,2.664);\endgroup
\node at (7.332,10.377) {\footnotesize $A$};
\node at (19.175,62.036) {\footnotesize $B$};
\node at (43.989,6.993) {\footnotesize $C$};
\node at (29.326,36.207) {\footnotesize $E$};
\node at (12.633,40.831) {\footnotesize $F$};
\node at (39.929,28.649) {\footnotesize $G$};
\node at (73.090,6.880) {\footnotesize $A'$};
\node at (117.869,47.599) {\footnotesize $B'$};
\node at (128.471,11.279) {\footnotesize $C'$};
\node at (115.049,30.116) {\footnotesize $E'$};
\node at (97.227,33.951) {\footnotesize $F'$};
\node at (125.990,23.799) {\footnotesize $G'$};}
\DefFig{MB1_212.40}{%
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (8.231,10.580)--(46.031,7.650);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (6.681,23.292)--(51.570,24.907);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (10.473,29.112)--(12.901,6.389);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (28.127,32.364)--(24.461,4.656);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (48.749,29.357)--(39.344,3.923);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (12.489,10.250)--(27.023,24.024);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (11.078,23.450)--(25.072,9.274);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (25.072,9.274)--(47.043,24.744);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (27.023,24.024)--(40.870,8.050);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (63.872,11.362)--(111.197,5.559);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (64.565,31.272)--(110.182,19.080);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (70.894,33.166)--(67.279,5.468);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (85.112,30.017)--(85.839,4.414);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (102.401,25.767)--(109.109,1.967);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (67.983,10.858)--(85.234,25.748);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (70.442,29.701)--(85.718,8.683);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (85.718,8.683)--(103.805,20.784);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (85.234,25.748)--(107.985,5.953);\endgroup
\node at (15.918,6.859) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (28.213,5.694) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (14.106,26.789) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (31.060,27.825) {\color[HTML]{B25813}\footnotesize $D'$};
\node at (35.978,4.918) {\color[HTML]{B25813}\footnotesize $E'$};
\node at (43.743,28.213) {\color[HTML]{B25813}\footnotesize $F'$};
\node at (70.791,7.377) {\color[HTML]{00586F}\footnotesize $A$};
\node at (88.262,5.177) {\color[HTML]{00586F}\footnotesize $B$};
\node at (73.509,32.484) {\color[HTML]{00586F}\footnotesize $C$};
\node at (88.003,28.213) {\color[HTML]{00586F}\footnotesize $D$};
\node at (105.863,2.847) {\color[HTML]{00586F}\footnotesize $E$};
\node at (106.251,23.295) {\color[HTML]{00586F}\footnotesize $F$};}
\DefFig{MB1_216.41}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (42.293,61.122)--(5.021,8.111);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (42.293,61.122)--(64.224,7.242);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (42.293,61.122)--(25.637,25.347);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (42.293,61.122)--(49.535,4.056);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (57.212,23.609) .. controls (57.212,18.489) and (48.198,14.339) .. (37.079,14.339) .. controls (25.960,14.339) and (16.946,18.489) .. (16.946,23.609) .. controls (16.946,28.728) and (25.960,32.879) .. (37.079,32.879) .. controls (48.198,32.879) and (57.212,28.728) .. (57.212,23.609);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (16.512,22.885)--(17.815,23.319);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (7.821,7.966) .. controls (11.054,13.885) and (15.693,23.289) .. (17.925,26.464) .. controls (20.250,29.771) and (22.404,32.542) .. (24.431,34.860) .. controls (26.457,37.179) and (28.355,39.045) .. (30.157,40.510) .. controls (31.959,41.975) and (33.665,43.039) .. (35.299,43.731) .. controls (36.934,44.422) and (38.497,44.742) .. (40.010,44.697) .. controls (41.523,44.652) and (42.985,44.244) .. (44.415,43.462) .. controls (45.845,42.680) and (47.242,41.525) .. (48.624,39.966) .. controls (50.005,38.407) and (51.371,36.445) .. (52.739,34.026) .. controls (54.107,31.608) and (55.477,28.733) .. (56.867,25.316) .. controls (58.202,22.037) and (60.253,12.238) .. (61.847,6.083);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (27.230,25.492) .. controls (27.719,27.590) and (27.495,29.338) .. (28.757,32.050) .. controls (30.073,34.875) and (31.270,37.148) .. (32.380,38.961) .. controls (33.489,40.773) and (34.510,42.123) .. (35.464,43.063) .. controls (36.417,44.003) and (37.303,44.532) .. (38.137,44.677) .. controls (38.971,44.821) and (39.753,44.581) .. (40.495,43.957) .. controls (41.237,43.333) and (41.939,42.326) .. (42.610,40.915) .. controls (43.281,39.505) and (43.922,37.691) .. (44.540,35.430) .. controls (45.158,33.168) and (45.754,30.458) .. (46.335,27.225) .. controls (46.916,23.991) and (47.482,20.234) .. (48.040,15.834) .. controls (48.577,11.609) and (47.776,8.317) .. (47.652,4.780);\endgroup
\node at (42.293,64.454) {\footnotesize $D$};
\node at (60.543,24.623) {\footnotesize $A$};
\node at (20.857,24.768) {\footnotesize $B$};
\node at (30.996,29.547) {\footnotesize $P$};
\node at (44.900,18.395) {\footnotesize $C$};}
\DefFig{MB1_227.42}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (4.639,26.813)--(75.010,27.040);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (4.752,23.985)--(79.083,56.342);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (47.404,5.657)--(25.003,32.801);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (47.404,5.657)--(39.598,39.154);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (47.404,5.657)--(54.306,45.557);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (47.404,5.657)--(72.860,53.634);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (52.491,39.049)--(53.829,38.818);\endgroup
\node at (10.409,29.303) {\footnotesize $A$};
\node at (28.397,24.211) {\footnotesize $B$};
\node at (40.503,24.211) {\footnotesize $M$};
\node at (48.536,24.324) {\footnotesize $N$};
\node at (60.415,24.324) {\footnotesize $R$};
\node at (24.438,35.186) {\footnotesize $P$};
\node at (39.145,41.521) {\footnotesize $C$};
\node at (53.966,47.857) {\footnotesize $Q$};
\node at (72.634,56.116) {\footnotesize $S$};
\node at (47.178,3.055) {\footnotesize $E$};
\node at (55.437,37.562) {\footnotesize $D$};}
\DefFig{MB1_237.43}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (11.162,6.293)--(128.153,6.727);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (44.154,83.052)--(82.558,6.558);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (11.162,6.293)--(74.930,55.087);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (62.839,45.835)--(62.536,6.484);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (11.162,6.293)--(69.293,32.980);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (82.558,6.558)--(54.602,39.532);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (54.602,39.532)--(128.153,6.727);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (44.154,83.052)--(62.536,6.484);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (74.930,55.087)--(62.536,6.484);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.35pt,dash pattern=on 2.25pt off 1.50pt] (44.154,83.052)--(74.930,55.087);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.35pt,dash pattern=on 2.25pt off 1.50pt] (74.930,55.087)--(128.153,6.727);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.35pt,dash pattern=on 2.25pt off 1.50pt] (44.154,83.052)--(67.181,24.696);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.35pt,dash pattern=on 2.25pt off 1.50pt] (74.930,55.087)--(57.477,27.555);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.35pt,dash pattern=on 2.25pt off 1.50pt] (128.153,6.727)--(57.477,27.555);\endgroup
\node at (63.339,50.590) {\footnotesize $A$};
\node at (8.273,6.375) {\footnotesize $B$};
\node at (82.328,3.526) {\footnotesize $C$};
\node[fill=white,inner sep=0.5pt] at (64.600,29.900) {\footnotesize $D$};
\node at (61.847,3.391) {\footnotesize $A'$};
\node at (73.105,34.721) {\footnotesize $B'$};
\node at (50.455,40.147) {\footnotesize $C'$};
\node at (64.95,37.155) {\footnotesize $A''$};
\node at (53.710,22.786) {\footnotesize $B''$};
\node at (68.605,19.811) {\footnotesize $C''$};
\node at (128.094,5.419) {\footnotesize $F$};
\node at (40.960,82.328) {\footnotesize $G$};
\node at (78.259,57.100) {\footnotesize $H$};}
\DefFig{MB1_247.44}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (95.392,4.343)--(60.189,64.059);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (60.189,64.059)--(18.896,4.573);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (18.896,4.573)--(95.392,4.343);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (60.189,64.059)--(53.367,4.470);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.32pt] (95.392,4.343)--(31.082,22.129);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.32pt] (18.896,4.573)--(83.496,24.523);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.32pt] (95.392,4.343)--(37.715,31.683);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.32pt] (18.896,4.573)--(77.609,34.509);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.325pt] (31.082,22.129)--(83.496,24.523);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.32pt] (95.392,4.343)--(41.886,37.692);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.32pt] (18.896,4.573)--(74.096,40.468);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.325pt] (31.082,22.129)--(77.609,34.509);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.325pt] (37.715,31.683)--(83.496,24.523);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.32pt] (95.392,4.343)--(44.751,41.819);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.32pt] (18.896,4.573)--(71.763,44.427);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.325pt] (31.082,22.129)--(74.096,40.468);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.325pt] (37.715,31.683)--(77.609,34.509);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.325pt] (41.886,37.692)--(83.496,24.523);\endgroup
\node at (60.156,66.878) {\footnotesize $A$};
\node at (17.546,2.507) {\footnotesize $B$};
\node at (96.614,2.279) {\footnotesize $C$};
\node at (56.510,12.419) {\footnotesize $D$};
\node at (57.080,20.508) {\footnotesize $2$};
\node at (57.194,26.090) {\footnotesize $3$};
\node at (58.675,36.686) {\footnotesize $4$};
\node at (21.305,22.445) {\footnotesize $aA+bB$};
\node at (27.686,32.471) {\footnotesize $2aA+bB$};
\node at (31.787,38.167) {\footnotesize $3aA+bB$};
\node at (34.749,42.725) {\footnotesize $4aA+bB$};
\node at (92.513,24.951) {\footnotesize $aA+cC$};
\node at (87.614,34.977) {\footnotesize $2aA+cC$};
\node at (80.678,40.807) {\footnotesize $3aA+cC$};
\node at (77.952,44.745) {\footnotesize $4aA+cC$};}
\DefFig{MB1_250.45}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (5.334,8.668)--(81.608,9.068);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (45.191,65.618)--(9.809,4.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (34.787,66.403)--(79.309,2.579);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (51.372,25.269) .. controls (51.372,20.464) and (47.476,16.568) .. (42.671,16.568) .. controls (37.866,16.568) and (33.970,20.464) .. (33.970,25.269) .. controls (33.970,30.075) and (37.866,33.970) .. (42.671,33.970) .. controls (47.476,33.970) and (51.372,30.075) .. (51.372,25.269);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (40.737,57.872)--(30.256,8.798);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (40.737,57.872)--(57.437,8.941);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (40.737,57.872)--(38.936,8.844);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (38.695,27.704)--(40.561,27.635);\endgroup
\node at (9.868,11.334) {\footnotesize $A$};
\node at (77.341,11.735) {\footnotesize $B$};
\node at (37.470,58.006) {\footnotesize $C$};
\node at (42.004,22.136) {\footnotesize $P$};
\node at (29.870,6.001) {\footnotesize $U$};
\node at (58.139,6.001) {\footnotesize $V$};
\node at (38.671,6.001) {\footnotesize $W$};
\node at (41.604,14.001) {\footnotesize $X$};
\node at (42.538,37.070) {\footnotesize $Y$};
\node at (42.538,29.470) {\footnotesize $Z$};}
\DefFig{MB1_251.46}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (48.922,26.453)--(11.155,6.215);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (11.155,6.215)--(106.767,7.171);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (106.767,7.171)--(48.922,26.453);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (48.922,26.453)--(60.077,89.876);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (11.155,6.215)--(60.077,89.876);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (106.767,7.171)--(60.077,89.876);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (48.922,26.453)--(67.791,52.672);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (11.155,6.215)--(70.872,52.893);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (106.767,7.171)--(49.932,61.238);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (60.077,89.876)--(67.514,13.621);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (34.960,18.971)--(106.767,7.171);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (34.960,18.971)--(60.077,89.876);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (81.788,15.497)--(11.155,6.215);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (81.788,15.497)--(60.077,89.876);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (77.288,6.876)--(48.922,26.453);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (77.288,6.876)--(60.077,89.876);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (55.797,71.062)--(57.680,70.731);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (49.452,73.601)--(51.103,72.636);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (76.041,59.653)--(77.706,60.593);\endgroup
\node at (53.862,27.887) {\footnotesize $A$};
\node at (7.808,6.215) {\footnotesize $B$};
\node at (109.955,7.012) {\footnotesize $C$};
\node at (59.599,93.541) {\footnotesize $D$};
\node at (33.783,13.864) {\footnotesize $AB$};
\node at (87.008,17.529) {\footnotesize $AC$};
\node at (78.562,3.665) {\footnotesize $BC$};
\node at (58.825,73.834) {\footnotesize $AD$};
\node at (44.619,74.259) {\footnotesize $BD$};
\node at (82.546,61.830) {\footnotesize $CD$};
\node at (67.087,56.454) {\color[HTML]{00586F}\footnotesize $AE$};
\node at (72.687,56.454) {\color[HTML]{00586F}\footnotesize $BE$};
\node at (47.146,58.489) {\color[HTML]{00586F}\footnotesize $CE$};
\node at (63.582,9.880) {\color[HTML]{00586F}\footnotesize $DE$};
\node at (63.138,43.115) {\color[HTML]{00586F}\footnotesize $E$};}
\DefFig{MB1_253.47}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (7.192,5.659)--(39.612,5.541);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (18.323,68.813)--(23.007,5.601);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (45.162,71.285)--(23.007,5.601);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (18.323,68.813)--(39.612,5.541);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (45.162,71.285)--(7.192,5.659);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (21.208,29.883)--(39.612,5.541);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (31.310,30.217)--(7.192,5.659);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (23.007,5.601)--(32.195,75.500);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (21.208,29.883)--(31.310,30.217);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (18.323,68.813)--(45.162,71.285);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (87.477,18.627)--(59.065,5.305);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (59.065,5.305)--(130.862,4.952);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (130.862,4.952)--(87.477,18.627);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (87.477,18.627)--(96.437,66.374);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (59.065,5.305)--(96.437,66.374);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (130.862,4.952)--(96.437,66.374);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (87.477,18.627)--(107.880,5.065);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (59.065,5.305)--(112.791,10.648);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (130.862,4.952)--(76.186,13.333);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (93.983,53.295)--(107.880,5.065);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (88.992,54.208)--(112.791,10.648);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (108.340,45.138)--(76.186,13.333);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (87.477,18.627)--(101.442,39.562);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (101.049,39.823)--(101.834,39.300);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (59.065,5.305)--(104.210,39.890);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (103.923,40.264)--(104.496,39.515);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (130.862,4.952)--(88.640,45.952);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (88.312,45.614)--(88.969,46.291);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (96.437,66.374)--(101.213,9.497);\endgroup
\node at (17.802,71.326) {\footnotesize $R$};
\node at (46.922,73.802) {\footnotesize $S$};
\node at (24.522,41.852) {\footnotesize $\Delta$};
\node at (17.684,30.063) {\footnotesize $P$};
\node at (34.307,30.417) {\footnotesize $Q$};
\node at (26.396,20.094) {\footnotesize $E$};
\node at (5.187,2.476) {\footnotesize $M$};
\node at (22.989,2.476) {\footnotesize $D'$};
\node at (41.027,2.594) {\footnotesize $N$};
\node at (34.543,72.859) {\color[HTML]{B25813}\footnotesize $D$};
\node at (24.525,31.409) {\color[HTML]{B25813}\footnotesize $\Delta'$};
\node at (91.722,20.631) {\footnotesize $A$};
\node at (57.532,2.476) {\footnotesize $B$};
\node at (133.102,2.712) {\footnotesize $C$};
\node at (96.791,69.204) {\footnotesize $D$};
\node at (96.015,54.975) {\color[HTML]{00586F}\footnotesize $F$};
\node at (86.063,56.471) {\color[HTML]{00586F}\footnotesize $G$};
\node at (111.174,47.158) {\color[HTML]{00586F}\footnotesize $H$};
\node at (108.816,2.240) {\color[HTML]{00586F}\footnotesize $J$};
\node at (115.536,13.204) {\color[HTML]{00586F}\footnotesize $K$};
\node at (76.395,10.375) {\color[HTML]{00586F}\footnotesize $L$};
\node at (103.275,35.722) {\color[HTML]{00586F}\footnotesize $E$};
\node at (101.625,44.682) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (107.755,39.848) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (89.422,47.768) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (100.705,7.47) {\color[HTML]{B25813}\footnotesize $D'$};}
\DefFig{MB1_263.48}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (101.276,43.863)--(57.183,73.259);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (57.183,73.259)--(39.959,45.012);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (39.959,45.012)--(53.968,8.956);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (53.968,8.956)--(86.119,15.616);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (86.119,15.616)--(101.276,43.863);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (101.276,43.863)--(39.959,45.012);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (101.276,43.863)--(53.968,8.956);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (67.578,45.873)--(67.526,43.117);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (47.968,28.204)--(45.399,27.206);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (81.535,31.009)--(83.171,28.792);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (71.372,13.969)--(71.931,11.270);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (93.317,31.945)--(95.746,30.642);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (76.143,60.619)--(12.367,45.528);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (39.959,45.012)--(12.367,45.528);\endgroup
\node at (105.640,44.093) {\footnotesize $J$};
\node at (61.317,76.244) {\footnotesize $K$};
\node at (36.974,41.108) {\footnotesize $L$};
\node at (54.198,4.823) {\footnotesize $M$};
\node at (88.645,11.942) {\footnotesize $N$};
\node at (78.770,64.532) {\color[HTML]{00586F}\footnotesize $P$};
\node at (41.567,57.413) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (67.518,49.375) {\color[HTML]{00586F}\footnotesize $R$};
\node at (41.337,28.706) {\color[HTML]{00586F}\footnotesize $S$};
\node at (80.837,34.448) {\color[HTML]{00586F}\footnotesize $T$};
\node at (72.799,8.038) {\color[HTML]{00586F}\footnotesize $U$};
\node at (99.669,30.084) {\color[HTML]{00586F}\footnotesize $V$};
\node at (7.349,47.079) {\color[HTML]{B25813}\footnotesize $X$};}
\DefFig{MB1_267.49}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (6.438,6.275)--(37.900,48.172);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (6.438,6.275)--(50.568,6.491);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (23.766,29.350)--(50.568,6.491);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (23.766,29.350)--(30.965,6.395);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (6.438,6.275)--(33.410,21.125);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (18.395,22.197)--(50.568,6.491);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (30.965,6.395)--(37.900,48.172);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (91.772,55.484)--(65.637,6.616);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (91.772,55.484)--(125.889,9.403);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (77.301,28.426)--(111.524,28.806);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (91.772,55.484)--(95.778,21.192);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (77.301,28.426)--(125.889,9.403);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (65.637,6.616)--(111.524,28.806);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (81.767,36.776)--(125.889,9.403);\endgroup
\node at (20.964,30.023) {\color[HTML]{00586F}\footnotesize $A$};
\node at (5.694,3.623) {\color[HTML]{00586F}\footnotesize $B$};
\node at (50.858,3.882) {\color[HTML]{00586F}\footnotesize $C$};
\node at (25.752,14.106) {\color[HTML]{00586F}\footnotesize $D$};
\node at (30.670,3.494) {\color[HTML]{00586F}\footnotesize $E$};
\node at (35.976,22.388) {\color[HTML]{00586F}\footnotesize $F$};
\node at (15.917,23.294) {\color[HTML]{00586F}\footnotesize $G$};
\node at (34.164,11.647) {\color[HTML]{00586F}\footnotesize $H$};
\node at (40.634,47.752) {\color[HTML]{00586F}\footnotesize $J$};
\node at (92.398,58.493) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (74.151,29.505) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (114.786,30.152) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (95.763,17.858) {\color[HTML]{B25813}\footnotesize $D'$};
\node at (97.575,31.446) {\color[HTML]{B25813}\footnotesize $E'$};
\node at (127.597,6.729) {\color[HTML]{B25813}\footnotesize $F'$};
\node at (64.963,3.882) {\color[HTML]{B25813}\footnotesize $G'$};
\node at (108.445,23.811) {\color[HTML]{B25813}\footnotesize $H'$};
\node at (78.810,38.046) {\color[HTML]{B25813}\footnotesize $J'$};}
\DefFig{MB1_280.50}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (5.028,8.353)--(83.160,8.274);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (7.349,72.177)--(78.518,86.126);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (8.316,17.442)--(75.037,30.520);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (14.698,28.943)--(72.910,40.352);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.345pt] (11.023,8.347)--(69.875,91.089);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.345pt] (32.490,8.325)--(49.876,89.928);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.345pt] (47.768,8.310)--(36.104,90.895);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.345pt] (77.358,8.280)--(15.137,83.546);\endgroup
\node at (45.448,51.636) {\footnotesize $O$};
\node at (8.509,5.028) {\color[HTML]{00586F}\footnotesize $A$};
\node at (31.330,5.028) {\color[HTML]{00586F}\footnotesize $B$};
\node at (47.188,5.028) {\color[HTML]{00586F}\footnotesize $C$};
\node at (77.358,5.028) {\color[HTML]{00586F}\footnotesize $P$};
\node at (67.495,79.678) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (51.249,76.971) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (35.004,74.263) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (19.339,71.169) {\color[HTML]{B25813}\footnotesize $P'$};
\node at (21.273,15.665) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (39.259,19.726) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (49.316,21.660) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (67.881,25.528) {\color[HTML]{B25813}\footnotesize $P'$};
\node at (24.174,35.971) {\color[HTML]{B25813}\footnotesize $A''$};
\node at (34.424,35.585) {\color[HTML]{B25813}\footnotesize $B''$};}
\DefFig{MB1_282.51}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (38.975,18.470)--(6.544,4.799);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (6.544,4.799)--(64.571,6.108);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (64.571,6.108)--(38.975,18.470);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (36.628,42.099)--(17.182,26.626);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (17.182,26.626)--(50.611,32.335);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (50.611,32.335)--(36.628,42.099);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (38.975,18.470)--(34.613,62.390);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (6.544,4.799)--(34.613,62.390);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (64.571,6.108)--(34.613,62.390);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (34.613,62.390)--(33.304,10.762);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (34.651,35.200)--(33.197,35.237);\endgroup
\node at (34.758,65.008) {\footnotesize $O$};
\node at (41.448,20.215) {\color[HTML]{00586F}\footnotesize $A$};
\node at (4.654,2.618) {\color[HTML]{00586F}\footnotesize $B$};
\node at (65.444,3.927) {\color[HTML]{00586F}\footnotesize $C$};
\node at (33.740,8.144) {\color[HTML]{00586F}\footnotesize $D$};
\node at (39.557,44.502) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (14.398,27.196) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (53.809,32.431) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (30.977,34.176) {\color[HTML]{B25813}\footnotesize $D'$};}
\DefFig{MB1_301.52}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (56.012,85.681)--(15.857,37.597);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (15.857,37.597)--(89.517,37.086);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (89.517,37.086)--(56.012,85.681);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (46.594,10.333)--(86.896,71.616);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (86.896,71.616)--(22.303,69.312);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (22.303,69.312)--(46.594,10.333);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (56.012,85.681)--(46.594,10.333);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (15.857,37.597)--(86.896,71.616);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (89.517,37.086)--(22.303,69.312);\endgroup
\node at (57.035,91.563) {\color[HTML]{00586F}\footnotesize $A$};
\node at (11.509,35.807) {\color[HTML]{00586F}\footnotesize $B$};
\node at (93.098,35.295) {\color[HTML]{00586F}\footnotesize $C$};
\node at (45.270,4.604) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (91.308,71.358) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (19.694,72.637) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (55.245,49.362) {\footnotesize $D$};
\node at (30.436,32.738) {\footnotesize $M$};
\node at (82.356,54.222) {\footnotesize $N$};
\node at (39.643,75.706) {\footnotesize $O$};
\node at (66.243,32.738) {\footnotesize $P$};
\node at (69.312,75.706) {\footnotesize $Q$};
\node at (23.275,53.966) {\footnotesize $R$};}
\DefFig{MB1_303.53}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (63.820,79.117)--(14.341,10.517);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (14.341,10.517)--(103.020,10.517);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (103.020,10.517)--(63.820,79.117);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (52.473,10.517)--(87.457,37.751);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (87.457,37.751)--(47.591,56.616);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (47.591,56.616)--(52.473,10.517);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (63.820,79.117)--(52.473,10.517);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (14.341,10.517)--(87.457,37.751);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (103.020,10.517)--(47.591,56.616);\endgroup
\node at (64.059,83.420) {\color[HTML]{00586F}\footnotesize $A$};
\node at (12.190,6.454) {\color[HTML]{00586F}\footnotesize $B$};
\node at (104.454,6.454) {\color[HTML]{00586F}\footnotesize $C$};
\node at (51.151,6.215) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (92.981,38.961) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (45.951,58.273) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (76.727,38.722) {\footnotesize $D$};
\node at (54.020,43.503) {\footnotesize $E$};
\node at (57.844,21.990) {\footnotesize $F$};
\node at (63.820,55.932) {\footnotesize $J$};
\node at (46.132,27.488) {\footnotesize $K$};
\node at (77.205,24.620) {\footnotesize $L$};}
\DefFig{MB1_305.54}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (29.722,60.181)--(73.200,79.095);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (73.200,79.095)--(96.536,21.616);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (96.536,21.616)--(27.757,20.879);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (27.757,20.879)--(29.722,60.181);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (12.808,69.944)--(115.536,10.649);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (84.258,93.261)--(14.294,3.632);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (12.808,69.944)--(79.944,62.484);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (84.258,93.261)--(74.183,21.377);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (115.536,10.649)--(28.376,33.259);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (14.294,3.632)--(44.157,66.461);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (44.157,66.461)--(74.183,21.377);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (79.944,62.484)--(28.376,33.259);\endgroup
\node at (24.073,57.234) {\color[HTML]{00586F}\footnotesize $A$};
\node at (69.761,83.026) {\color[HTML]{00586F}\footnotesize $B$};
\node at (100.220,25.792) {\color[HTML]{00586F}\footnotesize $C$};
\node at (28.985,15.966) {\color[HTML]{00586F}\footnotesize $D$};
\node at (42.004,70.989) {\color[HTML]{B25813}\footnotesize $E$};
\node at (84.745,60.673) {\color[HTML]{B25813}\footnotesize $F$};
\node at (72.709,16.212) {\color[HTML]{B25813}\footnotesize $G$};
\node at (22.599,31.196) {\color[HTML]{B25813}\footnotesize $H$};
\node at (8.843,70.252) {\footnotesize $J$};
\node at (86.465,98.992) {\footnotesize $K$};
\node at (113.485,6.387) {\footnotesize $L$};
\node at (22.599,4.421) {\footnotesize $M$};
\node at (68.779,67.059) {\footnotesize $P$};
\node at (81.306,36.846) {\footnotesize $Q$};
\node at (36.109,25.301) {\footnotesize $R$};
\node at (43.969,57.234) {\footnotesize $S$};}
\DefFig{MB1_310.55}{%
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (10.587,15.109)--(66.572,6.447);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (10.587,15.109)--(65.673,90.295);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (118.894,14.854)--(66.572,6.447);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (118.894,14.854)--(65.673,90.295);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (25.926,15.073)--(66.322,29.745);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (25.926,15.073)--(65.719,86.018);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (111.140,14.872)--(66.322,29.745);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (111.140,14.872)--(65.719,86.018);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (10.587,15.109)--(25.926,15.073);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (118.894,14.854)--(111.140,14.872);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (66.572,6.447)--(66.322,29.745);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (65.673,90.295)--(65.719,86.018);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (35.970,11.182)--(45.922,22.336);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (83.727,64.703)--(81.162,61.828);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (100.134,11.840)--(93.347,20.777);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (53.338,73.459)--(56.408,69.417);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (25.926,15.073)--(111.140,14.872);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (66.322,29.745)--(65.719,86.018);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (45.922,22.336)--(81.162,61.828);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (93.347,20.777)--(56.408,69.417);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.45pt] (87.962,14.927)--(65.878,71.162);\endgroup
\node at (22.911,18.088) {\footnotesize $A$};
\node at (106.141,18.542) {\footnotesize $B$};
\node at (69.538,32.960) {\footnotesize $C$};
\node at (64.466,80.083) {\footnotesize $D$};
\node at (42.004,25.323) {\color[HTML]{00586F}\footnotesize $E$};
\node at (80.592,55.269) {\color[HTML]{00586F}\footnotesize $F$};
\node at (96.268,23.916) {\color[HTML]{00586F}\footnotesize $G$};
\node at (56.876,62.504) {\color[HTML]{00586F}\footnotesize $H$};
\node at (82.802,18.088) {\color[HTML]{B25813}\footnotesize $P$};
\node at (70.141,71.146) {\color[HTML]{B25813}\footnotesize $Q$};
\node at (74.160,60.092) {\color[HTML]{B25813}\footnotesize $R$};
\node at (80.994,43.411) {\color[HTML]{B25813}\footnotesize $S$};
\node at (7.034,18.490) {\footnotesize $A'$};
\node at (122.797,15.073) {\footnotesize $B'$};
\node at (67.126,2.814) {\footnotesize $C'$};
\node at (67.126,95.263) {\footnotesize $D'$};
\node at (34.367,7.637) {\footnotesize $E'$};
\node at (89.033,65.518) {\footnotesize $F'$};
\node at (102.498,8.441) {\footnotesize $G'$};
\node at (48.837,75.768) {\footnotesize $H'$};}
\DefFig{MB1_328.56}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.423pt] (6.820,38.838)--(92.833,4.736);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.423pt] (62.331,96.622)--(74.456,1.705);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.423pt] (7.199,23.492)--(92.454,59.489);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.423pt] (33.912,6.441)--(81.466,95.106);\endgroup
\node at (44.332,19.135) {\footnotesize $A$};
\node at (78.055,15.346) {\footnotesize $B$};
\node at (71.614,54.942) {\footnotesize $C$};
\node at (50.016,46.227) {\footnotesize $D$};
\node at (64.794,52.290) {\color[HTML]{00586F}\footnotesize $G$};
\node at (43.385,31.639) {\color[HTML]{00586F}\footnotesize $G$};
\node at (80.518,30.313) {\color[HTML]{00586F}\footnotesize $G$};
\node at (57.405,13.072) {\color[HTML]{00586F}\footnotesize $G$};
\node at (70.477,86.960) {\color[HTML]{B25813}\footnotesize $H$};
\node at (33.344,67.825) {\color[HTML]{B25813}\footnotesize $H$};
\node at (79.760,66.499) {\color[HTML]{B25813}\footnotesize $H$};
\node at (14.588,31.260) {\color[HTML]{B25813}\footnotesize $H$};
\node at (59.678,30.692) {\color[HTML]{B25813}\footnotesize $H$};
\node at (28.418,24.061) {\color[HTML]{B25813}\footnotesize $H$};
\node at (79.760,4.357) {\color[HTML]{B25813}\footnotesize $H$};}
\DefFig{MB1_328.57}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (7.261,9.257) .. controls (41.262,83.202) and (54.698,81.327) .. (47.568,3.632);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (75.309,61.562) .. controls (-3.680,48.405) and (-3.635,30.576) .. (75.446,8.074);\endgroup
\node at (20.025,26.011) {\footnotesize $A$};
\node at (53.468,19.405) {\footnotesize $B$};
\node at (53.881,53.262) {\footnotesize $C$};
\node at (23.741,52.849) {\footnotesize $D$};
\node at (19.199,39.843) {\footnotesize $L$};
\node at (40.049,58.010) {\footnotesize $L$};
\node at (53.881,34.476) {\footnotesize $L$};
\node at (27.663,13.212) {\footnotesize $L$};}
\DefFig{MB1_338.58}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (4.029,2.933)--(60.171,74.924);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (78.795,2.123)--(40.476,97.792);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (10.372,56.761)--(99.229,17.254);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (7.975,20.493)--(85.240,60.407);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (35.278,96.720)--(102.159,8.525);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.44pt] (4.378,3.036) .. controls (38.244,50.543) and (63.004,50.037) .. (78.659,1.520);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (55.563,36.668)--(75.406,10.583);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (75.406,10.583)--(9.995,10.583);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (9.995,10.583)--(55.563,36.668);\endgroup
\node at (48.948,67.175) {\footnotesize $A$};
\node at (35.425,49.242) {\footnotesize $B$};
\node at (70.409,33.661) {\footnotesize $C$};
\node at (58.943,38.953) {\color[HTML]{00586F}\footnotesize $D$};
\node at (78.493,11.612) {\color[HTML]{00586F}\footnotesize $E$};
\node at (6.321,12.053) {\color[HTML]{00586F}\footnotesize $F$};
\node at (46.596,44.685) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (62.618,52.917) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (21.461,31.750) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (8.378,25.870) {\color[HTML]{B25813}\footnotesize $\mathfrak{d}$};
\node at (81.139,61.883) {\color[HTML]{B25813}\footnotesize $\mathfrak{d}$};
\node at (36.601,89.223) {\footnotesize $\mathfrak{e}$};
\node at (97.896,8.819) {\footnotesize $\mathfrak{e}$};}
\DefFig{MB1_344.59}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (49.667,32.262)--(10.613,9.551);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (10.613,9.551)--(101.244,9.551);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (101.244,9.551)--(49.667,32.262);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (49.455,91.268)--(49.667,32.262);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (49.455,91.268)--(65.719,9.551);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.34pt] (49.667,32.262)--(65.719,9.551);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (49.455,91.268)--(10.613,9.551);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (49.455,91.268)--(73.960,21.566);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.34pt] (10.613,9.551)--(73.960,21.566);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (49.455,91.268)--(101.244,9.551);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (49.455,91.268)--(35.425,23.980);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.34pt] (101.244,9.551)--(35.425,23.980);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (49.455,91.268)--(59.205,18.767);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (57.497,44.997)--(59.832,44.997);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (61.197,54.549)--(63.531,54.549);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (40.764,55.186)--(43.099,55.186);\endgroup
\node at (45.634,34.597) {\footnotesize $A$};
\node at (8.278,5.519) {\footnotesize $B$};
\node at (104.004,7.217) {\footnotesize $C$};
\node at (49.667,95.513) {\footnotesize $D$};
\node at (62.614,42.663) {\footnotesize $E$};
\node at (66.647,54.549) {\footnotesize $F$};
\node at (38.418,54.973) {\footnotesize $G$};
\node at (67.496,14.433) {\footnotesize $H$};
\node at (65.374,5.094) {\color[HTML]{00586F}\footnotesize $J$};
\node at (77.260,24.834) {\color[HTML]{00586F}\footnotesize $K$};
\node at (30.989,26.107) {\color[HTML]{00586F}\footnotesize $L$};
\node at (56.671,14.645) {\color[HTML]{00586F}\footnotesize $M$};}
\DefFig{MB1_349.60}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (17.218,17.104) .. controls (17.416,13.837) and (19.208,10.802) .. (22.199,8.666) .. controls (25.190,6.529) and (29.136,5.466) .. (33.167,5.711) .. controls (37.199,5.956) and (40.987,7.489) .. (43.697,9.971) .. controls (46.408,12.454) and (47.819,15.684) .. (47.621,18.951) .. controls (47.422,22.217) and (45.630,25.252) .. (42.639,27.389) .. controls (39.648,29.525) and (35.703,30.588) .. (31.671,30.343) .. controls (27.640,30.098) and (23.852,28.566) .. (21.141,26.083) .. controls (18.431,23.600) and (17.020,20.370) .. (17.218,17.104);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (7.255,5.758)--(27.754,36.852);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (27.754,36.852)--(77.159,5.528);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (77.159,5.528)--(7.255,5.758);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.31pt,dash pattern=on 2.25pt off 1.50pt] (7.255,5.758)--(41.979,27.833);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.31pt,dash pattern=on 2.25pt off 1.50pt] (27.754,36.852)--(31.967,5.677);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.31pt,dash pattern=on 2.25pt off 1.50pt] (77.159,5.528)--(19.040,23.634);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (41.979,27.833)--(19.040,23.634);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (27.754,36.852)--(35.404,5.983);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (30.153,24.722)--(31.305,24.975);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (31.728,17.866)--(33.110,18.188);\endgroup
\node at (4.607,5.758) {\footnotesize $A$};
\node at (27.754,39.386) {\footnotesize $B$};
\node at (79.347,4.607) {\footnotesize $C$};
\node at (44.568,29.597) {\footnotesize $A'$};
\node at (31.324,3.109) {\footnotesize $B'$};
\node at (16.468,25.106) {\footnotesize $C'$};
\node at (31.209,32.015) {\color[HTML]{B25813}\footnotesize $K$};
\node at (32.246,27.985) {\color[HTML]{B25813}\footnotesize $N$};
\node at (35.125,16.583) {\color[HTML]{B25813}\footnotesize $M$};
\node at (36.967,8.637) {\color[HTML]{B25813}\footnotesize $L$};}
\DefFig{MB1_351.61}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (51.053,89.170)--(8.778,10.395);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (8.778,10.395)--(106.265,10.395);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (106.265,10.395)--(51.053,89.170);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.32pt,dash pattern=on 2.25pt off 1.50pt] (51.053,89.170)--(58.334,10.395);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.32pt,dash pattern=on 2.25pt off 1.50pt] (8.778,10.395)--(79.690,48.312);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.32pt,dash pattern=on 2.25pt off 1.50pt] (106.265,10.395)--(29.479,48.968);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (58.334,10.395)--(79.690,48.312);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (79.690,48.312)--(29.479,48.968);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (29.479,48.968)--(58.334,10.395);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (54.799,48.637)--(44.175,29.322);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (44.175,29.322)--(68.904,29.163);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (68.904,29.163)--(54.799,48.637);\endgroup
\node at (50.822,93.790) {\footnotesize $A$};
\node at (5.313,9.702) {\footnotesize $B$};
\node at (110.192,9.702) {\footnotesize $C$};
\node at (58.677,5.082) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (84.550,52.670) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (28.252,50.982) {\color[HTML]{00586F}\footnotesize $C'$};
\node at (57.291,54.287) {\color[HTML]{B25813}\footnotesize $A''$};
\node at (39.734,23.563) {\color[HTML]{B25813}\footnotesize $B''$};
\node at (75.309,30.955) {\color[HTML]{B25813}\footnotesize $C''$};
\node at (59.66,25.323) {\footnotesize $A'''$};
\node at (69.02,44.937) {\footnotesize $B'''$};
\node at (48.245,43.344) {\footnotesize $C'''$};
\node at (57.753,39.965) {\footnotesize $D$};}
\DefFig{MB1_354.62}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (5.141,2.220)--(42.108,51.988);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (14.335,51.778)--(52.645,7.378);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (9.177,7.653)--(34.396,28.528);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (23.417,26.825)--(47.303,13.569);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (23.417,26.825)--(34.396,28.528);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (9.177,7.653)--(47.303,13.569);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (16.297,17.239)--(40.850,21.049);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.44pt] (18.379,52.187) .. controls (18.860,51.795) and (19.300,51.449) .. (19.711,51.138) .. controls (20.121,50.827) and (20.501,50.551) .. (20.858,50.303) .. controls (21.215,50.054) and (21.548,49.832) .. (21.863,49.633) .. controls (22.177,49.433) and (22.473,49.254) .. (22.754,49.093) .. controls (23.036,48.932) and (23.302,48.789) .. (23.555,48.659) .. controls (23.809,48.530) and (24.051,48.414) .. (24.283,48.311) .. controls (24.514,48.207) and (24.735,48.115) .. (24.948,48.033) .. controls (25.161,47.951) and (25.366,47.879) .. (25.563,47.815) .. controls (25.760,47.751) and (25.950,47.696) .. (26.134,47.647) .. controls (26.318,47.599) and (26.496,47.557) .. (26.669,47.522) .. controls (26.842,47.486) and (27.009,47.457) .. (27.172,47.433) .. controls (27.335,47.409) and (27.493,47.390) .. (27.647,47.376) .. controls (27.802,47.362) and (27.952,47.353) .. (28.099,47.347) .. controls (28.246,47.342) and (28.389,47.340) .. (28.530,47.342) .. controls (28.670,47.344) and (28.808,47.350) .. (28.942,47.359) .. controls (29.077,47.367) and (29.209,47.379) .. (29.338,47.394) .. controls (29.468,47.409) and (29.595,47.426) .. (29.719,47.446) .. controls (29.844,47.466) and (29.967,47.489) .. (30.088,47.513) .. controls (30.209,47.538) and (30.327,47.565) .. (30.445,47.594) .. controls (30.562,47.623) and (30.677,47.654) .. (30.791,47.687) .. controls (30.904,47.720) and (31.017,47.755) .. (31.127,47.791) .. controls (31.238,47.828) and (31.347,47.866) .. (31.455,47.905) .. controls (31.563,47.945) and (31.670,47.986) .. (31.776,48.028) .. controls (31.881,48.071) and (31.985,48.115) .. (32.089,48.160) .. controls (32.192,48.205) and (32.294,48.251) .. (32.395,48.299) .. controls (32.496,48.346) and (32.596,48.395) .. (32.696,48.445) .. controls (32.795,48.495) and (32.893,48.545) .. (32.991,48.597) .. controls (33.088,48.649) and (33.185,48.702) .. (33.280,48.756) .. controls (33.376,48.809) and (33.471,48.864) .. (33.566,48.919) .. controls (33.660,48.975) and (33.753,49.031) .. (33.846,49.088) .. controls (33.939,49.145) and (34.031,49.203) .. (34.123,49.262) .. controls (34.215,49.320) and (34.306,49.380) .. (34.396,49.440) .. controls (34.486,49.500) and (34.576,49.560) .. (34.665,49.622) .. controls (34.755,49.683) and (34.843,49.745) .. (34.932,49.807) .. controls (35.020,49.870) and (35.108,49.933) .. (35.195,49.996) .. controls (35.282,50.060) and (35.369,50.124) .. (35.455,50.189) .. controls (35.541,50.254) and (35.627,50.319) .. (35.713,50.385) .. controls (35.798,50.450) and (35.883,50.516) .. (35.968,50.583) .. controls (36.053,50.650) and (36.137,50.717) .. (36.221,50.784) .. controls (36.305,50.852) and (36.388,50.920) .. (36.471,50.988) .. controls (36.555,51.056) and (36.637,51.125) .. (36.720,51.194) .. controls (36.802,51.263) and (36.885,51.333) .. (36.966,51.403) .. controls (37.048,51.473) and (37.130,51.543) .. (37.211,51.613) .. controls (37.292,51.684) and (37.373,51.755) .. (37.454,51.826) .. controls (37.535,51.897) and (37.615,51.969) .. (37.695,52.041) .. controls (37.776,52.112) and (37.856,52.185) .. (37.935,52.257) .. controls (38.015,52.329) and (38.094,52.402) .. (38.174,52.475) .. controls (38.253,52.548) and (38.332,52.621) .. (38.410,52.695);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.44pt] (7.905,3.026) .. controls (8.060,3.216) and (8.215,3.406) .. (8.371,3.595) .. controls (8.526,3.785) and (8.682,3.974) .. (8.838,4.163) .. controls (8.994,4.352) and (9.150,4.541) .. (9.306,4.730) .. controls (9.462,4.918) and (9.619,5.107) .. (9.775,5.295) .. controls (9.932,5.483) and (10.089,5.671) .. (10.246,5.859) .. controls (10.403,6.047) and (10.560,6.234) .. (10.717,6.422) .. controls (10.875,6.609) and (11.032,6.796) .. (11.190,6.983) .. controls (11.348,7.170) and (11.506,7.356) .. (11.665,7.542) .. controls (11.823,7.728) and (11.982,7.914) .. (12.141,8.100) .. controls (12.300,8.286) and (12.459,8.471) .. (12.618,8.656) .. controls (12.778,8.841) and (12.937,9.025) .. (13.097,9.209) .. controls (13.258,9.394) and (13.418,9.578) .. (13.579,9.761) .. controls (13.739,9.944) and (13.900,10.128) .. (14.062,10.310) .. controls (14.223,10.493) and (14.385,10.675) .. (14.547,10.857) .. controls (14.710,11.039) and (14.872,11.220) .. (15.035,11.401) .. controls (15.198,11.581) and (15.362,11.762) .. (15.526,11.942) .. controls (15.690,12.121) and (15.854,12.300) .. (16.019,12.479) .. controls (16.184,12.658) and (16.349,12.836) .. (16.515,13.013) .. controls (16.681,13.190) and (16.848,13.367) .. (17.015,13.543) .. controls (17.182,13.719) and (17.350,13.894) .. (17.518,14.069) .. controls (17.687,14.243) and (17.856,14.417) .. (18.026,14.590) .. controls (18.196,14.763) and (18.367,14.935) .. (18.538,15.106) .. controls (18.710,15.277) and (18.882,15.447) .. (19.055,15.616) .. controls (19.228,15.785) and (19.403,15.952) .. (19.578,16.119) .. controls (19.753,16.286) and (19.929,16.451) .. (20.107,16.615) .. controls (20.284,16.780) and (20.463,16.942) .. (20.642,17.104) .. controls (20.822,17.265) and (21.004,17.425) .. (21.186,17.583) .. controls (21.369,17.741) and (21.553,17.897) .. (21.739,18.052) .. controls (21.925,18.206) and (22.112,18.358) .. (22.302,18.509) .. controls (22.491,18.659) and (22.682,18.807) .. (22.876,18.952) .. controls (23.070,19.097) and (23.265,19.240) .. (23.464,19.380) .. controls (23.662,19.520) and (23.863,19.657) .. (24.067,19.790) .. controls (24.271,19.924) and (24.478,20.053) .. (24.688,20.179) .. controls (24.899,20.305) and (25.113,20.427) .. (25.331,20.543) .. controls (25.550,20.660) and (25.772,20.772) .. (26.000,20.878) .. controls (26.227,20.984) and (26.460,21.084) .. (26.699,21.177) .. controls (26.938,21.270) and (27.183,21.355) .. (27.436,21.432) .. controls (27.688,21.509) and (27.949,21.577) .. (28.219,21.634) .. controls (28.489,21.691) and (28.768,21.736) .. (29.060,21.768) .. controls (29.352,21.799) and (29.656,21.817) .. (29.977,21.815) .. controls (30.297,21.814) and (30.633,21.794) .. (30.991,21.749) .. controls (31.348,21.704) and (31.728,21.635) .. (32.137,21.530) .. controls (32.546,21.426) and (32.984,21.287) .. (33.466,21.099) .. controls (33.948,20.910) and (34.472,20.673) .. (35.061,20.359) .. controls (35.650,20.046) and (36.304,19.659) .. (37.063,19.149) .. controls (37.822,18.639) and (38.683,18.010) .. (39.732,17.164) .. controls (40.781,16.319) and (42.008,15.266) .. (43.615,13.774) .. controls (45.222,12.281) and (47.170,10.393) .. (50.075,7.396);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (79.299,4.388)--(118.164,59.994);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (76.874,57.824)--(127.957,3.133);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (74.378,41.297)--(124.396,6.946);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (74.378,41.297)--(110.445,48.951);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (110.445,48.951)--(124.396,6.946);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (95.133,27.042)--(89.344,44.473);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (99.895,46.712)--(109.764,16.994);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.44pt] (82.901,5.728) .. controls (83.030,5.889) and (83.160,6.049) .. (83.290,6.209) .. controls (83.420,6.368) and (83.550,6.528) .. (83.680,6.687) .. controls (83.810,6.847) and (83.941,7.006) .. (84.071,7.165) .. controls (84.202,7.323) and (84.333,7.482) .. (84.464,7.640) .. controls (84.596,7.799) and (84.727,7.957) .. (84.859,8.115) .. controls (84.990,8.272) and (85.122,8.430) .. (85.255,8.587) .. controls (85.387,8.744) and (85.520,8.901) .. (85.652,9.058) .. controls (85.785,9.214) and (85.919,9.370) .. (86.052,9.526) .. controls (86.186,9.682) and (86.319,9.838) .. (86.454,9.993) .. controls (86.588,10.148) and (86.722,10.303) .. (86.857,10.457) .. controls (86.992,10.612) and (87.127,10.766) .. (87.263,10.919) .. controls (87.399,11.073) and (87.535,11.226) .. (87.671,11.378) .. controls (87.808,11.531) and (87.945,11.683) .. (88.082,11.835) .. controls (88.220,11.987) and (88.358,12.138) .. (88.496,12.288) .. controls (88.635,12.439) and (88.774,12.589) .. (88.913,12.738) .. controls (89.053,12.888) and (89.193,13.037) .. (89.333,13.185) .. controls (89.474,13.333) and (89.615,13.481) .. (89.757,13.627) .. controls (89.899,13.774) and (90.042,13.920) .. (90.185,14.066) .. controls (90.329,14.211) and (90.473,14.356) .. (90.617,14.499) .. controls (90.762,14.643) and (90.908,14.786) .. (91.054,14.928) .. controls (91.201,15.070) and (91.348,15.211) .. (91.497,15.351) .. controls (91.645,15.491) and (91.794,15.630) .. (91.945,15.768) .. controls (92.095,15.905) and (92.247,16.042) .. (92.399,16.178) .. controls (92.552,16.313) and (92.706,16.447) .. (92.861,16.580) .. controls (93.016,16.712) and (93.173,16.844) .. (93.331,16.973) .. controls (93.489,17.103) and (93.648,17.231) .. (93.809,17.357) .. controls (93.970,17.484) and (94.133,17.608) .. (94.298,17.731) .. controls (94.463,17.853) and (94.629,17.974) .. (94.798,18.092) .. controls (94.967,18.210) and (95.137,18.326) .. (95.311,18.439) .. controls (95.484,18.552) and (95.660,18.663) .. (95.838,18.771) .. controls (96.017,18.878) and (96.198,18.983) .. (96.383,19.084) .. controls (96.568,19.185) and (96.756,19.283) .. (96.948,19.376) .. controls (97.139,19.470) and (97.335,19.559) .. (97.535,19.644) .. controls (97.735,19.728) and (97.940,19.808) .. (98.149,19.882) .. controls (98.359,19.957) and (98.574,20.025) .. (98.796,20.087) .. controls (99.018,20.148) and (99.246,20.203) .. (99.481,20.249) .. controls (99.717,20.296) and (99.961,20.334) .. (100.214,20.362) .. controls (100.467,20.390) and (100.729,20.407) .. (101.004,20.412) .. controls (101.278,20.417) and (101.565,20.409) .. (101.867,20.385) .. controls (102.168,20.361) and (102.485,20.320) .. (102.822,20.259) .. controls (103.158,20.197) and (103.514,20.115) .. (103.897,20.004) .. controls (104.280,19.893) and (104.688,19.754) .. (105.133,19.577) .. controls (105.578,19.399) and (106.059,19.183) .. (106.592,18.912) .. controls (107.124,18.641) and (107.707,18.315) .. (108.368,17.907) .. controls (109.028,17.498) and (109.765,17.009) .. (110.624,16.388) .. controls (111.482,15.768) and (112.461,15.019) .. (113.651,14.043) .. controls (114.842,13.067) and (116.236,11.874) .. (118.043,10.238) .. controls (119.850,8.602) and (122.038,6.558) .. (125.202,3.469);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.44pt] (80.240,57.577) .. controls (82.090,55.877) and (83.521,54.627) .. (84.743,53.600) .. controls (85.965,52.573) and (86.970,51.778) .. (87.852,51.116) .. controls (88.734,50.453) and (89.489,49.926) .. (90.166,49.482) .. controls (90.843,49.039) and (91.440,48.681) .. (91.985,48.380) .. controls (92.529,48.078) and (93.020,47.834) .. (93.473,47.630) .. controls (93.927,47.426) and (94.343,47.262) .. (94.731,47.128) .. controls (95.120,46.993) and (95.481,46.888) .. (95.821,46.805) .. controls (96.162,46.722) and (96.482,46.661) .. (96.786,46.617) .. controls (97.090,46.573) and (97.378,46.546) .. (97.653,46.532) .. controls (97.929,46.518) and (98.192,46.518) .. (98.445,46.529) .. controls (98.698,46.539) and (98.941,46.560) .. (99.176,46.590) .. controls (99.411,46.620) and (99.638,46.658) .. (99.858,46.704) .. controls (100.078,46.750) and (100.292,46.803) .. (100.500,46.862) .. controls (100.708,46.921) and (100.910,46.986) .. (101.107,47.056) .. controls (101.305,47.126) and (101.498,47.201) .. (101.686,47.280) .. controls (101.875,47.359) and (102.060,47.443) .. (102.241,47.530) .. controls (102.423,47.618) and (102.601,47.709) .. (102.775,47.803) .. controls (102.950,47.897) and (103.122,47.994) .. (103.292,48.094) .. controls (103.461,48.194) and (103.628,48.297) .. (103.792,48.402) .. controls (103.957,48.508) and (104.119,48.615) .. (104.280,48.725) .. controls (104.440,48.835) and (104.598,48.947) .. (104.755,49.061) .. controls (104.911,49.175) and (105.066,49.290) .. (105.219,49.408) .. controls (105.372,49.525) and (105.524,49.644) .. (105.674,49.765) .. controls (105.825,49.885) and (105.973,50.008) .. (106.121,50.131) .. controls (106.269,50.254) and (106.415,50.379) .. (106.560,50.505) .. controls (106.705,50.631) and (106.850,50.758) .. (106.993,50.886) .. controls (107.136,51.015) and (107.278,51.144) .. (107.419,51.274) .. controls (107.560,51.405) and (107.700,51.536) .. (107.840,51.668) .. controls (107.979,51.800) and (108.118,51.934) .. (108.255,52.068) .. controls (108.393,52.201) and (108.530,52.336) .. (108.666,52.472) .. controls (108.803,52.607) and (108.938,52.743) .. (109.073,52.880) .. controls (109.208,53.017) and (109.343,53.155) .. (109.476,53.293) .. controls (109.610,53.431) and (109.743,53.570) .. (109.876,53.710) .. controls (110.008,53.849) and (110.140,53.989) .. (110.272,54.130) .. controls (110.404,54.271) and (110.535,54.412) .. (110.665,54.553) .. controls (110.796,54.695) and (110.926,54.837) .. (111.056,54.980) .. controls (111.185,55.122) and (111.315,55.265) .. (111.443,55.409) .. controls (111.572,55.552) and (111.701,55.696) .. (111.829,55.840) .. controls (111.957,55.985) and (112.085,56.129) .. (112.212,56.274) .. controls (112.339,56.419) and (112.466,56.565) .. (112.593,56.711) .. controls (112.720,56.856) and (112.846,57.003) .. (112.972,57.149) .. controls (113.098,57.295) and (113.224,57.442) .. (113.350,57.589) .. controls (113.475,57.736) and (113.601,57.884) .. (113.725,58.031) .. controls (113.850,58.179) and (113.975,58.327) .. (114.100,58.475) .. controls (114.224,58.623) and (114.348,58.772) .. (114.472,58.921) .. controls (114.596,59.069) and (114.720,59.218) .. (114.843,59.367) .. controls (114.967,59.517) and (115.090,59.666) .. (115.213,59.816) .. controls (115.336,59.965) and (115.459,60.115) .. (115.582,60.265);\endgroup
\node at (21.930,14.462) {\color[HTML]{00586F}\footnotesize $A$};
\node at (33.546,24.300) {\color[HTML]{00586F}\footnotesize $B$};
\node at (35.087,17.070) {\color[HTML]{00586F}\footnotesize $C$};
\node at (20.744,27.857) {\footnotesize $D$};
\node at (13.869,18.611) {\footnotesize $E$};
\node at (6.638,9.009) {\footnotesize $F$};
\node at (50.616,14.699) {\footnotesize $D'$};
\node at (43.741,22.641) {\footnotesize $E'$};
\node at (37.103,30.583) {\footnotesize $F'$};
\node at (108.581,14.106) {\color[HTML]{00586F}\footnotesize $A$};
\node at (71.597,41.726) {\color[HTML]{00586F}\footnotesize $B$};
\node at (99.454,49.786) {\color[HTML]{00586F}\footnotesize $C$};
\node at (113.560,48.956) {\footnotesize $D$};
\node at (105.855,37.932) {\footnotesize $E$};
\node at (91.037,26.197) {\footnotesize $F$};
\node at (83.570,45.993) {\footnotesize $D'$};
\node at (109.529,27.975) {\footnotesize $E'$};
\node at (127.784,7.942) {\footnotesize $F'$};}
\DefFig{MB1_356.63}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (89.870,38.558) .. controls (89.870,34.224) and (87.929,30.396) .. (84.474,27.917) .. controls (81.019,25.437) and (76.333,24.510) .. (71.446,25.339) .. controls (66.560,26.167) and (61.874,28.683) .. (58.419,32.334) .. controls (54.964,35.985) and (53.023,40.471) .. (53.023,44.805) .. controls (53.023,49.140) and (54.964,52.968) .. (58.419,55.447) .. controls (61.874,57.926) and (66.560,58.853) .. (71.446,58.025) .. controls (76.333,57.196) and (81.019,54.680) .. (84.474,51.029) .. controls (87.929,47.379) and (89.870,42.893) .. (89.870,38.558);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.34pt] (59.666,4.533)--(58.567,55.551);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.34pt] (59.666,4.533)--(82.567,52.826);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.34pt] (59.666,4.533)--(88.030,45.989);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.34pt] (59.666,4.533)--(89.836,39.559);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (58.567,55.551)--(44.566,45.782);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (44.566,45.782)--(59.082,31.663);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (69.707,25.707)--(134.286,9.323);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (134.286,9.323)--(82.567,52.826);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (77.482,25.217)--(90.686,27.040);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (90.686,27.040)--(89.836,39.559);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (5.774,61.546)--(82.567,52.826);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (5.774,61.546)--(69.707,25.707);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (59.082,31.663)--(82.567,52.826);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (58.567,55.551)--(69.707,25.707);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (5.774,61.546)--(134.286,9.323);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (59.666,4.533)--(53.242,42.256);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (59.666,4.533)--(90.269,33.187);\endgroup
\node at (57.288,29.033) {\color[HTML]{00586F}\footnotesize $A$};
\node at (59.402,58.957) {\color[HTML]{00586F}\footnotesize $B$};
\node at (65.965,23.360) {\color[HTML]{00586F}\footnotesize $C$};
\node at (84.875,55.286) {\color[HTML]{00586F}\footnotesize $D$};
\node at (73.084,28.032) {\color[HTML]{00586F}\footnotesize $E$};
\node at (84.653,46.720) {\color[HTML]{00586F}\footnotesize $F$};
\node at (77.200,27.500) {\color[HTML]{00586F}\footnotesize $G$};
\node at (93.218,39.490) {\color[HTML]{00586F}\footnotesize $H$};
\node at (60.069,1.891) {\color[HTML]{00586F}\footnotesize $Z$};
\node at (3.560,61.070) {\color[HTML]{B25813}\footnotesize $V$};
\node at (66.298,41.826) {\color[HTML]{B25813}\footnotesize $W$};
\node at (94.442,28.811) {\color[HTML]{B25813}\footnotesize $U$};
\node at (29.033,54.729) {\color[HTML]{B25813}\footnotesize $z$};
\node at (106.678,23.138) {\color[HTML]{B25813}\footnotesize $z$};
\node at (56.843,38.600) {\color[HTML]{B25813}\footnotesize $M$};
\node at (70.525,32.704) {\color[HTML]{B25813}\footnotesize $N$};
\node at (77.756,35.040) {\color[HTML]{B25813}\footnotesize $O$};}
\DefFig{MB1_358.64}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (48.584,66.055) .. controls (51.980,61.229) and (53.872,55.314) .. (53.939,49.311) .. controls (54.006,43.308) and (52.245,37.586) .. (48.953,33.113) .. controls (45.662,28.640) and (41.042,25.692) .. (35.876,24.767) .. controls (30.711,23.842) and (25.316,24.997) .. (20.607,28.037) .. controls (15.897,31.077) and (12.161,35.815) .. (10.032,41.449) .. controls (7.902,47.082) and (7.510,53.266) .. (8.921,58.952);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.34pt] (8.219,49.284)--(43.837,28.090);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.34pt] (29.294,24.691)--(53.136,55.865);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (12.271,6.041)--(7.390,58.133);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (12.271,6.041)--(51.904,33.725);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (61.658,19.752)--(18.469,26.343);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (61.658,19.752)--(50.403,67.450);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (5.083,4.046)--(65.939,20.941);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (38.128,14.419)--(38.763,12.197);\endgroup
\node at (5.237,48.407) {\color[HTML]{00586F}\footnotesize $S$};
\node at (46.58,27.852) {\color[HTML]{00586F}\footnotesize $T$};
\node at (26.981,20.632) {\color[HTML]{00586F}\footnotesize $U$};
\node at (56.818,55.866) {\color[HTML]{00586F}\footnotesize $V$};
\node at (36.345,38.091) {\color[HTML]{00586F}\footnotesize $Y$};
\node at (12.379,3.174) {\color[HTML]{B25813}\footnotesize $Z$};
\node at (62.056,16.506) {\color[HTML]{B25813}\footnotesize $W$};
\node at (36.503,9.681) {\color[HTML]{B25813}\footnotesize $X$};}
\DefFig{MB1_361.65}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (92.711,44.593) .. controls (92.711,40.686) and (91.122,36.935) .. (88.293,34.165) .. controls (85.464,31.396) and (81.628,29.835) .. (77.628,29.826) .. controls (73.627,29.816) and (69.791,31.360) .. (66.962,34.116) .. controls (64.133,36.873) and (62.544,40.616) .. (62.544,44.524) .. controls (62.544,48.431) and (64.133,52.182) .. (66.962,54.952) .. controls (69.791,57.721) and (73.627,59.282) .. (77.628,59.291) .. controls (81.628,59.300) and (85.464,57.757) .. (88.293,55.001) .. controls (91.122,52.244) and (92.711,48.500) .. (92.711,44.593);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (91.843,49.517)--(62.612,74.619);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (62.612,74.619)--(68.974,32.471);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (68.974,32.471)--(125.737,74.782);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (125.737,74.782)--(65.778,53.647);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (7.370,74.476)--(107.619,6.122);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (7.370,74.476)--(89.039,57.229);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (82.698,74.671)--(107.619,6.122);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (82.698,74.671)--(55.907,41.381);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (68.974,32.471)--(80.848,58.959);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (91.843,49.517)--(65.778,53.647);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (107.619,6.122)--(71.621,60.907);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (89.039,57.229)--(55.907,41.381);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (7.370,74.476)--(125.737,74.782);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (71.621,60.907)--(62.612,74.619);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (125.737,74.782)--(89.039,57.229);\endgroup
\node at (66.260,30.390) {\color[HTML]{00586F}\footnotesize $A$};
\node at (95.155,48.699) {\color[HTML]{00586F}\footnotesize $B$};
\node at (81.579,62.150) {\color[HTML]{00586F}\footnotesize $C$};
\node at (62.523,54.179) {\color[HTML]{00586F}\footnotesize $D$};
\node at (107.859,3.363) {\color[HTML]{B25813}\footnotesize $E$};
\node at (92.789,56.296) {\color[HTML]{B25813}\footnotesize $F$};
\node at (71.512,63.964) {\color[HTML]{B25813}\footnotesize $G$};
\node at (53.058,39.357) {\color[HTML]{B25813}\footnotesize $H$};
\node at (4.484,74.729) {\footnotesize $J$};
\node at (83.323,77.469) {\footnotesize $K$};
\node at (128.659,74.854) {\footnotesize $L$};
\node at (62.523,77.469) {\footnotesize $M$};
\node at (77.968,46.457) {\footnotesize $N$};}
\DefFig{MB1_362.66}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (81.298,53.018) .. controls (81.298,46.781) and (78.543,40.221) .. (73.637,34.780) .. controls (68.732,29.339) and (62.078,25.464) .. (55.141,24.006) .. controls (48.203,22.549) and (41.550,23.629) .. (36.644,27.008) .. controls (31.739,30.388) and (28.983,35.790) .. (28.983,42.027) .. controls (28.983,48.264) and (31.739,54.825) .. (36.644,60.266) .. controls (41.550,65.706) and (48.203,69.582) .. (55.141,71.039) .. controls (62.078,72.497) and (68.732,71.417) .. (73.637,68.037) .. controls (78.543,64.658) and (81.298,59.255) .. (81.298,53.018);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (55.466,88.765)--(11.307,9.196);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (11.307,9.196)--(88.315,38.281);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (88.315,38.281)--(55.466,88.765);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (59.577,13.802)--(98.062,77.890);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (98.062,77.890)--(9.842,58.184);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (9.842,58.184)--(59.577,13.802);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (55.466,88.765)--(59.577,13.802);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (11.307,9.196)--(98.062,77.890);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (88.315,38.281)--(9.842,58.184);\endgroup
\node at (55.315,92.871) {\color[HTML]{00586F}\footnotesize $A$};
\node at (9.065,5.365) {\color[HTML]{00586F}\footnotesize $B$};
\node at (92.131,37.555) {\color[HTML]{00586F}\footnotesize $C$};
\node at (59.570,9.990) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (101.566,81.400) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (9.483,56.046) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (47.730,19.425) {\footnotesize $M$};
\node at (85.470,50.505) {\footnotesize $N$};
\node at (39.775,69.190) {\footnotesize $O$};
\node at (71.965,27.565) {\footnotesize $P$};
\node at (68.820,74.925) {\footnotesize $Q$};
\node at (24.420,40.330) {\footnotesize $R$};}
\DefFig{MB1_365.67}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (28.618,45.065) .. controls (28.618,42.005) and (27.378,39.024) .. (25.170,36.777) .. controls (22.962,34.531) and (19.968,33.203) .. (16.845,33.086) .. controls (13.723,32.969) and (10.728,34.073) .. (8.520,36.154) .. controls (6.312,38.235) and (5.072,41.123) .. (5.072,44.183) .. controls (5.072,47.243) and (6.312,50.225) .. (8.520,52.471) .. controls (10.728,54.718) and (13.723,56.045) .. (16.845,56.162) .. controls (19.968,56.279) and (22.962,55.176) .. (25.170,53.095) .. controls (27.378,51.014) and (28.618,48.125) .. (28.618,45.065);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (11.850,68.047)--(28.618,44.959);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (28.618,44.959)--(12.460,33.752);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (28.218,2.148)--(5.579,47.552);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (5.579,47.552)--(20.879,55.615);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (28.618,44.959)--(5.579,47.552);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (12.460,33.752)--(20.879,55.615);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.34pt] (11.850,68.047)--(5.579,47.552);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.34pt] (28.218,2.148)--(28.618,44.959);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (11.850,68.047)--(28.218,2.148);\endgroup
\node at (30.807,45.607) {\footnotesize $M$};
\node at (10.854,32.232) {\footnotesize $N$};
\node at (3.837,47.471) {\footnotesize $O$};
\node at (21.926,57.557) {\footnotesize $P$};}
\DefFig{MB1_366.68}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (71.018,72.839) .. controls (71.018,61.912) and (62.161,53.054) .. (51.234,53.054) .. controls (40.307,53.054) and (31.449,61.912) .. (31.449,72.839) .. controls (31.449,83.765) and (40.307,92.623) .. (51.234,92.623) .. controls (62.161,92.623) and (71.018,83.765) .. (71.018,72.839);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.47pt] (93.373,58.182) .. controls (93.373,28.526) and (74.507,4.485) .. (51.234,4.485) .. controls (27.961,4.485) and (9.095,28.526) .. (9.095,58.182) .. controls (9.095,87.839) and (27.961,111.880) .. (51.234,111.880) .. controls (74.507,111.880) and (93.373,87.839) .. (93.373,58.182);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (37.861,87.419)--(67.154,61.092);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (64.607,87.419)--(35.314,61.092);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (51.234,99.685)--(51.234,39.516);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (77.711,75.400)--(24.757,75.400);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (40.041,109.951)--(71.959,11.428);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (30.509,11.428)--(62.427,109.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (86.579,87.419)--(9.157,61.092);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (15.888,87.419)--(93.311,61.092);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (40.041,109.951)--(30.509,11.428);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (30.509,11.428)--(86.579,87.419);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (86.579,87.419)--(15.888,87.419);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (15.888,87.419)--(71.959,11.428);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (71.959,11.428)--(62.427,109.951);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (62.427,109.951)--(9.157,61.092);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (9.157,61.092)--(93.311,61.092);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (93.311,61.092)--(40.041,109.951);\endgroup
\node at (34.789,90.452) {\color[HTML]{00586F}\footnotesize $A$};
\node at (67.930,90.452) {\color[HTML]{00586F}\footnotesize $B$};
\node at (70.311,57.677) {\color[HTML]{00586F}\footnotesize $C$};
\node at (32.226,57.860) {\color[HTML]{00586F}\footnotesize $D$};
\node at (51.268,104.184) {\color[HTML]{00586F}\footnotesize $E$};
\node at (81.846,75.621) {\color[HTML]{00586F}\footnotesize $F$};
\node at (51.268,34.789) {\color[HTML]{00586F}\footnotesize $G$};
\node at (20.507,75.987) {\color[HTML]{00586F}\footnotesize $B$};
\node at (40.099,113.889) {\color[HTML]{B25813}\footnotesize $M$};
\node at (29.113,7.324) {\color[HTML]{B25813}\footnotesize $N$};
\node at (90.818,87.522) {\color[HTML]{B25813}\footnotesize $O$};
\node at (11.902,87.156) {\color[HTML]{B25813}\footnotesize $P$};
\node at (72.142,7.141) {\color[HTML]{B25813}\footnotesize $Q$};
\node at (63.170,113.889) {\color[HTML]{B25813}\footnotesize $R$};
\node at (4.394,60.973) {\color[HTML]{B25813}\footnotesize $S$};
\node at (96.860,61.156) {\color[HTML]{B25813}\footnotesize $T$};}
\DefFig{MB1_367.69}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (34.045,75.697) .. controls (51.310,91.246) and (74.753,93.361) .. (86.406,80.422) .. controls (98.058,67.482) and (93.508,44.388) .. (76.243,28.840) .. controls (58.977,13.291) and (35.534,11.176) .. (23.882,24.115) .. controls (12.229,37.055) and (16.779,60.149) .. (34.045,75.697);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (65.696,88.895)--(91.031,72.819);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (91.031,72.819)--(84.591,38.281);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (84.591,38.281)--(39.766,15.985);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (39.766,15.985)--(17.706,37.852);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (17.706,37.852)--(32.232,73.991);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (32.232,73.991)--(65.696,88.895);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (84.884,88.885)--(97.275,56.501);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (97.275,56.501)--(66.380,12.121);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (66.380,12.121)--(20.291,18.812);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (20.291,18.812)--(15.090,57.117);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (15.090,57.117)--(47.384,88.905);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (47.384,88.905)--(84.884,88.885);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (84.884,88.885)--(20.291,18.812);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (97.275,56.501)--(15.090,57.117);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (66.380,12.121)--(47.384,88.905);\endgroup
\node at (63.978,83.437) {\footnotesize $A$};
\node at (85.500,68.695) {\footnotesize $B$};
\node at (80.783,40.981) {\footnotesize $C$};
\node at (43.340,22.702) {\footnotesize $D$};
\node at (22.997,40.097) {\footnotesize $E$};
\node at (36.559,69.874) {\footnotesize $F$};
\node at (88.154,92.281) {\color[HTML]{00586F}\footnotesize $G$};
\node at (101.421,58.081) {\color[HTML]{00586F}\footnotesize $H$};
\node at (67.516,7.666) {\color[HTML]{00586F}\footnotesize $J$};
\node at (15.036,15.331) {\color[HTML]{00586F}\footnotesize $K$};
\node at (10.909,56.902) {\color[HTML]{00586F}\footnotesize $L$};
\node at (46.288,94.050) {\color[HTML]{00586F}\footnotesize $M$};}
\DefFig{MB1_367.70}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (19.712,25.351) .. controls (14.554,32.903) and (15.689,42.656) .. (22.247,47.134) .. controls (28.804,51.612) and (38.301,49.119) .. (43.458,41.567) .. controls (48.616,34.014) and (47.481,24.262) .. (40.923,19.784) .. controls (34.366,15.306) and (24.869,17.798) .. (19.712,25.351);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (25.271,66.342)--(10.167,17.520);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (10.167,17.520)--(61.074,17.609);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (61.074,17.609)--(25.271,66.342);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (31.682,4.658)--(63.968,52.095);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (63.968,52.095)--(6.718,47.604);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (6.718,47.604)--(31.682,4.658);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (10.167,17.520)--(63.968,52.095);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (6.718,47.604)--(61.074,17.609);\endgroup
\node at (21.782,65.779) {\color[HTML]{00586F}\footnotesize $A$};
\node at (7.645,16.733) {\color[HTML]{00586F}\footnotesize $B$};
\node at (63.183,16.733) {\color[HTML]{00586F}\footnotesize $C$};
\node at (34.188,3.751) {\color[HTML]{B25813}\footnotesize $D$};
\node at (65.347,54.672) {\color[HTML]{B25813}\footnotesize $E$};
\node at (4.616,50.344) {\color[HTML]{B25813}\footnotesize $F$};
\node at (12.406,32.457) {\footnotesize $G$};
\node at (53.518,32.024) {\footnotesize $H$};
\node at (33.323,36.352) {\footnotesize $J$};}
\DefFig{MB1_368.71}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (33.819,42.842) .. controls (25.138,54.745) and (26.624,70.609) .. (37.138,78.277) .. controls (47.651,85.945) and (63.211,82.512) .. (71.892,70.609) .. controls (80.572,58.707) and (79.086,42.842) .. (68.573,35.174) .. controls (58.059,27.507) and (42.499,30.940) .. (33.819,42.842);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (55.501,31.091)--(72.255,70.100);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (72.255,70.100)--(29.666,68.290);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (29.666,68.290)--(55.501,31.091);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (47.860,82.267)--(31.683,46.220);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (31.683,46.220)--(73.153,39.756);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (73.153,39.756)--(47.860,82.267);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (44.860,109.347)--(16.059,31.524);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (16.059,31.524)--(99.823,30.605);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (99.823,30.605)--(44.860,109.347);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (51.367,9.962)--(108.253,87.758);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (108.253,87.758)--(13.794,79.170);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (13.794,79.170)--(51.367,9.962);\endgroup
\node at (43.701,113.094) {\color[HTML]{00586F}\footnotesize $A$};
\node at (14.407,27.613) {\color[HTML]{00586F}\footnotesize $B$};
\node at (102.769,28.093) {\color[HTML]{00586F}\footnotesize $C$};
\node at (50.184,5.763) {\color[HTML]{B25813}\footnotesize $D$};
\node at (111.413,90.043) {\color[HTML]{B25813}\footnotesize $E$};
\node at (8.884,80.198) {\color[HTML]{B25813}\footnotesize $F$};
\node at (54.746,25.932) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (78.517,69.633) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (25.212,72.034) {\color[HTML]{00586F}\footnotesize $C'$};
\node at (51.625,87.642) {\color[HTML]{B25813}\footnotesize $D'$};
\node at (26.893,42.980) {\color[HTML]{B25813}\footnotesize $E'$};
\node at (77.317,36.497) {\color[HTML]{B25813}\footnotesize $F'$};
\node at (42.433,74.703) {\footnotesize $M$};
\node at (42.500,58.108) {\footnotesize $N$};
\node at (45.141,39.619) {\footnotesize $O$};
\node at (58.348,46.342) {\footnotesize $P$};
\node at (70.353,52.825) {\footnotesize $Q$};
\node at (53.545,62.670) {\footnotesize $R$};}
\DefFig{MB1_370.72}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (35.755,40.785) .. controls (35.755,34.641) and (30.775,29.661) .. (24.632,29.661) .. controls (18.488,29.661) and (13.508,34.641) .. (13.508,40.785) .. controls (13.508,46.929) and (18.488,51.909) .. (24.632,51.909) .. controls (30.775,51.909) and (35.755,46.929) .. (35.755,40.785);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (6.999,9.962)--(18.346,65.652);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (18.346,65.652)--(58.840,17.201);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (6.999,9.962)--(40.046,39.688);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (11.785,33.453)--(58.840,17.201);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (33.167,47.919)--(2.482,3.410);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (13.732,43.006)--(66.534,12.799);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (4.018,2.482) .. controls (4.373,4.963) and (5.322,7.530) .. (6.999,9.962) .. controls (8.340,11.908) and (11.463,15.127) .. (15.127,15.836);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (52.116,28.126) .. controls (52.235,23.517) and (55.558,19.079) .. (58.840,17.201) .. controls (60.994,15.968) and (66.179,16.899) .. (68.898,18.318);\endgroup
\node at (18.554,67.716) {\footnotesize $N$};
\node at (42.780,39.826) {\footnotesize $O$};
\node at (9.336,33.208) {\footnotesize $M$};
\node at (26.944,25.645) {\footnotesize $P$};
\node at (3.900,9.691) {\color[HTML]{00586F}\footnotesize $A$};
\node at (11.581,42.544) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (33.799,29.308) {\color[HTML]{00586F}\footnotesize $S$};
\node at (61.925,20.327) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (35.217,49.398) {\color[HTML]{B25813}\footnotesize $R$};
\node at (17.490,28.599) {\color[HTML]{B25813}\footnotesize $T$};}
\DefFig{MB1_371.73}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (6.109,8.181)--(57.050,8.007);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (6.109,8.181)--(30.107,36.325);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (25.634,8.114)--(30.107,36.325);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (40.361,8.064)--(30.107,36.325);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (19.526,23.916)--(57.050,8.007);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (6.109,8.181)--(27.597,20.494);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (25.634,8.114)--(19.526,23.916);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (25.634,8.114)--(37.351,16.359);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (27.597,20.494)--(40.361,8.064);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (17.999,18.414)--(57.050,8.007);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (83.230,38.833)--(89.169,5.454);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (86.393,6.385)--(121.518,33.925);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (76.140,25.973)--(117.264,6.240);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (83.230,38.833)--(116.125,5.345);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (83.885,6.575)--(125.663,20.554);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (76.903,22.195)--(129.045,15.921);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (121.518,33.925)--(112.560,5.236);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (83.448,8.204)--(119.991,8.043);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (83.230,38.833)--(104.481,5.236);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (121.518,33.925)--(101.108,6.000);\endgroup
\node at (4.581,5.563) {\footnotesize $A$};
\node at (26.725,5.236) {\footnotesize $B$};
\node at (17.235,25.307) {\footnotesize $C$};
\node at (30.107,22.362) {\footnotesize $D$};
\node at (39.597,5.127) {\footnotesize $E$};
\node at (30.107,39.597) {\footnotesize $F$};
\node at (39.379,18.762) {\footnotesize $G$};
\node at (57.596,5.236) {\color[HTML]{00586F}\footnotesize $H$};
\node at (20.071,13.308) {\color[HTML]{00586F}\footnotesize $J$};
\node at (33.488,10.145) {\color[HTML]{00586F}\footnotesize $K$};
\node at (88.248,24.980) {\footnotesize $a$};
\node at (106.137,24.762) {\footnotesize $b$};
\node at (73.958,26.398) {\footnotesize $c$};
\node at (100.465,25.089) {\footnotesize $d$};
\node at (127.627,22.035) {\footnotesize $e$};
\node at (75.049,21.271) {\footnotesize $f$};
\node at (120.427,23.126) {\footnotesize $g$};
\node at (89.666,3.272) {\footnotesize $a$};
\node at (85.194,3.818) {\footnotesize $b$};
\node at (119.773,5.345) {\footnotesize $c$};
\node at (116.827,3.054) {\footnotesize $d$};
\node at (82.357,5.236) {\footnotesize $e$};
\node at (128.608,14.181) {\footnotesize $f$};
\node at (111.810,2.836) {\footnotesize $g$};
\node at (84.212,10.690) {\color[HTML]{B25813}\footnotesize $h$};
\node at (94.466,24.762) {\color[HTML]{B25813}\footnotesize $i$};
\node at (111.155,23.235) {\color[HTML]{B25813}\footnotesize $k$};
\node at (119.445,10.363) {\color[HTML]{B25813}\footnotesize $h$};
\node at (105.483,3.382) {\color[HTML]{B25813}\footnotesize $i$};
\node at (99.374,4.036) {\color[HTML]{B25813}\footnotesize $k$};}
\DefFig{MB1_379.74}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (5.942,6.151)--(15.012,24.916);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (15.012,24.916)--(30.649,6.151);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (5.942,6.151)--(30.649,6.151);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (17.925,6.776)--(17.925,5.525);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (25.391,6.776)--(25.391,5.525);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (76.936,22.101)--(48.997,22.205);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (48.997,22.205)--(62.550,5.004);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (57.564,22.173)--(62.550,5.004);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (66.729,22.139)--(62.550,5.004);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (76.936,22.101)--(62.550,5.004);\endgroup
\node at (5.004,3.440) {\color[HTML]{00586F}\footnotesize $A$};
\node at (17.618,3.440) {\color[HTML]{00586F}\footnotesize $F$};
\node at (24.916,3.440) {\color[HTML]{00586F}\footnotesize $G$};
\node at (30.545,3.440) {\color[HTML]{00586F}\footnotesize $B$};
\node at (12.614,24.707) {\footnotesize $C$};
\node at (48.893,24.603) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (57.546,24.499) {\color[HTML]{B25813}\footnotesize $F'$};
\node at (67.658,24.603) {\color[HTML]{B25813}\footnotesize $G'$};
\node at (77.666,24.603) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (62.654,2.606) {\color[HTML]{B25813}\footnotesize $C'$};}
\DefFig{MB1_380.75}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (63.747,52.559)--(41.063,2.913);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (63.747,52.559)--(90.002,1.515);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (76.138,28.469)--(4.195,4.995);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (63.747,52.559)--(68.874,1.398);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (70.366,39.691)--(30.423,2.564);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (57.959,39.892)--(114.209,4.547);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (3.263,7.925)--(110.479,7.925);\endgroup
\node at (63.747,55.473) {\footnotesize $P$};
\node at (45.917,21.676) {\footnotesize $Q$};
\node at (78.664,30.300) {\footnotesize $R$};
\node at (64.086,31.365) {\color[HTML]{00586F}\footnotesize $S$};
\node at (73.420,40.556) {\color[HTML]{00586F}\footnotesize $Q'$};
\node at (12.819,5.128) {\color[HTML]{B25813}\footnotesize $X$};
\node at (31.433,6.371) {\color[HTML]{B25813}\footnotesize $Y'$};
\node at (45.917,5.477) {\color[HTML]{B25813}\footnotesize $Z$};
\node at (71.672,5.477) {\color[HTML]{B25813}\footnotesize $X'$};
\node at (84.258,5.477) {\color[HTML]{B25813}\footnotesize $Y$};
\node at (106.284,5.244) {\color[HTML]{B25813}\footnotesize $Z'$};}
\DefFig{MB1_382.76}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (24.547,49.319)--(12.837,21.732);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (12.837,21.732)--(37.158,21.619);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (37.158,21.619)--(24.547,49.319);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (19.359,35.080)--(17.908,35.696);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (12.837,21.732)--(6.049,5.743);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (32.596,31.641)--(6.049,5.743);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (56.526,7.769)--(101.566,26.011);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (94.022,47.630)--(109.857,2.252);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (94.022,47.630)--(72.024,2.477);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (94.022,47.630)--(94.349,2.139);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (98.100,35.944)--(66.210,4.054);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (101.566,26.011)--(97.175,2.027);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (80.510,42.920)--(128.253,4.581);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (57.427,10.922)--(129.041,10.922);\endgroup
\node at (24.998,52.247) {\footnotesize $A$};
\node at (9.684,21.507) {\footnotesize $B$};
\node at (39.973,20.944) {\footnotesize $C$};
\node at (23.083,18.917) {\footnotesize $D$};
\node at (35.469,32.091) {\footnotesize $E$};
\node at (15.426,35.132) {\footnotesize $F$};
\node at (5.630,3.040) {\color[HTML]{00586F}\footnotesize $G$};
\node at (64.408,8.220) {\footnotesize $a$};
\node at (69.300,9.300) {\footnotesize $e$};
\node at (77.470,8.333) {\footnotesize $c$};
\node at (91.770,8.107) {\footnotesize $d$};
\node at (101.454,7.882) {\footnotesize $f$};
\node at (111.138,8.783) {\footnotesize $b$};
\node at (119.808,8.220) {\color[HTML]{00586F}\footnotesize $g$};}
\DefFig{MB1_383.77}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (6.215,39.019)--(11.105,27.405);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (11.105,27.405)--(22.006,24.043);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (22.006,24.043)--(29.544,44.826);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (29.544,44.826)--(6.215,39.019);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (9.072,34.069)--(7.758,33.516);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (16.656,26.439)--(16.236,25.076);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (24.275,32.392)--(25.616,31.905);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (16.652,40.882)--(16.307,42.266);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (11.105,27.405)--(17.616,11.941);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (22.006,24.043)--(17.616,11.941);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (86.086,45.234)--(60.047,1.834);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (86.086,45.234)--(128.264,4.890);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (97.802,34.027)--(74.514,4.992);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (77.529,30.971)--(122.559,6.610);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (96.376,54.912)--(41.872,3.645);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (96.376,54.912)--(99.980,2.139);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (98.236,27.678)--(50.633,7.946);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (79.137,38.697)--(72.333,6.011);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (86.086,45.234)--(93.829,3.260);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (40.547,9.984)--(129.690,9.780);\endgroup
\node at (3.464,38.713) {\footnotesize $A$};
\node at (8.863,26.284) {\footnotesize $B$};
\node at (24.349,22.719) {\footnotesize $C$};
\node at (32.193,45.234) {\footnotesize $D$};
\node at (5.400,32.805) {\footnotesize $E$};
\node at (15.995,22.107) {\footnotesize $F$};
\node at (27.507,30.767) {\footnotesize $G$};
\node at (16.097,44.113) {\footnotesize $H$};
\node at (19.968,10.392) {\color[HTML]{00586F}\footnotesize $J$};
\node at (42.687,7.743) {\footnotesize $e$};
\node at (53.588,6.520) {\footnotesize $g$};
\node at (65.813,7.131) {\footnotesize $a$};
\node at (74.778,8.252) {\footnotesize $h$};
\node at (79.566,7.437) {\footnotesize $c$};
\node at (97.191,7.335) {\footnotesize $f$};
\node at (113.797,7.641) {\footnotesize $d$};
\node at (128.264,7.845) {\footnotesize $b$};
\node at (90.773,7.233) {\color[HTML]{00586F}\footnotesize $i$};}
\DefFig{MB1_386.78}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (58.910,57.375)--(33.433,5.305);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (58.910,57.375)--(79.814,3.909);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (66.169,38.808)--(20.760,3.490);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (58.910,57.375)--(70.809,2.792);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (54.470,48.301)--(111.120,2.334);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (77.888,29.299)--(5.444,8.363);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (49.741,54.443)--(78.438,17.170);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (5.723,11.028)--(111.120,11.028);\endgroup
\node at (58.910,60.725) {\color[HTML]{00586F}\footnotesize $A$};
\node at (36.854,20.800) {\color[HTML]{00586F}\footnotesize $B$};
\node at (69.380,40.483) {\color[HTML]{00586F}\footnotesize $C$};
\node at (29.036,6.840) {\color[HTML]{00586F}\footnotesize $a$};
\node at (81.944,8.236) {\color[HTML]{00586F}\footnotesize $b$};
\node at (36.993,7.399) {\color[HTML]{00586F}\footnotesize $c$};
\node at (81.664,30.711) {\color[HTML]{B25813}\footnotesize $A'$};
\node[fill=white,inner sep=0.5pt] at (60.250,43.650) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (62.260,22.196) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (65.750,7.817) {\color[HTML]{B25813}\footnotesize $a'$};
\node at (14.099,7.678) {\color[HTML]{B25813}\footnotesize $b'$};
\node at (99.114,7.817) {\color[HTML]{B25813}\footnotesize $c'$};
\node at (58.771,36.993) {\footnotesize $D$};
\node at (74.334,25.321) {\footnotesize $E$};
\node at (50.255,46.765) {\footnotesize $F$};}
\DefFig{MB1_403.unnumbered}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (8.165,64.580)--(66.659,64.580);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (66.659,64.580)--(66.659,6.087);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (66.659,6.087)--(8.165,6.087);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (8.165,6.087)--(8.165,64.580);\endgroup
\node at (37.412,35.334) {\footnotesize $1$};}
\DefFig{MB1_403.unnumbered2}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (69.208,34.411) .. controls (69.208,17.178) and (55.239,3.208) .. (38.006,3.208) .. controls (20.773,3.208) and (6.803,17.178) .. (6.803,34.411) .. controls (6.803,51.643) and (20.773,65.613) .. (38.006,65.613) .. controls (55.239,65.613) and (69.208,51.643) .. (69.208,34.411);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (38.115,65.613)--(56.258,9.104);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (67.715,43.949)--(19.578,9.232);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (56.258,9.104)--(8.364,44.156);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (19.578,9.232)--(38.115,65.613);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (8.364,44.156)--(67.715,43.949);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (38.115,65.613)--(67.715,43.949);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (67.715,43.949)--(56.258,9.104);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (56.258,9.104)--(19.578,9.232);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (19.578,9.232)--(8.364,44.156);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (8.364,44.156)--(38.115,65.613);\endgroup
\node at (38.126,68.823) {\color[HTML]{00586F}\footnotesize $A$};
\node at (70.771,44.930) {\color[HTML]{00586F}\footnotesize $B$};
\node at (58.136,6.500) {\color[HTML]{00586F}\footnotesize $C$};
\node at (17.682,6.641) {\color[HTML]{00586F}\footnotesize $D$};
\node at (5.315,45.159) {\color[HTML]{00586F}\footnotesize $E$};}
\DefFig{MB1_403.unnumbered3}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (64.215,34.382) .. controls (64.215,18.879) and (51.648,6.311) .. (36.145,6.311) .. controls (20.642,6.311) and (8.075,18.879) .. (8.075,34.382) .. controls (8.075,49.884) and (20.642,62.452) .. (36.145,62.452) .. controls (51.648,62.452) and (64.215,49.884) .. (64.215,34.382);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (36.267,62.452)--(9.487,43.172);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (52.545,11.601)--(62.879,42.939);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (9.487,43.172)--(19.547,11.745);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (62.879,42.939)--(36.267,62.452);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (19.547,11.745)--(52.545,11.601);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (36.267,62.452)--(52.545,11.601);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (52.545,11.601)--(9.487,43.172);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (9.487,43.172)--(62.879,42.939);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (62.879,42.939)--(19.547,11.745);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (19.547,11.745)--(36.267,62.452);\endgroup
\node at (36.283,66.125) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (54.691,8.619) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (5.998,44.323) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (66.377,44.059) {\color[HTML]{B25813}\footnotesize $D'$};
\node at (17.375,8.782) {\color[HTML]{B25813}\footnotesize $E'$};}
\DefFig{MB1_403.unnumbered4}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (64.352,33.255) .. controls (64.352,18.099) and (52.066,5.812) .. (36.910,5.812) .. controls (21.753,5.812) and (9.467,18.099) .. (9.467,33.255) .. controls (9.467,48.411) and (21.753,60.698) .. (36.910,60.698) .. controls (52.066,60.698) and (64.352,48.411) .. (64.352,33.255);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (37.053,60.698)--(52.924,10.969);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (63.053,41.599)--(20.663,11.138);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (52.924,10.969)--(10.855,41.872);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (20.663,11.138)--(37.053,60.698);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (10.855,41.872)--(63.053,41.599);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (37.053,60.698)--(63.053,41.599);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (63.053,41.599)--(52.924,10.969);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (52.924,10.969)--(20.663,11.138);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (20.663,11.138)--(10.855,41.872);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (10.855,41.872)--(37.053,60.698);\endgroup
\node at (37.072,64.352) {\color[HTML]{00586F}\footnotesize $\mathfrak{A}$};
\node at (66.535,42.710) {\color[HTML]{00586F}\footnotesize $\mathfrak{B}$};
\node at (55.056,8.002) {\color[HTML]{00586F}\footnotesize $\mathfrak{C}$};
\node at (18.500,8.193) {\color[HTML]{00586F}\footnotesize $\mathfrak{D}$};
\node at (7.385,43.020) {\color[HTML]{00586F}\footnotesize $\mathfrak{E}$};}
\DefFig{MB1_403.unnumbered5}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (69.049,34.670) .. controls (69.049,17.414) and (55.060,3.425) .. (37.804,3.425) .. controls (20.547,3.425) and (6.558,17.414) .. (6.558,34.670) .. controls (6.558,51.927) and (20.547,65.916) .. (37.804,65.916) .. controls (55.060,65.916) and (69.049,51.927) .. (69.049,34.670);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (37.640,65.915)--(8.037,44.170);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (56.301,9.489)--(67.469,44.481);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (8.037,44.170)--(19.571,9.296);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (67.469,44.481)--(37.640,65.915);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (19.571,9.296)--(56.301,9.489);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (37.640,65.915)--(56.301,9.489);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (56.301,9.489)--(8.037,44.170);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (8.037,44.170)--(67.469,44.481);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (67.469,44.481)--(19.571,9.296);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (19.571,9.296)--(37.640,65.915);\endgroup
\node at (37.623,69.150) {\color[HTML]{B25813}\footnotesize $\mathfrak{A}'$};
\node at (58.216,6.882) {\color[HTML]{B25813}\footnotesize $\mathfrak{B}'$};
\node at (4.956,45.153) {\color[HTML]{B25813}\footnotesize $\mathfrak{C}'$};
\node at (70.540,45.497) {\color[HTML]{B25813}\footnotesize $\mathfrak{D}'$};
\node at (17.683,6.670) {\color[HTML]{B25813}\footnotesize $\mathfrak{E}'$};}
\DefFig{MB1_410.1}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (64.098,35.265) .. controls (64.098,20.249) and (51.926,8.076) .. (36.910,8.076) .. controls (21.894,8.076) and (9.721,20.249) .. (9.721,35.265) .. controls (9.721,50.281) and (21.894,62.454) .. (36.910,62.454) .. controls (51.926,62.454) and (64.098,50.281) .. (64.098,35.265);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (38.938,62.378)--(64.098,35.265);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (64.098,35.265)--(56.676,16.597);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (56.676,16.597)--(35.259,8.126);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (35.259,8.126)--(10.351,29.444);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (10.351,29.444)--(13.792,49.576);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (13.792,49.576)--(38.938,62.378);\endgroup
\node at (39.198,65.840) {\footnotesize $A$};
\node at (67.570,35.265) {\footnotesize $B$};
\node at (59.200,14.213) {\footnotesize $C$};
\node at (35.049,4.661) {\footnotesize $D$};
\node at (6.960,28.701) {\footnotesize $E$};
\node at (10.840,51.403) {\footnotesize $F$};}
\DefFig{MB1_410.2}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (67.195,33.694) .. controls (67.195,17.973) and (54.450,5.228) .. (38.729,5.228) .. controls (23.008,5.228) and (10.263,17.973) .. (10.263,33.694) .. controls (10.263,49.415) and (23.008,62.160) .. (38.729,62.160) .. controls (54.450,62.160) and (67.195,49.415) .. (67.195,33.694);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (50.582,59.574)--(66.250,40.967);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (66.250,40.967)--(17.835,14.362);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (17.835,14.362)--(53.517,9.371);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (53.517,9.371)--(64.150,20.886);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (64.150,20.886)--(12.005,43.499);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (12.005,43.499)--(50.582,59.574);\endgroup
\node at (52.115,62.919) {\footnotesize $A$};
\node at (69.807,41.908) {\footnotesize $B$};
\node at (15.134,11.863) {\footnotesize $C$};
\node at (55.429,6.227) {\footnotesize $D$};
\node at (67.436,19.231) {\footnotesize $E$};
\node at (8.551,44.767) {\footnotesize $F$};}
\DefFig{MB1_410.3}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (67.500,33.651) .. controls (67.500,17.581) and (54.472,4.553) .. (38.402,4.553) .. controls (22.331,4.553) and (9.304,17.581) .. (9.304,33.651) .. controls (9.304,49.722) and (22.331,62.749) .. (38.402,62.749) .. controls (54.472,62.749) and (67.500,49.722) .. (67.500,33.651);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (26.676,60.282)--(62.174,50.432);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (62.174,50.432)--(11.739,45.304);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (11.739,45.304)--(65.488,23.017);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (65.488,23.017)--(22.627,9.200);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (22.627,9.200)--(59.077,13.175);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (59.077,13.175)--(26.676,60.282);\endgroup
\node at (25.161,63.724) {\footnotesize $A$};
\node at (65.247,52.600) {\footnotesize $B$};
\node at (8.292,46.810) {\footnotesize $C$};
\node at (68.988,21.643) {\footnotesize $D$};
\node at (20.588,6.040) {\footnotesize $E$};
\node at (61.749,10.529) {\footnotesize $F$};}
\DefFig{MB1_411.4}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (66.510,33.745) .. controls (66.510,18.357) and (54.035,5.882) .. (38.647,5.882) .. controls (23.258,5.882) and (10.783,18.357) .. (10.783,33.745) .. controls (10.783,49.134) and (23.258,61.609) .. (38.647,61.609) .. controls (54.035,61.609) and (66.510,49.134) .. (66.510,33.745);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (21.474,11.803)--(10.786,33.371);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (10.786,33.371)--(19.135,53.636);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (19.135,53.636)--(66.470,35.249);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (66.470,35.249)--(51.640,9.097);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (51.640,9.097)--(31.042,60.551);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (31.042,60.551)--(21.474,11.803);\endgroup
\node at (19.267,8.982) {\footnotesize $A$};
\node at (7.204,33.323) {\footnotesize $B$};
\node at (16.626,56.193) {\footnotesize $C$};
\node at (70.046,35.443) {\footnotesize $D$};
\node at (53.310,5.928) {\footnotesize $E$};
\node at (30.065,63.997) {\footnotesize $F$};}
\DefFig{MB1_411.5}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (67.896,33.057) .. controls (67.896,17.205) and (55.046,4.355) .. (39.194,4.355) .. controls (23.342,4.355) and (10.491,17.205) .. (10.491,33.057) .. controls (10.491,48.909) and (23.342,61.760) .. (39.194,61.760) .. controls (55.046,61.760) and (67.896,48.909) .. (67.896,33.057);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (44.079,61.341)--(66.113,23.099);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (66.113,23.099)--(12.274,23.099);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (12.274,23.099)--(32.591,60.990);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (32.591,60.990)--(60.048,13.336);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (60.048,13.336)--(18.339,13.336);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (18.339,13.336)--(44.079,61.341);\endgroup
\node at (44.719,65.047) {\footnotesize $A$};
\node at (69.641,21.795) {\footnotesize $B$};
\node at (8.747,21.795) {\footnotesize $C$};
\node at (31.725,64.650) {\footnotesize $D$};
\node at (63.677,14.844) {\footnotesize $E$};
\node at (14.276,14.24) {\footnotesize $F$};}
\DefFig{MB1_426.10}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (65.992,34.763) .. controls (65.992,18.106) and (52.489,4.603) .. (35.832,4.603) .. controls (19.176,4.603) and (5.673,18.106) .. (5.673,34.763) .. controls (5.673,51.419) and (19.176,64.922) .. (35.832,64.922) .. controls (52.489,64.922) and (65.992,51.419) .. (65.992,34.763);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (36.517,64.915)--(54.772,11.291);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (54.772,11.291)--(10.090,19.049);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (10.090,19.049)--(61.846,19.501);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (61.846,19.501)--(15.769,12.244);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (15.769,12.244)--(36.517,64.915);\endgroup}
\DefFig{MB1_426.11}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (65.922,35.229) .. controls (65.922,18.777) and (52.584,5.440) .. (36.132,5.440) .. controls (19.680,5.440) and (6.343,18.777) .. (6.343,35.229) .. controls (6.343,51.681) and (19.680,65.018) .. (36.132,65.018) .. controls (52.584,65.018) and (65.922,51.681) .. (65.922,35.229);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (38.366,64.934)--(59.734,17.053);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (59.734,17.053)--(10.545,19.976);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (10.545,19.976)--(64.265,25.432);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (64.265,25.432)--(6.973,29.137);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (6.973,29.137)--(38.366,64.934);\endgroup}
\DefFig{MB1_426.6}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (65.352,32.927) .. controls (65.352,17.526) and (52.866,5.040) .. (37.465,5.040) .. controls (22.064,5.040) and (9.579,17.526) .. (9.579,32.927) .. controls (9.579,48.328) and (22.064,60.813) .. (37.465,60.813) .. controls (52.866,60.813) and (65.352,48.328) .. (65.352,32.927);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (38.147,60.805)--(64.189,40.894);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (64.189,40.894)--(53.300,9.973);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (53.300,9.973)--(20.528,10.773);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (20.528,10.773)--(11.162,42.190);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (11.162,42.190)--(38.147,60.805);\endgroup
\node at (38.231,64.280) {\color[HTML]{00586F}\footnotesize $A$};
\node at (67.521,41.887) {\color[HTML]{00586F}\footnotesize $B$};
\node at (55.274,7.111) {\color[HTML]{00586F}\footnotesize $C$};
\node at (18.416,8.012) {\color[HTML]{00586F}\footnotesize $D$};
\node at (7.883,43.344) {\color[HTML]{00586F}\footnotesize $E$};}
\DefFig{MB1_426.7}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (64.783,32.391) .. controls (64.783,16.996) and (52.302,4.515) .. (36.907,4.515) .. controls (21.511,4.515) and (9.030,16.996) .. (9.030,32.391) .. controls (9.030,47.787) and (21.511,60.268) .. (36.907,60.268) .. controls (52.302,60.268) and (64.783,47.787) .. (64.783,32.391);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (36.907,60.268)--(61.048,18.453);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (61.048,18.453)--(12.765,18.453);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (12.765,18.453)--(36.907,60.268);\endgroup
\node at (36.907,63.801) {\color[HTML]{00586F}\footnotesize $A$};
\node at (62.947,14.827) {\color[HTML]{B25813}\footnotesize $B$};
\node at (10.867,14.827) {\color[HTML]{B25813}\footnotesize $C$};
\node at (66.605,22.165) {\color[HTML]{B25813}\footnotesize $D$};
\node at (7.208,22.165) {\color[HTML]{B25813}\footnotesize $E$};}
\DefFig{MB1_426.8}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (63.347,33.193) .. controls (63.347,17.937) and (50.980,5.570) .. (35.724,5.570) .. controls (20.469,5.570) and (8.101,17.937) .. (8.101,33.193) .. controls (8.101,48.448) and (20.469,60.816) .. (35.724,60.816) .. controls (50.980,60.816) and (63.347,48.448) .. (63.347,33.193);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (35.965,60.815)--(50.157,9.640);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (50.157,9.640)--(9.158,40.760);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (9.158,40.760)--(62.394,40.389);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (62.394,40.389)--(21.374,9.590);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (21.374,9.590)--(35.965,60.815);\endgroup
\node at (35.995,64.190) {\color[HTML]{00586F}\footnotesize $A$};
\node at (51.921,6.762) {\color[HTML]{00586F}\footnotesize $B$};
\node at (5.912,41.685) {\color[HTML]{00586F}\footnotesize $C$};
\node at (65.653,41.268) {\color[HTML]{00586F}\footnotesize $D$};
\node at (19.620,6.706) {\color[HTML]{00586F}\footnotesize $E$};}
\DefFig{MB1_426.9}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (66.605,34.618) .. controls (66.605,17.959) and (53.100,4.454) .. (36.440,4.454) .. controls (19.781,4.454) and (6.276,17.959) .. (6.276,34.618) .. controls (6.276,51.278) and (19.781,64.783) .. (36.440,64.783) .. controls (53.100,64.783) and (66.605,51.278) .. (66.605,34.618);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (36.124,64.781)--(63.000,20.318);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (63.000,20.318)--(18.498,10.370);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (18.498,10.370)--(54.383,10.370);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (54.383,10.370)--(9.757,20.550);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (9.757,20.550)--(36.124,64.781);\endgroup}
\DefFig{MB1_443.1}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (9.460,45.449)--(124.007,45.346);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (69.197,70.486)--(35.260,45.426);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (69.197,70.486)--(70.956,45.394);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (57.516,61.860)--(91.234,45.375);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (51.810,21.246)--(81.673,45.384);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (51.810,21.246)--(117.906,45.351);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (81.901,32.220)--(19.961,45.439);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.374pt,dash pattern=on 2.25pt off 1.50pt] (62.763,5.243)--(35.260,45.426);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.374pt,dash pattern=on 2.25pt off 1.50pt] (62.763,5.243)--(91.234,45.375);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.374pt,dash pattern=on 2.25pt off 1.50pt] (62.763,5.243)--(70.956,45.394);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.374pt,dash pattern=on 2.25pt off 1.50pt] (69.197,70.486)--(81.673,45.384);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.374pt,dash pattern=on 2.25pt off 1.50pt] (57.516,61.860)--(117.906,45.351);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.374pt,dash pattern=on 2.25pt off 1.50pt] (75.994,56.809)--(19.961,45.439);\endgroup
\node at (6.375,45.552) {\footnotesize $M$};
\node at (127.195,45.449) {\footnotesize $N$};
\node at (53.263,62.929) {\footnotesize $A$};
\node at (69.201,73.726) {\footnotesize $B$};
\node at (67.248,52.235) {\footnotesize $C$};
\node at (66.117,38.868) {\footnotesize $F$};
\node at (84.214,28.997) {\footnotesize $G$};
\node at (48.739,20.462) {\footnotesize $H$};
\node at (61.901,2.365) {\color[HTML]{00586F}\footnotesize $D$};
\node at (77.633,60.050) {\color[HTML]{B25813}\footnotesize $J$};
\node at (17.892,41.644) {\footnotesize $H'$};
\node at (34.858,38.765) {\footnotesize $C'$};
\node at (72.731,43.641) {\footnotesize $A'$};
\node at (84.419,42.055) {\footnotesize $G'$};
\node at (94.393,42.055) {\footnotesize $B'$};
\node at (118.557,41.850) {\footnotesize $F'$};}
\DefFig{MB1_445.2}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (15.329,79.516)--(6.066,8.853);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (15.329,79.516)--(88.370,92.141);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (11.948,53.724)--(50.181,53.495);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (39.725,83.733)--(50.181,53.495);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.374pt,dash pattern=on 2.25pt off 1.50pt] (15.329,79.516)--(26.198,53.639);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.374pt,dash pattern=on 2.25pt off 1.50pt] (39.725,83.733)--(6.066,8.853);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.374pt,dash pattern=on 2.25pt off 1.50pt] (6.066,8.853)--(88.370,92.141);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.374pt,dash pattern=on 2.25pt off 1.50pt] (11.948,53.724)--(88.370,92.141);\endgroup
\node at (14.920,83.451) {\footnotesize $A$};
\node at (39.676,87.222) {\footnotesize $B$};
\node at (52.792,51.481) {\footnotesize $C$};
\node at (8.198,53.284) {\footnotesize $D$};
\node at (28.528,49.513) {\color[HTML]{B25813}\footnotesize $F$};
\node at (5.246,4.427) {\color[HTML]{B25813}\footnotesize $G$};
\node at (90.829,95.911) {\color[HTML]{B25813}\footnotesize $H$};
\node at (18.526,60.990) {\color[HTML]{B25813}\footnotesize $J$};
\node at (16.723,69.187) {\color[HTML]{B25813}\footnotesize $a$};
\node at (31.479,71.975) {\color[HTML]{B25813}\footnotesize $b$};
\node at (71.319,70.007) {\color[HTML]{B25813}\footnotesize $c$};
\node at (51.317,77.549) {\color[HTML]{B25813}\footnotesize $d$};
\node at (18.699,39.777) {\color[HTML]{B25813}\footnotesize $b$};
\node at (33.118,31.807) {\color[HTML]{B25813}\footnotesize $c$};}
\DefFig{MB1_457.1}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (7.219,3.880)--(62.893,4.241);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (7.219,3.880)--(58.291,23.280);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (72.097,4.151)--(127.952,4.331);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (72.097,4.151)--(131.020,32.845);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (36.635,33.206)--(22.739,3.981);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (36.635,33.206)--(37.989,4.080);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (36.635,33.206)--(52.246,4.172);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (85.001,4.192)--(96.280,38.933);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (98.897,4.237)--(110.176,38.978);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (112.973,4.283)--(124.253,39.023);\endgroup
\node at (4.782,3.519) {\footnotesize $A$};
\node at (21.295,1.624) {\footnotesize $B$};
\node at (37.808,1.805) {\footnotesize $C$};
\node at (52.065,1.805) {\footnotesize $D$};
\node at (61.269,6.407) {\footnotesize $a$};
\node at (9.384,7.941) {\footnotesize $A'$};
\node at (23.461,13.716) {\footnotesize $B'$};
\node at (34.289,17.415) {\footnotesize $C'$};
\node at (46.651,22.378) {\footnotesize $D'$};
\node at (57.840,19.310) {\footnotesize $a'$};
\node at (36.635,35.913) {\color[HTML]{B25813}\footnotesize $O$};
\node at (71.917,2.075) {\footnotesize $\alpha$};
\node at (84.098,2.075) {\footnotesize $\beta$};
\node at (98.085,2.075) {\footnotesize $\gamma$};
\node at (112.342,2.075) {\footnotesize $\delta$};
\node at (84.459,14.257) {\footnotesize $\beta'$};
\node at (100.972,22.198) {\footnotesize $\gamma'$};
\node at (117.666,29.958) {\footnotesize $\delta'$};
\node at (98.175,37.447) {\color[HTML]{B25813}\footnotesize $o$};
\node at (111.891,37.447) {\color[HTML]{B25813}\footnotesize $o$};
\node at (126.057,37.447) {\color[HTML]{B25813}\footnotesize $o$};}
\DefFig{MB1_461.2}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (54.662,26.957)--(6.739,27.171);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (25.245,67.285)--(6.739,27.171);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (25.245,67.285)--(35.685,27.041);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (25.245,67.285)--(21.116,27.107);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (54.662,26.957)--(15.863,46.947);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (54.662,26.957)--(12.624,39.927);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (122.589,26.743)--(64.504,67.606);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (122.589,26.743)--(83.926,26.825);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (64.504,67.606)--(93.493,6.739);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (122.589,26.743)--(93.493,6.739);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (122.589,26.743)--(88.333,17.573);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (64.504,67.606)--(108.005,16.716);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (64.504,67.606)--(116.528,22.576);\endgroup
\node at (54.234,23.962) {\color[HTML]{00586F}\footnotesize $A$};
\node at (25.459,70.494) {\color[HTML]{00586F}\footnotesize $B$};
\node at (3.958,26.743) {\color[HTML]{00586F}\footnotesize $C$};
\node at (35.514,24.282) {\color[HTML]{00586F}\footnotesize $M$};
\node at (12.944,47.281) {\color[HTML]{00586F}\footnotesize $N$};
\node at (20.432,24.603) {\color[HTML]{00586F}\footnotesize $P$};
\node at (9.413,40.435) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (36.049,40.435) {\color[HTML]{00586F}\footnotesize $D$};
\node at (24.710,33.268) {\color[HTML]{00586F}\footnotesize $E$};
\node at (126.226,27.492) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (64.076,70.922) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (79.480,28.026) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (113.600,29.000) {\color[HTML]{B25813}\footnotesize $M'$};
\node at (93.386,3.530) {\color[HTML]{B25813}\footnotesize $N'$};
\node at (101.300,29.300) {\color[HTML]{B25813}\footnotesize $P'$};
\node at (84.721,15.939) {\color[HTML]{B25813}\footnotesize $Q'$};
\node at (120.450,20.218) {\color[HTML]{B25813}\footnotesize $D'$};
\node at (100.553,17.329) {\color[HTML]{B25813}\footnotesize $E'$};}
\DefFig{MB1_463.3}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (10.628,30.467)--(70.855,29.334);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (10.628,30.467)--(20.690,48.323);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (70.855,29.334)--(20.690,48.323);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (10.628,30.467)--(31.601,6.802);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (70.855,29.334)--(31.601,6.802);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (20.690,48.323)--(31.601,6.802);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (10.628,30.467)--(55.692,51.866);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (70.855,29.334)--(55.692,51.866);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (10.628,30.467)--(50.624,33.652);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (70.855,29.334)--(50.624,33.652);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (55.692,51.866)--(49.534,29.735);\endgroup
\node at (7.652,29.901) {\footnotesize $A$};
\node at (73.547,29.050) {\footnotesize $B$};
\node at (20.973,51.582) {\color[HTML]{00586F}\footnotesize $C$};
\node at (31.459,3.684) {\color[HTML]{00586F}\footnotesize $D$};
\node at (29.192,26.500) {\color[HTML]{00586F}\footnotesize $M$};
\node at (55.975,54.983) {\color[HTML]{B25813}\footnotesize $E$};
\node at (49.24,35.537) {\color[HTML]{B25813}\footnotesize $F$};
\node at (48.181,26.641) {\color[HTML]{B25813}\footnotesize $N$};}
\DefFig{MB1_469.4}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (81.164,76.012)--(49.097,6.622);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (81.164,76.012)--(111.518,31.838);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (81.164,76.012)--(77.132,32.035);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (15.523,32.388)--(111.518,31.838);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (60.884,32.128)--(98.237,51.166);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (111.518,31.838)--(66.335,43.923);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (15.523,32.388)--(98.237,51.166);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (98.237,51.166)--(49.097,6.622);\endgroup
\node at (81.095,79.611) {\footnotesize $A$};
\node at (55.323,29.415) {\footnotesize $B$};
\node at (114.828,32.654) {\footnotesize $C$};
\node at (74.213,34.813) {\footnotesize $D$};
\node at (78.936,27.661) {\footnotesize $F$};
\node at (102.280,52.894) {\footnotesize $G$};
\node at (66.073,47.844) {\footnotesize $H$};
\node at (12.414,32.654) {\color[HTML]{B25813}\footnotesize $K$};
\node at (82.309,51.140) {\color[HTML]{B25813}\footnotesize $L$};
\node at (47.497,3.373) {\color[HTML]{B25813}\footnotesize $M$};
\node at (87.437,35.083) {\color[HTML]{B25813}\footnotesize $N$};}
\DefFig{MB1_471.5}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (41.626,79.928)--(8.705,6.331);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (41.626,79.928)--(105.885,6.647);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (8.705,6.331)--(105.885,6.647);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (41.626,79.928)--(39.845,6.432);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (41.626,79.928)--(53.991,6.478);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (25.363,43.571)--(105.885,6.647);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (25.363,43.571)--(40.331,26.520);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (40.331,26.520)--(53.991,6.478);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (8.705,6.331)--(49.619,32.448);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (20.434,32.552)--(105.885,6.647);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (20.434,32.552)--(83.365,32.329);\endgroup
\node at (21.842,45.108) {\footnotesize $A$};
\node at (52.388,36.719) {\footnotesize $B$};
\node at (53.813,2.691) {\footnotesize $C$};
\node at (4.748,6.014) {\footnotesize $D$};
\node at (41.626,83.885) {\footnotesize $F$};
\node at (38.229,22.901) {\footnotesize $G$};
\node at (110.158,6.331) {\footnotesize $H$};
\node at (16.460,32.763) {\footnotesize $L$};
\node at (39.410,2.849) {\footnotesize $N$};
\node at (55.396,18.360) {\footnotesize $R$};
\node at (27.065,35.295) {\color[HTML]{B25813}\footnotesize $O$};
\node at (44.317,39.727) {\color[HTML]{B25813}\footnotesize $Z$};
\node at (86.417,34.662) {\color[HTML]{B25813}\footnotesize $P$};}
\DefFig{MB1_472.6}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (39.635,7.330)--(61.081,58.638);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (8.823,28.233)--(75.062,28.504);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (39.635,7.330)--(26.468,64.610);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (8.823,28.233)--(61.081,58.638);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (26.468,64.610)--(75.062,28.504);\endgroup
\node at (46.422,53.751) {\footnotesize $A$};
\node at (57.471,44.248) {\footnotesize $B$};
\node at (50.086,25.383) {\footnotesize $C$};
\node at (31.626,25.790) {\footnotesize $D$};
\node at (28.369,43.571) {\footnotesize $E$};
\node at (39.363,4.344) {\footnotesize $F$};
\node at (5.837,28.233) {\footnotesize $G$};
\node at (26.061,67.461) {\footnotesize $H$};
\node at (63.117,61.081) {\footnotesize $J$};
\node at (78.455,28.776) {\footnotesize $K$};}
\DefFig{MB1_475.7}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (39.465,58.840)--(17.800,15.295);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (39.465,58.840)--(71.356,12.563);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (2.816,23.223)--(64.866,21.981);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (2.816,23.223)--(45.702,36.274);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (39.465,58.840)--(31.605,22.647);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (39.465,58.840)--(40.682,22.465);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (39.465,58.840)--(52.793,22.223);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (21.558,22.848)--(49.068,44.906);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (31.605,22.647)--(49.068,44.906);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.5pt] (20.065,18.322) .. controls (20.209,19.138) and (20.421,19.981) .. (20.717,20.840) .. controls (21.013,21.700) and (21.393,22.577) .. (21.875,23.455) .. controls (22.357,24.333) and (22.941,25.212) .. (23.641,26.070) .. controls (24.340,26.928) and (25.155,27.765) .. (26.092,28.552) .. controls (27.028,29.340) and (28.087,30.077) .. (29.262,30.734) .. controls (30.436,31.391) and (31.726,31.967) .. (33.111,32.432) .. controls (33.331,32.506) and (33.552,32.577) .. (33.776,32.645) .. controls (34.966,33.007) and (36.219,33.288) .. (37.513,33.477) .. controls (39.051,33.701) and (40.646,33.795) .. (42.254,33.751) .. controls (43.862,33.707) and (45.482,33.526) .. (47.066,33.217) .. controls (47.700,33.093) and (48.329,32.949) .. (48.949,32.786) .. controls (49.878,32.542) and (50.790,32.255) .. (51.674,31.930) .. controls (53.148,31.389) and (54.547,30.743) .. (55.844,30.024) .. controls (57.142,29.304) and (58.338,28.511) .. (59.422,27.675) .. controls (60.505,26.839) and (61.477,25.961) .. (62.337,25.069) .. controls (63.196,24.176) and (63.945,23.269) .. (64.593,22.369) .. controls (65.240,21.469) and (65.787,20.576) .. (66.246,19.705) .. controls (66.705,18.833) and (67.077,17.983) .. (67.378,17.163);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (73.388,1.800)--(91.889,66.893);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (73.388,1.800)--(124.862,20.195);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (91.889,66.893)--(102.227,12.106);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (91.889,66.893)--(93.419,8.958);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (91.889,66.893)--(99.382,11.089);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (79.203,22.261)--(124.862,20.195);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.5pt] (100.682,19.268) .. controls (100.682,13.221) and (95.781,8.320) .. (89.734,8.320) .. controls (83.688,8.320) and (78.786,13.221) .. (78.786,19.268) .. controls (78.786,25.314) and (83.688,30.216) .. (89.734,30.216) .. controls (95.781,30.216) and (100.682,25.314) .. (100.682,19.268);\endgroup
\node at (23.397,19.209) {\footnotesize $A$};
\node at (61.816,19.756) {\footnotesize $B$};
\node at (31.318,35.778) {\footnotesize $C$};
\node at (39.329,61.998) {\footnotesize $D$};
\node at (2.003,25.946) {\footnotesize $E$};
\node at (29.861,19.938) {\footnotesize $F$};
\node at (52.530,45.702) {\footnotesize $G$};
\node at (44.154,31.135) {\footnotesize $H$};
\node at (41.787,19.209) {\footnotesize $R$};
\node at (50.891,35.414) {\footnotesize $M$};
\node at (52.985,19.209) {\footnotesize $N$};
\node at (19.581,15.833) {\color[HTML]{00586F}\footnotesize $k$};
\node at (65.300,15.200) {\color[HTML]{00586F}\footnotesize $k$};
\node at (93.224,69.736) {\footnotesize $D'$};
\node at (75.745,23.670) {\footnotesize $A'$};
\node at (103.057,25.036) {\footnotesize $B'$};
\node at (94.135,5.553) {\footnotesize $C'$};
\node at (128.001,20.848) {\footnotesize $E'$};
\node at (89.583,18.026) {\footnotesize $F'$};
\node at (95.956,14.384) {\footnotesize $M'$};
\node at (95.500,23.500) {\footnotesize $N'$};
\node at (89.037,33.138) {\color[HTML]{B25813}\footnotesize $K'$};
\node at (80.024,7.829) {\color[HTML]{B25813}\footnotesize $K'$};}
\DefFig{MB1_480.8}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (9.877,15.203)--(57.975,15.116);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (34.071,61.786)--(2.839,1.652);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (34.071,61.786)--(64.131,3.098);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (57.975,15.116)--(19.277,33.302);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (9.877,15.203)--(44.515,41.396);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (34.071,61.786)--(17.088,15.190);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (34.071,61.786)--(37.752,15.153);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.5pt] (5.631,5.577) .. controls (6.436,7.727) and (7.310,9.838) .. (8.252,11.882) .. controls (9.194,13.925) and (10.205,15.901) .. (11.283,17.779) .. controls (12.361,19.657) and (13.506,21.438) .. (14.713,23.090) .. controls (15.920,24.742) and (17.188,26.266) .. (18.510,27.632) .. controls (19.832,28.999) and (21.207,30.207) .. (22.623,31.233) .. controls (22.763,31.335) and (22.903,31.434) .. (23.044,31.532) .. controls (24.327,32.424) and (25.642,33.166) .. (26.979,33.744) .. controls (28.462,34.386) and (29.970,34.827) .. (31.488,35.056) .. controls (33.006,35.285) and (34.533,35.302) .. (36.051,35.108) .. controls (36.094,35.103) and (36.136,35.097) .. (36.178,35.092) .. controls (37.654,34.891) and (39.121,34.491) .. (40.563,33.899) .. controls (42.047,33.291) and (43.505,32.480) .. (44.923,31.484) .. controls (46.340,30.488) and (47.717,29.307) .. (49.040,27.967) .. controls (50.364,26.626) and (51.634,25.125) .. (52.843,23.494) .. controls (54.051,21.862) and (55.198,20.099) .. (56.277,18.236) .. controls (57.356,16.373) and (58.368,14.409) .. (59.311,12.376) .. controls (60.253,10.342) and (61.127,8.239) .. (61.932,6.093);\endgroup
\node at (16.421,33.565) {\footnotesize $H$};
\node at (47.301,41.930) {\footnotesize $J$};
\node at (7.849,16.214) {\footnotesize $C$};
\node at (60.314,15.698) {\footnotesize $D$};
\node at (33.875,64.651) {\footnotesize $E$};
\node at (15.905,12.600) {\color[HTML]{B25813}\footnotesize $A$};
\node at (37.490,12.600) {\color[HTML]{B25813}\footnotesize $B$};
\node at (22.223,33.93) {\color[HTML]{00586F}\footnotesize $F$};
\node at (33.772,38.522) {\color[HTML]{00586F}\footnotesize $G$};}
\DefFig{MB1_483.unnumbered}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.45pt] (80.372,58.068) .. controls (80.372,44.217) and (69.143,32.988) .. (55.291,32.988) .. controls (41.440,32.988) and (30.211,44.217) .. (30.211,58.068) .. controls (30.211,71.920) and (41.440,83.149) .. (55.291,83.149) .. controls (69.143,83.149) and (80.372,71.920) .. (80.372,58.068);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (56.347,108.156)--(97.971,32.547);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (97.971,32.547)--(11.012,33.442);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (11.012,33.442)--(56.347,108.156);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (6.471,71.656)--(90.837,92.865);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (90.837,92.865)--(68.019,9.638);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (68.019,9.638)--(6.471,71.656);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (56.347,108.156)--(35.482,33.190);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (79.479,51.437)--(6.471,71.656);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (55.046,34.236)--(55.020,31.743);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (97.971,32.547)--(43.952,87.729);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (37.489,40.401)--(90.837,92.865);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (34.915,70.432)--(32.784,71.726);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (11.012,33.442)--(86.549,53.295);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (49.176,82.392)--(68.019,9.638);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (76.170,69.562)--(78.355,70.765);\endgroup
\node at (81.279,44.254) {\color[HTML]{00586F}\footnotesize $A$};
\node at (33.976,40.872) {\color[HTML]{00586F}\footnotesize $B$};
\node at (48.061,86.156) {\color[HTML]{00586F}\footnotesize $C$};
\node at (56.845,113.067) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (98.606,28.423) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (9.432,33.653) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (34.032,29.669) {\color[HTML]{00586F}\footnotesize $J$};
\node at (40.141,88.758) {\color[HTML]{00586F}\footnotesize $K$};
\node at (90.753,53.978) {\color[HTML]{00586F}\footnotesize $L$};
\node at (55.474,28.672) {\color[HTML]{B25813}\footnotesize $J'$};
\node at (32.178,73.41) {\color[HTML]{B25813}\footnotesize $K'$};
\node at (80.29,70.596) {\color[HTML]{B25813}\footnotesize $L'$};
\node at (3.366,72.428) {\footnotesize $F$};
\node at (89.321,94.013) {\footnotesize $G$};
\node at (67.691,5.111) {\footnotesize $H$};
\node at (41.526,63.777) {\footnotesize $F'$};
\node at (71.181,66.943) {\footnotesize $G'$};
\node at (64.200,43.506) {\footnotesize $H'$};}
\DefFig{MB1_497.unnumbered}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (54.221,39.750)--(54.918,110.360);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (54.221,39.750)--(105.129,7.148);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (54.221,39.750)--(4.882,6.451);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (92.062,15.517)--(18.314,15.517);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (55.379,89.961) .. controls (55.379,89.596) and (55.083,89.299) .. (54.717,89.299) .. controls (54.351,89.299) and (54.054,89.596) .. (54.054,89.961) .. controls (54.054,90.327) and (54.351,90.624) .. (54.717,90.624) .. controls (55.083,90.624) and (55.379,90.327) .. (55.379,89.961) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.56pt] (91.539,14.296)--(92.585,16.737);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (28.244,22.218) .. controls (28.879,26.310) and (29.513,30.402) .. (30.685,34.346) .. controls (31.794,38.083) and (33.385,41.687) .. (35.217,45.155) .. controls (37.523,49.518) and (40.210,53.665) .. (43.237,57.533) .. controls (46.701,61.960) and (50.611,66.023) .. (54.521,70.086);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (38.530,81.070) .. controls (41.063,79.609) and (43.595,78.148) .. (46.027,76.537) .. controls (48.987,74.576) and (51.797,72.393) .. (54.521,70.086) .. controls (59.189,66.131) and (63.602,61.813) .. (67.122,56.836) .. controls (70.740,51.722) and (73.414,45.913) .. (75.317,39.925) .. controls (76.996,34.638) and (78.074,29.211) .. (79.152,23.784);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (28.244,22.218) .. controls (31.065,21.251) and (33.887,20.284) .. (36.787,19.701) .. controls (40.091,19.036) and (43.496,18.869) .. (46.898,18.829) .. controls (52.699,18.761) and (58.489,19.063) .. (64.159,20.050) .. controls (69.221,20.930) and (74.187,22.357) .. (79.152,23.784);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (38.530,81.070) .. controls (37.151,76.401) and (35.773,71.732) .. (35.043,66.948) .. controls (34.482,63.271) and (34.305,59.526) .. (34.346,55.790) .. controls (34.384,52.224) and (34.621,48.666) .. (35.217,45.155) .. controls (35.982,40.654) and (37.339,36.230) .. (39.227,32.079) .. controls (41.341,27.433) and (44.120,23.131) .. (46.898,18.829);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (54.221,39.750)--(46.898,18.829);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (54.221,39.750)--(35.217,45.155);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (54.221,39.750)--(38.530,81.070);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (51.353,31.556)--(39.576,43.915);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (39.576,43.915)--(43.694,67.471);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (43.694,67.471)--(51.353,31.556);\endgroup
\node at (58.928,41.843) {\footnotesize $M$};
\node at (59.626,92.577) {\footnotesize $A'$};
\node at (89.090,10.809) {\footnotesize $B'$};
\node at (20.573,10.809) {\footnotesize $C'$};
\node at (54.395,28.069) {\color[HTML]{B25813}\footnotesize $A$};
\node at (40.624,40.708) {\color[HTML]{B25813}\footnotesize $B$};
\node at (46.550,71.655) {\color[HTML]{B25813}\footnotesize $C$};
\node at (59.626,23.362) {\footnotesize $\alpha$};
\node at (27.023,35.043) {\footnotesize $\beta$};
\node at (74.793,53.349) {\footnotesize $\gamma$};
\node at (13.250,17.434) {\footnotesize $\alpha$};
\node at (18.829,21.270) {\footnotesize $\beta$};
\node at (86.300,24.408) {\footnotesize $\alpha$};
\node at (88.088,20.624) {\footnotesize $\gamma$};
\node at (50.908,89.090) {\footnotesize $\beta$};
\node at (57.533,85.428) {\footnotesize $\gamma$};
\node at (30.859,62.066) {\color[HTML]{00586F}\footnotesize $\mu$};}
\DefFig{MB1_548.1}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (8.557,18.590)--(29.065,45.589);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (29.065,45.589)--(19.475,62.261);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (19.475,62.261)--(8.557,18.590);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (34.672,23.754)--(62.114,44.704);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (62.114,44.704)--(65.360,61.671);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (65.360,61.671)--(34.672,23.754);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (8.557,18.590)--(34.672,23.754);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (29.065,45.589)--(62.114,44.704);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (13.426,6.639)--(57.688,13.721);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (22.987,8.105) .. controls (22.987,7.885) and (22.808,7.707) .. (22.588,7.707) .. controls (22.368,7.707) and (22.190,7.885) .. (22.190,8.105) .. controls (22.190,8.325) and (22.368,8.504) .. (22.588,8.504) .. controls (22.808,8.504) and (22.987,8.325) .. (22.987,8.105) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (49.145,12.291) .. controls (49.145,12.071) and (48.967,11.892) .. (48.747,11.892) .. controls (48.527,11.892) and (48.348,12.071) .. (48.348,12.291) .. controls (48.348,12.511) and (48.527,12.689) .. (48.747,12.689) .. controls (48.967,12.689) and (49.145,12.511) .. (49.145,12.291) -- cycle;\endgroup
\node at (6.492,16.377) {\color[HTML]{00586F}\footnotesize $A$};
\node at (31.131,47.950) {\color[HTML]{00586F}\footnotesize $B$};
\node at (20.360,64.622) {\color[HTML]{00586F}\footnotesize $C$};
\node at (33.491,20.950) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (65.360,44.409) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (67.130,64.179) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (7.082,6.639) {\footnotesize $(ab)$};
\node at (21.983,4.869) {\footnotesize $M$};
\node at (48.098,9.442) {\footnotesize $N$};}
\DefFig{MB1_549.2}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (13.050,40.491)--(7.192,63.488);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (30.710,40.237)--(37.227,63.056);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (7.192,63.488)--(37.227,63.056);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (21.410,7.669)--(13.050,40.491);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (13.050,40.491)--(30.710,40.237);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (30.710,40.237)--(21.410,7.669);\endgroup
\node at (9.906,39.625) {\color[HTML]{00586F}\footnotesize $A$};
\node at (5.912,65.349) {\color[HTML]{00586F}\footnotesize $B$};
\node at (33.713,39.945) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (40.424,65.030) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (20.452,4.474) {\footnotesize $D$};}
\DefFig{MB1_550.3}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (12.382,30.448)--(48.513,36.943);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (48.513,36.943)--(35.116,55.618);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (35.116,55.618)--(12.382,30.448);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (12.382,11.976)--(48.513,11.976);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (48.513,11.976)--(35.116,22.531);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (35.116,22.531)--(12.382,11.976);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.32pt] (12.382,30.448)--(12.382,11.976);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.32pt] (48.513,36.943)--(48.513,11.976);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.32pt] (35.116,55.618)--(35.116,22.531);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (68.812,48.919)--(104.537,44.048);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (104.537,44.048)--(93.982,65.158);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (93.982,65.158)--(68.812,48.919);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (68.812,26.794)--(104.537,17.660);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (104.537,17.660)--(93.982,31.869);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (93.982,31.869)--(68.812,26.794);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.32pt] (68.812,48.919)--(68.812,26.794);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.32pt] (104.537,44.048)--(104.537,17.660);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.32pt] (93.982,65.158)--(93.982,31.869);\endgroup
\node at (8.525,30.245) {\color[HTML]{00586F}\footnotesize $A$};
\node at (52.167,36.943) {\color[HTML]{00586F}\footnotesize $B$};
\node at (36.131,59.678) {\color[HTML]{00586F}\footnotesize $C$};
\node at (64.346,49.731) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (109.003,45.266) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (97.230,69.218) {\color[HTML]{00586F}\footnotesize $C'$};
\node at (11.164,7.104) {\color[HTML]{B25813}\footnotesize $\mathfrak{A}$};
\node at (34.507,17.457) {\color[HTML]{B25813}\footnotesize $\mathfrak{C}$};
\node at (50.543,6.901) {\color[HTML]{B25813}\footnotesize $\mathfrak{B}$};
\node at (66.376,22.125) {\color[HTML]{B25813}\footnotesize $\mathfrak{A}'$};
\node at (105.146,12.991) {\color[HTML]{B25813}\footnotesize $\mathfrak{B}'$};
\node at (90.734,27.200) {\color[HTML]{B25813}\footnotesize $\mathfrak{C}'$};}
\DefFig{MB1_553.4}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.44pt] (11.307,12.096)--(28.925,53.906);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (11.307,12.096)--(57.324,28.399);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (57.324,28.399)--(28.925,53.906);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (57.324,28.399)--(58.376,53.906);\endgroup
\node at (8.415,6.574) {\color[HTML]{00586F}\footnotesize $A$};
\node at (28.399,58.113) {\color[HTML]{00586F}\footnotesize $B$};
\node at (59.428,24.718) {\footnotesize $P$};
\node at (60.480,60.480) {\color[HTML]{B25813}\footnotesize $P'$};}
\DefFig{MB1_553.5}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (10.899,19.911)--(28.085,40.032);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (61.201,28.714)--(44.014,8.593);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (28.085,40.032)--(61.201,28.714);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (44.014,8.593)--(10.899,19.911);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (10.899,19.911)--(10.899,35.840);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (28.085,46.739)--(28.085,55.961);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (61.201,28.714)--(61.201,44.643);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (44.014,8.593)--(44.014,18.863);\endgroup
\node at (7.336,20.959) {\color[HTML]{00586F}\footnotesize $A$};
\node at (28.504,43.176) {\color[HTML]{00586F}\footnotesize $B$};
\node at (64.135,28.085) {\color[HTML]{00586F}\footnotesize $C$};
\node at (43.176,5.449) {\color[HTML]{00586F}\footnotesize $D$};
\node at (11.887,42.918) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (29.972,59.105) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (63.297,47.577) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (45.272,22.007) {\color[HTML]{B25813}\footnotesize $D'$};}
\DefFig{MB1_555.6}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (23.029,67.295)--(23.029,51.559);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (23.029,35.183)--(23.029,30.193);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (23.029,17.727)--(23.029,2.047);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (5.693,39.405)--(5.693,55.781);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (5.693,55.781)--(23.029,51.559);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (23.029,51.559)--(23.029,35.183);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (23.029,35.183)--(5.693,39.405);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (23.029,17.727)--(23.029,30.193);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (23.029,30.193)--(45.802,35.567);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (45.802,35.567)--(45.802,23.101);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (45.802,23.101)--(23.029,17.727);\endgroup
\node at (3.838,39.277) {\color[HTML]{00586F}\footnotesize $A$};
\node at (5.245,57.956) {\color[HTML]{00586F}\footnotesize $B$};
\node at (25.076,51.943) {\color[HTML]{00586F}\footnotesize $C$};
\node at (25.204,35.695) {\color[HTML]{00586F}\footnotesize $D$};
\node at (20.854,16.632) {\color[HTML]{B25813}\footnotesize $F$};
\node at (20.982,29.809) {\color[HTML]{B25813}\footnotesize $G$};
\node at (47.849,36.462) {\color[HTML]{B25813}\footnotesize $H$};
\node at (47.337,22.133) {\color[HTML]{B25813}\footnotesize $J$};}
\DefFig{MB1_556.7}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (14.793,6.840)--(5.249,63.308);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (27.359,14.316)--(38.176,55.832);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (39.289,25.928)--(45.015,34.199);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (50.424,25.769)--(56.150,34.040);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (39.289,25.928)--(50.424,25.769);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (45.015,34.199)--(56.150,34.040);\endgroup
\node at (13.998,4.454) {\color[HTML]{00586F}\footnotesize $F$};
\node at (5.567,65.853) {\color[HTML]{00586F}\footnotesize $G$};
\node at (26.405,12.089) {\color[HTML]{B25813}\footnotesize $H$};
\node at (39.130,58.695) {\color[HTML]{B25813}\footnotesize $J$};
\node at (37.698,23.223) {\footnotesize $A$};
\node at (44.538,36.903) {\footnotesize $B$};
\node at (58.536,36.744) {\footnotesize $C$};
\node at (49.946,23.064) {\footnotesize $D$};}
\DefFig{MB1_559.8}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (6.725,67.827)--(6.725,3.434);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (7.133,57.667) .. controls (7.133,57.442) and (6.951,57.259) .. (6.725,57.259) .. controls (6.500,57.259) and (6.318,57.442) .. (6.318,57.667) .. controls (6.318,57.892) and (6.500,58.075) .. (6.725,58.075) .. controls (6.951,58.075) and (7.133,57.892) .. (7.133,57.667) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (7.133,30.193) .. controls (7.133,29.968) and (6.951,29.785) .. (6.725,29.785) .. controls (6.500,29.785) and (6.318,29.968) .. (6.318,30.193) .. controls (6.318,30.418) and (6.500,30.601) .. (6.725,30.601) .. controls (6.951,30.601) and (7.133,30.418) .. (7.133,30.193) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (6.725,21.607)--(39.923,21.178);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (19.604,8.013)--(52.802,7.584);\endgroup
\node at (4.436,21.321) {\color[HTML]{B25813}\footnotesize $D$};
\node at (42.070,21.178) {\color[HTML]{B25813}\footnotesize $C$};
\node at (18.316,5.151) {\color[HTML]{00586F}\footnotesize $A$};
\node at (52.659,4.865) {\color[HTML]{00586F}\footnotesize $B$};
\node at (9.444,30.622) {\footnotesize $M$};
\node at (9.444,57.381) {\footnotesize $N$};}
\DefFig{MB1_560.9}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (4.998,65.457)--(4.998,10.963);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (39.984,6.771)--(39.984,33.535);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (39.984,33.535)--(21.765,33.535);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (21.765,33.535)--(21.765,6.771);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (21.765,6.771)--(39.984,6.771);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (21.765,6.771)--(39.984,33.535);\endgroup
\node at (4.837,8.706) {\footnotesize $M$};
\node at (7.739,63.845) {\footnotesize $N$};
\node at (20.475,3.869) {\color[HTML]{00586F}\footnotesize $A$};
\node at (40.306,36.437) {\color[HTML]{00586F}\footnotesize $B$};
\node at (39.822,3.869) {\color[HTML]{B25813}\footnotesize $F$};
\node at (21.765,36.275) {\color[HTML]{B25813}\footnotesize $G$};}
\DefFig{MB1_567.10}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.38pt] (13.354,9.870)--(54.965,9.290);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (13.354,9.870)--(31.934,25.353);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.38pt] (13.354,9.870)--(8.516,41.611);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (54.965,9.290)--(73.544,24.773);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (54.965,9.290)--(50.126,41.030);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (31.934,25.353)--(73.544,24.773);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (31.934,25.353)--(27.095,57.094);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (73.544,24.773)--(68.706,56.513);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (8.516,41.611)--(50.126,41.030);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (8.516,41.611)--(27.095,57.094);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (50.126,41.030)--(68.706,56.513);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (27.095,57.094)--(68.706,56.513);\endgroup
\node at (10.064,7.935) {\footnotesize $D$};
\node at (54.191,5.419) {\footnotesize $A$};
\node at (32.321,21.676) {\footnotesize $B$};
\node at (76.835,24.773) {\footnotesize $C'$};
\node at (5.226,41.804) {\footnotesize $C$};
\node at (55.352,39.095) {\footnotesize $B'$};
\node at (28.837,60.384) {\footnotesize $A'$};
\node at (70.448,59.416) {\footnotesize $D'$};}
\DefFig{MB1_570.11}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (9.025,7.248)--(27.486,7.343);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (27.486,7.343)--(27.390,25.804);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (8.930,25.708)--(27.390,25.804);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (9.025,7.248)--(8.930,25.708);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (27.486,7.343)--(45.947,7.439);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (45.947,7.439)--(45.851,25.900);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (27.390,25.804)--(45.851,25.900);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (45.851,25.900)--(45.755,44.361);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (27.295,44.265)--(45.755,44.361);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (27.390,25.804)--(27.295,44.265);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (45.851,25.900)--(64.312,25.996);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (64.312,25.996)--(64.216,44.456);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (45.755,44.361)--(64.216,44.456);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (64.216,44.456)--(64.121,62.917);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (45.660,62.822)--(64.121,62.917);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (45.755,44.361)--(45.660,62.822);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (64.216,44.456)--(82.677,44.552);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (82.677,44.552)--(82.581,63.013);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (64.121,62.917)--(82.581,63.013);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (82.581,63.013)--(82.486,81.474);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (64.025,81.378)--(82.486,81.474);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (64.121,62.917)--(64.025,81.378);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (94.355,32.546)--(112.406,32.682);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (94.355,32.546)--(104.748,41.571);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (94.355,32.546)--(94.219,50.596);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (112.406,32.682)--(122.799,41.708);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (112.406,32.682)--(112.269,50.733);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (104.748,41.571)--(122.799,41.708);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (104.748,41.571)--(104.611,59.622);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (122.799,41.708)--(122.662,59.758);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (94.219,50.596)--(112.269,50.733);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (94.219,50.596)--(104.611,59.622);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (112.269,50.733)--(122.662,59.758);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (104.611,59.622)--(122.662,59.758);\endgroup
\node at (18.208,16.526) {\color[HTML]{00586F}\footnotesize $1$};
\node at (36.669,16.622) {\footnotesize $2$};
\node at (36.573,35.082) {\footnotesize $3$};
\node at (55.034,35.178) {\footnotesize $4$};
\node at (54.938,53.639) {\footnotesize $5$};
\node at (73.399,53.735) {\footnotesize $6$};
\node at (73.303,72.195) {\color[HTML]{00586F}\footnotesize $7$};
\node at (5.196,6.837) {\footnotesize $B$};
\node at (26.119,3.788) {\footnotesize $A$};
\node at (47.178,3.610) {\footnotesize $C'$};
\node at (5.374,25.708) {\footnotesize $C$};
\node at (23.835,29.633) {\footnotesize $D$};
\node at (49.270,22.208) {\footnotesize $B$};
\node at (69.098,24.902) {\footnotesize $C'$};
\node at (23.739,44.812) {\footnotesize $C$};
\node at (41.106,48.190) {\footnotesize $A'$};
\node at (69.002,40.627) {\footnotesize $D'$};
\node at (87.463,44.552) {\footnotesize $C'$};
\node at (42.104,63.095) {\footnotesize $C$};
\node at (59.334,66.746) {\footnotesize $B'$};
\node at (86.137,63.013) {\footnotesize $A$};
\node at (60.469,81.652) {\footnotesize $C$};
\node at (86.041,81.747) {\footnotesize $D$};
\node at (92.578,28.717) {\footnotesize $D$};
\node at (111.449,28.990) {\footnotesize $A$};
\node at (101.193,46.220) {\footnotesize $B$};
\node at (124.754,41.43) {\footnotesize $C'$};
\node at (90.116,51.690) {\footnotesize $C$};
\node at (115.193,50.267) {\footnotesize $B'$};
\node at (104.064,63.998) {\footnotesize $A'$};
\node at (123.346,63.861) {\footnotesize $D'$};}

\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}\BookStart{Volume I\\ The Barycentric Calculus and Papers on Geometry}{I. The Barycentric Calculus and Papers on Geometry (1885)}
\UnitStart{P}{FRONT MATTER}{Title page, preface and contents}
\Source{\emph{Gesammelte Werke}~I (1885), pp.~V--VIII}
\PaperTitle{\NFolio{MB1}{V}August Ferdinand Möbius, Collected Works.}
\Center{Published at the Initiative of the Royal Saxon Society of Sciences.}
\Center{First Volume}
\Center{With a Portrait of Möbius}
\Center{Edited}
\Center{by}
\Center{R. Baltzer.}
\Center{Leipzig}
\Center{Published by S. Hirzel}
\Center{1885.}
\NFolio{MB1}{VII}\Head{\HeadMark{P-h2558}{Contents of the First Volume}Contents of the First Volume.}
Preface on Möbius by Richard Baltzer, V--XX

\Head{\HeadMark{P-h2560}{The Barycentric Calculus 1827}The Barycentric Calculus 1827.}
Preface and Contents, 1--22

Section I, 23--166

Section II, 167--318

Section III, 319--388

Two Geometrical Problems 1823. [Beobachtungen auf der Königl. Universitäts-Sternwarte zu Leipzig], 389--398

Letter to Schumacher 1824. [Astronomische Nachrichten vol. 3], 399--404

On the Equations for Finding, from the Sides of a Polygon to Be Inscribed in a Circle, the Radius of the Circle and the Area of the Polygon 1828. [Crelle's Journal vol. 3], 405--438

Can Each of Two Triangular Pyramids Be Both Circumscribed about and Inscribed in the Other? 1828. [Crelle's Journal vol. 3], 439--446

On Metric Relations in Straightedge Geometry 1829. [Crelle's Journal vol. 4], 447--480

Barycentric Solution of Mr. Clausen's Problem 1830. [Crelle's Journal vol. 5], 481--488

On a Particular Kind of Dual Relations Between Figures in Space 1833. [Crelle's Journal vol. 10], 489--515

On a More General Kind of Affinity of Geometric Figures 1834. [Crelle's Journal vol. 12], 517--544

On the Composition of Infinitesimal Rotations 1838. [Crelle's Journal vol. 18], 545--570

Derivation of Some Trigonometric Formulas by Means of the Theory of Cross-Ratios 1842. [Crelle's Journal vol. 24], 571--580

\NFolio{MB1}{VIII}The Condition for Five Points to Lie on a Sphere, Reported by Dr. Luchterhand at the End of Volume 23, Derived from a Barycentric Principle 1843. [Crelle's Journal vol. 26], 581--588

Generalization of Pascal's Theorem on the Hexagon Inscribed in a Conic 1847. [Leipziger Sitzungsberichte vol. 1], 589--595

On Dr. Baltzer's Paper in the 1855 Volume of the Berichte, p. 62, Concerning Leibniz's Quadrature of Sectors of Conic Sections 1856. [Leipziger Sitzungsberichte math.-phys. Classe vol. 8], 597--600

On the Composition of Line Segments and a Resulting New Way to Establish the Barycentric Calculus 1844. [Crelle's Journal vol. 28], 601--612

Grassmann's Theory of Point Magnitudes and the Forms of Magnitude That Depend on Them 1847. [Appendix to Grassmann's Prize Essay: Geometrische Analyse], 613--633

Notes, 634

\selectlanguage{english}\frenchspacing
\UnitStart{B}{BIOGRAPHY BY RICHARD BALTZER}{Life of Möbius, by R. Baltzer}
\Source{\emph{Gesammelte Werke}~I (1885), pp.~IX--XXIV}
\PaperTitle{\NFolio{MB1}{IX}August Ferdinand Möbius}
\noindent was born on November 17, 1790, at Schulpforta. He lost his father, who was dancing master at the renowned old princely school, as early as 1793. He received his first education from his mother Johanne Catharine Christiane, née Keil, of Kötschau, and from his unmarried paternal uncle. He attended Schulpforta from 1803 to 1809 and entered the University of Leipzig to study law on the advice of a fatherly friend. He soon gave himself entirely to his inclination for the mathematical sciences, attending lectures by the mathematician \Sp{von Prasse}, the physicist \Sp{Gilbert}, and especially the astronomer \Sp{Mollweide}, who honored him with a closer friendship. In May 1813, supported by a travel fellowship, he goes to Göttingen to pursue further astronomical studies with \Sp{Gauss}. In April 1814, after \Sp{Prasse} had died in Leipzig and was to be replaced by \Sp{Mollweide}, he returns to Leipzig with the prospect of succeeding \Sp{Mollweide} at the observatory. In the meantime he finds himself led to take a modest teaching position at the Pädagogium in Halle, which gives him the opportunity to attend a Privatissimum on higher mathematics with J. F. \Sp{Pfaff}. On December 11, 1814, he receives his doctorate in Leipzig (without a dissertation), and on April 19, 1815, his habilitation at the University of Leipzig on the strength of the mathematical paper \emph{De peculiaribus quibusdam aequationum trigonometricarum affectionibus}\Qm{25}\Qt{25}{``On Certain Peculiar Properties of Trigonometric Equations''}. In the same year he publishes the astronomical paper \emph{De computandis occultationibus fixarum per planetas}\Qm{26}\Qt{26}{``On Calculating Occultations of Fixed Stars by Planets''}, and on May 1, 1816, he takes office as extraordinary professor of astronomy and observer at the Leipzig observatory, with the paper \emph{De minima variatione azimuthi stellarum circulos parallelos uniformiter describentium}\Qm{27}\Qt{27}{``On the Minimum Variation of Azimuth for Stars Moving Uniformly Along Parallel Circles''} and a speech (which was never printed), \emph{De incrementis analyseos per astronomiam subortis}\Qm{28}\Qt{28}{``On the Advances in Analysis Arising from Astronomy''}. The observatory's new astronomer \NFolio{MB1}{X}was immediately able, through a travel fellowship, to visit the Seeberg near Gotha, where he gained the friendship of \Sp{Lindenau} and made the acquaintance of \Sp{Encke} and \Sp{Nicolai}. He went on to visit Coburg, Nuremberg, Stuttgart, Tübingen, Munich, Vienna, and Ofen, and made the acquaintance of \Sp{Bohnenberger}, \Sp{Reichenbach}, \Sp{Soldner}, \Sp{Pasquich}, and \Sp{Littrow}. On his return in October 1816 he moved into the official residence in the Pleissenburg, which he was never to leave again in his lifetime. His mother stood by him at first, until death took her from him in 1820, shortly before his marriage to Miss Dorothea Christiane Johanna Rothe of Gera, born on July 26, 1790. He lived in a happy marriage, blessed with two sons and a daughter, until his beloved wife's death in 1859. Afterward, a lady friend cared for him until his death on September 26, 1868. Such were the stages of the quiet, modest, and fruitful life of scholarship to whose memory these lines are dedicated.

The young professor was sought elsewhere, first as an astronomer at Greifswald in 1816, as soon as he took up his Leipzig professorship, and later as a mathematician at Dorpat in 1819, shortly before his marriage and his mother's death. In both cases his attachment to his home and to the life he was accustomed to easily prevailed over offers of honors and more comfortable circumstances. The Berlin Academy of Sciences appointed him a corresponding member in 1829, but another 15 years went by before a German university sought to appoint the extraordinary professor, by then renowned, to a full professorship. The University of Jena called \Sp{Möbius} after the death of \Sp{Fries} in 1844. He was able more easily to stay in his beloved home when his extraordinary professorship was converted into a full professorship of astronomy and higher mechanics and his salary, inadequate until then, was modestly increased.

The world in which \Sp{Möbius} moved was his study, the family who lived above it, and a small circle of acquaintances and friends. Next to his study was his lecture room, and in it, locked away in tall, opaque cabinets, was the observatory's fine library. But he finds the inspiration for his researches chiefly in the rich \NFolio{MB1}{XI}wellspring of his original mind. His ways of seeing things, the problems he sets himself, and the solutions he finds have something unusually thoughtful and naturally original about them. He works with calm steadiness, quietly and alone, almost withdrawn, until everything has been fitted into its proper place. Free from haste and far from showiness or presumption, he lets the fruits of his mind ripen until, after the interval Horace prescribed, he publishes them in perfected form. How different from what \Sp{Delambre} writes in his account of the astronomer at the court of King Louis XIV --- la manière de Cassini\Qm{29}\Qt{29}{``Cassini's way was to announce his discoveries long in advance, extolling them greatly without giving the reader any means of assessing them.''} était d'annoncer longtemps d'avance ses découvertes en les vantant beaucoup sans donner au lecteur le moyen de les apprécier.

Everywhere in \Sp{Möbius}'s work we can see the effort to reach his goals by the shortest paths, with the least expenditure of means, and by the most appropriate means. The master shows himself as much in the results that enrich the mathematical sciences as in the choice and handling of the means by which the propositions of the science are established and linked together. Grandia parvis\Qm{30}\Qt{30}{``Great things by small means.''} is a special merit of works of artistic perfection, and it distinguishes the writings of \Sp{Möbius}. His university lectures had the same merit. In them \Sp{Möbius} generally kept to narrower subjects and stimulated his listeners by his distinctive ways of seeing things. Since it was not in \Sp{Möbius}'s nature to keep up steadily with the mathematical literature, it could sometimes happen that he found on his own paths, and took for new, what others on their own paths had found before him. It was owing to his deliberate reserve and the unassuming form of his communications that the converse also happened, and others came to reap where \Sp{Möbius} had sown.

Four periods can be discerned in \Sp{Möbius}'s works. The first runs from 1817 to the appearance of the barycentric calculus in 1827, the second to the Statik of 1837, and the third to the Mechanik des Himmels of 1843. The fourth and last comprises the impressive series of papers published from 1846 to 1865 in the writings of the Royal Saxon Society of Sciences, which \Sp{Möbius} helped found. For the first period we need at first mention only a short work published in 1823, \NFolio{MB1}{XII}``Beobachtungen auf der Leipziger Sternwarte mit Beschreibung der neuen Einrichtung dieser Sternwarte, und einem Anhang geometrischen Inhalts.''\Qm{31}\Qt{31}{``Observations at the Leipzig Observatory, with a Description of the New Arrangement of This Observatory and an Appendix of Geometric Content''} For the appendix shows that in 1823 \Sp{Möbius} already had his barycentric calculus and was immersed in the second section of his work. The new geometrical problems posed there were immediately singled out for attention by \Sp{Gauss} and \Sp{Clausen}, as the Astronomische Nachrichten reported.

The barycentric calculus was published in 1827. It was a wholly new work in several respects, containing a new kind of analytic geometry, then the theory of the relationships of figures based on it, together with the classes of geometrical problems that arise from them, and finally the application of the new calculus to the development of several properties of conic sections. The first thing in it that seemed new and almost strange was the assignment of the sign of a segment according to the preassigned positive direction of its straight line. The same was true of the assignment of the sign of the area of a triangle according to the preassigned positive sense of its plane, and of the assignment of the sign of the volume of a tetrahedron. Only later, through \Sp{Möbius}, did people learn to recognize in these determinations the firm foundation for the metric part of geometry that \Sp{Carnot} had sought in his \emph{géométrie de position}. Set beside the familiar Greek coordinates and those named after \Sp{Descartes}, for a point referred to 1, 2, 3 axes, the barycentric coordinates invented by \Sp{Möbius} were likewise new and unfamiliar. They give a point with respect to 2, 3, 4 fundamental points and are ratios that determine it uniquely. To find the point \(P\) whose barycentric coordinates with respect to the fundamental points \(A\), \(B\), \(C\), \(D\) are \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), divide the segment \(AB\) in the ratio \(-\beta:\alpha\) at \(N\), then \(NC\) in the ratio \(-\gamma:\alpha+\beta\) at \(\mathrm{O}\), and finally \(OD\) in the ratio \(-\delta:\alpha+\beta+\gamma\) at \(P\). The point \(P\) is then, in the sense defined by \Sp{Archimedes}, the center of gravity of the fundamental points loaded with weights in the same ratios as the coordinates \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). As such it has the following property. If parallel straight lines of an arbitrary given direction pass through \(A\), \(B\), \(C\), \(D\), \(P\) and are cut by an arbitrarily placed plane at \(A'\), \(B'\), \(C'\), \(D'\), \(P'\), then the parallel segments \(AA'\), \(\ldots\) are related by the barycentric equation \NFolio{MB1}{XIII}\[\alpha\cdot AA'+\beta\cdot BB'+\gamma\cdot CC'+\delta\cdot DD'=(\alpha+\beta+\gamma+\delta)PP'.\]
As a result of this equation, the symbolic formula
\[\alpha A+\beta B+\gamma C+\delta D\]
is used as the ``barycentric expression'' for the point \(P\). If the coordinates \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are functions of one parameter, the point lies on a definite curve. If they depend on two parameters, the point lies on a definite surface. The curves and surfaces so determined, when the barycentric coordinates are polynomials, are singular curves and surfaces, indeed the most singular among the curves and surfaces of a given order. The barycentric calculus is used first to investigate properties of curves and surfaces, their points at infinity, the points of inflection of curves, their multiple points, and their contacts. In particular, nonplanar curves of the third order are considered for the first time.

The barycentric coordinates of a point are the first homogeneous coordinates introduced into geometry and are therefore of particular importance from a historical point of view, although they were soon surpassed by homogeneous coordinates and the introduction of homogeneous equations. For while the barycentric calculus was being printed, \Sp{Plücker}, building on \Sp{Gergonne} and overlapping in some points with the work of \Sp{Lamé} and \Sp{Bobillier}, was writing his ``Entwickelungen,'' in which homogeneous coordinates of a point with respect to 3 straight lines in a plane and to 4 planes come more and more to the fore. Then, drawing on the theory of envelopes, \Sp{Plücker} enriched geometry with figures formed by lines and by surfaces, corresponding to figures formed by points. He added the likewise homogeneous coordinates of a straight line with respect to 3 points of a plane containing that line, and the homogeneous coordinates of a plane with respect to 4 points. A number of geometers, headed by \Sp{Hesse} and \Sp{Cayley}, advanced along the paths that \Sp{Plücker} had opened. Finally \Sp{Plücker} and \Sp{Cayley}, whose work here coincided, also introduced homogeneous coordinates of a straight line with respect to 2 planes (axis coordinates) or 2 points (ray coordinates). By then little interest in the barycentric coordinates of a point remained. But the \NFolio{MB1}{XIV}many points of contact between \Sp{Plücker}'s results and those of the barycentric calculus did not escape \Sp{Plücker} himself.

The barycentric determination of points led \Sp{Möbius} to develop the theory of relationships between figures of points, set out in the second section of the barycentric calculus. He had ascribed the relationship of collineation to two figures if each point of one figure corresponds to a point of the other in such a way that any 3 points of the first figure lying on a straight line correspond to 3 points of the other figure that also lie on a straight line, namely the corresponding straight line (collineantur\Qm{32}\Qt{32}{``they lie on one and the same straight line''}). To shed more light on this relationship, he develops the theory of cross-ratios formed from 4 points of a straight line, from 4 straight lines that lie in a plane and have a point in common, and from 4 planes that have a straight line in common. He forms his net from 4 points in a plane and the net from 5 points in space, and thus arrives at the significant equality of corresponding cross-ratios in figures related by a collineation.

The influence of this part of \Sp{Möbius}'s work on the further progress of geometry is unmistakable when we look, among the geometrical works that came just after it, at \Sp{Steiner}'s systematische Entwickelung of 1832, \Sp{Magnus}'s Aufgaben of 1833, and \Sp{Chasles}'s Aperçu of 1837. Projective straight lines and pencils of rays are figures related by a collineation, formed respectively by the points of a straight line and by the lines through a point. The anharmonic function of 4 points on a straight line is their cross-ratio, and homography is the Greek word corresponding to collineation. In discussing his nets, \Sp{Möbius} had conjectured that the cases in which, as straight lines are drawn in succession, 3 or more points lie on one straight line or 3 or more straight lines meet at a point could be established without calculation, solely by repeated use of a geometrical theorem (used earlier by \Sp{Desargues} and \Sp{Poncelet} for the same purpose) (Barycentrischer Calcul 207 and 243 note). \Sp{Staudt} based the geometry of position on that same theorem in 1847.

Among the novelties in this section of the barycentric calculus are the formulation and solution of particular problems arising from the several relationships between figures, together with a classification of geometrical problems. There are also the \NFolio{MB1}{XV}observations that not all surfaces of the second order are related by a collineation, that there are equal and affine figures, and that to bring equal and similar figures of 3 dimensions that are not congruent into congruence requires space of more dimensions. \Sp{Möbius} hardly expected modern magic to exploit that last observation.

The third section of the barycentric calculus is particularly well suited to bring out the distinctive power of the new instrument. The barycentric calculus is used to develop properties of conic sections, their points, and their tangents. The determination of a conic from 5 points, a parabola from 4 points or tangents, and a conic from 5 tangents is treated in detail. It is shown that one could bet \(\sqrt{\infty}\) to 1 that 5 points thrown at random onto a plane lie on a hyperbola and not on an ellipse. The barycentric calculus is not meant to be a universal remedy. But the ease with which the new tool works in the master's hands on certain classes of problems is admirable, especially in the last chapters of this section. Some of the results were new, while others showed familiar things in a new setting and worked out in more detail, in particular the reciprocal of a figure of points as a figure of straight lines or planes (with no conic section taken as a basis and without the names now current).

There are several accounts of the reception \Sp{Möbius}'s first work met with among his contemporaries. One of the earliest is \Sp{Cauchy}'s review of the book in \Sp{Férussac}'s \emph{Bulletin}, 1828, p. 77--80, which recognizes the book's worth without holding back its reservations. ``Il ne nous est pas facile de donner, par forme d'extrait, une idée satisfaisante à nos lecteurs de cet ouvrage, où tout est nouveau, aussi bien la forme que le fond, les idées aussi bien que les notations et les termes. C'est une autre méthode de géométrie analytique, dont les bases sont assurément moins simples; ce n'est que par une étude plus approfondie qu'on peut décider si les avantages de cette méthode en compensent les difficultés.''\Qm{33}\Qt{33}{``It is not easy for us to give our readers, in the form of an extract, a satisfactory idea of this work, in which everything is new, the form as much as the substance, the ideas as much as the notation and terminology. It is another method of analytic geometry, whose foundations are certainly less simple. Only a more thorough study can decide whether the advantages of this method compensate for its difficulties.''} \Sp{Cauchy} then gives the contents of the first section and ends his account of the new relationships presented in the second section with the words ``Il faut être bien sûr qu'on fait faire à la science un grand pas, pour la surcharger de tant de \NFolio{MB1}{XVI}termes nouveaux, et d'exiger des lecteurs qu'ils vous suivent dans des recherches, qui s'offrent à eux avec tant d'étrangeté.''\Qm{34}\Qt{34}{``One must be quite sure that one is bringing science a great step forward before burdening it with so many new terms and demanding that readers follow you in investigations that seem so strange to them.''} After giving several propositions from the third section, the review concludes, ``On doit penser que l'auteur du calcul barycentrique n'a point eu connaissance de la théorie générale de réciprocité entre les propriétés d'une système de points et d'un système de lignes, que M. \Sp{Gergonne} a établi.''\Qm{35}\Qt{35}{``We must suppose that the author of the barycentric calculus had no knowledge of the general theory of reciprocity between the properties of a system of points and a system of lines, which Mr. Gergonne established.''} This conjecture was mistaken and could be corrected at once from what \Sp{Möbius} had said at the end of his preface to the book.

\Sp{Jacobi} and \Sp{Dirichlet} came to Leipzig on a journey in 1829 to meet the author of the barycentric calculus in person. In the same year the Berlin Academy of Sciences elected him a corresponding member. Further testimony comes from \Sp{Plücker}'s citations in the Analytisch-geometrische Entwickelungen, 1828--1830, and \Sp{Steiner}'s in the Systematische Entwickelung, 1832. \Sp{Steiner} says in several places in his book how much \Sp{Möbius}'s work aided his own investigations. \Sp{Gauss}, who at first had lost sight of the new book for some time, writes to \Sp{Schumacher} on May 15, 1843 (Briefwechsel vol. 4, p. 147), that he had lately picked up the book wondering whether it was worth the trouble of learning a quite ingeniously devised method of calculation if it could do nothing that could not be done just as easily without it. He soon found, with great pleasure, that the quintessence of the theory of conic sections is brought in nucem\Qm{36}\Qt{36}{``into a nutshell''} there, and that it is precisely the barycentric calculus that gives the easiest route to the solution of all the problems in that field. ``Generally speaking,'' \Sp{Gauss} continues, ``with all new calculi of this kind, they can do nothing that could not also be done without them. The advantage, however, is that when such a calculus answers to the very nature of needs that arise repeatedly, anyone who has mastered it completely can solve the problems that belong to it even without the seemingly unconscious inspirations of genius, which no one can compel. Indeed, they can solve even complicated cases almost mechanically, where without such help genius itself is powerless. So it was with the invention of calculation with letters in general, and with the differential calculus. So it is also (though in more limited spheres) \NFolio{MB1}{XVII}with \Sp{Lagrange}'s calculus of variations, with my calculus of congruences, and with \Sp{Möbius}'s calculus. Through such conceptions, countless problems that otherwise stand apart and each require fresh efforts (greater or smaller) of the inventive mind become, as it were, an organic realm.''

As soon as the barycentric calculus was finished, the Journal für Mathematik that \Sp{Crelle} had founded shortly before, in 1826, counted \Sp{Möbius} among its most distinguished contributors alongside \Sp{Abel}, \Sp{Jacobi}, \Sp{Steiner}, \Sp{Dirichlet}, and \Sp{Plücker}. Vol. 3, 1828, contains a paper by \Sp{Möbius}, distinguished for the breadth of its considerations and the subtlety of its methods, that solves the problem posed in vol. 2 of calculating the radius of a circle and the area of a polygon to be inscribed in it from the sides of the polygon. A series of subsequent papers presents the relationships using the ordinary coordinates of points in 1829, then new applications of the barycentric calculus and cross-ratios. Then comes the discovery that of 2 tetrahedra each can be both circumscribed about and inscribed in the other, and that, more generally, a figure and its reciprocal can be such that each point of the figure lies in the plane corresponding to it, and the figure together with its reciprocal forms what is called a null system (1833). Also noteworthy is the discovery of affine figures that are not related by a collineation and whose points correspond only in such a way that corresponding areas have a constant ratio (1834). A theorem from the theory of functional determinants is proved in passing in this paper.

In the same period \Sp{Möbius} completes investigations into systems of simple lenses, to which he had earlier been prompted by \Sp{Piola}'s paper on telescopes in the Milan Ephemerides for 1822. In a first paper, in 1830, the equations for a system of simple lenses are derived by forming a continued fraction. In the next paper, this connection is used to develop anew and supplement the known properties of continued fractions, so that the properties of the system of lenses in turn stand out more simply. \Sp{Gauss}'s Dioptrische Untersuchungen of 1841 and \Sp{Bessel}'s paper of the same time (Astronomische Nachrichten, vol. 18, p. 97) established that the beautiful theorems on systems of lenses found over time keep their simplicity even when \NFolio{MB1}{XVIII}the thickness of the lenses is taken into account. \Sp{Möbius} took a further step in 1855, when he derived the properties of a system of lenses of finite thickness and the theory of dioptric images in general much more simply by means of collineation in place of continued fractions.

No less subtle and consequential are two independent works from the same period, on a particular kind of inversion of series and on geometrical properties of a table of factors. The remaining papers from this time are closely related to the Statik that \Sp{Möbius} published in 1837. Among them is the proof of the theorem first published without proof by \Sp{Chasles} about the volume of the tetrahedron of two forces that can replace the forces acting on a rigid body. In this paper (1829), for the first time for the purpose at hand, the moment of the force represented by the segment \(PQ\) with respect to the segment \(AB\) is expressed by the volume of the tetrahedron \(ABPQ\). The next paper, in 1831, uses the couples introduced into statics in 1806 by \Sp{Poinsot}, under the name pairs of forces, to derive simply the familiar conditions for the equilibrium of forces acting on a rigid body. Other papers connected with the Statik discuss the equilibrium of figures that can change while remaining similar, or equal and affine. They also discuss the center of nonparallel forces and the principal line of rotation. Of particular importance in this series is the paper on the composition of infinitesimal rotations, as much a work of geometry as of mechanics.

The textbook of statics with which \Sp{Möbius} enriched the mathematical literature differs from earlier treatments of the subject first in that couples acting on a rigid body are considered from the outset. After laying down the necessary axioms, he determines the conditions for the equilibrium of couples. From these then follow the conditions for the equilibrium of forces acting at a point as well as of forces acting on a rigid body. Using the definitions of the moment of a couple, the moment of a force with respect to a point and with respect to a segment (axis), and the moment of a system of forces, he then presents the conditions sought in so geometrically clear a \NFolio{MB1}{XIX}way that it was only a short step from \Sp{Möbius}'s Statik to the recently developed descriptive (graphical) statics.

A system of forces acting on a rigid body and not in equilibrium has, however, a moment with respect to a segment that, when the segment's length is held fixed, depends on its initial point and direction. Accordingly, the segments are determined with respect to which the moments of the system take greatest, least, or equal values, or are zero. In the last case the segments issuing from a point lie in a plane, the null plane of the point. All points with their null planes form a null system.

Further investigations ask how the action of the forces on a rigid body changes when the body is brought into a different position by rotation and translation while the forces retain their points of application, magnitudes, and directions. These investigations give the center of parallel forces and a new elementary theory of the center of gravity of a heavy body. In agreement with \Sp{Minding}'s results of the same time they also give the center of forces lying in a plane, and then the particular straight lines called ``axes of equilibrium'' when the forces are in equilibrium and ``principal axes of equilibrium'' when they are not. Finally come the concepts of ``central point, central line, central plane'' for a system of forces. As a result of these considerations the stability of equilibrium is made to depend on a ternary quadratic form. Functions of the forces and their points of application that attain greatest or least values at equilibrium, and the theorem of virtual velocities, make up the close of the first part of the Statik. The second part contains a wealth of new investigations and beautiful results on the equilibrium of connected bodies, on immobility, and on infinitesimal mobility. To mention only one thing, the analogy between equilibrium along a thread and the motion of a point is carried through and put to use brilliantly.

While working on the Statik and in the years immediately following, \Sp{Möbius} developed the concept of the ``composition or geometric \NFolio{MB1}{XX}addition'' of segments and of polygonal areas, equally fruitful in geometry and mechanics. His work on it converged with that of \Sp{Grassmann} and \Sp{Saint-Venant} in 1844, and with that of \Sp{Hamilton}, who in his Quaternionen of 1853 also considered the geometric sum of arcs of great circles of a sphere. The concept of the geometric sum of segments given in magnitude and direction is found in \Sp{Argand} in 1806. His aim was to represent complex magnitudes geometrically, but what he actually constructed in a plane was the real vector (modulus) of a complex number, of a sum, or of a product of complex numbers. The same concept appears more clearly in \Sp{Bellavitis}, who from 1832 based his work on the ``equipollence'' of the geometric sum of segments, \(AB+BC\), with the segment \(AC\). Independently of these developments, \Sp{Möbius} showed in \Sp{Crelle}'s Journal, vol. 28, in 1844, by elementary mathematics, in what sense the segment \(AB\) can be replaced in the calculus by the difference of the points \(A-B\). That gave him a new foundation for his barycentric calculus without any further aids. Alongside geometric addition, \Sp{Möbius} paid particular attention to the geometric multiplication developed by \Sp{Grassmann}. We can see this from the explanatory paper with which he accompanied the publication of \Sp{Grassmann}'s prize-winning geometrical analysis in 1847.

The Mechanik des Himmels, published in 1843, begins by setting out the fundamental concepts of dynamics and the theory of the center of gravity in a new and illuminating way using geometric addition. Alongside the path of a moving point, a new curve of its velocities is constructed, which was also invented by \Sp{Hamilton} in 1846 and named the hodograph of the moving point. In preparation for the theory of planetary motion, the theory of epicycles, obsolete and disdained in astronomy (though only in appearance), is brought back to life, because any motion of a point can be represented as closely as one wishes by composing uniform circular motions. The formulas for the forces that produce an epicyclic motion, which follow quite easily, later serve in reverse to determine the inequalities caused in planetary motions by the disturbing forces, without recourse to further devices.

\NFolio{MB1}{XXI}The works that \Sp{Möbius} published in the writings of the Royal Saxon Society of Sciences were in part begun and in part completed during the last period of his life. The first of these gives a barycentric calculus adapted to spherical geometry and its applications in 1846. Connected with it are the paper on spherical figures with no distinguished points in 1848 and the major paper on the basic forms of plane curves of the 3rd order in 1849. In the latter he considers, in place of the curve of the 3rd order, a cone that projects it or rather the section of that cone by a sphere, a spherical curve of the 3rd order. He shows in a way that can be seen intuitively, without calculation, that the spherical curve has three (real) pairs of points of inflection as well as a closed twin curve. The twin curve and two pairs of points of inflection can each contract into a pair of points or lose their reality. Thus the spherical curve and the corresponding plane curve can occur in five distinct forms that are not related to one another by a collineation, corresponding to the five divergent \Sp{Newton}ian parabolas.

These works are followed by the purely geometrical treatment of the circular transformation in 1853, with two preparatory papers in 1852/3. To his figures related by a collineation \Sp{Möbius} adds circularly related figures, whose points correspond in such a way that any four points of one figure lying on a circle correspond to points that also lie on a circle. He develops the properties of the circular transformation fully and simply, using for the deeper ones the cross-ratios and double angles that he devised for the purpose. He notes that the circular transformation is one of the relationships considered by \Sp{Magnus}, in which the curve corresponding to one of the \(n\)th order is generally of the \(2n\)th order. It had escaped him that figures generated by so-called inversion, that is, by reciprocal vectors (\Sp{Liouville}'s Journal 1847 t. 12 p. 265), are circularly related, and he had not remembered that the circular transformation is a particular case of the general relationship of figures of points called conformity (isogonality).

The coyness of crystallography in the face of geometry's courtship also spurred \Sp{Möbius} to write a paper on crystallography. In it, in 1849, he teaches how to regard crystals in general as \NFolio{MB1}{XXII}kaleidoscopic figures and how to determine the system to which a crystal belongs by the angle between the mirrors of the kaleidoscope. Building on this, in his paper on symmetrical figures in 1851 he gives a new and consequential definition of symmetry and pursues it further, finding support in several places from the Mémoire of \Sp{Bravais}, written in a spirit congenial to his own (\Sp{Liouville}'s Journal 1849). The instructive papers on involutions follow in 1853 and 1855/6. They present the material then known in a simple way, though without taking account of what had shortly before been given in the Geometrie der Lage. They connect the concept of an involution of points with the new concept of symmetry and extend the former in several directions.

The papers on imaginary circles in 1857 and on conjugate circles in 1858 relate to the investigations given by \Sp{Chasles} in 1852 in the Géom. supér. art. 778 ff. They open up a series of new vistas, starting from the determination of a circle by what \Sp{Möbius} calls its two vertices. In the 1859 Bericht there appears the new proof of a theorem of \Sp{Hamilton} on the geometric addition of arcs of great circles of a sphere. The 1860 Bericht gives the derivation of the basic formulas of spherical trigonometry for unrestricted sides and angles, independently of what \Sp{Gauss} had reported to settle this question in the notes to \Sp{Schumacher}'s translation of \Sp{Carnot}'s Géom. de position (\Sp{Gauss} Werke 4 p. 401). The properties of infinitely thin bundles of rays that \Sp{Kummer} had made known in 1860 in his paper on rectilinear systems of rays are set out simply and vividly by \Sp{Möbius} in the 1862 Bericht. Starting from a purely geometrical definition of an infinitely thin bundle of rays, he puts geometrical reasoning in place of calculation.

The two last works that \Sp{Möbius} published, in 1863 and 1865, are outstanding for invention and acuity and demand no ordinary degree of imagination from the reader. The first gives the theory of a new relationship of figures of points, called elementary relationship, so far removed from metric considerations that to any two infinitely close points (a line element) in one figure there correspond two points in the other figure that are also infinitely \NFolio{MB1}{XXIII}close to one another. A plane figure with several boundaries (closed boundary curves, none of which intersects itself or another boundary curve) and another plane figure with just as many boundaries are elementarily related. A connected piece of surface with \(n\) boundaries serves as a ``basic form of the \(n\)th class.'' A closed surface is split up by parallel planes into basic forms of definite classes, and accordingly the class number is calculated for a closed surface expressed by basic forms of given classes. The resulting equation leads to an important theorem on the normals drawn from a point to the surface and is finally transformed into \Sp{Euler}'s equation relating the numbers of vertices, faces, and edges of a polyhedron of the first class. How far these investigations touched on \Sp{Riemann}'s determination of the \((2p+1)\)-fold connectivity of a closed surface by its cross-cuts (Grundlagen 1851 Art. 6 and \Sp{Crelle}'s Journal 1857 vol. 54 p. 133) seems to have remained unknown to \Sp{Möbius}.

The last work, on polyhedra, begins with two new discoveries of the first rank. One is the law of edges for ordinary polyhedra, a hint of which can already be found in the Statik, \GoV{III}{en-1.1-s55}{§ 55}. The other is the existence of extraordinary polyhedra without volume for which the law of edges fails to hold. The simplest of \Sp{Möbius}'s new polyhedra has ten triangles, six vertices with five edges each, and fifteen edges instead of fourteen. It is two-sided, so that one can travel along its surface to the opposite side of the triangle from which one started. The rest of the paper deals with the area of a plane polygon and the volume of a polyhedron, even with self-intersecting boundaries, and determines the area or volume both by the vertices, as was largely known from the barycentric calculus, and, in an entirely new reciprocal way, by the straight lines of the polygon's sides and the planes of the polyhedron's faces. That such creations could at first go unnoticed for a time or be insufficiently appreciated may be due in part to the unassuming form in which \Sp{Möbius} published his deep and new ideas.

At the beginning of the century, with \Sp{Gauss} at its head, almost the only people who kept mathematics alive and advanced it in Germany were astronomers. Only in the next period, \NFolio{MB1}{XXIV}marked by \Sp{Humboldt}'s powerful influence, did the recognition prevail in the new center of German science that there were young people there who could give new life to mathematical research. This recognition found expression in the founding of the Journal für Mathematik by \Sp{Crelle} in 1826, and immediately took definite shape when \Sp{Abel}, \Sp{Jacobi}, \Sp{Steiner}, \Sp{Poncelet}, \Sp{Clausen}, \Sp{Gauss}, \Sp{Dirichlet}, \Sp{Möbius}, \Sp{Plücker}, and \Sp{Gudermann} appeared in the first volumes of the journal. Alongside the great advance of analysis in the first half of our century stands a no less considerable advance in geometry, marked by the succession of \Sp{Dupin}, \Sp{Gergonne}, \Sp{Brianchon}, \Sp{Poncelet}, Disquisitiones generales circa superficies curvas\Qm{37}\Qt{37}{``General Investigations of Curved Surfaces''}, and then \Sp{Möbius}, \Sp{Plücker}, \Sp{Steiner}, \Sp{Chasles}, and \Sp{Staudt}.

The preceding account of the works he left bears witness to the part \Sp{Möbius} played in deepening the fundamental concepts of geometry and opening new fields for geometrical research. The generations to come must develop further the seeds contained in these works and will join us in honoring our astronomer \Sp{Möbius} as an outstanding mathematician of the German nation and an outstanding geometer of all nations. The Royal Society of Sciences at Leipzig resolved to republish the collected works of \Sp{Möbius} and commissioned our colleagues, Messrs. \Sp{Klein} and \Sp{Scheibner}, and the undersigned to carry out its decision. The present edition has been prepared accordingly. The undersigned took charge of the first volume, containing the barycentric calculus and a series of geometrical papers. Mr. \Sp{Klein} undertook the second and third volumes, containing a second series of mathematical papers and the Statik, and Mr. \Sp{Scheibner} the fourth, containing astronomical papers and the Mechanik des Himmels. May the monument erected to the master from his works be a source of knowledge and elevation for those who share his pursuits and for those who come after him.

\Right{Richard Baltzer.}
\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{1.0}{The Barycentric Calculus, 1827}
\UnitStart{1.0}{No. 1}{1. The Barycentric Calculus: preface and contents}
\Source{Leipzig: Barth, 1827. \emph{Gesammelte Werke}~I (1885), pp.~1--22}
\PaperTitle{\NFolio{MB1}{1}The Barycentric Calculus}
\Center{A New Tool}
\Center{for the}
\Center{Analytical Treatment of Geometry}
\Center{Presented}
\Center{and in Particular}
\Center{Applied to the Formation of New Classes of Problems and the Development of Several Properties}
\Center{of Conics}
\Center{by}
\Center{August Ferdinand Möbius}
\Center{Professor of Astronomy in Leipzig.}
\Center{Leipzig}
\Center{Published by Johann Ambrosius Barth}
\Center{1827.}
\NFolio{MB1}{3}\Center{To His Excellency}
\Center{the}
\Center{Full Privy Councillor and Minister}
\Center{Baron von Lindenau}
\Center{Deputy Director of the Estates in Altenburg, Knight Grand Cross of the Grand Ducal Weimar Order of the Falcon, Commander of the Royal Saxon Order of Civil Merit, Knight of the Imperial Russian Order of St. Vladimir and the Royal Prussian Order of St. John}
\Center{this work is dedicated}
\Center{as a token}
\Center{of deepest and most grateful esteem}
\Center{by the author.}
\NFolio{MB1}{5}\Head{\HeadMark{1.0-h22}{Preface}Preface.}
It is well known that the theory of the center of gravity, which belongs to mechanics, has often been used to discover purely geometrical truths. The earliest attempts are undoubtedly the mechanical quadrature of the parabola by \Sp{Archimedes} and the theorem found as early as \Sp{Pappus}'s mathematical collections, now known as the \Sp{centrobaric} rule or \Sp{Guldin}'s rule. Passing over later efforts of this kind, which, like those just mentioned, aim chiefly at the quadrature of surfaces and the cubature of solids, I will mention only the mathematicians \Sp{Carnot} and \Sp{L'Huilier} in more recent times. Both\Fn{\Sp{Carnot} in his \emph{Géométrie de position}\Qm{1}, \Sp{L'Huilier} in his \emph{Elémens d'analyse géométrique et d'analyse algébrique.}\Qm{2}}\Qt{1}{``Geometry of Position''}\Qt{2}{``Elements of Geometric Analysis and of Algebraic Analysis''} seek to bring the center of gravity into elementary geometry. They consider the center of gravity simply of a system of points with weights, rather than of solids, surfaces, and lines. To set aside all mechanical ideas, they call it the point of mean distances, since its distance from any plane equals the mean distance of all the points of the system from that same plane. It is generally acknowledged that they have enriched geometry in this way.

The investigations presented here likewise start from this elementary and purely geometrical notion of the center of gravity. They began when I considered how much follows \NFolio{MB1}{6}from the theorem that any system of points with weights has only \Sp{one} center of gravity. Thus in whatever order we join the points successively, we must always end up with one and the same point. How easily I could prove several geometrical theorems this way prompted me to devise a suitable algorithm to simplify such investigations still further.

To use the language of mechanics, I expressed equilibrium by the equality sign. On one side I put the points of the system with their weights, and on the other I put the center of gravity of the system with a weight equal to their sum. The equilibrium thus represented had to persist if all the weights were increased or decreased in the same proportion, or if points with their weights were moved from one side to the other with the opposite sign (that is, acting in the opposite direction), or, finally, if new systems in equilibrium were added to both sides. These operations, as one sees, were entirely analogous to the ordinary operations of algebra.

I noticed that one can always assign weights to any three points in a plane so that a given fourth point in the plane can be considered their center of gravity, and that the relative positions of the four points determine the ratios of these three weights to one another in only \Sp{one} way. This led me to a new method for determining the position of points in a plane. I called the three points that thus served to determine all the others the \Sp{fundamental points}, the straight lines joining them the \Sp{fundamental lines}, and the triangle they form the \Sp{fundamental triangle}. The coordinates of the point to be determined were the ratios that must hold for that point between the weights of the fundamental points, or their \Sp{coefficients}, as I called the weights from then on. I proceeded in a similar way to determine a point in space, where four \Sp{fundamental points} were needed, giving six \Sp{fundamental lines} and a \Sp{fundamental pyramid}.

In this method the fundamental lines plainly played the same part as the axes in the ordinary method of parallel \NFolio{MB1}{7}coordinates. Each of the fundamental points, however, was analogous to an origin of coordinates. The fundamental triangle in the plane or the fundamental pyramid in space could therefore be seen as combining three or four such systems of axes. With the ordinary method of coordinates only one of these can be considered at a time (\Go{en-1.1-s126}{§ 126}). Combining several systems of axes in this way could only be an advantage, since each new system affords a new view of the figure and thus leads to new properties of it. A further advantage was the great ease with which the fundamental points chosen at the outset could be changed (\Go{en-1.1-s35}{§ 35}).

A main subject of analytical geometry is the properties of curved lines and surfaces. To treat these too by \Sp{barycentric} calculation, I had to let the coefficients of the fundamental points vary instead of keeping them constant. If the coefficients of the three fundamental points of a plane or of the four fundamental points in space were functions of a variable quantity, all the centers of gravity I got by giving the variable all its possible values in turn formed a line in the plane or in space. This was a straight line if the coefficients were linear functions of the variable, a line of the second order if they were quadratic functions, and so on. I examined the lines of the second order, or conics, more closely, and I hope the reader will not be displeased by the new analytical expressions for them or by the way these expressions yield both familiar properties and several new ones. I have also treated contact and the remarkable points of curved lines in some detail. If it seems too much, perhaps the ease with which all these subjects lend themselves to the barycentric method will excuse it.

When I took the coefficients of the four fundamental points in space as functions of two variables, the result was an expression for a surface. With functions of linear form the surface was a plane. The coefficients also had to contain quadratic terms for the surface to be of the second order, \NFolio{MB1}{8}and so on. Among these investigations I would draw particular attention to the theorem presented in \Go{en-1.1-s108}{§ 108} on contact between curved surfaces and planes, and to the properties of the radii of curvature, etc., drawn from it in \Go{en-1.1-s109}{§ 109}\Fn{Although I arrived at this theorem and its consequences in the course of my own investigations, I later found, shortly before my book went to press, that \Sp{Dupin} had already stated the same theorem in connection with his very extensive theory of conjugate tangents. \Sp{Dupin}, \emph{Développements de Géométrie}\Qm{3}. Paris 1813. p. 149. Even so, this way of treating contact is probably not too widely known, so I thought it fitting to present it here on this occasion, in the form in which I wrote it before I knew \Sp{Dupin}'s work. \NPar These properties of contact are connected with the adjectives \Sp{elliptic} and \Sp{hyperbolic}, which I have used to distinguish the hyperboloids and the paraboloids (which, together with the ellipsoid, make up the three main kinds of surfaces of the second order). A plane parallel to a tangent plane cuts the elliptic hyperboloid, like the elliptic paraboloid, in an ellipse, and it cuts the hyperbolic hyperboloid, like the hyperbolic paraboloid, in a hyperbola. I should add, however, that it was \Sp{Dupin} who prompted me to adopt these entirely fitting names, in place of others I had used before. \emph{Développements de Géométrie}, p. 50.}\Qt{3}{``Developments of Geometry''}.

What precedes is a brief outline of an analytical geometry that uses barycentric determination by fundamental points in place of the method of parallel coordinates. So that the results of the two methods can be compared, I have set out the connection between them at the end of the first part and shown how to go from the barycentric expression for a curve or surface to its equation in parallel coordinates, and conversely.

One thing that particularly deserves attention in this passage from either method to the other is that the coordinates of the fundamental points enter both into the equation sought and into the coefficients of the expression sought. The coefficients of the expressions dealt with up to that point were entirely independent of these coordinates, which meant, of course, that no quantities expressible by these coordinates could enter into the calculation either, such as the ratios of the distances between the fundamental points \NFolio{MB1}{9}or the angles formed by the fundamental lines. This might have led me to introduce those coordinates, or quantities depending on them, and apply the barycentric calculus to every kind of geometrical investigation. But I soon saw that the calculation would then often be more involved than with the ordinary method of coordinates. By contrast, the results the barycentric calculus can give without taking into account the relative positions of the fundamental points can for the most part be found more easily that way than by using parallel coordinates.

I therefore kept the barycentric calculus independent of the positions of the fundamental points. In this form it applies only to a certain class of investigations, but to make up for this limitation the investigations themselves are all the more general. For suppose that all the points of a figure are given by the coefficients of certain fundamental points. All the relations expressible in those coefficients will also hold in any other figure constructed with the same coefficients and different fundamental points chosen at will. One sees at once that such figures are not \Sp{similar}, but stand in a more general relation to each other. I found that this relation was the same as the one \Sp{Euler} calls \Sp{affinity} in his \emph{Introductio}\Fn{For what is said on this subject in \Go{en-1.2-s147}{§ 147}, cf. also \Sp{Kästner}'s \emph{Anfangsgründe der Analysis endlicher Grössen}\Qm{4}, 3rd ed., p. 248, where \Sp{Kästner}, misled by \Sp{Euler}'s mistaken view, refuses to see much use for affinity at all.}\Qt{4}{``First Principles of the Analysis of Finite Quantities''}.

At the same time this prompted me to look for other relations of this kind between figures. That is how the second part of my book came to deal with \Sp{geometrical relationships}, a theory that, in the sense used here, encompasses the foundations of the whole of geometry, but that might also be one of its most difficult if it were to be expounded in full generality and exhaustively. Here I have considered only the simplest kinds of \NFolio{MB1}{10}relationships, those that can also be used in elementary geometry.

The chief usefulness of these relationships belonging to elementary geometry is that each leads to a separate class of problems. In these problems certain elements of a figure are given in sufficient number, and one or more of the other elements are to be found. So far, it seems, only the problems that arise from \Sp{equality and similarity}, the simplest relationship, have been known. In a system of \(n\) points in a plane or in space, all the remaining elements can be found from \(2n-3\) or \(3n-6\) independent ones, the familiar principle of trigonometry, polygonometry, and polyhedrometry. The problems to which \Sp{similarity} alone leads do not essentially differ from these. But \Sp{affinity} and \Sp{equality} lead to problems of quite a different kind. Equality is just as special a kind of affinity as equality and similarity are of similarity alone. Finally, the still more general \Sp{relationship of collineation} presents yet other problems. Presenting these different classes of problems and solving the new ones among them\Fn{I appended two problems of this kind, one arising from equality and the other from the relationship of collineation, to my \emph{Beobachtungen auf der Königlichen Universitäts-Sternwarte zu Leipzig}\Qm{5}, which I published in 1823. Two solutions to the first (\Go{en-1.2-s165}{§ 165}, 2), by Mr. \Sp{Gauss}, Court Councillor and Knight, and by Mr. \Sp{Clausen} in Altona, are in \Sp{Schumacher}'s \emph{Astronomische Nachrichten}, No. 42. Later remarks of mine on the same problem are in No. 56 of that journal. In particular, we arrive at the same final equation if, instead of the 5 triangles, we take as given the 5 quadrilaterals that complete the triangles to form the pentagon.}\Qt{5}{``Observations at the Royal University Observatory in Leipzig''} by means of the barycentric calculus is the chief subject of the second part and also what I would most like to commend to the reader's attention in my book.

I was led to this last relationship, the relationship of collineation, by considering the perspective image of a plane figure. It is well known that the theory of perspective projections has often been used to reduce more difficult \NFolio{MB1}{11}geometrical theorems and problems to simpler ones\Fn{Examples include \Sp{Newton}'s \emph{Genesis Curvarum per umbras}\Qm{6} and the problem posed by the same geometer, \emph{Figuras in alias ejusdem generis figuras mutare. Philos. natur. Princ.}\Qm{7} book I, lemma 22.}\Qt{6}{``The Generation of Curves by Shadows''}\Qt{7}{``To transform figures into other figures of the same kind.''}. Here I sought to present the subject from a still more general point of view and to extend the relationship that holds between a plane figure and its perspective image to figures in space as well. In fact, for figures in space as for plane figures, this relationship can already be defined by requiring that to any three points on a straight line in one figure there correspond three points that also lie on a straight line in the other. It is from this way of defining the relationship that it takes its name. I gave it that name on the advice of my much esteemed friend Mr. \Sp{Weiske}, a professor here in Leipzig, to whom I also owe thanks for a few other names used here.

Another definition that can be given of the relationship of collineation rests on the equality of a certain kind of compound ratio, here called \Sp{cross-ratios}. The theory of these ratios, which as far as I know has not yet been treated, is presented in a separate chapter. But to bring out the connection between this second definition and the first, other investigations had to come first. These are brought together in the chapter on \Sp{geometrical nets}.

Closely connected with the theory of the relationship of collineation is the theory to which I was led by a familiar property of conics: to each point in the plane of such a curve there corresponds a straight line, and conversely. But before I sent this theory and some of its applications to press, I learned\Fn{From the notice of Gergonne's Annales, vol. XVI, No. 7, in \Sp{Férussac}'s \emph{Bulletin des sciences mathém.} etc. February 1826, p. 112--116.} that French mathematicians had already treated the same subject in great generality. Although I could find out nothing further about it, I have tried in the last chapter of my book to present the theory with the help of the barycentric calculus \NFolio{MB1}{12}in the same generality. At the same time I have used the theory of cross-ratios and polygonal division ratios that is connected with these properties, to extend the scope both of that theory itself and of the theory of the correspondence.

I hope what I have said gives a sufficient view of the course and character of these investigations. I will add only that I have used throughout a procedure already used by several others, in which the positive or negative value of a line is expressed by the order in which the letters denoting its endpoints are put side by side. I have also extended it to indicate the area of triangles (of polygons, in the note to \Go{en-1.2-s165}{§ 165}) and the volume of triangular pyramids. In this way, as well as in part through the barycentric calculus itself, the visual clarity of the synthetic method is brought as close as possible to the generality of the analytical method. Using purely geometrical signs such as the letters chosen for the points of a figure, one expresses the arithmetic relations between the parts of the figure by formulas that hold for all possible positions of the parts.

I will save the further development of this and of a few other subjects in the book for another occasion. For now, my hope is that in the fair judgment of others I have in some measure achieved my aim of helping, through the methods and theorems presented here, to simplify the investigations of geometry and extend its scope.

\NFolio{MB1}{13}\Head{\HeadMark{1.0-h40}{Contents. Part One. Presentation of the Barycentric Calculus and of an Analytical Geometry Based on It. Chapter One. On the Center of Gravity}Contents.\NL Part One.\NL Presentation of the Barycentric Calculus and of an Analytical Geometry Based on It.\NL Chapter One.\NL On the Center of Gravity.}
\Go{en-1.1-s1}{§ 1}. How to use two letters placed at the endpoints of a segment of a line to express at the same time the positive or negative value of that segment. --- \Go{en-1.1-s2}{§§ 2}--\Go{en-1.1-s8}{8}. Definition of the center of gravity in a purely geometrical sense. How to find the center of gravity of a system of given points with given weights or coefficients. --- \Go{en-1.1-s9}{§ 9}. Investigation of the special case when the sum of the coefficients \(=0\) and, \Go{en-1.1-s10}{§ 10}, when in addition one of the points is the center of gravity of the others. --- \Go{en-1.1-s11}{§§ 11}, \Go{en-1.1-s12}{12}. Several consequences.

\Head{\HeadMark{1.0-h42}{Chapter Two. The Barycentric Calculus}Chapter Two.\NL The Barycentric Calculus.}
\Go{en-1.1-s13}{§§ 13}, \Go{en-1.1-s14}{14}. Abbreviation of the formulas found in the preceding chapter, giving rise to the barycentric calculus. --- \Go{en-1.1-s15}{§ 15}. Basic rules of this calculus. --- \Go{en-1.1-s16}{§ 16}. The need for formulas for passing from the figure to the calculation and conversely. --- \Go{en-1.1-s17}{§ 17}. The three letters placed at the vertices to denote a triangle are also to express the positive or negative value of the triangle. --- \Go{en-1.1-s18}{§ 18}. General relations that hold here. --- \Go{en-1.1-s19}{§§ 19}, \Go{en-1.1-s20}{20}. The same for triangular pyramids. --- \Go{en-1.1-s21}{§§ 21}--\Go{en-1.1-s27}{27}. \Sp{Theorems for applying the barycentric calculus}.

\Head{\HeadMark{1.0-h44}{Chapter Three. A New Method for Determining the Positions of Points}Chapter Three.\NL A New Method for Determining the Positions of Points.}
\Go{en-1.1-s28}{§ 28}. General character of this method. --- \Go{en-1.1-s29}{§§ 29}, \Go{en-1.1-s30}{30}. \Sp{Determining a point on a straight line by two fundamental points}. --- \Go{en-1.1-s31}{§§ 31}, \Go{en-1.1-s32}{32}. \Sp{Determining a point} \NFolio{MB1}{14}\Sp{in a plane by three fundamental points}. Fundamental lines, fundamental triangle. The two ways in which four points in a plane can lie relative to one another. --- \Go{en-1.1-s33}{§§ 33}, \Go{en-1.1-s34}{34}. \Sp{Determining a point in space by four fundamental points}. Fundamental planes, fundamental pyramid. The two kinds of arrangement of five points in space. --- \Go{en-1.1-s35}{§ 35}. \Sp{Changing the fundamental points}. --- \Go{en-1.1-s36}{§ 36}. Example.

\Head{\HeadMark{1.0-h46}{Chapter Four. On Expressions for Straight Lines and Planes}Chapter Four.\NL On Expressions for Straight Lines and Planes.}
\Go{en-1.1-s37}{§ 37}. Simplest expression for a straight line.

\Sp{Expressions for straight lines in a plane}. \Go{en-1.1-s38}{§ 38}. General expression for such a line. --- \Go{en-1.1-s39}{§ 39}. Its intersections with the fundamental lines. Expression for the point at infinity on the line. --- \Go{en-1.1-s40}{§ 40}. Simplification of the general expression for a straight line. --- \Go{en-1.1-s41}{§§ 41}--\Go{en-1.1-s43}{43}. Problems concerning the point of intersection of two lines, the equation of condition for their parallelism, etc. --- \Go{en-1.1-s44}{§ 44}. Expressions for some particular positions of the straight line relative to the fundamental triangle.

\Sp{Expressions for straight lines in space in general}. \Go{en-1.1-s45}{§ 45}. General expression for such a line. --- \Go{en-1.1-s46}{§ 46}. Its intersections with the four fundamental planes. Expression for the point at infinity on the line. --- \Go{en-1.1-s47}{§ 47}. Simplification of the general expression for the line. --- \Go{en-1.1-s48}{§ 48}. Equation of condition for two straight lines to lie in a plane and be parallel there.

\Sp{Expressions for planes}. \Go{en-1.1-s49}{§ 49}. General expression for a plane. --- \Go{en-1.1-s50}{§ 50}. Points where the plane intersects the fundamental lines. Lines of intersection with the fundamental planes. --- \Go{en-1.1-s51}{§ 51}. Simplification of the general expression for a plane. --- \Go{en-1.1-s52}{§ 52}. Expression for a line at infinity in a plane. --- \Go{en-1.1-s53}{§§ 53}--\Go{en-1.1-s55}{55}. Problems concerning intersections of planes with one another and with straight lines, etc. --- \Go{en-1.1-s56}{§ 56}. Expressions for straight lines and planes in some particular positions relative to the fundamental pyramid.

\Head{\HeadMark{1.0-h51}{Chapter Five. On Expressions for Curved Lines in Planes}Chapter Five.\NL On Expressions for Curved Lines in Planes.}
\Go{en-1.1-s57}{§ 57}. What is meant by the expression for a curve. --- \Go{en-1.1-s58}{§ 58}. Nature of the expressions for curves to be investigated here. --- \Go{en-1.1-s59}{§ 59}. General expression for lines of the second order. --- \Go{en-1.1-s60}{§ 60}. Simplification of this expression by introducing a different variable. --- \Go{en-1.1-s61}{§ 61}. Simplification by choosing different fundamental points. --- \Go{en-1.1-s62}{§ 62}. On the three essentially different forms of lines of the second order. --- \Go{en-1.1-s63}{§ 63}. How the nature of the coefficients reveals the position of a curve relative to the fundamental triangle. --- \Go{en-1.1-s64}{§ 64}. Expressions for lines of the second order in some remarkable positions relative to the fundamental triangle. --- \Go{en-1.1-s65}{§ 65}. Simple construction of a line of the second order. Remarkable theorem discovered by \Sp{Maclaurin} and \Sp{Braikenridge}. --- \Go{en-1.1-s66}{§ 66}. Expressions for lines of higher orders. --- \Go{en-1.1-s67}{§ 67}. The order of a curve stays the same when the fundamental points are changed. --- \Go{en-1.1-s68}{§ 68}. The number of intersections of a \NFolio{MB1}{15}curve with a straight line cannot exceed the order of the curve. --- \Go{en-1.1-s69}{§ 69}. Reducing the number of constants in the general expression for a curve by introducing a different variable. --- \Go{en-1.1-s70}{§ 70}. Determining a curve by given points. --- \Go{en-1.1-s71}{§ 71}. Converting the expression for a curve into a series in successive powers of the variable. Construction deduced from this of a curve of arbitrary order simply by drawing straight lines.

\Head{\HeadMark{1.0-h53}{Chapter Six. On Contact, Remarkable Points, and Infinite Branches of Curved Lines in Planes}Chapter Six.\NL On Contact, Remarkable Points, and Infinite Branches of Curved Lines in Planes.}
\Go{en-1.1-s72}{§ 72}. Purpose of the investigations in this chapter. --- \Go{en-1.1-s73}{§§ 73}--\Go{en-1.1-s76}{76}. Determining lines that have contact of the first, second, etc. order with a given curve at a given point. --- \Go{en-1.1-s77}{§ 77}. General expression for the straight-line tangent. The contact of a curve with a straight line is in general of the first order. --- \Go{en-1.1-s78}{§ 78}. Exceptions at remarkable points. Point of inflection. --- \Go{en-1.1-s79}{§ 79}. Cusp of the first kind. --- \Go{en-1.1-s80}{§ 80}. Cusp of the second kind. --- \Go{en-1.1-s81}{§ 81}. General form of the expression at remarkable points. --- \Go{en-1.1-s82}{§ 82}. More general conditions for remarkable points to occur. --- \Go{en-1.1-s83}{§§ 83}--\Go{en-1.1-s87}{87}. Another way to treat the same subjects, defining contact by the coincidence of points where two lines initially intersect. --- \Go{en-1.1-s88}{§ 88}. On double, triple, etc. points of a curve. Isolated points.

\Sp{On infinite branches}. \Go{en-1.1-s89}{§ 89}. Infinite branches occur when the sum of the coefficients can become \(=0\). --- \Go{en-1.1-s90}{§§ 90}, \Go{en-1.1-s91}{91}. Determining simpler lines that approach a given line asymptotically. --- \Go{en-1.1-s92}{§ 92}. Cases analogous to remarkable points in which the infinite branches of a curve have a particular position relative to the straight-line asymptote. --- \Go{en-1.1-s93}{§ 93}. The case in which the branches have a parabola instead of a straight line as an asymptote. --- \Go{en-1.1-s94}{§ 94}. General results.

\Head{\HeadMark{1.0-h56}{Chapter Seven. On Expressions for Curved Lines in Space}Chapter Seven.\NL On Expressions for Curved Lines in Space.}
\Go{en-1.1-s95}{§ 95}. Classification of these lines by order. A plane can meet a line of the \(n\)th order in at most \(n\) points. --- \Go{en-1.1-s96}{§ 96}. Converting the expression for a line in space into a series in successive powers of the variable. --- \Go{en-1.1-s97}{§ 97}. On contact of curved lines in space. --- \Go{en-1.1-s98}{§ 98}. General expression for the straight-line tangent and the osculating plane. Application to lines of the third order. --- \Go{en-1.1-s99}{§ 99}. Double curvature of lines in space and what it consists in. Remarkable points of lines of double curvature. Simple and double points of inflection. --- \Go{en-1.1-s100}{§ 100}. On the plane determined by an infinite branch and the asymptote running parallel to it at infinity.

\NFolio{MB1}{16}\Head{\HeadMark{1.0-h58}{Chapter Eight. On Expressions for Curved Surfaces}Chapter Eight.\NL On Expressions for Curved Surfaces.}
\Go{en-1.1-s101}{§ 101}. General character of these expressions. --- \Go{en-1.1-s102}{§ 102}. Classification of surfaces by order. --- \Go{en-1.1-s103}{§ 103}. Position of a surface relative to the fundamental pyramid.

\Sp{On contact of surfaces}. \Go{en-1.1-s104}{§ 104}. Course of the investigation. --- \Go{en-1.1-s105}{§ 105}. Expression for the plane tangent to a surface. --- \Go{en-1.1-s106}{§ 106}. General expression for a surface when one of the fundamental planes touches it at one of the fundamental points. --- \Go{en-1.1-s107}{§ 107}. The two kinds of contact between a surface and a plane. --- \Go{en-1.1-s108}{§ 108}. Examination of the tangent plane in its very next position, where it begins to cut the surface. This section is in general a conic. --- \Go{en-1.1-s109}{§ 109}. A simple and visually clear way to use this to present the familiar properties of the radius of curvature and of infinitesimally close normals to a curved surface.

\Sp{On surfaces of the second order}. \Go{en-1.1-s110}{§ 110}. On the different kinds of these surfaces. --- \Go{en-1.1-s111}{§ 111}. Simplification of the expression for the hyperbolic hyperboloid. Properties of this surface. --- \Go{en-1.1-s112}{§ 112}. On the hyperbolic paraboloid.

\Sp{On developable surfaces}. \Go{en-1.1-s113}{§ 113}. General expression for a surface generated by the motion of a straight line. --- \Go{en-1.1-s114}{§ 114}. General expression for a developable surface as a special kind of the preceding surface. --- \Go{en-1.1-s115}{§§ 115}, \Go{en-1.1-s116}{116}. Still other expressions for this surface, derived from geometrical considerations. --- \Go{en-1.1-s117}{§ 117}. Analytical connection between these expressions.

\Head{\HeadMark{1.0-h63}{Chapter Nine. Conversion of Barycentric Expressions into Equations Between Parallel Coordinates and Conversely}Chapter Nine.\NL Conversion of Barycentric Expressions into Equations Between Parallel Coordinates and Conversely.}
\Go{en-1.1-s118}{§§ 118}, \Go{en-1.1-s119}{119}. Determining a point expressed barycentrically by means of parallel coordinates. --- \Go{en-1.1-s120}{§§ 120}--\Go{en-1.1-s125}{125}. The inverse problem. --- \Go{en-1.1-s126}{§ 126}. Simplest form of the formulas needed here. --- \Go{en-1.1-s127}{§ 127}. On the greater generality in which determination by parallel coordinates is understood here. --- \Go{en-1.1-s128}{§ 128}. Wider scope of barycentric investigations when the ratios between the distances separating the fundamental points are also taken into account. --- \Go{en-1.1-s129}{§ 129}. Converting the expression for a plane curve into an equation, and conversely. --- \Go{en-1.1-s130}{§ 130}. Examples. --- \Go{en-1.1-s131}{§ 131}. The same problem for curves in space. --- \Go{en-1.1-s132}{§ 132}. Examples. --- \Go{en-1.1-s133}{§ 133}. The same problem for surfaces. --- \Go{en-1.1-s134}{§ 134}. Examples. --- \Go{en-1.1-s135}{§§ 135}--\Go{en-1.1-s137}{137}. Connection between rational expressions and equations. Every rational expression for a plane curve can be converted into an equation of the same order as the expression, but the converse does not hold. --- \Go{en-1.1-s138}{§ 138}. Number of equations of condition that must hold for the two variables of an algebraic equation to be expressible as rational functions of a third variable.

\ShortRule
\NFolio{MB1}{17}\Head{\HeadMark{1.0-h66}{Part Two. On the Relationships Between Figures and the Classes of Geometrical Problems Arising from Them. Chapter One. On Equality and Similarity}Part Two.\NL On the Relationships Between Figures and the Classes of Geometrical Problems Arising from Them.\NL Chapter One.\NL On Equality and Similarity.}
\Go{en-1.2-s139}{§ 139}. Definition of equality and similarity. --- \Go{en-1.2-s140}{§ 140}. Constructing a system of points equal and similar to a given system. Note on figures in space that are equal and similar but cannot be brought into congruence. --- \Go{en-1.2-s141}{§ 141}. Proof of that construction. Number of elements that must be given in a system of \(n\) points for all the remaining elements to be found from them.

\Head{\HeadMark{1.0-h68}{Chapter Two. On Similarity}Chapter Two.\NL On Similarity.}
\Go{en-1.2-s142}{§ 142}. Definition of similarity. --- \Go{en-1.2-s143}{§ 143}. Construction of similar figures. Number of ratios from which all the remaining ratios can be found for a system of \(n\) points. General remark on the connection between construction and calculation.

\Head{\HeadMark{1.0-h70}{Chapter Three. On Affinity}Chapter Three.\NL On Affinity.}
\Go{en-1.2-s144}{§ 144}. How the notion of affinity arises from the barycentric determination of points. --- \Go{en-1.2-s145}{§ 145}. Definition of affinity between plane figures by proportionality between the areas of corresponding parts. --- \Go{en-1.2-s146}{§ 146}. Another definition by means of parallel coordinates. --- \Go{en-1.2-s147}{§ 147}. \Sp{Euler} has already treated affinity. --- \Go{en-1.2-s148}{§ 148}. Refutation of a claim of \Sp{Euler}'s. --- \Go{en-1.2-s149}{§ 149}. Yet another definition of figures related by affinity in planes. --- \Go{en-1.2-s150}{§§ 150}--\Go{en-1.2-s153}{153}. Analogous definitions and properties of figures related by affinity in space. --- \Go{en-1.2-s154}{§ 154}. Affinity is the same as similarity for systems of points on straight lines. --- \Go{en-1.2-s155}{§§ 155}, \Go{en-1.2-s156}{156}. Construction of figures related by affinity in planes. Number of ratios between the areas of parts that must be given in a plane rectilinear figure for all other ratios of this kind to be found from them. The barycentric calculus serves to solve the problems that arise here. --- \Go{en-1.2-s157}{§ 157}. Examples. --- \Go{en-1.2-s158}{§§ 158}--\Go{en-1.2-s160}{160}. Analogous problems for figures in space.

\Head{\HeadMark{1.0-h72}{Chapter Four. On Equality}Chapter Four.\NL On Equality.}
\Go{en-1.2-s161}{§§ 161}, \Go{en-1.2-s162}{162}. Narrower meaning in which the equality of figures is taken here. How the notion of equality arises from that of affinity. --- \Go{en-1.2-s163}{§ 163}. How the relationships defined so far are connected. --- \Go{en-1.2-s164}{§ 164}. Construction of equal figures in planes. The number of parts of a plane rectilinear figure from which the areas of the remaining parts can be found. --- \NFolio{MB1}{18}\Go{en-1.2-s165}{§ 165}. Examples. Definition of the area of a polygon that also applies to polygons with double points. --- \Go{en-1.2-s166}{§ 166}. Remarkable relation between the triangles of a pentagon divided by diagonals, by which all problems of this kind can be put into a form suitable for calculation. --- \Go{en-1.2-s167}{§ 167}. Construction of equal figures in space. --- \Go{en-1.2-s168}{§ 168}. From how many solid parts of a system of points joined by planes the remaining solid parts can be found. --- \Go{en-1.2-s169}{§ 169}. Example. --- \Go{en-1.2-s170}{§§ 170}, \Go{en-1.2-s171}{171}. Two relations between pyramids analogous to the relation between triangles in \Go{en-1.2-s166}{§ 166}.

\Sp{On affinity and equality of curved lines and surfaces}. \Go{en-1.2-s172}{§ 172}. General relations between curves related by affinity. --- \Go{en-1.2-s173}{§ 173}. All conics of the same kind are related by affinity. Any two parabolas can also be taken as equal figures. --- \Go{en-1.2-s174}{§ 174}. Consequences of this peculiarity of the parabola. General properties of infinitesimal segments of a curve. --- \Go{en-1.2-s175}{§ 175}. Affinity and equality of curved surfaces in general. --- \Go{en-1.2-s176}{§ 176}. Any two surfaces of the second order of the same kind are related by affinity. Paraboloids of the same kind can also be considered equal. --- \Go{en-1.2-s177}{§§ 177}, \Go{en-1.2-s178}{178}. Proof of this theorem for the hyperbolic paraboloid and consequences. Cubature of this paraboloid. --- \Go{en-1.2-s179}{§ 179}. Proof for the elliptic paraboloid. Its cubature. Note on infinitesimal segments of curved surfaces in general.

\Head{\HeadMark{1.0-h75}{Chapter Five. Cross-Ratios}Chapter Five.\NL Cross-Ratios.}
\Go{en-1.2-s180}{§ 180}. Preliminary remark. --- \Go{en-1.2-s181}{§ 181}. Examination of the ratio in which a straight line of a given length is divided at a point. --- \Go{en-1.2-s182}{§ 182}. Cross-ratios. Their values for different positions of the four points that determine them. --- \Go{en-1.2-s183}{§ 183}. Abbreviated notation for cross-ratios. --- \Go{en-1.2-s184}{§ 184}. Relations between the cross-ratios that arise by permuting the four letters in their notation. A table for these.

\Sp{Relations between cross-ratios in a system of more than four points on a straight line}. \Go{en-1.2-s185}{§ 185}. Basic formulas. --- \Go{en-1.2-s186}{§ 186}. Simple applications. --- \Go{en-1.2-s187}{§ 187}. From how many cross-ratios for a system of \(n\) points on a straight line the others can be found.

\Sp{Cross-ratios in a system of straight lines in a plane}. \Go{en-1.2-s188}{§§ 188}, \Go{en-1.2-s189}{189}. Cross-ratios for four straight lines that intersect at a point. --- \Go{en-1.2-s190}{§ 190}. Relations between cross-ratios in a system of five points, and \Go{en-1.2-s191}{§ 191}, in a system of five straight lines in a plane. --- \Go{en-1.2-s192}{§ 192}. From how many cross-ratios in a system of \(n\) straight lines in a plane, etc.

\Sp{Cross-ratios in a system of planes}. \Go{en-1.2-s193}{§ 193}. General examination of a system of intersecting planes. --- \Go{en-1.2-s194}{§ 194}. From how many cross-ratios in a system of \(n\) planes, etc. --- \Go{en-1.2-s195}{§ 195}. More suitable notation for the \NFolio{MB1}{19}cross-ratios in the formulas used here. --- \Go{en-1.2-s196}{§ 196}. Cross-ratios for four planes that intersect along a straight line. --- \Go{en-1.2-s197}{§ 197}. Example for \Go{en-1.2-s194}{§ 194}.

\Head{\HeadMark{1.0-h80}{Chapter Six. Geometrical Nets}Chapter Six.\NL Geometrical Nets.}
\Sp{The net in a plane}. \Go{en-1.2-s198}{§ 198}. Four points in a plane are joined by straight lines. Properties of this figure. Harmonic division. --- \Go{en-1.2-s199}{§ 199}. Additions. --- \Go{en-1.2-s200}{§ 200}. By continuing to join the points of intersection of this figure without end, one covers the plane with an ever denser net. --- \Go{en-1.2-s201}{§§ 201}--\Go{en-1.2-s205}{205}. General properties of the net. Every cross-ratio formed by points of the net is rational. Points of the net can be found in all parts of the plane, etc.

\Sp{The net in space}. \Go{en-1.2-s206}{§ 206}. Figure that arises when five points in space are joined in threes by planes. --- \Go{en-1.2-s207}{§§ 207}, \Go{en-1.2-s208}{208}. Properties of this figure found by purely geometrical means. Conversely, these properties can be used to establish the properties of the figure in \Go{en-1.2-s198}{§ 198} without any calculus or proportions. --- \Go{en-1.2-s209}{§ 209}. Barycentric derivation of the properties of this system of planes. --- \Go{en-1.2-s210}{§ 210}. By continuing to join points of this system three at a time by planes, one gets the net in space. --- \Go{en-1.2-s211}{§§ 211}--\Go{en-1.2-s214}{214}. Its general properties, analogous to the preceding properties of the net in a plane.

\Sp{On polygonal division ratios}. \Go{en-1.2-s215}{§§ 215}, \Go{en-1.2-s216}{216}. How polygonal division ratios arise. Every polygonal division ratio formed from points of the net is rational. A cross-ratio is the division ratio for a digon.

\Head{\HeadMark{1.0-h84}{Chapter Seven. On the Relationship of Collineation}Chapter Seven.\NL On the Relationship of Collineation.}
\Go{en-1.2-s217}{§ 217}. Simplest definition of this relationship by means of the straight line. --- \Go{en-1.2-s218}{§ 218}. The points in two planes that correspond in this way can be found by constructing two nets. --- \Go{en-1.2-s219}{§ 219}. Barycentric definition of the relationship of collineation for plane figures. --- \Go{en-1.2-s220}{§ 220}. Additions. Any two conics are related by a collineation. --- \Go{en-1.2-s221}{§ 221}. Equality of cross-ratios and polygonal division ratios between corresponding points of plane figures related by a collineation. --- \Go{en-1.2-s222}{§ 222}. Study of the relationship of collineation for figures in space by constructing nets in space. --- \Go{en-1.2-s223}{§ 223}. Barycentric definition of the relationship of collineation for figures in space. --- \Go{en-1.2-s224}{§ 224}. Additions. Surfaces of the second order are not all related to one another by a collineation, but fall into two classes in this respect. --- \Go{en-1.2-s225}{§ 225}. Equality of cross-ratios and polygonal division ratios for figures in space related by a collineation. --- \Go{en-1.2-s226}{§ 226}. Relationship of collineation for systems of points on straight lines.

\Sp{Constructing figures related by a collineation}. \Go{en-1.2-s227}{§§ 227}, \Go{en-1.2-s228}{228}. Construction when the given figure consists only of points on a straight line. --- \Go{en-1.2-s229}{§ 229}. The same problem for plane figures. --- \Go{en-1.2-s230}{§ 230}. The planes of two figures related by a collineation can always be placed, in countless ways, \NFolio{MB1}{20}in such a position relative to each other that the straight lines joining each pair of corresponding points intersect at a single point. --- \Go{en-1.2-s231}{§ 231}. Construction of figures in space related by a collineation. --- \Go{en-1.2-s232}{§ 232}. Proof of the constructions presented, etc.

\Head{\HeadMark{1.0-h87}{Chapter Eight. On Problems Arising from the Relationship of Collineation}Chapter Eight.\NL On Problems Arising from the Relationship of Collineation.}
\Go{en-1.2-s233}{§§ 233}, \Go{en-1.2-s234}{234}. How many cross-ratios and polygonal division ratios must be given for a system of \(n\) points in order to find the others from them.

\Sp{The abbreviated barycentric calculus}. \Go{en-1.2-s235}{§ 235}. Subjects that lend themselves to this calculus. --- \Go{en-1.2-s236}{§ 236}. Abbreviating barycentric equations for a system of points on a straight line. --- \Go{en-1.2-s237}{§ 237}. Calculating cross-ratios and polygonal division ratios. --- \Go{en-1.2-s238}{§ 238}. Given enough cross-ratios and polygonal division ratios of points on a straight line, find the others. Example. --- \Go{en-1.2-s239}{§§ 239}--\Go{en-1.2-s242}{242}. Formulas of the abbreviated calculus and rules for their application to plane figures. --- \Go{en-1.2-s243}{§ 243}. Examples. Remarkable relations among triangles inscribed in one another and among quadrilaterals inscribed in one another. --- \Go{en-1.2-s244}{§ 244}. Applying the abbreviated calculus to figures in space. --- \Go{en-1.2-s245}{§§ 245}, \Go{en-1.2-s246}{246}. Example. Draw a straight line that intersects four other given straight lines. General solution by constructing a hyperbolic hyperboloid. Solution by calculation for a particular arrangement of the given straight lines.

\Sp{Concluding remarks}. \Go{en-1.2-s247}{§ 247}. Survey of the kinds of problems arising from the relationships defined so far. --- \Go{en-1.2-s248}{§ 248}. Classification of all properties of figures into three classes.

\ShortRule
\Head{\HeadMark{1.0-h92}{Part Three. Applying the Barycentric Calculus to Derive Several Properties of Conics. Chapter One. Determining a Conic by Given Points}Part Three.\NL Applying the Barycentric Calculus to Derive Several Properties of Conics.\NL Chapter One.\NL Determining a Conic by Given Points.}
\Go{en-1.3-s249}{§ 249}. Simplification of the expression for a conic passing through the three fundamental points. --- \Go{en-1.3-s250}{§ 250}. Expression for a conic drawn through five points. --- \Go{en-1.3-s251}{§ 251}. A point in the plane of a conic can occupy three different kinds of position relative to the conic. Conditions for each. --- \Go{en-1.3-s252}{§ 252}. Expression for a parabola drawn through the fundamental points. --- \Go{en-1.3-s253}{§§ 253}, \Go{en-1.3-s254}{254}. Hyperbolas can always be drawn through four points of a plane, while ellipses and parabolas cannot always be drawn. --- \Go{en-1.3-s255}{§ 255}. Determining the kind of conic that can be drawn through five given points. --- \NFolio{MB1}{21}\Go{en-1.3-s256}{§ 256}. Additions. The probability that five points lie on a hyperbola is infinitely greater than that they lie on an ellipse. --- \Go{en-1.3-s257}{§ 257}. Another proof of the theorem in \Go{en-1.3-s255}{§ 255}.

\Head{\HeadMark{1.0-h94}{Chapter Two. Determination of a Conic by Given Tangents}Chapter Two.\NL Determination of a Conic by Given Tangents.}
\Go{en-1.3-s258}{§ 258}. Simplification of the expression for a conic touched by the three fundamental lines. --- \Go{en-1.3-s259}{§ 259}. Expression for a parabola touched by them. --- \Go{en-1.3-s260}{§ 260}. Determining the kind of conic when three tangents and the points of contact on two of them are given. --- \Go{en-1.3-s261}{§ 261}. Expression for a conic drawn tangent to five straight lines. --- \Go{en-1.3-s262}{§ 262}. Remarkable theorems for a parabola touched by three straight lines. --- \Go{en-1.3-s263}{§ 263}. The three kinds of position of a straight line relative to a conic. Conditions for each. --- \Go{en-1.3-s264}{§ 264}. Determining the kind of conic that can be drawn tangent to five given straight lines. --- \Go{en-1.3-s265}{§ 265}. Particular property of a triangular pyramid circumscribed about a surface of the second order.

\Head{\HeadMark{1.0-h96}{Chapter Three. On the Diameters and Center of a Conic and the Asymptotes of the Hyperbola}Chapter Three.\NL On the Diameters and Center of a Conic and the Asymptotes of the Hyperbola.}
\Go{en-1.3-s266}{§§ 266}--\Go{en-1.3-s268}{268}. Properties of the diameters and of the center of a conic. --- \Go{en-1.3-s269}{§ 269}. Construction of conics inscribed in triangles inscribed in one another, with the centers of the conics lying on a straight line. --- \Go{en-1.3-s270}{§§ 270}, \Go{en-1.3-s271}{271}. Properties of the asymptotes of the hyperbola.

\Head{\HeadMark{1.0-h98}{Chapter Four. Mutual Correspondence Between Points and Straight Lines With Respect to a Conic}Chapter Four.\NL Mutual Correspondence Between Points and Straight Lines With Respect to a Conic.}
\Go{en-1.3-s272}{§ 272}. Properties of chords of a conic that intersect at a single point. --- \Go{en-1.3-s273}{§ 273}. To each point in the plane of a conic there corresponds a certain straight line with respect to the conic, and conversely. --- \Go{en-1.3-s274}{§§ 274}, \Go{en-1.3-s275}{275}. Relative position of these points and straight lines. --- \Go{en-1.3-s276}{§ 276}. Applying this theory to derive new, analogous properties of conics from known ones. Examples. Quadrilaterals inscribed in and circumscribed about a conic.

\Sp{Properties of hexagons inscribed in and circumscribed about a conic}. \Go{en-1.3-s277}{§§ 277}--\Go{en-1.3-s280}{280}. The inscribed hexagon. Drawing a conic through five points. --- \Go{en-1.3-s281}{§ 281}. Return to properties of quadrilaterals. Inscribed and circumscribed octagon. --- \Go{en-1.3-s282}{§ 282}. The circumscribed hexagon. Drawing a conic tangent to five given straight lines. --- \Go{en-1.3-s283}{§ 283}. A second conic can be drawn about (in) two triangles circumscribed about (inscribed in) a conic. --- \Go{en-1.3-s284}{§ 284}. Reciprocal correspondence between the points and tangents of two conics.

\NFolio{MB1}{22}\Head{\HeadMark{1.0-h101}{Chapter Five. A More General Account of the Mutual Correspondence Between Points and Straight Lines}Chapter Five.\NL A More General Account of the Mutual Correspondence Between Points and Straight Lines.}
\Go{en-1.3-s285}{§ 285}. Even for purely rectilinear figures, analogous theorems can be derived from given ones by exchanging points for straight lines and straight lines for points. --- \Go{en-1.3-s286}{§ 286}. Analytical proof. Reciprocal relation in which all the points of one of two planes can be placed with the straight lines of the other. --- \Go{en-1.3-s287}{§ 287}. Each curve in one plane then has an associated curve in the other, so that the points of either curve correspond to the tangents of the other. --- \Go{en-1.3-s288}{§§ 288}, \Go{en-1.3-s289}{289}. The first four pairs of corresponding points and lines can be chosen arbitrarily in this kind of relation. --- \Go{en-1.3-s290}{§ 290}. Equality of the cross-ratios that holds here. --- \Go{en-1.3-s291}{§§ 291}--\Go{en-1.3-s294}{294}. The remarkable way in which the same polygonal division ratios also reappear in the corresponding figure. --- \Go{en-1.3-s295}{§ 295}. Consequences. --- \Go{en-1.3-s296}{§ 296}. Discovering analogous theorems concerning polygonal division ratios. --- \Go{en-1.3-s297}{§ 297}. Examples. --- \Go{en-1.3-s298}{§ 298}. All properties of the third class occur in pairs.

\selectlanguage{english}\frenchspacing
\UnitStart{1.1}{No. 1.1}{1.1. Presentation of the barycentric calculus}
\Source{Leipzig: Barth, 1827. \emph{Gesammelte Werke}~I (1885), pp.~23--166}
\PaperTitle{\NFolio{MB1}{23}Part One.\NL Presentation of the Barycentric Calculus and of an Analytical Geometry Based on It.}
\NFolio{MB1}{25}\Head{\HeadMark{1.1-h104}{Chapter One. On the Center of Gravity}Chapter One.\NL On the Center of Gravity.}
\SecKey{1.1-s1}§ 1. \Sp{Preliminary Remark}. When we denote a segment of a straight line by placing side by side the two letters with which we named its endpoints, the notation here is meant to do more than express the absolute value of the segment. By varying the order of the letters it is also to indicate whether this value is to be taken as positive or negative once the positive direction of the line has been fixed.

A point can move along a straight line in two different directions, each of which is opposite to the other. Let us call one of these directions positive and the other negative. Now let \(A\) and \(B\) be any two points on a straight line. We then take the expression \(AB\) to mean the value of the segment of the line between \(A\) and \(B\), taken positively or negatively according as a point moving along the line must travel in the positive or negative direction to go from the point \(A\), put first in the expression, to the point \(B\) that follows it.

Thus we always have
\[AB+BA=0\]
and if \(C\) denotes a third point on the same straight line, whether this third point lies between \(A\) and \(B\) or outside, on the side of \(A\) or on the side of \(B\), we have
\[BC+CA+AB=0 \tag*{I)}\]
\[CB-CA=AB,\text{ etc.} \tag*{II)}\]

For two different straight lines, the positive direction of one is in general entirely independent of that of the other. If, \NFolio{MB1}{26}however, the lines are parallel, we will fix the positive direction of one and choose that of the other so that when the second line is moved parallel to itself until it coincides with the first line, the two then agree in their positive direction as well.

Consequently, if \(A\), \(B\), \(C\), \(D\) are the four successive vertices of a parallelogram, we have
\[AB=DC\text{ and }BC=AD\]
whereas
\[AB+CD=0\]
and
\[BC+DA=0.\]
If, further, \(P\) (\Go{en-fig-MB1_026.1}{Fig. 1}) is the intersection of the two straight lines \(AB\) and \(A'B'\), and \(AA'\) and \(BB'\) are parallel to each other, we always have the proportion
\[AP:BP=AA':BB'\]
whether the two parallels \(AA'\) and \(BB'\) lie on the same side or on opposite sides of the point \(P\). The exponents of both ratios are positive in the first case and negative in the second.

\Figs{\OneFig{MB1_026.1}{1}}
\ShortRule
\SecKey{1.1-s2}§ 2. \Sp{Problem}. Two parallel lines \(AA'\) and \(BB'\) have been drawn through two given points \(A\) and \(B\) (\Go{en-fig-MB1_026.1}{Fig. 1}). Let \(a\) and \(b\) also denote two numbers standing in a given ratio to each other, whose sum is nonzero. The problem is to cut the two parallels by a third straight line in such a way that, if \(A'\) and \(B'\) are the respective points of intersection, we have
\[a\cdot AA'+b\cdot BB'=0.\]

\Sp{Solution}. Draw the straight line \(AB\) and divide it at \(P\) in such a way that
\[AP:PB=b:a\]
Every straight line through \(P\) that cuts the parallels, such as \(A'PB'\), and no other line, will then have the required property.

\NFolio{MB1}{27}For by the similarity of the triangles \(AA'P\) and \(BB'P\) we have the proportion
\[AA':BB'=AP:BP=AP:-PB=b:-a\]
so
\[a\cdot AA'+b\cdot BB'=0\]
as required.

Nor can any other straight line, one that does not pass through \(P\), cut the parallels in the required way. For let \(A''B''\) be such a straight line, meeting the parallels at \(A''\) and \(B''\). Through \(P\) draw \(A'B'\) parallel to \(A''B''\), cutting the parallels \(AA'\) and \(BB'\) at \(A'\) and \(B'\), and draw \(PP''\) parallel to \(AA'\) and \(BB'\), meeting \(A''B''\) at \(P''\). Then
\[A'A''=B'B''=PP''\]
and therefore
\[a\cdot A'A''+b\cdot B'B''=(a+b)PP''.\]
But by what we just proved,
\[a\cdot AA'+b\cdot BB'=0\]
so
\[a(AA'+A'A'')+b(BB'+B'B'')=(a+b)PP''\]
that is,
\[a\cdot AA''+b\cdot BB''=(a+b)PP''\]
which is therefore not \(=0\).

\SecKey{1.1-s3}§ 3. \Sp{Additions}. \emph{a}) What was proved for a straight line cutting the parallels plainly also holds for a plane cutting them. Every plane drawn through \(P\), and no other, will cut the two parallels in such a way that, if \(A'\) and \(B'\) are the points of intersection, we have
\[a\cdot AA'+b\cdot BB'=0.\]
But if a plane does not pass through \(P\) and meets the line drawn through \(P\) parallel to \(AA'\) and \(BB'\) at \(P''\), and meets \(AA'\) and \(BB'\) at \(A''\) and \(B''\), then we always have
\[a\cdot AA''+b\cdot BB''=(a+b)PP''.\]

\emph{b}) The position of \(P\) depends only on the positions of \(A\) and \(B\), which lie on the same straight line as it, and on the ratio \(a:b\). It does not depend at all on the angle that the parallels through \(A\) and \(B\) make with \(AB\). If \(a\) and \(b\) have the same sign, then \(BP\) and \(PA\), which are proportional to them, must also have the same sign. Hence \(P\) lies between \(A\) and \(B\), closer to \(A\) or to \(B\) according as \(a>b\) \NFolio{MB1}{28}or \(b>a\). For \(a=b\), \(P\) is the midpoint of \(AB\). If \(a\) and \(b\) have opposite signs, so must \(BP\) and \(PA\), and hence \(PB\) and \(PA\) must have the same sign. Thus in this case \(P\) lies outside \(AB\), on the side of \(A\) or of \(B\) according as \(PB\) or \(PA\) is the greater of the two distances, that is, according as \(a>b\) or \(b>a\) in absolute value. Here too, then, \(P\) lies closer to whichever of the two points \(A\) and \(B\) has the coefficient that is greater in absolute value.

\emph{c}) If we imagine weights attached at \(A\) and \(B\) proportional to the numbers \(a\) and \(b\), then \(P\) is the center of gravity of this system. So here too let \(P\) be called the \Sp{center of gravity} of the points \(A\) and \(B\) with coefficients \(a\) and \(b\), respectively.

\SecKey{1.1-s4}§ 4. \Sp{Problem}. Three parallels \(AA'\), \(BB'\), \(CC'\) (\Go{en-fig-MB1_028.2}{Fig. 2}) pass through three given points \(A\), \(B\), \(C\) and may or may not lie in the plane \(ABC\) itself. Cut them by a plane so that, if \(A'\), \(B'\), \(C'\) are the respective points of intersection and \(a\), \(b\), \(c\) denote numbers in given ratios to one another whose sum is nonzero, we have
\[a\cdot AA'+b\cdot BB'+c\cdot CC'=0.\]

\Figs{\OneFig{MB1_028.2}{2}}
\Sp{Solution}. 1) Join any two of the three given points, for example \(A\) and \(B\), by a straight line and divide it at \(P\) so that
\[BP:PA=a:b\]
and hence \(P\) is the center of gravity of \(A\) and \(B\) with coefficients \(a\) and \(b\), respectively.

2) Draw \(PC\) and take the point \(Q\) on it so that
\[CQ:QP=a+b:c\]
and hence \(Q\) is the center of gravity of \(P\) and \(C\) with coefficients \(a+b\) and \(c\), respectively.

Every plane drawn through the point \(Q\), and no other, will then satisfy the problem.

To prove this, also draw through \(P\) a line \(PP'\) parallel to the parallels \(AA'\), \(BB'\), \(CC'\). Now let any plane drawn through \(Q\) cut the parallels through \(A\), \(B\), \(C\), \(P\) at \(A'\), \(B'\), \(C'\), \(P'\). Then by \Go{en-1.1-s3}{§ 3}, \emph{a}, in view of 1), we have
\[a\cdot AA'+b\cdot BB'=(a+b)\cdot PP'\]
\NFolio{MB1}{29}and from 2) we have
\[(a+b)\cdot PP'+c\cdot CC'=0\]
so
\[a\cdot AA'+b\cdot BB'+c\cdot CC'=0.\]

Here is how to show that any other plane, one that does not go through \(Q\), fails to meet the requirement of the problem. Let such a plane cut the parallels through \(A\), \(B\), \(C\), \(P\) at \(A''\), \(B''\), \(C''\), \(P''\), and let it cut a further parallel drawn through \(Q\) at \(Q''\). Then by 1) we have
\[a\cdot AA''+b\cdot BB''=(a+b)\cdot PP''\]
and by 2) we have
\[(a+b)\cdot PP''+c\cdot CC''=(a+b+c)\cdot QQ''\]
so
\[a\cdot AA''+b\cdot BB''+c\cdot CC''=(a+b+c)\cdot QQ''\]
which is therefore not \(=0\).

\SecKey{1.1-s5}§ 5. \Sp{Additions}. \emph{a}) The point \(Q\) lies in one and the same plane as the three given points \(A\), \(B\), \(C\). Its position there depends only on the positions of \(A\), \(B\), \(C\) and on the ratios \(a:b:c\) of their coefficients. Neither the position of the parallels relative to the plane nor the choice of the two points with which we begin the construction matters. For if a different choice could give a different point, then all planes passing through that point without also passing through \(Q\) would have to satisfy the problem as well, which conflicts with what we proved.

\emph{b}) If we attach weights at \(A\), \(B\), and \(C\) in the ratios \(a:b:c\), mechanics shows that \(Q\) is the center of gravity of the system. So here too let \(Q\) be called the \Sp{center of gravity} of \(A\), \(B\), and \(C\) with coefficients \(a\), \(b\), and \(c\), respectively.

\SecKey{1.1-s6}§ 6. \Sp{Problem}. Through four given points \(A\), \(B\), \(C\), and \(D\) (\Go{en-fig-MB1_030.3}{Fig. 3}), which may or may not lie in a plane, four parallels have been drawn in an arbitrary direction. The problem is to cut these parallels by a plane so that, if \(A'\), \(B'\), \(C'\), \(D'\) are the respective points of intersection and \(a\), \(b\), \(c\), \(d\) denote coefficients in given ratios to one another, whose sum is nonzero, we have
\[a\cdot AA'+b\cdot BB'+c\cdot CC'+d\cdot DD'=0.\]

\Sp{Solution}. 1) Find the center of gravity of any two of the given points with their respective coefficients, for example of \(A\) with coefficient \NFolio{MB1}{30}\(a\) and \(B\) with coefficient \(b\). Let the center be \(P\).

2) Following the preceding problem, find in turn the center of gravity of \(P\) with coefficient \(a+b\) and of the other two points \(C\) and \(D\) with coefficients \(c\) and \(d\).

\Figs{\OneFig{MB1_030.3}{3}}
Call this center \(Q\). Then every plane through \(Q\), and no other, will have the required property.

For let such a plane cut the parallels through \(A\), \(B\), \(C\), \(D\) and a further parallel drawn through \(P\) at \(A'\), \(B'\), \(C'\), \(D'\), and \(P'\). Then by 1) we have
\[a\cdot AA'+b\cdot BB'=(a+b)\cdot PP'\]
and by 2) we have
\[(a+b)\cdot PP'+c\cdot CC'+d\cdot DD'=0\]
so
\[a\cdot AA'+b\cdot BB'+c\cdot CC'+d\cdot DD'=0.\]

Further, let another plane, one that does not pass through \(Q\), cut the parallels at \(A''\), \(B''\), \(C''\), \(D''\), \(P''\) and a further parallel drawn through \(Q\) at \(Q''\). Then by 1) we have
\[a\cdot AA''+b\cdot BB''=(a+b)\cdot PP''\]
and by 2) we have
\[(a+b)\cdot PP''+c\cdot CC''+d\cdot DD''=(a+b+c+d)\cdot QQ''\]
so
\[a\cdot AA''+b\cdot BB''+c\cdot CC''+d\cdot DD''=(a+b+c+d)\cdot QQ''\]
which is therefore not \(=0\).

\SecKey{1.1-s7}§ 7. \Sp{Addition}. For the same reason as in the preceding problems, let the point \(Q\) found in this way be called the \Sp{center of gravity} of the points \(A\), \(B\), \(C\), \(D\) with their respective coefficients \(a\), \(b\), \(c\), \(d\). As before, it is independent of the position of the parallels and of \NFolio{MB1}{31}the order in which the four points are considered in turn.

\SecKey{1.1-s8}§ 8. Just as we went from two to three and from three to four given points in the problems so far, we can now go from four to five points and so on, and thus prove the following theorem in general.

\emph{Given an arbitrary number \(=\nu\) of points \(A\), \(B\), \(C\), \(\ldots\), \(N\) with respective coefficients \(a\), \(b\), \(c\), \(\ldots\), \(n\) whose sum is not \(=0\), one can always find a point \(S\), and only one, the center of gravity, with the following property. Draw parallels in an arbitrary direction through the given points and through \(S\), and cut them by an arbitrarily placed plane at \(A'\), \(B'\), \(C'\), \(\ldots\), \(N'\), \(S'\), respectively. Then we always have}
\[a\cdot AA'+b\cdot BB'+c\cdot CC'+\ldots+n\cdot NN'=(a+b+c+\ldots+n)\cdot SS'\]
\emph{and so if the plane passes through \(S\) itself, then}
\[a\cdot AA'+b\cdot BB'+c\cdot CC'+\ldots+n\cdot NN'=0\]
\emph{holds.}

To show this theorem at once in its full generality, find, as in \Go{en-1.1-s2}{§ 2}, the center of gravity of any two of the given points, say \(A\) and \(B\) with their coefficients \(a\) and \(b\). Call this center \(P\) and let a parallel drawn through it cut the arbitrarily placed plane at \(P'\). Then
\[a\cdot AA'+b\cdot BB'=(a+b)\cdot PP'\]
and hence
\[\begin{aligned} &a\cdot AA'+b\cdot BB'+c\cdot CC'+\ldots+n\cdot NN' \\ &=(a+b)\cdot PP'+c\cdot CC'+\ldots+ n\cdot NN'. \end{aligned}\]

In this way the given system of \(\nu\) points with their coefficients is reduced to another system of \(\nu-1\) points \(P\), \(C\), \(\ldots\), \(N\) with coefficients
\[a+b, c, \ldots, n.\]
Its sum of coefficients
\[(a+b)+c+\ldots+n\]
and its sum of products of the coefficients by the segments of the parallels are equal to the sum of coefficients and the sum of products in the first system, respectively. In the same way this second system of \(\nu-1\) points can be converted into a third of \(\nu-2\) points, and so on, until at last, after \(\nu-1\) such conversions, we arrive at a single point \(S\) whose \NFolio{MB1}{32}coefficient and the product of that coefficient by the segment \(SS'\) associated with \(S\) are equal to the sum of coefficients and the sum of products in the system originally given, respectively.

Moreover, we can already see that there can be only one point of this kind, so that the same point must always be found, in whatever order we join the given points. For if some other point \(\Sigma\) had the same property, then for every plane drawn through \(\Sigma\), and thus also for a plane that does not pass through \(S\),
\[a\cdot AA'+\ldots+n\cdot NN'=0\]
would have to hold. But this contradicts what precedes, since for such a plane, if it cuts a parallel drawn through \(S\) at \(S'\), we have
\[a\cdot AA'+\ldots+n\cdot NN'=(a+\ldots+n)\cdot SS'\]
which is therefore not \(=0\).

\SecKey{1.1-s9}§ 9. So far we have assumed that the sum of the coefficients belonging to the given points is not \(=0\). If it is, however, one sees at once that such a system can have no constructible center of gravity. For otherwise, since
\[a\cdot AA'+b\cdot BB'+\ldots=(a+b+\ldots=0)\cdot SS'\]
every other plane that does not go through \(S\) would also satisfy the requirement of the problem,
\[a\cdot AA'+b\cdot BB'+\ldots=0.\]
This is simply impossible in general, that is, for arbitrary positions of the given points. This special case therefore calls for a separate investigation.

So let the points \(A\), \(B\), \(C\), \(..\), \(N\) be given with their respective coefficients \(a\), \(b\), \(c\), \(..\), \(n\), and let their sum be
\[a+b+c+..+n=0.\]
Then we cannot also have
\[b+c+..+n=0,\]
since otherwise we would have \(a=0\), and in that case the point \(A\) would have to be treated as absent altogether. We can therefore find the center of gravity of the points \(B\), \(C\), \(..\), \(N\) with coefficients \(b\), \(c\), \(..\), \(n\) by the method given in \Go{en-1.1-s8}{§ 8}. Let this center be \(T\) and let any plane cut the parallels drawn through \(A\), \(B\), \(..\), \(N\), \(T\) at \(A'\), \(B'\), \(..\), \(N'\), \(T'\). Then
\[b\cdot BB'+..+n\cdot NN'=(b+..+n)\cdot TT'=-a\cdot TT'.\]
\NFolio{MB1}{33}This gives
\[a\cdot AA'+b\cdot BB'+..+n\cdot NN'=a\cdot AA'-a\cdot TT'\]
and so our problem comes down to placing the plane so that
\[a\cdot AA'-a\cdot TT'=0\]
that is, so that \(AA'=TT'\). But since the lines \(AA'\) and \(TT'\) are parallel, every plane parallel to the straight line \(AT\), and no other, satisfies this condition.

Thus if the sum of the coefficients in a given system of points \(=0\), we can always reduce it to two points, if indeed it does not already consist of only two points. For every plane parallel to the straight line that joins these two points, and for no other, the sum of products is
\[a\cdot AA'+\ldots=0.\]
One of these two points was in our argument one of the given points itself, though we can of course take the center of gravity of several of the given points in its place. The other point is the center of gravity of the rest. So whenever more than two points are given, several such pairs of points can be found. But the straight lines joining the points of each of these pairs are all parallel to one another, for otherwise some planes would meet the requirement of the problem without all being parallel to one and the same straight line.

By the definition of the center of gravity as the point where all the planes that satisfy our problem intersect, and because parallel lines can be considered lines that intersect only at an infinite distance, we can therefore also say that \emph{when the sum of the coefficients \(=0\), the center of gravity lies at infinity}, in a direction determined by the parallels last found.

\SecKey{1.1-s10}§ 10. There is, however, an exception in this special case. For suppose that the center of gravity \(T\) of the points \(B\), \(C\), \(..\), \(N\) turns out to be the point \(A\) itself. Then \(TT'\) would also be identical with \(AA'\), and the sum
\[a\cdot AA'+b\cdot BB'+..+n\cdot NN'\]
would always be \(=0\) however the plane might be placed. \emph{If, then, in a system of points with their coefficients the sum of the latter \(=0\), and if one of the points is in addition the center of gravity of the} \NFolio{MB1}{34}\emph{others}, then every plane meets the requirement, or in other words, \emph{such a system has no center of gravity at all.}

To get a system of this kind, we need only find the center of gravity of an ordinary system whose sum of coefficients is not \(=0\) and add that center as a new point with a coefficient equal to the negative sum of the given coefficients.

\SecKey{1.1-s11}§ 11. Several consequences can be drawn from the notion of the center of gravity given in \Go{en-1.1-s8}{§ 8}.

Let the center of gravity of the points \(A\), \(B\), \(C\), \(D\) with their respective coefficients \(a\), \(b\), \(c\), \(d\) be \(S\). Taking \(A'\), \(B'\), \(C'\), \(D'\), \(S'\) in the sense already used several times and setting, for brevity,
\[a+b+c+d=s,\]
we have
\[a\cdot AA'+b\cdot BB'+c\cdot CC'+d\cdot DD'=s\cdot SS'\]
Hence for every position of the plane cutting the parallels, we also have
\[a\cdot AA'+b\cdot BB'+c\cdot CC'-s\cdot SS'=-d\cdot DD'\]
that is, \(D\) is the center of gravity of the points \(A\), \(B\), \(C\), \(S\) with their respective coefficients \(a\), \(b\), \(c\), \(-s\).

We also have
\[a\cdot AA'+b\cdot BB'=s\cdot SS'-c\cdot CC'-d\cdot DD'.\]

Now let the center of gravity of \(A\) and \(B\) with coefficients \(a\) and \(b\) be \(P\), so that
\[a\cdot AA'+b\cdot BB'=(a+b)\cdot PP'\]
Then we also have
\[s\cdot SS'-c\cdot CC'-d\cdot DD'=(a+b)\cdot PP'\]
that is, the points \(A\) and \(B\) with coefficients \(a\) and \(b\) have the same center of gravity as the points \(C\), \(D\), and \(S\) with coefficients \(c\), \(d\), and \(-s\).

Since what we have said can be applied to any greater or smaller number of points, we conclude that each point of a system can be considered the center of gravity of the remaining points if the center of gravity of the whole system is added to them as a new point, with a coefficient equal to the negative sum of all the coefficients. Also, any part of the system has the same center of gravity as the remaining points together with the center of gravity of the whole system with the coefficient just described.

\NFolio{MB1}{35}Further, if a system lacks a center of gravity altogether (\Go{en-1.1-s10}{§ 10}), one proves in just the same way that each point of the system is the center of gravity of the others, and that the two parts of any division of the whole system also have the same center of gravity.

\SecKey{1.1-s12}§ 12. The consequences are more varied still when two or more systems are considered together. Let \(A\), \(B\), \(C\) be the points of one system, \(a\), \(b\), \(c\) their respective coefficients, and \(P\) the center of gravity. Let \(D\) and \(E\) with coefficients \(d\) and \(e\) be the points of a second system and \(Q\) its center of gravity. Draw parallels through all the points \(A\), \(B\), \(C\), \(P\), \(D\), \(E\), \(Q\), and cut these by an arbitrarily placed plane at the points \(A'\), \(B'\), \(\ldots\), \(Q'\). Then, setting for brevity
\[a+b+c=p\text{ and }d+e=q,\]
we have
\[a\cdot AA'+b\cdot BB'+c\cdot CC'=p\cdot PP' \tag*{1)}\]
\[d\cdot DD'+e\cdot EE'=q\cdot QQ'. \tag*{2)}\]

Multiply the two equations by arbitrary numbers \(m\) and \(n\), respectively, and then add them. This gives
\[\begin{aligned} &ma\cdot AA'+mb\cdot BB'+mc\cdot CC'+nd\cdot DD'+ne\cdot EE' \\ &=mp\cdot PP'+nq\cdot QQ', \end{aligned} \tag*{3)}\]
that is, the center of gravity of \(A\), \(B\), \(C\), \(D\), \(E\) with coefficients \(ma\), \(mb\), \(mc\), \(nd\), \(ne\) is also the center of gravity of \(P\) and \(Q\) with coefficients \(mp\) and \(nq\).

Let us suppose further that the point \(D\) of the second system is identical with the point \(A\) of the first, and hence that \(DD'\) is identical with \(AA'\). Then 3) reduces to
\[(ma+nd)AA'+mb\cdot BB'+mc\cdot CC'+ne\cdot EE'=mp\cdot PP'+nq\cdot QQ'\]
and if we now choose the ratio \(m:n\) so that
\[ma+nd=0,\]
that is, if we set
\[m:n=d:-a,\]
we have
\[bd\cdot BB'+cd\cdot CC'-ae\cdot EE'=dp\cdot PP'-aq\cdot QQ'.\]
So a point that two systems have in common can be eliminated from them.

\NFolio{MB1}{36}Likewise, if \(C\) were identical with \(Q\), eliminating this point would give
\[aq\cdot AA'+bq\cdot BB'+cd\cdot DD'+ce\cdot EE'=pq\cdot PP'\]
so that \(P\) would be the center of gravity of \(A\), \(B\), \(D\), \(E\) with coefficients \(aq\), \(bq\), \(cd\), \(ce\), and so on.

One sees without further explanation how what has been said here for just two systems can be extended to the combination of any number of systems and any sets of their points.

\ShortRule
\Head{\HeadMark{1.1-h159}{Chapter Two. The Barycentric Calculus}Chapter Two.\NL The Barycentric Calculus.}
\SecKey{1.1-s13}§ 13. In calculations like the ones we have just made (\Go{en-1.1-s11}{§§ 11} and \Go{en-1.1-s12}{12}), a small abbreviation suggests itself. The terms of all those equations are products of numerical coefficients by segments of parallel lines. One endpoint of each segment lies in the same plane, while the other endpoints are given points or points to be determined from them. Since it is only these last points that distinguish the segments, we can express the segments in the equations by the letters denoting these points alone, without fear of confusion. So if, for example, \(S\) is the center of gravity of \(A\), \(B\), \(C\) with coefficients \(a\), \(b\), \(-c\), and thus
\[a\cdot AA'+b\cdot BB'-c\cdot CC'=(a+b-c)\cdot SS'\]
we write instead
\[aA+bB-cC=(a+b-c)S.\]

And indeed there is no simpler way of representing in the signs of algebra the bare fact that \(S\) is the center of gravity of \(A\), \(B\), \(C\) with weights \(a\), \(b\), \(-c\), and that we are to imagine these weights combined at \(S\). But our formula is more than an abbreviated expression of this fact. If that were all, it would have only the form of an algebraic equation \NFolio{MB1}{37}without yet allowing algebraic operations to be carried out on it. When we let \(A\), \(B\), \(C\), \(\ldots\) stand for the corresponding segments in place of the points alone (a convention we need not think about as the calculation proceeds), the formula also expresses a main property of the center of gravity in the language of algebra. This allows it to be treated just like any other algebraic equation.

\SecKey{1.1-s14}§ 14. It is calculation with such abbreviated formulas that I have called the \Sp{barycentric} calculus, that is, the calculus derived from the notion of the center of gravity. It deals with actual numerical quantities and seemingly also with points alone, yet on the whole it does not differ from the ordinary way of calculating in algebra. For a clearer view, I think it helpful to gather the basic rules of the new calculus briefly in the following propositions, although they have already been sufficiently covered above.

\SecKey{1.1-s15}§ 15. 1) The objects of the barycentric calculus are points and their numerical coefficients. The former are denoted by capital letters of the alphabet, the latter by lowercase letters and are put before the former with their signs. For example, \(aA\), or \(+aA\) within an expression, means the point \(A\) with coefficient \(a\), and \(-bB\) means the point \(B\) with coefficient \(-b\). If the coefficient is unity, only its sign is put before the point, as in \(A\) or \(+A\), and \(-B\), that is, \(A\) with coefficient \(1\) and \(B\) with coefficient \(-1\).

2) To express that \(S\) is the center of gravity of the points \(A\), \(B\), \(C\), \(D\), \(\ldots\) with their respective coefficients \(a\), \(b\), \(c\), \(d\), \(\ldots\), we write
\[aA+bB+cC+dD+\ldots=(a+b+c+d+\ldots)S \tag*{I)}\]
so that on one side of the equality sign stand the points with their coefficients, and on the other the center of gravity with a coefficient equal to the algebraic sum of those coefficients.

3) To express that the points \(A\), \(B\), \(C\), \(\ldots\) with coefficients \(a\), \(b\), \(c\), \(\ldots\) have the same center of gravity as the points \(F\), \(G\), \(..\) with coefficients \(f\), \(g\), \(..\), provided that the sums of the coefficients of the \NFolio{MB1}{38}former points and the latter points satisfy \(a+b+c+\ldots=\) \(f+g+\ldots\), we use the equation
\[aA+bB+cC+\ldots=fF+gG+\ldots \tag*{II)}\]

If two systems have the same center of gravity but the sums of their originally given coefficients differ, we need only multiply each coefficient of each system by the sum of the coefficients of the other to make the sums equal and so express the identity of the centers of gravity by an equation.

4) The equation
\[aA+bB+cC+\ldots=0 \tag*{III)}\]
which can hold only if the sum of the coefficients also satisfies
\[a+b+c+\ldots=0,\]
indicates that the system of points \(A\), \(B\), \(C\), \(\ldots\) with coefficients \(a\), \(b\), \(c\), \(\ldots\) has no center of gravity.

5) All equations of the barycentric calculus have one of the three forms I), II), and III), and must retain these forms through all the transformations performed on them. The algebraic operations applicable to such equations are therefore limited to the following two.

\emph{a}) Add equal quantities to both sides of the equation or subtract equal quantities from both sides. The quantity added or subtracted must be a point or an aggregate of several points with their coefficients and cannot be a mere number.

\emph{b}) Multiply or divide both sides by the same quantity. The multiplier or divisor must be a mere number and cannot contain any points.

6) All equations falling under forms I), II), III) have this in common: they remain equations even after the letters denoting the points (or rather the corresponding segments of the parallels) are dropped. The theory developed in the preceding chapter explains why the sums of the coefficients on the two sides of the sign (\(=\)) are equal. If all we wished to represent by signs were that a certain point is the center of gravity of a given system or that two systems have the same center of gravity, there would plainly be no need to observe the requirement of equal sums of coefficients, and we would get somewhat \NFolio{MB1}{39}shorter formulas. Because this brevity is very convenient in several cases, we will then use the sign (\(\equiv\)) in place of (\(=\)) to distinguish such formulas from equations proper. Thus in place of equation I) we write the formula
\[aA+bB+cC+\ldots\equiv S\]
and in place of equation II), even when
\[a+b+c+..\]
is not
\[=f+g+\ldots,\]
the formula
\[aA+bB+cC+\ldots\equiv fF+gG+\ldots\]

\SecKey{1.1-s16}§ 16. To prove a theorem or solve a problem in geometry with the help of algebra, it is not enough to know algebra itself. First we must know how to put the geometrical conditions of the theorem or problem into algebraic formulas, and second we must be able to translate the result of a suitable calculation with these formulas back into the language of geometry. Now the propositions of the previous section have shown only the mechanism of the barycentric calculus, only the form of its equations and how to work with them. For although these equations are already both arithmetical and geometrical in character, since they always refer to a particular system of points, no direct use will be made of the geometrical meaning given to them above. It remains, then, to establish the propositions by which we can pass in geometrical investigations from the properties of a figure to the barycentric formulas and back again. In other words, we have yet to show how the formulas we have so often discussed can arise as equations of condition, and for which properties of a figure. But to present these propositions without interruption, we must first give the following preliminary remarks, which continue from \Go{en-1.1-s1}{§ 1}.

\ShortRule
\SecKey{1.1-s17}§ 17. A point moving along the perimeter of a triangle can go around it in either of two senses. Let us call one motion positive, for example from left to \NFolio{MB1}{40}right if we imagine ourselves inside the area of the triangle and looking down on it, and the other, from right to left, negative. Now let the triangle be expressed as usual by some arrangement of the three letters placed at its vertices. Let the expression denote the positive or negative value of the area of the triangle according as the motion of a point imagined to trace the perimeter in such a way that it meets the vertices in the order given by the expression is positive or negative under the convention just made. From this we draw the following conclusions.

\SecKey{1.1-s18}§ 18. \emph{a}) Let \(A\), \(B\), \(C\) denote the three vertices of a triangle. Then the expressions \(ABC\), \(BCA\), \(CAB\) for its area have the same value as one another and the opposite value to \(CBA\), \(BAC\), \(ACB\).

\emph{b}) Let \(B\), \(C\), \(D\) be three points on a straight line and \(A\) a fourth outside it. Just as we had by \Go{en-1.1-s1}{§ 1}
\[CD+DB+BC=0,\]
so by putting \(A\) at the beginning we have for the sum of the triangles
\[ACD+ADB+ABC=0\]
and we also have the proportion
\[ACD:ADB:ABC=CD:DB:BC.\]

\emph{c}) Let \(A\), \(B\), \(C\), \(D\) be any four points in a plane, no three of which lie on a straight line. Join them in pairs by straight lines and let \(Z\) be the intersection of the straight lines \(AB\) and \(CD\). (For at least one of the straight lines drawn through \(A\) and one of the three points \(B\), \(C\), \(D\) will always cut the straight line through the other two points. Let \(AB\) be that line here.) Then, because \(C\), \(D\), \(Z\) lie on a straight line,
\[\begin{aligned} ADZ+AZC+ACD&=0 \\ BDZ+BZC+BCD&=0, \end{aligned}\]
and because \(A\), \(B\), \(Z\) lie on a straight line,
\[\begin{aligned} CBZ+CZA+CAB&=0 \\ DBZ+DZA+DAB&=0. \end{aligned}\]

Add these four equations with signs \(-\), \(+\), \(-\), \(+\). Then all the expressions containing \(Z\) cancel, and we get
\[-ACD+BCD-CAB+DAB=0\]
\NFolio{MB1}{41}for which we can also substitute the symmetrical formulas
\[BCD-CDA+DAB-ABC=0 \tag*{I)}\]
or
\[DBC+DCA+DAB=ABC \tag*{II)}\]
and so on. Cf. \Go{en-1.1-s1}{§ 1}, I) and II).

\SecKey{1.1-s19}§ 19. A triangular pyramid is denoted by an arrangement of the four letters (\(A\), \(B\), \(C\), \(D\)) placed at its vertices, such as (\(BCAD\)). To use the order of the letters in the arrangement to express here too whether the volume of the pyramid is to be taken positively or negatively, and so to reach formulas as general as those for the triangle, imagine the eye at the vertex denoted by the first letter (\(B\)) in the arrangement, looking toward the triangle (\(CAD\)) denoted by the three remaining letters as its base. Now according as the order of these letters corresponds by the rule given in \Go{en-1.1-s17}{§ 17} to the positive or negative value of the area of the triangle, let the expression for the pyramid likewise represent the positive or negative value of its volume. (If we imagine the face \(ACD\) of the pyramid [\Go{en-fig-MB1_041.4}{Fig. 4}] in the plane of the paper and the vertex \(B\) in front of [behind] it, and take motion from left to right as positive as before, then \(BCAD\) expresses the positive [negative] value of the pyramid.) This gives the following propositions.

\Figs{\OneFig{MB1_041.4}{4}}
\SecKey{1.1-s20}\NFolio{MB1}{42}§ 20. \emph{a}) Let \(A\), \(B\), \(C\), \(D\) denote the four vertices of a triangular pyramid. If we relate each of the 24 permutations of these 4 letters to the pyramid in the way described, we get the following two columns.
\[\begin{array}{cc} ABCD & ABDC \\ ACDB & ACBD \\ ADBC & ADCB \\ BADC & BACD \\ BCAD & BCDA \\ BDCA & BDAC \\ CABD & CADB \\ CBDA & CBAD \\ CDAB & CDBA \\ DACB & DABC \\ DBAC & DBCA \\ DCBA & DCAB \end{array}\]
The expressions in each column have the same value as one another and the opposite value to the expressions in the other column.

\Sp{Note}. If we look at these 24 expressions a little more carefully, we soon see that any two of them in which two letters of one have exchanged places in the other are opposite to each other, for example \(ABCD\) and \(BACD\), \(ADCB\) and \(ABCD\), \(BDCA\) and \(ADCB\). Thus to see how any two of these expressions are related, take one and keep exchanging the places of two letters until the other appears. If the number of these operations is even, the expressions have the same sign. If it is odd, they have different signs.

Take, for instance, \(BADC\) and \(DBAC\). Starting with \(\pm BADC\) we get 1) \(\mp DABC\) and 2) \(\pm DBAC\).

Let \(ABCD\) and \(BCDA\) be compared. Starting with \(\pm ABCD\) we get 1) \(\mp BACD\), 2) \(\pm BCAD\), and 3) \(\mp BCDA\).

\emph{b}) If \(C\), \(D\), \(E\) are three points on a straight line, \(B\) a fourth point outside it, and \(A\) a fifth point outside the plane through \(B\), \(C\), \(D\), \(E\), then by \Go{en-1.1-s18}{§ 18}, \emph{b}, we had
\[BDE+BEC+BCD=0\]
and likewise, by putting the letter \(A\) first, we have for the sum of the pyramids
\[ABDE+ABEC+ABCD=0\]
and for their ratios
\[\begin{aligned} &ABDE:ABEC:ABCD=BDE:BEC:BCD \\ &=ADE:AEC:ACD=DE:EC:CD. \end{aligned}\]

\NFolio{MB1}{43}\emph{c}) If \(B\), \(C\), \(D\), \(E\) are any four points of a plane and \(A\) is a fifth point outside it, then by \Go{en-1.1-s18}{§ 18}, \emph{c}, we had
\[CDE-DEB+EBC-BCD=0\]
and likewise, by putting \(A\) first, we have for the sum of the pyramids
\[ACDE-ADEB+AEBC-ABCD=0\]
and for their ratios
\[ACDE:ADEB:AEBC:ABCD=CDE:DEB:EBC:BCD.\]

\emph{d}) Let \(A\), \(B\), \(C\), \(D\), \(E\) be any five points in space, no four of which lie in a plane. Let the straight line \(DE\) cut the plane \(ABC\) at the point \(Z\). (For at least one of the straight lines drawn through \(E\) and one of the four points \(A\), \(B\), \(C\), \(D\) will always cut the plane through the other three points. Let \(DE\) be that line here.) First, since the points \(D\), \(E\), \(Z\) thus lie on a straight line, we have
\[\begin{aligned} BCEZ+BCZD+BCDE&=0 \\ CAEZ+CAZD+CADE&=0 \\ ABEZ+ABZD+ABDE&=0. \end{aligned}\]
Second, since the points \(A\), \(B\), \(C\), \(Z\) lie in a plane, we have
\[\begin{aligned} DBCZ-DCZA+DZAB-DABC&=0 \\ -EBCZ+ECZA-EZAB+EABC&=0. \end{aligned}\]
Now add these five equations. Since
\[BCEZ=EBCZ,\quad BCZD=-DBCZ\]
and so on, all the terms containing \(Z\) drop out, and we get
\[BCDE+CADE+ABDE-DABC+EABC=0\]
or, more symmetrically,
\[BCDE+CDEA+DEAB+EABC+ABCD=0 \tag*{I)}\]
or
\[EBCD-ECDA+EDAB-EABC=ABCD \tag*{II)}\]
and so on, however the five points are placed in space. Cf. formulas I) and II) in \Go{en-1.1-s1}{§§ 1} and \Go{en-1.1-s18}{18}.

\NFolio{MB1}{44}\Head{\HeadMark{1.1-h188}{Theorems for Applying the Barycentric Calculus}Theorems for Applying the Barycentric Calculus.}
\SecKey{1.1-s21}§ 21. \Sp{Theorem}. If
\[aA+bB\equiv C\]
then \(C\) lies on a straight line with \(A\) and \(B\), and we have the proportion
\[a:b=BC:CA.\]

\Sp{Proof}. By \Go{en-1.1-s2}{§§ 2} and \Go{en-1.1-s3}{3}, the center of gravity \(C\) of two points \(A\) and \(B\) lies on a straight line with the points themselves and is found precisely by dividing the line \(BA\) at \(C\) in the ratio \(a:b\) of the coefficients.

\SecKey{1.1-s22}§ 22. \Sp{Additions}. \emph{a}) If
\[aA+bB\equiv C\text{ and }a'A+b'B\equiv C\]
then the ratios satisfy
\[a:b=a':b'.\]

\emph{b}) Since the line \(BA\) can be divided in a given ratio \(a:b\) at only one point \(C\), the converse also holds. So every point \(C\) of a straight line can always be considered the center of gravity of any two other points \(A\) and \(B\) lying on it, whose coefficients stand in the ratio \(BC:CA\) given by the relative positions of the points, and in no other.

To be sure, any given point \(P\) on a straight line can also be considered the center of gravity of three or more points \(A\), \(B\), \(C\), \(\ldots\) on the same line. But the ratios between the coefficients of the points are then no longer determinate. For let \(P\), when referred to \(A\) and \(B\), be
\[\equiv aA+bB\]
and, when referred to \(B\) and \(C\), be
\[\equiv bB+cC.\]
Then we also have
\[P\equiv aA+bB+m(bB+cC)\equiv aA+(1+m)bB+mcC\]
where \(m\) can be any number at all. Similar remarks hold again in the following \Go{en-1.1-s24}{§§ 24}, \emph{b}, and \Go{en-1.1-s26}{26}, \emph{b}.

\emph{c}) From
\[aA+bB=(a+b)C\]
\NFolio{MB1}{45}we get
\[aA+bB-(a+b)C=0\]
and if we set \(-(a+b)=c\), we get
\[aA+bB+cC=0,\quad bB+cC\equiv A\]
and from this, just as before,
\[b:c=CA:AB.\]
Our theorem can therefore be expressed more symmetrically as follows.

If
\[aA+bB+cC=0\]
then \(A\), \(B\), \(C\) lie on a straight line, and the ratios are
\[a:b:c=BC:CA:AB.\]
The converse of this theorem also holds.

\SecKey{1.1-s23}§ 23. \Sp{Theorem}. If
\[aA+bB+cC\equiv D\]
and \(A\), \(B\), \(C\) do not lie on a straight line, then \(D\) lies in a plane with \(A\), \(B\), \(C\) (\Go{en-1.1-s4}{§§ 4} and \Go{en-1.1-s5}{5}), and the ratios are
\[a:b:c=\text{ the triangles }DBC:DCA:DAB.\]

\Sp{Proof}. Of the three sums formed by taking the three coefficients \(a\), \(b\), \(c\) two at a time, there is always at least one whose value is not \(=0\). Let \(a+b\) be this sum, and set
\[aA+bB=(a+b)Z \tag*{I)}\]
Then
\[D\equiv(a+b)Z+cC. \tag*{II)}\]

By II) the points \(C\), \(D\), \(Z\) now lie on a straight line (\Go{en-1.1-s21}{§ 21}), and the ratios are
\[\EqKey{en-eq-198-1}a+b:c=CD:DZ=BCD:BDZ=ACD:ADZ\text{ (§. 18, \emph{b}),} \tag*{1)}\]
hence
\[\EqKey{en-eq-198-2}DBZ:DZA=DBC:DCA\text{ (§. 18, \emph{a}).} \tag*{2)}\]

By I), however, \(Z\) also lies on the straight line \(AB\), and the ratios are
\[\EqKey{en-eq-199-3}a:b=BZ:ZA=DBZ:DZA \tag*{3)}\]
hence by \Go{en-eq-198-2}{2)}
\[\EqKey{en-eq-199-4}a:b=DBC:DCA. \tag*{4)}\]

Further, from \Go{en-eq-199-3}{3)} we get
\[b:a+b=DZA:DBZ+DZA=ADZ:DBA\text{ (§. 18, \emph{b}),}\]
\NFolio{MB1}{46}hence in conjunction with \Go{en-eq-198-1}{1)} we get
\[b:c=ACD:DBA=DCA:DAB\]
and from this together with \Go{en-eq-199-4}{4)} we get the proportion stated in the theorem.

\SecKey{1.1-s24}§ 24. \Sp{Additions}. \emph{a}) If \(A\), \(B\), \(C\) do not lie on a straight line and
\[aA+bB+cC\equiv D,\quad a'A+b'B+c'C\equiv D,\]
then the ratios satisfy
\[a:b:c=a':b':c'.\]

\emph{b}) Every point \(D\) in a plane can be considered the center of gravity of any three other points \(A\), \(B\), \(C\) of the plane that do not lie on a straight line, with coefficients in determinate ratios to one another.

For let \(Z\) be the intersection of the lines \(AB\) and \(CD\) (\Go{en-1.1-s18}{§ 18}, \emph{c}). Since it lies on a straight line with \(A\) and \(B\), and also with \(C\) and \(D\), we can set it (\Go{en-1.1-s22}{§ 22}, \emph{b})
\[\equiv\alpha A+\beta B\text{ and }\equiv\gamma C+\delta D\]
where \(\alpha:\beta\) and \(\gamma:\delta\) are determinate ratios.

If we choose the numbers in these ratios \(\alpha:\beta\) and \(\gamma:\delta\) so that \(\alpha+\beta=\gamma+\delta\) (\Go{en-1.1-s15}{§ 15}, 3), as we always can, then \(\beta:\gamma\) also becomes a determinate ratio, and we get
\[\alpha A+\beta B=\gamma C+\delta D\]
and hence
\[D\equiv\alpha A+\beta B-\gamma C.\]

Moreover, by the theorem, \(\alpha\), \(\beta\), \(-\gamma\) can stand in no other ratios than those of the triangles \(DBC\), \(DCA\), \(DAB\).

\emph{c}) Set
\[a+b+c=-d\]
in the formula of the theorem. Then
\[aA+bB+cC=-dD,\quad aA+bB+cC+dD=0,\quad bB+cC+dD\equiv A\]
and the ratios are
\[b:c:d=ACD:ADB:ABC.\]
To combine this proportion with the one above, write it as follows (\Go{en-1.1-s18}{§ 18}, \emph{a}).
\[\begin{aligned} a:b:c&=BCD:-CDA:DAB \\ b:c:d&=-CDA:DAB:-ABC. \end{aligned}\]
This gives the following still more symmetrical theorem. If
\[aA+bB+cC+dD=0\]
\NFolio{MB1}{47}then \(A\), \(B\), \(C\), \(D\) lie in a plane and the ratios are
\[a:b:c:d=BCD:-CDA:DAB:-ABC.\]
Cf. \Go{en-1.1-s18}{§ 18}, \emph{c}. By the preceding addition, the converse of this theorem also holds.

\emph{d}) If
\[aA+bB+cC+dD=0\]
and the intersections of \(BC\) and \(AD\), \(AC\) and \(BD\), \(AB\) and \(CD\) are called \(E\), \(F\), \(G\), respectively, then
\[\begin{aligned} E&\equiv bB+cC\equiv aA+dD, \\ F&\equiv aA+cC\equiv bB+dD, \\ G&\equiv aA+bB\equiv cC+dD. \end{aligned}\]

\SecKey{1.1-s25}§ 25. \Sp{Theorem}. If
\[aA+bB+cC+dD\equiv E\]
and \(A\), \(B\), \(C\), \(D\) do not lie in a plane, then the ratios are
\[a:b:c:d=\text{ the pyramids }BCDE:CDEA:DEAB:EABC.\]

\Sp{Proof}. From the four coefficients \(a\), \(b\), \(c\), \(d\), taken three at a time, four sums can be formed, and there is always at least one whose value is not \(=0\). Let \(a+b+c\) be that sum, and set
\[aA+bB+cC=(a+b+c)Z \tag*{I)}\]
Then
\[(a+b+c)Z+dD\equiv E. \tag*{II)}\]

By II) \(Z\), \(D\), \(E\) now lie on a straight line, and the ratios are
\[\EqKey{en-eq-210-1}\begin{aligned} a+b+c:d&=DE:EZ=BCDE:BCEZ \\ &=CADE:CAEZ=ABDE:ABEZ \end{aligned} \tag*{1)}\]
(\Go{en-1.1-s20}{§ 20}, \emph{b}), hence
\[\EqKey{en-eq-210-2}EZBC:EZCA:EZAB=BCDE:CDEA:DEAB. \tag*{2)}\]

Next, by I), \(Z\) also lies in the plane \(ABC\) (\Go{en-1.1-s23}{§ 23}), and the ratios are
\[\EqKey{en-eq-211-3}a:b:c=ZBC:ZCA:ZAB=EZBC:EZCA:EZAB \tag*{3)}\]
(\Go{en-1.1-s20}{§ 20}, \emph{c}), hence by \Go{en-eq-210-2}{2)}
\[\EqKey{en-eq-211-4}a:b:c=BCDE:CDEA:DEAB. \tag*{4)}\]

Further, from \Go{en-eq-211-3}{3)} we find
\[c:a+b+c=ZAB:ABC\text{ (§. 18, \emph{c}. II) }=EZAB:EABC\]
and from this together with \Go{en-eq-210-1}{1)},
\[c:d=DEAB:EABC\]
\NFolio{MB1}{48}from which together with \Go{en-eq-211-4}{4)} we get the proportion stated in the theorem.

\SecKey{1.1-s26}§ 26. \Sp{Additions}. \emph{a}) If \(A\), \(B\), \(C\), \(D\) do not lie in a plane and
\[aA+bB+cC+dD\equiv E,\quad a'A+b'B+c'C+d'D\equiv E,\]
then the ratios satisfy
\[a:b:c:d=a':b':c':d'.\]

\emph{b}) Every point \(E\) in space can be taken as the center of gravity of any four other points \(A\), \(B\), \(C\), \(D\) that do not lie in a plane, with coefficients in determinate ratios to one another. For let the straight line \(DE\) cut the plane \(ABC\) at the point \(Z\) (\Go{en-1.1-s20}{§ 20}, \emph{d}). Then by \Go{en-1.1-s22}{§ 22}, \emph{b}, \Go{en-1.1-s24}{§ 24}, \emph{b}, and \Go{en-1.1-s15}{§ 15}, 3, we can set
\[Z\equiv\delta D+\varepsilon E=\alpha A+\beta B+\gamma C.\]
This gives
\[E\equiv\alpha A+\beta B+\gamma C-\delta D.\]
But by the theorem \(\alpha\), \(\beta\), \(\gamma\), \(-\delta\) can stand in no other ratios than those of the pyramids \(BCDE\), \(\ldots\), \(EABC\).

\emph{c}) Set
\[a+b+c+d=-e.\]
By the same reasoning as in \Go{en-1.1-s22}{§ 22}, \emph{c}, for three points on a straight line and in \Go{en-1.1-s24}{§ 24}, \emph{c}, for four points in a plane, we get the following theorem.

If
\[aA+bB+cC+dD+eE=0\]
then the five points \(A\), \(B\), \(C\), \(D\), \(E\) lie in space in such a way that
\[BCDE:CDEA:DEAB:EABC:ABCD=a:b:c:d:e.\]
Cf. \Go{en-1.1-s20}{§ 20}, \emph{d}. The converse of this theorem also holds.

\emph{d}) If
\[aA+bB+cC+dD+eE=0\]
and we denote the intersections of the straight lines and planes \(AB\) and \(CDE\), \(AC\) and \(BDE\), etc., by \(F\), \(G\), etc., respectively, we get
\[\begin{aligned} F&\equiv aA+bB\equiv cC+dD+eE \\ G&\equiv aA+cC\equiv bB+dD+eE,\text{ etc.} \end{aligned}\]

\SecKey{1.1-s27}§ 27. The theorems (\Go{en-1.1-s22}{§ 22}, \emph{c}, \Go{en-1.1-s24}{§ 24}, \emph{c}) that if
\[aA+bB+cC=0\]
then \(A\), \(B\), \(C\) lie on a straight line, and if
\[aA+bB+cC+dD=0\]
\NFolio{MB1}{49}then \(A\), \(B\), \(C\), \(D\) lie in a plane, plainly hold only on the assumption that the coefficients, taken individually, are not all \(=0\). For otherwise any three points, even ones that do not lie on a straight line, would satisfy the first equation, and any four points, even ones that do not lie in a plane, would satisfy the second. So if we know conversely that \(A\), \(B\), \(C\) do not lie on a straight line, and nevertheless require
\[aA+bB+cC=0,\]
we must conclude that
\[a=b=c=0.\]
This can also be shown directly, as follows.

In the equation
\[aA+bB+cC=0\]
set \(a=g-h\) and \(b=h-f\), and therefore \(c=f-g\). It becomes
\[(g-h)A+(h-f)B+(f-g)C=0\]
and hence
\[gA+hB+fC=hA+fB+gC.\]
Now if \(A\), \(B\), \(C\) do not lie on a straight line, then
\[gA+hB+fC\text{ and }hA+fB+gC\]
express one and the same point of the plane \(ABC\), and we have the proportion (\Go{en-1.1-s24}{§ 24}, \emph{a})
\[g:h:f=h:f:g\]
from which \(f=g=h\) follows. Therefore \(a=b=c=0\).

In a similar way we prove that if
\[aA+bB+cC+dD=0\]
and \(A\), \(B\), \(C\), \(D\) do not lie in a plane, then each of the four coefficients \(a\), \(b\), \(c\), \(d\) must individually be \(=0\).

If, further,
\[aA+bB+cC+dD=0\]
and \(A\), \(B\), \(C\) lie on a straight line while \(D\) lies outside it, then we must have \(d=0\), since otherwise
\[D\equiv aA+bB+cC\]
would also be a point of the straight line \(ABC\).

Finally, if
\[aA+bB+cC+dD+eE=0\]
and \(A\), \(B\), \(C\), \(D\) lie in a plane while \(E\) lies outside it, then for much the same reason we get \(e=0\).

\ShortRule
\NFolio{MB1}{50}\Head{\HeadMark{1.1-h224}{Chapter Three. A New Method for Determining the Positions of Points}Chapter Three.\NL A New Method for Determining the Positions of Points.}
\SecKey{1.1-s28}§ 28. To determine the position of points, whether on a given straight line, in a given plane, or in space in general, we need two kinds of elements. The first stay the same for all the points, as, for example, the axes of an ordinary coordinate system. The other elements, which are called coordinates in the most general sense, depend on the different positions of the points relative to the first elements and therefore vary from one point to another.

The method of determining points that we are now to explain consists essentially in taking certain points, which I will call \Sp{fundamental points}, as the fixed elements, and thinking of the point to be determined as their center of gravity. The variable elements, or coordinates, are therefore the ratios that must hold between the coefficients of the fundamental points for the point to be determined to be the center of gravity of these points.

For a method of determination to be complete, any possible values given for the coordinates must always correspond to one and no more than one particular point. Conversely, for any given point, each coordinate must always have just one possible value. Now every given system of points and their coefficients always has one and no more than one center of gravity (\Go{en-1.1-s8}{§ 8}), so the first of these requirements will always be met. How the second requirement is also met, and how every given point can be considered the center of gravity of the fundamental points with coefficients that can be determined in only one way, follows directly from the results of \Go{en-1.1-s22}{§ 22}, \emph{b}, \Go{en-1.1-s24}{§ 24}, \emph{b}, and \Go{en-1.1-s26}{§ 26}, \emph{b}, as we will see in more detail at once.

\NFolio{MB1}{51}\Head{\HeadMark{1.1-h228}{Determining a Point on a Straight Line}Determining a Point on a Straight Line.}
\SecKey{1.1-s29}§ 29. Take any two points \(A\) and \(B\) of the straight line as \Sp{fundamental points}. If we set
\[pA+qB\equiv P,\]
then for each given value of the ratio \(p:q\) a point \(P\) on the straight line is determined, and conversely with each point \(P\) on the straight line the ratio
\[p:q=BP:PA\]
is also given (\Go{en-1.1-s22}{§ 22}, \emph{b}). So let \(pA+qB\) be called \Sp{the expression} for the point \(P\).

\SecKey{1.1-s30}§ 30. The fundamental points \(A\) and \(B\) divide the straight line into three parts. The part between \(A\) and \(B\) is finite, and the other two are infinite. Now if \(p\) and \(q\) have the same sign, \(P\) lies in the finite part. If in addition \(p\) and \(q\) are equal, then \(P\) is the midpoint of \(AB\), and so its expression is \(A+B\). If the coefficient of one fundamental point \(=0\), then \(P\) coincides with the other fundamental point itself. If \(p\) and \(q\) have different signs, \(P\) lies in the infinite part on the side of \(A\) or in that on the side of \(B\), according as \(p\) or \(q\) is the coefficient that is greater in absolute value (\Go{en-1.1-s3}{§ 3}, \emph{b}). For \(p=-q\), \(P\) is a point at infinity on the line, and its expression is therefore \(A-B\) or \(B-A\) (\Go{en-1.1-s9}{§ 9}).

\ShortRule
\Head{\HeadMark{1.1-h232}{Determining a Point in a Plane}Determining a Point in a Plane.}
\SecKey{1.1-s31}§ 31. Take as \Sp{fundamental points} any three points \(A\), \(B\), \(C\) of the plane that do not lie on a straight line. The three straight lines \(BC\), \(CA\), \(AB\) that join them are called \Sp{fundamental lines}, and the triangle \(ABC\) bounded by them is called the \Sp{fundamental triangle}. Now if we set
\[pA+qB+rC\equiv P\]
then to any given values of the two ratios contained in \(p:q:r\) there corresponds a particular point \(P\) in the plane. Conversely, if any point \(P\) of the plane is given, the values of the ratios \(p:q:r\) can always be determined unambiguously from it (\Go{en-1.1-s24}{§ 24}, \emph{b}).

\NFolio{MB1}{52}Again, let \(pA+qB+rC\) be called the \Sp{expression} for the point \(P\).

By \Go{en-1.1-s23}{§ 23}, the ratios to one another of the three triangles \(PBC\), \(PCA\), \(PAB\) that \(P\) forms with the fundamental points can also be taken as coordinates here.

\SecKey{1.1-s32}§ 32. The three fundamental lines divide the plane into seven parts, one of which is the fundamental triangle itself, while the other six are infinite areas. Following \Go{en-fig-MB1_052.5}{Fig. 5} alongside, we denote the seven parts by \(\overline{ABC}\), \(\overline{BC}\), \(\overline{CA}\), \(\overline{AB}\), \(\overline{A}\), \(\overline{B}\), \(\overline{C}\). We will now try to determine the relations that hold between the coefficients of \(A\), \(B\), \(C\) according as \(P\) lies in one or another of these parts.

\Figs{\OneFig{MB1_052.5}{5}}
For this purpose let
\[qB+rC\equiv X.\]
Then
\[pA+(q+r)X\equiv P\]
and \(X\) is the intersection of the lines \(BC\) and \(AP\) (\Go{en-1.1-s23}{§ 23}).

Now suppose \(q\) and \(r\) have the same sign. Then (\Go{en-1.1-s30}{§ 30}) \(X\) lies between \(B\) and \(C\), and the line \(APX\) passes through the regions \(\overline{A}\), \(\overline{ABC}\), \(\overline{BC}\). The part outside \(AX\) on the side of \(A\) passes through the first, the segment \(AX\) itself through the second, and the part outside \(AX\) on the side of \(X\) through the third.

Now since
\[P\equiv pA+(q+r)X\]
the point \(P\) falls in the first of these parts, thus in the region \(\overline{A}\), if \(p\) is greater in absolute value than the sum \(q+r\) and is opposite in sign to it. It falls in the second part, and hence in \(\overline{ABC}\), if \(p\) has the same sign as \(q+r\), that is, if \(p\), \(q\), and \(r\) have the same sign. \NFolio{MB1}{53}It falls in the third part, or in \(\overline{BC}\), if \(q+r\) is greater in absolute value than \(p\) and is opposite in sign to it.

Accordingly, \(P\) lies
\[\text{in }\overline{ABC},\text{ when }p, q, r\text{ have the same sign,} \tag*{I)}\]
\[\left\{\begin{aligned} &\text{in }\overline{BC},\text{ when }q+r>p\text{ and likewise} \\ &\text{in }\overline{CA},\text{ when }r+p>q \\ &\text{in }\overline{AB},\text{ when }p+q>r \end{aligned}\right. \tag*{II)}\]
\[\left\{\begin{aligned} &\text{in }\overline{A},\text{ when }p>q+r\text{ and likewise} \\ &\text{in }\overline{B},\text{ when }q>r+p \\ &\text{in }\overline{C},\text{ when }r>p+q \end{aligned}\right. \tag*{III)}\]
with the necessary observation that the two coefficients on one side of the sign (\(>\)) always have the same sign as each other and the opposite sign to the coefficient on the other side.

In the special case when the coefficient of one fundamental point \(=0\), \(P\) lies on the fundamental line joining the other two fundamental points. If the coefficients of two fundamental points are each \(=0\), then \(P\) is the third fundamental point itself.

Finally, if the sum of the three coefficients \(=0\), so that two of them, say \(q\) and \(r\), have the same sign and their sum equals the negative of the third \(p\), then \(P\) is a point at infinity in a direction extending through the regions \(\overline{BC}\) and \(\overline{A}\). The direction is determined by the three parallel lines through \(A\) and the point \(qB+rC\), through \(B\) and \(rC-(q+r)A\), and through \(C\) and \(-(q+r)A+qB\) (\Go{en-1.1-s9}{§ 9}). It remains undetermined, however, at least in general, whether \(P\) lies in \(\overline{BC}\) or \(\overline{A}\).

Since this exhausts all possible cases, the converses of these propositions also hold.

\Sp{Addition}. Set
\[p+q+r=-s\]
and for the sake of symmetry write \(D\) for \(P\). We get
\[pA+qB+rC+sD=0.\]

Since
\[p+q+r+s=0\]
either three of these four coefficients, for example \(p\), \(q\), \(r\), have the same sign and the fourth, \(s\), has the opposite sign, or two \NFolio{MB1}{54}of them, for example \(p\) and \(q\), are positive and the other two, \(r\) and \(s\), are negative. In the first case \(D\) lies inside the triangle \(ABC\). In the latter case, set
\[pA+qB=-rC-sD\equiv Z.\]
Then \(Z\) is the intersection of the straight lines \(AB\) and \(CD\) and, because \(p\) has the same sign as \(q\) and \(r\) the same as \(s\), it falls between the endpoints of both straight lines. Consequently each of the four points \(A\), \(B\), \(C\), \(D\) lies outside the triangle formed by the other three.

\emph{Thus in general there are two possible cases for the relative positions of four points in a plane. Either one of the four points lies inside the triangle formed by the other three, or each lies outside it. In the latter case the four points can be paired in three ways (\(AB\), \(CD\); \(AC\), \(BD\); \(AD\), \(BC\)), one of which is distinguished from the other two in that the two straight lines determined by the pairs intersect between the points determining them, whereas for the other two pairings the point of intersection always falls outside.}

\ShortRule
\Head{\HeadMark{1.1-h249}{Determining a Point in Space}Determining a Point in Space.}
\SecKey{1.1-s33}§ 33. This requires four \Sp{fundamental points} \(A\), \(B\), \(C\), \(D\) that do not lie in a plane. The six straight lines \(AB\), \(AC\), \(AD\), \(BC\), \(BD\), \(CD\) joining them in pairs are called \Sp{fundamental lines}. The four planes \(BCD\), \(CDA\), \(DAB\), \(ABC\) joining them in threes are called \Sp{fundamental planes}, and the pyramid \(ABCD\) bounded by these four planes is called the \Sp{fundamental pyramid}.

The \Sp{expression} for a point \(P\) in space then has the form
\[pA+qB+rC+sD.\]
For any given values of the ratios of the coefficients \(p\), \(q\), \(r\), \(s\) always determine the point \(P\) unambiguously. Conversely, if \(P\) is given, these ratios also always have determinate values without ambiguity. In fact, the coefficients must be in the same ratios as the pyramids \(PBCD\), \(-PCDA\), \(PDAB\), \(-PABC\) (\Go{en-1.1-s26}{§ 26}, \emph{b}). The ratios of the latter to one another can therefore also be taken as the coordinates of \(P\) in this method.

\SecKey{1.1-s34}\NFolio{MB1}{55}§ 34. The four fundamental planes, imagined to extend to infinity, bound a triangular pyramid and divide the rest of infinite space into fourteen parts. Four of these are infinite pyramids, each having as its vertex one of the four vertices of the fundamental pyramid, and as its edges the extensions of the edges through that vertex. Let their designations, taken from the vertices they meet, be \(\overline{\overline{A}}\), \(\overline{\overline{B}}\), \(\overline{\overline{C}}\), \(\overline{\overline{D}}\). Four other regions are also infinite pyramids, but truncated, one over each side face of the pyramid. They are denoted by \(\overline{\overline{BCD}}\), \(\overline{\overline{CDA}}\), \(\overline{\overline{DAB}}\), \(\overline{\overline{ABC}}\) after the side faces they lie over. The six remaining infinite regions might be called four-sided pyramids. Their four sides, however, meet at two vertices of the fundamental pyramid instead of at one, so that each region shares with the fundamental pyramid the edge between these two vertices and is bounded by the four sides of the fundamental pyramid that meet at these vertices, extended beyond the vertices. We will denote these regions by \(\overline{\overline{AB}}\), \(\overline{\overline{AC}}\), \(\overline{\overline{AD}}\), \(\overline{\overline{BC}}\), \(\overline{\overline{BD}}\), \(\overline{\overline{CD}}\) after the pairs of vertices they have in common with the fundamental pyramid, and the fundamental pyramid itself, finally, by \(\overline{\overline{ABCD}}\).

To see the relative positions of the infinite regions easily, imagine a sphere drawn about some point of the pyramid with an infinitely large radius. Then each of the four fundamental planes will cut the spherical surface in a great circle, and these four circles will divide the spherical surface into fourteen parts corresponding to the same number of infinite regions. \Go{en-fig-MB1_056.6}{Fig. 6} gives a stereographic drawing of this spherical surface in relation to the pyramid in \Go{en-fig-MB1_041.4}{Fig. 4}. The middle circle represents the plane \(BCD\) and the lower one the plane \(CDA\). Of the two upper circles, the one on the right represents the plane \(DAB\) and the one on the left the plane \(ABC\).

We are now to show, just as in \Go{en-1.1-s30}{§§ 30} and \Go{en-1.1-s32}{32}, how the relations among the coefficients \(p\), \(q\), \(r\), \(s\) determine the part of space in which the point
\[P\equiv pA+qB+rC+sD\]
lies.

First let \(q\), \(r\), \(s\) have the same sign, and let
\[qB+rC+sD\equiv X\]
so that
\[pA+(q+r+s)X\equiv P.\]
\NFolio{MB1}{56}Then \(X\) is the intersection of the straight line \(AP\) with the plane \(BCD\) (\Go{en-1.1-s25}{§ 25}) and lies inside the triangle \(BCD\) (\Go{en-1.1-s32}{§ 32}), and the straight line \(AP\) passes through the regions \(\overline{\overline{A}}\), \(\overline{\overline{ABCD}}\), \(\overline{\overline{BCD}}\). Just as in \Go{en-1.1-s32}{§ 32}, we can now prove here too that the point \(P\) lies
\[\text{in }\overline{\overline{ABCD}},\text{ when }p, q, r, s\text{ have the same sign;} \tag*{I)}\]
\[\left\{\begin{aligned} &\text{in }\overline{\overline{BCD}},\text{ when }q+r+s>p,\text{ and likewise} \\ &\text{in }\overline{\overline{CDA}},\text{ when }r+s+p>q \\ &\text{u. s. w.,} \end{aligned}\right. \tag*{II)}\]
\[\left\{\begin{aligned} &\text{in }\overline{\overline{A}},\text{ when }p>q+r+s,\text{ and likewise} \\ &\text{in }\overline{\overline{B}},\text{ when }q>r+s+p \\ &\text{u. s. w.,} \end{aligned}\right. \tag*{III)}\]
with the observation about signs made in \Go{en-1.1-s32}{§ 32} again applying to formulas II) and III).

\Figs{\OneFig{MB1_056.6}{6}}
Next let \(p\) and \(q\) be positive and \(r\) and \(s\) negative, or conversely, and let \(p+q>r+s\) in absolute value. Set
\[pA+qB\equiv M\text{ and }rC+sD\equiv N\]
so that
\[(p+q)M+(r+s)N\equiv P.\]
Then \(M\) lies on the fundamental line \(AB\) between \(A\) and \(B\), and \(N\) on the fundamental line \(CD\) between \(C\) and \(D\). As one readily sees, the part of the straight line \(MN\) between \(M\) and \NFolio{MB1}{57}\(N\) thus lies within the fundamental pyramid itself, the part beyond \(M\) in the region \(\overline{\overline{AB}}\), and the part beyond \(N\) in the region \(\overline{\overline{CD}}\). Now since \(p+q\) and \(r+s\) have opposite signs and \(p+q>r+s\) in absolute value, \(P\) lies on the straight line \(MN\), in the part of it extending beyond \(M\), that is, in the region \(\overline{\overline{AB}}\). Thus \(P\) lies
\[\left\{\begin{aligned} &\text{in }\overline{\overline{AB}},\text{ when }p+q>r+s,\text{ and likewise} \\ &\text{in }\overline{\overline{AC}},\text{ when }p+r>q+s \\ &\text{etc.} \end{aligned}\right. \tag*{IV)}\]
with the same qualification about signs as before.

In the special case when one of the four coefficients vanishes, for example \(p=0\), \(P\) falls in the fundamental plane \(BCD\). If two coefficients vanish at once, for example \(p\) and \(q=0\), \(P\) lies on the fundamental line \(CD\), and if three coefficients vanish, for example \(p\), \(q\), and \(r=0\), then \(P\) coincides with the fundamental point \(D\).

Finally, suppose the coefficients are not each \(=0\) but their sum \(=0\), so that either three coefficients, for example \(q\), \(r\), \(s\), have the same sign, opposite to that of the fourth, \(p\), and disregarding the signs we have
\[q+r+s=p\]
or two coefficients, for example \(p\), \(q\), are positive, the other two \(r\), \(s\) are negative, and in absolute value we have
\[p+q=r+s.\]
Then \(P\) lies at infinity relative to the fundamental pyramid. The direction in which it lies is determined in the first case by parallels to the straight line drawn through the points \(A\) and \(qB+rC+sD\), and in the second by parallels to the straight line through the points \(pA+qB\) and \(rC+sD\). In the first case it therefore lies in the region \(\overline{\overline{A}}\) or \(\overline{\overline{BCD}}\), and in the second in the region \(\overline{\overline{AB}}\) or \(\overline{\overline{CD}}\).

The converses of all the propositions of this section also hold. Cf. \Go{en-1.1-s32}{§ 32}.

\Sp{Addition}. Set
\[p+q+r+s=-t\]
and we get
\[pA+qB+rC+sD+tE=0\]
if for symmetry we also write \(E\) for \(P\). Now since
\[p+q+r+s+t=0\]
either four of these five coefficients, say \(p\), \(q\), \(r\), \(s\), have the same sign and the fifth, \(t\), has the opposite sign, or three \NFolio{MB1}{58}coefficients, say \(p\), \(q\), \(r\), have the same sign and the other two, \(s\), \(t\), have the opposite sign. It follows that \emph{for the relative positions of five points in space}, as in the addition to \Go{en-1.1-s32}{§ 32}, \emph{there are in general two cases. In the first, one point, \(E\), lies inside the pyramid whose vertices are the other four, \(A\), \(B\), \(C\), \(D\).} In the second case set
\[pA+qB+rC=-(sD+tE)\equiv F.\]
Then \(F\) is the intersection of the plane \(ABC\) with the straight line \(DE\) and lies both inside the triangle \(ABC\) and between the points \(D\) and \(E\). As one readily sees, \emph{in the second case each point thus lies outside the pyramid formed by the other four. At the same time, one of the ten straight lines joining the five points in pairs is distinguished from the others in that its intersection with the plane through the other three points falls both inside the triangle formed by those three points and between the two points that determine the line itself.}

\ShortRule
\Head{\HeadMark{1.1-h263}{Changing the Fundamental Points}Changing the Fundamental Points.}
\SecKey{1.1-s35}§ 35. Let a point \(P\) be given in the way just shown with respect to two, three, or four fundamental points \(A\), \(B\), \(..\), according as it lies on a straight line, in a plane, or in space. The problem is to find the expression for \(P\) with respect to two, three, or four other fundamental points \(A_{\prime}\), \(B_{\prime}\), \(..\), provided that these new fundamental points are also given with respect to the original ones.

Plainly the problem is analogous to changing the axes of an ordinary coordinate system. It is well known that this task, one of the most important in analytical geometry, though it presents no difficulties, does call for a good deal of care in the different cases and requires formulas that one cannot always summon from memory. Changing the fundamental points, on the other hand, calls for just one rule, which follows from the very nature of the problem and applies in every case.

If the new fundamental points \(A_{\prime}\), \(B_{\prime}\), \(..\) are given expressed in terms of the old ones \(A\), \(B\), \(..\), then find conversely the values \NFolio{MB1}{59}of \(A\), \(B\), \(..\) expressed in terms of \(A_{\prime}\), \(B_{\prime}\), \(..\). Substituting these values in the expression for \(P\) gives what was asked for.

The matter is so simple that the following example will be quite enough to explain it.

\SecKey{1.1-s36}§ 36. \Sp{Example}. In a plane let the new fundamental points \(A_{\prime}\), \(B_{\prime}\), \(C_{\prime}\) be the midpoints of the sides of the old fundamental triangle \(ABC\), with \(A_{\prime}\) the midpoint of \(BC\), \(B_{\prime}\) of \(CA\), and \(C_{\prime}\) of \(AB\). Then we have the equations (\Go{en-1.1-s30}{§ 30})
\[2A_{\prime}=B+C,\quad 2B_{\prime}=C+A,\quad 2C_{\prime}=A+B\]
from which it follows at once that
\[A=B_{\prime}+C_{\prime}-A_{\prime},\quad B=C_{\prime}+A_{\prime}-B_{\prime},\quad C=A_{\prime}+B_{\prime}-C_{\prime}.\]

Now if the expression for any point \(P\) in the plane with respect to the old fundamental points is
\[P\equiv pA+qB+rC\]
then its expression with respect to the new ones is
\[P\equiv p(B_{\prime}+C_{\prime}-A_{\prime})+q(C_{\prime}+A_{\prime}-B_{\prime})+r(A_{\prime}+B_{\prime}-C_{\prime})\]
that is,
\[P\equiv(q+r-p)A_{\prime}+(r+p-q)B_{\prime}+(p+q-r)C_{\prime}.\]

\Sp{Note}. We have seen (\Go{en-1.1-s32}{§ 32}) that the three fundamental lines \(BC\), \(CA\), \(AB\) divide the plane into seven regions, and how the relations among the coefficients \(p\), \(q\), \(r\) tell us in which of these the point \(P\) lies. The new fundamental lines \(B_{\prime}C_{\prime}\), \(A_{\prime}B_{\prime}\), that is, the lines through the midpoints of the sides of the fundamental triangle \(ABC\), also divide the plane into seven regions. In just the same way we can now tell in which of these the point \(P\) lies by using the coefficients \(q+r-p\), \(r+p-q\), \(p+q-r\), and therefore ultimately by using \(p\), \(q\), \(r\).

If these regions are called \(\overline{A_{\prime}B_{\prime}C_{\prime}}\), \(\overline{B_{\prime}C_{\prime}}\), \(\overline{A_{\prime}}\), and so on, in keeping with the notation used in \Go{en-1.1-s32}{§ 32}, the following results will be found without difficulty.

The point \(P\) lies

I) in \(\overline{A_{\prime}B_{\prime}C_{\prime}}\), if \(p\), \(q\), \(r\) have the same sign and in absolute value the sum of any two coefficients is greater than the third.

II) in \(\overline{B_{\prime}C_{\prime}}\), if \(p>q+r\) disregarding the signs, with the corresponding condition for \(\overline{C_{\prime}A_{\prime}}\), and so on.

III) in \(\overline{A_{\prime}}\), if \(p\) has a sign different from that of the other two coefficients, and if, moreover, the sum of any two coefficients is greater than the third disregarding the signs, with the corresponding condition for \(\overline{B_{\prime}}\), and so on.

The three original fundamental lines \(BC\), \(..\) and the three new ones \(B_{\prime}C_{\prime}\), \(..\) divide the plane into sixteen parts, four of which are finite and twelve infinite. By combining the criteria given above \NFolio{MB1}{60}for the first set of fundamental lines with those just established for the second, we can easily find the criteria for each of these sixteen regions in turn. But to avoid going into too much detail, I must leave the further development of this and the proof of the rules just given to the readers themselves.

\ShortRule
\Head{\HeadMark{1.1-h278}{Chapter Four. On Expressions for Straight Lines and Planes}Chapter Four.\NL On Expressions for Straight Lines and Planes.}
\SecKey{1.1-s37}§ 37. Let \(E\) and \(E'\) denote two points. Then \(E+wE'\) is the expression for a point on the straight line determined by \(E\) and \(E'\), and indeed for any point on that line if we are free to give the ratio \(1:w\) any value we choose (\Go{en-1.1-s29}{§ 29}). When \(w\) in the expression \(E+wE'\) is taken as a variable quantity, we can therefore call it \Sp{the expression for the straight line} \(EE'\) itself, since constructing it gives all the points of the line.

\ShortRule
\Head{\HeadMark{1.1-h281}{I. Expressions for Straight Lines in a Plane}I. Expressions for Straight Lines in a Plane.}
\SecKey{1.1-s38}§ 38. Let \(E\) and \(E'\) now be two points in a plane. Let its fundamental points be called \(A\), \(B\), \(C\), and let the expressions in terms of them be
\[eE=aA+bB+cC,\quad e'E'=a'A+b'B+c'C\]
Then if in place of \(w\) we introduce the variable \(v\), so that \(w=\frac{ve'}{e}\), we get
\[E+wE'\equiv eE+ve'E'=(a+a'v)A+(b+b'v)B+(c+c'v)C.\]
This last expression with the variable \(v\) is therefore the expression for a straight line passing through the two points
\[aA+bB+cC\text{ and }a'A+b'B+c'C\]
in the plane, and consequently the general expression for a \NFolio{MB1}{61}straight line in a plane, since the expressions for the two points are of completely general form.

\SecKey{1.1-s39}§ 39. \Sp{Additions}. \emph{a}) In general a straight line in a plane will cut each of the three fundamental lines \(BC\), \(CA\), \(AB\) of the plane. Let it do so at the points \(A'\), \(B'\), \(C'\), respectively. For these points of the line we are now to find the particular values of the variable \(v\) in the expression for the line, and thus the expressions for the points themselves. Since the point \(A'\) also lies on the fundamental line \(BC\), the coefficient of \(A\) in the expression for the line at that point satisfies
\[a+a'v=0\]
(\Go{en-1.1-s32}{§ 32}), so
\[v=-\frac{a}{a'}.\]
Substituting this value in the coefficients of \(B\) and \(C\) gives
\[A'\equiv(ab'-a'b)B-(ca'-c'a)C.\]
If for brevity we set
\[bc'-b'c=\alpha,\quad ca'-c'a=\beta,\quad ab'-a'b=\gamma \tag*{1)}\]
we get
\[\EqKey{en-eq-283-2}\left\{\begin{aligned} &(\gamma-\beta)A'=\gamma B-\beta C, \\ &\text{and likewise we find} \\ &(\alpha-\gamma)B'=\alpha C-\gamma A, \\ &(\beta-\alpha)C'=\beta A-\alpha B. \end{aligned}\right. \tag*{2)}\]

\emph{b}) Since the three points \(A'\), \(B'\), \(C'\) lie on a straight line, there must also be an equation between these points alone. Indeed, divide the three equations \Go{en-eq-283-2}{2)} respectively by \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\) and then add them. This gives
\[\left(\frac{1}{\beta}-\frac{1}{\gamma}\right)A'+\left(\frac{1}{\gamma}-\frac{1}{\alpha}\right)B'+\left(\frac{1}{\alpha}-\frac{1}{\beta}\right)C'=0.\]

\emph{c}) If in the expression for a straight line in a plane we give the variable \(v\) such a value that the sum of the three coefficients becomes zero, we get the expression for a point at infinity on the line (\Go{en-1.1-s32}{§ 32}). Now that sum
\[=a+b+c+(a'+b'+c')v\]
so, setting it equal to 0, we get
\[v=-\frac{a+b+c}{a'+b'+c'}.\]
\NFolio{MB1}{62}Substituting this value of \(v\) in the expression gives the coefficient of \(A\)
\[=\frac{a(a'+b'+c')-a'(a+b+c)}{a'+b'+c'}=\frac{\gamma-\beta}{a'+b'+c'}\]
and likewise the coefficients of \(B\) and \(C\)
\[\frac{\alpha-\gamma}{a'+b'+c'}\text{ and }\frac{\beta-\alpha}{a'+b'+c'}.\]
Thus, after first multiplying each coefficient by
\[-(a'+b'+c'),\]
we get the expression for the point at infinity on the line
\[(\beta-\gamma)A+(\gamma-\alpha)B+(\alpha-\beta)C.\]

It is easy to see that this procedure amounts to expanding
\[\frac{aA+bB+cC}{a+b+c}-\frac{a'A+b'B+c'C}{a'+b'+c'}=E-E'\]
But \(E-E'\) is the expression for the point at infinity on the straight line \(EE'\).

Because \(A'\), \(B'\), \(C'\) are also points of the straight line, \(B'-C'\), \(C'-A'\), \(A'-B'\) will also be expressions for the point at infinity and, expanded in terms of \(A\), \(B\), \(C\), must lead to the same expression. For example,
\[\begin{aligned} B'-C'&=\frac{\gamma A-\alpha C}{\gamma-\alpha}-\frac{\alpha B-\beta A}{\alpha-\beta} \\ &=\frac{\alpha(\gamma-\beta)A-\alpha(\gamma-\alpha)B-\alpha(\alpha-\beta)C}{(\gamma-\alpha)(\alpha-\beta)} \\ &\equiv(\beta-\gamma)A+(\gamma-\alpha)B+(\alpha-\beta)C \end{aligned}\]
as before.

The simplest way to get this expression, however, is to add equations \Go{en-eq-283-2}{2)}. This gives
\[(\gamma-\beta)A'+(\alpha-\gamma)B'+(\beta-\alpha)C'=(\beta-\gamma)A+(\gamma-\alpha)B+(\alpha-\beta)C.\]

Now the sum of the coefficients here is 0 on both sides of the equality sign, so the expressions on the two sides either equal 0 or denote a point at infinity. The first is impossible, however, because the three points \(A\), \(B\), \(C\) on the right do not lie on a straight line and their coefficients are not all individually equal to 0 (\Go{en-1.1-s27}{§ 27}). Both expressions therefore represent a point at infinity, specifically the point on the straight line \(A'B'C'\).

\SecKey{1.1-s40}\NFolio{MB1}{63}§ 40. The general expression for a straight line in a plane can be reduced to a much simpler form without losing any of its generality. It was found by taking the expressions for any two points on the line, multiplying one by a variable, and adding it to the other. Now nothing restricts our choice of these two points, so we take two of the intersections with the fundamental lines themselves, since the expressions for the intersections are made up of only two fundamental points each. For instance, combining the two intersections \(A'\) and \(B'\) gives the expression for the line
\[\gamma A-\alpha C+x(\gamma B-\beta C)\equiv A+xB-\frac{\alpha+\beta x}{\gamma}C.\]

But we can also arrive at the same simplified expression by purely analytical operations, by introducing a different variable. To do so, in the general expression
\[(a+a'v)A+(b+b'v)B+(c+c'v)C\]
first set
\[a+a'v=t\]
so that \(t\) is the new variable. This gives
\[v=\frac{t-a}{a'}\]
and
\[\begin{aligned} b+b'v&=\frac{a'b-ab'+b't}{a'}=\frac{-\gamma+b't}{a'}, \\ c+c'v&=\frac{a'c-ac'+c't}{a'}=\frac{\beta+c't}{a'}, \end{aligned}\]
if for brevity we again use the letters \(\alpha\), \(\beta\), \(\gamma\) with their previous meanings. The expression takes the form
\[tA-\frac{\gamma-b't}{a'}B+\frac{\beta+c't}{a'}C.\]

Divide it by \(t\) and set
\[\frac{1}{t}=u.\]
It then becomes
\[A+\frac{b'-\gamma u}{a'}B+\frac{c'+\beta u}{a'}C.\]

\NFolio{MB1}{64}Now take
\[\frac{b'-\gamma u}{a'}\]
as the variable, equal to \(x\). Then
\[u=\frac{b'-a'x}{\gamma}\]
and
\[\frac{c'+\beta u}{a'}=\frac{c'\gamma+b'\beta}{a'\gamma}-\frac{\beta x}{\gamma}=-\frac{\alpha+\beta x}{\gamma}\]
because we always have
\[a'\alpha+b'\beta+c'\gamma=0.\]
This converts the expression into
\[A+xB-\frac{\alpha+\beta x}{\gamma}C\]
as before. It becomes a little simpler still if we set
\[-\frac{\alpha}{\gamma}=f\text{ and }-\frac{\beta}{\gamma}=g\]
to get
\[A+xB+(f+gx)C\]
in which only two constants now appear.

\SecKey{1.1-s41}§ 41. \Sp{Problem}. The expressions for two straight lines in a plane are given,
\[A+xB+(a+bx)C \tag*{I)}\]
\[A+yB+(a'+b'y)C. \tag*{II)}\]
Find the expression for the point of intersection of the lines and the equation of condition for their parallelism.

\Sp{Solution}. Since I) expresses every point of one line and II) every point of the other, the problem asks us only to find values of \(x\) and \(y\) for which the point expressed by I) is identical with the one expressed by II). But for these values of \(x\) and \(y\) we must have, by \Go{en-1.1-s24}{§ 24}, \emph{a}, the proportion
\[1:x:a+bx=1:y:a'+b'y.\]
From this we get
\[x=y,\quad a+bx=a'+b'y\]
and
\[x=y=-\frac{a-a'}{b-b'}.\]
\NFolio{MB1}{65}Substituting this value for \(x\) or \(y\) in I) or II) gives the desired expression for the point of intersection.
\[(b-b')A-(a-a')B+(a'b-ab')C.\]

If the sum of the coefficients of this expression \(=0\), then the point common to the lines lies at infinity, that is, the lines are parallel to one another. The equation of condition for the parallelism of lines I) and II) is therefore
\[b-b'-a+a'+a'b-ab'=0.\]

The same relation can be found another way. At the point at infinity of line I) we have
\[1+x+a+bx=0\]
so
\[x=-\frac{1+a}{1+b}.\]
This gives the point at infinity itself as
\[(1+b)A-(1+a)B+(a-b)C. \tag*{1)}\]

In the same way we find the point at infinity of line II),
\[(1+b')A-(1+a')B+(a'-b')C. \tag*{2)}\]

Now two parallel lines can be considered lines that intersect at a point at infinity. Thus when the lines are parallel, point 1) must coincide with point 2), and we must therefore have the proportion
\[1+b:1+a:a-b=1+b':1+a':a'-b'.\]

This gives the equations of condition
\[\frac{1+a}{1+b}=\frac{1+a'}{1+b'}\text{ and }\frac{1+a}{a-b}=\frac{1+a'}{a'-b'}\]
which are identical to one another and to the one found before.

\SecKey{1.1-s42}§ 42. \Sp{Problem}. The expressions for three straight lines in a plane are given,
\[\begin{aligned} &A+xB+(a+bx)C, \\ &A+yB+(a'+b'y)C, \\ &A+zB+(a''+b''z)C. \end{aligned}\]
Find the equation of condition for the lines to intersect at a point.

\Sp{Solution}. For this it is necessary that the given expressions can represent one and the same \NFolio{MB1}{66}point for certain values of the variables \(x\), \(y\), \(z\). For these values, then, by \Go{en-1.1-s24}{§ 24}, \emph{a}, we must have
\[x=y=z\]
and
\[a+bx=a'+b'y=a''+b''z.\]

Eliminating \(x\), \(y\), \(z\) from these gives
\[a'b''-a''b'+a''b-ab''+ab'-a'b=0\]
as the desired equation of condition.

\SecKey{1.1-s43}§ 43. \Sp{Problem}. Find the equation of condition for three points of a plane given by their expressions
\[\begin{aligned} P&\equiv aA+bB+C \\ P'&\equiv a'A+b'B+C \\ P''&\equiv a''A+b''B+C \end{aligned}\]
to lie on a straight line.

\Sp{Solution}. For \(P\), \(P'\), \(P''\) to lie on a straight line, there must be numbers \(k\), \(k'\), \(k''\) in such ratios (\Go{en-1.1-s22}{§ 22}, \emph{c}) that
\[k(a+b+1)P+k'(a'+b'+1)P'+k''(a''+b''+1)P''=0.\]
Substituting for \(P\), \(P'\), \(P''\) their expressions in terms of \(A\), \(B\), \(C\) and arranging the terms gives
\[(ak+a'k'+a''k'')A+(bk+b'k'+b''k'')B+(k+k'+k'')C=0.\]

Now since \(A\), \(B\), \(C\) do not lie on a straight line, by \Go{en-1.1-s27}{§ 27} we must have
\[ak+a'k'+a''k''=0,\quad bk+b'k'+b''k''=0,\quad k+k'+k''=0.\]
The first two of these equations give
\[k:k':k''=a'b''-a''b':a''b-ab'':ab'-a'b\]
and this together with the third gives
\[a'b''-a''b'+a''b-ab''+ab'-a'b=0\]
as the desired equation of condition.

\SecKey{1.1-s44}§ 44. I will add the expressions for some particular positions of a straight line relative to the fundamental triangle.

If the line goes through two fundamental points themselves, say \(A\) and \(B\), its expression is \(A+vB\), the simplest possible.

If the line goes through only one fundamental point, say \(A\), let some other point on it be
\[\equiv aA+bB+cC.\]
\NFolio{MB1}{67}Then the expression for the line is
\[vA+aA+bB+cC=(v+a)A+bB+cC\]
or, if we set the variable \(v+a=x\),
\[xA+bB+cC.\]

So if the variable occurs in only one of the three coefficients, the expression belongs to a straight line passing through the corresponding point. The point where this straight line cuts the fundamental line \(BC\) is \(\equiv bB+cC\). At this point itself we have \(x=0\), and at the point \(A\) we have \(x=\infty\).

If the line runs parallel to one of the fundamental lines, for instance \(BC\), we can consider it to cut \(BC\) at the point \(B-C\). The general expression for such a line is therefore
\[aA+bB+cC+x(B-C)\]
that is,
\[aA+(b+x)B+(c-x)C.\]

A parallel to \(BC\) that also goes through \(A\) has the expression \(xA+B-C\). Likewise, the expression of a parallel to \(AC\) through \(B\) is \(A+yB-C\). For \(x=1\) the former expression and for \(y=1\) the latter become \(A+B-C\), which is therefore the intersection of both parallels, that is, the point that, together with \(A\), \(C\), \(B\), gives the vertices of a parallelogram. Cf. \Go{en-1.1-s36}{§ 36}.

\ShortRule
\Head{\HeadMark{1.1-h314}{II. Expressions for Straight Lines in Space in General}II. Expressions for Straight Lines in Space in General.}
\SecKey{1.1-s45}§ 45. Again let \(E\) and \(E'\) be any two points on the line. Consider them as points in space and express them in terms of the four fundamental points \(A\), \(B\), \(C\), \(D\).
\[\begin{aligned} eE&=aA+bB+cC+dD, \\ e'E'&=a'A+b'B+c'C+d'D, \end{aligned}\]
Then the expression for the line is
\[eE+ve'E'=(a+a'v)A+(b+b'v)B+(c+c'v)C+(d+d'v)D\]
which is therefore the general expression for a straight line in space.

\SecKey{1.1-s46}§ 46. \Sp{Additions}. \emph{a}) In general the line cuts each of the four fundamental planes. Let these intersections with \(BCD\), \NFolio{MB1}{68}\(CDA\), \(DAB\), \(ABC\) be called \(A'\), \(B'\), \(C'\), \(D'\), respectively. Their expressions follow from the expression for the line in a way similar to \Go{en-1.1-s39}{§ 39}, \emph{a}. For instance, for \(A'\), as a point of the plane \(BCD\), the coefficient of \(A\) must satisfy
\[a+a'v=0\]
and hence
\[v=-\frac{a}{a'}.\]
Substituting this value of \(v\) in the remaining coefficients and setting for brevity
\[\EqKey{en-eq-316-1}\left\{\begin{aligned}&ab'-a'b=\alpha,\quad ac'-a'c=\beta,\quad ad'-a'd=\gamma\\&bc'-b'c=\delta,\quad bd'-b'd=\varepsilon,\quad cd'-c'd=\zeta\end{aligned}\right.\tag*{1)}\]
gives the first of the following equations,

\noindent and likewise the others.
\[\EqKey{en-eq-317-2}\left\{\begin{aligned}(\alpha+\beta+\gamma)A'&=\alpha B+\beta C+\gamma D\\(\delta+\varepsilon-\alpha)B'&=\delta C+\varepsilon D-\alpha A\\(\beta+\delta-\zeta)C'&=\beta A+\delta B-\zeta D\\(\gamma+\varepsilon+\zeta)D'&=\gamma A+\varepsilon B+\zeta C.\end{aligned}\right.\tag*{2)}\]

\emph{b}) Because the four points \(A'\), \(B'\), \(C'\), \(D'\) lie on a straight line, an equation must hold for any three of them taken separately. To find the one that holds between \(B'\), \(C'\), \(D'\), multiply the last three of equations \Go{en-eq-317-2}{2)} by \(-\zeta\), \(-\varepsilon\), \(\delta\) respectively and then add them. This gives
\[\delta(\gamma+\varepsilon+\zeta)D'-\zeta(\delta+\varepsilon-\alpha)B'-\varepsilon(\beta+\delta-\zeta)C'=(\alpha\zeta-\beta\varepsilon+\gamma\delta)A.\]

But since \(B'\), \(C'\), \(D'\) are points of the straight line and the fundamental point \(A\) in general lies outside it, the coefficient of \(A\) must satisfy, by \Go{en-1.1-s27}{§ 27},
\[\alpha\zeta-\beta\varepsilon+\gamma\delta=\delta(\gamma+\varepsilon+\zeta)-\zeta(\delta+\varepsilon-\alpha)-\varepsilon(\beta+\delta-\zeta)=0.\]
The relation between \(\alpha\), \(\beta\), \(\ldots\), \(\zeta\) found by this geometrical reasoning is also confirmed by calculation. For of the two equations that follow very easily from \Go{en-eq-316-1}{1)},
\[\begin{aligned}a\delta-b\beta+c\alpha&=0,\\a'\delta-b'\beta+c'\alpha&=0,\end{aligned}\]
multiply the first by \(d'\) and the second by \(d\), then subtract one from the other. Using \Go{en-eq-316-1}{1)} again gives the same result.

\NFolio{MB1}{69}We therefore have
\[\zeta(\delta+\varepsilon-\alpha)B'+\varepsilon(\beta+\delta-\zeta)C'=\delta(\gamma+\varepsilon+\zeta)D'\]
and likewise
\[\begin{aligned}\zeta(\alpha+\beta+\gamma)A'+\gamma(\beta+\delta-\zeta)C'&=\beta(\gamma+\varepsilon+\zeta)D'\\\gamma(\delta+\varepsilon-\alpha)B'+\alpha(\gamma+\varepsilon+\zeta)D'&=\varepsilon(\alpha+\beta+\gamma)A'\\\beta(\delta+\varepsilon-\alpha)B'+\alpha(\beta+\delta-\zeta)C'&=\delta(\alpha+\beta+\gamma)A'.\end{aligned}\]

\emph{c}) To get the expression for the point at infinity on the line, we need only set the sum of the coefficients in the expression for the line equal to \(0\), as in \Go{en-1.1-s39}{§ 39}, \emph{c}. This gives
\[v=-\frac{a+b+c+d}{a'+b'+c'+d'}\]
and from it, after simplifying, the expression for the point itself.
\[(\alpha+\beta+\gamma)A+(\delta+\varepsilon-\alpha)B-(\beta+\delta-\zeta)C-(\gamma+\varepsilon+\zeta)D.\]

We also get the same expression by expanding \(A'-B'\) or \(A'-C'\), and so on, if we use the identity
\[\alpha\zeta+\gamma\delta=\beta\varepsilon\]
in doing so. The shortest way to get the expression, finally, is to add equations \Go{en-eq-317-2}{2)} with the signs \(+\), \(+\), \(-\), \(-\) and then reason as in \Go{en-1.1-s39}{§ 39}, \emph{c}.

\SecKey{1.1-s47}§ 47. The general expression for a straight line in space (\Go{en-1.1-s45}{§ 45}) can be simplified in much the same way as in \Go{en-1.1-s40}{§ 40} by starting from two of its intersections with the four fundamental planes in place of the two points \(E\) and \(E'\) chosen arbitrarily on the line. For instance, we can set \(D'\), a point of the fundamental plane \(ABC\), \(\equiv fA+gB+C\), and \(C'\), a point of the fundamental plane \(ABD\), \(\equiv f'A+g'B+D\). This reduces the expression for the line to
\[(fx+f')A+(gx+g')B+xC+D.\]

Just as was shown for the straight line in a plane, this simplified expression can also be derived from the more complex one by analytical transformations. But the course to be taken here is much the same as there, so we will not dwell on it.

\SecKey{1.1-s48}\NFolio{MB1}{70}§ 48. \Sp{Problem}. The expressions for two straight lines in space are given,
\[\begin{aligned}&(ax+a')A+(bx+b')B+xC+D\\&(\alpha y+\alpha')A+(\beta y+\beta')B+yC+D.\end{aligned}\]
Find the equations of condition for the lines to lie in a plane and be parallel there.

\Sp{Solution}. Suppose the two lines meet at a point. Then the variable \(x\) in the first expression and the variable \(y\) in the second must be able to take values at that point that make the two expressions identical. On this assumption we have, by \Go{en-1.1-s26}{§ 26}, \emph{a}, the equations
\[\EqKey{en-eq-326-1}ax+a'=\alpha y+\alpha'\tag*{1)}\]
\[bx+b'=\beta y+\beta'\tag*{2)}\]
\[\EqKey{en-eq-326-3}x=y.\tag*{3)}\]
Eliminating \(x\) and \(y\) from these gives
\[\frac{a-\alpha}{a'-\alpha'}=\frac{b-\beta}{b'-\beta'}\tag*{\emph{A})}\]
as the equation of condition for the lines to have a point in common, whether that point lies at infinity or not, and thus in general for the lines to lie in a plane.

If in addition the point common to the two lines is to lie at infinity, that is, if the lines are to be parallel to one another, then for the particular values that \(x\) and \(y\) have at the common point, the sums of the coefficients in the expressions for the lines must be equal to \(0\). Thus we must have
\[\EqKey{en-eq-327-4}(a+b+1)x+a'+b'+1=0\tag*{4)}\]
\[\EqKey{en-eq-327-5}(\alpha+\beta+1)y+\alpha'+\beta'+1=0.\tag*{5)}\]
We therefore have five equations \Go{en-eq-326-1}{1)} \(\ldots\) \Go{en-eq-327-5}{5)}, which must hold together for the lines to be parallel, but any one of them is a consequence of the other four. Thus after eliminating \(x\) and \(y\) from them, only two independent equations remain. One of these is \emph{A}). To get a second, eliminate \(x\) and \(y\) from \Go{en-eq-326-3}{3)}, \Go{en-eq-327-4}{4)}, \Go{en-eq-327-5}{5)}. This gives
\[\frac{a+b+1}{a'+b'+1}=\frac{\alpha+\beta+1}{\alpha'+\beta'+1}.\tag*{\emph{B})}\]
Thus \emph{A}) and \emph{B}) are the equations of condition required for the two lines to be parallel.

\ShortRule
\NFolio{MB1}{71}\Head{\HeadMark{1.1-h329}{III. Expressions for Planes}III. Expressions for Planes.}
\SecKey{1.1-s49}§ 49. The position of a plane is determined by any three of its points that do not lie on a straight line. Let these points, expressed in terms of the fundamental points \(A\), \(B\), \(C\), \(D\) in space, be
\[\begin{aligned}eE&=aA+bB+cC+dD\\e'E'&=a'A+b'B+c'C+d'D\\e''E''&=a''A+b''B+c''C+d''D.\end{aligned}\]
By \Go{en-1.1-s24}{§ 24}, \emph{b}, every point lying in a plane with \(E\), \(E'\), \(E''\) has an expression of the form
\[eE+e'vE'+e''wE''\]
where \(v\) and \(w\) can take any values at all. Substituting the fundamental points gives
\[(a+a'v+a''w)A+(b+b'v+b''w)B+(c+c'v+c''w)C+(d+d'v+d''w)D.\tag*{I)}\]

This, then, with \(v\) and \(w\) taken as variables, is the expression in terms of the fundamental points for every point of the plane, or more briefly the general \Sp{expression for the plane} itself.

\SecKey{1.1-s50}§ 50. \Sp{Additions}. \emph{a}) In general the plane cuts each of the six fundamental lines. We see at once that to get the expression for such an intersection, we must determine \(v\) and \(w\) in the expression for the plane so that the coefficients of the two fundamental points through which the fundamental line in question does \Sp{not} pass become zero.

For the shortest way to do this, set the coefficients of the four fundamental points as follows,
\[\EqKey{en-eq-333-1}\left\{\begin{aligned}a+a'v+a''w&=p,\\b+b'v+b''w&=q,\\c+c'v+c''w&=r,\\d+d'v+d''w&=s,\end{aligned}\right.\tag*{1)}\]
so that the expression for the plane itself is
\[pA+qB+rC+sD.\tag*{II)}\]
Now multiply the four equations \Go{en-eq-333-1}{1)} by \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), respectively, and add them, and set
\[\EqKey{en-eq-333-2}\left\{\begin{aligned}\alpha a+\beta b+\gamma c+\delta d&=0,\\\alpha a'+\beta b'+\gamma c'+\delta d'&=0,\\\alpha a''+\beta b''+\gamma c''+\delta d''&=0.\end{aligned}\right.\tag*{2)}\]
\NFolio{MB1}{72}Then
\[\EqKey{en-eq-333-3}\alpha p+\beta q+\gamma r+\delta s=0\tag*{3)}\]
is also an equation between the coefficients of the expression. Here \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) stand for numbers whose ratios to one another can be found from the constants of the expression by means of equations \Go{en-eq-333-2}{2)}\Fn{The simplest way to do this is as follows. Multiply equations \Go{en-eq-333-2}{2)} by \(k\), \(k'\), \(k''\), respectively, and add them. To determine these newly introduced auxiliary quantities, set
\[\begin{aligned}ck+c'k'+c''k''&=0,\\dk+d'k'+d''k''&=0.\end{aligned}\]
This gives
\[\alpha(ak+a'k'+a''k'')+\beta(bk+b'k'+b''k'')=0.\]
From this we get further
\[\begin{aligned}&k:k':k''=c'd''-c''d':c''d-cd'':cd'-c'd,\\&\alpha:\beta=(bk+b'k'+b''k''):-(ak+a'k'+a''k'').\end{aligned}\]
Now substitute in the latter proportion the values of \(k\), \(k'\), \(k''\) in the ratios given by the former, and set for brevity
\[bc'd''-bc''d'+b'c''d-b'cd''+b''cd'-b''c'd=(bcd)\]
and the function formed in the same way from \(c\), \(d\), \(a\), \(c'\), \(d'\), \(\ldots\) as \(=(cda)\), and so on. Then we have the proportion
\[\alpha:\beta=(bcd):-(cda)\]
and in general
\[\alpha:\beta:\gamma:\delta=(bcd):-(cda):(dab):-(abc).\]
}. This equation holds for any values at all of the variables \(v\) and \(w\), and therefore together with expression II) it takes the place of expression I).

By what precedes, for the intersection of the plane with \(AB\) the coefficients of \(C\) and \(D\), that is \(r\) and \(s\), are to be set equal to \(0\). This gives
\[\alpha p+\beta q=0\]
hence
\[p:q=\beta:-\alpha\]
and the expression for the point of intersection
\[\equiv pA+qB\equiv\beta A-\alpha B.\]
The expressions for the remaining intersections are found just as easily. Denoting the intersection with \(AB\) by \((AB)\), that with \(AC\) by \((AC)\), and so on, we get the following six equations.
\[\begin{aligned}(\alpha-\beta)(AB)&=\alpha B-\beta A,\quad&(\beta-\gamma)(BC)&=\beta C-\gamma B,\\(\alpha-\gamma)(AC)&=\alpha C-\gamma A,\quad&(\beta-\delta)(BD)&=\beta D-\delta B,\\(\alpha-\delta)(AD)&=\alpha D-\delta A,\quad&(\gamma-\delta)(CD)&=\gamma D-\delta C.\end{aligned}\]

\NFolio{MB1}{73}\emph{b}) These equations give the following relations between the intersections themselves, first for any three that lie in one and the same fundamental plane and hence on a straight line.
\[\begin{aligned}&\left(\frac{1}{\gamma}-\frac{1}{\delta}\right)(CD)+\left(\frac{1}{\delta}-\frac{1}{\beta}\right)(BD)+\left(\frac{1}{\beta}-\frac{1}{\gamma}\right)(BC)=0,\\&\left(\frac{1}{\delta}-\frac{1}{\alpha}\right)(AD)+\left(\frac{1}{\alpha}-\frac{1}{\gamma}\right)(AC)+\left(\frac{1}{\gamma}-\frac{1}{\delta}\right)(CD)=0,\\&\left(\frac{1}{\alpha}-\frac{1}{\beta}\right)(AB)+\left(\frac{1}{\beta}-\frac{1}{\delta}\right)(BD)+\left(\frac{1}{\delta}-\frac{1}{\alpha}\right)(AD)=0,\\&\left(\frac{1}{\beta}-\frac{1}{\gamma}\right)(BC)+\left(\frac{1}{\gamma}-\frac{1}{\alpha}\right)(AC)+\left(\frac{1}{\alpha}-\frac{1}{\beta}\right)(AB)=0.\end{aligned}\]

Since all six intersections also lie in one plane, an equation must hold for any four that do not lie on a straight line. These equations are
\[\left(\frac{1}{\alpha}-\frac{1}{\beta}\right)(AB)+\left(\frac{1}{\beta}-\frac{1}{\gamma}\right)(BC)+\left(\frac{1}{\gamma}-\frac{1}{\delta}\right)(CD)+\left(\frac{1}{\delta}-\frac{1}{\alpha}\right)(AD)=0\]
and likewise two others,

one relating \((AB)\), \((BD)\), \((CD)\), \((AC)\),

the other relating \((AC)\), \((BC)\), \((BD)\), \((AD)\).

\emph{c}) In general the plane cuts each of the four fundamental planes. The expression for such a line of intersection, for example the one lying in \(BCD\), can be found by setting the coefficient of \(A\) in the expression for the plane equal to zero,
\[a+a'v+a''w=0,\]
and using the resulting relation between \(v\) and \(w\) to eliminate one of these variables from the coefficients of the three remaining fundamental points. The aim can still more easily be reached with expression II) and the associated equation \Go{en-eq-333-3}{3)}, which for \(p=0\) reduce to
\[qB+rC+sD\tag*{II*)}\]
and
\[\beta q+\gamma r+\delta s=0.\tag*{3*)}\]
In this abbreviated form they can be taken as equivalent to the expression for a straight line, namely the line of intersection with \(BCD\). For if we eliminate \(s\) from II*) using 3*), and then take
\[\frac{r}{q}=x\]
\NFolio{MB1}{74}as the variable, we get
\[\delta B+\delta xC-(\beta+\gamma x)D\]
the same expression as when we join the points of intersection \((BD)\) and \((CD)\) lying in fundamental plane \(BCD\).

\emph{d}) The point at infinity on this line is
\[(\gamma-\delta)B+(\delta-\beta)C+(\beta-\gamma)D.\]
Likewise,
\[\begin{aligned}&(\delta-\alpha)C+(\alpha-\gamma)D+(\gamma-\delta)A\\&(\alpha-\beta)D+(\beta-\delta)A+(\delta-\alpha)B\\&(\beta-\gamma)A+(\gamma-\alpha)B+(\alpha-\beta)C\end{aligned}\]
are the points at infinity on the lines of intersection of the plane with the fundamental planes \(CDA\), \(DAB\), \(ABC\).

\SecKey{1.1-s51}§ 51. As in \Go{en-1.1-s40}{§§ 40} and \Go{en-1.1-s47}{47} for the straight line, the general expression for the plane can also be made simpler by choosing three of its six intersections with the fundamental lines as the three points that determine it. Let these be \((AD)\), \((BD)\), \((CD)\). Then if we take their values from \Go{en-1.1-s50}{§ 50}, \emph{a}, combine them with the variables \(x\) and \(y\) and arrange the terms, we get
\[\delta A+\delta xB+\delta yC-(\alpha+\beta x+\gamma y)D\]
or, more simply still, if we set
\[-\frac{\alpha}{\delta}=f,\quad-\frac{\beta}{\delta}=g,\quad-\frac{\gamma}{\delta}=h,\]
\[A+xB+yC+(f+gx+hy)D.\]

The same result can also be found analytically using expression II) and the associated equation \Go{en-eq-333-3}{3)}, by using the latter to eliminate \(s\) from the former and then taking \(q:p\) and \(r:p\) as the variables \(x\) and \(y\).

\SecKey{1.1-s52}§ 52. If in the expression for a plane the two variables are given values that make the sum of the coefficients zero, the expression applies to a point at infinity of the plane. So if we set the sum of the coefficients equal to \(0\) and use this equation to eliminate one of the two variables, we get an expression that comprises all the points at infinity of the plane. In this expression the sum of the coefficients will always be zero independently of the remaining \NFolio{MB1}{75}variable, so both the part of this sum free of the variable and the part that multiplies it are each zero. The expression will therefore have the form appropriate to a straight line drawn through two points at infinity in the plane, or, if one likes, it will be the expression for a straight line at infinity. But we can no more determine which region of the plane it lies toward than we can say, for the point at infinity on a straight line, at which end of the line it lies.

As an illustration, take the simplified expression found in the preceding section. Setting the sum of its coefficients equal to \(0\) gives
\[y=\frac{\delta-\alpha+(\delta-\beta)x}{\gamma-\delta}.\]
Eliminating \(y\) from the expression with this result gives, after a short reduction,
\[(\gamma-\delta)A+(\gamma-\delta)xB+[\delta-\alpha+(\delta-\beta)x]C+[\alpha-\gamma+(\beta-\gamma)x]D\]
the expression for the line at infinity in the plane. The points joined in it by the variable \(x\) are, by \Go{en-1.1-s50}{§ 50}, \emph{d}, the points at infinity on the intersections of the plane with \(BCD\) and \(CDA\). The expression reduces to the former point for \(x=\infty\), and to the latter for \(x=0\). If we now set
\[x=-\frac{\delta-\alpha}{\delta-\beta}\text{ and }=-\frac{\alpha-\gamma}{\beta-\gamma}\]
we get the expressions for the points at infinity on the intersections with \(DAB\) and \(ABC\).

\SecKey{1.1-s53}§ 53. \Sp{Problem}. The expressions for two planes are given,
\[A+vB+wC+(a+bv+cw)D\tag*{I)}\]
\[A+xB+yC+(a'+b'x+c'y)D.\tag*{II)}\]
Find the expression for their line of intersection and the equations of condition for them to be parallel to one another.

\Sp{Solution}. For a point common to the two planes we have
\[\EqKey{en-eq-346-1}v=x\tag*{1)}\]
\[\EqKey{en-eq-346-2}w=y\tag*{2)}\]
\[\EqKey{en-eq-346-3}a+bv+cw=a'+b'x+c'y\tag*{3)}\]
Hence by eliminating \(x\) and \(y\) from these three equations we get
\[a-a'+(b-b')v+(c-c')w=0.\]

\NFolio{MB1}{76}This, then, is the relation between the variables of plane I) for any point it has in common with II). So if we use this relation to eliminate one of the two variables from I), say \(w\), we get the expression for the line of intersection.
\[\begin{gathered}(c-c')A+(c-c')vB-[a-a'+(b-b')v]C\\-[ac'-a'c+(bc'-b'c)v]D.\end{gathered}\]

If the sum of the coefficients in this expression is found to be equal to \(0\) independently of \(v\), then the line common to the two planes lies at infinity, that is, the planes are parallel to one another. The equations of condition for parallelism are therefore
\[\begin{aligned}c-c'-a+a'-ac'+a'c&=0\\c-c'-b+b'-bc'+b'c&=0.\end{aligned}\]

These equations can also be found easily as follows, without first deriving the expression for the line of intersection. For a point at infinity of plane I) we have
\[\EqKey{en-eq-349-4}1+a+(1+b)v+(1+c)w=0\tag*{4)}\]
and of plane II) we have
\[\EqKey{en-eq-349-5}1+a'+(1+b')x+(1+c')y=0.\tag*{5)}\]

Now for the planes to be parallel, all their common points must lie at infinity. Expressed analytically, all values of the variables \(v\), \(w\), \(x\), \(y\) that satisfy equations \Go{en-eq-346-1}{1)}, \Go{en-eq-346-2}{2)}, \Go{en-eq-346-3}{3)} must also satisfy equations \Go{en-eq-349-4}{4)}, \Go{en-eq-349-5}{5)}. But each of these five equations is a consequence of the other four, so one of them, say 3), can always be disregarded. Thus if we eliminate \(x\) and \(y\) from \Go{en-eq-346-1}{1)}, \Go{en-eq-346-2}{2)}, and \Go{en-eq-349-5}{5)}, we must also have, alongside 4),
\[\EqKey{en-eq-350-6}1+a'+(1+b')v+(1+c')w=0\tag*{6)}\]
without this giving \(v\) and \(w\) determinate values. Equations \Go{en-eq-349-4}{4)} and \Go{en-eq-350-6}{6)} must therefore give one and the same relation between \(v\) and \(w\), and the coefficients of one must stand in the same ratios to one another as those of the other. This gives
\[\frac{1+a}{1+a'}=\frac{1+b}{1+b'}=\frac{1+c}{1+c'}\]
the equations of condition for parallelism, which differ from those found above only in form.

\SecKey{1.1-s54}\NFolio{MB1}{77}§ 54. \Sp{Problem}. The expressions for a straight line and a plane are given,
\[\begin{gathered}(\alpha u+\alpha')A+(\beta u+\beta')B+uC+D,\\A+vB+wC+(a+bv+cw)D.\end{gathered}\]
Find the expression for their point of intersection and the equations of condition for their coincidence and parallelism.

\Sp{Solution}. For those values of the variables for which these expressions represent one and the same point, the ratios must satisfy
\[\alpha u+\alpha':\beta u+\beta':u:1=1:v:w:a+bv+cw.\]

This gives
\[(\alpha u+\alpha')v=\beta u+\beta',\quad(\alpha u+\alpha')w=u,\quad(\alpha u+\alpha')(a+bv+cw)=1\]
and eliminating \(v\) and \(w\) from these three equations gives
\[\EqKey{en-eq-353-1}a(\alpha u+\alpha')+b(\beta u+\beta')+cu=1\tag*{1)}\]
or \(nu=m\) if we set
\[a\alpha+b\beta+c=n,\quad1-a\alpha'-b\beta'=m.\]

Substituting the resulting value of \(u\) in the expression for the straight line gives the point common to the straight line and the plane, thus in general their point of intersection.
\[(\alpha m+\alpha'n)A+(\beta m+\beta'n)B+mC+nD.\]

If the straight line is to coincide with the plane, that is, if every point of the former is also to be a point of the latter, equation \Go{en-eq-353-1}{1)} must hold for every value of \(u\) in the expression for the straight line. We must therefore have
\[a\alpha+b\beta+c=0,\quad1-a\alpha'-b\beta'=0\]
the equations of condition for coincidence. Note also that these make the coefficients of all four fundamental points in the expression for the point of intersection become zero.

If the straight line is parallel to the plane, the point they have in common lies at infinity. In this case the value of \(u\) found from \Go{en-eq-353-1}{1)} must therefore also satisfy the equation
\[\EqKey{en-eq-356-2}\alpha u+\alpha'+\beta u+\beta'+u+1=0.\tag*{2)}\]
So the equation of condition for parallelism results from eliminating \(u\) from equations \Go{en-eq-353-1}{1)} and \Go{en-eq-356-2}{2)}.
\[\frac{a\alpha'+b\beta'-1}{a\alpha+b\beta+c}=\frac{\alpha'+\beta'+1}{\alpha+\beta+1}.\]

\SecKey{1.1-s55}\NFolio{MB1}{78}§ 55. \Sp{Problem}. The expressions for three planes are given,
\[A+tB+uC+(a+bt+cu)D\tag*{I)}\]
\[A+vB+wC+(a'+b'v+c'w)D\tag*{II)}\]
\[A+xB+yC+(a''+b''x+c''y)D.\tag*{III)}\]
Find the expression for their point of intersection and the equations of condition for the special cases that can occur.

\Sp{Solution}. For the point that all three expressions represent we must have
\[\begin{gathered}t=v=x,\quad u=w=y,\\a+bt+cu=a'+b'v+c'w=a''+b''x+c''y.\end{gathered}\]
Set, therefore,
\[\EqKey{en-eq-358-1}a+bt+cu=s.\tag*{1)}\]
Then we have also
\[\begin{aligned}a'+b't+c'u&=s,\\a''+b''t+c''u&=s.\end{aligned}\]
Multiply these three equations respectively by \(c'-c''\), \(c''-c\), \(c-c'\), then add them. If in addition we denote
\[b'c''-b''c'+b''c-bc''+bc'-b'c\]
by \((bc)\) and the functions formed in the same way from \(c\), \(a\), \(c'\), \(\ldots\) and \(a\), \(b\), \(a'\), \(\ldots\) by \((ca)\) and \((ab)\), we get
\[(bc)t=(ca)\]
and likewise
\[(bc)u=(ab).\]
Substituting the values of \(t\) and \(u\) thus found into I) gives the expression for the point of intersection.
\[(bc)A+(ca)B+(ab)C+[a(bc)+b(ca)+c(ab)]D.\]

Note that if we set the function
\[\EqKey{en-eq-359-2}a(bc)+b(ca)+c(ab)=(abc)\tag*{2)}\]
then we also have
\[a'(bc)+b'(ca)+c'(ab)=(abc)\]
and
\[a''(bc)+b''(ca)+c''(ab)=(abc).\]

This follows immediately from equations \Go{en-eq-358-1}{1)} if we substitute the values found for \(t\) and \(u\). Moreover, the function \((abc)\) is the same as the one denoted in the same way in the note to \Go{en-1.1-s50}{§ 50}, \emph{a}.

Now if the sum of the coefficients in the expression for the point of intersection satisfies
\[(1+a)(bc)+(1+b)(ca)+(1+c)(ab)=0\tag*{3)}\]
\NFolio{MB1}{79}then this point lies at infinity. In general the three lines of intersection of the planes are then parallel to one another, so that the three planes enclose an infinitely long triangular prism.

But it is also possible that the three planes intersect along one and the same straight line, or in other words that the line of intersection of two of the planes lies in the third plane. So if we find the expression for the line of intersection of two of the planes and then the expression for the point where this line cuts the third plane, in the present case each of the four coefficients in the latter expression, that is, in the expression for the point of intersection of all three planes, must be equal to \(0\) (\Go{en-1.1-s54}{§ 54}). The equations of condition for the three planes to intersect along one and the same straight line are therefore
\[(bc)=0,\quad(ca)=0,\quad(ab)=0\]
any one of which is in general a consequence of the other two, as is easy to see from equations \Go{en-eq-359-2}{2)}.

\Sp{Note}. Set \(a+1=a_{\prime}\), \(b+1=b_{\prime}\), \(c+1=c_{\prime}\), \(a'+1=a'_{\prime}\), and so on, and denote by \((b_{\prime}c_{\prime})\) the function made from \(b_{\prime}\), \(c_{\prime}\), \(b'_{\prime}\), \(\ldots\) just as \((bc)\) is made from \(b\), \(c\), \(b'\), \(\ldots\), and likewise for the other functions. One soon sees that \((b_{\prime}c_{\prime})=(bc)\), \((c_{\prime}a_{\prime})=(ca)\), \((a_{\prime}b_{\prime})=(ab)\). This makes the equation of condition for the three planes to intersect in parallel lines
\[a_{\prime}(b_{\prime}c_{\prime})+b_{\prime}(c_{\prime}a_{\prime})+c_{\prime}(a_{\prime}b_{\prime})=0\]
and thus, by the first of equations \Go{en-eq-359-2}{2)},
\[(a_{\prime}b_{\prime}c_{\prime})=0\]
if we denote the function derived in the same way from \((abc)\) by \((a_{\prime}b_{\prime}c_{\prime})\). We would have found this result directly if, without first finding the point of intersection, we had separately set the sums of the coefficients in the expressions for the planes equal to \(0\).

\SecKey{1.1-s56}§ 56. This chapter will conclude with a collection of expressions for straight lines and planes in some particular positions relative to the fundamental pyramid. It is easy to verify these expressions by separating each into the part free of the variable or variables and the part or parts involving them, then considering separately the two parts for straight lines or the three parts for planes. Cf. \Go{en-1.1-s44}{§ 44}.

I) Expression for a straight line that

1) cuts the opposite fundamental lines \(AB\) and \(CD\).
\[axA+xB+cC+D\]

\NFolio{MB1}{80}2) cuts the fundamental line \(AB\) and runs parallel to \(CD\).
\[axA+xB-C+D\]

3) passes through \(A\) and is parallel to \(BCD\).
\[xA+bB-(1+b)C+D\]

4) cuts \(AB\) and is parallel to \(BCD\).
\[axA+(b+x)B-(1+b)C+D.\]

II) Expression for a plane that

1) is drawn through \(BC\) and runs parallel to \(AD\).
\[A+xB+yC-D\]

2) passes through \(A\) and is parallel to \(BCD\).
\[A+xB+yC-(x+y)D\]

3) is parallel to \(AB\) and \(CD\).
\[(a+x)A-xB+yC+(1-y)D.\]

The intersections of this plane with the remaining fundamental lines are
\[\begin{aligned}&aA+C,\text{ for }x=0,\ y=1;\quad&&aB+C,\text{ for }x=-a,\ y=1;\\&aA+D,\text{ for }x=0,\ y=0;\quad&&aB+D,\text{ for }x=-a,\ y=0.\end{aligned}\]

Accordingly, the expression for a straight line that lies in a plane parallel to \(AB\) and \(CD\) and at the same time cuts \(AC\) and \(BD\) is
\[axA+aB+xC+D.\]

\ShortRule
\Head{\HeadMark{1.1-h377}{Chapter Five. On Expressions for Curved Lines in Planes}Chapter Five.\NL On Expressions for Curved Lines in Planes.}
\SecKey{1.1-s57}§ 57. If in the expression \(pA+qB+rC\) for a point in a plane the coefficients \(p\), \(q\), \(r\) are arbitrary given functions of a variable quantity \(v\), and we substitute in turn all values of \(v\) for which the exponents of the ratios \(p:q:r\) remain real, the points constructed from all the expressions thus obtained form a line in the plane. This line is in general curved and is straight only if, \NFolio{MB1}{81}as in the preceding chapter, the functions are of linear form or can at least be put into that form by transformation. So let the expression \(pA+qB+rC\) with the variable \(v\) be called \Sp{the expression for the line}.

\SecKey{1.1-s58}§ 58. For now we will restrict ourselves to curves in whose expressions the coefficients are \Sp{rational} functions of the variable. Now in an expression only the ratios of the coefficients to one another matter, whatever their absolute values. If one, two, or all three coefficients are fractional functions, we can always turn them into polynomials by multiplying all the coefficients by the common denominator. So without losing any of our original generality, we stipulate that the coefficients are to be \Sp{polynomial} functions of the variable.

\SecKey{1.1-s59}§ 59. The simplest curves, then, are those in whose expressions the second power of \(v\) occurs as well as the first, and following the usual terminology elsewhere we will call them \Sp{lines of the second order}. Their general expression will be
\[(a+a'v+a''v^{2})A+(b+b'v+b''v^{2})B+(c+c'v+c''v^{2})C\tag*{I)}\]
provided that the three coefficients neither have a common linear factor nor can be brought to linear form by introducing a different variable\Fn{The first would occur, for instance, if \(a=b=c=0\). For then \(v\) would be a common factor, and after dividing by it the coefficients would be \(a'+a''v\), \(b'+b''v\), \(c'+c''v\), which belong only to a straight line. The second would occur, among other cases, for \(a'=b'=c'=0\), where setting \(v^{2}=w\) would likewise turn the expression into one for a straight line.}.

Apart from these two cases, constructing the expression always gives a curved line.

\SecKey{1.1-s60}§ 60. To investigate these curves more closely, let us first try to put their general expression into simpler forms.

The first way to do this is by introducing a different variable.

We must distinguish two cases, according as the coefficient with which the simplification is to begin can be factored or not.

\NFolio{MB1}{82}In the first case, then, let the coefficient of \(A\) be
\[a+a'v+a''v^{2}=a''(\alpha+v)(\alpha'+v).\]
Set
\[\alpha'+v=w\]
and it becomes
\[a''[(\alpha-\alpha')w+w^{2}]\]
or, after dividing by \(a''w^{2}\) and setting \(\frac{1}{w}=x\),
\[1+(\alpha-\alpha')x.\]
Now take
\[1+(\alpha-\alpha')x=y\]
as the new variable. We soon see that after the variables \(w\), \(x\), \(y\) are introduced in turn in the coefficients of \(B\) and \(C\), depending on \(v\) and on one another in the way indicated, those coefficients finally emerge as trinomials in \(y\). Only six undetermined constants therefore remain in the expression. Now divide the expression by one of the two constants free of \(y\), for example the one that appears in the coefficient of \(B\), and take \(y\) divided by that constant, equal to \(z\), as the new variable. The expression reduces to the following form,
\[zA+(1+\beta'z+\beta''z^{2})B+(\gamma+\gamma'z+\gamma''z^{2})C\tag*{II)}\]
in which there are only five undetermined constants left.

In the second case let the coefficient of \(A\) be incapable of being factored, so that we can set
\[a+a'v+a''v^{2}=a''[\alpha^{2}+(\alpha'+v)^{2}]=a''\alpha^{2}(1+w^{2})\]
where
\[w=\frac{\alpha'+v}{\alpha}\]
is a new variable. If we introduce it in the other two coefficients as well and then divide the expression by \(a''\alpha^{2}\), it takes the form
\[(1+w^{2})A+(g+g'w+g''w^{2})B+(h+h'w+h''w^{2})C.\]

To remove one of the six constants occurring here, set
\[w=\frac{1-dx}{d+x}\]
where \(x\) is the new variable and \(d\) a constant still to be determined. Now since we always have
\[(1-dx)^{2}+(d+x)^{2}=(1+d^{2})(1+x^{2})\]
\NFolio{MB1}{83}after making this substitution and then multiplying by
\[\frac{(d+x)^{2}}{1+d^{2}},\]
the expression becomes
\[(1+x^{2})A+(\beta+\beta'x+\beta''x^{2})B+(\gamma+\gamma'x+\gamma''x^{2})C\]
an expression whose six constants are formed from those of the previous expression and from \(d\). Now determine \(d\) so that one of these constants has a definite value. For example, expanding gives
\[\beta'=\frac{g'+2(g-g'')d-g'd^{2}}{1+d^{2}}.\]

We can therefore always choose \(d\) so that \(\beta'=0\). This reduces the last expression to
\[(1+x^{2})A+(\beta+\beta''x^{2})B+(\gamma+\gamma'x+\gamma''x^{2})C\tag*{III)}\]
in which again only five undetermined constants remain.

\SecKey{1.1-s61}§ 61. The number of constants cannot be reduced any further in this way. But if we give up the generality of the curve's position relative to the fundamental triangle, we can get even simpler expressions by choosing other fundamental points, just as the expression for a straight line is made simplest by choosing any two points on the straight line itself as fundamental points. Indeed, take in place of \(A\), \(B\), \(C\) three other fundamental points \(A_{\prime}\), \(B_{\prime}\), \(C_{\prime}\) depending on the former in such a way that
\[\begin{aligned}a_{\prime}A_{\prime}&=aA+bB+cC,\\b_{\prime}B_{\prime}&=a'A+b'B+c'C,\\c_{\prime}C_{\prime}&=a''A+b''B+c''C.\end{aligned}\]
Then expression I) becomes
\[a_{\prime}A_{\prime}+b_{\prime}vB_{\prime}+c_{\prime}v^{2}C_{\prime}\tag*{IV)}\]
or, more simply still, if we multiply it by \(\frac{c_{\prime}}{b_{\prime}^{2}}\) and set
\[\frac{c_{\prime}}{b_{\prime}}v=w\text{ and }\frac{a_{\prime}c_{\prime}}{b_{\prime}^{2}}=\alpha,\]
\[\alpha A_{\prime}+wB_{\prime}+w^{2}C_{\prime}.\tag*{V)}\]

But we can remove even this one constant \(\alpha\) by introducing another variable and choosing other fundamental points. To do so, set \(w=m+nx\), \NFolio{MB1}{84}where \(x\) is the new variable and \(m\) and \(n\) are two constants still to be determined. The expression becomes
\[\alpha A_{\prime}+(m+nx)B_{\prime}+(m^{2}+2mnx+n^{2}x^{2})C_{\prime}\]
or
\[(\alpha+m+m^{2})A_{\prime\prime}+(n+2mn)xB_{\prime\prime}+n^{2}x^{2}C_{\prime}\]
if we take two other fundamental points \(A_{\prime\prime}\) and \(B_{\prime\prime}\) in place of \(A_{\prime}\) and \(B_{\prime}\) such that
\[\alpha A_{\prime}+mB_{\prime}+m^{2}C_{\prime}\equiv A_{\prime\prime}\text{ and }nB_{\prime}+2mnC_{\prime}\equiv B_{\prime\prime}.\]

Now determine \(m\) and \(n\) so that
\[\alpha+m+m^{2}=n+2mn=n^{2}.\]
The last expression can then be divided by this common value and takes the simplest possible form.
\[A_{\prime\prime}+xB_{\prime\prime}+x^{2}C_{\prime}.\]
But from those equations we find
\[n=\pm\sqrt{\frac{4\alpha-1}{3}},\quad m=-\frac{1}{2}\pm\frac{1}{2}\sqrt{\frac{4\alpha-1}{3}}.\]
Thus for this transformation of the expression to be possible, we need \(\alpha>\frac{1}{4}\).

If instead \(\alpha<\frac{1}{4}\), set
\[-\alpha-m-m^{2}=n+2mn=n^{2}.\]
Then
\[n=\pm\sqrt{\frac{1-4\alpha}{5}},\quad m=-\frac{1}{2}\pm\frac{1}{2}\sqrt{\frac{1-4\alpha}{5}}\]
and the expression reduces to
\[-A_{\prime\prime}+xB_{\prime\prime}+x^{2}C_{\prime}.\]

If, finally, \(\alpha=\frac{1}{4}\), neither of the transformations applies, since then \(n^{2}\), and consequently the two other coefficients
\[\alpha+m+m^{2}\text{ and }n+2mn,\]
become zero.

We see from this that the general expression for lines of the second order can always be brought to one of these three forms,
\[A+xB+x^{2}C\tag*{VI)}\]
\[-A+xB+x^{2}C\tag*{VII)}\]
\[\frac{1}{4}A+xB+x^{2}C\tag*{VIII)}\]
according as in V) we have \(\alpha>\), \(<\), or \(=\frac{1}{4}\), and hence in IV) \(4a_{\prime}c_{\prime}>\), \(<\), or \(=b_{\prime}^{2}\). That is, it depends on whether the two factors of the sum of coefficients \NFolio{MB1}{85}in IV), \((a_{\prime}+b_{\prime}v+c_{\prime}v^{2})\), and thus also of the sum of coefficients in I) (since that sum is the same in both expressions), are nonreal, real and unequal, or real and equal.

\SecKey{1.1-s62}§ 62. These three different cases that can occur for the sum of the coefficients in the expression for a line of the second order correspond to as many essentially different forms of these curves.

1) Since the sum of the coefficients in expression VI) has no real factors and thus cannot become equal to \(0\) for any real value of \(x\), the corresponding curve cannot have a point at infinity either and must be confined to a finite region.

To learn more about the shape of this curve and its position relative to the fundamental triangle, imagine \(x\) moving continuously from \(-\infty\) through \(0\) to \(+\infty\). Call the point that traces the curve \(P\) and the coefficients of the fundamental points \(p\), \(q\), \(r\), as in \Go{en-1.1-s32}{§ 32}. We then see the following.

For \(x=-\infty\), \(p\) and \(q\) vanish in comparison with \(r\), and \(P\) coincides with \(C\). Next, as the negative quantity \(x\) decreases in magnitude from \(-\infty\) to \(0\), \(p\) and \(r\) are positive, \(q\) is negative, and \(p+r>q\) in absolute value. Thus \(P\) moves from \(C\) into the region \(\overline{CA}\) and goes on to \(A\), where \(r\) and \(q\) vanish along with \(x\). When \(x\) then becomes positive and increases to \(+\infty\), \(p\), \(q\), \(r\) are always positive and \(P\) goes back from \(A\) to \(C\) in the region \(\overline{ABC}\). It is also clear that, since \(P\) stays on the same side of each of the fundamental lines \(AB\) and \(BC\) as it passes through \(A\) and \(C\), the curve touches these lines at \(A\) and \(C\). See \Go{en-fig-MB1_085.7}{Fig. 7}.

\Figs{\OneFig{MB1_085.7}{7}}
2) In expression VII) the sum of the coefficients can be split into two real factors, namely
\[-1+x+x^{2}=(x+k)(x-l)\]
where \(k=\frac{1}{2}(\sqrt{5}+1)\) and \(l=\frac{1}{2}(\sqrt{5}-1)\). So as \(x\) goes from \(-\infty\) to \(+\infty\), the sum equals \(0\) twice, for \(x=-k\) and for the value \(l\) of the variable. The curve itself therefore has two points at infinity,
\[-A-kB+k^{2}C\text{ and }-A+lB+l^{2}C\]
that is, it extends to infinity in two directions determined by these expressions.

\NFolio{MB1}{86}To examine the course of the curve more closely here too, first note that the sum of the coefficients is positive from \(x=-\infty\) to \(-k\), where therefore \(r>p+q\), and from \(l\) to \(\infty\), where \(q+r>p\). It is negative from \(x=-k\) to \(0\), where \(p+q>r\), and from \(0\) to \(l\), where \(p>q+r\). I hardly need to remind the reader that these formulas relating \(p\), \(q\), \(r\) are to be understood in the same absolute sense as formulas II) and III) in \Go{en-1.1-s32}{§ 32}.

From \(x=-\infty\) to \(-k\), then, the point \(P\) goes from \(C\) through \(\overline{C}\) to infinity. It then appears again in the opposite direction in \(\overline{AB}\), where it moves as far as \(A\) as the variable goes from \(x=-k\) to \(0\). From \(x=0\) to \(l\) it moves from \(A\) into \(\overline{A}\), touching \(AB\) as it goes, and in \(\overline{A}\) it disappears to infinity a second time. From there it returns in the region \(\overline{BC}\) and makes its way, from \(x=l\) to \(\infty\), to the point \(C\) from which it started and where it also touches the fundamental line \(BC\). See \Go{en-fig-MB1_086.8}{Fig. 8}.

\Figs{\OneFig{MB1_086.8}{8}}
3) In expression VIII) the sum of the coefficients \(=(\frac{1}{2}+x)^{2}\), and thus becomes equal to \(0\) only once, for \(x=-\frac{1}{2}\). The corresponding curve therefore extends to infinity only in the one direction determined by the expression
\[\frac{1}{4}A-\frac{1}{2}B+\frac{1}{4}C\equiv A-2B+C.\]

Indeed, from \(x=-\infty\) to \(-\frac{1}{2}\) it goes from \(C\) through \(\overline{CA}\) to infinity. From \(x=-\frac{1}{2}\) to \(0\) it returns in the same region and, touching \(AB\), goes through \(A\) into \(\overline{ABC}\), where, from \(x=0\) to \(\infty\), it goes back as far as \(C\), touching \(BC\). See \Go{en-fig-MB1_086.9}{Fig. 9}.

\SecKey{1.1-s63}§ 63. We can see at a glance that the three curves just considered are the ellipse, the hyperbola, and the parabola. Expression I) therefore always belongs to a conic or line of the second order in the usual sense. The rigorous proof will follow below (\Go{en-1.1-s130}{§ 130}, 1). For now, a few more general remarks on the positions of these curves relative to the fundamental triangle.

\Figs{\OneFig{MB1_086.9}{9}}
1) Each coefficient in the expression for such a curve is in general a trinomial, and so may or may not split into two \NFolio{MB1}{87}real factors. For example, let the coefficient of \(A\) be
\[a+a'v+a''v^{2}=a''(v-\alpha)(v-\alpha')\]
so that it can be factored when \(\alpha\) and \(\alpha'\) denote real numbers. Then for \(v=\alpha\) and for \(v=\alpha'\) the coefficient of \(A\) equals \(0\) and the expression reduces to the other two fundamental points \(B\) and \(C\), thus to expressions for points on the fundamental line \(BC\). That is, the curve cuts this fundamental line for \(v=\alpha\) and \(v=\alpha'\). If, on the other hand, the coefficient of \(A\) cannot be factored, the expression reduces to \(B\) and \(C\) alone for no value of \(v\), and the curve does not cut \(BC\). Applying what we have said to the coefficients of \(B\) and \(C\) in the same way, it follows that the curve cuts each of the three fundamental lines either in two points or in none.

2) If the two factors of a coefficient are real and moreover equal, the two points of intersection coincide, that is, the curve touches the fundamental line that goes through the other two fundamental points. Thus if, for example, the coefficient of \(A=a''(v-\alpha)^{2}\), then \(BC\) will be a tangent to the curve for \(v=\alpha\).

3) If the coefficients of two fundamental points can be resolved into real factors and have a factor in common, setting this factor to zero makes both coefficients equal to \(0\) at once. The expression reduces to the third fundamental point alone, so that this is a point of the curve.

\SecKey{1.1-s64}§ 64. We readily see from these propositions why the following expressions apply in general to some particularly remarkable configurations of our curves with the fundamental triangle.

1) A line of the second order that passes through the three fundamental points has the expression
\[a(v-\beta)(v-\gamma)A+b(v-\gamma)(v-\alpha)B+c(v-\alpha)(v-\beta)C.\]
The curve passes through \(A\) for \(v=\alpha\), through \(B\) for \(v=\beta\), and through \(C\) for \(v=\gamma\).

2) The expression for a line of the second order that touches the three fundamental sides is
\[a(v-\alpha)^{2}A+b(v-\beta)^{2}B+c(v-\gamma)^{2}C.\]
The three points of contact are found by setting \(v=\alpha\), \(\beta\), \(\gamma\) in turn. The point of contact with the side \(BC\) is therefore
\[b(\alpha-\beta)^{2}B+c(\alpha-\gamma)^{2}C\]
\NFolio{MB1}{88}with the side \(CA\),
\[c(\beta-\gamma)^{2}C+a(\beta-\alpha)^{2}A\]
and with the side \(AB\),
\[a(\gamma-\alpha)^{2}A+b(\gamma-\beta)^{2}B.\]

We readily see that these three points are also the points where the three straight lines drawn from the vertices \(A\), \(B\), \(C\) to the point
\[\frac{a}{(\beta-\gamma)^{2}}A+\frac{b}{(\gamma-\alpha)^{2}}B+\frac{c}{(\alpha-\beta)^{2}}C\]
meet the opposite sides \(BC\), \(CA\), \(AB\). We thus get the familiar, beautiful theorem.

\emph{If a triangle is circumscribed about a line of the second order, the three straight lines joining the vertices of the triangle to the opposite points of contact intersect at a point.}

3) For a line of the second order passing through the two fundamental points \(A\) and \(C\) and there touching the fundamental sides \(AB\) and \(CB\), the expression is
\[a(v-\alpha)^{2}A+b(v-\alpha)(v-\gamma)B+c(v-\gamma)^{2}C.\]

For at \(v=\gamma\) and \(v=\alpha\) the expression reduces to \(A\) and \(C\), so \(A\) and \(C\) are points of the curve. There it also touches the fundamental sides \(AB\) and \(CB\), since the coefficients of \(C\) and \(A\) are squares.

Each of these three expressions can be brought to simpler forms by introducing a different variable. The simplification of the first two will be shown later. To present the third more simply, we need only divide it by \((v-\alpha)^{2}\) and take \(\frac{v-\gamma}{v-\alpha}\) as the new variable. We soon see that this reduces it to form IV).

\SecKey{1.1-s65}§ 65. Expression IV) gives us a very easy way to construct these curves.

Set
\[aA+bvB+cv^{2}C\equiv P\]
so that \(P\) represents an arbitrary point of the curve. Set further
\[\begin{aligned}bB+cC&=gG\text{ and }&bB+cvC&=xX\\aA+bB&=hH&aA+cvC&=yY\\&&aA+bvB&=zZ.\end{aligned}\]

\NFolio{MB1}{89}From these equations it follows that
\[\begin{gathered}P\equiv aA+vxX=cv^{2}C+zZ\\aA+xX=bB+yY=hH+cvC\\bvB+yY=cvC+zZ=aA+gvG.\end{gathered}\]

Thus \(X\) (\Go{en-fig-MB1_089.10}{Fig. 10}) is the intersection of \(BC\) with \(AP\), and \(Z\) of \(AB\) with \(CP\). The three straight lines \(AX\), \(BY\), \(CH\) meet at a point
\[\equiv aA+xX=\text{etc.}\]
which we will call \(R\), and likewise \(AG\), \(BY\), \(CZ\) meet at a point
\[\equiv bvB+yY=\text{etc.}\]
which we will call \(Q\). That is, the intersection of \(AX\) and \(CH\) and the intersection of \(AG\) and \(CZ\) lie on a straight line with \(B\). This gives the following construction.

Determine on \(BC\) and \(AB\) the points
\[G\equiv bB+cC\text{ and }H\equiv aA+bB\]
and draw the straight lines \(AG\) and \(CH\). Next draw through \(C\) a straight line \(CZ\) in an arbitrary direction, cutting \(AG\) at \(Q\). Draw \(BQ\), which cuts \(CH\) at \(R\), and draw \(AR\), which cuts \(CZ\) at \(P\). Then \(P\) is a point of the curve. We can also state this as a theorem, as follows.

\Figs{\OneFig{MB1_089.10}{10}}
\emph{If three straight lines \(AX\), \(BY\), \(CZ\) move about three fixed points \(A\), \(B\), \(C\) not on a straight line, so that the intersection \(R\) of the first and second traces a straight line \(CH\) through the third point and the intersection \(Q\) of the second and third traces a straight line \(AG\) through the first point, then the intersection \(P\) of the first and third traces a conic that passes through the first and third points and there touches the straight lines \(AB\) and \(BC\) drawn from these points to the second point} (\Go{en-1.1-s64}{§ 64}, 3).

\Sp{Note}. The intersection \(P\) still moves on a conic even when the straight lines traced by the intersections \(R\) and \(Q\) do not go through \(C\) and \(A\) but have some other position. In this more general form the geometers \Sp{Maclaurin} and \Sp{Braikenridge} seem to have discovered the theorem independently. It is \emph{Prop. I.} in the latter's \emph{Exercitatio geometr. de descriptione linear. curv.} In the preface to his \emph{Sect. con.}, \Sp{Robert Simson} reports that this theorem \NFolio{MB1}{90}had been communicated to him long before by \Sp{Maclaurin}, and in the language of the older geometry he puts it as follows. \emph{Si a tribus punctis datis, quae non sunt in recta linea, ducantur tres rectae lineae, et ipsarum intersectiones duae tangant rectas positione datas; tanget reliqua intersectio scctionem conicam positione datam.}\Qm{8}\Qt{8}{``If three straight lines are drawn from three given points that are not on a straight line, and two of their intersections trace straight lines given in position, the remaining intersection will trace a conic given in position.''}

\ShortRule
\SecKey{1.1-s66}§ 66. The definition of lines of the second order given at the beginning of this chapter already shows clearly how lines in planes can be classified into orders by their expressions. Suppose each of the three coefficients is a polynomial in the variable, that the coefficients have no factor common to them all, and that the highest power of the variable in the expression cannot be reduced to a lower degree by introducing another variable. Then we classify a line as being \Sp{of the \(n\)th order} if the variable in the expression rises to the \(n\)th degree. Thus the general expression for a straight line in \Go{en-1.1-s38}{§ 38} is also the general expression for lines of the first order. Expression I) in \Go{en-1.1-s59}{§ 59} was the general expression for lines of the second order. For lines of the third order the general form of the coefficients will be
\[a+a'v+a''v^{2}+a'''v^{3}\]
and so on.

\SecKey{1.1-s67}§ 67. The ordinary classification of lines into orders by their equations in abscissas and ordinates has the advantage that the order of a line is entirely independent of changes in the axes of the coordinate system. The same advantage holds here too, since the order of the line always stays the same through any change of the fundamental points. For to express a line given with respect to the fundamental points \(A\), \(B\), \(C\) in terms of any other fundamental points \(A_{\prime}\), \(B_{\prime}\), \(C_{\prime}\), we need only substitute expressions of the form
\[a_{\prime}A_{\prime}+b_{\prime}B_{\prime}+c_{\prime}C_{\prime}\]
for \(A\), \(B\), \(C\) in the expression for the line, where \(a_{\prime}\), \(b_{\prime}\), \(c_{\prime}\) are constant quantities. Cf. \Go{en-1.1-s35}{§ 35}.

\SecKey{1.1-s68}§ 68. In the expression for a line of the \(n\)th order, any of the three coefficients, for example the coefficient of \(C\), \NFolio{MB1}{91}can be resolved into at most \(n\) distinct real linear factors and so can vanish for at most \(n\) distinct values of the variable. For these \(n\) values of the variable the expression reduces to the other two fundamental points \(A\) and \(B\) alone, that is, to points of the curve on the fundamental line \(AB\). A line of the \(n\)th order can thus cut none of the fundamental lines at more than \(n\) points. Now by changing the fundamental points any other straight line in the plane of the curve can be made a fundamental line, and changing the fundamental points does not change the order of the curve. It follows that the number of points where a straight line cuts a curve cannot exceed the order of the curve.

\SecKey{1.1-s69}§ 69. The number of constants that occur in one coefficient of the general expression for a line of the \(1\)st, \(2\)nd, \(3\)rd, \(\ldots\), \(n\)th order \(=2\), \(3\), \(4\), \(\ldots\), \(n+1\). Hence the number of constants in all three coefficients \(=6\), \(9\), \(12\), \(\ldots\), \(3n+3\). As long as these \(3n+3\) constants in the general expression for a line of the \(n\)th order remain undetermined, the shape, size, and position of the line relative to the fundamental triangle also remain undetermined. Without reducing this indeterminacy at all, however, we can always decrease the number of undetermined constants by \(4\) by introducing a new variable. Thus the \(6\) constants in the general expression for the straight line (\Go{en-1.1-s38}{§ 38}) were reduced to \(2\) (\Go{en-1.1-s40}{§ 40}), and the \(9\) constants for lines of the second order (\Go{en-1.1-s59}{§ 59}) to \(5\) (\Go{en-1.1-s60}{§ 60}). To show the generality of this proposition, substitute \(\frac{\zeta x+\eta}{x+\vartheta}\) for \(v\) in the general expression of the \(n\)th order,
\[(a+a'v+\ldots+a^{(n)}v^{n})A+(b+\ldots+b^{(n)}v^{n})B+(c+\ldots+c^{(n)}v^{n})C\]
where \(x\) is the new variable and \(\zeta\), \(\eta\), \(\vartheta\) are constants still to be determined. To clear the fractions, multiply the expression by \((x+\vartheta)^{n}\) and then arrange the three coefficients in powers of \(x\). We thus get an expression of the same form as before,
\[(\alpha+\alpha'x+\ldots+\alpha^{(n)}x^{n})A+(\beta+\ldots+\beta^{(n)}x^{n})B+(\gamma+\ldots+\gamma^{(n)}x^{n})C\]
in which the \(3n+3\) constants \(\alpha\), \(\alpha'\), \(\ldots\), \(\alpha^{(n)}\), \(\beta\), \(\ldots\), \(\beta^{(n)}\), \(\gamma\), \(\ldots\), \(\gamma^{(n)}\) are known functions of the \(3n+3\) former constants \(a\), \(a'\), \(\ldots\), \(c^{(n)}\) and of the \NFolio{MB1}{92}three new ones \(\zeta\), \(\eta\), \(\vartheta\). Now divide the transformed expression by one of its constants, for example \(\alpha\). Unity takes the place of \(\alpha\), and the other \(3n+2\) constants become the previous ones divided by \(\alpha\). The three quantities \(\zeta\), \(\eta\), \(\vartheta\), which are quite independent of the shape and position of the curve, can now be chosen so that the same number of the remaining \(3n+2\) constants take definite numerical values. Only \(3n-1\) undetermined constants therefore remain. The number cannot be reduced further, because no more than three arbitrary constants can be included in the substitution \(\frac{\zeta x+\eta}{x+\vartheta}\) made for the variable \(v\).

\SecKey{1.1-s70}§ 70. This also lets us answer the question of how many points chosen at will must be given to determine completely a line of the \(n\)th order drawn through them. For if the point
\[fA+gB+hC\]
is to lie on the line
\[(\alpha+\alpha'x+\ldots)A+(\beta+\beta'x+\ldots)B+(\gamma+\gamma'x+\ldots)C\]
then by \Go{en-1.1-s24}{§ 24}, \emph{a}, we have the two equations
\[\frac{\alpha+\alpha'x+\ldots}{f}=\frac{\beta+\beta'x+\ldots}{g}=\frac{\gamma+\gamma'x+\ldots}{h}\]
from which, after eliminating \(x\), we get the necessary relation between the constants in the expression for the line and the coefficients in the expression for the point. In the same way, for every new point through which the line is to pass we get a new relation of this kind. Now the number of constants in the general expression for a line of the \(n\)th order can always be brought to \(3n-1\), and to determine \(3n-1\) quantities the same number of equations between them are needed. It follows that in general there is always one and no more than one line of the \(n\)th order that can be drawn through \(3n-1\) points chosen arbitrarily.

Thus a line of the first order is completely determined by \(2\) points, a line of the second order by \(5\), of the third by \(8\), of the fourth by \(11\), and so on.

Thus it is only for the first and second orders that the new classification of lines into orders agrees in this respect with the one known until now. For in the latter classification, determining a line of the third order requires \(9\) points, a line of the \NFolio{MB1}{93}fourth order as many as \(14\) points, and in general a line of the \(n\)th order \(\frac{1}{2}n(n+3)\) points. This is
\[\frac{1}{2}n(n+3)-(3n-1)=\frac{1}{2}(n-1)(n-2)\]
more points than in the new classification, a difference that vanishes only for \(n=1\) and \(n=2\). The reason for this difference is that, as we will see later, an equation of the same order corresponds to every expression of the third or a higher order, but conversely not every equation of an order above the second can be converted into an expression with rational coefficients.

\SecKey{1.1-s71}§ 71. The way in which we reduced the general expression for a line of the second order to a very simple form (\Go{en-1.1-s61}{§ 61}) merely by introducing other fundamental points can also be used for expressions for lines of higher orders. The only difference is that with each higher order the number of fixed points to which the moving point tracing the curve is referred increases by one. In fact, if we treat higher powers of \(v\) as we did there and set
\[\begin{aligned}a'''A+b'''B+c'''C&=d_{\prime}D_{\prime},\\a''''A+b''''B+c''''C&=e_{\prime}E_{\prime},\end{aligned}\]
and so on, the general expression for a line of the third order becomes
\[a_{\prime}A_{\prime}+b_{\prime}vB_{\prime}+c_{\prime}v^{2}C_{\prime}+d_{\prime}v^{3}D_{\prime}\]
and for one of the fourth order,
\[a_{\prime}A_{\prime}+b_{\prime}vB_{\prime}+c_{\prime}v^{2}C_{\prime}+d_{\prime}v^{3}D_{\prime}+e_{\prime}v^{4}E_{\prime}\]
and so on.

These very simple expressions are particularly useful for drawing lines of any higher order by continuing the procedure by which lines of the second order were constructed in \Go{en-1.1-s65}{§ 65}. Let \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) (\Go{en-fig-MB1_094.11}{Fig. 11}) be the points contained in the expression to be constructed,
\[aA+bvB+cv^{2}C+dv^{3}D+ev^{4}E+\ldots.\]
Draw the straight lines \(AB\), \(BC\), \(CD\), \(DE\), \(\ldots\) and take on them the points
\[aA+bB,\quad bB+cC,\quad cC+dD,\quad dD+eE\]
and so on.

\NFolio{MB1}{94}Further let \(B'\) be any point of the straight line \(AB\) and set it
\[\equiv aA+bvB.\]
From this we can determine by \Go{en-1.1-s65}{§ 65} the point
\[C'\equiv bB+cvC\]
on \(BC\). For in \Go{en-fig-MB1_089.10}{Fig. 10} we had
\[H\equiv aA+bB,\quad G\equiv bB+cC\]
and from the straight line \(CZ\), which met \(AB\) at
\[Z\equiv aA+bvB,\]
simply by drawing straight lines we found the straight line \(AX\), which met \(BC\) at the point
\[X\equiv bB+cvC.\]
In exactly the same way, using this point, which is called \(C'\) in \Go{en-fig-MB1_094.11}{Fig. 11}, and with the help of the points \(bB+cC\) and \(cC+dD\), we can find on \(CD\) the point
\[D'\equiv cC+dvD\]
and go on in this way to the points
\[E'\equiv dD+evE,\quad F',\ldots.\]

\Figs{\OneFig{MB1_094.11}{11}}
Now from this we have
\[aA+bvB+cv^{2}C=(a+bv)B'+cv^{2}C=aA+v(b+cv)C'\]
and hence \(\equiv\) the intersection of the straight lines \(B'C\) and \(AC'\), which we will call \(C''\). Also
\[\begin{gathered}aA+bvB+cv^{2}C+dv^{3}D\\=(a+bv+cv^{2})C''+dv^{3}D=(a+bv)B'+v^{2}(c+dv)D',\end{gathered}\]
and hence \(\equiv\) the intersection of the straight lines \(C''D\) and \(B'D'\), which we will call \(D''\). Likewise we then find
\[aA+bvB+cv^{2}C+dv^{3}D+ev^{4}E\]
as the intersection \(E''\) of the straight lines \(D''E\) and \(C''E'\),
\[aA+bvB+\ldots+fv^{5}F\]
as the intersection \(F''\) of the straight lines \(E''F\) and \(D''F'\), and so on.

Thus once the points \(A\), \(B\), \(C\), \(\ldots\), \(aA+bB\), \(bB+cC\), \(\ldots\) are determined and we have thus constructed the constants that occur in the expressions, for all points \(B'\) of the straight line \NFolio{MB1}{95}\(aA+bvB\), and therefore for all values of the variable \(v\), we can find the corresponding points \(C''\), \(D''\), \(\ldots\) on the lines of higher orders
\[aA+\ldots+cv^{2}C,\quad aA+\ldots+dv^{3}D,\ldots\]
\Sp{simply by drawing straight lines}.

\ShortRule
\Head{\HeadMark{1.1-h442}{Chapter Six. On Contact, Remarkable Points, and Infinite Branches of Curved Lines in Planes}Chapter Six.\NL On Contact, Remarkable Points, and Infinite Branches of Curved Lines in Planes.}
\SecKey{1.1-s72}§ 72. All the investigations in this chapter aim to solve the following problem.

For a given point of a given curve, find another, simpler curve or a straight line that comes as close as possible to the given curve at that point, so as to learn about the character of the given curve there from the character of the simpler curve at that spot and its position relative to the given curve.

The more important these investigations are in the theory of curves, the less superfluous it may be to show how the new calculus can be applied here too.

\SecKey{1.1-s73}§ 73. Let
\[pA+qB+rC\]
then be the given expression for a line in a plane, with \(p\), \(q\), \(r\) given functions of a variable \(v\). Let \(v\) have the definite value \(v'\) at the point of the line where its course is to be investigated. Accordingly, substitute \(v'+x\) for \(v\) so that \(x\) is the variable. Then
\[\begin{aligned}p&=p'+\frac{dp'}{dv'}x+\frac{d^{2}p'}{2dv'^{2}}x^{2}+\ldots\\q&=q'+\frac{dq'}{dv'}x+\frac{d^{2}q'}{2dv'^{2}}x^{2}+\ldots\\r&=r'+\frac{dr'}{dv'}x+\frac{d^{2}r'}{2dv'^{2}}x^{2}+\ldots\end{aligned}\]
\NFolio{MB1}{96}where \(p'\), \(q'\), \(r'\) denote the same functions of \(v'\) as \(p\), \(q\), \(r\) are of \(v\).

Now substitute these series for \(p\), \(q\), \(r\) in the expression, arrange it in powers of \(x\), and then set
\[\begin{gathered}p'A+q'B+r'C=\mathfrak{a}\mathfrak{A}\\\frac{dp'}{dv'}A+\frac{dq'}{dv'}B+\frac{dr'}{dv'}C=\mathfrak{b}\mathfrak{B}\\\frac{d^{2}p'}{2dv'^{2}}A+\frac{d^{2}q'}{2dv'^{2}}B+\frac{d^{2}r'}{2dv'^{2}}C=\mathfrak{c}\mathfrak{C}\end{gathered}\]
and so on, so that
\[\mathfrak{a}=p'+q'+r',\quad\mathfrak{b}=\frac{d\mathfrak{a}}{dv'},\quad\mathfrak{c}=\frac{d^{2}\mathfrak{a}}{2dv'^{2}},\ldots\]
This gives the expression the form of a series,
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x^{2}\mathfrak{C}+\mathfrak{d}x^{3}\mathfrak{D}+\ldots\tag{\(N\)}\]
which will have \(n+1\) terms if the line belongs to the \(n\)th order.

The first term, \(\mathfrak{a}\mathfrak{A}\equiv\mathfrak{A}\), is simply the point of the curve under consideration, since there we have \(v=v'\) and hence \(x=0\). Thus the smaller we take \(x\), the closer the point expressed by the series will lie to the point \(\mathfrak{A}\). At the same time the terms involving higher powers of \(x\) will have less influence in determining such a point. By omitting these terms we therefore get expressions for other simpler lines that come as close as possible to the curve \((N)\) at \(\mathfrak{A}\).

\SecKey{1.1-s74}§ 74. Accordingly, take the first two, three, four, etc. terms of the series together to form the expressions
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}\tag*{I)}\]
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x^{2}\mathfrak{C}\tag*{II)}\]
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x^{2}\mathfrak{C}+\mathfrak{d}x^{3}\mathfrak{D}\tag*{III)}\]
and so on, where the numbers attached also denote the orders of the lines expressed.

Now for an infinitely small value of \(x\), which we will call \(i\), let the corresponding points on lines I), II), III), \(\ldots\) be \(\mathfrak{B}'\), \(\mathfrak{C}'\), \(\mathfrak{D}'\), \(\ldots\) (\Go{en-fig-MB1_097.12}{Fig. 12}), so that
\[\begin{aligned}\mathfrak{B}'&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B},\\\mathfrak{C}'&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B}+\mathfrak{c}i^{2}\mathfrak{C},\\\mathfrak{D}'&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B}+\mathfrak{c}i^{2}\mathfrak{C}+\mathfrak{d}i^{3}\mathfrak{D},\text{ etc.}\end{aligned}\]
\NFolio{MB1}{97}From this it follows that
\[\begin{aligned}\mathfrak{C}'&\equiv(\mathfrak{a}+\mathfrak{b}i)\mathfrak{B}'+\mathfrak{c}i^{2}\mathfrak{C},\\\mathfrak{D}'&\equiv(\mathfrak{a}+\mathfrak{b}i+\mathfrak{c}i^{2})\mathfrak{C}'+\mathfrak{d}i^{3}\mathfrak{D},\end{aligned}\]
and so on, or more briefly, since only the ratios of the coefficients to one another ever matter and \(i\) is infinitely small,
\[\mathfrak{B}'\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B},\quad\mathfrak{C}'\equiv\mathfrak{a}\mathfrak{B}'+\mathfrak{c}i^{2}\mathfrak{C},\quad\mathfrak{D}'\equiv\mathfrak{a}\mathfrak{C}'+\mathfrak{d}i^{3}\mathfrak{D},\ldots\]
Likewise, if for \(x=-i\) the corresponding points on lines I), II), III), \(\ldots\) are denoted by \(\mathfrak{B}_{\prime}\), \(\mathfrak{C}_{\prime}\), \(\mathfrak{D}_{\prime}\), \(\ldots\), we get
\[\mathfrak{B}_{\prime}\equiv\mathfrak{a}\mathfrak{A}-\mathfrak{b}i\mathfrak{B},\quad\mathfrak{C}_{\prime}\equiv\mathfrak{a}\mathfrak{B}_{\prime}+\mathfrak{c}i^{2}\mathfrak{C},\quad\mathfrak{D}_{\prime}\equiv\mathfrak{a}\mathfrak{C}_{\prime}-\mathfrak{d}i^{3}\mathfrak{D},\ldots\]
Thus, as we see by resolving these formulas into proportions (\Go{en-1.1-s21}{§ 21}), the points are situated as follows.

\Figs{\OneFig{MB1_097.12}{12}}
1) \(\mathfrak{B}'\) and \(\mathfrak{B}_{\prime}\) lie on the straight line \(\mathfrak{A}\mathfrak{B}\) infinitely close to \(\mathfrak{A}\), but on opposite sides of this point.

2) \(\mathfrak{C}'\) and \(\mathfrak{C}_{\prime}\) lie on the straight lines \(\mathfrak{B}'\mathfrak{C}\) and \(\mathfrak{B}_{\prime}\mathfrak{C}\) at a distance of an infinitesimal of the second order from \(\mathfrak{B}'\) and \(\mathfrak{B}_{\prime}\), both toward \(\mathfrak{C}\) or both away from \(\mathfrak{C}\), hence always on the same side of line \(\mathfrak{B}_{\prime}\mathfrak{A}\mathfrak{B}'\), or I).

3) \(\mathfrak{D}'\) and \(\mathfrak{D}_{\prime}\) lie on the straight lines \(\mathfrak{C}'\mathfrak{D}\) and \(\mathfrak{C}_{\prime}\mathfrak{D}\) at a distance of an infinitesimal of the third order from \(\mathfrak{C}'\) and \(\mathfrak{C}_{\prime}\), one toward \(\mathfrak{D}\) and the other away from \(\mathfrak{D}\), hence on opposite sides of line \(\mathfrak{C}_{\prime}\mathfrak{A}\mathfrak{C}'\), or II), and so on.

\SecKey{1.1-s75}§ 75. \Sp{Lemma}. Suppose that of three points \(A\), \(M\), \(N\), the point \(M\) is separated from \(A\) by an infinitesimal of the first order, and \(N\) from \(M\) by an infinitesimal of the second, third, fourth, etc. order. Then \(N\) is likewise separated from \(A\) by an infinitesimal of the first order. If at the same time the angles \(AMN\) and \(ANM\) are of finite magnitude, then \(AM\) and \(AN\) can be considered the elements of two curves that have contact at \(A\) \NFolio{MB1}{98}of the first, second, third, etc. order.

More generally, if \(m\) and \(n\) are positive integers and \(AM\) is of the \(m\)th order and \(MN\) of the \((m+n)\)th order, then \(AN\) too is of the \(m\)th order. Under the same assumption that \(AMN\) and \(ANM\) are finite angles, the contact of the two curves that have \(AM\) and \(AN\) as their elements is, by analogy, of the \(\frac{n}{m}\)th order.

\SecKey{1.1-s76}§ 76. With the help of this proposition, which, even if it has not yet been put this way, will at once be clear to anyone who understands the abbreviated language of higher analysis, we now see the following.

1) The distances \(\mathfrak{A}\mathfrak{B}'\), \(\mathfrak{A}\mathfrak{C}'\), \(\mathfrak{A}\mathfrak{D}'\), \(\ldots\), \(\mathfrak{A}\mathfrak{B}_{\prime}\), \(\mathfrak{A}\mathfrak{C}_{\prime}\), \(\mathfrak{A}\mathfrak{D}_{\prime}\), \(\ldots\) are of the first order. The distances \(\mathfrak{B}'\mathfrak{C}'\), \(\mathfrak{B}'\mathfrak{D}'\), \(\ldots\), \(\mathfrak{B}_{\prime}\mathfrak{C}_{\prime}\), \(\mathfrak{B}_{\prime}\mathfrak{D}_{\prime}\), \(\ldots\) are of the second, those \(\mathfrak{C}'\mathfrak{D}'\), \(\ldots\), \(\mathfrak{C}_{\prime}\mathfrak{D}_{\prime}\), \(\ldots\) of the third, and so on.

2) Since the mutual inclinations of the straight lines \(\mathfrak{A}\mathfrak{B}\), \(\mathfrak{A}\mathfrak{C}\), \(\mathfrak{A}\mathfrak{D}\), \(\ldots\) are also to be taken as finite, all the lines I), II), III), \(\ldots\), \((N)\) touch one another at \(\mathfrak{A}\). The contact of line I) with each of the others II), III), \(\ldots\), \((N)\) is of the first order. The contact of line II) with III), \(\ldots\), \((N)\) is of the second, that of line III) with each of the lines that follow is of the third, and so on.

3) On each of these lines, the parts immediately before and after the contact lie on opposite sides of every straight line that passes through \(\mathfrak{A}\) and is inclined at a finite angle to \(\mathfrak{A}\mathfrak{B}\), or, as we will put it for short, on opposite sides of the point \(\mathfrak{A}\).

4) The lines II), III), \(\ldots\), \((N)\) near \(\mathfrak{A}\) all lie on the same side of line I). Likewise, III) has all the lines that follow on the same side of it, and so on for every line of higher odd order. Every line of even order, such as II), is crossed at \(\mathfrak{A}\) by all the lines that follow. Even then, those parts of the later lines that lie on the same side of \(\mathfrak{A}\) as one another also lie on one and the same side of II).

\SecKey{1.1-s77}§ 77. From now on we will deal only with line I), the straight-line tangent. Its expression is \(\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}\).

Substituting the values from \Go{en-1.1-s73}{§ 73} for \(\mathfrak{a}\mathfrak{A}\) and \(\mathfrak{b}\mathfrak{B}\) gives \NFolio{MB1}{99}\[(p'+\frac{dp'}{dv'}x)A+(q'+\frac{dq'}{dv'}x)B+(r'+\frac{dr'}{dv'}x)C\]
as the general expression for the straight-line tangent to the curve
\[pA+qB+rC\]
at the point where \(v=v'\).

If
\[\frac{dp'}{dv'}+\frac{dq'}{dv'}+\frac{dr'}{dv'}=0\]
and hence \(\mathfrak{b}=0\), then \(\mathfrak{B}\) is a point at infinity. The tangent is a line through \(\mathfrak{A}\), parallel to the direction determined by \(\mathfrak{B}\), and so can be constructed, although its individual points cannot be found from the expression \(\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}\) and require the one referred back to \(A\), \(B\), \(C\). The same holds for the expressions for tangent lines of higher orders. If, for example, in the expression
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x^{2}\mathfrak{C}\]
one of the sums of differential quotients represented by \(\mathfrak{b}\) and \(\mathfrak{c}\) is equal to \(0\), or both sums are at once, so that the points \(\mathfrak{B}\) and \(\mathfrak{C}\) are at infinity, there is nonetheless a tangent line of the second order. To construct such a line, however, we must first refer the expression to \(A\), \(B\), \(C\). If \(\mathfrak{a}=0\) and hence \(\mathfrak{A}\) is at infinity, the tangent becomes an asymptote, about which more will be said later.

It is different if the three differential quotients that make up one of the sums \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) are each individually equal to \(0\), as for example when
\[\frac{dp'}{dv'}=0,\quad\frac{dq'}{dv'}=0,\quad\frac{dr'}{dv'}=0.\]
For then the corresponding term \(\mathfrak{b}x\mathfrak{B}\) must be taken to be absent altogether. Only the first term \(\mathfrak{a}\mathfrak{A}\) cannot be lost in this way. For if \(p'\), \(q'\), \(r'\) were all equal to \(0\) at once, each of the three coefficients \(p\), \(q\), \(r\) would have to contain the factor \(v-v'\), contrary to the assumption made in \Go{en-1.1-s66}{§ 66}.

\SecKey{1.1-s78}§ 78. A curve's contact with a straight line is in general of the first order, but at particular places on the curve it may be of another order. Such places, or so-called \Sp{remarkable points}, occur when one or several terms at the beginning of the series \((N)\), \NFolio{MB1}{100}always excepting \(\mathfrak{a}\mathfrak{A}\), are lost in the way just described, so that the third term actually present contains a power of \(x\) higher than the second. The second term present may still contain the first power as usual, or it too may contain a higher power.

Suppose, for example, that the term \(\mathfrak{c}x^{2}\mathfrak{C}\) is absent, so that the series begins with
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{d}x^{3}\mathfrak{D}+\ldots.\tag{\(N\)}\]
Using the notation of \Go{en-1.1-s74}{§ 74}, we find
\[\begin{aligned}\mathfrak{B}'&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B},\quad&\mathfrak{D}'&\equiv\mathfrak{a}\mathfrak{B}'+\mathfrak{d}i^{3}\mathfrak{D},\\\mathfrak{B}_{\prime}&\equiv\mathfrak{a}\mathfrak{A}-\mathfrak{b}i\mathfrak{B},\quad&\mathfrak{D}_{\prime}&\equiv\mathfrak{a}\mathfrak{B}_{\prime}-\mathfrak{d}i^{3}\mathfrak{D}.\end{aligned}\]
The points \(\mathfrak{D}'\), \(\mathfrak{D}_{\prime}\) are therefore only an infinitesimal of the third order away from the points \(\mathfrak{B}'\), \(\mathfrak{B}_{\prime}\) of the line \(\mathfrak{A}\mathfrak{B}\), or the straight-line tangent, and lie on opposite sides of this line (\Go{en-fig-MB1_100.13}{Fig. 13}). Thus the curve \(\mathfrak{D}_{\prime}\mathfrak{A}\mathfrak{D}'\) expressed by the first three terms of \((N)\) crosses the tangent at \(\mathfrak{A}\), so it has a \Sp{point of inflection} there and the contact is of the second order (\Go{en-1.1-s75}{§ 75}). But the same will hold for the curve \((N)\) itself, since near \(\mathfrak{A}\) it is only an infinitesimal of a still higher order away from \(\mathfrak{D}_{\prime}\mathfrak{A}\mathfrak{D}'\).

\Figs{\OneFig{MB1_100.13}{13}}
\SecKey{1.1-s79}§ 79. Let us now assume that the term \(\mathfrak{b}x\mathfrak{B}\) is lost and the series therefore begins with
\[\mathfrak{a}\mathfrak{A}+\mathfrak{c}x^{2}\mathfrak{C}+\mathfrak{d}x^{3}\mathfrak{D}+\ldots.\tag{\(N\)}\]
Then for an infinitesimal \(x\) we have
\[\begin{aligned}\mathfrak{C}'&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i^{2}\mathfrak{C},\quad&\mathfrak{D}'&\equiv\mathfrak{a}\mathfrak{C}'+\mathfrak{d}i^{3}\mathfrak{D},\\\mathfrak{C}_{\prime}&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i^{2}\mathfrak{C},\quad&\mathfrak{D}_{\prime}&\equiv\mathfrak{a}\mathfrak{C}_{\prime}-\mathfrak{d}i^{3}\mathfrak{D}.\end{aligned}\]
The points \(\mathfrak{C}'\), \(\mathfrak{C}_{\prime}\) thus coincide at a point on the straight line \(\mathfrak{A}\mathfrak{C}\) an infinitesimal of the second order away from \(\mathfrak{A}\). The points \(\mathfrak{D}'\), \(\mathfrak{D}_{\prime}\) are an infinitesimal of the third order away from it, one toward \(\mathfrak{D}\), the other away from \(\mathfrak{D}\) (\Go{en-fig-MB1_101.14}{Fig. 14}). Here, then, \(\mathfrak{A}\mathfrak{C}\) is the tangent to the curve \(\mathfrak{D}_{\prime}\mathfrak{A}\mathfrak{D}'\) and hence also to the curve \((N)\) at \(\mathfrak{A}\). The contact, however, is of order \(\frac{1}{2}\), and is such that the parts immediately before and after the contact lie on the same side of the point \(\mathfrak{A}\) and on opposite sides of the tangent \(\mathfrak{A}\mathfrak{C}\). \NFolio{MB1}{101}The curve therefore has a so-called \Sp{cusp} or \Sp{point of return of the first kind}.

\SecKey{1.1-s80}§ 80. Suppose that the term \(\mathfrak{b}x\mathfrak{B}\) is again absent and that the term \(\mathfrak{d}x^{3}\mathfrak{D}\) is absent as well, so that the series begins with
\[\mathfrak{a}\mathfrak{A}+\mathfrak{c}x^{2}\mathfrak{C}+\mathfrak{e}x^{4}\mathfrak{E}+\ldots.\tag{\(N\)}\]

Here, if we set \(x^{2}=y\), the first three terms give the expression for a line of the second order that touches the straight line \(\mathfrak{A}\mathfrak{C}\) at the point \(\mathfrak{A}\), but goes on from \(\mathfrak{A}\) on one side only, since \(y\) cannot become negative. For the same reason the curve \((N)\) would also be interrupted at \(\mathfrak{A}\) if the following terms of its expression contained only even powers of \(x\). But then substituting \(y\) for \(x^{2}\) would reduce it to order \(\frac{1}{2}n\), contrary to \Go{en-1.1-s66}{§ 66}. Suppose, then, that the next term after \(\mathfrak{e}x^{4}\mathfrak{E}\) with an odd power, \(\mathfrak{f}x^{5}\mathfrak{F}\), is actually present. Then if we mark the letters \(\mathfrak{E}\) and \(\mathfrak{F}\) with primes in the same sense as before, we get
\[\begin{aligned}\mathfrak{C}'\equiv\mathfrak{C}_{\prime}&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i^{2}\mathfrak{C},\quad&\mathfrak{E}'\equiv\mathfrak{E}_{\prime}&\equiv\mathfrak{a}\mathfrak{C}'+\mathfrak{e}i^{4}\mathfrak{E},\\\mathfrak{F}'&\equiv\mathfrak{a}\mathfrak{E}'+\mathfrak{f}i^{5}\mathfrak{F},\quad&\mathfrak{F}_{\prime}&\equiv\mathfrak{a}\mathfrak{E}'-\mathfrak{f}i^{5}\mathfrak{F}.\end{aligned}\]

\Figs{\OneFig{MB1_101.14}{14}}
Thus (\Go{en-fig-MB1_101.15}{Fig. 15}) \(\mathfrak{A}\mathfrak{C}'\), along \(\mathfrak{A}\mathfrak{C}\), is of the second order, and \(\mathfrak{C}'\mathfrak{E}'\), along \(\mathfrak{C}'\mathfrak{E}\), of the fourth order. Both \(\mathfrak{E}'\mathfrak{F}'\) and \(\mathfrak{E}'\mathfrak{F}_{\prime}\), which extend on opposite sides of \(\mathfrak{E}'\) along \(\mathfrak{E}'\mathfrak{F}\), are of the fifth order. It follows that \(\mathfrak{F}'\) and \(\mathfrak{F}_{\prime}\) lie on the same side of \(\mathfrak{A}\mathfrak{C}\) and are separated from \(\mathfrak{C}'\) by an infinitesimal of the fourth order. The parts of the curve \(\mathfrak{F}_{\prime}\mathfrak{A}\mathfrak{F}'\) immediately before and after \(\mathfrak{A}\) therefore lie on the same side both of the point \(\mathfrak{A}\) and of the straight line \(\mathfrak{A}\mathfrak{C}\), which is at the same time the tangent and has first-order contact with each of the two parts. Thus the curve \(\mathfrak{F}_{\prime}\mathfrak{A}\mathfrak{F}'\), and consequently the curve \((N)\) as well, has a \Sp{cusp of the second kind} at \(\mathfrak{A}\).

\Figs{\OneFig{MB1_101.15}{15}}
The line of the second order \(\mathfrak{A}\mathfrak{E}'\) passes between the two branches \(\mathfrak{A}\mathfrak{F}'\) and \(\mathfrak{A}\mathfrak{F}_{\prime}\) that meet to form this cusp. Its contact with each of the two branches, \NFolio{MB1}{102}and hence the contact of the branches with one another, is of order \(\frac{3}{2}\).

\SecKey{1.1-s81}§ 81. Let the first three terms of the series now have the general form
\[\mathfrak{a}\mathfrak{A}+\mathfrak{g}x^{g}\mathfrak{G}+\mathfrak{h}x^{h}\mathfrak{H}+\ldots\tag{\(N\)}\]
where \(g\) and \(h\) are positive integers and \(g<h\). Then we can see the following by proceeding just as we did in the particular cases above.

1) The straight line \(\mathfrak{A}\mathfrak{G}\) touches the curve \((N)\) at \(\mathfrak{A}\).

2) The parts of the curve immediately before and after \(\mathfrak{A}\) lie on the same side of this point (as in \Go{en-fig-MB1_101.14}{Figs. 14} and \Go{en-fig-MB1_101.15}{15}) or on opposite sides of it (as in \Go{en-fig-MB1_097.12}{Figs. 12} and \Go{en-fig-MB1_100.13}{13}), according as \(g\) is even or odd. They also lie on the same side of the tangent \(\mathfrak{A}\mathfrak{G}\) (as in \Go{en-fig-MB1_097.12}{Figs. 12} and \Go{en-fig-MB1_101.15}{15}) or on opposite sides (as in \Go{en-fig-MB1_100.13}{Figs. 13} and \Go{en-fig-MB1_101.14}{14}), according as \(h\) is even or odd.

3) The curve's contact with \(\mathfrak{A}\mathfrak{G}\) is of order \(\frac{h}{g}-1\).

\SecKey{1.1-s82}§ 82. These rules about the existence and nature of remarkable points hold, however, only under the assumption tacitly made until now that the first three points actually present in the series are distinct and do not lie on a straight line. For if, for example, \(\mathfrak{G}\) is identical with \(\mathfrak{A}\), the beginning of the series reduces to
\[(\mathfrak{a}+\mathfrak{g}x^{g})\mathfrak{A}+\mathfrak{h}x^{h}\mathfrak{H}=\mathfrak{a}\mathfrak{A}+\mathfrak{h}x^{h}\mathfrak{H}\]
since we are dealing here only with infinitesimal values of the variable, and for such values \(\mathfrak{g}x^{g}\) vanishes compared with \(\mathfrak{a}\). Or if \(\mathfrak{H}\) is identical with \(\mathfrak{G}\), then for the same reason the series begins with
\[\mathfrak{a}\mathfrak{A}+(\mathfrak{g}x^{g}+\mathfrak{h}x^{h})\mathfrak{G}=\mathfrak{a}\mathfrak{A}+\mathfrak{g}x^{g}\mathfrak{G}.\]
But if \(\mathfrak{H}\) lies on a straight line with \(\mathfrak{A}\) and \(\mathfrak{G}\), let
\[\mathfrak{h}\mathfrak{H}=\mathfrak{a}'\mathfrak{A}+\mathfrak{g}'\mathfrak{G}\]
and the beginning of the series becomes
\[(\mathfrak{a}+\mathfrak{a}'x^{h})\mathfrak{A}+(\mathfrak{g}x^{g}+\mathfrak{g}'x^{h})\mathfrak{G}\]
which reduces to \(\mathfrak{a}\mathfrak{A}+\mathfrak{g}x^{g}\mathfrak{G}\), as before. In each of these cases, then, the first three terms merge into two, and we have to go farther along the series and take as the third term the first of the subsequent terms whose point \NFolio{MB1}{103}neither coincides with either of the first two points, \(\mathfrak{A}\) and \(\mathfrak{G}\) or \(\mathfrak{H}\), nor lies on a straight line with them.

This also shows how remarkable points can occur without one or several terms dropping out at the beginning of the series. Thus the point of inflection in \Go{en-1.1-s78}{§ 78} also occurs when \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) lie on a straight line. The cusp of the first kind in \Go{en-1.1-s79}{§ 79} also occurs when \(\mathfrak{A}\) and \(\mathfrak{B}\) are identical, and the cusp of the second kind in \Go{en-1.1-s80}{§ 80} occurs when \(\mathfrak{A}\) and \(\mathfrak{B}\) are identical and \(\mathfrak{A}\), \(\mathfrak{C}\), \(\mathfrak{D}\) lie on a straight line\Fn{If we take from \Go{en-1.1-s73}{§ 73} the expressions for the points \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\mathfrak{D}\) referred to \(A\), \(B\), \(C\), then with the help of \Go{en-1.1-s43}{§§ 43} and \Go{en-1.1-s24}{24}, \emph{a}, we can write these conditions as equations as follows. \NPar The curve \(pA+qB+rC\) has a point of inflection for \(v=v'\) if for this value of \(v\) we have
\[d^{2}p(qdr-rdq)+d^{2}q(rdp-pdr)+d^{2}r(pdq-qdp)=0.\]
It has a cusp of the first kind if
\[qdr=rdq\text{ and }rdp=pdr\]
(and hence also \(pdq=qdp\)), and a cusp of the second kind if
\[qdr=rdq,\quad rdp=pdr\]
and
\[d^{3}p(qd^{2}r-rd^{2}q)+d^{3}q(rd^{2}p-pd^{2}r)+\ldots=0.\]
}. For in general we will have to take
\[\mathfrak{a}\mathfrak{A}+\mathfrak{g}x^{g}\mathfrak{G}+\mathfrak{h}x^{h}\mathfrak{H}\]
as the beginning of the series if, of the points following \(\mathfrak{A}\), \(\mathfrak{G}\) is the first distinct from \(\mathfrak{A}\), and if, of the points following \(\mathfrak{G}\), \(\mathfrak{H}\) is the first that neither coincides with either \(\mathfrak{A}\) or \(\mathfrak{G}\) nor lies on a straight line with \(\mathfrak{A}\) and \(\mathfrak{G}\).

\ShortRule
\SecKey{1.1-s83}§ 83. I believe I have now explained the main circumstances of contact between curved lines and the chief features of their remarkable points. But let me treat the same subjects in another way. It calls for somewhat more preparation, but it has the advantage of being easier to visualize and sheds a clearer light in particular on the nature of the remarkable points. This other way of presenting the subject will also give me a chance to say something about the still unmentioned points at which two or more branches of the curve intersect, and which are called double, triple, etc. points.

I start here from the following definition of contact.

\NFolio{MB1}{104}If two lines intersect at two, three, four, etc. points, and one line or both lines at once are changed in such a way that the points of intersection move closer and closer together, then at the moment when they coincide we say that the lines have contact of the first, second, third, etc. order.

\SecKey{1.1-s84}§ 84. In place of the expression \((N)\) in \Go{en-1.1-s73}{§ 73}, consider first the following expression
\[\begin{gathered}\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x(x-i)\mathfrak{C}+\mathfrak{d}x(x-i)(x-i')\mathfrak{D}\\+\mathfrak{e}x(x-i)(x-i')(x-i'')\mathfrak{E}+\ldots,\end{gathered}\tag{\(N^{*}\)}\]
where \(i\), \(i'\), \(i''\), \(\ldots\) are finite, constant quantities, which, to be definite, we take to be positive and to satisfy \(i<i'<i''<\ldots\).

Further, let \(\mathfrak{A}'\), \(\mathfrak{A}''\), \(\mathfrak{A}'''\), \(\ldots\) (\Go{en-fig-MB1_104.16}{Fig. 16}) be the respective points of the curve at which the variable \(x\) becomes equal to these quantities in order, so that
\[\begin{aligned}\mathfrak{A}'&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B},\\\mathfrak{A}''&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i'\mathfrak{B}+\mathfrak{c}i'(i'-i)\mathfrak{C},\\\mathfrak{A}'''&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i''\mathfrak{B}+\mathfrak{c}i''(i''-i)\mathfrak{C}+\mathfrak{d}i''(i''-i)(i''-i')\mathfrak{D},\end{aligned}\]
and so on.

\Figs{\OneFig{MB1_104.16}{16}}
Now, as in \Go{en-1.1-s74}{§ 74}, take the first two, three, four, etc. terms of the expression \((N^{*})\) in succession to form the expressions
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}\tag*{I*)}\]
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x(x-i)\mathfrak{C}\tag*{II*)}\]
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x(x-i)\mathfrak{C}+\mathfrak{d}x(x-i)(x-i')\mathfrak{D}\tag*{III*)}\]
and so on. They will belong to lines of the first, second, third, etc. order as indicated by the numbers beside them.

The expression I*) now reduces to \(\mathfrak{A}\) and \(\mathfrak{A}'\) for \(x=0\) and for \(i\). The expression II*) reduces to \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{A}''\) for \(x=0\), \(i\) and \(i'\). The expression III*) reduces to \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{A}''\), \(\mathfrak{A}'''\) for \(x=0\), \(i\), \(i'\), \(i''\), and so on. Thus line I*) passes through the points \(\mathfrak{A}\) and \(\mathfrak{A}'\), line II*) through the points \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{A}''\), and line III*) also \NFolio{MB1}{105}through the point \(\mathfrak{A}'''\). In general, then, the line of the \(k\)th order passes through the first \(k+1\) points of the series \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\ldots\), and has them in common with all the lines of higher order.

The quantities \(i\), \(i'\), \(i''\), \(\ldots\), however, can always be taken so small that these are the only points in the immediate vicinity where the lines meet. At these points any two lines will actually cross, with no mere touching. We will illustrate this by comparing line II*) with any of the other lines of higher order.

Let \(P\) be the point describing the line of higher order and \(Q\) the point describing line II*). Then
\[P\equiv[\mathfrak{a}+\mathfrak{b}x+\mathfrak{c}x(x-i)]Q+x(x-i)(x-i')[\mathfrak{d}\mathfrak{D}+\mathfrak{e}(x-i'')\mathfrak{E}+\ldots]\]
is an expression that, for sufficiently small values of \(i\), \(i'\), \(i''\), \(\ldots\) and for values of \(x\) just as small or not much larger, can be taken as nearly equivalent to the expression
\[P\equiv Q+p\mathfrak{D},\text{ where }p=\mathfrak{d}x(x-i)(x-i'):\mathfrak{a}.\]

According to this last expression, \(P\) and \(Q\) lie on a straight line that can turn about \(\mathfrak{D}\). Since \(p\) is always very small, the former point is much nearer to \(Q\) than to \(\mathfrak{D}\), sometimes toward \(\mathfrak{D}\) from \(Q\), sometimes on the other side of \(Q\), according as \(p\) is positive or negative. For \(p=0\), \(P\) coincides with \(Q\). Now \(p\) passes through zero and changes sign when \(x\) goes from negative through zero to positive, and then passes through \(i\) and \(i'\) while positive, that is, at the points \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{A}''\), and nowhere else. So in the immediate vicinity the curves described by \(P\) and \(Q\) will meet only at these three points, and they will cross at each.

If we now imagine the quantities \(i\), \(i'\), \(i''\), \(\ldots\) decreasing until they vanish, the points of intersection \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{A}''\), \(\ldots\) come together into one, and the expressions I*), II*), \(\ldots\), \((N^{*})\) become I), II), \(\ldots\), \((N)\) (\Go{en-1.1-s74}{§ 74}). Thus according to the definition in \Go{en-1.1-s83}{§ 83}, the lines I), II), \(\ldots\), \((N)\) must touch one another at \(\mathfrak{A}\), and the \(k\)th of these lines has contact of the \(k\)th order with each line that follows it.

\SecKey{1.1-s85}§ 85. From that definition we can also derive very easily the remaining circumstances that occur in contacts. For two lines that intersect at several points, the two parts of one line extending beyond the first and last intersections lie on the same side of the other line if the number of intersections is even, and on different \NFolio{MB1}{106}sides if it is odd. So at the point of contact too, one line will lie entirely on one side of the other or will cross it there, according as their order of contact is odd or even.

Consider also any three of the lines I*), II*), \(\ldots\), \((N^{*})\). Call them \(K\), \(L\), \(M\) and let their orders be the \(k\)th, \(l\)th, \(m\)th, with \(k\) smaller than \(l\) and \(m\). Then the line \(K\) will intersect each of the lines \(L\) and \(M\) at the first \(k+1\) points \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\ldots\), \(\mathfrak{A}^{(k)}\) and at no more. Now if \(L\) and \(M\) lay on different sides of \(K\) before the first of these intersections \(\mathfrak{A}\), then they would also be on opposite sides of \(K\) after that intersection and each of the others, and hence after the \((k+1)\)th intersection \(\mathfrak{A}^{(k)}\) as well. But since \(L\) and \(M\) are lines of orders higher than the \(k\)th, they intersect in more than the first \(k+1\) points. For that to happen, one of these lines would have to cross \(K\) once again, which is impossible. Thus \(L\) and \(M\) must be on the same side of \(K\) before the first intersection with \(K\). For then they will also come to lie on the same side of \(K\) after the \((k+1)\)th intersection (on the same side as before, or on the opposite side, according as \(k\) is odd or even), and they can then intersect at further points without either meeting the line \(K\) again.

It follows that for any three of the lines touching at \(\mathfrak{A}\), the line of lowest order also lies outside the other two on both sides of \(\mathfrak{A}\). Cf. \Go{en-1.1-s76}{§ 76}, 4.

\SecKey{1.1-s86}§ 86. Let us now apply the same way of presenting the subject to the remarkable points considered in \Go{en-1.1-s78}{§ 78} and the following sections.

In the case considered in \Go{en-1.1-s78}{§ 78}, where \(\mathfrak{c}\mathfrak{C}=0\), the series begins with
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{d}x(x-i)(x-i')\mathfrak{D}+\ldots.\tag{\(N^{*}\)}\]

If we again denote by \(\mathfrak{A}'\), \(\mathfrak{A}''\), \(\ldots\) the points that \((N^{*})\) gives for \(x=i\), \(i'\), \(\ldots\), then we get
\[\mathfrak{A}'\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B}\]
as before, and
\[\mathfrak{A}''\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i'\mathfrak{B}.\]
Thus here the curve has \Sp{three} successive points \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{A}''\) in common with the straight line \(\mathfrak{A}\mathfrak{B}\), and it can be shown as above (\Go{en-1.1-s84}{§ 84}) that for sufficiently small values of \(i\), \(i'\), \(\ldots\), \NFolio{MB1}{107}these points are the only intersections in the immediate vicinity and are actual crossings of the two lines. \Go{en-fig-MB1_107.17}{Fig. 17} gives the construction, which becomes \Go{en-fig-MB1_100.13}{Fig. 13} when
\[i=i'=\ldots=0.\]

In the second case (\Go{en-1.1-s79}{§ 79}), where \(\mathfrak{b}\mathfrak{B}=0\), the series begins with
\[\mathfrak{a}\mathfrak{A}+\mathfrak{c}x(x-i)\mathfrak{C}+\mathfrak{d}x(x-i)(x-i')\mathfrak{D}+\ldots\]
and for \(x=0\), \(i\) and \(i'\) we get the points
\[\mathfrak{A},\quad\mathfrak{A}'\equiv\mathfrak{A},\quad\mathfrak{A}''\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i'(i'-i)\mathfrak{C}\]
so that here the curve passes twice through the point \(\mathfrak{A}\), which is therefore a \Sp{double} point of the curve. To see more precisely how the curve runs, set, as in \Go{en-1.1-s84}{§ 84},
\[\begin{gathered}\mathfrak{a}\mathfrak{A}+\mathfrak{c}x(x-i)\mathfrak{C}\equiv Q,\\{} [\mathfrak{a}+\mathfrak{c}x(x-i)]Q+x(x-i)(x-i')[\mathfrak{d}\mathfrak{D}+\ldots]\equiv P.\end{gathered}\]

\Figs{\OneFig{MB1_107.17}{17}}
Accordingly, \(Q\) is a point on the straight line \(\mathfrak{A}\mathfrak{C}\) and, if we take the ratio \(\mathfrak{c}:\mathfrak{a}\) to be positive, moves along it as follows. From \(x=-\infty\) to \(0\) it goes from \(\mathfrak{C}\) to \(\mathfrak{A}\). Then, from \(x=0\) to \(\frac{1}{2}i\), it moves to the other side of \(\mathfrak{A}\) as far as the point \(\mathfrak{a}\mathfrak{A}-\frac{1}{4}i^{2}\mathfrak{c}\mathfrak{C}\). Next, from \(x=\frac{1}{2}i\) to \(i\), it returns to \(\mathfrak{A}\), and from \(x=i\) to \(\infty\) it goes back toward \(\mathfrak{C}\). Now the point \(P\) describing the curve lies on a straight line with \(Q\) and \(\mathfrak{D}\) (or rather, with another point only a little removed from \(\mathfrak{D}\) for very small values of \(x\), \(i\), \(i'\), \(\ldots\)). It coincides with \(Q\) for \(x=0\), \(i\) and \(i'\), and crosses the straight line \(\mathfrak{A}\mathfrak{C}\) at these three places alone in the immediate vicinity. So the parts of the curve before the first and after the last intersection lie on different sides of \(\mathfrak{A}\mathfrak{C}\) but on the same side of \(\mathfrak{A}\). \Go{en-fig-MB1_107.18}{Fig. 18} shows how to construct this course. For \(i=0\) the loop at \(\mathfrak{A}\) contracts to a point, and if we also set \(i'=0\), this point merges with \(\mathfrak{A}''\) and \Go{en-fig-MB1_107.18}{Fig. 18} becomes \Go{en-fig-MB1_101.14}{Fig. 14}.

\Figs{\OneFig{MB1_107.18}{18}}
Finally, in the third case (\Go{en-1.1-s80}{§ 80}), where \(\mathfrak{b}\mathfrak{B}=0\) and \(\mathfrak{d}\mathfrak{D}=0\) and the series begins with the terms
\[\mathfrak{a}\mathfrak{A}+\mathfrak{c}x(x-i)\mathfrak{C}+\mathfrak{e}x(x-i)(x-i')(x-i'')\mathfrak{E}+\ldots,\]
the only difference from the preceding case is that after \(\mathfrak{A}''\) the straight line \(\mathfrak{A}\mathfrak{C}\) intersects the curve at the further point toward \(\mathfrak{C}\) given by
\[\mathfrak{A}'''\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i''(i''-i)\mathfrak{C}.\]
\NFolio{MB1}{108}Thus after all the intersections the curve turns back to the side of \(\mathfrak{A}\mathfrak{C}\) on which it lay before them. Cf. \Go{en-fig-MB1_108.19}{Figs. 19} and \Go{en-fig-MB1_101.15}{15}.

\Sp{Addition}. The rule laid down in \Go{en-1.1-s83}{§ 83} for determining the order of the subsequent contact from the number of initial intersections cannot be applied directly where \(\mathfrak{b}\mathfrak{B}=0\). Nevertheless here too we can get results consistent with those above (\Go{en-1.1-s79}{§ 79} and \Go{en-1.1-s80}{§ 80}) if we apply that rule somewhat differently, as follows. Call the part of the curve in \Go{en-fig-MB1_107.18}{Fig. 18} generated while the point \(Q\) moved in the direction \(\mathfrak{C}\mathfrak{A}\) the \Sp{first}, and the part generated as \(Q\) went on in the opposite direction \(\mathfrak{A}\mathfrak{C}\) the \Sp{second}. As the figure shows, the first part crosses the straight line \(\mathfrak{A}\mathfrak{C}\) only once, at \(\mathfrak{A}\), while the second crosses it twice, at \(\mathfrak{A}'\equiv\mathfrak{A}\) and \(\mathfrak{A}''\). Since the order of contact is one less than the number of crossings, the contacts of the first and second parts with \(\mathfrak{A}\mathfrak{C}\) would thus be of the \(0\)th and first orders, respectively. But this difference between the contacts is evidently only apparent and arises from the arbitrary choice of \(i\) and \(i'\). For we need only set \(i'<\frac{1}{2}i\), or take \(i\) and \(i'\) negative and \(i'\) greater in absolute value than \(i\), to make the first part cross \(\mathfrak{A}\mathfrak{C}\) twice and the second part once. So as \(i\) and \(i'\) vanish, this apparent difference will even out, and the contact of each of the two parts, the first and the second, with \(\mathfrak{A}\mathfrak{C}\) will have as its order the arithmetic mean of the previous two, which is \(\frac{1}{2}\).

\Figs{\OneFig{MB1_108.19}{19}}
In the same way we see from \Go{en-fig-MB1_108.19}{Fig. 19} that the curve of \Go{en-fig-MB1_101.15}{Fig. 15} has contact of the first order with \(\mathfrak{A}\mathfrak{C}\). For by \Go{en-fig-MB1_108.19}{Fig. 19} the contact of the first part is of the \(0\)th order and that of the second of the second order, and the arithmetic mean of \(0\) and \(2\) is \(1\).

\SecKey{1.1-s87}§ 87. Finally, suppose as in \Go{en-1.1-s81}{§ 81} that the series now begins in general with
\[\mathfrak{a}\mathfrak{A}+\mathfrak{g}x^{g}\mathfrak{G}+\mathfrak{h}x^{h}\mathfrak{H}+\ldots.\tag{\(N\)}\]
In place of \(x^{h}\) put a product of \(h\) factors \(x(x-i)(x-i')\ldots\), and in place of \(x^{g}\) the product of any \(g\) of these \(h\) factors. This gives the expression for a curve \NFolio{MB1}{109}that intersects the straight line \(\mathfrak{A}\mathfrak{G}\) \(h\) times, and hence before the first and after the last crossing lies on the same or on different sides of \(\mathfrak{A}\mathfrak{G}\), according as \(h\) is even or odd. But \(g\) of these \(h\) points of intersection are identical with \(\mathfrak{A}\), so that the curve changes its direction along \(\mathfrak{A}\mathfrak{G}\) \((g-1)\) times, once between each two successive passages through \(\mathfrak{A}\). Before the first and after the last passage through \(\mathfrak{A}\), the curve is on the same side of \(\mathfrak{A}\) for even \(g\) and on different sides for odd values.

Now if we let \(i\), \(i'\), \(\ldots\) decrease until they vanish, the \((g-1)\)-fold looping at \(\mathfrak{A}\) contracts into \(\mathfrak{A}\) itself, and the remaining \(h-g\) intersections on \(\mathfrak{A}\mathfrak{G}\) likewise merge with this point. The resulting curve will touch \(\mathfrak{A}\mathfrak{G}\) at \(\mathfrak{A}\) in such a way that before and after the contact it lies on the same side or on different sides of \(\mathfrak{A}\mathfrak{G}\) (of \(\mathfrak{A}\)), according as \(h\) \((g)\) is even or odd.

\SecKey{1.1-s88}§ 88. When a curve passes through one and the same point two, three, or more times, we call such a point a \Sp{double}, \Sp{triple}, or, in general, \Sp{multiple} point of the curve. The point \(\mathfrak{A}\), through which the curve we have just considered passed \(g\) times before we set \(i\), \(i'\), \(\ldots\) to zero, is therefore a \(g\)-fold point of this curve. At the same time the preceding section shows how very easily curves with such points can be represented by barycentric expressions.

If for brevity we write \(a\), \(b\), \(c\), \(\ldots\) in place of \(v-a\), \(v-b\), \(v-c\), \(\ldots\), and if \(p\), \(q\), \(r\) are arbitrary other functions of \(v\), we have the following general expressions for a curve.

1) For a curve with a double point at \(A\),
\[pA+abqB+abrC.\]

2) For a curve with \(A\) and \(B\) as double points,
\[cdpA+abqB+abcdrC.\]

3) For a curve with \(A\), \(B\), \(C\) as double points,
\[cdefpA+abefqB+abcdrC.\]

It follows that a line with a double point is at least of the third order. For in 1) \(q\) and \(r\) cannot both be constants, since then the expression would belong to a straight line. The expressions in 2) and 3), where \(p\), \(q\), \(r\) can all be constants, show that a line with two or three double points is at least of the fourth order.

\NFolio{MB1}{110}In the same way we see that a line with a triple point is at least of the fourth order, a line with two or three triple points at least of the sixth order, and so on.

Let us also note that expressions for curves can sometimes lead to \Sp{isolated} points on them. An example is given by the simple expression of the third order
\[A+(1+v^{2})B+v(1+v^{2})C.\]

If we let \(v\) increase from \(-\infty\) through \(0\) to \(+\infty\), we get the series of points that form the main course of the curve. Outside this series, however, there is another point belonging to the curve, the fundamental point \(A\), since the expression reduces to it when
\[1+v^{2}=0\]
and hence for the imaginary value \(\sqrt{-1}\) of \(v\). Thus \(A\) is an isolated point of the curve.

\ShortRule
\Head{\HeadMark{1.1-h521}{On Infinite Branches}On Infinite Branches.}
\SecKey{1.1-s89}§ 89. So far we have spoken of contact between curved lines at places on their course at finite distances. It remains to discuss their contact at points at infinity. Such points, and therefore branches extending to infinity, occur in a curve given by its expression when the sum of the coefficients becomes equal to \(0\) for one or more values of the variable, and hence has one or more real factors. If, on the other hand, the factors of the sum of the coefficients are all imaginary, which is possible only for a curve of even order, then the curve is confined to a finite region.

\SecKey{1.1-s90}§ 90. Let \(v-v'\) then be a factor of \(p+q+r\), so that
\[p'+q'+r'=\mathfrak{a}=0.\]
Then
\[p'A+q'B+r'C\equiv\mathfrak{A}\]
is a point at infinity of the curve \((N)\), and also of the simpler preceding lines \(\ldots\), III), II), I), whose expressions all reduce to \(\mathfrak{A}\) for \(x=0\). All these lines \NFolio{MB1}{111}therefore extend to infinity in a direction determined by \(\mathfrak{A}\) and are to be considered coincident there.

To determine more precisely the positions of these lines relative to one another at infinity, let \(\mathfrak{B}'\), \(\mathfrak{C}'\), \(\mathfrak{D}'\), \(\ldots\) (\(\mathfrak{B}_{\prime}\), \(\mathfrak{C}_{\prime}\), \(\mathfrak{D}_{\prime}\), \(\ldots\)) again be the points on the lines I), II), III), \(\ldots\) corresponding to an infinitesimal positive (negative) value \(x=i\). With \(\mathfrak{a}=0\) here, we get
\[\begin{aligned}\mathfrak{B}'&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B},\\\mathfrak{C}'&\equiv\mathfrak{b}i\mathfrak{B}'+\mathfrak{c}i^{2}\mathfrak{C}\equiv\mathfrak{b}\mathfrak{B}'+\mathfrak{c}i\mathfrak{C},\\\mathfrak{D}'&\equiv(\mathfrak{b}i+\mathfrak{c}i^{2})\mathfrak{C}'+\mathfrak{d}i^{3}\mathfrak{D}\equiv\mathfrak{b}\mathfrak{C}'+\mathfrak{d}i^{2}\mathfrak{D},\end{aligned}\]
since \(\mathfrak{c}i\) vanishes compared with \(\mathfrak{b}\), and so on.

In the same way, for negative \(i\) we get
\[\mathfrak{B}_{\prime}\equiv\mathfrak{a}\mathfrak{A}-\mathfrak{b}i\mathfrak{B},\quad\mathfrak{C}_{\prime}\equiv\mathfrak{b}\mathfrak{B}_{\prime}-\mathfrak{c}i\mathfrak{C},\quad\mathfrak{D}_{\prime}\equiv\mathfrak{b}\mathfrak{C}_{\prime}+\mathfrak{d}i^{2}\mathfrak{D}\]
and so on.

Consider first the positions of the points \(\mathfrak{B}'\) and \(\mathfrak{B}_{\prime}\). Let \({}'\mathfrak{A}\) be any point on the straight line \(\mathfrak{A}\mathfrak{B}\) at a finite distance from \(\mathfrak{B}\). Then we can set \(\mathfrak{a}\mathfrak{A}\equiv\mathfrak{B}-{}'\mathfrak{A}\) and we get
\[\begin{aligned}\mathfrak{B}'&\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B}\equiv(1+\mathfrak{b}i)\mathfrak{B}-{}'\mathfrak{A},\\\mathfrak{B}_{\prime}&\equiv\mathfrak{a}\mathfrak{A}-\mathfrak{b}i\mathfrak{B}\equiv(1-\mathfrak{b}i)\mathfrak{B}-{}'\mathfrak{A}.\end{aligned}\]
Thus \(\mathfrak{B}'\) and \(\mathfrak{B}_{\prime}\) (\Go{en-fig-MB1_111.20}{Fig. 20}) are two points of the line \({}'\mathfrak{A}\mathfrak{B}\), one of them infinitely far from \({}'\mathfrak{A}\) beyond \(\mathfrak{B}\), the other infinitely far from \(\mathfrak{B}\) beyond \({}'\mathfrak{A}\). That is, they are two points at infinitely large distances of the first order in opposite directions along the line \(\mathfrak{A}\mathfrak{B}\), or I), when, as \NFolio{MB1}{112}before, \(i\) is taken as an infinitesimal of the first order.

\Figs{\OneFig{MB1_111.20}{20}}
Second, the points \(\mathfrak{C}'\), \(\mathfrak{C}_{\prime}\) lie on the straight lines \(\mathfrak{B}'\mathfrak{C}\), \(\mathfrak{B}_{\prime}\mathfrak{C}\), one toward \(\mathfrak{C}\) and the other away from \(\mathfrak{C}\), hence on opposite sides of line I). Their distances from \(\mathfrak{B}'\), \(\mathfrak{B}_{\prime}\) are infinitesimal compared with the infinitely large \(\mathfrak{B}'\mathfrak{C}\), \(\mathfrak{B}_{\prime}\mathfrak{C}\), and therefore finite in themselves.

Third, \(\mathfrak{D}'\), \(\mathfrak{D}_{\prime}\) lie on the straight lines \(\mathfrak{C}'\mathfrak{D}\), \(\mathfrak{C}_{\prime}\mathfrak{D}\), both toward \(\mathfrak{D}\) or both away from \(\mathfrak{D}\), at distances from \(\mathfrak{C}'\), \(\mathfrak{C}_{\prime}\) that are infinitesimal of the second order compared with the infinitely large \(\mathfrak{C}'\mathfrak{D}\), \(\mathfrak{C}_{\prime}\mathfrak{D}\), and consequently infinitesimal of the first order in themselves, and so on.

\SecKey{1.1-s91}§ 91. If a third point \(A\) is separated from two points \(M\) and \(N\) at a finite distance from one another, and thus also from the straight line joining them, by an infinitely large quantity of the first (\(m\)th) order, and if a fourth point \(B\) on \(AM\) is separated from \(A\) by a finite quantity or an infinitesimal of the first, second, etc. (\(n\)th) order, then that point \(B\), and hence also a parallel to \(AN\) drawn through it, is separated from \(AN\) by an infinitesimal of the first, second, third, etc. [\((m+n)\)th] order.

Applying this proposition and noting that at infinity itself the infinite branches of lines II), III), \(\ldots\) can be viewed as parallels to the straight line \(\mathfrak{A}\mathfrak{B}\) drawn through \(\mathfrak{C}'\) and \(\mathfrak{C}_{\prime}\), through \(\mathfrak{D}'\) and \(\mathfrak{D}_{\prime}\), and so on, we now find the following.

1) Each of the lines I), II), III), \(\ldots\) (\Go{en-fig-MB1_111.20}{Fig. 20}) has two branches extending to infinity in opposite directions, because the sum of the coefficients in its expression contains the factor \(v-v'\).

2) Any two of these lines serve as \Sp{asymptotes} to one another, since the farther their branches are extended, the closer they come to one another, closer than any distance we can specify.

3) At an infinite distance at which the distance between lines I) and II) can be taken as an infinitesimal of the first order, the distance between lines II) and III) is of the second order, that between lines III) and IV) of the third, and so on. We can put this as follows. The \Sp{asymptotic contact} of line I) with II), and hence also with III), IV), \(\ldots\), is of the first order. The asymptotic contact of line II) with III), IV), \(\ldots\) is of the second, and so on. In general, then, \NFolio{MB1}{113}the order of asymptotic contact is the order of the infinitesimal distance between the two lines divided by the order of the infinitely large distance at which a line is compared with the line approaching it asymptotically.

4) It further follows that among the branches extending in one and the same direction, each branch has all the branches that follow, that is, the branches of all the lines of higher order, on one and the same side of it.

5) Further, the two branches of line II) lie on opposite sides of line I), that is, one above and the other below this line. The two branches of line III) lie on the same side of the branches of II), that is, both above or both below the branches of II). The branches of IV) again lie on opposite sides of the branches of III), and so on in alternation.

6) In general, then, when any two lines have asymptotic contact of even order, the two branches of one lie on the same side of the other line, and when the order is odd, they lie on opposite sides.

\SecKey{1.1-s92}§ 92. These are the positions in which the branches of two lines approaching one another asymptotically ordinarily lie. But just as with contact in a finite region, here too there are cases analogous to the remarkable points and still other cases that depart from the ordinary ones and therefore call for separate investigation.

To discuss just a few of these cases, let us first set \(\mathfrak{c}\mathfrak{C}=0\) as well as \(\mathfrak{a}=0\), as in \Go{en-1.1-s78}{§ 78}. We get
\[\begin{aligned} &\mathfrak{B}'\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B},\quad \mathfrak{B}_{\prime}\equiv\mathfrak{a}\mathfrak{A}-\mathfrak{b}i\mathfrak{B}, \\ &\mathfrak{D}'\equiv\mathfrak{b}\mathfrak{B}'+\mathfrak{d}i^{2}\mathfrak{D},\quad \mathfrak{D}_{\prime}\equiv\mathfrak{b}\mathfrak{B}_{\prime}+\mathfrak{d}i^{2}\mathfrak{D}. \end{aligned}\]

\Figs{\OneFig{MB1_113.21}{21}}
The points \(\mathfrak{B}'\), \(\mathfrak{B}_{\prime}\) (\Go{en-fig-MB1_113.21}{Fig. 21}) thus lie just as before, but from those points \(\mathfrak{D}'\), \(\mathfrak{D}_{\prime}\) both lie toward \(\mathfrak{D}\) or both away from \(\mathfrak{D}\), so both always lie on the same side of the straight line \(\mathfrak{A}\mathfrak{B}\). Their distances from \(\mathfrak{B}'\), \(\mathfrak{B}_{\prime}\) are infinitesimal of the second \NFolio{MB1}{114}order compared with \(\mathfrak{B}'\mathfrak{D}\), \(\mathfrak{B}_{\prime}\mathfrak{D}\). The curve through \(\mathfrak{D}'\) and \(\mathfrak{D}_{\prime}\) therefore has two infinite branches that also run in opposite directions, but lie on one and the same side of their straight-line asymptote \(\mathfrak{A}\mathfrak{B}\) and have asymptotic contact of the second order with it.

Second, let \(\mathfrak{a}=0\) and in addition \(\mathfrak{b}\mathfrak{B}=0\), as in \Go{en-1.1-s79}{§ 79}. In this case we get
\[\begin{gathered} \mathfrak{C}'\equiv\mathfrak{C}_{\prime}\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i^{2}\mathfrak{C}, \\ \mathfrak{D}'\equiv\mathfrak{c}\mathfrak{C}'+\mathfrak{d}i\mathfrak{D},\quad \mathfrak{D}_{\prime}\equiv\mathfrak{c}\mathfrak{C}'-\mathfrak{d}i\mathfrak{D}. \end{gathered}\]

Draw a straight line through \(\mathfrak{C}\) (\Go{en-fig-MB1_114.22}{Fig. 22}) parallel to the direction determined by \(\mathfrak{A}\). The points \(\mathfrak{C}'\), \(\mathfrak{C}_{\prime}\) then coincide at a point on it at an infinitely large distance of the second order. The points \(\mathfrak{D}'\), \(\mathfrak{D}_{\prime}\), one toward \(\mathfrak{D}\) and the other away from \(\mathfrak{D}\), lie at distances from this point that are infinitesimal of the first order compared with \(\mathfrak{C}'\mathfrak{D}\), hence in themselves infinitely large of the first order. The distances of the points \(\mathfrak{D}'\), \(\mathfrak{D}_{\prime}\) from \(\mathfrak{A}\mathfrak{C}\) are therefore infinitesimal of the first order. Thus the curve has \(\mathfrak{A}\mathfrak{C}\) as its straight-line asymptote, extends to infinity on both sides of that line in one and the same direction, and has asymptotic contact of order \(\frac{1}{2}\).

\Figs{\OneFig{MB1_114.22}{22}}
If, third, \(\mathfrak{a}=0\) and \(\mathfrak{b}\mathfrak{B}=0\), and also \(\mathfrak{d}\mathfrak{D}=0\) as in \Go{en-1.1-s80}{§ 80}, then we get
\[\begin{gathered} \mathfrak{C}'\equiv\mathfrak{C}_{\prime}\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i^{2}\mathfrak{C}, \\ \mathfrak{E}'\equiv\mathfrak{E}_{\prime}\equiv\mathfrak{c}\mathfrak{C}'+\mathfrak{e}i^{2}\mathfrak{E}, \\ \mathfrak{F}'\equiv\mathfrak{c}\mathfrak{E}'+\mathfrak{f}i^{3}\mathfrak{F},\quad \mathfrak{F}_{\prime}\equiv\mathfrak{c}\mathfrak{E}'-\mathfrak{f}i^{3}\mathfrak{F}. \end{gathered}\]

The point \(\mathfrak{C}'\) therefore lies at an infinitely large distance of the second order along the straight line \(\mathfrak{A}\mathfrak{C}\) (\Go{en-fig-MB1_114.23}{Fig. 23}). On the straight line \(\mathfrak{C}'\mathfrak{E}\) the point \(\mathfrak{E}'\) is separated from \(\mathfrak{C}'\) by a distance infinitesimal of the second order compared with \(\mathfrak{C}'\mathfrak{E}\), and on the straight line \(\mathfrak{E}'\mathfrak{F}\) the points \(\mathfrak{F}'\), \(\mathfrak{F}_{\prime}\) are on either side of \(\mathfrak{E}'\) at distances infinitesimal of the third order compared with \(\mathfrak{E}'\mathfrak{F}\). This shows that the curve has two infinite branches extending in the same direction and lying on the same side of their straight-line asymptote \(\mathfrak{A}\mathfrak{C}\). The asymptotic contact, however, is of the first order.

\Figs{\OneFig{MB1_114.23}{23}}
\SecKey{1.1-s93}\NFolio{MB1}{115}§ 93. In the last two cases, where \(\mathfrak{a}\) and \(\mathfrak{b}\mathfrak{B}\) are both equal to \(0\), the sum of the coefficients, \(p+q+r\), cannot have just the factor \(v-v'\), and must contain its square. But if the factor \(v-v'\) occurs to the second power, then in general only \(\mathfrak{a}=0\) and \(\mathfrak{b}=0\) hold. The relation \(\mathfrak{b}\mathfrak{B}=0\) does not hold and \(\mathfrak{B}\) is a point at infinity, so that the asymptote \(\mathfrak{A}\mathfrak{B}\) is a straight line at infinity and therefore cannot be constructed. To find in this case too how the curve extends to infinity, set
\[\mathfrak{b}\mathfrak{B}+\mathfrak{c}i\mathfrak{C}\equiv Q',\quad \mathfrak{b}\mathfrak{B}-\mathfrak{c}i\mathfrak{C}\equiv Q_{\prime}\]
and then, since \(\mathfrak{b}=0\), we get
\[\mathfrak{C}'\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i^{2}Q',\quad \mathfrak{C}_{\prime}\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{c}i^{2}Q_{\prime}.\]

Thus \(Q'\) and \(Q_{\prime}\) (\Go{en-fig-MB1_115.24}{Fig. 24}) are two points infinitely far away in opposite directions on \(\mathfrak{B}\mathfrak{C}\) (\Go{en-1.1-s90}{§ 90}). Now imagine two parallels drawn through \(Q'\) and \(Q_{\prime}\) in the direction determined by \(\mathfrak{A}\). On these the points \(\mathfrak{C}'\) and \(\mathfrak{C}_{\prime}\) lie at infinite distances of the second order from \(Q'\) and \(Q_{\prime}\), and toward the same side. The curve II), and likewise each one that follows, therefore has two infinite branches that go on in one and the same direction determined by \(\mathfrak{A}\) and at the same time move farther and farther apart, so that when their length has reached an infinitely large quantity of the second order, the distance between them is an infinitely large quantity of the first order.

\Figs{\OneFig{MB1_115.24}{24}}
If, as usual, among all the lines that asymptotically approach a given line we single out the simplest and call it the asymptote, then in this case it is the line of the second order
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x^{2}\mathfrak{C}.\]
Since \(\mathfrak{a}\) and \(\mathfrak{b}=0\), the sum of the coefficients in its expression is equal to \(\mathfrak{c}x^{2}\), and so it is a parabola. Cf. \Go{en-1.1-s62}{§§ 62} and \Go{en-1.1-s63}{63}.

\SecKey{1.1-s94}\NFolio{MB1}{116}§ 94. The explanation of these few cases alone should give enough of an idea of how to proceed in all the others. I will therefore content myself with adding the following general results.

1) Each real value of the variable that makes the sum of the coefficients zero reveals a pair of infinite branches. Thus a curve has as many such pairs as there are distinct real factors in the sum of its coefficients.

2) The two branches of a pair extend either in opposite directions or in one and the same direction, according as the power of their corresponding factor is odd or even.

3) To get the expression for the asymptote of one of these pairs, if \((v-v')^{m}\) is the corresponding factor, substitute \(x+v'\) for \(v\) in the expression for the curve and then suppress all powers of \(x\) higher than the \(m\)th. Accordingly, the sum of the coefficients in the expression for the asymptote is equal to \(x^{m}\) multiplied by a constant, so the asymptote in general is a line of the \(m\)th order. That is, its order is equal to the exponent of the corresponding factor. It can also have at most one pair of infinite branches, since \(x\) is the only factor in the sum of its coefficients.

\ShortRule
\Head{\HeadMark{1.1-h557}{Chapter Seven. On Expressions for Curved Lines in Space}Chapter Seven.\NL On Expressions for Curved Lines in Space.}
\SecKey{1.1-s95}§ 95. The general form of the expression for a line in space is
\[pA+qB+rC+sD\]
where the coefficients \(p\), \(q\), \(r\), \(s\) are functions of a variable \(v\). Cf. \Go{en-1.1-s33}{§§ 33} and \Go{en-1.1-s57}{57}.

We will also stipulate here the assumptions made in \Go{en-1.1-s66}{§ 66}, that the coefficients are polynomials in \(v\), that they have no common \NFolio{MB1}{117}factor, and that introducing another variable cannot lower the highest degree in which powers of \(v\) occur in the expression. Just as there, we will divide the lines into orders according to the highest power of \(v\).

For lines of the first order, then, \(p\), \(q\), \(r\), \(s\) are merely linear functions of \(v\), and the lines themselves are consequently straight lines (\Go{en-1.1-s45}{§ 45}).

The general expression for a line of the second order is
\[\begin{gathered} (a+a'v+a''v^{2})A+(b+b'v+b''v^{2})B+(c+c'v+c''v^{2})C \\ +(d+d'v+d''v^{2})D. \end{gathered}\]

For lines of the third order the terms \(a'''v^{3}\), \(b'''v^{3}\), \(c'''v^{3}\), \(d'''v^{3}\) are added to these coefficients, respectively, and so on for lines of still higher orders.

\Sp{Additions}. \emph{a}) If, in the expression for a line of the \(n\)th order, we set one of the four coefficients, for example \(s\), equal to \(0\) and substitute the resulting values of \(v\), which can number at most \(n\), in turn into the other three coefficients \(p\), \(q\), \(r\), we get the intersections of the line with the fundamental plane \(ABC\). A line of the \(n\)th order can therefore be intersected by one of the fundamental planes, and likewise by any other plane, in at most \(n\) points. For by changing the fundamental points we can make any plane a fundamental plane, and we see just as easily as in \Go{en-1.1-s67}{§ 67} that here too the order of the line stays the same if we take different fundamental points.

\emph{b}) In general, a straight line drawn through the point
\[pA+qB+rC+sD\]
and one of the fundamental points, for example \(A\), meets the opposite fundamental plane \(BCD\) at the point
\[qB+rC+sD.\]
In the same way, here, where \(p\), \(q\), \(r\), \(s\) are functions of one variable, the conical surface whose directrix is
\[pA+qB+rC+sD\]
and whose vertex is \(A\) intersects the plane \(BCD\) in the curve
\[qB+rC+sD.\]
Conversely, if we describe the curves
\[qB+rC+sD,\quad rC+sD+pA,\ldots\]
\NFolio{MB1}{118}in the four fundamental planes, we can think of the curve
\[pA+qB+rC+sD\]
as the intersection of any two of the four conical surfaces whose directrices are those curves in the fundamental planes and whose vertices are the opposite fundamental points.

\SecKey{1.1-s96}§ 96. Just as in \Go{en-1.1-s61}{§§ 61} and \Go{en-1.1-s71}{71}, we can recast the expression for a line in space as a series by grouping the terms in which \(v\) occurs to the same power. The series then has one more term than the order of the line. For if we set
\[\begin{aligned} aA+bB+cC+dD&=a_{\prime}A_{\prime}, \\ a'A+b'B+c'C+d'D&=b_{\prime}B_{\prime}, \\ a''A+b''B+c''C+d''D&=c_{\prime}C_{\prime}, \end{aligned}\]
and so on, the expression for lines of the first order becomes
\[a_{\prime}A_{\prime}+b_{\prime}vB_{\prime},\]
that for the second order
\[a_{\prime}A_{\prime}+b_{\prime}vB_{\prime}+c_{\prime}v^{2}C_{\prime},\]
that for the third order
\[a_{\prime}A_{\prime}+b_{\prime}vB_{\prime}+c_{\prime}v^{2}C_{\prime}+d_{\prime}v^{3}D_{\prime},\]
that for the fourth order
\[a_{\prime}A_{\prime}+\ldots+d_{\prime}v^{3}D_{\prime}+e_{\prime}v^{4}E_{\prime},\]
and so on.

We see from this that lines of both the first and the second order in space are the same as lines of those orders in a plane. For here too a line of the second order lies entirely in a plane, the one passing through \(A_{\prime}\), \(B_{\prime}\), \(C_{\prime}\). It is only from the third order onward that lines in general cease to lie in a plane.

The expression we have just found for lines of the third order
\[a_{\prime}A_{\prime}+b_{\prime}vB_{\prime}+c_{\prime}v^{2}C_{\prime}+d_{\prime}v^{3}D_{\prime}\]
differs from those that follow for higher orders in that we can also use its four points as the four fundamental points of space. It is therefore both the general and the simplest expression for lines of the third order referred to the four fundamental points. By \Go{en-1.1-s95}{§ 95}, \emph{b}, we can think of this curve as the intersection of two \NFolio{MB1}{119}conical surfaces whose directrices are the lines of the second order
\[a_{\prime}A_{\prime}+b_{\prime}vB_{\prime}+c_{\prime}v^{2}C_{\prime}\text{ and }b_{\prime}B_{\prime}+c_{\prime}vC_{\prime}+d_{\prime}v^{2}D_{\prime}\]
and whose vertices are \(D_{\prime}\) and \(A_{\prime}\), respectively.

All these expressions in series form, moreover, can also be used to construct the curves they belong to, and hence all the curves we are dealing with here, merely by drawing straight lines, in exactly the way shown in \Go{en-1.1-s71}{§ 71}. For it is clear that the assumption made there that the points \(A\), \(B\), \(C\), \(D\), \(\ldots\) lie in a plane is inessential.

\SecKey{1.1-s97}§ 97. The study of contacts, remarkable points, and infinite branches of curved lines in space can likewise be carried out in just the same way as for curved lines in a plane in the preceding chapter. Suppose, as there, that \(v=v'\) at the point near which we want to examine the course of the curve, and accordingly set the variable \(v=v'+x\), which gives
\[\begin{aligned} p&=p'+\frac{dp'}{dv'}x+\frac{d^{2}p'}{2dv'^{2}}x^{2}+\ldots \\ q&=q'+\frac{dq'}{dv'}x+\frac{d^{2}q'}{2dv'^{2}}x^{2}+\ldots \\ r&=r'+\frac{dr'}{dv'}x+\frac{d^{2}r'}{2dv'^{2}}x^{2}+\ldots \\ s&=s'+\frac{ds'}{dv'}x+\frac{d^{2}s'}{2dv'^{2}}x^{2}+\ldots \end{aligned}.\]
If we further set
\[\begin{gathered} p'A+q'B+r'C+s'D=\mathfrak{a}\mathfrak{A}, \\ \frac{dp'}{dv'}A+\frac{dq'}{dv'}B+\frac{dr'}{dv'}C+\frac{ds'}{dv'}D=\mathfrak{b}\mathfrak{B}, \\ \frac{d^{2}p'}{2dv'^{2}}A+\frac{d^{2}q'}{2dv'^{2}}B+\frac{d^{2}r'}{2dv'^{2}}C+\frac{d^{2}s'}{2dv'^{2}}D=\mathfrak{c}\mathfrak{C}, \end{gathered}\]
and so on, the expression for the curve
\[pA+qB+rC+sD\]
becomes the same series as in \Go{en-1.1-s73}{§ 73},
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x^{2}\mathfrak{C}+\mathfrak{d}x^{3}\mathfrak{D}+\ldots. \tag{\(N\)}\]

It follows in particular that everything said there about tangent lines of the first and second orders and about remarkable points, for which we had to consider only the first two \NFolio{MB1}{120}or three terms of the series, applies word for word here. For the points belonging to these two or three terms lie, as always, on a straight line or in a plane.

\SecKey{1.1-s98}§ 98. The expression for the straight-line tangent to a curve in space is therefore \(\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}\), or, if we substitute the values of \(\mathfrak{a}\mathfrak{A}\) and \(\mathfrak{b}\mathfrak{B}\) in it,
\[(p'+\frac{dp'}{dv'}x)A+(q'+\frac{dq'}{dv'}x)B+(r'+\frac{dr'}{dv'}x)C+(s'+\frac{ds'}{dv'}x)D.\]

Likewise
\[\mathfrak{a}\mathfrak{A}+\mathfrak{b}x\mathfrak{B}+\mathfrak{c}x^{2}\mathfrak{C}\]
is the expression for the line of the second order that has contact of the second order with the curve, that is, has three successive points in common with the curve (\Go{en-1.1-s83}{§ 83}). The same will therefore hold for the plane \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) that contains this line. Of all the planes drawn through \(\mathfrak{A}\mathfrak{B}\), which therefore touch the curve, the plane \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) follows the curve most closely. For it passes through three successive points of the curve, whereas every other plane through \(\mathfrak{A}\mathfrak{B}\) has only two successive points in common with the curve, and each of the remaining planes through \(\mathfrak{A}\) has only the one point \(\mathfrak{A}\) in common with it.

We call this plane \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) \Sp{the osculating plane}. Since we get it by bringing three intersections of the curve with a plane together until they coincide, we see just as in \Go{en-1.1-s85}{§ 85} that the curve passes from one side of this plane to the other, while with planes that merely touch it the curve remains on the same side.

The expression for the osculating plane is
\[\mathfrak{A}+x\mathfrak{B}+y\mathfrak{C}\]
or, if in place of \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) we put the expressions proportional to them,
\[\begin{gathered} (p'+\frac{dp'}{dv'}x+\frac{d^{2}p'}{dv'^{2}}y)A+(q'+\frac{dq'}{dv'}x+\frac{d^{2}q'}{dv'^{2}}y)B \\ +(r'+\frac{dr'}{dv'}x+\frac{d^{2}r'}{dv'^{2}}y)C+(s'+\frac{ds'}{dv'}x+\frac{d^{2}s'}{dv'^{2}}y)D. \end{gathered}\]

\Sp{Example}. Let us apply this to the expression found above for the lines of the third order,
\[aA+bvB+cv^{2}C+dv^{3}D.\]

\NFolio{MB1}{121}At the point where \(v=v'\), their tangent has the expression
\[aA+b(v'+x)B+c(v'^{2}+2v'x)C+d(v'^{3}+3v'^{2}x)D.\]

At the point where this tangent intersects the fundamental plane \(ABC\) the coefficient of \(D\) is equal to \(0\), so \(x=-\frac{1}{3}v'\), and the point itself is therefore
\[3aA+2bv'B+cv'^{2}C. \tag{\(K'\)}\]

Its locus is therefore a line of the second order. For the intersection of the tangent with the fundamental plane \(BCD\) we must set \(x=\infty\), so the point is
\[bB+2cv'C+3dv'^{2}D \tag{\(L'\)}\]
and thus likewise lies on a line of the second order.

If for brevity we denote the lines
\[aA+bvB+cv^{2}C\text{ and }bB+cvC+dv^{2}D\]
by \(K\) and \(L\), this gives us the following theorem.

\emph{Let \(K\) and \(L\)} (\Go{en-fig-MB1_121.25}{Fig. 25}) \emph{be two lines of the second order lying in two different planes but having a common tangent that touches the line \(K\) at \(C\) and \(L\) at \(B\). Draw a second tangent \(BA\) from \(B\) to \(K\), and a second \(CD\) from \(C\) to \(L\), where \(A\) and \(D\) are the respective points of contact. Now form two conical surfaces with vertices \(D\) and \(A\) and with directrices \(K\) and \(L\). A straight line drawn tangent to the intersection curve of these conical surfaces and moved along it will again describe two lines of the second order \(K'\) and \(L'\) in the planes \(ABC\) and \(BCD\). Just as \(K\) and \(L\) do, these lines touch \(AB\), \(BC\) at \(A\), \(C\) and \(BC\), \(CD\) at \(B\), \(D\).}

\Figs{\OneFig{MB1_121.25}{25}}
A remarkable feature here is that the line \(K'\) depends only on \(K\), and so stays the same however we change the shape and plane of the line of the second order \(L\) touching \(BC\) at \(B\). Likewise, \(L'\) is determined by \(L\) alone, independently of \(K\).

The expression for the osculating plane of the curve
\[aA+..+dv^{3}D\]
is found to be
\[aA+b(v'+x)B+c(v'^{2}+2v'x+2y)C+d(v'^{3}+3v'^{2}x+6v'y)D.\]

\NFolio{MB1}{122}If we set the coefficient of \(D\) here equal to \(0\) and use this to eliminate \(y\) from the coefficient of \(C\), we get the expression for the line of intersection of the osculating plane with \(ABC\),
\[aA+b(v'+x)B+c(\frac{2}{3}v'^{2}+v'x)C\]
or, if we set \(x=\frac{2}{3}z-\frac{1}{3}v'\),
\[3aA+2b(v'+z)B+c(v'^{2}+2v'z)C.\]

To find the intersection of the osculating plane with \(BCD\) we must set \(x\) and \(y=\infty\) in its expression. This makes all terms free of \(x\) and \(y\) vanish, and if we take \(\frac{y}{x}\) as the variable and put it equal to \(z\), we get
\[bB+2c(v'+z)C+3d(v'^{2}+2v'z)D.\]

It is easy to see that these expressions for the lines of intersection are also the expressions for the tangents drawn to the lines \(K'\) and \(L'\). The geometric reason is that the osculating plane passes through three successive points and hence through two successive tangents. Its intersection with any other plane therefore always touches the line that the tangent, as it moves along the curve, describes in that other plane.

\SecKey{1.1-s99}§ 99. Curves in space in general have double curvature. The first curvature, just as with curves in a plane, consists in the straight line drawn through each pair of successive points of the curve, the tangent, continually changing its position. The other shows itself in the fact that the plane drawn through each three successive points of the curve, the osculating plane, differs from point to point along the curve.

But just as curves in a plane have places where the tangent stays the same for two or more successive points, curves in space can have such places for the tangent and for the osculating plane too, that is, places where four or more points in succession lie in one and the same plane. This happens when in the series (\(N\)) the term \(\mathfrak{d}\mathfrak{D}\), or several of the terms immediately following it as well, are lost.

To consider only the simplest of these cases, let \(\mathfrak{d}\mathfrak{D}=0\) for a certain value of \(v'\), so that
\[d^{3}p'=d^{3}q'=d^{3}r'=d^{3}s'=0.\]
\NFolio{MB1}{123}If we use the method of \Go{en-1.1-s84}{§ 84} and the following sections again, we get \(\mathfrak{A}'\), \(\mathfrak{A}''\) as there, and
\[\mathfrak{A}'''\equiv\mathfrak{a}\mathfrak{A}+\mathfrak{b}i''\mathfrak{B}+\mathfrak{c}i''(i''-i)\mathfrak{C}.\]
Hence this further point too lies in the plane \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) or \(\mathfrak{A}\mathfrak{A}'\mathfrak{A}''\). So here the plane originally intersects the curve at four points in succession, and the preceding and following parts of the curve therefore lie on the same side of both this plane and the subsequent osculating plane. In \Sp{Monge}'s \emph{Application de l'Analyse à la Géometrie, partie II}\Qm{9}\Qt{9}{``Application of Analysis to Geometry''}, p. 363, such a place on the curve is called a \emph{point de simple inflexion.}\Qm{10}\Qt{10}{``point of simple inflection''}

If \(\mathfrak{c}\mathfrak{C}=0\) and hence
\[d^{2}p'=d^{2}q'=d^{2}r'=d^{2}s'=0,\]
the three points \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{A}''\) lie on a straight line (\(\mathfrak{A}\mathfrak{B}\)), as in \Go{en-1.1-s86}{§ 86}. Consequently the four points \(\mathfrak{A}\), .., \(\mathfrak{A}'''\) also lie in a plane (\(\mathfrak{A}\mathfrak{B}\mathfrak{D}\)). Both curvatures of the curve vanish at once in this case. In the place cited \Sp{Monge} therefore calls such a point a \emph{point de double inflexion.}\Qm{11}\Qt{11}{``point of double inflection''} Here too, incidentally, the curve will stay on the same side of the osculating plane.

\SecKey{1.1-s100}§ 100. For the infinite branches of curves in space we have the following to add to what was said in \Go{en-1.1-s89}{§§ 89} to \Go{en-1.1-s94}{94} about curves in a plane, which applies fully here too. The farther a curve extends toward infinity, the more nearly parallel it becomes to its asymptote, so that at infinity itself the curve and its asymptote can be taken as two parallels. For lines of double curvature, then, we might also ask for the plane of these two parallels. Clearly this is the osculating plane of the curve at that point, and accordingly we get its expression by working out the expression for the osculating plane \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) at the value of \(v\) that gives the point at infinity.

Imagine, then, the plane \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) for the point at infinity \(\mathfrak{A}\). It contains the points denoted in \Go{en-1.1-s90}{§ 90} by \(\mathfrak{B}'\), \(\mathfrak{B}_{\prime}\) and \(\mathfrak{C}'\), \(\mathfrak{C}_{\prime}\). Outside it lie the points
\[\mathfrak{D}'\equiv\mathfrak{b}\mathfrak{C}'+\mathfrak{d}i^{2}\mathfrak{D},\quad \mathfrak{D}_{\prime}\equiv\mathfrak{b}\mathfrak{C}_{\prime}+\mathfrak{d}i^{2}\mathfrak{D}\]
which according to these expressions are both on the same side of the plane. From this we draw the following conclusion.

The closer two corresponding branches of a line of double curvature approach their asymptote, the closer they come at the same time to a plane through the asymptote, in such a way that \NFolio{MB1}{124}in the ordinary case both branches lie on the same side of this plane. Their distance from it is an infinitesimal of the second order when their distance from the asymptote itself is an infinitesimal of the first order.

Finally, just as the straight-line asymptote for branches indicated by a factor of the second or a higher power in the sum of the coefficients in general lies at infinity and therefore cannot be constructed (\Go{en-1.1-s93}{§ 93}), so too the asymptotic osculating plane cannot be constructed when the factor corresponding to the branches occurs to the third power or higher. For then we have \(\mathfrak{a}\), \(\mathfrak{b}\) and \(\mathfrak{c}=0\), so that \(\mathfrak{B}\) and \(\mathfrak{C}\), as well as \(\mathfrak{A}\), are points at infinity.

\ShortRule
\Head{\HeadMark{1.1-h596}{Chapter Eight. On Expressions for Curved Surfaces}Chapter Eight.\NL On Expressions for Curved Surfaces.}
\SecKey{1.1-s101}§ 101. The expression
\[pA+qB+rC+sD\]
belongs in general to a surface if its coefficients are functions of two variables \(v\) and \(w\). Indeed, assigning the variable \(w\) any definite value gives the expression for a line. All the lines that arise by giving \(w\) all possible values in turn form a surface in general. I say in general. For if the coefficients can be represented as functions of one and the same function of two variables, the expression clearly belongs to a line and only appears to belong to a surface. Thus, for example, the expression
\[w^{3}A+w^{2}vB+wv^{2}C+v^{3}D\]
becomes
\[A+xB+x^{2}C+x^{3}D.\]
if we set \(\frac{v}{w}=x\).

\NFolio{MB1}{125}An example of an expression for a surface is the expression already found in \Go{en-1.1-s49}{§ 49} for the plane, in which the coefficients are linear functions of \(v\) and \(w\). If higher powers of the variables occur, the expression in general represents a curved surface.

\SecKey{1.1-s102}§ 102. Surfaces whose expressions have coefficients that are polynomials in \(v\) and \(w\), like lines (\Go{en-1.1-s66}{§§ 66} and \Go{en-1.1-s95}{95}), can be divided into orders according to the highest total degrees in \(v\) and \(w\) occurring in the coefficients. We assume here, as there, that the coefficients have no factor common to them all and that the highest degree in the variables cannot be lowered by introducing other variables. We further assume that the coefficients are not functions of one and the same function of the two variables. But I will leave this division of surfaces into orders for now and remark only that the order a surface has according to its \Sp{expression} is in general lower than the order to which it belongs according to its \Sp{equation}. We will see this directly in the expressions for surfaces of the second order, for which
\[a+a'v+a''w+a'''v^{2}+a^{\mathrm{IV}}vw+a^{\mathrm{V}}w^{2}\]
is the general form of the coefficients.

\SecKey{1.1-s103}§ 103. \Sp{Additions}. \emph{a}) If, in the expression for a surface, we set the coefficient of one of the four fundamental points equal to \(0\) and use this equation to eliminate one of the two variables from the other three coefficients, we get the expression for the line in which the fundamental plane through the other three fundamental points intersects the surface. Suppose, for example, that we are given the expression for the surface of the second order
\[A+vB+vwC+(v^{2}-w)D \tag{\(A\)}\]
and asked for the intersection of this surface with the fundamental plane \(ABC\). Setting the coefficient of \(D\) to zero gives
\[v^{2}-w=0\]
and hence \(w=v^{2}\). We then get
\[A+vB+v^{3}C\]
as the expression for the line sought, which is therefore of the \NFolio{MB1}{126}third order in the ordinary sense too (end of \Go{en-1.1-s70}{§ 70}). But since the intersection of a plane with a surface of the second order in the ordinary sense always produces a line of the second order, this surface, which was of the second order according to its expression, must belong to a higher order according to its equation.

\emph{b}) To find the points where a surface meets one of the fundamental lines, set each coefficient of the two fundamental points off that line equal to \(0\) in the expression for the surface, and substitute the values of the two variables that follow from these two equations into the expression.

\emph{c}) Set the coefficients of three fundamental points each equal to \(0\). If we can find values of \(v\) and \(w\) that satisfy these three equations at once, or, what comes to the same thing, if on eliminating \(v\) and \(w\) from these equations we arrive at an identity, then the surface passes through the fourth fundamental point.

\emph{d}) If two of the four coefficients, say \(q\) and \(r\), are functions of the two variables and the other two are constant, so that the expression is of the form
\[aA+qB+rC+dD\]
then we can take \(q\) and \(r\) as the two variables themselves. The expression belongs to a plane drawn through the fundamental line \(BC\) and the point \(aA+dD\), whatever functions of \(v\) and \(w\) the coefficients \(q\) and \(r\) may be.

\emph{e}) If the coefficients of three fundamental points are functions of one variable alone, then we can take the coefficient of the fourth fundamental point as the other variable itself. The expression refers to a conical surface whose vertex is the fourth fundamental point and whose directrix is expressed by the aggregate of the first three fundamental points with their coefficients.

\emph{f}) If the coefficients of two fundamental points have a common factor, it follows that the fundamental line joining the other two fundamental points lies on the surface itself. For if we set this common factor equal to \(0\) and use it to eliminate one of the two variables, we get the expression for the fundamental line in question.

For example, in the expression (\(A\)) the coefficient \NFolio{MB1}{127}of \(B\) and that of \(C\) both have the factor \(v\). Setting it to zero gives \(A-wD\). If we further divide the expression by \(w\) and put \(\frac{1}{w}=t\), it becomes
\[tA+tvB+vC+(v^{2}t-1)D\]
and reduces to \(vC-D\) for \(t=0\). Thus the two fundamental lines \(AD\) and \(CD\) lie on the surface (\(A\)) itself.

\emph{g}) If the coefficients of three fundamental points have a common factor, setting this factor to zero reduces the expression to the fourth fundamental point, and the surface forms a kind of cone vertex there.

\ShortRule
\Head{\HeadMark{1.1-h609}{On Contact Between Surfaces}On Contact Between Surfaces.}
\SecKey{1.1-s104}§ 104. By the same procedure used above for expressions for lines, we can also expand the expression for a surface into a series whose first term is any given point on the surface itself and whose following terms are arranged according to powers of the two variables and the products of these powers. We can then show, much as for lines, that the beginning of this series through the terms of the \(m\)th order expresses a second surface, which is in general of the \(m\)th order and has contact of the \(m\)th order with the first surface at that point on it.

I will pass over the expansion of this series and leave aside too the relative positions of all the surfaces that touch one another, where there are more and more cases to distinguish as the order increases. I will confine myself to contact of the first order, that is, contact with a plane. To determine this plane I will start from the proposition that every point of the surface infinitely close to the point of contact also lies in the tangent plane (or rather, is separated from it by an infinitesimal of a higher order).

\SecKey{1.1-s105}§ 105. Let
\[pA+qB+rC+sD\]
then be the expression for the surface, and let \(v=v'\), \(w=w'\) at the point where \NFolio{MB1}{128}the tangent plane is to be drawn. The point itself is therefore
\[\mathfrak{A}\equiv p'A+q'B+r'C+s'D\]
if \(p'\), \(q'\), \(r'\), \(s'\) are the same functions of \(v'\) and \(w'\) as \(p\), \(q\), \(r\), \(s\) are of \(v\) and \(w\).

Further, let \(x\) and \(y\) be two independent infinitesimal quantities. We then get the expression for any point \(\mathfrak{A}'\) of the surface infinitely close to \(\mathfrak{A}\) by substituting \(v'+x\) for \(v'\) and \(w'+y\) for \(w'\) in the preceding expression. This changes \(p'\) into
\[p'+\frac{dp'}{dv'}x+\frac{dp'}{dw'}y\]
and so on, and the expression for \(\mathfrak{A}'\) becomes
\[\begin{gathered} (p'+\frac{dp'}{dv'}x+\frac{dp'}{dw'}y)A+(q'+\frac{dq'}{dv'}x+\frac{dq'}{dw'}y)B \\ +(r'+\frac{dr'}{dv'}x+\frac{dr'}{dw'}y)C+(s'+\frac{ds'}{dv'}x+\frac{ds'}{dw'}y)D. \end{gathered}\]

If we now take \(x\) and \(y\) as two independent variable quantities in general, allowing values beyond the infinitesimal ones, this is the expression for a plane containing \(\mathfrak{A}\) and all those points \(\mathfrak{A}'\) infinitely close to \(\mathfrak{A}\), and therefore for the plane tangent to the surface at \(\mathfrak{A}\).

\SecKey{1.1-s106}§ 106. \Sp{Additions}. \emph{a}) If one of the fundamental planes, say \(ABC\), is to touch the surface, then for certain values of \(v\) and \(w\), which we again call \(v'\) and \(w'\), the coefficient of \(D\) in the expression for the tangent plane must always be equal to \(0\), whatever values are assigned to the variables \(x\) and \(y\). Consequently \(s'\), \(\frac{ds'}{dv'}\), \(\frac{ds'}{dw'}\) must all be equal to \(0\) at once.

Accordingly, put \(s\), as a function that is to vanish for \(v=v'\) and \(w=w'\),
\[=b(v-v')+c(w-w')\]
where \(b\) and \(c\) (just like \(d\), \(e\), \(\ldots\), \(h\) later on) are arbitrary functions of \(v\) and \(w\) that in general take finite values for \(v=v'\) and \(w=w'\). It follows that
\[\begin{aligned} \frac{ds}{dv}&=(v-v')\frac{db}{dv}+b+(w-w')\frac{dc}{dv}, \\ \frac{ds}{dw}&=(v-v')\frac{db}{dw}+c+(w-w')\frac{dc}{dw}. \end{aligned}\]

\NFolio{MB1}{129}Since \(\frac{ds}{dv}\) and \(\frac{ds}{dw}\) are also to be zero for \(v=v'\) and \(w=w'\), \(b\) and \(c\), to which these differential quotients then reduce, must themselves be of the form
\[b(v-v')+c(w-w')\]
and consequently \(s\) of the form
\[f(v-v')^{2}+g(v-v')(w-w')+h(w-w')^{2}.\]

\emph{b}) If the point of contact of the surface with the fundamental plane \(ABC\) is to be the fundamental point \(A\) itself, then in the expression for the surface at \(v=v'\) and \(w=w'\) the coefficients of \(B\) and \(C\) must vanish too, along with that of \(D\). Thus the former two are both to be of the form
\[b(v-v')+c(w-w').\]

The general expression for a surface that passes through the fundamental point \(A\) and has the fundamental plane \(ABC\) as its tangent plane there is therefore
\[\begin{gathered} aA+[b(v-v')+c(w-w')]B+[d(v-v')+e(w-w')]C \\ +[f(v-v')^{2}+g(v-v')(w-w')+h(w-w')^{2}]D, \end{gathered}\]
where, for uniformity, we have also written \(a\) for \(p\).

\SecKey{1.1-s107}§ 107. The contact of a surface with a plane is in general of two kinds. To examine them, let us suppose that the fundamental pyramid, whose position is always arbitrary, is placed so that, as at the end of the last section, \(ABC\) is a tangent plane and \(A\) is the point of contact. Since we are concerned here only with the part of the surface immediately adjoining \(A\), and since \(v=v'\) and \(w=w'\) at \(A\), we take \(v-v'\) and \(w-w'\) to be infinitesimal. Accordingly, in the expression we have just found for the surface, let \(a\), \(b\), \(\ldots\), \(h\) stand for the constants themselves to which the functions previously denoted by these letters reduce for \(v=v'\) and \(w=w'\). For still greater brevity, now choose as the two variables the coefficients of \(B\) and \(C\) each divided by \(a\) and set them equal to \(t\) and \(u\), respectively. Then we take \(t\) and \(u\) too as infinitesimal only. The coefficient of \(D\) reduces to the form
\[it^{2}+ktu+lu^{2}\]
and the expression becomes
\[A+tB+uC+(it^{2}+ktu+lu^{2})D.\]

\NFolio{MB1}{130}Now set
\[A+tB+uC\equiv Q\text{ and }Q+(it^{2}+ktu+lu^{2})D\equiv P\]
so \(Q\) is a point in the tangent plane \(ABC\) infinitely close to the point of contact \(A\), and \(P\) is a point of the surface itself separated from \(Q\), and thus from the tangent plane, by an infinitesimal of the second order, toward \(D\) or away from \(D\) according as
\[it^{2}+ktu+lu^{2}\]
is positive or negative.

Accordingly, there are in general two cases to distinguish, according as the trinomial
\[it^{2}+ktu+lu^{2}\]
has two imaginary factors or two real factors.

In the \Sp{first} case, where \(k^{2}<4il\), the trinomial always keeps the same sign, so near the point of contact the surface lies entirely on one side of the tangent plane.

In the \Sp{second} case, where \(k^{2}>4il\), the sign of the trinomial changes, and the surface lies partly on one side and partly on the other side of the tangent plane, which therefore also intersects it. It does so in two lines through \(A\). We get their expressions, or rather, the expressions for the tangents drawn through \(A\) to these lines, by setting the two factors of the trinomial equal to \(0\) in turn. These two lines divide the tangent plane around \(A\) into four parts, and the surface lies alternately above and below them.

An example of such a surface is a surface of revolution whose generating line turns its convex side toward the axis. For imagine the generating line in any one of its positions, and draw through any of its points the circle that this point describes as it revolves. Both lines, the generating line and the circle, lie on the surface itself, so the plane through the two tangents drawn to them at that point is the tangent plane there. But the circle lies on the side of its tangent toward the axis, and the generating line on the side of its tangent away from the axis. Thus the surface will also lie partly on one side and partly on the other side of the tangent plane, and so is intersected by it.

Besides these two principal kinds of contact, there is a special \Sp{third} kind, namely when the two factors of the trinomial are equal, so that \(k^{2}=4il\). In this case too, \NFolio{MB1}{131}as in the first, the surface lies on only one side of the plane, since the coefficient of \(D\) has the same sign for all values of \(t\) and \(u\). But here the contact extends beyond \(A\) along a line through \(A\), and the tangent to that line is found, as in the second case, by setting the quadratic trinomial equal to zero. If this kind of contact occurs everywhere on the surface and not just in isolated places, the lines of contact are straight lines, and the surface itself is one of those called developable, of which the cone and the cylinder are particular kinds.

\SecKey{1.1-s108}§ 108. To understand more fully the nature of the contact of curved surfaces with planes, let us imagine the tangent plane displaced parallel to itself and consider the curve in which it intersects the surface immediately before or after contact. Clearly the expression for this curve can be derived from the expression for the surface above. But the investigation will be easier if we use a system of rectangular coordinates \(x\), \(y\), \(z\) in place of the fundamental points and barycentric expressions, and take the surface to be given by an equation between \(x\), \(y\), \(z\).

Let the plane of \(x\), \(y\) then be the tangent plane and let the origin of the coordinates be the point of contact. The variable \(z\) must be such a function of \(x\) and \(y\) that at \(x=0\) and \(y=0\) the quantities \(z\) and \(\frac{dz}{dx}\) vanish and \(\frac{dz}{dy}=0\). By reasoning like that used in \Go{en-1.1-s106}{§ 106}, we thus find
\[z=ax^{2}+bxy+cy^{2}\]
where \(a\), \(b\), \(c\) are functions of \(x\) and \(y\) that take finite values at \(x=0\) and \(y=0\). Since we are concerned now only with the part of the curve immediately near the point of contact, we use those values in place of the functions themselves.

From this it follows first, just as in the preceding section, that contact takes place at a single point and the surface lies entirely on one side of the tangent plane, or that the plane also intersects the surface, or that the plane touches it along a line, according as \(b^{2}\) is less than, greater than, or equal to \(4ac\).

Further, let \(A\) be the origin of the coordinates, or the point of contact, and draw a plane parallel to the plane of \(x\), \(y\) through a point \(A'\) \NFolio{MB1}{132}infinitely close to \(A\) on the axis of \(z\). If we put \(AA'=i\), the equation for the plane is \(z=i\), so the equation for the plane's line of intersection with the surface is
\[ax^{2}+bxy+cy^{2}=i.\]

We conclude from this that \emph{the line in which a tangent plane begins to intersect a curved surface when shifted parallel to itself is in general a conic. Its center is the projection of the point of contact onto the intersecting plane (that is, \(A'\)). It is an ellipse or a hyperbola (according as \(b^{2}<\) or \(>4ac\), that is,) according as the surface shares only the point of contact with the tangent plane or is also intersected by it.}

In the first case, however, the trinomial \(ax^{2}+..\) has the same sign for all values of \(x\) and \(y\), so we must move the tangent plane to the side where \(i\) takes that same sign.

In the second case the plane intersects the surface both before and after contact. If we assume that each of the two intersections of the plane with the axis of \(z\) is equally distant from \(A\), the equations of the intersections with the surface are
\[ax^{2}+bxy+cy^{2}=i\text{ and }ax^{2}+bxy+cy^{2}=-i\]
and the sections themselves are therefore two hyperbolas, which on projection onto the plane of \(x\), \(y\) become two conjugate hyperbolas. The equation for the common asymptotes of the projected hyperbolas is
\[ax^{2}+bxy+cy^{2}=0\]
so the asymptotes are also the lines in which the tangent plane intersects the surface.

\SecKey{1.1-s109}§ 109. The intersections we have considered between a curved surface and a plane infinitely close to its tangent plane lend themselves particularly well to deriving the remarkable theorems about radii of curvature and infinitely close normals to a surface. Strictly speaking, we can no more discuss these subjects here than we could in the earlier treatment of the contact of curved lines. The notion of a right angle, which underlies them, and the notion of the ratio of two angles in general are entirely outside \NFolio{MB1}{133}the investigations to which this work is devoted. Yet the following presentation makes those subjects especially easy to visualize, and I cannot refrain from stepping for once outside the limits set here.

Let the plane of the paper (\Go{en-fig-MB1_133.26}{Fig. 26}) be the tangent plane, let \(A\) be the point of contact in it, and let \(PRQS\) be the projection of the ellipse in which a plane parallel to the tangent plane and infinitely close to it intersects the surface in the first case. This projection will be an ellipse equal to the original one, and \(A\) will be its center. Call the distance between the two planes \(i\), as before. It is of the second order if the diameters of the ellipse are taken as infinitesimals of the first order. Now let \(TAU\) be the projection of any curve drawn on the surface through the point of contact \(A\). The part of this projection within the ellipse, \(TU\), can be taken as straight because the ellipse is infinitesimal. The part of the curve itself corresponding to the part \(AT\) or \(AU\) of the projection, taken as an arc of a circle, will have the still infinitely smaller \(i\) as its versed sine. The radius of curvature of this curve at \(A\) is therefore \(=\frac{AT^{2}}{2i}\), hence proportional to the square of the diameter along which the curve intersects the ellipse.

\Figs{\OneFig{MB1_133.26}{26}}
From the nature of the ellipse it follows immediately that of all the radii of curvature at \(A\) of curves drawn on the surface through a point \(A\) on it, the greatest and the least belong to two curves that intersect at right angles at \(A\). These are the curves that coincide near \(A\) with the major and minor axes \(PQ\) and \(RS\) of the ellipse.

Let the angle \(PAT=\varphi\). If we take \(PQ\) and \(RS\) as the axes of a rectangular coordinate system, the coordinates of \(T\) are
\[AT\cos\varphi,\quad AT\sin\varphi,\]
and from the familiar equation between these coordinates we get
\[\frac{1}{AT^{2}}=\frac{\cos\varphi^{2}}{AP^{2}}+\frac{\sin\varphi^{2}}{AR^{2}}.\]

\NFolio{MB1}{134}If the radii of curvature of the curves \(PQ\), \(RS\), \(TU\) are \(r\), \(r'\), \(\varrho\), respectively, then
\[r:r':\varrho=AP^{2}:AR^{2}:AT^{2}\]
and the preceding equation becomes
\[\frac{1}{\varrho}=\frac{\cos\varphi^{2}}{r}+\frac{\sin\varphi^{2}}{r'}\]
the familiar relation between the greatest radius \(r\), the least \(r'\), and any other radius of curvature \(\varrho\) whose curve intersects that of the greatest at the angle \(\varphi\).

Finally, erect a normal to the surface at an arbitrary point of the small ellipse. Since the ellipse lies on the surface itself, this normal also meets the circumference of the ellipse at a right angle. Consequently the orthogonal projection of the normal onto the tangent plane is also a normal to the ellipse projected onto this plane, for example \(TN\). The normal to the surface at the point of contact is perpendicular to the tangent plane, and its orthogonal projection is therefore the point \(A\) itself. Now the only normals to an ellipse that meet its center are those drawn through the endpoints of its major and minor axes. It follows that if we draw a normal through a point \(A\) on the surface, the only other infinitely close normals that intersect it are those erected on the curves of greatest and least curvature that pass through \(A\) on the surface.

Very similar considerations apply in the second case, where the surface is also intersected by the plane that touches it. Let the plane of the paper (\Go{en-fig-MB1_134.27}{Fig. 27}) again be the tangent plane, with \(A\) the point of contact and \(KL\), \(MN\) the lines of intersection of the surface with the tangent plane. As already noted, these are the common asymptotes of the projections of the two hyperbolas in which the tangent plane, moving parallel to itself, intersects the surface immediately before and after contact. Let \(KPN..MQL\), \(KRM..NSL\) be these projections, the first belonging to the hyperbola above and the second to the hyperbola below the tangent plane at distance \(\pm i\). It is then clear that of all curves drawn on the surface \NFolio{MB1}{135}through \(A\), those inside the angles \(MAL\), \(KAN\) turn their concave sides and radii of curvature upward at \(A\), and those within the angles \(KAM\), \(NAL\) turn their concave sides and radii of curvature downward. Consequently, if the radii of curvature of the first curves are taken as positive, those of the second are negative, while the radii of curvature of the curves that coincide with the asymptotes are infinite.

\Figs{\OneFig{MB1_134.27}{27}}
If a curve drawn through \(A\) intersects one of the two hyperbolas at \(T\), its radius of curvature, taken in absolute value, \(=\frac{AT^{2}}{2i}\), and is thus smaller the smaller the angle that the curve makes with the principal axis \(PQ\) (or \(RS\)) of the hyperbola it intersects. Thus the two curves that coincide with the principal axes themselves each have the greatest curvature among the curves near them. They therefore intersect at right angles, and their radii of curvature have opposite signs.

Denote the absolute values of these radii of curvature of \(PQ\), \(RS\) by \(r\), \(r'\), and denote by \(\varrho\) the radius of curvature of any other curve \(TU\) through \(A\) that makes an angle equal to \(\varphi\) with \(PQ\). From the equation of the hyperbola, in the same way as we used that of the ellipse, we can show that
\[\frac{1}{\varrho}=\frac{\cos\varphi^{2}}{r}-\frac{\sin\varphi^{2}}{r'}.\]

We see also, just as before, that among all the normals drawn through points on the surface infinitely close to \(A\), the only ones that intersect the normal erected at \(A\) are those whose points lie on the curves of greatest curvature.

Finally, consider the case where
\[ax^{2}+bxy+cy^{2}\]
is a square and the plane touches the surface along a line. By a completely analogous procedure we see that if the tangent plane is moved parallel to itself by an infinitesimal of the second order toward the side where the surface lies, it intersects the surface in two parallel lines. The lines are separated by an infinitesimal of the first order, with the point of contact halfway between them. We can further conclude that of all the curves through the point of contact, the one that goes parallel to those parallels \NFolio{MB1}{136}has no curvature at all, while the one that intersects them at right angles has the greatest curvature. If we set the radius of curvature of the latter equal to \(r\) and keep the preceding notation, then
\[\frac{1}{\varrho}=\frac{\cos\varphi^{2}}{r}.\]
Finally, the only normals that intersect the normal through the point of contact are those drawn through points of the curve of greatest curvature. The normals through points of the curve with no curvature run parallel to that normal.

\ShortRule
\Head{\HeadMark{1.1-h648}{On Surfaces of the Second Order}On Surfaces of the Second Order.}
\SecKey{1.1-s110}§ 110. When \(t\) and \(u\) range over all their values, including the infinitesimal values taken there, the expression of the second order considered in \Go{en-1.1-s107}{§ 107},
\[A+tB+uC+(it^{2}+ktu+lu^{2})D\]
is also the expression for a surface of the second order in the ordinary sense. The proof will be given in the following chapter (\Go{en-1.1-s134}{§ 134}, 1). Taking it for granted, however, we can already determine the features by which to recognize which kind of surface it is.

For this purpose we must first look more closely at the sum of the coefficients in the expression. If we arrange it in powers of \(u\) and denote it by \(s\), it can be written as
\[s=lu^{2}+(kt+1)u+it^{2}+t+1.\]

Since in general
\[ax^{2}+bx+c=\frac{1}{4a}(v^{2}+d),\]
where
\[v=2ax+b\text{ and }d=4ac-b^{2},\]
it follows that
\[s=\frac{1}{4l}(v^{2}+d),\]
where
\[v=2lu+kt+1\]
\NFolio{MB1}{137}and
\[\begin{aligned} d&=4l(it^{2}+t+1)-(kt+1)^{2} \\ &=(4il-k^{2})t^{2}+2(2l-k)t+4l-1=\frac{w^{2}+e}{4(4il-k^{2})}, \end{aligned}\]
with
\[w=2(4il-k^{2})t+2(2l-k)\]
and
\[\begin{aligned} e&=4(4il-k^{2})(4l-1)-4(2l-k)^{2} \\ &=16l(4il-k^{2}-i+k-l). \end{aligned}\]
This gives
\[s=\frac{1}{4l}\left[v^{2}+\frac{w^{2}+e}{4(4il-k^{2})}\right]\]
where \(v\) and \(w\) are linear functions of \(t\) and \(u\).

Now there are three principal kinds of surfaces of the second order. The \Sp{ellipsoid} is confined to a finite region, and two \Sp{hyperboloids}, the \Sp{elliptic} and the \Sp{hyperbolic}, extend to infinity. The first of the two hyperboloids lies entirely on one side of each tangent plane, and the second is also intersected by such a plane.

If the hyperboloids are also surfaces of revolution, the elliptic one is produced by revolving a hyperbola about its principal axis, and the hyperbolic one by revolving it about its conjugate axis.

The surface represented by the expression is therefore an ellipsoid if \(s\) can never be equal to \(0\), that is, if \(4il-k^{2}\) and \(e\) are positive, or equivalently when
\[4il>k^{2}\text{ and }4il-k^{2}-i+k-l\]
has the same sign as \(l\) and hence as \(i\). For \(4il>k^{2}\) implies that \(i\) and \(l\) must have the same sign.

Second, the surface is an elliptic hyperboloid if \(s=0\) is possible and \(4il>k^{2}\) (\Go{en-1.1-s107}{§ 107}), and therefore if \(4il>k^{2}\) and
\[4il-k^{2}-i+k-l\]
has the opposite sign to \(i\) and \(l\).

Finally, the surface is a hyperbolic hyperboloid if \(4il<k^{2}\), whether \(e\) has a positive or a negative sign.

In the special case where
\[4il-k^{2}-i+k-l=0\]
the surface is a \Sp{paraboloid}, either \Sp{elliptic} or \Sp{hyperbolic} again according as \(4il>\) or \(<k^{2}\). Thus for an elliptic paraboloid \(s\) is equal to the sum of two squares and can \NFolio{MB1}{138}vanish only when \(v\) and \(w\) are both equal to \(0\), so the elliptic paraboloid extends to infinity only in the single direction determined by \(v=0\) and \(w=0\). For the hyperbolic paraboloid \(s\) is equal to the difference of two squares and hence can be resolved into two factors, so it can be zero for infinitely many corresponding values of the variables.

A still more special case is that where
\[4il-k^{2}=0\]
and hence contact takes place along a straight line. Indeed, the coefficient of \(D\) then becomes \(\frac{v^{2}}{4l}\), where
\[v=2lu+kt\]
and the expression reduces to
\[4lA+4ltB+2(v-kt)C+v^{2}D.\]
It therefore belongs to a \Sp{conical surface} whose directrix is
\[4lA+2vC+v^{2}D\equiv lA+xC+x^{2}D,\text{ for }v=2x\]
and whose vertex is \(2lB-kC\).

Finally, if \(4il-k^{2}\) vanishes and moreover
\[4il-k^{2}-i+k-l=0,\]
we find
\[k=2i=2l.\]
The vertex of that conical surface now has expression \(\equiv B-C\) and is thus at infinity. That is, the previous cone becomes a \Sp{cylinder} with the same directrix as the cone and with a generating line that moves parallel to the fundamental line \(BC\).

\SecKey{1.1-s111}§ 111. The expression
\[A+tB+uC+(it^{2}+ktu+lu^{2})D\]
for surfaces of the second order can be put in a very simple form when the trinomial coefficient of \(D\) can be resolved into two factors, and the corresponding surface is therefore a hyperbolic hyperboloid. For let the factors be
\[it+au=x,\quad t+bu=y\]
and hence
\[it^{2}+..=xy.\]
Then we can in turn represent \(t\) and \(u\) as linear functions of \(x\) and \(y\), and the expression, with \(x\) and \(y\) introduced as variables, takes the form
\[A+(cx+dy)B+(ex+fy)C+xyD.\]

\NFolio{MB1}{139}If we further set
\[cB+eC=\beta B_{\prime}\text{ and }dB+fC=\gamma C_{\prime}\]
and take \(B_{\prime}\), \(C_{\prime}\) as the fundamental points in place of \(B\), \(C\), we get the expression
\[A+\beta xB_{\prime}+\gamma yC_{\prime}+xyD\]
or, still more simply, if we write \(\frac{x}{\beta}\) and \(\frac{y}{\gamma}\) in place of \(x\) and \(y\), set \(\frac{1}{\beta\gamma}=\delta\), and leave off the primes on \(B\) and \(C\) that are no longer needed,
\[A+xB+yC+\delta xyD. \tag*{I)}\]

The fundamental plane tangent to the surface and the point of contact \(A\) have stayed the same. The present fundamental lines \(AB\) and \(AC\) are also the lines in which the tangent plane at \(A\) intersects the surface. For at \(y=0\) the expression reduces to \(A+xB\), and at \(x=0\) it reduces to \(A+yC\). The two intersections of the surface with the tangent plane at \(A\) are therefore \Sp{straight lines}.

The same holds for any other tangent plane. For suppose that at some point of the surface \(x=x'\), \(y=y'\). If in the expression for the surface we set \(x=x'\) and keep \(y\) as the variable in one instance and set \(y=y'\) and let \(x\) vary in the other, we get
\[\EqKey{en-eq-663-1}A+x'B+yC+\delta x'yD \tag*{1)}\]
\[\EqKey{en-eq-663-2}A+xB+y'C+\delta y'xD \tag*{2)}\]
the expressions for two \Sp{straight} lines passing through that point and lying on the surface itself. Now the plane through the tangents drawn to two lines on a surface at their intersection is the tangent plane of the surface at that point, and a straight line is its own tangent at every point. Thus the plane drawn through the straight lines 1) and \Go{en-eq-663-2}{2)} is tangent at that point and consequently intersects the surface in those two straight lines\Fn{Indeed, \Go{en-1.1-s105}{§ 105} also gives the expression for the tangent plane at the point where \(x=x'\) and \(y=y'\) as
\[A+(x'+v)B+(y'+w)C+\delta(x'y'+y'v+x'w)D\]
or, more simply, if we take \(x'+v\), \(y'+w\) as the variables and set them equal to \(x\), \(y\), as
\[A+xB+yC+\delta(y'x+x'y-x'y')D\]
an expression that reduces to \Go{en-eq-663-1}{1)} for \(x=x'\) and to \Go{en-eq-663-2}{2)} for \(y=y'\).}.

\NFolio{MB1}{140}\emph{Thus through every point of the hyperbolic hyperboloid we can draw two straight lines lying on the surface itself. All these straight lines form two systems such that each straight line in one system intersects each straight line in the other. The hyperboloid can therefore always be generated by the motion of a straight line, and in two ways.}

The converse holds too. \emph{Given three straight lines, no two of which lie in a plane, a fourth straight line moved so that it continually intersects the first three will generate a hyperbolic hyperboloid.}

For let \(AB\) and \(CD\) be two of the three straight lines. A straight line intersecting them has the expression (\Go{en-1.1-s56}{§ 56}, I, 1)
\[mxA+xB+nC+D \tag{\(A\)}\]
where \(m\) and \(n\) are constants still to be determined. We will determine them so that the straight line (\(A\)) passes through a particular point \(P\) of the straight line
\[(a+a'y)A+(b+b'y)B+yC+D. \tag{\(B\)}\]
For the particular value of the variable \(y\) in the expression (\(B\)) for \(P\), we must therefore have
\[n=y,\quad mx=a+a'y,\quad x=b+b'y\]
and hence
\[m=\frac{a+a'y}{b+b'y}.\]

If we substitute these values for \(m\) and \(n\) in the expression (\(A\)) and, for simplicity, take another variable \(z\) in place of \(x\) so that
\[x=(b+b'y)z\]
we get the expression for the required straight line intersecting \(AB\) and \(CD\) and passing through \(P\),
\[(a+a'y)zA+(b+b'y)zB+yC+D.\]

If we now let \(y\) vary, the expression we have found includes all the straight lines that meet \(AB\), \(CD\) and (\(B\)) at once. It is consequently the expression for the surface generated by the motion of a straight line whose directrices are the three straight lines \(AB\), \(CD\) and (\(B\)).

But if we take \(D\), \(C\), \(aA+bB\) and \(a'A+b'B\) as the fundamental points, the expression reduces to the form of expression I). The surface to which it belongs is therefore a hyperbolic hyperboloid.

\SecKey{1.1-s112}\NFolio{MB1}{141}§ 112. The hyperbolic paraboloid is to be considered a special kind of hyperbolic hyperboloid. For it arises from the hyperboloid when the sum of the coefficients in the latter's expression can be resolved into two factors, that is, when \(\delta=1\) in the simplified expression I). The expression for the hyperbolic paraboloid is therefore
\[A+xB+yC+xyD. \tag*{II)}\]

For this surface too we can draw through each of its points two straight lines lying on the surface itself,
\[\begin{aligned} &A+xB+y'C+y'xD, \\ &A+x'B+yC+x'yD. \end{aligned}\]
The first intersects the fundamental lines \(AC\) and \(BD\) and lies in a plane parallel to \(AB\) and \(CD\). The second intersects \(AB\) and \(CD\) and lies in a plane parallel to \(AC\) and \(BD\). Cf. the end of \Go{en-1.1-s56}{§ 56}.

\emph{The hyperbolic paraboloid thus contains two systems of straight lines of the same kind as on the hyperboloid, with the additional property that the straight lines of each system are parallel to a plane, or, what comes to the same thing, that they intersect three straight lines (belonging to the other system) parallel to a plane.}

It is easy to see for oneself that, \emph{conversely, a hyperbolic paraboloid is always generated when a straight line moves parallel to a given plane while passing through two given straight lines, or when it has as its directrices three straight lines parallel to one and the same plane.}

Finally, we can draw one further theorem from these properties of the hyperbolic hyperboloid and hyperbolic paraboloid.

\emph{Suppose we have three straight lines \(a\), \(b\), \(c\), no two of which lie in a plane, and four or more other straight lines \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\), each of which is intersected by all three of \(a\), \(b\), \(c\). Then every straight line \(d\) that intersects any three \(\alpha\), \(\beta\), \(\gamma\) of the straight lines \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) also intersects all the others \(\delta\), \(\ldots\). If \(a\), \(b\), \(c\) are parallel to a plane, then \(d\) is also parallel to that same plane, and the straight lines \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) are likewise parallel to a plane.}

\ShortRule
\NFolio{MB1}{142}\Head{\HeadMark{1.1-h677}{On Developable Surfaces}On Developable Surfaces.}
\SecKey{1.1-s113}§ 113. If \(p\), \(q\), \(r\), \(s\) are taken as constant and \(v\) as variable, the expression
\[(pv+q)A+(rv+s)B+vC+D \tag{\(A\)}\]
is the general expression for a straight line (\Go{en-1.1-s47}{§ 47}). But if we let \(p\), \(q\), \(r\), \(s\) be arbitrary functions of a second variable \(w\), independent of \(v\), then (\(A\)) becomes the general expression for a surface generated by the motion of a straight line. Cf. \Go{en-1.1-s101}{§ 101}.

An example is the expression above for the hyperbolic hyperboloid. For this surface \(p\), \(q\), \(r\), \(s\) are linear functions of \(w\), and thus the expression (\(A\)) also belongs to a straight line when \(v\) is taken as constant and \(w\) as variable. Hence a straight line can describe this surface in two ways. It is also easy to see how to bring the expression (\(A\)) back to the simple form I) in \Go{en-1.1-s111}{§ 111} by choosing other fundamental points.

\SecKey{1.1-s114}§ 114. When the surface (\(A\)) is generated, the straight line immediately following the straight line
\[(pv+q)A+(rv+s)B+vC+D\]
is
\[[(p+dp)x+q+dq]A+[(r+dr)x+s+ds]B+xC+D.\]

Two such successive straight lines in general do not intersect. But if it happens that they do, we have \(v=x\) at the point of intersection (\Go{en-1.1-s48}{§ 48}), and
\[vdp+dq=0,\quad vdr+ds=0,\]
hence
\[dp:dq=dr:ds,\]
from which we can determine the values of \(v\) and \(w\) corresponding to the intersection.

Thus if every two successive positions of the generating line are always to intersect or at least lie in a plane, the differentials of the four functions \(p\), \(q\), \(r\), \(s\) must stand in a geometric proportion independently of any particular value of \(w\).

In this case we can imagine the entire surface as made up of plane elements of unlimited length and infinitesimal width, adjoining along their long \NFolio{MB1}{143}sides. Imagine turning the first of these elements about its straight line of intersection with the second until it falls in the plane of the second, then turning the first two elements together about the intersection of the second and third until they fall in the plane of the third, and so on. The surface is gradually developed and spread out in a plane. We therefore call surfaces of this kind \Sp{developable surfaces}.

To get their general expression, set, by the proportion above,
\[\frac{dp}{dr}=\frac{dq}{ds}=z\]
and then we have
\[p=\int zdr,\quad q=\int zds.\]
Therefore, substituting these integrals for \(p\) and \(q\) in the expression (\(A\)) gives
\[(v\int zdr+\int zds)A+(rv+s)B+vC+D \tag*{I)}\]
where \(r\), \(s\), \(z\) are arbitrary functions of the variable \(w\).

\SecKey{1.1-s115}§ 115. The expression for a developable surface can be put in several other forms, which can be found both by geometric considerations and by analytic transformations of the expression I).

First, we can think of all the different planes containing the plane elements of the surface as the positions of a plane moving according to a certain law, and thus regard the positions of the generating line as the intersections of any two immediately successive positions of the moving plane.

Now let the expression for this plane (\Go{en-1.1-s51}{§ 51}) be
\[(u+tx+zy)A+yB+xC+D \tag{\(B\)}\]
where \(t\), \(u\), \(z\) are constant for the same plane but vary from one plane to the next. If we take \(t\), \(u\), \(z\) as arbitrary functions of a variable \(w\), the next plane is
\[[u+du+(t+dt)x+(z+dz)y]A+yB+xC+D\]
and for its intersection with the preceding one (\Go{en-1.1-s53}{§ 53}) we have
\[du+xdt+ydz=0.\]

Using this to eliminate \(y\) from either expression gives the expression for the line of intersection, or the generating straight line, and hence also for the developable surface it generates,
\[\left[u+tx-z\left(\frac{du}{dz}+x\frac{dt}{dz}\right)\right]A-\left(\frac{du}{dz}+x\frac{dt}{dz}\right)B+xC+D. \tag*{II)}\]

\NFolio{MB1}{144}Note also that the plane (\(B\)) in every one of its positions touches the surface II), and that the surface itself is the \Sp{enveloping} surface of the region swept out by the plane.

\SecKey{1.1-s116}§ 116. All the points in which any two immediately successive positions of the straight line generating a developable surface intersect form a line of double curvature, the so-called \Sp{edge of regression} of the surface (\emph{arête de rebroussement}\Qm{12}\Qt{12}{``edge of regression''}), to which the straight lines themselves are tangents. For on each of these straight lines lie two successive points of the curve, the one at which it is intersected by the immediately preceding straight line, and the other at which it is intersected by the immediately following one. Thus we can also imagine a developable surface generated by moving a tangent along a line of double curvature and arrive in the following way at another general expression for these surfaces.

Let the expression for the edge of regression be
\[tA+uB+zC+D \tag{\(C\)}\]
where \(t\), \(u\), \(z\) are arbitrary functions of a variable \(w\), so that \(t\) and \(u\) are also functions of \(z\). Then for a particular \(z\) the expression for the tangent drawn to the curve is
\[\left(t+x\frac{dt}{dz}\right)A+\left(u+x\frac{du}{dz}\right)B+(z+x)C+D \tag*{III)}\]
and this is therefore the expression for a developable surface as soon as we take \(z\) to vary as well as \(x\).

\SecKey{1.1-s117}§ 117. I now want to show how the expressions II) and III) can also be derived from I) by analytic operations. To do this, I first put
\[rdz=-dt,\quad sdz=-du\]
and then we have
\[\begin{gathered} r=-\frac{dt}{dz},\quad s=-\frac{du}{dz}, \\ p=\int zdr=zr-\int rdz=-z\frac{dt}{dz}+t, \\ q=\int zds=zs-\int sdz=-z\frac{du}{dz}+u. \end{gathered}\]

But substituting these values in the expression I) gives the expression II).

\NFolio{MB1}{145}Further, all that is needed is for the differentials of the four functions \(p\), \(q\), \(r\), \(s\) to stand in a geometric proportion. Thus if the expression
\[(pv+q)A+(rv+s)B+..\]
belongs to a developable surface, the same must hold for the expression
\[(p+rv)A+(q+sv)B+vC+D.\]
If we now substitute into the latter expression the values given for \(p\), \(q\), \(r\), \(s\), we get
\[\left[t-(z+v)\frac{dt}{dz}\right]A+\left[u-(z+v)\frac{du}{dz}\right]B+vC+D\]
which reduces to III) if we take \(z+v\) as the variable instead of \(v\) and then change the sign of \(z\).

\ShortRule
\Head{\HeadMark{1.1-h696}{Chapter Nine. Conversion of Barycentric Expressions into Equations Between Parallel Coordinates and Conversely}Chapter Nine.\NL Conversion of Barycentric Expressions into Equations Between Parallel Coordinates and Conversely.}
\SecKey{1.1-s118}§ 118. \Sp{Problem}. The coordinates of the points \(A\), \(B\), \(C\), \(D\), .. are given with respect to an arbitrary system of three axes \(X\), \(Y\), \(Z\). Find the coordinates of the point
\[P\equiv pA+qB+rC+sD+\ldots\]
with respect to the same system of axes.

\Sp{Solution}. Let the given coordinates of \(A\), \(B\), \(C\), \(\ldots\) be, in order, the triples \(a\), \(a'\), \(a''\) and \(b\), \(b'\), \(b''\) and \(c\), \(c'\), \(c''\) and so on, and let the coordinates of \(P\) sought be \(x\), \(y\), \(z\). Now by \Go{en-1.1-s13}{§§ 13} and \Go{en-1.1-s8}{8} the expression
\[P\equiv pA+qB+\ldots\]
means simply that if we draw parallels in any direction through the points \(P\), \(A\), \(B\), \(C\), \(\ldots\) and intersect them with an arbitrarily placed plane at \(P'\), \(A'\), \(B'\), \(C'\), \(\ldots\), then
\[p\cdot AA'+q\cdot BB'+r\cdot CC'+..=(p+q+r+..)PP'.\]
\NFolio{MB1}{146}Thus first give the parallels the direction of the axis \(X\) and take the plane \(YZ\) as the intersecting plane. Then those intercepts are the coordinates parallel to \(X\) themselves, so that \(AA'=a\), \(BB'=b\), \(CC'=c\), and so on, and \(PP'=x\). Hence
\[pa+qb+rc+\ldots=(p+q+r+\ldots)x\]
and
\[x=\frac{pa+qb+rc+\ldots}{p+q+r+\ldots}.\]

In exactly the same way, by taking the parallels in the direction of the axis \(Y\) or \(Z\) and choosing the plane \(ZX\) or \(XY\) as the intersecting plane, we find
\[y=\frac{pa'+qb'+rc'+\ldots}{p+q+r+\ldots},\quad z=\frac{pa''+qb''+rc''+\ldots}{p+q+r+\ldots}.\]

\SecKey{1.1-s119}§ 119. \Sp{Addition}. If the points \(A\), \(B\), \(C\), \(\ldots\) and hence \(P\) lie in one and the same plane, then on taking this plane as the plane \(XY\) we have \(a''\), \(b''\), \(c''\), \(\ldots\) all zero, and \(z=0\). The point \(P\) is then already determined by the coordinates
\[x=\frac{pa+qb+rc+\ldots}{p+q+r+\ldots},\quad y=\frac{pa'+qb'+rc'+\ldots}{p+q+r+\ldots}.\]

If all the points lie on a straight line, however, and we take it as the axis \(X\), then \(a''\), \(b''\), \(c''\), \(\ldots\) vanish and \(z=0\), and likewise \(a'\), \(b'\), \(c'\), \(\ldots\) vanish and \(y=0\). Thus \(P\) is found from the equation
\[x=\frac{pa+qb+rc+\ldots}{p+q+r+\ldots}\]
alone. Here \(a\), \(b\), \(c\), \(\ldots\), \(x\) are the distances of the points \(A\), \(B\), \(C\), \(\ldots\), \(P\) from an arbitrary origin chosen on the line.

\SecKey{1.1-s120}§ 120. \Sp{Problem}. A point \(P\) on a straight line is given by its distance \(x\) from an arbitrary origin on the line. Find the expression for \(P\) with respect to two fundamental points \(A\), \(B\) on the same line, likewise given by their distances \(a\), \(b\) from the origin.

\Sp{Solution}. Put
\[P\equiv pA+qB\]
then by the preceding results
\[x=\frac{pa+qb}{p+q}.\]
\NFolio{MB1}{147}Thus
\[p(x-a)+q(x-b)=0\]
and
\[p:q=x-b:-(x-a)\]
and consequently
\[P\equiv(x-b)A-(x-a)B.\]

\SecKey{1.1-s121}§ 121. \Sp{Additions}. \emph{a}) Since
\[AP=x-a\text{ and }BP=x-b\]
we have the ratio
\[AP:PB=x-a:-(x-b)\]
from which we get the same expression for \(P\) by \Go{en-1.1-s22}{§ 22}, \emph{b}.

\emph{b}) If we take one of the two fundamental points itself, say \(B\), as the origin, then \(b=0\), \(a=BA\), and the formulas become
\[x=\frac{p\cdot BA}{p+q},\quad p:q=\frac{x}{BA}:1-\frac{x}{BA}. \tag*{I)}\]

\SecKey{1.1-s122}§ 122. \Sp{Problem}. Let a point \(P\) in a plane and three fundamental points \(A\), \(B\), \(C\) in the same plane have, with respect to any system of two axes in the plane, the respective coordinate pairs \(x\), \(y\) and \(a\), \(a'\) and \(b\), \(b'\) and \(c\), \(c'\). Find the expression for \(P\) in terms of \(A\), \(B\), \(C\).

\Sp{Solution}. Put
\[P\equiv pA+qB+rC\]
then by \Go{en-1.1-s119}{§ 119} we have
\[\begin{aligned} p(x-a)+q(x-b)+r(x-c)&=0, \\ p(y-a')+q(y-b')+r(y-c')&=0. \end{aligned}\]
It follows that
\[\begin{gathered} p:q:r=(x-b)(y-c')-(x-c)(y-b'): \\ (x-c)(y-a')-(x-a)(y-c'):(x-a)(y-b')-(x-b)(y-a'), \end{gathered}\]
and all that remains is to substitute these quantities proportional to \(p\), \(q\), \(r\) into the expression \(pA+qB+rC\) taken for \(P\).

\SecKey{1.1-s123}§ 123. \Sp{Additions}. \emph{a}) It was proved in \Go{en-1.1-s23}{§ 23} that the coefficients \(p\), \(q\), \(r\) are proportional to the triangles \(PBC\), \(PCA\), \(PAB\). The same can be seen here, since the quantity \((x-b)(y-c')-(x-c)(y-b')\) proportional to \(p\) expresses twice the triangle \(PBC\) if the axes intersect at right angles. But if the axes intersect at any \NFolio{MB1}{148}other angle, that quantity is equal to twice the triangle \(PBC\) divided by the sine of the angle between the axes.

\emph{b}) To make the formulas simpler, and thus more suitable for later applications, let us take two of the three fundamental lines themselves, for instance \(CA\) and \(CB\), as the axes \(X\) and \(Y\). Then \(c\), \(c'\) and \(a'\) vanish. We have \(b=0\), \(a=CA\) and \(b'=CB\), and we get
\[\begin{gathered} x=\frac{p\cdot CA}{p+q+r},\quad y=\frac{q\cdot CB}{p+q+r}, \\ p:q:r=\frac{x}{CA}:\frac{y}{CB}:1-\frac{x}{CA}-\frac{y}{CB}. \end{gathered} \tag*{II)}\]

\emph{c}) We can also derive these last formulas as follows without returning to the meaning of a barycentric expression itself. Draw through \(P\) a parallel to \(CB\) that intersects \(CA\) at \(M\). Then \(CM=x\) and the ratio is
\[CM:CA=x:CA=CMB:CAB\]
(\Go{en-1.1-s18}{§ 18}, \emph{b}).

But since \(M\) and \(P\) lie on a parallel to \(CB\), we have \(CMB=CPB=PBC\) and therefore
\[x:CA=PBC:ABC=p:p+q+r\]
(\Go{en-1.1-s23}{§ 23}).

In the same way, by drawing a parallel to \(CA\) through \(P\), we find the value given above for the coordinate \(y\).

\SecKey{1.1-s124}§ 124. \Sp{Problem}. A point \(P\) in space is given by three coordinates \(x\), \(y\), \(z\) with respect to an arbitrary system of three axes. Four fundamental points are likewise given by their coordinates with respect to the same system, \(a\), \(a'\), \(a''\) for \(A\), \(b\), \(b'\), \(b''\) for \(B\), \(c\), \(c'\), \(c''\) for \(C\), and \(d\), \(d'\), \(d''\) for \(D\). Find the expression for \(P\) in terms of \(A\), \(B\), \(C\), \(D\).

\Sp{Solution}. Put
\[P\equiv pA+qB+rC+sD\]
then by \Go{en-1.1-s118}{§ 118} we have
\[\begin{aligned} p(x-a)+q(x-b)+r(x-c)+s(x-d)&=0, \\ p(y-a')+q(y-b')+r(y-c')+s(y-d')&=0, \\ p(z-a'')+q(z-b'')+r(z-c'')+s(z-d'')&=0, \end{aligned}\]
from which we can determine the ratios of \(p\), \(q\), \(r\), \(s\) to one another. For if we denote by \([bcd]\) a function formed from \(x-b\), \(x-c\), \(x-d\), \(y-b'\), \(\ldots\) in the same way as \((bcd)\) was formed from \(b\), \(c\), \(d\), \(b'\), \(c'\), \(\ldots\) in a very similar calculation in \Go{en-1.1-s50}{§ 50}, \emph{a}, and so on, then the ratios are
\[p:q:r:s=[bcd]:-[cda]:[dab]:-[abc].\]

\SecKey{1.1-s125}\NFolio{MB1}{149}§ 125. \Sp{Additions}. \emph{a}) By \Go{en-1.1-s25}{§ 25} the coefficients \(p:q:r:s\) are in the same ratios as the pyramids
\[PBCD:-PCDA:PDAB:-PABC.\]
In agreement with this, for a rectangular system of axes the function \([bcd]\) here is equal to six times the pyramid \(PBCD\). For an oblique system it is equal to six times the pyramid \(PBCD\) divided by the product of the sine of the angle between any two of the three axes and the sine of the angle that the third axis makes with the plane of the first two\Fn{This product in turn can be considered as six times a pyramid one of whose vertices is the origin of the coordinates, while the other three vertices lie on the axes themselves, each at a distance from the origin equal to the length taken as the unit. If we denote the three angles that the axes make with one another by \(\alpha\), \(\beta\), \(\gamma\), the product has the symmetric expression
\[\sqrt{1+2\cos\alpha\cos\beta\cos\gamma-\cos\alpha^{2}-\cos\beta^{2}-\cos\gamma^{2}}.\]
}.

\emph{b}) We arrive at very simple formulas by taking three of the fundamental lines, for example \(DA\), \(DB\), \(DC\), as the axes \(X\), \(Y\), \(Z\). This makes \(d\), \(d'\), \(d''\), \(a'\), \(a''\), \(b\), \(b''\), \(c\) all zero, and we have \(c'=0\), \(a=DA\), \(b'=DB\), \(c''=DC\). We thus get
\[\begin{gathered} x=\frac{p\cdot DA}{p+q+r+s},\quad y=\frac{q\cdot DB}{p+q+r+s},\quad z=\frac{r\cdot DC}{p+q+r+s}, \\ p:q:r:s=\frac{x}{DA}:\frac{y}{DB}:\frac{z}{DC}:1-\frac{x}{DA}-\frac{y}{DB}-\frac{z}{DC}. \end{gathered} \tag*{III)}\]

\emph{c}) Draw a plane through \(P\) parallel to \(BCD\), intersecting \(DA\) at \(M\). Then \(DM=x\), and the ratio is
\[DM:DA=x:DA=DMBC:DABC\]
(\Go{en-1.1-s20}{§ 20}, \emph{b}).

But \(P\) and \(M\) lie in a plane parallel to \(BCD\), so \(DMBC=DPBC\) and
\[x:DA=PBCD:ABCD=p:p+q+r+s\]
(\Go{en-1.1-s25}{§ 25}), as before. In exactly the same way we can also find the values of \(y\) and \(z\) independently of the general formulas in \Go{en-1.1-s118}{§ 118}.

\SecKey{1.1-s126}§ 126. All the formulas that reduce the barycentric determination of a point to the ordinary determination by coordinates can be made a little simpler still by first dividing each coefficient in the expression by \NFolio{MB1}{150}the sum of all the coefficients. For if we call the resulting new coefficients \(\mathfrak{p}\), \(\mathfrak{q}\), \(\mathfrak{r}\), \(\ldots\), so that
\[\mathfrak{p}=\frac{p}{p+q+r+..},\quad \mathfrak{q}=\frac{q}{p+q+r+..},\quad \mathfrak{r}=\frac{r}{p+q+r+..}\]
and so on, and thus
\[\mathfrak{p}+\mathfrak{q}+\mathfrak{r}+..=1\text{ and }P=\mathfrak{p}A+\mathfrak{q}B+\mathfrak{r}C+..\]
then the denominator disappears from the formulas for the coordinates. In particular, the formulas I), II), III) become
\[x=\mathfrak{p}\cdot BA \tag*{I)}\]
where
\[P=\mathfrak{p}A+\mathfrak{q}B,\]
\[x=\mathfrak{p}\cdot CA,\quad y=\mathfrak{q}\cdot CB \tag*{II)}\]
where
\[P=\mathfrak{p}A+\mathfrak{q}B+\mathfrak{r}C,\]
and
\[x=\mathfrak{p}\cdot DA,\quad y=\mathfrak{q}\cdot DB,\quad z=\mathfrak{r}\cdot DC \tag*{III)}\]
where
\[P=\mathfrak{p}A+\mathfrak{q}B+\mathfrak{r}C+\mathfrak{s}D,\]
or quite simply
\[x=\mathfrak{p} \tag*{I)}\]
\[x=\mathfrak{p},\quad y=\mathfrak{q} \tag*{II)}\]
\[x=\mathfrak{p},\quad y=\mathfrak{q},\quad z=\mathfrak{r} \tag*{III)}\]
if for the positive unit of each coordinate we take the distance from the fundamental point chosen as origin to the other fundamental point on the axis parallel to that coordinate, and thus set the positive direction of each axis from the first of these fundamental points toward the second. Under these assumptions the coordinates are therefore equal to the coefficients themselves.

Now for
\[P=\mathfrak{p}A+\mathfrak{q}B+\mathfrak{r}C\]
the coordinates of \(P\) are \(\mathfrak{p}\), \(\mathfrak{q}\) if we take \(CA\), \(CB\) as the axes. Likewise \(\mathfrak{q}\), \(\mathfrak{r}\) are the coordinates of the same point if we take \(AB\), \(AC\) as the axes, and \(\mathfrak{r}\), \(\mathfrak{p}\) are its coordinates with \(BC\), \(BA\) as the system of axes. Any three-term expression for a point in a plane may thus be viewed as a combination of three coordinate systems, of which any two have one axis in common and whose three essentially different axes form the fundamental triangle.

In the same way, after division \NFolio{MB1}{151}by the sum of the coefficients, the coefficients in the four-term expression for a point in space are simply the coordinates of the point referred to four different systems whose origins are the vertices and whose axes are the edges of the fundamental pyramid.

Finally, for a point lying on a straight line,
\[P=\mathfrak{p}A+\mathfrak{q}B\]
either \(\mathfrak{p}\) or \(\mathfrak{q}\) is the abscissa of \(P\), according as we take \(B\) or \(A\) as the origin.

\SecKey{1.1-s127}§ 127. For ease of calculation, we will retain for the applications that now follow the assumptions made above. We take the fundamental lines as axes and use different units of length to measure the coordinates along different axes, measuring each coordinate by the distance between the two fundamental points on its axis. Just as we have so far disregarded the distances between the fundamental points, we will now leave both the angles between the axes and the ratio of the units with which the coordinates on different axes are measured undetermined. The greater generality this gives to the ordinary determination by coordinates will be the subject of a separate investigation later on. For now, let us remark only that if we leave the distances between the fundamental points, or rather the ratios of these distances to one another, undetermined, then the angles of the fundamental triangle and the fundamental pyramid also remain undetermined. So do all the angles of a figure referred to them, and all other ratios that depend on functions of angles, such as the ratio of two straight lines that are not parts of one and the same straight line.

\SecKey{1.1-s128}§ 128. Only by taking account of the distances between the fundamental points and introducing them into the coefficients of the fundamental points can we express points, lines, and so on whose positions with respect to the fundamental points are determined by functions of angles. Thus, for example, if we denote the sides \(BC\), \(CA\), \(AB\) of the fundamental triangle by \(a\), \(b\), \(c\), respectively, we find
\[P\equiv aA+bB+cC\]
\NFolio{MB1}{152}for the center of the circle inscribed in the triangle \(ABC\). For if \(P\) is this point, then the triangles \(PBC\), \(PCA\), \(PAB\) are half the products of \(a\), \(b\), \(c\) and the radius of the circle, and so are in the ratios \(a:b:c\). But the expression shows the same ratio.

Likewise, it is easy to see that if we represent the point of intersection of the three perpendiculars dropped from the vertices of the triangle to the opposite sides by
\[Q\equiv fA+gB+hC\]
the center of the circumscribed circle is
\[R\equiv (g+h)A+(h+f)B+(f+g)C\]
and, with \(a\), \(b\), \(c\) in their previous senses, the ratio must be
\[f:g:h=\frac{1}{b^{2}+c^{2}-a^{2}}:\frac{1}{c^{2}+a^{2}-b^{2}}:\frac{1}{a^{2}+b^{2}-c^{2}}.\]

From this it follows very easily that
\[Q+2R=A+B+C=3S.\]
This gives the familiar theorem that in every triangle the common intersection of the perpendiculars from the vertices to the opposite sides, \(Q\), the center of the circumscribed circle, \(R\), and the center of gravity of the triangle, \(S\), lie on a straight line, and that \(SQ=2RS\).

But I will spend no more time on this, since expressions of this sort will have no more place in what follows than they have had up to now.

\ShortRule
\SecKey{1.1-s129}§ 129. \Sp{Problem}. From the expression for a curve in a plane, find the equation of the curve between parallel coordinates, and conversely derive the expression from the equation.

\Sp{Solution}. Let the expression for the curve be
\[pA+qB+rC\]
where \(p\), \(q\), \(r\) are given functions of a variable \(v\). Taking \(CA\) and \(CB\) as the axes and their lengths as the respective units, we find the equation sought between \(x\) and \(y\) by eliminating \(v\) from the equations
\[(p+q+r)x=p,\quad (p+q+r)y=q.\]
For the converse, try to represent \(x\) and \(y\) as functions, rational if possible, of a third variable \(v\) that satisfy the given equation between \(x\) and \(y\). \NFolio{MB1}{153}Substitute these functions for \(x\) and \(y\) in
\[xA+yB+(1-x-y)C\tag*{II*)}\]
to get the required expression (\Go{en-1.1-s123}{§ 123}, \emph{b}).

\SecKey{1.1-s130}§ 130. \Sp{Examples}. 1) In \Go{en-1.1-s61}{§ 61} we proved that every expression for a curve of the second order can be brought to the simple form
\[\alpha A+vB+v^{2}C\]
by changing the fundamental points. To find the equation corresponding to this curve, set, as above,
\[(\alpha+v+v^{2})x=\alpha,\quad (\alpha+v+v^{2})y=v.\]
This gives at once
\[v=\alpha\frac{y}{x}\]
and using it to eliminate \(v\) from either equation gives
\[x^{2}+xy+\alpha y^{2}=x\]
the equation of a line of the second order in the ordinary sense too, that is, of a conic. As already indicated in \Go{en-1.1-s63}{§ 63}, we can also see from this equation that the line is an ellipse, a hyperbola, or a parabola, according as \(\alpha\) is taken to be greater than, less than, or equal to \(\frac{1}{4}\).

If we let the lengths \(CA\) and \(CB\), measured on one and the same scale, equal \(a\) and \(b\) respectively, then to express the coordinates on that same scale in the equation, we need only substitute \(\frac{x}{a}\) and \(\frac{y}{b}\) for \(x\) and \(y\). We get
\[b^{2}x^{2}+abxy+\alpha a^{2}y^{2}=ab^{2}x.\]

This leaves unchanged the criterion for which kind of conic the equation belongs to (\(\alpha\) greater than, less than, or equal to \(\frac{1}{4}\)).

2) Let the following expression be given for a line of the third order,
\[A+vB+v^{3}C.\]
Then
\[(1+v+v^{3})x=1,\quad (1+v+v^{3})y=v,\]
hence \(v=\frac{y}{x}\), and using this to eliminate \(v\) gives
\[x^{3}+x^{2}y+y^{3}=x^{2}.\]

The line is thus also of the third order according to its equation.

\NFolio{MB1}{154}\Go{en-fig-MB1_154.28}{Fig. 28} shows this curve. It has a point of inflection at \(A\) (\Go{en-1.1-s78}{§ 78}) and \(AB\) as its tangent. If we then put \(v=\frac{1}{w}\), the expression becomes
\[w^{3}A+w^{2}B+C\]
and it is clear from \Go{en-1.1-s79}{§ 79} that the curve forms a cusp of the first kind at \(C\) and is touched by \(CB\). Finally, the only factor in the sum of the coefficients,
\[v+(0,68232=a),\]
shows that the curve has two infinite branches extending in opposite directions and a straight-line asymptote (\Go{en-1.1-s94}{§ 94}). To find this asymptote, set that factor
\[v+a=z,\]
substitute \(z-a\) for \(v\) in the expression for the curve and retain only the first power of \(z\). This gives the expression for the asymptote,
\[A+(z-a)B+(3a^{2}z-a^{3})C.\]

Its intersections with the fundamental lines are therefore
\[B+3a^{2}C,\quad 2a^{3}C+A,\quad A-\frac{2}{3}aB\]
or
\[B+1,397\,C,\quad C+1,574\,A,\quad A-0,455\,B\]
from which the asymptote can easily be constructed.

\Figs{\OneFig{MB1_154.28}{28}}
3) The equation for the hyperbola referred to its asymptotes is
\[xy=k.\]

To convert this equation into an expression, put \(x=v\) and hence \(y=\frac{k}{v}\). If we substitute these values into II*) and clear the fractions, we get
\[v^{2}A+kB+(v-v^{2}-k)C\]
the expression for a hyperbola with \(CA\) and \(CB\), the axes of the preceding coordinate system, as its asymptotes.

The expression becomes a little simpler if we take a tangent to the hyperbola as the third fundamental line \(AB\). By \Go{en-1.1-s63}{§ 63}, 2 the coefficient of \(C\) must then be a square, so \(k=\frac{1}{4}\), and the expression becomes
\[v^{2}A+\frac{1}{4}B-(v-\frac{1}{2})^{2}C\]
or
\[w^{2}A+B-(w+1)^{2}C\]
if we put
\[v=-\frac{1}{2}w.\]
\NFolio{MB1}{155}This is the expression for a hyperbola with \(CA\) and \(CB\) as asymptotes and \(AB\) as any tangent. For the point of contact of the latter we have \(v=\frac{1}{2}\) or \(w=-1\) and hence this point itself is \(\equiv A+B\). From this we see, as is already known from elsewhere, that the part of a tangent between the asymptotes is bisected at the point of contact.

For \(k=\frac{1}{4}\) the equation of the hyperbola becomes \(xy=\frac{1}{4}\). By the preceding result this must be an equation such that the straight line through the two points \(A\), \(B\), which are one respective unit of length away from the origin \(C\) on the asymptotes or axes, touches the hyperbola. Indeed, the equation of this straight line is
\[x+y=1\]
and the line itself touches the hyperbola at the point (\(x=\frac{1}{2}\), \(y=\frac{1}{2}\)).

I must add a remark here about the sum of the coefficients. In the present example this sum is equal to \(v\) because the squares of \(v\) cancel one another. It would therefore seem that the curve has just one point at infinity, the point \(B-C\) for \(v=0\), and hence just one asymptote \(BC\). But notice that whenever the highest powers of the variable \(v\) in the sum of the coefficients of an expression cancel one another, the sum must be taken to become zero for \(v=\infty\) too, since for \(v=\infty\) all the lower powers of \(v\) cease to count compared with the highest. Thus, if we retain only the squares of \(v\), our expression for the hyperbola reduces to \(v^{2}A-v^{2}C\) and reveals the existence of a second asymptote \(AC\). To dispense with infinity, substitute any fractional function for \(v\) before adding the coefficients. After clearing the fractions, the sum of the coefficients will contain the denominator of the function as a factor as well, so making the denominator vanish, which makes \(v=\infty\), will also make the sum equal to zero. If, for example, we set
\[v=\frac{1}{2}\frac{z+1}{z-1}\]
then
\[v-\frac{1}{2}=\frac{1}{z-1}\]
and the preceding expression becomes
\[(z+1)^{2}A+(z-1)^{2}B-4C.\]
\NFolio{MB1}{156}Here the sum of the coefficients, equal to \(2(z^{2}-1)\), vanishes for \(z=\pm 1\). The value \(z=1\) gives the asymptote \(AC\), and \(z=-1\) gives the asymptote \(BC\).

4) Convert the equation for an ellipse referred to conjugate diameters \(2a\) and \(2b\),
\[\frac{x^{2}}{a^{2}}+\frac{y^{2}}{b^{2}}=1,\]
into an expression. To represent \(x\) and \(y\) first as rational functions of a third variable, put
\[\frac{y}{b}=\sqrt{1-\frac{x^{2}}{a^{2}}}=1-\frac{xv}{a}\]
and on working this out we get
\[x=\frac{2av}{1+v^{2}},\quad y=\frac{b(1-v^{2})}{1+v^{2}}.\]

Substituting these values into II*) gives
\[2avA+b(1-v^{2})B+[1-b-2av+(1+b)v^{2}]C\]
the expression for an ellipse with center \(C\) and with two conjugate diameters \(2a\) and \(2b\) lying along the fundamental lines \(CA\) and \(CB\). Thus \(2a\) and \(2b\) are to be understood in the expression as the numerical values of these lines, the first measured with \(CA\) as its unit and the second with \(CB\) as its unit. Accordingly, if we set \(a=1\), that is, \(=CA\), then \(A\) becomes the endpoint of a diameter and we get the expression
\[2vA+b(1-v^{2})B+[(1-v)^{2}-b(1-v^{2})]C\]
in which, as required (\Go{en-1.1-s63}{§ 63}, 3), the coefficients of \(B\) and \(C\) have a common factor, \(1-v\). If we also set \(b=1\), that is, equal to \(CB\), then the ellipse passes through \(B\) as well, and the expression becomes
\[2vA+(1-v^{2})B-2v(1-v)C\]
in which the coefficients of \(A\) and \(C\) also have a common factor, \(v\). Thus this is the expression for an ellipse that has the fundamental sides \(CA\) and \(CB\), in both position and length, as two conjugate semidiameters.

\SecKey{1.1-s131}§ 131. \Sp{Problem}. From the expression for a curve in space, find the two equations of the curve, and conversely find the expression from its equations.

\Sp{Solution}. Let the expression for the curve be
\[pA+qB+rC+sD\]
\NFolio{MB1}{157}where \(p\), \(q\), \(r\), \(s\) are therefore given functions of a variable \(v\). Eliminating \(v\) from the three equations
\[(p+q+r+s)x=p,\quad (p+q+r+s)y=q,\quad (p+q+r+s)z=r\]
gives two equations between the coordinates \(x\), \(y\), \(z\) parallel to the fundamental lines \(DA\), \(DB\), \(DC\). These are the required equations for the curve.

Conversely, if the two equations between \(x\), \(y\), \(z\) are given, look for three functions, rational if possible, of a variable \(v\) that satisfy the equations when substituted respectively for \(x\), \(y\), \(z\). Substituting these functions in
\[xA+yB+zC+(1-x-y-z)D\tag*{III*)}\]
gives the required expression (\Go{en-1.1-s125}{§ 125}, \emph{b}).

\SecKey{1.1-s132}§ 132. \Sp{Examples}. 1) By changing the fundamental points, the general expression for lines of the third order in space can always be reduced (\Go{en-1.1-s96}{§ 96}) to the simple form
\[aA+bvB+cv^{2}C+dv^{3}D.\]
Now put
\[a+bv+cv^{2}+dv^{3}=t\]
then
\[tx=a\tag*{1)}\]
\[\EqKey{en-eq-749-2}ty=bv\tag*{2)}\]
\[\EqKey{en-eq-749-3}tz=cv^{2}\tag*{3)}\]
which gives at once
\[b^{2}xz=acy^{2}\tag*{4)}\]
as one equation between \(x\), \(y\), \(z\). Further,
\[t(x+y+z)=a+bv+cv^{2}=t-dv^{3}\]
and if we substitute for \(v^{3}\) the value \(\frac{b}{c^{2}}t\frac{z^{2}}{y}\) that follows from \Go{en-eq-749-2}{2)} and \Go{en-eq-749-3}{3)}, we get
\[c^{2}y(1-x-y-z)=bdz^{2}\tag*{5)}\]
the other equation for the curve.

2) Let the two equations for a curve in space be given as
\[yz+zx+xy=0,\quad xyz=1.\]
Eliminating \(z\) from them gives
\[x+y+x^{2}y^{2}=0.\]
Now set \(y=vx\), and on division by \(x\) the latter equation becomes \NFolio{MB1}{158}\[1+v+v^{2}x^{3}=0\]
from which
\[x=-\sqrt[3]{\frac{1+v}{v^{2}}},\quad y=-\sqrt[3]{v(1+v)},\quad z=\frac{1}{xy}=\sqrt[3]{\frac{v}{(1+v)^{2}}}\]
follows. In this way we have indeed represented \(x\), \(y\), \(z\) as functions of a fourth variable. But they are irrational functions of it and cannot by any means be turned into rational ones. All we can do, then, is substitute these irrational values for \(x\), \(y\), \(z\) into the expression III*).

\SecKey{1.1-s133}§ 133. \Sp{Problem}. From the expression for a surface, find its equation, and conversely find the expression from the equation.

\Sp{Solution}. Let the expression for the surface be
\[pA+qB+rC+sD\]
where \(p\), \(q\), \(r\), \(s\) are given functions of two variables \(v\) and \(w\). If we eliminate both variables from the three equations
\[(p+q+r+s)x=p,\quad (p+q+r+s)y=q,\quad (p+q+r+s)z=r\]
the resulting equation between \(x\), \(y\), \(z\) is the equation sought for the surface.

If the equation between \(x\), \(y\), \(z\) is given instead, try to represent each of the three variables as a function, rational if possible, of two others \(v\) and \(w\) in such a way as to satisfy the equation. Substitution of these functions in
\[xA+yB+zC+(1-x-y-z)D\tag*{III*)}\]
gives the required expression.

\SecKey{1.1-s134}§ 134. \Sp{Examples}. 1) The surface whose expression is
\[A+tB+uC+(it^{2}+ktu+lu^{2})D\]
(\Go{en-1.1-s110}{§ 110}) is also of the second order according to its equation. To show this, put
\[1+t+u+it^{2}+ktu+lu^{2}=\sigma\]
for the sum of the coefficients. Then \(\sigma x=1\), \(\sigma y=t\), \(\sigma z=u\), and hence
\[\sigma=\frac{1}{x},\quad t=\frac{y}{x},\quad u=\frac{z}{x}.\]
Substituting these values in the equation for \(\sigma\) and then rearranging gives \NFolio{MB1}{159}\[x(1-x-y-z)=iy^{2}+kyz+lz^{2}\]
the second-order equation sought.

2) If we take three conjugate diameters as the axes \(X\), \(Y\), \(Z\) and their halves as the respective units of length for the coordinates parallel to them, the equation for the hyperbolic hyperboloid is
\[x^{2}+y^{2}-z^{2}=1.\]

Now to express \(x\), \(y\), \(z\) as rational functions of two variables, give the equation the form
\[(y+z)(y-z)=(1+x)(1-x).\]
If we set
\[y+z=w(1+x)\]
then
\[y-z=\frac{1}{w}(1-x)\]
and together these give
\[2y=w(1+x)+\frac{1}{w}(1-x),\quad 2z=w(1+x)-\frac{1}{w}(1-x).\]
Substitute these values for \(y\) and \(z\) into III*), and we get the expression for the hyperboloid
\[\begin{gathered}2wxA+[w^{2}(1+x)+1-x]B+[w^{2}(1+x)-1+x]C\\+2w[1-x-w(1+x)]D,\end{gathered}\]
from which the surface seems to be of the third order. But we soon see that the expression can be brought to the second order by dividing it by \(1+x\) and then taking \(\frac{1-x}{1+x}=u\) as one variable in place of \(x\). This gives
\[(1-u)wA+(w^{2}+u)B+(w^{2}-u)C+2w(u-w)D.\]

We get the expression a little more simply still by setting \(u=vw\), which makes it divisible by \(w\). It becomes
\[(1-vw)A+(w+v)B+(w-v)C-2w(1-v)D\]
the expression for the hyperbolic hyperboloid (\Go{en-1.1-s113}{§ 113}), with \(D\) as its center and \(DA\), \(DB\), \(DC\) as three conjugate semidiameters in both position and length, the first two real and the third imaginary.

If in this expression we set the coefficients of \(C\), \(B\), \(A\) equal to zero in turn, we get the intersections of the surface with the coordinate planes \(DAB\), \(DAC\), \(DBC\). \NFolio{MB1}{160}\[\begin{gathered}(1-v^{2})A+2vB-2v(1-v)D,\text{ for }w=v;\\(1+v^{2})A-2vC+2v(1-v)D,\text{ for }w=-v;\\(1+v^{2})B+(1-v^{2})C-2(1-v)D,\text{ for }w=\frac{1}{v},\end{gathered}\]
Or, if we put \(v=\frac{1+u}{1-u}\), the last expression becomes
\[(1+u^{2})B-2uC+2u(1-u)D.\]

The first of these three expressions corresponds to the equation
\[x^{2}+y^{2}=1\]
and therefore belongs to an ellipse with \(DA\) and \(DB\) as conjugate semidiameters (\Go{en-1.1-s130}{§ 130}, 4). The second corresponds to the equation
\[x^{2}-z^{2}=1\]
and therefore represents a hyperbola of which \(DA\) is a real semidiameter and \(DC\) the corresponding imaginary one. Similarly, the third expression, which belongs to the equation
\[y^{2}-z^{2}=1,\]
refers to a hyperbola with \(DB\) as its real and \(DC\) as its imaginary semidiameter.

Finally, if in the expression for the hyperboloid we set the coefficient of \(D=0\), so that \(w=0\) or \(v=1\), we get the intersection of the surface with the plane \(ABC\). For \(w=0\) we get the line
\[A+vB-vC\]
that is, a parallel to \(BC\) drawn through \(A\). For \(v=1\) we get the line
\[(1-w)A+(1+w)B-(1-w)C\]
that is, a parallel to \(AC\) through \(B\). Thus if \(E\) is the intersection of the two parallels, then \(BCAE\) is a parallelogram whose plane intersects the hyperboloid in the sides \(AE\), \(BE\) and therefore touches it at \(E\) (\Go{en-1.1-s111}{§ 111}). This gives us the following theorem.

\emph{Construct an octahedron whose six vertices are the endpoints of three conjugate diameters of a hyperbolic hyperboloid. Each of its eight faces then touches the hyperboloid in such a way that the point of contact of a face forms a parallelogram with the three endpoints of the diameters in that face. One diagonal of the parallelogram is the line through the endpoints of the two real diameters, and the sides of the parallelogram meeting at the point of contact are the two straight lines in which the plane of the parallelogram also intersects the hyperboloid.}

\SecKey{1.1-s135}\NFolio{MB1}{161}§ 135. So far we have concerned ourselves only with expressions for lines and surfaces whose coefficients were rational functions of the variables, and in the problems just set we required that, in converting equations into expressions, we seek rational coefficients wherever possible. The reason is that it is easiest to derive from such expressions the properties of the lines and surfaces they represent. But clearly rationality is no essential requirement. We soon see that there are infinitely more algebraic lines and surfaces that cannot be represented by expressions with rational coefficients than there are ones for which this is possible. Only for a very small part of the former can we represent the variables of the equation by irrational functions, as in \Go{en-1.1-s132}{§ 132}, 2. For the incomparably larger part, owing to the imperfection of algebra, it is impossible to represent the variables separately even using irrational forms. Then all we can do is leave the expression in its general form II*) or III*) and write underneath it the one or two given equations between \(x\), \(y\) or \(x\), \(y\), \(z\).

But rational expressions are always preferable to the other expressions because they are easier to handle, and even in purely analytic terms it is interesting to know when the variables of an equation can be given as rational functions of another variable. So we will now examine somewhat more generally the connection between rational expressions and equations and the passage from one to the other. To avoid going on too long and meeting too many difficulties, we will confine ourselves to expressions and equations for lines in planes.

\SecKey{1.1-s136}§ 136. To begin with the easiest case, let us first consider the expression for a line of the first order. Let the coefficient of \(A=a+a'v\), the coefficient of \(B=b+b'v\), and the sum of all three coefficients \(=e+e'v\). Then the equation for the line follows by eliminating \(v\) from the two equations
\[\EqKey{en-eq-764-1}x=\frac{a+a'v}{e+e'v}\tag*{1)}\]
\NFolio{MB1}{162}\[\EqKey{en-eq-764-2}y=\frac{b+b'v}{e+e'v}.\tag*{2)}\]

Now for a definite value of \(x\) we find a definite value of \(v\) from \Go{en-eq-764-1}{1)}, and for this value a definite value of \(y\) from \Go{en-eq-764-2}{2)}. Thus to every value of \(x\) there corresponds only one of \(y\), and likewise to every value of \(y\) only one of \(x\). To meet this requirement in the most general way, put
\[0=1+\alpha x+\beta y+\gamma xy.\tag*{3*)}\]

But if in place of \(x\) and \(y\) we use two other variables \(t\) and \(u\), both of the linear form \(f+gx+hy\), we can easily see from the equal denominators \((e+e'v)\) in \Go{en-eq-764-1}{1)} and \Go{en-eq-764-2}{2)} that \(t\) and \(u\), when expressed in terms of \(v\), must likewise be of the form \(\frac{k+lv}{e+e'v}\). Thus only one value of \(u\) can correspond to each value of \(t\), and conversely. On the other hand, when we introduce \(t\) and \(u\) in place of \(x\) and \(y\) in 3*), we get the squares of \(t\) and \(u\) as well, because of the term \(\gamma xy\). There would then be two values of \(u\) for every value of \(t\), and conversely, contrary to the former conclusion. Thus we must have \(\gamma=0\), so put
\[\EqKey{en-eq-766-3}0=1+\alpha x+\beta y.\tag*{3)}\]
Substituting for \(x\) and \(y\) their values from \Go{en-eq-764-1}{1)} and \Go{en-eq-764-2}{2)} gives an equation of the form
\[0=\mathfrak{a}+\mathfrak{b}v\tag*{4)}\]
where \(\mathfrak{a}\) and \(\mathfrak{b}\) are given functions of \(a\), \(a'\), \(b\), \(b'\), \(e\), \(e'\), \(\alpha\), \(\beta\). This equation must hold for every value of \(v\), so we must have \(\mathfrak{a}=0\) and \(\mathfrak{b}=0\). From these two equations we can find the values of the two remaining unknowns \(\alpha\) and \(\beta\). Substituting them in \Go{en-eq-766-3}{3)} gives us the equation for the line corresponding to the given expression, which therefore is also of the first order according to its equation.

Exactly the same procedure can also be used successfully for expressions of the second order. Let the coefficient of \(A=a+a'v+a''v^{2}\), the coefficient of \(B=b+b'v+b''v^{2}\), and the sum of all three coefficients \(=e+e'v+e''v^{2}\). Then
\[\EqKey{en-eq-767-1}x=\frac{a+a'v+a''v^{2}}{e+e'v+e''v^{2}}\tag*{1)}\]
\[\EqKey{en-eq-767-2}y=\frac{b+b'v+b''v^{2}}{e+e'v+e''v^{2}}\tag*{2)}\]
\NFolio{MB1}{163}are the two equations from which the equation between \(x\) and \(y\) follows by elimination of \(v\). Thus two values of \(v\) correspond to every value of \(x\). Substituting each of the two in \Go{en-eq-767-2}{2)} gives a value of \(y\), so that there are two values of \(y\) for each value of \(x\) and likewise two of \(x\) for every \(y\). The equation sought must therefore be of the second degree with respect to each of the two variables \(x\) and \(y\) and would thus in general have the form
\[0=1+\alpha x+\beta y+\gamma x^{2}+\delta xy+\varepsilon y^{2}+\zeta x^{2}y+\eta xy^{2}+\vartheta x^{2}y^{2}.\]
But in much the same way as before, the equal denominators \(e+e'v+e''v^{2}\) in \Go{en-eq-767-1}{1)} and \Go{en-eq-767-2}{2)} show that here too all terms in which the sum of the exponents of \(x\) and \(y\) is greater than 2 must drop out. So put
\[0=1+\alpha x+\beta y+\gamma x^{2}+\delta xy+\varepsilon y^{2}\tag*{3)}\]
and substitute for \(x\) and \(y\) their values from \Go{en-eq-767-1}{1)} and \Go{en-eq-767-2}{2)}. After reduction we get an equation of the form
\[\EqKey{en-eq-767-4}0=\mathfrak{a}+\mathfrak{b}v+\mathfrak{c}v^{2}+\mathfrak{d}v^{3}+\mathfrak{e}v^{4}\tag*{4)}\]
where \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\mathfrak{e}\) are given functions of \(a\), \(b\), \(e\), \(a'\), \(b'\), \(\ldots\) and \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\). Now since every arbitrary value of \(v\) must satisfy equation \Go{en-eq-767-4}{4)}, we have the five equations \(\mathfrak{a}=0\), \(\mathfrak{b}=0\), \(\ldots\), \(\mathfrak{e}=0\) from which we can find the values of the same number of unknowns \(\alpha\), \(\beta\), \(\ldots\), \(\varepsilon\) in terms of \(a\), \(b\), \(e\), \(a'\), \(b'\), \(\ldots\). Thus the general expression for a line of the second order has been converted into an equation of the same order.

\SecKey{1.1-s137}§ 137. Let us now try to treat the expressions of higher orders by the same method. To find the equation corresponding to the general expression for a line of the third order, we must eliminate \(v\) from two equations of the form
\[\EqKey{en-eq-768-1}x=\frac{a+a'v+a''v^{2}+a'''v^{3}}{e+e'v+e''v^{2}+e'''v^{3}}\tag*{1)}\]
\[\EqKey{en-eq-768-2}y=\frac{b+b'v+b''v^{2}+b'''v^{3}}{e+e'v+e''v^{2}+e'''v^{3}}.\tag*{2)}\]
Reasoning as in the preceding section, we see that here each value of either of the two variables \(x\) and \(y\) corresponds to three values of the other. Accordingly, put
\[\EqKey{en-eq-768-3}0=1+\alpha x+\beta y+\gamma x^{2}+\delta xy+\varepsilon y^{2}+\zeta x^{3}+\eta x^{2}y+\vartheta xy^{2}+\iota y^{3}.\tag*{3)}\]
\NFolio{MB1}{164}Here again, because of the equal denominators in \Go{en-eq-768-1}{1)} and \Go{en-eq-768-2}{2)}, we have dropped all terms in which the power of each variable by itself does not exceed the third and the sum of their exponents is greater than 3.

Thus an equation of the same order will belong to every expression of the third order. But if we substitute in \Go{en-eq-768-3}{3)} for \(x\) and \(y\) their values from \Go{en-eq-768-1}{1)} and \Go{en-eq-768-2}{2)}, we get an equation
\[\EqKey{en-eq-769-4}0=\mathfrak{a}+\mathfrak{b}v+\mathfrak{c}v^{2}+\ldots+\mathfrak{k}v^{9}\tag*{4)}\]
whose 10 coefficients \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\), \(\mathfrak{k}\) are given functions of \(a\), \(b\), \(e\), \(a'\), \(b'\), \(\ldots\) and \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), and must all equal zero. This gives 10 equations, and there are only 9 unknowns \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\iota\) to determine. So we can determine all the unknowns, and eliminating them from the 10 equations still leaves an equation between \(a\), \(b\), \(e\), \(a'\), \(b'\), \(\ldots\) themselves. But this equation must be an identity and cannot be an equation of condition. For if it did impose a condition, then for values \(a\), \(b\), \(e\), \(\ldots\) that failed to satisfy it, the equations \(\mathfrak{a}=0\), \(\mathfrak{b}=0\), \(\ldots\) could not hold together either. The assumed form of equation \Go{en-eq-768-3}{3)} could therefore not be correct, but would have to contain terms of order higher than the third. Yet this has been shown to contradict the nature of equations \Go{en-eq-768-1}{1)} and \Go{en-eq-768-2}{2)}. Admittedly, the equation obtained from \Go{en-eq-768-1}{1)} and \Go{en-eq-768-2}{2)} by the usual process of elimination may appear to be of degree higher than the third. If so, however, we can be sure that the algebraic transformations have introduced one or more extraneous factors, which we can separate out again by division and thus bring the equation back to the third degree.

If we continue reasoning in the same way for the general expression of the fourth order, the fourth power of \(v\) is added to equations \Go{en-eq-768-1}{1)} and \Go{en-eq-768-2}{2)}. The equation \Go{en-eq-768-3}{3)} corresponding to the expression must be of the fourth order, so it gains the five terms \(x^{4}\), \(x^{3}y\), \(x^{2}y^{2}\), \(xy^{3}\), \(y^{4}\) with coefficients to be determined. Equation \Go{en-eq-769-4}{4)} thus rises to the sixteenth degree. Here, then, there are 14 coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) to determine and 17 equations \(\mathfrak{a}=0\), \(\mathfrak{b}=0\), \(\mathfrak{c}=0\), etc. Eliminating the former from the latter leaves three equations between \(a\), \(b\), \(e\), \(a'\), \(b'\), \(\ldots\) that, for the same reason as before, must be identities.

\NFolio{MB1}{165}In general we see that a line of the \(m\)th order according to its expression also belongs to the \(m\)th order according to its equation. This equation in general contains \(\frac{1}{2}(m+1)(m+2)\) terms, and hence
\[\frac{1}{2}(m+1)(m+2)-1=\frac{1}{2}m(m+3)\]
coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) to be determined. If we substitute for \(x\) and \(y\) their values given in terms of \(v\), we arrive at an equation in \(v\) of the \(m^{2}\)th degree, whose \(m^{2}+1\) coefficients, all set equal to zero, give the equations required to determine \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\). Thus we have
\[m^{2}+1-\frac{1}{2}m(m+3)=\frac{1}{2}(m-1)(m-2)\]
more equations than quantities to determine. Therefore, since the equation of the line is unconditionally of the \(m\)th order, the \(m^{2}+1\) equations must be connected in such a way that from any \(\frac{1}{2}m(m+3)\) of them that are independent, the remaining \(\frac{1}{2}(m-1)(m-2)\) can be derived. We have already seen in \Go{en-1.1-s136}{§ 136} that this excess disappears for \(m=1\) and \(m=2\).

\SecKey{1.1-s138}§ 138. Let us now turn to the converse problem of finding the expression corresponding to the given equation of a line, or, what comes to the same thing, representing the variables \(x\) and \(y\) of the equation as rational functions of a third variable \(v\) that satisfy the equation. It is already known from \Sp{Euler's} \emph{Introductio} (vol. I, chap. III, \emph{De transformatione Functionum per substitutionem}\Qm{13}\Qt{13}{``On the transformation of functions by substitution''}) that this can always be done only for equations of the first and second orders, and that already for equations of the third order irrational forms are unavoidable in most cases. The method we have taken here gives a little more insight.

First, it is certain that an equation of the \(m\)th order must also lead to an expression of the \(m\)th order whenever it is possible at all to convert the equation into a rational expression. For conversely an equation of the same order corresponds to every expression of the \(m\)th order. Now suppose that by the method shown in the preceding section we have found the values of the coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) expressed in terms of \(a\), \(b\), \(e\), \(a'\), \(\ldots\). We then have \(\frac{1}{2}m(m+3)\) equations \(\alpha=\ldots\), \(\beta=\ldots\), \(\ldots\), from which we now have to solve in turn for the values of \(a\), \(b\), \(e\), \(a'\), \(\ldots\), \NFolio{MB1}{166}expressed in terms of \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\). But, as was proved in \Go{en-1.1-s69}{§ 69}, we can reduce the number of constants \(a\), \(b\), \(e\), \(a'\), \(\ldots\) to \(3m-1\) without detracting from the generality of the expression. There are therefore
\[\frac{1}{2}m(m+3)-3m+1=\frac{1}{2}(m-1)(m-2)\]
more equations than there are quantities to determine. Now since the coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), and hence the corresponding \(\frac{1}{2}m(m+3)\) equations, are entirely independent of one another, eliminate the \(3m-1\) quantities to be determined from those equations. This gives \(\frac{1}{2}(m-1)(m-2)\) equations between \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), which are likewise independent of one another and hence are no identities. Accordingly they must be satisfied if it is possible to convert the equation of the curve into a rational expression.

For \(m=1\), 2, 3, 4, 5, etc., \(\frac{1}{2}(m-1)(m-2)\) takes the respective values 0, 0, 1, 3, 6, etc. Thus if the equation between \(x\) and \(y\) is only of the first or second order, a corresponding rational expression can be found without further conditions. For an equation of the third order, however, a certain equation of condition among its coefficients must be satisfied if \(x\) and \(y\) are to be expressible as rational functions of a third variable. For an equation of the fourth order, three equations of condition must be satisfied for the same purpose, and so on. Working out these equations of condition themselves, however, would likely require a very lengthy calculation.

\selectlanguage{english}\frenchspacing
\UnitStart{1.2}{No. 1.2}{1.2. On the relationships of figures}
\Source{Leipzig: Barth, 1827. \emph{Gesammelte Werke}~I (1885), pp.~167--318}
\PaperTitle{\NFolio{MB1}{167}Part Two.\NL On Relationships of Figures and the Classes of Geometric Problems That Arise from Them.}
\NFolio{MB1}{169}\Head{\HeadMark{1.2-h776}{Chapter One. On Equality and Similarity}Chapter One.\NL On Equality and Similarity.}
\SecKey{1.2-s139}§ 139. If in two figures every point of the first corresponds to a point of the second in such a way that the distance between any two points in the first figure is equal to the distance between the corresponding points in the second, the figures are \Sp{equal and similar}. This definition of equality and similarity, for we can take the preceding statement as such, applies in general, whether the figures consist only of isolated points, of lines, or of surfaces, and whether in the first case the points lie on a straight line, in a plane, or in space at large.

The simplest figures that can be equal and similar are therefore systems each made up of two points. Let \(A\) and \(B\) be the two points in one system and \(A'\) and \(B'\) the corresponding points that make up the other system. Then under the definition the systems are equal and similar if \(B'\) is as far from \(A'\) as \(B\) is from \(A\), or in symbols, if \(A'B'=AB\). If a third point \(C\) is added to the system \(A\), \(B\), whether or not it lies on a straight line with \(A\) and \(B\), then \(C'\) is the corresponding point in the other system \(A'\), \(B'\) if \(C'A'=CA\) and \(C'B'=CB\). If a fourth point \(D\) is added to the system \(A\), \(B\), \(C\), whether it lies in a plane with \(A\), \(B\), \(C\) or outside it, then \(D'\) is the corresponding point in the other system \(A'\), \(B'\), \(C'\) if we also have \(D'A'=DA\), \(D'B'=DB\), \(D'C'=DC\), and so on.

\SecKey{1.2-s140}\NFolio{MB1}{170}§ 140. \Sp{Problem}. Construct a system of \(n\) points equal and similar to another given system of \(n\) points.

\Sp{Solution}. Let \(A\), \(B\), \(C\), \(D\), \(\ldots\) be the points of the given system and \(A'\), \(B'\), \(C'\), \(D'\), \(\ldots\) their respective corresponding points in the system to be constructed. We must now distinguish three cases, according as the given points lie on a straight line, in a plane, or in space at large.

In the first case choose \(A'\) again on a straight line and lay off \(A'B'=AB\) on that line, on either side of \(A'\). Then lay off \(A'C'=AC\) on the same line so that \(C'\) and \(B'\) are on the same or on opposite sides of \(A'\) according as \(C\) and \(B\) are on the same or on opposite sides of \(A\). To determine each of the remaining points, proceed just as for \(C\). Thus \(A'\) is chosen quite arbitrarily, while each of the other \(n-1\) points is determined by one distance. The construction of the whole system accordingly requires that exactly \(n-1\) distances be given.

Second, if \(A\), \(B\), \(C\), \(\ldots\) lie in a plane, then \(A'\), \(B'\), \(C'\), \(\ldots\) lie in a plane as well. The position of \(A'\) in it is left to our choice. The point \(B'\) is any point of the circle drawn with \(A'\) as its center and \(AB\) as its radius. The point \(C'\) is one of the two intersections of the circles drawn from \(A'\) with radius \(AC\) and from \(B'\) with radius \(BC\). To find one of the remaining points, say \(D'\), draw circles from \(A'\) with radius \(AD\) and from \(B'\) with radius \(BD\). For \(D'\) take the one of their two intersections that lies on the same side of \(A'B'\) as \(C'\), or on the opposite side, according as \(D\) and \(C\) lie on the same or on opposite sides of \(AB\). Thus no distance is required to determine \(A'\), one to determine \(B'\), and two to determine each of the remaining \(n-2\) points. In all we need exactly
\[1+2(n-2)=2n-3\]
distances.

Finally, if the given system lies in space, then \(A'\) is entirely arbitrary. The point \(B'\) is any point of the spherical surface with center \(A'\) and radius \(AB\). The point \(C'\) is any point of the circle in which the two spherical surfaces drawn from \(A'\) with radius \(AC\) and from \(B'\) with radius \(BC\) intersect. The point \(D'\) is one of the two points in which the three spherical surfaces drawn from \(A'\), \(B'\) and \(C'\) with radii \(AD\), \(BD\) and \(CD\) respectively intersect. Just as we found \(D'\), we then find \NFolio{MB1}{171}each of the remaining points, say \(E'\), with the proviso that of the two common intersections of the spherical surfaces drawn from \(A'\), \(B'\), \(C'\) with radii \(AE\), \(BE\), \(CE\), we take the one that lies on the same side of the plane \(A'B'C'\) as \(D'\), or on the opposite side, according as one or the other is the case for the corresponding points in the given system. Thus we need no distance to determine \(A'\), one to determine \(B'\), two to determine \(C'\), and three to determine each of the remaining \(n-3\) points. In all we need
\[1+2+3(n-3)=3n-6\]
distances.

\Sp{Remark}. Thus \(D'\) is the last point for which we are free to choose between the two intersections of the three spherical surfaces. These two intersections lie on different sides of the plane \(A'B'C'\) and differ from each other in that, seen from one of them, the sequence of points \(A'B'C'\) goes from right to left, and from the other from left to right. We could also say that the first point lies to the left of the plane \(A'B'C'\) and the second to the right. According as we choose one or the other of these two points for \(D'\), the sequence in question either agrees with or differs from the one in which the points \(A\), \(B\), \(C\) appear when seen from \(D\). In both cases the systems \(A\), \(B\), \(C\), \(D\), \(\ldots\) and \(A'\), \(B'\), \(C'\), \(D'\), \(\ldots\) are equal and similar, but only in the first case can they be brought to coincide.

It seems strange that solid figures can be equal and similar without coincidence, whereas for figures in planes or systems of points on straight lines equality and similarity are always accompanied by coincidence. The reason might be that beyond solid space with its three dimensions there is no other space, one of four dimensions. If there were no solid space, and all spatial relations were confined to a single plane, then it would likewise be impossible to superpose two equal and similar triangles in which the corresponding vertices follow one another in opposite senses. We can do so only by giving one triangle half a turn about one of its sides, or about any other straight line in the plane taken as an axis, until it falls back in the plane. The corresponding vertices of this triangle and the other then follow one another in the same sense, and we can make it coincide with the other by moving it in the plane itself, without any further help from solid space.

It is just the same with two equal systems of points \(A\), \(B\), \(\ldots\) and \(A'\), \(B'\), \(\ldots\) on one and the same straight line. If the directions \(AB\) and \(A'B'\) are opposite, then merely moving one system along the straight line itself can in no way bring corresponding points into coincidence. That is possible only after \NFolio{MB1}{172}half a turn of one system in any plane through the straight line.

Thus, judging by analogy, to bring to coincidence two equal and similar systems \(A\), \(B\), \(C\), \(D\), \(\ldots\) and \(A'\), \(B'\), \(C'\), \(D'\), \(\ldots\) in three-dimensional space, in which the points \(D\), \(E\), \(\ldots\) and \(D'\), \(E'\), \(\ldots\) lie on unlike sides of the planes \(ABC\) and \(A'B'C'\), we would have to be able to give one system half a turn in four-dimensional space. But since such a space cannot be conceived, coincidence in this case is impossible too.

\SecKey{1.2-s141}§ 141. \Sp{Additions}. \emph{a}) In a system of \(n\) points the total number of distances between pairs of points \(=\frac{1}{2}n(n-1)\). Of these distances, according as the points lay on a straight line, in a plane, or in space, only \(n-1\), \(2n-3\), or \(3n-6\) were made equal in the two systems. In each of the three cases we must prove separately that, as the definition of equality and similarity requires, the remaining
\[\begin{aligned}\frac{1}{2}n(n-1)-n+1&=\frac{1}{2}(n-1)(n-2)\\\frac{1}{2}n(n-1)-2n+3&=\frac{1}{2}(n-2)(n-3)\\\frac{1}{2}n(n-1)-3n+6&=\frac{1}{2}(n-3)(n-4)\end{aligned}\]
distances in one system are then always equal to the same number of corresponding distances in the other.

The proof in the first case, where the points lie on a straight line, follows directly from the superposition of straight lines of equal length.

In the second case the triangles \(A'B'C'\), \(A'B'D'\), \(A'B'E'\), etc. have, by construction, sides equal to those of the respective triangles \(ABC\), \(ABD\), etc., and therefore coincide with them in turn. Thus the whole figures \(ABCD..\) and \(A'B'C'D'..\) can also be superposed.

The proof in the third case, when the points \(D\), \(E\), \(\ldots\) and \(D'\), \(E'\), \(\ldots\) lie on like sides of the planes of the triangles \(ABC\) and \(A'B'C'\), proceeds similarly by means of the theorem that two pyramids \(ABCD\) and \(A'B'C'D'\) fit into one another if the six edges of the one are equal in order to the six edges of the other and if \(D'\) is on the same side of \(A'B'C'\) as \(D\) is of \(ABC\)\Fn{This theorem is easy to show as follows. Since \(A'B'=AB\), \(B'C'=BC\), \(C'A'=CA\), the triangles \(ABC\) and \(A'B'C'\) can always be superposed. By assumption \(D\) and \(D'\) are then on the same side of \(ABC\). If \(D\) and \(D'\) did not coincide, then because \(AD=A'D'\), etc., we would have the isosceles triangles \(ADD'\), \(BDD'\), \(CDD'\) with common base \(DD'\). Let \(M\) be the midpoint of \(DD'\). Then \(AM\), \(BM\), \(CM\) would be perpendicular to \(DD'\), and thus \(A\), \(B\), \(C\), \(M\) would lie in one plane that perpendicularly bisects \(DD'\). So \(D\) and \(D'\) would lie on different sides of \(ABC\), contrary to the assumption. Thus \(D\) and \(D'\) coincide, and consequently so do \(AD\) and \(A'D'\), etc., and the whole pyramids fit into one another. \NPar If \(D\) and \(D'\) lie on unlike sides of \(ABC\) and \(A'B'C'\), the same reasoning shows that on superposing the triangles \(ABC\) and \(A'B'C'\) the straight line \(DD'\) is perpendicularly bisected by the plane \(ABC\). The result derived here is used by \Sp{Legendre} (book VI, def. 16) to define solids of this kind, which he calls \emph{polyèdres symmétriques}\Qm{14}.}\Qt{14}{``symmetric polyhedra''}. When the positions are unlike, \NFolio{MB1}{173}the proof requires further preparations that I cannot go into here. I refer instead to \Sp{Legendre}'s \emph{Géométrie}, book VI, prop. 2 and note VII.

\emph{b}) Suppose we are given only the \(n-1\) or \(2n-3\) or \(3n-6\) distances required to construct an equal and similar system, along with the sides of the point \(A\), straight line \(AB\), or plane \(ABC\) on which the remaining points lie. These data take the place of the whole system of \(n\) points assumed given in the problem. The very construction just shown then lets us find the remaining distances and all the other quantities that occur. More generally, we have the following.

\emph{Given a system of \(n\) points on a straight line, in a plane, or in space, and, respectively, \(n-1\), \(2n-3\), \(3n-6\) independent quantities from among those that can in any way be determined by the system, we can find all the others from them.}

\ShortRule
\NFolio{MB1}{174}\Head{\HeadMark{1.2-h795}{Chapter Two. On Similarity}Chapter Two.\NL On Similarity.}
\SecKey{1.2-s142}§ 142. Equality and similarity is the simplest and closest kind of relationship there can be between figures, for of two such figures one is simply a perfect repetition, a second instance, of the other. Mere similarity is less simple and covers more. Here we may consider one figure as a repetition of the other on a larger or smaller scale. More precisely, two figures are \Sp{similar} when the distances between any two points in the first figure are in the same ratios to one another as the distances between the corresponding points in the second.

Thus the simplest figures for which we can speak of similarity are systems each formed by three points. The system \(A'\), \(B'\), \(C'\) is similar to the system \(A\), \(B\), \(C\) if
\[A'B':B'C':C'A'=AB:BC:CA\]
or, what comes to the same thing, if
\[A'B'=m\cdot AB,\quad B'C'=m\cdot BC,\quad C'A'=m\cdot CA,\]
where \(m\) is an arbitrary number. For the systems \(A\), \(B\), \(C\), \(D\) and \(A'\), \(B'\), \(C'\), \(D'\) to be similar, we must also have
\[A'D'=m\cdot AD,\quad B'D'=m\cdot BD,\quad C'D'=m\cdot CD\]
and so on.

\SecKey{1.2-s143}§ 143. \Sp{Additions and Consequences}. \emph{a}) That figures similar according to this definition actually exist does not yet follow from it in general and needs to be proved. The proof belongs to elementary geometry. Once it is granted, however, we immediately see how to construct a system \(A'\), \(B'\), \(C'\), \(\ldots\) similar to a given system \(A\), \(B\), \(C\), \(\ldots\). Choose \(A'\) and \(B'\) quite arbitrarily and then, \NFolio{MB1}{175}setting \(A'B'=m\cdot AB\), imagine that there already exists a system similar to the given one in which each distance is \(m\) times the corresponding distance in the given system. Now determine the remaining points \(C'\), \(D'\), \(\ldots\) by constructing a system equal and similar to this imagined system as shown in \Go{en-1.2-s140}{§ 140}.

\emph{b}) Thus for the distances \(AB\), \(AC\), \(BC\), \(\ldots\) used in the construction in \Go{en-1.2-s140}{§ 140} we now take the lengths \(m\cdot AB\), \(m\cdot AC\), \(m\cdot BC\), \(\ldots\), where \(m\) is an arbitrary number. To construct a similar system, then, we need only know the ratios in which any one of the distances required to construct an equal and similar system stands to all the others. Since there is always one fewer of these ratios than there are distances, we need \(n-2\), \(2n-4\), or \(3n-7\) ratios according as the points of the given system lie on a straight line, in a plane, or in space.

\emph{c}) If only the ratios needed to construct a similar system are given, without the system itself, we can use the construction to find all the remaining ratios between pairs of distances and all other quantities that similar figures have in common, such as angles, ratios of areas, and so on. From this we conclude, just as in \Go{en-1.2-s141}{§ 141}, \emph{b}, the following.

\emph{For a system of \(n\) points on a straight line, in a plane, or in space, suppose that any \(n-2\), \(2n-4\), \(3n-7\) independent ratios among the distances between the points, respectively, or as many other quantities or conditions depending on these ratios, are given. All the remaining ratios between the distances and all quantities depending on them can then be found from these data.}

\emph{d}) Ratios can always be expressed by numbers. Here, then, we find numbers by construction from given numbers. Consequently we must also be able to find the former from the latter by calculation. Thus all the remaining ratios in the system must be expressible as analytic functions of the given \(n-2\), \(\ldots\) ratios.

It follows further that the problem shown to be solvable in \Go{en-1.2-s141}{§ 141}, \emph{b} can also be solved by calculation as well as by construction. For from the \(n-1\), \(\ldots\) data given there, which we now take as expressed in numbers, it is always possible to form \(n-2\), \(\ldots\) independent ratios. \NFolio{MB1}{176}But from these, as we have just said, we can find by calculation all the remaining ratios in the system, and thus also the ratios of the remaining quantities to the given ones, and hence the remaining quantities themselves as numbers.

\Sp{Remark}. From the fact that a geometric problem can be solved by construction, we cannot yet infer that it can be solved by calculation unless we take the theory of similarity as already proved.

For example, let \(a\), \(b\), \(c\), \(d\) be the four sides of a quadrilateral, and \(e\), \(f\) its two diagonals. Let \(r\) further be any length taken as the unit, and let \(a\), \(b\), \(\ldots\), \(f\) be \(=\alpha\), \(\beta\), \(\ldots\), \(\zeta\) when expressed in these units, so that \(a=\alpha r\), \(b=\beta r\), etc. Now a very simple construction gives the line \(f\) from the lines \(a\), \(b\), \(c\), \(d\), \(e\), and consequently gives the number \(\zeta\) from the line \(r\) and the numbers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\). But this still does not settle whether the number \(\zeta\) can be found from \(\alpha\), \(\beta\), \(\ldots\), \(\varepsilon\) alone, that is, whether \(\zeta\) stays the same however large or small we take \(r\).

Admittedly, if determining \(\zeta\) required \(r\) as well as \(\alpha\), \(\ldots\), \(\varepsilon\), it would have to be possible in turn to find \(r\) from \(\alpha\), \(\ldots\), \(\zeta\). For a function of numbers can only give another number and can never give a magnitude with extension. But when \Sp{Legendre} uses this kind of reasoning to give an analytic foundation for the theory of similarity (\emph{Elém. de Géom.}, note 2), it may well be objected that although \(r\) certainly cannot be an analytic function of \(\alpha\), \(\ldots\), \(\zeta\), it is by no means inconceivable that \(r\) could be found from \(\alpha\), \(\ldots\), \(\zeta\) by geometric means. Consequently \Sp{Legendre} still must first prove that whatever can be determined by construction can also be found by calculation. For only then can we conclude that whatever cannot be found by calculation cannot be determined by construction either. Thus \Sp{Legendre} argues in a circle, since it is precisely the theory of similarity that he is to prove that first shows it possible to apply analysis to geometry.

\NFolio{MB1}{177}\Head{\HeadMark{1.2-h807}{Chapter Three. On Affinity}Chapter Three.\NL On Affinity.}
\SecKey{1.2-s144}§ 144. Besides equality and similarity, and similarity on its own, there are several other kinds of relationships that also belong to elementary geometry. The barycentric method for determining points will lead us to recognize these relationships and the very remarkable consequences that can be drawn from them.

Imagine a system of points \(A\), \(B\), \(C\), \(D\), \(\ldots\) in a plane. Take three of them, \(A\), \(B\), \(C\), as the fundamental points and determine each of the others with respect to them by an expression of the form \(aA+bB+cC\). Now if the three sides of the triangle \(ABC\) are given, and for each of the remaining points the ratios \(a:b:c\) of the coefficients in its expression are given, clearly all figures constructed from these sides and these ratios will be equal and similar to one another and to the original. It is likewise clear that if only the ratios of the sides of the fundamental triangle to one another are given, the constructed figures and the original will be similar only. But suppose that nothing at all is given about the fundamental triangle and that only the ratios of the coefficients for the remaining points are given. Then, since the three fundamental points can be chosen entirely at will, the resulting figures will stand in a still more distant relation to one another.

\SecKey{1.2-s145}§ 145. To find the nature of this relation, let \(A'\), \(B'\), \(C'\) (\Go{en-fig-MB1_178.29}{Fig. 29}) be any three points that we take to correspond to the points \(A\), \(B\), \(C\), respectively. If one of the remaining points in the first figure is
\[D\equiv aA+bB+cC\]
then \(D'\) will be the corresponding point in the second if
\[D'\equiv aA'+bB'+cC'.\]
\NFolio{MB1}{178}That is, the areas of the triangles formed by \(A'\), \(B'\), \(C'\), \(D'\) are in the same ratios to one another as the corresponding ones formed by \(A\), \(B\), \(C\), \(D\) (\Go{en-1.1-s24}{§ 24}, \emph{c}). Draw, then, the straight line \(CD\), which intersects \(AB\) at \(Z\), and divide \(A'B'\) at \(Z'\) so that
\[A'B':B'Z'=AB:BZ.\]
Draw \(C'Z'\) and choose \(D'\) on it so that
\[C'D':Z'D'=CD:ZD.\]
This gives \(D'\).

\Figs{\OneFig{MB1_178.29}{29}}
The only immediate result of such a construction is that, if we set
\[A'B'C'=m\cdot ABC,\]
every other triangle in the second figure that has a side in common with the triangle \(A'B'C'\) is also equal to \(m\) times the corresponding triangle in the first figure, as for example
\[B'C'D'=m\cdot BCD.\]
But it is easy to show that the same relation must hold between any other two corresponding triangles, for example
\[D'E'F'=m\cdot DEF.\]

For let \(P\), \(Q\), \(R\), \(S\) be any four points of the first figure, determined by their expressions with respect to \(A\), \(B\), \(C\). Treat these four expressions as equations and eliminate the three fundamental points. We get an equation between the four points themselves,
\[\pi P+\varkappa Q+\varrho R+\sigma S=0\]
\NFolio{MB1}{179}whose coefficients \(\pi\), \(\varkappa\), \(\varrho\), \(\sigma\) are formed from the coefficients in the first four equations and are thus given as well. Now let \(P'\), \(Q'\), \(R'\), \(S'\) be the points corresponding to these points in the other figure, so that when
\[P\equiv pA+qB+rC\]
we also have
\[P'\equiv pA'+qB'+rC'\]
and so on. An equation must then hold between these last four points with the same coefficients as the one that holds between the first four,
\[\pi P'+\varkappa Q'+\varrho R'+\sigma S'=0.\]
Thus the areas of the triangles formed by \(P'\), \(Q'\), \(R'\), \(S'\) are in the same ratios to one another as the corresponding areas formed by \(P\), \(Q\), \(R\), \(S\). Applying this to the systems \(B\), \(C\), \(D\), \(E\) and \(B'\), \(C'\), \(D'\), \(E'\), we see that since
\[B'C'D'=m\cdot BCD\]
we must also have
\[C'D'E'=m\cdot CDE.\]
In like manner the latter equation applied to the systems \(C\), \(D\), \(E\), \(F\) and \(C'\), \(D'\), \(E'\), \(F'\) gives
\[D'E'F'=m\cdot DEF.\]
In general, then, the areas of the triangles of one figure are in the same ratios to one another as the corresponding areas of the other. Finally, since by drawing diagonals we can view any plane figure as an aggregate of triangles, we can describe the nature of the relationship at issue for plane figures in still greater generality. Any two portions of area in one figure are in the same ratio to one another as the corresponding portions of the other.

\SecKey{1.2-s146}§ 146. Another way to view this more distant relationship is the following. Let \(A\), \(B\), \(C\), \(P\) and \(A'\), \(B'\), \(C'\), \(P'\) again be corresponding points in the two figures, so that
\[P'\equiv pA'+qB'+rC'\]
if
\[P\equiv pA+qB+rC.\]
Now take the lines \(CA\) and \(CB\) as the axes of a system of parallel coordinates, \(CA\) as the \(X\) axis and \(CB\) as the \(Y\) axis. Then for the point \(P\) (\Go{en-1.1-s123}{§ 123}, \emph{b})
\[x=\frac{p}{p+q+r}\cdot CA,\quad y=\frac{q}{p+q+r}\cdot CB.\]
\NFolio{MB1}{180}Similarly, in the other figure take \(C'A'\) and \(C'B'\) as the axes of a coordinate system, and call the coordinates of \(P'\) referred to these axes \(x'\) and \(y'\). Then
\[x'=\frac{p}{p+q+r}C'A',\quad y'=\frac{q}{p+q+r}C'B'\]
and hence
\[x'=\frac{C'A'}{CA}x,\quad y'=\frac{C'B'}{CB}y.\]

Thus refer the points of a plane figure by coordinates to two axes intersecting at an arbitrary angle \((ACB)\). Now construct a second figure with a different angle \((A'C'B')\) between its axes, so that each abscissa in the second is in an arbitrary constant ratio \((C'A':CA)\) to its corresponding abscissa in the first, and so that the corresponding ordinates too are in an arbitrary constant ratio \((C'B':CB)\) that differs from the ratio of the abscissas. Then the two figures will also have the new, more general relationship. In other words, refer a plane figure to any two axes, measure the abscissas by an arbitrary length taken as the unit, and likewise measure the ordinates with any other unit of length. If we take as given the two numbers that result from these measurements for each point of the figure and leave the angle between the axes and both units of length to our choice, then all the figures constructed with those numbers will stand in the stated relationship to one another and to the original. Cf. \Go{en-1.1-s127}{§ 127}.

\SecKey{1.2-s147}§ 147. \Sp{Euler} has already dealt with such a relation between figures in \emph{Introd. in Anal. Inf.}, vol. II, chap. XVIII, \emph{De Similitudine et Affinitate Linearum curvarum.}\Qm{15}\Qt{15}{``On the similarity and affinity of curved lines''} ``Quemadmodum'', he says there in art. 442, ``in Curvis similibus Abscissae et Applicatae homologae in eadem ratione sive augentur sive diminuuntur; ita, si Abscissae aliam sequantur rationem, aliam vero Applicatae, Curvae non amplius orientur similes. Verum tamen, quia Curvae hoc modo ortae inter se quandam Affinitatem tenent, has Curvas \Sp{affines} vocabimus: complectitur ergo Affinitas sub se similitudinem tanquam speciem: quippe Curvae affines in similes abeunt, si ambae illae rationes, quas Abscissae et Applicatae seorsim sequuntur, evadant aequales.''\Qm{16}\Qt{16}{``Just as corresponding abscissas and ordinates in similar curves are increased or decreased in the same ratio, so if the abscissas follow one ratio and the ordinates another, the resulting curves will no longer be similar. Still, because curves produced in this way bear a certain affinity to one another, we will call these curves affine. Affinity therefore includes similarity as a species under it. Indeed, affine curves become similar if the two ratios that the abscissas and ordinates separately follow turn out to be equal.''} The concept of Affinitas set out here by \Sp{Euler} is thus exactly the same as the one developed above. I will therefore likewise call this more general \NFolio{MB1}{181}relationship \Sp{affinity}, and figures between which it holds \Sp{affine} figures.

\Sp{Euler}, however, seems to have pursued this concept no further. Otherwise he would not have drawn, in art. 444, this distinction between similar and affine curves, which, as I will show at once, is incorrect. ``quod Curvae, quae sunt similes respectu unius Axis vel puncti fixi, eaedem similes sint futurae respectu aliorum quorumvis Axium seu punctorum homologorum. Curvae autem, quae tantum sunt affines, tales tantum sunt respectu eorum Axium, ad quos referuntur, neque pro lubitu alii Axes, seu puncta homologa, in ipsis dantur, ad quae affinitas referri possit.''\Qm{17}\Qt{17}{``that the curves that are similar with respect to one axis or fixed point will also be similar with respect to any other corresponding axes or points. But curves that are merely affine are so only with respect to the axes to which they are referred, and they furnish no other axes or corresponding points that can be chosen at will to which their affinity might be referred.''}

This claim, that affinity always holds only with respect to a single system of axes, is incorrect, as is clear at once from the fact that any three points of the plane containing the figure can be taken as fundamental points. But we can also refute the claim very easily without barycentric means, by quite simple reasoning based on the first elements of geometry. I consider it all the less superfluous to do so because the matter goes beyond a particular proposition and concerns an important way of viewing figures in general.

\SecKey{1.2-s148}§ 148. Let \(P\), \(Q\), \(R\), \(\ldots\) be several points in a plane, with coordinate pairs \(=t\), \(u\) and \(t'\), \(u'\) and \(t''\), \(u''\), \(\ldots\) referred to a certain system of axes. Then according to \Sp{Euler's} definition the points \(P'\), \(Q'\), \(R'\), \(\ldots\) form an affine system if they too lie in a plane and their coordinates with respect to a certain system of axes in it are respectively \(mt\), \(nu\) and \(mt'\), \(nu'\) and \(mt''\), \(nu''\), \(\ldots\). Thus to any point in the first plane there corresponds a certain point in the second. We find it by making its abscissa \(m\) times the abscissa of the first point and its ordinate \(n\) times the ordinate of the first point. Likewise, every straight or curved line drawn at will in one plane has a corresponding and hence affine line in the other. To get it, join by a line the points in the other plane corresponding to the points on the line in the first.

Now suppose the points \(P\), \(Q\), \(R\) lie on a straight line. The ratios are then
\[PQ:QR=t'-t:t''-t'=u'-u:u''-u'\]
and hence also
\[=mt'-mt:mt''-mt'=nu'-nu:nu''-nu'.\]
\NFolio{MB1}{182}Thus \(P'\), \(Q'\), \(R'\) also lie on a straight line and we have the ratio
\[PQ:QR=P'Q':Q'R'.\]

Thus the points in the other plane corresponding to all the points of a straight line in one plane likewise lie on a straight line. The two straight lines correspond and are divided in the same ratios by their corresponding points.

The intersection of two straight lines in one plane and the intersection of the corresponding straight lines in the other must therefore be corresponding points as well.

If \(t\), \(u\) are the coordinates of the first intersection, then \(mt\), \(nu\) are the coordinates of the second. Now if the first two straight lines are parallel to one another, so that \(t\), \(u\) are to be taken as infinitely large, then the same holds for \(mt\), \(nu\), and consequently the second pair of straight lines are parallel to one another too.

Parallel lines in one plane thus correspond to parallel lines in the other. Taken with what precedes, this also readily shows that two straight lines (\(b\), \(b'\)) drawn through two corresponding points (\(A\), \(A'\)) parallel to two corresponding straight lines (\(a\), \(a'\)) (\(b\) through \(A\) and parallel to \(a\), and \(b'\) through \(A'\) and parallel to \(a'\)) likewise correspond to one another.

With that established, let \(a\), \(b\) be two arbitrary straight lines in the first plane that intersect at \(\mathfrak{C}\), and let \(a'\), \(b'\) be their corresponding straight lines in the second plane, which will intersect at the point \(\mathfrak{C}'\) corresponding to \(\mathfrak{C}\). I now claim that the two systems \(P\), \(Q\), \(R\), \(\ldots\) and \(P'\), \(Q'\), \(R'\), \(\ldots\) are also affine to one another with respect to these two pairs of straight lines taken as axes. To prove this, I draw parallels to \(b\) through \(P\), \(Q\), \(R\), \(\ldots\), and parallels to \(b'\) through \(P'\), \(Q'\), \(R'\), \(\ldots\). The first parallels correspond to the second ones. Consequently the intersections of the first set with \(a\), call them \(\mathfrak{P}\), \(\mathfrak{Q}\), \(\mathfrak{R}\), \(\ldots\), correspond to the intersections of the second set with \(a'\), which I will call \(\mathfrak{P}'\), \(\mathfrak{Q}'\), \(\mathfrak{R}'\), \(\ldots\). Thus \(\mathfrak{C}\), \(\mathfrak{P}\), \(\mathfrak{Q}\), \(\mathfrak{R}\), \(\ldots\) and \(\mathfrak{C}'\), \(\mathfrak{P}'\), \(\mathfrak{Q}'\), \(\mathfrak{R}'\), \(\ldots\) are two series of corresponding points lying on the corresponding straight lines \(a\) and \(a'\), and hence
\[\mathfrak{C}\mathfrak{P}:\mathfrak{C}\mathfrak{Q}:\mathfrak{C}\mathfrak{R}:\ldots=\mathfrak{C}'\mathfrak{P}':\mathfrak{C}'\mathfrak{Q}':\mathfrak{C}'\mathfrak{R}':\ldots.\]
That is, if we take \(a\) and \(a'\) as the abscissa lines, the new abscissas in one system are in the same ratios as the new abscissas in the other. Now since the same can also be proved for the new ordinates lying in \(b\) and \(b'\), \NFolio{MB1}{183}the two systems are also affine to one another with respect to the new pairs of axes.

\SecKey{1.2-s149}§ 149. \Sp{Additions}. \emph{a}) Let \(\varphi\) and \(\psi\) be the angles between the axes in the two original coordinate systems considered above. Then the area of the first triangle is given by
\[PQR=\frac{1}{2}\sin\varphi[t(u''-u')+t'(u-u'')+t''(u'-u)]\]
and that of the second by
\[P'Q'R'=\frac{1}{2}\sin\psi\cdot mn[t(u''-u')+\ldots],\]
and thus
\[PQR:P'Q'R'=\sin\varphi:mn\sin\psi.\]
This again gives the theorem above (\Go{en-1.2-s145}{§ 145}) that any two corresponding triangles are in a constant ratio.

\emph{b}) The properties of affine figures given in the previous section can also be derived very easily from this theorem. If, for example, \(P\), \(Q\), \(R\) lie on a straight line, then for the triangle we have \(PQR=0\), and therefore \(P'Q'R'=0\) too, so \(P'\), \(Q'\), \(R'\) likewise lie on a straight line. If \(S\) and \(S'\) are two further corresponding points lying outside those straight lines, then
\[PQS:QRS=PQ:QR,\text{ and }P'Q'S':Q'R'S'=P'Q':Q'R'\]
and hence
\[PQ:QR=P'Q':Q'R'.\]
If the four points \(P\), \(Q\), \(R\), \(S\) lie in such a way that the straight lines \(PQ\) and \(RS\) are parallel to one another, then \(PQR=PQS\) and consequently \(P'Q'R'=P'Q'S'\), so \(P'Q'\) and \(R'S'\) are also parallel to one another. More than that, under the same assumption that \(PQ\) and \(RS\), and therefore also \(P'Q'\) and \(R'S'\), are parallel, we have
\[PQS:RQS=PQ:RS\text{ and }P'Q'S':R'Q'S'=P'Q':R'S'\]
hence
\[PQ:RS=P'Q':R'S'.\]
That is, segments of parallels in one figure are in the same ratios as the corresponding segments in the other.

\emph{c}) To the two definitions of affinity given in \Go{en-1.2-s145}{§ 145} and \Go{en-1.2-s146}{§ 146} we can add a very simple third, based on the theorem just proved that corresponding straight lines are divided by corresponding points in the same ratio. By this definition, two plane figures are affine to one another if the straight-line distance between any two points in one figure is divided by the straight line joining any two other points in \NFolio{MB1}{184}the same ratio as the corresponding distance in the other figure. Or suppose that any two points of each figure are joined by straight lines. Then, for the figures to be called affine, the ratios in which each of these straight lines in one figure is cut by the remaining straight lines must equal the ratios formed in the same way in the other figure.

If the figures are similar, the ratios between segments that are \Sp{not} parts of one and the same straight line are also equal in the two figures. In affine figures, then, only pairs of corresponding rows of points on corresponding straight lines are similar systems of points, for example \(A\), \(M\), \(N\), \(C\) and \(A'\), \(M'\), \(N'\), \(C'\) (\Go{en-fig-MB1_178.29}{Fig. 29}).

\SecKey{1.2-s150}§ 150. It is now easy to extend the notion of affinity to solid figures. Just as the affinity of plane figures came from specifying points in a plane by the barycentric method, so the affinity of figures of three dimensions will follow from specifying points in space by that method. Let \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) and \(A'\), \(B'\), \(C'\), \(D'\), \(E'\), \(\ldots\) be two systems of points in space. We will call these systems affine to one another if their points correspond in such a way, \(A'\) to \(A\), \(B'\) to \(B\), etc., that when \(A\), \(B\), \(C\), \(D\) in one system and \(A'\), \(B'\), \(C'\), \(D'\) in the other are taken as fundamental points, the corresponding fundamental points have equal coefficients in the expressions for any other pair of corresponding points, for example
\[E\equiv aA+bB+cC+dD,\quad E'\equiv aA'+bB'+cC'+dD'.\]

So if the system \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) is given and we are to construct a system \(A'\), \(B'\), \(C'\), \(D'\), \(E'\), \(\ldots\) affine to it, choose the first four points \(A'\), \(B'\), \(C'\), \(D'\) arbitrarily. To find one of the others, say \(E'\), draw the straight line \(ED\), which cuts the fundamental plane \(ABC\) at \(Y\), and join \(Y\) and \(C\) by a straight line that meets the fundamental line \(AB\) at \(Z\). Now divide \(A'B'\) at \(Z'\), \(C'Z'\) at \(Y'\) and \(D'Y'\) at \(E'\) in the same ratios in which \(AB\) is divided at \(Z\), \(CZ\) at \(Y\) and \(DY\) at \(E\), and we have found \(E'\).

\SecKey{1.2-s151}§ 151. Let \(P\), \(Q\), \(R\), \(S\), \(T\) be any five points of one system and \(P'\), \(Q'\), \(R'\), \(S'\), \(T'\) the corresponding points of the other, so that if \NFolio{MB1}{185}\[P\equiv pA+qB+rC+sD\]
then also
\[P'\equiv pA'+qB'+rC'+sD'\]
and so on. It then follows, just as in \Go{en-1.2-s145}{§ 145}, that if we take \(P\), \(Q\), \(R\), \(S\) as fundamental points and find, in terms of these,
\[T\equiv \pi P+\varkappa Q+\varrho R+\sigma S\]
we must also have
\[T'\equiv \pi P'+\varkappa Q'+\varrho R'+\sigma S'\]
Consequently (\Go{en-1.1-s26}{§ 26}, \emph{c}), the volumes of the five pyramids that can be formed by taking any five points of one system as vertices stand in the same ratios to one another as the volumes of the corresponding pyramids of the other system. By combining and compounding such ratios, we find further that any two pyramids in one figure, or more generally, since any bounded region of space can be divided into pyramids by diagonal planes, any two regions of one figure stand in the same ratio to one another as the corresponding regions of the other. And this is what constitutes the affinity of solid figures.

\SecKey{1.2-s152}§ 152. Take \(D\) as the origin of a coordinate system and \(DA\), \(DB\), \(DC\) as its three axes. The coordinates of \(P\) are then (\Go{en-1.1-s125}{§ 125}, \emph{b})
\[x=\frac{p}{p+q+r+s}\cdot DA,\quad y=\frac{q}{p+\ldots}\cdot DB,\quad z=\frac{r}{p+\ldots}\cdot DC\]
and likewise in the affine figure, taking \(D'A'\), \(D'B'\), \(D'C'\) as the three axes, the coordinates of \(P'\) are
\[x'=\frac{p}{p+\ldots}\cdot D'A',\quad y'=\frac{q}{p+\ldots}\cdot D'B',\quad z'=\frac{r}{p+\ldots}\cdot D'C'\]
hence
\[x'=\frac{D'A'}{DA}\cdot x,\quad y'=\frac{D'B'}{DB}\cdot y,\quad z'=\frac{D'C'}{DC}\cdot z.\]

Thus, given the coordinates of the points of a figure in space with respect to three axes, we can construct an affine figure much as in \Go{en-1.2-s146}{§ 146}. Form a second system of three axes at arbitrary angles and make the coordinates along each axis of this system proportional to the given coordinates along the corresponding axis, with a different ratio for each axis. Moreover, since any four points of one \NFolio{MB1}{186}figure and the corresponding points of the other may be taken as fundamental points, and any other pair of corresponding points are expressed in terms of them by the same coefficients (\Go{en-1.2-s151}{§ 151}), it is clear that in solid figures, too, affinity is not limited to a single system of axes. Every choice of axes for one figure has a corresponding choice for the other.

\SecKey{1.2-s153}§ 153. \Sp{Additions}. \emph{a}) If three points of one figure lie in a straight line, or four points in a plane, the corresponding three or four points of the other figure also lie in a straight line or plane. A straight line therefore corresponds to a straight line, and a plane to a plane. We can show this much as we did for plane figures in \Go{en-1.2-s148}{§ 148}, but it also follows directly from the general expressions for straight lines and planes (\Go{en-1.1-s45}{§ 45} and \Go{en-1.1-s49}{§ 49}). We need only replace \(A\), \(\ldots\), \(D\) in them with \(A'\), \(\ldots\), \(D'\), respectively, to get the expressions for the corresponding straight lines and planes of the other figure.

In general, it is clear that all relations and properties of a figure that can be expressed by the coefficients of the fundamental points must hold in the same way in all affine figures. Thus if two straight lines in a figure are parallel or intersect (\Go{en-1.1-s48}{§ 48}), or if two planes are parallel (\Go{en-1.1-s53}{§ 53}), or if three planes intersect in the same straight line (\Go{en-1.1-s55}{§ 55}), and so on, then in every affine figure the corresponding straight lines will likewise be parallel or intersect, the two corresponding planes will be parallel, and so on. All relations that cannot be expressed by the coefficients of the fundamental points, on the other hand, can vary from one affine figure to another. Examples are the angles of a figure, the ratios between straight lines that form an angle with one another, and the ratios between the areas of plane figures that lie neither in the same plane nor in parallel planes, and so on.

\emph{b}) If any four points in a system of points in space lie in a plane, an equation must hold between these points alone (\Go{en-1.1-s24}{§ 24}, \emph{b}), and so the same equation must hold between the four corresponding points of the affine system. Thus the first four points and the four corresponding points also have the affinity defined earlier for systems in planes. In the same way, in systems in space any two \NFolio{MB1}{187}corresponding straight lines are also divided in the same ratios by the corresponding points that lie in them.

We can accordingly give the following further properties as definitions of affinity for solid figures. If every three points of each figure are joined by planes, then in each pair of corresponding planes the figures formed by their intersections with the other planes stand in the relation defined above for affine figures in planes. Or, each straight line in which two of the planes of one figure intersect is cut by the other planes in the same ratios as the corresponding portions of the other figure.

\SecKey{1.2-s154}§ 154. Finally, as for affinity between systems of points lying in straight lines, the systems \(A\), \(B\), \(C\) and \(A'\), \(B'\), \(C'\) will be affine to one another if, on setting
\[C\equiv aA+bB,\]
we have
\[C'\equiv aA'+bB',\]
and thus if
\[AC:CB=A'C':C'B'.\]
Here, then, affinity is exactly the same as similarity.

Compare this with the definitions of affinity for systems in planes and in space given in \Go{en-1.2-s145}{§ 145} and \Go{en-1.2-s151}{§ 151}. For a system in space, the parts of space are formed by joining any three points by planes, and for a system in a plane, the parts of the plane by joining any two points by straight lines. In just the same way, for a system in a straight line, the parts into which it is divided by the points in it stand in the same ratios to one another as the corresponding parts of the other system.

So what distinguishes affinity in general is that all ratios between corresponding parts of the space containing the figures in each case are equal, without requiring equality of the ratios between the corresponding boundaries of those parts.

\ShortRule
\SecKey{1.2-s155}§ 155. Constructing equal and similar figures and figures that were merely similar led us to theorems by which, given a certain \NFolio{MB1}{188}number of independent elements determined by the relative positions of the points of a system, we could find all the other elements of the system. In the same way, constructing affine figures will lead us to new theorems of this kind.

Given a system of \(n\) points \(A\), \(B\), \(C\), \(D\), \(\ldots\) in a plane, to construct an affine system we took (\Go{en-1.2-s145}{§ 145}) the points \(A'\), \(B'\), \(C'\) corresponding to the first three points \(A\), \(B\), \(C\) at will. But to find the point \(D'\) corresponding to one of the remaining \(n-3\) points, say \(D\), we chose \(D'\) in the plane \(A'\), \(B'\), \(C'\) so that the two ratios of triangle areas \(D'B'C':D'C'A'\) and \(D'C'A':D'A'B'\) equaled the ratios of the corresponding triangles \(DBC:DCA\) and \(DCA:DAB\), respectively. In all, we therefore set \(2(n-3)\) ratios of triangle areas of one system equal to as many ratios of the other. All the other ratios of regions in one figure then had to equal the ratios of the corresponding regions in the other, as we proved. Consequently all the remaining ratios between regions of the system must be expressible as functions of the first \(2(n-3)\) ratios. Thus in general:

\emph{In a system of \(n\) points in a plane, join any two points of the system by a straight line. If any \(2n-6\) independent ratios between the resulting regions are given, we can find all the other ratios of this kind from them.}

If the system consists of only three points, then \(2n-6=0\), since joining three points determines only one area and thus as yet no ratio between areas. With systems of 4, 5, 6, 7, 8, \(\ldots\) points, respectively, we need 2, 4, 6, 8, 10, \(\ldots\) ratios to be given.

The various problems that can be posed on the strength of this theorem are most conveniently solved by the barycentric calculus.

Take any three of the \(n\) points \(A\), \(B\), \(C\), \(D\), \(\ldots\), say \(A\), \(B\), \(C\), as fundamental points and express the remaining \(n-3\) points \(D\), \(E\), \(\ldots\) in terms of the first three by setting
\[\begin{aligned}dA+d'B+C&=(d+d'+1)D,\\eA+e'B+C&=(e+e'+1)E,\end{aligned}\]
and so on.

Since the coefficient of \(C\) is always set equal to 1, the \(2(n-3)\) letters \(d\), \(d'\), \(e\), \(\ldots\) specify the numbers \NFolio{MB1}{189}themselves and not just their ratios. Now by eliminating the points \(A\), \(B\) and \(C\) in succession from these equations, we can derive an equation between any four other points of the system (\(D\), \(E\), \(F\), \(G\)) and from it find, by \Go{en-1.1-s24}{§ 24}, \emph{c}, the ratio \((DEF:EFG)\) of any two triangles with a common side, expressed in terms of \(d\), \(d'\), \(e\), \(\ldots\). By combining and compounding these ratios, we can then express the \(2n-6\) given ratios and the \((2n-5)\)th that we are looking for as functions of \(d\), \(d'\), \(e\), \(\ldots\). This gives us \(2n-5\) equations, and finally, on eliminating the \(2n-6\) auxiliary quantities \(d\), \(d'\), \(e\), \(\ldots\), we get the equation between the given ratios and the one we are looking for.

\SecKey{1.2-s156}§ 156. \Sp{Addition}. Apart from ratios of regions, the elements given and those to be found may also be arbitrary functions of those ratios. These include all the ratios and conditions the system has in common with every system affine to it, and thus, among others, the ratios between parts of one and the same straight line (\Go{en-1.2-s148}{§ 148}). Imagine the \(n\) points in a certain order, and join the first point to the second, the second to the third, and so on, and the \(n\)th to the first by straight lines. This gives a system of \(n\) independent straight lines, which in turn determine the original \(n\) points. So all the ratios in which each of the \(n\) straight lines is cut by the other \(n-1\) can be found if we know any \(2(n-3)\) of these ratios. Now all the ratios between the segments of a straight line formed by \(n\) points on it are determined by \(n-2\) ratios (\Go{en-1.2-s143}{§ 143}, \emph{c}), and so with \(n-1\) points by any \(n-3\) independent ratios. We conclude:

\emph{Given a system of straight lines in a plane, if we know the ratios in which each of any two of these lines is cut by all the other lines, we can find the ratios between the segments of every other straight line in the system and the ratios between the figures bounded by these straight lines.}

It is obvious that the problems covered here too are easily solved by the barycentric calculus.

\SecKey{1.2-s157}§ 157. \Sp{Examples}. 1) \(AB\), \(BC\), \(CD\), \(DA\) (\Go{en-fig-MB1_190.30}{Fig. 30}) are four straight lines in a plane, of which \(AB\) and \(CD\) intersect at \(E\), and \NFolio{MB1}{190}\(AD\) and \(BC\) at \(F\). From the resulting ratios
\[AE:EB=a\]
in the first straight line and
\[BF:FC=b\]
in the second, find the ratios
\[CE:ED=x\]
in the third and
\[DF:FA=y\]
in the fourth.

\Figs{\OneFig{MB1_190.30}{30}}
Set
\[dA+d'B+C=(1+d+d')D\]
and we have (\Go{en-1.1-s24}{§ 24}, \emph{d})
\[\begin{gathered}E\equiv dA+d'B\equiv (1+d+d')D-C,\\F\equiv d'B+C\equiv (1+d+d')D-dA,\end{gathered}\]
hence
\[\begin{gathered}AE:EB=d':d=a,\\BF:FC=1:d'=b,\\CE:ED=-(1+d+d')=x,\\DF:FA=-d:1+d+d'=y.\end{gathered}\]
Eliminating \(d\) and \(d'\) gives
\[1+x=-\frac{1}{b}\left(1+\frac{1}{a}\right)\]
that is,
\[\frac{DC}{DE}=\frac{FC}{FB}\cdot \frac{AB}{AE}\]
and
\[1+\frac{1}{y}=-a(1+b)\]
that is,
\[\frac{DA}{DF}=\frac{EA}{EB}\cdot \frac{CB}{CF}.\]

2) In a system of five points \(A\), \(\ldots\), \(E\) in a plane (\Go{en-fig-MB1_190.31}{Fig. 31}), find, from the four ratios of triangles
\[\begin{aligned}ABC:CDA&=p,\\BCD:DAB&=q,\\ABE:CDE&=r,\\DAE:BCE&=s,\end{aligned}\]
\NFolio{MB1}{191}the ratio
\[DBE:ACE=t.\]

\Figs{\OneFig{MB1_190.31}{31}}
Set
\[dA+d'B+C-d''D=0\tag*{I)}\]
\[eA+e'B+C-e''E=0\tag*{II)}\]
where
\[d''=1+d+d'\text{ and }e''=1+e+e'.\]
Eliminating \(C\) and \(A\) gives
\[(d-e)A+(d'-e')B-d''D+e''E=0\tag*{III)}\]
\[(de'-ed')B+(d-e)C+ed''D-de''E=0.\tag*{IV)}\]

These four equations now give the following proportions
\[\begin{gathered}BCD:CDA:DAB:ABC=d:-d':1:d'',\\BCE:CEA:EAB=e:-e':1,\\BDE:DEA:EAB=d-e:e'-d':-d'',\\CDE:EBC=de'-ed':ed'';\end{gathered}\]
and from them we further get
\[\EqKey{en-eq-859-1}ABC:CDA=-\frac{d''}{d'}=p\tag*{1)}\]
\[\EqKey{en-eq-859-2}BCD:DAB=d=q\tag*{2)}\]
\[\EqKey{en-eq-859-3}ABE:CDE=\frac{EAB}{BCE}\cdot \frac{EBC}{CDE}=\frac{d''}{de'-ed'}=r\tag*{3)}\]
\[\EqKey{en-eq-859-4}DAE:BCE=\frac{DAE}{EAB}\cdot \frac{EAB}{BCE}=\frac{e'-d'}{ed''}=s\tag*{4)}\]
\[\EqKey{en-eq-859-5}DBE:ACE=\frac{DBE}{EAB}\cdot \frac{EAB}{CEA}=\frac{e-d}{e'd''}=t.\tag*{5)}\]

It remains to eliminate the auxiliary quantities \(d\), \(d'\), \(e\), \(e'\) from these five equations. Eliminating \(e\) and \(e'\) from \Go{en-eq-859-3}{3)}, \Go{en-eq-859-4}{4)} and \Go{en-eq-859-5}{5)} gives
\[\EqKey{en-eq-860-6}d^{2}rs-d'^{2}rt+d''^{2}st=1.\tag*{6)}\]
Then by \Go{en-eq-859-2}{2)} we have \(d=q\), and by \Go{en-eq-859-1}{1)}
\[-d'p=d''=1+d+d'=1+q+d'\]
hence
\[d'=-\frac{1+q}{1+p},\quad d''=\frac{p(1+q)}{1+p}.\]
Substituting these values of \(d\), \(d'\), \(d''\) in \Go{en-eq-860-6}{6)} gives the result
\[t=\frac{(1+p)^{2}(1-q^{2}rs)}{(1+q)^{2}(p^{2}s-r)}.\]

\SecKey{1.2-s158}\NFolio{MB1}{192}§ 158. Let us now consider a system of \(n\) points in space. If any four points of the system are taken as fundamental points, each of the remaining \(n-4\) points is determined by the three ratios between the coefficients of those four points in its expression in terms of them. Equivalently, it is determined by the ratios between the four pyramids whose bases are the four faces of the fundamental pyramid and whose common vertex is the point to be determined. But the ratio between any two other pyramids, or solid figures in general, formed by joining the points of the system by planes is a quantity independent of these ratios, whose total is thus \(3(n-4)\) (\Go{en-1.2-s151}{§ 151}). So by the reasoning we have already used several times:

\emph{In a system of \(n\) points in space, join any three points by a plane. If any \(3n-12\) independent ratios between the parts of space bounded by these planes are given, we can find every other ratio of this kind from them.}

Thus for a system of 5, 6, 7, 8, \(\ldots\) points in space we need 3, 6, 9, 12, \(\ldots\) such ratios to be given.

\SecKey{1.2-s159}§ 159. \Sp{Addition}. Let the \(n\) points of the system be \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\), \(L\), \(M\), \(N\). Join them in that order, three at a time by planes, taking \(A\) to follow \(N\) again. This gives a system of \(n\) planes, \(ABC\), \(BCD\), \(CDE\), \(\ldots\), \(LMN\), \(MNA\), \(NAB\), which in turn determine the original \(n\) points as the intersections of every three consecutive planes of the series, with the end of the series understood to join the beginning. All the ratios in which the line of intersection of any two planes of the system is divided by the other \(n-2\) planes can be found if we know any \((n-2)-2\) independent ones among them (\Go{en-1.2-s143}{§ 143}, \emph{c}). Since these ratios are also functions of the ratios between parts of space considered earlier (\Go{en-1.2-s153}{§ 153}, \emph{b}), and since
\[3[(n-2)-2]=3n-12,\]
we conclude:

\emph{In a system of planes, take any three lines of intersection \NFolio{MB1}{193}of the planes that do not all lie in the same plane. If we know the ratios in which each of these lines is divided by the remaining planes in each case, we can find all the other ratios of this kind and the ratios between the solid figures bounded by the planes of the system.}

\SecKey{1.2-s160}§ 160. It is easy to see that all problems arising from the theorems of the preceding two sections can be solved by the barycentric calculus, much as in \Go{en-1.2-s155}{§ 155}. Let \(A\), \(B\), \(C\), \(\ldots\) be the \(n\) points of the system, as before, and set
\[\begin{aligned}eA+e'B+e''C+D&=(e+e'+e''+1)E,\\fA+f'B+f''C+D&=(f+f'+f''+1)F,\end{aligned}\]
and so on. From these \(n-4\) equations we can express both the given ratios and those we are looking for in terms of the \(3(n-4)\) auxiliary quantities \(e\), \(e'\), \(e''\), \(f\), \(\ldots\). Eliminating the auxiliary quantities from the resulting equations, we can express the ratios we are looking for as functions of the \(3n-12\) given ones.

To add a simple example, let the system consist of 5 points \(A\), \(\ldots\), \(E\) (\Go{en-fig-MB1_193.32}{Fig. 32}). The 4 straight lines \(AE\), \(BE\), \(CE\), \(DE\) are each cut by the plane through the other three points, \(AE\) by \(BCD\) at \(A'\), \(BE\) by \(CDA\) at \(B'\), and so on. Of the 4 ratios in which they are cut, let 3 be given and the fourth be the one to find. From
\[eA+e'B+e''C+D=\varepsilon E\]
where
\[\varepsilon=e+e'+e''+1\]
we have (\Go{en-1.1-s26}{§ 26}, \emph{d})
\[A'\equiv \varepsilon E-eA,\quad B'\equiv \varepsilon E-e'B,\quad C'\equiv \varepsilon E-e''C,\quad D'\equiv \varepsilon E-D\]
and hence
\[\frac{A'E}{A'A}+\frac{B'E}{B'B}+\frac{C'E}{C'C}+\frac{D'E}{D'D}=\frac{e+e'+e''+1}{\varepsilon}=1\]
which solves the problem. We can put this formula into words as follows:

\Figs{\OneFig{MB1_193.32}{32}}
\emph{Join the four vertices of a triangular pyramid \(ABCD\) by straight lines to any fifth point \(E\). In each of these four lines \(AE\), \(\ldots\), take the ratio of the} \NFolio{MB1}{194}\emph{distances \(A'E\) and \(A'A\) of the fifth point \(E\) and the vertex \(A\) of the pyramid from the intersection \(A'\) with the opposite face \(BCD\) of the pyramid. The sum of these ratios is equal to unity.}

Join the three vertices of a triangle \(ABC\) (\Go{en-fig-MB1_194.33}{Fig. 33}) to any fourth point \(D\) in the plane of the triangle. If these lines \(AD\), \(BD\), \(CD\) cut the opposite sides of the triangle at \(A'\), \(B'\), \(C'\), we find in the same way
\[\frac{A'D}{A'A}+\frac{B'D}{B'B}+\frac{C'D}{C'C}=1\]
or more simply still,
\[\frac{A'D}{A'A}+\frac{B'D}{B'B}=\frac{DC}{C'C}.\]

\Figs{\OneFig{MB1_194.33}{33}}
\ShortRule
\Head{\HeadMark{1.2-h873}{Chapter Four. On Equality}Chapter Four.\NL On Equality.}
\SecKey{1.2-s161}§ 161. We usually call two triangles equal when they have the same area. We call a triangle equal to a quadrilateral, or to a circle, and in general call two bounded plane figures equal in the same sense. We consider the bounding lines themselves only to the extent that they enclose equal areas. Here, however, I will use equality of figures in a narrower sense. I will apply the expression only when the figures are equal in area both as wholes and in all their individual parts. To put it more clearly:

Two plane figures, or two systems of points in planes, are called \Sp{equal} if to every point of one system there corresponds a point of the other in such a way that any two \NFolio{MB1}{195}rectilinear figures whose vertices are corresponding points have the same area.

By this definition, then, the quadrilateral \(ABCD\) will be called equal to the quadrilateral \(A'B'C'D'\) if the quadrilaterals themselves are equal in area and so are the corresponding triangles \(ABC\) and \(A'B'C'\), \(BCD\) and \(B'C'D'\), etc., contained in them.

There is no need to discuss why this always holds for figures that are equal and similar (\Go{en-1.2-s139}{§ 139}). But it is clear from what we have just said about affinity that there may be equality without similarity. For suppose that in two affine plane figures some one pair of corresponding regions are equal in area. Then (\Go{en-1.2-s145}{§ 145}) any other two corresponding regions must also stand in the ratio of equality.

\SecKey{1.2-s162}§ 162. Now for figures in space, as for plane figures, the notion of equality will follow from that of affinity. If the constant ratio that must hold between any two corresponding solid parts of two affine solid figures is equal to unity, we will call the figures themselves equal. Or, there is \Sp{equality} between two systems of points in space if to each point of one system there corresponds a point of the other in such a way that any two regions of space whose bounding planes are determined by corresponding points have the same volume. For example, the two systems of five points in space \(A\), \(B\), \(C\), \(D\), \(E\) and \(A'\), \(\ldots\), \(E'\) are equal if the pyramids \(ABCD\) and \(A'B'C'D'\), \(BCDE\) and \(B'..E'\), \(CDEA\) and \(C'..A'\), etc., are equal in volume pair by pair.

Finally, for systems of points that lie in straight lines, equality coincides with equality and similarity, just as affinity between two such systems coincides with similarity (\Go{en-1.2-s154}{§ 154}).

\SecKey{1.2-s163}§ 163. \Sp{Additions}. \emph{a}) Just as the notion of equality was derived earlier from that of affinity, we can conversely define affinity by equality. If the first of three figures is equal to the second, and the second is similar to the third, then the first is affine to the third.

\NFolio{MB1}{196}\emph{b}) Equality is as much a special case of affinity as equality and similarity are of similarity alone. In two affine or similar figures, any two corresponding elements of a certain kind stand in a constant but unspecified ratio. In two figures that are merely equal or that are equal and similar, this constant ratio is simply unity. So everything said in \Go{en-1.2-s148}{§ 148}, \Go{en-1.2-s152}{§ 152} and \Go{en-1.2-s153}{§ 153} about affinity, as the more general kind of relationship, must also hold for equality.

\ShortRule
\SecKey{1.2-s164}§ 164. Given a system of \(n\) points \(A\), \(B\), \(C\), \(D\), \(\ldots\) in a plane, to construct an equal system \(A'\), \(B'\), \(C'\), \(D'\), \(\ldots\), take the points \(A'\), \(B'\) arbitrarily. The locus of \(C'\) is then a straight line parallel to \(A'B'\) at such a distance that the triangles \(A'B'C'\) and \(ABC\) are equal in area. For the other points \(D'\), \(E'\), \(\ldots\), proceed just as in \Go{en-1.2-s145}{§ 145}.

So in addition to the \(2n-6\) independent ratios required for affinity (\Go{en-1.2-s155}{§ 155}), we require the area of one region itself to be given. This determines the area of every other region of the figure. Now suppose that each of the \(2n-6\) ratios holds between this given region and one of \(2n-6\) other regions, independent of one another and of the given region. Then giving these \(2n-6\) ratios also gives the \(2n-6\) other regions, a total of \(2n-5\) regions, and we have the following theorem:

\emph{In a system of \(n\) points in a plane, join any two of them by a straight line. If we take the areas of any \(2n-5\) independent rectilinear figures formed in this way as given, we can find the area of each of the others from them.}

So if the system consists of 4 points, 3 figures must be given. For 5 points we need 5 figures, for 6 points we need 7 figures, and so on, to be able to determine the others.

\SecKey{1.2-s165}§ 165. \Sp{Examples}. 1) If in the system of four points \(A\), \(B\), \(C\), \(D\) (\Go{en-fig-MB1_194.33}{Fig. 33}) the three triangles \NFolio{MB1}{197}\[BCD=a,\quad CAD=b,\quad ABD=c\]
are given, then by \Go{en-1.1-s18}{§ 18}, \emph{c}, II, we have
\[ABC=a+b+c.\tag*{I)}\]
And if \(A'\), \(B'\), \(C'\) are the intersections of the straight lines \(AD\) and \(BC\), \(BD\) and \(CA\), \(CD\) and \(AB\), then
\[AC':AB=AC'D:ABD=AC'C:ABC\]
and by \Go{en-1.1-s18}{§ 18}, \emph{b}, the same ratio
\[=(AC'C-AC'D=ADC):(ABC-ABD)\]
that is,
\[AC'D:c=AC'C:a+b+c=b:a+b\]
hence
\[AC'D=\frac{bc}{a+b}\tag*{II)}\]
\[AC'C=\frac{b(a+b+c)}{a+b}\tag*{III)}\]
and likewise
\[\begin{gathered}DB'A=\frac{bc}{a+c},\\ BB'A=\frac{c(a+b+c)}{a+c},\\ DC'B=\frac{ac}{a+b},\end{gathered}\]
and so on.

Go a step further and draw the straight lines \(B'C'\), \(C'A'\), \(A'B'\). We can also express the new triangles formed in this way in terms of \(a\), \(b\), \(c\). We have the ratios
\[a+b:b=AB:AC'=\left(ABB'=\frac{c(a+b+c)}{c+a}\right):AC'B'\]
hence
\[C'B'A=\frac{bc(a+b+c)}{(c+a)(a+b)}.\tag*{IV)}\]
Then
\[ABD:ADB'=BD:DB'=C'BD:C'DB'\]
that is,
\[c:\frac{bc}{a+c}=\frac{ac}{a+b}:C'DB'\]
and so
\[B'C'D=\frac{abc}{(c+a)(a+b)}=m(b+c)\tag*{V)}\]
\NFolio{MB1}{198}if we set the symmetric function
\[\frac{abc}{(b+c)(c+a)(a+b)}=m.\]
Likewise
\[C'A'D=m(c+a),\quad A'B'D=m(a+b)\]
and hence
\[A'B'C'=B'C'D+C'A'D+A'B'D=2m(a+b+c)\]
that is,
\[A'B'C'=\frac{2abc(a+b+c)}{(b+c)(c+a)(a+b)}.\tag*{VI)}\]

Suppose we also want to determine, from the three triangles
\[C'B'A=p,\quad A'C'B=q,\quad B'A'C=r,\]
the triangle
\[A'B'C'=x.\]
By IV) we have
\[p=\frac{bc(a+b+c)}{(c+a)(a+b)}\]
and likewise
\[\begin{gathered}q=\frac{ca(a+b+c)}{(a+b)(b+c)},\\ r=\frac{ab(a+b+c)}{(b+c)(c+a)};\end{gathered}\]
but by VI) we have
\[x=\frac{2abc(a+b+c)}{(b+c)(c+a)(a+b)}.\]
From this it follows quite easily that
\[pqr=\frac{1}{4}x^{2}(a+b+c).\]
At the same time, however,
\[p+q+r+x=ABC=a+b+c\]
and hence
\[pqr=\frac{1}{4}x^{2}(p+q+r+x)\]
so that to find \(x\) we have to solve the cubic equation
\[x^{3}+(p+q+r)x^{2}-4pqr=0.\]

2) Any two of five arbitrary points \(A\), \(B\), \(C\), \(D\), \(E\) (\Go{en-fig-MB1_199.34}{Fig. 34}) in a plane are joined by straight lines. From the areas of the five triangles thus formed
\[EAB=a,\quad ABC=b,\quad BCD=c,\quad CDE=d,\quad DEA=e,\]
find the area of the pentagon
\[ABCDE=x.\]

\NFolio{MB1}{199}Set, as in \Go{en-1.2-s157}{§ 157}, 2,
\[\begin{aligned}\delta A+\delta'B+C&=\delta''D\\ \varepsilon A+\varepsilon'B+C&=\varepsilon''E,\end{aligned}\]
and thus
\[(\delta-\varepsilon)A+(\delta'-\varepsilon')B=\delta''D-\varepsilon''E.\]
From this it follows that
\[\EqKey{en-eq-891-1}CDA:DAB=-\delta'\tag*{1)}\]
\[\EqKey{en-eq-891-2}ABC:DAB=\delta''\tag*{2)}\]
\[\EqKey{en-eq-891-3}CEA:EAB=-\varepsilon'\tag*{3)}\]
\[\EqKey{en-eq-891-4}DEA:EAB=\delta'-\varepsilon':\delta''\tag*{4)}\]
and on substituting in \Go{en-eq-891-4}{4)} the values of \(\delta'\), \(\delta''\), \(\varepsilon'\) from \Go{en-eq-891-1}{1)}, \Go{en-eq-891-2}{2)}, \Go{en-eq-891-3}{3)},
\[\EqKey{en-eq-891-5}ABC\cdot DEA+EAB\cdot CDA=CEA\cdot DAB.\tag*{5)}\]

\Figs{\OneFig{MB1_199.34}{34}}
Now under the notation we have chosen, and with an eye to the figure,
\[\begin{aligned}ABC&=b,\\ DEA&=e,\\ EAB&=a,\\ CDA&=x-b-e,\\ CEA&=x-b-d,\\ DAB&=x-c-e.\end{aligned}\]
Thus equation \Go{en-eq-891-5}{5)} becomes
\[be+a(x-b-e)=(x-b-d)(x-c-e)\]
and on simplifying,
\[x^{2}-(a+b+c+d+e)x+ab+bc+cd+de+ea=0\]
So if this equation has real roots, in general two different values for the area of the pentagon satisfy the problem. Once we have calculated these values, we can construct the pentagon \(ABCDE\) itself for either of them as follows.

Take \(A\) and \(B\) arbitrarily and draw a line parallel to \(AB\) at a distance
\[=b:2AB=ABC:2AB,\]
taking \(C\) anywhere on it. Draw another line parallel to \(AB\) at the distance
\[x-c-e:2AB=ABD:2AB\]
and a line parallel to \(BC\) at the distance
\[c:2BC=BCD:2BC\]
\NFolio{MB1}{200}Then \(D\) will be the intersection of these two parallels. Observe only that the former (latter) parallel must lie on the same side of \(AB\) \((BC)\) as \(C\) \((A)\), or on the opposite side, according as \(x-c-e\) \((c)\) and \(b\) have the same or different signs. Now we can find \(E\) in the same way as \(D\), from the triangles given by their areas
\[ABE=a\text{ and }BCE=x-a-d.\]

\Sp{Remarks}. The pentagon \(ABCDE\) in \Go{en-fig-MB1_199.34}{Fig. 34} has a perimeter that closes on itself without crossing itself. But we soon see that the construction just given will very often also produce pentagons whose perimeters contain double points, points at which they intersect themselves. (The pentagons in \Go{en-fig-MB1_200.35}{Fig. 35} with one, \Go{en-fig-MB1_200.36}{Fig. 36} with two, \Go{en-fig-MB1_200.37}{Fig. 37} with three and \Go{en-fig-MB1_200.38}{Fig. 38} with five double points have this form.) From what precedes it is easy to see what the area of such a pentagon means. The formulas will always agree with the construction if we define the area of the pentagon \(ABCDE\) as the sum of the triangles \(DEA+DAB+DBC\) or \(EAB+EBC+ECD\), etc., properly taking the signs of these triangles into account (\Go{en-1.1-s17}{§ 17}).

\Figs{\OneFig{MB1_200.35}{35}}
\Figs{\OneFig{MB1_200.36}{36}}
\Figs{\OneFig{MB1_200.37}{37}}
\Figs{\OneFig{MB1_200.38}{38}}
We get one of these sums from another by replacing each letter with the next. For one and the same pentagon they are all equal to its area, and consequently to one another. We see this without further discussion for a pentagon whose perimeter a straight line can cut in at most two points. But if the pentagon has a less simple form, the equality of these sums requires a proof, which can be given as follows.

First I claim that the sum of the five triangles
\[\EqKey{en-eq-901-1}\Sigma=PAB+PBC+PCD+PDE+PEA\tag*{1)}\]
always stays the same, wherever we take the point \(P\) in the plane of the five points \(A\), \(\ldots\), \(E\). For since
\[PCA+PAC=0\text{ and }PDA+PAD=0\]
(\Go{en-1.1-s18}{§ 18}, \emph{a}), we also have \NFolio{MB1}{201}\[\begin{aligned}\Sigma=PAB&+PBC+PCA\\ +PAC&+PCD+PDA\\ +PAD&+PDE+PEA.\end{aligned}\tag*{2)}\]
Now by \Go{en-1.1-s18}{§ 18}, \emph{c},
\[PAB+PBC+PCA=ABC\]
and likewise the sum of the next three terms \(=ACD\) and the sum of the last three \(=ADE\), hence
\[\EqKey{en-eq-901-3}\Sigma=ABC+ACD+ADE\tag*{3)}\]
so \(\Sigma\) is independent of the position of the point \(P\). This fixed value of \(\Sigma\) must therefore also hold if we take \(P\) in \Go{en-eq-901-1}{1)} to coincide with one of the five points themselves. Indeed, let \(P\) coincide with \(A\), and the triangles \(PAB\) and \(PEA\) vanish and \(\Sigma\) reduces to the expression \Go{en-eq-901-3}{3)} just found. But if we take \(P\) to coincide with \(D\) or \(E\), we get the sums \(DEA+\ldots\), \(EAB+\ldots\) considered earlier. So whatever the shape of the pentagon \(ABCDE\), these sums still have the same value. When the perimeter has no double points, this value is the area of the pentagon. If we extend the investigation to pentagons with double points, it is therefore the area of these figures as well.

It is easy to see how to generalize this reasoning. In any \(n\)-gon \(AB\ldots MN\) the sum of the \(n\) triangle areas
\[PAB+PBC+\ldots+PMN+PNA\]
is quite independent of the position of the point \(P\) and at the same time represents the area of the polygon, whatever its shape.

\SecKey{1.2-s166}§ 166. \Sp{Additions}. The relation found in the last example
\[ABC\cdot DEA+EAB\cdot CDA=CEA\cdot DAB\]
can be stated as follows:

\emph{Take six triangles in a plane with a common vertex \((A)\) and with the four sides and two diagonals of a quadrilateral \((BCDE)\) as their bases. The sum of the two products of the triangles on opposite sides (\(BC\) and \(DE\), \(BE\) and \(CD\)) is equal to the product of the triangles on the diagonals (\(BD\) and \(CE\)).}\Fn{This will call to mind the theorem, very similar in form, that if a circle can be circumscribed about a quadrilateral \(BCDE\), then
\[BC\cdot DE+BE\cdot CD=BD\cdot CE.\]
}

\emph{b}) Write the six triangles with \(A\) as the first letter in each and bring all the terms to one side. Then \NFolio{MB1}{202}by \Go{en-1.1-s18}{§ 18}, \emph{a}, we have
\[ABE\cdot ACD+ACE\cdot ADB+ADE\cdot ABC=0\]
a formula whose symmetry with respect to \(A\), \(E\) and \(BCD\) is immediately apparent.

\emph{c}) This relation deserves special attention for another reason. On its own it immediately solves all problems in which, for a system of \(n\) points \(A\), \(\ldots\), \(N\) in a plane, we are to find a \((2n-4)\)th figure from \(2n-5\) given figures. Set the triangle \(ABC=a\), the \(n-3\) triangles \(ABD\), \(ABE\), \(ABF\), \(\ldots\) respectively \(=d\), \(e\), \(f\), \(\ldots\), and the \(n-3\) triangles \(ACD\), \(ACE\), \(ACF\), \(\ldots\) respectively \(=d'\), \(e'\), \(f'\), \(\ldots\). From these \(2n-5\) triangles \(a\), \(d\), \(d'\), \(e\), \(\ldots\), we can determine every other triangle of the system with \(A\) as a vertex, say \(AEH\). For in the quadrilateral \(BCEH\), \(a\), \(e\), \(h\), \(e'\), \(h'\) are the triangles on the sides and diagonals \(BC\), \(BE\), \(BH\), \(CE\), \(CH\). From these, by the theorem above, we can find the triangle \(AEH\) on the side \(EH\). Now by joining the vertices of any rectilinear figure in the plane of the system to \(A\), we can treat its area as equal to a sum of triangles with common vertex \(A\). So we can express each of the \(2n-5\) given figures and the \((2n-4)\)th figure in terms of \(a\), \(d\), \(d'\), \(e\), \(\ldots\). By eliminating the \(2n-5\) auxiliary quantities \(a\), \(d\), \(\ldots\) from the resulting \(2n-4\) equations, we can find the area of the figure we are looking for in terms of the given figures.

\ShortRule
\SecKey{1.2-s167}§ 167. Given a system of points \(A\), \(B\), \(C\), \(D\), \(\ldots\) in space, to construct an equal system \(A'\), \(B'\), \(C'\), \(D'\), \(\ldots\), take the first three points \(A'\), \(B'\), \(C'\) at will and the fourth \(D'\) in a plane parallel to \(A'B'C'\) at such a distance that a pyramid with its vertex in the plane and \(A'B'C'\) as its base is equal to the pyramid \(ABCD\). Each of the remaining points \(E'\), \(\ldots\) is then found just as in \Go{en-1.2-s150}{§ 150} when we constructed an affine system.

\SecKey{1.2-s168}§ 168. As proved, in a system of \(n\) points in space, any \(3n-12\) independent ratios between solid parts suffice to derive all the other ratios of the same kind. Now to form \(3n-12\) independent ratios we need at least \NFolio{MB1}{203}\(3n-11\) independent quantities. Thus if the ratios between \(3n-11\) independent parts are given, we can find from them their ratios to the other parts. If in addition the volume itself of one of the \(3n-11\) parts is given, we can find the volume of every other part. This gives us the following theorem, based on the nature of equality between solid figures:

\emph{In a system of \(n\) points in space, join any three of them by a plane. If the volumes of any \(3n-11\) independent parts of space thus formed are given, we can determine the volume of each of the others from them.}

\SecKey{1.2-s169}§ 169. \Sp{Example}. Let the system consist of 5 points \(A\), \(B\), \(C\), \(D\), \(E\), and let the volumes be given of the \(3\cdot 5-11=4\) pyramids \(EBCD\), \(ECDA\), \(EDAB\), \(EABC\), which have \(E\) as their common vertex and the faces of the pyramid \(ABCD\) as their bases. The faces \(BCD\), \(CDA\), \(\ldots\) of this pyramid are cut at \(A'\), \(B'\), \(C'\), \(D'\), respectively, by the straight lines joining the opposite vertices \(A\), \(B\), \(\ldots\) to \(E\). We are asked for the volume of the pyramid \(A'B'C'D'\) (\Go{en-fig-MB1_193.32}{Fig. 32}).

Set
\[BCDE=a,\quad CDEA=b,\quad DEAB=c,\quad EABC=d\]
and
\[a+b+c+d=-ABCD\text{ (§. 20, \emph{d}) }=e\]
Then by \Go{en-1.1-s26}{§ 26}, \emph{b},
\[aA+bB+cC+dD=eE\]
hence by \Go{en-1.1-s26}{§ 26}, \emph{d},
\[\begin{aligned}eE-aA&=(e-a)A',\\ eE-bB&=(e-b)B',\\ eE-cC&=(e-c)C',\\ eE-dD&=(e-d)D';\end{aligned}\]
and adding these five equations gives
\[3eE=(e-a)A'+(e-b)B'+(e-c)C'+(e-d)D'.\]
From this we have the ratios (\Go{en-1.1-s20}{§ 20}, \emph{b})
\[\begin{aligned}EABC:EA'BC&=EA:EA'=e-a:-a,\\ EA'BC:EA'B'C&=EB:EB'=e-b:-b,\\ EA'B'C:EA'B'C'&=EC:EC'=e-c:-c,\\ EA'B'C':A'B'C'D'&=e-d:-3e,\end{aligned}\]
(\Go{en-1.1-s25}{§ 25}), hence \NFolio{MB1}{204}\[EABC:A'B'C'D'=(e-a)(e-b)(e-c)(e-d):3abce\]
and since \(EABC=d\), on writing \(a+b+c+d\) again for \(e\), we get
\[A'B'C'D'=\frac{3abcd(a+b+c+d)}{(b+c+d)(c+d+a)(d+a+b)(a+b+c)}.\]

\SecKey{1.2-s170}§ 170. Instead of giving more examples, I will give two further relations between pyramids. They will be as useful for the problems that belong here as the relation between triangles in \Go{en-1.2-s166}{§ 166} was for plane figures.

Let \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), \(G\) be any seven points in space. Taking the first four as fundamental points, let the expressions for the last three be
\[\begin{aligned}aA+bB+cC+dD&=eE,\\ a'A+b'B+c'C+d'D&=fF,\\ a''A+b''B+c''C+d''D&=gG.\end{aligned}\]

Eliminate first \(A\) and then \(B\) from the first two of these equations. This gives
\[\begin{aligned}(ab'-a'b)B-(ca'-c'a)C+(ad'-a'd)D+a'eE-afF&=0,\\ (ab'-a'b)A-(bc'-b'c)C+(b'd-bd')D-b'eE+bfF&=0.\end{aligned}\]
We therefore have the ratios
\[\begin{aligned}CDEF:DEFB&=ab'-a'b:-(ca'-c'a),\\ CDEF:DEFA&=ab'-a'b:-(bc'-b'c),\end{aligned}\]
so by \Go{en-1.1-s20}{§ 20}, \emph{a},
\[\begin{gathered}DEFB=-BDEF,\quad DEFA=-ADEF,\\ ADEF:BDEF:CDEF=bc'-b'c:ca'-c'a:ab'-a'b;\end{gathered}\]
while the expression for \(E\) also gives the ratios
\[\begin{aligned}a:b:c&=BCDE:CDEA:DEAB\\ &=BCDE:CADE:ABDE.\end{aligned}\]
Now since we always have
\[a(bc'-b'c)+b(ca'-c'a)+c(ab'-a'b)=0\]
we get the following formula, entirely symmetric with respect to \(ABC\), \(DE\) and \(F\)
\[ADEF\cdot BCDE+BDEF\cdot CADE+CDEF\cdot ABDE=0.\tag*{I)}\]
Written in the form
\[AFDE\cdot BCDE+ABDE\cdot CFDE=ACDE\cdot BFDE,\]
it can be put into words as follows:

\NFolio{MB1}{205}\emph{Take six triangular pyramids with a common edge \((DE)\). Let the edges opposite their common edge be the four sides and two diagonals of a quadrilateral \((ABCF)\), which in general does not lie in a plane. The sum of the two products of the pyramids on opposite sides of the quadrilateral is equal to the product of the pyramids on the diagonals.} This theorem, as we see, is entirely analogous to the one stated for triangles in the Additions to \Go{en-1.2-s166}{§ 166}.

\SecKey{1.2-s171}§ 171. We get a second relation of this kind by eliminating two fundamental points at a time from the expressions for \(E\), \(F\) and \(G\) above. But the calculation can be simplified a great deal by the same device that we used in a very similar case in \Go{en-1.1-s50}{§ 50}, \emph{a}. Let \(v\) and \(w\) be two independent variables, and let \(p\), \(q\), \(r\), \(s\), \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) have the same meanings as there, so that again
\[\alpha p+\beta q+\gamma r+\delta s=0.\]
If we multiply the expressions for \(E\), \(F\), \(G\) by 1, \(v\), \(w\), respectively, and then add them, we get
\[pA+qB+rC+sD=eE+vfF+wgG.\]

Now first choose \(v\) and \(w\) so that \(p\) and \(q\) both become 0. We then get
\[\gamma r+\delta s=0,\quad rC+sD-eE-vfF-wgG=0\]
and hence
\[\delta:-\gamma=r:s=DEFG:EFGC\]
or
\[CEFG:DEFG=\gamma:\delta.\]

In the same way, let \(q\) and \(r\), and then \(r\) and \(s\), both become 0. Taking all the results together, we find
\[AEFG:BEFG:CEFG:DEFG=\alpha:\beta:\gamma:\delta.\]
Then, from the expression for \(G\), we have the ratios
\[BCDG:-CDAG:DABG:-ABCG=a'':b'':c'':d''.\]
But by \Go{en-1.1-s50}{§ 50} we had
\[\alpha a''+\beta b''+\gamma c''+\delta d''=0\]
and thus
\[\begin{gathered}AEFG\cdot BCDG-BEFG\cdot CDAG+CEFG\cdot DABG\\ -DEFG\cdot ABCG=0,\end{gathered}\tag*{II)}\]
a relation between eight pyramids in a system of seven points in space. The four pyramids that come first in each of the \NFolio{MB1}{206}four products have the triangle \(EFG\) as their common base and the points \(A\), \(B\), \(C\), \(D\) in turn as their vertices. The other four pyramids have the faces of the pyramid \(ABCD\) as their bases and \(G\) as their common vertex.

Suppose the six points \(A\), \(\ldots\), \(F\) lie in a plane. Then the pyramids are proportional to their faces lying in this plane. Thus in a system of six points in a plane we must have
\[AEF\cdot BCD-BEF\cdot CDA+CEF\cdot DAB-DEF\cdot ABC=0\]
a relation between eight triangles that we would also have reached directly by setting \(G\) equal to zero in the equations above.

\ShortRule
\Head{\HeadMark{1.2-h922}{On the Affinity and Equality of Curved Lines and Surfaces}On the Affinity and Equality of Curved Lines and Surfaces.}
\SecKey{1.2-s172}§ 172. Since in this chapter as in the preceding one we have considered only systems of straight lines and planes, it remains to add a few words about curves and curved surfaces insofar as they stand in the relations we have just discussed.

A curve in a plane,
\[pA+qB+rC,\]
and another,
\[pA'+qB'+rC',\]
are affine to one another if in both expressions the coefficients \(p\), \(q\), \(r\) denote the same functions of one variable. If, in addition, the triangles \(ABC\) and \(A'B'C'\) have equal area, the curves are equal. Giving the variable one and the same value in the two expressions gives corresponding points of the curves. The tangents at corresponding points of the curves will likewise be corresponding straight lines (\Go{en-1.2-s153}{§ 153}, \emph{a}). Thus any two polygons inscribed in or circumscribed about the affine curves, whose vertices or points of contact are corresponding points in the same order, stand in the ratio of the triangles \(ABC:A'B'C'\). Furthermore, since every arc can be considered as made up of infinitely many infinitesimal straight lines, the segments cut off by corresponding \NFolio{MB1}{207}chords and the areas bounded by corresponding arcs and the tangents drawn at their endpoints will also stand in the ratio \(ABC:A'B'C'\). Consequently this also holds for the areas enclosed by the curves themselves, provided the curves close on themselves. Thus for equal curves these areas will be equal.

\SecKey{1.2-s173}§ 173. When two affine curves are given, with each point of one curve, as a rule, the corresponding point of the other is also given. The conics are an exception. With them we can choose the first pair of corresponding points at will.

Take two ellipses, for example. If we take two conjugate semidiameters \(CA\) and \(CB\), \(C'A'\) and \(C'B'\) in the respective ellipses as the fundamental sides, the expressions of these curves are
\[2vA+(1-v^{2})B-2v(1-v)C\]
and
\[2vA'+(1-v^{2})B'-2v(1-v)C'\]
(\Go{en-1.1-s130}{§ 130}, 4). So any two ellipses are affine to one another. But since \(A'\) is left to our choice and is not determined by \(A\), they can be compared as affine figures in countless ways. In each comparison, any two corresponding regions, and hence the whole areas of the ellipses, stand in the ratio of the triangles \(ABC\) and \(A'B'C'\). Thus these triangles must stand in a constant ratio to the areas of the ellipses themselves, however the conjugate semidiameters are chosen, and therefore four times these triangles stand in a constant ratio to the ellipse areas as well. This gives the familiar theorem \emph{that in an ellipse all parallelograms whose diagonals are two conjugate diameters have the same area.}

If the triangles \(ABC\) and \(A'B'C'\) are equal, the ellipses are also equal and enclose equal areas. Conversely, every figure equal to an ellipse is an ellipse of the same area.

In just the same way, the expression for the hyperbola, free of undetermined constants, namely
\[-2vA+(1+v^{2})B+2v(1-v)C\]
(\Go{en-1.1-s134}{§ 134}, 2), with \(CB\) a real semidiameter and \(CA\) the conjugate imaginary semidiameter, shows that any two hyperbolas can be treated as affine figures in infinitely many ways, and that every figure affine or equal to a hyperbola is also a hyperbola.

\NFolio{MB1}{208}Finally, the same will hold for the parabola. But there is more. With two parabolas we can choose at will both the first and the second pair of corresponding points. For let \(A\) and \(C\) be any two points on one parabola. Draw the two tangents to it at \(A\) and \(C\), which intersect at \(B\). Then, taking \(A\), \(B\), \(C\) as fundamental points, the expression for the curve as a conic touched at \(A\) and \(C\) by \(AB\) and \(CB\) is
\[\alpha A+vB+v^{2}C\]
(\Go{en-1.1-s64}{§ 64}, 3). But since for a parabola the sum of the coefficients is a square, we must have \(\alpha=\frac{1}{4}\), so the expression is
\[\frac{1}{4}A+vB+v^{2}C.\]
In the same way, let \(A'\) and \(C'\) be two arbitrary points of the other parabola and \(B'\) the intersection of the two tangents to the curve at these points. Then
\[\frac{1}{4}A'+vB'+v^{2}C'\]
is the expression for this second parabola. If we now make \(A'\) correspond to \(A\) and \(C'\) to \(C\), the two expressions give all the other pairs of corresponding points, and any two corresponding regions will stand in the ratio of \(ABC\) to \(A'B'C'\).

So while two ellipses or hyperbolas themselves also give the ratio between their corresponding regions, here that ratio remains entirely undetermined. For changing the choice of the entirely arbitrary points \(A'\) and \(C'\) changes the ratio of the triangles \(ABC\) and \(A'B'C'\). \emph{Any two parabolas can therefore also be treated as equal figures, if we only choose the points \(A'\) and \(C'\), as we can in countless ways, so that the triangles have equal area.}

\SecKey{1.2-s174}§ 174. Several very remarkable consequences can be drawn from this distinctive property of parabolas.

1) If \(ABC=A'B'C'\) (\Go{en-fig-MB1_209.39}{Fig. 39}), the parabolic segments on \(AC\) and \(A'C'\) are equal as well. Hence any parabolic segment must stand in a constant ratio \(1:m\) to the triangle formed by the chord and the tangents drawn at its endpoints.

2) With the same assumption that \(ABC=A'B'C'\), take \(E\) and \(E'\) on the two parabolas between the endpoints of \(AC\) and \(A'C'\), respectively, so that the segments on \(AE\) and \(A'E'\) are equal. \NFolio{MB1}{209}Then \(E\) and \(E'\) are corresponding points, and consequently the segments on \(EC\) and \(E'C'\) are equal too. Thus an equation must hold between the three segments on the sides \(AC\), \(AE\), \(EC\) of a triangle inscribed in a parabola, so that from two of them we can immediately find the third.

\Figs{\OneFig{MB1_209.39}{39}}
Draw a tangent at \(E\) that cuts \(AB\) and \(BC\) at \(F\) and \(G\). Then, if we write the segment on \(AC\) as \((AC)\), etc., we have
\[m(AC)=ABC,\quad m(AE)=AFE,\quad m(EC)=EGC.\]
So the same equation that holds between the three segments must also hold between these triangles, which are proportional to the segments. We will see later (\Go{en-1.3-s262}{§ 262}) that
\[ABC^{\frac{1}{3}}=AFE^{\frac{1}{3}}+EGC^{\frac{1}{3}}\]
so we will also have
\[(AC)^{\frac{1}{3}}=(AE)^{\frac{1}{3}}+(EC)^{\frac{1}{3}}\tag*{I)}\]
that is:

\emph{In a triangle inscribed in a parabola, the cube root of the largest of the segments on the sides is equal to the sum of the cube roots of the other two segments.}

3) Cubing equation I) gives
\[\begin{aligned}(AC)&=(AE)+(EC)+3(AE)^{\frac{1}{3}}(EC)^{\frac{1}{3}}[(AE)^{\frac{1}{3}}+(EC)^{\frac{1}{3}}]\\ &=(AE)+(EC)+3(AE)^{\frac{1}{3}}(EC)^{\frac{1}{3}}(AC)^{\frac{1}{3}},\end{aligned}\]
\[(AC)-(AE)-(EC)=AEC\]
\[AEC=3(AE)^{\frac{1}{3}}(EC)^{\frac{1}{3}}(AC)^{\frac{1}{3}}\tag*{II)}\]
that is:

\NFolio{MB1}{210}\emph{A triangle inscribed in a parabola is equal to three times the product of the cube roots of the segments on its three sides.}

4) In the special case where \(FG\) runs parallel to \(AC\), \(E\) is the midpoint of \(FG\)\Fn{This can be proved by the barycentric calculus as follows. For the point \(E\), let \(v=v'\). Then
\[E\equiv\frac{1}{4}A+v'B+v'^{2}C.\]
The tangent drawn at \(E\) has the expression
\[\frac{1}{4}A+(v'+x)B+(v'^{2}+2v'x)C\]
and so cuts the fundamental lines at the points
\[\frac{1}{4}A-v'^{2}C,\quad \frac{1}{4}A+\frac{1}{2}v'B\equiv F,\quad B+2v'C\equiv G\]
for
\[x=-v',\quad =-\frac{1}{2}v',\quad =\infty.\]
\NPar Now if the tangent runs parallel to \(AC\), the first of these three points is at infinity, so \(v'=\frac{1}{2}\). This gives
\[2F=A+B\text{ and }2G=B+C,\]
so \(AB\) and \(BC\) are bisected at \(F\) and \(G\). \NPar Finally, for \(v'=\frac{1}{2}\) we have
\[E\equiv\frac{1}{4}A+\frac{1}{2}B+\frac{1}{4}C\equiv(A+B)+(B+C)\equiv F+G\]
so \(E\) is the midpoint of \(FG\).}. We may take it as the vertex belonging to the double ordinate \(AC\). Then the triangles \(AFE\) and \(EGC\), and hence the segments \((AE)\) and \((EC)\), are equal, and equation I) becomes
\[(AC)^{\frac{1}{3}}=2(AE)^{\frac{1}{3}}\]
From this we get
\[(AC)=8(AE),\quad (AC)-2(AE)=6(AE)\]
that is,
\[AEC=\frac{3}{4}(AC)\]
and so:

\emph{A triangle inscribed in a parabola with its vertex at the vertex belonging to its base taken as a double ordinate stands to the parabolic segment on the base as three to four.}

(\Sp{Archimedes}, Quadrature of the Parabola, Propositions 17 and 24.)

5) Under the same assumption that \(FG\) runs parallel to \(AC\), \(F\) is the midpoint of \(AB\), and \(G\) that of \(BC\). Hence
\[\frac{3}{4}(AC)=AEC=AFC=\frac{1}{2}ABC\]
and thus
\[(AC)=\frac{2}{3}ABC\tag*{III)}\]
that is:

\NFolio{MB1}{211}\emph{A parabolic segment equals two thirds of the triangle bounded by its chord and the tangents drawn at the endpoints of the chord.}

Thus the value above is \(m=\frac{3}{2}\).

6) Let \(E\) once again be any point of the parabola between \(A\) and \(C\). Multiply the equation
\[AEC=(AC)-(AE)-(EC)\]
by \(m=\frac{3}{2}\). This gives
\[\frac{3}{2}AEC=ABC-AFE-EGC=AEC+FBG\]
and hence
\[AEC=2FBG\tag*{IV)}\]
that is:

\emph{A triangle inscribed in a parabola equals twice the circumscribed triangle whose sides touch the parabola at the vertices of the first triangle.}

We will prove this theorem later in another way, independent of what precedes. From that proof we can then find, conversely, the value of the constant \(m\) and thus the quadrature of the parabola as well (\Go{en-1.3-s262}{§ 262}).

\Sp{Remark}. Since an infinitesimal arc of any curve can always be treated as part of a parabola, the theorems 2) to 6) will also hold \emph{for all other curves} as soon as the points \(A\), \(E\), \(C\) are taken infinitely close to one another. For example, every infinitesimal segment of a curve will be two thirds of the triangle having as its sides the chord and the tangents drawn at its endpoints. The point of intersection of these tangents will also be twice as far from the chord as the midpoint of the infinitesimal arc.

\SecKey{1.2-s175}§ 175. Another curved surface is affine to
\[pA+qB+rC+sD\]
if its expression can be brought to the form
\[pA'+..+sD',\]
so that \(p\), \(q\), \(r\), \(s\) are the same functions of two variables in both expressions. The points of the two surfaces correspond when the two variables have the same particular values in one expression as in the other. Tangent planes drawn at corresponding points also correspond. If we impose one and the same relation between the two variables in both expressions, we get the expressions for two lines lying in the surfaces \NFolio{MB1}{212}and corresponding to one another. If one of them is a straight line, so is the other, and so on. Any two corresponding parts of space, that is, parts formed by corresponding planes or bounded by corresponding parts of the surfaces themselves, stand to one another in the ratio of the pyramids \(ABCD\) and \(A'B'C'D'\). If the latter have equal volume, the surfaces are called \Sp{equal}.

\SecKey{1.2-s176}§ 176. If for a hyperbolic hyperboloid we take its center and the endpoints of three conjugate semidiameters as the four fundamental points, the expression for the surface is the one found in \Go{en-1.1-s134}{§ 134}, 2
\[(1-vw)A+\ldots.\]
Since it contains no undetermined constants, we conclude that every surface affine or equal to a hyperbolic hyperboloid is again a hyperbolic hyperboloid. Moreover, any two hyperbolic hyperboloids are affine to one another and can be treated as such in infinitely many ways, since the first pair of corresponding semidiameters \(DA\) and \(D'A'\) can be chosen at will. The same will hold for elliptic hyperboloids and ellipsoids. Moreover, for each of these three surfaces the pyramid with three conjugate semidiameters as adjoining edges has constant size. It follows that however we take the first pair of corresponding points, the constant ratio between corresponding regions of space is unchanged by that choice. For the ellipsoid this is clear in much the same way as for the ellipse above.

Like the parabola, however, the elliptic and hyperbolic paraboloids have the remarkable property that the constant ratio between corresponding regions of space can be chosen at will.

\Figs{\OneFig{MB1_212.40}{40}}
\SecKey{1.2-s177}§ 177. To show this first for the hyperbolic paraboloid, let \(A\) and \(D\) (\Go{en-fig-MB1_212.40}{Fig. 40}) be any two points of such a \NFolio{MB1}{213}surface. Through each we can draw two straight lines lying in the surface itself. One line of the pair through \(A\) is cut by one line of the pair through \(D\), and the other by the other. If we call these two intersections \(B\) and \(C\), then
\[A+xB+yC+xyD\]
is the expression for the surface\Fn{It is easy to see that this expression, found in \Go{en-1.1-s112}{§ 112}, fits the arrangement just assumed for the fundamental points. We can see in the following way that this choice of fundamental points is the only condition needed to bring the expression to this simple form. For any line drawn according to some law on a surface, there is some relation \(f(v,w)=0\) between the variables in the expression for the surface. So if, for example, the fundamental line \(AB\) is to lie in the surface, then for \(f(v,w)=0\) the coefficients of \(C\) and \(D\) must vanish. That is, these coefficients must have a common factor. Accordingly, the general expression for a surface that contains all four fundamental lines \(AB\), \(AC\), \(BD\), \(CD\) is
\[apqA+bprB+cqsC+drsD\]
where \(p\), \(q\), \(r\), \(s\) are arbitrary functions of \(v\) and \(w\), and \(a\), \(b\), \(c\), \(d\) are either such functions as well or constants. But on dividing this expression by \(apq\) and then setting \(\frac{br}{aq}=x\), \(\frac{cs}{ap}=y\), \(\frac{ad}{bc}=\delta\), it becomes
\[A+xB+yC+\delta xyD.\]
Now if the surface is to be of no higher than the second order, \(\delta\) must be constant. The surface is then a hyperbolic hyperboloid, and a hyperbolic paraboloid only for \(\delta=1\).}. In the same way, let \(A'\) and \(D'\) be any two points of another hyperbolic paraboloid, and let \(B'\) and \(C'\) be the points of intersection of the straight lines through \(A'\) and \(D'\) contained in the surface itself. Then
\[A'+xB'+yC'+xyD'\]
is the expression for this second paraboloid. If we now make \(A'\), \(B'\), \(C'\), \(D'\) correspond to \(A\), \(B\), \(C\), \(D\), this expression and the previous one are the expressions for two affine surfaces. But the ratio between any two corresponding regions of space,
\[=ABCD:A'B'C'D'\]
can be chosen at will, since the pyramid \(A'B'C'D'\) can be made to have any size by varying the choice of \(A'\) and \(D'\).

\SecKey{1.2-s178}\NFolio{MB1}{214}§ 178. \Sp{Consequences}. Take any point \(E\) in \(AB\) and a point \(E'\) in \(A'B'\) such that
\[A'B':B'E'=AB:BE.\]
Then \(E\) and \(E'\) are corresponding points. So the straight lines \(EF\) and \(E'F'\) drawn through \(E\) and \(E'\) in the surfaces themselves will also correspond, as will the points \(F\) and \(F'\) at which these lines are cut by \(CD\) and \(C'D'\). And we will have the ratios
\[C'D':D'F'=CD:DF.\]

So with the ratio \(AB:BE\) the ratio \(CD:DF\) and the ratio of the pyramids \(ABCD:BEDF\) must also be given, and from any two of the three pyramids \(ABCD\), \(BEDF\), \(AECF\) we must be able to find the third. Finally, each of these pyramids will be divided by the curved surface itself in a constant ratio. Let us now try to determine these relations.

1) Let \(E\equiv A+bB\). Then the expression for the straight line \(EF\) is
\[A+bB+yC+byD\]
(\Go{en-1.1-s112}{§ 112}), so the intersection \(F\) of this straight line with \(CD\) \(\equiv C+bD\). Hence
\[AB:BE=CD:DF\tag*{I)}\]
that is:

\emph{On the hyperbolic paraboloid, all straight lines of one system are cut in the same ratios by the straight lines of the other system.}

2) The pyramids stand in the ratios
\[ABCD:BECD=AB:BE\]
(\Go{en-1.1-s20}{§ 20}, \emph{b}),
\[BECD:BEDF=CD:DF=AB:BE\]
hence
\[ABCD:BEDF=AB^{2}:BE^{2}.\tag*{II)}\]

3) In the same way,
\[ABCD:AECF=AB^{2}:AE^{2}\]
Together with II), this gives, if \(B\) lies between \(A\) and \(E\),
\[ABCD^{\frac{1}{2}}+BEDF^{\frac{1}{2}}=AECF^{\frac{1}{2}}\tag*{III)}\]
that is:

\emph{If a rectilinear quadrilateral is drawn on the surface of a hyperbolic paraboloid and a fifth straight line drawn in the surface} \NFolio{MB1}{215}\emph{divides it into two other quadrilaterals, then the square root of the pyramid that has the same vertices as the original quadrilateral is equal to the sum of the square roots of the two pyramids that share the vertex with the latter two quadrilaterals.}

Observe also that a pyramid such as \(ABCD\) can be called both inscribed and circumscribed. It is inscribed because its four vertices lie on the surface of the paraboloid. It is circumscribed because its four faces touch the surface, the face \(CAB\) at the vertex \(A\), \(ABD\) at \(B\), and so on (\Go{en-1.1-s111}{§ 111}).

4) The part of the paraboloid surface bounded by the sides of the quadrilateral \(ABDC\) lies within the pyramid \(ABCD\) and divides it into two parts. One is bounded by the surface \(ABDC\) and by the triangles \(ABC\) and \(BCD\), that is, by the planes tangent to the surface at \(A\) and \(D\). The other is bounded by the same quadrilateral surface and by the triangles \(ABD\) and \(ACD\), that is, by the tangent planes drawn at \(B\) and \(C\). Let us therefore denote the former part by \([AD]\) and the latter by \([BC]\). These two parts must stand in a constant ratio \(1:m\) to one another, so that
\[[AD]:[BC]=1:m.\]

Now in the expression for the surface
\[A+xB+yC+xyD,\]
put \(\frac{1}{z}\) in place of \(y\). It becomes
\[C+xD+zA+xzB.\]

The previous constant ratio will therefore also hold if we interchange \(C\) and \(A\) and interchange \(D\) and \(B\). But this takes \([AD]\) into \([BC]\) and vice versa, so we must also have
\[[BC]:[AD]=1:m\]
and thus
\[[AD]=[BC]=\frac{1}{2}ABCD\tag*{IV)}\]
that is:

\emph{If we construct a rectilinear quadrilateral on the surface of a hyperbolic paraboloid, the surface bisects the pyramid whose vertices are the vertices of the quadrilateral.}

5) Just as with the notation \([AD]\) and \([BC]\), let \([BF]\) denote the region bounded by the curved \NFolio{MB1}{216}surface and the tangent planes drawn at \(B\) and \(F\), and so on. Then the very simple cubature we have just found, combined with equation III), gives the relation
\[[AD]^{\frac{1}{2}}+[BF]^{\frac{1}{2}}=[AF]^{\frac{1}{2}}\tag*{V)}\]
where the four points \(A\), \(B\), \(D\), \(F\) of the paraboloid lie so that the three straight lines \(AB\), \(BD\), \(DF\) lie in the surface itself and \(A\) and \(F\) are on opposite sides of \(BD\). This is the analogue of relation I in \Go{en-1.2-s174}{§ 174} for the parabola.

6) By 2), \(BECD\), and likewise \(ABDF\), is the mean proportional between \(ABCD\) and \(BEDF\). So using IV) as well, we get
\[ABDF=BECD=2[AD]^{\frac{1}{2}}[BF]^{\frac{1}{2}}=2[BC]^{\frac{1}{2}}[ED]^{\frac{1}{2}}\tag*{VI)}\]
analogous to II in \Go{en-1.2-s174}{§ 174}.

\SecKey{1.2-s179}§ 179. We have still to investigate the elliptic paraboloid, but we must first derive an expression for it suited to this purpose. Every surface of the second order has the familiar property that a plane always cuts it in a conic \(K\). If we move a second plane along this curve, keeping it tangent to the surface, all positions of the moving plane pass through a common point \(D\). This point thus appears as the vertex of a cone that envelops the surface and touches it along \(K\). Now let \(A\), \(B\), \(C\) (\Go{en-fig-MB1_216.41}{Fig. 41}) be any three points of the conic. Its expression is
\[a(1-v)A+bvB-(1-v)vC\tag{\(K\)}\]
to which the expression found for this case in \Go{en-1.1-s64}{§ 64}, 1 can always be reduced, as we will see later. Draw a plane through \(D\), \(C\) and any other point
\[pP=a(1-v)A+bvB-\ldots\]
of the curve \(K\). This plane cuts the cone in the straight lines \(DC\) and \(DP\), and it cuts the surface itself in a conic which \(DC\) and \(DP\) touch at \(C\) and \(P\). Its expression is therefore of the form
\[\varphi P+xD+x^{2}C\text{ or }pP+wD+\psi w^{2}C\]
\NFolio{MB1}{217}(\Go{en-1.1-s64}{§ 64}, 3), where \(\varphi\) or \(\psi=\frac{\varphi}{p}\) denotes a function of \(v\) yet to be determined. But this expression also represents the surface itself if, in addition to \(w\), we let \(v\) vary, and with it the point \(P\). Thus if we substitute the value above for \(pP\), we get the expression for the surface
\[a(1-v)A+bvB+(v^{2}+cw^{2}-v)C+wD\tag{\(F\)}\]
where \(A\), \(B\), \(C\) are points of the surface itself, and \(D\) is the intersection of the three planes tangent to the surface at those points. Here we have also written \(c\) in place of \(\psi\), for it is easy to show that \(\psi\) must be a constant independent of \(v\). Indeed, if in \((F)\) we set the coefficient of \(C\) equal to zero and so eliminate \(w\) from the coefficient of \(D\), we get for the intersection of the surface with the plane \(ABD\) the expression
\[a(1-v)A+bvB+\sqrt{\frac{v-v^{2}}{\psi}}D\]
or
\[aA+by^{2}B+\frac{1}{\sqrt{\psi}}\cdot yD\]
where
\[y=\sqrt{\frac{v}{1-v}}.\]
But this intersection must be a conic touched by \(AD\) and \(BD\) at \(A\) and \(B\), and its expression agrees with this only if \(\psi\) is independent of \(y\), and hence of \(v\).

\Figs{\OneFig{MB1_216.41}{41}}
Now if the surface is to be an elliptic paraboloid, in \((F)\) the sum of the coefficients
\[\begin{gathered}=v^{2}-(1+a-b)v+cw^{2}+w+a\\ =[v-\frac{1}{2}(1+a-b)]^{2}+\frac{1}{4c}[2cw+1]^{2}-\frac{1}{4}(1+a-b)^{2}-\frac{1}{4c}+a\end{gathered}\]
must be the sum of two squares (\Go{en-1.1-s110}{§ 110}), so \(c\) must be positive and
\[=\frac{1}{4a-(1+a-b)^{2}}.\]
The resulting condition
\[4a>(1+a-b)^{2}\]
also shows that the conic \(K\) is then an ellipse.

Now imagine a second elliptic paraboloid. Call its section by an arbitrarily placed plane, in general an ellipse, \(K'\), and compare it with the previous ellipse \(K\) as \NFolio{MB1}{218}an affine curve. For this purpose, take any point \(A'\) in \(K'\) and let it correspond to the point \(A\) in \(K\). Then choose another point \(B'\) in \(K'\) so that the area of the ellipse \(K'\) is divided by the chord \(A'B'\) in the same ratio as the area of the ellipse \(K\) by the chord \(AB\). Then \(B'\) is the point corresponding to \(B\). In the same way we find the point \(C'\) that corresponds to \(C\), except that \(C'\) must be taken in the larger or the smaller of the two segments formed by the chord \(A'B'\), according as \(C\) is in the larger or smaller segment with respect to the chord \(AB\)\Fn{Incidentally, this shows that it must be possible to solve the following problem. \emph{Given the areas of the three segments on the sides of a triangle inscribed in an ellipse, find the area of the whole ellipse.}}. So since \(A\), \(B\), \(C\) and \(A'\), \(B'\), \(C'\) are corresponding points in the affine curves \(K\) and \(K'\), we get the expression for \(K'\) directly from that for \(K\) just by replacing the fundamental points \(A\) by \(A'\), and so on. This gives
\[a(1-v)A'+bvB'-(1-v)vC'\tag{\(K'\)}\]
where \(a\) and \(b\) have the same values as in \((K)\).

Finally, draw three tangent planes to the second paraboloid at \(A'\), \(B'\), \(C'\), which intersect at \(D'\). Then, by what was just proved,
\[a(1-v)A'+bvB'+(v^{2}+cw^{2}-v)C'+wD'\tag{\(F'\)}\]
is the expression for the surface, where, by the nature of the elliptic paraboloid, \(c\) must be positive and must depend on \(a\) and \(b\) in the same way as in \((F)\).

So if we also let \(D'\) correspond to \(D\), the two surfaces are affine to one another under this correspondence. Now two corresponding regions of space are the paraboloid segments cut off by the planes of the ellipses \(K\) and \(K'\). Since the positions of these planes are entirely unrestricted, each of the segments can have any size. So here too the constant ratio between any two corresponding regions of space can be chosen at will.

An immediate consequence is that the segment on the area of the ellipse \(K\) stands in a constant ratio to the cone considered earlier, which also had \(K\) as its base and \(D\) as its vertex. If the paraboloid is a surface of revolution and the plane of \(K\) is perpendicular to the axis of revolution, \(K\) is \NFolio{MB1}{219}a circle. In this case, as we can easily find by integral calculus, the segment is three quarters of the cone. So the same ratio must hold in every other case, and hence in general:

\emph{The segment of an elliptic paraboloid is equal to three quarters of the cone with the same base as the segment and with its vertex at the common intersection of the planes that touch the paraboloid along the boundary of the segment.}

\Sp{Remark}. The elements of curved surfaces, apart from developable surfaces, fall into two large classes. The elements of one class have only the point of contact in common with a tangent plane drawn to them. The elements of the other class are cut by the tangent plane in two lines through the point of contact (\Go{en-1.1-s107}{§ 107}). Each surface element of the first class can be treated as an element of an elliptic paraboloid, and each surface element of the second class as an element of a hyperbolic paraboloid. The simple properties proved in this section for the elliptic paraboloid and in \Go{en-1.2-s178}{§ 178} for the hyperbolic paraboloid will therefore apply to infinitesimal parts of every other curved surface of either class as well. Cf. the Remark to \Go{en-1.2-s174}{§ 174}.

\ShortRule
\Head{\HeadMark{1.2-h978}{Chapter Five. Cross-Ratios}Chapter Five.\NL Cross-Ratios.}
\SecKey{1.2-s180}§ 180. In this division we are to give the theory of a fifth relationship between figures in addition to the four relationships discussed so far. To make it easier to understand, I think it helpful to give a few preliminary results in this chapter and the next. In particular, a distinctive kind of compounded ratio will play an important part in the fifth relationship. This chapter will deal with the properties of these ratios and the algorithm for working with them. I might add that the chapter can also be read as a self-contained treatise, since the barycentric calculus interwoven through the \NFolio{MB1}{220}rest of this work is left out altogether here.

\SecKey{1.2-s181}§ 181. Let a straight line \(AB\) be determined by its endpoints \(A\) and \(B\) and divided at a third point \(C\), inside or outside the endpoints. By the ratio in which it is divided we mean the ratio between the part \(AC\), which extends from the point written first in the expression for the line, or the starting point \(A\), to the point of division \(C\), and the part \(CB\) from the point of division \(C\) to the other endpoint, or final point \(B\).

This ratio \(AC:CB\) can take all possible values as the position of the point of division varies relative to the two endpoints.

If \(C\) lies between \(A\) and \(B\), so that
\[ACB\]
is the order of the points, then the value of the ratio \(AC:CB\), which I will set \(=c\), is positive and is smaller or larger, the nearer \(C\) is to \(A\) or \(B\). If \(C\) is the midpoint of \(AB\), then \(c=1\).

If \(C\) falls outside \(A\) and \(B\), then \(c\) is negative. If \(C\) falls on the side of \(A\), as in the order
\[CAB\]
its absolute value is less than 1 and is smaller the nearer \(C\) lies to \(A\). If \(C\) comes to lie outside \(AB\) on the side of \(B\), so that
\[ABC\]
is the order of the points, then the absolute value of \(c\) is greater than 1 and is larger the nearer \(C\) comes to \(B\).

Finally, in the special cases where \(C\) lies at infinity or coincides with \(A\) or \(B\), we have \(c=-1\), or 0, or \(\infty\), respectively.

\SecKey{1.2-s182}§ 182. A \Sp{cross-ratio} (\emph{ratio bissectionalis}) \emph{is the ratio between the two ratios in which a straight line, with two points on it taken as endpoints, is divided at two other points.}

Thus if, as before, \(A\) is the starting point of the line, \(B\) its final point, and \(C\) and \(D\) are the two points of division in order, then the ratio between the ratios \(AC:CB\) and \(AD:DB\), or
\[\frac{AC}{CB}:\frac{AD}{DB}\]
\NFolio{MB1}{221}is the cross-ratio in which \(AB\) is divided at \(C\) and \(D\).

Set the ratios \(AC:CB=c\), \(AD:DB=d\) and the cross-ratio \(c:d=\Delta\). Now if \(C\) and \(D\) both lie between \(A\) and \(B\), then (preceding section) \(c\) and \(d\) are positive, and \(c<d\) or \(c>d\) according as \(C\) or \(D\) is the point nearer \(A\). Thus \(\Delta\) is positive, and in the former case, with the order \(ACDB\), it is less than 1, while in the latter case, with the order \(ADCB\), it is greater than 1.

Proceeding in the same way for the other positions of the points \(C\) and \(D\) relative to \(A\) and \(B\), we find that in general \(\Delta\) is positive when \(C\) and \(D\) lie either both inside or both outside \(A\) and \(B\), that is, for the eight orders
\[\begin{gathered}ACDB,\quad CABD,\quad DCAB,\quad ABDC,\\ ADCB,\quad DABC,\quad CDAB,\quad ABCD,\end{gathered}\]
and it is less than 1 for the first four of them and greater than 1 for the last four.

On the other hand, \(\Delta\) is negative when one of the points \(C\) and \(D\) is inside \(A\) and \(B\) and the other outside, that is, in the four orders
\[ACBD,\quad DACB,\quad ADBC,\quad CADB.\]

If \(C\) and \(D\) coincide or are both at infinity, then \(\Delta=1\). If \(C\) coincides with \(A\) or \(D\) with \(B\), then \(\Delta=0\). And if \(C\) coincides with \(B\) or \(D\) with \(A\), then \(\Delta=\infty\).

It is also easy to see that if any three of the four points are given, the fourth can always be found once the value of the cross-ratio is given.

\SecKey{1.2-s183}§ 183. For brevity, from now on we will express the cross-ratio formed by four points by writing the letters for the starting point, the final point, and the first and second points of division next to one another in that order, separating them with commas and enclosing them in parentheses.

Thus from now on, instead of
\[\frac{AC}{CB}:\frac{AD}{DB}\]
we will write
\[(A,B,C,D)\]
and likewise instead of
\[\frac{BA}{AD}:\frac{BC}{CD}\]
\NFolio{MB1}{222}where \(B\) and \(D\) are the endpoints and \(A\) and \(C\) the points of division, we will write \((B,\penalty300 D,\penalty300 A,\penalty300 C)\), and so on.

Conversely, to express the cross-ratio \((C,\penalty300 A,\penalty300 B,\penalty300 D)\) in the usual way, first form from the first two letters \(C\) and \(A\) the expression
\[\frac{C\quad}{\quad A}:\frac{C\quad}{\quad A}\]
and then complete the first term with the third letter \(B\) and the second with the fourth \(D\). This gives
\[\frac{CB}{BA}:\frac{CD}{DA}.\]

\SecKey{1.2-s184}§ 184. Since the four letters \(A\), \(B\), \(C\), \(D\) can be permuted in 24 ways, the first question is whether and how the cross-ratios corresponding to these 24 permutations are related, assuming the relative positions of the four points \(A\), \(B\), \(C\), \(D\) stay the same.

Clearly
\[\frac{AC}{CB}:\frac{AD}{DB}=\frac{BD}{DA}:\frac{BC}{CA}=\frac{CA}{AD}:\frac{CB}{BD}=\frac{DB}{BC}:\frac{DA}{AC}\]
and so
\[(A,B,C,D)=(B,A,D,C)=(C,D,A,B)=(D,C,B,A).\tag*{I)}\]

In the same way, of the 20 remaining cross-ratios, each group of four with the initial letters \(A\), \(B\), \(C\), \(D\) in that order, like the first four, consists of equal cross-ratios. So we need only look for the relations between the cross-ratios that start with one and the same letter, say \(A\). There are 6 of them.

Now
\[\left(\frac{AC}{CB}:\frac{AD}{DB}\right)\left(\frac{AD}{DB}:\frac{AC}{CB}\right)=1\]
so
\[(A,B,C,D)(A,B,D,C)=1\tag*{II)}\]
and likewise
\[\begin{gathered}(A,C,D,B)(A,C,B,D)=1,\\ (A,D,B,C)(A,D,C,B)=1.\end{gathered}\]

Further, on setting \(AB=b\), \(AC=c\), \(AD=d\), we have the identity
\[b(d-c)+c(b-d)+d(c-b)=0\]
\NFolio{MB1}{223}and hence, since \(A\), \(B\), \(C\), \(D\) lie in a straight line and so \(d-c=CD\), etc., we have
\[AB\cdot CD+AC\cdot DB+AD\cdot BC=0.\]
(Cf. the note to \Go{en-1.2-s166}{§ 166})

Divide this equation by \(AD\cdot CB\) to get
\[\frac{AC\cdot DB}{AD\cdot CB}+\frac{AB\cdot CD}{AD\cdot CB}=1\]
which we can also write as
\[\left(\frac{AC}{CB}:\frac{AD}{DB}\right)+\left(\frac{AB}{BC}:\frac{AD}{DC}\right)=1\]
that is,
\[(A,B,C,D)+(A,C,B,D)=1\tag*{III)}\]
and likewise
\[\begin{gathered}(A,C,D,B)+(A,D,C,B)=1,\\ (A,D,B,C)+(A,B,D,C)=1.\end{gathered}\]

Equations II) and III) determine the relations between any two of the six cross-ratios starting with \(A\). For if we set
\[\EqKey{en-eq-1001-1}(A,B,C,D)=a\tag*{1)}\]
then by II)
\[(A,B,D,C)=\frac{1}{a}\tag*{2)}\]
and from this by III)
\[(A,D,B,C)=\frac{a-1}{a}\tag*{3)}\]
and from this by II)
\[(A,D,C,B)=\frac{a}{a-1}\tag*{4)}\]
and from this by III)
\[(A,C,D,B)=\frac{1}{1-a}\tag*{5)}\]
and from this by II)
\[(A,C,B,D)=1-a\tag*{6)}\]
which also follows from \Go{en-eq-1001-1}{1)} by III).

By also using the permutations specified in I), which leave the value unchanged, we can now express every one of the remaining cross-ratios that do not start with \(A\) in terms of \(a\), and so give the relation between any two of them.

To make it as easy as possible to find the relation between any two of the 24 cross-ratios that can be formed from 4 points in a straight line, I give the following \NFolio{MB1}{224}table. The four points are denoted by the four digits 1, 2, 3, 4, and the 24 permutations of these four elements are listed in numerical order, with their values expressed in terms of the first,
\[(1,2,3,4)=\frac{a}{b}\]
\[\begin{array}{ll}(1,2,3,4)=\frac{a}{b} & (3,1,2,4)=\frac{b}{b-a}\\[7pt] (1,2,4,3)=\frac{b}{a} & (3,1,4,2)=\frac{b-a}{b}\\[7pt] (1,3,2,4)=\frac{b-a}{b} & (3,2,1,4)=\frac{a}{a-b}\\[7pt] (1,3,4,2)=\frac{b}{b-a} & (3,2,4,1)=\frac{a-b}{a}\\[7pt] (1,4,2,3)=\frac{a-b}{a} & (3,4,1,2)=\frac{a}{b}\\[7pt] (1,4,3,2)=\frac{a}{a-b} & (3,4,2,1)=\frac{b}{a}\\[7pt] (2,1,3,4)=\frac{b}{a} & (4,1,2,3)=\frac{a}{a-b}\\[7pt] (2,1,4,3)=\frac{a}{b} & (4,1,3,2)=\frac{a-b}{a}\\[7pt] (2,3,1,4)=\frac{a-b}{a} & (4,2,1,3)=\frac{b}{b-a}\\[7pt] (2,3,4,1)=\frac{a}{a-b} & (4,2,3,1)=\frac{b-a}{b}\\[7pt] (2,4,1,3)=\frac{b-a}{b} & (4,3,1,2)=\frac{b}{a}\\[7pt] (2,4,3,1)=\frac{b}{b-a} & (4,3,2,1)=\frac{a}{b}.\end{array}\]

Now if, for example, from the value of \((B,\penalty300 D,\penalty300 C,\penalty300 A)\) I am to find that of \((A,\penalty300 D,\penalty300 B,\penalty300 C)\), I see that the 1st, 2nd, 3rd and 4th letters of the latter arrangement are the 4th, 2nd, 1st and 3rd of the former. So if we set
\[(B,D,C,A)=(1,2,3,4)=\frac{a}{b}\]
or \(a\), we get
\[(A,D,B,C)=(4,2,1,3)=\frac{b}{b-a}\text{ or }\frac{1}{1-a}.\]

\ShortRule
\NFolio{MB1}{225}\Head{\HeadMark{1.2-h1006}{Relations between Cross-Ratios in a System of More Than Four Points in a Straight Line}Relations between Cross-Ratios in a System of More Than Four Points in a Straight Line.}
\SecKey{1.2-s185}§ 185. \Sp{Theorem}. If \(A\), \(B\), \(C\), \(D\), \(E\) are five points lying in a straight line, then
\[(A,B,C,D)(A,B,D,E)(A,B,E,C)=1.\tag*{I)}\]

\Sp{Proof}. We need only write these cross-ratios in the usual notation
\[\left(\frac{AC}{CB}:\frac{AD}{DB}\right)\left(\frac{AD}{DB}:\frac{AE}{EB}\right)\left(\frac{AE}{EB}:\frac{AC}{CB}\right)=1\]
to see that the formula is correct.

\Sp{Addition}. Since
\[(A,B,E,C)(A,B,C,E)=1\]
(\Go{en-1.2-s184}{§ 184}, II), we can also write in place of I)
\[(A,B,C,D)(A,B,D,E)=(A,B,C,E)\tag*{II)}\]
or
\[(A,B,C,E):(A,B,C,D)=(A,B,D,E).\tag*{III)}\]

\SecKey{1.2-s186}§ 186. The formulas just established show how to eliminate one of the common points from two cross-ratios that have three points in common and so involve only five distinct points. That is, they show how to find the cross-ratio formed by the other four points. So if three cross-ratios are given that all have the same three points in common, we will be able to eliminate two of these points from them.

Indeed, take the three cross-ratios
\[(A,B,C,D)=d,\quad (A,B,C,E)=e,\quad (A,B,C,F)=f\]
which have the three points \(A\), \(B\), \(C\) in common, and suppose we are to eliminate \(C\) and \(B\). First, eliminating \(C\) gives
\[(A,B,D,E)=\frac{e}{d},\quad (A,B,E,F)=\frac{f}{e}\]
two cross-ratios with the points \(A\), \(B\), \(E\) in common. To eliminate \(B\) from them, we use \Go{en-1.2-s184}{§ 184} to write
\[(A,E,B,D)=\frac{e-d}{e},\quad (A,E,B,F)=\frac{e-f}{e}\]
\NFolio{MB1}{226}and from this we get
\[(A,E,D,F)=\frac{e-f}{e-d}.\]

Finally, if four cross-ratios with the same three points \(A\), \(B\), \(C\) in common are given,
\[\begin{gathered}(A,B,C,D)=d,\quad (A,B,C,E)=e,\quad (A,B,C,F)=f,\\ (A,B,C,G)=g,\end{gathered}\]
we can eliminate all three of these points and so find the cross-ratio between the four remaining points \(D\), \(E\), \(F\), \(G\). For just as the first three cross-ratios give
\[(A,E,D,F)=\frac{e-f}{e-d},\]
combining the first, second and fourth gives
\[(A,E,D,G)=\frac{e-g}{e-d}\]
and from these
\[(D,E,A,F)=\frac{e-f}{d-f},\quad (D,E,A,G)=\frac{e-g}{d-g}\]
hence
\[(D,E,F,G)=\frac{e-g}{d-g}:\frac{e-f}{d-f}.\]

\SecKey{1.2-s187}§ 187. \Sp{Theorem}. \emph{If any \(n-3\) independent cross-ratios formed by a system of \(n\) points in a straight line are given, all the other cross-ratios can be found from them.}

\Sp{Proof}. Call the \(n\) points of the system \(A\), \(B\), \(C\), \(D\), \(\ldots\). For the cross-ratios each containing the 3 points \(A\), \(B\), \(C\) and therefore \(=n-3\) in number, set
\[(A,B,C,D)=d,\quad (A,B,C,E)=e,\quad (A,B,C,F)=f,\text{ etc.}\]
By what precedes, eliminating \(A\), \(B\) and \(C\) in succession lets us express all the other cross-ratios formed between the points of the system, hence also the \(n-3\) given ones and the \((n-2)\)th that we are looking for, in terms of the \(n-3\) quantities \(d\), \(e\), \(f\), \(\ldots\). If we eliminate the quantities \(d\), \(e\), \(f\), \(\ldots\) from these \(n-2\) equations, we can therefore express the \((n-2)\)th as a function of the \(n-3\) given cross-ratios.

\ShortRule
\NFolio{MB1}{227}\Head{\HeadMark{1.2-h1016}{Cross-Ratios in a System of Straight Lines in a Plane}Cross-Ratios in a System of Straight Lines in a Plane.}
\SecKey{1.2-s188}§ 188. \Sp{Theorem}. Let three straight lines in a plane, \(BP\), \(MC\), \(NQ\) (\Go{en-fig-MB1_227.42}{Fig. 42}), intersect at one and the same point \(E\) and meet two other straight lines whose intersection is \(A\) at the points \(B\), \(M\), \(N\) and \(P\), \(C\), \(Q\), respectively. Then
\[(A,B,M,N)=(A,P,C,Q).\]

\Figs{\OneFig{MB1_227.42}{42}}
\Sp{Proof}. We have the ratios
\[AM:BM=ACM:BCM=AME:BME\]
hence
\[=ACE:BCE\]
since
\[ACM+AME=ACE\]
and so on. Further,
\[AC:PC=ACE:PCE\]
so
\[\frac{AM}{BM}:\frac{AC}{PC}=\frac{PCE}{BCE}=\frac{PE}{BE}\]
and likewise
\[\frac{AN}{BN}:\frac{AQ}{PQ}=\frac{PE}{BE}\]
hence
\[\frac{AM}{MB}:\frac{AN}{NB}=\frac{AC}{CP}:\frac{AQ}{QP}\]
that is,
\[\EqKey{en-eq-1019-1}(A,B,M,N)=(A,P,C,Q).\tag*{1)}\]

\SecKey{1.2-s189}\NFolio{MB1}{228}§ 189. \Sp{Addition}. Draw a fourth straight line \(RS\) through \(E\) that cuts \(AB\) and \(AC\) at \(R\) and \(S\), respectively. Then in the same way
\[(A,B,M,R)=(A,P,C,S).\]

Now as is clear from \Go{en-1.2-s184}{§ 184}, two equal cross-ratios remain equal when we permute their four letters in the same way in both. So we can also write
\[\begin{gathered}(B,M,N,A)=(P,C,Q,A),\\ (B,M,A,R)=(P,C,A,S).\end{gathered}\]

Multiplying these two equations together gives (\Go{en-1.2-s185}{§ 185}, II)
\[(B,M,N,R)=(P,C,Q,S)\tag*{2)}\]
which yields the following still more general theorem:

\emph{Take two straight lines in a plane and make the points of one correspond to those of the other in such a way that the straight lines joining any two corresponding points meet at a common point. Then each cross-ratio on one line is equal to the cross-ratio formed by the corresponding points on the other line.} Or:

\emph{Four straight lines in a plane that meet at a point cut every other straight line in the plane in one and the same cross-ratio.}

\SecKey{1.2-s190}§ 190. In the notation for a cross-ratio used so far, in which the letters denoting the four points stand next to one another, suppose expressions for lines replace two of the letters. By these lines we mean the points at which they cut the straight line through the other two points of the cross-ratio.

Thus the expression \((A,\penalty300 B,\penalty300 CE,\penalty300 DE)\) stands for the cross-ratio whose four points are \(A\) and \(B\) and the intersections of \(AB\) with \(CE\) and \(DE\). In the same way, in the expression \((A,\penalty300 BE,\penalty300 C,\penalty300 DE)\), \(BE\) and \(DE\) indicate the points at which the straight line through the two separately written points \(A\) and \(C\) is cut by the straight lines \(BE\) and \(DE\).

Compare this with \Go{en-fig-MB1_227.42}{Fig. 42}, where \(D\) is an arbitrarily chosen point on the straight line \(NQ\). It is clear that the first expression is the same as \((A,\penalty300 B,\penalty300 M,\penalty300 N)\) and the second is the same as \((A,\penalty300 P,\penalty300 C,\penalty300 Q)\). Hence in place of \Go{en-eq-1019-1}{1)} we may put \NFolio{MB1}{229}\[(A,B,CE,DE)=(A,BE,C,DE)\]
a formula that must always hold, however the five points \(A\), \(\ldots\), \(E\) lie in the plane. For it is easy to see that these five points are quite independent of one another in the figure.

In general it is clear that if \(A\), \(\ldots\), \(E\) denote any five points of a plane, all six cross-ratios that arise when in the form \((A,\penalty300 B,\penalty300 C,\penalty300 D)\) we append the fifth letter \(E\) to any two of the four letters in it,
\[\begin{gathered}(A,B,CE,DE),\quad (A,BE,C,DE),\quad (A,BE,CE,D),\\ (AE,B,C,DE),\quad (AE,B,CE,D),\quad (AE,BE,C,D)\end{gathered},\]
must be equal. For they are the cross-ratios in which the six straight lines \(AB\), \(AC\), \(AD\), \(BC\), \(BD\), \(CD\) are cut in turn by the four straight lines \(AE\), \(BE\), \(CE\), \(DE\) that meet at \(E\).

\SecKey{1.2-s191}§ 191. Let \(A\), \(B\), \(C\), \(D\), \(E\) again be any five points in a plane, and let the points at which the straight line \(AB\) is cut by the straight lines \(DE\), \(EC\), \(CD\) be \(C'\), \(D'\), \(E'\), respectively. Then \(A\), \(B\), \(C'\), \(D'\), \(E'\) are five points lying in a straight line, and by \Go{en-1.2-s185}{§ 185} we have
\[(A,B,C',D')(A,B,D',E')=(A,B,C',E')\]
or, using the notation explained in the preceding section,
\[(A,B,DE,CE)(A,B,CE,CD)=(A,B,DE,CD).\]

In the first of these three cross-ratios the appended letter is \(E\), in the second \(C\), and in the third \(D\). Now by what we just proved, the value of a cross-ratio expressed in this way stays the same however the point named by the appended letter is moved. Thus we will also have
\[(AE,B,DE,C)(A,BC,E,CD)=(A,B,DE,CD)\]
a relation that can be expressed still more simply as follows.

Join each of the five points \(A\), \(B\), \(C\), \(D\), \(E\) in order to the next by a straight line, and the last to the first. This gives a system of five independent straight lines in a plane
\[CD,\quad DE,\quad EA,\quad AB,\quad BC\]
which we will call
\[a,\quad b,\quad c,\quad d,\quad e.\]
\NFolio{MB1}{230}The four points of the cross-ratio \((AE,\penalty300 B,\penalty300 DE,\penalty300 C)\) are then those at which the straight line \(BC\) is cut, in order, by the straight lines \(AE\), \(AB\), \(DE\), \(CD\), that is, \(e\) by \(c\), \(d\), \(b\), \(a\). So let this cross-ratio be written for short as
\[{}^{e}(c,d,b,a)\]
with the line \(e\) containing its four points written at the upper left outside the parentheses and the four points themselves replaced by the four lines \(c\), \(d\), \(b\), \(a\) that cut the line \(e\) at these points.

In the same way, \((A,\penalty300 BC,\penalty300 E,\penalty300 CD)\) is the cross-ratio in which \(AE\) is cut by \(AB\), \(BC\), \(DE\) and \(CD\), that is, \(c\) by \(d\), \(e\), \(b\) and \(a\), and it can conveniently be expressed as \({}^{c}(d,\penalty300 e,\penalty300 b,\penalty300 a)\). Finally, we can express \((A,\penalty300 B,\penalty300 DE,\penalty300 CD)\) as \({}^{d}(c,\penalty300 e,\penalty300 b,\penalty300 a)\).

If we now substitute these forms of notation in the equation above, we get
\[{}^{e}(c,d,b,a)\cdot {}^{c}(d,e,b,a)={}^{d}(c,e,b,a)\]
This formula shows how, in a system of five straight lines \((a,\penalty300 b,\penalty300 c,\penalty300 d,\penalty300 e)\) in a plane, we can find the cross-ratio in which each of the other three lines, say \(d\), is cut by the remaining four \((c,\penalty300 e,\penalty300 b,\penalty300 a)\), from the two cross-ratios in which any two of the lines (\(e\) and \(c\)) are cut by the four remaining lines in each case (\(c\), \(d\), \(b\), \(a\) and \(d\), \(e\), \(b\), \(a\)).

The results about permuting the four elements plainly apply in full to these forms of cross-ratio too. Thus we can also write (\Go{en-1.2-s184}{§ 184}, I)
\[{}^{e}(a,b,d,c)\cdot {}^{c}(a,b,e,d)={}^{d}(a,b,e,c)\]
and, replacing these cross-ratios with their reciprocals (ibid., II),
\[{}^{e}(a,b,c,d)\cdot {}^{c}(a,b,d,e)={}^{d}(a,b,c,e)\]
or
\[{}^{c}(a,b,d,e)\cdot {}^{d}(a,b,e,c)\cdot {}^{e}(a,b,c,d)=1\]
The only difference in appearance between these formulas and those in \Go{en-1.2-s185}{§ 185} is that the capital letters there are replaced here by the corresponding lowercase letters, and that in every arrangement the one letter missing from the five \(a\), \(b\), \(c\), \(d\), \(e\) is appended at the upper left.

\NFolio{MB1}{231}To illustrate with an example the theorem that from the cross-ratios in any two of the five straight lines we can find the cross-ratios in each of the other three, suppose we are given
\[{}^{a}(b,c,d,e)=p,\quad {}^{b}(a,c,d,e)=q\]
and wish to find
\[{}^{e}(d,b,c,a)=x.\]

By what precedes, we have
\[{}^{a}(c,d,b,e)\cdot {}^{b}(c,d,e,a)={}^{e}(c,d,b,a).\]
Then by \Go{en-1.2-s184}{§ 184},
\[\begin{gathered}{}^{a}(c,d,b,e)=\frac{p-1}{p},\quad {}^{b}(c,d,e,a)=\frac{q}{q-1},\\ {}^{e}(c,d,b,a)=\frac{1}{1-x};\end{gathered}\]
and therefore
\[\frac{p-1}{p}\cdot \frac{q}{q-1}=\frac{1}{1-x}\]
hence
\[x=\frac{p-q}{(p-1)q}.\]

\SecKey{1.2-s192}§ 192. \Sp{Theorem}. \emph{In a system of \(n\) straight lines in a plane, if any \(2n-8\) independent cross-ratios formed along these lines by their mutual intersections are given, all the other cross-ratios can be found from them.}

\Sp{Proof}. Let the \(n\) lines of the system be called \(a\), \(b\), \(c\), \(d\), \(\ldots\), and assume at first that we know all the cross-ratios formed in \(a\) and \(b\) by the intersection of these lines with one another and by their intersections with each of the others. By the preceding section, from these we can derive all the cross-ratios in a third line of the system, say \(c\), formed by its intersections with \(a\) and \(b\) and with a fourth and a fifth line, that is, with any two other lines of the system. And from these, by \Go{en-1.2-s186}{§ 186}, we can derive all the remaining cross-ratios in \(c\), and in the same way the cross-ratios in each of the remaining lines.

Now in a system of \(n\) lines, \(n-1\) points of intersection lie in each of them, so that by \Go{en-1.2-s187}{§ 187} any \((n-1)-3\) independent cross-ratios in such a line determine all the cross-ratios in it. Thus all the cross-ratios in \NFolio{MB1}{232}our system, including the \(2n-8\) given ones and the \((2n-7)\)th that we are looking for, can be expressed as functions of \(n-4\) independent cross-ratios in \(a\) and \(n-4\) in \(b\). Eliminating these last \(2(n-4)\) gives the desired equation between the first \(2n-7\).

\Sp{Addition}. This proof also establishes the theorem analogous to that in \Go{en-1.2-s156}{§ 156}:

\emph{In a system of straight lines in a plane, the cross-ratios in two of the lines determine those in all the others.}

\ShortRule
\Head{\HeadMark{1.2-h1043}{Cross-Ratios in a System of Planes}Cross-Ratios in a System of Planes.}
\SecKey{1.2-s193}§ 193. Imagine a system of \(n\) planes called \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\). Each of these planes, say \(\alpha\), is cut by the \(n-1\) other planes \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) in \(n-1\) straight lines \(\alpha\beta\), \(\alpha\gamma\), \(\alpha\delta\), \(\ldots\), if we denote the intersection of two planes by writing the letters chosen for them together. But each of these straight lines, say \(\alpha\beta\), contains a system of \(n-2\) points, since the remaining \(n-2\) planes \(\gamma\), \(\delta\), \(\ldots\) cut it at as many points, which we can similarly denote by \(\alpha\beta\gamma\), \(\alpha\beta\delta\), \(\ldots\). We can also view these \(n-2\) points of a straight line \(\alpha\beta\) as the intersections of \(\alpha\beta\) with the other \(n-2\) straight lines \(\beta\gamma\), \(\beta\delta\), \(\ldots\) of the other plane \(\beta\) of the two whose common intersection is \(\alpha\beta\).

Any four of these \(n-2\) points lying in a straight line, taken in a certain order, determine the value of a cross-ratio. Thus \(n\) must be at least 6 if we are to speak of cross-ratios in a system of planes. The relations between all the cross-ratios formed in this way, however, can already be derived, without any new means, from the relations found for a system of straight lines in a plane, and we can establish the following general theorem at once.

\SecKey{1.2-s194}§ 194. \Sp{Theorem}. \emph{In a system of \(n\) planes, consider the cross-ratios formed on the intersection of each pair of planes by its intersections with the other planes. If any \(3n-15\) independent cross-ratios of this kind are given, all the other cross-ratios can be found from them.}

\NFolio{MB1}{233}\Sp{Proof}. Call the \(n\) planes \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) again. First, consider the three planes \(\alpha\), \(\beta\), \(\gamma\). Their mutual intersections are the three straight lines \(\alpha\beta\), \(\alpha\gamma\), \(\beta\gamma\) with the common point \(\alpha\beta\gamma\). Now by \Go{en-1.2-s192}{§ 192}, from the cross-ratios in \(\alpha\beta\) and \(\alpha\gamma\), two lines of the plane \(\alpha\), we can find the cross-ratios in all the other \(n-3\) lines of this plane, and so also the cross-ratios in \(\alpha\delta\). In the same way, from the cross-ratios in \(\alpha\beta\) and \(\beta\gamma\), we can derive the cross-ratios in the line \(\beta\delta\), which likewise belongs to the plane \(\beta\). Further, from the cross-ratios in \(\alpha\delta\) and \(\beta\delta\), two lines of the plane \(\delta\), we get the cross-ratios of the line \(\delta\varepsilon\) in the same plane. In the same way we get the cross-ratios of every other line that lies in none of the three planes \(\alpha\), \(\beta\), \(\gamma\). Thus every cross-ratio in the system must be expressible as a function of the cross-ratios in the three lines \(\alpha\beta\), \(\alpha\gamma\), \(\beta\gamma\). But obviously the cross-ratios in each of these three lines are quite independent of those in the other two. Further, each of these lines contains \(n-2\) points, and hence by \Go{en-1.2-s187}{§ 187} \(n-5\) independent cross-ratios. Thus the three lines together contain \(3n-15\) such ratios, on which every other cross-ratio of the system must depend. But once these relations have been put into equations, all the other cross-ratios can also be found from any \(3n-15\) other independent cross-ratios of the system, just as in \Go{en-1.2-s187}{§ 187} and \Go{en-1.2-s192}{§ 192}.

\Sp{Addition}. Since each line of the system contains \(n-5\) independent cross-ratios, any three of them, whether they intersect at a point as \(\alpha\beta\), \(\alpha\gamma\), \(\beta\gamma\) did above or do not intersect at all, together contain \(3n-15\) independent cross-ratios. We conclude, by analogy with \Go{en-1.2-s159}{§ 159}:

\emph{In a system of planes, the cross-ratios on all the other lines of intersection can be found from the cross-ratios on any three lines of intersection of the planes that do not lie in the same plane.}

\SecKey{1.2-s195}§ 195. The previous section shows how we can use the formula established in \Go{en-1.2-s191}{§ 191} for a system of straight lines in a plane to find all the relations between cross-ratios that arise in a system of planes as well. But for this purpose we can give that \NFolio{MB1}{234}formula a still more convenient form, one that makes it easier to follow the calculation.

Let \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), \(\zeta\) be any six planes. Denote the intersections of the plane \(\zeta\) with the other five by \(\alpha\zeta\), \(\beta\zeta\), \(\gamma\zeta\), \(\delta\zeta\), \(\varepsilon\zeta\) as before. Since these five intersections are five straight lines lying in a plane, we have (\Go{en-1.2-s191}{§ 191}), calling them \(a\), \(b\), \(c\), \(d\), \(e\), respectively, for brevity,
\[{}^{e}(a,b,c,d)\cdot {}^{c}(a,b,d,e)={}^{d}(a,b,c,e).\]

Now the first of these three cross-ratios, \({}^{e}(a,\penalty300 b,\penalty300 c,\penalty300 d)\), comprises the four points of the straight line \(e\) or \(\varepsilon\zeta\) at which it is cut by the four straight lines \(a\), \(b\), \(c\), \(d\) or \(\alpha\zeta\), \(\beta\zeta\), \(\gamma\zeta\), \(\delta\zeta\), and thus also by the four planes \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) that contain these lines. Using analogous notation, we can therefore express that cross-ratio as
\[{}^{\varepsilon\zeta}(\alpha,\beta,\gamma,\delta).\]
Likewise \({}^{c}(a,\penalty300 b,\penalty300 d,\penalty300 e)\) consists of the four points at which the straight line \(\gamma\zeta\) is cut by the planes \(\alpha\), \(\beta\), \(\delta\), \(\varepsilon\). Let it therefore be expressed by \({}^{\gamma\zeta}(\alpha,\penalty300 \beta,\penalty300 \delta,\penalty300 \varepsilon)\), and \({}^{d}(a,\penalty300 b,\penalty300 c,\penalty300 e)\) similarly by \({}^{\delta\zeta}(\alpha,\penalty300 \beta,\penalty300 \gamma,\penalty300 \varepsilon)\).

If we substitute these expressions in the formula above, it becomes
\[{}^{\varepsilon\zeta}(\alpha,\beta,\gamma,\delta)\cdot {}^{\gamma\zeta}(\alpha,\beta,\delta,\varepsilon)={}^{\delta\zeta}(\alpha,\beta,\gamma,\varepsilon)\]
a formula identical in substance to the one in \Go{en-1.2-s191}{§ 191}. The only difference in appearance is that a new letter \(\zeta\) has been appended to the letter at the upper left in each case.

\SecKey{1.2-s196}§ 196. \Sp{Additions}. \emph{a}) Just as four straight lines lying in a plane and intersecting at a point cut every other straight line in the plane in the same cross-ratio (\Go{en-1.2-s189}{§ 189}), so the following theorem holds for four planes in space:

\emph{Four planes intersecting in one and the same straight line divide every other straight line in one and the same cross-ratio.}

For call the four planes \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), and their common line of intersection \(e\). Let these planes cut two arbitrarily drawn straight lines \(f\) and \(f'\), one, \(f\), at \(A\), \(B\), \(C\), \(D\), and the other, \(f'\), at \(A'\), \(B'\), \(C'\), \(D'\), respectively. The fact that
\[(A,B,C,D)=(A',B',C',D')\]
\NFolio{MB1}{235}follows immediately from \Go{en-1.2-s189}{§ 189} in the case where \(f\) and \(f'\) lie in a plane. For then the four straight lines \(AA'\), \(BB'\), \(CC'\), \(DD'\) meet at one point, the intersection of this plane with the straight line \(e\).

But if \(f\) and \(f'\) do not lie in a plane, draw an arbitrary plane through each of them. Let the intersection of these two planes be called \(f''\) and let it be cut by the planes \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) at the points \(A''\), \(B''\), \(C''\), \(D''\). Then by the preceding case, since \(f''\) lies in a plane with \(f\),
\[(A'',B'',\ldots)=(A,B,\ldots)\]
and since \(f''\) lies in a plane with \(f'\),
\[(A'',B'',\ldots)=(A',B',\ldots)\]
so again
\[(A,B,\ldots)=(A',B',\ldots).\]

\emph{b}) Suppose two planes replace two of the four points in the expression for a cross-ratio, and by these planes we mean the points at which they are cut by the straight line joining the other two points in the expression. Then by the theorem just proved we can show, much as in \Go{en-1.2-s190}{§ 190}, that if \(A\), \(\ldots\), \(F\) are any six points in space and we append the pair of letters \(EF\) to two of the four letters in the form \((A,\penalty300 B,\penalty300 C,\penalty300 D)\), all six cross-ratios formed in this way,
\[\begin{gathered}(A,B,CEF,DEF),\quad (A,BEF,C,DEF),\\ (A,BEF,CEF,D),\end{gathered}\]
etc., have equal values. For they are the cross-ratios in which each of the six straight lines \(AB\), \(AC\), \(AD\), \(\ldots\) in turn is divided by the four planes \(AEF\), \(BEF\), \(CEF\), \(DEF\), whose common intersection is \(EF\).

\SecKey{1.2-s197}§ 197. Let us show in a simple example how to apply the formula given in \Go{en-1.2-s195}{§ 195} to problems that can be posed by the theorem of \Go{en-1.2-s194}{§ 194}.

\Sp{Problem}. For six planes \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), \(\zeta\), the intersection of any two is cut by the other four at four points. A cross-ratio is thus formed on the intersection of any two planes. Let the cross-ratios on the intersections \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\),
\[{}^{\beta\gamma}(\alpha,\delta,\varepsilon,\zeta)=p,\quad {}^{\alpha\gamma}(\beta,\delta,\varepsilon,\zeta)=q,\quad {}^{\alpha\beta}(\gamma,\delta,\varepsilon,\zeta)=r\]
\NFolio{MB1}{236}be given. Find the cross-ratio on the intersection \(\varepsilon\zeta\),
\[{}^{\varepsilon\zeta}(\alpha,\beta,\gamma,\delta)=x.\]

\Sp{Solution}. Each of the six planes contains five intersections and thus a system of five straight lines, in which by \Go{en-1.2-s191}{§ 191} we can find the cross-ratio in each of the remaining three lines from the cross-ratios in two of them.

So in the plane \(\gamma\), find the cross-ratio of the straight line \(\gamma\varepsilon\) from the given cross-ratios of the straight lines \(\alpha\gamma\) and \(\beta\gamma\). Likewise in the plane \(\beta\), find that of \(\beta\varepsilon\) from the cross-ratios of \(\alpha\beta\) and \(\beta\gamma\). We then know two cross-ratios in the plane \(\varepsilon\), those of the straight lines \(\gamma\varepsilon\) and \(\beta\varepsilon\). From these we can find, in the same way, the required cross-ratio of the straight line \(\varepsilon\zeta\), which lies in the same plane.

The calculation itself is as follows. By \Go{en-1.2-s195}{§ 195} we have
\[\EqKey{en-eq-1063-1}{}^{\beta\gamma}(\delta,\zeta,\alpha,\varepsilon)\cdot {}^{\alpha\gamma}(\delta,\zeta,\varepsilon,\beta)={}^{\gamma\varepsilon}(\delta,\zeta,\alpha,\beta)\tag*{1)}\]
\[\EqKey{en-eq-1063-2}{}^{\beta\gamma}(\delta,\zeta,\alpha,\varepsilon)\cdot {}^{\alpha\beta}(\delta,\zeta,\varepsilon,\gamma)={}^{\beta\varepsilon}(\delta,\zeta,\alpha,\gamma)\tag*{2)}\]
\[\EqKey{en-eq-1063-3}{}^{\gamma\varepsilon}(\alpha,\delta,\beta,\zeta)\cdot {}^{\beta\varepsilon}(\alpha,\delta,\zeta,\gamma)={}^{\varepsilon\zeta}(\alpha,\delta,\beta,\gamma).\tag*{3)}\]
If we also set
\[{}^{\gamma\varepsilon}(\delta,\zeta,\alpha,\beta)=m,\quad {}^{\beta\varepsilon}(\delta,\zeta,\alpha,\gamma)=n\]
we get by \Go{en-1.2-s184}{§ 184}
\[\begin{aligned}{}^{\beta\gamma}(\delta,\zeta,\alpha,\varepsilon)&=1-p,\quad &{}^{\gamma\varepsilon}(\alpha,\delta,\beta,\zeta)&=1-m,\\ {}^{\alpha\gamma}(\delta,\zeta,\varepsilon,\beta)&=\frac{1}{1-q},\quad &{}^{\beta\varepsilon}(\alpha,\delta,\zeta,\gamma)&=\frac{1}{1-n},\\ {}^{\alpha\beta}(\delta,\zeta,\varepsilon,\gamma)&=\frac{1}{1-r},\quad &{}^{\varepsilon\zeta}(\alpha,\delta,\beta,\gamma)&=1-\frac{1}{x}.\end{aligned}\]
This makes equations \Go{en-eq-1063-1}{1)}, \Go{en-eq-1063-2}{2)}, \Go{en-eq-1063-3}{3)} into
\[\frac{1-p}{1-q}=m,\quad \frac{1-p}{1-r}=n,\quad \frac{1-m}{1-n}=1-\frac{1}{x}\]
and hence, on eliminating \(m\) and \(n\),
\[x=\frac{1-q}{1-p}\cdot \frac{p-r}{q-r}.\]

\ShortRule
\NFolio{MB1}{237}\Head{\HeadMark{1.2-h1065}{Chapter Six. Geometric Nets. I. The Net in a Plane}Chapter Six.\NL Geometric Nets.\NL I. The Net in a Plane.}
\SecKey{1.2-s198}§ 198. Let \(A\), \(B\), \(C\), \(D\) (\Go{en-fig-MB1_237.43}{Fig. 43}) be any four points in a plane, no three of them in a straight line. Taking \(A\), \(B\), \(C\) as the three fundamental points of the plane, set
\[D\equiv aA+bB+cC\]
or more symmetrically, on setting
\[a+b+c=-d,\]
we have (\Go{en-1.1-s24}{§ 24}, \emph{c})
\[aA+bB+cC+dD=0.\tag*{I)}\]

\Figs{\OneFig{MB1_237.43}{43}}
Join the four points pairwise by straight lines and call \(A'\) the intersection of the straight lines \(BC\) and \(AD\), \(B'\) the intersection of \(CA\) and \(BD\), and \(C'\) the intersection of \(AB\) and \(CD\). Or, as we will write this for brevity from now on, let
\[BC\cdot AD\equiv A',\quad CA\cdot BD\equiv B',\quad AB\cdot CD\equiv C'.\]

\NFolio{MB1}{238}Then by \Go{en-1.1-s24}{§ 24}, \emph{d}, we have
\[\left\{\begin{aligned} bB+cC&=-aA-dD=a'A',\\ cC+aA&=-bB-dD=b'B',\\ aA+bB&=-cC-dD=c'C', \end{aligned}\right.\tag*{II)}\]
where
\[a'=b+c,\quad b'=c+a,\quad c'=a+b.\]

Draw the further straight lines \(B'C'\), \(C'A'\), \(A'B'\) and set
\[B'C'\cdot AD\equiv A'',\quad C'A'\cdot BD\equiv B'',\quad A'B'\cdot CD\equiv C''.\]
We get the expressions for these new points of intersection by adding equations II) in pairs and taking into account that
\[aA+bB+cC=-dD.\]
This gives
\[\left\{\begin{aligned} 2aA+bB+cC&=aA-dD=b'B'+c'C'=(a-d)A''\\ aA+2bB+cC&=bB-dD=c'C'+a'A'=(b-d)B''\\ aA+bB+2cC&=cC-dD=a'A'+b'B'=(c-d)C''. \end{aligned}\right.\tag*{III)}\]

Finally, let
\[BC\cdot B'C'\equiv F,\quad CA\cdot C'A'\equiv G,\quad AB\cdot A'B'\equiv H\]
Then subtracting equations II) in pairs from one another gives
\[\left\{\begin{aligned} bB-cC&=c'C'-b'B'=(b-c)F,\\ cC-aA&=a'A'-c'C'=(c-a)G,\\ aA-bB&=b'B'-a'A'=(a-b)H. \end{aligned}\right.\tag*{IV)}\]

From this we deduce the following remarkable properties of our construction.

1) By II) we have the ratios
\[\begin{aligned} BA':A'C&=c:b,\\ CB':B'A&=a:c,\\ AC':C'B&=b:a, \end{aligned}\]
hence
\[\frac{BA'}{A'C}\cdot\frac{CB'}{B'A}\cdot\frac{AC'}{C'B}=1\]
that is:

\emph{If the three vertices of a triangle are joined by straight lines to a fourth point in the plane of the triangle, then the product of the three ratios in which these lines cut the sides of the triangle is equal to positive unity.}

\NFolio{MB1}{239}2) From the first equation in II) it follows that
\[cC-a'A'\equiv B,\quad a'A'+aA\equiv D\]
and hence
\[\begin{aligned} CB:BA'&=-a':c,\\ A'D:DA&=a:a'. \end{aligned}\]
But we also had
\[AB':B'C=c:a\]
and therefore
\[\frac{CB}{BA'}\cdot\frac{A'D}{DA}\cdot\frac{AB'}{B'C}=-1\]
a relation easily remembered if we state it as follows:

\emph{The product of the three ratios in which the three sides of a triangle (\(ACA'\)) are cut by a fourth straight line (\(BDB'\)), cutting \(CA'\) at \(B\), \(A'A\) at \(D\) and \(AC\) at \(B'\), is equal to negative unity.}

3) By II) we have
\[A'\equiv aA+dD\]
and by III)
\[A''\equiv aA-dD\]
hence
\[\frac{AA'}{A'D}:\frac{AA''}{A''D}=\frac{d}{a}:\frac{-d}{a}=-1\]
or
\[(A,D,A',A'')=-1.\]

In the same way the cross-ratios
\[\begin{array}{lll} &(B,D,B',B''),&(C,D,C',C''),\\ (B,C,A',F),&(C,A,B',G),&(A,B,C',H),\\ (B',C',A'',F),&(C',A',B'',G),&(A',B',C'',H) \end{array}\]
are also found to equal negative unity. Thus:

\emph{Join any four points in a plane pairwise by straight lines, and then join the three intersections thus formed by further straight lines. This gives a system of nine lines, each containing four intersections. Take any four such points on one line. The cross-ratio in which the part of the line between either of the two outer points and the farther of the two inner points is divided at the other two points is equal to negative unity.}

This equality of the cross-ratios can also be shown easily from \Go{en-1.2-s188}{§ 188} alone. Since \(AC\), \(DB\), \(A''F\) \NFolio{MB1}{240}intersect at one point, \(B'\), we have
\[(A,D,A',A'')=(C,B,A',F)\]
and likewise, since \(AB\), \(DC\), \(A''F\) intersect at one point, \(C'\),
\[(A,D,A',A'')=(B,C,A',F)\]
hence
\[(B,C,A',F)=(C,B,A',F).\]

Now by \Go{en-1.2-s184}{§ 184}, one of these two equal cross-ratios is also the reciprocal of the other, and so each \(=\pm 1\). But since a cross-ratio cannot be \(=+1\) unless two of its four points coincide or are at infinity (\Go{en-1.2-s182}{§ 182}), only negative unity is possible, and hence
\[(A,D,A',A'')=(B,C,A',F)=-1.\]

Then
\[(B,C,A',F)=(C',B',A'',F)\]
because \(BC'\), \(CB'\), \(A'A''\) meet at \(A\). In the same way it is further proved that
\[(B,D,B',B'')=(C,A,B',G)=(A',C',B'',G)=-1\]
and so on.

Notice here that a cross-ratio equal to negative unity agrees exactly with what is called harmonic division. Three quantities are in continued harmonic proportion when their reciprocals are in continued arithmetic proportion, or, equivalently, when the difference between the first and second quantities stands to the difference between the second and third as the first quantity stands to the third. Thus if \(A\), \(B\), \(C\), \(D\) are four points of a straight line, the three segments \(AB\), \(AC\), \(AD\) form a harmonic proportion if
\[AC-AB:AD-AC=AB:AD\]
that is,
\[BC:CD=AB:AD.\]
So a line \(AD\) is said to be divided harmonically when it is divided into three parts \(AB\), \(BC\), \(CD\) in such a way that the middle part stands to one of the two outer parts as the other outer part stands to the whole line. But this proportion gives
\[\frac{BC}{CD}:\frac{BA}{AD}=-1\]
that is,
\[(B,D,C,A)=-1.\]

\Sp{Carnot} says instead in his \emph{Géométrie de position} that the line \(BD\) is divided at \(C\) and \(A\) into proportional segments.

Moreover, it is clear from \Go{en-1.2-s184}{§ 184} that if
\[(B,D,C,A)=-1\]
then also
\[\begin{aligned} (B,D,A,C)&=(D,B,A,C)=(D,B,C,A)=(C,A,B,D)\\ &=(C,A,D,B)=(A,C,B,D)=(A,C,D,B)=-1 \end{aligned}.\]

\NFolio{MB1}{241}4) Adding the three equations IV) gives
\[(b-c)F+(c-a)G+(a-b)H=0\]
hence \(F\), \(G\) and \(H\) lie in a straight line. Thus:

\emph{If we inscribe a second triangle (\(A'B'C'\)) in a triangle (\(ABC\)) so that the three straight lines joining the opposite vertices meet at a single point (\(D\)), then the three points (\(F\), \(G\), \(H\)) where the opposite sides intersect lie in a single straight line.}

5) Subtracting equations III) in pairs from one another and taking equations IV) into account gives
\[\begin{aligned} (b-d)B''-(c-d)C''&=(b-c)F,\\ (c-d)C''-(a-d)A''&=(c-a)G,\\ (a-d)A''-(b-d)B''&=(a-b)H. \end{aligned}\]

Thus \(B''\) and \(C''\) also lie in a straight line with \(F\), \(C''\) and \(A''\) with \(G\), and \(A''\) and \(B''\) with \(H\). This gives the following theorem:

\emph{Let a second triangle \(A'B'C'\) be inscribed in a triangle \(ABC\), and a third \(A''B''C''\) in the second, so that the vertices with the same letter always lie on one straight line with a fourth point \(D\), that is, \(A\), \(A'\), \(A''\) with \(D\); \(B\), \(B'\), \(B''\) with \(D\); and \(C\), \(C'\), \(C''\) with \(D\). Then the sides of the three triangles that have the same letters in turn meet at a point, namely \(BC\), \(B'C'\), \(B''C''\) at \(F\); \(CA\), \(C'A'\), \(C''A''\) at \(G\); and \(AB\), \(A'B'\), \(A''B''\) at \(H\). And these three points \(F\), \(G\), \(H\) lie in a straight line.}

\SecKey{1.2-s199}§ 199. \Sp{Additions}. \emph{a}) The relation found in 2), to which the formulas found in \Go{en-1.2-s157}{§ 157}, 1 and those used to prove the theorem of \Go{en-1.2-s188}{§ 188} already amount, can be derived still more symmetrically from the general expressions in \Go{en-1.1-s39}{§ 39} for the intersections of a straight line with the sides of the fundamental triangle \(ABC\). For if these intersections are \(I\), \(K\), \(L\), then by \Go{en-1.1-s39}{§ 39}
\[I\equiv\gamma B-\beta C,\quad K\equiv\alpha C-\gamma A,\quad L\equiv\beta A-\alpha B\]
and hence as before
\[\EqKey{en-eq-1091-1}\frac{BI}{IC}\cdot\frac{CK}{KA}\cdot\frac{AL}{LB}=\left(-\frac{\beta}{\gamma}\right)\left(-\frac{\gamma}{\alpha}\right)\left(-\frac{\alpha}{\beta}\right)=-1.\tag*{1)}\]

\emph{b}) If the sides of triangle \(ABC\) are cut at \(M\), \(N\), \(O\) by a second straight line, then in the same way
\[\EqKey{en-eq-1092-2}\frac{BM}{MC}\cdot\frac{CN}{NA}\cdot\frac{AO}{OB}=-1.\tag*{2)}\]

\NFolio{MB1}{242}Now divide \Go{en-eq-1091-1}{1)} by \Go{en-eq-1092-2}{2)} to get
\[(B,C,I,M)(C,A,K,N)(A,B,L,O)=1\]
or, if we denote the straight lines \(IKL\) and \(MNO\) by \(a\) and \(b\) (\Go{en-1.2-s190}{§ 190}),
\[(B,C,a,b)(C,A,a,b)(A,B,a,b)=1\tag*{3)}\]
and if we call the sides of the triangle \(BC\), \(CA\), \(AB\) respectively \(c\), \(d\), \(e\) (\Go{en-1.2-s191}{§ 191}),
\[{}^{c}(e,d,a,b)\cdot {}^{d}(c,e,a,b)\cdot {}^{e}(d,c,a,b)=1\]
As we see at once, this formula is identical to the one found in \Go{en-1.2-s191}{§ 191} in a less simple way. In form 3) it expresses the following theorem:

\emph{The product of the three cross-ratios in which the sides of a triangle (\(ABC\)) are cut by two other straight lines (\(a\), \(b\)) is equal to positive unity.}

c) This property and the one in 2) above hold not only for the triangle but can be extended to any polygon. Given a polygon and a straight line in a plane, divide the polygon into triangles by diagonals from one point. Then mark the points at which the sides of these triangles (or their extensions) are cut by the straight line and form an equation like \Go{en-eq-1091-1}{1)} for each triangle. When we multiply these equations together, the ratios in which the diagonals are cut cancel one another, and we get the theorem:

\emph{The product of the ratios in which all the sides of a plane polygon are cut by a straight line is equal to unity, positive or negative according as the number of sides of the polygon is even or odd.}

Form the same equation for a second straight line cutting the polygon and divide the previous equation by this one. The result is:

\emph{The product of the cross-ratios in which all the sides of a plane polygon are cut by two straight lines is equal to positive unity.}

\emph{Finally, if the polygon does not lie in a plane, the same two theorems hold when its sides are cut by one or two planes in place of straight lines.}

The proof is quite similar to the one above. I hardly need add that, in all these ratios, no vertex of the polygon is to be taken as the common starting \NFolio{MB1}{243}or final point of the two sides that meet there. It must always be taken as the starting point of one and the final point of the other (\Go{en-1.2-s181}{§ 181}).

\SecKey{1.2-s200}§ 200. To construct the figure considered in \Go{en-1.2-s198}{§ 198}, we joined four points \(A\), \(B\), \(C\), \(D\) lying in a plane by straight lines and then joined the three resulting points of intersection \(A'\), \(B'\), \(C'\) by further straight lines. This gave us six new intersections \(A''\), \(B''\), \(C''\), \(F\), \(G\), \(H\), which in turn can be joined to one another and to the first seven points by straight lines\Fn{These will be the following sixteen lines.
\[\begin{gathered} AF,\ BA'',\ CA'',\ DF,\ B''C''F\\ AB'',\ BG,\ CB'',\ DG,\ C''A''G\\ AC'',\ BC'',\ CH,\ DH,\ A''B''H\text{ and }FGH. \end{gathered}\]
\NPar If we examine the points at which these lines intersect one another and the lines drawn earlier, we will discover a host of remarkable relations once again. It will also happen several times, as before, that three of these lines meet at a point and that three or more points of intersection lie in a straight line. Thus on \(BC\) lie the points
\[DG\cdot AC''\equiv bB+2cC,\quad DH\cdot AB''\equiv 2bB+cC\]
on \(B'C'\) the points
\[\begin{aligned} DG\cdot AB''&\equiv 3aA+2bB+cC,&\quad DH\cdot AC''&\equiv 3aA+bB+2cC,\\ BG\cdot CB''&\equiv aA+2bB-cC,&\quad CH\cdot BC''&\equiv aA-bB+2cC; \end{aligned}\]
and on \(AD\) the points
\[BC''\cdot CB''\equiv aA+2bB+2cC,\quad CH\cdot BG\equiv -aA+bB+cC.\]
\NPar The points that fall similarly on the straight lines \(CA\), \(C'A'\), \(BD\) and \(AB\), \(A'B'\), \(CD\) follow from these by simply interchanging the letters. \NPar We can easily check that the expressions given are correct by using formulas I) to IV) from \Go{en-1.2-s198}{§ 198}. For example, we find the expression
\[\begin{aligned} 3aA+2bB+cC&=2(aA+bB)+(aA+cC)=2(a+b)C'+(a+c)B'\\ &=2(aA+bB+cC)+(aA-cC)=-2dD+(a-c)G\\ &=2aA+(aA+2bB+cC)=2aA+(b-d)B''. \end{aligned}\]
\NPar Thus this expression belongs to a point lying on all three straight lines \(B'C'\), \(DG\) and \(AB''\).}. And in this way we can continue without end to join points of intersection that arise from earlier joins.

We will call the system of lines that forms in this way, gradually, from the four points \(A\), \(B\), \(C\), \(D\) arbitrarily chosen in a plane \Sp{a net in a plane}, the lines themselves and their mutual points of intersection \Sp{the lines} \NFolio{MB1}{244}\Sp{and points of the net}, and the four points \(A\), \(\ldots\), \(D\) from which the construction starts \Sp{the four principal points of the net}.

It would be very tiring, and of no considerable use, to go into the details of the continued construction of the net as we did for its first lines in \Go{en-1.2-s198}{§ 198}. Instead, in the next sections we will develop several general properties of the net. They are remarkable enough in themselves, but they are especially important for the fifth relationship still to be presented.

\SecKey{1.2-s201}§ 201. \Sp{Theorem}. If \(A\), \(B\), \(C\) and \(D\equiv aA+bB+cC\) are the four principal points of a net in a plane, then every other point \(P\) of the net can be represented by an expression of the form
\[\varphi aA+\chi bB+\psi cC\]
where \(\varphi\), \(\chi\), \(\psi\) are rational numbers, including zero, that depend only on how we join points to get to \(P\) from the principal points, regardless of the relative positions of those principal points.

\Sp{Proof}. Each new point \(P\) added to the net is the intersection of two straight lines \(IK\) and \(LM\) whose points \(I\), \(K\), \(L\), \(M\) are already points of the net. Suppose now the expressions for these four points are of the kind specified in the theorem, and hence set
\[\EqKey{en-eq-1105-1}\left\{\begin{aligned} iI&=\iota'aA+\iota''bB+\iota'''cC,\\ kK&=\varkappa'aA+\varkappa''bB+\varkappa'''cC,\\ lL&=\lambda'aA+\lambda''bB+\lambda'''cC,\\ mM&=\mu'aA+\mu''bB+\mu'''cC, \end{aligned}\right.\tag*{1)}\]
where \(\iota'\), \(\iota''\), \(\iota'''\), \(\varkappa'\), etc., are rational numbers. Eliminate \(A\), \(B\), \(C\) from these four equations. The coefficients \(a\), \(b\), \(c\) associated with them respectively disappear too, and we get an equation of the form
\[\EqKey{en-eq-1105-2}\iota iI+\varkappa kK+\lambda lL+\mu mM=0\tag*{2)}\]
where \(\iota\), \(\varkappa\), \(\lambda\), \(\mu\) stand for coefficients that can be found from \(\iota'\), \(\iota''\), \(\iota'''\), \(\varkappa'\), \(\ldots\) by solving linear equations. But from this last equation it follows that
\[\iota iI+\varkappa kK\equiv\lambda lL+\mu mM\equiv P\]
and hence, substituting for \(iI\) and \(kK\) (or \(lL\) and \(mM\)) their values above and setting \NFolio{MB1}{245}\[\iota\iota'+\varkappa\varkappa'=\varphi,\quad \iota\iota''+\varkappa\varkappa''=\chi,\quad \iota\iota'''+\varkappa\varkappa'''=\psi,\]
we have
\[P\equiv\varphi aA+\chi bB+\psi cC.\]
Now if \(\iota'\), \(\iota''\), \(\iota'''\), \(\varkappa'\), \(\ldots\) are rational numbers, as we supposed, then so are \(\iota\) and \(\varkappa\), and thus also \(\varphi\), \(\chi\), \(\psi\).

But the four principal points \(A\), \(B\), \(C\), \(D\) can themselves be represented by expressions of the assumed form. For \(A\) we have \(\chi=\psi=0\), and so on, and for \(D\) we have \(\varphi=\chi=\psi\). Thus the same form also applies to all the intersections derived from \(A\), \(\ldots\), \(D\), that is, to all the other points of the net.

The expressions in \Go{en-1.2-s198}{§ 198} and in the note to \Go{en-1.2-s200}{§ 200} provide examples.

It is also easy to see that \(\varphi\), \(\chi\), \(\psi\) do not depend on \(a\), \(b\), \(c\) and therefore do not depend on the relative positions of the four principal points.

\SecKey{1.2-s202}§ 202. \Sp{Additions}. \emph{a}) Just as the intersection \(P\) of the lines \(IK\) and \(LM\) had the expression \(\iota iI+\varkappa kK\), so the expression for the intersection \(Q\) of \(IK\) with any other line of the net will be \(\iota_{\prime}iI+\varkappa_{\prime}kK\), where \(\iota_{\prime}\), \(\varkappa_{\prime}\) are rational for the same reason as \(\iota\), \(\varkappa\). But from \(P\equiv\iota iI+\varkappa kK\) it follows that
\[IP:PK=\varkappa k:\iota i\]
and from \(Q\equiv\iota_{\prime}iI+\varkappa_{\prime}kK\) that
\[IQ:QK=\varkappa_{\prime}k:\iota_{\prime}i\]
Hence we have
\[\frac{IP}{PK}:\frac{IQ}{QK}=(I,K,P,Q)=\frac{\varkappa}{\iota}:\frac{\varkappa_{\prime}}{\iota_{\prime}}\]
which is therefore rational as well. That is:

\emph{Every cross-ratio formed in the plane net has a rational value that depends only on how it is constructed, independently of the relative positions of the four principal points.}

The cross-ratios found in \Go{en-1.2-s198}{§ 198} serve as examples.

\emph{b}) Let \(N\) be any further point of the net, with the expression
\[nN=\nu'aA+\nu''bB+\nu'''cC\]
where \(\nu'\), \(\nu''\), \(\nu'''\) are rational numbers. Eliminate the points \(A\), \(B\), \(C\) from this equation and from equations \Go{en-eq-1105-1}{1)} above for \(I\), \(K\), \(L\). We get
\[\EqKey{en-eq-1112-3}\iota_{\prime}iI+\varkappa_{\prime}kK+\lambda_{\prime}lL+\nu nN=0\tag*{3)}\]
where, much as in \Go{en-eq-1105-2}{2)}, \(\iota_{\prime}\), \(\varkappa_{\prime}\), \(\lambda_{\prime}\), \(\nu\) denote rational numbers. \NFolio{MB1}{246}If we also set \(\iota i=i_{\prime}\), \(\varkappa k=k_{\prime}\), \(\lambda l=l_{\prime}\), then in place of \Go{en-eq-1105-2}{2)} and \Go{en-eq-1112-3}{3)} we can write
\[\begin{gathered} M\equiv i_{\prime}I+k_{\prime}K+l_{\prime}L,\\ N\equiv\frac{\iota_{\prime}}{\iota}i_{\prime}I+\frac{\varkappa_{\prime}}{\varkappa}k_{\prime}K+\frac{\lambda_{\prime}}{\lambda}l_{\prime}L. \end{gathered}\]
Since \(\frac{\iota_{\prime}}{\iota}\), \(\frac{\varkappa_{\prime}}{\varkappa}\), \(\frac{\lambda_{\prime}}{\lambda}\) are rational, we conclude that if \(I\), \(K\), \(L\), \(M\) are any four points of a plane net, no three lying in a straight line, then any other point \(N\) of that net can equally be represented by an expression for a point belonging to the net formed from \(I\), \(K\), \(L\), \(M\) as principal points.

The converse of the theorem in \Go{en-1.2-s201}{§ 201} now follows.

\SecKey{1.2-s203}§ 203. \Sp{Theorem}. Let \(A\), \(B\), \(C\) and
\[D\equiv aA+bB+cC\]
be four given points in a plane, no three in a straight line, and let \(\varphi\), \(\chi\), \(\psi\) be any three numbers that stand in rational ratios to one another. Then the point of the plane
\[P\equiv\varphi aA+\chi bB+\psi cC\]
can be found by repeatedly joining the first four points by straight lines.

\Sp{Proof}. Under the assumption that the ratios \(\varphi:\chi:\psi\) are rational, we can and will take \(\varphi\), \(\chi\) and \(\psi\) to be integers only. We then get:

1) the points
\[aA+bB\text{ and }aA+cC\]
(\Go{en-fig-MB1_247.44}{Fig. 44}) as the intersections of \(AB\) with \(CD\) and of \(AC\) with \(BD\) (\Go{en-1.2-s198}{§ 198}).

2) The next point is given by
\[2aA+bB+cC\FnM{en5}=aA+(aA+bB+cC)=(aA+bB)+(aA+cC)\]\FnT{en5}{For lack of space, this point and those that follow
\[3aA+bB+cC,\quad 4aA+\ldots\]
are indicated in the figure only by the digits 2, 3, 4.}and can therefore be found as the intersection of the straight line \(AD\) with the straight line drawn through
\[aA+bB\text{ and }aA+cC.\]
Joining this point to \(C\) and \(B\) gives on the lines \(AB\) and \(AC\) the intersections
\[2aA+bB\text{ and }2aA+cC.\]
\NFolio{MB1}{247}With these we get

3) the point
\[\begin{gathered} 3aA+bB+cC=2aA+(aA+bB+cC)\\ =(2aA+bB)+(aA+cC)=(2aA+cC)+(aA+bB), \end{gathered}\]
as the intersection of two of the three straight lines joining \(A\) to \(D\),
\[2aA+bB\text{ to }aA+cC,\quad 2aA+cC\text{ to }aA+bB.\]
Draw two straight lines from this point to \(C\) and \(B\). They cut \(AB\) and \(AC\) at the points
\[3aA+bB\text{ and }3aA+cC\]
from which we get

4) the point
\[4aA+bB+cC\]
as the intersection of two of the four straight lines through \(A\) and \(D\), through
\[2aA+bB\text{ and }2aA+cC\]
through
\[3aA+bB\text{ and }aA+cC\]
and through
\[3aA+cC\text{ and }aA+bB.\]
Joining this intersection to \(C\) and \(B\) gives on \(AB\) and \(AC\) the points
\[4aA+bB\text{ and }4aA+cC.\]

\Figs{\OneFig{MB1_247.44}{44}}
Continuing in this way, we get the points
\[5aA+bB+cC,\quad 6aA+bB+cC\]
etc., and thus in general
\[\varphi aA+bB+cC\]
where \(\varphi\) can be any positive number.

\NFolio{MB1}{248}In much the same way, from the point
\[\varphi aA+bB+cC\]
we can now derive the points
\[\varphi aA+2bB+cC,\quad \varphi aA+3bB+cC\]
and so on, and in general the point
\[\varphi aA+\chi bB+cC\]
where \(\chi\) again denotes any positive integer.

Finally, in exactly the same way, using
\[\varphi aA+\chi bB+cC\]
we find the point
\[\varphi aA+\chi bB+\psi cC\]
whatever positive integer \(\psi\) is.

It remains only to give the construction for a point at which \(\varphi\), \(\chi\), \(\psi\) do not all have one and the same sign, as they have had up to now. So assuming \(\varphi\), \(\chi\), \(\psi\) are positive integers, let the point to be found be
\[P\equiv\varphi aA+\chi bB-\psi cC.\]

First find the point
\[\varphi aA+\chi bB+\psi cC.\]
Just as in \Go{en-1.2-s198}{§ 198} we derived from the points
\[A,\ B,\ C,\ aA+bB+cC\]
the points
\[aA-cC\text{ and }bB-cC,\]
so from
\[A,\ B,\ C,\ \varphi aA+\chi bB+\psi cC\]
we can find the points
\[\varphi aA-\psi cC\text{ and }\chi bB-\psi cC\]
and with them the point
\[\varphi aA+\chi bB-\psi cC\]
as the intersection of two of the three lines
\[\begin{gathered} \text{through }C\text{ and }\varphi aA+\chi bB+\psi cC,\\ \text{through }B\text{ and }\varphi aA-\psi cC,\\ \text{through }A\text{ and }\chi bB-\psi cC. \end{gathered}\]

It is easy to see, moreover, that besides the constructions just given there are many others, and in some particular cases much simpler ones, by which we can reach the point we are looking for. But the purpose here was only to show the possibility of the \NFolio{MB1}{249}construction as such, as simply as could be done in general.

\SecKey{1.2-s204}§ 204. \Sp{Addition}. We saw in \Go{en-1.2-s202}{§ 202}, \emph{b}, that if the relation
\[M\equiv i_{\prime}I+k_{\prime}K+l_{\prime}L\]
held between four points \(I\), \(K\), \(L\), \(M\) of a net, then every other point \(N\) of the net had rational coefficients with respect to \(i_{\prime}I\), \(k_{\prime}K\), \(l_{\prime}L\). It could therefore be represented by an expression of the kind belonging to points obtained by joining \(I\), \(K\), \(L\), \(M\). By what we have just proved, we can therefore actually find \(N\) from \(I\), \(K\), \(L\), \(M\), that is, of any five points of a net, one from the other four, by repeatedly joining those four. Or:

\emph{We can treat any four points of a plane net, no three lying in a straight line, as principal points and derive all the other points of the net by repeatedly joining them.}

Thus, for example, from the four points \(A'\), \(B'\), \(C'\), \(D\) (\Go{en-fig-MB1_237.43}{Fig. 43}) we must be able to work back to the points \(A\), \(B\), \(C\). By \Go{en-1.2-s198}{§ 198}, 5, we can do this by the following joins:
\[\begin{gathered} A'D\cdot B'C'\equiv A'',\quad B'D\cdot C'A'\equiv B'',\quad C'D\cdot A'B'\equiv C'',\\ B'C'\cdot B''C''\equiv F,\quad C'A'\cdot C''A''\equiv G,\quad A'B'\cdot A''B''\equiv H,\\ B'G\cdot C'H\equiv A,\quad C'H\cdot A'F\equiv B,\quad A'F\cdot B'G\equiv C. \end{gathered}\]

\SecKey{1.2-s205}§ 205. \Sp{Theorem}. \emph{If \(A\), \(B\), \(C\), \(D\) are four given points in a plane, no three lying in a straight line, and \(P\) is any given fifth point of the plane, then by repeatedly joining the first four by straight lines we can reach a point that either coincides with the fifth, \(P\), or lies at a distance from it smaller than any prescribed distance.}

\Sp{Proof}. Let \(D\) and \(P\), expressed in terms of \(A\), \(B\), \(C\) as fundamental points, be
\[D\equiv aA+bB+cC,\quad P\equiv pA+qB+rC.\]
Set
\[\frac{p}{a}:\frac{q}{b}:\frac{r}{c}=\varphi:\chi:\psi\]
and then
\[P\equiv\varphi aA+\chi bB+\psi cC.\]

Now if \(\varphi\), \(\chi\), \(\psi\) stand in rational ratios to one another, then by \Go{en-1.2-s203}{§ 203} we can reach \(P\) itself by repeatedly joining the points \(A\), \(B\), \(C\), \(D\).

\NFolio{MB1}{250}But if the ratios \(\varphi:\chi\) and \(\chi:\psi\) are both irrational, or if only one of them is, draw a circle (\Go{en-fig-MB1_250.45}{Fig. 45}) with \(P\) as center and the given distance, which we call \(\pi\), as radius. Draw the two tangents \(CU\) and \(CV\) to the circle from \(C\), meeting \(AB\) at \(U\) and \(V\). Set these points as
\[U\equiv aA+ubB,\quad V\equiv aA+vbB.\]

Now between two numbers, whether rational or irrational and however little they differ from one another, we can always insert infinitely many rational numbers. So let \(w\) be a rational number between \(u\) and \(v\), and let
\[aA+wbB=tW\]
Then \(W\) is a point lying between \(U\) and \(V\). (If \(CA\) or \(CB\) cuts the circle, we can take \(A\) or \(B\) itself for \(W\).) A straight line drawn from \(C\) to \(W\) will therefore cut the circle at two points \(X\) and \(Y\). Set
\[X\equiv tW+xcC,\quad Y\equiv tW+ycC\]
and let \(z\) be a rational number between \(x\) and \(y\), and
\[tW+zcC\equiv Z\]
Then \(Z\) is a point between \(X\) and \(Y\), hence inside the circle and therefore at a distance from \(P\) of less than \(\pi\). (If \(AB\) cuts the circle, \(W\) can also take the place of \(Z\).) But this point is
\[Z\equiv tW+zcC\equiv aA+wbB+zcC\]
and so can be found by repeatedly drawing straight lines, since the ratios \(1:w:z\) are rational.

\Figs{\OneFig{MB1_250.45}{45}}
To make this proof secure against all objections, we have still to consider two special cases.

1) We tacitly assumed that the straight line \(CW\) from \(C\) to a point \(W\) on \(AB\) between the two intersections \(U\) and \(V\) of the tangents with \(AB\) always cuts the circle. But we easily see that it no longer does so when the circle is cut by the parallel drawn through \(C\) to \(AB\). In that case a line drawn through \(C\) that cuts the circle meets the line \(AB\) outside \NFolio{MB1}{251}\(UV\). To avoid this case, we need only replace the circle drawn about \(P\) with radius \(\pi\) by a smaller one contained in the first and lying wholly on one side or the other of that parallel.

2) If \(\pi>PC\), the preceding proof is impossible, because the point \(C\) then falls inside the circle and we cannot draw tangents to the circle from it. It is also unnecessary, because the point \(C\) itself can now be taken for the point \(Z\) that we are looking for.

\ShortRule
\Head{\HeadMark{1.2-h1140}{II. The Net in Space}II. The Net in Space.}
\SecKey{1.2-s206}§ 206. Let \(A\), \(B\), \(C\), \(D\), \(E\) be any five points, no four lying in a plane. First join them pairwise by straight lines
\[AB,\ AC,\ BC,\ AD,\ BD,\ CD,\ AE,\ BE,\ CE,\ DE.\]
To make these ten straight lines easier to grasp, we can think of the first six as the edges of a triangular pyramid \(ABCD\) (\Go{en-fig-MB1_251.46}{Fig. 46}) and the last four as lines from a fifth point \(E\) to the vertices of the pyramid. Now join the five points three at a time by planes. This gives ten planes, four of which, \(ABC\), \(ABD\), \(ACD\), \(BCD\), are the faces of the pyramid, while the other six pass through \(E\) and the six edges of the pyramid. Each of the ten straight lines thus appears as the common intersection of three of the ten planes, for example \(AB\) as the intersection of the planes \NFolio{MB1}{252}\(ABC\), \(ABD\), \(ABE\). Of the seven remaining planes, three, \(ACD\), \(ACE\), \(ADE\), pass through one endpoint \(A\) of this straight line, and three others, \(BCD\), \(BCE\), \(BDE\), through the other endpoint \(B\). The seventh \(CDE\) cuts \(AB\) at a further point, which we will denote by \([AB]\). Likewise each of the other nine straight lines is cut at a new point by the plane through the other three points in each case. The straight line \(AC\) is cut by the plane \(BDE\) at \([AC]\), \(BC\) by \(ADE\) at \([BC]\), and so on. This gives us ten new points
\[[AB],\ [AC],\ [BC],\ \ldots,\ [DE].\]

\Figs{\OneFig{MB1_251.46}{46}}
These ten points and the first five, fifteen in all, are distributed among the ten planes so that there are seven points in each. In the plane \(ABC\), for example, are the seven points
\[A,\ B,\ C,\ [AB],\ [AC],\ [BC],\ [DE].\]

Now draw a plane through every three of the 15 points that are not already joined by a plane. We first get 15 new planes, each containing 5 points, namely the 3 planes through \(D\)
\[\begin{gathered} D[AB][AC][BE][CE]\\ D[BC][AB][CE][AE]\\ D[AC][BC][AE][BE]; \end{gathered}\]
and likewise 3 through each of the 4 remaining points \(A\), \(B\), \(C\), \(E\).

Then we get 20 more planes, each containing only 3 points, namely the faces of the 5 pyramids \([AE][BE][CE][DE]\), \([AD][BD][CD][DE]\), etc.

After this second joining of points by planes, then, we have in all a system of 45 planes, namely
\[\begin{array}{cccccc} 10&\text{planes,}&\text{each}&\text{with}&7&\text{points,}\\ 15&\text{-}&\text{-}&\text{-}&5&\text{-}\\ 20&\text{-}&\text{-}&\text{-}&3&\text{-} \end{array}\]
leaving out of the count the points that arise from the second joining itself.

\SecKey{1.2-s207}§ 207. The system of planes just constructed from five points is evidently to space what the system of lines constructed from four points in \Go{en-1.2-s198}{§ 198} was to the plane. So the relations that held in that system of lines will appear again, in analogous ways, in the present system of planes, though it is much more complicated.

\NFolio{MB1}{253}First of all, it is quite remarkable that the relations by which three or more points lie in a straight line, four or more planes meet at a point, and so on, and in general any properties that do not involve ratios of magnitudes, can be proved without using ratios of magnitudes and therefore without applying the calculus at all. What is more, the properties of the same kind that we found with the aid of the calculus in \Go{en-1.2-s198}{§ 198} for a system of straight lines in a plane can likewise be derived simply from the fundamental properties of the plane by bringing other planes into relation with the plane figure in a suitable way.

\Figs{\OneFig{MB1_253.47}{47}}
Thus in \Go{en-1.2-s198}{§ 198} we showed that if another triangle \(IKL\) is inscribed in a triangle \(ABC\) (\Go{en-fig-MB1_253.47}{Fig. 47}) so that the straight lines \(AI\), \(BK\), \(CL\) joining the opposite vertices meet at one point \(D'\), then the intersections of the opposite sides, that is, the points \(BC\cdot KL\), \(CA\cdot LI\), \(AB\cdot IK\), lie in a straight line.

To prove this theorem in the way just described, draw through \(D'\) a straight line that cuts the plane \(ABC\). Choose two points \(D\), \(E\) on it at will and join one of them, \(D\), to \(A\), \(B\), \(C\) and the other, \(E\), to \(I\), \(K\), \(L\) by straight lines. Since \(EI\) lies in a plane with \(DD'\) and \(AI\) and hence also with \(AD\), \(EI\) will cut \(AD\). Let it do so at \(F\). In the same way \(EK\) cuts \(BD\) at \(G\), and \(EL\) cuts \(CD\) at \(H\).

Next draw a plane through \(F\), \(G\), \(H\) that cuts the straight lines \(BC\), \(CA\), \(AB\) at points that I will denote respectively by \((BC)\), \((CA)\), \NFolio{MB1}{254}\((AB)\). These points lie in a straight line, since they are points of the intersection of two planes \(ABC\) and \(FGH\). But since \(G\), \(H\) lie in a plane with \(B\), \(C\), \((BC)\) is also the intersection of the straight lines \(BC\) and \(GH\). Further, \(G\), \(H\), \(K\), \(L\) lie in a plane, since they are points on two straight lines that meet at a point \(E\). Thus \(BC\), \(GH\), \(KL\) are the mutual intersections of the three planes \(GHKL\), \(KLBC\), \(BCGH\), and so they meet at a point. Hence \((BC)\) is also the intersection of \(BC\) and \(LK\). In the same way we find that \(LI\) as well as \(HF\) cuts \(CA\) at \((CA)\), and \(IK\) as well as \(FG\) cuts \(AB\) at \((AB)\). Thus the three intersections \(BC\cdot KL\), \(CA\cdot LI\), \(AB\cdot IK\) lie in a straight line.

The theorem just proved shows at once that in \Go{en-fig-MB1_237.43}{Fig. 43} three more sets of points each lie in a straight line, namely \(B''\), \(C''\) with \(F\); \(C''\), \(A''\) with \(G\); and \(A''\), \(B''\) with \(H\). For if we take \(DBC\) as the original triangle and draw lines from \(A\) to its vertices \(D\), \(B\), \(C\), these lines cut the opposite sides at \(A'\), \(C'\), \(B'\), respectively. So according to the theorem, \(BC\cdot C'B'\), \(CD\cdot B'A'\), \(DB\cdot A'C'\), that is, \(F\), \(C''\), \(B''\), lie in a straight line. We proceed in much the same way for the other points.

In general it seems that, even if this system of straight lines is carried further, all cases of three or more points lying in a straight line or of three or more straight lines meeting at a point could already be proved just by applying that theorem repeatedly.

\SecKey{1.2-s208}§ 208. The reason why the three straight lines (\Go{en-fig-MB1_253.47}{Fig. 47})
\[\begin{array}{lcccl} BC,\ GH,\ KL&\text{in}&\text{one}&\text{point,}&(BC),\\ CA,\ HF,\ LI&\text{-}&\text{-}&\text{-}&(AC),\\ AB,\ FG,\ IK&\text{-}&\text{-}&\text{-}&(AB) \end{array}\]
intersect can be put briefly as follows. If every two of three straight lines lie in a plane but all three do not lie in the same plane, then the three lines meet at a point. For the same reason we also have the intersections
\[\begin{array}{lccccl} AD,\ LG,\ KH&\text{in}&\text{one}&\text{point,}&\text{called}&(AD),\\ BD,\ IH,\ LF&\text{-}&\text{-}&\text{-}&\text{-}&(BD),\\ CD,\ KF,\ IG&\text{-}&\text{-}&\text{-}&\text{-}&(CD) \end{array}.\]
Thus just as there lie in the intersection of the planes
\[ABC\text{ and }FGH\text{ the points }(AB),\ (AC),\ (BC),\]
so there lie in the intersections of the planes \NFolio{MB1}{255}\[\begin{array}{lccl} ABD\text{ and }KIH&\text{the}&\text{points}&(AB),\ (AD),\ (BD),\\ ACD\text{ and }LIG&\text{-}&\text{-}&(AC),\ (AD),\ (CD),\\ BCD\text{ and }LKF&\text{-}&\text{-}&(BC),\ (BD),\ (CD) \end{array}.\]
From this it follows quite easily that all six points \((AB)\), \(\ldots\), \((CD)\), and hence also the four straight lines in which the four pairs of planes, \(ABC\) and \(FGH\), and so on, intersect, lie in a plane. Thus:

\emph{If an octahedron \(FGHIKL\) is inscribed in a tetrahedron \(ABCD\) so that the six vertices of the octahedron lie on the six edges of the tetrahedron and the three straight lines \(FI\), \(GK\), \(HL\) joining opposite vertices of the octahedron meet at a point \(E\), then the four straight lines in which the faces of the tetrahedron are cut by the opposite faces of the octahedron lie in one and the same plane.}

Draw also the straight lines \(BE\) and \(CE\), which cut the planes \(ACD\) and \(ABD\) at the points \(B'\) and \(C'\), respectively. Then \(B'\), \(C'\) lie in a plane with \(B\), \(C\). Further, \(B'\) lies in the plane \(BDEK\) and so in a straight line with \(D\) and \(K\), namely the intersection of the planes \(BDK\) and \(ACD\). Likewise \(C'\) lies in a straight line with \(D\) and \(L\), and hence \(B'\), \(C'\) also lie in a plane with \(K\), \(L\) (and \(D\)). Thus the three planes \(BCB'C'\), \(B'C'KL\), \(BCKL\) intersect pairwise in the three straight lines \(KL\), \(BC\), \(B'C'\). Consequently these three lines must meet at one point. But the lines \(BC\) and \(KL\) met at the point \((BC)\). So \(BC\) and \(B'C'\) will meet at the same point.

Now draw also the straight line \(AE\), which cuts the plane \(BCD\) at \(A'\). Then we find in the same way that, just as
\[BC\cdot B'C'\equiv(BC)\]
we also have
\[AB\cdot A'B'\equiv(AB),\quad AC\cdot A'C'\equiv(AC)\]
and
\[AD\cdot A'D'\equiv(AD),\quad BD\cdot B'D'\equiv(BD),\quad CD\cdot C'D'\equiv(CD).\]

It follows further that the three planes \(ABC\), \(A'B'C'\), \(FGH\) intersect in one and the same straight line, the one containing the three points \((AB)\), \((AC)\), \((BC)\). Likewise the three planes \(BCD\), \(B'C'D'\), \(LKF\) intersect in one straight line, and so on. Combining this with the preceding theorem, we can easily draw the following conclusion, analogous to that in \Go{en-1.2-s198}{§ 198}, 4.

\NFolio{MB1}{256}\emph{If a second tetrahedron \(A'B'C'D'\) is inscribed in a tetrahedron \(ABCD\) so that the vertices of the second lie on the faces of the first and the four straight lines \(AA'\), \(BB'\), \(CC'\), \(DD'\) through the opposite vertices of the two tetrahedra meet at a point \(E\), then the four straight lines in which the opposite faces, \(BCD\) and \(B'C'D'\), \(CDA\) and \(C'D'A'\), etc., intersect lie in a plane. These are also the same straight lines in which the faces of the tetrahedron \(ABCD\) were cut earlier by the opposite faces of the octahedron \(FGHIKL\), if the point \(E\) from that construction and the point \(E\) here are one and the same.}

\SecKey{1.2-s209}§ 209. All of this, which followed from purely geometric considerations, can also be found easily by the barycentric calculus.

Taking \(A\), \(B\), \(C\), \(D\) as fundamental points, let
\[E\equiv aA+bB+cC+dD\]
or, if we set
\[a+b+c+d=-e,\]
\[aA+bB+cC+dD+eE=0.\tag*{I)}\]
From this we get at once
\[aA+dD\equiv bB+cC+eE\]
\(\equiv\) the intersection \(F\)\Fn{It takes only a little attention to see that the points
\[F,\quad G,\quad H,\quad I,\quad K,\quad L\]
are the same as
\[[AD],\ [BD],\ [CD],\ [BC],\ [AC],\ [AB]\]
(\Go{en-1.2-s206}{§ 206}), and
\[A',\quad B',\quad C',\quad D'\]
are the same as the points denoted there by
\[[AE],\ [BE],\ [CE],\ [DE].\]
} of the straight line \(AD\) with the plane \(BCE\), hence
\[fF=aA+dD,\quad iI=bB+cC\tag*{II)}\]
and likewise
\[\begin{aligned} gG&=bB+dD,&\quad kK&=aA+cC,\\ hH&=cC+dD,&\quad lL&=aA+bB,\\ a'A'&=aA+eE,&\quad c'C'&=cC+eE,\\ b'B'&=bB+eE,&\quad d'D'&=dD+eE, \end{aligned}\]
where
\[f=a+d,\quad g=b+d\]
and so on.

\NFolio{MB1}{257}From this we further deduce
\[\begin{aligned} fF-gG&=kK-iI=a'A'-b'B'=aA-bB,\\ fF-hH&=lL-iI=a'A'-c'C'=aA-cC, \end{aligned}\]
and so on. That is, the four straight lines \(FG\), \(KI\), \(A'B'\), \(AB\) meet at a point, and likewise the four straight lines \(FH\), \(LI\), \(A'C'\), \(AC\), and so on. We denoted these points earlier by \((AB)\), \((AC)\), and so on. Hence
\[(AB)\equiv aA-bB,\quad (AC)\equiv aA-cC,\quad (BC)\equiv bB-cC\tag*{III)}\]
and so on.

Cf. also \Go{en-1.1-s50}{§ 50}, \emph{a} and \emph{b}. The symbols \((AB)\), \((AC)\), \(\ldots\) there denote the points at which a plane was cut by the six fundamental lines. Those points and the coefficients \(\frac{1}{\alpha}\), \(\frac{1}{\beta}\), \(\frac{1}{\gamma}\), \(\frac{1}{\delta}\) used there are the same as \((AB)\), \((AC)\), \(\ldots\) and \(a\), \(b\), \(c\), \(d\) here.

Add the values given in II) for \(fF\), \(gG\), \(hH\). By I) this gives
\[fF+gG+hH=aA+bB+cC+3dD=2dD-eE\]
\(\equiv\) the intersection of the face \(FGH\) of the inscribed octahedron with the straight line \(DE\). Call it \(\Delta\).

Likewise adding the values for \(a'A'\), \(b'B'\), \(c'C'\) gives
\[a'A'+b'B'+c'C'=aA+bB+cC+3eE=2eE-dD\]
\(\equiv\) the intersection of the face \(A'B'C'\) of the inscribed tetrahedron with the straight line \(DE\). Call it \(\Delta'\).

We therefore have
\[D'\equiv dD+eE,\quad \Delta\equiv 2dD-eE,\quad \Delta'\equiv dD-2eE\]
hence
\[\frac{DD'}{D'E}=\frac{e}{d},\quad \frac{D\Delta}{\Delta E}=-\frac{e}{2d},\quad \frac{D\Delta'}{\Delta'E}=-\frac{2e}{d}\]
and
\[(D,E,D',\Delta)=-2,\quad (D,E,D',\Delta')=-\frac{1}{2}\ldots\]

To eliminate \(E\), use \Go{en-1.2-s184}{§ 184} to get
\[(D,D',E,\Delta)=3,\quad (D,D',\Delta',E)=\frac{2}{3}\]
and hence by \Go{en-1.2-s185}{§ 185}
\[(D,D',\Delta',\Delta)=2,\quad (D,\Delta',D',\Delta)=-1\]
In much the same way, by eliminating \(D\) we get
\[(E,\Delta,D',\Delta')=-1.\]

The relative positions of the five points \(E\), \(D\), \(D'\), \(\Delta\), \(\Delta'\) can thus be shown very easily by the following construction. \NFolio{MB1}{258}Choose the three points \(E\), \(D'\), \(\Delta\) (\Go{en-fig-MB1_253.47}{Fig. 47}*) at will in one straight line, and choose two arbitrary points \(M\) and \(N\) on another straight line with \(D'\). From these find the points
\[P\equiv M\Delta\cdot NE,\quad Q\equiv ME\cdot N\Delta,\quad R\equiv N\Delta\cdot D'P,\quad S\equiv M\Delta\cdot D'Q\]
Then
\[\Delta'\equiv D'E\cdot PQ\text{ and }D\equiv D'E\cdot RS.\]
For by \Go{en-1.2-s198}{§ 198}, 3, in the triangle \(\Delta MN\) we then have
\[(E,\Delta,D',\Delta')=-1\]
and in the triangle \(D'RS\),
\[(D,\Delta',D',\Delta)=-1\]
as required.

It is obvious that the same cross-ratios hold on the line \(AE\) (\Go{en-fig-MB1_253.47}{Fig. 47}) between the points \(A\), \(E\), \(A'\) and the intersections of the line with the planes \(FKL\) and \(B'C'D'\), and likewise on the lines \(BE\) and \(CE\).

\SecKey{1.2-s210}§ 210. Without spending any more time on these particular investigations, we will now extend the system of planes we have so far, in the same way as we did before for a system of straight lines in a plane. Draw new planes through any three of the points of intersection already found, if they are not yet joined by planes, and continue without end.

Call such a system of planes formed from five points in space \Sp{a net in space}. We will call the planes themselves, the straight lines in which the planes intersect pairwise, and the points in which they intersect three at a time the \Sp{planes}, \Sp{lines} and \Sp{points of the net}. The five points on which the construction is based we will call \Sp{the five principal points of the net}.

We are now to develop the general properties of this net in space, just as we did before for the plane net.

\SecKey{1.2-s211}§ 211. \Sp{Theorem}. If \(A\), \(B\), \(C\), \(D\) and
\[E\equiv aA+bB+cC+dD\]
are the five principal points of a net in space, then every other point of the net can be represented by an expression of the form
\[\varphi aA+\chi bB+\psi cC+\omega dD\]
where \(\varphi\), \(\chi\), \(\psi\), \(\omega\) are rational numbers that depend only on how we continue joining the points by planes, independently of the relative positions of the five principal points.

\NFolio{MB1}{259}\Sp{Proof}. Each new point \(P\) of the net arises as the intersection of three planes \(\alpha\), \(\beta\), \(\gamma\), each passing through three points already found, so that in general nine points are needed to determine \(P\). But there is a simpler way to think of extending the net. Find each new point as the intersection of a straight line through two points and a plane through three points already found. Then we need only five points in all to determine it.

For let \(F\), \(G\), \(H\) be the three points already known that determine the plane \(\alpha\). From these we find \(I\) as the intersection of the straight line \(FG\) with the plane \(\beta\), and \(K\) as the intersection of \(FH\) with \(\beta\). Then \(I\) and \(K\) are two points in the line of intersection of the planes \(\alpha\) and \(\beta\). So the point \(P\) where all three planes \(\alpha\), \(\beta\), \(\gamma\) intersect is the same as the intersection of the straight line \(IK\) with the plane \(\gamma\).

Let this last plane be determined by the three points \(L\), \(M\), \(N\) already found. Express the five points \(I\), \(K\), \(L\), \(M\), \(N\) as follows:
\[\begin{gathered} iI=\iota'aA+\iota''bB+\iota'''cC+\iota''''dD,\\ kK=\varkappa'aA+\varkappa''bB+\varkappa'''cC+\varkappa''''dD,\\ lL=\lambda'aA+\ldots,\quad mM=\mu'aA+\ldots,\quad nN=\nu'aA+\ldots \end{gathered}\]

This gives five equations, from which, on eliminating \(aA\), \(bB\), \(cC\) and \(dD\), we get an equation of the form
\[\iota iI+\varkappa kK+\lambda lL+\mu mM+\nu nN=0\]
whose coefficients \(\iota\), \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\) are determined from the coefficients \(\iota'\), \(\varkappa'\), \(\lambda'\), \(\mu'\), \(\nu'\), \(\iota''\), \(\varkappa''\), \(\ldots\) by linear equations.

From this we get \(P\) as the intersection of the straight line \(IK\) with the plane \(LMN\),
\[P\equiv\iota iI+\varkappa kK\equiv\lambda lL+\mu mM+\nu nN\]
and substituting for \(iI\) and \(kK\) their values in terms of \(aA\), \(bB\), \(cC\), \(dD\) and setting for brevity
\[\iota\iota'+\varkappa\varkappa'=\varphi,\quad \iota\iota''+\varkappa\varkappa''=\chi,\quad \iota\iota'''+\varkappa\varkappa'''=\psi,\quad \iota\iota''''+\varkappa\varkappa''''=\omega,\]
we get
\[P\equiv\varphi aA+\chi bB+\psi cC+\omega dD.\]

Thus if the coefficients \(\iota'\), \(\varkappa'\), \(\lambda'\), \(\mu'\), \(\nu'\), \(\iota''\), \(\varkappa''\), \(\ldots\) are rational, the coefficients \(\iota\), \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\) also have rational values, and so do \(\varphi\), \(\chi\), \(\psi\), \(\omega\). So if the expressions for the five points \(I\), \(K\), \(L\), \(M\), \(N\) have the form specified in the theorem, so does the expression for the new point \(P\) determined by them. But this form \NFolio{MB1}{260}belongs to the expressions for the five principal points
\[A,\ B,\ C,\ D,\ E\equiv aA+\ldots+dD\]
themselves (cf. \Go{en-1.2-s201}{§ 201}), and consequently to the expressions for all points derived from them, that is, all the other points of the net.

\SecKey{1.2-s212}§ 212. \Sp{Additions}. \emph{a}) Each point of the straight line \(IK\) that is also a point of the net has an expression of the form \(\iota iI+\varkappa kK\), where \(\iota\) and \(\varkappa\) vary from one point to another and are rational. From this we conclude, as in \Go{en-1.2-s202}{§ 202}, \emph{a}:

\emph{Every cross-ratio formed in the net in space is rational.}

\emph{b}) Every point of the net lying in the plane \(LMN\) has an expression of the form
\[\lambda lL+\mu mM+\nu nN\]
where \(\lambda\), \(\mu\), \(\nu\) vary from one point of the net to another and are rational. So it must be possible by joining any four such points by straight lines to derive all the other points of the net lying in the plane \(LMN\) (\Go{en-1.2-s204}{§ 204}). Or:

\emph{The system of straight lines in which a plane of a net in space is cut by the other planes of the net forms a net in a plane.}

\emph{c}) Let
\[oO=o'aA+o''bB+o'''cC+o''''dD\]
be a further point of the net in space, so that \(o'\), \(\ldots\), \(o''''\) are rational. If we eliminate the fundamental points \(A\), \(B\), \(C\), \(D\) from this equation and from the equations above for \(I\), \(K\), \(L\), \(M\), we get for \(O\) an expression of the form
\[O\equiv\iota_{\prime}iI+\varkappa_{\prime}kK+\lambda_{\prime}lL+\mu_{\prime}mM\]
where \(\iota_{\prime}\), \(\ldots\), \(\mu_{\prime}\) are rational. This is an expression of the kind belonging to points of the net that can be derived from the five points \(I\), \(K\), \(L\), \(M\) and
\[N\equiv\iota iI+\varkappa kK+\lambda lL+\mu mM\]
as principal points. (Cf. \Go{en-1.2-s202}{§ 202}, \emph{b}.) Now, as the next section will show, each point of this net has an expression of this form, and conversely every point having this form belongs to the net itself. So we conclude by analogy with \Go{en-1.2-s204}{§ 204}:

\emph{Any five points of a net in space, no four lying in a plane, can be taken as the five principal points, and all the other points can be found from them by repeatedly drawing planes.}

\SecKey{1.2-s213}\NFolio{MB1}{261}§ 213. \Sp{Theorem}. If \(A\), \(B\), \(C\), \(D\) and
\[E\equiv aA+bB+cC+dD\]
are five given points, no four lying in a plane, we can reach any sixth point
\[P\equiv\varphi aA+\chi bB+\psi cC+\omega dD\]
by repeatedly joining the first five, provided \(\varphi\), \(\chi\), \(\psi\), \(\omega\) stand in rational ratios to one another.

\Sp{Proof}. Draw the plane \(ABC\) and the straight line \(DE\), which cuts it at the point
\[D'\equiv aA+bB+cC\]
Then by \Go{en-1.2-s203}{§ 203}, repeatedly joining the four points \(A\), \(B\), \(C\), \(D'\) gives the point
\[\varphi aA+\chi bB+\psi cC\equiv Q\]
In the same way, in the plane \(ABD\) we get the point
\[C'\equiv aA+bB+dD\]
as the intersection of this plane with the straight line \(CE\), and from this by repeatedly joining the four points \(A\), \(B\), \(D\), \(C'\) we get the point
\[\varphi aA+\chi bB+\omega dD\equiv R.\]
Now draw the straight lines \(DQ\) and \(CR\). They will intersect at the point we are looking for,
\[P\equiv\varphi aA+\chi bB+\psi cC+\omega dD.\]

\SecKey{1.2-s214}§ 214. \Sp{Theorem}. \emph{If \(A\), \(B\), \(C\), \(D\), \(E\) are five given points, no four lying in a plane, and \(P\) is a given sixth point, then by repeatedly joining the first five by planes we can find a point that either coincides with the sixth or lies at a distance from it smaller than any prescribed distance.}

\Sp{Proof}. Take \(A\), \(B\), \(C\), \(D\) as fundamental points and let
\[E\equiv aA+bB+cC+dD,\quad P\equiv pA+qB+rC+sD.\]

Set
\[\frac{p}{a}:\frac{q}{b}:\frac{r}{c}:\frac{s}{d}=\varphi:\chi:\psi:\omega\]
and we have
\[P\equiv\varphi aA+\chi bB+\psi cC+\omega dD.\]
Now if the ratios of the coefficients \(\varphi\), \(\chi\), \(\psi\), \(\omega\) to one another are rational, then by \Go{en-1.2-s213}{§ 213} we can find a point coinciding with \(P\) by repeatedly joining the points \(A\), \(B\), \(C\), \(D\), \(E\).

\NFolio{MB1}{262}If, however, these ratios are all irrational, or at least some of them are, draw a sphere with center \(P\) and the given distance as radius, and an enveloping conical surface with vertex \(D\). This conical surface will cut the plane \(ABC\) in an ellipse, except when the sphere is cut or touched by the plane drawn through \(D\) parallel to \(ABC\). To get an ellipse in this case too, replace that sphere with another contained in it which the plane in question neither cuts nor touches. Now draw the straight line \(DE\), which meets the plane \(ABC\) at the point
\[aA+bB+cC.\]
It can be shown, just as in \Go{en-1.2-s205}{§ 205}, that in the plane \(ABC\) there are points inside the ellipse in whose expressions
\[zZ=\varphi'aA+\chi'bB+\psi'cC\]
the coefficients \(\varphi'\), \(\chi'\), \(\psi'\) are rational. Join such a point \(Z\) to \(D\) by a straight line. The line will cut the spherical surface at two points \(M\) and \(N\), which we express as
\[M\equiv mdD+zZ\text{ and }N\equiv ndD+zZ.\]
Now let \(\omega'\) be a rational number between \(m\) and \(n\). Then \(\omega'dD+zZ\) is a point between \(M\) and \(N\), and hence lies inside the sphere. It is therefore a point at a distance from \(P\) less than the given distance. At the same time the expression for this point is
\[\omega'dD+zZ=\varphi'aA+\chi'bB+\psi'cC+\omega'dD\]
where \(\varphi'\), \(\chi'\), \(\psi'\), \(\omega'\) are rational numbers. So this point can also be found by repeatedly joining the points \(A\), \(B\), \(C\), \(D\), \(E\).

\ShortRule
\Head{\HeadMark{1.2-h1194}{On Polygonal Division Ratios}On Polygonal Division Ratios.}
\SecKey{1.2-s215}§ 215. Let \(A\), \(B\), \(\ldots\), \(aA+bB+\ldots\) denote the four or five principal points of a net in a plane or in space. And let
\[iI=\iota'aA+\iota''bB+\ldots,\quad kK=\varkappa'aA+\varkappa''bB+\ldots\]
where \(\iota'\), \(\iota''\), \(\ldots\), \(\varkappa'\), \(\ldots\) denote rational numbers, be any two other points of the net (\Go{en-fig-MB1_263.48}{Fig. 48}). Then every point of the net lying in the straight line \(IK\) can be written \NFolio{MB1}{263}\[P\equiv\iota iI+\varkappa kK\]
or more simply
\[\equiv\iota iI+kK\]
where \(\iota\) is a rational number (\Go{en-1.2-s202}{§ 202}, \emph{a} and \Go{en-1.2-s212}{§ 212}, \emph{a}). From this we concluded (in the same sections) that every cross-ratio formed from the points of a net must have a rational value. But this conclusion can be generalized a great deal further.

For let
\[lL=\lambda'aA+\lambda''bB+\ldots\]
be any third point of the net, so that \(\lambda'\), \(\lambda''\), \(\ldots\) are rational. Then in the same way we can write a point of the net on the straight line \(KL\) as
\[Q\equiv\varkappa kK+lL\]
and one on the straight line \(LI\) as
\[R\equiv\lambda lL+iI\]
where \(\varkappa\) and \(\lambda\) are rational.

\Figs{\OneFig{MB1_263.48}{48}}
Express these formulas for \(P\), \(Q\), \(R\) as proportions and we get
\[\frac{IP}{PK}=\frac{k}{\iota i},\quad \frac{KQ}{QL}=\frac{l}{\varkappa k},\quad \frac{LR}{RI}=\frac{i}{\lambda l}\]
and compounding these proportions gives
\[\frac{IP}{PK}\cdot\frac{KQ}{QL}\cdot\frac{LR}{RI}=\frac{1}{\iota\varkappa\lambda}\tag*{3]}\]
That is, the product of the three ratios in which the sides \(IK\), \(KL\), \(LI\) of the triangle \(IKL\) are cut at \(P\), \(Q\), \(R\), which we will call for short a \Sp{triangle division ratio}, is rational. The simplest examples are the theorems 1) and 2) in \Go{en-1.2-s198}{§ 198}.

Let \(M\) be any further point of the net, which, if the net is in space, can also lie outside the plane of the triangle \(IKL\). Let \(S\) and \(T\) be two more points of the net, lying on the straight lines \(LM\) and \(IM\), respectively. Then for the same reason as before, the triangle division ratio
\[\frac{IR}{RL}\cdot\frac{LS}{SM}\cdot\frac{MT}{TI}\]
will be rational. Multiplying it by the previous one, and thus multiplying a rational quantity by a rational quantity, we get \NFolio{MB1}{264}\[\frac{IP}{PK}\cdot\frac{KQ}{QL}\cdot\frac{LS}{SM}\cdot\frac{MT}{TI}\tag*{4]}\]
that is, the ratio compounded of the ratios in which the sides of the quadrilateral \(IKLM\) are divided at \(P\), \(Q\), \(S\), \(T\). So this ratio, which we can call for short a \Sp{quadrilateral division ratio}, will also have a rational value.

If we construct on one side of this quadrilateral, say on \(MI\), a new triangle \(MNI\) whose vertex \(N\) is again a point of the net, and take two points of the net \(U\) and \(V\) on its sides \(MN\) and \(NI\), then by the same reasoning we see that the \Sp{pentagon division ratio}
\[\frac{IP}{PK}\cdot\frac{KQ}{QL}\cdot\frac{LS}{SM}\cdot\frac{MU}{UN}\cdot\frac{NV}{VI}\tag*{5]}\]
is rational, and so on for polygons with still more sides. We therefore give the general definition:

\emph{A polygonal division ratio (ratio sectionalis polygonica\Qm{18}\Qt{18}{``polygonal division ratio''}) is a ratio compounded of the ratios in which each side of a polygon, whether or not the polygon lies in one plane, is cut by any third point lying on the side itself or its extension, with the starting and final points of each side taken as the final and starting points of the adjoining sides.}

And now the theorem:

\emph{Every polygonal division ratio in which both the vertices of the polygon and the points dividing its sides are points of a net in a plane or in space has a rational value.}

\SecKey{1.2-s216}§ 216. \Sp{Additions}. \emph{a}) The simplest polygonal division ratio is the cross-ratio. For if we write the cross-ratio
\[\frac{AC}{CB}:\frac{AD}{DB}\]
in the form
\[\frac{AC}{CB}\cdot\frac{BD}{DA}\tag*{2]}\]
it is the product of the ratios in which the two sides \(AB\) and \(BA\) of a \Sp{digon} are cut, the first at \(C\) and the second at \(D\). A cross-ratio could therefore also be called a \Sp{digon division ratio}.

\NFolio{MB1}{265}\emph{b}) We can also prove very easily that a polygonal division ratio formed in a net is rational by reducing it step by step to a cross-ratio, or digon division ratio, contained in the same net and therefore rational. For let \(P\), \(Q\), \(R\) be the points of division of the sides of the triangle \(IKL\), as before. Set
\[IL\cdot PQ\equiv X\]
Then \(X\) is also a point of the net, and by \Go{en-1.2-s198}{§ 198}, 2,
\[\frac{IP}{PK}\cdot\frac{KQ}{QL}=-\frac{IX}{XL}.\]

In this way the polygonal division ratios 3], 4], 5], \(\ldots\) reduce to
\[\begin{gathered} -\frac{IX}{XL}\cdot\frac{LR}{RI},\quad -\frac{IX}{XL}\cdot\frac{LS}{SM}\cdot\frac{MT}{TI},\\ -\frac{IX}{XL}\cdot\frac{LS}{SM}\cdot\frac{MU}{UN}\cdot\frac{NV}{VI}, \end{gathered}\]
and so to the forms 2], 3], 4], \(\ldots\). We can now reduce the second of these and those that follow to the forms 2], 3], \(\ldots\) in the same way. And after repeating the procedure sufficiently many times, we can bring each to the form 2], that is, to a cross-ratio formed from points of the net.

\emph{c}) In the special case where the vertices of the polygon and hence the points of division all lie on one and the same straight line, a polygonal division ratio can be expressed directly as a product of cross-ratios. For then we have
\[\begin{aligned} \text{3]}\quad&=-\left(\frac{IP}{PK}\cdot\frac{KQ}{QI}\right)\left(\frac{IQ}{QL}\cdot\frac{LR}{RI}\right)\\ &=-(I,K,P,Q)(I,L,Q,R),\\ \text{4]}\quad&=\left(\frac{IP}{PK}\cdot\frac{KQ}{QI}\right)\left(\frac{IQ}{QL}\cdot\frac{LS}{SI}\right)\left(\frac{IS}{SM}\cdot\frac{MT}{TI}\right)\\ &=(I,K,P,Q)(I,L,Q,S)(I,M,S,T); \end{aligned}\]
and so on.

\NFolio{MB1}{266}\Head{\HeadMark{1.2-h1208}{Chapter Seven. On the Relationship of Collineation}Chapter Seven.\NL On the Relationship of Collineation.}
\SecKey{1.2-s217}§ 217. The four relationships defined in the first chapters of this division all had the following in common. If two figures stood in one of these relationships, unless each figure was merely a system of points in a straight line, the line corresponding to each straight line of one figure was necessarily straight in the other. Consequently for figures in space, the surface corresponding to each plane of one figure was likewise a plane in the other. For the figures to be called affine, in addition to this shared feature, the ratios between corresponding parts of the plane or space had to be equal. Affinity was the most general relationship, so further conditions had to hold for the figures to be equal, or similar, or both at once.

We will now keep the correspondence of straight lines (and planes) as the sole mark of related figures, thus establishing a relationship even more general than affinity. Indeed, it is the most general relationship under which figures can be called related in that part of geometry which deals only with straight lines and planes. (In a still more general relationship, and infinitely many such relationships can be imagined, a curve will correspond to a straight line and a curved surface to a plane.)

So this new relationship consists in the following. In two plane or solid spaces, every point of one space corresponds to a point of the other in such a way that if we draw any straight line in one space, the points in the other space corresponding to all the points met by this line (\emph{collineantur}) can likewise be joined by a straight line.

This relationship has therefore been called the \Sp{relationship of collineation}. Figures between which it holds \NFolio{MB1}{267}are called \Sp{figures in the relationship of collineation}, or simply \Sp{figures related by a collineation}.

\SecKey{1.2-s218}§ 218. The properties of geometric nets developed in the preceding chapter show quite easily how to make the points of two spaces correspond under the law of collineation just defined, using that law alone.

To begin with plane figures, let the point \(A\) (\Go{en-fig-MB1_267.49}{Fig. 49}) in one plane have the corresponding point \(A'\) in the other, and let \(B\) in the first have \(B'\) in the other. Hence each point on the straight line \(AB\) has a certain corresponding point on the straight line \(A'B'\). Further, let \(C\) be a third point in the first plane lying off \(AB\) and let the corresponding point \(C'\) in the second plane be taken at will off \(A'B'\). Again, each point on the straight lines \(AC\) and \(BC\) will have a corresponding point on the straight lines \(A'C'\) and \(B'C'\), respectively. But apart from the points \(A\), \(B\), \(C\), \(A'\), \(\ldots\) themselves, it is still undetermined which point on the lines \(A'B'\), \(A'C'\) or \(B'C'\) corresponds to a given point on the lines \(AB\), \(AC\) or \(BC\). So choose arbitrarily a fourth pair of corresponding points \(D\) and \(D'\) off those straight lines, and the points of the straight lines \(A'D'\), \(B'D'\), \(C'D'\) will have their counterparts on the straight lines \(AD\), \(BD\), \(CD\). At the same time, the intersections of these straight lines with the earlier ones will lead to new pairs of corresponding points. For if we set
\[\begin{gathered} AD\cdot BC\equiv E,\quad BD\cdot AC\equiv F,\quad CD\cdot AB\equiv G,\\ A'D'\cdot B'C'\equiv E',\quad B'D'\cdot A'C'\equiv F',\quad C'D'\cdot A'B'\equiv G', \end{gathered}\]
\(E'\), as the common point of the straight lines \(A'D'\) and \(B'C'\), must correspond to \(E\), the common point of the straight lines \(AD\) \NFolio{MB1}{268}and \(BC\). For the same reason \(F'\) must correspond to \(F\), and \(G'\) to \(G\).

\Figs{\OneFig{MB1_267.49}{49}}
Then draw the straight lines \(EF\), \(EG\), \(FG\) and \(E'F'\), \(E'G'\), \(F'G'\), and set
\[EF\cdot CD\equiv H,\quad EF\cdot AB\equiv I\]
etc.,
\[E'F'\cdot C'D'\equiv H',\quad E'F'\cdot A'B'\equiv I'\]
etc. Then \(H\) and \(H'\), \(I\) and \(I'\), etc., are corresponding points.

Just as in the preceding chapter, we can now go on without end joining the new points of intersection as they arise in both planes, and so find infinitely many corresponding points.

Now by \Go{en-1.2-s205}{§ 205}, repeatedly joining four points in a plane by straight lines lets us reach any given fifth point in the same plane, either directly or in the sense that we can find another point less than any prescribed distance from the fifth. So once the first four pairs of corresponding points \(A\) and \(A'\), \(\ldots\) have been chosen at will, we must be able to specify for each point \(P\) in one plane a corresponding point \(P'\) in the other. To do so we repeat in the other plane, starting from \(A'\), \(B'\), \(C'\), \(D'\), the same operation of drawing straight lines by which, starting from \(A\), \(B\), \(C\), \(D\), we can reach \(P\).

\SecKey{1.2-s219}§ 219. By \Go{en-1.2-s201}{§ 201}, every point \(P\) found by repeatedly joining the four points
\[A,\ B,\ C\text{ and }D\equiv aA+bB+cC\]
has an expression of the form
\[\varphi aA+\chi bB+\psi cC\]
where \(\varphi\), \(\chi\), \(\psi\) are coefficients that depend only on how the successive joins are made, independently of \(a\), \(b\), \(c\). Thus by what we just said, on setting
\[D'\equiv a'A'+b'B'+c'C'\]
we will have
\[P'\equiv\varphi a'A'+\chi b'B'+\psi c'C'\]
where \(\varphi\), \(\chi\), \(\psi\) have the same values as in the expression for \(P\). Conversely, every point of the plane \(ABC\) can be written
\[\equiv\varphi aA+\chi bB+\psi cC\]
\NFolio{MB1}{269}and found, given the values of \(\varphi\), \(\chi\), \(\psi\), simply by drawing straight lines, with the proviso that if the ratios of these coefficients are irrational, the number of lines to be drawn becomes infinite. We can therefore also define corresponding points barycentrically as follows when two plane figures stand in the relationship of collineation.

Let four arbitrary points \(A\), \(B\), \(C\), \(D\) of one plane, no three lying in a straight line, be assigned four arbitrary corresponding points \(A'\), \(B'\), \(C'\), \(D'\) in the other plane under the same condition. Then the point \(P'\) in the second plane corresponds to any other point \(P\) in the first if, on setting
\[\begin{aligned} D&\equiv aA+bB+cC,&\quad P&\equiv pA+qB+rC,\\ D'&\equiv a'A'+b'B'+c'C',&\quad P'&\equiv p'A'+q'B'+r'C' \end{aligned},\]
the following ratios hold:
\[\frac{p}{a}:\frac{q}{b}:\frac{r}{c}=\frac{p'}{a'}:\frac{q'}{b'}:\frac{r'}{c'}(=\varphi:\chi:\psi).\]

So we can also say that in the general expression for a point
\[\varphi aA+\chi bB+\psi cC\]
the quantities \(A\), \(B\), \(C\), \(a\), \(b\), \(c\) are constant for one and the same plane, while \(\varphi\), \(\chi\), \(\psi\) vary as we go from one point of the plane to another. Conversely, \(A\), \(B\), \(C\), \(a\), \(b\), \(c\) vary from one plane to another, while \(\varphi\), \(\chi\), \(\psi\) are constant for corresponding points of different planes.

\SecKey{1.2-s220}§ 220. \Sp{Additions}. \emph{a}) Once the four pairs of corresponding points \(A\) and \(A'\), \(B\) and \(B'\), \(C\) and \(C'\), \(D\) and \(D'\) are fixed, every other point \(P\) of the plane \(ABC\) will have one corresponding point \(P'\), and only one, in the plane \(A'B'C'\). For the points \(A\), \(B\), \(C\), \(D\), \(P\) give the ratios \(a:b:c\) and \(\varphi:\chi:\psi\), and the points \(A'\), \(B'\), \(C'\), \(D'\) give the ratios \(a':b':c'\). Consequently the ratios \(\varphi a':\chi b':\psi c'\) in the expression for \(P'\), and hence \(P'\) itself, are unambiguously determined.

\emph{b}) If in the expressions for two corresponding points
\[\varphi aA+\chi bB+\psi cC\text{ and }\varphi a'A'+\chi b'B'+\psi c'C'\]
the coefficients of one satisfy
\[\varphi a+\chi b+\psi c=0\]
it does not follow that we also have
\[\varphi a'+\chi b'+\psi c'=0.\]
So a point at infinity in one plane, that is, a \NFolio{MB1}{270}point we can take to be the intersection of two parallels, will in general have a corresponding point in the other plane that is not at infinity. Conversely, straight lines that intersect in one plane at \(P\) may have corresponding straight lines in the other plane that are parallel to one another.

\emph{c}) If \(\varphi\), \(\chi\), \(\psi\) denote given functions of one variable, then
\[\varphi aA+\chi bB+\psi cC\text{ and }\varphi a'A'+\chi b'B'+\psi c'C'\]
are the expressions for two corresponding lines. Since the coefficients in these expressions differ only in the constants by which \(\varphi\), \(\chi\), \(\psi\) are multiplied, it is clear that the order of the lines remains unchanged in the relationship of collineation as well. Thus a straight line corresponds to a straight line, as the definition given in \Go{en-1.2-s217}{§ 217} already requires. Further, the line corresponding to a line of the second, third, etc., order will likewise be of the second, third, etc., order. A given ellipse, however, can correspond to any other ellipse, as in affinity (\Go{en-1.2-s173}{§ 173}), and also to any hyperbola and any parabola. In other words, all three kinds of conic are related by a collineation. This is clear at once from the fact that the expression for any conic can be brought to the simple form
\[aA+bvB+cv^{2}C\]
(\Go{en-1.1-s61}{§ 61}, IV), while under the relationship of collineation both the points \(A\), \(B\), \(C\) and the coefficients \(a\), \(b\), \(c\) can vary from one figure to another.

\SecKey{1.2-s221}§ 221. In the general expression
\[\varphi aA+\chi bB+\psi cC\]
for a point belonging to the plane net formed from the four principal points
\[A,\ B,\ C\text{ and }aA+bB+cC\]
the quantities \(\varphi\), \(\chi\), \(\psi\) stood in rational ratios to one another. All the other ratios proved rational for the net were rational because they could be expressed as rational functions of ratios such as \(\varphi:\chi:\psi\). In the present investigation, which extends from the points of the net to all other points of the plane as well, the ratios \(\varphi:\chi:\psi\) need no longer be rational. What distinguishes them is that they keep their values from one plane to another. So we can draw the \NFolio{MB1}{271}conclusion that all ratios proved rational for the net are now constant from one plane to another. This entitles us to draw the following further conclusions:

1) By \Go{en-1.2-s204}{§ 204}, any four points \(I\), \(K\), \(L\), \(M\) of a plane net, no three lying in a straight line, can be taken as principal points. In other words, if
\[M\equiv iI+kK+lL\]
and we set any other point of the net as
\[P\equiv\iota iI+\varkappa kK+\lambda lL,\]
then the ratios \(\iota:\varkappa:\lambda\) are rational. Now let \(I\), \(\ldots\), \(M\), \(P\) denote five points of a plane in general, and \(I'\), \(\ldots\), \(M'\), \(P'\) the points corresponding to them in a figure related by a collineation. Then if we set
\[M'\equiv i'I'+k'K'+l'L',\]
we must have
\[P'\equiv\iota i'I'+\varkappa k'K'+\lambda l'L'.\]
Thus if two figures are related by a collineation by the definition given in \Go{en-1.2-s219}{§ 219}, they are so related with respect to the particular system of four pairs of corresponding points (\(A\) and \(A'\), \(\ldots\), \(D\) and \(D'\)), and can equally be treated as figures related by a collineation with respect to any other system of this kind (\(I\) and \(I'\), \(\ldots\), \(M\) and \(M'\)).

Systems each consisting of only four points in a plane can always be treated as related by a collineation, just as all triangles are affine to one another and all systems of only two points are similar to one another.

2) We saw in \Go{en-1.2-s202}{§ 202}, \emph{a}, that all cross-ratios of a plane net are rational. From this we conclude that cross-ratios between corresponding points of figures related by a collineation have equal values. So if \(A\), \(B\), \(C\), \(D\) are four points of one figure lying in a straight line, and \(A'\), \(\ldots\), \(D'\) are the corresponding points of the other figure, which therefore also lie in a straight line, then
\[(A,B,C,D)=(A',B',C',D')\]
and in general, if \(A\), \(\ldots\), \(F\) are any six points of one figure and \(A'\), \(\ldots\), \(F'\) are the corresponding points of the other, then by \Go{en-1.2-s190}{§ 190}
\[(A,B,CD,EF)=(A',B',C'D',E'F').\]

Set
\[AB\cdot CD\equiv M,\quad AB\cdot EF\equiv N\]
\NFolio{MB1}{272}and we have the ratios
\[\begin{aligned} AM:BM&=ACD:BCD,\\ AN:BN&=AEF:BEF; \end{aligned}\]
(cf. the proof of \Go{en-1.2-s188}{§ 188}). Hence
\[(A,B,CD,EF)=(A,B,M,N)=\frac{ACD}{CDB}:\frac{AEF}{EFB}\]
and we can put our theorem in plain terms:

\emph{Let the points of two planes correspond in such a way that any three points in a straight line in one plane correspond to three points likewise in a straight line in the other. Then if \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) denote any six points of the first plane, the ratio formed from the triangles}
\[\frac{ACD}{CDB}:\frac{AEF}{EFB}\]
\emph{is equal to the ratio formed in the same way from the six corresponding points of the other plane.}

For affine figures, of the two terms composing this ratio, which are themselves ratios, each term on its own, such as \(ACD:CDB\), is already constant from one figure to the other. And for equal figures, of the two terms of that latter ratio, each term on its own, such as \(ACD\), is likewise constant. The same observation will hold for figures related by a collineation in space and in straight lines. We can therefore treat affinity as a special case of the relationship of collineation, just as equality was a special case of affinity.

3) By \Go{en-1.2-s215}{§ 215} all the polygonal division ratios between corresponding points of figures related by a collineation are also equal.

Polygonal division ratios, like the cross-ratios above, can also be expressed as ratios between triangles. Take, for example, the triangle division ratio
\[\frac{BN}{NC}\cdot\frac{CO}{OA}\cdot\frac{AP}{PB}=\Delta.\]
Thus \(N\) is on a straight line with \(B\) and \(C\), \(O\) with \(C\) and \(A\), and \(P\) with \(A\) and \(B\). Draw three other straight lines at will in the plane of the triangle through \(N\), \(O\), and \(P\), and choose points \(D\), \(E\); \(F\), \(G\); and \(H\), \(I\) on them at will, so that
\[BC\cdot DE\equiv N,\quad CA\cdot FG\equiv O,\quad AB\cdot HI\equiv P.\]

\NFolio{MB1}{273}Since we then have
\[BN:NC=-BDE:DEC,\]
etc., it follows that
\[\Delta=-\frac{BDE}{DEC}\cdot\frac{CFG}{FGA}\cdot\frac{AHI}{HIB}.\]

In this ratio, \(A\), \(\ldots\), \(I\) can be any nine points in the plane. To prove that it equals the ratio formed in the same way from the corresponding points of a figure related by a collineation, we can also simply resolve it into a product of cross-ratios, just as we did with polygonal division ratios between points on a straight line in \Go{en-1.2-s216}{§ 216}, \emph{c}. We get
\[\begin{aligned} \Delta&=-\frac{BDE}{DEC}\cdot\frac{CFG}{FGB}\cdot\frac{BFG}{FGA}\cdot\frac{AHI}{HIB}\\ &=-(B,C,DE,FG)(B,A,FG,HI). \end{aligned}\]
The same can be done for quadrilateral division ratios, and so on.

4) The relationship of collineation between plane figures, according to \Go{en-1.2-s219}{§ 219}, consisted in the constancy of the ratios \(\varphi:\chi:\psi\) for each pair of corresponding points. The only way to express these ratios geometrically, too, is by cross-ratios. For from
\[D\equiv aA+bB+cC\text{ and }P\equiv\varphi aA+\chi bB+\psi cC\]
we have
\[a:b=-BCD:CDA\]
and
\[\varphi a:\chi b=-BCP:CPA,\]
hence
\[\varphi:\chi=(B,A,CP,CD)=(A,B,CD,CP),\]
and likewise
\[\chi:\psi=(B,C,AD,AP).\]

Consequently, we can also define the relationship of collineation directly by equality of the cross-ratios, so that two plane figures are related by a collineation if every ratio of the form
\[\frac{ACD}{CDB}:\frac{AEF}{EFB}\]
in one figure equals the ratio formed in the same way from the corresponding points of the other.

\SecKey{1.2-s222}§ 222. The relationship of collineation between figures in space, as between plane figures, consists in the mutual \NFolio{MB1}{274}correspondence of straight lines (\Go{en-1.2-s217}{§ 217}). It necessarily follows that a plane surface in one space corresponds to every plane in the other. For suppose \(A\), \(B\), \(C\), \(D\) are four points in a plane in one space and \(E\) is the intersection of \(AB\) and \(CD\) that exists under this assumption. If \(A'\), \(\ldots\), \(E'\) are the points corresponding to these five in the other space, then \(A'\), \(B'\), \(E'\) and \(C'\), \(D'\), \(E'\) will also lie on straight lines, and consequently \(A'\), \(B'\), \(C'\), \(D'\) will lie in a plane.

The geometric net will again serve to show clearly this correspondence by collineation, free of any other condition, between all the points of two spaces\Fn{Since each space must be thought of as unbounded and yet there is only \Sp{one} infinite space, we must imagine the two spaces passing through one another like two coincident infinite planes or straight lines, so that each point is the union of two points, one belonging to each space.}, and to work out the other relations that occur here.

For let \(A\), \(B\), \(C\), \(D\) be any four points that do not lie in a plane. Join them three at a time by planes. The planes intersect three at a time only at the four points themselves, and so they alone determine no further point. But if a fifth point \(E\) is added, lying in no plane with any three of the first four, then, by \Go{en-1.2-s214}{§ 214}, continuing to join points from this system of five yields infinitely many new points. We can also reach any given sixth point \(P\) exactly, or at least find another point infinitely close to \(P\), which can therefore be treated as identical with \(P\).

Now let \(A'\), \(B'\), \(C'\), \(D'\), \(E'\) be five other points, again with no four in a plane. Make them correspond to the first five in order, \(A'\) to \(A\), \(B'\) to \(B\), and so on. Imagine joining them three at a time by planes, and continuing to join them in the same way that led from \(A\), \(B\), \(C\), \(D\), \(E\) to \(P\). Then the point reached in the same way from \(A'\), \(B'\), \(C'\), \(D'\), \(E'\), call it \(P'\), will be the point corresponding to \(P\). So once the five points \(A\), \(\ldots\), \(E\) in one space and their five counterparts \(A'\), \(\ldots\), \(E'\) in the other are fixed, it is clear that for every sixth point in one space we must be able to specify a sixth point in the other that corresponds to it under the relationship of \NFolio{MB1}{275}collineation.

\SecKey{1.2-s223}§ 223. Let
\[E\equiv aA+bB+cC+dD,\quad P\equiv\varphi aA+\chi bB+\psi cC+\omega dD\]
as in \Go{en-1.2-s211}{§ 211}. The ratios of the coefficients \(\varphi\), \(\chi\), \(\psi\), \(\omega\) depend only on how we can reach \(P\) from \(A\), \(\ldots\), \(E\) by continuing to join points with planes. Thus if we set
\[E'\equiv a'A'+b'B'+c'C'+d'D'\]
in the other space, the point corresponding to \(P\) will be
\[P'\equiv\varphi a'A'+\chi b'B'+\psi c'C'+\omega d'D'.\]
Just as in \Go{en-1.2-s219}{§ 219}, then, we can also define systems of points in space related by a collineation by requiring that in the general expression for a point,
\[\varphi aA+\chi bB+\psi cC+\omega dD,\]
the points \(A\), \(B\), \(C\), \(D\) and the ratios of coefficients \(a:b:c:d\) remain constant only within one and the same system, whereas the ratios between the coefficients \(\varphi\), \(\chi\), \(\psi\), \(\omega\) remain constant only for corresponding points of different systems.

\SecKey{1.2-s224}§ 224. \Sp{Additions}. \emph{a}) From this definition of the relationship of collineation by barycentric formulas, it follows just as in \Go{en-1.2-s220}{§ 220}, \emph{a} and \emph{b}, that once the five points \(A'\), \(\ldots\), \(E'\) corresponding to \(A\), \(\ldots\), \(E\) have been chosen, at most one point of the other system can correspond to each sixth point of either system. It also follows that one of two corresponding points may lie at infinity while the other does not.

\emph{b}) If \(\varphi\), \(\chi\), \(\psi\), \(\omega\) are functions of one or two variables, then
\[\varphi aA+\chi bB+\psi cC+\omega dD\text{ and }\varphi a'A'+\chi b'B'+\psi c'C'+\omega d'D'\]
represent two curves in space or surfaces related by a collineation. By the same reasoning as in \Go{en-1.2-s220}{§ 220}, \emph{c}, they are therefore always of the same order. Accordingly, as above, a straight line corresponds to a straight line and a plane to a plane. Thus a system of straight lines in a plane corresponds to a system of straight lines that also lie in a plane. If several straight lines of one figure intersect at one and the same point, the corresponding lines of the other \NFolio{MB1}{276}figure do the same, though they can also be parallel, and conversely, a system of parallel straight lines corresponds to a system of straight lines that in general intersect at a point. A system of planes that intersect in parallel lines will in general correspond to a system of planes that pass through one and the same point, and a system of parallel planes to a system of planes that intersect in a common straight line.

\emph{c}) Surfaces of the second order, unlike curves of the second order, are not all related to one another by a collineation. In this respect they divide into two kinds, one comprising the ellipsoid, the elliptic hyperboloid, and the elliptic paraboloid, and the other the hyperbolic hyperboloid and the hyperbolic paraboloid.

To show this, first put the general expression for these surfaces
\[A+tB+uC+(it^{2}+ktu+lu^{2})D\]
(\Go{en-1.1-s110}{§ 110}) into a somewhat simpler form by writing the coefficient of \(D\),
\[=\frac{1}{4i}(2it+ku)^{2}+\frac{1}{4i}(4il-k^{2})u^{2},\]
as a sum of two squares. For this purpose set
\[2it+ku=2ix,\]
use it to eliminate \(t\), then take
\[C_{\prime}\equiv 2iC-kB\]
as the fundamental point in place of \(C\) and set also
\[(2i-k)u=2iy\]
and
\[\EqKey{en-eq-1246-1}(4il-k^{2})i=(2i-k)^{2}m.\tag*{1)}\]
This gives the expression
\[A+xB+yC_{\prime}+(ix^{2}+my^{2})D.\tag*{I)}\]

The expression for a surface related to it by a collineation is
\[aA'+bxB'+cyC'+d(ix^{2}+my^{2})D',\]
or, more simply, if we set
\[bx=av,\quad cy=aw\]
and
\[\EqKey{en-eq-1247-2}adi=b^{2}i',\quad adm=c^{2}m',\tag*{2)}\]
\[A'+vB'+wC'+(i'v^{2}+m'w^{2})D'.\tag*{II)}\]

\NFolio{MB1}{277}Now since \(a\), \(b\), \(c\), \(d\) can be chosen arbitrarily, it follows immediately from equations \Go{en-eq-1247-2}{2)} that the only relation between the constants \(i\) and \(m\) in expression I) and the constants \(i'\) and \(m'\) in II) is that the ratios \(i:m\) and \(i':m'\) must have the same sign. The absolute values of \(i'\) and \(m'\), on the other hand, are entirely independent of \(i\) and \(m\). But by \Go{en-eq-1246-1}{1)} the sign of \(i:m\) is the same as the sign of \(4il-k^{2}\), which is positive for the surfaces of the first kind named above and negative for those of the second kind (\Go{en-1.1-s110}{§ 110}). Thus the surfaces of the first kind are all related to one another by a collineation, and so are all the surfaces of the second kind. (See the \Sp{Note} to \Go{en-1.2-s179}{§ 179})

\SecKey{1.2-s225}§ 225. The reasoning in \Go{en-1.2-s221}{§ 221} applies here in full as well. There, all ratios whose values were rational for the net were equal between corresponding points of figures related by a collineation. We thus get the following results, entirely analogous to those found there.

1) The definition given in \Go{en-1.2-s223}{§ 223} of figures in space related by a collineation is not confined to any particular system of five pairs of corresponding points. If the relation noted there holds between \(P\) and \(P'\) when referred to \(A\) and \(A'\), \(\ldots\), \(E\) and \(E'\), a relation of the same kind will hold when \(P\) and \(P'\) are referred to any five other pairs of corresponding points (\Go{en-1.2-s212}{§ 212}, \emph{c}).

No relation of this kind yet exists between systems each consisting of only five points in space, and consequently there is always a relationship of collineation between them.

2) All cross-ratios (\Go{en-1.2-s212}{§ 212}, \emph{a}) and polygonal division ratios (\Go{en-1.2-s215}{§ 215}) between corresponding points of figures in space related by a collineation have equal values. Thus if \(A\), \(\ldots\), \(H\) are any eight points of one figure and \(A'\), \(\ldots\), \(H'\) their counterparts in the other, we have (\Go{en-1.2-s196}{§ 196}, \emph{b})
\[(A,B,CDE,FGH)=(A',B',C'D'E',F'G'H').\]
Set
\[E\equiv aA+bB+cC+dD\text{ and }AB\cdot CDE\equiv M.\]
Then
\[M\equiv aA+bB,\]
so that \(AM:MB\), or the ratio in which the straight line \(AB\) is divided by the plane \(CDE\),
\[=b:a=CDEA:BCDE.\]
\NFolio{MB1}{278}In the same way, setting
\[AB\cdot FGH\equiv N\]
gives
\[AN:NB=FGHA:BFGH.\]
This gives
\[(A,B,CDE,FGH)=\frac{ACDE}{CDEB}:\frac{AFGH}{FGHB},\]
and we have the following theorem.

\emph{If all the points in two spaces are put into correspondence in such a way that whenever three points in one space lie on a straight line, the corresponding points in the other space also lie on a straight line, then the ratio of the pyramids}
\[\frac{ACDE}{CDEB}:\frac{AFGH}{FGHB}\]
\emph{formed from any eight points \(A\), \(\ldots\), \(H\) in one space equals the ratio formed in the same way from the corresponding eight points in the other space.}

3) Of polygonal division ratios it should also be said that they, like cross-ratios, can be expressed by ratios between pyramids. For example, take the triangle division ratio denoted by \(\Delta\) in \Go{en-1.2-s221}{§ 221}, 3 and set
\[N\equiv BC\cdot DEF,\quad O\equiv CA\cdot GHI,\quad P\equiv AB\cdot KLM.\]
Then
\[BN:NC=BDEF:DEFC,\]
etc., and hence
\[\Delta=\frac{BDEF}{DEFC}\cdot\frac{CGHI}{GHIA}\cdot\frac{AKLM}{KLMB}.\]
Here, too, we can resolve such a ratio into cross-ratios. For we have
\[\begin{aligned} \Delta&=-\frac{BDEF}{DEFC}\cdot\frac{CGHI}{GHIB}\cdot\frac{BGHI}{GHIA}\cdot\frac{AKLM}{KLMB}\\ &=-(B,C,DEF,GHI)(B,A,GHI,KLM). \end{aligned}\]

4) Finally, for figures in space as for plane figures, the relationship of collineation can be defined by the equality of all cross-ratios between corresponding points. For here too the ratios \NFolio{MB1}{279}\(\varphi:\chi:\psi:\omega\), which were noted in the definition in \Go{en-1.2-s223}{§ 223} as constant from one figure to the other, can be expressed geometrically as cross-ratios. Thus we find
\[\varphi:\chi=(A,B,CDE,CDP),\]
etc.

\SecKey{1.2-s226}§ 226. For completeness, we must add a few words about the relationship of collineation between systems of points each confined to a single straight line. Since it is impossible to construct a net from points on one and the same straight line, there can be no definition in this case analogous to the one in which straight lines corresponded to one another for systems in planes and in space. But just as, for two corresponding straight lines in two planes or in two solid spaces, every cross-ratio on either line equaled the cross-ratio between the corresponding points on the other, so too for two isolated straight lines we must make the relationship of collineation between their points consist in the equality of the cross-ratios.

Thus if \(A\), \(B\), \(C\), \(D\), \(\ldots\) are several points on one straight line and \(A'\), \(B'\), \(\ldots\) are the corresponding points on the other, then, if these two systems are related by a collineation, we have
\[(A,B,C,D)=(A',B',C',D'),\]
etc. Or, equivalently, take \(A\), \(B\) as the fundamental points of one system and \(A'\), \(B'\) as those of the other, and set
\[C\equiv aA+bB,\quad C'\equiv a'A'+b'B'.\]
Then if one of the remaining points of the first system is
\[P\equiv\varphi aA+\chi bB,\]
the corresponding point of the second system must be
\[P'\equiv\varphi a'A'+\chi b'B'.\]
For it follows that
\[\varphi:\chi=(A,B,C,P)=(A',B',C',P').\]
And if \(Q\) and \(Q'\), \(R\) and \(R'\), \(S\) and \(S'\) are taken to correspond in the same way as \(P\) and \(P'\), then we also have
\[(P,Q,R,S)=(P',Q',R',S'),\]
as is clear already from \Go{en-1.2-s186}{§ 186}.

I would only recall that any systems each consisting of just three points on a straight line are to be regarded as related to each other by a collineation.

\ShortRule
\NFolio{MB1}{280}\Head{\HeadMark{1.2-h1260}{Construction of Figures Related by a Collineation}Construction of Figures Related by a Collineation}
\SecKey{1.2-s227}§ 227. \Sp{Problem}. Given a system of points on a straight line, construct a system related to it by a collineation.

\Sp{Solution}. In this problem and the next two, let \(A\), \(B\), \(\ldots\), \(P\), \(\ldots\) be the points that make up the given system and \(A'\), \(B'\), \(\ldots\), \(P'\), \(\ldots\) their respective counterparts in the system to be constructed.

Choose any three points \(A'\), \(B'\), \(C'\) on a straight line \(a'\), and place this line relative to the line \(a\) containing the given points \(A\), \(B\), \(\ldots\) so that \(A'\) coincides with \(A\). The two lines thus come to lie in one and the same plane. Now draw \(BB'\) and \(CC'\), which intersect at \(O\). For any other point \(P\) in the given system, the corresponding point \(P'\) is then the intersection of \(OP\) with \(a'\). The proof of this procedure follows directly from \Go{en-1.2-s189}{§ 189}.

\SecKey{1.2-s228}§ 228. \Sp{Addition}. If \(O\) (\Go{en-fig-MB1_280.50}{Fig. 50}) is chosen arbitrarily, the straight line \(a'\) can always be placed in either of two ways so that \(A'\), \(B'\), \(C'\) fall on \(OA\), \(OB\), \(OC\), respectively. Then \(P'\) is the intersection of \(OP\) with \(a'\), just as before. For the sides \(AA'\), \(A'B'\), \(B'B\), \(BA\) of the quadrilateral \(AA'B'B\) are cut by the straight line \(CC'\) at \(O\), \(C'\), \(O\), \(C\), respectively, and so (\Go{en-1.2-s199}{§ 199}, \emph{c}) we have
\[\frac{AO}{OA'}\cdot\frac{A'C'}{C'B'}\cdot\frac{B'O}{OB}\cdot\frac{BC}{CA}=1.\]
The ratio \(A'O:OB'\) is thus given by the proportion
\[\frac{AC}{CB}:\frac{A'C'}{C'B'}=\frac{AO}{OB}:\frac{A'O}{OB'},\]
and we can therefore draw a straight line parallel to the position sought for \(a'\). Let this parallel cut \(OA\) and \(OB\) at \(A''\) and \(B''\), respectively. Then \(OA'\) is the fourth proportional to \(A''B''\), \(A'B'\), and \(OA''\), which completely determines the position of \(a'\) in two ways, \NFolio{MB1}{281}since \(OA'\) can be laid off along \(OA\) on either side of \(O\).

\Figs{\OneFig{MB1_280.50}{50}}
\SecKey{1.2-s229}§ 229. \Sp{Problem}. Construct a system related by a collineation to a given system of points in a plane.

\Sp{Solution}. In the given system take the straight lines \(CA\) and \(CB\) as axes. Refer every other point of the system to them by joining it to \(B\) and \(A\) by straight lines and specifying their intersections with the axes \(CA\) and \(CB\). Thus for \(D\) let
\[CA\cdot BD\equiv M,\quad CB\cdot AD\equiv N,\]
and for \(P\) let
\[CA\cdot BP\equiv X,\quad CB\cdot AP\equiv Y.\]

In the same way, in the other system, which we imagine already constructed, take \(C'A'\) and \(C'B'\) as axes and project onto them from \(B'\) and \(A'\) the point \(D'\) and each of the remaining points \(P'\), setting
\[C'A'\cdot B'D'\equiv M',\quad C'B'\cdot A'D'\equiv N'\]
for \(D'\) and
\[C'A'\cdot B'P'\equiv X',\quad C'B'\cdot A'P'\equiv Y'\]
for \(P'\). Now choose \(A'\), \(B'\), \(C'\), \(D'\) at will, which also determines \(M'\) and \(N'\), corresponding to \(M\) and \(N\). Moreover, of the four points \(C'\), \(A'\), \(M'\), \(X'\) on the axis \(C'A'\), the first three correspond to \(C\), \(A\), \(M\) on \(CA\). By \Go{en-1.2-s227}{§ 227} we can therefore find the fourth point \(X'\) corresponding to \(X\), and likewise on the axis \(C'B'\), from \(C'\), \(B'\), \(N'\) in relation to \(C\), \(B\), \(N\), we can find the point \(Y'\) corresponding to \(Y\). This finally gives
\[P'\equiv A'Y'\cdot B'X'.\]

\SecKey{1.2-s230}§ 230. \Sp{Addition}. The simple means we used to construct a system related by a collineation to a given system of points on a straight line, which gave each nonarbitrary point of the new system by drawing a single straight line, suggests a question. Can an equally simple procedure be used to construct figures in planes related by a collineation? This much is easily seen. If two planes are placed arbitrarily with respect to one another and straight lines are drawn from the points of one plane to any point \(O\) outside both planes, the points where these lines meet the other \NFolio{MB1}{282}plane will form a system related by a collineation to the first set of points. For with this construction each straight line \(a\) of one plane corresponds to a straight line \(a'\) in the other, namely the line in which the other plane is cut by the plane through \(O\) and \(a\)\Fn{If we put the eye at \(O\), one system appears as a perspective image of the other. The image of a plane figure projected in perspective onto a plane is therefore always in a \Sp{relationship of collineation} with the figure. \NPar If the eye is assumed to be at infinity, the figure and its image are related by an \Sp{affinity}. If the two planes are parallel, there is \Sp{similarity}, and if in this case the eye is either at infinity or halfway between the two planes, there is \Sp{equality and similarity}.}. But conversely, if any four points \(A'\), .., \(D'\) in one plane are made to correspond to any four points \(A\), \(B\), \(C\), \(D\) in the other, can one plane always be placed with respect to the other so that the four straight lines \(AA'\), .., \(DD'\), and consequently every fifth line joining two points that correspond under the collineation with respect to \(A\), .., \(D\) and \(A'\), .., \(D'\), go through one and the same point \(O\)?

To look into this more closely, we will consider at first only the first three pairs of corresponding points. Let the sides of the triangles \(ABC\) and \(A'B'C'\) formed by them (\Go{en-fig-MB1_282.51}{Fig. 51}) be
\[BC=f,\quad CA=g,\quad AB=h;\quad B'C'=f',\quad C'A'=g',\quad A'B'=h'.\]

Assume further that the three straight lines \(AA'\), \(BB'\), \(CC'\) intersect at a point \(O\) and let
\[\begin{gathered}OA=x,\quad OB=y,\quad OC=z;\\ OA'=x',\quad OB'=y',\quad OC'=z'.\end{gathered}\]
Now consider the two pyramids with edges \(f\), \(g\), \(h\), \(x\), \(y\), \(z\) and \(f'\), \(\ldots\), \(z'\). We must express by equations that the solid angles formed by the edges \(x\), \(y\), \(z\) and \(x'\), \(y'\), \(z'\) can be made to coincide (or that the edges of one can be made to coincide with the backward extensions of the edges of the other). Consequently the plane angles \(yz\), \(zx\), \(xy\) are respectively equal to the angles \(y'z'\), etc. So in the triangles \(fyz\) and \(f'y'z'\) equate the cosines of the angles \(yz\) and \(y'z'\) expressed in terms of \NFolio{MB1}{283}the sides of the triangles. This gives
\[y'z'(y^{2}+z^{2}-f^{2})=yz(y'^{2}+z'^{2}-f'^{2}),\]
or after a slight reduction,
\[\EqKey{en-eq-1271-1}(yz'-y'z)(yy'-zz')=f^{2}y'z'-f'^{2}yz,\tag*{1)}\]
and likewise
\[\begin{gathered}(zx'-z'x)(zz'-xx')=g^{2}z'x'-g'^{2}zx,\\ (xy'-x'y)(xx'-yy')=h^{2}x'y'-h'^{2}xy,\end{gathered}\]
if we also equate the cosines of the angles \(zx\) and \(z'x'\), and of \(xy\) and \(x'y'\). These, then, are the required equations that the values of \(x\), \(y\), \(z\), \(x'\), \(y'\), \(z'\) must satisfy. Since there are three fewer equations than unknown quantities, any three of the unknowns can be chosen arbitrarily, provided we take care that the other three do not take imaginary values.

\Figs{\OneFig{MB1_282.51}{51}}
But this freedom is greatly restricted if we require a fourth pair of points chosen arbitrarily in the planes \(ABC\) and \(A'B'C'\), \(D\) and \(D'\), which we write as
\[dD=aA+bB+cC,\quad d'D'=a'A'+b'B'+c'C',\]
to lie on a straight line with \(O\). The equations needed for this condition can be found as follows. Since
\[OA=x,\quad OA'=x'\]
and hence
\[AO:OA'=-x:x',\]
etc., we have
\[\EqKey{en-eq-1273-2}O\equiv x'A-xA',\quad O\equiv y'B-yB',\quad O\equiv z'C-zC'.\tag*{2)}\]
Multiply these three expressions for \(O\) by \(\frac{a'}{x}\), \(\frac{b'}{y}\), \(\frac{c'}{z}\), respectively, and then add them. This gives
\[O\equiv a'\frac{x'}{x}A+b'\frac{y'}{y}B+c'\frac{z'}{z}C-d'D'.\]
Now the straight line \(D'O\) is to cut the plane \(ABC\) at the point \(D\), so we have
\[a'\frac{x'}{x}A+b'\frac{y'}{y}B+c'\frac{z'}{z}C\equiv D.\]
Comparison with the expression assumed above for \(D\) gives
\[\frac{x'}{x}:\frac{y'}{y}:\frac{z'}{z}=\frac{a}{a'}:\frac{b}{b'}:\frac{c}{c'}.\]
\NFolio{MB1}{284}The two equations contained in these ratios are the conditions we want. To combine them with equations \Go{en-eq-1271-1}{1)} above, set
\[\frac{a}{a'}:\frac{b}{b'}:\frac{c}{c'}=\alpha:\beta:\gamma\]
and
\[\EqKey{en-eq-1273-3}x'=\alpha ux.\tag*{3)}\]
This gives
\[y'=\beta uy,\quad z'=\gamma uz.\]

Here \(\alpha\), \(\beta\), \(\gamma\) are three numbers in given ratios, one of which can be chosen at will, say \(=1\). The number \(u\) is still unknown, though it too depends on this choice. Substituting these values for \(x'\), \(y'\), \(z'\) in equations \Go{en-eq-1271-1}{1)} gives
\[\EqKey{en-eq-1274-4}\left\{\begin{aligned}(\beta-\gamma)(\beta y^{2}-\gamma z^{2})u^{2}&=f'^{2}-\beta\gamma f^{2}u^{2},\\ (\gamma-\alpha)(\gamma z^{2}-\alpha x^{2})u^{2}&=g'^{2}-\gamma\alpha g^{2}u^{2},\\ (\alpha-\beta)(\alpha x^{2}-\beta y^{2})u^{2}&=h'^{2}-\alpha\beta h^{2}u^{2}.\end{aligned}\right.\tag*{4)}\]
We must now find values of the four unknowns \(u\), \(x\), \(y\), \(z\) that satisfy these three equations. The first of these unknowns, \(u\), can be expressed independently of the other three. For if we first divide the equations by \(\beta-\gamma\), \(\gamma-\alpha\), \(\alpha-\beta\), respectively, and then add them, we get
\[\frac{f'^{2}-\beta\gamma f^{2}u^{2}}{\beta-\gamma}+\frac{g'^{2}-\gamma\alpha g^{2}u^{2}}{\gamma-\alpha}+\frac{h'^{2}-\alpha\beta h^{2}u^{2}}{\alpha-\beta}=0.\]

It is also soon apparent that the value of \(u^{2}\) that follows from this must always be positive, so that \(u\) itself is always possible. For in the given triangles \(fgh\) and \(f'g'h'\), introduce the angles opposite the sides \(h\), \(h'\) in place of those sides, set these angles \(=\mu\), \(\mu'\), and hence set
\[h^{2}=f^{2}+g^{2}-2fg\cos\mu,\quad h'^{2}=f'^{2}+g'^{2}-2f'g'\cos\mu'.\]
Then we have
\[u^{2}=\frac{(\alpha-\gamma)^{2}f'^{2}+(\beta-\gamma)^{2}g'^{2}-2(\alpha-\gamma)(\beta-\gamma)f'g'\cos\mu'}{(\alpha-\gamma)^{2}\beta^{2}f^{2}+(\beta-\gamma)^{2}\alpha^{2}g^{2}-2(\alpha-\gamma)(\beta-\gamma)\alpha\beta fg\cos\mu}.\]

But the numerator of this fraction equals the square of the side of a triangle in which the other two sides
\[=(\alpha-\gamma)f',\quad (\beta-\gamma)g'\]
and the angle between them \(=\mu'\). The numerator is therefore always positive, and for the same reason so is the denominator.

\NFolio{MB1}{285}Once we have found \(u\), we can always choose one of the three lines \(x\), \(y\), \(z\), for instance \(x\), in countless ways so that equations \Go{en-eq-1274-4}{4)} give the other two lines definite real values. Equations \Go{en-eq-1273-3}{3)} then give us \(x'\), \(y'\), \(z'\) as well, and we can construct the figure.

Our problem, then, can in general always be solved and in infinitely many ways. To find the geometrical connection between these solutions, observe that the number \(u\), which cannot be chosen at will, also gives the line in which the planes \(ABC\) and \(A'B'C'\) must intersect. For brevity, call the planes \(\varepsilon\) and \(\varepsilon'\). Formulas \Go{en-eq-1273-2}{2)} combined with \Go{en-eq-1273-3}{3)} give
\[(1-\beta u)O=B'-\beta uB,\quad (1-\gamma u)O=C'-\gamma uC,\]
from which, on eliminating \(O\), we have
\[\frac{\beta}{1-\beta u}B-\frac{\gamma}{1-\gamma u}C\equiv\frac{1}{1-\beta u}B'-\frac{1}{1-\gamma u}C'\]
\(\equiv\) the intersection of the lines \(BC\) and \(B'C'\). Likewise the intersection of \(CA\) with \(C'A'\)
\[\equiv\frac{\alpha}{1-\alpha u}A-\frac{\gamma}{1-\gamma u}C\equiv\frac{1}{1-\alpha u}A'-\frac{1}{1-\gamma u}C'.\]

Since these two points (and also the four other points \(AB\cdot A'B'\), \(AD\cdot A'D'\), \(BD\cdot B'D'\), \(CD\cdot C'D'\)) clearly lie on the line of intersection of the planes \(\varepsilon\) and \(\varepsilon'\), the expression for this line in terms of \(A\), \(B\), \(C\) is
\[\frac{\alpha}{1-\alpha u}A+\frac{\beta v}{1-\beta u}B-\frac{\gamma(1+v)}{1-\gamma u}C,\]
and in terms of \(A'\), \(B'\), \(C'\) it is
\[\frac{1}{1-\alpha u}A'+\frac{w}{1-\beta u}B'-\frac{1+w}{1-\gamma u}C',\]
where \(v\) and \(w\) are the variables.

Thus if the two planes have the required position with respect to one another, they will intersect in this line. Any angle of intersection is possible. This already follows from the fact that \(x\) can always be chosen arbitrarily, but a simple geometric argument also shows it. For if the two lines \(AA'\) and \(BB'\) meet at one position of the planes \(\varepsilon\) and \(\varepsilon'\), they will go on meeting even if one or both planes are rotated about their line of intersection \(\varepsilon\varepsilon'\) as an axis. The reason is \NFolio{MB1}{286}that if \(AA'\) and \(BB'\) meet, \(AB\) and \(A'B'\) must meet on \(\varepsilon\varepsilon'\), and conversely. For the same reason any other pair among the four lines \(AA'\), \(\ldots\), \(DD'\) will also go on meeting if they do so in the initial position of the two planes. By the reasoning used in \Go{en-1.2-s208}{§ 208}, the four lines \(AA'\), \(\ldots\), \(DD'\) must therefore always meet at one point \(O\), which itself moves as the planes turn about their axis\Fn{It is easy to prove that if just one plane is taken as movable, the point \(O\) describes a circle perpendicular to the axis \(\varepsilon\varepsilon'\).}.

Since we found \(u^{2}\) instead of finding \(u\) directly, \(u\) has two equal and opposite values. Hence there will be a second line in which the two planes can intersect and still satisfy the problem. The expressions for this second line are found by substituting \(-u\) for \(u\) in the expressions for the first. Geometrically, we can derive the second line from the first by laying off on the four lines \(OA\), \(\ldots\), \(OD\) the segments \(OA'\), \(\ldots\), \(OD'\) from \(O\) to the opposite side, to \(A''\), \(\ldots\), \(D''\), so that
\[A''A'=2OA',\]
etc. For then the system of four points \(A''\), \(\ldots\), \(D''\) will also lie in a plane and will be equal and similar to the system of four points \(A'\), \(\ldots\), \(D'\). This plane will therefore represent the plane \(\varepsilon'\) in a different position, one obviously parallel to the first. The intersection of the plane \(\varepsilon'\) in this second position with the plane \(\varepsilon\), which has stayed fixed, will be the second line we seek. So in each of the two planes the second line must likewise be parallel to the first. The parallelism of the two lines can also be seen by finding their point at infinity (\Go{en-1.1-s41}{§ 41}). From the expressions for the lines given above, the expression for this point in terms of \(A\), \(B\), \(C\) is
\[\left(\frac{1}{\beta}-\frac{1}{\gamma}\right)A+\left(\frac{1}{\gamma}-\frac{1}{\alpha}\right)B+\left(\frac{1}{\alpha}-\frac{1}{\beta}\right)C,\]
and in terms of \(A'\), \(B'\), \(C'\) it is
\[(\beta-\gamma)A'+(\gamma-\alpha)B'+(\alpha-\beta)C'.\]
It is therefore entirely independent of \(u\) and so stays the same whether \(u\) is taken positive or negative.

\NFolio{MB1}{287}The result of the investigation so far is therefore as follows.

\emph{Given two planes \(\varepsilon\) and \(\varepsilon'\) and four points in each, \(A\), \(B\), \(C\), \(D\) in \(\varepsilon\) and \(A'\), \(\ldots\), \(D'\) in \(\varepsilon'\), we can in general always place the planes relative to one another in infinitely many ways so that the four lines \(AA'\), \(BB'\), \(CC'\), \(DD'\) intersect at a single point. For in each plane we can draw two parallel lines, the parallels \(p\) and \(q\) in \(\varepsilon\), \(p'\) and \(q'\) in \(\varepsilon'\), with the following property. Join the four points in each plane separately in pairs by (six) straight lines and determine the intersections of these straight lines with the two parallels of that plane. Then the system of six intersections with \(p\) is equal and similar to the system of corresponding intersections with \(p'\), and likewise the system of six points on \(q\) to that of six points on \(q'\). Now put the two planes in a position in which the six points on \(p\) coincide with their counterparts on \(p'\), or the six points on \(q\) with their counterparts on \(q'\). Then whatever the angle of inclination of the planes (they can even coincide), the four lines \(AA'\), \(\ldots\), \(DD'\) will meet at a point.}

\Sp{Notes}. It follows from this result that, in general, either of any two plane quadrilaterals, and hence either of any two plane figures related by a collineation, can always be regarded as a perspective image of the other.

One case that deserves special mention here is when the two figures \(A..D\) and \(A'..D'\) are related by an \Sp{affinity}. Then (\Go{en-1.2-s145}{§ 145})
\[a:b:c=a':b':c',\]
from which the calculations above in turn give
\[\alpha=\beta=\gamma;\quad f:g:h=f':g':h';\quad x:y:z=x':y':z'.\]
Thus if \(A..D\) and \(A'..D'\) are affine figures, they must also be similar to one another and their planes must be placed parallel to each other for the four lines \(AA'\), \(\ldots\) to meet. But if the figures are merely affine to one another, it is either quite impossible for the four lines to meet or at best possible for them to meet at infinity, that is, for them to be parallel to one another. For it can be shown that the corresponding vertices of two triangles \(ABC\) and \(A'B'C'\) can be joined by parallel lines, and consequently that one of two affine figures \(A..D..\) and \(A'..D'..\) can be regarded as the projection of the other by parallel lines, only if, with \(f\), \(g\), \(h\), \(f'\), \(\ldots\) taken in their previous sense and
\[f'^{2}-f^{2}=i,\quad g'^{2}-g^{2}=k,\quad h'^{2}-h^{2}=l\]
set,
\[i^{2}+k^{2}+l^{2}-2(kl+li+ik)\]
is a positive quantity.

\SecKey{1.2-s231}\NFolio{MB1}{288}§ 231. \Sp{Problem}. Construct a system related by a collineation to a given system of points in space.

\Sp{Solution}. Let \(A\), \(\ldots\), \(E\) be five points of the given system, no four of which lie in a plane. Take the lines \(DA\), \(DB\), \(DC\) as axes, hence \(D\) as their common origin and \(A\), \(B\), \(C\) as their endpoints. Refer every other point of the system to the axes by specifying, for each axis, the point where it is cut by a plane drawn through the endpoints of the other two axes and the point to be determined. Accordingly let \(E\) be determined by
\[DA\cdot BCE\equiv M,\quad DB\cdot CAE\equiv N,\quad DC\cdot ABE\equiv O,\]
and \(P\) by
\[DA\cdot BCP\equiv X,\quad DB\cdot CAP\equiv Y,\quad DC\cdot ABP\equiv Z.\]
Imagine the same procedure repeated in the other system, and denote the points corresponding to \(M\), \(N\), \(O\), \(X\), \(\ldots\) by \(M'\), \(N'\), \(O'\), \(X'\), \(\ldots\), so that
\[M'\equiv D'A'\cdot B'C'E',\]
etc.

Now choose \(A'\), \(B'\), \(\ldots\), \(E'\) at will, though so that no four of them lie in a plane. Then, of the four points \(D'\), \(A'\), \(M'\), \(X'\), which lie on a straight line and correspond to the given points \(D\), \(A\), \(M\), \(X\), the first three are also known. We can therefore find the fourth, \(X'\), by \Go{en-1.2-s227}{§ 227}. In the same way we also find \(Y'\) and \(Z'\) on the straight lines \(D'B'N'Y'\) and \(D'C'O'Z'\), which finally gives \(P'\) as the common intersection of the three planes \(B'C'X'\), \(C'A'Y'\), \(A'B'Z'\).

\SecKey{1.2-s232}§ 232. \Sp{Addition}. The proof of this construction and of the procedure for plane figures in \Go{en-1.2-s229}{§ 229} rests on the fact that in two plane figures related by a collineation, any four points of one, taken by themselves, are in general entirely independent of the four corresponding points of the other. Likewise, in two figures in space related by a collineation there is as yet no relation between any five points of one and the corresponding five of the other. Finally, the two or three cross-ratios that completely determine each other point of the given figure relative to the first four or five points have been made equal in value in the figure to be constructed.

\NFolio{MB1}{289}If, instead of choosing the first four or five points of the figure to be constructed at will, we make them, as a system on their own, stand in one of the closer relationships already defined to the first four or five points of the given figure, then clearly the whole figure constructed by the rules just given will stand in the same closer relationship to the given figure. If, for example, in constructing a plane figure related by a collineation, we make the quadrilateral \(A'B'C'D'\) similar to the quadrilateral \(A..D\), there will also be similarity between the figures as a whole.

Finally, the same will hold for systems on straight lines related by a collineation. If a closer relationship holds between three points of one system and the corresponding three points of the other, it will extend to the whole systems as well.

\ShortRule
\Head{\HeadMark{1.2-h1293}{Chapter Eight. On Problems Arising from the Relationship of Collineation}Chapter Eight.\NL On Problems Arising from the Relationship of Collineation.}
\SecKey{1.2-s233}§ 233. \Sp{Theorem}. \emph{Given a system of \(n\) points on a straight line, in a plane, or in space, and given any \(n-3\), \(2n-8\), \(3n-15\) independent cross-ratios and polygonal division ratios, respectively, formed from the points, we can find all the remaining ratios.}

\Sp{Proof}. The first case, in which the points are on a straight line and the given ratios are cross-ratios, was already proved in \Go{en-1.2-s187}{§ 187}. That the theorem also holds for polygonal division ratios follows from \Go{en-1.2-s216}{§ 216}, \emph{c}.

In the second case, if the points lie in a plane, take four points of the system, \(A\), \(\ldots\), \(D\), no three of which lie on a straight line, and establish the relation
\[aA+bB+cC\equiv D\]
as in \Go{en-1.2-s219}{§ 219}. \NFolio{MB1}{290}Bring the expression for each of the remaining \(n-4\) points to the form
\[\varphi aA+\chi bB+\psi cC,\]
so that two ratios such as \(\varphi:\chi\) and \(\chi:\psi\) determine each of these points relative to the first four, and consequently \(2(n-4)\) such ratios determine all \(n-4\) points. By \Go{en-1.2-s221}{§ 221}, however, all the cross-ratios and polygonal division ratios of the system are functions of these \(2n-8\) ratios. It must therefore be possible to find any other ratio of this kind from any \(2n-8\) independent cross-ratios and polygonal division ratios of the system.

Finally, the proof for the third case goes the same way. Set
\[E\equiv aA+\ldots+dD,\]
and each of the remaining \(n-5\) points, \(F\), \(G\), \(\ldots\), is determined by three ratios such as \(\varphi:\chi\), \(\chi:\psi\), \(\psi:\omega\), and consequently all \(n-5\) points are determined by \(3(n-5)\) such ratios relative to the first five. But all the cross-ratios and polygonal division ratios that occur in the system can be expressed as functions of these ratios (\Go{en-1.2-s225}{§ 225}).

\SecKey{1.2-s234}§ 234. \Sp{Additions}. \emph{a}) For a system of 4, 5, 6, 7, 8, 9, \(\ldots\) points in a plane, 0, 2, 4, 6, 8, 10, \(\ldots\) cross-ratios (and polygonal division ratios) must therefore be given if we are to determine all the others.

For a system of just four points in a plane, then, no cross-ratio is yet required as given. That is, all the cross-ratios formed by joining the four points by straight lines and continuing to join the resulting points of intersection as far as we wish depend only on how the points are joined, as we know already from \Go{en-1.2-s202}{§ 202}, \emph{a}. All such cross-ratios also have rational values.

If we similarly construct a geometric net from five points in a plane instead of four, knowing how to join points to get from the five given points to those forming a cross-ratio is no longer enough to determine all the cross-ratios that occur. Any two independent cross-ratios must be given as well. In the geometric net based on six points chosen arbitrarily in a plane, \NFolio{MB1}{291}from any four independent cross-ratios we can derive the values of all the others, and so on.

The reader will already have noticed that the theorem just explained generalizes the one proved in \Go{en-1.2-s192}{§ 192}. There we dealt only with the cross-ratios formed on and by the lines themselves in a system of \(n\) straight lines in a plane. Here a system of \(n\) points in a plane likewise determines only \(n\) independent straight lines, but the calculation can be extended from these to all the lines of the net that can be constructed from \(n\) points.

\emph{b}) Similar remarks can be made about the theorem of the last section as far as it concerns systems in space. There it appears as an extension of the theorem in \Go{en-1.2-s194}{§ 194}. For a system of 5, 6, 7, 8, 9, \(\ldots\) points, the numbers of cross-ratios required are 0, 3, 6, 9, 12, \(\ldots\).

\ShortRule
\Head{\HeadMark{1.2-h1304}{The Abbreviated Barycentric Calculus}The Abbreviated Barycentric Calculus}
\SecKey{1.2-s235}§ 235. The relationship of collineation is a generalization of affinity, and everything a figure has in common with one related to it by a collineation is also shared by every figure affine to it. Moreover, all problems arising from affinity can be solved with the help of the barycentric calculus. So all problems based on the relationship of collineation must be ones we can express and solve by means of barycentric formulas as well. But in this latter kind of problem the barycentric calculation can be shortened considerably by letting the coefficients of the points consist only of numbers that stay the same in every figure related to the given one by a collineation. To the same extent that the more complicated relations seem to make the inquiry harder on the one hand, shortening the formulas makes it easier on the other.

The purpose of this abbreviated calculus is therefore to work out all the properties a figure has in common with every figure related to it by a collineation, simply in virtue of that relation. The only ratios of magnitudes at issue in problems to be solved and theorems to be proved by this calculus are \NFolio{MB1}{292}cross-ratios and polygonal division ratios. And if we are investigating only figures bounded by straight lines and plane surfaces, the only conditions at issue are such things as three or more points lying on a straight line, two or more straight lines meeting at a point, three or more planes meeting in a straight line, and the like. The abbreviated calculus can no more take account of simple ratios between segments of a straight line, parts of a plane area, or parts of space than it can single out the cases in which the point of intersection of straight lines or the line of intersection of planes is at infinity, so that those straight lines or planes are parallel (\Go{en-1.2-s220}{§ 220}, \emph{b}, and \Go{en-1.2-s224}{§ 224}, \emph{a}, \emph{b}).

We will now go through the three kinds of spatial extension one by one, beginning with the straight line.

\SecKey{1.2-s236}§ 236. Take a system of points \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) lying on a straight line. With \(A\) and \(B\) as fundamental points, let the remaining points be determined by the equations
\[\begin{gathered}aA+bB+cC=0,\quad \delta aA+\delta'bB+dD=0,\\ \varepsilon aA+\varepsilon'bB+eE=0,\end{gathered}\]
etc., so that
\[a+b+c=0,\quad \delta a+\delta'b+d=0,\]
etc. Then, by \Go{en-1.2-s226}{§ 226}, the ratios \(\delta:\delta'\), \(\varepsilon:\varepsilon'\), etc., are the only ones this system of points has in common with all other systems related to it by a collineation, while the ratio \(a:b\) varies from one such system to another. Accordingly, leave out for now the coefficients \(a\), \(b\) and the coefficients \(c\), \(d\), \(e\), \(\ldots\) that depend on them, since they will no longer enter the calculation, and write
\[A+B+C=0,\quad \delta A+\delta'B+D=0,\quad \varepsilon A+\varepsilon'B+E=0,\]
etc. Or more simply, since we could have used \(\delta:1\), \(\varepsilon:1\), etc., in place of \(\delta:\delta'\), \(\varepsilon:\varepsilon'\), etc., from the outset, write
\[A+B+C=0,\quad \delta A+B+D=0,\quad \varepsilon A+B+E=0,\]
etc.

Strictly speaking, then, in these new equations the letters \(A\), \(B\), \(C\), \(\ldots\) no longer stand, as they did before, for the points \(A\), \(B\), \(C\), \(\ldots\) alone (or, more precisely, for the segments \(AA'\), \(BB'\), \(CC'\), \(\ldots\), \Go{en-1.1-s13}{§ 13}). They stand for these points each with a certain coefficient \NFolio{MB1}{293}\(a\), \(b\), \(c\), \(\ldots\) that stays constant throughout the calculation. Clearly we can perform the same algebraic operations with equations like these as with the previous ones. By successively eliminating the points \(A\) and \(B\), we can derive an equation between any three other points of the system, for example
\[\begin{gathered}(1-\delta)A+C-D=0,\quad (1-\varepsilon)A+C-E=0,\\ (\delta-\varepsilon)C-(1-\varepsilon)D+(1-\delta)E=0,\end{gathered}\]
etc. But the only ratios we may infer from these equations are those that are functions solely of the coefficients \(\delta\), \(\varepsilon\), \(\ldots\) we have retained, so only cross-ratios and polygonal division ratios. For in these ratios the coefficients \(a\), \(b\), \(c\), \(\ldots\) would have dropped out of their own accord in the end even if we had kept them to begin with.

Suppose, for example, that we want the value of the cross-ratio \((C,\penalty300  D,\penalty300  A,\penalty300  E)\). The equations needed are those between \(C\), \(D\), \(A\) and \(C\), \(D\), \(E\), namely
\[C-D+(1-\delta)A=0,\quad (\delta-\varepsilon)C-(1-\varepsilon)D+(1-\delta)E=0.\]
From the first we get
\[\begin{gathered}CA:AD=-1:1,\\{} [\text{or rather }=-d:c],\end{gathered}\]
from the second
\[\begin{gathered}CE:ED=-(1-\varepsilon):(\delta-\varepsilon),\\{} [\text{or rather }=-d(1-\varepsilon):c(\delta-\varepsilon)],\end{gathered}\]
and by combining these proportions,
\[(C, D, A, E)=\frac{\delta-\varepsilon}{1-\varepsilon}.\]

If we are also to find the value of the triangle division ratio
\[\frac{AB}{BC}\cdot\frac{CD}{DE}\cdot\frac{EF}{FA},\]
it is easy to see, first, that the coefficients \(b\), \(d\), \(f\) of the points \(B\), \(D\), \(F\) do not enter at all. Second, multiplying \(AB:BC\) by \(CD:DE\) removes the coefficient \(c\), and multiplying this in turn by \(EF:FA\) makes both \(e\) and \(a\) drop out.

In this way we can express every cross-ratio and polygonal division ratio between the points of the system as a function of the coefficients \(\delta\), \(\varepsilon\), \(\ldots\). These coefficients themselves are simply the values of the cross-ratios \((A,\penalty300  B,\penalty300  C,\penalty300  D)\), \((A,\penalty300  B,\penalty300  C,\penalty300  E)\), etc. (\Go{en-1.2-s226}{§ 226}).

\SecKey{1.2-s237}\NFolio{MB1}{294}§ 237. To find these compound ratios without having to write down the values of each simple ratio, we can use the following rule, which follows readily from what precedes. For each simple ratio, such as \(AB:BC\), find the equation reduced to zero between its three points, \(A\), \(B\), \(C\). Also put the points in the order in which they occur in the ratio itself, so here \(A\) first, then \(B\), and finally \(C\). Then the product of the coefficients of the last points in all the equations divided by the product of the coefficients of all the first points is the value sought for the polygonal division ratio.

The same rule works for finding the value of a cross-ratio \((I,\penalty300  K,\penalty300  L,\penalty300  M)\) by treating it as a digon division ratio \((IL:LK)(KM:MI)\). Thus find the equations between \(I\), \(L\), \(K\) and between \(K\), \(M\), \(I\), namely
\[\begin{gathered}\iota I+\lambda L+\varkappa K=0,\\ \varkappa'K+\mu M+\iota'I=0.\end{gathered}\]
Or, equivalently, express each of the two points of division \(L\), \(M\) in terms of the two endpoints \(I\), \(K\), taking \(L\) in terms of \(I\) and \(K\), and \(M\) in terms of \(K\) and \(I\), so that
\[\begin{gathered}\iota I+\varkappa K\equiv L,\\ \varkappa'K+\iota'I\equiv M.\end{gathered}\]
We have at once
\[(I, K, L, M)=\varkappa\iota':\iota\varkappa'.\]

\SecKey{1.2-s238}§ 238. Now take \(n\) points \(A\), \(B\), \(C\), \(D\), \(\ldots\), \(N\) on a straight line. If \(n-3\) independent cross-ratios and polygonal division ratios formed from the points are given and we are to find one of the remaining ratios from them (\Go{en-1.2-s233}{§ 233}), set
\[A+B+C=0,\quad \delta A+B+D=0,\quad \ldots,\quad \nu A+B+N=0.\]
From this find the values of the \(n-3\) given ratios and of the one sought as functions of the \(n-3\) coefficients \(\delta\), \(\varepsilon\), \(\ldots\), \(\nu\). This gives a system of \(n-2\) equations. Eliminating the \(n-3\) auxiliary quantities \(\delta\), \(\varepsilon\), \(\ldots\), \(\nu\) gives an equation between the \(n-3\) given ratios and the one sought, and so we can express the latter in terms of the values of the former.

\NFolio{MB1}{295}\Sp{Example}. For a system of six points \(A\), \(\ldots\), \(F\) on a straight line, the \(6-3=3\) triangle division ratios
\[\begin{aligned}(BC:CA)(AE:EF)(FD:DB)&=p\\ (DE:EC)(CA:AB)(BF:FD)&=q\\ (FA:AE)(EC:CD)(DB:BF)&=r\end{aligned}\]
are given. Find the triangle division ratio
\[(AD:DC)(CF:FE)(EB:BA)=x.\]
Set
\[\begin{aligned}A+B+C&=0,\quad &\delta A+B+D&=0,\\ \varepsilon A+B+E&=0,\quad &\zeta A+B+F&=0.\end{aligned}\]

First, to express the values of \(p\), \(q\), \(r\), \(x\) in terms of \(\delta\), \(\varepsilon\), \(\zeta\), form the groups of equations by the rule given in the last section, for \(p\)
\[\begin{array}{rrr}B+&C+&A=0,\\ (\zeta-\varepsilon)A-&E+&F=0,\\ \delta F-&\zeta D+&(\delta-\zeta)B=0;\end{array}\]
and for \(q\)
\[\begin{array}{rrr}-(1-\varepsilon)D+&(1-\delta)E+&(\delta-\varepsilon)C=0,\\ C+&A+&B=0,\\ (\delta-\zeta)B+&\delta F-&\zeta D=0,\end{array}\]
from which we get
\[p=\frac{\delta-\zeta}{\delta(\zeta-\varepsilon)},\quad q=\frac{(\delta-\varepsilon)\zeta}{(1-\varepsilon)(\delta-\zeta)}.\]

In the same way we get
\[r=\frac{\delta(1-\varepsilon)}{\zeta(\delta-1)},\quad x=\frac{\varepsilon(\zeta-1)}{(\delta-1)(\zeta-\varepsilon)},\]
and all that remains is to eliminate \(\delta\), \(\varepsilon\), \(\zeta\) from these four equations. Notice for this purpose that in each of the fractions expressing \(p\), \(q\), \(r\), the sum of the numerator and denominator is always the same, namely
\[\delta-\zeta+\delta(\zeta-\varepsilon)=v.\]
Hence with this sum denoted by \(v\) we can write
\[\begin{gathered}p=\frac{v}{\delta(\zeta-\varepsilon)}-1,\quad q=\frac{v}{(1-\varepsilon)(\delta-\zeta)}-1,\\ r=\frac{v}{\zeta(\delta-1)}-1\end{gathered}.\]
\NFolio{MB1}{296}\Fn{It follows that for \(v=0\) each of the three quantities \(p\), \(q\), \(r\), and hence also their product, reduces to \(-1\). Indeed, we find that this product is
\[pqr=(FA:AB)(BC:CD)(DE:EF)=\frac{\delta-\varepsilon}{(\zeta-\varepsilon)(\delta-1)}=\frac{v}{(\zeta-\varepsilon)(\delta-1)}-1.\]
} For brevity, then, set
\[\frac{1}{1+p}=p',\quad \frac{1}{1+q}=q',\quad \frac{1}{1+r}=r'.\]
This gives
\[vp'=\delta(\zeta-\varepsilon),\quad vq'=(1-\varepsilon)(\delta-\zeta),\quad vr'=\zeta(\delta-1),\]
from which we further find
\[\begin{gathered}v(1-q'-r')=\zeta(1-\varepsilon),\quad v(1-r'-p')=\delta(1-\zeta),\\ v(1-p'-q')=\varepsilon(\delta-\zeta).\end{gathered}\]
Hence if we divide the product of these three equations by the product of the preceding three, we get
\[\frac{(1-q'-r')(1-r'-p')(1-p'-q')}{p'q'r'}=\frac{\varepsilon(1-\zeta)}{(\zeta-\varepsilon)(\delta-1)}=-x,\]
or, if \(p'\), \(q'\), \(r'\) are expressed in terms of \(p\), \(q\), \(r\) again,
\[x=\frac{(1-qr)(1-rp)(1-pq)}{(1+p)(1+q)(1+r)}.\]

If, for example, we set \(p=-2\), \(q=-2\), \(r=-\frac{5}{4}\), this gives \(x=27\). These values hold for
\[AB=BC=CD=DE=EF.\]

\ShortRule
\SecKey{1.2-s239}§ 239. Let us now consider a system of points \(A\), \(B\), \(\ldots\) lying in a plane. Taking \(A\), \(B\), \(C\) as fundamental points, let the equations for the remaining points be
\[\begin{gathered}aA+bB+cC+dD=0,\\ \varepsilon aA+\varepsilon'bB+\varepsilon''cC+eE=0,\\ \zeta aA+\zeta'bB+\zeta''cC+fF=0,\end{gathered}\]
and so on, so that
\[a+b+c+d=0,\quad \varepsilon a+\varepsilon'b+\varepsilon''c+e=0,\]
etc. Since for the moment we want to consider only the properties that this system has in common with a system related to it by a collineation, simply in virtue of that relation, and since only the ratios \(\varepsilon:\varepsilon':\varepsilon''\), \(\zeta:\zeta':\zeta''\), etc., stay unchanged (\Go{en-1.2-s219}{§ 219}), we again omit the coefficients \(a\), \(b\), \(c\), \(d\), \(e\), \(f\), \(\ldots\). Moreover, since it is only the mutual ratios \NFolio{MB1}{297}of \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\) that matter, rather than their absolute values, we set \(\varepsilon''=1\), and likewise \(\zeta''=1\), etc., and write those equations in the following simplest possible form,
\[\begin{aligned}A+B+C+D&=0,\\ \varepsilon A+\varepsilon'B+C+E&=0,\\ \zeta A+\zeta'B+C+F&=0,\end{aligned}\]
and so on.

To use these equations correctly we need only think of \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\), just as in \Go{en-1.2-s236}{§ 236}, as standing for points each coupled with a certain coefficient that stays unchanged throughout the calculation, rather than points alone. Again, it follows that calculation with these equations is exactly the same as with the original, unabbreviated equations. By successively eliminating the fundamental points \(A\), \(B\), \(C\), we can derive an equation between any four other points of the system.

\SecKey{1.2-s240}§ 240. Taking \(A\), \(B\), \(C\) in the sense just specified, \(\varepsilon A+\varepsilon'B\) denotes a point of the straight line \(AB\) (whose position relative to \(A\) and \(B\) is fully determined only by compounding the ratio \(\varepsilon:\varepsilon'\) with the ratio of the omitted coefficients, \(a:b\)). Likewise, \(C+E\) is a certain point on \(CE\) (specifically the point \(cC+eE\), which need not be the midpoint (\Go{en-1.1-s30}{§ 30})). Now since
\[\varepsilon A+\varepsilon'B+C+E=0,\]
it follows that
\[\varepsilon A+\varepsilon'B=-(C+E)\]
\(\equiv\) the intersection of the straight lines \(AB\) and \(CE\). Call it \(P\). We can then set
\[\varepsilon A+\varepsilon'B=-C-E=P\]
without giving \(P\) any coefficient other than unity, by thinking of the coefficient \(P\) should properly have,
\[[\varepsilon a+\varepsilon'b=-(c+e)],\]
as joined to the letter \(P\), just as \(a\) is joined to \(A\), \(b\) to \(B\), etc.

In general, then, if the equation
\[\iota I+\varkappa K+\lambda L+\mu M=0\]
holds between the four points \(I\), \(K\), \(L\), \(M\) of the system, it follows that for the intersection \(P\) of the lines \(IK\) and \(LM\) we have
\[P=\pm(\iota I+\varkappa K)=\mp(\lambda L+\mu M).\]

\NFolio{MB1}{298}It makes no difference whether we set \(P=+\) or \(-(\iota I+\varkappa K)\). We need only stick to the choice we made as the calculation proceeds. If we have taken
\[P=+(\iota I+\varkappa K),\]
we must take \(-(\lambda L+\mu M)\) for the other value, never \(+\), and conversely. Likewise, it is clear that it is not essential to take all the terms of the equations of the previous section as positive, or all the terms of the analogous equations in \Go{en-1.2-s236}{§ 236}. We can just as well set
\[A-B+C=D,\quad \varepsilon A+\varepsilon'B-C=E,\]
etc., as long as we carry on consistently with the signs once chosen.

Incidentally, just as there is always an equation between any three points, such as \(I\), \(K\), \(P\), that lie by construction on a straight line, so conversely if the calculus gives an equation between three points in a plane, these three points lie on a straight line.

\SecKey{1.2-s241}§ 241. Cross-ratios and polygonal division ratios are calculated in the same way as they were above for a system of points on a straight line. Following the previous section, first find separately, for each simple ratio, the equation between the three points of the ratio lying on a straight line, and then proceed by the rule given in \Go{en-1.2-s237}{§ 237}.

Suppose, for example, that we want the value of a cross-ratio of the form \((I,\penalty300  K,\penalty300  LM,\penalty300  NO)\). First find the equations between \(I\), \(K\), \(L\), \(M\) and \(I\), \(K\), \(N\), \(O\). Let these be
\[\EqKey{en-eq-1328-1}\iota I+\varkappa K+\lambda L+\mu M=0\tag*{1)}\]
and
\[\EqKey{en-eq-1328-2}\iota'I+\varkappa'K+\nu N+oO=0.\tag*{2)}\]
Let also
\[IK\cdot LM\equiv P,\quad IK\cdot NO\equiv Q.\]
Then
\[\begin{gathered}\iota I+\varkappa K=P,\\ \varkappa'K+\iota'I=Q,\end{gathered}\]
so
\[(I, K, LM, NO)=(I, K, P, Q)=\iota'\varkappa:\iota\varkappa'.\]

At the same time we see from this that we can also get the value of the cross-ratio \((I,\penalty300  K,\penalty300  LM,\penalty300  NO)\) directly from equations \Go{en-eq-1328-1}{1)} and \Go{en-eq-1328-2}{2)}, \NFolio{MB1}{299}without first using the designations \(P\) and \(Q\). We need only take \(\lambda L+\mu M\) and \(\nu N+oO\) in those equations at once as the points indicated by \(LM\) and \(NO\) in the expression for the cross-ratio. In the same way we can shorten the calculation of a polygonal division ratio if the points of division of the sides are not given directly, but in place of each we are given two points that lie on a straight line with it, as in \Go{en-1.2-s221}{§ 221}, 3.

Once we have expressed in this way the values of all the cross-ratios and polygonal division ratios involved in the problem in terms of the \(2(n-4)\) auxiliary quantities \(\varepsilon\) and \(\varepsilon'\), \(\zeta\) and \(\zeta'\), etc., we can eliminate these quantities and work out the relation sought between the \(2n-8\) given ratios and a \((2n-7)\)th ratio to be found, together with the other properties of the figure that belong here.

\SecKey{1.2-s242}§ 242. \Sp{Additions}. \emph{a}) As already follows from \Go{en-1.2-s221}{§ 221}, 4, and is also very easily found from the previous section, the auxiliary quantities \(\varepsilon\) and \(\varepsilon'\), \(\zeta\) and \(\zeta'\), etc., are the values of cross-ratios on the lines \(AC\) and \(BC\), namely
\[\varepsilon=(A, C, BD, BE),\quad \varepsilon'=(B, C, AD, AE),\]
and so on. Thus by the original equations themselves each of the \(n-4\) points \(E\), \(F\), .. is already determined relative to the first four, \(A\), .., \(D\), by two cross-ratios.

\emph{b}) If one of the \(n\) points of the figure, \(G\), lies on a straight line with two others, \(E\) and \(F\), one of the two cross-ratios needed to determine \(G\) can already be treated as given. For if \(H\), \(I\) are any two other points of the figure outside the straight line \(EFG\), then the points \(EF\cdot GH\) and \(EF\cdot GI\) are identical with \(G\), and hence (\Go{en-1.2-s182}{§ 182})
\[(E, F, GH, GI)=1.\]
Conversely, from this equation it follows that \(E\), \(F\), \(G\) lie on a straight line. The other cross-ratio, or rather the only one needed in this case to determine \(G\) completely, and the very condition that \(E\), \(F\), \(G\) lie on a straight line, are expressed most simply by referring \(G\) directly to \(E\) and \(F\) and thus setting
\[\eta E+F+G=0.\]
For from the equations for \(E\) and \(F\) we have
\[(\varepsilon-\zeta)A+(\varepsilon'-\zeta')B+E-F=0,\]
\NFolio{MB1}{300}and from this combined with
\[G+F+\eta E=0\]
we get the cross-ratio
\[(E, F, AB, G)=-\eta.\]

Thus in a system of \(n\) points in a plane, the number of auxiliary quantities \(\varepsilon\), \(\varepsilon'\), \(\ldots\) can be smaller than \(2n-8\) by as many units as there are instances of three points of the system lying on a straight line. The number of given cross-ratios must be smaller than \(2n-8\) by that same number if the given cross-ratios are still to be independent of one another.

\SecKey{1.2-s243}§ 243. The following examples will make what precedes still clearer.

1) The simplest plane figure to which the abbreviated barycentric calculus can be applied is the plane net arising from four points, since here we do not yet need auxiliary quantities. All cross-ratios and polygonal division ratios occurring in the net, as well as the noteworthy cases in which three or more points lie on a straight line, and so on, can be found more easily with this calculus than in any other way. To show this only for the properties worked out in \Go{en-1.2-s198}{§ 198}, set (\Go{en-fig-MB1_237.43}{Fig. 43})
\[A+B+C+D=0.\]
It follows that
\[-B-C=A+D=A'\]
(\Go{en-1.2-s240}{§ 240}),
\[\begin{gathered}-C-A=B+D=B'\\ -A-B=C+D=C',\end{gathered}\]
and further that
\[\begin{gathered}B-C=B'-C'=F\\ C-A=C'-A'=G\\ A-B=A'-B'=H,\end{gathered}\]
hence
\[F+G+H=0.\]
That is, \(F\), \(G\), \(H\) lie on a straight line. From the values for \(A'\), \(B'\), \(C'\) we further get
\[B'+C'=B+C+2D=D-A=A'',\]
and likewise
\[C'+A'=D-B=B'',\quad A'+B'=D-C=C''.\]
\NFolio{MB1}{301}Consequently
\[B-C=B'-C'=C''-B''=F,\]
etc., that is, the straight line \(B''C''\) goes through the intersection \(F\) of the straight lines \(BC\) and \(B'C'\), and so on.

Next, from
\[A'=A+D\text{ and }A''=D-A\]
follows the cross-ratio
\[(A, D, A', A'')=-1,\]
and from the values of \(A'\), \(B'\), \(C'\) expressed in terms of \(A\), \(B\), \(C\) follows the triangular division ratio
\[(BA':A'C)(CB':B'A)(AC':C'B)=1.\]

2) The triangles \(ABC\) and \(A'B'C'\) in \Go{en-fig-MB1_237.43}{Fig. 43} are placed so that, first, the vertices of \(A'B'C'\) lie on the sides of \(ABC\) and, second, the straight lines joining the opposite vertices of the two triangles intersect at a point \(D\). We will now keep just one of these two conditions in one case and just the other in the other case, and so try to generalize the previous theorems in two ways.

Let \(ABC\) and \(A'B'C'\) (\Go{en-fig-MB1_301.52}{Fig. 52}) then be two triangles in a plane, with the vertices \(A\), \(B\), \(C\) of one corresponding to the vertices \(A'\), \(B'\), \(C'\) of the other merely in such a way that the straight lines joining corresponding vertices meet at one and the same point \(D\). The equations on which this figure is based will then be
\[A+B+C+D=0\]
and, by \Go{en-1.2-s242}{§ 242}, \emph{b},
\[\begin{gathered}A'=\alpha A+D,\quad B'=\beta B+D,\\ C'=\gamma C+D.\end{gathered}\]

\Figs{\OneFig{MB1_301.52}{52}}
Again denote the intersections of the corresponding pairs of sides by
\[BC\cdot B'C'\equiv F,\quad CA\cdot C'A'\equiv G,\quad AB\cdot A'B'\equiv H.\]
Then
\[\begin{gathered}B'-C'=\beta B-\gamma C=F,\\ C'-A'=\gamma C-\alpha A=G,\\ A'-B'=\alpha A-\beta B=H,\end{gathered}\]
hence
\[F+G+H=0,\]
\NFolio{MB1}{302}so that here too the intersections \(F\), \(G\), \(H\) of the three pairs of corresponding sides lie on a straight line\Fn{It will soon be seen that, as with the more special theorem (\Go{en-1.2-s207}{§ 207}), this can also be shown without calculation by a construction in solid space, and that it holds even when the two triangles no longer lie in one and the same plane.}.

Let the points of intersection of the pairs of noncorresponding sides be
\[\begin{gathered}BC\cdot C'A'\equiv M,\quad CA\cdot A'B'\equiv N,\quad AB\cdot B'C'\equiv O,\\ BC\cdot A'B'\equiv P,\quad CA\cdot B'C'\equiv Q,\quad AB\cdot C'A'\equiv R.\end{gathered}\]
To get the expressions for these points, we have
\[\begin{aligned}A'&=\alpha A+D=(\alpha-1)A-B-C\\ B'&=\beta B+D=-A+(\beta-1)B-C\\ C'&=\gamma C+D=-A-B+(\gamma-1)C,\end{aligned}\]
hence
\[(\alpha-1)C'+A'=-\alpha B+[(\gamma-1)(\alpha-1)-1]C=M,\]
and likewise
\[\begin{gathered}(\beta-1)A'+B'=N,\quad (\gamma-1)B'+C'=O,\\ A'+(\alpha-1)B'=P,\quad B'+(\beta-1)C'=Q,\quad C'+(\gamma-1)A'=R.\end{gathered}\]

This gives the triangular division ratios
\[\begin{aligned}\frac{C'M}{MA'}\cdot\frac{A'N}{NB'}\cdot\frac{B'O}{OC'}&=\frac{1}{(\alpha-1)(\beta-1)(\gamma-1)},\\ \frac{A'P}{PB'}\cdot\frac{B'Q}{QC'}\cdot\frac{C'R}{RA'}&=(\alpha-1)(\beta-1)(\gamma-1),\end{aligned}\]
hence
\[\frac{B'O\cdot B'Q}{OC'\cdot QC'}\cdot\frac{C'M\cdot C'R}{MA'\cdot RA'}\cdot\frac{A'N\cdot A'P}{NB'\cdot PB'}=1,\]
and in the same way
\[\frac{BM\cdot BP}{MC\cdot PC}\cdot\frac{CN\cdot CQ}{NA\cdot QA}\cdot\frac{AO\cdot AR}{OB\cdot RB}=1.\]
Thus we have the following result.

\emph{If two triangles in a plane are placed so that the three straight lines joining corresponding vertices intersect at a point, then the product of the ratios in which each side of one triangle is cut by the two noncorresponding sides of the other equals unity.}

If we let the point \(A'\) move along \(AD\) until it falls on the side \(BC\), and likewise \(B'\) along \(BD\) to \(CA\) and \(C'\) along \(CD\) to \(AB\), then \NFolio{MB1}{303}\(M\), \(P\) coincide with \(A'\), \(N\), \(Q\) with \(B'\), and \(O\), \(R\) with \(C'\). The left side of the latter equation becomes the square of the triangular division ratio that we found equal to unity in the special case 1).

3) We now assume, in the second case, that the vertices of the triangle \(A'B'C'\) (\Go{en-fig-MB1_303.53}{Fig. 53}) lie on the sides of the triangle \(ABC\), but that the straight lines through opposite vertices intersect at three points instead of one, namely
\[\begin{gathered}BB'\cdot CC'\equiv D,\quad CC'\cdot AA'\equiv E,\\ AA'\cdot BB'\equiv F\end{gathered}.\]
Let also
\[AA'\cdot B'C'\equiv I,\quad BB'\cdot C'A'\equiv K,\quad CC'\cdot A'B'\equiv L.\]

\Figs{\OneFig{MB1_303.53}{53}}
It is clear at once that only the five points \(A\), \(B\), \(C\), \(D\) and \(A'\) lying on \(BC\) need be given to construct this figure, since all the others can be found from them by simply drawing straight lines. Set
\[\EqKey{en-eq-1347-1}A+B+C+D=0\tag*{1)}\]
and
\[\EqKey{en-eq-1347-2}B+cC=A'.\tag*{2)}\]
Then all the cross-ratios and polygonal division ratios that occur in this figure will be functions of \(c\), so that any two such ratios are already enough for a relation between them. For from \Go{en-eq-1347-1}{1)} and \Go{en-eq-1347-2}{2)} follow the expressions for the remaining points,
\[\EqKey{en-eq-1347-3}A+C=-B-D=B'\tag*{3)}\]
\[\EqKey{en-eq-1347-4}A+B=-C-D=C',\tag*{4)}\]
from \Go{en-eq-1347-2}{2)} and \Go{en-eq-1347-4}{4)},
\[\EqKey{en-eq-1347-5}A+A'=cC+C'=E,\tag*{5)}\]
from \Go{en-eq-1347-2}{2)} and \Go{en-eq-1347-3}{3)},
\[\EqKey{en-eq-1347-6}cA+A'=B+cB'=F,\tag*{6)}\]
from \Go{en-eq-1347-2}{2)}, \Go{en-eq-1347-3}{3)}, and \Go{en-eq-1347-4}{4)},
\[\EqKey{en-eq-1347-7}(1+c)A+A'=cB'+C'=I,\tag*{7)}\]
etc. From these equations we get the values of the following cross-ratios in terms of \(c\), from \Go{en-eq-1347-5}{5)} and \Go{en-eq-1347-6}{6)},
\[(A, A', E, F)=c,\]
from \Go{en-eq-1347-5}{5)} and \Go{en-eq-1347-7}{7)},
\[(A, A', E, I)=1+c,\]
\NFolio{MB1}{304}and from \Go{en-eq-1347-6}{6)} and \Go{en-eq-1347-7}{7)},
\[(A, A', F, I)=\frac{1+c}{c}.\]

We therefore have the following relations between cross-ratios.
\[\begin{aligned}&(A', I, A, E)=(A', I, F, A)=-(A, A', E, F)\\ &=(B', K, B, F)=(B', K, D, B)=\text{ etc. }=-c.\end{aligned}\]

The equality of the first two cross-ratios can also be expressed by saying that the ratio \(A'A:AI\) is the mean proportional between the ratios \(A'E:EI\) and \(A'F:FI\), or, equivalently, that
\[A'A^{2}:IA^{2}=A'E\cdot A'F:IE\cdot IF.\]

The figure presents several more triangular division ratios to investigate. From equations \Go{en-eq-1347-2}{2)}, \Go{en-eq-1347-3}{3)}, \Go{en-eq-1347-4}{4)} we get
\[\EqKey{en-eq-1350-c}(BA':A'C)(CB':B'A)(AC':C'B)=c.\tag{\(c\)}\]
Further, let
\[BC\cdot B'C'\equiv M,\quad CA\cdot C'A'\equiv N,\quad AB\cdot A'B'\equiv O.\]
Then from \Go{en-eq-1347-3}{3)} and \Go{en-eq-1347-4}{4)} we get
\[B-C=-B'+C'\equiv M,\]
from \Go{en-eq-1347-5}{5)},
\[cC-A=-C'+A'=N,\]
and from \Go{en-eq-1347-6}{6)},
\[cA-B=-A'+cB'=O.\]
These give the triangular division ratios
\[\EqKey{en-eq-1350-d}(BM:MC)(CN:NA)(AO:OB)=-\frac{1}{c^{2}}\tag{\(d\)}\]
\[\EqKey{en-eq-1350-e}(B'M:MC')(C'N:NA')(A'O:OB')=-c,\tag{\(e\)}\]
which give us the following theorem.

\emph{If one triangle (\(A'B'C'\)) is inscribed in another (\(ABC\)), then, first, the triangular division ratio \Go{en-eq-1350-d}{(\(d\))} in which the sides of the circumscribed triangle are cut by the opposite sides of the inscribed triangle equals the negative of the square of the reciprocal of the triangular division ratio \Go{en-eq-1350-e}{(\(e\))} in which the sides of the inscribed triangle are cut by the sides of the circumscribed triangle. Second, the latter triangular division ratio \Go{en-eq-1350-e}{(\(e\))} equals the negative of the triangular division ratio \Go{en-eq-1350-c}{(\(c\))} in which the sides of the circumscribed triangle are divided by the vertices of the inscribed triangle.}

Of the three triangles \(ABC\), \(A'B'C'\), \(DEF\), the first two have their vertices on the sides of the third and are therefore \NFolio{MB1}{305}to be considered inscribed in the third. First take \(DEF\) as the circumscribed triangle and \(ABC\) as the inscribed triangle. Then by the first part of the preceding theorem, and since
\[EF\cdot BC\equiv A',\quad FD\cdot CA\equiv B',\quad DE\cdot AB\equiv C',\]
we have
\[\begin{gathered}(EA':A'F)(FB':B'D)(DC':C'E)\\ =-1:[(BA':A'C)(CB':B'A)(AC':C'B)]^{2}.\end{gathered}\]

Second, take \(A'B'C'\) as the triangle inscribed in \(DEF\). By the second part of the theorem, and since \(EF\cdot B'C'\equiv I\), etc., we have
\[\begin{gathered}(B'I:IC')(C'K:KA')(A'L:LB')\\ =-(EA':A'F)(FB':B'D)(DC':C'E).\end{gathered}\]

Combining these two equations gives us the following third part of the theorem above.

\emph{The triangular division ratio in which the sides of the inscribed triangle (\(A'B'C'\)) are cut by the straight lines joining its vertices to the opposite vertices of the circumscribed triangle (\(ABC\)) equals the square of the reciprocal of the triangular division ratio in which the sides of the circumscribed triangle are cut by the vertices of the inscribed triangle.}

4) For the last example take a quadrilateral \(ABCD\) (\Go{en-fig-MB1_305.54}{Fig. 54}) in which another quadrilateral \(EFGH\) is inscribed, so that \(E\) lies on \(AB\), \(F\) on \(BC\), and so on. In accordance with these simple conditions set
\[\left\{\begin{aligned}A+B+C+D&=0,\\ eA+B+E&=0,\\ fB+C+F&=0,\\ gC+D+G&=0,\\ hD+A+H&=0.\end{aligned}\right.\tag*{I)}\]
All cross-ratios and polygonal division ratios occurring in this figure can therefore be expressed in terms of \(e\), \(f\), \(g\), \(h\), and so from any four such ratios we can determine the value of any fifth one. Take the following problem.

\Figs{\OneFig{MB1_305.54}{54}}
Given the four cross-ratios
\[\begin{gathered}(E, G, BD, AC)=a,\quad (F, H, AC, BD)=b,\\ (A, C, EG, FH)=c,\quad (B, D, FH, EG)=d,\end{gathered}\]
\NFolio{MB1}{306}in which the diagonals of the inscribed quadrilateral are cut by those of the circumscribed quadrilateral, and conversely those of the latter by those of the former, find the quadrilateral division ratio
\[(AE:EB)(BF:FC)(CG:GD)(DH:HA)=x\]
in which the sides of the circumscribed quadrilateral are divided by the vertices of the inscribed one.

From equations I) we infer
\[\begin{gathered}gE+eG+e(1-g)D+g(1-e)B=0,\\ G+E-(1-e)A-(1-g)C=0,\\ hF+fH+h(1-f)C+f(1-h)A=0,\\ H+F-(1-f)B-(1-h)D=0,\end{gathered}\]
and hence the given cross-ratios in terms of \(e\), \(\ldots\), \(h\) are
\[\begin{gathered}(E, G, BD, AC)=a=\frac{e}{g},\quad (F, H, AC, BD)=b=\frac{f}{h},\\ (A, C, EG, FH)=c=\frac{f(1-g)(1-h)}{h(1-e)(1-f)},\\ (B, D, FH, EG)=d=\frac{g(1-e)(1-h)}{e(1-f)(1-g)}.\end{gathered}\]
The value of \(x\) follows directly from equations I), namely
\[x=1:efgh.\]

Conversely, we must now use the four equations for \(a\), .., \(d\) to find the values of \(e\), .., \(h\) in terms of \(a\), .., \(d\), and then substitute them into the equation for \(x\). This gives the following calculation. First we have
\[\begin{gathered}\frac{abd}{c}=\left(\frac{1-e}{1-g}\right)^{2}=a^{2}\left(\frac{1-e}{a-e}\right)^{2},\\ \frac{acd}{b}=\left(\frac{1-h}{1-f}\right)^{2}=\frac{1}{b^{2}}\left(\frac{b-f}{1-f}\right)^{2}.\end{gathered}\]
Hence if for brevity we set \(a\), \(b\), \(c\), \(d\) respectively \(=\alpha^{2}\), \(\beta^{2}\), \(\gamma^{2}\), \(\delta^{2}\), we have
\[\frac{\beta\delta}{\alpha\gamma}=\frac{1-e}{\alpha^{2}-e},\quad \alpha\beta\gamma\delta=\frac{\beta^{2}-f}{1-f}.\]
From this it follows at once that
\[\begin{gathered}e=\frac{\alpha(\alpha\beta\delta-\gamma)}{\beta\delta-\alpha\gamma},\quad f=\frac{\beta(\alpha\gamma\delta-\beta)}{\alpha\beta\gamma\delta-1},\\ g=\frac{e}{\alpha^{2}}=\frac{\alpha\beta\delta-\gamma}{\alpha(\beta\delta-\alpha\gamma)},\quad h=\frac{f}{\beta^{2}}=\frac{\alpha\gamma\delta-\beta}{\beta(\alpha\beta\gamma\delta-1)}.\end{gathered}\]
\NFolio{MB1}{307}If we also denote the square root of \(x\) by \(\xi\), we get the following result.
\[\xi=\frac{(\beta\delta-\alpha\gamma)(\alpha\beta\gamma\delta-1)}{(\alpha\beta\delta-\gamma)(\alpha\gamma\delta-\beta)}.\]

The figure we have just considered consists of two quadrilaterals, one inscribed in the other, just as the preceding figure (\Go{en-fig-MB1_303.53}{Fig. 53}) consisted of two triangles. We may therefore expect some relations in the figure of the two quadrilaterals analogous to the very simple and remarkable relations we discovered in the two triangles, one inscribed in the other. To look into this, infer from equations I) that
\[\begin{gathered}efA-C+fE-F=0,\quad fgB-D+gF-G=0,\\ ghC-A+hG-H=0,\quad heD-B+eH-E=0.\end{gathered}\]
Accordingly, if
\[EF\cdot AC\equiv I,\quad FG\cdot BD\equiv K,\quad GH\cdot AC\equiv L,\quad HE\cdot BD\equiv M,\]
we have
\[(A, C, I, L)=(B, D, K, M)=1:efgh\tag*{[\(a\)]}\]
\[(EI:IF)(FK:KG)(GL:LH)(HM:ME)=1:efgh.\tag*{[\(b\)]}\]

If we also set
\[EF\cdot BD\equiv P,\quad FG\cdot CA\equiv Q,\quad GH\cdot DB\equiv R,\quad HE\cdot AC\equiv S,\]
then since \((1-e+ef)B-eD+E+eF=0\), we have
\[P=E+eF,\]
and likewise
\[Q=F+fG,\quad R=G+gH,\quad S=H+hE,\]
hence
\[(EP:PF)(FQ:QG)(GR:RH)(HS:SE)=efgh.\tag*{[\(c\)]}\]
Finally we have
\[\begin{gathered}(e-1)gA+(1-g)D+gE+G=0,\\ (g-1)eC+(1-e)B+eG+E=0,\end{gathered}\]
and therefore
\[(E, G, AD, BC)=1:eg,\tag*{[\(d\)]}\]
and likewise
\[(F, H, AB, CD)=1:fh.\tag*{[\(d\)]}\]
All this together now forms the following theorem.

\emph{If a plane quadrilateral \(ABCD\) has another inscribed in it whose vertices \(E\), \(F\), \(G\), \(H\) fall on the sides \(AB\), \(BC\), \(CD\), \(DA\) of the first, respectively, then the following are equal in value.}

\NFolio{MB1}{308}1) \emph{The quadrilateral division ratio [\(x\)] in which the sides of the first or circumscribed quadrilateral are divided by the vertices of the second or inscribed one.}

2) \emph{The quadrilateral division ratio [\(b\)] in which the sides \(EF\), \(\ldots\) of the second quadrilateral are cut alternately by the diagonals \(AC\), \(BD\) of the first.}

3) \emph{The reciprocal of the quadrilateral division ratio [\(c\)] in which the sides \(EF\), \(\ldots\) of the second quadrilateral are cut alternately by the diagonals \(BD\), \(AC\) of the first.}

4) \emph{Each of the two cross-ratios [\(a\)] in which the diagonals \(AC\), \(BD\) of the first quadrilateral are divided, \(AC\) by the sides \(EF\) and \(GH\), and \(BD\) by the sides \(FG\) and \(HE\) of the second.}

5) \emph{The product of the two cross-ratios [\(d\)] in which the diagonals \(EG\), \(FH\) of the second quadrilateral are divided, \(EG\) by the sides \(DA\) and \(BC\), and \(FH\) by the sides \(AB\) and \(CD\) of the first.}

\ShortRule
\SecKey{1.2-s244}§ 244. It remains to show how the abbreviated calculus applies to systems of points in space. The following are the results we need, and they will be clear from what has been said in the preceding sections about systems on straight lines and in planes.

\emph{a}) Let the points of the system in space be \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), \(G\), \(\ldots\). Taking \(A\), \(B\), \(C\), \(D\) as fundamental points, set
\[\begin{gathered}A+B+C+D+E=0,\\ \zeta A+\zeta'B+\zeta''C+D+F=0,\\ \eta A+\eta'B+\eta''C+D+G=0,\end{gathered}\]
and so on.

From these equations we can derive an equation between any five other points of the system by successively eliminating \(A\), \(B\), \(C\), \(D\).

\emph{b}) To find the point \(R\) where a straight line through the two points \(I\), \(K\) is cut by a plane through the three points \(L\), \(M\), \(N\) of the system, work out the equation between the five points \(I\), \(K\), \(L\), \(M\), \(N\), namely
\[\iota I+\varkappa K+\lambda L+\mu M+\nu N=0.\]
Then we have
\[R=\pm(\iota I+\varkappa K)=\mp(\lambda L+\mu M+\nu N).\]

\NFolio{MB1}{309}c) Every equation between just three points, such as
\[R=\iota I+\varkappa K,\]
shows that the three points \(R\), \(I\), \(K\) lie on a straight line, and every equation between just four points, such as
\[R+\lambda L+\mu M+\nu N=0,\]
shows that the four points \(R\), \(L\), \(M\), \(N\) lie in a plane.

\emph{d}) Here we calculate cross-ratios and recurrent ratios by the same rules as for systems on straight lines and in planes, once we have written down the equation between the three points of each simple ratio. To calculate the value of a cross-ratio of the form \((I,\penalty300  K,\penalty300  LMN,\penalty300  OPQ)\), work out the equations between \(I\), \(K\), \(L\), \(M\), \(N\) and \(I\), \(K\), \(O\), \(P\), \(Q\), namely
\[\begin{gathered}\iota I+\varkappa K+\lambda L+\mu M+\nu N=0,\\ \iota'I+\varkappa'K+oO+\pi P+\varrho Q=0,\end{gathered}\]
and infer immediately that
\[(I, K, LMN, OPQ)=\iota'\varkappa:\iota\varkappa'.\]

\emph{e}) The number of coefficients \(\zeta\), \(\zeta'\), \(\ldots\) in the equations in \emph{a}) is \(3(n-5)\), namely three for each of the \(n-5\) points \(F\), \(G\), \(H\), \(\ldots\). Thus if for a system of \(n\) points in space we are given \(3n-15\) independent cross-ratios or polygonal division ratios and we express them, along with a \((3n-14)\)th ratio we seek, in terms of the \(3n-15\) coefficients, eliminating these coefficients from the \(3n-14\) resulting equations will give the required result.

\emph{f}) From the equations
\[\begin{gathered}A+B+C+D+E=0,\\ \zeta A+\zeta'B+\zeta''C+D+F=0,\end{gathered}\]
etc., it follows that
\[\begin{gathered}\zeta=(A, D, BCE, BCF),\quad \zeta'=(B, D, ACE, ACF),\\ \zeta''=(C, D, ABE, ABF),\end{gathered}\]
etc. Thus each of the coefficients \(\zeta\), \(\zeta'\), \(\zeta''\), \(\eta\), \(\ldots\) is also the value of a cross-ratio. See \Go{en-1.2-s225}{§ 225}, 4.

If \(F\) lies in the plane \(ABD\), then \(\zeta''=0\). If \(F\) lies on the straight line \(AD\), then \(\zeta'\) and \(\zeta''=0\). Accordingly, with the condition that four points of the system lie in a plane or three points lie on a straight line, we can regard one or two cross-ratios as given.

\SecKey{1.2-s245}\NFolio{MB1}{310}§ 245. \Sp{Example}. In the three-sided pyramid \(ABCD\) (\Go{en-fig-MB1_310.55}{Fig. 55}), the opposite sides \(AC\), \(BD\) are cut by the straight line \(EF\) at the points \(E\), \(F\), and the opposite sides \(BC\), \(AD\) by the straight line \(GH\) at the points \(G\) and \(H\).

To write equations for this system of points, imagine passing a plane through \(A\), \(G\), \(H\) so as to cut the straight line \(EF\) at the point \(M\). Then in one plane we have the points \(B\), \(D\), \(F\), \(E\), \(M\), in a second the points \(A\), \(C\), \(E\), \(F\), \(M\), and in a third the points \(A\), \(D\), \(H\), \(G\), \(M\). The intersection of the first of these three planes, \(BDM\), with \(AC\) is \(E\), of the second, \(ACM\), with \(BD\) is \(F\), and of the third, \(ADM\), with \(BC\) is \(G\). Thus with \(A\), \(B\), \(C\), \(D\) as fundamental points, let
\[A+B+C+D+M=0.\]
Then
\[\EqKey{en-eq-1380-1}A+C=-(B+D+M)=E\tag*{1)}\]
\[B+D=-(A+C+M)=F\tag*{2)}\]
\[B+C=-(A+D+M)=G.\tag*{3)}\]
Finally, for \(H\), as a point on \(AD\) independent of the others, let
\[aA+D=H.\tag*{4)}\]

\Figs{\OneFig{MB1_310.55}{55}}
All the cross-ratios and polygonal division ratios arising from this system of eight points will therefore be functions of the single quantity \(a\), and so there will already be a relation between any two of these ratios. This can also be seen as follows. In a system of eight points, \(3\cdot 8-15=9\) cross-ratios must be given. But the condition that the four points \(E\), \(F\), \(G\), \(H\) are to lie on the straight lines \(AC\), etc., respectively, already gives us as many pairs of cross-ratios. Thus there are only \(9-2\cdot 4=1\) still to know in order to determine every other one.

Now suppose we are asked \emph{to draw a straight line that cuts all four straight lines \(AB\), \(CD\), \(EF\), \(GH\).}

\NFolio{MB1}{311}Move a straight line so that it continually cuts the first three given straight lines, \(AB\), \(CD\), \(EF\), thus generating a hyperbolic hyperboloid (\Go{en-1.1-s111}{§ 111}). If this surface cuts the fourth straight line \(GH\), which it does at two points, then whenever the moving straight line passes through either of these two points of intersection, it will meet all four given straight lines at once and will therefore be the one sought. We can already see from this that solving the problem must lead to a quadratic equation.

Indeed, let the straight line sought meet \(EF\) and \(GH\) at the points
\[\begin{gathered}R=rE+F=rA+B+rC+D,\\ S=sG+H=aA+sB+sC+D.\end{gathered}\]
Let it also meet the straight lines \(AB\) and \(CD\) at the points
\[\begin{gathered}P=pR+S=(pr+a)A+(p+s)B+(pr+s)C+(p+1)D,\\ Q=qR+S=(qr+a)A+(q+s)B+(qr+s)C+(q+1)D.\end{gathered}\]

Since \(P\) is to lie on \(AB\) and \(Q\) on \(CD\), we have the equations
\[pr+s=0,\quad p+1=0,\quad qr+a=0,\quad q+s=0,\]
which on solving give
\[p=-1,\quad -q=r=s=\sqrt{a}.\]

This gives
\[R=\sqrt{a}E+F\tag*{5)}\]
\[S=\sqrt{a}G+H\tag*{6)}\]
\[P=-R+S=-(1-\sqrt{a})(\sqrt{a}A+B)\tag*{7)}\]
\[\EqKey{en-eq-1387-8}Q=-\sqrt{a}R+S=+(1-\sqrt{a})(\sqrt{a}C+D).\tag*{8)}\]

From equations \Go{en-eq-1380-1}{1)}, \(\ldots\), \Go{en-eq-1387-8}{8)}, we can calculate all the polygonal division ratios in the figure in terms of \(a\). From among them we single out the following, which equal unity itself.
\[\begin{gathered}(AP:PB)(BF:FD)(DQ:QC)(CE:EA)=1,\\ (AP:PB)(BG:GC)(CQ:QD)(DH:HA)=1,\\ (ER:RF)(FD:DB)(BP:PA)(AC:CE)=1,\\ (ER:RF)(FB:BD)(DQ:QC)(CA:AE)=1,\\ (GS:SH)(HD:DA)(AP:PB)(BC:CG)=1,\\ (GS:SH)(HA:AD)(DQ:QC)(CB:BG)=1.\end{gathered}\]

\NFolio{MB1}{312}The first two of these formulas already let us solve our problem completely. They give the ratios
\[\begin{gathered}AP:PB=\sqrt{(AE:EC)(CG:GB)(AH:HD)(DF:FB)},\\ CQ:QD=\sqrt{(CG:GB)(BF:FD)(CE:EA)(AH:HD)},\end{gathered}\]
and thus the two points \(P\) and \(Q\) on the straight line sought. We also see from these formulas that the solution is possible if and only if the two products
\[(BF:FD)(CE:EA)\text{ and }(BG:GC)(DH:HA)\]
have the same sign. Moreover, depending on whether their common sign is positive or negative, the ratios \(AP:PB\) and \(CQ:QD\) must be given the same or different signs\Fn{It will be easy to work out for oneself the conditions that follow for the positions of \(E\), \(F\), \(G\), \(H\) on the lines \(AC\), \(BD\), \(\ldots\), and likewise what follows for the positions of \(P\) and \(Q\) on \(AB\) and \(CD\).}. Finally, as the radical \(\sqrt{a}\) already indicates, whenever a solution is possible there are always two lines that satisfy the problem.

The points \(R\) and \(S\), which after drawing the straight line \(PQ\) appear as its intersections with \(EF\) and \(GH\), can also be determined without drawing it by means of the ratios \(ER:RF\) and \(GS:SH\). Their values too are easily found from the formulas above.

As for the relation between the two lines that solve the problem, let \(P'\), \(Q'\), \(R'\), \(S'\) be the points at which the second line cuts the straight lines \(AB\), \(CD\), \(EF\), \(GH\). Clearly, because of the radical sign, the ratios \(AP:PB\) and \(AP':P'B\), \(CQ:QD\) and \(CQ':Q'D\), etc., are equal and opposite in pairs. Or, equivalently,
\[(A, B, P, P')=(C, D, Q, Q')=(E, F, R, R')=(G, H, S, S')=-1,\]
that is, each of the four given straight lines \(AB\), \(CD\), \(EF\), \(GH\) is divided harmonically by the two sought.

Finally, just as
\[P=-R+S,\quad Q=-\sqrt{a}R+S,\]
so too
\[P'=-R'+S',\quad Q'=+\sqrt{a}R'+S',\]
and consequently
\[(P, Q, R, S)=-(P', Q', R', S')=\sqrt{a}.\]

\SecKey{1.2-s246}\NFolio{MB1}{313}§ 246. Of the four straight lines \(AB\), \(CD\), \(EF\), \(GH\) that were to be cut by a single straight line in the preceding section, the first two were a pair of opposite sides of a three-sided pyramid, while the third and fourth cut the other two pairs of opposite sides of the pyramid. Here we may also ask whether any four straight lines, no two of which lie in a plane, can be related to one another in the same way, and so whether the calculation in the preceding section has solved in full generality the problem of finding a straight line that cuts four given ones.

To investigate this more closely, let \(AB\), \(CD\), \(EF\), \(GH\) (\Go{en-fig-MB1_310.55}{Fig. 55}) be any four straight lines in space. Pass a plane through \(AB\) and an arbitrarily chosen point \(C\) on the straight line \(CD\), letting it cut \(EF\) at \(E\) and \(GH\) at \(G\). Draw \(CE\) and \(CG\), which meet \(AB\) at \(A\) and \(B\), respectively. Further, pass a plane through \(B\) and \(CD\) so that it meets \(EF\) at \(F\), draw \(BF\), which cuts \(CD\) at \(D\), and draw \(AD\). Now \(AD\) in general will not pass through \(GH\) as required. But since the point \(C\) was taken arbitrarily on \(CD\) and a different choice of \(C\) also gives \(A\) and \(D\) at different places on the lines \(AB\) and \(CD\), it does seem as if \(C\) could be chosen so that \(AD\) also cuts \(GH\). Yet in general this does not happen at all. For we will show at once that if for some choice of \(C\) the lines \(AD\) and \(GH\) intersect, then the same happens for every other choice of \(C\). Thus if for some \(C\) the lines \(AD\) and \(GH\) fail to intersect, neither will they intersect for any other \(C\). Consequently the position of the four lines \(AB\), \(CD\), \(\ldots\) in the preceding section is only a special one.

This can also be inferred already from the equation found above,
\[(P, Q, R, S)=-(P', Q', R', S').\]
Take two straight lines \(p\) and \(p'\) that do not lie in a plane, and choose four points at will on each of them, \(P\), \(Q\), \(R\), \(S\) on \(p\), and \(P'\), \(\ldots\), \(S'\) on \(p'\). Then draw the four straight lines \(PP'\), \(QQ'\), \(RR'\), \(SS'\). If, conversely, we are now asked for a straight line that cuts all four at once, each of the two straight lines \(p\) and \(p'\) satisfies the requirement, and no other does. (For the geometrical solution given above by means of the hyperboloid is not confined to any special position of the four lines, and the answer must therefore always be quadratic in nature.) The four given straight lines \(PP'\), \(QQ'\), \(\ldots\) \NFolio{MB1}{314}can thus be met by the lines sought only at the points \(P\), \(\ldots\), \(S\) and \(P'\), \(\ldots\), \(S'\) that were taken quite independently of one another. The above equality of cross-ratios between these points therefore reveals a special position of the four lines \(AB\), \(\ldots\), \(GH\).

\emph{In the pyramid \(ABCD\) the opposite sides \(AC\), \(BD\) are met by the straight line \(EF\) at \(E\), \(F\), and the opposite sides \(BC\), \(AD\) by the straight line \(GH\) at \(G\), \(H\). Now construct a second pyramid \(A'B'C'D'\) in such a way that the side \(A'B'\) lies on the same straight line as \(AB\) and the side \(C'D'\) on the same straight line as \(CD\), that \(A'C'\) and \(B'D'\) are cut by \(EF\), and that \(B'C'\) is cut by \(GH\). Then \(GH\) will meet \(A'D'\) as well.}

\Sp{Proof}. Here is the construction of the second pyramid \(A'B'C'D'\). Choose the vertex \(C'\) anywhere on \(CD\). Then a plane through \(C'\) and \(EF\) cuts \(AB\) at \(A'\), a second plane through \(C'\) and \(GH\) cuts \(AB\) at \(B'\), and a third plane through \(B'\) and \(EF\) cuts \(CD\) at \(D'\). It remains to show that a fourth plane through \(A'\) and \(GH\) also meets \(CD\) at \(D'\). Let
\[E=A+C,\quad F=B+D,\quad G=B+C,\quad H=aA+D\]
as before, and let also
\[C'=cC+D.\]
It follows that
\[\begin{gathered}cE+F-C'=cA+B=A',\\ cG+H-C'=aA+cB=B',\end{gathered}\]
and further that
\[\begin{gathered}aE+cF-B'=aC+cD=D',\\ aG+cH-aA'=aC+cD.\end{gathered}\]
Thus \(CD\) is cut by the planes \(EFB'\) and \(GHA'\) at one and the same point
\[D'=aC+cD,\]
as was to be proved.

The following relations between cross-ratios are also to be noted in this figure. With notation analogous to that used so far, set
\[\begin{gathered}A'C'\cdot EF\equiv E',\quad B'D'\cdot EF\equiv F',\\ B'C'\cdot GH\equiv G',\quad A'D'\cdot GH\equiv H',\end{gathered}\]
so that by the preceding equations we have \NFolio{MB1}{315}\[\begin{gathered}E'=cE+F,\quad G'=cG+H,\\ F'=aE+cF,\quad H'=aG+cH,\end{gathered}\]
and from all of these
\[(A, B, A', B')=(C, D, C', D')=(E, F, E', F')=(G, H, G', H')=\frac{a}{c^{2}}.\]

\ShortRule
\Head{\HeadMark{1.2-h1400}{Concluding Remarks}Concluding Remarks}
\SecKey{1.2-s247}§ 247. Just as each of the five relationships defined so far leads to a particular kind of geometrical problem, so conversely every problem in elementary geometry in which, from certain given elements of a system of points, straight lines, or planes sufficient in number, other elements of the system are to be found can be treated as arising from one of the five relationships. For if the given elements are of such a number and kind that we can use them to construct a system equal and similar to the one to which they belong, or merely similar to it, and so on, we will classify the problem under the relationship of equality and similarity, of similarity alone, and so on. All problems of the kind described can therefore be divided into five classes.

The following table gives an overview of this division and at the same time of the principal theorems found in this part. On the left are the five kinds of relationships from which the problems arise. The three columns that follow, marked I), II), III), contain the number of independent elements that must be given in a system of \(n\) points on a straight line, in a plane, or in space if we are to find the others from them. To the right of these columns is the kind of elements given and sought. For problems arising from equality and similarity, this entry has been left out because the number of elements and the condition that they be independent already tell us their kind, at least negatively. (For \(n\) points in a plane, for example, \(2n-3\) elements that are \Sp{merely} ratios cannot be independent.) Likewise, for problems based on similarity, it is enough to know that the given elements must be ratios between spatial magnitudes rather than the magnitudes themselves. But the fact that we cannot take \Sp{only} \NFolio{MB1}{316}ratios between parts of the space in which the figure lies in each case (parts of space, \Go{en-1.2-s154}{§ 154}, at the end), or \Sp{only} polygonal division ratios, already follows from the number of given elements and the requirement that they be independent, so this too did not need to be noted. (Thus \(2n-4\) cross-ratios for \(n\) points in a plane cannot be independent of one another.)
\[\begin{array}{l||c|c|c|l}\hline & \text{I.} & \text{II.} & \text{III.} & \\ \hline\hline \text{Equality and similarity} & n-1 & 2n-3 & 3n-6 & \\ \text{Similarity} & n-2 & 2n-4 & 3n-7 & \text{Ratios.} \\ \text{Equality} & n-1 & 2n-5 & 3n-11 & \text{Parts of space.} \\ \text{Affinity} & n-2 & 2n-6 & 3n-12 & \text{Ratios between parts of space.} \\ \text{Relationship of collineation} & n-3 & 2n-8 & 3n-15 & \text{Polygonal division ratios.} \end{array}\]

\SecKey{1.2-s248}§ 248. A problem can be regarded as solved when a relation or equation has been found between the given elements and the one sought. This might lead us also to divide these relations and the properties of figures in general into five classes, so that, for example, a property would be put in the class arising from affinity if the figure shared it with all figures affine to it, simply in virtue of that relation. But since the relations between parts of a figure depend only on their mutual ratios and not on their absolute magnitudes, every relation that holds for a given figure always holds also for any other figure similar to it. On that account the first two classes of relations, arising from equality and similarity and from similarity alone, would merge into one, as would the next two classes, based on equality and affinity (\Go{en-1.2-s163}{§ 163}, \emph{b}). Or, more precisely, we can establish only three classes of properties of figures. The first arises from similarity, the second from affinity, and the third from the relationship of collineation. Further, since similar figures are also \NFolio{MB1}{317}affine and affine figures are also related by a collineation, we must distinguish these classes as follows if we are to avoid having one class included in another.

A property of the \Sp{third} class holds among ratios and conditions that a figure must have in common with another if it is to be called related to the other by a collineation. (Cross-ratios and polygonal division ratios and all conditions that can be expressed by them.)

A property is counted in the \Sp{second} class if it holds between ratios in a figure that have the same values in all affine figures but fail to do so in figures that are merely related by a collineation. (Ratios between segments of a straight line, between parts of a plane, and between parts of space, that cannot be compounded into polygonal division ratios\Fn{For example, the relation in \Go{en-1.2-s160}{§ 160} (\Go{en-fig-MB1_193.32}{Fig. 32}),
\[\frac{A'D}{A'A}+\frac{B'D}{B'B}=\frac{DC}{C'C}.\]
}.

All the remaining properties, those in which ratios occur that only similar figures have in common, whereas merely affine figures do not, form the first class. (Ratios between segments of different straight lines, between parts of different planes, and angles as functions of such ratios.)

The following division agrees exactly with this classification and takes as its basis the means used to work out the properties. Every property that can be found by the abbreviated barycentric calculus belongs to the third class. The properties that can be found with the barycentric calculus itself but cannot also be found by the abbreviated calculus make up the second class. Finally, the properties that cannot be proved by the barycentric calculus itself, and consequently cannot be proved by the abbreviated calculus either, but for which the theory of angles (the Pythagorean theorem, trigonometric formulas, etc.) is indispensable, make up the first class\Fn{Exceptions to this are the proportions in \Go{en-1.1-s18}{§ 18}, \emph{b} and \Go{en-1.1-s20}{§ 20}, \emph{b}, \emph{c}, which form the basis of the barycentric calculus and in whose proof the theory of angles nevertheless cannot be dispensed with.}.

But this division of properties into classes can be extended beyond systems of straight lines and planes to curves and surfaces. In general it is to be noted that the properties of the second class enter less into the nature of curved forms \NFolio{MB1}{318}themselves than those of the first, and those of the third class still less than those of the second. For with the help of the analysis of the infinite, the unabbreviated barycentric calculus can deal only with problems of quadrature\Fn{If \(pA+qB+rC\) is the expression for a plane curve and the area of the fundamental triangle is set at \(ABC=1\), then the element of area bounded by an element of the curve and the two straight lines drawn from \(A\) to the endpoints of this element
\[=\frac{qdr-rdq}{(p+q+r)^{2}}.\]
} and cubature. But rectifying curves and finding the areas of surfaces are impossible without considering angles. In this respect, all that remains for the abbreviated calculus to investigate is contacts and their different orders, apart from contacts at infinity, or the theory of asymptotes, which can still be a subject for the unabbreviated calculus. But differences in curvature, and consequently the size of the radius of curvature, can only be investigated by bringing in angles and therefore belong among the subjects of the first class.

As for the properties of curves of the second order, which we will now examine more closely with the help of the barycentric calculus, the following belong specifically to the first class and therefore cannot be considered here. These are the distinction between the circle and the ellipse, that between the equilateral and the nonequilateral hyperbola, and the theory of the principal axes and foci. The following are excluded from the third class but can still be treated in the second. These are the distinction between the three kinds of conics, and the theories of the center, conjugate diameters, and asymptotes. The properties of the third class hold for all three kinds of conics alike. They concern chiefly remarkable cross-ratios in very simple arrangements of straight lines and conics that are conditioned neither by angles nor by parallelism, remarkable positions of the points determined by such arrangements, and the like.

\selectlanguage{english}\frenchspacing
\UnitStart{1.3}{No. 1.3}{1.3. Application to conic sections}
\Source{Leipzig: Barth, 1827. \emph{Gesammelte Werke}~I (1885), pp.~319--388}
\PaperTitle{\NFolio{MB1}{319}Part Three.\NL Application of the Barycentric Calculus to Working Out Several Properties of Conics.}
\NFolio{MB1}{321}\Head{\HeadMark{1.3-h1411}{Chapter One. Determination of a Conic by Given Points}Chapter One.\NL Determination of a Conic by Given Points.}
\SecKey{1.3-s249}§ 249. The general expression for a conic drawn through the three fundamental points \(A\), \(B\), \(C\) is (\Go{en-1.1-s64}{§ 64}, 1)
\[a(v-\beta)(v-\gamma)A+b(v-\gamma)(v-\alpha)B+c(v-\alpha)(v-\beta)C.\]

But this expression can be simplified considerably. For a conic is determined by five points, and the present one already passes through the three fundamental points, so that only two further points need be given to determine it completely. Hence the six constants occurring in the expression must be reducible to two. This can be done as follows. Divide the expression by \((v-\gamma)(v-\alpha)\), which makes it
\[a\frac{v-\beta}{v-\alpha}A+bB+c\frac{v-\beta}{v-\gamma}C.\]

Now we have the identity
\[(\beta-\gamma)(v-\alpha)+(\gamma-\alpha)(v-\beta)+(\alpha-\beta)(v-\gamma)=0.\]

Hence if we set
\[\frac{\alpha-\beta}{\gamma-\alpha}\cdot\frac{v-\gamma}{v-\beta}=-x,\]
then
\[\frac{\beta-\gamma}{\gamma-\alpha}\cdot\frac{v-\alpha}{v-\beta}=-1+x.\]

Introducing \(x\) as the variable in the expression in place of \(v\) now gives
\[\frac{a(\beta-\gamma)}{(\gamma-\alpha)(1-x)}A-bB+\frac{c(\alpha-\beta)}{(\gamma-\alpha)x}C,\]
\NFolio{MB1}{322}and setting the constants
\[a(\beta-\gamma)=f,\quad b(\gamma-\alpha)=g,\quad c(\alpha-\beta)=h\]
gives
\[\frac{f}{1-x}A-gB+\frac{h}{x}C,\tag*{I)}\]
or
\[fxA-gx(1-x)B+h(1-x)C.\]
Of the three constants \(f\), \(g\), \(h\) that still remain, one can be taken at will, for example equal to \(1\). We will leave it as it is, however, so as not to disturb the symmetry.

\SecKey{1.3-s250}§ 250. The ratios \(f:g:h\) are in general determined (for the ellipse and hyperbola) if, in addition to the three fundamental points, two other points are given through which the curve is to pass. Let one of these points be
\[D\equiv aA+bB+cC.\]
By comparing its expression with that of the conic I) (\Go{en-1.1-s24}{§ 24}, \emph{a}), we get
\[\frac{f}{1-x}:-g:\frac{h}{x}=a:b:c,\]
hence
\[\frac{f}{a}:\frac{g}{b}:\frac{h}{c}=1-x:-1:x,\]
and therefore
\[\EqKey{en-eq-1417-1}\frac{f}{a}+\frac{g}{b}+\frac{h}{c}=0,\tag*{1)}\]
the equation for the condition that the point \(D\) lie on the conic I).

Let the other point through which the conic is also to be drawn be
\[E\equiv a'A+b'B+c'C.\]
Then in the same way we find
\[\frac{f}{a'}+\frac{g}{b'}+\frac{h}{c'}=0,\tag*{2)}\]
and combining this equation with the previous one gives
\[\begin{aligned}f:g:h&=\left(\frac{1}{bc'}-\frac{1}{b'c}\right):\left(\frac{1}{ca'}-\frac{1}{c'a}\right):\left(\frac{1}{ab'}-\frac{1}{a'b}\right)\\&=a(\beta-\gamma):b(\gamma-\alpha):c(\alpha-\beta),\end{aligned}\]
if for brevity we set
\[a'=\frac{a}{\alpha},\quad b'=\frac{b}{\beta},\quad c'=\frac{c}{\gamma}.\]

\NFolio{MB1}{323}The expression for the conic drawn through the five points \(A\), \(B\), \(C\), \(D\), \(E\) is therefore
\[a(\beta-\gamma)xA-b(\gamma-\alpha)x(1-x)B+c(\alpha-\beta)(1-x)C.\]
The curve goes through \(A\) for \(x=1\), through \(B\) for \(x=\infty\), through \(C\) for \(x=0\), through \(D\) for
\[x=-(\alpha-\beta):(\gamma-\alpha),\]
and through \(E\) for
\[x=-\gamma(\alpha-\beta):\beta(\gamma-\alpha).\]

If in this expression we set
\[(\alpha-\beta):(\gamma-\alpha)=-m,\]
and consequently
\[(\beta-\gamma):(\gamma-\alpha)=-1+m,\]
it reduces to
\[a(1-m)xA+bx(1-x)B+cm(1-x)C\tag*{II)}\]
which, if \(m\) is left undetermined, is the general expression for any conic on which the four points \(A\), \(B\), \(C\), \(D\) lie. The same expression can also be had at once by setting
\[\frac{f}{a}:\frac{g}{b}:\frac{h}{c}=1-m:-1:m\]
in accordance with equation \Go{en-eq-1417-1}{1)}, which gives
\[f:g:h=a(1-m):-b:cm.\]

\SecKey{1.3-s251}§ 251. Now let
\[D\equiv aA+bB+cC\]
be any point in the plane of the conic I), and let a tangent to the conic be drawn through it. By \Go{en-1.1-s77}{§ 77} we find the following expression for the tangent to I) at the point where \(x=x'\).
\[\frac{f}{(1-x')^{2}}(1-x'+v)A-gB+\frac{h}{x'^{2}}(x'-v)C.\]

If this tangent is to pass through the point \(aA+bB+cC\) as required, then
\[\frac{f}{(1-x')^{2}}(1-x'+v):-g:\frac{h}{x'^{2}}(x'-v)=a:b:c,\]
or, if we temporarily set
\[\frac{a}{f}=i,\quad \frac{b}{g}=k,\quad \frac{c}{h}=l,\]
\[1-x'+v:-1:x'-v=i(1-x')^{2}:k:lx'^{2}.\]

\NFolio{MB1}{324}This gives
\[i(1-x')^{2}+k+lx'^{2}=0,\]
the equation whose solution gives the value of \(x\) for the point of contact, so that the tangent can be drawn. But arranging this equation in powers of \(x'\) gives
\[(i+l)x'^{2}-2ix'+i+k=0.\]
Its two roots are therefore real and distinct, real and equal, or imaginary, depending on whether
\[(i+l)(i+k)-i^{2}=kl+li+ik=\frac{a}{f}\frac{b}{g}\frac{c}{h}\left(\frac{f}{a}+\frac{g}{b}+\frac{h}{c}\right)\]
is negative, zero, or positive. In the first case, two distinct tangents can be drawn to the conic from the given point, in the second two identical tangents, and in the third none at all. The first happens when the point lies on the convex side and thus outside the conic, the second when it is a point of the curve itself, and the third when it lies on the concave side and thus inside the conic. We draw the following conclusion.

The point \(aA+bB+cC\) lies inside or outside the conic I) depending on whether the sum of the three quotients \(\frac{f}{a}\), \(\frac{g}{b}\), \(\frac{h}{c}\) has the same sign as their product or the opposite sign. But if this sum is equal to \(0\), the point lies on the conic itself, as was already found in the preceding section.

\SecKey{1.3-s252}§ 252. A conic given by its expression is a hyperbola or an ellipse depending on whether or not the sum of the coefficients in the expression can be resolved into two real factors. If the factors are real and equal, the conic is a parabola. (\Go{en-1.1-s61}{§§ 61}--\Go{en-1.1-s63}{63}.)

Now the sum of the coefficients in expression I) is
\[fx-gx(1-x)+h(1-x)=gx^{2}-(g+h-f)x+h,\]
and the expression therefore belongs to a hyperbola, parabola, or ellipse depending on whether
\[(g+h-f)^{2}-4gh=f^{2}+g^{2}+h^{2}-2(gh+hf+fg)\]
is positive, zero, or negative.

For the parabola in particular, then, we require
\[g+h-f=2\sqrt{gh},\]
\NFolio{MB1}{325}hence
\[f=\left(\sqrt{g}-\sqrt{h}\right)^{2}.\]
The expression for a parabola through the three fundamental points is therefore
\[\left(\sqrt{g}-\sqrt{h}\right)^{2}xA-gx(1-x)B+h(1-x)C,\]
or, more simply, if we set
\[\sqrt{\frac{h}{g}}=e,\]
\[(1-e)^{2}xA-x(1-x)B+e^{2}(1-x)C,\]
with sum of coefficients \(=(e-x)^{2}\).

\SecKey{1.3-s253}§ 253. Since there is only one constant left in this expression for the parabola, \emph{a parabola is already completely determined by four points.} Thus in addition to \(A\), \(B\), and \(C\), let the fourth point through which the parabola is to be drawn be
\[D\equiv aA+bB+cC.\]
We then have the quadratic equation for determining \(e\) (\Go{en-1.3-s250}{§ 250}, 1),
\[\frac{(1-e)^{2}}{a}+\frac{1}{b}+\frac{e^{2}}{c}=0,\]
or
\[(a+c)be^{2}-2bce+(a+b)c=0.\]

It follows that in general either two distinct parabolas or none at all can be drawn through the four points \(A\), \(B\), \(C\), \(D\), depending on whether the two roots of the equation solved for \(e\) are real or imaginary, and thus on whether the quantity
\[b^{2}c^{2}-(a+b)(a+c)bc=-abc(a+b+c)=abcd,\]
where we set
\[a+b+c+d=0,\]
is positive or negative. But if this product is positive, two of its factors are positive and the other two negative, and in that case each of the four points \(A\), \(B\), \(C\), \(D\) lies outside the triangle formed by the other three (\Go{en-1.1-s32}{§ 32}, Addition). If, on the other hand, the product is negative, one factor has the opposite sign to the other three, and the point whose coefficient is that factor lies inside the triangle whose vertices are the other three points. Thus we have the following result.

\NFolio{MB1}{326}\emph{If four points in a plane are so placed that each lies outside the triangle formed by the other three, two distinct parabolas can be drawn through them. If, on the other hand, one of the four points lies inside the triangle formed by the other three, no parabola can be drawn through them.}

In the case not considered above, in which the product becomes
\[abc(a+b+c)=0\]
and the two roots of the equation become equal, the two possible parabolas merge into one. For if one of the first three factors of that product becomes zero, say \(a=0\), then \(D\) falls on the fundamental line \(BC\). Now if two parabolas could be constructed through the four points before it actually falls on the line, then as \(D\) approaches \(BC\), each parabola will draw closer and closer to the straight line \(BC\) and to the parallel to it drawn through \(A\). When \(D\) comes to lie on \(BC\) itself, each parabola becomes the system of these two parallels.

Second, set the factor equal to zero,
\[a+b+c=0.\]
Then \(D\) becomes a point at infinity. It is clear that as \(D\) recedes farther from \(A\), \(B\), \(C\), though so that two parabolas can still always be constructed, these two parabolas draw closer together, until for \(D\) at infinity they coincide in one parabola. It is determined by \(A\), \(B\), \(C\) and also by the direction in which \(D\) lies, to which the diameters of the parabola must be parallel.

\SecKey{1.3-s254}§ 254. Let us now consider, besides the parabolas, the other conics that can be drawn through the four points \(A\), \(B\), \(C\), \(D\). Comparing the general expression II) for these curves with expression I) gives
\[f=a(1-m),\quad g=-b,\quad h=cm,\]
or
\[f=ap,\quad g=bq,\quad h=cr\]
if for symmetry we set the terms of the ratio
\[1-m=p,\quad -1=q,\quad m=r,\]
so that
\[p+q+r=0.\]
This changes the formula
\[f^{2}+g^{2}+h^{2}-2gh-2hf-2fg\]
(\Go{en-1.3-s252}{§ 252}) into
\[a^{2}p^{2}+b^{2}q^{2}+c^{2}r^{2}-2bcqr-2carp-2abpq.\]

But since
\[p+q+r=0,\]
\NFolio{MB1}{327}we can write the coefficients of \(a^{2}\), \(b^{2}\), \(c^{2}\) as
\[p^{2}=-rp-pq,\quad q^{2}=-pq-qr,\quad r^{2}=-qr-rp.\]
So the formula contracts to
\[-(b+c)^{2}qr-(c+a)^{2}rp-(a+b)^{2}pq,\]
and when we bring back \(m\), it becomes
\[(b+c)^{2}m-(c+a)^{2}m(1-m)+(a+b)^{2}(1-m).\]

Thus the conic II) drawn through the four points \(A\), \(B\), \(C\), and \(aA+bB+cC\) is a hyperbola, parabola, or ellipse (\Go{en-1.3-s252}{§ 252}), according as the formula last found,
\[f^{2}+\ldots-2gh-\ldots,\]
is positive, zero, or negative. But for this function of \(m\), which we will denote by \(M\) below, to be able to become zero, that is, for parabolas to be possible through the four points, \(M\), solved for \(m\), must be expressible as a product of two real factors. For this it is required (see \Go{en-1.3-s252}{§ 252}) that if we set
\[b+c=i,\quad c+a=k,\quad a+b=l,\]
then
\[\begin{gathered}i^{4}+k^{4}+l^{4}-2k^{2}l^{2}-2l^{2}i^{2}-2i^{2}k^{2}\\=-(-i+k+l)(i-k+l)(i+k-l)(i+k+l)\\=-16abc(a+b+c)=16abcd\end{gathered}\]
be a positive quantity, which we already found in the preceding section as the distinguishing condition for the parabola. At the same time it is clear that \(M\) is then zero for two different values of \(m\) and therefore sometimes positive and sometimes negative for other values of \(m\). If, on the other hand, \(abcd\) is negative, \(M\) can never become zero, but keeps one and the same sign for every value of \(m\), namely the positive sign, since for \(m=0\), among other cases, it reduces to \((a+b)^{2}\). Now a positive \(M\) goes with a hyperbola, a negative one with an ellipse, and a vanishing one with a parabola. Moreover, depending on whether \(abcd\) is positive or negative, the four points \(A\), .., \(D\) have one or the other of the two positions relative to one another that are possible in general (preceding section). So the result we have just found, expressed geometrically, is as follows.

\emph{If each of four points in a plane lies outside the triangle formed by the other three, both ellipses and hyperbolas can be drawn through them, as can two distinct parabolas. But if one lies inside the triangle formed by the other three, then the only conics that can be drawn through them are hyperbolas, with neither ellipses nor parabolas.}

\NFolio{MB1}{328}For brevity, in what follows we will call the first arrangement of four points parabolic and the second hyperbolic.

\SecKey{1.3-s255}§ 255. We will now extend the investigation to a system of five points \(A\), \(B\), \(C\), \(D\), \(E\) in a plane and try to find from their relative positions the kind of the single conic determined by them. We first give the following theorem, which is easy to prove.

In a system of five points in a plane, no three of which lie on a straight line, the five sets of four formed by taking the points four at a time include at least one whose four points have a parabolic arrangement.

Of the five points \(A\), \(\ldots\), \(E\), take the first four \(A\), \(B\), \(C\), \(D\) (\Go{en-fig-MB1_328.56}{Fig. 56}) to be the points of such a set, and name them so that the straight lines \(AC\) and \(BD\) intersect between their endpoints (\Go{en-1.1-s32}{§ 32}, Addition). Draw the four straight lines \(AB\), \(BC\), \(CD\), \(DA\). They generally divide the plane into eleven parts. The four adjoining the sides of the quadrilateral \(ABCD\) on the outside are marked \(G\) and the other seven \(H\). If the fifth point \(E\) lies in one of these latter parts, the figure shows that there are then always three of the points \(A\), \(B\), \(C\), \(D\) with which \(E\) has a hyperbolic arrangement. In this case, then, the five points always determine a hyperbola. But if the point \(E\) lies in one of the four parts marked \(G\), then all five sets of four among the five points are parabolic. Depending on the particular position of the point \(E\) in these parts, the conic through it and the other four can be a hyperbola, an ellipse, or a parabola. Or, to put it briefly, \(E\) can then be hyperbolic, elliptic, or parabolic. To determine when it is parabolic, draw the two possible parabolas through \(A\), \(B\), \(C\), \(D\) (\Go{en-fig-MB1_328.57}{Fig. 57}), which can run only through the \NFolio{MB1}{329}regions \(G\). If the point \(E\) lies on one of these parabolas itself, it is parabolic. If it does not lie on either, it is not parabolic, since otherwise it would have to be possible to draw other parabolas through \(A\), \(B\), \(C\), \(D\), and this cannot be done.

\Figs{\OneFig{MB1_328.56}{56}}
\Figs{\OneFig{MB1_328.57}{57}}
But these two parabolas separate the plane into six regions. One is the quadrilateral enclosed by the parabolic arcs \(AB\), \(BC\), \(CD\), \(DA\) and belongs to both parabolic areas in common. Four others, marked \(L\) in the figure and bordering on the sides of this quadrilateral, lie inside one parabola and outside the other. The remaining sixth region lies outside both parabolas. I now maintain that all points of any one of these regions are of the same kind, either all hyperbolic or all elliptic, and I prove this as follows.

The value of \(m\) (\Go{en-1.3-s250}{§ 250} and \Go{en-1.3-s254}{§ 254}) is known once, besides the four points \(A\), .., \(D\), which are taken as fixed here, the fifth point \(E\) is given. Thus each position of \(E\) corresponds to a certain value of \(m\), and consequently of \(M\), which is a function of \(m\). If \(E\) lies on one of the parabolas themselves, then \(M=0\), and conversely. Now imagine the point \(E\) moving continuously at will, though so that it does not meet either parabola and therefore stays in whichever of the six regions it occupied at the start. Then the function \(M\) will also change continuously without becoming zero, and so will always keep the same sign\Fn{Since \(M\) is a quadratic function of \(m\), it can pass from positive to negative or vice versa only through \(0\) and never through \(\infty\). We have \(m=\infty\), and consequently \(M=\infty^{2}\), for \(\alpha=\gamma\), that is,
\[a:a'=c:c',\]
hence when \(E\) comes to lie on the straight line \(BD\).}. But depending on whether \(M\) is positive or negative, the five points lie on a hyperbola or on an ellipse, and the point \(E\) is consequently hyperbolic or elliptic. This proves the assertion above.

Now all the points of the rectilinear quadrilateral \(ABCD\) were hyperbolic, so all points of the quadrilateral bounded by the parabolic arcs must be hyperbolic too. In the same way it follows that all points of the sixth region, outside both parabolas, are hyperbolic. But each of the other four regions marked \(L\) \NFolio{MB1}{330}will contain only elliptic points. For imagine an ellipse drawn through \(A\), \(B\), \(C\), \(D\). It can lie only in the regions \(L\), yet it will pass through every one of them because it is a closed curve without cusps. Consequently in each of the regions \(L\) there is a series of elliptic points, so that all points of each of these four regions must be elliptic.

The result of our investigation can therefore be set out as follows.

\emph{\Sp{Problem}. Five points in a plane are given, no three of them lying on a straight line. Determine what kind of conic can be drawn through the five points.}

\emph{\Sp{Solution}. From the five points we can always choose four such that each lies outside the triangle formed by the other three. Having done so, draw the two parabolas through these four points, which is always possible}\Fn{If the straight lines \(AB\) and \(CD\) (\Go{en-fig-MB1_328.57}{Fig. 57}) are parallel, the parabola \(BADC\) is to be counted as equivalent to the system of these parallels. And if \(AD\) is also parallel to \(BC\), take the four sides of the parallelogram \(ABCD\) extended to infinity as the two parabolas.}\emph{. Now if the fifth point lies on one of the parabolas itself, this parabola is the conic that can be drawn through all five points. If the point lies inside both parabolas or outside both, the conic is a hyperbola. But if it lies inside one and outside the other, it lies on an ellipse with the other four.}

\SecKey{1.3-s256}§ 256. \Sp{Additions}. \emph{a}) Imagine all possible conics drawn through the four points \(A\), \(B\), \(C\), \(D\) (\Go{en-fig-MB1_328.57}{Fig. 57}). Any fifth point of the plane will lie on one of them, so the plane will be completely covered with conics. Further, since a conic is completely determined by five points, any two of these conics will intersect only at the points \(A\), \(B\), \(C\), \(D\), which they all have in common. At every other place in the plane the nearest elements of these curves will be parallel to one another. Finally, only elliptic arcs will fall within the four regions \(L\), and only hyperbolic arcs will fill the other two.

\emph{b}) Only hyperbolas can be drawn through four points of a plane one of which lies inside the triangle formed by the other three. Again imagine all the \NFolio{MB1}{331}possible hyperbolas drawn through these four points. They too will cover the whole plane, and no two of them will intersect anywhere except at the four points.

\emph{c}) There is no third way of covering a plane with conics that all pass through four points of the plane, because in general four points in a plane can have between them only one of the two arrangements assumed in \emph{a}) and \emph{b}).

\emph{d}) Since both of these arrangements are equally possible, and since the area of a parabola extending to infinity is to the infinite plane in which it lies as a finite quantity is to \(\sqrt{\infty}\), \emph{one can always wager the square root of infinity against a finite quantity that five points taken at random in a plane lie on a hyperbola rather than on an ellipse.}

\SecKey{1.3-s257}§ 257. We can also show by calculation alone that the kind of a conic is correctly determined by the position of the fifth point relative to the two possible parabolas through the first four points.

The expression for a conic passing through
\[A,\quad B,\quad C,\quad D\equiv aA+bB+cC\]
is (\Go{en-1.3-s250}{§ 250})
\[a(1-m)xA+bx(1-x)B+cm(1-x)C,\]
and such a conic is a parabola if (\Go{en-1.3-s254}{§ 254})
\[M=(b+c)^{2}m-(c+a)^{2}m(1-m)+(a+b)^{2}(1-m)=0.\]
Thus if \(m'\) and \(m''\) are the two roots of this quadratic equation solved for \(m\), substituting them in turn into the expression for the conic gives the expressions for the two possible parabolas through \(A\), \(B\), \(C\), \(D\) themselves.

Now by \Go{en-1.3-s251}{§ 251} the fifth point
\[E\equiv a'A+b'B+c'C\]
lies inside or outside the parabola for which \(m=m'\), and hence
\[f=a(1-m'),\quad g=-b,\quad h=cm',\]
depending on whether
\[\begin{gathered}-\frac{a(1-m')}{a'}\cdot\frac{b}{b'}\cdot\frac{cm'}{c'}\left[\frac{a(1-m')}{a'}-\frac{b}{b'}+\frac{cm'}{c'}\right]\\=-\alpha\beta\gamma(1-m')m'[\alpha-\beta+(\gamma-\alpha)m']\end{gathered}\]
\NFolio{MB1}{332}(\Go{en-1.3-s250}{§ 250}) is positive or negative. Likewise it lies inside or outside the other parabola, for which \(m=m''\), depending on whether
\[-\alpha\beta\gamma(1-m'')m''[\alpha-\beta+(\gamma-\alpha)m'']\]
is positive or negative. Thus \(E\) lies inside both parabolas or outside both if
\[m'm''(1-m')(1-m'')[\alpha-\beta+(\gamma-\alpha)m'][\alpha-\beta+(\gamma-\alpha)m'']\]
is positive, and inside one and outside the other if the same quantity is negative. But it follows from the quadratic equation \(M=0\) that
\[m'm''=\left(\frac{a+b}{c+a}\right)^{2},\]
and likewise on interchanging \(m\) with \(1-m\) and \(a\) with \(c\), which leaves the formula \(M\) unchanged, that
\[(1-m')(1-m'')=\left(\frac{b+c}{c+a}\right)^{2}.\]
Thus the product \(m'm''(1-m')(1-m'')\) is always positive, and the two conditions just considered reduce to
\[[\alpha-\beta+(\gamma-\alpha)m'][\alpha-\beta+(\gamma-\alpha)m'']>,<0.\]

Further, the conditions under which a conic through \(A\), \(B\), \(C\), \(D\) is a hyperbola or an ellipse are (\Go{en-1.3-s254}{§ 254})
\[M=(c+a)^{2}(m-m')(m-m'')>,<0.\]

Thus for the conic to be drawn through \(A\), \(B\), \(C\), \(D\), \(E\), for which by \Go{en-1.3-s250}{§ 250}
\[m=-\frac{\alpha-\beta}{\gamma-\alpha},\]
we have a hyperbola or an ellipse depending on whether
\[[\alpha-\beta+(\gamma-\alpha)m'][\alpha-\beta+(\gamma-\alpha)m'']>\text{ or }<0.\]
These conditions agree as required with the previous ones concerning the position of \(E\) relative to the two parabolas.

\ShortRule
\NFolio{MB1}{333}\Head{\HeadMark{1.3-h1459}{Chapter Two. Determination of a Conic by Given Tangents}Chapter Two.\NL Determination of a Conic by Given Tangents.}
\SecKey{1.3-s258}§ 258. The general expression for a conic touched by the three fundamental lines \(BC\), \(CA\), \(AB\) is, by \Go{en-1.1-s64}{§ 64}, 2,
\[a(v-\alpha)^{2}A+b(v-\beta)^{2}B+c(v-\gamma)^{2}C.\]
But this expression can be simplified in much the same way as the expression in \Go{en-1.3-s249}{§ 249} by setting
\[v-\alpha=\frac{p}{\beta-\gamma},\quad v-\beta=\frac{q}{\gamma-\alpha},\quad v-\gamma=\frac{r}{\alpha-\beta}\]
and then
\[\frac{a}{(\beta-\gamma)^{2}}=i,\quad \frac{b}{(\gamma-\alpha)^{2}}=k,\quad \frac{c}{(\alpha-\beta)^{2}}=l.\]
This gives the expression
\[ip^{2}A+kq^{2}B+lr^{2}C,\]
and if, since
\[p+q+r=0,\]
we also set the ratios
\[p:q:r=1-y:-1:y,\]
it becomes
\[i(1-y)^{2}A+kB+ly^{2}C.\tag*{I)}\]

\SecKey{1.3-s259}§ 259. The sum of the coefficients in this expression is
\[(i+l)y^{2}-2iy+i+k,\]
and so the conic is an ellipse, parabola, or hyperbola, depending on whether (\Go{en-1.3-s252}{§ 252})
\[(i+l)(i+k)-i^{2}=kl+li+ik\]
is positive, zero, or negative.

Thus to get the general expression for a parabola that touches the three fundamental sides, set
\[kl:li:ik=\frac{1}{i}:\frac{1}{k}:\frac{1}{l}=1-e:-1:e,\]
\NFolio{MB1}{334}hence
\[i:k:l=e:-e(1-e):1-e,\]
and the expression becomes
\[e(1-y)^{2}A-e(1-e)B+(1-e)y^{2}C,\]
with sum of coefficients \(=(e-y)^{2}\).

\SecKey{1.3-s260}§ 260. The points of contact of the conic I) with the sides of the fundamental triangle are
\[kB+lC,\quad lC+iA,\quad iA+kB,\]
for \(y=1\), \(\infty\), \(0\). It follows, as was already noted in \Go{en-1.1-s64}{§ 64}, \emph{that the three straight lines drawn from the vertices of a triangle circumscribed about a conic to its points of contact with the opposite sides intersect at a point.} In this case the expression for that point is
\[iA+kB+lC.\]

Since any point
\[D\equiv iA+kB+lC\]
given in the plane \(ABC\) determines the ratios \(i:k:l\), and these completely determine the conic I), it follows also conversely \emph{that if a point (\(D\),} Fig. 43) \emph{taken at will in the plane of a triangle (\(ABC\)) is joined by straight lines to its vertices, there is always one and only one conic that touches the sides of the triangle at their intersections (\(A'\), \(B'\), \(C'\)) with these straight lines.} Thus to each point \(D\) of the plane there corresponds a definite conic relative to the triangle \(ABC\). The question then arises which points of the plane have an ellipse as their corresponding conic, which a parabola, etc., or, to put it briefly, which points of the plane are elliptic, which parabolic, and which hyperbolic in this respect.

The answer, by the preceding section, is that a point \(iA+kB+lC\) belongs to the first, second, or third kind depending on whether \(kl+li+ik\) is positive, zero, or negative. The parabolic points in particular will therefore form a curve in whose expression the three coefficients \(i\), \(k\), \(l\) are related by
\[kl+li+ik=0.\]
Accordingly, set
\[kl:li:ik=1-z:-1:z.\]
\NFolio{MB1}{335}Then
\[i:k:l=z:-z(1-z):1-z,\]
and the expression for the curve is
\[zA-z(1-z)B+(1-z)C.\]

The curve is therefore (\Go{en-1.3-s252}{§ 252}) an ellipse passing through \(A\), \(B\), \(C\). As follows from the determination of the center of a conic in the next chapter, its center is the point \(A+B+C\), that is, the center of gravity of the triangle \(ABC\).

Finally, if we replace \(f\), \(g\), \(h\), \(a\), \(b\), \(c\) in \Go{en-1.3-s251}{§ 251} by \(1\), \(1\), \(1\), \(i\), \(k\), \(l\), it follows that the point \(iA+kB+lC\) lies inside or outside the conic \(zA-\) etc. depending on whether \(kl+li+ik\) is positive or negative. Thus the points inside the ellipse are elliptic and those outside it are hyperbolic. We can now sum up the result as follows.

\emph{\Sp{Problem}. A point in the plane of a triangle is joined to its vertices by straight lines. Determine what kind of conic touches the sides of the triangle at their intersections with these straight lines.}

\emph{\Sp{Solution}. Circumscribe about the triangle an ellipse that has the center of gravity of the triangle as its center. The conic is a parabola, an ellipse, or a hyperbola depending on whether the first-mentioned point lies on the boundary of this ellipse, inside it, or outside it.}

\SecKey{1.3-s261}§ 261. By \Go{en-1.1-s77}{§ 77} we find the expression for the tangent to the conic
\[i(1-y)^{2}A+kB+ly^{2}C\tag*{I)}\]
at the point where \(y=y'\). It is
\[i(1-y')(1-y'-2v)A+kB+ly'(y'+2v)C,\]
or, on setting
\[y'+2v=w,\]
\[i(1-y')(1-w)A+kB+ly'wC.\tag*{1)}\]

The intersections of this straight line with the fundamental lines are
\[kB+ly'C,\quad ly'C-i(1-y')A,\quad i(1-y')A+kB.\]

Draw an arbitrary straight line in the plane \(ABC\), let it cut the fundamental lines at the points
\[bB-cC,\quad cC-aA,\quad aA-bB\]
\NFolio{MB1}{336}(\Go{en-1.1-s39}{§ 39}, \emph{a}), and let its expression therefore be
\[a(1-v)A-bB+cvC.\tag{\(\mathfrak{d}\)}\]
We are asked for the equation expressing the condition under which this straight line is a tangent to the conic I).

If the tangent 1) can coincide with the straight line \(\mathfrak{d}\) for some value of \(y'\), then for the same value of \(y'\) their intersections with the fundamental lines must also coincide. By comparing these points we see that the proportions must be
\[a:b:c=i(1-y'):-k:ly',\]
hence
\[\frac{a}{i}:\frac{b}{k}:\frac{c}{l}=1-y':-1:y',\text{ and }\frac{a}{i}+\frac{b}{k}+\frac{c}{l}=0.\]
This gives the condition sought.

It also follows from these proportions that
\[i:k:l=\frac{a}{1-y'}:-b:\frac{c}{y'}.\]
Thus expression I) becomes
\[\frac{a(1-y)^{2}}{1-y'}A-bB+\frac{cy^{2}}{y'}C,\]
the expression for all conics touched by the three fundamental lines and the fourth straight line \(\mathfrak{d}\). For the point of contact with the latter, \(y=y'\), and this point itself is therefore
\[a(1-y')A-bB+cy'C.\]

If a fifth straight line
\[a'(1-w)A-b'B+c'wC\tag{\(\mathfrak{e}\)}\]
is also to touch the conic I), the additional condition is
\[\frac{a'}{i}+\frac{b'}{k}+\frac{c'}{l}=0,\]
from which, together with the preceding condition, it follows that
\[i:k:l=\frac{1}{bc'-b'c}:\frac{1}{ca'-c'a}:\frac{1}{ab'-a'b}.\]
Thus the expression for the conic touched by the three fundamental lines and the straight lines \(\mathfrak{d}\), \(\mathfrak{e}\) is
\[\frac{(1-y)^{2}}{bc'-b'c}A+\frac{1}{ca'-c'a}B+\frac{y^{2}}{ab'-a'b}C.\]

Since this expression contains no further undetermined constant, we conclude \emph{that a conic, and no more than one, can always be drawn tangent to five straight lines in a plane,} \NFolio{MB1}{337}\emph{and consequently that five tangents in general completely determine a conic.}

\SecKey{1.3-s262}§ 262. A parabola is already completely determined by four tangents. For if the parabola
\[\frac{(1-y)^{2}}{1-e}A-B+\frac{y^{2}}{e}C\]
(\Go{en-1.3-s259}{§ 259}) touching the three fundamental lines is also to be touched by the fourth straight line \(\mathfrak{d}\), then by the preceding section we must have
\[a(1-e)-b+ce=0\]
and hence
\[e=-\frac{a-b}{c-a}.\]
The expression for the parabola thus becomes
\[\frac{(1-y)^{2}}{b-c}A+\frac{1}{c-a}B+\frac{y^{2}}{a-b}C.\]

\emph{One and only one parabola can therefore always be drawn tangent to four straight lines in a plane.}

If \(D\), \(E\), \(F\) (\Go{en-fig-MB1_338.58}{Fig. 58}) are the points of contact of the parabola with the three fundamental lines, we have
\[(a-b)B+(c-a)C+(b-c)D=0\]
for \(y=1\),
\[(b-c)C+(a-b)A+(c-a)E=0\]
for \(y=\infty\), and
\[(c-a)A+(b-c)B+(a-b)F=0\]
for \(y=0\).

From these follow the proportions
\[\begin{gathered}CB:BD:DC=EA:AC:CE=AF:FB:BA\\=b-c:c-a:a-b,\end{gathered}\]
which can be expressed by the following theorem.

\emph{If two tangents, \(AE\)} and \emph{\(AF\), are drawn to a parabola, the segments between their common intersection \(A\) and the points of contact \(E\) and \(F\) are cut in inverse ratios by any third tangent \(CB\)} (\(AE\) at \(C\) as \(FA\) at \(B\)).

These simple proportions are the source of several other remarkable properties of the parabola. We have the proportions \NFolio{MB1}{338}(\Go{en-1.1-s18}{§ 18}, \emph{b})
\[\begin{gathered}ABC:ABE=AC:AE=-(c-a):(b-c),\\ABE:AFE=AB:AF=-(a-b):(b-c),\end{gathered}\]
hence
\[ABC:AFE=(c-a)(a-b):(b-c)^{2}.\]
Therefore, if we set
\[(b-c)(c-a)(a-b)=p,\]
we have
\[AEF=-ABC\cdot (b-c)^{3}:p,\]
and likewise
\[\begin{gathered}BFD=-ABC\cdot (c-a)^{3}:p,\\CDE=-ABC\cdot (a-b)^{3}:p.\end{gathered}\]

\Figs{\OneFig{MB1_338.58}{58}}
Taking the cube roots in these three equations and then adding gives
\[\EqKey{en-eq-1484-1}AEF^{\frac{1}{3}}+BFD^{\frac{1}{3}}+CDE^{\frac{1}{3}}=0.\tag*{1)}\]
Multiplying the three equations gives
\[AEF\cdot BFD\cdot CDE=-ABC^{3}.\tag*{2)}\]
Finally, since
\[(b-c)^{3}+(c-a)^{3}+(a-b)^{3}=3(b-c)(c-a)(a-b)=3p,\]
adding the three equations directly gives
\[\EqKey{en-eq-1484-3}AEF+BFD+CDE=-3ABC,\tag*{3)}\]
or
\[AFE-BFD-CDE=3ABC.\]
Now the figure shows that the triangles \NFolio{MB1}{339}in the latter formula, \(AFE\), \(BFD\), \(\ldots\), all have the same sign, so we get
\[FED=2ABC.\FnM{en6}\tag*{4)}\]\par\nobreak \FnT{en6}{We can also reach this result from equation \Go{en-eq-1484-3}{3)} without having to consult the figure, by applying the general formulas in \Go{en-1.1-s18}{§ 18} as follows. \NPar We have
\[0=ABC+ACD+ADB\]
because \(D\), \(B\), \(C\) lie on a straight line,
\[0=DCA+DAE+DEC\]
because \(E\), \(C\), \(A\) do, and
\[0=DAB+DBF+DFA\]
because \(F\), \(A\), \(B\) do (\Go{en-1.1-s18}{§ 18}, \emph{b}). And
\[DEF=AEF+AFD+ADE\]
(\Go{en-1.1-s18}{§ 18}, \emph{c}, II). Adding these four equations gives
\[DEF=ABC+AEF+DBF+DEC,\]
and adding this sum to equation \Go{en-eq-1484-3}{3)} gives
\[DEF=-2ABC,\]
as before.}

From these equations \Go{en-eq-1484-1}{1)}, .., 4) we now draw the following theorems.

\emph{If three tangents are drawn to a parabola, any two of them and the straight line through their points of contact bound a triangle. Of the three triangles thus formed, the one whose sides include the two outermost tangents has cube root equal to the sum of the cube roots of the other two triangles.} (The theorem applied in \Go{en-1.2-s174}{§ 174}, 2.)

\emph{The product of these three cube roots equals the very triangle enclosed by the three tangents.} (Analogous to \Go{en-1.2-s174}{§ 174}, 3.)

\emph{This circumscribed triangle is also equal to half the inscribed triangle whose vertices are the points of contact on the sides of the former} (\Go{en-1.2-s174}{§ 174}, 6). It follows readily that, in general, \emph{every polygon circumscribed about a parabola is half as large as the inscribed polygon whose vertices are the points of contact of the circumscribed polygon.}

\Sp{Addition}. Denote by \(A'\), \(B'\), \(C'\) the points where the fourth straight line \(\mathfrak{d}\) is cut by the fundamental lines. Then
\[(c-a)B'-cC+aA=0,\quad (a-b)C'-aA+bB=0,\]
and consequently
\[\frac{AC}{CB'}:\frac{AB}{BC'}=-\frac{c-a}{a-b}=BD:CD.\]
As is soon seen, this proportion makes it possible to solve the following problem.

\NFolio{MB1}{340}\emph{Four straight lines in a plane are given. Find the points where the parabola to be drawn tangent to the lines touches them.}

\SecKey{1.3-s263}§ 263. Let us now consider in general the relative positions of the conic
\[i(1-y)^{2}A+kB+ly^{2}C\]
and the straight line
\[a(1-v)A-bB+cvC.\]
For their common points, if indeed there are any, the proportions must be
\[i(1-y)^{2}:k:ly^{2}=a(1-v):-b:cv.\]
From this, by the reasoning often used above, follows
\[\frac{i}{a}(1-y)^{2}+\frac{k}{b}+\frac{l}{c}y^{2}=0,\]
a quadratic equation whose solution gives the values of \(y\) at the points of intersection. The straight line will accordingly cut the conic at two points, touch it at one, or fail to meet it altogether, depending on whether the roots of this equation are real and distinct, etc., and thus on whether (see \Go{en-1.3-s259}{§ 259})
\[\frac{kl}{bc}+\frac{li}{ca}+\frac{ik}{ab}=\frac{ikl}{abc}\left(\frac{a}{i}+\frac{b}{k}+\frac{c}{l}\right)\]
is negative, zero (\Go{en-1.3-s261}{§ 261}), or positive.

To find these conditions in particular for the relative positions of the straight line \(\mathfrak{e}\) and the parabola drawn tangent to the three fundamental lines and \(\mathfrak{d}\), replace \(a\), \(b\), \(c\) in the previous formula by \(a'\), \(b'\), \(c'\), and \(i\), \(k\), \(l\) by \(\frac{1}{b-c}\), \(\frac{1}{c-a}\), \(\frac{1}{a-b}\). We get
\[\frac{a'(b-c)+b'(c-a)+c'(a-b)}{a'b'c'(b-c)(c-a)(a-b)}\begin{smallmatrix}<\\=\\>\end{smallmatrix}0,\]
or
\[\frac{a'-a+b-b'+ab'-a'b}{a'b'(1-a)(1-b)(a-b)}\begin{smallmatrix}<\\=\\>\end{smallmatrix}0\tag{\(n\)}\]
if we set \(c=c'=1\), since only the ratios among the coefficients ever matter. Then \(a\) and \(b\), as well as \(a'\) and \(b'\), are definite numbers in their own right, whereas before it was only their ratios to one another that were definite.

\SecKey{1.3-s264}§ 264. Since five tangents determine a conic completely, we will now carry out an investigation similar to that in \NFolio{MB1}{341}\Go{en-1.3-s255}{§ 255} and show how the kind of conic to be drawn tangent to five straight lines in a plane can be determined from their relative positions.

Keeping the notation used so far, the conic drawn tangent to the three fundamental lines and the straight lines \(\mathfrak{d}\) and \(\mathfrak{e}\) (\Go{en-1.3-s261}{§ 261}) is an ellipse, parabola, or hyperbola depending on whether the function (\(kl+li+ik\), \Go{en-1.3-s259}{§ 259})
\[\frac{bc'-b'c+ca'-c'a+ab'-a'b}{(bc'-b'c)(ca'-c'a)(ab'-a'b)},\]
or
\[\frac{a'-a+b-b'+ab'-a'b}{(a'-a)(b-b')(ab'-a'b)}\tag{\(N\)}\]
if, as in the preceding section, we set \(c=c'=1\), is positive, zero, or negative.

Now let \(ABC\) (\Go{en-fig-MB1_338.58}{Fig. 58}) be the fundamental triangle, whose sides are cut by the fourth straight line \(\mathfrak{d}\) at the points
\[bB-C\equiv A',\quad C-aA\equiv B',\quad aA-bB\equiv C'.\]
We take all four straight lines as fixed, and therefore \(a\) and \(b\) as constant, and draw the parabola touching these lines. Imagine the fifth straight line \(\mathfrak{e}\), which cuts the fundamental lines at the points
\[b'B-C,\quad C-a'A,\quad a'A-b'B,\]
moving at will, with \(a'\) and \(b'\) therefore varying at will. Our investigation will then come down to determining when, as \(\mathfrak{e}\) moves, the function depending on \(a'\) and \(b'\) and denoted by \(N\) goes from positive to negative or from negative to positive. We will only further restrict the motion of \(\mathfrak{e}\) by the condition that this straight line must not pass through two of the six points \(A\), \(B\), .., \(B'\), \(C'\) at once, where the first four straight lines intersect. Thus when it touches the parabola it never coincides with any of these straight lines.

Now first move the straight line \(\mathfrak{e}\) across the point \(A\), so that its intersections \(C-a'A\) and \(a'A-b'B\) with \(AC\) and \(AB\) shift along these lines from one side of \(A\) to the other. Then \(a'\) passes through infinity from positive to negative or vice versa, but the function \(N\), which for \(a'=\infty\) reduces to \(-\frac{1-b}{a'b(b-b')}\), changes sign through zero. In the same way \(b'\) passes through \(\infty\) and \(N\) through \(0\) to the opposite sign when \(\mathfrak{e}\) is moved across \(B\). If the \NFolio{MB1}{342}motion crosses \(C\), so that the intersections of \(\mathfrak{e}\) with \(AC\) and \(BC\), namely \(C-a'A\) and \(b'B-C\), move along these lines simultaneously from one side of \(C\) to the other, then \(a'\) and \(b'\) change sign through zero, and \(N\), which for \(a'=b'=0\) reduces to \(-\frac{b-a}{ab(ab'-a'b)}\), changes sign through \(\infty\).

Second, suppose the line \(\mathfrak{e}\) is moved across the point \(A'\), so that its intersection \(b'B-C\) with \(BC\) passes \(A'\equiv bB-C\) along this line. Then \(b'\) passes \(b\), that is, the difference \(b-b'\) changes sign through \(0\), and the function \(N\), which has \(b-b'\) as a factor in the denominator, changes to the opposite sign through \(\infty\). It is likewise clear that when \(\mathfrak{e}\) is moved across \(B'\) or \(C'\), the differences \(a'-a\) or \(ab'-a'b\) change sign through \(0\), and therefore \(N\) changes sign through \(\infty\).

Finally, let the straight line \(\mathfrak{e}\) start from a position in which it does not meet the parabola and move until it cuts it, or vice versa. By the preceding section, at the instant of contact the numerator of \(N\), and thus \(N\) itself, changes sign through zero. For the numerator of the function denoted there by \(n\) is the same as the numerator of \(N\). But the variable factors \(a'\) and \(b'\) in the denominator of \(n\) retain finite values at contact, since otherwise \(\mathfrak{e}\) would coincide with one of the fundamental lines, contrary to our earlier assumption.

Thus during the motion of \(\mathfrak{e}\) the function \(N\) changes sign whenever one of the seven cases occurs, namely that one of the six points \(A\), \(B\), \(C\), \(A'\), \(B'\), \(C'\) goes from one side of \(\mathfrak{e}\) to the other, or that \(\mathfrak{e}\) begins to cut the parabola after having failed to meet it, or vice versa. It changes sign in no other case. For so long as \(\mathfrak{e}\) neither meets one of those six points nor touches the parabola, the coefficients \(a'\) and \(b'\) have finite values, and no one of the three factors in the denominator of \(N\), any more than its numerator, can be \(=0\). Thus \(N\) itself must remain finite.

Whenever \(N\) changes sign, the five lines, if they touched an ellipse before, become the tangents to a hyperbola afterward, and conversely. Thus it remains only to find the kind of conic determined by one particular position of the line \(\mathfrak{e}\) in which it neither touches the parabola nor passes through any of the six points. We can then infer the kind of conic for every other position of \(\mathfrak{e}\). \NFolio{MB1}{343}To this end assume that \(\mathfrak{e}\) does not meet the parabola, and that the six points lie on the same side of \(\mathfrak{e}\) as the parabola. But if five straight lines touch an ellipse, they form a region, wholly or at least partly bounded, such that from each point of it we can reach each of the five lines without having to cross any of the other four. Yet we see at once that no such region arises when \(\mathfrak{e}\) is in the position just assumed. The conic for this position is consequently a hyperbola. Now if any other position of the line \(\mathfrak{e}\) is given, move it from the position assumed before to the given one. Depending on whether an even or an odd number of the seven cases above occurs during this motion, the corresponding conic will also be a hyperbola or will be an ellipse. This yields the following result.

\emph{\Sp{Problem}. Five straight lines in a plane are given, no three of which intersect at a point. Determine what kind of conic touches all of them.}

\emph{\Sp{Solution}. Draw the parabola touching any four of the given straight lines, and then distinguish the following three cases.}

1) \emph{If the parabola does not meet the fifth straight line, the conic is an ellipse or a hyperbola depending on whether on one side, and hence on the other side too, of the fifth there is an odd or even number of the six points where the first four straight lines intersect.}

2) \emph{If the fifth straight line touches the parabola, the conic is this parabola itself.}

3) \emph{If the fifth straight line cuts the parabola, the conic is an ellipse or a hyperbola depending on whether on one side, and hence on the other side too, of the fifth there is an even or odd number of the six points of intersection of the first four straight lines.}

I pass over the special cases where one or two pairs of the five straight lines are parallel, so as not to go on at too great a length. The case where three straight lines are parallel is to be treated as equivalent to the case where three straight lines intersect at a point and therefore remains excluded.

\ShortRule
\SecKey{1.3-s265}§ 265. The remarkable property proved in \Go{en-1.3-s260}{§ 260} of a triangle circumscribed about a conic led me to investigate whether in the analogous figure in space, a \NFolio{MB1}{344}three-sided pyramid circumscribed about a surface of the second order, the four straight lines joining the vertices of the pyramid to the points of contact on the opposite faces also intersect at a point. Although I soon saw that so simple a relation could not hold here, I did manage to discover, in place of the property I had supposed, another one that seems remarkable enough to add to this chapter as an appendix, together with its derivation.

Let \(A\), \(B\), \(C\), \(D\) (\Go{en-fig-MB1_344.59}{Fig. 59}) be the vertices of the circumscribed pyramid and \(E\), \(F\), \(G\), \(H\) the respective opposite points of contact. To show first that in general the four lines \(AE\), \(BF\), \(\ldots\) do not intersect, imagine that the surface itself and the three points \(E\), \(F\), \(G\) on it are given. This also gives the point \(D\), the common intersection of the planes tangent to the surface at \(E\), \(F\), \(G\), and the straight lines \(DA\), \(DB\), \(DC\) in which these planes intersect. But any two of the three points \(A\), \(B\), \(C\), for example \(A\) and \(B\), can be chosen at will on the lines \(DA\) and \(DB\). The third, \(C\), is then found as the intersection with \(DC\) of the plane drawn through \(AB\) tangent to the surface. Now if for every choice of the two points \(A\) and \(B\) on the lines \(DA\) and \(DB\) the straight lines \(AE\) and \(BF\) were to intersect, so that the four points \(A\), \(B\), \(E\), \(F\) always lay in a plane, then \(E\) and \(F\) would have to lie in the plane \(DAB\) itself, which is contrary to the assumption.

\Figs{\OneFig{MB1_344.59}{59}}
Now imagine a cone enveloping the surface, with \(D\) as its vertex. This cone will touch the planes \(DBC\), \(DCA\), \(DAB\), which pass through \(D\) and touch the surface at \(E\), \(F\), \(G\), along the straight lines \(DE\), \(DF\), \(DG\). It will cut the plane \(ABC\) in a curve touched by the straight lines \(BC\), \(CA\), \(AB\) at the points \(I\), \(K\), \(L\) where these lines are cut by \(DE\), \(DF\), \(DG\), respectively.

But it is known that the curve along which a surface of the second order is touched by an enveloping cone lies in a plane and is of the second order, and that consequently any other plane, such as \(ABC\), also cuts such a cone in \NFolio{MB1}{345}a curve of the second order. Thus the three straight lines \(AI\), \(BK\), \(CL\) must meet at a point \(M\) (\Go{en-1.3-s260}{§ 260}).

It follows further that the three planes \(DAI\), \(DBK\), \(DCL\) intersect along the straight line \(DM\). Consequently the three lines \(AE\), \(BF\), \(CG\), which lie in these planes respectively, meet the straight line \(DM\). Equivalently, through \(D\) we can draw a straight line \(DM\) that cuts the three lines \(AE\), \(BF\), \(CG\) and thus cuts all four lines \(AE\), .., \(DH\) at once. In the same way it is proved that we can draw a straight line \(CN\) through \(C\), a straight line \(BO\) through \(B\), and also a straight line \(AP\) through \(A\), each meeting all four straight lines \(AE\), .., \(DH\). Thus if we take \(DM\), \(CN\), \(BO\) as the three guiding lines of a hyperbolic hyperboloid, then \(AE\), .., \(DH\) are four different positions of the line generating the hyperboloid. This gives the following theorem (see the end of \Go{en-1.1-s112}{§ 112}).

\emph{If a three-sided pyramid is circumscribed about a surface of the second order and the four vertices of the pyramid are joined by four straight lines to the points of contact on the opposite faces, then every other straight line that meets three of these four lines also cuts the fourth.}

\ShortRule
\Head{\HeadMark{1.3-h1516}{Chapter Three. On the Diameters and Center of a Conic and the Asymptotes of the Hyperbola}Chapter Three.\NL On the Diameters and Center of a Conic and the Asymptotes of the Hyperbola.}
\SecKey{1.3-s266}§ 266. The general expression for a conic that passes through the three fundamental points is (\Go{en-1.3-s249}{§ 249})
\[fxA-gx(1-x)B+h(1-x)C.\]

Let \(P\) and \(Q\) be two points on it, with \(x=p\) for the first and \(x=q\) for the second. Then we have
\[\begin{gathered}p'P=fpA-gp(1-p)B+h(1-p)C,\\q'Q=fqA-gq(1-q)B+h(1-q)C.\end{gathered}\]
\NFolio{MB1}{346}Eliminating \(A\) gives
\[p'qP-pq'Q=gpq(p-q)B-h(p-q)C\]
\(\equiv\) the intersection of the straight lines \(PQ\) and \(BC\).

Now suppose that the chord \(PQ\) of the conic is parallel to the fundamental line \(BC\) and consequently that their common intersection is at infinity. For this we require
\[p'q-pq'=gpq(p-q)-h(p-q)=0.\]
But since the factor \(p-q\) in this equation equals \(0\) only when \(P\) and \(Q\) coincide,
\[gpq-h=0\]
already gives the condition needed for \(PQ\) and \(BC\) to be parallel.

Now add the equations for \(P\) and \(Q\) after multiplying them by \(q\) and \(p\), respectively. This gives
\[p'qP+pq'Q=2fpqA-gpq(2-p-q)B+h(p+q-2pq)C.\]
Again assume \(PQ\) is parallel to \(BC\) so that
\[p'q-pq'=0.\]
Then
\[p'qP+pq'Q\equiv P+Q\]
\(\equiv\) the midpoint of the chord \(PQ\). If we denote this midpoint by \(M\), substitute for \(pq\) the value \(h:g\) arising from the condition just found, and for greater simplicity set
\[p+q=2h:z,\]
we get
\[M\equiv fzA+g(h-z)B+h(g-z)C.\]

\SecKey{1.3-s267}§ 267. \Sp{Consequences}. 1) In the expression just found for the midpoint of a chord parallel to \(BC\), only \(z\) varies from one chord to another. This expression with variable \(z\) therefore belongs to the line containing the midpoints of all chords parallel to \(BC\). Thus it is a straight line, and since any chord can be taken as the fundamental line \(BC\), we may conclude as follows.

\emph{The midpoints of three or more chords of a conic parallel to one another lie on a straight line.}

Such a straight line is called a \Sp{diameter} of the conic.

2) The coefficients \(f\), \(g\), \(h\) are formed in the same way from the constants \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\) of the symmetric expression in \Go{en-1.1-s64}{§ 64}, 1 (\Go{en-1.3-s249}{§ 249}). \NFolio{MB1}{347}Thus from the expression for the diameter bisecting the chord \(BC\) (for \(z=0\)) and the chords parallel to it,
\[fzA+g(h-z)B+h(g-z)C,\tag{\emph{a}}\]
we get the expression for the diameter bisecting the chords parallel to \(CA\) by changing the letters in (\emph{a}), \(A\) to \(B\), \(B\) to \(C\), \(C\) to \(A\), \(f\) to \(g\), \(g\) to \(h\), and \(h\) to \(f\). This diameter is therefore
\[f(h-w)A+gwB+h(f-w)C.\tag{\emph{b}}\]
The same change then gives the diameter (\emph{c}) on which the midpoints of \(AB\) and the chords parallel to it lie.

Now the intersection of (\emph{a}) with \(AC\)
\[\equiv fA+(g-h)C\]
for \(z=h\), and the intersection of (\emph{b}) with \(BC\)
\[\equiv gB+(f-h)C\]
for \(w=h\).

Thus if \(A\) on the conic is chosen so that \(AC\) is parallel to (\emph{a}), the first intersection is a point at infinity. It follows that
\[f+g-h=0,\]
hence the latter intersection too is at infinity, that is, \(BC\) is parallel to (\emph{b}). Thus we have the following result.

\emph{If one (a) of two diameters of a conic is parallel to the chords (\(AC\)) bisected by the other (b), then that other diameter is also parallel to the chords (\(BC\)) through whose midpoints the first passes.}

Two diameters related in this way are called \Sp{conjugate} diameters. It also follows that if one of two conjugate diameters is itself a chord, it is bisected by the other.

3) For the points at which the diameter (\emph{a}) cuts the curve, the proportions are
\[z:h-z:g-z=x:-x(1-x):1-x,\]
hence
\[z:h=x:x^{2}\text{ and }z:g=x:1,\]
from which
\[z=\pm\sqrt{gh}\text{ and }x=\pm\sqrt{\frac{h}{g}}\]
follows. Thus the diameter (\emph{a}) cuts the curve either at \NFolio{MB1}{348}two points or at none, depending on whether \(g\) and \(h\) have the same sign or different signs.

For the ellipse
\[(g+h-f)^{2}-4gh\]
is negative (\Go{en-1.3-s252}{§ 252}), so \(4gh\) is always positive. Consequently, since any two points of the ellipse can take the places of \(B\) and \(C\), we get the following result.

\emph{An ellipse is cut by each of its diameters at two points.}

Likewise, for the points where the diameter (\emph{b}) meets the conic, we find
\[x=\pm\sqrt{\frac{f}{h}}.\]
Now if we set
\[f+g-h=0\]
as in 2), so that (\emph{a}) and (\emph{b}) are conjugate diameters, the formula
\[(g+h-f)^{2}-4gh=(f+g-h)^{2}-4fg\]
reduces to \(-4fg\). For the hyperbola this formula is always positive, so \(f\) and \(g\) must then have different signs. Considering the values of \(x\) for (\emph{a}) and (\emph{b}), it further follows that if (\emph{a}) cuts the hyperbola, (\emph{b}) does not meet it at all, and conversely. Thus we have the following result.

\emph{Of two conjugate diameters of a hyperbola, one meets the hyperbola at two points, and the other at none.}

4) If we set
\[z=\frac{1}{2}(g+h-f)\]
in the expression for \(M\), or (\emph{a}), it becomes
\[M\equiv f(g+h-f)A+g(h+f-g)B+h(f+g-h)C.\]
Since this expression is unchanged by the change of letters indicated in 2), the point it expresses lies on the diameter (\emph{a}) and also on both of the other diameters (\emph{b}) and (\emph{c}). We conclude that any three diameters intersect at a point, and hence we have the following result.

\emph{All the diameters of a conic intersect at a point.} This point is called the \Sp{center} of the conic.

\emph{All diameters that are also chords therefore have the center of the conic as their own midpoint.}

5) The sum of the coefficients in the expression for the center is
\[-f^{2}-g^{2}-h^{2}+2gh+2hf+2fg.\]

\NFolio{MB1}{349}Since this sum equals \(0\) for the parabola (\Go{en-1.3-s252}{§ 252}), it follows that \emph{all diameters of a parabola are parallel to one another.}

\SecKey{1.3-s268}§ 268. \Sp{Additions}. \emph{a}) The expression for a conic inscribed in the fundamental triangle \(ABC\) is (\Go{en-1.3-s258}{§ 258})
\[i(1-y)^{2}A+kB+ly^{2}C.\]
To find the expression for the center of this conic, take the points of contact (\Go{en-1.3-s260}{§ 260}),
\[kB+lC=fA',\quad lC+iA=gB',\quad iA+kB=hC'\]
(\Go{en-fig-MB1_349.60}{Fig. 60}), where therefore
\[f=k+l,\quad g=l+i,\quad h=i+k,\]
as fundamental points. Thus substitute in the preceding expression, for \(iA\), \(kB\), \(lC\), respectively,
\[\frac{1}{2}(gB'+hC'-fA'),\quad \frac{1}{2}(hC'+fA'-gB'),\quad \frac{1}{2}(fA'+gB'-hC'),\]
and after the requisite reduction we get
\[fyA'-gy(1-y)B'+h(1-y)C'.\]

\Figs{\OneFig{MB1_349.60}{60}}
Now the center of the conic expressed in this way is
\[M\equiv f(g+h-f)A'+g(h+f-g)B'+h(f+g-h)C'.\]
If we replace \(fA'\), \(gB'\), \(hC'\) here once more by \(kB+lC\), etc., and \(g+h-f\), \(\ldots\) respectively by \(2i\), \(\ldots\), we get
\[M\equiv i(k+l)A+k(l+i)B+l(i+k)C\]
as the expression for the center of the conic inscribed in the triangle \(ABC\).

\emph{b}) From the expressions for \(A'\), \(B'\), \(C'\) it follows that
\[gB'=fA'+hC'-2kB.\]

Using this to eliminate \(B'\) from the expression for the conic circumscribed about \(A'B'C'\) and from the expression for its center gives
\[fy^{2}A'+2ky(1-y)B+h(1-y)^{2}C'\]
\NFolio{MB1}{350}and
\[M\equiv 2fhA'-4k^{2}B+2fhC',\]
or, more simply, if we set
\[\frac{1-y}{y}=v\text{ and }\frac{fh}{4k^{2}}=\alpha\]
(\Go{en-1.1-s61}{§ 61}, V),
\[\alpha A'+vB+v^{2}C'\text{ and }M\equiv 2\alpha A'-B+2\alpha C'.\]
These are the general expression for a conic that is touched at \(A'\) and \(C'\) by \(A'B\) and \(C'B\), and the expression for its center.

\emph{c}) If we denote the midpoint of \(A'C'\) by \(N\), then
\[M\equiv 4\alpha N-B.\]
Thus we have the following result.

\emph{If two tangents are drawn to a conic, their intersection and the midpoint of the chord joining the points of contact lie on a straight line with the center of the conic.}

\emph{Thus if a second triangle \(A'B'C'\) is inscribed in a triangle \(ABC\) so that the straight lines \(AA'\), \(\ldots\) through opposite vertices intersect at a point, then the straight lines joining the midpoints of the sides \(B'C'\), \(\ldots\) of the inscribed triangle to the vertices \(A\), \(\ldots\) of the circumscribed one also meet at a point. This point is the center of the conic that touches the sides of the circumscribed triangle at the vertices of the inscribed one.}

\emph{d}) The intersections of the straight line \(BNM\) with the conic are
\[\alpha A'+\sqrt{\alpha}B+\alpha C'\equiv 2\sqrt{\alpha}N+B\]
for \(v=+\sqrt{\alpha}\), and
\[\alpha A'-\sqrt{\alpha}B+\alpha C'\equiv 2\sqrt{\alpha}N-B\]
for \(v=-\sqrt{\alpha}\).

Call one intersection \(K\) and the other \(L\). From these expressions combined with \(M\equiv 4\alpha N-B\) it follows that
\[BM:NM=BK^{2}:NK^{2}=BL^{2}:NL^{2}(=4\alpha:1).\]

\SecKey{1.3-s269}§ 269. \emph{In the triangle \(ABC\)} (\Go{en-fig-MB1_351.61}{Fig. 61}) \emph{the triangle \(A'B'C'\) is inscribed, in it the triangle \(A''B''C''\), in it the triangle \(A'''B'''C'''\), and so on, in such a way that each of the three series of corresponding vertices, \(A\), \(A'\), \(\ldots\); \(B\), \(B'\), \(\ldots\); \(C\), \(C'\), \(\ldots\), lies on a straight line and these three straight lines intersect at a point \(D\). Then} \NFolio{MB1}{351}\emph{a conic can be inscribed in the triangle \(ABC\) that touches its sides at the points \(A'\), \(B'\), \(C'\), and a conic in the triangle \(A'B'C'\) with points of contact \(A''\), \(B''\), \(C''\), and a conic in \(A''B''C''\) with points of contact \(A'''\), \(B'''\), \(C'''\), and so on without end. I now maintain that the centers of all these conics lie on a straight line through \(D\).}

\Sp{Proof}. First set, for brevity,
\[\begin{gathered}k+l=i',\quad l+i=k',\quad i+k=l',\\k'+l'=i'',\quad l'+i'=k'',\quad i'+k'=l'',\\k''+l''=i''',\quad l''+i''=k''',\quad i''+k''=l''',\end{gathered}\]
and so on. Now let
\[dD=iA+kB+lC,\]
where
\[d=i+k+l.\]
Then
\[i'A'=kB+lC,\quad k'B'=lC+iA,\quad l'C'=iA+kB,\]
hence
\[i'A'+k'B'+l'C'\equiv iA+kB+lC\equiv D,\]
and consequently, since
\[A'D\cdot B'C'\equiv A'',\]
etc., we have
\[i''A''=k'B'+l'C',\quad k''B''=l'C'+i'A',\quad l''C''=i'A'+k'B'.\]

\Figs{\OneFig{MB1_351.61}{61}}
Now the center \(M\) of the conic that touches the triangle \(ABC\) at the points
\[A'\equiv kB+lC,\ldots\]
is (\Go{en-1.3-s268}{§ 268}, \emph{a}) given by
\[mM=i(k+l)A+\ldots=ii'A+kk'B+ll'C,\]
where
\[m=ii'+kk'+ll'.\]
Likewise for the center \(M'\) of the next conic, touching the triangle \(A'B'C'\) at the points
\[A''\equiv k'B'+l'C',\ldots,\]
we have
\[\begin{aligned}m'M'&=i'(k'+l')A'+\ldots=i'i''A'+k'k''B'+l'l''C'\\&=i''(kB+lC)+k''(lC+iA)+l''(iA+kB)\\&=i(k''+l'')A+\ldots=ii'''A+kk'''B+ll'''C,\end{aligned}\]
\NFolio{MB1}{352}where
\[m'=i'i''+\ldots=ii'''+\ldots\FnM{en7}.\]\par\nobreak \FnT{en7}{In the same way
\[ii''''+kk''''+ll''''=i'i'''+k'k'''+l'l'''=i''^{2}+k''^{2}+l''^{2},\]
and generally
\[ii^{(p)}+kk^{(p)}+ll^{(p)}=i^{(q)}i^{(p-q)}+\ldots,\]
where \(p\) and \(q\) denote positive integers and \(p>q\).}

\noindent From these expressions for \(M\) and \(M'\) it follows further that
\[m'M'-mM=i(i'''-i')A+k(k'''-k')B+l(l'''-l')C,\]
and since
\[i'''-i'=k''+l''-i'=i'+k'+l'=2(i+k+l)=2d,\]
and likewise
\[k'''-k'=l'''-l'=2d\FnM{en8},\]\FnT{en8}{These relations can also be expressed more generally. First, we have
\[i^{(p)}+k^{(p)}+l^{(p)}=2^{p}(i+k+l).\]
\NPar Further, we have
\[k-i=i'-k'=k''-i''=i'''-k'''=\text{ etc.}\]
and
\[i^{(p)}-i^{(q)}=k^{(p)}-k^{(q)}=l^{(p)}-l^{(q)}=\frac{1}{3}(2^{p}-2^{q})(i+k+l)\]
when \(p-q\) is a positive even number. \NPar Finally, if \(t\), \(u\), \(v\), \(w\) are positive integers and \(t+u-v-w\) is a positive even number, we find
\[(i^{(t)}i^{(u)}+k^{(t)}k^{(u)}+l^{(t)}l^{(u)})-(i^{(v)}i^{(w)}+\ldots)=\frac{1}{3}(2^{t+u}-2^{v+w})(i+k+l)^{2}.\]
}we get
\[m'M'-mM=2d(iA+kB+lC)=2d^{2}D.\]

Thus \(M\) and \(M'\) lie on a straight line through \(D\), and so do the centers of any two other successive conics, and consequently the entire series of centers.

To find the law according to which the centers are distributed on this straight line, we have
\[m'M'-mM=2d^{2}D=2(i+k+l)^{2}D\]
and likewise
\[m''M''-m'M'=2(i'+k'+l')^{2}D=8d^{2}D,\]
hence
\[M\equiv m'M'-2d^{2}D,\text{ and }M''\equiv m'M'+8d^{2}D,\]
and consequently (\Go{en-1.2-s237}{§ 237})
\[(M',D,M,M'')=-\frac{1}{4},\]
and likewise
\[(M'',D,M',M''')=-\frac{1}{4},\]
and so on. Thus, given \(D\), \(M\), and \(M'\), we can find the following centers \(M''\), \(M'''\), \(\ldots\).

\NFolio{MB1}{353}From these cross-ratios it follows further (\Go{en-1.2-s184}{§ 184}) that
\[(M',M'',D,M)=5,\quad (M',M'',M''',D)=\frac{5}{4},\]
hence (\Go{en-1.2-s185}{§ 185})
\[(M',M'',M''',M)=\frac{25}{4},\]
and therefore
\[(M,M',M'',M''')=\frac{25}{21},\]
and likewise
\[(M',M'',M''',M'''')=\frac{25}{21},\]
and so on. This determines the law of the centers after the manner of recurrent series.

\ShortRule
\SecKey{1.3-s270}§ 270. By \Go{en-1.1-s61}{§ 61}, V, the general expression for a conic touched by the fundamental lines \(AB\) and \(CB\) at the fundamental points \(A\) and \(C\) is
\[\alpha A+vB+v^{2}C.\]
For a tangent to it at \(v=v'\), \Go{en-1.1-s77}{§ 77} gives the expression
\[\alpha A+(v'+x)B+(v'^{2}+2v'x)C,\]
or, if we set \(v'+2x=y\),
\[2\alpha A+(v'+y)B+2v'yC.\]

Likewise a second tangent, with \(v=v''\) at the point of contact, has the expression
\[2\alpha A+(v''+z)B+2v''zC.\]

Now let \(v'\) and \(v''\) be the roots of the quadratic equation
\[v^{2}+v+\alpha=0.\]
Thus the conic is a hyperbola (\Go{en-1.3-s252}{§ 252}), the two points of contact are at infinity (\Go{en-1.1-s89}{§ 89}), and the two tangents are the asymptotes of the hyperbola. But if, since we must have \(\alpha<\frac{1}{4}\), we first set \(\alpha=\frac{1}{4}(1-m^{2})\), it follows from the quadratic equation that
\[v'=-\frac{1}{2}(1-m),\quad v''=-\frac{1}{2}(1+m).\]

Substituting these values into the expressions for the tangents gives
\[\begin{gathered}(1-m^{2})A+(2y-1+m)B-2(1-m)yC,\\(1-m^{2})A+(2z-1-m)B-2(1+m)zC,\end{gathered}\]
or, more simply, if we set
\[2y=(1-m)t\text{ and }2z=(1+m)u,\]
\[\begin{gathered}(1+m)A-(1-t)B-(1-m)tC,\\(1-m)A-(1-u)B-(1+m)uC.\end{gathered}\]

\NFolio{MB1}{354}These, then, are the expressions for the two asymptotes of the hyperbola with expression
\[\frac{1}{4}(1-m^{2})A+vB+v^{2}C.\]
We will try to work out from them some of the more noteworthy properties of these lines.

\SecKey{1.3-s271}§ 271. First, for the intersection of the asymptotes we find
\[t=-\frac{1+m}{1-m},\quad u=-\frac{1-m}{1+m},\]
so the intersection itself is
\[(1-m^{2})A-2B+(1-m^{2})C,\]
which is the center of the hyperbola (\Go{en-1.3-s268}{§ 268}, \emph{b}). Thus we have the following result.

\emph{The two asymptotes of a hyperbola intersect at its center.}

Further, let the intersections of the two asymptotes with the fundamental lines \(BC\), \(CA\), \(AB\) be, respectively, \(D\), \(E\), \(F\) for one and \(D'\), \(E'\), \(F'\) for the other (\Go{en-fig-MB1_354.62}{Fig. 62}). Then we have
\[\begin{aligned}mD&=B-(1-m)C,&\quad -mD'&=B-(1+m)C,\\-2mE&=(1-m)C-(1+m)A,&\quad 2mE'&=(1+m)C-(1-m)A,\\mF&=(1+m)A-B,&\quad -mF'&=(1-m)A-B.\end{aligned}\]

\Figs{\OneFig{MB1_354.62}{62}}
Combining these six equations now gives
\[D+D'=2C\text{ and }F+F'=2A,\tag*{1)}\]
that is, \(C\) is the midpoint of \(DD'\), and likewise \(A\) of \(FF'\). Thus we have the following result.

\emph{If a tangent is drawn to a hyperbola, its segment between the asymptotes is bisected at the point of contact.} We also have
\[E+E'=C+A,\tag*{2)}\]
that is, \(EE'\) and \(CA\) have the same midpoint. Thus we have the following result.

\NFolio{MB1}{355}\emph{If a straight line cuts a hyperbola, the segment between the points of the hyperbola and the segment between the asymptotes have the same midpoint.} Further,
\[D+F=2E\text{ and }D'+F'=2E',\tag*{3)}\]
that is, \(E\) is the midpoint of \(DF\) and \(E'\) of \(D'F'\). Hence we have the following result.

\emph{If two tangents are drawn to a hyperbola, the segments they cut off on its two asymptotes are bisected by the straight line joining the points of contact.} Further,
\[m(D-F')=(1-m)(A-C)\text{ and }m(F-D')=(1+m)(A-C),\tag*{4)}\]
that is, \(DF'\) and \(FD'\) are parallel to \(AC\). In other words, we have the following result.

\emph{The straight lines joining the points at which two tangents drawn to a hyperbola cut the asymptotes are parallel to one another and to the chord through the points of contact.}

\ShortRule
\Head{\HeadMark{1.3-h1573}{Chapter Four. Mutual Correspondence Between Points and Straight Lines With Respect to a Conic}Chapter Four.\NL Mutual Correspondence Between Points and Straight Lines With Respect to a Conic.}
\SecKey{1.3-s272}§ 272. The properties of parallel chords of a conic noted in the preceding chapter can be generalized considerably by considering a figure related to it by a collineation.

Let \(A\), \(B\), \(C\), \(D\) and \(A'\), \(B'\), \(C'\), \(D'\) be two systems of four points, each lying in a plane, with no three points of either system on a straight line. Let the points correspond in order, \(A'\) to \(A\), \(B'\) to \(B\), and so on. By the law of the relationship of collineation, for any fifth point of one system we can find the corresponding fifth point of the other (\Go{en-1.2-s219}{§ 219}).

Now draw a conic through the first four points. Its corresponding curve passes through the latter four points and is likewise a conic (\Go{en-1.2-s220}{§ 220}, \emph{c}). Thus to each point on one conic there corresponds a point on the other, and the tangent at the first to the tangent at the second.

\NFolio{MB1}{356}On the conic drawn through \(A\), .., \(D\), take two further points \(E\) and \(F\) (\Go{en-fig-MB1_356.63}{Fig. 63}) so that the three chords \(AB\), \(CD\), \(EF\) intersect at a point \(Z\). Then if \(E'\), \(F'\) are the corresponding points to \(E\), \(F\) on the other conic, the chord \(E'F'\) will also pass through the point \(Z'\equiv A'B'\cdot C'D'\), which corresponds to \(Z\). Further, since the initial two systems of four points, \(A\), .., \(D\) and \(A'\), .., \(D'\), can be chosen entirely independently of each other, let \(A'B'\) and \(C'D'\) be parallel to one another. Then \(Z'\) is a point at infinity, and consequently \(E'F'\) is parallel to these chords too. If we now denote the midpoints of \(A'B'\), \(C'D'\), \(E'F'\) by \(M'\), \(N'\), \(O'\), respectively, then by \Go{en-1.3-s267}{§ 267} these points lie on a straight line through the center of the conic, which we can call \(z'\). If \(M\), \(N\), \(O\) are the corresponding points on the lines \(AB\), \(CD\), \(EF\) of the first figure, they too lie on a straight line \(z\). But more is true. Because cross-ratios between corresponding points in figures related by a collineation are equal (\Go{en-1.2-s221}{§ 221}, 2), we must have
\[(A,B,Z,M)=(A',B',Z',M').\]

\Figs{\OneFig{MB1_356.63}{63}}
Now since \(Z'\) is at infinity, \(A'Z'\) and \(B'Z'\) are to be treated as equal, so that \(A'Z'=-Z'B'\). Since also \(A'M'=M'B'\), we have
\[(A',B',Z',M')=-1,\]
and hence
\[(A,B,Z,M)=-1,\]
and likewise
\[(C,D,Z,N)=-1,\quad (E,F,Z,O)=-1.\]
This gives us the following theorem.

\NFolio{MB1}{357}1) \emph{Take a system of three or more chords of a conic that intersect at one and the same point \(Z\), and determine on each chord a further point so that it and the point \(Z\) divide the chord harmonically. Then all these further points (\(M\), \(N\), \(O\), ..) lie on a straight line \(z\).}

Draw tangents to the second conic at \(A'\) and \(B'\). Their intersection lies on a straight line with the midpoint \(M'\) of \(A'B'\) and the center of the conic (\Go{en-1.3-s268}{§ 268}, \emph{c}), that is, on the straight line \(z'\). Applying this to the first conic, we have the following result.

2) \emph{On the line \(z\) lie the intersections of pairs of tangents drawn at the endpoints of the same chord} (at \(A\) and \(B\), at \(C\) and \(D\), etc.).

Set
\[AC\cdot BD\equiv V\text{ and }AD\cdot BC\equiv W.\]
Then by \Go{en-1.2-s198}{§ 198}, 3 we have
\[(A,B,Z,VW)=(C,D,Z,VW)=-1.\]
Thus the straight line \(VW\) is the same as \(z\), which gives the following result.

3) \emph{The line \(z\) also contains the intersections of pairs of straight lines joining the endpoints of two chords.}

Finally, since
\[(A,B,Z,z)=-1,\]
if \(Z\) lies beyond the segment with endpoints \(A\) and \(B\), the intersection of \(z\) with \(AB\) must fall between \(A\) and \(B\). It must still fall between them when \(A\) and \(B\) are infinitely close to one another, that is, when \(ZAB\) becomes a tangent. Thus we have the following result.

4) \emph{If the common intersection of the chords, \(Z\), lies outside the conic and two tangents to the conic are drawn from \(Z\), the points of contact also fall on the line \(z\). They are consequently the very points at which this line cuts the curve.}

\SecKey{1.3-s273}§ 273. Conversely, take any point \(U\) outside the conic on the straight line \(z\), and draw two tangents \(UG\) and \(UH\) to the conic from it, with \(G\) and \(H\) as the points of contact. Then \(G\) and \(H\) lie on a straight line with \(Z\). For suppose they did not. Let \(ZG\) cut the curve again at \(H_{\prime}\). The intersection of the tangents at \(G\) and \(H_{\prime}\) would have to be a point of \(z\). Hence since the tangent at \(G\) cuts \(z\) at \(U\), the tangent at \(H_{\prime}\) would also have to pass through \(U\). \NFolio{MB1}{358}Consequently it would have to be possible to draw three tangents \(UG\), \(UH\), \(UH_{\prime}\) from \(U\) to the conic, which is impossible. Thus we have the following result.

\emph{Take a conic and a straight line \(z\) in a plane. If we draw pairs of tangents to the curve from three or more points of the straight line lying outside the curve, all the straight lines joining the points of contact of the respective pairs intersect at one and the same point \(Z\).}

Thus just as a straight line \(z\) corresponds to every point \(Z\) in the plane of a conic, so conversely to each straight line \(z\) there corresponds a point \(Z\) in relation to which the straight line has the properties just discussed.

\SecKey{1.3-s274}§ 274. As before, let \(AB\) be one of the chords through \(Z\) and \(M\) the intersection of this chord with \(z\). Then
\[(A,B,Z,M)=-1.\]
It follows that one of the two points \(Z\) and \(M\) falls inside \(AB\) and the other outside, so that if \(Z\) lies outside or inside the conic, \(z\) cuts it or fails to meet it, respectively. If the point \(Z\) lies outside the conic and then moves all the way to the curve itself, the two tangents to be drawn through \(Z\) and the straight line \(z\) joining the points of contact (\Go{en-1.3-s272}{§ 272}, 4) merge into one. Thus when \(Z\) falls on the conic, \(z\) becomes the tangent at this point. Finally, for \(Z\) at infinity, the chords become parallel to one another and \(z\) becomes a diameter of the conic. This is the standard case taken as our starting point.

\SecKey{1.3-s275}§ 275. To find the straight line \(z\) corresponding to a given point \(Z\) when \(Z\) lies outside the conic, the simplest way is to draw two tangents \(ZS\), \(ZT\) (\Go{en-fig-MB1_358.64}{Fig. 64}) from \(Z\) to the conic. Then the straight line \(ST\) joining the points of contact will be the required \(z\).

By \Go{en-1.3-s272}{§ 272}, 2 the following procedure works in general, whether the given point \(Y\) lies inside or outside the conic. Draw two straight lines \(ST\) and \(UV\) through \(Y\) cutting the curve, and draw tangents at the endpoints of these chords, which intersect at \(Z\) and \(W\), respectively. Then \(ZW\) is the required straight \NFolio{MB1}{359}line \(y\) corresponding to \(Y\). It follows at once that if \(Z\) lies outside, every point \(Y\) of the straight line \(z\) corresponds to a straight line \(y\) through \(Z\).

\Figs{\OneFig{MB1_358.64}{64}}
Let \(Y\) lie between \(S\) and \(T\), as in the figure, and thus inside the conic, and let \(X\) be any third point on the straight line \(ZW\) or \(y\), which then falls outside the conic. By \Go{en-1.3-s273}{§ 273} the straight line drawn through the points of contact of the tangents from \(X\) to the conic will pass through \(Y\). Now since this straight line is the line corresponding to the point \(X\) (\Go{en-1.3-s272}{§ 272}, 4), we conclude that even when the point \(Y\) lies inside the conic and its corresponding straight line \(y\) therefore falls outside it, every point \(X\) on the latter corresponds to a straight line passing through the former.

Finally, since the tangent \(SZ\) drawn at \(S\) corresponds to this point of the conic itself (preceding section), and the straight line \(ST\) through \(S\) corresponds to the point \(Z\) on that tangent, we can state the following theorem in general.

1) If the straight line \(x\) corresponds to the point \(X\), then conversely every point of \(x\) corresponds to a straight line through \(X\).

From this we readily infer the following.

2) If \(X\), \(Y\) are two points and \(x\), \(y\) their corresponding straight lines, then the straight line drawn through \(X\) and \(Y\) corresponds to the point of intersection of \(x\), \(y\).

For a point on \(x\) corresponds to a straight line through \(X\), and a point on \(y\) to a straight line through \(Y\), and thus the common point of \(x\) and \(y\) corresponds to the straight line that goes through \(X\) and \(Y\) at once.

If \(Z\) is a third point on the straight line \(XY\), its corresponding straight line \(z\) must pass through the point \(x\cdot y\) corresponding to the straight line \(XY\). Conversely, if a third straight line \(z\) is drawn through the point \(x\cdot y\), then \(Z\) must lie on \(XY\), since otherwise the common intersection of \(x\), \(y\), \(z\) would correspond to three different straight lines \(YZ\), \(ZX\), \(XY\). Thus we have the following result.

3) If three or more points lie on a straight line, their corresponding straight lines intersect at a point, and conversely.

Notice further that if the straight line on which the points \(X\), \(Y\), \(Z\) lie is taken to be at infinity, the straight lines \(x\), \(y\), \(z\) meeting at a point become diameters of the conic. We thus return to the theorem that all diameters intersect at a point.

\SecKey{1.3-s276}\NFolio{MB1}{360}§ 276. As we soon see, the theorems just obtained can be used to great advantage to derive new, analogous properties of conics from certain ones already found. Just as every point in the plane of such a curve corresponds to a straight line, and conversely, so too for every third-class property (\Go{en-1.2-s248}{§ 248}) of conics according to which certain straight lines intersect at a point or certain points lie on a straight line, there is a corresponding property to be found with the help of those theorems. In it points and straight lines exchange places, as do lying on one straight line and meeting at one point.

To illustrate this first with a pair of simple examples, let us consider the triangle \(ABC\) (\Go{en-fig-MB1_349.60}{Fig. 60}) circumscribed about a conic and touching it at \(A'\), \(B'\), \(C'\). Here the points \(A'\), \(B'\), \(C'\) correspond to the straight lines \(BC\), \(CA\), \(AB\). Hence the points \(A\), \(B\), \(C\) correspond to the straight lines \(B'C'\), \(C'A'\), \(A'B'\), and consequently the straight lines \(AA'\), \(BB'\), \(CC'\) correspond to the points \(BC\cdot B'C'\), \(CA\cdot C'A'\), \(AB\cdot A'B'\). Now since those three straight lines intersect at a point (\Go{en-1.3-s260}{§ 260}), these three points must lie on a straight line, as also follows already from \Go{en-1.2-s198}{§ 198}, 4.

Here is another example. If \(A\), \(B\), \(C\), \(D\) are four points on a conic and, for brevity, we denote the tangent drawn at \(A\) by \(\mathrm{t}A\), etc., then the points \(\mathrm{t}A\cdot\mathrm{t}B\) and \(\mathrm{t}C\cdot\mathrm{t}D\) lie on a straight line with \(AC\cdot BD\) (\Go{en-1.3-s272}{§ 272}, 2, 3). Consequently, if we interchange \(B\) and \(D\), \(\mathrm{t}A\cdot\mathrm{t}D\) and \(\mathrm{t}B\cdot\mathrm{t}C\) also lie on a straight line with \(AC\cdot BD\). With reference to \Go{en-fig-MB1_361.65}{Fig. 65}, where
\[\begin{gathered}\mathrm{t}A\cdot\mathrm{t}B\equiv E,\quad \mathrm{t}B\cdot\mathrm{t}C\equiv F,\quad \mathrm{t}C\cdot\mathrm{t}D\equiv G,\\\mathrm{t}D\cdot\mathrm{t}A\equiv H,\quad AC\cdot BD\equiv N\end{gathered},\]
this gives the familiar theorem.

\emph{If we inscribe a quadrilateral (\(ABCD\)) in a conic and circumscribe another (\(EFGH\)) about the same conic, the points of contact of the latter being the vertices of the former, then the four diagonals of the two quadrilaterals intersect at a point (\(N\)).}

Now to find the analogous theorem, the point \(\mathrm{t}A\cdot\mathrm{t}C\equiv I\) corresponds to the straight line \(AC\), and the point \(\mathrm{t}B\cdot\mathrm{t}D\equiv K\) to the straight line \(BD\). The straight lines \(AB\) and \(CD\) correspond to the points \(E\) and \(G\), so the point \(AB\cdot CD\equiv L\) corresponds to the straight line \(EG\), and likewise the point \(AD\cdot BC\equiv M\) to the straight line \(FH\). Since the four straight lines \(AC\), \(BD\), \(EG\), \(FH\) intersect at a point, the four points \(I\), \(K\), \(L\), \(M\) must lie on a straight line. That is, we have the following result.

\NFolio{MB1}{361}\emph{For two quadrilaterals inscribed in and circumscribed about a conic in the same way, the four points of intersection of opposite sides lie on a straight line.}

\Figs{\OneFig{MB1_361.65}{65}}
It can also be noted in this figure that the straight line \(ENG\) passes through the point \(M\) as well, since the four points \(E\), \(G\), \(N\), \(M\) lie on the straight line corresponding to the point \(L\). In the same way \(F\), \(H\), \(N\), \(L\) are also on a straight line, namely the one corresponding to the point \(M\). Now by \Go{en-1.2-s198}{§ 198}, 3 we have
\[(A,B,L,NM)=-1.\]
Consequently the four straight lines \(NA\), \(NB\), \(NL\), \(NM\), that is, \(AC\), \(BD\), \(FH\), \(EG\), divide the straight line \(ABL\), and hence every other straight line (\Go{en-1.2-s189}{§ 189}), harmonically. Finally, since \(EA\), \(EB\), \(ENM\) cut the straight line \(IL\) at \(I\), \(K\), \(M\), we have also
\[(I,K,L,M)=-1.\]
Thus we have the following result.

\emph{The four diagonals of the two quadrilaterals divide every other straight line harmonically. Likewise, the four points of intersection of opposite sides, which lie on a straight line, form a harmonic division.}

\ShortRule
\Head{\HeadMark{1.3-h1613}{Properties of Hexagons Inscribed in and Circumscribed About a Conic}Properties of Hexagons Inscribed in and Circumscribed About a Conic}
\SecKey{1.3-s277}§ 277. By \Go{en-1.1-s63}{§ 63}, 1, the general expression for a conic that cuts each of the three fundamental sides at two points is
\[\alpha(v-a)(v-a')A+\beta(v-b)(v-b')B+\ldots,\]
\NFolio{MB1}{362}or, if we want to work out only polygonal division ratios and therefore use the abbreviated calculus, according to which the coefficients \(\alpha\), \(\beta\), \(\gamma\) can be joined to the letters \(A\), \(B\), \(C\),
\[(v-a)(v-a')A+(v-b)(v-b')B+(v-c)(v-c')C.\]

If the intersections of the curve with \(BC\), \(CA\), \(AB\) are, respectively, \(M\), \(P\); \(N\), \(Q\); \(O\), \(R\) (\Go{en-fig-MB1_362.66}{Fig. 66}), then we have
\[M=(a-b)(a-b')B+(a-c)(a-c')C\]
for \(v=a\),
\[N=(b-c)(b-c')C+(b-a)(b-a')A\]
for \(v=b\),
\[O=(c-a)(c-a')A+(c-b)(c-b')B\]
for \(v=c\),
\[P=(a'-b)(a'-b')B+(a'-c)(a'-c')C\]
for \(v=a'\),
\[Q=(b'-c)(b'-c')C+(b'-a)(b'-a')A\]
for \(v=b'\), and
\[R=(c'-a)(c'-a')A+(c'-b)(c'-b')B\]
for \(v=c'\).

From this follow the triangular division ratios
\[\begin{gathered}\frac{BM}{MC}\cdot\frac{CN}{NA}\cdot\frac{AO}{OB}=-\frac{a-c'}{a-b'}\cdot\frac{b-a'}{b-c'}\cdot\frac{c-b'}{c-a'},\\\frac{BP}{PC}\cdot\frac{CQ}{QA}\cdot\frac{AR}{RB}=-\frac{a'-c}{a'-b}\cdot\frac{b'-a}{b'-c}\cdot\frac{c'-b}{c'-a},\end{gathered}\]
so that
\[\frac{BM\cdot BP}{MC\cdot PC}\cdot\frac{CN\cdot CQ}{NA\cdot QA}\cdot\frac{AO\cdot AR}{OB\cdot RB}=1.\tag*{I)}\]
In other words, we have the following result.

\emph{Given a triangle \(ABC\) and a conic cutting each side or its extension, the product of the six ratios in which the sides \(BC\), \(CA\), \(AB\) of the triangle are divided, each in two places, by the conic is equal to unity.}

\SecKey{1.3-s278}§ 278. Conversely, construct from six points \(M\), \(\ldots\), \(R\) in a plane a triangle \(ABC\) by setting
\[NQ\cdot OR\equiv A,\quad OR\cdot MP\equiv B,\quad MP\cdot NQ\equiv C.\]
If equation I) then holds between the segments of the sides of the triangle, \NFolio{MB1}{363}the six points lie on a conic. For five points determine a conic completely. If the conic determined by \(M\), \(N\), \(O\), \(P\), \(Q\) met the straight line \(AB\), besides at \(O\), at a point \(R'\) other than \(R\), the preceding equation I) would still have to hold on substituting \(R'\) for \(R\) in it. Consequently we would have the proportion
\[AR:RB=AR':R'B,\]
which is impossible.

\Figs{\OneFig{MB1_362.66}{66}}
Now we saw in \Go{en-1.2-s243}{§ 243}, 2 that the same equation I) also held for two triangles \(ABC\) and \(A'B'C'\) (Fig. 52) when the straight lines through corresponding vertices intersected at a point, so that the intersections of corresponding sides lay on a straight line, and \(M\), \(N\), \(\ldots\), \(R\), distributed as here along the sides of the triangle \(ABC\), were the intersections of noncorresponding sides. Combined with the theorem of the previous section just reversed, this gives us the following theorem.

\emph{If two triangles in a plane, \(ABC\) and \(A'B'C'\), are so placed that the three straight lines \(AA'\), \(BB'\), \(CC'\) through corresponding vertices intersect at a point, then the three intersections \(BC\cdot B'C'\), \(CA\cdot C'A'\), \(AB\cdot A'B'\) of corresponding sides lie on a straight line, and the six intersections \(BC\cdot C'A'\), \(BC\cdot A'B'\), \(CA\cdot A'B'\), etc., of noncorresponding sides lie on a conic.}

\SecKey{1.3-s279}§ 279. The theorem quoted from \Go{en-1.2-s243}{§ 243} can be reversed in two ways.

\emph{a}) If the points \(BC\cdot B'C'\), \(CA\cdot C'A'\), \(AB\cdot A'B'\) lie on a straight line, then conversely the straight lines \(AA'\), \(BB'\), \(CC'\) intersect at a point, and consequently equation I) holds between the segments of the sides of the triangle \(ABC\). For if \(CC'\) did not pass through the point \(AA'\cdot BB'\), let the straight line through \(C\) and this point cut \(B'C'\) at \(C''\). By the direct theorem, since \(B'C''\) lies on \(B'C'\), the points \(BC\cdot B'C'\), \(CA\cdot C''A'\), \(AB\cdot A'B'\) would lie on a straight line. Thus the straight line through \(BC\cdot B'C'\) and \(AB\cdot A'B'\) would contain \(CA\cdot C''A'\) in addition to \(CA\cdot C'A'\). Consequently the three lines \(CA\), \(C'A'\), \(C''A'\) would have to meet at one and the same point on this straight line, which cannot be, since the last two already meet at \(A'\).

\emph{b}) If equation I) holds between the segments of the sides of the triangle \(ABC\), then the intersections of the corresponding \NFolio{MB1}{364}sides of the two triangles lie on a straight line, and hence by \emph{a}) the straight lines through corresponding vertices intersect at a point. For suppose the straight line through the points \(BC\cdot B'C'\) and \(AB\cdot A'B'\) did not also contain the point \(CA\cdot C'A'\). Let \(CA\) cut this straight line at \(X\) and \(MX\) cut \(AB\) at \(R'\). Then by \emph{a}) equation I) would still have to hold when \(R'\) was substituted for \(R\) in it, which is impossible, as was already shown in \Go{en-1.3-s278}{§ 278}.

Now from this double reversal of the theorem in \Go{en-1.2-s243}{§ 243}, and the converse of the theorem in \Go{en-1.3-s277}{§ 277}, it follows readily that of the four conditions,

1) the three straight lines through corresponding vertices intersect at a point,

2) the three points in which corresponding sides intersect lie on a straight line,

3) the six intersections of noncorresponding sides lie on a conic,

4) equation I),

\noindent any one can be taken as the hypothesis, and the other three in each case as consequences. Leaving out the fourth condition gives three different theorems, one of which was already stated in \Go{en-1.3-s278}{§ 278}. The other two, in which 3) is taken as a consequence of 2) and vice versa, will form the subject of the next section.

\SecKey{1.3-s280}§ 280. 1) \emph{If, of two triangles \(ABC\) and \(A'B'C'\) in a plane, the three intersections of corresponding sides lie on a straight line, a conic can be drawn through the six intersections of noncorresponding sides.} Or equivalently, we have the following result.

\emph{If in a hexagon (\(MPNQOR\)) the three intersections of the three pairs of opposite sides (\(MP\cdot QO\), \(PN\cdot OR\), \(NQ\cdot RM\)) lie on a straight line, the vertices of the hexagon lie on a conic.}

This theorem makes it very easy to solve the following problem. \emph{Given five points \(M\), \(P\), \(N\), \(Q\), \(O\) in a plane, find further points of the plane that lie on the conic to be drawn through the given five.} Draw any straight line \(OB\) through \(O\), find
\[OB\cdot NP\equiv X,\quad MP\cdot OQ\equiv Y,\quad XY\cdot QN\equiv Z,\]
and \(ZM\cdot OB\equiv R\) is a sixth point of the conic.

\NFolio{MB1}{365}2) \emph{In a hexagon inscribed in a conic, the three points at which the pairs of opposite sides intersect lie on a straight line.}

The discoverer of this very remarkable theorem is \Sp{Robert Simson}. See his \emph{Sect. con.} V, 47.

\SecKey{1.3-s281}§ 281. \Sp{Additions}. \emph{a}) The properties of a quadrilateral inscribed in a conic, worked out above, can also be derived very easily from the latter theorem. For if we let the two endpoints of a side \(RM\) of the inscribed hexagon approach one another along the conic until they coincide, the side itself becomes zero, while its extension becomes a tangent to the conic. Now if we also let \(Q\) coincide with \(N\), the hexagon turns into the inscribed quadrilateral \(MPNO\), and the three points that are to lie on a straight line, using the notation for the tangents in \Go{en-1.3-s276}{§ 276}, become \(MP\cdot NO\), \(PN\cdot OM\), \(\mathrm{t}N\cdot\mathrm{t}M\). This agrees with \Go{en-fig-MB1_356.63}{Figs. 63} and \Go{en-fig-MB1_361.65}{65} if we replace \(A\), \(B\), \(C\), \(D\) there by \(M\), \(N\), \(O\), \(P\).

\Figs{\OneFig{MB1_365.67}{67}}
\emph{b}) The sides of the hexagon taken as vanishing here are two opposite sides. But if we let two such sides with just one side between them go to zero, for example \(QO\) and \(RM\), we get the quadrilateral \(MPNO\) with the three points \(MP\cdot\mathrm{t}O\), \(PN\cdot OM\), \(NO\cdot\mathrm{t}M\) on a straight line. See \Go{en-fig-MB1_365.67}{Fig. 67}. This can be put into words as follows.

\emph{The intersection of the diagonals of a quadrilateral \(MNOP\) inscribed in a conic lies on a straight line with the two points in which the tangents at the endpoints of one diagonal \(MO\) cut two opposite sides \(MP\), \(NO\).}

\emph{c}) Applying this construction to both pairs of opposite sides and to both diagonals gives the eight-pointed star in \Go{en-fig-MB1_366.68}{Fig. 68}, which can be described as follows.

\emph{\(ABCD\) is a quadrilateral inscribed in a conic, and \(EFGH\) is another circumscribed about it whose points of contact are the vertices of the first. Then the intersections of the sides of one quadrilateral with the} \NFolio{MB1}{366}\emph{sides of the other form the vertices of an octagon \(MNOPQRST\) whose sides \(MN\), \(NO\), \(OP\), \(\ldots\) lie alternately on the sides of the one quadrilateral and on the sides of the other. It has the following properties.}

1) \emph{The four diagonals \(AC\), \(BD\), \(EG\), \(FH\) of the two quadrilaterals intersect at a point} (\Go{en-1.3-s276}{§ 276}).

2) \emph{The four diagonals \(MQ\), \(NR\), \(OS\), \(PT\) through opposite vertices of the octagon also meet at the same point.} (Preceding theorem.)

3) \emph{A conic can be drawn through all eight vertices of the octagon.}

This last statement can be proved as follows. In the hexagon \(MNOPQR\) the opposite sides \(MN\) and \(PQ\) intersect at \(D\), and \(NO\) and \(QR\) at \(C\). Also, by the preceding part of this section the three points
\[AB\cdot CD,\quad \mathrm{t}A\cdot BC,\quad \mathrm{t}B\cdot AD,\]
that is,
\[OP\cdot CD,\quad R,\quad M,\]
lie on a straight line, and consequently so do \(OP\cdot RM\), \(D\), \(C\), that is, the intersection of the third pair of opposite sides together with the intersections of the first and second pairs. Consequently the six successive vertices of the octagon, \(M\), \(N\), \(\ldots\), \(R\), lie on a conic. In the same way the six successive vertices \(N\), \(O\), \(P\), \(Q\), \(R\), \(S\) also lie on a conic. These latter six points have the five points \(N\), \(O\), \(P\), \(Q\), \(R\) in common with the first six. But only one conic is determined by five points, so all seven points \(M\), \(N\), \(\ldots\), \(S\) must lie on one conic, and for the same reason so must the seven points \(N\), \(O\), \(\ldots\), \(T\), on the very same conic as the preceding ones. Thus all eight points \(M\), \(N\), \(\ldots\), \(T\) lie on one and the same conic.

\Figs{\OneFig{MB1_366.68}{68}}
\SecKey{1.3-s282}§ 282. We will now look for the analogue of the theorem that the three intersections of opposite sides of a hexagon inscribed in a conic lie on a straight line. Let \(ABCDEF\) (\Go{en-fig-MB1_367.69}{Fig. 69}) be a \NFolio{MB1}{367}hexagon inscribed in a conic. Draw the tangents \(MG\), \(GH\), \(HI\), etc., at its vertices \(A\), \(B\), \(C\), etc. Then \(AB\) and \(\mathrm{t}A\cdot\mathrm{t}B\equiv G\) correspond, as do \(BC\) and \(\mathrm{t}B\cdot\mathrm{t}C\equiv H\), \(CD\) and \(I\), etc., and hence so do \(AB\cdot DE\) and \(GK\), \(BC\cdot EF\) and \(HL\), \(CD\cdot FA\) and \(IM\). Now by the theorem above the three points \(AB\cdot DE\), \(BC\cdot EF\), \(CD\cdot FA\) lie on a straight line, so the three straight lines \(GK\), \(HL\), \(IM\) must intersect at a point (\Go{en-1.3-s275}{§ 275}, 3). Thus we have the following result.

\emph{If a hexagon is circumscribed about a conic, the three diagonals joining its opposite vertices meet at a point.}

\Figs{\OneFig{MB1_367.69}{69}}
This equally remarkable theorem, discovered by \Sp{Brianchon}, holds in reverse as well. Thus \emph{if the three diagonals \(GK\), \(HL\), \(IM\) through the opposite vertices of a hexagon \(GHIKLM\) meet at a point, a conic can be inscribed in the hexagon.} For if the conic tangent to the five sides \(GH\), \(HI\), \(IK\), \(KL\), \(LM\) (\Go{en-1.3-s261}{§ 261}) failed to touch the sixth side \(MG\) as well, a tangent to it from \(G\) would cut the side \(LM\) at a point \(M'\) distinct from \(M\). Then by the direct theorem, \(IM'\) as well as \(IM\) would have to pass through the point of intersection of \(GK\) and \(HL\), which is impossible.

This also gives an easy way, \emph{given five straight lines \(GH\), \(HI\), \(IK\), \(KL\), \(LM\), to find as many other tangents as we like to the conic they determine as tangents.} Take any point \(M\) on \(LM\). Since \(H\), \(I\), \(K\), \(L\) are given as the intersections of the first and second, \(\ldots\) fourth and fifth tangents, find the points
\[HL\cdot IM\equiv X,\quad KX\cdot GH\equiv G.\]
Then \(MG\) is the required sixth tangent.

\SecKey{1.3-s283}§ 283. A couple more theorems deserve a place here for their elegance.

Let \(ABC\) and \(DEF\) (\Go{en-fig-MB1_367.70}{Fig. 70}) be two triangles circumscribed about a conic. Set
\[AB\cdot DF\equiv G,\quad AC\cdot DE\equiv H.\]
Then \(BGFEHC\) is a hexagon circumscribed about the conic. \NFolio{MB1}{368}Hence the three straight lines \(BE\), \(GH\), \(FC\) meet at a point. In other words, if we set \(BE\cdot FC\equiv I\), the three points \(G\), \(H\), \(I\) lie on a straight line. These three points, though, are precisely where the opposite sides of the hexagon \(ABEDFC\) meet. So a conic can be drawn through the vertices of this hexagon (\Go{en-1.3-s280}{§ 280}), that is, through the vertices of the two triangles \(ABC\) and \(DEF\). Thus:

\Figs{\OneFig{MB1_367.70}{70}}
\emph{The six vertices of two triangles circumscribed about a conic lie on a conic in turn.}

To derive the corresponding theorem as well, call the points of contact on the sides of the two triangles \(ABC\), \(DEF\) (\Go{en-fig-MB1_368.71}{Fig. 71}) \(A'\), \(B'\), \(C'\), \(D'\), \(E'\), \(F'\) after the vertices opposite those sides. Then \(A\) and \(B'C'\) correspond, as do \(F\) and \(D'E'\), and hence \(AF\) and \(B'C'\cdot D'E'\equiv M\). In the same way \(CD\) and \(A'B'\cdot E'F'\equiv P\) correspond, and hence \(AF\cdot CD\) and \(MP\). So do \(BF\cdot CE\) and \(NQ\), and \(BD\cdot AE\) and \(OR\). Now the three points \(AF\cdot CD\), \(BF\cdot CE\), \(BD\cdot AE\) lie on a straight line, since, as we just proved, the six points \(A\), \(B\), \(\ldots\), \(F\) lie on a conic. Thus the three straight lines \(MP\), \(NQ\), \(OR\) must meet at a point. So once again a conic can be inscribed in the hexagon \(MNOPQR\), that is, in the two triangles \(A'B'C'\) and \(D'E'F'\) whose vertices lie on a conic.

\Figs{\OneFig{MB1_368.71}{71}}
\emph{The six sides of two triangles inscribed in a conic are the tangents to a second conic.}

Here, then, the theorem corresponding to the preceding one is also its converse.

\SecKey{1.3-s284}§ 284. Let \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) be six points in the plane of a conic, and \(a\), \(b\), \(c\), \(d\), \(e\), \(f\) the straight lines corresponding to these points with respect to the conic. Then \(AB\) and \(a\cdot b\) correspond as well, as do \(BC\) and \(b\cdot c\), etc. Thus we also have the correspondences
\[AB\cdot DE\equiv I\text{ and }a\cdot b^{-}d\cdot e\equiv i,\]
that is, the point \(I\) and the straight line \(i\) drawn through the points \(a\cdot b\) and \(d\cdot e\), and likewise
\[\begin{aligned}BC\cdot EF&\equiv K\text{ and }b\cdot c^{-}e\cdot f\equiv k,\\ CD\cdot FA&\equiv L\text{ and }c\cdot d^{-}f\cdot a\equiv l.\end{aligned}\]
\NFolio{MB1}{369}Hence if the points \(I\), \(K\), \(L\) lie on a straight line, the straight lines \(i\), \(k\), \(l\) meet at a point (\Go{en-1.3-s275}{§ 275}, 3). So by \Go{en-1.3-s280}{§ 280} and \Go{en-1.3-s282}{§ 282}:

\emph{If six points \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) lie on a conic, there is a second conic touched by the six straight lines corresponding to them.}

Of course, each of these two conics differs from the one we first considered, with respect to which the points and straight lines are said to correspond to one another. It is also easy to see that this theorem can be reversed and, by reasoning like that used in \Go{en-1.3-s281}{§ 281}, \emph{c}, extended to any greater number of points and straight lines. Thus in general, if six or more points lie on a conic, their corresponding straight lines touch a second conic, and conversely. This theorem is a supplement to theorems 1), 2), 3) in \Go{en-1.3-s275}{§ 275}. If we assume that each of the six or more points lies outside the original conic, we can state the theorem in plain terms as follows (cf. the beginning of \Go{en-1.3-s275}{§ 275}).

Take a conic and six or more points outside it that lie on a second conic. Draw two tangents to the first conic from each of these points and join the two points of contact of each pair of tangents by a straight line. There is then a third conic touched by all these latter lines. Or:

\emph{If two tangents to a conic move in such a way that their point of intersection traces a second conic, the straight line joining their two points of contact moves as a tangent to a third conic.}

Conversely, draw six or more tangents to a conic. Then draw new tangents to a second conic, which is cut by these tangents, through the points of intersection. The intersections of the pairs of new tangents determined by each of the original tangents also lie on a conic. Or:

\emph{If two tangents to a conic move in such a way that the straight line through their two points of contact moves as a tangent to a second conic, the intersection of those two tangents traces a third conic.}

Finally, just as the straight lines corresponding to the points \NFolio{MB1}{370}of one conic touch a second conic, the straight lines corresponding to the points of the second are tangents to the first. For let \(A\) and \(B\) be two points of the first, \(A'\) and \(B'\) two points of the second, chosen so that \(\mathrm{t}A'\) corresponds to \(A\) and \(\mathrm{t}B'\) to \(B\). Then \(AB\) and \(\mathrm{t}A'\cdot\mathrm{t}B'\) also correspond. Now if \(A\) and \(B\) are infinitely close to each other, so are \(A'\) and \(B'\). But extended, \(AB\) becomes the tangent, and the point \(\mathrm{t}A'\cdot\mathrm{t}B'\) coincides with \(A'\) or \(B'\) itself. Thus if the point \(A\) on one of two such conics corresponds to the tangent drawn to the other through its point \(A'\), then conversely the point \(A'\) on the other corresponds to the tangent drawn to the first through \(A\).

To see this more clearly, look at \Go{en-fig-MB1_370.72}{Fig. 72}. The circle represents the conic with respect to which the points and straight lines of the plane are to correspond. The arcs drawn at \(A\) and \(A'\) indicate two conics related as just described. Two tangents are drawn to the circle from the point \(A\) of one conic. The straight line \(QS\) joining their points of contact, and thus corresponding to \(A\), touches the other conic at \(A'\). The tangents from \(A'\) to the circle have their points of contact at \(R\) and \(T\), and conversely the straight line \(RT\), which therefore corresponds to \(A'\), must be tangent to the first conic at \(A\). This gives us one last theorem.

\Figs{\OneFig{MB1_370.72}{72}}
\emph{Let \(MNOP\) be a quadrilateral circumscribed about a conic. If the point of intersection \(A\) of one pair of opposite sides \(MN\), \(OP\) lies on a conic, and the straight line \(TR\) through the points of contact on the other pair of sides \(MP\), \(NO\) is tangent to this second conic at the said intersection \(A\), then the intersection \(A'\) of the other pair of sides also lies on a conic, and the straight line \(QS\) through the points of contact on the first pair of sides is tangent to this third conic at the latter intersection \(A'\).}

\NFolio{MB1}{371}\Head{\HeadMark{1.3-h1671}{Chapter Five. A More General Account of the Mutual Correspondence Between Points and Straight Lines}Chapter Five.\NL A More General Account of the Mutual Correspondence Between Points and Straight Lines.}
\SecKey{1.3-s285}§ 285. In the preceding chapter we saw how, with respect to a conic, a straight line corresponds to each point in its plane and conversely, and how the laws of this correspondence let us derive analogous properties of conics from a large number of their properties. This way of deriving analogous theorems applies beyond the properties of conics. Even for figures made up entirely of straight lines, for every property of the third class according to which certain points lie on a straight line or certain straight lines meet at a point, we can state an analogous property with the points and straight lines interchanged.

\Figs{\OneFig{MB1_371.73}{73}}
For example, take three straight lines meeting at \(F\) (\Go{en-fig-MB1_371.73}{Fig. 73}) which two other straight lines cut at \(A\), \(B\), \(E\) and at \(C\), \(D\), \(G\) respectively. Then the intersection \(H\) of these last two lines lies on a straight line with the intersections \(I\) and \(K\) of the diagonals of the two quadrilaterals \(ABDC\) and \(BEGD\). The reason is simply that the line \(BD\) is divided harmonically by \(F\) together with its intersection with \(HI\), and by the same point together with its intersection with \(HK\).

So we can construct this figure by taking three arbitrary points \(A\), \(B\), \(E\) on a straight line and two more arbitrary points \(C\), \(D\) off that line. The remaining points are then \NFolio{MB1}{372}\[\begin{gathered}F\equiv AC\cdot BD,\quad G\equiv CD\cdot EF,\\ H\equiv AB\cdot CD,\quad I\equiv AD\cdot BC,\quad K\equiv BG\cdot DE,\end{gathered}\]
of which the last three lie on a straight line.

Now take, in the same way, three straight lines \(a\), \(b\), \(e\) meeting at a point and any two other straight lines \(c\), \(d\). From these determine the straight lines
\[\begin{gathered}f\equiv ac^{-}bd,\quad g\equiv cd^{-}ef,\\ h\equiv ab^{-}cd,\quad i\equiv ad^{-}bc,\quad k\equiv bg^{-}de,\end{gathered}\]
that is, draw the straight line \(f\) through the intersections of \(a\) with \(c\) and of \(b\) with \(d\), etc. Then \(h\), \(i\), \(k\) must meet at a point.

To see this, draw any conic in the plane of the latter figure and find the points corresponding to its straight lines \(a\), \(b\), \(\ldots\), \(k\) with respect to the conic. We thus get a system of points \(A'\), \(B'\), \(\ldots\), \(K'\) with the same arrangement of points on straight lines as the original system, in which we proved that the three points \(H\), \(I\), \(K\) lie on a straight line. The same must therefore hold for \(H'\), \(I'\), \(K'\), so \(h\), \(i\), \(k\) meet at a point.

It is now easy to see how this proof applies to any other figure made up of straight lines, and we can therefore state the following general theorem.

\emph{Take any theorem in which a system of arbitrarily chosen points and straight lines in a plane gives rise, by repeatedly joining points and intersections of lines, to other points and lines, with some three of the points lying on a line or some three of the lines meeting at a point. We can derive another theorem by interchanging points and lines, and lying on a line and meeting at a point.}

\SecKey{1.3-s286}§ 286. We arrived at this remarkable result from properties of conics, but have now stated it without any reference to those curves. Since it concerns only the relative positions of points and straight lines, we must be able to derive it from the theory of the straight line alone. We take the following analytic route.

The expression for a straight line that cuts the fundamental lines at the points \(\gamma B-\beta C\), \(\alpha C-\gamma A\), \(\beta A-\alpha B\) (\Go{en-1.1-s39}{§ 39}, \emph{a}), \NFolio{MB1}{373}and thus the general expression for a straight line in a plane, can be put in the form
\[\frac{1-v}{\alpha}A-\frac{1}{\beta}B+\frac{v}{\gamma}C,\]
which reduces to those three points for \(v=1\), \(\infty\), \(0\). Now take in the plane \(ABC\) a point
\[X\equiv\varphi\alpha A+\chi\beta B+\psi\gamma C\]
and a straight line drawn through it,
\[\frac{1-v}{p}\alpha A-\frac{1}{q}\beta B+\frac{v}{r}\gamma C,\tag{\(x\)}\]
where \(\frac{p}{\alpha}\), \(\frac{q}{\beta}\), \(\frac{r}{\gamma}\) take the place of the previous \(\alpha\), \(\beta\), \(\gamma\). This requires
\[\varphi:\chi:\psi=\frac{1-v}{p}:-\frac{1}{q}:\frac{v}{r}\]
and consequently
\[p\varphi:q\chi:r\psi=1-v:-1:v\]
so
\[p\varphi+q\chi+r\psi=0.\]

Thus the condition for \(X\) to lie on \(x\) depends only on \(p\), \(q\), \(r\) and \(\varphi\), \(\chi\), \(\psi\), and is independent of \(A\), \(B\), \(C\) and \(\alpha\), \(\beta\), \(\gamma\). Moreover, it depends on the first three coefficients in just the same way as on the last three. So the same equation must hold if, in a second plane \(A'B'C'\), the straight line
\[\frac{1-v}{\varphi}\alpha'A'-\frac{1}{\chi}\beta'B'+\frac{v}{\psi}\gamma'C'\tag{\(x'\)}\]
is to pass through the point
\[X'\equiv p\alpha'A'+q\beta'B'+r\gamma'C'.\]

Let us therefore relate the points and straight lines of the two planes to one another so that to every point of the plane \(ABC\),
\[X\equiv\varphi\alpha A+\ldots,\]
there corresponds the straight line
\[\frac{1-v}{\varphi}\alpha'A'+\ldots\tag{\(x'\)}\]
in the plane \(A'B'C'\), and conversely to every point of the latter plane,
\[X'\equiv p\alpha'A'+\ldots,\]
there corresponds the straight line
\[\frac{1-v}{p}\alpha A+\ldots\tag{\(x\)}\]
\NFolio{MB1}{374}in the former. Whenever we choose any point \(X\) in one plane and draw any straight line \(x\) through it, the straight line \(x'\) corresponding to the point \(X\) in the other plane will then pass through the point \(X'\) corresponding to the straight line \(x\). As in \Go{en-1.3-s275}{§ 275}, we can further conclude that if \(X\), \(Y\) are two points in one plane and \(x'\), \(y'\) the corresponding straight lines in the other, the intersection \(x'\cdot y'\) of the latter corresponds to the straight line \(XY\) through the former. And if three or more points \(X\), \(Y\), \(Z\), \(\ldots\) of one plane lie on a straight line, their corresponding straight lines \(x'\), \(y'\), \(z'\), \(\ldots\) in the other plane must meet at a point, and conversely.

From these relations the truth of the above theorem follows at once. Construct in one plane the figure for the analogous theorem to be proved and find the straight lines and points in the other plane that correspond to the points and straight lines of this figure. This gives the figure for the original theorem, and we can then work backward from the properties already proved for the latter figure to the analogous properties of the former.

\SecKey{1.3-s287}§ 287. It follows at once that if a point \(X\) moves along a straight line \(x\) in one plane, the straight line \(x'\) corresponding to \(X\) in the other plane moves about a fixed point, namely \(X'\), the point corresponding to the straight line \(x\). But if the first point \(X\) traces any curve, each pair of successive positions of the corresponding straight line \(x'\) will meet at a different point \(X'\). This point in turn corresponds to the element of the curve, or rather to its extension \(x\), which the point \(X\) has traced in the meantime. In other words, the straight line \(x'\) moves as a tangent to a second curve, and its point of contact \(X'\) with that curve corresponds to the tangent \(x\) drawn to the first curve at \(X\). Thus each curve in one plane has a corresponding curve in the other, and each point of the first curve has a corresponding point on the second, so that each point always corresponds to the tangent drawn at its counterpart. Cf. \Go{en-1.3-s284}{§ 284}.

To find the relation between the expressions for two curves paired in this way, let (omitting \(\alpha\), \(\beta\), \(\ldots\), \(\gamma'\)) \NFolio{MB1}{375}\[pA+qB+rC\tag*{I)}\]
\[p_{\prime}A+q_{\prime}B+r_{\prime}C\tag*{I*)}\]
be two successive points on one curve, and hence let
\[\frac{1-v}{p}A'-\frac{1}{q}B'+\frac{v}{r}C'\tag*{II)}\]
\[\frac{1-w}{p_{\prime}}A'-\frac{1}{q_{\prime}}B'+\frac{w}{r_{\prime}}C'\tag*{II*)}\]
be the two successive tangents to the other curve corresponding to these points. Let the intersection of these tangents, and thus the point on the second curve corresponding to the point I) on the first, be
\[sA'+tB'+uC'.\tag*{III)}\]
Since III) must lie on both II) and II*), we have the equations (preceding section)
\[ps+qt+ru=0,\quad p_{\prime}s+q_{\prime}t+r_{\prime}u=0\]
and hence
\[s:t:u=qr_{\prime}-q_{\prime}r:rp_{\prime}-r_{\prime}p:pq_{\prime}-p_{\prime}q.\]

If we now take \(p\), \(q\), \(r\) as functions of a variable \(x\), we have
\[p_{\prime}=p+\frac{dp}{dx}dx,\quad q_{\prime}=q+\frac{dq}{dx}dx,\quad r_{\prime}=r+\frac{dr}{dx}dx\]
and thus
\[s:t:u=q\frac{dr}{dx}-r\frac{dq}{dx}:\text{ etc.}\]
This gives
\[\left(q\frac{dr}{dx}-r\frac{dq}{dx}\right)A'+\left(r\frac{dp}{dx}-p\frac{dr}{dx}\right)B'+\left(p\frac{dq}{dx}-q\frac{dp}{dx}\right)C',\tag*{III)}\]
which therefore also represents the expression for the curve paired with curve I).

If the line I) is of the second order, we have (\Go{en-1.1-s59}{§ 59})
\[p=a+a'x+a''x^{2},\quad q=b+b'x+b''x^{2},\quad r=c+c'x+c''x^{2}\]
and hence
\[\frac{dp}{dx}=a'+2a''x,\quad \frac{dq}{dx}=b'+2b''x,\quad \frac{dr}{dx}=c'+2c''x\]
so that, as is easy to see, the coefficients in III) also take quadratic form. The curve paired with a conic is therefore itself a conic. That is, if six or more points lie on a conic, the corresponding \NFolio{MB1}{376}straight lines are tangents to a second conic, and conversely. Cf. \Go{en-1.3-s284}{§ 284}.

\Sp{Remark}. Since the curves I) and III) are paired with each other, the coefficients in III) must give back those in I) just as those in I) give those in III). That is, if we set
\[\EqKey{en-eq-1689-1}\begin{aligned}q\,dr-r\,dq&=s\,dx\\ r\,dp-p\,dr&=t\,dx\\ p\,dq-q\,dp&=u\,dx\end{aligned}\tag*{1)}\]
we must have the ratios
\[t\,du-u\,dt:u\,ds-s\,du:s\,dt-t\,ds=p:q:r.\]

To show this by calculation, multiply the three equations \Go{en-eq-1689-1}{1)} by \(dp\), \(dq\), \(dr\) respectively and add them. This gives
\[\EqKey{en-eq-1690-2}s\,dp+t\,dq+u\,dr=0.\tag*{2)}\]
Next multiply equations \Go{en-eq-1689-1}{1)} by \(p\), \(q\), \(r\) respectively and add them to get
\[\EqKey{en-eq-1690-3}ps+qt+ru=0.\tag*{3)}\]
Subtract equation \Go{en-eq-1690-2}{2)} from the differential of this equation to get
\[p\,ds+q\,dt+r\,du=0.\tag*{4)}\]
Together with \Go{en-eq-1690-3}{3)}, this gives the proportion to be proved.

\SecKey{1.3-s288}§ 288. Suppose we want the points and straight lines of two planes to correspond under the rule that three points on a straight line correspond to three straight lines meeting at a point. The first question is how many points in one plane, and how many lines to correspond to them in the other, may be chosen at will to start with. The theorem of \Go{en-1.3-s285}{§ 285} already gives the answer.

For only once four points in one plane have been made to correspond to as many straight lines in the other can we find further pairs of corresponding points and straight lines by repeatedly joining them with straight lines. So construct a geometric net from the first four points and find the lines and points in the other plane that correspond in our present scheme to the points and lines of this net\Fn{If we make the points
\[A,\ B,\ C,\ D\]
correspond to the lines
\[a,\ b,\ c,\ d,\]
the lines
\[AB,\ AC,\ AD,\ BC,\ BD,\ CD\]
then correspond to the points
\[ab,\ ac,\ ad,\ bc,\ bd,\ cd.\]
The points
\[AB\cdot CD,\ AC\cdot BD,\ AD\cdot BC\]
correspond to the lines
\[ab^{-}cd,\quad ac^{-}bd,\quad ad^{-}bc.\]
The lines
\[(AB\cdot CD)^{-}(AC\cdot BD),\ (AB\cdot CD)^{-}(AD\cdot BC),\]
etc., correspond to the points
\[(ab^{-}cd)\cdot(ac^{-}bd),\quad (ab^{-}cd)\cdot(ad^{-}bc),\]
etc., and so on without end.}. Now if three points of a \NFolio{MB1}{377}net lie on a straight line or three of its straight lines meet at a point, this is independent of the relative positions of the four principal points and thus always happens however the four principal points are chosen, for all nets are related by a collineation. By the theorem of \Go{en-1.3-s285}{§ 285}, then, the straight lines (points) that correspond to three such points (straight lines) meet at a point (lie on a straight line). Further, by \Go{en-1.2-s205}{§ 205}, repeatedly joining four points in a plane takes us either to any fifth point of the plane exactly or at least infinitely close to it. In this way we will be able to find for any point or straight line of the first plane the corresponding straight line or point in the second. We can also do the same for the second plane in relation to the first, since four straight lines drawn arbitrarily in a plane determine at most four mutually independent points, and hence the figure formed by repeatedly joining the intersections of these straight lines cannot differ from a net derived from four principal points. Thus:

\emph{Take four points in a plane, no three lying on a straight line, and make them correspond to four straight lines in a plane, no three meeting at a point. Then for any other point or straight line in one plane we can specify a corresponding straight line or point in the other, such that if three points of one plane lie on a straight line, their three corresponding straight lines meet at a point, and conversely.}

\SecKey{1.3-s289}§ 289. \Sp{Additions}. \emph{a}) The same result follows easily from the formulas in \Go{en-1.3-s286}{§ 286}. For if we set
\[\alpha A+\beta B+\gamma C\equiv D\]
then \(A\), \(B\), \(C\), \(D\) are four mutually independent points, and the straight lines corresponding to them are also entirely \NFolio{MB1}{378}independent of one another. Indeed, the expression for \(X\) reduces to the point \(A\) when we set \(\chi\) and \(\psi=0\). This makes the coefficient of \(A'\) in the expression for the corresponding line \(x'\) vanish in comparison with the coefficients of \(B'\) and \(C'\), and the expression represents the line \(B'C'\). Thus the point \(A\) corresponds to the line \(B'C'\), which we call \(a\), and likewise the points \(B\), \(C\) correspond to the lines \(C'A'\), \(A'B'\), which we call \(b\), \(c\). Finally, for \(\varphi=\chi=\psi\) we get the point
\[\alpha A+\beta B+\gamma C\equiv D\]
and the corresponding line
\[(1-v)\alpha'A'-\beta'B'+\gamma'vC',\]
which we call \(d\). Since we can now choose the points \(A'\), \(B'\), \(C'\) and the coefficients \(\alpha'\), \(\beta'\), \(\gamma'\) at will, we can also choose the four lines \(a\), \(b\), \(c\), \(d\) at will. But once we have fixed these four lines and those four points, the coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) are fixed as well. Hence, by the formulas in \Go{en-1.3-s286}{§ 286}, only one definite straight line and one definite point in the other plane can correspond to a given point and a given straight line in one plane.

\emph{b}) Suppose that from the initial four points \(A\), .., \(D\) and the straight lines \(a\), .., \(d\) assigned to them, we have found the straight lines \(i\), \(k\), \(l\), \(m\) in one plane corresponding to any four other points \(I\), \(K\), \(L\), \(M\) in the other. If we repeatedly join the points \(I\), .., \(M\) and the intersections of the straight lines \(i\), .., \(m\), we will find no pairs of corresponding points and straight lines beyond those we can already get from \(A\), .., \(D\) and \(a\), .., \(d\). In other words, any four points of one plane can be taken as the initial four points and their corresponding straight lines in the other plane as the straight lines initially assigned to them.

\SecKey{1.3-s290}§ 290. If the points of two planes correspond under the law of the relationship of collineation, each cross-ratio in one plane equals the cross-ratio formed from the corresponding points in the other (\Go{en-1.2-s221}{§ 221}, 2). The unmistakably close connection between the relationship of collineation and the way we are now making points and straight lines of two planes correspond gives us reason to expect the same equality of cross-ratios in the latter kind of correspondence as well.

\NFolio{MB1}{379}A cross-ratio is formed by four points lying on a straight line. They now correspond to four straight lines meeting at a point. Since such four straight lines divide any fifth straight line in the same cross-ratio, we must ask whether this latter cross-ratio, determined by four straight lines meeting at a point, has the same value as that formed by the original four points.

By \Go{en-1.3-s286}{§ 286}, to the point
\[\varphi\alpha A+\chi\beta B+\psi\gamma C\]
there corresponds the straight line
\[\frac{1-v}{\varphi}\alpha'A'-\frac{1}{\chi}\beta'B'+\frac{v}{\psi}\gamma'C'\]
or, if we replace \(v\) with another variable \(x\) such that \(v=\psi x\), the straight line
\[\frac{1-\psi x}{\varphi}\alpha'A'-\frac{1}{\chi}\beta'B'+x\gamma'C'.\]
Now set \(\psi=0\). The point \(\varphi\alpha A+\chi\beta B\) then corresponds to the straight line
\[\frac{1}{\varphi}\alpha'A'-\frac{1}{\chi}\beta'B'+x\gamma'C'\]
or
\[\chi\alpha'A'-\varphi\beta'B'+yC',\]
where \(y=\varphi\chi\gamma'x\). Consequently, the straight line
\[\alpha'A'-\beta'B'+yC'\]
corresponds to the point \(\alpha A+\beta B\) for \(\varphi=\chi\). And, as we already noted in \Go{en-1.3-s289}{§ 289}, \emph{a}, the straight lines \(B'C'\), \(A'C'\) correspond to the points \(A\), \(B\) when we take \(\chi=0\), \(\varphi=0\) respectively. So set (\Go{en-fig-MB1_379.74}{Fig. 74})
\[\begin{gathered}\alpha A+\beta B\equiv F,\quad \alpha'A'-\beta'B'\equiv F',\\ \varphi\alpha A+\chi\beta B\equiv G,\quad \chi\alpha'A'-\varphi\beta'B'\equiv G'.\end{gathered}\]
Then the four points \(A\), \(B\), \(F\), \(G\) on a straight line correspond to the four straight lines \(B'C'\), \(A'C'\), \(F'C'\), \(G'C'\) meeting at a point. A fifth straight line \(A'B'\) cuts them at the points \(B'\), \(A'\), \(F'\), \(G'\). From the expressions \NFolio{MB1}{380}for \(F\), \(G\), \(F'\), \(G'\), though, we get the expected equality of cross-ratios
\[(A,\ B,\ F,\ G)=(B',\ A',\ F',\ G')=\varphi:\chi.\]

\Figs{\OneFig{MB1_379.74}{74}}
For the first cross-ratio, \(A\) and \(B\) are two of the initial four points \(A\), .., \(D\) themselves, \(F\) is the intersection of \(AB\) with \(CD\), and \(G\) is any other point on \(AB\). So the four points \(A\), .., \(G\) on a straight line are entirely independent of one another. Likewise, the four straight lines \(B'C'\), .., \(G'C'\) that meet at a point and cut a fifth straight line at the four points of the second cross-ratio partly coincide with the four initial straight lines \(a\), .., \(d\) and are partly determined by them, but are themselves independent of one another. Now (\Go{en-1.3-s289}{§ 289}, \emph{b}) we can also take any four other points and their corresponding straight lines as the initial points and straight lines. So this equality of cross-ratios must hold in full generality, and we have the following theorem.

\emph{Let the points and straight lines of two planes correspond so that any three points lying on a straight line in one plane correspond to three straight lines meeting at a point in the other. Then each cross-ratio in one plane equals the cross-ratio in which, in the other plane, any fifth straight line cuts the four straight lines corresponding to the four points of the first cross-ratio.}

\SecKey{1.3-s291}§ 291. We now want to extend what we have shown about the equality of cross-ratios to polygonal division ratios. For this we first need the following theorem.

\Figs{\OneFig{MB1_380.75}{75}}
\emph{If the three vertices of a triangle \(PQR\)} (\Go{en-fig-MB1_380.75}{Fig. 75}) \emph{are joined by straight lines to a fourth point \(S\) in its plane, \NFolio{MB1}{381}and if any other straight line in the plane is cut at \(X\), \(Y\), \(Z\) by the sides \(QR\), \(RP\), \(PQ\) of the triangle and at \(X'\), \(Y'\), \(Z'\) by those three straight lines \(PS\), \(QS\), \(RS\), then the triangle division ratio is always}
\[(YX':X'Z)(ZY':Y'X)(XZ':Z'Y)=-1.\]

\Sp{Proof}. Set \(RP\cdot QS\equiv Q'\). Then \(Q'Y\), \(QZ\), \(SX'\) meet at a point \(P\), and thus (\Go{en-1.2-s188}{§ 188})
\[(Q',\ Q,\ S,\ Y')=(Y,\ Z,\ X',\ Y')\]
and likewise
\[(Q',\ Q,\ Y',\ S)=(Y,\ X,\ Y',\ Z')\]
since \(Q'Y\), \(QX\), \(SZ'\) meet at a point \(R\). Multiplying these two equations together gives (\Go{en-1.2-s184}{§ 184}, II)
\[\begin{aligned}1&=(Y,\ Z,\ X',\ Y')(Y,\ X,\ Y',\ Z')=\frac{YX'}{X'Z}\cdot\frac{ZY'}{Y'Y}\cdot\frac{YY'}{Y'X}\cdot\frac{XZ'}{Z'Y}\\ &=-(YX':X'Z)(ZY':Y'X)(XZ':Z'Y),\end{aligned}\]
as required.

\SecKey{1.3-s292}§ 292. In what follows, as in this theorem and the preceding one, we will be dealing with a system of straight lines all cut by another straight line drawn at will. For brevity, the letters chosen for those lines will also denote their intersections with the arbitrary straight line, just as in barycentric formulas the capital letters denote intercepts on parallel straight lines made by an arbitrarily placed plane, rather than points alone. So we can state the theorems of the preceding two sections briefly as follows.

1) If \(A\), \(B\), \(F\), \(G\) are four points on a straight line and \(a\), \(b\), \(f\), \(g\) are their corresponding straight lines, which therefore meet at a point, then
\[(A,\ B,\ F,\ G)=(a,\ b,\ f,\ g).\tag*{I)}\]

2) If \(p\), \(q\), \(r\) are three straight lines in a plane, and we draw in that plane the straight lines \(p'\), \(q'\), \(r'\) through the intersections of \(q\) and \(r\), of \(r\) and \(p\), and of \(p\) and \(q\) respectively, and these meet at a point, then
\[(qp':p'r)(rq':q'p)(pr':r'q)=-1.\tag*{II)}\]

\SecKey{1.3-s293}§ 293. To turn now to triangle division ratios, let \(D\), \(E\), \(F\) (\Go{en-fig-MB1_382.76}{Fig. 76}) be the points of division of the sides \NFolio{MB1}{382}\(BC\), \(\ldots\) of the triangle \(ABC\). Then the triangle division ratio itself is
\[(BD:DC)(CE:EA)(AF:FB)=\Delta.\]

Call the straight lines corresponding to the points \(A\), \(\ldots\), \(F\) by the names \(a\), \(\ldots\), \(f\). Then the triples \(b\), \(c\), \(d\) and \(c\), \(a\), \(e\) and \(a\), \(b\), \(f\) each meet at a point of their own. Set \(AB\cdot DE\equiv G\). To this point there corresponds the line \(ab^{-}de\), which we call \(g\), and we have (\Go{en-1.2-s198}{§ 198}, 2)
\[(BD:DC)(CE:EA)(AG:GB)=-1.\]
This gives
\[\begin{gathered}\Delta=-(AF:FB)(BG:GA)=-(A,\ B,\ F,\ G)\\ =-(a,\ b,\ f,\ g)\text{ (preceding §, I) }=-(af:fb)(bg:ga).\end{gathered}\]
Further, since \(d\), \(e\), \(g\) meet at a point and pass through the intersections of \(b\) with \(c\), \(c\) with \(a\), and \(a\) with \(b\) respectively, by II) we have
\[(bd:dc)(ce:ea)(ag:gb)=-1.\]
Thus the last expression we got for \(\Delta\) reduces to
\[\Delta=(bd:dc)(ce:ea)(af:fb),\]
which, as we see, is formed from \(a\), \(\ldots\), \(f\) in the same way as the original expression from \(A\), \(\ldots\), \(F\). We can put this result into words as follows.

\Figs{\OneFig{MB1_382.76}{76}}
\emph{Take three straight lines \(a\), \(b\), \(c\) in a plane and three others \(d\), \(e\), \(f\) passing through the respective intersections of the first three, with \(d\) through the point of intersection of \(b\) with \(c\), etc. Then the triangle division ratio in which \(d\), \(e\), \(f\) respectively divide the parts of another straight line \(z\) lying between \(b\) and \(c\), between \(c\) and \(a\), and between \(a\) and \(b\) is the same for every position of \(z\).} That is, this triangle division ratio equals the triangle division ratio in which the sides \(BC\), \(\ldots\) of a triangle \(ABC\) are divided \NFolio{MB1}{383}at \(D\), \(E\), \(F\) respectively if \(A\), \(\ldots\), \(F\) are the points corresponding to the lines \(a\), \(\ldots\), \(f\).

In the special case where \(d\), \(e\), \(f\) meet at a point and hence \(D\), \(E\), \(F\) lie on a straight line, the latter triangle division ratio, and consequently the former as well, becomes \(=-1\). We thus recover the theorem of \Go{en-1.3-s291}{§ 291}.

\Figs{\OneFig{MB1_383.77}{77}}
\SecKey{1.3-s294}§ 294. Now let \(E\), \(F\), \(G\), \(H\) (\Go{en-fig-MB1_383.77}{Fig. 77}) be the points of division of the sides \(AB\), .., \(DA\) of a plane quadrilateral \(ABCD\), and let \(a\), \(\ldots\), \(h\) be the straight lines corresponding to these eight points. Then each of the triples \(a\), \(b\), \(e\) and \(b\), \(c\), \(f\) and \(c\), \(d\), \(g\) and \(d\), \(a\), \(h\) meets at a point of its own. Set \(AB\cdot CD\equiv I\) and likewise \(ab^{-}cd\equiv i\). By the preceding theorem, for the triangle \(DAI\) with points of division \(E\), \(G\), \(H\) we have
\[(AE:EI)(IG:GD)(DH:HA)=(ae:ei)(ig:gd)(dh:ha)\]
and for the triangle \(CIB\) with points of division \(E\), \(F\), \(G\) we have
\[(IE:EB)(BF:FC)(CG:GI)=(ie:eb)(bf:fc)(cg:gi).\]
When we multiply these equations together, we get
\[\begin{gathered}(AE:EB)(BF:FC)(CG:GD)(DH:HA)\\ =(ae:eb)(bf:fc)(cg:gd)(dh:ha),\end{gathered}\]
a relation entirely analogous to the one we just found for triangle division ratios. In exactly the same way we can pass from the quadrilateral division ratio to the pentagon division ratio and so on, and thus reach the following general theorem.

\emph{Call the sides of a plane polygon \(a\), \(b\), \(c\), \(\ldots\) and the sides of a polygon circumscribed about it \(m\), \(n\), \(o\), \(\ldots\), so that \(a\) and \(b\) meet on \(m\), \(b\) and \(c\) on \(n\), etc. Now draw any other straight line \(z\) in the plane. The polygonal division ratio in which the portions cut off by each pair of successive sides} \NFolio{MB1}{384}\emph{of the first polygon, \(a\) and \(b\), \(b\) and \(c\), etc., on the line \(z\) are divided respectively by the sides \(m\), \(n\), \(\ldots\) of the second polygon is the same for every position of \(z\).} It equals the polygonal division ratio \((AM:MB)(BN:NC)\ldots\) in which the sides of the polygon \(ABC\ldots\) are divided by the vertices of the polygon \(MNO\ldots\) inscribed in it, if \(A\), \(B\), .., \(M\), \(N\), .. are the points corresponding to the straight lines \(a\), \(b\), .., \(m\), \(n\), ... Or:

\emph{Let the points and straight lines of two planes correspond so that any three points on a straight line in one plane correspond to three straight lines meeting at a point in the other. Then each polygonal division ratio in one plane equals the polygonal division ratio in the other formed by replacing the points that determine the first polygonal division ratio with the points where their corresponding straight lines cut an arbitrarily drawn straight line in the other plane.}

\SecKey{1.3-s295}§ 295. \Sp{Addition}. If we find the figure in the first plane that corresponds to the figure thus formed in the second, we get back the initial points and straight lines. Further, in place of the arbitrarily drawn straight line and its points of intersection, we get an arbitrarily chosen point and the lines that join it to the vertices and points of division of the polygon. But by the preceding theorem the intersections of these lines with an arbitrarily drawn straight line in the first plane must again determine a polygonal division ratio equal to the one on the arbitrary straight line in the second plane, and thus to the original polygonal division ratio in the first plane. We conclude the following.

\emph{The value of a polygonal division ratio stays the same when the points that determine it are replaced by their projections from an arbitrarily chosen point onto an arbitrarily drawn straight line.}

For example, let \(D\), \(E\), \(F\) be the points of division of the sides \(BC\), .. of the triangle \(ABC\), \(Z\) any point in the plane of the triangle, and \(z\) any straight line drawn in it. Call the intersections of \(ZA\), \(ZB\), .., \(ZF\) with \(z\) respectively \(A'\), \(B'\), \(\ldots\), \(F'\). Then
\[\frac{BD}{DC}\cdot\frac{CE}{EA}\cdot\frac{AF}{FB}=\frac{B'D'}{D'C'}\cdot\frac{C'E'}{E'A'}\cdot\frac{A'F'}{F'B'}.\]

\NFolio{MB1}{385}An immediate consequence of this theorem is the following.

\emph{If the vertices and points of division of two polygons in a plane with the same number of sides correspond in such a way that all the straight lines joining pairs of corresponding points meet at a point, the polygonal division ratios of the two polygons have equal values.}

That this theorem also holds when the two polygons lie in different planes is already clear from the beginning of \Go{en-1.2-s230}{§ 230}.

\SecKey{1.3-s296}§ 296. For each figure made by joining several arbitrarily chosen points in a plane by straight lines, there are certain relations between the polygonal division ratios thus formed. So these relations stay the same no matter how we change the relative position of the points we first chose. Now construct a second figure whose points and straight lines correspond to the straight lines and points of the first as stated in the theorem of \Go{en-1.3-s294}{§ 294}. All the polygonal division ratios of the first figure therefore appear again in the second in analogous form and with the same values. So the relations just noted must also hold between the corresponding polygonal division ratios. An arbitrary change in the initial points of the first figure will thus lead to an arbitrary change in the positions of their corresponding straight lines in the second. Even so, the relations between the corresponding polygonal division ratios must hold here too. This gives us the following fruitful theorem.

\emph{Suppose that, for a plane figure made of straight lines, we have deduced certain relations between polygonal division ratios from the way its lines meet at points. Then construct a second figure by interchanging the points and straight lines of the first. The same relations will hold between the polygonal division ratios of the second figure, formed on an arbitrarily drawn straight line by the lines corresponding to the points of the first.}

\SecKey{1.3-s297}§ 297. \Sp{Examples}. 1) The theorem in \Go{en-1.3-s291}{§ 291} is analogous to \Go{en-1.2-s198}{§ 198}, 2).

2) If \(A\), \(B\), \(C\), \(D\) are four points in a plane and we set
\[AD\cdot BC\equiv A',\quad BD\cdot CA\equiv B',\quad CD\cdot AB\equiv C'\]
\NFolio{MB1}{386}then
\[(BA':A'C)(CB':B'A)(AC':C'B)=1\]
(\Go{en-1.2-s198}{§ 198}, 1).

So if \(a\), \(b\), \(c\), \(d\) are four straight lines in a plane and we set
\[ad^{-}bc\equiv a',\quad bd^{-}ca\equiv b',\quad cd^{-}ab\equiv c'\]
we must likewise have
\[(ba':a'c)(cb':b'a)(ac':c'b)=1,\]
or in plain terms (\Go{en-fig-MB1_386.78}{Fig. 78}):

\Figs{\OneFig{MB1_386.78}{78}}
\emph{Circumscribe a triangle \(A'B'C'\) about a triangle \(ABC\) in such a way that the intersections \(D\), \(E\), \(F\) of sides bearing the same names lie on a straight line (so the three straight lines joining vertices bearing the same names also meet at a point). If the sides of the triangles \(ABC\) and \(A'B'C'\) cut an arbitrarily drawn straight line at \(a\), \(b\), \(c\) and \(a'\), \(b'\), \(c'\) respectively, then}
\[(ba':a'c)(cb':b'a)(ac':c'b)=1.\]

3) Let \(a\), \(b\), \(c\), \(d\), \(\ldots\) be the sides of a plane polygon and \(m\), \(n\), \(o\), \(\ldots\) the straight lines joining its vertices \(ab\), \(bc\), \(cd\), \(\ldots\) to any point \(Z\) in the plane of the polygon. The polygonal division ratio is then
\[(am:mb)(bn:nc)(co:od)\ldots=\pm 1\]
according as the number of sides of the polygon is even or odd. This is the theorem analogous to \Go{en-1.2-s199}{§ 199}, \emph{c}.

If we take a quadrilateral and let \(Z\) be the intersection of its diagonals, we get
\[(am:mb)(bn:nc)(cm:md)(dn:na)=1\]
or
\[(m,\ n,\ a,\ b)=(m,\ n,\ d,\ c),\]
where \(m\) and \(n\) are the two diagonals \(ab^{-}cd\) and \(bc^{-}da\). Thus:

\NFolio{MB1}{387}\emph{Given a quadrilateral and an arbitrarily drawn straight line in a plane, the part of the straight line cut off by the two diagonals of the quadrilateral is divided in equal triangle division ratios by the first and second sides and by the fourth and third sides of the quadrilateral.}

\SecKey{1.3-s298}§ 298. Thus for a plane figure made of straight lines, each theorem that concerns only points lying on straight lines and straight lines meeting at points has an analogous theorem found by turning points into straight lines and vice versa (\Go{en-1.3-s285}{§ 285}). The same holds for relations between the cross-ratios and polygonal division ratios of such a figure, and hence in general for every property that can be derived by the abbreviated barycentric calculus (\Go{en-1.2-s235}{§ 235}), that is, for every property of the third class (\Go{en-1.2-s248}{§ 248}). So each theorem that presents a property of the third class has this distinction: it has an analogous theorem beside it, which we get by interchanging points and straight lines. In other words:

\emph{All properties of the third class for plane figures made of straight lines can be arranged in pairs, so that of the two properties in each pair one arises from the other by interchanging points and straight lines.}

\Sp{Remark}. We can extend what we have just said about systems of points and straight lines in planes to systems of points, straight lines and planes in space. To stay within the bounds of this work, I will only note that for figures in space we assign a plane to each point, so that the straight line joining two points corresponds to the line of intersection of their corresponding planes. If three points lie on a straight line, or four points lie in a plane, the planes corresponding to these points must meet in a straight line in the first case and at a point in the second. And here too, finally, all properties of the third class come in pairs.

\NFolio{MB1}{388}The space left on this sheet gives me occasion to add one more observation that occurs to me. All the cross-ratios and polygonal division ratios determined as in this chapter by the points where certain straight lines cut any other straight line can also be expressed solely as functions of the angles those first lines make with one another.

To show this for cross-ratios alone, let \(a\), \(b\), \(c\), \(d\) be four straight lines in a plane meeting at a point, and let \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) be their angles with any other straight line in the plane. Then the cross-ratio is
\[(a,\ d,\ b,\ c)=\frac{\sin(\alpha-\beta)}{\sin(\beta-\delta)}:\frac{\sin(\alpha-\gamma)}{\sin(\gamma-\delta)}.\]

If the three angles that \(a\) makes with \(b\), \(b\) with \(c\), and \(c\) with \(d\) are equal, each of them \(=\mu\), then
\[(a,\ d,\ b,\ c)=\frac{\sin\mu}{\sin 2\mu}:\frac{\sin 2\mu}{\sin\mu}=\frac{1}{4}\sec\mu^{2}.\]

If, for example, \(a\), \(b\), \(c\), \(d\) are four successive hour lines on an equinoctial sundial (whose plane is parallel to the equator), then \(\mu=15^{\circ}\) and hence
\[(a,\ d,\ b,\ c)=\frac{1}{4}(\sec 15^{\circ})^{2}.\]

Notice that the same equation must hold for a sundial constructed on any other plane, since every other sundial appears as a perspective image of the equinoctial sundial when we put our eye at the gnomon parallel to the axis of the heavens. Thus if an arbitrarily drawn straight line cuts four successive hour lines of a sundial at the points \(A\), \(B\), \(C\), \(D\), we always have
\[\frac{AB}{BD}:\frac{AC}{CD}=\frac{1}{4}(\sec 15^{\circ})^{2}.\]

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{2}{Papers}
\UnitStart{2}{No. 2}{2. Two Geometrical Problems (1823)}
\Source{\emph{Beobachtungen auf der Königl. Universitäts-Sternwarte zu Leipzig} (1823). \emph{Gesammelte Werke}~I (1885), pp.~389--398}
\PaperTitle{\NFolio{MB1}{389}Two Geometrical Problems.}
\Center{[Appendix to ``Beobachtungen auf der Königl. Universitäts-Sternwarte zu Leipzig etc.'', Leipzig, Carl Cnobloch, 1823, p. 57--64.]}
\NFolio{MB1}{391}Two systems of points are called \Sp{equal and similar} if each point of one system corresponds to a point of the other in such a way that the distance in a straight line between any two points in one system equals the distance in a straight line between the corresponding points in the other. But if only the ratio of every two such distances in one system equals the ratio of the corresponding distances in the other, the systems are merely \Sp{similar}.

Apart from equality and similarity together, and similarity on its own, other possible relationships between systems of points, and hence between geometrical figures in general, seem, even if they were known, not to have been subjected to any closer examination so far.

There is another relationship of this kind which, by analogy with the names of the first two, could be called mere \Sp{equality}. For suppose the systems lie in planes and we join every pair of points in each system by a straight line. We can show that any two corresponding figures thus formed, that is, figures whose vertices are corresponding points, can be equal in area alone. Likewise, if the systems lie in space and we pass planes through every three points in each system, any two of the solid figures thus formed whose vertices are corresponding points can be equal in volume alone\Fn{For example, the points \(A'\), \(B'\), \(C'\), \(D'\), which also lie in a plane, can correspond to the points \(A\), \(B\), \(C\), \(D\) in a plane so that the triangles have equal areas as follows
\[BCD=B'C'D',\quad CDA=C'D'A',\quad DAB=D'A'B'\text{ and }ABC=A'B'C',\]
without any two of these equal triangles also being similar to one another.}. If this equality \NFolio{MB1}{392}holds, the systems are related by mere \Sp{equality}.

Now let there be two systems (\(S\), \(S'\)) that are merely equal to one another, and let one of them (\(S\)) be related by similarity to a third system (\(S''\)). Then the third (\(S''\)) stands in a still more distant degree of relationship to the other (\(S'\)) of the first two. That is, only the ratio of any two of the plane or solid figures just considered in one system equals the ratio of the corresponding figures in the other.

What \Sp{Euler} calls Affinitas in the second part of his Introductio, chapter XVIII, is nothing but this more distant relationship, as is easy to see. Yet what he says about it there goes no further than a first development of the idea, and is even wrong in part (§ 444, Curvae \(\ldots\) affines\Qm{19}\Qt{19}{``Affine curves are such only with respect to the axes to which they are referred, etc.''} tales tantum sunt respectu eorum Axium, ad quos referuntur, etc.). And \Sp{Kästner}, who follows \Sp{Euler} in also mentioning affinity in his Anfangsgr. d. Anal. endl. Gr. (3rd ed., p. 248), will see no great use for it at all.

To be sure, once we look at geometrical figures from the standpoint of affinity, to use Euler's name, many of their properties cannot be investigated at all. Examples are the Pythagorean theorem, all trigonometric formulas, the theory of the principal axes of a conic and the foci that lie on them, the rectification of curves (though quadrature is still possible), and in general anything that necessarily involves considering angles.

On the other hand, the properties of a figure with respect to affinity, that is, properties it shares with every other figure related to it by affinity, have the advantage of greater generality. Thus no property of the square belongs here unless it also holds for every parallelogram, no property of the circle unless it is shared by every ellipse, no property of the two principal axes of a conic unless every other pair of conjugate axes has it, etc. Also, all properties of this kind can be derived solely from the theorems about equality of parallel segments between parallel lines and the ratio of triangles whose bases and vertices lie on parallel lines, and from the corresponding theorems for parallel planes and pyramids when we are dealing with space.

It might therefore be worth trying, \NFolio{MB1}{393}starting from these simple theorems as principles, so to speak, to develop those more general properties as fully as possible. They occur in great numbers in geometrical works, to be sure, but mixed in with the more special ones and often proved by extraneous means such as trigonometric formulas and the like. The aim would be to put them in systematic order and thus erect a geometrical edifice of its own \Sp{without angle measurement or a Magister Matheseos}.

In my first years here, when my official duties left me more leisure, I made an attempt of this kind. What prompted me was a particular kind of geometric-analytic calculus I had found earlier. I soon saw that those more general properties of figures were its proper domain, and found it put me in a position to discover theorems here that other paths would hardly have led me to. Without going further into this new method or what it led me to find, I want to mention one more class of problems that arise from those investigations and are, I believe, quite new.

To prove that two systems, each of \(n\) points, are \Sp{equal and similar}, we need not prove separately the equality of each pair of corresponding parts. From \((n-1)\), \((2n-3)\), or \((3n-6)\) pairs of equal corresponding parts independent of one another in each system, according as the systems lie on straight lines, in planes, or in space, we can infer the equality of all the remaining pairs, though in general there is some ambiguity. Likewise, we can show that to prove that two systems are merely \Sp{equal} (in the sense explained above), it suffices to prove that \((2n-5)\) or \((3n-11)\) mutually independent figures (considered only in area or volume), or functions of such figures, in one system equal the corresponding figures or functions of them in the other, according as the systems lie in planes or in space. From this alone we can infer that each remaining pair of corresponding figures is equal. If the systems lie on straight lines, mere equality is obviously identical to equality and similarity together.

It follows further that if we join every two of a system of \(n\) points in a plane by straight lines \NFolio{MB1}{394}and take as given \((2n-5)\) of the resulting straight-sided figures that are mutually independent in area, we can determine every other one from them. In the same way, if we join every three of \(n\) points in space by planes, we can find all the solid figures thus formed if we know the volumes of \((3n-11)\) mutually independent figures.

Thus if the system lies in a plane and consists of 4 points (with three we have only one figure and so no relation yet), 3 figures must be given\Fn{Call the four points \(A\), \(B\), \(C\), \(D\). If, for example, the three triangles
\[BCD=a,\quad CAD=b,\quad ABD=c\]
are given, we get from them the triangle
\[ABC=a+b+c,\]
and, if the lines \(AD\) and \(BC\), \(BD\) and \(CA\), and \(CD\) and \(AB\) meet at \(E\), \(F\), \(G\) respectively, the triangle
\[AGD=\frac{bc}{a+b},\]
the triangle
\[FGD=\frac{abc}{(c+a)(a+b)},\]
the triangle
\[EFG=\frac{2abc(a+b+c)}{(b+c)(c+a)(a+b)},\]
etc.}. With 5 points we need 5 figures to be given, with 6 points we need 7 figures, and so on.

Of the many problems that arise from these considerations, I take the liberty of recommending the following to my readers to solve for themselves.

\ShortRule
\Head{\HeadMark{2-h1757}{First Problem}First Problem.}
Join every pair of five arbitrary points \(A\), \(B\), \(C\), \(D\), \(E\) in a plane by straight lines. Given the areas of the five resulting triangles \(EAB\), \(ABC\), \(BCD\), \(CDE\), \(DEA\), find the area of the pentagon \(ABCDE\). We can also take the five quadrilaterals \(BCDE\), \(CDEA\), \(DEAB\), \(EABC\), \(ABCD\) as given in place of the five triangles and seek to determine the pentagon \(ABCDE\) from them as well.

\ShortRule
\NFolio{MB1}{395}Finally, there is a still more general relationship between geometrical figures, which might be called the \Sp{relationship based on the straight line alone}. For when the systems lie in planes or in space, all they have in common here is that whenever three points of one system lie on a straight line, the three corresponding points in the other system also lie on a straight line.

This definition may seem imprecise, so to make it clearer, let \(A\), \(B\), \(C\), \(D\) be four given points in a plane, no three lying on a straight line. Join them in pairs by straight lines and call the intersections of \(AD\) and \(BC\), of \(BD\) and \(CA\), and of \(CD\) and \(AB\) respectively \(E\), \(F\), \(G\). Join these points to one another in turn, which gives six new intersections that we call \(H\), \(I\), \(\ldots\), and so on. Now if \(P\) is any fifth point given in the plane, we can prove that by going on drawing straight lines through intersections already found, we can find an intersection that either coincides with \(P\) or lies closer to it than any other given point and can therefore also be considered to coincide with it.

Now take four points \(A'\), \(B'\), \(C'\), \(D'\), again in a plane, and assign them to the points with the same names as before, \(A'\) to \(A\), \(B'\) to \(B\), etc. Apply to them the same operation as we did before to the points \(A\), \(B\), \(C\), \(D\) and find the intersections \(E'\), \(F'\), \(G'\), \(H'\), \(I'\), \(\ldots\) corresponding to \(E\), \(F\), \(G\), \(H\), \(I\), \(\ldots\), so that \(E'\) is the intersection of \(A'D'\) and \(B'C'\), and so on, until we come to the intersection \(P'\) corresponding to the intersection in the earlier system that can be considered to coincide with \(P\).

Now if the two systems \(A\), \(B\), \(C\), \(D\) and \(A'\), \(B'\), \(C'\), \(D'\) are equal and similar to one another, or merely similar, or merely equal, or related by affinity, then clearly in each case the same relationship also holds between the systems \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\), \(P\) and \(A'\), \(B'\), \(C'\), \(D'\), \(E'\), \(\ldots\), \(P'\). But if the points \(A'\), \(\ldots\), \(D'\) correspond to the points \(A\), \(\ldots\), \(D\) under none of these laws, the system \(A'\), \(\ldots\), \(D'\), \(E'\), \(\ldots\), \(P'\) stands in the last, still more general relationship to the system \(A\), \(\ldots\), \(D\), \(E\), \(\ldots\), \(P\).

To construct two systems in space corresponding in this way, we initially assign five points of one system, no four lying in a plane, to any five points subject to the same condition \NFolio{MB1}{396}that are to belong to the other system. The points in the second system corresponding to the remaining points of the first are then found by repeatedly joining points three at a time by planes.

A principal property of the relationship based on the straight line is that whenever \(P\), \(Q\), \(R\), \(S\) are any four points of one system lying on a straight line and \(P'\), \(Q'\), \(R'\), \(S'\) are their counterparts in the other system, hence also lying on a straight line, we always have
\[\EqKey{en-eq-1765-1}\frac{PR}{QR}:\frac{PS}{QS}=\frac{P'R'}{Q'R'}:\frac{P'S'}{Q'S'}.\tag*{1)}\]
This same property should serve as the definition of the relationship when the points of the systems lie only on straight lines.

It follows further that if the points lie in planes, and \(P\), \(Q\), \(R\), \(S\), \(T\) are any five of them in one system, the ratio of triangles
\[\EqKey{en-eq-1766-2}\frac{PRT}{QRT}:\frac{PST}{QST}\tag*{2)}\]
must equal the ratio formed in the same way from the corresponding triangles of the other system. And if the points lie in space and \(P\), \(Q\), \(R\), \(S\), \(T\), \(U\) are any six of them in one system, the ratio of pyramids
\[\EqKey{en-eq-1766-3}\frac{PRTU}{QRTU}:\frac{PSTU}{QSTU}\tag*{3)}\]
is the same as the ratio likewise formed from the corresponding pyramids in the other system.

Here too, as with affinity, a new source of problems opens up. For we can show that if in a system of \(n\) points on a straight line, in a plane, or in space, we are given \((n-3)\) ratios like \Go{en-eq-1765-1}{1)}, \(2n-8\) ratios like \Go{en-eq-1766-2}{2)}, or \(3n-15\) ratios like \Go{en-eq-1766-3}{3)}, we can find all the remaining ratios of the same kind from these\Fn{So for four points on a straight line we need only \Sp{one} ratio to be given. Indeed, call the four points \(A\), \(B\), \(C\), \(D\). Then if we set \(\frac{AC}{BC}:\frac{AD}{BD}=a\), we have
\[\frac{AB}{CB}:\frac{AD}{CD}=1-a,\text{ and }\frac{AB}{DB}:\frac{AC}{DC}=1-\frac{1}{a}.\]
This is the simplest problem of this kind.}.

\NFolio{MB1}{397}It goes without saying that the given ratios must all be independent of one another and that we may instead be given as many functions formed from them.

We will have no difficulty putting such problems into a form we can calculate with so long as the points lie on a straight line, or with five points in a plane. With more points in a plane, and with points in space, this is often laborious without some special means, such as the new calculus mentioned above was for me. The following problem about six points in a plane has a very simple result and can serve as an example for those inclined to try it.

\ShortRule
\Head{\HeadMark{2-h1771}{Second Problem}Second Problem.}
Every pair of six points \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) in a plane is joined by a straight line. From the four ratios of triangle areas
\[\begin{gathered}\frac{ADB}{CDB}:\frac{AEB}{CEB},\quad \frac{ADB}{CDB}:\frac{AFB}{CFB},\\ \frac{BDA}{CDA}:\frac{BEA}{CEA},\quad \frac{BDA}{CDA}:\frac{BFA}{CFA},\end{gathered}\]
find the ratio
\[\frac{ACD}{BCD}:\frac{AEF}{BEF}.\]

I will also note one peculiarity of the relationship based on the straight line. Here neither angles nor even parallel lines or planes can enter into the discussion. Consequently for curves and surfaces the classification into orders still stands, but many more subdivisions fall away than when we take the standpoint of affinity. Examples are the division of conics into ellipses, parabolas and hyperbolas, and the theory of their conjugate axes. In any case, the one theorem needed as the foundation of all investigations in this area is that triangles (or pyramids) whose bases lie on the same straight line (or plane) and whose vertices coincide are in the same ratio as their bases.

\NFolio{MB1}{398}But I will break off here, as this is no place for a more detailed account of the results of my investigations and the means I used. If I may hope to have aroused some interest in them by this paper, I will publish in a separate work the following year what I have so far worked out about the more general relationships between figures and have already, for the most part, put in order.

\selectlanguage{english}\frenchspacing
\UnitStart{3}{No. 3}{3. Letter from Professor Möbius to the Editor of Astronomische Nachrichten (1824)}
\Source{\emph{Astronomische Nachrichten}~3 (1824). \emph{Gesammelte Werke}~I (1885), pp.~399--404}
\PaperTitle{\NFolio{MB1}{399}Letter from Professor Möbius to the Editor of Astronomische Nachrichten.}
\Center{Leipzig, February 11, 1824.}
\Center{[Schumacher's Astronomische Nachrichten. Third volume, 1825, cols. 131--136.]}
\NFolio{MB1}{401}I was pleased to read in No. 42 of Astron. Nachrichten two solutions to my geometrical problem of finding the pentagon \(ABCDE\) from the five triangles \(EAB\), \(ABC\), \(\ldots\), one from Mr. Gauss, the Court Councilor, and the other from Mr. Clausen. Both gentlemen\Fn{This calls for a correction. When Mr. Gauss, the Court Councilor, showed Mr. Hansen and me the solution entered in Mr. Möbius's book, he at once gave the solution orally for the case in which the quadrilaterals are given in place of the triangles. S.} did, however, pass over the addition I made in my little paper.

``We can also take the five quadrilaterals \(BCDE\), \(CDEA\), \(DEAB\), \(EABC\), \(ABCD\) as given in place of the five triangles and seek to determine the pentagon \(ABCDE\) from them as well.''

This leads to a consequence of some interest, so perhaps you would be kind enough to include the following on the matter in Astron. Nachrichten when you have occasion, as a postscript to those solutions. The matter is quite easy.

For if we set the triangles \(EAB\), \(ABC\), \(\ldots=a\), \(b\), \(c\), \(d\), \(e\), the quadrilaterals \(BCDE\), \(CDEA\), \(\ldots=\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\mathfrak{e}\), and the pentagon \(ABCDE=x\), then clearly \(a=x-\mathfrak{a}\), \(b=x-\mathfrak{b}\), \(c=x-\mathfrak{c}\), \(d=x-\mathfrak{d}\), \(e=x-\mathfrak{e}\). Substituting these values in the equation found in No. 42,
\[x^{2}-(a+b+c+d+e)x+ab+bc+cd+de+ea=0,\]
and simplifying gives
\[x^{2}-(\mathfrak{a}+\mathfrak{b}+\mathfrak{c}+\mathfrak{d}+\mathfrak{e})x+\mathfrak{a}\mathfrak{b}+\mathfrak{b}\mathfrak{c}+\mathfrak{c}\mathfrak{d}+\mathfrak{d}\mathfrak{e}+\mathfrak{e}\mathfrak{a}=0.\]
Thus the relation between \(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\) and \(x\) is the same as the one between \(a\), \(b\), \(\ldots\) and \(x\). This gives the following theorem.

Suppose five areas are given. In one problem we are asked for the area of a pentagon \(ABCDE\) whose five triangles \(EAB\), \(ABC\), \(\ldots\) equal those five areas in order, and in the other for the area of a pentagon \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\mathfrak{D}\mathfrak{E}\) whose five quadrilaterals \(\mathfrak{B}\mathfrak{C}\mathfrak{D}\mathfrak{E}\), \(\mathfrak{C}\mathfrak{D}\mathfrak{E}\mathfrak{A}\), \(\ldots\) equal them in order. If these problems admit solutions at all, there are always two areas that satisfy the first problem and the very same two that satisfy the second. \NFolio{MB1}{402}The sum of these areas equals the sum of the five given ones, and their product, etc.

Thus, strange as this may seem to some at first, we can have two pentagons of equal area such that the five triangles of one equal the five quadrilaterals of the other, and conversely the five quadrilaterals of the first also equal the five triangles of the other.

The following simple example will illustrate this.

Suppose the five triangles of the pentagon to be determined all have the same area, each equal to 1. Then our equation becomes
\[x^{2}-5x+5=0\]
and the area of the pentagon is thus
\[x=\frac{1}{2}(5+\sqrt{5})\text{ and }=\frac{1}{2}(5-\sqrt{5}).\]

We can now add the condition that the pentagon be regular. The two values of \(x\) then belong to the two different forms of regular pentagon. The first is for the ordinary pentagon, whose sides are chords of \(\frac{1}{5}\) of the circumference of the circumscribed circle. The second is for what is called the Pentalpha, whose sides are chords of \(\frac{2}{5}\) of that circumference. If \(r\) and \(r'\) are the respective radii of the circles about these two pentagons, their areas are
\[\frac{5}{2}r^{2}\sin\alpha\text{ and }\frac{5}{2}r'^{2}\sin 2\alpha,\]
where \(\alpha=72^{\circ}\). This gives the two equations
\[5+\sqrt{5}=5r^{2}\sin\alpha,\quad 5-\sqrt{5}=5r'^{2}\sin 2\alpha.\]
Noting that
\[8\cdot \sin\alpha^{2}=5+\sqrt{5}\text{ and }8\cdot \sin 2\alpha^{2}=5-\sqrt{5},\]
we get from them
\[\begin{aligned}r&=2\cdot \sqrt{(\frac{2}{5}\sin\alpha)}=2^{\frac{3}{4}}\left(\frac{5+\sqrt{5}}{25}\right)^{\frac{1}{4}}=1.2336\\ r'&=2\sqrt{(\frac{2}{5}\sin 2\alpha)}=2^{\frac{3}{4}}\left(\frac{5-\sqrt{5}}{25}\right)^{\frac{1}{4}}=0.9698\end{aligned}.\]

The same equation
\[x^{2}-5x+5=0\]
holds, and hence we get the same two values for the area of the pentagon as before if each of the five quadrilaterals is to equal 1. Under the same assumption that the pentagons are regular, however, the value \(\frac{1}{2}(5-\sqrt{5})\) now belongs to an ordinary pentagon and the value \(\frac{1}{2}(5+\sqrt{5})\) to a Pentalpha. So if we set the radii of the circles to be circumscribed about these two pentagons equal to \(\mathfrak{r}\), \(\mathfrak{r}'\), we have \NFolio{MB1}{403}the equations
\[5-\sqrt{5}=5\mathfrak{r}^{2}\sin\alpha,\quad 5+\sqrt{5}=5\mathfrak{r}'^{2}\sin 2\alpha\]
and consequently
\[\begin{aligned}\mathfrak{r}&=2\cdot \sqrt{\left(\frac{2}{5}\cdot \frac{\sin 2\alpha^{2}}{\sin\alpha}\right)}=2^{\frac{1}{4}}\left(\frac{5-\sqrt{5}}{5}\right)^{\frac{3}{4}}=0.7624\\ \mathfrak{r}'&=2\cdot \sqrt{\left(\frac{2}{5}\cdot \frac{\sin\alpha^{2}}{\sin 2\alpha}\right)}=2^{\frac{1}{4}}\left(\frac{5+\sqrt{5}}{5}\right)^{\frac{3}{4}}=1.5691.\end{aligned}\]

In view of all this, draw four circles with the radii \(r\), \(r'\), \(\mathfrak{r}\), \(\mathfrak{r}'\) as given, and inscribe in them, in order, the regular pentagons \(ABCDE\), \(A'\ldots E'\), \(\mathfrak{A}\ldots\mathfrak{E}\), \(\mathfrak{A}'\ldots\mathfrak{E}'\). The sides \(AB\), \(BC\), \(\ldots\) and \(\mathfrak{A}\mathfrak{B}\), \(\mathfrak{B}\mathfrak{C}\), \(\ldots\) of the first and third pentagons are chords of \(72^{\circ}\), while the sides \(A'B'\), \(\ldots\) and \(\mathfrak{A}'\mathfrak{B}'\), \(\ldots\) of the second and fourth are chords of \(144^{\circ}\). \NFolio{MB1}{404}First, the triangles \(EAB\), \(ABC\), \(\ldots\) in the first pentagon are then equal to the triangles \(E'A'B'\), \(A'B'C'\), \(\ldots\) in the second, to the quadrilaterals \(\mathfrak{B}\mathfrak{C}\mathfrak{D}\mathfrak{E}\), \(\ldots\) in the third, and to the quadrilaterals \(\mathfrak{B}'\mathfrak{C}'\mathfrak{D}'\mathfrak{E}'\), \(\ldots\)\Fn{The area of such a quadrilateral, where two sides still meet between their endpoints, equals the difference of the two triangles that have the point of intersection as their common vertex and the two other sides as their bases. \NPar The area of a Pentalpha equals the sum of the five triangles with the five sides of the figure as their bases and any point inside the little ordinary pentagon formed in the middle as their common vertex. It therefore equals twice this little pentagon plus the sum, counted once, of the five triangles on the sides of this pentagon.} in the fourth, and each of these figures equals 1. Second, the first pentagon \(ABCDE\) equals the fourth \(\mathfrak{A}'\ldots=\frac{1}{2}(5+\sqrt{5})\), and the second \(A'\ldots\) equals the third \(\mathfrak{A}\ldots=\frac{1}{2}(5-\sqrt{5})\). Hence the quadrilaterals in the first (second\FnAgain{}) pentagon also equal the triangles in the fourth (third).

\Figs{\OneFig{MB1_403.unnumbered}{}}
\Figs{\OneFig{MB1_403.unnumbered2}{}}
\Figs{\OneFig{MB1_403.unnumbered3}{}}
\Figs{\OneFig{MB1_403.unnumbered4}{}}
\Figs{\OneFig{MB1_403.unnumbered5}{}}
\Sp{Addition}. Just as before, we find the areas of the pentagons
\[\begin{gathered}ACEBD=\frac{5}{2}r^{2}\cdot \sin 2\alpha,\quad A'D'B'E'C'=\frac{5}{2}r'^{2}\cdot \sin\alpha,\\ \mathfrak{A}\mathfrak{C}\mathfrak{E}\mathfrak{B}\mathfrak{D}=\frac{5}{2}\mathfrak{r}^{2}\cdot \sin 2\alpha,\quad \mathfrak{A}'\mathfrak{D}'\mathfrak{B}'\mathfrak{E}'\mathfrak{C}'=\frac{5}{2}\cdot \mathfrak{r}'^{2}\sin\alpha.\end{gathered}\]
Substituting the values found for \(r^{2}\), \(r'^{2}\), .. gives
\[\begin{gathered}ACEBD=A'D'B'E'C'=\sqrt{5},\\ \mathfrak{A}\mathfrak{C}\mathfrak{E}\mathfrak{B}\mathfrak{D}=\frac{1}{2}(3\sqrt{5}-5),\quad \mathfrak{A}'\mathfrak{D}'\mathfrak{B}'\mathfrak{E}'\mathfrak{C}'=\frac{1}{2}(3\sqrt{5}+5).\end{gathered}\]
It remains to note that the resulting consequences
\[\begin{gathered}ACEBD=A'D'B'E'C'=ABCDE-A'B'C'D'E',\\ \mathfrak{A}\mathfrak{C}\mathfrak{E}\mathfrak{B}\mathfrak{D}=\mathfrak{A}'\mathfrak{B}'\mathfrak{C}'\mathfrak{D}'\mathfrak{E}'-2\mathfrak{A}\mathfrak{B}\mathfrak{C}\mathfrak{D}\mathfrak{E},\\ \mathfrak{A}'\mathfrak{D}'\mathfrak{B}'\mathfrak{E}'\mathfrak{C}'=2\mathfrak{A}'\mathfrak{B}'\mathfrak{C}'\mathfrak{D}'\mathfrak{E}'-\mathfrak{A}\mathfrak{B}\mathfrak{C}\mathfrak{D}\mathfrak{E},\end{gathered}\]
hold in full generality, even when the triangles or quadrilaterals in one and the same pentagon are unequal and no circle can be circumscribed about the pentagon.

But enough about so easy a problem. In itself it is a mere curiosity and may be worth some attention only as an example of a theorem that seems new to me. ``If we join every two of a system of \(n\) points in a plane by straight lines and take as given \(2n-5\) of the resulting straight-sided figures that are mutually independent in area, we can determine every other one from them.'' (Page 60 of my little work on the Leipzig Observatory.)

\selectlanguage{english}\frenchspacing
\UnitStart{4}{No. 4}{4. On the Equations for Finding, from the Sides of a Polygon to Be Inscribed in a Circle, the Radius … (1828)}
\Source{\emph{Crelle’s Journal}~3 (1828). \emph{Gesammelte Werke}~I (1885), pp.~405--438}
\PaperTitle{\NFolio{MB1}{405}On the Equations for Finding, from the Sides of a Polygon to Be Inscribed in a Circle, the Radius of the Circle and the Area of the Polygon.}
\Center{[Crelle's Journal, 1828, vol. 3, p. 5--34.]}
\NFolio{MB1}{407}The equations for finding the radius of a circle and the area of an inscribed triangle or quadrilateral from its sides are well known. What has kept us from developing the same equations for polygons with more sides may be partly how seldom they are needed, but the main reason is probably that they get very much more complicated as the number of sides grows. For here, just as in the trisection of the angle and in many other cases, the analysis has to include those polygons whose perimeter crosses itself once or several times before closing, polygons that we usually regard as mere variants because they are of no particular use in practice. But such polygons grow ever more varied as the number of sides increases, and so there must also be more circles in which the same sides can be assembled into polygons. Of course, merely changing the order of the sides cannot increase the number of circles.

The purpose of this paper is to look more closely into the nature of these equations. Though I have not worked them out here, I have shown a simple way to do so. I hope that this method, together with the determination of the degree of the equations, a look at the nature of those star-shaped polygons, and a few other matters, will be of some interest to the geometer and of some use to science.\Fn{\Sp{Remark}. As the author reports to the editor of Crelle's Journal, this paper arose from problem No. 21, vol. 2, p. 100 of the journal. C.}

\ShortRule
\NFolio{MB1}{408}Let \(A\) be a point on the circumference of a circle and \(B\) a second point on it that we initially imagine to coincide with \(A\). Now let \(B\) leave \(A\) and keep moving in the same direction, say from left to right when we are inside the circle.

While the arc \(AB\) grows without bound in this way, and the point \(B\) coincides once more with the point \(A\) each time the arc becomes equal to a multiple of the circumference, the chord \(AB\), whose initial value is 0, grows until the arc \(AB\) equals \(180^{\circ}\), when the chord reaches the length of the diameter. It then decreases in the same way, vanishes when the arc has grown to \(360^{\circ}\), and passes through 0 to its opposite. Thus if we initially take the chord to be positive, it now becomes negative. While the point \(B\) makes its second circuit, the chord increases and decreases as it did on the first, only with a negative sign. When \(B\) returns once more to \(A\), so that the arc equals \(2\cdot 360^{\circ}\), the chord goes back from negative to positive, and then from positive to negative again when the arc has become \(3\cdot 360^{\circ}\), and so on.

Thus if \(n\) denotes any positive integer and \(\varphi\) an arc \(<360^{\circ}\), the chord of the arc \(n\cdot 360^{\circ}+\varphi\) is positive or negative according as \(n\) is even or odd. The absolute value of the chord, however, equals the chord of \(\varphi\) itself. Similar considerations readily show that this theorem still holds even if \(n\) is taken to be negative.

Now let \(A\), \(B\), \(C\), \(\ldots\), \(M\) be the vertices of a polygon inscribed in a circle, in the order in which they follow one another along the perimeter. The successive sides of the polygon are therefore \(AB\), \(BC\), \(\ldots\), \(MA\), and there are \(m\) of them. There is of course no necessity for the points \(A\), \(B\), \(C\), \(\ldots\), \(M\) also to occur in this order on the circumference. That is simply a special case and also the simplest one, for then no side is cut by another between its endpoints.

Now let a point move from \(A\) along the circle in either direction, which we take as positive, until it comes to \(B\) for the first time. We are stopping short of the extra circuit that would bring it to \(B\) again. Then let it go from \(B\) until it first reaches \(C\), and so on, and finally from the last vertex \(M\) until it first reaches the starting vertex \(A\) again. Clearly the sum of the arcs \NFolio{MB1}{409}thus traversed is either \(360^{\circ}\) itself or some multiple of it, for example \(n\cdot 360^{\circ}\).

As we have seen, the chords of these arcs, or the sides of the polygon, are to be taken as all positive. We can also add or subtract any even multiple of \(360^{\circ}\) to or from any arc and keep that positive sign, so we can assume that the sum of all the arcs
\[=n\cdot 360^{\circ}\pm 2p\cdot 360^{\circ}.\]

Now for the same polygon take the opposite direction around the circle as positive and find the arcs \(AB\), \(BC\), \(\ldots\), \(MA\) as before. Clearly each arc completes the previous one to \(360^{\circ}\), so the sum of all \(m\) arcs is \((m-n)360^{\circ}\). We can add the term \(\pm 2p\cdot 360^{\circ}\) to this sum for the same reason as before.

In general, then, in an \(m\)-sided polygon, if the corresponding chords or sides of the polygon are to be all positive, we must set the sum of the arcs \(AB\), \(BC\), \(\ldots\), \(MA\)
\[=(n\pm 2p)360^{\circ}\text{ or }=(m-n\pm 2p)360^{\circ},\]
where \(m\) is the number of sides of the polygon, \(n\) is an integer that depends on the order of the vertices along the circle in a specified direction, and \(p\) is any integer.

This at once reveals a remarkable difference between polygons with an even number of sides and those with an odd number, or, as we will say for brevity from now on, between \Sp{even} and \Sp{odd polygons}. If, for instance, in a given odd polygon \(n\) turns out to be even (odd), then \(n\pm 2p\) represents every other even (odd) number and \(m-n\pm 2p\) every odd (even) number.

So for an odd polygon the sum of the arcs can be set equal to an even or an odd multiple of \(360^{\circ}\).

For an even polygon, on the other hand, if \(n\) turns out to be even (odd), \(n\pm 2p\) and \(m-n\pm 2p\) both express every other even (odd) number.

All even polygons thus fall into two distinct classes. For polygons of one class the sum of the arcs equals an odd multiple of \(360^{\circ}\). Let us call this the \Sp{first} class, since it includes the simplest polygons, whose sides never meet between their endpoints. For even polygons of the second class, the sum of the arcs can be set equal only to even multiples of \(360^{\circ}\).

\NFolio{MB1}{410}For example, in the quadrilateral \(ABCD\), if \(B\) and \(D\) lie on opposite sides of the diagonal \(AC\), the sum of the arcs is
\[AB+BC+CD+DA=360^{\circ},\text{ or }3\cdot 360^{\circ}\text{ etc.}\]
But if \(B\) and \(D\) lie on the same side of \(AC\), the sum of the arcs is \(2\cdot 360^{\circ}\), \(4\cdot 360^{\circ}\), etc., whichever direction we take around the circle in this quadrilateral or in the one before. Thus the former quadrilateral belongs to the first class and the latter to the second. In one and the same triangle \(ABC\), by contrast, the sum of the arcs \(AB+BC+CA\), counted in one direction, equals \(360^{\circ}\) or \(3\cdot 360^{\circ}\), etc., and counted in the opposite direction it equals \(2\cdot 360^{\circ}\), \(4\cdot 360^{\circ}\), etc.

We can also always tell whether an even polygon belongs to the first or the second class just from the sequence of letters giving the order of the vertices along the circumference. Compare this sequence with the expressions for the individual sides \(AB\), \(BC\), \(CD\), \(\ldots\), \(MA\). If, for an odd (even) number of sides, the two letters denoting the side occur in the same order in the sequence as in those expressions, and thus in reverse order for an odd (even) number of sides as well, the polygon belongs to the first (second) class.

For example, in the hexagon (\Go{en-fig-MB1_410.1}{Fig. 1}), the order of the vertices along the circumference is \(ABCDEF\), and only the expression for the side \(FA\) occurs in reverse order (\(AF\)). It is therefore a hexagon of the first class.

\Figs{\OneFig{MB1_410.1}{1}}
\Figs{\OneFig{MB1_410.2}{2}}
\Figs{\OneFig{MB1_410.3}{3}}
In the hexagon (\Go{en-fig-MB1_410.2}{Fig. 2}), the sequence of vertices is \(ABEDCF\). Here \(AB\), \(BC\), \(EF\) occur in direct order and \(CD\), \(DE\), \(FA\) in reverse order. So this hexagon also belongs to the first class, as does \Go{en-fig-MB1_410.3}{Fig. 3} with the sequence \(ABDFEC\).

\NFolio{MB1}{411}On the other hand, \Go{en-fig-MB1_411.4}{Figs. 4} and \Go{en-fig-MB1_411.5}{5} belong to the second class. In the sequence \(ABCFDE\) of the first hexagon, the two expressions \(EF\) and \(FA\) are found in reverse order, and in the sequence \(ABEFCD\) of the second, the two expressions \(DE\) and \(FA\) are reversed.

\Figs{\OneFig{MB1_411.4}{4}}
\Figs{\OneFig{MB1_411.5}{5}}
\ShortRule
The theorems developed above can be expressed very simply by trigonometric functions. If we set the arcs \(AB\), \(BC\), \(\ldots\), \(MA\) equal to \(2\alpha\), \(2\beta\), \(\ldots\), \(2\mu\) respectively, then for \Sp{odd polygons} we have
\[2\alpha+2\beta+\ldots+2\mu=p\cdot 360^{\circ}\]
and thus
\[\alpha+\beta+\ldots+\mu=p\cdot 180^{\circ}\]
or, equivalently,
\[\sin(\alpha+\beta+\ldots+\mu)=0.\tag*{I)}\]
Further, for \Sp{even polygons of the first class} we have
\[2\alpha+2\beta+\ldots+2\mu=(2p+1)\cdot 360^{\circ}\]
and hence
\[\frac{1}{2}(\alpha+\beta+\gamma+\ldots+\mu)=(2p+1)\cdot 90^{\circ}\]
or
\[\cos\frac{1}{2}(\alpha+\beta+\ldots+\mu)=0,\tag*{II)}\]
and for \Sp{even polygons of the second class}
\[\begin{gathered}2\alpha+2\beta+\ldots+2\mu=2p\cdot 360^{\circ},\\ \frac{1}{2}(\alpha+\beta+\ldots)=p\cdot 180^{\circ},\end{gathered}\]
or
\[\sin\frac{1}{2}(\alpha+\beta+\ldots+\mu)=0.\tag*{II*)}\]

With equations I), II), II*) we can go straight to the main problem, which is to find the radius of a circle from the given sides of a polygon to be inscribed in it.

If we denote the sides \(AB\), \(BC\), \(\ldots\), \(MA\) of the polygon by \NFolio{MB1}{412}\(2a\), \(2b\), \(\ldots\), \(2m\), and the radius by \(r\), clearly
\[\sin\alpha=\frac{a}{r},\quad\sin\beta=\frac{b}{r},\quad\ldots,\quad\sin\mu=\frac{m}{r}.\]
We will have found the required equation relating the sides and the radius once we have used these last equations to eliminate the auxiliary angles \(\alpha\), \(\beta\), \(\ldots\), \(\mu\) from I), II), or II*).

For this we must express the sines and cosines of the sums of arcs in I), II), II*) as functions of the sines of the individual arcs \(\alpha\), \(\beta\), \(\ldots\), \(\mu\). They must be rational functions of these sines if the equation relating \(r\), \(a\), \(b\), \(c\), \(\ldots\) is to be rational, as we would presumably always require.

To make the procedure as clear as possible, we begin with the \Sp{triangle}. Its equation is
\[\sin(\alpha+\beta+\gamma)=0.\tag*{\emph{a})}\]
To make it rational in \(\sin\alpha\) first, consider that the essential feature of the function \(\sin\alpha\), and of every rational function of \(\sin\alpha\) in general, is that such a function is unchanged if we substitute
\[\alpha+2p\cdot 180^{\circ},\text{ or }-\alpha+(2p+1)180^{\circ}\]
for \(\alpha\). The first substitution leaves \(\sin(\alpha+\beta+\gamma)\) unchanged, while the second turns it into \(\sin(\alpha-\beta-\gamma)\). Thus equation \emph{a}), rationalized in \(\sin\alpha\), becomes
\[\sin(\alpha+\beta+\gamma)\sin(-\alpha+\beta+\gamma)=0,\tag*{\emph{b})}\]
which is unchanged under either substitution for \(\alpha\).

To make equation \emph{b}) rational in \(\sin\beta\), substitute
\[-\beta+(2p+1)180^{\circ}\]
for \(\beta\) on the left-hand side of \emph{b}) to get
\[\sin(-\alpha+\beta-\gamma)\sin(\alpha+\beta-\gamma).\]
Multiplying the last expression we got into \emph{b}) gives the equation rationalized in \(\sin\beta\),
\[\sin(\alpha+\beta+\gamma)\sin(-\alpha+\beta+\gamma)\sin(\alpha-\beta+\gamma)\sin(\alpha+\beta-\gamma)=0.\tag*{III)}\]
At the same time we see that equation III) is already rational in \(\sin\gamma\), so \(\sin\gamma\) calls for no further multiplication. All that remains is to expand \NFolio{MB1}{413}equation III) itself. As we soon find, this gives
\[\begin{gathered}\sin\alpha^{4}+\sin\beta^{4}+\sin\gamma^{4}-2(\sin\beta^{2}\sin\gamma^{2}+\sin\gamma^{2}\sin\alpha^{2}+\sin\alpha^{2}\sin^{2}\beta)\\ +4\sin^{2}\alpha\sin^{2}\beta\sin^{2}\gamma=0,\end{gathered}\]
and if we set \(\sin\alpha=\frac{a}{r}\), etc.,
\[[a^{4}+b^{4}+c^{4}-2(b^{2}c^{2}+c^{2}a^{2}+a^{2}b^{2})]r^{2}+4a^{2}b^{2}c^{2}=0\]
or
\[(a+b+c)(-a+b+c)(a-b+c)(a+b-c)r^{2}-4a^{2}b^{2}c^{2}=0,\]
the familiar equation relating the half-sides of a triangle and the radius of its circumscribed circle.

We will try to derive the equation for the next odd polygon, the \Sp{pentagon}, in a similar way.

The original equation is
\[\sin(\alpha+\beta+\gamma+\delta+\varepsilon)=0.\tag*{\emph{a})}\]
Replace \(\alpha\) in it by \(-\alpha\) and multiply the result into \emph{a}). This gives the equation rationalized in \(\sin\alpha\),
\[\sin(\alpha+\beta+\gamma+\delta+\varepsilon)\sin(-\alpha+\beta+\gamma+\delta+\varepsilon)=0.\tag*{\emph{b})}\]
To make \emph{b}) rational in \(\sin\beta\), reverse the sign of \(\beta\) in \emph{b}) and multiply the altered \emph{b}) into the previous one. We get
\[\begin{aligned}&\sin(\alpha+\beta+\gamma+\delta+\varepsilon)\sin(-\alpha+\beta+\gamma+\delta+\varepsilon)\\ \times{}&\sin(\alpha-\beta+\gamma+\delta+\varepsilon)\sin(-\alpha-\beta+\gamma+\delta+\varepsilon)=0,\end{aligned}\tag*{\emph{c})}\]
an equation that is rational in both \(\sin\alpha\) and \(\sin\beta\). We must also multiply it by
\[\begin{aligned}&\sin(\alpha+\beta-\gamma+\delta+\varepsilon)\sin(-\alpha+\beta-\gamma+\delta+\varepsilon)\\ \times{}&\sin(\alpha-\beta-\gamma+\delta+\varepsilon)\sin(-\alpha-\beta-\gamma+\delta+\varepsilon)\end{aligned}\]
to get an equation rational in \(\sin\gamma\) as well, and then multiply the new product by
\[\begin{aligned}&\sin(\alpha+\beta+\gamma-\delta+\varepsilon)\sin(-\alpha+\beta+\gamma-\delta+\varepsilon)\\ \times{}&\sin(\alpha-\beta+\gamma-\delta+\varepsilon)\sin(-\alpha-\beta+\gamma-\delta+\varepsilon)\\ \times{}&\sin(\alpha+\beta-\gamma-\delta+\varepsilon)\sin(-\alpha+\beta-\gamma-\delta+\varepsilon)\\ \times{}&\sin(\alpha-\beta-\gamma-\delta+\varepsilon)\sin(-\alpha-\beta-\gamma-\delta+\varepsilon),\end{aligned}\]
to make the equation rational in \(\sin\delta\) too.

To see the whole product of 16 factors at a glance, the most convenient form is the following. Denote the product of the 5 factors we get by taking \Sp{only one} of the 5 arcs in \emph{a}) as negative at a time by
\[\Sigma\sin(-\alpha+\beta+\gamma+\delta+\varepsilon),\]
\NFolio{MB1}{414}and likewise the product of the 10 factors we get by taking \Sp{two} arcs in \emph{a}) as negative together by
\[\Sigma\sin(-\alpha-\beta+\gamma+\delta+\varepsilon).\]
Then the product of all 16 factors is
\[\sin(\alpha+\beta+\gamma+\delta+\varepsilon)\Sigma\sin(-\alpha+\beta+\ldots)\Sigma\sin(-\alpha-\beta+\gamma+\ldots)\tag*{V)}\]
and setting it equal to zero will let us work out the rational equation for the pentagon directly. For the equation rationalized in \(\sin\alpha\), \(\ldots\), \(\sin\delta\) is symmetric in \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), from which it follows at once that it is rational in \(\sin\varepsilon\) as well.

It is now easy to go further in this way and work out the equations for odd polygons with still more sides. Thus, using the previous notation, the equation for the \Sp{heptagon} is
\[\begin{gathered}\sin(\alpha+\beta+\ldots+\eta)\Sigma\sin(-\alpha+\beta+\ldots)\Sigma\sin(-\alpha-\beta+\gamma+\ldots)\\ \times\Sigma\sin(-\alpha-\beta-\gamma+\delta+\ldots)=0.\end{gathered}\tag*{VII)}\]
Of the three products denoted by \(\Sigma\), the first consists of 7 factors, the second of 21, the third of 35. We can see in the following way why we need all these factors, and no others, to make
\[\sin(\alpha+\beta+\ldots+\eta)\]
rational in \(\sin\alpha\), \(\sin\beta\), \(\ldots\), \(\sin\eta\).

First, for brevity let \(P=0\) represent the rationalized equation. Since
\[\sin(\alpha+\beta+\ldots+\eta)\]
is a symmetric function of \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\eta\), it is clear that \(P\) must also be symmetric in these quantities.

2) From the method used for the triangle and pentagon, we see that \(P\) must be a product of \(m\) factors of the form
\[\sin(\pm\alpha\pm\beta\pm\gamma\pm\ldots\pm\eta).\]

3) Each of these factors is irrational in itself, but together with the other \(m-1\) it always gives the rational \(P\).

4) Certainly
\[\sin(-\alpha+\beta+\ldots+\eta)\]
is one of the \(m\) factors. We can therefore see \(P\) as arising from the rationalization of this factor too. But \(P\) first arose by rationalizing
\[\sin(\alpha+\beta+\ldots+\eta).\]
\NFolio{MB1}{415}Hence \(P\) stays the same if we put \(-\alpha\) in place of \(\alpha\) or, by symmetry, change the sign of any element in all \(m\) factors. In other words, the change of sign must give us the same factors, only in a different order.

5) It follows easily that in the sines
\[\sin(\pm\alpha\pm\beta\pm\ldots)\]
of which \(P\) is made up, there must occur all possible combinations of the arcs \(\alpha\), \(\beta\), \(\ldots\) with \(+\) and \(-\) that are distinct in absolute value. Each sine must also occur in the same way, that is, each must occur to the first power, or each to the second, or each to the third, etc.

6) But it suffices to take all the different sines, which we can call \(p\), \(q\), \(r\), \(s\), \(\ldots\), just to the first power. For suppose that replacing \(\alpha\) by \(-\alpha\) changes \(p\) into \(q\) and \(q\) into \(p\), \(r\) into \(s\) and \(s\) into \(r\). Then the individual products \(pq\), \(rs\), \(\ldots\) are already rational functions of \(\sin\alpha\), so the whole product \(pqrs\ldots\) is a rational function of the same sine. It is just as clear that when we change the sign of \(\beta\), one half of all the different sines \(p\), \(q\), \(r\), \(s\), \(\ldots\) must change into the other, and conversely. The individual products of any two sines that change into each other must already be rational in \(\sin\beta\). The same holds for rationality in \(\sin\gamma\), and so on. Thus the product \(pqrs\ldots\) itself, without taking it to a higher power, will already be rational in all the individual sines \(\sin\alpha\), \(\sin\beta\), \(\ldots\).

Now the left-hand side of the above equation does contain all the sines that arise from the form
\[\sin(\pm\alpha\pm\beta\pm\ldots\pm\eta)\]
by all possible combinations of signs, and each sine occurs at most once. Thus this equation must rationalize the original equation
\[\sin(\alpha+\ldots+\eta)=0\]
and do so in the simplest way.

By the same reasoning, the rationalized equation for the \((2m+1)\)-sided polygon will in general have zero on one side and a product of the following factors on the other.

1) the sine \(f\) of the sum of all \(2m+1\) arcs \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\),

2) the \(2m+1\) sines we get by taking one of the \(2m+1\) arcs in \(f\) as negative,

\NFolio{MB1}{416}3) the \(\frac{(2m+1)2m}{1\cdot 2}\) sines we get from \(f\) by taking 2 arcs at a time as negative,

4) the \(\frac{(2m+1)2m(2m-1)}{1\cdot 2\cdot 3}\) sines we get by taking 3 arcs at a time as negative, etc.,

and finally the \(\frac{(2m+1)2m(2m-1)\ldots(m+2)}{1\cdot 2\cdot 3\ldots m}\) sines with \(m\) negative arcs.

The total number of these sines \(=2^{2m}\).

\ShortRule
We now go on to \Sp{polygons with an even number of sides}. As we showed above, they fall into two classes, of which we need to look at only one in more detail. Let us take the first.

For a \Sp{quadrilateral of the first class}, the equation to be rationalized is
\[\cos\frac{1}{2}(\alpha+\beta+\gamma+\delta)=0.\]
Substituting
\[-\alpha+(2p+1)180^{\circ}\]
for \(\alpha\) turns this cosine into
\[\cos[(2p+1)90^{\circ}+\frac{1}{2}(-\alpha+\beta\ldots)]=-\sin\frac{1}{2}(-\alpha+\beta\ldots)\sin(2p+1)90^{\circ}.\]
The same substitution turns
\[\sin\frac{1}{2}(-\alpha+\beta\ldots)\]
into
\[\sin[\frac{1}{2}(\alpha+\beta+\ldots)-(2p+1)90^{\circ}]=-\cos\frac{1}{2}(\alpha+\beta+\ldots)\sin(2p+1)90^{\circ}.\]
Since
\[[\sin(2p+1)90^{\circ}]^{2}=1,\]
this substitution therefore leaves the product
\[\cos\frac{1}{2}(\alpha+\beta+\ldots)\sin\frac{1}{2}(-\alpha+\beta+\ldots)\]
unchanged. It is just as easy to see that this product does not change if we replace \(\alpha\) by \(\alpha+2p\cdot 180^{\circ}\), since this turns \(\cos\frac{1}{2}(\alpha+\beta+\ldots)\) into
\[\begin{gathered}\cos[\frac{1}{2}(\alpha+\beta+\ldots)+p\cdot 180^{\circ}]=\cos\frac{1}{2}(\alpha+\beta+\ldots)\cos(p\cdot 180^{\circ}),\\ \sin\frac{1}{2}(-\alpha+\beta+\ldots)\text{ becomes }\sin[\frac{1}{2}(-\alpha+\beta+\ldots)-p\cdot 180^{\circ}]\\ =\sin\frac{1}{2}(-\alpha+\beta+\ldots)\cos(p\cdot 180^{\circ})\end{gathered},\]
and we have
\[[\cos(p\cdot 180^{\circ})]^{2}=1.\]

\NFolio{MB1}{417}Consequently
\[\cos\frac{1}{2}(\alpha+\beta+\ldots)\sin\frac{1}{2}(-\alpha+\beta+\ldots)\]
must be rational in \(\sin\alpha\), as indeed it is, since it
\[=\frac{1}{2}\sin(\beta+\ldots)-\frac{1}{2}\sin\alpha.\]
Likewise, replacing \(\alpha\) by \(-\alpha\) shows that
\[\cos\frac{1}{2}(-\alpha+\beta+\ldots)\sin\frac{1}{2}(\alpha+\beta+\ldots)\]
must be rational in \(\sin\alpha\). This gives the rule that to make
\[\cos\text{ or }\sin\frac{1}{2}(\alpha+\beta+\ldots)\]
rational in \(\sin\alpha\), we have to multiply it by
\[\sin\text{ or }\cos\frac{1}{2}(-\alpha+\beta+\ldots).\]

The equation for the quadrilateral rationalized in \(\sin\alpha\) is therefore
\[\cos\frac{1}{2}(\alpha+\beta+\gamma+\delta)\sin\frac{1}{2}(-\alpha+\beta+\gamma+\delta)=0.\]
To make it rational in \(\beta\), by the rule we must multiply it by
\[\sin\frac{1}{2}(\alpha-\beta+\gamma+\delta)\cos\frac{1}{2}(-\alpha-\beta+\gamma+\delta).\]
Multiply this product of 4 factors by
\[\begin{gathered}\sin\frac{1}{2}(\alpha+\beta-\gamma+\delta)\cos\frac{1}{2}(-\alpha+\beta-\gamma+\delta)\cos\frac{1}{2}(\alpha-\beta-\gamma+\delta)\\ \times\sin\frac{1}{2}(-\alpha-\beta-\gamma+\delta),\end{gathered}\]
to make it rational in \(\sin\gamma\). Thus the equation of the quadrilateral, rationalized in \(\sin\alpha\), \(\sin\beta\), \(\sin\gamma\), is
\[0=\left\{\begin{aligned}&\cos\frac{1}{2}(\alpha+\beta+\gamma+\delta)\cos\frac{1}{2}(-\alpha-\beta+\gamma+\delta)\\ \times{}&\cos\frac{1}{2}(-\alpha+\beta-\gamma+\delta)\cos\frac{1}{2}(-\alpha+\beta+\gamma-\delta)\\ \times{}&\sin\frac{1}{2}(-\alpha+\beta+\gamma+\delta)\sin\frac{1}{2}(\alpha-\beta+\gamma+\delta)\\ \times{}&\sin\frac{1}{2}(\alpha+\beta-\gamma+\delta)\sin\frac{1}{2}(\alpha+\beta+\gamma-\delta).\end{aligned}\right.\tag*{IV)}\]
But since
\[\cos\frac{1}{2}(-\alpha-\beta+\gamma+\delta)=\cos\frac{1}{2}(\alpha+\beta-\gamma-\delta),\text{ etc.,}\]
this equation is clearly symmetric in \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). Hence it is rational in \(\sin\delta\) too, and is the equation we were seeking.

From this we can finally derive the equation relating \(r\), \(a\), \(b\), \(c\), \(d\), perhaps most briefly as follows. Multiplying each cosine by a sine gives
\[\begin{aligned}&[\sin\alpha-\sin(\beta+\gamma+\delta)][\sin\alpha+\sin(-\beta+\gamma+\delta)]\\ \times{}&[\sin\alpha+\sin(\beta-\gamma+\delta)][\sin\alpha+\sin(\beta+\gamma-\delta)]=0.\end{aligned}\]
Call these factors in order \(f\), \(g\), \(h\), \(i\).

We also have
\[\begin{aligned}fg&=\sin\alpha^{2}-2\sin\alpha\sin\beta\cos(\gamma+\delta)-\frac{1}{2}\cos 2\beta+\frac{1}{2}\cos 2(\gamma+\delta),\\ hi&=\sin\alpha^{2}+2\sin\alpha\sin\beta\cos(\gamma-\delta)-\frac{1}{2}\cos 2\beta+\frac{1}{2}\cos 2(\gamma-\delta).\end{aligned}\]
\NFolio{MB1}{418}Set \(r=1\) for the moment, and hence \(\sin\alpha=a\), \(\sin\beta=b\), etc. This gives
\[\begin{gathered}\cos(\gamma\pm\delta)=\cos\gamma\cos\delta\mp cd,\\ \cos 2\beta=1-2b^{2},\\ \cos 2(\gamma\pm\delta)=(1-2c^{2})(1-2d^{2})\mp 4cd\cos\gamma\cos\delta,\end{gathered}\]
and thus
\[\begin{aligned}fg&=a^{2}+b^{2}-c^{2}-d^{2}+2c^{2}d^{2}+2abcd-2(ab+cd)\cos\gamma\cos\delta,\\ hi&=a^{2}+b^{2}-c^{2}-d^{2}+2c^{2}d^{2}+2abcd+2(ab+cd)\cos\gamma\cos\delta.\end{aligned}\]
It follows that \(fghi=0\)
\[\begin{gathered}=[a^{2}+b^{2}-c^{2}-d^{2}+2cd(ab+cd)]^{2}-4(ab+cd)^{2}(1-c^{2})(1-d^{2})\\ =(a^{2}+b^{2}-c^{2}-d^{2})^{2}+4cd(ab+cd)(a^{2}+b^{2}-c^{2}-d^{2})\\ -4(ab+cd)^{2}(1-c^{2}-d^{2}).\end{gathered}\]
Now put \(r\) back in so that all terms have the same dimension. We get
\[\begin{gathered}{}[4(ab+cd)^{2}-(a^{2}+b^{2}-c^{2}-d^{2})^{2}]r^{2}\\ =4(ab+cd)[ab(c^{2}+d^{2})+cd(a^{2}+b^{2})],\end{gathered}\]
which can easily be put in the familiar form
\[\begin{gathered}(-a+b+c+d)(a-b+c+d)(a+b-c+d)(a+b+c-d)r^{2}\\ =4(ab+cd)(ac+bd)(ad+bc).\end{gathered}\]

If \(a\), \(b\), \(c\), \(d\) denote the whole sides in place of the half-sides we assumed above, the factor 4 drops out.

To find the rational equation for the hexagon, and in general for \Sp{even polygons} with more sides, it suffices to consider the following.

1) The equation must be symmetric in all \(2m\) arcs that occur in it (if \(2m\) is the number of sides).

2) As we take one, two, three, \(\ldots\) arcs at a time as negative in
\[\cos\frac{1}{2}(\alpha+\beta+\gamma+\ldots),\]
we must change cosine to sine, then back to cosine, and so on alternately, as follows directly from the rule above. So we put cos or sin in front according as the number of negative arcs, and hence also the number of positive arcs (since there are \(2m\) in all), is even or odd.

3) At most \(m\) arcs are to be taken as negative. For the cosines or sines with \(m+n\) negative arcs agree with the cosines or sines with \(m-n\) negative arcs, the cosines exactly and the sines in absolute value.

\NFolio{MB1}{419}4) For the same reason we only need to keep one half of the factors with \(m\) negative arcs, for example all those in which \(\alpha\) is negative, as in IV).

These considerations give the rationalized equation for the hexagon as
\[\begin{gathered}0=\cos\frac{1}{2}(\alpha+\beta+\gamma+\delta+\varepsilon+\zeta)\\ \times\sin\frac{1}{2}(-\alpha+\beta\ldots+\zeta)\sin\frac{1}{2}(\alpha-\beta+\gamma+\ldots+\zeta)\ldots\sin\frac{1}{2}(\alpha+\ldots+\varepsilon-\zeta)\\ \times\cos\frac{1}{2}(-\alpha-\beta+\gamma\ldots+\zeta)\cos\frac{1}{2}(-\alpha+\beta-\gamma+\ldots+\zeta)\ldots\\ \cos\frac{1}{2}(\alpha+\ldots+\delta-\varepsilon-\zeta)\\ \times\sin\frac{1}{2}(-\alpha-\beta-\gamma+\ldots+\zeta)\ldots\sin\frac{1}{2}(-\alpha+\beta+\gamma+\delta-\varepsilon-\zeta).\end{gathered}\tag*{VI)}\]
The total number of factors is
\[1+6+\frac{6\cdot 5}{2}+\frac{1}{2}\cdot \frac{6\cdot 5\cdot 4}{1\cdot 2\cdot 3}=32.\]
It is also easy to see that this product is rational in all \(\sin\alpha\), \(\sin\beta\), \(\ldots\), \(\sin\zeta\), since for each of these sines the factors fall into pairs whose product is rational in that sine. For example, for \(\sin\delta\) the factor
\[\sin\frac{1}{2}(-\alpha-\beta-\gamma+\delta+\varepsilon+\zeta)\]
is paired with
\[\cos\frac{1}{2}(-\alpha-\beta-\gamma-\delta+\varepsilon+\zeta)=\cos\frac{1}{2}(\alpha+\beta+\gamma+\delta-\varepsilon-\zeta)\]
and the latter with the former, since their product
\[=\frac{1}{2}\sin\delta-\frac{1}{2}\sin(\alpha+\beta+\gamma-\varepsilon-\zeta).\]

In the same way, the rationalized equation for a \(2m\)-sided polygon of the first class will in general be
\[\begin{gathered}0=\cos\frac{1}{2}(\alpha+\beta+\ldots)\Sigma\sin\frac{1}{2}(-\alpha+\beta+\ldots)\Sigma\cos\frac{1}{2}(-\alpha-\beta+\gamma+\ldots)\\ \times\Sigma\sin\frac{1}{2}(-\alpha-\beta-\gamma+\delta+\ldots)\end{gathered},\]
and so on up to the product of all the cosines (if \(m\) is even) or sines (if \(m\) is odd) in which one and the same arc, say \(\alpha\), and \(m-1\) others are negative and the remaining \(m\) are positive. The total number of factors is
\[\begin{gathered}1+2m+\frac{2m(2m-1)}{1\cdot 2}+\frac{2m(2m-1)(2m-2)}{1\cdot 2\cdot 3}+\ldots\\ +\frac{1}{2}\cdot \frac{2m(2m-1)\ldots(m+1)}{1\cdot 2\ldots m}=2^{2m-1}.\end{gathered}\]

For \Sp{even polygons of the second class}, the equation to be made rational has the form
\[\sin\frac{1}{2}(\alpha+\beta+\gamma+\ldots)=0.\]
\NFolio{MB1}{420}By the rule given above, multiplying this equation by
\[\cos\frac{1}{2}(-\alpha+\beta+\ldots)\]
makes it rational in \(\sin\alpha\), and multiplying this product, already rational in \(\sin\alpha\), by
\[\cos\frac{1}{2}(\alpha-\beta+\gamma\ldots)\sin\frac{1}{2}(-\alpha-\beta+\ldots)\]
will also make it rational in \(\sin\beta\), and so on. Thus we get the rationalized equation for an even polygon of the second class straight from the equation for the same polygon of the first class by interchanging the words sine and cosine in the latter equation. For example, the rationalized equation for a quadrilateral of the second class is
\[0=\left\{\begin{aligned}&\sin\frac{1}{2}(\alpha+\beta+\gamma+\delta)\sin\frac{1}{2}(-\alpha-\beta+\gamma+\delta)\\ \times{}&\sin\frac{1}{2}(-\alpha+\beta-\gamma+\delta)\sin\frac{1}{2}(-\alpha+\beta+\gamma-\delta)\\ \times{}&\cos\frac{1}{2}(-\alpha+\beta+\gamma+\delta)\cos\frac{1}{2}(\alpha-\beta+\gamma+\delta)\\ \times{}&\cos\frac{1}{2}(\alpha+\beta-\gamma+\delta)\cos\frac{1}{2}(\alpha+\beta+\gamma-\delta).\end{aligned}\right.\tag*{IV*)}\]
Here, then, the number of negative arcs is odd for the cosines and even for the sines, the reverse of what we found for the first class. It follows further that IV) changes into IV*), VI) into VI*), and so on, and conversely, also when we take any one of the \(2m\) arcs, say \(\alpha\), as negative, or any three, five, etc. of them. The equations IV), VI), etc., as well as IV*), VI*), etc., stay unchanged when we reverse the signs of any even number of the \(2m\) arcs. Consequently, the equation relating \(r\), \(a\), \(b\), \(\ldots\) derived for an even polygon of one class either changes into the equation for the polygon of the other class or stays unchanged, according as we give opposite values to an odd or even number of sides.

The equation relating \(r\), \(a\), \(b\), \(\ldots\) for the quadrilateral of the second class will therefore be
\[\begin{gathered}(a+b+c+d)(-a-b+c+d)(-a+b-c+d)(-a+b+c-d)r^{2}\\ =-4(ab-cd)(ac-bd)(ad-bc).\end{gathered}\]
This equation and the previous one for the quadrilateral of the first class thus have the property that each turns into the other when any of the four quantities is taken as negative. So each one changes in the same way whether we turn \(a\) into \(-a\) or \(b\) into \(-b\), etc., and is symmetric in \(a\), \(b\), \(c\), \(d\) both before and after the change. From this we conclude that each of the two equations, when expanded \NFolio{MB1}{421}into individual terms, will contain symmetric functions of \(a^{2}\), \(b^{2}\), \(c^{2}\), \(d^{2}\), which stay the same whenever an element \(a\), \(b\), \(\ldots\) changes sign. It will also contain the product \(abcd\), the simplest symmetric function of \(a\), \(b\), \(c\), \(d\) that changes in the same way whenever any one of its 4 elements changes sign. And indeed equations IV) and IV*) can be put in the form
\[\begin{gathered}{}[-a^{4}-\ldots-d^{4}+2(a^{2}b^{2}+a^{2}c^{2}+\ldots+c^{2}d^{2})\pm 8abcd]r^{2}\\ =4(a^{2}b^{2}c^{2}+\ldots+b^{2}c^{2}d^{2})\pm 4abcd(a^{2}+\ldots+d^{2}),\end{gathered}\]
where the upper sign is for the first class and the other for the second. In the same way the equation for the hexagon is made up of symmetric functions of \(a^{2}\), \(b^{2}\), \(\ldots\), \(f^{2}\) and the product \(abcdef\), and so on.

The equations for odd polygons, on the other hand, contain only symmetric functions of \(a^{2}\), \(b^{2}\), \(\ldots\) and therefore stay unchanged whenever any of their elements change sign.

We can also observe that when we multiply the two rationalized equations for the first and second classes of an even polygon together, we get a product in the form of the rationalized equation for an odd polygon. Namely,
\[\begin{aligned}&\cos\frac{1}{2}(\alpha+\beta+\ldots)\Sigma\sin\frac{1}{2}(-\alpha+\beta+\ldots)\ldots\\ \times{}&\sin\frac{1}{2}(\alpha+\beta+\ldots)\Sigma\cos\frac{1}{2}(-\alpha+\beta+\ldots)\ldots=0,\end{aligned}\]
is equivalent to
\[\sin(\alpha+\beta+\ldots)\Sigma\sin(-\alpha+\beta+\ldots)\ldots=0.\]
Also, if for an odd polygon we started with an equation to be rationalized of the same form as for even polygons, we would still reach the same rationalized equation as before. For example, take for the triangle the equation
\[\cos\frac{1}{2}(\alpha+\beta+\gamma)=0.\]
We would have to multiply it by
\[\sin\frac{1}{2}(-\alpha+\beta+\gamma)\]
to make it rational in \(\sin\alpha\), and by
\[\sin\frac{1}{2}(\alpha-\beta+\gamma)\cos\frac{1}{2}(-\alpha-\beta+\gamma)\]
as well for \(\sin\beta\). It then still needs to be made rational in \(\sin\gamma\), which requires multiplying by
\[\sin\frac{1}{2}(\alpha+\beta-\gamma)\cos\frac{1}{2}(-\alpha+\beta-\gamma)\cos\frac{1}{2}(\alpha-\beta-\gamma)\sin\frac{1}{2}(-\alpha-\beta-\gamma)\]
and brings us back to equation III) above.

\ShortRule
\NFolio{MB1}{422}This should be enough to see how, from the number of sides of any polygon to be inscribed in a circle, we can find the equation relating its sides and the radius of the circle. It also shows that beyond the equations already worked out for the triangle and quadrilateral, the equations must be quite complicated even for the pentagon. So I will leave the actual expansion aside for now and try to answer only the question that is surely of most interest here. How high is the degree of such an equation when arranged in powers of \(r\), and hence how many different circles are there in which we can assemble a polygon from a given number of sides?

Since the equation relating \(r\), \(a\), \(b\), \(c\), \(\ldots\) contains only the squares of \(a\), \(b\), \(\ldots\), together with the product of all the sides for even polygons, we see first that the equation can contain only even powers of \(r\). So, arranged in those powers, it has the form
\[0=A+Br^{2}+Cr^{4}+\ldots+ Pr^{2p},\tag*{\(\Theta\))}\]
where \(A\), \(B\), \(C\), \(\ldots\) are symmetric polynomials in \(a^{2}\), \(b^{2}\), \(c^{2}\), \(\ldots\) (and \(abc\ldots\)), and \(p\) is an integer depending on the number \(m\) of sides, which we now have to determine. For this equation can be split into \(p\) factors of the form \(r^{2}-q\). Each one, provided \(q\) is real and positive, gives a particular circle of radius \(=\pm\sqrt{q}\) in which the polygon can be inscribed.

To determine the degree of the equation, or \(2p\), for a given \(m\), it suffices to work out its first and last terms. The difference in the dimensions of these terms will then equal the \(2p\) we are seeking. To show the method first for the triangle, take the first factor of the product set equal to 0 in the rationalized equation III), namely \(\sin(\alpha+\beta+\gamma)\), and write it in the form
\[\begin{gathered}\frac{1}{2i}[\cos(\alpha+\beta+\gamma)+i\sin(\alpha+\beta+\gamma)]\\ -\frac{1}{2i}[\cos(\alpha+\beta+\gamma)-i\sin(\alpha+\beta+\gamma)]\\ =\frac{1}{2i}(\cos\alpha+i\sin\alpha)(\cos\beta+i\sin\beta)(\cos\gamma+i\sin\gamma)\\ -\frac{1}{2i}(\cos\alpha-i\sin\alpha)(\cos\beta-i\sin\beta)(\cos\gamma-i\sin\gamma)=\mathfrak{a},\end{gathered}\]
\NFolio{MB1}{423}where \(i=\sqrt{-1}\), and likewise
\[\begin{gathered}\sin(-\alpha+\beta+\gamma)=\mathfrak{b}\\ =\frac{1}{2i}(\cos\alpha-i\sin\alpha)(\cos\beta+i\sin\beta)(\cos\gamma+i\sin\gamma)\\ -\frac{1}{2i}(\cos\alpha+i\sin\alpha)(\cos\beta-i\sin\beta)(\cos\gamma-i\sin\gamma),\end{gathered}\]
and so on. If we take \(r=1\) for now, then
\[\begin{gathered}\cos\alpha\pm i\sin\alpha=\sqrt{1-a^{2}}\pm ia,\\ \cos\beta\pm i\sin\beta=\sqrt{1-b^{2}}\pm ib,\end{gathered}\]
etc. Substitute these expressions in \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\), and the radicals will cancel one another in the product \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\mathfrak{d}\). Set this product equal to 0 and add powers of \(r\) to make the dimensions the same everywhere. This gives the equation we are seeking for the triangle.

We necessarily arrive at the same result if we replace the radicals \(\sqrt{1-a^{2}}\), etc., by their expansions in infinite series, \(1-\frac{1}{2}a^{2}-\ldots\), etc. At the same time these expansions, arranged by ascending powers of \(a\), \(\ldots\), let us isolate the term of lowest dimension in the equation \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\mathfrak{d}=0\) simply by keeping only the lowest term of each series, which always equals 1. This gives
\[\cos\alpha\pm i\sin\alpha=1\pm ia,\]
etc., and
\[\mathfrak{a}=\frac{1}{2i}(1+ia)(1+ib)(1+ic)-\frac{1}{2i}(1-ia)(1-ib)(1-ic).\]
Expanding these products and again keeping only the lowest dimension in \(a\), \(b\), \(c\) gives
\[\mathfrak{a}=a+b+c\]
and likewise
\[\mathfrak{b}=-a+b+c,\]
etc. Thus the lowest term of \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\mathfrak{d}\)
\[=(a+b+c)(-a+b+c)(a-b+c)(a+b-c).\]
We found the lowest term by expanding the radicals \(\sqrt{1-a^{2}}\), etc., in series of ascending powers of \(a\), \(\ldots\). In the same way we will get the term of highest dimension in \(a\), \(b\), \(c\) by expanding the radicals in descending powers and again taking \NFolio{MB1}{424}only the beginning of each series. We then have
\[\sqrt{1-a^{2}}=i\sqrt{a^{2}-1}=ia-\frac{i}{2a}-\ldots\]
and hence
\[\begin{gathered}\sqrt{1-a^{2}}+ia=2ia,\\ \sqrt{1-a^{2}}-ia=-\frac{i}{2a}=\frac{1}{2ia},\end{gathered}\]
and so on, and
\[\mathfrak{a}=\frac{1}{2i}\cdot 2ia\cdot 2ib\cdot 2ic-\frac{1}{2i}\cdot \frac{1}{2ia}\cdot \frac{1}{2ib}\cdot \frac{1}{2ic}=-4abc\]
since we drop the second term, where \(a\), \(b\), \(c\) occur in the denominator, in comparison with the first. For the same reason we have
\[\begin{gathered}\mathfrak{b}=\frac{1}{2i}\cdot \frac{1}{2ia}\cdot 2ib\cdot 2ic-\frac{1}{2i}\cdot 2ia\frac{1}{2ib}\cdot \frac{1}{2ic}=\frac{bc}{a},\\ \mathfrak{c}=\frac{ac}{b},\quad\mathfrak{d}=\frac{ab}{c},\end{gathered}\]
and hence the highest term of \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\mathfrak{d}\)
\[=-4abc\frac{bc}{a}\cdot \frac{ac}{b}\cdot \frac{ab}{c}=-4a^{2}b^{2}c^{2}.\]
Since it is only 2 dimensions higher than the lowest term, the equation itself is only of the second degree and therefore has no middle terms. After we put \(r^{2}\) back in, it is
\[(a+b+c)(-a+b+c)(a-b+c)(a+b-c)r^{2}-4a^{2}b^{2}c^{2}=0,\]
as we already found above.

In a similar way we can also treat the equations for the pentagon and for odd polygons with still more sides. In general, when we expand
\[\sin(\pm\alpha\pm\beta\pm\gamma\pm\ldots)\]
in ascending powers of \(a\), \(b\), \(c\), \(\ldots\), the first or lowest term
\[=\pm a\pm b\pm c\pm\ldots.\]
If we expand the same sine in descending powers, however, the first and thus highest term
\[=-\frac{1}{2}i(2ia)^{\pm 1}(2ib)^{\pm 1}(2ic)^{\pm 1}\ldots\]
or
\[\frac{1}{2}i(2ia)^{\mp 1}(2ib)^{\mp 1}(2ic)^{\mp 1}\ldots\]
according as the dimension of one or the other expression is positive. Since the number of \(a\), \(b\), \(c\), \(\ldots\) is odd, the \(i\) always cancel one another.

For the pentagon, then, in
\[\sin(\alpha+\beta+\gamma+\delta+\varepsilon)\Sigma\sin(-\alpha+\beta+\gamma+\delta+\varepsilon)\Sigma\sin(-\alpha-\beta+\gamma+\ldots)\]
\NFolio{MB1}{425}the lowest term \(P\) in equation \(\Theta\))
\[=(a+b+c+d+e)\Sigma(-a+b+c+d+e)\Sigma(-a-b+c+d+e)\]
and its dimension
\[=1+5+\frac{5\cdot 4}{1\cdot 2}=16.\]
For the highest term \(A\) we have
\[\begin{gathered}\sin(\alpha+\beta+\ldots)=-\frac{1}{2}i\cdot 2ia\cdot 2ib\cdot 2ic\cdot 2id\cdot 2ie=16abcde,\\ \sin(-\alpha+\beta+\ldots)=-\frac{1}{2}i(2ia)^{-1}\cdot 2ib\cdot 2ic\cdot 2id\cdot 2ie=-\frac{4bcde}{a},\\ \sin(-\alpha-\beta+\gamma+\ldots)=-\frac{1}{2}i(2ia)^{-1}(2ib)^{-1}\cdot 2ic\cdot 2id\cdot 2ie=\frac{cde}{ab},\end{gathered}\]
so \(A\) itself
\[=16abcde\sum\left(-\frac{4bcde}{a}\right)\sum\left(\frac{cde}{ab}\right)\]
and its dimension
\[=5\cdot 1+3\cdot 5+1\cdot \frac{5\cdot 4}{1\cdot 2},\]
since each of the 5 factors included under the first \(\Sigma\) is of the third dimension and each of the 10 under the second \(\Sigma\) is of the first. Thus the difference in dimension between \(A\) and \(P\) is
\[2p=5-1+(3-1)5=4+2\cdot 5\text{ and }p=2+1\cdot 5=7.\]
In other words, the equation for the pentagon is of degree seven in \(r^{2}\). So if all 7 roots of this equation are real, there are \Sp{seven} (in general) distinct circles in which a pentagon with the five given sides can be drawn. Since
\[\sum\left(-4\frac{bcde}{a}\right)=\left(-4\frac{bcde}{a}\right)\cdot \left(-4\frac{acde}{b}\right)\ldots=-4^{5}a^{3}b^{3}c^{3}d^{3}e^{3}\]
and
\[\sum\left(\frac{cde}{ab}\right)=\frac{cde}{ab}\cdot \frac{bde}{ac}\ldots\frac{abc}{de}=a^{2}b^{2}\ldots e^{2}\]
the highest term, expanded,
\[=-4^{7}a^{6}b^{6}c^{6}d^{6}e^{6}.\]
Hence the product of the squares of all 7 radii is
\[r_{1}^{2}r_{2}^{2}\ldots r_{7}^{2}=\frac{2^{14}a^{6}b^{6}\ldots e^{6}}{(a+\ldots+e)\Sigma(-a+b+\ldots)\Sigma(-a-b+\ldots)}\]
and, if \(a\), \(b\), \(\ldots\) mean the whole sides themselves instead of the half-sides,
\[r_{1}r_{2}\ldots r_{7}=\frac{a^{3}b^{3}\ldots e^{3}}{\sqrt{(a+b+\ldots+e)\Sigma(-a+b+\ldots)\Sigma(-a-b+c+d+e)}}.\]

\NFolio{MB1}{426}To give a simple example of how pentagons with the same five sides can be inscribed in seven distinct circles, let us first take all five sides to be equal. Then the 7 distinct circles reduce to 3, since 5 coincide. The pentagon to be inscribed in the largest (\Go{en-fig-MB1_426.6}{Fig. 6}) is the ordinary regular pentagon, and the one in the smallest (\Go{en-fig-MB1_426.8}{Fig. 8}) is the one known as the Pentalpha. The pentagon in the middle circle (\Go{en-fig-MB1_426.7}{Fig. 7}) has the shape of an equilateral triangle, since three successive sides, for example \(BC\), \(CD\), \(DE\), coincide. Now let each of the five sides be shortened or lengthened by a small amount chosen at will. \Go{en-fig-MB1_426.6}{Figs. 6} and \Go{en-fig-MB1_426.8}{8} will keep essentially the same shape. But in \Go{en-fig-MB1_426.7}{Fig. 7} the three coinciding sides will separate slightly and form figures like 9, 10 and 11. Since the middle of the three sides that previously coincided can be any of the five sides, \Go{en-fig-MB1_426.7}{Fig. 7} gives rise to five different pentagons and as many distinct circles, though they differ only slightly.

\Figs{\OneFig{MB1_426.6}{6}}
\Figs{\OneFig{MB1_426.7}{7}}
\Figs{\OneFig{MB1_426.8}{8}}
\Figs{\OneFig{MB1_426.9}{9}}
\Figs{\OneFig{MB1_426.10}{10}}
\Figs{\OneFig{MB1_426.11}{11}}
We see from the investigation for the pentagon that in general each sine \(\sin(\pm\alpha\pm\beta\pm\ldots)\) that occurs as a factor in the rationalized trigonometric equation gives a factor of the first dimension \((\pm a\pm b\pm\ldots)\) for the term \(P\) of equation \(\Theta\)), arranged in powers of \(r^{2}\). For the term \(A\), it gives a factor of dimension \(f-g\), if, of \NFolio{MB1}{427}all the arcs in \(\sin(\pm\alpha\pm\beta\pm\ldots)\), \(f\) have the same sign and the remaining \(g\) the opposite sign, with \(f\) the larger number. Hence the difference in dimension between \(A\) and \(P\), equal to \(2p\), grows by \(f-g-1\) for each \(\sin(\pm\alpha\pm\ldots)\), and so by \(n(f-g-1)\) units for each \(\Sigma\sin(\pm\alpha\pm\ldots)\) if \(n\) is the number of sines to be multiplied together under \(\Sigma\).

Let us apply this to the heptagon, whose rationalized equation is
\[\begin{gathered}\sin(\alpha+\ldots+\eta)\Sigma\sin(-\alpha+\ldots)\Sigma\sin(-\alpha-\beta+\ldots)\\ \times\Sigma\sin(-\alpha-\beta-\gamma+\ldots)=0\end{gathered}.\]
We have for the first factor
\[\sin(\alpha+\ldots+\eta),\quad f=7,\quad g=0,\]
for the first sign \(\Sigma\),
\[f-g=5,\quad n=7,\]
for the second \(\Sigma\),
\[f-g=3,\quad n=\frac{7\cdot 6}{1\cdot 2},\]
and for the third \(\Sigma\),
\[f-g=1,\quad n=\frac{7\cdot 6\cdot 5}{1\cdot 2\cdot 3}.\]
Thus \(f-g-1\) equals 6, 4, 2, 0 in order, and hence
\[\begin{gathered}2p=6\cdot 1+4\cdot 7+2\cdot \frac{7\cdot 6}{1\cdot 2},\\ p=3\cdot 1+2\cdot 7+1\cdot \frac{7\cdot 6}{1\cdot 2}=38.\end{gathered}\]
There can therefore be 38 distinct circles in which heptagons with the same 7 given sides can be inscribed.

Likewise, in general for the \((2m+1)\)-sided polygon, for \(\sin(\alpha+\beta+\ldots)\) we have
\[f-g-1=2m,\quad n=1,\]
for the first \(\Sigma\),
\[f-g-1=2m-2,\quad n=2m+1,\]
for the second \(\Sigma\),
\[f-g-1=2m-4,\quad n=\frac{2m+1\cdot 2m}{1\cdot 2},\]
for the next to last \(\Sigma\),
\[f-g-1=2,\quad n=\frac{2m+1\cdot 2m\ldots m+3}{1\cdot 2\ldots m-1},\]
and for the last \(\Sigma\),
\[f-g-1=0.\]
\NFolio{MB1}{428}Taking half the values of \(f-g-1\) now gives
\[\begin{gathered}p=m\cdot 1+(m-1)(2m+1)+(m-2)\frac{2m+1\cdot 2m}{1\cdot 2}\\ +(m-3)\frac{2m+1\cdot 2m\cdot 2m-1}{1\cdot 2\cdot 3}+\ldots+1\cdot \frac{2m+1\cdot 2m\ldots m+3}{1\cdot 2\ldots m-1}.\end{gathered}\]
It is easy, however, to turn this series expression for \(p\) into a closed form. We have
\[\begin{gathered}p=m\left[1+(2m+1)+\frac{(2m+1)2m}{1\cdot 2}+\ldots+\frac{(2m+1)2m\ldots m+3}{1\cdot 2\ldots m-1}\right]\\ -(2m+1)\left[1+2m+\frac{2m(2m-1)}{1\cdot 2}+\ldots+\frac{2m(2m-1)\ldots m+3}{1\cdot 2\ldots m-2}\right].\end{gathered}\]

Now since
\[\begin{gathered}1+(2m+1)+\ldots+\frac{(2m+1)\ldots(m+3)}{1\ldots m-1}+\frac{(2m+1)\ldots(m+2)}{1\ldots m}=2^{2m},\\ 1+2m+\frac{2m\cdot 2m-1}{1\cdot 2}+\ldots+\frac{2m\ldots m+3}{1\ldots m-2}\\ +\frac{2m\ldots m+2}{1\ldots m-1}+\frac{1}{2}\frac{2m\ldots m+1}{1\ldots m}=2^{2m-1},\end{gathered}\]
we have
\[\begin{gathered}p=m\left[2^{2m}-\frac{2m+1\ldots m+2}{1\ldots m}\right]\\ -(2m+1)\left[2^{2m-1}-\frac{2m\ldots m+2}{1\ldots m-1}-\frac{1}{2}\frac{2m\ldots m+1}{1\ldots m}\right],\end{gathered}\]
which reduces directly to
\[p=\frac{2m+1}{2}\cdot \frac{2m\cdot 2m-1\ldots m+2\cdot m+1}{1\cdot 2\ldots m-1\cdot m}-2^{2m-1}.\]
Thus for the equation arranged in \(r^{2}\), the degree for the triangle
\[=\frac{3}{2}\cdot \frac{2}{1}-2^{1}=1,\]
for the pentagon
\[=\frac{5}{2}\cdot \frac{4\cdot 3}{1\cdot 2}-2^{3}=7,\]
for the heptagon
\[=\frac{7}{2}\cdot \frac{6\cdot 5\cdot 4}{1\cdot 2\cdot 3}-2^{5}=38,\]
for the nonagon
\[=\frac{9}{2}\cdot \frac{8\cdot 7\cdot 6\cdot 5}{1\cdot 2\cdot 3\cdot 4}-2^{7}=187,\]
\NFolio{MB1}{429}for the 11-sided polygon
\[=\frac{11}{2}\cdot \frac{10\cdot 9\cdot 8\cdot 7\cdot 6}{1\cdot 2\cdot 3\cdot 4\cdot 5}-2^{9}=874,\]
for the 13-sided polygon
\[=\frac{13}{2}\cdot \frac{12\cdot 11\cdot 10\cdot 9\cdot 8\cdot 7}{1\cdot 2\cdot 3\cdot 4\cdot 5\cdot 6}-2^{11}=3958,\]
and so on. As we see, these numbers grow so fast that the formula for the 13-sided polygon could already fill a rather thick book.

These numbers can also be expressed very simply by recurrence. The expression for \(p\) has two parts, a binomial coefficient and a power of 2. Likewise for the \((2m-1)\)-sided polygon
\[p_{1}=\frac{2m-1}{2}\cdot \frac{2m-2\cdot 2m-3\ldots m+1\cdot m}{1\cdot 2\ldots m-2\cdot m-1}-2^{2m-3}.\]
Eliminating the binomial coefficients from the expressions for \(p\) and \(p_{1}\) in one case and the powers of 2 in the other, we get the two recurrences
\[\begin{gathered}mp-2(2m+1)p_{1}=2^{2m-2},\\ p-4p_{1}=\frac{2m-1\cdot 2m-2\ldots m+1}{1\cdot 2\ldots m-1}.\end{gathered}\]
So
\[\begin{gathered}7=\frac{1}{2}(10\cdot 1+4)=4\cdot 1+3,\\ 38=\frac{1}{3}(14\cdot 7+4^{2})=4\cdot 7+\frac{5\cdot 4}{1\cdot 2},\\ 187=\frac{1}{4}(18\cdot 38+4^{3})=4\cdot 38+\frac{7\cdot 6\cdot 5}{1\cdot 2\cdot 3},\\ 874=\frac{1}{5}(22\cdot 187+4^{4})=4\cdot 187+\frac{9\cdot 8\cdot 7\cdot 6}{1\cdot 2\cdot 3\cdot 4},\end{gathered}\]
and so on. It follows further that \(p:p_{1}>4:1\), that is, each succeeding number is greater than four times the one before. Indeed, the exponents of the ratio \(p:p_{1}\) are, in order,
\[\begin{gathered}\frac{7}{1}=7,\quad\frac{38}{7}=5\frac{3}{7},\\ \frac{187}{38}=4\frac{35}{38},\quad\frac{874}{187}=4\frac{126}{187},\quad\frac{3958}{874}=4\frac{231}{437},\end{gathered}\]
etc. We can also show that the farther we go in the sequence, the smaller the amounts by which these exponents exceed 4, and that they fall below any bound we can assign.

\NFolio{MB1}{430}Now as for the degree of the equation for an even polygon, it is clear first of all that the equations for the \(2m\)-sided polygon of either class must have the same degree, since either equation turns into the other simply by changing the sign of any one of the elements. We can also show that both equations for the \(2m\)-sided polygon have the same degree as the equation for the next smaller odd polygon, with \((2m-1)\) sides.

To illustrate this theorem first with the equation for the quadrilateral, put equation IV) in a form already rational in the sine of the last arc \(\delta\). It is
\[\begin{gathered}0=[\sin(\alpha+\beta+\gamma)-\sin\delta][\sin(-\alpha+\beta+\gamma)+\sin\delta]\\ \times[\sin(\alpha-\beta+\gamma)+\sin\delta][\sin(\alpha+\beta-\gamma)+\sin\delta].\end{gathered}\]
As before, we want to find the terms of lowest and highest dimension in the rational equation relating \(a\), \(b\), \(c\), \(d\) to be derived from this one. In either case we need only substitute \(d\) for \(\sin\delta\). But just as for the triangle, we must expand the remaining sines \(\sin(\pm\alpha\pm\ldots)\) in ascending powers of \(a\), \(b\), \(c\) in one case and descending powers of those quantities in the other, keeping only the leading terms from each expansion. So if we substitute the values found for those terms in the triangle, the term of lowest dimension in the equation for the quadrilateral
\[=(a+b+c-d)(-a+b+c+d)(a-b+c+d)(a+b-c+d)\]
and the term of highest dimension
\[=(-4abc-d)\left(\frac{bc}{a}+d\right)\left(\frac{ac}{b}+d\right)\left(\frac{ab}{c}+d\right).\]
If, as required, we drop the simple \(d\) in the first factor in comparison with the product \(abc\), it reduces to
\[-4(bc+ad)(ac+bd)(ab+cd).\]
Since the latter term is only two dimensions higher than the former and the equations for even and odd polygons alike can contain only even powers of \(r\), the equation for the quadrilateral is given by adding the latter term to the former multiplied by \(r^{2}\), and setting the sum equal to 0. This agrees exactly with what we already found by another route.

If we apply the same procedure to equation VI) for a hexagon of the first class, the product of 32 factors set \NFolio{MB1}{431}equal to 0 in it becomes a product of 16 factors of the form
\[\sin(\pm\alpha\pm\beta\pm\ldots\pm\varepsilon)\pm\sin\zeta\]
when we express it rationally in the sine of the last arc \(\zeta\) and for that purpose multiply the sines and cosines in pairs. Here \(\sin\zeta\) takes the sign \(+\) or \(-\) according as the number of positive arcs in
\[\sin(\pm\alpha\pm\ldots)\]
is even or odd, and I always take the number of positive arcs to exceed the number of negative arcs. Thus we get the same product if, in the rationalized equation V) for the pentagon, we add \(\sin\zeta\) with \(+\) or \(-\) to each of the 16 sine factors according to the rule just given, so that equation VI) can also be written in the form
\[\begin{gathered}{}[\sin(\alpha+\beta+\ldots+\varepsilon)-\sin\zeta]\Sigma[\sin(-\alpha+\beta+\ldots)+\sin\zeta]\\ \times\Sigma[\sin(-\alpha-\beta+\gamma+\ldots)-\sin\zeta]=0.\end{gathered}\]
For it is easy to see that the two factors of the form
\[\cos\frac{1}{2}(\pm\alpha\pm\ldots\pm\zeta)\text{ and }\sin\frac{1}{2}(\pm\alpha\pm\ldots\pm\zeta),\]
into which each of these 16 factors can be split, must occur among the 32 factors of VI), and that no two of the 32 factors we get by splitting them up are equal.

We now use equation VI) in its present form to find the degree of the equation for the hexagon, just as we used equation V) before. Clearly adding \(\sin\zeta\), for which we must now put \(f\), does not change the dimension of the first term in the expansion of
\[\sin(\pm\alpha\pm\ldots)\]
in either ascending or descending powers of \(a\), \(b\), \(c\), \(\ldots\). If in either case this first term of \(\sin(\pm\alpha\pm\ldots)\) is only of the first dimension, we must add \(\pm f\), since it has the same dimension. But if the term is of higher dimension, \(f\) drops out in comparison with it. Consequently the lowest and highest dimensions in the expansion of the whole product for the hexagon must equal the lowest and highest dimensions of the expression that comes from expanding the product for the pentagon. Hence in the equation for the hexagon \(r^{2}\) reaches the same degree as in the equation for the pentagon.

\NFolio{MB1}{432}Of the two extreme terms in the equation for the hexagon of the first class, we find one in this way to be
\[\Sigma(-a+b+c+d+e+f)\Sigma(-a-b+c+d+e-f)r^{14},\]
where the first \(\Sigma\) comprises 6 factors. The number of factors in the second \(\Sigma\), where three elements are taken as negative, always including one and the same element, here \(f\),
\[=\frac{5\cdot 4}{1\cdot 2}=\frac{1}{2}\cdot \frac{6\cdot 5\cdot 4}{1\cdot 2\cdot 3}=10.\]
The other extreme term is
\[\begin{gathered}16abcde\sum\left(-\frac{4bcde}{a}\right)\sum\left(\frac{cde}{ab}-f\right)\\ =16abcde(-4^{5}a^{3}b^{3}\ldots e^{3})\sum\left(\frac{cde-abf}{ab}\right)\\ =-2^{14}(cde-abf)(bde-acf)(bce-adf)(bcd-aef)(ade-bcf)\\ \times(ace-bdf)(acd-bef)(abe-cdf)(abd-cef)(abc-def),\end{gathered}\]
where \(f\) always occurs in the negative part of each factor, just as \(f\) was always to be taken as negative in the second \(\Sigma\) of the first term. But we soon see that neither term changes if we subject any other of the 6 elements to this condition in place of \(f\), so that both terms are symmetric in all 6 elements, as they must be.

The equation for the hexagon of the first class, and consequently also of the second, is therefore of degree seven in \(r^{2}\), just as for the pentagon. Thus provided all the roots are real and distinct from one another, hexagons can be drawn with the 6 given sides in 14 distinct circles. Half of the hexagons belong to one class and half to the other.

In the same way, each of the two equations for the octagon will have the same degree as the equation for the heptagon, namely the 38th, and so on for even polygons with more sides. For just as we derived the trigonometric equation for the hexagon from that for the pentagon simply by adding \(\pm\sin\zeta\) to the individual factors of the pentagon equation, and this addition left the dimensions of the two extreme terms of the equation for the pentagon unchanged, we can draw the same conclusion from any other odd polygon about the next even one.

\ShortRule
\NFolio{MB1}{433}We now come to the last part of our investigation, finding the \Sp{area} of a polygon inscribed in a circle from its given sides. Imagine drawing radii from the center of the circle to every vertex of the polygon. This divides the area of the polygon into as many isosceles triangles with the center of the circle as their common vertex and the sides of the polygon as their bases. Now each leg of these triangles has length \(=r\) and the angles at their vertices \(=2\alpha\), \(2\beta\), \(\ldots\) in order. So the areas of the triangles \(=\frac{1}{2}r^{2}\sin 2\alpha\), \(\frac{1}{2}r^{2}\sin 2\beta\), \(\ldots\), and thus, if \(F\) denotes the area of the polygon,
\[2F=r^{2}(\sin 2\alpha+\sin 2\beta+\ldots).\]
We now have to eliminate the quantities \(r\), \(\alpha\), \(\beta\), \(\ldots\) from this equation, from the equation for the polygon relating \(r\), \(a\), \(b\), \(c\), \(\ldots\), and from the equations \(r\sin\alpha=a\), \(r\sin\beta=b\), etc., to get an equation relating \(F\), \(a\), \(b\), \(c\), \(\ldots\).

Before carrying out these operations, however, we need to be quite clear about what the area of a polygon means. For in most of the polygons we deal with here, two or more, or even all the sides cross between their endpoints. So what are we to understand by the value of the area of the polygon, and does the formula given above, for which we tacitly had in mind an ordinary polygon without such points of intersection, still apply in these cases?

Fix one endpoint of a straight line of varying length at the center of the circle, while its other endpoint traces the perimeter of the polygon. The area thus swept out by the line, counting the parts traced by opposite motions with opposite signs, is the area of the polygon. Thus if \(A\), \(B\), \(C\) are three successive vertices on the perimeter and \(Z\) is the center of the circle, as the moving endpoint of the line goes straight from \(A\) to \(B\) and from \(B\) to \(C\), the line itself sweeps out the triangles \(ZAB\) and \(ZBC\). By the definition just given they are to be combined with the same or different signs according as the center \(Z\) lies inside or outside the angle \(ABC\). If the side \(BC\) passes through \(Z\) itself, then its corresponding triangle \(ZBC=0\).

\NFolio{MB1}{434}The formula above for \(F\) agrees with this. For the signs of the triangle areas \(\frac{1}{2}r^{2}\sin 2\alpha\) and \(\frac{1}{2}r^{2}\sin 2\beta\) depend on the signs of \(\sin 2\alpha\) and \(\sin 2\beta\). The latter are the same when \(2\alpha=\) arc \(AB\) and \(2\beta=BC\) are both greater or both less than \(180^{\circ}\). They differ when one of the arcs \(AB\) and \(BC\) is greater and the other less than \(180^{\circ}\). As we can easily see, this agrees precisely with the position of \(Z\) relative to the angle \(ABC\) just described.

Turning now to the derivation of the equation relating \(F\), \(a\), \(b\), \(\ldots\), we readily see that if the equation relating \(r^{2}\), \(a\), \(b\), \(\ldots\) is of the \(p\)th degree in \(r^{2}\), the first equation must also give \(p\) different values of \(F\), since each polygon inscribed in a different circle will also have a different area. Further, since the area can be taken as negative just as well as positive, the equation will proceed in powers of \(F^{2}\), and so it will be of the \(p\)th degree in \(F^{2}\).

I will at least show that we can reach this equation, and to that end will first show that \(F^{2}\) can always be expressed as a rational function of \(r^{2}\), \(a\), \(b\), \(\ldots\). Let \(a\) increase by \(da\) while \(b\), \(c\), \(\ldots\) stay unchanged, and find the corresponding increment \(dr\) in \(r\). Since \(\alpha+\beta+\gamma+\ldots\) is always a multiple of \(180^{\circ}\), we have
\[d\alpha+d\beta+d\gamma+\ldots=0.\]
Next, from the equations \(r\sin\alpha=a\), \(r\sin\beta=b\), etc., it follows that
\[r\cos\alpha d\alpha+\sin\alpha dr=da,\quad r\cos\beta d\beta+\sin\beta dr=0,\ldots.\]
Divide these equations by \(\cos\alpha\), \(\cos\beta\), \(\cos\gamma\), \(\ldots\) respectively and add them. Because of the first of the following equations, this gives the second:
\[\begin{gathered}d\alpha+d\beta+d\gamma+\ldots=0,\\ (\operatorname{tang}\alpha+\operatorname{tang}\beta+\operatorname{tang}\gamma+\ldots)dr=\frac{da}{\cos\alpha}.\end{gathered}\]
Therefore, since \(\operatorname{tang}\alpha+\operatorname{tang}\beta+\ldots\) is a symmetric function of \(\alpha\), \(\beta\), \(\ldots\), \(\frac{dr}{da}\) is inversely proportional to \(\cos\alpha\), and likewise \(\frac{dr}{db}\), \(\frac{dr}{dc}\), \(\ldots\) to \(\cos\beta\), \(\cos\gamma\), \(\ldots\).

We will now use this theorem, that the partial derivatives of the radius of a circle with respect to the sides of an inscribed polygon are inversely proportional to the distances of the sides from the center (\(=r\cos\alpha\), \(r\cos\beta\), \(\ldots\)), \NFolio{MB1}{435}to eliminate the cosines of \(\alpha\), \(\beta\), \(\ldots\) from the expression for \(F\). Since \(\frac{1}{2}r^{2}\sin 2\alpha=ra\cos\alpha\), etc., we have
\[\begin{gathered}F^{2}=r^{2}(a\cos\alpha+b\cos\beta+\ldots)^{2}\\ =\left(\frac{a}{\cos\alpha}r^{2}\cos\alpha^{2}+\frac{b}{\cos\beta}r^{2}\cos^{2}\beta+\ldots\right)(a\cos\alpha+b\cos\beta+\ldots).\end{gathered}\]
Now \(r^{2}\cos^{2}\alpha=r^{2}-a^{2}\), etc. If we set \(\frac{dr}{da}=a'\), \(\frac{dr}{db}=b'\), etc., the ratios and the resulting expression are therefore
\[\begin{gathered}\frac{1}{a'}:\frac{1}{b'}:\ldots=\cos\alpha:\cos\beta:\ldots:\\ F^{2}=[aa'(r^{2}-a^{2})+bb'(r^{2}-b^{2})+\ldots]\left[\frac{a}{a'}+\frac{b}{b'}+\ldots\right].\end{gathered}\]

Let the equation from above, taken as known, relating \(r^{2}\), \(a\), \(b\), \(c\), \(\ldots\) be
\[0=A+Br^{2}+Cr^{4}+\ldots,\]
where \(A\), \(B\), \(C\), \(\ldots\) are known rational functions of \(a\), \(b\), \(c\), \(\ldots\). Differentiating this equation with respect to \(a\) and \(r\) gives
\[0=\frac{dA}{da}+r^{2}\frac{dB}{da}+r^{4}\frac{dC}{da}+\ldots+2Bra'+4Cr^{3}a'+\ldots\]
and from this
\[ra'=-\frac{\frac{dA}{da}+r^{2}\frac{dB}{da}+r^{4}\frac{dC}{da}+\ldots}{2B+4Cr^{2}+\ldots}.\]
Likewise \(rb'\), \(rc'\), \(\ldots\) equal known rational functions of \(r^{2}\), \(a\), \(b\), \(c\), \(\ldots\). Substitute these functions in the last expression we found for \(F^{2}\), and we get \(F^{2}\) expressed as a rational function of \(r^{2}\), \(a\), \(b\), \(c\), \(\ldots\), as required.

Write this last equation for \(F^{2}\) as
\[F^{2}=\varphi(r^{2},a,b,\ldots).\]
It now remains to eliminate \(r^{2}\) from this equation and
\[0=A+Br^{2}+\ldots.\]
This is a very lengthy task, but it presents no further difficulty. For let the \(p\) values that satisfy the equation
\[0=A+Br^{2}+\ldots+Pr^{2p}\]
\NFolio{MB1}{436}when substituted for \(r^{2}\) be \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\), \(\mathfrak{p}\). Then \(\frac{A}{P}\), \(\frac{B}{P}\), \(\ldots\) are known rational symmetric functions of \(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\), \(\mathfrak{p}\), and any other rational symmetric function of \(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\), \(\mathfrak{p}\) can be expressed rationally in the familiar way in terms of \(\frac{A}{P}\), \(\frac{B}{P}\), \(\ldots\). Now the squares of the areas of the polygons belonging to these \(p\) different values of \(r^{2}\) are
\[\varphi(\mathfrak{a},a,b,c,\ldots),\quad\varphi(\mathfrak{b},a,b,c,\ldots),\quad\varphi(\mathfrak{c},a,b,c,\ldots),\ldots\]
and therefore the equation that comprises them all is
\[\{F^{2}-\varphi(\mathfrak{a},a,b,c,\ldots)\}\{F^{2}-\varphi(\mathfrak{b},a,b,c,\ldots)\}\ldots=0.\]
On expanding this equation, we find that it goes up to the \(p\)th degree in \(F^{2}\), and clearly can contain only symmetric functions of \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\), which we can also express in terms of \(\frac{A}{P}\), \(\frac{B}{P}\), \(\ldots\) as noted above. Do that, and finally replace \(A\), \(B\), \(\ldots\), \(P\) by their values expressed in \(a\), \(b\), \(\ldots\). This gives the rational equation we were seeking for the area, which is of the \(p\)th degree in \(F^{2}\) and contains only \(a\), \(b\), \(c\), \(\ldots\) in its coefficients.

Finally, let us apply this method to the triangle, though for both the triangle and the quadrilateral in a circle we can find the equation relating sides and area by much shorter routes. For the triangle we have
\[0=A+Br^{2},\]
where
\[\begin{gathered}A=-4a^{2}b^{2}c^{2},\\ B=2(b^{2}c^{2}+c^{2}a^{2}+a^{2}b^{2})-a^{4}-b^{4}-c^{4}=4b^{2}c^{2}-(b^{2}+c^{2}-a^{2})^{2},\end{gathered}\]
and hence
\[\frac{dA}{da}=-8ab^{2}c^{2},\quad\frac{dB}{da}=4a(b^{2}+c^{2}-a^{2})\]
and
\[\begin{gathered}2Bra'=-\frac{dA}{da}-r^{2}\frac{dB}{da}=\frac{1}{B}\left(A\frac{dB}{da}-B\frac{dA}{da}\right)\\ =\frac{8ab^{2}c^{2}}{B}(c^{2}+a^{2}-b^{2})(a^{2}+b^{2}-c^{2}).\end{gathered}\]
This last result can also be written as
\[\frac{a}{a'}=Qa^{2}(b^{2}+c^{2}-a^{2}),\]
\NFolio{MB1}{437}where \(Q\) is a symmetric function of \(a\), \(b\), \(c\). In the same way
\[\frac{b}{b'}=Qb^{2}(c^{2}+a^{2}-b^{2}),\quad\frac{c}{c'}=Qc^{2}(a^{2}+b^{2}-c^{2})\]
and consequently
\[\frac{a}{a'}+\frac{b}{b'}+\frac{c}{c'}=QB.\]
Next,
\[r^{2}-a^{2}=-\frac{A+a^{2}B}{B}=\frac{a^{2}(b^{2}+c^{2}-a^{2})^{2}}{B}\]
and hence
\[(r^{2}-a^{2})aa'=\frac{a^{2}(b^{2}+c^{2}-a^{2})}{BQ}\]
and likewise
\[(r^{2}-b^{2})bb'=\frac{b^{2}(c^{2}+a^{2}-b^{2})}{BQ},\]
etc. Thus
\[(r^{2}-a^{2})aa'+(r^{2}-b^{2})bb'+(r^{2}-c^{2})cc'=\frac{B}{BQ}=\frac{1}{Q}\]
and finally
\[F^{2}=[(r^{2}-a^{2})aa'+\ldots]\left[\frac{a}{a'}+\ldots\right]=\frac{1}{Q}\cdot QB=B,\]
that is,
\[F=\sqrt{(a+b+c)(-a+b+c)(a-b+c)(a+b-c)}.\]
If \(a\), \(b\), \(c\) denote the whole sides, we take one fourth of this radical.

We can also note that the expression for \(F^{2}\) in terms of \(r^{2}\), \(a\), \(b\), \(c\), \(\ldots\), \(a'\), \(b'\), \(\ldots\) can be given in a somewhat simpler form if we give up its symmetry. For we have
\[\frac{F}{r\cos\alpha}=a+b\frac{\cos\beta}{\cos\alpha}+c\frac{\cos\gamma}{\cos\alpha}+\ldots=a+b\frac{a'}{b'}+c\frac{a'}{c'}+\ldots\]
and hence
\[F^{2}=(r^{2}-a^{2})a'^{2}\left(\frac{a}{a'}+\frac{b}{b'}+\frac{c}{c'}+\ldots\right)^{2}.\]

A few other formulas that may be useful in pursuing these investigations are
\[\frac{dF}{da}=2r\cos\alpha,\quad\frac{dF}{db}=2r\cos\beta,\]
etc., and consequently
\[\frac{dF}{da}\cdot \frac{dr}{da}=\frac{dF}{db}\cdot \frac{dr}{db}=\text{ etc. }=\frac{2r}{\operatorname{tang}\alpha+\operatorname{tang}\beta+\ldots}.\]
\NFolio{MB1}{438}Finally, since \(r\) and \(F\), expressed in \(a\), \(b\), \(c\), \(\ldots\), are homogeneous functions of these quantities, \(r\) of the first and \(F\) of the second dimension, we have
\[\begin{gathered}r=a\frac{dr}{da}+b\frac{dr}{db}+c\frac{dr}{dc}+\ldots,\\ 2F=a\frac{dF}{da}+b\frac{dF}{db}+c\frac{dF}{dc}+\ldots,\end{gathered}\]
as also follows easily from the preceding results.

\selectlanguage{english}\frenchspacing
\UnitStart{5}{No. 5}{5. Can Each of Two Triangular Pyramids Be Both Circumscribed about and Inscribed in the Other? (1828)}
\Source{\emph{Crelle’s Journal}~3 (1828). \emph{Gesammelte Werke}~I (1885), pp.~439--446}
\PaperTitle{\NFolio{MB1}{439}Can Each of Two Triangular Pyramids Be Both Circumscribed about and Inscribed in the Other?}
\Center{[Crelle's Journal, 1828, vol. 3, p. 273--278.]}
\NFolio{MB1}{441}Clearly a triangle inscribed in another cannot also be circumscribed about it. It likewise seems quite impossible to construct two pyramids such that the vertices of each lie on the faces of the other. Indeed, the requirement cannot be met if the vertices of each are to lie on the actual faces of the other, excluding their extensions, for then the inscribed pyramid is always the smaller, the circumscribed one the larger. But the paradox in the requirement disappears for pyramids (though not for triangles) if we lift this restriction and let the vertices of one pyramid lie on the \Sp{extended} faces of the other as well. For if \(A\), \(B\), \(C\), \(D\) are the four vertices of one pyramid and \(F\), \(G\), \(H\), \(I\) the four vertices of the other, we can show that the eight conditions required for this,
\[\begin{array}{rlrl}\text{I)}&A\text{ in }GHI&\text{V)}&F\text{ in }BCD\\ \text{II)}&B\text{ in }HIF&\text{VI)}&G\text{ in }CDA\\ \text{III)}&C\text{ in }IFG&\text{VII)}&H\text{ in }DAB\\ \text{IV)}&D\text{ in }FGH&\text{VIII)}&I\text{ in }ABC\end{array},\]
can certainly hold together and, moreover, \emph{that each of these eight conditions follows from the other seven.}

Let me prove this with my barycentric calculus, which allows us to handle the matter symmetrically and simply, as follows.

\ShortRule
The center of gravity of three points always lies in a plane with them, and any point in a plane can be taken as the center of gravity of any three other points of that plane which do not lie on a \NFolio{MB1}{442}straight line. So to express condition I), that \(A\) is to be a point of the plane \(GHI\), I write
\[\alpha A=aG+a'H+a''I.\]
Here \(a\), \(a'\), \(a''\) are the weights to apply at the points \(G\), \(H\), \(I\) so that \(A\) becomes their center of gravity, and \(\alpha=a+a'+a''\) is the weight that, when applied at \(A\), produces the same effect as the three individual weights at \(G\), \(H\), \(I\).

In the same way, the equations
\[\begin{aligned}\beta B&=bH+b'I+b''F,\\ \gamma C&=cI+c'F+c''G,\\ \delta D&=dF+d'G+d''H\end{aligned}\]
express conditions II), III) and IV). If the points \(F\), \(G\), \(H\), \(I\) are given with their weights or coefficients \(a\), \(a'\), \(a''\), \(b\), \(\ldots\), \(d''\), this makes the points \(A\), \(B\), \(C\), \(D\) known as well. The question is now whether we can choose those coefficients so as to meet conditions V)---VIII) too.

For this, since by V) \(F\) is to be a point of the plane \(BCD\), set
\[\zeta F=f\beta B+f'\gamma C+f''\delta D,\]
where \(f\), \(f'\), \(f''\) are coefficients to be determined. Substituting from the preceding equations the values of \(\beta B\), \(\gamma C\), \(\delta D\) and arranging the terms gives
\[(\zeta-fb''-f'c'-f''d)F=(f'c''+f''d')G+(f''d''+fb)H+(fb'+f'c)I.\]

In general this equation expresses that \(F\) lies in the plane \(GHI\), at least as long as the coefficients of the points \(G\), \(H\), \(I\) are not all 0. For except in that case, the position of \(F\) relative to \(G\), \(H\), \(I\) in the plane of these points is always determined by the ratios of their coefficients. Now \(F\), \(G\), \(H\), \(I\) are to be the four vertices of a pyramid, so they do not lie in a plane. We conclude that
\[f'c''+f''d'=0,\quad f''d''+fb=0,\quad fb'+f'c=0.\]
This gives the ratios of \(f\), \(f'\), \(f''\) and, on eliminating these coefficients, the condition
\[\EqKey{en-eq-1911-1}bcd'=-b'c''d''\tag*{1)}\]
\NFolio{MB1}{443}for \(F\) to lie in \(BCD\). In exactly the same way, conditions VI), VII), VIII) lead to the equations
\[\EqKey{en-eq-1911-2}cda'=-c'd''a''\tag*{2)}\]
\[\EqKey{en-eq-1911-3}dab'=-d'a''b''\tag*{3)}\]
\[\EqKey{en-eq-1911-4}abc'=-a'b''c''.\tag*{4)}\]
But multiplying equation \Go{en-eq-1911-1}{1)} by \Go{en-eq-1911-3}{3)}, or \Go{en-eq-1911-2}{2)} by \Go{en-eq-1911-4}{4)}, gives
\[abcd=a''b''c''d'',\]
from which we see that each of equations \Go{en-eq-1911-1}{1)} \(\ldots\) \Go{en-eq-1911-4}{4)} follows from the other three. So if conditions I), \(\ldots\) IV) and any three of V), \(\ldots\) VIII) are satisfied, the fourth of the latter is satisfied as well. Since interchanging the two pyramids also interchanges conditions I), \(\ldots\) IV) with V), \(\ldots\) VIII), we conclude that if any seven of all eight conditions are satisfied, the eighth holds as well.

\ShortRule
Accordingly, given a pyramid \(ABCD\) (\Go{en-fig-MB1_443.1}{Fig. 1}), we can construct a second pyramid \(FGHI\) both inscribed in and circumscribed about the first in the following way, for example. Pass a plane through vertex \(D\) of the pyramid \(ABCD\) so that it cuts the edges \(BC\), \(CA\), \(AB\) at \(A'\), \(B'\), \(C'\). By IV) let the face \(FGH\) of pyramid \(FGHI\) lie in this plane. Since by V) \(F\) must also lie in the plane \(BCDA'\), \(F\) must be some \NFolio{MB1}{444}point on the straight line \(DA'\). Likewise, by VI) and VII), we may choose \(G\) and \(H\) arbitrarily on \(DB'\) and \(DC'\). Next, by I), II), III), determine \(I\) as the common point of intersection of the three planes \(AGH\), \(BHF\), \(CFG\). This meets conditions I), \(\ldots\) VII). Then, by the theorem proved above, \(I\) must lie in the plane \(ABC\), as required by VIII).

\Figs{\OneFig{MB1_443.1}{1}}
Instead of passing the three planes \(AGH\), \(\ldots\), we can also determine the point \(I\) as follows. Draw \(GH\), which cuts the straight line \(A'B'C'\) at \(F'\). Then \(F'\) is a point in the plane \(ABC\), so \(AF'\) is the intersection of the planes \(AGH\) and \(ABC\) and must contain \(I\). Likewise draw \(HF\), \(FG\), which cut \(A'B'C'\) at \(G'\), \(H'\), and \(I\) must also lie on \(BG'\), \(CH'\). The three straight lines \(AF'\), \(BG'\), \(CH'\) must therefore meet at a point, namely \(I\). This also yields the following theorem of some interest.

\emph{Let \(ABC\), \(FGH\) be two triangles, and \(MN\) a straight line in the plane of each, so that it is the line of intersection of their planes if the triangles lie in different planes. If \(MN\) is cut by the sides \(BC\), \(CA\), \(AB\), \(GH\), \(HF\), \(FG\) at \(A'\), \(B'\), \(C'\), \(F'\), \(G'\), \(H'\) respectively, and \(A'F\), \(B'G\), \(C'H\) meet at a point \(D\), then \(AF'\), \(BG'\), \(CH'\) also meet at a point \(I\).}

Just as this theorem follows from the preceding result, we can conversely derive that property of the pyramids from the theorem itself. But we can prove this theorem independently of what precedes, with another theorem (Baryc. Calcul \Go{en-1.3-s291}{§ 291}) and its converse. That theorem says the following. Suppose the three vertices of a triangle \(FGH\) are joined by straight lines to a fourth point \(D\) in its plane. If any other straight line \(MN\) in that plane is cut at \(F'\), \(G'\), \(H'\) by the sides \(GH\), \(HF\), \(FG\) of the triangle and at \(A'\), \(B'\), \(C'\) by the three straight lines \(DF\), \(DG\), \(DH\), then the product of the three ratios satisfies
\[(G'A':H'A')(H'B':F'B')(F'C':G'C')=1.\]
By the converse we likewise require
\[(B'F':C'F')(C'G':A'G')(A'H':B'H')=1,\]
since \(BC\), \(CA\), \(AB\) cut the line \(MN\) at \(A'\), \(B'\), \(C'\) and \(AF'\), \(BG'\), \(CH'\) are to meet at the point \(I\). But this equation is identical to the preceding one.

\ShortRule
\NFolio{MB1}{445}\Sp{Addition}. Although it is quite impossible to construct two triangles each inscribed in and thus also circumscribed about the other, we cannot assert this impossibility for polygons with more sides without looking at the matter more closely first.

Let \(A\), \(B\), \(C\), \(D\) (\Go{en-fig-MB1_445.2}{Fig. 2}), for example, be the successive vertices of a plane quadrilateral and \(a\), \(b\), \(c\), \(d\) four straight lines drawn through them respectively. They form a quadrilateral circumscribed about \(ABCD\), whose vertices are the intersections of \(a\) with \(b\), of \(b\) with \(c\), etc., or, as I will write them for brevity, \(ab\), \(bc\), \(cd\), \(da\). If this quadrilateral is also to be inscribed, \(ab\) must lie on one of the sides of \(ABCD\), specifically \(CD\), for otherwise some sides of one quadrilateral would coincide with sides of the other. Similarly, \(bc\) must lie on \(DA\), \(cd\) on \(AB\), and \(da\) on \(BC\). So imagine that the lines \(a\), \(b\), \(c\), \(d\) rotate about \(A\), \(B\), \(C\), \(D\) respectively. Let \(a\) move at will, \(b\) so that the point \(ab\) moves along \(CD\), \(c\) so that \(bc\) moves along \(AD\), and \(d\) so that \(cd\) moves along \(AB\). The point \(ad\) will then trace a curve, and if it ever passes through the straight line \(BC\), the quadrilateral formed at that moment by the lines \(a\), \(b\), \(c\), \(d\) will also be inscribed.

\Figs{\OneFig{MB1_445.2}{2}}
To find the curve in question and its possible intersections with \(BC\), first set, since \(D\) lies in a plane with \(A\), \(B\), \(C\),
\[\delta D=\alpha A+\beta B+\gamma C,\]
or, for brevity, writing simply \(A\), \(B\), \(C\), \(-D\) for \(\alpha A\), \(\beta B\), \(\gamma C\), \(\delta D\) here and throughout the rest of the calculation,
\[A+B+C+D=0.\]
Further, denote the points \(ab\), \(bc\), \(cd\), \(da\) by \(F\), \(G\), \(H\), \(I\) and, since \(F\) is to lie on \(CD\), set
\[F=C+xD\]
[or rather
\[fF=\gamma C-x\delta D,\]
where
\[f=\gamma-\delta x\]
\NFolio{MB1}{446}and \(\gamma\), \(-\delta x\) are the weights that, when applied at the points \(C\), \(D\), make \(F\) their center of gravity. Just as the coefficients \(\gamma\) and \(-\delta\) were understood to be included in \(C\) and \(D\) above, so too here the coefficient \(f\) is understood to be included in \(F\). The same applies to the letters \(G\), \(H\), \(I\) below (Baryc. Calcul \Go{en-1.2-s235}{§ 235} ff.)].

Substitute for \(C\) its value from the preceding equation to get
\[F=-A-B-D+xD\]
and
\[F+B=-A+(x-1)D=G,\]
because \(G\) is the point common to \(FB\) and \(AD\). This further gives
\[\begin{gathered}G=-A-(x-1)(A+B+C),\\ G+(x-1)C=-xA-(x-1)B=H,\end{gathered}\]
since \(GC\) and \(AB\) meet at \(H\), then
\[\begin{gathered}H=-xA+(x-1)(A+C+D)=-A+(x-1)(C+D)\\ =-A+(x-1)D+(x-1)(F-xD),\\ H+(x-1)^{2}D=-A+(x-1)F=I;\end{gathered}\]
for the intersection of \(HD\) with \(AF\), and
\[I=B+C+D+(x-1)(C+xD)=B+xC+(1-x+x^{2})D.\]
Thus \(I\) is the center of gravity of the points \(B\), \(C\), \(D\) with weights in the ratios
\[1:x:1-x+x^{2}\]
[or rather
\[\beta:\gamma x:-\delta(1-x+x^{2})].\]

Now let \(F\) (or \(ab\)) move along the straight line \(CD\). Then \(x\) takes every real value in turn, and all the resulting centers of gravity \(I\) (or \(ad\)) lie on a conic (B. C. \Go{en-1.1-s130}{§ 130}). But this conic cannot meet \(BC\), or, equivalently, \(I\) can never lie on a straight line with \(B\) and \(C\), since the expression for \(I\) in terms of \(B\), \(C\), \(D\) can never be reduced to \(B\) and \(C\) alone. For the coefficient of \(D\) cannot satisfy \(1-x+x^{2}=0\) for any real value of \(x\).

So it is likewise impossible for two quadrilaterals each to be both inscribed in and circumscribed about the other. I have not extended the investigation to polygons with more sides.

\selectlanguage{english}\frenchspacing
\UnitStart{6}{No. 6}{6. On Metric Relations in Straightedge Geometry (1829)}
\Source{\emph{Crelle’s Journal}~4 (1829). \emph{Gesammelte Werke}~I (1885), pp.~447--480}
\PaperTitle{\NFolio{MB1}{447}On Metric Relations in Straightedge Geometry.}
\Center{[Crelle's Journal, 1829, vol. 4, p. 101--139.]}
\NFolio{MB1}{449}The geometry of the straight line, or straightedge geometry, a term that the ingenious \Sp{Lambert}\Fn{\Sp{Lambert}'s freie Perspective, 1774, Anmerkungen und Zusätze, p. 162.} seems to have used first, includes all geometrical problems that can be solved with the straightedge alone, without a compass. It is likewise confined to the properties of a figure that arise from the conditions that three or more specified points of the figure lie on a straight line or that three or more specified straight lines meet at a point. These are thus properties that a figure retains unchanged, however its parts change position relative to one another, provided that any three or more points that initially lay on a straight line still lie on a straight line. In my Barycentrischer Calcul I called the relation that holds between the figure thus changed and the original figure the \Sp{relationship of collineation}, and discussed it in chapters 5--8 of the second part.

As long as we are dealing only with plane figures, this relation or relationship is the same as the one that holds between a plane figure and its perspective projection onto another plane. For if three points of the first figure lie on a straight line, their projections always lie on a straight line too, namely the line in which the latter plane is cut by a plane passed through the eye and the first straight line. Conversely, we can show that of two plane figures so related, one can always be regarded as a perspective projection of the other. (Bar. Calc. \Go{en-1.2-s230}{§ 230}, Remark.) Still, I made no use in that work of this view, fruitful as it is in itself, partly because bringing in the auxiliary notion of the eye point \NFolio{MB1}{450}seemed to me too far removed from the subject, and partly because this view is no longer readily applicable to figures in space. So in the place cited I started directly from the relation of figures to one another based on the straight line. I then developed the relevant relations, graphic as well as metric, and sought to determine the general character of the metric relations in particular, their various forms and their dependence on one another.

But I used barycentric calculation in those derivations, which, along with the new expressions I used there, may have kept some readers from looking more closely into my investigations. Since the results may nevertheless be of some value for geometry, I have thought it worth treating these matters anew here by the usual method of coordinates, so as to make them generally accessible. This seemed all the more worthwhile since investigations in straightedge geometry have lately, it seems, been pursued with a kind of fondness, especially by French mathematicians.

Besides using only the ordinary method of coordinates as its basis, this paper differs from what the work mentioned above contains on these subjects in several new observations, especially the metric relations for conics established at the end, which I found only recently. To keep the paper from running too long, I have confined myself to plane figures. The sections cited refer to the Barycentrischer Calcul.

\ShortRule
1. Take two planes, regardless of their positions relative to each other, and let each point in one correspond to a point in the other so that whenever three points of one plane lie on a straight line, the three corresponding points in the other also lie on a straight line. Consequently, if a straight line is drawn in one plane, the points in the other that correspond to the points of this line also form a straight line. In other words, each straight line in one plane corresponds to a straight line in the other (and thus each curved line in one corresponds to a curved line, never a straight one, in the other).

\NFolio{MB1}{451}2. To express this correspondence between the points of the two planes analytically, draw in each plane two coordinate axes meeting at an arbitrary angle. Call the coordinates of any point of one plane \(x\), \(y\) and those of the corresponding point of the other \(t\), \(u\). Accordingly both \(t\) and \(u\) must be functions of \(x\) and \(y\),
\[t=F(x,y),\quad u=G(x,y).\]
To find the forms of these functions, suppose any straight line has been drawn in the plane of \(t\), \(u\), and its equation is
\[\alpha t+\beta u+\gamma=0.\]
The equation for the corresponding line in the plane of \(x\), \(y\) is then
\[\EqKey{en-eq-1933-1}\alpha F(x,y)+\beta G(x,y)+\gamma=0.\tag*{1)}\]
Since this line must also be straight, equation \Go{en-eq-1933-1}{1)}, which is linear in \(\alpha\), \(\beta\), \(\gamma\), must also be linear in \(x\) and \(y\). But the most general form of such an equation is
\[\EqKey{en-eq-1933-2}\alpha(ax+by+c)+\beta(fx+gy+h)+\gamma(x+my+n)=0,\tag*{2)}\]
where the coefficient of \(x\) in the last term is left unwritten, since we can imagine dividing all the other coefficients \(a\), \(b\), \(\ldots\), \(n\) by it. From the identity of equations \Go{en-eq-1933-1}{1)} and \Go{en-eq-1933-2}{2)} for all values we may give the constants \(\alpha\), \(\beta\), \(\gamma\), it follows that
\[\EqKey{en-eq-1933-3}F(x,y)=t=\frac{ax+by+c}{x+my+n},\quad G(x,y)=u=\frac{fx+gy+h}{x+my+n}.\tag*{3)}\]
This completely determines the forms of the functions that \(t\) and \(u\) must be of \(x\), \(y\).

3. If, conversely, we express \(x\) and \(y\) in terms of \(t\), \(u\) by equations \Go{en-eq-1933-3}{3)}, we get expressions of the same form as before, namely fractions whose numerators and denominators are linear functions of \(t\) and \(u\) and whose denominators are also equal. We conclude that if every straight line in the plane of \(t\), \(u\) corresponds to a straight line in the plane of \(x\), \(y\), then conversely every straight line of the latter plane has a straight line in the former as its counterpart.

Likewise, the form of equations \Go{en-eq-1933-3}{3)} plainly does not change if we substitute expressions of the form \(\delta x+\varepsilon y+\zeta\) or \(\lambda t+\mu u+\nu\) in place of \(x\) and \(y\), or \(t\) and \(u\). That is, we can choose \NFolio{MB1}{452}any other lines as axes in place of the original coordinate axes, as also follows from the nature of the matter.

Equation \Go{en-eq-1933-3}{3)} further shows that a point in one plane lying at a finite distance from the origin may correspond to a point at infinity in the other, and that a point at infinity in one plane in general corresponds to a point at a finite distance in the other. In fact, all points at infinity of the plane \(t\), \(u\) are represented in the plane of \(x\), \(y\) by the points of the straight line whose equation is
\[x+my+n=0.\]
Likewise there is a certain straight line in the plane of \(t\), \(u\) such that each point in the plane of \(x\), \(y\) corresponding to a point of that line lies at infinity. In perspective projection this straight line is the one where a plane passed through the eye parallel to the plane to be drawn cuts the picture plane.

Thus the lines corresponding to two or more mutually parallel lines meet at a point and are no longer parallel to one another. Each system of parallel lines in one plane therefore has a point in the other plane, namely the intersection of the straight lines corresponding to the parallels of that system. All these points, however, lie on the same straight line, namely the one whose points correspond to the points at infinity of the first plane.

4. In the two equations \Go{en-eq-1933-3}{3)} there are eight mutually independent constants \(a\), \(b\), \(c\), \(f\), \(g\), \(h\), \(m\), \(n\). We can determine them if we know the coordinates of four points in one plane and those of the four corresponding points in the other. Substitute these coordinates in turn for \(x\), \(y\), \(t\), \(u\) in equations \Go{en-eq-1933-3}{3)}. We get 4 pairs of equations from which we can derive expressions for the 8 constants in terms of the coordinates of the four pairs of corresponding points. Now for any fifth point of one plane given by its coordinates, we can also find the coordinates of the corresponding point in the other. For the 8 constants to be determined in this way, there is just one more point to note. No three of the initial four points of one plane, and hence no three of their four counterparts in the other, may lie on a straight line.

\NFolio{MB1}{453}So to put the points of two planes into the linear relation we are now discussing, take any 4 points \(A\), \(B\), \(C\), \(D\) in one plane and any 4 points \(A'\), \(B'\), \(C'\), \(D'\) in the other, with no three of either set on a straight line, and make them correspond, \(A'\) to \(A\), \(\ldots\), \(D'\) to \(D\). This completely determines for any fifth point \(E\) in one plane the position of the corresponding fifth point \(E'\) in the other. It follows, finally, that for any four points and their counterparts, where no three of either set of four lie on a straight line, no metric relation of the kind at issue can yet hold. Such a relation can hold once we add a fifth or further pairs of corresponding points.

5. To develop these relations, let us start with the special case where the points under consideration in one plane, and hence their counterparts in the other, lie on straight lines. Let \(X\), \(X'\), \(X''\), \(\ldots\) be the points in the plane of \(x\), \(y\), and \(T\), \(T'\), \(T''\), \(\ldots\) the corresponding points in the other plane of \(t\), \(u\). Since the coordinate axes in each plane can be placed at will, draw the \(x\)-axis through the points \(X\), \(X'\), \(\ldots\) and the \(t\)-axis through the points \(T\), \(T'\), \(\ldots\). If the abscissas of \(X\), \(X'\), \(\ldots\) are then \(x\), \(x'\), \(\ldots\) and those of \(T\), \(T'\), \(\ldots\) are \(t\), \(t'\), \(\ldots\) respectively, the ordinates (\(y\) and \(u\)) of both sets of points are zero, so we have the equations
\[t=\frac{ax+c}{x+n},\quad t'=\frac{ax'+c}{x'+n},\quad t''=\frac{ax''+c}{x''+n},\]
etc. Since each of these contains only three of the eight constants above, we can combine any four such equations to get an equation involving only the abscissas of four pairs of corresponding points. Further, choosing different origins on the \(x\) and \(t\) axes clearly leaves the form of those equations between \(t\) and \(x\) unchanged and alters only the values of the constants \(a\), \(c\), \(n\) in them. So the equation that results from eliminating these constants will also be independent of the origins of the abscissas and will contain only quantities that determine the relative positions of the points \(X\), \(X'\), \(\ldots\) and \(T\), \(T'\), \(\ldots\) themselves.

\NFolio{MB1}{454}Thus if the points under consideration in one plane, and so their counterparts in the other, lie on straight lines, a metric relation will hold between any four in the one plane and their counterparts in the other. To derive it, we can eliminate \(a\), \(c\), \(n\) as follows. First we have
\[t'-t=\frac{(an-c)(x'-x)}{(x+n)(x'+n)},\quad t''-t'=\frac{(an-c)(x''-x')}{(x'+n)(x''+n)}\]
and so
\[\frac{t'-t}{t''-t'}=\frac{x''+n}{x+n}\cdot \frac{x'-x}{x''-x'}\]
and likewise
\[\frac{t'''-t}{t''-t'''}=\frac{x''+n}{x+n}\cdot \frac{x'''-x}{x''-x'''}.\]
Hence
\[\frac{t'-t}{t''-t'}:\frac{t'''-t}{t''-t'''}=\frac{x'-x}{x''-x'}:\frac{x'''-x}{x''-x'''}.\]

Now let \(M\) be the origin on the \(t\)-axis. Then \(t=MT\), \(t'=MT'\), \(t''=MT''\), etc. Any two of these segments, such as \(MT\) and \(MT'\), have the same or opposite signs according as the points \(T\) and \(T'\) lie on the same or different sides of \(M\). This gives \(t'-t=TT'\), \(t''-t'=T'T''\), etc. Again, any two of these, such as \(TT'\) and \(T'T''\), must be taken with the same or different signs according as the directions on the \(t\)-axis indicated by the order of the letters, from \(T\) to \(T'\) and from \(T'\) to \(T''\), are the same or opposite. In the same way \(x'-x=XX'\), etc., on the \(x\)-axis, and the proportion we found takes the form
\[\frac{TT'}{T'T''}:\frac{TT'''}{T'''T''}=\frac{XX'}{X'X''}:\frac{XX'''}{X'''X''}.\]

6. Thus for three points \(A\), \(B\), \(C\) of one plane lying on a straight line, so long as no other pairs of corresponding points have been chosen, their counterparts \(A'\), \(B'\), \(C'\) in the other plane may be chosen at will, provided they also lie on a straight line. For every fourth point \(D\) on the straight line \(ABC\), the corresponding point \(D'\) on the straight line \(A'B'C'\) is then determined by the proportion
\[\frac{AB}{BC}:\frac{AD}{DC}=\frac{A'B'}{B'C'}:\frac{A'D'}{D'C'},\]
\NFolio{MB1}{455}where we have merely replaced the previous \(T\), \(T'\), \(X\), \(X'\) with \(A\), \(B\), \(\ldots\), \(A'\), \(B'\), \(\ldots\).

As follows from the above, the first term \(\frac{AB}{BC}\) is positive or negative according as \(B\) lies between or outside \(A\) and \(C\), and expresses the ratio in which the line \(AC\) is divided at the point \(B\). The same applies to the other terms of the proportion.

The ratio \(\frac{AB}{BC}:\frac{AD}{DC}\) is therefore just the ratio between the ratios in which the straight line \(AC\) is divided, once at \(B\) and once at \(D\). I have called such a ratio formed from four points on a straight line a \Sp{cross-ratio} (\Go{en-1.2-s182}{§ 182}).

Since, as we will see, \Sp{all} metric relations in straightedge geometry are made up of cross-ratios or can at least be reduced to them, I was led to introduce a shorter notation. I expressed a cross-ratio simply by writing the four points in the stated order, the first and second endpoints of the divided line and then the first and second points of division, separating them with commas and enclosing them in parentheses (\Go{en-1.2-s183}{§ 183}). Accordingly, I wrote the preceding cross-ratio as \((A,\penalty300  C,\penalty300  B,\penalty300  D)\).

The simplest example of a cross-ratio is the familiar harmonic division. A line \(AB\) is divided harmonically at \(C\) and \(D\) if it is divided at \(C\) and \(D\) in equal ratios whose exponents have opposite signs. Thus one of the two points \(C\) and \(D\) lies between \(A\) and \(B\), and the other outside them. In symbols, this means
\[AC:CB=-(AD:DB),\]
that is,
\[\frac{AC}{CB}:\frac{AD}{DB}=-1,\]
or, in the shorter notation,
\[(A, B, C, D)=-1.\]

7. We can now state briefly the result of No. 5. \emph{Every cross-ratio of four points on a straight line in one plane equals the cross-ratio formed from the corresponding} \NFolio{MB1}{456}\emph{points of the other plane.} Thus if \(A\), \(B\), \(\ldots\), \(A'\), \(B'\), \(\ldots\) have the same meanings as in No. 6, we have
\[(A, B, C, D)=(A', B', C', D').\]
As we noted there, this lets us find the eighth point when 7 of the 8 points are given. In exactly the same way we must also have
\[(A, C, B, D)=(A', C', B', D'), \quad (B, A, C, D)=(B', A', C', D'),\]
etc., however the letters are interchanged in the two equal cross-ratios, provided they are interchanged in the same way in both. But since this can give no new determinations of the eighth point, the cross-ratios \((A,\penalty300  B,\penalty300  C,\penalty300  D)\), \((B,\penalty300  A,\penalty300  C,\penalty300  D)\), etc., however else we may permute the four elements \(A\), \(..\), \(D\), must all be functions of \((A,\penalty300  B,\penalty300  C,\penalty300  D)\), and so must depend on one another as well. And indeed it is easy to find that when we set \((A,\penalty300  B,\penalty300  C,\penalty300  D)=a\), we have
\[(B, A, C, D)=\frac{1}{a} \tag*{I)}\]
\[(A, C, B, D)=1-a \tag*{II)}\]
\[(A, B, D, C)=\frac{1}{a}, \tag*{III)}\]
from which we can calculate all the remaining permutations. For from any of the 24 permutations of 4 elements we can proceed step by step to any other by interchanging as needed the first two, the middle two, or the last two elements. Interchanging the first two, I), or the last two, III), gives the reciprocal of the preceding value, while interchanging the middle two, II), gives the complement of the preceding value to one. In this way we see that each of the 24 cross-ratios that can be formed from the four points takes one of the 6 values
\[\text{1)}\quad a, \quad \text{2)}\quad \frac{1}{a}, \quad \text{3)}\quad \frac{a-1}{a}, \quad \text{4)}\quad \frac{a}{a-1}, \quad \text{5)}\quad \frac{1}{1-a}, \quad \text{6)}\quad 1-a\]
(\Go{en-1.2-s184}{§ 184}).

NB. If we set these 6 values in their order \(=a\), \(b\), \(c\), \(d\), \(e\), \(f\), then
\[ab=cd=ef=1 \quad\text{ and }\quad b+c=d+e=f+a=1.\]
\NFolio{MB1}{457}Thus an infinite sequence whose first term \(=a\), with the product of each odd-numbered term and the following even-numbered term equal to 1, and the sum of each even-numbered term and the following odd-numbered term \(=1\), would simply repeat those 6 values \(a\), \(\frac{1}{a}\), \(\ldots\), \(1-a\) over and over.

8. Suppose the points \(A\), \(B\), \(C\), \(D\) of a straight line \(a\) are given, and of the corresponding points \(A'\), \(B'\), \(\ldots\) on the corresponding straight line \(a'\) we are given the three points \(A'\), \(B'\), \(C'\). We can find the fourth point \(D'\) by the following simple construction.

Place the lines \(a\) and \(a'\) (\Go{en-fig-MB1_457.1}{Fig. 1}) at any angle to one another so that the points \(A\) and \(A'\) coincide. Then draw \(BB'\) and \(CC'\), which meet at \(O\). The intersection of \(OD\) with \(a'\) is the point \(D'\) we are looking for.

\Figs{\OneFig{MB1_457.1}{1}}
To prove the construction correct, we need only show that
\[(A', B', C', D')=(A, B, C, D).\]
To this end imagine a figure drawn corresponding to the one we just constructed. Let the points in it corresponding to \(A\), \(B\), \(\ldots\), \(B'\), \(\ldots\), \(O\) be \(\alpha\), \(\beta\), \(\ldots\), \(\beta'\), \(\ldots\), \(o\). Thus
\[(\alpha, \beta, \gamma, \delta)=(A, B, C, D), \quad (\alpha, \beta', \gamma', \delta')=(A, B', C', D').\]
If we now take the point \(o\) at infinity, which can always be done (No. 3), \(\beta\beta'\), \(\gamma\gamma'\), \(\delta\delta'\) are parallel to one another and we have the proportions
\[\alpha\gamma:\gamma\beta=\alpha\gamma':\gamma'\beta', \quad \alpha\delta:\delta\beta=\alpha\delta':\delta'\beta'.\]
Hence
\[(\alpha, \beta, \gamma, \delta)=(\alpha, \beta', \gamma', \delta')\]
and so also
\[(A, B, C, D)=(A, B', C', D').\]

\NFolio{MB1}{458}9. Now suppose that besides the four points \(A\), \(..\), \(D\) on the straight line \(AB\), several others \(E\), \(F\), \(G\), \(\ldots\) are given. Call their counterparts on the straight line \(A'B'\) by the names \(E'\), \(F'\), \(G'\), \(\ldots\). Once \(A'\), \(B'\), \(C'\) had been arbitrarily chosen, the point \(D'\) was determined by the equality of cross-ratios
\[(A, B, C, D)=(A', B', C', D')=d\]
(No. 6). In the same way, we can find the remaining points \(E'\), \(F'\), \(G'\), \(\ldots\) from the equations
\[\begin{aligned} (A, B, C, E)&=(A', B', C', E')=e, \\ (A, B, C, F)&=(A', B', C', F')=f, \end{aligned}\]
and so on. When the construction has been carried out, any two other cross-ratios between corresponding points, for example
\[(B, C, E, F) \text{ and } (B', C', E', F'),\]
will also be equal to each other, each equal to \(x\). Now since the first three points can be chosen at will, we need only know the exponents \(d\), \(e\), \(f\), \(\ldots\) to construct the system of points \(A'\), \(B'\), \(\ldots\), \(E'\), \(F'\), \(\ldots\). The construction then gives the value of \(x\) itself, so \(x\) must be a function of \(d\), \(e\), \(f\), \(\ldots\). Thus if we have a system of \(m\) points \(A\), \(B\), \(C\), \(D\), \(\ldots\) on a straight line, every other cross-ratio \(x\) of the system is a function of the \(m-3\) cross-ratios \(d\), \(e\), \(f\), \(\ldots\) formed by the first three points \(A\), \(B\), \(C\) with each of the remaining \(m-3\). So imagine that all possible cross-ratios of the \(m\) points are expressed as functions of these \(m-3\) quantities \(d\), \(e\), \(f\), \(\ldots\). Given any \(m-3\) mutually independent cross-ratios, we can then find from them the values of \(d\), \(e\), \(f\), \(\ldots\) and hence the value of any other cross-ratio. Thus:

\emph{From any \(m-3\) mutually independent cross-ratios of a system of \(m\) points on a straight line we can find every other cross-ratio of the system.} (\Go{en-1.2-s187}{§ 187})

Thus if the two cross-ratios
\[(A, B, C, D)=p \text{ and } (B, C, D, E)=q\]
for the five points \(A\), \(\ldots\), \(E\) are given, we can find any third as a function of \(p\) and \(q\), for example
\[(A, E, B, D)=(1-p)(1-q).\]

\NFolio{MB1}{459}10. The relation between two systems of points on straight lines expressed by the equality of the cross-ratios can be presented in another remarkable way. We have
\[d=(A, B, C, D)=\frac{AC}{CB}:\frac{AD}{DB}\]
and therefore
\[AD\cdot CB\cdot d=AC\cdot DB\]
or
\[AD(AB-AC)d=AC(AB-AD)\]
and, dividing by \(AB\cdot AC\cdot AD\),
\[\frac{1-d}{AB}+\frac{d}{AC}=\frac{1}{AD}.\]
If we now set \(1-d:d=\beta:\gamma\), we get
\[\frac{\beta}{AB}+\frac{\gamma}{AC}=\frac{\beta+\gamma}{AD}. \tag*{\emph{a})}\]
Conversely, from this follows the equation
\[(A, B, C, D)=d=\frac{\gamma}{\beta+\gamma}\]
and from that the further equation
\[(A', B', C', D')=\frac{\gamma}{\beta+\gamma}.\]
So if relation \emph{a}) holds between the segments \(AB\), \(AC\), \(AD\), then the corresponding segments \(A'B'\), etc., must satisfy
\[\frac{\beta}{A'B'}+\frac{\gamma}{A'C'}=\frac{\beta+\gamma}{A'D'}. \tag*{\emph{a}\('\))}\]
That is, if \(AD\) is the harmonic mean of \(AB\) and \(AC\) for the coefficients \(\beta\) and \(\gamma\), then \(A'D'\) is also the harmonic mean of \(A'B'\) and \(A'C'\) for the same coefficients.

\Sp{Poncelet} shows in his Mémoire sur les centres de moyennes harmoniques in vol. 3 of Crelle's Journal, p. 240, that this relation can be extended to any greater number of pairs of corresponding points on straight lines. Thus if
\[\frac{\beta}{AB}+\frac{\gamma}{AC}+\frac{\delta}{AD}+\ldots=\frac{\beta+\gamma+\delta+\ldots}{AM}\]
holds, the same equation still holds when we replace \(A\), \(B\), \(\ldots\), \(M\) by the corresponding points \(A'\), \(B'\), \(\ldots\), \(M'\).

To prove this extension of the preceding theorem by means of cross-ratios, start from the \NFolio{MB1}{460}assumed equation. It gives
\[\beta\left(\frac{1}{AB}-\frac{1}{AM}\right)+\gamma\left(\frac{1}{AC}-\frac{1}{AM}\right)+\delta\left(\frac{1}{AD}-\frac{1}{AM}\right)+\ldots=0,\]
that is,
\[\beta\frac{BM}{AB\cdot AM}+\gamma\frac{CM}{AC\cdot AM}+\delta\frac{DM}{AD\cdot AM}+\ldots=0\]
and hence also
\[\beta\frac{BM}{AB}:\frac{PM}{AP}+\gamma\frac{CM}{AC}:\frac{PM}{AP}+\delta\frac{DM}{AD}:\frac{PM}{AP}+\ldots=0,\]
where \(P\) denotes any point on the straight line \(AB\ldots\). And since
\[\frac{BM}{AB}:\frac{PM}{AP}=\frac{AP}{PM}:\frac{AB}{BM}=(A, M, P, B), \text{ etc.},\]
we get
\[\beta(A, M, P, B)+\gamma(A, M, P, C)+\delta(A, M, P, D)+\ldots=0.\]
Since the cross-ratios stay unchanged from one system to the other, we also have
\[\beta(A', M', P', B')+\gamma(A', M', P', C')+\ldots=0.\]
From this, reversing the steps, we get
\[\frac{\beta}{A'B'}+\frac{\gamma}{A'C'}+\ldots=\frac{\beta+\gamma+\ldots}{A'M'}.\]

11. We now go on to relations between two systems of points where the points of each system no longer lie merely on a straight line, as before, but anywhere in a plane. Let \(A\), \(B\), \(C\), \(D\) (\Go{en-fig-MB1_461.2}{Fig. 2}), then, be any four points of one plane, no three lying on a straight line, and \(A'\), \(B'\), \(C'\), \(D'\) their corresponding points in the other, with no three of these lying on a straight line either. There are no further conditions between the systems beyond these negative ones, and the first four points and the last four can each be chosen entirely at will. But whenever we add a fifth point \(E\) to the first four, the corresponding point \(E'\) in the plane of the last four will also be determined (No. 4).

To find \(E'\) when \(E\) is given, here too we need only apply the principle of equality of cross-ratios. To do so, draw \(BD\), \(BE\), which meet \(AC\) at \(M\), \(P\), and \(AD\), \(AE\), which cut \(BC\) at \(N\), \(Q\). \NFolio{MB1}{461}In the same way, \(M'\), \(P'\), \(N'\), \(Q'\) are determined in the other plane, with \(E'\), and hence \(P'\), \(Q'\), assumed known for the moment. Since \(B\), \(B'\) and \(D\), \(D'\) are two pairs of corresponding points, a point on \(B'D'\) will also correspond to each other point of line \(BD\), and likewise a point on \(A'C'\) to each point of \(AC\). Therefore to the point \(M\), which \(BD\) and \(AC\) have in common, there corresponds the point of intersection \(M'\) of \(B'D'\) and \(A'C'\). Likewise \(N\) and \(N'\), \(P\) and \(P'\), \(Q\) and \(Q'\) are pairs of corresponding points. Now \(A\), \(C\), \(M\), \(P\) and their counterparts \(A'\), \(C'\), \(M'\), \(P'\) lie on straight lines. We must therefore have
\[\frac{AM}{MC}:\frac{AP}{PC}=\frac{A'M'}{M'C'}:\frac{A'P'}{P'C'}, \tag*{I)}\]
from which \(P'\) can be found, since all the other points in the proportion are given. In the same way we find \(Q'\) from the equality of the cross-ratios \((B,\penalty300  C,\penalty300  N,\penalty300  Q)\) and \((B',\penalty300  C',\penalty300  N',\penalty300  Q')\). Finally, this gives \(E'\) as the intersection of \(B'P'\) and \(A'Q'\).

\Figs{\OneFig{MB1_461.2}{2}}
12. Just as for the point \(E'\), for any other point in the first plane we can find the corresponding point in the second by two equations between cross-ratios. It follows necessarily that all metric relations between the two systems come down to the equality of their cross-ratios, and that in the general case, where no three of the points under consideration \NFolio{MB1}{462}lie on a straight line, such a relation can hold between no fewer than five pairs of corresponding points.

We can eliminate the auxiliary points \(M\), \(P\) or \(N\), \(Q\) used to set up such a relation above, along with their counterparts \(M'\), \(P'\), etc., as follows. There is a familiar theorem that if one straight line \(AC\) is cut by another \(BD\) at a point \(M\), the ratio in which it is cut is given by
\[AM:CM=\text{ the ratio of the triangles }ABD:CBD.\]
In the same way, since \(BE\) cuts \(AC\) at \(P\), we have
\[AP:CP=ABE:CBE\]
and likewise in the other figure
\[A'M':C'M'=A'B'D':C'B'D', \quad A'P':C'P'=\text{ etc.}\]
This turns the proportion I) above into
\[\frac{ABD}{CBD}:\frac{ABE}{CBE}=\frac{A'B'D'}{C'B'D'}:\frac{A'B'E'}{C'B'E'}. \tag*{II)}\]
So if \(A\), \(\ldots\), \(E\) are any five points of one plane and \(A'\), \(\ldots\), \(E'\) are their counterparts in the other, proportion II) always holds between the triangles formed by joining them.

Since the five pairs of corresponding points can be taken entirely at will, we can also interchange the letters denoting them in II) at will, provided we do so in the same way in both systems. For example, interchanging \(A\) with \(B\) and \(A'\) with \(B'\) gives
\[\frac{BAD}{CAD}:\frac{BAE}{CAE}=\frac{B'A'D'}{C'A'D'}:\frac{B'A'E'}{C'A'E'},\]
a proportion that also follows directly from the equation between the cross-ratios \((B,\penalty300  C,\penalty300  N,\penalty300  Q)\) and \((B',\penalty300  C',\penalty300  N',\penalty300  Q')\) (No. 11).

13. If we are willing to use more than the smallest possible number (5) of arbitrarily chosen points when stating the ratios that remain constant from one plane to the other, we can give these ratios several further forms that deserve to be mentioned for their symmetry. Let the line \(AB\) (\Go{en-fig-MB1_463.3}{Fig. 3}) be cut by the lines \(CD\) and \(EF\) at the points \(M\) and \(N\). Then, as in No. 12, \NFolio{MB1}{463}\[\begin{aligned} AM:BM&=ACD:BCD, \\ AN:BN&=AEF:BEF. \end{aligned}\]
Thus the ratio
\[(ACD:BCD):(AEF:BEF) \tag*{II*)}\]
equals the cross-ratio
\[(AM:MB):(AN:NB)\]
and consequently has the same value as the ratio formed in the same way from the 6 corresponding points \(A'\), \(\ldots\), \(F'\). Note further that of the four triangles in ratio II*), the first two share the base \(CD\) and the last two the base \(EF\), while the first and third have the same vertex \(A\), and the second and fourth the same vertex \(B\).

\Figs{\OneFig{MB1_463.3}{3}}
We can therefore express this ratio still more briefly by
\[(Aa:Ba):(Ab:Bb)=\frac{Aa}{Ba}\cdot \frac{Bb}{Ab},\]
where \(a\), \(b\) stand for the lines \(CD\), \(EF\), so that \(Aa\) denotes the triangle with \(A\) as vertex and \(a\) as base, and so on.

14. Let \(A\), \(B\), \(C\), \(\ldots\) now be several points, and \(a\), \(b\), \(c\), \(\ldots\) several straight lines of definite length in one plane. As we just saw, the ratio
\[\frac{Aa}{Ba}\cdot \frac{Bb}{Ab}=\alpha\]
is constant from this plane to the other, and the ratios
\[\frac{Ab}{Cb}\cdot \frac{Cc}{Ac}=\beta, \quad \frac{Ac}{Dc}\cdot \frac{Dd}{Ad}=\gamma, \quad \frac{Ad}{Ed}\cdot \frac{Ee}{Ae}=\delta,\]
etc., must be as well. If we form their products \(\alpha\beta\), \(\alpha\beta\gamma\), \(\alpha\beta\gamma\delta\), etc., we get
\[\frac{Aa}{Ba}\cdot \frac{Bb}{Cb}\cdot \frac{Cc}{Ac} \tag*{III)}\]
\[\frac{Aa}{Ba}\cdot \frac{Bb}{Cb}\cdot \frac{Cc}{Dc}\cdot \frac{Dd}{Ad} \tag*{IV)}\]
\NFolio{MB1}{464}\[\frac{Aa}{Ba}\cdot \frac{Bb}{Cb}\cdot \frac{Cc}{Dc}\cdot \frac{Dd}{Ed}\cdot \frac{Ee}{Ae} \tag*{V)}\]
etc., compound ratios that therefore must also be constant from one plane to the other.

But these ratios can be made easier to visualize by bringing in, in place of the lines \(a\), \(b\), \(c\), \(\ldots\), their intersections with the lines joining the points \(A\), \(B\), \(C\), \(\ldots\) to one another. Let the line \(AB\) be cut by \(a\) at the point \(M\), \(BC\) by \(b\) at \(N\), \(CA\) and \(CD\) by \(c\) at \(O\) and \(P\), \(DA\) and \(DE\) by \(d\) at \(Q\) and \(R\), \(EA\) by \(e\) at \(S\), etc. Then by the theorem cited in No. 12 we have
\[\frac{Aa}{Ba}=\frac{AM}{BM}, \quad \frac{Bb}{Cb}=\frac{BN}{CN}, \quad \frac{Cc}{Ac}=\frac{CO}{AO}, \quad \frac{Cc}{Dc}=\frac{CP}{DP}, \quad \frac{Dd}{Ad}=\frac{DQ}{AQ},\]
etc., and the ratios III), IV), V), etc. thus become
\[\frac{AM}{MB}\cdot \frac{BN}{NC}\cdot \frac{CO}{OA} \tag*{III*)}\]
\[\frac{AM}{MB}\cdot \frac{BN}{NC}\cdot \frac{CP}{PD}\cdot \frac{DQ}{QA} \tag*{IV*)}\]
\[\frac{AM}{MB}\cdot \frac{BN}{NC}\cdot \frac{CP}{PD}\cdot \frac{DR}{RE}\cdot \frac{ES}{SA}, \tag*{V*)}\]
and so on\Fn{Here the letters in the denominators of the individual factors have been written in reverse order, \(MB\) in place of the previous \(BM\), etc., to make these formulas agree with those in the Barycentrischer Calcul. This leaves their absolute values unchanged and changes only the signs of III), V), VII), etc.}. Each individual factor, such as \(\frac{AM}{BM}\), expresses the ratio in which the point \(M\), written twice, divides the line joining the other two points \(A\) and \(B\). The three points in each factor thus always lie on a straight line.

Thus ratio III*) is made up of the three ratios in which the three sides \(AB\), \(BC\), \(CA\) of triangle \(ABC\) are divided by the points \(M\), \(N\), \(O\) lying on them respectively. Likewise IV*) is the ratio in which the four sides \(AB\), \(\ldots\), \(DA\) of quadrilateral \(ABCD\) are divided at \(M\), \(N\), \(P\), \(Q\) respectively, and so on. So I have called the ratios III*), IV*), V*), etc., formed in this way, \Sp{triangle, quadrilateral, and pentagon division ratios}, etc., and in general \Sp{polygonal division ratios} (\Go{en-1.2-s215}{§ 215}).

\NFolio{MB1}{465}15. \emph{Every polygonal division ratio is therefore constant from one plane to the other.} That is, let \(A\) and \(A'\), \(B\) and \(B'\), \(\ldots\), \(I\) and \(I'\) be several pairs of corresponding points, so that \(AB\ldots I\) and \(A'B'\ldots I'\) are two corresponding polygons. Let \(M\), \(N\), \(\ldots\), \(X\) also be points chosen at will on the sides \(AB\), \(BC\), \(\ldots\), \(IA\) of the first polygon respectively, and \(M'\), \(N'\), \(\ldots\), \(X'\) their corresponding points, which will therefore lie respectively on the sides \(A'B'\), \(B'C'\), \(\ldots\), \(I'A'\) of the other polygon. Then the product of the ratios \(AM:MB\), \(BN:NC\), \(\ldots\), \(IX:XA\) in which the sides \(AB\), \(BC\), \(\ldots\), \(IA\) of one polygon are divided by the points \(M\), \(N\), \(\ldots\), \(X\) chosen on them has the same value as the product made up of the corresponding ratios \(A'M':M'B'\), \(B'N':N'C'\), \(\ldots\), \(I'X':X'A'\) of the other polygon.

This theorem always holds, wherever the points \(A\), \(B\), \(\ldots\), \(I\), that is, the vertices of the polygon, may lie, even if all of them, and hence also the points of division \(M\), \(N\), \(\ldots\), \(X\), lie on one and the same straight line. It always holds, whatever the number of vertices, even if there are only two, so that the polygon becomes a digon. For let \(A\), \(B\) be the two vertices and hence \(AB\), \(BA\) the two sides, and \(M\), \(N\) their points of division. Then the polygonal division ratio reduces to \((AM:MB)\times(BN:NA)\), which is the same as the cross-ratio \((AM:MB):(AN:NB)\) and is therefore also constant from one plane to the other. A cross-ratio can therefore also be seen as the simplest polygonal division ratio, namely as a digon division ratio.

Here we must therefore take the notion of a polygon in a wholly general sense, as a figure formed by a broken straight line that returns to itself. This return is evident in each of the formulas III*), IV*), V*), etc., from the fact that the vertex of the polygon in the numerator of the first factor also occurs in the denominator of the last, and that in general, of any two adjacent factors, the vertex in the denominator of the preceding factor is the same as the vertex in the numerator of the following one. This return is essential, for leaving out one of the factors would break the closure of the polygon, and the ratio would then no longer stay unchanged from one plane to the other.

\NFolio{MB1}{466}16. Given \(m\) points in one plane, to find their counterparts in another plane we can choose any 4 of the latter at will. We then find each of the remaining \(m-4\) points by making two cross-ratios that determine its position in the first plane equal to their counterparts in the other (No. 11). Thus to construct the whole system in the other plane we need to carry over at most \(2(m-4)\) cross-ratios, and any two other cross-ratios between corresponding points in the two planes will then also be equal. It follows, as in No. 9, that all other cross-ratios in the figures depend on those \(2(m-4)\) cross-ratios. In general, since every polygonal division ratio can be regarded as a function of cross-ratios, and every cross-ratio also as a polygonal division ratio (No. 15), we reach the following conclusion.

\emph{For a system of \(m\) points in a plane, if we are given any \(2m-8\) mutually independent polygonal division ratios among those formed by joining the points to one another by straight lines, we can find every other polygonal division ratio of the figure from them} (\Go{en-1.2-s233}{§ 233}). In other words:

\emph{There is always at least one equation between any \(2m-7\) polygonal division ratios formed by joining \(m\) points in a plane by straight lines.}

Further, this joining by straight lines is by no means confined to the \(\frac{1}{2}m(m-1)\) lines that join the \(m\) points in pairs. For the points of intersection thereby formed in the two planes correspond in turn (No. 11). So the new straight lines drawn through pairs of intersections that had yet to be joined by a straight line are also corresponding lines, and the new cross-ratios and polygonal division ratios they form in the one plane equal those in the other. Thus however far we continue joining the \(m\) points, always joining the resulting intersections anew to one another and to the initial \(m\) points or to points of intersection already present, we can still find all the polygonal division ratios thus formed from any \(2m-8\) of them that are mutually independent.

\NFolio{MB1}{467}17. The theorem we have just reached deserves special attention when \(m\) has its smallest possible value, 4, so that \(2m-8=0\). Thus for a system of four points in a plane, no three lying on a straight line, we can find all the cross-ratios and polygonal division ratios that arise from repeatedly joining these points without being given a single one of them. This remarkable result is already clear from the fact that in constructing a corresponding system we can choose the first four points at will, in this case all the points, and that all polygonal division ratios formed in the same way by joining the points with straight lines in the two systems then have the same value. Thus these ratios, or rather their exponents, depend solely on how the 4 points are joined together in succession and are entirely independent of the relative positions of the initial 4 points.

But there is more. These exponents must always be \Sp{rational}. For if we are given the four points and also the way to join them by straight lines to reach the points that form any polygonal division ratio, we can always find those latter points without ambiguity. So the exponent of the polygonal division ratio, which by the preceding argument depends only on how the first four points are connected by straight lines and is independent of their relative positions, cannot involve expressions with two or more values. It cannot involve radicals, then, still less irrational numbers that arise from transcendental operations. So it must be an integer or a rational fraction.

18. Join four points in a plane, no three lying on a straight line, by straight lines. Again join the three intersections thus formed in pairs by straight lines, and continue for as long as we like to join each newly arising intersection to the others and to those already present. I have called the resulting figure a \Sp{net} (\Go{en-1.2-s200}{§ 200}), the lines themselves and their points of intersection the \Sp{lines and points of the net}, and the four points the construction starts from the \Sp{principal points of the net}. We can thus state the result just reached in simple terms.

\NFolio{MB1}{468}\emph{Every polygonal division ratio formed in the net has a rational value that depends solely on the way the net is constructed and is independent of the relative positions of the four principal points} (\Go{en-1.2-s202}{§ 202} and \Go{en-1.2-s215}{§ 215}).

Hence if \(A\), \(B\), \(C\), \(D\) are the four principal points and \(P\) is any point of the net, then the intersections of \(PD\) with \(AB\) and \(BC\), which we call \(M\) and \(N\), are also points of the net. Consequently the cross-ratio
\[(PM:MD):(PN:ND)\]
is rational, and so is the equal ratio of triangles
\[(PAB:ABD):(PBC:BCD).\]
The latter remains rational however we interchange its four principal points. The rationality of this ratio can be taken as the characteristic property of a point \(P\) of the net with respect to the four principal points. For we can prove (\Go{en-1.2-s203}{§ 203}) that conversely every point in the plane for which these ratios of triangles formed from it and the principal points are rational is a point of the net and can therefore be found by repeatedly joining the principal points.

From this we can deduce a further property of a net, no less remarkable (\Go{en-1.2-s205}{§ 205}). If, in addition to the four principal points, any fifth point of the plane is given, we can repeatedly join the first four points to find one that either coincides with the fifth or lies at a distance from it smaller than any given distance. Thus, if we go on weaving the net without stopping, the plane is filled in all its parts and in all directions with points and lines of the net.

19. Let us now illustrate by a few examples what we proved in No. 17 about the rationality of the polygonal division ratios in a net.

1) Join the four points \(A\), \(B\), \(C\), \(D\) (\Go{en-fig-MB1_469.4}{Fig. 4}) pairwise by straight lines, and call the intersections of \(AD\) with \(BC\), of \(BD\) with \(CA\), and of \(CD\) with \(AB\) respectively \(F\), \(G\), \(H\). These points then belong to the net formed from \(A\), \(B\), \(C\), \(D\). So even before we know the exponent of the triangle division ratio
\[(BF:FC)(CG:GA)(AH:HB),\]
we can already say that it will be a rational number. Now we know from the very elements of geometry that if \(ABC\) is an equilateral triangle and \(D\) is the \NFolio{MB1}{469}center of its circumscribed circle, then \(F\), \(G\), \(H\) are the midpoints of the sides, so the exponent of that ratio is 1. It must therefore also equal 1 for any other position of the four points \(A\), \(\ldots\), \(D\).

\Figs{\OneFig{MB1_469.4}{4}}
2) Another triangle division ratio occurring in this figure is
\[(BC:CF)(FD:DA)(AH:HB),\]
in which the sides \(BF\), \(FA\), \(AB\) of triangle \(ABF\) are cut by a straight line at \(C\), \(D\), \(H\). This ratio too must therefore have a constant rational value. Now in the special case we used just before, \(FD=DH\), and by the similarity of triangles \(AHD\), \(AFB\) we have
\[DH:DA=BF:BA=1:2,\]
hence also
\[FD:DA=\frac{1}{2}.\]
Furthermore,
\[BC:CF=-2 \text{ and } AH:HB=1.\]
This makes the value of that triangle division ratio, for this position of \(A\), \(\ldots\), \(D\) and hence for any other,
\[=\frac{1}{2}.-2\cdot 1=-1.\]
That is,

\emph{The product of the three ratios in which the sides of a triangle are cut by a transversal is always equal to negative unity.}

\Sp{Remark}. Since this product is always to be negative, we see that either one or all three of its factors must be negative. Thus the transversal cuts either two sides themselves and the third on its extension, or all three sides on their extensions. See \NFolio{MB1}{470}No. 5. --- Likewise, since we found the preceding triangle division ratio
\[(BF:FC)(CG:GA)(AH:HB)\]
to be equal to positive unity, either all three factors are positive or only one is. Hence either all three points \(F\), \(G\), \(H\) lie on their respective sides themselves, or only one lies on its side and the other two on the extensions of theirs. There is no third possibility. --- Now although this also follows from the simplest geometric considerations, such a comparison of the formula with the figure, which has not been made before, is already worth noting in its own right. It can even be useful with less simple figures, as it leads to results about the relative position of the parts that we would not have found so easily by another route.

Thus we find, for example (\Go{en-1.2-s199}{§ 199}, \emph{c}), that every polygonal division ratio whose points of division lie on a straight line equals unity, positive or negative according as the number of sides of the polygon is even or odd. It follows in the same way that if a transversal cuts a polygon, taken in the general sense of No. 15, the number of sides cut on their extensions is even in a polygon with an even number of sides and odd in one with an odd number. Hence, whatever the number of sides, the number of sides cut between their endpoints is always even. --- If we let the sides of the polygon become infinitesimal, we get a closed curve, which a straight line therefore always cuts in an even number of points. This still holds if we replace the straight line by a second curve that either extends beyond all bounds or is itself closed.

3) Draw \(GH\), cutting \(BC\) at \(K\). To find the value of the necessarily rational cross-ratio
\[(BF:FC):(BK:KC)\]
that this gives, recall that on the assumption made in 1) we have
\[BF:FC=1.\]
Since \(HG\) is parallel to \(BC\), \(BK\) must be counted equal to \(CK\), so
\[BK:KC=-1.\]
This makes the value of that cross-ratio \(=-1\). That is, \(BC\) is divided harmonically at \(F\) and \(K\) (No. 6).

\NFolio{MB1}{471}4) Let \(GH\) cut \(AD\) at \(L\). Draw also \(FG\), meeting \(AB\), \(CD\) at \(M\), \(N\), and suppose we are asked for the exponent of the quadrilateral division ratio
\[(AM:MB)(BK:KC)(CN:ND)(DL:LA)\]
in which the sides of the quadrilateral \(ABCD\) are cut at \(M\), \(K\), \(N\), \(L\). The simplest way to find it is to imagine \(A\), \(B\), \(C\), \(D\) as the vertices of a parallelogram. For then, as we soon see from \Go{en-fig-MB1_471.5}{Fig. 5}, \(M\), \(N\), \(K\), \(L\) become the midpoints of its sides, and the exponent we are looking for is therefore 1.

There is no need to explain that we could also have found the values of the preceding cross-ratios and triangle division ratios with the help of this new way of looking at the figure, or how we might have done so.

\Figs{\OneFig{MB1_471.5}{5}}
5) Let \(O\) be the intersection of \(AC\) with \(BL\). We then find the triangle division ratio
\[(BL:LO)(OC:CG)(GD:DB)=-2.\]

For if we draw \(ABCD\) as a parallelogram and call the intersection of \(BL\) with \(GM\) the point \(Z\), the ratios are
\[LO:OZ=AO:OG=LA:GZ=KB:GZ=LK:LG=2:1.\]
Since \(LZ=ZB\) as well, we have
\[\begin{gathered} LO=2OZ=\frac{2}{3}LZ=\frac{1}{3}LB; \\ OG=\frac{1}{2}AO=\frac{1}{3}AG=\frac{1}{3}GC; \quad OC=\frac{4}{3}GC, \end{gathered}\]
and finally
\[GD=\frac{1}{2}BD,\]
which gives the stated value of the triangle division ratio.

6) Let \(P\) be the intersection of \(FH\) with \(BL\). We have
\[(BL:LO)(OP:PB)=3.\]

For in the parallelogram
\[LB=3LO \text{ and } OP=BP,\]
since \(F\) and \(H\), and so \(P\) as well, are points at infinity.

7) Dividing triangle division ratio 5) by digon division ratio 6) gives the triangle division ratio
\[(OC:CG)(GD:DB)(BP:PO)=-\frac{2}{3}.\]

\NFolio{MB1}{472}20. If we join five points taken arbitrarily in a plane by straight lines, or, what amounts to the same thing, construct a net starting from those five points as principal points, the resulting polygonal division ratios no longer all depend solely on how the points are joined. But each of them can be determined if we know any \(2\cdot 5-8=2\) of them that are independent of one another (No. 16).

\Sp{Example}. Let \(A\), \(B\), \(C\), \(D\), \(E\) (\Go{en-fig-MB1_472.6}{Fig. 6}) be five arbitrary points in a plane. Draw the five straight lines \(AB\), \(BC\), \(CD\), \(DE\), \(EA\), which intersect at \(F\), \(G\), \(H\), \(I\), \(K\) as the figure shows. The four points at which each of the five straight lines is cut by the other four give rise to several cross-ratios, but on each individual straight line they depend on one another (No. 8). Suppose, then, that we are asked to find a cross-ratio on \(CD\) from one of the cross-ratios on \(BC\) and one on \(DE\).

\Figs{\OneFig{MB1_472.6}{6}}
Since the sides \(FC\), \(CD\), \(DF\) of triangle \(CDF\) are cut by \(EA\) at \(I\), \(G\), \(E\) and by \(AB\) at \(B\), \(K\), \(H\), we have (No. 19, 2)
\[\begin{aligned} (FI:IC)(CG:GD)(DE:EF)&=-1, \\ (FB:BC)(CK:KD)(DH:HF)&=-1, \end{aligned}\]
and dividing the former equation by the latter gives
\[\left(\frac{FI}{IC}:\frac{FB}{BC}\right)\left(\frac{FH}{HD}:\frac{FE}{ED}\right)=\left(\frac{CK}{KD}:\frac{CG}{GD}\right).\]
So if we set the cross-ratios
\[(F, C, I, B)=p, \quad (F, D, H, E)=q,\]
we have
\[(C, D, K, G)=pq.\]
In just the same way, every other cross-ratio and polygonal division ratio in this figure must be expressible in terms of \(p\) and \(q\). Thus by barycentric calculation I find that the two pentagon division ratios
\[\frac{AK}{KB}\cdot \frac{BF}{FC}\cdot \frac{CG}{GD}\cdot \frac{DH}{HE}\cdot \frac{EI}{IA} \text{ and } \frac{AG}{GE}\cdot \frac{EF}{FD}\cdot \frac{DK}{KC}\cdot \frac{CI}{IB}\cdot \frac{BH}{HA}\]
\NFolio{MB1}{473}are equal, each with value
\[=\frac{pq-1}{pq(p-1)(q-1)}.\]

21. If we have a system of 6, 7, 8, \(\ldots\) points taken arbitrarily in a plane, or, what comes to the same thing, a system of just as many straight lines drawn arbitrarily in the plane, then 4, 6, 8, \(\ldots\) mutually independent polygonal division ratios must be given if we are to find the values of all the rest. The problems that belong here are, however, too complicated to give an example in this place. The means ordinarily used in geometry, too, would probably lead to the goal only with difficulty in problems of this kind. I have explained the advantages of the barycentric calculus here, and how it can be further simplified for this purpose, in Chapter 8 of the second part, to which I refer those who want to go into the subject more closely. --- If we are dealing simply with a system of arbitrarily drawn straight lines whose points of intersection are not joined in turn by straight lines, the method explained in Chapter 5 of the same part is also sufficient. It consists of a special algorithm with cross-ratios.

\ShortRule
22. Let us close this paper with a few propositions about the metric relations that arise for \Sp{conics} in straightedge geometry.

Suppose that a curve is drawn in one of the two planes we have so often considered, and that its equation in the rectangular or oblique coordinates \(t\) and \(u\) is given. We get the equation for the corresponding curve in the coordinates \(x\), \(y\) in the other plane by substituting
\[t=\frac{ax+by+c}{x+my+n}, \quad u=\frac{fx+gy+h}{x+my+n}\]
in the equation in \(t\) and \(u\) (No. 2). Since the denominators in these expressions for \(t\) and \(u\) are equal, we easily see that the resulting equation in \(x\) and \(y\) is of the same degree as the equation in \(t\) and \(u\), and thus that any two corresponding curves always belong to the same order. So just as every straight line corresponds to a straight line, every conic corresponds to a conic, and so on.

\NFolio{MB1}{474}Furthermore, if \(A\) and \(A'\) are two corresponding points on corresponding curves, the tangents drawn to the curves at \(A\) and \(A'\) will also be two corresponding straight lines. For if \(B\) is a point on one curve infinitely close to \(A\), its corresponding point \(B'\) on the other curve will be infinitely close to \(A'\), since, in general at least, infinitesimal changes in \(t\) and \(u\) bring about only infinitesimal changes in \(x\) and \(y\). The straight lines \(AB\) and \(A'B'\), imagined extended as far as we like, that is, the tangents drawn at \(A\) and \(A'\), will therefore correspond as well.

It remains only to recall that an asymptote of one curve corresponds in general to a tangent of the other curve rather than an asymptote, since even if \(t\), \(u\) are infinitely large, \(x\), \(y\) need not be infinite as well.

23. If a conic is given in one plane, then as long as no other pairs of corresponding points have been specified, we can do more than take any conic drawn arbitrarily in the other plane to correspond to it. We can also make any 3 points of one conic correspond to 3 points taken arbitrarily on the other.

To prove this, let \(k\) and \(k'\) (\Go{en-fig-MB1_475.7}{Fig. 7}) be any two conics, \(k\) in one plane and \(k'\) in the other. Take any three points \(A\), \(B\), \(C\) on \(k\), and take \(A'\), \(B'\), \(C'\) on \(k'\) as corresponding to \(A\), \(B\), \(C\) respectively. Draw also two tangents to \(k\) at \(A\) and \(B\), intersecting at \(D\), and two tangents to \(k'\) at \(A'\) and \(B'\), intersecting at \(D'\), and take \(D\) and \(D'\) as corresponding. We now have four pairs of corresponding points, \(A\) and \(A'\), \(\ldots\), \(D\) and \(D'\), and they determine the point in the other plane corresponding to any fifth point of one plane (No. 4). I now claim that given these four pairs of corresponding points, a point on \(k'\) will correspond to every point on \(k\), or more briefly, \(k\) and \(k'\) will be corresponding curves. For if the curve \(l\) corresponded to the conic \(k\) in place of \(k'\), then in the first place that curve would itself have to be a conic by No. 22.

Furthermore, since \(k\) passes through \(A\), \(B\), \(C\) and is touched by \(AD\) and \(BD\), \(A'\), \(B'\), \(C'\) must lie on \(l\), and \(A'D'\), \(B'D'\) must be tangents to \(l\). But these properties of \(l\) also belong to the conic \(k'\).

Now a conic is always determined unambiguously by three points on it \NFolio{MB1}{475}and the tangents drawn at two of them, so \(l\) cannot differ from \(k'\).

\Figs{\OneFig{MB1_475.7}{7}}
Thus if we have two conics \(k\) and \(k'\) and take three points \(A\), \(B\), \(C\) of the first to correspond to three points \(A'\), \(B'\), \(C'\) of the second, a point on \(k'\) will correspond to every other point on \(k\) as well. That is, \(k\) and \(k'\) will be corresponding curves if we add, as a fourth pair of corresponding points, the intersections \(D\) and \(D'\) of the tangents drawn at \(A\), \(B\) and at \(A'\) and \(B'\) to \(k\) and \(k'\) respectively. So any two conics \(k\) and \(k'\) can always be regarded as corresponding curves, and we can in addition assign to any three points \(A\), \(B\), \(C\) of the one any three corresponding points \(A'\), \(B'\), \(C'\) of the other.

24. Draw also the tangents at \(C\), \(C'\), cutting \(AB\), \(A'B'\) at \(E\), \(E'\), and draw \(CD\), \(C'D'\), meeting \(AB\), \(A'B'\) at \(F\), \(F'\). Then \(E\), \(E'\) and \(F\), \(F'\) are two new pairs of corresponding points, so the cross-ratios \((A,\penalty300  B,\penalty300  E,\penalty300  F)\) and \((A',\penalty300  B',\penalty300  E',\penalty300  F')\) are equal. Thus however the three points \(A\), \(B\), \(C\) are taken on a conic, if \(E\) and \(F\) have been derived from them in the stated way, the exponent of the cross-ratio
\[(AE:EB):(AF:FB)\]
must always have the same value and hence be a definite and indeed rational number, \NFolio{MB1}{476}since \(E\) and \(F\) can be found from \(A\), \(B\), \(C\) in only one way. But if we take a circle for the conic and \(C\) as the midpoint of the arc \(AB\), then \(E\) is at infinity on the straight line \(AB\), and \(F\) is the midpoint of that straight line. Consequently
\[AE:EB=-1, \quad AF:FB=1,\]
so in this case, and hence in all other cases, the exponent of the cross-ratio equals \(-1\). That is, \(AB\) is divided harmonically at \(E\) and \(F\).

Further, let \(AC\) cut \(BD\) at \(G\), let \(GF\) cut the conic at \(H\), and let \(DH\) cut \(AB\) at \(K\). By the same reasoning as before, the exponent of the resulting cross-ratio \((A,\penalty300  B,\penalty300  F,\penalty300  K)\) must be a definite number, though it is no longer rational and contains a square root, since the straight line \(FG\) necessarily meets the conic twice, giving two possibilities for \(H\) and thus also for \(K\). Indeed, we find
\[(A, B, F, K)=\frac{1}{2}(3\pm\sqrt{5}) \text{ and } (A, B, F, K_1)=\frac{1}{2}(3\mp\sqrt{5})\]
if \(FG\) meets the conic a second time at \(H_1\) and \(DH_1\) cuts \(AB\) at \(K_1\).

The simplest way to see this is to take a circle for the conic, \(A\), \(B\) as the endpoints of a diameter, and \(C\) as the midpoint of the semicircle \(ACB\). Then \(FC\), \(KH\), \(BG\) are normal to \(AB\), \(F\) is the center of the circle, and \(AF=FB=FC=FH=\) the radius, which we set equal to 1.

From this it follows further that \(BG=2\), \(FG=\sqrt{5}\), and the ratios are
\[FB:FK=FG:FH=\sqrt{5}:1,\]
hence
\[FB+FK:FB-FK=\sqrt{5}+1:\sqrt{5}-1,\]
that is,
\[AK:KB=5-1:(\sqrt{5}-1)^{2}=2:3-\sqrt{5}.\]
Since in addition
\[AF:FB=1:1,\]
we have
\[(AF:FB):(AK:KB)=\frac{1}{2}(3-\sqrt{5}),\]
as was to be proved.

In the very same way, every other cross-ratio or polygonal division ratio arising from drawing further straight lines in our figure will have a definite value, and so we get the following remarkable proposition.

\emph{Join three points on a conic by} \NFolio{MB1}{477}\emph{straight lines and draw tangents to the conic at those same points. Then extend the figure by repeatedly joining the existing intersections of the straight lines with one another and with the conic by new straight lines, and drawing tangents to the conic from the intersections that fall outside it, in turn joining their points of contact to one another and to those intersections. However far we carry this construction, the value of every polygonal division ratio formed in this way depends solely on the way we arrive at its points starting from the three initial points. It depends neither on the parameters of the conic nor on where the three initial points lie on it. The value of such a ratio is therefore always a definite number. But because every straight line drawn through a point inside the conic cuts it at \Sp{two} points, and because \Sp{two} tangents to it can be drawn from every point outside it, this number will in general contain square roots and will not be rational.}

25. As above (No. 18), the figure just described can be called a \Sp{net} \Sp{whose construction starts from a conic and three points \(A\), \(B\), \(C\) on it}. Let us now also take a fourth point \(M\), chosen arbitrarily on the conic, as a basis for this construction. To find the corresponding point \(M'\) in the other plane, draw \(DM\), cutting \(AB\) at \(N\). Then determine the point \(N'\) on \(A'B'\) so that
\[(A', B', E', N')=(A, B, E, N),\]
and draw \(D'N'\), which will cut the conic \(A'B'C'\) at two points. To decide which of them is the point \(M'\) corresponding to \(M\), imagine a point going around the conic \(ABC\) so that it starts at \(A\) and reaches \(B\) without meeting \(C\). Then, continuing in the same direction from \(B\), it will reach \(C\) without meeting \(A\), and go back from \(C\) to \(A\) without meeting \(B\)\Fn{It is immediately clear how this requirement can always be met for the \Sp{ellipse}. --- Here we must imagine a \Sp{parabola} as an ellipse extending to infinity, so that after traveling infinitely far along one arm, the point tracing it returns from infinity along the other arm. --- For a \Sp{hyperbola}, both times the point has gone infinitely far in the direction of an asymptote, it must jump across to the opposite point at infinity on the same asymptote and return to the finite part.}.

\NFolio{MB1}{478}Denote the three parts thus traversed by \(\overline{AB}\), \(\overline{BC}\), \(\overline{CA}\). The parts defined in the same way on the other conic, to be denoted by \(\overline{A'B'}\), \(\overline{B'C'}\), \(\overline{C'A'}\), correspond to them respectively. So if, for example, \(M\) lies in \(\overline{BC}\) as it does in our figure, \(M'\) must also lie in \(\overline{B'C'}\).

Any two polygonal division ratios formed in the same way in the two planes by constructing nets from the conics and the four points on each will now be equal. From this we conclude first that the cross-ratio \((A,\penalty300  B,\penalty300  E,\penalty300  N)\) of one net also gives all the other cross-ratios and polygonal division ratios occurring in it, and in general we conclude as follows.

\emph{All the polygonal division ratios of a net constructed from a conic and four points on it can be found if any one ratio depending on all four points at once is given.}

26. Like the point \(M\), every other point chosen arbitrarily on the conic is determined with respect to the first three \(A\), \(B\), \(C\) by a cross-ratio. For every new arbitrary point added to the conic, therefore, one more cross-ratio or polygonal division ratio must be given. Now since four points required \Sp{one} polygonal division ratio, we draw the general conclusion that follows.

\emph{Given a conic and any \(m\) points on it, any \(m-3\) mutually independent polygonal division ratios must be given in the net constructed from them if we are to find all the others.}

This proposition is a generalization of the one in No. 9, where for a system of \(m\) points on a straight line \(m-3\) cross-ratios also had to be given. --- Notice too that a conic and five points on it require \(5-3=2\) polygonal division ratios, just as when we have a system of five points in a plane in general (No. 20). The reason lies in the familiar proposition that through five points of a plane we can always draw a conic and only one. Hence any five points of the plane always already determine completely the conic on which they lie. Six points of a plane do not in general lie on a conic. \NFolio{MB1}{479}So if the sixth point is also to lie on the conic through the first five, that in itself gives one condition on its position in the plane. Since two conditions are required to determine a point in a plane completely, a second condition is still needed for the sixth point, and likewise for each further point of the conic. And this second condition is the polygonal division ratio to be added for any sixth point.

27. Suppose we have a conic in a plane and \(m\) points taken arbitrarily outside it, where \(m>1\). From each point draw two tangents to the conic. This gives \(2m\) points of contact, which will likewise be independent of one another and from which we can in turn find the original \(m\) points. If we now construct a net from the latter \(2m\) points together with the conic, it follows from the preceding argument that all its polygonal division ratios are known if \(2m-3\) of them are given. So the same number of polygonal division ratios must also be given if we construct a net from the conic and the original \(m\) points, since this net is identical to the one we just constructed from \(2m\) points.

Now imagine \(n\) arbitrary points inside a conic in its plane, where \(n>2\). Take these points in a certain order, and in that order join the first to the second, the second to the third, and so on, and the \(n\)th to the first, by straight lines, each of which will cut the conic at two points. This gives a system of \(n\) mutually independent straight lines and \(2n\) points on the conic that do not determine one another. Conversely, from those points we can find the \(n\) straight lines, and from these the \(n\) initial points. The net constructed from the conic and the \(n\) initial points is therefore the same as the one based on the conic and the \(2n\) points on it. So its polygonal division ratios are completely determined if \(2n-3\) of them are given.

Finally, then, if we have \(m+n\) points in the plane of a conic, with \(m\) outside the curve and \(n\) inside, the method just described gives us a system of \(2m+2n\) mutually independent points on the conic itself, from which we can in turn find the initial \(m+n\) points, --- and with it a system of \(2(m+n)-3\) mutually independent \NFolio{MB1}{480}polygonal division ratios. It is easy to see for oneself that this holds even if, contrary to our earlier assumption, in \(m+n\) we have either \(m=1\) or \(n=1\) or 2 (provided only that \(m+n>1\)). We can thus state the proposition quite generally as follows.

\emph{If a net is constructed from a conic and any \(m\) points in its plane that do not lie on the conic itself, \(2m-3\) mutually independent polygonal division ratios must be given if we are to find all the others. That is five more polygonal division ratios than when the \(m\) points are joined only to one another and not also to the conic.}

\Sp{Example}. \(A\), \(B\) (\Go{en-fig-MB1_480.8}{Fig. 8}) are two points inside a conic. Let the straight line \(AB\) cut it at \(C\) and \(D\). Draw tangents at these points, meeting at \(E\). Draw \(EA\), \(EB\), meeting the conic at \(F\), \(G\), and finally draw \(DF\), \(CG\), cutting \(CE\), \(DE\) at \(H\), \(I\) respectively. So the number of initial points here is \(m=2\). This makes \(2m-3=1\), so for this figure only \Sp{one} polygonal division ratio needs to be given to know the values of all the others. That is, an equation will hold between any two polygonal division ratios.

\Figs{\OneFig{MB1_480.8}{8}}
Thus, for example, the equation between the two triangle division ratios
\[\begin{aligned} (CA:AD)(DI:IE)(EH:HC)&=p, \\ (CB:BD)(DI:IE)(EH:HC)&=q, \end{aligned}\]
is
\[pq=1,\]
a result that can also be expressed by the proportion
\[\frac{CA}{AD}:\frac{DB}{BC}=\left(\frac{CH}{HE}\right)^{2}:\left(\frac{DI}{IE}\right)^{2}.\]
Just so, every other polygonal division ratio must be expressible in terms of \(p\) or \(q\), as with the cross-ratio
\[(CA:AD):(CB:BD)=p:q=p^{2}\]
and the quadrilateral division ratio equal to it
\[(CE:EH)(HF:FD)(DE:EI)(IG:GC)=p^{2}.\]

\selectlanguage{english}\frenchspacing
\UnitStart{7}{No. 7}{7. Barycentric Solution of Mr. Clausen’s Problem in Crelle’s Journal, 1829, vol. 4, p. 391 (1830)}
\Source{\emph{Crelle’s Journal}~5 (1830). \emph{Gesammelte Werke}~I (1885), pp.~481--488}
\PaperTitle{\NFolio{MB1}{481}Barycentric Solution of Mr. Clausen's Problem in Crelle's Journal, 1829, vol. 4, p. 391.}
\Center{[Crelle's Journal 1830, vol. 5, p. 102--106.]}
\NFolio{MB1}{483}If one of two triangles is inscribed in a circle and the other circumscribed about it, and the former is to be inscribed in the latter at the same time, we see at once that we must take the points where the latter touches the circle as the vertices of the former. A very interesting problem, posed and solved by Mr. \Sp{Clausen} in the place cited, arises if we require, conversely, that the vertices of the triangle circumscribed about the circle lie on the (extended) sides of the triangle inscribed in it. Here I want to extend this problem to conics in general and show how it can be solved by barycentric calculation.

Let \(ABC\) be a triangle inscribed in a conic and \(A'B'C'\) a triangle circumscribed about it. Let the latter also be inscribed in the former, so that \(A'\) lies on \(BC\), \(B'\) on \(CA\), and \(C'\) on \(AB\). Since the conic is to pass through \(A\), \(B\), \(C\), we can take its expression to be
\[fpA+gqB+hrC, \tag*{I)}\]
where
\[\EqKey{en-eq-2039-1}\frac{1}{p}+\frac{1}{q}+\frac{1}{r}=0 \tag*{1)}\]
is the equation that must hold between the variables of the expression. And since the conic is to touch the sides of triangle \(A'B'C'\), its expression must also have the form
\[ixA'+kyB'+lzC', \tag*{II)}\]
\NFolio{MB1}{484}where
\[\EqKey{en-eq-2039-2}\sqrt{x}+\sqrt{y}+\sqrt{z}=0 \tag*{2)}\]
is the equation between the variables of the expression\Fn{Since only the ratios of \(p\), \(q\), \(r\) to one another matter and not their absolute values, we can set
\[\frac{1}{r}=u, \quad \frac{1}{q}=-1,\]
and thus
\[\frac{1}{p}=1-u,\]
in I) and \Go{en-eq-2039-1}{1)}. Then I) reduces to expression I) in Barycentrischer Calcul, \Go{en-1.3-s249}{§ 249}. Likewise, II) takes the form I) in \Go{en-1.3-s258}{§ 258} if we set \(\sqrt{z}=v\), \(\sqrt{y}=-1\) and thus \(\sqrt{x}=1-v\).}.

\Figs{\OneFig{MB1_483.unnumbered}{}}
Since \(A'\) is also to lie on \(BC\), and so on, set
\[\left\{\begin{aligned} iA'&=agB+a'hC \\ kB'&=bhC+b'fA \\ lC'&=cfA+c'gB, \end{aligned}\right. \tag*{III)}\]
where \(a\), \(a'\), \(b\), \(\ldots\) are coefficients still to be determined. Substituting these values of \(A'\), \(B'\), \(C'\) in II) and setting, for brevity,
\[\EqKey{en-eq-2041-3}b'y+cz=\xi, \quad c'z+ax=\eta, \quad a'x+by=\zeta, \tag*{3)}\]
we turn II) into
\[f\xi A+g\eta B+h\zeta C, \tag*{IV)}\]
and the curve expressed by this must be identical with the conic I). But for a point common to the two curves I) and IV), which are referred to the same fundamental points, the ratios are
\[p:q:r=\xi:\eta:\zeta\]
and thus also
\[\frac{1}{p}:\frac{1}{q}:\frac{1}{r}=\frac{1}{\xi}:\frac{1}{\eta}:\frac{1}{\zeta},\]
so that
\[\frac{1}{\xi}+\frac{1}{\eta}+\frac{1}{\zeta}=0,\]
or
\[\EqKey{en-eq-2041-4}\eta\zeta+\zeta\xi+\xi\eta=0,\tag*{4)}\]
by \Go{en-eq-2039-1}{1)}. Now if the curves were not identical, it would be possible to find the ratios of \(x\), \(y\), \(z\) for the point or points common to the two curves from \Go{en-eq-2041-4}{4)} together with \Go{en-eq-2039-2}{2)}, after substituting in \Go{en-eq-2041-4}{4)} for \(\xi\), \(\eta\), \(\zeta\) their values given in \Go{en-eq-2041-3}{3)} in terms of \(x\), \(y\), \(z\). But since the curves are to have all their points \NFolio{MB1}{485}in common, equation \Go{en-eq-2041-4}{4)} must hold whatever values are assigned to the variables \(x\), \(y\), \(z\), provided only that equation \Go{en-eq-2039-2}{2)} is always satisfied at the same time.

Expanding \Go{en-eq-2041-4}{4)} now gives
\[\begin{aligned} 0=aa'x^{2}&+bc'yz+c'a'zx+abxy \\ +bb'y^{2}&+bcyz+ca'zx+a'b'xy \\ +cc'z^{2}&+b'c'yz+cazx+ab'xy, \end{aligned}\]
and expressing the condition \Go{en-eq-2039-2}{2)} in rational form gives
\[0=x^{2}+y^{2}+z^{2}-2yz-2zx-2xy.\]
By the familiar method of multipliers, now add these two equations, first multiplying the latter by an undetermined coefficient \(m\), and then set each of the coefficients of \(x^{2}\), \(y^{2}\), \(z^{2}\), \(xy\), \(yz\), \(zx\) separately equal to 0. This gives
\[\begin{aligned} aa'+m&=0, \quad & bc+bc'+b'c'&=2m, \\ bb'+m&=0, \quad & ca+ca'+c'a'&=2m, \\ cc'+m&=0, \quad & ab+ab'+a'b'&=2m, \end{aligned}\]
and when we substitute the values of \(a'\), \(b'\), \(c'\) from the first three equations into the last three we get
\[(m-bc)^{2}=mb^{2}, \quad (m-ca)^{2}=mc^{2}, \quad (m-ab)^{2}=ma^{2}.\]
Thus if we set \(m=n^{2}\) we get
\[n^{2}-bc=\pm nb, \quad n^{2}-ca=\pm nc, \quad n^{2}-ab=\pm na,\]
where we must take either all three upper signs together or all three lower signs together. It makes no difference which we take, since \(n\) is still undetermined. If, for example, we took the lower sign in the first equation and the upper signs in the other two, we would get \(a=\infty\), \(b=-n\), \(c=0\), hence \(a'=0\), \(b'=n\) and \(c'=\infty\). By III) this would bring us to the inadmissible result that \(A'\) and \(C'\) coincide with \(B\). Taking the upper signs, we now easily find
\[a=b=c=-\frac{1}{2}(1\pm\sqrt{5})n,\]
and with this
\[a'=b'=c'=-\frac{m}{a}=-\frac{n^{2}}{a}=-\frac{1}{2}(1\mp\sqrt{5})n=-\nu a,\]
if we set
\[\frac{a'}{a}=\frac{1\mp\sqrt{5}}{1\pm\sqrt{5}}=-\nu,\]
that is,
\[\frac{\sqrt{5}\mp 1}{\sqrt{5}\pm 1}=\nu.\]
\NFolio{MB1}{486}Thus expressing \(b\), \(c\), \(a'\), \(b'\), \(c'\) in III) all in terms of \(a\) gives
\[\left\{\begin{aligned} iA'&=agB-\nu ahC, \\ kB'&=ahC-\nu afA, \\ lC'&=afA-\nu agB, \end{aligned}\right. \tag*{V)}\]
and from this we further get
\[kB'+\nu lC'=ahC-\nu^{2}agB.\]
So if we denote the intersections of \(B'C'\) with \(BC\), of \(C'A'\) with \(CA\), and of \(A'B'\) with \(AB\) by \(I\), \(K\), \(L\) respectively, we have
\[I\equiv kB'+\nu lC', \tag*{VI)}\]
and likewise
\[K\equiv lC'+\nu iA', \quad L\equiv iA'+\nu kB'.\]

With these preparations, first suppose we are given the conic and the triangle \(A'B'C'\) circumscribed about it, and are to find the triangle \(ABC\) to be inscribed. Call the points of contact of the conic with \(B'C'\), \(C'A'\), \(A'B'\), which are given at the same time, \(I'\), \(K'\), \(L'\). From expression II), Barycentrischer Calcul, \Go{en-1.3-s260}{§ 260}, we then have
\[I'\equiv kB'+lC', \quad K'\equiv lC'+iA', \quad L'\equiv iA'+kB'. \tag*{VII)}\]
This gives the ratio
\[B'I':I'C'=l:k,\]
and in the same way VI) gives
\[B'I:IC'=\nu l:k,\]
so
\[B'I:IC'=\nu\cdot B'I':I'C'=(\sqrt{5}\mp 1)B'I':(\sqrt{5}\pm 1)I'C',\]
and likewise
\[C'K:KA'=\nu\cdot C'K':K'A', \quad A'L:LB'=\nu\cdot A'L':L'B'.\]
This lets us find the points \(I\), \(K\), \(L\), which, when joined to the opposite vertices \(A'\), \(B'\), \(C'\), determine the sides of the triangle \(ABC\) to be inscribed in the conic.

If, secondly, we are to find the circumscribed triangle \(A'B'C'\) from the inscribed triangle \(ABC\), draw the tangents \(GH\), \(HF\), \(FG\) to the conic at \(A\), \(B\), \(C\), so that \(FGH\) is a circumscribed triangle. Draw the straight lines \(AF\), \(BG\), \(CH\), cutting \(BC\), \(CA\), \(AB\) at \(F'\), \(G'\), \(H'\) respectively. From expression I) we then have
\[\left\{\begin{aligned} F&\equiv gB+hC-fA, \\ G&\equiv hC+fA-gB, \\ H&\equiv fA+gB-hC, \end{aligned}\right. \tag*{VIII)}\]
\NFolio{MB1}{487}(Bar. Calc., \Go{en-1.3-s268}{§ 268}), and hence \(gB+hC\equiv\) the intersection of \(BC\) with \(AF\equiv F'\), and likewise
\[hC+fA\equiv G', \quad fA+gB\equiv H'.\]
Hence the ratio is
\[BF':F'C=h:g,\]
and by V)
\[BA':A'C=-\nu h:g,\]
or
\[BA':CA'=\nu h:g,\]
so
\[BA':CA'=\nu\cdot BF':F'C=(\sqrt{5}\mp 1)BF':(\sqrt{5}\pm 1)F'C,\]
and likewise
\[CB':AB'=\nu\cdot CG':G'A, \quad AC':BC'=\nu\cdot AH':H'B.\]
These proportions thus allow us to find the vertices \(A'\), \(B'\), \(C'\) of the circumscribed triangle, which lie on \(BC\), \(CA\), \(AB\) respectively.

Each of these two problems, incidentally, has two solutions because \(\nu\) has two possible values, given by the quadratic equation
\[\nu^{2}-3\nu+1=0.\]

\Sp{Additions}. 1) Expressing \(I'\), \(K'\), \(L'\) in VII) in terms of \(A\), \(B\), \(C\) with the help of equation V) gives
\[\begin{array}{lrrr} I'\equiv kB'+lC'\equiv & (1-\nu)fA & -\nu gB & +hC, \\ K'\equiv lC'+iA'\equiv & fA & +(1-\nu)gB & -\nu hC, \\ L'\equiv iA'+kB'\equiv & -\nu fA & +gB & +(1-\nu)hC. \end{array}\]
Multiply the expression for \(K'\) by \(\nu\) and subtract it from the expression for \(L'\). This gives
\[-2\nu fA+(1-\nu+\nu^{2})gB+(1-\nu+\nu^{2})hC,\]
which must therefore be the expression for a point on the line \(K'L'\) and by
\[\nu^{2}=3\nu-1\]
reduces to
\[-2\nu fA+2\nu gB+2\nu hC\equiv -fA+gB+hC\equiv F\]
(see VIII). Thus \(K'\), \(L'\) lie on a straight line with \(F\), and likewise \(L'\), \(I'\) with \(G\), and \(I'\), \(K'\) with \(H\), giving the following remarkable proposition.

\emph{If of two triangles \(ABC\) and \(A'B'C'\) the first is inscribed in a conic and the second circumscribed about it, and at the same time the vertices of the second lie on the sides of the first, then the same relation holds between the inscribed triangle \(I'K'L'\), whose} \NFolio{MB1}{488}\emph{vertices are the points of contact of the circumscribed triangle \(A'B'C'\), and the circumscribed triangle \(FGH\), whose sides are the tangents drawn to the conic at the vertices of the inscribed triangle \(ABC\). For here too the vertices of \(FGH\) lie on the sides of \(I'K'L'\).}

2) It is well known that the three straight lines joining the vertices of a triangle circumscribed about a conic to the opposite points of contact intersect at a point. Call this point \(P\) for the circumscribed triangle \(A'B'C'\). We have
\[P\equiv iA'+kB'+lC'\]
(Bar. Calc., \Go{en-1.3-s260}{§ 260}). If we set in addition
\[Q\equiv fA+gB+hC\]
and subtract from it the expressions for \(F\), \(G\), \(H\) in VIII), we get \(2fA\), \(2gB\), \(2hC\). That is, for the circumscribed triangle \(FGH\) that touches the conic at \(A\), \(B\), \(C\), the straight lines \(FA\), \(GB\), \(HC\) all intersect at \(Q\). Now adding equations V) gives
\[iA'+kB'+lC'=a(1-\nu)(fA+gB+hC),\]
that is, \(P\equiv Q\). Thus we get the following.

\emph{The six lines \(A'I'\), \(B'K'\), \(C'L'\), \(FA\), \(GB\), \(HC\) intersect at a point.}

\selectlanguage{english}\frenchspacing
\UnitStart{8}{No. 8}{8. On a Particular Kind of Dual Relations between Figures in Space (1833)}
\Source{\emph{Crelle’s Journal}~10 (1833). \emph{Gesammelte Werke}~I (1885), pp.~489--515}
\PaperTitle{\NFolio{MB1}{489}On a Particular Kind of Dual Relations between Figures in Space}
\noindent \NFolio{MB1}{491}\AtKey{\Here-f-MB1-492}\AtKey{\Here-f-MB1-493}\AtKey{\Here-f-MB1-494}\AtKey{\Here-f-MB1-495}\AtKey{\Here-f-MB1-496}\AtKey{\Here-f-MB1-497}\AtKey{\Here-f-MB1-498}\AtKey{\Here-f-MB1-499}\AtKey{\Here-f-MB1-500}\AtKey{\Here-f-MB1-501}\AtKey{\Here-f-MB1-502}\AtKey{\Here-f-MB1-503}\AtKey{\Here-f-MB1-504}\AtKey{\Here-f-MB1-505}\AtKey{\Here-f-MB1-506}\AtKey{\Here-f-MB1-507}\AtKey{\Here-f-MB1-508}\AtKey{\Here-f-MB1-509}\AtKey{\Here-f-MB1-510}\AtKey{\Here-f-MB1-511}\AtKey{\Here-f-MB1-512}\AtKey{\Here-f-MB1-513}\AtKey{\Here-f-MB1-514}\AtKey{\Here-f-MB1-515}This paper is not translated here, because there is an English translation of the whole: D.~H.~Delphenich, \href{https://www.neo-classical-physics.info/uploads/3/4/3/6/34363841/moebius_-_dual_figures_in_space.pdf}{“On a special kind of dual relationship between figures in space”}, with all 24~numbers and 21~theorems. One word is missing there. In no.~22, on its last page, the sum of the moments is proportional to the angle between the axis and the plane; Möbius has the sine of this angle (p.~514).

\selectlanguage{english}\frenchspacing
\UnitStart{9}{No. 9}{9. On a More General Kind of Affinity of Geometric Figures (1834)}
\Source{\emph{Crelle’s Journal}~12 (1834). \emph{Gesammelte Werke}~I (1885), pp.~517--544}
\PaperTitle{\NFolio{MB1}{517}On a More General Kind of Affinity of Geometric Figures.}
\Center{[Crelle's Journal 1834, vol. 12, p. 109--133.]}
\NFolio{MB1}{519}In my ``Barycentrischer Calcul'' I tried to show that besides the relations between figures that are considered in the very elements of geometry, and by which two figures are called \Sp{equal and similar}, or just \Sp{similar}, there are some other relations or relationships of the same kind. Though more general than those already known, they still belong to elementary geometry, since under them too, points of one figure lying on a straight line correspond to points of the other figure lying on a straight line. I called these more general relationships \Sp{affinity} and the \Sp{relationship of collineation}. As for \Sp{equality}, although I also treated it there as a separate relationship, it is really only a special kind of affinity.

The correspondence of straight lines just mentioned is the sole characteristic of the relationship of collineation, as its very name is meant to say. Affinity, on the other hand, has a second characteristic as well. Any two parts of one figure, parts of an area or parts of space according as the figure lies in a plane or in space at large, are in the same ratio by measure as the corresponding parts of the other figure.

Now just as affinity gives rise to the more general relationship of collineation if we retain only the \Sp{first} of the two characteristics just mentioned, affinity likewise turns into a more general relationship if we set aside the first characteristic and retain only the \Sp{second}. In this more general kind of affinity, then, the points of two planes correspond in such a way that if any closed curve is drawn \NFolio{MB1}{520}in one plane, the corresponding curve in the other plane, that is, the curve passing through the points corresponding to the points of the first curve, encloses an area that stands in a constant ratio to the area bounded by the first curve. And so too for two three-dimensional spaces that are to stand in this more general relationship of affinity, it is enough that any two corresponding parts of the two spaces, that is, parts whose bounding surfaces are determined by corresponding points, stand in a constant ratio to one another. Here, then, curves and curved surfaces in one space can correspond, and in general will correspond, to straight lines and planes in the other, and these curves and surfaces can take any form we like. For as long as we have not yet settled which points are to correspond, nothing stops us, in the case of two planes, for example, from beginning by making the perimeter of a rectilinear polygon in one plane correspond to any closed curve in the other, provided only that the areas of the two figures stand in the constant ratio that any two corresponding areas are to have to one another.

We can already see from this that the fundamental formulas of this relationship, that is, the general relations between the coordinates of two corresponding points, will be equations involving partial derivatives, since only such equations can lead to arbitrary functions and hence to arbitrary curves and surfaces. The purpose of this paper is to develop these fundamental formulas and integrate them, which here can be done in a particularly simple way. But before beginning this analytic investigation, let us first look at the subject in the following purely geometric way to see it more plainly.

\ShortRule
\SecKey{9-s1}§ 1. Call the two planes whose points are to stand in a relation of affinity \(M\) and \(N\). Imagine the plane \(N\) covered by two systems of parallel straight lines \(T\), \(T_1\), \(T_2\), \(\ldots\) and \(U\), \(U_1\), \(U_2\), \(\ldots\), with the lines of one system cutting those of the other at right angles. In each of the two systems separately, let each line be an infinitesimal but equal distance from the one that follows. This divides \(N\) into infinitely many infinitesimal rectangles equal to one another.

\NFolio{MB1}{521}Now let \(X\), \(X_1\), \(X_2\), \(\ldots\) and \(Y\), \(Y_1\), \(Y_2\), \(\ldots\) be the lines in plane \(M\) corresponding to \(T\), \(T_1\), \(\ldots\) and \(U\), \(U_1\), \(\ldots\). These lines must also divide \(M\) into infinitesimal quadrilaterals equal to one another, each bounded by any two consecutive lines of one series \(X\), \(\ldots\) and two consecutive lines of the other series \(Y\), \(\ldots\). If these lines are actually drawn, the relation of affinity of the two planes is completely determined. For we can now specify the point in either plane corresponding to any point of the other: to the intersection of \(T_p\) and \(U_p\) in \(N\) there corresponds the intersection of \(X_p\) and \(Y_p\) in \(M\). And any two corresponding parts of the areas in \(N\) and \(M\) are in the same ratio as one of the elementary rectangles in \(N\) to one of the elementary quadrilaterals in \(M\).

\SecKey{9-s2}§ 2. The question now arises how many of the lines \(X\), \(X_1\), \(\ldots\), \(Y\), \(Y_1\), \(\ldots\) in \(M\) can be drawn arbitrarily, and how the others are then to be determined so that the quadrilaterals formed by the crossing of the two systems are equal to one another, as required, and stand in a given ratio to the rectangular elements of plane \(N\). Let us look at a few special cases before answering this.

1) It is clear that the requirement of equal elements in \(M\) is met if each of the two systems \(X\), \(\ldots\) and \(Y\), \(\ldots\) consists of parallel straight lines following one another at equal, infinitesimal distances. For whatever angle the parallels of one system make with those of the other, the plane will always be divided into parallelograms equal and similar to one another. It is also easy to see that any three points of one plane lying on a straight line then correspond to three points of the other plane likewise lying on a straight line. Thus this relation of the two planes is affinity itself in the narrower sense.

2) As in the previous case, let \(Y\), \(Y_1\), \(\ldots\) be parallel straight lines spaced equally far apart, but let \(X\) be an arbitrary curve. Now imagine the curve moving parallel to itself without changing shape, so that each of its points traces a parallel to \(Y\). From all the different positions of the curve, pick out a series of positions at equal, infinitesimal distances from one another. These will be the remaining lines \(X_1\), \(X_2\), \(\ldots\). For this too divides the plane into equal \NFolio{MB1}{522}parallelograms, but only those lying on one and the same parallel to \(Y\) are also similar to one another.

Here, then, the straight lines \(U\), \(U_1\), \(\ldots\) correspond to the straight lines \(Y\), \(Y_1\), \(\ldots\), and the straight lines \(T\), \(T_1\), \(\ldots\) to the curves \(X\), \(X_1\), \(\ldots\). And likewise, as we easily see, any third system of parallel straight lines in \(N\) corresponds to a system of equal and similar curves lying parallel to one another in \(M\), so that any two corresponding points of two of these curves lie on a parallel to \(Y\).

3) Let \(X\) be a straight line, with the points at which \(Y\), \(Y_1\), \(\ldots\) cut it equally far apart. But let the lines \(Y\), \(Y_1\), \(\ldots\) be straight lines intersecting at a point \(D\) at a finite distance from \(X\). We see at once that the line \(X_1\) must be a straight line parallel to \(X\), since only on this condition can the trapezoids contained between \(X\) and \(X_1\) be equal to one another. For the same reason \(X_2\) must be parallel to \(X_1\), \(X_3\) to \(X_2\), and so on. Thus \(X\), \(X_1\), \(X_2\), \(\ldots\) must be mutually parallel straight lines, and at the same time they must lie closer together in the same ratio as they lie farther from \(D\), since the lines \(Y\), \(Y_1\), \(\ldots\) issuing from \(D\) grow farther apart in just that ratio. Moreover, the system of parallels \(X\), \(X_1\), \(\ldots\) does not stop at one side of the point \(D\). It extends to the other side of \(D\) as well, so that \(D\) occupies a symmetrical position among all these parallels.

To get a closer look at the law by which the points of the two planes \(M\) and \(N\) are to be related here, let us consider two corresponding quadrilaterals, \(w\) in \(M\) and \(v\) in \(N\). Let \(X\) and \(X_1\), \(Y\) and \(Y_1\) be the two pairs of opposite sides of the quadrilateral \(w\). Thus \(T\) and \(T_1\), \(U\) and \(U_1\) are the two pairs of opposite sides of \(v\). Now while the lines \(X\), \(Y\) and \(Y_1\) stay fixed, let the line \(X_1\), which starts out nearer to \(D\) than \(X\) is, move toward \(D\) with uniform speed while remaining parallel to \(X\). At first this increases the area of \(w\), but more and more slowly. From the moment \(X_1\) passes through \(D\) so that the quadrilateral \(w\) becomes a triangle, however, the increase turns into a decrease. For as \(X_1\) moves farther, that triangle gains as an increment a triangle lying on the opposite side of \(D\), which must accordingly be counted as negative. Once \(X_1\) has moved as far away from \(D\) on this side as \(X\) lies on the other side \NFolio{MB1}{523}of \(D\), \(w\) is equal to \(0\), and with still further motion of \(X_1\), \(w\) becomes negative.

Now for changes in \(v\) to correspond in proportion to these changes in the area of \(w\), the line \(T_1\), which in moving parallel to itself continues to form a rectangle \(v\) with the fixed lines \(T\), \(U\), \(U_1\), must move away from \(T\) more and more slowly until it reaches a position \(\Theta\) corresponding to the position of \(X_1\) that passes through \(D\). It must then go back toward \(T\) and finally cross \(T\) to the other side of \(T\), while \(v\) goes from positive through zero to negative. From this we now draw the following conclusions.

\emph{a}) \emph{To the point \(D\) in \(M\) where \(Y\), \(Y_1\), \(\ldots\) meet there correspond in \(N\), instead of just one point, all the points of a certain straight line \(\Theta\) parallel to \(T\).}

\emph{b}) \emph{Only the points in \(N\) lying on one side of \(\Theta\) have corresponding points in \(M\), and}

\emph{c}) \emph{to each of these points in \(N\) there correspond two points in \(M\), with the point \(D\) always midway between them.}

4) Let us again take \(Y\), \(Y_1\), \(Y_2\), \(\ldots\) to be straight lines meeting at a point \(D\), but assume in addition that all the infinitesimal angles made by any two consecutive lines are equal. If \(X\) is then a circle drawn with \(D\) as center, it easily follows that the remaining lines \(X_1\), \(X_2\), \(\ldots\) must be circles concentric with \(X\), and that the distance between two consecutive circles, or the difference of their radii, must decrease in the same ratio as the radii themselves increase. Circles now correspond to the straight lines \(T\), \(T_1\), \(\ldots\), so to every point in \(M\) there will correspond a series of infinitely many points in \(N\), all lying on a parallel to \(T\) at equal finite distances from one another. Just as in the previous example, every point in \(N\) lying on a certain parallel \(\Theta\) to \(T\) will correspond to the point \(D\). Again, only the points in \(N\) lying on one side of \(\Theta\) have corresponding points in \(M\), and to each such point in \(N\) there correspond two in \(M\), with \(D\) midway between them.

\SecKey{9-s3}§ 3. To consider the fully general case now, let \(Y\), \(Y_1\), \(Y_2\), \(\ldots\) be arbitrary lines, subject in general only to the following two conditions, which follow from the nature of the matter itself.

\NFolio{MB1}{524}\emph{a}) That any two consecutive lines, such as \(Y\) and \(Y_1\), are infinitely close to one another everywhere, so that every element of either can be regarded as parallel to the nearest element of the other.

\emph{b}) That for any three consecutive curves, such as \(Y\), \(Y_1\), \(Y_2\), the distances from each element of the middle line \(Y_1\) to the nearest elements of the lines \(Y\) and \(Y_2\) on either side are infinitely close to being equal to one another. Thus these two distances, already infinitesimal in themselves, differ only by an infinitesimal of a higher order.

With this assumed, let \(X\) be any line cutting \(Y\), \(Y_1\), \(\ldots\) at finite angles. What we first need to do now is draw a second line \(X_1\) infinitely close to \(X\) so that all the infinitesimal parallelograms into which the lines \(Y\), \(Y_1\), \(Y_2\), \(\ldots\) divide the strip between \(X\) and \(X_1\) have one and the same given area \(f\). But this is always possible. For let \(p\), \(p_1\), \(p_2\), \(\ldots\) be the parts into which \(X\) is divided at the intersections with \(Y\), \(Y_1\), \(\ldots\), and \(q\), \(q_1\), \(q_2\), \(\ldots\) the corresponding widths of the strip. Then \(pq\), \(p_1q_1\), \(p_2q_2\), \(\ldots\) are the areas of those parallelograms, so we are to have \(pq=p_1q_1=\ldots=f\). The width of the strip must therefore increase or decrease in the same ratio as the parts \(p\), \(p_1\), \(\ldots\) decrease or increase. Since, by assumption \emph{b}), these parts vary continuously, the width will also increase or decrease continuously, and thus the line \(X_1\), like \(X\), will be continuous. The width of the strip at a particular place, for example at the element \(p\), is \(f:p\).

In the same way a third line \(X_2\) can be drawn following \(X\) and \(X_1\) and infinitely close to \(X_1\), so that \(Y\), \(Y_1\), \(\ldots\) divide the strip bounded by \(X_1\) and \(X_2\) into parallelograms equal to one another and to \(f\). Under the same condition we can follow \(X_2\) by a fourth line \(X_3\), a fifth \(X_4\), and so on to infinity.

The two systems of lines \(X\), \(X_1\), \(\ldots\) and \(Y\), \(Y_1\), \(\ldots\) have now divided plane \(M\), as required, into elements of one and the same size. One of these systems \(Y\), \(Y_1\), \(\ldots\) could be chosen quite arbitrarily, subject only to the conditions given under \emph{a}) and \emph{b}), and one of the curves of the other system, \(X\), could likewise be chosen arbitrarily. But this, together with the given constant area of the element, \NFolio{MB1}{525}completely determined all the other lines \(X_1\), \(X_2\), \(\ldots\) of the other system.

\SecKey{9-s4}§ 4. We will now examine the same subject by means of analysis. Let \(x\), \(y\) be the rectangular coordinates of a point in plane \(M\), and \(t\), \(u\) the rectangular coordinates of the point corresponding to it in plane \(N\) under some law. Then we are to regard \(t\) and \(u\) as certain functions of \(x\), \(y\). So if we denote the partial derivatives \(\frac{dt}{dx}\), \(\frac{dt}{dy}\), \(\frac{du}{dx}\), \(\frac{du}{dy}\) here and similarly below for brevity by \(t_x\), \(t_y\), \(u_x\), \(u_y\), we have
\[\EqKey{en-eq-2200-1}dt=t_xdx+t_ydy,\tag*{1)}\]
\[\EqKey{en-eq-2200-2}du=u_xdx+u_ydy.\tag*{2)}\]
Thus, just as to the point \((x, y)\) there corresponds the point \((t, u)\), so to the point
\[(x+dx, y+dy)\text{ there corresponds the point }(t+t_xdx+t_ydy, u+u_xdx+u_ydy),\]
\[\begin{array}{llllll}\text{hence}&\text{to the}&\text{point}&(x+dx, y)&\text{corresponds the point}&(t+t_xdx, u+u_xdx)\\ \text{and}&\text{-}&\text{-}&(x, y+dy)&\text{-}\quad\text{-}&(t+t_ydy, u+u_ydy).\end{array}\]

Now the elementary triangle in plane \(M\) with vertices \((x, y)\), \((x+dx, y)\), \((x, y+dy)\) has area \(=\frac{1}{2}dxdy\), and the triangle formed by the corresponding points in \(N\) has area
\[=\frac{1}{2}(t_xu_y-t_yu_x)dxdy.\]
If, then, as our problem requires, any two corresponding area elements of planes \(M\) and \(N\) are to stand in a constant ratio \(=1:m\) to each other, we have the fundamental equation in partial derivatives
\[t_xu_y-t_yu_x=m,\tag*{I)}\]
from which all the foregoing results can be derived. But first we want to draw attention to an analytic consequence that follows easily from this equation and is perhaps not wholly without interest.

For having set equation I), conversely each element in \(N\) also stands to the corresponding element in \(M\) in the ratio \(\frac{1}{m}:1\). So, taking \(x\) and \(y\) to be functions of \(t\), \(u\) and accordingly setting
\[\EqKey{en-eq-2202-3}dx=x_tdt+x_udu,\tag*{3)}\]
\NFolio{MB1}{526}\[\EqKey{en-eq-2202-4}dy=y_tdt+y_udu,\tag*{4)}\]
we must also have the equation
\[x_ty_u-x_uy_t=\frac{1}{m}.\]
And since this equation and the preceding I) evidently still hold together even if \(m\) varies from one pair of corresponding points to another, we conclude as follows.

\emph{Whatever functions of \(x\) and \(y\) we take \(t\) and \(u\) to be, and hence whatever functions of \(t\), \(u\) we have for \(x\) and \(y\), we always have}
\[(t_xu_y-t_yu_x)(x_ty_u-x_uy_t)=1.\]

If we work by analysis alone, the simplest way to prove this formula is probably as follows. From \Go{en-eq-2200-1}{1)} and \Go{en-eq-2200-2}{2)} it follows that
\[u_ydt-t_ydu=(t_xu_y-t_yu_x)dx.\]
Since \(dt\) and \(du\) are independent of one another, the coefficients of \(dt\), \(du\), \(dx\) here must stand in the same ratios to one another as in \Go{en-eq-2202-3}{3)}, and so
\[t_xu_y-t_yu_x=-\frac{t_y}{x_u}.\]
On the other hand, from \Go{en-eq-2202-3}{3)} and \Go{en-eq-2202-4}{4)} we get
\[y_udx-x_udy=(x_ty_u-x_uy_t)dt,\]
and since this equation must be identical with \Go{en-eq-2200-1}{1)}, we have
\[x_ty_u-x_uy_t=-\frac{x_u}{t_y}\]
hence, etc.

In the same way we can go on to conclude that if \(v\) and \(w\) are any functions of \(t\), \(u\), and thus also of \(x\), \(y\), and if, as before, we set
\[\EqKey{en-eq-2205-5}\left\{\begin{aligned}dt&=t_xdx+t_ydy,&\quad du&=u_xdx+u_ydy,\\ dv&=v_tdt+v_udu,&\quad dw&=w_tdt+w_udu,\\ dx&=x_vdv+x_wdw,&\quad dy&=y_vdv+y_wdw,\end{aligned}\right.\tag*{5)}\]
and in addition
\[\EqKey{en-eq-2205-6}\begin{gathered}t_xu_y-t_yu_x=m,\quad v_tw_u-v_uw_t=m_1,\\ x_vy_w-x_wy_v=m_2\end{gathered},\tag*{6)}\]
then
\[mm_1m_2=1.\]
For if we regard \(x\) and \(y\), \(t\) and \(u\), and \(v\) and \(w\) as rectangular coordinates of three corresponding points in three planes, and \(e\), \(e_1\), \(e_2\) are three corresponding area elements \NFolio{MB1}{527}of the planes, the ratios are
\[e:e_1=1:m,\quad e_1:e_2=1:m_1,\quad e_2:e=1:m_2\]
hence, etc.\Fn{To verify this by analysis, combine the 6 equations \Go{en-eq-2205-5}{5)} as follows. In the last two, which express \(dx\) and \(dy\) in terms of \(dv\) and \(dw\), use the two preceding equations to express \(dv\) and \(dw\) in terms of \(dt\) and \(du\), and then substitute for \(dt\) and \(du\) their values from the first two equations. This gives two equations, each between \(dx\) and \(dy\), whose four coefficients must all be zero, since \(dx\) and \(dy\) are independent of one another. Setting these coefficients to zero and also setting for brevity
\[\EqKey{en-eq-2205-7}\left\{\begin{aligned}x_vv_t+x_ww_t&=X,&\quad y_vv_t+y_ww_t&=Y,\\ x_vv_u+x_ww_u&=X',&\quad y_vv_u+y_ww_u&=Y'\end{aligned}\right.\tag*{7)}\]
gives the following four relations between the partial derivatives in \Go{en-eq-2205-5}{5)}:
\[\begin{aligned}t_xX+u_xX'&=1,&\quad t_yY+u_yY'&=1,\\ t_yX+u_yX'&=0,&\quad t_xY+u_xY'&=0.\end{aligned}\]
From these, with \Go{en-eq-2205-6}{6)}, we get the four equations
\[\begin{aligned}mX&=u_y,&\quad mY&=-u_x,\\ mX'&=-t_y,&\quad mY'&=t_x,\end{aligned}\]
and from these it follows that
\[\EqKey{en-eq-2205-8}m(XY'-X'Y)=1.\tag*{8)}\]
But combining equations \Go{en-eq-2205-7}{7)} gives
\[x_vm_1=w_uX-w_tX',\quad y_vm_1=w_uY-w_tY',\quad -w_um_2=y_vX'-x_vY',\]
and eliminating \(x_v\) and \(y_v\) from these three equations gives
\[m_1m_2=XY'-X'Y,\]
so by \Go{en-eq-2205-8}{8)} we have
\[mm_1m_2=1.\]
}.

From this geometric argument it is clear at once that analogous relations must hold for four or more pairs of variable quantities, each of which depends in an arbitrary way on each of the others.

\SecKey{9-s5}§ 5. Our task now is to find functions of \(x\), \(y\) for \(t\) and \(u\) that satisfy the equation
\[t_xu_y-t_yu_x=m,\tag*{I)}\]
where \(m\) is a given constant. Since from \Sp{one} differential equation we can determine only \Sp{one} function, we can choose one of the functions \(t\) and \(u\), say \(t\), at will (that is, the lines \(Y\), \(Y_1\), \(\ldots\) in plane \(M\) can be arbitrary, \Go{en-9-s3}{§ 3}), and the other, \(u\), is then to be derived by integrating I). To do so, we will try to bring equation I) into a form still better suited to this purpose.

\NFolio{MB1}{528}We can think of \(y\) as eliminated from the equation \(u=f(x, y)\) by means of the equation \(t=F(x, y)\). This makes \(u\) a function of \(t\), \(x\), and then
\[du=u_tdt+u_xdx=u_t(t_xdx+t_ydy)+u_xdx.\]
On this view, therefore, we must replace the earlier \(u_x\) and \(u_y\), for which \(u\) was treated directly as a function of \(x\), \(y\), by \(u_tt_x+u_x\) and \(u_tt_y\) respectively. On substituting these expressions, equation I) reduces to
\[-t_yu_x=m.\]
But this gives
\[u_xdx=-\frac{mdx}{t_y},\]
and if we use the equation \(t=F(x, y)\) to express \(t_y\) as a function of \(x\), \(t\) and then integrate with \(t\) held constant, we get
\[u=Q+\varphi t,\]
where
\[Q=-m\int\frac{dx}{t_y}\]
and \(\varphi t\) is an arbitrary function of \(t\). Now substitute in \(Q\) and \(\varphi t\) the value \(F(x, y)\) for \(t\), and we have found \(u\) as a function of \(x\) and \(y\), as required.

In agreement with \Go{en-9-s3}{§ 3}, the arbitrary function \(\varphi t\) can always be chosen so that the \(t\)-axis or any parallel drawn to it, with equation \(u=e\), corresponds to any given curve in plane \(M\). That is, the equation \(e=Q+\varphi t\) is any given equation \(f_1(x, y)=0\) between \(x\) and \(y\). For this we need only eliminate \(x\) and \(y\) from \(Q\) by means of equations \(f_1(x, y)=0\) and \(t=F(x, y)\), and so express \(Q\) as a function of \(t\). In this way we get \(\varphi t=e-Q\) as a known function of \(t\).

\SecKey{9-s6}§ 6. That the arbitrary function added to the particular value \(Q\) of \(u\) must be a function of \(F(x, y)\) or \(t\) can also be seen geometrically as follows. Imagine again the net described in \Go{en-9-s1}{§ 1}, formed by the two systems \(T'\), \(T\), \(\ldots\) and \(U\), \(U'\), \(\ldots\), dividing plane \(N\) into equal rectangular elements. Let the lines \(T\), \(\ldots\) be parallel to the \(t\)-axis, and \(U\), \(\ldots\) parallel to the \(u\)-axis. Let \(P\) and \(Q\) furthermore be two functions of \(x\), \(y\) which, when set equal to \(t\) and \(u\) respectively, give a relation of affinity between \NFolio{MB1}{529}planes \(M\) and \(N\). So if \(u=b\) and \(t=a\) are the equations of one of the straight lines \(T\), \(\ldots\) and one of the straight lines \(U\), \(\ldots\), respectively, then in plane \(M\) the corresponding lines of the systems \(X\), \(\ldots\) and \(Y\), \(\ldots\) have equations \(Q=b\) and \(P=a\).

Now the elements in \(N\) remain equal and keep the same size if we leave the straight lines \(U\), \(\ldots\) unchanged but turn the straight lines \(T\), \(\ldots\) into any equal curves lying parallel to one another, so that the parts of \(U\), \(U_1\), \(\ldots\) falling between any two of these curves are still of the same size as before, when \(T\), \(\ldots\) were straight lines (see \Go{en-9-s2}{§ 2}, 2). Consequently \(M\) and \(N\) will still stand in a relation of affinity and in the same ratio \(1:m\) if we make the lines \(Y\), \(Y_1\), \(\ldots\) correspond to the straight lines \(U\), \(\ldots\) and the lines \(X\), \(\ldots\) correspond to the curves that \(T\), \(\ldots\) have now become.

Now let \(u-\varphi t=0\) be the equation of the curve into which the \(t\)-axis has changed. Then \(u-\varphi t=b\) is the equation of the curve into which any other straight line of the system \(T\), \(\ldots\) with equation \(u=b\) has changed. But to that straight line, and hence to the curve it has now become, there corresponds in \(M\) the curve whose equation is \(Q=b\). Since this holds for every value of the constant \(b\), we now have \(u-\varphi t=Q\) in place of the previous equation \(u=Q\). The equation \(t=P\), on the other hand, is unchanged, since the straight lines \(U\), \(\ldots\) are to correspond as before to the curves \(Y\), \(\ldots\).

Thus if the equations \(t=P\) and \(u=Q\) establish a relation of affinity between \(M\) and \(N\), such a relation still holds, with the same constant ratio between corresponding parts of the areas, if we set \(t=P\) and
\[u=Q+\varphi t=Q+\varphi P.\]

\SecKey{9-s7}§ 7. We will now illustrate the analytic method developed in \Go{en-9-s5}{§ 5} by the examples set out in \Go{en-9-s2}{§ 2}. So \Sp{first} we set
\[t=ax+by+c,\]
so that to the \(u\)-axis and the straight lines parallel to it there corresponds a system of parallels in \(M\), and the distance between any two of the former parallels is proportional to that between the corresponding latter parallels. For at \(t=t'\) and \(t=t''\) the corresponding parallels in \(M\) cut the \(x\)-axis at points that are at distances \NFolio{MB1}{530}\(\frac{t'-c}{a}\) and \(\frac{t''-c}{a}\) from the origin of \(x\), and thus are separated from each other by the segment \(\frac{t''-t'}{a}\), which is proportional to \(t''-t'\).

But from the equation for \(t\) we get \(t_y=b\), and with it
\[Q=-m\int\frac{dx}{b}=-\frac{mx}{b}\]
and
\[u=-\frac{mx}{b}+\varphi t.\]

Suppose we are now asked to determine the function \(\varphi\) so that for \(u=e\) the equation we get becomes \(a_1x+b_1y+c_1=0\), that is, so that a certain parallel to the \(t\)-axis corresponds to a given straight line in \(M\). Eliminating \(y\) from the equation of this straight line and from the equation for \(t\) gives
\[x=\frac{b_1t-cb_1+c_1b}{ab_1-a_1b},\]
and with this
\[\varphi t=e+\frac{m(b_1t-cb_1+c_1b)}{b(ab_1-a_1b)}.\]
Then on substituting the given value of \(t\) into the function \(\varphi\) we have now found, and simplifying, the equation for \(u\) becomes
\[(ab_1-a_1b)(u-e)=m(a_1x+b_1y+c_1).\]
So if we choose \(a_1\) and \(b_1\) so that \(ab_1-a_1b=m\), we get
\[u=a_1x+b_1y+c_1,\]
where \(c_1\) now stands for the earlier \(c_1+e\). Equivalently, for the equations
\[t=ax+by+c,\quad u=a_1x+b_1y+c_1,\]
each element of plane \(M\) is to the corresponding element of plane \(N\) as \(1\) is to \(ab_1-a_1b\), which is also easy to see by elementary means. These are the two fundamental formulas for affinity in the narrower sense between plane figures.

\Sp{Secondly}, let
\[t=\frac{ax}{y}\tag*{\(\alpha\))}\]
be the function of \(x\), \(y\) given for \(t\), so that to every straight line \(t=t'\) parallel to the \(u\)-axis there corresponds a straight line \(t'=\frac{ax}{y}\) passing through the origin of \(x\), \(y\). This happens in such a way that \NFolio{MB1}{531}when the former straight line moves parallel to itself at constant speed, the latter turns about the origin, and its intersection with a line parallel to the \(x\)-axis moves uniformly along that line (for when \(y\) is held constant, \(x\) increases in proportion to \(t'\)). From \(\alpha\)), on eliminating \(y\), it now follows that
\[t_y=-\frac{ax}{y^{2}}=-\frac{t^{2}}{ax},\]
and hence
\[Q=m\int\frac{ax}{t^{2}}dx=\frac{max^{2}}{2t^{2}}=\frac{my^{2}}{2a}\]
and
\[u=\frac{my^{2}}{2a}+\varphi t.\]

In agreement with \Go{en-9-s2}{§ 2}, 3, let the function \(\varphi\) now be determined so that the parallel \(y=b\) to the \(x\)-axis corresponds to the parallel \(u=e\) to the \(t\)-axis. With these values of \(u\) and \(y\) we get
\[e=\frac{mb^{2}}{2a}+\varphi t,\]
and therefore
\[u-e=\frac{m}{2a}(y^{2}-b^{2}),\]
or simply
\[u=\frac{m}{2a}y^{2}\tag*{\(\beta\))}\]
if we make the \(x\)-axis correspond to the \(t\)-axis. Now if \(a\) is positive, to each positive \(u\) there belong two equal and opposite values of \(y\), while for a negative \(u\), \(y\) becomes imaginary. That is, only the points on the positive side of the \(t\)-axis have corresponding points in \(M\), and to each of the former there correspond two of the latter, which by \(\alpha\)) have the origin of \(x\), \(y\) midway between them, all just as we already noted in \Go{en-9-s2}{§ 2}.

From \(\alpha\)) and \(\beta\)) together it also follows that \(tu=\frac{1}{2}mxy\). Thus to a hyperbola in \(N\) with the \(t\)- and \(u\)-axes as asymptotes, or more precisely to the half of that hyperbola on the positive side of the \(t\)-axis, there corresponds a complete hyperbola in \(M\) between the \(x\)- and \(y\)-axes as asymptotes. The power of the latter hyperbola is to the power of the former as \(1:\frac{1}{2}m\).

\Sp{Thirdly}, as in the previous example, let a straight line through the origin of \(x\), \(y\) correspond to each parallel to the \(u\)-axis, but let the angle the former makes with the \(y\)-axis be proportional \NFolio{MB1}{532}to the distance of that parallel from the \(u\)-axis, so that
\[t=a\operatorname{arc}\operatorname{tang}\frac{x}{y}.\]
It follows that
\[t_y=-\frac{ax}{x^{2}+y^{2}}=-\frac{a}{x}\left(\sin\frac{t}{a}\right)^{2}\]
and
\[\begin{gathered}Q=m\int\frac{1}{a}\left(\operatorname{cosec}\frac{t}{a}\right)^{2}xdx=\frac{m}{2a}\left(\operatorname{cosec}\frac{t}{a}\right)^{2}x^{2}=\frac{m}{2a}(x^{2}+y^{2}),\\ u=\frac{m}{2a}(x^{2}+y^{2})+\varphi t.\end{gathered}\]

Now let a circle drawn from the origin of \(x\), \(y\) with \(b\) as radius correspond to the \(t\)-axis, so that \(u=0\) and \(x^{2}+y^{2}=b^{2}\) are equations of corresponding lines. This gives
\[0=\frac{m}{2a}b^{2}+\varphi t\]
and thus
\[u=\frac{m}{2a}(x^{2}+y^{2}-b^{2}).\]

On this assumption, then, as we already foresaw in \Go{en-9-s2}{§ 2}, 4, every parallel to the \(t\)-axis also corresponds to a circle whose center is the origin of \(x\), \(y\). The formulas here will also be found to confirm the other properties noted there.

If the \(t\)-axis is to correspond to a parallel to the \(x\)-axis, so that the straight line \(u=0\) also corresponds to a straight line \(y=b\), then first, using the equations for \(t\) and \(u\), we set \(u\) and \(y\) to \(0\) and \(b\) respectively and eliminate \(x\) from them. This gives
\[\varphi t=-\frac{m}{2a}b^{2}\left(\sec\frac{t}{a}\right)^{2}=-\frac{m}{2a}b^{2}\frac{x^{2}+y^{2}}{y^{2}},\]
and thus
\[u=\frac{m}{2a}\frac{y^{2}-b^{2}}{y^{2}}(x^{2}+y^{2}).\]
Accordingly, every parallel to the \(t\)-axis has a line of the fourth order in \(M\) as its counterpart.

\SecKey{9-s8}§ 8. Problems of this kind can be posed more generally still if we take a given system of lines in \(N\) of the kind described in \Go{en-9-s3}{§ 3}, in place of the straight lines parallel to the \(u\)-axis specifically, and assign to it a like system in \(M\). Let the system in \(N\) \NFolio{MB1}{533}be expressed by the equation \(F(t, u)=c\), where \(c\) is constant for one and the same line of the system and varies from one line to another. The line in \(M\) corresponding to each fixed value of \(c\), and thus to each particular line of the system in \(N\), will have an equation relating \(x\), \(y\) and \(c\), to which we can therefore give the form \(f(x, y)=c\). We will thus be able to express the given relation between \(M\) and \(N\) by an equation like
\[p=q,\tag*{1)}\]
where \(p\) and \(q\) are given functions, the former of \(x\), \(y\) and the latter of \(t\), \(u\). What remains is to find a second equation between \(x\), \(y\), \(t\), \(u\) which, in combination with the first, gives \(t\) and \(u\) as functions of \(x\), \(y\) that satisfy the fundamental equation I).

To this end, differentiate 1) with respect to the independent variables \(x\) and \(y\). We get the two equations
\[\begin{aligned}p_x&=q_tt_x+q_uu_x\\ p_y&=q_tt_y+q_uu_y\end{aligned},\]
and from these together with I) we get
\[\EqKey{en-eq-2225-2}p_xu_y-p_yu_x=mq_t.\tag*{2)}\]

Now since \(p\) and \(u\) are both functions of \(x\), \(y\), \(u\) can also be regarded as a function of \(x\) and \(p\). Then, as in \Go{en-9-s5}{§ 5}, we have to replace \(u_x\) and \(u_y\) by \(u_x+u_pp_x\) and \(u_pp_y\) respectively. But this turns equation \Go{en-eq-2225-2}{2)} into the simpler equation
\[-p_yu_x=mq_t,\]
and hence
\[\EqKey{en-eq-2226-3}-\frac{u_xdx}{q_t}=\frac{mdx}{p_y}.\tag*{3)}\]

Like \(p\) and \(q\), the partial derivatives \(p_y\) and \(q_t\) are originally functions of \(x\), \(y\) and \(t\), \(u\) respectively. Now use the given equations for \(p\) and \(q\) to express them instead as functions of \(x\), \(p\) and \(u\), \(q\) respectively, or \(u\), \(p\) for the latter, since \(p=q\). With this, and since \(u_x\) is now to be regarded as a function of \(x\), \(p\), we can integrate differential equation \Go{en-eq-2226-3}{3)} by treating \(p\) as constant. This gives
\[\EqKey{en-eq-2227-4}-\int\frac{du}{q_t}=m\int\frac{dx}{p_y}+\varphi p,\tag*{4)}\]
\NFolio{MB1}{534}an equation of the form
\[F(u, x, p)=\varphi p,\]
where \(F\) is a known function and \(\varphi\) an arbitrary function. In it we need only substitute for \(p\) its expression in terms of \(x\) and \(y\) to express \(u\) in terms of \(x\) and \(y\) as required.

Here, just as above (\Go{en-9-s5}{§ 5}), we can in general determine the arbitrary function \(\varphi\) by requiring a given line \(u=f_1t\) in \(M\) to correspond to any given line \(y=fx\) in \(N\), provided these lines are not themselves included in the two systems of corresponding lines initially given. For using these equations to eliminate \(y\) and \(u\) from \(p\), \(q\) and from equation \Go{en-eq-2227-4}{4)}, which we found by integrating, gives
\[p=F_1x,\quad q=p=F_2t,\quad \varphi p=F_3(t, x, p).\]
If we then use the first two of these equations to remove \(x\) and \(t\) from the third, we get \(\varphi p\) equal to a known function of \(p\).

\SecKey{9-s9}§ 9. We can also arrive at the integral formula \Go{en-eq-2227-4}{4)} of the preceding section directly from the simpler formula in \Go{en-9-s5}{§ 5}, without going back to the fundamental equation I). Let \(p=q\) again be the given equation between two systems of corresponding lines in \(M\) and \(N\). Imagine adding a third plane \(O\) with rectangular coordinates \(v\), \(w\), standing in a relation of affinity to planes \(M\) and \(N\) in such a way that one and the same point \((v, w)\) in \(O\) corresponds to any two corresponding points \((x, y)\) and \((t, u)\) in \(M\) and \(N\). Thus one and the same line in \(O\) also corresponds to any two corresponding lines in \(M\) and \(N\), such as \(p=a\) and \(q=a\). Let \(v=a\), a parallel to the \(w\)-axis, be the line in \(O\) corresponding to the lines \(p=a\), \(q=a\) for every value of \(a\). Then \(v=p\) and \(v=q\), so the one coordinate \(v\) in \(O\) is given as a function of \(x\), \(y\) with respect to plane \(M\) and as a function of \(t\), \(u\) with respect to \(N\). If we now stipulate that every element in \(O\) is to stand to the corresponding element in \(M\) as \(n:1\), and therefore to the corresponding element in \(N\) as \(n:m\), we can also find the other coordinate \(w\) by \Go{en-9-s5}{§ 5}, as a function of \(x\), \(y\) in the one case and of \(t\), \(u\) in the other, namely
\[w=-n\int\frac{dx}{p_y}+\varphi_1p,\quad w=-\frac{n}{m}\int\frac{dt}{q_u}+\varphi_2q.\]
\NFolio{MB1}{535}This gives
\[\int\frac{dt}{q_u}-m\int\frac{dx}{p_y}=\frac{m}{n}(\varphi_2q-\varphi_1p)=\varphi p,\]
since \(p=q\). In this formula, before integrating, we are to express \(p_y\) in terms of \(p\) and \(x\) and \(q_u\) in terms of \(q\) and \(t\). In the integration itself we take \(p=q\) as constant, and afterward we substitute for \(p\) and \(q\) the given function of \(x\) and \(y\) that defines \(p\). This gives us first of all \(t\) as a function of \(x\), \(y\).

Formula \Go{en-eq-2227-4}{4)} of the preceding section gave us \(u\) as a function of \(x\), \(y\). But it is easy to reduce one formula to the other. For since we treat \(q\) as a constant when integrating, we have
\[q_tdt+q_udu=0,\]
and therefore
\[\int\frac{dt}{q_u}=-\int\frac{du}{q_t},\]
which shows that the two formulas are identical. For the same reason, we can also exchange \(\int\frac{dx}{p_y}\) for \(-\int\frac{dy}{p_x}\) in either formula.

\SecKey{9-s10}§ 10. To add an example of the more general problem we have just considered, let
\[2mxy=t^{2}-u^{2}\tag*{\(\alpha\))}\]
be the given equation. Then hyperbolas in \(M\) having the coordinate axes as asymptotes correspond to equilateral hyperbolas in \(N\) whose principal axes lie along the coordinate axes. We therefore have
\[p=2mxy,\quad q=t^{2}-u^{2},\]
and hence
\[\begin{gathered}p_y=2mx,\quad q_t=2t=2\sqrt{q+u^{2}},\quad q_u=-2u=-2\sqrt{t^{2}-q},\\ m\int\frac{dx}{p_y}=\frac{1}{2}\log x,\quad \int\frac{du}{q_t}=\frac{1}{2}\log(u+\sqrt{q+u^{2}})=\frac{1}{2}\log(t+u),\\ \int\frac{dt}{q_u}=-\frac{1}{2}\log(t+\sqrt{t^{2}-q})=-\frac{1}{2}\log(t+u).\end{gathered}\]
\NFolio{MB1}{536}So whether we use the formula of \Go{en-9-s8}{§ 8} or that of \Go{en-9-s9}{§ 9}, we get
\[x(t+u)=\varphi p.\tag*{\(\beta\))}\]

To determine the function \(\varphi\), let the straight line \(u=bt\) in \(N\) correspond to the straight line \(y=ax\) in \(M\). This gives
\[p=2max^{2},\quad q=(1-b^{2})t^{2},\quad \varphi p=(1+b)xt,\]
and therefore, since \(q=p\),
\[\varphi p=\frac{p}{\sqrt{2ma}}\sqrt{\frac{1+b}{1-b}}.\]
Substituting this value of \(\varphi p\) in \(\beta\)) and putting \(2mxy\) for \(p\), we get
\[y=(t+u)\sqrt{\frac{a(1-b)}{2m(1+b)}},\]
and from this together with \(\alpha\)) we get
\[x=(t-u)\sqrt{\frac{1+b}{2ma(1-b)}}.\]
These are two equations of the first degree between \(x\), \(y\), \(t\), \(u\), so with the choice we made for \(\varphi\), affinity in the narrower sense holds between the two planes.

\SecKey{9-s11}§ 11. We will now examine the affinity of figures in space, and do so at once by analysis. Let \(x\), \(y\), \(z\) be the rectangular coordinates of a point in space \(M\), and \(t\), \(u\), \(v\) the rectangular coordinates of the corresponding point in space \(N\). Each of the latter three is thus a certain function of the former three, and conversely. Accordingly, to the point
\[\begin{array}{lll}(x, y, z)&\text{there corresponds the point}&(t, u, v),\\ (x+dx, y, z)&\text{-}\quad\text{-}&(t+t_xdx, u+u_xdx, v+v_xdx),\\ (x, y+dy, z)&\text{-}\quad\text{-}&(t+t_ydy, u+u_ydy, v+v_ydy),\\ (x, y, z+dz)&\text{-}\quad\text{-}&(t+t_zdz, u+u_zdz, v+v_zdz).\end{array}\]
Now the tetrahedron formed by the four points in \(M\) has volume \(=\frac{1}{6}dxdydz\), and the tetrahedron with the 4 corresponding points in \(N\) as its vertices has volume
\[=\frac{1}{6}dxdydz[v_x(t_yu_z-t_zu_y)+v_y(t_zu_x-t_xu_z)+v_z(t_xu_y-t_yu_x)].\]
Thus if the points of the two spaces are to correspond in such a way that any two corresponding elements of volume in \(M\) and \(N\) stand in the constant ratio \(1:m\), the equation expressing the condition, \NFolio{MB1}{537}and thus the fundamental equation for affinity of figures in space, is
\[v_x(t_yu_z-t_zu_y)+v_y(t_zu_x-t_xu_z)+v_z(t_xu_y-t_yu_x)=m.\tag*{II)}\]
As above (\Go{en-9-s4}{§ 4}), we can observe here that on the assumption that an element in \(M\) stands to the corresponding element in \(N\) as \(1:m\), an element in \(N\) must stand to the corresponding element in \(M\) in the ratio \(1:\frac{1}{m}\). So, taking \(x\), \(y\), \(z\) as functions of \(t\), \(u\), \(v\), we must have
\[z_t(x_uy_v-x_vy_u)+z_u(x_vy_t-x_ty_v)+z_v(x_ty_u-x_uy_t)=\frac{1}{m},\]
and consequently always
\[[v_x(t_yu_z-t_zu_y)+\ldots][z_t(x_uy_v-x_vy_u)+\ldots]=1,\]
however \(t\), \(u\), \(v\) may depend on \(x\), \(y\), \(z\).

It may be worth adding the analytic proof of this formula as well, since it brings to light some relations among the partial derivatives used here which might also be of use elsewhere.

Set the first factor on the left of the equation to be proved equal to \(m\) as before, and the second equal to \(m_1\). Now we have
\[\begin{aligned}dt&=t_xdx+t_ydy+t_zdz,&\quad dx&=x_tdt+x_udu+x_vdv,\\ du&=u_xdx+u_ydy+u_zdz,&\quad dy&=y_tdt+y_udu+y_vdv,\\ dv&=v_xdx+v_ydy+v_zdz,&\quad dz&=z_tdt+z_udu+z_vdv.\end{aligned}\]
Eliminating \(dy\) and \(dz\) from the three equations on the left gives
\[mdx=(u_yv_z-u_zv_y)dt+(v_yt_z-v_zt_y)du+(t_yu_z-t_zu_y)dv.\]
If we set this result beside the first equation on the right, comparing the coefficients of \(dx\) and \(dv\) gives
\[t_yu_z-t_zu_y=mx_v.\]
In like manner we find
\[t_zu_x-t_xu_z=my_v,\]
and if we go the other way, from the three equations on the right to those on the left,
\[x_uy_v-x_vy_u=m_1t_z,\quad x_vy_t-x_ty_v=m_1u_z.\]
It is also easy to see how to add 14 more analogous equations to the four we have found, \NFolio{MB1}{538}making 18 in all, corresponding to the 18 partial derivatives\Fn{Still other remarkable relations turn up if we substitute the values of \(dx\), \(dy\), \(dz\) into those of \(dt\), \(du\), \(dv\), and conversely, and then set the coefficient of each of the three other differentials to zero in each case. The relations are
\[\begin{aligned}t_xx_t+t_yy_t+t_zz_t&=1,&\quad x_tt_x+x_uu_x+x_vv_x&=1,\\ t_xx_u+t_yy_u+t_zz_u&=0,&\quad x_tt_y+x_uu_y+x_vv_y&=0,\\ t_xx_v+t_yy_v+t_zz_v&=0,&\quad x_tt_z+x_uu_z+x_vv_z&=0,\end{aligned}\]
etc. We see at once that they are entirely analogous to those between the cosines of the angles between axes when coordinates are transformed in space.}.

Further, eliminating \(dz\) from the first two equations on the left above and \(dv\) from the first two on the right gives
\[\begin{aligned}u_zdt-t_zdu&=(t_xu_z-t_zu_x)dx+(t_yu_z-t_zu_y)dy\\ &=-my_vdx+mx_vdy,\\ y_vdx-x_vdy&=(x_ty_v-x_vy_t)dt+(x_uy_v-x_vy_u)du\\ &=-m_1u_zdt+m_1t_zdu.\end{aligned}\]

Now since the independent quantities \(dx\) and \(dy\) determine neither \(dt\) by itself nor \(du\) by itself, the coefficients of \(dx\), \(dy\), \(dt\), \(du\) must stand in the same ratios to one another in the two equations we have just found. It follows, for example by comparing the coefficients of \(dx\) and \(dt\), that \(mm_1=1\), as was to be proved.

\SecKey{9-s12}§ 12. As for integrating equation II) to express \(t\), \(u\), \(v\) as functions of \(x\), \(y\), \(z\), this integration cannot be carried out until we are given two of these functions, or in general two equations, each between a function of \(t\), \(u\), \(v\) and a function of \(x\), \(y\), \(z\). Let us start with the simpler case and take \(t\) and \(u\) as known functions of \(x\), \(y\), \(z\), then use equation II) to try to determine the still unknown function \(v\).

But we can greatly simplify equation II) for this purpose in much the same way as we did with I) in \Go{en-9-s5}{§ 5}. Imagine using the given equations for \(t\) and \(u\) to eliminate \(y\) and \(z\) from the still unknown equation for \(v\). Then \(v\) becomes a function of \(x\), \(t\), \(u\), and so
\[\begin{gathered}dv=v_xdx+v_tdt+v_udu\\ =v_xdx+v_t(t_xdx+t_ydy+t_zdz)+v_u(u_xdx+u_ydy+u_zdz)\end{gathered}.\]
\NFolio{MB1}{539}On this view, therefore, we must replace \(v_x\), \(v_y\), \(v_z\) in II) by
\[v_x+v_tt_x+v_uu_x,\quad v_tt_y+v_uu_y,\quad v_tt_z+v_uu_z\]
respectively. This, however, reduces equation II) to
\[v_x(t_yu_z-t_zu_y)=m,\]
where the expression in parentheses is a known function of \(x\), \(y\), \(z\) and can therefore also be expressed as a function of \(x\), \(t\), \(u\) by means of the equations for \(t\) and \(u\). If we do this and treat \(t\) and \(u\) as constant, then because \(v\) is now to be regarded as a function of \(x\), \(t\), \(u\), we have \(v_xdx=dv\). If we set
\[m\int\frac{dx}{t_yu_z-t_zu_y}=R,\]
this gives
\[v=R+\varphi(t, u),\]
and thus we have found \(v\) as a function of \(x\), \(t\), \(u\), and therefore also of \(x\), \(y\), \(z\).

The arbitrary function \(\varphi\) here can always be determined so that an arbitrary surface \(z=F(x, y)\) in \(M\) corresponds to any plane \(v=a\) parallel to the plane of \(t\), \(u\), or more generally to any given surface \(v=f(t, u)\) in \(N\). For if \(P\) and \(Q\) denote the given functions of \(x\), \(y\), \(z\) that give \(t\) and \(u\), we need only eliminate the three variables \(x\), \(y\), \(z\) from the four equations
\[t=P,\quad u=Q,\quad z=F(x, y),\quad f(t, u)=R+\varphi(t, u),\]
and in this way we get \(\varphi(t, u)\) equal to a known function of \(t\) and \(u\).

\SecKey{9-s13}§ 13. The following geometric considerations may give a clearer view of the problem we have just considered. In assuming that \(t\) and \(u\) are given functions of \(x\), \(y\), \(z\), we are taking as given two systems of surfaces in space \(M\) which are to correspond to two systems of surfaces in space \(N\) parallel to the plane of \(u\), \(v\) and the plane of \(t\), \(v\) respectively. Imagine the planes of each of the latter two systems at equal infinitesimal distances from one another. Together with a third system of planes parallel to the plane of \(t\), \(u\) and likewise following one another at equal infinitesimal distances, they divide space \(N\) into equal right-angled elements. Our task now is to find, for the third system of planes, a third system of surfaces in \(M\) which cut across the infinitesimally thin four-sided prisms, in general curved, into which space \(M\) is divided by the first two systems of surfaces. They thus \NFolio{MB1}{540}divide the prisms into elements of parallelepipedal form, equal to one another and standing to the elements in \(N\) in a given ratio \(1:m\). One of the surfaces of this third system can evidently be chosen at will. But once it has been determined, all the other surfaces of the system are determined with it.

A geometric argument like the one above (\Go{en-9-s6}{§ 6}) can also make clear that the arbitrary function which for this reason is added to the value of \(v\) is a function of \(t\), \(u\). For suppose we have already found for \(t\), \(u\), \(v\) three functions \(P\), \(Q\), \(R\) of \(x\), \(y\), \(z\) satisfying the condition of affinity. Neither the relation of affinity between the two spaces nor the ratio \(1:m\) changes if, in \(N\), we replace the plane of \(t\), \(u\) and the planes \(v=c\) parallel to it, which correspond to the surfaces \(R=c\) in \(M\), by a system of arbitrarily curved surfaces parallel to one another. If \(v=\varphi(t, u)\) is the equation of the surface into which the plane of \(t\), \(u\) itself has changed, then \(v=c+\varphi(t, u)\) is the equation of the surface that has taken the place of the plane \(v=c\). Thus the surface in \(N\) corresponding to the surface \(R=c\) is now given by \(v=c+\varphi(t, u)\). Since \(c\) can have any constant value, the equation \(v=R+\varphi(t, u)\) therefore takes the place of \(v=R\).

\SecKey{9-s14}§ 14. More generally still, in place of equations \(t=P\), \(u=Q\) we can take two equations
\[\EqKey{en-eq-2243-1}p=q\tag*{1)}\]
and
\[\EqKey{en-eq-2243-2}p'=q',\tag*{2)}\]
where \(p\) and \(p'\) represent given functions of \(x\), \(y\), \(z\), and \(q\) and \(q'\) given functions of \(t\), \(u\), \(v\). Then for two systems of surfaces in \(M\) we know the corresponding systems of surfaces in \(N\) in general. The relation of affinity between the two spaces will be fully determined if we can also specify the corresponding surfaces in \(M\) for any third system of surfaces in \(N\), taking again for simplicity the system of planes parallel to the plane of \(t\), \(u\). That is, it will be determined if we know \(v\) as a function of \(x\), \(y\), \(z\). But this function can be found from the two given equations \Go{en-eq-2243-1}{1)} and \Go{en-eq-2243-2}{2)} as follows.

Differentiating 1) and \Go{en-eq-2243-2}{2)} in succession with respect to \(x\), \(y\), \(z\) gives
\[\EqKey{en-eq-2244-3}p_x=q_tt_x+q_uu_x+q_vv_x,\tag*{3)}\]
\[\EqKey{en-eq-2244-4}p_y=q_tt_y+q_uu_y+q_vv_y,\tag*{4)}\]
\NFolio{MB1}{541}\[\EqKey{en-eq-2244-5}p_z=q_tt_z+q_uu_z+q_vv_z,\tag*{5)}\]
\[\EqKey{en-eq-2244-6}p'_x=q'_tt_x+q'_uu_x+q'_vv_x,\tag*{6)}\]
\[\EqKey{en-eq-2244-7}p'_y=q'_tt_y+q'_uu_y+q'_vv_y,\tag*{7)}\]
\[\EqKey{en-eq-2244-8}p'_z=q'_tt_z+q'_uu_z+q'_vv_z.\tag*{8)}\]

These 6 equations are to be used to eliminate from II) the 6 derivatives \(t_x\), \(t_y\), \(t_z\), \(u_x\), \(u_y\), \(u_z\), which no longer enter into the calculation. To carry out the elimination, form from \Go{en-eq-2244-4}{4)}, \Go{en-eq-2244-5}{5)}, \Go{en-eq-2244-7}{7)}, \Go{en-eq-2244-8}{8)} the equation
\[\begin{gathered}(p_y-q_vv_y)(p'_z-q'_vv_z)-(p_z-q_vv_z)(p'_y-q'_vv_y)\\ =(q_tq'_u-q_uq'_t)(t_yu_z-t_zu_y).\end{gathered}\tag*{9)}\]

In the same way, derive an equation 10) from \Go{en-eq-2244-5}{5)}, \Go{en-eq-2244-3}{3)}, \Go{en-eq-2244-8}{8)}, \Go{en-eq-2244-6}{6)}, and an equation 11) from \Go{en-eq-2244-3}{3)}, \Go{en-eq-2244-4}{4)}, \Go{en-eq-2244-6}{6)}, \Go{en-eq-2244-7}{7)}. If we now add 9), 10), 11) after first multiplying them by \(v_x\), \(v_y\), \(v_z\) respectively, then using II) and simplifying gives
\[\EqKey{en-eq-2246-12}\begin{gathered}v_x(p_yp'_z-p_zp'_y)+v_y(p_zp'_x-p_xp'_z)+v_z(p_xp'_y-p_yp'_x)\\ =m(q_tq'_u-q_uq'_t),\end{gathered}\tag*{12)}\]
the equation between partial derivatives that we were looking for. We can simplify it by a procedure like the one we have already used several times. For since \(v\), \(p\) and \(p'\) are functions of \(x\), \(y\), \(z\), \(v\) can also be viewed as a function of \(x\), \(p\), \(p'\). But then we are to replace the previous
\[\begin{array}{llr}v_x&\text{by}&v_x+v_pp_x+v_{p'}p'_x,\\ v_y&\text{-}\quad\text{-}&v_pp_y+v_{p'}p'_y,\\ v_z&\text{-}\quad\text{-}&v_pp_z+v_{p'}p'_z.\end{array}\]
With these substitutions \Go{en-eq-2246-12}{12)} reduces to
\[v_x(p_yp'_z-p_zp'_y)=m(q_tq'_u-q_uq'_t).\tag*{13)}\]

Now use the 4 equations giving \(p\) and \(p'\) as functions of \(x\), \(y\), \(z\) and \(q\) and \(q'\) as functions of \(t\), \(u\), \(v\) to express \(p_yp'_z-p_zp'_y\) in terms of \(x\), \(p\), \(p'\), and \(q_tq'_u-q_uq'_t\) in terms of \(v\), \(q\), \(q'\). If in integrating we treat \(p\), \(p'\) and the equal quantities \(q\), \(q'\) as constant, so that \(v\) varies only with \(x\), we get the finite result
\[\EqKey{en-eq-2247-14}\int\frac{dv}{q_tq'_u-q_uq'_t}=m\int\frac{dx}{p_yp'_z-p_zp'_y}+\varphi(p, p').\tag*{14)}\]

Instead of taking \(x\) and \(v\) as variables in the integration we must obviously be able to choose any other two coordinates as variables, one from \(x\), \(y\), \(z\) and the other from \(t\), \(u\), \(v\). \NFolio{MB1}{542}The necessary change to the last formula can be made in much the same way as above (end of \Go{en-9-s9}{§ 9}), without having to go back to where it came from. For since \(q\) and \(q'\) are treated as constant in the integration, we have
\[\begin{aligned}q_tdt+q_udu+q_vdv&=0,\\ q'_tdt+q'_udu+q'_vdv&=0,\end{aligned}\]
and therefore
\[dt:du:dv=q_uq'_v-q_vq'_u:q_vq'_t-q_tq'_v:q_tq'_u-q_uq'_t\]
and
\[\int\frac{dt}{q_uq'_v-q_vq'_u}=\int\frac{du}{q_vq'_t-q_tq'_v}=\int\frac{dv}{q_tq'_u-q_uq'_t}.\]
In this last line, the equations for \(q\) and \(q'\) are to be used to express the partial derivatives as functions of \(q\), \(q'\), \(t\) in the first integral, of \(q\), \(q'\), \(u\) in the second, and of \(q\), \(q'\), \(v\) in the third. Now these three integrals are equal to one another, or more precisely differ only by constants which, since \(q\) and \(q'\) are taken as constant here, can also be functions of \(q\) and \(q'\). In the very same way the integral with respect to \(x\) can be changed to one with respect to \(y\) or \(z\).

Finally, to determine the arbitrary function \(\varphi(p, p')\), let \(z=F(x, y)\) and \(v=f(t, u)\) be given equations of two surfaces that are to correspond to one another, as in \Go{en-9-s12}{§ 12}. Use \(z=F(x, y)\) and the two equations giving \(p\) and \(p'\) in terms of \(x\), \(y\), \(z\) to express \(x\) in terms of \(p\) and \(p'\). Likewise, use \(v=f(t, u)\) and the two equations for \(q\) and \(q'\) to express \(v\) in terms of \(q\) and \(q'\). Then equation \Go{en-eq-2247-14}{14)} makes \(\varphi(p, p')\) equal to a known function of \(p\), \(p'\), \(q\), \(q'\), and thus also of \(p\), \(p'\) alone, because \(q=p\) and \(q'=p'\).

\SecKey{9-s15}§ 15. \Sp{Example}. Let the given equations of the two corresponding systems of surfaces be
\[\EqKey{en-eq-2250-1}p=\frac{yz}{x}=at+bu+cv=q\tag*{1)}\]
and
\[\EqKey{en-eq-2250-2}p'=\frac{zx}{y}=a't+b'u+c'v=q'.\tag*{2)}\]
It follows that
\[\begin{gathered}p_y=\frac{z}{x},\quad p'_z=\frac{x}{y},\quad p_z=\frac{y}{x},\quad p'_y=-\frac{zx}{y^{2}},\\ q_t=a,\quad q'_u=b',\quad q_u=b,\quad q'_t=a',\end{gathered}\]
hence
\[p_yp'_z-p_zp'_y=\frac{2z}{y}=\frac{2p'}{x},\quad q_tq'_u-q_uq'_t=ab'-a'b\]
and \NFolio{MB1}{543}\[\begin{gathered} \int\frac{dx}{p_yp'_z-p_zp'_y}=\frac{1}{4}\frac{x^2}{p'}=\frac{1}{4}\frac{xy}{z}, \\ \int\frac{dv}{q_tq'_u-q_uq'_t}=\frac{v}{ab'-a'b}, \end{gathered}\]
and the finite equation becomes
\[\EqKey{en-eq-2250-3}\frac{mxy}{4z}=\frac{v}{ab'-a'b}+\varphi(p,p'). \tag*{3)}\]

As noted before, we can also substitute the integral with respect to \(t\) or that with respect to \(u\) for the integral with respect to \(v\). These integrals are
\[\frac{t}{bc'-b'c}\text{ and }\frac{u}{ca'-c'a}.\]
A short calculation shows that these three integrals with respect to \(v\), \(t\), \(u\) differ from one another only by functions of \(q\) and \(q'\). Indeed, setting \(bc'-b'c=\alpha\), \(ca'-c'a=\beta\), \(ab'-a'b=\gamma\) for brevity, we find
\[\frac{v}{\gamma}-\frac{t}{\alpha}=\frac{bq'-b'q}{\gamma\alpha},\quad \frac{t}{\alpha}-\frac{u}{\beta}=\frac{cq'-c'q}{\alpha\beta}.\]
If equation \Go{en-eq-2250-3}{3)} is therefore to take a form
\[\frac{xy}{z}=a''t+b''u+c''v\]
analogous to equations \Go{en-eq-2250-1}{1)} and \Go{en-eq-2250-2}{2)}, and if accordingly, as already follows from \Go{en-eq-2250-1}{1)} and \Go{en-eq-2250-2}{2)},
\[\varphi(p,p')=\varphi(q,q')\]
is to be a linear function of \(q\), \(q'\), then we can also write equation \Go{en-eq-2250-3}{3)} as
\[\frac{xy}{z}=\frac{4v}{m\gamma}+g\left(\frac{v}{\gamma}-\frac{t}{\alpha}\right)+h\left(\frac{t}{\alpha}-\frac{u}{\beta}\right).\]

Comparing this last form with the one just proposed gives
\[a''=\frac{h-g}{\alpha},\quad b''=-\frac{h}{\beta},\quad c''=\frac{4+mg}{m\gamma}.\]
From this, eliminating the coefficients \(g\) and \(h\) that we introduced gives
\[\alpha a''+\beta b''+\gamma c''=\frac{4}{m},\]
that is,
\[\EqKey{en-eq-2252-4}(bc'-b'c)a''+(ca'-c'a)b''+(ab'-a'b)c''=\frac{4}{m}. \tag*{4)}\]
\NFolio{MB1}{544}The three equations
\[\begin{aligned} \frac{yz}{x}&=at+bu+cv, \\ \frac{zx}{y}&=a't+b'u+c'v, \\ \frac{xy}{z}&=a''t+b''u+c''v, \end{aligned}\]
therefore always establish a relation of affinity between the space of \(x\), \(y\), \(z\) and that of \(t\), \(u\), \(v\), whatever the values of the constants \(a\), \(b\), \(\ldots\), \(c''\) may be. The ratio \(1:m\) between any two corresponding parts of the two spaces is given by equation \Go{en-eq-2252-4}{4)}.

If, for example, we set
\[b=c=c'=a'=a''=b''=0\text{ and }a=b'=c''=1,\]
the equations become
\[\frac{yz}{x}=t,\quad \frac{zx}{y}=u,\quad \frac{xy}{z}=v,\]
so
\[x=\sqrt{uv},\quad y=\sqrt{vt},\quad z=\sqrt{tu}\]
and \(m=4\). That is, each part of the space of \(t\), \(u\), \(v\) is then four times the corresponding part of the space of \(x\), \(y\), \(z\).

\selectlanguage{english}\frenchspacing
\UnitStart{10}{No. 10}{10. On the Composition of Infinitesimal Rotations (1838)}
\Source{\emph{Crelle’s Journal}~18 (1838). \emph{Gesammelte Werke}~I (1885), pp.~545--570}
\PaperTitle{\NFolio{MB1}{545}On the Composition of Infinitesimal Rotations.}
\Center{[Crelle's Journal 1838, vol. 18, p. 189--212.]}
\NFolio{MB1}{547}This paper on the composition of infinitesimal rotations takes further what I said on the subject in my recently published Lehrbuch der Statik (\GoV{III}{en-1.1-s183}{§ 183}). There the long familiar proposition\Fn{According to \Sp{Ide}, System der reinen und angewandten Mechanik fester Körper, preface, p. XIV, the discovery of this proposition goes back to Italy.} that infinitesimal rotations about axes intersecting at a point can be combined into a resultant rotation by the same law as forces is first proved by the analytic method ordinarily used up to now. With little effort we then conclude from this that in all other cases, too, rotations can be composed and resolved in just the same way as forces. Finally, attention is drawn to the thoroughgoing reciprocal relation between forces and rotations, and it is shown how the theory of the static moments of forces, and with it all the remarkable propositions found so far in that theory, apply in full to rotations.

Apart from going into more detail and adding examples and some geometric propositions inferred from them, the account I give here differs from the earlier one chiefly in that I used analysis there and have used construction here. What led me to do so was the thought that a purely geometric treatment is best suited to a subject that belongs wholly to geometry, and indeed to its elementary part. If I have managed by this route to develop the subject more simply than usual, it is especially because I have introduced the theory of rotations by looking at two equal but opposite rotations about \NFolio{MB1}{548}parallel axes, just as the theory of the composition of forces is greatly simplified by giving the theory of so-called couples first\Fn{See Crelle's Journal, vol. 7, p. 205.}.

\SecKey{10-s1}§ 1. The simplest motions a body can undergo, and from which all the others can be regarded as composed, are rotation about an axis that remains fixed and parallel translation. Or we can count rotation alone, since a parallel translation can be viewed as a rotation about an axis at infinity. So if two different positions of a body are given, it must always be possible to bring it from one position to the other by rotations about certain axes.

It is now easy to show that \Sp{two rotations} are always enough for this. Let \(A\), \(B\), \(C\) (\Go{en-fig-MB1_548.1}{Fig. 1}) be any three points of the body in one position that do not lie on a straight line, and \(A'\), \(B'\), \(C'\) the positions of those points in the other position of the body, so that \(ABC\) and \(A'B'C'\) are two equal and similar triangles. The position of a body is completely determined by the positions occupied by three of its points that do not lie on a straight line. The body will therefore have been brought from one position to the other once one of the two triangles \(ABC\) and \(A'B'C'\) has been brought into coincidence with the other. To this end, bisect the line \(AA'\) by a plane \(a\) cutting it normally. We will be able to bring \(A\) into coincidence with \(A'\) by rotating the body about any axis in \(a\). Similarly, \(B\) and \(B'\) will come together if we rotate the body about any axis lying in the plane \(b\) that bisects the line \(BB'\) at right angles. Consequently, if we rotate the body about the common line of intersection \((ab)\) of the planes \(a\) and \(b\) as axis, \(A\) will come to \(A'\) and \(B\) to \(B'\), both at the same time.

\Figs{\OneFig{MB1_548.1}{1}}
To show that they come together at the same time, take any two points \(M\) and \(N\) on the line \((ab)\). Since \(M\), \(N\) \NFolio{MB1}{549}are points of plane \(a\), we have \(MA=MA'\), \(NA=NA'\), and since \(M\), \(N\) are also points of plane \(b\), we have \(MB=MB'\), \(NB=NB'\). Now since \(AB=A'B'\) as well, the two pyramids \(MNAB\) and \(MNA'B'\) are equal and similar, and so can be brought into coincidence by rotating one about the common edge \(MN\), that is, about \((ab)\). In doing so \(AB\) and \(A'B'\) coincide, as required. Finally, to bring \(C\) to \(C'\) as well, we need only rotate the body about \(AB\) and \(A'B'\), which now coincide, as axis.

\SecKey{10-s2}§ 2. \Sp{Additions}. \emph{a}) The first part of the operation described above cannot be used in the special case where plane \(b\) coincides with plane \(a\). Then \(AA'\) and \(BB'\) are perpendicular to the same plane \(a\), so these lines and the lines \(AB\) and \(A'B'\) all lie in a single plane. The intersection of \(AB\) and \(A'B'\), which we will call \(D\) (\Go{en-fig-MB1_549.2}{Fig. 2}), falls in plane \(a\), and we have \(DA=DA'\) as well as \(DB=DB'\). Thus to bring \(AB\) to \(A'B'\) here, we must rotate the body about an axis erected at \(D\) normal to plane \(ABA'B'\). We then bring \(C\) and \(C'\) into coincidence as before.

\Figs{\OneFig{MB1_549.2}{2}}
\emph{b}) In the case discussed above, where planes \(a\) and \(b\) are one and the same, take anywhere in this plane two points \(M\) and \(N\) that do not lie on a straight line with \(D\). Then \(MNAB\) and \(MNA'B'\) are two equal and similar pyramids and are also situated symmetrically. (If the points \(M\) and \(N\) of plane \(a\) lie on a straight line with \(D\), then \(MNAB\) and \(MNA'B'\) are only plane figures.) Conversely, if two equal and similar pyramids \(MNAB\) and \(MNA'B'\) are situated symmetrically, a plane that bisects the line \(AA'\) at right angles will also bisect \(BB'\) at right angles and contain the common edge \(MN\). So if the plane that bisects \(AA'\) at right angles does not do the same for \(BB'\), that is, if planes \(a\) and \(b\) do not coincide, it is impossible to draw a line \(MN\) so as to get two equal and similar pyramids \(MNAB\) and \(MNA'B'\) that are also situated symmetrically.

This remark is meant to complete the proof in \Go{en-10-s1}{§ 1}. For under the assumption tacitly made there, \NFolio{MB1}{550}that planes \(a\) and \(b\) are distinct, it follows from what we said above that the equal and similar pyramids \(MNAB\) and \(MNA'B'\) cannot be situated symmetrically as well. If they are not, it is always possible to bring one into coincidence with the other by rotating it about \(MN\). For only when they are also situated symmetrically with respect to one another is there no way to bring them into coincidence.

\emph{c}) The three points \(A\), \(B\), \(C\) can be chosen quite arbitrarily in the body, provided only that they do not lie on a straight line. With a different choice of \(A\), \(B\), \(C\) and their counterparts \(A'\), \(B'\), \(C'\) in the second position of the body, the line \(MN\) and the lines \(AB\) and \(A'B'\) that coincide after the first rotation also change their positions. So it is clear that the body can be brought from one position to the other in infinitely many different ways by two rotations.

\emph{d}) Sometimes a single rotation is already enough to bring the body from one of the two given positions to the other. But this case can arise only if the three lines \(AA'\), \(BB'\), \(CC'\) are parallel to one and the same plane. For with a single rotation the paths of \(A\), \(B\), \(C\) are circular arcs whose planes are normal to the axis of rotation and therefore parallel to one another. So if a single rotation brings the points \(A\), \(B\), \(C\) to \(A'\), \(B'\), \(C'\), then the lines \(AA'\), \(BB'\), \(CC'\), being the chords of those circular arcs, are parallel to a plane normal to the axis of rotation.

Let us now ask whether, conversely, if \(AA'\), \(BB'\), \(CC'\) are parallel to one and the same plane \(e\), triangles \(ABC\) and \(A'B'C'\) can be brought into coincidence by a single rotation. For this purpose let \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\mathfrak{A}'\), \(\mathfrak{B}'\), \(\mathfrak{C}'\) (\Go{en-fig-MB1_550.3}{Fig. 3}) be the orthogonal projections of \(A\), \(B\), \(C\), \(A'\), \(B'\), \(C'\) onto \(e\). Then, since \(AA'\) is parallel to \(e\), we have \(A\mathfrak{A}=A'\mathfrak{A}'\), and likewise \(B\mathfrak{B}=B'\mathfrak{B}'\). From this, the right angles at \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{B}\), \(\mathfrak{B}'\), and \(AB=A'B'\), it follows that quadrilaterals \(A\mathfrak{A}\mathfrak{B}B\) and \(A'\mathfrak{A}'\mathfrak{B}'B'\) are equal and similar, and consequently that \(\mathfrak{A}\mathfrak{B}=\mathfrak{A}'\mathfrak{B}'\). In the same way we see that \(\mathfrak{B}\mathfrak{C}=\mathfrak{B}'\mathfrak{C}'\) and \(\mathfrak{C}\mathfrak{A}=\mathfrak{C}'\mathfrak{A}'\). Thus triangles \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) and \(\mathfrak{A}'\mathfrak{B}'\mathfrak{C}'\) \NFolio{MB1}{551}in plane \(e\) are equal and similar, and the order in which the vertices of the same name follow one another is either one and the same in both triangles or it is not.

\Figs{\OneFig{MB1_550.3}{3}}
In the first case, one triangle can be made to coincide with the other by a rotation about a point \(\mathfrak{M}\) in plane \(e\). We find this point \(\mathfrak{M}\) as the common intersection of the two straight lines \(\mathfrak{a}\) and \(\mathfrak{b}\) drawn in \(e\) which bisect the lines \(\mathfrak{A}\mathfrak{A}'\) and \(\mathfrak{B}\mathfrak{B}'\) at right angles, or, if \(\mathfrak{a}\) and \(\mathfrak{b}\) coincide, as the common intersection of \(\mathfrak{A}\mathfrak{B}\) and \(\mathfrak{A}'\mathfrak{B}'\) themselves. --- The proof proceeds along the same lines as the earlier one for bodies. --- In the same case, then, one body will also be brought into coincidence with the other by a rotation about an axis \(\mathfrak{m}\) cutting plane \(e\) at right angles at \(\mathfrak{M}\). For this brings \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) to \(\mathfrak{A}'\), \(\mathfrak{B}'\), \(\mathfrak{C}'\) at the same time. And since \(\mathfrak{A}A\) and \(\mathfrak{A}'A'\) are equal to one another and parallel to the axis of rotation, it also brings \(A\) to \(A'\) at the same time, and likewise \(B\) to \(B'\) and \(C\) to \(C'\).

In the other case, when the order of the vertices of one of the two triangles \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) and \(\mathfrak{A}'\mathfrak{B}'\mathfrak{C}'\) is opposite to the order of the vertices of the same name in the other, a rotation about axis \(\mathfrak{m}\) does likewise bring \(\mathfrak{A}\mathfrak{B}\) into coincidence with \(\mathfrak{A}'\mathfrak{B}'\) and thus \(AB\) with \(A'B'\). But it does not bring \(\mathfrak{C}\) into coincidence with \(\mathfrak{C}'\) or, consequently, \(C\) with \(C'\). Now at least in general, there is no way to bring \(\mathfrak{A}\mathfrak{B}\) into coincidence with \(\mathfrak{A}'\mathfrak{B}'\) except by a rotation about axis \(\mathfrak{m}\). So we see that in this case two rotations are in general needed to bring the body from one of the two given positions to the other.

In this case a single rotation is enough only when the straight lines \(\mathfrak{a}\) and \(\mathfrak{b}\) coincide, that is, when triangles \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\) and \(\mathfrak{A}'\mathfrak{B}'\mathfrak{C}'\) are situated symmetrically. Then \(\mathfrak{A}\mathfrak{A}'\), \(\mathfrak{B}\mathfrak{B}'\), \(\mathfrak{C}\mathfrak{C}'\), and thus also \(AA'\), \(BB'\), \(CC'\), are parallel to one another, over and above being parallel to one and the same plane. Triangles \(ABC\) and \(A'B'C'\) are situated symmetrically with respect to the plane in which the midpoints of the last three lines lie. And one of these triangles is brought into coincidence with the other by rotating it about the line of intersection of their planes.

\SecKey{10-s3}§ 3. Imagine now that a body is brought from its initial position to any other by rotations about three or more axes. As we have already shown, every change in a body's position can always be brought about by two rotations \NFolio{MB1}{552}if it cannot be brought about by one. So those three or more rotations will always be equivalent to two, if not to one, and can be reduced to two. This gives us the following problem. \emph{Given the directions of three or more axes and the angles through which a body is rotated about them, find two axes and their corresponding angles of rotation so that the change in the body's position produced by the latter rotations is the same as the change produced by the former.}

Solving this problem in full generality would probably give a rather complicated result. For now we will therefore confine ourselves to the simplest possible case, where the angles of rotation are infinitesimal and for just that reason only their ratios to one another matter, rather than their absolute values.

\SecKey{10-s4}§ 4. For any rotation, you can position your own body so that the rotation appears to go in one and the same direction, say from left to right. Call the positive direction of its axis, then, the one for which the rotation goes to the right when the direction from your feet to your head coincides with it. Express the magnitude of the infinitesimal angle of rotation by a part of the axis proportional to it. Then by the rotation \(AB\) understand a rotation proportional to the length \(AB\) about an axis whose positive direction goes from the point \(A\) to the point \(B\). Likewise, when it is said without further qualification that the body is to be rotated about \(AB\), let \(AB\) be taken to express both the direction of the axis and the magnitude of the rotation.

So if \(A\), \(B\), \(C\), \(D\), \(\ldots\) are several points on a straight line, then rotations \(AB\) and \(BC\) have the same effect as the single rotation \(AC\), rotations \(AB\), \(BC\) and \(CD\) have the same effect as the single rotation \(AD\), and so on, whatever order the points may come in.

\SecKey{10-s5}§ 5. In rotation \(AB\) (\Go{en-fig-MB1_553.4}{Fig. 4}) the point \(P\) of the body traces an infinitesimal line perpendicular to plane \(ABP\), proportional to the magnitude of the rotation, that is, to \(AB\), and to the distance of point \(P\) from \(AB\), and thus proportional to the area of triangle \(PAB\). But the direction in which \(P\) moves is the same as the positive direction \NFolio{MB1}{553}of the axis belonging to the rotation whose sense is indicated by the order \(PAB\). For suppose \(PP'\) is the path traced by \(P\) and that it appears to go to the right when \(AB\) is the direction from feet to head. Then if we take \(PP'\) as the direction from feet to head, the direction \(AB\), and therefore also the sense of rotation \(PAB\), will likewise go to the right.

\Figs{\OneFig{MB1_553.4}{4}}
Thus for several rotations \(AB\), \(CD\), \(\ldots\) about axes in one and the same plane, the motions of a point \(P\) lying in the same plane are proportional to the triangles \(PAB\), \(PCD\), \(\ldots\) in magnitude and in sign as well. For in rotations \(AB\) and \(CD\) the paths of \(P\) normal to the plane are directed toward the same side or opposite sides of it according as the orders \(PAB\) and \(PCD\) are of the same or of opposite sense, and therefore the triangles \(PAB\) and \(PCD\) have the same or different signs.

\SecKey{10-s6}§ 6. Let \(A\), \(B\), \(C\), \(D\) (\Go{en-fig-MB1_553.5}{Fig. 5}) be the four successive vertices of a parallelogram, and let \(C'\), \(D'\) be the positions occupied after a rotation \(AB\) by the points of the body initially coinciding with \(C\), \(D\). Likewise, let \(A'\), \(B'\) be the positions after a rotation \(CD\) of the points of the body initially coinciding with \(A\), \(B\). Since \(C'\), \(D'\) lie infinitely close to \(C\), \(D\) respectively, they remain unmoved in the second rotation \(CD\). The paths \(AA'\), \(BB'\), \(CC'\), \(DD'\) traced by \(A\), \(B\), \(C\), \(D\) after both rotations are at right angles to plane \(ABCD\) and proportional to the triangles \(ACD\), \(BCD\), \(CAB\), \(DAB\) respectively. Thus they are equal to one another, in sign as well, so that the two rotations produce a parallel translation of the body without rotation by a segment proportional to half the parallelogram \(ABCD\).

\Figs{\OneFig{MB1_553.5}{5}}
In general, then, \emph{two equal but opposite rotations about two parallel axes produce a translation perpendicular to the plane of the axes and proportional to the product of the distance between the two axes and the angle of rotation.}

\SecKey{10-s7}\NFolio{MB1}{554}§ 7. Let \(A\), \(B\), \(C\) be three points that do not lie on a straight line, and let the body be rotated in turn about \(AB\), \(BC\), \(CA\). A point \(P\) of the body lying in plane \(ABC\) then moves at right angles to the plane by segments proportional to triangles \(PAB\), \(PBC\), \(PCA\). The total displacement of \(P\) is therefore proportional to the sum of those triangles, taking due account of their signs. But that sum equals triangle \(ABC\). Thus every point of the plane, and consequently the body itself, moves perpendicular to it by an amount proportional to the area of triangle \(ABC\).

\Sp{Addition}. In the same way we can prove the result for a plane polygon with more sides. Take each of its sides in the direction in which a point tracing the perimeter of the polygon traverses it. Then the body rotated about each side through an angle proportional to its length moves perpendicular to the plane of the polygon by a segment proportional to the area of that polygon.

This parallel translation of the body occurs even if the polygon is not plane. For example, if \(A\), \(B\), \(C\), \(D\) are four points that do not lie in a plane, the rotations \(AB\), \(BC\), \(CA\) produce a translation perpendicular to plane \(ABC\), and the rotations \(AC\), \(CD\), \(DA\) produce a translation perpendicular to plane \(ACD\). Now on the one hand these six rotations reduce to the four \(AB\), \(BC\), \(CD\), \(DA\), since \(CA\) and \(AC\) cancel each other. On the other hand, two translations in different directions combine to produce a parallel translation in a resultant direction.

\SecKey{10-s8}§ 8. Let \(A\), \(B\), \(C\), \(D\) again be the four vertices of a parallelogram in their order of succession. The two rotations \(AB\), \(CD\) have the same effect as the three \(AB\), \(BC\), \(CA\), since the former (\Go{en-10-s6}{§ 6}) and the latter (\Go{en-10-s7}{§ 7}) both produce a translation to the same side of the plane of triangle \(ABC\), perpendicular to it and proportional to the area of the triangle. Thus if we add the rotations \(BA\), \(CB\) on both sides, the two rotations \(CB\) and \(CD\) likewise have the same effect as the single rotation \(CA\). That is, \emph{two rotations whose axes intersect at a point can be composed into a single rotation, the direction of whose axis and whose magnitude are expressed by the diagonal of a parallelogram in which the adjacent sides represent the original rotations by their directions and magnitudes.}

\NFolio{MB1}{555}\Sp{Addition}. From the composition of two rotations with intersecting axes, we must be able to derive the composition of rotations about parallel axes as a special case, since parallel axes can also be regarded as intersecting at infinity. This special case can, however, also be dealt with directly by applying the proposition established in \Go{en-10-s6}{§ 6}.

Let \(ABCD\) and \(FGHI\) (\Go{en-fig-MB1_555.6}{Fig. 6}) be two parallelograms in a plane, and let their areas be equal in sign as well, so that the orders \(ABC\) and \(FGH\) express the same sense of turning. Then the rotations \(AB\) and \(CD\) have the same effect as the rotations \(FG\) and \(HI\), since each pair of rotations produces a translation perpendicular to the plane of their axes, directed toward the same side and proportional to the area of the parallelogram. So the four rotations \(AB\), \(CD\), \(GF\), \(IH\) cancel one another. Now take the two parallelograms in such a position relative to each other, which is always possible, that \(CD\) and \(GF\) lie on the same straight line and have the same direction on it. That straight line is then parallel to \(AB\) and \(IH\) and lies between them at distances that, because the parallelograms are equal, are in the ratio \(IH:AB\). Here the rotations \(CD\) and \(GF\) have the same effect as the single rotation \(CD+GF\), so we draw the following conclusion.

\Figs{\OneFig{MB1_555.6}{6}}
Suppose that of three rotations about parallel axes in a plane, the rotation about the middle axis is of the opposite sense to the other two and equal to their sum in magnitude. If the distances of the middle axis from the other two are in the inverse ratio of the rotations about those axes, the rotations cancel one another.

How this lets us combine rotations about two parallel axes into a third is clear without further discussion.

\SecKey{10-s9}§ 9. In showing above how two or more rotations produce a parallel translation and how two rotations can be composed into one, the arguments used there already showed that the order in which the two or more rotations \NFolio{MB1}{556}were taken was quite arbitrary. But apart from those special cases we can also show in general that the order of infinitesimal rotations is arbitrary. This is a fundamental proposition of the theory of rotations and rests on the fact that the paths traced by two infinitely close points of a body during an infinitesimal rotation of it can be regarded as two equal parallel segments.

Thus if the point \(A\) (\Go{en-fig-MB1_556.7}{Fig. 7}) traces the path \(AB\) in rotation \(FG\) and the path \(AD\) in rotation \(HI\), then, if the second of these rotations \(HI\) follows the first, the point will set out from \(B\) and travel along a path equal and parallel to \(AD\), since its position relative to axis \(HI\) differs only infinitesimally from that of \(A\) relative to the same axis. But if it was first brought by rotation \(HI\) from \(A\) to \(D\), then if rotation \(FG\) follows, it will trace a path equal and parallel to \(AB\) starting from \(D\). So whether rotation \(FG\) takes place first and rotation \(HI\) second or the other way around, point \(A\) will always reach the fourth vertex \(C\) of the parallelogram whose three other vertices are, in their order, \(B\), \(A\), \(D\). Since the same holds for all the other points of the body, we conclude that the displacement produced by two infinitesimal rotations about two different axes is independent of the order of the rotations. Finally, since of any two orderings of three or more elements, one can be derived from the other by repeatedly interchanging two neighboring elements, it is clear that the total displacement produced by three or more rotations is likewise independent of the order in which they follow one another.

\Figs{\OneFig{MB1_556.7}{7}}
With the help of this proposition we can also prove the propositions used in the preceding section. If one or more rotations have the same effect as several other rotations, the former, combined with the latter taken in the opposite sense, leave the body unmoved. And if several rotations cancel one another, then one or some of them have the same effect as the rest taken in the opposite sense.

\NFolio{MB1}{557}For if the rotations \(AB\), \(CD\), \(\ldots\) have the same effect as the rotations \(FG\), \(HI\), \(\ldots\), then \(AB\), \(CD\), \(\ldots\), \(GF\), \(IH\), \(\ldots\) likewise have the same effect as \(FG\), \(HI\), \(\ldots\), \(GF\), \(IH\), \(\ldots\). But the latter, taken in the order \(FG\), \(GF\), \(HI\), \(IH\), \(\ldots\), cancel in pairs. So the total effect of the former must also be zero.

The converse is proved in a similar way.

\SecKey{10-s10}§ 10. The way in which, by \Go{en-10-s4}{§ 4} and \Go{en-10-s8}{§ 8}, two or more rotations whose axes lie on the same straight line, and two rotations whose axes lie in the same plane, can be composed into one is entirely analogous to the composition of forces whose directions lie on the same straight line or in the same plane. For to derive the rule for the composition of rotations from the familiar rule for the composition of forces, we need only exchange the direction and magnitude of the force for the axis and magnitude of the rotation. Now, as we know from statics, all the other propositions about the composition and resolution of forces follow by applying the proposition for forces whose directions lie on the same straight line and using the parallelogram of forces. So it is clear that the analogy between forces and rotations must be complete, in all the remaining cases as well as in those considered separately before. Thus among other things, all the remarkable properties of the so-called couples will also belong to pairs of rotations, that is, pairs of equal but opposite rotations about parallel axes. For example, it follows at once from \Go{en-10-s6}{§ 6} that a pair of rotations, like a couple, can be moved in its plane or parallel to it without changing its effect.

Thus in general, \emph{when several forces acting on a freely movable body are in equilibrium, the total effect of rotations whose axes are the directions of the forces and whose magnitudes are in the same ratios as the intensities of the forces will also be zero.} Or, more briefly, if the forces represented in direction and intensity by the lines \(AB\), \(CD\), \(EF\), \(\ldots\) balance one another, then the rotations \(AB\), \(CD\), \(EF\), \(\ldots\) in combination likewise produce no displacement.

In particular, it also follows that since three or more forces acting on a body can always be reduced to two if they cannot be reduced to one, rotations of any number can always be reduced to at least two as well. \NFolio{MB1}{558}We already inferred the same thing in \Go{en-10-s3}{§ 3} from the considerations in \Go{en-10-s1}{§§ 1} and \Go{en-10-s2}{2}.

\SecKey{10-s11}§ 11. The analogy between forces and rotations is especially remarkable for its reciprocal nature. A single force is determined by the straight line in which it acts, by which of the two directions along this line it has, and by its magnitude. The effect of two equal, parallel and opposite forces, or a couple, is determined by any line perpendicular to the plane of the couple, by the sense of the rotation about this line, and by the moment of the couple, or the product of one of the forces and its distance from the other. For every other couple for which these particulars are the same has the same effect as the first.

Likewise, on exchanging translation and rotation with each other, a single rotation is determined by its axis, its sense, and its magnitude. A pair of rotations, however, is determined by any line perpendicular to the plane of the axes of the two rotations, by the direction in which the body is translated along this line, and by the magnitude of this translation. By \Go{en-10-s6}{§ 6} that magnitude equals the product of one of the rotations and the distance between the two axes and so, by analogy, can be called the moment of the pair of rotations.

\SecKey{10-s12}§ 12. In a similar way we can also apply the notion of the moment of a force about a given axis to rotations. The moment of a force about an axis measures how strongly the force tends to rotate the body to which it is applied about the axis when the axis is held fixed. For equilibrium holds when the moments of two forces that tend to rotate the body in opposite directions about a fixed axis are equal with respect to that axis. So on exchanging rotation for translation, the moment of rotation \(AB\) about an axis \(MN\) will be proportional to the amount by which the points of the body initially coinciding with \(MN\) are translated along \(MN\) by the rotation \(AB\). The following considerations will make this clearer still.

First, if \(MN\) lies in a plane with \(AB\), then in the rotation about \(AB\) every point of that plane moves perpendicular to \NFolio{MB1}{559}it. Thus every point on \(MN\) also moves perpendicular to \(MN\), so the translation of any point on \(MN\) along \(MN\), and thus also the moment of rotation \(AB\) about \(MN\), is \(0\), just as the moment of a force about any axis lying in a plane with the force is \(0\).

Suppose further that \(AB\) and \(MN\) do not lie in a plane, and first take them to be inclined at a right angle to one another. We can then pass through \(AB\) a plane which \(MN\) cuts at right angles. Through the point of intersection, which we will call \(D\) (\Go{en-fig-MB1_559.8}{Fig. 8}), draw a line \(DC\) equal and parallel to \(AB\), so that it will lie in the plane just mentioned. Now the rotations \(AB\) and \(CD\) produce a translation perpendicular to plane \(ABD\) and therefore parallel to \(MN\), proportional to the area \(ABD\). These two rotations therefore translate every point on \(MN\) along \(MN\) itself by an amount proportional to \(ABD\). But since \(MN\) lies in a plane with \(CD\), and the rotation \(CD\) therefore contributes nothing to the movement of the points on \(MN\) along \(MN\), the rotation \(AB\) alone already translates every point on \(MN\) along \(MN\) by the same amount. This amount is proportional to \(ABD\), that is, to the product of the rotation and the distance of its axis from the axis of the moment, and is to be taken as the moment of rotation \(AB\) about \(MN\).

\Figs{\OneFig{MB1_559.8}{8}}
If we take the part of the axis of the moment expressed by \(MN\) to have a constant length, we can also take the moment to be proportional to the product \(\frac{1}{3}MN\cdot ABD\), that is, to the pyramid \(ABMN\), in place of triangle \(ABD\). For since the plane \(ABD\) is cut perpendicularly by \(MN\) at \(D\), it is easy to see that the pyramid \(ABMN\) equals one that has \(ABD\) as base and \(MN\) as height.

Secondly, if \(AB\) and \(MN\), which do not lie in a plane, make an oblique angle with one another, reduce this case to the previous one by describing a rectangle \(AFBG\) (\Go{en-fig-MB1_560.9}{Fig. 9}) with \(AB\) as diagonal, its side \(AG\) parallel to \(MN\), and consequently its side \(AF\) making a right angle with \(MN\). Rotation \(AB\) thus has the same effect as rotations \(AG\) and \(AF\). The former of these, since its axis \(AG\) lies in a plane with \(MN\), produces no displacement of the points on \NFolio{MB1}{560}\(MN\) along \(MN\). The displacement produced by rotation \(AB\) is therefore the same as the one produced by \(AF\). That is, rotations \(AB\) and \(AF\) have equal moments about \(MN\). But from the preceding result the moment of rotation \(AF\) is proportional to pyramid \(AFMN\), which equals pyramid \(ABMN\) because both have the same base \(AMN\) and the line through their vertices \(F\) and \(B\) is parallel to \(AG\), hence to \(MN\), and hence to the base. The moment of rotation \(AB\) about \(MN\) is therefore proportional to pyramid \(ABMN\) for any position of \(MN\) relative to \(AB\). That is, by rotation \(AB\) every point on the line \(MN\) is translated along \(MN\) by an equal amount. If segment \(MN\) of this line is taken to have constant length, that amount is proportional to the pyramid that has this segment and the line \(AB\) representing the rotation as opposite sides.

\Figs{\OneFig{MB1_560.9}{9}}
An immediate consequence is that the displacement along \(MN\) produced by several rotations \(AB\), \(CD\), \(\ldots\) is likewise of the same magnitude for all points on \(MN\). This magnitude is proportional to the sum of the pyramids \(ABMN+CDMN+\ldots\), taking due account of their signs, and can be called the moment of the system of rotations \(AB\), \(CD\), \(\ldots\) about axis \(MN\). And since by \Go{en-10-s1}{§§ 1} and \Go{en-10-s2}{2} every displacement of a body can be produced by two rotations if it cannot be produced by a single one, any displacement whatever will move every point of an arbitrarily chosen axis \(MN\) by the same amount along \(MN\). This amount is to be taken as the moment of the displacement about \(MN\).

\SecKey{10-s13}§ 13. There is therefore a complete analogy between forces and rotations in their moments too. For as can be shown\Fn{See the author's paper in vol. 4 of Crelle's Journal, p. 179, and his Lehrbuch der Statik, \GoV{III}{en-1.1-s59}{§ 59}.}, the moment of force \(AB\) about axis \(MN\) can be represented geometrically by the pyramid \(ABMN\). All the remarkable propositions that hold for moments of forces therefore hold here as well.

\NFolio{MB1}{561}Take, for instance, the proposition that if a system of forces is in equilibrium, the sum of the moments of the forces of the system, or more briefly the moment of the system, is zero about any axis whatever. The corresponding proposition here is as follows. If several rotations cancel one another, their moment, that is, the sum of the moments of the individual rotations about any axis we choose, is zero. This also follows directly from the notion of the moment of a rotation given earlier. For when a body has returned to its initial position after several rotations, no point of the body has changed its position along a straight line passing through it (the axis of the moment).

Furthermore, if several forces act in a plane and their three moments about three axes which cut the plane at right angles and do not lie in one plane are each zero, the forces balance one another. So several rotations whose axes lie in a plane can likewise produce no displacement if their three moments about three axes normal to that plane and not contained in a single plane are each zero. This proposition, too, follows quite easily from the definition given for moments. For since all the axes of rotation are to be in one and the same plane, the motion of the points of the plane produced by the individual rotations must be perpendicular to it. And since the moments about three axes cutting the plane perpendicularly are to be zero, the three points of intersection have no motion at all. But these three points do not lie on a straight line, because the three axes are not to lie in a single plane. And if three points of a body that do not lie on a straight line have no motion, the body itself is also at rest.

\SecKey{10-s14}§ 14. One of the most fruitful propositions in the theory of moments in statics is the following. Determine the moments of a system \(S\) of forces about several axes. If a force can be made to act in the direction of each of these axes with such a magnitude that all these new forces balance one another, then the sum of the moments of \(S\), each first multiplied by a coefficient proportional to the force belonging to the axis of that moment, is \(0\)\Fn{See Lehrbuch der Statik, \GoV{III}{en-1.1-s93}{§ 93}.}.

\NFolio{MB1}{562}Applied to the theory of rotations, this proposition reads as follows.

\emph{Determine the moments of any displacement of a body about several axes. If angles of rotation can be found for these axes in such ratios to one another that all the rotations cancel, then the sum of the moments of the displacement, each first multiplied by a coefficient proportional to the angle of rotation belonging to the axis of that moment, is zero.}

This proposition is probably most easily proved as follows. Let \(a\), \(b\), \(c\), \(\ldots\) denote straight lines specified by their positions and directions. Let \(t\), \(u\), \(v\), \(\ldots\) denote numbers, and \(a_t\), \(b_u\), \(\ldots\) segments of the lines \(a\), \(b\), \(\ldots\) of lengths \(t\), \(u\), \(\ldots\) units respectively. Finally, let \([a_tb_u]\) denote the volume of a pyramid that has the segments \(a_t\) and \(b_u\) as opposite sides. It hardly needs pointing out that \(a\), \(b\), \(t\), \(u\) completely determine the volume of pyramid \([a_tb_u]\) even if the starting points of segments \(a_t\) and \(b_u\) on the lines \(a\) and \(b\) are left unspecified. Also, as we easily see,
\[a_t=t\cdot a_1,\quad [a_tb_u]=t[a_1b_u]=u[a_tb_1]=tu[a_1b_1]=[a_ub_t],\]
where \(a_1\) and \(b_1\) denote segments of the lines \(a\), \(b\) of unit length.

Now let the displacement in question have been produced by two rotations about axes \(a\) and \(b\) proportional to the numbers \(t\), \(u\) (end of \Go{en-10-s12}{§ 12}). Let the total effect of rotations \(x\), \(y\), \(z\), \(\ldots\) about the axes \(f\), \(g\), \(h\), \(\ldots\) furthermore be zero. Then, referring the moment of this system of rotations first to \(a\) as axis and then to \(b\) as axis, and assigning these axes the lengths \(t\) and \(u\) respectively, we have
\[[a_tf_x]+[a_tg_y]+[a_th_z]+\ldots=0,\]
or
\[x[a_tf_1]+y[a_tg_1]+z[a_th_1]+\ldots=0,\]
and likewise
\[x[b_uf_1]+y[b_ug_1]+z[b_uh_1]+\ldots=0.\]

But the sum of these two equations is the analytic expression of the proposition to be proved. The quantities
\[[a_tf_1]+[b_uf_1],\quad [a_tg_1]+[b_ug_1],\quad [a_th_1]+[b_uh_1]\]
and so on are the moments of the displacement determined by \(a_t\) and \(b_u\) about the (equal-length) axes (\(f\), \(g\), \(h\), \(\ldots\)), and these moments have the coefficients \(x\), \(y\), \(z\), \(\ldots\) in the equation formed by addition.

\Sp{Example}. If \(f\), \(g\), \(h\) are three straight lines in a plane intersecting at a point \(I\), then this determines the shape of a \NFolio{MB1}{563}parallelogram \(FGHI\) whose vertices \(F\), \(G\), \(H\) lie on \(f\), \(g\), \(h\) respectively. The rotations about \(f\), \(g\), \(h\) cancel one another if their magnitudes are proportional to \(IF\), \(GI\), \(IH\). Thus if \(p\), \(q\), \(r\) are the moments of any displacement about \(f\), \(g\), \(h\), we have
\[IF\cdot p+GI\cdot q+IH\cdot r=0\]
as well as
\[IF\cdot p+IH\cdot r=IG\cdot q.\]

In these equations every term, for example \(IF\cdot p\), is to be taken as positive or negative according as the direction \(IF\) on \(f\) and the direction in which the points on \(f\) move along \(f\) by \(p\) in the displacement are the same or opposite.

\SecKey{10-s15}§ 15. If rotations canceling one another can be found for given axes, then forces having the directions of the axes and proportional to the rotations will also balance one another. In \GoV{III}{en-1.1-s98}{§§ 98} and \GoV{III}{en-1.1-s99}{99} of the Lehrbuch der Statik mentioned above, I investigated the conditions to which the relative position of two, three, or more directions must be subject if forces acting along those directions and in equilibrium are to be found. When the number of directions was less than seven, certain positive conditions on their relative position emerged. Thus with four directions, for example, any straight line that meets three of them must also meet the fourth. With seven directions, on the other hand, it was always possible in general to find forces acting along them that balance one another. Hence a force given arbitrarily in direction and intensity could always in general be resolved into six others whose directions could be given arbitrarily. The qualification ``in general'' was specified by the negative condition that neither all six given directions nor some of them should be so situated with respect to one another that forces acting along them and balancing one another could be found.

By the analogy between forces and rotations, then, and to consider only the latter case here, it must likewise be possible to equate every rotation and thus every displacement in general to six other rotations about as many mutually independent axes that can otherwise be chosen arbitrarily. So \emph{if a body can be rotated about six mutually independent axes, it can be displaced in every possible way.} \NFolio{MB1}{564}Now we will call six or fewer axes mutually independent if it is impossible to find rotations about them that cancel one another. From this we see at the same time that seven or more axes can never be mutually independent.

By the preceding section, then, if we are given the moments of any displacement about six mutually independent axes, we must be able to derive from them the moment about any seventh axis. For if, as is always possible by what we noted above, we resolve a rotation about the seventh axis into six rotations about the first six, then the sum of the products of each of these six rotations and the moment of the displacement about its axis will equal the product of the rotation about the seventh axis and the sought moment about that axis.

\SecKey{10-s16}§ 16. To illustrate these propositions, too, by an example, let us try to resolve a rotation \(\varrho\) about an arbitrarily given axis \(PQ\) into six rotations about the six edges of a three-sided pyramid \(ABCD\). Or, what amounts to the same thing, let us resolve a force \(\varrho\) directed along \(PQ\) into six others directed along the edges of \(ABCD\). This must be possible, since, as we easily see, of six forces acting along the six edges of a pyramid, none can be the resultant of the other five or of some of them.

To solve this problem, we can use the method given in \GoV{III}{en-1.1-s102}{§ 102} of my textbook, which is based on the principal proposition of the theory of moments. --- Let the sought rotations about the axes be given as follows.
\[\begin{array}{rcccccc} & AD, & BD, & CD, & BC, & CA, & AB \\ \text{respectively }= & \alpha, & \beta, & \gamma, & \delta, & \varepsilon, & \zeta. \end{array}\]

Now referring the moments of all the rotations to an arbitrarily chosen axis \(XY\), the moment of a rotation expressed by \(AD\) in both axis and magnitude equals pyramid \(ADXY\). So for a magnitude of \(1\) in place of \(AD\), the moment
\[=\frac{1}{AD}ADXY,\]
and if \(\alpha\) expresses the magnitude of the rotation, the moment
\[=\frac{\alpha}{AD}ADXY.\]
\NFolio{MB1}{565}Likewise the moment of rotation \(\beta\) about axis \(BD\)
\[=\frac{\beta}{BD}BDXY,\]
etc. Now since rotations \(\alpha\), \(\beta\), \(\ldots\), \(\zeta\) about axes \(AD\), \(BD\), \(\ldots\), \(AB\) are to have the same effect as rotation \(\varrho\) about axis \(PQ\), the theorem on moments (\Go{en-10-s13}{§ 13}) gives
\[\left\{\begin{aligned} &\frac{\alpha}{AD}ADXY+\frac{\beta}{BD}BDXY+\frac{\gamma}{CD}CDXY \\ &+\frac{\delta}{BC}BCXY+\frac{\varepsilon}{CA}CAXY+\frac{\zeta}{AB}ABXY \end{aligned}\right\}=\frac{\varrho}{PQ}PQXY. \tag*{I)}\]

Now let the points \(X\) and \(Y\), which can be chosen arbitrarily, coincide with \(A\) and \(D\). Each of the five pyramids \(ADXY\), \(BDXY\), \(CDXY\), \(CAXY\), \(ABXY\) becomes zero, and equation I) reduces to
\[\EqKey{en-eq-2327-1}\frac{\delta}{BC}BCAD=\frac{\varrho}{PQ}PQAD. \tag*{1)}\]
Likewise, letting \(XY\) coincide in turn with \(BD\), \(CD\), \(BC\), \(CA\), \(AB\) gives
\[\frac{\varepsilon}{CA}CABD=\frac{\varrho}{PQ}PQBD, \tag*{2)}\]
\[\frac{\zeta}{AB}ABCD=\frac{\varrho}{PQ}PQCD, \tag*{3)}\]
\[\frac{\alpha}{AD}ADBC=\frac{\varrho}{PQ}PQBC, \tag*{4)}\]
\[\frac{\beta}{BD}BDCA=\frac{\varrho}{PQ}PQCA, \tag*{5)}\]
\[\EqKey{en-eq-2327-6}\frac{\gamma}{CD}CDAB=\frac{\varrho}{PQ}PQAB. \tag*{6)}\]

These six equations completely determine the magnitudes of rotations \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), \(\zeta\). Now if the moments of a displacement about the axes are given as
\[\begin{array}{rccccccc} & AD, & BD, & CD, & BC, & CA, & AB, & PQ \\ \text{respectively }= & a, & b, & c, & d, & e, & f, & r, \end{array}\]
then by \Go{en-10-s15}{§ 15} we have
\[a\alpha+b\beta+c\gamma+d\delta+e\varepsilon+f\zeta=r\varrho.\]
Or, substituting for \(\alpha\), \(\beta\), \(\ldots\), \(\zeta\) their values from \Go{en-eq-2327-1}{1)}, \(\ldots\), \Go{en-eq-2327-6}{6)}, and taking into account that pyramids \(BCAD\), \(CABD\), \(\ldots\) agree \NFolio{MB1}{566}in absolute value and in sign as well\Fn{Lehrbuch der Statik, \GoV{III}{en-1.1-s63}{§ 63}, 1.}, we have
\[\left\{\begin{gathered} a\cdot AD\cdot PQBC+b\cdot BD\cdot PQCA+c\cdot CD\cdot PQAB \\ +d\cdot BC\cdot PQAD+e\cdot CA\cdot PQBD+f\cdot AB\cdot PQCD \\ =r\cdot PQ\cdot ABCD. \end{gathered}\right. \tag*{II)}\]
This is the equation by which, given the figure \(ABCDPQ\) and the moments \(a\), \(b\), \(\ldots\), \(f\) of a displacement about the edges of pyramid \(ABCD\) as axes, we can find the moment \(r\) of the same displacement about \(PQ\).

\SecKey{10-s17}§ 17. \Sp{Additions}. \emph{a}) Substituting for \(\alpha\), \(\beta\), \(\ldots\), \(\zeta\) in equation I) their values from \Go{en-eq-2327-1}{1)}, \(\ldots\), \Go{en-eq-2327-6}{6)} gives
\[\left\{\begin{gathered} BCPQ\cdot ADXY+CAPQ\cdot BDXY+ABPQ\cdot CDXY \\ +ADPQ\cdot BCXY+BDPQ\cdot CAXY+CDPQ\cdot ABXY \\ =ABCD\cdot PQXY, \end{gathered}\right. \tag*{III)}\]
a relation between fourteen pyramids in an arbitrarily chosen system of eight points in space, with an immediately apparent symmetry with respect to \(ABCD\), \(PQ\), \(XY\).

\emph{b}) If we let \(XY\) coincide with \(PQ\), III) reduces to
\[\begin{gathered} BCPQ\cdot ADPQ+CAPQ\cdot BDPQ \\ +ABPQ\cdot CDPQ=0, \end{gathered} \tag*{IV)}\]
a relation between six pyramids for six points in space\Fn{This last relation is already given in the author's Der barycentrische Calcul, \Go{en-1.2-s170}{§ 170}.}.

\emph{c}) Substituting for the six pyramids in IV) their values from \Go{en-eq-2327-1}{1)}, \(\ldots\), \Go{en-eq-2327-6}{6)} gives
\[\frac{\alpha}{AD}\cdot \frac{\delta}{BC}+\frac{\beta}{BD}\cdot \frac{\varepsilon}{CA}+\frac{\gamma}{CD}\cdot \frac{\zeta}{AB}=0. \tag*{V)}\]
This is the relation that must hold between six rotations \(\alpha\), \(\ldots\), \(\zeta\) about the edges \(AD\), \(\ldots\), \(AB\) of a pyramid if the rotations are to be reducible to a single one. Accordingly, it is also the equation of condition for six forces \(\alpha\), \(\ldots\), \(\zeta\) directed along the edges of a pyramid to have the same effect as a single force.

\SecKey{10-s18}§ 18. The proposition that a body can move with complete freedom if it can be rotated \NFolio{MB1}{567}about six mutually independent axes is indisputably one of the most remarkable in the theory of rotations. A case in which we can see this very easily without any calculation is when the six edges \(DA\), \(DB\), \(DC\), \(BC'\), \(CA'\), \(AB'\) (\Go{en-fig-MB1_567.10}{Fig. 10}) of a parallelepiped are taken for the six axes. Here \(A\), \(B\), \(C\) are the vertices nearest vertex \(D\), and \(A'\), \(B'\), \(C'\), \(D'\) are diagonally opposite \(A\), \(B\), \(C\), \(D\).

For every displacement can be resolved into a rotation about an arbitrary point \(D\) and a parallel translation. Of these, the rotation about \(D\) can be resolved into three others \(\alpha\), \(\beta\), \(\gamma\) about three axes \(DA\), \(DB\), \(DC\) passing through \(D\). Likewise we can resolve the parallel translation into three others, which here are to be perpendicular to the planes \(BC\), \(CA\), \(AB\). But in place of the translation perpendicular to \(BC\) we can put two rotations \(\beta'\), \(-\beta'\) about two parallel axes \(CA'\), \(DB\) in that plane. Now if we similarly turn the translations perpendicular to \(CA\) and \(AB\) into the rotations \(\gamma'\), \(-\gamma'\) about \(AB'\), \(DC\) and the rotations \(\alpha'\), \(-\alpha'\) about \(BC'\), \(DA\), respectively, the entire displacement reduces to the six rotations
\[\begin{array}{cccccc} \alpha-\alpha', & \beta-\beta', & \gamma-\gamma', & \alpha', & \beta', & \gamma' \end{array}\]
about the axes
\[\begin{array}{cccccc} DA, & DB, & DC, & BC', & CA', & AB'. \end{array}\]

\Figs{\OneFig{MB1_567.10}{10}}
To determine the values of \(\alpha\), \(\alpha'\), \(\beta\), \(\ldots\) when any rotation \(\varrho\) about an axis \(PQ\) is given to be resolved into rotations about the six axes \(DA\), \(DB\), \(\ldots\), we can again use the method explained earlier to advantage. For brevity, write in place of
\[\begin{array}{ccccccc} DA, & DB, & DC, & BC', & CA', & AB', & PQ \end{array}\]
the symbols
\[\begin{array}{ccccccc} a, & b, & c, & a', & b', & c', & r \end{array},\]
and likewise let \(ab'\), \(ar\), \(\ldots\) denote the pyramids \(DACA'\), \(DAPQ\), \(\ldots\). Then, as in \Go{en-10-s16}{§ 16}, if we refer the moments of all the rotations to an undetermined axis \(x\), we have
\[\begin{gathered} \frac{\alpha-\alpha'}{a}ax+\frac{\beta-\beta'}{b}bx+\frac{\gamma-\gamma'}{c}cx \\ +\frac{\alpha'}{a'}a'x+\frac{\beta'}{b'}b'x+\frac{\gamma'}{c'}c'x=\frac{\varrho}{r}rx. \end{gathered}\]
\NFolio{MB1}{568}When we let \(x\) coincide first with \(a\) and then with \(a'\), this equation reduces to
\[\frac{\beta'}{b'}b'a=\frac{\varrho}{r}ra\text{ and }\frac{\gamma-\gamma'}{c}ca'+\frac{\beta'}{b'}b'a'+\frac{\gamma'}{c'}c'a'=\frac{\varrho}{r}ra'.\]
But we readily see that the pyramids \(b'a\), \(ca'\), \(b'a'\) and \(c'a'\) are equal in sign as well as in absolute value, since each equals one sixth of the parallelepiped \(DD'\). So if we set
\[\frac{\varrho}{r}\cdot \frac{1}{b'a}=R\]
and note that \(c'=c\), the two equations we have found reduce to
\[\frac{\beta'}{b'}=R\cdot ra\text{ and }\frac{\gamma}{c}+\frac{\beta'}{b'}=R\cdot ra'.\]
In like manner we get
\[\begin{aligned} \frac{\gamma'}{c'}&=R\cdot rb, & \frac{\alpha}{a}+\frac{\gamma'}{c'}&=R\cdot rb', \\ \frac{\alpha'}{a'}&=R\cdot rc, & \frac{\beta}{b}+\frac{\alpha'}{a'}&=R\cdot rc', \end{aligned}\]
by making \(x\) identical with \(b\), \(b'\), \(c\), \(c'\) in turn.

These equations determine the six rotations \(\alpha\), \(\ldots\), \(\gamma'\) from rotation \(\varrho\) and the position of its axis relative to those of the former rotations, as required.

If we let \(x\) coincide with \(r\) in the principal equation, and then substitute for \(ar\), \(br\), \(\ldots\), \(c'r\) their values given by the last six equations, a short simplification gives
\[\frac{\alpha}{a}\cdot \frac{\beta'}{b'}+\frac{\beta}{b}\cdot \frac{\gamma'}{c'}+\frac{\gamma}{c}\cdot \frac{\alpha'}{a'}=0.\]
This is the condition under which in the present case the six rotations \(\alpha\), \(\ldots\), \(\gamma'\) can be reduced to a single one.

\SecKey{10-s19}§ 19. So far we have treated the axes about which a body is rotated in turn as immovable. But this is not strictly necessary. For under the assumption in force throughout, that every angle of rotation is infinitesimal, two equal rotations \(\alpha\) about two axes \(a\) and \(a'\) that differ infinitesimally in position (that is, two axes whose shortest distance from one another and whose mutual inclination are infinitesimal) are to be treated as having the same effect. If a point \(A\) is brought by rotation \(\alpha\) about \(a\) from \(A\) to \NFolio{MB1}{569}\(B\), and by rotation \(\alpha\) about \(a'\) from \(A\) to \(B'\), then \(BB'\) is an infinitesimal line of the second order, while \(AB\) and \(AB'\) are of the first order. The total effect of several rotations will therefore remain the same if we take the axes of rotation to be fixed to the movable body itself. In that case each rotation moves the axes of all the other rotations an infinitesimal amount as well.

\SecKey{10-s20}§ 20. The fact that an infinitesimal change in the position of the axes has no effect on the position of the body rotated about them can lead us to extend our considerations still further. Suppose, for example, that to a system of six axes called \(a\), \(b\), \(c\), \(d\), \(e\), \(f\) in their order we firmly attach seven bodies \(A\), \(B\), \(\ldots\), \(F\), \(G\) in such a way that \(A\) and \(B\) can rotate about their common axis \(a\), \(B\) and \(C\) about their common axis \(b\), \(C\) and \(D\) about \(c\), and so on. Let \(A\), and hence \(a\), remain at rest, and let \(B\) together with the remaining bodies \(C\), \(D\), \(\ldots\), \(G\) be rotated as a rigid whole about \(a\) through the angle \(\alpha\). Next, while \(A\) and \(B\), hence also \(a\) and \(b\), remain at rest, rotate body \(C\) together with the remaining bodies \(D\), \(\ldots\), \(G\) in their unchanged connection about \(b\) through angle \(\beta\), and so on. Finally rotate body \(G\) alone about \(f\) through angle \(\zeta\) while all the preceding bodies \(A\), \(\ldots\), \(F\) remain unmoved. After all these rotations, body \(G\) will have changed its position just as if it had been rotated in turn about the fixed axes \(a\), \(b\), \(\ldots\), \(f\) through the angles \(\alpha\), \(\beta\), \(\ldots\), \(\zeta\) respectively. Now the six rotations just described can bring the system of the six bodies \(B\), \(C\), \(\ldots\), \(G\) into any position differing infinitesimally from its initial position that it can assume consistently with the connection of the bodies by their axes. Since a body that can be rotated about six mutually independent axes can undergo any displacement, we draw the following conclusion.

\emph{If of several bodies taken in a certain order any two consecutive ones can rotate about a common axis, then when the first is held fixed, the seventh is the first with complete freedom of movement, and then only if the six axes joining these seven bodies can be brought into a mutually independent position.}

The figure opposite can serve as a simple example. Of its seven squares 1, 2, 3, 4, 5, 6, 7, any two consecutive ones have a \NFolio{MB1}{570}side in common. If we think of this side as the axis about which the two squares it joins can rotate, the seventh square is the first that can be brought into any position relative to the first, though of course only within certain limits. The required independence of the axes follows from the fact that the seven squares, joined as they are, can be made to cover a cube in which the sides \(AD\), \(DB\), \(BA'\), \(A'D'\), \(D'B'\), \(B'A\) common to two consecutive squares have such positions relative to one another that there can be no equilibrium among forces having the six sides as their directions. --- It is also very easy to check by experiment that the squares at the two ends are completely free to move relative to one another, by cutting the figure out of stiff paper, for example, and folding along the sides where the squares meet.

\Figs{\OneFig{MB1_570.11}{11}}
Finally, let me add that the proposition just explained can help us understand an arrangement that nature has made in the limbs of crayfish (and probably of other insects as well). For in these animals both the legs and the limbs that have claws at their ends consist of six segments, joined to one another and to the body itself by six joints with axes of rotation\Fn{Observationes de sceleto astaci\Qm{20} fluviatilis et marini, dissertatio inauguralis auctore C. E. \Sp{Hasse}. Lipsiae 1823 p. 27.}\Qt{20}{``Observations on the Skeleton of Freshwater and Marine Crayfish, an inaugural dissertation by C. E. Hasse. Leipzig, 1823, p. 27.''}. By our preceding argument this achieves the result that while the body rests, the outermost segment of each leg has complete freedom of movement.

\selectlanguage{english}\frenchspacing
\UnitStart{11}{No. 11}{11. Derivation of Some Trigonometric Formulas by Means of the Theory of Cross-Ratios (1842)}
\Source{\emph{Crelle’s Journal}~24 (1842). \emph{Gesammelte Werke}~I (1885), pp.~571--580}
\PaperTitle{\NFolio{MB1}{571}Derivation of Some Trigonometric Formulas by Means of the Theory of Cross-Ratios.}
\Center{[Crelle's Journal 1842, vol. 24, p. 85--92.]}
\NFolio{MB1}{573}The familiar formula first given by \Sp{Euler} is
\[\begin{gathered} \frac{a^p}{(a-b)(a-c)\ldots(a-m)}+\frac{b^p}{(b-a)(b-c)\ldots(b-m)}+\ldots \\ +\frac{m^p}{(m-a)(m-b)\ldots(m-l)}=0, \end{gathered} \tag*{\(A\))}\]
where \(p\) denotes a positive integer less than the number of elements \(a\), \(b\), \(\ldots\), \(l\), \(m\) diminished by \(1\), and can also be zero.

If I am not mistaken, it has also already been found that there is a trigonometric formula analogous to this algebraic one. It is obtained from the latter by replacing the simple differences \(a-b\), \(a-c\), \(b-c\), \(\ldots\) in the denominators by their sines, and the powers of \(a\), \(b\), \(c\), \(\ldots\) by the powers of the sines or cosines of \(a\), \(b\), \(c\), \(\ldots\). The following way of deriving the trigonometric formula from the algebraic one may, however, be new, and may deserve some attention.

Let the number \(p\) be taken two units less than the number of elements, so that it has its greatest possible value. First consider the special case where the number of elements is \(5\) and thus \(p=3\). The algebraic identity is then
\[\frac{a^3}{(a-b)(a-c)(a-d)(a-e)}+\frac{b^3}{(b-a)(b-c)(b-d)(b-e)}+\ldots=0,\]
or, if we replace \(a\), \(b\), \(\ldots\) by \(a-x\), \(b-x\), \(\ldots\) respectively,
\[\frac{(a-x)^3}{(a-b)(a-c)(a-d)(a-e)}+\frac{(b-x)^3}{(b-a)(b-c)(b-d)(b-e)}+\ldots=0.\]
Dividing the remaining terms by the first gives
\[1-(b)-(c)-(d)-(e)=0, \tag*{\(A'\))}\]
\NFolio{MB1}{574}where
\[\begin{aligned} (b)&=\frac{(b-x)^3(a-c)(a-d)(a-e)}{(a-x)^3(b-c)(b-d)(b-e)}, \\ (c)&=\frac{(c-x)^3(a-b)(a-d)(a-e)}{(a-x)^3(c-b)(c-d)(c-e)}, \end{aligned}\]
and so on.

But we can express the value of \((b)\) by
\[(b)=\left(\frac{b-x}{a-x}:\frac{b-c}{a-c}\right)\left(\frac{b-x}{a-x}:\frac{b-d}{a-d}\right)\left(\frac{b-x}{a-x}:\frac{b-e}{a-e}\right),\]
which can be regarded as a product of three cross-ratios. For if we take an arbitrary point \(Z\) on a straight line \(l\) and six other points \(X\), \(A\), \(B\), \(C\), \(D\), \(E\) so that, taking account of the signs of \(x\), \(a\), \(b\), \(\ldots\), we have
\[ZX=x,\quad ZA=a,\quad ZB=b,\quad \ldots,\quad ZE=e,\]
then
\[(b)=\left(\frac{XB}{XA}:\frac{CB}{CA}\right)\left(\frac{XB}{XA}:\frac{DB}{DA}\right)\left(\frac{XB}{XA}:\frac{EB}{EA}\right)\]
gives the product of the three cross-ratios in which one and the same line \(BA\) is divided at \(X\) and \(C\), at \(X\) and \(D\), and at \(X\) and \(E\) (Baryc. Calc., \Go{en-1.2-s182}{§ 182}).

A cross-ratio has the remarkable and very easily proved property that its value is unchanged if, in place of its line segments, we put the sines of the angles made with one another by the straight lines drawn from an arbitrary point \(O\) outside the straight line \(l\) to the endpoints of the segments. Accordingly, for example,
\[\frac{XB}{XA}:\frac{CB}{CA}=\frac{\sin XOB}{\sin XOA}:\frac{\sin COB}{\sin COA}.\]
Thus if we set the angles, counted toward one and the same side, that the lines \(OX\), \(OA\), \(OB\), \(\ldots\), \(OE\) make with \(OZ\) equal to \(\varphi\), \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) respectively, we have
\[\frac{b-x}{a-x}:\frac{b-c}{a-c}=\frac{XB}{XA}:\frac{CB}{CA}=\frac{\sin(\beta-\varphi)}{\sin(\alpha-\varphi)}:\frac{\sin(\beta-\gamma)}{\sin(\alpha-\gamma)},\]
and likewise
\[\begin{aligned} \frac{b-x}{a-x}:\frac{b-d}{a-d}&=\frac{\sin(\beta-\varphi)}{\sin(\alpha-\varphi)}:\frac{\sin(\beta-\delta)}{\sin(\alpha-\delta)}, \\ \frac{b-x}{a-x}:\frac{b-e}{a-e}&=\frac{\sin(\beta-\varphi)}{\sin(\alpha-\varphi)}:\frac{\sin(\beta-\varepsilon)}{\sin(\alpha-\varepsilon)}. \end{aligned}\]
\NFolio{MB1}{575}This gives
\[(b)=\frac{\sin(\beta-\varphi)^3\sin(\alpha-\gamma)\sin(\alpha-\delta)\sin(\alpha-\varepsilon)}{\sin(\alpha-\varphi)^3\sin(\beta-\gamma)\sin(\beta-\delta)\sin(\beta-\varepsilon)},\]
and in the same way we find
\[(c)=\frac{\sin(\gamma-\varphi)^3\sin(\alpha-\beta)\sin(\alpha-\delta)\sin(\alpha-\varepsilon)}{\sin(\alpha-\varphi)^3\sin(\gamma-\beta)\sin(\gamma-\delta)\sin(\gamma-\varepsilon)},\]
and so on. Now substitute these values of \((b)\), \((c)\), \(\ldots\) in equation \(A'\)). On multiplying by \(\frac{\sin(\alpha-\varphi)^3}{\sin(\alpha-\beta)\ldots\sin(\alpha-\varepsilon)}\), we get
\[\begin{gathered} \frac{\sin(\alpha-\varphi)^3}{\sin(\alpha-\beta)\sin(\alpha-\gamma)\sin(\alpha-\delta)\sin(\alpha-\varepsilon)} \\ +\frac{\sin(\beta-\varphi)^3}{\sin(\beta-\alpha)\sin(\beta-\gamma)\sin(\beta-\delta)\sin(\beta-\varepsilon)}+\ldots=0, \end{gathered}\]
an equation that must be an identity, since the angles \(\varphi\), \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) are independent of one another just as the quantities \(x\), \(a\), \(b\), \(c\), \(d\), \(e\) are.

In the same way we see that for an arbitrary number \(n\) of angular elements \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\mu\), \(\nu\), if for brevity we set
\[\begin{array}{c} \frac{1}{\sin(\alpha-\beta)\sin(\alpha-\gamma)\ldots\sin(\alpha-\nu)}=[\alpha], \\[7pt] \frac{1}{\sin(\beta-\alpha)\sin(\beta-\gamma)\ldots\sin(\beta-\nu)}=[\beta], \\[7pt] \hdotsfor{1} \\ \frac{1}{\sin(\nu-\alpha)\sin(\nu-\beta)\ldots\sin(\nu-\mu)}=[\nu] \end{array},\]
the equation
\[[\alpha]\sin(\alpha-\varphi)^{n-2}+[\beta]\sin(\beta-\varphi)^{n-2}+\ldots+[\nu]\sin(\nu-\varphi)^{n-2}=0. \tag*{\(O\))}\]
holds.

First, if \(n\), and with it \(n-2\), is an \Sp{even} number, then we can expand \(\sin(\alpha-\varphi)^{n-2}\) in a series of the form
\[\begin{aligned} A&+B\cos 2(\alpha-\varphi)+C\cos 4(\alpha-\varphi)+\ldots+N\cos(n-2)(\alpha-\varphi) \\ &=A+B\cos 2\alpha\cos 2\varphi+\ldots+N\cos(n-2)\alpha\cos(n-2)\varphi \\ &\quad +B\sin 2\alpha\sin 2\varphi+\ldots+N\sin(n-2)\alpha\sin(n-2)\varphi, \end{aligned}\]
where \(A\), \(B\), \(C\), \(\ldots\), \(N\) denote numbers depending in a familiar way on \(n-2\). Proceeding in the same way with \(\sin(\beta-\varphi)^{n-2}\), \(\ldots\), \(\sin(\nu-\varphi)^{n-2}\) and substituting all these expansions in \(O\)), we get an equation of the form
\[\begin{aligned} 0=A_1&+B_1\cos 2\varphi+C_1\cos 4\varphi+\ldots+N_1\cos(n-2)\varphi \\ &+B_2\sin 2\varphi+C_2\sin 4\varphi+\ldots+N_2\sin(n-2)\varphi, \end{aligned}\]
which must hold for all values of \(\varphi\). But this is possible only if every one of the coefficients \(A_1\), \(B_1\), \(B_2\), \(C_1\), \(C_2\), \(\ldots\), \NFolio{MB1}{576}\(N_1\), \(N_2\) is zero. Thus when the number of elements is even, we get the particular formulas
\[\begin{array}{c}{} [\alpha]+[\beta]+[\gamma]+\ldots+[\nu]=0 \\ {[\alpha]}\begin{matrix}\cos\\ \sin\end{matrix}2\alpha+[\beta]\begin{matrix}\cos\\ \sin\end{matrix}2\beta+\ldots+[\nu]\begin{matrix}\cos\\ \sin\end{matrix}2\nu=0 \\ {[\alpha]}\begin{matrix}\cos\\ \sin\end{matrix}4\alpha+[\beta]\begin{matrix}\cos\\ \sin\end{matrix}4\beta+\ldots+[\nu]\begin{matrix}\cos\\ \sin\end{matrix}4\nu=0 \\ \hdotsfor{1} \\ {[\alpha]}\begin{matrix}\cos\\ \sin\end{matrix}(n-2)\alpha+[\beta]\begin{matrix}\cos\\ \sin\end{matrix}(n-2)\beta+\ldots+[\nu]\begin{matrix}\cos\\ \sin\end{matrix}(n-2)\nu=0. \end{array}\]

If, on the other hand, \(n\) is \Sp{odd}, then
\[\begin{gathered} \sin(\alpha-\varphi)^{n-2}=A'\sin(\alpha-\varphi)+B'\sin 3(\alpha-\varphi) \\ +C'\sin 5(\alpha-\varphi)+\ldots+N'\sin(n-2)(\alpha-\varphi), \end{gathered}\]
from which the formulas
\[\begin{array}{c}{} [\alpha]\begin{matrix}\sin\\ \cos\end{matrix}\alpha+[\beta]\begin{matrix}\sin\\ \cos\end{matrix}\beta+\ldots+[\nu]\begin{matrix}\sin\\ \cos\end{matrix}\nu=0 \\ {[\alpha]}\begin{matrix}\sin\\ \cos\end{matrix}3\alpha+[\beta]\begin{matrix}\sin\\ \cos\end{matrix}3\beta+\ldots+[\nu]\begin{matrix}\sin\\ \cos\end{matrix}3\nu=0 \\ \hdotsfor{1} \\ {[\alpha]}\begin{matrix}\sin\\ \cos\end{matrix}(n-2)\alpha+\ldots+[\nu]\begin{matrix}\sin\\ \cos\end{matrix}(n-2)\nu=0 \end{array}\]
follow by reasoning exactly like the preceding. In general, then, we have
\[[\alpha]\begin{matrix}\sin\\ \cos\end{matrix}p\alpha+[\beta]\begin{matrix}\sin\\ \cos\end{matrix}p\beta+\ldots+[\nu]\begin{matrix}\sin\\ \cos\end{matrix}p\nu=0, \tag*{I)}\]
where \(p\) is smaller in absolute value than \(n\), and \(n-p\) is an even number.

Finally, it is easy to see how, with the same conditions on \(p\), we can infer the formula
\[[\alpha]\left(\begin{matrix}\sin\\ \cos\end{matrix}\alpha\right)^p+[\beta]\left(\begin{matrix}\sin\\ \cos\end{matrix}\beta\right)^p+\ldots+[\nu]\left(\begin{matrix}\sin\\ \cos\end{matrix}\nu\right)^p=0 \tag*{II)}\]
from this.

\Sp{Addition}. The latter formula can be written more generally still as
\[\begin{aligned} &[\alpha]\begin{matrix}\sin\\ \cos\end{matrix}(\alpha-\varphi)\begin{matrix}\sin\\ \cos\end{matrix}(\alpha-\chi)\begin{matrix}\sin\\ \cos\end{matrix}(\alpha-\psi)\ldots \\ &+[\beta]\begin{matrix}\sin\\ \cos\end{matrix}(\beta-\varphi)\begin{matrix}\sin\\ \cos\end{matrix}(\beta-\chi)\begin{matrix}\sin\\ \cos\end{matrix}(\beta-\psi)\ldots \\ &+\ldots \\ &+[\nu]\begin{matrix}\sin\\ \cos\end{matrix}(\nu-\varphi)\begin{matrix}\sin\\ \cos\end{matrix}(\nu-\chi)\begin{matrix}\sin\\ \cos\end{matrix}(\nu-\psi)\ldots=0, \end{aligned} \tag*{III)}\]
\NFolio{MB1}{577}where the number of elements \(\varphi\), \(\chi\), \(\psi\), \(\ldots\) is equal to the earlier \(p\), and thus less than the number of elements \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\nu\) by an even number.

We see at once that this is right if we turn the products of sines or cosines by which \([\alpha]\), \([\beta]\), \(\ldots\), \([\nu]\) are multiplied into sums of sines and cosines of multiples of \(\alpha\), \(\beta\), \(\ldots\), \(\nu\). For in the equation in this form, it follows from I) that each sum of terms containing the same multiples of \(\alpha\), \(\beta\), \(\ldots\), \(\nu\) is separately zero.

Formula III) also has a special application to the sphere. Let \(A\), \(B\), \(C\), \(\ldots\) be \(n\) points on a great circle of the sphere, and \(P\), \(Q\), \(\ldots\) be \(p\) points lying anywhere on the sphere outside the circle. From the latter points drop the spherical perpendiculars \(PP'\), \(QQ'\), \(\ldots\) onto the circle. Set the spherical distances of the points \(A\), \(B\), \(C\), \(\ldots\) and \(P'\), \(Q'\), \(\ldots\) from a starting point chosen arbitrarily on the circle equal to \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) and \(\varphi\), \(\chi\), \(\ldots\) respectively. Then by that formula we have
\[\frac{\cos AP'\cdot \cos AQ'\ldots}{\sin AB\cdot \sin AC\cdot \sin AD\ldots}+\frac{\cos BP'\cdot \cos BQ'\ldots}{\sin BA\cdot \sin BC\cdot \sin BD\ldots}+\ldots=0.\]

Multiplying this equation by
\[\cos PP'\cdot \cos QQ'\ldots\]
and noting that
\[\begin{gathered} \cos AP'\cdot \cos PP'=\cos AP,\quad \cos AQ'\cdot \cos QQ'=\cos AQ,\quad \ldots, \\ \cos BP'\cdot \cos PP'=\cos BP, \end{gathered}\]
and so on, gives
\[\frac{\cos AP\cdot \cos AQ\ldots}{\sin AB\cdot \sin AC\cdot \sin AD\ldots}+\frac{\cos BP\cdot \cos BQ\ldots}{\sin BA\cdot \sin BC\cdot \sin BD\ldots}+\ldots=0.\]

In particular, then, for \(n=3\) and \(p=1\) we have
\[\frac{\cos AP}{\sin AB\cdot \sin AC}+\frac{\cos BP}{\sin BA\cdot \sin BC}+\frac{\cos CP}{\sin CA\cdot \sin CB}=0,\]
or
\[\sin BC\cdot \cos AP+\sin CA\cdot \cos BP+\sin AB\cdot \cos CP=0\FnM{en9}.\]\FnT{en9}{If we take the points \(A\), \(B\), \(C\), \(P\) to be very close to one another and take account only of the third powers of their mutual distances, then
\[\sin BC\cdot \cos AP=(BC-\frac{1}{6}BC^3)(1-\frac{1}{2}AP^2)=BC-\frac{1}{2}BC\cdot AP^2-\frac{1}{6}BC^3,\]
and so on. This reduces the formula above to
\[BC\cdot AP^2+CA\cdot BP^2+AB\cdot CP^2=-\frac{1}{3}(BC^3+CA^3+AB^3)=-BC\cdot CA\cdot AB,\]
since \(BC+CA+AB=0\). This is a familiar relation for a system of three points \(A\), \(B\), \(C\) on a straight line and a fourth point \(P\) outside it.}\NFolio{MB1}{578}For \(n=4\) and \(p=2\) we have
\[\begin{gathered} \frac{\cos AP\cdot \cos AQ}{\sin AB\cdot \sin AC\cdot \sin AD}+\frac{\cos BP\cdot \cos BQ}{\sin BA\cdot \sin BC\cdot \sin BD} \\ +\frac{\cos CP\cdot \cos CQ}{\sin CA\cdot \sin CB\cdot \sin CD}+\frac{\cos DP\cdot \cos DQ}{\sin DA\cdot \sin DB\cdot \sin DC}=0. \end{gathered}\]
For \(n=5\) we can set \(p=1\) or \(=3\), and so on.

\ShortRule
The derivation just given of the trigonometric formulas I) and II) from the algebraic formula \(A\)) made use of a geometric argument. If one found this inadmissible because the subject of the inquiry is purely analytic, we could proceed as follows without changing the substance of the proof. Express the ratio
\[\frac{a-c}{b-c}:\frac{a-d}{b-d}\]
by \((a,\penalty300 b,\penalty300 c,\penalty300 d)\), on the model of the notation used in my Baryc. Calcul (\Go{en-1.2-s183}{§ 183}). Then, as there (\Go{en-1.2-s184}{§ 184}), the three functions arising from \((a,\penalty300 b,\penalty300 c,\penalty300 d)\) by interchanging two neighboring letters are
\[\EqKey{en-eq-2360-1}(b,a,c,d)=\frac{1}{(a,b,c,d)}, \tag*{1)}\]
\[\EqKey{en-eq-2360-2}(a,b,d,c)=\frac{1}{(a,b,c,d)}, \tag*{2)}\]
\[\EqKey{en-eq-2360-3}(a,c,b,d)=1-(a,b,c,d). \tag*{3)}\]
This lets us express in turn all the other functions formed by permuting the four elements \(a\), \(b\), \(c\), \(d\) in terms of \((a,\penalty300 b,\penalty300 c,\penalty300 d)\) as well.

Furthermore (\Go{en-1.2-s185}{§ 185}), we have
\[\EqKey{en-eq-2361-4}(a,b,c,d)(a,b,e,c)=(a,b,e,d), \tag*{4)}\]
which lets us eliminate one element \(c\) from two functions having the three elements \(a\), \(b\), \(c\) in common. That is, it lets us find the function formed from the other four elements, with the help of formulas \Go{en-eq-2360-1}{1)}, \Go{en-eq-2360-2}{2)} and \Go{en-eq-2360-3}{3)} even when the elements occur in any order in the two given functions other than the order in \Go{en-eq-2361-4}{4)}.

It follows further that when three functions with the same three elements \(a\), \(b\), \(c\) are given, for instance
\[(a,b,c,d)=D,\quad (a,b,c,e)=E,\quad (a,b,c,f)=F,\]
\NFolio{MB1}{579}we can eliminate two of these elements, say \(b\) and \(c\), and thus express \((a,\penalty300 d,\penalty300 e,\penalty300 f)\) in terms of \(D\), \(E\), \(F\). If the fourth function
\[(a,b,c,g)=G\]
is also given, we will be able to eliminate \(a\) as well and so express \((d,\penalty300 e,\penalty300 f,\penalty300 g)\) in terms of \(D\), \(E\), \(F\), \(G\). In fact we find (\Go{en-1.2-s186}{§ 186})
\[(d,e,f,g)=(D,E,F,G).\]

Thus suppose that for \(n\) quantities \(a\), \(b\), \(c\), \(d\), \(e\), \(f\), \(\ldots\) we are given the \(n-3\) functions \(D\), \(E\), \(F\), \(\ldots\), each having as its elements the first three \(a\), \(b\), \(c\) and one of the \(n-3\) remaining quantities \(d\), \(e\), \(f\), \(\ldots\). From these functions, which are evidently independent of one another, we can determine all the other functions that can be formed from four of the \(n\) quantities (\Go{en-1.2-s187}{§ 187}), and do so merely by repeatedly applying the algorithm expressed by the four formulas \Go{en-eq-2360-1}{1)}, \(\ldots\), \Go{en-eq-2361-4}{4)}.

If, then, we have any identity between any of the functions formed from \(a\), \(b\), \(c\), \(d\), \(e\), \(f\), \(\ldots\), and substitute for those functions their values in terms of \(D\), \(E\), \(F\), \(\ldots\), the equation that results between \(D\), \(E\), \(F\), \(\ldots\) must also be an identity. Otherwise it would express a dependence among the mutually independent \(D\), \(E\), \(F\), \(\ldots\). Thus without knowing anything more of how the function represented by \((a,\penalty300 b,\penalty300 c,\penalty300 d)\) is made up from \(a\), \(b\), \(c\), \(d\), the algorithm in question is enough on its own to prove that any equation between such functions is an identity whenever it is one.

Thus if the relations \Go{en-eq-2360-1}{1)}, \(\ldots\), \Go{en-eq-2361-4}{4)} on which that algorithm is based also hold for a function made up in some other way from four elements, then any equation between functions of the former kind, provided it is an identity, must remain an identity when functions of the other kind are substituted for them.

Now such another function of four elements \(a\), \(b\), \(c\), \(d\) is
\[\frac{\sin(a-c)}{\sin(b-c)}:\frac{\sin(a-d)}{\sin(b-d)}.\]
For if we denote it by \([a,\penalty300 b,\penalty300 c,\penalty300 d]\), we clearly have
\[[b,a,c,d]=[a,b,d,c]=\frac{1}{[a,b,c,d]}.\]
Then
\[[a,c,b,d]=1-[a,b,c,d],\]
\NFolio{MB1}{580}since
\[\begin{gathered} \sin(a-b)\sin(c-d)+\sin(a-c)\sin(d-b) \\ +\sin(a-d)\sin(b-c)=0. \end{gathered}\]
We also have
\[[a,b,c,d][a,b,e,c]=[a,b,e,d].\]
Thus every identity between functions of the first kind, \((a,\penalty300 b,\penalty300 c,\penalty300 d)\), etc., will remain an identity if we substitute the functions \([a,\penalty300 b,\penalty300 c,\penalty300 d]\), etc., for them. Now in the identity
\[1=(b)+(c)+(d)+(e), \tag*{\(A'\))}\]
each of the four terms \((b)\), \(\ldots\), \((e)\) was a product of functions of the first kind, namely
\[\begin{aligned} (b)&=(b,a,x,c)(b,a,x,d)(b,a,x,e), \\ (c)&=(c,a,x,b)(c,a,x,d)(c,a,x,e), \end{aligned}\]
and so on. Hence the equation
\[1=[b]+[c]+[d]+[e]\]
with
\[[b]=[b,a,x,c][b,a,x,d][b,a,x,e],\]
and so on, must also be an identity. The rest follows from this in the way already shown.

\selectlanguage{english}\frenchspacing
\UnitStart{12}{No. 12}{12. The Condition for Five Points to Lie on a Sphere, Reported by Dr. Luchterhand at the End of Volume … (1843)}
\Source{\emph{Crelle’s Journal}~26 (1843). \emph{Gesammelte Werke}~I (1885), pp.~581--588}
\PaperTitle{\NFolio{MB1}{581}The Condition for Five Points to Lie on a Sphere, Reported by Dr. Luchterhand at the End of Volume 23, Derived from a Barycentric Principle.}
\Center{[Crelle's Journal 1843, vol. 26, p. 26--31.]}
\NFolio{MB1}{583}Dr. \Sp{Luchterhand} derives in Crelle's Journal, vol. 23, p. 375, the relation that holds between the rectangular coordinates of five points on a sphere. By interpreting this relation geometrically he arrives at the remarkable proposition that \emph{if, of the five pyramids determined by taking four of the five points at a time, we multiply the volume of each by the square of the distance of the remaining fifth point from any sixth point, the sum of three of these products equals the sum of the other two.} The corresponding proposition for the plane is added in a note.

The following barycentric considerations probably give the simplest proof of these propositions. In them the propositions appear as special cases of more general propositions, and the latter in turn as particular applications of a barycentric principle that may also be of use in many other geometric investigations.

1. In a rectangular coordinate system, let \((X,Y,Z)\) be the center of gravity of the weights \(m\), \(m'\), etc., located at the points \((x,y,z)\), \((x',y',z')\), etc. Here, where only spatial quantities enter into consideration, these weights are to be understood as arbitrary numbers, some of which can also be negative. Then, as is well known,
\[X=\frac{mx+m'x'+\ldots}{m+m'+\ldots}\text{ or }m(X-x)+m'(X-x')+\ldots=0,\]
hence
\[\begin{gathered} mx^2+m'x'^2+\ldots=m[X+(x-X)]^2+m'[X+(x'-X)]^2+\ldots \\ =(m+m'+\ldots)X^2+m(x-X)^2+m'(x'-X)^2+\ldots, \end{gathered} \tag*{\(a\))}\]
and likewise
\[\begin{gathered} my^2+m'y'^2+\ldots=(m+m'+\ldots)Y^2+m(y-Y)^2 \\ +m'(y'-Y)^2+\ldots, \end{gathered} \tag*{\(b\))}\]
\[\begin{gathered} mz^2+m'z'^2+\ldots=(m+m'+\ldots)Z^2+m(z-Z)^2 \\ +m'(z'-Z)^2+\ldots. \end{gathered} \tag*{\(c\))}\]
\NFolio{MB1}{584}Adding \emph{a}), \emph{b}) and \emph{c}), and denoting the origin of the coordinate system by \(O\), the points \((x,y,z)\), \((x',y',z')\), etc., by \(A\), \(A'\), \(\ldots\), and their center of gravity \((X,Y,Z)\) by \(S\), gives
\[\begin{gathered} m\cdot OA^2+m'\cdot OA'^2+\ldots=(m+m'+\ldots)OS^2+m\cdot SA^2 \\ +m'\cdot SA'^2+\ldots. \end{gathered} \tag*{\(d\))}\]

Thus if \(S\) is the center of gravity of the points \(A\), \(A'\), \(\ldots\), to which the weights \(m\), \(m'\), \(\ldots\) belong respectively, then wherever the point \(O\) is taken, the aggregate
\[m\cdot OA^2+m'\cdot OA'^2+\ldots-(m+m'+\ldots)OS^2\]
is always of the same magnitude. We find its value
\[m\cdot SA^2+m'\cdot SA'^2+\ldots,\]
which follows from \emph{d}), by letting \(O\) coincide with \(S\).

2. To express these relations a little more simply, add to the system of points \(A\), \(A'\), \(\ldots\) loaded with weights \(m\), \(m'\), \(\ldots\) the center of gravity \(S\) itself, with a weight equal to the negative of the sum of the weights at \(A\), \(A'\), \(\ldots\). This gives a system in which the sum of the weights is zero and which has no center of gravity at all. But for just that reason it has the property that each of its points is the center of gravity of all the others. For example, \(A\) is the center of gravity of \(A'\), \(\ldots\) and \(S\) with the respective weights \(m'\), \(\ldots\) and \(-(m+m'+\ldots)\). Baryc. Calcul, \Go{en-1.1-s10}{§ 10}.

Let the statement that the system of points \(A\), \(B\), \(C\), \(\ldots\) with weights \(a\), \(b\), \(c\), \(\ldots\) has no center of gravity be expressed by
\[aA+bB+cC+\ldots=0.\]
We must then always have
\[a+b+c+\ldots=0\]
as well (ibid., \Go{en-1.1-s15}{§ 15}, 4). The geometric meaning is that if parallels drawn through \(A\), \(B\), \(C\), \(\ldots\) in any direction are cut at \(A'\), \(B'\), \(C'\), \(\ldots\) by any plane that is not parallel to this direction, then
\[a\cdot AA'+b\cdot BB'+c\cdot CC'+\ldots=0\]
(\Go{en-1.1-s13}{§ 13}). Or, what amounts to the same thing, wherever the point \(Z\) is taken, the polygon whose sides are parallel to \(ZA\), \(ZB\), \(ZC\), \(\ldots\) and respectively equal to \(a\cdot ZA\), \(b\cdot ZB\), \(c\cdot ZC\), \(\ldots\) returns to itself, or is closed.

Combining this with the proposition about the center of gravity proved in 1., we now draw the following conclusion.

\emph{If}
\[aA+bB+cC+\ldots=0,\]
\NFolio{MB1}{585}\emph{then for every position of the point \(O\) the sum}
\[a\cdot OA^2+b\cdot OB^2+c\cdot OC^2+\ldots\]
\emph{has the same magnitude.} Or equivalently, \emph{however we choose the points \(O\) and \(P\), we have}
\[a(OA^2-PA^2)+b(OB^2-PB^2)+c(OC^2-PC^2)+\ldots=0.\]

3. \Sp{Applications}. Taking due account of the signs when a straight line, a triangle, or a three-sided pyramid is denoted by writing side by side the two, three, or four letters assigned to its endpoints or vertices (Bar. Calc., \Go{en-1.1-s1}{§§ 1}, \Go{en-1.1-s18}{18} and \Go{en-1.1-s19}{19}), we have, if three points \(A\), \(B\), \(C\) lie on a straight line,
\[aA+bB+cC=0,\]
where the ratios are
\[a:b:c=BC:CA:AB\]
(\Go{en-1.1-s22}{§ 22}, \emph{c}), or in brief,
\[BC\cdot A+CA\cdot B+AB\cdot C=0.\]
Likewise for four points \(A\), \(B\), \(C\), \(D\) contained in a plane (\Go{en-1.1-s24}{§ 24}, \emph{c}) we have
\[BCD\cdot A-CDA\cdot B+DAB\cdot C-ABC\cdot D=0,\]
and for five points \(A\), \(\ldots\), \(E\) in space (\Go{en-1.1-s26}{§ 26}, \emph{c}) we have
\[\begin{gathered} BCDE\cdot A+CDEA\cdot B+DEAB\cdot C+EABC\cdot D \\ +ABCD\cdot E=0. \end{gathered}\]
Thus wherever the points \(O\) and \(P\) may be taken, if \(A\), \(B\) and \(C\) lie on a straight line, we have
\[BC(OA^2-PA^2)+CA(OB^2-PB^2)+AB(OC^2-PC^2)=0. \tag*{[1]}\]
If \(A\), \(B\), \(C\) and \(D\) lie in a plane, we have
\[\begin{gathered} BCD(OA^2-PA^2)-CDA(OB^2-PB^2) \\ +DAB(OC^2-PC^2)-ABC(OD^2-PD^2)=0, \end{gathered} \tag*{[2]}\]
and if \(A\), \(\ldots\), \(E\) are any five points in space, we have
\[\begin{gathered} BCDE(OA^2-PA^2)+CDEA(OB^2-PB^2) \\ +DEAB(OC^2-PC^2)+EABC(OD^2-PD^2) \\ +ABCD(OE^2-PE^2)=0. \end{gathered} \tag*{[3]}\]

4. \Sp{Further Consequences}. \emph{a}) Let the point \(P\) in [1] coincide with \(A\). This gives
\[\begin{gathered} BC\cdot OA^2+CA\cdot OB^2+AB\cdot OC^2=CA\cdot AB^2+AB\cdot CA^2 \\ =CA\cdot AB(CA+AB)=CA\cdot AB\cdot CB, \end{gathered}\]
which we can also write as
\[AB\cdot OC^2+BC\cdot OA^2=AC\cdot OB^2+AB\cdot BC\cdot AC.\]
\NFolio{MB1}{586}This formula, in which all the terms are positive if \(B\) is taken between \(A\) and \(C\), expresses the familiar relation in a triangle \(ACO\) in which the vertex \(O\) is joined to a point \(B\) on the base \(AC\).

\emph{b}) If in [2] we suppose that the four points \(A\), \(\ldots\), \(D\) lie on a circle and take \(P\) to be its center, we have
\[PA^{2}=PB^{2}=PC^{2}=PD^{2}.\]
Since we always have
\[BCD-CDA+DAB-ABC=0\]
(Bar. Calc., \Go{en-1.1-s18}{§ 18}, \emph{c}), [2] reduces to
\[BCD\cdot OA^{2}-CDA\cdot OB^{2}+DAB\cdot OC^{2}-ABC\cdot OD^{2}=0.\]
Here, if \(A\), \(B\), \(C\), \(D\) is the order in which the four points follow one another around the circle, all four triangles \(BCD\), \(CDA\), etc., have the same sign. Notice too that the point \(O\) may lie outside the plane of the circle. This is \Sp{Luchterhand}'s relation for the circle.

\emph{c}) If \(A\), \(B\), \(C\), \(D\), \(E\) are five points on the surface of a sphere with center \(P\), then
\[PA^{2}=PB^{2}=\text{ etc.}\]
For this reason, and since we always have
\[BCDE+CDEA+\ldots+ABCD=0\]
(\Go{en-1.1-s20}{§ 20}, \emph{d}), under our assumption formula [3] reduces to
\[\begin{gathered}BCDE\cdot OA^{2}+CDEA\cdot OB^{2}+DEAB\cdot OC^{2}+EABC\cdot OD^{2}\\+ABCD\cdot OE^{2}=0.\end{gathered}\]
Suppose, as is always possible, that the points \(A\) and \(E\) lie on opposite sides of plane \(BCD\). Then, as we can easily see from \Go{en-1.1-s19}{§ 19} with the help of a drawing, of the five pyramids \(BCDE\), \(\ldots\), \(ABCD\) in the formula, the first and the last have the same sign, and the other three the opposite sign. This is \Sp{Luchterhand}'s theorem for the sphere.

\emph{d}) To add one more consequence, suppose that the four points \(A\), \(B\), \(C\), \(D\) in [2] lie on an ellipse with \(O\) and \(P\) as its two foci. Then the common value in
\[OA+PA=OB+PB=\text{ etc.}\]
is equal to the major axis of the ellipse, which we call \(2a\). This gives
\[OA^{2}-PA^{2}=2a(OA-PA)=2a(2OA-2a),\]
and likewise
\[OB^{2}-PB^{2}=2a(2OB-2a),\text{ etc.}\]
\NFolio{MB1}{587}So equation [2] becomes
\[BCD(OA-a)-CDA(OB-a)+\ldots=0,\]
or, since
\[BCD-CDA+\ldots=0,\]
\[OA\cdot BCD-OB\cdot CDA+OC\cdot DAB-OD\cdot ABC=0. \tag*{\(K\))}\]

Quite similar reasoning leads to the same equation on the assumption that \(A\), \(B\), \(C\), \(D\) lie on a hyperbola whose foci are \(O\) and \(P\). Moreover, a conic is completely determined by three points on it and one of its two foci. We conclude \emph{that equation \(K\)) gives the necessary and sufficient condition for four points \(A\), \(B\), \(C\), \(D\) of a plane to lie on a conic of which \(O\) is one focus.}

\Sp{Additions}. \emph{a}) Resolve triangles \(BCD\), \(CDA\), \(\ldots\) into triangles all having \(O\) as vertex. We then have
\[\begin{aligned}BCD&=OBC+OCD+ODB,\\CDA&=OCD+ODA+OAC\end{aligned},\]
etc., and equation \(K\)) becomes
\[\begin{aligned}&(OD-OA)OBC+(OB-OA)OCD+(OB-OC)ODA\\&+(OD-OC)OAB+(OC-OA)ODB+(OD-OB)OCA=0.\end{aligned}\]

From this follows immediately the equation between the polar coordinates of four points of a conic when one focus is taken as the pole (or the equation between the radius vectors and longitudes of four positions of a planet). For if we set
\[OA=r,\quad OB=r',\quad OC=r'',\quad OD=r'''\]
and set the angles these four lines make, counted toward the same side, with a baseline drawn in the plane of the conic equal to \(l\), \(l'\), \(l''\), \(l'''\), then the triangles are
\[OBC=\frac{1}{2}r'r''\sin(l''-l'),\quad OCD=\frac{1}{2}r''r'''\sin(l'''-l''),\]
etc., and the preceding equation becomes
\[\begin{aligned}&(r'''-r)r'r''\sin(l''-l')+(r'-r)r''r'''\sin(l'''-l'')\\&+(r'-r'')r'''r\sin(l-l''')+(r'''-r'')rr'\sin(l'-l)\\&+(r''-r)r'''r'\sin(l'-l''')+(r'''-r')r''r\sin(l-l'')=0.\end{aligned}\]
The same equation must also result from elimination using the four equations
\[\begin{aligned}p&=r[1+e\cos(l-\omega)],\quad&p&=r''[1+e\cos(l''-\omega)],\\p&=r'[1+e\cos(l'-\omega)],\quad&p&=r'''[1+e\cos(l'''-\omega)]\end{aligned},\]
which express in order that the four points \NFolio{MB1}{588}\((r, l)\), \((r', l')\), \((r'', l'')\), \((r''', l''')\) lie on a conic whose half-parameter equals \(p\), whose eccentricity equals \(e\), whose principal axis makes an angle equal to \(\omega\) with the baseline, and one of whose foci is the origin of the coordinates.

\emph{b}) If in [2] we assume, as before, that
\[OA\pm PA=OB\pm PB=\text{ etc. }=2a,\]
without also assuming that \(O\) and \(P\) lie in a plane with \(A\), \(B\), \(C\), \(D\), then \(A\), \(..\), \(D\) are four points of a surface generated by rotating a conic with foci \(O\) and \(P\) about its principal axis. \emph{Thus equation \(K\)) also holds when \(A\), \(B\), \(C\), \(D\) lie on the intersection of a plane with such a surface of revolution having \(O\) as one of its foci.}

\emph{c}) Since equation \(K\)) must still hold even when only \(O\) is in plane \(ABCD\) and \(P\) is outside it, and since in this case by proposition \emph{d}) \(A\), \(..\), \(D\) lie on a conic with \(O\) as focus, we can further conclude as follows.

\emph{If a surface is generated by rotating a conic about its principal axis, its section by any plane through one focus of the conic is itself a conic with the same focus.}

\emph{d}) Treating equation [3] in much the same way as [2], we find
\[\begin{gathered}OA\cdot BCDE+OB\cdot CDEA+OC\cdot DEAB\\+OD\cdot EABC+OE\cdot ABCD=0,\end{gathered}\]
\emph{as the equation of condition for five points \(A\), \(\ldots\), \(E\) to lie on a surface with \(O\) as one of its foci, generated by rotating a conic about its principal axis.}

Resolve each of the five pyramids \(BCDE\), etc., into four others, each having \(O\) as vertex. This gives, for example,
\[BCDE=OCDE-ODEB+OEBC-OBCD\]
(end of \Go{en-1.1-s20}{§ 20}), and the previous equation becomes
\[\sum(OA-OB)OCDE+\sum(OA-OD)OEBC=0.\]
Here each of the two summation expressions represents a sum of five terms, each obtained from the one before it, and the second from the first one written down, by changing \(A\), \(B\), \(C\), \(D\), \(E\) into \(B\), \(C\), \(D\), \(E\), \(A\) respectively.

\selectlanguage{english}\frenchspacing
\UnitStart{13}{No. 13}{13. Generalization of Pascal’s Theorem on the Hexagon Inscribed in a Conic (1847)}
\Source{\emph{Leipziger Sitzungsberichte}~1 (1847). \emph{Gesammelte Werke}~I (1885), pp.~589--595}
\PaperTitle{\NFolio{MB1}{589}Generalization of Pascal's Theorem on the Hexagon Inscribed in a Conic.}
\Center{[Berichte der Königl. Sächsischen Gesellschaft der Wissenschaften math.-phys. Classe 1847, vol. 1, p. 170--175, and Crelle's Journal, vol. 36, p. 216--220.]}
\NFolio{MB1}{591}As is well known, a projective property of a plane figure is one that also belongs to every other figure obtained by projecting the first figure onto another plane by lines from a point. Thus if such a property has been proved for one projection, it has also been established for every other projection, and therefore in general. It will be most advantageous, however, to choose a projection in which as many as possible of the ratios of the figure that vary from one projection to another take the simplest possible values. This makes it as easy as possible to prove the projective property by drawing on other, nonprojective properties of the figure that follow from these simple ratios.

An example is the highly remarkable projective property of conics discovered by \Sp{Pascal}, according to which the three intersections of the opposite sides of a hexagon inscribed in such a curve lie on a straight line. Since every conic can be projected onto another plane as a circle, Pascal's theorem will have been proved for all conics once it has been shown for the circle. But there is more. Given a conic and a straight line \(l\) drawn in its plane which does not meet it, we can always choose a plane and a center of projection in such a way that the projection of the conic is a circle and the projection of every point of the straight line \(l\) lies at infinity. That is, the projections of any two straight lines in the plane of the conic that intersect on \(l\) are parallel to one another. We need then only show that if in a hexagon inscribed in a circle two consecutive sides are each parallel to its opposite side, the two \NFolio{MB1}{592}remaining opposite sides are also parallel to one another. This would establish Pascal's theorem at least for the case where the straight line \(l\) drawn through two of the three intersections does not meet the conic. That it still holds when \(l\) touches or cuts the conic can be shown by adding a simple analytic argument, even though we cannot do it by this simple method of projection.

The foregoing is roughly the route by which Mr. \Sp{Gergonne} proved the remarkable theorem in vol. 4 of his Annalen der Mathematik, p. 78 ff. The heart of this proof, as we see, is the property of a hexagon in a circle just noted and still to be shown. It rests on the elementary proposition that arcs of a circle between parallel chords are equal to one another and, conversely, that the endpoints of two equal circular arcs can be joined by parallel chords. Or, to put it more precisely and establish the property in full generality for whatever shape the hexagon in the circle may take, we can state the proposition as follows.

\emph{If two chords \(AB\) and \(A'B'\) of a circle are parallel to one another, whether the directions \(AB\) and \(A'B'\) are the same or opposite, then the arcs \(AA'\) and \(B'B\) of the circle are equal to one another when counted in the same sense. Conversely, if two arcs \(AA'\) and \(B'B\) of a circle, counted in the same sense, are equal to one another, then the chords \(AB\) and \(A'B'\) are parallel to one another.}

Thus if from any two points \(A\) and \(A'\) of a circle we draw any two parallel chords \(AB\) and \(A'B'\), and from \(B\) and \(B'\) any two other parallel chords \(BC\) and \(B'C'\), then the arcs \(AA'\) and \(B'B\) counted in the same sense are equal to one another. So are the arcs \(B'B\) and \(CC'\), and consequently so are the arcs \(CC'\) and \(AA'\). Hence the chords \(CA'\) and \(C'A\) are parallel to one another. Or, to put it another way, if in a hexagon \(ABCA'B'C'\) inscribed in a circle the first side \(AB\) is parallel to the fourth \(A'B'\), and the second \(BC\) to the fifth \(B'C'\), then the third \(CA'\) is also parallel to the sixth \(C'A\).

The proof Mr. \Sp{Gergonne} gives of this proposition differs, to be sure, from the one just given only in its outward form. But the form used here offers further evidence of the usefulness of always paying attention to the order \NFolio{MB1}{593}of the letters in the notation for geometric objects. And in this form the proof leads us almost of itself to the generalization of Pascal's theorem.

Indeed, if we draw from \(C\) and \(C'\) two more parallel chords \(CD\) and \(C'D'\) in any direction, we have the equal arcs
\[AA'=B'B=CC'=D'D.\]
Thus the chords \(AD\) and \(D'A'\) must also be parallel to one another. But all the chords now drawn form two quadrilaterals \(ABCD\) and \(A'B'C'D'\). We therefore conclude that if of two quadrilaterals \(A..D\) and \(A'..D'\) inscribed in a circle, three sides \(AB\), \(BC\), \(CD\) of one are parallel to the sides with the same names \(A'B'\), \(B'C'\), \(C'D'\) of the other, then the two remaining sides \(DA\) and \(D'A'\) are also parallel to one another.

If we follow \(CD\) and \(C'D'\) by yet another pair of parallel chords \(DE\) and \(D'E'\), then the arcs satisfy
\[AA'=\ldots=D'D=EE',\]
so the chords \(EA'\) and \(E'A\) are parallel to one another. This gives a decagon \(ABCDEA'B'C'D'E'\) inscribed in the circle, in which \(AB\) and \(A'B'\), \(BC\) and \(B'C'\), and so on, that is, each pair of opposite sides, are parallel to one another. Here the parallelism of the fifth pair follows from that of the preceding four.

Add at \(E\) and \(E'\) a fifth pair of parallel chords \(EF\) and \(E'F'\). The arcs now satisfy
\[AA'=\ldots= EE'=F'F,\]
so the chords \(FA\) and \(F'A'\) are parallel to one another. We thus get two hexagons \(ABCDEF\) and \(A'\ldots F'\) inscribed in the circle, whose sides of the same name are parallel to one another. Here again the parallelism of the last pair can be inferred from what precedes.

These few cases are already enough to see that all figures formed in this way by successively adding parallel chords are of two kinds, according as the number of pairs of parallel sides is odd or even. When the number of pairs is odd, equal to \(2m+1\), all \(4m+2\) sides form a single polygon. When the number of pairs is even, equal to \(2m\), we get two separate polygons, each with \(2m\) sides. Yet each of these figures has the property that the parallelism of any pair of sides follows from the parallelism of all the other pairs.

\NFolio{MB1}{594}It now remains to extend this property of the circle to conics in general by the laws of projection. By reasoning of exactly the same kind as above for the hexagon, we thus get the following two propositions.

I) \emph{If in a polygon of \(6\), \(10\), \(14\), etc., or generally \(4m+2\) sides inscribed in a conic, the intersections of all but one pair of opposite sides lie on a straight line, then the intersection of this last pair also lies on it.}

II) \emph{Suppose that with a polygon having an even number of sides inscribed in a conic, a second polygon with the same number of sides is inscribed in the conic in such a way that the intersections of pairs of sides with the same number in the two polygons, all but one, the last, lie on a straight line. Then the last intersection also lies on that straight line.}

Finally, I add the propositions that correspond to these by the law of duality. If desired, these too can be derived from the nature of the circle by taking the straight lines to be drawn through pairs of vertices of the multilaterals to intersect all together at the center of the circle about which the multilaterals are circumscribed (see Gergonne's paper).

I) \emph{If in a multilateral with \(4m+2\) vertices circumscribed about a conic, all the straight lines joining opposite vertices except one intersect one another at a point, then the straight line joining the remaining pair of vertices also meets that point.}

II) \emph{Suppose that with a multilateral with an even number of vertices circumscribed about a conic, a second multilateral with the same number of vertices is circumscribed in such a way that all the straight lines drawn through pairs of vertices with the same number in the two multilaterals, except one, the last, intersect at a point. Then the last straight line also meets that point.}

\ShortRule
The proposition that arcs of a circle between parallel chords are equal to one another and, conversely, that the endpoints of two equal arcs of a circle can be joined by parallel chords, can be extended to all conics if put in a slightly different way. In place of the arcs put the circular sectors that are always proportional to them, and then project the figure by parallel lines onto a plane inclined to its own plane. We get the following theorem.

\NFolio{MB1}{595}\emph{If \(AB\) and \(A'B'\) are two parallel chords of an ellipse and \(M\) is the center of the ellipse, then the elliptic sectors \(MA'A\) and \(MBB'\) are equal to each other, and so are \(MA'B\) and \(MAB'\), including in sign, as determined by the order of the letters in their expressions. Conversely, if two elliptic sectors \(MA'A\) and \(MBB'\) are equal to one another with account taken of their signs, then the chords \(AB\) and \(A'B'\) are parallel to one another.} Or put another way,

\emph{Let a point \(P\) move on an ellipse in such a way that the radius drawn to it from the center of the ellipse sweeps out equal areas in equal times. Then \(P\) traverses the arcs \(A'A\) and \(BB'\) in equal times, and likewise the arcs \(A'B\) and \(AB'\), where these arcs lie between the two parallel chords \(AB\) and \(A'B'\) of the ellipse. The converse also holds.}

As is easy to show, the same propositions hold for the hyperbola as well. The converse holds in all cases, while the direct proposition has a restriction arising from the double form of the hyperbola, by which two points of a hyperbola can be the endpoints of a hyperbolic arc only when they lie on one and the same half of the curve.

Finally, these phoronomic propositions also hold word for word for the parabola if we let a point traverse it in such a way that a straight line drawn through the point and remaining parallel to the axis of the parabola sweeps out parallel strips of equal width in equal times. This is simply parabolic projectile motion, so we can draw one further conclusion.

\emph{If a body that has been thrown traverses the arcs \(AB\) and \(CD\) in equal times, the straight lines \(AD\) and \(BC\) are parallel to one another. And if the arcs \(AB\) and \(BC\) are traced in equal times, the straight line \(AC\) is parallel to the tangent drawn to the curve at \(B\).}

\selectlanguage{english}\frenchspacing
\UnitStart{14}{No. 14}{14. On Dr. Baltzer’s Paper in the 1855 Volume of the Berichte, p. 62, Concerning Leibniz’s Quadrature … (1856)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~8 (1856). \emph{Gesammelte Werke}~I (1885), pp.~597--600}
\PaperTitle{\NFolio{MB1}{597}On Dr. Baltzer's Paper in the 1855 Volume of the Berichte, p. 62, Concerning Leibniz's Quadrature of Sectors of Conic Sections.}
\Center{[Berichte der Königl. Sächsischen Gesellschaft der Wissenschaften math.-phys. Classe 1856 vol. 8 p. 19--20.]}
\NFolio{MB1}{599}Let \(O\) be the center of an ellipse, \(AM\) an arc of it, \(OB\) the radius conjugate to \(OA\), \(X\) the intersection of \(OA\) with a line drawn through \(M\) parallel to \(OB\), \(S\) the intersection of \(OM\) with the tangent drawn to the ellipse at \(A\) and therefore parallel to \(OB\), and \(T\) the intersection of \(AS\) with the tangent drawn at \(M\). Then, as a very simple analytical calculation shows in the place cited, the ratio of the elliptic sector \(OAM\) to the area of the triangle \(OAB\), which is constant from one pair of conjugate radii to another, is given by
\[\frac{\operatorname{sect}OAM}{\operatorname{tr}OAB}=\operatorname{arc}\cos\frac{OX}{OA}=\operatorname{arc}\operatorname{tang}\frac{AS}{OB}=2\operatorname{arc}\operatorname{tang}\frac{AT}{OB}.\]

But we can also derive these same formulas directly from the nature of the circle, without any calculation, by the principle of affinity, since every ellipse is a curve affine to a circle. To do so, construct a figure \(O'A'B'M'X'S'T'\) affine to the figure \(OABMXST\) in such a way that \(O'B'=O'A'\) and \(A'O'B'=90^{\circ}\), which is always possible. The ellipse \(AMB..\) then becomes a circle \(A'M'B'..\) with center \(O'\). The points \(O'\), \(X'\), \(A'\) are on a straight line. So are \(O'\), \(M'\), \(S'\), and so are \(A'\), \(T'\), \(S'\). The lines \(O'B'\), \(X'M'\), \(A'S'\) are perpendicular to \(O'A'\), and \(M'T'\) is perpendicular to \(O'S'\), while the arc \(A'M'\) is bisected by \(O'T'\). It follows that
\[\begin{gathered}\frac{\operatorname{sect}O'A'M'}{\operatorname{tr}O'A'B'}=\frac{\operatorname{arc}A'M'}{O'A'}=\operatorname{arc}\cos\frac{O'X'}{O'A'}\\=\operatorname{arc}\operatorname{tang}\frac{A'S'}{O'B'}=2\operatorname{arc}\operatorname{tang}\frac{A'T'}{O'B'}.\end{gathered}\]
But by the metric properties of affine figures,
\[\begin{gathered}\frac{\operatorname{sect}O'A'M'}{\operatorname{tr}O'A'B'}=\frac{\operatorname{sect}OAM}{\operatorname{tr}OAB},\\\frac{O'X'}{O'A'}=\frac{OX}{OA},\quad\frac{A'S'}{O'B'}=\frac{AS}{OB},\quad\frac{A'T'}{O'B'}=\frac{AT}{OB};\end{gathered}\]
hence, etc.

\NFolio{MB1}{600}If we wish, we can deduce the corresponding formulas for a sector of a hyperbola, likewise given by Dr. Baltzer, at once from those for the elliptic sector. Change \(OB\) to \(i\cdot OB\), where \(i=\sqrt{-1}\), and thus change
\[\operatorname{tr}OAB=\frac{1}{2}OA\cdot OB\cdot \sin AOB\]
to \(i\cdot \operatorname{tr}OAB\), and use the familiar transformations
\[i\cdot \operatorname{arc}\cos u=\log(u+\sqrt{u^{2}-1})\text{ and }2i\operatorname{arc}\operatorname{tang}iv=\log\frac{1-v}{1+v}.\]

Without going further into this, I will add a formula for the sector \(OAM\) that seems to me no less noteworthy for its simplicity. A line of reasoning quite like the one above gives, for the ellipse,
\[\frac{\operatorname{sect}OAM}{\operatorname{tr}OAB}=\operatorname{arc}\sin\frac{\operatorname{tr}OAM}{\operatorname{tr}OAB}.\]

For the hyperbola this gives
\[\frac{\operatorname{sect}OAM}{i\operatorname{tr}OAB}=\operatorname{arc}\sin\frac{\operatorname{tr}OAM}{i\operatorname{tr}OAB},\]
and if we put the real ratio \(\operatorname{tr}OAM:\operatorname{tr}OAB=p\), we get
\[\frac{\operatorname{sect}OAM}{\operatorname{tr}OAB}=i\cdot \operatorname{arc}\sin\frac{p}{i}=\log(p+\sqrt{1+p^{2}}).\]
This formula can already be deduced from the one given for the hyperbola in the place cited,
\[\frac{\operatorname{sect}OAM}{\operatorname{tr}OAB}=\log\left(\frac{x}{a}+\frac{y}{b}\right),\]
since
\[p:1=\operatorname{tr}OAM:\operatorname{tr}OAB=XM:OB=y:b\]
and hence
\[\sqrt{1+p^{2}}:1=x:a.\]

\selectlanguage{english}\frenchspacing
\UnitStart{15}{No. 15}{15. On the Composition of Line Segments and a Resulting New Way to Establish the Barycentric Calculus (1844)}
\Source{\emph{Crelle’s Journal}~28 (1844). \emph{Gesammelte Werke}~I (1885), pp.~601--612}
\PaperTitle{\NFolio{MB1}{601}On the Composition of Line Segments and a Resulting New Way to Establish the Barycentric Calculus}
\Center{[Crelle's Journal 1844 Band 28 p. 1--9.]}
\noindent \NFolio{MB1}{603}\AtKey{\Here-f-MB1-604}\AtKey{\Here-f-MB1-605}\AtKey{\Here-f-MB1-606}\AtKey{\Here-f-MB1-607}The first five numbers of this paper and the first paragraph of no.~6 are not translated here, because they can be read in English: D.~H.~Delphenich, \href{https://www.neo-classical-physics.info/uploads/3/4/3/6/34363841/moebius_-_barycentric_calculus.pdf}{“On the composition of line segments and a new way of founding the barycentric calculus that arises from it”}. That translation ends in the middle of p.~607. From there we go on. An equation such as \(AB=CD\) says in this paper that the two segments have the same length and the same direction, and segments are added like forces.

But this way of calculating with line segments can be recast in a peculiar way, thanks to a remarkable relation between the initial points and endpoints of the segments to be added geometrically. Suppose, for example, that we are to add the segments \(AB\) and \(CD\). We always have \NFolio{MB1}{608}\[AB=AD+DB\text{ and }CD=CB+BD,\]
so we get
\[AB+CD=AD+DB+CB+BD=AD+CB\]
since
\[DB+BD=0.\]
Thus, if \(A\), \(B\), \(C\), \(D\) are any four points in space, we get the same result whether we compose the segments \(AB\) and \(CD\) or the segments \(AD\) and \(CB\). In other words, \emph{to compose two segments it is enough to know which are their initial points} (\(A\) and \(C\)) \emph{and which are their endpoints} (\(B\) and \(D\)), \emph{without knowing how the endpoints are paired with the initial points} (whether \(B\) goes with \(A\) and \(D\) with \(C\), or \(D\) with \(A\) and \(B\) with \(C\)).

As is easy to see, the same principle now applies to the composition of three or more segments. For suppose, for example, that the three segments \(AB\), \(CD\), and \(EF\) are to be added. Since they can be added in any order, and any two can therefore be taken as the first two, we can start by interchanging any two endpoints, such as \(B\) and \(D\), or \(D\) and \(F\), or \(B\) and \(F\). But if any two of several elements that follow one another in a given order can be interchanged, we can bring them into any order by repeating the operation. We can therefore pair the endpoints \(B\), \(D\), \(F\) with the initial points \(A\), \(C\), \(E\) in any way we please, so that, for example,
\[AB+CD+EF=AF+CB+ED.\]

In the same way, in place of \(AB+BC+CA\), in which \(A\), \(B\), \(C\) are the initial points and \(B\), \(C\), \(A\) the endpoints, we can put \(AA+BB+CC\). And since each of the segments \(AA\), \(BB\), \(CC\) is obviously zero on its own, we must also have \(AB+BC+CA=0\) (cf. No. 2).

7. Thus, whatever the number of segments to be added geometrically, all we ever need to know is which are the initial points and which are the endpoints. How the latter are paired with the former makes no difference. Let us therefore write all these points separately and distinguish them by giving the initial points the positive sign and the endpoints the negative sign. Thus in place of \(AB+CD+EF\) we will write
\[A-B+C-D+E-F,\text{ or }A+C+E-B-D-F,\]
or put these six letters with their signs in any other order we like. This way of writing is further justified by the fact that, just as the expression \NFolio{MB1}{609}\(AA\), taken geometrically, denotes a segment equal to \(0\), so too \(A-A\) is equal to \(0\) in the arithmetical sense. Thus, in keeping with the nature of geometric composition, the line segment that can be drawn from one point to another and determines the difference between the positions of the two points can be expressed in the calculus by the \Sp{difference of the two points} themselves.

Further, just as
\[AB+CD=AD+CB,\]
so too
\[a\cdot AB+a\cdot CD=a\cdot AD+a\cdot CB.\]
Hence, if a formula contains terms with numerical coefficients, such as \(a\cdot AB\), etc., we may write \(aA-aB\), etc., in their place, and so, instead of
\[a\cdot AB+c\cdot CD+\ldots=l\cdot LM \tag*{\emph{a})}\]
we may write
\[aA-aB+cC-cD+\ldots=lL-lM. \tag*{\emph{a}*)}\]
Every conclusion we can draw from \emph{a}) alone, or from \emph{a}) in conjunction with other formulas like it, by the rules stated in No. 5, can also be drawn from \emph{a}*) and formulas like it, and we can derive no others from them. If, for example, four points \(A\), \(B\), \(C\), \(D\) are situated so that
\[AB+2CD=2BC\]
we will write instead
\[A-B+2C-2D=2B-2C\text{ or }A+4C=3B+2D\]
and can deduce from it, among other things,
\[4C-4B+B-A=2D-2A\]
that is,
\[4CB+BA=2DA.\]

With formulas like \emph{a}*), then, we may carry out all the arithmetical operations under which they remain linear in the points they contain. There is the further advantage that we no longer need to remember formulas that are identities in the geometric sense, such as
\[AB+BC=AC\]
because they become arithmetic identities \((A-B+B-C=A-C)\).

8. Conversely, if a formula whose terms are formed by multiplying numbers by points is to have sense and meaning, the \NFolio{MB1}{610}sum of all the numbers on one side of the equals sign must equal the sum of the numbers on the other side. That is, the formula must still be correct if all the points are struck out.

For example, for the formula
\[\EqKey{en-eq-2447-1}aA+bB=cC \tag*{1)}\]
to hold, we must have \(a+b=c\). Indeed, we then have
\[aA-aC=bC-bB\]
that is,
\[a\cdot AC=b\cdot CB.\]
But if, as this indicates, the segments \(AC\) and \(CB\) have the same direction and also have the point \(C\) in common, then \(C\) lies on a straight line with \(A\) and \(B\). Formula \Go{en-eq-2447-1}{1)} therefore says that \(A\), \(B\), and \(C\) lie on a straight line and that the ratio of the segments is given by
\[AC:CB=b:a.\]

For the formula
\[\EqKey{en-eq-2448-2}aA+bB+cC=dD \tag*{2)}\]
to hold, we must have \(a+b+c=d\), from which it follows that
\[aA-aD+bB-bD=cD-cC\]
that is,
\[a\cdot AD+b\cdot BD=c\cdot DC.\]
The segment formed by composing \(a\cdot AD\) and \(b\cdot BD\) must obviously lie in the plane drawn through \(AD\) and \(BD\), or at least be parallel to the plane \(ABD\). And since the segment is to have the direction \(DC\) and so pass through the point \(D\) of the plane, \Go{en-eq-2448-2}{2)} says that \(A\), \(B\), \(C\), and \(D\) lie in a plane.

The same follows from the fact that, if we put
\[aA+bB=(a+b)E \tag*{\(\alpha\))}\]
and hence
\[(a+b)E+cC=(a+b+c)D, \tag*{\(\beta\))}\]
then \(E\) lies on a straight line with \(A\) and \(B\), and \(D\) on a straight line with \(E\) and \(C\), so that \(AB\) and \(CD\) intersect at a point \(E\). The proportions are
\[AE:EB=b:a\text{ and }ED:DC=c:a+b. \tag*{\(\gamma\))}\]

We can use these proportions to determine the point \(D\) if the points \(A\), \(B\), \(C\) and the ratios between \(a\), \(b\), \(c\) are given. Accordingly, the left-hand side of equation \Go{en-eq-2448-2}{2)} is called the \Sp{expression for the point} \(D\), which stands on the \NFolio{MB1}{611}right-hand side. Similarly, in \Go{en-eq-2447-1}{1)} \(aA+bB\) is the expression for \(C\). Conversely, every point on a straight line with \(A\) and \(B\) has an expression of the form 1), and every point in a plane with \(A\), \(B\), and \(C\) has an expression of the form 2).

In the special case where in \Go{en-eq-2448-2}{2)} we have \(a+b=0\), and hence \(b=-a\), we must have \(d=c\). Then \Go{en-eq-2448-2}{2)} becomes
\[aA-aB=cD-cC\]
and so
\[a\cdot AB=c\cdot DC\]
that is, the segments \(AB\) and \(DC\) are parallel to one another and stand in the ratio of \(c\) to \(a\). We reach the same result from the proportion \(\gamma\)), which, when \(b=-a\), gives
\[AE:BE=1:1.\]
But if \(A\) and \(B\) are to be distinct points, this can happen only if \(E\), or the point of intersection of \(CD\) and \(AB\), lies at infinity. Let us therefore also note that \(aA-aB\) or \(A-B\), taken as the expression for a point, expresses a point at infinity in the direction \(AB\).

In the case where the sum in equation \Go{en-eq-2448-2}{2)} satisfies
\[a+b+c=0,\]
\(D\) is, by \(\beta\)), a point at infinity on the straight line \(EC\), and hence a point at infinity in a definite direction in the plane \(ABC\).

In much the same way, it turns out that, if \(A\), \(B\), \(C\), \(D\) do not lie in a plane and we put
\[\EqKey{en-eq-2453-3}aA+bB+cC+dD=(a+b+c+d)E, \tag*{3)}\]
then \(E\) is a point in space uniquely determined by the positions of \(A\), \(B\), \(C\), \(D\) and by the ratios between \(a\), \(b\), \(c\), \(d\). It also turns out that, if \(a+b+c+d=0\), \(E\) lies at infinity in a definite direction, and that, conversely, every point in space can be represented by an expression of the form 3).

9. It is the calculus with formulas such as \Go{en-eq-2447-1}{1)}, \Go{en-eq-2448-2}{2)}, and \Go{en-eq-2453-3}{3)} that I called \Sp{barycentric} in my work of 1827. The derivation of these formulas given here is obviously simpler than the one in that work, since their explanation there still required a system of extraneous auxiliary lines. That is, the formula
\[aA+bB+cC+\ldots=(a+b+c+\ldots)S \tag*{\(\alpha\))}\]
\NFolio{MB1}{612}was taken as the abbreviated expression for the equation
\[a\cdot AA'+b\cdot BB'+c\cdot CC'+\ldots=(a+b+c+\ldots)SS', \tag*{\(\beta\))}\]
where \(A'\), \(B'\), \(C'\), \(\ldots\), and \(S'\) were the points at which an arbitrarily placed plane \(\varepsilon\) was met by lines drawn through \(A\), \(B\), \(C\), \(\ldots\), and \(S\) parallel to an arbitrary direction \(l\) that crosses \(\varepsilon\)\Fn{The equation \(\beta\)) can also be derived very easily from the formula \(\alpha\)) using the principles on which we have proceeded here. The formula \(\alpha\)) is equivalent to
\[a\cdot AS+b\cdot BS+c\cdot CS+\ldots=0\]
or, since
\[AS=AA'+A'S'+S'S\]
and so on, it is equivalent to
\[a(AA'+A'S'+S'S)+b(BB'+B'S'+S'S)+\ldots=0\]
or to
\[TU+VW=0\]
if we put
\[\begin{gathered}a(AA'+S'S)+b(BB'+S'S)+\ldots=TU,\\a\cdot A'S'+b\cdot B'S'+\ldots=VW\end{gathered}.\]
But since \(AA'\), \(BB'\), \(\ldots\), and \(SS'\) are all parallel to the line \(l\), and \(A'S'\), \(B'S'\), \(\ldots\) lie in the plane \(\varepsilon\), \(TU\) must also be parallel to \(l\), and \(VW\) to \(\varepsilon\). Thus \(VW\) cannot be parallel to \(l\) or \(TU\), since \(l\) and \(\varepsilon\) are supposed to intersect. Hence the geometric sum of \(TU\) and \(VW\) can be zero only if each of these segments is itself zero. This gives the formulas
\[a(AA'+S'S)+b(BB'+S'S)+\ldots=0\]
and
\[a\cdot A'S'+b\cdot B'S'+\ldots=0\]
of which the former is identical with \(\beta\)), the equation we were to prove, while the latter shows that if the geometric sum of several segments is zero, so is the geometric sum of their projections onto an arbitrary plane by parallels to an arbitrary straight line.}.

On the other hand, it cannot of course be denied that with such an explanation every term in the formula acquires a mathematical meaning, whereas in the account given here the individual terms appear without being actual magnitudes, merely, I might say, through a play of the calculus. Be that as it may, what I have said here about geometric addition, and the intimate connection between this theory and the barycentric calculus, may after all have been not altogether unworthy of being communicated.

\selectlanguage{english}\frenchspacing
\UnitStart{16}{No. 16}{16. Grassmann’s Theory of Point Magnitudes and the Forms of Magnitude That Depend on Them (1847)}
\Source{\emph{Anhang zu Grassmann’s Geometrische Analyse} (1847). \emph{Gesammelte Werke}~I (1885), pp.~613--633}
\PaperTitle{\NFolio{MB1}{613}Grassmann's Theory of Point Magnitudes and the Forms of Magnitude That Depend on Them.}
\Center{[Appendix to H. \Sp{Grassmann}'s ``geometrische Analyse geknüpft an die von \Sp{Leibniz} erfundene geometrische Characteristik,''\Qm{21}\Qt{21}{``Geometric Analysis, Connected with the Geometric Characteristic Invented by Leibniz''} included in the Preisschriften gekrönt und herausgegeben\Qm{22}\Qt{22}{``Prize-winning essays published by the Princely Jablonowski Society in Leipzig.''} von der Fürstlich Jablonowski'schen Gesellschaft zu Leipzig, 1847.]}
\NFolio{MB1}{615}Studying the preceding paper by Mr. \Sp{Grassmann}, particularly its latter part, may present some difficulties despite the author's unmistakable striving for clarity. They arise because he seeks to establish his new geometrical analysis in a way rather far removed from the course that mathematical reasoning has usually taken up to now, and because, by analogy with arithmetical operations, he treats as magnitudes objects that are in themselves no magnitudes and some of which one cannot form any conception of. Still, this new analysis seems to deserve every attention for the simplicity with which it lets us carry out geometrical investigations. In what follows I have therefore tried to establish it in a way closer to the spirit of geometry and thus, I hope, easier to grasp, and to show how those apparent magnitudes can be taken as abbreviated expressions for actual magnitudes. I have written my paper, besides, as a self-contained treatise instead of a commentary, so anyone will be able to understand it even before reading what comes before it. I have kept the names Mr. \Sp{Grassmann} introduced without alteration, just as I have followed this geometer's course in all essentials where the developments are purely mathematical. Anything else I have added is of too little consequence to draw particular attention to here.

\SecKey{16-s1}§ 1. In what follows, by \Sp{lines} we always mean straight lines only.

Two lines \(AB\) and \(CD\) that are either parallel to one another or parts of one and the same straight line are said to have \Sp{the same (opposite) directions} if, \NFolio{MB1}{616}after one of the lines, say \(CD\), has been moved parallel to itself until its initial point \(C\) coincides with the initial point \(A\) of the other line, the endpoints \(B\) and \(D\) of the two lines lie on the same side (on opposite sides) of their now common initial point.

The equals sign placed between the expressions for two lines, for example in
\[AB=CD,\]
will \Sp{always} indicate here that the lines \(AB\) and \(CD\) are of equal length \Sp{and also have the same direction}. Similarly, the formula
\[CD=\alpha AB,\]
in which \(\alpha\) denotes a numerical coefficient, is to mean that the absolute lengths of \(AB\) and \(CD\) are in the ratio of \(1\) to \(\alpha\), and that \(CD\) has the same direction as \(AB\) or the opposite direction according as \(\alpha\) is positive or negative. We accordingly always have
\[BA=-1\cdot AB,\]
for which we write \(-AB\) for short.

\ShortRule
\Head{\HeadMark{16-h2462}{Geometric Addition of Lines}Geometric Addition of Lines.}
\SecKey{16-s2}§ 2. If two or more lines \(AB\), \(CD\), \(EF\) are given in length and direction, and we start at an arbitrary point \(O\) and make
\[OP=AB,\quad PQ=CD,\quad QR=EF,\]
the straight line \(OR\) whose initial point and endpoint are the initial point and endpoint of the broken line \(OPQR\) formed by this operation is called \Sp{the geometric sum} of the lines \(AB\), \(CD\), \(EF\), and the operation itself \Sp{geometric addition}. We find \(SV\) as the sum of the lines \(\alpha AB\), \(\gamma CD\), \(\varepsilon EF\) with their coefficients in the same way, by starting at an arbitrary point \(S\) and making
\[ST=\alpha AB,\quad TU=\gamma CD,\quad UV=\varepsilon EF.\]
If the endpoint of the broken line \(OPQR\) or \(STUV\) coincides with its initial point, so that a closed polygon is formed, the sum is equal to \(0\).

It is easy to show that the length and direction of the line expressing the sum are independent both of the position of the starting point \(O\) or \(S\) and of the order in which the lines to be \NFolio{MB1}{617}added are placed one after another. They therefore depend only on the lengths and directions of those lines.

\Sp{Addition}. If a line \(OR\) is the geometric sum of several other lines \(AB\), \(CD\), \(EF\), and all these lines are projected by parallel planes onto a straight line, the projection of the first line \(OR\) is the algebraic sum of the projections of the other lines. This is clear at once if we find \(OR\) by making, as before,
\[OP=AB,\quad PQ=CD,\quad QR=EF,\]
and also project \(OP\), \(PQ\), \(QR\). The projections of two equal lines having the same direction, such as \(AB\) and \(OP\), are also equal and have the same direction, and the projection of \(OR\) is the algebraic sum of the projections of \(OP\), \(PQ\), \(QR\).

\SecKey{16-s3}§ 3. That \(SV\) is the geometric sum of \(\alpha AB\), \(\gamma CD\), \(\varepsilon EF\) is expressed by the equation
\[SV=\alpha AB+\gamma CD+\varepsilon EF.\]

Similarly, the equation
\[\alpha AB+\gamma CD-\varepsilon EF=\varkappa KL-\mu MN\]
means that the two lines representing the sums of \(\alpha AB\), \(\gamma CD\), \(-\varepsilon EF\) and of \(\varkappa KL\), \(-\mu MN\) have the same length and the same direction.

It follows from the nature of geometric composition that equations of this kind can be treated just like algebraic equations, provided they remain linear in the lines they contain. We can therefore move terms from one side of the equals sign to the other with opposite signs, multiply or divide every term by the same number, add two or more such equations, or \Sp{subtract} one from another, that is, add it to the other with its signs changed.

\SecKey{16-s4}§ 4. If the initial point of the second and every subsequent line to be added coincides with the endpoint of the line immediately before it, so that the lines already form a broken line, as do for example the lines \(AB\), \(BC\), \(CD\), the operation prescribed in \Go{en-16-s2}{§ 2} is unnecessary. We then have directly
\[AB+BC=AC,\quad AB+BC+CD=AD\]
\NFolio{MB1}{618}and so also
\[AB+BC+CA=0,\quad AC=AB-CB=BC-BA\]
and so on, equations that hold however the points \(A\), \(B\), \(C\), \(D\) may lie in space. Cf. my ``Elemente der Mechanik des Himmels,''\Qm{23}\Qt{23}{``Elements of Celestial Mechanics''} \GoV{IV}{en-1-s1}{§§ 1} and \GoV{IV}{en-1-s2}{2}, and a paper of mine in Crelle's Journal für Mathematik, vol. 28, p. 1.

\ShortRule
\Head{\HeadMark{16-h2471}{Inner Multiplication of Lines}Inner Multiplication of Lines.}
\SecKey{16-s5}§ 5. The product of two lines means here, as usual, the number of units of area we get by choosing a certain line as the unit of length and the square constructed on it as the unit of area, then multiplying together the two numbers that measure the first two lines in units of length.

The product of two lines \(AB\) and \(CD\) multiplied by the cosine of the angle that their directions make with one another is called the \Sp{inner product of the two lines}\Fn{The product of one line \(a\) and another \(b\), multiplied by the sine of the angle \(a^{\wedge}b\), is called the \Sp{outer product} of \(a\) and \(b\) (\Sp{Grassmann}'s Ausdehnungslehre 1844 § 38). Since
\[\sin b^{\wedge}a=-\sin a^{\wedge}b,\]
the outer products of \(a\) and \(b\) and of \(b\) and \(a\) are equal in magnitude and opposite, whereas, since
\[\cos b^{\wedge}a=\cos a^{\wedge}b,\]
the value of an inner product remains unchanged even in sign when its factors are interchanged.} and is expressed by
\[AB\times CD.\]
In other words, the inner product of two lines \(AB\) and \(CD\) is equal to the product of one line and the orthogonal projection of the other onto it, and thus to the product of the lines \(AB\) and \(C'D'\) if \(C'\) and \(D'\) are the orthogonal projections of the points \(C\) and \(D\) onto the line \(AB\) or its extension. This product is taken as positive or negative according as \(AB\) and \(C'D'\) have the same or opposite directions.

\SecKey{16-s6}\NFolio{MB1}{619}§ 6. Since the inner product of two lines depends only on their lengths and on the angle between their directions, it stays the same if either or both lines are replaced by others of the same length and direction. Hence if \(AB=EF\) and \(CD=GH\), then \(AB\times CD=EF\times GH\) as well. For the same reason we see that
\[\alpha(AB\times CD)=\alpha AB\times CD=AB\times\alpha CD.\]

\SecKey{16-s7}§ 7. It also follows from the concept of the inner product that if we imagine two lines whose lengths stay constant while their inclination to one another varies, their inner product is zero when one line makes a right angle with the other. It takes its greatest positive (most negative) value when the lines have the same (opposite) directions, and apart from its sign this value is equal to the product of the lines themselves. The inner product of two lines of equal length and the same direction is the square of either line. As usual, we indicate it by placing the exponent \(2\) above and to the right of the expression for the line.

\SecKey{16-s8}§ 8. Let \(a\), \(b\), \(f\) denote three lines of arbitrary length and direction, and let \(a+b=c\). By the addition to \Go{en-16-s2}{§ 2}, the projection of \(c\) onto any straight line is then equal to the algebraic sum of the projections of \(a\) and \(b\) onto the same straight line. If we project \(a\), \(b\), and \(c\) orthogonally onto \(f\), we therefore have the algebraic equation
\[c\cos f^{\wedge}c=a\cos f^{\wedge}a+b\cos f^{\wedge}b\]
and hence also
\[fc\cos f^{\wedge}c=fa\cos f^{\wedge}a+fb\cos f^{\wedge}b.\]
But we can write \(f\times c\), \(=f\times(a+b)\) in place of \(fc\cos f^{\wedge}c\), and \(f\times a\) in place of \(fa\cos f^{\wedge}a\), and so on. Thus
\[f\times(a+b)=f\times a+f\times b.\]
In this equation the plus sign on the left has the geometric meaning given in \Go{en-16-s3}{§ 3}, while the one on the right, like the equals sign, has its ordinary arithmetical meaning. We may also note here that in equations between inner products the equals sign in general has its usual meaning. It indicates that the numbers of units of area on the two sides are equal, whereas in equations whose terms are \NFolio{MB1}{620}lines alone, it also applies to their direction. If, for example, the two lines \(a\) and \(b\) are of equal length, then \(a=b\) only if they also have the same direction, while \(a^{2}=b^{2}\) always holds, whatever their directions.

If we add a fourth line \(g\) to the three lines \(a\), \(b\), \(f\) above, we have in the same way
\[\begin{gathered}(f+g)\times(a+b)=(f+g)\times a+(f+g)\times b\\=f\times a+g\times a+f\times b+g\times b,\end{gathered}\]
and likewise products of sums of still more lines can be separated into partial products exactly according to the rules of arithmetic. In other words, \emph{in calculating with lines of arbitrary direction, both their geometric addition and their inner multiplication are carried out just as if all the lines lay in one and the same straight line.}

To add a very simple example, if we put \(a+b=c\), then \(a^{2}+2a\times b+b^{2}=c^{2}\). If \(a\) and \(b\) are at right angles to one another, then \(a\times b=0\) and hence \(a^{2}+b^{2}=c^{2}\), which, as we see at once, proves the Pythagorean theorem.

\ShortRule
\Head{\HeadMark{16-h2480}{On Point Magnitudes and Magnitudes of the First Grade in General}On Point Magnitudes and Magnitudes of the First Grade in General.}
\SecKey{16-s9}§ 9. Suppose that in an equation between lines, two or more of them have a common initial point, and the equation has the property that it remains valid wherever we take the common initial point to be, while the endpoints of those lines and the initial points and endpoints of the remaining lines are fixed. The former lines are then called \Sp{point magnitudes} and their fixed endpoints the \Sp{positions} of the point magnitudes. The common initial point of the point magnitudes, which remains undetermined, will always be denoted here by \(X\).

Lines of definite length and direction are called \Sp{directed segments}. For example, wherever \(X\) may lie,
\[XB-XA=AB.\]
That is, the difference of two point magnitudes whose positions are \(B\) and \(A\) is equal to a directed segment of the same length and direction as the line \(AB\).

If, furthermore, \(C\) is the midpoint of \(AB\), then for every position of \(X\) we have
\[XC-XA=AC=CB=XB-XC\]
\NFolio{MB1}{621}and hence
\[XA+XB=2XC.\]
That is, the sum of two point magnitudes is twice a point magnitude whose position is the midpoint between their positions.

In calculating with point magnitudes we can, for brevity, omit throughout the letter \(X\) that denotes the common initial point of these lines, and thus write, in place of the two preceding equations,
\[B-A=AB,\quad A+B=2C.\]
But in what follows, where I am concerned only with setting out the theory of point magnitudes and shall give no applications of it, I will make no use of this abbreviated notation.

\SecKey{16-s10}§ 10. In the equations we are now considering, either every term is a \Sp{magnitude of the first grade}, that is, a line, or every term is a \Sp{magnitude of the second grade}, that is, the inner product of two lines. Accordingly, since each line is either a directed segment or a point magnitude, the general form of an equation of the first kind is
\[\EqKey{en-eq-2485-1}k+\alpha XA+\alpha'XA'+\ldots=0. \tag*{1)}\]
Here \(k\) denotes the sum of all the terms that are directed segments. By what we said about the addition of lines, this sum is itself a directed segment, or else zero. The following terms are point magnitudes accompanied by the numerical coefficients or \Sp{weights} \(\alpha\), \(\alpha'\), \(\ldots\). Using the summation sign, we write their sum briefly as \(\sum\alpha XA\).

Let us first try to find what is necessary and sufficient for an equation of this kind to hold. Wherever the point \(O\) lies, we have
\[XA=OA-OX,\quad XA'=OA'-OX,\]
and so on, and therefore in place of \Go{en-eq-2485-1}{1)} we may also write
\[\EqKey{en-eq-2486-2}k+\sum\alpha(OA-OX)=0, \tag*{2)}\]
that is,
\[k+\sum\alpha OA-\sum\alpha OX=0.\]

Let \(O\) now denote an arbitrarily fixed point. Since equation \Go{en-eq-2486-2}{2)}, which is identical to \Go{en-eq-2485-1}{1)}, must hold for every position of \(X\), and therefore also \NFolio{MB1}{622}when \(X\) coincides with \(O\), the first necessary condition is the equation
\[k+\sum\alpha OA=0.\]

This, together with \Go{en-eq-2486-2}{2)}, gives, when \(X\) does not coincide with \(O\),
\[\sum\alpha OX=0\]
and hence \(\sum\alpha=0\).

The necessary and, as we see, also sufficient conditions for equation \Go{en-eq-2485-1}{1)} to hold are therefore, first, that it holds when a fixed point \(O\) is put in place of \(X\), and second, that the sum of the weights of the point magnitudes is zero.

To see more clearly how we proceeded in this investigation, imagine (\Go{en-16-s8}{§ 8}) that all the directed segments whose sum is \(k\), and the points \(X\), \(A\), \(A'\), \(\ldots\), all lie on a straight line, and take the auxiliary point \(O\) we introduced as the origin of the line. Then \(OX\), \(OA\), \(OA'\), \(\ldots\) are the abscissas of the points \(X\), \(A\), \(A'\), \(\ldots\), and we put those abscissas equal to \(x\), \(a\), \(a'\), \(\ldots\). This turns 2) into the algebraic equation
\[k+\sum\alpha(a-x)=0\]
or
\[\mathrm{M}-\mu x=0,\]
where
\[\mathrm{M}=k+\sum\alpha a\text{ and }\mu=\sum\alpha.\]
This equation will hold for every value of \(x\), and hence 2), or \Go{en-eq-2485-1}{1)}, for every position of \(X\), if, in agreement with what we found above, each of the two magnitudes \(\mathrm{M}\) and \(\mu\) is zero on its own.

\SecKey{16-s11}§ 11. As we noted above, a sum of directed segments can always be reduced to a single directed segment. Let us now ask about the simplest form to which a sum of point magnitudes \(\sum\alpha XA\) can be reduced. If, as before, we introduce an arbitrarily fixed point \(O\), this sum takes the form
\[=\sum\alpha(OA-OX)=\sum\alpha OA-\mu OX,\]
where \(\mu=\sum\alpha\). First, then, if the sum of the weights satisfies \(\mu=0\), we have
\[\sum\alpha XA=\sum\alpha OA.\]
The right-hand side is a sum of lines independent of \(X\) (and likewise of \(O\)), and thus a directed segment that may also be equal to \(0\).

Second, if the sum of the weights \(\mu\) is not equal to \(0\), lay off from \(O\) a line
\[OM=\frac{1}{\mu}\sum\alpha OA.\]
\NFolio{MB1}{623}This gives \(\sum\alpha OA=\mu OM\), and hence
\[\sum\alpha XA=\mu OM-\mu OX=\mu XM.\]
The sum is thus equal to a point magnitude whose weight \(\mu\) is the sum of the weights of the point magnitudes being added. Its position \(M\) is independent of \(X\) and likewise independent of \(O\) itself. It is the \Sp{center of gravity} of the weights \(\alpha\), \(\alpha'\), \(\ldots\) placed at the points \(A\), \(A'\), \(\ldots\).

A sum of point magnitudes is accordingly equal either to \(0\), to a directed segment, or to a point magnitude. The first or second case occurs when the sum of the weights of the point magnitudes equals \(0\), and the third when it does not equal \(0\).

We can therefore also conclude conversely that the sum of the weights of the point magnitudes is zero or nonzero according as their sum can be reduced to a directed segment, which may also be zero, or to a point magnitude.

\SecKey{16-s12}§ 12. The sum of a directed segment \(KL\) and a point magnitude \(\mu XM\) can always be reduced to a point magnitude whose weight is equal to the weight \(\mu\) of the original point magnitude. For if we lay off from \(M\) a line \(MN=\frac{1}{\mu}KL\), we get
\[KL+\mu XM=\mu XM+\mu MN=\mu XN.\]
Combining this theorem with the results of the preceding section, we also conclude that a sum of directed segments and point magnitudes, and thus a sum of magnitudes of the first grade in general, can be reduced just like a sum of point magnitudes alone. According as the sum of the weights of the point magnitudes is zero or nonzero, it reduces to a directed segment or to a point magnitude whose weight equals that sum of weights. The same also follows directly from the fact that a directed segment can be expressed as a sum of two point magnitudes whose weights add to zero, as in
\[\alpha KL=\alpha XL-\alpha XK,\]
so a sum of directed segments and point magnitudes can be written as a sum of point magnitudes alone whose weights add to the same value as the weights of the point magnitudes in the original sum.

\NFolio{MB1}{624}\Head{\HeadMark{16-h2496}{On Magnitudes of the Second Grade}On Magnitudes of the Second Grade.}
\SecKey{16-s13}§ 13. A magnitude of the second grade, that is, an inner product of two lines (\Go{en-16-s10}{§ 10}), is either an inner product of two directed segments, hence a definite number of units of area, or an inner product of a directed segment and a point magnitude, such as \(AB\times XC\), or an inner product of two point magnitudes, such as \(XA\times XB\). Now (\Go{en-16-s8}{§ 8})
\[AB\times XC=\frac{1}{4}(XC+AB)^{2}-\frac{1}{4}(XC-AB)^{2}\]
and if we lay off from \(C\) two lines \(CE=AB\) and \(CD=-AB=BA\), so that \(C\) is the midpoint of a line \(DE\) with the same direction as \(AB\) and twice its length, we get
\[AB\times XC=\frac{1}{4}(XC+CE)^{2}-\frac{1}{4}(XC+CD)^{2}=\frac{1}{4}XE^{2}-\frac{1}{4}XD^{2}.\]
Furthermore,
\[XA\times XB=\frac{1}{4}(XA+XB)^{2}-\frac{1}{4}(XB-XA)^{2}=XM^{2}-\frac{1}{4}AB^{2},\]
where \(M\) denotes the midpoint of \(AB\) (\Go{en-16-s9}{§ 9}).

This shows how a sum of magnitudes of the second grade can always be represented as a sum of inner products of directed segments and squares of point magnitudes.

\SecKey{16-s14}§ 14. Accordingly, since a sum of inner products of directed segments is a sum of numbers of units of area and can thus be replaced by a single inner product of directed segments, an equation in which every term is a magnitude of the second grade can always be brought into the form
\[\EqKey{en-eq-2499-1}\Delta+\sum\alpha XA^{2}=0, \tag*{1)}\]
where \(\Delta\) denotes an inner product of directed segments. To find the conditions for such an equation to hold, let us introduce an arbitrarily fixed point \(O\), as we did for equations of the first grade in \Go{en-16-s10}{§ 10}, and write \(OA-OX\) in place of \(XA\). This makes the equation
\[\Delta+\sum\alpha OA^{2}-2(\sum\alpha OA)\times OX+\sum\alpha OX^{2}=0.\]

If this is to hold for every position of \(X\), it must first still hold when \(X\) coincides with \(O\). We must therefore have
\[\Delta+\sum\alpha OA^{2}=0\]
and then
\[\EqKey{en-eq-2500-2}2(\sum\alpha OA)\times OX-\sum\alpha OX^{2}=0. \tag*{2)}\]

\NFolio{MB1}{625}From this last equation, however, we cannot conclude, as in algebra, that at least one of the two factors on the left,
\[2(\sum\alpha OA)-\sum\alpha OX\text{ and }OX,\]
must be zero. Their inner product is also zero when the two lines they express are at right angles to one another (\Go{en-16-s7}{§ 7}). To avoid this ambiguity, let us choose the position of \(X\) so that the line \(OX\) is perpendicular to the directed segment \(\sum\alpha OA\), if that segment is nonzero. The first term on the left in \Go{en-eq-2500-2}{2)} then equals \(0\), and for the equation still to hold for a position of \(X\) so chosen, we must have \(\sum\alpha OX^{2}=0\), and therefore in any case \(\sum\alpha=0\). The equation itself then reduces to
\[2(\sum\alpha OA)\times OX=0,\]
which holds for every position of \(X\) if and only if \(\sum\alpha OA=0\).

The necessary and sufficient conditions for \Go{en-eq-2499-1}{1)} to hold are accordingly
\[\Delta+\sum\alpha OA^{2}=0 \tag*{\emph{a})}\]
\[\sum\alpha=0 \tag*{\emph{b})}\]
\[\sum\alpha OA=0. \tag*{\emph{c})}\]
But we can replace \emph{b}) and \emph{c}) by the single equation
\[\sum\alpha XA=0,\]
since \emph{b}) and \emph{c}) are the necessary and sufficient conditions for this equation to hold (\Go{en-16-s10}{§ 10}).

Accordingly, the conditions for equation \Go{en-eq-2499-1}{1)} to hold are \Sp{first}, equation \emph{a}), or the condition that \Go{en-eq-2499-1}{1)} still holds when a fixed point is put in place of \(X\), and \Sp{second}, that the sum \(\sum\alpha XA\), which is called the \Sp{mean magnitude} of \(\Delta+\sum\alpha XA^{2}\), is zero.

\SecKey{16-s15}§ 15. Before we go on, it will be good to look a little more closely at the new concept of mean magnitude. By the definition just given of the mean magnitude of \(\Delta+\sum\alpha XA^{2}\), the mean magnitude of \(\Delta\), that is, of an inner product of directed segments, is zero. Moreover, since (\Go{en-16-s13}{§ 13})
\[AB\times XC=\frac{1}{4}(XC+AB)^{2}-\frac{1}{4}(XC-AB)^{2}\]
and
\[XA\times XB=XM^{2}-\frac{1}{4}AB^{2},\]
\NFolio{MB1}{626}where \(M\) is the midpoint of \(AB\), the mean magnitude of \(AB\times XC\)
\[=\frac{1}{4}(XC+AB)-\frac{1}{4}(XC-AB)=\frac{1}{2}AB\]
and the mean magnitude of \(XA\times XB\) is equal to \(XM\).

It follows that we can give the mean magnitude of a sum of magnitudes of the second grade directly as the sum of the mean magnitudes of its individual terms, without first transforming it into the form \(\Delta+\sum\alpha XA^{2}\).

\Sp{Remark}. We could also define the mean magnitude of another given magnitude as follows. Suppose that \(X'\) is any point infinitely close to \(X\). As \(X\) passes to \(X'\), the given magnitude changes in value by an infinitesimal amount. This change can be represented as an inner product with the infinitesimal line \(X'X\) as one factor. Half the other factor is called the mean magnitude of the given magnitude.

For example, the change in \(AB\times XC\)
\[=AB\times X'C-AB\times XC=AB\times X'X,\]
so \(\frac{1}{2}AB\) is the mean magnitude of \(AB\times XC\).

Likewise the change in \(XA\times XB\)
\[\begin{gathered}=(X'X+XA)\times(X'X+XB)-XA\times XB\\=X'X\times(XA+XB)+X'X^{2}.\end{gathered}\]
Dropping the second term, which is infinitesimal compared with the first, we find that the mean magnitude of \(XA\times XB\)
\[=\frac{1}{2}(XA+XB)=XM.\]

In the same way, for the mean magnitude of \(XA^{2}\) we find \(=XA\), for that of \(XA\) we find \(=\frac{1}{2}\), and so on.

\SecKey{16-s16}§ 16. The theorem established in \Go{en-16-s14}{§ 14} can also be stated as follows. Two sums of magnitudes of the second grade are equal if and only if they are equal when we substitute a fixed point for \(X\) and the mean magnitudes of the two sums are equal. Incidentally, the same statement applies word for word to two sums of magnitudes of the first grade, since by the definition given in the last remark, the mean magnitude of such a sum is half the sum of the weights of its point magnitudes.

With this criterion for equality it is very easy to reduce a given sum of magnitudes of the second grade, which we can express as above by \(\Delta+\sum\alpha XA^{2}\), to its simplest form. Let us distinguish the only three possible cases here (\Go{en-16-s11}{§ 11}), according as the mean magnitude \(\sum\alpha XA\) of the given sum equals \(0\), a directed segment \(k\), or a point magnitude \(\mu XM\). Let us \NFolio{MB1}{627}write the sum \(\Delta+\sum\alpha XA^{2}\), which is a magnitude depending on \(X\), as \([X]\) for brevity, and so also \(\Delta+\sum\alpha OA^{2}\) as \([O]\).

In the first case,
\[[X]=[O], \tag*{\emph{a})}\]
that is, the sum equals an inner product of directed segments. For this equation still holds when we put the fixed point \(O\) in place of \(X\). Moreover, the mean magnitude on the left side equals \(0\) by hypothesis, and so does the one on the right, since the right side is independent of \(X\). So the mean magnitudes of both sides also agree; hence, etc.

In the second case, we will be able to put
\[[X]=2k\times XN. \tag*{\emph{b})}\]
For the inner product \(k\times ON\), in which \(k\) is a given directed segment and \(O\) is a fixed point, can take any possible value for a suitable choice of the point \(N\). We will therefore always be able to determine \(N\) so that
\[[O]=2k\times ON.\]
This satisfies the first condition for the equality expressed by \emph{b}). The second condition is also fulfilled, because the mean magnitude on either side of \emph{b}) is equal to \(k\).

If, finally, in the third case the mean magnitude of the given sums is equal to \(\mu XM\), then to make the mean magnitudes on both sides equal, put
\[[X]=\mu(\Gamma+XM^{2}), \tag*{\emph{c})}\]
where \(\Gamma\) denotes an inner product of directed segments. The other condition, still to be satisfied, requires us to choose its value so that equality still holds when a fixed point \(O\) is put in place of \(X\). This gives
\[\Gamma=\frac{1}{\mu}[O]-OM^{2}.\]
Thus a sum of magnitudes of the second grade can be reduced to an inner product of directed segments, an inner product of a directed segment and a point magnitude, or the sum of a point square and an inner product of directed segments, according as its mean magnitude is zero, a directed segment, or a point magnitude.

\SecKey{16-s17}§ 17. \Sp{Additions and Explanations}. 1) The condition \(\sum\alpha XA=0\), which holds in the first of the three cases we have just \NFolio{MB1}{628}considered, says that for the points \(A\), \(A'\), \(\ldots\) with the weights \(\alpha\), \(\alpha'\), \(\ldots\) placed at them, each point is the center of gravity of all the others\Fn{For when \(\sum\alpha XA=0\), always \(\sum\alpha=0\) as well, and hence
\[\alpha'+\alpha''+\ldots=-\alpha\]
(\Go{en-16-s11}{§ 11}). Thus the first equation is identical, among others, with
\[\alpha'XA'+\alpha''XA''+\ldots=-\alpha XA=(\alpha'+\alpha''+\ldots)XA,\]
so \(A\) is the center of gravity of the weights \(\alpha'\), \(\alpha''\), \(\ldots\) situated at \(A'\), \(A''\), \(\ldots\).}. When this condition is met, by \emph{a}) the sum \([X]\), and hence \(\sum\alpha XA^{2}\), is independent of \(X\). That is, the sum of the squares of the distances from the points \(A\), \(A'\), \(\ldots\) to one and the same point \(X\), multiplied by their respective weights, is of the same magnitude for every position of \(X\). Several consequences I have drawn from this remarkable theorem, which was already known, can be found in Crelle's Journal für Mathematik, vol. 26, p. 26.

2) In the second case, where the mean magnitude of \([X]\) is a directed segment \(k\), we had to choose a point \(N\) so as to satisfy the equation
\[[O]=2k\times ON.\]
But this can be done in countless ways. For at a point \(N_{1}\) distinct from \(N\) we likewise have
\[[O]=2k\times ON_{1}\]
if
\[k\times ON_{1}-k\times ON=0,\]
that is, if
\[k\times NN_{1}=0,\]
and hence if the line \(NN_{1}\) is perpendicular to the directed segment \(k\) (\Go{en-16-s7}{§ 7}). Put differently, \(N_{1}\) and \(N\) must lie in one and the same plane meeting the directed segment \(k\) at right angles.

In the same way, we see that the value of the product of a directed segment and a point magnitude, such as \(k\times XN\), remains unchanged when we change the position \(N\) of the latter if and only if the new point \(N_{1}\) lies in a plane drawn through \(N\) and meeting the directed segment \(k\) at right angles. For every point \(N_{1}\) of this plane, and for no other point, the projection of \(XN_{1}\) onto \(k\) has the same magnitude (\Go{en-16-s5}{§ 5}). We therefore call the product of a directed segment and a point magnitude a \Sp{plane magnitude}, and the plane determined in this way by the direction of the segment and the position of the point magnitude the \Sp{factor surface of the plane magnitude}.

\NFolio{MB1}{629}3) In the third case, where \([X]\) can be reduced to \(\mu\) times the sum of an inner product of directed segments \(\Gamma\) and a point square \(XM^{2}\), we must distinguish two subcases, according as the product \(\Gamma\) is negative or positive.

If it is negative, the sum \(XM^{2}+\Gamma\) can be reduced to a single term. Draw a line through \(M\) in an arbitrary direction and take two points \(K\) and \(L\) on it that are equally distant from \(M\) in opposite directions, so that
\[MK^{2}=ML^{2}=-\Gamma.\]
This gives
\[\begin{gathered}XM^{2}+\Gamma=(XM+MK)\times(XM-MK)\\=(XM+MK)\times(XM+ML)=XK\times XL,\end{gathered}\]
and hence
\[[X]=\mu XK\times XL,\]
equal to \(\mu\) times the inner product of two point magnitudes. Their positions \(K\) and \(L\) must be determined from \(M\) and \(\Gamma\) so that
\[KL^{2}=-4\Gamma\]
and \(KL\) is bisected by \(M\). In other words, \(K\) and \(L\) are to be the two endpoints of any diameter of a sphere with radius \(\sqrt{-\Gamma}\) and center \(M\). As we also see from this, the product \(XK\times XL\) of two point magnitudes has the remarkable property that it remains unchanged when \(K\) and \(L\) are replaced by the endpoints of any other diameter of the sphere drawn with \(KL\) as diameter. For this reason the inner product of two point magnitudes is called a \Sp{sphere magnitude}, and the surface of the sphere the \Sp{factor surface of the sphere magnitude}. The mean magnitude of the sphere magnitude is \(XM\), or the point magnitude whose position is the center of the sphere.

If \(\Gamma\) is positive, the radius of the sphere becomes imaginary. Let us see, then, whether in this case we can associate the sum \(XM^{2}+\Gamma\) with a sphere that likewise has center \(M\) and whose radius has square \(\Gamma\). Indeed, if \(K\) and \(L\) denote the endpoints of any diameter of this sphere, we find
\[\begin{aligned}XM^{2}+\Gamma&=XM^{2}+MK^{2}\\&=\frac{1}{2}(XM+MK)^{2}+\frac{1}{2}(XM-MK)^{2}\\&=\frac{1}{2}(XM+MK)^{2}+\frac{1}{2}(XM+ML)^{2}\\&=\frac{1}{2}XK^{2}+\frac{1}{2}XL^{2}.\end{aligned}\]

\NFolio{MB1}{630}The sum \(\frac{1}{2}(XK^{2}+XL^{2})\) of the squares of two point magnitudes accordingly has the same property as their inner product \(XK\times XL\) and is therefore also called a \Sp{sphere magnitude}. As before, the position of its mean magnitude is the center of the sphere. The sum \([X]\), however, becomes
\[\frac{1}{2}\mu(XK^{2}+XL^{2}).\]

4) We can now state briefly the result obtained at the end of the last section. According as the mean magnitude of a sum of magnitudes of the second grade is zero, a directed segment, or a point magnitude, the sum itself is an inner product of directed segments, a plane magnitude, or a sphere magnitude.

\SecKey{16-s18}§ 18. In the previous section we found conditions under which the functions \(XK\times XL\) and \(XK^{2}+XL^{2}\) of point magnitudes stay unchanged when the positions of their points \(K\) and \(L\) change. It is easy to show that they are also the only conditions under which these functions retain their values.

For if \(XK\times XL\) is to remain unchanged when the points \(F\), \(G\) replace \(K\), \(L\), so that the equation
\[XK\times XL=XF\times XG\]
holds, first the mean magnitudes on both sides must be equal (\Go{en-16-s16}{§ 16}). Thus (\Go{en-16-s15}{§ 15}) \(XM=XH\), where \(M\) and \(H\) denote the midpoints of \(KL\) and \(FG\). From this it follows that
\[XM-XH=HM=0.\]
That is, the midpoints of \(KL\) and \(FG\) must coincide. The second condition that the equation must still satisfy is that it hold when a fixed point is put in place of \(X\). If we take this to be the common midpoint \(M\) of the lines \(KL\) and \(FG\), then, since \(-MK=ML=\frac{1}{2}KL\) and \(-MF=MG=\frac{1}{2}FG\), we find \(KL^{2}=FG^{2}\), that is, \(KL\) and \(FG\) must have the same length. It is therefore both necessary and sufficient for the equation to hold that \(KL\) and \(FG\) be diameters of one and the same sphere.

In exactly the same way, we find that the same condition is necessary and sufficient for the equation
\[XK^{2}+XL^{2}=XF^{2}+XG^{2}.\]
to hold.

For this gives the equation that must hold between the mean magnitudes,
\[XK+XL=XF+XG,\]
\NFolio{MB1}{631}that is, \(XM=XH\), where \(M\) and \(H\) have their previous meanings. As before, \(KL\) and \(FG\) must therefore have a common midpoint, and when we substitute this point for \(X\) in the first equation, we get \(KL^{2}=FG^{2}\); hence, etc.

To supplement these considerations, let us also try to find how, in general, for a sum of two point squares with arbitrary coefficients such as \(\alpha XA^{2}+\beta XB^{2}\), we can change the points \(A\) and \(B\) without changing the sum itself. If, when \(A\) and \(B\) are changed to \(C\) and \(D\), we are still to have
\[\alpha XA^{2}+\beta XB^{2}=\alpha XC^{2}+\beta XD^{2}, \tag*{\emph{a})}\]
then the equation between the mean magnitudes of the two sums
\[\alpha XA+\beta XB=\alpha XC+\beta XD\]
must hold first of all. Except in the case where \(\alpha+\beta=0\), in which the sums in \emph{a}) become plane magnitudes (\Go{en-16-s13}{§ 13} and \Go{en-16-s17}{§ 17}, 2), we can put (\Go{en-16-s11}{§ 11})
\[\alpha XA+\beta XB=(\alpha+\beta)XM,\]
and hence also
\[\alpha XC+\beta XD=(\alpha+\beta)XM.\]
If we let \(X\) coincide with \(M\), this gives
\[\alpha MA+\beta MB=0 \tag*{\emph{b})}\]
\[\alpha MC+\beta MD=0. \tag*{\emph{c})}\]
Since by \emph{b}) the lines \(MA\) and \(MB\) have the same or opposite directions (\Go{en-16-s1}{§ 1}), \(M\) must be a point of the straight line \(AB\), and likewise by \emph{c}) a point of the straight line \(CD\). Both straight lines must therefore meet at a point \(M\) in such a way that
\[AM:MB:AB=CM:MD:CD=\beta:\alpha:\alpha+\beta. \tag*{\emph{d})}\]
In other words, the center of gravity of the weights \(\alpha\) and \(\beta\), whether they are placed at \(A\) and \(B\) or at \(C\) and \(D\), must be one and the same point \(M\).

Second, the equation that follows from \emph{a}) when a fixed point, say \(M\), is put in place of \(X\) must hold, namely the equation
\[\alpha MA^{2}+\beta MB^{2}=\alpha MC^{2}+\beta MD^{2}.\]
Substituting for \(MB\) and \(MD\) their values from \emph{b}) and \emph{c}), we get
\[MA^{2}=MC^{2}\]
and hence also
\[MB^{2}=MD^{2}\text{ and }AB^{2}=CD^{2}\]
by the proportion \emph{d}). This leads us to the following result.

Divide the line \(AB\) at \(M\) in the ratio \(\beta:\alpha\) and draw two spherical surfaces about \(M\) as center with radii \(MA\) and \(MB\). Then the sum \(\alpha XA^{2}+\beta XB^{2}\) will remain unchanged when the positions of \(A\) and \(B\) are changed if and only if the new positions \(C\) and \(D\), just like \(A\) and \(B\) themselves, are the intersections of an arbitrary straight line through \(M\) with the first and second spherical surfaces. The sole restriction is that, according as the ratio \(\beta:\alpha\) is positive or negative, so that \(A\) and \(B\) are on opposite sides or on the same side of \(M\), \(C\) and \(D\) must be situated in the same way relative to \(M\).

\SecKey{16-s19}\NFolio{MB1}{632}§ 19. The theorem proved in \Go{en-16-s16}{§ 16} concerning the reduction of a sum of magnitudes of the second grade could also have been shown in a way similar to that used for the corresponding theorem for magnitudes of the first grade in \Go{en-16-s11}{§§ 11} and \Go{en-16-s12}{12}, and thus more directly. I think there is no need, however, to dwell on the calculation this requires, and I will only show how to carry out the reduction of a sum of magnitudes of the second grade directly in the simpler cases.

1) The sum of a plane magnitude, such as \(AB\times XC\), and an inner product of directed segments can be reduced to a plane magnitude. For we can put the inner product of directed segments equal to \(AB\times CD\), a product that can take any value with a suitable choice of \(D\). The sum then
\[=AB\times XC+AB\times CD=AB\times XD.\]

2) The sum of two plane magnitudes, and hence also of several, can be reduced to a plane magnitude. For if we lay off from \(B\) a line \(BC\) equal to \(DE\), the sum
\[AB\times XF+DE\times XG \tag*{\(S\))}\]
then
\[\begin{gathered}=AB\times XF+BC\times(XF+FG)\\=AC\times XF+BC\times FG\end{gathered},\]
which by the preceding theorem is equal to a plane magnitude.

We can also add two plane magnitudes in the following somewhat simpler way. If \(AB\) is the directed segment factor and \(L\) is any point of the factor surface of a plane magnitude, the plane magnitude itself is \(AB\times XL\). Thus, if \(AB\) and \(DE\) are the directed segment factors of two plane magnitudes, and \(L\) is a point common to their factor surfaces, that is, any point on the line where the two surfaces intersect, we get for their sum
\[AB\times XL+DE\times XL,\quad =(AB+DE)\times XL=AC\times XL\]
when we make \(BC=DE\) as before.

This method of addition fails to apply only if the two factor surfaces are parallel to one another. But then the two directed segment factors \(AB\) and \(DE\), which are perpendicular to these surfaces, are also parallel to one another, so we can put \(DE=\alpha AB\) (\Go{en-16-s1}{§ 1}). The sum \(S\)) then
\[\begin{gathered}=AB\times XF+\alpha AB\times XG\\=AB\times(XF+\alpha XG)=(1+\alpha)AB\times XH,\end{gathered}\]
hence a plane magnitude, if we put (\Go{en-16-s11}{§ 11})
\[XF+\alpha XG=(1+\alpha)XH.\]
\NFolio{MB1}{633}Letting \(X\) coincide with \(G\) in this equation gives
\[GF=(1+\alpha)GH,\]
and therefore the point \(H\) is to be determined on the straight line \(FG\) so that
\[GH=\frac{1}{1+\alpha}GF.\]

3) A sum of point squares \(\alpha XA^{2}\), \(\alpha'XA'^{2}\), \(\ldots\) whose coefficients \(\alpha\), \(\alpha'\), \(\ldots\) add to zero can be reduced to a plane magnitude. For if \(O\) is an arbitrarily fixed point, then
\[\sum\alpha XO^{2}=XO^{2}\sum\alpha=0\]
since \(\sum\alpha=0\), and hence
\[\sum\alpha XA^{2}=\sum\alpha(XA^{2}-XO^{2})=\sum\alpha(XA+XO)\times(XA-XO).\]
Now if \(M\), \(M'\), \(\ldots\) denote the midpoints of \(OA\), \(OA'\), \(\ldots\), then
\[XA+XO=2XM,\quad XA'+XO=2XM'\]
and so on, and this gives
\[\sum\alpha XA^{2}=2\sum\alpha OA\times XM,\]
that is, a sum of plane magnitudes equal to a single plane magnitude by 2).

4) Since
\[XM=OM-OX,\]
we can also write the last equation we obtained as
\[\sum\alpha XA^{2}=2\sum\alpha OA\times OM-2OX\times\sum\alpha OA.\]
If, then, both \(\sum\alpha\) and \(\sum\alpha OA\) are zero, we get
\[\sum\alpha XA^{2}=2\sum\alpha OA\times OM.\]
That is, a sum \(\sum\alpha XA^{2}\) of point squares can be reduced to an inner product of directed segments if its mean magnitude \(\sum\alpha XA\) is zero (from which \(\sum\alpha OA=0\) and \(\sum\alpha=0\) follow).

5) If \(\sum\alpha\) is nonzero, we get by 3)
\[\begin{gathered}\sum\alpha XA^{2}=\sum\alpha(XA^{2}-XO^{2})+\sum\alpha XO^{2}\\=2\sum\alpha OA\times XM+\sum\alpha XO^{2}\end{gathered},\]
equal to a plane magnitude plus a point square. But much as we can change \(2ax+x^{2}\) into \((x+a)^{2}-a^{2}\), we can transform this sum into the sum of a point square and an inner product of directed segments. A sum of point squares can therefore always be reduced to such a sum if the sum of its coefficients is nonzero. Cf. \Go{en-16-s16}{§ 16}.

\selectlanguage{english}\frenchspacing
\clearpage
\UnitStart{Anm}{NOTES OF THE EDITOR}{Notes}
\Source{\emph{Gesammelte Werke}~I (1885), p.~634}
\PaperTitle{\NFolio{MB1}{634}Notes.}
p. 8. The note had left the paraboloids unmentioned alongside the hyperboloids.

p. 131. Cf. the note on p. 8 of this volume.

p. 161. The imperfection of algebra would show itself if algebra pursued the impossible and failed to achieve the possible.

p. 219. In the original the note begins with the words ``All curved surfaces are divided'' etc.

On p. 365 \Sp{Robert Simson} (1735) is named as the discoverer of the famous theorem that we are now accustomed to call Pascal's theorem. The same theorem appears in \Sp{Carnot}'s Géom. de position, 1803, no. 398, without an indication of its source. \Sp{Brianchon}, who in 1806 based his theory of poles with respect to conic sections on this theorem (Journal de l'École polyt. Cah. 13), refers to Carnot. Only later, in 1817, in his Mémoire sur les lignes du 2. ordre, no. XIII, does he name \Sp{Pascal} as the discoverer of the theorem, on the evidence of \Sp{Leibniz}. For \Sp{Pascal}'s work on conic sections was formerly known chiefly from the account Leibniz gave in a letter to Périer on August 30, 1676, of the geometrical papers left by Pascal, which had been presented to him. This account mentions ``l'hexagramme mystique with its remarkable properties''\Qm{24}\Qt{24}{``the mystic hexagram''} without further detail. \Sp{Pascal}'s Essais pour les Coniques, a short early paper building on \Sp{Desargues} and republished by Bossut in 1779, contains sketches without proof, but does not contain Pascal's theorem.

p. 510 ff. The expression ``direction of the force'' is used several times here for ``line of the force.''

p. 601. The expression ``directed segment,'' which one might miss here, had been used by \Sp{Steiner} in 1833, Geom. Constr. § 6.

\Right{R. B.}
\ShortRule
\Center{Printed by Breitkopf \& Härtel in Leipzig.}

\Volume{II}{1}
\input{v2_figures_en}
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-top}\BookStart{Volume II\\ Papers on Geometry and Topology}{II. Papers on Geometry and Topology (1886)}
\UnitStart{P}{FRONT MATTER}{Title page, preface and contents}
\Source{\emph{Gesammelte Werke}~II (1886), pp.~V--XI}
\PaperTitle{\NFolio{MB2}{V}August Ferdinand Möbius, Collected Works.}
\Center{Published at the Initiative of the Royal Saxon Society of Sciences.}
\Center{Second Volume}
\Center{Edited}
\Center{by}
\Center{F. Klein.}
\Center{Leipzig}
\Center{Published by S. Hirzel}
\Center{1886.}
\NFolio{MB2}{VII}\Head{\HeadMark{P-h2621}{Preface}Preface.}
The second volume of the works of \Sp{Möbius}, which I now present to the public on behalf of the Royal Saxon Society of Sciences, brings together those geometric investigations of Möbius that are not directly connected with the barycentric calculus. It follows the general plan set out by my colleague Mr. Baltzer in the preliminary remarks to the first volume. This meant reprinting numerous papers and notes that Möbius himself had already published (sheets 1--32 of the present volume) and publishing several investigations on the subject from the papers Möbius left (sheet 33 to the end). First of all I owe my warmest thanks to my esteemed collaborators, Dr. \Sp{Staude}, a Privatdozent in Breslau, and Dr. \Sp{Reinhardt}, a senior teacher in Plauen. Mr. Staude gave me the most thorough help with proofreading the works to be reprinted. This was no easy task, since the format chosen for the new edition called for rearranging the formulas and the like in many places. The order we chose for these works was guided first by how their subjects are related. The order is chronological only within the five divisions distinguished in the table of contents, a procedure for which we count on the reader's approval. The work of going through the many, often unordered papers that Möbius left, and in particular of putting together the two pieces published here, is entirely to the \NFolio{MB2}{VIII}credit of Mr. Reinhardt, who will later publish a comprehensive report on the rest of the papers (in the fourth volume of the present edition). For the details I refer to the remarks Mr. Reinhardt placed before the respective pieces, and here I must also thank Messrs. \Sp{Bertrand} and \Sp{Darboux} for the help they gave us at an earlier stage of our efforts. It was still known that in 1861 Möbius had competed for the grand prize in mathematics of the Paris Academy (\emph{Question des polyèdres}\Qm{48}\Qt{48}{``Problem of Polyhedra''}). Through these gentlemen we did indeed gain access to a work kept in the Academy's archive whose contents at once showed it to be Möbius's\Fn{It bears the inscription ``\Sp{Tentasse juvat}''\Qm{49} and is numbered 5 among the mathematical prize submissions of 1861.}\Qt{49}{``It is a pleasure to have tried.''}. We had a copy made, which is later to be kept at the observatory of the University of Leipzig along with Möbius's papers. It did turn out afterward that the German original of that prize essay had survived intact among Möbius's papers. Moreover, it turned out that Möbius himself had published the essential contents of the prize essay in his last two papers (\emph{Theorie der elementaren Verwandtschaft}\Qm{50}\Qt{50}{``Theory of Elementary Relationship''} and \emph{Ueber die Bestimmung des Inhaltes eines Polyëders}, see pp. 433--512 of the present volume). The noteworthy details still to be found in the prize essay have been included by Mr. Reinhardt in the first contribution drawn from the papers Möbius left (\emph{Zur Theorie der Polyëder und der Elementarverwandtschaft}, pp. 513--560 of the present volume).

On p. VII are some further corrections to the first volume compiled by Mr. Baltzer.

\Sp{Leipzig}, October 1885.

\Right{Felix Klein.}
\NFolio{MB2}{IX}\Head{\HeadMark{P-h2626}{Contents of the Second Volume}Contents of the Second Volume.}
On a New Approach to Analytic Spherical Geometry 1846. [Abhandlungen, herausgegeben von der Jablonowski'schen Gesellschaft], 1--54

A New Proof of the Associative Principle Set Out in Hamilton's Lectures on Quaternions for the Composition of Arcs of Great Circles on a Sphere 1859. [Leipziger Sitzungsberichte math.-phys. Classe vol. 11], 55--70

Derivation of the Fundamental Formulas of Spherical Trigonometry in the Greatest Possible Generality 1860. [Leipziger Sitzungsberichte math.-phys. Classe vol. 12], 71--88

On the Fundamental Forms of Lines of the Third Order 1852. [Leipziger Abhandlungen math.-phys. Classe vol. 1], 89--176

Author's Notice of the Paper: On the Fundamental Forms of Lines of the Third Order 1848. [Leipziger Sitzungsberichte vol. 2], 177--182

On the Shape of Spherical Curves That Have No Special Points 1848. [Leipziger Sitzungsberichte vol. 2], 183--188

On a Method for Passing from Relations in the Geometry of the Line to Corresponding Theorems in Plane Geometry 1852. [Leipziger Sitzungsberichte math.-phys. Classe vol. 4], 189--204

On a New Relationship between Plane Figures 1853. [Leipziger Sitzungsberichte math.-phys. Classe vol. 5], 205--218

On the Involution of Points in a Plane 1853. [Leipziger Sitzungsberichte math.-phys. Classe vol. 5], 219--236

Two Purely Geometrical Proofs of Bodenmiller's Theorem 1854. [Leipziger Sitzungsberichte math.-phys. Classe vol. 6], 237--242

The Theory of Circular Transformation in a Purely Geometrical Exposition 1855. [Leipziger Abhandlungen math.-phys. Classe vol. 2], 243--314

On Imaginary Circles 1857. [Leipziger Sitzungsberichte math.-phys. Classe vol. 9], 315--328

\NFolio{MB2}{X}On Conjugate Circles 1858. [Leipziger Sitzungsberichte math.-phys. Classe vol. 10], 329--348

On the Law of Symmetry of Crystals and the Application of This Law to the Classification of Crystals into Systems 1849. [Leipziger Sitzungsberichte math.-phys. Classe vol. 1], 349--360

On Symmetric Figures 1851. [Leipziger Sitzungsberichte math.-phys. Classe vol. 3], 361--372

On Extensions of the Concept of Involution of Points 1855. [Leipziger Sitzungsberichte math.-phys. Classe vol. 7], 373--382

On Involutions of Higher Order 1855. [Leipziger Sitzungsberichte math.-phys. Classe vol. 7], 383--408

Theory of Projective Involution of Pairs of Points in a Plane and in Space 1856. [Leipziger Sitzungsberichte math.-phys. Classe vol. 8], 409--432

Theory of Elementary Relationship 1863. [Leipziger Sitzungsberichte math.-phys. Classe vol. 15], 433--472

On Determining the Volume of a Polyhedron 1865. [Leipziger Sitzungsberichte math.-phys. Classe vol. 17], 473--512

\Head{\HeadMark{P-h2647}{Posthumous Papers}Posthumous Papers.}
I. On the Theory of Polyhedra and Elementary Relationship, 513--560

II. Theory of Symmetric Figures, 561--708

\NFolio{MB2}{XI}\Head{\HeadMark{P-h2650}{Further Corrections to the First Volume}Further Corrections to the First Volume.}
On p. VIII, line 7 from the bottom, delete the comma after Schwerpunct.

On p. XIV, line 2 from the top, compare Bessel's letter to Gauss of January 20, 1841 (p. 532).

On p. XVII, line 19 from the bottom, read 1855 for 1853.

At the top of p. 536, read eine for die.

On p. 542, line 10 from the top, delete the sign \(=\) after \(\int\).

On p. 634, in the note to p. 365, the last sentence should read: Pascal's Essais pour les Coniques\Qm{51}\Qt{51}{``Essays on Conics''}, a short essay building on Desargues, printed separately in 1640, seen by Leibniz among Pascal's papers, and reissued by Bossut in 1779, contains neither the expression hexagramme mystique\Qm{52}\Qt{52}{``mystic hexagram''} nor Pascal's theorem in its usual form. But Pascal's theorem could indeed be read off from Lemma 1.

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{1}{Papers}
\UnitStart{1}{No. 1}{1. On a New Approach to Analytic Spherical Geometry (1846)}
\Source{\emph{Abhandlungen, herausgegeben von der Jablonowski’schen Gesellschaft} (1846). \emph{Gesammelte Werke}~II (1886), pp.~1--54}
\PaperTitle{\NFolio{MB2}{1}On a New Approach to Analytic Spherical Geometry}
\Center{Abhandlungen bei Begründung der Königl. Sächs. Gesellschaft der Wissenschaften, herausgegeben von der Fürstlich Jablonowski'schen Gesellschaft, Leipzig 1846, p. 45--86.}
\NFolio{MB2}{3}In these pages I try to apply the method for treating geometry analytically that I set out earlier in my ``barycentrischen Calcul'' to the branch of geometry concerned with figures on the surface of a sphere. There, each point of a plane was determined by thinking of it as the center of gravity of three weights placed at three specified fundamental points of the plane. Here too, each point on the surface of a sphere is determined by three fundamental points of the surface and by weights or coefficients assigned to them. The formulas that express this allow us to calculate in much the same way as we did there for plane figures, so that in particular all the properties of plane figures having to do with the \emph{relationship of collineation} can be found again in spherical geometry in exactly corresponding ways. The spherical formulas, however, can be treated in another way as well (\Go{en-1-s11}{§ 11}, IV), which lets us get at the properties that concern the \emph{relationship of equality and similarity}, properties for whose investigation the barycentric calculus was at least not directly suited. And yet it is precisely in these last properties that the greater generality of spherical geometry and its richness compared with plane geometry show themselves most clearly.

The ease with which properties of this last kind, too, can be brought under the new algorithm has prompted me to make it public. I am all the less inclined to think I have done something entirely superfluous, since there are still few writings that treat the geometry of the sphere analytically, and to my knowledge no proper \NFolio{MB2}{4}textbook of the subject has appeared apart from \emph{Gudermann}'s valuable \emph{Grundrisse der analytischen Sphärik}\Qm{1}\Qt{1}{``Outline of Analytic Spherics''} (Köln 1830).

As for the applications of the spherical algorithm that I have added to the discussion of its principles, I would like to mention that, as a first example of such an application, I have derived the four familiar fundamental formulas of spherical trigonometry. I have done this both for the simplicity of the subject and to give a proof of these formulas as general as the formulas themselves, since the proofs so far have been confined to triangles in which every side and every angle is less than \(180^{\circ}\).

\ShortRule
\Head{\HeadMark{1-h5}{Preliminary Propositions}Preliminary Propositions}
\SecKey{1-s1}§ 1. The angle \(vf\) (\Go{en-fig-MB2_004.1}{Fig. 1}) that one straight line \(f\) makes with another \(v\) is determined once we specify the positive direction of each and the positive sense of rotation in the plane containing both or, if they do not lie in a plane, in a plane parallel to both. Through an arbitrary point \(O\) draw two parallels to \(v\) and \(f\) and lay off on them, starting at \(O\), two lines \(OV\) and \(OA\) of equal length, so that the directions from \(O\) to \(V\) and to \(A\) are the positive directions of \(v\) and \(f\). Now rotate \(OV\) about \(O\) in the plane \(VOA\) parallel to \(v\) and \(f\) in the positive sense of rotation of that plane until \(V\) coincides with \(A\). The circular arc that \(V\) has thus traced, or rather the ratio of this arc to the whole circle, is the measure of the angle \(vf\).

\Figs{\OneFig{MB2_004.1}{1}}
\NFolio{MB2}{5}If \(OV\) is rotated about \(O\) in the negative sense until it coincides with \(OA\), the arc that \(V\) traces in the process completes the previous one to make a whole circle. Now the cosines of two arcs that together make a whole circle agree in absolute value as well as in sign, whereas their sines have different signs. Thus, if we specify only the positive directions of the lines \(v\) and \(f\) and leave the positive sense of rotation in a plane parallel to them unspecified, \(\cos vf\) is still determined, including its sign, while the sign of \(\sin vf\) remains undetermined.

\SecKey{1-s2}§ 2. Let \(F\) and \(G\) be two arbitrary points on the straight line \(f\), and \(F_1\) and \(G_1\) their orthogonal projections onto the straight line \(v\). Then
\[F_1G_1=FG\cos vf.\]

Here the segment \(FG\) is to be taken as positive or negative according as the direction from the point written first, \(F\), to the point written second, \(G\), is the positive or negative direction of \(f\). The same applies to the segment \(F_1G_1\) lying on the straight line \(v\).

Let \(H\) be any point outside the straight line \(f\) and \(H_1\) its orthogonal projection onto \(v\). Join \(H\) to \(G\) and \(F\) by two straight lines, call them \(g\) and \(h\) respectively, and choose their positive directions arbitrarily. Then, as before, with due attention to the signs, we have
\[G_1H_1=GH\cos vg \text{ and } F_1H_1=FH\cos vh.\]

With the same attention to signs, however the points \(F_1\), \(G_1\), \(H_1\) may lie on \(v\), we have
\[F_1G_1+G_1H_1=F_1H_1\]
hence
\[\EqKey{en-eq-12-1}FG\cos vf+GH\cos vg=FH\cos vh \tag{1}\]
an equation that therefore always holds when \(f\), \(g\), \(h\) are three straight lines in a plane that intersect at the points \(F\), \(G\), \(H\), whatever the position of the fourth straight line \(v\) and however the positive direction of each of the four lines is chosen.

\SecKey{1-s3}§ 3. \Sp{Porism}. \emph{Given two points \(A\), \(B\) on the surface of a sphere and two numbers \(a\), \(b\), one can find a further point \(P\) on the sphere and a number \(p\) such that, wherever a further point \(V\) is taken on the sphere,}
\[\EqKey{en-eq-13-2}a\cos VA+b\cos VB=p\cos VP \tag{2}\]
\emph{holds.}

\NFolio{MB2}{6}\Sp{Construction}. Let \(O\) be the center of the sphere. Draw a straight line \(f\) with the same direction as \(OA\), that is, a straight line parallel to \(OA\) whose positive direction is the direction from \(O\) to \(A\). Using an arbitrary unit of length fixed beforehand, lay off on \(f\) the segment \(FG=a\) so that the direction from \(F\) to \(G\) is the positive or negative direction of \(f\) according as \(a\) is positive or negative. Through \(G\) draw a straight line \(g\) with the same direction as \(OB\), and on it lay off \(GH=b\). Join \(F\) and \(H\) by a straight line \(h\), choose its positive direction arbitrarily, and take the radius \(OP\) in the same direction as \(h\). Write \(=p\) for the number of units of length in \(FH\), taking this number as positive when the direction from \(F\) to \(H\) is the positive direction of \(h\). Equation \Go{en-eq-13-2}{(2)} will then hold for every position of \(V\) on the sphere.

\Sp{Proof}. Since \(f\), \(g\), \(h\) have the same directions as \(OA\), \(OB\), \(OP\), if we draw a further straight line \(v\) with the same direction as \(OV\) we have (\Go{en-1-s1}{§ 1})
\[\cos vf=\cos VA,\quad \cos vg=\cos VB,\quad \cos vh=\cos VP.\]
Furthermore, the segments \(FG\), \(GH\), \(FH\) on \(f\), \(g\), \(h\) are proportional to the numbers \(a\), \(b\), \(p\). Equation \Go{en-eq-13-2}{(2)} is therefore identical with equation \Go{en-eq-12-1}{(1)}, which holds for every position of \(v\), and so it too holds for every position of \(V\).

\SecKey{1-s4}§ 4. \Sp{Additions}. \emph{a}) The construction leaves us free to choose either direction of \(h\) as positive, \(FH\) or \(HF\). In the first case we take the number \(p\), equal to \(FH\), as positive, and in the second as negative. If the radius in the same direction as \(FH\) is \(OP\), the point we are looking for is \(P\) in the first case and the point diametrically opposite \(P\) in the second, that is, the antipode of \(P\), which we will call \(P'\). As it should, the value of \(p\cos VP\) remains the same under both choices, since wherever \(V\) may lie,
\[PV+VP'=180^{\circ}\]
and hence
\[\cos VP'=-\cos VP.\]

\emph{b}) Thus besides the point \(P\) and the number \(p\), \(P'\) and \(-p\) also satisfy the requirement of the porism, but no other point \(Q\) and no other number \(q\) do. For if they did, then \NFolio{MB2}{7}for every position of \(V\) the sum \(a\cos VA+b\cos VB\) would have to be both \(=p\cos VP\) and \(=q\cos VQ\), so that we would also have
\[p\cos VP=q\cos VQ. \tag{\emph{a}}\]
But if we let the arbitrary point \(V\) in (\emph{a}) coincide first with \(P\) and then with \(Q\), we get
\[p=q\cos PQ \text{ and } p\cos PQ=q\]
and hence, after eliminating \(q\),
\[p(1-\cos PQ^{2})=0\]
and therefore either
\[\cos PQ=1, \text{ or } \cos PQ=-1, \text{ or } p=0.\]
In the first case \(q=p\), and \(Q\) is identical with \(P\). In the second \(q=-p\), and \(Q\) is identical with \(P'\). So as long as \(p=0\) does not hold, and consequently neither does
\[a\cos VA+b\cos VB=0,\]
the point and number we are looking for can only be \(P\) and \(p\), or \(P'\) and \(-p\).

It also follows from this that if, in an equation like (\emph{a}), \(Q\) is identical neither with \(P\) nor with the antipode of \(P\), the equation can hold only if \(p=0\) and \(q=0\).

\emph{c}) Since the straight lines \(f\), \(g\), \(h\), to which the radii \(OA\), \(OB\), \(OP\) are parallel, lie in a plane, \(P\) lies on a great circle with \(A\) and \(B\). And since, as we have just seen, the point \(P\) satisfying equation \Go{en-eq-13-2}{(2)} can be found only as shown in \Go{en-1-s3}{§ 3}, we can also conclude that if equation \Go{en-eq-13-2}{(2)} holds for three particular points \(A\), \(B\), \(P\) of the sphere and their corresponding coefficients \(a\), \(b\), \(p\), wherever a fourth point \(V\) is taken on the surface, then the first three points lie on a great circle.

\emph{d}) In the special case where
\[a\cos VA+b\cos VB=0\]
and hence, by addition \emph{b}), either \(b=-a\) and \(B\) is identical with \(A\), or \(b=a\) and \(B\) is the antipode of \(A\), we have \(p=0\), and \(P\) cannot be determined. In the triangle \(FGH\) to be constructed, \(H\) then coincides with \(F\).

\SecKey{1-s5}§ 5. The porism proved in \Go{en-1-s3}{§ 3} can also be extended to systems of three or more points of the sphere given with their coefficients. To begin with, suppose three points \(A\), \(B\), \(C\) \NFolio{MB2}{8}are given with their respective coefficients \(a\), \(b\), \(c\), and that from the first two we have determined \(P\) and \(p\) as shown above, so that for every position of \(V\) we have
\[a\cos VA+b\cos VB=p\cos VP.\]
Then in the same way we can determine from \(P\), \(p\) and \(C\), \(c\) a new point \(Q\) with its coefficient \(q\) such that
\[p\cos VP+c\cos VC=q\cos VQ\]
and thus
\[\EqKey{en-eq-21-3}a\cos VA+b\cos VB+c\cos VC=q\cos VQ. \tag{3}\]
The relation
\[a\cos VA+b\cos VB+c\cos VC=0\]
must, however, fail to hold among the points given with their coefficients, since otherwise \(q=0\), and \(Q\) would remain undetermined. This case would arise if, after determining \(P\) and \(p\) from \(A\), \(B\) and \(a\), \(b\), we took \(A\), \(B\), \(P\) and \(a\), \(b\), \(-p\) as the given points and their coefficients.

As in the previous section, here too we see that we may take the antipode \(Q'\) in place of \(Q\), provided we then change \(q\) to \(-q\), and that no third point besides \(Q\), \(Q'\) satisfies equation \Go{en-eq-21-3}{(3)}. Finally, it is clear that if \(A\), \(B\), \(C\) lie on a great circle, we will find on that circle (the point \(P\) and therefore) the point \(Q\) as well.

Just as we went from two points to three, we can proceed from three points to four, etc., and state the following general porism.

\Sp{Porism}. \emph{Given two or more points \(A\), \(B\), \(C\), \(\ldots\) on the surface of a sphere and their corresponding coefficients \(a\), \(b\), \(c\), \(\ldots\), we can always find one and only one pair of antipodes \(P\) and \(P'\) with corresponding coefficients \(p\) and \(p'\) equal and opposite to each other, such that for every position of a further point \(V\) on the sphere we have}
\[a\cos VA+b\cos VB+c\cos VC+\ldots=p\cos VP=p'\cos VP'\]
\emph{with the sole exception of the case where the sum satisfies}
\[a\cos VA+b\cos VB+c\cos VC+\ldots=0.\]
\emph{If the given points \(A\), \(B\), \(C\), \(\ldots\) lie on a great circle, then \(P\) and \(P'\) lie on it too.}

Let me add only that, instead of going from two points to three or more as above, we can prove \NFolio{MB2}{9}this proposition directly by constructing a broken line \(FGHI\ldots N\) whose parts \(FG\), \(GH\), \(HI\), \(\ldots\) are respectively parallel to the radii \(OA\), \(OB\), \(OC\), \(\ldots\) and proportional in length to \(a\), \(b\), \(c\), \(\ldots\), and by joining the two endpoints \(F\) and \(N\) of this line with a straight line. The radius \(OP\) is then drawn parallel to this straight line, and the coefficient \(p\) is taken proportional to the segment \(FN\) in the same ratio as \(a\) to \(FG\), \(b\) to \(GH\), etc. With these choices the formula above expresses the immediately evident proposition that the sum of the projections of the separate parts of the broken line \(FG\ldots N\) onto a straight line parallel to \(OV\) equals the projection onto that same straight line of the line \(FN\) joining the two endpoints of the broken line. If those two points coincide, we have the special case in which \(p=0\) and \(OP\) cannot be determined.

\SecKey{1-s6}§ 6. \Sp{Porism}. \emph{Given three points \(A\), \(B\), \(P\) on a great circle, no two of which are identical or antipodal, we can find three numbers \(a\), \(b\), \(p\) in such ratios to one another that, for every position of a fourth point \(V\) on the sphere,}
\[\EqKey{en-eq-26-2}a\cos VA+b\cos VB=p\cos VP \tag{2}\]
\emph{always holds.}

\Sp{Construction}. In the plane of the great circle or a plane parallel to it, draw three straight lines (\Go{en-fig-MB2_004.1}{Fig. 1}), \(f\), \(g\), \(h\), which do not meet at one point and have the same directions as \(OA\), \(OB\), \(OP\) respectively. Call the intersections of \(h\) with \(f\), \(f\) with \(g\), and \(g\) with \(h\) by the names \(F\), \(G\), \(H\), respectively. Then the segments \(FG\), \(GH\), \(FH\) are in the ratios we are looking for.

The proof is the same as for the porism in \Go{en-1-s3}{§ 3}.

\SecKey{1-s7}§ 7. \Sp{Additions}. \emph{a}) The ratios between the three numbers are uniquely determined. For if the numbers could be in the ratio \(a':b':p\) as well as \(a:b:p\), then in addition to \Go{en-eq-26-2}{(2)} we would have
\[a'\cos VA+b'\cos VB=p\cos VP\]
and hence
\[(a-a')\cos VA+(b-b')\cos VB=0.\]
As \(a'=a\) and \(b'=b\) are not both to hold, this would lead to the case excluded here, in which \(B\) is identical with \(A\) or is the antipode of \(A\) (\Go{en-1-s4}{§ 4}, \emph{b}).

\NFolio{MB2}{10}\emph{b}) The uniquely determined ratios between \(a\), \(b\), \(p\) are equal to those between the sides of a triangle \(FGH\) whose angles are measured by the arcs between \(A\), \(B\), \(P\). Thus all the relations known from trigonometry between the sides and angles of a triangle must also hold between the numbers \(a\), \(b\), \(p\) and the arcs bounded by the points \(A\), \(B\), \(P\).

We can also reach these relations directly from equation \Go{en-eq-26-2}{(2)} by choosing the undetermined point \(V\) appropriately. To show this in just two examples, let \(V\) coincide in turn with \(A\), \(B\), \(P\), and we get
\[\begin{aligned} &a+b\cos AB=p\cos AP, \\ &a\cos AB+b=p\cos BP, \\ &a\cos AP+b\cos BP=p; \end{aligned}\]
and if we multiply these three equations by \(a\), \(b\), \(p\) respectively and then add them, we get
\[aa+bb+2ab\cos AB=pp\]
the familiar relation between the three sides and one angle of a triangle.

Next take the point \(V\) on the great circle \(ABP\) in such a position that, after fixing the positive direction of this circle, the arc \(VB\), that is, the arc traced in this direction from the point written first, \(V\), to the point written second, \(B\), is \(=90^{\circ}\). Then, however \(A\) and \(P\) may lie relative to \(B\), we have
\[\begin{aligned} VA&=VB-AB=90^{\circ}-AB, \\ VP&=VB-PB=90^{\circ}-PB, \end{aligned}\]
and equation \Go{en-eq-26-2}{(2)} reduces to
\[a\sin AB=p\sin PB\FnM{en7}.\]\FnT{en7}{It may not be quite superfluous to recall here that in these and other formulas involving sines of arcs, we must always take into account the order of the two letters that express the arc. For since all arcs on the same great circle are reckoned in the same direction, we have
\[AB+BA=360^{\circ},\quad \text{ hence } \sin BA=-\sin AB\]
whereas
\[\cos BA=\cos AB.\]
}\NFolio{MB2}{11}Similarly, if we choose \(V\) so that \(VA=90^{\circ}\), we find
\[b\sin AB=p\sin AP\]
and hence the ratios
\[a:b:p=\sin PB:\sin AP:\sin AB\]
that is, the sides of a triangle are in the ratios of the sines of the opposite angles.

\emph{c}) The last result becomes still more symmetric if we write \(C\) and \(-c\) in place of \(P\) and \(p\), and hence
\[a\cos VA+b\cos VB+c\cos VC=0\]
in place of \Go{en-eq-26-2}{(2)}. For then we must have
\[a:b:c=\sin BC:\sin CA:\sin AB.\]

Substituting these ratios of \(a\), \(b\), \(c\) into the previous equation gives the familiar proposition that if \(A\), \(B\), \(C\) are three points on a great circle, then for every fourth point \(V\) on the sphere we have
\[\sin BC\cos VA+\sin CA\cos VB+\sin AB\cos VC=0.\]

\SecKey{1-s8}§ 8. \Sp{Porism}. \emph{For four points \(A\), \(B\), \(C\), \(Q\) on the sphere, no three of which lie on a great circle, we can always find four numbers \(a\), \(b\), \(c\), \(q\) in uniquely determined ratios, such that for every position of a fifth point \(V\) on the surface,}
\[\EqKey{en-eq-35-3}a\cos VA+b\cos VB+c\cos VC=q\cos VQ \tag{3}\]
\emph{holds.}

\Sp{Proof}. Let \(P\) be one of the two intersections of the great circles \(AB\) and \(CQ\). Then \(A\), \(B\), \(P\) lie on a great circle, so we can find (\Go{en-1-s6}{§ 6}) three numbers \(a\), \(b\), \(p\) in such ratios to one another that
\[a\cos VA+b\cos VB=p\cos VP \tag{\emph{a}}\]
holds. Since \(P\), \(C\), \(Q\) also lie on a great circle, for the same reason we can find two numbers \(c\), \(q\) in such ratios to \(p\) that
\[p\cos VP+c\cos VC=q\cos VQ \tag{\emph{b}}\]
holds. Thus equation \Go{en-eq-35-3}{(3)}, the sum of (\emph{a}) and (\emph{b}), must hold as well.

\NFolio{MB2}{12}But if there were three other ratios \(a':b':c':q\) that likewise satisfied equation \Go{en-eq-35-3}{(3)}, so that in addition to \Go{en-eq-35-3}{(3)} we had
\[a'\cos VA+b'\cos VB+c'\cos VC=q\cos VQ\]
we would have to have
\[(a-a')\cos VA+(b-b')\cos VB+(c-c')\cos VC=0\]
and hence \(A\), \(B\), \(C\) would have to lie on a great circle (\Go{en-1-s4}{§ 4}, \emph{c}), contrary to the hypothesis.

\SecKey{1-s9}§ 9. \Sp{Additions}. \emph{a}) \emph{Thus, given three points \(A\), \(B\), \(C\) on the sphere that do not lie on a great circle, we can determine every fourth point \(Q\) on the surface by means of those points and the ratios between certain coefficients assigned to them.} If \(Q\) lies on a great circle with two of the three points \(A\), \(B\), \(C\), these two alone already determine it, and the coefficient of the third point is zero. But if \(Q\) coincides with one of the three given points, the coefficients of the other two are both zero.

\emph{b}) If \(A\), \(B\), \(C\), \(Q\) lie on a great circle, the ratios between \(a\), \(b\), \(c\), \(q\) in \Go{en-eq-35-3}{(3)} can be determined in infinitely many ways. For then \(Q\) is already determined by \(A\) and \(B\) alone, as well as by \(B\) and \(C\) alone, so we can put
\[\begin{aligned} f\cos VA+g\cos VB&=r\cos VQ, \\ h\cos VB+i\cos VC&=s\cos VQ \end{aligned}\]
where the ratios \(f:g:r\) and \(h:i:s\) are uniquely determined. It follows that
\[f\cos VA+(g+hx)\cos VB+ix\cos VC=(r+sx)\cos VQ\]
and hence
\[a:b:c:q=f:g+hx:ix:r+sx\]
whatever value is assigned to \(x\). Thus one of the ratios between \(a\), \(b\), \(c\), \(q\) can be chosen arbitrarily.

In just the same way, we see that in an equation between \(5\), \(6\), \(\ldots\) points on a great circle, any \(2\), \(3\), \(\ldots\) of the ratios between their coefficients can be chosen arbitrarily.

\emph{c}) The same applies in an equation between more than four points, no three of which lie on a great circle. For in this case any four points satisfy an \NFolio{MB2}{13}equation in which the coefficients are in uniquely determined ratios, so that in an equation between \(5\), \(6\), \(\ldots\) points any \(1\), \(2\), \(\ldots\) of these ratios can be chosen at will.

\ShortRule
\Head{\HeadMark{1-h43}{Outline of a Spherical Algorithm}Outline of a Spherical Algorithm}
\SecKey{1-s10}§ 10. As we have seen above, every point on the sphere can be determined by means of three other points on the surface that do not lie on a great circle and by certain coefficients assigned to them. It is natural to think of using this way of determining a point on the sphere as a coordinate method for the sphere, and so, since every geometric investigation can be carried out by a calculation with coordinates, to try to build an analytic spherical geometry on the formulas developed above and their properties.

To this end we will first leave out, for brevity, the signs \emph{cos} and \(V\), which recur in the same way in every term of all the formulas so far. Thus in place of
\[a\cos VA+b\cos VB=p\cos VP,\quad a\cos VA+b\cos VB+..=0\]
etc., we will now write
\[aA+bB=pP,\quad aA+bB+..=0,\quad \text{u. s. w.,}\]
and call these equations, whose terms appear to be points of the sphere with numerical coefficients, \emph{spherical equations}. It is obvious that we are entitled to perform on these abbreviated equations all operations that leave their terms in the stated form. We may therefore add them to or subtract them from one another, multiply or divide them by any number, and move terms from one side of the equals sign to the other with the opposite sign.

\SecKey{1-s11}§ 11. We have already learned the propositions that tell us how to set up any problem in spherical geometry for calculation using these equations and how, once the calculation is done, to read the result we are looking for from the final equations. To make them easier to see together, however, we will \NFolio{MB2}{14}briefly collect them here, with a few further remarks.

I) With respect to two points \(A\) and \(B\) on the sphere that are neither identical nor antipodal, any third point \(P\) on a great circle with them can be written (\Go{en-1-s6}{§ 6}) as
\[P=aA+bB.\]

Here (\Go{en-1-s7}{§ 7}, \emph{b}) we have
\[1:a:b=\sin AB:\sin PB:\sin AP\]
and thus the identity
\[\sin AB\cdot P=\sin PB\cdot A+\sin AP\cdot B.\]
For \(AB=90^{\circ}\) this becomes
\[P=\cos AP\cdot A+\sin AP\cdot B.\]
If \(P\) is the midpoint of \(AB\) and hence
\[AP=PB=\frac{1}{2}AB\]
then
\[1:a:b=\sin AB:\sin\frac{1}{2}AB:\sin\frac{1}{2}AB=2\cos\frac{1}{2}AB:1:1\]
and consequently
\[2\cos\frac{1}{2}AB\cdot P=A+B.\]

Notice also that every arc admits two midpoints, one the antipode of the other. The equation also shows this, since
\[\cos\frac{1}{2}AB=\cos\frac{1}{2}(AB+180^{\circ}\pm 180^{\circ})\]
has two equal and opposite values.

II) \emph{With respect to three points \(A\), \(B\), \(C\) on the sphere that do not lie on a great circle, any fourth point \(P\) on the surface can be written as}
\[P=aA+bB+cC\]
\emph{where \(a\), \(b\), \(c\) are uniquely determined numbers} (\Go{en-1-s9}{§ 9}, \emph{a}).

III) In any term of a spherical equation the point it contains can be replaced by its antipode without changing the value of the term, provided we also give the coefficient the opposite sign. Thus if, as we will always do in what follows, we denote the antipode of a point by the same letter with a prime, we can write, for example, in place of
\[aA+bB+..=pP\]
the equation
\[aA-bB'+..=-pP'.\]

\NFolio{MB2}{15}IV) From any spherical equation such as
\[aA+bB+..=pP \tag{\emph{a}}\]
we infer
\[a\cos VA+b\cos VB+..=p\cos VP \tag{\emph{b}}\]
wherever the point \(V\) lies on the surface of the sphere. Thus when, in what follows, we are told to substitute a particular point, say \(A\), for \(V\) in an equation like (\emph{a}), what is meant, of course, is to substitute \(A\) for \(V\) in (\emph{b}), which gives
\[a+b\cos AB+..=p\cos AP.\]

V) Every aggregate of terms (\Go{en-1-s5}{§ 5}), provided it is nonzero, can be equated to a single term, as in
\[aA+bB+cC+..=pP,\quad \text{ and thus also } =-pP'. \tag{\emph{a}}\]
Here the point \(P\) or \(P'\) and its coefficient \(p\) or \(-p\) are uniquely determined from the points and their coefficients in the aggregate, and if \(A\), \(B\), \(C\), \(\ldots\) lie on a great circle, \(P\) lies on it as well.

Since the coefficient determined by \(A\), \(B\), \(C\), \(\ldots\) and \(a\), \(b\), \(c\), \(\ldots\) may be either \(p\) or \(-p\), we can see in advance that the equation determining it must be a pure quadratic. We have already seen this confirmed in \Go{en-1-s7}{§ 7}, \emph{b}, for an aggregate of just two terms, and it can be shown in exactly the same way for an aggregate of several terms. In (\emph{a}), substitute \(A\), \(B\), \(C\), \(\ldots\) and \(P\) in turn for \(V\), multiply the resulting equations by \(a\), \(b\), \(c\), \(\ldots\) and \(p\) respectively, and then add them to get
\[aa+bb+cc+..+2ab\cos AB+2ac\cos AC+2bc\cos BC+\ldots=pp.\]

In what follows, if all we want to express is that \(P\) is the point determined by \(A\), \(B\), \(\ldots\) and \(a\), \(b\), \(\ldots\) without regard to its coefficient, we will use the sign \((\equiv)\) in place of \((=)\) and accordingly write
\[P\equiv aA+bB+\ldots.\]

VI) \emph{If the calculation leads to an equation between two points, such as}
\[aA=bB\]
\emph{and we know that the coefficients \(a\) and \(b\) are nonzero, we must conclude that either \(B\) is identical with \(A\) and \(b=a\),} \NFolio{MB2}{16}\emph{or \(B\) is the antipode of \(A\) and \(b=-a\). But if we know that \(B\) is neither identical with \(A\) nor the antipode of \(A\), we must conclude that \(a=0\) and \(b=0\)} (\Go{en-1-s4}{§ 4}, \emph{b}).

VII) \emph{If we come to an equation between three points, such as}
\[aA+bB+cC=0\]
\emph{and we know that \(a\), \(b\), \(c\) are not all zero, we must conclude that \(A\), \(B\), \(C\) lie on a great circle} (\Go{en-1-s4}{§ 4}, \emph{c}), \emph{and that}
\[\sin BC:\sin CA:\sin AB=a:b:c\]
\emph{holds.}

\emph{But if we know that \(A\), \(B\), \(C\) do not lie on a great circle, then \(a\), \(b\), \(c\) must each be zero.} For if, for example, \(a\) and \(b\) were nonzero and we then put
\[aA+bB=pP\]
\(P\) would be a point lying on a great circle with \(A\) and \(B\) and therefore distinct from \(C\) and \(C'\). At the same time, however, we would have
\[\begin{gathered} pP+cC=0,\quad \text{ hence (VI) } p=0,\quad c=0, \\ \text{ hence } aA+bB=0; \end{gathered}\]
so \(B\) would coincide with \(A\) or \(A'\), contrary to the hypothesis that \(A\), \(B\), \(C\) do not lie on a great circle.

VIII) Similarly, suppose we come to an equation between still more points,
\[aA+bB+cC+\ldots=0,\]
all but one of which, say \(A\), lie on a great circle. Then we can show that the coefficient \(a\) of this one point must be \(=0\), and hence that we must also have
\[bB+cC+\ldots=0.\]

\SecKey{1-s12}§ 12. Suppose that the surface of the sphere is infinitely large and that the part of it in which the points under consideration lie is finite in itself and thus infinitely small compared with the whole surface. We can then take this part as plane and the arcs of great circles within it as straight lines, and replace the sines of such arcs by the arcs themselves, or rather by the straight lines that now take their place. So the equation
\[aA+bB=pP\]
\NFolio{MB2}{17}now expresses that \(P\) lies on a straight line with \(A\) and \(B\), that the ratios are
\[a:b:p=PB:AP:AB,\]
and consequently that
\[p=a+b.\]
In other words, \(P\) is the center of gravity of \(A\) and \(B\) with weights \(a\) and \(b\). Similarly, the equation
\[aA+bB+cC=qQ, \text{ or } (a+b)P+cC=qQ\]
now expresses that \(Q\) is the center of gravity of \(P\) and \(C\) with weights \(a+b\) and \(c\), and hence the center of gravity of \(A\), \(B\), \(C\) with weights \(a\), \(b\), \(c\). We also have
\[q=a+b+c.\]
The same applies to systems of still more points in a plane.

Readers familiar with my ``barycentrischen Calcul'' will remember that I expressed the relation of a point, as center of gravity, to two or more other points by equations of exactly the same form. Insofar as the barycentric calculus is restricted to points in a plane, we can therefore regard the present algorithm as an extension of it in just the same way as spherical geometry is an extension of plane geometry.

But the converse is also possible. The main propositions on which the spherical calculus rests can be derived from the principles of the theory of the center of gravity. I think it all the less superfluous to show this because it will yield some consequences of no little importance for the spherical calculus itself.

\SecKey{1-s13}§ 13. Let \(S\) be the center of gravity of the weights \(a\), \(b\), \(c\), \(\ldots\) placed at the points \(A\), \(B\), \(C\), \(\ldots\) of a sphere. Some of these weights may be negative, that is, they may press upward instead of downward. This center of gravity will in general lie off the surface of the sphere, but we can always add a weight \(o\) at the center \(O\) so that the center of gravity of \(a\), \(b\), \(c\), \(\ldots\) and \(o\) falls on the surface. The center of gravity of a system of weights remains unchanged if we let some of them be combined at the point that is their own center of gravity. Thus the center of gravity, which we will call \(P\), of the weights \(a\), \(b\), \(c\), \(\ldots\) and \(o\) placed at \(A\), \(B\), \(C\), \(\ldots\) and \(O\) is the same as the center of gravity of a weight \(s\), equal to \(a+b+c+\ldots\), placed at \(S\), \NFolio{MB2}{18}and the weight \(o\) acting at \(O\). It is therefore the point that divides the line \(SO\) in the ratio of \(o\) to \(s\). If the center of gravity \(P\) of the weights \(a\), \(b\), \(c\), \(\ldots\) and \(o\) is to fall on the surface of the sphere, as required, we must take it to be one of the two points at which \(SO\) intersects the sphere, and choose the weight \(o\) so that
\[o:s=SP:PO.\]

Now drop the perpendiculars \(AA_1\), \(BB_1\), \(CC_1\), \(\ldots\) and \(OO_1\), \(PP_1\) from \(A\), \(B\), \(C\), \(\ldots\) and \(O\), \(P\) to an arbitrarily positioned plane. By the principal property of the center of gravity we have
\[a\cdot AA_1+b\cdot BB_1+c\cdot CC_1+\ldots+o\cdot OO_1=(s+o)PP_1\]
in which \(OO_1=0\), and hence the term \(o\cdot OO_1\) drops out, if we take the plane through the center \(O\) of the sphere itself. With that choice, if a perpendicular erected to the plane at \(O\) meets the sphere at \(V\), then \(AA_1\), \(BB_1\), \(CC_1\), \(\ldots\) and \(PP_1\) equal the cosines of the arcs \(VA\), \(VB\), \(VC\), \(\ldots\) and \(VP\) multiplied by the radius of the sphere. This gives
\[a\cos VA+b\cos VB+c\cos VC+\ldots=(s+o)\cos VP\]
and the porism in \Go{en-1-s5}{§ 5} is proved, since the position of \(V\) on the sphere is just as arbitrary as that of the plane on which \(V\) depends.

\SecKey{1-s14}§ 14. \Sp{Additions and Consequences}. \emph{a}) The spherical equation
\[aA+bB+cC+\ldots=pP\]
where \(p\) is now written for the earlier \(s+o\) or \(a+b+c+\ldots+o\), thus has the following meaning in statics. The weights \(a\), \(b\), \(c\), \(\ldots\) placed at the points \(A\), \(B\), \(C\), \(\ldots\) on the sphere, together with the weight \(o\), equal to \(p-a-b-c-\ldots\), placed at the center \(O\) of the sphere, have the point \(P\) on the surface as their center of gravity. Equivalently, the center of gravity of the weights \(a\), \(b\), \(c\), \(\ldots\) at \(A\), \(B\), \(C\), \(\ldots\) is the same as that of the two weights
\[a+b+c+\ldots-p \text{ and } p\]
at \(O\) and \(P\).

We can picture this by imagining the sphere, loaded at \(A\), \(B\), \(C\), \(\ldots\) with the weights \(a\), \(b\), \(c\), \(\ldots\), set on a horizontal table. For then, if the sphere itself is entirely without mass, or, which amounts here to the same thing, if the center of gravity of its original mass is its center, it will be in equilibrium only if \NFolio{MB2}{19}it touches the table at \(P\) or at the antipode of \(P\). One of these equilibria will be stable, the other will not. If
\[aA+bB+cC+\ldots=0\]
the center of gravity of the weights \(a\), \(b\), \(c\), \(\ldots\) falls at the center of the sphere, and the sphere set on the table stays at rest in any position.

\emph{b}) The fact that \(P\) is the center of gravity of the weights \(a\), \(b\), \(\ldots\) and \(p-a-b-\ldots\) at \(A\), \(B\), \(\ldots\) and \(O\) is expressed in the barycentric calculus by
\[aA+bB+\ldots+(p-a-b-\ldots)O=pP\]
or
\[aA+bB+\ldots=pP+(a+b+\ldots-p)O.\]

The spherical equation, which says the same thing, differs from this only in that it lacks the term with the center \(O\). So to turn a spherical equation back into a barycentric one, we have only to add the center of the sphere on one side or the other of the equals sign, with a coefficient chosen to make the sums of the coefficients on both sides equal.

\emph{c}) If the spherical equation
\[aA+bB=pP\]
holds, so that \(P\) is the center of gravity of the weights \(a\), \(b\) and \(p-a-b\) at \(A\), \(B\) and \(O\), then, by the theory of the center of gravity, \(P\) lies in a plane with \(A\), \(B\) and \(O\), and \(a\) and \(b\) are in the ratio of the triangles \(PBO\) and \(POA\) (Baryc. Calc. \GoV{I}{en-1.1-s23}{§ 23}). This also agrees, as it should, with what we found above (\Go{en-1-s11}{§ 11}, VII), namely that \(P\) lies with \(A\) and \(B\) on a great circle and that the ratio is
\[a:b=\sin BP:\sin PA.\]
For if we set the radius of the sphere equal to \(1\), we have for the triangles (\Go{en-fig-MB2_019.2}{Fig. 2})
\[PBO=\frac{1}{2}\sin BP\]
and
\[POA=\frac{1}{2}\sin PA.\]

\Figs{\OneFig{MB2_019.2}{2}}
\emph{d}) If we have the spherical equation
\[aA+bB+cC=pP\]
then \(P\) is the center of gravity of \(A\), \(B\), \(C\) and \(O\) with weights \NFolio{MB2}{20}\(a\), \(b\), \(c\) and \(p-a-b-c\), so that the ratios are (Baryc. Calc. \GoV{I}{en-1.1-s25}{§ 25})
\[a:b:c \text{ as the pyramids } OPBC:OPCA:OPAB.\]

Now in the pyramid \(OPBC\), if we take \(P\) as its vertex and set the radius of the sphere equal to \(1\) as before, the base is \(OBC=\frac{1}{2}\sin BC\) and the height is the sine of the spherical perpendicular dropped from \(P\) to \(BC\), which we will call \(\varphi\). Thus
\[OPBC=\frac{1}{6}\sin BC\sin\varphi.\]
The same applies to the other two pyramids, so the theory of the center of gravity has brought us to the following proposition of interest for our algorithm.

If
\[aA+bB+cC=pP\]
then the ratios are
\[a:b:c=\sin BC\sin\varphi:\sin CA\sin\chi:\sin AB\sin\psi\]
where \(\varphi\), \(\chi\), \(\psi\) denote the spherical perpendiculars dropped from \(P\) onto \(BC\), \(CA\), \(AB\).

\emph{e}) From the proposition of spherical trigonometry that in every spherical triangle the sines of the angles are proportional to the sines of the opposite sides, it follows at once that the product of the sines of two sides and the sine of the angle they enclose has the same magnitude whichever of the three pairs of sides we choose, and that this product equals the product of the sine of any side and the sine of the spherical perpendicular dropped onto it from the opposite vertex. So if in the spherical triangle \(ABC\) we write the product, with due attention to the order of the letters, as
\[\sin AB\sin CA\sin AB^{\wedge}CA=[ABC]\]
and thus also
\[\sin BC\sin AB\sin BC^{\wedge}AB=[BCA]\]
etc., we have
\[[ABC]=[BCA]=[CAB]\]
but also
\[=-[CBA]=-[ACB]=-[BAC].\]

With this notation the previous proportion can be expressed as
\[a:b:c=[PBC]:[PCA]:[PAB].\]

\NFolio{MB2}{21}\emph{f}) There is also no difficulty in proving this proportion directly by means of the spherical calculus. For this purpose put
\[aA+bB=hH\]
Then, by the equation for \(P\),
\[hH+cC=pP\]
so \(H\) is a point lying on both great circles \(AB\) and \(CP\), hence their intersection (\Go{en-fig-MB2_021.3}{Fig. 3}), and (\Go{en-1-s14}{§ 14}, \emph{c}) the ratio is
\[a:b=\sin HB:\sin AH.\]

\Figs{\OneFig{MB2_021.3}{3}}
But from the properties observed just now of the functions \([ABC]\) of the triangle \(ABC\), it follows that if two spherical triangles have equal heights, the functions of these triangles are in the ratio of the sines of their bases. Accordingly
\[[PHB]:[PAH]=\sin HB:\sin AH=a:b\]
and for the same reason
\[[PHB]:[CPB]=\sin PH:\sin CP=[PAH]:[CAP]\]
hence
\[a:b=[CPB]:[CAP]=[PBC]:[PCA]\]
and likewise we can prove that
\[b:c=[PCA]:[PAB].\]

\emph{g}) In place of the equation for \(P\) we can also write
\[aA-pP+bB=-cC\]
and infer from it as before
\[a:-p=[CPB]:[CBA]=[PBC]:-[ABC]\]
so that in full we have
\[a:b:c:p=[PBC]:[PCA]:[PAB]:[ABC].\]

Thus the functions \([PBC]\), etc., of the four triangles formed by the points \(A\), \(B\), \(C\), \(P\) appear here in just the same way as the sines of the three arcs bounded by the points \(A\), \(B\), \(P\) of a great circle do in the corresponding formula for those three points. If \(A\), \(B\), \(C\), \(P\) lie in a plane, the ratios between \([PBC]\), \([PCA]\), etc., become the ratios between the areas of the triangles \(PBC\), \(PCA\), etc. (Baryc. Calc. \GoV{I}{en-1.1-s24}{§ 24}, \emph{c}).

\NFolio{MB2}{22}\emph{h}) Since
\[[PBC]=\sin PB\sin CP\sin PB^{\wedge}CP,\quad [PCA]=\text{etc.,}\]
we can give the ratios between the coefficients in the following symmetric form.
\[a:b:c=\frac{\sin BPC}{\sin AP}:\frac{\sin CPA}{\sin BP}:\frac{\sin APB}{\sin CP}.\]

\ShortRule
\Head{\HeadMark{1-h83}{Applying the Spherical Algorithm to Derive the Four Fundamental Formulas of Spherical Trigonometry}Applying the Spherical Algorithm to Derive the Four Fundamental Formulas of Spherical Trigonometry}
\SecKey{1-s15}§ 15. In spherical trigonometry we have to consider angles as well as the arcs we have considered so far. The simplest and most convenient way to express the measure of an angle here is as the spherical distance between the poles of the two great circles that form it. As for the concept and properties of the poles, it will more than suffice, in deriving these too from the principles of \Go{en-1-s11}{§ 11}, to point out that the whole theory of poles can be based on the following proposition. If two points \(A\) and \(B\) are neither identical nor antipodal and a further point \(N\) is a quadrant away from each, then \(N\) is a quadrant away from every third point \(C\) that lies on a great circle with \(A\) and \(B\). This proposition follows directly from \Go{en-1-s11}{§ 11}, I). For by that rule we can put
\[C=aA+bB.\]
Letting \(V\) coincide with \(N\) in this equation (\Go{en-1-s11}{§ 11}, IV), we get
\[\cos NC=a\cos NA+b\cos NB.\]
But by hypothesis
\[\cos NA=0 \text{ and } \cos NB=0\]
and hence also
\[\cos NC=0\]
hence, etc. I need hardly add that \(N\) is called the pole of the great circle \(ABC\).

\SecKey{1-s16}\NFolio{MB2}{23}§ 16. Take three points \(A\), \(B\), \(C\) (\Go{en-fig-MB2_023.4}{Fig. 4}) on the sphere that do not lie on a great circle, and join them in pairs by great circles. Let \(\alpha\) be the great circle through \(B\) and \(C\), \(\beta\) the one through \(C\) and \(A\), and \(\gamma\) the one through \(A\) and \(B\). Choose the positive directions of these three great circles arbitrarily, and then lay off on \(\alpha\) the arc \(BK=90^{\circ}\) and on \(\gamma\) the arc \(BL=90^{\circ}\). Draw a great circle through \(K\) and \(L\), choose its positive direction arbitrarily, and in that direction lay off the arcs \(KA_1=LC_1=90^{\circ}\). Then \(A_1\) and \(C_1\) are poles of \(\alpha\) and \(\gamma\), and the two poles have \emph{the same name}. Of the two poles of a great circle, let us call the one to the right (left) of someone walking along the great circle in its positive direction on the outer surface of the sphere the right (left) pole. Now the completed construction shows at a glance that according as \(A_1\) is the right or left pole of \(\alpha\), \(C_1\) is also the right or left pole of \(\gamma\). In short, the poles \(A_1\) and \(C_1\) of \(\alpha\) and \(\gamma\) have the same name.

\Figs{\OneFig{MB2_023.4}{4}}
In the same way, lay off the arc \(CM=90^{\circ}\) on \(\alpha\) and the arc \(CN=90^{\circ}\) on \(\beta\), and join \(M\) and \(N\) by a great circle. This circle will contain the poles of \(\alpha\), one of which is \(A_1\), and those of \(\beta\). Choose the positive direction of this great circle so that \(MA_1=90^{\circ}\) and not \(=270^{\circ}\), and then lay off \(NB_1=90^{\circ}\) on it. Then, as before, the poles \(A_1\) and \(B_1\) of \(\alpha\) and \(\beta\) have the same name, and consequently the poles \(A_1\), \(B_1\), \(C_1\) of \(\alpha\), \(\beta\), \(\gamma\) all have the same name.

It follows that \(A\), \(B\), \(C\) are in turn the poles of the great circles drawn through \(B_1\) and \(C_1\), through \(C_1\) and \(A_1\), and through \(A_1\) and \(B_1\), which we will call \(\alpha_1\), \(\beta_1\), \(\gamma_1\). Furthermore, \NFolio{MB2}{24}the positive directions of \(\beta_1\) and \(\gamma_1\) fixed above depend on each other in such a way that \(KA_1=MA_1=90^{\circ}\), while in the circle through \(K\) and \(M\) we have \(BK=CM=90^{\circ}\). As before, it is therefore clear that the poles \(B\) and \(C\) of \(\beta_1\) and \(\gamma_1\) have the same name. Thus, once we have made an arbitrary choice of the positive direction of \(\beta_1\), our earlier choice of the positive direction of \(\gamma_1\) can also be expressed by saying that the poles \(B\) and \(C\) of \(\beta_1\) and \(\gamma_1\) are to have the same name.

Finally, let us choose the positive direction of the great circle \(\alpha_1\) so that \(A\), as one of its two poles, receives the same name as \(B\) has with respect to \(\beta_1\) and \(C\) with respect to \(\gamma_1\). Thus, given a system of three points \(A\), \(B\), \(C\) and the three great circles \(\alpha\), \(\beta\), \(\gamma\) they determine, we have found a system of three other points \(A_1\), \(B_1\), \(C_1\) and the great circles \(\alpha_1\), \(\beta_1\), \(\gamma_1\) they determine. We have fixed the positive directions of all six circles (arbitrarily for \(\alpha\), \(\beta\), \(\gamma\) and \(\beta_1\)) so that the three points of either system are poles of the three circles in the other and have the same name.

\SecKey{1-s17}§ 17. Let us now work out the metric relations between the six arcs \(BC\), \(CA\), \(AB\), \(B_1C_1\), \(C_1A_1\), \(A_1B_1\). Call these arcs, in order, \(a\), \(b\), \(c\), \(a_1\), \(b_1\), \(c_1\). Since
\[BL=CN=KA_1=MA_1=90^{\circ}\]
and the points \(A\), \(A\), \(L\), \(N\) lie on these four arcs (or on their extensions), respectively, we have (\Go{en-1-s11}{§ 11}, I)
\[\begin{aligned} A&=\cos BA\cdot B+\sin BA\cdot L,\quad & L&=\cos KL\cdot K+\sin KL\cdot A_1, \\ A&=\cos CA\cdot C+\sin CA\cdot N,\quad & N&=\cos MN\cdot M+\sin MN\cdot A_1; \end{aligned}\]
or, since \(BA=360^{\circ}-AB=360^{\circ}-c\), \(CA=b\), \(KL=A_1C_1=360^{\circ}-b_1\), \(MN=A_1B_1=c_1\),
\[\begin{aligned} A&=\cos c\cdot B-\sin c\cdot L,\quad & L&=\cos b_1\cdot K-\sin b_1\cdot A_1, \\ A&=\cos b\cdot C+\sin b\cdot N,\quad & N&=\cos c_1\cdot M+\sin c_1\cdot A_1. \end{aligned}\]

From the two equations on the left we get
\[\cos c\cdot B-\cos b\cdot C=\sin c\cdot L+\sin b\cdot N\]
and substituting for \(L\) and \(N\) their values from the two equations on the right, we get
\[\begin{aligned} \cos c\cdot B-\cos b\cdot C&=\sin c\cos b_1\cdot K+\sin b\cos c_1\cdot M \\ &+(\sin b\sin c_1-\sin c\sin b_1)A_1. \end{aligned}\]

The relations we are looking for follow from this equation with the greatest of ease. Of the five points between which it holds, the first four, \(B\), \(C\), \(K\), \(M\), lie on a \NFolio{MB2}{25}great circle, and the fifth, \(A_1\), does not lie on that circle. So the coefficient of the fifth must be zero (\Go{en-1-s11}{§ 11}, VIII), and we have
\[\EqKey{en-eq-92-I}\sin b\sin c_1=\sin c\sin b_1 \tag{I}\]
and
\[\cos c\cdot B-\cos b\cdot C=\sin c\cos b_1\cdot K+\sin b\cos c_1\cdot M.\]

Substituting first \(B\) and then \(K\) for \(V\) in this equation, we get, since \(BK=90^{\circ}\),
\[\begin{aligned} \cos c-\cos b\cos BC&=\sin b\cos c_1\cos\,BM, \\ -\cos b\cos KC&=\sin c\cos b_1+\sin b\cos c_1\cos KM, \end{aligned}\]
or, because
\[\begin{gathered} BC=a,\quad BM=BC+CM=a+90^{\circ}, \\ CK=BK-BC=90^{\circ}-a,\quad KM=BC=a \end{gathered},\]
\[\EqKey{en-eq-93-II}\cos c-\cos a\cos b=-\sin a\sin b\cos c_1 \tag{II}\]
\[\EqKey{en-eq-93-IIIS}-\cos b\sin a=\sin c\cos b_1+\sin b\cos c_1\cos a \tag{III*}\]
and if in \Go{en-eq-93-IIIS}{(III*)} we substitute for \(\sin c\) its value from \Go{en-eq-92-I}{(I)}, we get
\[\EqKey{en-eq-93-III}-\sin a\operatorname{cotg} b=\sin c_1\operatorname{cotg} b_1+\cos c_1\cos a. \tag{III}\]

Finally, of the two systems \(A\), \(B\), \(C\) and \(A_1\), \(B_1\), \(C_1\), the second stands in the same relation to the first as the first to the second. So we must be allowed to interchange the arcs \(a\), \(b\), \(c\) with \(a_1\), \(b_1\), \(c_1\) in equations \Go{en-eq-92-I}{(I)}, \Go{en-eq-93-II}{(II)}, \Go{en-eq-93-III}{(III)}. Equation \Go{en-eq-92-I}{(I)} is unchanged by this interchange, and \Go{en-eq-93-II}{(II)} becomes
\[\EqKey{en-eq-94-IV}\cos c_1-\cos a_1\cos b_1=-\sin a_1\sin b_1\cos c \tag{IV}\]
while the equation into which \Go{en-eq-93-III}{(III)} turns can also be found by interchanging \(a\) and \(c\) and also \(a_1\) and \(c_1\) in \Go{en-eq-93-III}{(III)}, and is therefore nothing essentially new.

\SecKey{1-s18}§ 18. Let two great circles \(\alpha\) and \(\beta\) have \(A_1\) and \(B_1\) as poles of the same name. If the first circle \(\alpha\) is rotated about its two intersections with the other, \(\beta\), that is, about \(C\) and the antipode of \(C\), until it coincides with \(\beta\), their positive directions coinciding as well, then \(A_1\) moves along the great circle \(\gamma_1\) drawn through its initial position and \(B_1\). At the end of the rotation it coincides with \(B_1\) and thus traces an arc that measures the angle through which \(\alpha\) has turned. Both motions, \NFolio{MB2}{26}the rotation of \(\alpha\) about \(C\) and the advance of \(A_1\) along \(\gamma_1\), appear to someone standing at \(C\) on the sphere to be directed toward the same side. But we can see directly that, according as \(C\) is the right or left pole of \(\gamma_1\), a point moving along \(\gamma_1\) in the positive direction of \(\gamma_1\) seems to someone standing at \(C\) to be moving to the right or to the left. Suppose, then, that \(C\) is the left pole of \(\gamma_1\). If in the rotation of \(\alpha\) the point \(A_1\) is to move in the positive direction of \(\gamma_1\), \(\alpha\) must be rotated to the left about \(C\), and the arc \(A_1B_1\), equal to \(c_1\), traced by \(A_1\) is then equal to the angle \(\alpha\beta\) reckoned to the left from \(C\). It is also equal to the angle \(\alpha\beta\) reckoned to the right from \(C'\), since \(C'\), as the antipode of \(C\), is the right pole of \(\gamma_1\).

But if \(C\) is the left pole of \(\gamma_1\), then since the poles \(A\), \(B\), \(C\) have the same name, \(A\) and \(B\) are also the left poles of \(\alpha_1\) and \(\beta_1\). By the same reasoning, \(a_1\) and \(b_1\) are therefore equal to the angles \(\beta\gamma\) and \(\gamma\alpha\) reckoned to the left from \(A\) and \(B\), respectively. The same applies if \(C\) is the right pole of \(\gamma_1\). But once we take the positive directions of \(\alpha\), \(\beta\), \(\gamma\) as given, whether \(C\) is the left or right pole of \(\gamma_1\) depends, by the construction above, on the arbitrarily chosen positive direction of the great circle \(\beta_1\), and so is itself arbitrary.

We can therefore also interpret equations \Go{en-eq-92-I}{(I)}, \Go{en-eq-93-II}{(II)}, \Go{en-eq-93-III}{(III)}, and \Go{en-eq-94-IV}{(IV)} from the previous section as saying that \(a_1\), \(b_1\), \(c_1\) represent the angles \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\) reckoned from \(A\), \(B\), \(C\) respectively toward the same side, whichever side that is, and leave the system \(A_1B_1C_1\) out of account altogether.

\SecKey{1-s19}§ 19. \Sp{Additions}. \emph{a}) All that can matter is that all three angles are reckoned toward the same side, whichever side that is. As they should, the four equations \Go{en-eq-92-I}{(I)}, .. \Go{en-eq-94-IV}{(IV)} show this too, since they remain unchanged if we put \(-a_1\), \(-b_1\), \(-c_1\) in place of \(a_1\), \(b_1\), \(c_1\) and so reckon all three angles toward the side opposite to the one chosen before.

\emph{b}) Equation \Go{en-eq-93-II}{(II)}, which contains only one angle \(c_1\), therefore contains a function of that angle that itself remains unchanged if we replace \(c_1\) by \(-c_1\), namely the even function called the cosine.

\emph{c}) Just as we get \Go{en-eq-93-II}{(II)}, so too, if we replace \(a\), \(b\), \(c\), \(a_1\) \(\ldots\) by \(b\), \(c\), \(a\), \(b_1\) \(\ldots\), we get \NFolio{MB2}{27}\[\EqKey{en-eq-100-IIS}\cos a-\cos b\cos c=-\sin b\sin c\cos a_1 \tag{II*}\]
\[\EqKey{en-eq-100-IISS}\cos b-\cos c\cos a=-\sin c\sin a\cos b_1. \tag{II**}\]

If from \Go{en-eq-93-II}{(II)}, \Go{en-eq-100-IIS}{(II*)}, and \Go{en-eq-100-IISS}{(II**)} we eliminate \(a\) and \(a_1\) the first time, \(c\) and \(a_1\) the second time, and \(a\) and \(b\) the third time, we get three equations involving the same quantities as \Go{en-eq-92-I}{(I)}, \Go{en-eq-93-III}{(III)}, and \Go{en-eq-94-IV}{(IV)}, respectively, though they will still not be identical with these. For \Go{en-eq-92-I}{(I)}, \Go{en-eq-93-III}{(III)}, and \Go{en-eq-94-IV}{(IV)} hold only under the assumption that the angles occurring together in each are reckoned toward the same side, whereas in equations \Go{en-eq-93-II}{(II)}, \Go{en-eq-100-IIS}{(II*)}, and \Go{en-eq-100-IISS}{(II**)}, and hence in those derived from them, each angle can be reckoned toward whichever side we choose for it. So the equations to be derived will be the same as those found by squaring to eliminate the odd functions of the angles that occur in \Go{en-eq-92-I}{(I)}, \Go{en-eq-93-III}{(III)}, and \Go{en-eq-94-IV}{(IV)}. Thus, for example, eliminating \(a\) from \Go{en-eq-93-II}{(II)} and \Go{en-eq-100-IISS}{(II**)} does not give \Go{en-eq-92-I}{(I)} directly. It gives the equation
\[\sin b^{2}\sin c_1^{2}=\sin c^{2}\sin b_1^{2}.\]

\SecKey{1-s20}§ 20. The four equations \Go{en-eq-92-I}{(I)}, .. \Go{en-eq-94-IV}{(IV)} solve the following problem in full generality. Three points \(A\), \(B\), \(C\) on the sphere that do not lie on a great circle have been joined by three great circles \(\alpha\), \(\beta\), \(\gamma\), and the positive directions of these circles have been fixed. Consider the three arcs \(BC\), \(CA\), \(AB\) (\(=a\), \(b\), \(c\)) reckoned in these directions and the three angles \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\) (\(=a_1\), \(b_1\), \(c_1\)) reckoned from \(A\), \(B\), \(C\) toward the same side. Given any three of these six elements, find the other three. Without restricting the generality of this problem, let us finally state it in the form usual in spherical trigonometry.

Follow each of the three great circles in its positive direction, along \(\gamma\) from \(A\) to \(B\), then along \(\alpha\) from \(B\) to \(C\), and finally along \(\beta\) from \(C\) back to \(A\). The figure whose perimeter is the path so traced is called a spherical triangle, and \(A\), \(B\), \(C\) are its three vertices. Distinguish the right and left sides of each of the three arcs \(AB\), \(BC\), \(CA\) traversed, but from now on call them the outer and inner sides (or the other way around). At each vertex the elements of two arcs meet, for example at \(C\) the last element of \(BC\) and the first of \(CA\), and there form two angles which together make \(360^{\circ}\). In one of these two angles the \NFolio{MB2}{28}outer sides of the two elements face each other, and in the other the inner sides do. Let us then call the former the exterior angle of the vertex, and the latter the interior angle.

Now suppose we reckon the angles expressed above by \(\beta\gamma\), \(\gamma\alpha\), \(\alpha\beta\) or \(a_1\), \(b_1\), \(c_1\) to the left, say, from \(A\), \(B\), \(C\), take the left side of each of the three arcs as the inner side, and denote the interior angles at the vertices \(A\), \(B\), \(C\) simply by \(A\), \(B\), \(C\). Then for each of the three sums we have, as we can easily see,
\[a_1+A,\quad b_1+B,\quad c_1+C \text{ either } =180^{\circ} \text{ or } =180^{\circ}+360^{\circ}\]
and consequently, if we introduce the angles \(A\), \(B\), \(C\) in place of \(a_1\), \(b_1\), \(c_1\) in equations \Go{en-eq-92-I}{(I)}, .. \Go{en-eq-94-IV}{(IV)}, we get
\[\EqKey{en-eq-104-I}\sin b\sin C=\sin c\sin B \tag{I}\]
\[\cos c-\cos a\cos b=\sin a\sin b\cos C \tag{II}\]
\[\sin a\operatorname{cotg} b=\sin C\operatorname{cotg} B+\cos a\cos C \tag{III}\]
\[\cos C+\cos A\cos B=\sin A\sin B\cos c. \tag{IV}\]

Here \(a\), \(b\), \(c\) thus denote the three arcs making up the perimeter of the spherical triangle, and \(A\), \(B\), \(C\) denote its three interior (exterior) angles, that is, the angles formed at the vertices by the inner (outer) sides of the arcs. Note also that we are free to choose which side of one of the three arcs is outer and which is inner. Once we make that choice, the outer and inner sides of each of the other two arcs are determined as well.

The last four equations are the four well-known fundamental formulas of spherical trigonometry, proved here in full generality and hence also for the case where the arcs and angles take values between \(180^{\circ}\) and \(360^{\circ}\).

\Sp{Addition}. Call two of the six elements of the triangle of the same kind if they are both \(<180^{\circ}\) or both \(>180^{\circ}\), and of different kinds if one is \(<180^{\circ}\) and the other \(>180^{\circ}\). Then from \Go{en-eq-104-I}{(I)} we can further conclude that, according as an arc and its opposite angle are of the same kind or of different kinds, each of the other two arcs and its opposite angle are also of the same kind or of different kinds.

\NFolio{MB2}{29}\Head{\HeadMark{1-h108}{On Special Points of Spherical Triangles}On Special Points of Spherical Triangles}
\SecKey{1-s21}§ 21. To determine these points, let us first try to find the poles \(A_1\), \(B_1\), \(C_1\) of the arcs bounding the triangle \(ABC\), expressed in terms of \(A\), \(B\), \(C\). Put
\[A_1=lA+mB+nC. \tag{\emph{a}}\]
If in this equation (\Go{en-1-s11}{§ 11}, IV) we let \(V\) coincide in turn with \(A_1\), \(B_1\), \(C_1\), we get, since \(A_1B\), \(A_1C\), \(B_1A\), etc., are quadrants,
\[\left\{\begin{aligned} 1&=l\cos A_1A, \\ \cos B_1A_1&=m\cos B_1B, \\ \cos C_1A_1&=n\cos C_1C. \end{aligned}\right. \tag{\emph{b}}\]

But from the equation
\[A=\cos c\cdot B-\sin c\cdot L\]
in \Go{en-1-s17}{§ 17}, substituting \(A_1\) for \(V\), we get
\[\cos A_1A=-\sin c\cos A_1L=\sin c\sin b_1\]
because
\[LA_1=90^{\circ}-A_1C_1=90^{\circ}+b_1\]
and if we put
\[\sin a_1\sin b_1\sin c_1\frac{\sin c}{\sin c_1}=k\]
and note that
\[\frac{\sin a}{\sin a_1}=\frac{\sin b}{\sin b_1}=\frac{\sin c}{\sin c_1}\]
and hence that \(k\) is a symmetric function of \(a_1\), \(b_1\), \(c_1\) (identical with \([A_1B_1C_1]\) in \Go{en-1-s14}{§ 14}, \emph{e}), we get
\[\cos A_1A=\frac{k}{\sin a_1}\]
and likewise
\[\cos B_1B=\frac{k}{\sin b_1},\quad \cos C_1C=\frac{k}{\sin c_1}.\]

Thus equations (\emph{b}) become
\[\sin a_1=kl,\quad \sin b_1\cos c_1=km,\quad \sin c_1\cos b_1=kn\]
and with them equation (\emph{a}) becomes
\[kA_1=\sin a_1\cdot A+\sin b_1\cos c_1\cdot B+\sin c_1\cos b_1\cdot C.\]
Here \(A_1\) is the left (right) pole of \(BC\) if the arcs \(b_1\), \(c_1\) or the angles \(\gamma\alpha\), \(\alpha\beta\) they measure are reckoned from \(B\), \(C\) to \NFolio{MB2}{30}the left (right). If we further introduce the angles \(A\) \(=180^{\circ}-a_1\), \(B\) \(=180^{\circ}-b_1\), and \(C\) \(=180^{\circ}-c_1\) (\Go{en-1-s20}{§ 20}) in place of \(a_1\), \(b_1\), and \(c_1\), we get
\[kA_1=\sin A\cdot A-\sin B\cos C\cdot B-\sin C\cos B\cdot C\]
and likewise, by changing the letters accordingly,
\[\begin{aligned} kB_1&=\sin B\cdot B-\sin C\cos A\cdot C-\sin A\cos C\cdot A, \\ kC_1&=\sin C\cdot C-\sin A\cos B\cdot A-\sin B\cos A\cdot B. \end{aligned}\]

These, then, are the expressions we were looking for, specifically for the poles on the inner (outer) sides of the arcs \(BC\), \(CA\), \(AB\) when \(A\), \(B\), \(C\) are the interior (exterior) angles of the triangle.

\SecKey{1-s22}§ 22. \Sp{Consequences}. \emph{a}) From the expression for \(A_1\) it follows that
\[\frac{k}{\cos B\cos C}A_1=\frac{\sin A}{\cos B\cos C}A-\operatorname{tang} B\cdot B-\operatorname{tang} C\cdot C\]
and hence, if we put
\[\operatorname{tang} A\cdot A+\operatorname{tang} B\cdot B+\operatorname{tang} C\cdot C=pP\]
we have
\[\frac{k}{\cos B\cos C}A_1=\sin A\left(\frac{1}{\cos B\cos C}+\frac{1}{\cos A}\right)A-pP.\]

Thus \(P\) lies on a great circle with \(A\) and \(A_1\). But the expression for \(P\) is symmetric in \(A\), \(B\), \(C\), so \(P\) lies on \(BB_1\) and \(CC_1\) as well as on \(AA_1\). \emph{The three great circles \(AA_1\), \(BB_1\), \(CC_1\), or equivalently the three spherical perpendiculars dropped from the vertices \(A\), \(B\), \(C\) onto the opposite arcs \(BC\), \(CA\), \(AB\), therefore intersect at a point}
\[P\equiv\operatorname{tang} A\cdot A+\operatorname{tang} B\cdot B+\operatorname{tang} C\cdot C.\]

\emph{b}) Adding the expressions for \(A_1\) and \(B_1\) (\Go{en-1-s21}{§ 21}) gives
\[\begin{aligned} k(A_1+B_1)&=(1-\cos C)(\sin A\cdot A+\sin B\cdot B) \\ &-\sin C(\cos A+\cos B)C. \end{aligned}\]

So if we put
\[\sin A\cdot A+\sin B\cdot B+\sin C\cdot C=qQ\]
we get
\[k(A_1+B_1)=\sin C(-1-\cos A-\cos B+\cos C)C+(1-\cos C)qQ.\]

Now \(A_1+B_1\) is proportional to the midpoint of \(A_1B_1\) (\Go{en-1-s11}{§ 11}, I), which we will call \(C_2\). Thus \(Q\) lies on a great circle with \(C\) and \(C_2\). But because of the symmetric form of the expression for \(Q\), the same point must also lie on the great circle through \(A\) and the midpoint \(A_2\) \NFolio{MB2}{31}of \(B_1C_1\), as well as on the great circle through \(B\) and the midpoint \(B_2\) of \(C_1A_1\). That is, the three great circles drawn through \(A\), \(B\), \(C\) and the midpoints of \(B_1C_1\), \(C_1A_1\), \(A_1B_1\) intersect at a point
\[Q\equiv\sin A\cdot A+\sin B\cdot B+\sin C\cdot C.\]

\emph{c}) Because \(ABC\) and \(A_1B_1C_1\) are reciprocal, the three great circles drawn through \(A_1\), \(B_1\), \(C_1\) and the midpoints of \(BC\), \(CA\), \(AB\) must also intersect at a point
\[Q_1\equiv\sin A_1\cdot A_1+\sin B_1\cdot B_1+\sin C_1\cdot C_1.\]
Since
\[\sin A_1:\sin B_1:\sin C_1=\sin a_1:\sin b_1:\sin c_1=\sin A:\sin B:\sin C\]
we can also write
\[Q_1\equiv\sin A\cdot kA_1+\sin B\cdot kB_1+\sin C\cdot kC_1\]
and substituting for \(kA_1\), \(kB_1\), \(kC_1\) their values from the previous section gives
\[Q_1\equiv\sin A(\sin A-\sin B\cos C-\sin C\cos B)A+\ldots\]
which by further calculation reduces to
\[\begin{aligned} Q_1&\equiv\sin A\sin\frac{1}{2}(B+C-A)\cdot A+\sin B\sin\frac{1}{2}(C+A-B)\cdot B \\ &+\sin C\sin\frac{1}{2}(A+B-C)\cdot C \end{aligned}.\]

\emph{d}) Since \(C_2\) is the midpoint of \(A_1B_1\), we have (\Go{en-fig-MB2_023.4}{Fig. 4})
\[NC_2=NB_1-C_2B_1=90^{\circ}-\frac{1}{2}c_1=\frac{1}{2}C\text{ (§. 20) }=\frac{1}{2}CN^{\wedge}CB.\]
On the other hand, since \(C\) is the pole of \(NC_2\), we have
\[NC_2=CN^{\wedge}CC_2\]
so \(CC_2\) bisects the angle of the triangle, and likewise \(AA_2\) and \(BB_2\) bisect the angles \(A\) and \(B\). \emph{Thus by the proposition in \(b\) the three great circles that bisect the angles of a triangle \(ABC\) meet at a point \(Q\).}

Moreover \(BC\) is intersected at right angles by every great circle drawn through \(A_1\), \(CA\) by every one drawn through \(B_1\), etc. So we can also state the proposition in \emph{c} as follows. \emph{The three great circles that bisect the arcs of a triangle \(ABC\) at right angles meet at a point \(Q_1\).}

\emph{e}) As we know, the points \(Q\) and \(Q_1\) so determined are the centers of the circles inscribed in and circumscribed about the triangle \(ABC\). In the same way, they are also the centers \NFolio{MB2}{32}of the circles circumscribed about and inscribed in the triangle \(A_1B_1C_1\). It follows as well that if two triangles are in a polar relation to one another, the circle inscribed in one and the circle circumscribed about the other are concentric.

\ShortRule
\Head{\HeadMark{1-h123}{On Spherical Lines and Their Different Orders}On Spherical Lines and Their Different Orders}
\SecKey{1-s23}§ 23. Given three points \(A\), \(B\), \(C\) of the sphere that do not lie on a great circle, we can express every other point \(P\) of the surface by assigning to the first three certain coefficients \(x\), \(y\), \(z\) whose values vary from one point \(P\) to another. As already mentioned, this proposition can be used to set up a spherical coordinate method very similar to that in the barycentric calculus. As in that calculus, let us call the fixed points \(A\), \(B\), \(C\) the \Sp{fundamental points} and the three great circles \(BC\), \(CA\), \(AB\) drawn through them in pairs the \Sp{fundamental circles}. The coordinates of \(P\) are then the two ratios of one of the three coefficients, say \(x\), to the other two, \(y\) and \(z\).

Now if the ratios \(x:y\) and \(x:z\) are given functions of a variable \(u\), so that one ratio is also a given function of the other, or, equivalently, if there is a homogeneous equation between \(x\), \(y\), \(z\), then each set of corresponding values of \(x\), \(y\), \(z\) will in general give a different point \(P\) through the expression \(xA+yB+zC\), and all these points \(P\) will form a certain curve. Let us call this curve a line of order \(m\) if the homogeneous equation between \(x\), \(y\), \(z\) is of degree \(m\) and contains only positive integral powers of \(x\), \(y\), \(z\), so that every term of the equation is of the form \(ax^{p}y^{q}z^{r}\), where \(p\), \(q\), \(r\) denote positive integers, including zero, with sum \(=m\).

\SecKey{1-s24}§ 24. The order of a curve referred to the fundamental points \(A\), \(B\), \(C\) does not change if in place of \(A\), \(B\), \(C\) we choose as fundamental points any three other points \(F\), \(G\), \(H\) that do not lie on a great circle. For if, with respect to the latter, \NFolio{MB2}{33}\[\begin{aligned} A&=fF+gG+hH, \\ B&=f'F+g'G+h'H, \\ C&=f''F+g''G+h''H, \end{aligned}\]
then
\[xA+yB+zC=tF+uG+vH\]
provided we put
\[\begin{aligned} fx+f'y+f''z&=t, \\ gx+g'y+g''z&=u, \\ hx+h'y+h''z&=v \end{aligned}.\]
From these last three equations we can express each of the three variables \(x\), \(y\), \(z\) in the form \(it+ku+lv\), where \(i\), \(k\), \(l\) are quantities that depend on the constants \(f\), \(g\), \(h\), \(f'\), \(\ldots\). But if we substitute these expressions for \(x\), \(y\), \(z\) in a homogeneous equation of degree \(m\) between \(x\), \(y\), \(z\), we get a homogeneous equation of the same degree between \(t\), \(u\), \(v\); hence, etc.

\SecKey{1-s25}§ 25. If we put \(z=0\), the general expression for points of the curve,
\[xA+yB+zC,\]
reduces to \(xA+yB\), thus to those points of the curve that lie on a great circle with \(A\) and \(B\), that is, to the intersections of the fundamental circle \(AB\) with the curve. At the same time the homogeneous equation between \(x\), \(y\), \(z\), if it is of degree \(m\), reduces to a homogeneous equation of the same degree between \(x\) and \(y\), that is, to an equation of degree \(m\) for the ratio \(y:x\). Substituting the resulting real values of this ratio into \(xA+yB\) gives the individual intersections of the fundamental circle \(AB\) with the curve, which is therefore intersected by \(AB\) in at most \(m\) points. And because the order of a curve is independent of the choice of fundamental points, so that any great circle can be taken as the fundamental circle \(AB\), we conclude that a great circle cuts a spherical line of order \(m\) in \(m\), or \(m-2\), or \(m-4\), etc., points, according as that equation of degree \(m\) has \(m\), or \(m-2\), or \(m-4\), etc., real roots.

We must bear in mind, however, that \(xA+yB+zC\) always expresses two points at once, one the antipode of the other. Thus a spherical line expressed by an equation between \(x\), \(y\), \(z\) always contains the antipode \NFolio{MB2}{34}of every point it meets. So if we count two antipodes belonging to the same pair as distinct, the number of intersections of a line of order \(m\) with a great circle is \(2m\), or \(2m-4\), or \(2m-8\), etc.

\SecKey{1-s26}§ 26. The line expressed by
\[\EqKey{en-eq-129-1}xA+yB+zC \tag{1}\]
will be a line of the first order if \(x\), \(y\), \(z\) satisfy the equation
\[\EqKey{en-eq-129-2}\frac{x}{a}+\frac{y}{b}+\frac{z}{c}=0, \tag{2}\]
where \(a\), \(b\), \(c\) denote constants. Here we can readily express the coefficients \(x\), \(y\), \(z\) as functions of a single variable and so dispense with the additional equation. Substituting in \Go{en-eq-129-1}{(1)} the value of \(z\) from \Go{en-eq-129-2}{(2)} gives
\[xA+yB-c\left(\frac{x}{a}+\frac{y}{b}\right)C\]
and dividing by \(x\), setting the variable \(\frac{y}{x}=\frac{b}{a}t\), and finally multiplying by \(a\) gives
\[\EqKey{en-eq-129-3}aA+btB-c(1+t)C \tag{3}\]
an expression sufficient in itself for a line of the first order. It takes an even simpler form if we choose two points \(F\), \(G\) with their coefficients \(f\), \(g\) to satisfy
\[\EqKey{en-eq-129-4}bB-cC=fF \tag{4}\]
and
\[\EqKey{en-eq-129-5}cC-aA=gG \tag{5}\]
for it then reduces to
\[ftF-gG\]
and so represents every point lying on a great circle with \(F\) and \(G\). In other words, it is the expression for the great circle drawn through \(F\) and \(G\). \emph{So a line of the first order is always a great circle.}

\SecKey{1-s27}§ 27. \Sp{Additions}. \emph{a}) By \Go{en-eq-129-4}{(4)} and \Go{en-eq-129-5}{(5)} the points \(F\) and \(G\) on the great circle expressed by \Go{en-eq-129-3}{(3)} are points of the fundamental circles \(BC\) and \(CA\). That is, the great circle \Go{en-eq-129-3}{(3)} \NFolio{MB2}{35}intersects these fundamental circles at the points \(bB-cC\) and \(cC-aA\). Expression \Go{en-eq-129-3}{(3)} also reduces to these same points when we set \(t\) first equal to \(\infty\) and then equal to \(0\). For \(t=-1\), expression \Go{en-eq-129-3}{(3)} reduces to \(aA-bB\), which is therefore the intersection of the great circle with the fundamental circle \(AB\). It is also clear how these three points of intersection follow from \Go{en-eq-129-1}{(1)} and \Go{en-eq-129-2}{(2)} taken together when we set, in succession, \(x\), \(y\), \(z=0\).

\emph{b}) From \Go{en-eq-129-4}{(4)} and \Go{en-eq-129-5}{(5)} we have the proportions (\Go{en-1-s11}{§ 11}, I)
\[\sin BF:\sin FC=-c:b\text{ and }\sin CG:\sin GA=-a:c\]
and similarly, if \(H\) denotes the intersection of the great circle \Go{en-eq-129-3}{(3)} with \(AB\), we have
\[\EqKey{en-eq-131-6}aA-bB=hH\text{ and }\sin AH:\sin HB=-b:a.\tag{6}\]

This gives the familiar relation when three great circles \(BC\), \(CA\), \(AB\) are cut by a fourth at \(F\), \(G\), \(H\) respectively.
\[\frac{\sin BF}{\sin FC}\cdot\frac{\sin CG}{\sin GA}\cdot\frac{\sin AH}{\sin HB}=-1.\]

\emph{c}) Since \(F\), \(G\), \(H\) lie on a great circle, there must be an equation between these three points alone. Adding equations \Go{en-eq-129-4}{(4)}, \Go{en-eq-129-5}{(5)}, \Go{en-eq-131-6}{(6)} gives it.
\[fF+gG+hH=0.\]

\SecKey{1-s28}§ 28. Let us also derive the expression for the poles of the great circle represented by \Go{en-eq-129-3}{(3)}. The simplest way is to refer the poles we are looking for to the poles \(A_1\), \(B_1\), \(C_1\) of the fundamental circles, instead of directly to \(A\), \(B\), \(C\). Indeed, let \(P\) be one of the poles of \Go{en-eq-129-3}{(3)} and put
\[P=pA_1+qB_1+rC_1.\]
If in this expression we let \(V\) coincide in turn with \(A\), \(B\), \(C\), we find
\[\begin{aligned}\cos AP&=p\cos AA_1,\\ \cos BP&=q\cos BB_1,\\ \cos CP&=r\cos CC_1.\end{aligned}\]

Now equation \Go{en-eq-129-4}{(4)}, with \(P\) substituted for \(V\), gives
\[b\cos PB-c\cos PC=f\cos PF.\]

But \(F\) is a point of the very great circle whose pole is \(P\), so
\[\cos PF=0\]
\NFolio{MB2}{36}and hence
\[\cos PB:\cos PC=c:b\]
similarly, from \Go{en-eq-129-5}{(5)} we have
\[\cos PC:\cos PA=a:c.\]

Furthermore, by \Go{en-1-s21}{§ 21},
\[\begin{aligned}\cos AA_1:\cos BB_1:\cos CC_1&=\frac{1}{\sin BC}:\frac{1}{\sin CA}:\frac{1}{\sin AB}\\ &=\frac{1}{\sin A}:\frac{1}{\sin B}:\frac{1}{\sin C}.\end{aligned}\]

It follows from all this that the ratios are
\[p:q:r=\frac{\sin A}{a}:\frac{\sin B}{b}:\frac{\sin C}{c}\]
and therefore that
\[P\equiv\frac{\sin A}{a}\cdot A_1+\frac{\sin B}{b}\cdot B_1+\frac{\sin C}{c}\cdot C_1\]
is the expression, referred to poles of the fundamental circles that all have the same name, for the poles of the great circle that cuts the fundamental circles at \(bB-cC\), \(cC-aA\), \(aA-bB\).

To express \(P\) with respect to the fundamental points \(A\), \(B\), \(C\) themselves, we would only need to substitute for \(A_1\), \(B_1\), \(C_1\) in the expression just found their values in terms of \(A\), \(B\), \(C\) from \Go{en-1-s21}{§ 21}.

In the special case where
\[BC=CA=AB=90^{\circ}\]
we also have for the angles
\[A=B=C=90^{\circ}\text{ or }=270^{\circ}\]
the points \(A_1\), \(B_1\), \(C_1\) coincide with \(A\), \(B\), \(C\) themselves or with the antipodes of \(A\), \(B\), \(C\), and consequently
\[P\equiv\frac{1}{a}A+\frac{1}{b}B+\frac{1}{c}C.\]

\SecKey{1-s29}§ 29. As for spherical lines of the second and higher orders, there is no room here to discuss them at any length. So I will content myself with adding a few things about small circles of a sphere, the simplest of the lines of the second order.

To find the equation between \(x\), \(y\), \(z\) when \(xA+\ldots\) is to express a small circle, let \(U\) denote an arbitrary point of that circle and put
\[\EqKey{en-eq-142-1}xA+yB+zC=uU.\tag{1}\]

\NFolio{MB2}{37}If in this equation we let \(V\) coincide with one of the two poles of the circle, which we will call \(P\), we get
\[x\cos PA+y\cos PB+z\cos PC=u\cos PU\]
or, if we put
\[\EqKey{en-eq-143-2}\frac{\cos PA}{\cos PU}=f,\quad\frac{\cos PB}{\cos PU}=g,\quad\frac{\cos PC}{\cos PU}=h,\tag{2}\]
\[\EqKey{en-eq-143-3}fx+gy+hz=u.\tag{3}\]

Since \(PA\), \(PB\), \(PC\) are the spherical distances of the pole from the fundamental points and \(PU\) is the spherical radius of the circle, \(f\), \(g\), \(h\) are constants that depend on the position and size of the circle.

Furthermore, by \Go{en-1-s11}{§ 11}, V, it follows from \Go{en-eq-142-1}{(1)} that
\[xx+yy+zz+2\alpha yz+2\beta zx+2\gamma xy=uu\]
where, for brevity, we have written \(\alpha\), \(\beta\), \(\gamma\) for \(\cos BC\), \(\cos CA\), \(\cos AB\). Substituting for \(u\) its value from \Go{en-eq-143-3}{(3)}, we find
\[\EqKey{en-eq-145-4}\begin{aligned}(1-ff)xx&+(1-gg)yy+(1-hh)zz\\ &+2(\alpha-gh)yz+2(\beta-hf)zx+2(\gamma-fg)xy=0,\end{aligned}\tag{4}\]
which is therefore the equation we are looking for between \(x\), \(y\), \(z\). It shows at the same time \emph{that a small circle belongs to the lines of the second order.}

\SecKey{1-s30}§ 30. If the circle meets the three fundamental points, then
\[\cos PA=\cos PB=\cos PC=\cos PU\]
and consequently by \Go{en-eq-143-2}{(2)},
\[f=g=h=1.\]
Thus \Go{en-eq-145-4}{(4)} reduces to
\[(1-\alpha)yz+(1-\beta)zx+(1-\gamma)xy=0.\]
or
\[\frac{1-\alpha}{x}+\frac{1-\beta}{y}+\frac{1-\gamma}{z}=0.\]

So if we put
\[\frac{1-\alpha}{x}=pt,\quad\frac{1-\beta}{y}=-p,\]
then
\[\frac{1-\gamma}{z}=p(1-t)\]
\NFolio{MB2}{38}and when we substitute the resulting values of \(x\), \(y\), \(z\) into \Go{en-eq-142-1}{(1)} we get
\[\frac{1-\alpha}{t}A-(1-\beta)B+\frac{1-\gamma}{1-t}C\]
or
\[\sin\frac{1}{2}BC^{2}\cdot (1-t)A-\sin\frac{1}{2}CA^{2}\cdot t(1-t)B+\sin\frac{1}{2}AB^{2}\cdot tC\]
an expression sufficient in itself for the circle to be drawn through the three fundamental points. The circle meets \(A\) at \(t=0\), \(B\) at \(t=\infty\), and \(C\) at \(t=1\).

\SecKey{1-s31}§ 31. \Sp{Additions}. \emph{a}) For
\[f=g=h=1,\]
equation \Go{en-eq-143-3}{(3)} becomes
\[x+y+z=u.\]
From this we infer, putting \(a\), \(b\), \(c\), \(d\), \(D\) for \(x\), \(y\), \(z\), \(-u\), \(U\) for the sake of symmetry, the following proposition, which is not without interest.

\emph{If}
\[aA+bB+cC+dD=0\]
\emph{and \(A\), \(B\), \(C\), \(D\) lie on a small circle, then}
\[a+b+c+d=0.\]
We also see at once how to prove the converse, that if
\[aA+..+dD=0\text{ and }a+..+d=0,\]
then \(A\), .., \(D\) lie on a circle.

\emph{b}) To give a couple of examples of how notable relations can be derived from the expression for a line, let \(S\) and \(T\) (\Go{en-fig-MB2_038.5}{Fig. 5}) be the intersections of \(AU\) with \(BC\) and of \(CU\) with \(AB\). Then (cf. \Go{en-1-s14}{§ 14}, \emph{f})
\[\begin{aligned}S&\equiv yB+zC\\ &\equiv-(1-\beta)(1-t)B+(1-\gamma)C,\\ T&\equiv xA+yB\equiv(1-\alpha)A-(1-\beta)tB,\end{aligned}\]
and hence
\[\frac{\sin SC}{\sin SB}=\frac{1-\beta}{1-\gamma}(1-t)\]
and
\[\frac{\sin TA}{\sin TB}=\frac{1-\beta}{1-\alpha}\cdot t.\]

\Figs{\OneFig{MB2_038.5}{5}}
So if a spherical quadrilateral \NFolio{MB2}{39}\(ABCU\) is inscribed in a small circle and its two pairs of opposite sides \(AU\) and \(BC\) intersect at \(S\), and \(CU\) and \(AB\) at \(T\), then
\[\frac{\sin SC}{\sin SB}\sin\frac{1}{2}AB^{2}+\frac{\sin TA}{\sin TB}\sin\frac{1}{2}BC^{2}=\sin\frac{1}{2}CA^{2}\]
for this follows from the preceding two equations by eliminating \(t\).

\emph{c}) Let \(\varphi\), \(\chi\), \(\psi\) be the spherical perpendiculars dropped from a point \(xA+yB+zC\) of the circle circumscribed about \(ABC\) onto \(BC\), \(CA\), \(AB\). Then (\Go{en-1-s14}{§ 14}, \emph{d})
\[x:y:z=\sin BC\sin\varphi:\sin CA\sin\chi:\sin AB\sin\psi\]
and substituting these ratios of \(x\), \(y\), \(z\) into the equation
\[\frac{1-\alpha}{x}+\frac{1-\beta}{y}+\frac{1-\gamma}{z}=\frac{2\sin\frac{1}{2}BC^{2}}{x}+..=0\]
of the previous section gives the remarkable relation
\[\frac{\operatorname{tang}\frac{1}{2}BC}{\sin\varphi}+\frac{\operatorname{tang}\frac{1}{2}CA}{\sin\chi}+\frac{\operatorname{tang}\frac{1}{2}AB}{\sin\psi}=0\FnM{en8}.\]\par\nobreak \FnT{en8}{\emph{Gudermann}'s Grundriss, p. 160.}

\SecKey{1-s32}§ 32. The equation for a small circle takes its simplest form if we seek to place the circle so that it touches two fundamental circles, say \(AB\) and \(BC\), at the fundamental points \(A\) and \(C\) they have in common with the third fundamental circle. For the circle merely to pass through the fundamental points \(A\) and \(C\) to begin with, we must have (\Go{en-1-s29}{§ 29})
\[PA=PC=PU\]
and hence
\[f=h=1.\]
This reduces the general equation \Go{en-eq-145-4}{(4)} to
\[\EqKey{en-eq-154-4S}(1-gg)yy+2(\alpha-g)yz+2(\beta-1)zx+2(\gamma-g)xy=0.\tag{4*}\]

If we put \(z=0\) in this equation, we get for the two intersections of the circle with \(AB\) (\Go{en-1-s25}{§ 25})
\[(1-gg)yy+2(\gamma-g)xy=0\]
hence
\[y=0\tag{\emph{a}}\]
for one intersection and
\[(1-gg)y+2(\gamma-g)x=0\tag{\emph{b}}\]
for the other. The first is the fundamental point \NFolio{MB2}{40}\(A\), since the expression \(xA+yB+zC\) reduces to \(A\) for \(z=0\) and \(y=0\). Now if the small circle is to touch the fundamental circle \(AB\) at \(A\), as required, the other intersection, for which (\emph{b}) holds, must also fall at \(A\). Consequently the value of \(y\) given by (\emph{b}), or rather the value it gives for the ratio \(y:x\), must be zero. The condition for this is
\[\gamma-g=0.\]

The same reasoning gives
\[\alpha-g=0\]
as the condition for the small circle already passing through \(C\) to touch the fundamental circle \(BC\) there. Under the conditions
\[\alpha=\gamma=g,\]
the equation \Go{en-eq-154-4S}{(4*)} of the circle reduces to
\[(1-\alpha\alpha)yy=2(1-\beta)xz.\]

Hence we can draw a circle touching the fundamental circles \(AB\) and \(BC\) at \(A\) and \(C\) only if \(\gamma=\alpha\), that is, if
\[\cos AB=\cos BC\]
and therefore
\[AB=BC,\text{ not }=360^{\circ}-BC,\]
provided we also assume that the arcs \(AB\) and \(BC\) are either both less or both greater than \(180^{\circ}\), or equivalently that both arms of the angle \(B\) touch the circle on their inner sides or both on their outer sides. But if \(AB=BC\), then in the triangle \(ABC\) (\Go{en-1-s20}{§ 20}, II) we have
\[\cos CA=\cos BC^{2}+\sin BC^{2}\cos B\]
that is,
\[\beta=\alpha\alpha+(1-\alpha\alpha)\cos B\]
and hence
\[1-\beta=(1-\alpha\alpha)(1-\cos B)=2(1-\alpha\alpha)\sin\frac{1}{2}B^{2}\]
which gives the equation of the circle
\[yy=4\sin\frac{1}{2}B^{2}\cdot xz.\]

From this the ratios between \(x\), \(y\), \(z\) can very easily be expressed as functions of a single variable. For if we put
\[\frac{y}{x}=2\sin\frac{1}{2}B\cdot t\]
\NFolio{MB2}{41}we have
\[\frac{z}{x}=\frac{yy}{xx}\cdot\frac{zx}{yy}=tt\]
and thus get an expression sufficient in itself for the circle.
\[A+2\sin\frac{1}{2}B\cdot tB+ttC.\]

\SecKey{1-s33}§ 33. \Sp{Consequences}. \emph{a}) For \(t=0\) and \(t=\infty\) the expression just found reduces to the points \(A\) and \(C\). For \(t=1\) and \(t=-1\), on the other hand, we get the points of the circle
\[A+2\sin\frac{1}{2}B\cdot B+C\text{ and }A-2\sin\frac{1}{2}B\cdot B+C\]
which we will call \(D\) and \(D_1\). But if \(M\) denotes the midpoint of \(AC\) (\Go{en-1-s11}{§ 11}, I), we have
\[A+C=2\cos\frac{1}{2}AC\cdot M\]
and hence
\[\begin{aligned}D&\equiv\cos\frac{1}{2}AC\cdot M+\sin\frac{1}{2}B\cdot B,\\ D_1&\equiv\cos\frac{1}{2}AC\cdot M-\sin\frac{1}{2}B\cdot B.\end{aligned}\]

Thus \(D\) and \(D_1\) are the points at which the circle is cut by the great circle \(BM\) (\Go{en-fig-MB2_041.6}{Fig. 6}), and we have the ratios
\[\sin MD:\sin DB=\sin\frac{1}{2}B:\cos\frac{1}{2}AC=-\sin MD_1:\sin D_1B\]
from which it follows as well that \(BM\) is divided harmonically at \(D\) and \(D_1\).

\emph{b}) We soon see how this proposition on harmonic division can be generalized further. Write \(m\) for \(2\sin\frac{1}{2}B\) for brevity and put
\[\begin{aligned}A+mtB+ttC&=uU,\\ A-mtB+ttC&=u_1U_1,\end{aligned}\]
Then \(U\) and \(U_1\) are two points of the circle, \(U\) being arbitrary and \(U_1\), because
\[uU-u_1U_1=2mtB,\]
being the point at which the great circle \(BU\) cuts the circle a second time. Put also
\[A+ttC=qQ\]
and we have
\[\begin{aligned}qQ+mtB&=uU,\\ qQ-mtB&=u_1U_1.\end{aligned}\]

\Figs{\OneFig{MB2_041.6}{6}}
\NFolio{MB2}{42}Thus \(Q\) is the intersection of \(AC\) and \(BUU_1\), and the ratios are
\[\sin BU:\sin UQ=q:mt=-\sin BU_1:\sin U_1Q\]
so that the arc \(BQ\) between \(B\) and \(AC\) on any great circle drawn through \(B\) is divided harmonically by the small circle at \(U\) and \(U_1\).

Since it does not matter here that \(AB=BC\) and \(m=2\sin\frac{1}{2}B\), what we have just proved holds for every curve expressed by \(A+mtB+ttC\), whatever the relative positions of the fundamental points and whatever the value of the constant \(m\). That is, it holds for every line of the second order that touches \(AB\) and \(BC\) at \(A\) and \(C\). For we can show briefly, as follows, how the expression for every such line can be reduced to that simple form.

The general equation of a line of the second order is
\[axx+byy+czz+fyz+gzx+hxy=0\quad\text{(§. 23)}.\]

For this line to pass through \(A\), the point for which \(y\) and \(z\) are zero, \(x=0\) must not also hold when \(y=0\) and \(z=0\). Thus we must have \(a=0\). Likewise, for the line to pass through \(C\), we must have \(c=0\). This reduces the equation to
\[byy+fyz+gzx+hxy=0\FnM{en9}.\]\par\nobreak \FnT{en9}{If the line is also to meet the fundamental point \(B\), we must have \(b=0\). The equation for a line of the second order drawn through the three fundamental points is therefore
\[fyz+gzx+hxy=0.\]
}

Just as in the previous section, we find that for the second intersections of the curve with \(AB\) and \(BC\) to fall at \(A\) and \(C\) themselves, the coefficients of \(xy\) and \(yz\), that is, \(h\) and \(f\) respectively, must be zero. Thus the equation becomes
\[byy+gzx=0\]
so the ratios are
\[x:y:z=1:\frac{y}{x}:-\frac{b}{g}\frac{yy}{xx}=1:mt:tt\]
if we put
\[\frac{g}{b}=-mm\text{ and }\frac{y}{x}=mt\]
hence, etc.

\Figs{\OneFig{MB2_042.7}{7}}
\emph{c}) If through an arbitrary point \(U\) (\Go{en-fig-MB2_042.7}{Fig. 7}) of the small circle \NFolio{MB2}{43}we draw two great circles \(AU\) and \(CU\) which intersect \(BC\) and \(AB\) at \(S\) and \(T\), then, as in \Go{en-1-s31}{§ 31}, \emph{b},
\[T\equiv A+mtB,\quad S\equiv mtB+ttC\]
so the ratios are
\[\begin{aligned}\sin AT:\sin TB&=mt:1,\\ \sin CS:\sin SB&=m:t;\end{aligned}\]
and hence
\[\frac{\sin AT}{\sin TB}\cdot\frac{\sin CS}{\sin SB}=mm=4\sin\frac{1}{2}B^{2}.\]

\SecKey{1-s34}§ 34. From the expression for the circle that touches \(AB\) and \(BC\) at \(A\) and \(C\) we can readily derive the expression for a circle that touches all three fundamental circles \(BC\), \(CA\), \(AB\), say at \(F\), \(G\), \(H\) (\Go{en-fig-MB2_043.8}{Fig. 8}). Let us make the further assumption, which is always possible, that the three fundamental circles are touched on sides of the same name. Then if we put
\[GA=f,\quad HB=g,\quad FC=h\]
we must also have
\[AH=f,\quad BF=g,\quad CG=h\]
(\Go{en-1-s32}{§ 32}). And if, as in \Go{en-1-s17}{§ 17}, we denote the arcs \(BC\), \(CA\), \(AB\) by \(a\), \(b\), \(c\), we have
\[g+h=a,\text{ or }=a+360^{\circ}\]
according as \(F\) lies on the arc \(BC\) itself or on its extension, and similarly
\[\begin{aligned}h+f&=b,\text{ or }=b+360^{\circ},\\ f+g&=c,\text{ or }=c+360^{\circ}.\end{aligned}\]

\Figs{\OneFig{MB2_043.8}{8}}
If we take \(a\), \(b\), \(c\) as given, this gives us the values of \(f\), \(g\), \(h\) and hence the positions of the points of contact \(F\), \(G\), \(H\). For it is easy to see that whichever of the two values we choose for each of the three sums \(g+h\), \(h+f\), \(f+g\), no more than two sets of values for \(f\), \(g\), \(h\) arise. For either
\[f=\frac{1}{2}(b+c-a),\quad g=\frac{1}{2}(c+a-b),\quad h=\frac{1}{2}(a+b-c)\]
or \(f\), \(g\), \(h\) have the same values each increased (or decreased) by \(180^{\circ}\). Thus there must also be two sets of points of contact, the points of one being the antipodes of those of the other.

\NFolio{MB2}{44}Hence whichever of the two sets of values of \(f\), \(g\), \(h\) we choose, the ratios are
\[\begin{gathered}\sin f:\sin g:\sin h\\ =\sin\frac{1}{2}(b+c-a):\sin\frac{1}{2}(c+a-b):\sin\frac{1}{2}(a+b-c),\end{gathered}\]
and for each of the two sets we have
\[\begin{aligned}2\sin g\sin h&=2\sin\frac{1}{2}(c+a-b)\sin\frac{1}{2}(a+b-c)\\ &=\cos(b-c)-\cos a=\sin b\sin c+\cos b\cos c-\cos a\\ &=\sin b\sin c(1-\cos A)\text{ (§ 20, II) }=2\sin b\sin c\sin\frac{1}{2}A^{2},\end{aligned}\]
and similarly
\[\begin{aligned}\sin h\sin f&=\sin c\sin a\sin\frac{1}{2}B^{2},\\ \sin f\sin g&=\sin a\sin b\sin\frac{1}{2}C^{2};\end{aligned}\]
from which it follows that
\[\begin{aligned}\sin f:\sin g&=\frac{\sin\frac{1}{2}B^{2}}{\sin b}:\frac{\sin\frac{1}{2}A^{2}}{\sin a}=\frac{\sin\frac{1}{2}B^{2}}{\sin B}:\frac{\sin\frac{1}{2}A^{2}}{\sin A}\\ &=\operatorname{tang}\frac{1}{2}B:\operatorname{tang}\frac{1}{2}A,\end{aligned}\]
and likewise
\[\sin g:\sin h=\operatorname{tang}\frac{1}{2}C:\operatorname{tang}\frac{1}{2}B.\]

With this in hand, the expression for the circle that touches \(AB\) and \(BC\) on sides of the same name at \(H\) and \(F\) is (\Go{en-1-s32}{§ 32})
\[H+2\sin\frac{1}{2}B\cdot tB+ttF.\]

But by \Go{en-1-s11}{§ 11}, I, we have
\[\sin AB\cdot H=\sin HB\cdot A+\sin AH\cdot B\]
that is,
\[\sin c\cdot H=\sin g\cdot A+\sin f\cdot B\]
and likewise
\[\sin a\cdot F=\sin h\cdot B+\sin g\cdot C.\]

Substituting the resulting values of \(H\) and \(F\) in the expression for the circle gives the expression with respect to \(A\), \(B\), \(C\),
\[\frac{\sin g}{\sin c}A+\left[\frac{\sin f}{\sin c}+2\sin\frac{1}{2}B\cdot t+\frac{\sin h}{\sin a}\cdot tt\right]B+\frac{\sin g}{\sin a}\cdot ttC.\tag{\emph{o}}\]

This circle, touched by \(AB\) and \(BC\) at \(H\) and \(F\), will also be touched by \(CA\) at \(G\), and will therefore be the one we are looking for, if \(H\) and \(F\) are the points determined as above, that is, if \(f\), \(g\), \(h\) have the values found earlier. Let us therefore first substitute the value that follows from the relations above,
\[\sin\frac{1}{2}B=\sqrt{\frac{\sin h\sin f}{\sin c\sin a}}\]
\NFolio{MB2}{45}and the expression becomes
\[\frac{\sin g}{\sin c}A+\left[\sqrt{\frac{\sin f}{\sin c}}+t\sqrt{\frac{\sin h}{\sin a}}\right]^{2}B+\frac{\sin g}{\sin a}ttC.\]

Further, introduce another variable \(u\) in place of \(t\) so that
\[t\sqrt{\frac{\sin h}{\sin a}}=u\sqrt{\frac{\sin f}{\sin c}}.\]
The expression then reduces to
\[\frac{1}{\sin f}A+\frac{(1+u)^{2}}{\sin g}B+\frac{uu}{\sin h}C\]
and if we substitute the values found above for the ratios between \(\sin f\), \(\sin g\), \(\sin h\), it becomes
\[\frac{1}{\sin\frac{1}{2}(b+c-a)}A+\frac{(1+u)^{2}}{\sin\frac{1}{2}(c+a-b)}B+\frac{uu}{\sin\frac{1}{2}(a+b-c)}C\]
or
\[\operatorname{tang}\frac{1}{2}A\cdot A+\operatorname{tang}\frac{1}{2}B\cdot (1+u)^{2}B+\operatorname{tang}\frac{1}{2}C\cdot uuC\]
the expression for the circle that touches the three fundamental circles on sides of the same name. The three points of contact follow on putting, in succession,
\[u=\infty,\quad=-1,\quad=0,\]
so that, as we already know, they are
\[\sin h\cdot B+\sin g\cdot C\]
etc.

\SecKey{1-s35}§ 35. \Sp{Additions}. \emph{a}) The value of \(\sin\frac{1}{2}B\) found above and then used to simplify expression (\emph{o}) can also be derived directly from (\emph{o}). Indeed, in this expression, which belongs to a circle touched by \(AB\) and \(BC\), setting the coefficient of \(B\) to zero gives two values for \(t\) and thus the two points at which the circle is in general cut by \(CA\). Now if these two intersections are to come together in a point of contact, as required, those two values of \(t\) must be equal, and this occurs only if
\[\sin\frac{1}{2}B^{2}=\frac{\sin f}{\sin c}\cdot\frac{\sin h}{\sin a}.\]

\emph{b}) The last expression takes an even more symmetric form if we put \(u=\frac{p-q}{q-r}\), namely \NFolio{MB2}{46}\[\operatorname{tang}\frac{1}{2}A\cdot (q-r)^{2}\cdot A+\operatorname{tang}\frac{1}{2}B\cdot (r-p)^{2}\cdot B+\operatorname{tang}\frac{1}{2}C\cdot (p-q)^{2}\cdot C\]
where \(p\), \(q\), \(r\) can be any numbers.

\emph{c}) If for brevity we write \(i\), \(k\), \(l\) for \(\operatorname{tang}\frac{1}{2}A\), \(\operatorname{tang}\frac{1}{2}B\), \(\operatorname{tang}\frac{1}{2}C\) and put
\[i(q-r)^{2}=x,\quad k(r-p)^{2}=y,\quad l(p-q)^{2}=z\]
we get on the one hand the expression \(xA+yB+zC\), and on the other
\[\sqrt{\frac{x}{i}}+\sqrt{\frac{y}{k}}+\sqrt{\frac{z}{l}}=0\]
or, after eliminating the radicals,
\[\frac{xx}{ii}+\frac{yy}{kk}+\frac{zz}{ll}-\frac{2yz}{kl}-\frac{2zx}{li}-\frac{2xy}{ik}=0\]
which is therefore the equation for the circle touching the three fundamental circles, or more generally for a line of the second order touching the three fundamental circles, if \(i\), \(k\), \(l\) simply denote numbers in constant ratios. This is clear at once, since if in the general equation for a line of the second order (\Go{en-1-s33}{§ 33}, \emph{b}) we put \(x=0\), which gives
\[byy+czz+fyz=0,\]
the two resulting values of the ratio \(y:z\) must be equal. The same must hold for \(y=0\) and for \(z=0\).

\emph{d}) Suppose the perpendiculars \(\varphi\), \(\chi\), \(\psi\) are dropped from a point \(xA+yB+zC\) of the circle inscribed in \(ABC\) onto the sides \(BC\), \(CA\), \(AB\) of the triangle. If in the equation
\[\sqrt{\frac{x}{i}}+\ldots=\sqrt{\frac{x}{\operatorname{tang}\frac{1}{2}A}}+\ldots=0\]
we substitute the products \(\sin BC\sin\varphi\), etc., proportional to \(x\), \(y\), \(z\) (\Go{en-1-s14}{§ 14}, \emph{d}), or equivalently the products \(\sin A\sin\varphi\), \(\sin B\sin\chi\), \(\sin C\sin\psi\), we find
\[\cos\frac{1}{2}A\sqrt{\sin\varphi}+\cos\frac{1}{2}B\sqrt{\sin\chi}+\cos\frac{1}{2}C\sqrt{\sin\psi}=0\]
That is, of the three products \(\cos\frac{1}{2}A\sqrt{\sin\varphi}\), etc., if they are taken with the same sign, the one largest in absolute value equals the sum of the other two.

\ShortRule
\NFolio{MB2}{47}\Head{\HeadMark{1-h184}{Duality of the Preceding Propositions and Formulas}Duality of the Preceding Propositions and Formulas}
\SecKey{1-s36}§ 36. As we know, the fundamental properties of the poles of circles on a sphere let us infer a second proposition from any proposition of spherical geometry. We interchange points with great circles, several points lying on a great circle with several great circles intersecting at a point, and the arcs between points with the angles between the great circles corresponding to the points, and vice versa. Since the proposition inferred in the same way from the second proposition is again the first, all the propositions of spherical geometry go together in pairs. This is what constitutes the principle of duality that governs spherical geometry throughout.

To apply this principle to the preceding investigations, let us call the circles having as their poles the points denoted above by \(V\), \(A\), \(B\), \(C\), \(\ldots\), by the names \(\mathrm{V}\), \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\ldots\). Let us fix the positive directions of these circles so that those points are their poles and all have the same name. Thus, for example, if \(A\) and \(A'\) are antipodes, the circles \(\mathrm{A}\) and \(\mathrm{A}'\) coincide but have opposite directions. Accordingly the cosine of the arc between the points \(V\) and \(A\) and the cosine of the angle between the great circles \(\mathrm{V}\) and \(\mathrm{A}\) are equal, and so on. From the initial porisms of \Go{en-1-s5}{§§ 5}, \Go{en-1-s6}{6}, and \Go{en-1-s8}{8}, which form the basis of all the later considerations, we can therefore infer the following propositions at once.

\emph{Given two or more great circles \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\ldots\) with their positions and positive directions, and their corresponding coefficients \(a\), \(b\), \(c\), \(\ldots\), we can find one and only one further great circle \(\mathrm{P}\) and a coefficient \(p\) such that for every position and direction of a further great circle \(\mathrm{V}\),}
\[a\cos\mathrm{VA}+b\cos\mathrm{VB}+c\cos\mathrm{VC}+\ldots=\pm p\cos\mathrm{VP}\]
\emph{holds, where the sign of \(p\) depends on the arbitrary choice of direction for the circle \(\mathrm{P}\). If \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\ldots\) intersect at a point, \(\mathrm{P}\) also passes through it. In the special case where the sum satisfies}
\[a\cos\mathrm{VA}+\ldots=0\]
\emph{the position of \(\mathrm{P}\) remains undetermined.}

\emph{Given three great circles \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{P}\) intersecting at a point,} \NFolio{MB2}{48}\emph{we can find three numbers \(a\), \(b\), \(p\) in uniquely determined ratios, such that for every fourth great circle \(\mathrm{V}\),}
\[a\cos\mathrm{VA}+b\cos\mathrm{VB}=p\cos\mathrm{VP}\]
\emph{holds.}

\emph{For four great circles \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\mathrm{Q}\), no three of which intersect at a point, we can find four numbers \(a\), \(b\), \(c\), \(q\) in uniquely determined ratios, such that for every fifth great circle \(\mathrm{V}\),}
\[a\cos\mathrm{VA}+b\cos\mathrm{VB}+c\cos\mathrm{VC}=q\cos\mathrm{VQ}\]
\emph{holds.}

\SecKey{1-s37}§ 37. It is easy to see how these porisms can serve as the basis for a spherical coordinate method, just as the corresponding earlier ones did. Here, though, the coordinates determine great circles in place of points. With this method, too, spherical curves can be expressed by equations in much the same way as they were with the previous one.

For let \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\) be three great circles fixed in position and direction that do not intersect at a point, and let \(x\), \(y\), \(z\) be three numbers in fixed ratios. The equation
\[x\cos\mathrm{VA}+y\cos\mathrm{VB}+z\cos\mathrm{VC}=u\cos\mathrm{VU}\]
then determines a further great circle \(\mathrm{U}\). Equivalently, on dropping the signs \(\cos\) and \(\mathrm{V}\), \(x\mathrm{A}+y\mathrm{B}+z\mathrm{C}\) is the expression for a further definite great circle. Thus let \(x\), \(y\), \(z\) be variables connected by a homogeneous equation, and in the expression \(x\mathrm{A}+\ldots\) let us substitute, one after another, all the ratios between \(x\), \(y\), \(z\) allowed by this equation. We get a series of infinitely many great circles, and the curve that touches or envelops all these circles is the one represented by the equation.

If, as above, the poles \(A\), \(B\), \(C\) of the great circles \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\) all have the same name, then \(xA+yB+zC\) is the pole of the great circle \(x\mathrm{A}+y\mathrm{B}+z\mathrm{C}\) and at the same time the expression for the curve that contains the poles of all the great circles tangent to the previous curve \(x\mathrm{A}+..\). So if we let a great circle move in such a way that its poles move along the present curve, which we will call \(K\), the previous curve, which we will call \(\mathrm{K}\), is the enveloping \NFolio{MB2}{49}curve of all the different positions of the moving great circle.

But just as \(\mathrm{K}\) arises from \(K\), so \(K\) can also be generated from \(\mathrm{K}\). For let \(U\) be any point of the curve \(K\) and \(W\) the point of the curve \(\mathrm{K}\) where it is touched by the great circle with pole \(U\). We can then also regard \(W\) as the intersection of the two great circles that have \(U\) and the point \(U'\) immediately following \(U\) on \(K\) as their poles. But since
\[UW=U'W=90^{\circ},\]
the element \(UU'\) of the curve \(K\) is also an element of the great circle whose pole is \(W\). Conversely, then, the curve \(K\) also envelops all the great circles whose poles lie on \(\mathrm{K}\). In other words, when a great circle moves tangent to either curve \(K\) or \(\mathrm{K}\), its poles trace the other curve. It follows as well that a great circle that cuts either of the two curves normally also meets the other at right angles, and that the arc of the great circle between the two intersections is a quadrant.

Of two curves in the same relation to each other as \(K\) and \(\mathrm{K}\), let us therefore call one the \Sp{reciprocal} of the other. Their expressions are \(xA+yB+zC\) and \(x\mathrm{A}+y\mathrm{B}+z\mathrm{C}\) with respect to one and the same homogeneous equation between \(x\), \(y\), \(z\).

\SecKey{1-s38}§ 38. We can further ask for the expression for the curve \(\mathrm{K}\) when it, too, is referred to the points \(A\), \(B\), \(C\). To find it, put, for the two infinitely close points \(U\) and \(U'\) on \(K\),
\[\EqKey{en-eq-195-1}uU=xA+yB+zC\tag{1}\]
\[\EqKey{en-eq-195-2}u'U'=(x+dx)A+(y+dy)B+(z+dz)C.\tag{2}\]

From this, following the preceding argument, we must determine the point
\[\EqKey{en-eq-196-3}W=pA+qB+rC\tag{3}\]
of the reciprocal \(\mathrm{K}\) in such a way that
\[\cos UW=\cos U'W=0.\]
Thus, putting \(W\) for \(V\) in \Go{en-eq-195-1}{(1)}, we must have
\[\EqKey{en-eq-196-4}0=x\cos WA+y\cos WB+z\cos WC.\tag{4}\]

\NFolio{MB2}{50}If now, to simplify the calculation, we further assume that \(BC\), \(CA\), \(AB\) are quadrants, then by putting \(A\), \(B\), \(C\) in turn for \(V\) we get from \Go{en-eq-196-3}{(3)}
\[\cos WA=p,\quad\cos WB=q,\quad\cos WC=r.\]

Thus \Go{en-eq-196-4}{(4)} becomes
\[0=px+qy+rz\]
and similarly from \Go{en-eq-195-2}{(2)} and \Go{en-eq-196-3}{(3)} together we get
\[0=p(x+dx)+q(y+dy)+r(z+dz)\]
and hence
\[p:q:r=ydz-zdy:zdx-xdz:xdy-ydx\]
and
\[W\equiv(ydz-zdy)A+(zdx-xdz)B+(xdy-ydx)C\]
which is at the same time the expression for the reciprocal curve \(\mathrm{K}\).

If, then, the coefficients \(x\), \(y\), \(z\) in the expression \(xA+\ldots\) for the curve \(K\) are given as functions of a variable \(t\), we can immediately find the ratios of the coefficients of \(A\), \(B\), \(C\) in the expression for \(\mathrm{K}\) as functions of \(t\), which solves the problem. But if the nature of the curve \(K\) is determined, as we have always assumed so far, by a homogeneous equation between \(x\), \(y\), \(z\), let us first recall the property of homogeneous functions that if \(v\) denotes such a function of degree \(n\) in \(x\), \(y\), \(z\), then
\[x\frac{dv}{dx}+y\frac{dv}{dy}+z\frac{dv}{dz}=nv.\]

Thus if \(v=0\) is the equation of the curve \(K\), we have
\[x\frac{dv}{dx}+y\frac{dv}{dy}+z\frac{dv}{dz}=0\]
but also
\[\frac{dv}{dx}dx+\frac{dv}{dy}dy+\frac{dv}{dz}dz=0\]
and hence
\[\frac{dv}{dx}:\frac{dv}{dy}:\frac{dv}{dz}=ydz-zdy:zdx-xdz:xdy-ydx\]
so the expression for the curve \(\mathrm{K}\) becomes
\[\frac{dv}{dx}A+\frac{dv}{dy}B+\frac{dv}{dz}C\]
\NFolio{MB2}{51}where \(x\), \(y\), \(z\) must also satisfy the equation \(v=0\).

\Sp{Example}. Let \(K\) be a line of the second order, and hence
\[v=axx+byy+czz+2fyz+2gzx+2hxy.\]
It follows that
\[\begin{aligned}\frac{1}{2}\cdot\frac{dv}{dx}&=ax+gz+hy,\\ \frac{1}{2}\cdot\frac{dv}{dy}&=by+hx+fz,\\ \frac{1}{2}\cdot\frac{dv}{dz}&=cz+fy+gx.\end{aligned}\]
If we equate these three aggregates to \(\xi\), \(\eta\), \(\zeta\) respectively, the expression for \(\mathrm{K}\) becomes
\[\xi A+\eta B+\zeta C\]
together with a homogeneous equation of the second degree between \(\xi\), \(\eta\), \(\zeta\). To get this homogeneous equation, we use the three equations
\[\xi=ax+gz+hy,\quad\text{etc.}\]
to find the values of \(x\), \(y\), \(z\) in terms of \(\xi\), \(\eta\), \(\zeta\) and substitute them into \(v=0\).

Let us also consider the special case in which
\[v=2xz-yy.\]
It follows that
\[\frac{dv}{dx}=2z,\quad\frac{dv}{dy}=-2y,\quad\frac{dv}{dz}=2x\]
and so if we also put
\[z=\xi,\quad-y=\eta,\quad x=\zeta,\]
the expression for \(\mathrm{K}\) becomes \(\ldots\), \(\xi A+\eta B+\zeta C\), together with the equation that we get by setting
\[v=2\xi\zeta-\eta\eta\]
equal to zero. In this case the reciprocal curve \(\mathrm{K}\) is identical with the original \(K\). The reason is that, by \Go{en-1-s32}{§ 32}, since the sides of the fundamental triangle are now quadrants and consequently
\[\sin\frac{1}{2}B=\sqrt{\frac{1}{2}},\]
the original curve is a small circle touched by \(AB\) and \(BC\) at \(C\) and \(A\) and, as readily follows, its diameter is a quadrant. That such a circle is its own reciprocal needs no explanation.

\NFolio{MB2}{52}\Sp{Addition}. Since the reciprocal of the curve \(xA+yB+zC\) is \(x\mathrm{A}+y\mathrm{B}+z\mathrm{C}\), provided one and the same equation between \(x\), \(y\), \(z\) holds for both expressions, the previous investigation has also solved the problem of finding, from the expression for a curve referred to three great circles \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), the expression for that same curve referred to the poles \(A\), \(B\), \(C\) of those great circles.

\SecKey{1-s39}§ 39. As in \Go{en-1-s23}{§ 23}, we can call a curve a line of order \(m\) when it is referred to three great circles and the homogeneous equation between their coefficients is of degree \(m\). Such a line, however, is in general of a different order when referred to three points. Only a line of the second order when referred in one way is also of that order when referred in the other (\Go{en-1-s38}{§ 38}). By contrast, a difference already appears in the first order. If
\[ax+by+cz=0,\]
all the great circles represented by \(x\mathrm{A}+\ldots\) intersect at one point and its antipode, and a line of the first order referred to three great circles therefore consists of just two antipodes.

Here, just as in \Go{en-1-s24}{§ 24}, it is also clear that the order of a curve referred to \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\) does not change if we choose three other great circles in place of \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\). Finally, for any three corresponding values of \(x\), \(y\), \(z\), the expression \(x\mathrm{A}+y\mathrm{B}+z\mathrm{C}\) represents some great circle tangent to the curve which, if \(z=0\), passes through the intersections of \(\mathrm{B}\) with \(\mathrm{A}\). So if the curve is of order \(m\), at most \(m\) great circles can be drawn tangent to it through the intersections of \(\mathrm{A}\) with \(\mathrm{B}\), and hence through any other point of the sphere (\Go{en-1-s25}{§ 25}).

\ShortRule
\Head{\HeadMark{1-h207}{Further Remark on the Meaning of Spherical Equations}Further Remark on the Meaning of Spherical Equations}
Suppose several straight lines are given in length and direction, and we join them without changing their directions, making the starting point of each \NFolio{MB2}{53}successive line coincide with the endpoint of the one just before it. We can then regard the straight line from the starting point of the first to the endpoint of the last as the sum of these lines. To distinguish it from the idea ordinarily associated with the word \emph{sum}, we can call it their \emph{geometric sum}. The length and direction of the line expressing the sum stay the same whatever the order in which the lines to be added are joined, just as in arithmetic the sum of several numbers is independent of the order in which we add them\Fn{See the author's ``Elemente der Mechanik des Himmels''\Qm{2} (Leipzig, 1843), \GoV{IV}{en-1-s2}{§§ 2} and \GoV{IV}{en-1-s74}{74}, and his article (Ueber die Zusammensetzung gerader Linien und eine daraus entspringende Begründungsweise des barycentrischen Calculs) in \emph{Crelle}'s Journal für Mathematik, vol. XXVIII, p. 1 etc. The idea of geometric addition, as well as that of geometric multiplication, is also developed and accompanied by a series of remarkable consequences in \emph{Grassmann}'s ``Die Wissenschaft der extensiven Grösse oder die Ausdehnungslehre''\Qm{3} (part 1, Leipzig 1844). A French geometer, Mr. \emph{de Saint-Venant}, seems recently to have arrived independently at these same new ideas and points of view, which are certainly very conducive to simplifying geometry. His ``Mémoire sur les sommes et les différences géometriques, et sur leur usage pour simplifier la Mécanique''\Qm{4} is announced in the Comptes rendus, vol. XXI, p. 620 (1845).}\Qt{2}{``Elements of Celestial Mechanics''}\Qt{3}{``The Science of Extensive Magnitude, or the Theory of Extension''}\Qt{4}{``Memoir on geometric sums and differences, and on their use in simplifying mechanics.''}.

Now let the lengths of several lines to be added be \(a\), \(b\), \(c\), \(\ldots\) and the length of the line representing their geometric sum be \(p\). Suppose further that the directions of all these lines agree with the directions of the radii of a sphere drawn respectively to the points \(A\), \(B\), \(C\), \(\ldots\) and \(P\) on its surface. Then for every position of a further point \(V\) on the sphere we have
\[a\cos VA+b\cos VB+c\cos VC+\ldots=p\cos VP\]
as is immediately clear from the remark at the end of \Go{en-1-s5}{§ 5}.

The equation
\[aA+bB+cC+\ldots=pP\]
which we wrote in place of the previous one for brevity, can therefore also be taken to express that the geometric sum of several straight lines with lengths \(a\), \(b\), \(c\), \(\ldots\) and directions fixed by the points \(A\), \(B\), \(C\), \(\ldots\) on a sphere is a line of length \(p\) whose direction is fixed by the point \(P\) on the surface.

\NFolio{MB2}{54}To give an application of this interpretation of spherical equations, let \(x\), \(y\), \(z\) be the coordinates of a point \(P\) with respect to a system of three axes intersecting at right or oblique angles. Their geometric sum, as is easy to see, is the straight line drawn from the origin of the coordinates to the point \(P\). Call its length \(p\). If we describe a sphere about the origin as center with \(p\) as radius, and if the three coordinate axes meet the sphere in their positive directions at \(A\), \(B\), \(C\), then
\[xA+yB+zC=pP.\]

Conversely, from this spherical equation we can conclude that the three coefficients \(x\), \(y\), \(z\) are proportional to the coordinates of the point \(P\) with respect to a system of axes whose origin is the center of the sphere and whose positive directions are those of the straight lines drawn from the center toward \(A\), \(B\), \(C\), and that the coefficient \(p\) is proportional in the same ratio to the distance of \(P\) from the origin.

Similarly, finally, in the equation
\[x\mathrm{A}+y\mathrm{B}+z\mathrm{C}=p\mathrm{P}\]
the coefficients \(x\), \(y\), \(z\), \(p\) are proportional to the areas of the four triangles formed as follows. Take four planes parallel to the planes of the great circles \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\mathrm{P}\) but not intersecting at a single point. In each of these planes the triangle is formed by the straight lines along which the other three planes intersect it.

\selectlanguage{english}\frenchspacing
\UnitStart{2}{No. 2}{2. A New Proof of the Associative Principle Set Out in Hamilton’s Lectures on Quaternions for the … (1859)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~11 (1859). \emph{Gesammelte Werke}~II (1886), pp.~55--70}
\PaperTitle{\NFolio{MB2}{55}A New Proof of the Associative Principle Set Out in Hamilton's Lectures on Quaternions for the Composition of Arcs of Great Circles on a Sphere}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft d. Wissenschaften, math.-phys. Klasse, 1859, vol. 11, p. 138--149.]}
\SecKey{2-s1}\NFolio{MB2}{57}§ 1. Let \(AB\) and \(CD\) be two segments on the same straight line, and suppose we are to add the second, \(CD\), to the first, \(AB\), taking both directions into account. Slide the segment \(CD\) along the line until its starting point \(C\) coincides with the endpoint \(B\) of \(AB\). The segment \(AD\) from the starting point \(A\) of \(AB\) to the endpoint \(D\) of \(CD\) is then the sum we are looking for. As we know, this procedure has more recently been applied to the addition of segments that lie on different straight lines as well. The idea is to regard two segments as equal if they are equal in length and have the same direction. To add the segment \(CD\) to \(AB\), we move it parallel to itself, whether or not its direction agrees with that of \(AB\), until \(C\) coincides with \(B\). Again, we take the segment \(AD\) as the sum of \(AB\) and \(CD\), which is also called their \Sp{geometric} sum to distinguish it from the \Sp{arithmetic} sum, which is made up of \(AB\) and \(CD\) laid end to end in the same direction.

In the same way a third, a fourth, etc., segment can be added geometrically to the geometric sum of two segments. It is also a familiar and easily proved proposition that the geometric sum of any number of segments, like the arithmetic sum, is independent of the order in which the segments are added.

\SecKey{2-s2}§ 2. In his ``Lectures on Quaternions,'' so rich in new ideas and propositions,\Fn{\emph{William Hamilton}, Lectures on quaternions, containing a new statement of a new mathematical method, Dublin 1853.} Mr. \emph{Hamilton} was led to an addition of arcs of great circles on a sphere entirely analogous to this geometric \NFolio{MB2}{58}addition of segments. Two arcs of great circles\Fn{In what follows, we will usually leave out the words ``of great circles,'' since arcs of small circles of a sphere will not enter into consideration. Likewise, ``circles'' without further qualification will always mean only \Sp{great} circles.} count as equal here \Sp{in the strict sense} if they lie on the same circle and are of equal length when reckoned along it in the same direction. Or, as we could put the latter condition, if one arc is slid along their common circle until its starting point coincides with that of the other, then their endpoints also coincide, whether the arcs themselves are reckoned in the same or in opposite directions. For in the latter case their algebraic difference is a whole circle, and two arcs whose difference is a whole circle or a multiple of one are to be regarded as equal.

Now suppose the arc \(CD\) is to be added to the arc \(AB\) (cf. the figure on the next page), and let \(\alpha\) and \(\gamma\) be the two distinct circles containing these arcs. The case where \(AB\) and \(CD\) lie on the same circle needs no discussion. As before, to make \(B\) and \(C\) coincide, we must slide \(AB\) along \(\alpha\) and \(CD\) along \(\gamma\) until \(B\) and \(C\) both coincide with one of the two intersections of \(\alpha\) and \(\gamma\), which we will call \(Q\). If \(A\) thereby moves to \(P\) and \(D\) to \(R\), the sum we are looking for is
\[AB+CD=PQ+QR=PR.\]

It is also clear that if \(P'\), \(Q'\), \(R'\) denote the antipodes of \(P\), \(Q\), \(R\) and, instead of \(Q\), we had chosen the other intersection of \(\gamma\) with \(\alpha\), which is \(Q'\), as the point where \(B\) and \(C\) coincide, the sum would have been the arc \(P'R'\) and hence an arc equal to the previous arc \(PR\) in the strict sense.

\SecKey{2-s3}§ 3. But the geometric addition of segments and of arcs of great circles on a sphere differ essentially in their results in that \emph{the sum in the latter kind of addition depends on the order of the summands, whereas in the former it does not.}

\NFolio{MB2}{59}This is apparent even in the addition of \Sp{two} arcs that do not lie on the same circle. For to add the first of the same two arcs \(AB\) and \(CD\) lying, as above, on the circles \(\alpha\) and \(\gamma\) to the second, we have to make the starting point \(A\) of \(AB\) coincide with the endpoint \(D\) of \(CD\). The point of coincidence is again \(Q\) (or \(Q'\)), so we must make the arc \(SQ\) equal to \(CD\) on \(\gamma\) and the arc \(QT\) equal to \(AB\) on \(\alpha\), giving
\[CD+AB=SQ+QT=ST.\]
Given this and the previous construction, \(Q\) is the common midpoint of the arcs \(PT\) and \(RS\). Hence the arcs \(PR\) and \(ST\) representing the sums \(AB+CD\) and \(CD+AB\) are equal in length but lie on different circles, so they are unequal in the strict sense and have a geometric difference. Indeed, if \(PR\) and \(ST\) intersect at \(L\), and if we make \(ML\) equal to \(PR\) and \(NL\) equal to \(ST\), the difference \(PR-ST=ML-NL=ML+LN\) equals the arc \(MN\).

\Figs{\OneFig{MB2_059.1}{1}}
Similarly, when three or more arcs are added, it is clear that the arcs expressing the sums for different orders of the same summands in general lie on different circles and differ in length as well.

\SecKey{2-s4}§ 4. There is, however, a proposition about arithmetic addition, called \Sp{the associative principle} by Mr. \emph{Hamilton}, that remains valid for the geometric addition of circular arcs. It says that \emph{the sum of three or more arcs to be added in a given order stays the same if two or more consecutive arcs in the expression for the sum are replaced by the sum that they form on their own.} This proposition is easily established in full generality once it has been proved for just three arcs. In this case, if \(q\), \(r\), \(s\) denote those arcs, it can be expressed briefly by the formula
\[(q+r)+s=q+(r+s).\]
\NFolio{MB2}{60}Thus if we put
\[\begin{aligned}\text{(1)}\quad q+r&=t,&\qquad\text{(3)}\quad r+s&=u,\\ \text{(2)}\quad t+s&=v,&\qquad\text{(4)}\quad q+u&=w\end{aligned},\]
so that \(t\) denotes the arc found by adding \(r\) geometrically to \(q\), and so on, we are to show that the arcs \(v\) and \(w\) are equal in the strict sense.

\SecKey{2-s5}§ 5. To shed more light on what is to be proved here, I will give the construction used for this purpose in the Lectures (art. 294).

Let \(\alpha\), \(\beta\), \(\gamma\) be the circles containing \(q\), \(r\), \(s\). Let \(B\) be one of the intersections of \(\beta\) with \(\alpha\), and on \(\alpha\) make \(AB\) equal to \(q\) and on \(\beta\) make \(BC\) equal to \(r\). Then
\[t=AB+BC=AC.\tag{1}\]
If further \(E\) is one intersection of \(\gamma\) with the circle \(AC\), and we make \(EF\) equal to \(s\) on \(\gamma\) and also make \(DE\) equal to \(AC=t\) (here, as in the following equations between two arcs, equality of the arcs is always meant in the strict sense), then
\[v=DE+EF=DF.\tag{2}\]
On the other hand, if \(H\) is one intersection of \(\beta\) with \(\gamma\), and we make \(GH=BC\) equal to \(r\) and \(HI=EF\) equal to \(s\), we have
\[u=GH+HI=GI\tag{3}\]
and finally, if \(L\) is one intersection of \(\alpha\) with \(GI\) and we make \(KL=AB\) equal to \(q\) and \(LM=GI\) equal to \(u\), we have
\[w=KL+LM=KM.\tag{4}\]

\Figs{\OneFig{MB2_060.2}{2}}
What we must now show is that \(DF=KM\), that is, that \(D\), \(F\), \(K\), \(M\) lie on a great circle and that the arcs \(DF\) and \(KM\) reckoned along it in the same direction are equal. In other words, we have to show that if the relative positions of twelve points \(A\), \(B\), \(\ldots\), \(M\) on a sphere satisfy the five equations \NFolio{MB2}{61}\[\begin{gathered}\begin{aligned}\text{(\emph{a})}\quad DE&=AC,&\qquad\text{(\emph{c})}\quad HI&=EF,\\ \text{(\emph{b})}\quad GH&=BC,&\qquad\text{(\emph{d})}\quad KL&=AB,\end{aligned}\\ \text{(\emph{e})}\quad LM=GI\end{gathered}\]
then the sixth equation
\[MK=FD\tag{\emph{f}}\]
also holds.

\SecKey{2-s6}§ 6. This proposition, however, can be put in another form that is much easier to grasp. For the three equations (\emph{a}), (\emph{b}), and (\emph{c}) are obviously identical with
\[\begin{gathered}\text{(\emph{a}*)}\quad DA=EC,\qquad\text{(\emph{b}*)}\quad BG=CH,\\ \text{(\emph{c}*)}\quad IF=HE.\end{gathered}\]
These last equations say simply that the three arcs \(DA\), \(BG\), \(IF\) can be put together to form a triangle \(ECH\) by sliding each along its circle. The vertices of this triangle are suitably chosen intersections of the three circles \(DA\), \(\ldots\) themselves.

In the same way, equations (\emph{d}), (\emph{e}), and (\emph{f}) show directly that a triangle \(KLM\) can be formed from the arcs \(AB\), \(GI\), \(FD\) by sliding them along.

The inference from (\emph{a}), (\emph{b}), .., (\emph{e}) to (\emph{f}) can thus be put briefly in words as follows.

\emph{If a spherical hexagon (\(DABGIF\)) is such that a triangle can be formed from its first, third, and fifth sides (\(DA\), \(BG\), \(IF\)) by sliding each one along its circle, then the same can also be done with the second, fourth, and sixth sides (\(AB\), \(GI\), \(FD\)) of the hexagon.}

\SecKey{2-s7}§ 7. That the three arcs \(DA\), \(BG\), \(IF\) can be joined to make a triangle (\(ECH\)) by sliding them along their circles can be expressed briefly by the equation
\[DA+BG+IF=0\tag{\emph{g}}\]
which follows when we substitute for \(EC\), \(\ldots\) in the identity
\[EC+CH+HE=0\]
their values from (\emph{a}*), (\emph{b}*), (\emph{c}*). Similarly, the identity
\[KL+LM+MK=0\]
\NFolio{MB2}{62}gives, by (\emph{d}), (\emph{e}), (\emph{f}), the equation
\[AB+GI+FD=0\tag{\emph{h}}\]
which tells us that the arcs \(AB\), \(\ldots\) can be slid into place to form a triangle (\(KLM\)).

We can therefore also put the previous proposition by saying \emph{that if equation (g) holds between six points \(D\), \(A\), \(B\), \(G\), \(I\), \(F\) on a sphere, then equation (h) always holds as well, as does any other equation of the same form as (g) containing the same six points in the same cyclic order as (g).}

\SecKey{2-s8}§ 8. As for the proof of this proposition, remarkable in its own right, and with it the proof of the associative principle that plays a particularly important part in the theory of quaternions, Mr. \emph{Hamilton} first shows the truth of the principle in a few special cases, then more generally when each of the three arcs \(q\), \(r\), \(s\) (\Go{en-2-s4}{§ 4}) is a quadrant (Lect. art. 235), and finally for arbitrary values of \(q\), \(r\), \(s\). He proves the principle in this generality very simply (Lect. art. 296), with the help of two propositions borrowed from the theory of spherical conics. But it seems inappropriate to him to base a principle as important and essential to the quaternion calculus as the associative principle on properties of spherical conics, when in his view, at the present state of the science, no calculation can develop these properties more easily and elegantly than that calculus (Lect. art. 297). So he gives (art. 298--301) a wholly elementary proof which differs in no essential way from the preceding proof but can also be understood by readers not yet familiar with the theory of spherical conics. The reasoning and construction it uses, however, are a little too complicated, and the proof thus seems out of proportion to the simplicity of the principle to be proved. Later (art. 489) he gives another proof, a short one to be sure, but based on deeper properties of quaternions and therefore not to be considered elementary.

It seems to me, however, that the simplest way to establish this principle by elementary means may be to start from a fundamental proposition about the composition of rotations of a sphere about axes, found by Mr. \emph{Hamilton} and also given in his Lectures. For by \NFolio{MB2}{63}this proposition the composition of such rotations is likewise associative, and from this it is easy to infer the associative nature of the addition of circular arcs. What follows develops this idea further. I therefore begin by deriving that remarkable fundamental proposition in a way that differs from the derivation in the Lectures in that for mine, as well as for the proof of the principle itself, I need virtually no figure at all.

\SecKey{2-s9}§ 9. Imagine two spherical surfaces \(\Sigma\) and \(\sigma\) with equal radii described about the same center \(O\), the one \(\Sigma\) fixed, the other \(\sigma\) free to rotate about \(O\) in every way and so free to slide over \(\Sigma\) in every way. Let
\[F\quad A\quad B\quad G\quad H\]
be five points following one another at equal intervals in this order on a great circle of the surface \(\Sigma\), and let \(P\) and \(Q\) be the points on the surface \(\sigma\) that initially coincide with \(A\) and \(B\). Now rotate \(\sigma\) through a semicircle about \(OA\) as axis. Then \(P\) stays at \(A\), and \(Q\) moves from \(B\) to \(F\), describing a (smaller) semicircle about \(A\). Next rotate \(\sigma\) a second time through a semicircle, but with \(OB\) as axis. Then \(P\) and \(Q\) move from \(A\) and \(F\) to \(G\) and \(H\), describing semicircles about \(B\). Thus the two successive rotations of \(\sigma\) through semicircles about \(OA\) and \(OB\) bring the two points \(P\) and \(Q\), which originally coincided with \(A\) and \(B\), to \(G\) and \(H\). But this change in the positions of \(P\) and \(Q\) can also be brought about in one step by rotating \(\sigma\) about the axis of the circle \(AB\) through an angle measured by the arc \(AG\), equal to \(BH\), equal to \(2AB\). Now the change of position of a sphere free to rotate about its center is completely determined when the original and subsequent positions of two points of its surface are given. So we conclude that the third rotation just considered has the same effect as the first two successive rotations on \(P\) and \(Q\) and also on every other point of \(\sigma\) (Lect. art. 342).

\SecKey{2-s10}§ 10. Let us express this result briefly by
\[(A)+(B)=(2AB)\]
in which we take \((A)\) [\((B)\)] to mean a rotation of \(\sigma\) through a semicircle about \(OA\) [\(OB\)] as axis, and \((2AB)\) \NFolio{MB2}{64}to mean a rotation of \(\sigma\) about the axis of the great circle \(AB\) through an angle measured by the arc \(2AB\). In this equation and the ones that follow containing only rotations, we use the plus sign to mean that the rotation to its right is to follow the rotation to its left.

Hence, if \(C\) denotes an arbitrary third point of the sphere \(\Sigma\), we will also have
\[(B)+(C)=(2BC)\]
and therefore
\[(A)+(B)+(B)+(C)=(2AB)+(2BC).\]

But obviously the two immediately successive rotations \((B)\) and \((B)\) have no effect. This reduces the left-hand side of the equation to \((A)+(C)\), in place of which, by what we just proved, we can write \((2AC)\), and thus we have
\[\EqKey{en-eq-240-i}(2AB)+(2BC)=(2AC)\quad\text{(Lect. art. 343)}.\tag{\emph{i}}\]

This formula tells us that the change in position of \(\sigma\) brought about by any two successive rotations (and hence also by several) can always be produced by a single rotation, and shows us how to find this rotation from the first two. For the arc \(AC\) is the geometric sum of the arcs \(AB\) and \(BC\). So in general if \(q\) and \(r\) are any two arcs of great circles and adding \(r\) to \(q\) gives the arc \(t\), the two successive rotations \((2q)\) and \((2r)\) have the same effect as the rotation \((2t)\). In symbols, we have the following.

\emph{If}
\[q+r=t\]
\emph{then}
\[(2q)+(2r)=(2t)\]
\emph{whatever the initial position of the sphere \(\sigma\) free to rotate about its center.} Or, to express this consequence in the form we will need next,
\[X+(2q)+(2r)=X+(2t)\]
where \(X\) denotes the arbitrary initial position of \(\sigma\), and \(X+(2q)\), \(X+(2q)+(2r)\), etc., denote the positions to which \(\sigma\) is brought from \(X\) by the rotation \((2q)\), by the two successive rotations \((2q)\) and \((2r)\), and so on.

\Sp{Addition}. In place of equation \Go{en-eq-240-i}{(\(i\))}, we can also write, on adding the rotation \((2CA)\) on both sides, and \NFolio{MB2}{65}since the two rotations \((2AC)\) and \((2CA)\) cancel one another,
\[(2AB)+(2BC)+(2CA)=0\tag{\emph{k}}\]
that is, \emph{three successive rotations expressed by doubling the three successive sides of a spherical triangle have no effect overall} (Lect. art. 344).

\SecKey{2-s11}§ 11. From the fundamental proposition in the theory of the composition of rotations derived in \Go{en-2-s10}{§ 10}, we can now see with the greatest of ease that the associative principle, still to be proved for the composition of arcs, always applies to the composition of rotations. For if, as in \Go{en-2-s4}{§ 4}, we put
\[q+r=t,\quad t+s=v,\quad r+s=u,\quad q+u=w\]
and hence
\[\EqKey{en-eq-244-1}\EqKey{en-eq-244-3}\EqKey{en-eq-244-2}\EqKey{en-eq-244-4}\begin{aligned}\text{(1)}\quad(2q)+(2r)&=(2t),&\qquad\text{(3)}\quad(2r)+(2s)&=(2u),\\ \text{(2)}\quad(2t)+(2s)&=(2v),&\qquad\text{(4)}\quad(2q)+(2u)&=(2w),\end{aligned}\]
then, taking \(X\), \(X+(2q)\), etc., in the sense explained above, we have by \Go{en-eq-244-1}{(1)}
\[X+(2q)+(2r)=X+(2t)\]
and if we add the rotation \((2s)\) on both sides,
\[X+(2q)+(2r)+(2s)=X+(2t)+(2s).\]

But we can also regard \(X+(2q)\) as the initial position of \(\sigma\). Then by \Go{en-eq-244-3}{(3)},
\[X+(2q)+(2r)+(2s)=X+(2q)+(2u)\]
and hence
\[X+(2t)+(2s)=X+(2q)+(2u)\]
In other words, it comes to the same thing whether we add the rotation \((2r)\) to \((2q)\) and then add the rotation \((2s)\) to the resulting \((2t)\), or add \((2s)\) to \((2r)\) and then add the resulting \((2u)\) to \((2q)\).

\SecKey{2-s12}§ 12. The associative property of rotations has thus been established, as expressed by the last formula or, by \Go{en-eq-244-2}{(2)} and \Go{en-eq-244-4}{(4)}, more briefly by
\[X+(2v)=X+(2w).\]
This will also prove the associative property of arcs as soon as we can infer from the rotations \((2v)\) and \((2w)\), which accordingly have the same effect, that the arcs \(v\) and \(w\) are equal in the strict sense (\Go{en-2-s4}{§ 4}).

\NFolio{MB2}{66}But the two rotations \((2v)\) and \((2w)\) obviously have the same effect if and only if they are about the same axis through equal angles in the same sense, so that the two arcs \(2v\) and \(2w\) lie on the same great circle and are equal when reckoned along it in the same direction. Thus \(v\) and \(w\) themselves indeed lie on that circle, and this settles one part of the principle we are to prove. But since the arcs \(2w\) and \(2w\pm 360^{\circ}\) must be counted as equal, from \(2v=2w\) we can conclude either \(v=w\) or \(v=w\pm 180^{\circ}\). Thus if we give the arcs \(v\) and \(w\) the same starting point on their common circle, their endpoints either coincide as well or lie opposite each other. To complete the proof of the associative principle for arcs, it remains to show that only the first of these two cases can occur here.

\SecKey{2-s13}§ 13. To this end, let us first note that if two sides of a spherical triangle vary continuously in length and position, the change in the length and position of the third side that they determine is also continuous. Or to put it another way, since when \(q+r=t\) a spherical triangle can be constructed from the three arcs \(q\), \(r\), \(t\) by sliding them along their circles, let \(q\) and \(r\) be two arcs of great circles, and let a continuous change of such an arc mean a continuous change of its length and of the position of its circle. Then as \(q\) and \(r\) vary continuously, so too does the arc \(t\) representing their geometric sum.

Suppose, then, that each of the three independent arcs \(q\), \(r\), \(s\) varies continuously. The resulting changes in the arcs \(t\) (\(=q+r\)), \(u\) (\(=r+s\)), \(v\) (\(=t+s\)), \(w\) (\(=q+u\)) will also be continuous. By the previous section, at every instant the arcs \(v\) and \(w\) lie on the same circle and, reckoned along it in the same direction, either are equal or differ by \(180^{\circ}\). But because the change is continuous, equality of \(v\) and \(w\) at one instant cannot give way to a difference of \(180^{\circ}\) at the next, or vice versa. So whichever holds at any one instant, \(v=w\) or \(=w\pm 180^{\circ}\), must also hold at every other instant, \(v=w\) or \(=w\pm 180^{\circ}\), respectively.

Now let \(q\), \(r\), \(s\) gradually decrease and finally \NFolio{MB2}{67}reach zero at the same time. Then their geometric sums \(q+r\) and \(r+s\), or \(t\) and \(u\), and hence also the sums \(t+s\) and \(q+u\), or \(v\) and \(w\), will finally vanish at the same time. Only equation \(v=w\) is compatible with this final state, whereas equation \(v=w\pm 180^{\circ}\) is not. Hence we must have had \(v=w\) at the outset as well. Q. e. d.\Qm{5}\Qt{5}{``which was to be proved''}

\Sp{Addition}. All that matters in the inference we have just made is that the arcs \(q\), \(r\), \(s\) keep decreasing. The great circles they lie on can keep their initial positions. We can also proceed the other way, taking the lengths of \(q\), \(r\), \(s\) as fixed and letting the three circles gradually change position until they coincide in a single circle. For once they coincide the four equations
\[q+r=t,\quad t+s=v,\quad r+s=u,\quad q+u=w\]
hold in the algebraic as well as in the geometric sense, and therefore \(v=w\). Again we can conclude that \(v=w\) must also have held at the outset.

\SecKey{2-s14}§ 14. Let me add how the proposition I derived in \Go{en-2-s6}{§ 6} from Hamilton's preceding construction can readily be established directly from the fundamental proposition on rotations and the principle of continuity. That proposition says that if the equation
\[AB+CD+EF=0\tag{\emph{g}}\]
holds between six points \(A\), \(\ldots\), \(F\) on a sphere, the equation
\[BC+DE+FA=0\tag{\emph{h}}\]
always holds as well.

Since, by (\emph{g}), a spherical triangle can be constructed from the three arcs \(AB\), \(CD\), \(EF\) with their lengths, positions, and directions, we have (\Go{en-2-s10}{§ 10}, Addition)
\[(2AB)+(2CD)+(2EF)=0\]
and hence also (\Go{en-2-s10}{§ 10})
\[(A)+(B)+(C)+(D)+(E)+(F)=0\]
or, equivalently,
\[(A)+(2BC)+(2DE)+(F)=0\]
and, adding the rotation \((A)\) to both sides,
\[(A)+(2BC)+(2DE)+(2FA)=(A).\]

\NFolio{MB2}{68}Thus the combined effect of the three rotations following \((A)\) on the left-hand side must be nil, so
\[(2BC)+(2DE)+(2FA)=0.\]

Now put
\[BC+DE+PQ=0\tag{\emph{l}}\]
and hence
\[(2BC)+(2DE)+(2PQ)=0\]
Then
\[(2PQ)=(2FA)\]
so \(PQ\) is equal either to \(FA\) or to \(FA\pm 180^{\circ}\) (\Go{en-2-s12}{§ 12}). But the principle of continuity shows, just as in \Go{en-2-s13}{§ 13}, that only the first of these two values for \(PQ\) can be taken, if we let the six points \(A\), \(\ldots\), \(F\), and with them the two points \(P\) and \(Q\), move ever closer together. With \(PQ=FA\), equation (\emph{l}) becomes (\emph{h}), which was to be proved.

\SecKey{2-s15}§ 15. We see at once that the inference from (\emph{g}) to (\emph{h}) also holds for a system of just four points on a sphere, namely that if
\[AB+CD=0\]
then also
\[BC+DA=0.\]
For by either equation the four points \(A\), .., \(D\) lie on a great circle, and hence the addition indicated by the plus sign is algebraic. But we can also readily see that the reasoning from (\emph{g}) to (\emph{h}) just set out for six points extends to every larger even number of points on a sphere, and how to extend it. Thus in general we have the following.

\emph{If a spherical polygon has an even number of sides, equal to \(2n\), and if a spherical \(n\)-gon can be formed from the odd-numbered sides (the first, the third, etc.) in order by sliding them along their circles, then an \(n\)-gon can also be formed in the same way from the even-numbered sides.}

\noindent Or we could put this proposition in the following way.

\emph{Given a spherical \(n\)-gon \(ABC\ldots N\), slide each of its sides arbitrarily along its circle, so that \(AB\) goes to \(A_2B_1\),} \NFolio{MB2}{69}\emph{\(BC\) to \(B_2C_1\), \(CD\) to \(C_2D_1\), etc., and \(NA\) to \(N_2A_1\). An \(n\)-gon can then also be constructed from the arcs \(A_1A_2\), \(B_1B_2\), \(C_1C_2\), etc., \(N_1N_2\) by sliding them along their circles.}

\SecKey{2-s16}§ 16. Without using the composition of rotations and the principle of continuity again, we can also derive from the proposition proved in \Go{en-2-s14}{§ 14} for six points the corresponding proposition for eight points, and from this the one for ten points, and so on, using the associative principle alone. To give a brief indication of this for the passage from six to eight points, suppose
\[AB+CD+EF+GH=0\]
If we put
\[\EqKey{en-eq-260-1}EF+GH+IK=0\tag{1}\]
it follows that
\[\EqKey{en-eq-260-2}AB+CD+KI=0.\tag{2}\]
But from \Go{en-eq-260-1}{(1)} we get
\[\EqKey{en-eq-260-3}FG+HI+KE=0\tag{3}\]
and from \Go{en-eq-260-2}{(2)}
\[BC+DK+IA=BC+DE+EK+IA=0\tag{4}\]
and from this, by use of \Go{en-eq-260-3}{(3)},
\[BC+DE+FG+HI+IA=BC+DE+FG+HA=0.\]

\selectlanguage{english}\frenchspacing
\UnitStart{3}{No. 3}{3. Derivation of the Fundamental Formulas of Spherical Trigonometry in the Greatest Possible Generality (1860)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~12 (1860). \emph{Gesammelte Werke}~II (1886), pp.~71--88}
\PaperTitle{\NFolio{MB2}{71}Derivation of the Fundamental Formulas of Spherical Trigonometry in the Greatest Possible Generality}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1860, vol. 12, p. 51--64.]}
\NFolio{MB2}{73}In my paper ``über eine neue Behandlungsweise der analytischen Sphärik,''\Qm{6}\Qt{6}{``On a New Approach to Analytic Spherical Geometry''} which is among the papers published by the Fürstlich Jablonowski'sche Gesellschaft in 1846 at the founding of our Society of Sciences, I set out an algorithm for spherical figures similar to my barycentric calculus. Among its several applications to spherical geometry I gave, as the first example, the derivation of the four fundamental formulas of spherical trigonometry in their greatest possible generality. I did this, as I also noted in the preface to that paper, chiefly because in the textbooks so far these fundamental formulas are always proved only for triangles whose angles and sides are all less than \(180^{\circ}\). Yet the formulas are valid without this restriction, and it seems appropriate to the present state of the science to establish them in their generality from the outset.

Indeed, only by taking the idea of a spherical triangle in the greatest possible generality\Fn{On this point \emph{Gauss} says in his Theoria motus corporum coelestium, art. 54, ``Quodsi quidem idea trianguli sphaerici in maxima generalitate concipitur, ut nec latera nec anguli ullis limitibus restringantur (quod plurima commoda insignia praestat, attamen quibusdam dilucidationibus praeliminaribus indiget)''\Qm{7} etc.}\Qt{7}{``But if indeed the idea of a spherical triangle is conceived in the greatest generality, so that neither sides nor angles are restricted by any bounds (which offers very many notable advantages, but requires certain preliminary clarifications) etc.''} can we bring the formulas and the construction into complete agreement. For if any three of the three sides and three angles of a triangle are given and a fourth element is sought, the corresponding formula always gives two values for that element, in general distinct. And in agreement with this, \NFolio{MB2}{74}if we also allow reflex sides and angles, we can always construct two distinct triangles with the given three elements\Fn{The sole exception is when the three sides are given, since only one triangle can be constructed from them. But we can take its interior angles in one case and its exterior angles in the other, so that in this case too the element sought, namely one of the three angles, has two distinct values (which together make \(360^{\circ}\)).}. The element sought has one of the two values found from the formula in one triangle and the other value in the other. But if we add the condition, arbitrary in itself, that no side or angle is to exceed \(180^{\circ}\), in most cases only one of the two values yielded by the formula for the fourth element is admissible.

For example, take a spherical triangle \(ABC\) in which two sides \(a\), \(b\) and the angle \(C\) they enclose are given, and we are to find the third side \(c\). This side is either of the two parts of the great circle drawn through \(A\) and \(B\) into which \(A\) and \(B\) divide it. It therefore has two values that together make \(360^{\circ}\). On the other hand, we find \(c\) from \(a\), \(b\) and \(C\) by the formula
\[\cos c=\cos a\cos b+\sin a\sin b\cos C\]
according to which the arc \(c\) determined by its cosine likewise has two values whose sum equals \(360^{\circ}\).

Or suppose we are to find the angle \(A\) from these same three elements \(a\), \(b\), \(C\). Depending on which of the two arcs \(AB\) that form a whole circle we take for the third side \(c\), as one arm of the angle \(A\), we get two angles that differ by \(180^{\circ}\). For the angles share the arm \(AC\), but their other arms run in opposite directions from \(A\) along the great circle drawn through \(A\) and \(B\), and the two angles themselves must be reckoned from \(AC\) in the same sense. In agreement with this, the formula
\[\sin b\operatorname{cotg}a-\sin C\operatorname{cotg}A=\cos b\cos C\]
connecting \(a\), \(b\), \(C\) and \(A\) gives the angle \(A\) through its tangent, and we know that to every tangent correspond two angles whose difference equals \(180^{\circ}\).

In the same way, in all the other cases where the two values of the element sought, by the construction taken more generally, \NFolio{MB2}{75}have either \(360^{\circ}\) or \(180^{\circ}\) for their sum, or \(180^{\circ}\) for their difference, trigonometry gives that element by its cosine, its sine, or its tangent, respectively.

Now although I established the four fundamental formulas of spherical trigonometry in full generality in the paper cited above, I did so by a means foreign to an elementary treatment, a calculus modeled on the barycentric one. So I think it is not superfluous to show as well how these formulas can be derived in the desired generality quite elementarily, from the basic concepts of trigonometry and with the help of a few propositions from the geometry of position.

\ShortRule
\Head{\HeadMark{3-h269}{Determining Arcs and Angles on the Sphere}Determining Arcs and Angles on the Sphere}
\SecKey{3-s1}§ 1. If \(A\) and \(B\) denote two points on a sphere, let \(AB\) mean the arc stretching from \(A\) to \(B\) along the great circle through \(A\) and \(B\). We must first fix the sense of traversal of the circle, since without this the arc is ambiguous and its two values have sum \(360^{\circ}\). All arcs on the same great circle are reckoned in the sense once fixed for it. Thus if \(A\), \(B\), \(C\) lie on a great circle,
\[AB+BC=AC,\quad AC+CB=AB,\quad\text{etc.}\]

\SecKey{3-s2}§ 2. To determine the angle \(bc\) that the second of two great circles \(b\) and \(c\) on a sphere makes with the first, we must first fix the senses of the circles and the sense of rotation about the diameter of the sphere drawn through their intersections. The angle \(bc\) is then the angle through which \(b\) must be rotated about this diameter in the latter sense until \(b\) coincides with \(c\) in position and sense. In what follows we will fix the sense of rotation by taking one of the two intersections of \(b\) with \(c\), which we can call \(A\) and \(A'\), namely \(A\), as the vertex and the other, \(A'\), as the foot, and specifying whether the rotation, viewed from the vertex \(A\), is to be to the right or to the left.

\NFolio{MB2}{76}If \(\alpha\) denotes the resulting value of the angle \(bc\), then \(\alpha\) changes to \(\alpha+180^{\circ}\) if the sense of \(b\) or \(c\) is reversed.

On the other hand, \(\alpha\) changes to \(360^{\circ}-\alpha\) (or simply to \(-\alpha\)) if the vertex stays fixed and the sense of rotation is reversed, or if the sense of rotation stays fixed, say always to the right, and the vertex and foot are interchanged.

\SecKey{3-s3}§ 3. In what follows we will consider only one of the two intersections of any two great circles, and we will always take it as the vertex of the angle formed by the circles. We will also reckon all angles in any one figure in the same sense of rotation, regarding each, for example, as produced by a rotation to the right about its vertex.

\SecKey{3-s4}§ 4. In the rotation of the circle \(b\) about \(A\) until it coincides with \(c\), as considered in \Go{en-3-s2}{§ 2}, the point \(M\) of \(b\) that is \(90^{\circ}\) away from \(A\) traces a great-circle arc \(MN\) that measures the angle \(bc\). Let \(a_1\) be this new great circle, one pole of which is \(A\). The motion of \(M\) along it appears from \(A\) to be to the right if \(b\) is rotated to the right about \(A\). And to someone walking along \(a_1\) in this sense, the pole \(A\) will always be on the right, and the other pole \(A'\) always on the left. Let us therefore call \(A\) the \emph{right} pole of \(a_1\) and the other, \(A'\), its \emph{left} pole. Conversely, it is clear that the sense of the great circle is given as soon as we know which of its two poles is to be the right (left) pole.

Accordingly (cf. \Go{en-fig-MB2_076.1}{Fig. 1}), fix the senses of two great circles \(b\) and \(c\) intersecting at \(A\), lay off on them the arcs
\[AM=AN=90^{\circ}\]
draw a third great circle \(a_1\) through \(M\) and \(N\), and choose its sense so that \(A\) is its right pole. Then the angle reckoned to the right about \(A\) is
\[bc=MN.\]

\Figs{\OneFig{MB2_076.1}{1}}
\NFolio{MB2}{77}Furthermore, we can see directly from this construction that each of the two angles \(ba_1\) at \(M\) and \(ca_1\) at \(N\), when reckoned to the right, is equal to \(90^{\circ}\) (not \(270^{\circ}\)).

Thus let \(A\) be one pole of the great circle \(a_1\), and \(b\) a second great circle drawn through \(A\) and an arbitrary point \(M\) of \(a_1\). If we fix the senses of \(b\) and \(a_1\) so that \(AM=90^{\circ}\) and \(A\) is the right pole of \(a_1\), the angle reckoned to the right is
\[ba_1=90^{\circ}.\]
But if instead we put \(MA=90^{\circ}\) or, equivalently, \(AM=270^{\circ}\), giving the circle \(b\) the opposite sense from before, while the sense of \(a_1\) is unchanged, so that \(A\) remains the right pole of \(a_1\), then
\[ba_1=270^{\circ}.\]

In both cases, then,
\[AM=ba_1\]
and so we have the following more general proposition.

\emph{\(\alpha\)) If \(A\) is the right pole of the great circle \(a_1\), and \(M\) is any point of \(a_1\), then, whatever the sense of the great circle \(b\) drawn through \(A\) and \(M\), the angle reckoned to the right about \(M\) is}
\[ba_1=AM.\]
From this we further conclude the following.

\emph{\(\beta\)) If two great circles \(a_1\) and \(b\) intersect at right angles at \(M\) and thus the poles of each lie on the other, then, if \(A\) and \(B_1\) denote the right poles of \(a_1\) and \(b\), the arcs \(MB_1\) and \(AM\) on those circles, reckoned in the senses fixed by this choice, are equal (each equal to \(\pm 90^{\circ}\)).}

\noindent For if all angles of the figure are reckoned to the right, then since \(A\) is the right pole of \(a_1\), we have
\[AM=ba_1\]
and similarly since \(B_1\) is the right pole of \(b\),
\[B_1M=a_1b\]
and therefore also
\[MB_1=ba_1=AM.\]

\ShortRule
\NFolio{MB2}{78}\Head{\HeadMark{3-h285}{The Spherical Triangle with Two Right Angles}The Spherical Triangle with Two Right Angles}
\SecKey{3-s5}§ 5. Let \(A\) be one of the two poles of the great circle \(a_1\), let \(M\) and \(N\) be two points of \(a_1\), and denote the great circles drawn through \(A\) and \(M\) and through \(A\) and \(N\) by \(b\) and \(c\) (cf. \Go{en-fig-MB2_076.1}{Fig. 1}). Then, for an arbitrary choice of the senses of \(a_1\), \(b\), \(c\) and of the common sense of rotation for the angles of the figure, we have the ratios
\[\sin AM:\sin AN:\sin MN=\sin ca_1:\sin ba_1:\sin bc\]
[and thus equally \(\sin a_1c:\sin a_1b:\sin cb\). These last three terms come from the first three, \(\sin AM\), etc., by replacing each of the points \(A\), \(M\), \(N\) by the great circle that does not pass through it, hence by \(a_1\), \(c\), \(b\)].

\Sp{Proof}. The truth of this proportion follows directly from the preceding section if the senses of \(b\), \(c\), and \(a_1\) are fixed by taking
\[AM=AN=90^{\circ},\]
with \(A\) as the right pole of \(a_1\), and if we measure angles by rotations to the right. For then
\[bc=MN\text{ and }ca_1=ba_1=90^{\circ}.\]

Now if we reverse only the sense of \(b\), then \(AM\), \(ba_1\), \(bc\) become \(360^{\circ}-AM\), \(180^{\circ}+ba_1\), \(180^{\circ}+bc\), and all other arcs and angles are unchanged. Hence in the proportion only the terms \(\sin AM\), \(\sin ba_1\) and \(\sin bc\) change signs, so the proportion itself continues to hold. The same applies, and follows in a similar way, if we reverse either the sense of \(c\) or that of \(a_1\).

If, furthermore, we measure the angles by rotations to the left without changing the senses of \(b\), \(c\), \(a_1\), each of the three angles \(ca_1\), etc., changes into its complement to \(360^{\circ}\). Thus only the last three terms of the proportion change signs, which likewise leaves the proportion valid.

Finally, it needs no further discussion that these reversals of sense may also occur together.

\ShortRule
\NFolio{MB2}{79}\Head{\HeadMark{3-h292}{The Spherical Triangle with One Right Angle}The Spherical Triangle with One Right Angle}
\SecKey{3-s6}§ 6. \Sp{Lemmas}. 1) The angle \(\alpha\beta\) that one straight line \(\beta\) makes with another \(\alpha\) when the two intersect at a point \(O\) (cf. \Go{en-fig-MB2_079.2}{Fig. 2}) is determined once we fix the direction in which each is thought of as traced by a point and the sense of rotation in the plane containing both. The angle is the one through which \(\alpha\) must be rotated in that sense about \(O\) until it coincides with \(\beta\), including in direction.

2) Let \(G\) be an arbitrary point on \(\beta\) and \(F\) the orthogonal projection of \(G\) onto \(\alpha\). Then, taking into account the signs of the segments \(OF\) and \(OG\) according to the directions of \(\alpha\) and \(\beta\), the ratio is
\[OF:OG=\cos\alpha\beta,\quad =\cos\beta\alpha\]
since reversing the sense of rotation does not change the ratio of the segments.

\Figs{\OneFig{MB2_079.2}{2}}
3) Suppose two planes intersect at right angles along the straight line \(\gamma\), let \(G\) be a point of one plane and \(\alpha\) a straight line in the other, and let \(H\) be the orthogonal projection of \(G\) onto \(\gamma\) and \(F\) the orthogonal projection of \(H\) onto \(\alpha\). Then \(F\) is also the orthogonal projection of \(G\) onto \(\alpha\).

\SecKey{3-s7}§ 7. \Sp{Consequences}. 1) Let \(O\) be the intersection of the two straight lines \(\alpha\) and \(\gamma\), which lie in one plane in the construction just given, and let \(\beta\) be the straight line drawn through \(O\) and \(G\). Then by the second lemma, after an arbitrary choice of the directions on \(\alpha\), \(\beta\), \(\gamma\), we have
\[OF:OG=\cos\alpha\beta,\quad OF:OH=\cos\alpha\gamma,\quad OH:OG=\cos\gamma\beta\]
and hence
\[\cos\alpha\gamma\cdot \cos\gamma\beta=\cos\alpha\beta.\]

2) Let the parts of the straight lines \(\alpha\), \(\beta\), \(\gamma\) that extend beyond \(O\) in their (positive) directions meet a sphere described about \(O\) as center at \(A\), \(B\), \(C\). Clearly then
\[\cos AB=\cos\alpha\beta,\quad \cos AC=\cos\alpha\gamma\]
\NFolio{MB2}{80}and so on. Of the three great circles drawn through \(A\) and \(B\), through \(A\) and \(C\), and through \(C\) and \(B\), and denoted in what follows by \(c\), \(b\), \(a\), the circles \(a\) and \(b\) intersect at right angles, since their planes are the same as the planes \(\beta\gamma\) and \(\alpha\gamma\), which intersect at right angles. From all this we conclude the following.

\emph{If three points \(A\), \(B\), \(C\) on a sphere lie in such a way that the great circles drawn through \(A\) and \(C\) and through \(C\) and \(B\) intersect at right angles, then (independently of the senses of the three great circles)}
\[\EqKey{en-eq-299-I}\cos AC\cdot \cos CB=\cos AB\tag{I}\]
a formula from which all the other formulas of spherical trigonometry can be derived without turning to straight lines again.

\SecKey{3-s8}§ 8. Choose the senses of the three great circles \(a\), \(b\), \(c\) arbitrarily, and in those senses lay off on \(a\) the arc \(CL\), on \(b\) the arc \(AM\), and on \(c\) the arc \(AN\), each equal to \(90^{\circ}\) (cf. \Go{en-fig-MB2_080.3}{Fig. 3}). Then \(L\) is one pole of \(b\), and consequently
\[ML=\pm 90^{\circ}\text{ and }AL=\pm 90^{\circ}.\]
But by the latter equality \(L\), \(M\), \(N\) lie on a great circle \(a_1\) of which \(A\) is one pole. Choose its sense so that \(ML=+90^{\circ}\).

In the resulting triangle \(BLN\), right-angled at \(N\), we now have by \Go{en-3-s7}{§ 7}
\[\cos BL=\cos BN\cdot \cos NL.\]
But by \Go{en-3-s1}{§ 1}, wherever \(B\) lies on \(a\),
\[CB+BL=CL=90^{\circ}\]
and likewise
\[AB+BN=90^{\circ},\quad MN+NL=90^{\circ}\]
and therefore
\[\cos BL=\sin CB,\quad \cos BN=\sin AB,\quad \cos NL=\sin MN\]
giving
\[\sin CB=\sin AB\cdot \sin MN.\]

\Figs{\OneFig{MB2_080.3}{3}}
Furthermore (\Go{en-3-s5}{§ 5}), in the triangle \(AMN\) with two right angles the ratios are
\[\sin a_1b:\sin cb=\sin AN:\sin MN=1:\sin MN\]
\NFolio{MB2}{81}and in the triangle \(LMC\) with two right angles they are
\[\sin ab:\sin a_1b=\sin ML:\sin CL=1:1.\]

From this we get
\[\sin MN\cdot \sin ab=\sin cb\]
and the preceding equation becomes
\[\sin CB\cdot \sin ab=\sin AB\cdot \sin cb\]
or, equivalently,
\[\EqKey{en-eq-304-II}\sin BC\cdot \sin ab=\sin AB\cdot \sin bc\tag{II}\]
a formula that always holds, however the senses of the great circles \(a\), \(b\), \(c\) may have been fixed and whatever common sense of rotation is used to reckon the angle \(ab\) (equal to \(\pm 90^{\circ}\)) at \(C\) and the angle \(bc\) at \(A\). We can also see from the formula itself that it is independent of these senses, since, for example, if the sense of \(a\) is reversed, only \(\sin BC\) and \(\sin ab\) change signs.

The same remarks apply to the formulas that follow.

\SecKey{3-s9}§ 9. If we also consider (cf. \Go{en-fig-MB2_080.3}{Fig. 3}) the two triangles \(BCM\) and \(MNB\) with right angles at \(C\) and \(N\), then by \Go{en-eq-299-I}{(I)} we have
\[\cos CM\cdot \cos BC=\cos MB=\cos MN\cdot \cos BN\]
and hence, by \Go{en-3-s8}{§ 8} and because \(MN\) is equal either to \(bc\) or to \(360^{\circ}-bc\),
\[\EqKey{en-eq-306-alpha}\sin AC\cdot \cos BC=\cos bc\cdot \sin AB.\tag{\(\alpha\)}\]

Dividing this equation by \Go{en-eq-299-I}{(I)} gives
\[\EqKey{en-eq-307-III}\operatorname{tang}AC=\operatorname{tang}AB\cdot \cos bc\tag{III}\]
and dividing \Go{en-eq-304-II}{(II)} by \Go{en-eq-306-alpha}{(\(\alpha\))} gives
\[\EqKey{en-eq-307-IV}\operatorname{tang}BC\cdot \sin ab=\sin AC\cdot \operatorname{tang}bc.\tag{IV}\]
Further, if we interchange \(A\) and \(B\) and so also \(a\) and \(b\), it follows from \Go{en-eq-304-II}{(II)} that
\[\sin AC\cdot \sin ba=\sin BA\cdot \sin ac\]
or
\[\EqKey{en-eq-307-IIS}\sin AC\cdot \sin ab=\sin AB\cdot \sin ac\tag{II*}\]
\NFolio{MB2}{82}and similarly, from \Go{en-eq-307-IV}{(IV)}, that
\[\EqKey{en-eq-307-IVS}\operatorname{tang}AC\cdot \sin ab=\sin BC\cdot \operatorname{tang}ca.\tag{IV*}\]
But dividing \Go{en-eq-307-IIS}{(II*)} by \Go{en-eq-306-alpha}{(\(\alpha\))} gives
\[\cos bc\cdot \sin ab=\cos BC\cdot \sin ac\tag{V}\]
and multiplying \Go{en-eq-307-IVS}{(IV*)} by \Go{en-eq-307-IV}{(IV)} gives
\[\sin ab^{2}=\cos BC\cdot \cos AC\cdot \operatorname{tang}bc\cdot \operatorname{tang}ca\]
or, by \Go{en-eq-299-I}{(I)} and since \(\sin ab^{2}=1\),
\[\EqKey{en-eq-307-VI}\operatorname{cotg}bc\cdot \operatorname{cotg}ca=\cos AB.\tag{VI}\]

\ShortRule
\Head{\HeadMark{3-h309}{The Spherical Triangle in General}The Spherical Triangle in General}
\SecKey{3-s10}§ 10. Let \(A\), \(B\), \(C\) (cf. \Go{en-fig-MB2_082.4}{Fig. 4}) be three arbitrary points on the sphere and again denote the great circles drawn through \(B\) and \(C\), through \(C\) and \(A\), and through \(A\) and \(B\) by \(a\), \(b\), \(c\). Through \(C\) draw a fourth great circle \(d\) intersecting \(c\) at right angles. Call one of its two intersections with \(c\), whichever one, \(D\). Choose arbitrarily the senses of \(a\), \(b\), \(c\), \(d\) and the common sense of rotation for measuring angles. Then in the triangles \(ACD\) and \(BCD\), with right angles at \(D\), we have by \Go{en-eq-304-II}{(II)} in \Go{en-3-s8}{§ 8} the ratios
\[\begin{aligned}\sin DC:\sin bc&=\sin CA:\sin cd,\\ \sin CB:\sin DC&=\sin cd:\sin ac,\end{aligned}\]
and consequently
\[\sin CB:\sin bc=\sin CA:\sin ac\]
or
\[\EqKey{en-eq-310-A}\sin BC:\sin bc=\sin CA:\sin ca.\tag{A}\]

\Figs{\OneFig{MB2_082.4}{4}}
\SecKey{3-s11}§ 11. To derive the relation between the three arcs \(BC\), \(CA\), \(AB\) and the angle \(bc\), let us first try to find the arc \(BC\) from the two arcs \(CA\), \(AB\) and the angle \(bc\) they form. Using the auxiliary point \(D\) introduced \NFolio{MB2}{83}in \Go{en-3-s10}{§ 10}, we have the equations
\[\operatorname{tang}DA=\operatorname{tang}CA\cdot \cos bc\tag{a}\]
by \Go{en-eq-307-III}{(III)},
\[DB=DA+AB\tag{b}\]
by \Go{en-3-s1}{§ 1}, and
\[\text{(c)}\quad \cos CA=\cos CD\cdot \cos DA,\qquad \text{(d)}\quad \cos BC=\cos CD\cdot \cos DB\]
by \Go{en-eq-299-I}{(I)}.

Now it follows from (b) that
\[\cos DB:\cos DA=\cos AB-\operatorname{tang}DA\cdot \sin AB\]
and substituting for the ratio \(\cos DB:\cos DA\) the ratio \(\cos BC:\cos CA\), which equals it by (c) and (d), and for \(\operatorname{tang}DA\) its value from (a), gives
\[\EqKey{en-eq-313-B}\cos BC=\cos CA\cdot \cos AB-\sin CA\cdot \sin AB\cdot \cos bc.\tag{B}\]

\SecKey{3-s12}§ 12. A similar procedure can also give us the equation between the three angles \(bc\), \(ca\), \(ab\) and the one arc \(BC\). But as we know, this equation can be derived from the previous equation \Go{en-eq-313-B}{(B)} itself without any calculation, by means of the polar triangle. Let us use that triangle here too, but first we must state the fundamental proposition of spherical geometry needed for this, that the angle between two great circles is equal to the distance between their poles, more generally and more precisely than is usual. It runs as follows.

\emph{Let \(B_1\) and \(C_1\)} (cf. \Go{en-fig-MB2_076.1}{Fig. 1}) \emph{be the right poles of two great circles \(b\) and \(c\) whose senses are also given, and let \(A\) be one of the two intersections of \(b\) with \(c\), thus also one of the two poles of the great circle drawn through \(B_1\) and \(C_1\), which we will call \(a_1\). If the sense of \(a_1\) is chosen so that \(A\) is its right pole, then the angle \(bc\) reckoned to the right at \(A\) is measured by the arc \(B_1C_1\) of \(a_1\).}

\Sp{Proof}. Lay off on \(b\) and \(c\) the arcs
\[AM=AN=90^{\circ}\]
so that \(M\) and \(N\) are points of \(a_1\) and (\Go{en-3-s4}{§ 4})
\[bc=MN.\]
Further, since \(A\) and \(B_1\) are the right poles of the great circles \(a_1\) and \(b\), which intersect at right angles at \(M\), we have (\Go{en-3-s4}{§ 4}, \(\beta\))
\[MB_1=AM,\quad =90^{\circ}\]
\NFolio{MB2}{84}and similarly, since \(C_1\) is the right pole of \(c\),
\[NC_1=AN,\quad =90^{\circ}\]
hence
\[MB_1=NC_1,\quad \text{i.e. }MN+NB_1=NB_1+B_1C_1\]
and therefore
\[bc=MN=B_1C_1.\]

It hardly needs saying that the proposition just proved still holds when \Sp{left} is put everywhere for \Sp{right}.

\SecKey{3-s13}§ 13. Now add to the two great circles \(b\) and \(c\) a third, \(a\), whose right pole, after its sense has been fixed, is \(A_1\). The intersections of \(a\) with \(b\) and \(c\), which we will call \(C\) and \(B\) as before, are then poles of the great circles drawn through \(A_1\) and \(B_1\) and through \(C_1\) and \(A_1\), which we will call \(c_1\) and \(b_1\). If the senses of these new great circles are chosen so that \(C\) and \(B\) are their right poles, then, with all angles reckoned to the right, just as we have
\[bc=B_1C_1\]
so in general we have
\[\EqKey{en-eq-318-alpha}bc=B_1C_1,\quad ca=C_1A_1,\quad ab=A_1B_1.\tag{\(\alpha\)}\]

By our assumptions the two systems
\[A, B, C, a, b, c\text{ and }A_1, B_1, C_1, a_1, b_1, c_1\]
are of the same kind, since \(a\), \(b\), \(c\) are the great circles drawn through \(B\) and \(C\), etc., and \(a_1\), \(b_1\), \(c_1\) those drawn through \(B_1\) and \(C_1\), etc. Moreover the first system depends on the second just as the second depends on the first. For \(A\), \(B\), \(C\) are the right poles of \(a_1\), \(b_1\), \(c_1\) in the same way that \(A_1\), \(B_1\), \(C_1\) are the right poles of \(a\), \(b\), \(c\). Thus we must also be allowed, in equations \Go{en-eq-318-alpha}{(\(\alpha\))}, to interchange the elements of the one system with the corresponding elements of the other, and the angles reckoned to the right about \(A_1\), \(B_1\), \(C_1\) must therefore be
\[\EqKey{en-eq-319-beta}b_1c_1=BC,\quad c_1a_1=CA,\quad a_1b_1=AB.\tag{\(\beta\)}\]

Now since the two systems are of the same kind, applying \Go{en-eq-313-B}{(B)} to the second gives
\[\cos B_1C_1=\cos C_1A_1\cdot \cos A_1B_1-\sin C_1A_1\cdot \sin A_1B_1\cdot \cos b_1c_1\]
\NFolio{MB2}{85}and hence by equations \Go{en-eq-318-alpha}{(\(\alpha\))} and \Go{en-eq-319-beta}{(\(\beta\))} we also have
\[\cos bc=\cos ca\cdot \cos ab-\sin ca\cdot \sin ab\cdot \cos BC\tag{C}\]
which is the equation sought in \Go{en-3-s12}{§ 12}. It remains only to observe that after an arbitrary choice of the senses of \(a\), \(b\), \(c\), the three angles \(bc\), \(ca\), \(ab\) may also be reckoned to the left instead of to the right as above. This is clear already from the fact that reversing the common sense of rotation does not change the sign of the product \(\sin ca\cdot \sin ab\), the only one at issue here.

\SecKey{3-s14}§ 14. As for the equation between two arcs \(CA\) and \(AB\), the angle \(bc\) formed by their circles, and one of the other two angles \(ca\), we can get it as in \Go{en-3-s11}{§ 11} by trying to determine the fourth element from the first three just named, drawing for this purpose an auxiliary circle \(d\) through \(C\) perpendicular to \(c\), and so on. But we reach the goal much more quickly if we follow \emph{Lagrange}'s example (Journal de l'école polytechnique, Cahier VI). In the equation
\[\cos CA=\cos AB\cdot \cos BC-\sin AB\cdot \sin BC\cdot \cos ca\]
which follows from \Go{en-eq-313-B}{(B)} by interchanging \(A\) and \(B\) and \(a\) and \(b\), we take for \(\cos BC\) its value from \Go{en-eq-313-B}{(B)}, and in the resulting equation
\[\cos CA\cdot \sin AB+\sin CA\cdot \cos AB\cdot \cos bc+\sin BC\cdot \cos ca=0\]
we substitute for \(\sin BC\) its value from \Go{en-eq-310-A}{(A)}. For this gives
\[\EqKey{en-eq-321-D}\operatorname{cotg}CA\cdot \sin AB+\cos AB\cdot \cos bc+\sin bc\cdot \operatorname{cotg}ca=0.\tag{D}\]

Let me add that the common sense of rotation used to measure the angles \(bc\) and \(ca\) can be chosen arbitrarily. Just as in the same case in \Go{en-3-s13}{§ 13}, this is clear already from the form of the term \(\sin bc\cdot \operatorname{cotg}ca\).

\ShortRule
\Head{\HeadMark{3-h324}{The Usual Formulas of Spherical Trigonometry}The Usual Formulas of Spherical Trigonometry}
\SecKey{3-s15}§ 15. So far we have considered less a spherical triangle than a system of three points \(A\), \(B\), \(C\) on a sphere and the three great circles \NFolio{MB2}{86}\(a\), \(b\), \(c\) joining them in pairs. Having fixed arbitrarily the senses of these three great circles and the common sense of rotation for angles, we sought to derive the relations between the arcs \(BC\), \(\ldots\) and the angles \(bc\), \(\ldots\).

Things are a little different for a spherical triangle proper, where one is not in the habit of speaking of senses at all. It is defined as a system of three great-circle arcs joining three points \(A\), \(B\), \(C\) on a sphere in pairs. But two points \(B\) and \(C\) on a circle divide it into two parts, so we must first choose which of the two arcs that together make \(360^{\circ}\) is meant by \(BC\). Here this choice takes the place of fixing the sense of the great circle \(a\) through \(B\) and \(C\). The same applies to the arcs \(CA\) and \(AB\).

As for the angles of the triangle \(ABC\), each of them, such as the angle that the two arcs \(AB\) and \(AC\) issuing from \(A\) make with each other, also has two values that together make \(360^{\circ}\). To distinguish them, imagine walking on the outside of the sphere around the perimeter of the triangle in the sense \(ABC\). Call the side of each of the three arcs that lies to the right (left) as you go the inner (outer) side of that arc, and take as the interior (exterior) angle at \(A\) the one within which the inner (outer) sides of its two arms \(AB\) and \(AC\) lie. Now just as we reckoned the three angles \(bc\), \(ca\), \(ab\) before in the same sense of rotation, we must now take angles of the same name for all three angles of the triangle, that is, either all three interior angles or all three exterior angles\Fn{To make this easier to grasp, we can indicate the inner side of the perimeter by a dotted line running close beside it on its right, as in \Go{en-fig-MB2_086.5}{Fig. 5}. Here both arcs \(CA\) and \(AB>180^{\circ}\) are taken as reflex, and the third satisfies \(BC<180^{\circ}\). The figure shows at a glance that of the interior angles at \(A\), \(B\) and \(C\), the last two are reflex and the first is less than a straight angle. The reverse would hold if we interchanged the letters \(B\) and \(C\) in the figure, since then the dotted line would fall on the side of the perimeter opposite to the one it was on at first.}.

\Figs{\OneFig{MB2_086.5}{5}}
\NFolio{MB2}{87}To turn the four equations \Go{en-eq-310-A}{(A)}, \(\ldots\), \Go{en-eq-321-D}{(D)} above into the familiar equations for a spherical triangle using these conventions, let us denote the interior angles at \(A\), \(B\), \(C\) in the usual way by \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\) and the arcs opposite them by \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\). Let us also fix the sense of the great circle \(a\) so that a point moving along \(a\) in this sense from \(B\) to \(C\) traces the arc \(\mathrm{a}\) itself, and not its complement to \(360^{\circ}\). Thus
\[BC=\mathrm{a}\]
and likewise
\[CA=\mathrm{b}\text{ and }AB=\mathrm{c}\]
if we also fix the senses of \(b\) and \(c\) in the corresponding way.

Further, the angle is
\[bc=CA^{\wedge}AB,\quad =AD^{\wedge}AB\]
if \(AD\) is an arc of the great circle \(b\) reckoned in the same sense as \(CA\). But the arms of the angle \(\mathrm{A}\) are \(AB\) and \(AC\). By the convention above, the arc \(AB\) has its inner side on the right, and \(AC\) has its inner side on the left, since \(CA\), like \(AB\), has its inner side on the right. Thus the interior angle \(\mathrm{A}\) is the angle through which the arc \(AB\) must be rotated to the right about \(A\) until it coincides with \(AC\), or equivalently through which \(AC\) must be rotated to the left about \(A\) until it coincides with \(AB\). If we take rotation to the right as the reference rotation, in which sense we must then also reckon the angle \(bc\) at the same vertex \(A\), we have
\[\mathrm{A}=AB^{\wedge}AC\]
and hence
\[bc+\mathrm{A}=AD^{\wedge}AB+AB^{\wedge}AC=AD^{\wedge}AC=180^{\circ}\]
since \(AD\) and \(AC\) have opposite senses. Thus
\[bc=180^{\circ}-\mathrm{A}\]
and in the same way
\[ca=180^{\circ}-\mathrm{B}\text{ and }ab=180^{\circ}-\mathrm{C}.\]

Substituting \(\mathrm{a}\), \(\ldots\) and \(180^{\circ}-\mathrm{A}\), \(\ldots\) for \(BC\), \(\ldots\) and \(bc\), \(\ldots\) in \Go{en-eq-310-A}{(A)}, \(\ldots\), \Go{en-eq-321-D}{(D)} turns these equations into the following.
\[\sin\mathrm{a}:\sin\mathrm{A}=\sin\mathrm{b}:\sin\mathrm{B}\tag*{[A]}\]
\[\cos\mathrm{a}=\cos\mathrm{b}\cdot \cos\mathrm{c}+\sin\mathrm{b}\cdot \sin\mathrm{c}\cdot \cos\mathrm{A}\tag*{[B]}\]
\[\cos\mathrm{A}=-\cos\mathrm{B}\cdot \cos\mathrm{C}+\sin\mathrm{B}\cdot \sin\mathrm{C}\cdot \cos\mathrm{a}\tag*{[C]}\]
\[\sin\mathrm{c}\cdot \operatorname{cotg}\mathrm{b}-\sin\mathrm{A}\cdot \operatorname{cotg}\mathrm{B}=\cos\mathrm{c}\cdot \cos\mathrm{A}.\tag*{[D]}\]

\NFolio{MB2}{88}Finally, the six formulas for a right triangle can be derived in exactly the same way from \Go{en-eq-299-I}{(I)}, \Go{en-eq-304-II}{(II)}, \(\ldots\), \Go{en-eq-307-VI}{(VI)} in \Go{en-3-s7}{§§ 7}, \Go{en-3-s8}{8}, and \Go{en-3-s9}{9}. For if we set the angle \(ab\) of the great circles \(a\) and \(b\) intersecting at right angles at \(C\) equal to \(90^{\circ}\) (not equal to \(270^{\circ}\)), then also
\[\mathrm{C}=180^{\circ}-ab=90^{\circ}\]
the substitutions to be made for \(bc\), \(ca\), \(AB\), \(BC\), \(CA\) stay the same, and we get
\[\begin{gathered}\cos\mathrm{a}\cdot \cos\mathrm{b}=\cos\mathrm{c},\quad \sin\mathrm{a}=\sin\mathrm{c}\cdot \sin\mathrm{A},\\ \operatorname{tang}\mathrm{b}=\operatorname{tang}\mathrm{c}\cdot \cos\mathrm{A},\quad \text{etc.}\end{gathered}\]

\selectlanguage{english}\frenchspacing
\UnitStart{4}{No. 4}{4. On the Fundamental Forms of Lines of the Third Order (1852)}
\Source{\emph{Leipziger Abhandlungen math.-phys. Classe}~1 (1852). \emph{Gesammelte Werke}~II (1886), pp.~89--176}
\PaperTitle{\NFolio{MB2}{89}On the Fundamental Forms of Lines of the Third Order}
\Center{[Abhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1852, vol. I, p. 1--82.]}
\SecKey{4-s1}\NFolio{MB2}{91}§ 1. Ever since \emph{Descartes} applied algebra to the theory of curves and algebraic lines were consequently divided into orders according to the degree of the equation belonging to each, it has been common knowledge that the straight line alone belongs to the first order, while all lines of the second order can be cut from one and the same cone with a circular base. They are thus precisely the conic sections already studied by the ancient Greek geometers, the ellipse, the hyperbola, and the parabola.

According to the account I gave of the relationships between geometrical figures in my ``barycentrischen Calcul,'' any two plane figures that can be cut from the same cone, or, in other words, any two plane figures one of which is the perspective image of the other, are \Sp{related by a collineation}. Conversely, any two plane figures related by a collineation can be placed relative to each other so that all the straight lines joining corresponding points of the two figures intersect at a point \(\mathrm{O}\), the vertex of the cone or the position of the eye. The points in one plane that correspond to the points at infinity in the other lie on a straight line that is in general at a finite distance. If the point \(\mathrm{O}\) moves out to infinity and the cone thus becomes a cylinder, the points at infinity in one plane correspond to the points at infinity in the other, and the two figures stand in the closer relationship of \Sp{affinity}.

It follows that all lines of the second order are related by a collineation. From one and the same cylinder whose base \NFolio{MB2}{92}is an ellipse (hyperbola), we can cut any other ellipse (hyperbola) or, if not that one itself, at least one similar to it. So within either of the two main species into which lines of the second order fall, all the lines are related by an affinity. There is also a transitional species, the parabola, and all the lines belonging to it are, as we know, \Sp{similar} to one another.

\SecKey{4-s2}§ 2. After what we have just observed about lines of the second order, it might be tempting to use the relations between lines of the third or a higher order to divide each order into species as well. This paper is an attempt of that kind for lines of the third order, or at least the beginning of one. Lines of the third and higher orders differ from those of the second in this respect. For any one of the higher orders, the lines are no longer all related by a collineation. Before we set about separating them into \Sp{species}, therefore, we must first classify them under a broader concept, into \Sp{genera}, so that all lines of the same order related by a collineation are counted as one genus of that order, and then all lines of the same genus related by an affinity as one species of that genus.

The main purpose of the investigations that follow is to divide lines of the third order into genera. Dividing each genus in turn into its species calls for due care, though it presents no difficulty at all and will be left aside here.

\SecKey{4-s3}§ 3. Let \(l\) be any line of the third or a higher order, and let \(\mathrm{O}\) be an arbitrary point outside its plane. Construct the conical surface whose vertex is \(\mathrm{O}\) and whose directrix is \(l\). All plane sections of this surface, being lines related to one another by collineations, will belong to the same genus as \(l\). Conversely, if \(l'\) is a line of the same genus as \(l\), we can cut from the conical surface, if not \(l'\) itself, at least a line belonging to the same species as \(l'\), that is, a line \(l''\) related by an affinity to \(l'\). For if \(l''\) and \(l'\) are to be related by an affinity, the points at infinity in the plane of \(l''\) must correspond to the points at infinity in the plane of \(l'\). Thus if \(g\) is the straight line in the plane of \(l\) whose points correspond to \NFolio{MB2}{93}the points at infinity in the plane of \(l'\), we must place the plane that is to cut the cone in \(l''\) so that the straight line \(g\) projected from \(\mathrm{O}\) falls at infinity in it. In other words, the plane of \(l''\) must be placed parallel to the plane through \(\mathrm{O}\) and \(g\).

We can therefore always represent all species of the same genus as sections of one and the same cone, so that each genus of lines of a given order is represented by a certain conical surface. But even for lines of the third order it is somewhat difficult to picture such a conical surface clearly. In its place we will use a curve that is always easy to visualize, the one in which the conical surface cuts a sphere drawn with the vertex \(\mathrm{O}\) of the cone as center and with an arbitrary radius. Or, to say the same thing another way, we take as the representative of each genus the spherical curve \(\lambda\) that is the central projection of any line \(l\) belonging to the genus. By projecting \(\lambda\) centrally onto a plane that is not parallel to the plane of \(l\), we can obtain every other line \(l'\) of the same genus as \(l\) or, if not that line itself, at least a line \(l''\) of the same species as \(l'\).

\SecKey{4-s4}§ 4. A conical surface is called a conical surface of the \(n\)th order if one plane, and hence every other plane, cuts it in a line of the \(n\)th order. We will call the section of a conical surface of the \(n\)th order by a sphere drawn with its vertex as center a spherical line of the \(n\)th order. It may therefore also be defined as the central projection of a plane line of the \(n\)th order onto the sphere. Since the different species of the same genus of plane lines are represented by one and the same spherical line, spherical lines of any order exhibit the same distinction between genera as plane lines of that order, but the spherical lines of a genus do not fall into species as plane lines do.

It may help to get some idea of the nature of spherical lines by first looking at those of the first two orders.

The spherical projection of any point \(\mathrm{P}\) in space consists of two points \(P\) and \(P'\), the points where a straight line through \(\mathrm{P}\) and the center \(\mathrm{O}\) of the sphere \NFolio{MB2}{94}cuts its surface. Now suppose the line to be projected is of the first order and so is a straight line, and let \(\mathrm{A}\) and \(\mathrm{B}\) denote its two points at infinity in opposite directions. As \(\mathrm{P}\) moves along this line from \(\mathrm{A}\) to \(\mathrm{B}\), \(P\) will trace one half and \(P'\) the other half of the great circle in which the sphere is cut by the conical surface with vertex \(\mathrm{O}\) and directrix \(\mathrm{AB}\), that is, by the plane \(\mathrm{OAB}\). A spherical line of the first order is therefore always a great circle. Notice also that the points where the two semicircles meet, or the endpoints of the diameter parallel to the straight line, are the projection of both \(\mathrm{A}\) and \(\mathrm{B}\), and thus of the point at infinity on the straight line.

To form an idea of the shape of a spherical line of the second order, we need only recall that for a conical surface whose directrix is any plane line of the second order, a plane can always be placed so that it cuts the surface in a circle, which can therefore itself be taken as the directrix. A conical surface with a circular base evidently cuts a sphere drawn with its vertex as center in two distinct curves, each of which closes on itself. One is the antipodal curve of the other, that is, it contains the antipodes of the other.

Thus, while there are three differently shaped species of plane lines of the second order, spherical lines of the same order have only the one form just described. This agrees with our earlier observation that the distinction between species disappears for spherical lines.

\SecKey{4-s5}§ 5. Let \(l\) be a plane curve and \(g\) a straight line drawn in its plane. Let \(\lambda\) and \(\gamma\) be the spherical projections of \(l\) and \(g\), so that \(\gamma\) is a great circle. If \(l\) is cut by \(g\) in \(m\) points, then since each point in the plane has two images on the sphere (cf. \Go{en-4-s4}{§ 4}), \(\lambda\) is cut by \(\gamma\) in \(2m\) points, opposite each other in pairs. If two intersections of \(l\) and \(g\) come together in a point of tangency, \(\lambda\) is touched by \(\gamma\) at the two antipodes that are the projections of the point of tangency. And if two infinitely close points of the curve \(l\) lie on a straight line \(g\) along with the third point immediately following them, so that the curve makes a turn there and the parts of \(l\) immediately preceding and \NFolio{MB2}{95}following those three points lie on opposite sides of \(g\), then the two antipodes on the sphere corresponding to this place will also be points of inflection of \(\lambda\) and will have \(\gamma\) as their common tangent. Likewise every node or double point, every cusp, etc., found on \(l\) will occur twice on \(\lambda\) as a point of the same kind.

From this, and from the fact that a plane line of the \(n\)th order is cut by a straight line drawn in its plane in \(n\), or \(n-2\), or \(n-4\), etc., points, we draw the following conclusion.

\emph{A spherical line of the \(n\)th order is cut by a great circle in \(2n\), or \(2n-4\), or \(2n-8\), etc., points, opposite each other in pairs. For each point of inflection or other special point a plane line of the \(n\)th order can have, there can be a pair of special points}\Fn{Here and in what follows, a pair of points on the sphere is always understood to mean only a pair of points opposite each other.} \emph{of the same kind on a spherical line of the \(n\)th order.}

\SecKey{4-s6}§ 6. As we saw in \Go{en-4-s4}{§ 4}, a line of the first order on the sphere is always a great circle, and a line of the second order is a system of two closed curves. Likewise every spherical line of higher order, or the spherical projection of a plane line of higher order, consists of one, two, or even more curves, each of which closes on itself. To show this, I start from the familiar rule that a plane algebraic line \(l\) does not come to an abrupt end at any finite place along its course. If its spherical projection \(\lambda\) were interrupted anywhere, it could therefore only be at a place \(A\) that corresponds, if I may put it this way, to the last point \(\mathrm{A}\) of an infinite branch of \(l\). But we see at once that there can be no interruption here either if we project \(l\), or equivalently \(\lambda\), from the center of the sphere onto another plane that is not parallel to the direction in which the infinite branch of \(l\) runs. Let \(l_1\) be this projection of \(l\) or \(\lambda\). If \(\lambda\) were interrupted at \(A\), \(l_1\) would have to be interrupted at \(\mathrm{A}_1\), the projection of \(\mathrm{A}\) or \(A\) onto the other plane. But since \(\mathrm{A}_1\) is a point at a finite distance along the course of \(l_1\), this contradicts the rule we started from.

A spherical curve that never breaks off must close on itself, unless, as is also \NFolio{MB2}{96}conceivable, it approaches another closed spherical curve or even a point asymptotically in infinitely many windings. But that cannot occur here, since we could then plainly draw a great circle so that it would cut the curve in infinitely many points, which is incompatible with the nature of a spherical curve of a given order.

\SecKey{4-s7}§ 7. What we have seen so far may already give some idea of the use of projecting plane algebraic lines onto the sphere. We strip them of their less essential properties. Their more essential properties, the ones the projected line has in common with all others of the same genus, stay the same. A plane line looks distorted and torn apart by the infinite branches it usually has, while the spherical curve lies whole and undivided on a finite surface. So it is much easier to see what goes together there than in the plane. Nor can the properties of a plane line that concern its infinite branches be counted among the more essential ones. For as we project the spherical curve back onto one plane or another, whatever parts of the curve happen to be hit by the great circle parallel to the plane of projection appear in the plane as infinite branches.

But another and especially clear advantage of looking at spherical curves is that, at least for lines of the second and third orders, it lets us determine the essentially different forms of these lines using only the proposition about the possible number of intersections of a spherical line with a great circle (\Go{en-4-s5}{§ 5}). The purely geometrical discussion that follows will justify this claim.

\ShortRule
\Head{\HeadMark{4-h354}{On the Fundamental Forms of Algebraic Lines in General}On the Fundamental Forms of Algebraic Lines in General}
\SecKey{4-s8}§ 8. According to \Go{en-4-s6}{§ 6} a spherical line of any order is either one curve that closes on itself or a system of several such curves. Since whenever \(P\) is a point of the spherical line, the antipode of \(P\) also lies on the \NFolio{MB2}{97}line, the different curves making up the system generally go together in pairs as curve and antipodal curve. But one of the curves may also coincide with its antipodal curve, as happens, for example, with a great circle. Let us call a curve that closes on itself in this way and contains the antipode of each of its points a \emph{single curve}. We will call a closed spherical curve distinct from its antipodal curve, taken together with the latter, a \emph{twin curve}. The two polar circles of the Earth together are an example.

\SecKey{4-s9}§ 9. The following properties of a single curve follow immediately from the definition we have just given.

1) If \(A\), \(B\), \(C\), \(\ldots\) are points of a single curve, and if, as we will always do in what follows, we denote the antipodes of points by the same letters with primes, then \(A'\), \(B'\), \(C'\), \(\ldots\) also lie on the curve. The portions of the curve from \(A\) to \(B\), from \(B\) to \(C\), etc., are equal and similar to the portions from \(A'\) to \(B'\), from \(B'\) to \(C'\), etc., respectively, but they can no more be made to coincide than a spherical triangle can be made to coincide with its antipodal triangle. If \(A\) is any special point of the curve, then \(A'\) is a special point of the same kind.

2) Any pair of antipodes on a single curve divides it into two halves that are equal and similar but are not congruent. The definition of a single curve imposes no dependence of any part of either half on any other part of that half. To form a single curve, then, let a point move from any point \(A\) on the sphere along any path on it to \(A'\). The sole restriction is that if \(A\) and \(A'\) are to be neither corners nor cusps of the curve, the directions of motion at departure from \(A\) and at arrival at \(A'\) must be directly opposite. This constructs one half of the single curve, and to get the whole curve we need only add the antipodal curve of this half.

3) If a single curve and a great circle are drawn on a sphere, any pair of antipodes of the curve, unless they are points of the circle itself, lie on opposite sides of it. From this and from the fact that both lines are closed, it follows that a single curve and \NFolio{MB2}{98}a great circle must have at least one pair of antipodes in common.

4) Imagine a point traveling along the curve from \(A\). Before reaching \(A'\), it meets the points \(B\), \(C\), \(D\), \(\ldots\), \(M\) of the curve in order, and so on the second half of its path from \(A'\) to \(A\) it meets the points \(B'\), \(C'\), \(D'\), \(\ldots\), \(M'\) in the same order. Assume further that these points are the only places where a great circle \(\mu\) crosses the curve. To fix our ideas, imagine the great circle \(\mu\) horizontal. Then if the arc \(AB\) is above \(\mu\), and consequently \(BC\) is below \(\mu\), \(CD\) above \(\mu\), and so on, the arcs \(A'B'\), \(B'C'\), \(C'D'\), etc., will lie alternately below and above \(\mu\). But for the arc \(A'B'\) to lie below \(\mu\), the immediately preceding arc \(MA'\) must lie above \(\mu\), just as \(AB\) itself does. This is plainly possible only if the number of crossing points \(B\), \(\ldots\), \(M\) between \(A\) and \(A'\) is even, equal to \(2m\), including zero. Accordingly the total number of crossing points \(A\), then \(B\), \(C\), \(\ldots\), \(M\), then \(A'\), then \(B'\), \(C'\), \(\ldots\), \(M'\) is
\[1+2m+1+2m=2(1+2m).\]

\emph{A great circle therefore crosses a single curve in one, three, five, etc., pairs of antipodes, in every case an odd number of pairs.}

\SecKey{4-s10}§ 10. If a great circle \(\mu\) touches a single curve at a point \(A\), it also touches it at the antipode \(A'\) of that point. Suppose \(A\) is no special point of the curve, so that the part \(ZA\) immediately before \(A\) (cf. \Go{en-fig-MB2_098.1}{Fig. 1}) and the part \(AB\) immediately after it lie on one side of \(\mu\). Then the arcs \(Z'A'\) and \(A'B'\) will also lie on the same side of \(\mu\) as each other, on the side opposite to \(ZA\) and \(AB\). The arcs \(ZAB\) and \(Z'A'B'\) face the great circle \(\mu\) with their convex sides and lie on different sides of it. So someone traveling on the sphere along the curve from \(A\) toward \(B\) and on through \(Z'\), \(A'\), \(B'\), and finally returning through \(Z\) to \(A\), will find, if they started at \(A\) with the great circle \(\mu\) and so the convex side of the curve to their left, that on their \NFolio{MB2}{99}spherical path at \(A'\) the great circle and thus the convex side of the curve are on their right. On the way from \(A\) to \(A'\) they must therefore have passed through at least one, or else three, five, etc., points at which the side of the curve that was convex before becomes concave, and conversely. In other words, they have passed through an odd number of points of inflection. And since just as many such points must lie on the way from \(A'\) to \(A\), we draw the following conclusion.

\Figs{\OneFig{MB2_098.1}{1}}
\emph{A single curve always has an odd number of pairs of antipodal points of inflection.}

But it cannot have just one pair, at least as long as we allow no nodes or cusps. For suppose the points \(W\) and \(W'\) of such a curve, which divide it into the two halves \(w\) and \(w'\), were its only pair of points of inflection. A point \(W\) (or \(W'\)) can be recognized as a point of inflection only by comparing the curvatures of the portions preceding and following it. Neither alone is enough. Thus it would be possible to draw a curve \(w\) (or \(w'\)) from a point \(W\) on the sphere to its antipode \(W'\) with no special points at all, which is impossible\Fn{To see why this is impossible, imagine a curve on the sphere from a point \(A\) to its antipode \(A'\), different from a semicircle and with no cusps or corners. The part of this curve nearest \(A\) turns its concave side toward \(A\). That is, if we draw a great circle through \(A\) and any of the immediately following points of the curve, call it \(B\), the arc \(AB\), which is less than a semicircle, has its element that meets the curve at \(B\) on the concave side of the curve. Likewise the part of the curve nearest \(A'\) is concave toward \(A'\) and hence convex toward \(A\). As we travel along the curve from \(A\) to \(A'\), we must therefore meet a point \(C\) where the curve, up to then concave toward \(A\), begins to become convex toward \(A\). Thus either \(C\) is a point of inflection, or, if \(C\) is an ordinary point of the curve, the great circle touching the curve there must meet \(A\) before the arc from \(C\) in the direction in which the curve runs has grown to a semicircle (cf. \Go{en-fig-MB2_099.2}{Fig. 2}). In the latter case the part of the curve immediately after \(C\) lies within the region of the sphere bounded by the curve arc \(ABC\) and the circular arc \(CA\), which excludes \(A'\). Thus to continue on to \(A'\) the curve must cross either the part \(ABC\) it has already traced or the circular arc \(CA\) somewhere. But the latter is plainly impossible without making a turn before crossing \(CA\). So it is also impossible to draw from \(A\) to \(A'\) a curve different from a semicircle with no cusp or corner, no point of inflection, and no intersection with itself, and thus no special point at all.}. \emph{For this reason and by the proposition above, a single} \NFolio{MB2}{100}\emph{curve in which there are no nodes or cusps must have at least three pairs of points of inflection.}

\Figs{\OneFig{MB2_099.2}{2}}
The following simple example shows that single curves without nodes or cusps really do exist with this small number (six) of points of inflection. Divide a great circle into six equal parts. From the first point of division to the second, from the second to the third, and so on, and finally from the sixth to the first, draw arcs of one and the same small circle, alternately on one side and the other of the great circle, each of them less than a semicircle if we wish. The six arcs will thus be equal to one another and form a closed curve without nodes or cusps, with the six points of division as points of inflection. Moreover, the curve will be a single curve, since the first arc is diametrically opposite the fourth, the second the fifth, and the third the sixth.

If a single curve has a pair of nodes or cusps, one pair of points of inflection suffices. For a node, like a cusp\Fn{Here and in what follows, a \emph{cusp} without further qualification always means a so-called cusp of the \emph{first kind}, for which the two arcs of the curve forming the cusp face each other with their convex sides. \NPar We may add here that a cusp of the \emph{second kind}, at which the convex side of one arc faces the concave side of the other, can only form on lines of the fourth or a higher order. For a tangent drawn to the first of those two arcs very close to the cusp itself cuts the other in two points, so that, taking the point of tangency as two points coming together, it has four points in common with the curve.}, may be thought of as formed by two points of inflection coming together, with the difference that the piece of curve between the two joined points of inflection remains of finite size in the case of the node and disappears in the case of the cusp (cf. \Go{en-fig-MB2_100.3}{Figs. 3} and \Go{en-fig-MB2_100.3}{3}*, where the letter \(W\) denotes the former points of inflection).

\Figs{\OneFig{MB2_100.3}{3}}
\Figs{\OneFig{MB2_100.3*}{3*}}
One way to get a curve of the last kind is to divide a great circle at \(A\), \(B\), \(A'\), \(B'\) into four \NFolio{MB2}{101}quadrants and draw two semicircles on one side of the great circle on \(AB\) and \(BA'\), and two on the other side on \(A'B'\) and \(B'A\). For the curve made up of these four semicircles will be a single curve, with cusps at \(B\) and \(B'\) and points of inflection at \(A\) and \(A'\).

\SecKey{4-s11}§ 11. There is little to add about twin curves. If \(A\) is a point on one of the two closed curves that form a twin curve, then \(A'\) lies on the other. An arc \(AB\) of one curve is equal and similar to the arc \(A'B'\) of the other, though it cannot be superimposed on it. The same holds for the two curves taken as wholes.

Further, since a great circle through \(A\) also meets \(A'\), and since a great circle either does not cross a closed spherical curve at all or crosses it at an even number of points, a great circle either does not cross a twin curve at all or crosses it at an even number of pairs of points. A great circle that touches one curve at \(A\) touches the other at \(A'\).

As for points of inflection, their number on a closed curve is even, including zero. For if someone starts at an ordinary point of the curve and walks all the way around it, then if they have the concave side to their right at the start, say, it will also be on their right at the end of their path, and they will consequently have made either no turns or an even number of turns. \emph{A twin curve, being a system of two equal and similar curves, therefore has no pairs of points of inflection or an even number of them.}

\SecKey{4-s12}§ 12. \Sp{Further Consequences}. 1) A great circle cuts a spherical line of even (odd) order in an even (odd) number of pairs of points (\Go{en-4-s5}{§ 5}). Since a great circle crosses a single curve in an odd number of pairs of points and a twin curve in an even number, \emph{the curves that make up a spherical line of odd order cannot all be twin curves. At least one of them must be a single curve, or else three, five, etc., in every case an odd number of them.} In the same way it is clear \emph{that single curves can occur only in even numbers among the curves of a spherical line of even order.} As for the number of twin curves, it \NFolio{MB2}{102}can be either even or odd in both cases. Here and in what follows, by the way, the even numbers always include zero.

2) A single curve has an odd number of pairs of points of inflection, and a twin curve has an even number. In a system made up of single and twin curves, the number of such pairs will therefore be odd or even according as the number of single curves is odd or even. Taken together with the preceding proposition, this gives us the result \emph{that a spherical line of odd order has an odd number of pairs of points of inflection, and one of even order has an even number of pairs.} Hence a line of odd order has at least one pair of points of inflection and, if it has no nodes or cusps, at least three pairs.

\SecKey{4-s13}§ 13. I cannot leave these general considerations about spherical lines without pointing out some of their consequences for plane algebraic lines, considered as projections of spherical ones.

Let \(\gamma\) denote one of the curves making up a spherical algebraic line, and take it first to be one of the two curves that form a twin curve. Imagine the curve traced by a point \(P\). Let \(\mathrm{P}\) be the central projection of \(P\) onto a particular plane, and \(c\) the curve traced by \(\mathrm{P}\) in the plane, hence the projection of \(\gamma\) onto it. Finally let \(\nu\) be the great circle of the sphere parallel to the plane. Now if, as is possible with a twin curve, the curve \(\gamma\) lies wholly on one side of the great circle \(\nu\) and never meets it, \(c\) is a plane curve confined to a finite region and closing on itself. If \(\gamma\) meets the circle \(\nu\) somewhere without crossing it, then when \(P\) reaches this place, \(\mathrm{P}\) moves away to infinity and returns to a finite distance from the same side of the plane. The curve \(c\) thus acquires two branches extending to infinity in the same direction. If \(\gamma\) meets the circle \(\nu\) and also crosses it, each time it does so two branches form in the plane that run off to infinity in opposite directions. The number of pairs of branches of the latter kind will be even, since \(\gamma\) is a closed curve and \(\nu\) crosses it in an even number of points. It will scarcely be necessary to add that \NFolio{MB2}{103}the other curve, which in combination with \(\gamma\) forms the twin curve, gives the same projection \(c\) as \(\gamma\) itself.

Things are different if \(\gamma\) is one of the single curves of the spherical line. Let \(K\) then be the point of \(\gamma\) where \(P\) starts to trace the curve. This point and its antipode \(K'\) divide \(\gamma\) into two halves, each with the same projection as the other, just as the projections of \(K\) and \(K'\) are one and the same point, which we will denote by \(\mathrm{K}\). Since each of the two halves of \(\gamma\) crosses the circle \(\nu\) in an odd number of points (\Go{en-4-s9}{§ 9}), the curve \(c\), as the image of such a half, must contain an odd number of pairs of branches extending to infinity in opposite directions.

\SecKey{4-s14}§ 14. Just as a spherical algebraic line consists of one, two, or more curves, which may be single or twin curves, so a plane algebraic line, since it can always be viewed as the projection of a spherical one, is either one curve or a system of several. In light of what we saw in \Go{en-4-s13}{§ 13}, it is easy, at least in general, to break a plane line down into its individual curves and to determine for each one whether the spherical curve of which it is the projection is single or twin. Start at an arbitrary point \(\mathrm{K}\) on a plane line and travel along it. Each time you reach the last point (\Go{en-4-s6}{§ 6}) of an infinite branch, jump to the last point of the corresponding branch parallel to it, and follow this second branch back into the finite part of the plane. You will finally return to \(\mathrm{K}\), and the path you have traveled will be one of the individual curves making up the line. On the sphere, a single or twin curve will correspond to it, according as the number of pairs of infinite branches whose branches point in opposite directions is odd or even. Or, to put it another way, count those jumps in which the two points you jump between lie in opposite directions. The spherical curve is single or twin according as this count is odd or even.

Lines of the second order already give us an example. A point moving along the ellipse traverses it without a single jump. For the parabola \NFolio{MB2}{104}there is one jump, which does not count here because the last points of the two branches of this curve lie in the same direction. The hyperbola consists of two distinct halves, each with two infinite branches. These extend in opposite directions in pairs, one branch from each half. Let \(\mathrm{A}\) and \(\mathrm{B}\) be the last points of the two branches of one half, and \(\mathrm{A}'\) and \(\mathrm{B}'\) the opposite last points of the other half, respectively. Now start at an arbitrary point \(\mathrm{K}\) of the first half and go as far as \(\mathrm{B}\). Then jump from \(\mathrm{B}\) to \(\mathrm{B}'\) into the other half, travel all the way along it from \(\mathrm{B}'\) to \(\mathrm{A}'\), and then jump from \(\mathrm{A}'\) to \(\mathrm{A}\) back into the first half and go along it from \(\mathrm{A}\) to \(\mathrm{K}\). You have thus traversed the entire hyperbola, making two infinite jumps between opposite directions. Each of the three forms of a line of the second order must therefore appear on the sphere as a twin curve (cf. \Go{en-4-s4}{§ 4}).

\SecKey{4-s15}§ 15. To make the relations between plane and spherical curves even plainer, we will extend the idea of closed plane curves to include curves with infinite branches, provided only that their spherical projections are closed curves. If we also call a closed plane curve \Sp{a curve of the first} or \Sp{of the second kind} according as its projection on the sphere is a single or a twin curve, we can state the following propositions on the strength of the foregoing.

1) Every straight line drawn in the plane of a curve of the first (second) kind crosses it at an odd (even) number of points. The curve therefore has an odd (even) number of pairs of infinite branches running in opposite directions\Fn{Each pair of such branches shows that the curve crosses the straight line at infinity in its plane, or, on the sphere, that it crosses the great circle \(\nu\) (\Go{en-4-s13}{§ 13}).}, and it has an odd (even) number of points of inflection.

Since these propositions exclude the other cases, they also hold conversely, so the presence of any one of the three properties just mentioned implies the presence of the other two in each case. For example, a closed curve with an odd (even) number of pairs of opposite branches has an odd (even) number of points of inflection.

2) Among the curves that make up a plane algebraic line \NFolio{MB2}{105}of odd (even) order, there is an odd (even) number of curves of the first kind. From this it follows, just as in \Go{en-4-s12}{§ 12}, 2, that a plane line of odd (even) order has an odd (even) number of points of inflection and, more generally, has the same three properties stated in the preceding proposition for curves of the first (second) kind.

Finally, when counting the points where a straight line in the plane of a plane curve crosses it, and when counting the points of inflection, we must remember the points at infinity. Otherwise the propositions in 1) and 2) would cease to hold in general. If the straight line drawn is parallel to a pair of infinite branches of the curve, it has a point at infinity in common with the curve. It also crosses the curve at that point if the two branches lie on opposite sides of the straight line when they go in the same direction, or on the same side when they go in opposite directions. We can recognize a point of inflection at infinity by the fact that two branches extending to infinity in opposite directions lie on one and the same side of their common straight asymptote, the tangent at the point of inflection. But the tangent as well as the point of inflection can also lie at infinity. In this case the two opposite branches are parabolic in shape, where before they were hyperbolic, and lie on the same side of every straight line drawn parallel to them in the plane.

The reader can easily verify these claims by projecting the curve onto the sphere, starting with the hemisphere facing the plane of the curve, bounded by the great circle \(\nu\) (\Go{en-4-s13}{§ 13}). The spherical image of a point \(\mathrm{Q}\) at infinity in the plane is a point \(Q\) on the circle \(\nu\), and the image of a straight line \(a\) in the plane directed toward \(\mathrm{Q}\) is a great circle \(\alpha\) through \(Q\). If \(a\) lies at infinity in the plane, \(\alpha\) coincides with \(\nu\). Thus the image of a hyperbolic branch that has the straight line \(a\) at a finite distance as its asymptote is an arc ending at \(Q\) and touched there by \(\alpha\), and a parabolic branch directed toward \(\mathrm{Q}\) appears on the sphere as an arc ending at \(Q\) and touched there by \(\nu\). Finally add to the curve so constructed on one hemisphere its antipodal curve on the other \NFolio{MB2}{106}half. You can then see how the whole curve behaves where it meets \(\nu\) and will find the claims above confirmed.

\ShortRule
\Head{\HeadMark{4-h389}{Geometrical Derivation of the Fundamental Forms of Spherical Lines of the Third Order}Geometrical Derivation of the Fundamental Forms of Spherical Lines of the Third Order}
\SecKey{4-s16}§ 16. Let us now apply the foregoing general considerations about algebraic lines to lines of the third order. We will try to determine the number and nature of the curves making up a line of this order, and so to find the different fundamental forms of the line itself, as far as this can be done without calculation. I think there is no need to begin with a similar investigation of lines of the second order. The considerations below on lines of the third order will make it clear enough how to prove in a similar way that a spherical line of the second order is one twin curve (\Go{en-4-s4}{§ 4}) without any special points.

As a criterion for a spherical line of the third order in the investigation that follows, we will use the proposition \emph{that such a line}, which for short we will now denote by \(\lambda\), \emph{is cut by a great circle in three pairs of points or in one pair. Hence a great circle touching it in one pair of points cuts it in a second pair and cannot touch it in a second pair. In the special case where the great circle touches the line \(\lambda\) at a pair of points of inflection, nodes, or cusps, it has no second pair of points in common with it.}

\SecKey{4-s17}§ 17. Since \(\lambda\) is a line of odd order, according to \Go{en-4-s12}{§ 12}, 1, the curves of which it is made up include one, three, five, etc., single curves. But \(\lambda\) can have no more than one single curve. Call it \(\varepsilon\). For since a great circle always crosses a single curve in an odd number of pairs of points (\Go{en-4-s9}{§ 9}), a great circle drawn through two pairs of points of the curve \(\varepsilon\) meets it at a third pair. It would also meet a \NFolio{MB2}{107}second single curve belonging to \(\lambda\) in at least one pair of points, the fourth pair, in contradiction to the criterion above.

If we assume for now that no nodes or cusps occur in the single curve \(\varepsilon\) belonging to \(\lambda\), then according to \Go{en-4-s10}{§ 10} \(\varepsilon\) has at least three pairs of points of inflection, or five, or seven, and so on. Our criterion, however, will again let us show that \(\varepsilon\) cannot have more than three pairs of such points.

For suppose the curve \(\varepsilon\) has five pairs, and call five points of inflection, in the order in which they follow one another, \(A\), \(B\), \(C\), \(D\), \(E\), so that the five others in the same order are \(A'\), \(\ldots\), \(E'\). Draw a great circle \(\nu\) touching the curve at \(A\) and \(A'\) and project the curve onto a plane parallel to \(\nu\). Let \(\mathrm{B}\), \(\mathrm{C}\), \(\ldots\) be the projections of \(B\) and \(B'\), \(C\) and \(C'\), etc., and let \(e\) be the projection of \(\varepsilon\) itself. Since \(\nu\) touches \(\varepsilon\) at the pair of points of inflection \(A\), \(A'\), the plane curve \(e\) has two opposite parabolic branches that lie on the same side of any straight line \(a\) parallel to them in the plane of the curve (\Go{en-4-s15}{§ 15}). It has no other infinite branches, since otherwise \(\varepsilon\) would be met by \(\nu\) at points besides \(A\) and \(A'\), contrary to the criterion. The curve \(e\) therefore continues without interruption from the last point of one parabolic branch to the last point of the other, making turns at \(\mathrm{B}\), \(\mathrm{C}\), \(\mathrm{D}\), \(\mathrm{E}\) along the way. We will imagine the last elements of the two branches, and thus also the straight line \(a\) parallel to them, as horizontal, and picture the side of \(a\) on which the branches lie as the lower side. Let us also suppose that the straight line is placed so that the four points of inflection \(\mathrm{B}\), \(\ldots\), \(\mathrm{E}\) all fall above it. It then cuts \(e\), but in only two points, because it already has its point at infinity in common with \(e\). Let \(\mathrm{A}_1\) and \(\mathrm{A}_2\) be the two points of intersection, which together with the four points of inflection form the sequence \(\mathrm{A}_1\mathrm{BCDEA}_2\) in that order. Let \(\mathrm{A}_1\) lie on the left and \(\mathrm{A}_2\) on the right.

Since the curve \(e\) rises above the straight line \(a\) at \(\mathrm{A}_1\) and sinks back down to it at \(\mathrm{A}_2\), it will have one or more high points between \(\mathrm{A}_1\) and \(\mathrm{A}_2\). But it cannot have more than one. For suppose it had two high points \(\mathrm{F}\) and \(\mathrm{G}\) (cf. \Go{en-fig-MB2_108.4}{Fig. 4}). Draw a tangent \(f\) at the lower one, say \(\mathrm{F}\). This tangent would be horizontal and would have \(\mathrm{G}\) above it. On its way from \(\mathrm{F}\) to \(\mathrm{G}\), the curve at first descends below \(f\) as it leaves \(\mathrm{F}\), so it would have to rise again above \(f\) \NFolio{MB2}{108}to \(\mathrm{G}\), and then pass back through \(f\) in order to meet the lower horizontal line \(a\) at \(\mathrm{A}_2\) (or at \(\mathrm{A}_1\)). The tangent \(f\) drawn to the curve at \(\mathrm{F}\) would therefore cut it in two more points, contrary to the criterion. The two high points cannot be at the same height either, for then the tangent drawn at one would also touch the curve at the other.

\Figs{\OneFig{MB2_108.4}{4}}
We can now show further that at least one of the tangents drawn to the curve \(e\) between \(\mathrm{B}\) and \(\mathrm{C}\) must be horizontal, and so the arc \(\mathrm{BC}\) must have at least one high or low point. For suppose otherwise (cf. \Go{en-fig-MB2_108.4}{Fig. 4}*). Draw a straight line \(t\) touching the curve \(e\) at \(\mathrm{B}\) itself, and turn it in such a way that it stays in contact with \(e\) while the point of tangency moves from \(\mathrm{B}\) to \(\mathrm{C}\). Because \(\mathrm{B}\) is a point of inflection, the straight line \(t\) in its initial position has three consecutive points in common with \(e\). As \(t\) then turns, two of these three points, remaining together and forming the point of tangency, move from \(\mathrm{B}\) to \(\mathrm{C}\), while the third point common to \(e\) and \(t\) proceeds in the opposite direction, from \(\mathrm{B}\) toward \(\mathrm{A}_1\), and perhaps even beyond \(\mathrm{A}_1\) along the left infinite branch. It cannot reach the last point of the branch, however, since by assumption none of the tangents from \(\mathrm{B}\) to \(\mathrm{C}\) is horizontal, and thus none is parallel to the direction of the branch at its last point. Nor can this third point return to \(\mathrm{B}\), because the arc \(\mathrm{BC}\) is concave toward one and the same side, and so no tangent to \(\mathrm{BC}\) can meet \(\mathrm{B}\) except the tangent at \(\mathrm{B}\) itself. The tangent \(t\) after turning as far as \(\mathrm{C}\) would therefore meet the left branch at a point lying in the direction from \(\mathrm{B}\) toward \(\mathrm{A}_1\). But since \(\mathrm{C}\) is a point of inflection, this contradicts the criterion.

\Figs{\OneFig{MB2_108.4*}{4*}}
This contradiction disappears if the arc \(\mathrm{BC}\) has at least one high or low point between its endpoints. But if it had a low point \(\mathrm{T}\), a tangent drawn at \(\mathrm{T}\), which would therefore be horizontal, would have to cut the curve \(e\) between \(\mathrm{A}_1\) \NFolio{MB2}{109}and \(\mathrm{T}\), because \(\mathrm{A}_1\) is lower than \(\mathrm{T}\). For the same reason the tangent would have to meet \(e\) once more between \(\mathrm{T}\) and \(\mathrm{A}_2\), contrary to the criterion. The arc \(\mathrm{BC}\) thus has to have a high point and can have no low point.

In exactly the same way, the arc \(\mathrm{DE}\) must also have a high point. All we need to do in the preceding arguments is to exchange \(\mathrm{A}_1\), \(\mathrm{B}\), \(\mathrm{C}\) with \(\mathrm{A}_2\), \(\mathrm{E}\), \(\mathrm{D}\), and the left branch with the right. But then the curve would have two high points, contrary to what was proved above. So the supposition that the curve \(e\) has five points of inflection must be wrong, and still less can it have seven or more.

Thus the spherical curve \(\varepsilon\) also has just three pairs of points of inflection, though two of them, as we have already observed (\Go{en-4-s10}{§ 10}), can come together in a pair of nodes or cusps. Reasoning based on the geometry of position like that used above would also give a direct proof that if the curve \(\varepsilon\) has a pair of nodes or cusps and a pair of points of inflection, it can have no further special points of this sort. Moreover, it cannot happen that all three pairs of points of inflection in \(\varepsilon\) unite in a single pair of points. Otherwise the curve would have to run from one of these points to the other, opposite point without turning or crossing itself, which is impossible by \Go{en-4-s10}{§ 10}.

\SecKey{4-s18}§ 18. It remains to examine whether and when a line of the third order \(\lambda\) can have a twin curve in addition to the single curve \(\varepsilon\) that it must have in any case. We see at once that it cannot have two or more, since a twin curve always has an even number of pairs of points in common with a great circle (\Go{en-4-s11}{§ 11}). Thus if there were two twin curves, a great circle drawn through one pair of points on each would meet the curves in at least two more pairs, making at least four pairs in all, contrary to \Go{en-4-s16}{§ 16}. For the same reason, we see that a twin curve belonging to \(\lambda\), if such a curve is possible for \(\lambda\) at all, must not be met by any great circle in more than two pairs of points. So it must have no points of inflection, nodes, or cusps. Each of the two curves that form it must lie entirely on one and the same side of a great circle that touches the twin curve in a pair of points, and the two must therefore lie \NFolio{MB2}{110}on different sides of it. Finally, neither the single curve \(\varepsilon\) itself nor any great circle drawn tangent to \(\varepsilon\) may meet the twin curve, and so the two individual curves of the twin curve must lie on opposite sides of the single one.

Now if the single curve \(\varepsilon\) has three distinct pairs of points of inflection, a twin curve is possible as well, though it does not always occur. To see how this is possible, if only in a very extreme case, draw a great circle \(\alpha\) through two pairs of points of \(\varepsilon\). It will meet \(\varepsilon\) in a third pair. Let us suppose that all the remaining points of \(\varepsilon\) lie very near \(\alpha\) and that all great circles drawn tangent to \(\varepsilon\) also make very small angles with \(\alpha\). This would be so, for example, if in the example of \Go{en-4-s10}{§ 10} the arcs drawn alternately to one side and the other of the six equal parts of a great circle were all very flat, parts of a small circle differing only slightly from a great circle. Any great circle drawn through a pair of points near the poles of \(\alpha\) will then cut \(\varepsilon\) in only one pair of points. Now suppose that the two individual curves of the twin curve have no special points and are very small, say two small circles of very small diameter, and that one of them lies very close to one pole of \(\alpha\) and consequently the other just as close to the other pole. Then, as required, no great circle will be able to cut the line \(\lambda\) made up of \(\varepsilon\) and the twin curve in more than three pairs of points.

If, on the other hand, the single curve \(\varepsilon\) has only one pair of points of inflection and a pair of nodes or cusps in place of the other two pairs, it cannot be combined with a twin curve. For since two points of the curve are united in a node, a great circle drawn through the pair of nodes will always cut \(\varepsilon\) in another pair of points. So if there were also a twin curve, a great circle drawn through a pair of points of the latter and through the pair of nodes of \(\varepsilon\) would meet both the twin curve and \(\varepsilon\) in another pair of points each, contrary to our criterion. And what we said about nodes applies word for word to cusps.

\SecKey{4-s19}§ 19. Given all this, and observing further that the two individual curves of a twin curve can contract to two isolated points, every line of the third order \NFolio{MB2}{111}has one of the five forms below. Such a line consists either

1) of a single curve with three pairs of points of inflection and a twin curve without special points, or

2) of a single curve with three pairs of points of inflection and an isolated pair of points, or it is

3) just a single curve with three pairs of points of inflection, or

4) a single curve with a pair of points of inflection and a pair of nodes, or

5) a single curve with a pair of points of inflection and a pair of cusps.

Whether the algebraic equation of spherical lines of the third order also allows them to have all five forms that the criterion we have so often used allows on its own is a question that can be settled only by calculation. All that is certain for now is that such a line can have no form outside those five. In particular, it always has at least one pair of points of inflection, and if it has two pairs it has a third, but no more. The investigation that follows will also convince us that the five forms we have found really do arise algebraically.

To this end I will use the algorithm I published in my paper ``über eine neue Behandlungsweise der analytischen Sphärik''\Fn{Cf. Abhandlungen, herausgegeben von der Fürstlich Jablonowski'schen Gesellschaft, Leipzig, 1846, or pp. 1--54 of the present volume.}. Since I cannot assume that everyone reading this paper has seen that one, I will first explain the basis and the nature of my spherical algorithm so far as we need it here. To be as brief as possible, I will derive it from the first principles of equilibrium, where I used geometrical principles in that paper. We can think of its formulas, if we like, as symbols for those principles of equilibrium.

\ShortRule
\NFolio{MB2}{112}\Head{\HeadMark{4-h414}{The Spherical Algorithm}The Spherical Algorithm}
\SecKey{4-s20}§ 20. 1) Let \(A\), \(B\), \(\ldots\) be points on the surface of a sphere whose center is \(O\), and let \(a\), \(b\), \(\ldots\) be any numbers. Then let
\[aA,\quad bB,\quad \ldots\]
denote forces acting on \(O\), which we imagine is free to move, in the directions \(OA\), \(OB\), \(\ldots\), with strengths in the ratios of the numbers \(a\), \(b\), \(\ldots\).

The equation
\[aA+bB+\ldots=0\tag{\emph{a}}\]
is to express that the forces \(aA\), \(bB\), \(\ldots\) balance one another. The equation
\[aA+bB+\ldots=pP\tag{\emph{b}}\]
is to express that the force \(pP\) is the resultant of the forces \(aA\), \(bB\), \(\ldots\). The equation
\[aA+bB+\ldots=pP+qQ+\ldots\tag{\emph{c}}\]
is to express that the forces \(aA\), \(bB\), \(\ldots\) together have the same effect as the forces \(pP\), \(qQ\), \(\ldots\) together.

2) Two equal forces in opposite directions can also be thought of as having the same direction, with strengths equal in absolute value and opposite in sign. So if there are one or more negative terms in equations (\emph{a}), (\emph{b}), (\emph{c}), where until now we have tacitly treated all the numbers expressing strengths as positive, the forces represented by them are to be counted as equal to forces with positive strengths of the same size and with opposite directions. We can therefore change the minus sign of a term to a plus sign, or conversely, if we like, provided that at the same time we replace the point occurring in the term by its antipode. For example, \(\mp aA\) means the same as \(\pm aA'\) (\Go{en-4-s9}{§ 9}, 1).

3) In equations (\emph{a}), (\emph{b}), and (\emph{c}), only the ratios among the coefficients \(a\), \(b\), \(\ldots\), \(p\), \(q\), \(\ldots\) matter. Their absolute values do not, so each equation still holds if all its terms are multiplied or divided by one and the same number. It is a familiar rule of statics that if two or more systems of \NFolio{MB2}{113}forces are each separately in equilibrium, then the forces from all the systems together also balance one another. From this rule and others like it, it further follows that we can add two or more equations like (\emph{a}), (\emph{b}), (\emph{c}), subtract one from another, move terms from one side of the equals sign to the other with opposite signs, and in general perform all algebraic operations on these equations in which the individual terms keep the form given above and thus remain points with numerical coefficients.

4) Two forces acting on \(O\) have the same effect if and only if they have the same direction and equal strengths. From the equation
\[aA=pP\]
we therefore conclude either that \(P\) and \(A\) are the same point and \(p=a\), or that \(P\) is the antipode of \(A\) and \(p=-a\).

5) From the equation
\[aA+bB=pP\]
we conclude by the parallelogram of forces that the three straight lines \(OA\), \(OB\), \(OP\) lie in one plane. If we construct a parallelogram in this plane with two sides on \(OA\) and \(OB\) and one diagonal on \(OP\), those two sides and that diagonal are in the ratios of the numbers \(a\), \(b\), \(p\). To say the same thing another way, in a coordinate system in the plane \(OAB\) with axes in the directions \(OA\) and \(OB\), the coordinates of the point \(P\), which also lies in this plane, and the distance of \(P\) from the coordinate origin \(O\) are proportional to the numbers \(a\), \(b\), \(p\). Or, once more in other words, the points \(A\), \(B\), \(P\) lie on a great circle in such a way that
\[\sin PB:\sin AP:\sin AB=a:b:p,\]
where the arcs from \(P\) to \(B\), from \(A\) to \(P\), and from \(A\) to \(B\) are to be reckoned in one and the same sense.

6) Likewise, by the parallelepiped of forces, and supposing that \(A\), \(B\), \(C\) do not lie on a great circle, it follows from the equation
\[aA+bB+cC=pP\]
that \(a\), \(b\), \(c\) are in the same ratios as the coordinates of \(P\) with respect to three axes in the directions \(OA\), \(OB\), \(OC\), and that, in \NFolio{MB2}{114}the same proportion, the coefficient \(p\) corresponds to the distance of \(P\) from the coordinate origin \(O\), that is, to the radius of the sphere.

The relative positions of the points \(A\), \(B\), \(C\), \(P\) thus determine the ratios among \(a\), \(b\), \(c\), \(p\) unambiguously. Conversely, if the points \(A\), \(B\), \(C\) and the ratios among their coefficients \(a\), \(b\), \(c\) are given, two opposite points on the sphere are unambiguously determined. They are the intersections \(P\) and \(P'\) of the sphere with a straight line through \(O\) placed so that, with \(OA\), \(OB\), \(OC\) as axes, the coordinates of every point of the line are in the ratios of \(a\), \(b\), \(c\).

7) As we thus refer all points \(P\) on the sphere to three points \(A\), \(B\), \(C\) that lie on no one great circle, let us call these last three points the \Sp{fundamental points}, the three great circles \(BC\), \(CA\), \(AB\) drawn through the three pairs the \Sp{fundamental circles}, and the triangle \(ABC\) they form the \Sp{fundamental triangle}.

The sum
\[aA+bB+cC\]
in which the coefficients \(a\), \(b\), \(c\) are the coordinates of \(P\) with \(OA\), \(OB\), \(OC\) as axes, or stand for quantities proportional to these coordinates, and which determines both the point \(P\) and its antipode \(P'\), shall be called the \Sp{expression} for the pair of points \(P\), \(P'\), or, for short, for the point \(P\), with \(P\) understood to include its antipode. Only the sign of its coefficient \(p\) tells us which of the two points is meant. Simply to indicate that \(aA+\ldots\) is the expression for \(P\) (and its antipode), we will omit \(p\), use the sign (\(\equiv\)), and write
\[aA+bB+cC\equiv P\]
instead of
\[=pP\text{ or }=-pP'.\]

If one of the three coefficients of the expression, say \(c\), is zero, so that
\[P\equiv aA+bB\]
then \(P\) lies on the fundamental circle \(AB\) (5). If two coefficients are both zero, say \(b\) and \(c\), then \(P\) coincides with \(A\) (4). It is clear that these propositions also hold conversely.

8) Now let \(x\), \(y\), \(z\) be the coefficients of \(A\), \(B\), \(C\), and \(\alpha\), \(\beta\) the values of the ratios \(x:z\), \(y:z\). If these values \NFolio{MB2}{115}are given, so is the point \(P\) expressed by \(xA+yB+zC\). For
\[\frac{x}{z}=\alpha\text{ and }\frac{y}{z}=\beta\]
are the equations of the straight line \(OP\) when \(OA\), \(OB\), \(OC\) are taken as the axes for \(x\), \(y\), \(z\). But if only an equation \(\beta=f(\alpha)\) relating \(\alpha\) and \(\beta\) is given, so that different values of \(\alpha\) always correspond to different values of \(\beta\), then all the straight lines that arise in this way form a conical surface with vertex \(O\), whose equation
\[\frac{y}{z}=f\left(\frac{x}{z}\right)\tag{\emph{d}}\]
is thus a homogeneous equation in \(x\), \(y\), \(z\). All the points expressed by \(xA+\ldots\) form a spherical curve, which is precisely the intersection of the sphere with that conical surface.

\emph{The expression \(xA+yB+zC\) in combination with a homogeneous equation in \(x\), \(y\), \(z\) therefore always represents a spherical curve, the curve in which the sphere is cut by the conical surface represented by the same equation when the coordinates \(x\), \(y\), \(z\) in it are referred to \(OA\), \(OB\), \(OC\) as axes.}

9) If the homogeneous equation (\emph{d}) is algebraic and of degree \(n\) after the fractions have been cleared, so that in each of its terms the sum of the exponents of \(x\), \(y\), \(z\) equals \(n\), then the conical surface it expresses belongs to the \(n\)th order, and so (\Go{en-4-s4}{§ 4}) does the spherical curve represented by the same equation.

The general form of a homogeneous equation of the first degree is
\[ax+by+cz=0.\]
The conical surface it expresses is a plane containing \(O\), so that the spherical curve is a great circle (\Go{en-4-s4}{§ 4}). For \(x=0\) we get
\[y:z=-c:b.\]
With this the expression \(xA+yB+zC\) becomes \(cB-bC\). In other words, the great circle whose equation is
\[ax+by+cz=0\]
\NFolio{MB2}{116}cuts the fundamental circle \(BC\) at the point with expression
\[cB-bC.\]
In the same way,
\[aC-cA\text{ and }bA-aB\]
are found to be the expressions for the intersections of the great circle with the fundamental circles \(CA\) and \(AB\).

If the constant \(a=0\), the last two expressions reduce to \(-cA\) and \(bA\). That is, the great circle with equation
\[by+cz=0\]
passes through the fundamental point \(A\) and cuts the fundamental circle \(BC\) at the point \(cB-bC\).

If in addition \(b=0\), this last intersection then \(\equiv B\). That is, the great circle with equation
\[z=0\]
is the fundamental circle \(AB\) itself. Similarly,
\[x=0\text{ and }y=0\]
are the equations of the fundamental circles \(BC\) and \(CA\).

10) The convenience of our spherical algorithm is particularly clear when we pass from one fundamental triangle or coordinate system to another. Suppose a homogeneous equation in \(x\), \(y\), \(z\) is given as the equation of a spherical curve with respect to the fundamental points \(A\), \(B\), \(C\), and we want to find its equation with respect to three other fundamental points \(A_1\), \(B_1\), \(C_1\). Let the new fundamental points be expressed in terms of the old ones as follows.
\[\left\{\begin{aligned}A_1&=aA+bB+cC,\\ B_1&=a'A+b'B+c'C,\\ C_1&=a''A+b''B+c''C,\end{aligned}\right.\tag{\emph{e}}\]
Taking the radius of the sphere as 1, \(a\), \(b\), \(c\) are the coordinates of \(A_1\), etc., with respect to \(OA\), \(OB\), \(OC\) as axes. Further, let \(t\), \(u\), \(v\) be three variables depending on the variables \(x\), \(y\), \(z\) and the constants \(a\), \(b\), \(c\), \(a'\), \(\ldots\), \(c''\) so that
\[\left\{\begin{aligned}at+a'u+a''v&=x,\\ bt+b'u+b''v&=y,\\ ct+c'u+c''v&=z.\end{aligned}\right.\tag{\emph{f}}\]
\NFolio{MB2}{117}If we multiply the three equations (\emph{e}) in order by \(t\), \(u\), \(v\) and then add them, we get
\[tA_1+uB_1+vC_1=xA+yB+zC.\]

Thus when \(t\), \(u\), \(v\) depend on \(x\), \(y\), \(z\) in the way expressed by (\emph{f}), the expressions \(tA_1+\ldots\) and \(xA+\ldots\) give the same points on the sphere. All we need to do, then, is substitute the values of \(x\), \(y\), \(z\) from (\emph{f}) into the given equation of the curve. The resulting homogeneous equation in \(t\), \(u\), \(v\) will represent the same curve referred to \(A_1\), \(B_1\), \(C_1\) as fundamental points.

For example, \(x=0\) was the equation of the fundamental circle \(BC\). So
\[at+a'u+a''v=0\]
is the equation of the great circle \(BC\) referred to \(A_1\), \(B_1\), \(C_1\), and likewise
\[bt+b'u+b''v=0\]
is the equation of the great circle \(CA\), and so on.

\ShortRule
\Head{\HeadMark{4-h436}{Analytical Derivation of the Fundamental Forms of Spherical Lines of the Third Order}Analytical Derivation of the Fundamental Forms of Spherical Lines of the Third Order}
\SecKey{4-s21}§ 21. Using the calculus we have just explained, we will now try to find what different forms the equation of a spherical line of the third order allows. Of the properties we found geometrically, we will at first use only the proposition that the line always has at least one point of inflection\Fn{We say one point of inflection in place of a \Sp{pair} of points of inflection since, as we have already mentioned (\Go{en-4-s20}{§ 20}, 7), each point of the curve is now understood to include its antipode, which is also a point of the curve.}.

The general equation of a spherical line of the third order is
\[\begin{aligned} ax^{3}+by^{3}+cz^{3}&+fy^{2}z+gz^{2}x+hx^{2}y \\ &+iyz^{2}+kzx^{2}+lxy^{2}+mxyz=0. \end{aligned}\tag{A}\]

We can simplify this equation a little without losing any generality by placing the fundamental triangle \(ABC\) \NFolio{MB2}{118}so that \(B\) falls on the one point of inflection that the curve necessarily has, and \(AB\) touches it there. In other words, the point \(B\) and two points of \(AB\) immediately next to it belong to the curve.

Now for the points common to the curve and the fundamental circle \(AB\) we have \(z=0\) (\Go{en-4-s20}{§ 20}, 7), and hence
\[ax^{3}+by^{3}+hx^{2}y+lxy^{2}=0.\tag{a}\]

The points themselves are expressed by \(xA+yB\) once the three values of the ratio \(x:y\) that follow from (\emph{a}) have been substituted in turn.

If \(B\) is to be one of these three points, and the curve is thus to pass through \(B\), then since the expression \(xA+yB\) reduces to \(B\) only for \(x=0\), equation (\emph{a}) must be satisfied when we set \(x=0\), so we must have the constant \(b=0\). This indeed reduces (\emph{a}) to
\[ax^{3}+hx^{2}y+lxy^{2}=0\]
whose left side contains the factor \(x\). Dividing it out gives the equation
\[ax^{2}+hxy+ly^{2}=0\tag{b}\]
and solving this equation gives the other two intersections of the curve with \(AB\).

If another of them is to fall at \(B\), so that the curve passes through \(B\) and is touched there by \(AB\), then for the same reason as before we must have \(l=0\). This turns (\emph{b}) into the equation
\[ax^{2}+hxy=0\]
which again contains the factor \(x\). After dividing it out, we get for the remaining intersection of the curve with \(AB\)
\[ax+hy=0.\tag{c}\]

So if this last intersection is also to be identical with \(B\), as required, we must in addition set \(h=0\), making each of the coefficients of \(y^{3}\), \(xy^{2}\), and \(x^{2}y\) in (\emph{A}) equal to zero.

When the fundamental triangle is placed relative to a line of the third order so that \(B\) falls on a point of inflection of the line and \(AB\) touches it there, the line's general equation is therefore
\[ax^{3}+cz^{3}+fy^{2}z+gz^{2}x+iyz^{2}+kzx^{2}+mxyz=0\]
\NFolio{MB2}{119}which we can also write as
\[[fy^{2}+(mx+iz)y]z+ax^{3}+kzx^{2}+gz^{2}x+cz^{3}=0\tag{\emph{B}}\]
an equation that can be simplified further by the considerations that follow.

\SecKey{4-s22}§ 22. Let \(P'\) (cf. \Go{en-fig-MB2_119.5}{Fig. 5}) be any point of the curve and let its expression be
\[p'P'=x'A+y'B+z'C\tag{\emph{a}}\]
so that \(x'\), \(y'\), \(z'\) when substituted for \(x\), \(y\), \(z\) satisfy equation (\emph{B}). Since the equation is quadratic in \(y\), when we set
\[x=x'\text{ and }z=z'\]
in it, we find a second value \(y''\) of \(y\) satisfying the equation besides \(y'\). Let \(P''\) be the corresponding point of the curve, so that
\[p''P''=x'A+y''B+z'C.\tag{\emph{b}}\]

\Figs{\OneFig{MB2_119.5}{5}}
From (\emph{a}) and (\emph{b}) it follows that
\[p'P'-p''P''=(y'-y'')B\tag{\emph{c}}\]
and on setting
\[p'P'+p''P''=qQ\tag{\emph{d}}\]
we get
\[qQ=2x'A+(y'+y'')B+2z'C.\tag{\emph{e}}\]

But by equation (\emph{B}), which is quadratic in \(y\), we have
\[y'+y''=-\frac{mx'+iz'}{f}.\]
Equation (\emph{e}) thus becomes
\[fqQ=2fx'A-(mx'+iz')B+2fz'C\]
so, if we also set
\[2fA-mB=dD\tag{\emph{f}}\]
and
\[2fC-iB=eE,\tag{\emph{g}}\]
we get
\[Q\equiv dx'D+ez'E.\tag{\emph{h}}\]

\NFolio{MB2}{120}Now by (\emph{c}) the two points \(P'\) and \(P''\) of the curve lie on a great circle with \(B\), and by (\emph{d}) the point \(Q\) also lies on it. Furthermore (\Go{en-4-s20}{§ 20}, 5), we have the ratios
\[\sin P'B:\sin BP''=-p'':p'\]
and
\[\sin P'Q:\sin QP''=p'':p'\]
and hence
\[\sin P'B:\sin BP''=-\sin P'Q:\sin QP''\]
so that the arc \(P'P''\) is divided harmonically at \(B\) and \(Q\). Finally, by (\emph{h}) \(Q\) is a point on the great circle \(DE\), which by (\emph{f}) and (\emph{g}) is independent of the arbitrarily chosen point \(P'\). We therefore draw the following conclusion.

\emph{If on each of three or more spherical chords \(P'P''\) of the curve intersecting at a point of inflection \(B\) a point \(Q\) is determined so that it and \(B\) divide the chord harmonically, then all these points \(Q\) lie on one great circle \(DE\).}

By analogy with a similar property of lines of the second order, we will call this great circle the \Sp{polar} of the point of inflection \(B\).

If the chord \(P'P''\) is infinitely small and \(B\) lies outside its endpoints, the point \(Q\) of the polar lies between the endpoints by the nature of harmonic division. This gives the following result.

\emph{The point of contact of a tangent drawn to the curve through a point of inflection \(B\), unless it is \(B\) itself, is a point of the polar of \(B\). Conversely, if a great circle is drawn through \(B\) and one of the intersections of the curve with the polar of \(B\), it touches the curve at that intersection.}

\SecKey{4-s23}§ 23. We reduced the general equation (\emph{A}) of the curve to the simpler form (\emph{B}) by having the fundamental point \(B\) coincide with the one point of inflection of the curve and the fundamental circle \(AB\) with the tangent there. The fundamental circle \(CA\) and the circle \(BC\) to be drawn through \(B\) were left to our choice. To simplify the equation further, let us now assume that the fundamental circles \(AB\) and \(BC\) remain in their former positions while the third, \(CA\), coincides with the polar \(DE\) of the point of inflection \(B\). Since \(DE\) cut \(BA\) and \(BC\) at \(D\) and \(E\) by formulas (\emph{f}) and (\emph{g}), \(A\) now coincides with \(D\) and \(C\) with \(E\). The former requires, by (\emph{f}), that
\[m=0\]
\NFolio{MB2}{121}and the latter requires, by (\emph{g}), that
\[i=0.\]
The general equation (\emph{B}) of a spherical line of the third order then reduces to
\[fy^{2}z+ax^{3}+kzx^{2}+gz^{2}x+cz^{3}=0.\tag{C}\]

\SecKey{4-s24}§ 24. To find the nature of the curve expressed by (\emph{C}), we will first study its projection onto a plane parallel to the fundamental circle \(AB\). By \Go{en-4-s20}{§ 20}, 8, the equation of a spherical curve can also be taken as the equation, referred to \(OA\), \(OB\), \(OC\) as coordinate axes, of a conical surface with the center \(O\) of the sphere as vertex and the spherical curve as directrix. In the same coordinate system a plane drawn through a point \(\mathrm{C}\) of the axis \(OC\) parallel to the plane \(OAB\) has equation
\[z=O\mathrm{C}.\]
So we get the desired projection as the section of that conical surface by this plane simply by assigning the constant value \(O\mathrm{C}\) to the coordinate \(z\) in (\emph{C}). If we now set the quantities that have become constant as follows,
\[a:fz=-\alpha,\quad k:f=-\beta,\quad gz:f=-\gamma,\quad cz^{2}:f=-\delta\]
the equation of the projection is
\[y^{2}=\alpha x^{3}+\beta x^{2}+\gamma x+\delta.\tag{C*}\]

Here the axes for \(x\) and \(y\) are parallel to \(OA\) and \(OB\). Their common origin is \(\mathrm{C}\), the projection of \(C\), so we can also think of these axes as the projections of the fundamental circles \(CA\) and \(CB\).

Since \(B\) lies on the great circle \(AB\) parallel to the plane of projection, the course of the spherical curve near \(B\) is represented by two infinite branches tending to become parallel to \(OB\), or to the axis for \(y\) (cf. \Go{en-fig-MB2_122.6}{Fig. 6}). Because the spherical curve touches the circle \(AB\) at \(B\) and makes a turn there, the branches are parabolic in shape. They run in opposite directions on one and the same side of the axis for \(y\), toward which they turn their concave sides (\Go{en-4-s15}{§ 15}). The point of inflection \(\mathrm{B}\) of the plane curve that corresponds to the point of inflection \(B\) of the spherical curve therefore lies at infinity in a direction parallel to the axis for \(y\). Its polar is the axis for \(x\), the projection of the polar \(CA\) of \(B\). Just as every chord \(P'P''\) of the spherical curve that passes through \(B\) \NFolio{MB2}{122}is divided harmonically at \(B\) and by \(CA\) at \(Q\) (\Go{en-4-s22}{§ 22}), so every chord \(\mathrm{P'P''}\) of the plane curve directed toward \(\mathrm{B}\), and thus parallel to the axis for \(y\), is divided harmonically at \(\mathrm{B}\) and by the axis for \(x\), say at \(\mathrm{Q}\). That is,
\[\mathrm{P'B}:\mathrm{BP''}=-\mathrm{P'Q}:\mathrm{QP''}\FnM{en10}.\]\FnT{en10}{This follows from the familiar proposition that if \(P'\), \(P''\), \(B\), \(Q\) are any four points of a great circle and \(\mathrm{P'}\), \(\mathrm{P''}\), \(\mathrm{B}\), \(\mathrm{Q}\) are their projections onto any plane and hence four points on a straight line, then the two ratios
\[\frac{\sin P'B}{\sin BP''}:\frac{\sin P'Q}{\sin QP''}\text{ and }\frac{\mathrm{P'B}}{\mathrm{BP''}}:\frac{\mathrm{P'Q}}{\mathrm{QP''}}\]
are equal. If the first four points lie in harmonic position, the first ratio, and consequently the second, \(=-1\), so the last four points also lie in harmonic position.}But since \(\mathrm{B}\) lies at infinity, the value of the first of these two ratios is \(-1\), and hence
\[\mathrm{P'Q}=\mathrm{QP''}\]
as also follows directly from equation (\emph{C}*), by which each abscissa \(\mathrm{CQ}\) has two equal and opposite ordinates \(\mathrm{QP'}\) and \(\mathrm{QP''}\).

\Figs{\OneFig{MB2_122.6}{6}}
\SecKey{4-s25}§ 25. The spherical curve with equation (\emph{C}) and the plane curve with equation (\emph{C}*) lie on one and the same conical surface with vertex \(O\). Thus the projections of both curves onto any other plane along lines from \(O\) are identical. Equation (\emph{C}) includes the same curves as the general equation (\emph{A}), since it was arrived at from (\emph{A}) by choosing a particular position of the fundamental triangle. So, by varying the values of the constants \NFolio{MB2}{123}occurring in (\emph{C}) and the position of the plane onto which the spherical curve expressed by (\emph{C}) is projected, we can get all possible plane lines of the third order. The same must therefore hold for the plane curve represented by (\emph{C}*).

In fact, it is from equation (\emph{C}*) that \emph{Newton}, in his \emph{Enumeratio linearum tertii ordinis}\Qm{8}\Qt{8}{``Enumeration of lines of the third order''}, derives his five so-called diverging parabolas. They are five curves whose shadows, he adds, produce all the other lines of the third order, just as every line of the second order is the shadow of a circle.

Now \emph{Newton} gets the five different forms the plane curve constructed from equation (\emph{C}*) can take directly by considering the three roots of the equation
\[\alpha x^{3}+\beta x^{2}+\gamma x+\delta=0.\tag{\emph{i}}\]
For either all three roots are real or only one is real and the other two are imaginary. In the first case, of the three real roots, either

I. no two are equal, or

II. the two smaller ones are equal, or

III. the two larger ones are equal, or

IV. all are equal. Besides these, there is

V. the case in which equation (\emph{i}) has only one real root.

We will also denote the five curves corresponding to these five cases by I, II, \(\ldots\), V, and try to find their forms one by one.

First let us observe that by their common equation (\emph{C}*), each of the five curves is divided into two symmetric halves by the axis for \(x\) when the coordinate system is rectangular. But here we will also use the word \Sp{symmetric} for oblique coordinate systems. We will call any two points symmetrically situated with respect to the axis for \(x\) if the straight line joining them is parallel to the axis for \(y\) and is cut midway between the two points by the axis for \(x\), which we will simply call the \Sp{axis}. We see at once that even with this extension of symmetric position, if three or more points of the plane lie on a straight line, the points corresponding to them by symmetry likewise lie on a straight line, and the two straight lines intersect at a point of the axis. The distances between pairs of the former points have \NFolio{MB2}{124}the same ratios to one another as the distances between pairs of the latter. Consequently, if four points lie in harmonic position, so do their four corresponding points. Moreover, if the axis divides a curve into two symmetric parts, then tangents drawn at corresponding points of the two parts are two symmetrically situated straight lines, and if one of the two points is a point of inflection, the other is as well, and so on.

\SecKey{4-s26}§ 26. Assuming that all three roots of equation (\emph{i}) are real, we can write equation (\emph{C}*) as
\[y^{2}=\alpha(x-l)(x-m)(x-n).\]

Let \(\mathrm{P}\) now be any point of the curve and let \(\mathrm{Q}\) be the point at which the axis for \(x\) is cut by the parallel to the axis for \(y\) through \(\mathrm{P}\), so that
\[y=\mathrm{QP},\quad x=\mathrm{CQ}.\]
Lay off the lengths
\[\mathrm{CL}=l,\quad \mathrm{CM}=m,\quad \mathrm{CN}=n\]
with their signs along the axis for \(x\), starting at its origin \(\mathrm{C}\). Then
\[x-l=\mathrm{LQ},\quad x-m=\mathrm{MQ},\quad x-n=\mathrm{NQ}\]
and the equation of the curve becomes
\[y^{2}=\alpha\cdot \mathrm{LQ}\cdot \mathrm{MQ}\cdot \mathrm{NQ}.\]

We will take the constant \(\alpha\) to be positive, since if \(\alpha\) is negative, we can reduce that case at once to the positive one by taking the previously negative direction of the axis for \(x\) as positive and vice versa. We will further assume that the points \(\mathrm{L}\), \(\mathrm{M}\), \(\mathrm{N}\) follow one another in this order in the positive direction of the axis for \(x\), so that the segments \(\mathrm{LM}\) and \(\mathrm{MN}\) are both positive.

Now on curve I, \(\mathrm{L}\), \(\mathrm{M}\), \(\mathrm{N}\) are three distinct points and are the only points where \(y=0\). If \(\mathrm{Q}\) lies between \(\mathrm{L}\) and \(\mathrm{M}\) or on the positive side of \(\mathrm{N}\), the right side of the equation is positive. It is negative if \(\mathrm{Q}\) lies between \(\mathrm{M}\) and \(\mathrm{N}\) or on the negative side of \(\mathrm{L}\). It follows that two branches symmetric with respect to the axis extend from \(\mathrm{N}\) to infinity on the positive side of the axis, and that \NFolio{MB2}{125}between \(\mathrm{L}\) and \(\mathrm{M}\) and reaching to these endpoints there lies a curve (ovalis\Qm{9}\Qt{9}{``oval''}) that closes on itself and is thus separate from those branches (cf. \Go{en-fig-MB2_125.7}{Fig. 7}).

If \(\mathrm{Q}\) is infinitely close to \(\mathrm{N}\), we can write in place of the previous equation
\[y^{2}=\alpha\cdot \mathrm{LN}\cdot \mathrm{MN}\cdot \mathrm{NQ}.\]
This is the equation of a parabola of the second order with the axis for \(x\) as its axis and \(\mathrm{N}\) as its vertex. From this we conclude that the curve is concave toward the axis in the immediate neighborhood of \(\mathrm{N}\). But since the two infinite branches of the curve turn their concave sides toward the axis for \(y\) (\Go{en-4-s24}{§ 24}), and hence their convex sides toward the axis for \(x\), each of the two branches must first make a turn\Fn{Or three, five, etc., turns, but that would give a greater number of points of inflection than can occur on a line of the third order (\Go{en-4-s17}{§ 17}).}. So beyond \(\mathrm{N}\) on its positive side the curve must have two symmetrically situated points of inflection, marked \(\mathrm{F}\) and \(\mathrm{G}\) in the figure.

\Figs{\OneFig{MB2_125.7}{7}}
\emph{Newton} accordingly calls curve I \Sp{parabola campaniformis cum ovali}\Qm{10}\Qt{10}{``bell-shaped parabola with an oval''}.

Curve II, for which \(l=m\), differs from the previous one only in that the points \(\mathrm{L}\) and \(\mathrm{M}\) are united here, and the curve that previously lay between them has thus contracted to an isolated point \(\mathrm{M}\) (cf. \Go{en-fig-MB2_125.8}{Fig. 8}). \emph{Newton} gives it the name \Sp{parabola punctata}\Qm{11}\Qt{11}{``parabola with a point''}, and its equation is
\[y^{2}=\alpha(x-l)^{2}(x-n)\]
where
\[l<n.\]

Curve V, whose equation we can thus write as
\[y^{2}=\alpha[(x-f)^{2}+g^{2}](x-n)\]
has only one point \(\mathrm{N}\) in common with the axis, a parabolic vertex. From this point, as in I \NFolio{MB2}{126}and II, two infinite branches proceed symmetrically with respect to the axis, facing it at first with their concave sides and later with their convex sides, as they finally become parallel to the axis for \(y\) (cf. Fig. \(9^{\text{a}}\) and \(9^{\text{b}}\)). This is the \Sp{parabola pura}\Qm{12}\Qt{12}{``pure parabola''}.

\Figs{\OneFig{MB2_125.8}{8}}
\Figs{\OneFig{MB2_126.9_text_a}{\(9^{\text{a}}\)}}
\Figs{\OneFig{MB2_126.9_text_b}{\(9^{\text{b}}\)}}
For curve III, \(m=n\), so that its equation is
\[y^{2}=\alpha(x-l)(x-n)^{2}\]
where \(l<n\), or
\[y^{2}=\alpha\cdot \mathrm{LQ}\cdot \mathrm{NQ}^{2}\]
where \(\mathrm{LN}\) is positive. Here the oval that appeared in I remains. Of its two vertices, however, \(\mathrm{M}\), the one nearest the vertex \(\mathrm{N}\) of the parabola, has now moved up as far as \(\mathrm{N}\). To determine how the curve runs near \(\mathrm{N}\), let \(\mathrm{Q}\) be a point infinitely close to \(\mathrm{N}\). The equation is then very nearly
\[y^{2}=\alpha\cdot \mathrm{LN}\cdot \mathrm{NQ}^{2}.\tag{k}\]
It belongs to two straight lines symmetric with respect to the axis that intersect at \(\mathrm{N}\), the tangents to the curve at \(\mathrm{N}\). From this we see that the two branches of the curve now cross at \(\mathrm{N}\), so \(\mathrm{N}\) has become a node and the former oval has taken the shape of a loop (cf. \Go{en-fig-MB2_126.10}{Fig. 10}). \Sp{Parabola nodata}\Qm{13}\Qt{13}{``nodal parabola''}.

The constant \(\alpha\) can be determined in a particular way here. Draw through \(\mathrm{L}\) a straight line parallel to the axis for \(y\) that cuts either of the two tangents, no matter which, at \(\mathrm{K}\). Then \(\mathrm{LK}\) is the ordinate of this intersection and \(\mathrm{L}\) is the endpoint of its abscissa, so by equation (\emph{k})
\[\mathrm{LK}^{2}=\alpha\cdot \mathrm{LN}\cdot \mathrm{NL}^{2}\text{ and }\alpha=\frac{\mathrm{LK}^{2}}{\mathrm{LN}^{3}}.\]
\NFolio{MB2}{127}Substituting this value of \(\alpha\) into the curve's equation gives
\[\frac{y^{2}}{\mathrm{LK}^{2}}=\frac{\mathrm{LQ}\cdot \mathrm{NQ}^{2}}{\mathrm{LN}^{3}}\]
or, if we set the lengths
\[\mathrm{LN}=a,\quad \mathrm{LK}=b\]
and measure the abscissa from the node \(\mathrm{N}\) by putting
\[\mathrm{NQ}=x,\]
which gives
\[\mathrm{LQ}=\mathrm{LN}+\mathrm{NQ}=a+x,\]
we get
\[\frac{y^{2}}{b^{2}}=\frac{x^{2}}{a^{2}}+\frac{x^{3}}{a^{3}}.\tag{l}\]

\Figs{\OneFig{MB2_126.10}{10}}
Finally, if the point \(\mathrm{L}\) also coincides with \(\mathrm{N}\), we get curve IV, which therefore has equation
\[y^{2}=\alpha(x-n)^{3}\text{ or }y^{2}=\alpha\cdot \mathrm{NQ}^{3}.\]
If here \(\mathrm{NQ}\) is an infinitely small line of the first order, \(y\) becomes a line of the still higher order \(\frac{3}{2}\). Thus the axis touches the two symmetric branches of the curve at \(\mathrm{N}\), where the former loop has contracted to a cusp (cf. \Go{en-fig-MB2_127.11}{Fig. 11}). \Sp{Parabola cuspidata}\Qm{14}\Qt{14}{``cuspidal parabola''}.

Note also that the two symmetric points of inflection found in curves I, II, and V are absent in III and IV. In III a node has taken their place, and in IV a cusp (cf. \Go{en-4-s10}{§ 10}). The absence of points of inflection in III and IV could also be shown very easily from the equations of these curves.

\Figs{\OneFig{MB2_127.11}{11}}
\SecKey{4-s27}§ 27. Let us now project the five parabolic curves I, \(\ldots\), V back onto the sphere. In this way we will obtain all the different forms that the equation of a spherical line of the third order allows it to take.

Since each of the five parabolas is a continuous curve with two branches running in opposite directions, the spherical projection of each is a single curve (\Go{en-4-s14}{§ 14}). The \NFolio{MB2}{128}point at infinity of the branches appears in the projection as a point of inflection\Fn{Instead of saying a pair of points of inflection. Here too, as in \Go{en-4-s20}{§ 20}, 7, each point of a spherical curve is understood to include its antipode.} of this curve. Each of the single curves that come from I, II, and V also has two further points of inflection. Of these three single curves, each with three points of inflection, the first is accompanied by a twin curve and the second by an isolated point. Curves III and IV, however, appear on the sphere as single curves, one with a point of inflection and a node, the other with a point of inflection and a cusp.

We have thus returned to the five forms of spherical lines of the third order found in \Go{en-4-s19}{§ 19}, and we see that all the forms of these lines that follow from the geometrical criterion of \Go{en-4-s16}{§ 16} really do occur among the curves given by the general equation (\emph{A}) of \Go{en-4-s21}{§ 21}.

As for how these five forms are subordinate to one another, we readily see that there are really only two principal forms. Each consists of a single curve with three points of inflection. The first (I) also has a separate twin curve, and the other (V) has no further addition. The first principal form can change into the second in two ways. Either the separate curve contracts to an isolated point and then disappears, or this curve and the single curve approach each other until they touch, and by joining their diagonally opposite parts they form a node. This node then comes apart again in such a way that the adjacent parts of the two curves join (cf. \Go{en-fig-MB2_100.3}{Fig. 3}, \Go{en-4-s10}{§ 10}). These give the two transitional forms II and III. We are to regard IV as a still more special transitional form, the transition from II to III or conversely. For IV arises from II when the single curve and the isolated point of II approach each other until they touch, and arises from III when the loop of III contracts to a point.

\ShortRule
\NFolio{MB2}{129}\Head{\HeadMark{4-h493}{Principal Properties of Lines of the Third Order with Three Points of Inflection}Principal Properties of Lines of the Third Order with Three Points of Inflection}
\SecKey{4-s28}§ 28. The proposition handed down to us by \emph{Newton}, though he stated it without proof, that every line of the third order can be viewed as the projection of one of the parabolas constructed from equation (\emph{C}*) in \Go{en-4-s24}{§ 24} seems to me to be among the most important in the theory of those lines. For almost all the fundamental properties of lines of the third order can be derived very simply from the symmetric form of these parabolas. The observations that follow, which deal first with lines having three points of inflection, will amply bear this out.

1) Every straight line drawn through two symmetric points of one of the parabolas is parallel to the axis for \(y\). It therefore projects onto the sphere as a great circle through \(B\), since \(B\) is the projection of the point at infinity of the axis for \(y\). If we apply this to the two symmetric points of inflection of parabolas I, II, and V and observe that \(B\) is a point of inflection of the spherical curve, we get the remarkable proposition \emph{that the three points of inflection of a spherical (plane) line of the third order lie on one great circle (straight line).}

2) Two tangents drawn to the parabola at two symmetric points are two symmetric straight lines and therefore meet at a point of the axis for \(x\) (\Go{en-4-s25}{§ 25}). That is, they meet at a point of the polar of the point of inflection at infinity, which lies on a straight line with the two points in question. \emph{In general, then, two great circles tangent to the spherical curve intersect at a point on the polar of a point of inflection if their points of contact lie on a great circle with that point of inflection. In particular, the two tangents drawn to the curve at two points of inflection and the polar of the third point of inflection intersect at a single point.}

3) Let \(\mathrm{F}\) and \(\mathrm{G}\) be the two symmetric points of inflection of the parabola, let \(\mathrm{F}_1\) and \(\mathrm{G}_1\) be any two other symmetric points of the curve, and let \(\mathrm{F}_2\) and \(\mathrm{G}_2\) be the third points of the curve collinear with \(\mathrm{F}\), \(\mathrm{F}_1\) and with \(\mathrm{G}\), \(\mathrm{G}_1\), respectively. They will therefore be symmetrically situated, as will the straight lines themselves. Finally, let \(\mathrm{F}_3\) and \(\mathrm{G}_3\) be the fourth harmonic points, the first to \(\mathrm{F}_1\), \(\mathrm{F}_2\), \(\mathrm{F}\) and the second to \(\mathrm{G}_1\), \(\mathrm{G}_2\), \(\mathrm{G}\). This fourth pair of points is also \NFolio{MB2}{130}symmetrically situated (\Go{en-4-s25}{§ 25}). But by \Go{en-4-s22}{§ 22} \(\mathrm{F}_3\) is a point of the polar of \(\mathrm{F}\), and \(\mathrm{G}_3\) a point of the polar of \(\mathrm{G}\). In the same way, we can find as many other pairs of symmetric points as we like on the polars of \(\mathrm{F}\) and \(\mathrm{G}\). Thus these two polars are themselves two symmetric lines and therefore intersect at a point of the axis for \(x\), that is, of the polar of \(\mathrm{B}\). \emph{So the polars of the three points of inflection intersect at one point.}

We will call this point the \Sp{central point} of the curve.

4) Denote the polars of the two symmetric points of inflection \(\mathrm{F}\), \(\mathrm{G}\) by \(f\), \(g\), and the tangents drawn to the parabola at \(\mathrm{F}\), \(\mathrm{G}\) by \(f'\), \(g'\). The latter are two symmetric straight lines (\Go{en-4-s25}{§ 25}), and since \(f\), \(g\) are as well, as we have just shown, the intersections of \(f'\) with \(f\) and \(g'\) with \(g\) are two symmetric points. The straight line joining these points is therefore parallel to the axis for \(y\) and thus directed toward the point of inflection \(\mathrm{B}\) at infinity. If we call the intersection of the tangent to the curve at a point of inflection with its polar the point \emph{conjugate to the point of inflection}, we have the following proposition. \emph{The points conjugate to two of the points of inflection lie on one great circle (straight line) with the third point of inflection.}

5) The chord \(\mathrm{FG}\) is bisected by the axis for \(x\), say at \(\mathrm{D}\) (cf. \Go{en-fig-MB2_131.13}{Fig. 13}). Hence (\Go{en-4-s24}{§ 24}) \(\mathrm{F}\), \(\mathrm{G}\), \(\mathrm{B}\) (which is the point at infinity on \(\mathrm{FG}\)), and \(\mathrm{D}\) are four harmonic points. Thus with \(\mathrm{V}\) denoting the central point, \(\mathrm{VF}\), \(\mathrm{VG}\), \(\mathrm{VB}\), and \(\mathrm{VD}\) (which is the polar of \(\mathrm{B}\)) are four harmonic lines. Carrying this over to the sphere or to another plane by projection gives the following proposition. \emph{The great circles (straight lines) drawn from the central point toward the three points of inflection taken in any order, and the polar of the third point of inflection in that order, are four harmonic lines.}

The directions in which the three points of inflection lie from the central point therefore also give the directions of the three polars. To find the latter directions from the former, construct a triangle \(ABC\) (cf. \Go{en-fig-MB2_130.12}{Fig. 12}) whose sides are parallel to the former directions. Then the straight lines \(AF\), \(BG\), \(CH\), drawn from the vertices \(A\), \(B\), \(C\) to the midpoints \(F\), \(G\), \(H\) of the opposite sides, \NFolio{MB2}{131}will be parallel to the three polars. For \(F\), as the midpoint of \(BC\), is the fourth harmonic point to \(C\), \(B\) and the point at infinity on \(BC\). Thus \(AF\) is the fourth harmonic line to \(AC\), \(AB\) and the parallel to \(BC\) drawn through \(A\), so that \(AF\) is parallel to the polar of the point of inflection that lies in a direction parallel to \(BC\) from the central point. In the same way \(BG\) and \(CH\) give the directions of the polars of the points of inflection determined by the directions \(CA\) and \(AB\).

\Figs{\OneFig{MB2_130.12}{12}}
Moreover, the three straight lines \(AF\), \(BG\), \(CH\) intersect at one point, call it \(U\). As before, the parallel to \(BC\) drawn through \(U\) is the fourth harmonic line to \(UB\), \(UC\), \(UF\), that is, to \(BG\), \(CH\), \(AF\). \emph{So the three polars taken in any order, and the line drawn from the central point toward the point of inflection to which the third polar belongs, are in harmonic position as well.} Thus the same construction we just used to find the directions of the polars from the directions of the three points of inflection also works the other way around. For if we make \(BC\), \(CA\), \(AB\) parallel to the directions of the polars, \(AF\), \(BG\), \(CH\) will be parallel to the directions of the points of inflection.

6) Parabola I also has a curve closing on itself that is likewise symmetric about the axis for \(x\) and has no points of inflection, nodes, or cusps (\Go{en-4-s18}{§ 18}). It lies entirely between the two straight lines drawn through \(\mathrm{L}\) and \(\mathrm{M}\) (cf. \Go{en-fig-MB2_131.13}{Fig. 13}) parallel to the axis for \(y\) (\Go{en-4-s26}{§ 26}). It is easy to see that two tangents drawn to the oval meet between those two parallels or outside them according as the two points of contact lie on the same side or on different sides of the axis for \(x\).

\Figs{\OneFig{MB2_131.13}{13}}
The parabola itself, and hence its two symmetric points of inflection \(\mathrm{F}\) and \(\mathrm{G}\), lie outside the two parallels. So if we draw two tangents to the oval from one of these points of inflection, \(\mathrm{F}\), the two points of contact, call them \(\mathrm{H}\) and \(\mathrm{J}\), lie on different sides of the axis for \(x\), or of \(\mathrm{LM}\). \NFolio{MB2}{132}Hence the intersection \(\mathrm{V}\) of \(\mathrm{HJ}\) and \(\mathrm{LM}\) falls between \(\mathrm{L}\) and \(\mathrm{M}\). But \(\mathrm{H}\) and \(\mathrm{J}\) are points on the polar of \(\mathrm{F}\) (\Go{en-4-s22}{§ 22}), so \(\mathrm{HJ}\) is this polar itself, while \(\mathrm{LM}\) is the polar of the point of inflection \(\mathrm{B}\) at infinity. Therefore \(\mathrm{V}\) is the central point of the curve and we draw the following conclusion. \emph{If a line of the third order has an oval, its central point lies inside the oval.}

7) Since this must hold however small the oval may be, we further conclude the following. \emph{If a line of the third order has an isolated point, that point is also the central point of the line.}

8) If the oval belonging to parabola I is infinitely small and the points \(\mathrm{L}\) and \(\mathrm{M}\) are thus infinitely close together, then for the points of the parabola in the immediate neighborhood of \(\mathrm{L}\) and \(\mathrm{M}\) its equation can be written as follows.
\[y^{2}=\alpha\cdot \mathrm{LQ}\cdot \mathrm{MQ}\cdot \mathrm{NL},\quad =\alpha\cdot \mathrm{LN}\cdot \mathrm{LQ}\cdot \mathrm{QM}.\]

Since this is the equation of an ellipse having as two conjugate diameters the axis for \(x\) and a parallel to the axis for \(y\), we conclude \emph{that an infinitely small oval has the shape of an ellipse,} with one diameter lying on the polar of \(\mathrm{B}\) and its conjugate directed toward \(\mathrm{B}\). Now an infinitely small ellipse in the \(x\), \(y\) plane again gives an ellipse when projected onto the sphere or onto another plane, and the projection takes any two conjugate diameters of the first ellipse to conjugate diameters. And on the sphere the point of inflection \(B\) has no privilege over the other two. Thus we conclude further \emph{that three diameters of the infinitely small elliptical oval lie on the polars of the three points of inflection, and the conjugate diameters are directed toward the three points of inflection themselves. So the center of the ellipse, where all its diameters intersect, and the central point of the whole curve, where the polars of the three points of inflection intersect, must also be the same point.}

If the three sides \(BC\), \(CA\), \(AB\) of a triangle (cf. \Go{en-fig-MB2_130.12}{Fig. 12}) have the directions in which the three points of inflection lie from the central point, then the straight lines \(AF\), \(BG\), \(CH\) drawn from the vertices of the triangle to the midpoints of the opposite sides are parallel to the three polars (5). The infinitely small elliptical oval will therefore have the shape and position of an ellipse with three pairs of conjugate diameters parallel to \NFolio{MB2}{133}\(BC\) and \(AF\), \(CA\) and \(BG\), and \(AB\) and \(CH\). We readily recognize such an ellipse as the one that touches the sides of the triangle \(ABC\) at their midpoints (the largest ellipse that can be inscribed in the triangle). For the chord \(GH\) of this ellipse is parallel to the tangent \(BC\) and is bisected by the straight line \(AF\) directed toward the point of contact \(F\). So one diameter of the ellipse lies on \(AF\) and the conjugate diameter is parallel to \(BC\). The same can be proved in like manner for \(BG\) and \(CA\), and for \(CH\) and \(AB\).

We need only add that by the considerations given in 5), we also get an ellipse of the desired shape and position if we make the sides of the triangle that the ellipse is to touch at their midpoints parallel to the three polars.

\SecKey{4-s29}§ 29. To make the propositions of the previous section easier to picture, let us draw a stereographic projection of the spherical curve (cf. \Go{en-fig-MB2_133.14}{Fig. 14}). Take the great circle with the eye at one of its poles, whose plane, or a plane parallel to it, is the plane of projection of the sphere, to be the very circle on which the three points of inflection lie (\Go{en-4-s28}{§ 28}, 1). We will therefore call it the \Sp{circle of inflection} \NFolio{MB2}{134}for short. The points of inflection themselves, together with their antipodes, are marked \(F\), \(G\), \(H\), \(F'\), \(G'\), \(H'\) in the figure.

\Figs{\OneFig{MB2_133.14}{14}}
Every point of the sphere off the circle of inflection is represented in the plane of projection by a point outside or inside the circle of inflection according as it is or is not on the same side of this circle as the eye. We will denote the points inside by unprimed letters and their antipodes outside, which we will for the most part disregard, by primed letters.

Accordingly, let \(A\), \(B\), \(C\) be the intersections of the great circles drawn tangent to the curve at the three points of inflection, with \(A\) the intersection of the tangents at \(G\) and \(H\), and so on. The polars of the points of inflection \(F\), \(G\), \(H\) are represented by the three great circles \(PP'\), \(QQ'\), \(RR'\). They pass through the vertices of the triangle \(ABC\) formed by the tangents (\Go{en-4-s28}{§ 28}, 2) and cut its sides at \(I\), \(K\), \(L\), the points conjugate to the points of inflection \(F\), \(G\), \(H\). These lie in pairs on great circles with the points of inflection themselves, namely \(K\) and \(L\) with \(F\), \(L\) and \(I\) with \(G\), and \(I\) and \(K\) with \(H\) (\Go{en-4-s28}{§ 28}, 4). The polars intersect one another at the central point \(V\) (\Go{en-4-s28}{§ 28}, 3) and cut the single curve at the points \(P\), \(P'\), \(Q\), \(Q'\), \(R\), \(R'\), which may well be called the \Sp{vertices} of the curve. They have the remarkable property that the circles drawn tangent to the curve at them meet the points of inflection. The tangent at \(P\) meets the point of inflection \(F\), and so on (\Go{en-4-s22}{§ 22}).

Of the two triangles \(ABC\) and \(IKL\), then, the latter is inscribed in the former. They are also placed relative to one another so that the three great circles \(AI\), \(BK\), \(CL\) joining opposite vertices intersect at one point \(V\), and so that the three points \(F\), \(G\), \(H\) at which the opposite sides \(BC\) and \(KL\), etc., intersect lie on one great circle. Of these two relations, one follows from the other\Fn{This is clear at once if we transfer to the sphere, by the laws of central projection, the familiar proposition that if the three straight lines through opposite vertices of two plane triangles meet at a point, the three intersections of the opposite sides lie on a straight line, and conversely. The same is true of the conclusion that follows (cf. Baryc. Calcul, \GoV{I}{en-1.2-s198}{§ 198}, 3).}. It further follows that each of the nine great circles \(BC\), \(CA\), \(AB\), \(KL\), \(LI\), \(IK\), \(AI\), \(BK\), \(CL\) is cut by the other eight in four harmonic points, for example \(BC\) in \(B\), \(C\), \(I\), \(F\). Likewise, \NFolio{MB2}{135}from each one of the nine points \(A\), \(B\), \(C\), \(I\), \(K\), \(L\), \(F\), \(G\), \(H\) we can draw four harmonic great circles toward the other eight, for example from \(A\) the great circles \(AB\), \(AC\), \(AI\), \(AF\).

That the arc \(BC\) is divided harmonically at \(I\) and \(F\) also follows directly from \Go{en-4-s28}{§ 28}, 5, by which the polars \(VQ\), \(VR\), \(VP\) of the three points of inflection \(G\), \(H\), \(F\) and the great circle \(VF\) drawn through \(V\) and the third point of inflection \(F\) are in harmonic position. For these four circles meet the spherical tangent at \(F\) in the four points \(B\), \(C\), \(I\), and \(F\), which must therefore also be in harmonic position.

A consequence of some importance can also be drawn from this. Since \(B\), \(C\), \(I\) are all on one side of the circle of inflection and \(F\), as a point of that circle, lies outside the arc from \(B\) to \(C\), the nature of harmonic division requires \(I\) to fall between \(B\) and \(C\). Likewise, \(K\) falls between \(C\) and \(A\), and \(L\) between \(A\) and \(B\). Thus the central point \(V\), the common intersection of \(AI\), \(BK\), \(CL\), lies inside the triangle \(ABC\) formed by the spherical tangents at the points of inflection, the triangle lying entirely on one side of the circle of inflection. It does not lie in any of the triangles formed by the same tangents, such as \(ABC'\), \(A'B'C\), etc., which have two vertices on one side of the circle of inflection and their third on the other.

If besides the single curve there is a twin curve, it encloses the central point \(V\) (\Go{en-4-s28}{§ 28}, 6) and, like that point itself, lies inside the triangle \(ABC\). Otherwise, to enclose \(V\) it would have to cut the sides of \(ABC\). But that cannot happen, since each of its sides, as a tangent at a point of inflection, already accounts for three points of the curve.

\Sp{Addition}. Given the central point \(V\) and the intersections \(A\), \(B\), \(C\) of the tangents \(BC\), etc., at the three points of inflection \(F\), \(G\), \(H\), we find the points of inflection themselves and hence the circle of inflection by inscribing in the triangle \(ABC\) a second triangle \(IKL\) so that the great circles through the opposite vertices of the two triangles intersect at \(V\). Then \(F\), \(G\), \(H\) are the intersections of the opposite sides. Similarly, by the principle of duality, exchanging points and great circles, we can find the polars of the points of inflection and hence the central point \(V\) from the circle of inflection and the three tangents \(BC\), etc., at the points of inflection. Circumscribe a second triangle \(STU\) about the triangle \(ABC\) formed by the three tangents, so that the intersections \NFolio{MB2}{136}of the opposite sides fall on the circle of inflection, hence at \(F\), \(G\), \(H\). Thus \(S\), \(T\), \(U\) are the intersections of \(BG\) with \(CH\), \(CH\) with \(AF\), and \(AF\) with \(BG\). For then the great circles \(AS\), \(BT\), \(CU\) joining the opposite vertices of the two triangles will be the three polars that meet at \(V\).

To show an application of this construction, take one of \emph{Newton}'s parabolas with two points of inflection \(\mathrm{F}\) and \(\mathrm{G}\) (cf. \Go{en-fig-MB2_136.15}{Fig. 15}). Assuming that these points and the intersection \(\mathrm{C}\) of the tangents drawn at them are given, we will try to determine the three polars and the central point. Here the third point of inflection \(\mathrm{H}\) lies at infinity in a direction parallel to \(\mathrm{FG}\). Since the tangent \(\mathrm{AB}\) drawn at \(\mathrm{H}\) also lies at infinity, \(\mathrm{A}\) and \(\mathrm{B}\) are the points at infinity of the straight lines \(\mathrm{CG}\) and \(\mathrm{CF}\). The lines \(\mathrm{AF}\), \(\mathrm{BG}\), \(\mathrm{CH}\) are precisely the parallels to the opposite sides drawn through the vertices of the triangle \(\mathrm{FGC}\). The points \(\mathrm{S}\), \(\mathrm{T}\), \(\mathrm{U}\) are thus the intersections of these parallels, and \(\mathrm{SA}\) and \(\mathrm{TB}\), the parallels through \(\mathrm{S}\) to \(\mathrm{CG}\) and through \(\mathrm{T}\) to \(\mathrm{CF}\), are the polars of \(\mathrm{F}\) and \(\mathrm{G}\). Their intersection \(\mathrm{V}\) is the central point of the parabola.

\Figs{\OneFig{MB2_136.15}{15}}
Since \(\mathrm{F}\), \(\mathrm{G}\), \(\mathrm{C}\) are thus the midpoints of the sides of the triangle \(\mathrm{STU}\), and \(\mathrm{SUTV}\) is a parallelogram, we see at once that \(\mathrm{CU}\), the polar of \(\mathrm{H}\) or the axis of the parabola, must meet the central point \(\mathrm{V}\) we have found, as it should. In fact, we could have found this point simply by bisecting \(\mathrm{FG}\) at \(\mathrm{D}\) and making \(\mathrm{CV}\) equal to \(2\mathrm{DC}\) on the extension of \(\mathrm{DC}\). The polars of \(\mathrm{F}\) and \(\mathrm{G}\) would then have been the straight lines drawn through \(\mathrm{V}\) parallel to \(\mathrm{CG}\) and \(\mathrm{CF}\).

\ShortRule
\SecKey{4-s30}\NFolio{MB2}{137}§ 30. In the last two sections we based our considerations about lines of the third order on \emph{Newton}'s parabola. Starting from the symmetry of this curve about an axis, a symmetry based on the number two, we derived a series of propositions, all showing a symmetry based on the number three. Now the general expression for a point on the sphere,
\[xA+yB+zC\]
is likewise symmetric in three terms. Hence we can expect that the equation of a line of the third order will take a particularly simple form, and that from this equation we will be able to derive the properties already found, and other properties as well, with particular ease if, as the three fundamental points in the expression, we choose three points situated symmetrically with respect to the curve, such as the intersections of the tangents drawn at the three points of inflection.

To this end we first take two of the three points of inflection as the fundamental points \(B\) and \(C\) and the tangents at them as the fundamental circles \(AB\) and \(AC\). If \(B\) is to coincide with a point of inflection and \(AB\) with its tangent, the coefficients of \(y^{3}\), \(xy^{2}\), and \(x^{2}y\) in the general equation of the line must be zero by \Go{en-4-s21}{§ 21}. Likewise, if \(C\) and \(AC\) are also to coincide with a point of inflection and its tangent, the coefficients of \(z^{3}\), \(xz^{2}\), and \(x^{2}z\) must vanish. Assuming that a line of the third order has at least two points of inflection, that \(B\) and \(C\) are those two points, and that the line is touched there by \(AB\) and \(AC\), its general equation is therefore
\[ax^{3}+(mx+fy+iz)yz=0\tag{a}\]
to which equation (\emph{A}) in \Go{en-4-s21}{§ 21} reduces when the coefficients in question are set to zero.

As we already know, besides the two points of inflection \(B\) and \(C\) assumed to lie on the line, it has a third, which lies on a great circle with \(B\) and \(C\). This can also be deduced very easily from equation (\emph{a}) of the line. To do so, find the three points the great circle (\Go{en-4-s20}{§ 20}, 9) expressed by the equation
\[mx+fy+iz=0\tag{b}\]
has in common with the line (\emph{a}). We do this by eliminating one of the variables \NFolio{MB2}{138}\(x\), \(y\), \(z\), say \(y\), from (\emph{a}) and (\emph{b}). For this gives a homogeneous equation of the third degree in \(x\) and \(z\), that is, an equation of the third degree for the ratio \(x:z\). The three resulting values of this ratio, together with the corresponding values of the ratio \(y:z\) from (\emph{b}), will tell us what the three points we seek are.

But eliminating \(y\) from (\emph{a}) and (\emph{b}) gives
\[x^{3}=0.\]

The three values sought for the ratio \(x:z\) are thus all equal, each equal to \(0\). Hence the three values that then follow from (\emph{b}) for the ratio \(y:z\) are also equal, each equal to \(i:-f\). The three common points of (\emph{a}) and (\emph{b}) are therefore identical, each \(\equiv iB-fC\), to which the general expression \(xA+yB+zC\) reduces with the values found for the ratios \(x:y:z\). In other words, the great circle (\emph{b}) touches the curve (\emph{a}) in a third point of inflection \(\equiv iB-fC\) that falls on the fundamental circle \(BC\) and therefore lies on a great circle with the two assumed points of inflection \(B\) and \(C\).

\SecKey{4-s31}§ 31. Let us now refer the points of the sphere to three other points \(A_1\), \(B_1\), \(C_1\) on the sphere that do not lie on one great circle, in place of \(A\), \(B\), \(C\). If one and the same point is always expressed by both
\[xA+yB+zC\text{ and }tA_1+uB_1+vC_1,\]
then the quantities \(x\), \(y\), \(z\), and consequently the sum \(mx+fy+iz\), which we set equal to \(w\), are homogeneous functions of the first degree in \(t\), \(u\), \(v\). Setting the functions \(x\), \(y\), \(z\), \(w\) in turn equal to zero gives the equations of the great circles \(BC\), \(CA\), \(AB\), (\emph{b}) with respect to \(A_1\), \(B_1\), \(C_1\) as fundamental points (\Go{en-4-s20}{§ 20}, 10). Now in the preceding section \(CA\), \(AB\), (\emph{b}) were the tangents to the curve at its three points of inflection, and \(BC\) was the great circle on which those three points themselves lie. Taking this and equation (\emph{a}) into account, we draw the following conclusion.

\emph{Let \(x\), \(y\), \(z\), \(w\) be homogeneous functions of the first degree in the three variables in the expression for a point, and let a spherical line of the third order have three points of inflection. If}
\[y=0,\quad z=0,\quad w=0\]
\emph{are the equations of the great circles touching the curve at these three points, and}
\[x=0\]
\NFolio{MB2}{139}\emph{is the equation of the great circle on which the points themselves lie, then the ratio}
\[x^{3}:yzw\]
\emph{has a constant value.}

Now, for the sake of the symmetry already mentioned, let us place the fundamental triangle \(A_1B_1C_1\), to which we last referred each point of the sphere expressed by \(tA_1+uB_1+vC_1\), so that its sides coincide with the great circles touching the curve at the three points of inflection. The equations of these three circles are then
\[t=0,\quad u=0,\quad v=0\]
so if we write the equation of the great circle that contains the three points of inflection as
\[\frac{t}{a}+\frac{u}{b}+\frac{v}{c}=0\]
and let \(d\) denote a constant, the general equation of the curve is
\[\left(\frac{t}{a}+\frac{u}{b}+\frac{v}{c}\right)^{3}=dtuv.\]

Finally, to make the calculations that follow still simpler, we replace \(t\), \(u\), \(v\) with other variables, which we can again call \(x\), \(y\), \(z\), so that
\[t=ax,\quad u=by,\quad v=cz.\]
On then setting
\[abcd=e,\]
we have
\[\EqKey{en-eq-533-1}(x+y+z)^{3}=exyz\tag{1}\]
together with the expression
\[\EqKey{en-eq-533-2}axA+byB+czC\tag{2}\]
(where the now unnecessary subscripts on \(A\), \(B\), \(C\) have been dropped) as the general equation of a line of the third order with three points of inflection, at which the sides of the fundamental triangle touch it.

This last fact is also quite clear from equation \Go{en-eq-533-1}{(1)} of the curve itself. For the points that the fundamental circle \(BC\) has in common with the curve, we have
\[x=0.\]
\NFolio{MB2}{140}This reduces the equation to
\[(y+z)^{3}=0\]
and thus identifies three consecutive points, for each of which
\[x=0\text{ and }z=-y,\]
and hence a point of inflection with \(BC\) as tangent. Its expression is
\[bB-cC\]
to which the general expression \Go{en-eq-533-2}{(2)} reduces with the equations
\[x=0\text{ and }z=-y.\]
And since the same two equations also satisfy the equation
\[\EqKey{en-eq-534-3}x+y+z=0,\tag{3}\]
this point of inflection also lies on the great circle represented by \Go{en-eq-534-3}{(3)}. In the same way,
\[cC-aA\text{ and }aA-bB\]
are the points of inflection where the curve is touched by \(CA\) and \(AB\), and each of them also lies on the great circle \Go{en-eq-534-3}{(3)}. Equation \Go{en-eq-534-3}{(3)} is therefore the equation of the circle of inflection.

\SecKey{4-s32}§ 32. The remaining properties of the curve developed in \Go{en-4-s28}{§ 28} can now be deduced as easily from the symmetric equation \Go{en-eq-533-1}{(1)}. To show this, first note that the three variables \(x\), \(y\), \(z\) in this equation can be interchanged arbitrarily. Therefore, if
\[ax'A+by'B+cz'C\]
is a point of the curve,
\[ax'A+bz'B+cy'C\]
must also be one. Call the former point \(P'\) and the latter \(P''\), and thus set
\[\begin{aligned} p'P'&=ax'A+by'B+cz'C, \\ p''P''&=ax'A+bz'B+cy'C. \end{aligned}\]

It follows that
\[\begin{aligned} p'P'-p''P''&=(y'-z')(bB-cC), \\ p'P'+p''P''&=2ax'A+(y'+z')(bB+cC), \end{aligned}\]
\NFolio{MB2}{141}and so, if we also set
\[bB-cC=fF,\quad bB+cC=iI\]
and
\[2ax'A+(y'+z')iI=qQ,\]
where \(F\) therefore denotes the point of inflection on \(BC\) and \(I\) another fixed point on this fundamental circle, we get
\[\begin{aligned} p'P'-p''P''&=(y'-z')fF, \\ p'P'+p''P''&=qQ. \end{aligned}\]

As in \Go{en-4-s22}{§ 22}, it follows that every chord \(P'P''\) passing through a point of inflection \(F\) is divided harmonically at \(F\) and at its intersection \(Q\) with a fixed great circle \(AI\). This great circle, the polar of the point of inflection \(F\), passes (in agreement with \Go{en-4-s28}{§ 28}, 2) through the intersection \(A\) of the tangents \(CA\), \(AB\) at the other two points of inflection and meets the tangent \(BC\) drawn at \(F\) at \(I\), which is therefore the point conjugate to \(F\). We also see from the expressions for \(F\) and \(I\) in terms of \(B\), \(C\) that \(BC\) is divided harmonically at \(F\) and \(I\) (\Go{en-4-s29}{§ 29}).

The same holds for the other two points of inflection and their conjugate points. If, as in \Go{en-fig-MB2_133.14}{Fig. 14}, where the letters \(A\), \(B\), \(C\), \(F\), \(I\) have the meanings just assigned to them, we denote the other two points of inflection by \(G\), \(H\) and their conjugate points by \(K\), \(L\), we have the full set of equations
\[\EqKey{en-eq-538-4}\left\{\begin{aligned} fF&=bB-cC, & gG&=cC-aA, & hH&=aA-bB, \\ iI&=bB+cC, & kK&=cC+aA, & lL&=aA+bB. \end{aligned}\right.\tag{4}\]

It follows further that
\[fF+gG+hH=0\]
so the three points of inflection lie on a great circle. It also follows that
\[lL-kK=fF,\quad iI-lL=gG,\quad kK-iI=hH\]
so the conjugate points of two points of inflection lie on a great circle with the third point of inflection (\Go{en-4-s28}{§ 28}, 4).

If we further set
\[\EqKey{en-eq-540-5}aA+bB+cC=vV\tag{5}\]
we get
\[\EqKey{en-eq-540-6}vV=aA+iI=bB+kK=cC+lL\tag{6}\]
so the three polars \(AI\), \(BK\), \(CL\) have a point \(V\) in common, the central point of the curve (\Go{en-4-s28}{§ 28}, 3), whose expression is therefore
\[aA+bB+cC.\]

\NFolio{MB2}{142}The equations of the three polars are
\[y=z,\quad z=x,\quad x=y.\]

For with \(y=z\), for example, the general expression \Go{en-eq-533-2}{(2)} for a point of the sphere becomes
\[axA+z(bB+cC)\]
the general expression for a point that lies on a great circle with \(A\) and \(bB+cC\), or \(I\). Moreover, it follows directly from these equations that the three polars have a point in common. For all three equations are satisfied at once when we set
\[x=y=z.\]
The general expression \Go{en-eq-533-2}{(2)} then reduces to
\[aA+bB+cC.\]

As for the points marked \(S\), \(T\), \(U\) in \Go{en-fig-MB2_133.14}{Fig. 14}, by equations \Go{en-eq-538-4}{(4)} we have
\[gG+hH=cC-bB\]
and thus
\[bB+gG=cC-hH\]
\(\equiv\) the common point \(S\) of the great circles \(BG\) and \(CH\). If we substitute for \(gG\) or \(hH\) their values from \Go{en-eq-538-4}{(4)}, we get
\[S\equiv bB+cC-aA\]
and likewise
\[T\equiv cC+aA-bB,\quad U\equiv aA+bB-cC.\]

Since another use of \Go{en-eq-538-4}{(4)} reduces these expressions to
\[S\equiv iI-aA,\quad T\equiv kK-bB,\quad U\equiv lL-cC,\]
\(S\), \(T\), \(U\) lie on the polars \(AI\), \(BK\), \(CL\) (\Go{en-4-s29}{§ 29}).

From these last expressions and \Go{en-eq-540-6}{(6)} it also follows that
\[AISV,\quad BKTV,\quad CLUV\]
are three systems of harmonic points.

\Sp{Note}. In the derivation just given of the properties of the curve expressed by equation \Go{en-eq-533-1}{(1)} of the third degree, we used only its symmetry, the fact that its three variables \(x\), \(y\), \(z\) may be interchanged arbitrarily. Therefore the same properties must hold for the curve determined by any other equation of the third degree in combination with expression \Go{en-eq-533-2}{(2)}, provided only that the equation stays the same when \(x\), \(y\), \(z\) are interchanged, as in the equation
\[x^{3}+y^{3}+z^{3}=0.\]

\NFolio{MB2}{143}Thus here too each of the three points \(bB-cC\), \(cC-aA\), \(aA-bB\) that lie on one great circle, which we can again call \(F\), \(G\), \(H\), must have the following property. Take \(F\), for example. The locus of the fourth harmonic point to the two endpoints \(P'\), \(P''\) of a chord meeting \(F\) and to \(F\) itself is a great circle. This great circle belonging to \(F\), or the polar of \(F\) as we called it above, must intersect the polars of \(G\) and \(H\) at a point \(\equiv aA+bB+cC\), and so on.

Here too \(F\), \(G\), \(H\) are the three points of inflection of the curve. For \(F\), or \(bB-cC\), the variables in general expression \Go{en-eq-533-2}{(2)} are \(x=0\) and \(z=-y\). But setting \(x=0\) in an equation of the third degree symmetric in \(x\), \(y\), \(z\) gives an equation of the same degree symmetric in \(y\) and \(z\), so it has the form
\[i(y^{3}+z^{3})+k(y^{2}z+yz^{2})=0\]
and is satisfied for \(z=-y\). Hence \(F\) is a point of the curve. Now let \(P'\) be a point of the curve infinitely close to \(F\), and suppose a great circle through \(F\) and \(P'\) cuts the curve again at \(P''\) and the polar of \(F\) at \(Q\). Then \(P'\), \(P''\), \(F\), \(Q\) are four harmonic points, and by the nature of harmonic division, and because \(P'\) is infinitely close to \(F\), \(F\) must be infinitely close to the middle between \(P'\) and \(P''\). Thus \(P'\), \(F\), \(P''\) are three consecutive points of the curve lying on a great circle, and so \(F\) is a point of inflection. The same is proved for \(G\) and \(H\) in the same way.

The present \(F\), \(G\), \(H\) are therefore the very points previously so denoted, so the three polars are the same as before, and their intersection is the point we called the central point. There is only one difference. For a curve represented by a symmetric equation of the third degree different from \Go{en-eq-533-1}{(1)}, the three great circles \(BC\), \(CA\), \(AB\) also pass through the three points of inflection but do not touch the curve at those points.

We can also conclude that \(F\), \(G\), \(H\) are always the three points of inflection from the proposition, which is easily proved, that if \(F\) is any other point of a line of the third order besides its points of inflection, the locus of the point \(Q\) determined from \(F\) as before is a line of the second order instead of a line of the first order.

\SecKey{4-s33}§ 33. The general expression \Go{en-eq-533-2}{(2)} for a point becomes expression \Go{en-eq-540-5}{(5)} for the central point \(V\) when
\[x=y=z.\]
The central point will therefore be a point of the curve itself if equation \Go{en-eq-533-1}{(1)} is satisfied when we set \(x=y=z\). We see at once that this happens only if the constant is
\[e=3^{3}.\]
The equation can then be written
\[\EqKey{en-eq-551-7}[\frac{1}{3}(x+y+z)]^{3}=xyz\text{ or }\frac{1}{3}(x+y+z)=\sqrt[3]{xyz}\tag{7}\]
\NFolio{MB2}{144}and thus expresses that the arithmetic and geometric means of \(x\), \(y\), \(z\) are equal, while the more general equation \Go{en-eq-533-1}{(1)} shows that in every case the two means are in a constant ratio, equal to \(\sqrt[3]{e}:3\).

In that special case, the equation can also be given another remarkable form. To this end, set
\[x=p^{3},\quad y=q^{3},\quad z=r^{3}.\]
This changes equation \Go{en-eq-551-7}{(7)} into
\[\EqKey{en-eq-552-8}p^{3}+q^{3}+r^{3}-3pqr=0\tag{8}\]
and expression \Go{en-eq-533-2}{(2)}, to which it refers, into
\[\EqKey{en-eq-552-9}ap^{3}A+bq^{3}B+cr^{3}C.\tag{9}\]

But we have
\[\EqKey{en-eq-553-10}p^{3}+q^{3}-(p+q)^{3}+3pq(p+q)=0\tag{10}\]
so equation \Go{en-eq-552-8}{(8)} is satisfied if we set
\[r=-(p+q).\]
Hence \(p+q+r\) is a factor of the left side of \Go{en-eq-552-8}{(8)}, and so we can think of equation \Go{en-eq-551-7}{(7)} as the result of rationalizing
\[p+q+r=0\]
that is,
\[\EqKey{en-eq-553-11}\sqrt[3]{x}+\sqrt[3]{y}+\sqrt[3]{z}=0.\tag{11}\]
This last equation, together with expression \Go{en-eq-533-2}{(2)}, should therefore also represent the curve for which \(e=27\). Yet, remarkably, the central point then ceases to be a point of the curve, since equation \Go{en-eq-553-11}{(11)} is no longer satisfied by \(x=y=z\), at least as long as we consider only the real values of the cube roots of \(x\), \(y\), \(z\). The only possible reason is that in the rationalization just described, \(p+q+r\) acquires a further factor expressing that very point.

Indeed, just as in \Go{en-eq-553-10}{(10)}, we have the following identity.
\[(p+q)^{3}+r^{3}-(p+q+r)^{3}+3(p+q+r)(p+q)r=0.\]
Adding equation \Go{en-eq-553-10}{(10)} to it gives
\[\begin{aligned} p^{3}+q^{3}+r^{3}-3pqr-(p+q+r)[&(p+q+r)^{2} \\ &-3(qr+rp+pq)]=0. \end{aligned}\]
The equation of the curve \Go{en-eq-552-8}{(8)} thus reduces to
\[\EqKey{en-eq-554-12}(p+q+r)[(q-r)^{2}+(r-p)^{2}+(p-q)^{2}]=0.\tag{12}\]

\NFolio{MB2}{145}In this way we have decomposed the left side of \Go{en-eq-552-8}{(8)} into two factors. The factor in brackets vanishes only when
\[p=q=r\]
and consequently
\[x=y=z,\]
that is, at the central point \(V\). Therefore the other factor \(p+q+r\), when set equal to zero, must give all the remaining points of the curve.

To show further that \(V\) is an isolated point of the curve, set the values of the ratios \(p:r\) and \(q:r\) equal to \(t\) and \(u\), respectively. The homogeneous equation \Go{en-eq-554-12}{(12)} then becomes
\[\EqKey{en-eq-556-12S}(1+t+u)[(1-t)^{2}+(1-u)^{2}+(t-u)^{2}]=0.\tag{12*}\]
For \(V\), then, each of the two quantities \(t\) and \(u\) is equal to \(1\). So at any other point of the sphere very close to \(V\), \(t\) and \(u\) are both very close to \(1\). But we see at once that values of \(t\) and \(u\) differing very little from \(1\) do not satisfy equation \Go{en-eq-556-12S}{(12*)}, so no point in the immediate neighborhood of \(V\) can belong to the curve.

Thus equation \Go{en-eq-554-12}{(12)} together with expression \Go{en-eq-552-9}{(9)}, or \Go{en-eq-551-7}{(7)} together with \Go{en-eq-533-2}{(2)}, belongs to a line of the third order that has an isolated point. The still simpler equation \Go{en-eq-553-11}{(11)} differs from \Go{en-eq-551-7}{(7)} only in omitting the isolated point.

\SecKey{4-s34}§ 34. Considering the special case in the preceding section in which the constant \(e\) of the general equation \Go{en-eq-533-1}{(1)} takes the value \(3^{3}\) can help us investigate the nature of the curves expressed by \Go{en-eq-533-1}{(1)} itself. Indeed, introducing \(p\), \(q\), \(r\) in place of \(x\), \(y\), \(z\) changes this equation to
\[\EqKey{en-eq-558-1S}p^{3}+q^{3}+r^{3}=\sqrt[3]{e}\cdot pqr\tag{1*}\]
or, if we set
\[\sqrt[3]{e}=3+f,\]
to
\[p^{3}+q^{3}+r^{3}-3pqr=fpqr\]
which according to \Go{en-4-s33}{§ 33} can also be written
\[f=\frac{p+q+r}{2pqr}[(q-r)^{2}+(r-p)^{2}+(p-q)^{2}]\]
\NFolio{MB2}{146}or, using the ratio values \(t\) and \(u\),
\[f=\frac{1+t+u}{2tu}[(1-t)^{2}+(1-u)^{2}+(t-u)^{2}].\]

If for now we consider the constant \(f\) as a function of the variables \(t\) and \(u\) determined by this equation, then as long as both \(t\) and \(u\) are positive, \(f\) is also positive, except when \(t=1\) and \(u=1\), in which case \(f=0\). Thus \(f\) is a minimum, equal to zero, for
\[t=u=1\]
that is, for
\[p=q=r\]
Hence if we consider the quantity \(\sqrt[3]{e}\), equal to \(3+f\), as a function of the ratios \(p:q:r\) determined by \Go{en-eq-558-1S}{(1*)}, or as a function of the ratios \(x:y:z\) determined by \Go{en-eq-533-1}{(1)}, that is, by
\[\sqrt[3]{e}=\frac{x+y+z}{\sqrt[3]{xyz}},\]
it will be a minimum equal to \(3\) in the first case for \(p=q=r\) and in the second for \(x=y=z\). If we further set
\[\sqrt[3]{e}=3:g,\]
the function
\[\EqKey{en-eq-559-13}g=\frac{\sqrt[3]{xyz}}{\frac{1}{3}(x+y+z)}\tag{13}\]
will consequently be a maximum equal to \(1\) when \(x\), \(y\), \(z\) are again equal.

\SecKey{4-s35}§ 35. Since at every particular point of the sphere
\[\equiv axA+byB+czC\]
the two ratios \(x:y:z\) have definite values, to each particular point of the sphere there will correspond a definite value of the function \(g\) of the preceding section, and only one. All points for which \(g\) has one and the same value \(g'\) will form a line of the third order for which we may call the number \(g'\) the \Sp{characteristic}, and whose equation is
\[\frac{\sqrt[3]{xyz}}{\frac{1}{3}(x+y+z)}=g'.\]
Thus, by giving \(g\) all possible constant values in turn, we will cover the \emph{whole} sphere with lines \NFolio{MB2}{147}of the third order. Each has the points \(F\), \(G\), \(H\), or \(bB-cC\), etc., as points of inflection and is touched there by the fundamental circles \(BC\), \(CA\), \(AB\). But no two of these curves will have a point in common apart from the three points of inflection, for otherwise the function \(g\) would have to have different values for the same values of the ratios \(x:y\) and \(y:z\).

To learn more about the course of these lines covering the sphere, and hence about the form of the line expressed by \Go{en-eq-559-13}{(13)} for any given value of \(g\), we first need a rough idea of the value of the function \(g\) at each point of the sphere. Let us therefore assume, as in \Go{en-4-s29}{§ 29}, that the three fundamental points \(A\), \(B\), \(C\) lie on one and the same half of the sphere divided by the circle of inflection \(FGH\). Imagine the circle of inflection horizontal and take the half containing \(A\), \(B\), \(C\) to be the upper one.

The three fundamental circles divide each half into four triangles and three quadrilaterals. Assuming that in the upper halves of these circles their intersections with one another and with the circle of inflection occur in the orders
\[F'BCF,\quad G'CAG,\quad H'ABH\]
(cf. \Go{en-fig-MB2_147.16}{Fig. 16}), the seven regions of the upper hemisphere are
\[\begin{gathered} ABC,\quad AGH', \\ BHF',\quad CFG', \\ BCG'H,\quad CAH'F,\quad ABF'G; \end{gathered}\]
from which we get the seven regions of the lower hemisphere by exchanging unprimed letters with the corresponding primed letters and conversely.

Now from
\[F\equiv bB-cC\]
(\Go{en-4-s32}{§ 32}) we get, by \Go{en-4-s20}{§ 20}, 5,
\[\begin{aligned} c:b&=-\sin BF:\sin FC, \\ &=\sin FB:\sin FC. \end{aligned}\]

\Figs{\OneFig{MB2_147.16}{16}}
Under our assumption that \(A\), \(B\), \(C\) lie on the same side of the circle of inflection, the sines of the \NFolio{MB2}{148}arcs \(FB\) and \(FC\), taken in the same sense, plainly have the same sign, so \(b\) and \(c\) have the same sign as well. Likewise we find that \(a\) has the same sign as \(b\) and \(c\).

Let us also suppose that the common sign of \(a\), \(b\), \(c\) is positive, so that the signs of \(ax\), \(by\), \(cz\) are the same as those of \(x\), \(y\), \(z\), respectively. The former three quantities can be taken as the coordinates of the point expressed by \(axA+byB+czC\) (\Go{en-4-s20}{§ 20}, 6), if we take the straight lines drawn from the center of the sphere toward \(A\), \(B\), \(C\) as their positively directed axes. Accordingly, the coordinate \(ax\), and hence \(x\) itself, is zero, positive, or negative according as the point \(axA+byB+czC\) lies on the fundamental circle \(BC\), on the same side of the circle as \(A\), or on its opposite side. The same holds for \(y\) and \(z\) with respect to the fundamental circles \(CA\) and \(AB\). Finally the sum \(x+y+z\) is zero for all points of the circle of inflection \(FGH\) (\Go{en-4-s31}{§ 31}, 3), positive for each of \(A\), \(B\), \(C\) and thus for all points of the upper hemisphere, and negative for all points of the lower one.

With equation \Go{en-eq-559-13}{(13)} in mind, it further follows that the function \(g\) is zero at every point of the three fundamental circles and infinitely large at every point of the circle of inflection. The intersections of the latter circle with the first three, that is, the points of inflection, are exceptions, and there \(g\) can have any value. Further, crossing any of the four circles away from a point of inflection always changes the sign of just one of the four quantities \(x\), \(y\), \(z\), \(x+y+z\), and consequently changes the sign of \(g\). Thus for any two of the fourteen regions formed by the four circles that have a side in common, the function \(g\) has opposite signs. Now, by what we saw above, for any point inside triangle \(ABC\) each of the four quantities \(x\), \(\ldots\), and thus also \(g\), is positive. Consequently, as we see at a glance from the figure, at every point inside one of the triangles (quadrilaterals) the function \(g\) is positive (negative). Moreover, \(g\) has its greatest value, equal to \(1\), inside triangle \(ABC\) and inside the antipodal triangle \(A'B'C'\) when \(x=y=z\) (\Go{en-4-s34}{§ 34}), that is, at the central point, and decreases from there in every direction to zero at the perimeter of the triangle. In the remaining triangles and quadrilaterals there is neither a maximum nor a minimum. In triangle \(AGH'\), \(g\) increases positively from the sides \(AG\) and \(AH'\), where it is zero, until it is infinitely large on \(GH'\). In quadrilateral \(FCAH'\), \(g\) increases in the negative direction from the sides \NFolio{MB2}{149}\(FC\), \(CA\), \(AH'\), where it is zero, and becomes infinitely large on \(H'F\), and so on.

\SecKey{4-s36}§ 36. Having examined the values that the function \(g\) takes at the different points of the sphere, we can picture the curve made up of the points belonging to any given value of \(g\) as follows. We already know that its points of inflection are the intersections of the circle of inflection with the fundamental circles, which touch it there.

For a given positive (negative) value of \(g\), the curve winds like a snake through the six triangles (quadrilaterals) lying alternately on the upper and lower sides of the circle of inflection. At its six crossings of the circle of inflection it joins onto the sides of the triangles or quadrilaterals that lie on the fundamental circles. In general, the smaller the absolute value of \(g\), the closer it comes to these sides. The greater the absolute value of \(g\), the closer it comes to the circle of inflection, and for an infinitely large \(g\) it coincides with that circle.

For a value of \(g\) that is positive and less than \(1\), the single curve running through the six triangles on the circle of inflection is joined by two separate curves forming a twin curve. They lie inside the triangles \(ABC\) and \(A'B'C'\) and enclose the central points \(V\) and \(V'\) that lie in them. As this positive \(g\) increases toward \(1\), the two curves contract more and more, until finally for \(g=1\) they vanish into \(V\) and \(V'\). Conversely, as it decreases, the curves approach more and more closely the perimeters of the triangles \(ABC\) and \(A'B'C'\) containing them.

For \(g=0\) the whole curve reduces to the system of the three fundamental circles. According as we take \(g\) to have passed to zero from the positive or negative side, we should picture this system either as the single broken curve
\[GAH'B'FCG'A'HBF'C'G\]
together with the two triangles \(ABC\) and \(A'B'C'\) as a twin curve, or as the single broken curve
\[GABF'C'A'HBCG'A'B'FCAH'B'C'G\]
alone. The former single curve makes up, with the circle of inflection, the six triangles lying on that circle, and the latter makes up, with the same circle, the six quadrilaterals bordering it.

\NFolio{MB2}{150}Thus as \(g\) increases continuously from zero to infinity in either the positive or the negative direction, the system of three great circles \(BC\), \(CA\), \(AB\) gradually changes into the one great circle \(FGH\). From what we have seen above, it is easy to follow the two paths by which this change takes place.

\SecKey{4-s37}§ 37. Equation \Go{en-eq-559-13}{(13)}, which we have been considering, or the identical equation \Go{en-eq-533-1}{(1)} of \Go{en-4-s31}{§ 31}, can also be expressed as a very simple relation between so-called cross-ratios. Let \(S\) be a point of the curve for which the ratios \(x:y:z\) in the general expression \Go{en-eq-533-2}{(2)} take the particular values \(x':y':z'\), so that
\[sS=ax'A+by'B+cz'C.\]

Then the general expression for a point that lies on a great circle with \(S\) and \(A\) is
\[auA+sS=a(u+x')A+by'B+cz'C\]
if we are free to give the ratio of \(u\) to \(s\) or \(x'\), etc., any value we like.

If we set
\[u=-x'\]
the expression reduces to
\[by'B+cz'C\]
the expression of a point that also lies on the great circle \(BC\). So if we denote the common point of the great circles \(SA\) and \(BC\) by \(P\) (cf. \Go{en-fig-MB2_150.17}{Fig. 17}), we have
\[P\equiv by'B+cz'C=-ax'A+sS.\]

\Figs{\OneFig{MB2_150.17}{17}}
Further, for any point \(axA+byB+czC\) on the sphere that also lies in the circle of inflection \(FGH\) (\Go{en-4-s31}{§ 31}), we have
\[x+y+z=0.\]
\NFolio{MB2}{151}Now for any point on the great circle \(SA\), \(x:y:z\) are in the ratios \(u+x':y':z'\). So at the point common to \(SA\) and \(FGH\), which we can call \(T\), we have
\[u+x'+y'+z'=0\]
and hence
\[T\equiv auA+sS\equiv -a(x'+y'+z')A+sS.\]

From this formula for \(T\) and the preceding one for \(P\) it follows that
\[\begin{aligned} \sin ST:\sin TA&=-a(x'+y'+z'):s, \\ \sin SP:\sin PA&=-ax':s. \end{aligned}\]

In my Barycentrischer Calcul (\GoV{I}{en-1.2-s183}{§ 183}), for four points \(\mathrm{S}\), \(\mathrm{A}\), \(\mathrm{T}\), \(\mathrm{P}\) lying on a straight line, I denoted the ratio of the ratios in which the line \(\mathrm{SA}\) is cut at \(\mathrm{T}\) and at \(\mathrm{P}\), that is, the ratio
\[\frac{\mathrm{ST}}{\mathrm{TA}}:\frac{\mathrm{SP}}{\mathrm{PA}},\]
by \((\mathrm{SATP})\). So if, in the same way, for four points \(S\), \(A\), \(T\), \(P\) lying on a great circle we denote the ratio
\[\frac{\sin ST}{\sin TA}:\frac{\sin SP}{\sin PA}\]
by \((SATP)\), we get
\[(SATP)=\frac{x'+y'+z'}{x'}.\]

Likewise, if \(Q\) and \(U\) denote the intersections of the great circle \(SB\) with the great circles \(CA\) and \(FGH\), and \(R\) and \(V\) the intersections of \(SC\) with \(AB\) and \(FGH\), we find
\[(SBUQ)=\frac{x'+y'+z'}{y'}\text{ and }(SCVR)=\frac{x'+y'+z'}{z'}.\]
Equation \Go{en-eq-533-1}{(1)} thus becomes
\[(SATP)(SBUQ)(SCVR)=e.\]

\SecKey{4-s38}§ 38. The equation we have just obtained for a spherical line of the third order with three points of inflection holds in the same form also for any plane line of the same order with the same number of points of inflection. For if, as we may always do, we take the latter line as the central projection of the former, and denote the points in the projection corresponding both in position and in meaning to \(A..F..S\), \(P..T..\) by \(\mathrm{A..F..S}\), \(\mathrm{P..T..}\), \NFolio{MB2}{152}then because \(S\), \(A\), \(T\), \(P\) lie on a great circle, \(\mathrm{S}\), \(\mathrm{A}\), \(\mathrm{T}\), \(\mathrm{P}\) lie on a straight line. By \Go{en-4-s24}{§ 24}, note, we have
\[(SATP)=(\mathrm{SATP}),\quad\text{u. s. w.;}\]
and hence
\[(\mathrm{SATP})(\mathrm{SBUQ})(\mathrm{SCVR})=e.\tag*{[1]}\]

To state more precisely in words the fundamental property that this represents for plane lines of the third order with three points of inflection, let us call the straight line on which the points of inflection lie the line of inflection, and the triangle formed by the three tangents drawn at the points of inflection the tangent triangle. The property is the following.

\emph{The straight lines (\(\mathrm{SA}\), \(\mathrm{SB}\), \(\mathrm{SC}\)) joining any point of the curve to the vertices of the tangent triangle are cut by the line of inflection (at \(\mathrm{T}\), \(\mathrm{U}\), \(\mathrm{V}\)) and by the sides of the triangle opposite those vertices (at \(\mathrm{P}\), \(\mathrm{Q}\), \(\mathrm{R}\)). The product of the three cross-ratios in which the lines are so cut has a constant value (\(=e\)).}

\SecKey{4-s39}§ 39. Equation [1] for a line of the third order with three points of inflection takes a particularly simple form if the plane onto which we project the spherical line is taken parallel to the circle of inflection. For in this case the line of inflection, and hence the points \(\mathrm{T}\), \(\mathrm{U}\), \(\mathrm{V}\) on it, lie at infinity. The ratio is then
\[\mathrm{ST}:\mathrm{TA}=-1\]
so that the cross-ratio
\[(\mathrm{SATP})=\frac{\mathrm{ST}}{\mathrm{TA}}:\frac{\mathrm{SP}}{\mathrm{PA}}=-\frac{\mathrm{PA}}{\mathrm{SP}}=\frac{\mathrm{PA}}{\mathrm{PS}}\]
equals the ratio of the areas of the triangles \(\frac{\mathrm{ABC}}{\mathrm{SBC}}\), and similarly
\[(\mathrm{SBUQ})=\frac{\mathrm{BCA}}{\mathrm{SCA}},\quad (\mathrm{SCVR})=\frac{\mathrm{CAB}}{\mathrm{SAB}}\]
Here we must remember to take any two of these areas with the same or with opposite signs according as the sense in which we imagine tracing the perimeter of each triangle, as expressed by the order of its vertices, is the same for both or opposite. Thus
\[\mathrm{ABC}=\mathrm{BCA}=\mathrm{CAB}=-\mathrm{CBA}=-\mathrm{ACB}=-\mathrm{BAC}\]
\NFolio{MB2}{153}and if \(\mathrm{S}\) lies inside the perimeter of \(\mathrm{ABC}\), the areas \(\mathrm{ABC}\) and \(\mathrm{SBC}\) have the same sign, and so on.

Thus equation [1] becomes
\[\frac{\mathrm{ABC}^{3}}{\mathrm{SBC}\cdot \mathrm{SCA}\cdot \mathrm{SAB}}=e\]
or, if we use the characteristic \(g\) (\Go{en-4-s35}{§ 35}) in place of \(e\),
\[\frac{3\sqrt[3]{\mathrm{SBC}\cdot \mathrm{SCA}\cdot \mathrm{SAB}}}{\mathrm{ABC}}=g.\tag*{[2]}\]

Thus if a line of the third order has three points of inflection at infinity, the product of the areas of three triangles is constant. These triangles have a point \(\mathrm{S}\) of the curve as a common vertex, and as the opposite sides they have the sides of the triangle \(\mathrm{ABC}\) formed by the three tangents (now asymptotic) at the points of inflection. \emph{Consequently,} just as for a hyperbola of the second order, \emph{the product of the distances from a point of the curve to the three asymptotes is also constant.}

\SecKey{4-s40}§ 40. The reasoning applied to equation \Go{en-eq-559-13}{(13)} of the curve in \Go{en-4-s35}{§§ 35} and \Go{en-4-s36}{36} can also be applied to the equation [2] just obtained. Taking \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\) to be three given points of a plane, each point \(\mathrm{S}\) in the plane has a numerical value \(g\) determined by [2]. All points for which \(g\) has one and the same value \(g'\) lie on a line of the third order with characteristic \(g'\). It has three points of inflection at infinity and at them has the extended sides of the triangle \(\mathrm{ABC}\) as asymptotic tangents.

To get an overall idea of the values that \(g\) takes for different positions of \(\mathrm{S}\), we need only recall what was said in the preceding section about the signs of the areas of triangles. Each of the three areas \(\mathrm{SBC}\), \(\mathrm{SCA}\), \(\mathrm{SAB}\) has the same sign as \(\mathrm{ABC}\) when \(\mathrm{S}\) lies inside that triangle. The area \(\mathrm{SBC}\) changes sign through zero when \(\mathrm{S}\) crosses the side \(\mathrm{BC}\) or its extension, and the absolute value of \(\mathrm{SBC}\) is proportional to the distance of \(\mathrm{S}\) from \(\mathrm{BC}\). The same holds for the areas \(\mathrm{SCA}\) and \(\mathrm{SAB}\). It follows by equation [2] that the number \(g\) is positive when \(\mathrm{S}\) falls inside \(\mathrm{ABC}\) and changes sign through zero each time \(\mathrm{S}\) crosses from one side to the other of any of the three straight lines \(\mathrm{BC}\), \NFolio{MB2}{154}\(\mathrm{CA}\), \(\mathrm{AB}\) imagined extended to infinity. These three lines divide the plane into seven parts (cf. \Go{en-fig-MB2_154.18}{Fig. 18}), one of which, the triangle \(\mathrm{ABC}\) itself, is finite, and the other six infinitely large. Three of the latter each have a side in common with the finite triangle, so \(g\) is negative in them. On the sphere they correspond to the quadrilaterals bordering the circle of inflection (\Go{en-4-s35}{§ 35}). In the other three parts, which lie between the previous ones, meet the vertices of the triangle and correspond to the triangles bordering the circle of inflection, \(g\) is positive. In these six infinite regions the number \(g\) can increase without bound in absolute value. In the finite triangle, where it is positive, it cannot exceed one and attains that greatest value at the center or center of gravity of the triangle.

\Figs{\OneFig{MB2_154.18}{18}}
This consideration is even easier to picture if, at every point \(\mathrm{S}\) of the plane \(\mathrm{ABC}\), which we can call \(\varepsilon\), we imagine erecting a perpendicular whose length in some previously fixed unit of length is given by the value \(g\) belonging to \(\mathrm{S}\). The endpoints of these perpendiculars form a curved surface. Its section by a plane \(\varepsilon'\) parallel to \(\varepsilon\) and a distance \(g'\) from \(\varepsilon\), or rather the orthogonal projection of this section onto \(\varepsilon\), is the line of the third order described above with characteristic \(g'\).

As for the shape of this curved surface, it is clear first of all that the three straight lines \(\mathrm{BC}\), \(\mathrm{CA}\), \(\mathrm{AB}\) extended to infinity lie in the surface itself and divide it, just as they divide the plane \(\varepsilon\), into seven parts. Further, imagine the plane \(\varepsilon\) horizontal and the perpendiculars laid off upward or downward according as \(g\) is positive or negative. Then the part of the surface bounded by the perimeter of the triangle rises above \(\varepsilon\), reaching its greatest height, one unit of length, over the center of the triangle. Of the six remaining infinite parts, those bordering the sides of the triangle lie below \(\varepsilon\), and those touching its vertices lie above \(\varepsilon\). Both sets of parts recede from \(\varepsilon\) without bound the farther they are from the triangle itself and from the extensions of its sides.

A plane \(\varepsilon'\) parallel to \(\varepsilon\) will therefore cut either the first three or the last three \NFolio{MB2}{155}infinite parts of the surface according as it is below or above \(\varepsilon\). It cuts them in hyperbola-like curves whose asymptotes are the three straight lines \(\mathrm{BC}\), \(\ldots\). The part of the surface above the finite triangle is cut by a plane \(\varepsilon'\) lying above the base plane only when the distance \(g'\) of \(\varepsilon'\) from \(\varepsilon\) is less than \(1\), and then the section is a closed curve. If \(g'=1\), this part is touched by \(\varepsilon'\) at the point above the center of the triangle. For \(g'=0\) the curve reduces to the system of the three straight lines \(\mathrm{BC}\), \(\ldots\), and for \(g'=\infty\) it lies at infinity. The agreement of all these cases with those that occur on the sphere and were discussed in \Go{en-4-s36}{§ 36} is apparent at a glance.

\SecKey{4-s41}§ 41. When the characteristic \(g\) of a spherical line of the third order with three points of inflection is between \(0\) and \(1\), so that \(e>27\), the line has a twin curve in addition to the single curve. For \(g=1\) or \(e=27\) the twin curve changes into an isolated point. This can also be deduced easily by considering the vertices, or the intersections of the line with the polars of its points of inflection.

The equation of the polar of the point of inflection \(H\) is \(x=y\) (\Go{en-4-s32}{§ 32}). In combination with equation \Go{en-eq-533-1}{(1)} of the line, this gives for the points common to the polar and the line, or the vertices lying on the polar of \(H\),
\[(2x+z)^{3}=ex^{2}z\]
or, if we set
\[z:x=p,\]
\[(2+p)^{3}=ep.\tag{p}\]

If \(p'\) is a root of this cubic equation, then for one of those vertices the ratios are
\[x:y:z=1:1:p'\]
and the vertex itself has the expression
\[aA+bB+p'cC.\tag{$p'$}\]

Now each of the three polars cuts the single curve of the line at one point, and the twin curve, if there is one, at two points that finally come together in one isolated point as the twin curve contracts more and more. The line will therefore either consist of just a single curve, or also be accompanied by a twin curve, or be accompanied by an isolated point, \NFolio{MB2}{156}according as, of the three roots of equation (\emph{p}), or of the equation
\[q^{3}-eq+2e=0\]
that it becomes when we set
\[2+p=q,\]
only one is real, all three are real and distinct, or all are real and two of them are equal. In agreement with what we have already observed, by a familiar rule the latter equation is in the first, second, or third case according as \(e-27\) is negative, positive, or zero.

\Sp{Additions}. \emph{a}) If \(e=27\), so that the line has an isolated point, (\emph{p}) reduces to
\[(p-1)^{2}(p+8)=0.\]

For the isolated point itself we therefore have
\[p=1\]
and for the vertex \(R\) (cf. \Go{en-fig-MB2_133.14}{Fig. 14}) lying on the polar of \(H\),
\[p=-8.\]
By (\emph{p'}) the former point thus
\[\equiv aA+bB+cC\]
the central point \(V\) (\Go{en-4-s28}{§ 28}, 7), and the latter
\[\equiv aA+bB-8cC.\]

\emph{b}) For the intersection \(L\) of the polar of \(H\) with the tangent drawn at \(H\), we had in \Go{en-4-s32}{§ 32}
\[lL=aA+bB\]
so that
\[V\equiv lL+cC\text{ and }R\equiv lL-8cC.\]
Since the equations of this polar and of the circle of inflection are
\[x=y\text{ and }x+y+z=0,\]
the ratios at the intersection of the two circles, which we can call \(D\), are
\[x:y:z=1:1:-2\]
and hence
\[D\equiv aA+bB-2cC\equiv lL-2cC.\]

From these expressions for \(V\), \(R\) and \(D\) in terms of \(L\) and \(C\), we get the cross-ratios, in much the same way as in \Go{en-4-s37}{§ 37},
\[(CLVD)=-2,\quad (CLVR)=-8\]
\NFolio{MB2}{157}of which the first equation holds for all values of \(e\), the second only for \(e=27\).

The same two equations still hold when \(C\), \(L\), \(V\), \(D\), \(R\) denote the projections of these points onto any plane. If \(L\) falls at infinity, as it does, for example, in \emph{Newton}'s parabolas, where the tangent \(ALB\) at one point of inflection \(H\) lies at infinity and the other two, \(F\) and \(G\), thus take on a symmetric position, we get
\[(CLVD)=\frac{CV}{VL}:\frac{CD}{DL}=\frac{CV}{CD},\quad (CLVR)=\frac{CV}{CR}\]
and so, in view of \Go{en-4-s29}{§ 29},
\[VC=2CD=8CR\text{ and }VC:CR:RD=8:1:3.\]

\emph{c}) Let \(\mathrm{N}\) therefore denote the vertex of one of \emph{Newton}'s parabolas, \(\mathrm{C}\) the intersection of the tangents drawn at its symmetric points of inflection, and \(\mathrm{D}\) the midpoint of \(\mathrm{FG}\), lying on the axis together with \(\mathrm{C}\) and \(\mathrm{N}\). Then for the Parabola punctata (cf. \Go{en-fig-MB2_125.8}{Fig. 8}, \Go{en-4-s26}{§ 26})
\[\mathrm{CN}=\frac{1}{4}\mathrm{CD}.\]
For the Parabola cum ovali, on the other hand (cf. \Go{en-fig-MB2_125.7}{Fig. 7}, \Go{en-4-s26}{§ 26}),
\[\mathrm{CN}<\frac{1}{4}\mathrm{CD}\]
as is immediately clear from the fact that the characteristic \(g\) of such a parabola lies between \(0\) and \(1\), whereas for the punctata
\[g=1,\]
and from the argument in \Go{en-4-s35}{§§ 35} and \Go{en-4-s36}{36} that of any two lines with the same system of points of inflection and tangents at them, and lying on the same side of these tangents, the line closer to the tangents has the smaller characteristic. For a similar reason, in the Parabola pura, where \(g\) is either greater than \(1\) or negative,
\[\mathrm{CN}>\frac{1}{4}\mathrm{CD}\]
for \(g>1\), \(\mathrm{CN}\) lies between \(\frac{1}{4}\mathrm{CD}\) and \(\mathrm{CD}\) (cf. Fig. \(9^{\text{a}}\), \Go{en-4-s26}{§ 26}), and for \(g<0\),
\[\mathrm{CN}>\mathrm{CD}.\]
(cf. Fig. \(9^{\text{b}}\), \Go{en-4-s26}{§ 26}). For \(g=\infty\), according to \Go{en-4-s42}{§ 42} below,
\[\mathrm{CN}=\mathrm{CD}\]
\NFolio{MB2}{158}\(\mathrm{C}\) then lies at infinity, that is, the tangents at \(\mathrm{F}\) and \(\mathrm{G}\) are parallel (cf. \Go{en-fig-MB2_158.19}{Fig. 19}).

\Figs{\OneFig{MB2_158.19}{19}}
\SecKey{4-s42}§ 42. A line of the third order with three points of inflection can also present the special case in which the tangents drawn at the three points of inflection meet at a single point. The simplest way to get the equation of such a line is to use the general proposition found in \Go{en-4-s31}{§ 31}. As before, let \(F\), \(G\), \(H\) be the three points of inflection (cf. \Go{en-fig-MB2_158.19}{Fig. 19}). As three points of a great circle, they satisfy an equation of the form
\[fF+gG+hH=0.\]
Let \(C\) denote the intersection of the tangents drawn at \(F\) and \(G\), and take as the general expression for a point of the sphere with respect to the fundamental triangle \(FGC\)
\[fxF+gyG+czC.\]
Then the equation of the circle of inflection is
\[z=0\]
and the equations of the tangents \(FC\), \(GC\) at \(F\), \(G\) are
\[y=0,\quad x=0.\]
The equation of the tangent drawn at \(H\), which is now to meet \(C\) as well, is
\[x-y=0\]
for this reduces the general expression \(fxF+gyG+czC\) for a point to \(-hxH+czC\), the expression for any point lying on a great circle with \(H\) and \(C\). By \Go{en-4-s31}{§ 31}, then, the equation of the line is
\[z^{3}:xy(x-y)=\text{const.}\]
\NFolio{MB2}{159}where we will set the constant on the right equal to \(i^{3}\). Or, more simply still, if we write \(iz\) in place of \(z\), the equation is
\[\EqKey{en-eq-604-alpha}z^{3}=xy(x-y)\tag{\(\alpha\)}\]
and its expression becomes
\[fxF+gyG+cizC\]
or, if we set \(ci=k\),
\[\EqKey{en-eq-604-beta}fxF+gyG+kzC.\tag{\(\beta\)}\]

\Sp{Additions}. \emph{a}) The characteristic of the line whose tangents at the three points of inflection meet at one point is to be taken as infinitely large. We see this at once from the value of \(e\) expressed by cross-ratios in \Go{en-4-s37}{§ 37}. For when the three points \(A\), \(B\), \(C\) at which the tangents intersect come together at one point, the points \(P\), \(Q\), \(R\) from that section also coincide with it. This makes each of the three cross-ratios \((SATP)\), \((SBUQ)\), \((SCVR)\) equal to zero, and hence
\[e=0\]
with the characteristic equal to
\[3:\sqrt[3]{e}=\infty.\]

\emph{b}) The polar of \(H\) meets the central point \(C\) and cuts the chord \(FG\) through \(H\) at a point \(J\), which by \Go{en-4-s22}{§ 22} is the fourth harmonic point to \(F\), \(G\), \(H\) and hence \(\equiv fF-gG\), because
\[H\equiv fF+gG.\]
Now take \(H\) and \(J\) as fundamental points in place of \(F\) and \(G\), so that the fundamental triangle is formed by the circle of inflection \(HJ\), the polar \(CJ\) of the point of inflection \(H\), and the tangent \(HC\) drawn at \(H\). Since
\[fF+gG=-hH\]
and since we can set
\[fF-gG=iJ,\]
we get
\[2fF=iJ-hH,\quad 2gG=-iJ-hH\]
so that expression \Go{en-eq-604-beta}{(\(\beta\))} becomes
\[x(iJ-hH)-y(iJ+hH)+2kzC\]
that is,
\[\EqKey{en-eq-606-gamma}ipJ+hqH+kzC\tag{\(\gamma\)}\]
\NFolio{MB2}{160}if we further set
\[x-y=2p\text{ and }-x-y=2q.\]
This changes equation \Go{en-eq-604-alpha}{(\(\alpha\))} of the line to
\[\EqKey{en-eq-606-delta}z^{3}=2p(q^{2}-p^{2}).\tag{\(\delta\)}\]

\emph{c}) Finally, let us project this spherical curve onto a plane parallel to the fundamental circle \(HC\) and try to find the equation of this projection. Call the projections of \(J\), \(H\), \(C\) respectively \(\mathrm{J}\), \(\mathrm{H}\), \(\mathrm{C}\). Then \(\mathrm{H}\) and \(\mathrm{C}\) lie at infinity, and taking \(\mathrm{J}\) as origin and the straight lines \(\mathrm{JH}\) and \(\mathrm{JC}\) as axes for the coordinates \(y\) and \(x\), the coefficients in expression \Go{en-eq-606-gamma}{(\(\gamma\))} are in the ratios
\[ip:hq:kz=c:y:x\]
where, with \(\mathrm{O}\) denoting the center of the sphere,
\[c=\mathrm{OJ}\]
(\Go{en-4-s24}{§ 24}). Substituting the resulting ratio values of \(p\), \(q\), \(z\) in \Go{en-eq-606-delta}{(\(\delta\))} gives the desired equation of the projection as
\[\frac{x^{3}}{k^{3}}=2\frac{c}{i}\left(\frac{y^{2}}{h^{2}}-\frac{c^{2}}{i^{2}}\right)\]
or, more simply,
\[\frac{y^{2}}{b^{2}}=1+\frac{x^{3}}{a^{3}}\]
an equation which, as we expected, belongs to a \emph{Parabola pura} (\Go{en-4-s26}{§ 26}). At the vertex of the parabola we have
\[x=-a\text{ and }y=0\]
and at the two symmetric points of inflection \(\mathrm{F}\) and \(\mathrm{G}\), the projections of \(F\) and \(G\), we have
\[x=0\text{ and }y=\pm b\]
and the tangents \(\mathrm{FC}\) and \(\mathrm{GC}\) drawn to the curve there are parallel to \(\mathrm{JC}\), that is, to the axis of the parabola.

\ShortRule
\Head{\HeadMark{4-h609}{On Lines of the Third Order with Nodes or Cusps}On Lines of the Third Order with Nodes or Cusps}
\SecKey{4-s43}§ 43. It remains to consider the spherical lines of the third order in which two of the three points of inflection have come together in a node or a cusp. We therefore return to equation \NFolio{MB2}{161}\[fy^{2}z+ax^{3}+kzx^{2}+gz^{2}x+cz^{3}=0 \tag{C}\]
of \Go{en-4-s23}{§ 23}, which, when referred to the expression \(xA+yB+zC\), represents a curve for which \(B\) is a point of inflection, \(AB\) the tangent at that point, and \(CA\) its polar. When we set the variable \(z\) constant in \((C)\), we got (\Go{en-4-s24}{§ 24}) the projection of the curve onto a plane parallel to the fundamental circle \(AB\). If this plane curve was to have a node in place of the other two points of inflection, the sum of the terms of its equation free of \(y\) had to contain a perfect-square quadratic factor in \(x\) (\Go{en-4-s26}{§ 26}). So the spherical curve expressed by \((C)\) can likewise have a node only if \((C)\) can be reduced to the form
\[y^{2}z=\alpha(x-\beta z)(x-\gamma z)^{2}\]
(cf. \Go{en-4-s5}{§ 5}). But, as we already know from \Go{en-4-s26}{§ 26}, this condition alone does not suffice. If we introduce another variable \(x_1\), equal to \(x-\gamma z\), in place of \(x\) and set
\[\gamma-\beta=\delta\]
the equation becomes
\[y^{2}z=\alpha x_1^{2}(x_1+\delta z) \tag{$\alpha$}\]
and its expression becomes
\[(x_1+\gamma z)A+yB+zC\]
or, if we set
\[\gamma A+C=c_1C_1,\]
\[x_1A+yB+c_1zC_1. \tag{$\beta$}\]

Equation \((\alpha)\) is now satisfied for
\[x_1=0 \text{ and } y=0\]
and \(C_1\) is therefore a point of the curve. But if \(x_1\) is very small, so that we have very nearly
\[y^{2}=\alpha\delta x_1^{2}\]
the equation can be satisfied only when the product \(\alpha\delta\) is positive. A negative product cannot satisfy it, and in that case \(C_1\) is therefore an isolated point. In the first case set
\[\alpha\delta=\varepsilon^{2}.\]
For a very small \(x_1\), we then have
\[y=\pm\varepsilon x_1\]
which are the equations of two great circles, each passing through \(C_1\) and a point of the curve very close to \(C_1\), and thus \NFolio{MB2}{162}the equations of two great circles tangent to the curve at \(C_1\). So \(C_1\) must then be a node.

So the equation for a spherical line of the third order with a node is
\[y^{2}z=\alpha x_1^{3}+\varepsilon^{2}x_1^{2}z\]
with \((\beta)\) as its expression. Or, if we set
\[x_1=\frac{x_2}{\varepsilon} \text{ and } z=\frac{\alpha}{\varepsilon^{3}}z_1,\]
the equation is
\[y^{2}z_1=x_2^{3}+x_2^{2}z_1\]
and the expression is
\[\frac{x_2}{\varepsilon}A+yB+\frac{\alpha}{\varepsilon^{3}}c_1z_1C_1.\]
Finally, if we set
\[1:\varepsilon:\frac{\alpha c_1}{\varepsilon^{2}}=a:b:c\]
and omit the subscripts that are no longer needed, the equation is
\[y^{2}z=x^{3}+x^{2}z \tag{$\gamma$}\]
and the expression is
\[axA+byB+czC. \tag{$\delta$}\]

Here \(C\) is the node, \(B\) the remaining point of inflection, \(AB\) the tangent at \(B\), and \(AC\) the polar of \(B\) (cf. \Go{en-fig-MB2_162.20}{Fig. 20}). Since the other two points of inflection are now united in \(C\), the great circle \(BC\) takes the place of the circle of inflection.

\Sp{Addition}. It follows directly from the preceding discussion that
\[y=x \text{ and } y=-x\]
are the equations of the great circles touching the curve at \(C\), and so their intersections with the fundamental circle \(AB\), whose equation is
\[z=0,\]
\(\equiv aA+bB\) and \(\equiv aA-bB\). If we denote these intersections, as in the figure, by \(D\) and \(E\), we can set
\[-2dD=aA+bB, \quad -2eE=aA-bB\]
\NFolio{MB2}{163}from which it follows that
\[aA=-dD-eE, \quad bB=-dD+eE.\]
And expression \((\delta)\), if we choose \(D\) and \(E\) as fundamental points in place of \(A\) and \(B\), becomes
\[-x(dD+eE)-y(dD-eE)+czC\]
or, if we set
\[x+y=-u, \quad x-y=-v\]
and write \(t\) in place of \(z\),
\[ctC+duD+evE.\]

\Figs{\OneFig{MB2_162.20}{20}}
Equation \((\gamma)\) then becomes
\[tuv=\left(\frac{u+v}{2}\right)^{3}\]
which says that the geometric mean of \(t\), \(u\), \(v\) equals the arithmetic mean of \(u\) and \(v\) (cf. \Go{en-4-s33}{§ 33}).

Here the fundamental triangle is formed by the tangent at the point of inflection \(B\) and the two tangents at the node \(C\). Relative to it the point of inflection \(\equiv dD-eE\), and its polar is the great circle drawn through \(C\) and \(dD+eE\). One point of this great circle is
\[cC+dD+eE\]
which we can call \(L\). At this point
\[t=u=v\]
and since this equality of the variables satisfies the equation of the curve, \(L\) is the further intersection of the curve with the polar through \(C\), and thus the vertex of the curve. We already observed in \Go{en-4-s29}{§ 29} that the great circle drawn through \(L\) and \(B\) touches the curve at \(L\).

\SecKey{4-s44}§ 44. In the still more special case where the part of equation \((C)\) free of \(y\) is a pure cube and hence in \((\alpha)\) the coefficient satisfies
\[\delta=0,\]
the spherical line of the third order has a cusp by \Go{en-4-s26}{§ 26} and by the same reasoning as in \Go{en-4-s43}{§ 43}. The equation of such a line is therefore
\[y^{2}z=\alpha x^{3}\]
together with the expression
\[xA+yB+zC.\]

If we further choose three constants \(a\), \(b\), \(c\) so that
\[b^{2}c=\alpha a^{3}\]
\NFolio{MB2}{164}the equation becomes
\[\frac{y^{2}}{b^{2}}\cdot\frac{z}{c}=\frac{x^{3}}{a^{3}}\]
and if we now write \(ax\), \(by\), \(cz\) in place of \(x\), \(y\), \(z\) in the equation and the expression, the former becomes
\[y^{2}z=x^{3}\]
and the latter
\[axA+byB+czC.\]

Here \(C\) is the cusp and, as before, \(B\) is the point of inflection, \(CA\) is its polar and \(AB\) its tangent. Also, \(aA+bB+cC\) is a point of the curve, since \(x=y=z\) satisfies the equation.

\ShortRule
\Head{\HeadMark{4-h622}{On the Relationship of Collineation for Plane and Spherical Figures}On the Relationship of Collineation for Plane and Spherical Figures}
\SecKey{4-s45}§ 45. The main purpose of this paper was to classify plane lines of the third order by the principle of collineation. Since lines related by a collineation, or at least lines related to them by affinities, can all be regarded as central projections of one and the same spherical line, we first investigated the different forms of spherical lines of the third order and the properties that follow from them. Having discussed these matters adequately, as I hope, I now turn to the attempt at classification itself. First I give the following propositions on the collineation of plane and spherical figures in general.

1) If to every point of one plane there corresponds a point of another plane in such a way that whenever three points of the first plane lie on a straight line the corresponding points in the second also lie on a straight line, we say that the points of the two planes correspond according to the law of \Sp{collineation}, and we call any two figures in the two planes determined by corresponding points \Sp{related by a collineation}.

2) If the points of two planes are to be related by the law of collineation, we may choose the first four pairs of corresponding points, call them \(\mathrm{A}\) and \(\mathrm{A}_1\), \(\mathrm{B}\) and \(\mathrm{B}_1\), \NFolio{MB2}{165}\(\mathrm{C}\) and \(\mathrm{C}_1\), \(\mathrm{D}\) and \(\mathrm{D}_1\), at will, provided that no three of the four points in either plane lie on a straight line. The point \(\mathrm{S}_1\) in the other plane corresponding to any fifth point \(\mathrm{S}\) in the first is then completely determined.

One way to find the point \(\mathrm{S}_1\) from the given \(\mathrm{A}..\mathrm{D}\), \(\mathrm{A}_1..\mathrm{D}_1\) and \(\mathrm{S}\) is to place the two planes so that the four straight lines \(\mathrm{A}\mathrm{A}_1\), \(\mathrm{B}\mathrm{B}_1\), \(\mathrm{C}\mathrm{C}_1\), \(\mathrm{D}\mathrm{D}_1\) intersect at a point \(\mathrm{X}\). This can always be done (Baryc. Calcul, \GoV{I}{en-1.2-s230}{§ 230}). The point \(\mathrm{S}_1\) will then be the intersection of the plane \(\mathrm{A}_1\mathrm{B}_1\mathrm{C}_1\) with the straight line \(\mathrm{XS}\). For it is clear that when the points of the two planes correspond in this way, three points in either plane always lie on a straight line if the corresponding points in the other lie on a straight line.

Thus two planes whose points correspond by a collineation can always be brought into perspective position, that is, a position in which all the straight lines joining corresponding points intersect at a point.

3) Suppose \(\mathrm{F}\), \(\mathrm{G}\), \(\mathrm{H}\), \(\mathrm{J}\) are four points in one plane and \(\mathrm{F}_1\), \(\mathrm{G}_1\), \(\mathrm{H}_1\), \(\mathrm{J}_1\) the corresponding points in the other, and suppose the first four, and hence the last four as well, lie on a straight line. In perspective position the four straight lines \(\mathrm{F}\mathrm{F}_1\), \(\mathrm{G}\mathrm{G}_1\), \(\mathrm{H}\mathrm{H}_1\), \(\mathrm{J}\mathrm{J}_1\) lie in one plane and intersect at a point. Hence by a familiar theorem already used in \Go{en-4-s38}{§ 38} the cross-ratios
\[(\mathrm{FGHJ}) \text{ and } (\mathrm{F}_1\mathrm{G}_1\mathrm{H}_1\mathrm{J}_1)\]
are equal.

4) The points of two spheres can be related by a collineation just like the points of two planes. Let all the points of one sphere correspond to those of the other in such a way that any three points on one sphere that lie on a great circle correspond to three points on the other that lie on a great circle. One sees at once that when the points of the two spheres are related in this way, their central projections onto two arbitrarily placed planes are related by a collineation. Conversely, if the points of two planes correspond by a collineation, then projecting them onto two spheres gives, for each point on one sphere, a point on the other that corresponds to it by the law of spherical collineation. The reason is simple in both cases. If three points on a sphere \NFolio{MB2}{166}lie on a great circle, their central projections onto a plane lie on a straight line, and conversely.

5) It follows readily that if we are to set the points of two spheres in correspondence, we can, as we did just now with two planes, arbitrarily choose four points on one sphere and the four points on the other that are to correspond to them, provided that no three of either set of four lie on a great circle. This completely determines the point on the other sphere that corresponds to each point on the first.

6) If \(F\), \(G\), \(H\), \(J\) are four points on a great circle of one sphere and \(F_1\), \(G_1\), \(H_1\), \(J_1\) the points on the other sphere that correspond to them by the collineation and so likewise lie on a great circle, then the spherical cross-ratios
\[(FGHJ) \text{ and } (F_1G_1H_1J_1)\]
are equal. For if \(\mathrm{F}\), \(\mathrm{G}\), \(\mathrm{H}\), \(\mathrm{J}\) denote the projections of the first four points onto a plane, and \(\mathrm{F}_1\), \(\mathrm{G}_1\), \(\mathrm{H}_1\), \(\mathrm{J}_1\) the projections of the last four onto a second plane, then (\Go{en-4-s24}{§ 24}, note)
\[(FGHJ)=(\mathrm{FGHJ}) \text{ and } (F_1G_1H_1J_1)=(\mathrm{F}_1\mathrm{G}_1\mathrm{H}_1\mathrm{J}_1).\]
But the points in the two planes that are projections of corresponding points of the two spheres correspond by the law of collineation, so
\[(\mathrm{FGHJ})=(\mathrm{F}_1\mathrm{G}_1\mathrm{H}_1\mathrm{J}_1)\]
hence, etc.

7) As is clear, the converse of the theorem just proved also holds. Suppose we have related the points of two spheres by a collineation, with three points \(F\), \(G\), \(H\) on a great circle of one sphere corresponding to the points \(F_1\), \(G_1\), \(H_1\) on the other, which will therefore also lie on a great circle. Then two points \(J\) and \(J_1\) lying on these same two circles will correspond if
\[(FGHJ)=(F_1G_1H_1J_1).\]

8) Suppose four points \(A\), \(B\), \(C\) and \(M\) \((\equiv aA+bB+cC)\) on a sphere, no three of them on a great circle, are made to correspond by a collineation to four arbitrary points \(A_1\), \(B_1\), \(C_1\) and \(M_1\) \((\equiv a_1A_1+b_1B_1+c_1C_1)\) on a second sphere, \NFolio{MB2}{167}subject only to the same condition. Then the points
\[S\equiv axA+byB+czC \text{ and } S_1\equiv a_1xA_1+b_1yB_1+c_1zC_1\]
on the two spheres also correspond by that law.

\Sp{Proof}. From the expressions for \(M\) and \(S\) we can write
\[aA+bB+cC=mM \text{ and } axA+byB+czC=sS.\]

Accordingly, put
\[bB+cC=mM-aA\equiv J \text{ and } byB+czC=sS-axA\equiv P.\]
Then \(J\) and \(P\) are the points the great circle \(BC\) has in common with the great circles \(MA\) and \(SA\) (cf. \Go{en-fig-MB2_167.21}{Fig. 21}), and the ratios are
\[\frac{\sin BJ}{\sin JC}=\frac{c}{b}, \quad \frac{\sin BP}{\sin PC}=\frac{cz}{by}\]
hence
\[(BCJP)=\frac{y}{z}.\]

Likewise, if \(K\) and \(Q\) denote the intersections of the great circle \(CA\) with \(MB\) and \(SB\), we find
\[(CAKQ)=\frac{z}{x}.\]

\Figs{\OneFig{MB2_167.21}{21}}
Further, let the points \(J_1\), \(P_1\), \(K_1\), \(Q_1\) on the second sphere have the same meaning as the points of the same name on the first, so that \(J_1\) denotes the intersection of \(B_1C_1\) with \(M_1A_1\), etc. Then in the same way
\[(B_1C_1J_1P_1)=\frac{y}{z} \text{ and } (C_1A_1K_1Q_1)=\frac{z}{x}\]
hence
\[(BCJP)=(B_1C_1J_1P_1) \text{ and } (CAKQ)=(C_1A_1K_1Q_1).\]

But by hypothesis and by construction the points \(A\), \(B\), \(C\), \(J\), \(K\) correspond to the points \(A_1\), \(B_1\), \(C_1\), \(J_1\), \(K_1\). By the last two equations, then, \(P\) and \(P_1\) correspond, as do \(Q\) and \(Q_1\). Hence the intersections of \(AP\) with \(BQ\) and of \(A_1P_1\) with \(B_1Q_1\), that is, \(S\) and \(S_1\), are also corresponding points.

9) Suppose we are given the four points \(A\), \(B\), \(C\) and \(M\) on a sphere, where
\[M\equiv aA+bB+cC\]
\NFolio{MB2}{168}and hence also the ratios \(a:b\) and \(b:c\). Suppose we are given an equation between the ratios \(x:y\) and \(y:z\), or a homogeneous equation between \(x\), \(y\), \(z\), without being given the ratios individually, so that the locus of \(S\) \((\equiv axA+byB+czC)\) is a spherical curve. By the preceding theorem, this curve and the curve constructed from the same equation with respect to the expression
\[a_1xA_1+b_1yB_1+c_1zC_1\]
are related by a collineation. Indeed, any two points, one on each curve, for which \(x\), \(y\), \(z\) are in the same ratios to one another correspond. In addition, \(A\), \(B\), \(C\), \(M\) and \(A_1\), \(B_1\), \(C_1\), \(M_1\) are corresponding points whether they belong to the curves themselves or not.

Two curves constructed from two different equations, one with respect to the expression \(axA+byB+czC\) and the other with respect to \(a_1xA_1+b_1yB_1+c_1zC_1\), are not related by a collineation, at least not in such a way that \(A\), \(B\), \(C\) and \(aA+bB+cC\) would correspond to \(A_1\), \(B_1\), \(C_1\) and \(a_1A_1+b_1B_1+c_1C_1\). For this reason, and because choosing different fundamental points does not change the order to which a curve belongs, two curves of different orders cannot be related by a collineation in any way.

10) Let \((x, y, z)\) denote a homogeneous function of \(x\), \(y\), \(z\). Call the curve determined by the equation
\[(x, y, z)=0\]
\(l\), \(l_1\) or \(l_2\), according to which of the three expressions
\[\begin{gathered} axA+byB+czC, \\ a_1xA_1+b_1yB_1+c_1zC_1, \quad b_1xB_1+a_1yA_1+c_1zC_1 \end{gathered}\]
we start with.

Thus \(l\) and \(l_1\) are two curves related by a collineation, with the points \(A\), \(B\), \(C\) and \(aA+bB+cC\), \((\equiv M)\), corresponding to \(A_1\), \(B_1\), \(C_1\) and \(a_1A_1+b_1B_1+c_1C_1\) \((\equiv M_1)\). Likewise, \(l\) and \(l_2\) are related by a collineation, with \(A\), \(B\), \(C\), \(M\) and \(B_1\), \(A_1\), \(C_1\), \(M_1\) as corresponding points. In general the curves \(l_1\) and \(l_2\), which are likewise related by a collineation, will differ. But suppose \((x, y, z)\) is symmetric in \(x\) and \(y\). Then for the equation of \(l_2\) we can also write
\[(x, y, z)=0\]
\NFolio{MB2}{169}and this equation, together with the expression
\[a_1yA_1+b_1xB_1+c_1zC_1\]
for \(l_2\), gives a curve identical to \(l_1\). So if the function \((x, y, z)\) is symmetric in \(x\) and \(y\), the curves \(l\) and \(l_1\) are also related by a collineation in which \(A\), \(B\), \(C\), \(M\) and \(B_1\), \(A_1\), \(C_1\), \(M_1\) correspond.

Consequently, if \((x, y, z)\) is symmetric in \(x\), \(y\), \(z\) jointly, the curves \(l\) and \(l_1\) can be put in correspondence in six different ways, for we can then let the points \(A\), \(B\), \(C\) correspond to \(A_1\), \(B_1\), \(C_1\) taken in any order. But \(M_1\) always corresponds to \(M\), since the coefficients \(a_1\), \(b_1\), \(c_1\) always remain attached to the points \(A_1\), \(B_1\), \(C_1\) respectively.

\ShortRule
\Head{\HeadMark{4-h646}{On the Relationship of Collineation between Lines of the Third Order}On the Relationship of Collineation between Lines of the Third Order}
\SecKey{4-s46}§ 46. With what precedes, there will now be no difficulty in determining the conditions under which two spherical lines of the third order are related by a collineation. We need only take into account two further facts that are easily proved. For two spherical (or plane) curves related by a collineation, every point of inflection, node or cusp of one curve corresponds to a special point of the same kind on the other, and the two circles tangent to the curves at two corresponding points also correspond (cf. \Go{en-4-s5}{§ 5}).

So if one of two lines of the third order related by a collineation has three points of inflection, the other must also have three. Except in the case considered in \Go{en-4-s42}{§ 42}, the equation of such a line with respect to the expression
\[axA+byB+czC\]
can always be put in the form
\[\sqrt[3]{xyz}=\frac{1}{3}g(x+y+z)\]
(\Go{en-4-s35}{§ 35}). Thus any two such lines are related by a collineation if they have the same characteristic \(g\) and hence a common equation. The central point \(aA+bB+cC\) of one corresponds to the central point of the other, and, as \NFolio{MB2}{170}it should be, the points \(bB-cC\), \(cC-aA\), \(aA-bB\), that is, the points of inflection (\Go{en-4-s31}{§ 31}) of one, correspond to the points of inflection of the other, the fundamental circles \(BC\), \(CA\), \(AB\), that is, the tangent circles at the points of inflection of one line, to the same circles on the other, and so on. Since the equation is moreover symmetric in \(x\), \(y\), \(z\), we can set the points \(A\), \(B\), \(C\) for one line in correspondence with the points of the same name for the other, or, what comes to the same thing, the three points of inflection of one with the three points of inflection of the other, in any order. The two lines are therefore related by a collineation in six different ways.

Furthermore, for two lines each with three points of inflection to be related by a collineation, the points of inflection of one must correspond to those of the other, and so must the triangles (\(ABC\) and \(A_1B_1C_1\)) formed by their tangents at the points of inflection. The lines therefore cannot be related by a collineation if they have different characteristics and their equations with respect to these triangles are consequently different.

\emph{Two lines of the third order each having three points of inflection are therefore related by a collineation if and only if their characteristics are equal, and then in six different ways.}

In particular, this holds for all lines with characteristic \(1\), which accordingly have an isolated point (\Go{en-4-s36}{§ 36}).

What we have just said about lines with three points of inflection in general holds also for the special case discussed in \Go{en-4-s42}{§ 42}, when the tangents at the three points of inflection \(F\), \(G\), \(H\) intersect at a point \(C\). For the equation of such a line with respect to the expression
\[fxF+gyG+kzC,\]
namely
\[z^{3}=xy(x-y)\]
contains no constant still to be determined. Hence all these lines are related by a collineation. And since, as \Go{en-4-s42}{§ 42} shows, the same equation arises when we take another pair of points of inflection as fundamental points in place of \(F\) and \(G\), any two of these lines can also be related by a collineation in six different ways. Finally, it follows directly from the principle of collineation that none of these lines can be related by a collineation to a line whose three tangents at the points of inflection do not intersect at a point.

\emph{As for lines of the third order with a node,} \NFolio{MB2}{171}\emph{they are all related to one another by a collineation}, since their equation with respect to the expression
\[ctC+duD+evE,\]
namely
\[8tuv=(u+v)^{3}\]
(\Go{en-4-s43}{§ 43}), contains no constant still to be determined.

Since the equation is symmetric in \(u\) and \(v\), any two of these lines can be related in two ways. If we have constructed one line with the four points \(C\), \(D\), \(E\) and \(L\) \((\equiv cC+dD+eE)\) and the other with the four corresponding points \(C_1\), \(D_1\), \(E_1\) and \(L_1\), we can also let \(E_1\) correspond to \(D\) and \(D_1\) to \(E\). That is, the two tangents \(CD\) and \(CE\) at the node \(C\) of one line can be made to correspond in either order to the two tangents at the node of the other. But no two such lines can be related by a collineation in a third way, since the node \(C\) and the point of inflection \(B\) of one line and the tangents drawn to the line through these points, \(CD\) and \(CE\), \(BDE\) and \(BL\), must correspond to the same elements of the other.

\emph{Finally, just as all lines with a node are related by a collineation, so are any two lines with a cusp}. For their equation with respect to the expression
\[axA+byB+czC\]
is
\[y^{2}z=x^{3}\]
(\Go{en-4-s44}{§ 44}), which contains no arbitrary constant. The cusp \(C\), the point of inflection \(B\) and the intersection \(A\) of the tangents drawn at \(C\) and \(B\) for one line correspond to the elements of the same name for the other. Any two such lines can, however, be related by a collineation in infinitely many ways. The point \(aA+bB+cC\) is an arbitrary point of one line, and as the corresponding point \(a_1A_1+b_1B_1+c_1C_1\) we can choose any point of the other at will.

\SecKey{4-s47}§ 47. If two spherical lines are related by a collineation, so are their central projections onto planes, and conversely, if two plane lines are related by a collineation, so are their spherical projections. Everything said in the preceding section about the relation of collineation between \emph{spherical} lines of the third order must therefore hold word for word for \emph{plane} lines of that order as well.

\NFolio{MB2}{172}\emph{Thus, if one of two plane lines of the third order has three points of inflection, or in place of two of them a node or a cusp, then for the other to be related to the first by a collineation it must have, in the first case, three points of inflection, in the second a node and in the third a cusp. In the second and third cases no further condition need be met. In the first, however, the tangents at the three points of inflection of the line that is to correspond must intersect at one point or fail to do so according as those of the first line do or do not intersect at one point. And if the three tangents do not intersect at one point for either line, the characteristic of one must also equal that of the other.}

In \Go{en-4-s40}{§ 40} we constructed a curved surface with the property that every section by a plane parallel to a certain base plane gave a line of the third order with three points of inflection at infinity and a characteristic proportional to the distance \(g'\) of the cutting plane from the base plane. This surface may therefore be taken to represent all plane lines of the third order with three points of inflection, since each such line is related by a collineation to a certain section of the surface parallel to the base plane.

Even the line whose tangents at the three points of inflection meet at a point can be regarded as a section of this surface. For the greater the distance \(g'\) of the cutting plane from the base plane on either side, the farther from the central point are the points on the three hyperbolic curves of the section that are nearest to it. In comparison with the curves themselves, the finite triangle formed by the asymptotes of the three curves projected at right angles onto the base plane, and having the central point for its center, thus dwindles as if to a mere point. So when \(g'\) is infinitely large, the section may be taken as one of the lines considered in \Go{en-4-s42}{§ 42}, only magnified infinitely. This also agrees with the remark there that the characteristic \(g'\) of such a line is infinitely large.

\ShortRule
\NFolio{MB2}{173}\Head{\HeadMark{4-h661}{Classification of Lines of the Third Order into Genera}Classification of Lines of the Third Order into Genera}
\SecKey{4-s48}§ 48. Under the stipulation in \Go{en-4-s2}{§ 2}, the lines of the third order were to be divided into genera according to the principle of collineation, so that any two of these lines would belong to the same genus or to different ones according as they were or were not related by a collineation. On this basis, lines with a node would make up one genus and lines with a cusp a second. The remaining genera would contain all lines with three points of inflection. But there would be infinitely many of these genera, since a separate genus would correspond to each characteristic and the characteristic can have any positive or negative, rational or irrational numerical value, and can even be infinite.

Now although giving the characteristic does express something peculiar to the line, and the line can accordingly have countless different forms, such a distinction could not be called a classification. For under the law of continuity the passage from one genus to another would go through infinitely many others. In these circumstances, if we are unwilling to give up collineation as the highest principle of classification, it seems most fitting to settle on the following rule for division into genera. Count any two lines as belonging to different genera if we can tell, without first making a measurement, that they are not related by a collineation. But if we cannot tell this without making a measurement first, count them as belonging to the same genus.

With that settled, the lines with three points of inflection will fall into five genera by \Go{en-4-s36}{§ 36}. To see this, consider first only spherical lines and draw three tangent circles at the points of inflection of such a line, assuming to begin with that they do not intersect at a point. These circles and the circle of inflection divide the sphere into eight triangles and six quadrilaterals, of which all six quadrilaterals and six of the eight triangles border on the circle of inflection (\Go{en-4-s35}{§ 35}).

Now count in the \Sp{first} genus all lines consisting solely of a curve winding through the six triangles that lie along the circle of inflection. The characteristic \(g\) of each such line is greater than \(1\) and finite.

\NFolio{MB2}{174}If an isolated point is added to a curve of that form, count the line in the \Sp{second} genus. For this line \(g=1\).

In lines of the \Sp{third} genus the isolated point has expanded into an isolated curve, and \(g\) lies between \(1\) and \(0\). From \Go{en-4-s36}{§ 36} we know that the point and its antipode, like the curve and its antipodal curve, are always to be found in the two antipodal triangles that do not border on the circle of inflection.

The \Sp{fourth} genus comprises all lines consisting of a curve that runs through the six quadrilaterals. For these lines \(g\) has a negative finite value.

The \Sp{fifth} genus is made up of the lines whose tangents at the three points of inflection intersect at a point, and for which \(g\) is infinitely large.

Of these five genera, the second and the fifth can also be viewed simply as transitional genera, the second as the transition from the first to the third, and the fifth as the transition from the fourth to the first, since the infinitely large \(g\) in the fifth can be taken as positive or negative alike. The transition from the third to the fourth genus, left out of the count here, consists of a system of three great circles, into which the line is transformed for \(g=0\) (\Go{en-4-s36}{§ 36}).

To these five genera of lines with three points of inflection we add as the \Sp{sixth} and \Sp{seventh} genera all the lines in which a node or, respectively, a cusp has taken the place of two of the three points of inflection.

\SecKey{4-s49}§ 49. Now the plane lines of the third order must fall into seven genera just like the spherical lines, and it will be easy to give the features by which each genus is recognized. If the line to be classified has only one point of inflection and a node or a cusp instead of the two others, it belongs in the former case to the sixth genus and in the latter to the seventh. If, on the other hand, it has three points of inflection, draw three tangents at these points. If they intersect at a point, count the line in the fifth genus. Otherwise the three tangents and the straight line joining the three points of inflection divide the plane in general, that is, when no two of these four straight lines are parallel, into two finite triangles, one finite quadrilateral and eight infinite regions (cf. \Go{en-fig-MB2_175.22}{Fig. 22}). When this figure is projected onto the sphere, the two plane triangles give two spherical triangles and the plane quadrilateral gives a spherical \NFolio{MB2}{175}quadrilateral. But the eight infinite regions correspond to alternating triangles and quadrilaterals on the sphere, so that only quadrilaterals border on the sides of triangles and conversely\Fn{In the figure, the regions corresponding to the spherical triangles and quadrilaterals are marked \(+\) and \(-\) respectively.}. Now since a spherical line of the fourth genus winds through all the quadrilaterals, the plane line also belongs to this genus if part of it lies within the finite quadrilateral. If none of the line is found inside the quadrilateral, it belongs to one of the first three genera, to the second if it has an isolated point and otherwise to the first or third. To decide between these, use the method given in \Go{en-4-s14}{§ 14} to see whether the line consists of a single curve or is made up of two. In the first case it is a line of the first genus, in the second a line of the third.

\Figs{\OneFig{MB2_175.22}{22}}
Here is another way to distinguish the first genus from the third. See whether the plane line contains a curve, call it \(\lambda\), that runs continuously (through regions marked \(+\), hence triangular regions) and has two infinite branches extending in opposite directions. If there is such a curve, a line of the first genus differs from one of the third in consisting of \(\lambda\) alone. But if there is no curve like \(\lambda\), the third genus is distinguished from the first by the presence of a finite curve that closes on itself. The reason is that the curve \(\lambda\), with only one pair of infinite branches, projects onto the sphere as a single curve. The great circle \(\nu\) (\Go{en-4-s13}{§ 13}), which is parallel to the plane of \(\lambda\), cuts this curve in only one point. If there is no curve like \(\lambda\), the great circle \(\nu\) must have three points in common with the single curve belonging to the spherical projection of the line and so cannot also meet the twin curve, if there is one.

We would now have to add the changes that the \NFolio{MB2}{176}preceding rules undergo when one or more of the special points of the line, or one of the straight lines determined by these points, moves to infinity. But as it poses no difficulty at all to work out these changes, let it suffice to look once more at \emph{Newton}'s five parabolas as an example of this and to observe that the parabola pura represents a line of the first, fourth or fifth genus according as the tangents drawn at its two symmetric points of inflection converge toward the vertex, diverge, or are parallel to one another, while the other four parabolas may be taken to represent the other four genera.

Still less is there room here to describe the different \Sp{species} of lines belonging to each of the seven genera. I will only note that on the sphere the different species of one and the same genus are distinguished by how the great circle parallel to the plane of projection lies with respect to the spherical line representing the genus. So we can get a rough idea of the forms of the different species of the same genus simply by taking a sphere with the line representing the genus drawn on it, viewing it from far away and from different points of view, and imagining each time that the parts of the line that meet the apparent rim of the sphere turn into infinite branches.

\selectlanguage{english}\frenchspacing
\UnitStart{5}{No. 5}{5. Author’s Notice of the Paper ``On the Fundamental Forms of Lines of the Third Order’’ (1848)}
\Source{\emph{Leipziger Sitzungsberichte}~2 (1848). \emph{Gesammelte Werke}~II (1886), pp.~177--182}
\PaperTitle{\NFolio{MB2}{177}Author's Notice of the Paper ``On the Fundamental Forms of Lines of the Third Order''}
\Center{[Berichte über die Verhandlungen der Königlich Sächsischen Gesellschaft der Wissenschaften, 1848, p. 12--15.]}
\NFolio{MB2}{179}My aim in writing this paper was to find as natural a basis as possible for classifying lines of the third order. To this end I started from the relationships of collineation and affinity discussed in my barycentric calculus. As far as is needed here, these two concepts may be explained as follows. Two plane curves are said to be related by a collineation if one can be taken as a perspective image of the other, so that both can be cut from one and the same cone. In the special case where the two curves are in perspective position with the eye at infinity, so that both are sections of one and the same cylinder, one curve is said to be affine to the other and to any third curve similar to the other.

Thus all lines of the second order are related by a collineation, for they can all be cut from one and the same cone. They fall into two main species, ellipses and hyperbolas, and all those belonging to one and the same main species are affine to one another. There is also a transitional species, the parabola, and everyone knows that all parabolas are similar to one another.

Since the different species of lines of the second order can thus be determined by the relationships they bear to one another, I tried to use these relationships as the principle for classifying lines of the third order as well. What makes the investigation a little more involved is that while all lines of the second order are related by a collineation, this is not true of all those of the third. This led me, before attempting to sort the lines of the third order by \Sp{species}, to arrange them by a \NFolio{MB2}{180}higher grouping, by \Sp{genera}, so that all lines of the third order that are related by a collineation and can thus be cut from one and the same cone are counted as belonging to one and the same genus. Only then are all lines of the same genus that are also affine to one another grouped into one species of that genus.

Each genus, then, is represented by a separate conical surface. Such a surface has a far less simple form than the ordinary conical surface with a circular base. But it is easy to visualize it by means of the curve in which it cuts a sphere drawn with the vertex of the cone as center and with any radius. This spherical curve is plainly identical with the central projection onto the sphere of any of the plane curves that can be cut from the conical surface. Conversely, if we project the spherical curve along straight lines drawn from the center of the sphere onto arbitrarily placed planes, we get sections of the cone and thus only lines of one and the same genus. We may therefore take this spherical curve to represent the genus and so picture all the different genera by as many different curves on the sphere.

This already shows the advantage of considering first the central projections of the \emph{plane} lines of the third order onto a sphere, that is, the \emph{spherical} lines of the third order. For while in the plane we are to group the lines first into species and then the species into genera, on the sphere the different species of a genus merge into one form. So we have only as many distinct forms on the sphere as there are genera in the plane. There is also the noteworthy fact that the infinite branches that always accompany a \emph{plane} line of the third order and, I am almost tempted to say, leave it disfigured and torn apart, disappear on the sphere. A \emph{spherical} line of the third order, like a spherical algebraic line in general, consists only of one or more curves that close on themselves, and thus has a far simpler form that is easier to take in than that of the plane line.

In this way, using only the law of continuity and the theorem that a great circle cuts a spherical line of the third order in either three pairs or one pair of antipodal points, I was able to determine in advance the essentially different forms \NFolio{MB2}{181}that such a line can possibly have. That investigation led me to a few other results concerning the nature of spherical lines in general that struck me as remarkable. To give just one of them, it is impossible to join two antipodal points of a sphere by a spherical curve other than half a great circle without the curve having special points, at least one of them a point of inflection.

Whether these forms, reached by the simplest geometrical considerations, also belong to lines of the third order in virtue of their algebraic equation is a question that only calculation can decide. For although the forms given by the equation must be among those found geometrically, it might be that some of the latter could not be derived from the equation. An analytical investigation shows, however, that all those geometric forms have an algebraic basis too, for they coincide exactly with the forms given by projecting \emph{Newton}'s five parabolas onto the sphere.

For \emph{Newton}, in his \emph{Enumeratio linearum tertii ordinis}\Fn{\emph{Newton}, Analysis per quantitatum series, fluxiones ac differentias, cum enumeratione linearum tertii ordinis (1723): V, Genesis curvarum per umbras (p. 93).}, states without proof that just as a circle held before a luminous point gives all lines of the second order by its shadow, five diverging parabolas produce all lines of the third order by theirs.

This beautiful theorem has always been considered one of the most difficult, and it seems, as \emph{Chasles} puts it in his history of geometry\Fn{\emph{Chasles}, Aperçu historique sur l'origine et le developpement des méthodes en géométrie, Chap. IV, § 4 (p. 143 of \emph{Sohnke}'s translation).}, that the analytical considerations from which several geometers have drawn sufficient proofs of the truth of the theorem have failed to penetrate its nature and underlying idea.

Whether and to what extent I have succeeded, in the paper that is shortly to appear, in giving a simple and concise proof of \emph{Newton}'s theorem and so establishing on a sufficient footing the true principle for classifying lines of the third order, I leave to others to judge. The calculus I used for this purpose is the spherical algorithm \NFolio{MB2}{182}I published in the collection of papers issued two years ago by the Jablonowski Society\Fn{Cf. pp. 1--54 of the present volume.}. Since I could not assume that every reader of my present paper had seen the earlier one, I have set out the algorithm afresh here, though in a simpler, if less geometrical way, basing it on the familiar theorems about equilibrium among forces acting on a freely moving point.

The further investigations I carried out with the aid of this calculus on the nature of lines of the third order and their relations to one another do not readily lend themselves to a summary.

\selectlanguage{english}\frenchspacing
\UnitStart{6}{No. 6}{6. On the Shape of Spherical Curves That Have No Special Points (1848)}
\Source{\emph{Leipziger Sitzungsberichte}~2 (1848). \emph{Gesammelte Werke}~II (1886), pp.~183--188}
\PaperTitle{\NFolio{MB2}{183}On the Shape of Spherical Curves That Have No Special Points}
\Center{[Berichte über die Verhandlungen der Königlich Sächsischen Gesellschaft der Wissenschaften, 1848, p. 179--182.]}
\SecKey{6-s1}\NFolio{MB2}{185}§ 1. \emph{If a great circle is drawn tangent to a spherical curve free of special points---that is, a spherical curve that has neither points of inflection nor cusps nor corners and does not intersect itself---and if the curve, continued to one side from the point of tangency \(A\), meets the circle again} (cf. \Go{en-fig-MB2_185.1}{Fig. 1}), \emph{then the arc traced on the circle from \(A\) to the same side as far as the intersection \(B\) is greater than a semicircle.}

The following consideration will readily convince us that this theorem is true. Call the directions indicated in the theorem, in which the curve is to be continued and the arc traced along the circle, the positive directions of the curve and the circle. They are shown by arrows in \Go{en-fig-MB2_185.1}{Fig. 1}. Now hold the circle tangent to the curve at \(A\), call it \(a\), fixed in position, and let a second great circle \(c\) move along the curve, remaining tangent to it, so that its point of tangency \(C\) moves from \(A\) along the curve in the positive direction. The intersection of \(c\) with \(a\), namely the intersection \(D\) that lies on the positive side along \(c\), will at first be the point \(A'\) antipodal to \(A\). From there it will go on without a break in the positive direction along \(a\) until the point of tangency \(C\) comes back to the circle \(a\), that is, until the curve intersects \(a\). But if \(C\) has yet to reach \(a\) by the time \(D\) reaches \(A\), it cannot do so later either. For if, when \(D\) coincides with \(A\), \(C\) has reached only the point \(C_m\) on the curve \NFolio{MB2}{186}(cf. \Go{en-fig-MB2_186.2}{Fig. 2}), then, by the assumed nature of the curve, the rest of it will lie in the region enclosed by the arc \(AC_m\) of the curve and the circular arc \(C_mA\) tangent to it. Hence when the curve reaches \(a\), if it does so at all, it must do so in the half of \(a\) that lies on the positive side of \(A'\), say at \(B\). Thus along \(a\) it lies more than a semicircle from \(A\) on that same side.

\Figs{\OneFig{MB2_185.1}{1}}
If the part of the curve extending from \(A\) to the positive side meets the circle \(a\) at \(B\), the arc of the curve going from \(A\) to the negative side cannot also meet \(a\). For, by the same reasoning as before, the next meeting would have to occur in the semicircle lying on the negative side of \(A\). But for that to happen the negative arc of the curve would have to pass through the positive arc \(AB\) somewhere, which is against the nature of the curve. We therefore conclude:

\Figs{\OneFig{MB2_186.2}{2}}
\emph{Of the two parts of the curve issuing from the point of tangency \(A\), only one can meet the tangent circle \(a\) again.}

\SecKey{6-s2}§ 2. The meeting at \(B\) is either a second tangency or a crossing of the curve and the circle \(a\). In the first case, apart from the two points of tangency \(A\) and \(B\), the curve lies entirely on one side of the circle, and each of its two sides ends in an ever-narrowing spiral (cf. \Go{en-fig-MB2_186.3}{Fig. 3}). The circle \(a\), however, is divided at \(A\) and \(B\) into two unequal halves, such that one can get from any point of the smaller half to any point of the curve without crossing the circle or the curve, but cannot do so from any point of the larger half.

\Figs{\OneFig{MB2_186.3}{3}}
It can also happen that neither of the two parts of the curve issuing from the point of tangency meets the tangent circle again, however far they are continued. Except for the one point of tangency, the curve then lies entirely on one side of the circle. It either has the double spiral shape described above (cf. \Go{en-fig-MB2_186.3}{Fig. 3}), where we now have to imagine the tangent circle drawn, \NFolio{MB2}{187}say, at \(C\), or it is a simple line that closes on itself.

There remains the case in which a great circle is tangent to the curve and the circle cuts the curve on one side of the point of tangency. Let the circle move along the curve toward that same side, staying tangent to it, and suppose that its next meeting with the curve always remains a crossing (cf. \Go{en-fig-MB2_187.4}{Fig. 4}) and never becomes a tangency. Then the part of the curve that lies from the outset on the other side of the point of tangency and inside the circle, by \Go{en-6-s2}{§ 2}, is joined by an ever greater part of the curve within the hemisphere bounded by the circle. Thus there is no point of the curve that cannot be brought, together with the whole preceding part of the curve, into the hemisphere bounded by the tangent circle by continuing to move that circle.

\Figs{\OneFig{MB2_187.4}{4}}
If the first meeting of the curve with the tangent circle after the point of tangency should turn from a crossing into a tangency by merging with the next crossing, the first case just noted occurs. Then the curve, apart from the two points of tangency, which are not diametrically opposite, lies inside the tangent circle.

\SecKey{6-s3}§ 3. \emph{It follows from all this that a spherical curve without special points can have three different forms. Either it closes on itself, or it runs out into two narrowing spirals, one on each side, or it forms a single spiral that narrows on one side, widens on the other and in doing so asymptotically approaches a great circle or the concave side of another curve that closes on itself, has no special points and is therefore smaller than a great circle. But one can always find a great circle that encloses it completely without meeting it. Finally, it follows that no two points of a spherical curve free of special points can be antipodal.}

\selectlanguage{english}\frenchspacing
\UnitStart{7}{No. 7}{7. On a Method for Passing from Relations in the Geometry of the Line to Corresponding Theorems in … (1852)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~4 (1852). \emph{Gesammelte Werke}~II (1886), pp.~189--204}
\PaperTitle{\NFolio{MB2}{189}On a Method for Passing from Relations in the Geometry of the Line to Corresponding Theorems in Plane Geometry}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft d. Wissenschaften, math.-phys. Klasse, 1852, vol. 4, p. 41--54\Fn{Reprinted in Crelle's Journal für die reine und angewandte Mathematik, vol. 52 (1856).}.]}
\SecKey{7-s1}\NFolio{MB2}{191}§ 1. Of the three parts into which geometry has been divided in keeping with the nature of space, the geometry of the line is by far the simplest. For all we consider here is a system of points on a straight line and relations between the distances from one point to another. And all these relations follow by repeatedly applying the simplest of them. It says that if two segments of a straight line have an endpoint in common and the other two endpoints lie on opposite sides of it, the segment between those other endpoints equals the sum of the first two segments. Or, more generally and in symbols, if \(A\), \(B\), \(C\) are three points on a straight line, then, in whatever order the three points follow one another on that line, we always have
\[AB+BC=AC\]
provided we take due account of the directions determined by the order of the letters in the expressions for the segments and of the resulting signs of the segments.

Despite this great simplicity, the geometry of the line has already been the subject of several very remarkable investigations. The mathematical collections of \emph{Pappus} (Book 7) already give a long series of theorems about relations between segments of a straight line, and more recent geometers have both extended these theorems and added new ones.

Lately I have managed to extend these theorems still further by finding a method that gives, for every theorem about a system of points on a straight line, a corresponding theorem for \NFolio{MB2}{192}a system of points in a plane. I arrived at it by considering that if several segments of a straight line are to satisfy an equation, and every endpoint of the segments but one is given directly, that one point is determined by the equation but cannot always be constructed. For its distance from one of the given points, and hence from all the others, can turn out to be of complex form, so that the point itself is imaginary on the straight line. We now know, however, that although such a point cannot be constructed as a real point on the straight line where it ought properly to lie, it can be constructed as a real point in a plane drawn through that line. Indeed, if \(A\) is one of the given points on the straight line, \(P\) the point sought, and the segment is found to be
\[AP=x+y\sqrt{-1}\]
then \(P\) is the point of the plane whose rectangular coordinates are \(x\) and \(y\) with the straight line as the axis of abscissas and \(A\) as the origin.

This may lead us to regard the endpoints of all the segments occurring in the equation from the outset as imaginary points of the straight line and hence as real points of the plane. On this view, the equation itself will express one relation, or rather two, that hold for a plane figure and correspond to the relation that the same equation originally represents for a system of points on a straight line.

To get these two relations for the plane, we could set the distances of the endpoints of the segments from a single point on the line, taken as origin, equal to
\[x+y\sqrt{-1}, \quad x'+y'\sqrt{-1}\]
etc. The segments themselves, as differences of pairs of these distances, would likewise be of complex form. Substituting these complex expressions for the segments in the equation relating them would then give a result of the form
\[X+Y\sqrt{-1}=0\]
where \(X\) and \(Y\) are each a real function of the coordinates \(x\) and \(y\), \(x'\) and \(y'\), etc., of the points of the plane figure. The two relations themselves would then be
\[X=0 \text{ and } Y=0.\]

\SecKey{7-s2}\NFolio{MB2}{193}§ 2. There is, however, a much better route for most of the relations in question, if we wish to go \emph{from the straight line through the realm of the imaginary to the plane}. Here is a more precise description of the route.

If \(A\) and \(B\) are two points in a plane, distinguish the real value of the segment \(AB\) from its complex value.

To specify the real value, we must first fix a unit of length and decide which of the two directions in which the straight line through \(A\) and \(B\) can be traversed is to be positive. The real value of \(AB\) is then the number of units by which \(AB\) is measured, and this number is taken as positive or negative according as the direction from \(A\) to \(B\) is the positive or the negative direction of the line.

To specify the complex value of the segment, in addition to the two preceding choices we must first fix an arbitrary direction in the plane as the reference direction and take one of the two senses in which a line can be rotated in the plane as the positive sense. Once these are fixed, the complex value of \(AB\) is the real value of \(AB\) times a certain function of the angle the line \(AB\) makes with the reference direction. The angle meant here is the angle through which a line pointing in the reference direction must be rotated in the positive sense before its direction is identical with the positive direction of the line \(AB\). If \(\alpha\) denotes the angle, the function of the angle is the familiar
\[\cos\alpha+\sqrt{-1}\cdot \sin\alpha\]
which we will write below simply as \(\varphi(\alpha)\). Thus, if we write the real value of the segment \(AB\) simply as \(AB\), its complex value as \([AB]\) and a line pointing in the reference direction as \(x\), then
\[[AB]=AB\cdot \varphi(x^{\wedge}AB).\]

From this one sees readily, to begin with, that for any three points \(A\), \(B\), \(C\) in the plane
\[[AB]+[BC]=[AC].\]
For by the nature of the function \(\varphi\), this equation says simply that if we project the points \(A\), \(B\), \(C\) at right angles, first onto the line \(x\) and then onto a line in the plane perpendicular to \(x\), in either case the sum of the projections of \(AB\) and \NFolio{MB2}{194}\(BC\) equals the projection of \(AC\). The complex values of the distances between any three points in a plane thus satisfy the same simple relation as the real values of the distances when the three points lie on a straight line. We noted at the outset that any more involved relation between segments of a straight line is the result of combining such simple equations between the distances separating three points. And the same simple equations hold for any three points in the plane, provided we use complex values for the distances where we used real values before. So any identity between the distances separating points on a straight line must still hold when we take the points to lie anywhere in a plane and read the distances in the complex sense instead of the real sense. Working out the equation so understood, in particular by using the familiar properties of the function \(\varphi\),
\[\varphi(\alpha)\cdot \varphi(\beta)=\varphi(\alpha+\beta) \text{ and } \frac{\varphi(\alpha)}{\varphi(\beta)}=\varphi(\alpha-\beta),\]
reduces it, as above, to the form
\[X+Y\sqrt{-1}=0\]
and the equations
\[X=0, \quad Y=0\]
give the relations sought.

The two examples treated below (I, II) will shed still more light on the matter. I will also take the opportunity to show how to use an algorithm for angles that corresponds to the one I first used in my ``barycentrischen Calcul'' for lines, areas of triangles and tetrahedra. Using signs for things that have position only and no magnitude, this algorithm expresses the arithmetical relations between the parts of the figure in formulas that hold for all possible positions (cf. ``Baryc. Calcul,'' end of the preface).

\ShortRule
\NFolio{MB2}{195}\Head{\HeadMark{7-h716}{I. Reduction of a Quadrilateral to a Triangle}I. Reduction of a Quadrilateral to a Triangle}
\SecKey{7-s3}§ 3. If \(A\), \(B\), \(C\), \(D\) are any four points on a straight line, then
\[BC=BD-CD, \quad CA=CD-AD, \quad AB=AD-BD.\]

If we multiply these three equations by \(AD\), \(BD\), \(CD\) respectively and then add them, we get
\[AD\cdot BC+BD\cdot CA+CD\cdot AB=0.\]

Therefore, when four points \(A\), .., \(D\) lie anywhere in a plane, the relation
\[\EqKey{en-eq-719-1}[AD][BC]+[BD][CA]+[CD][AB]=0. \tag{1}\]
must also hold. Now
\[[AD]=AD\cdot \varphi(x^{\wedge}AD) \text{ and } [BC]=BC\cdot \varphi(x^{\wedge}BC)\]
hence
\[[AD][BC]=AD\cdot BC\cdot \varphi(x^{\wedge}AD+x^{\wedge}BC)\]
and the two other terms in \Go{en-eq-719-1}{(1)} can be rewritten similarly. So if for brevity we put
\[AD\cdot BC=p, \quad BD\cdot CA=q, \quad CD\cdot AB=r \tag{2}\]
and
\[\EqKey{en-eq-719-3}\left\{\begin{aligned} x^{\wedge}AD+x^{\wedge}BC&=\alpha, \\ x^{\wedge}BD+x^{\wedge}CA&=\beta, \\ x^{\wedge}CD+x^{\wedge}AB&=\gamma, \end{aligned}\right. \tag{3}\]
then \Go{en-eq-719-1}{(1)} becomes
\[p\cdot \varphi(\alpha)+q\cdot \varphi(\beta)+r\cdot \varphi(\gamma)=0\]
an equation that splits into two when we separate its real part from its imaginary part.
\[\EqKey{en-eq-719-4}\left\{\begin{aligned} p\cos\alpha+q\cos\beta+r\cos\gamma&=0, \\ p\sin\alpha+q\sin\beta+r\sin\gamma&=0. \end{aligned}\right. \tag{4}\]

Now to give a geometrical picture of this result, let \(f\), \(g\), \(h\) be three straight lines in a plane that do not meet at a point and make with a fourth straight line \(v\) in the plane angles equal to \(\alpha\), \(\beta\), \(\gamma\) respectively. Call the intersections of \(g\) with \(h\), \(h\) with \(f\) and \(f\) with \(g\) respectively \(F\), \(G\), \(H\). Then
\[\EqKey{en-eq-720-5}v^{\wedge}GH=\alpha, \quad v^{\wedge}HF=\beta, \quad v^{\wedge}FG=\gamma. \tag{5}\]

Next we have
\[[GH]+[HF]+[FG]=0\]
that is, if we take \(v\) for the reference direction,
\[GH\cdot \varphi(\alpha)+HF\cdot \varphi(\beta)+FG\cdot \varphi(\gamma)=0\]
\NFolio{MB2}{196}an equation that, like the previous one
\[p\cdot \varphi(\alpha)+q\cdot \varphi(\beta)+r\cdot \varphi(\gamma)=0\]
splits into the two equations
\[\begin{aligned} GH\cos\alpha+HF\cos\beta+FG\cos\gamma&=0, \\ GH\sin\alpha+HF\sin\beta+FG\sin\gamma&=0. \end{aligned}\]

From this and from \Go{en-eq-719-4}{(4)} it follows that
\[GH:HF:FG=\sin(\gamma-\beta):\sin(\alpha-\gamma):\sin(\beta-\alpha)=p:q:r\]
and thus
\[\EqKey{en-eq-722-6}GH:HF:FG=AD\cdot BC:BD\cdot CA:CD\cdot AB. \tag{6}\]

Further, from \Go{en-eq-720-5}{(5)} and \Go{en-eq-719-3}{(3)} we can conclude that
\[v^{\wedge}FG-v^{\wedge}HF=x^{\wedge}CD+x^{\wedge}AB-x^{\wedge}BD-x^{\wedge}CA.\]
Just as we have in general, if \(a\), \(b\), \(c\) denote three points on a straight line,
\[ac-ab=bc,\]
\emph{so, just as generally, if \(a\), \(b\), \(c\) stand for three straight lines in a plane}, we have
\[a^{\wedge}c-a^{\wedge}b=b^{\wedge}c.\]

With this the preceding equation reduces to
\[\EqKey{en-eq-724-7}HF^{\wedge}FG=BD^{\wedge}CD+CA^{\wedge}AB=CA^{\wedge}CD+BD^{\wedge}AB \tag{7}\]
and likewise by \Go{en-eq-720-5}{(5)} and \Go{en-eq-719-3}{(3)} we have in addition
\[\left\{\begin{aligned} FG^{\wedge}GH&=CD^{\wedge}AD+AB^{\wedge}BC=AB^{\wedge}AD+CD^{\wedge}BC \\ GH^{\wedge}HF&=AD^{\wedge}BD+BC^{\wedge}CA=BC^{\wedge}BD+AD^{\wedge}CA. \end{aligned}\right. \tag{7}\]

So if for a quadrilateral \(ABCD\) we construct a triangle \(FGH\) whose sides make with one another the angles determined by \Go{en-eq-724-7}{(7)} from the angles of the quadrilateral, then by \Go{en-eq-722-6}{(6)} the sides of the triangle are in the same ratios as the products \(p\), \(q\), \(r\) of the sides and diagonals of the quadrilateral. Conversely, then, for a quadrilateral each of these three products, taken in absolute value, will be smaller than the sum of the other two, so that a triangle can be drawn with lines proportional to them. And the angles in this triangle will have the values given in \Go{en-eq-724-7}{(7)}, or, depending on the sense in which the triangle was drawn, will be equal to their complements to \(360^{\circ}\).

\SecKey{7-s4}§ 4. But if formulas \Go{en-eq-722-6}{(6)} and \Go{en-eq-724-7}{(7)} are to hold generally, we must always take due account of the positive directions of the lines that occur in them. At the outset \NFolio{MB2}{197}we can choose at will the positive directions of the six straight lines joining the four points \(A\), \(B\), \(C\), \(D\) in pairs and likewise the positive direction of one side of the triangle, say \(GH\). This determines the signs of the seven segments \(AD\), \(BD\), \(\ldots\), \(AB\) and \(GH\) and hence by \Go{en-eq-722-6}{(6)} the signs and therefore also the positive directions of \(HF\) and \(FG\). Once we also fix the positive sense of rotation in the planes of the quadrilateral and the triangle, the angles in \Go{en-eq-724-7}{(7)} are completely determined. Indeed, \(HF^{\wedge}FG\) denotes the angle through which the straight line through \(H\) and \(F\) must be rotated in the positive sense for its positive direction to coincide with the positive direction of the straight line through \(F\) and \(G\). The same applies to the other expressions for angles. Note also that for all the expressions \(AD\), \(BD\), \(\ldots\), \(FG\) we must therefore take account of the order of the two letters in each expression in the proportion \Go{en-eq-722-6}{(6)}, though this is no longer necessary in equations \Go{en-eq-724-7}{(7)}. For in \Go{en-eq-722-6}{(6)} the segments \(GH\) and \(HG\) have opposite values, while in \Go{en-eq-724-7}{(7)} \(GH\) and \(HG\) both denote a straight line through \(G\) and \(H\).

The simplest choice now is to fix the positive directions of the seven straight lines \(AD\), \(BD\), \(\ldots\), \(AB\) and \(GH\) so that the expressions of the same name for their segments are positive in \Go{en-eq-722-6}{(6)}. Thus take the positive direction of \(AD\) to be from \(A\) to \(D\), and so on. This makes the segments \(HF\) and \(FG\) positive too, and hence the directions from \(H\) to \(F\) and from \(F\) to \(G\) are positive.

In this way all the directions indicated by the order of the letters in equations \Go{en-eq-724-7}{(7)} for the angles, as we wrote them, can be taken as positive. We can therefore dispense with the notion of a \Sp{positive} direction altogether and interpret the expressions for angles in these equations as follows. Take \(PQ^{\wedge}RS\) as the angle through which the line \(PQ\) must be rotated in the positive sense until its direction from \(P\) to \(Q\), indicated by the order of its letters, coincides with the direction from \(R\) to \(S\) indicated by the order of the letters of the other line.

This also lets us put the equations for angles into a more readily understood form. If we recall that by the preceding explanation \(PQ^{\wedge}QP\) equals \(180^{\circ}\) and write the angle \(PQ^{\wedge}PR\) simply as \(QPR\), as is customary, we get \NFolio{MB2}{198}\[\begin{aligned} HF^{\wedge}FG&=HF^{\wedge}FH+FH^{\wedge}FG=180^{\circ}+HFG, \\ BD^{\wedge}CD&=180^{\circ}+DB^{\wedge}CD=2\cdot 180^{\circ}+DB^{\wedge}DC=BDC, \\ CA^{\wedge}AB&=180^{\circ}+AC^{\wedge}AB=180^{\circ}+CAB, \end{aligned}\]
etc., and equations \Go{en-eq-724-7}{(7)} reduce to
\[\EqKey{en-eq-729-8}\left\{\begin{aligned} HFG&=BDC+CAB=ACD+DBA, \\ FGH&=CDA+ABC=BAD+DCB, \\ GHF&=ADB+BCA=CBD+DAC; \end{aligned}\right. \tag{8}\]
for which, since
\[CAB+BAC=AC^{\wedge}AB+AB^{\wedge}AC=AC^{\wedge}AC=0\]
etc., we may also write
\[\EqKey{en-eq-729-8S}\left\{\begin{aligned} HFG&=BDC-BAC=DBA-DCA, \\ FGH&=CDA-CBA=DCB-DAB, \\ GHF&=ADB-ACB=DAC-DBC. \end{aligned}\right. \tag{8*}\]

\SecKey{7-s5}§ 5. At first, then, we had to pay attention to the order of the letters in each pair only in equation \Go{en-eq-722-6}{(6)} between segments, and no longer in equations \Go{en-eq-724-7}{(7)} for the angles. Now, conversely, the order of the letters matters only in the latter equations and can be disregarded altogether in the former. For in constructing the triangle \(FGH\) from its sides, all that matters is the absolute values of the products \(p\), \(q\), \(r\), to which the sides are to be proportional. We are thus spared having to fix the positive directions of the lines beforehand, without affecting the general applicability of the equations in the least.

Moreover, equations \Go{en-eq-729-8}{(8)} and \Go{en-eq-729-8S}{(8*)}, which we derived on the hypothesis that all seven directions indicated by \(AD\), \(\ldots\), \(AB\) and \(GH\) were positive, must also reappear under any other hypothesis about those directions. Suppose, for example, that of the seven directions we take \(CA\) as negative and leave the other six positive. Then by \Go{en-eq-722-6}{(6)}, \(HF\) becomes negative, but \(FG\) remains positive. Accordingly, to make the definition just given of an expression for an angle applicable to equations \Go{en-eq-724-7}{(7)}, we must write \(AC\) and \(FH\) in place of \(CA\) and \(HF\). The first and third equations are the only ones containing these directions, so they become
\[\begin{aligned} FH^{\wedge}FG&=BD^{\wedge}CD+AC^{\wedge}AB=\ldots, \\ GH^{\wedge}FH&=AD^{\wedge}BD+BC^{\wedge}AC=\ldots, \end{aligned}\]
and one sees at once how these equations agree with the corresponding ones in \Go{en-eq-729-8}{(8)}.

\NFolio{MB2}{199}Finally, here is how one might put into words the result expressed by \Go{en-eq-722-6}{(6)} and \Go{en-eq-729-8}{(8)} or \Go{en-eq-729-8S}{(8*)}.

\emph{If we have four points (\(A\), \(B\), \(C\), \(D\)) in a plane and multiply the distance between any two of them by the distance between the other two, we can construct a triangle (\(FGH\)) with lines proportional to the three products obtained. Now take any angle (say \(F\)) in this triangle. Its opposite side (\(GH\)) is proportional to the product of two distances (\(DA\) and \(BC\)). The angle equals the difference between the angles subtended by one of these distances at the endpoints of the other (\(BC\) viewed from \(D\) and \(A\), or, what comes to the same thing, \(DA\) viewed from \(B\) and \(C\)).}

A remarkable consequence follows at once. \emph{For a plane quadrilateral, take the three ratios between the three products just considered and the three angle differences just considered. If any two of these six elements are given, the other four can be found from them}, just as in a triangle, given any two of its six elements, namely the three ratios between the sides and the three angles, we can determine the other four.

\SecKey{7-s6}§ 6. The following two special cases may deserve particular mention.

1) If three of the four points \(A\), .., \(D\), say \(A\), \(B\), \(C\), are equally far from one another, so that \(D\) is any point in the plane of an equilateral triangle \(ABC\), then the products \(p\), \(q\), \(r\) are in the same ratios as \(AD\), \(BD\), \(CD\). In that case we can construct a triangle with \(AD\), \(BD\), \(CD\) themselves, and the angles of this triangle will respectively equal \(BDC-BAC\), etc.

2) If \(P\), \(Q\), \(R\), \(S\) are four points on a circle, the angle difference \(PRQ-PSQ\) is either zero or \(180^{\circ}\), according as \(R\) and \(S\) lie on the same side or on opposite sides of the straight line \(PQ\), always provided that all angles in the same plane are reckoned in the same sense.

Thus if the four points \(A\), \(B\), \(C\), \(D\) lie on a circle, with \(C\) and \(D\) on opposite sides of \(AB\), then
\[\begin{aligned} BDC-BAC&=0, \\ CDA-CBA&=0, \\ ADB-ACB&=180^{\circ}; \end{aligned}\]
so by \Go{en-eq-729-8S}{(8*)}
\[(\alpha)\quad HFG=0, \qquad (\beta)\quad FGH=0, \qquad (\gamma)\quad GHF=180^{\circ}.\]
\NFolio{MB2}{200}By \((\alpha)\), \(FH\) and \(FG\) have the same direction, and so do \(GF\) and \(GH\) by \((\beta)\). Hence, as also follows from \((\gamma)\) alone, \(F\), \(G\), \(H\) now lie on a straight line, with \(H\) between \(F\) and \(G\). So in the absolute sense, that is, without regard to the direction indicated by the order of the letters,
\[GH+HF=FG.\]
From this, by \Go{en-eq-722-6}{(6)}, follows the familiar equation between the sides and diagonals of a quadrilateral inscribed in a circle.
\[AD\cdot BC+BD\cdot CA=CD\cdot AB.\]

\ShortRule
\Head{\HeadMark{7-h740}{II. Harmonic Position of Four Points in a Plane}II. Harmonic Position of Four Points in a Plane}
\SecKey{7-s7}§ 7. In the equation set up at the beginning of \Go{en-7-s3}{§ 3}, valid for any four points on a straight line, the sum of three products was zero. If we now set two of those products, say the first two, equal to one another and so assume
\[\EqKey{en-eq-741-1}AD\cdot BC=BD\cdot CA, \tag{1}\]
that equation reduces to
\[\EqKey{en-eq-741-2}2BD\cdot CA=BA\cdot CD. \tag{2}\]

Further, if \(M\) denotes the midpoint of \(AB\), that is, a point on the straight line such that
\[MA+MB=0, \tag{3}\]
then we have
\[\begin{gathered} AD=MD-MA, \quad BC=MC-MB=MC+MA, \\ BD=MD-MB=MD+MA, \quad CA=MA-MC. \end{gathered}\]

With these values for \(AD\), \(BC\), etc., \Go{en-eq-741-1}{(1)} becomes
\[\EqKey{en-eq-743-4}MA^{2}=MC\cdot MD. \tag{4}\]

Another form we can give equation \Go{en-eq-741-1}{(1)} is
\[(CA-CD)CB=(CD-CB)CA\]
that is,
\[2CA\cdot CB=CD(CA+CB)\]
or, since
\[CA+CB=CM+MA+CM+MB=2CM,\]
\[\EqKey{en-eq-744-5}CA\cdot CB=CD\cdot CM \tag{5}\]
\NFolio{MB2}{201}and \Go{en-eq-741-1}{(1)} can be rewritten in several more such ways.

Apply the method discussed above to the conditions we have just laid down. If for three points \(A\), \(B\), \(C\) that do not lie on one straight line we can find a point \(D\) in their plane so that
\[[AD][BC]=[BD][CA], \tag*{[1]}\]
then we will also have
\[2[BD][CA]=[BA][CD]. \tag*{[2]}\]
And if we add a point \(M\) such that
\[[MA]+[MB]=0 \tag*{[3]}\]
we will further have
\[[MA]^{2}=[MC][MD] \tag*{[4]}\]
and
\[[CA][CB]=[CD][CM]. \tag*{[5]}\]

Now equation \Go{en-eq-741-1}{(1)}, which can also be written in the form of the proportion
\[CA:CB=-DA:DB,\]
says that the line \(AB\) is divided at \(C\) and \(D\) in ratios whose values are equal and opposite. This is, as we know, the definition of harmonic division of \(AB\) at \(C\) and \(D\), and likewise of \(CD\) at \(A\) and \(B\). So we may also say that two pairs of points in a plane, \(A\) and \(B\), \(C\) and \(D\), are in \Sp{harmonic position} with respect to one another if equation [1] holds between the complex values of the distances from the points of one pair to those of the other. And just as equations \Go{en-eq-741-2}{(2)}, \Go{en-eq-743-4}{(4)}, \Go{en-eq-744-5}{(5)}, which follow from \Go{en-eq-741-1}{(1)}, express other properties of two pairs of points in harmonic position on a straight line, so [2], [4], [5] will express the corresponding properties of two harmonic pairs in a plane.

\SecKey{7-s8}§ 8. It remains to work out the real meaning of [1], \(\ldots\), [5]. Equation [1] is identical with
\[\frac{[CB][DA]}{[CA][DB]}=-1. \tag{a}\]
But
\[\frac{[CB]}{[CA]}=\frac{CB\cdot \varphi(x^{\wedge}CB)}{CA\cdot \varphi(x^{\wedge}CA)}=\frac{CB}{CA}\cdot \varphi(CA^{\wedge}CB)\]
\NFolio{MB2}{202}and likewise
\[\frac{[DA]}{[DB]}=\frac{DA}{DB}\cdot\varphi(DB^{\wedge}DA).\]
Thus (\emph{a}) becomes
\[\frac{CB}{CA}\cdot\frac{DA}{DB}\cdot\varphi(\alpha)=-1 \tag{\emph{b}}\]
where
\[\alpha=CA^{\wedge}CB+DB^{\wedge}DA=CA^{\wedge}CB-DA^{\wedge}DB.\]

Now equation (\emph{b}) can only hold if \(\varphi(\alpha)\) has a real value, so that it equals either \(1\) or \(-1\), and \(\alpha\) is accordingly either zero or \(180^{\circ}\). Both hypotheses lead to the same result. If we adopt the latter, then
\[CB\cdot DA=CA\cdot DB \tag{\emph{c}}\]
and
\[CA^{\wedge}CB-DA^{\wedge}DB=180^{\circ}. \tag{\emph{d}}\]
By (\emph{c}) we can let the directions of \(CA\), \(CB\), \(DA\), \(DB\) all be positive and then, in keeping with the discussion in \Go{en-7-s4}{§ 4}, write instead of (\emph{d})
\[ACB-ADB=180^{\circ}. \tag{\emph{e}}\]

\emph{The harmonic position of the pairs of points \(A\) and \(B\), \(C\) and \(D\) in a plane is thus specified by the two equations (c) and (e). By (e) the four points must lie on a circle, with \(C\) and \(D\) on opposite sides of \(AB\), hence in the order \(A\), \(C\), \(B\), \(D\). By (c) the two products of opposite sides of the quadrilateral \(ACBD\) must be equal.} In place of (\emph{c}) we may also use the easily understood proportion
\[CA:CB=DA:DB\quad\text{ or }\quad AC:AD=BC:BD.\]

\SecKey{7-s9}§ 9. As for the other properties of harmonic position, suppose we treat equation [2] in the same way as [1]. What follows first is the equality of the angles \(ABD\) and \(ACD\) and hence that the four points lie on a circle. It also follows that equation \Go{en-eq-741-2}{(2)} holds for the plane too, and hence that the product of the diagonals of quadrilateral \(ACBD\) is twice the product of either pair of opposite sides. This is also immediate from the definition of harmonic position just given, together with the theorem in \Go{en-7-s6}{§ 6}.

\NFolio{MB2}{203}From [3] it is easy to see that \(M\) is still the midpoint of the line \(AB\). By the procedure we showed for [1], equation [4] becomes
\[\frac{MA}{MC}\cdot\frac{MA}{MD}\cdot\varphi(\alpha)=1\]
where
\[\alpha=MC^{\wedge}MA+MD^{\wedge}MA.\]
If we take the directions \(MA\), \(MC\), \(MD\) as positive, we must have
\[\varphi(\alpha)=1,\quad\text{ hence }\quad\alpha=0.\]
This gives the equation between angles
\[CMA=AMD\]
and the proportion
\[MC:MA=MA:MD.\]
Taken together, the two imply that the triangles \(CMA\) and \(AMD\) are similar and similarly placed, and the same must hold for the triangles \(CMB\) and \(BMD\).

In the same way, finally, it follows from [5] that the triangles \(CMB\) and \(CAD\), and likewise \(CMA\) and \(CBD\), are similar and similarly placed.

\emph{Thus for two pairs of points \(A\) and \(B\), \(C\) and \(D\) in harmonic position in a plane, if \(M\) denotes the midpoint of one of the pairs, \(AB\), the triangles}
\[CMA,\quad AMD,\quad CBD\]
\emph{and likewise the triangles}
\[CMB,\quad BMD,\quad CAD\]
\emph{are similar and similarly placed.}

\SecKey{7-s10}§ 10. From the equality of the angles \(CMA\) and \(AMD\) we can also derive a very simple construction. Given one of two harmonic pairs of points, \(A\) and \(B\), and one point \(C\) of the other pair, we can find its other point \(D\) as follows. Draw a circle through \(A\), \(B\), \(C\). From \(B\) mark off an arc \(BE\) on it, equal to the arc \(CA\) and in the same sense, and draw a straight line through \(E\) and the midpoint \(M\) of the line \(AB\). Its second intersection with the circle will be the point \(D\) sought.

The point \(D\) can also be found by drawing two tangents to the circle at \(A\) and \(B\) and joining their intersection, call it \(F\), to \(C\) by a straight line. \NFolio{MB2}{204}For this line will cut the circle a second time at \(D\). Indeed, by this construction the triangles \(AFC\) and \(DFA\) are similar, as are the triangles \(BFC\) and \(DFB\). Hence
\[AC:DA=FC:FA\quad\text{ and }\quad BC:DB=FC:FB\]
from which, since \(FA=FB\), the fundamental proportion
\[AC:DA=BC:DB\]
follows.

\emph{Any two points \(C\) and \(D\) on a circle}, we further conclude, \emph{that are in harmony with two fixed points \(A\) and \(B\) of the circle thus lie on a straight line with a fixed point \(F\).} If \(C\) moves infinitely close to \(A\) or \(B\), then by the fundamental proportion \(D\) does the same. So, as we already know, each of the two tangents at \(A\) and \(B\) must also pass through the point \(F\).

\ShortRule
Just as with harmonic division of a line, I have also sought to carry over to the plane the properties of the involution of six points on a straight line. I intend to report later on the very remarkable results I found, as well as a new kind of relationship between plane figures, a relationship I arrived at by carrying over to the plane systems of points on a straight line related by a collineation. Here I will only note that this new relationship, like each of those already known, gives rise to a special class of problems. The simplest of these is the one already mentioned in \Go{en-7-s5}{§ 5}, where any two of certain six elements of a quadrilateral let us find each of the remaining four.

\selectlanguage{english}\frenchspacing
\UnitStart{8}{No. 8}{8. On a New Relationship between Plane Figures (1853)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~5 (1853). \emph{Gesammelte Werke}~II (1886), pp.~205--218}
\PaperTitle{\NFolio{MB2}{205}On a New Relationship between Plane Figures}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, vol. 5, 1853, p. 14--24\Fn{Reprinted in \emph{Crelle}'s Journal für die reine und angewandte Mathematik, vol. 52 (1856).}.]}
\NFolio{MB2}{207}In an earlier report\Fn{Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen der Planimetrie zu gelangen. Cf. pp. 189--204 of the present volume. Below this paper will be cited under the name ``Planimetrische Sätze.''} I showed how, by a route through the realm of the imaginary, corresponding theorems of plane geometry can be found from theorems about the geometry of the line. At the end of that report I remarked that by following this route from the relationship of collineation between systems of points on straight lines I had arrived at a new relationship between plane figures. The aim of the present report is to explain this more fully and show what the new relationship consists in.

\SecKey{8-s1}§ 1. In the ``Barycentrischen Calcul''\Fn{Part II, Chapter 5, \GoV{I}{en-1.2-s182}{§ 182}.}, for any four points \(A\), \(B\), \(C\), \(D\) on a straight line, the ratio between the ratios in which the segment of the line between two of the four points, say \(AB\), is divided at the other two points \(C\) and \(D\), that is, the ratio
\[\frac{AC}{CB}:\frac{AD}{DB}\]
is called a \Sp{cross-ratio}. It is proved in the same work\Fn{\GoV{I}{en-1.2-s187}{§ 187}.} that if, for a system of \(n\) points \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) on a straight line, we are given the \(n-3\) cross-ratios
\[\frac{AC}{CB}:\frac{AD}{DB},\quad\frac{AC}{CB}:\frac{AE}{EB}\]
\NFolio{MB2}{208}etc., which three particular points \(A\), \(B\), \(C\) of the system form with each of the \(n-3\) remaining points \(D\), \(E\), \(\ldots\), all the other cross-ratios that can be formed from the \(n\) points can be found from them unambiguously.

\SecKey{8-s2}§ 2. Now consider a system of \(n\) points \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) in a plane. As before (Planimetrische Sätze, \Go{en-7-s2}{§ 2}), denote by \([AC]\) the complex value of the segment \(AC\), and call
\[\frac{[AC]}{[CB]}:\frac{[AD]}{[DB]}\]
the \Sp{complex cross-ratio} of \(A\), \(B\), \(C\), \(D\), while we call
\[\frac{AC}{CB}:\frac{AD}{DB}\]
the \Sp{real cross-ratio} of the same four points. Then by the reasoning given in the place cited (\Go{en-7-s2}{§ 2}), every other complex cross-ratio of the system can be found from the \(n-3\) complex cross-ratios of \(A\), \(B\), \(C\), \(D\), of \(A\), \(B\), \(C\), \(E\), etc., by the same rules laid down in the Baryc. Calcul (\GoV{I}{en-1.2-s184}{§ 184} and \GoV{I}{en-1.2-s185}{§ 185}) for real cross-ratios in a system of points on a straight line.

Now (cf. Planimetrische Sätze, \Go{en-7-s8}{§ 8})
\[\frac{[AC]}{[CB]}=\frac{AC}{CB}\cdot\varphi(CB^{\wedge}AC)\quad\text{ and }\quad\frac{[AD]}{[DB]}=\frac{AD}{DB}\cdot\varphi(DB^{\wedge}AD)\]
hence
\[\frac{[AC]}{[CB]}:\frac{[AD]}{[DB]}=a\varphi(\alpha)\]
where
\[a=\frac{AC}{CB}:\frac{AD}{DB}\quad\text{ and }\quad\alpha=CB^{\wedge}AC-DB^{\wedge}AD.\]

In the equation for \(\alpha\), \(CB\) denotes a straight line through \(B\) and \(C\) whose positive direction remains to be determined, whether it is to go from \(B\) to \(C\) or from \(C\) to \(B\). The same holds for the other three straight lines \(AC\), \(DB\), \(AD\). So we can also write
\[\alpha=CB^{\wedge}CA-DB^{\wedge}DA\]
and if from now on we take the directions of these straight lines expressed by \(CB\), \(CA\), \(DB\) and \(DA\) \NFolio{MB2}{209}(Planimetrische Sätze, \Go{en-7-s4}{§ 4}) as the positive ones,
\[\alpha=BCA-BDA,\quad=ADB-ACB.\]
On this assumption \(a\) also becomes a positive number.

Now the complex quantity
\[a\varphi(\alpha)=a\cdot \cos\alpha+a\sqrt{-1}\cdot \sin\alpha\]
is given when \(a\) and \(\alpha\) are given, and conversely both \(a\) and \(\alpha\) are given when \(a\varphi(\alpha)\) is given. This leads us to conclude that if for our system of \(n\) points in a plane we are given the \(n-3\) cross-ratios
\[\frac{AC}{CB}:\frac{AD}{DB},\quad\frac{AC}{CB}:\frac{AE}{EB}\]
etc., and the \(n-3\) angle differences
\[ACB-ADB,\quad ACB-AEB\]
etc., then from these \(2n-6\) quantities we can find unambiguously all the other cross-ratios and angle sums that can be formed from any four points of the system.

\SecKey{8-s3}§ 3. Suppose, then, that we have a system of \(n\) points \(A\), \(B\), \(C\), \(D\), \(\ldots\) in a plane and construct a second system of \(n\) points \(A'\), \(B'\), \(C'\), \(D'\), \(\ldots\), also in a plane. We take \(A'\), \(B'\), \(C'\) at will, but determine each subsequent point, such as \(D'\), with the help of the point \(D\) of the same name in the first system, so that
\[\frac{A'C'}{C'B'}:\frac{A'D'}{D'B'}=\frac{AC}{CB}:\frac{AD}{DB} \tag{\emph{d}}\]
and
\[\EqKey{en-eq-766-delta}A'C'B'-A'D'B'=ACB-ADB. \tag{\(\delta\)}\]
Then every other cross-ratio and every other angle difference (in the previous sense) in the one system will equal the corresponding cross-ratio and angle difference in the other system.

\emph{It is this equality of the cross-ratios and angle differences for any four points in one system and their corresponding points in the other that constitutes the new relationship}. In just the same way, for two systems of points each lying on a straight line, equality of cross-ratios of corresponding points establishes a relationship of collineation between the two systems (cf. Baryc. Calcul, \GoV{I}{en-1.2-s225}{§ 225}).

\SecKey{8-s4}\NFolio{MB2}{210}§ 4. To explore the properties of the new relationship further, let us first take a closer look at the construction that determines the point \(D'\) in the plane \(A'B'C'\) according to equations (\emph{d}) and \Go{en-eq-766-delta}{(\(\delta\))}. From (\emph{d}) we find unambiguously the (always positive) value of the ratio \(A'D':D'B'\), which we set equal to \(d\). And from \Go{en-eq-766-delta}{(\(\delta\))} we find just as unambiguously the value of the angle \(A'D'B'\), which we call \(\delta\), after first fixing the positive sense of rotation in each of the two planes \(ABC\) and \(A'B'C'\). By
\[A'D':D'B'=d:1,\]
however, \(D'\) lies on a circle that cuts the segment \(A'B'\) at right angles in the ratios \(d:1\) and \(-d:1\) and so encloses one of the two points \(A'\) and \(B'\) and leaves the other outside. In view of
\[A'D'B'=\delta,\]
draw a straight line \(B'R\) so that
\[A'B'R=\delta\quad(\text{not }=360^{\circ}-\delta)\]
and then \(D'\) must lie on a circle through \(A'\) and tangent to \(B'R\) at \(B'\). It must lie on the opposite side of \(A'B'\) from \(R\), since on the same side we would have
\[A'D'B'=180^{\circ}+\delta.\]
As this circle passes through both \(A'\) and \(B'\), it cuts the previous one at two points on opposite sides of \(A'B'\). Of these two intersections, \(D'\) is the one that does not lie on the same side of \(A'B'\) as \(R\) and is thus determined unambiguously.

\SecKey{8-s5}§ 5. Suppose the point \(D'\) has been determined in this way by means of (\emph{d}) and \Go{en-eq-766-delta}{(\(\delta\))}, and likewise each of the remaining points \(E'\), \(F'\), \(\ldots\) by means of equations analogous to (\emph{d}) and \Go{en-eq-766-delta}{(\(\delta\))}, which I will denote by (\emph{e}) and (\(\varepsilon\)), (\emph{f}) and (\(\zeta\)), and so on. Then for the resulting figure \(A'B'C'D'E'\ldots\) the equations for angles \Go{en-eq-766-delta}{(\(\delta\))}, (\(\varepsilon\)), (\(\zeta\)), \(\ldots\) still hold if in both planes we take the originally negative sense of rotation as positive. For this turns every angle occurring in \Go{en-eq-766-delta}{(\(\delta\))}, (\(\varepsilon\)), \(\ldots\) into what must be added to it to make \(360^{\circ}\). But as soon as we reverse the sense in just one of the two planes, the figure \(A'\ldots E'\ldots\) no longer satisfies these equations for angles, and for them to hold we must give the points \(D'\), \(E'\), \(\ldots\) other positions. Thus, once the points \(A'\), \(B'\), \(C'\) \NFolio{MB2}{211}have been chosen arbitrarily, there are always two figures \(A'B'C'D'E'\ldots\) and \(A'B'C'D''E''\ldots\) according to which senses of rotation are taken in the two planes, and no more than two, each of which stands in the new relationship to the figure \(ABCDE\ldots\).

\SecKey{8-s6}§ 6. To determine \(D'\) we can also use equation \Go{en-eq-766-delta}{(\(\delta\))} together with the equation
\[\EqKey{en-eq-770-deltaP}A'B'C'-A'D'C'=ABC-ADC, \tag{\(\delta'\)}\]
which likewise expresses the equality of two corresponding angle differences. For just as \Go{en-eq-766-delta}{(\(\delta\))} places the point \(D'\) on a certain circle through \(A'\) and \(B'\), \Go{en-eq-770-deltaP}{(\(\delta'\))} places it on a certain circle to be drawn through \(A'\) and \(C'\). It is consequently the other intersection of these two circles, which already intersect at \(A'\).

The new relationship is therefore already adequately defined by saying that each angle difference of the form \(ACB-ADB\) in one system equals the angle difference for the corresponding points in the other.

It is clear in the same way as before that with the same \(A'\), \(B'\), \(C'\) we can again construct two different figures related to \(ABCDE\ldots\), according to which sense of rotation is taken.

\SecKey{8-s7}§ 7. The point \(D'\) can also be determined by combining equation (\emph{d}) with the equation
\[\EqKey{en-eq-773-dP}\frac{A'B'}{B'C'}:\frac{A'D'}{D'C'}=\frac{AB}{BC}:\frac{AD}{DC}, \tag{\(d'\)}\]
which, like (\emph{d}), expresses the equality of two corresponding cross-ratios. As these two equations contain no quantities that depend on the rotation, we will find with them at once both positions of \(D'\) that arose from the different choices of sense of rotation. Indeed, the values of the ratios \(A'D':D'B'\) and \(A'D':D'C'\) follow from (\emph{d}) and \Go{en-eq-773-dP}{(\(d'\))} and give us two circles as the geometric loci of \(D'\). The construction of the first was given in \Go{en-8-s4}{§ 4}, and the same applies to the construction of the second, which will cut the first at \(D'\) and \(D''\) (\Go{en-8-s5}{§ 5}).

Despite this ambiguity in determining \(D'\) by corresponding cross-ratios, the equality of these ratios from one figure to the other can still serve as a \NFolio{MB2}{212}sufficient criterion for defining the new relationship. In exactly the same way, it is perfectly sufficient to define the similarity of two figures by saying that the distances between pairs of points in one figure are in the same ratios to one another as the distances between the corresponding points in the other. Yet if we start with a plane figure \(ABC\ldots\) and on that basis construct a similar figure \(A'B'C'\ldots\), which will thus be plane as well, then once \(A'\) and \(B'\) have been chosen arbitrarily, we find two points for \(C'\), namely the intersections of the two circles drawn about \(A'\) and \(B'\) as centers with radii \(\frac{A'B'}{AB}\cdot AC\) and \(\frac{A'B'}{AB}\cdot BC\).

\Sp{Note}. In comparing the new relationship with similarity, I cannot help calling attention to an analogy between the two relationships that lets us think of the new one as similarity raised, in a certain sense, to a power. For in two similar figures the geometric ratios between any two segments of one figure are equal to the corresponding ratios in the other. Likewise, the angles, which can be regarded, if one wishes, as differences of directions and hence as arithmetical ratios, are equal in magnitude from one figure to the other. In the new relationship, however, equality from one figure to the other holds only between geometric ratios of those geometric ratios (that is, cross-ratios) and between arithmetical ratios of those arithmetical ratios (that is, angle differences). For two figures, just as we can infer equality of the simple arithmetical ratios between directions from equality of the simple geometric ratios between segments, and conversely, since either equality defines similarity of the two figures, so too we can infer (\Go{en-8-s7}{§ 7}) equality of the compound arithmetical ratios from equality of the compound geometric ratios, and conversely (\Go{en-8-s6}{§ 6}) equality of the compound geometric ratios from equality of the compound arithmetical ratios.

\SecKey{8-s8}§ 8. If four points \(A\), \(B\), \(C\), \(D\) of a plane lie on a circle, the angle difference \(ACB-ADB\) equals either zero or \(180^{\circ}\). It is zero if \(C\) and \(D\) lie on the same side, and \(180^{\circ}\) if they lie on opposite sides, of the straight line \(AB\). This theorem also holds conversely. \emph{By equation} \Go{en-eq-766-delta}{(\(\delta\))} (\Go{en-8-s3}{§ 3}), \emph{then, if four points of one of two figures standing in the new relationship lie on a circle, the corresponding points of the other also lie on a circle, and in the same order.} Conversely, it can also be shown that if every point of one of two planes corresponds to a point of the other in such a way that for any \NFolio{MB2}{213}four points of the first that lie on a circle, the four corresponding points of the second likewise lie on a circle, then the cross-ratios and angle differences have the same values for any four points of the first plane and the four corresponding points of the second. \emph{By this theorem}, whose proof I reserve for another occasion, \emph{the new relationship can also be defined by saying that, for any four points of one plane that lie on a circle, the corresponding points in the other can likewise be joined by a circle, and thus that to every circle in one plane there corresponds a circle in the other.} I will therefore call the new relationship \Sp{circular transformation}.

\SecKey{8-s9}§ 9. If \(A\), \(B\), \(C\), \(D\) do not lie on a circle, the angle difference \(ACB-ADB\), apart from its sign, equals the angle at which the two circles drawn through \(A\), \(C\), \(B\) and \(A\), \(D\), \(B\) intersect at \(A\) and \(B\). Thus, by formula \Go{en-eq-766-delta}{(\(\delta\))}, when two figures are related by a circular transformation and two circles of one intersect, the corresponding circles of the other also intersect, and at the same angle as the first two.

\SecKey{8-s10}§ 10. An immediate consequence is \emph{that two figures related by a circular transformation are similar in their smallest parts.} For if \(FGH\) is an infinitely small triangle in one figure and \(K\) a point at a finite distance from it, and if \(F'\), \(G'\), \(H'\), \(K'\) are the corresponding points of the other figure, then, at least in general, the triangle \(F'G'H'\) will also be infinitely small and \(K'\) will lie at a finite distance from it. Thus the angle \(GFH\) equals the angle at which the circles \(FGK\) and \(FHK\) intersect, which equals the angle at which the corresponding circles \(F'G'K'\) and \(F'H'K'\) intersect, which equals the angle \(G'F'H'\). And in the same way we prove equality of the angles \(HGF\) and \(H'G'F'\). Any two corresponding infinitely small triangles, such as \(FGH\) and \(F'G'H'\), are therefore similar.

\SecKey{8-s11}§ 11. A straight line can be regarded as an infinitely small part of an infinitely large circle. When two figures are related by a circular transformation, let us denote their planes below by \(p\) and \(p'\). A straight line \(a\) in \(p\) will then correspond in \(p'\) \NFolio{MB2}{214}to a circle \(a'\). It may also happen that \(a'\) is itself a straight line. Here each point on \(a\) corresponds to a point on \(a'\), so that the point at infinity on the straight line \(a\), which we call \(N\), also corresponds to a definite point \(N'\) on the circle \(a'\). Now let \(A\), \(B\) be any two points in \(p\) off \(a\), and \(A'\), \(B'\) their corresponding points in \(p'\). Then the circle \(ABN\) corresponds to the circle \(A'B'N'\). But the former circle, since \(N\) lies at infinity, cannot be distinguished from the straight line \(AB\). Consequently the straight line \(a\) and every other straight line drawn in \(p\) correspond in \(p'\) to a circle through \(N'\). Similarly, conversely, any circle drawn in \(p'\) through \(N'\), as well as any straight line drawn in \(p'\) through \(N'\), always corresponds to a straight line in \(p\).

Thus we must regard the point \(N'\) in \(p'\) as corresponding to the point at infinity on \(a\) and to that on every other straight line in the plane \(p\). Similarly, there must be a point \(M\) in \(p\) whose corresponding point \(M'\) in \(p'\) is infinitely far away in a direction that remains indeterminate. Then to any straight line drawn in \(p'\) through \(N'\), such as \(N'A'\), since we can also regard it as the circle \(M'N'A'\), there will correspond in \(p\) the circle \(MNA\), that is, the straight line \(MA\). And conversely, to every straight line through \(M\) there will correspond a straight line through \(N'\).

\SecKey{8-s12}§ 12. Suppose we are given the points \(M\) and \(N'\) in \(p\) and \(p'\) that correspond to the points at infinity in \(p'\) and \(p\), as well as two corresponding points \(A\) and \(A'\) at finite distances. Then, once we have fixed the positive sense of rotation in \(p\) and \(p'\), we can find, for every other point \(B\) in \(p\), its corresponding point \(B'\) in \(p'\) by a very simple construction. For by \Go{en-8-s3}{§ 3} the four pairs of corresponding points \(A\) and \(A'\), \(B\) and \(B'\), \(M\) and \(M'\), \(N\) and \(N'\) satisfy the two equations
\[\begin{gathered}\frac{A'M'}{M'B'}:\frac{A'N'}{N'B'}=\frac{AM}{MB}:\frac{AN}{NB},\\ A'M'B'-A'N'B'=AMB-ANB.\end{gathered}\]
But since the points \(M'\) and \(N\) are at infinity,
\[A'M':M'B'=AN:NB=1:1\]
and the angles are given by
\[A'M'B'=ANB=0.\]
\NFolio{MB2}{215}The two equations thus reduce to
\[A'N':N'B'=BM:MA\quad\text{ and }\quad A'N'B'=BMA\]
and so we must determine the point \(B'\) in \(p'\) in such a way that the triangle \(A'N'B'\) is similar to the triangle \(BMA\) and has the same sign of sense. Moreover, equality of the angles \(A'N'B'\) and \(AMB\) also follows from the theorem in \Go{en-8-s9}{§ 9}, since the sides of one angle correspond to those of the other.

\SecKey{8-s13}§ 13. One consequence follows directly from the construction given in \Go{en-8-s12}{§ 12} for determining \(B'\). Let \(A\) and \(A'\), \(B\) and \(B'\), \(C\) and \(C'\), and so on, be pairs of corresponding points of two figures related by a circular transformation. Let \(M\) and \(N'\) be the points of the planes \(AB\ldots\) and \(A'B'\ldots\) that correspond to the points at infinity of the planes \(A'B'\ldots\) and \(AB\ldots\). Then any two of the directions \(N'A'\), \(N'B'\), \(N'C'\), \(\ldots\) make with one another the same angles as the corresponding two among the directions \(MA\), \(MB\), \(MC\), \(\ldots\). But the segments \(N'A'\), \(N'B'\), \(N'C'\), \(\ldots\) are inversely proportional to the segments \(MA\), \(MB\), \(MC\), \(\ldots\), or, what comes to the same thing, the mean proportional segments between \(MA\) and \(N'A'\), between \(MB\) and \(N'B'\), etc., are equal in length.

This simple connection between two figures related by a circular transformation, in respect of the points \(M\) and \(N'\), leads to a construction that sheds unexpected light on the relationship by connecting its theory with another long familiar theory. Place the planes of the two figures so that the segment from \(M\) to \(N'\) equals the constant length of those mean proportional segments, and so that the two planes are normal to the line \(MN'\) and hence parallel to one another. Place them so also that, as must be possible by the equality of the angles at \(M\) and \(N'\), \(N'A'\) has the same direction as \(MA\), \(N'B'\) the same as \(MB\), and so on. The two triangles \(AMN'\) and \(MN'A'\) then lie in one plane and have right angles at \(M\) and \(N'\). For this reason, and because \(MN'\) is the mean proportional segment between \(AM\) and \(N'A'\), they are similar. It readily follows that the hypotenuses \(AN'\) and \(MA'\) of these triangles intersect at right angles, say at \(A_1\). For a similar reason \(BN'\) and \(MB'\) intersect at right angles at a point we call \(B_1\), \(CN'\) and \(MC'\) at right angles at a point \(C_1\), and so on. The points \(A_1\), \(B_1\), \(C_1\), \(\ldots\) therefore lie \NFolio{MB2}{216}on a sphere with diameter \(MN'\), \emph{and the figures \(ABC\ldots\) and \(A'B'C'\ldots\) thus appear as the stereographic projections of one and the same spherical figure \(A_1B_1C_1\ldots\) from the viewpoints \(N'\) and \(M\) onto two planes that touch the sphere at \(M\) and \(N'\).}

This view of the matter at once gives the two main properties of circular transformation, namely that circles correspond to circles and that corresponding angles are equal in magnitude. For, as we know, these same relations hold between any spherical figure and its stereographic projection. Thus any two stereographic projections of one and the same spherical figure will be related by a circular transformation, even when the two viewpoints are not antipodes as they were before.

It can also be shown easily that
\[\frac{A_1C_1}{C_1B_1}:\frac{A_1D_1}{D_1B_1}=\frac{AC}{CB}:\frac{AD}{DB}\]
so that equality of corresponding cross-ratios also holds for a spherical figure and its stereographic projection.

\SecKey{8-s14}§ 14. Each of the relationships treated in the ``Baryc. Calcul'' leads, as shown there, to a special class of geometrical problems, and such a class likewise belongs to the circular transformation we have been considering. Indeed, it was already noted in \Go{en-8-s2}{§ 2} that for a system of \(n\) points in a plane, the \(n-3\) cross-ratios and \(n-3\) angle differences that three particular points of the system form with the \(n-3\) others suffice to find all the other cross-ratios and angle differences in the system, that is, to express them as functions of those \(2n-6\) quantities. For brevity we will now bring cross-ratios and angle differences under the common name \Sp{quaternions}, as quantities each determined by four points (in the form specified in \Go{en-8-s2}{§ 2}). We can then express all the other quaternions of the system as functions of the \(2n-6\) just considered. By eliminating those \(2n-6\) we can also express all the others as functions of any \(2n-6\) other quaternions of the system that are independent of one another. This gives the following theorem.

\NFolio{MB2}{217}\emph{In a system of \(n\) points in a plane, all the other quaternions can be found from any \(2n-6\) quaternions of the system that are independent of one another. Hence there exists at least one relation between any \(2n-5\) quaternions of the system.}

Thus for a system of four points all the other quaternions can be found from any two independent ones. That this is possible, and how, can be seen from the theorems given in the previous report (Planimetrische Sätze, \Go{en-7-s5}{§ 5}).

To add an example for a system of five points \(A\), \(\ldots\), \(E\), for which at least one equation holds between any five quaternions, I found that the five angle differences
\[\begin{gathered}BCD-BED,\quad CDE-CAE,\quad DEA-DBA,\\ EAB-ECB,\quad ABC-ADC,\end{gathered}\]
if we denote them in order by \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), satisfy the equation
\[\begin{gathered}\sin(\alpha+\beta+\gamma-\delta-\varepsilon)+\sin(\beta+\gamma+\delta-\varepsilon-\alpha)\\ +\sin(\gamma+\delta+\varepsilon-\alpha-\beta)+\sin(\delta+\varepsilon+\alpha-\beta-\gamma)+\sin(\varepsilon+\alpha+\beta-\gamma-\delta)\\ =\sin(\alpha+\beta+\gamma+\delta+\varepsilon)\end{gathered},\]
which is completely symmetric, as one might have expected.

One last observation. In three-dimensional space we can set up a relationship analogous to the circular transformation of plane figures, in which to every sphere in one space there corresponds a sphere in the other.

\selectlanguage{english}\frenchspacing
\UnitStart{9}{No. 9}{9. On the Involution of Points in a Plane (1853)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~5 (1853). \emph{Gesammelte Werke}~II (1886), pp.~219--236}
\PaperTitle{\NFolio{MB2}{219}On the Involution of Points in a Plane}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1853, vol. 5, p. 176--190.]}
\NFolio{MB2}{221}Following the concept of involution introduced into geometry by \emph{Desargues}, a French mathematician of the seventeenth century, we can say that three or more pairs of points on a straight line are \Sp{in involution} if two points, \(E\) and \(F\), can be found on the straight line with respect to which the two points in each pair are in harmonic position (\emph{first} definition of involution).

With respect to \(E\) and \(F\), then, all points of the straight line belong together in pairs and are \Sp{conjugate} to one another. Any two conjugate points are distinct, the points \(E\) and \(F\) alone excepted, since by the nature of harmonic position each of them is conjugate to itself. Thus \(E\) and \(F\) are called the \Sp{double points} of the involution. Conjugate to the point at infinity on the straight line is the midpoint of \(EF\), which we denote by \(O\). It is called the \Sp{central point} of the involution.

From the theory of harmonic division we know that if the points \(A\) and \(A'\) on the straight line are in harmonic position with respect to \(E\) and \(F\) and are therefore conjugate to one another, then
\[OA\cdot OA'=OE^{2}=OF^{2}.\]
This leads to a \emph{second} definition of involution, according to which for each pair the product of the distances of its two points from one and the same point on the straight line, the central point \(O\), is constant in magnitude and in sign. According as the common sign is positive or negative, any two conjugate points lie on the same side or on opposite sides of \(O\), except that in the latter case the two double points \(E\) and \(F\) become imaginary.

The three pairs \(A\) and \(A'\), \(B\) and \(B'\), \(C\) and \(C'\) are thus in involution if the equations
\[OA\cdot OA'=OB\cdot OB'\quad\text{ and }\quad OA\cdot OA'=OC\cdot OC'\]
\NFolio{MB2}{222}hold. We can eliminate the point \(O\) from these two equations and put the result, among other ways, in the simple form
\[\frac{BA'}{A'C}\cdot\frac{CB'}{B'A}\cdot\frac{AC'}{C'B}=-1\]
an equation that gives us the conjugate \(C'\) of any fifth point \(C\) directly once two pairs \(A\) and \(A'\), \(B\) and \(B'\) are given. This gives a \emph{third} definition of involution for three pairs of points, independent moreover of any point outside the three pairs.

Let me add only that the left-hand side of the equation is what I call a triangle division ratio in \GoV{I}{en-1.2-s215}{§ 215} of my ``Baryc. Calcul.'' It is the product of the three ratios in which the three sides \(BC\), \(CA\), \(AB\) of a triangle, which now fall on one straight line, are cut at the points \(A'\), \(B'\), \(C'\).

\ShortRule
\SecKey{9-s1}§ 1. In my talk at the meeting of October 16, 1852\Fn{Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen der Planimetrie zu gelangen, pp. 189--204 of the present volume (hereafter again cited as ``Planimetrische Sätze'').}, I showed how for every theorem about a system of points on a straight line we can find a corresponding theorem for the plane. I will now try to extend the theory of involution, until now limited to a system of points on a straight line, to the plane. There is no need, however, to take again the route through the realm of the imaginary proposed on that occasion. I already showed there how the method extends the theory of points in harmonic position on a straight line to points in a plane, and the concept of involution, as we first defined it above, can be based quite simply on the concept of harmonic position.

Now according to that talk (\Go{en-7-s8}{§ 8} there), of four points in a plane the pair \(A\) and \(A'\) is in harmonic position with respect to the other pair, \(E\) and \(F\), if a circle can be drawn through all four points and the two \NFolio{MB2}{223}points of one pair lie on opposite sides of the chord joining the other pair in such a way that the segments are in the proportion
\[AE:AF=A'E:A'F. \tag{\emph{a}}\]

\emph{Just as before on a straight line, we will now say of three or more pairs of points in a plane that they are in involution if two points \(E\) and \(F\) (here always real) can be found in the plane with which each pair is in harmony in the way just described (first definition).}

Here too \(E\) and \(F\) are called the double points of the involution, since by proportion (\emph{a}), when \(A\) coincides with \(E\) or \(F\), \(A'\) does the same, and so each of the two points \(E\) and \(F\) is conjugate to itself.

If \(A\) lies at infinity, no matter in what direction, the ratio \(AE:AF\), and hence also \(A'E:A'F\), becomes \(1:1\), the circle \(AEF\) becomes infinitely large, its perceptible part becomes the straight line \(EF\), and \(A'\) becomes the midpoint of \(EF\). As before, let us call this midpoint the central point of the involution and denote it by \(O\). Call the straight line \(EOF\) the \Sp{axis} of the involution.

\SecKey{9-s2}§ 2. As can be inferred from proportion (\emph{a}) together with the fact that its four points lie on a circle (cf. also Planimetrische Sätze, \Go{en-7-s9}{§ 9}), the point \(O\) still has the property it has for harmony on a straight line, namely that
\[OA\cdot OA'=OE^{2}=OF^{2}\]
and that therefore the figures \(OAE\) and \(OEA'\), as well as \(OAF\) and \(OFA'\), are similar. The difference is that these figures now no longer lie on a straight line but are similar triangles of the same sense. Consequently
\[AOE=EOA',\]
and the angle \(AOA'\) is bisected by \(OE\). Thus if \(B\) and \(B'\) are a second pair of conjugate points, then
\[OA\cdot OA'=OB\cdot OB'\]
and the angles \(AOA'\) and \(BOB'\) are bisected by one and the same straight line (\(OE\)), or, what comes to the same thing,
\[BOA=A'OB'\]
and likewise
\[BOA'=AOB'\]
\NFolio{MB2}{224}so that if all the points \(O\), \(A\), \(B\), \(A'\), \(B'\) but \(B'\) are given, the latter is found unambiguously by constructing a triangle \(OB'A'\) or \(OB'A\) similar to and of the same sense as triangle \(OAB\) or \(OA'B\) respectively.

\emph{The involution of three pairs of points \(A\) and \(A'\), etc., in a plane can thus also be defined in a second way. It must be possible to find a point \(O\) in the plane such that, first, the products \(OA\cdot OA'\), \(OB\cdot OB'\), \(OC\cdot OC'\) are equal in magnitude and, second, the angles \(AOA'\), \(BOB'\), \(COC'\) are bisected by one and the same straight line (the axis of the involution).} In other words, triangle \(OAB\) is similar to and of the same sense as \(OB'A'\), and triangle \(OBC\) is similar to and of the same sense as \(OC'B'\). It follows that the triangles in each of the pairs
\[\begin{aligned}&OCA\text{ and }OA'C',\quad&&OAB'\text{ and }OBA',\\ &OBC'\text{ and }OCB',\quad&&OCA'\text{ and }OAC'\end{aligned}\]
are also similar and of the same sense.

\SecKey{9-s3}§ 3. So to find whether three given pairs of points in a plane, \(A\) and \(A'\), etc., are in involution, first try to determine the point \(O\) from two of the pairs, \(A\) and \(A'\), \(B\) and \(B'\). This must always be possible, since conversely from \(O\) and three of the four points \(A\), .., \(B'\) we can find the fourth, as already noted. If, with the point \(O\) so obtained, the two triangles \(OBC\) and \(OC'B'\) turn out to be similar and of the same sense, the involution under examination does indeed hold.

It remains to find the construction that actually determines the point \(O\) from the four given points \(A\), .., \(B'\), which we have so far only shown to be possible. To develop the construction in full generality, however, I will first give three simple theorems.

\emph{a}) If \(P\), \(Q\), \(R\) are three points on a straight line and \(S\) is a point off it, then the angle difference is
\[SPQ-SPR=0\quad\text{ or }\quad=180^{\circ}\]
according as \(Q\) and \(R\) lie on the same side or on opposite sides of \(P\). So in either case (reckoning \(360^{\circ}\) as congruent to \(0\))
\[2SPQ=2SPR\]
and conversely it follows from this equation that \(P\), \(Q\), \(R\) lie on a straight line, though their order cannot be determined.

\NFolio{MB2}{225}\emph{b}) If \(P\), \(Q\), \(R\), \(S\) are four points on a circle, then according as \(Q\) and \(S\) lie on the same side or on opposite sides of the chord \(PR\), the angle difference is
\[PQR-PSR=0\quad\text{ or }\quad=180^{\circ}\]
so in either case
\[2PQR=2PSR\]
and conversely the equation implies that the four points \(P\), .., \(S\) lie on a circle, whatever their order may be.

\emph{c}) Let \(\alpha\), \(\beta\), \(\gamma\) and \(\alpha'\), \(\beta'\), \(\gamma'\) denote the angles of two triangles in a plane reckoned in the same sense. If
\[\alpha=\alpha'\quad\text{ and }\quad\beta=\beta'\]
the triangles are similar and of the same sense. \emph{But they are also both if we know that}
\[2\alpha=2\alpha' \tag{\emph{a}}\]
\emph{and}
\[2\beta=2\beta' \tag{\emph{b}}\]
\emph{hold.} For the angles of a triangle reckoned in the same sense are either all three convex or all three reflex. So if from (\emph{a}), instead of inferring
\[\alpha'=\alpha\]
we were to infer
\[\alpha'=180^{\circ}+\alpha, \tag{\emph{c}}\]
we would be assuming the angles of one triangle to be convex and those of the other to be reflex, and would also have to set, by (\emph{b}),
\[\beta'=180^{\circ}+\beta \tag{\emph{d}}\]
In that case one of the angles \(\gamma\) and \(\gamma'\) would have to be convex and the other reflex, whereas from (\emph{c}) and (\emph{d}), together with the equations that hold in either case,
\[\alpha+\beta+\gamma=180^{\circ}\quad\text{ and }\quad\alpha'+\beta'+\gamma'=180^{\circ}\]
we get
\[\gamma=\gamma'.\]
We therefore have to infer
\[\alpha=\alpha'\]
rather than (\emph{c}) from (\emph{a}), and likewise
\[\beta=\beta'\]
from (\emph{b}); hence, etc.

\SecKey{9-s4}\NFolio{MB2}{226}§ 4. Suppose that for two arbitrarily given pairs of conjugate points \(A\) and \(A'\), \(B\) and \(B'\) in a plane we are to find the central point, that is, a point \(O\) in the plane such that triangles \(OAB'\) and \(OBA'\) are similar and of the same sense, and hence that their angles satisfy
\[\EqKey{en-eq-810-1}OAB'=OBA' \tag{1}\]
and
\[\EqKey{en-eq-810-2}OB'A=OA'B. \tag{2}\]
Then if the straight lines \(AB'\) and \(A'B\) intersect at \(N\) (cf. \Go{en-fig-MB2_226.1}{Fig. 1}), so that \(A\), \(B'\), \(N\) lie on one straight line and \(A'\), \(B\), \(N\) on another, by the first of the three theorems above we have
\[2OAB'=2OAN\quad\text{ and }\quad 2OBA'=2OBN\]
and hence by \Go{en-eq-810-1}{(1)}
\[2OAN=2OBN\]
Thus by the second theorem \(O\), \(A\), \(B\), \(N\) lie on a circle, and similarly from \Go{en-eq-810-2}{(2)} we conclude that \(O\), \(A'\), \(B'\), \(N\) also lie on a circle. \emph{Thus \(O\) is the second intersection of the circles drawn through \(A\), \(B\), \(N\) and \(A'\), \(B'\), \(N\), with \(N\) denoting the intersection of the straight lines \(AB'\) and \(A'B\).}

\Figs{\OneFig{MB2_226.1}{1}}
To see that with the point \(O\) thus found the triangles \(OAB'\) and \(OBA'\) are similar and of the same sense, as required, proceed as follows. Since \(A\), \(B'\), \(N\) lie on one straight line and \(A'\), \(B\), \(N\) on another, and since \(O\), \(A\), \(B\), \(N\) lie on a circle, we have
\[2OAB'=2OAN=2OBN=2OBA' \tag{\emph{a}}\]
Similarly, since \(O\), \(A'\), \(B'\), \(N\) also lie on a circle,
\[2OB'A=2OA'B\]
and so
\[2AB'O=2BA'O. \tag{\emph{b}}\]
Applying the third of the three theorems to (\emph{a}) and (\emph{b}) gives what we had to prove.

\SecKey{9-s5}§ 5. \Sp{Consequences}. \emph{a}) Instead of joining \(A\) to \(B'\) and \(A'\) to \(B\) by straight lines, we can interchange \(B\) and \(B'\) and draw the straight lines \(AB\) and \(A'B'\). If these meet at \(N'\), draw the circles \(AB'N'\) and \(A'BN'\), \NFolio{MB2}{227}which will likewise intersect a second time at \(O\). The familiar theorem follows \emph{that the four circles drawn about the four triangles formed by four straight lines in a plane (\(AB'\), \(A'B\), \(AB\), \(A'B'\)) meet at a point (\(O\)).}

\emph{b}) Now let us find the central point for \(A\) and \(A'\), \(N\) and \(N'\), taken as two pairs of conjugate points. Since \(AN'\) and \(A'N\) meet at \(B\), it is the second intersection of the circles \(ANB\) and \(A'N'B\). But we already know that both these circles pass through \(O\). Hence the central point sought is again \(O\), and the triangles \(OAN\) and \(ON'A'\) are therefore similar and of the same sense.

\emph{c}) Since the same holds for the triangles \(OAB\) and \(OB'A'\), the three pairs \(A\) and \(A'\), \(B\) and \(B'\), \(N\) and \(N'\) are in involution. This gives the remarkable theorem that follows.

\emph{The six points where four straight lines in a plane intersect are in involution, in such a way that the intersection of any two of the four straight lines is conjugate to the intersection of the other two. The central point of this involution is the common intersection of the four circles that can be drawn about the four triangles formed by the four straight lines.}

\SecKey{9-s6}§ 6. Just as the points \(A\), \(B\), \(N\), which lie on a circle with \(O\), have conjugate points \(A'\), \(B'\), \(N'\) on a straight line, so every other point \(C\) of that circle also has a conjugate point \(C'\) on this straight line. For according to the second definition of involution (\Go{en-9-s2}{§ 2}), just as
\[OBA=OA'B'\]
so too
\[OCA=OA'C'.\]
But since \(O\), \(A\), \(B\), \(C\) are to lie on a circle, the angle equation is
\[2OBA=2OCA\]
and hence
\[2OA'B'=2OA'C'\]
so that \(A'\), \(B'\), \(C'\) lie on a straight line.

Thus the straight line \(A'B'\) is conjugate, so to speak, to the circle \(OAB\), and likewise the straight line \(AB\) to the circle \(OA'B'\), the straight line \(A'B\) to the circle \(OAB'\), and the straight line \(AB'\) to the \NFolio{MB2}{228}circle \(OA'B\). \emph{In general, then, every circle through the central point is conjugate to a straight line that does not pass through it.}

It is just as easy to show \emph{that conversely any straight line that does not pass through \(O\) is conjugate to a circle that passes through \(O\).}

On the other hand, it is immediately clear that a straight line through \(O\) is conjugate to a straight line that also passes through \(O\), that the angle formed by two such straight lines is bisected by the axis of the involution, and that one of the lines therefore coincides with the other if it coincides with the axis or is normal to it.

\Sp{Addition}. \Go{en-fig-MB2_226.1}{Fig. 1} can be constructed in full if we are given the circle \(OAB\), call it \(k\), two of its points \(A\) and \(B\), the straight line \(A'B'\), call it \(g\), and the point \(A'\) on this line. For these give \(N\) as the intersection of the straight line \(A'B\) with \(k\), \(B'\) as the intersection of the straight line \(AN\) with \(g\), and so on. Thus, given a circle \(k\), its conjugate straight line \(g\), a point \(A\) of \(k\) and the point \(A'\) in \(g\) conjugate to \(A\), we can use the construction just given to find, for every other point \(B\) on \(k\), its conjugate \(B'\) on \(g\). The construction can also be expressed very simply. If two straight lines \(a\) and \(a'\) rotate respectively about \(A\) and \(A'\) so that their intersection (\(N\)) travels along \(k\), the intersection of \(a\) with \(g\) and the second intersection of \(a'\) with \(k\) will always be conjugate points. The latter intersection will be the central point \(O\) when \(a\) becomes parallel to \(g\), since the conjugate of \(O\) lies at infinity.

\SecKey{9-s7}§ 7. The foregoing leads us to investigate the curve conjugate to a circle that does not pass through \(O\). Let \(A\), \(B\), \(C\), \(\ldots\) be several points on such a circle and \(A'\), \(B'\), \(C'\), \(\ldots\) their conjugates, so that the triangles \(OBA\), \(OCB\), etc., are similar to and of the same sense as the triangles \(OA'B'\), \(OB'C'\), etc., respectively. Further, let \(a\), \(b\), \(c\), \(\ldots\) be the points at which the straight lines \(OA\), \(OB\), \(OC\), etc., cut the circle a second time. By a familiar property of circles, the triangles \(Oab\), \(Obc\), etc., are respectively similar to the triangles \(OBA\), \(OCB\), etc., and of opposite senses. Thus the triangles \(Oab\), \(Obc\), etc., also stand in that relation to the triangles \(OA'B'\), \(OB'C'\), etc., and hence so does the figure \(abc\ldots\) to the figure \(A'B'C'\ldots\). Now since \NFolio{MB2}{229}\(a\), \(b\), \(c\), \(\ldots\) lie on a circle, so do \(A'\), \(B'\), \(C'\), \emph{and a circle that does not pass through \(O\) is therefore conjugate to a circle that likewise does not pass through \(O\)}, since otherwise the line conjugate to it would be a straight line.

Thus if we denote the two conjugate circles \(ABC..\) and \(A'B'C'..\) simply by \(k\) and \(k'\), each point \(P\) of \(k\) is conjugate to a point \(P'\) of \(k'\), and conversely each point \(\Pi'\) of \(k'\) is conjugate to a point \(\Pi\) of \(k\). Now let \(P\) be the point of \(k\) farthest from \(O\). Then \(P'\) is the point of \(k'\) nearest to \(O\). For if
\[O\Pi'<OP'\]
then by the equation from \Go{en-9-s2}{§ 2} we would have
\[\begin{gathered}OP\cdot OP'=O\Pi\cdot O\Pi',\\ OP<O\Pi\end{gathered},\]
which is contrary to the hypothesis. Thus the point \(P\) of \(k\) farthest from \(O\) and the point \(P'\) of \(k'\) nearest to \(O\) are conjugate, as are the point of \(k\) nearest to \(O\) and the point of \(k'\) farthest from \(O\).

If we call the latter two points \(p\) and \(p'\), then by the nature of the circle \(Pp\) and \(P'p'\) are diameters of \(k\) and \(k'\) and \(O\) is their intersection. For this reason, and because by \Go{en-9-s2}{§ 2} the triangles \(OPp'\) and \(OpP'\) are similar and of the same sense, the straight lines \(Pp'\) and \(P'p\) are parallel. Thus (cf. \Go{en-fig-MB2_229.2}{Fig. 2}) \(O\) lies either outside both circles with diameters \(Pp\) and \(P'p'\) or inside both. The former occurs when \(O\) lies outside the two parallels and the latter when \(O\) lies between them.

\Figs{\OneFig{MB2_229.2}{2}}
If \(M\) and \(M'\) are the midpoints of \(Pp\) and \(P'p'\) and hence also the centers of the two circles, then \(MM'\) is parallel to \(Pp'\) and \(pP'\). Here \(M\) lies between \(O\) and \(P\), while \(M'\) lies outside the interval between \(O\) and \(P'\), \NFolio{MB2}{230}on the side of \(P'\) in the first of the two cases, and on the side of \(O\) in the second. Thus the angle \(MOM'\) is the same as \(POP'\) in the first case, and the adjacent supplementary angle of \(POP'\) in the second. Now by \Go{en-9-s2}{§ 2} the angle \(POP'\) is bisected by the axis of the involution. Consequently, it is the straight line bisecting the angle \(MOM'\) or its adjacent supplementary angle that is the axis of the involution, according as \(O\) lies outside or inside both circles.

Since \(MM'\) is parallel to \(Pp'\), we have
\[OM:OM'=MP:M'p'\]
that is, the distances of the centers of two conjugate circles from the central point are in the same ratio as their radii. Thus if \(O\) lies outside \(k\) and \(k'\), the two circles \(k\) and \(k'\) subtend equal angles at \(O\).

Finally, if \(E\) denotes one of the two double points of the involution as above, we also have
\[OE^{2}=OP\cdot OP'=Op\cdot Op'\]
and hence
\[\begin{aligned}OE^{4}&=OP\cdot Op\times OP'\cdot Op'\\ &=(OM^{2}-MP^{2})(OM'^{2}-M'P'^{2})\\ &=OT^{2}\cdot OT'^{2},\end{aligned}\]
where \(T\) and \(T'\) denote the two points of tangency of the tangents drawn from \(O\) to \(k\) and \(k'\). These points are real when \(O\) lies outside \(k\) and \(k'\), and imaginary when \(O\) lies inside. From this, together with the preceding theorems, we can also readily infer that when \(O\) lies outside \(k\) and \(k'\), of the four points of tangency given by the four tangents from \(O\) to \(k\) and \(k'\), the two farther from the axis of the involution are conjugate, as are the two nearer the axis.

\SecKey{9-s8}§ 8. The special case in which the two circles \(k\) and \(k'\) merge into one deserves particular attention. Indeed, let \(O\), \(P\), \(p\) be any three points on a straight line and \(p'\) any fourth point of the plane. If we determine the point \(P'\) on the straight line \(Op'\) so that the proportion
\[OP:Op=Op':OP'\]
holds, in sign as well, then by the foregoing the two circles with \(Pp\) and \(P'p'\) as diameters are conjugate with respect to \(O\) as central point and the straight line bisecting the angle \(POP'\) as axis. Now if we take \(p'\) to be identical with \(P\), it follows from the proportion that \(p\) and \(P'\) likewise coincide, and hence so do the two \NFolio{MB2}{231}circles themselves. It must therefore be possible to conjugate all points of a circle in pairs in involution with respect to a central point \(O\) chosen anywhere in its plane.

One such pair consists to begin with of the points \(P\) and \(P'\) where a straight line through \(O\) and the center \(M\) of the circle cuts it. Let \(P'\) be the nearer point to \(O\) and \(P\) the farther one. The axis of the involution is thus the straight line bisecting the angle \(POP'\), hence either the straight line \(OP\) itself (cf. the left drawing in \Go{en-fig-MB2_231.3}{Fig. 3}) or the perpendicular to it at \(O\) (cf. the right drawing in \Go{en-fig-MB2_231.3}{Fig. 3}), according as \(O\) lies outside or inside the circle.

\Figs{\OneFig{MB2_231.3}{3}}
Further, let a straight line through \(O\) and any other point \(A\) of the circle cut the circle again at \(B\), and let a straight line through \(O\) making the same angle with the axis as \(OA\) does, but on its other side, cut the circle at \(A'\) and \(B'\), so that
\[OA'<OB',\quad\text{ if }\quad OA>OB.\]
Thus
\[OP\cdot OP'=OA\cdot OB=OA\cdot OA'=OB\cdot OB'\]
and the points \(A\) and \(A'\) of the circle are therefore conjugate to each other, as are \(B\) and \(B'\).

Here the intersection of the chords \(AA'\) and \(BB'\), which we call \(M'\), plainly lies on the straight line \(OM\). But this point can also be determined in a way entirely independent of \(A\). For, as we readily see, the angle \(OBM'\) is bisected by the straight line \(BP'\), and its adjacent supplementary angle \(B'BA\) by \(BP\). From the former we have
\[BO:BM'=OP':P'M'\]
\NFolio{MB2}{232}and from the latter
\[BO:BM'=OP:M'P\]
hence
\[OP':OP=P'M':M'P.\]
Thus \(M'\) is the point that, together with \(O\), divides the diameter \(PP'\) harmonically.

For this reason, and because \(PP'\) is bisected at \(M\), we also have
\[OP\cdot OP'=OM\cdot OM'\]
and we can thus also define \(M'\) as the point conjugate to \(M\).

Like \(A\), every other point \(C\) of the circle now has for its conjugate the point where the straight line \(CM'\) meets the circle a second time. We thus conclude the following. \emph{The pairs of endpoints of three or more chords of a circle meeting at a point \(M'\) are in involution. The central point \(O\) of this involution lies on the diameter \(PP'\) drawn through \(M'\), in such a way that \(PP'\) is divided harmonically at \(M'\) and \(O\).}

The two double points \(E\) and \(F\) lie on the same diameter when \(M'\) lies inside the circle and hence \(O\) outside. One of them lies between \(M'\) and the center \(M\) of the circle (cf. the left drawing in \Go{en-fig-MB2_231.3}{Fig. 3}), since
\[OE^{2}=OF^{2}=OP\cdot OP'=OM\cdot OM'\FnM{en11}.\]\FnT{en11}{The point \(F\) is not shown in the left drawing in \Go{en-fig-MB2_231.3}{Fig. 3}, since it lies far below \(O\).}But if \(M'\) lies outside and hence \(O\) inside, \(E\) and \(F\) are points on the perpendicular to \(PP'\) at \(O\). By the latter formulas they are the intersections of this perpendicular with the circle itself, or, as the same formulas show, the points of tangency of the two tangents drawn through \(M'\) to the circle. This also follows from the fact that the two endpoints of a chord drawn through \(M'\), which are always conjugate, merge into one when the chord becomes a tangent.

\SecKey{9-s9}§ 9. It remains to develop a definition of involution for points in a plane analogous to the third definition given at the outset for points on a straight line and independent of \(E\), \(F\) and \(O\). From the similarity of the triangle pairs
\[\begin{gathered}OBC'\text{ and }OCB',\quad OCA'\text{ and }OAC',\\ OAB'\text{ and }OBA'\end{gathered}\]
\NFolio{MB2}{233}(\Go{en-9-s2}{§ 2}) it follows that
\[\frac{CB'}{BC'}=\frac{OC}{OB},\quad\frac{AC'}{CA'}=\frac{OA}{OC},\quad\frac{BA'}{AB'}=\frac{OB}{OA}.\]
Hence in the absolute sense
\[\EqKey{en-eq-837-I}\frac{BA'}{A'C}\cdot\frac{CB'}{B'A}\cdot\frac{AC'}{C'B}=1. \tag{I}\]

Further, because the triangles in those same three pairs are similar and of the same sense, the angles
\[OB'C\text{ and }OC'B,\quad OC'A\text{ and }OA'C,\quad OA'B\text{ and }OB'A\]
are equal, pair by pair.

Thus if we add the three identities
\[\begin{aligned}BA'C&=OA'C-OA'B,\\ CB'A&=OB'A-OB'C,\\ AC'B&=OC'B-OC'A,\end{aligned}\]
we get
\[\EqKey{en-eq-839-II}BA'C+CB'A+AC'B=0. \tag{II}\]

\emph{Thus if the three pairs \(A\) and \(A'\), etc., are in involution, they satisfy equations} \Go{en-eq-837-I}{(I)} \emph{and} \Go{en-eq-839-II}{(II)}.

Conversely, however, we can also assert that the three pairs are in involution if they satisfy these two equations together. This is clear because by \Go{en-9-s3}{§ 3}, given five arbitrary points \(A\), \(A'\), \(B\), \(B'\), \(C\) in the plane with \(A\) and \(A'\), and likewise \(B\) and \(B'\), to be conjugate, the point \(C'\) conjugate to \(C\) can be determined unambiguously. For by equation \Go{en-eq-837-I}{(I)} the five points give us the ratio \(AC':C'B\) and so a circle as the locus of \(C'\), enclosing one of the two points \(A\) and \(B\) and leaving the other outside. From equation \Go{en-eq-839-II}{(II)} we find the angle \(AC'B\) and with it, as the second locus of \(C'\), a circle through \(A\) and \(B\), as well as which side of \(AB\) the point \(C'\) must lie on in this circle.

\SecKey{9-s10}§ 10. Several other conditions similar to equations \Go{en-eq-837-I}{(I)} and \Go{en-eq-839-II}{(II)} can be given in their place. In defining the involution of three pairs, whether by the two double points or by the central point, neither the order of the pairs nor the order of the two points within each pair mattered. So in \Go{en-eq-837-I}{(I)} and \Go{en-eq-839-II}{(II)} we can interchange the two points of one pair with those of \NFolio{MB2}{234}another, or interchange the two points within one and the same pair.

For example, from \Go{en-eq-837-I}{(I)} and \Go{en-eq-839-II}{(II)}, if in place of \(A\) and \(A'\), \(B\) and \(B'\) we write \(B'\) and \(B\), \(A\) and \(A'\) respectively, we get the equations
\[\EqKey{en-eq-843-IS}\frac{AB}{BC}\cdot\frac{CA'}{A'B'}\cdot\frac{B'C'}{C'A}=1 \tag{I*}\]
\[\EqKey{en-eq-843-IIS}ABC+CA'B'+B'C'A=0. \tag{II*}\]

Yet \Go{en-eq-843-IS}{(I*)} and \Go{en-eq-837-I}{(I)} are distinct, as are \Go{en-eq-843-IIS}{(II*)} and \Go{en-eq-839-II}{(II)}. Indeed, just as we can find the sixth point from five of the six by means of \Go{en-eq-837-I}{(I)} and \Go{en-eq-839-II}{(II)}, we can in general do so by means of any two of these four equations. Thus the involution of the six points can also be defined by any two such equations, for example \Go{en-eq-839-II}{(II)} and \Go{en-eq-843-IIS}{(II*)}.

Equations \Go{en-eq-837-I}{(I)} and \Go{en-eq-839-II}{(II)} [or \Go{en-eq-843-IS}{(I*)} and \Go{en-eq-843-IIS}{(II*)}] can also readily be put into words. \emph{By these equations the three pairs \(A\) and \(A'\), etc., are in involution if, in a hexagon \(AB'CA'BC'\) (or \(ABCA'B'C'\)) in which the two points in each pair are opposite vertices, the product of the first, third and fifth sides equals the product of the other three, and likewise the sum of the first, third and fifth angles equals the sum of the other three, each of the two sums being zero (equal to \(360^{\circ}\)).}

It is also easy to see how the two involutions dealt with in particular above (\Go{en-9-s5}{§§ 5} and \Go{en-9-s8}{8}) satisfy equations \Go{en-eq-837-I}{(I)} and \Go{en-eq-839-II}{(II)}. Specifically, in the involution of the six intersections of four straight lines in a plane, \Go{en-eq-837-I}{(I)} expresses the \emph{Ptolemaic} relation between the ratios in which the sides \(BC\), \(CA\), \(AB\) of a triangle are cut by a fourth straight line at \(A'\), \(B'\), \(C'\). Moreover, in this figure either the three angles \(BA'C\), \(CB'A\), \(AC'B\) are all zero, or one is zero and each of the other two equals \(180^{\circ}\), so \Go{en-eq-839-II}{(II)} is satisfied as well.

\SecKey{9-s11}§ 11. The concept of the involution of points on a straight line can also be based, as is well known, on the relationship of collineation. Indeed, two systems of points on one and the same straight line that are related by a collineation can always be placed so that to each point of the line, whether taken as a point of one system or of the other, there corresponds one and the same point \NFolio{MB2}{235}in the other system in either case. Any three or more pairs of points associated in this way are in involution.

Indeed, let \(A\), \(B\), \(C\), \(\ldots\) be points of one system on the same straight line and \(A'\), \(B'\), \(C'\), \(\ldots\) the points of the other that correspond to them by the collineation. Suppose too that the point at infinity \(U\) of the straight line, taken as a point of the first system, corresponds to the point \(O'\) in the second, and that the same \(U\), taken as a point of the second, corresponds to the point \(O\) in the first. Then if we shift one of the two systems \(O\), \(A\), \(B\), \(C\), \(\ldots\) and \(O'\), \(A'\), \(B'\), \(C'\), \(\ldots\) along the straight line until \(O\) and \(O'\) coincide, the reciprocal relation in question will hold between \(A\) and \(A'\), and so on, as well as between \(O\) and \(U\). For as \(U\) remains at infinity in this shift, the figures \(OUAB\) and \(UOA'B'\) are then related by a collineation, so that
\[\frac{OA}{AU}:\frac{OB}{BU}=\frac{UA'}{A'O}:\frac{UB'}{B'O}\]
a proportion that, by
\[AU:BU=UA':UB'=1:1\]
reduces to
\[OA\cdot OA'=OB\cdot OB',\]
and we similarly find
\[OA\cdot OA'=OC\cdot OC'\]
and so on.

In these equations we can now interchange \(A\) and \(A'\), likewise \(B\) and \(B'\), etc., which at once gives us the reciprocity of these pairs of points that was to be proved, or, what comes to the same thing, the relationship of collineation between the two systems
\[A,B,C,\ldots A',B',C',\ldots\]
and
\[A',B',C',\ldots A,B,C,\ldots.\]
The same equations, however, also express the involution of the same pairs with \(O\) as central point; hence, etc.

We may also note that from the relationship of collineation now holding between the figures \(BCA'B'\) and \(B'C'AB\) follows the proportion
\[\frac{BA'}{A'C}:\frac{BB'}{B'C}=\frac{B'A}{AC'}:\frac{B'B}{BC'}\]
\NFolio{MB2}{236}and from this the equation for involution already given at the beginning,
\[\frac{BA'}{A'C}\cdot\frac{CB'}{B'A}\cdot\frac{AC'}{C'B}=-1.\]
And we can derive just as easily from the collineation of the figures \(ACBA'\) and \(A'C'B'A\) the equation
\[\frac{AB}{BC}\cdot\frac{CA'}{A'B'}\cdot\frac{B'C'}{C'A}=-1.\]

\SecKey{9-s12}§ 12. As for the involution of points in a plane, it is the \emph{circular transformation} discussed in my last report\Fn{Ueber eine neue Verwandtschaft zwischen ebenen Figuren, cf. pp. 205--217 of the present volume.} that must hold between the two systems \(A\), \(A'\), \(B\), \(B'\), \(C\), \(C'\), \(\ldots\) and \(A'\), \(A\), \(B'\), \(B\), \(C'\), \(C\), \(\ldots\) lying in a plane, if the pairs \(A\) and \(A'\), etc., are to be in involution. For let \(ABC\ldots\) and \(A'B'C'\ldots\) be two figures in a plane related by a circular transformation, and let \(O\) and \(O'\) denote the points belonging to the first and the second figure that correspond to a point at infinity of the plane, taken respectively as a point of the second and of the first figure. Then by \Go{en-9-s12}{§ 12} of the last report the triangles \(OAB\), \(OBC\), etc., are similar to and of the same sense as the triangles \(O'B'A'\), \(O'C'B'\), etc., respectively. Now if by shifting one figure in the plane we make \(O'\) coincide with \(O\), triangle \(OB'A'\) becomes similar to and of the same sense as \(OAB\), triangle \(OC'B'\) as \(OBC\), and so on. Hence this is also true of triangle \(OB'A\) and \(OA'B\), of \(OC'B\) and \(OB'C\), and so on, and therefore \(A'\) and \(A\), \(B'\) and \(B\), and so on, now stand in the required reciprocal relation. From this, by \Go{en-9-s2}{§ 2} of the present paper, follows in turn the involution of these pairs of points.

\selectlanguage{english}\frenchspacing
\UnitStart{10}{No. 10}{10. Two Purely Geometrical Proofs of Bodenmiller’s Theorem (1854)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~6 (1854). \emph{Gesammelte Werke}~II (1886), pp.~237--242}
\PaperTitle{\NFolio{MB2}{237}Two Purely Geometrical Proofs of Bodenmiller's Theorem}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft d. Wissenschaften, math.-phys. Klasse, vol. 6, 1854, p. 87--91.]}
\NFolio{MB2}{239}This remarkable theorem says that \emph{the three circles drawn with the three diagonals of a complete quadrilateral as diameters have two points (real or imaginary) in common}\Fn{Communicated under the name of \emph{Bodenmiller} by \emph{Gudermann} in the Analytische Sphärik (Köln 1830), p. 138.}. At our meeting before last, Mr. \emph{Schlömilch} gave a proof of it using trigonometric formulas\Fn{\emph{Schlömilch}, Ueber das vollständige Viereck, Berichte über die Verhandl. der Königl. Sächs. Ges. der Wissensch., math.-phys. Klasse, vol. 6, p. 4--13.}. Since then I have found two purely geometrical proofs of the theorem, and as they are quite simple, I take the liberty of presenting them now.

\SecKey{10-s1}§ 1. Let \(k\), \(l\), \(m\), \(n\) be four straight lines in a plane, and put
\[\EqKey{en-eq-854-1}\left\{\begin{aligned}k\cdot l&=A_1,\quad&k\cdot m&=B_1,\quad&k\cdot n&=C_1,\\ m\cdot n&=A_2,\quad&n\cdot l&=B_2,\quad&l\cdot m&=C_2,\end{aligned}\right. \tag{1}\]
(that is, denote the intersection of \(k\) and \(l\) by \(A_1\), and so on). Then \(A_1A_2\), \(B_1B_2\), \(C_1C_2\) are the three diagonals of the complete quadrilateral \(klmn\).

As we know, each of these diagonals is divided harmonically by the other two. Thus if we also put
\[\EqKey{en-eq-855-2}\left\{\begin{aligned}B_1B_2\cdot C_1C_2&=F,\\ C_1C_2\cdot A_1A_2&=G,\\ A_1A_2\cdot B_1B_2&=H,\end{aligned}\right. \tag{2}\]
then \(G\) and \(H\) are in harmonic position with respect to \(A_1\) and \(A_2\), and similarly \(H\) and \(F\) with respect to \(B_1\) and \(B_2\), and \(F\) and \(G\) with respect to \(C_1\) and \(C_2\).

We also know that if a segment \(A_1A_2\) is divided harmonically at \(G\) and \(H\) and we draw a circle with \(A_1A_2\) as diameter, then as we pass from one point \(X\) of this circle to another, the \NFolio{MB2}{240}ratio \(GX:HX\) remains constant, equal to \(GA_1:HA_1\) and to \(GA_2:HA_2\), since \(A_1\) and \(A_2\) are themselves points of the circle.

So if we draw three circles \(\alpha\), \(\beta\), \(\gamma\) in our figure with \(A_1A_2\), \(B_1B_2\), \(C_1C_2\) as diameters, and let \(X\) denote any point on the circle \(\alpha\), \(Y\) any point on \(\beta\) and \(Z\) any point on \(\gamma\), then we have
\[\EqKey{en-eq-857-3}\frac{GX}{HX}=\frac{GA_1}{HA_1},\quad\frac{HY}{FY}=\frac{HB_1}{FB_1},\quad\frac{FZ}{GZ}=\frac{FC_1}{GC_1} \tag{3}\]
three equations that can be taken as the equations of the three circles.

But by \Go{en-eq-855-2}{(2)}, \(A_1\) lies on the straight line \(GH\), \(B_1\) on \(HF\) and \(C_1\) on \(FG\), and by \Go{en-eq-854-1}{(1)}, \(A_1\), \(B_1\), \(C_1\) are points on the straight line \(k\). They are thus the intersections of the sides of triangle \(FGH\) with \(k\), so the right-hand sides of the equations of the three circles satisfy the relation
\[\frac{GA_1}{HA_1}\cdot\frac{HB_1}{FB_1}\cdot\frac{FC_1}{GC_1}=1.\]
Hence we also have
\[\EqKey{en-eq-858-4}\frac{GX}{HX}\cdot\frac{HY}{FY}\cdot\frac{FZ}{GZ}=1. \tag{4}\]

From this simple relation between any points on the three circles \(\alpha\), \(\beta\), \(\gamma\), it is now very easy to derive the theorem we are to prove. Let \(P\) and \(Q\) be the two points (real or imaginary) that the circles \(\alpha\) and \(\beta\) have in common. Equation \Go{en-eq-858-4}{(4)} will still hold if we put \(P\) for both \(X\) and \(Y\) and then put \(Q\) for both. This gives the two equations
\[\EqKey{en-eq-859-5}\frac{GP}{FP}=\frac{GZ}{FZ} \tag{5}\]
and
\[\EqKey{en-eq-859-6}\frac{GQ}{FQ}=\frac{GZ}{FZ} \tag{6}\]
which hold in respect of \(Z\) if and only if \(Z\) is a point of the circle \(\gamma\). But \Go{en-eq-859-5}{(5)} holds when \(Z\) is taken to be identical with \(P\), and \Go{en-eq-859-6}{(6)} when \(Z\) is taken to be identical with \(Q\). Thus \(P\) and \(Q\) will also be points of the circle \(\gamma\), and hence the three circles \(\alpha\), \(\beta\), \(\gamma\) have two points \(P\) and \(Q\) in common, or, as \emph{Plücker} puts it, a common radical axis \(PQ\).

\Sp{Additions}. 1) Since three circles can only have a common radical axis if their centers lie on a straight line, \NFolio{MB2}{241}and since the centers of \(\alpha\), \(\beta\), \(\gamma\) are just the midpoints of \(A_1A_2\), \(B_1B_2\), \(C_1C_2\), the foregoing also proves \emph{Gauss}'s theorem \emph{that the midpoints of the three diagonals of a complete quadrilateral lie on a straight line.}

2) From equations \Go{en-eq-857-3}{(3)}, if in place of \(X\), \(Y\), \(Z\) we put either of the points \(P\) and \(Q\) common to all three circles, it follows that
\[\frac{GP}{HP}=\frac{GQ}{HQ},\quad\frac{HP}{FP}=\frac{HQ}{FQ}\]
etc., and hence also
\[\frac{FP}{FQ}=\frac{GP}{GQ}=\frac{HP}{HQ}.\]

Thus for each of the three points \(F\), \(G\), \(H\) the ratio between its distances from \(P\) and \(Q\) has the same magnitude. So they lie (as does any fourth point \(V\) for which the ratio \(VP:VQ\) has that same magnitude) on a circle whose center lies on \(PQ\) and which cuts the line \(PQ\) harmonically.

\emph{Thus the common radical axis of the three circles passes through the center of the circle drawn about triangle \(FGH\) formed by the three diagonals, and so coincides with the perpendicular dropped from this center to the line of centers of the three circles. The circle \(FGH\) itself, however, cuts the common radical axis harmonically.}

\ShortRule
\SecKey{10-s2}§ 2. If anyone thinks it too bold to bring in the two intersections \(P\) and \(Q\) of the circles \(\alpha\) and \(\beta\), which are often imaginary (while the straight line \(PQ\), or common radical axis of the circles, is always real, as we know), the following proof may serve instead. In it, however, \emph{Gauss}'s theorem is assumed to have been proved.

Let \(A\), \(B\), \(C\) be the centers of the circles \(\alpha\), \(\beta\), \(\gamma\). Then since \(G\) and \(H\) are in harmonic position with respect to \(A_1\) and \(A_2\) and \(A\) is also the midpoint of \(A_1A_2\), we have
\[AA_1^{2}=AG\cdot AH.\]
But if \(M\) denotes the center of the circle \(FGH\) and \(m\) its radius, then
\[AG\cdot AH=AM^{2}-m^{2}\]
\NFolio{MB2}{242}hence
\[AA_1^{2}=AM^{2}-m^{2}\]
and likewise
\[BB_1^{2}=BM^{2}-m^{2}\]
so
\[AA_1^{2}-BB_1^{2}=AM^{2}-BM^{2}.\]
Thus the radical axis of \(\alpha\) and \(\beta\) passes through \(M\), since, as we know, for every point \(U\) on the radical axis of two circles whose centers are \(A\) and \(B\) and whose radii are \(a\) and \(b\),
\[a^{2}-b^{2}=AU^{2}-BU^{2}.\]
The radical axis of \(\alpha\) and \(\beta\) is therefore the perpendicular dropped from \(M\) to \(AB\).

In the same way, the radical axis of \(\beta\) and \(\gamma\), which is perpendicular to \(BC\), also passes through \(M\). But since by \emph{Gauss}, \(A\), \(B\), \(C\) lie on a straight line, the two perpendiculars coincide; hence, etc.

\ShortRule
When the foregoing was already ready for the printer, a friend, Dr. \emph{Baltzer} in Dresden, pointed out to me a very simple proof of \emph{Bodenmiller}'s theorem in the latest work of Mr. \emph{Chasles}, \emph{Traité de Géométrie supérieure}\Qm{15}\Qt{15}{``Treatise on Higher Geometry''}\Fn{Cf. Chapter XVIII, art. 354 of the second edition.}. In brief, the proof is that the three pairs of straight lines \(OA_1\) and \(OA_2\), \(OB_1\) and \(OB_2\), \(OC_1\) and \(OC_2\) drawn through any point \(O\) in the plane of the figure are in involution. If the angles \(A_1OA_2\) and \(B_1OB_2\) are both right angles, so that \(O\) is taken as one of the two intersections of the circles \(\alpha\) and \(\beta\), then by the nature of the involution the angle \(C_1OC_2\) must also be a right angle, and hence \(O\) must lie on \(\gamma\) as well.

If I leave my two proofs standing beside his, which leaves nothing to be desired in simplicity, it is only because they also reveal a noteworthy property of the position of the common radical axis.

\selectlanguage{english}\frenchspacing
\UnitStart{11}{No. 11}{11. The Theory of Circular Transformation in a Purely Geometrical Exposition (1855)}
\Source{\emph{Leipziger Abhandlungen math.-phys. Classe}~2 (1855). \emph{Gesammelte Werke}~II (1886), pp.~243--314}
\PaperTitle{\NFolio{MB2}{243}The Theory of Circular Transformation in a Purely Geometrical Exposition}
\Center{[Abhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, vol. II, 1855, p. 529--595.]}
\NFolio{MB2}{245}In 1852\Fn{Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen der Planimetrie zu gelangen, p. 189 ff. of the present volume.} I presented a method that leads from theorems about the geometry of the line through the realm of the imaginary to theorems of plane geometry. Using this method to carry over the relationship of collineation between systems of points on straight lines to systems of points in planes, I arrived at a new kind of relationship between plane figures, as I noted at the end of that paper. In a later paper\Fn{Ueber eine neue Verwandtschaft zwischen ebenen Figuren, p. 205 ff. in the same volume.} I developed the main properties of this relationship by that method. I called the relationship itself \Sp{circular transformation} because, of any two figures related in this way, to every circle in one there corresponds a circle in the other.

In pursuing these investigations, in particular by extending them to three-dimensional space, I arrived at results that also seem to me not unworthy of publication. I have therefore brought them together in the present paper with the previously reported theorems about circular transformation, which are developed here by a different method and in part extended as well. In particular, this time I have started directly from the definition of circular transformation by circles, without making use of the method that calls upon the imaginary.

The exposition I have used here is \NFolio{MB2}{246}purely geometrical. As in my ``Baryc. Calcul,'' however, I have tried to combine the generality afforded by the analytical method with the intuitive clarity of the purely geometrical one. When expressing spatial magnitudes by placing side by side the letters marking their bounds, I have always taken due account of the order of those letters\Fn{A French geometer has recently taken this same account of the order of letters in expressions for segments of a straight line and for angles in a plane, and has done so consistently throughout a more extensive work. I mean Mr. \emph{Chasles} in his very valuable \emph{Traité de Géométrie supérieure}, Paris 1852. But Mr. \emph{Chasles} puts it this way in art. II of the preface: \NPar \emph{Jusqu'à présent on n'a point introduit, d'une \Sp{manière générale et systématique}, en Géométrie, le \Sp{principe des signes}, pour marquer la direction des segments ou des angles, excepté dans la Géométrie analytique et dans quelques questions particulières, telles que la théorie des centres des \Sp{moyennes distances} et des \Sp{moyennes harmoniques}, où l'on ne considère que des segments formés sur une seule droite; ---}\Qm{16} \NPar and again in art. III: \NPar \emph{On a donc beaucoup perdu à ne pas introduire systématiquement dans la Géométrie pure, le principe des signes; les progrès de la science en ont été nécessairement retardés; ---}\Qm{17} \NPar I can agree with him only insofar as no proper \emph{textbook of geometry}, with the exception of his own work, has so far admitted the principle of signs. For my part, I have adhered to it strictly in my Baryc. Calcul, which Mr. \emph{Chasles} also cites and where I put it at the very beginning (\GoV{I}{en-1.1-s1}{§ 1}) and extended it to areas (\GoV{I}{en-1.1-s17}{§ 17} and \GoV{I}{en-1.2-s165}{§ 165}, note) and solid regions (\GoV{I}{en-1.1-s19}{§ 19}). I have done so as well in every work on geometry and mechanics that I have published since then (since 1827). \NPar For the sake of the subject itself, let me also say a little about a remark of Mr. \emph{Chasles} in art. IV of the same preface that does not seem quite right to me. Mr. \emph{Chasles} maintains there that several theorems of elementary geometry do not admit the application of the principle of signs, in particular the theorem about the square of the hypotenuse, the theorem that corresponding sides in similar triangles are proportional, and the theorem that the sides of a triangle are proportional to the sines of the opposite angles. \NPar The principle of signs does, to be sure, fall out of consideration in the Pythagorean theorem, because the formula expressing it contains only squares of lines and because, if \(A\) and \(B\) are the endpoints of a line, \(AB^{2}\) is always positive whether the positive direction of the line is taken to go from \(A\) to \(B\) or from \(B\) to \(A\). The same, however, cannot be said of the other two theorems. \NPar For let \(a\), \(b\), \(c\) be three straight lines drawn arbitrarily in a plane, with \(b\) and \(c\) intersecting at \(A\), \(c\) and \(a\) at \(B\), and \(a\) and \(b\) at \(C\). Choose arbitrarily the positive directions of \(a\), \(b\), \(c\) and accordingly the signs of the segments \(BC\), \(CA\), \(AB\). Then fix as positive one of the two senses in which a line can be rotated in the plane, say from left to right, and determine accordingly the angles \(bc\), \(ca\), \(ab\) so that \(bc\) denotes the angle through which the straight line \(b\) must be rotated about \(A\) to the \emph{right} before its positive direction coincides with the positive direction of \(c\), and so on. Then we always have, \emph{in sign as well},
\[BC:CA:AB=\sin bc:\sin ca:\sin ab.\]
\NPar The reason Mr. \emph{Chasles} finds the principle of signs inapplicable to this proportion is that while we have just reckoned \emph{all} the angles in one and the same plane in the same sense, he reckons only those angles with a common vertex in the same sense, and regards the senses of angles with different vertices as independent of one another (in the place cited, art. IV). Yet this assumption comes to much the same thing as comparing directions only for segments of one and the same straight line that have a common starting point and regarding the directions of segments with different starting points as independent of one another. \NPar Finally, as for the proportions between corresponding sides of two similar triangles, the main theorems on this subject (\emph{Euclid}, \emph{Elements} VI, 4 to 7) might be stated as follows while observing the principle of signs. \NPar Let \(a\), \(b\), \(c\), \(A\), \(B\), \(C\) have the same meaning as before, and take \(a'\), \(b'\), \(\ldots\), \(C'\) in an analogous sense for a second triangle. Let the positive directions of the straight lines \(a\), \(b\), \(\ldots\), \(c'\), and the sense in which the angles in each of the two triangles are to be reckoned separately, be fixed at will. If the segments are in the proportions
\[\EqKey{en-eq-874-I}B'C':C'A':A'B'=BC:CA:AB,\tag{I}\]
the angles \(b'c'\), \(c'a'\), \(a'b'\) are equal to \(bc\), \(ca\), \(ab\) respectively, or else to \(cb\), \(ac\), \(ba\) respectively, and conversely. By taking the previously negative direction of one of the straight lines, say \(a\), as positive, we see at once that if
\[\EqKey{en-eq-874-II}B'C':C'A':A'B'=CB:CA:AB,\tag{II}\]
the angles \(b'c'\), \(c'a'\), \(a'b'\) are equal respectively to \(bc\), \(ca+180^{\circ}\), \(ab+180^{\circ}\), or else respectively to \(cb\), \(ac+180^{\circ}\), \(ba+180^{\circ}\), and conversely. \NPar If further
\[C'A':A'B'=CA:AB,\quad\text{ and if }\quad b'c'=bc\]
then one of the two double proportions \Go{en-eq-874-I}{(I)} and \Go{en-eq-874-II}{(II)} holds along with its consequences. It remains undetermined which, however, so to cover both we must write
\[B'C'^{2}:C'A'^{2}=BC^{2}:CA^{2},\quad 2c'a'=2ca,\quad 2a'b'=2ab.\]
\NPar Finally, if
\[C'A':A'B'=CA:AB\quad\text{ and }\quad c'a'=ca\]
and if the angles \(ab\) and \(a'b'\) fall in the same quadrant, then they too are equal, and also
\[b'c'=bc\]
and
\[B'C':C'A'=BC:CA.\]
}\Qt{16}{``Until now the principle of signs has not been introduced in geometry in a general and systematic way to mark the direction of segments or of angles, except in analytic geometry and in a few particular questions, such as the theory of centers of mean distances and harmonic means, where only segments formed on a single straight line are considered. ---''}\Qt{17}{``Much has therefore been lost by failing to introduce the principle of signs systematically into pure geometry. The progress of the science has necessarily been delayed by this. ---''}.

\NFolio{MB2}{247}I must also mention that a mutual relation between two plane systems of points identical with my circular transformation was already set out as a special case of a still more general relation in a paper by Mr. \emph{J. L. Magnus} in Berlin (\emph{Nouvelle} \NFolio{MB2}{248}\emph{méthode pour découvrir des théorèmes de géométrie}\Qm{18}\Qt{18}{``a method for discovering theorems of geometry''}), published in 1833 in vol. 8 of \emph{Crelle}'s Journal für Mathematik, and in his ``\emph{Sammlung von Aufgaben und Lehrsätzen aus der analytischen Geometrie},''\Qm{19}\Qt{19}{``Collection of Problems and Theorems in Analytic Geometry''} Berlin 1833, p. 236 and p. 290. Under this more general relation, a conic corresponds to a straight line, a line of the fourth order to a conic, and in general to a line of the \(n\)th order there corresponds a line of the \(2n\)th order. This enables us, as Mr. \emph{Magnus} shows in several very remarkable examples, to infer from properties of lines of lower order corresponding properties of lines of higher order. In the last place cited it is also remarked, though only in passing, that if, as in the present case, the conics in one plane that correspond to the straight lines of the other are all circles, then what corresponds to a circle is again a circle, not a line of the fourth order. But I do not find it mentioned by Mr. \emph{Magnus} that in this case certain cross-ratios between lines and certain sums or differences of angles retain their values from one figure to the other. Yet it seems to me that it is precisely these theorems, already proved in my earlier report, and the new class of problems arising from them that give circular transformation, the simplest relationship after the five considered in my Baryc. Calcul, a value and significance for the elements of geometry like those of the five earlier ones. This is why I have directed my attention chiefly to these theorems and to the consequences to be drawn from them.

\ShortRule
\Head{\HeadMark{11-h877}{Circular Transformation of Plane Figures}Circular Transformation of Plane Figures}
\SecKey{11-s1}§ 1. \emph{Suppose that, for two planes, each point in one corresponds to a point, and no more than one, in the other, in such a way that for any four points of the first that} \NFolio{MB2}{249}\emph{lie on a circle, the corresponding points in the other likewise lie on a circle. Then we will say that every system of points in one plane and the system formed by the corresponding points in the other, and hence also every line in one and the line in the other joining the points that correspond to those of the first line, are related by a circular transformation} (cf. \Go{en-11-s10}{§ 10}, f., below).

We also assume, in keeping with the principle of continuity, that for any two points in one plane that are infinitely close to one another, the corresponding points in the other are likewise infinitely close to one another, at least in general.

\SecKey{11-s2}§ 2. In what follows we will denote points in one plane by unprimed letters and the points in the other that correspond to them under the circular transformation by the same letters primed. Let the two planes themselves be called \(p\) and \(p'\) respectively.

Thus the circle in \(p\) drawn through the points \(A\), \(B\), \(C\) corresponds to the circle \(A'B'C'\) in \(p'\). And if \(D\) is a point of the former circle, \(D'\) will be a point of the latter.

If a point \(X\) moves on a circle without changing sense, then \(X'\) also moves on the corresponding circle without changing sense. Otherwise, one and the same point of the latter circle, reached by \(X'\) first when moving forward and then when moving backward, would correspond to two different points of the former circle, reached at those two times by \(X\) in its uninterrupted forward motion. Thus if \(ABCD\) is the order of four points on a circle, then on the corresponding circle, starting from \(A'\), we will come first to \(B'\) on one side and first to \(D'\) on the other.

It is likewise clear that according as two circles in \(p\) cross, are tangent or do not meet at all, the two corresponding circles in \(p'\) always do the same, and that in the case of crossing or tangency, the two points of intersection or the point of tangency of one pair correspond to the two points of intersection or the point of tangency of the other.

\SecKey{11-s3}§ 3. In general, to each point at a finite distance in one plane there corresponds a point at a finite distance in the other. But it can also happen that to a certain point at a finite distance in one plane, say the \NFolio{MB2}{250}point \(M\) in \(p\), there corresponds a point \(M'\) at infinity in the other plane \(p'\). In that case, to a point \(N\) at infinity in \(p\) there will also correspond a point \(N'\) at a finite distance in \(p'\).

For let \(A\) and \(B\) be two points at finite distances in \(p\) which do not lie on a straight line with \(M\), and let \(A'\) and \(B'\) also be at finite distances in \(p'\), so that the circles \(ABM\) and \(ABN\) correspond to the circles \(A'B'M'\) and \(A'B'N'\). The first of these four circles, \(ABM\), is fully constructible. The point \(N\), however, lies at infinity, so the circle \(ABN\) is indistinguishable from the straight line \(AB\). Similarly, if \(M'\) and \(N'\) are both assumed to lie at infinity in \(p'\), each of the circles \(A'B'M'\) and \(A'B'N'\) is identical with the straight line \(A'B'\). The straight line \(A'B'\) would then correspond both to the circle \(ABM\) and to the straight line \(AB\), and hence each point in \(A'B'\) would correspond to one point in \(ABM\) and one in \(AB\). This goes against the definition given in \Go{en-11-s1}{§ 1}; hence, etc.

Also, if the point \(M'\) at infinity in one plane \(p'\) corresponds to a point \(M\) at a finite distance in the other plane \(p\), then a point \(P'\) that lies at infinity in \(p'\) in a direction different from that of \(M'\) cannot correspond to a point \(P\) in \(p\) distinct from \(M\). For otherwise, if \(A\) and \(B\) were two points that did not lie on a circle with \(M\) and \(P\), the circles \(A'B'M'\) and \(A'B'P'\), that is, one and the same straight line \(A'B'\) in \(p'\), would correspond to two different circles \(ABM\) and \(ABP\) in \(p\). \emph{If, then, a point at a finite distance in one plane corresponds to a point at infinity in the other, the direction in which the latter lies remains entirely undetermined.}

Finally, suppose \(N\) and \(N'\) lie at infinity while \(M\) lies at a finite distance. Then \(M'\) lies at a finite distance too. For if \(M'\) lay at infinity, by what we have just proved \(N'\) too would correspond to the point \(M\), instead of to the point \(N\) at infinity.

After all this, we must suppose either that two particular points (\(M\) and \(N'\)) at finite distances in the two planes correspond to points at infinity (\(M'\) and \(N\)) in the other plane in each case, or that a point at infinity in one plane corresponds to a point at infinity in the other. In the latter case, as we just saw, every point at a finite distance in one plane will correspond to such a point in the other.

\SecKey{11-s4}§ 4. Let us first consider what follows from the latter hypothesis, the simpler of the two. Suppose, then, that the point \(N\) at infinity \NFolio{MB2}{251}in \(p\) corresponds to the point \(N'\) at infinity in \(p'\). Then

1) the circle \(ABN\) corresponds to the circle \(A'B'N'\), that is, every straight line in one plane corresponds to a straight line in the other.

2) Two parallel straight lines in one plane correspond to two parallel straight lines in the other. For if the latter two lines intersected at a point at a finite distance, the former would also have to intersect at such a point (\Go{en-11-s3}{§ 3}).

3) A parallelogram therefore corresponds to a parallelogram.

4) If a circle can be drawn through the four vertices of one parallelogram, the four vertices of the other also lie on a circle. That is, a rectangle corresponds to a rectangle, and consequently

5) a right angle corresponds to a right angle.

6) If, then, the two diagonals of one rectangle intersect at right angles, so must the diagonals of the other, since they correspond to the first two. That is, a square corresponds to a square. From this we can easily go on to conclude that

7) any two corresponding rectangles are similar. For let \(ABCD\) be a rectangle whose sides \(AB\) and \(BC\) are in the ratio of two integers \(m\) and \(n\). Divide \(AB\) into \(m\) equal parts and \(BC\) into \(n\) equal parts, and draw through the points of division lines parallel to the other side in each case. This divides the rectangle into \(mn\) squares. The figure corresponding to this one will therefore be a rectangle made up in the same way of \(mn\) squares, hence a rectangle \(A'B'C'D'\) whose sides \(A'B'\) and \(B'C'\) are in the ratio of \(m\) to \(n\), that is, a rectangle similar to \(ABCD\).

From this we can go on to show in the usual way that the two are still similar when the ratio \(AB:BC\) is irrational.

8) Hence the triangle \(A'B'C'\) corresponding to the triangle \(ABC\), which is right-angled at \(B\), is similar to it. And since every oblique triangle can be divided into two right triangles, any two corresponding triangles are similar, and therefore so are any two corresponding systems of more than three points.

\SecKey{11-s5}§ 5. \emph{If a point at infinity in one plane corresponds to a point at infinity in the other,} \NFolio{MB2}{252}\emph{the circular transformation is therefore identical with the relationship of similarity.} This assumption, then, leads to no new relationship, so let us look into the other hypothesis, the only one still admissible under \Go{en-11-s3}{§ 3}. It is that two particular points \(M\) and \(N'\) at finite distances in \(p\) and \(p'\) correspond respectively to two points at infinity \(M'\) and \(N\) in \(p'\) and \(p\). The result we found under the previous assumption will make this very easy to settle.

Indeed, our conclusions in \Go{en-11-s4}{§ 4} were based on the assumption that the points \(N\) and \(N'\) lie at distances from the two figures under consideration---call them \(f\) and \(f'\)---that are infinitely large compared with the dimensions of those figures, which we took to be finite. The same conclusions therefore still hold if \(f\) and \(f'\) are infinitely small and the points \(N\) and \(N'\) lie at finite distances from them, or even if only \(N'\) is at a finite distance from \(f'\) while \(N\) is infinitely far from \(f\). For although the circles through \(N'\) and points of \(f'\) are then fully constructible, the only parts of them we need consider here are indistinguishable from straight lines.

So let us assume that a circular transformation is indeed possible under the hypothesis we have just made, which is the only one we will consider from now on. That it is possible will be proved rigorously below. Any two corresponding figures under this transformation will then be similar if the dimensions of one, and hence, by the law of continuity, at least in general those of the other, are infinitely small. \emph{Any two finite figures related by a circular transformation are therefore similar in their smallest parts.}

\SecKey{11-s6}§ 6. Let us call the points \(M\) and \(N'\) at finite distances in the planes \(p\) and \(p'\), which correspond to the points \(M'\) and \(N\) at infinity in \(p'\) and \(p\), the \Sp{central points} of the planes \(p\) and \(p'\). From this definition and what we have shown so far, the following properties of these points follow.

\emph{a}) Every circle (\(MAB\)) drawn through the central point of one plane corresponds in the other plane to a straight line (\(M'A'B'\)) that misses its central point. Conversely, every straight line (\(NAB\)) drawn so as to miss the central point of one plane corresponds to a circle (\(N'A'B'\)) through the central point of the other.

\NFolio{MB2}{253}\emph{b}) Every straight line (\(MAN\)) drawn through the central point of one plane corresponds to a straight line (\(M'A'N'\)) through the central point of the other. Hence if two points \(A\) and \(B\) of one plane lie on a straight line with its central point, the corresponding points \(A'\) and \(B'\) of the other plane also lie on a straight line with its central point \(N'\). If we think of these straight lines as infinitely large circles and \(MABN\) is the order of the points on one circle, then \(M'A'B'N'\) is their order on the other (\Go{en-11-s2}{§ 2}). Thus if the two points in one plane are on the same side of its central point, the corresponding points in the other plane are on the same side of its central point too. In fact, the point \(A\) nearer to the central point \(M\) in one plane corresponds to the point \(A'\) farther from the central point \(N'\) in the other. If a point in one plane moves along a straight line toward its central point, then the corresponding point in the other moves along a straight line away from its own central point. As the former comes infinitely close to its central point, the latter recedes to infinity. It is just as easy to see that if the two points in one plane lie on opposite sides of its central point, the same holds for the corresponding points in the other.

\emph{c}) If a circle \(k\) in \(p\) is cut by a straight line \(a\) drawn through \(M\) at \(A\) and \(B\), then \(A\) and \(B\) lie on the same side or on opposite sides of \(M\) according as \(M\) lies outside or inside the circle. The same holds with respect to \(N'\) for the points \(A'\) and \(B'\) where the straight line corresponding to \(a\) cuts the circle corresponding to \(k\). \emph{The central points of the planes of two corresponding circles are therefore either both outside their circles or both inside.}

\emph{d}) Similarly, it is clear from \emph{b}) \emph{that if two corresponding circles enclose the central points of their planes, every point inside one circle corresponds to a point outside the other, and that if the two circles exclude the central points of their planes, every point inside or outside one corresponds to a point inside or outside the other, respectively.}

\SecKey{11-s7}§ 7. When a circle is written by placing side by side the three letters for any three of its points, the order of those letters will also give \NFolio{MB2}{254}the sense in which we are to imagine the circle traced by a moving point.

Now let \(ABC\) and \(XYZ\) be two infinitely small circles in the plane \(p\), infinitely close to one another and at finite distances from \(M\). The circles \(A'B'C'\) and \(X'Y'Z'\) in \(p'\) are then also infinitely small, infinitely close to one another and at finite distances from \(N'\) (\Go{en-11-s6}{§ 6}, \emph{b}). The figures \(ABCXYZ\) and \(A'\ldots Z'\), being infinitely small, will be similar (\Go{en-11-s5}{§ 5}). It follows immediately that the senses of \(A'B'C'\) and \(X'Y'Z'\) are the same or opposite according as the senses expressed by the sequences \(ABC\) and \(XYZ\) are the same or opposite.

So we can go a step further. Once the positive sense in each of the two planes \(p\) and \(p'\) has been fixed, suppose two particular corresponding infinitely small circles \(ABC\) and \(A'B'C'\) have senses of the same sign, that is, the sense of \(A'B'C'\) is positive or negative according as the sense of \(ABC\) is positive or negative. Then the senses of any two other corresponding infinitely small circles \(XYZ\) and \(X'Y'Z'\) infinitely close to the first two are also of the same sign.

But it is easy to see that this proposition must still hold when the latter two circles are at finite distances from the former two. For then we can imagine drawing, between \(ABC\) and \(XYZ\), a series of infinitely many infinitely small circles \(DEF\), \(GHJ\), \(\ldots\), \(UVW\), each pair of successive circles lying infinitely close to one another, the first \(DEF\) infinitely close to \(ABC\) and the last \(UVW\) infinitely close to \(XYZ\), with none of them infinitely close to \(M\). The corresponding series in \(p'\) will have the same properties. As before, we can now conclude from the senses of \(ABC\) and \(A'B'C'\) being of the same sign that those of \(DEF\) and \(D'E'F'\) are of the same sign, from these that those of \(GHJ\) and \(G'H'J'\) are, and so on, until at last we conclude from \(UVW\) and \(U'V'W'\) that \(XYZ\) and \(X'Y'Z'\) have senses of the same sign.

\emph{In what follows, once we have fixed the positive sense in \(p\) at will, we will always choose the positive sense in \(p'\) so that two particular corresponding infinitely small circular motions have senses of the same sign, and hence, by what we have just proved, so do any two others of this sort.} We need hardly add that neither circle may lie infinitely close to the central point of its plane, since in that case the two circles cannot both be infinitely small.

\NFolio{MB2}{255}Let us also examine how the senses of two corresponding circular motions \(ABC\) and \(A'B'C'\) are related if the two circles are infinitely large. Let \(D\) be a fourth point on the circle \(ABC\) following \(C\) and preceding \(A\), and let \(E\) be a point inside the circle in its plane \(p\). As is easy to see, the two circular motions \(ABCD\) and \(CDE\) then have the same sense. In \(p'\), the point \(E'\) now lies inside or outside the circle \(A'B'C'\) according as the two circles \(ABC\) and \(A'B'C'\) exclude or enclose the central points of their planes (\Go{en-11-s6}{§ 6}, \emph{d}), and so the circular motions \(A'B'C'D'\) and \(C'D'E'\) have the same or opposite senses, respectively.

If we further suppose that the auxiliary points \(D\) and \(E\) lie infinitely close to \(C\), so that the circle \(CDE\), and therefore the circle \(C'D'E'\), becomes infinitely small, then by our earlier assumption the senses of \(CDE\) and \(C'D'E'\) are always of the same sign. We therefore conclude \emph{that the senses of any two corresponding circular motions have the same sign or opposite signs according as both exclude or enclose the central points of their planes.}

\SecKey{11-s8}§ 8. To state and justify the propositions that follow as generally as possible, I think it necessary to insert here the principal formulas for calculating with angles.

All angles in the same plane are to be reckoned in the same sense. Thus by the angle \(ABC\) we always mean the angle through which the straight line \(BA\) must be turned about \(B\) in its plane, in the positive sense already chosen in that plane, until the direction from \(B\) to \(A\) coincides with the direction from \(B\) to \(C\).

The positive sense in a plane is expressed by the sense of any circular motion in it, that is, by putting side by side three points that follow one another in this sense on the circle. Thus if \(A\), \(B\), \(C\) do not lie on a straight line and the positive sense of the plane is given by the sequence \(A\), \(B\), \(C\), each of the three angles \(ABC\), \(BCA\), \(CAB\) is reflex. If \(CBA\) gives the positive sense, each is convex.

Any two angles or sums of angles that differ by \(360^{\circ}\) can always be treated as identical. In what follows we will therefore treat \(\pm 360^{\circ}\) as equal to \(0\), \(-180^{\circ}\) to \(+180^{\circ}\), \(-270^{\circ}\) to \(+90^{\circ}\), and so on.

With this understood, the equation
\[ABC+CBA=0\tag{1}\]
always holds, \NFolio{MB2}{256}and hence
\[CBA=-ABC.\]
Likewise,
\[\EqKey{en-eq-918-2}ABC+BCA+CAB=180^{\circ}.\tag{2}\]
If the point \(D\) lies in a plane with \(A\), \(B\), \(C\), then
\[\EqKey{en-eq-918-3}ABC+CBD=ABC-DBC=CBD-CBA=ABD.\tag{3}\]
The same thing is expressed by the formulas
\[\EqKey{en-eq-918-3S}a^{\wedge}b+b^{\wedge}c=a^{\wedge}b-c^{\wedge}b=b^{\wedge}c-b^{\wedge}a=a^{\wedge}c,\tag{3*}\]
where \(a\), \(b\), \(c\) denote three straight lines in one plane with their positive directions specified.

Just as in \Go{en-eq-918-2}{(2)}, we have
\[CDA+ACD+DAC=180^{\circ},\]
and if we add this equation to \Go{en-eq-918-2}{(2)} and take \Go{en-eq-918-3}{(3)} into account, we get
\[\EqKey{en-eq-919-4}ABC+BCD+CDA+DAB=0,\tag{4}\]
however the four points \(A\), \(\ldots\), \(D\) may lie in the plane.

If \(A\), \(B\), \(C\) are three points on a straight line, then
\[ABC=0\quad\text{ or }\quad ABC=180^{\circ}\tag{5}\]
according as \(B\) lies outside or between \(A\) and \(C\).

If \(A\), \(B\), \(C\), \(D\) are four points on a circle, then
\[\EqKey{en-eq-921-6}ABC+CDA=ABC-ADC=0\quad\text{ or }\quad =180^{\circ}\tag{6}\]
according as \(B\) and \(D\) lie on the same or opposite sides of the chord \(AC\), or, what comes to the same thing, according as the chords \(AC\) and \(BD\) intersect outside or inside the circle.

\Sp{Addition}. If \(ABC\) and \(A'B'C'\) are two similar triangles and the senses their letters also express have the same sign, then the angles satisfy
\[A'B'C'=ABC,\quad B'C'A'=BCA,\]
and so on. If their senses are of opposite signs, then
\[A'B'C'=-ABC=CBA,\]
and so on.

Thus if \(ABC\) and \(A'B'C'\) are corresponding triangles with infinitely small sides in two figures related by a circular transformation, then by \Go{en-11-s5}{§ 5} and the assumption made in \Go{en-11-s7}{§ 7}, the angles satisfy
\[A'B'C'=ABC,\quad B'C'A'=BCA,\]
and so on.

\SecKey{11-s9}\NFolio{MB2}{257}§ 9. \Sp{Theorem}. \emph{The two triangles \(MAB\) and \(N'B'A'\) are similar and their senses have the same sign. The first is formed by two points \(A\) and \(B\) of one plane and its central point \(M\), and the second by the two corresponding points \(A'\) and \(B'\) of the other plane taken in reverse order and its central point \(N'\).}

\Sp{Proof}. Let \(P\) and \(Q\) (cf. \Go{en-fig-MB2_257.1}{Fig. 1}) be two points infinitely close to \(A\), lying on the straight lines from \(A\) toward \(M\) and \(B\). Then \(P'\) and \(Q'\) will also be infinitely close to \(A'\), with \(P'\) on the straight line \(N'A'\) beyond \(A'\) (\Go{en-11-s6}{§ 6}, \emph{b}). And \(Q'\) will be a point of the circle \(A'B'N'\) corresponding to the straight line \(AB\) (\Go{en-11-s6}{§ 6}, \emph{a}), lying on the same side of the chord \(A'N'\) as \(B'\), since \(AQBN\) is the order of the points on the corresponding infinite circle (\Go{en-11-s2}{§ 2}).

\Figs{\OneFig{MB2_257.1}{1}}
We now have the following equations for the angle \(MAB=PAQ\). By \Go{en-11-s8}{§ 8} (Addition),
\[MAB=P'A'Q',\]
then by \Go{en-11-s8}{§ 8}, \Go{en-eq-918-2}{(2)},
\[MAB=180^{\circ}-Q'A'N'=A'N'Q'+N'Q'A',\]
and finally, since the angle \(A'N'Q'\) is infinitely small,
\[MAB=N'Q'A'.\]
Also, by \Go{en-11-s8}{§ 8}, \Go{en-eq-921-6}{(6)},
\[N'Q'A'=N'B'A',\]
and hence
\[MAB=N'B'A'.\]
We can show in the same way that the angles satisfy
\[ABM=B'A'N'\]
hence, etc.

\Sp{Addition}. The equation
\[N'B'A'=P'A'Q',\]
which follows from what we have just shown, can lead us to a formula that will be useful later. We have
\[P'A'Q'=A'P'^{\wedge}A'Q'=N'A'^{\wedge}A'Q',\]
\NFolio{MB2}{258}since \(A'P'\) and \(N'A'\) have the same direction. But the direction \(A'Q'\) is the same as the direction of the circular motion \(A'B'N'\) at the point \(A'\). So we can also write the angle \(P'A'Q'\), which is equal to \(N'B'A'\), as \(N'A'^{\wedge}A'B'N'\). Writing \(A\), \(B\), \(C\) in place of \(A'\), \(B'\), \(N'\), we get the formula
\[CBA=CA^{\wedge}ABC,\]
valid for any three points. Here the ternion \(ABC\) next to the angle sign denotes the direction at \(A\) of the arc going from \(A\) through \(B\) to \(C\). We can also write this formula as
\[ABC=ABC^{\wedge}CA\quad\text{ or }\quad ABC=ABC^{\wedge}AC+180^{\circ}.\]

\SecKey{11-s10}§ 10. \Sp{Consequences}. \emph{a}) The triangles \(MAB\) and \(N'B'A'\) are similar and their senses are of the same sign, so their angles satisfy
\[AMB=B'N'A'=-A'N'B'.\]
In other words, the angle made by two straight lines drawn through the central point of one plane is equal in magnitude and opposite in sign to the angle made by the corresponding straight lines, which therefore pass through the central point of the other plane (\Go{en-11-s6}{§ 6}, \emph{b}).

\emph{b}) If
\[MA=MB,\]
then also
\[N'A'=N'B'.\]
Thus a circle with center \(M\) corresponds to a circle with center \(N'\), and two corresponding points that travel around these circles simultaneously trace similar arcs in senses of opposite signs (\Go{en-11-s7}{§ 7}).

\emph{c}) In general we have
\[MA:MB=N'B':N'A'.\]
The distances of points in one plane from its central point, or their central distances for short, are therefore inversely proportional to the central distances of the corresponding points in the other plane. In other words, the product of the central distances is constant from one pair of corresponding points to another.

\emph{d}) The similarity of the triangles \(MAB\) and \(N'B'A'\) also gives the proportion
\[AB:BM=B'A':A'N',\]
\NFolio{MB2}{259}and likewise, if \(C\) and \(C'\), and \(D\) and \(D'\) are two more pairs of corresponding points, the similarity of the triangles \(MBC\) and \(N'C'B'\), and so on, gives
\[\begin{aligned}MB:BC&=N'C':C'B',\\ CD:DM&=D'C':C'N',\\ MD:DA&=N'A':A'D'.\end{aligned}\]
Combining these four proportions, we get
\[AB\cdot CD:BC\cdot DA=A'B'\cdot C'D':B'C'\cdot D'A',\]
a proportion between four pairs of corresponding points that does not involve the central points.

In these proportions, incidentally, as in all those to follow, the individual segments, which generally lie on different straight lines, are all taken in the absolute, that is, positive, sense.

\emph{e}) We can also derive an equation between the angles of the two figures analogous to this proportion. For we have
\[ABM=B'A'N',\]
and likewise
\[MBC=N'C'B',\quad CDM=D'C'N',\quad MDA=N'A'D'.\]

Adding these four equations and taking formula \Go{en-eq-918-3}{(3)} in \Go{en-11-s8}{§ 8} into account gives
\[ABC+CDA=B'A'D'+D'C'B',\]
which
\[=A'B'C'+C'D'A'\]
because, by \Go{en-eq-919-4}{(4)} in the same section,
\[B'A'D'+A'D'C'+D'C'B'+C'B'A'=0.\]

\emph{f}) \emph{The theorem in} \Go{en-11-s9}{§ 9} \emph{and the consequences we have just drawn from it make it easy to show that the circular transformation, which has so far only been assumed possible, really does exist.}

Suppose we are given the positive sense in each of the two planes \(p\) and \(p'\), their central points \(M\) and \(N'\), and two corresponding points \(A\) and \(A'\). Then by \Go{en-11-s9}{§ 9} we can find the points \(B'\), \(C'\), \(D'\), \(\ldots\) in \(p'\) corresponding to all the other points \(B\), \(C\), \(D\), \(\ldots\) in \(p\) by making the triangles \(N'A'B'\), \(N'A'C'\), \(N'A'D'\), etc. similar to the triangles \(MBA\), \(MCA\), \(MDA\), etc., with senses of the same sign. All that remains to be shown is that, as the definition of a circular transformation requires, for any four points of \(p\) or \(p'\) that lie on a \NFolio{MB2}{260}circle, the corresponding points in \(p'\) or \(p\) also lie on a circle.

Indeed, by our construction, first the angles \(A'N'B'\), \(A'N'C'\), \(A'N'D'\), etc. are equal to \(-AMB\), \(-AMC\), \(-AMD\), etc. Hence in general the angle between any two of the directions \(N'A'\), \(N'B'\), \(N'C'\), \(\ldots\) is equal in magnitude and opposite in sign to the angle formed by the two corresponding directions among \(MA\), \(MB\), \(MC\), \(\ldots\). For example,
\[B'N'C'=CMB.\]
Second, the lengths \(N'A'\), \(N'B'\), \(N'C'\), \(\ldots\) are inversely proportional to the lengths \(MA\), \(MB\), \(MC\), \(\ldots\). For example,
\[N'B':N'C'=MC:MB.\]
Hence the triangles \(MBC\) and \(N'C'B'\) are similar and their senses have the same sign. The same holds for any other two triangles besides those already mentioned, when they are formed at \(M\) and \(N'\) by two pairs of corresponding points taken in reverse order. Thus between any four points, say \(A\), \(B\), \(C\), \(D\), of one plane and the corresponding points \(A'\), \(B'\), \(C'\), \(D'\) of the other, we have the angle equation found in \emph{e}),
\[ABC+CDA=A'B'C'+C'D'A'.\]

Now if \(A\), \(B\), \(C\), \(D\) lie on a circle, so that by \Go{en-11-s8}{§ 8}, \Go{en-eq-921-6}{(6)} the left side of this equation is zero or \(180^{\circ}\), then by this equation and the converse of the proposition in \Go{en-11-s8}{§ 8}, the points \(A'\), \(B'\), \(C'\), \(D'\) must likewise lie on a circle, as we had to prove. We need only note that by the same proposition, the corresponding chords of the latter circle intersect outside or inside it according as the chords \(AC\) and \(BD\) of the former intersect outside or inside it. This agrees with the fact that corresponding points of corresponding circles follow one another in the same order on each (\Go{en-11-s2}{§ 2}).

\SecKey{11-s11}§ 11. To put the relations between figures related by a circular transformation that we found in \emph{d}) and \emph{e}) of \Go{en-11-s10}{§ 10} in simple terms, let us call a ratio of the form \(AB\cdot CD:BC\cdot DA\) determined by four points \(A\), \(B\), \(C\), \(D\) of a plane a \Sp{cross-ratio}. Let us call a sum of angles of the form \(ABC+CDA\), which we can also write as the angle difference \(ABC-ADC\) or \(CDA-CBA\), a \Sp{double angle}.

\NFolio{MB2}{261}\emph{With this understood, for two plane figures related by a circular transformation, every cross-ratio of one figure, by consequence d), and every double angle, by e), is equal to the cross-ratio or double angle formed in the same way from the corresponding points of the other.}

Cross-ratios and double angles are the simplest quantities independent of the central points that have the same values from one figure to another under a circular transformation. Since we can thus expect to use them particularly often in our further investigations, let us try now to devise an algorithm so that we can carry out these calculations as briefly and conveniently as possible.

Take first the cross-ratio \(AB\cdot CD:BC\cdot DA\). The second term comes from the first by replacing the first, second, third, and fourth letters respectively with the second, third, fourth, and first. To save writing its letters twice, let us write this cross-ratio using only its first term, dropping the multiplication sign (.) and putting parentheses around it, thus
\[(ABCD).\]

Conversely, by this rule the abbreviated cross-ratio \((BCDA)\) has first term \(BC\cdot DA\) and second term \(CD\cdot AB\). We also see from this that \((BCDA)\) is the reciprocal of \((ABCD)\). Thus if we keep the cyclic order of the letters in an expression for a cross-ratio, sense included, but begin with the letter that came second, the value of the new cross-ratio is the reciprocal of the original. So we have
\[(ABCD)=\frac{1}{(BCDA)}=(CDAB)=\frac{1}{(DABC)}.\]

If we now reverse the sense in which the letters follow one another while keeping the first letter first, the value of the cross-ratio again becomes its reciprocal. For in this way \((ABCD)\) becomes
\[(ADCB)=AD\cdot CB:DC\cdot BA=\frac{1}{(ABCD)}.\]
\NFolio{MB2}{262}In the same way we find
\[(BADC)=\frac{1}{(BCDA)}=(ABCD),\]
and likewise
\[(CBAD)=\frac{1}{(ABCD)},\quad (DCBA)=(ABCD).\]

\SecKey{11-s12}§ 12. There are always three different quadrilaterals with the same four points \(A\), \(B\), \(C\), \(D\) as vertices. If we always make \(D\) the fourth vertex, these quadrilaterals are
\[ABCD,\quad BCAD,\quad CABD.\]
We can write each in eight ways, by keeping the cyclic order of its vertices fixed while allowing either sense of traversal, and so we get the twenty-four permutations that can be formed from the four elements \(A\), \(\ldots\), \(D\).

The discussion in \Go{en-11-s11}{§ 11} showed us that any two of the eight expressions for the first quadrilateral, and hence any two of the eight expressions for one and the same quadrilateral in general, when taken as cross-ratios, are either equal or reciprocal. Two expressions for different quadrilaterals, on the other hand, are in general independent. But there is a relation between any three expressions that belong to three different quadrilaterals. For if we also take the signs into account in expanding them this time, we have
\[(ABCD)(BCAD)(CABD)=-1.\]

\Sp{Addition}. In the special case where the four points lie on a straight line, any two expressions belonging to different quadrilaterals are also dependent, and hence so are any two of all twenty-four expressions. For as we can easily find, if we take proper account of the signs in this case,
\[(ABCD)+(ACBD)=1,\]
where the first expression belongs to the first quadrilateral and the second to the second.

This last formula, incidentally, agrees completely with one already found in my Baryc. Calcul, \GoV{I}{en-1.2-s184}{§ 184}, III, again on the assumption that the four points lie on a straight line, although the expressions there have a somewhat different meaning from the ones here, since \((A,\penalty300 B,\penalty300 C,\penalty300 D)\) there is the same as \((ACBD)\) here. But I have left the older notation behind and chosen this entirely new one, \NFolio{MB2}{263}chiefly because the latter can also be adapted to the still more complicated division ratios for polygons (Baryc. Calcul, \GoV{I}{en-1.2-s215}{§ 215}). For example, we can write the division ratio for a triangle
\[\frac{AB}{BC}\cdot\frac{CD}{DE}\cdot\frac{EF}{FA}\]
in the corresponding way as \((ABCDEF)\).

\SecKey{11-s13}§ 13. The double angles determined by a system of four points in a plane satisfy relations just like those among the cross-ratios formed from the same points. Indeed, by \Go{en-11-s8}{§ 8}, \Go{en-eq-919-4}{(4)}, the double angle is given by
\[BCD+DAB=-ABC-CDA.\]

Let us now write the sum of angles \(ABC+CDA\) or, equivalently, the difference of angles \(ABC-ADC\), simply as
\[ABCD\]
for short. Then to recover the sum or difference, we take the first three letters in order as the first angle. If the second angle is to be added, we take the third, fourth, and first letters of the expression as its three letters. If it is to be subtracted, we form it from the first angle by replacing the middle letter with the fourth letter of the expression.

The previous equation can accordingly be written
\[BCDA=-ABCD,\]
from which it follows that starting such an expression with its second letter while keeping the cyclic order of its letters and the sense of that order changes the sign of its value. Thus
\[ABCD=-BCDA=CDAB=-DABC.\]
Likewise, the value of the expression changes sign if we keep the order and the first letter but reverse the sense of the order. For we have
\[ADC+CBA=-ABC-CDA,\]
and hence
\[ADCB=-ABCD,\]
\NFolio{MB2}{264}and likewise
\[BADC=-CBAD=DCBA=ABCD.\]

Thus all eight expressions with the same cyclic order, which therefore stand for one and the same of the three quadrilaterals considered in \Go{en-11-s12}{§ 12}, are equal in absolute value. But any two of them have the same or opposite signs according as the two corresponding expressions for cross-ratios are equal or reciprocal. So these double angles behave like the logarithms of the corresponding cross-ratios.

Just as in \Go{en-11-s12}{§ 12}, any two expressions belonging to different quadrilaterals are also independent here, whereas there is always a relation between any three expressions belonging to the three different quadrilaterals. For we have
\[ABC+BCA+CAB=180^{\circ}\]
and
\[CDA+ADB+BDC=0,\]
hence by adding these equations,
\[ABCD+BCAD+CABD=180^{\circ},\]
a formula also related logarithmically to the corresponding one in \Go{en-11-s12}{§ 12}.

\SecKey{11-s14}§ 14. \Sp{Additions}. \emph{a}) If \(A\), \(B\), \(C\), \(D\) lie on a circle, then by \Go{en-11-s8}{§ 8}, \Go{en-eq-921-6}{(6)}, according as the chords \(AC\) and \(BD\) intersect outside or inside the circle, we have
\[ABCD=0\quad\text{ or }\quad =180^{\circ},\]
hence in either case
\[2\cdot ABCD=0.\]
Conversely, it follows from this equation that the four points lie on a circle.

\emph{b}) If \(A\), \(B\), \(C\), \(D\), \(E\) are any five points of a plane, we have
\[ACBD=ACB-ADB,\quad ADBE=ADB-AEB\]
and
\[AEBC=AEB-ACB,\]
hence
\[ACBD+ADBE+AEBC=0,\]
which we can also write as
\[ACBD+ADBE=ACBE.\]

\NFolio{MB2}{265}This formula is easy to remember. In each of its three terms, \(A\) is the first letter and \(B\) the third. If we leave these two letters out, the remaining formula
\[CD+DE+EC=0\quad\text{ or }\quad CD+DE=CE\]
expresses the familiar relation between the segments determined by three points on a straight line.

We may also add here the analogous relation among cross-ratios,
\[(ACBD)(ADBE)(AEBC)=1,\]
or, what comes to the same thing,
\[(ACBD)(ADBE)=(ACBE)\]
(cf. Baryc. Calcul, \GoV{I}{en-1.2-s185}{§ 185}).

\emph{c}) The double angle \(ABC-ADC\) can also be expressed as a single angle using the same letters. Indeed, by \Go{en-11-s9}{§ 9}, Addition,
\[CBA=CA^{\wedge}ABC,\quad CDA=CA^{\wedge}ADC.\]
Subtracting the former of these equations from the latter and applying formula \Go{en-eq-918-3S}{(3*)} in \Go{en-11-s8}{§ 8} gives
\[ABC-ADC=ABC^{\wedge}ADC,\]
where the two ternions on the right denote two circles or, more precisely, the directions in which two points move as they pass through \(A\) while tracing those circles in the senses also expressed by the triples.

\emph{d}) The identity
\[ABCD=BADC\]
can accordingly also be written
\[ABC^{\wedge}ADC=BAD^{\wedge}BCD,\]
\emph{so that if we draw a circle through each set of three of four points in a plane, the angles any two of these four circles make with each other are equal to those made by the two remaining circles.}

\emph{e}) Applying the same transformation to the equation
\[ABCD=A'B'C'D'\]
(\Go{en-11-s10}{§ 10}, \emph{e}) gives
\[ABC^{\wedge}ADC=A'B'C'^{\wedge}A'D'C'\]
and thus teaches us \emph{that for two figures related by a circular transformation, any two intersecting circles of one figure meet at the same angles as the corresponding circles of the other}. This, incidentally, \NFolio{MB2}{266}follows already if we consider that the angles of intersection of two circles are the same as the angles made by the two elements of the respective circles that meet at either intersection, and that figures related by a circular transformation are similar in their elementary parts (\Go{en-11-s5}{§ 5}).

\SecKey{11-s15}§ 15. Each of the two forms of quantity \((ABCD)\) and \(ABCD\) considered in \Go{en-11-s11}{§§ 11}--\Go{en-11-s14}{14} depends on the four segments \(BA\), \(BC\), \(DA\), \(DC\) determined by four points in a plane, the former only on their lengths, the latter only on their directions. In fact, \((ABCD)\) is the ratio of the ratios \(BA:BC\) and \(DA:DC\), and \(ABCD\) is the difference of the amounts by which the direction \(BC\) differs from \(BA\) on the one hand and the direction \(DC\) differs from \(DA\) on the other.

Thus in addition to the similarity in the smallest parts of figures related by a circular transformation, there is another striking connection between the relationship of similarity and the circular transformation. Just as the simple ratios of segments \(BA:BC\) and \(B'A':B'C'\) have the same value in two similar figures \(ABC\ldots\) and \(A'B'C'\ldots\), and so do the differences in the directions of these segments, that is, the angles \(ABC\) and \(A'B'C'\), so, in figures related by a circular transformation, the ratios of those simple ratios and the differences of those simple differences or angles remain constant from one figure to the other.

\Sp{Addition}. Like the cross-ratios, the more complicated ratios of segments mentioned in \Go{en-11-s12}{§ 12}, Addition, have the same value in figures related by a circular transformation, since each can be resolved into a product of cross-ratios. For taking all segments in the absolute sense, we have
\[\frac{AB}{BC}\cdot\frac{CD}{DE}\cdot\frac{EF}{FA}=\frac{AB}{BC}\cdot\frac{CD}{DA}\times\frac{AD}{DE}\cdot\frac{EF}{FA},\]
or in the abbreviated notation,
\[(ABCDEF)=(ABCD)(ADEF).\]

The same holds for combining three or more angles. For if by \(ABCDEF\) we mean the sum of the three angles \(ABC\), \(CDE\), \(EFA\), then
\[ABCDEF=ABC+CDA+ADE+EFA=ABCD+ADEF.\]

\NFolio{MB2}{267}Thus the three-part angle \(A\ldots F\), being equal to the sum of two double angles, also has the same value in all figures related by a circular transformation.

It is also easy to see that the simple relations noted in \Go{en-11-s11}{§ 11} for cross-ratios and in \Go{en-11-s13}{§ 13} for double angles hold for the more complicated ratios and angles as well, since
\[\begin{aligned}(ABCDEF)&=\frac{1}{(BCDEFA)}=(CDEFAB)=\text{ etc.}\\ =(FEDCBA)&=\frac{1}{(EDCBAF)}=\text{ etc.}\end{aligned}\]
and
\[\begin{aligned}ABCDEF&=-BCDEFA=CDEFAB=\text{ etc.}\\ =FEDCBA&=-EDCBAF=\text{ etc.}\end{aligned}.\]

\SecKey{11-s16}§ 16. There are also some striking relations between the cross-ratios and the double angles formed from the same four points. To find them, imagine constructing for any system of four points \(A\), \(B\), \(C\), \(D\) in a plane a system \(A'\), \(B'\), \(C'\), \(D'\) related to it by a circular transformation, taking \(D\) as the central point of the first plane and thus \(D'\) at infinity. Then the cross-ratios and double angles of the figure \(A..D\) are equal to the simple ratios of the sides and to the angles of the triangle \(A'B'C'\), and all the familiar relations between these simple ratios and angles must reappear in the corresponding cross-ratios and double angles of the figure \(A..D\).

Indeed, by \Go{en-11-s10}{§ 10}, \emph{d}), we have
\[AB\cdot CD:BC\cdot DA=A'B'\cdot C'D':B'C'\cdot D'A'=A'B':B'C',\]
since \(D'\) is at infinity and so
\[C'D':D'A'=1:1.\]
And likewise
\[BC\cdot AD:CA\cdot DB=B'C':C'A'.\]

Also, we have
\[ABCD=A'B'C'D'=A'B'C',\]
since for the same reason the angle satisfies
\[C'D'A'=0.\]
\NFolio{MB2}{268}And similarly,
\[BCAD=B'C'A',\quad CABD=C'A'B'.\]

The three angles
\[ABCD,\quad BCAD,\quad CABD,\]
whose sum we already found in \Go{en-11-s13}{§ 13} to be \(180^{\circ}\), are therefore the angles of a triangle whose sides opposite these angles are in the ratios
\[AC\cdot BD,\quad BA\cdot CD,\quad CB\cdot AD\FnM{en12}\]\FnT{en12}{I already stated this proposition in my paper ``Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen der Planimetrie zu gelangen''\Qm{20} (there in \Go{en-7-s5}{§ 5}), and proved it using complex quantities. At the time I thought it was new. But as my esteemed friend Dr. \emph{Baltzer} in Dresden later informed me, the same proposition, together with several interesting consequences drawn from it, already appears in a paper by Professor \emph{Bretschneider} in Gotha in \emph{Grunert}'s Archive der Math., vol. II, p. 240.}\Qt{20}{``On a Method for Passing from Relations in the Geometry of the Line to Corresponding Theorems in Plane Geometry''}.

In particular, therefore,
\[\sin ABCD:\sin BCAD=AC\cdot BD:BA\cdot CD=(CABD).\]

\Sp{Consequences}. \emph{a}) If the three double angles \(ABCD\), \(BCAD\), \(CABD\) of a plane quadrilateral are equal to the simple angles \(A'B'C'\), etc. of a triangle, then the three cross-ratios \((ABCD)\), etc. of the quadrilateral are also equal to the simple ratios \(A'B':B'C'\), etc. of the triangle, and conversely.

\emph{b}) If the central point \(D\) of the plane \(ABC\) lies outside (inside) the circle \(ABC\), then the central point of the plane \(A'B'C'\) also lies outside (inside) the circle \(A'B'C'\) (\Go{en-11-s6}{§ 6}, \emph{c}). The senses of the circular motions \(ABC\) and \(A'B'C'\) then have the same sign (opposite signs) (\Go{en-11-s7}{§ 7}), so the angles \(ABC\) and \(A'B'C'\) are of the same kind, that is, both convex or both reflex (of different kinds, that is, one convex and the other reflex) (\Go{en-11-s8}{§ 8}, Addition). But by what we just showed the angle \(A'B'C'\) is equal to \(ABCD\), and so \(ABCD\) is of the same kind as (of a different kind from) \(ABC\).

Thus for four points \(A\), \(\ldots\), \(D\) in a plane, the double angle \(ABCD\) is of the same kind as the simple angle \(ABC\) or of a different kind according as \(D\) lies outside or inside the circle drawn through the other three points \(A\), \(B\), \(C\).

\ShortRule
\SecKey{11-s17}\NFolio{MB2}{269}§ 17. In \Go{en-11-s10}{§ 10} we showed how, given a system of points \(A\), \(B\), \(\ldots\) in a plane \(p\), we can construct a system \(A'\), \(B'\), \(\ldots\) in another plane \(p'\) that is related to it by a circular transformation, provided we are also given the positive senses in \(p\) and \(p'\), the two central points \(M\) and \(N'\), and the point \(A'\). Thus for three points \(M\), \(N\), \(A\) in \(p\), the corresponding points \(M'\), \(N'\), \(A'\) in \(p'\) are given, with \(N\) and \(M'\) lying at infinity. We might then expect in general to be able to construct the system in \(p'\) if we choose three points at will in \(p'\) and let them correspond to any three points of the system in \(p\). The following propositions will bear out this expectation.

\Sp{Theorem}. Once the positive senses have been fixed in the planes \(p\) and \(p'\) of two triangles \(ABC\) and \(A'B'C'\), we can find a unique point \(M\) in the plane of the first triangle \(ABC\) such that the double angles of the quadrilateral \(ABCM\) are equal to the angles of the triangle \(A'B'C'\). Namely,
\[ABCM=A'B'C',\quad BCAM=B'C'A',\]
and hence also
\[CABM=C'A'B'.\]

\Sp{Proof}. By \Go{en-11-s14}{§ 14}, \emph{c}), the first of these equations is identical with
\[ABC^{\wedge}AMC=A'B'C',\]
and the second, which can also be written
\[ACBM=A'C'B',\]
is identical with
\[ACB^{\wedge}AMB=ABC^{\wedge}AMB+180^{\circ}=A'C'B'.\]

Thus we find \(M\) as the second intersection of two circles. One, \(AMC\), passes through \(A\) and \(C\) and makes an angle equal to \(A'B'C'\) with the circle \(ABC\) at \(A\). The other, \(AMB\), passes through \(A\) and \(B\) and makes an angle equal to \(A'C'B'+180^{\circ}\) with the same circle \(ABC\) at \(A\).

\Sp{Addition}. The senses in the planes \(p\) and \(p'\) are independent of one another. If the sense in \(p\) is chosen so that the angle \(ABC\) is convex, then depending on the sense chosen in \(p'\), the angle \(A'B'C'\) may also be convex or may be reflex. But each of these choices gives a different location for the point \(M\). For with the first choice, the angle \(ABC\) is of the same kind as \(A'B'C'\) and hence also as \(ABCM\), while with the second it is of a different kind from both. Thus \(M\) lies outside the circle \(ABC\) with the first choice and inside it with the second (\Go{en-11-s16}{§ 16}, Addition \emph{b}).

\SecKey{11-s18}\NFolio{MB2}{270}§ 18. \Sp{Theorem}. As the previous proposition permits, choose points \(M\) and \(N'\) in the planes of two triangles \(ABC\) and \(A'B'C'\), respectively, in such a way that, once the senses in the two planes are fixed, the double angles of the quadrilateral \(ABCM\) are equal to the angles of the triangle \(A'B'C'\), and the double angles of the quadrilateral \(A'B'C'N'\) to the angles of the triangle \(ABC\). Then the triangles \(N'A'B'\), \(N'B'C'\), \(N'C'A'\) are similar to the triangles \(MBA\), \(MCB\), \(MAC\), respectively, and their senses have the same sign.

\Sp{Proof}. The required positions of \(M\) and \(N'\) give
\[ABC+CMA=A'B'C'\quad\text{ and }\quad A'B'C'+C'N'A'=ABC.\]
Adding these equations gives
\[C'N'A'+CMA=0\quad\text{ or }\quad C'N'A'=AMC.\tag{\(a\)}\]

The same equality of the double angles of the quadrilaterals \(ABCM\) and \(A'B'C'N'\) to the angles of the triangles \(A'B'C'\) and \(ABC\) also gives (\Go{en-11-s16}{§ 16}, Addition, \emph{a})
\[AB\cdot CM:BC\cdot AM=A'B':B'C'\]
and
\[A'B'\cdot C'N':B'C'\cdot A'N'=AB:BC,\]
hence
\[C'N':A'N'=AM:CM.\tag{\(b\)}\]
From (\emph{a}) and (\emph{b}) together it follows that the triangles \(N'C'A'\) and \(MAC\) are similar and that their senses have the same sign. The same can be proved in a similar way for the triangles \(N'A'B'\) and \(MBA\), and for \(N'B'C'\) and \(MCB\).

\SecKey{11-s19}§ 19. \Sp{Theorem}. \emph{To construct a system of points in a plane \(p'\) related by a circular transformation to a given system \(A\), \(B\), \(C\), \(D\), \(\ldots\) in a plane \(p\), we can choose three points of the new system at will}---let them be \(A'\), \(B'\), \(C'\), corresponding to \(A\), \(B\), \(C\)---\emph{as well as the positive senses in \(p\) and \(p'\). But then the point of the new system corresponding to any fourth point of the first is uniquely determined.}

\Sp{Proof}. Add the points \(M\) and \(N'\) to the triangles \(ABC\) and \(A'B'C'\) in the manner described in \Go{en-11-s17}{§ 17}. Then by \Go{en-11-s18}{§ 18} the triangles \(MBA\) and \(N'A'B'\), as well as \(MCA\) and \(N'A'C'\), are similar and their senses have the same sign. If for every fourth point \(D\) we find the corresponding point \(D'\) in the same way, by making the triangle \(N'A'D'\) similar to \(MDA\) with senses of the same sign, then the figures \(ABCD\ldots\) and \(A'B'C'D'\ldots\) are related by a circular transformation (\Go{en-11-s10}{§ 10}, \emph{f}).

\NFolio{MB2}{271}\Sp{Additions}. \emph{a}) If either or both of the circles \(ABC\) and \(A'B'C'\) are straight lines, we can no longer use double angles to find the central points \(M\) and \(N'\) as in \Go{en-11-s17}{§ 17}, and must use cross-ratios instead.

Indeed, if \(A\), \(B\), \(C\) lie on a straight line, and so do \(A'\), \(B'\), \(C'\), then \(M\) and \(N'\) lie on those same lines, respectively, so that
\[(ABCM)=(A'B'C'M')=-A'B':B'C'\]
and
\[(A'B'C'N')=(ABCN)=-AB:BC.\]
Accordingly, with proper account taken of the signs, if we set the ratio
\[-(A'B':B'C'):(AB:BC)=e:1,\]
we find \(M\) and \(N'\) from the proportions
\[CM:MA=e:1\quad\text{ and }\quad C'N':N'A'=1:e.\]

But if only \(A'\), \(B'\), \(C'\) lie on a straight line, then \(M\) is a point on the circle \(ABC\) and is to be found by the same proportion as before. To do so, draw a circle cutting the line \(CA\) at right angles and harmonically in the ratio \(e:1\) (cf. \Go{en-11-s22}{§ 22}, \emph{a}). Of its two intersections with the circle \(ABC\), the one that gives \(M\) is the one from which \(A\), \(B\), \(C\) follow one another on the circle in the same order as \(A'\), \(B'\), \(C'\) on the straight line. We can then find \(N'\) by making the triangle \(N'A'B'\) similar to \(MBA\) with senses of the same sign.

\emph{b}) We can also find the point \(D'\) directly, without first finding the central points \(M\) and \(N'\), by using the formulas
\[ABC^{\wedge}ADC=A'B'C'^{\wedge}A'D'C'\]
and
\[ACB^{\wedge}ADB=A'C'B'^{\wedge}A'D'B'\]
(\Go{en-11-s14}{§ 14}, \emph{e}). By these formulas, \(D'\) is the second intersection of two circles. One passes through \(A'\) and \(C'\) and makes an angle equal to \(ABC^{\wedge}ADC\) with the circle \(A'B'C'\). The other passes through \(A'\) and \(B'\) and makes an angle equal to \(ACB^{\wedge}ADB\) with the circle \(A'C'B'\).

\SecKey{11-s20}§ 20. If for the figure to be related to the given figure \(ABCDE\ldots\) by a circular transformation we are given only the points \(A'\), \(B'\), \(C'\) and have yet to choose the positive sense in its plane \(p'\), then the point \(D'\) in \(p'\) corresponding to any \NFolio{MB2}{272}fourth point \(D\) in \(p\) can generally be chosen in two ways. Thus, according as we take one or the other sense of rotation in \(p'\) as positive, we can construct two distinct figures \(A'B'C'D'E'\ldots\) and \(A'B'C'D''E''\ldots\) with the first three points in common. Each is related by a circular transformation to \(ABCDE\ldots\), and hence they are also so related to each other.

\emph{Thus given any plane figure \(ABCDE\ldots\), we can construct in its plane a figure \(A'B'C'D'E'\ldots\) related to it by a circular transformation, such that the corresponding points \(A'\), \(B'\), \(C'\) coincide with three points \(A\), \(B\), \(C\) of the first figure. And by taking one and the same sense of the plane as positive for one figure and negative for the other, we make the remaining points \(D'\), \(E'\), \(\ldots\) distinct, at least in general, from the corresponding points \(D\), \(E\), \(\ldots\).}

\SecKey{11-s21}§ 21. The relation between two such figures has several features that deserve a closer look both in their own right and for what comes later.

1) If as before we denote the central points of the two figures by \(M\) and \(N'\), then by \Go{en-11-s9}{§ 9}, since each of the points \(A\), \(B\), \(C\) is to correspond to itself, the triangles \(MAB\) and \(N'BA\), \(MBC\) and \(N'CB\), and \(MCA\) and \(N'AC\) are similar and also equal, since
\[AB=BA,\]
and so on. Hence
\[MA=N'B\quad\text{ and }\quad MC=N'B,\]
and therefore
\[MA=MC,\quad\text{ and likewise }\quad =MB,\]
as well as
\[N'A=N'B=N'C.\]
Thus \(N'\) coincides with \(M\) at the center of the circle drawn through \(A\), \(B\), \(C\). Call that circle \(k\).

To be sure, the proportions
\[MA:MB:MC=N'A:\text{ etc. }=1:1:1\]
can also be satisfied by assuming \(M\) and \(N'\) to be at infinity. But then a point at infinity \(M\) or \(N\) of one figure corresponds to a point at infinity \(M'\) or \(N'\) of the other, so the two figures are related by a circular transformation and are also similar (\Go{en-11-s5}{§ 5}) and equal, and they coincide because the triangles \(ABC\) and \(A'B'C'\) coincide.

\NFolio{MB2}{273}2) By the theorem in \Go{en-11-s9}{§ 9}, the triangles \(MAD\) and \(N'D'A\), the latter equal to \(MD'A\), are also similar and have senses of the same sign, which now means opposite senses (as also with \(MAB\) and \(MBA\), and so on). Hence by \Go{en-11-s8}{§ 8}, Addition, the angles satisfy
\[AMD=-D'MA=AMD',\]
and we have
\[MD:MA=MA:MD'.\]
Thus any two corresponding points \(D\) and \(D'\) lie on a straight line with \(M\) and on the same side of \(M\), in such a way that \(MA\), the radius of the circle \(k\), is the mean proportional between \(MD\) and \(MD'\). Or, what comes to the same thing, any two corresponding points lie on a diameter of \(k\) and divide it harmonically.

\Figs{\OneFig{MB2_273.2}{2}}
Thus, just like \(A\), \(B\), \(C\), every other point on the circle \(k\) corresponds to itself, and every point inside \(k\) corresponds to a point outside it, and conversely. Hence the point \(D'\) corresponding to a fourth point \(D\) coincides with \(D\) if and only if \(D\) lies on the circle \(ABC\).

3) From the relation between \(D\) and \(D'\) found in 2), it follows that if \(D\) in one figure corresponds to the point \(D'\) in the other, then \(D'\), as a point in the former figure, will correspond to the point \(D\) in the latter. The correspondence between the two figures is therefore what is called an involution.

4) Any two pairs of corresponding points, such as \(D\), \(D'\) and \(E\), \(E'\), lie on a circle \(i\) (cf. \Go{en-fig-MB2_273.2}{Fig. 2}), for
\[MD\cdot MD'=MA^{2}=ME\cdot ME'.\]
It is clear in the same way that the point corresponding to any other point of \(i\) also lies on \(i\), so \(i\) corresponds to itself. If \(F\) is one of the two intersections of \(i\) with \(k\), then \(F'\) coincides with \(F\), and the straight line \(MFF'\) is a tangent to \(i\). Thus the circle drawn through two pairs of corresponding points corresponds to itself and cuts the circle \(k\) at right angles. Conversely, every circle that cuts \(k\) at right angles corresponds to itself.

5) For any two corresponding circles, \(M\) is one of the two centers of similitude. This is easiest to see when \(M\) lies outside one circle and hence also outside \NFolio{MB2}{274}the other (\Go{en-11-s6}{§ 6}, \emph{c}). For the two tangents we can then draw from \(M\) to one circle are straight lines that correspond to themselves, so they must also touch the other circle; hence, etc.

\SecKey{11-s22}§ 22. \Sp{Consequences and Additions}. \emph{a}) If \(X\) (cf. \Go{en-fig-MB2_274.3}{Fig. 3}) is any point of the circle \(k\) and thus corresponds to itself, the triangles \(MDX\) and \(MXD'\) are similar, so we have
\[MD:DX=MX:XD'.\]
This gives the familiar proposition that from one point \(X\) of a circle to another, the ratio \(DX:XD'\) of the distances from \(X\) to two fixed points \(D\) and \(D'\) that divide a diameter of the circle harmonically remains unchanged, equal to \(MD:MX\).

\Figs{\OneFig{MB2_274.3}{3}}
The same figure also proves the converse, that the plane locus of a point \(X\) whose distances from two fixed points \(D\) and \(D'\) in the plane are in a given ratio \(e:1\) is a circle that cuts the line \(DD'\) at right angles and harmonically. For if we choose the point \(M\) on the straight line \(DD'\) so that
\[DXM=DD'X,\]
we get two similar triangles \(MDX\) and \(MXD'\), hence
\[MD:MX=MX:MD'=DX:XD'=e:1,\]
and therefore
\[MD:MD'=ee:1.\]
Thus \(M\) is a fixed point, just as \(D\) and \(D'\) are. For this reason, and because
\[MX=MD:e=e\cdot MD',\]
the locus of \(X\) is a circle with center \(M\). Finally, if \(H\) and \(J\) denote the intersections of this circle with \(DD'\), then
\[DH:HD'=DJ:JD'=e:1,\]
so \(D\), \(D'\) and \(H\), \(J\) are two harmonic pairs of points.

\emph{b}) Thus if \(A\), \(B\), \(C\) are fixed points, then just as the locus of \(X\) given by the equation
\[2\cdot ABCX=0\]
\NFolio{MB2}{275}is a circle (\Go{en-11-s14}{§ 14}, \emph{a}), so too is the locus given by the equation
\[(ABCX)=1,\tag{\(a\)}\]
that is, by the proportion
\[AX:XC=AB:BC.\]
In the first equation \(A\), \(B\), \(C\) are points on the circle itself. In the second, only \(B\) is such a point, since the proportion is satisfied when \(B\) is put in place of \(X\), while \(A\) and \(C\) divide a diameter of the circle harmonically.

\emph{c}) In this paper, as already noted (\Go{en-11-s10}{§ 10}, \emph{d}), all segments are taken in the absolute sense, so there is no distinction between \(AB\) and \(BA\). But if we take this distinction into account, the preceding \((ABCX)\) can be equal to \(-1\) just as well as to \(+1\). For a cross-ratio can have a negative or a positive value, depending on how we arbitrarily choose the independent directions of the four straight lines containing its four segments. To include both equally possible values, then, we must write
\[(ABCX)^{2}=1\]
in place of the earlier (\emph{a}).

Here again we see the logarithmic relation noted in \Go{en-11-s13}{§ 13} between equations with double angles and the corresponding equations with cross-ratios. Indeed, the double-angle equation expressing that \(X\) is any point of a circle combined the alternatives
\[ABCX=0\quad\text{ or }\quad =180^{\circ}\]
into the single equation
\[2\cdot ABCX=0.\]

\emph{d}) If we take the locus of \(X\) given by the equation
\[\EqKey{en-eq-1008-1}(ADBX)=1\tag{1}\]
in all of space, it is the spherical surface formed by rotating the circle in the plane \(ADB\), also expressed by \Go{en-eq-1008-1}{(1)}, about \(AB\) as axis. Similarly,
\[\EqKey{en-eq-1008-2}(CDAX)=1\tag{2}\]
and
\[\EqKey{en-eq-1008-3}(BDCX)=1\tag{3}\]
\NFolio{MB2}{276}are the equations of two other spherical surfaces, which have the straight lines \(CA\) and \(BC\) as their axes and therefore cut the plane \(ABC\) at right angles. Since both surfaces contain the point \(D\), they intersect (cf. \Go{en-fig-MB2_276.4}{Fig. 4}) in a circle \(h\) passing through \(D\) and meeting the plane \(ABC\) at right angles, say at \(F\) and \(G\), with \(FG\) as a diameter.

Thus this circle is expressed by equations \Go{en-eq-1008-2}{(2)} and \Go{en-eq-1008-3}{(3)} taken together, and hence also by the equivalent double proportion
\[AX:BX:CX=AD:BD:CD.\tag{\(h\)}\]
And since (\emph{h}) also satisfies equation \Go{en-eq-1008-1}{(1)}, the three spherical surfaces \Go{en-eq-1008-1}{(1)}, \Go{en-eq-1008-2}{(2)}, and \Go{en-eq-1008-3}{(3)} intersect in one and the same circle \(h\).

\Figs{\OneFig{MB2_276.4}{4}}
\emph{e}) Since \(F\) and \(G\) lie on \(h\) and are therefore possible positions of \(X\) in (\emph{h}), we have
\[\EqKey{en-eq-1011-4}AF:BF:CF=AG:BG:CG=AD:BD:CD.\tag{4}\]

For this reason, and since \(F\) and \(G\) are also points of the plane \(ABC\), the circle \(k\) expressed by the equation
\[(FAGX)=1\tag{\(k\)}\]
is the circle \(ABC\) itself. For the proportion
\[FX:GX=FA:GA,\]
which is equivalent to (\emph{k}), is satisfied if \(A\) is put in place of \(X\), and by \Go{en-eq-1011-4}{(4)} it is also satisfied if \(B\) or \(C\) is put in its place. Further, by \emph{b}), \(F\) and \(G\) lie on a diameter of the circle and divide it harmonically.

\emph{The circles \(k\) and \(h\) are thus situated so that their planes meet at right angles, the line of intersection of the planes contains a diameter of each circle, and one of these diameters divides the other harmonically.} Hence if we are given the circle \(k\) and one of the two intersections \(F\) and \(G\) of the other circle \(h\) with the plane of \(k\), we can construct \(h\) immediately. The proportion (\emph{h}) that expresses this circle, in which \(A\), \(B\), \(C\) are points of \(k\) and \(X\), \(D\) are points of \(h\), must therefore remain valid wherever we take the points \(A\), \(B\), \(C\) on \(k\). So if we call two circles situated as just described \Sp{conjugate circles}, we can state the following proposition.

\NFolio{MB2}{277}\emph{If \(A\), \(B\) are any two points on one of two conjugate circles and \(X\), \(Y\) any two points on the other, then}
\[AX:BX=AY:BY\FnM{en13}\]\par\nobreak \FnT{en13}{\emph{Chasles}, Traité de géométrie supérieure, art. 795.}

\noindent \emph{and hence}
\[(AXBY)=1.\]

\SecKey{11-s23}§ 23. The particular arrangement of two figures related by a circular transformation that we considered in \Go{en-11-s21}{§ 21} is of wider interest because any two such figures can be brought into that arrangement. To do so, make the plane \(p'\) of one figure coincide with the plane \(p\) of the other so that the negative sense in \(p'\) is identical with the positive sense in \(p\). Then slide \(p'\) along \(p\) until \(N'\) coincides with \(M\), and finally turn \(p'\) in its own plane about \(M\) until some two corresponding points, \(A\) and \(A'\), lie on a straight line with \(M\) and on the same side of \(M\). For then any two other corresponding points, \(B\) and \(B'\), etc., will have the same position with respect to \(M\), and the mean proportionals between \(MA\) and \(MA'\), between \(MB\) and \(MB'\), etc., will all have the same value, which we can call \(c\). Thus every point of the circle drawn in \(p\) with center \(M\) and radius \(c\) will coincide with its corresponding point, and these are the only points that do.

\SecKey{11-s24}§ 24. We can bring the plane \(p'\), which now coincides with \(p\) as described, into another, more striking position relative to \(p\) by moving it parallel to \(p\) without turning it in its own plane. Its central point \(N'\), which until now coincided with \(M\), is to trace a perpendicular to \(p\) at \(M\) of length \(c\). At the end of this motion, when
\[MN'=c,\]
the directions of \(MA\) and \(N'A'\) are still the same, just as they were at the start. Thus the triangles \(AMN'\) and \(MN'A'\) lie in one and the same plane normal to \(p\) and \(p'\) and so (cf. \Go{en-fig-MB2_277.5}{Fig. 5}) are right-angled at \(M\) and \(N'\), respectively. For this reason and because of the proportion
\[AM:MN'=MN':N'A',\]
\NFolio{MB2}{278}they are similar. Hence
\[AN'M=MA'N'=90^{\circ}-N'MA',\]
so \(MA'\) and \(N'A\) intersect at right angles. For the same reason \(MB'\) and \(N'B\), \(MC'\) and \(N'C\), etc., also intersect at right angles. The points of intersection, which we call \(A_1\), \(B_1\), \(C_1\), etc., respectively, therefore lie on a spherical surface of which \(MN'\) is a diameter.

\Figs{\OneFig{MB2_277.5}{5}}
\emph{Thus the two plane figures \(ABC\ldots\) and \(A'B'C'\ldots\) appear as stereographic projections of one and the same spherical figure \(A_1B_1C_1\ldots\), viewed from \(N'\) in one case and from \(M\) in the other}. From this it is easy to see how, using a spherical surface and simply drawing straight lines, we can construct for a system of points \(A\), \(B\), \(\ldots\) in a plane \(p\) a corresponding system \(A'\), \(B'\), \(\ldots\) in another plane \(p'\) under the rule that the triangles \(MAB\) and \(N'B'A'\), etc., are similar (\Go{en-11-s9}{§ 9}).

Draw the two planes \(p\) and \(p'\) tangent to a spherical surface at their points \(M\) and \(N'\), so that \(MN'\) is a diameter of the sphere. Then project the points \(A\), \(B\), \(\ldots\) given in \(p\) from \(N'\) onto the spherical surface, and project these projections \(A_1\), \(B_1\), \(\ldots\) from \(M\) onto the plane \(p'\). The resulting points will be the sought points \(A'\), \(B'\), \(\ldots\).

This construction also gives a new proof that the two figures are related by a circular transformation. For it is a property of stereographic projection, already known to \emph{Ptolemy}, that every circle on the spherical surface projects to a circle and, conversely, that every circle in the plane of projection gives a circle when projected onto the spherical surface.

Another principal property of stereographic projection is the similarity of the smallest parts of a spherical figure to the corresponding parts of its projection. It likewise follows that figures related by a circular transformation must have this same property, as was already shown in \Go{en-11-s5}{§ 5}.

Accordingly, the projected circles in the plane meet at the same angles as the two circles on the sphere (cf. \Go{en-11-s14}{§ 14}, \emph{e}). If to an eye inside the sphere the positive senses for reckoning angles on its surface and angles in the tangent plane of projection appear identical, then
\[ABC^{\wedge}ADC=A_1B_1C_1^{\wedge}A_1D_1C_1.\]

\NFolio{MB2}{279}Thus just as we had
\[ABC^{\wedge}ADC=ABCD\]
(\Go{en-11-s14}{§ 14}, \emph{c}), we can write the angle made at \(A_1\) by two circles \(A_1B_1C_1\) and \(A_1D_1C_1\) on the sphere briefly as \(A_1B_1C_1D_1\). For a system of points on a spherical surface, expressions of this kind will then satisfy all the relations we found in \Go{en-11-s13}{§ 13} and \Go{en-11-s14}{§ 14}, \emph{a}), \emph{b}), \emph{d}) between double angles of a plane figure. For example, since a spherical surface can always be drawn through four points that are not in one plane, of the four circles each drawn through three of those four points, any two intersect at the same angles as the other two.

\SecKey{11-s25}§ 25. A spherical figure and its stereographic projection have in common with figures related by a circular transformation the correspondence between circles and similarity in their smallest parts. \emph{And here, too, every cross-ratio of four points on the sphere is equal to the cross-ratio of their stereographic projections.}

We can prove this equality, which seems to have gone unnoticed until now, as follows. Because of the right angles at \(M\) and \(A_1\) in \Go{en-fig-MB2_277.5}{Fig. 5}, we have
\[N'A\cdot N'A_1=MN'^{2},\]
and likewise
\[N'B\cdot N'B_1=MN'^{2},\]
hence
\[N'A:N'B=N'B_1:N'A_1.\]

For this reason, and because the angles \(AN'B\) and \(A_1N'B_1\) are identical, the triangles \(AN'B\) and \(B_1N'A_1\) are similar. Hence
\[AB:N'B=B_1A_1:N'A_1,\]
and likewise
\[CB:N'B=B_1C_1:N'C_1,\]
so
\[AB:BC=(A_1B_1:B_1C_1):(N'A_1:N'C_1),\]
and likewise
\[AD:DC=(A_1D_1:D_1C_1):(N'A_1:N'C_1).\]
Thus
\[(ABCD)=(A_1B_1C_1D_1).\]

\SecKey{11-s26}\NFolio{MB2}{280}§ 26. \Sp{Additions}. \emph{a}) The equality of corresponding cross-ratios in the figures \(AB\ldots\) and \(A_1B_1\ldots\) follows directly from the definition of stereographic projection. Using it, we can also easily prove the similarity in the smallest parts and the correspondence of circles in these figures.

For if \(ABC\), and therefore \(A_1B_1C_1\) as well, is an infinitely small triangle, and \(D\) and \(D_1\) are points at finite distances from these triangles, respectively, then
\[AD:DC=A_1D_1:D_1C_1=1:1.\]
Hence
\[(ABCD)=AB:BC\quad\text{ and }\quad (A_1B_1C_1D_1)=A_1B_1:B_1C_1,\]
and therefore
\[AB:BC=A_1B_1:B_1C_1.\]
In the same way we can show that
\[BC:CA=B_1C_1:C_1A_1.\]
Thus \(ABC\) and \(A_1B_1C_1\), that is, any two corresponding infinitely small triangles, are similar.

Further, if the points \(A_1\), \(B_1\), \(C_1\), \(D_1\) of the spherical surface lie on a circle in the stated order, then by a theorem of \emph{Ptolemy},
\[A_1B_1\cdot D_1C_1+A_1D_1\cdot B_1C_1=B_1D_1\cdot C_1A_1,\]
or
\[(A_1B_1D_1C_1)+(A_1D_1B_1C_1)=1.\]
Hence we also have
\[\EqKey{en-eq-1030-alpha}(ABDC)+(ADBC)=1,\tag{\(\alpha\)}\]
from which, since Ptolemy's theorem also holds conversely, it follows that \(A\), \(B\), \(C\), \(D\) lie on a circle.

\emph{b}) Ptolemy's theorem and its converse can be proved very simply using the proposition in \Go{en-11-s16}{§ 16} that, for a triangle whose angles equal \(ABCD\), \(BCAD\), \(CABD\), the sides opposite these angles are in the ratios
\[AC\cdot BD,\quad BA\cdot CD,\quad CB\cdot AD.\]
For if the points \(A\), \(B\), \(C\), \(D\) lie on a circle in that order, then
\[\EqKey{en-eq-1031-1}ABCD=180^{\circ},\tag{1}\]
so that one angle of the triangle equals \(180^{\circ}\). The side opposite it is then equal to the sum of the other two, so
\[\EqKey{en-eq-1031-2}BA\cdot CD+CB\cdot AD=AC\cdot BD.\tag{2}\]
\NFolio{MB2}{281}This is the forward direction. And since, conversely, relation \Go{en-eq-1031-2}{(2)} between the sides of the triangle implies the angle equation \Go{en-eq-1031-1}{(1)} (\Go{en-11-s16}{§ 16}, Consequence \emph{a}), the converse must hold as well.

\emph{c}) Ptolemy's theorem and its converse have a further particular value for the circular transformation, \emph{since they let us define it by the condition that the cross-ratio of any four points of one plane is equal to that of the corresponding points of the other.} For if \(A\), \(B\), \(C\), \(D\) are four successive points on a circle, so that by the forward direction of Ptolemy's theorem they satisfy equation \Go{en-eq-1031-2}{(2)} or \Go{en-eq-1030-alpha}{(\(\alpha\))}, then by this definition the same equation must hold for \(A'\), \(B'\), \(C'\), \(D'\). By the converse, therefore, \(A'\), \(B'\), \(C'\), \(D'\) must lie on a circle.

Likewise, we may add here, \emph{the circular transformation can also be defined by the equality of corresponding double angles}. For the proposition that \(ABCD\) equals zero or \(180^{\circ}\) when \(A\), \(B\), \(C\), \(D\) lie on a circle also holds conversely.

\emph{d}) In the proof just given of the converse of Ptolemy's theorem, we tacitly assumed that the four points \(A\), \(B\), \(C\), \(D\) lie in one plane. But it is quite remarkable \emph{that we need not add this condition at all}, since it follows from equation \Go{en-eq-1031-2}{(2)} or \Go{en-eq-1030-alpha}{(\(\alpha\))} itself. For if we draw a spherical surface through \(A\), \(B\), \(C\), \(D\), which is always possible, and then project these four points stereographically onto a plane at \(A_{\prime}\), \(B_{\prime}\), \(C_{\prime}\), \(D_{\prime}\), we have by the above
\[(ABDC)=(A_{\prime}B_{\prime}D_{\prime}C_{\prime})\quad\text{ and }\quad (ADBC)=(A_{\prime}D_{\prime}B_{\prime}C_{\prime}).\]
Therefore if \(A\), \(B\), \(C\), \(D\) satisfy equation \Go{en-eq-1030-alpha}{(\(\alpha\))}, it is also satisfied by the four points \(A_{\prime}\), \(B_{\prime}\), \(C_{\prime}\), \(D_{\prime}\) of the plane, so these must lie on a circle \(k_{\prime}\), as shown in \emph{b}). But this circle is the stereographic projection of the circle \(k\) drawn on the sphere through \(A\), \(B\), \(C\), and since \(D_{\prime}\) is a point of \(k_{\prime}\), \(D\) must lie on \(k\); hence, etc.

Likewise, if for four points \(A\), \(B\), \(C\), \(D\) in space we always take \(ABCD\) as an abbreviation for the angle \(ABC^{\wedge}ADC\), then as is immediately clear the equation \(ABCD=0\), or \(=180^{\circ}\), can only hold if \(A\), \(B\), \(C\), \(D\) lie in one plane and on a circle in that plane.

\ShortRule
\NFolio{MB2}{282}\Head{\HeadMark{11-h1037}{Circular Transformations of Spherical Figures}Circular Transformations of Spherical Figures}
\SecKey{11-s27}§ 27. According to \Go{en-11-s24}{§§ 24} and \Go{en-11-s25}{25}, a spherical figure and its stereographic projection onto a plane share all the quantities and relations common to two plane figures related by a circular transformation. We can therefore extend the circular transformation, which we have so far confined to plane figures, to spherical ones too. We say that a plane figure and a spherical figure, or two spherical figures, are related by a circular transformation when every circle of one corresponds to a circle in the other.

Thus if \(\sigma\) and \(\sigma'\) denote two spherical figures and \(\pi\) and \(\pi'\) their stereographic projections onto any planes, then \(\sigma\) and \(\pi\) are related by a circular transformation, as are \(\sigma'\) and \(\pi'\). If \(\pi\) and \(\pi'\) are also so related, then so are \(\sigma\) and \(\sigma'\), and conversely the circular transformation relating \(\sigma\) and \(\sigma'\) implies the one relating \(\pi\) and \(\pi'\). From this and the propositions in \Go{en-11-s24}{§§ 24} and \Go{en-11-s25}{25} we can draw the following conclusions.

\emph{In two spherical figures related by a circular transformation, any two corresponding cross-ratios are equal, and so are any two corresponding double angles.} For if \(\sigma\) and \(\sigma'\) are so related, and thus also \(\pi\) and \(\pi'\), then every cross-ratio in \(\sigma\) is equal to the corresponding one in \(\pi\), that one to the corresponding one in \(\pi'\), and that one to the corresponding one in \(\sigma'\). The proof for corresponding double angles is the same, with the proviso that a double angle is always taken here in the sense specified at the end of the last section. And since any two circles of one figure therefore intersect at angles equal to those of the corresponding circles of the other, \emph{it follows, just as for two plane figures related by a circular transformation (cf.} \Go{en-11-s14}{§ 14}, \emph{e), that two spherical figures so related are similar in their smallest parts.}

\emph{Conversely, if in two spherical figures \(\sigma\) and \(\sigma'\) every cross-ratio of one equals the corresponding one of the other, then the figures are related by a circular transformation.} For on this assumption, every cross-ratio in \(\pi\) also equals the corresponding one in \(\pi'\). Hence \(\pi\) and \(\pi'\) are related by a circular transformation (\Go{en-11-s26}{§ 26}, \emph{c}), and so are \(\sigma\) and \(\sigma'\). \emph{In the same way, the circular transformation between \(\sigma\) and \(\sigma'\) follows from the equality of any two corresponding double angles.}

\SecKey{11-s28}§ 28. \emph{Suppose we are given a system of points \(A\), \(B\), \(C\), \(D\), \(\ldots\) on a spherical surface \(s\), and that of the corresponding points on another} \NFolio{MB2}{283}\emph{spherical surface \(s'\) we are given any three, say \(A'\), \(B'\), \(C'\), and also the senses of both surfaces} (\Go{en-11-s29}{§ 29}). \emph{Then just as for plane figures, for any fourth point \(D\) on \(s\) we can find the corresponding point \(D'\) on \(s'\) uniquely.}

For let \(P\) and \(P'\) (cf. \Go{en-fig-MB2_283.6}{Fig. 6}) be any two points on \(s\) and \(s'\), and \(Q\) and \(Q'\) their antipodes. Draw planes \(p\) and \(p'\) tangent at \(P\) and \(P'\) to \(s\) and \(s'\), respectively. Project the points \(A\), \(B\), \(C\), \(D\) from \(Q\) onto \(p\) at \(a\), \(b\), \(c\), \(d\), and the points \(A'\), \(B'\), \(C'\) from \(Q'\) onto \(p'\) at \(a'\), \(b'\), \(c'\). Then find the point \(d'\) in \(p'\) corresponding to \(d\) by \Go{en-11-s19}{§ 19}, Addition \emph{b}), taking the senses in \(p\) and \(p'\) to be the same as those of the elements of \(s\) and \(s'\) that lie in \(p\) and \(p'\) at \(P\) and \(P'\). The projection of \(d'\) from \(Q'\) onto \(s'\) will then be the sought point \(D'\).

\Figs{\OneFig{MB2_283.6}{6}}
We can also find \(D'\) directly, as in \Go{en-11-s19}{§ 19}, Addition \emph{b}), by constructing two circles \(A'D'C'\) and \(A'D'B'\) on the surface \(s'\) that satisfy the angle equations
\[ABCD=A'B'C'D'\quad\text{ and }\quad ACBD=A'C'B'D'\]
for the assumed senses of \(s\) and \(s'\).

\SecKey{11-s29}§ 29. So far, except in \Go{en-11-s24}{§§ 24} and \Go{en-11-s28}{28}, we have considered only the sense in a plane when determining angles. The sense on a spherical surface is a concept that must be clearly distinguished from it. For a point moving in one and the same sense around a circle changes its direction of motion from one element to the next. For this motion, then, it seems fitting to give the concept corresponding to the \Sp{direction} of a point moving on a straight line a different name, \Sp{sense}. The sense on a spherical surface likewise differs from one element of the surface to another. Strictly speaking, we should choose a new expression for the whole of these different senses of the elements of a spherical surface, in the same way that the word sense stands for all the different directions of the elements of a circle taken together. Since I can think of no suitable \NFolio{MB2}{284}expression, let us use the word \Sp{sense} for now in this higher meaning too.

In circular motion, the direction in which a point traces one element of the circle gives the direction in the next, that direction gives the direction in the following element, and so on. This gives the sense of the motion. If \(A\) and \(B\) are two points of a circle infinitely close to one another, then the sequence \(AB\) gives its sense as well. It is the sense in which a point tracing the circle passes through \(B\) immediately after passing through \(A\). But if \(AB\) is a finite arc of the circle (cf. \Go{en-fig-MB2_284.7}{Fig. 7}), the sequence \(AB\) alone does not determine the sense. We need to add a third point \(C\) to give the sequence \(ABC\), in which a point tracing the circle from \(A\) is to reach \(B\) first and only then \(C\). Or, what comes to the same thing, we can project the points \(B\) and \(C\) from \(A\) onto a straight line tangent to the circle at the point diametrically opposite \(A\), giving \(b\) and \(c\). If we take the sequence \(bc\) to express the direction of every element of this straight line, then we can define the sense of the circle expressed by \(ABC\) as the sense that agrees with the direction of the element the circle shares with the straight line.

\Figs{\OneFig{MB2_284.7}{7}}
We can now determine the sense of a spherical surface in a similar way. As on the circle, the sense of any element of the surface gives the sense of every adjoining element, that of each adjoining element gives the sense of the ones that follow, and so the sense of the surface itself is given. Thus if \(A\), \(B\), \(C\) are three points of the surface infinitely close to one another and consequently contained in one element, but do not lie on a circle of finite size, then one of their arrangements, such as \(ABC\), determines the sense of the spherical surface. If the three points are not all infinitely close to one another, \(ABC\) does determine the sense of the finite circle on the sphere containing them, but it does not yet determine the sense of the surface itself. For that we need to add a fourth point \(D\) of the surface that does not lie on a circle with the first three.

To picture \NFolio{MB2}{285}the sense of the surface expressed by some ordering of the four points, say \(ABCD\), proceed as with the circle. Draw a plane tangent to the sphere at the antipode of \(A\), which we call \(A_1\), and project the points \(B\), \(C\), \(D\) from \(A\) onto that plane at \(b\), \(c\), \(d\). For the sense of the element that the spherical surface shares with the tangent plane, take the sense of the plane determined by the sequence \(bcd\). For then, as already noted, the sense of every other element and of the surface itself is determined.

Now if the sphere is placed with \(A\) at the top and \(A_1\) at the bottom, and the circular motion \(bcd\), and hence \(BCD\), goes to the right, we will call the sense of the spherical surface expressed by \(ABCD\) a sense to the right. It is evident that if we now place the sphere so that the direction from \(A\) to \(B\) is downward, the circular motion \(BCD\) will still appear to go to the right, and so will the direction \(CD\) when it lies in front. We can therefore also define the sense that goes to the right (left) by requiring that when \(A\) is at the top, \(B\) at the bottom and \(CD\) in front, the segment \(CD\) is directed to the right (left).

\SecKey{11-s30}§ 30. Let us also examine which changes in the order of the four letters reverse the sense of a spherical surface expressed by \(ABCD\).

Since the sequences \(cbd\) and \(bdc\) express the opposite sense to that of \(bcd\), each of the senses \(ACBD\) and \(ABDC\) will be opposite to \(ABCD\).

It is also easy to see that if the segment \(CD\) appears to run to the right when \(AB\) points down, the same segment \(CD\) will appear to point left when \(BA\) points down. Hence the senses \(ABCD\) and \(BACD\) are opposite.

Thus if we express the sense of a spherical surface by a sequence of four points on it, interchanging the first two points, the middle two as we saw before, or the last two reverses that sense. By repeatedly interchanging adjacent letters in the expression \(ABCD\) we can get all the remaining 23 permutations of \(A\), \(B\), \(C\), \(D\). We can thereby distinguish the eleven that express the same sense as \(ABCD\) from the other twelve, which express \NFolio{MB2}{286}the opposite sense. This gives the same two groups I set out in my Baryc. Calcul, \GoV{I}{en-1.1-s20}{§ 20}.

\SecKey{11-s31}§ 31. Suppose that for a system of points on a spherical surface \(s_1\) we have constructed a system \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) on another spherical surface \(s\) related to it by a circular transformation. We have chosen \(A\), \(B\), \(C\) at will and found every remaining point \(D\), \(E\), \(\ldots\) by transferring certain angles from \(s_1\) to \(s\) (end of \Go{en-11-s28}{§ 28}). Then, just as with plane figures in \Go{en-11-s20}{§ 20}, starting with the same \(A\), \(B\), \(C\), we can find positions \(D'\), \(E'\), \(\ldots\) for the remaining points different from the earlier \(D\), \(E\), \(\ldots\) by reckoning the angles on \(s\) in the opposite sense in this second construction. We thus get two figures \(ABCDE\ldots\) and \(ABCD'E'\ldots\) on the same spherical surface \(s\) that are related by a circular transformation, one uniquely determined by the other.

To look more closely at the relations between these two figures, which we call \(\sigma\) and \(\sigma'\), project them from any point \(O\) of the spherical surface onto a plane tangent to the surface at the antipode of \(O\). Denote the projections by \(\pi\) and \(\pi'\). Since \(\sigma\) and \(\sigma'\) are related by a circular transformation, so are their projections (\Go{en-11-s27}{§ 27}). Furthermore, since the points \(A\), \(B\), \(C\) in \(\sigma\) correspond to the same points in \(\sigma'\), the projections of \(A\), \(B\), \(C\), as points in \(\pi\), correspond to themselves in \(\pi'\), and so the figures \(\pi\) and \(\pi'\) stand in the same relation to each other as those considered in \Go{en-11-s21}{§ 21}. Thus each point that lies on a circle with the projections of \(A\), \(B\), \(C\) corresponds to itself, and these are the only points of the plane that do. The correspondence as a whole is an involution, and so on. But because \(\pi\), \(\pi'\), \(\sigma\), \(\sigma'\) are related by circular transformations, all these relations between \(\pi\) and \(\pi'\) must also hold between \(\sigma\) and \(\sigma'\). So we conclude that the following properties hold for two figures on the same spherical surface related by a circular transformation and sharing three points \(A\), \(B\), \(C\) that correspond to themselves.

1) Besides \(A\), \(B\), \(C\), every other point that lies on a circle \(k\) with these three also corresponds to itself. Any other two corresponding points of the spherical surface lie on opposite sides of this circle \(k\).

2) The two figures are in involution.

\NFolio{MB2}{287}3) Any two pairs of corresponding points lie on a circle. Such a circle corresponds to itself and cuts the circle \(k\) at right angles. Conversely, all the points of a circle cutting \(k\) at right angles correspond in pairs, so the circle corresponds to itself.

\Sp{Further Consequences}. 4) Let \(D\) be one of the two poles of \(k\). Every great circle through \(D\) corresponds to itself because it cuts \(k\) at right angles. Thus it also contains the point \(D'\) corresponding to \(D\) and distinct from \(D\) by 1). Now since all great circles through \(D\) intersect at the antipode of \(D\), \(D'\) is identical with that antipode, and so the poles of \(k\) are two corresponding points.

5) If two systems of points in the same plane are in involution, their central points coincide. For if the point \(U\) at infinity in the plane, taken as a point of the second system, corresponds to the point \(M\) in the first, then \(U\), taken as a point of the first system, also corresponds to the point \(M\) in the second.

By this proposition, a system of points contained in a great circle or meridian through the poles \(D\) and \(D'\) shares a central point \(M\) with its corresponding system, which lies on the same meridian and hence in the same plane. We will now try to find it.

6) Let \(F\) and \(G\) be the intersections of the meridian under consideration with the circle \(k\) (cf. \Go{en-fig-MB2_287.8}{Fig. 8}). Since by 1) each of these two points corresponds to itself, the triangle \(MFG\) is similar to \(MGF\) (\Go{en-11-s9}{§ 9}). Hence \(MFG\) is an isosceles triangle and \(M\) is a point on the axis \(DD'\).

But there are two possible choices of \(M\) on \(DD'\), according as we take senses of the same sign in the two corresponding systems in the same plane to be the same or opposite. Accordingly, for each point \(X\) in the meridian plane we must find the corresponding point \(X'\) by making the triangles \(MFX\) and \(MX'F\) similar and either always of the same sense or always of opposite senses (\Go{en-11-s9}{§ 9}). But \(X'\) itself is \NFolio{MB2}{288}uniquely determined only if, as here, \(X\), and hence also \(X'\), is a point on the meridian.

\Figs{\OneFig{MB2_287.8}{8}}
7) Now the senses of the triangles \(MFG\) and \(MGF\) are always opposite wherever \(M\) lies on the axis \(DD'\), except in the single case where \(M\) is the intersection \(T\) of \(DD'\) with \(FG\), since three points \(T\), \(F\), \(G\) on a straight line do not express a sense of the plane. On the first of the two previous assumptions, namely that the triangles \(MFX\) and \(MX'F\) are always to have the same sense, \(M\) must therefore coincide with \(T\).

8) On the second of our previous assumptions, the same similar triangles have opposite senses. Hence their angles satisfy
\[FMX'=-XMF=FMX,\]
and thus
\[XMX'=0,\]
so \(X\) and \(X'\) lie on a straight line with \(M\). But if \(X\) is a point of the meridian infinitely close to \(F\), then since \(F\) corresponds to itself, so is \(X'\), and the straight line \(XX'\) becomes a tangent to the meridian. The location of \(M\) under the second assumption, which we call \(S\), is therefore the intersection with \(DD'\) of the tangent to the meridian at \(F\).

9) We can also define the points \(T\) and \(S\) as the center of the circle \(k\) and the vertex of the conical surface tangent to the spherical surface along the same circle. It is clear from what precedes how to use either of these two points to find the point \(X'\) corresponding to any point \(X\) of any meridian, that is, to any point \(X\) of the spherical surface. To find it using \(T\), since the triangles \(TDX\) and \(TX'D'\) are similar and of the same sense, make the angle in the meridian plane of \(X\) satisfy
\[D'TX'=XTD.\]
Or, what comes to the same thing, find the second intersection \(X''\) of \(XT\) with the spherical surface and draw the arc
\[DX'=X''D\]
on the great circle \(DX\). And we can find the same point \(X'\) still more simply using \(S\), as the second intersection of \(SX\) with the spherical surface.

10) If the points \(X\), \(Y\), \(\ldots\) of the spherical surface lie on a circle, so do \(X'\), \(Y'\), \(\ldots\), because the two systems are related by a circular transformation. And because the construction we have just \NFolio{MB2}{289}carried out places \(X'\) and \(X''\), and likewise \(Y'\) and \(Y''\), etc., symmetrically with respect to the axis \(DD'\), the points \(X''\), \(Y''\), \(\ldots\) lie on a circle equal to \(X'Y'\ldots\). Thus if we denote the three systems to which the points \(X\), \(X'\), \(X''\) belong by \(\sigma\), \(\sigma'\), \(\sigma''\), respectively, then just as \(\sigma\) and \(\sigma'\) are related by a circular transformation, so are \(\sigma\) and \(\sigma''\). The latter are also in involution, since \(X''\), as a point of \(\sigma\), corresponds to the point \(X\) in \(\sigma''\).

11) For the two systems \(\sigma\) and \(\sigma''\), \(T\) and \(S\) are again the two central points, but their former roles are reversed. For if \(X\), \(Y\) denote two points of a meridian circle, then in its plane the triangles \(TXY\) and \(TY''X''\) are similar and of opposite senses, whereas the triangles \(SXY\) and \(SY''X''\) are similar and of the same sense. The relationship between \(\sigma\) and \(\sigma''\) also differs from that between \(\sigma\) and \(\sigma'\) in that in the latter each of two particular points (\(F\) and \(G\)) on every meridian corresponds to itself, while the former has no point corresponding to itself.

It is immediately clear, incidentally, that \(T\) and \(S\) divide the diameter \(DD'\) harmonically. I will add only that just as \(S\) is the vertex of a conical surface tangent to the sphere along a circle with center \(T\), so \(T\) can be regarded as the vertex of an imaginary conical surface tangent to the sphere along an imaginary circle with center \(S\), and that the sum of the squares of the radii of the two circles is \(-ST^{2}\).

12) If we project a circle on the sphere back onto the spherical surface from either \(S\) or \(T\) as center, then by 9) we get a circle again. Now as we vary the circle \(k\), \(S\) can be any point outside the spherical surface and \(T\) any point inside it. This gives the striking proposition \emph{that if one of the two intersections of a conical surface with a spherical surface is a circle, then so is the other.}

We can conclude from this \emph{that if a conical surface can be drawn through two circles whose planes are not parallel, the circles also lie on a spherical surface, and conversely.}

\ShortRule
\NFolio{MB2}{290}\Head{\HeadMark{11-h1076}{Circular Transformations Between Figures in Space in General}Circular Transformations Between Figures in Space in General}
\SecKey{11-s32}§ 32. Suppose the circular transformation can also be extended to three-dimensional space, so that whenever four points of one such space lie on a circle, the corresponding four points of the other always lie on a circle too. Then, even though we have yet to prove that such a transformation exists (cf. \Go{en-11-s35}{§ 35} below), we can use the properties already found for spherical figures related by a circular transformation to deduce the following properties of the circular transformation in space.

1) If five points \(A\), \(B\), \(C\), \(D\), \(E\) of one space \(r\) lie on a spherical surface \(\alpha\), then a spherical surface can also be drawn through the corresponding five points \(A'\), \(B'\), \(C'\), \(D'\), \(E'\) of the other space \(r'\). \emph{Thus every spherical surface in one space corresponds to a spherical surface in the other.}

\Sp{Proof}. Draw the circles \(ABC\) and \(ADE\), which since they both lie on \(\alpha\) will intersect at a point \(F\) of that surface in addition to \(A\). By the assumption made, \(A'\), \(B'\), \(C'\), \(F'\) and \(A'\), \(D'\), \(E'\), \(F'\) will therefore also lie on circles. Thus if we draw a spherical surface through \(A'\), \(B'\), \(C'\), \(D'\), it will also contain \(F'\), as a point of the circle \(A'B'C'\). Hence the same surface contains the circle \(A'D'F'\) and with it the point \(E'\), which lies on that circle.

2) Accordingly, the spherical surface that can be drawn through any four points of \(r\) corresponds under the rule of the circular transformation to the spherical surface determined by the four corresponding points of \(r'\). Thus by \Go{en-11-s27}{§ 27} every cross-ratio of four points in one space equals that formed from the corresponding four points in the other. The same holds for double angles if we take them in the same sense as on spherical surfaces (in the same section). In other words, \emph{any two circles in space \(r\) that intersect at two points correspond to two circles in \(r'\) that intersect at two points at the same angles as the first two.}

3) If \(A\), \(B\), \(C\) are infinitely close to one another, and so, at least in general, are \(A'\), \(B'\), \(C'\), then the triangles \(ABC\) and \(A'B'C'\) are similar, since they can be regarded as elements of two \NFolio{MB2}{291}spherical surfaces related by a circular transformation (\Go{en-11-s27}{§ 27}). Consequently any two corresponding tetrahedra that are infinitely small in all dimensions are also similar, since the four triangles bounding the one are similar to the four corresponding triangles of the other. \emph{Thus in general any two spatial figures related by a circular transformation are similar in their smallest parts, just as plane and spherical figures are.}

4) It follows also that the angles at which two circles, even when they meet at only one point, or a circle and a spherical surface, or two spherical surfaces intersect in one space equal the angles at which the corresponding circles and spherical surfaces intersect in the other.

\SecKey{11-s33}§ 33. It is easy to see that the conclusions in \Go{en-11-s3}{§ 3} about plane figures related by a circular transformation hold unchanged for spatial figures. Thus if the circular transformation is to be distinct from similarity, then two particular points at finite distances in \(r\) and \(r'\), namely the central points \(M\) and \(N'\) of these spaces, must correspond to two points \(M'\) and \(N\) at infinity in \(r'\) and \(r\), in directions that remain undetermined.

Thus the spherical surface \(MABN\) corresponds to the spherical surface \(M'A'B'N'\). In other words, any plane through \(M\) corresponds to a plane through \(N'\), and similarly any straight line through \(M\) corresponds to a straight line through \(N'\), and conversely. It is also clear that for any two corresponding planes drawn through \(M\) and \(N'\), the central points belonging to them in their own right as planes whose points are related by a circular transformation are identical with the central points \(M\) and \(N'\) of the two spaces.

From this and \Go{en-11-s9}{§ 9} it follows that for any two pairs of corresponding points in \(r\) and \(r'\), such as \(A\) and \(A'\), \(B\) and \(B'\), the triangles \(MAB\) and \(N'B'A'\) are similar. Hence for two systems of points related by a circular transformation in space, as in the plane, any two of the segments \(N'A'\), \(N'B'\), \(N'C'\), \(\ldots\) make an angle of the same size as the corresponding segments among \(MA\), \(MB\), \(MC\), \(\ldots\), and the former segments are inversely proportional to the latter.

\SecKey{11-s34}§ 34. To construct for a system of points \(A\), \(B\), \(C\), \(\ldots\) in space \(r\) a system in \(r'\) related to it by a circular transformation, suppose the central points \(M\) and \(N'\) of the two spaces \NFolio{MB2}{292}are also given. Draw straight lines \(a'\), \(b'\), \(c'\), \(\ldots\) through \(N'\) in such directions that the system \(a'\), \(b'\), \(c'\), \(\ldots\) is equal to the one formed by the directions \(MA\), \(MB\), \(MC\), \(\ldots\). That is, one system can be brought to coincide with the other either directly or after reversing its directions. Then choose \(A'\) at will on \(a'\), and find \(B'\) on \(b'\), \(C'\) on \(c'\), etc., so that
\[N'B':N'A'=MA:MB,\quad N'C':N'A'=MA:MC,\]
and so on, with the signs fixed by the directions taken into account as well.

We can show as follows that the system \(A'\), \(B'\), \(C'\), \(\ldots\) found in this way really is related by a circular transformation to the given system \(A\), \(B\), \(C\), \(\ldots\). By construction the triangles \(N'B'A'\), \(N'C'B'\), \(N'D'C'\), \(N'A'D'\) are similar, respectively, to the triangles \(MAB\), \(MBC\), \(MCD\), \(MDA\). From this, as in \Go{en-11-s10}{§ 10}, \emph{d}, it follows that the cross-ratios \((ABCD)\) and \((A'B'C'D')\) are equal, that is, that any two cross-ratios formed from corresponding points are equal. Thus if the points \(A\), \(B\), \(C\), \(D\) lie on a circle in this order, so that
\[(ABDC)+(ADBC)=1\]
(\Go{en-11-s26}{§ 26}, \emph{a}), the same equation also holds for \(A'\), \(B'\), \(C'\), \(D'\). Hence we conclude (\Go{en-11-s26}{§ 26}, \emph{d}) that these four points also lie on a circle in the stated order, as the circular transformation requires.

\SecKey{11-s35}§ 35. \Sp{Additions}. \emph{a}) As we see, this simultaneously proves the existence of the circular transformation in space (\Go{en-11-s32}{§ 32}) and the proposition analogous to those in \Go{en-11-s26}{§ 26}, \emph{c} and \Go{en-11-s27}{§ 27}, \emph{that the circular transformation in space can be defined by the equality of corresponding cross-ratios.}

Further, for two systems each of four points that do not lie in a plane, a spherical surface can be drawn through the four points in each system. From the equality of corresponding double angles in the two systems we can infer their relation by a circular transformation (\Go{en-11-s27}{§ 27}) and hence the equality of their cross-ratios. \emph{Thus the definition of the circular transformation by equality of corresponding double angles, proved earlier for plane and spherical figures, must also hold for figures in space.}

\NFolio{MB2}{293}\emph{b}) In the construction carried out in \Go{en-11-s34}{§ 34}, the following data for the system in \(r'\) are left to our choice. 1) The position of \(A'\). 2) The plane through \(N'A'\) that is to contain \(B'\). 3) The side of the line \(N'A'\) in this plane on which \(B'\) is to lie. 4) The side of this plane itself on which \(C'\) is to lie. Once we have chosen these four data, however, the system in \(r'\) is fully determined. For the first three data and the angle \(AMB\), to which the angle \(A'N'B'\) is equal, determine the direction \(N'B'\). Given this direction, the position of \(B'\) is determined by the proportion
\[MB:MA=N'A':N'B'.\]
The fourth datum and the angles \(AMC\) and \(BMC\) then give the direction of \(N'C'\), since the solid angle formed by \(N'A'\), \(N'B'\), \(N'C'\) must be equal to that formed by \(MA\), \(MB\), \(MC\). The length of \(N'C'\) follows from a proportion like the previous one. Then, just as for \(C'\), each of the remaining points, say \(D'\), can be found uniquely. For according as \(C\) and \(D\) lie on the same or opposite sides of the plane \(MAB\), \(C'\) and \(D'\) must also lie on the same or opposite sides of the plane \(N'A'B'\). So the side of the latter plane on which \(D'\) lies is determined.

\emph{c}) Suppose we are given in \(r'\) the central point \(N'\) and the data 1) and 2), that is, the point \(A'\) and the plane \(N'A'B'\), and the choices 3) and 4) are left open. Then we can construct \emph{four} different systems in \(r'\), each related by a circular transformation to the given system in \(r\). For in the plane \(N'A'B'\) we can put the point \(B'\) to either the right or the left of the straight line \(N'A'\), and we can put the point \(C'\) either in front of or behind that plane.

\SecKey{11-s36}§ 36. It is easy to say how the construction in \Go{en-11-s34}{§ 34} of a system related by a circular transformation to a given system must be modified if the central points of the two systems are no longer among the data. This comes to the same thing as saying that the points \(M'\) and \(N\) corresponding to the given points \(M\) and \(N'\) lie at finite distances and so must now also be given, since even before, when they lay at infinity, they were to be taken as two given points.

To solve this more general problem, first construct a system of circles \(M'A'N'\), \(M'B'N'\), \(M'C'N'\), etc., any two of which intersect at \(M'\) and \(N'\) at the same angles as \NFolio{MB2}{294}the corresponding two of the circles \(MAN\), \(MBN\), \(MCN\), etc., at \(M\) and \(N\). To do so, draw the straight tangents \(a\), \(b\), \(c\), \(\ldots\) to the latter circles at \(M\). Set the positive direction of each tangent to agree with the direction at \(M\) of the element of the circle it touches, in accordance with the sense of the circle expressed by the sequence of three letters (\(MAN\), etc.). Then, as in \Go{en-11-s34}{§ 34}, construct a system of directions \(a'\), \(b'\), \(c'\), \(\ldots\) through the point \(M'\) equal to the system of directions \(a\), \(b\), \(c\), \(\ldots\) passing through \(M\). The circles through \(M'\) and \(N'\) tangent at \(M'\) to \(a'\), \(b'\), \(c'\), \(\ldots\) are now fully determined. This will be the required system if we also take the senses of the circles to agree with the directions of their tangents \(a'\), \(b'\), \(c'\), \(\ldots\) at \(M'\).

Since the senses of these latter circles can also be expressed by the sequences \(M'A'N'\), \(M'B'N'\), etc., the sense of each also determines on which side of the common chord \(M'N'\) the point \(A'\) in the first, the point \(B'\) in the second, and so on, must lie.

The point \(A'\) can be taken anywhere on its assigned side of the chord \(M'N'\) in the first circle. If we then set the ratio
\[\frac{M'A'}{A'N'}:\frac{MA}{AN}=\alpha,\]
the equality of cross-ratios of corresponding points, which holds in space too, gives
\[\frac{M'B'}{B'N'}=\alpha\cdot \frac{MB}{BN},\quad \frac{M'C'}{C'N'}=\alpha\cdot \frac{MC}{CN},\]
and so on.

With this we can find the points \(B'\), \(C'\), \(\ldots\) uniquely, since we also know on which sides of \(M'N'\) they must lie in their circles \(M'B'N'\), etc. Thus the proposed problem is solved.

\SecKey{11-s37}§ 37. Let us also list, as in \Go{en-11-s35}{§ 35}, \emph{b}, the data that can be chosen at will in the construction we have just made. If we assume nothing given about the system in \(r'\), the data we may choose are the following.

I) The points \(M'\), \(N'\) and \(A'\), which also give the circle \(M'A'N'\), the straight line \(a'\) tangent to it at \(M'\), and through this last \NFolio{MB2}{295}sequence of three points, the positive direction of \(a'\).

II) The plane through \(a'\) that is to contain \(b'\), or the plane \(a'b'\). Since \(a'\) and \(b'\) touch the circles \(M'A'N'\) and \(M'B'N'\) at \(M'\), this plane touches the spherical surface \(M'A'N'B'\), which we call \(s'\), at \(M'\). The center of \(s'\) is the intersection of the axis of the circle \(M'A'N'\) with the perpendicular to the plane \(a'b'\) at \(M'\), since both lines are axes of \(s'\). Accordingly, the circle \(M'A'N'\) and the plane \(a'b'\) also give \(s'\), so we can take the spherical surface \(s'\) as the second datum in place of the plane \(a'b'\).

III) The side of \(a'\) in the plane \(a'b'\) on which the positive part of the direction \(b'\) is to lie. Or, since the circular arc from \(M'\) through \(B'\) to \(N'\) (cf. \Go{en-fig-MB2_295.9}{Fig. 9}) and the positive part of its tangent \(b'\) lie on the same side of the plane \(M'A'N'a'\), we can specify which of the two parts of the spherical surface \(s'\) divided by the circle \(M'A'N'\) is to contain the point \(B'\).

IV) The side of the plane \(a'b'\) on which the positive part of the direction \(c'\) is to lie. That is, we specify whether this part is to enter the sphere \(s'\), touched by \(a'b'\) at \(M'\), as it leaves \(M'\). Or, since the arc from \(M'\) through \(C'\) to \(N'\) lies inside \(s'\) if and only if that part does enter, we can specify whether \(C'\) is to lie inside or outside the spherical surface \(s'\).

\Figs{\OneFig{MB2_295.9}{9}}
\SecKey{11-s38}§ 38. \Sp{Additions and Consequences}. \emph{a}) Given what we have already said in \Go{en-11-s34}{§ 34} and \Go{en-11-s35}{§ 35}, \emph{b} about constructing a system of directions equal to a given system of directions intersecting at a point, it is immediately clear that we can choose at will the data listed in I) to IV). The relations between the two figures under a circular transformation therefore do not let us find any of these data from some of the others. So if we are to construct a system related by a circular transformation to a given system in space, and for any three points \(M\), \(N\), \(A\) of the first we are \NFolio{MB2}{296}given the corresponding points \(M'\), \(N'\), \(A'\) of the second, these still do not suffice to find the corresponding points in the second for all the other points of the first. On the other hand, if we tried to choose freely the points of the second system corresponding to any four points of the first, that would be too many data, since the four points determine cross-ratios and double angles that have to equal the corresponding ones in the first system. But we can find every point \(B'\), \(C'\), \(\ldots\) after \(M'\), \(N'\), \(A'\) in the second system uniquely if, in addition to those three points, we are given a spherical surface \(s'\) through them corresponding to a particular spherical surface \(s\) through \(M\), \(N\), \(A\), say the one also containing \(B\), and if we are also given the two data III) and IV), which concern position alone.

\emph{b}) Given only the three points \(M'\), \(N'\), \(A'\) and the spherical surface \(s'\), with neither of those last two data given, we can construct four different systems, as in \Go{en-11-s35}{§ 35}, \emph{c}. For denote the spherical surface \(MANB\) corresponding to \(s'\) by \(s\), and the two parts into which the surface \(s\) (\(s'\)) is divided by the circle \(MNA\) (\(M'N'A'\)) by \(\alpha\) and \(\beta\) (\(\alpha'\) and \(\beta'\)). Denote the regions enclosed by \(s\) and \(s'\) by \(\gamma\) and \(\gamma'\), and the regions outside \(s\) and \(s'\) by \(\delta\) and \(\delta'\). Then we can make the points in \(\alpha\) and \(\beta\) correspond either to the points in \(\alpha'\) and \(\beta'\) or to those in \(\beta'\) and \(\alpha'\), and in either case make the points in \(\gamma\) and \(\delta\) correspond either to the points in \(\gamma'\) and \(\delta'\) or to those in \(\delta'\) and \(\gamma'\).

\emph{c}) Thus for a given system of points in space we can always construct three other systems related to it by a circular transformation. First, three particular points \(M\), \(N\), \(A\) of the given system are identical with their corresponding points in each of the other three systems, and so every other point of the circle \(MNA\), which we call \(k\), coincides with its three corresponding points as well. Second, a particular spherical surface \(s\) through \(M\), \(N\), \(A\) corresponds to itself in each of the other three systems. For to the surfaces and regions previously denoted by \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) we can assign corresponding parts of the system to be constructed in any of these orders,
\[\beta,\alpha,\gamma,\delta,\text{ or }\beta,\alpha,\delta,\gamma,\text{ or }\alpha,\beta,\delta,\gamma.\]

A closer examination of these three cases, which presented no difficulty and for which I took the discussion in \Go{en-11-s31}{§ 31} as my starting point, led me to the following results.

\NFolio{MB2}{297}The correspondence of points in each of the three cases is an involution. Hence the two systems always have a common central point (cf. \Go{en-11-s31}{§ 31}, 5). If we call it \(O\) and denote any point of the circle \(k\) by \(E\), then for any two corresponding points \(X\) and \(X'\) we have in each of the three cases
\[OX\cdot OX'=OE^{2}.\]

In the first case, \(O\) is the vertex of the cone tangent to the sphere \(s\) along the circle \(k\). The points \(X\) and \(X'\) lie on a straight line with \(O\) and on the same side of \(O\).

In the second case, \(O\) is the center of the circle \(k\), and the angle \(XOX'\) is bisected at right angles by the plane of this circle.

In the third case, \(O\) is the center of the sphere \(s\). As in the first case, \(X\) and \(X'\) lie on a straight line with \(O\) and on the same side of \(O\).

\emph{d}) Two systems \(A\), \(B\), \(C\), \(\ldots\) and \(A'\), \(B'\), \(C'\), \(\ldots\) related by a circular transformation in space can always be placed so that, first, their central points coincide at a point \(O\), and so the products \(OA\cdot OA'\), \(OB\cdot OB'\), \(OC\cdot OC'\), etc., all have the same value, which we set equal to \(c^{2}\). Second, for two pairs of corresponding points, \(A\) and \(A'\), \(B\) and \(B'\), the two points in each pair lie on a straight line with \(O\) and on the same side of \(O\). Then either the two points of each of the remaining pairs \(C\) and \(C'\), \(D\) and \(D'\), etc., have the same position with respect to \(O\) as the points of the first two pairs, or the angles \(COC'\), \(DOD'\), etc., are all bisected at right angles by the plane \(OAA'BB'\).

In the first of these two cases, a point corresponds to itself if and only if it lies on the spherical surface drawn with center \(O\) and radius \(c\). Apart from this spherical surface, a spherical surface corresponds to itself if and only if it cuts this one at right angles. In the latter case, the points of the circle drawn in the plane \(OAB\) with center \(O\) and radius \(c\), as well as the spherical surfaces through that circle, are what correspond to themselves.

\ShortRule
\NFolio{MB2}{298}\Head{\HeadMark{11-h1114}{On Problems Arising from the Circular Transformation}On Problems Arising from the Circular Transformation}
\SecKey{11-s39}§ 39. The chief advantage of the theory of relationships between figures is surely this. Suppose we want to prove that two systems of points stand in a certain relationship. We need not show separately the equality of each quantity in one system to the corresponding quantity in the other that the relationship requires to be equal. We can always infer the equality of every remaining pair of corresponding quantities from a much smaller number \(\nu\) of such equalities. Thus for any such relationship, in a system of \(n\) points we can find all the remaining quantities of the kind specified by that relationship from any \(\nu\) independent quantities of the same kind. We do so by constructing a second system of \(n\) points in which the \(\nu\) quantities corresponding to the \(\nu\) given ones equal those given. Here \(\nu\) is a number that depends on the number \(n\), the kind of relationship, and whether the system lies on a straight line, in a plane, or in space.

Every relationship therefore gives rise to a class of geometrical problems of its own. In the second section of my ``barycentrischen Calculs'' I listed separately the classes of problems arising from the five kinds of relationships treated there. The circular transformation, too, leads to a class of problems of its own. For plane figures this follows at once from the proposition (\Go{en-11-s19}{§ 19}) that to construct for a system of \(n\) points \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) in a plane a system \(A'\), \(B'\), \(C'\), \(D'\), \(E'\), \(\ldots\) related to it by a circular transformation, we can choose the three points \(A'\), \(B'\), \(C'\) at will, and it is enough to give two double angles for each of the remaining \(n-3\) points \(D'\), \(E'\), \(\ldots\),
\[\begin{aligned}&\text{for }D'\text{ the double angles }ABCD\text{ and }ACBD,\\&\text{for }E'\text{ the double angles }ABCE\text{ and }ACBE,\end{aligned}\]
and so on. But once we have constructed the system related by a circular transformation from these \(2n-6\) double angles, we have also found all the remaining double angles and all the cross-ratios of the original system, since these quantities have the same values in the two \NFolio{MB2}{299}systems. So if we include double angles and cross-ratios under the common name \Sp{quaternions}, as quantities each determined by four points, all the other quaternions of the system must be expressible as functions of those \(2n-6\) double angles. Hence by expressing \(2n-5\) quaternions of the system as functions of those \(2n-6\) double angles and eliminating the double angles from these \(2n-5\) equations, we get at least one equation among the \(2n-5\) quaternions, and just one if any \(2n-6\) of them are independent of one another.

\emph{Thus in a system of \(n\) points in a plane, if any \(2n-6\) independent quaternions formed by those points are given, we can find all the remaining quaternions.}

\SecKey{11-s40}§ 40. Here is another proof of this proposition, which will also lead us to the simplest possible solution of the problems that arise from it.

For the system of \(n\) points \(A\), \(B\), \(\ldots\), \(L\), \(M\), imagine a system \(A'\), \(B'\), \(\ldots\), \(L'\), \(M'\) related to it by a circular transformation, and suppose one of the \(n\) points of the latter, say \(M'\), lies at infinity. Every quaternion of the first system that contains the point \(M\) will then correspond in the latter to an equal ternion, that is, a quantity determined by just three points. For example, the double angle
\[MCBA=CMAB=BAMC=ABCM\]
becomes equal to the simple angle \(A'B'C'\), and the cross-ratio
\[(MCBA)=(CMAB)=(BAMC)=(ABCM)\]
to the simple ratio \(A'B':B'C'\). Likewise, conversely, every ternion of either of these forms in the second system equals a quaternion in the first containing the point \(M\). Thus to find all the remaining quaternions of a plane system of \(n\) points \(A\), \(B\), \(\ldots\), \(L\), \(M\) from \(x\) of its quaternions, we need only find all the remaining ternions of a plane system of \(n-1\) points \(A'\), \(B'\), \(\ldots\), \(L'\) from \(x\) of its quantities, some of which are ternions and others quaternions, and hence functions of ternions.

But as we know, in a plane system of \(n-1\) points, from \(2(n-1)-4\) independent ratios of the distances between the points, or from as many quantities depending on such ratios, \NFolio{MB2}{300}we can find every other quantity of the same kind. Thus we need \(2n-6\) quantities, which in their simplest form are ternions of the kind described above. This is the proposition behind the class of problems arising from similarity of plane figures (Baryc. Calc. \GoV{I}{en-1.2-s143}{§ 143}). Hence
\[x=2n-6,\]
so in a plane system of \(n\) points every \((2n-5)\)th quaternion also depends on \(2n-6\) independent quaternions of the system. The equation expressing this dependence is the same as the one that holds between the corresponding quantities of the system of \(n-1\) points at finite distances related by a circular transformation, and can be found by the familiar rules of polygonometry.

This reduction of the problems based on the circular transformation to problems arising from similarity of figures is also clear from the fact that all systems \(A'\), \(B'\), \(\ldots\), \(M'\) related by circular transformations to the system \(A\), \(B\), \(\ldots\), \(M\), and therefore to each other, become similar if we require the point \(M'\) in each to lie at infinity (\Go{en-11-s5}{§ 5}).

\SecKey{11-s41}§ 41. Accordingly, to find any \((2n-5)\)th quaternion from any \(2n-6\) independent quaternions of a system of \(n\) points \(A\), \(\ldots\), \(L\), \(M\) in a plane, or, what comes to the same thing, to find the relation between the \(2n-5\) quaternions, we can transfer the solution in \Go{en-11-s40}{§ 40}, which applied in the first instance to the system \(A'\), \(\ldots\), \(L'\), to the system \(A\), \(\ldots\), \(L\), \(M\) itself. Working with the latter as though it were the former, we get the following rules.

1) In each of the \(2n-5\) quaternions containing \(M\), unless that point is already fourth, put it in fourth place by rearranging the four points without changing the value of the quaternion (cf. \Go{en-11-s40}{§ 40}). Then omit \(M\) and thus turn the quaternion into a ternion, namely the double angle \(ABCM\) into the simple angle \(ABC\), and the cross-ratio \((ABCM)\) into the simple ratio \(AB:BC\).

2) Express any quaternion in which \(M\) does not occur in terms of two ternions, as for example \(ABCD\) by \(ABC+CDA\) and \((ABCD)\) by \((AB:BC)(CD:DA)\).

3) Find the relation that holds for the system of \(n-1\) points \(A\), \(B\), \(\ldots\), \(L\) between the \(2n-5\) quaternions, some turned \NFolio{MB2}{301}into ternions and others expressed in terms of them. \emph{The same relation then holds between the \(2n-5\) quaternions formed from the \(n\) points \(A\), \(B\), \(\ldots\), \(L\), \(M\).}

\SecKey{11-s42}§ 42. The smallest value \(n\) can have here is 4, which gives
\[2n-5=3.\]
For a system of 4 points we can therefore find any third quaternion from any two independent ones. Indeed, the relations between
\[ABCD,\quad BCAD,\quad CABD,\quad (ABCD),\quad (BCAD),\quad (CABD),\]
to which all the other quaternions of \(A\), \(\ldots\), \(D\) can be reduced, are the same as the relations among the angles and ratios that result from omitting \(D\), namely
\[ABC,\quad BCA,\quad CAB,\quad AB:BC,\quad BC:CA,\quad CA:AB.\]
And we know from trigonometry that there is a relation between any three of these six quantities of the triangle \(ABC\) (cf. \Go{en-11-s16}{§ 16}).

For \(n=5\) we get
\[2n-5=5,\]
so for a pentagon \(A\), \(B\), \(C\), \(D\), \(E\) we can give at least one relation between any five of its quaternions.

Suppose, for example, that we want the relation between the five double angles
\[\begin{gathered}BCDE=\alpha,\quad CDEA=\beta,\quad DEAB=\gamma,\\ EABC=\delta,\quad ABCD=\varepsilon\end{gathered}.\]
Leaving out the point \(E\) gives
\[\begin{gathered}\alpha=BCD,\quad \beta=DCAE=DCA,\quad \gamma=ABDE=ABD,\\ \delta=CBAE=CBA,\quad \varepsilon=ABC+CDA=-\delta+CDA,\end{gathered}\]
so our problem reduces to finding the relation between the five angles \(BCD\), \(DCA\), \(ABD\), \(CBA\), \(CDA\) of the quadrilateral \(ABCD\).

The simplest way to derive this relation would seem to be as follows. We have
\[\begin{aligned}BA:AC&=\sin BCA:\sin ABC,\\ CA:AD&=\sin CDA:\sin ACD,\\ DA:AB&=\sin DBA:\sin ADB,\end{aligned}\]
where, if all the angles are properly reckoned in the same sense, the values of all the ratios are positive. Combining these proportions thus gives
\[\sin BCA\sin CDA\sin DBA=\sin ABC\cdot \sin ACD\cdot \sin ADB.\tag{\emph{a}}\]
\NFolio{MB2}{302}But we have (\Go{en-11-s8}{§ 8}, 3)
\[\begin{gathered}BCA=BCD+DCA=\alpha+\beta,\quad CDA=\delta+\varepsilon,\\ DBA=-\gamma,\quad ABC=-\delta,\quad ACD=-\beta;\end{gathered}\]
and also (\Go{en-11-s8}{§ 8}, 4)
\[BAD=ABC+BCD+CDA=\varepsilon+\alpha,\]
so (\Go{en-11-s8}{§ 8}, 2)
\[ADB=180^{\circ}-DBA-BAD=180^{\circ}+\gamma-\varepsilon-\alpha.\]
Indeed, all the other angles made by the sides and diagonals of the quadrilateral \(ABCD\) can also be expressed as sums of \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\).

Substituting these values of \(BCA\), etc., into (\emph{a}) gives the required relation
\[\sin(\alpha+\beta)\sin(\delta+\varepsilon)\sin\gamma+\sin\delta\sin\beta\sin(\varepsilon+\alpha-\gamma)=0,\]
an equation that, as we might expect, takes a symmetric form when we use the identity
\[\begin{gathered}4\sin x\sin y\sin z\\ =\sin(y+z-x)+\sin(z+x-y)+\sin(x+y-z)-\sin(x+y+z).\end{gathered}\]
We find
\[\begin{gathered}\sin(\alpha+\beta+\gamma-\delta-\varepsilon)+\sin(\beta+\gamma+\delta-\varepsilon-\alpha)\\ +\sin(\gamma+\delta+\varepsilon-\alpha-\beta)+\sin(\delta+\varepsilon+\alpha-\beta-\gamma)+\sin(\varepsilon+\alpha+\beta-\gamma-\delta)\\ =\sin(\alpha+\beta+\gamma+\delta+\varepsilon).\end{gathered}\tag{\emph{A}}\]

Let us also try to solve the analogous problem and find the relation among the five cross-ratios
\[(BCDE),\quad (CDEA),\quad (DEAB),\quad (EABC),\quad (ABCD).\]

Removing \(E\) as before reduces the first four cross-ratios to
\[BC:CD,\quad DC:CA,\quad AB:BD,\quad CB:BA.\]
Thus the required relation is identical with the one that holds between those four simple ratios and the cross-ratio
\[(AB\cdot CD):(BC\cdot DA)\]
in a quadrilateral \(ABCD\).

But it is clear at once that if this last relation had been derived, we could use it to find the sixth of the six segments joining the four points \(A\), \(B\), \(C\), \(D\) from any five of them. Thus the relation must follow \NFolio{MB2}{303}directly from the equation that holds among the six sides of a complete quadrangle \(ABCD\). If we set
\[\begin{aligned}BC&=\sqrt{f},&\quad CA&=\sqrt{g},&\quad AB&=\sqrt{h},\\ AD&=\sqrt{f'},&\quad BD&=\sqrt{g'},&\quad CD&=\sqrt{h'}\end{aligned},\]
this equation is
\[\begin{gathered}fgh-(g+h-f)ff'-(h+f-g)gg'-(f+g-h)hh'\\ -f(h'-f')(f'-g')-g(f'-g')(g'-h')-h(g'-h')(h'-f')=0\FnM{en14}\end{gathered}\]\FnT{en14}{For if \(l\), \(m\), \(n\) denote the cosines of the angles \(BDC\), \(CDA\), \(ADB\), then
\[g'+h'-f=2l\sqrt{g'h'},\quad h'+f'-g=2m\sqrt{h'f'},\quad f'+g'-h=2n\sqrt{f'g'}\]
and
\[1-l^{2}-m^{2}-n^{2}+2lmn=0.\]
Eliminating \(l\), \(m\), \(n\) from these four equations gives the above equation, which was probably first derived by \emph{Carnot} in his \emph{Géométrie de position}\Qm{21}.}\Qt{21}{``Geometry of Position''}.

Now set the five ratios \(BC:CD\), etc., between which the relation is sought, respectively equal to
\[\frac{1}{\sqrt{a}},\quad \frac{1}{\sqrt{b}},\quad \frac{1}{\sqrt{c}},\quad \frac{1}{\sqrt{d}},\quad \frac{1}{\sqrt{e}}.\]
This gives
\[\frac{h'}{f}=a,\quad \frac{g}{h'}=b,\quad \frac{g'}{h}=c,\quad \frac{h}{f}=d,\quad \frac{ff'}{hh'}=e,\]
and with it
\[g=abf,\quad h=df,\quad f'=adef,\quad g'=cdf,\quad h'=af.\]
Finally, substituting these values for \(g\), \(h\), \(f'\), \(g'\), \(h'\) in the equation above and dividing it by \(adf^{3}\) gives the required relation between \(a\), \(b\), \(c\), \(d\), \(e\), that is, between \(1:(BCDE)^{2}\), \(1:(CDEA)^{2}\), and so on. It is
\[\EqKey{en-eq-1134-B}\begin{gathered}1-a-b-c-d-e+ab+bc+cd+de+ea\\ +(1-a)eab+(1-b)abc+(1-c)bcd+(1-d)cde+(1-e)dea\\ +abcde=0.\end{gathered}\tag{\emph{B}}\]

\Sp{Addition}. Notice that this last formula also expresses the condition that holds in general among the distances between five points for the fifth point to lie in the same plane when four of them do.

\NFolio{MB2}{304}Indeed, if \(A\), \(B\), \(C\), \(D\) lie in one plane and \(E\) outside it, find a point \(E_1\) in the plane such that
\[(BCDE_1)=(BCDE)=1:\sqrt{a}\]
and
\[(CDE_1A)=(CDEA)=1:\sqrt{b},\]
and hence
\[\EqKey{en-eq-1136-1}DE_1:E_1B=DE:EB\tag{1}\]
and
\[\EqKey{en-eq-1136-2}DE_1:E_1A=DE:EA.\tag{2}\]

This is always possible, in fact in two ways. For by \Go{en-eq-1136-1}{(1)} and \Go{en-eq-1136-2}{(2)}, \(E_1\) lies on the circle determined by the double proportion
\[AX:BX:DX=AE:BE:DE,\]
which passes through \(E\) and is bisected at right angles by the plane \(ABD\) (\Go{en-11-s22}{§ 22}, \emph{d}). And since \(E_1\) is also to lie in that plane, \(E_1\) is one of the two endpoints of the diameter along which the plane bisects the circle.

Now suppose the letters \(a\), \(b\), \(c\), \(d\), \(e\) have the meanings assigned to them above by the distances between the points \(A\), \(B\), \(C\), \(D\), \(E\), and denote the numbers depending in the same way on the points \(A\), \(B\), \(C\), \(D\), \(E_1\) by \(a_1\), \(b_1\), \(c_1\), \(d_1\), \(e_1\). Then by \Go{en-eq-1136-1}{(1)} and \Go{en-eq-1136-2}{(2)},
\[\EqKey{en-eq-1138-3}a_1=a,\quad b_1=b,\quad c_1=c,\tag{3}\]
and furthermore
\[e_1=e.\]

Since \(A\), \(B\), \(C\), \(D\), \(E_1\) lie in one plane, the equation (\emph{B}) found above for \(a\), \(b\), \(c\), \(d\), \(e\) now holds for \(a_1\), \(b_1\), \(c_1\), \(d_1\), \(e_1\). If that relation is still to hold for \(a\), \(b\), \(c\), \(d\), \(e\) themselves, then by \Go{en-eq-1138-3}{(3)} we must also have
\[d_1=d,\]
hence
\[(E_1ABC)=(EABC),\]
and therefore
\[EC:E_1C=EA:E_1A.\]
Combining this with proportions \Go{en-eq-1136-1}{(1)} and \Go{en-eq-1136-2}{(2)}, which we may also write as
\[EB:E_1B=ED:E_1D=EA:E_1A,\]
we see that the point \(C\) must lie on a particular spherical surface through \(B\), \(D\), \(A\) with its center on \(EE_1\). \NFolio{MB2}{305}Thus if \(A\), \(B\), \(C\), \(D\) lie in one plane but \(E\) lies outside it, equation (\emph{B}) still holds only in the special case where those four points lie on a circle, the intersection of the spherical surface with the plane.

\SecKey{11-s43}§ 43. We still have to give special consideration to the case where the \(n\) points \(A\), \(\ldots\), \(M\) of the system lie on a circle. This condition is fully expressed by requiring that each of the \(n-3\) double angles that the remaining points form with three particular points among the \(n\) is either 0 or \(180^{\circ}\). Thus of the \(2n-6\) independent quaternions required in general, \(n-3\) are already to be regarded as known from the condition that the points lie on a circle. So only \(n-3\) quaternions need be given, and these must be cross-ratios, just as the quaternion sought can only be a cross-ratio. \emph{Thus in a system of \(n\) points of a circle, all the other cross-ratios can be found from \(n-3\) independent cross-ratios.}

The same follows, much as in \Go{en-11-s40}{§ 40}, from the fact that every figure \(A'\), \(\ldots\), \(L'\), \(M'\) related by a circular transformation to the circular figure \(A\), \(\ldots\), \(L\), \(M\) and having \(M'\) at infinity lies on a straight line. All these figures, each consisting of \(n-1\) points \(A'\), \(\ldots\), \(L'\) on a straight line, are similar, and to construct a figure similar to one of them we have to be given \((n-1)-2\) independent ratios of the distances between the \(n-1\) points of that figure.

We can also infer the number \(n-3\) from the fact that, by the nature of the circular transformation, any relation between cross-ratios formed from arbitrary points of a circle must still hold when we take the points on a straight line, and that from \(n-3\) independent cross-ratios of \(n\) points on a straight line we can find all the others (Baryc. Calcul, \GoV{I}{en-1.2-s187}{§ 187}).

Thus for \(n\) points of a circle the formula expressing the relation between \(n-3\) given cross-ratios and one to be found is the same as for \(n\) points of a straight line. But in the latter case, if the formula is to hold generally, we have to take into account \NFolio{MB2}{306}both the absolute value and the sign of each cross-ratio. The same has to be done for a system of points on a circle, so we still have to find how to tell the sign of a cross-ratio whose four points lie on a circle.

If \(A\), \(B\), \(C\), \(\ldots\) are points on a straight line, the ratio \(AB:BC\) is positive or negative according as \(B\) lies between \(A\) and \(C\) or outside them. Hence the cross-ratio \((ABCD)\), made up of the two ratios \(AB:BC\) and \(CD:DA\), is negative if and only if of the two points \(B\) and \(D\) one lies between \(A\) and \(C\) and the other outside them. This is when one of the two angles \(ABC\) and \(ADC\) is \(180^{\circ}\) and the other is 0, hence when the double angle \(ABCD\) is \(180^{\circ}\). The cross-ratio will instead be positive when the double angle denoted by the same letters is 0. So since corresponding double angles are equal in figures related by a circular transformation, the same rule gives the sign to be taken for the cross-ratio \((ABCD)\) when \(A\), \(B\), \(C\), \(D\) lie on a circle. It is therefore negative or positive (\Go{en-11-s14}{§ 14}, \emph{a}) according as the chords \(AC\) and \(BD\) intersect inside or outside the circle, or, to put it another way, as the arcs \(AC\) and \(BD\), neither taken greater than a semicircle, interlock or do not interlock.

\SecKey{11-s44}§ 44. To illustrate what precedes, it will be enough to choose the simplest of the problems at issue and show how, for four points \(A\), \(B\), \(C\), \(D\) on a circle, so that
\[n-3=1,\]
we can find either of the two cross-ratios
\[(ABCD)=a\text{ and }(ACBD)=b\]
from the other.

Suppose \(A\), \(B\), \(C\), \(D\) lie on a straight line and \(D\) is at infinity on it. Then
\[a=(AB:BC)(CD:DA)=-AB:BC=BA:BC,\]
since
\[CD:DA=-1,\]
and likewise
\[b=-AC:CB=AC:BC.\]
\NFolio{MB2}{307}Hence
\[a+b=1,\]
since
\[BA+AC=BC.\]

Accordingly, when the four points lie on a straight line at finite distances, and also when they lie on a circle,
\[(ABCD)+(ACBD)=1\]
(cf. \Go{en-11-s26}{§ 26}). With due account of the signs, this equation holds generally for any order of the four points. For example, if \(ABDC\) is the order, neither \(AC\) and \(BD\) nor \(AB\) and \(CD\) interlock, so \(a\) and \(b\) are positive. With the order \(ABCD\), on the other hand, we find \(a\) negative and \(b\) positive.

\Sp{Addition}. In every equation between cross-ratios whose points lie on a circle, and in every equation identical with one of these, for example
\[AD\cdot BC+BD\cdot CA+CD\cdot AB=0,\]
which is symmetric in \(A\), \(B\), \(C\), we can also find the signs of the individual terms by first finding the signs of the individual segments by the following rule. Choose a point \(M\) anywhere on the circle, and take each of the chords \(AD\), \(BC\), etc., to be negative or positive according as, when we move along the circle always in one and the same sense to get from \(A\) to \(D\), from \(B\) to \(C\), and so on, we have to pass through \(M\) or not. The correctness of this rule is immediately clear if in a rectilinear figure related by a circular transformation we take \(M\) to lie at infinity.

\SecKey{11-s45}§ 45. By the theory of the circular transformation of plane figures, any relation between cross-ratios formed from points on a straight line also holds for a system of points on a circle. Similarly, by the propositions developed in \Go{en-11-s32}{§ 32} and following on the circular transformation in space, we must be able to transfer every equation between quaternions of a plane figure unchanged from the plane to a spherical surface, as also follows from the theory of stereographic projection (\Go{en-11-s24}{§§ 24} and \Go{en-11-s25}{25}).

\emph{Thus for a system of \(n\) points on a spherical surface, \(2n-6\) independent quaternions again determine each} \NFolio{MB2}{308}\emph{of the others} (\Go{en-11-s39}{§ 39}), with the proviso that \(ABCD\) now means the angle made by the two circles \(ABC\) and \(ADC\).

\emph{Thus for four points on a spherical surface, that is, for four points \(A\), \(B\), \(C\), \(D\) situated arbitrarily in space,}
\[\text{\emph{the products} }\quad BC\cdot AD,\quad CA\cdot BD,\quad AB\cdot CD\]
\emph{and}
\[\text{\emph{the angles} }\quad BAC^{\wedge}BDC,\quad CBA^{\wedge}CDA,\quad ACB^{\wedge}ADB\]
\emph{satisfy the same relations as the sides and opposite angles of a plane triangle.}

Likewise the two formulas (\emph{A}) and (\emph{B}) derived in \Go{en-11-s42}{§ 42} for a plane pentagon also hold for a system of five points on a spherical surface. Now formula (\emph{B}) can also be taken as the condition the distances between the five points have to satisfy for the fifth to be in the same plane when four of them are. And since a spherical surface can always be drawn through four points, \emph{it follows} from the laws of the circular transformation \emph{that the same formula \Go{en-eq-1134-B}{(B)} also expresses the condition for the five points to lie on a spherical surface}. I will only add that the special case considered there, in which equation (\emph{B}) still holds even though one point does not lie in the plane of the other four, gives no exception here. For then the four points must lie on a circle, and through such four points and any fifth a spherical surface can always be drawn.

\SecKey{11-s46}§ 46. As for the problems arising from the circular transformation of figures in space, and in particular the number of quaternions that must be given for a system of \(n\) points in space to find all the others, this number follows by the same kind of reasoning as for plane figures in \Go{en-11-s39}{§§ 39} and \Go{en-11-s40}{40}.

For to construct a system related by a circular transformation to a system of \(n\) points \(M\), \(N\), \(A\), \(B\), \(C\), \(\ldots\), by \Go{en-11-s36}{§ 36} we first draw straight tangents \(a\), \(b\), \(c\), \(\ldots\) at \(M\) to the \(n-2\) circles \(MAN\), \(MBN\), \(MCN\), \(\ldots\). Then we construct a system of straight lines \(a'\), \(b'\), \(c'\), \(\ldots\) equal to this system of lines, which meet at a point \(M'\) that we choose at will. Here \(a'\) can be drawn at will through \(M'\). The angle
\[a'^{\wedge}b'=a^{\wedge}b\]
determines \(b'\), \NFolio{MB2}{309}and two angles determine each of the \(n-4\) remaining straight lines \(c'\), \(d'\), \(\ldots\), for example
\[a'^{\wedge}c'=a^{\wedge}c\text{ and }b'^{\wedge}c'=b^{\wedge}c\]
for \(c'\). The total number of angles thus taken from the original system is \(1+2(n-4)\), and each of these angles is a quaternion. For example,
\[a^{\wedge}b=MAN^{\wedge}MBN=MANB.\]

Once \(N'\) has been chosen at will, we can draw the \(n-2\) circles \(M'A'N'\), \(M'B'N'\), \(M'C'N'\), etc. On the first circle \(A'\) is an arbitrary point. Each of the remaining points \(B'\), \(C'\), \(\ldots\) is determined on its circle by a cross-ratio, for example \(B'\) by
\[(M'A'N'B')=(MANB).\]
The number of cross-ratios required for this is therefore \(n-3\).

Thus the total number of quaternions needed to construct the system related by a circular transformation is
\[1+2(n-4)+n-3=3n-10.\]
From this, as in \Go{en-11-s39}{§ 39}, we conclude \emph{that in a system of \(n\) points in space all the remaining quaternions can be found from any \(3n-10\) independent quaternions of the system.}

We can reach the same result, as in \Go{en-11-s40}{§ 40}, by reducing the system of \(n\) points to another system of \(n-1\) points. We replace the first by a system related to it by a circular transformation in which one point lies at infinity. Here too, every quaternion containing that point then turns into a ternion, and every problem of this kind into one arising from the relationship of similarity. As we know, for such problems in space, the proposition holds that in a system of \(n-1\) points we can find all the remaining quantities of the same kind from \(3(n-1)-7\), or \(3n-10\), independent quantities, some of which are ternions and others functions of ternions.

It is also immediately clear that the rules in \Go{en-11-s41}{§ 41} for reducing a problem about the circular transformation in the plane to an ordinary problem of polygonometry \NFolio{MB2}{310}apply here too. I will add only that for \(n=4\), when
\[3n-10=2,\]
the problem coincides with the one already posed in \Go{en-11-s42}{§ 42} for the same value of \(n\).

\ShortRule
\SecKey{11-s47}§ 47. In what immediately precedes, to find a relation between quaternions of a figure we took one of its points at infinity and thereby turned every quaternion containing that point into a ternion. For the same reasons, grounded in the nature of the circular transformation, from any equation between ternions, that is, from any proposition relating simple angles and ratios of segments, we can derive a corresponding proposition about quaternions by adding one and the same new point to every ternion. The circular transformation thus becomes a very rich source of new propositions, whose nature will be clear enough from the following examples.

1) From the fact that the sum of the three angles of a triangle is given by
\[ABC+BCA+CAB=180^{\circ},\]
it follows on adding \(D\) that
\[ABCD+BCAD+CABD=180^{\circ}\]
(\Go{en-11-s13}{§ 13}). We can also write this as
\[BCD^{\wedge}BAD+CAD^{\wedge}CBD+ABD^{\wedge}ACD=180^{\circ}.\]
\emph{Thus in a triangle \(ABC\) formed by three circular arcs, if the three circles also intersect at a point \(D\), the sum of the three angles is again equal to two right angles.}

The analogous propositions for quadrilaterals, pentagons, and so on formed from circular arcs in a plane or on a spherical surface follow at once from this.

2) From the fundamental trigonometric formula
\[CA:AB=\sin ABC:\sin BCA\]
it follows (\Go{en-11-s16}{§ 16}) that
\[(CABD)=\sin ABCD:\sin BCAD.\]

\NFolio{MB2}{311}3) If
\[BAC=180^{\circ},\]
then
\[(AB:BC)+(AC:CB)=-1.\]
Hence if
\[BACD=180^{\circ},\]
that is, if the four points \(B\), \(A\), \(C\), \(D\) lie on a circle in the stated order, then since for a point \(D\) at infinity we have
\[AD:DC=AD:DB=-1,\]
we get
\[(ABCD)+(ACBD)=1\]
(cf. \Go{en-11-s44}{§§ 44} and \Go{en-11-s26}{26}).

4) If
\[BAC=90^{\circ},\]
then
\[(AB:BC)^{2}+(AC:CB)^{2}=1.\]
Thus from
\[BACD=90^{\circ}\]
it follows that
\[(ABCD)^{2}+(ACBD)^{2}=1,\]
that is,
\[AB^{2}\cdot CD^{2}+AC^{2}\cdot BD^{2}=AD^{2}\cdot BC^{2}.\]
\emph{Therefore if the sum of two opposite angles of a plane quadrilateral is a right angle, or more generally if for a quadrilateral \(BACD\), whether plane or otherwise, the circles \(BAC\), \(BDC\) it determines, and hence also the circles \(ACD\), \(ABD\), intersect at right angles, then the sum of the products of the squares of opposite sides equals the product of the squares of the diagonals.} This new proposition is entirely analogous to Ptolemy's and follows from the Pythagorean theorem just as Ptolemy's follows from the proposition that in a triangle with an angle of \(180^{\circ}\) the two sides forming it sum to the third side.

5) Any two sides \(AB\), \(AC\) of a triangle are cut in equal ratios by a line \(DE\) parallel to the third side (cf. \Go{en-fig-MB2_311.10}{Fig. 10}). In equations, if
\[\begin{gathered}\text{(\emph{a})}\quad ADB=180^{\circ},\qquad \text{(\emph{b})}\quad AEC=180^{\circ},\\ \text{(\emph{c})}\quad CBD+BDE=180^{\circ},\end{gathered}\]
\NFolio{MB2}{312}then
\[AD:DB=AE:EC.\tag{\emph{d}}\]
Thus on adding the point \(N\) we conclude that if
\[\begin{gathered}\text{[\emph{a}]}\quad ADBN=180^{\circ},\qquad \text{[\emph{b}]}\quad AECN=180^{\circ},\\ \text{[\emph{c}]}\quad CBDN+BDEN=180^{\circ},\end{gathered}\]
then
\[(ADBN)=(AECN).\tag*{[\emph{d}]}\]

\Figs{\OneFig{MB2_311.10}{10}}
But [\emph{c}] is identical with
\[BDN^{\wedge}BCN=180^{\circ}-DEN^{\wedge}DBN=BDN^{\wedge}DEN,\]
and therefore
\[BCN^{\wedge}DEN=0.\tag*{[\emph{c}*]}\]
We could also have concluded this directly from
\[BC^{\wedge}DE=0.\]

Thus (cf. \Go{en-fig-MB2_312.11}{Fig. 11}) take a triangle \(ABC\) formed by three circles \(ABN\), \(ACN\), \(BCN\) that meet at a point \(N\), and draw through \(N\) a fourth circle \(DEN\) that touches one of those circles, \(BCN\), at \(N\), as required by [\emph{c}*], and cuts the other two \(ABN\) and \(ACN\) at \(D\) and \(E\), as required by [\emph{a}] and [\emph{b}]. Then by [\emph{d}] we have
\[(AD:DB)BN=(AE:EC)\cdot CN,\]
or, what comes to the same thing (\Go{en-11-s12}{§ 12}),
\[(ADBNCE)=-1.\]

In just the same way, the proportions
\[BA:AD=CA:AE\text{ and }AD:DE=AB:BC\]
give the equations
\[(BADN)=(CAEN)\text{ and }(DABCNE)=-1.\]

\Figs{\OneFig{MB2_312.11}{11}}
Also, in the figure made of circles as in the rectilinear one, the two triangles \(ABC\) and \(ADE\) are equiangular.

6) If a fourth straight line cuts the three sides \(BC\), \(CA\), \(AB\) of a triangle at \(F\), \(G\), \(H\), then as we know,
\[\frac{BF}{FC}\cdot \frac{CG}{GA}\cdot \frac{AH}{HB}=-1.\]

The three circles \(BCN\), \(CAN\), \(ABN\) are determined by the four points \(A\), \(B\), \(C\), \(N\) and therefore lie, \NFolio{MB2}{313}if not in a plane, on a spherical surface. Thus the same equation holds (\Go{en-11-s15}{§ 15}, Addition) if they cut a fourth circle through \(N\) in that same surface at \(F\), \(G\), \(H\). Take the ratio \(BF:FC\) as positive if \(BFCN\) is the order of the four points on their circle, and negative if the order is \(FBCN\) or \(BCFN\). For if \(F\) lies with \(B\) and \(C\) on a straight line and \(N\) lies at infinity on that line, then under the same conditions the value of the ratio \(BF:FC\) is positive or negative. I need hardly add that the same holds for the ratios \(CG:GA\) and \(AH:HB\).

7) If the straight lines \(AB\) and \(CD\) are parallel and so are \(AC\) and \(BD\), then
\[AB=CD\text{ and }AC=BD,\]
so
\[BA:AC=DC:CA\]
and
\[CA:AB=DB:BA.\]
The following proposition follows (cf. \Go{en-fig-MB2_313.12}{Fig. 12}).

If in a plane or a spherical surface we draw two pairs of circles \(ABN\) and \(CDN\), \(ACN\) and \(BDN\) through a point \(N\) so that the circles of each pair touch at that point, then
\[AB:CD=AN\cdot BN:CN\cdot DN\quad \text{ i.e. }\quad (ABNCDN)=1\]
and
\[AC:BD=AN\cdot CN:BN\cdot DN\quad \text{ i.e. }\quad (ACNBDN)=1.\]

\Figs{\OneFig{MB2_313.12}{12}}
Incidentally, as in the rectilinear parallelogram \(ABDC\), so too in the quadrilateral of the same name formed by the four circles, the sum of any two adjacent angles equals \(180^{\circ}\).

8) If two circles, each passing through just one of the two common points of four circles in a plane or on a spherical surface, are cut by those four circles at \(A\), \(B\), \(C\), \(D\) and at at \(F\), \(G\), \(H\), \(J\), then
\[(ABCD)=(FGHJ),\]
as follows from the familiar proposition about four coplanar straight lines meeting at a point. And since that proposition also holds for a system of four planes meeting in the same straight line, \emph{four spherical surfaces through one and the same circle also cut every other circle that meets it} \NFolio{MB2}{314}\emph{exactly once, always in one and the same cross-ratio.}

9) If the three sides \(BC\), \(CA\), \(AB\) of a triangle are cut by a fourth straight line at \(A'\), \(B'\), \(C'\), the two systems
\[A,B,C,A',B',C'\text{ and }A',B',C',A,B,C\]
are related by a circular transformation. This is easy to show by the equality of any two corresponding double angles or of any two corresponding cross-ratios. Thus the four straight lines \(A'BC\), \(AB'C\), \(ABC'\), \(A'B'C'\) of one system correspond to the four circles \(AB'C'\), \(A'BC'\), \(A'B'C\), \(ABC\) of the other. These must therefore meet at one point, the central point of the other system (which, because the two systems are in involution, is also the central point of the first). This gives the familiar proposition that the four circles drawn around the four triangles formed by four straight lines in a plane meet at one point.

We conclude further that if four circles in a plane or on a spherical surface have a point in common, the four new circles that can be drawn around the triangles formed by arcs of the first four also meet at one point. In other words, \emph{if six points \(A\), \(B\), \(C\), \(A'\), \(B'\), \(C'\) are situated so that the four circles \(A'BC\), \(AB'C\), \(ABC'\), \(A'B'C'\) meet at one point, in which case the six points, if they are not in a plane, must lie on a spherical surface, then the four circles \(AB'C'\), \(A'BC'\), \(A'B'C\), \(ABC\) also meet at one point.}

\selectlanguage{english}\frenchspacing
\UnitStart{12}{No. 12}{12. On Imaginary Circles (1857)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~9 (1857). \emph{Gesammelte Werke}~II (1886), pp.~315--328}
\PaperTitle{\NFolio{MB2}{315}On Imaginary Circles}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, vol. 9, 1857, p. 38--48.]}
\SecKey{12-s1}\NFolio{MB2}{317}§ 1. By an \Sp{imaginary circle} we will mean here the imaginary intersection of a plane with a spherical surface that does not cut it, that is, with a spherical surface whose center is farther from the plane than its radius.

If \(S\) and \(r\) denote the center and radius of a spherical surface \(\sigma\), and \(K\) and \(h\) the center and radius of the circle \(k\) in which \(\sigma\) cuts a plane \(\varepsilon\), then \(KS\) is perpendicular to \(\varepsilon\), and
\[h^{2}=r^{2}-KS^{2}.\]
Now if \(KS\) is greater in absolute value than \(r\), \(h^{2}\) is negative and \(h\) itself is therefore of the form \(h_1\cdot \sqrt{-1}\). So we can replace the preceding geometrical definition of an imaginary circle with the analytic one that it is a circle whose center is real and whose squared radius is negative.

In what follows we will speak only of imaginary circles of this kind. For we could with equal right call imaginary the circles whose center is real and whose radius has the complex form \(c+h\cdot \sqrt{-1}\), those with a real radius and an imaginary center, and those whose radius and center are both imaginary.

Suppose we are given the plane \(\varepsilon\), the center \(K\), and the radius \(h\), equal to \(h_1\cdot \sqrt{-1}\), of an imaginary circle of the only kind to be considered here. In accordance with the geometrical definition of such a circle, erect a perpendicular to \(\varepsilon\) at \(K\) and draw a spherical surface \(\sigma\) of arbitrary radius \(r\) around a center \(S\) that lies on this perpendicular, the axis of the circle, in such a way that
\[KS^{2}=r^{2}-h^{2}=r^{2}+h_1^{2}.\]
\NFolio{MB2}{318}Since the radius \(r\) is arbitrary here, let us take it for simplicity to be infinitely small or simply equal to 0, and thus imagine the sphere concentrated at \(S\). Let us call this point \(S\) the \Sp{vertex} of the circle. An imaginary circle is thus fully determined by its plane \(\varepsilon\) and its vertex \(S\) outside \(\varepsilon\). Its center is the foot \(K\) of the perpendicular from \(S\) to \(\varepsilon\), and its radius is
\[h_1\cdot \sqrt{-1}=KS\cdot \sqrt{-1}.\]
The circle itself is the imaginary intersection of a spherical surface concentrated at \(S\) with \(\varepsilon\).

I will now show how this geometrical meaning of the point \(S\) lets us derive the remarkable properties of imaginary circles as simply as possible\Fn{Most of these properties are collected in \emph{Chasles, Traité de Géométrie supérieure}, chap. XXXIII, for application to the theory of cones with circular bases in the following chapter. The author starts from the analytic definition of imaginary circles and likewise arrives at the point \(S\). It seems, however, that he did not recognize its actual geometrical meaning, for he says only (article 787), ``Ces propriétés permettent de substituer le point \(S\) au cercle imaginaire dans la définition des \emph{points conjugués}, comme dans celle de la \emph{polaire} d'un point.''\Qm{22}}\Qt{22}{``These properties allow the point \(S\) to replace the imaginary circle in the definition of conjugate points, as in that of the polar of a point.''}.

\Sp{Additions}. \emph{a}) It hardly needs saying that an imaginary circle has another point besides \(S\) as vertex, on the perpendicular to \(\varepsilon\) at \(K\), on the other side of \(\varepsilon\) and just as far from \(K\) as \(S\) is. It is also clear that we can regard an imaginary circle as the imaginary intersection of two spherical surfaces concentrated at its two vertices.

\emph{b}) We can also assign a real circle one vertex, or rather two. By the equation
\[KS^{2}=-h^{2}\]
determining their locations, they are two imaginary points on the axis of the circle, whereas before they were real. A real circle can thus also be regarded as the intersection of its plane with a spherical surface concentrated at its (imaginary) vertex.

To make this clearer, imagine two straight lines \(l\) and \(l'\) intersecting at right angles at \(K\). At equal distances \NFolio{MB2}{319}from \(K\) and on opposite sides of it lie the real points \(A\), \(B\) on \(l\) and the imaginary points \(A'\), \(B'\) on \(l'\), such that
\[KB'=-KA'=KB\cdot \sqrt{-1}=-KA\cdot \sqrt{-1}.\]
If we now rotate this system about \(l\) (\(l'\)) as axis, then \(A'\), \(B'\) (\(A\), \(B\)) trace an imaginary (real) circle whose vertices are the real points \(A\), \(B\) (the imaginary points \(A'\), \(B'\)).

\SecKey{12-s2}§ 2. Let \(P\) be a point in the plane \(\varepsilon\) of a circle \(k\), \(K\) its center, and \(h\) its radius. For every straight line through \(P\) in \(\varepsilon\), if \(U\), \(V\) are its intersections with \(k\), the product \(PU\cdot PV\) has a constant value \(PK^{2}-h^{2}\) and is called the \Sp{power} of the point \(P\) with respect to the circle \(k\). Similarly, if a straight line through \(P\) cuts a spherical surface with center \(S\) and radius \(r\) at \(U\) and \(V\), then the product is
\[PU\cdot PV=PS^{2}-r^{2}\]
and is called the \Sp{power} of \(P\) with respect to the spherical surface.

It follows at once that the power of a point \(P\) with respect to a spherical surface \(\sigma\) and the power of the same point \(P\) with respect to the circle \(k\) in which any plane through \(P\) cuts \(\sigma\) are equal. Now if we imagine \(\sigma\) becoming infinitely small, the power of \(P\) reduces to \(PS^{2}\). Thus for any plane through \(P\), the power of \(P\) with respect to the imaginary circle whose vertex is \(S\) equals \(PS^{2}\). That is, \emph{the power of a point in the plane of an imaginary circle with respect to that circle equals the square of the distance from the point to the vertex of the circle.}

As is immediately clear, this proposition also applies to a real circle, for which \(S\) is imaginary. We need only note that the power \(PS^{2}\), \(=PK^{2}-h^{2}\), is always positive for an imaginary circle, whereas for a real circle it is positive or negative according as \(P\) lies outside or inside the circle.

\SecKey{12-s3}§ 3. Two points \(Q\), \(R\) are called \Sp{conjugate} with respect to a circle \(k\) in whose plane they lie if they are in harmonic relation to the two points \(U\), \(V\) where the straight line \(QR\) cuts the circle, that is, if
\[QU:UR=QV:RV,\]
\NFolio{MB2}{320}or equivalently, with \(P\) denoting the midpoint of \(QR\), if
\[QP+PU:QP-PU=PV+QP:PV-QP\text{ (cf. Fig. 1).}\]

\Figs{\OneFig{MB2_320.1}{1}}
It follows that
\[QP:PU=PV:QP\text{ and }PQ^{2}=PR^{2}=PU\cdot PV=PS^{2}\]
(\Go{en-12-s2}{§ 2}), with \(S\) taken as the vertex of \(k\). Thus if \(k\) is imaginary and hence \(S\) is real, then since in absolute value
\[PQ=PR=PS,\]
the angle \(QSR\) is a right angle, being an angle in a semicircle. \emph{Thus any two points conjugate with respect to an imaginary circle are seen at a right angle from the vertex of the circle.}

If \(R'\), \(R''\), \(\ldots\) are other points each conjugate to \(Q\) with respect to \(k\), then \(QSR'\), \(QSR''\), etc., are also right angles. Hence \(R\), \(R'\), \(R''\), \(\ldots\) lie on the straight line in which the plane through \(S\) perpendicular to \(SQ\) cuts the plane of \(k\). Since \(SK\) is perpendicular to the plane of \(k\), this line makes right angles with the straight line \(QK\). \emph{The locus of the point conjugate to a point \(Q\) with respect to an imaginary circle is accordingly a straight line, the so-called \Sp{polar} of \(Q\), which cuts the straight line through \(Q\) and the center of the circle at right angles.}

From this we can conclude that for a real circle too, all the points conjugate to a point with respect to the circle lie on a straight line, the polar of the point, and so on. Conversely, if we assume this proposition proved in the usual way for the real circle, then the proposition above about the right angle for the imaginary circle is easily derived from it. For in the analogous case of a spherical surface \(\sigma\), let us call two points conjugate with respect to the surface if they and the two intersections \(U\), \(V\) of the straight line through them with \(\sigma\) form two harmonic pairs. We then conclude first from the proposition for the real circle that all points conjugate to one and the same point \(Q\) with respect to \(\sigma\) lie in a plane \(\pi\), the polar plane of \(Q\), perpendicular to the straight line joining the center \(S\) of \(\sigma\) to \(Q\). Further, the polar of \(Q\) with respect to the circle \(k\) in which a plane \(\varepsilon\) through \(Q\) cuts \(\sigma\) is the intersection of \(\pi\) and \(\varepsilon\). Now suppose \(\sigma\) is not cut by \(\varepsilon\), and also suppose \(\sigma\) is vanishingly \NFolio{MB2}{321}small. Then \(k\) becomes an imaginary circle and \(S\) its vertex. Meanwhile \(UV\) becomes equal to 0, and the polar plane \(\pi\) of \(Q\) is now the plane through \(S\) itself at right angles to \(QS\). Thus for every point \(R\) of the plane \(\pi\), and hence also for every point \(R\) of the polar of \(Q\) with respect to \(k\), the intersection of \(\pi\) with \(\varepsilon\), the angle \(QSR\) is a right angle.

\SecKey{12-s4}§ 4. Suppose two circles \(k\), \(k'\) in a plane intersect at \(A\), \(B\), so that the straight line \(AB\) is their radical axis. Then any two spherical surfaces \(\sigma\) and \(\sigma'\) drawn through \(k\) and \(k'\) intersect in a third circle \(k''\) through \(A\), \(B\), whose plane can be called the radical plane of the two spherical surfaces. Thus the radical axis of two circles \(k\), \(k'\) in a plane is the same as the straight line in which their plane is cut by the radical plane of any two spherical surfaces drawn through \(k\) and \(k'\).

If only the circle \(k\) is real and the other circle \(k'\) is imaginary, take as the spherical surface \(\sigma'\) through \(k'\) an infinitely small one centered at the vertex \(S\) of \(k'\). For the spherical surface \(\sigma\) drawn through \(k\) choose the one that also passes through \(S\). The radical plane of \(\sigma\) and \(\sigma'\) is then the plane tangent at \(S\) to the surface \(\sigma\). \emph{Thus the common radical axis of a real circle \(k\) and an imaginary circle \(k'\) in the same plane \(\varepsilon\) is the intersection of \(\varepsilon\) with a second plane \(\varepsilon_1\) tangent at \(S\) to the spherical surface \(\sigma\) drawn through \(k\) and through the vertex \(S\) of \(k'\).}

\SecKey{12-s5}§ 5. \Sp{Consequences and Additions}. \emph{a}) The projection of the circle \(k\) by straight lines drawn from \(S\) onto a plane parallel to \(\varepsilon_1\) is a stereographic projection of \(k\), and therefore a circle too. For \(k\) and \(S\) lie on the spherical surface \(\sigma\), and \(\varepsilon_1\) is tangent to \(\sigma\) at \(S\). Thus if we have a cone with a circle \(k\) as its base and \(S\) as its vertex, and draw a spherical surface through \(k\) and \(S\), the plane tangent to that surface at \(S\) is parallel to the planes of what is called the subcontrary section. In other words, \emph{given a real and an imaginary circle in one plane, the plane passing through the vertex of the imaginary circle and the common radical axis of the two is parallel to the subcontrary sections of the cone with the real circle as base and the vertex of the imaginary circle as vertex.}

\NFolio{MB2}{322}\emph{b}) The circles \(k\) and \(k'\) are determined if we are given the vertex \(S\) of \(k'\) and the two points \(A\), \(B\) where a plane through the centers \(K\) and \(K'\) of \(k\) and \(k'\) cuts the circle \(k\). For \(\varepsilon\), the common plane of \(k\) and \(k'\), is the plane that cuts the plane \(ABS\) at right angles along \(AB\), and \(AB\) is a diameter of \(k\). Thus \(k\) is determined by \(\varepsilon\) and \(AB\), and \(k'\) by \(\varepsilon\) and \(S\).

\emph{c}) The plane \(ABS\) cuts the spherical surface \(\sigma\) drawn through \(k\) and \(S\) in a great circle. If the plane \(\varepsilon_1\) tangent to \(\sigma\) at \(S\) cuts the line of centers \(KK'\), or \(AB\), at \(O\), then \(SO\) is a tangent to the circle \(ABS\), and the perpendicular to \(AB\) at \(O\) drawn in the plane \(\varepsilon\) is the radical axis of \(k\) and \(k'\).

Thus to find the radical axis for the two circles \(k\) and \(k'\) determined by the triangle \(ABS\) (cf. \Go{en-fig-MB2_322.2}{Fig. 2}), draw a circle around the triangle and a tangent to it at \(S\). If this tangent meets \(AB\) at \(O\), then the perpendicular to the plane \(ABS\) erected at \(O\) is the radical axis we seek.

\Figs{\OneFig{MB2_322.2}{2}}
\emph{d}) Since \(A\), \(B\), \(O\) lie on a straight line and \(OS\) touches the circle \(ABS\),
\[OS^{2}=OA\cdot OB.\]
Conversely, if \(A\), \(B\), \(O\) lie on a straight line, it follows from this equation that \(OS\) touches the circle \(ABS\). Hence \(S\) is the vertex of an imaginary circle whose common radical axis with the real circle determined by \(AB\) is the straight line determined by \(O\). The vertices of all the imaginary circles characterized in this way therefore lie on a circle whose axis is the common radical axis of those circles, whose center is \(O\), and whose radius equals \(\sqrt{OA\cdot OB}\). The points \(E\), \(F\) where this circle (cf. \Go{en-fig-MB2_322.2}{Fig. 2}) cuts \(AB\) are the locations of \(S\) for which the imaginary circle \(k'\) reduces to a single point, \(E\) or \(F\) itself.

\NFolio{MB2}{323}\emph{e}) The construction just made lets us derive some propositions about harmonic division that may not yet have been stated. Since \(OS\) touches the circle \(ABS\), this circle and the circle \(ESF\) intersect at right angles. And since
\[OE^{2}=OF^{2}=OS^{2}=OA\cdot OB,\]
the pairs \(A\), \(B\) and \(E\), \(F\) are harmonic (cf. \Go{en-12-s3}{§ 3}). \emph{Thus if two circles intersect at right angles, every diameter (\(EF\)) of one is divided harmonically by the other (at \(A\) and \(B\)). And conversely, two circles of which one divides a diameter of the other harmonically intersect at right angles.}

These propositions take a somewhat simpler form if we also let \(AB\) be a diameter of the circle \(ABS\), just as \(EF\) is a diameter of \(ESF\). \emph{The line of centers of two circles intersecting at right angles meets them in two harmonic pairs of points, and conversely.} So if \(K\) and \(O\) are the midpoints of the collinear pairs of points \(A\), \(B\) and \(E\), \(F\), we can also use the formula
\[KA^{2}+OE^{2}=KO^{2}\text{ or }AB^{2}+EF^{2}=4KO^{2}\]
as the definition of the harmonic relation of these pairs. For if \(K\), \(O\) are the centers of two circles intersecting at right angles at \(S\), then
\[KS^{2}+OS^{2}=KO^{2}.\]

\emph{f}) To generalize the preceding propositions, we can construct a figure related to their figure by a circular transformation. The straight line \(ABEF\) then also becomes a circle, while the angles at which the circles through \(A\), \(B\) and through \(E\), \(F\) cut this line and one another remain unchanged. We can conclude, among other things, \emph{that if each pair of three circles in a plane or on a spherical surface intersects at right angles, each circle is divided harmonically by the other two.} Now two points \(A\), \(B\) of a circle are in harmonic relation to two other points \(E\), \(F\) of it if the ratios of the chords \(AE:EB\) and \(AF:FB\) are equal\Fn{Cf. ``Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen der Planimetrie zu gelangen'', \Go{en-7-s8}{§ 8} (p. 189 of this volume).}.

\emph{g}) About two circles in a plane intersecting at right angles, I would like to add the following proposition, which strikes me \NFolio{MB2}{324}as remarkable. \emph{If two chords of two circles bisect each other at right angles and the sum of their squares is zero, the circles intersect at right angles.}

For since the two chords are to bisect each other at right angles, each passes through the center of the other circle. Thus if \(K\), \(K'\) denote the centers of the two circles, \(AB\), \(A'B'\) their respective chords, and \(M\) the common midpoint of the chords, then \(A\), \(M\), \(K'\) lie on a straight line and \(A'MK\) likewise lies on a straight line that cuts the first at right angles. Hence
\[\EqKey{en-eq-1211-1}MA^{2}+MK^{2}=KA^{2}\tag{1}\]
\[\EqKey{en-eq-1211-2}MA'^{2}+MK'^{2}=K'A'^{2}\tag{2}\]
\[\EqKey{en-eq-1211-3}KK'^{2}=MK^{2}+MK'^{2}.\tag{3}\]

Further, by hypothesis,
\[\EqKey{en-eq-1212-4}0=MA^{2}+MA'^{2},\tag{4}\]
so just as at the end of \Go{en-12-s1}{§ 1}, of the two pairs of points \(A\), \(B\) and \(A'\), \(B'\) only one is real and the other is imaginary. Adding equations \Go{en-eq-1211-1}{(1)}, \Go{en-eq-1211-2}{(2)}, \Go{en-eq-1211-3}{(3)}, and \Go{en-eq-1212-4}{(4)} gives
\[KK'^{2}=KA^{2}+K'A'^{2},\]
equal to the sum of the squares of the radii of the two circles with centers \(K\), \(K'\); hence, etc.

We can just as easily prove the converse, \emph{namely that if two chords of two circles intersecting at right angles bisect each other at right angles, the sum of their squares is zero}. From this and the previous proposition it follows \emph{that if two chords of two circles bisect each other at right angles and the sum of their squares is zero, the same relation holds for every other pair of chords of these circles that bisect each other at right angles.}

\emph{h}) The following remarks may be worth adding to the proof just given. Imagine drawing in the plane of the figure all the circles with \(AB\) as chord and all those with \(A'B'\) as chord, and denote these two systems of circles by \(\Sigma\) and \(\Sigma'\), respectively. Since the segments \(AB\) and \(A'B'\) bisect each other at right angles, the straight line \(AB\) (\(A'B'\)), which we call \(l\) (\(l'\)) for short, is the common radical axis and \(l'\) (\(l\)) the common line of centers of all the circles in the system \(\Sigma\) (\(\Sigma'\)). Here the straight line \(l\) (\(l'\)) is to be regarded as the infinitely large circle belonging to \(\Sigma\) (\(\Sigma'\)). Further, for the circle of the system \(\Sigma'\) with its \NFolio{MB2}{325}center \(K'\) on \(l\) coinciding with \(A\), by \Go{en-eq-1211-2}{(2)} its squared radius is
\[K'A'^{2}=MA'^{2}+MA^{2},\]
and thus by \Go{en-eq-1212-4}{(4)} is 0. So the point \(A\) considered as an infinitely small circle belongs to \(\Sigma'\), and so does \(B\). Likewise, the circles concentrated at \(A'\) and \(B'\) belong to \(\Sigma\).

Except for the two pairs of points \(A\), \(B\) and \(A'\), \(B'\)---or rather, only the real pair, which we take to be \(A\), \(B\)---through every other real point \(P\) of the plane pass two real circles belonging to \(\Sigma\) and \(\Sigma'\) and thus intersecting at right angles. One is the circle drawn through \(P\), \(A\), \(B\), and if the tangent to that circle at \(P\) meets \(l\) at \(K'\), then \(K'\) is the center and \(K'P\) the radius of the other.

Incidentally, every circle in \(\Sigma'\) (\(\Sigma\)) divides the segment \(AB\) (\(A'B'\)) harmonically. Equivalently, any two circles, one belonging to \(\Sigma\) and the other to \(\Sigma'\), cut both the straight lines \(l\) and \(l'\) in two harmonic pairs of points. I will add only that the two systems \(\Sigma\) and \(\Sigma'\) can be pictured as the stereographic projection of all the meridians and all the parallels of the celestial sphere onto a plane through its poles \(A\) and \(B\) or parallel to \(AB\).

\SecKey{12-s6}§ 6. Let us now find the radical axis of two imaginary circles \(k\) and \(k'\) lying in a plane \(\varepsilon\). By \Go{en-12-s4}{§ 4}, it is the intersection of \(\varepsilon\) with the radical plane \(\varepsilon_1\) of two spherical surfaces imagined as concentrated at the vertices \(S\) and \(S'\) of \(k\) and \(k'\). Now in general, for every point \(P\) of the radical plane \(\varepsilon_1\) of two spherical surfaces \(\sigma\) and \(\sigma'\), its powers with respect to \(\sigma\) and \(\sigma'\) are equal, since each is equal to the power of \(P\) with respect to the circle of intersection of \(\sigma'\) and \(\sigma\). Thus
\[PS^{2}-r^{2}=PS'^{2}-r'^{2},\]
where \(S\), \(S'\) denote the centers and \(r\), \(r'\) the radii of \(\sigma\), \(\sigma'\). In the present case, where \(r\) and \(r'\) are zero, we therefore have for every point \(P\) of the plane \(\varepsilon_1\)
\[PS^{2}=PS'^{2},\]
that is, \(\varepsilon_1\) bisects \(SS'\) at right angles. \emph{Thus the radical axis of two imaginary circles in one plane is the intersection of that plane with the plane that bisects at right angles the segment joining the vertices of the two circles.}

\NFolio{MB2}{326}\Sp{Additions}. \emph{a}) To find the radical axis of two circles \(k\), \(k'\) in a plane \(\varepsilon\) as the intersection of \(\varepsilon\) with the radical plane \(\varepsilon_1\) of any two spherical surfaces \(\sigma\), \(\sigma'\) drawn through \(k\), \(k'\), denote as before the centers of \(k\), \(k'\), \(\sigma\), \(\sigma'\) by \(K\), \(K'\), \(S\), \(S'\) and their radii by \(h\), \(h'\), \(r\), \(r'\). Then in general we have the three equations
\[\EqKey{en-eq-1218-1}KS^{2}+h^{2}=r^{2}\tag{1}\]
\[\EqKey{en-eq-1218-2}K'S'^{2}+h'^{2}=r'^{2}\tag{2}\]
\[\EqKey{en-eq-1218-3}PS^{2}-r^{2}=PS'^{2}-r'^{2}.\tag{3}\]

Here \(K\), \(K'\), \(h\), \(h'\) are given, and we can choose \(S\), \(S'\) or \(r\), \(r'\) at will. From these choices, \Go{en-eq-1218-1}{(1)} and \Go{en-eq-1218-2}{(2)} determine \(r\), \(r'\) or \(S\), \(S'\), and \Go{en-eq-1218-3}{(3)} then determines the plane \(\varepsilon_1\). In the previous case, when \(h^{2}\), \(h'^{2}\) were negative and thus \(k\), \(k'\) were imaginary, we set
\[r=r'=0.\]
By \Go{en-eq-1218-1}{(1)} and \Go{en-eq-1218-2}{(2)} this made \(S\), \(S'\) the vertices of \(k\), \(k'\), and by \Go{en-eq-1218-3}{(3)} it made \(\varepsilon_1\) a plane that bisects \(SS'\) at right angles. If instead \(k\), \(k'\) are real and therefore \(h^{2}\), \(h'^{2}\) are positive, it is simplest to set
\[r^{2}=r'^{2}=h^{2}+h'^{2},\]
which reduces the three equations to
\[KS^{2}=h'^{2},\quad K'S'^{2}=h^{2},\quad PS^{2}=PS'^{2}.\]
Thus lay off on the axes of \(k\), \(k'\) the segments
\[KS=h',\quad K'S'=h,\]
whether on the same side or opposite sides of \(\varepsilon\). Then a plane \(\varepsilon_1\) bisecting \(SS'\) at right angles again cuts \(\varepsilon\) in the radical axis. Equivalently, a perpendicular to \(SS'\) at the midpoint of \(SS'\) in the plane \(KK'SS'\) meets the line of centers \(KK'\) at the point \(O\), through which we draw the required radical axis perpendicular to that plane.

\emph{b}) The \emph{p}owers of \(O\) with respect to the circles \(k\) and \(k'\) equal \(OK^{2}-h^{2}\) and \(OK'^{2}-h'^{2}\). Since these have to be equal by the nature of the radical axis, we have
\[OK'^{2}-OK^{2}=h'^{2}-h^{2}.\]
From this and
\[OK'-OK=KK'\]
it follows that
\[OK=\frac{h'^{2}-h^{2}-KK'^{2}}{2KK'},\quad OK'=\frac{h'^{2}-h^{2}+KK'^{2}}{2KK'}.\]
\NFolio{MB2}{327}The same values of \(OK\) and \(OK'\) also follow, as they should, from the simple construction just described.

\emph{c}) Let \(O_1\) be the intersection of the radical axis with the line of centers when the radii of the two circles drawn around \(K\), \(K'\) are imaginary, equal to \(h\cdot \sqrt{-1}\) and \(h'\cdot \sqrt{-1}\). Then
\[O_1K=\frac{-h'^{2}+h^{2}-KK'^{2}}{2KK'}=-OK'\]
and likewise
\[O_1K'=-OK.\]
That is, \(OO_1\) and \(KK'\) have the same midpoint, a result evident at a glance from the stated constructions for \(O\) and \(O_1\).

\SecKey{12-s7}§ 7. When a spherical surface \(\gamma\) of finite size and a plane \(\varepsilon\) do not intersect, their imaginary intersection \(k\), which we have so far considered as an imaginary circle in \(\varepsilon\), can also be regarded as an imaginary circle of the spherical surface \(\gamma\). The latter and the two spherical surfaces \(\sigma\), \(\sigma_1\) concentrated at the vertices \(S\), \(S_1\) of \(k\) then meet in the same circle \(k\) and hence have a common line of centers and a common radical plane \(\varepsilon\), which cuts the line of centers at right angles at the center \(K\) of \(k\). Since \(K\) is a point in the radical plane, its powers with respect to \(\sigma\), \(\sigma_1\), \(\gamma\) must be equal. Thus
\[KS^{2}=KS_1^{2}=KA\cdot KB\]
if the straight line \(SS_1\) cuts the spherical surface \(\gamma\) at \(A\), \(B\), and so \(S\), \(S_1\) and \(A\), \(B\) are two harmonic pairs. \emph{The two vertices \(S\), \(S_1\) of an imaginary circle on a sphere thus lie on a straight line with the center of the sphere and are in harmonic relation to the two intersections of that line with the spherical surface.} The circle itself, as we already know, has the straight line \(SS_1\) as its axis and the midpoint of \(SS_1\) as its center, and the square of its diameter equals the negative of the square of \(SS_1\).

As for \emph{the common radical axis of two circles on a sphere}, since it is the straight line joining their two intersections (real or imaginary), it lies in the planes of both circles. Hence it is \emph{the intersection of their planes, and therefore always real}, whether the circles are both real, both imaginary, or one real and the other imaginary. It follows at once \emph{that for three circles on a sphere, \NFolio{MB2}{328}the three radical axes of the three pairs that can be formed from these circles always meet at one point, the common intersection of the planes of the three circles.}

Incidentally, to stay on the spherical surface, we could also define the radical axis of two circles on a sphere as the great circle drawn through their two intersections. This would be the great circle in which the plane through the center of the sphere and the intersection of the planes of the two circles cuts the spherical surface. The three radical axes for three circles on a sphere would then be three great circles intersecting at the same two antipodes.

\selectlanguage{english}\frenchspacing
\UnitStart{13}{No. 13}{13. On Conjugate Circles (1858)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~10 (1858). \emph{Gesammelte Werke}~II (1886), pp.~329--348}
\PaperTitle{\NFolio{MB2}{329}On Conjugate Circles.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft d. Wissenschaften, math.-phys. Klasse, 1858, vol. 10, p. 1--17.]}
\SecKey{13-s1}\NFolio{MB2}{331}§ 1. Take two circles whose planes intersect at right angles, with a diameter of each lying on the line of intersection of the planes and one of these diameters dividing the other harmonically. I called two such circles \Sp{conjugate} in my ``Theorie der Kreisverwandtschaft''\Fn{Cf. \Go{en-11-s22}{§ 22} in the place cited, p. 276 of the present volume.} and proved a theorem about them that \emph{Chasles} had already stated in his ``\emph{Traité de géométrie supérieure},'' art. 795. The ratio of the distances from two points of one circle to a point of the other is independent of the latter point. Thus, if \(A\), \(B\) are any two points of one circle and \(X\), \(Y\) any two points of the other, we have
\[AX:BX=AY:BY\]\FnAgain{}.

My recent investigations of imaginary circles, which I published in the 1857 volume of these Berichte\Fn{Cf. ``Ueber imaginäre Kreise,''\Qm{23} p. 315 ff. of the present volume.}\Qt{23}{``On Imaginary Circles''}, have led me to a new and far simpler way of looking at conjugate circles. In the process they have also let me find what strikes me as a remarkable reciprocal relation that can hold between two sequences of circles, and likewise between two sequences of spheres.

\SecKey{13-s2}§ 2. To present these newer results here as well, I start, as in that paper, from the determination of a circle by its two \Sp{vertices}. This was my name there for the two points \(S\) and \(T\) on the axis of the circle, on opposite sides of its center \(K\), for which
\[KS^{2}=KT^{2}\]
\NFolio{MB2}{332}is equal to the negative of the square of its radius. Thus \(S\) and \(T\) determine the circle itself, since its axis is the straight line \(ST\), its center \(K\) is the midpoint between \(S\) and \(T\), and the square of its radius is
\[-KS^{2}=-KT^{2}.\]
Or we can say that the circle with \(S\) and \(T\) as its vertices is the intersection of two spheres concentrated at \(S\) and \(T\). It follows that for a real circle \(KS^{2}\) and \(KT^{2}\) are negative, so its vertices are two imaginary points on its axis. If the vertices of a circle are to be real, its radius must have the imaginary form \(KS\cdot \sqrt{-1}\) and the circle itself must be imaginary, although its center and axis, and hence its plane, remain real. As in that earlier paper, imaginary circles of this kind are the only ones we will consider here.

\SecKey{13-s3}§ 3. \emph{The two vertices \(S\), \(T\) of a circle can also be defined as the two points each of which is at zero distance from every point \(X\) of the circle.}

Indeed, if \(K\) is the center and hence \(KX\) a radius of the circle, then by the preceding section
\[KX^{2}=-KS^{2}.\]
Since \(KX\) is also perpendicular to the axis \(ST\) of the circle, we have
\[SX^{2}=KX^{2}+KS^{2}\]
and hence
\[SX^{2}=0\]
and likewise
\[TX^{2}=0.\]

The converse also holds. If \(S\) and \(T\) are the two vertices of a circle, the only points that satisfy the equations
\[SX=0\text{ and }TX=0\]
are the points of that circle. For from these two equations, wherever \(K\) is placed, we have
\[\EqKey{en-eq-1231-1}\left\{\begin{aligned} SX^{2}&=KS^{2}+KX^{2}-2\cdot KS\cdot KX\cos SKX=0,\\ TX^{2}&=KT^{2}+KX^{2}-2\cdot KT\cdot KX\cos TKX=0. \end{aligned}\right.\tag{1}\]
\NFolio{MB2}{333}Now take \(K\) to be the midpoint of \(ST\). Then
\[KS^{2}=KT^{2}\]
and \(SKX\) and \(TKX\) are supplementary, so
\[\cos TKX=-\cos SKX\]
and subtracting one of the two equations \Go{en-eq-1231-1}{(1)} from the other gives
\[KS\cdot KX\cos SKX=0.\]
Here
\[KS=\frac{1}{2}TS\]
so this factor is nonzero. And we cannot have \(KX=0\) either, since the first of equations \Go{en-eq-1231-1}{(1)} would then give \(KS=0\). Therefore
\[\cos SKX=0\]
so \(KX\) is perpendicular to \(ST\), and equations \Go{en-eq-1231-1}{(1)} reduce to
\[KS^{2}=KT^{2}=-KX^{2}\]
Thus \(X\) is a point of a circle whose center is \(K\) and whose vertices are \(S\) and \(T\).

The two propositions just proved, which show that our latest definition of the vertices agrees with the preceding analytic definition (\(KS^{2}=KT^{2}=-KX^{2}\)), are also clear from the geometric definition. By that definition the circle with vertices \(S\) and \(T\) consists of all and only the points \(X\) lying on both spheres concentrated at \(S\) and at \(T\), that is, all the points for which \(SX\) and \(TX\) are both zero. A remarkable consequence of this definition follows.

\SecKey{13-s4}§ 4. Let \(S_1\) and \(T_1\) be two points of a circle \(k\), and \(S\), \(T\) its vertices. By the last definition we have
\[SS_1=0,\quad TS_1=0,\quad ST_1=0,\quad TT_1=0.\]

Conversely, by the same four equations, \(S\) and \(T\) are two points of the circle \(k_1\), which has \(S_1\) and \(T_1\) as its vertices. Let \(K\), \(K_1\) denote the centers of \(k\), \(k_1\) and thus also the midpoints of \(ST\), \(S_1T_1\), and let \(\varepsilon\), \(\varepsilon_1\) denote the planes of \(k\), \(k_1\). Then \(K\) and \(S_1K_1T_1\) lie in \(\varepsilon\), and similarly \(K_1\) and \(SKT\) lie in \(\varepsilon_1\), since \(S\), \(T\) are points of \(k_1\). Thus \(\varepsilon\) and \(\varepsilon_1\) intersect along the line of centers \(KK_1\) of the two circles, and they do so at right angles because \(SKT\) lies in \(\varepsilon_1\) and is perpendicular to \(\varepsilon\). Finally, since \(KS\) is perpendicular to \(\varepsilon\) and hence also to \(KK_1\), we have
\[KS^{2}+KK_1^{2}=K_1S^{2}\]
\NFolio{MB2}{334}and since \(K_1S_1\) is perpendicular to \(\varepsilon_1\) and hence also to \(K_1S\),
\[K_1S_1^{2}+K_1S^{2}=SS_1^{2}=0\]
so
\[KK_1^{2}=-KS^{2}-K_1S_1^{2}=h^{2}+h_1^{2}\]
where \(h\), \(h_1\) are the radii of \(k\), \(k_1\). This gives us the theorem that underlies all that follows.

\emph{If one of two circles passes through the vertices of the other, then the other also passes through the vertices of the first. The planes of the two circles intersect at right angles along their line of centers, and the square of the distance between their centers equals the sum of the squares of their radii.}

\SecKey{13-s5}§ 5. The theorem we have just reached can also be shown simply by analytic geometry. Let \(S_1\), \(T_1\) be any two points of a circle \(k\) with center \(K\). Take the plane of \(k\) to be the plane of \(x\), \(y\) in a rectangular coordinate system, and the perpendicular from \(K\) to \(S_1T_1\) to be the \(x\)-axis. Then the vertices of \(k\), which we call \(S\), \(T\), lie in the plane of \(x\), \(z\), and \(ST\) is bisected at right angles by the \(x\)-axis at \(K\). If we therefore put the coordinates of \(S\) along the \(x\)- and \(z\)-axes equal to \(\xi'\), \(\zeta'\), then \(\xi'\), \(-\zeta'\) are the coordinates of \(T\), \(\xi'\) is the abscissa of the center \(K\) of \(k\), \(-\zeta'^{2}\) is the square of the radius of \(k\), and the equation of \(k\) is
\[(x-\xi')^{2}+y^{2}=-\zeta'^{2}.\]
Next put the coordinates of \(S_1\) and \(T_1\), two points in the plane of \(x\), \(y\) that are symmetric about the \(x\)-axis, equal to \(x'\), \(\pm y'\). Since \(S_1\), \(T_1\) are to be points of \(k\), we have
\[\EqKey{en-eq-1236-2}(x'-\xi')^{2}+y'^{2}=-\zeta'^{2}.\tag{2}\]

Now let us add a second circle \(k_1\) with vertices \(S_1\) and \(T_1\). By our assumptions about \(S_1\) and \(T_1\) it will lie in the plane of \(x\), \(z\) and its center \(K_1\) on the \(x\)-axis. The abscissa of \(K_1\) will be \(x'\), the square of its radius will be \(-y'^{2}\), and its equation will consequently be
\[(x-x')^{2}+z^{2}=-y'^{2}.\]

By equation \Go{en-eq-1236-2}{(2)}, this equation is satisfied when \(\xi'\), \(\pm\zeta'\) are written in place of \(x\), \(z\). The circle \(k_1\) therefore passes through the vertices \(S\), \(T\), or [\(\xi'\), \(\pm\zeta'\)], of \(k\).

\NFolio{MB2}{335}Thus if, for two circles \(k\) and \(k_1\), the vertices \(S_1\), \(T_1\) of \(k_1\) are points of \(k\), then the vertices \(S\), \(T\) of \(k\) are also points of \(k_1\). The planes of \(k\) and \(k_1\), those of \(x\), \(y\) and \(x\), \(z\), intersect at right angles along the \(x\)-axis, that is, along the line of centers \(KK_1\), and we have
\[KK_1^{2}=(x'-\xi')^{2}\]
or by \Go{en-eq-1236-2}{(2)},
\[KK_1^{2}=-y'^{2}-\zeta'^{2}\]
This is the sum of the squares of the radii of \(k\) and \(k_1\), so in the notation introduced in \Go{en-13-s4}{§ 4},
\[KK_1^{2}=h^{2}+h_1^{2}.\]

\SecKey{13-s6}§ 6. The equality of \(KK_1^{2}\) and \(h^{2}+h_1^{2}\) can also be expressed by saying \emph{that the two circles themselves cut their line of centers in two harmonic pairs of points.} Indeed, rotate one circle about the line of centers as axis until it lies in the plane of the other. By that equality it then intersects the other at right angles. And according to my paper on imaginary circles (cf. \Go{en-12-s5}{§ 5}, \emph{c}, in the place cited), for two circles intersecting at right angles every diameter of one is divided harmonically by the other.

Two circles, one of which passes through the vertices of the other, are therefore precisely what I previously called conjugate circles (\Go{en-13-s1}{§ 1}). I will keep the name in what follows, though I can now define it quite briefly by saying \emph{that of two conjugate circles, the two vertices of one are points of the other.}

\Sp{Addition}. Since \(K\), \(K_1\) are always real points, \(h^{2}+h_1^{2}\), which is equal to \(KK_1^{2}\), is always positive. Thus at most one of two conjugate circles can be imaginary. Either both are real or one is real and the other imaginary, in which case the square of the real circle's radius is the greater in absolute value. In fact, two imaginary circles cannot be conjugate for the simple reason that an imaginary circle would then have to pass through two real points, namely the real vertices of the other circle. This is impossible, at least under the restriction we have placed here on the notion of an imaginary circle.

\SecKey{13-s7}§ 7. \Sp{Consequences}. \emph{a}) The vertices of two or more circles, each passing through the same two points, lie on a single circle, namely the one that has those two points as its \NFolio{MB2}{336}vertices and is therefore conjugate to each of the first circles. Conversely,

\emph{b}) If the vertices of two or more circles lie on one circle, the first circles have two points in common, namely the vertices of the latter circle, to which each of the first circles is therefore conjugate.

\emph{c}) Two circles that have two points in common and so share a chord are usually called \Sp{chordal}. When I say in what follows \emph{that two circles \(k_1\) and \(k_2\) are chordal with respect to a third circle \(k_{1,2}\)}, I mean that the two points that \(k_1\) and \(k_2\) share as chordal circles are the vertices of the third circle \(k_{1,2}\). And since, conversely, the circle \(k_{1,2}\) also passes through the vertices of \(k_1\) and \(k_2\), the circle with respect to which two chordal circles are chordal can also be defined as the one that contains their four vertices.

\emph{d}) Thus if \(k_1\) and \(k_2\) are chordal with respect to \(k_{1,2}\), both \(k_1\) and \(k_2\) are conjugate to \(k_{1,2}\), and conversely.

\emph{e}) Suppose that of three circles \(k_1\), \(k_2\), \(k_3\), the first two \(k_1\), \(k_2\) are chordal with respect to the circle \(k_{1,2}\) and the last two \(k_2\), \(k_3\) with respect to the circle \(k_{2,3}\). Then \(k_{1,2}\) and \(k_{2,3}\) are also chordal with respect to \(k_2\). For by assumption \(k_2\) and \(k_{1,2}\) are conjugate, as are \(k_2\) and \(k_{2,3}\); hence, etc.

\SecKey{13-s8}§ 8. Now consider a sequence of circles \(k_1\), \(k_2\), \(k_3\), \(k_4\), \(\ldots\) in which every two successive circles \(k_1\) and \(k_2\), \(k_2\) and \(k_3\), \(k_3\) and \(k_4\), etc., are chordal with respect to the circles \(k_{1,2}\), \(k_{2,3}\), \(k_{3,4}\), \(\ldots\) respectively. In turn, every two successive circles of the latter sequence, \(k_{1,2}\) and \(k_{2,3}\), \(k_{2,3}\) and \(k_{3,4}\), etc., are chordal with respect to the circles \(k_2\), \(k_3\), \(\ldots\) of the former sequence, respectively (\Go{en-13-s7}{§ 7}, \emph{e}). \emph{Consequently, the two sequences stand in a reciprocal relation such that the pairs of points shared by successive circles in either sequence are the vertices of the circles in the other sequence.}

Let us also suppose that every two successive circles of the \emph{first} sequence (\(k_1\), \(k_2\), \(\ldots\)) differ infinitesimally in both position and size. The same will plainly hold for every two successive circles of the \emph{second} sequence (\(k_{1,2}\), \(k_{2,3}\), \(\ldots\)). The points shared by every two successive, and hence chordal, circles of the first sequence will then form a curve \(c\), the envelope of all these circles. \NFolio{MB2}{337}In the same way, the points shared by every two successive circles of the second sequence, which are also chordal, will form a second curve \(\gamma\), which envelops the second sequence. From what precedes we can also think of these two curves \(c\) and \(\gamma\) as formed by the vertices of the circles in the second and first sequences, respectively. And like the two sequences of circles, these two curves will stand in a reciprocal relation. Derive a curve from the second in the same way the second was derived from the first, and we get the first again.

\SecKey{13-s9}§ 9. To see this more clearly in the simplest possible case, recall that any two circles in a plane are chordal. Let the circles of the first sequence lie in a plane, say the plane of \(x\), \(y\) in a rectangular coordinate system, and their centers on a straight line, say the \(x\)-axis of this system. The vertices of these circles therefore lie in the plane of \(x\), \(z\) symmetrically about the \(x\)-axis. Now let \(\xi\), \(\pm\zeta\) be the coordinates in this plane of the vertices of one of these circles \(k\), and \(\xi+d\xi\), \(\pm(\zeta+d\zeta)\) the coordinates of the vertices of the next circle \(k'\). Then \(\xi\) and \(\xi+d\xi\) are the abscissas of the centers and \(-\zeta^{2}\) and \(-(\zeta+d\zeta)^{2}\) the squares of the radii of \(k\) and \(k'\). The equations for \(k\) and \(k'\) are therefore
\[(x-\xi)^{2}+y^{2}=-\zeta^{2}\]
and
\[(x-\xi-d\xi)^{2}+y^{2}=-(\zeta+d\zeta)^{2}.\]

Combining these two equations, or equivalently combining the equations
\[\EqKey{en-eq-1251-1}(x-\xi)^{2}+y^{2}+\zeta^{2}=0\tag{1}\]
\[\EqKey{en-eq-1251-2}(x-\xi)d\xi=\zeta d\zeta\tag{2}\]
gives the coordinates \(x\), \(\pm y\) of the two points shared by \(k\) and \(k'\), and thus the coordinates of two points of the curve \(c\). This curve therefore lies in the plane of \(x\), \(y\) symmetrically about the line of centers of all the circles of the first sequence, that is, about the \(x\)-axis. The curve \(\gamma\), which passes through the vertices of these circles and thus through the points [\(\xi\), \(\pm\zeta\)] and [\(\xi+d\xi\), \(\pm(\zeta+d\zeta)\)], lies in the plane of \(x\), \(z\) and is likewise symmetric about the \(x\)-axis.

The equations for \(c\) and \(\gamma\) thus take the forms
\[\EqKey{en-eq-1252-3}\EqKey{en-eq-1252-4}\text{(3)}\quad y^{2}=f(x)\text{ and }\text{(4)}\quad \zeta^{2}=\varphi(\xi)\]
\NFolio{MB2}{338}and now, given \(\gamma\) and hence the function \(\varphi(\xi)\), we can use \Go{en-eq-1251-1}{(1)} and \Go{en-eq-1251-2}{(2)} to find the function \(f(x)\) and thus \(c\). Indeed, \Go{en-eq-1252-4}{(4)} gives
\[2\zeta d\zeta=\varphi'(\xi)d\xi\]
so \Go{en-eq-1251-1}{(1)} and \Go{en-eq-1251-2}{(2)} become
\[\EqKey{en-eq-1252-6}\text{(5)}\quad (x-\xi)^{2}+y^{2}+\varphi(\xi)=0,\qquad \text{(6)}\quad 2(x-\xi)=\varphi'(\xi).\]

Eliminate \(\xi\) from these and we have the required equation \Go{en-eq-1252-3}{(3)}.

Conversely, to find \(\varphi(\xi)\) from \(f(x)\), and thus \(\gamma\) from \(c\), start from the circles lying in the plane of \(x\), \(z\), that is, the circles of the second sequence. Equation \Go{en-eq-1251-1}{(1)} can again be taken as the equation of one of these circles. Now \(\xi\) and \(\zeta\) are the coordinates that vary from one point of the circle to another, \(x\) is the abscissa of its center, and \(-y^{2}\) is the square of its radius. Its vertices are therefore the points [\(x\), \(\pm y\)]. It shares the two points [\(\xi\), \(\pm\zeta\)] with the next circle in the second sequence, determined by the vertices [\(x+dx\), \(\pm(y+dy)\)]. To find the two points, combine equation \Go{en-eq-1251-1}{(1)} with that same equation differentiated with respect to \(x\) and \(y\),
\[(\xi-x)dx=ydy\tag{2*}\]
Thus, given
\[f(x)=y^{2}\]
we have
\[\EqKey{en-eq-1254-6S}2(\xi-x)=f'(x)\tag{6*}\]
and can now find \(\zeta^{2}\) as a function of \(\xi\) by eliminating \(x\) from \Go{en-eq-1254-6S}{(6*)} and the equation
\[\EqKey{en-eq-1254-5S}(x-\xi)^{2}+f(x)+\zeta^{2}=0\tag{5*}\]
that follows from \Go{en-eq-1251-1}{(1)}.

\Sp{Addition}. Suppose the coordinates \(x\), \(\pm y\) and \(\xi\), \(\pm\zeta\) of two pairs of points, symmetric about the \(x\)-axis and belonging to the curves \(c\) and \(\gamma\), satisfy equation \Go{en-eq-1251-1}{(1)} when substituted into it. By the two meanings of \Go{en-eq-1251-1}{(1)}, the pairs then correspond in such a way that the circle tangent to either curve at the points of one pair has the points of the other pair, lying on the other curve, for its vertices. For each pair of points on one curve that is symmetric about the \(x\)-axis, there is a pair on the other curve that corresponds to it in this way. The relation between the abscissas \(x\) and \(\xi\) of the two pairs is given \NFolio{MB2}{339}by equation \Go{en-eq-1252-6}{(6)}, by \Go{en-eq-1254-6S}{(6*)}, and by the equation
\[(x-\xi)^{2}+f(x)+\varphi(\xi)=0,\tag{7}\]
which follows from \Go{en-eq-1251-1}{(1)} using \Go{en-eq-1252-3}{(3)} and \Go{en-eq-1252-4}{(4)}. These let us find either pair given the other.

Two pairs of points that correspond in the way just described are the pairs of vertices of two conjugate circles. Since two such circles are either both real or one real and the other imaginary (\Go{en-13-s6}{§ 6}, Addition), notice that two corresponding pairs of points are either both made up of two imaginary points or one made up of two imaginary and the other of two real points.

\SecKey{13-s10}§ 10. \Sp{First Example}. Let
\[f(x)=y^{2}=2px\]
so the curve \(c\) is a parabola in the plane of \(x\), \(y\) whose axis coincides with the \(x\)-axis and whose parameter is \(2p\). Then
\[f'(x)=2p\]
and equations \Go{en-eq-1254-5S}{(5*)} and \Go{en-eq-1254-6S}{(6*)} become
\[(x-\xi)^{2}+2px+\zeta^{2}=0\text{ and }\xi-x=p\]
from which, on eliminating \(x\), we get
\[\zeta^{2}=2p(\frac{1}{2}p-\xi).\]
The curve \(\gamma\) is therefore also a parabola. It lies in the plane of \(x\), \(z\), has the \(x\)-axis for its axis in the opposite direction to the first, has the same parameter \(2p\), and has its vertex, where \(\xi\) equals \(\frac{1}{2}p\), at the focus of the first parabola. \emph{The two reciprocal curves \(c\) and \(\gamma\) are therefore in this case two parabolas whose relation is fully characterized by the fact that their planes meet at right angles and the vertex of each is the focus of the other.}

The equation we have already found,
\[\xi-x=p,\]
holds between the abscissas \(x\) and \(\xi\) of two corresponding pairs of points of the parabolas \(c\) and \(\gamma\). Thus let \(A\) and \(A_1\) be the vertices and hence \(A_1\) and \(A\) the foci of \(c\) and \(\gamma\), so that
\[2AA_1=p\]
\NFolio{MB2}{340}and choose two points \(X\) and \(X_1\) on the common axis \(AA_1\) so that, signs included,
\[XX_1=2AA_1.\]
Then two planes through \(X\) and \(X_1\) at right angles to the axis will meet the parabolas \(c\) and \(\gamma\) respectively in two corresponding pairs of points, \(S\), \(T\) and \(S_1\), \(T_1\). By the last equation, for the points \(A\), \(A_1\), \(X\), \(X_1\), apart from the intervening limiting cases, the only possible orders are the following five,
\[XX_1AA_1,\quad XAX_1A_1,\quad XAA_1X_1,\quad AXA_1X_1,\quad AA_1XX_1\]
and we can easily see that in the first and second orders \(S\), \(T\) are imaginary and \(S_1\), \(T_1\) real, in the third \(S\), \(T\) and \(S_1\), \(T_1\) are both imaginary, and in the fourth and fifth \(S\), \(T\) are real and \(S_1\), \(T_1\) imaginary.

As we have already noted, the equation
\[\xi-x=p\]
must also follow from substituting the values \(2px\) and \(p^{2}-2p\xi\) for \(y^{2}\) and \(\zeta^{2}\) in \Go{en-eq-1251-1}{(1)}. Indeed, this gives
\[(x-\xi)^{2}+2p(x-\xi)+p^{2}=(x-\xi+p)^{2}=0.\]

This leads to another, very remarkable property of the figure. The left-hand side of \Go{en-eq-1251-1}{(1)} expresses the square of the distance between the points (\(x\), \(y\)) and (\(\xi\), \(\zeta\)). So if \(P\), \(\Pi\) are any two points of the parabolas \(c\), \(\gamma\), if \(x\), \(\xi\) are their abscissas, and if \(X\), \(\Xi\) are their orthogonal projections on the common axis, then
\[P\Pi^{2}=(x-\xi+p)^{2}=(\Xi X+p)^{2}\]
and hence, provided that \(AA_1\) is the positive direction of the axis, so that
\[p=2AA_1\]
is positive, and that the segment \(P\Pi\) is always taken positive,
\[P\Pi=\Xi X+p.\]
Likewise, if \(P'\) is another point of \(c\) and \(X'\) its projection on the axis, then
\[P'\Pi=\Xi X'+p\]
and consequently
\[P'\Pi-P\Pi=\Xi X'-\Xi X=XX'\]
Likewise
\[P'\Pi'-P\Pi'=XX'\]
\NFolio{MB2}{341}if \(\Pi'\) denotes a second point of \(\gamma\), so
\[P'\Pi-P\Pi=P'\Pi'-P\Pi'.\]

\emph{Thus if the vertex of each of two parabolas coincides with the focus of the other and their planes intersect at right angles, then the difference between the distances from an arbitrary point (\(\Pi\) or \(\Pi'\)) of one parabola to two arbitrary points (\(P\) and \(P'\)) of the other is independent of the first point}. This proposition, incidentally, is already known, and is why either parabola is called the \Sp{focal line} of the other.

\SecKey{13-s11}§ 11. \Sp{Second Example}. Let \(c\) be an ellipse whose major axis, of length \(2a\), lies along the \(x\)-axis, and whose minor axis, of length \(2b\), lies along the \(y\)-axis. Then
\[\frac{x^{2}}{a^{2}}+\frac{y^{2}}{b^{2}}=1\]
is the equation of \(c\), and consequently
\[f(x)=y^{2}=b^{2}-\frac{b^{2}}{a^{2}}x^{2}\]
and
\[\EqKey{en-eq-1262-6SS}f'(x)=2(\xi-x)=-\frac{2b^{2}}{a^{2}}x.\tag{6**}\]

If we now substitute the value of \(x\) given by the last equation into
\[\EqKey{en-eq-1263-5SS}(x-\xi)^{2}+b^{2}-\frac{b^{2}}{a^{2}}x^{2}+\zeta^{2}=0,\tag{5**}\]
we get
\[\EqKey{en-eq-1263-4S}\frac{\xi^{2}}{a^{2}-b^{2}}-\frac{\zeta^{2}}{b^{2}}=1\tag{4*}\]
the equation of a hyperbola in the plane of \(x\), \(z\) whose vertices lie on the \(x\)-axis at signed distances \(\pm\sqrt{a^{2}-b^{2}}\) from the coordinate origin, and thus are the foci of the ellipse. Conversely, the vertices of the ellipse coincide with the foci of the hyperbola, since the abscissas of both pairs of points are \(\pm a\).

\emph{An ellipse (hyperbola) thus stands in a reciprocal relation to a hyperbola (ellipse) whose plane is perpendicular to that of the first curve and whose vertices and foci coincide with the foci and vertices of the first curve.}

The relation between the abscissas \(x\) and \(\xi\) of corresponding pairs of points of the ellipse and hyperbola is expressed by \NFolio{MB2}{342}equation \Go{en-eq-1262-6SS}{(6**)} or, more simply, if we write \(e^{2}\) in place of \(a^{2}-b^{2}\), by the proportion
\[x:\xi=a^{2}:e^{2}.\]
Thus the abscissas always have the same sign, and \(x>\xi\) in absolute value. Let us therefore consider only positive values of \(x\), and hence of \(\xi\), since exactly the same holds in absolute terms for negative values. Now a pair of points on the ellipse is real only for \(x<a\), and a pair on the hyperbola only for \(\xi>e\). So from
\[x=a\text{ to }x=a^{2}:e\]
and thus from
\[\xi=e^{2}:a\text{ to }\xi=e\]
both the elliptic pairs and the corresponding hyperbolic pairs are imaginary. For smaller (larger) values of \(x\) and \(\xi\) the elliptic pairs are real (imaginary) and the corresponding hyperbolic pairs imaginary (real).

The left-hand side of \Go{en-eq-1263-5SS}{(5**)} expresses the square of the distance from the point (\(x\), \(y\)) of the ellipse to the point (\(\xi\), \(\zeta\)) of the hyperbola. Substituting for \(\zeta^{2}\) its value from \Go{en-eq-1263-4S}{(4*)} gives
\[\left(\frac{a}{e}\xi-\frac{e}{a}x\right)^{2}.\]

If we set this expression equal to \(0\) as equation \Go{en-eq-1263-5SS}{(5**)} requires, we are back at the ratio already noted between the abscissas \(x\) and \(\xi\) of two corresponding pairs of points. Set that special case aside and take \(x\) and \(\xi\) as the abscissas of any real point \(P\) of the ellipse and any real point \(\Pi\) of the hyperbola. Then, by the meaning of the expression,
\[P\Pi=\pm\left(\frac{a}{e}\xi-\frac{e}{a}x\right)\]
where, if the segment \(P\Pi\) is always to be positive, the upper or lower sign on the right must be chosen according as \(\xi\) is positive or negative. This is because, under the assumption that \(P\) and \(\Pi\) are real, \(a\xi:e\) is always greater in absolute value than \(ex:a\). Now let \(P'\), \(\Pi'\) denote another pair of real points of the ellipse and hyperbola. Just as for the two parabolas, it follows from this formula that
\[P'\Pi-P\Pi=\pm(P'\Pi'-P\Pi')\]
with the upper or lower sign according as \(\Pi\) and \(\Pi'\) \NFolio{MB2}{343}lie on the same half of the hyperbola or on different halves.

\emph{Thus, just as with two reciprocal parabolas}, as is also already known, \emph{when an ellipse and a hyperbola stand in a reciprocal relation of the kind described, each of the two curves is to be taken as the focal line of the other.}

\ShortRule
\SecKey{13-s12}§ 12. \Sp{Lemma}. Any two circles \(k\) and \(k'\) on a sphere are chordal.

\Sp{Proof}. Any straight line \(l\) shares two real or two imaginary points \(A\), \(B\) with the sphere. Now suppose \(l\) is the intersection of the planes of \(k\) and \(k'\). Then \(A\), as a point of the sphere and of the plane of \(k\), is also a point of \(k\) itself, and likewise of \(k'\) itself. In the same way, \(B\) is seen to be a point shared by the circles \(k\), \(k'\). Thus the intersection \(l\) or \(AB\) of the planes of two circles of a sphere is their common radical axis.

\SecKey{13-s13}§ 13. \Sp{Lemma}. Any two chordal circles \(k\) and \(k'\) lie on a sphere.

\Sp{Proof}. The four vertices of two chordal circles lie on one circle (\Go{en-13-s7}{§ 7}, \emph{c}) and so in one plane, and the two vertices of a circle lie on its axis. Thus the axes of \(k\) and \(k'\) lie in one plane, and so they intersect. Let \(O\) be their intersection. Now let \(A\), \(B\) be the two points shared by \(k\) and \(k'\), \(X\) any other point of \(k\), and \(X'\) any other point of \(k'\). Then
\[OA=OB=OX\]
since \(O\) lies on the axis of \(k\), and also
\[OA=OB=OX'\]
since \(O\) likewise lies on the axis of \(k'\). Thus \(k\) and \(k'\) are circles on a sphere with center \(O\) and radius \(OA=OB\).

\Sp{Addition}. If \(K\) denotes the center of \(k\), then \(KA\) is a radius of \(k\), so \(OKA\) is a right angle, and hence \(OA^{2}\), the square of the radius of the sphere, equals \(OK^{2}+KA^{2}\). In this expression for \(OA^{2}\), \(OK^{2}\) is always positive because \(O\) and \(K\) are real points. The sign of \(KA^{2}\), on the other hand, is positive or negative according as \NFolio{MB2}{344}the circle \(k\) is real or imaginary. In the latter case, if \(KA^{2}>OK^{2}\) in absolute value, then \(OA^{2}\) is also negative and the sphere itself is imaginary. This is in the same narrower sense in which we call a circle imaginary here. The sphere has a real center and the square of its radius is negative.

\SecKey{13-s14}§ 14. In \Go{en-13-s8}{§ 8} we started from a sequence of circles in which every two successive circles were chordal and derived a second sequence whose successive circles were also chordal in pairs and which stood in a reciprocal relation to the circles of the first sequence. Using the two preceding lemmas, we can now likewise derive from a sequence of spheres of arbitrary size and position a second sequence of spheres reciprocal to it, so that the third sequence of spheres derived from the second in the same way is identical to the first. To do this, we need only arrange for a sequence of spheres \Go{en-eq-1276-I}{(I)} to precede the first \Go{en-eq-1276-1}{(1)} of those two sequences of circles, and for a sequence of spheres \Go{en-eq-1277-II}{(II)} to follow the second \Go{en-eq-1277-2}{(2)}, such that every two successive spheres of \Go{en-eq-1276-I}{(I)} intersect in the circles of \Go{en-eq-1276-1}{(1)}, and \Go{en-eq-1277-II}{(II)} consists of the spheres drawn through every two successive circles of \Go{en-eq-1277-2}{(2)}.

Indeed, let
\[\EqKey{en-eq-1276-I}\sigma_1,\quad \sigma_2,\quad \sigma_3,\quad \ldots\tag{I}\]
be the given sequence of spheres, subject to no restriction, and
\[\EqKey{en-eq-1276-1}k_{12},\quad k_{23},\quad k_{34},\quad \ldots\tag{1}\]
the sequence of circles shared by \(\sigma_1\) and \(\sigma_2\), \(\sigma_2\) and \(\sigma_3\), and so on. Since the circles \(k_{12}\) and \(k_{23}\) both lie on \(\sigma_2\), they are chordal by the first lemma. Likewise \(k_{23}\) and \(k_{34}\), as two circles of the sphere \(\sigma_3\), are chordal, and so on.

Next let the circles with respect to which \(k_{12}\) and \(k_{23}\), etc., are chordal be, respectively,
\[\EqKey{en-eq-1277-2}k_{123},\quad k_{234},\quad k_{345},\quad \ldots\tag{2}\]
Then, as in \Go{en-13-s8}{§ 8}, every two successive circles of this sequence are also chordal, and by the second lemma a sphere can therefore be drawn through any two successive ones. Let these spheres, determined by \(k_{123}\) and \(k_{234}\), etc., be
\[\EqKey{en-eq-1277-II}\sigma_{1234},\quad \sigma_{2345},\quad \sigma_{3456},\quad \ldots\tag{II}\]
\NFolio{MB2}{345}I claim that if we start with \Go{en-eq-1277-II}{(II)} as the given sequence and derive a new sequence of spheres in the same way, we return to the spheres of the original sequence \Go{en-eq-1276-I}{(I)}. Thus \Go{en-eq-1276-I}{(I)} and \Go{en-eq-1277-II}{(II)} stand in a reciprocal relation.

For the circles shared by \(\sigma_{1234}\) and \(\sigma_{2345}\), \(\sigma_{2345}\) and \(\sigma_{3456}\), \(\ldots\) are the circles \(k_{234}\), \(k_{345}\), \(\ldots\) of sequence \Go{en-eq-1277-2}{(2)}, which are chordal in successive pairs. The circles with respect to which \(k_{234}\) and \(k_{345}\), etc., are chordal form, by the reciprocity between \Go{en-eq-1276-1}{(1)} and \Go{en-eq-1277-2}{(2)}, the sequence \(k_{34}\), \(k_{45}\), \(\ldots\), or \Go{en-eq-1276-1}{(1)}. And the spheres that can be drawn through \(k_{34}\) and \(k_{45}\), etc., are precisely the spheres \(\sigma_4\), \(\sigma_5\), \(\ldots\) of sequence \Go{en-eq-1276-I}{(I)}.

Notice also that to get each sphere in \Go{en-eq-1277-II}{(II)} we need four successive spheres from \Go{en-eq-1276-I}{(I)}, for example \(\sigma_1\), \(..\), \(\sigma_4\) to get \(\sigma_{1234}\). So sequence \Go{en-eq-1277-II}{(II)} contains three fewer spheres than \Go{en-eq-1276-I}{(I)}, and the new sequence to be derived from \Go{en-eq-1277-II}{(II)} contains six fewer spheres than \Go{en-eq-1276-I}{(I)}, since the first three and the last three spheres of \Go{en-eq-1276-I}{(I)} are left out of the new one. To make up this deficit, we need only think of sequence \Go{en-eq-1276-I}{(I)} as cyclic, with its first term following its last. Then \Go{en-eq-1276-1}{(1)}, \Go{en-eq-1277-2}{(2)}, and \Go{en-eq-1277-II}{(II)} are also cyclic, and each cycle has the same number of terms.

\SecKey{13-s15}§ 15. In the special case when the spheres \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), \(\ldots\) are infinitesimal or mere points, \(k_{12}\), \(k_{23}\), \(\ldots\) are the circles that have \(\sigma_1\) and \(\sigma_2\), \(\sigma_2\) and \(\sigma_3\), etc., as their vertices. The circle \(k_{123}\), with respect to which \(k_{12}\) and \(k_{23}\) are chordal, passes through the vertices of those circles, and thus through the points \(\sigma_1\), \(\sigma_2\), \(\sigma_3\). Likewise \(k_{234}\) is the circle drawn through \(\sigma_2\), \(\sigma_3\), \(\sigma_4\), and so on. The sphere \(\sigma_{1234}\) is determined by the two circles \(k_{123}\) and \(k_{234}\), which both contain \(\sigma_2\), \(\sigma_3\) and are therefore chordal. It is consequently the sphere drawn through the four points \(\sigma_1\), \(..\), \(\sigma_4\), and the same can be said of the remaining spheres \(\sigma_{2345}\), etc.

In this special case, \(k_{123}\) is a circle determined by the points \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), so it is independent of the order of those points and could, for example, be written \(k_{132}\). The same holds for the sphere \(\sigma_{1234}\) drawn through \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), \(\sigma_4\). It therefore seems likely that the order will likewise make no difference when \(\sigma_1\), \(\sigma_2\), \(\ldots\) are spheres of finite size.

\NFolio{MB2}{346}Indeed, the circle \(k_{123}\), with respect to which \(k_{12}\) and \(k_{23}\) are chordal, has for its vertices the two points shared by those circles, which we call \(S\) and \(T\). But \(k_{12}\) lies on both \(\sigma_1\) and \(\sigma_2\), and \(k_{23}\) on both \(\sigma_2\) and \(\sigma_3\), so \(S\) and \(T\) both lie on \(\sigma_1\), \(\sigma_2\), \(\sigma_3\). Thus they are the two points shared by the three spheres. These two points are independent of the order in which we consider the three spheres to find them. Hence the circle \(k_{123}\) with vertices \(S\) and \(T\) must also be independent of that order.

\Sp{Addition}. The circle \(k_{123}\) with vertices \(S\) and \(T\) passes through the vertices of every circle drawn through \(S\) and \(T\), and thus also through the vertices of the three circles \(k_{12}\), \(k_{23}\), and \(k_{13}\) in which \(\sigma_1\), \(\sigma_2\), \(\sigma_3\) intersect in pairs. \emph{Thus the six vertices of the three circles in which three spheres intersect lie on a circle whose vertices are the two points (\(S\), \(T\)) shared by the three spheres. The axis of this circle is the common radical axis of the three spheres, its center is the midpoint of the common chord (\(ST\)), and its plane is the plane of centers of the three spheres.}

\SecKey{13-s16}§ 16. It remains to consider the related case of a system of four spheres \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), \(\sigma_4\). They intersect in pairs in the six circles
\[\EqKey{en-eq-1284-1}k_{12},\quad k_{13},\quad k_{14},\quad k_{23},\quad k_{24},\quad k_{34}\tag{1}\]
and taking the four spheres three at a time gives the four circles
\[\EqKey{en-eq-1284-2}k_{123},\quad k_{124},\quad k_{134},\quad k_{234}\tag{2}\]
of which \(k_{123}\) has as its vertices the two points shared by the three spheres \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), and therefore (\Go{en-13-s15}{§ 15}, Addition) passes through the vertices of the three circles \(k_{12}\), \(k_{13}\), \(k_{23}\), and so on. Any two of these four circles \Go{en-eq-1284-2}{(2)} are chordal. For example, \(k_{123}\) and \(k_{234}\) are chordal because they both contain the vertices of \(k_{23}\). A sphere can therefore be drawn through any two of the four circles \Go{en-eq-1284-2}{(2)}. This gives six spheres in all, which are all identical.

For \(k_{123}\) passes through the vertices of \(k_{12}\), \(k_{13}\), \(k_{23}\), and \(k_{234}\) passes through the vertices of \(k_{23}\), \(k_{24}\), \(k_{34}\), so the sphere \(\sigma_{1234}\) determined by \(k_{123}\) and \(k_{234}\) contains the vertices of \(k_{12}\), \(k_{13}\), \(k_{23}\), \(k_{24}\), \(k_{34}\). Thus it also contains the circles \(k_{124}\) and \(k_{134}\), since the four vertices of \(k_{12}\) and \(k_{24}\) more than suffice to determine the former, as do the four vertices of \(k_{13}\) and \(k_{34}\) for the latter. The four circles \Go{en-eq-1284-2}{(2)} therefore lie on a single sphere \(\sigma_{1234}\), which \NFolio{MB2}{347}is identical to the six spheres we just considered. This proves that the sphere \(\sigma_{1234}\) is independent of the order in which the spheres \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), \(\sigma_4\) are taken.

\Sp{Additions}. \emph{a}) The vertices of the six circles \Go{en-eq-1284-1}{(1)} lie in pairs on the six edges of the tetrahedron whose vertices are the centers of the four spheres \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), \(\sigma_4\) and whose edges are therefore the lines of centers of these spheres taken in pairs. For the vertices of the circle \(k_{12}\) shared by the spheres \(\sigma_1\) and \(\sigma_2\) lie along the line of centers of these spheres, which is the axis of \(k_{12}\), and so on. For this reason, and because the vertices of \(k_{12}\), \(k_{23}\), \(k_{13}\) lie on \(k_{123}\), and so on, we can say that the sphere \(\sigma_{1234}\) cuts the edges of that tetrahedron at the vertices of the circles \Go{en-eq-1284-1}{(1)} and its faces along the circles \Go{en-eq-1284-2}{(2)}.

\emph{b}) Since the vertices of the circle \(k_{12}\) shared by the spheres \(\sigma_1\) and \(\sigma_2\) are symmetric about the circle's plane, this plane passes through the center of the sphere \(\sigma_{1234}\), which contains those vertices. The same holds for the planes of the other circles \Go{en-eq-1284-1}{(1)}, and this gives us the theorem that follows.

\emph{The planes of the six circles shared in pairs by four spheres intersect at a point. And this point is also the center of a sphere that can be drawn through the twelve vertices of the six circles.}

The first part of this theorem is already known, and there is a familiar, very simple proof using the properties of the powers of a point with respect to spheres and with respect to circles whose planes contain it. The second part is also very easy to prove using the same principle. For by the first part, the powers of the center of \(\sigma_{1234}\) with respect to the four spheres \(\sigma_1\), \(\sigma_2\), \(\sigma_3\), \(\sigma_4\) and to their six intersections, the circles \Go{en-eq-1284-1}{(1)}, are all equal. So the powers of the same center with respect to the vertices of the circles \Go{en-eq-1284-1}{(1)}, viewed as infinitesimal spheres, must have that same value, since these circles can also be viewed as the intersections of the latter spheres. Now the power of a point with respect to an infinitesimal sphere equals the square of the distance of the point from the sphere; hence, etc.

\selectlanguage{english}\frenchspacing
\UnitStart{14}{No. 14}{14. On the Law of Symmetry of Crystals and the Application of This Law to the Classification of … (1849)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~1 (1849). \emph{Gesammelte Werke}~II (1886), pp.~349--360}
\PaperTitle{\NFolio{MB2}{349}On the Law of Symmetry of Crystals and the Application of This Law to the Classification of Crystals into Systems.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1849, vol. 1, p. 65--75\Fn{Reprinted in \emph{Crelle}'s Journal für die reine und angewandte Mathematik, vol. 43 (1852).}.]}
\SecKey{14-s1}\NFolio{MB2}{351}§ 1. Two fundamental laws govern all crystal formation, \Sp{the law of rational ratios} and \Sp{the law of symmetry}.

Suppose \(A\), \(B\), \(C\), \(D\) are the vertices of a pyramid whose faces are parallel to four faces of a crystal, and the three edges \(DA\), \(DB\), \(DC\) issuing from one vertex, say \(D\), or their extensions, are cut at \(A'\), \(B'\), \(C'\) by a plane parallel to a fifth face of the crystal. The first law says that the values of the ratios
\[DA:DA',\quad DB:DB',\quad DC:DC'\]
are proportional to integers\Fn{From \emph{Miller}, in his \emph{Treatise on Crystallography}, Cambridge 1839, art. 2.}.

Take three faces of a crystal that are not parallel to one and the same straight line and draw planes \(DBC\), \(DCA\), \(DAB\) parallel to them through a point \(D\) chosen anywhere. Take these planes as coordinate planes, and thus their intersections \(DA\), \(DB\), \(DC\) as coordinate axes. Now call the parts \(DA\), \(DB\), \(DC\) of these axes that extend from their common intersection \(D\) to their intersections \(A\), \(B\), \(C\) with any fourth plane \(ABC\) the \Sp{parameters} of that fourth plane. The law of rational ratios can then also be expressed by saying \emph{that the ratios between the ratios of the parameters of any fourth face of the crystal to the corresponding parameters of any fifth face are always rational.}

The relation this gives between any five faces of a crystal is quite remarkable from a purely geometric point of view. Take four planes, no three of which are parallel to one and the same straight line. Let the three lines of intersection \(DA\), \(DB\), \(DC\) issuing from one of the \NFolio{MB2}{352}four points \(D\) at which triples of these planes intersect be cut by the fourth plane at \(A\), \(B\), \(C\) and by a fifth at \(A'\), \(B'\), \(C'\). If the two ratios between the three ratios
\[DA:DA',\quad DB:DB',\quad DC:DC'\]
are rational, call the fifth plane \(A'B'C'\) \Sp{arithmetically derivable} from the first four. Further, add several other planes to the first four, one at a time, so that each new plane is parallel to two lines of intersection of the planes already present. Call each new plane \Sp{geometrically derivable} from the first four. Then it can be shown that every plane arithmetically derivable from the first four is also geometrically derivable from them and, conversely, that every geometrically derivable plane is also arithmetically derivable. It can also be shown that if, for a system of five or more planes, the rest are derivable from some four of them, then the remaining planes can also be derived from any four other planes of the system, provided no three of those four are parallel to one and the same straight line. In particular, given any four faces of a crystal, no three of them parallel to the same straight line, we can find a plane parallel to any fifth face of the crystal without using compass and ruler. Simply add a number of new planes, each parallel to two lines of intersection of the planes already present. We can always arrange this operation so as to end with a plane parallel to that fifth face.

The preceding propositions follow easily from my studies of ``geometric nets'' in the ``Barycentrischen Calcul''\Fn{Baryc. Calcul, part II, chapter 6.}, studies that I then took for purely geometric speculations, without the least inkling of how closely they are connected with a principal property of all crystals. \emph{Grassmann} was the first to call attention to this, in his \emph{Die Wissenschaft der extensiven Grösse oder die Ausdehnungslehre} (Leipzig, 1844, cf. p. 262 ff. in the place cited).

\SecKey{14-s2}§ 2. The textbooks of crystallography express the other fundamental law of all crystal formation, \emph{the law of symmetry}, \NFolio{MB2}{353}less precisely than the law of rational ratios. Nevertheless, this second principle too can be expressed in a single statement that applies equally to all crystals. To do so, however, I must first say a few things about symmetric figures in general.

A figure is to be called \Sp{symmetric} (in the broader sense) if it can be put in a correspondence of equality and similarity with an equal and similar figure in more than one way.

Plane figures, the only ones we will consider at first, can always be superposed on equal and similar figures. We will therefore call a plane figure symmetric if it can be superposed on an equal and similar figure in more than one way. For example, suppose
\[AB=ab,\quad BC=bc,\quad CA=ca\]
so that \(ABC\) and \(abc\) are two equal and similar triangles. If one, and hence the other, is scalene, they can be superposed in only one way, with \(A\) coinciding with \(a\), \(B\) with \(b\), and \(C\) with \(c\). Thus a scalene triangle is an unsymmetric figure. If instead
\[AB=AC\]
and hence \(ABC\), and therefore \(abc\), is an isosceles triangle, then \(abc\) can be superposed on both \(ABC\) and \(ACB\). But if the triangles are equilateral, there are six superpositions, those of \(abc\) with \(ABC\), \(BCA\), \(CAB\) and with \(CBA\), \(ACB\), \(BAC\).

If a figure can be put in a correspondence of equality and similarity with another in \(n\) (\(>1\)) distinct ways, we will call it symmetric with the number \(n\). Thus an isosceles triangle is symmetric with the number 2, and an equilateral triangle with the number 6. The latter therefore has three times the degree of symmetry of the former. Just as for a triangle, or a system of three points, any system of still more points has the highest degree of symmetry possible for it when the points are the vertices of a regular polygon. The number that expresses this degree is twice the number of points, as it is for the triangle. For example, if \(A\), \(B\), \(C\), \(D\) and \(a\), \(b\), \(c\), \(d\) are the successive vertices of two squares of the same size, then \(abcd\) can be superposed on
\[\begin{array}{llll} ABCD, & BCDA, & CDAB, & DABC,\\ DCBA, & ADCB, & BADC, & CBAD \end{array}.\]

\NFolio{MB2}{354}Adding a fifth point \(E\) in the plane of the regular quadrilateral \(ABCD\) generally destroys the symmetry. For in general a figure \(abcde\) equal and similar to \(ABCDE\) can be superposed on it in only one way. But we can restore the symmetry lost by adding \(E\) by adding seven more points \(F\), \(G\), \(H\), \(I\), \(K\), \(L\), \(M\) in the plane of \(ABCDE\). They are the points on which the point \(e\) of the figure \(abcde\) falls when the square \(abcd\) is superposed on the square \(ABCD\) in the seven remaining ways (cf. \Go{en-fig-MB2_354.1}{Fig. 1}). For if we also add seven new points \(f\), \(g\), \(h\), \(i\), \(k\), \(l\), \(m\) to the figure \(abcde\), so that the figure \(a\), \(b\), \(\ldots\), \(m\) is equal and similar to \(A\), \(B\), \(\ldots\), \(M\), then whenever the two squares \(ABCD\) and \(abcd\) are superposed in one of the eight ways, the eight points \(e\), \(\ldots\), \(m\) likewise coincide with the eight points \(E\), \(\ldots\), \(M\), only each time in a different order. So just like the square \(ABCD\), the added figure \(E\ldots M\) and the figure \(A\ldots M\) made up of the two are each symmetric with the number 8.

\Figs{\OneFig{MB2_354.1}{1}}
Let us call the regular quadrilateral we started from the \emph{fundamental figure}, and the figure of eight points that arose by choosing an arbitrary point \(E\) in its plane an \emph{associated figure} of the fundamental figure. It is easy to see that an associated figure can be constructed in the same way for any other symmetric figure, that the position of one of its points is arbitrary, and that the number of its points is the number with which the fundamental figure is symmetric. Thus, if the fundamental figure is a regular \(n\)-gon, as we will suppose in what follows, the associated figure consists of \(2n\) points. For, as we can already see from \Go{en-fig-MB2_354.1}{Fig. 1}, it is made up of two equal regular \(n\)-gons that have the same center as the fundamental \(n\)-gon and whose sides depart from being parallel to the sides of the fundamental figure by equal angles in opposite directions.

If the fundamental figure is a system of just two points, or a digon, for which the distinction between regular and irregular \NFolio{MB2}{355}disappears, then the associated figure has four points. They can be defined as the four vertices of a rectangle whose center is the midpoint of the fundamental figure and two of whose opposite sides are bisected at right angles by the line joining the two points of the fundamental figure.

If the fundamental figure consists of just one point, then by analogy with the preceding case we are to take the associated figure to consist of two points, with the point of the fundamental figure midway between them.

We need only recall that for certain choices of the first, arbitrary point of a figure associated with any fundamental figure, the points of the associated figure coincide in pairs, so their number is reduced to half the one given above. All these points can also coincide in a single point, namely the center of the fundamental figure.

\SecKey{14-s3}§ 3. By the law of duality, what we have just said about symmetric systems of points in a plane also holds in full for systems of straight lines that do not lie in a plane and intersect at a point \(O\). The vertices of a perfectly symmetric figure in a plane, or of a regular plane polygon, can be defined as a system of points in a plane, all at the same distance from a certain other point of the plane, the center of the figure, and such that, taken in a certain order, each is as far from the next and the last as far from the first. In the same way, a system of straight lines through a point \(O\) is to be called perfectly symmetric if all the lines make equal angles with another line through \(O\), the midline of the system, and if they can be taken in an order such that the angles each makes with the next and the last with the first are all equal. Further, a regular \(n\)-gon can be superposed on an equal one in \(2n\) ways, and an arbitrary point added in the plane of one then generates in the plane of the other an associated figure of \(2n\) points, symmetric with the number \(2n\), with the other polygon as its fundamental figure. Likewise, a perfectly symmetric system of \(n\) lines in space that intersect at a point \(O\) can be superposed on another equal system in \(2n\) ways. With an arbitrary line through \(O\) added to the first, it generates an associated \NFolio{MB2}{356}figure symmetric with the number \(2n\), consisting of \(2n\) lines through the common intersection of the \(n\) lines of the other system.

To picture this more clearly, erect a perpendicular to the plane of a regular polygon, say an equilateral triangle \(ABC\), at its center \(M\). Then the three lines joining an arbitrary point \(O\) of this perpendicular to \(A\), \(B\), \(C\), imagined extended indefinitely in both directions, form a figure in space that is symmetric with the number 6 and has \(OM\) as its midline (cf. \Go{en-fig-MB2_356.2}{Fig. 2}). Indeed, label the points of another, equal figure corresponding to \(A\), \(B\), \(C\), \(M\), \(O\) by \(a\), \(b\), \(c\), \(m\), \(o\). In three superpositions of the two figures, \(om\) coincides with \(OM\) and \(a\), \(b\), \(c\) with \(A\), \(B\), \(C\), with \(B\), \(C\), \(A\), and with \(C\), \(A\), \(B\), in that order. In the other three superpositions \(om\) coincides with \(OM'\) and \(a\), \(b\), \(c\) with \(C'\), \(B'\), \(A'\), with \(A'\), \(C'\), \(B'\), and with \(B'\), \(A'\), \(C'\), in that order. Here \(M'\), \(A'\), \(B'\), \(C'\) are points on the lines \(OM\), \(OA\), \(OB\), \(OC\) extended beyond \(O\) so that \(O\) is the common midpoint of \(MM'\), \(AA'\), \(BB'\), \(CC'\). Finally, it is immediately clear that if the six points \(F\), \(G\), \(H\), \(I\), \(K\), \(L\) in the plane \(ABC\) form a figure associated with this triangle, then the system of six lines \(OF\), \(OG\), \(\ldots\), \(OL\) is a figure associated with the three lines \(OA\), \(OB\), \(OC\) as its fundamental figure. The analogous statement holds for fundamental figures made up of more or fewer than three lines. If the fundamental figure is a single line \(g\), the associated figure consists of two lines that intersect at a point of \(g\) and lie in a plane with \(g\) in such a way that \(g\) bisects the angle they make.

\Figs{\OneFig{MB2_356.2}{2}}
The observation made about symmetric figures of points in a plane also holds here. In certain special cases the lines of the associated figure coincide in pairs, or they may all coincide with the midline of the fundamental figure.

\SecKey{14-s4}§ 4. With the help of what we have just said about symmetric figures, it will now be easy to express in a definite law the symmetry that \NFolio{MB2}{357}appears in almost all crystal formations.

Setting aside, here and in what follows, the so-called hemihedral forms and twin crystals, which are better treated as exceptions, the faces of a fully formed crystal are parallel in pairs. Moreover, every such crystal has a \Sp{center}, that is, a point midway between each pair of parallel faces. A straight line drawn through the center, perpendicular to one face and hence also to its parallel face, is to be called the \Sp{carrier} of the two faces. All the carriers of a crystal thus form a system of straight lines intersecting at one point, the center of the crystal. This point bisects the part of each carrier between the two faces it carries.

Now there are crystals whose arrangement of carriers shows no symmetry at all. The other possibility is precisely the law of symmetry we have yet to state. \emph{The carriers of all the faces of a crystal can be collected into one, two, or more groups, each of which is a figure associated with one and the same perfectly symmetric fundamental figure.} In keeping with the preceding discussion, the lines that make up this fundamental figure are likewise to be thought of as passing through the center of the crystal. The number of these lines can only be one of the five numbers 1, 2, 3, 4, or 6. The numbers 5, 7, 8, and any larger number can be shown to conflict with the law of rational ratios. Only five fundamental figures are therefore possible. For each of them we also find crystals in nature, so we are naturally led to classify crystals into as many classes or systems according to their different fundamental figures. This classification, however, is already known. It agrees completely with the classification established by \Sp{Weiss} and accepted up to now, as the following table shows.
\[\begin{array}{c|c|c|c|l} \hline \text{F.F.} & \text{Car.} & \text{Fa.} & \text{Ang.} & \text{Systems}\\ \hline\hline \text{---} & 1 & 2 & \text{---} & \text{Triclinohedral or tetraprismatic system}\\ 1 & 2 & 4 & 180^{\circ} & \text{Monoclinohedral or hemiprismatic system}\\ 2 & 4 & 8 & 90 & \text{Rhombic or prismatic system}\\ 3 & 6 & 12 & 60 & \text{Rhombohedral system}\\ 4 & 8 & 16 & 45 & \text{Tetragonal or pyramidal system}\\ 6 & 12 & 24 & 30 & \text{Hexagonal system} \end{array}\]

\NFolio{MB2}{358}The F.F. column contains the possible numbers of lines of the fundamental figure. The numbers in the Car. and Fa. columns indicate how many carriers and faces each group belonging to the corresponding fundamental figure consists of, in general and at most. The Ang. column is explained below. The last column gives the names of the various systems, starting with the one that has no fundamental figure, so that the carriers and their pairs of faces are considered individually.

\SecKey{14-s5}§ 5. There is one more system to add to those just enumerated, one that surpasses them all in symmetry. It arises from a fundamental figure of three straight lines, or four if we prefer, which have a particularly remarkable arrangement. As we saw, a fundamental figure of three or four lines is in general congruent to an equal figure in only six or eight ways, respectively. If, however, we take as the fundamental figure the three lines joining the centers of opposite faces of a cube or the four lines joining opposite vertices of the cube, there are twenty-four congruences. The reason is that a cube can be superposed on an equal cube in six times four ways, with the three and the four lines of one cube always superposed on the corresponding three and four lines of the other. Any further straight line drawn arbitrarily through the center of the cube takes, in general and at most, 24 distinct positions in these 24 superpositions. So it is clear that a figure associated in the sense defined above with the fundamental figure we have now chosen consists of 24 lines, and hence that for a crystal having such a fundamental figure, in general and at most, a group contains 24 carriers along with the 48 faces they carry. The system that includes such crystals is called \Sp{tessular}, or sometimes the \Sp{regular} system par excellence, or \Sp{octahedral}, since the three lines joining opposite vertices of an octahedron and the four lines joining centers of opposite faces form figures identical to the preceding fundamental figures of three and four lines.

It can now be shown that, apart from the arrangement just explained, no other special choice for the relative \NFolio{MB2}{359}position of the 2, 3, 4, or 6 lines that can form the fundamental figure of a crystal gives that figure a higher degree of symmetry and at the same time generates an associated figure distinct from the preceding ones and consistent with the law of rational ratios. And so, if the theory is based on the law just mentioned and on the law of symmetry as stated above, it too gives exactly as many crystal systems as are found in nature.

There are seven of these systems. First comes the one with no symmetry at all in the arrangement of its carriers. Then there are five systems with a fundamental figure of 1, 2, 3, 4, or 6 lines and associated figures of 2, 4, 6, 8, or 12 carriers respectively. Last is the system called regular par excellence. But we can, as is usually done, count the two systems whose fundamental figures have three and six lines as one, either by treating the groups of faces of the former as hemihedral forms of the latter, or by treating each group of faces of the latter, as \emph{Miller} does, as made up of two groups of the former. This reduces the number of systems to six\Fn{Another system that several crystallographers include is the so-called \emph{diclinohedral} system. I note that the crystals that belong to it, which so far have been observed only as rarities, can also be counted in the triclinohedral system, with two carriers intersecting at right angles. This, together with the law of rational ratios, does make a symmetry possible, though it is limited to the carriers in the plane of those two carriers, and its fundamental figure is one of those two carriers itself. As with the diclinohedral system, there could be a few other systems in which only the carriers in a certain plane show symmetry, with respect to a fundamental figure consisting of two lines meeting at right angles or three lines meeting at angles of \(60^{\circ}\), all lying in the same plane.}. We could call them, at least more simply than before, the \emph{irregular} or \emph{pre-first}, the \emph{first, second, third, fourth}, and the \emph{regular} system, with the four middle ones named for the numbers of lines in their fundamental figures. A further advantage would be that for each of the four middle systems its number, multiplied by four, would at the same time give the number of faces generally to be counted in each of its groups or forms.

\SecKey{14-s6}§ 6. We can also take the fundamental figures to consist, in place of the 1, 2, 3, 4, or 6 straight lines used above, \NFolio{MB2}{360}of as many planes drawn through the center of the crystal. If there are more than two, they intersect along one and the same straight line, and if there is more than one, they meet at equal angles, namely at angles of \(90^{\circ}\), \(60^{\circ}\), \(45^{\circ}\), or \(30^{\circ}\). With respect to each plane of the fundamental figure the carriers of any one group fall into pairs, each symmetric about that plane. This is very easy to illustrate by setting two plane mirrors against one another at an angle of \(180^{\circ}\), \(90^{\circ}\), \(60^{\circ}\), \(45^{\circ}\), or \(30^{\circ}\). See the Ang. column in the table above. The mirror planes themselves and the images they form of themselves are the planes of the fundamental figure. Hold a rod between the mirrors so that it meets their common boundary line, and it and its mirror images will show the carriers of a group. You will see only the half of each carrier that lies on one side of the center of the crystal, which is the point where the rod meets the common boundary of the mirrors. If you place the part of a crystal between two successive planes of the fundamental figure between the two mirror planes inclined at the same angle, you will think you see the whole crystal. Likewise, you will see all 24 carriers that belong to a group of the regular system if you set up three mirrors at angles of \(90^{\circ}\), \(60^{\circ}\), and \(45^{\circ}\), then hold a rod inside the resulting pyramid so as to touch its apex. A plane triangle whose vertices lie in the edges of the pyramid gives the appearance of a so-called forty-eight-faced polyhedron. In the special cases where the plane of the triangle is perpendicular to the corresponding edge of a dihedral angle of \(90^{\circ}\), \(60^{\circ}\), or \(45^{\circ}\), it gives the appearance of a rhombic dodecahedron, an octahedron, or a cube.

\emph{Apart from the forms already mentioned, then, we can say briefly that crystals are kaleidoscopic figures, and the system to which a crystal belongs is determined by the angle between the mirrors of the kaleidoscope.}

\selectlanguage{english}\frenchspacing
\UnitStart{15}{No. 15}{15. On Symmetric Figures (1851)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~3 (1851). \emph{Gesammelte Werke}~II (1886), pp.~361--372}
\PaperTitle{\NFolio{MB2}{361}On Symmetric Figures.}
\Center{[Berichte über die Verhandlungen der Königl Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1851, vol. 3, p. 19--28\Fn{Reprinted in \emph{Crelle}'s Journal für die rein und angewandte Mathematik, vol. 44 (1852).}.]}
\NFolio{MB2}{363}Since giving my report ``über das Gesetz der Symmetrie der Krystalle und über die Anwendung dieses Gesetzes auf die Eintheilung der Krystalle in Systeme'' in the summer of 1849\Fn{Cf. p. 349 ff. of the present volume.}, I have returned several times to the symmetry of geometric figures in general. I now intend to give a brief account of part of what I have found. First, though, I want to mention that at the same time as that report, Mr. \emph{Bravais} in Paris published a very thorough memoir on the same subject, written in a genuinely geometric spirit\Fn{\emph{Mémoire sur les polyèdres de forme symétrique; par M. A. Bravais, professeur à l'école polytechnique.}\Qm{24} [\emph{Extrait du journal de mathématiques pures et appliquées tome XIV.} 1849.]}\Qt{24}{``Memoir on polyhedra of symmetric form, by Mr. A. Bravais, professor at the École Polytechnique. [Offprint from the Journal de mathématiques pures et appliquées, volume XIV. 1849.]''}. This was of use to me in my later investigations, particularly for the figures he calls \emph{polyèdres symétriques sphéroédriques}\Qm{25}\Qt{25}{``spherohedral symmetric polyhedra''}.

\ShortRule
\SecKey{15-s1}§ 1. Just as every magnitude is equal to itself, so every figure is equal and similar to itself. But there are figures that are equal and similar to themselves in more than one way, and these are to be called \Sp{symmetric}\Fn{Or, as I put it earlier, a figure is to be called symmetric if it can be put in a correspondence of equality and similarity with an equal and similar figure in more than one way. ``Ueber das Gesetz der Symmetrie der Krystalle u. s. w.,'' in the place cited. \NPar Mr. \emph{Bravais} specifies the nature of symmetry by the following definitions. \NPar \emph{I. Je nommerai \Sp{centre de symétrie} d'un polyèdre, un point \(\mathrm{C}\), tel, qu'en le joignant à un sommet quelconque \(\mathrm{S}\) du polyèdre, et prolongeant \(\mathrm{SC}\) d'une}\Qm{26} \emph{quantité égale à elle-même, le point \(\mathrm{s}\) ainsi obtenu soit aussi un sommet du polyèdre.} \NPar \emph{II. Je nommerai \Sp{axe de symétrie} d'un polyèdre, une droite \(\mathrm{AB}\), telle, qu'en faisant tourner le polyèdre d'un angle (une partie aliquote de \(360^{\circ}\)) autour de \(\mathrm{AB}\), les nouveaux lieux des sommets coincident avec les anciens.}\Qm{27} \NPar \emph{III. Je nommerai \Sp{plan de symétrie} du polyèdre un plan, tel, qu'en, abaissant d'un sommet quelconque \(\mathrm{S}\) une perpendiculaire sur ce plan, et la prolongeant d'une quantité égale à alle-même, l'extrémité \(\Sigma\) ainsi obtenue soit aussi un sommet du polyèdre.}\Qm{28} \NPar \emph{IV. Nous pouvons maintenant définir .. un \Sp{polyèdre symétrique}, celui qui possédera, soit un centre de symétrie, soit un ou plusieurs axes de symétrie, soit un ou plusieurs plans de symétrie.}\Qm{29} \NPar Mr. \emph{Bravais}'s paper gives no indication of what prompted him to put forward these different criteria of symmetry with respect to a point, a straight line, and a plane. The following, however, will show that these criteria all spring from my definition of symmetry as their common source, and that every figure called symmetric by Mr. \emph{Bravais} is symmetric by my definition too, and conversely.}\Qt{26}{``I will call a point \(\mathrm{C}\) a center of symmetry of a polyhedron if, on joining it to any vertex \(\mathrm{S}\) of the polyhedron and extending \(\mathrm{SC}\) by its own length, the point \(\mathrm{s}\) so reached is also a vertex of the polyhedron.''}\Qt{27}{``I will call a straight line \(\mathrm{AB}\) an axis of symmetry of a polyhedron if, on rotating the polyhedron about \(\mathrm{AB}\) by an angle that is an aliquot part of \(360^{\circ}\), the new positions of the vertices coincide with the old ones.''}\Qt{28}{``I will call a plane a plane of symmetry of the polyhedron if, on dropping a perpendicular from any vertex \(\mathrm{S}\) onto the plane and extending it by its own length, the endpoint \(\Sigma\) so reached is also a vertex of the polyhedron.''}\Qt{29}{``We can now define .. a symmetric polyhedron as one with a center of symmetry, one or more axes of symmetry, or one or more planes of symmetry.''}.

\NFolio{MB2}{364}Two figures are called \Sp{equal and similar} if to every point of the one figure there corresponds a point of the other in such a way that the distance between any two points in one figure equals the distance between the two corresponding points in the other.

To say that two systems of points
\[A,B,C,D,E\text{ and }M,N,O,P,Q\]
are equal and similar, with letters in the same position in the two rows, so \(A\) and \(M\), \(B\) and \(N\), \(C\) and \(O\), etc., denoting corresponding points, we will write the equation
\[ABCDE=MNOPQ\]
or better still
\[\begin{aligned} &ABCDE\\ =&MNOPQ, \end{aligned}\]
since in the latter form the corresponding points stand one above the other, making it much easier than in the first form to see which points of the two systems correspond. For example, from the latter form we see at a glance that the lines \(BD\) and \(NP\) have equal lengths and the angles \(ACE\) and \(MOQ\) are equal. We also see that according as the points \(A\) and \(B\) lie on the same or different sides of the plane \(CDE\), so too \(M\) and \(N\) lie on the same or different sides of the plane \NFolio{MB2}{365}\(OPQ\), and likewise for whatever else follows from the notion of equality and similarity.

The order in which the letters of one of the two rows, say the upper row, are written is of course entirely arbitrary, provided we put under each letter the corresponding one from the other row. So instead of
\[\begin{aligned} &ABCDE\\ =&MNOPQ \end{aligned}\]
we can, for example, write
\[\begin{aligned} &BEADC\\ =&NQMPO. \end{aligned}\]
Put another way, if we simply call any two letters one above the other in the equation a \Sp{pair}, the pairs can be reordered at will. All letters that were in one row at first must still be in one row afterwards.

\SecKey{15-s2}§ 2. With this established, we can always express the symmetry of a system of points by an equation, according to the definition of symmetric figures given above. We take the letters denoting the points of the system in an arbitrary order and set that ordering equal to another ordering of the same letters, for example
\[\begin{aligned} &ABC\\ =&CBA \end{aligned}\text{ or }\begin{aligned} &ABC\\ =&CAB. \end{aligned}\]

From the first of these two equations we would get only
\[AB=CB\]
while from the second we would get
\[AB=CA=BC.\]
The triangle \(ABC\) would thus be isosceles in the first case, with \(B\) as its apex, and equilateral in the second. Both triangles, however, are by definition symmetric figures.

To see what kinds of symmetric figures are possible on this basis, let us first arrange the various pairs in an equation, whose order is arbitrary in itself, according to this rule. Wherever possible, make each pair immediately followed by the pair whose upper letter is the same as the lower letter of the preceding \NFolio{MB2}{366}pair. Starting from any pair of the equation, we continue in this way until we reach the pair whose lower letter is the same as the upper letter of the starting pair. If there are any pairs left in the equation, we can again choose any one of them as the next pair. From this new starting pair we proceed by the same rule until we reach the pair whose lower letter is identical to the upper letter of the new starting pair, and repeat the process until all pairs of the equation have been used. In the special case where the lower letter is the same as the upper in one or several pairs, since no letter can occur more than once in either row, such a pair determines no further continuation, and we can take any of the remaining pairs as the next.

Once rearranged in this way, the equation consists of one or more groups of pairs, in each of which the first pair depends on the last in the same way as each of the others depends on the one immediately preceding it. I will therefore call such groups \Sp{periods} and distinguish them by the number of pairs they contain as \emph{one-term, two-term, three-term,} and so on.

For example, the two equations above for the isosceles and equilateral triangles, when arranged in periods, become
\[\begin{aligned} &ACB\\ =&CAB, \end{aligned}\quad \begin{aligned} &ACB\\ =&CBA. \end{aligned}\]
The first consists of a two-term period and a one-term period, the second of a three-term period.

In the same way the equation
\[\begin{aligned} &ABCDEFG\\ =&FGBCEAD \end{aligned}\]
becomes
\[\EqKey{en-eq-1331-1}\begin{aligned} &AFCBGDE\\ =&FABGDCE \end{aligned}\tag{1}\]
and thus splits into a two-term period, a four-term period, and a one-term period.

\SecKey{15-s3}§ 3. Arranging an equation in periods also opens the way to determining more precisely the shape of the system of points it contains.

\NFolio{MB2}{367}Let us first assume that the equation consists of only \Sp{one} period.

If the period has one term, then the equation expresses only the law of identity, as in
\[A=A.\]
Likewise, an equation with a two-term period, such as
\[AB=BA\]
is always satisfied, whatever the positions of \(A\) and \(B\). As we have already seen, the equation with a three-term period gives an equilateral triangle. For periods of four or more terms, we must distinguish constructions confined to a plane from constructions in space at large. In the first case, constructing an equation with a period of \(n\) terms, such as
\[\begin{aligned} &ABCD\ldots MN\\ =&BCDE\ldots NA, \end{aligned}\]
gives an ordinary regular \(n\)-gon. For the equation gives
\[AB=BC,\quad BC=CD,\quad \text{etc.}\]
and
\[ABC=BCD,\quad BCD=CDE,\quad \text{etc.}\]
so that the sides of the \(n\)-gon \(AB\ldots N\) are all equal, and so are its angles.

The same regular \(n\)-gon also satisfies the equation if the construction is in space. And in that case it is the only figure that satisfies the equation whenever \(n\) is odd. If \(n\) is even, however, another construction is possible. Draw a regular \(n\)-gon \(A'B'C'\ldots M'N'\) in a plane, and at its vertices erect perpendiculars \(A'A\), \(B'B\), \(C'C\), \(\ldots\), \(N'N\) of equal length on alternate sides of the plane, so that \(A\), \(C\), \(E\), \(..\), \(M\) lie on one side and \(B\), \(D\), \(F\), \(\ldots\), \(N\) on the other. The resulting nonplanar figure \(ABC\ldots N\) also satisfies the equation and could likewise be called a regular polygon, since it shares the principal property of an ordinary regular polygon that any two diagonals spanning the same number of sides, such as \(AD\) and \(BE\), are equal in length. Such a nonplanar regular polygon \(AB\ldots MN\) has the peculiarity that it cannot be superposed on the figure \(BC..NA\) with \(A\) falling on \(B\), \(B\) on \(C\), and so on.

\NFolio{MB2}{368}One further, special way of constructing the equation is possible when the even number \(n\) is twice an odd number, and so is 6, 10, 14, etc. To show this here only for \(n=6\), construct a regular triangle \(A'B'C'\) and, as before, erect the equal perpendiculars \(A'A\), \(B'B\), \(C'C\), \(A'D\), \(B'E\), \(C'F\) alternately above and below the plane of the triangle, imagining the plane horizontal. The resulting figure \(ABCDEF\) likewise satisfies the equation
\[\begin{aligned} &ABCDEF\\ =&BCDEFA \end{aligned}\]
and for the same reason as before is to be called a regular hexagon in the broader sense.

\SecKey{15-s4}§ 4. Let us now proceed to the construction of an equation containing more than one period, under the simplifying assumption that no two points of the equation coincide in the construction. When two rows containing the same letters in different orders are equated, it will usually happen that two or more points have to coincide in the construction of the equation. For example, to construct the equation marked \Go{en-eq-1331-1}{(1)} above in a plane, we would either have to put \(A\) and \(F\) at different points with \(C\), \(B\), \(G\), \(D\), \(E\) all together halfway between \(A\) and \(F\), or draw a square \(CBGD\) at whose center \(A\), \(F\), \(E\) would coincide. Now since letting one or more further points coincide with a point of a figure does not change the figure, I will at the same time indicate what an equation must be like so that we need not let two or more differently designated points coincide.

1) If the equation is to be constructed on a straight line, all periods must have two terms, apart from one that may have one term. To construct it, take the two points of each two-term period at equal distances on opposite sides of one and the same point on the line. If there is a one-term period, place its point at this same point. Indeed, beyond making each point correspond to itself, there is only one further way in which a system of points on a straight line can be \NFolio{MB2}{369}equal and similar to itself. If \(A\), \(B\), \(C\), \(D\), \(E\) denote the points of the system in the order they follow along the line, they correspond respectively to \(E\), \(D\), \(C\), \(B\), \(A\). This gives for the symmetry of the system the equation
\[\begin{aligned} &ABCDE\\ =&EDCBA, \end{aligned}\]
or, arranged in periods,
\[\begin{aligned} &AEBDC\\ =&EADBC, \end{aligned}\]
an equation made up of two two-term periods and one one-term period. At the same time the particular equations
\[ACE=ECA\text{ and }BCD=DCB\]
that follow from it tell us that \(C\) is the common midpoint of \(AE\) and \(BD\).

2) If the equation is to be constructed in a plane, one period may have one term, but all the others must have the same number of terms. Call this common number \(n\). Then each of these periods gives a regular \(n\)-gon of arbitrary size, and the sole restriction on the relative positions of these \(n\)-gons is that they have a common center, which is also the position of the point of the one-term period.

In the special case \(n=2\), there is another construction in addition to the one just described. Take the straight lines, or digons, that join the two points in each of the different two-term periods. In the plane they can be positioned either so that their midpoints coincide, as in the preceding construction, or so that one and the same straight line bisects them all at right angles. In the latter case there can be any number of one-term periods in the equation, with their points placed anywhere on the bisecting line.

3) If an equation is to be constructed in space, then apart from the one- and two-term periods, all the other periods must have the same number of terms\Fn{However, if \(n\) is an odd number (\(>1\)), periods of \(n\) and of \(2n\) terms can occur in the equation together. The former are then constructed as regular plane \(n\)-gons and the latter as regular nonplanar \(2n\)-gons of the special kind just described, with a common axis and a common center for all the polygons.}, say \(n\). If there are one or more two-term periods in addition to the periods of \(n\) terms, \NFolio{MB2}{370}there can be only one further one-term period, and if there is more than one of the latter, there can be no two-term period. Now call the straight line through the center of a regular plane polygon and perpendicular to its plane its axis, and take the center and axis of a regular nonplanar polygon to be the center and axis of the plane polygon used to construct it. Then the periods of \(n\) terms in the equation are to be represented by as many regular \(n\)-gons with a common axis\Fn{\emph{Axe de symétrie}\Qm{30}, according to Mr. Bravais, with the difference that his regular \(n\)-gons belonging to the axis are all planar.}\Qt{30}{``axis of symmetry''}. Note also that if \(n\) is even and one, several, or all the periods are constructed as nonplanar \(n\)-gons, all the \(n\)-gons must share their centers as well as their axis. The centers of all the \(n\)-gons must likewise coincide if the equation contains one or more two-term periods. The points of the latter are to be placed on the common axis, on which they form a figure symmetric in itself about the common center. This center is the position of the point of the one-term period, if there is one. If, besides the periods of \(n\) terms, there are two or more one-term periods, in which case, as we have noted, there can be no two-term period, only regular \Sp{plane} \(n\)-gons are allowed. The points of the one-term periods may be chosen anywhere on their common axis.

One of the simplest examples here is the construction in space of equation \Go{en-eq-1331-1}{(1)} above. Here \(CBGD\) is a regular plane or nonplanar quadrilateral, and \(E\) is its center. The two points \(A\) and \(F\) lie on its axis at equal distances on opposite sides of \(E\).

Finally, when all the periods of the equation apart from the one-term periods have two terms, the construction in space can be carried out in three ways. The lines joining the two points of each of the two-term periods must either have a common midpoint\Fn{\emph{Centre de symétrie}\Qm{31}, according to Mr. Bravais.}\Qt{31}{``center of symmetry''}, all be bisected at right angles by one and the same straight line\Fn{\emph{Axe de symétrie binaire}\Qm{32}, according to Mr. Bravais.}\Qt{32}{``axis of binary symmetry''}, or all be bisected at right angles by one and the same \NFolio{MB2}{371}plane\Fn{\emph{Plan de symétrie}\Qm{33}, according to Mr. Bravais.}\Qt{33}{``plane of symmetry''}. The first construction, however, can be used only if the equation has either no one-term period or just one. In the latter case the point of the period is placed at the common midpoint. In the second and third constructions the number of one-term periods is arbitrary, and their points can be placed anywhere on the bisecting line or in the corresponding plane. Incidentally, the symmetry of a figure constructed in the third way is symmetry in what has been almost the only usual sense of the word up to now.

\ShortRule
\SecKey{15-s5}§ 5. The symmetric figures considered so far arose when we sought to satisfy an equation between several points. These, however, are only the simplest symmetric figures. A figure can be required to satisfy two or more independent equations between its points at the same time. For example, the relative positions of four points \(A\), \(B\), \(C\), \(D\) can be required to satisfy both equations
\[ABCD=BADC\text{ and }ADBC=DACB\]
or both equations
\[ACBD=ACDB\text{ and }ACBD=CABD\]
at once. As we can easily see, the figures this calls for, when constructed in a plane, are a rectangle and a rhombus, respectively. Such figures determined by two or more equations generally\Fn{That there are exceptions is already shown by the examples of the oblong and the rhombus just given. They are less symmetric than the square, determined by the single equation
\[ABCD=BCDA\]
alone. The safest way to determine the degree of symmetry of a figure may be to take the number that tells us in how many different ways the figure is equal and similar to itself. This number is 8 for the square, 4 for the oblong and the rhombus, and 2 for the quadrilateral that satisfies
\[ACBD=CADB\]
and is either a rhomboid or a quadrilateral in which two sides are parallel but unequal and the other two sides equal but not parallel. It is also 2 for the quadrilateral defined by
\[ACBD=ACDB,\]
that is, the one in which two adjoining sides (\(AB\) and \(AD\)) are equal to one another and the other two sides (\(CB\) and \(CD\)) are likewise equal to one another.} have a \NFolio{MB2}{372}higher degree of symmetry and require new methods to discuss them. The breadth of the subject prevents me from going into it further now, but I plan later, in a longer paper, to give as full an account as possible of the theory of symmetric figures according to my definition. I will only add here that it is the symmetric figures of this last, more complex kind that Mr. \emph{Bravais} chiefly studied in the memoir I mentioned at the beginning of this report, and whose various forms he sought to classify.

\selectlanguage{english}\frenchspacing
\UnitStart{16}{No. 16}{16. On Extensions of the Concept of Involution of Points (1855)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~7 (1855). \emph{Gesammelte Werke}~II (1886), pp.~373--382}
\PaperTitle{\NFolio{MB2}{373}On Extensions of the Concept of Involution of Points.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1855, vol. 7, p. 33--39.]}
\NFolio{MB2}{375}Suppose two systems of points \(A\), \(B\), \(C\), \(D\), \(\ldots\) and \(A'\), \(B'\), \(C'\), \(D'\), \(\ldots\) on a straight line are related by a collineation, and each two corresponding points of the first and second systems, such as \(A\) and \(A'\), \(B\) and \(B'\), etc., also correspond when taken as points of the second and first systems. Thus the two systems or figures
\[\EqKey{en-eq-1347-alpha}AA'BB'CC'DD'\ldots\text{ and }A'AB'BC'CD'D\ldots\tag{\(\alpha\)}\]
stand in a relationship of collineation. We then say that the pairs of points \(A\) and \(A'\), \(B\) and \(B'\), etc., are in \Sp{involution}.

It seems to me that this is the simplest way to explain the nature of involution. Beyond its simplicity, this definition has a further advantage over other definitions of involution of points. It lets us extend the notion of involution in various ways.

\SecKey{16-s1}§ 1. \emph{First}, we can replace the relationship of collineation prescribed between the two systems of points \Go{en-eq-1347-alpha}{(\(\alpha\))} on a straight line with any other relationship. Take it to be equality and similarity, or even equality alone, which for figures on straight lines is the same as equality and similarity (\Sp{Symmetric Involution}). Now two figures are called equal and similar when the distance between any two points in one figure equals the distance between the corresponding points in the other. So if the two figures \(AA'B\) and \(A'AB'\) are to be equal and similar, we must have
\[AB=A'B'\text{ and }A'B=AB'.\]
\NFolio{MB2}{376}Since the four points \(A\), \(A'\), \(B\), \(B'\) are to lie on a straight line, this is possible only if the segments \(AA'\) and \(BB'\) have a common midpoint \(\Delta\). Then the figures \(AA'BB'\) and \(A'AB'B\) are also equal. We likewise see that the two figures \Go{en-eq-1347-alpha}{(\(\alpha\))} are equal if every other segment \(CC'\), \(DD'\), etc., also has the point \(\Delta\) for its midpoint, that is, if the pairs of points \(A\) and \(A'\), \(B\) and \(B'\), etc., are symmetric about a certain point \(\Delta\) on the line. This point thus corresponds to itself and is therefore to be called the \emph{double point} of the involution.

We need only note that we are led to the same symmetric arrangement of the points \(A\), \(A'\), \(B\), \(\ldots\) on a straight line if we take similarity or affinity in place of equality as the relationship that holds between the figures \Go{en-eq-1347-alpha}{(\(\alpha\))}. For on straight lines affinity amounts to similarity, and if the figures \Go{en-eq-1347-alpha}{(\(\alpha\))} are similar, then by \(AA'=A'A\) they are also equal.

\SecKey{16-s2}§ 2. A \emph{second} extension of involution is to let the two related figures \Go{en-eq-1347-alpha}{(\(\alpha\))} lie in a plane or in space at large, beyond the case of a straight line.

Let us start again with equality and similarity as the underlying relationship. Then the pairs \(A\) and \(A'\), \(B\) and \(B'\), etc., in a plane will be in involution if the figures \Go{en-eq-1347-alpha}{(\(\alpha\))} are equal and similar. For this, all the lines \(AA'\), \(BB'\), \(\ldots\) must either share a common midpoint \(\Delta\) or be bisected at right angles by one and the same straight line \(\delta\). Thus the pairs \(A\) and \(A'\), etc., must be symmetric with respect to a point \(\Delta\) or a straight line \(\delta\) in the plane. (Cf. my paper ``Ueber symmetrische Figuren''\Qm{34}\Qt{34}{``On Symmetric Figures''} in the 1851 volume of these Berichte\Fn{p. 361 ff. of the present volume.}, especially \Go{en-15-s4}{§ 4}, 2 in the place cited.) In the first case \(\Delta\) is a \emph{double point}, and in the second every point on the straight line \(\delta\) is one, so \(\delta\) can be called the \emph{double line} of the latter involution.

In three-dimensional space we likewise have involution if the lines \(AA'\), \(BB'\), \(\ldots\) are all bisected by one and the same point \(\Delta\), all bisected at right angles by one and the same line \(\delta\), or all bisected at right angles by one and the same plane \(\varepsilon\). Thus the pairs \(A\) and \(A'\), etc., are symmetric with respect \NFolio{MB2}{377}to a point \(\Delta\), a line \(\delta\), or a plane \(\varepsilon\) (in the place cited, \Go{en-15-s4}{§ 4}), and in the same sense as before, \(\Delta\) is the \emph{double point}, \(\delta\) the \emph{double line}, and \(\varepsilon\) the \emph{double plane} of the involution.

\SecKey{16-s3}§ 3. \Sp{Affine Involution}. If we construct figures affine to the preceding symmetric figures in the plane or in space, then in the new figures the two systems \Go{en-eq-1347-alpha}{(\(\alpha\))} will be affine to one another. This gives us the conditions under which the pairs \(A\) and \(A'\), etc., in the plane or in space are in involution when the underlying relationship is affinity (or even equality alone) in place of equality and similarity.

Accordingly, if the lines \(AA'\), \(BB'\), \(\ldots\) lie in a plane, they must either share a common midpoint \(\Delta\) as before, or be parallel to one another and be bisected by one and the same straight line \(\delta\), which need not be perpendicular to them.

In space the conditions for affine involution are that these same lines either share a common midpoint \(\Delta\) as before, or are parallel to a plane with their midpoints on a line \(\delta\) meeting that plane at an arbitrary angle, or are parallel to a line with their midpoints in a plane \(\varepsilon\) inclined arbitrarily to it. It goes without saying that the point \(\Delta\), every point on \(\delta\), and every point in \(\varepsilon\) correspond to themselves, so \(\Delta\), \(\delta\), and \(\varepsilon\) here too are to be called the \emph{double point}, the \emph{double line}, and the \emph{double plane}.

\SecKey{16-s4}§ 4. \Sp{Projective Involution}. From the conditions for symmetric involution, which rests on equality and similarity, we found the conditions for involution based on affinity by constructing a figure affine to one belonging to the former involution. In the same way we can find the conditions for involution based on the relationship of collineation, or projective involution for short, by constructing figures related by a collineation to the figures we found for equality and similarity, or to those we just found for affinity. Above all, we must recall that if \(\Delta\) is the midpoint of \(AA'\) and \(\Delta_1\) denotes the point at infinity of the straight line \(AA'\), then in a figure related to it by a collineation alone the point \(\Delta_1\) is at a finite distance and the line \(AA'\) is divided harmonically at \(\Delta\) and \(\Delta_1\).

\NFolio{MB2}{378}Thus for the pairs \(A\) and \(A'\), \(B\) and \(B'\), etc., lying on a straight line, where the lines \(AA'\), \(BB'\), \(\ldots\) previously had to share a midpoint \(\Delta\), we now require each line to be divided harmonically by the same two points \(\Delta\) and \(\Delta_1\). This is a familiar property of the only involution studied in geometry up to now. Both \(\Delta_1\) and \(\Delta\) are double points. And, as is well known, it can happen that the two double points are imaginary.

Further, under a collineation between the points of two planes, the points corresponding to all the points at infinity of one plane lie on a line \(\delta\) at a finite distance in the other plane. So take a figure related by a collineation to the earlier figure in which the coplanar lines \(AA'\), \(BB'\), \(\ldots\) were bisected at \(\Delta\). The corresponding lines meet at a point \(\Delta\) and are divided harmonically by this point and their intersections with a certain line \(\delta\) of the plane. A figure of the same kind also arises from the second way in which symmetric or affine involution could occur in the plane. For in that case the lines \(AA'\), \(\ldots\) were parallel, so now they must meet at a finite point \(\Delta\) and be divided harmonically by this point and by a line \(\delta\) corresponding to the earlier bisecting line \(\delta\). Thus in a projective involution in a plane there is always both a double point \(\Delta\) and a double line \(\delta\). In short, the condition for this involution is that each of the lines \(AA'\), etc., is divided harmonically by \(\Delta\) and \(\delta\).

As in the plane, the conditions for projective involution in space that follow from the first of the three spatial constructions above are identical to those that follow from the third. For all points at infinity of a spatial figure correspond to points lying in a plane in a figure related to it by a collineation, and parallel lines of one figure correspond to lines intersecting at a point in the other. The conditions that follow from the first as well as from the third of those three constructions are therefore that all the lines \(AA'\), \(\ldots\) meet at a point \(\Delta\), the double point, and are divided harmonically by this point and a certain plane \(\varepsilon\), the double plane.

The second of those three constructions gives different conditions. For straight lines parallel to a plane, and thus meeting a \NFolio{MB2}{379}line at infinity of that plane, correspond under a collineation to straight lines that meet a finite line. So by the second construction each of the lines must be cut harmonically by two certain lines \(\delta\) and \(\delta'\), the two double lines. But the two double lines can also turn out to be imaginary, just like the two double points in a projective involution on a straight line.

In general, then, the projective involution of the pairs of points \(A\) and \(A'\), \(B\) and \(B'\), etc., consists in the harmonic division of all the lines \(AA'\), \(BB'\), etc., by the same two elements. If the points lie on a straight line, the two elements are two points, real or imaginary. In a plane they are a point and a straight line. In space they are either a point and a plane or two straight lines, real or imaginary.

If both elements are real and either one is at infinity, the pairs of points are in affine involution. Each pair is then bisected by the element at a finite distance. If the bisecting element is more than a point, the bisected lines are parallel in twos (any two parallel to one and the same straight line) or in threes (any three parallel to one and the same plane).

Finally, if in this parallel arrangement of the lines the bisecting element is perpendicular to them, or if the bisecting element is simply a point, then the pairs of points are symmetric with respect to the element and are therefore in symmetric involution.

\SecKey{16-s5}§ 5. \Sp{Cyclic Involution}. As for the involution arising from the circular transformation that I recently considered, I note that it can be called cyclic, and that among its kinds is the involution that I exhibited between points in a plane in the Berichte for 1853\Fn{Ueber die Involution von Puncten in einer Ebene, p. 221 ff. of the present volume.}. I had arrived at this involution, starting from ordinary involution between points on a straight line, by the method that turns relations in the geometry of the line into relations in plane geometry by using imaginary quantities\Fn{Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, u. s. w., p. 189 ff. of the present volume.} (see the Berichte for 1852). I gave another kind of cyclic involution \NFolio{MB2}{380}in \Go{en-11-s21}{§ 21} of my ``Theorie der Kreisverwandtschaft,'' and two kinds for three-dimensional space in the same paper, \Go{en-11-s38}{§ 38}, \emph{c}\Fn{Cf. p. 272 and p. 295 of the present volume.}. But there are still other kinds of this involution. I will leave a complete enumeration for another occasion and now say a little about a \emph{third} extension of the notion of involution.

\SecKey{16-s6}§ 6. \Sp{Involutions of Higher Order}. Imagine two systems of points standing in some relationship to one another and both lying on a straight line, in a plane, or in space at large. Let the point \(A\) of the first system correspond to the point \(A'\) in the second, \(A'\) as a point of the first to \(A''\) in the second, and \(A''\) as a point of the first to \(A\) in the second. Let the same hold for the points \(B\), \(B'\), \(B''\) and for \(C\), \(C'\), \(C''\), and so on. The involution now consists in the relationship between the two systems
\[\EqKey{en-eq-1366-beta}\left\{\begin{aligned}&AA'A''BB'B''CC'C''\ldots\\&A'A''AB'B''BC'C''C\ldots\end{aligned}\right..\tag{\(\beta\)}\]
We can call this involution \emph{ternary}, and the one considered before would be called \emph{binary}. It is clear how we would likewise define a \emph{quaternary}, \emph{quinary}, and any higher involution.

If the underlying relationship is equality and similarity, then these definitions, as before in the binary case, agree with those I gave for symmetric figures in the paper of 1851 already cited\Fn{Cf. p. 363 of the present volume.}. Accordingly, when there is equality and similarity, involutions of higher order too are to be called symmetric. So, for example, in a ternary symmetric involution, if the ternions of points lie in a plane, \(AA'A''\), \(BB'B''\), etc., are equilateral triangles with a common center. In space the same triangles are equilateral, with their centers lying on a straight line that meets their planes at right angles. For relationships more general than equality and similarity, I have yet to investigate these higher \NFolio{MB2}{381}orders of involution, and the investigation is likely to be far more involved than in the purely binary case.

\ShortRule
\Sp{Concluding Remark}. In the last paper mentioned I defined a symmetric figure as one equal and similar to itself in more than one way. From this definition I arrived at expressing symmetry by the equality and similarity of figures \Go{en-eq-1347-alpha}{(\(\alpha\))} or \Go{en-eq-1366-beta}{(\(\beta\))}, etc. Involution in the extended sense just given is more general, since any relationship can take the place of equality and similarity. Thus symmetry and involution are two notions that coincide when extended. This extended notion consists in \emph{a figure standing in the same relationship to itself in more than one way.}

\selectlanguage{english}\frenchspacing
\UnitStart{17}{No. 17}{17. On Involutions of Higher Order (1855)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~7 (1855). \emph{Gesammelte Werke}~II (1886), pp.~383--408}
\PaperTitle{\NFolio{MB2}{383}On Involutions of Higher Order.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft d. Wissenschaften math.-phys. Klasse, 1855, vol. 7, p. 123--140.]}
\NFolio{MB2}{385}In the last talk I gave here (on July 1, 1855)\Fn{Ueber Erweiterungen des Begriffes der Involution von Puncten, p. 373 ff. of the present volume.}, I tried to extend in three ways the notion of involution established by Desargues. I started from the familiar definition that three or more pairs of points \(X\) and \(X_1\), \(Y\) and \(Y_1\), \(Z\) and \(Z_1\), etc., lying on a straight line, are in involution if the two systems
\[\EqKey{en-eq-1371-alpha}\text{(\(\alpha\))}\quad XX_1YY_1ZZ_1\ldots\text{ and }\text{(\(\alpha_1\))}\quad X_1XY_1YZ_1Z\ldots\]
are related by a collineation. In the \Sp{first} extension I substituted any other relationship for collineation. I arrived at the \Sp{second} by letting the points lie in a plane or in space at large, beyond the case of a straight line. Finally, in the \Sp{third} the points were taken in groups of three or four, etc., in place of pairs, and the systems
\[\EqKey{en-eq-1371-beta}\text{(\(\beta\))}\quad XX_1X_2YY_1Y_2Z\ldots\text{ and }\text{(\(\beta_1\))}\quad X_1X_2XY_1Y_2YZ_1\ldots\]
or
\[\EqKey{en-eq-1371-gamma}\text{(\(\gamma\))}\quad XX_1X_2X_3Y\ldots\text{ and }\text{(\(\gamma_1\))}\quad X_1X_2X_3XY_1\ldots\]
etc., were required to stand in a geometric relationship to one another. This led to the notion of involutions of higher order, of ternary, quaternary, and further involutions, with the ordinary involution called binary.

The simplest relationship that can hold between systems of points is equality and similarity. When we assumed this between the systems \Go{en-eq-1371-alpha}{(\(\alpha\))} and (\(\alpha_1\)), or \Go{en-eq-1371-beta}{(\(\beta\))} and (\(\beta_1\)), etc., the points formed a symmetric figure, so the resulting involution was called \NFolio{MB2}{386}symmetric. I then constructed a figure standing in some other relationship to it, say collineation. Then the systems of the new figure corresponding to \Go{en-eq-1371-alpha}{(\(\alpha\))} and (\(\alpha_1\)), or \Go{en-eq-1371-beta}{(\(\beta\))} and (\(\beta_1\)), etc., were also related by a collineation. The involution itself was therefore projective, that is, based on the relationship of collineation. At the same time I was able to infer the more complex properties of projective involution from the familiar and extremely simple properties of a symmetric figure.

Although the results found by this method are strictly correct as I expressed them then, the method does not give enough assurance in every case. We must still seek other ways of finding whatever modifications or generalizations the results may allow. The reason is simple. To keep collineation as our example, constructing a figure related by a collineation to a symmetric figure always gives a projective involution, but some possible projective involutions cannot be found in this way.

This is already apparent in the ordinary involution of points on a straight line. For if the two systems \Go{en-eq-1371-alpha}{(\(\alpha\))} and (\(\alpha_1\)) are equal, then every pair \(X\) and \(X_1\), \(Y\) and \(Y_1\), etc., has the same midpoint. If we construct a figure related by a collineation to this figure, the corresponding pairs of points in it form an involution whose two double points are the points corresponding to that midpoint and to the point at infinity of the first figure. Thus this method never leads to an involution whose two double points are imaginary.

The inadequacy of this method is even more apparent for projective involutions of higher order between points on a straight line. It is soon clear that if the two systems of points \Go{en-eq-1371-beta}{(\(\beta\))} and (\(\beta_1\)) on a straight line are to be equal and similar, the three points in each ternion must coincide. For equality and similarity of \(XX_1X_2\) and \(X_1X_2X\) require equality of the lines \(XX_1\), \(X_1X_2\), and \(X_2X\). Thus \(XX_1X_2\) must be an equilateral triangle, and so \(X\), \(X_1\), \(X_2\) cannot lie on a straight line without coinciding. But if the three points of each ternion in the figure coincide, this will also hold for any figure related to it by a collineation and thus for the ternary involution \NFolio{MB2}{387}represented by such a figure. And we would have to infer similar coincidences for involutions of still higher order. For example, in a quaternary involution, unless all four points \(X\), \(X_1\), \(X_2\), \(X_3\) coincide, at least \(X_2\) must coincide with \(X\) and \(X_3\) with \(X_1\). Yet if we try to construct directly two systems of points on a straight line related by a collineation, such as \Go{en-eq-1371-beta}{(\(\beta\))} and (\(\beta_1\)), or \Go{en-eq-1371-gamma}{(\(\gamma\))} and (\(\gamma_1\)), etc., we find that the three points of each ternion, or the four points of each ordered quadruple, etc., can all be distinct.

In what follows I have collected these direct constructions as a first attempt at a theory of involutions of higher order. At the end I have also extended them to the plane, where the previously projective involutions become cyclic, that is, based on circular transformation.

\ShortRule
\SecKey{17-s1}§ 1. Take two systems of points related by a collineation and lying on one and the same straight line. Let the point at infinity \(U\) of the line, as a point of the second (first) system, correspond to the point \(M\) (\(N\)) in the first (second)\Fn{We might well call the points \(M\) and \(N\) so defined the \Sp{foci} of the two systems. For with a lens, a series of objects on its axis and the resulting series of images, also on the axis, are always related by a collineation (cf. my ``Entwickelung der Lehre von dioptrischen Bildern mit Hülfe der Collineationsverwandtschaft''\Qm{35} in the Berichte for 1855 [vol. IV of the present edition]). And the two positions of the image when the object is at infinity on one side of the lens or the other are called the foci of the lens. What is more, the word ``focus'' has already acquired citizenship in geometry.}\Qt{35}{``Development of the Theory of Dioptric Images by Means of Collineation''}, and let any other points \(X\), \(Y\), \(\ldots\) of the first system correspond to \(X_1\), \(Y_1\), \(\ldots\) in the second. Since a collineation consists in equality between the cross-ratios of the points of one system and those of the corresponding points in the other, we then have
\[\frac{MX}{XU}:\frac{MY}{YU}=\frac{UX_1}{X_1N}:\frac{UY_1}{Y_1N}\]
that is,
\[MX:MY=\frac{1}{X_1N}:\frac{1}{Y_1N}\]
\NFolio{MB2}{388}and hence the product \(MX\cdot NX_1\) is constant from one pair \(X\), \(X_1\) of corresponding points to the next. If this constant is denoted by \(b\), we have
\[MX\cdot NX_1=b\]
and likewise, if \(X_1\), taken as a point of the first system, corresponds to \(X_2\) in the second, and \(X_2\), taken as a point of the first, to \(X_3\) in the second, and so on,
\[MX_1\cdot NX_2=b,\quad MX_2\cdot NX_3=b\]
etc.

Now in a binary involution the points \(X\) and \(X_1\) in the first system are to correspond to \(X_1\) and \(X\) in the second. Thus the point \(X_2\) derived by the last equations from any point \(X\) of the line must be identical to \(X\). Likewise, in a ternary involution, where \(X\), \(X_1\), \(X_2\) are to correspond to \(X_1\), \(X_2\), \(X\), the point \(X_3\) derived from \(X\) must coincide with \(X\), and so on.

To develop these conditions further, take \(M\) as the origin on the straight line and set the abscissas
\[MN=a,\quad MX=x,\quad MX_1=x_1,\quad MX_2=x_2\]
and so on.

This gives
\[NX_1=NM+MX_1=x_1-a,\quad NX_2=x_2-a,\quad\text{u. s. w.,}\]
and the preceding equations become
\[\EqKey{en-eq-1381-1}x(x_1-a)=b,\quad x_1(x_2-a)=b,\quad x_2(x_3-a)=b\tag{1}\]
and so on.

It follows that
\[x_1=a+\frac{b}{x},\quad x_2=a+\frac{b}{a+\frac{b}{x}},\quad x_3=a+\frac{b}{a+\frac{b}{a+\frac{b}{x}}},\quad\text{etc.}\]
and the conditions for the binary, ternary, and further involutions, which by the preceding discussion are
\[x_2=x,\quad x_3=x,\quad\text{etc.}\]
are thus given respectively by
\[\EqKey{en-eq-1382-2}x=a+\frac{b}{a+\frac{b}{x}},\quad x=a+\frac{b}{a+\frac{b}{a+\frac{b}{x}}},\quad\text{u. s. w.,}\tag{2}\]
independently of any particular value of \(x\).

\NFolio{MB2}{389}The conditions sought are therefore those under which equations \Go{en-eq-1382-2}{(2)} hold for every value of \(x\). To find these equations of condition, which are free of \(x\), first observe that each of equations \Go{en-eq-1382-2}{(2)} can be taken as a consequence of
\[x=a+\frac{b}{x}.\]
Thus each, when solved for \(x\), must give the same two values for \(x\) as the equation
\[x^{2}-ax-b=0.\]
So after the fractions have been cleared, each of equations \Go{en-eq-1382-2}{(2)} must take the form
\[\EqKey{en-eq-1383-2S}C(x^{2}-ax-b)=0\tag{2*}\]
where \(C\) is a constant depending on \(a\) and \(b\). Since such an equation is to hold independently of \(x\), either \(C=0\), or both \(a=0\) and \(b=0\). The nature of the problem rules out the latter, however. For with \(a=0\) and \(b=0\) we have \(xx_1=0\), that is,
\[MX\cdot MX_1=0\]
and so for any position of \(X\), \(MX_1\) would equal \(0\), that is, one and the same point \(M\) would correspond to every point on the straight line.

It is therefore equation \(C=0\) that expresses the condition for involution. We get it by putting \(x=0\) in \Go{en-eq-1383-2S}{(2*)}. Thus the conditions for the binary, ternary, and further involutions follow by setting \(x\) to zero in the first, second, and further equations \Go{en-eq-1382-2}{(2)}, respectively. These conditions are consequently
\[\EqKey{en-eq-1384-3}a=0,\quad a+\frac{b}{a}=0,\quad a+\frac{b}{a+\frac{b}{a}}=0\tag{3}\]
and so on.

\SecKey{17-s2}§ 2. To draw further conclusions from these equations, we must first get rid of their continued-fraction form. With this end in view, set
\[a=B_2,\quad a+\frac{b}{a}=B_3,\quad a+\frac{b}{a+\frac{b}{a}}=B_4\]
\NFolio{MB2}{390}and so on. This gives
\[B_2=a,\quad B_3=a+\frac{b}{B_2},\quad B_4=a+\frac{b}{B_3},\quad\text{u. s. w.,}\]
or, if we use \(B_2\), \(B_3\), \(\ldots\) to determine the quantities \(A_2\), \(A_3\), \(\ldots\) so that
\[B_2=A_2,\quad B_3=\frac{A_3}{A_2},\quad B_4=\frac{A_4}{A_3},\quad\text{etc.}\]
we have
\[\EqKey{en-eq-1385-4}\left\{\begin{aligned}&A_4=aA_3+bA_2,&\quad&A_5=aA_4+bA_3,\\&A_2=a,&\quad&A_3=aA_2+b,\end{aligned}\right.\tag{4}\]
and so on.

Thus \(A_2\), \(A_3\), \(A_4\), etc., are polynomial functions of \(a\) and \(b\), namely
\[\begin{gathered}A_2=a,\quad A_3=a^{2}+b,\quad A_4=a^{3}+2ab,\\A_5=a^{4}+3a^{2}b+b^{2},\quad A_6=a^{5}+4a^{3}b+3ab^{2},\quad\text{etc.}\end{gathered}\]
and in general
\[\EqKey{en-eq-1386-5}\begin{aligned}A_n=a^{n-1}+(n-2)a^{n-3}b&+\frac{(n-3)(n-4)}{2}a^{n-5}b^{2}\\&+\frac{(n-4)(n-5)(n-6)}{2\cdot 3}a^{n-7}b^{3}+\ldots\end{aligned}\tag{5}\]
up to the first vanishing term.

At the same time it is already clear from the form of equations \Go{en-eq-1385-4}{(4)} that no two successive \(A\) share a polynomial in \(a\) and \(b\) as a factor. The conditions for the binary, ternary, and further involutions, which according to \Go{en-eq-1384-3}{(3)} are \(B_2=0\), \(B_3=0\), etc., can therefore also be written \(A_2=0\), \(A_3=0\), etc., and are thus expressed as required by polynomials in \(a\) and \(b\).

\Sp{Addition}. It is immediately clear from the nature of involution that a binary involution can also be taken as a quaternary, senary, etc., and generally as an involution of \(2n\)th order, that a ternary involution can also be taken as a senary, etc., and that in general an involution of \(m\)th order can also be taken as an involution of \(mn\)th order. Accordingly, \(A_4\), \(A_6\), \(A_8\), \(\ldots\) must be divisible without remainder by \(A_2\) or \(a\), \(A_6\), \(A_9\), \(\ldots\) by \(A_3\) or \(a^{2}+b\), and generally \(A_{mn}\) by both \(A_m\) and \(A_n\). The values we developed above for \(A_2\), etc., confirm this as well. For example,
\[A_4=a^{3}+2ab=A_2(a^{2}+2b)\]
and hence
\[a^{2}+2b=0\]
\NFolio{MB2}{391}is the condition for a quaternary involution that is not also binary. Likewise,
\[A_6=a^{5}+4a^{3}b+3ab^{2}=a(a^{2}+b)(a^{2}+3b)=A_2A_3(a^{2}+3b)\]
so
\[a^{2}+3b=0\]
is the condition for a purely senary involution that is neither binary nor ternary.

The same follows from the continued-fraction conditions \(B_2=0\), etc. For with \(B_2=a=0\) we get
\[B_3=a+\frac{b}{B_2}=\infty,\quad B_4=a+\frac{b}{B_3}=0,\quad B_5=a+\frac{b}{B_4}=\infty\]
and so on. Thus when \(B_2\) is zero, \(B_4\), \(B_6\), \(B_8\), \(\ldots\) are at the same time equal to \(0\), whereas \(B_3\), \(B_5\), \(B_7\), \(\ldots\) are equal to \(\infty\).

With
\[B_3=a+\frac{b}{a}=0\]
we get
\[\begin{gathered}B_4=a+\frac{b}{B_3}=\infty,\quad B_5=a+\frac{b}{B_4}=a,\\B_6=a+\frac{b}{B_5}=a+\frac{b}{a}=0,\quad B_7=a+\frac{b}{B_6}=\infty,\quad B_8=a,\end{gathered}\]
and so on, and therefore in general
\[B_{3n}=0,\quad B_{3n+1}=\infty,\quad B_{3n+2}=a.\]

Similarly, setting \(B_4=0\) gives
\[B_{4n}=0,\quad B_{4n+1}=\infty,\quad B_{4n+2}=a,\quad B_{4n+3}=a+\frac{b}{a}\]
so in general, if among the quantities \(B_2\), \(B_3\), \(\ldots\) the first zero is given by \(B_m=0\), then all \(B_{mn}\) and no other \(B\) vanish, as was to be proved.

\SecKey{17-s3}§ 3. Let us now use the conditions expressed by polynomials for involutions of the various orders, together with the equation
\[MX\cdot NX_1=b,\]
to try to construct the involutions themselves.

1) For a binary involution the condition is \(A_2=0\), that is, \(a=MN=0\), so \(N\) is identical to \(M\). Hence, as is already known, for the two points \(X\) and \(X_1\) of every pair the product \(MX\cdot MX_1\) has the constant value \(b\). The point corresponding to \(M\) then lies at infinity.

\NFolio{MB2}{392}2) The condition for a ternary involution is
\[A_3=a^{2}+b=0\]
so
\[b=-a^{2}=-MN^{2}\]
from which
\[XM\cdot NX_1=MN^{2}\text{ and }XM:MN=MN:NX_1\]
follows. Thus from one point \(X\) of the three points in a ternion we find the next point \(X_1\) by making the figure \(MNX_1\) similar to the figure \(XMN\). Likewise, from \(X_1\) we find the third point \(X_2\) by constructing a figure \(MNX_2\) similar to \(X_1MN\). And since the point following \(X_2\) is again \(X\), the figures \(MNX\) and \(X_2MN\) (cf. \Go{en-fig-MB2_392.1}{Fig. 1}) must now be similar to one another.

\Figs{\OneFig{MB2_392.1}{1}}
The inference from the similarities
\[XMN\sim MNX_1\text{ and }X_1MN\sim MNX_2\]
to
\[X_2MN\sim MNX\]
is also immediately clear. For we can write the second similarity as
\[MNX_1\sim NX_2M\]
which, combined with the first similarity, gives
\[XMN\sim NX_2M\]
and this is identical to the third.

Notice only that if \(M\) is one point of a ternion, the point at infinity \(U\) is the second point and \(N\) the third.

3) For a quaternary involution that is not also binary we have
\[a^{2}+2b=0\]
and therefore
\[XM\cdot NX_1=-b=\frac{1}{2}a^{2}=\frac{1}{2}MN^{2}=MN\cdot LN\]
where \(L\) denotes the midpoint of \(MN\). Thus
\[XM:MN=LN:NX_1.\]
So construct
\[LNX_1\sim XMN\tag{\emph{a}}\]
\NFolio{MB2}{393}and likewise
\[\text{(\emph{b})}\quad LNX_2\sim X_1MN,\qquad\text{(\emph{c})}\quad LNX_3\sim X_2MN\]
This gives the three points \(X_1\), \(X_2\), \(X_3\) that belong to an ordered quadruple with \(X\), and on returning to the start we must have
\[LNX\sim X_3MN.\]

Here too it is easy to prove separately the inference from the first three similarities to the fourth, or the coincidence of \(X_4\) with \(X\) if we further construct
\[LNX_4\sim X_3MN.\tag{\emph{d}}\]
For from (\emph{a}), or
\[LN:NX_1=XM:MN,\]
it follows that
\[MN:NX_1=XM:(LN=ML),\]
that is,
\[MNX_1\sim XML\]
and this, combined with (\emph{b}), gives
\[LNX_2\sim LXM\tag{\emph{e}}\]
Likewise (\emph{c}) and (\emph{d}) must give
\[LNX_4\sim LX_2M\text{ or }LN:LX_2=LX_4:LM\]
that is,
\[LNX_2\sim LX_4M.\]
From this and (\emph{e}) the required coincidence is clear.

With \(M\) as the first point of an ordered quadruple, \(U\) is the second, \(N\) the third, and \(L\) the fourth.

4) We can now proceed in much the same way for still higher involutions. To say a little about the quinary case too, the equation of condition was
\[a^{4}+3a^{2}b+b^{2}=0\]
hence
\[b=\lambda a^{2}\]
where
\[\lambda=\frac{1}{2}(-3\pm\sqrt{5})\]
and
\[XM\cdot NX_1=-\lambda\cdot MN^{2}=MN\cdot LN\]
if for one of the two values of \(\lambda\) we make
\[NL=\lambda\cdot MN.\]
\NFolio{MB2}{394}From this we get, as before,
\[LNX_1\sim XMN,\quad\ldots,\quad LNX_4\sim X_3MN\]
and hence on returning to the start
\[LNX\sim X_4MN.\]
There is no need to point out that the two values of \(\lambda\) give two different ordered quintuples from each point \(X\).

\SecKey{17-s4}§ 4. To find the points \(X_1\), \(X_2\), \(\ldots\) from the given points \(M\), \(N\), and \(X\), we can also calculate their abscissas \(x_1\), \(x_2\), \(\ldots\) from the abscissas \(a\) and \(x\) of \(N\) and \(X\), taking \(M\) as the origin.

By formulas \Go{en-eq-1381-1}{(1)}, if for simplicity we set
\[MN=a=1\]
we have
\[x_1=1+\frac{b}{x}\]
so for the ternary involution, where
\[b=-a^{2}=-1\]
we get
\[x_1=1-\frac{1}{x},\quad x_2=1-\frac{1}{x_1}=\frac{1}{1-x},\quad x_3=1-\frac{1}{x_2}=x\]
as required. In \Go{en-fig-MB2_392.1}{Fig. 1}, for example, the value chosen is
\[x=-\frac{3}{2}\]
which gives
\[x_1=\frac{5}{3},\quad x_2=\frac{2}{5}.\]

For a quaternary involution that is not also binary we have
\[b=-\frac{1}{2}\]
and hence
\[\begin{gathered}x_1=1-\frac{1}{2x},\quad x_2=1-\frac{1}{2x_1}=\frac{1-x}{1-2x},\\x_3=1-\frac{1}{2x_2}=\frac{1}{2-2x},\end{gathered}\]
and from this
\[x_4=1-\frac{1}{2x_3}=x.\]

For a senary involution that is neither binary nor ternary, we find
\[b=-\frac{1}{3}\]
\NFolio{MB2}{395}which gives
\[\begin{aligned}&x_1=1-\frac{1}{3x},&\quad&x_2=\frac{1-2x}{1-3x},&\quad&x_3=\frac{2-3x}{3-6x},\\&x_4=\frac{1-x}{2-3x},&\quad&x_5=\frac{1}{3-3x},&\quad&x_6=x\end{aligned}.\]
For \(x=0\) these values of \(x_1\), \(x_2\), \(\ldots\) are \(\infty\), \(1\), \(\frac{2}{3}\), \(\frac{1}{2}\), \(\frac{1}{3}\), and \(0\).

We can also reach the same results by first working out the general values of \(x_1\), \(x_2\), \(\ldots\) in terms of \(a\), \(b\), and \(x\) and then assigning to \(b\) its particular value for each order of involution.

By \Go{en-eq-1381-1}{(1)} and \Go{en-eq-1385-4}{(4)} we have
\[\begin{gathered}x_1=\frac{b}{x}+a=\frac{b+A_2x}{x},\\x_2=\frac{b}{x_1}+a=\frac{bx}{b+A_2x}+a=\frac{ab+(aA_2+b)x}{b+A_2x}=\frac{A_2b+A_3x}{b+A_2x},\end{gathered}\]
and likewise
\[x_3=\frac{A_3b+A_4x}{A_2b+A_3x},\quad x_4=\frac{A_4b+A_5x}{A_3b+A_4x},\quad\text{u. s. w.,}\]
Or, substituting for \(A_2\), \(A_3\), \(\ldots\) their values in terms of \(a\) and \(b\) and again setting \(a=1\), we have
\[\begin{gathered}x_1=\frac{b+x}{x},\quad x_2=\frac{b+(1+b)x}{b+x},\\x_3=\frac{(1+b)b+(1+2b)x}{b+(1+b)x},\quad\text{u. s. w.,}\end{gathered}\]
in which for ternary, quaternary, and further involutions \(b\) is to be set equal to \(-1\), \(-\frac{1}{2}\), etc., respectively.

\SecKey{17-s5}§ 5. There is another, more geometric way to solve the problem we have been treating. In combination with the preceding work it will also give some remarkable trigonometric relations. Keeping the same meanings for the letters \(M\), \(N\), \(U\), \(X\), \(X_1\), \(\ldots\), let \(L\) be the point of the second system corresponding to \(N\) as a point of the first. Then for an involution of \(n\)th order the sequences of points
\[MUNXX_1\ldots X_{n-2}X_{n-1}\text{ and }UNLX_1X_2\ldots X_{n-1}X\]
are related by a collineation. So if we denote the straight lines drawn from a point \(C\) off the line to \(M\), \(N\), \(U\), \(L\), \(X\), \(X_1\), \(\ldots\), \(X_{n-1}\) \NFolio{MB2}{396}(cf. \Go{en-fig-MB2_396.2}{Fig. 2}) by \(m\), \(n\), \(u\), \(l\), \(s\), \(s_1\), \(\ldots\), \(s_{n-1}\), the pencils of rays
\[munss_1\ldots s_{n-2}s_{n-1}\text{ and }unls_1s_2\ldots s_{n-1}s\]
are likewise related by a collineation.

\Figs{\OneFig{MB2_396.2}{2}}
Now let \(C\) lie on a straight line bisecting the segment \(MN\) at right angles at \(O\), and choose it on that line so that
\[LC=NL,\]
which presupposes \(LN^{2}>OL^{2}\). First we have the equality of angles
\[CMN=LNC=NCL\]
that is,
\[m^{\wedge}u=u^{\wedge}n=n^{\wedge}l.\]
If we denote this angle by \(\alpha\), then a rotation of the first pencil through \(\alpha\) about \(C\) brings its first three rays \(m\), \(u\), \(n\) into coincidence with the first three rays \(u\), \(n\), \(l\) of the second. Because the pencils are related by a collineation, the remaining rays \(s\), \(s_1\), \(\ldots\), \(s_{n-1}\) of the first pencil will also coincide with the remaining rays \(s_1\), \(s_2\), \(\ldots\), \(s_{n-1}\), \(s\) of the second. Thus after \(n\) rotations about \(C\), each through \(\alpha\), every ray will coincide with its initial position, though possibly pointing in the opposite direction. It follows that \(\alpha\) is the \(n\)th part of \(180^{\circ}\), or more generally of \(p\cdot 180^{\circ}\). Here \(p\) can be any integer except \(n\) and multiples of \(n\), and \(p\) must be relatively prime to \(n\) if the involution is to be of no lower order than the \(n\)th.

Thus if the points \(M\) and \(N\) are given, choose a point \(C\) on the perpendicular bisector of \(MN\) by making the angle
\[CMN=\frac{p}{n}\cdot180^{\circ}\]
\NFolio{MB2}{397}equal to half the central angle of a regular \(n\)-gon. Then for any point \(X\) of the straight line \(MN\) we can find the \(n-1\) other points \(X_1\), \(X_2\), \(\ldots\) by making each of the angles \(XCX_1\), \(X_1CX_2\), etc., equal to \(CMN\) in sense as well as in magnitude. \emph{The \(n\) points \(X\), \(X_1\), \(\ldots\) are thus the vertices of a regular \(2n\)-gon with center \(C\), projected from \(C\) onto \(MN\).}

\SecKey{17-s6}§ 6. It is easy to show that the construction just given leads to the same points \(X_1\), \(X_2\), \(\ldots\) as we found from a given point \(X\) by the procedure in \Go{en-17-s3}{§ 3}. Since the points \(X\), \(M\), \(N\), \(U\) of one sequence correspond to \(X_1\), \(U\), \(L\), \(N\) in the other, we have
\[\frac{XM}{MN}:\frac{XU}{UN}=\frac{X_1U}{UL}:\frac{X_1N}{NL}\]
that is,
\[XM:MN=LN:NX_1\]
since \(U\) is at infinity. Further,
\[CN=\frac{1}{2}MN\sec\alpha,\quad LN=\frac{1}{2}CN\sec\alpha=\frac{1}{4}MN\sec\alpha^{2}\]
and hence
\[MX\cdot NX_1=-MN\cdot LN=-\frac{1}{4}MN^{2}\sec\alpha^{2}=-\frac{1}{4}a^{2}\sec\alpha^{2}.\]
By \Go{en-17-s1}{§ 1}, then, it only remains to show that this quantity equals the value of \(b\) determined by the equation \(A_n=0\) (\Go{en-17-s2}{§ 2}), and so that the equation
\[1-(n-2)\frac{\sec\alpha^{2}}{4}+\frac{(n-3)(n-4)}{1\cdot 2}\cdot\frac{\sec\alpha^{4}}{4^{2}}-\ldots=0\]
is satisfied by setting
\[\alpha=\frac{p}{n}\cdot180^{\circ}\]
where \(p\) can be any integer except multiples of \(n\). Equivalently, the continued fractions \(B_3\), \(B_4\), \(\ldots\) must be zero when \(b\) in them is expressed in terms of \(\alpha\) and \(\alpha\) is set equal to
\[\frac{p}{3}\cdot180^{\circ},\quad\frac{p}{4}\cdot180^{\circ}\]
respectively, and so on. The latter can be proved as follows.

We have
\[\begin{gathered}2\sin\alpha\cos\alpha=\sin2\alpha,\quad2\sin2\alpha\cos\alpha=\sin3\alpha+\sin\alpha,\\2\sin3\alpha\cos\alpha=\sin4\alpha+\sin2\alpha,\quad\text{u. s. w.;}\end{gathered}\]
\NFolio{MB2}{398}hence
\[\begin{gathered}2\cos\alpha=\frac{\sin2\alpha}{\sin\alpha},\quad2\cos\alpha=\frac{\sin3\alpha}{\sin2\alpha}+\frac{\sin\alpha}{\sin2\alpha},\\2\cos\alpha=\frac{\sin4\alpha}{\sin3\alpha}+\frac{\sin2\alpha}{\sin3\alpha},\quad\text{u. s. w.,}\end{gathered}\]
and therefore
\[\begin{aligned}\frac{\sin3\alpha}{\sin2\alpha}&=2\cos\alpha-\frac{1}{2\cos\alpha},\\\frac{\sin4\alpha}{\sin3\alpha}&=2\cos\alpha-\frac{1}{2\cos\alpha-\frac{1}{2\cos\alpha}},\\\frac{\sin5\alpha}{\sin4\alpha}&=2\cos\alpha-\frac{1}{2\cos\alpha-\frac{1}{2\cos\alpha-\frac{1}{2\cos\alpha}}},\end{aligned}\]
etc., which, on setting
\[2\cos\alpha=1:c\]
can also be written
\[\begin{gathered}\frac{\sin3\alpha}{2\sin2\alpha\cos\alpha}=1-c^{2},\quad\frac{\sin4\alpha}{2\sin3\alpha\cos\alpha}=1-\frac{c^{2}}{1-c^{2}},\\\frac{\sin5\alpha}{2\sin4\alpha\cos\alpha}=1-\frac{c^{2}}{1-\frac{c^{2}}{1-c^{2}}},\end{gathered}\]
etc.

Now if we set
\[b=-\frac{1}{4}a^{2}\sec\alpha^{2}=-a^{2}c^{2}\]
in the continued fractions denoted by \(B_3\), \(B_4\), \(\ldots\) in \Go{en-17-s2}{§ 2}, we get
\[\begin{gathered}B_3=a(1-c^{2}),\quad B_4=a\left(1-\frac{c^{2}}{1-c^{2}}\right),\\B_5=a\left(1-\frac{c^{2}}{1-\frac{c^{2}}{1-c^{2}}}\right),\end{gathered}\]
etc., that is, by what we just worked out,
\[B_3=\frac{a\sin3\alpha}{2\sin2\alpha\cos\alpha},\quad B_4=\frac{a\sin4\alpha}{2\sin3\alpha\cos\alpha},\quad B_5=\frac{a\sin5\alpha}{2\sin4\alpha\cos\alpha}\]
etc.

A glance shows that these expressions for \(B_3\), \(B_4\), \(\ldots\) meet the requirement we stated.

\NFolio{MB2}{399}\Sp{Additions}. \emph{a}) Combine these values of \(B_3\), \(\ldots\) with the equations (\Go{en-17-s2}{§ 2})
\[A_2=B_2=a,\quad A_3=A_2B_3,\quad A_4=A_3B_4,\quad\text{u. s. w.,}\]
and we get
\[A_3=\frac{a^{2}\sin3\alpha}{4\sin\alpha\cos\alpha^{2}},\quad A_4=\frac{a^{3}\sin4\alpha}{8\sin\alpha\cos\alpha^{3}},\quad\text{u. s. w.,}\]
and in general
\[A_n=\frac{a^{n-1}\sin n\alpha}{2^{n-1}\sin\alpha\cos\alpha^{n-1}}.\]

Substitute this value of \(A_n\) in \Go{en-eq-1386-5}{(5)}, putting \(-\frac{1}{4}a^{2}\sec\alpha^{2}\) in place of \(b\) at the same time, and we get the following series expansion, which may not have been given before.
\[\begin{aligned}\sin n\alpha=\sin\alpha&[(2\cos\alpha)^{n-1}-(n-2)(2\cos\alpha)^{n-3}+\\&+\frac{(n-3)(n-4)}{2}(2\cos\alpha)^{n-5}-\frac{(n-4)(n-5)(n-6)}{2\cdot 3}(2\cos\alpha)^{n-7}\\&+\text{etc., up to the first vanishing term}].\end{aligned}\]

\emph{b}) If \(\alpha\) is any constant angle and \(\varphi\) a variable angle, then the function
\[\sin(\alpha+\varphi):\sin\varphi=\sin\alpha\operatorname{cotg}\varphi+\cos\alpha\]
is periodic. Thus the sequence that arises when we put \(\varphi\) successively equal to \(\alpha\), \(2\alpha\), \(3\alpha\), \(\ldots\), that is, the sequence
\[\frac{\sin2\alpha}{\sin\alpha},\quad\frac{\sin3\alpha}{\sin2\alpha},\quad\frac{\sin4\alpha}{\sin3\alpha},\quad\text{etc.}\]
will also be periodic, at least to the extent that later terms always come back close to the earlier ones even if they are not identical to them.

Thus the continued fractions
\[k,\quad k-\frac{1}{k},\quad k-\frac{1}{k-\frac{1}{k}},\quad\text{etc.}\]
will also form such a periodic sequence when it is possible to put
\[k=2\cos\alpha\]
that is, when \(k\) lies between \(2\) and \(-2\), since the continued fractions then become
\[\sin2\alpha:\sin\alpha,\quad\sin3\alpha:\sin2\alpha,\quad\text{etc.}\]
\NFolio{MB2}{400}respectively. In this case the value of the continued fraction
\[k-\frac{1}{k-\ldots}\]
when continued without end is imaginary. For if we call this value \(x\), then
\[x=k-\frac{1}{x}\]
hence
\[x^{2}-kx+1=0\]
that is,
\[x^{2}-2\cos\alpha\cdot x+1=0.\]

If \(k\) is greater in absolute value than \(2\), then the further the continued fractions are carried, the more closely they approach, and as closely as we please, the root of larger absolute value of the two now real roots of the equation
\[x^{2}-kx+1=0.\]

\ShortRule
\Head{\HeadMark{17-h1422}{Involutions of Higher Order in a Plane}Involutions of Higher Order in a Plane.}
\SecKey{17-s7}§ 7. The inference we made in \Go{en-17-s3}{§ 3} in constructing a ternary involution, from the similarities
\[XMN\sim MNX_1\text{ and }X_1MN\sim MNX_2\]
to the similarity
\[X_2MN\sim MNX,\]
plainly still holds when \(X\), \(X_1\), \(X_2\) no longer lie on a straight line with \(M\) and \(N\) as they did there, so that the figures \(XMN\), etc., are actual triangles. If for simplicity we let all the points lie in a plane and construct the triangles named in the formulas with the same sense in that plane, then the point \(X_3\) derived from \(X_2\) in the same way as \(X_1\) was derived from \(X\) and \(X_2\) from \(X_1\) will coincide with \(X\).

The coincidence of \(X_4\) with \(X\) proved in \Go{en-17-s3}{§ 3} for the quaternary involution likewise still holds when the points \(X\), \(X_1\), \(\ldots\) and \(M\), \(L\), \(N\) lie in a plane through \(MN\) in place of a straight line, and each two triangles required by formulas (\emph{a}), (\emph{b}), (\emph{c}), (\emph{d}) to be similar also have the same sense in that plane. For choose \(X\) arbitrarily and construct the triangle \(LNX_1\sim XMN\). Here and in what follows the \NFolio{MB2}{401}sign \(\sim\) is to indicate that the two triangles have the same sense as well as being similar. Now
\[LN:NX_1=ML:NX_1=XM:MN\]
and the angle \(LNX_1=XMN\), so also \(MNX_1=XML\), and consequently the triangle \(MNX_1\sim XML\). Thus, as there,
\[LNX_2\sim LXM\tag{\emph{e}}\]
and likewise
\[LNX_4\sim LX_2M\tag{\emph{f}}\]
from which, again as there, we can infer
\[LX_4M\sim LNX_2.\tag{\emph{g}}\]
For in addition to the proportion already noted there that follows from (\emph{f}), the angles at \(L\) in (\emph{g}) are supplementary to the angles at \(L\) in (\emph{f}), making \(180^{\circ}\).

We can now expect that the analogous constructions for still higher orders of involution can likewise be transferred from a straight line to a plane. Thus in general, if on a straight line \(MN\) we make the segment \(LN\)
\[=\frac{1}{4}MN\sec\alpha^{2},\]
where
\[\alpha=\frac{p}{n}\cdot 180^{\circ}\]
(\Go{en-17-s6}{§§ 6} and \Go{en-17-s5}{5}), and then in a plane through \(MN\) start from any point \(X\) and determine the points \(X_1\), \(X_2\), \(\ldots\), \(X_{n-1}\), \(X_n\) by the formulas
\[LNX_1\sim XMN,\quad LNX_2\sim X_1MN,\quad\ldots,\quad LNX_n\sim X_{n-1}MN,\]
then \(X_n\) will coincide with \(X\).

In fact, imaginary quantities make it quite easy to show that we may carry over to the plane the proposition proved for the straight line. First imagine \(X\), \(X_1\), \(\ldots\) on the straight line \(LMN\) itself and assign an imaginary value to the freely chosen ratio \(MX:MN\), that is, put
\[MX:MN=\varrho(\cos\varphi+\sqrt{-1}\sin\varphi).\tag{\emph{i}}\]
Then all the other ratios \(NL:NX_1\), \(MX_1:MN\), etc., derivable from it and from the relative positions of \(M\), \(N\), and \(L\) will likewise be imaginary, and \(X\), \(X_1\), \(\ldots\) can be constructed as real points in a plane through \(MN\). For by (\emph{i}), \(X\) is a point in the plane whose distance from \(M\) is \(\varrho\cdot MN\) and whose connecting line \(MX\) makes an angle \(\varphi\) with \(MN\). \NFolio{MB2}{402}Because the ratios \(MX:MN\) and \(NL:NX_1\) are equal, the latter likewise equals
\[\varrho(\cos\varphi+\sqrt{-1}\sin\varphi)\]
and so \(X_1\) is a point in the plane for which
\[NL=\varrho\cdot NX_1\text{ and }X_1NL=\varphi.\]
Thus the triangles \(XMN\) and \(LNX_1\) are similar and have the same sense. And the same follows for the pairs of triangles \(X_1MN\) and \(LNX_2\), etc., from the proportions
\[MX_1:MN=NL:NX_2\]
etc. Hence, etc.

\SecKey{17-s8}§ 8. By \Go{en-17-s5}{§ 5} the points \(M\), \(N\), \(L\), \(X\), \(X_1\), \(\ldots\), \(X_{n-1}\) on a straight line stand in a relation such that when the point at infinity \(U\) of the line is included, the two systems
\[\EqKey{en-eq-1427-alpha}\text{(\(\alpha\))}\quad MUNXX_1\ldots X_{n-2}X_{n-1}\text{ and }\text{(\(\alpha_1\))}\quad UNLX_1X_2\ldots X_{n-1}X\]
are related by a collineation. But if the points \(X\), \(X_1\), \(\ldots\), \(X_{n-1}\) are determined in the way just described in a plane through the straight line \(LMN\), we soon see that the same two systems are related by a circular transformation.

For in two systems of points, each in a plane, related by a circular transformation, let \(A\), \(A'\) and \(B\), \(B'\) be two pairs of corresponding points, and let \(M\), \(N'\) be the central points of the two planes, that is, the two points each of which corresponds to all the points at infinity of the other plane. Then by \Go{en-11-s9}{§ 9} of my paper ``Die Theorie der Kreisverwandtschaft''\Fn{Cf. p. 257 of the present volume.} the two triangles \(MAB\) and \(N'B'A'\) are similar and have the same sense in the respective planes. Thus after arbitrarily choosing \(M\), \(N'\), \(A\), and \(A'\), and arbitrarily assigning the positive sense in each plane, we can immediately find, for every point \(B\) of one plane, the corresponding \(B'\) in the other. Given the system in the first plane, we can in this way construct in the second plane a system related to it by a circular transformation.

Now in the present case both systems lie in one and the same plane. For each point \(X\) of \Go{en-eq-1427-alpha}{(\(\alpha\))} the corresponding point \(X_1\) of (\(\alpha_1\)) is determined by constructing a triangle \(NX_1L\) similar to the triangle \(MNX\) and of the same sense. In the same way we find from \(X_1\), taken as a point of \Go{en-eq-1427-alpha}{(\(\alpha\))}, the point \(X_2\) \NFolio{MB2}{403}in (\(\alpha_1\)), and so on. Thus \(X\), \(X_1\), \(\ldots\) and \(X_1\), \(X_2\), \(\ldots\) form two systems related by a circular transformation, whose central points are \(M\) and \(N\) and in which \(N\), taken as a point of the former system, corresponds to \(L\) in the latter.

From this we draw the conclusion, important to our theory, \emph{that if we start with one or more arbitrary points \(X\), \(Y\), \(Z\), \(\ldots\) in the plane and determine for each the \(n-1\) associated points (using \(M\), \(N\), and \(L\)), then the system of all these points belongs together in an involution of \(n\)th order based on circular transformation, or cyclic involution.}

\SecKey{17-s9}§ 9. If the point \(X\) of the plane is to correspond to itself, the triangles \(MNX\) and \(NXL\) must be similar and have the same sense. The angle \(NMX\) must therefore equal \(XNL=XNM\), so \(MX=NX\) and hence also \(NL=LX\). Thus \(X\) is identical to the point \(C\) determined in \Go{en-17-s5}{§ 5}.

\emph{There is thus one point, or rather there are two points \(C\) and \(D\), each of which corresponds to itself in such a way that all the other \(n-1\) points derived from \(C\) or \(D\) coincide with \(C\) or \(D\), respectively.} They are the intersections of the perpendicular bisector of the line \(MN\) with a circle of center \(L\) and radius \(LN\) (cf. \Go{en-fig-MB2_403.3}{Fig. 3}). Equivalently, \emph{\(MCND\) is a rhombus whose angles}
\[DMC=CND=2\alpha\]
(\Go{en-17-s5}{§ 5}) \emph{equal the central angle, and whose angles}
\[MCN=NDM\]
\emph{equal the polygon angle of a regular \(n\)-gon.}

\Figs{\OneFig{MB2_403.3}{3}}
\SecKey{17-s10}§ 10. Since each of the two points \(C\) and \(D\) corresponds to itself, the theorem cited in \Go{en-17-s8}{§ 8} from my paper on circular transformation gives the triangle similarities
\[MCX\sim NX_1C\text{ and }MDX\sim NX_1D\]
and hence the proportions
\[MC:CX=NX_1:X_1C\text{ and }MD:DX=NX_1:X_1D\]
so
\[CX:DX=CX_1:DX_1\]
\NFolio{MB2}{404}and likewise
\[CX_1:DX_1=CX_2:DX_2\]
and so on. \emph{Thus the \(n\) points \(X\), \(X_1\), \(\ldots\) that belong together lie on a circle that cuts the line \(CD\) at right angles and divides it harmonically, say at \(A\) and \(B\), and whose diameter is therefore \(AB\)} (cf. \Go{en-fig-MB2_403.3}{Fig. 3}). Notice also that the various circles obtained by taking different positions for \(X\) include the straight line \(MN\) itself. Since a diameter of each divides \(CD\) harmonically, no two of these circles intersect. Thus each lies entirely on one side of \(MN\) or the other, and encloses either the point \(C\) or the point \(D\).

\SecKey{17-s11}§ 11. The similarity and agreement in sense of the triangles \(MCX\) and \(NX_1C\), and of the triangles \(MDX\) and \(NX_1D\), also give the angle equations
\[MXC=NCX_1\text{ and }MXD=NDX_1\]
and hence
\[MXD-MXC=NDX_1-NCX_1=NDX_1+X_1CN.\tag{\emph{a}}\]
But
\[MXD-MXC=CXD\]
and
\[NDX_1+DX_1C+X_1CN+CND=0.\]
So (\emph{a}) becomes
\[CXD=-DX_1C-CND\]
or
\[CX_1D-CXD=CND=2\alpha\]
which, since
\[CX_1D+X_1DX+DXC+XCX_1=0,\]
can also be written
\[X_1CX-X_1DX=2\alpha.\tag{\emph{b}}\]

Let us now call the figure just considered \(f\) and imagine another figure \(f'\) related to it by a circular transformation, in which the points \(A'\), \(B'\), \(C'\), \(D'\) corresponding to \(A\), \(B\), \(C\), \(D\) likewise lie on a straight line. But let \(C'\) be the midpoint of \(A'B'\), and thus the center of the circle with diameter \(A'B'\). This circle corresponds to the circle drawn earlier on \(AB\), which contains \(X\), \(X_1\), \(\ldots\), and so will \NFolio{MB2}{405}contain the points \(X'\), \(X_1'\), \(\ldots\). By this assumption, and by the harmonic division of \(AB\) at \(C\) and \(D\), \(D'\) is at infinity. Equation (\emph{b}) therefore reduces for the figure \(f'\) to
\[X_1'C'X'=2\alpha\]
and likewise
\[X_2'C'X_1'=2\alpha\]
and so on. Thus the figure \(X'X_1'X_2'\ldots X'_{n-1}\) is a regular \(n\)-gon inscribed in the circle with diameter \(A'B'\), and so is a regular \(n\)-gon with center \(C'\). Likewise any other \(n\) points of the figure \(f'\) that belong together form a regular \(n\)-gon with the same center.

\emph{A cyclic involution of \(n\)th order among points in a plane can therefore also be defined by saying that the figure of those points is related by a circular transformation to the figure formed in a plane by the vertices of a regular \(n\)-gon or of several such concentric \(n\)-gons.}

\SecKey{17-s12}§ 12. Draw a circle with \(CD\) as diameter in a plane perpendicular to the plane of the figure \(f\) (cf. \Go{en-fig-MB2_405.4}{Fig. 4}). From any point \(F\) of the circle drop a perpendicular to \(CD\), draw a sphere with the foot \(G\) as center and \(GF\) as radius, and project onto this sphere from \(F\) the points \(A\), \(B\), \(C\), \(D\), \(X\), \(\ldots\) of the figure \(f\) to \(A''\), \(B''\), \(C''\), \(D''\), \(X''\), \(\ldots\). Since the radius \(FG\) of the sphere is perpendicular to the plane of \(f\), this projection is stereographic. Thus the projection of the circle drawn in \(f\) with \(AB\) as diameter is also a circle and has \(A''B''\) for its diameter. Since \(CD\) is divided harmonically at \(A\) and \(B\), the lines \(FA\) and \(FB\) are also in harmonic position with respect to \(FC\) and \(FD\). And since by our \NFolio{MB2}{406}construction the angle \(CFD\) is a right angle, we have the equality of angles
\[AFC=CFB\]
and hence of arcs
\[A''C''=C''B''\]
on the sphere, where \(A''\), \(C''\), \(B''\) lie on one great circle. Thus \(C''\) is one pole of the circle with diameter \(A''B''\). The other pole is \(D''\).

\Figs{\OneFig{MB2_405.4}{4}}
In the same way, the stereographic projection onto the sphere of each of the other circles of the figure \(f\) considered in \Go{en-17-s10}{§ 10} is a circle with poles \(C''\) and \(D''\). Thus all these circles on the sphere are parallel to one another and have \(C''D''\) for their common axis. And each circle is divided into \(n\) equal parts by the \(n\) points that are the projections of the \(n\) points of the corresponding circle in \(f\).

To prove this just for the spherical circle with diameter \(A''B''\), project it and its \(n\) points \(X''\), \(X_1''\), \(\ldots\), \(X''_{n-1}\) from \(D''\) onto a plane \(\varepsilon\) that cuts the axis \(C''D''\) at right angles. This projection is again stereographic. Moreover, since \(\varepsilon\) is parallel to the plane of the circle with diameter \(A''B''\), the projected figure is similar to that circle with its \(n\) points. The center of the circle projected onto \(\varepsilon\) is thus the projection of \(C''\), and the projection of \(D''\) is at infinity in \(\varepsilon\). Now any two stereographic projections of the same figure on a sphere are related by a circular transformation, since the stereographic projection of any circle of a sphere is again a circle. Thus the original figure \(f\), consisting of the points \(A\), \(B\), \(C\), \(D\), the circle with diameter \(AB\), and the \(n\) points \(X\), \(\ldots\), \(X_{n-1}\) on it, is related by a circular transformation to the figure we now have in \(\varepsilon\). In the latter figure the projection of \(D''\), or the point corresponding to \(D\) in the figure \(f\), is at infinity. Thus by \Go{en-17-s11}{§ 11} the circle \(\varepsilon\) is divided by its \(n\) points into equal parts, and by the similarity of the two circular figures the spherical circle with diameter \(A''B''\) is likewise divided into equal parts by its \(n\) points.

These considerations give the following result.

\emph{A system of points in a plane forming a cyclic involution of \(n\)th order can be viewed in countless ways (since \(F\) can be chosen freely on the circle with diameter \(CD\)) as the stereographic projection of a symmetric system of \(n\)th order of points on a sphere. This means a system that, when the sphere is turned about one of its axes through \(360^{\circ}:n\),} \NFolio{MB2}{407}\emph{coincides with itself again. For each set of \(n\) corresponding points on the sphere lies on a circle and divides it into \(n\) equal parts. All these circles are parallel, and their common axis meets the sphere at the two points whose projections are the points (\(C\) and \(D\)) of the plane that correspond to themselves.}

Here the straight line \(MN\) is the projection of the parallel circle passing through the viewpoint \(F\). And if \(F\) itself is taken as one of the division points of this circle, then \(M\), \(N\), \(L\) are the projections of the immediately preceding and the two immediately following division points.

It also follows from the theory of stereographic projection that every circle drawn in the plane of \(f\) through \(C\) and \(D\) cuts each of the circles with diameter \(AB\), etc., at right angles, and that if \(X\), \(X_1\) are two successive division points of one of the latter circles, then the circles \(CXD\) and \(CX_1D\) meet at an angle of
\[\frac{p}{n}\cdot360^{\circ}=2\alpha.\]

\ShortRule
I would like to add a consequence of \Go{en-17-s6}{§ 6}. If the number of individual fractions \(\frac{1}{x}\) in the equation
\[x-\frac{1}{x-\frac{1}{\begin{array}{l}x-\ldots\\\quad\frac{1}{x-\frac{1}{x}}\end{array}}}=0\]
is \(n\), so that the equation itself is of degree \((n+1)\), then its \(n+1\) roots
\[=2\cos\frac{1}{n+2}\cdot180^{\circ},\quad2\cos\frac{2}{n+2}\cdot180^{\circ},\ldots,\quad2\cos\frac{n+1}{n+2}\cdot180^{\circ}.\]

\selectlanguage{english}\frenchspacing
\UnitStart{18}{No. 18}{18. Theory of Projective Involution of Pairs of Points in a Plane and in Space (1856)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~8 (1856). \emph{Gesammelte Werke}~II (1886), pp.~409--432}
\PaperTitle{\NFolio{MB2}{409}Theory of Projective Involution of Pairs of Points in a Plane and in Space.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1856, vol. 8, p. 143--162.]}
\NFolio{MB2}{411}I already sought to explain the nature of this involution in the 1855 volume of these Berichte\Fn{Ueber Erweiterungen des Begriffes der Involution von Puncten, p. 373 ff. of the present volume.}. I took the simplest involution, symmetric involution, as my starting point, thus beginning with a system of points symmetric in pairs with respect to one and the same element. This element was a point of the line for a system of points on a straight line, either a point or a straight line of the plane for a plane system, and either a point, a straight line, or a plane for a system in space. I then constructed systems related to these by a collineation, and so found systems of pairs of points in projective involution. From the symmetry of the original systems and the nature of the relationship of collineation it followed that the resulting projective involution consisted in the harmonic division of each pair of points by the same two elements. These two elements were two points of the line for a system on a straight line, a point and a straight line of the plane for a plane system, and either a point and a plane or two straight lines for a system in space.

Yet in the same volume of the Berichte\Fn{Ueber Involutionen höherer Ordnung, p. 383 ff. of the present volume.} I already noted that when we derive projective involution, or involution based on any more general relationship, from symmetric involution, which rests on equality and similarity, we cannot be sure of finding the full range of conditions under which the former holds. Constructing a figure related by a collineation to a symmetric figure does \NFolio{MB2}{412}always give a projective involution, but some possible projective involutions may fall outside this construction. For this reason, and because projective involution of pairs of points \emph{on a straight line} is the very relation known up to now as involution and has already been adequately investigated, I have derived the conditions for the involution named in the title directly from the general concept of involution, using the familiar analytic formulas for the relationship of collineation between two systems in the plane or in space. In view of several remarkable relations that came to light in the process, I hope that treating the subject in a little more detail will not seem altogether superfluous.

\ShortRule
\Head{\HeadMark{18-h1452}{Projective Involution of Pairs of Points in a Plane}Projective Involution of Pairs of Points in a Plane.}
\SecKey{18-s1}§ 1. Take two systems of points \(\Sigma\) and \(\Sigma'\) in a plane, related by a collineation. With respect to two axes meeting at an arbitrary angle in the plane, let \(x\), \(y\) be the coordinates of a point \(P\) of \(\Sigma\), and \(x'\), \(y'\) the coordinates of the corresponding point \(P'\) in \(\Sigma'\). Then, as we know,
\[x'=\frac{a+bx+cy}{k+lx+my},\quad y'=\frac{f+gx+hy}{k+lx+my}\]
where \(a\), \(b\), \(\ldots\), \(l\), \(m\) are quantities that are constant from one pair of corresponding points to another.

Now if these pairs are also to be in involution, each point \(P'\), when viewed as belonging to \(\Sigma\), must have the point \(P\) corresponding to it in \(\Sigma'\). Thus we must also have
\[x=\frac{a+bx'+cy'}{k+lx'+my'},\quad y=\frac{f+gx'+hy'}{k+lx'+my'}.\]

Eliminate \(x'\) and \(y'\) from these two equations using the two preceding ones. This gives two equations between \(x\), \(y\) and the constants \(a\), \(b\), \(\ldots\), \(l\), \(m\). Since \((x,y)\) can be any point of the plane, each equation must hold for all values of \(x\) and \(y\). The equations between the constants required for the pairs of points to be in involution then follow directly.

\NFolio{MB2}{413}To simplify the required calculation as much as possible, first take the straight line whose equation is
\[k+lx+my=0\]
as one of the two axes, say the \(x\)-axis. Since this axis has equation \(y=0\), the preceding four equations reduce to
\[\EqKey{en-eq-1456-1}\EqKey{en-eq-1456-3}\EqKey{en-eq-1456-2}\EqKey{en-eq-1456-4}\begin{aligned}&\text{(1)}\quad x'=\frac{a+bx+cy}{y},&\qquad&\text{(3)}\quad x=\frac{a+bx'+cy'}{y'},\\&\text{(2)}\quad y'=\frac{f+gx+hy}{y},&\qquad&\text{(4)}\quad y=\frac{f+gx'+hy'}{y'}.\end{aligned}\]
Next take the line whose equation is \(x=c\) as the \(y\)-axis, that is, write \(c+x\) and \(c+x'\) in place of \(x\) and \(x'\). This does not change the form of \Go{en-eq-1456-2}{(2)} and \Go{en-eq-1456-4}{(4)}, while \Go{en-eq-1456-1}{(1)} and \Go{en-eq-1456-3}{(3)} take the simpler form
\[\EqKey{en-eq-1456-1S}\EqKey{en-eq-1456-3S}\text{(1*)}\quad x'=\frac{a+bx}{y},\qquad\text{(3*)}\quad x=\frac{a+bx'}{y'}.\]

The remaining step, substituting the values of \(x'\) and \(y'\) from \Go{en-eq-1456-1S}{(1*)} and \Go{en-eq-1456-2}{(2)} into \Go{en-eq-1456-3S}{(3*)} and \Go{en-eq-1456-4}{(4)}, now gives
\[(f+gx+hy)x-ay-b(a+bx)=0\]
and
\[(f+gx+hy)(y-h)-fy-g(a+bx)=0\]
Since \(x\) and \(y\) are arbitrary, we set the coefficients of \(xx\), \(xy\), \(x\), \(y\) in the first of these equations individually equal to \(0\), giving
\[g=0,\quad h=0,\quad f=b^{2},\quad a=0\]
These values satisfy the second equation as well as the first for all values of \(x\) and \(y\). The last four equations are therefore the conditions for involution. Equations \Go{en-eq-1456-1S}{(1*)} and \Go{en-eq-1456-2}{(2)} thus become
\[\EqKey{en-eq-1457-1}\EqKey{en-eq-1457-2}\text{(1)}\quad x'=\frac{bx}{y},\qquad\text{(2)}\quad y'=\frac{b^{2}}{y}\]
from which we get, as the nature of involution requires,
\[\EqKey{en-eq-1457-3}\text{(3)}\quad x=\frac{bx'}{y'},\qquad\text{(4)}\quad y=\frac{b^{2}}{y'}.\]

\SecKey{18-s2}§ 2. \Sp{Consequences}. \emph{a}) We will call two points forming a pair in involution, such as \((x,y)\) and \((x',y')\) or \(P\) and \(P'\), \Sp{conjugate} points, and consider first those \NFolio{MB2}{414}points of the plane that are conjugate to themselves and are therefore called \Sp{double points}. For these \(x'\) equals \(x\) and \(y'\) equals \(y\), so by equations \Go{en-eq-1457-1}{(1)} and \Go{en-eq-1457-2}{(2)},
\[x(y-b)=0\text{ and }y^{2}-b^{2}=0.\]

Both equations are satisfied by \(y=b\) and any value of \(x\), and also by \(y=-b\) and \(x=0\). Thus every point of the straight line \(y=b\) is a double point. We will therefore call this line a \Sp{double line} and denote it by \(d\). The point \((0,-b)\) is an isolated double point, which we will call \(D\).

\emph{b}) For \(y=0\), \(x'\) and \(y'\) become infinitely large. The points conjugate to the points of the \(x\)-axis are thus at infinity. Conversely, the conjugates of all points at infinity lie on the \(x\)-axis. Since it lies midway between the isolated double point \((0,-b)\) and the double line (\(y=b\)), to which it is parallel, we will call it the \Sp{midline} and denote it by \(m\).

\emph{c}) From \Go{en-eq-1457-2}{(2)} we have
\[y'(b+y)=b(b+y')\]
and this combined with \Go{en-eq-1457-3}{(3)} gives
\[b+y:b+y'=x:x'\]
the condition for the points \((x,y)\), \((x',y')\), and \((0,-b)\) to lie on a straight line. \emph{Thus any two conjugate points \(P\) and \(P'\) lie on a straight line with the isolated double point.}

\emph{d}) Take the straight line \(PP'\) through \(D\) as the \(y\)-axis, which likewise meets \(D\), and suppose this line (cf. \Go{en-fig-MB2_414.1}{Fig. 1}) cuts the double line \(d\) at \(E\) and the midline \(m\) at \(M\). Then
\[\begin{aligned}&MD=-b,&\quad&MP=y,\\&ME=b,&\quad&MP'=y';\end{aligned}\]
so by [2],
\[MP\cdot MP'=MD^{2}=ME^{2}\]
from which we further conclude that \(PP'\) is divided harmonically at \(D\) and \(E\). Thus \emph{any two conjugate points \(P\) and \(P'\) lie in harmonic position} \NFolio{MB2}{415}\emph{with respect to the two double points on their line, the isolated point \(D\) and the intersection \(E\) of their line with the double line \(d\).} At the same time this shows how, given \(D\) and \(d\), we can easily find for each point \(P\) of the plane \(Dd\) its conjugate \(P'\).

\Figs{\OneFig{MB2_414.1}{1}}
\SecKey{18-s3}§ 3. We can also reach the same results by the following purely geometric considerations.

1) Suppose we are to construct for a system \(\Sigma\) of points in a plane a system \(\Sigma'\) related to it by a collineation and thus likewise lying in a plane. Given four points of \(\Sigma\), no three on a straight line, we can choose the four corresponding points of \(\Sigma'\) arbitrarily, provided no three of these lie on a straight line either. Then the point corresponding to any fifth point of \(\Sigma\) can be found unambiguously in \(\Sigma'\) (Baryc. Calcul, \GoV{I}{en-1.2-s229}{§ 229}).

2) Accordingly, let \(A\), \(A'\), \(B\), \(B'\) be the four given points of the system \(\Sigma\) to which the four points \(A'\), \(A\), \(B'\), \(B\) in \(\Sigma'\) are to correspond respectively. We are now to determine the point \(P'\) of \(\Sigma'\) corresponding to a fifth point \(P\) of \(\Sigma\). By this assumption, first of all, both systems lie in one and the same plane. Moreover, by the nature of the relationship of collineation, the points \(AA'\cdot BB'\), \(AB\cdot A'B'\), \(AB'\cdot A'B\) in \(\Sigma\), that is, the intersections of the straight lines \(AA'\) and \(BB'\), etc., correspond respectively to the points \(A'A\cdot B'B\), \(A'B'\cdot AB\), \(A'B\cdot AB'\). Thus each of these three points corresponds to itself and is therefore a double point. We will call these three double points \(D\), \(L\), \(M\), in that order.

3) Since \(L\) and \(M\) are double points, the point \(LM\cdot AA'\) corresponds to the point \(LM\cdot A'A\), that is, to itself. Denote this new double point on \(LM\) by \(F\).

4) If three double points \(L\), \(M\), \(F\) lie on a straight line, then any fourth point \(X\) of this line, which we call \(d\), is also a double point, so the line itself is a double line. For the point \(X'\) corresponding to \(X\) must also lie on \(d\). And since each of the points \(L\), \(M\), \(F\) corresponds to itself, the cross-ratio of \(L\), \(M\), \(F\), \(X'\) must equal the cross-ratio \NFolio{MB2}{416}of \(L\), \(M\), \(F\), \(X\). Hence \(X'\) is identical to \(X\), and consequently \(X\) is a double point.

\Figs{\OneFig{MB2_415.2}{2}}
5) Now to determine the point \(P'\) of \(\Sigma'\) corresponding to \(P\), taken as a point of \(\Sigma\) (cf. \Go{en-fig-MB2_415.2}{Fig. 2}), take the points
\[PB'\cdot d=Q\text{ and }PD\cdot d=R\]
which both correspond to themselves as points of the straight line \(d\). Since \(B'\), \(Q\), \(P\) of \(\Sigma\) lie on a straight line, the corresponding \(B\), \(Q\), \(P'\) in \(\Sigma'\) also lie on a straight line. Likewise \(D\), \(R\), \(P'\) lie on a straight line because \(D\), \(R\), \(P\) do. Thus we have found \(P'\) as the intersection of \(PD\) and \(BQ\), where \(Q\) is the intersection of \(PB'\) and \(d\), and \(D\) and \(d\) are determined from \(A\), \(A'\), \(B\), \(B'\) in the way described.

6) By the theorem that each of the three diagonals of a complete quadrilateral \(AB'A'B\), say \(BB'\), is divided harmonically by the other two, \(AA'\) and \(LM\), the points \(B'\) and \(B\) are in harmonic position with respect to \(D\) and \(G\) \((=BB'\cdot LM)\). So \(P\) and \(P'\) are also in harmonic position with respect to \(D\) and \(R\), that is, to \(D\) and \(d\), since the three lines \(B'P\), \(BP'\), \(GR\) meet at a point \(Q\). This agrees with the result already reached in \Go{en-18-s2}{§ 2}.

7) Thus if we start with \(P'\) as a point of the system \(\Sigma\) and look for the corresponding point in \(\Sigma'\), that point is again \(P\). So \(P\) and \(P'\) are conjugate in the involution, just as the two pairs \(A\) and \(A'\), \(B\) and \(B'\) were by assumption. We can therefore arrange all points of the plane into such pairs as soon as we are given just two of the pairs.

\Sp{Addition}. Suppose two systems of points \(A\), \(B\), \(\ldots\) and \(A'\), \(B'\), \(\ldots\) in two different planes \(\varepsilon\) and \(\varepsilon'\) are in perspective, so that all the straight lines \(AA'\), \(BB'\), \(\ldots\) joining corresponding points intersect at a point \(O\). Thus any two corresponding straight lines, such as \(AB\) and \(A'B'\), meet in \((\varepsilon, \varepsilon')\), that is, in the line of intersection of \(\varepsilon'\) and \(\varepsilon\). As is well known, this perspective relation persists if we rotate one plane with its points about \((\varepsilon, \varepsilon')\), even when such a rotation brings one plane into coincidence with the other.

It is now easy to see that this last arrangement is the one in which the two systems \(\Sigma\) and \(\Sigma'\) studied above lie. The line \(d\) was the intersection of \(\varepsilon\) and \(\varepsilon'\), and \(D\) is the position of \(O\) after \NFolio{MB2}{417}\(\varepsilon\) and \(\varepsilon'\) have been brought into coincidence. There is also the special circumstance that gives rise to the involution of the two systems. The two straight lines \(u\) in \(\varepsilon\) and \(u'\) in \(\varepsilon'\), which contain the points corresponding to the points at infinity of \(\varepsilon'\) and \(\varepsilon\), likewise coincide when \(\varepsilon'\) and \(\varepsilon\) coincide. For in the preceding construction the conjugates of the points at infinity of the plane lay on the midline, parallel to \(d\) and midway between \(D\) and \(d\). Now \(u\) and \(u'\) are the two straight lines parallel to \((\varepsilon, \varepsilon')\) along which \(\varepsilon\) and \(\varepsilon'\) are cut by two planes drawn through \(O\) parallel to \(\varepsilon'\) and \(\varepsilon\). Thus the coincidence of \(u'\) and \(u\) required for involution is possible when \(u\) and \(u'\) are equally far from \((\varepsilon, \varepsilon')\), and for this it is necessary and sufficient that \(O\) be equally far from \(\varepsilon\) and \(\varepsilon'\).

An involution of points in a plane can therefore also be obtained by the following construction. Project a system of points \(A\), \(B\), \(\ldots\) in a plane \(\varepsilon\) onto another plane \(\varepsilon'\) as \(A'\), \(B'\), \(\ldots\), along lines from a point \(O\) equidistant from \(\varepsilon\) and \(\varepsilon'\). Then rotate one plane and its points about its line of intersection \(d\) with the other until the sides of the two planes that initially faced \(O\) coincide. The pairs \(A\) and \(A'\), \(B\) and \(B'\), etc., now lying in one plane, will then be in involution.

\ShortRule
\Head{\HeadMark{18-h1477}{Projective Involution of Pairs of Points in Space}Projective Involution of Pairs of Points in Space.}
\SecKey{18-s4}§ 4. As before, let us first work out the condition for involution analytically. With respect to three coordinate axes meeting at arbitrary angles, let \((x, y, z)\) and \((x', y', z')\) be two corresponding points of two systems \(\Sigma\) and \(\Sigma'\) in space related by a collineation. Then
\[\begin{gathered}x'=\frac{a+bx+cy+dz}{\zeta},\quad y'=\frac{f+gx+hy+iz}{\zeta},\\ z'=\frac{k+lx+my+nz}{\zeta},\end{gathered}\]
where
\[\zeta=\alpha+\beta x+\gamma y+\delta z.\]
Accordingly \(\zeta=0\) is the equation of the plane whose points, taken as points of the system \(\Sigma\), have their corresponding points in \(\Sigma'\) \NFolio{MB2}{418}at infinity. Thus if for simplicity we take this plane as the plane of \(x\), \(y\), the previous equations become
\[x'=\frac{a+bx+cy+dz}{z},\quad \text{etc.}\]
or
\[\EqKey{en-eq-1478-1}\EqKey{en-eq-1478-2}\EqKey{en-eq-1478-3}\begin{gathered}\text{(1)}\quad z(x'-d)=a+bx+cy,\qquad \text{(2)}\quad z(y'-i)=f+gx+hy,\\ \text{(3)}\quad zz'=k+lx+my+nz.\end{gathered}\]

To simplify further, leave the directions of the axes unchanged and take \((d, i, 0)\) as their common origin. This reduces \Go{en-eq-1478-1}{(1)} and \Go{en-eq-1478-2}{(2)} to the form
\[\EqKey{en-eq-1479-1S}\EqKey{en-eq-1479-2S}\text{(1*)}\quad zx'=a+bx+cy,\qquad \text{(2*)}\quad zy'=f+gx+hy.\]

Now for the correspondence of points in \(\Sigma\) and \(\Sigma'\) to be involutory, we must be able to interchange \(x\), \(y\), \(z\) with \(x'\), \(y'\), \(z'\) in \Go{en-eq-1479-1S}{(1*)}, \Go{en-eq-1479-2S}{(2*)}, and \Go{en-eq-1478-3}{(3)}, so that we must also have
\[\EqKey{en-eq-1480-4}\EqKey{en-eq-1480-5}\begin{gathered}\text{(4)}\quad z'x=a+bx'+cy',\qquad \text{(5)}\quad z'y=f+gx'+hy',\\ \text{(6)}\quad z'z=k+lx'+my'+nz'.\end{gathered}\]
To find the required conditions, we eliminate \(x'\), \(y'\), \(z'\) from equations \Go{en-eq-1479-1S}{(1*)}, \Go{en-eq-1479-2S}{(2*)}, \Go{en-eq-1478-3}{(3)}, \Go{en-eq-1480-4}{(4)}, \(\ldots\). To do so, multiply \Go{en-eq-1480-4}{(4)} and \Go{en-eq-1480-5}{(5)} by \(z\) and then substitute for \(zx'\), \(zy'\), \(zz'\) their values from \Go{en-eq-1479-1S}{(1*)}, \Go{en-eq-1479-2S}{(2*)}, \Go{en-eq-1478-3}{(3)}. This gives
\[\begin{aligned}(k+lx+my+nz)x&=az+b(a+bx+cy)+c(f+gx+hy),\\ (k+lx+my+nz)y&=fz+g(a+bx+cy)+h(f+gx+hy),\end{aligned}\]
from which, since \(x\), \(y\), \(z\) are independent, we infer
\[\begin{gathered}k=b^{2}+cg=cg+h^{2},\quad l=0,\quad m=0,\quad n=0,\quad a=0,\\ f=0,\quad c(b+h)=0,\quad g(b+h)=0.\end{gathered}\]

Thus \Go{en-eq-1479-1S}{(1*)}, \Go{en-eq-1479-2S}{(2*)}, \Go{en-eq-1478-3}{(3)} reduce to the equations
\[zx'=bx+cy,\quad zy'=gx+hy,\quad zz'=k\]
whose constants satisfy the equations
\[\EqKey{en-eq-1481-7}\EqKey{en-eq-1481-8}\EqKey{en-eq-1481-9}\begin{gathered}\text{(7)}\quad b^{2}=h^{2}=k-cg,\qquad \text{(8)}\quad c(b+h)=0\\ \text{(9)}\quad g(b+h)=0\end{gathered}.\]

Now \Go{en-eq-1481-7}{(7)} gives \(h\) equal to either \(+b\) or \(-b\). In the first case, by \Go{en-eq-1481-8}{(8)} and \Go{en-eq-1481-9}{(9)}, we must set \(c=0\) and \(g=0\), and thus have
\[\EqKey{en-eq-1482-I}zx'=bx,\quad zy'=by,\quad zz'=b^{2}.\tag{I}\]
\NFolio{MB2}{419}In the second case \Go{en-eq-1481-8}{(8)} and \Go{en-eq-1481-9}{(9)} are already satisfied, and the equations that hold are
\[\EqKey{en-eq-1482-II}zx'=bx+cy,\quad zy'=gx-by,\quad zz'=b^{2}+cg.\tag{II}\]

Finally, a glance shows that if we interchange \(x\), \(y\), \(z\) with \(x'\), \(y'\), \(z'\) in \Go{en-eq-1482-I}{(I)} to get the equations
\[z'x=bx',\quad z'y=by',\quad z'z=b^{2},\]
those equations also follow directly from \Go{en-eq-1482-I}{(I)}, as the nature of involution requires. And a simple calculation shows that the same holds for equations \Go{en-eq-1482-II}{(II)}.

\SecKey{18-s5}§ 5. There are thus two different kinds of projective involution in space, expressed by equations \Go{en-eq-1482-I}{(I)} and \Go{en-eq-1482-II}{(II)}\Fn{The first kind corresponds to symmetry with respect to a point as well as symmetry with respect to a plane. The second corresponds to symmetry with respect to a straight line. Cf. the 1855 volume of these Berichte, Ueber Erweiterungen des Begriffes der Involution von Puncten, \Go{en-16-s2}{§ 2} there, p. 376 of the present volume.}. To study them more closely, let us begin as we did for involution in a plane, by determining for each kind its double points, that is, the points for which \(x'=x\), \(y'=y\), \(z'=z\).

Under this assumption equations \Go{en-eq-1482-I}{(I)} become
\[(z-b)x=0,\quad (z-b)y=0,\quad z^{2}-b^{2}=0\]
and these equations are satisfied both by \(z=b\), with \(x\) and \(y\) left arbitrary, and by \(z=-b\) and \(x=0\), \(y=0\). Thus the first kind of involution has a \Sp{double plane} \((z=b)\), or a plane in which every point is conjugate to itself, and an isolated \Sp{double point} \((0, 0, -b)\). Denote the former by \(\delta\) and the latter by \(D\). Parallel to \(\delta\) and midway between \(\delta\) and \(D\) lies the plane \((z=0)\), whose points are conjugate to the points at infinity of space and which we will call the \Sp{midplane}.

Now let \(P\) and \(P'\) be any two conjugate points, and let the straight line \(PD\) meet the double plane \(\delta\) at \(R\). By the law of collineation, since \(P\), \(D\), \(R\) lie on a straight line, their corresponding points \(P'\), \(D\), \(R\) must also lie on a straight line. Thus any two conjugate points \(P\) and \(P'\) lie on a straight line with the isolated double point \(D\). The two cross-ratios by which \(DR\) is divided at \(P\) and \(P'\), and \(DR\) at \(P'\) and \(P\), must also be equal. But if \(P\) and \(P'\) are to be distinct, this is possible \NFolio{MB2}{420}only when \(P\) and \(P'\) are in harmonic position with respect to \(D\) and \(R\). \emph{The straight line joining two conjugate points is therefore divided harmonically by the isolated double point, which always lies on it, and by the double plane.}

The fundamental properties of the first kind of involution in space are thus entirely analogous to those we found for involution in a plane. It is clear that, as in the plane (\Go{en-18-s2}{§ 2}), we could also have derived them in full from equations \Go{en-eq-1482-I}{(I)} without using any geometric considerations.

\SecKey{18-s6}§ 6. For the second kind of involution, represented by \Go{en-eq-1482-II}{(II)}, the equations for the double points are
\[(z-b)x=cy,\quad (z+b)y=gx,\quad z^{2}-b^{2}=cg\]
Each of these three equations follows from the other two, so together they describe a line, a system of two straight lines in fact, in place of a single point. If we put the constant
\[b^{2}+cg=p^{2}\]
then the equations for one line \((d_1)\) and the other \((d_2)\) are respectively
\[(b-p)x+cy=0,\quad z=p\]
and
\[(b+p)x+cy=0,\quad z=-p.\]
Exactly the points of these two straight lines are double points. Thus the second kind of involution has two \Sp{double lines} \(d_1\) and \(d_2\) parallel to the plane of \(x\), \(y\), or the midplane, at equal distances on opposite sides of it. This holds, however, only on the assumption that \(b^{2}+cg\) is positive and thus \(p\) is real. In the opposite case \(d_1\) and \(d_2\) are imaginary and no point of space is then a double point.

\SecKey{18-s7}§ 7. If the two double lines are real, equations \Go{en-eq-1482-II}{(II)} take their simplest form if we keep the \(z\)-axis unchanged and take as the \(x\)- and \(y\)-axes the projections of the double lines \(d_1\) and \(d_2\) onto the plane \(z=0\) along parallels to the \(z\)-axis. The equations for \(d_1\) and \(d_2\) then become, respectively,
\[y=0,\quad z=p\text{ and }x=0,\quad z=-p\]
To carry out this transformation of coordinates, recall that we made no special assumption in drawing the \NFolio{MB2}{421}\(x\)- and \(y\)-axes through \(O\), the intersection of the \(z\)-axis with the plane \(z=0\). Thus equations \Go{en-eq-1482-II}{(II)} keep the same form from one system of \(x\)- and \(y\)-axes through \(O\) to another. Only the values of the constants \(b\), \(c\), \(g\) change.

Accordingly, we can and will choose these constants so that, for every point of the double line \(d_1\), whose equations are to be
\[y=0,\quad z=p\]
we have
\[x'=x,\quad y'=y=0,\quad z'=z=p.\]
Equations \Go{en-eq-1482-II}{(II)} then reduce to
\[px=bx,\quad 0=gx,\quad p^{2}=b^{2}+cg\]
from which
\[p=b\text{ and }g=0\]
follows.

Likewise for every point of the double line \(d_2\), that is, the line \((x=0, z=-p)\), we must set
\[x'=x=0,\quad y'=y,\quad z'=z=-p.\]
Substitution of these values of the coordinates into \Go{en-eq-1482-II}{(II)} gives
\[0=cy,\quad -py=-by\]
so \(c=0\) and, as above, \(p=b\).

We can also express the assumption just made as follows. If \(D_1\) and \(D_2\) are any two points on the double lines \(d_1\) and \(d_2\), taken to be real, take the straight line \(D_2D_1\) as the \(z\)-axis and the lines through the midpoint \(O\) of \(D_2D_1\) parallel to \(d_1\) and \(d_2\) as the \(x\)- and \(y\)-a\emph{x}es. Under this assumption, then, we find the equations between the coordinates of any two conjugate points by putting
\[c=g=0\]
in \Go{en-eq-1482-II}{(II)}, giving
\[\EqKey{en-eq-1492-IIS}zx'=bx,\quad zy'=-by,\quad zz'=b^{2}\tag{II*}\]
with
\[b=D_2O=OD_1.\]

\SecKey{18-s8}§ 8. In place of equations \Go{en-eq-1492-IIS}{(II*)} we can also write
\[z(x'+y')=b(x-y),\quad z(x'-y')=b(x+y),\quad zz'=b^{2}.\tag{II\(_*\)}\]
Now take two new axes in place of the \(x\)- and \(y\)-axes on which these \NFolio{MB2}{422}equations are based, with equations in terms of the former axes given by
\[x+y=0\text{ and }x-y=0.\]
If we call the coordinates of two conjugate points with respect to the new axes \(t\), \(u\) and \(t'\), \(u'\), then we must put
\[x+y=ku,\quad x-y=lt\]
and likewise
\[x'+y'=ku',\quad x'-y'=lt'.\]
The equations \Go{en-eq-1482-II}{(II\(_*\))} then become
\[kzu'=blt,\quad lzt'=bku,\quad zz'=b^{2}\]
or, if we set the constants
\[\frac{bl}{k}=m\text{ and }\frac{bk}{l}=n,\]
we get
\[\EqKey{en-eq-1493-IISS}zu'=mt,\quad zt'=nu,\quad zz'=mn\tag{II**}\]
These equations have the same form as \Go{en-eq-1482-II}{(II)} with \(b=0\).

For the two double lines in this coordinate system we have
\[zu=mt,\quad zt=nu,\quad z^{2}=mn\]
and thus their equations are
\[u=\sqrt{\frac{m}{n}}\cdot t,\quad z=\sqrt{mn}\text{ and }u=-\sqrt{\frac{m}{n}}\cdot t,\quad z=-\sqrt{mn}.\]

The two double lines are therefore real or imaginary according as \(m\) and \(n\) have the same or different signs. When the lines are real, equations \Go{en-eq-1493-IISS}{(II**)} are as general as \Go{en-eq-1492-IIS}{(II*)}, and so as general as \Go{en-eq-1482-II}{(II)}. And since \Go{en-eq-1493-IISS}{(II**)} also include the case of two imaginary double lines, they express precisely the same involutory relations as \Go{en-eq-1482-II}{(II)}, in the simplest possible form.

\Sp{Additions}. \emph{a}) \emph{Because \(zz'=mn\), either any two conjugate points always lie on the same side of the midplane, or any two always lie on different sides of it. In the first case the two double lines are real, and in the second imaginary.}

\emph{b}) If the two double lines are real and we draw through an arbitrary point \(P\) a straight line that meets both, say at \(S\) and \(T\), then, since \(S\) and \(T\) are conjugate to themselves, the point \(P'\) conjugate to \(P\) also lies on this line. Thus \(PP'\) is divided harmonically \NFolio{MB2}{423}by the two double lines (at \(S\) and \(T\)) (cf. \Go{en-18-s5}{§ 5}). \emph{Conversely, every straight line joining two conjugate points meets the two double lines and is divided harmonically by them.}

\emph{c}) The two equations
\[zu=mt\text{ and }zt=nu\]
represent two hyperbolic paraboloids, each of which can be generated by a straight line that intersects the \(z\)-axis and moves parallel to the plane of \(t\), \(u\). The two surfaces therefore intersect along the \(z\)-axis, and also along two real or imaginary straight lines parallel to the plane of \(t\), \(u\), the two double lines of the involution.

\SecKey{18-s9}§ 9. Equations \Go{en-eq-1493-IISS}{(II**)}, or the equations
\[zx'=cy,\quad zy'=gx,\quad zz'=cg\tag{\(A\)}\]
that follow from \Go{en-eq-1482-II}{(II)} if we put \(b=0\), can also be deduced very easily and directly from the general equations
\[\EqKey{en-eq-1499-1}\EqKey{en-eq-1499-2}\text{(1)}\quad zx'=a+bx+cy+dz,\qquad \text{(2)}\quad zy'=f+gx+hy+iz\]
(\Go{en-18-s4}{§ 4}). For it is clear at a glance that in (\(A\)) the conjugate of each point in the plane of \(x\), \(z\) lies in the plane of \(y\), \(z\), and conversely. Now suppose that this condition, \emph{always admissible in general}, is to hold for equations \Go{en-eq-1499-1}{(1)} and \Go{en-eq-1499-2}{(2)}. First, if for \(y=0\) we are to have \(x'=0\) whatever the values of \(x\) and \(z\), then by \Go{en-eq-1499-1}{(1)}, \(a\), \(b\), and \(d\) must be zero. And second, if for \(x=0\) we are always to have \(y'=0\), then by \Go{en-eq-1499-2}{(2)}, \(f\), \(h\), and \(i\) must be zero. Thus \Go{en-eq-1499-1}{(1)} and \Go{en-eq-1499-2}{(2)} reduce to
\[zx'=cy\text{ and }zy'=gx\]
and since the involution requires that we be able to interchange the coordinates \(x\), \(y\), \(z\) with \(x'\), \(y'\), \(z'\), we must add the equations
\[z'x=cy',\quad z'y=gx'\]
from which finally
\[zz'=cg\]
follows.

If the system in involution has a double plane and an isolated double point in place of two double lines, real or imaginary, then any two conjugate planes intersect in the double plane, and thus in a straight line parallel to the midplane (\Go{en-18-s5}{§ 5}). Thus we cannot, as before, take the midplane and two conjugate planes as the three coordinate planes.

\NFolio{MB2}{424}In what follows we will consider only the case when the system has two double lines, and try to work out some properties of this involution, starting from equations (\(A\)).

\SecKey{18-s10}§ 10. \emph{Suppose we are given the midplane, a point \(A\) in it, the direction in which its conjugate point \(A'\) lies at infinity, and two further conjugate points \(B\) and \(B'\) that are not coplanar with \(A\) and \(A'\). Then we can find the conjugate of any other point.}

\Sp{Proof}. Take the midplane as the plane of \(x\), \(y\), the plane \(AA'B\) as the plane of \(x\), \(z\), and its conjugate plane \(A'AB'\) as the plane of \(y\), \(z\). Through \(B\) and \(B'\) draw two lines parallel to \(AA'\) (cf. \Go{en-fig-MB2_424.3}{Fig. 3}), which meet the midplane at \(C\) and \(D\). Then \(AC\), \(AD\), \(AA'\) are the \(x\)-, \(y\)-, and \(z\)-axes, and for the conjugate points \(B\) and \(B'\) we have
\[x=AC,\quad y=0,\quad z=CB\]
and
\[x'=0,\quad y'=AD,\quad z'=DB'\]
and so by equations (\(A\)), which are likewise based on the midplane and two conjugate planes,
\[CB\cdot AD=g\cdot AC,\quad CB\cdot DB'=cg.\]

\Figs{\OneFig{MB2_424.3}{3}}
With the resulting values of
\[c=\frac{AC}{AD}\cdot DB'\text{ and }g=\frac{AD}{AC}\cdot CB\]
we can then use (\(A\)) to calculate the coordinates \(x'\), \(y'\), \(z'\) of the point conjugate to any point \((x, y, z)\).

\Sp{Addition}. Since \(A'\), \(B\) and \(C\) lie on a straight line, so must \(A\), \(B'\) and the point \(C'\) conjugate to \(C\). For this reason, and because \(C\) lies in the midplane, \(C'\) is the point at infinity on the line \(AB'\). Likewise, the point \(D'\) conjugate to \(D\) lies at infinity on \(AB\) (cf. \Go{en-fig-MB2_424.3}{Fig. 3}).

\SecKey{18-s11}§ 11. Given a system of pairs of points in projective involution, every system related to it by a collineation is also in projective involution, so that each pair of conjugate points in the first system corresponds to a pair of conjugate points in the second. --- \NFolio{MB2}{425}This follows at once from the fact that projective involution consists in the equality of certain cross-ratios, and that every cross-ratio of points in one figure is equal to the cross-ratio of the corresponding points in a figure related to it by a collineation.

We can thus state the theorem of \Go{en-18-s10}{§ 10} more generally as follows. Given two pairs of conjugate points \(A\), \(A'\) and \(B\), \(B'\) that do not lie in a plane, and two conjugate planes \(ACD\) and \(A'C'D'\) drawn through the points \(A\) and \(A'\) of the first pair, respectively, we can find the point \(P'\) conjugate to any other point \(P\). --- For take the system of points \(A\), \(A'\), \(B\), \(\ldots\), \(D'\) and \(P\) and construct a second system \(a\), \(a'\), \(b\), \(\ldots\), \(d'\) and \(p\) related to it by a collineation, in which the plane \(a'c'd'\) lies at infinity and \(acd\) is therefore the midplane. We can then find the point \(p'\) conjugate to \(p\) by \Go{en-18-s10}{§ 10}, and the point in the first system that corresponds to \(p'\) will be the required \(P'\).

Finally, the data of the last theorem also give us the intersections \(C\) and \(D\) of the plane \(ACD\) with the lines \(A'B\) and \(A'B'\) and the intersections \(C'\) and \(D'\) of \(A'C'D'\) with \(AB'\) and \(AB\). Conversely, these four intersections and the points \(A\) and \(A'\) give us the two planes \(ACD\) and \(A'C'D'\). So we may also state the last theorem as follows:

\emph{To construct a system in space of pairs of points in projective involution of the second kind} (\Go{en-18-s5}{§ 5}), \emph{we may arbitrarily choose two such pairs \(A\), \(A'\) and \(B\), \(B'\) that do not lie in a plane, a third pair \(C\), \(C'\) in the lines \(A'B\), \(AB'\) that are then conjugate, and a fourth pair \(D\), \(D'\) in the conjugate lines \(A'B'\), \(AB\). These choices determine unambiguously the point \(P'\) conjugate to every other point \(P\) in space.}

\SecKey{18-s12}§ 12. The preceding theorem, which we derived from the equations (\(A\)), seems to me the most important one about the involution now under discussion. I will therefore add the following purely geometric proof, which for that very reason puts the subject in a still clearer light.

1) In constructing a system of points related by a collineation to a given system of points in space, for five points \(A\), \(B\), \(C\), \(D\), \(E\) of the given system, no four of which lie in a plane, we may choose the corresponding points \(A'\), \(B'\), \(C'\), \(D'\), \(E'\) of the new system as we please, provided that no four of these lie in a plane either (Baryc. Calcul, \NFolio{MB2}{426}\GoV{I}{en-1.2-s231}{§ 231}). We may also replace one of the five points \(A\), \(\ldots\), \(E\), say \(E\), by taking as given the three points \(F\), \(G\), \(H\) where three edges of the pyramid \(A\), \(B\), \(C\), \(D\), say \(AB\), \(BC\), \(CD\), are cut by the planes drawn through \(E\) and the three opposite edges \(CD\), \(DA\), \(AB\). For conversely, \(F\), \(G\), \(H\) determine the point \(E\) as the common point of the three planes \(CDF\), \(DAG\), \(ABH\).

Suppose, then, that \(A\), \(B\), \(C\), \(D\) are four points of a given system that do not lie in a plane, and that \(F\), \(G\), \(H\) are three points of the system on the lines \(AB\), \(BC\), \(CD\), respectively. In constructing a system related by a collineation to the given one, we may choose \(A'\), \(B'\), \(C'\), \(D'\), corresponding to the first four points, arbitrarily in space, provided they do not lie in a plane, and \(F'\), \(G'\), \(H'\), corresponding to the last three, arbitrarily on the lines \(A'B'\), \(B'C'\), \(C'D'\). For any eighth point of the first system we can then find the corresponding point in the second unambiguously.

Let \(A\), \(A'\), \(B\), \(B'\), \(C\), \(C'\), \(D\) thus be seven points of one system \(\Sigma_1\), of which the four \(A\), \(A'\), \(B\), \(B'\) do not lie in a plane, while the three \(C\), \(C'\), \(D\) lie on \(A'B\), \(AB'\), \(A'B'\), respectively. In the other system \(\Sigma_2\), let \(A'\), \(A\), \(B'\), \(B\) correspond to the first four points in that order. Then the points corresponding to the last three must lie on \(AB'\), \(A'B\), \(AB\), respectively. Of these three points, let those on \(AB'\) and \(A'B\) be \(C'\) and \(C\), and denote the one on \(AB\) by \(D'\). By what precedes, we can now find, for any other point of one system, its corresponding point in the other, and we will first try to determine the point \(X\) of \(\Sigma_2\) that lies on \(A'B'\) and corresponds to \(D'\) regarded as a point of \(\Sigma_1\).

3) Draw a line through \(D\) so that it intersects both \(CC'\) and \(AB\). To this line, as a line belonging to \(\Sigma_1\), there corresponds in \(\Sigma_2\) the line through \(D'\) that intersects both \(C'C\) and \(A'B'\) (cf. \Go{en-fig-MB2_426.4}{Fig. 4}). If the former line meets \(AB\) at \(E\) and the latter meets \(A'B'\) at \(E'\), then \(E\) and \(E'\) are corresponding points in \(\Sigma_1\) and \(\Sigma_2\), respectively. --- The table of correspondences for the points considered so far is therefore
\[\begin{aligned}\Sigma_1&\ldots A\ A'\ B\ B'\ C\ C'\ D\ D'\ E,\\ \Sigma_2&\ldots A'\ A\ B'\ B\ C'\ C\ D'\ X\ E',\end{aligned}\]
\NFolio{MB2}{427}and consequently we have
\[(AED'B)=(A'E'XB')\]
that is,
\[\frac{AE\cdot D'B}{ED'\cdot BA}=\frac{A'E'\cdot XB'}{E'X\cdot B'A'}.\]

\Figs{\OneFig{MB2_426.4}{4}}
But each of the four lines \(AB'\), \(ED\), \(D'E'\), \(BA'\) intersects each of the three lines \(AB\), \(C'C\), \(B'A'\), so we also have
\[(AED'B)=(B'DE'A')=(A'E'DB')\]
and consequently
\[(A'E'XB')=(A'E'DB').\]
Thus \(X\) is identical with \(D\), and we must replace \(X\) by \(D\) in the table of correspondences. --- This proves the first part of the theorem above, namely that the four pairs \(A\) and \(A'\), \(\ldots\), \(D\) and \(D'\) are always in involution.

4) By 1), to each point \(P\) in space we can assign a point \(P'\) unambiguously so that
\[\EqKey{en-eq-1518-a}AA'BB'CC'DP\ascnode A'AB'BC'CD'P'\tag{\(a\)}\]
that is, so that the figures on the two sides of the sign \(\ascnode\) are \Sp{related by a collineation}, and hence \(P\) and \(P'\) are corresponding points in \(\Sigma_1\) and \(\Sigma_2\). Since we have also proved that \(D'\), as a point of \(\Sigma_1\), corresponds to \(D\) in \(\Sigma_2\), we have
\[AA'BB'CC'D'P\ascnode A'AB'BC'CDP'.\]
But we can write this as
\[AA'BB'CC'DP'\ascnode A'AB'BC'CD'P\]
and from this together with \Go{en-eq-1518-a}{(\(a\))} we see that \(P\) and \(P'\) can be interchanged in \(\Sigma_1\) and \(\Sigma_2\) and are thus conjugate to each other. --- This was the second part of the theorem to be proved.

\SecKey{18-s13}§ 13. Given the four pairs \(A\) and \(A'\), \(\ldots\) \(D\) and \(D'\), and an arbitrary point \(P\), the actual construction that determines the conjugate \(P'\) of that point can be carried out as follows.

Suppose first that \(P\) lies on one of the sides of the quadrilateral \(ABA'B'\), say on \(AB\). Then \(P'\) lies on the opposite side \(A'B'\), in such a way that \((AD'BP)=(A'DB'P')\). This determines the ratio \(A'P':P'B'\), and thus \(P'\) itself.

If the point \(P\) does not lie on a side of the quadrilateral \(ABA'B'\), draw two lines through it, one intersecting the opposite sides \(AB\) and \(A'B'\) at, say, \(Q\) and \(R\), and the other intersecting the opposite sides \NFolio{MB2}{428}\(AB'\) and \(A'B\) at \(S\) and \(T\). In the way just shown, find the points \(Q'\), \(R'\), \(S'\), \(T'\) conjugate to \(Q\), \(R\), \(S\), \(T\). The conjugate points lie on \(A'B'\), \(AB\), \(A'B\), \(AB'\), respectively. Then \(Q'R'\) and \(S'T'\) will intersect at \(P'\), since \(P\) is the intersection of \(QR\) and \(ST\).

In the special case where \(P\) lies on one of the two diagonals of the quadrilateral, say on \(AA'\), this procedure does not apply. Draw any line through \(P\) in the plane of the triangle \(AA'B\), and find the points on \(A'B'\) and \(AB'\) conjugate to the intersections of that line with the sides \(AB\) and \(A'B\) of the triangle. The line through those conjugate points will meet \(AA'\) at \(P'\).

\SecKey{18-s14}§ 14. \Sp{Additions and Consequences}. \emph{a}) Each of the three lines \(PST\), \(QAB\), \(RB'A'\) intersects each of the three lines \(PQR\), \(SAB'\), \(TBA'\). Hence there is a hyperbolic hyperboloid for which the first three belong to one system \(\sigma_1\) of the lines forming the surface, and the last three to the other system \(\sigma_2\). Now by the law of collineation
\[(SAT'B')=(S'A'TB)\]
and so also
\[(SAT'B')=(TBS'A')\]
and hence \(S\) and \(T\), \(A\) and \(B\), \(T'\) and \(S'\), \(B'\) and \(A'\) are also pairs of points corresponding under a collineation. For this reason, and because \(ST\), \(AB\), \(B'A'\) are lines of the system \(\sigma_1\), \(T'S'\) also belongs to \(\sigma_1\). Likewise, \(R'Q'\) is found to belong to \(\sigma_2\). Consequently (cf. \Go{en-fig-MB2_428.5}{Fig. 5}),
\[T'S'\cdot R'Q'\]
that is, \(P'\), is a point of the hyperboloidal surface determined by the quadrilateral \(ABA'B'\) and the point \(P\).

Likewise, the point \(X'\) conjugate to any other point \(X\) of this surface also lies on the surface, and the two lines we can draw on the surface through \(X\) are conjugate, respectively, to the two we can draw through \(X'\).

\Figs{\OneFig{MB2_428.5}{5}}
\emph{Of the two systems of lines that can be drawn on the surface of a hyperbolic hyperboloid, if two lines (\(AB\) and \(A'B'\)) of one system are conjugate to each other, and likewise two} \NFolio{MB2}{429}\emph{lines (\(AB'\) and \(A'B\)) of the other, then all the lines of each system taken separately, as well as all points of the surface, are conjugate in pairs.}

\emph{b}) Let \(a\) and \(a'\), \(b\) and \(b'\), \(c\) and \(c'\), etc., be pairs of conjugate lines belonging to one of the two systems \(\sigma_1\) and \(\sigma_2\), and let \(l\) and \(l'\) be two conjugate lines of the other system. By the definition of involution, we then have
\[aa', bb', cc', \ldots, ll'\ascnode a'a, b'b, c'c, \ldots, l'l\]
and consequently also
\[al, a'l, bl, b'l, cl, c'l, \ldots\ascnode a'l', al', b'l', bl', c'l', cl', \ldots\]
where \(al\) denotes the intersection of \(a\) with \(l\), and so on.

But by the nature of the hyperbolic hyperboloid we have
\[a'l', al', b'l', bl', c'l', cl', \ldots\ascnode a'l, al, b'l, bl, c'l, cl, \ldots\]
and consequently
\[al, a'l, bl, b'l, \ldots\ascnode a'l, al, b'l, bl, \ldots\]
that is, \emph{the pairs of points at which a line of one system is intersected by pairs of conjugate lines of the other form an involution of their own.}

\SecKey{18-s15}§ 15. \Sp{Problem}. \emph{From the eight points \(A\), \(\ldots\), \(D'\) to be chosen arbitrarily to construct a projective involution in space} (\Go{en-18-s11}{§§ 11} and \Go{en-18-s12}{12}), \emph{determine the midplane \(\mu\) of the involution.}

\Sp{Solution}. Since this plane is formed by the points conjugate to the points at infinity in space, find by \Go{en-18-s13}{§ 13} the points conjugate to the points at infinity on three of the four sides of the quadrilateral \(ABA'B'\). The plane through those conjugate points will be the required \(\mu\).

Let us therefore assume from the outset that the points \(C'\) on \(AB'\) and \(D'\) on \(AB\) lie at infinity, so that \(C\) on \(A'B\) and \(D\) on \(A'B'\) are two points of the midplane. If \(E'\), \(F'\) are then the points at infinity on \(A'B\), \(A'B'\), and \(E\), \(F\) their conjugate points, which accordingly lie on \(AB'\), \(AB\), we have the equations
\[(AEB'C')=(A'E'BC),\quad (AFBD')=(A'F'B'D)\]
which, since \(C'\), \(D'\), \(E'\), \(F'\) lie at infinity, reduce to the simple proportions
\[AE:EB'=BC:CA',\quad AF:FB=B'D:DA'.\]
\NFolio{MB2}{430}Thus, on the assumption that the points conjugate to \(C\) and \(D\) are at infinity, take the quadrilateral \(ABA'B'\) and divide its side \(AB'\) at \(E\) and its side \(AB\) at \(F\), in the same ratios as \(BA'\) is divided at \(C\) and \(B'A'\) at \(D\). Then \(C\) and \(D\) (cf. \Go{en-fig-MB2_430.6}{Fig. 6}) lie in the midplane, and so do \(E\) and \(F\), which determines the position of the midplane.

We can also show as follows that the points \(E\) and \(F\), derived in the way indicated from \(C\) and \(D\), lie in a plane with them. --- Since \(C\), \(D\) are points of the plane \(A'BB'\), and \(E\), \(F\) points of the plane \(ABB'\), \(CD\) and \(EF\) intersect the line \(BB'\), say at \(O\) and \(O_1\), respectively, and we have
\[\frac{B'D}{DA'}\cdot\frac{A'C}{CB}\cdot\frac{BO}{OB'}=-1\text{ and }\frac{B'E}{EA}\cdot\frac{AF}{FB}\cdot\frac{BO_1}{O_1B'}=-1\]
from which, together with the proportions above, it follows that
\[BO:OB'=BO_1:O_1B'\]
Thus \(O\) and \(O_1\) are identical. Hence, etc.~---

\Figs{\OneFig{MB2_430.6}{6}}
In the same way, \(CF\), \(DE\), \(AA'\) also intersect at one point.

\SecKey{18-s16}§ 16. The assumption in \Go{en-18-s15}{§ 15} that \(C'\) and \(D'\) are to lie at infinity has the further advantage that from the position of \(C\) on \(A'B\) and of \(D\) on \(A'B'\) we can tell at once whether the two double lines of the involution are real or imaginary. For \(C\) and \(D\) are then two points of the midplane \(\mu\), so \(A'\) and \(B\) lie on the same side or on opposite sides of \(\mu\) according as \(C\) lies outside or between \(A'\) and \(B\). In the same way, \(D\) determines the position of \(A'\) and \(B'\) in relation to \(\mu\). Thus if \(D\) lies outside or between \(A'\) and \(B'\) according as \(C\) lies outside or between \(A'\) and \(B\), then the two conjugate points \(B\) and \(B'\) lie on the same side of \(\mu\) and the two double lines are real. They are imaginary, on the other hand, if \(C\) lies outside (between) \(A'\) and \(B\) and \(D\) lies between (outside) \(A'\) and \(B'\) (cf. \Go{en-18-s8}{§ 8}, Addition \emph{a}).

To find the two double lines themselves when the first case holds and they are real, first note that the line \(BB'\) \NFolio{MB2}{431}is intersected by these lines and divided harmonically at the intersections (cf. \Go{en-fig-MB2_430.6}{Fig. 6}), which we call \(K_1\) and \(K_2\) (\Go{en-18-s8}{§ 8}, Addition \emph{b}). Since the two double lines are at equal distances from \(\mu\) and on opposite sides of it, the point \(O\), equal to \(\mu\cdot BB'\), is the midpoint of \(K_1K_2\). We thus have
\[OK_1^{2}=OK_2^{2}=OB\cdot OB'\]
from which we can find the two points \(K_1\) and \(K_2\) on \(BB'\) at equal distances from \(O\) and on opposite sides of it.

Finally, since the two double lines are parallel to \(\mu\) and are cut by \(AA'\) just as they are by \(BB'\), draw through \(K_1\) and \(K_2\) two planes parallel to the midplane. If \(L_1\) and \(L_2\) are their intersections with \(AA'\), then \(K_1L_1\) and \(K_2L_2\) will be the required double lines.

\selectlanguage{english}\frenchspacing
\UnitStart{19}{No. 19}{19. Theory of Elementary Relationship (1863)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~15 (1863). \emph{Gesammelte Werke}~II (1886), pp.~433--472}
\PaperTitle{\NFolio{MB2}{433}Theory of Elementary Relationship.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1863, vol. 15, p. 18--57.]}
\SecKey{19-s1}\NFolio{MB2}{435}§ 1. Two geometric figures will be called \Sp{elementarily related} if to every element of one figure that is infinitely small in all its dimensions there corresponds a like element in the other, in such a way that whenever two elements of one figure adjoin, the two corresponding elements of the other also meet. In other words, to each point of one figure there corresponds a point of the other in such a way that whenever two points of one are infinitely close to each other, the corresponding points of the other are also infinitely close to each other.

Thus only a line can be elementarily related to a line, only a surface to a surface, and only a three-dimensional space to a three-dimensional space.

\SecKey{19-s2}§ 2. \emph{Every line \(l\) of finite length is elementarily related to every other line \(l'\) of finite length.} For let \(A\) and \(B\) denote the endpoints of \(l\), and \(A'\) and \(B'\) those of \(l'\). If we imagine the line \(l\) divided into elements from \(A\) to \(B\), we can imagine the line \(l'\) divided into the same number of elements from \(A'\) to \(B'\), and match the elements of \(l\) in their order from \(A\) to \(B\) with the elements of \(l'\) in their order from \(A'\) to \(B'\), or from \(B'\) to \(A'\). Thus the two endpoints of \(l\) will always correspond to the two endpoints of \(l'\), and we are free to choose which endpoint of \(l'\) is to correspond to one endpoint of \(l\) and which to the other.

If a line of finite length is closed, so that each of its elements without exception adjoins two other elements of the same line, then any other line of finite length that returns into itself, and only such a line, will be elementarily related to the first.

\SecKey{19-s3}\NFolio{MB2}{436}§ 3. Let us now go on to elementary relationship between \emph{surfaces}. We will always assume that they have finite extent and hence, when they have a boundary and do not close back on themselves in every direction as the surface of a sphere does, that their boundary curves are closed lines of finite length.

We will first compare \emph{plane} surfaces with one another, as they are the simplest. A finite, everywhere connected plane surface is always bounded by one or more closed lines. We will assume that none intersects itself or, when there are several, any of the others. If there are several boundary curves, one will always enclose all the others, and each of the others will bound a part of the plane that does not belong to the surface. We will call the first the \emph{outer} boundary curve and the others the \emph{inner} boundary curves.

\SecKey{19-s4}§ 4. If two plane surfaces \(\alpha\) and \(\alpha'\) are to be elementarily related, an element of \(\alpha\) that meets one of the boundary curves of \(\alpha\) cannot correspond to an element of \(\alpha'\) in the interior of \(\alpha'\). For all the elements of the plane of \(\alpha'\) that adjoin the latter element on every side are elements of \(\alpha'\) itself, whereas only some of the elements of the plane of \(\alpha\) that surround the former element belong to \(\alpha\) itself. Thus every element at a boundary of the surface \(\alpha\) corresponds to a boundary element of the surface \(\alpha'\).

Accordingly, for every point \(P\) on a boundary curve \(l\) of \(\alpha\), the corresponding point \(P'\) must also lie on a boundary curve of \(\alpha'\). Let \(l'\) be that boundary curve. If a point \(Q\) infinitely close to \(P\) also lies on \(l\), the corresponding point \(Q'\) will be infinitely close to \(P'\) and must therefore lie on \(l'\) alone.

Thus every element \(PQ\) of a boundary curve \(l\) of \(\alpha\) corresponds to an element \(P'Q'\) of a boundary curve \(l'\) of \(\alpha'\). If \(P\), \(Q\), \(R\), \(S\), \(\ldots\) is a sequence of points following one another on \(l\) at infinitely small distances, the corresponding points \(P'\), \(Q'\), \(R'\), \(S'\), \(\ldots\) will follow one another on \(l'\) at infinitely small distances as well. Hence \(l\) and \(l'\) will themselves be corresponding lines. That is, \emph{to each boundary curve of \(\alpha\) there corresponds a boundary curve of \(\alpha'\)}, from which we finally conclude \emph{that of two elementarily related plane surfaces, one must be bounded by the same number of closed lines as the other.}

\SecKey{19-s5}\NFolio{MB2}{437}§ 5. This condition is both necessary and sufficient for an elementary relationship between two plane surfaces. For if the surface \(\alpha\) is enclosed

1) by only \emph{one boundary curve \(f\)}, and \(\alpha'\) is therefore also enclosed by only one, \(f'\), take any point \(A\) in \(\alpha\) inside \(f\). Imagine constructing around this point in \(\alpha\), as is always possible, a system of \(m\) \((=\infty)\) closed lines \(f_1\), \(f_2\), \(\ldots\), \(f_m\) (cf. \Go{en-fig-MB2_437.1}{Fig. 1}), of which the first \(f_1\) encloses the point \(A\) at an infinitely small distance, each is enclosed by the next at an infinitely small distance, and the last \(f_m\) by \(f\) itself at an infinitely small distance. This divides the surface \(\alpha\) into the surface element bounded by \(f_1\) and \(m\) infinitely narrow rings \(f_1f_2\), \(f_2f_3\), \(\ldots\), \(f_mf\).

\Figs{\OneFig{MB2_437.1}{1}}
Next, starting from an arbitrary point \(F_1\) on the line \(f\), divide it into \(n\) \((=\infty)\) elements \(F_1F_2\), \(F_2F_3\), \(\ldots\), \(F_nF_1\). Draw \(n\) lines \(F_1A\), \(F_2A\), \(\ldots\), \(F_nA\) in the surface \(\alpha\) from the points of division \(F_1\), \(F_2\), \(\ldots\), \(F_n\) to its point \(A\), so that any two consecutive lines in cyclic order remain infinitely close to each other all the way from \(f\) to \(A\), just as they are at \(f\). The surface \(\alpha\) is thus divided into \(n\) infinitely narrow sectors \(F_1AF_2\), \(\ldots\), \(F_nAF_1\).

Divide the surface \(\alpha'\) bounded by \(f'\) in just the same way, choosing an arbitrary point \(A'\) inside \(f'\) and an arbitrary point \(F_1'\) on \(f'\) itself. First divide it by \(m\) closed lines \(f_1'\), \(f_2'\), \(\ldots\), \(f_m'\) into a surface element bounded by \(f_1'\) and containing the point \(A'\), and \(m\) infinitely narrow rings \(f_1'f_2'\), \(f_2'f_3'\), \(\ldots\), \(f_m'f'\). Then divide the closed line \(f'\), starting at \(F_1'\), into \(n\) elements \(F_1'F_2'\), \(F_2'F_3'\), \(\ldots\), \(F_n'F_1'\), and use \(n\) lines \(A'F_1'\), \(A'F_2'\), \(\ldots\), \(A'F_n'\) to divide the surface into \(n\) infinitely narrow sectors \(F_1'A'F_2'\), \(\ldots\), \(F_n'A'F_1'\).

Finally, count the rings and sectors in each of the two surfaces \(\alpha\) and \(\alpha'\) in the order just described. Match the element common to the \(p\)th ring and the \(q\)th sector of \(\alpha\) with the element common to the \(p\)th ring and the \(q\)th sector of \(\alpha'\), and match the element of \(\alpha\) enclosed by \(f_1\) with the element of \(\alpha'\) enclosed by \(f_1'\). Then, as the definition of elementary relationship requires, whenever two elements of \(\alpha\) adjoin, the two corresponding elements in \(\alpha'\) also have a common boundary.

\NFolio{MB2}{438}2) A similar procedure shows the elementary relationship between the surfaces \(\alpha\) and \(\alpha'\) when \(\alpha\) has \emph{two boundary curves \(f\), \(g\)}, and \(\alpha'\) therefore also has two corresponding ones \(f'\), \(g'\). First we can divide the surface \(\alpha\) bounded by \(f\) and \(g\), by means of \(m-1\) closed lines enclosing one another, into \(m\) infinitely narrow rings. If \(f\) is the outer and \(g\) the inner boundary of \(\alpha\), the first ring has the line \(f\) as its outer boundary and the last has \(g\) as its inner boundary. Now let \(F_1\) be any point on \(f\) and \(G_1\) any point on \(g\). Divide \(f\) from \(F_1\) into \(n\) elements \(F_1F_2\), \(\ldots\), \(F_nF_1\), and \(g\) from \(G_1\) into \(n\) elements \(G_1G_2\), \(\ldots\), \(G_nG_1\), going around in the same sense as along \(f\). By drawing \(n\) lines \(F_1G_1\), \(F_2G_2\), \(\ldots\), \(F_nG_n\) that do not intersect one another, we can divide the surface \(\alpha\) into \(n\) infinitely narrow strips, and so, in combination with the \(m\) rings, into \(mn\) elements.

Repeat the same construction for \(\alpha'\) and thus divide this surface too into \(m\) rings and \(n\) strips, and so into \(mn\) elements. If, as in 1), we match each pair of these elements in \(\alpha\) and \(\alpha'\) that lie in rings and strips with the same numbers in \(\alpha\) and \(\alpha'\), the two surfaces will stand in the required elementary relationship.

It is also clear from this that, if \(f\) is the outer and \(g\) the inner boundary curve of \(\alpha\), as we assumed above, \(f'\) need not be the outer and \(g'\) the inner boundary curve of \(\alpha'\). We can also take \(g'\) as the outer one, and so on. We are therefore free to choose which of the two boundary curves of one surface corresponds to one boundary curve of the other surface and which, then, corresponds to the other.

3) Now let us consider two plane surfaces \(\alpha\) and \(\alpha'\), each enclosed by \emph{three boundary curves}, \(\alpha\) by \(f\), \(g\), \(h\) and \(\alpha'\) by \(f'\), \(g'\), \(h'\). Join any two points \(P\) and \(Q\) of the boundary curve \(f\), which we take to be the outer boundary of \(\alpha\), by a line \(u\) lying in \(\alpha\) and passing between \(g\) and \(h\) (cf. \Go{en-fig-MB2_438.2}{Fig. 2}). Of the two parts into which \(P\) and \(Q\) divide the line \(f\), let \(v\) (\(w\)) be the one that lies on the same side of \(u\) as \(g\) (\(h\)). This divides \(\alpha\) into two surfaces. One of them, \(uv\), \(g\), has the line \(uv\), made up of \(u\) and \(v\), as its outer boundary and \NFolio{MB2}{439}\(g\) as its inner boundary. The other, \(uw\), \(h\), has the line \(uw\) as its outer boundary and \(h\) as its inner boundary.

\Figs{\OneFig{MB2_438.2}{2}}
If the boundary curve \(f'\) corresponding to \(f\) is also the outer one for the surface \(\alpha'\), we can carry out exactly the same construction for \(\alpha'\) as we have just done for \(\alpha\). Thus by choosing two points \(P'\) and \(Q'\) and drawing a line \(u'\) from \(P'\) to \(Q'\), we can divide \(\alpha'\) into two parts \(u'v'\), \(g'\) and \(u'w'\), \(h'\), each with two boundary curves and in the same position relative to each other as \(uv\), \(g\) and \(uw\), \(h\).

By 2), we can take the surfaces \(uv\), \(g\) and \(u'v'\), \(g'\) to be elementarily related, as well as \(uw\), \(h\) and \(u'w'\), \(h'\). If in both cases we match the points of \(u\) with the very same points of \(u'\), then the sums \(uv, g+uw, h\) and \(u'v', g'+u'w', h'\), that is, \(\alpha\) and \(\alpha'\) themselves, will also stand in an elementary relationship.

Now suppose that \(f\) is the outer boundary of the surface \(\alpha\), as before, but that the surface \(\alpha'\) has, say, \(g'\) as its outer boundary instead of the line \(f'\) corresponding to \(f\) (cf. \Go{en-fig-MB2_439.3}{Fig. 3}). The line \(u'\) drawn by the previous rule divides \(\alpha'\) as before into the two surfaces \(u'v'\), \(g'\) and \(u'w'\), \(h'\), except that now the former has \(u'v'\) as its inner boundary and \(g'\) as its outer boundary. Still, by the observation at the end of 2), we can take \(u'w'\), \(h'\) and \(uw\), \(h\) to be elementarily related and do the same for \(u'v'\), \(g'\) and \(uv\), \(g\), and hence for \(\alpha'\) and \(\alpha\) themselves.

\emph{Thus two plane surfaces that each have three boundary curves are always elementarily related, however we match each boundary curve of one surface with a boundary curve of the other.}

4) \emph{The same proposition also holds for two plane surfaces each bounded by four or five lines, and so on.} For let \(f\), \(g\), \(h\), \(i\) be the boundary curves of \(\alpha\), and \(f'\), \(g'\), \(h'\), \(i'\) those of \(\alpha'\). Draw a closed line \(x\) in the surface \(\alpha\), as is always possible, with two of the four lines \(f\), \(g\), \(h\), \(i\), say \(f\) and \(g\), on one side and the other two, \(h\) and \(i\), on the other, thus dividing the surface into the two parts \(fgx\) and \(xhi\). If we now divide the surface \(\alpha'\) in the same way by the closed line \(x'\) into the two parts \(f'g'x'\) and \(x'h'i'\), we can, by 3), take the part \(f'g'x'\) to be elementarily related to \(fgx\) \NFolio{MB2}{440}and the part \(x'h'i'\) to \(xhi\). If both times we match the points of \(x\) with the very same points of \(x'\), then \(fghi\) and \(f'g'h'i'\), that is, \(\alpha\) and \(\alpha'\) themselves, will also stand in an elementary relationship.

\Figs{\OneFig{MB2_439.3}{3}}
Similarly, we can show the elementary relationship of any two plane surfaces bounded by five or more lines. For example, a surface \(fghik\) bounded by five lines can be divided by a closed line \(x\) into two surfaces \(fgx\) and \(xhik\) bounded by three and four lines, and the relationship has already been proved for these separately.

\ShortRule
\SecKey{19-s6}§ 6. Let us now investigate the conditions under which two surfaces that close back on themselves in every direction, or, in short, two \emph{closed surfaces}, are elementarily related. For surfaces of this kind have an infinitely greater variety of forms than closed lines, so it is very likely from the outset that the elementary relationship that holds between any two closed lines will not hold between any two closed surfaces. This will be confirmed in what follows, once we have developed a method for representing the form of a closed surface by a simple scheme, as far as we will need to do so.

Along with a closed surface \(\varphi\), which for ease of visualization we will take to be continuously curved and not to intersect itself, imagine a plane \(\varepsilon\), say a horizontal one, that in its initial position \(\varepsilon_0\) meets the surface \(\varphi\) at no point and so has the whole surface on one side, say below it. Now move this plane \(\varepsilon\) parallel to itself downward until the surface \(\varphi\) lies entirely above \(\varepsilon\). The first meeting of \(\varepsilon\) and \(\varphi\), like the last, will be a mere tangency. Several others may occur between these two tangencies. But between any two successive tangencies \(\varphi\) will always be cut by \(\varepsilon\) in one or more closed lines that neither intersect themselves nor one another. We can and will assume without loss of generality that for no position of \(\varepsilon\) do two or more tangencies \NFolio{MB2}{441}occur at once. We will also assume that each tangency always occurs at just one point, never along a line, and is ordinary, hence either elliptic or hyperbolic.

Thus the first and last of all the tangencies will always be elliptic, and \(\varphi\) will be cut by \(\varepsilon\) in only \emph{one} closed line both between the first and second tangencies and between the next-to-last and last. Further, let \(\varepsilon_1\) denote any position of the plane moving downward parallel to itself between the first and second tangencies, \(\varepsilon_2\) any position between the second and third, and so on, so that the first tangency occurs between \(\varepsilon_0\) and \(\varepsilon_1\), the second between \(\varepsilon_1\) and \(\varepsilon_2\), and so on. Then in any two successive positions of \(\varepsilon\), such as \(\varepsilon_m\) and \(\varepsilon_{m+1}\), the numbers of lines of intersection with \(\varphi\) in the two planes will always differ by one. For as \(\varepsilon\) moves downward from \(\varepsilon_m\) to \(\varepsilon_{m+1}\) parallel to itself, the lines of intersection in \(\varepsilon_m\) also move along in parallel planes, though in general their shapes change. They are thus found again in \(\varepsilon_{m+1}\), except that either

1) a line not yet present in \(\varepsilon_m\) has appeared in \(\varepsilon_{m+1}\), or

2) one of the lines present in \(\varepsilon_m\) has disappeared in \(\varepsilon_{m+1}\), or

3) one of the lines in \(\varepsilon_m\) has split into two in \(\varepsilon_{m+1}\), or finally

4) two of the lines in \(\varepsilon_m\) have merged into one in \(\varepsilon_{m+1}\).

The first or second of these four cases occurs if the tangency between \(\varepsilon_m\) and \(\varepsilon_{m+1}\) is elliptic. The third or fourth occurs if the tangency in question is hyperbolic.

The following examples will put this in an even clearer light.

\SecKey{19-s7}§ 7. 1) \Sp{Example}. Let \(\varphi'\) be a spherical surface and \(\varepsilon_0\) a plane that does not meet it. Then a plane \(\varepsilon\) that at first coincides with \(\varepsilon_0\) and then moves toward the surface \(\varphi'\) while staying parallel to \(\varepsilon_0\) will be tangent to it twice elliptically (or rather circularly), will cut it in a circle in any intermediate position such as \(\varepsilon_1\), and will no longer meet it in any position \(\varepsilon_2\) beyond the second tangency. The numbers of lines of intersection in \(\varepsilon_0\), \(\varepsilon_1\), \(\varepsilon_2\) are therefore 0, 1, 0, respectively.

\NFolio{MB2}{442}2) Let \(\varphi''\) denote the surface of a body bent into a horseshoe, with its two arms pointing upward and of unequal lengths. Let \(A\) be the highest point of the longer arm, \(B\) the highest of the shorter, \(C\) the lowest point between the two arms, and \(D\) the lowest point on the outside and hence the lowest of the whole surface. A horizontal plane moving from top to bottom (cf. \Go{en-fig-MB2_442.4}{Fig. 4}) will then be tangent to the surface in succession at \(A\), \(B\), \(C\), \(D\), elliptically at \(A\), \(B\), \(D\) and hyperbolically at \(C\), and between these tangencies it will cut the surface in one closed line, in two, and then again in one. For the first elliptic point of tangency \(A\) first expands into a closed line, and after the second elliptic tangency at \(B\) another such line is added to it. After the hyperbolic tangency at \(C\) the two contract into one again, and this one finally reduces to the third point of elliptic tangency \(D\). Thus if \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\) are any positions of \(\varepsilon\) between \(A\) and \(B\), between \(B\) and \(C\), and between \(C\) and \(D\), if \(\varepsilon_0\) is a position of \(\varepsilon\) before \(A\), and if \(\varepsilon_4\) lies beyond \(D\), then \(\varphi''\) is cut by \(\varepsilon_0\), \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\), \(\varepsilon_4\) in 0, 1, 2, 1, 0 closed lines.

\Figs{\OneFig{MB2_442.4}{4}}
3) If a plane is rotated about a straight line \(x\) in it as an axis, a circle \(k\) drawn in the plane and not meeting the axis generates a ring surface \(\varphi'''\), indicated by two concentric circles in the accompanying \Go{en-fig-MB2_442.5}{Fig. 5}. These are the intersections of \(\varphi'''\) with the plane \(\lambda\) of the circle traced by the center of \(k\) (the plane of the paper in \Go{en-fig-MB2_442.5}{Fig. 5}), and the axis \(x\) coincides with the common axis of the two concentric circles. Now imagine the plane \(\lambda\) vertical and hence the axis \(x\) horizontal. If a horizontal plane \(\varepsilon\) is moved, while staying horizontal, from its initial position \(\varepsilon_0\) above \(\varphi'''\) \NFolio{MB2}{443}downward, it is tangent to \(\varphi'''\) four times in succession, at \(A\), \(B\), \(C\), \(D\), elliptically at \(A\) and \(D\) and hyperbolically at \(B\) and \(C\). And if \(\varepsilon_0\), \(\ldots\), \(\varepsilon_4\) have the same meaning as before with respect to \(A\), \(..\), \(D\), then the numbers of lines of intersection with \(\varphi'''\) in these five positions of \(\varepsilon\) are again, as we see from the figure, 0, 1, 2, 1, 0.

\Figs{\OneFig{MB2_442.5}{5}}
\SecKey{19-s8}§ 8. Now write the lines of intersection of the surface \(\varphi\) with each of the planes \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\), \(\ldots\) in a horizontal row, using a single letter for each line, and put the rows one beneath the other in the order in which the planes follow one another.

In this way, if we denote the single line in \(\varepsilon_1\) by \(a\) (cf. \Go{en-fig-MB2_442.4}{Figs. 4}, \Go{en-fig-MB2_442.5}{5}), the two in \(\varepsilon_2\) by \(b\), \(c\), and the one in \(\varepsilon_3\) by \(d\), each of the two surfaces \(\varphi''\) and \(\varphi'''\) gives the scheme
\[\begin{array}{c|c}\varepsilon_1&a\\ \varepsilon_2&bc\\ \varepsilon_3&d\end{array}\]

Now the planes \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) divide the surface \(\varphi\) into several parts, each bounded by one, two, or three of the lines of intersection of \(\varphi\) with \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\).

For suppose that the tangency between \(\varepsilon_m\) and \(\varepsilon_{m+1}\) is elliptic and that \(A\) is the point of tangency. For that very reason there is either a line of intersection \(f\) in \(\varepsilon_m\) that contracts to the point \(A\) as \(\varepsilon\) descends from \(\varepsilon_m\) to \(A\), or a line \(g\) in \(\varepsilon_{m+1}\) into which the point \(A\) expands as \(\varepsilon\) moves from \(A\) to \(\varepsilon_{m+1}\). In either case there is a piece of surface between \(\varepsilon_m\) and \(\varepsilon_{m+1}\) bounded by only one line, \(f\) or \(g\), and extending either from \(f\) to \(A\) or from \(A\) to \(g\), respectively.

If the tangency between \(\varepsilon_m\) and \(\varepsilon_{m+1}\) is hyperbolic, however, there is a piece of surface bounded by three lines between those two planes. For either a line \(f\) in \(\varepsilon_m\) splits in \(\varepsilon_{m+1}\) into two, \(g\) and \(h\), or two lines \(f\) and \(g\) in \(\varepsilon_m\) merge into one line \(h\) in \(\varepsilon_{m+1}\).

Finally, if a line of intersection \(f\) of \(\varepsilon_m\) with \(\varphi\) remains a simple closed line as the plane \(\varepsilon\) moves from \(\varepsilon_m\) to \(\varepsilon_{m+1}\) and is called \(g\) in \(\varepsilon_{m+1}\), it gives rise to a piece of surface bounded by the two lines \(f\) and \(g\).

\NFolio{MB2}{444}Depending on whether these pieces of surface are bounded by one line \(f\), by two lines \(f\) and \(g\), or by three lines \(f\), \(g\) and \(h\), we will write them as
\[(f), (fg), (fgh)\]
and, for brevity, call them \Sp{unions}, \Sp{binions}, and \Sp{ternions} in what follows.

In our scheme we will now add, on the right between each two successive rows of boundary curves, the expressions for the pieces of surface determined by those curves. Above and below these new rows of surface pieces we will put the only two pieces still missing, the ones above the first plane \(\varepsilon_1\) and below the last of the planes \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), bounded respectively by the first and the last of all the lines of intersection.

We are thus to complete the previous scheme, which applies to both \(\varphi''\) and \(\varphi'''\), as follows.
\[\text{for }\varphi''\quad \begin{array}{c|c|l}\begin{array}{c}\varepsilon_1\\ \varepsilon_2\\ \varepsilon_3\end{array}&\begin{array}{c}a\\ bc\\ d\end{array}&\begin{array}{l}(a)\\ (ab)\ (c)\\ (bcd)\\ (d)\end{array}\end{array};\quad \text{for }\varphi'''\quad \begin{array}{c|c|l}\begin{array}{c}\varepsilon_1\\ \varepsilon_2\\ \varepsilon_3\end{array}&\begin{array}{c}a\\ bc\\ d\end{array}&\begin{array}{l}(a)\\ (abc)\\ (bcd)\\ (d)\end{array}\end{array}\]
and so for the surfaces we have
\[\varphi''=(a)+(ab)+(c)+(bcd)+(d)\]
and
\[\varphi'''=(a)+(abc)+(bcd)+(d).\]

The spherical surface \(\varphi'\) of \Go{en-19-s7}{§ 7} has the scheme
\[\begin{array}{c|c|l}\varepsilon_1&a&\begin{array}{l}(a)\\ (a)\end{array}\end{array}\]
so we get
\[\varphi'=(a)+(a)\]
that is, we think of this surface as consisting of two parts with the circle \(a\) as their common boundary curve, and so, though they are distinct, we give them the same notation \((a)\).

\SecKey{19-s9}§ 9. Two more examples of schemes for closed surfaces are \NFolio{MB2}{445}\[\varphi^{\text{IV}}\left\{\begin{array}{l|l}\begin{array}{l}a\\ bc\\ def\\ gh\\ ikl\\ mn\\ o\end{array}&\begin{array}{l}(a)\\ (ab)\ (c)\\ (bde)\ (cf)\\ (eh)\ (dfg)\\ (hk)\ (gi)\ (l)\\ (ikm)\ (ln)\\ (mno)\\ (o)\end{array}\end{array}\right.,\quad \varphi^{\text{V}}\left\{\begin{array}{l|l}\begin{array}{l}a\\ bc\\ def\\ ghik\\ lmn\\ op\\ q\end{array}&\begin{array}{l}(a)\\ (abc)\\ (bd)\ (cef)\\ (dgh)\ (ei)\ (fk)\\ (gl)\ (him)\ (kn)\\ (lmo)\ (np)\\ (opq)\\ (q)\end{array}\end{array}\right.\]
which you may compare with the two figures below.

\Figs{\OneFig{MB2_445.6}{6}}
\Figs{\OneFig{MB2_445.7}{7}}
I have added these examples to show more clearly what laws always hold for such a scheme. They are as follows.

1) All the lines in all the rows of lines are distinct from one another.

2) The first and the last of all the rows of lines each consist of just one line.

3) If there are three or more rows of lines, the numbers of lines in any two successive rows differ by one (near the end of \Go{en-19-s6}{§ 6}). So the numbers of lines in the successive rows are alternately odd and even. Since the number of lines in the first row and in the last is odd, namely 1, the number of rows of lines is itself odd. But between each two of these rows there is a tangency of \(\varphi\) and \(\varepsilon\), and there is one more before the first row and one after the last. Hence the total number of tangencies is even. That is, \emph{a plane moving parallel to itself is tangent to a continuously curved closed surface at an even number of points.}

\NFolio{MB2}{446}4) Now consider the rows of surface pieces that follow the rows of lines on the right of each scheme. Let \(\pi\) and \(\varrho\) be any two successive rows of lines, and \(q\) the row of surface pieces between them. Then \(q\) is made up of all the lines of \(\pi\) and \(\varrho\). Thus each line of the scheme is found twice in the rows of surface pieces, and always in two successive rows. Further, since one and only one tangency occurs between \(\pi\) and \(\varrho\), and it is either elliptic or hyperbolic, in \(q\) we will find either one and only one union or one and only one ternion, respectively (\Go{en-19-s8}{§ 8}). All the other surface pieces of the scheme are binions, except for the two unions that alone form the first and last rows of surface pieces and are bounded by the first and last lines in the preceding rows of lines.

5) Every binion occurring in \(q\) is made up of one line from \(\pi\) and one from \(\varrho\). A ternion, however, if there is one in \(q\), is made up of one line from \(\pi\) and two from \(\varrho\), or vice versa (end of \Go{en-19-s6}{§ 6}).

6) Since the closed surface \(\varphi\) is to be connected throughout, we must be able to get from any of its points to any other by moving within the surface itself. So between any two pieces of surface in the scheme that do not adjoin, we must always be able to insert one or more other pieces of surface in such an order that any two consecutive pieces share a boundary curve.

For example, in the scheme for \(\varphi^{\text{IV}}\) we get from the piece \((a)\) to the piece \((bde)\) in the two steps \((a)\), \((ab)\), \((bde)\), from \((a)\) to \((c)\) in the five steps \((a)\), \((ab)\), \((bde)\), \((dfg)\), \((cf)\), \((c)\), from \((gi)\) to \((l)\) in the four steps \((gi)\), \((ikm)\), \((mno)\), \((ln)\), \((l)\), from \((cf)\) to \((ikm)\) in the three steps \((cf)\), \((dfg)\), \((gi)\), \((ikm)\), and so on.

If we cannot always go from one piece of surface to another in this way in a scheme, even though it satisfies the other laws listed in 1) through 5), we must conclude that it expresses two or more closed surfaces at once.

For example, in the first of the two schemes below,
\[\begin{array}{l|l}\begin{array}{l}a\\ bc\\ d\end{array}&\begin{array}{l}(a)\\ (ac)\ (b)\\ (c)\ (bd)\\ (d)\end{array}\end{array}\text{ and }\begin{array}{l|l}\begin{array}{l}a\\ bc\\ d\end{array}&\begin{array}{l}(a)\\ (ac)\ (b)\\ (cd)\ (b)\\ (d)\end{array}\end{array}\]
\NFolio{MB2}{447}we cannot go in the way described from any of the three pieces of surface \((a)\), \((ac)\), \((c)\) to any of the other three \((b)\), \((bd)\), \((d)\), nor in the second scheme from \((b)\) to any of the pieces \((a)\), \((ac)\), \((cd)\), \((d)\). The reason is that the former scheme expresses both of the closed surfaces \((a)+(ac)+(c)\) and \((b)+(bd)+(d)\) at once, and the latter both of the closed surfaces \((a)+(ac)+(cd)+(d)\) and \((b)+(b)\) at once.

\ShortRule
\SecKey{19-s10}§ 10. Having shown how parallel planes divide a closed surface into unions, binions, and ternions, I now take up the investigation already mentioned in \Go{en-19-s6}{§ 6} of the conditions under which two closed surfaces are elementarily related. To this end I first prove \emph{that every union, every binion, and every ternion stands in an elementary relationship with a plane surface bounded by one, two, and three closed lines, respectively.}

1) The proof for the union and for the binion can be given in much the same way as in \Go{en-19-s5}{§ 5}, 1 and \Go{en-19-s2}{2}. Let \(\zeta\) and \(\varepsilon_1\) be the two positions of the plane \(\varepsilon\), the former elliptically tangent to the union \((f)\) at \(A\) and the latter containing the boundary curve \(f\). Imagine a system of infinitely many planes parallel to \(\zeta\) and \(\varepsilon_1\), following one another at infinitely small intervals from \(\zeta\) to \(\varepsilon_1\). Let their infinite number be denoted by \(m\). They cut the surface \((f)\) in the lines \(f_1\), \(f_2\), \(\ldots\). Thus, just like the plane surface \(\alpha\) in \Go{en-19-s5}{§ 5}, 1, the surface is divided into \(m\) infinitely narrow rings and the element containing the point \(A\) and bounded by the infinitely small ellipse \(f_1\). Now, just as we did there, divide the boundary curve \(f\) into \(n\) elements, and draw lines in \((f)\) from the points of division to \(A\) to divide \((f)\) into \(n\) infinitely narrow sectors, and thus, in combination with the \(m\) rings, into \(mn+1\) surface elements. We can then match these with the same number of elements of the surface \(\alpha'\) in \Go{en-19-s5}{§ 5}, 1, in the way described there, according to the law of elementary relationship.

2) To prove that every binion \((fg)\) is elementarily related to a plane surface bounded by two closed lines \(f'\), \(g'\), proceed just as we did in \Go{en-19-s5}{§ 5}, 2 to show the elementary relationship of the two plane surfaces \(\alpha\) and \(\alpha'\), \NFolio{MB2}{448}of which \(\alpha\) had the lines \(f\), \(g\) and \(\alpha'\) had \(f'\), \(g'\) as its boundaries. The only difference is that now, if \(f\) and \(g\) lie in the planes \(\varepsilon_1\) and \(\varepsilon_2\), we divide the surface \((fg)\) into \(m\) infinitely narrow rings by parallel planes following one another at infinitely small intervals.

3) Let the line \(f\) of the ternion \((fgh)\) lie in the plane \(\varepsilon_1\) and the lines \(g\), \(h\) in the plane \(\varepsilon_2\). The ternion then has a hyperbolic tangency, say at the point \(J\), with a certain plane \(\eta\) parallel to the other two planes and lying between them. So \(\eta\) cuts it in a closed line \(JKLJMNJ\) that intersects itself at \(J\) (cf. \Go{en-fig-MB2_448.8}{Figs. 8} and \Go{en-fig-MB2_448.9}{9}).

But we can also view this same line in two other ways (cf. the dotted lines in \Go{en-fig-MB2_448.8}{Figs. 8} and \Go{en-fig-MB2_448.9}{9}). The first is as a closed line \(JKLJNMJ\), equal to \(i\), which does not cross itself and on which two formerly distinct points have now come so close together that they coincide at \(J\). The second is as two distinct closed lines \(JKLJ\), equal to \(k\), and \(JNMJ\), equal to \(n\), that meet at \(J\).

\Figs{\OneFig{MB2_448.8}{8}}
\Figs{\OneFig{MB2_448.9}{9}}
Now as the plane \(\varepsilon\) descends from the position \(\varepsilon_1\) to the position \(\eta\), its initial line of intersection \(f\) with the surface gradually turns into \(i\) and so generates the binion \((fi)\). As the plane \(\varepsilon\) descends farther from \(\eta\) to \(\varepsilon_2\), the two closed lines \(k\) and \(n\) of which \(i\) is made up separate. When \(\varepsilon\) coincides with \(\varepsilon_2\), they join up with the lines \(g\) and \(h\) respectively, and so generate the two binions \((kg)\) and \((nh)\).

Thus the ternion \((fgh)\) is made up of the three binions \((fi)\), \((kg)\), and \((nh)\). In view of what was said about binions in 2), we will therefore get a plane surface elementarily related to the ternion if we construct three closed lines \(g'\), \(h'\), \(f'\) in the plane \(\eta\), to serve as the lines \NFolio{MB2}{449}corresponding to \(g\), \(h\), \(f\), in such a way that together with the lines \(k\), \(n\), and \(i\) \((=k+n)\) already present in \(\eta\) they bound, respectively, three regions \((kg')\), \((nh')\), \((f'i)\), no two of which have a part in common. This is always possible. We need only consider that the two lines \(k\) and \(n\) of which \(i\) consists can have two different positions relative to each other. Either they lie side by side or one, say \(n\), is enclosed by the other \(k\).

In the former of these two cases, the line \(f'\) encloses both \(k\) and \(n\) and hence \(i\), while the line \(g'\) is enclosed by \(k\) and \(h'\) by \(n\). In the latter case, \(f'\) must lie between \(k\) and \(n\), \(g'\) must enclose \(k\), and \(h'\) must be enclosed by \(n\).

It also follows that, according as the lines \(k\) and \(n\) in the plane \(\eta\) lie side by side or one lies inside the other, the lines \(g\) and \(h\) lying in the plane \(\varepsilon_2\) likewise lie side by side or one inside the other. Hence there are two kinds of ternions, depending on whether the two boundary curves of a ternion that lie in the same plane lie side by side or one inside the other. We will distinguish these two kinds as the \Sp{first} and \Sp{second} kinds, respectively.

\Sp{Addition}. In \Go{en-fig-MB2_442.4}{Fig. 4} (\Go{en-19-s7}{§ 7}, 2), of the three lines of the ternion \((bcd)\), the two lying in the plane \(\varepsilon_2\), \(b\) and \(c\), were drawn side by side, so that the ternion was constructed as one of the first kind. For that is what the horseshoe shape initially assumed for the surface required. But if we had had to derive the form from the scheme instead of deriving the scheme from the form of the surface \(\varphi''\) as we did there, we could also have represented \((bcd)\) as a ternion of the second kind and so drawn \(c\) enclosed by \(b\) in the plane \(\varepsilon_2\).

The easiest way to picture the surface \(\varphi''\) that arises in this latter way is to construct a closed line in a vertical plane in the shape of a horseshoe open downward, with a straight line \(x\) drawn obliquely to the horizontal in that plane as its axis of symmetry, and rotate it about that axis (cf. \Go{en-fig-MB2_450.10}{Fig. 10}). For the bell-shaped surface generated in this way will also satisfy the scheme for \(\varphi''\), and it will do so under the condition just stated.

Indeed, as with \(\varphi''\) in \Go{en-19-s7}{§ 7}, the descending horizontal plane \(\varepsilon\) is tangent to this surface four times in succession, \NFolio{MB2}{450}elliptically at \(A\) and \(B\), hyperbolically at \(C\), and elliptically again at \(D\). In its intermediate positions \(\varepsilon_1\), \(\varepsilon_2\), and \(\varepsilon_3\) the plane \(\varepsilon\) cuts the surface in one line \(a\), in two lines \(b\) and \(c\), and in one line \(d\). The only difference is that now \(c\) lies inside \(b\), and so \(B\) lies within the space bounded by the union \((b)\) and the plane \(\varepsilon_2\), and the plane tangent at \(C\) cuts \(\varphi''\) in two lines that pass through \(C\), one lying inside the other. But we can also think of these two lines as a single one bounding a crescent-shaped surface whose two tips meet at \(C\). As \(\varepsilon\) descends farther, the two tips of this crescent separate and become more and more rounded, and what is now the sole boundary curve \(d\) of the former crescent-shaped surface finally contracts to the point \(D\).

\Figs{\OneFig{MB2_450.10}{10}}
The ternions in the schemes for \(\varphi'''\), \(\varphi^{\text{IV}}\), \(\varphi^{\text{V}}\) in \Go{en-19-s8}{§§ 8} and \Go{en-19-s9}{9} were depicted in the accompanying figures as ternions of the first kind to make them easier to draw. It is clear from what was said about \(\varphi''\) that at least some of them could also have been constructed as ternions of the second kind, and how this could have been done.

\SecKey{19-s11}§ 11. \Sp{Further Consequences}. Two surfaces that are each elementarily related to the same third surface are obviously also elementarily related to each other. Now, since each union is elementarily related to a plane surface enclosed by one line (\Go{en-19-s10}{§ 10}, 1), any two unions also stand in an elementary relationship. And for a similar reason so do any two binions, and likewise any two ternions.

In general, a surface bounded by one or more closed lines that neither intersect themselves nor one another will be called a \Sp{fundamental form} if it is elementarily related to a plane surface, which is therefore bounded by the same number of lines of the same kind. It will be called a fundamental form of the \Sp{first} or \Sp{second} \Sp{class}, and so on, according to how many boundary curves it has. Hence by the same reasoning as before, \NFolio{MB2}{451}and in view of \Go{en-19-s5}{§ 5}, 4, any two fundamental forms of the same class stand in an elementary relationship.

The fundamental forms of the first three classes are the same as the surfaces we just called unions, binions, and ternions. Following the notation used for these, we will write \((fghi)\) for a fundamental form bounded by the four lines \(f\), \(g\), \(h\), \(i\), and so on.

\Sp{Addition}. A piece of a spherical surface bounded by a closed line, or, as one can also say, a spherical surface with one opening, is a fundamental form of the first class. Likewise, a spherical surface with two, three, and so on up to \(n\) openings is a fundamental form of the second, third, and so on up to the \(n\)th class.

For let \(a\) be the boundary curve of one of the \(n\) openings, and \(A\) a point of the spherical surface within the part enclosed by \(a\) and thus to be left out. If we project the line \(a\) and the boundary curves of the other \(n-1\) openings from \(A\) onto a plane perpendicular to the diameter of the sphere drawn through \(A\), we get a system of \(n\) closed lines in the plane, of which the one that is the projection of \(a\) encloses the other \(n-1\), and thus a plane fundamental form of the \(n\)th class. Clearly this plane surface stands in an elementary relationship with the spherical surface with \(n\) openings as soon as we match each point of the latter with its projection onto the plane, which, by the choice of \(A\), always stays at a finite distance.

A fundamental form of the \(n\)th class can thus also be defined as a surface elementarily related to the part of a spherical surface bounded by \(n\) closed lines. This definition has an advantage over the earlier one in terms of a plane bounded by \(n\) closed lines. In the plane a particular boundary curve is distinguished from the others by enclosing them, while on the spherical surface each boundary curve in turn can be seen as enclosing all the others. So the freedom we have in matching the boundary curves of one of two elementarily related fundamental forms with those of the other (cf. \Go{en-19-s5}{§ 5}) is even clearer for the spherical surface than for the plane.

\SecKey{19-s12}§ 12. Every closed surface can be divided by parallel planes into fundamental forms of the first three classes (beginning of \Go{en-19-s10}{§ 10}). But if all we want is to represent the surface as \NFolio{MB2}{452}a sum of fundamental forms, and we also use fundamental forms of higher classes, then, as what follows will show, just two fundamental forms will always be enough.

It is clear just by looking that two plane fundamental forms in the same plane, with any number of boundary curves, make up a single fundamental form if they have one and only one boundary curve in common and share no piece of surface. The boundary curves of this form are those of the first two, with the common boundary curve omitted. Under the conditions just stated we therefore have
\[\begin{gathered}(a)+(ab)=(b),\quad (ab)+(bc)=(ac),\quad (a)+(abc)=(bc),\\ (ab)+(bcd)=(acd),\quad (abc)+(cde)=(abde),\end{gathered}\]
and so on. By the more general definition of fundamental forms given above, these formulas for combining two fundamental forms also hold when the forms are not plane, provided only that they share no piece of surface.

The first formula can therefore also mean that a tube \((ab)\) open at both ends becomes a fundamental form \((b)\) enclosed by the boundary curve \(b\) at one end when we close the other end with the fundamental form \((a)\). The second formula can express that two tubes \((ab)\) and \((bc)\) that meet at their ends bounded by \(b\) form a single tube \((ac)\). The third can express that, of the three openings bounded by \(a\), \(b\), \(c\) in a spherical surface, only two remain once the fundamental form \((a)\) closes one opening. And so on.

\SecKey{19-s13}§ 13. In the schematic expressions for closed surfaces in terms of fundamental forms of the first three classes, drawn up in \Go{en-19-s8}{§§ 8} and \Go{en-19-s9}{9}, each boundary curve occurs twice (\Go{en-19-s9}{§ 9}, 4), and no two fundamental forms of such an expression have a part of their surfaces in common. For each lies in one of the successive spaces bounded by the planes \(\varepsilon_0\) and \(\varepsilon_1\), and \(\varepsilon_1\text{ und }\varepsilon_2\), and so on, and by the assumptions made no two fundamental forms that lie in the same one of these spaces share a part.

This observation, together with the formulas of \Go{en-19-s12}{§ 12}, gives us a simple way to reduce the number of fundamental forms in the expressions of \Go{en-19-s8}{§§ 8} and \Go{en-19-s9}{9} and in similar expressions. By applying those formulas, we can \NFolio{MB2}{453}combine any two fundamental forms in such an expression that have just one boundary curve in common into \Sp{one} fundamental form. And since this one obviously shares no part with any of the remaining forms, just as none of those share a part with one another, we can go on combining forms until we reach a system of fundamental forms no two of which have just one boundary curve in common. The exception is when this final system consists of only two fundamental forms of the first class enclosed by one and the same boundary curve.

In fact, a first reduction of
\[\varphi''=(a)+(ab)+(c)+(bcd)+(d)\]
in \Go{en-19-s8}{§ 8} uses
\[(a)+(ab)=(b)\text{ and }(c)+(bcd)=(bd)\]
to give
\[\varphi''=(b)+(bd)+(d)\]
and a second reduction uses
\[(b)+(bd)=(d),\text{ and also }(bd)+(d)=(b)\]
to give
\[\varphi''=(d)+(d),\text{ and also }=(b)+(b)\]
and in the same way we could have reduced \(\varphi''\) to \((a)+(a)\) or \((c)+(c)\). Each of these four values of \(\varphi''\) shows that the surface consists of two fundamental forms of the first class.

The surface
\[\varphi'''=(a)+(abc)+(bcd)+(d)\]
in \Go{en-19-s8}{§ 8} reduces, by virtue of
\[(a)+(abc)=(bc)\text{ and }(bcd)+(d)=(bc),\]
to
\[\varphi'''=(bc)+(bc)\]
that is, the surface \(\varphi'''\) constructed in \Go{en-19-s7}{§ 7}, 3 as a closed ring surface consists of two fundamental forms of the second class, each with the boundary curves \(b\) and \(c\).

To simplify the somewhat more complicated expression for \(\varphi^{\text{IV}}\) in \Go{en-19-s9}{§ 9}, we write the sums of its rows of fundamental forms as
\[\begin{gathered}(a)=\alpha,\quad (ab)+(c)=\beta,\quad (bde)+(cf)=\gamma,\\ (eh)+(dfg)=\delta,\quad (hk)+(gi)+(l)=\varepsilon,\quad (ikm)+(ln)=\zeta,\\ (mno)=\eta,\quad (o)=\vartheta,\end{gathered}\]
\NFolio{MB2}{454}and get
\[\begin{gathered}\alpha+\beta=(b)+(c),\quad \alpha+\beta+\gamma=(de)+(f),\\ \alpha+\beta+\gamma+\delta=(dh)+(dg)=(gh),\\ \alpha+\ldots+\varepsilon=(gk)+(gi)+(l)=(ik)+(l),\\ \alpha+\ldots+\zeta=(ik)+(ikm)+(n),\\ \alpha+\ldots+\eta=(ik)+(ikm)+(mo)=(ik)+(iko),\\ \alpha+\ldots+\vartheta=\varphi^{\text{IV}}=(ik)+(ik).\end{gathered}\]

So we can think of the surface \(\varphi^{\text{IV}}\) as a ring surface, like the previous surface \(\varphi'''\).

If we proceed in the same way with the surface \(\varphi^{\text{V}}\) in \Go{en-19-s9}{§ 9} and put
\[\begin{gathered}(a)=\alpha,\quad (abc)=\beta,\quad (bd)+(cef)=\gamma,\\ (dgh)+(ei)+(fk)=\delta,\quad (gl)+(him)+(kn)=\varepsilon,\\ (lmo)+(np)=\zeta,\quad (opq)=\eta,\quad (q)=\vartheta,\end{gathered}\]
we get
\[\begin{gathered}\alpha+\beta=(bc),\quad \alpha+\beta+\gamma=(def),\quad \alpha+\ldots+\delta=(ghik),\\ \alpha+\ldots+\varepsilon=(hiln)+(him),\quad \alpha+\ldots+\zeta=(himop)+(him),\\ \alpha+\ldots+\eta=(himop)+(him)+(opq),\\ \alpha+\ldots+\vartheta=\varphi^{\text{V}}=(himop)+(him)+(op);\end{gathered}\]
and so the surface \(\varphi^{\text{V}}\) consists of one fundamental form of the fifth, one of the third, and one of the second class.

\SecKey{19-s14}§ 14. Let \(\Sigma\) be the system of fundamental forms to which we have reduced an initial system of fundamental forms of the first three classes by \Go{en-19-s13}{§ 13}. Like the initial system, it contains each boundary curve still present in it twice, since each reduction removed two identical lines at once. But \(\Sigma\) differs from the initial system in that two of its fundamental forms never share just one line (except in the case mentioned above that occurs for \(\varphi'\) and \(\varphi''\)). Instead they share no lines, like \((him)\) and \((op)\) in \(\varphi^{\text{V}}\), or several, like \((himop)\) and \((him)\) in the same surface, or all their lines, like \((bc)\) and \((bc)\) in \(\varphi'''\). In the last case, where the expressions for two fundamental forms are identical, \(\Sigma\) can consist only of those two fundamental forms, since they alone already express a closed surface. But when the expressions are not identical, as with \(\varphi^{\text{V}}\), we can still always make them identical with the help of new boundary curves and thus reduce the system \(\Sigma\) to two terms.

\NFolio{MB2}{455}First, it is easy to see that if \(\Sigma\) does not already consist of only two fundamental forms, \(\Sigma\) must always contain pairs of lines such that the two lines of such a pair occur together in one fundamental form, or term, of \(\Sigma\) and separately in two others. For let \(A\) denote the collection of two or more lines that two terms of \(\Sigma\) have in common, \(B\) the collection of all the remaining lines of one of these two terms, and \(C\) the collection of all the remaining lines of the other. Thus \((AB)\) and \((AC)\) are the two terms themselves. Now if \(a\) is one of the lines of \(A\) and \(b\) one of the lines of \(B\), \(a\) and \(b\) both occur in \((AB)\), but only \(a\) occurs in \((AC)\), because \(B\) and \(C\) have no line in common. And since each line occurs only twice in \(\Sigma\), there must be a third term that contains \(b\) but not \(a\), as we set out to show.

With that established, write \(aA'\) for \(A\), so that \(A'\) denotes the collection of lines that together with \(a\) make up the collection \(A\), and similarly write \(bB'\) for \(B\). Set the third term, which contains \(b\) but not \(a\), equal to \((bD)\). The three terms involving \(a\) and \(b\) are then
\[(abA'B')+(aA'C)+(bD)\]
and we can always reduce them to two. For since \(A\), \(B\), \(C\) have no line in common, the same holds for \(A'\), \(B'\), \(C\). Nor can the collection \(D\) have a line in common with \(A'\), since otherwise one and the same line would be common to all three terms. So draw a closed line \(x\) in the fundamental form \((abA'B')\), as we can always do, in such a way that on one side of \(x\) lie \(a\) and the lines in \(B'\), and on the other \(b\) and the lines in \(A'\). This divides that fundamental form into the two parts \((xaB')\) and \((xbA')\), and the three terms above then
\[\begin{aligned}&=(xaB')+(aA'C)+(xbA')+(bD)\\ &=(xB'A'C)+(xA'D)\end{aligned}\]
(by \Go{en-19-s12}{§ 12}), so that we have reduced them to a sum of two terms. Thus if the system \(\Sigma\) consisted of \(n\) fundamental forms, it has been reduced to \(n-1\), in which a new line \(x\) has taken the place of the two original lines \(a\) and \(b\), and all the other lines in \(A'\), \(B'\), \(C\), \(D\) remain. In the same way these \(n-1\) fundamental forms can be reduced to \(n-2\), and so on, until we come to a system with only two terms, which therefore cannot be reduced any further. \emph{Q. e. d.}

\NFolio{MB2}{456}For example, the expression drawn up in \Go{en-19-s9}{§ 9} for the closed surface \(\varphi^{\text{V}}\) was reduced in \Go{en-19-s13}{§ 13} to the three terms
\[(himop)+(him)+(op),\]
of which the first contains both lines \(h\) and \(o\), the second only \(h\), and the third only \(o\), with \(h\) combined with \(im\) and \(o\) with \(p\). So to turn this last expression into one with two terms, put
\[(himop)=(xhp)+(xoim)\]
and the surface \(\varphi^{\text{V}}\) then
\[=(xhp)+(him)+(xoim)+(op)=(ximp)+(ximp)\]
so we see that it consists of two fundamental forms of the fourth class.

We can also reach the same result without introducing a new line \(x\), and do so still more simply, in the following way. With the notation \(\alpha\), \(\beta\), \(\ldots\) used for \(\varphi^{\text{V}}\) in \Go{en-19-s13}{§ 13}, we found
\[\alpha+\ldots+\varepsilon=(hiln)+(him).\]
We also have
\[\zeta+\eta+\vartheta=(lmo)+(np)+(op)=(lmn)\]
and hence
\[\varphi^{\text{V}}=\alpha+\ldots+\vartheta=(hiln)+(hiln)\]
the sum of two fundamental forms of the fourth class.

\SecKey{19-s15}§ 15. The system \(\Sigma\) (beginning of \Go{en-19-s14}{§ 14}) can therefore always be reduced to one of the two-term forms \((a)+(a)\), \((ab)+(ab)\), \((abc)+(abc)\), and so on. That is, \emph{a closed surface can always be divided by a certain number of closed lines drawn on it into two fundamental forms, each of which is bounded by all these lines and therefore has a class number equal to the number of lines.} We will now use this same number to classify the closed surfaces themselves and call a surface that can be divided into two fundamental forms of the \(n\)th class \emph{a closed surface of the \(n\)th class}.

Thus by the reductions carried out in \Go{en-19-s13}{§§ 13} and \Go{en-19-s14}{14}, the horseshoe-shaped surface \(\varphi''\), like the spherical surface \(\varphi'\) in \Go{en-19-s8}{§ 8}, belongs to the first class. The ring surfaces \(\varphi'''\) and \(\varphi^{\text{IV}}\) belong to the second, and the surface \(\varphi^{\text{V}}\) to the fourth.

To picture a surface of the \(n\)th class, imagine two spherical surfaces that do not intersect, each with \(n\) openings. If \NFolio{MB2}{457}we pair the openings of one surface with those of the other and join each pair by a tube, with no two tubes sharing a part, a surface of the \(n\)th class will result. For draw a closed line around each of the \(n\) tubes, say at the middle of each. The \(n\) lines divide the whole surface into two parts, each of which is a fundamental form of the \(n\)th class, just like each of the two spherical surfaces with \(n\) openings (\Go{en-19-s11}{§ 11}, Addition).

Or bring a plane surface that has \(n-1\) openings and so is a fundamental form of the \(n\)th class into coincidence with an equal and similar surface. Imagine that the \(n\) boundary curves of one still coincide with the \(n\) boundary curves of the other while one surface expands upward and the other downward. This likewise produces a surface of the \(n\)th class.

So we can also picture it as the surface of a body with \(n-1\) channels bored through it, provided that the surface belonged to the first class before the channels were bored and no two channels share a part.

Indeed, take a body bounded by a surface of the first class and bore a channel through it. Denote the boundary surface of the channel by \(\varkappa\) and the remaining boundary surface of the body by \(\lambda\), so that \(\varkappa+\lambda\) is now the surface of the body. Add two more channels that start at two different places on \(\lambda\) and end at two different places on \(\varkappa\), but otherwise have no part in common with one another or with the first channel. Then the new surface of the body will belong to the fourth class. But if we take the two places on \(\varkappa\) to be directly opposite each other, we can regard the second and third channels as a single channel intersecting the first. Thus boring two channels through a body bounded by a closed surface of the first class turns that surface into one of the fourth class, instead of the third, as soon as the channels have a portion of space in common. And we must determine the class of the surface bounding the body in the same way in all the still more complicated cases in which the channels bored through the body cross one another.

\SecKey{19-s16}§ 16. By \Go{en-19-s15}{§ 15}, a closed surface of the \(n\)th class is one that can be divided \NFolio{MB2}{458}into two fundamental forms by \(n\) closed lines \(a\), \(b\), \(\ldots\), \(n\) drawn on it. It is now clear that if two points \(P\) and \(Q\) of the surface lie in the very same fundamental form, we can go from \(P\) to \(Q\) within the surface itself without crossing any of the lines \(a\), \(b\), \(\ldots\), \(n\). If, however, \(P\) lies in one fundamental form and \(Q\) in the other, we must cross at least one of the lines \(a\), \(b\), \(\ldots\), \(n\) on the way from \(P\) to \(Q\). Thus if we omit one of these lines, say \(a\), we can go from an arbitrary point \(P\) of the surface to any other point \(Q\) of it without crossing any of the lines \(b\), \(\ldots\), \(n\) that are still present. So these last lines alone do not divide the surface into two separate parts.

\emph{Thus \(n-1\) closed lines can be drawn on a closed surface of the \(n\)th class in such a way that the surface remains undivided.}

So on a surface of the first class no closed line leaves it undivided. That is, every such line divides it into two parts.

On a surface of the second class, \((ab)+(ab)\), we can draw a line that leaves it undivided, either the line \(a\) or the line \(b\), while two lines divide it into two or even three parts. For the ring surface constructed in \Go{en-19-s7}{§ 7}, 3 we can take as \(a\) and \(b\) any two positions of the circle that generates it, or the two circles traced by any two points on the generating circle as its plane rotates about the axis \(x\). Each of these pairs of circles divides the ring surface into two parts. But it is also possible to draw two closed lines on the same surface in such a way that each encloses a fundamental form of the first class, thus dividing the whole surface into these two regions and the third lying between them.

Two closed lines may leave a surface of the third class undivided, while three lines divide it into two, three, or even four parts, and so on. It is always assumed, however, that no two of these lines meet at any point.

\SecKey{19-s17}§ 17. \emph{Any two closed surfaces \(\varphi\) and \(\varphi'\) that belong to the same class are elementarily related.} For under the definition given in \Go{en-19-s15}{§ 15} of two surfaces of the same class number, equal to \(n\), both \(\varphi\) and \(\varphi'\) can be divided by \(n\) closed lines into two fundamental forms, \(\varphi\) into \(\chi\) and \(\psi\), and \(\varphi'\) into \(\chi'\) and \(\psi'\), each of the \(n\)th class. These four fundamental forms \(\chi\), \(\psi\), \(\chi'\), \(\psi'\) \NFolio{MB2}{459}are elementarily related to one another by \Go{en-19-s11}{§ 11}, with one of the \(n\) common boundaries of \(\chi'\) and \(\psi'\) corresponding to each of the \(n\) common boundary curves of \(\chi\) and \(\psi\). So it must also be possible to bring the surface \(\varphi\) made up of the fundamental forms \(\chi\) and \(\psi\) and the surface \(\varphi'\) made up of \(\chi'\) and \(\psi'\) into an elementary relationship.

\emph{Two closed surfaces belonging to different classes, on the other hand, do not stand in an elementary relationship.} To prove this first for the simplest possible case, let \(\varphi\) be a surface of the first class and \(\varphi'\) one of the second. Draw on the surface \(\varphi'\) a closed line \(a'\) that does not divide it into two parts, as is always possible by \Go{en-19-s16}{§ 16}. Now if \(\varphi\) and \(\varphi'\) were elementarily related, it would have to be possible to specify a line \(a\) on \(\varphi\) corresponding to \(a'\). But \(a\) divides \(\varphi\) into two parts (\Go{en-19-s16}{§ 16}). Let \(P\) (cf. \Go{en-fig-MB2_459.11}{Fig. 11}) be a point in one part and \(Q\) a point in the other, and let \(P'\), \(Q'\) be the points corresponding to \(P\), \(Q\) in \(\varphi'\). Now on \(\varphi'\) we can draw from \(P'\) to \(Q'\) a line \(r'\) that does not cross \(a'\). Let the corresponding line on \(\varphi\) from \(P\) to \(Q\) be \(r\). By the assumption about where \(P\) and \(Q\) lie, this line \(r\) will cross \(a\) at least at one point \(R\) (or possibly at 3, 5, 7, \(\ldots\) points). So the point \(R'\) in \(\varphi'\) corresponding to \(R\) would have to lie on both \(a'\) and \(r'\). But there is no such point, because \(r'\) is not to meet \(a'\). Hence \(\varphi\) and \(\varphi'\) cannot stand in an elementary relationship to each other.

\Figs{\OneFig{MB2_459.11}{11}}
Thus, for example, it is impossible to map the Earth's surface onto the ring surface described in \Go{en-19-s7}{§ 7}, 3 so that any two infinitely close points of one surface correspond to two infinitely close points of the other.

In much the same way as for a surface of the first class and one of the second, we can prove for two surfaces \(\varphi\) and \(\varphi'\) of any two different classes, say the \(m\)th and the \((m+n)\)th, that they \NFolio{MB2}{460}cannot be elementarily related. For on \(\varphi'\) we can draw (by \Go{en-19-s16}{§ 16}) \(m+n-1\) closed lines, and thus certainly \(m\) such lines \(a'\), \(b'\), \(\ldots\), \(m'\), without dividing \(\varphi'\) into parts. Assume that \(\varphi\) and \(\varphi'\) stand in an elementary relationship, and let \(a\), \(b\), \(\ldots\), \(m\) be the corresponding lines on \(\varphi\). But since \(\varphi\) is a surface of the \(m\)th class, the latter lines divide it into at least two parts. We now choose two points \(P\), \(Q\) in two different parts of \(\varphi\) and use the corresponding points \(P'\), \(Q'\) on the surface \(\varphi'\) that remained undivided. We meet with the same contradiction as before. On \(\varphi'\) we can draw a line from \(P'\) to \(Q'\) that does not meet any of the lines \(a'\), \(b'\), \(\ldots\), \(m'\), while the corresponding line from \(P\) to \(Q\) on \(\varphi\) would cross at least one of the lines \(a\), \(b\), \(\ldots\), \(m\).

From what we have just proved we also conclude \emph{that any two elementarily related surfaces belong to one and the same class.}

\Sp{Addition}. Given the infinitely many ways in which a closed surface can be divided into two fundamental forms, it is quite conceivable, without further inquiry, that one and the same surface could be divided into two fundamental forms by certain \(n\) lines in one case and by certain \(n'\) lines in another, and so could belong to two different classes at once, the \(n\)th and the \(n'\)th. But this assumption conflicts with what we have just proved, that one and the same surface, being elementarily related to itself, cannot be counted in two different classes at once.

\ShortRule
\SecKey{19-s18}§ 18. In \Go{en-19-s13}{§§ 13} and \Go{en-19-s14}{14} we showed how an expression for a closed surface made up of any number of fundamental forms of the first three classes can be reduced to an expression containing only two fundamental forms, and how this determines the class number of the surface (\Go{en-19-s15}{§ 15}). But we can also determine this number directly from the numbers of fundamental forms of the first and third classes in the initial expression for the surface, without carrying out each of those reductions.

For let this expression consist of \(u\) fundamental forms of the first class, \(s\) of the second, and \(t\) of the third, and thus of \(u+s+t\) terms. The total number of lines it contains is then \NFolio{MB2}{461}\(u+2s+3t\). Since each of them occurs twice (\Go{en-19-s9}{§ 9}, 4), the number of distinct lines in the expression is \(\frac{1}{2}(u+2s+3t)\). It also follows that the numbers \(u\) and \(t\) are either both even or both odd.

Now to reduce the expression step by step to two terms, we first combined two terms with just one line in common into a single term, omitting the common line (\Go{en-19-s13}{§ 13}), for example,
\[(ab)+(bcd)=(acd)\]
and when this procedure did not yet suffice, we combined three terms of the forms \((abA'B')+(aA'C)+(bD)\) into two of the forms \((xB'A'C)+(xA'D)\) (\Go{en-19-s14}{§ 14}), so that the single line \(x\) took the place of the two lines \(a\) and \(b\). Thus each of these two kinds of reduction decreases both the number of terms and the number of distinct lines by one. So after any \(r\) reductions we have
\[\begin{aligned} \text{the number of terms } &=u+s+t-r, \\ \text{the number of lines } &=\frac{1}{2}(u+2s+3t)-r, \end{aligned}\]
and so \Sp{after} all the reductions, just as \Sp{before} them,
\[\text{the number of lines minus the number of terms }=\frac{1}{2}(t-u).\]

Thus when the initial number of terms has been reduced to 2, the number of lines diminished by 2 is \(\frac{1}{2}(t-u)\). Since the number of lines is then equal to the class number \(n\) of the surface (\Go{en-19-s15}{§ 15}), we have
\[n=\frac{1}{2}(t-u)+2 \tag{A}\]
that is, \emph{for a closed surface expressed in fundamental forms of the first three classes, we find the class number by subtracting the number of fundamental forms of the first class from the number of those of the third, taking half the remainder, and increasing it by two.}

Thus the schemes drawn up in \Go{en-19-s8}{§§ 8} and \Go{en-19-s9}{9} give
\[\begin{array}{lccccc} \text{for the surfaces} & \varphi', & \varphi'', & \varphi''', & \varphi^{\text{IV}}, & \varphi^{\text{V}}, \\ \text{the values of } u & 2, & 3, & 2, & 4, & 2, \\ \text{the values of } t & 0, & 1, & 2, & 4, & 6, \\ \text{hence the class numbers} & 1, & 1, & 2, & 2, & 4; \end{array}\]
in perfect agreement with the class numbers already given for these surfaces in \Go{en-19-s15}{§ 15}.

\SecKey{19-s19}\NFolio{MB2}{462}§ 19. In the equation \((A)\), by which we have just determined the class number \(n\) of a surface from the numbers \(u\) and \(t\) of fundamental forms of the first and third classes, we can define these two numbers in another way and thus give the equation itself a meaning that is even easier to grasp.

For in \Go{en-19-s6}{§§ 6} to \Go{en-19-s9}{9}, when we divided a closed surface \(\varphi\) by parallel planes \(\varepsilon_0\), \(\varepsilon_1\), \(\ldots\) into fundamental forms of the first three classes, there lay between each two successive planes either one and only one fundamental form of the first class or one and only one of the third. A plane parallel to \(\varepsilon_0\), \(\varepsilon_1\), \(\ldots\) was tangent to the former fundamental form elliptically at one point, and such a plane was tangent to the latter hyperbolically at one point, while no such tangency occurred for a fundamental form of the second class. The number \(u\) of fundamental forms of the first class is therefore also the number of points at which a moving plane \(\varepsilon\) that stays parallel to \(\varepsilon_0\) is elliptically tangent to the surface \(\varphi\). Likewise, \(t\) is the number of points of hyperbolic tangency of \(\varphi\) and \(\varepsilon\).

Now let \(E\) be an elliptic and \(H\) a hyperbolic point of tangency. By the nature of elliptic tangency, \(E\) is a point of the surface \(\varphi\) whose distance from \(\varepsilon_0\), or from any other fixed plane \(\zeta\) parallel to \(\varepsilon_0\), is either greatest or least among the distances of the points nearest to it, depending on whether the part of \(\varphi\) nearest \(E\) turns its concave or its convex side toward the plane \(\zeta\). Similarly, the distance of \(H\) from \(\zeta\) is both a maximum and a minimum at once. Thus we can also define \(u\) as the number of points of the surface \(\varphi\) whose distances from an arbitrary fixed plane \(\zeta\) are maxima in some cases and minima in others, and \(t\) as the number of points of \(\varphi\) whose distances from the same plane \(\zeta\) are both maxima and minima at once. The equation \((A)\) will always hold between these two numbers and the class number \(n\) of \(\varphi\).

\SecKey{19-s20}§ 20. We can think of the parallel planes \(\varepsilon_0\), \(\varepsilon_1\), \(\ldots\) used to divide the surface \(\varphi\) into fundamental forms of the first three classes as pieces of spherical surfaces with a common center at infinity. For the same purpose, however, we can also use a series of finite spherical surfaces sharing an arbitrarily chosen center \NFolio{MB2}{463}and thus arrive at a somewhat more general understanding of the numbers \(u\) and \(t\).

Let us suppose that the whole of the surface \(\varphi\) lies between the first \(\sigma_0\) and the last of this series of concentric spherical surfaces \(\sigma_0\), \(\sigma_1\), \(\ldots\). Let them follow one another in such a way that between any two consecutive spheres of the series we can draw one and only one concentric spherical surface tangent to the surface \(\varphi\). Then the intersections of the surface \(\varphi\) with \(\sigma_1\), \(\sigma_2\), \(\ldots\) divide it into fundamental forms, as before. Between any two consecutive spherical surfaces \(\sigma_0\), \(\sigma_1\), \(\sigma_2\), \(\ldots\) we always have, besides the fundamental forms of the second class, one and only one fundamental form of either the first or the third class, depending on whether the tangency that occurs between those two spherical surfaces is elliptic or hyperbolic.

The scheme for \(\varphi\) formed from the boundary curves of these fundamental forms is clearly of the same kind as the earlier one in \Go{en-19-s9}{§ 9}, so the reasoning that led from that scheme to equation \((A)\), relating the numbers \(u\) and \(t\) of fundamental forms of the first and third classes to the class number \(n\) of \(\varphi\) itself, must also apply here. Further, just as in \Go{en-19-s19}{§ 19}, \(u\) is the number of elliptic tangencies and \(t\) the number of hyperbolic tangencies of \(\varphi\) with the concentric spherical surfaces between \(\sigma_0\), \(\sigma_1\), \(\ldots\). And if \(O\) denotes their common center, \(E\) an elliptic point of tangency, and \(H\) a hyperbolic one, it is clear that of all the radii drawn from \(O\) to points of \(\varphi\) infinitely close to \(E\), the radius \(OE\) is a maximum or a minimum depending on whether the surface \(\varphi\) near \(E\) turns its concave or its convex side toward \(O\), while the radius \(OH\) among all its nearest radii is both a maximum and a minimum at once.

\emph{The number \((=u+t)\) of all the normals that can be drawn from any point \(O\) to a closed surface is therefore always even} (\Go{en-19-s18}{§ 18}). \emph{And if \(u\) of these normals are maxima in some cases and minima in others, while the remaining \(t\) are both maxima and minima at once, then \(t-u\) is a number independent of the position of \(O\). Half that number, increased by two, gives the class number \(n\) of the surface.}

For example, if we take the center of the ellipsoid as the point \(O\), we can draw six radii from it normal to the surface, the halves of the three principal axes. \NFolio{MB2}{464}Two of these radii are maxima, two others minima, and the remaining two are both maxima and minima at once. So here \(u=4\), \(t=2\), hence
\[n=\frac{1}{2}(t-u)+2=1\]
and therefore the ellipsoid, like a spherical surface, is a surface of the first class.

Next, for the ring surface \(\varphi'''\) constructed in \Go{en-19-s7}{§ 7}, 3, take the point \(O\) anywhere in the plane \(\lambda\) that bisected the surface symmetrically, cutting it in two concentric circles. Let a straight line through \(O\) and the center of the circles meet the outer circle at \(A\), \(D\) and the inner at \(B\), \(C\), so that \(A\), \(B\), \(C\), \(D\) is the order of the four points. Then of all the radii that can be drawn from \(O\) to the surface, only those to \(A\), \(B\), \(C\), \(D\) are normal to it. Now if \(O\) is closer to \(A\) than to the three other points \(B\), \(C\), \(D\), then of these four radii \(OA\) is a minimum, \(OD\) a maximum, and \(OB\), \(OC\) are both maxima and minima at once. But if \(O\) is closer to \(B\) than to \(A\), \(C\), \(D\), then \(OB\) is a minimum and \(OD\) a maximum, while \(OA\), \(OC\) are both maxima and minima at once, and so on. Thus here we always have \(u=2\), \(t=2\), and hence by formula \((A)\) in \Go{en-19-s18}{§ 18} the class number \(n\) of the surface \(\varphi'''\) is 2, in agreement with \Go{en-19-s15}{§ 15} and the end of \Go{en-19-s18}{§ 18}.

\Sp{Addition}. Let \(N\) be the number \((=u+t)\) of all the radii that can be drawn from an arbitrary point \(O\) normal to a closed surface. Then from \((A)\) in \Go{en-19-s18}{§ 18} we get
\[u=\frac{1}{2}N-n+2 \text{ and } t=\frac{1}{2}N+n-2.\]
For a closed surface of the first class, then,
\[u=\frac{1}{2}N+1 \text{ and } t=\frac{1}{2}N-1 \tag{R}\]
for one of the second class,
\[u=\frac{1}{2}N \text{ and } t=\frac{1}{2}N\]
for one of the third,
\[u=\frac{1}{2}N-1 \text{ and } t=\frac{1}{2}N+1\]
for one of the fourth,
\[u=\frac{1}{2}N-2 \text{ and } t=\frac{1}{2}N+2\]
and so on. I will only add that of these equations the two marked \((R)\), and these alone, were already proved in a paper in the \emph{Journal de l'école polytechnique, cahier} 37, entitled \emph{Démonstration d'une propriété générale des surfaces fermées, par M. Reech}\Qm{36}\Qt{36}{``Demonstration of a general property of closed surfaces, by Mr. Reech''}, and that in that paper \emph{surfaces fermées} should therefore be understood to mean only what I call surfaces of the \NFolio{MB2}{465}\emph{first} class. In much the same way, the equation
\[E+F=K+2\]
is usually presented as a general relation between the numbers of vertices, faces, and edges of a polyhedron, although it holds only for those polyhedra whose surfaces are closed surfaces of the first class.

\ShortRule
\SecKey{19-s21}§ 21. By \Go{en-19-s20}{§ 20}, the numbers \(u\) and \(t\) that determined the class number \(n\) of a closed surface \(\varphi\) can also be defined as the numbers of elliptic and hyperbolic tangencies, respectively, of the surface \(\varphi\) with a varying spherical surface \(\sigma\) that initially envelops the surface \(\varphi\) completely and then gradually contracts to its center \(O\) without changing the position of that point.

But we can understand the numbers \(u\) and \(t\) in an even more general sense by using any varying surface of the first class in place of a varying spherical surface, and so generalize the main theorem of \Go{en-19-s20}{§ 20} still further, as follows.

\emph{If any closed surface \(\chi\) is initially enclosed by a surface \(\tau\) of the first class, and the surface \(\tau\) then shrinks step by step, remaining a surface of the first class, in such a way that of any two successive forms the later is entirely enclosed by the earlier, so that the surface \(\tau\) finally contracts to a point, and if the successive tangencies of \(\tau\) and \(\chi\) in the process take place at points and not along lines, then, if \(u\) of these tangencies are elliptic and \(t\) hyperbolic, the class number of the surface \(\chi\) is \(\frac{1}{2}(t-u)+2\).}

To prove this theorem, I will first show that two \emph{three-dimensional spaces} each bounded by a closed surface of the first class can be brought into an elementary relationship, and how this can be done.

Denote the two spaces by \((S)\) and \((T)\) and the surfaces bounding them by \(\sigma_1\) and \(\tau_1\). To \(\sigma_1\) add a series of other surfaces of the first class \(\sigma\), \(\sigma'\), \(\sigma''\), \(\ldots\), with \(\sigma\) enclosed by \(\sigma_1\), \(\sigma'\) by \(\sigma\), \(\sigma''\) by \(\sigma'\), and so on, each at an infinitely small distance, until we come to a surface that can no longer be distinguished from a single point \(M\). The space \((S)\) is thus \NFolio{MB2}{466}divided into infinitely many infinitely thin shells \(\sigma_1\sigma\), \(\sigma\sigma'\), \(\sigma'\sigma''\), \(\ldots\), one inside another. In just the same way, imagine that the space \((T)\) is also divided into infinitely thin shells \(\tau_1\tau\), \(\tau\tau'\), \(\tau'\tau''\), \(\ldots\) by \emph{the same number} of nested surfaces of the first class \(\tau\), \(\tau'\), \(\tau''\), \(\ldots\), the last of which is a single point \(N\).

Further, since \(\sigma_1\) and \(\tau_1\) are to be surfaces of the first class, they are elementarily related. So we can match each point \(T\) on \(\tau_1\) with a point \(S\) on \(\sigma_1\) in such a way that any two infinitely close points on \(\tau_1\) correspond to two infinitely close points on \(\sigma_1\). Once we have found the points \(S\), \(S'\), \(\ldots\) on \(\sigma_1\) corresponding in this way to all the points \(T\), \(T'\), \(\ldots\) on \(\tau_1\), draw a line from \(N\) to each point \(T\) on \(\tau_1\). Each of these lines will pass through every one of the surfaces \(\ldots\), \(\tau''\), \(\tau'\), \(\tau\). Draw the lines \(NT\), however, so that, first, \(NT\) meets none of the surfaces \(\ldots\), \(\tau'\), \(\tau\), \(\tau_1\) in more than one point, and, second, if \(T\) and \(T'\) are infinitely close to each other on \(\tau_1\), the lines \(NT\) and \(NT'\) are only an infinitely small distance apart both at \(T\) and \(T'\) and all the way between these endpoints. By the same two rules, in the other space \((S)\) join the point \(M\) to all the points \(S\) of the surface \(\sigma_1\) by lines \(MS\).

After these preparations we can at once specify for each point \(Q\) of the space \((T)\) a point \(P\) corresponding to it in the space \((S)\) according to the law of elementary relationship. For we can always view \(Q\) as the intersection of one surface \(\tau^{(\mu)}\) among the surfaces \(\tau\), \(\tau'\), \(\ldots\) that fill the space \((T)\) with one line \(NT^{(\nu)}\) among the lines \(NT\), \(NT'\), \(\ldots\) that fill that same space. Let the surface \(\sigma^{(\mu)}\) in the space \((S)\) have the same place in the sequence \(\sigma\), \(\sigma'\), \(\ldots\) as \(\tau^{(\mu)}\) had in the sequence \(\tau\), \(\tau'\), \(\ldots\), and let \(S^{(\nu)}\) be the point of the surface \(\sigma_1\) corresponding to \(T^{(\nu)}\). Then the intersection of \(\sigma^{(\mu)}\) with the line \(MS^{(\nu)}\) will be the point \(P\) corresponding to \(Q\). For it is immediately clear that if \(Q\) and \(Q'\) are infinitely close to each other in \((T)\), then the corresponding points \(P\) and \(P'\) in \((S)\) will also be infinitely close to each other, as elementary relationship requires. From this we can also conclude that if we find, in the way just described, the corresponding points in the other space \((S)\) for all the points of a closed surface \(\chi\) contained in the space \((T)\), then these points form a surface in \((S)\) that is elementarily related to \(\chi\). Hence (end of \Go{en-19-s17}{§ 17}) the two surfaces belong to one and the same \NFolio{MB2}{467}class. And to every point of the surface \(\chi\) at which one of the surfaces \(\tau\), \(\tau'\), \(\ldots\) is tangent to it, whether elliptically or hyperbolically, there corresponds a point of elliptic or hyperbolic tangency, respectively, of the surface \(\varphi\) with the surface in the same position among \(\sigma\), \(\sigma'\), \(\ldots\).

We can now complete the proof of the theorem stated at the beginning of this section without difficulty. Since the surface \(\sigma_1\) and its successors \(\sigma\), \(\sigma'\), \(\ldots\), down to the one that vanishes at \(M\), are to be surfaces of the first class, we can and will take them all to be concentric spherical surfaces with common center \(M\). We will take the lines drawn from \(M\) to the points \(S\), \(S'\), \(\ldots\) of the surface \(\sigma_1\) to be straight. Now determine, in the way just shown, the point of the space \((S)\) corresponding to each point of the space \((T)\), and so the surface \(\varphi\) in \((S)\) corresponding to the given surface \(\chi\) in \((T)\). By \Go{en-19-s20}{§ 20} we then find the class number of this corresponding surface from the numbers \(u\) and \(t\) of elliptic and hyperbolic tangencies of \(\varphi\) with a spherical surface gradually contracting through \(\sigma\), \(\sigma'\), \(\ldots\) and finally to \(M\). But as we have just observed, the surfaces \(\varphi\) and \(\chi\) have one and the same class number, and to each elliptic or hyperbolic tangency of \(\varphi\) with one of \(\sigma\), \(\sigma'\), \(\ldots\) there corresponds an elliptic or hyperbolic tangency, respectively, of \(\chi\) with one of \(\tau\), \(\tau'\), \(\ldots\). Hence, etc.

\SecKey{19-s22}§ 22. I cannot pass over the connection between formula \((A)\) in \Go{en-19-s18}{§ 18} and the formula relating the numbers of vertices, faces, and edges of a polyhedron to its class number. Suppose that the surface of a polyhedron is not made up of separate parts, but that one can go from any of its points to any other by moving along the surface, and suppose that each face is bounded by only one perimeter, not by two or more. On these assumptions, count such a surface, like a closed surface in general, as belonging to the \(n\)th class if, when it is divided into two fundamental forms, as it always can be, that is, into two surfaces each elementarily related to a plane surface, each of these forms is bounded by \(n\) closed lines.

To apply the theorem of \Go{en-19-s21}{§ 21} to such a polyhedron, imagine the vertices and edges of the polyhedron \NFolio{MB2}{468}rounded off by an infinitely small amount, thus turning its surface, which we will call \(\pi\), into one that follows the law of continuity. Now draw a surface \(\tau\) of the first class enclosing \(\pi\), and let it gradually shrink as before, this time in such a way that it touches \(\pi\) once at each vertex, face, and edge in succession.

Of these tangencies, those at the vertices and faces are clearly elliptic, while those at the edges will be hyperbolic. For we must imagine the radius of curvature of the section of a rounded edge by a plane perpendicular to its lengthwise direction to be infinitely small. Thus in the immediate vicinity of such a tangency the line of intersection just described and the lengthwise direction of the edge lie on opposite sides of the tangent surface \(\tau\).

Thus if we set the numbers of vertices, faces, and edges of the polyhedron equal to \(E\), \(F\), and \(K\) respectively, the numbers denoted by \(u\) and \(t\) in the theorem become \(E+F\) and \(K\), and for the class number of the polyhedron we get
\[n=\frac{1}{2}(t-u)+2=\frac{1}{2}(K-E-F)+2.\]

The resulting equation
\[E+F=K-2(n-2)\]
was first given by \emph{Lhuilier}. It is found in a \emph{Mémoire sur la polyédrométrie, contenant une démonstration directe du théorème d'Euler sur les polyèdres, et un examen des diverses exceptions auxquelles ce théorème est assujetti; par M. Lhuilier, \(\ldots\) Extrait par M. Gergonne}\Qm{37}\Qt{37}{``Memoir on polyhedrometry, containing a direct demonstration of Euler's theorem on polyhedra and an examination of the various exceptions to which that theorem is subject, by Mr. Lhuilier, \(\ldots\) Extract by Mr. Gergonne''} in vol. 3 of \emph{Gergonne}'s Annals. The reason we read \(n-1\) there (p. 181) in place of \(n-2\) here is that \emph{Lhuilier} takes what we have called a polyhedron of the first class, that is, one for which the equation first stated by \emph{Euler}
\[E+F=K+2\]
holds, as the rule, and polyhedra of higher classes as exceptions. Following the way of picturing them described at the end of \Go{en-19-s15}{§ 15}, he takes \(n\) to be the number of channels bored through an ordinary polyhedron, that is, a polyhedron of the first class.

\ShortRule
\SecKey{19-s23}\NFolio{MB2}{469}§ 23. In closing I will add a few words about the elementary relationship between \emph{bodies}.

We already proved in \Go{en-19-s21}{§ 21} that two three-dimensional spaces each enclosed by a surface of the first class are elementarily related. In the same way, two bodies each bounded by a surface of the second class, or each by a surface of the third, and so on, will stand in an elementary relationship.

But a connected body, that is, one in which we can go from any point to any other by moving within the body itself, can also have two or more closed surfaces as its boundaries. One is the \Sp{outer} boundary. The others, which enclose parts of space that do not belong to the body and of which any two therefore always lie side by side, with neither inside the other, are the body's \Sp{inner} boundaries.

Let us consider only the simplest of these more complicated bodies. It is easy to see that two bodies \(K\) and \(K'\), with \(K\) bounded on the outside and inside by \(\alpha\) and \(\iota\), and \(K'\) by \(\alpha'\) and \(\iota'\), respectively, are elementarily related when all four surfaces belong to the first class. For obviously we can then bring all the points enclosed by \(\alpha\) and \(\alpha'\) into an elementary relationship in such a way that the points among them enclosed by \(\iota\) and \(\iota'\) stand in such a relationship on their own. This also matches the points between \(\alpha\) and \(\iota\) with the points between \(\alpha'\) and \(\iota'\), bringing the two bodies \(K\) and \(K'\) into an elementary relationship.

In the same way we see the elementary relationship between \(K\) and \(K'\) when \(\alpha\), \(\iota\) and \(\alpha'\), \(\iota'\) are all surfaces of the second class, or when \(\alpha\) and \(\alpha'\) belong to the first class and \(\iota\) and \(\iota'\) to the second, or conversely when \(\alpha\) and \(\alpha'\) belong to the second and \(\iota\) and \(\iota'\) to the first.

But \(K\) and \(K'\) also stand in an elementary relationship when \(\alpha\) and \(\iota\) are of the first and second classes and \(\alpha'\) and \(\iota'\) are of the second and first, respectively.

To show this, we will first take the bodies \(K\) and \(K'\) to be formed as regularly as possible. Let \(CAD\) (cf. \Go{en-fig-MB2_470.12}{Fig. 12}) be a semicircle bisected at \(A\). In its plane and inside it draw a circle \(k\) tangent to it at \(A\), and hence with diameter less than \(\frac{1}{2}CD\). Divide this circle \NFolio{MB2}{470}into \(n(=\infty)\) elements \(AA_1\), \(A_1A_2\), \(\ldots\), \(A_{n-1}A\), and likewise divide the line \(CD\) into \(n\) elements \(CC_1\), \(C_1C_2\), \(\ldots\), \(C_{n-1}D\). Now in the part of the plane bounded by the semicircle \(CAD\), the circle \(k\), and the straight line \(CD\), draw lines from \(A_1\) to \(C_1\), from \(A_2\) to \(C_2\), and so on, up to the one from \(A_{n-1}\) to \(C_{n-1}\). Let the first line \(A_1C_1\) be everywhere infinitely close to the quadrant \(AC\), the last \(A_{n-1}C_{n-1}\) to the quadrant \(AD\), and in general let any two successive lines be everywhere infinitely close to each other without meeting. Like the quadrants \(AC\) and \(AD\), let these lines meet the straight line \(CD\) at right angles.

If this figure is now rotated about \(CD\) as an axis, the semicircle \(CAD\) traces a spherical surface \(\sigma\), and the circle \(k\) a ring surface \(\varrho\) that touches \(\sigma\) in the circle traced by \(A\) during the rotation. The lines \(A_1C_1\), \(A_2C_2\), \(\ldots\), \(A_{n-1}C_{n-1}\) generate curved surfaces \(\varphi_1\), \(\varphi_2\), \(\ldots\), \(\varphi_{n-1}\) bounded by circles. These surfaces divide the body \(\sigma\varrho\) enclosed by \(\sigma\) as its outer boundary and \(\varrho\) as its inner boundary into infinitely thin circular shells. One example is the shell that has \(\varphi_1\) and \(\varphi_2\) as its two main surfaces, and whose rim surface is generated by the element \(A_1A_2\) as it rotates about \(CD\).

\Figs{\OneFig{MB2_470.12}{12}}
Now let \(\varrho'\) denote a second ring surface generated, like \(\varrho\) above, by rotating a circle about an axis in its plane that does not meet it. We will imagine this axis perpendicular to the plane of the drawing. Let \(k'\), \(k_1'\), \(k_2'\), \(\ldots\), \(k_{n-1}'\) be \(n\) positions of this circle, each infinitely close to the next in cyclic order and hence all contained in \(\varrho'\). To \(k'\) add the spherical surface \(\sigma'\), of which \(k'\) is a great circle and which will touch \(\varrho'\) in \(k'\). Inside \(\varrho'\) and outside \(\sigma'\) add surfaces \(\varphi_1'\), \(\varphi_2'\), \(\ldots\), \(\varphi_{n-1}'\) bounded by \(k_1'\), \(k_2'\), \(\ldots\), \(k_{n-1}'\) (cf. \Go{en-fig-MB2_470.13}{Fig. 13}). The surfaces \(\varphi_1'\) and \(\varphi_{n-1}'\) are everywhere infinitely close to the two hemispherical surfaces into which \(k'\) divides \(\sigma'\). Likewise any two successive surfaces, such as \(\varphi_1'\) and \(\varphi_2'\), are everywhere infinitely close to each other.

\Figs{\OneFig{MB2_470.13}{13}}
\NFolio{MB2}{471}The \(n\) shells into which these surfaces divide the body \(\varrho'\sigma'\) between \(\varrho'\) and \(\sigma'\) can now clearly be taken as elementarily related, in order, to the \(n\) shells into which we divided the body \(\sigma\varrho\) before. And since the \(n\) former shells are connected to one another in the same way as the \(n\) latter shells, the bodies \(\sigma\varrho\) and \(\varrho'\sigma'\) themselves will be elementarily related.

The spherical surfaces \(\sigma\) and \(\sigma'\) will also correspond, since in each system of shells they are formed by the hemispherical boundaries of the first and last shells. For this very reason, if we now construct a spherical surface \(\sigma_0\) around \(\sigma\) concentric with \(\sigma\), and a spherical surface \(\sigma_0'\) inside \(\sigma'\) concentric with \(\sigma'\), the spherical shells (of finite thickness) \(\sigma_0\sigma\) and \(\sigma'\sigma_0'\) will be elementarily related on their own, and so too will the bodies \(\sigma_0\sigma+\sigma\varrho\) and \(\varrho'\sigma'+\sigma'\sigma_0'\), that is, the bodies \(\sigma_0\varrho\) and \(\varrho'\sigma_0'\). In each of these last two bodies the two boundary surfaces no longer touch each other.

Finally, let \(\alpha\), \(\alpha'\) be the outer and \(\iota\), \(\iota'\) the inner boundary surfaces of two bodies \(\alpha\iota\) and \(\alpha'\iota'\), as above. If \(\alpha\), \(\iota'\) are any two surfaces of the first class, and \(\alpha'\), \(\iota\) any two of the second, then since \(\sigma_0\), \(\sigma_0'\) are also of the first class and \(\varrho\), \(\varrho'\) of the second, the observation at the beginning of \Go{en-19-s23}{§ 23} shows that the body \(\alpha\iota\) is elementarily related to \(\sigma_0\varrho\), and the body \(\alpha'\iota'\) to \(\varrho'\sigma_0'\). But we have proved that \(\sigma_0\varrho\) and \(\varrho'\sigma_0'\) themselves stand in an elementary relationship, and hence so do \(\alpha\iota\) and \(\alpha'\iota'\). \emph{Q. e. d.}

\emph{Thus two bodies each bounded by a surface of the first class and a surface of the second class always stand in an elementary relationship, whether the two outer boundary surfaces taken by themselves, and hence the two inner ones as well, belong to the same class or to different classes.}

This leads us to expect that, in general, two bodies will be elementarily related if one is bounded by the same number of closed surfaces as the other and if the class numbers of the boundary surfaces of one body are the same as those of the other, regardless, incidentally, of whether the two outer boundary surfaces of the bodies belong to the same class. A closer examination of this proposition, however, is left for another occasion.

\selectlanguage{english}\frenchspacing
\UnitStart{20}{No. 20}{20. On Determining the Volume of a Polyhedron (1865)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~17 (1865). \emph{Gesammelte Werke}~II (1886), pp.~473--512}
\PaperTitle{\NFolio{MB2}{473}On Determining the Volume of a Polyhedron.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft d. Wissenschaften, math.-phys. Klasse, 1865, vol. 17, p. 31--68.]}
\NFolio{MB2}{475}It is already nearly a hundred years since A. L. F. \Sp{Meister} published a paper (\emph{Generalia de genesi figurarum planarum et inde pendentibus earum affectionibus}\Qm{38}\Qt{38}{``General Considerations on the Formation of Plane Figures and the Properties That Follow from It''}) in the \emph{novi commentarii societatis reg. scient. Gotting., Tom. I ad annos}\Qm{39}\Qt{39}{``New Commentaries of the Royal Society of Sciences of Göttingen, vol. I for the years 1769 and 1770''} 1769 \& 1770 on finding the area of a plane polygon in the greatest possible generality, taking into account even polygons whose perimeters intersect themselves once or several times.

So far, polyhedra have been treated with less generality. Only in a few special cases has the volume been found for polyhedra whose surfaces intersect themselves. For if the peculiarities of polyhedra of this kind had been explored to their full extent, one would have arrived at the proposition, probably still unstated, that it is possible to construct polyhedra whose volume cannot be specified at all.

Here, then, after framing as general a definition of a polyhedron as possible, I intend to look for the conditions under which it has a volume and, on the assumption that these conditions are met, to develop formulas for calculating that volume. I will find the volume in two ways. Following the principle of duality, I will take as given in one case the vertices of the polyhedron and in the other the planes of its faces.

\ShortRule
\Head{\HeadMark{20-h1712}{The Law of Edges and the Expression for a Polyhedron}The Law of Edges and the Expression for a Polyhedron.}
\SecKey{20-s1}§ 1. A \Sp{plane polygon} can be defined as a system of bounded straight lines in a plane, joined so that each of the two endpoints \NFolio{MB2}{476}of each line coincides with an endpoint of one and only one of the other lines. The lines themselves are called the \Sp{edges} of the polygon (the usual word is \Sp{sides}, which will be used in a different sense below), and the whole set of edges is called its \Sp{perimeter}.

Similarly, a \Sp{polyhedron} can be defined as a system of plane polygons in space, joined so that every edge of every polygon is an edge of one and only one of the other polygons. The plane regions bounded by the individual polygons are simply called the \Sp{faces} of the polyhedron, and all these faces together are called the \Sp{surface} of the polyhedron.

These definitions of a plane polygon and a polyhedron still need a restriction. Under the first definition, for example, two triangles in a plane could count as a hexagon, since each endpoint of each of the six edges of the two triangles is an endpoint of one of the other five edges. In the same way, a system of three quadrilaterals in a plane could be called a dodecagon, and so on. This goes against the ordinary idea of a hexagon, a dodecagon, and so on. We must therefore restrict our definition of a plane polygon by adding that a point which can move only along its edges and pass from an edge to one of the two adjacent edges only through their common endpoint must still be able to traverse all the edges of the polygon in succession. In the same way, to rule out calling a system of two tetrahedra an octahedron, and so on, we must add to our definition of a polyhedron the condition that a point which can move only on its faces and pass from one face to an adjacent one only across their common edge must still be able to reach every other face from any face of the polyhedron.

The discussion that follows will therefore exclude all polyhedra for which one or several faces are bounded by more than one perimeter, as well as all polyhedra with one or more internal cavities.

\SecKey{20-s2}§ 2. \emph{Each edge of a plane polygon can be assigned a direction such that, for any two edges sharing an endpoint, that point is always the end of one edge and the} \NFolio{MB2}{477}\emph{start of the other}, by giving each edge the direction in which a point tracing the whole perimeter of the polygon traverses it. All these directions together are called the \Sp{sense} of the perimeter, which is given as soon as the direction of just one edge is given.

Alongside the proposition just stated, which is self-evident and holds for every polygon, we can set the following proposition about polyhedra.

\emph{Senses can be assigned to the perimeters of the faces bounding a polyhedron so that for each edge of the polyhedron the two directions it receives from the senses of the two faces sharing it are opposite to each other.}

This proposition, which holds for all the polyhedra that geometers have considered so far and will shortly be given a firmer basis, we will call the law of opposite edges, or simply the \Sp{law of edges}. Let us first illustrate it with the tetrahedron, the simplest example.

If \(A\), \(B\), \(C\), \(D\) denote the four vertices of a tetrahedron and its four faces are expressed by
\[BCD, CAD, DAB, ACB,\]
these expressions also give the senses of the four triangles, so that \(BC\), \(CD\), \(DB\) are the directions of the edges of the first triangle, \(CA\), \(AD\), \(DC\) the directions of the edges of the second, and so on. We see at a glance that the two directions of each edge of the tetrahedron, such as \(CD\) in \(BCD\) and \(DC\) in \(CAD\), are opposite to each other, as the law of edges requires.

\SecKey{20-s3}§ 3. In what follows we will call a plane \Sp{polygon} \Sp{ordinary} if its perimeter does not intersect itself. Similarly, we will call a \Sp{polyhedron} \Sp{ordinary} if each of the plane polygons that form it is ordinary and if the surface formed by the regions they bound does not intersect itself either. Accordingly, for an ordinary plane polygon we can distinguish the \Sp{outer} and the \Sp{inner side} of its \Sp{perimeter} in the plane in which it lies, and likewise for an ordinary polyhedron in three-dimensional space we can distinguish the \Sp{outer} and the \Sp{inner side} of the \Sp{surface} of the polyhedron.

\NFolio{MB2}{478}Imagine walking in the plane of an ordinary plane polygon along its perimeter until you return to your starting point. The inner side of the perimeter will be either always on your right or always on your left. Accordingly, call the sense in which you traversed the perimeter a sense going \Sp{to the right} or \Sp{to the left}, respectively, with respect to the side of the polygonal face you looked down on as you traversed its perimeter. If you view the face from the opposite side, the same sequence of vertices determines the opposite sense of the perimeter.

\SecKey{20-s4}§ 4. With the concepts defined in \Go{en-20-s3}{§ 3} it is now easy to show that the proposition at the end of \Go{en-20-s2}{§ 2} holds for ordinary polyhedra. For the requirement there will be met if we view the individual faces of the polyhedron from the same side, say the outer side of each, and take their perimeters in the same sense, say always to the right.

Indeed, if \(ABCD\) and \(ABEF\) represent the outer sides of two faces of an ordinary polyhedron that meet at the edge \(AB\), then the senses thus expressed for the two faces viewed from outside are unlike, that is, the sense of one face goes to the right and the sense of the other to the left. The senses expressed by \(ABCD\) and \(BAFE\) for the same two faces are therefore alike, that is, they either both go to the right or both go to the left, when the senses assigned to the two faces give their common edge the direction \(AB\) in one case and the opposite direction \(BA\) in the other.

\SecKey{20-s5}§ 5. A polygon is expressed by placing the labels of its vertices side by side in the order in which they follow one another along its perimeter. A polyhedron, accordingly, is expressed by putting together the expressions for all the polygons that join to form it (\Go{en-20-s1}{§ 1}).

Besides the expression already given in \Go{en-20-s2}{§ 2} for the tetrahedron, the following three may serve as examples of expressions for polyhedra. \NFolio{MB2}{479}\[\EqKey{en-eq-1727-1}ABCD, BAE, CBE, DCE, ADE \tag{1}\]
\[\EqKey{en-eq-1727-2}BCD, CAD, ABD, CBE, ACE, BAE \tag{2}\]
\[\EqKey{en-eq-1727-3}ABC, FED, BADE, CBEF, ACFD. \tag{3}\]

In each of them, as in the expression for the tetrahedron, the vertices must follow one another in each face expression according to the law of edges (\Go{en-20-s2}{§ 2}). The polyhedron \Go{en-eq-1727-1}{(1)} is a four-sided pyramid with the quadrilateral \(ABCD\) as its base and vertex \(E\) as its apex. The second \Go{en-eq-1727-2}{(2)} is made up of two tetrahedra \(ABCD\) and \(ABCE\) built on the triangle \(ABC\). The third \Go{en-eq-1727-3}{(3)} can be formed by passing a plane through the points \(D\), \(E\), \(F\) lying on the edges \(OA\), \(OB\), \(OC\) of a tetrahedron \(OABC\), thus cutting off the tetrahedron \(ODEF\) from it.

\SecKey{20-s6}§ 6. If a polyhedron given by its expression can be constructed as an ordinary polyhedron, it can always be constructed as an extraordinary one too. The tetrahedron alone is an exception, since its simple structure does not allow an extraordinary construction.

Thus, of the three polyhedra given in \Go{en-20-s5}{§ 5}, the first is ordinary or extraordinary according as the quadrilateral \(ABCD\) is ordinary or extraordinary, that is, in the latter case, one in which two opposite sides, such as \(AB\) and \(CD\), intersect between their endpoints. The second is extraordinary only if \(D\) and \(E\) lie on the same side of the plane \(ABC\) and the line \(DE\) meets that plane at a point outside the triangle \(ABC\). Finally, in the third polyhedron let \(O\) again denote the common point of the three lines \(AD\), \(BE\), \(CF\). This polyhedron is ordinary only if the three vertices \(D\), \(E\), \(F\) lie either on the edges \(OA\), \(OB\), \(OC\) of the tetrahedron \(OABC\) itself or all three on the extensions of these edges beyond \(A\), \(B\), \(C\).

The law of edges proved in \Go{en-20-s4}{§ 4} for ordinary polyhedra therefore applies also to all extraordinary polyhedra whose expressions allow them to be constructed as ordinary ones too. A polyhedron whose expression cannot be written in accordance with the law of edges can therefore never be ordinary. We will now show that extraordinary polyhedra of this latter kind do exist, although for the moment we will do so only for triangular polyhedra.

\SecKey{20-s7}\NFolio{MB2}{480}§ 7. From the letters denoting the vertices of a triangular polyhedron, form a sequence in which every three consecutive letters express a triangle of the polyhedron and every two consecutive triangles are entirely distinct. Thus, if \(F\), \(G\), \(H\) are three consecutive letters of the sequence and \(FGH\) is therefore a triangle of the polyhedron, \(H\) is followed by the third vertex of the triangle that shares the edge \(GH\) with \(FGH\), and \(F\) is preceded by the third vertex of the triangle that borders \(FGH\) along the edge \(FG\).

The sequence can therefore be continued without end in both directions, and it will at the same time repeat periodically. For three elements can be arranged in six ways, so if the total number of triangles bounding the triangular polyhedron is \(n\), at least two of any \(6n+1\) consecutive ternions \(\ldots\), \(FGH\), \(GHI\), \(\ldots\) of the sequence will be identical. Now, counting from a given ternion as the first, if the \(p\)th and the later \(q\)th are identical, then plainly the \((p+i)\)th and \((q+i)\)th are identical too, where \(i\) can be any positive or negative integer. If there is no further ternion identical to them between the \(p\)th and the \(q\)th, the period of the sequence therefore consists of \(q-p\) terms.

Now suppose a triangular polyhedron given by its expression satisfies the law of edges. In the sequence formed from its vertices as described, each ternion expresses a triangle and the order of its letters also determines its sense. We will then meet with no contradiction if we take the senses of any two consecutive triangles, such as \(FGH\) and \(GHI\), to be opposite to one another. For the senses expressed by \(FGH\) and \(IHG\) are then alike, and the directions \(GH\) and \(HG\) that these senses give the common edge of the two triangles are opposite to one another, as the law requires.

For example, the four triangles of the tetrahedron in \Go{en-20-s2}{§ 2} give a sequence with a four-term period, namely
\[\ldots BCDABCDABC\ldots.\]

If we take \(BCD\) as the first ternion or first triangle, \(CDA\) is the second, \(DAB\) the third, \(ABC\) the fourth, and the fifth is again \(BCD\), and so on. If we let the \NFolio{MB2}{481}senses of these triangles be alternately positive and negative, taking, say, the sense of the first triangle, and thus of every triangle in an odd position, as positive, and the sense of every triangle in an even position as negative, then the senses of \(BCD\), \(ADC\), \(DAB\), \(CBA\) are all positive. These last four senses, however, are just the ones we already gave in \Go{en-20-s2}{§ 2} as satisfying the law of edges.

Next let us try to form a sequence from the six triangles of the hexahedron \Go{en-eq-1727-2}{(2)} in \Go{en-20-s5}{§ 5}, beginning with triangle \(BCD\). Then \(CDA\) will be the second triangle, \(DAB\) the third, and so on. We get a sequence with an eighteen-term period
\[\ldots BCDABECADBCEABDCAEBCD\ldots,\]
since the first recurrence of the initial triangle with its vertices in the same order is at the nineteenth triangle. In fact, each of the six triangles occurs three times in this period, with its vertices in a different order each time, but always under the rule that any two triangles of the period whose position numbers differ by an even (odd) number have the same (opposite) senses. Thus, for example, if we take \(BCD\) as the first triangle of the sequence and its sense as positive, the sense of the ninth triangle \(DBC\) is also positive, while that of the fourteenth \(BDC\) is negative.

As it happens, it is far from always possible to form a sequence from the vertices of a triangular polyhedron that includes all of its triangles, as we have just done for the tetrahedron and hexahedron. It is already impossible for an octahedron whose expression agrees with that of a regular one. For if \(ABC\) is one of its eight triangles and \(D\), \(E\), \(F\) are the vertices opposite \(A\), \(B\), \(C\), then
\[ABC, BDC, DEC, EAC, BAF, DBF, EDF, AEF\]
are the eight triangles themselves, and the sequence they yield is
\[\ldots ABCDEFABC\ldots,\]
which has a period of only six terms, since the two opposite triangles \(EAC\) and \(DBF\) are left out.

We will call the connected surface formed by the triangles of a period in succession a \Sp{zone} of the triangular polyhedron. The simplest zone has four terms and already encloses a triangular polyhedron by itself, a tetrahedron. Thus, for a triangular polyhedron with more than four vertices, every zone has more than four terms.

\SecKey{20-s8}\NFolio{MB2}{482}§ 8. From what we have just seen, it is now easy to give polyhedra with the structure contemplated at the end of \Go{en-20-s6}{§ 6}, \emph{that is, polyhedra that conflict with the law of edges.} For if the law holds for a triangular polyhedron, the triangles of a zone derived from its expression must be taken alternately as positive and negative to give them the same sense (by \Go{en-20-s7}{§ 7}). The difference between the position numbers of two successive occurrences of the same ternion, that is, the number of terms in the period of the sequence, must therefore be even. Thus the law of edges will no longer be satisfied if the period has an odd number of terms.

The smallest odd number of terms still possible is \Sp{five}. Of the five vertices that then make up the period, no two can be identical, for otherwise the ternions of the sequence could not all represent triangles. The simplest sequence that conflicts with the law of edges is therefore
\[\ldots ABCDEABC\ldots.\]

Indeed, working back from this gives the periodically repeating sequence of triangles
\[\ldots, ABC, BCD, CDE, DEA, EAB, \ldots, \tag{R}\]
whose senses must be taken alternately as positive and negative. The first \(ABC\) and the \(ABC\) immediately following \(EAB\), the sixth triangle, will therefore have opposite senses. The same holds in general for any two successive occurrences of an identical triangle in the sequence continued in both directions.

The still free edges of the five distinct triangles in (R), that is, those that no two of these triangles share, are \(AC\), \(BD\), \(CE\), \(DA\), \(EB\). To get a triangular polyhedron that has the zone represented by (R), add five more triangles that have a common vertex \(F\) and those five edges as the edges opposite \(F\), that is, the triangles
\[\ldots, FAC, FBD, FCE, FDA, FEB. \tag{S}\]

For, as the definition of a polyhedron (\Go{en-20-s1}{§ 1}) requires, every edge of each of the ten triangles (R) and (S) is shared by two and no more of them, and by moving continuously along the faces of the polyhedron one can reach any face from any other.

\emph{Among the triangular polyhedra that conflict with the law of edges and so cannot be constructed without their} \NFolio{MB2}{483}\emph{faces intersecting one another, the one expressed by the triangles} (R) \emph{and} (S) \emph{must therefore count as the simplest.} It has six vertices, ten faces, and fifteen edges (so it is no Eulerian polyhedron). It is also distinguished by a kind of symmetry. Five triangles meet at each of the five other vertices, just as at \(F\), and in each case the five remaining triangles form a zone. For instance, the five triangles
\[ABC, ACF, AFD, ADE, AEB\]
lie around \(A\), and the remaining five can be assembled into the zone
\[BDC, DCE, CEF, EFB, FBD.\]

\SecKey{20-s9}§ 9. A very telling way to describe the peculiar structure of a polyhedron that conflicts with the law of edges is to observe that you can walk on its surface, without ever breaking through the face you are walking on, and reach the opposite side of the face you started from.

To illustrate this with just the preceding decahedron, suppose you walk through the triangles of zone (R) in order. The senses expressed by the expressions for the triangles appear to you alternately positive and negative. So if \(ABC\) is the first triangle, the sense of the sixth, which is again \(ABC\), appears negative. This is possible only if the sides of \(ABC\) you are on at the beginning and the end of your walk are opposite sides.

Plainly the same property as in zone (R) belongs to any other zone formed by an odd number of triangles, and to any polyhedron with such a zone, which for that very reason fails to satisfy the law of edges. In a zone with an even number of triangles, you can get from one side of one of its faces to the other only by breaking through its faces or jumping across its boundary curves.

In what follows, zones of the first kind may be called \Sp{one-sided} zones, since even though two sides can be distinguished at any individual point of such a zone, the zone considered as a continuous whole has only one side. We will call zones of the latter kind \Sp{two-sided}.

\SecKey{20-s10}\NFolio{MB2}{484}§ 10. There is another notable difference between the two kinds of zone surfaces. A zone with an odd number \((2n+1)\) of triangles, or the same number of vertices, is a one-sided zone and has a single polygon as its boundary, namely a \((2n+1)\)-gon. A zone with an even number \((2n)\) of vertices is two-sided and is bounded by two separate polygons, namely two \(n\)-gons.

Indeed, if \(F\), \(G\), \(H\), \(I\) are four consecutive vertices in the period of a zone, so that \(FGH\) and \(GHI\) are two consecutive triangles, these meet at the edge \(GH\). Along the edges \(FG\) and \(HI\) they border the immediately preceding and following triangles of the zone, while the edges \(FH\) and \(GI\) belong to the perimeter of the zone. So any two vertices with one vertex between them in the periodic sequence are the two endpoints of an edge of the perimeter. That includes the last and second points of the period, as well as the next-to-last and first points.

The perimeter of zone (R) in \Go{en-20-s8}{§ 8}, which comes from the five-term period \(ABCDE\), is therefore the pentagon \(ACEBD\). The zone that comes from the six-term period \(ABCDEF\) has the two triangles \(ACE\) and \(BDF\) as its perimeters (cf. \Go{en-20-s7}{§ 7}). The seven-term period \(ABCDEFG\) gives a zone bounded by the heptagon \(ACEGBDF\), the eight-term period \(ABCDEFGH\) gives a zone that has the two quadrilaterals \(ACEG\) and \(BDFH\) as its boundaries, and so on in alternation.

\SecKey{20-s11}§ 11. A rectangular strip of paper gives us a vivid picture of the different shapes of the two kinds of zone surfaces. Let \(A\), \(B\), \(B'\), \(A'\) (cf. \Go{en-fig-MB2_484.1}{Fig. 1}) be its four vertices in order. If we then bend it so that the edge \(A'B'\) remains parallel to itself until it finally coincides with \(AB\), the strip takes the shape of a cylindrical surface and is thus a two-sided zone with the now circular edges \(AA'\) and \(BB'\) of the original rectangle as its two boundary curves. We can also make \(A'\) coincide with \(B\) and \(B'\) with \(A\), provided the pair of parallel edges \(AA'\) and \(BB'\) is long enough compared with the other pair \(AB\) and \(A'B'\). To do so, first hold one end \(AB\) of the strip fixed and turn the other end \(A'B'\) halfway around the longitudinal axis of the \NFolio{MB2}{485}strip, so that \(A'B'\) has the same direction as \(BA\). The surface formed by this last joining has only one boundary curve, made up of the now bent lines \(AA'\) and \(BB'\), which meet where \(A\) and \(B'\) coincide and where \(B\) and \(A'\) coincide. This surface also has only one side. For, to picture this in yet another way, if we start painting it from an arbitrary spot and keep going without taking the brush across the boundary curve to the other side, in the end the two opposite sides of the surface at every spot will be painted all the same.

\Figs{\OneFig{MB2_484.1}{1}}
\SecKey{20-s12}§ 12. Just as we can distinguish one-sided from two-sided zones, we can distinguish polyhedra with a one-sided surface from those with a two-sided surface, according as, by walking continuously on the surface, we can reach either side of every individual face, or always come back to the same side of the face we started from.

If all the zones of a triangular polyhedron are two-sided, as all the zones of an ordinary triangular polyhedron are, for example, then the polyhedron itself is two-sided, and conversely. If all the zones are one-sided, as in the decahedron in \Go{en-20-s8}{§ 8}, the triangular polyhedron is one-sided too. The converse does not hold, since for a triangular polyhedron to be one-sided it is enough that some of its zones are one-sided.

\ShortRule
\Head{\HeadMark{20-h1758}{Determining the Area of a Plane Polygon}Determining the Area of a Plane Polygon.}
\SecKey{20-s13}§ 13. This section is meant only as an introduction to the next, which will deal with finding the volume of a polyhedron. I can make the introduction all the shorter because most of the material for it is already collected in my ``Barycentrischen Calcul''\Fn{Baryc. Calcul \GoV{I}{en-1.1-s17}{§§ 17}, \GoV{I}{en-1.1-s18}{18}; \GoV{I}{en-1.2-s165}{§ 165}, note.}.

The perimeter of an \Sp{ordinary} plane polygon cuts off a finite region in the infinite plane in which the polygon lies. This region is called the \Sp{area of the polygon} and is taken as a \Sp{positive} or \Sp{negative} quantity, \NFolio{MB2}{486}according as the sequence of vertices in the expression for the polygon gives it a positive or a negative sense (\Go{en-20-s3}{§ 3}).

Accordingly, for one and the same triangular area we have
\[ABC=BCA=CAB=-CBA=-ACB=-BAC.\]

Further, let \(A\), \(B\), \(C\), \(D\) be four points of a plane. If the first three lie in any order on a straight line, so that the algebraic sum of the three segments \(BC\), \(CA\), \(AB\) is zero, then on prefixing the fourth point \(D\), which lies off that line, we likewise have for the sum of the three triangular areas
\[DBC+DCA+DAB=0.\]

We can easily go on to conclude from this (Baryc. Calcul \GoV{I}{en-1.1-s18}{§ 18}, \emph{c}) that for four points \(A\), \(B\), \(C\), \(D\) in any positions at all in a plane,
\[\EqKey{en-eq-1763-m}DBC+DCA+DAB=ABC, \tag{m}\]
which can also be written a little more symmetrically as
\[\EqKey{en-eq-1763-n}ABC-BCD+CDA-DAB=0. \tag{n}\]

\SecKey{20-s14}§ 14. \emph{If \(ABC..MN\) is a plane polygon and \(O\) is an arbitrary point in its plane, the sum of the triangular areas}
\[\Sigma=OAB+OBC+\ldots+OMN+ONA\]
\emph{---that is, the area swept out by a radius vector \(OX\) whose one endpoint \(O\) is fixed somewhere in the plane of the polygon while the other \(X\) goes once around its perimeter---is independent of the position of \(O\).}

For if \(O'\) denotes any other point of the plane, then by \Go{en-20-s13}{§ 13}
\[O'AB=OAB+OBO'+OO'A\]
or equivalently
\[O'AB=OAB+OO'A-OO'B\]
and likewise
\[\begin{array}{l} O'BC=OBC+OO'B-OO'C, \\ \hdotsfor{1} \\ \hdotsfor{1} \\ O'MN=OMN+OO'M-OO'N, \\ O'NA=ONA+OO'N-OO'A \end{array}.\]
\NFolio{MB2}{487}Adding all these equations gives
\[\begin{aligned} &O'AB+O'BC+\ldots+O'MN+O'NA \\ ={}&OAB+OBC+\ldots+OMN+ONA, \end{aligned}\]
which proves our proposition.

\SecKey{20-s15}§ 15. \emph{For an ordinary plane polygon \(ABC\ldots MN\), the area expressed by the sum}
\[\Sigma=OAB+OBC+\ldots+OMN+ONA\]
(\Go{en-20-s14}{§ 14}) \emph{is equal to the area of the polygon.}

\Sp{Proof}. Let \(\omega\) be any element of the plane of the polygon that is infinitely small in all its dimensions. Choose the point \(O\) in this plane, as is always possible, so that if the line \(O\omega\) intersects the perimeter of the polygon, these intersections and \(\omega\) itself all lie on the same side of \(O\). Apart from the case, which we need not consider further here, in which a vertex of the polygon falls in \(\omega\), the number of these intersections is always even. Denote them, in the order in which they follow one another from \(O\), by \(F_1\), \(G_1\), \(F_2\), \(G_2\), \(\ldots\), \(F_n\), \(G_n\), and denote the edges of the polygon met at these points by \(f_1\), \(g_1\), \(f_2\), \(g_2\), \(\ldots\), \(f_n\), \(g_n\). The segments \(OF_1\), \(G_1F_2\), \(G_2F_3\), \(\ldots\) of the line \(O\omega\) thus lie outside the polygon (cf. \Go{en-fig-MB2_487.2}{Fig. 2}), and the segments \(F_1G_1\), \(F_2G_2\), \(\ldots\) lie inside it. The edges \(f_1\), \(f_2\), \(\ldots\) turn their outer sides toward \(O\) and the edges \(g_1\), \(g_2\), \(\ldots\) their inner sides. Thus, if we take the triangular area \(Of_1\) as negative, the triangular areas \(Of_1\), \(Og_1\), \(Of_2\), \(Og_2\), and so on are alternately negative and positive.

Now the element \(\omega\) of the plane belongs to the polygonal area \(ABC\ldots MN\) if it lies in any of the segments \(F_1G_1\), \(F_2G_2\), \(F_3G_3\), \(\ldots\), and lies outside that area if it falls in any of the segments \(OF_1\), \(G_1F_2\), \(G_2F_3\), \(\ldots\). If it lies in \(OF_1\), it is part of all \(2n\) triangles \(Of_1\), \(Og_1\), \(\ldots\), \(Og_n\). Since these \(2n\) triangles are alternately negative and positive, the area of this \(\omega\) as part of the area expressed by \(\Sigma\) is zero. In the second case, if \(\omega\) lies in \(F_1G_1\), it is part of each of the \(n\) positive triangles \(Og_1\), \(Og_2\), \(\ldots\), \(Og_n\) and the \(n-1\) negative triangles \(Of_2\), \(\ldots\), \(Of_n\), and of no \NFolio{MB2}{488}other triangle belonging to \(\Sigma\), so its area as part of \(\Sigma\) counts once positively. In the same way, its area is zero if it falls in \(G_1F_2\) and thus in each of the alternately negative and positive triangles \(Of_2\), \(Og_2\), \(\ldots\), \(Og_n\). Between \(F_2\) and \(G_2\) its area again counts once positively, and so on.

\Figs{\OneFig{MB2_487.2}{2}}
In general, then, an element of the plane of the polygon contributes once positively to the sum \(\Sigma\) or does not enter the sum at all, according as it lies in the polygonal area \(ABC\ldots MN\) itself or outside it. The sum \(\Sigma\) must therefore express the positive area of the polygon itself. Since \(\Sigma\) is independent of \(O\) (\Go{en-20-s14}{§ 14}), this still holds if \(O\) occupies any other position in the plane than the one just assigned to it.

\SecKey{20-s16}§ 16. Thus, for a plane polygon, the sum of the triangular areas with an arbitrary point \(O\) of the plane as their common apex and the sides of the polygon in order as their opposite sides is independent of \(O\) and, if the polygon is ordinary, expresses its area. So let us adopt this sum as the definition of its area even when the polygon is \Sp{extraordinary} and its area can no longer be grasped directly. The following definition says the same thing (\Go{en-20-s14}{§ 14}).

\emph{The area of a plane polygon is to mean, in general, the area \(\Sigma\) swept out by the radius vector \(OX\) drawn from an arbitrary fixed point \(O\) of its plane to a point \(X\) tracing the perimeter of the polygon, with the proviso that any two parts of the area are taken with opposite signs if the radius turns about \(O\) in opposite senses as it generates them.}

\SecKey{20-s17}§ 17. If a polygon \(\Pi\) is extraordinary, its perimeter, intersecting itself once or several times, divides the plane in which it lies into two or more ordinary polygonal regions \(\varphi_1\), \(\varphi_2\), \(\varphi_3\), \(\ldots\) and the infinitely large remainder of the plane, which we will call \(\varphi_0\). We will now go on to ask whether and how the area \(\Sigma\) of \(\Pi\) can be expressed in terms of \(\varphi_1\), \(\varphi_2\), \(\varphi_3\), \(\ldots\).

To this end, imagine the plane of the polygon divided into elements, each of which is infinitely small in all its dimensions, as in \Go{en-20-s15}{§ 15}. Suppose the radius bounded by \(O\) and \(X\) and turning about \(O\) sweeps over such an element \(\omega\) in \(p'\) turns to the \NFolio{MB2}{489}left and in \(p''\) turns to the right. Call the integer \(p''-p'\), which may be positive, negative, or zero, the \Sp{coefficient} of \(\omega\). Clearly the sum \(\Sigma\) is equal to the sum of all the elements of the plane of the polygon once each has been multiplied by its coefficient.

Now let \(\omega\) and \(\omega'\) be two elements situated so that no edge of the polygon cuts the straight line drawn from \(\omega\) to \(\omega'\), and choose the arbitrary point \(O\) somewhere on the extension of the line \(\omega\omega'\), say beyond \(\omega\). It is easy to see that whenever the radius \(OX\) sweeps over one of the two elements \(\omega\) and \(\omega'\), it will also sweep over the other at the same time and in the same sense as the first. Thus \(\omega\) and \(\omega'\) have equal coefficients, and the coefficients of the elements \(\omega''\), \(\omega'''\), \(\ldots\) will also be equal to these if none of the straight lines from \(\omega'\) to \(\omega''\), from \(\omega''\) to \(\omega'''\), and so on crosses an edge.

It follows at once that all elements of any one of the ordinary polygons labeled \(\varphi_1\), \(\varphi_2\), \(\varphi_3\), \(\ldots\) above, which lie side by side with none inside another, have equal coefficients. So if \(c_1\), \(c_2\), \(c_3\), \(\ldots\) are the coefficients of the elements inside \(\varphi_1\), \(\varphi_2\), \(\varphi_3\), \(\ldots\), respectively, the area is given by
\[\Sigma=c_1\varphi_1+c_2\varphi_2+c_3\varphi_3+\ldots.\]
All that remains, then, is to find the values of the coefficients \(c_1\), \(c_2\), \(\ldots\) of \(\varphi_1\), \(\varphi_2\), \(\ldots\) in order to give the area \(\Sigma\) of the extraordinary polygon \(\Pi\).

Accordingly, take an area generated by turning the radius \(OX\) about \(O\) to the right as positive. Let \(FG\) be an edge of one of the polygons \(\varphi_1\), \(\varphi_2\), \(\ldots\), so that \(FG\) is also a piece of an edge of \(\Pi\) containing no point where the perimeter of \(\Pi\) intersects itself. Let the point \(X\) that traces this perimeter traverse that piece in the direction from \(F\) to \(G\). The area \(OFG\) generated by \(OX\) will then be positive or negative according as \(O\) lies to the right or left of that direction.

Now suppose that of the regions \(\varphi_0\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) filling the whole plane, \(\varphi_1\) and \(\varphi_2\) are the two adjoining \(FG\) as their common edge, on the right and left, respectively, and that their coefficients \(c_1\) and \(c_2\) in the formula for \(\Sigma\) would have been equal without \(X\) traveling from \(F\) to \(G\). Then, whether \(O\) is taken to the right or the left of \(FG\), \NFolio{MB2}{490}every element of \(\varphi_1\) is swept over one more time in the positive sense than every element of \(\varphi_2\). Thus in either case
\[c_1=c_2+1.\]

To make this proposition easier to use, imagine that the point \(X\) tracing the perimeter of \(\Pi\) is accompanied along its path by a point \(X'\) that always stays as close as possible on its left. Regard the second perimeter, traced by \(X'\), as the shadow of the first perimeter, traced by \(X\), and call the side of the first on which the second lies the shaded side of the first, and the other its lit side. We can then put the preceding result this way. \emph{Given any two of the regions \(\varphi_0\), \(\varphi_1\), \(\varphi_2\), \(\ldots\) with a piece of the perimeter of \(\Pi\) as a common boundary, add a positive unit to the coefficient of the region on the shaded side of this boundary to get the coefficient of the region on the lit side.}

By using this rule and taking into account that the coefficient of the region \(\varphi_0\) lying entirely outside \(\Pi\) is naturally zero, we can start from \(\varphi_0\) and easily find the coefficients of the remaining regions \(\varphi_1\), \(\varphi_2\), \(\ldots\) one by one, and so find the area of the polygon \(\Pi\).

For illustration, drawings of three extraordinary polygons have been added, with the shaded side of each perimeter marked by a dotted line.

The first drawing (\Go{en-fig-MB2_490.3}{Fig. 3}) is a quadrilateral \(ABCD\) in which two opposite sides \(DA\) and \(BC\) intersect. This gives two triangles, with the lit side of the perimeter facing the inside of one triangle and the shaded side facing the inside of the other. Taking the coefficient of the rest of the plane as zero, the coefficients of the two triangular regions are \(+1\) and \(-1\), and the area of the quadrilateral is therefore equal to the difference between the two triangular areas. This result also follows very simply from the general formula
\[OAB+OBC+OCD+ODA\]
for the area of the quadrilateral \(ABCD\). For if we let the arbitrary \NFolio{MB2}{491}point \(O\) coincide with the intersection of the lines \(BC\) and \(DA\), then
\[OBC=ODA=0\]
and the formula reduces to
\[OAB+OCD=OAB-ODC.\]
But if the intersection \(O\) falls on the two sides \(BC\) and \(DA\) themselves, not on their extensions, the triangles \(OAB\) and \(ODC\) have the same sense. Hence, etc.

\Figs{\OneFig{MB2_490.3}{3}}
The second drawing (\Go{en-fig-MB2_491.4}{Fig. 4}), a star-shaped pentagon, consists of an ordinary pentagon and five triangles on its sides. From the accompanying shadow perimeter of the star-shaped pentagon, we see that in crossing from the space still left empty into any of the triangles, or from any triangle across the edge by which it borders the ordinary pentagon, we go from the shaded side to the lit side. Thus the area of the star-shaped pentagon equals the sum of the five triangles plus twice the ordinary pentagon.

\Figs{\OneFig{MB2_491.4}{4}}
\Figs{\OneFig{MB2_491.5}{5}}
The third drawing (\Go{en-fig-MB2_491.5}{Fig. 5}) shows a heptagon whose sides intersect at four points, giving a triangle \(\varphi_3\), two ordinary quadrilaterals \(\varphi_4\) and \(\varphi_4'\), an ordinary pentagon \(\varphi_5\), and an ordinary hexagon \(\varphi_6\), whose coefficients are \(+2\), \(+1\), \(0\), \(-1\), \(+1\), respectively. Its area is therefore
\[=2\varphi_3+\varphi_4-\varphi_5+\varphi_6.\]

\ShortRule
\Head{\HeadMark{20-h1789}{Determining the Volume of a Polyhedron}Determining the Volume of a Polyhedron.}
\SecKey{20-s18}§ 18. Let us now return to polyhedra and try to express the volume of a polyhedron \NFolio{MB2}{492}as a sum of pyramids, just as above we expressed the area of a plane polygon as a sum of triangles. To that end I begin with the following propositions on tetrahedra, analogous to the ones on triangles in \Go{en-20-s13}{§ 13} and, like those, taken from my Baryc. Calcul.

1) Express the volume of a tetrahedron, in the usual way, by placing side by side the letters denoting its four vertices, and decide which of the two movements, to the right or to the left, is to be positive, say the first. Then take the volume so expressed, for example \(ABCD\), as positive or negative according as the direction from the third vertex \(C\) to the fourth \(D\) appears to go to the right or to the left when you place your head at the first vertex \(A\) of the expression and your feet at the second \(B\), and turn your face toward the other two \(C\) and \(D\). Or, as we can also say, the sign depends on whether an eye looking down on the plane \(BCD\) from \(A\) sees the sense expressed by \(BCD\) as going to the right or to the left.

2) By direct inspection it follows that interchanging any two letters in such an expression for a tetrahedron changes its sign. Thus, for example, if \(ABCD\) is positive, interchanging \(B\) and \(C\) makes \(ACBD\) negative, and interchanging \(A\) and \(D\) in that expression gives \(DCBA\), which is positive again. In this way, from the sign of one of the 24 permutations that can be formed from \(A\), \(B\), \(C\), \(D\), we can determine the signs of the other 23, and we will find that there are always 12 positive permutations and 12 negative ones (cf. Baryc. Calcul \GoV{I}{en-1.1-s20}{§ 20}).

3) If three points \(C\), \(D\), \(E\) lie on a straight line, so that
\[CD+DE+EC=0\]
then on prefixing \(AB\), if the line \(AB\) and the preceding line do not lie in the same plane, we likewise have for the sum of the three tetrahedra
\[ABCD+ABDE+ABEC=0.\]

4) If four points \(B\), \(C\), \(D\), \(E\) lie in any positions in a plane, we have by \Go{en-20-s13}{§ 13}
\[BCD-CDE+DEB-EBC=0\]
and in the same way, on prefixing a point \(A\) outside that plane, we have for the sum of the four tetrahedra
\[ABCD-ACDE+ADEB-AEBC=0.\]

5) If no four of the five points \(A\), \(B\), \(C\), \(D\), \(E\) lie in a plane, we have for the sum of the five tetrahedra \NFolio{MB2}{493}\[ABCD+BCDE+CDEA+DEAB+EABC=0\]
which we can also write as
\[EBCD-ECDA+EDAB-EABC=ABCD\]
or (Baryc. Calcul \GoV{I}{en-1.1-s20}{§ 20})
\[DEBC+DECA+DEAB=DABC-EABC.\]

\SecKey{20-s19}§ 19. In what follows, a polyhedron expressed by more than four letters, such as \(PABCD\), is always to mean a pyramid whose apex is given by the first letter \(P\) of the expression and whose base is the plane polygon expressed by the following letters \(A\), \(B\), \(C\), \(D\). In the same way, \(PABC\) can already be viewed as a three-sided pyramid with apex \(P\) and base \(ABC\).

If the base has more than three edges, it is either an ordinary or an extraordinary polygon, and the pyramid itself is either an ordinary or an extraordinary polyhedron. In either case we have for the base
\[ABCD\ldots=OAB+OBC+OCD+\ldots\]
wherever the point \(O\) lies in the base. Hence also, on including an arbitrary factor \(p\),
\[p\cdot ABCD\ldots=p\cdot OAB+p\cdot OBC+p\cdot OCD+\ldots.\]
Now if we set this factor \(p\) equal to one third of the height of \(P\) above the plane \(OABC\ldots\), we have
\[p\cdot OAB=POAB, \quad p\cdot OBC=POBC, \quad \text{etc.}\]
as well as
\[p\cdot ABCD\ldots=PABCD\ldots\]
provided the polygon \(ABCD\ldots\) is ordinary. Thus in this case
\[PABCD\ldots=POAB+POBC+POCD+\ldots.\]

In much the same way as in \Go{en-20-s16}{§ 16}, let us therefore adopt the right side of the last equation, which is independent of \(O\), as the \Sp{definition of the volume of the pyramid} \(PABCD\ldots\) even when the polygon \(ABCD\ldots\) is extraordinary. This volume is then always equal to that of the space swept out by the area of a triangle \(POX\) whose vertices \(P\) and \(O\) are fixed, \(P\) as the apex of the pyramid and \(O\) as an arbitrary fixed point in the plane of its base, while the third vertex \(X\) traces the perimeter of the base.

\SecKey{20-s20}\NFolio{MB2}{494}§ 20. If two pyramids have a common base \(ABC\ldots\) but different apices \(P\) and \(P'\), and \(O\) is an arbitrary point in the plane \(ABC\), we have by \Go{en-20-s19}{§ 19}
\[PABC\ldots=POAB+POBC+\ldots \tag{p}\]
\[P'ABC\ldots=P'OAB+P'OBC+\ldots. \tag{$p'$}\]

Now let \(O\) be the intersection of the line \(PP'\) with the plane \(ABC\), so that \(P\), \(P'\), and \(O\) lie on a straight line. We then have (\Go{en-20-s18}{§ 18}, 3)
\[ABPO+ABOP'+ABP'P=0\]
or equivalently
\[POAB-P'OAB=PP'AB\]
and likewise
\[POBC-P'OBC=PP'BC\]
and so on.

Subtracting equation \((p')\) from \((p)\) therefore gives
\[PABC\ldots-P'ABC\ldots=PP'AB+PP'BC+\ldots,\]
that is, \emph{the difference of two pyramids built on the same base, with apices \(P\) and \(P'\), is equal to the volume of the space swept out by triangle \(PP'X\) when its vertex \(X\) goes around the perimeter of the base.}

In the special case when \(PP'\) is parallel to the base, we have
\[PABC\ldots=P'ABC\ldots\]
and the space swept out by \(PP'X\) therefore has zero volume.

\SecKey{20-s21}§ 21. \emph{If a polyhedron satisfies the law of opposite edges} (\Go{en-20-s2}{§ 2}), \emph{then, as in the proposition in} \Go{en-20-s14}{§ 14} \emph{about a plane polygon, the sum of the pyramids that have a common apex \(P\) and whose bases are the faces of the polyhedron written according to that law is independent of the position of \(P\).}

\Sp{Proof}. Denote the sum of pyramids in question by \((P)\), use \(a\), \(b\), \(c\), \(\ldots\) for short to denote the expressions for the faces of the polyhedron written according to the law of edges, and hence denote the pyramids themselves with those faces as their bases by \(Pa\), \(Pb\), \(Pc\), \(\ldots\). We therefore have
\[(P)=Pa+Pb+Pc+\ldots\]
and likewise, if we choose any other point \(P'\) as the common apex of the pyramids on \(a\), \(b\), \(c\), \(\ldots\),
\[(P')=P'a+P'b+P'c+\ldots\]
\NFolio{MB2}{495}hence
\[(P)-(P')=Pa-P'a+Pb-P'b+Pc-P'c+\ldots.\]

Here, by \Go{en-20-s20}{§ 20}, each of the differences \(Pa-P'a\), \(Pb-P'b\), \(Pc-P'c\), and so on is equal to a sum of tetrahedra whose common edge is \(PP'\) and whose opposite edges are the edges of \(a\), \(b\), \(c\), \(\ldots\), respectively. If \(KL\) is an edge of the polygon \(a\), and hence an edge of the polyhedron, and \(b\) is the polygon that abuts \(a\) along that edge, then \(b\) has that same edge in the direction \(LK\), since the polygons \(a\), \(b\), \(\ldots\) are to be written according to the law of edges. Thus \(PP'KL\) is a term in the expansion of \(Pa-P'a\), and \(PP'LK\) is a term in the expansion of \(Pb-P'b\). Now
\[PP'KL+PP'LK=0\]
and in the same way all the other tetrahedra in the expansion of the right side of the last equation must also cancel in pairs, namely the pairs of terms that come from the same edge of the polyhedron. We therefore have
\[(P)-(P')=0\]
hence, etc.

\SecKey{20-s22}§ 22. \emph{For an ordinary polyhedron, the sum}
\[Pa+Pb+Pc+\ldots\]
\emph{of the pyramids that have an arbitrary point \(P\) as their common apex and have as their bases the faces \(a\), \(b\), \(c\), \(\ldots\) of the polyhedron, expressed according to the law of edges, as is always possible here} (\Go{en-20-s4}{§ 4}), \emph{is equal to the volume of the polyhedron.}

For example, by prefixing the letter \(P\) to the faces of the tetrahedron \(ABCD\) in \Go{en-20-s2}{§ 2} as written according to the law of edges, we get
\[PBCD+PCAD+PDAB+PACB=ABCD\]
an equation that amounts to the same thing as the next-to-last equation in \Go{en-20-s18}{§ 18}. The equation also follows from the fact that, by \Go{en-20-s21}{§ 21}, its left side is independent of \(P\). If we let \(P\) coincide with any one of the four vertices of the tetrahedron, say \(A\), the first term on the left becomes \(ABCD\) and every other term becomes zero. Likewise, when \(P\) coincides with \(B\) the left side reduces to the tetrahedron \(BCAD\), which is also equal to \(ABCD\) (\Go{en-20-s18}{§ 18}, 2).

It remains to show that the proposition holds in general. This can be done in much the same way as the analogous proposition about the area of an ordinary polygon was proved above \NFolio{MB2}{496}(\Go{en-20-s15}{§ 15}).

Indeed, if the expressions for the faces of an ordinary polyhedron are written according to the law of edges, the succession of vertices in each expression, when the face it expresses is viewed from its outer side, always appears to go in the same sense (\Go{en-20-s4}{§ 4}), say to the left. If we therefore take a pyramid as negative whenever the sense of its base in its expression goes to the left as viewed from the apex, then among the pyramids \(Pa\), \(Pb\), \(\ldots\) those for which the point \(P\) lies on the outer (inner) side of the respective face \(a\), or \(b\), and so on, are negative (positive).

Now draw through an element of space \(\omega\) that is infinitely small in all its dimensions a line \(l\) that cuts the surface of the polyhedron while missing all of its edges and vertices. Choose a point \(P\) on \(l\) so that all those intersections, which will always be even in number, fall on the same side of \(P\). Denote the intersections in the order in which they follow one another from \(P\) by \(F_1\), \(G_1\), \(F_2\), \(G_2\), \(\ldots\), \(F_n\), \(G_n\), and label the faces that \(l\) cuts at these points \(f_1\), \(g_1\), \(f_2\), \(g_2\), \(\ldots\), \(f_n\), \(g_n\). These faces will turn their outer and inner sides toward \(P\) in alternation, so the pyramids \(Pf_1\), \(Pg_1\), \(Pf_2\), \(\ldots\) belonging to the sum \(Pa+Pb+\ldots\) will be alternately negative and positive. By reasoning like that in \Go{en-20-s15}{§ 15} the element \(\omega\) will thus be part of the polyhedron if it falls in one of the segments \(F_1G_1\), \(F_2G_2\), etc., and outside it if it falls in one of the segments \(PF_1\), \(G_1F_2\), \(G_2F_3\), etc. From this we can go on to conclude, just as we did there, that the sum \(Pa+Pb+\ldots\) expresses the volume of the polyhedron for the position chosen for \(P\), and thus also, by the preceding section, for any other position.

\SecKey{20-s23}§ 23. Following the general definitions of the area of a plane polygon and the volume of a pyramid given in \Go{en-20-s16}{§ 16} and \Go{en-20-s19}{§ 19}, let us now also \emph{define the volume of a polyhedron that satisfies the law of edges, in general, as the sum of the pyramids with a common apex and with the faces of the polyhedron expressed according to the law of edges as their bases.} For, first, whether the polyhedron is ordinary or extraordinary, this sum is independent of the position of the apex \(P\) \NFolio{MB2}{497}(\Go{en-20-s21}{§ 21}), and second, when the polyhedron is ordinary, the sum does in fact give its volume (\Go{en-20-s22}{§ 22}).

\SecKey{20-s24}§ 24. To illustrate the definition just given with some examples, let us return to the two polyhedra \Go{en-eq-1727-2}{(2)} and \Go{en-eq-1727-3}{(3)} written according to the law of edges in \Go{en-20-s5}{§ 5}.

From the expression for the hexahedron
\[BCD, CAD, ABD, CBE, ACE, BAE \tag{2}\]
we get its volume, which we will call \(h\),
\[h=PBCD+PCAD+PABD+PCBE+PACE+PBAE.\]

If we let the arbitrary point \(P\) coincide with the vertex \(A\), then of the six tetrahedra \(PBCD\), etc., the four in which \(A\) already occurs vanish, and we get
\[h=ABCD+ACBE=EABC-DABC \tag{\(m\)}\]
\[=EABC+DCBA \tag{\(n\)}\]
as we can also see easily in the following way when the hexahedron is ordinary. The tetrahedra \(DABC\) and \(EABC\) have the same or different signs according as \(D\) and \(E\) lie on the same or different sides of the plane \(ABC\). In the latter case \(DCBA\) and \(EABC\) have the same sign. The hexahedron is divided by \(ABC\) into these two tetrahedra lying side by side, so it is always ordinary, and its volume, in agreement with \((n)\), is equal to their sum. In the former case the hexahedron is ordinary only if either \(E\) lies inside \(DABC\), or \(D\) lies inside \(EABC\). Its volume is plainly equal to the difference of these tetrahedra, which then share the same sign, in agreement with \((m)\).

If, on the other hand, \(D\) and \(E\) lie on the same side of \(ABC\), with \(D\) outside \(EABC\) and \(E\) outside \(DABC\) (cf. \Go{en-fig-MB2_497.6}{Fig. 6}), the hexahedron is extraordinary. Then one of the edges \(EA\), \(EB\), \(EC\), say \(EA\), is cut by the face \(BCD\) opposite vertex \(A\) in the tetrahedron \(ABCD\), with the intersection falling on the edge and face themselves (their extensions excluded). Call this intersection \(G\), which therefore lies between \(A\) and \(E\) and within \(BCD\). Now if we put \(G\) in place of \(P\) in the general expression \((h)\) for the volume, we get \NFolio{MB2}{498}\[\begin{aligned} h&=GCAD+GABD+GCBE \\ &=AGCD+ABGD-EGCB=AGCDB-EGCB, \end{aligned}\]
where the quadrilateral given by
\[GCDB=GCD+BGD\]
is ordinary and thus \(AGCDB\) is an ordinary pyramid. Since the quadrilateral \(GCDB\) and the triangle \(GCB\) lying in its plane have opposite senses, and since \(A\) and \(E\) lie on different sides of that plane, the pyramids \(AGCDB\) and \(EGCB\) have the same sign, and the hexahedron \(h\) is equal to their difference.

\Figs{\OneFig{MB2_497.6}{6}}
\SecKey{20-s25}§ 25. For the second example to illustrate how to find the volume of a polyhedron, we were to take the pentahedron bounded in \Go{en-20-s5}{§ 5} by the faces
\[\EqKey{en-eq-1817-3}ABC, FED, BADE, CBEF, ACFD. \tag{3}\]
As there, let \(O\) denote the common point of the planes of the three quadrilaterals in \Go{en-eq-1817-3}{(3)} or, equivalently, the common point of the three edges \(AD\), \(BE\), \(CF\). Take it as the common apex of the pyramids whose bases are the faces \Go{en-eq-1817-3}{(3)} and whose sum makes up the volume of the pentahedron. The pyramids on the three quadrilaterals then vanish, and the volume of the pentahedron reduces to
\[p=OABC+OFED=OABC-ODEF.\]

Now the pentahedron takes different forms depending on the position of the point \(O\) relative to the two endpoints of each of the three edges \(AD\), \(BE\), \(CF\) that meet at it. I will examine only the following two more closely.

1) If \(OAD\), \(OBE\), \(OCF\) give the positions of \(O\), that is, if \(O\) lies outside the segment from \(A\) to \(D\), on the side of \(A\), outside the segment from \(B\) to \(E\), on the side of \(B\), and so on, then the three quadrilaterals in \Go{en-eq-1817-3}{(3)} are ordinary and the pentahedron itself is ordinary. The two tetrahedra \(OABC\) and \(ODEF\) have the same sign, and the pentahedron \(p\) is equal to their difference. Plainly the same also holds for the positions \(ADO\), \(BEO\), \(CFO\).

2) In the positions \(AOD\), \(BOE\), \(COF\), the three quadrilaterals, and hence the pentahedron too, are extraordinary. Just as the quadrilateral \(BADE\) then takes the form of two triangles \(OAB\) and \(ODE\) lying opposite one another with their common apex \(O\), the pentahedron is likewise made up of two tetrahedra \(OABC\) and \(OFED\) lying on opposite \NFolio{MB2}{499}sides of \(O\) (cf. \Go{en-fig-MB2_499.7}{Fig. 7}). The quadrilateral was equal to the \Sp{difference} of the two triangles \(OAB\) and \(ODE\), which have the same sense (\Go{en-20-s17}{§ 17}). Here, by the formula
\[p=OABC+OFED\]
the pentahedron is equal to the \Sp{sum} of the two tetrahedra \(OABC\) and \(OFED\), which have the same sign.

To account in another way for this result, which is a little surprising at first sight, let us imagine the outside of the tetrahedron \(OABC\) white and the inside black. Now denote the outer side of the face \(OAB\) by \(a\) and its inner side by \(i\), and likewise denote the outer and inner sides of the face \(OED\) of the tetrahedron \(OFED\) by \(a'\) and \(i'\). By our assumption, \(a\) is white and \(i\) is black. But \(i\) and \(a'\) are one and the same side of the plane of quadrilateral \(ABED\). Since this quadrilateral is extraordinary, its two triangles \(OAB\) and \(OED\) have different colors on the same side of their plane (\Go{en-20-s17}{§ 17}), so \(a'\) is white because \(i\) is black. In the same way, the outer sides of the remaining faces of \(OFED\) must be white too.

\Figs{\OneFig{MB2_499.7}{7}}
\SecKey{20-s26}§ 26. The definition of the volume of a polyhedron required it to satisfy the law of edges (\Go{en-20-s23}{§ 23}). For only under this condition were the senses of the remaining faces determined once the sense of one face was fixed, and the sum of the pyramids with a common apex \(P\) and with the faces taken in those senses as their bases was independent of \(P\). It was precisely this sum, which does not change with \(P\), that gave us the volume of the polyhedron. \emph{If the law of edges fails, however, the senses of the faces remain undetermined} (\Go{en-20-s9}{§ 9}), \emph{and we can no longer give a sum of pyramids independent of \(P\), and therefore can no longer give a volume either.} To do so we would have to \NFolio{MB2}{500}count each face twice, in opposite senses, since by walking on the surface of such a polyhedron we can reach both sides of each face. Thus if \(ABC\) were any one of the faces, \(CBA\) would also be included among them. But since
\[PABC+PCBA=0,\]
we would then have to set the total volume of a polyhedron that fails to satisfy the law of edges equal to zero.

\ShortRule
\Head{\HeadMark{20-h1825}{The Dual Nature of the Propositions Developed Above}The Dual Nature of the Propositions Developed Above.}
\SecKey{20-s27}§ 27. So far we have expressed the structure of a polyhedron by labeling its vertices individually with letters and representing each face by the vertices that follow one another along its perimeter. The same purpose can also be served by labeling the faces of the polyhedron individually with letters and expressing each vertex, or more precisely the solid angle at each vertex, by the faces that follow one another around the vertex.

In the first form of representation, any two cyclically consecutive vertices in the expression for a face express an edge of the polyhedron. In the second, any two cyclically consecutive faces in the expression for a vertex express an edge.

Moreover, in the first form of representation, any two cyclically consecutive letters in an expression for a face, as the expression for an edge, are always found in immediate succession in one and only one of the other face expressions. In the second form too, each pair of cyclically consecutive letters is present twice. For two faces that meet at an edge must be consecutive faces in the expressions for each of the two vertices that are the endpoints of that edge.

We also conclude from this that it always takes the same number of letters to represent a polyhedron in either of the two ways, namely twice as many letters as the polyhedron has edges.

\SecKey{20-s28}§ 28. It is always easy to represent a polyhedron by its vertex expressions when its structure is determined by the expressions for its faces, and conversely.

\NFolio{MB2}{501}To do this, denote the vertices of a polyhedron by capital letters of the Latin alphabet, as above, and its faces by lowercase Greek letters. Assuming the expressions for the faces satisfy the law of edges and are written according to that law, replace each expression by the ternions of every three cyclically consecutive vertices in it. Thus for the triangle \(ABC\) write its three ternions or angles \(ABC\), \(BCA\), \(CAB\), for the quadrilateral \(ABCD\) its four angles \(ABC\), \(BCD\), \(CDA\), \(DAB\), and so on.

Now let \(\varkappa\) and \(\lambda\) be the two faces that meet at the edge \(KL\) and
\[\ldots IKLH\ldots \text{ and } \ldots MLKN\ldots\]
be their expressions written according to the law of edges. Then
\[\ldots, IKL, KLH, \ldots \text{ and } \ldots, MLK, LKN, \ldots\]
are the sequences of angles we can derive from them.

Using these angles and those of the other faces of the polyhedron, now form the system of its vertex expressions by ordering, for each vertex separately, the angles that have that vertex as their apex so that the second arm of each angle is the first arm of the next angle in cyclic order. Finally, for each angle in this ordering write the Greek letter for the face that contains it.

In this way we get, for the vertices \(K\) and \(L\), respectively, the expressions
\[\ldots, IKL, LKN, \ldots \text{ and } \ldots, MLK, KLH, \ldots\]
or, more simply,
\[\ldots\varkappa\lambda\ldots \text{ and } \ldots\lambda\varkappa\ldots.\]

Completing these expressions for \(K\) and \(L\) and similarly deriving the expressions for the remaining vertices \(A\), \(B\), \(\ldots\) in terms of the faces \(\alpha\), \(\beta\), \(\ldots\) gives the required representation of the polyhedron by its faces \(\alpha\), \(\beta\), \(\ldots\)

Notice also that since the expression for the polyhedron given by \(A\), \(B\), \(\ldots\) was to satisfy the law of edges, the expression derived from it in terms of \(\alpha\), \(\beta\), \(\ldots\) will also satisfy that law. For just as in the example immediately above the common edge of faces \(\varkappa\) and \(\lambda\) is represented by \(\varkappa\lambda\) in one case and \(\lambda\varkappa\) in the other, any other two faces that meet at an edge will also satisfy the law.

\SecKey{20-s29}\NFolio{MB2}{502}§ 29. Take the hexahedron \Go{en-eq-1727-2}{(2)} in \Go{en-20-s5}{§ 5} as an example to illustrate the rules just given, with the following labels for its six faces.
\[\EqKey{en-eq-1837-I}\begin{array}{lcccccc} & BCD, & CAD, & ABD, & CBE, & ACE, & BAE \\ \text{respectively }= & \alpha, & \beta, & \gamma, & \delta, & \varepsilon, & \zeta \end{array} \tag{I}\]
From this we have
\[\begin{array}{ll} \alpha=BCD, CDB, DBC; & \delta=CBE, BEC, ECB; \\ \beta=CAD, ADC, DCA; & \varepsilon=ACE, CEA, EAC; \\ \gamma=ABD, BDA, DAB; & \zeta=BAE, AEB, EBA; \end{array}\]
that is, the face \(\alpha\) contains the three angles \(BCD\), \(CDB\), \(DBC\) and no other angles formed by the edges of the polyhedron, and so on.

Now arrange these eighteen angles according to their five apices \(A\), \(B\), \(C\), \(D\), \(E\) in five groups, so that in each group the second arm of each angle is the first of the next angle in cyclic order. The group of angles around \(A\) is
\[CAD, DAB, BAE, EAC\]
and since these four angles are contained in the faces \(\beta\), \(\gamma\), \(\zeta\), \(\varepsilon\), respectively, \(\beta\gamma\zeta\varepsilon\) is the expression for the solid corner \(A\). The solid corner \(B\) is likewise formed by the four angles that fit together
\[DBC, CBE, EBA, ABD\]
that is, by the faces \(\alpha\), \(\delta\), \(\zeta\), \(\gamma\), and we therefore have
\[B=\alpha\delta\zeta\gamma.\]
In the same way we find
\[C=\alpha\beta\varepsilon\delta, \quad D=\alpha\gamma\beta, \quad E=\delta\varepsilon\zeta\]
so the hexahedron, expressed by its vertices in terms of its faces, is
\[\EqKey{en-eq-1838-II}\begin{array}{rccccl} & \beta\gamma\zeta\varepsilon, & \alpha\delta\zeta\gamma, & \alpha\beta\varepsilon\delta, & \alpha\gamma\beta, & \delta\varepsilon\zeta \\ (= & A, & B, & C, & D, & E). \end{array} \tag{II}\]

\SecKey{20-s30}§ 30. The inverse problem is to derive system \Go{en-eq-1837-I}{(I)}, the expressions for the faces of a polyhedron in terms of its vertices, from system \Go{en-eq-1838-II}{(II)}, the expressions for its vertices in terms of its faces. It can be solved in the same way as the preceding problem. In the calculation we need only take the Greek letters as labels for vertices and the Latin letters as labels for faces, and so, to go back from \Go{en-eq-1838-II}{(II)} to \Go{en-eq-1837-I}{(I)}, view equation \Go{en-eq-1838-II}{(II)} as the formula for a pentahedron with the five faces \(A\), \(\ldots\), \(E\) and the six vertices \(\alpha\), \(\ldots\), \(\zeta\).

\NFolio{MB2}{503}Indeed, following the rules just given, we first write
\[\begin{aligned} A&=\beta\gamma\zeta,\quad \gamma\zeta\varepsilon,\quad \zeta\varepsilon\beta,\quad \varepsilon\beta\gamma; \\ B&=\alpha\delta\zeta,\quad \delta\zeta\gamma,\quad \zeta\gamma\alpha,\quad \gamma\alpha\delta; \\ C&=\alpha\beta\varepsilon,\quad \beta\varepsilon\delta,\quad \varepsilon\delta\alpha,\quad \delta\alpha\beta; \\ D&=\alpha\gamma\beta,\quad \gamma\beta\alpha,\quad \beta\alpha\gamma; \\ E&=\delta\varepsilon\zeta,\quad \varepsilon\zeta\delta,\quad \zeta\delta\varepsilon; \end{aligned}\]
and, arranging these eighteen angles \(\beta\gamma\zeta\), \(\ldots\), \(\zeta\delta\varepsilon\) according to their six apices \(\alpha\), \(\ldots\), \(\zeta\) in the way described, we get
\[\begin{aligned} \alpha&=\gamma\alpha\delta,\quad \delta\alpha\beta,\quad \beta\alpha\gamma; & \delta&=\alpha\delta\zeta,\quad \zeta\delta\varepsilon,\quad \varepsilon\delta\alpha; \\ \beta&=\varepsilon\beta\gamma,\quad \gamma\beta\alpha,\quad \alpha\beta\varepsilon; & \varepsilon&=\zeta\varepsilon\beta,\quad \beta\varepsilon\delta,\quad \delta\varepsilon\zeta; \\ \gamma&=\beta\gamma\zeta,\quad \zeta\gamma\alpha,\quad \alpha\gamma\beta; & \zeta&=\gamma\zeta\varepsilon,\quad \varepsilon\zeta\delta,\quad \delta\zeta\gamma; \end{aligned}\]
or, more simply, since from what precedes the angles \(\gamma\alpha\delta\), \(\delta\alpha\beta\), \(\beta\alpha\gamma\) lie in \(B\), \(C\), \(D\), respectively, and \(\varepsilon\beta\gamma\), \(\gamma\beta\alpha\), \(\alpha\beta\varepsilon\) lie in \(A\), \(D\), \(C\), and so on, we get
\[\alpha=BCD,\quad \beta=ADC,\quad \gamma=ABD,\quad \delta=BEC,\quad \text{etc.}\]
And so we have gone back from system \Go{en-eq-1838-II}{(II)} to the original \Go{en-eq-1837-I}{(I)}.

\SecKey{20-s31}§ 31. Since a polyhedron can be represented in two ways by a system of combinations whose elements are vertices in one case and faces in the other, the representation of a polyhedron by such a system can always be read with either meaning. The letters that denote the elements of the various combinations can be taken as symbols for the vertices of the polyhedron in one case and as symbols for its faces in the other. Two polyhedra represented in this way by one and the same system are called \Sp{reciprocal} to each other, or said to be \Sp{in a dual relation to each other}.

Thus, for example, each of the two expressions \Go{en-eq-1837-I}{(I)} and \Go{en-eq-1838-II}{(II)} in \Go{en-20-s29}{§ 29} represents both a hexahedron and a pentahedron. For \Go{en-eq-1837-I}{(I)}, let \(A\), \(B\), \(C\), \(D\), \(E\) stand for vertices in one case and for faces in the other. For \Go{en-eq-1838-II}{(II)}, take \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), \(\zeta\) as faces first and then as vertices. A hexahedron with five vertices and a pentahedron with six vertices are therefore reciprocal to each other.

Accordingly, for two reciprocal polyhedra, to each vertex of one there corresponds a face of the other. Moreover, for those vertices of one \NFolio{MB2}{504}which lie on the perimeter of one of its faces, the corresponding faces of the other meet at the vertex corresponding to that face, in the same order as those vertices. The number of vertices of one polyhedron is therefore equal to the number of faces of the other, and the number of edges is the same in both.

\Sp{Addition}. At the end of \Go{en-20-s28}{§ 28} we noted that if a system \Go{en-eq-1837-I}{(I)} of a polyhedron's faces expressed by its vertices satisfies the law of edges, the system \Go{en-eq-1838-II}{(II)} of its vertices expressed by its faces that is derived from it does too. Since the vertices and faces can always be interchanged, it also follows conversely that if a given system \Go{en-eq-1838-II}{(II)} of vertex expressions satisfies the law of edges, so does the system \Go{en-eq-1837-I}{(I)} of face expressions derived from it. From this we can go on to conclude that if the law of edges is not satisfied in one of the two systems it is not satisfied in the other either, and \emph{that therefore two reciprocal polyhedra always both satisfy the law of edges or both conflict with it.}

\ShortRule
\SecKey{20-s32}§ 32. Finally, I will show how the law of reciprocity also extends to the formulas that expressed the area of a plane polygon in terms of its vertices and an arbitrary point in its plane (\Go{en-20-s16}{§ 16}), and the volume of a polyhedron in terms of its vertices and an arbitrary point in space (\Go{en-20-s23}{§ 23}). \emph{In precisely the corresponding way, the area of a plane polygon can be expressed in terms of the straight lines containing its edges and an arbitrary straight line in the plane of the polygon, and likewise the volume of a polyhedron in terms of the planes of its faces and an arbitrary plane.} To show this, I will again begin with propositions for plane figures in preparation for those for figures in space.

1) Three straight lines \(a\), \(b\), \(c\) in a plane generally intersect at three points and thus form a triangular region, which we will denote by \(abc\). Give the absolute value of its area a positive or negative sign according as the sense of the motion in the plane, when the edges of the triangle are traversed in the order in which the lines containing them are named in the expression \(abc\), agrees or disagrees with the positive sense to be \NFolio{MB2}{505}fixed beforehand. Accordingly,
\[abc=bca=cab=-cba=-acb=-bac.\]

2) If the three edges \(BC\), \(CA\), \(AB\) of a triangle are cut by a fourth straight line in its plane at \(F\), \(G\), \(H\), respectively (cf. \Go{en-fig-MB2_505.8}{Fig. 8}), then
\[CA=CG+GA,\quad HA=HB+BA,\quad \text{etc.}\]
and hence
\[\begin{aligned} BCA&=BCG+BGA, \\ GHA&=GHB+GBA, \\ BHF&=BHG+BGF, \\ GCF&=GCB+GBF. \end{aligned}\]

Adding these four equations gives
\[BCA+GHA+BHF+GCF=0\]
or, if we denote the three lines \(BCF\), \(CAG\), \(ABH\) by \(a\), \(b\), \(c\) and the fourth \(FGH\) by \(d\),
\[abc+dcb+cda+bad=0\]
or equivalently
\[abc=dbc+dca+dab \tag{\(m^{*}\)}\]
or
\[abc-bcd+cda-dab=0 \tag{\(n^{*}\)}\]
all equations for a system of any four straight lines in a plane. They are reciprocal to equations \Go{en-eq-1763-m}{(\(m\))} and \Go{en-eq-1763-n}{(\(n\))} in \Go{en-20-s13}{§ 13}, so the latter also hold if \(A\), \(B\), \(C\), \(D\) are taken to mean four straight lines in a plane.

\Figs{\OneFig{MB2_505.8}{8}}
3) Let \(abcd\) (cf. \Go{en-fig-MB2_505.9}{Fig. 9}) denote the plane quadrilateral whose four edges lie, in order, in the straight lines \(a\), \(b\), \(c\), \(d\). This is the quadrilateral \(ABCD\) if the points \(ab\), \(bc\), \(cd\), \(da\) are called \(A\), \(C\), \(B\), \(D\), respectively. If we also denote the point \(ac\) by \(E\), then the area is
\[abcd=ABCD=ABE-DCE.\]

\Figs{\OneFig{MB2_505.9}{9}}
But by 2), if \(p\) denotes an arbitrary straight line in the plane of the quadrilateral, \NFolio{MB2}{506}we have
\[ABE=abc=pab+pbc+pca\]
and
\[DCE=adc=pad+pdc+pca\]
consequently
\[\begin{aligned} abcd&=pab+pbc-pad-pdc \\ &=pab+pbc+pcd+pda. \end{aligned}\]

4) The area of the plane pentagon \(ABCDE\) can be found in the same way. For if we denote its edges \(EA\), \(AB\), \(BC\), \(CD\), \(DE\) by \(a\), \(b\), \(c\), \(d\), \(e\) and call \(F\) the intersection of \(EA\) and \(DC\), then we have
\[ABCDE=abcde=ABCF-DFE.\]

From the foregoing, for the quadrilateral we have
\[ABCF=abcd=pab+pbc+pcd+pda\]
and for the triangle
\[DFE=aed=pae+ped+pda\]
and consequently for the pentagon
\[abcde=pab+pbc+pcd+pde+pea\]
We see at once both that analogous results must hold for polygons with still more sides and how they arise, so we have reached the formulas reciprocal to the equations in \Go{en-20-s14}{§ 14}.

\SecKey{20-s33}§ 33. Let us now proceed to the analogous inquiry for polyhedra, considering a tetrahedron first. Call its four vertices (cf. \Go{en-fig-MB2_506.10}{Fig. 10}) \(A\), \(B\), \(C\), \(D\) and let \(\pi\) be an arbitrary plane. Set
\[BC\cdot \pi=F,\quad CA\cdot \pi=G,\quad AB\cdot \pi=H\]
\NFolio{MB2}{507}that is, let \(F\), \(G\), \(H\) be the intersections of the lines \(BC\), \(CA\), \(AB\) with the plane \(\pi\). Then \(F\), \(G\), \(H\) lie on a straight line, namely the intersection of the planes \(ABC\) and \(\pi\), and so for the triangle we have (\Go{en-20-s32}{§ 32}, 2)
\[\EqKey{en-eq-1856-l}ABC=AHG+BFH+CGF. \tag{\(l\)}\]

\Figs{\OneFig{MB2_506.10}{10}}
Let also
\[DA\cdot \pi=A',\quad DB\cdot \pi=B',\quad DC\cdot \pi=C'\]
so that \(B\), \(C\), \(B'\), \(C'\) lie in the plane \(DBC\). Thus \(BC\) and \(B'C'\) intersect, and they do so at \(F\), because \(B'C'\) lies in \(\pi\) and we set
\[BC\cdot \pi=F.\]
Likewise,
\[CA\cdot C'A'=G \text{ and } AB\cdot A'B'=H.\]
The edges of the triangle \(A'B'C'\) in \(\pi\) therefore also meet the line \(FGH\) in \(\pi\) at \(F\), \(G\), \(H\), and consequently for the triangle we have
\[\EqKey{en-eq-1858-m}A'B'C'=A'HG+B'FH+C'GF. \tag{\(m\)}\]

Equations \Go{en-eq-1856-l}{(\(l\))} and \Go{en-eq-1858-m}{(\(m\))} then give the tetrahedra
\[\begin{aligned} DABC&=DAHG+DBFH+DCGF, \\ DA'B'C'&=DA'HG+DB'FH+DC'GF, \end{aligned}\]
and consequently
\[\begin{aligned} DABC-DA'B'C'=DAHG-DA'HG&+DBFH-DB'FH \\ &+DCGF-DC'GF. \end{aligned}\]

Since
\[DA\cdot \pi=A'\]
the points \(D\), \(A\), \(A'\) lie on a straight line, so
\[DAHG-DA'HG=A'AHG\]
and since likewise \(D\), \(B\), \(B'\) and \(D\), \(C\), \(C'\) lie on straight lines, the previous equation reduces to
\[\EqKey{en-eq-1860-n}DABC-DA'B'C'=A'AHG+B'BFH+C'CGF. \tag{\(n\)}\]
Now denote the planes \(BCD\), \(CDA\), \(DAB\), \(ABC\), \(A'B'C'\) by \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), and take into account that the planes \(BCD\), \(CAD\), \(ABD\) coincide with \(B'C'D\), \(C'A'D\), \(A'B'D\), respectively. Then
\[DABC-DA'B'C'=\delta\alpha\beta\gamma-\varepsilon\alpha\beta\gamma.\]

Furthermore, by our construction, the plane \(AHG\) is identical with the plane \(ABC\), that is, with \(\delta\). The plane \(HGA'\) is identical with \(B'C'A'\), that is, with \(\varepsilon\). The plane \(GA'A\) is identical with \(CDA\), that is, with \(\beta\). The plane \(A'AH\) is identical with \(DAB\), that is, with \(\gamma\).

\NFolio{MB2}{508}Thus for the tetrahedron we have
\[A'AHG=\delta\varepsilon\beta\gamma\]
and likewise we find
\[B'BFH=\delta\varepsilon\gamma\alpha,\quad C'CGF=\delta\varepsilon\alpha\beta.\]
Equation \Go{en-eq-1860-n}{(\(n\))} then becomes
\[\delta\alpha\beta\gamma-\varepsilon\alpha\beta\gamma=\delta\varepsilon\beta\gamma+\delta\varepsilon\gamma\alpha+\delta\varepsilon\alpha\beta\]
which can also be written
\[\varepsilon\beta\gamma\delta-\varepsilon\gamma\delta\alpha+\varepsilon\delta\alpha\beta-\varepsilon\alpha\beta\gamma=\alpha\beta\gamma\delta\]
or
\[\alpha\beta\gamma\delta+\beta\gamma\delta\varepsilon+\gamma\delta\varepsilon\alpha+\delta\varepsilon\alpha\beta+\varepsilon\alpha\beta\gamma=0\]
all equations among the five tetrahedra formed by any five planes \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) as bounding planes. They are reciprocal to the equations (\Go{en-20-s18}{§ 18}, at the end) among the five tetrahedra each of which has as its vertices four of any five points \(A\), \(B\), \(C\), \(D\), \(E\) in space.

\SecKey{20-s34}§ 34. By \Go{en-20-s23}{§ 23}, the volume of a polyhedron that satisfies the law of edges is equal to the sum of the pyramids that have an arbitrary point \(P\) as their common apex and whose bases are the faces of the polyhedron expressed according to the law of edges.

By the principle of reciprocity we can therefore expect \emph{that the volume of such a polyhedron is also equal to the sum of pyramids whose bases lie in one and the same arbitrary plane \(\pi\) and whose apices are the vertices of the polyhedron, where each vertex is expressed by the faces that meet there in succession, provided the law of edges is observed}, so that if \(AB\) is an edge of the polyhedron and the faces \(\alpha\) and \(\beta\) meet at this edge, those faces must stand next to each other in both the expression for \(A\) and the expression for \(B\), in the order \(\alpha\beta\) in one and the order \(\beta\alpha\) in the other.

Already the expression found in \Go{en-20-s33}{§ 33} for the volume of a tetrahedron confirms this proposition. For if \(A\), \(B\), \(C\), \(D\) are its vertices and \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are the faces opposite them, the solid angles \(A\), \(B\), \(C\), \(D\) are represented by \(\beta\gamma\delta\), \(\delta\gamma\alpha\), \(\alpha\beta\delta\), \(\gamma\beta\alpha\), expressions in which, as required, the law of edges is observed throughout. Accordingly,
\[ABCD=\pi\beta\gamma\delta+\pi\delta\gamma\alpha+\pi\alpha\beta\delta+\pi\gamma\beta\alpha=\alpha\beta\gamma\delta\]
\NFolio{MB2}{509}and the value \(-\alpha\beta\gamma\delta\) is excluded, for if we let the arbitrary plane \(\pi\) coincide with, say, \(\alpha\), the first term is
\[\pi\beta\gamma\delta=\alpha\beta\gamma\delta\]
and each of the remaining three is zero. This formula agrees completely with the one found at the end of \Go{en-20-s33}{§ 33} once we replace the \(\varepsilon\) there with \(\pi\).

Let us now try to prove the preceding proposition in general. To this end we will first give some propositions about breaking a polyhedron into tetrahedra and assembling one from them.

\SecKey{20-s35}§ 35. 1) In his memorable paper \emph{Demonstratio nonnullarum insignium proprietatum, quibus solida hedris planis inclusa sunt praedita}\Qm{40}\Qt{40}{``Demonstration of Some Remarkable Properties with Which Solids Enclosed by Plane Faces Are Endowed''} (\emph{Novi Comment. acad. Petrop.}\Qm{41}\Qt{41}{``New Commentaries of the Academy of St. Petersburg, vol. IV, p. 145''} vol. IV, p. 145), \emph{Euler} showed how cutting off one or more tetrahedra can reduce the number of vertices of a polyhedron by one. For example, let \(A\) be a vertex of the polyhedron \(\Pi\), and let \(AB\), \(AC\), \(AD\), \(AE\), \(AF\) be the edges coming out of \(A\) in order, so that \(B\), \(C\), \(D\), \(E\), \(F\) are also vertices of the polyhedron. Join them in order by the lines \(BC\), \(CD\), \(DE\), \(EF\), \(FB\) and divide the pentagon \(BCDEF\), which in general is nonplanar, by its two diagonals \(BD\) and \(BE\) into the three triangles \(BCD\), \(BDE\), \(BEF\). This gives (cf. \Go{en-fig-MB2_509.11}{Fig. 11}) the three tetrahedra \(ABCD\), \(ABDE\), \(ABEF\) with those three triangles as their bases and \(A\) as their common apex. When these three tetrahedra are removed, the polyhedron \(\Pi'\) left over has the same vertices as the original \(\Pi\), except for \(A\), so it has the \(n-1\) vertices \(B\), \(C\), \(D\), \(E\), \(\ldots\) if \(n\) was the number of vertices of \(\Pi\).

\Figs{\OneFig{MB2_509.11}{11}}
Proceed with \(\Pi'\) as we did with \(\Pi\). By removing all the tetrahedra that have one of the vertices of \(\Pi'\), say \(B\), as their common apex, we get from the polyhedron \(\Pi'\) another polyhedron \(\Pi''\), with only \(n-2\) vertices left, namely \(C\), \(D\), \(E\), \(\ldots\).

Continuing this procedure with one of the vertices of each polyhedron that remains, we reach in succession the polyhedra \(\Pi'''\), \(\Pi''''\), \(\ldots\) with \(n-3\), \(n-4\), \(\ldots\) \NFolio{MB2}{510}vertices and finally a tetrahedron itself. We have thus divided the polyhedron \(\Pi\) into a number of tetrahedra, the vertices of each of which are also vertices of \(\Pi\).

2) Conversely, then, any polyhedron can be formed by joining tetrahedra whose vertices, taken together once they have been joined, give the vertices of the polyhedron. The tetrahedra to be joined can always be taken in an order such that each new tetrahedron has either one or two faces in common with the polyhedron formed just before it. Thus in the previous example, to get from the polyhedron \(\Pi_1\), whose vertices are \(B\), \(C\), \(D\), \(E\), \(\ldots\), to the polyhedron \(\Pi_4\) where \(A\) is an additional vertex, add to \(\Pi_1\) in succession the tetrahedra \(ABCD\), \(ABDE\), \(ABEF\). For if this gives in succession the polyhedra \(\Pi_2\), \(\Pi_3\), \(\Pi_4\) from \(\Pi_1\), then \(ABCD\) has only the face \(BCD\) in common with \(\Pi_1\), \(ABDE\) has the two faces \(ABD\) and \(BDE\) in common with \(\Pi_2\), and \(ABEF\) has the two faces \(ABE\) and \(BEF\) in common with \(\Pi_3\). The addition of \(ABEF\) to the polyhedron \(\Pi_3\) turns it into \(\Pi_4\).

To establish the proposition of \Go{en-20-s34}{§ 34} in general, we note that by \Go{en-20-s33}{§ 33} it holds for the simplest polyhedron, namely a tetrahedron, and it remains to prove two things. First, assuming it holds for a polyhedron \(\Pi\) with any number of vertices \(B\), \(C\), \(D\), \(E\), \(\ldots\), it also holds for the polyhedron \(\Pi'\) that comes from \(\Pi\) when a tetrahedron \(ABCD\) is attached to an outer face, say \(BCD\), of one of the tetrahedra into which \(\Pi\) can always be thought of as divided. Second, if the proposition holds for a polyhedron \(\Pi''\) in which the two faces \(ABC\) and \(BCD\) meet along \(BC\) and may be pictured as forming a reentrant angle as seen from outside, it also holds for the polyhedron \(\Pi'''\) that comes from \(\Pi''\) by attaching the tetrahedron \(ABCD\) to \(\Pi''\). This amounts to showing that if we work out the volumes of \(\Pi\) and \(\Pi'\) in one case, and those of \(\Pi''\) and \(\Pi'''\) in the other, according to the proposition to be proved, which we will call the \Sp{main proposition} for short, the difference between \(\Pi\) and \(\Pi'\) and the difference between \(\Pi''\) and \(\Pi'''\) are both equal to the tetrahedron \(ABCD\).

\SecKey{20-s36}§ 36. These two propositions, then, can be proved as follows.

1) \Sp{Proof that} \(\Pi'-\Pi=ABCD\). Here \(B\), \(C\), \(D\), \(E\), \(\ldots\) are the vertices of \(\Pi\) and the triangle \(BCD\) is a face \NFolio{MB2}{511}of \(\Pi\). Call the plane of this triangle \(\alpha\) and denote by \(\varepsilon\), \(\zeta\), \(\eta\) the planes of the other faces of \(\Pi\) that meet the edges \(CD\), \(DB\), \(BC\) of this triangle. Taking the solid angles of \(\Pi\) at the vertices \(B\), \(C\), \(D\) in the same sense, say to the right, gives (cf. \Go{en-fig-MB2_511.12}{Fig. 12}) \(\eta\alpha\zeta\ldots\), \(\varepsilon\alpha\eta\ldots\), \(\zeta\alpha\varepsilon\ldots\). Thus by the main proposition
\[\begin{aligned} \Pi=\pi\eta\alpha\zeta\ldots&+\pi\varepsilon\alpha\eta\ldots+\pi\zeta\alpha\varepsilon\ldots \\ &+[\pi E]+[\pi F]+\text{etc.}, \end{aligned}\]
where \([\pi E]\), \([\pi F]\), and so on represent the pyramids whose bases lie in \(\pi\) and whose apices are formed by the polyhedron faces lying around the vertices \(E\), \(F\), \(\ldots\) in order to the right.

\Figs{\OneFig{MB2_511.12}{12}}
Now attach the tetrahedron \(ABCD\) to the face \(BCD\) of \(\Pi\), forming the polyhedron \(\Pi'\). In it the solid corner \(A\) is formed, going to the right, by the angles \(CAD\), \(DAB\), \(BAC\), whose planes are \(\beta\), \(\gamma\), \(\delta\), respectively. The solid corners at \(B\), \(C\), \(D\) are now given by \(\eta\delta\gamma\zeta\ldots\), \(\varepsilon\beta\delta\eta\ldots\), \(\zeta\gamma\beta\varepsilon\), \(\ldots\), and so by the main proposition
\[\begin{aligned} \Pi'=\pi\beta\gamma\delta+\pi\eta\delta\gamma\zeta\ldots+\pi\varepsilon\beta\delta\eta\ldots&+\pi\zeta\gamma\beta\varepsilon\ldots \\ &+[\pi E]+[\pi F]+\text{etc.}, \end{aligned}\]
where the values of \([\pi E]\), \([\pi F]\), and so on remain the same as in the expression for \(\Pi\). Thus
\[\begin{aligned} \Pi'-\Pi=\pi\beta\gamma\delta&+\pi\eta\delta\gamma\zeta\ldots+\pi\varepsilon\beta\delta\eta\ldots+\pi\zeta\gamma\beta\varepsilon\ldots \\ &-\pi\eta\alpha\zeta\ldots-\pi\varepsilon\alpha\eta\ldots-\pi\zeta\alpha\varepsilon\ldots. \end{aligned}\]
Plainly, however, for the solid angle we have
\[\eta\delta\gamma\zeta\ldots-\eta\alpha\zeta\ldots=\eta\delta\gamma\zeta-\eta\alpha\zeta=\delta\gamma\alpha\]
and likewise
\[\begin{aligned} \varepsilon\beta\delta\eta\ldots-\varepsilon\alpha\eta\ldots&=\beta\delta\alpha, \\ \zeta\gamma\beta\varepsilon\ldots-\zeta\alpha\varepsilon\ldots&=\gamma\beta\alpha; \end{aligned}\]
so
\[\Pi'-\Pi=\pi\beta\gamma\delta+\pi\delta\gamma\alpha+\pi\beta\delta\alpha+\pi\gamma\beta\alpha\]
and finally, by \Go{en-20-s33}{§ 33},
\[\Pi'-\Pi=\alpha\beta\gamma\delta=ABCD.\]
--- \emph{Q. e. d.}

2) \Sp{Proof that} \(\Pi'''-\Pi''=ABCD\). Denote by \(\delta\) and \(\alpha\) the planes of the faces \(ABC\) and \(BCD\) of the polyhedron \(\Pi''\) to which the tetrahedron \(ABCD\) is to be \NFolio{MB2}{512}attached, and denote by \(\varepsilon\), \(\zeta\), \(\eta\), \(\vartheta\) the planes of the other faces of \(\Pi''\) that border the edges \(AB\), \(BD\), \(DC\), \(CA\). Then the solid angles taken about the vertices \(A\), \(B\), \(D\), \(C\) in the same sense (to the right in \Go{en-fig-MB2_512.13}{Fig. 13}) are equal to \(\vartheta\delta\varepsilon\ldots\), \(\varepsilon\delta\alpha\zeta\ldots\), \(\zeta\alpha\eta\ldots\), \(\eta\alpha\delta\vartheta\ldots\), and by the main proposition
\[\Pi''=\pi\vartheta\delta\varepsilon\ldots+\pi\varepsilon\delta\alpha\zeta\ldots+\pi\zeta\alpha\eta\ldots+\pi\eta\alpha\delta\vartheta\ldots+\text{etc.},\]
where \(+\), etc., stands for the terms from the other vertices of \(\Pi''\).

\Figs{\OneFig{MB2_512.13}{13}}
\Figs{\OneFig{MB2_512.14}{14}}
Now attach the tetrahedron \(ABCD\) to the faces \(ABC\) and \(BCD\) of the polyhedron \(\Pi''\), and denote the planes of the faces \(ACD\) and \(ABD\) by \(\beta\) and \(\gamma\) (cf. \Go{en-fig-MB2_512.14}{Fig. 14}). We get a polyhedron \(\Pi'''\) whose solid angles at \(A\), \(B\), \(D\), \(C\), taken in the same sense as before, are equal to \(\vartheta\beta\gamma\varepsilon\ldots\), \(\varepsilon\gamma\zeta\ldots\), \(\zeta\gamma\beta\eta\ldots\), \(\eta\beta\vartheta\ldots\). So, again by the main proposition,
\[\Pi'''=\pi\vartheta\beta\gamma\varepsilon\ldots+\pi\varepsilon\gamma\zeta\ldots+\pi\zeta\gamma\beta\eta\ldots+\pi\eta\beta\vartheta\ldots+\text{etc.}\]

Finally, since
\[\begin{aligned} \vartheta\beta\gamma\varepsilon\ldots-\vartheta\delta\varepsilon\ldots&=\beta\gamma\delta, & \varepsilon\delta\alpha\zeta\ldots-\varepsilon\gamma\zeta\ldots&=\delta\alpha\gamma, \\ \zeta\gamma\beta\eta\ldots-\zeta\alpha\eta\ldots&=\gamma\beta\alpha, & \eta\alpha\delta\vartheta\ldots-\eta\beta\vartheta\ldots&=\alpha\delta\beta, \end{aligned}\]
and since the terms included under \(+\) etc. in \(\Pi''\) and \(\Pi'''\) are equal, we get, as we must,
\[\begin{aligned} \Pi'''-\Pi''&=\pi\beta\gamma\delta-\pi\delta\alpha\gamma+\pi\gamma\beta\alpha-\pi\alpha\delta\beta \\ &=\pi\beta\gamma\delta-\pi\gamma\delta\alpha+\pi\delta\alpha\beta-\pi\alpha\beta\gamma \end{aligned}\]
and finally by \Go{en-20-s33}{§ 33}
\[\Pi'''-\Pi''=\alpha\beta\gamma\delta=ABCD.\]

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{NI}{From the papers left at his death}
\UnitStart{NI}{POSTHUMOUS PAPERS, I}{Polyhedra and elementary relationship}
\Source{\emph{Gesammelte Werke}~II (1886), pp.~513--560}
\PaperTitle{\NFolio{MB2}{513}Material from Möbius's Unpublished Papers.}
\NFolio{MB2}{515}\Head{\HeadMark{NI-h1882}{I. On the Theory of Polyhedra and Elementary Relationship}I. On the Theory of Polyhedra and Elementary Relationship.}
\NFolio{MB2}{517}\Head{\HeadMark{NI-h1883}{Preliminary Remarks}Preliminary Remarks.}
An important part of the manuscripts Möbius left behind is a series of scientific journals, to which he entrusted the first results of his mathematical investigations. They are 11 quarto volumes of moderate thickness, about 300 pages each, dating from 1820--1865. They are of particular importance because they show with certainty when and how Möbius's works came into being. We will refer to these ``Diaria mathematica''\Qm{42}\Qt{42}{``Mathematical Journals''} hereafter by the letter \(\mathrm{D}\) with the indices 1, 2, \(\ldots\), 11. From the contents of \(\mathrm{D}_{9}\), \(\mathrm{D}_{10}\), \(\mathrm{D}_{11}\) we can give the following account of when Möbius carried out his investigations into polyhedra and elementary relationship.

Soon after Möbius learned of the Paris Academy's mathematical prize problem, ``Perfectionner en quelque point important la théorie géométrique des polyèdres''\Qm{43}\Qt{43}{``Improve the geometric theory of polyhedra in some important respect.''}, in the spring of 1858, he began to investigate the theory of polyhedra, evidently intending to compete for the grand prize in mathematics (cf. \(\mathrm{D}_{9}\) and \(\mathrm{D}_{10}\)). This preliminary work occupied him completely throughout 1858 and 1859. By January 1, 1860, he had come far enough to undertake a first systematic treatment of his results in \(\mathrm{D}_{11}\). It served as the basis for his prize essay, which he originally wrote in German and whose original is among the manuscripts he left behind. When he sent the essay to Paris in June 1861, Möbius brought his investigations in the theory of polyhedra to a close for the time being. Only in 1863, when revising his prize essay, did he divide it into the two papers ``\emph{Theorie} \NFolio{MB2}{518}\emph{der elementaren Verwandtschaft}''\Fn{Cf. p. 433 of this volume.} and ``\emph{Ueber die Bestimmung des Inhalts eines Polyëders}''\Qm{44}\Qt{44}{``On Determining the Volume of a Polyhedron''}\Fn{Cf. p. 473 of this volume.}.

In dividing the essay into two, Möbius left out a good deal that formed the link between his investigations of elementarily related surfaces and those of polyhedra. Among other things, it consequently did not become known that the theory of elementary relationship grew entirely out of his studies on the theory of polyhedra of a higher kind. Möbius's manuscripts also contain a number of valuable investigations into the theory of surfaces and polyhedra that he never published and indeed did not even include in the prize essay.

What follows is therefore an attempt both to fill those gaps again and to use the manuscripts to supplement the papers Möbius himself published. In several cases I have had to connect passages that belong together in substance but occur apart in Möbius's notes in \(\mathrm{D}_{9}\) and \(\mathrm{D}_{10}\), which he had yet to arrange systematically. Wherever possible, however, I have kept Möbius's text unchanged apart from some awkward wording and roughness of style, and have marked it with quotation marks.

\Right{Dr. Curt Reinhardt.}
\NFolio{MB2}{519}\Head{\HeadMark{NI-h1889}{I. One-Sided Polyhedra}I. One-Sided Polyhedra.}
\SecKey{NI-s1}§ 1. We can date Möbius's \Sp{discovery of one-sided polyhedra} with fair certainty to the last quarter of 1858. For according to a note in \(\mathrm{D}_{9}\), p. 161, it was in September of that year that he found the periodic sequences of vertices of a triangular polyhedron mentioned in \Go{en-20-s7}{§ 7} of the polyhedron treatise\Fn{Cf. p. 480 of this volume.}, which made it easy to prove the existence of one-sided zones (the polyhedron treatise, \Go{en-20-s8}{§ 8}). The discovery of the so-called \Sp{Möbius strip} also dates from this time. He used it (the polyhedron treatise, \Go{en-20-s11}{§ 11}) to illustrate in a simple way what distinguishes one-sided surfaces. It may be of some interest to learn how Möbius came to represent a one-sided zone with a strip of paper.

[\(\mathrm{D}_{9}\) pp. 183, 187.] ``Suppose that all \(n\) points \(A\), \(B\), \(C\), \(D\), \(\ldots\), \(M\), \(N\) of a periodic sequence \(\ldots MNABCD\ldots MNABCD\ldots\) representing a zone of \(n\) triangles \(ABC\), \(BCD\), \(CDE\), \(\ldots\), \(MNA\), \(NAB\) (the polyhedron treatise, \Go{en-20-s8}{§ 8}) are distinct. Imagine cutting the zone along the edge \(AB\) and then spreading it out in a plane, so that it becomes a sequence of \(n\) triangles \(ABC\), \(BCD\), \(\ldots\) joined to one another in a plane. Since the points \(A\) and \(B\) will now be vertices of both the first and the last triangle, we will label them \(A'\) and \(B'\) as vertices of the last triangle. The \(n\) triangles of the zone will then cover the region of an \((n+2)\)-gon in the plane (cf. \Go{en-fig-MB2_519.1}{Fig. 1} for \(n=7\)). The vertices on its perimeter will run \NFolio{MB2}{520}\(AB\ldots B'A'\ldots A\) for even \(n\) and \(AB\ldots A'B'\ldots A\) for odd \(n\). To return from this \((n+2)\)-gon to the original zone, make \(A'\) coincide with \(A\) and \(B'\) with \(B\). The zone will then be bounded by two separate \(\frac{1}{2}n\)-gons if \(n\) is even, and by a single \(n\)-gon if \(n\) is odd.

\Figs{\OneFig{MB2_519.1}{1}}
A strip of paper in the shape of a rectangle \(ABA'B'\) gives an idea of a zone of the latter kind. To think of this surface as one of the zones just described, suppose that the \(\frac{1}{2}(n-1)\) points \(C\), \(E\), \(G\), \(\ldots\) between \(A\) and \(B'\) lie on the side \(AB'\) of the rectangle itself, and that likewise the \(\frac{1}{2}(n-3)\) points \(D\), \(F\), \(\ldots\) lie on \(BA'\) itself. Suppose also that the odd number \(n\) is large enough for the intervals \(AC\), \(CE\), \(EG\), \(\ldots\), \(BD\), \(DF\), \(\ldots\) to be very small compared with \(AB\) (\(=A'B'\)). Now hold the side \(AB\) fixed and turn the strip about its midline, parallel to \(AB'\), through an angle of \(180^{\circ}\) until \(A'B'\) has the same direction as \(AB\), and then bring \(A'B'\) into coincidence with \(AB\).

But we can achieve the same end and produce a one-sided surface bounded by just one line by giving \(A'B'\), instead of just one half-turn as we did just now, 3, 5, 7, \(\ldots\) half-turns about the lengthwise axis of the strip, and finally bringing \(A'B'\) into coincidence with \(AB\). If, on the other hand, the number of half-turns is even, so that we turn \(A'B'\) all the way around one or more times, the final position of \(A'B'\) has the same direction as the first, and hence the same as the position of \(BA\). Making \(A'B'\) coincide with \(BA\) then gives a surface with two boundary curves \(ACEG\ldots B'\) and \(BDF\ldots A'\) and two distinguishable sides, just as when \(A'B'\) has not been turned at all.''

The following figures (from § 11 of the prize essay) show, in order, the zones made by giving the rectangular strip 3, 4, 5 half-turns about its midline. \Go{en-fig-MB2_520.2}{Fig. 2} shows a one-sided zone, \Go{en-fig-MB2_520.3}{Fig. 3} a two-sided zone, and \Go{en-fig-MB2_520.4}{Fig. 4} a one-sided zone again.

\Figs{\OneFig{MB2_520.2}{2}}
\Figs{\OneFig{MB2_520.3}{3}}
\Figs{\OneFig{MB2_520.4}{4}}
\SecKey{NI-s2}\NFolio{MB2}{521}§ 2. [Prize essay, § 11.] ``Clearly, when a triangular polyhedron has a two-sided surface, all its zones are two-sided as well. \emph{A triangular polyhedron with a one-sided surface, on the other hand, can have two-sided zones as well as one-sided ones.}

To get the simplest polyhedron of this kind, we suppose that in addition to the five-membered and therefore one-sided zone
\[ABC,\quad BCD,\quad CDE,\quad DEA,\quad EAB \tag{\(Z\)}\]
it has a six-membered and thus two-sided zone (\(Z_1\)). One with just four members will not do, because that expresses a tetrahedron and therefore already encloses a space completely on its own.

To keep things as simple as possible, suppose further that (\(Z_1\)) and (\(Z\)) have two consecutive triangles in common, say \(BCD\) and \(CDE\). With this choice, and since \(BD\) and \(CE\) are the only sides of these two triangles still free, we put
\[BDC,\quad DCE,\quad CEF,\quad EFG,\quad FGB,\quad GBD \tag{\(Z_1\)}\]
which adds the four triangles
\[CEF,\quad EFG,\quad FGB,\quad GBD \tag{\(Y\)}\]
to the five triangles of (\(Z\)). The sides of the nine triangles (\(Z\)) and (\(Y\)) that are still free are
\[AC,\quad DA,\quad EB,\quad CF,\quad EG,\quad FB,\quad GD\]
and they form the heptagon \(ACFBEGD\). To complete the surface made up of these triangles into the surface of a polyhedron, we add the seven triangles
\[HAC,\quad HCF,\quad HFB,\quad HBE,\quad HEG,\quad HGD,\quad HDA \tag{\(X\)}\]
with \(H\) as their common apex and the sides of the heptagon as their opposite sides.

The resulting polyhedron, formed by the triangles (\(Z\)), (\(Y\)), and (\(X\)), thus has 16 faces, 8 vertices \(A\), \(B\), \(\ldots\), \(H\), and 24 edges, since the numbers of edges issuing from the vertices \(A\), \(B\), \(\ldots\), \(H\) are 5, 7, 6, 6, 7, 5, 5, 7 in that order. This polyhedron is probably among the simplest one-sided polyhedra that also have two-sided zones.''

\NFolio{MB2}{522}\Head{\HeadMark{NI-h1903}{II. Eulerian Polyhedra}II. Eulerian Polyhedra.}
\SecKey{NI-s3}§ 3. \Sp{Building a Triangular Polyhedron from Its Faces}. [\(\mathrm{D}_{9}\) pp. 169, 170, 192, 193.] ``Given a system of points \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) in space, suppose we want to construct an \emph{Euler}ian triangular polyhedron with these points as its vertices. We can proceed as follows:

1) Join three of the points, say \(A\), \(B\), \(C\), to form a triangle.

2) From one of the sides of the triangle \(ABC\), say \(AB\), and one of the remaining points, say \(D\), construct a second triangle \(ABD\).

3) Add a series of new triangles, either by

\(\alpha\)) joining a free side of one of the triangles already in place, that is, a side it has in common with none of the other triangles already in place, to one of the vertices not yet used (a \Sp{triangle of the first kind}), or

\(\beta\)) adding the missing third side to two free sides issuing from one and the same vertex (a \Sp{triangle of the second kind}).

By keeping on adding new triangles, whether by rule (\(\alpha\)) or by rule (\(\beta\)), we thus build a surface made up of triangles. The number of vertices on its perimeter goes up by 1 when we add a triangle of the first kind and down by 1 when we add a triangle of the second kind. So if we apply (\(\alpha\)) and (\(\beta\)) strictly in alternation, the vertex count on the perimeter, which starts out as the perimeter of the triangle \(ABC\) itself, will alternate between 3 and 4 and end at 3. But suppose we apply (\(\alpha\)) and (\(\beta\)) in any other order, and suppose \(n\) is the number of vertices on the perimeter after we have used all the points of the given system to form triangles. From then on we can use only rule (\(\beta\)), which brings the vertex count \(n\) down successively to \(n-1\), \(n-2\), \(\ldots\), and finally to 3. At the end, then, there are three free sides left, forming a triangle \(PQR\). Adding it completes the polyhedron.

Let \(p_1\) be the perimeter of the polyhedron's triangle \(ABC\), \(p_2\) the perimeter of the quadrilateral formed by adding a second triangle of the polyhedron adjoining \NFolio{MB2}{523}\(p_1\), \(p_3\) the perimeter of the pentagon (or possibly triangle) formed by adding another triangle of the polyhedron adjoining \(p_2\), and so on, and finally \(p_k\) the last perimeter, which is also the perimeter of the triangle \(PQR\). We can then imagine each of these perimeters passing into the next according to the law of continuity. Thus if \(\ldots FGIK\ldots\) represents the perimeter \(p_i\) and \(\ldots FGHIK\ldots\) represents the perimeter \(p_{i+1}\), all the perimeters in the continuous passage from \(p_i\) to \(p_{i+1}\) have the parts \(\ldots FG\) and \(IK\ldots\) in common with \(p_i\) and \(p_{i+1}\). The part between them, which on \(p_i\) goes straight from \(G\) to \(I\), gradually changes into the broken line \(GHI\) and in doing so generates the triangular face \(GHI\). It never leaves the triangular face \(GHI\), and no two of its forms share any points apart from \(G\) and \(I\). If we apply this to all the triangles added one by one to \(ABC\), \emph{a line that initially coincides with the perimeter of \(ABC\) will, while always remaining closed and never crossing itself, gradually change shape and sweep over the whole surface of the polyhedron except for the triangle \(PQR\).} But we can also use this same line to generate the triangles \(ABC\) and \(PQR\), and with them the whole surface of the polyhedron. To do so, start with the line infinitely small, say as an infinitely small circle somewhere in the face \(ABC\), and let it expand until it coincides with the perimeter \(p_1\) or \(ABC\). Once the line has become the perimeter of \(PQR\), let it contract more and more within the face \(PQR\) until it has become a point or an infinitely small circle somewhere in that face.

\emph{But this way of generating the surface of a polyhedron is the same as the way we can imagine generating the surface of a sphere}. A line lying on the sphere, returning into itself and at first enclosing an infinitely small part of the surface, changes according to the law of continuity so that it first expands while staying on the surface, and so that of any two successive forms of the line, neither ever crosses the other. For in this way it will later narrow again and finally, after sweeping over the entire surface of the sphere, become infinitely small and shrink to a point.

We can now bring the surface of a sphere into infinitely many different forms by changing the size and shape of its smallest elements, provided only that we do not separate any two elements that adjoined one another at the start. In other words, as we might put it, we suppose \NFolio{MB2}{524}that the surface can stretch and contract elastically. Each of these forms can be generated in the same way as the surface of the sphere, by a closed line that expands from a point and finally contracts to a point again. This is clear as soon as we imagine that, when we reshape the surface, none of the various positions of the line that generates the surface of the sphere is lost. Each still goes through the same elements of the reshaped surface as on the surface of the sphere.

\emph{Conversely, too, a surface that can be generated in this way, and in particular any surface of a polyhedron formed by applying rules (\(\alpha\)) and (\(\beta\)) alone, will be closed everywhere and, assuming it is elastic, can also be changed into the surface of a sphere.}''

For this reason these polyhedra can also be called \Sp{sphere-like polyhedra}\Fn{The method given above for constructing a polyhedron by joining its faces in succession was Möbius's starting point for investigating the elementary relationship of surfaces. As explained in more detail in \Go{en-NI-s9}{§ 9}, showing that a polyhedron formed with the aid of rules (\(\alpha\)) and (\(\beta\)) is generated in the same way as the surface of a sphere by an expanding closed line led Möbius to apply this way of generating a surface to other surfaces as well, and to look more closely at the shape of the remaining piece of surface, which the curve ultimately encloses and which for the sphere is an infinitely small circle. R.}.

\SecKey{NI-s4}§ 4. \Sp{Proof of Euler's Relation for Sphere-Like Triangular Polyhedra}. [\(\mathrm{D}_{9}\) pp. 192, 217.] ``Adding a triangle of the first kind increases by 1 the number \(n\) of vertices on the perimeter of the surface formed by adding triangles to the starting triangle \(ABC\) according to rules (\(\alpha\)) and (\(\beta\)). Adding a triangle of the second kind decreases that number by 1. So if we have added to the triangle \(ABC\), whose perimeter has 3 vertices, \(p\) triangles of the first kind and \(q\) triangles of the second kind, then
\[n=3+p-q.\]

In the end the perimeter comes down to a triangle \(PQR\), and so \(n\) to 3. Thus in the end
\[3=3+p-q\]
so \(p=q\). It follows that among the \(F-2\) triangles we have to add by rules (\(\alpha\)) and (\(\beta\)) (these are all \(F\) \NFolio{MB2}{525}faces of the polyhedron except \(ABC\) and \(PQR\)), there must be just as many of the first kind as of the second, namely \(\frac{1}{2}F-1\) of each kind. But the number of triangles of the first kind is also the number \(E\) of all the vertices of the polyhedron less the first three \(A\), \(B\), \(C\), that is, \(=E-3\). We therefore have the equation
\[\frac{1}{2}F-1=E-3\]
or
\[\EqKey{en-eq-1917-1}F=2E-4. \tag{1}\]
Together with
\[\EqKey{en-eq-1917-2}2K=3F, \tag{2}\]
this gives Euler's equation at once. For if we write \Go{en-eq-1917-1}{(1)} in the form
\[E+F=3E-4\]
and add \Go{en-eq-1917-2}{(2)} to it, we get
\[E+F+2K=3(E+F)-4\]
and from this Euler's relation
\[K=E+F-2.\]

The main value of this proof is that it shows very simply which triangular polyhedra are exceptions to Euler's formula. The exception occurs when we have joined several triangles of the polyhedron into an open surface bounded by just one perimeter, and among the remaining triangles of the polyhedron there is neither one whose sides include two consecutive sides of the perimeter nor one that has a side on the perimeter and whose vertex opposite that side is a vertex of the polyhedron not yet used to form the surface.''

\SecKey{NI-s5}§ 5. \Sp{Nets of Triangular Polyhedra}. When all that matters about a polyhedron is how its faces and angles are situated and connected to one another, and their sizes are immaterial, we can use a projection method to good effect in drawing the polyhedron in the plane. Möbius explains it as follows [\(\mathrm{D}_{9}\) pp. 207, 210--212]:

``Imagine bringing the vertices of a polyhedron into a plane and using a line segment in the plane to join any two vertices that are joined by an edge of the polyhedron. We will call the plane figure that results a \Sp{net of the polyhedron}. This lets us identify its vertices and edges in the plane, as well as the faces \NFolio{MB2}{526}of the polyhedron. But such a drawing does not always make it easy to tell which polygons of the net are faces of the polyhedron and which are not. For example, from the accompanying net of a triangular polyhedron \(ABCDE\) with five vertices (cf. \Go{en-fig-MB2_526.5}{Fig. 5}), we cannot tell at a glance that the triangle \(ABC\) cannot be a face of the polyhedron. In the case of a sphere-like polyhedron, however, we can avoid this drawback by constructing the net so that no two faces of the polyhedron overlap, and hence no two edges in the net cross between their endpoints. It will be enough to show this remarkable property of sphere-like polyhedra here for triangular polyhedra alone. And it is quite simple to prove as follows that an Eulerian triangular polyhedron can be constructed in a plane in this way:

\Figs{\OneFig{MB2_526.5}{5}}
1) Suppose the vertices of the polyhedron, given by the expressions for its faces, are labeled \(A\), \(B\), \(C\), \(\ldots\), and that \(ABC\) is one of its triangles. Construct this triangle.

2) The vertex \(A\) of the polyhedron has either three or more edges. If it has just three, so that only one edge, say \(AD\), comes in addition to the edges \(AB\) and \(AC\), choose \(D\) anywhere inside the triangle \(ABC\) and draw the edges \(AD\), \(BD\), \(DC\). Then \(ABD\) and \(ACD\) are triangles of the polyhedron, and all its other triangles are contained within the triangle \(BCD\). But it may be that \(BCD\) is itself a triangle of the polyhedron. In that case the polyhedron is the tetrahedron \(ABCD\), and the construction is finished. If \(BCD\) is not a face of the polyhedron, proceed with this triangle just as with \(ABC\) itself.

3) Suppose \(A\) is a vertex with four or more edges, say five, and the five edges in cyclic order are \(AB\), \(AD\), \(AE\), \(AF\), \(AC\). (Here \(AB\) and \(AC\) are two consecutive edges in the cyclic order because of the polyhedron's triangle \(ABC\).) Then within the triangular region \(ABC\) draw a curve from \(B\) to \(C\) that always turns its concave side toward the straight line \(BC\) and so does not cross itself, but is otherwise arbitrary. Place the points \(D\), \(E\), \(F\) (cf. \Go{en-fig-MB2_527.6}{Fig. 6}) along it in that \NFolio{MB2}{527}order, and draw the edges \(AD\), \(AE\), \(AF\), \(BD\), \(DE\), \(EF\), \(FC\). Then the separate triangles \(ABD\), \(ADE\), \(AEF\), \(AFC\) lying next to one another are triangles of the polyhedron, and all the others are contained within the pentagon \(BDEFC\), whose angles are all convex and whose perimeter does not cross itself.

4) Now it may be that two consecutive sides of this pentagon, say \(CB\) and \(BD\), are two edges of a triangle of the polyhedron. Then \(DC\) is its third side and only the quadrilateral \(CDEF\) remains to be filled in. It could also happen that two consecutive sides of this quadrilateral, say \(DC\) and \(CF\), are edges of a triangle of the polyhedron. After drawing the edge \(DF\) we would then still have to fill in the triangle \(DEF\), unless it is itself a triangle of the polyhedron, in which case the construction is finished.

\Figs{\OneFig{MB2_527.6}{6}}
5) In general, it is clear that if \(A\) is a vertex with \(n\) edges, we must construct on \(BC\) as base an \(n\)-gon that does not cross itself, with all its angles convex and its remaining vertices inside the region \(ABC\). We must then join its \(n-2\) vertices not yet joined to \(A\) to \(A\), giving \(n-1\) triangles of the polyhedron lying in \(ABC\). If three consecutive vertices of this \(n\)-gon are the vertices of a triangle of the polyhedron, we then draw the third side of this triangle and thus reduce the \(n\)-gon to an \((n-1)\)-gon. Likewise, if three consecutive vertices of the latter belong to a triangle of the polyhedron, we reduce it to an \((n-2)\)-gon, and so on. If no further reduction is possible after \(m\) such reductions, the triangle \(ABC\) has been divided into \(n-1+m\) triangles of the polyhedron and an \((n-m)\)-gon whose angles are all convex and whose perimeter does not cross itself. No two of these \(n-1+m\) faces, however, share any portion of their area. The operation is finished if \(n-m=3\) and this triangle is a triangle of the polyhedron.

\Figs{\OneFig{MB2_527.7}{7}}
6) If these two conditions do not both hold, there are edges of the polyhedron not yet accounted for issuing from each vertex of the \((n-m)\)-gon. Let \(G\), \(H\), \(I\) (cf. \Go{en-fig-MB2_527.7}{Fig. 7}) be three consecutive \NFolio{MB2}{528}vertices of this \((n-m)\)-gon, and \(n'\) the number of new edges \(HK\), \(HL\), \(HM\), \(\ldots\) issuing from \(H\). This adds \(n'+1\) new triangles \(GHK\), \(KHL\), \(LHM\), \(\ldots\) to the \(n-1+m\) triangles of the polyhedron already in place, and the former \((n-m)\)-gon becomes an \((n-m+n'-1)\)-gon \(\ldots GKLM\ldots I\ldots\). Now none of the \(n'+1\) new triangles of the polyhedron should overlap any of the others or any of the previous \(n+m-1\), and it should be possible to carry on the construction in the same way whenever necessary. So we must choose the \(n'\) points \(K\), \(L\), \(M\), \(\ldots\) inside the triangle \(GHI\) in such a way that the \((n'+2)\)-gon \(GKLM\ldots I\), like the pentagon \(BDEFC\) above, does not cross itself and has all its angles convex. The same is then true of the \((n-m+n'-1)\)-gon \(\ldots GKLM\ldots I\ldots\).

7) Now if two consecutive sides of it, say \(GK\) and \(KL\), are edges of a triangle of the polyhedron, or, as we could also put it, if no new edge issues from the vertex \(K\) of the \((n-m+n'-1)\)-gon, draw \(GL\) and so reduce the \((n-m+n'-1)\)-gon to an \((n-m+n'-2)\)-gon. (Only at the vertices \(G\), \(K\), \(L\), \(\ldots\), \(I\) can it happen that no new edge issues. From the remaining vertices, those after \(I\) up to and including the last before \(G\), new edges certainly issue, because of the reductions made in step 5.) It may likewise be possible to reduce the latter polygon to an \((n-m+n'-3)\)-gon, and finally get an \((n-m+n'-1-m')\)-gon, where \(m'\) is the number of all these reductions.

8) This polygon whose sides do not cross and whose angles are all convex is then what remains of the triangular region \(ABC\). The rest of the region consists entirely of triangles of the polyhedron lying next to one another. The construction is finished if this polygon is itself a triangle of the polyhedron, the only one still left. Otherwise, treat this polygon just as we treated the \((n-m)\)-gon in 6) and 7), and continue until we have used all the triangles of the polyhedron. For the last \((n-m+n'-1-m'+n''-1-m''+\ldots)\)-gon that comes out of this process must be a triangle, the only one still to add. For if this polygon were a quadrilateral or a pentagon, and so on, each edge of the polyhedron that was a side of this quadrilateral, pentagon, \(\ldots\) would have just one triangle bordering it instead of two, which is contrary to the nature of a triangular polyhedron.''

Möbius illustrates the foregoing by constructing two triangular polyhedra with eight vertices (cf. \Go{en-fig-MB2_529.8}{Fig. 8} and \Go{en-fig-MB2_529.9}{Fig. 9}), given by the system of expressions for their faces. Using a notation that is easy \NFolio{MB2}{529}to follow, we can show how these triangular polyhedra are built up as follows:
\[\text{»}\Pi_1=\left\{\begin{array}{llllll} ABC, & BAD, & ACF, & DAF, & CBE, & BDE, \\ EDG, & GDF, & HCE, & HEG, & HGF, & HFC \end{array}\right\}.\]
\[\begin{aligned} &\text{1) }ABC, \\ &\text{2) }ABC-BAD-DAF-ACF=BDFC, \\ &\text{3) }BDFC-BDE-CBE=CEDF, \\ &\text{4) }CEDF-HCE-HFC=EDFH, \\ &\text{5) }EDFH-EDG-GDF=EGFH, \\ &\text{6) }EGFH-HEG=HGF, \\ &\text{7) }HGF. \end{aligned}\]
\[\Pi_2=\left\{\begin{array}{llllll} ABC, & BAD, & DAC, & CBE, & BDE, & DCF, \\ CEF, & EDG, & DFG, & FEH, & EGH, & HGF \end{array}\right\}.\]
\[\begin{aligned} &\text{1) }EDG, \\ &\text{2) }EDG-BDE-BAD-DAC-DCF-DFG \\ &\qquad\qquad=EBACFG, \\ &\text{3) }EBACFG-ABC=EBCFG, \\ &\text{4) }EBCFG-CBE=ECFG, \\ &\text{5) }ECFG-CEF=EFG, \\ &\text{6) }EFG-FEH-EGH=HGF, \\ &\text{7) }HGF.\text{«} \end{aligned}\]

\Figs{\OneFig{MB2_529.8}{8}}
\Figs{\OneFig{MB2_529.9}{9}}
\SecKey{NI-s6}§ 6. \Sp{Deriving Triangular Polyhedra with \((n+1)\) Vertices from Those with \(n\) Vertices}\Fn{The content of this section and of \Go{en-NI-s7}{§ 7}, insofar as it concerns deriving triangular polyhedra with 8 vertices from those with 7 vertices, agrees almost entirely with that of a paper by \Sp{Cayley}, ``\emph{On the \(\Delta\)-faced Polyacrons, in reference to the Problem of the Enumeration of Polyhedra}'', which he presented to the \emph{Literary and Philosophical Society of Manchester} on October 2, 1860, and which appeared in print in its Memoirs, 3rd series, vol. I, in 1862. Möbius's corresponding investigations undoubtedly date from 1858 and 1859. Möbius did, to be sure, later become acquainted with that paper by Cayley, as a loose sheet inserted in \(\mathrm{D}_{9}\) attests. It bears Cayley's drawings of the 14 triangular polyhedra with eight vertices, modified in several places by the method given in \Go{en-NI-s5}{§ 5}.}. [\(\mathrm{D}_{9}\) pp. 238, 144, 155.] If, as usual, \NFolio{MB2}{530}we let \(E\), \(F\), \(K\) stand for the numbers of vertices, faces, and edges of a polyhedron, and \(E_i\) for the number of its vertices with \(i\) edges, then the following equations hold:
\[\begin{aligned} E&=E_3+E_4+E_5+E_6+\ldots, \\ 2K&=3E_3+4E_4+5E_5+6E_6+\ldots. \end{aligned}\]
In particular, for a triangular polyhedron we have (\Go{en-NI-s4}{§ 4}) the relations
\[2E-F=4,\quad 2K=3F.\]

Eliminating the three quantities \(E\), \(F\), \(K\) from these four equations gives the following relation among the \(E_i\):
\[3E_3+2E_4+E_5=12+E_7+2E_8+3E_9+\ldots.\]

``From this equation we conclude:

1) \emph{Apart from the tetrahedron, which has four triangular faces and four vertices with three edges each, there are no other Eulerian triangular polyhedra all of whose vertices have three edges.}

2) \emph{There is no Eulerian triangular polyhedron that has no vertices with three, four, or five edges. Every polyhedron}\Fn{For brevity, in what follows we will always use polyhedron to mean a triangular polyhedron only.} \emph{that has no vertices with either three or four edges has at least 12 vertices with five edges.}

If, then, we can derive all the different forms of the polyhedra \(\Pi\) with \((n+1)\) vertices from the different forms of the polyhedra \(\Pi'\) with \(n\) vertices, which we take as known, we will be able to enumerate in succession all polyhedra with 5, 6, 7, \(\ldots\) vertices, since the series of polyhedra with four vertices is known in full and contains only the tetrahedron. \emph{By the second of the propositions above, however, it is enough to derive from the polyhedra \(\Pi'\) with \(n\) vertices}

1) \emph{the polyhedra \(\Pi\) with \((n+1)\) vertices, some of whose vertices have three edges,}

2) \emph{the polyhedra \(\Pi\) with \((n+1)\) vertices that have no vertices with three edges but do have vertices with four edges,}

3) \emph{the polyhedra \(\Pi\) with \((n+1)\) vertices that have no vertices with three or four edges but do have vertices with five edges, at least 12 of them.}

\NFolio{MB2}{531}Accordingly, we have the following three rules for generating all \(\Pi\) from the \(\Pi'\) that we take as known:

\(\alpha\)) If from a \(\Pi\) with one or more vertices with three edges we remove one such vertex together with its three edges, and join the three edges thus left free by a face, a \(\Pi'\) remains. Thus we get every \(\Pi\) with one or more vertices with three edges by attaching a tetrahedron \(LMNO\) to a triangular face \(LMN\) of a \(\Pi'\). Then \(O\) is the new vertex with three edges, and \(L\), \(M\), \(N\) are vertices of \(\Pi\) with \((\lambda+1)\), \((\mu+1)\), \((\nu+1)\) edges, respectively, if in \(\Pi'\) they had \(\lambda\), \(\mu\), \(\nu\) edges.

\(\beta\)) To generate all \(\Pi\) that are to have no vertices with three edges but are still to have vertices with four edges, first look among the \(\Pi'\) for those with no vertices with three edges. If \(KLM\) and \(LMN\) are two adjacent triangles of such a \(\Pi'\) (cf. \Go{en-fig-MB2_531.10}{Fig. 10}), we get a \(\Pi\) from it by removing the common edge \(LM\) and adding a new vertex \(O\) with the four edges \(KO\), \(LO\), \(MO\), \(NO\). If the vertices \(K\), \(L\), \(M\), \(N\) of \(\Pi'\) had \(\varkappa\), \(\lambda\), \(\mu\), \(\nu\) edges, respectively, in \(\Pi\) they have come to have \((\varkappa+1)\), \(\lambda\), \(\mu\), \((\nu+1)\) edges.

\Figs{\OneFig{MB2_531.10}{10}}
Then go on to the \(\Pi'\) that have just one vertex with three edges, take that vertex as \(K\) or \(N\), and proceed as before. Thus whichever of \(K\) or \(N\) is chosen will end up with four edges, as will \(O\), and the smallest number of edges at a vertex of \(\Pi\) will be \(=4\).

Finally, we can still use those \(\Pi'\) that have just two vertices with three edges, provided those vertices belong to two triangles adjoining one another along an edge and lie opposite that edge, like the vertices \(K\) and \(N\) of the triangles \(KLM\) and \(LMN\). Adding a vertex \(O\) then gives the vertices \(K\) and \(N\) four edges each, so that the polyhedron \(\Pi\) now has no vertices with three edges. We can also express this result as follows:

\emph{The necessary and sufficient condition for the existence of a \(\Pi\) whose vertices have at least four edges is the existence of a \(\Pi'\) in which the two noncoincident vertices \(K\) and \(N\) of two adjacent triangles \(KLM\) and \(LMN\) may have three edges, while all other vertices of \(\Pi'\) must have at least four edges.}

\(\gamma\)) Finally, to find the condition under which we can derive from a \NFolio{MB2}{532}\(\Pi'\) a \(\Pi\) whose vertices have at least five edges, consider the pentagon of edges \(LIKMN\) (cf. \Go{en-fig-MB2_532.11}{Fig. 11}), which also belongs to the generating \(\Pi'\) and results from removing one of the at least 12 vertices of \(\Pi\) with five edges. Then restore the faces \(LIK\), \(LKM\), and \(LMN\) of \(\Pi'\) by drawing the edges \(LK\) and \(LM\) from a vertex, say \(L\). Now if adding \(O\) to the pentagon of edges is to give every vertex of \(\Pi\) at least five edges, then in \(\Pi'\) the vertices \(I\) and \(N\) must have at least four edges, \(K\) and \(M\) at least five, and \(L\) at least six, while all other vertices of \(\Pi'\) must have at least five edges. It follows that:

\Figs{\OneFig{MB2_532.11}{11}}
\emph{The necessary and sufficient condition for the existence of a \(\Pi\) whose vertices have at least five edges is the existence of a \(\Pi'\) in which, for three triangles \(IKL\), \(KLM\), \(LMN\) that are consecutive faces at one and the same vertex \(L\), the two vertices \(I\) and \(N\) that do not belong to the common edges \(LK\) and \(LM\) have at least four edges, the vertex \(L\) common to the three triangles has at least six edges, and all other vertices of \(\Pi'\) have at least five edges.}''

\SecKey{NI-s7}§ 7. \Sp{Enumerating the Triangular Polyhedra with \(n\) Vertices [\(n=4\), 5, 6, 7, 8] by the Principle of Derivation Given in \Go{en-NI-s6}{§ 6}}. [\(\mathrm{D}_{9}\) pp. 145--151, 212--216.]

I. \emph{Polyhedra \(\Pi_4\) with Four Vertices}. This class contains only the tetrahedron, which we will take as given. From the following expressions for the polyhedron\Fn{Here and in what follows each polyhedron is represented in three ways, as in Möbius: \Sp{first} by the numbers of edges at its vertices, \Sp{second} by giving the number of its vertices with \(i\) edges, so that, for example, \(4e_3\) means that the polyhedron has 4 vertices with three edges, and finally \Sp{third} by the expressions for its faces. R.}
\[\left\{\begin{array}{cccc} A & B & C & D \\ 3 & 3 & 3 & 3 \end{array}\right\}=(4e_3)=(ABC,\quad CBD,\quad DBA,\quad DAC)\]
we can easily make a drawing of this polyhedron and the ones that follow by the method of \Go{en-NI-s5}{§ 5}.

II. \emph{Polyhedra \(\Pi_5\) with Five Vertices}. If by rule (\(\alpha\)) (cf. \Go{en-NI-s6}{§ 6}) we attach a new tetrahedron \(BCDE\) to one of the four equivalent triangles of the tetrahedron, say \(BCD\), we get the only polyhedron \(\Pi_5\) that exists: \NFolio{MB2}{533}\[\begin{gathered} \left\{\begin{array}{ccccc} A & B & C & D & E \\ 3 & 4 & 4 & 4 & 3 \end{array}\right\}=(2e_3,\quad 3e_4) \\ =(ABC,\quad DBA,\quad DAC,\quad DCE,\quad ECB,\quad EBD). \end{gathered}\]

Apart from this one there is no other \(\Pi_5\), in particular none with only vertices of four or more edges, since otherwise (cf. \Go{en-NI-s6}{§ 6}, \(\beta\), \(\gamma\)) \(\Pi_4\) would have to have at least two vertices that do not have three edges.

III. \emph{Polyhedra \(\Pi_6\) with Six Vertices}. We get a \(\Pi_6\) that has some vertices with three edges from \(\Pi_5\) by attaching a new tetrahedron \(CDEF\) to any one of its 6 equivalent triangles, say \(\left\{\begin{array}{ccc} C & D & E \\ 4 & 4 & 3 \end{array}\right\}\). This gives the vertices of that triangle 5, 5, and 4 edges, respectively. So there is only one form of \(\Pi_6\) that has vertices with three edges, namely:
\[\begin{gathered} \left\{\begin{array}{cccccc} A & B & C & D & E & F \\ 3 & 4 & 5 & 5 & 4 & 3 \end{array}\right\}=(2e_3,\quad 2e_4,\quad 2e_5) \\ =(ABC,\quad DBA,\quad DAC,\quad ECB,\quad EBD,\quad EDF,\quad FDC,\quad FCE). \end{gathered}\]

Likewise there is only one form of \(\Pi_6\) whose vertices have at least four edges. For \(\Pi_5\) consists of three pairs of adjacent triangles, and the only vertices with three edges in those pairs are those opposite the coincident edges in each pair. The conditions for applying rule (\(\beta\)) of \Go{en-NI-s6}{§ 6} are thus met. If we choose one of these pairs, say \(ACD\) and \(ECD\), remove the common edge \(CD\), and join \(A\), \(C\), \(D\), \(E\) to a sixth vertex \(F\), we get a \(\Pi_6\) with the following expression:
\[\begin{gathered} \left\{\begin{array}{cccccc} A & B & C & D & E & F \\ 4 & 4 & 4 & 4 & 4 & 4 \end{array}\right\}=(6e_4) \\ =(ABC,\quad DBA,\quad DAF,\quad FAC,\quad FCE,\quad FED,\quad ECB,\quad EBD). \end{gathered}\]

IV. \emph{Polyhedra \(\Pi_7\) with Seven Vertices}. The eight triangles of the polyhedron \((2e_3,\ 2e_4,\ 2e_5)\) are of three kinds. If we label triangles by the numbers of edges at their vertices, the three kinds are 445, 345, 355. We can choose the triangles \(EBD\), \(EDF\), \(FDC\) as their representatives. If we attach the tetrahedra \(EBDG\), \(EDFG\), and \(FDCG\) to these faces of \(\Pi_6\) according to \Go{en-NI-s6}{§ 6}, \(\alpha\), we get the following forms of \(\Pi_7\):
\[\EqKey{en-eq-1960-1}\begin{gathered} \left\{\begin{array}{ccccccc} A & B & C & D & E & F & G \\ 3 & 5 & 5 & 6 & 5 & 3 & 3 \end{array}\right\}=(3e_3,\quad 3e_5,\quad 1e_6) \\ =\left\{\begin{array}{lllll} ABC, & DBA, & DAC, & ECB, & BDG, \\ GDE, & BGE, & EDF, & FDC, & FCE \end{array}\right\}, \end{gathered} \tag{1}\]
\NFolio{MB2}{534}\[\EqKey{en-eq-1960-2}\begin{gathered} \left\{\begin{array}{ccccccc} A & B & C & D & E & F & G \\ 3 & 4 & 5 & 6 & 5 & 4 & 3 \end{array}\right\}=(2e_3,\quad 2e_4,\quad 2e_5,\quad 1e_6) \\ =\left\{\begin{array}{lllll} ABC, & DBA, & DAC, & ECB, & EBD, \\ EDG, & GDF, & GFE, & FDC, & FCE \end{array}\right\}, \end{gathered} \tag{2}\]
\[\EqKey{en-eq-1960-3}\begin{gathered} \left\{\begin{array}{ccccccc} A & B & C & D & E & F & G \\ 3 & 4 & 6 & 6 & 4 & 4 & 3 \end{array}\right\}=(2e_3,\quad 3e_4,\quad 2e_6) \\ =\left\{\begin{array}{lllll} ABC, & DBA, & DAC, & ECB, & EBD, \\ EDF, & FDG, & GDC, & GCF, & FCE \end{array}\right\}. \end{gathered} \tag{3}\]

We get a fourth form of \(\Pi_7\) with vertices with three edges by using the second \(\Pi_6\). Attaching the tetrahedron \(FEDG\) to the triangle \(FED\) of \((6e_4)\) gives
\[\EqKey{en-eq-1961-4}\begin{gathered} \left\{\begin{array}{ccccccc} A & B & C & D & E & F & G \\ 4 & 4 & 4 & 5 & 5 & 5 & 3 \end{array}\right\}=(1e_3,\quad 3e_4,\quad 3e_5) \\ =\left\{\begin{array}{lllll} ABC, & DBA, & DAF, & FAC, & FCE, \\ FEG, & GED, & GDF, & ECB, & EBD \end{array}\right\}. \end{gathered} \tag{4}\]

It remains to use rule (\(\beta\)) to determine which \(\Pi_7\) have no vertices with three edges. We can use both forms of \(\Pi_6\) for this. When we use the form \((2e_3,\ 2e_4,\ 2e_5)\), we must choose the quadrilateral of edges in which the two vertices \(A\) and \(F\) with three edges are opposite one another, namely \(ACFD\). We then get
\[\EqKey{en-eq-1962-5}\begin{gathered} \left\{\begin{array}{ccccccc} A & B & C & D & E & F & G \\ 4 & 4 & 5 & 5 & 4 & 4 & 4 \end{array}\right\}=(5e_4,\quad 2e_5) \\ =\left\{\begin{array}{lllll} ABC, & DBA, & DAG, & GAC, & GCF, \\ GFD, & ECB, & EBD, & EDF, & FCE \end{array}\right\}. \end{gathered} \tag{5}\]
But if we use the other form of \(\Pi_6\), namely \((6e_4)\), we can choose any quadrilateral of edges we like. If, for example, we take \(ADEF\) as the base for the new vertex \(G\) with four edges, we get:
\[\EqKey{en-eq-1962-5S}\begin{gathered} \left\{\begin{array}{ccccccc} A & B & C & D & E & F & G \\ 5 & 4 & 4 & 4 & 5 & 4 & 4 \end{array}\right\}=(5e_4,\quad 2e_5) \\ =\left\{\begin{array}{lllll} ABC, & DBA, & DAG, & GAF, & GFE, \\ GED, & FAC, & FCE, & ECB, & EBD \end{array}\right\}. \end{gathered} \tag{5*}\]

But the two polyhedra with seven vertices, \Go{en-eq-1962-5}{(5)} and \Go{en-eq-1962-5S}{(5*)}, are of the same kind, for one turns into the other when we replace \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), \(G\) in order by \(C\), \(B\), \(A\), \(E\), \(D\), \(G\), \(F\).

V. \emph{Polyhedra \(\Pi_8\) with Eight Vertices}. The first of the polyhedra \(\Pi_7\) with seven vertices has triangles of three kinds, namely 355, 356, 555. So if we choose for applying rule (\(\alpha\)), \NFolio{MB2}{535}in order, the triangles \(BGE\), \(GDE\), \(ECB\), and attach the tetrahedra \(BGEH\), \(GDEH\), \(ECBH\) to them respectively, we find the following forms of \(\Pi_8\):
\[\EqKey{en-eq-1964-1}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 6 & 5 & 6 & 6 & 3 & 4 & 3 \end{array}\right\}=(3e_3,\quad 1e_4,\quad 1e_5,\quad 3e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & BDG, & GDE, \\ GEH, & HEB, & HBG, & EDF, & FDC, & FCE \end{array}\right\}, \end{gathered} \tag{1}\]
\[\EqKey{en-eq-1964-2}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 5 & 5 & 7 & 6 & 3 & 4 & 3 \end{array}\right\}=(3e_3,\quad 1e_4,\quad 2e_5,\quad 1e_6,\quad 1e_7) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & BDG, & GDH, \\ GHE, & EHD, & BGE, & EDF, & FDC, & FCE \end{array}\right\}, \end{gathered} \tag{2}\]
\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 6 & 6 & 6 & 6 & 3 & 3 & 3 \end{array}\right\}=(4e_3,\quad 4e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & CBH, & HBE, & HEC, \\ BDG, & GDE, & BGE, & EDF, & FDC, & FCE \end{array}\right\}. \end{gathered} \tag{3}\]

The five kinds of triangles of the second \(\Pi_7\), namely 345, 346, 356, 455, and 456, give rise to five \(\Pi_8\) that have vertices with three edges. Attaching the tetrahedra \(GFEH\), \(GDFH\), \(EDGH\), \(FCEH\), \(FDCH\) in turn gives the following \(\Pi_8\):
\[\EqKey{en-eq-1965-4}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 4 & 5 & 6 & 6 & 5 & 4 & 3 \end{array}\right\}=(2e_3,\quad 2e_4,\quad 2e_5,\quad 2e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & EBD, & EDG, \\ GDF, & GFH, & HFE, & HEG, & FDC, & FCE \end{array}\right\}, \end{gathered} \tag{4}\]
\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 4 & 5 & 7 & 5 & 5 & 4 & 3 \end{array}\right\}=(2e_3,\quad 2e_4,\quad 3e_5,\quad 1e_7) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & EBD, & EDG, \\ GDH, & HDF, & HFG, & GFE, & FDC, & FCE \end{array}\right\}, \end{gathered} \tag{5}\]
\[\EqKey{en-eq-1965-6}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 4 & 5 & 7 & 6 & 4 & 4 & 3 \end{array}\right\}=(2e_3,\quad 3e_4,\quad 1e_5,\quad 1e_6,\quad 1e_7) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & EBD, & EDH, \\ HDG, & HGE, & GDF, & GFE, & FDC, & FCE \end{array}\right\}, \end{gathered} \tag{6}\]
\[\EqKey{en-eq-1965-1S}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 4 & 6 & 6 & 6 & 5 & 3 & 3 \end{array}\right\}=(3e_3,\quad 1e_4,\quad 1e_5,\quad 3e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & EBD, & EDG, \\ GDF, & GFE, & FDC, & FCH, & HCE, & HEF \end{array}\right\}, \end{gathered} \tag{1*}\]
\NFolio{MB2}{536}\[\EqKey{en-eq-1965-2S}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 4 & 6 & 7 & 5 & 5 & 3 & 3 \end{array}\right\}=(3e_3,\quad 1e_4,\quad 2e_5,\quad 1e_6,\quad 1e_7) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & EBD, & EDG, \\ GDF, & GFE, & FDH, & HDC, & HCF, & FCE \end{array}\right\}. \end{gathered} \tag{2*}\]

The two forms \Go{en-eq-1965-1S}{(1*)} and \Go{en-eq-1965-2S}{(2*)}, however, are identical with forms \Go{en-eq-1964-1}{(1)} and \Go{en-eq-1964-2}{(2)}, respectively. For if in \Go{en-eq-1965-1S}{(1*)} we replace the letters \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), \(G\), \(H\) in order by \(H\), \(G\), \(E\), \(B\), \(D\), \(C\), \(A\), \(F\), we get expression \Go{en-eq-1964-1}{(1)}. Likewise expression \Go{en-eq-1965-2S}{(2*)} becomes expression \Go{en-eq-1964-2}{(2)} if we substitute for the letters \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), \(G\), \(H\) the letters \(H\), \(G\), \(E\), \(D\), \(B\), \(C\), \(A\), \(F\).

The polyhedron \(\Pi_7\) labeled \Go{en-eq-1960-3}{(3)} has triangles of three kinds: 346, 366, 446. So if we choose the triangles \(FDG\), \(GDC\), \(EDF\) for applying rule (\(\alpha\)), we get the following \(\Pi_8\):
\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 4 & 6 & 7 & 4 & 5 & 4 & 3 \end{array}\right\}=(2e_3,\quad 3e_4,\quad 1e_5,\quad 1e_6,\quad 1e_7) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & EBD, & EDF, \\ FDH, & HDG, & HGF, & GDC, & GCF, & FCE \end{array}\right\}, \end{gathered} \tag{6*}\]
This polyhedron becomes \Go{en-eq-1965-6}{(6)} if we replace \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), \(G\), \(H\) by \(H\), \(G\), \(E\), \(D\), \(F\), \(C\), \(B\), \(A\). We also get:
\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 4 & 7 & 7 & 4 & 4 & 4 & 3 \end{array}\right\}=(2e_3,\quad 4e_4,\quad 2e_7) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & EBD, & EDF, \\ FDG, & GDH, & HDC, & HCG, & GCF, & FCE \end{array}\right\}, \end{gathered} \tag{7}\]
\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 3 & 4 & 6 & 7 & 5 & 5 & 3 & 3 \end{array}\right\}=(3e_3,\quad 1e_4,\quad 2e_5,\quad 1e_6,\quad 1e_7) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAC, & ECB, & EBD, & EDH, \\ HDF, & HFE, & FDG, & GDC, & GCF, & FCE \end{array}\right\}. \end{gathered} \tag{2**}\]

This last polyhedron is identical with \Go{en-eq-1964-2}{(2)}, as we see by replacing \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), \(G\), \(H\) by \(H\), \(G\), \(E\), \(D\), \(B\), \(C\), \(F\), \(A\).

Attaching tetrahedra to the faces \(FEG\) (355), \(ABC\) (444), \(DAF\) (455), \(ECB\) (445) of the polyhedron with seven vertices \Go{en-eq-1961-4}{(4)} gives the following forms of \(\Pi_8\):
\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 4 & 4 & 4 & 5 & 6 & 6 & 4 & 3 \end{array}\right\}=(1e_3,\quad 4e_4,\quad 1e_5,\quad 2e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAF, & FAC, & FCE, & FEH, \\ HEG, & HGF, & GED, & GDF, & ECB, & EBD \end{array}\right\}, \end{gathered} \tag{8}\]
\NFolio{MB2}{537}\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 5 & 5 & 5 & 5 & 5 & 5 & 3 & 3 \end{array}\right\}=(2e_3,\quad 6e_5) \\ =\left\{\begin{array}{llllll} ABH, & HBC, & HCA, & DBA, & DAF, & FAC, \\ FCE, & FEG, & GED, & GDF, & ECB, & EBD \end{array}\right\}, \end{gathered} \tag{9}\]
\[\EqKey{en-eq-1969-10}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 5 & 4 & 4 & 6 & 5 & 6 & 3 & 3 \end{array}\right\}=(2e_3,\quad 2e_4,\quad 2e_5,\quad 2e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAH, & HAF, & HFD, & FAC, \\ FCE, & FEG, & GED, & GDF, & ECB, & EBD \end{array}\right\}, \end{gathered} \tag{10}\]
\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 4 & 5 & 5 & 5 & 6 & 5 & 3 & 3 \end{array}\right\}=(2e_3,\quad 1e_4,\quad 4e_5,\quad 1e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAF, & FAC, & FCE, & FEG, \\ GED, & GDF, & ECH, & HCB, & HBE, & EBD \end{array}\right\}. \end{gathered} \tag{11}\]

Now although \Go{en-eq-1969-10}{(10)} has the same expression as \Go{en-eq-1965-4}{(4)}, the two polyhedra are nevertheless different. This already follows, as we can also see from the accompanying figures, from the fact that removing the two tetrahedra \(DEFG\) and \(ADFH\) from \Go{en-eq-1969-10}{(10)} (cf. \Go{en-fig-MB2_537.12}{Fig. 12}) leaves a \(\Pi_6\) with expression \((6e_4)\), whereas removing the two tetrahedra \(ABCD\) and \(EFGH\) from \Go{en-eq-1965-4}{(4)} (cf. \Go{en-fig-MB2_537.13}{Fig. 13}) gives the other of the two forms of \(\Pi_6\), namely \((2e_3,\ 2e_4,\ 2e_5)\).

\Figs{\OneFig{MB2_537.12}{12}}
\Figs{\OneFig{MB2_537.13}{13}}
Finally, to get polyhedra with eight vertices that include vertices with three edges, we still have to use the polyhedron with seven vertices \Go{en-eq-1962-5}{(5)}. All its faces are equivalent, with the expression 445. Attaching a tetrahedron to one of them, say \(FCE\), gives
\[\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 4 & 4 & 6 & 5 & 5 & 5 & 4 & 3 \end{array}\right\}=(1e_3,\quad 3e_4,\quad 3e_5,\quad 1e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAG, & GAC, & GCF, & GFD, \\ ECB, & EBD, & EDF, & EFH, & HFC, & HCE \end{array}\right\}. \end{gathered} \tag{12}\]

\NFolio{MB2}{538}Next come the polyhedra with eight vertices that have no vertices with three edges. Neither form \Go{en-eq-1960-1}{(1)} nor form \Go{en-eq-1960-2}{(2)} of the polyhedra with seven vertices meets the conditions for forming such a polyhedron. But we can construct the body we want from \Go{en-eq-1960-3}{(3)} by applying rule (\(\beta\)) to the quadrilateral of edges \(ACGD\) (3636). We then get
\[\EqKey{en-eq-1974-13}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 4 & 4 & 6 & 6 & 4 & 4 & 4 & 4 \end{array}\right\}=(6e_4,\quad 2e_6) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAH, & HAC, & HCG, & HGD, \\ ECB, & EBD, & EDF, & FDG, & GCF, & FCE \end{array}\right\}. \end{gathered} \tag{13}\]

The fourth form of \(\Pi_7\) gives a second polyhedron \(\Pi_8\) with no vertices with three edges if we apply rule (\(\beta\)) to one of the three equivalent quadrilaterals of edges 3545, say \(GECF\). This gives
\[\EqKey{en-eq-1975-14}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 4 & 4 & 5 & 5 & 5 & 5 & 4 & 4 \end{array}\right\}=(4e_4,\quad 4e_5) \\ =\left\{\begin{array}{llllll} ABC, & DBA, & DAF, & FAC, & FCH, & HCE, \\ HEG, & HGF, & GED, & GDF, & ECB, & EBD \end{array}\right\}. \end{gathered} \tag{14}\]

Finally, we can use the fifth form of the \(\Pi_7\) to form a \(\Pi_8\) with no vertices with three edges. It offers two different kinds of quadrilaterals of edges. If we apply rule (\(\beta\)) in one case to the quadrilateral of edges \(ADBC\) (4545) and in the other to the quadrilateral of edges \(ABEC\) (4445), we get the following \(\Pi_8\):
\[\EqKey{en-eq-1976-13S}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 4 & 4 & 6 & 6 & 4 & 4 & 4 & 4 \end{array}\right\}=(6e_4,\quad 2e_6) \\ =\left\{\begin{array}{llllll} DBH, & HBC, & HCA, & HAD, & DAG, & GAC, \\ GCF, & GFD, & ECB, & EBD, & EDF, & FCE \end{array}\right\}, \end{gathered} \tag{13*}\]
\[\EqKey{en-eq-1976-14S}\begin{gathered} \left\{\begin{array}{cccccccc} A & B & C & D & E & F & G & H \\ 5 & 4 & 5 & 5 & 5 & 4 & 4 & 4 \end{array}\right\}=(4e_4,\quad 4e_5) \\ =\left\{\begin{array}{llllll} ABH, & AHC, & CHE, & EHB, & DBA, & DAG, \\ GAC, & GCF, & GFD, & EBD, & EDF, & FCE \end{array}\right\}. \end{gathered} \tag{14*}\]

But polyhedron \Go{en-eq-1976-13S}{(13*)} is identical with \Go{en-eq-1974-13}{(13)} and \Go{en-eq-1976-14S}{(14*)} with \Go{en-eq-1975-14}{(14)}, as we see at once if in \Go{en-eq-1976-13S}{(13*)} we replace the letters \(A\), \(H\) by \(H\), \(A\), and in \Go{en-eq-1976-14S}{(14*)} the letters \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), \(G\), \(H\) by \(E\), \(H\), \(D\), \(C\), \(F\), \(A\), \(B\), \(G\) in that order.

Now there can be no \(\Pi_8\) with no vertices of either three or four edges, because such a polyhedron has at least 12 vertices with five edges. So there are no more than the 14 triangular polyhedra with eight vertices generated above.

\ShortRule
\NFolio{MB2}{539}\Head{\HeadMark{NI-h1980}{III. Surfaces and Polyhedra of Higher Classes}III. Surfaces and Polyhedra of Higher Classes.}
\SecKey{NI-s8}§ 8. \Sp{General Remarks on Surfaces of Higher Classes}. The proof that every surface can be represented as the sum of two fundamental forms bounded by the same lines (Elementarverw., \Go{en-19-s13}{§§ 13} and \Go{en-19-s14}{14}), and the classification of surfaces based on it (Elementarverw., \Go{en-19-s15}{§ 15}), rest essentially on a proposition obtained directly by inspection: two fundamental forms with arbitrarily many boundary curves make up a single fundamental form if they have one and only one boundary curve in common but share no part of their surfaces (Elementarverw., \Go{en-19-s12}{§ 12}).

[\(\mathrm{D}_{11}\) p. 70.] ``\emph{Two fundamental forms that have two or more boundary curves in common, on the other hand, do indeed also form a surface bounded by the remaining boundary curves of the two fundamental forms, but this surface is not a fundamental form.} For example, we cannot set \((ab)+(abc)\) \(=(c)\). For let \(x\) be a closed line drawn on \((ab)\) (cf. \Go{en-fig-MB2_539.14}{Fig. 14}), with \(a\) and \(b\) on different sides of it, so that
\[(ab)=(ax)+(xb).\]
Now let \(P\) be any point of the surface \((ax)\), and \(Q\) any point of \((bx)\), so that \(P\) and \(Q\) are two points in \((ab)\) on different sides of \(x\). Then on the surface composed of \((ab)\) and \((abc)\) and enclosed by \(c\) alone, which we will call \(\gamma\), we can get from \(P\) to \(Q\) without crossing \(x\). Starting from \(P\) in \((ax)\), we pass through \(a\) into \((abc)\), then through \(b\) and continue on our way in \((bx)\) until we reach \(Q\). But this would be impossible if \(\gamma=(c)\), that is, if \(\gamma\) were a fundamental form of the first class. For in such a form, two of its points \(P\) and \(Q\) that lie on different sides of a closed line \(x\) drawn in it can be joined only by a line that also crosses the curve \(x\).

\Figs{\OneFig{MB2_539.14}{14}}
We might also note here that the one-sided surface considered in \Go{en-NI-s1}{§ 1}, bounded by just one line \(a\), is no more a fundamental form. For if \(P\) and \(Q\) are two points of \(a\), then, if the surface were a fundamental form and hence of the first class, every line drawn on it from \(P\) to \(Q\) would divide it into two \NFolio{MB2}{540}parts. But if it is a one-sided surface, we can draw on it from \(P\) to \(Q\) both lines that divide it into two parts and lines that do not, just as a line from a point on \(a\) to one on \(b\) does not divide the fundamental form \((ab)\) into two parts.''

\SecKey{NI-s9}§ 9. [\(\mathrm{D}_{11}\) pp. 75--77, cf. also \(\mathrm{D}_{9}\) pp. 197 and 198.] ``We can always imagine a closed surface of any class generated by a closed line that initially encloses a region infinitely small in every dimension somewhere on the surface, and changes shape according to the law of continuity in such a way that any two successive positions of the line do not intersect, but enclose an infinitely narrow ring that is added as a new element to the part of the surface already swept over.

Now if the surface is of the first class, it is immediately clear that the generating line, which at first keeps growing larger, keeps growing smaller toward the end and finally becomes infinitely small. This is what happens, for example, when a circle that always remains parallel to itself generates the surface of a sphere (cf. \Go{en-NI-s3}{§ 3}).

\emph{It is different with surfaces of higher classes. Here the infinitely small part of the surface that remains is made up of two or more infinitely narrow rings and strips.}

To show this just for a surface of the second class, an ordinary \Sp{ring surface}, let \(AFEA\) and \(BCDB\) (cf. \Go{en-fig-MB2_540.15}{Figs. 15}, \Go{en-fig-MB2_540.16}{16}) be the two closed lines that divide such a surface into two fundamental forms. Imagining these lines to lie in a horizontal plane, let one fundamental form \(\alpha\) lie above the ring they enclose in the plane, and the other \(\beta\) below it. Now suppose \(AE\) and \NFolio{MB2}{541}\(BD\) are two elements of these lines, and we draw on \(\alpha\) two lines infinitely close to one another that do not intersect, one from \(A\) to \(B\) and one from \(E\) to \(D\). Then an infinitely small closed line \(i\) lying somewhere on \(\alpha\) can gradually expand into the closed line \(ABCDEFA\), so that the expanding line \(i\) sweeps over the fundamental form \(\alpha\) except for the infinitely narrow strip \(ABDE\) that remains. For the lines \(AB\) and \(DE\) cannot close up to meet each other, since two successive positions of the generating line are to have no part in common.

\Figs{\OneFig{MB2_540.15}{15}}
\Figs{\OneFig{MB2_540.16}{16}}
Now let the part \(BCD\) of the closed line \(AB\ldots FA\) sweep over the lower fundamental form \(\beta\) as far as it can. This part then extends into the closed line \(BCDGHI\) in such a way that there still remain of \(\beta\) the infinitely narrow strip \(BIGD\) and the infinitely narrow ring bounded by \(IHG\) and by the boundary curve \(AFE\) of the part of the surface already swept over in \(\alpha\).

Finally, to make things simpler, suppose that, as in \Go{en-fig-MB2_540.16}{Fig. 16}, the points \(I\) and \(G\) are infinitely close to the points \(A\) and \(E\). Then the two strips \(ABDE\) in \(\alpha\) and \(BIGD\) in \(\beta\) join to form a second ring. The part of the whole surface \(\alpha+\beta\) left by the expanding line \(i\) is therefore a system of two infinitely narrow rings joined to one another and bounded by only one line, the expanded \(i\).

We can easily visualize such a \emph{double ring} by cutting a sheet of paper into the shape of a cross and then joining the ends \(FH\) and \(F'H'\) of one pair of opposite arms, say above the original plane of the cross, and the ends \(BD\) and \(B'D'\) of the other pair below that plane (cf. \Go{en-fig-MB2_541.17}{Fig. 17}).

\Figs{\OneFig{MB2_541.17}{17}}
This surface, bounded by a single line \(A\overline{BB'}I\overline{HH'}G\overline{D'D}E\overline{F'F}A\), has a further remarkable property\Fn{In \(\mathrm{D}_{11}\), p. 77, we find the following remark about it: ``From an oral communication by \Sp{Gauss}. I do not know what led G. to consider this surface.''}. Given any four consecutive points \(P\), \(Q\), \(R\), \(S\) on its perimeter, we can join the first to the third and the second to the \NFolio{MB2}{542}fourth by two lines \(P\overline{TT'}R\) and \(Q\overline{UU'}S\) that lie in the surface itself and yet do not intersect, as they always would if the surface were a fundamental form of the first class.''

\SecKey{NI-s10}§ 10. \Sp{Decomposing a Closed Surface into Fundamental Forms of the First Class}. [Prize essay, § 56.] ``Besides decomposing a closed surface into fundamental forms of the first three classes by closed lines no two of which have any part in common, we can always decompose it into fundamental forms of the first class alone. In that case, though, each fundamental form adjoins two or more of the others, so its boundary curve consists of as many parts as it has in common with other fundamental forms of the surface\Fn{`A closed surface of the first class is the sole exception, since a single closed line can divide it into two fundamental forms of the first class.'}. Now there is a remarkable relation between the two kinds of decomposition. For brevity let us call the fundamental forms of the first, second, etc. classes \Sp{unions}, \Sp{binions}, etc. When we decompose a surface into unions or polygons, let us also call the individual parts into which the boundary curves of the unions are divided \Sp{edges}, and the points where two or more of these edges meet \Sp{vertices}. \emph{Then for a surface of the \(n\)th class decomposed into unions, the difference between the number of edges and the sum of the numbers of unions and vertices \(=2n-4\)}, which is just as great as the difference between the number of unions and of ternions was when we decomposed the same surface into unions, binions, and ternions (Elementarverwandtschaft, \Go{en-19-s18}{§ 18}).

In what follows we will call the figure formed by the unions into which a surface has been decomposed a \Sp{net}. If we now also set the numbers of unions or parts of the surface, vertices, and edges of such a net equal to \(u_1\), \(u_2\), and \(t\), respectively, what remains to show is that for a net constructed on a closed surface of the \(n\)th class we have
\[\EqKey{en-eq-1997-alpha}t-u_1-u_2=2n-4. \tag{\(\alpha\)}\]

\Sp{Proof}. 1) \emph{An \(n\)-ion, that is, a fundamental form of the \(n\)th class, can be decomposed into two unions, each having the same \(2n\) points as vertices. This gives a total number of edges for the net \(=3n\), with \(n\) of them common to the two unions.}

It will be enough to make this \NFolio{MB2}{543}clear for a ternion \((abc)\), shown in \Go{en-fig-MB2_543.18}{Fig. 18} as a surface enclosed by \(a\) with two openings bounded by \(b\) and \(c\). Choose two points arbitrarily on each of its three boundary curves, the points \(A\) and \(B\) on \(a\), the points \(C\) and \(D\) on \(b\), and the points \(E\) and \(F\) on \(c\). Draw lines on the surface from \(B\) to \(C\), from \(D\) to \(E\), and from \(F\) to \(A\). This divides the ternion into two unions, each with the expression \(ABCDEF\) and hence the expression of a hexagon. For each of the closed lines \(a\), \(b\), \(c\) is divided into two parts by the two points chosen on it. In the figure, one part lies on the left and the other on the right. So the edges \(AB\), \(CD\), \(EF\) of one hexagon are the parts of \(a\), \(b\), \(c\) that fall on the left, while the edges of the other with the same expressions are the parts that fall on the right. The edges \(BC\), \(DE\), \(FA\), on the other hand, are common to both hexagons, so the total number of edges is 9.

\Figs{\OneFig{MB2_543.18}{18}}
2) \emph{A closed surface of the \(n\)th class can be divided into four unions each having the same \(2n\) points as vertices. But the \(8n\) edges of these four \(2n\)-gons coincide in pairs, so the whole net has only \(4n\) distinct edges.}

For let \(n=3\) again, and let the closed surface consist of the two ternions \((abc)\) and \((abc)\). For simplicity imagine the three lines \(a\), \(b\), \(c\) lying in a horizontal plane, with one ternion extending above this plane and the other below it. Divide the upper ternion as before by drawing the lines \(BC\), \(DE\), \(FA\) on its surface, giving two hexagons \(ABC\ldots F\) and \(ABC\ldots F\), one to the left of the lines \(BC\), \(DE\), \(FA\) and one to their right. Draw three lines on the lower ternion as well, from \(B\) to \(C\), from \(D\) to \(E\), and from \(F\) to \(A\) (cf. \Go{en-fig-MB2_543.18}{Fig. 18}). In this way also divide this ternion into two hexagons \(ABC\ldots F\) and \(ABC\ldots F\), lying to the left and right of these lines. We have thus, as required, divided the surface of the third class into four unions, each a hexagon with the same six points as vertices, and each of their twelve edges belongs to two unions at once.

3) \emph{In the net so constructed we have \(u_1=4\), \(u_2=2n\), and \(t=4n\), so equation \Go{en-eq-1997-alpha}{(\(\alpha\))} above holds for this particular net.} It is easy to go on from this to show that it holds in general.

\NFolio{MB2}{544}To this end, first consider a net formed by decomposing a union \((a)\) itself into two or more unions\Fn{The developments in the text are supplemented in some measure by a communication by R. \Sp{Baltzer} in the Berichte der K. Sächs. Ges. d. Wissenschaften of January 12, 1885, \emph{Eine Erinnerung an Möbius und seinen Freund Weiske.} There he calls parts of a union that each touch all the others along a line (and not merely at a point) spatia confinia, and states and proves the proposition: \emph{Five spatia confinia are impossible.} R.}, and set \(t-u_1-u_2\) \(=v\) for this net. Such a net is formed by joining two or more unions one by one in such a way that each newly attached union has either one edge or several consecutive edges in common with the perimeter \(p\) that encloses the unions already joined. None of these additions changes the number \(v\), since it changes \(u_1\) to \(u_1+1\), \(t\) to \(t+m\), and \(u_2\) to \(u_2+m-1\), where \(m\) is the number of edges that the new union does not have in common with the perimeter \(p\). Thus \(v\) will always remain \(=-1\), since for a single union we have \(u_1=1\) and \(u_2=t\). Conversely, we conclude that if we remove all the net lines drawn inside the perimeter \(a\) of a union \((a)\) from the net formed by decomposing it, thus reducing the net to \((a)\) itself, the number \(v\) remains unchanged (\(=-1\)). So if the net enclosed by \(a\) is part of a larger net, whose remaining part therefore adjoins \(a\) from the outside, the value of \(v\) for this larger net does not change when we remove its edges and vertices lying within \(a\).

4) Suppose two different nets \(R\) and \(R'\) have been constructed on a closed surface. Together they form a third net, which we will call \(R''\). Let \(v\), the number determined by the numbers of unions, vertices, and edges of a net, have the values \(w\), \(w'\), \(w''\) for these three nets. Now since \(R''\) is composed of \(R\) and \(R'\), we get back \(R\) from \(R''\) if we remove from each union of \(R\) all the lines of \(R'\) that fall within it and turn it into a net of its own. So by the preceding proposition, \(w''=w\). And likewise, it is clear that \(w''=w'\) if from each union of \(R'\) we remove all the lines originating in \(R\) and thus turn \(R''\) into \(R'\). Consequently \(w=w'\), that is, \emph{for any two nets drawn on one and the same closed surface, the number \(v\) has one and the same value.}

5) Now for the particular net constructed in 2) on a surface of the \(n\)th class, \NFolio{MB2}{545}we had \(v=2n-4\). It follows that for every other net on this surface as well, if it has \(u_1\) unions, \(u_2\) vertices, and \(t\) edges, we must have
\[v=t-u_1-u_2=2n-4.\]
Q. E. D.''

\SecKey{NI-s11}§ 11. \Sp{Finding the Class Number of a Closed Surface}. [Prize essay, § 57.] ``At the same time, this equation gives a very simple way to find the class number \(n\) of a closed surface. Decompose the surface into unions. If \(u_1\) is their number, and the net they form has \(u_2\) vertices and \(t\) edges, then
\[n=\frac{1}{2}(t-u_1-u_2)+2\]
or we can also say that the surface belongs to the first, second, third, fourth, etc. class according as \(u_1+u_2=t+2\), or \(=t\), or \(=t-2\), or \(=t-4\), etc.

Here, as whenever a closed surface is decomposed into unions, we can use the word polygon in place of union if we take it in the broadest sense. An \(m\)-gon is then a closed line divided by \(m\) points, called vertices, into \(m\) parts, called edges. Here we may have \(m\) \(=\ldots\), \(4\), \(3\), but also \(=2\) or \(1\), and even \(=0\) when a closed line divides a surface of the first class. A digon consists of two distinct lines starting from a common point and ending at a common point. A line whose endpoint coincides with its starting point forms a monogon. Finally, a zero-gon is simply a closed line, with no point on it taken as a starting point or endpoint. Nor can we call such a line an edge, since an edge always has two endpoints, even if they coincide. The formula for \(n\) agrees with this, as it should. For if such a line divides a closed surface into two unions, we have \(u_1=2\), \(u_2=0\), \(t=0\), and consequently \(n=1\).

To give another example of the general applicability of that formula, let us construct on a closed surface two monogons with a common vertex. This divides the surface into three parts. If each of these parts is a union, and so the surface is of the first class, we have \(u_1=3\), \(u_2=1\), \(t=2\), from which the formula gives \(n=1\).

Finally, since every fundamental form is elementarily related to \NFolio{MB2}{546}a plane surface, and hence has two distinct sides just as a plane surface does, every closed surface that can be decomposed into two fundamental forms must also have two sides.

\emph{A one-sided closed surface therefore cannot be decomposed into two fundamental forms, and consequently cannot be included among the closed surfaces we have now arranged into classes.}''

\SecKey{NI-s12}§ 12. \Sp{The Extended Euler Equation}. [Prize essay, § 58.] ``The surface of a polyhedron is a closed surface, and must therefore always be decomposable into two fundamental forms, except in the case of one-sided polyhedral surfaces. Each fundamental form is of the first, second, etc. class, that is, is bounded by one, two, etc. closed lines. And just as we have classified closed surfaces in general on this basis, \emph{we will now put a polyhedron in the \(n\)th class if its surface can be decomposed into two fundamental forms of the \(n\)th class.}

But since every face of a polyhedron is a plane polygon and hence a union, we can also find the class number \(n\) of a polyhedron directly from the formula of the preceding section, namely, from
\[F+E=K-2n+4\tag{\(\beta\)}\]
if, as usual for a polyhedron, we denote the numbers of its faces, vertices, and edges by \(F\), \(E\), and \(K\).

This formula, so important to polyhedrometry, is also closely connected with the theorem that Mr. \emph{Reech} found for polyhedra of the first class and that was extended to higher classes in \Go{en-19-s20}{§ 20} of Theorie der elementaren Verwandtschaft. From that theorem it can be proved very simply, if not for all polyhedra, then at least for those whose shape satisfies certain conditions.

Suppose, then, that the shape lets us choose a point \(O\) so that the feet \(M\), \(M'\), \(M''\), \(\ldots\) of the perpendiculars dropped from \(O\) to the faces of the polyhedron lie on the faces themselves and not on their extensions, and so that \(N\), \(N'\), \(N''\), \(\ldots\) likewise are the feet of the perpendiculars from \(O\) on the edges themselves and not on their extensions. This assumption at least contains no internal contradiction, for every regular polyhedron satisfies it if we choose its center as the point \(O\).

Now it is clear that among all radii drawn in this figure from \(O\) to the surface of the polyhedron, the radii going to its vertices, and these alone, are maxima, and the \NFolio{MB2}{547}radii \(OM\), \(OM'\), \(OM''\), \(\ldots\), and no others, are minima. Further, if \(a\) is an edge of the polyhedron and \(N\) the foot of the perpendicular dropped from \(O\) to \(a\), then \(ON\) is a minimum among all radii drawn from \(O\) to \(a\), but a maximum among the radii to all points of the broken line in which a plane through \(O\) perpendicular to \(a\) cuts the pair of faces of the polyhedron adjoining one another at \(a\).

The relation that holds for a closed surface in general, according to \Go{en-19-s20}{§ 20} of Elementarverwandtschaft, between the counts of radii drawn from \(O\) to the surface that are maxima, minima, and so on, must therefore also hold for a polyhedron of the kind we have in mind if we substitute the numbers of vertices, faces, and edges of the polyhedron for the counts of the various kinds of radii.''

\SecKey{NI-s13}§ 13. \Sp{Decomposing a Polyhedron into Unions and Ternions}. [Prize essay, § 59.] ``Combining equation \((\beta)\) of the previous section with equation \((A)\) in \Go{en-19-s18}{§ 18} of Elementarverwandtschaft gives a further relation that strikes me as noteworthy:
\[t-u=K-F-E.\]
\emph{It says that if we decompose the surface of a polyhedron of any class into fundamental forms of the first three classes by closed lines no two of which have any part in common, the number of ternions minus the number of unions equals the number of edges minus the sum of the numbers of faces and vertices of the polyhedron.}

We can simplify this relation further by setting the number \(u\) of unions, which we can always choose freely here, \(=F+E\), \(=E\), or \(=F\). This makes \(t\) \(=K\), \(=K-F\), or \(=K-E\), respectively.

So if on the surface of a polyhedron we draw a union around every vertex and one in each individual face, we can decompose the rest of the surface into as many ternions as the polyhedron has edges.

But if we construct a union only around each vertex (only in each face), the number of ternions into which the rest of the surface can be decomposed equals the number of edges minus the number of faces (vertices). If, for example, on the surface of a tetrahedron we draw four unions \((a)\), \((b)\), \((c)\), \((d)\) around its four vertices and four unions \((a')\), \((b')\), \((c')\), \((d')\) in the faces opposite these vertices, respectively, then, since the \NFolio{MB2}{548}tetrahedron has six edges, we can decompose the remainder of its surface into the six ternions
\[(abp),\quad (pcq),\quad (qd'r),\quad (rds),\quad (sc't),\quad (tb'a')\]
where \(p\) represents a line enclosing only the two unions \((a)\) and \((b)\), \(q\) a line enclosing the line \(p\) and, besides it, only the union \((c)\), and so on.

But if only four unions, say \((a)\), \(\ldots\), \((d)\), are drawn on the surface of the tetrahedron, then the rest of the surface decomposes into \((6-4)\), that is, into two ternions \((abp)\) and \((pcd)\).''

\SecKey{NI-s14}§ 14. [Prize essay, § 60.] ``As for the various fundamental forms into which the faces of a polyhedron can be assembled, we might also note that just as each individual face is a union, so two or more faces together form a union, provided only that the perimeter of each newly added polygon has one or more consecutive edges in common with the perimeter enclosing the polygons already joined.

\emph{If all the faces of a polyhedron except one can be joined into a union, the perimeter of this union is the same as the perimeter of the remaining face, and the polyhedron is of the first class: it is Eulerian.}

If from a union composed of sufficiently many polygons we remove one, two, or more polygons that form a union on their own and have no edge in common with the perimeter of the original union, a binion remains, that is, a fundamental form bounded by two perimeters. In the same way and under the same condition, removing another union from a binion produces a ternion, and so on. Thus, for example, removing the triangle \(CBA\) from the union made up of the triangle \(CBA\) and the three quadrilaterals \(BCFE\), \(CADF\), \(ABED\) turns it into the binion bounded by the perimeters \(ABC\) and \(FED\). Likewise, the fundamental form composed of the quadrilateral \(ABED\) and the two triangles \(ACD\) and \(BCE\) is a binion bounded by \(ABC\) and \(DEC\), because it comes from removing the triangle \(ABC\) from the union \(CDE\). This triangle is part of the union, and its perimeter has no part in common with that of the union. Yet this binion bounded by \(ABC\) and \(DEC\) can also be thought of, if we wish, as a union whose perimeter is \(ABCEDCA\).

Every union composed of plane polygons has just \NFolio{MB2}{549}one perimeter. \emph{But the converse does not hold: a surface formed from plane polygons with just one perimeter need not be a union.} An example is the surface of a polyhedron of the second class with one of its bounding faces removed, for otherwise the surface of this polyhedron could be decomposed into two unions.

Nor is the pentagon \(ACEBD\) (the polyhedron treatise, \Go{en-20-s8}{§ 8}) enclosing the one-sided surface formed by the five triangles \(ABC\), \(BCD\), \(\ldots\), \(EAB\) a union. And the polyhedron bounded by these triangles and the five triangles of the sequence \((S)\) given there cannot be counted among the polyhedra we have now arranged into classes. Indeed, for this one-sided polyhedron the numbers are \(F\), \(E\), \(K=10\), \(6\), \(15\), from which \(n=\frac{3}{2}\) would follow. But for a two-sided polyhedron the number \(n\) is always a positive integer, and the sum of the numbers of its faces, vertices, and edges is therefore always even.

So we can always conclude with certainty that a polyhedron for which this sum is odd has a one-sided surface. The converse, however, does not hold, since the same sum for the polyhedron in \Go{en-NI-s2}{§ 2}, which is also one-sided, \(=16+8+24\) and thus even.''

\SecKey{NI-s15}§ 15. \Sp{Another Proof of the Extended Euler Equation}. The method mentioned above for turning a union into a binion, a ternion, and so on, together with the proposition that every polyhedron of the \(n\)th class can be divided into two fundamental forms of the \(n\)th class with the same boundaries, and can thus also be composed of two such forms, gives a direct proof of the relation among the numbers of vertices, faces, and edges of a polyhedron of the \(n\)th class. The proof corresponds to the one given in \Go{en-NI-s4}{§ 4} for Eulerian triangular polyhedra:

[\(\mathrm{D}_9\) p. 229.] ``Suppose we join the faces of a polyhedron by the rules of \Go{en-NI-s3}{§ 3}, and let the perimeter of the surface formed by adding \(p\) triangles of the first kind and \(q\) triangles of the second kind one by one to a triangle be an \(m\)-gon. If we denote the number of vertices of this surface by \(e\) and the number of faces by \(f\), then
\[m=3+p-q,\quad e=3+p,\quad f=1+p+q\]
and consequently
\[e-m=q,\quad f-e=q-2,\quad 2e-f=m+2\]
where \(e\) includes the \(m\) vertices of the \(m\)-gon.

This surface, which we will call \(\varphi\), is a union. We get a \NFolio{MB2}{550}binion \(\chi\) by removing from \(\varphi\) a surface \(\varphi'\) made up of adjoining triangles of \(\varphi\) that do not touch the perimeter of \(\varphi\). Let the perimeter of \(\varphi'\) be an \(m'\)-gon, and let the numbers of faces and vertices of \(\varphi'\) be \(f'\) and \(e'\). Since \(\varphi'\) is also a fundamental form of the first class, we have
\[2e'-f'=m'+2\]
and consequently
\[2(e-e')-(f-f')=m-m'.\]
Here \(f-f'\) is the number of triangles making up \(\chi\) (\(=F\)). Also,
\[e-e'=E+m\]
where \(E\) stands for the number of vertices between \(m\) and \(m'\). This gives
\[F-2E=m+m'.\]

We can derive the corresponding formula for a ternion in the same way. Let \(\varphi=(m,e,f)\) mean that \(\varphi\) is a fundamental form of the first class with an \(m\)-gon as its perimeter, made up of \(f\) triangles and having \(e\) vertices. Let the formulas \(\varphi'=(m',e',f')\) and \(\varphi''=(m'',e'',f'')\) have the analogous meanings. Now if \(\varphi'\) and \(\varphi''\) are parts of \(\varphi\) whose perimeters touch neither each other nor the perimeter of \(\varphi\), then after removing the surfaces \(\varphi'\) and \(\varphi''\) from \(\varphi\), we are left with a fundamental form \(\psi\) of the third class. The number of triangles contained in \(\psi\) is therefore
\[f-f'-f''=F\]
and the number of vertices of \(\psi\) other than those on the three perimeters of \(\psi\) is
\[e-e'-e''-m=E.\]
Now we have
\[\begin{aligned}2e-f&=m+2,\\2e'-f'&=m'+2,\\2e''-f''&=m''+2.\end{aligned}\]
from which it follows that
\[2(e-e'-e'')-(f-f'-f'')=m-m'-m''-2\]
that is,
\[2(E+m)-F=m-m'-m''-2\]
or
\[F-2E=m+m'+m''+2.\]
In general, for a fundamental form of the \(n\)th class we get
\[F-2E=M+2(n-2).\]
\NFolio{MB2}{551}Here \(M\) is the number of vertices lying on its \(n\) perimeters, so that
\[M=m+m'+m''+\ldots\]
\(E\) is the number of its remaining vertices, and \(F\) the number of its triangles.

Now two fundamental forms of the \(n\)th class make up a polyhedron of the \(n\)th class when the \(n\) perimeters of one coincide with the \(n\) perimeters of the other. Suppose one fundamental form is made up of \(F_1\) triangles and the other of \(F_2\), the number of vertices off the perimeters is \(E_1\) in one and \(E_2\) in the other, and \(M\) has its previous meaning for one fundamental form and hence also for the other. Then
\[\begin{aligned}F_1-2E_1-M&=2(n-2),\\F_2-2E_2-M&=2(n-2),\end{aligned}\]
and hence
\[F_1+F_2-2(E_1+E_2+M)=4(n-2).\]
Here \(F_1+F_2\) is the number \(F\) of all the triangles of the polyhedron, and \(E_1+E_2+M\) is the number \(E\) of all its vertices. So we can also write the last equation as
\[F-2E=4(n-2).\text{«}\]

But if we put this equation in the form
\[3F-2F-2E=4(n-2)\]
the equation \(3F=2K\) for triangular polyhedra, in which \(K\) means the number of all edges of the polyhedron, turns it into the relation we were looking for:
\[F+E=K-2(n-2).\]

\SecKey{NI-s16}§ 16. \Sp{Examples of Polyhedra of the Second Class}. [Prize essay, § 61.] ``1) Let the sides of the triangles \(FGH\) and \(LMN\) be parallel to those of the triangle \(ABC\) (cf. \Go{en-fig-MB2_551.19}{Fig. 19}), namely \(FG\) and \(LM\) to \(AB\), \(GH\) and \(MN\) to \(BC\), and so on. Then \(ABGF\), \(BCHG\), \(CAFH\) are three plane quadrilaterals making up a binion bounded by the two triangles \(ABC\) and \(FGH\). Similarly, the three quadrilaterals \(FGML\), \(GHNM\), \(HFLN\) make up a second binion with the boundary curves \(FGH\) and \(LMN\), and the three quadrilaterals \(MBAL\), \(CBMN\), \(ACNL\) a third with the boundaries \(LMN\) and \(ABC\). Now any two \NFolio{MB2}{552}of these three binions, for example the first and the second, combine into a new one because they have a common boundary curve \(FGH\). The new binion has the same two boundary curves as the third and so together with it makes up the surface of a polyhedron of the second class, a polyhedron that thus has 9 faces, 9 vertices, and 18 edges and satisfies the equation for the second class,
\[F+E=K\]
as it should.

\Figs{\OneFig{MB2_551.19}{19}}
Let me add only that just as any two of the three triangles \(ABC\), \(FGH\), \(LMN\) divide this polyhedral surface into two binions, so do any two of the three triangles \(AFL\), \(BGM\), \(CHN\).

2) Next let us try to construct the \Sp{simplest triangular polyhedron of the second class}. To do so, imagine enough points \(A\), \(B\), \(C\), \(\ldots\) in cyclic order, and take each set of four cyclically consecutive points as the vertices of a tetrahedron. We thus get a cyclic sequence with as many tetrahedra as points. Any two consecutive tetrahedra have a face in common, and the remaining faces will bound the triangular polyhedron we want.

A sequence of five points is not yet enough. For each face of each of the five tetrahedra
\[ABCD,\quad BCDE,\quad CDEA,\quad DEAB,\quad EABC\]
is a face of one of the other four, and so no faces remain to bound the polyhedron.

Six points are still insufficient. For among the faces of the six tetrahedra
\[ABCD,\quad BCDE,\quad CDEF,\quad DEFA,\quad EFAB,\quad FABC\]
those along which no two of these tetrahedra adjoin one another, and which would accordingly be the faces of the polyhedron, are
\[\begin{array}{llllll}ABD,&DCA,&BCE,&EDB,&CDF,&FEC,\\DEA,&AFD,&EFB,&BAE,&FAC,&CBF.\end{array}\]
But with these faces, each of the three edges \(AD\), \(BE\), \(CF\) would belong to four faces at once.

Only with a sequence of \Sp{seven} points can we construct a polyhedron of the desired kind. For the polyhedron made up of the seven tetrahedra
\[\begin{gathered}ABCD,\quad BCDE,\quad CDEF,\quad DEFG,\\EFGA,\quad FGAB,\quad GABC\end{gathered}\]
\NFolio{MB2}{553}is bounded by the 14 triangles
\[\begin{array}{lllllll}ABD,&DCA,&BCE,&EDB,&CDF,&FEC,&DEG,\\GFD,&EFA,&AGE,&FGB,&BAF,&GAC,&CBG\end{array}\]
and each side of each of these triangles is a side of one and only one of the other triangles. Moreover, these triangles are written in accordance with the law of edges, from which we can see that the polyhedral surface they make up is two-sided and must therefore belong to a certain class. Now this is the second class. We have \(F=14\) and \(E=7\), and since the polyhedron is triangular its number of edges is \(K\) \(=\frac{3}{2}F=21\). So, as before,
\[F+E=K\FnM{en15}.\]\par\nobreak \FnT{en15}{I have made models of this and the following polyhedron of the second class, as well as of the one-sided triangular polyhedron whose construction Möbius showed in \Go{en-20-s8}{§ 8} of the polyhedron treatise (cf. p. 482 of this volume) and of its polar counterpart. The models were added to the collection of the Mathematical Institute of the University of Leipzig. (Cf. my note \emph{Zu Möbius' Polyëdertheorie} in the Berichte der K. sächs. Ges. d. Wissensch. of March 2, 1885.) R.}

We can also see this by decomposing the polyhedron into two fundamental forms. For the six of the 14 triangles that have the point \(A\) as a vertex (cf. \Go{en-fig-MB2_553.20}{Fig. 20}) make up a union\Fn{\Go{en-fig-MB2_553.20}{Figs. 20} and \Go{en-fig-MB2_553.21}{21}, as well as the figures that follow, are to be understood as schematic drawings that show only how the faces are connected, without giving their relative measurements.} bounded by the hexagon \(BDCGEF\). Adding the triangles \(EDB\) and \(DEG\) turns it into a binion with the boundaries \(BEF\) and \(DCG\). But (cf. \Go{en-fig-MB2_553.21}{Fig. 21}) the \NFolio{MB2}{554}six remaining triangles \(BCE\), \(FEC\), \(CDF\), \(GFD\), \(FGB\), \(CBG\) likewise reduce to a binion with the same two boundaries; hence, etc.

\Figs{\OneFig{MB2_553.20}{20}}
\Figs{\OneFig{MB2_553.21}{21}}
3) I will take this opportunity to show how to construct a triangular polyhedron that also belongs to the second class. It has 12 vertices, 24 faces, and 36 edges, and is of some interest to musicians, since we can make its vertices correspond to the twelve notes of the chromatic scale, its faces to the twelve major and twelve minor chords, and its edges to the intervals of a major third, a minor third, and a perfect fifth in these chords\Fn{For this reason the polyhedron is called ``\emph{Polyèdre des accords musicaux}''\Qm{45} in the prize essay.}\Qt{45}{``Polyhedron of Musical Chords''}.

This will become clear from the following diagram, in which \(C\), \(D\), \(E\), \(F\), \(G\), \(A\), \(H\) denote the notes of the major scale of \(C\), and \(C^{\sharp}\), \(D^{\sharp}\), \(F^{\sharp}\), \(G^{\sharp}\), \(B\) the notes at the semitone positions between \(C\) and \(D\), between \(D\) and \(E\), between \(F\) and \(G\), between \(G\) and \(A\), and between \(A\) and \(H\):
\[\begin{array}{cccccccc}&C&&E&&G^{\sharp}&&C\\D^{\sharp}&&G&&H&&D^{\sharp}&\\&B&&D&&F^{\sharp}&&B\\C^{\sharp}&&F&&A&&C^{\sharp}&\\&G^{\sharp}&&C&&E&&G^{\sharp}\end{array}\]
The four notes in each of the five horizontal rows of this diagram, such as \(C\), \(E\), \(G^{\sharp}\), \(C\) (or, rather, with the last \(C\) in the next higher octave), proceed by major thirds. The notes in the oblique row \(E\), \(G\), \(B\), \(C^{\sharp}\) and the rows parallel to it proceed by minor thirds, and those in the oblique row \(C\), \(G\), \(D\), \(A\), \(E\) and the rows parallel to it by fifths. Thus any three neighboring notes in a triangle form a chord, a major chord if the apex of the triangle points down, as in \(CEG\), \(EG^{\sharp}H\), \(GHD\), etc., and a minor chord if the apex points up, as in \(CD^{\sharp}G\), \(EGH\), \(GBD\), etc.

Now all these triangles can be joined into a polyhedron of the second class by connecting them as in the diagram. For first (cf. \Go{en-fig-MB2_554.22}{Fig. 22}), the six triangles between any two consecutive horizontal rows form a binion. For example, the six triangles \(CD^{\sharp}G\), \(CEG\), \NFolio{MB2}{555}\(EGH\), \(EG^{\sharp}H\), \(G^{\sharp}HD^{\sharp}\), \(G^{\sharp}CD^{\sharp}\) between the first two of these rows form a binion whose two boundary curves are the triangles \(CEG^{\sharp}\) and \(D^{\sharp}GH\). Likewise the binion of the six triangles between the second and third horizontal rows is bounded by the two triangles \(D^{\sharp}GH\) and \(BDF^{\sharp}\) and hence has the boundary curve \(D^{\sharp}GH\) in common with the previous binion. Similarly, this second binion and the next, the third and the fourth, and the fourth and again the first have the triangles \(BDF^{\sharp}\), \(C^{\sharp}FA\), \(G^{\sharp}CE\) as their common boundary curves, respectively. All four binions together therefore form, according to the formula
\[(ab)+(bc)+(cd)+(da)=(ab)+(ba),\]
a ring-shaped polyhedron, that is, a polyhedron of the second class.

\Figs{\OneFig{MB2_554.22}{22}}
We can also regard this polyhedron as a system of four triangular octahedra, though they are not regular, each of which shares two opposite faces with two of the other three. This is clear at once from the fact that each of the four binions above becomes an octahedron when we add the two triangular faces that fill in its two boundary curves, and in this octahedron the two added faces are opposite one another.''

\SecKey{NI-s17}§ 17. [Prize essay, § 62.] ``To give an \Sp{example of a polyhedron of a class higher than the second}, I will examine one of the four regular but unusual polyhedra that \emph{Poinsot} added to Euclid's five regular polyhedra. Two of these four new polyhedra, the first and the third in the order in which Poinsot lists them in his \emph{Mémoire sur les polygones et les polyèdres}\Qm{46}\Qt{46}{``Memoir on Polygons and Polyhedra''} (\emph{Journal de l'école polytechnique, Cahier X}), have the same structure as Euclid's icosahedron and dodecahedron, respectively. So like the latter they belong to the first class. The second and the fourth have a quite different structure, though they have the same structure as each other. Each is bounded by 12 regular pentagons, the second by 12 ordinary ones and the fourth by 12 star-shaped ones, which meet at 12 vertices, 5 to a vertex. Thus each of these two polyhedra, like each of the first two, has \(\frac{5\cdot 12}{2}=30\) edges and therefore belongs to the \([\frac{1}{2}(30-12-12)+2]\)th \(=\) fifth class.

Of these two polyhedra, which are dodecahedra, the one bounded by 12 ordinary pentagons is constructed with the help of an icosahedron \NFolio{MB2}{556}of Euclid. We take the five vertices nearest one of its vertices, in order, as the vertices of a pentagon of the new dodecahedron. Thus if \(F\) (cf. \Go{en-fig-MB2_556.23}{Fig. 23}) is a vertex of the icosahedron, if \(A\), \(B\), \(C\), \(D\), \(E\) are the vertices nearest \(F\) in their order, and if \(F'\), \(A'\), \(\ldots\), \(E'\) are the vertices opposite \(F\), \(A\), \(\ldots\), \(E\), then, as we can easily see from the accompanying figure, the expressions for the pentagons of the new dodecahedron to be constructed around \(F\), \(A\), \(\ldots\), \(E\) are:
\[\begin{array}{lll}ABCDE=\zeta,&BFEC'D'=\alpha,&CFAD'E'=\beta,\\DFBE'A'=\gamma,&EFCA'B'=\delta,&AFDB'C'=\varepsilon.\end{array}\]
The expressions for the six remaining pentagons of the dodecahedron follow by changing the primed letters to unprimed ones and vice versa. If we write them, like the first six and together with them, according to the law of edges, they are therefore:
\[\begin{array}{lll}E'D'C'B'A'=\zeta',&DCE'F'B'=\alpha',&EDA'F'C'=\beta',\\AEB'F'D'=\gamma',&BAC'F'E'=\delta',&CBD'F'A'=\varepsilon'.\end{array}\]
The Greek letters that label these 12 pentagons correspond to the Latin letters used to name the vertices around which the 12 pentagons are drawn. I will add only that this system of expressions represents the structure both of the dodecahedron made of ordinary pentagons and of the one made of star-shaped pentagons, Poinsot's fourth polyhedron.

\Figs{\OneFig{MB2_556.23}{23}}
\Figs{\OneFig{MB2_556.24}{24}}
The first of these dodecahedra, as we have already seen from the numbers of its faces, vertices, and edges, belongs to the fifth class. Let us now try to find its class number by decomposing its surface into two fundamental forms.

\NFolio{MB2}{557}To do this, first note that the two pentagons \(\zeta\) and \(\alpha\) have the two nonconsecutive vertices \(B\) and \(E\) in common (cf. \Go{en-fig-MB2_556.24}{Fig. 24}) and therefore form a binion bounded by the quadrilateral
\[ABFE=a\]
and the hexagon \(BCDEC'D'\). Likewise the two pentagons \(\zeta'\) and \(\alpha'\) make up a binion with the quadrilateral
\[A'B'F'E'=a'\]
and the hexagon \(B'C'D'E'CD\) as its boundaries. But the two binions have the edges \(CD\) and \(C'D'\) in common, so the four quadrilaterals \(a\), \(a'\),
\[b=BCE'D'\text{ and }b'=B'C'ED\]
bound the quaternion \((aa'bb')\) that the two binions form together.

The eight remaining pentagons can also be assembled into quaternions in the same way. For the pentagons \(\delta'\), \(\gamma\), \(\delta\), \(\gamma'\) adjoin the sides \(AB\), \(BF\), \(FE\), \(EA\) of the quadrilateral \(a\) (cf. \Go{en-fig-MB2_556.24}{Fig. 24}) and constitute (cf. \Go{en-fig-MB2_557.25}{Fig. 25}) a quaternion \((aa'cc')\) bounded by the four quadrilaterals \(a\), \(a'\), \(c=A'DFC\), \(c'=AD'F'C'\). The four pentagons then still left, \(\beta\), \(\varepsilon\), \(\beta'\), \(\varepsilon'\), form (cf. \Go{en-fig-MB2_557.26}{Fig. 26}) a quaternion \((bb'cc')\) enclosed by the four quadrilaterals \(b\), \(b'\), \(c\), \(c'\).

\Figs{\OneFig{MB2_557.25}{25}}
\Figs{\OneFig{MB2_557.26}{26}}
The perimeters of the six quadrilaterals \(a\), \(a'\), \(\ldots\), \(c'\) thus divide the surface of the dodecahedron into the three quaternions
\[(aa'bb'),\quad (aa'cc'),\quad (bb'cc')\]
where
\[\begin{aligned}(aa'bb')&=\zeta+\alpha+\zeta'+\alpha',\\(aa'cc')&=\delta'+\gamma+\delta+\gamma',\\(bb'cc')&=\beta+\varepsilon+\beta'+\varepsilon'\end{aligned}.\]

\NFolio{MB2}{558}Finally, let \(G\) and \(G'\) be two arbitrary points of the edges \(CD\) and \(C'D'\). The perimeter \(g\) of the quadrilateral \(EGE'G'\) (cf. the dotted line in \Go{en-fig-MB2_556.24}{Fig. 24}) then divides the quaternion \((aa'bb')\) into the two ternions \((abg)\) and \((a'b'g)\), giving for the surface of the dodecahedron (Elementarverw., \Go{en-19-s13}{§ 13})
\[=(abg)+(aa'cc')+(a'b'g)+(bb'cc')=(a'bcc'g)+(a'bcc'g)\]
that is, as we set out to show, it can be decomposed by five closed lines (the perimeters of five quadrilaterals) into two fundamental forms of the fifth class, or quinions.

One of these quinions comprises the quaternion \((aa'cc')\) and the ternion \((abg)\), that is, the four pentagons \(\gamma\), \(\delta\), \(\gamma'\), \(\delta'\), together with the parts \(D'BFEG'\), \(EABCG\), \(CE'G\), \(E'D'G'\) of the four pentagons \(\alpha\), \(\zeta\), \(\alpha'\), \(\zeta'\). The other quinion is composed of the quaternion \((bb'cc')\) and the ternion \((a'b'g)\), that is, of \(\beta\), \(\varepsilon\), \(\beta'\), \(\varepsilon'\) and the remaining parts \(EC'G'\), \(DEG\), \(E'F'B'DG\), \(C'B'A'E'G'\) of \(\alpha\), \(\zeta\), \(\alpha'\), \(\zeta'\).''

\SecKey{NI-s18}§ 18. As we have already mentioned, the first and the third of Poinsot's four polyhedra belong to the polyhedra of the first class, which we have also called sphere-like polyhedra (\Go{en-NI-s3}{§ 3}). But if we project all points of each surface from its center onto the circumscribed sphere, according to Poinsot the projections cover the surface of the sphere more than once, in contrast to Euclid's regular polyhedra, whose projections go around the sphere just once.

[\(\mathrm{D}_9\) p. 238.] ``Just as a sphere-like polyhedron, and therefore a sphere-like surface in general, can cover the surface of a sphere several times, we can also imagine analogous shapes among the polyhedra of higher classes. A line \(\varphi\) lying in a plane \(\varepsilon\) and returning into itself without crossing itself generates a surface of the second class (an ordinary ring surface) when the plane \(\varepsilon\) is turned all the way around once about a straight line \(l\) drawn in the plane (and not crossing \(\varphi\)). The shape of \(\varphi\) may vary arbitrarily during the rotation, provided its initial shape coincides with its shape at the end of one full turn. But we can also imagine this coincidence taking place only after \(\varepsilon\) has been turned all the way around \(l\) twice, or three times, and so on. The surface generated by \(\varphi\) will still belong to the second class. Indeed, denote the initial shape and \NFolio{MB2}{559}position of \(\varphi\) by \(\varphi_0\) and the shape and position of \(\varphi\) after the first, second, \(\ldots\), \((n-1)\)th, \(n\)th turn of \(\varepsilon\) by \(\varphi_1\), \(\varphi_2\), \(\ldots\), \(\varphi_{n-1}\), \(\varphi_n\). Then the cylindrical surfaces generated by these turns are
\[\varphi_0\varphi_1,\quad \varphi_1\varphi_2,\quad \ldots,\quad \varphi_{n-2}\varphi_{n-1},\quad \varphi_{n-1}\varphi_n.\]
So the surface \(\Phi\) generated by all \(n\) turns is
\[\begin{aligned}\Phi&=\varphi_0\varphi_1+\varphi_1\varphi_2+\ldots+\varphi_{n-2}\varphi_{n-1}+\varphi_{n-1}\varphi_n\\&=\varphi_0\varphi_{n-1}+\varphi_{n-1}\varphi_n,\end{aligned}\]
and this in turn
\[=\varphi_0\varphi_{n-1}+\varphi_{n-1}\varphi_0\]
if \(\varphi_n\) coincides with \(\varphi_0\). The last formula, however, expresses a surface of the second class.''

\selectlanguage{english}\frenchspacing
\UnitStart{NII}{POSTHUMOUS PAPERS, II}{Theory of symmetric figures}
\Source{\emph{Gesammelte Werke}~II (1886), pp.~561--708}
\PaperTitle{\NFolio{MB2}{561}II. Theory of Symmetric Figures.}
\NFolio{MB2}{563}\Head{\HeadMark{NII-h2064}{Prefatory Note}Prefatory Note.}
On July 14, 1849, Möbius gave a lecture to the Mathematical and Physical Class of the Society of Sciences in Leipzig. The paper ``\emph{Ueber das Gesetz der Symmetrie der Krystalle und die Anwendung dieses Gesetzes auf die Eintheilung der Krystalle in Systeme},''\Qm{47}\Qt{47}{``On the Law of Symmetry of Crystals and the Application of This Law to the Classification of Crystals into Systems''} reprinted in this volume on pp. 349 ff., grew out of that lecture and appeared in the Society's Berichte. The draft of the lecture turned up again among Möbius's scientific papers. He noted in it that ``he had long intended to study the laws according to which crystals are formed, since they are the natural bodies in which the elementary forms of geometry appear most purely.'' The scientific diaries mentioned in the prefatory note to the preceding communication also give a clear view of this work of Möbius's. He began his investigations in the summer of 1848 by studying \emph{Miller's Crystallographie}, from which the main features of his theory of symmetric figures grew in that same year (cf. \(\mathrm{D}_7\), pp. 111--127). In particular, as early as 1848 he used the method of geometric equations and of decomposing them into cycles (or periods, as he called them at first and still did in 1851). At first Möbius's interest lay in \NFolio{MB2}{564}establishing a scientifically sound classification of crystal forms based on their symmetric properties. From 1850 onward he devoted his investigations to the symmetry of geometric figures in general, drawing encouragement and assistance, as he stresses, from \emph{Bravais's} researches. As to the source of the results, however, the \emph{definition} of symmetry, Möbius differs substantially from the French mathematician. From the outset Bravais distinguishes three kinds of symmetry, with respect to a point, to a straight line, and to a plane. Möbius himself describes his position on these definitions in the following words, from the surviving draft of the lecture on symmetric figures that gave rise to the communication of the same title in the Berichte\Fn{Cf. pp. 361 ff. of the present volume. The lecture mentioned in the text was given to the Society of Sciences on February 22, 1851.}. ``Point, straight line, and plane are indeed the three elements of geometry. If only the definitions [of symmetry] with respect to them were uniform, so that one could be derived from another! It was probably the symmetry that appears in crystals that led Bravais to his definitions. I do not think a similar objection can be raised against the definition of symmetry I have given.'' We may suppose that this difference in how they understood the nature of symmetry prompted Möbius to publish at least the main outlines of his method for treating symmetric figures in the communication mentioned above, reserving a fuller account for a later time\Fn{Cf. p. 372 of the present volume.}. This longer paper never appeared, and it is this very paper that we attempt to reconstruct here. Möbius had indeed kept to the intention he had expressed as early as 1851, and was still at work fulfilling his earlier promise in the last years of his scientific activity. By May 1852 the material for the paper had \NFolio{MB2}{565}all been collected. It is found in the two diaries \(\mathrm{D}_7\) and \(\mathrm{D}_8\), dating from 1847--1855. As early as 1851 Möbius had begun a first systematic treatment of the investigations recorded there. But it remained unfinished and covers only \Go{en-NII-s1}{§§ 1}--\Go{en-NII-s83}{83} of the present paper. He also left unfulfilled the intention he expressed in passing in \(\mathrm{D}_8\), p. 24, to make use of his definition of symmetry in the theory of symmetric functions. The first work to grow out of the theory of symmetric figures was a series of geometric investigations into involutions of points\Fn{Cf. pp. 219--236 and 373--431 of the present volume.}. Only in 1857 did he return to his original plan and start a second version of the ``symmetric figures,'' intended, by all appearances, for publication\Fn{It contains marginal notes meant for the typesetter, and the division into sections, absent from the older manuscript, has also been settled}. Early in 1858, however, when this second manuscript had reached \Go{en-NII-s34}{§ 34}, he set it aside to turn to the theory of polyhedra in order to compete for the grand mathematical prize of the Paris Academy. A number of loose sheets show that Möbius returned to symmetric figures after completing his prize essay, thus around 1861. Their notes concern the symmetric systems of points that arise from the regular polyhedra.

I have tried to work the manuscripts described above into a whole. For \Go{en-NII-s1}{§§ 1}--\Go{en-NII-s34}{34} the second manuscript alone supplied the text, and it has been printed word for word. From \Go{en-NII-s35}{§ 35} through \Go{en-NII-s83}{§ 83} the older manuscript takes its place, with changes of an editorial nature only, never changes in the exposition. The last part of the paper was drawn from diary \(\mathrm{D}_8\) and from the loose sheets mentioned last. Understandably, the exposition could \NFolio{MB2}{566}not always be kept uniform. This was unavoidable because the only course that seemed right to me was to treat Möbius's notes with due respect and give more of an account than a reworking.

Möbius used stereographic projection almost exclusively in constructing the figures. Wherever he merely indicated the figures without drawing them in full himself, I have completed them from his sketches.

\Right{Dr. Curt Reinhardt.}
\NFolio{MB2}{567}\Head{\HeadMark{NII-h2069}{I. Expressing the Equality and Similarity of Two Figures by an Equation}I. Expressing the Equality and Similarity of Two Figures by an Equation.}
\SecKey{NII-s1}§ 1. \emph{When two figures are equal and similar and the points \(A\), \(B\), \(C\), \(\ldots\) of one correspond to the points \(N\), \(O\), \(P\), \(\ldots\) of the other, we will express this in brief as}
\[ABC\ldots=NOP\ldots\tag{\(a\)}\]
\emph{in what follows}, or better still --- especially if there are rather more points to consider --- as
\[\begin{aligned}&ABCDEF\ldots\\={}&NOPQRS\ldots,\end{aligned}\tag{\(a^{*}\)}\]
since this notation lets us see at a glance which points are to correspond in the two figures, namely those that stand one above the other.

All that the equations \((a)\) and \((a^{*})\) say is that in two equal and similar figures the points \(A\) and \(N\), \(B\) and \(O\), \(\ldots\) correspond to each other. We can therefore put the points on one side of the equal sign in any other order, provided we rearrange the points on the other side in the same way. To put it another way for \((a^{*})\), all that matters is how the points in one row are paired with the points above or below them in the other. The order of the pairs themselves is arbitrary, so in place of \((a^{*})\) we could also write, for example,
\[\begin{aligned}&CDAFBE\ldots\\={}&PQNSOR\ldots\end{aligned}.\tag{\(a^{**}\)}\]

\SecKey{NII-s2}§ 2. \emph{A formula of the kind \((a)\) or \((a^{*})\), etc., except for the simplest of them, \(AB=NO\), is an equation only in form, not in meaning}. It is better \NFolio{MB2}{568}taken as a collection of several equations, since by the law of equality and similarity every quantity determined by two or more points of one figure has the same value as the quantity determined in the same way by the corresponding points of the other. Thus it follows, for example, from \((a^{*})\) or \((a^{**})\) that the segments satisfy \(AB=NO\), that the angles satisfy \(DCF=QPS\), that the area of triangle \(ACE\) equals that of triangle \(NPR\), that the perpendiculars dropped from point \(A\) onto the plane \(BCD\) and from \(N\) onto the plane \(OPQ\) are of equal length, and so on.

\emph{It follows further from the nature of equality and similarity that any two points derived in the same way, one from points of one figure and the other from the corresponding points of the other figure, also correspond to each other and can therefore be added at corresponding places in the equation expressing equality and similarity.} Thus, if in the relation expressed by \((a^{*})\), \(K\) and \(X\) denote the midpoints of the segments \(AB\) and \(NO\), \(L\) and \(Y\) the feet of the perpendiculars dropped from \(A\) onto \(BC\) and from \(N\) onto \(OP\), and \(M\) and \(Z\) the centers of gravity of the systems \(A\), \(B\), \(C\), \(D\) and \(N\), \(O\), \(P\), \(Q\), then we will also have
\[\begin{aligned}&ABCDE\ldots KLM\\={}&NOPQR\ldots XYZ\end{aligned}.\]

\SecKey{NII-s3}§ 3. From the same principle we can also conclude \emph{that if in \((a^{*})\) the points of one figure lie in a plane, and consequently so do those of the other, then the corresponding triangles \(NOP\) and \(QRS\) of the second figure are of the same sense or not according as the two triangles \(ABC\) and \(DEF\) of the first figure are of the same sense or not.} Thus if both figures lie in one and the same plane, then any two other corresponding triangles will be of the same sense or not according as two corresponding triangles \(ABC\) and \(NOP\) of the two figures are of the same sense or not. In the first case we will call the figures themselves \Sp{of the same sense}, and in the second \Sp{of opposite senses}.

\emph{The same applies, by analogy, to figures in space.} --- Two tetrahedra \(ABCD\) and \(NOPQ\) are of the same sense if, viewed from the points \(A\) and \(N\) written first in their expressions, the opposite triangles \(BCD\) and \(OPQ\) appear to have the same sense. Thus, if the two figures in \((a^{*})\) \NFolio{MB2}{569}are figures in space, any two other corresponding tetrahedra, and hence the figures as a whole, are of the same sense or of opposite senses according as two corresponding tetrahedra such as \(ABCD\) and \(NOPQ\) are of the same sense or of opposite senses.

Suppose two equal and similar figures \((a^{*})\) lie on the same sphere --- a case that will come up particularly often below. According as two corresponding spherical triangles, such as \(ABC\) and \(NOP\), are of the same sense or not, the same holds for any other pair of corresponding triangles, and hence for the two spherical figures themselves. This follows at once from what we noted above about figures in space, if we consider that for the two spherical figures the center of the sphere, which we will call \(\mathsf{M}\), corresponds as a point of one figure to itself in the other, and that two spherical triangles \(ABC\) and \(NOP\) have the same sense if and only if the tetrahedra \(\mathsf{M}ABC\) and \(\mathsf{M}NOP\) are of the same sense.

In what follows, when we want to take sense into account in equations like \((a^{*})\), we will put the sign \(+\) or \(-\) before one side, writing
\[\begin{aligned}&ABC\ldots\\=+&NOP\ldots\end{aligned}\text{ or }\begin{aligned}&ABC\ldots\\=-&NOP\ldots\end{aligned}\]
according as the two figures in the equation are of the same sense or of opposite senses.

\SecKey{NII-s4}§ 4. Two equal and similar plane figures \(ABCD\ldots\) and \(NOPQ\ldots\) can always be placed so that \(A\) and \(N\), \(B\) and \(O\), \(C\) and \(P\) coincide, and then the remaining pairs of corresponding points \(D\) and \(Q\), \(E\) and \(R\), \(\ldots\) will coincide as well. If, however, the two figures lie in one and the same plane and can move only in it, congruence of the triangles \(ABC\) and \(NOP\), and with it congruence of the whole figures, is possible only if those triangles, and hence the whole figures themselves, have the same sense.

If the two equal and similar figures \(ABC\ldots\) and \(NOP\ldots\) are figures in space and have the same sense, we can move one figure so that all its points coincide with the corresponding points of the other. This is no longer possible, however, if the figures are of opposite senses. For moving one figure is always confined to the three-dimensional space itself, in \NFolio{MB2}{570}which both figures lie, whereas, by analogy with what we noted about two figures in the plane, one of the figures would now have to be moved through a space of more dimensions to coincide with the other.

Finally, if \(ABC\ldots\) and \(NOP\ldots\) are two equal and similar figures lying on a sphere with center \(\mathsf{M}\), then they are of the same sense or not according as the corresponding equal and similar tetrahedra \(\mathsf{M}ABC\) and \(\mathsf{M}NOP\) are of the same sense or not. But by the preceding argument these tetrahedra can be made to coincide only in the first case. Consequently, two equal and similar spherical figures can likewise be superposed only if they are of the same sense, and in that case simply by moving one of them on the sphere.

\ShortRule
\Head{\HeadMark{NII-h2082}{II. On the Equations Expressing the Symmetry of a Figure and on Their Cycles}II. On the Equations Expressing the Symmetry of a Figure and on Their Cycles.}
\SecKey{NII-s5}§ 5. \emph{We call a figure symmetric if it is equal and similar to itself in more than one way.} For example, if \(AB\) and \(AC\) are the two legs of an isosceles triangle, we can equate it to itself as an equal and similar figure by making \(A\) correspond to \(A\), \(B\) to \(B\), and \(C\) to \(C\), but also by making \(A\) correspond to \(A\), \(B\) to \(C\), and \(C\) to \(B\). More briefly, \(ABC\) is equal to \(ABC\) and also to \(ACB\). Likewise an equilateral triangle \(ABC\) is equal to \(ABC\) and also to
\[BCA=CAB=CBA=ACB=BAC\]
and hence is equal and similar to itself in six different ways. An isosceles triangle is therefore a symmetric figure, and an equilateral triangle is so to a higher degree still. A scalene triangle, on the other hand, is not symmetric, since it is equal and similar to itself in only one way.

\emph{We can thus also explain the symmetry of a figure as consisting in the fact that its points, taken in an arbitrary order,} \NFolio{MB2}{571}\emph{correspond by the law of equality and similarity to the same points taken in one or more other orders. The symmetry can therefore always be expressed by one or more of the equations discussed above} --- equations with the same points on both sides, only in a different order, and with each point occurring just once on each side, for example
\[\begin{aligned}&ABCDEFG\\={}&FGBCEAD.\end{aligned}\]
Every equation of this kind therefore expresses a symmetric figure, and our main task will be to determine the shape the figure has in consequence of such an equation among its points.

\SecKey{NII-s6}§ 6. The \Sp{center of gravity} of the points in the equation is particularly useful in this investigation. For the points on one side of the equation are the same as those on the other, so the two sides have the same center of gravity. \emph{The center of gravity of a symmetric figure therefore corresponds to itself} (\Go{en-NII-s2}{§ 2}), and if we denote it by \(O\), as we will do throughout, we can also write the preceding equation as
\[\begin{aligned}&OABCDEFG\\={}&OFGBCEAD.\end{aligned}\]
At the same time we see from this \emph{that any two corresponding points in the equation are equally distant from the center of gravity \(O\)}, since by \Go{en-NII-s2}{§ 2} we have
\[\begin{array}{lll}OA=OF,&OB=OG,&OC=OB,\;OD=OC,\\OE=OE,&OF=OA,&OG=OD\end{array}.\]

Next, it follows from these seven equations that the four points \(B\), \(G\), \(C\), \(D\) are at equal distances from \(O\), and that \(A\) and \(F\) are likewise at equal distances from \(O\), with that distance independent of the first, while the point \(E\), which corresponds to itself, can lie at yet another distance from \(O\).

\SecKey{NII-s7}§ 7. For our further investigation it will certainly be helpful to choose the otherwise arbitrary order of the pairs of points, one above the other, that make up the equation so that we can see directly from the equation the individual groups of points lying at equal distances from the figure's center of gravity.

\NFolio{MB2}{572}To this end, let us start with an arbitrary pair, say \(\begin{pmatrix}B\\G\end{pmatrix}\) in the preceding equation, and follow it with the pair \(\begin{pmatrix}G\\D\end{pmatrix}\) whose upper point is the same as the lower point of the first. Then let the second pair be followed by the third, \(\begin{pmatrix}D\\C\end{pmatrix}\), whose upper point is the same as the lower point of the second, and so on. This will always be possible, since every point of the equation occurs once in its upper row and once in its lower row. But for that very reason we will eventually reach a pair \(\begin{pmatrix}C\\B\end{pmatrix}\) whose lower point is the same as the upper point of the first pair and which, by the rule we have given, would be followed by the first pair again. We will therefore call the sequence of pairs assembled up to that point a \Sp{cycle}, and the individual pairs the \Sp{terms of the cycle}. We will accordingly speak of a cycle of \Sp{length two}, of \Sp{length three}, and so on, or indeed of \Sp{length one} when the two points in the pair chosen as our starting point are identical.

Since every point of the cycle we have obtained occurs twice in it, the remaining pairs of the equation, if there are any, will consist entirely of points different from those in that cycle. So we can start with any of the remaining pairs and form a second cycle in the same way, then a third cycle from any pairs that are left, and so on until the equation is exhausted.

The equation set out in \Go{en-NII-s5}{§ 5} will therefore take the following form when arranged in cycles
\[\begin{aligned}&BGDCAFE\\={}&GDCBFAE,\end{aligned}\]
and will thus consist of a cycle of length four, a cycle of length two, and a cycle of length one.

If we also imagine the center of gravity \(O\) written before each side of the equation, as in \Go{en-NII-s6}{§ 6}, we see \emph{that all points belonging to one and the same cycle of the equation lie at equal distances from the center of gravity}, and so we have achieved our purpose.

\ShortRule
\NFolio{MB2}{573}\Head{\HeadMark{NII-h2093}{III. Construction of an Equation Consisting of a Single Cycle}III. Construction of an Equation Consisting of a Single Cycle.}
\SecKey{NII-s8}§ 8. An equation whose cycle has length one, such as \(A=A\), is an identity. Similarly, an equation with a cycle of length two, such as \(AB=BA\), is to be taken as an identity, since it is satisfied in every position of its two points. From an equation whose cycle has length three, such as
\[ABC=BCA\]
it follows that
\[AB=BC=CA\]
and so the three points in such an equation are the vertices of an equilateral triangle. They therefore cannot lie on a straight line, --- unless we take them to coincide at a point. \emph{But such coincidences are to be ruled out here, and always in what follows as well. The only constructions we will allow are those in which all the points denoted differently in the equation also occupy different positions in space}, since when points coincide we can no longer speak of their being symmetrically placed.

With this settled, an equation with a cycle of length four or more can no more be constructed on a straight line than one with a cycle of length three. We can see this at once, since the center of gravity of the figure would then also lie on the line and all the points of the cycle are equally distant from it. Thus, for an equation to be constructed on a straight line, all its cycles must have length two, with one exception that can also have length one and in that case contains the center of gravity of the figure. \emph{It remains, then, to investigate whether and how an equation formed by a cycle of length four or more can be constructed, either in the plane or in space.}

\SecKey{NII-s9}§ 9. Let \(n\) be the number of terms in the cycle and \(A\), \(B\), \(C\), \(D\), \(\ldots\), \(M\), \(N\) its \(n\) points in order. With their center of gravity \(O\) added, the equation to be constructed is therefore
\[\begin{aligned}&OABC\ldots MN\\={}&OBCD\ldots NA.\end{aligned}\tag{\(\alpha\)}\]
To carry out the construction first in a plane, \NFolio{MB2}{574}take the points \(O\) and \(A\) arbitrarily in that plane and draw a circle in it with center \(O\) and radius \(OA\). In addition to \(A\), the points \(B\), \(C\), \(\ldots\), \(N\) must lie on this circle, so that, as the equation says, the segments satisfy
\[AB=BC=CD=\ldots=MN=NA.\]
But of the \(n\) circular arcs bearing the same names, which are likewise all equal, any two consecutive arcs, and thus all of them, must have the same sense. For if, for example, the arcs \(AB\) and \(BC\) were of opposite senses, \(C\) would coincide with \(A\). Consequently each of the \(n\) arcs must be the \(n\)th part of \(360^{\circ}\), or of \(m\cdot 360^{\circ}\), where \(m\) denotes any positive integer that has no factor in common with \(n\). For if \(p\) were the greatest common factor of \(n\) and \(m\), the \(n\) points would coincide in groups of \(p\).

\emph{The plane figure satisfying equation \((\alpha)\) is therefore a regular \(n\)-gon \(AB\ldots N\)}, whose central angle can be \(=360^{\circ}:n\), \(=\omega\), and, subject to the restriction just noted, can also be \(=2\omega\), \(3\omega\), \(\ldots\), \((n-1)\omega\). --- Also, in agreement with the equation, the center of the polygon is the center of gravity of its vertices. We need only note further that in this construction the two figures equated in \((\alpha)\) also have the same sense.

\SecKey{NII-s10}§ 10. \emph{Let us now try to construct equation \((\alpha)\) on the assumption that its points \(A\), \(B\), \(\ldots\), \(N\) do not lie in a plane.} They then lie on a sphere with center \(O\).

First we see easily that the three points \(A\), \(B\), \(C\) cannot lie on a great circle of the sphere. For according to the equation,
\[ABC=BCD=CDE=\ldots\]
so \(B\), \(C\), \(D\) would lie on a great circle as well, and so would \(C\), \(D\), \(E\), etc. All the points would thus lie on a great circle, and hence in a plane, --- contrary to our assumption. The three points \(A\), \(B\), \(C\) must therefore be points on a small circle of the sphere.

But \(D\) cannot also lie on this small circle. For if \(A\), \(B\), \(C\), \(D\) lay on such a circle, then --- since the figures \(ABCD\) and \(BCDE\) are equal and similar and the three points \(B\), \(C\), \(D\) already determine the small circle --- \(E\) would also lie on it, and by \(BCDE=CDEF\) so would \(F\), \NFolio{MB2}{575}and so on. Thus all \(n\) points \(A\), \(B\), \(\ldots\), \(N\) would lie on a small circle and so would again lie in a plane. Indeed, this is ruled out simply because the center \(O\) of the sphere cannot be the center of gravity of points on a small circle.

Since \(A\), \(B\), \(C\), \(D\) do not lie on one circle, it follows further that the two equal and similar spherical triangles \(ABC\) and \(BCD\) are of opposite senses. For if the triangles satisfied
\[ABC=+BCD\]
(\Go{en-NII-s3}{§ 3}), we could evidently draw a circle through \(A\), \(B\), \(C\), \(D\), since the sides \(AB\), \(BC\), \(CD\) are equal and the angles \(ABC\) and \(BCD\) are equal and of the same sense.

Thus if the points \(A\), \(B\), \(\ldots\), \(N\) are to lie outside any one plane and still satisfy equation \((\alpha)\), we must set the triangles to satisfy
\[ABC=-BCD.\]
But then by \((\alpha)\) we also have
\[BCD=-CDE\]
and so on (\Go{en-NII-s3}{§ 3}). Thus any two consecutive spherical triangles in the sequence
\[ABC,\quad BCD,\quad CDE,\quad \ldots,\quad LMN,\quad MNA,\quad NAB\]
are of opposite senses. And since the last \(NAB\) is followed again by the first, the number of these triangles, and hence the equal number \(n\) of points \(A\), \(B\), \(\ldots\), \(N\), must be even.

Suppose then, for example, \(n=8\). Equation \((\alpha)\), with a minus sign put before one side because \(ABC=-BCD\) (\Go{en-NII-s3}{§ 3}), becomes
\[\begin{aligned}&ABCDEFGH\\=-&BCDEFGHA.\end{aligned}\tag{\(\alpha\)}\]
But this equation is identical with
\[\begin{aligned}&BCDEFGHA\\=-&CDEFGHAB;\end{aligned}\tag{\(\beta\)}\]
and from \((\alpha)\) and \((\beta)\) it follows that
\[\begin{aligned}&ABCDEFGH\\=+&CDEFGHAB,\end{aligned}\]
or, arranged in cycles,
\[\begin{aligned}&ACEGBDFH\\=+&CEGADFHB.\end{aligned}\tag{\(\gamma\)}\]
\NFolio{MB2}{576}Thus
\[ACE=+CEG\]
that is, the two spherical triangles \(ACE\) and \(CEG\) are equal and similar and have the same sense, from which it follows further that \(A\), \(C\), \(E\), \(G\) lie on a circle \(k\). Let \(P\) (on the sphere) be one pole of this circle. Then \(P\), as a point of equation \((\gamma)\), corresponds to itself, and we therefore have
\[PB=PD=PF=PH.\]
So \(B\), \(D\), \(F\), \(H\) also lie on a circle of which \(P\) is one pole, hence on a circle \(k'\) parallel to \(k\). This circle cannot be \(k\) itself, since otherwise all eight points \(A\), \(B\), \(\ldots\), \(H\) would lie in a plane.

Now in \((\alpha)\), the points \(A\), \(C\), \(E\), \(G\) correspond to the points \(B\), \(D\), \(F\), \(H\), and the circle \(k\) therefore corresponds to the circle \(k'\). Thus in \((\alpha)\) a plane \(\varepsilon\) drawn through the self-corresponding point \(O\) and parallel to either of the parallel circles \(k\), \(k'\) will also correspond to itself.

Now that we have proved that a plane can be drawn through \(O\) that corresponds to itself in \((\alpha)\), the solution of our problem presents no further difficulty. Drop perpendiculars from \(A\), \(B\), \(\ldots\), \(H\) onto \(\varepsilon\) and call their feet \(A_1\), \(B_1\), \(\ldots\), \(H_1\). In \((\alpha)\) these new points correspond to the feet of the perpendiculars dropped from \(B\), \(C\), \(\ldots\), \(A\) onto \(\varepsilon\), that is, \(B_1\), \(C_1\), \(\ldots\), \(A_1\). Thus if we add these points and the plane \(\varepsilon\) as new elements of equation \((\alpha)\), we get
\[\begin{aligned}&\varepsilon ABC\ldots GHA_1B_1C_1\ldots G_1H_1\\=-&\varepsilon BCD\ldots HAB_1C_1D_1\ldots H_1A_1.\end{aligned}\]
By this equation, and because \(A_1\), \(B_1\), \(\ldots\), \(H_1\) lie in one plane \(\varepsilon\), \(A_1B_1\ldots H_1\) is a regular octagon (\Go{en-NII-s9}{§ 9}). For the prefixed minus sign applies only to three-dimensional spaces and has no effect on the particular equation
\[A_1B_1\ldots H_1=B_1C_1\ldots A_1\]
whose points lie in a plane and whose two sides have the same sign (end of \Go{en-NII-s9}{§ 9}).

Further, by the equation above,
\[AA_1=BB_1=CC_1=\ldots=HH_1.\]
Finally, we can see from it that \(A\) and \(B\) cannot lie on the same side of \(\varepsilon\). For since the figures \(\varepsilon AB\), \(\varepsilon BC\), \(\varepsilon CD\), etc., are equal and similar, \(B\) and \(C\), \(C\) and \(D\), etc., and hence all eight points \(A\), \(B\), \(\ldots\), \(H\), would have to lie on the same \NFolio{MB2}{577}side of \(\varepsilon\). This is impossible because the center of gravity \(O\) of those points is to lie in \(\varepsilon\). Thus \(A\) and \(B\), and hence \(B\) and \(C\), \(C\) and \(D\), etc., lie on opposite sides of \(\varepsilon\).

Draw, then, a regular octagon \(A_1B_1\ldots H_1\). At its vertices \(A_1\), \(C_1\), \(E_1\), \(G_1\) erect equal perpendiculars \(A_1A\), \(\ldots\), \(G_1G\) on one side of its plane, and at \(B_1\), \(D_1\), \(F_1\), \(H_1\) erect perpendiculars \(B_1B\), \(\ldots\), \(H_1H\) of the same length on the other side. We will thus have found a system of points \(A\), \(B\), \(\ldots\), \(H\) that do not lie in a plane and yet satisfy equation \((\alpha)\).

We can now see for ourselves how to generalize the reasoning that led us to this construction of a cycle of length eight. We can therefore state the following theorem:

\emph{If an equation with a cycle of length \(n\), where \(n>2\), is to be constructed so that its \(n\) points do not lie in a plane, then \(n\) must be even. The \(n\) points of the cycle are then the endpoints of equal perpendiculars erected at the successive vertices of a regular \(n\)-gon, alternately on one side and on the other of its plane.}

\SecKey{NII-s11}§ 11. In finding the construction just given, the main thing was to show the existence of a plane \(\varepsilon\) that corresponds to itself in the equation to be constructed. Even without going through the reasoning by which we convinced ourselves that such a plane exists, reasoning suited only to this particular case, we can easily see a priori \emph{that for any system of points there must, at least in general, be a uniquely determined plane that, like the center of gravity, depends on all the points of the system in the same way, and that therefore corresponds to itself in the equation for the system if the system is symmetric.}

To this end, for a given system of points let the sum of the squares of the distances of the points from a given other point, from a line, or from a given plane be called the moment of the system with respect to that point, line, or plane. Now just as the center of gravity \(O\) of the system is the point at which the moment is smaller than at any other point, so in general there will be one and only one plane among all planes for which the moment of the system is a minimum, and which we can thus take, in a symmetric \NFolio{MB2}{578}system, as the plane that corresponds to itself. But this one plane must be drawn through \(O\). For if a plane \(\varepsilon'\) does not pass through \(O\), and the plane \(\varepsilon\) through \(O\) is parallel to it, then the moment for \(\varepsilon'\) is greater than the moment for \(\varepsilon\) by the square of the distance between \(\varepsilon\) and \(\varepsilon'\) multiplied by the number of points of the system. For let \(P\) be one of the \(n\) points of the system, and let \(Q\) and \(Q'\) be the feet, on a line with \(P\), of the perpendiculars dropped from \(P\) onto \(\varepsilon\) and \(\varepsilon'\). Then we have
\[PQ'=PQ+QQ'\]
consequently
\[PQ'^{2}=PQ^{2}+QQ'^{2}+2QQ'\cdot PQ\]
and
\[\sum(PQ'^{2})=\sum(PQ^{2})+n\cdot QQ'^{2}+2QQ'\cdot \sum(PQ).\]
But by the nature of the center of gravity,
\[\sum(PQ)=0\]
hence, etc.

Further, let \([O]\), \([l]\) and \([\varepsilon]\) denote the moments of the system with respect to point \(O\), a line \(l\) and a plane \(\varepsilon\), respectively. Then we see easily that if \(l\) and \(\varepsilon\) intersect at right angles at \(O\),
\[[l]+[\varepsilon]=[O]\]
and thus \([l]\) has a maximum and \([\varepsilon]\) a minimum at the same time. Now \([l]\) is precisely what mechanics calls the moment of inertia about the axis \(l\) if we assign to each point of the system a mass \(=1\). And we know that among all the axes that can be drawn through one and the same point there is in general one and only one for which the moment of inertia is a maximum. The plane in question is therefore the one that meets at right angles at \(O\) the axis for which, among all axes through \(O\), the moment of inertia of the system is a maximum.

As mechanics teaches us, however, it can also happen that for all the axes through \(O\) in a certain plane, and not just for one axis, the moments are equally large and greater than for any other axis through \(O\). In that case we would have to take that plane itself, for which the moment would be greater than for any other plane through \(O\), as the plane \(\varepsilon\) that corresponds to itself in the equation.

Thus, except in the still possible case in which the moments are equal for all axes through \(O\) and consequently also for all planes through \(O\), \NFolio{MB2}{579}we may assume that for any system of points there is a plane \(\varepsilon\) unique of its kind, and hence one that corresponds to itself in the equation for a symmetric figure. This can make it easier to work out the properties of the figure in various cases. --- To indicate briefly how this helps with the problem posed in the preceding section, first show in the same way as there that any two consecutive points in the sequence \(A\), \(B\), \(C\), \(\ldots\), \(N\) must lie on opposite sides of the assumed plane \(\varepsilon\), and conclude from this that \(n\) must be even. All that remains is to drop perpendiculars from \(A\), \(B\), \(\ldots\), \(N\) onto \(\varepsilon\) and to show, again as there, that these perpendiculars must be equal in length and their feet must form a regular \(n\)-gon.

\SecKey{NII-s12}§ 12. \Sp{The construction of equation \((\alpha)\) in space}, which by what precedes is possible only for an even number \(n\), \(=2m\), of points \(A\), \(B\), \(\ldots\), \(N\), can, \Sp{when \(m\) is odd}, also be carried out by starting with the regular \(m\)-gon constructed in a plane \((\varepsilon)\) in place of an \(n\)-gon or \(2m\)-gon. For any \(m\)-gon can also be regarded as a \(2m\)-gon whose last \(m\) vertices coincide in order with its first \(m\). If \(m\) is taken to be odd, then of the \(2m\) equal perpendiculars to be erected at the successive vertices of the \(m\)-gon \(A_1B_1\ldots N_1\) regarded as a \(2m\)-gon, alternately on one side and on the other of \(\varepsilon\), the first and \(m\)th will lie on the same side of \(\varepsilon\). Hence the first and the \((m+1)\)th, both to be erected at \(A_1\), will point in opposite directions, and so will the second and \((m+2)\)th to be erected at \(B_1\), and so on. Thus in this construction too all the endpoints of the \(2m\) perpendiculars, that is, the \(n\) points \(A\), \(B\), \(\ldots\), \(N\) of equation \((\alpha)\), occupy distinct positions.

For example, take \(m=3\). The figure determined by the equation
\[\begin{aligned}&ABCDEF\\=-&BCDEFA\end{aligned}\]
can be constructed by drawing a regular hexagon \(A_1B_1\ldots F_1\) in a plane, say a horizontal one, and erecting equal vertical segments \(A_1A\), \(B_1B\), \(\ldots\), \(F_1F\) alternately upward and downward. It can also be constructed with a regular horizontal triangle \(A_1B_1C_1\) and the \NFolio{MB2}{580}equal vertical segments \(A_1A\), \(B_1B\), \(C_1C\), \(A_1D\), \(B_1E\), \(C_1F\) directed alternately upward and downward.

By contrast the equation
\[\begin{aligned}&ABCD\\=-&BCDA,\end{aligned}\]
where \(m=2\), can be constructed only by drawing a square \(A_1B_1C_1D_1\) in \(\varepsilon\), and cannot be constructed with a mere digon \(A_1B_1\). For in that case the endpoints \(A\) and \(C\) (\(B\) and \(D\)) of the perpendiculars erected at \(A_1\) (\(B_1\)) would coincide.

\SecKey{NII-s13}§ 13. By \Go{en-NII-s9}{§ 9}, equation \((\alpha)\), when constructed in a plane, gives a regular polygon \(AB\ldots N\). And conversely, if \(A\), \(B\), \(\ldots\), \(N\) are the successive vertices of a regular polygon, then equation \((\alpha)\) holds among them. We can therefore simply take this equation as the definition of a regular polygon, provided we require its construction to take place in a plane. But now that we have learned to construct the same equation so that its points do not lie in a plane, it seems fitting to broaden the notion of a regular polygon and extend it to all figures that satisfy equation \((\alpha)\).

\emph{We are therefore to call a polygon regular, quite generally, if every two of its sides (such as \(AB\) and \(BC\)) are equal and if every two diagonals that span the same number of sides (such as \(AC\) and \(BD\), \(AD\) and \(BE\), etc.) are equal}, since equation \((\alpha)\) follows from a sufficient number of such equalities. Thus, for example, the quadrilateral \(ABCD\) is regular if
\[AB=BC=CD=DA\text{ and }AC=BD.\]
This defines the nonplanar regular quadrilateral as well as the plane regular quadrilateral (square).

\SecKey{NII-s14}§ 14. By \Go{en-NII-s10}{§§ 10} and \Go{en-NII-s12}{12} there are two forms of nonplanar regular polygons, which we will distinguish in what follows by adding the words ``\Sp{of the first kind, of the second kind}.'' \emph{A nonplanar regular polygon \(\Pi\) of the first (second) kind will thus be one for which the polygon used in constructing it in plane \(\varepsilon\) has as many (half as many) vertices as \(\Pi\) itself.}

The number of vertices of a plane regular polygon is arbitrary. For a nonplanar polygon it can only be even, and in fact for one of the first kind it can be any even \NFolio{MB2}{581}number at all, while for one of the second kind it can only be twice an odd number.

Conversely, we conclude that a regular polygon whose number of vertices is \(n=3\), \(5\), \(7\), \(\ldots\), \(2m+1\) can be constructed in only one way, namely as a plane polygon. If \(n=4\), \(8\), \(12\), \(\ldots\), \(4m\), it can be constructed in two ways, namely as a plane polygon and as a nonplanar polygon of the first kind. Finally, if \(n=6\), \(10\), \(14\), \(\ldots\), \(4m+2\), it can be constructed in three ways, since it can be a plane polygon, a nonplanar polygon of the first kind, or one of the second kind as well.

Compare the following figures for \(n=3\), \(4\), \(5\), \(6\). To draw them, the regular \(n\)-gons in space for the cases \(n=4\), \(6\) were projected stereographically onto their self-corresponding plane \(\varepsilon\) (cf. \Go{en-NII-s10}{§§ 10}--\Go{en-NII-s12}{12}).

\Figs{\OneFig{MB2_581.1_7}{1--7}}
\SecKey{NII-s15}§ 15. Just as the vertices of a regular polygon lie on a circle and its center is called the center of the polygon, so the vertices of a nonplanar regular polygon (a \(2m\)-gon) lie on a sphere, whose center is to be called the \Sp{center of the polygon}. Moreover, the \(2m\) vertices of such a polygon fall into two systems of \(m\) vertices each. Each system forms a plane regular \(m\)-gon on a circle of the sphere, and the two circles have a common axis. Let us call this axis, from which all \(2m\) vertices are equally distant, the \Sp{axis} or \NFolio{MB2}{582}the \Sp{midline of the \(2m\)-gon}. Finally, take the plane of the great circle belonging to this axis, or equivalently the plane through the center of the \(2m\)-gon, denoted above by \(\varepsilon\) and intersecting the axis at right angles. The two sets of \(m\) vertices each are equally far away on opposite sides of it. Let us call it the \Sp{midplane of the \(2m\)-gon}.

Note also that since any two consecutive vertices of the nonplanar \(2m\)-gon lie on opposite sides of its midplane, the midpoints of all its sides lie in the midplane. If the \(2m\)-gon is of the second kind, these midpoints coincide in pairs, namely the midpoints of the first and the \((m+1)\)th side, of the second and the \((m+2)\)th, and so on. Thus in general the midpoints of any two opposite sides coincide.

In nonplanar \(2m\)-gons the system of \(m\) \Sp{main diagonals} deserves particular attention. These are the diagonals connecting two opposite vertices of the \(2m\)-gon, the \(i\)th and the \((m+i)\)th. Any two opposite vertices lie on the same side or on opposite sides of the midplane according as \(m\) is even or odd. From this we see easily that for a \(2m\)-gon of the first kind, if \(m\) is odd, all \(m\) main diagonals are bisected by the center of the \(2m\)-gon, just as in a plane \(2m\)-gon. But if \(m\) is even, they are parallel to the midplane and bisected at right angles by the axis, alternately at the centers of the two plane \(m\)-gons into which the nonplanar \(2m\)-gon can be decomposed. Finally, if the \(2m\)-gon is of the second kind, then \(m\) is odd and the \(m\) main diagonals are bisected at right angles by the midplane. --- Thus all \(m\) main diagonals of a nonplanar regular \(2m\)-gon are bisected either by the center, at right angles by the midline, or at right angles by the midplane. In other words:

\emph{Any two opposite vertices of a nonplanar regular polygon are symmetrically placed with respect to its center, its midline, or its midplane.} (Cf. \Go{en-NII-s24}{§ 24})

\NFolio{MB2}{583}\Head{\HeadMark{NII-h2129}{IV. Construction of an Equation Containing More Than One Cycle on a Straight Line and in a Plane}IV. Construction of an Equation Containing More Than One Cycle on a Straight Line and in a Plane.}
\SecKey{NII-s16}§ 16. In an equation to be constructed on a straight line the cycles can only have lengths one and two (\Go{en-NII-s8}{§ 8}). Let \(A=A\) be one of the cycles of length one and let \(BC=CB\), \(DE=ED\), etc., be the cycles of length two of such an equation, so that the equation itself is
\[\begin{aligned}&ABCDE\ldots\\={}&ACBED\ldots\end{aligned}.\]

We thus have \(AB=AC\), \(AD=AE\), and so on. The pairs of points forming the cycles of length two therefore have a common midpoint. This is also the position of the point forming a cycle of length one, if there is such a cycle in the equation. And there can be only one cycle of length one in the equation, since otherwise several points denoted differently would coincide (\Go{en-NII-s8}{§ 8}).

\emph{The points of a symmetric figure on a straight line therefore lie in pairs at equal distances on opposite sides of one and the same point of the line --- the center of gravity of them all.}

\SecKey{NII-s17}§ 17. Let us now try to construct an equation consisting of two cycles, each with more than two terms. Let the points of one cycle be \(A\), \(B\), \(C\), \(\ldots\), \(N\) and those of the other \(A'\), \(B'\), \(C'\), \(\ldots\), \(N'\). Call the number of points of the first cycle \(n\) and that of the second \(n'\), and let \(O\) be the center of gravity of all \(n+n'\) points. The equation to construct is thus
\[\begin{aligned}&OAB\ldots NA'B'\ldots N'\\={}&OBC\ldots AB'C'\ldots A',\end{aligned}\tag{\(a\)}\]
from which we conclude first that \(ABC\ldots N\) is a regular \(n\)-gon and \(A'B'C'\ldots N'\) a regular \(n'\)-gon, and that both polygons have a common center \(O\).

If equation \((a)\) is to be constructed in a plane, the two sides of the equation
\[\begin{aligned}&OAB\ldots N\\={}&OBC\ldots A\end{aligned}\]
\NFolio{MB2}{584}are of the same sense (end of \Go{en-NII-s9}{§ 9}). Hence both sides of \((a)\) are so too (\Go{en-NII-s3}{§ 3}), and consequently the angles \(AOA'\) and \(BOB'\), which are equal by \((a)\), have the same sense as well. Thus
\[AOA'+A'OB=A'OB+BOB'\]
that is,
\[AOB=A'OB'.\]
The two regular polygons therefore have equal central angles of the same sense. But this is possible, \emph{and equation \((a)\) can therefore be constructed in a plane, only if \(n'=n\), that is, only if the two cycles of the equation have equally many terms, say \(n\).} The common central angle is then \(=m\cdot 360^{\circ}:n\), where \(m\) denotes a number that has no factor in common with \(n\) (\Go{en-NII-s9}{§ 9}).

To construct the figure itself, we can choose arbitrarily the common center \(O\) and the common sense of both \(n\)-gons, a vertex \(A\) of one and a vertex \(A'\) of the other \(n\)-gon, and the number \(m\). Once these have been fixed, draw two circles about \(O\) as center with radii \(OA\) and \(OA'\), divide \(m\) times the circumference of each into \(n\) equal parts, starting at \(A\) and \(A'\), respectively, and proceeding in the same sense, and label the points of division in order by \(B\), \(C\), \(\ldots\), \(N\) and \(B'\), \(C'\), \(\ldots\), \(N'\), respectively. The resulting figure will satisfy equation \((a)\).

\SecKey{NII-s18}§ 18. It is clear from what precedes that for an equation made up of three or more cycles of length greater than two to be constructed in a plane, each cycle must likewise have the same number of terms, \(=n\), and all these cycles are to be represented by as many concentric regular \(n\)-gons. The common center of these \(n\)-gons and one vertex of each can be chosen arbitrarily in the plane. These choices, together with the common central angle, \(=m\cdot 360^{\circ}:n\), and the common sense in which the vertices are to follow one another in each \(n\)-gon, completely determine all the remaining points in the equation. Finally, the equation can also contain a cycle of length one, whose point is the common center of the \(n\)-gons.

\SecKey{NII-s19}§ 19. We still have to consider separately the case excluded above in which cycles of length two occur in the equation to be constructed in a plane. For \NFolio{MB2}{585}it is easy to see that a cycle of length two and a longer cycle cannot occur together in such an equation. If, for example, we set
\[\begin{aligned}&OABA'B'C'\\={}&OBAB'C'A'\end{aligned},\]
then \(A'B'C'\) would be an equilateral triangle and \(O\) its center of gravity. Further, both sides of the equation would be of the same sense, since \(A'B'C'\) and \(B'C'A'\) are. Consequently the angles would satisfy (\Go{en-NII-s17}{§ 17})
\[AOB=A'OB'=120^{\circ}.\]
The points \(O\), \(A\), \(B\) would therefore fail to lie on a straight line, and hence \(O\) could not be the center of gravity of \(A\), \(B\), \(A'\), \(B'\), \(C'\).

An equation with several cycles of length two and with no other cycles, such as
\[\begin{aligned}&OABA'B'A''B''\ldots\\={}&OBAB'A'B''A''\ldots,\end{aligned}\tag{\(b\)}\]
can indeed be constructed in much the same way as an equation in \Go{en-NII-s18}{§ 18} whose cycles all have length three, or all have length four, and so on. Give the digons \(AB\), \(A'B'\), \(A''B''\), \(\ldots\) a common midpoint \(O\) and, after choosing \(O\), \(A\), \(A'\), \(\ldots\) arbitrarily in the plane, find the points \(B\), \(B'\), \(\ldots\) by extending \(AO\), \(A'O\), \(A''O\), \(\ldots\) and laying off the segments so that \(OB=AO\), \(OB'=A'O\), \(OB''=A''O\), \(\ldots\). Now from the equation
\[OAB=OBA\]
we cannot infer straight away that \(O\) is the midpoint of the digon \(AB\), but only that \(O\) lies at equal distances from \(A\) and \(B\), whereas in the equation
\[OAB\ldots N=OBC\ldots A\]
\(O\) is the center of the regular polygon \(AB\ldots N\). We may therefore expect another way of constructing \((b)\) in which the midpoints of \(AB\), \(A'B'\), \(A''B''\), \(\ldots\) do not coincide.

In fact each of these midpoints corresponds to itself in \((b)\) (\Go{en-NII-s2}{§ 2}), so that if we denote them by \(M\), \(M'\), \(M''\), \(\ldots\), respectively, we have
\[\begin{aligned}&MABM'A'B'M''A''B''\ldots\\={}&MBAM'B'A'M''B''A''\ldots\end{aligned}.\]

The angles therefore satisfy \NFolio{MB2}{586}\[\EqKey{en-eq-2140-1}M'MA=M'MB\tag{1}\]
\[\EqKey{en-eq-2140-2}M''MA=M''MB\tag{2}\]
and so on. But \(M\) lies on a straight line with \(A\), \(B\) and between them, so by \Go{en-eq-2140-1}{(1)}
\[M'MA=M'MB=90^{\circ}\]
and hence \(MM'\) is perpendicular to \(AB\). Likewise by \Go{en-eq-2140-2}{(2)}, \(MM''\) is perpendicular to \(AB\), and so on. The midpoints \(M\), \(M'\), \(M''\), \(\ldots\) therefore lie on a straight line perpendicular to \(AB\) and, for the same reason, to each of the other lines \(A'B'\), \(A''B''\), \(\ldots\). In other words, the lines \(AB\), \(A'B'\), \(A''B''\), \(\ldots\) are bisected at right angles by one and the same straight line. It is now clear how to find the remaining points of the pairs if that line, the \Sp{midline}, and one point from each pair \(A\) and \(B\), \(A'\) and \(B'\), \(\ldots\) are given arbitrarily.

\SecKey{NII-s20}§ 20. \Sp{Additions}. \emph{a}) The midpoints of \(AB\), \(A'B'\), \(\ldots\) either coincide or do not, so there is no third way of constructing equation \((b)\) besides the two just given. In the first the points of the figure are symmetric in pairs with respect to a point, and in the second they are symmetric in pairs with respect to a straight line.

\emph{b}) In the first construction the two corresponding triangles \(OAA'\) and \(OBB'\) evidently have the same sense, so the two sides of \((b)\) have the same sign. In the second, on the other hand, the two corresponding triangles \(M'MA\) and \(M'MB\) are of opposite senses, so the two sides of \((b)\) have opposite signs. Accordingly, in the first case we can make the figure coincide with itself (\(A\) with \(B\), \(A'\) with \(B'\), \(\ldots\)) by a rotation of \(180^{\circ}\) about the point \(O\) in the plane itself, whereas in the second case a rotation of the figure through \(180^{\circ}\) about the midline as axis produces coincidence.

\emph{c}) An equation consisting only of cycles of length two, as well as an equation in which one cycle of length one is added to the cycles of length two, can be constructed either way. In the first construction the point of the cycle of length one is the common midpoint of the pairs of points. In the second it is an arbitrary point on the midline, since every point on that line corresponds to itself. But an equation with cycles of length two and \NFolio{MB2}{587}two or more cycles of length one can be constructed only in the second way, with the points of the cycles of length one taken arbitrarily on the midline.

\ShortRule
\Head{\HeadMark{NII-h2145}{V. Construction in Space of an Equation Made Up of Several Cycles}V. Construction in Space of an Equation Made Up of Several Cycles.}
\SecKey{NII-s21}§ 21. Here too we will first try to construct an equation
\[\EqKey{en-eq-2146-a}\begin{aligned} &AB\ldots NA'B'\ldots N' \\ ={}&BC\ldots AB'C'\ldots A' \end{aligned} \tag{\(a\)}\]
consisting of two cycles of more than two terms, one of length \(n\) and one of length \(n'\).

The easiest way to find the procedure to follow is to use the self-corresponding midplane \(\varepsilon\) of the system of \(n+n'\) points, which passes through the center of gravity \(O\) (\Go{en-NII-s11}{§ 11}). Indeed, denote the feet of the perpendiculars dropped from \(A\), \(B\), \(C\), \(\ldots\), \(N\), \(A'\), \(B'\), \(C'\), \(\ldots\), \(N'\) onto \(\varepsilon\) by \(\mathrm{A}\), \(\mathrm{B}\), \(\Gamma\), \(\ldots\), \(\mathrm{N}\), \(\mathrm{A}'\), \(\mathrm{B}'\), \(\Gamma'\), \(\ldots\), \(\mathrm{N}'\). Since by equation \Go{en-eq-2146-a}{(\(a\))}, \(B\) corresponds to \(A\), \(C\) to \(B\), \(\ldots\), we also have \(\mathrm{B}\) corresponding to \(\mathrm{A}\), \(\Gamma\) to \(\mathrm{B}\), \(\ldots\), and therefore
\[\EqKey{en-eq-2147-aS}\begin{aligned} &\varepsilon OAB\ldots NA'B'\ldots N'\mathrm{A}\mathrm{B}\ldots \mathrm{N}\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}' \\ ={}&\varepsilon OBC\ldots AB'C'\ldots A'\mathrm{B}\Gamma\ldots \mathrm{A}\mathrm{B}'\Gamma'\ldots \mathrm{A}' \end{aligned}. \tag{\(a^{*}\)}\]
Thus \(\mathrm{A}\mathrm{B}\ldots \mathrm{N}\) and \(\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}'\) are two regular polygons in \(\varepsilon\) with common center \(O\), the same sense, equal central angles and therefore equally many vertices, \(=n\) (\Go{en-NII-s17}{§ 17}). \emph{Hence the two polygons \(AB\ldots N\) and \(A'B'\ldots N'\), which are regular by \Go{en-eq-2146-a}{(\(a\))}, also have the same number of vertices}, \(=n\), and it remains only to determine the relative positions and the nature of these two \(n\)-gons.

By \Go{en-eq-2147-aS}{(\(a^{*}\))} the figures satisfy \(\varepsilon AA'=\varepsilon BB'\). Thus, if \(A\) and \(A'\) are on the same side (opposite sides) of \(\varepsilon\), then \(B\) and \(B'\) are on the same side (opposite sides) of \(\varepsilon\). It follows easily that \(A'\) and \(B'\) lie on the same side or on opposite sides of \(\varepsilon\) according as \(A\) and \(B\) are on the same side or on opposite sides of \(\varepsilon\).

In the \Sp{first case}, by \NFolio{MB2}{588}\[\varepsilon AB=\varepsilon BC=\ldots=\varepsilon NA\]
all \(n\) vertices \(A\), \(B\), \(\ldots\), \(N\) lie on the same side of \(\varepsilon\), and similarly by
\[\varepsilon A'B'=\varepsilon B'C'=\ldots=\varepsilon N'A'\]
all \(n\) vertices \(A'\), \(B'\), \(\ldots\), \(N'\) lie on the same side of \(\varepsilon\). For this reason, and because \(\mathrm{A}A\), \(\mathrm{B}B\), \(\ldots\) \(\mathrm{N}N\) are perpendicular to \(\varepsilon\) and are equal by \Go{en-eq-2147-aS}{(\(a^{*}\))}, \(AB\ldots N\) is a regular plane \(n\)-gon parallel to \(\varepsilon\). Its center lies on the midline through \(O\) perpendicular to \(\varepsilon\) (the axis of the \(n\)-gon), its sense is the same as that of \(\mathrm{A}\mathrm{B}\ldots \mathrm{N}\), and its central angle equals that of the same \(n\)-gon. Likewise \(A'B'\ldots N'\) is a regular plane \(n\)-gon parallel to \(\varepsilon\), with the same axis, sense, and central angle as \(\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}'\). Since \(\mathrm{A}\mathrm{B}\ldots \mathrm{N}\) and \(\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}'\) have the same axis and sense and equal central angles (\Go{en-NII-s17}{§ 17}), we conclude that in this first case \(AB\ldots N\) and \(A'B'\ldots N'\) are two regular plane \(n\)-gons with a common axis, the same sense, and equal central angles.

In the \Sp{second case} \(A\) and \(B\), and hence \(A'\) and \(B'\) as well, lie on opposite sides of \(\varepsilon\), so that this case can occur only if \(n\) is even (\Go{en-NII-s10}{§ 10}). Here \(AB\ldots N\) and \(A'B'\ldots N'\) are two nonplanar regular \(n\)-gons with the same center \(O\) and the same midplane \(\varepsilon\) and thus also the same axis. Their projections onto the midplane are two regular polygons \(\mathrm{A}\mathrm{B}\ldots \mathrm{N}\) and \(\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}'\) with the same sense and equal central angles \(\mathrm{A}O\mathrm{B}\) and \(\mathrm{A}'O\mathrm{B}'\). --- If \(n\) is twice an odd number and, as is then possible (\Go{en-NII-s12}{§ 12}), one of the two \(n\)-gons, \(AB\ldots N\), is constructed as a nonplanar polygon of the second kind, then \(\mathrm{A}\mathrm{B}\ldots \mathrm{N}\) is an \(\frac{1}{2}n\)-gon. Because the central angles of the projections are equal, \(\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}'\) must also be an \(\frac{1}{2}n\)-gon, and consequently \(A'B'\ldots N'\) must also be a nonplanar \(n\)-gon of the second kind. --- At the same time we see from the equation that holds by \Go{en-eq-2147-aS}{(\(a^{*}\))} and still holds when \(\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}'\) is an \(\frac{1}{2}n\)-gon,
\[\begin{aligned} &AB\ldots N\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}' \\ ={}&BC\ldots A\mathrm{B}'\Gamma'\ldots \mathrm{A}', \end{aligned}\]
that if \(n\) (\(>2\)) is twice an odd number, we can also construct an equation with a cycle of length \(n\) and a cycle of length \(\frac{1}{2}n\), hence an equation with two cycles of unequal lengths. We do so by representing the cycle of length \(\frac{1}{2}n\) by a regular plane \(\frac{1}{2}n\)-gon \(\mathrm{A}'\mathrm{B}'\ldots \mathrm{N}'\), and the one of length \(n\) by a nonplanar regular \NFolio{MB2}{589}\(n\)-gon \(AB\ldots N\) of the second kind that has its center and axis in common with the \(\frac{1}{2}n\)-gon.

\Sp{Addition}. Draw a sphere about center \(O\) with radius \(OA\). In the first of the two cases just discussed, the points \(A\), \(B\), \(\ldots\), \(N\) lie on a circle of the sphere that is in general a small circle, and the two spherical triangles \(ABC\) and \(BCD\) are of the same sense. So too are the two corresponding pyramids \(OABC\) and \(OBCD\) in equation \Go{en-eq-2146-a}{(\(a\))}, and thus the two sides of \Go{en-eq-2146-a}{(\(a\))} have the same sign. In the second case, on the other hand, the signs of the two sides differ, since, as we already know (\Go{en-NII-s10}{§ 10}), the two sides of the equation
\[\begin{aligned} &AB\ldots N \\ ={}&BC\ldots A, \end{aligned}\]
have opposite signs when the equation is not constructed in a plane.

\SecKey{NII-s22}§ 22. If an equation with three or more cycles, each of more than two terms, is to be constructed in space, we need only consider that what was said in the preceding section about an equation with two cycles must hold for any two of these cycles. The following then becomes clear:

\emph{In general each cycle of the equation must have one and the same number, \(=n\), of terms. These cycles are to be represented by as many regular \(n\)-gons with a common axis and with orthogonal projections of the same sense and equal central angles onto a plane intersecting the axis at right angles. Further, in general these \(n\)-gons must all be of the same kind, that is, they must all be either}

\emph{a}) \emph{plane \(n\)-gons, or}

\emph{b}) \emph{nonplanar polygons of the first kind, or}

\emph{c}) \emph{nonplanar polygons of the second kind,}

\noindent \emph{and it should be added that in case a) the centers of the \(n\)-gons can be arbitrary points of the common axis, whereas in cases b) and c) they must coincide at a point \(O\) of the axis.}

As for the choice among these three constructions, whatever integer \(n\) is (\(>2\)), each of the \(n\)-gons can be constructed as a plane polygon. In the special case when \(n\) is even we can use nonplanar polygons of the first kind in place of the plane \(n\)-gons, and in the still more special case when \(n\) is twice an odd number we can use nonplanar polygons of the second kind.

\NFolio{MB2}{590}The data to be chosen arbitrarily in the construction itself are

1) one vertex of each \(n\)-gon,

2) the common axis of the \(n\)-gons,

3) the common sense, and

4) the common central angle in the projection, or in its place the integer \(m\) relatively prime to \(n\). From this we get the central angle in the projection for plane \(n\)-gons and for nonplanar \(n\)-gons of the first kind,
\[=m\cdot 360^{\circ}:n\]
and for nonplanar polygons of the second kind,
\[=2m\cdot 360^{\circ}:n.\]
For nonplanar \(n\)-gons we add

5) their common center \(O\), on the axis.

An equation with cycles of length \(n\), moreover, can contain any number of cycles of length \(\frac{1}{2}n\) as well whenever \(n\) is twice an odd number. The former are to be represented by nonplanar \(n\)-gons of the second kind, the latter by plane \(\frac{1}{2}n\)-gons with the same axis and center \(O\) as the former, and thus lying in the midplane.

\SecKey{NII-s23}§ 23. If the cycles of length \(n\) in the equation are represented by plane \(n\)-gons and one vertex of one of these \(n\)-gons, say vertex \(A\) of the \(n\)-gon \(AB\ldots N\), is taken somewhere on the axis itself, then the remaining \(n-1\) vertices \(B\), \(C\), \(\ldots\), \(N\) coincide with this vertex \(A\). The construction is the same as if the cycle of length one \(A=A\) had stood in the equation in place of the cycle of length \(n\)
\[AB\ldots N=BC\ldots A.\]

If \(n\) is even and, as is then possible, nonplanar \(n\)-gons are used to represent the cycles, then when \(A\) is taken on the axis, \(B\) also lies on it, in such a way that \(O\), the common center of the nonplanar \(n\)-gons, is also the midpoint of \(AB\). The remaining \(n-2\) points \(C\), \(D\), \(\ldots\), \(N\) of the cycle coincide alternately with \(A\) and \(B\). In this case the cycle of length \(n\)
\[AB\ldots N=BC\ldots A\]
therefore reduces to a cycle of length two \(AB=BA\), and it reduces to a cycle of length one \(A=A\) only if we make \(A\) coincide with \(O\). --- From this we draw the following conclusions:

\NFolio{MB2}{591}1) An equation with one or more cycles of length \(n\) can also contain any number of cycles of length one. The cycles of length \(n\) are then to be constructed as plane \(n\)-gons, and the points of the cycles of length one are to be chosen arbitrarily on the axis. If there is only one cycle of length one, then the \(n\)-gons can also be nonplanar, in which case the point of the cycle of length one is the common center \(O\).

2) An equation with cycles of length \(n\) can also contain any number of cycles of length two when \(n\) is even. The \(n\)-gons must then have a common center \(O\), and therefore one of them is plane only if it is constructed in the midplane. The two points of each cycle of length two are to be represented by two points of the axis lying symmetrically with respect to \(O\).

3) An equation with cycles of length \(n\) and two or more cycles of length one cannot contain any cycle of length two. And if one or more cycles of length two are added to the cycles of length \(n\), there can be at most one further cycle of length one, represented by \(O\).

\SecKey{NII-s24}§ 24. It remains to find how to construct in space an equation made up only of cycles of length two
\[\begin{aligned} &ABA'B'A''B''\ldots \\ ={}&BAB'A'B''A''\ldots \end{aligned}.\]
Just as in constructing the same equation in a plane (\Go{en-NII-s19}{§ 19}), we may begin here by assuming that the midpoints \(M\), \(M'\), \(M''\), \(\ldots\) of the digons \(AB\), \(A'B'\), \(A''B''\), \(\ldots\) coincide at a point \(O\). Then after choosing \(A\), \(A'\), \(A''\), \(\ldots\) and \(O\) arbitrarily, we find the points \(B\), \(B'\), \(B''\), \(\ldots\) by extending \(AO\), \(A'O\), \(\ldots\) beyond \(O\) and laying off the segments \(OB\), \(OB'\), \(\ldots\) equal respectively to \(AO\), \(A'O\), \(\ldots\).

But the equation can also be constructed without making the midpoints \(M\), \(M'\), \(M''\), \(\ldots\) coincide. Then we see, as in the place cited, that \(MM'\) must be perpendicular to \(AB\) and \(A'B'\), \(MM''\) to \(AB\) and \(A''B''\), \(M'M''\) to \(A'B'\) and \(A''B''\), and so on. If, therefore, as in \Go{en-NII-s19}{§ 19}, we further assume that \(M\), \(M'\), \(M''\), \(\ldots\) lie on a straight line \(l\), each of the digons \(AB\), \(A'B'\), \(\ldots\) is bisected at right angles by \(l\). Thus, after choosing \(A\), \(A'\), \(\ldots\) and \(l\) arbitrarily, we get \(B\), \(B'\), \(\ldots\) by dropping perpendiculars \(AM\), \(A'M'\), \(\ldots\) from \(A\), \(A'\), \(\ldots\) onto \(l\), etc.

\NFolio{MB2}{592}Finally, suppose the noncoincident points \(M\), \(M'\), \(M''\), \(\ldots\) are not to lie on a straight line either. Since \(MM'\), \(MM''\), \(MM'''\), \(\ldots\) are perpendicular to \(AB\) (\Go{en-NII-s19}{§ 19}), \(M'M\), \(M'M''\), \(M'M'''\), \(\ldots\) to \(A'B'\), and so on, it follows that \(M\), \(M'\), \(M''\), \(\ldots\) must lie in a plane \(\varepsilon\) bisecting \(AB\), \(A'B'\), \(A''B''\), \(\ldots\) at right angles. Thus, given arbitrary \(A\), \(A'\), \(\ldots\) and \(\varepsilon\), we find \(B\), \(B'\), \(\ldots\) by dropping perpendiculars from \(A\), \(A'\), \(\ldots\) onto \(\varepsilon\), and so on.

\emph{An equation with only cycles of length two can therefore be constructed in space in three ways, by placing the pairs of points of the individual cycles symmetrically with respect to a point (\(O\)), a straight line (\(l\)), or a plane (\(\varepsilon\)).}

There is no fourth construction, since the midpoints of the digons either coincide, or lie on a straight line, or do neither.

If, then, as we will do in what follows, we call a symmetry expressed by cycles of length two a \Sp{binary} symmetry, and similarly one represented by cycles of length three, four, etc., a \Sp{ternary}, \Sp{quaternary}, etc., symmetry, respectively, we can say that a binary symmetry in space can occur in three ways, namely with respect to a point, a straight line, or a plane, --- whereas only the first two kinds were possible in the case of binary symmetry of a plane figure.

\SecKey{NII-s25}§ 25. \Sp{Additions}. \emph{a}) The midpoints of the digons coincide in the first construction, lie arbitrarily on a straight line in the second, and lie arbitrarily in a plane in the third. On these grounds the first kind seems the most special and the third the most general. But we can also regard the third as the most special and the first as the most general, since the digons \(AB\), \(A'B'\), \(\ldots\) are parallel to \Sp{one} straight line (perpendicular to \(\varepsilon\)) in the third case and to \Sp{one} plane (perpendicular to \(l\)) in the second, and can have all possible directions in the first.

\emph{b}) In the second and third constructions the equation can also contain arbitrarily many cycles of length one, which are to be represented by arbitrary points of the midline \(l\) in the second case and of the midplane \(\varepsilon\) in the third. In the first construction these points would coincide with the common midpoint \(O\) of the digons, and therefore \NFolio{MB2}{593}it applies only if the equation has either no cycle of length one or just one, to be represented by \(O\).

\emph{c}) An equation with cycles of length \(n\), when \(n\) was even and \(>2\), was represented in space by a system of regular plane or nonplanar \(n\)-gons with a common axis. If the \(n\)-gons were plane, their centers could be chosen arbitrarily on the axis. If they were nonplanar, their centers coincided. We can now see easily that these two representations are quite analogous to the second and first, respectively, of the three constructions just found for an equation with cycles of length two. The third construction, on the other hand, has no counterpart among the representations of an equation with cycles of length greater than two and is of a kind all its own.

\emph{d}) The first two constructions of an equation with cycles of length two have something else in common with the corresponding two constructions of an equation with longer cycles. The figures expressed by the two sides of the former equation are of the same sense in the second construction and of opposite senses in the first. --- It is immediately clear that in the third construction, too, the two figures cannot be superposed and are therefore of opposite senses.

\ShortRule
\Head{\HeadMark{NII-h2182}{VI. On the Different Degrees of Symmetry}VI. On the Different Degrees of Symmetry.}
\SecKey{NII-s26}§ 26. The symmetry of a figure consists in its being equal and similar to itself in more than one way. The greater the number of these ways, the higher the degree of symmetry we are to assign to a symmetric figure. \emph{Therefore, and because a figure equal and similar to itself in only one way is not yet called symmetric, we will set the degree of symmetry of a figure equal to the number of these ways minus one}. Thus, for example, we ascribe symmetry of the first degree to a system of two points and also to an isosceles triangle, and symmetry of the fifth degree to an equilateral triangle.

To determine the degree of symmetry of a figure in each case on this basis, first recall that two figures \NFolio{MB2}{594}are to be called equal and similar when the distance between any two points in one figure equals the distance between the two corresponding points in the other. Hence if, as before, the symmetry of a figure is represented by an equation whose two sides each contain all the points of the figure, only in a different order, all the partial equations expressing the equality of each pair of points on one side of the equation with the pair in the same positions, and therefore corresponding to them, on the other side must hold. Suppose, then, that each of two equations is made up in this way of points of the same figure, and all the partial equations between pairs of points that follow from the second also follow from the first. We are then to regard the second equation as a consequence of the first. So alongside the way in which the figure is equal and similar to itself by the first equation, the way of being equal and similar expressed by the second will hold as well.

\SecKey{NII-s27}§ 27. Let us first apply these considerations to an equation consisting of a cycle of length \(n\). Denoting the \(n\) points of the cycle now by \(A_1\), \(A_2\), \(\ldots\), \(A_n\), let the equation be
\[\EqKey{en-eq-2185-I}\begin{aligned} &A_1A_2A_3\ldots A_{n-2}A_{n-1}A_n \\ ={}&A_2A_3A_4\ldots A_{n-1}A_nA_1. \end{aligned} \tag{I}\]

The partial equations that follow from it are
\[\begin{array}{l} A_1A_2=A_2A_3=A_3A_4=\ldots=A_{n-2}A_{n-1}=A_{n-1}A_n=A_nA_1, \\ A_1A_3=A_2A_4=A_3A_5=\ldots=A_{n-2}A_n=A_{n-1}A_1=A_nA_2, \\ A_1A_4=A_2A_5=A_3A_6=\ldots=A_{n-2}A_1=A_{n-1}A_2=A_nA_3, \\ \hdotsfor{1} \\ \hdotsfor{1} \end{array}.\]
Every partial equation following from \Go{en-eq-2185-I}{(I)} is therefore of the form
\[A_fA_g=A_hA_i\]
where \(f\), \(g\), \(h\), \(i\) are numbers in the sequence \(1\), \(2\), \(\ldots\), \(n\), such that the differences \(g-f\) and \(i-h\) in absolute value are either equal or have sum \(n\). We take absolute values because \(A_1A_2\) is \(=A_3A_2\) just as well as \(=A_2A_3\), and so on.

Now let \(p\), \(q\), \(r\), \(s\), \(\ldots\) denote the numbers \(1\), \(2\), \(\ldots\), \(n\) in a different order. If \NFolio{MB2}{595}\[\EqKey{en-eq-2187-II}\begin{aligned} &A_1A_2A_3A_4\ldots A_n \\ ={}&A_pA_qA_rA_s\ldots \end{aligned} \tag{II}\]
is to be an equation that follows from \Go{en-eq-2185-I}{(I)}, the only partial equations that may follow from \Go{en-eq-2187-II}{(II)} are those that follow from \Go{en-eq-2185-I}{(I)}. We must therefore have
\[\begin{array}{l} q-p=r-q=s-r=\ldots=\pm 1, \\ r-p=s-q=\ldots=\pm 2, \\ s-p=\ldots=\pm 3, \\ \hdotsfor{1} \end{array}\]
or, respectively,
\[=\pm(n-1),\quad \pm(n-2),\quad \pm(n-3),\quad \ldots.\]
Thus \(p\) may be chosen arbitrarily, but \(q\) is either \(=p+1\) or \(=p-1\) (or \(=n\) for \(p=1\)).

If we first set \(q=p+1\), then we also have \(r=q+1\), not \(=q-1\), since otherwise we would have \(r-p=0\) instead of the required \(=\pm 2\). Likewise, further, \(s=r+1\), and so on, giving
\[\EqKey{en-eq-2188-IIS}\begin{array}{rlllllll} &A_1&A_2&\ldots A_{n-p+1}&A_{n-p+2}&A_{n-p+3}&\ldots A_n \\ =&A_p&A_{p+1}&\ldots A_n&A_1&A_2&\ldots A_{p-1}. \end{array} \tag{II*}\]
In the same way, if we assume \(q=p-1\), we find
\[r=q-1,\quad s=r-1,\quad \ldots\]
which turns \Go{en-eq-2187-II}{(II)} into
\[\EqKey{en-eq-2188-IISS}\begin{array}{rlllllll} &A_1&A_2&\ldots A_{p-1}&A_p&A_{p+1}&A_{p+2}&\ldots A_n \\ =&A_p&A_{p-1}&\ldots A_2&A_1&A_n&A_{n-1}&\ldots A_{p+1} \end{array}. \tag{II**}\]
It is also easy to satisfy ourselves that every partial equation arising from \Go{en-eq-2188-IIS}{(II*)} or \Go{en-eq-2188-IISS}{(II**)} can be inferred from \Go{en-eq-2185-I}{(I)} as well.

Since the number \(p\) can take any of the values \(1\), \(2\), \(3\), \(\ldots\), \(n\) in both \Go{en-eq-2188-IIS}{(II*)} and \Go{en-eq-2188-IISS}{(II**)}, the figure determined by \Go{en-eq-2185-I}{(I)} is equal and similar to itself in \(2n\) different ways, --- except in the case \(n=2\), when the number of these ways is \(2\) instead of \(4\). \emph{The symmetry expressed by an equation consisting of a cycle of length \(n\) is therefore of the \((2n-1)\)th degree if \(n>2\).}

\SecKey{NII-s28}§ 28. \Sp{Additions}. \emph{a}) Starting from equation \Go{en-eq-2185-I}{(I)}, we can also arrive at equation \Go{en-eq-2188-IIS}{(II*)} by noting that
\[\EqKey{en-eq-2190-I}\begin{aligned} &A_1A_2A_3\ldots A_n \\ ={}&A_2A_3A_4\ldots A_1 \end{aligned} \tag{I}\]
is identical with the equations \NFolio{MB2}{596}\[\EqKey{en-eq-2190-IS}\begin{aligned} &A_2A_3A_4\ldots A_nA_1 \\ ={}&A_3A_4A_5\ldots A_1A_2, \end{aligned} \tag{I*}\]
\[\EqKey{en-eq-2190-ISS}\begin{aligned} &A_3A_4A_5\ldots A_nA_1A_2 \\ ={}&A_4A_5A_6\ldots A_1A_2A_3, \end{aligned} \tag{I**}\]
and so on. For by combining the first two, the first three, and so on, of these equations \Go{en-eq-2190-I}{(I)}, \Go{en-eq-2190-IS}{(I*)}, \Go{en-eq-2190-ISS}{(I**)}, \(\ldots\), we get equation \Go{en-eq-2188-IIS}{(II*)} for \(p=3\), \(4\), \(\ldots\).

\emph{b}) Equation \Go{en-eq-2188-IIS}{(II*)}, or, after writing \(q+1\) for \(p\), the equation
\[\begin{array}{rllll} &A_1&A_2&A_3&\ldots A_n \\ =&A_{q+1}&A_{q+2}&A_{q+3}&\ldots A_q \end{array}\]
becomes, when arranged in cycles,
\[\begin{array}{rllll} &A_1&A_{q+1}&A_{2q+1}&\ldots \\ =&A_{q+1}&A_{2q+1}&A_{3q+1}&\ldots, \end{array}\]
where each index \(iq+1\) that is \(>n\) is to be replaced by whichever of the numbers \(1\), \(2\), \(\ldots\), \(n\) is congruent to it modulo \(n\).

Now if \(n\) and \(q\) are relatively prime, then equation \Go{en-eq-2188-IIS}{(II*)}, just like \Go{en-eq-2190-I}{(I)}, consists of a cycle of length \(n\), since among the numbers \(q\), \(2q\), \(3q\), \(\ldots\) the first divisible by \(n\) is \(nq\), and hence among the indices \(q+1\), \(2q+1\), \(3q+1\), \(\ldots\) the first congruent to \(1\) modulo \(n\) is \(nq+1\). Equation \Go{en-eq-2188-IIS}{(II*)} is then to be regarded as identical with \Go{en-eq-2190-I}{(I)}, since every partial equation that follows from \Go{en-eq-2190-I}{(I)} follows from \Go{en-eq-2188-IIS}{(II*)} as well.

But if \(n\) and \(q\) have common divisors and \(g\) is the greatest of them, set
\[n=gn',\quad q=gq'\]
and among the multiples of \(q\), we need go as far as
\[n'q=n'gq'=nq'\]
to reach a number divisible by \(n\), without having to reach \(nq\). Thus we already have
\[n'q+1\equiv 1 \mo{n}.\]
Consequently the first \(n'\) terms of equation \Go{en-eq-2188-IIS}{(II*)} when arranged in cycles form a cycle, as do the next \(n'\), and so on. Thus equation \Go{en-eq-2188-IIS}{(II*)} is made up of \(g\) cycles of length \(n'\), and some of the partial equations that follow from \Go{en-eq-2190-I}{(I)} do not follow from \Go{en-eq-2188-IIS}{(II*)}, --- although conversely all those that arise from \Go{en-eq-2188-IIS}{(II*)} are contained in \Go{en-eq-2190-I}{(I)}.

Examples. Let \(n=6\) and \(q=2\), so that \(g=2\) and \(n'=3\). Omitting the letters \(A\) for brevity, the equation following from \NFolio{MB2}{597}\[\EqKey{en-eq-2194-I}\begin{array}{rcccccc} &1&2&3&4&5&6 \\ =&2&3&4&5&6&1 \end{array} \tag{I}\]
is
\[\EqKey{en-eq-2194-IIS}\begin{array}{rcccccc} &1&2&3&4&5&6 \\ =&3&4&5&6&1&2 \end{array} \tag{II*}\]
which is made up of two cycles of length three. And in fact, arranging the latter equation in cycles turns it into
\[\begin{array}{rcccccc} &1&3&5&2&4&6 \\ =&3&5&1&4&6&2. \end{array}\]
The equations that follow from \Go{en-eq-2194-IIS}{(II*)} are
\[\begin{gathered} 12=34=56,\quad 13=35=51, \\ 14=36=52,\quad 16=32=54, \\ 24=46=62, \end{gathered}\]
and to these \Go{en-eq-2194-I}{(I)} adds the two equations
\[12=23,\quad 13=24.\]

--- Let \(n=2m\) and \(q=m\). Then \(g=m\) and \(n'=2\), and we have
\[\begin{array}{rcccccccccc} &1&2&\ldots&m&m+1&\ldots&2m-1&2m \\ =&2&3&\ldots&m+1&m+2&\ldots&2m&1, \end{array} \tag{I}\]
\[\begin{array}{rcccccccc} &1&2&\ldots&m&m+1&m+2&\ldots&2m \\ =&m+1&m+2&\ldots&2m&1&2&\ldots&m. \end{array} \tag{II*}\]
Now the latter equation is identical with
\[\begin{array}{rccccccc} &1&m+1&2&m+2&\ldots&m&2m \\ =&m+1&1&m+2&2&\ldots&2m&m \end{array},\]
which consists of \(m\) cycles of length two.

\emph{c}) Equation \Go{en-eq-2188-IISS}{(II**)} is always made up of cycles of length two, with either zero, one, or two cycles of length one in addition.

For if \(n\) is \Sp{odd}, there is always one cycle of length one as well. For example,
\[\begin{aligned} &12345 \\ ={}&15432, \end{aligned}\quad \begin{aligned} &12345 \\ ={}&21543, \end{aligned}\quad \begin{aligned} &12345 \\ ={}&32154, \end{aligned}\]
and so on, or, arranged in cycles,
\[\begin{aligned} &12534 \\ ={}&15243, \end{aligned}\quad \begin{aligned} &41235 \\ ={}&42153, \end{aligned}\quad \begin{aligned} &21345 \\ ={}&23154, \end{aligned}\]
and so on. If \(n\) is \Sp{even}, on the other hand, zero or two cycles of length one are added, according as the even (odd) \NFolio{MB2}{598}numbers in the upper row correspond to odd (even) or even (odd) numbers in the lower row. For example, for \(n=6\) we have the equations
\[\begin{aligned} &123456 \\ ={}&165432, \end{aligned}\quad \begin{aligned} &123456 \\ ={}&216543, \end{aligned}\quad \begin{aligned} &123456 \\ ={}&321654, \end{aligned}\]
and so on, and after arranging them in cycles,
\[\begin{aligned} &142635 \\ ={}&146253, \end{aligned}\quad \begin{aligned} &123645 \\ ={}&216354, \end{aligned}\quad \begin{aligned} &251346 \\ ={}&253164, \end{aligned}\]
and so on.

\SecKey{NII-s29}§ 29. Let us now investigate the degree of symmetry expressed by an equation made up of two cycles of more than two terms. Let the equation, whose two cycles must have equal numbers of terms, at least in general (\Go{en-NII-s21}{§ 21}), be
\[\EqKey{en-eq-2198-III}\begin{aligned} &A_1A_2\ldots A_nB_1B_2\ldots B_n \\ ={}&A_2A_3\ldots A_1B_2B_3\ldots B_1; \end{aligned} \tag{III}\]
The question now is in how many different ways the points of the lower side of \Go{en-eq-2198-III}{(III)} can be written in a different order so that each new equation \Go{en-eq-2199-IV}{(IV)} thus produced leads only to the partial equations that already follow from \Go{en-eq-2198-III}{(III)}.

In \Go{en-eq-2198-III}{(III)}, under each \(A\) and \(B\) stand, respectively, an \(A\) and a \(B\) again. Thus in every partial equation following from \Go{en-eq-2198-III}{(III)} in which one side has the form \(A_pA_q\), the other side also has this form, not the form \(A_rB_s\) or \(B_rB_s\). In \Go{en-eq-2199-IV}{(IV)}, therefore, a \(B\) cannot stand under any \(A\), nor an \(A\) under any \(B\), since otherwise partial equations would follow from \Go{en-eq-2199-IV}{(IV)} that are not contained in \Go{en-eq-2198-III}{(III)}. We accordingly write
\[\EqKey{en-eq-2199-IV}\begin{aligned} &A_1A_2A_3\ldots A_nB_1B_2B_3\ldots B_n \\ ={}&A_pA_qA_r\ldots A_zB_{p'}B_{q'}B_{r'}\ldots B_{z'}, \end{aligned} \tag{IV}\]
where \(p\), \(q\), \(\ldots\), \(z\), as well as \(p'\), \(q'\), \(\ldots\), \(z'\), denote the numbers \(1\), \(2\), \(\ldots\), \(n\) in an order still to be determined.

Now from \Go{en-eq-2199-IV}{(IV)} we get
\[A_1B_1=A_pB_{p'},\quad A_2B_2=A_qB_{q'},\quad \ldots,\quad A_nB_n=A_zB_{z'}\]
and by \Go{en-eq-2198-III}{(III)} we have
\[A_1B_1=A_2B_2=\ldots=A_nB_n\]
hence we must have
\[p'=p,\quad q'=q,\quad \ldots,\quad z'=z.\]
Further, since by \Go{en-eq-2199-IV}{(IV)} the equation \NFolio{MB2}{599}\[\begin{aligned} &A_1A_2\ldots A_n \\ ={}&A_pA_q\ldots A_z \end{aligned}\]
must also hold by itself, \(q\), \(r\), \(\ldots\), \(z\), and hence \(q'\), \(r'\), \(\ldots\), \(z'\) as well, are either \(=p+1\), \(p+2\), \(\ldots\), \(p-1\), or \(=p-1\), \(p-2\), \(\ldots\), \(p+1\) (\Go{en-NII-s27}{§ 27}). Thus \Go{en-eq-2199-IV}{(IV)} becomes either
\[\EqKey{en-eq-2200-IVS}\begin{array}{rllllll} &A_1&A_2&\ldots A_n&B_1&B_2&\ldots B_n \\ =&A_p&A_{p+1}&\ldots A_{p-1}&B_p&B_{p+1}&\ldots B_{p-1}, \end{array} \tag{IV*}\]
or
\[\EqKey{en-eq-2200-IVSS}\begin{array}{rllllll} &A_1&A_2&\ldots A_n&B_1&B_2&\ldots B_n \\ =&A_p&A_{p-1}&\ldots A_{p+1}&B_p&B_{p-1}&\ldots B_{p+1}. \end{array} \tag{IV**}\]
But \Go{en-eq-2200-IVSS}{(IV**)} would imply
\[A_1B_2=A_pB_{p-1},\]
whereas by \Go{en-eq-2198-III}{(III)} we have
\[A_1B_2=A_2B_3=\ldots=A_pB_{p+1}=\ldots.\]
Therefore only \Go{en-eq-2200-IVS}{(IV*)} can be viewed as a consequence of \Go{en-eq-2198-III}{(III)}.

Since in \Go{en-eq-2200-IVS}{(IV*)} the number \(p\) can take any of the values \(1\), \(2\), \(\ldots\), \(n\), \emph{the figure defined by equation} \Go{en-eq-2198-III}{(III)} \emph{is equal and similar to itself in \(n\) different ways, and so its symmetry is only of the \((n-1)\)th degree}, whereas for the equation
\[A_1A_2\ldots A_n=A_2A_3\ldots A_1\]
it rose to the \((2n-1)\)th degree.

\SecKey{NII-s30}§ 30. \Sp{Additions}. \emph{a}) We can also derive equation \Go{en-eq-2200-IVS}{(IV*)} from \Go{en-eq-2198-III}{(III)} in much the same way as \Go{en-eq-2188-IIS}{(II*)} was derived from \Go{en-eq-2190-I}{(I)} in \Go{en-NII-s28}{§ 28}, \emph{a}. Indeed, if we denote the rows
\[\begin{array}{l} A_1A_2\ldots A_nB_1B_2\ldots B_n\text{ by }a_1, \\ A_2A_3\ldots A_1B_2B_3\ldots B_1\text{ by }a_2, \\ A_3A_4\ldots A_2B_3B_4\ldots B_2\text{ by }a_3, \\ \ldots, \end{array}\]
then \Go{en-eq-2198-III}{(III)} is expressed by \(a_1=a_2\). But this equation is identical with \(a_2=a_3\), \(a_3=a_4\), \(\ldots\). Hence if equation \Go{en-eq-2198-III}{(III)} holds, so do \(a_1=a_3\), \(a_1=a_4\), \(\ldots\), \(a_1=a_p\), and all these equations are contained in \Go{en-eq-2200-IVS}{(IV*)}.

\emph{b}) It goes without saying that what was said in the preceding section also applies to equations made up of three or more cycles of length \(n\), and that the figure belonging to such an equation likewise has symmetry of the \((n-1)\)th degree.

\ShortRule
\NFolio{MB2}{600}\Head{\HeadMark{NII-h2205}{VII. On the Basis of a Symmetric Figure}VII. On the Basis of a Symmetric Figure.}
\SecKey{NII-s31}§ 31. If the equation expressing a symmetric figure consists of a single cycle of length greater than two, say of length \(n\), then by \Go{en-NII-s9}{§§ 9}, \Go{en-NII-s10}{10}, \Go{en-NII-s12}{12}, \Go{en-NII-s13}{13} the figure is a regular \(n\)-gon. After choosing one of the \(n\) points of the equation arbitrarily, we can thus find the other \(n-1\) unambiguously, provided we are also given certain data independent of the individual points. We will call those data together the \Sp{basis of the figure}, or equally the \Sp{basis of the cycle}.

Thus, when the figure is constructed in a plane, the basis consists of

1) the center of the \(n\)-gon,

2) the sense in which the \(n\) vertices are to lie around the center,

3) the specification of the central angle, whether it is to be simply the \(n\)th part of \(360^{\circ}\), or \(m\) times the \(n\)th part, with \(m\) relatively prime to \(n\).

If the \(n\)-gon is to be constructed in space, then, by analogy, the data belonging to the basis when the \(n\)-gon is plane are

1) the axis of the \(n\)-gon,

2) its sense,

3) the specification of its central angle.

\noindent To these we add, if \(n\) is even and, as is then possible, the \(n\)-gon is constructed as a nonplanar polygon,

4) the center of the \(n\)-gon, which lies on the axis,

\noindent and in place of the central angle we must take its orthogonal projection onto a plane intersecting the axis at right angles. If \(n\) is twice an odd number, this projection can also be taken equal to the \(\frac{1}{2}n\)th part of \(360^{\circ}\), or to \(m\) times this part, provided \(m\) is relatively prime to \(\frac{1}{2}n\) (\Go{en-NII-s12}{§ 12}).

\emph{With the notion of the basis thus established, the results found in} \Go{en-NII-s17}{§§ 17}, \Go{en-NII-s18}{18}, \Go{en-NII-s21}{21}, \Go{en-NII-s22}{22} \emph{for an equation containing several cycles of more than two terms can now be combined into the theorem that all cycles of such an equation are to be constructed with one and the same basis.} And since the central angle is also among the data of the basis, and depends on the number \NFolio{MB2}{601}\(n\) of terms in the cycle, this also states that all cycles with more than two terms in an equation must have the same number of terms.

\SecKey{NII-s32}§ 32. All the symmetric figures considered so far were systems of points. When a regular polygon turned up here as the fundamental figure, we therefore meant only the system of its vertices, leaving its sides out of account. But the figure formed by the \(n\) vertices of a plane regular \(n\)-gon plainly always presents the same appearance, whether we take the central angle in constructing it to be the \(n\)th part of \(360^{\circ}\) or \(m\) times that part (subject to the restriction noted above), and whether we lay out the \(n\) vertices around the center in one direction or the other. The same holds in just the same way for a nonplanar regular \(n\)-gon. From now on, when we will always look at a figure of symmetrically placed points as a whole and pay no attention to their order, it will therefore suffice to understand the basis of a plane figure to mean the common center of its \(n\)-gons and the basis of a figure that does not lie in a plane to mean the common axis of its \(n\)-gons. If \(n\) is even and the \(n\)-gons are themselves to be nonplanar, their common center on the axis is to be added. If \(n\) is twice an odd number we also have to specify whether the \(n\)-gons are to be of the first or the second kind.

\emph{For \(n>2\), then, the basis of a plane figure is a point. The basis of a nonplanar figure is a straight line, or else a straight line together with a point on it (centered line, cf.} \Go{en-NII-s64}{§ 64}).

\emph{Finally, for \(n=2\), by what was said in} \Go{en-NII-s16}{§§ 16}, \Go{en-NII-s19}{19}, \Go{en-NII-s24}{24} \emph{about this particular value of \(n\), the basis of a figure on a straight line is a point, the basis of a plane figure is a point or a straight line, and the basis of a figure in space is a point or a straight line or a plane.}

\SecKey{NII-s33}§ 33. According as \(n=2\), \(3\), \(4\), \(\ldots\), the basis is called \Sp{binary}, \Sp{ternary}, \Sp{quaternary}, etc., and in the general case a \Sp{basis of the} \(n\)th \Sp{order}.

With a basis of the \(n\)th order, then, each point \(A\) of the figure has \(n-1\) other points associated with it that lie symmetrically with \(A\) with respect to the basis. \emph{We will say that these \(n-1\) points are generated from \(A\) by the basis.} In \NFolio{MB2}{602}general, they are distinct from each other and from \(A\), but they coincide with \(A\) if \(A\) is taken in the basis itself. But suppose the basis is a straight line \(l\) together with a point \(O\) on it, so that \(n\) is an even number \(>2\), and suppose \(A\) is a point of \(l\) distinct from \(O\). Then just one half of all \(n\) points coincide at \(A\), and the other half at the point of \(l\) placed symmetrically with \(A\) with respect to \(O\).

\emph{From what was said above about the center of gravity of a symmetric figure it is now clear that the center of gravity coincides with the basis if the basis is a single point, and lies in the basis if it is a line or a plane. If the basis consists of a line together with a point on it, the center of gravity coincides with that point.}

\SecKey{NII-s34}§ 34. A basis \(b\) of order \(n\) generates from \(m\) arbitrarily chosen points \(A\), \(A'\), \(A''\), \(\ldots\) as many regular \(n\)-gons with the basis as their common center or axis, or, if \(n=2\), possibly as their midplane. But this system of \(m\) \(n\)-gons can also be viewed as a system of \(n\) equal and similar \(m\)-gons, irregular in general, of which \(AA'A''\ldots\) is one and which are arranged symmetrically around \(b\).

For if \(ABC\ldots\), \(A'B'C'\ldots\), \(A''B''C''\ldots\), etc., are the \(n\)-gons generated from \(A\), \(A'\), \(A''\), \(\ldots\) by \(b\), then we have
\[\begin{aligned} &bABC\ldots A'B'C'\ldots A''B''C''\ldots \\ ={}&bBCD\ldots B'C'D'\ldots B''C''D''\ldots, \end{aligned}\]
since \(b\) corresponds to itself. But in its place we can also write
\[\begin{aligned} &bAA'A''\ldots BB'B''\ldots CC'C''\ldots \\ ={}&bBB'B''\ldots CC'C''\ldots DD'D''\ldots, \end{aligned}\]
from which we can see that the \(n\) \(m\)-gons \(AA'A''\ldots\), \(BB'B''\ldots\), etc., are equal and similar and are arranged symmetrically around \(b\).

Evidently, in place of the arbitrary system of points \(A\), \(A'\), \(A''\), \(\ldots\) we can also take any straight or curved line, any plane or curved surface, indeed any figure at all. The basis repeats each such figure \((n-1)\) times, producing a whole that lies symmetrically with respect to the basis. --- The only case in which no repetition takes place is when the figure is the basis itself or is already symmetric with respect to it.

\SecKey{NII-s35}\NFolio{MB2}{603}§ 35. In constructing a cyclic equation, we are still free to choose one point from each cycle --- the \(m\) points \(A\), \(A'\), \(A''\), \(\ldots\) in the equation above. That freedom can be greatly reduced and the symmetry of the figure increased to the same extent if we suppose a second cyclic equation holds among all the points of the equation.

To illustrate this for the moment by a few very simple examples, suppose we are to construct a quadrilateral \(ABCD\) satisfying both equations
\[\EqKey{en-eq-2229-a}\EqKey{en-eq-2229-b}\text{(\(a\))}\quad \begin{aligned} &ACBD \\ ={}&ACDB \end{aligned}\text{ and }\text{(\(b\))}\quad \begin{aligned} &BDAC \\ ={}&BDCA \end{aligned}.\]
Equation \Go{en-eq-2229-a}{(\(a\))} is satisfied if \(AB=AD\) and \(CB=CD\), so the three points \(A\), \(B\), \(C\) may be chosen arbitrarily. But \Go{en-eq-2229-b}{(\(b\))} also requires \(AB=CB\). \emph{The figure sought is therefore an equilateral quadrilateral, hence a rhombus if, to begin with, we construct it in a plane.} In that case, after choosing \(A\) and \(C\) arbitrarily, the point \(B\) must lie on the perpendicular bisector of \(AC\). Since \(A\) and \(C\) are self-corresponding points in \Go{en-eq-2229-a}{(\(a\))}, the straight line \(AC\) is the basis of \Go{en-eq-2229-a}{(\(a\))}, and for a similar reason \(BD\) is the basis of \Go{en-eq-2229-b}{(\(b\))}.

When the figure is constructed in space, \(B\) lies in the plane that bisects \(AC\) at right angles. The basis of \Go{en-eq-2229-a}{(\(a\))} can then no longer be the straight line \(AC\), since otherwise \(B\) and \(D\), which form a cycle of length two and hence lie symmetrically with respect to the basis, would lie in a plane with \(A\) and \(C\). The basis of \Go{en-eq-2229-a}{(\(a\))} is therefore a plane through \(AC\) with respect to which \(B\) and \(D\) must be symmetric, --- and likewise the basis of \Go{en-eq-2229-b}{(\(b\))} is a plane through \(BD\) with respect to which \(A\) and \(C\) must be symmetric. Call \(O\) the midpoint of \(AC\) and \(O'\) the midpoint of \(BD\) (cf. \Go{en-fig-MB2_603.8}{Fig. 8}). Then \(ACO'\) is the first plane serving as a basis and \(BDO\) the second. Thus here too \(AC\) and \(BD\) are at right angles to each other, and the planes \(ACO'\) and \(BDO\) intersect at right angles along the straight line \(OO'\), with respect to which \(A\) and \(C\), as well as \(B\) and \(D\), lie symmetrically. Hence we must also have \NFolio{MB2}{604}\[ACBD=CADB.\]
This equation also follows directly from \Go{en-eq-2229-a}{(\(a\))} and \Go{en-eq-2229-b}{(\(b\))}. For by \Go{en-eq-2229-a}{(\(a\))} we have
\[ACBD=ACDB\]
and by \Go{en-eq-2229-b}{(\(b\))}
\[ACDB=CADB\]
consequently
\[ACBD=CADB.\]

\Figs{\OneFig{MB2_603.8}{8}}
\SecKey{NII-s36}§ 36. For a second example, let us set down the two equations
\[\EqKey{en-eq-2232-1a}\EqKey{en-eq-2232-1b}\text{(1\(a\))}\quad \begin{aligned} &AA'BB' \\ ={}&A'AB'B \end{aligned}\text{ and }\text{(1\(b\))}\quad \begin{aligned} &A'BB'A \\ ={}&BA'AB' \end{aligned}\]
and try first to construct in a plane a figure satisfying them both. Let \(\alpha\) be the basis of \Go{en-eq-2232-1a}{(1\(a\))} and \(\beta\) the basis of \Go{en-eq-2232-1b}{(1\(b\))}, and suppose at first that \(\alpha\) is a point. Then it is the common midpoint of \(AA'\) and \(BB'\), and thus the figure \(ABA'B'\) is a parallelogram. In that case \(\beta\) cannot also be a point. For it would have to coincide with \(\alpha\) and be the common midpoint of \(A'B\) and \(B'A\), so that \(A'\) would be identical with \(B'\) and \(B\) with \(A\). Thus \(\beta\) is a straight line bisecting \(A'B\) and \(B'A\) at right angles, \emph{and consequently the figure expressed by} \Go{en-eq-2232-1a}{(1\(a\))} \emph{and} \Go{en-eq-2232-1b}{(1\(b\))} \emph{together is a rectangle \(ABA'B'\).} Similarly, if \(\beta\) is taken to be a point, \(\alpha\) must be a straight line, and the result would be the rectangle \(ABB'A'\).

Finally, \(\alpha\) and \(\beta\) can also be two straight lines. Then by \Go{en-eq-2232-1a}{(1\(a\))}, \(AA'\) and \(BB'\) are bisected at right angles by \(\alpha\), and \(AB\) and \(B'A'\) intersect at a point of \(\alpha\). But by \Go{en-eq-2232-1b}{(1\(b\))}, \(A'B\) and \(B'A\) are perpendicular to \(\beta\) and their intersection in \(\alpha\) therefore lies at infinity. \emph{Hence \(AA'BB'\) is now a rectangle and \(\alpha\) and \(\beta\) are the two straight lines that bisect its opposite sides and therefore intersect at right angles.}

The same three rectangles follow still more easily if we consider that the figure determined by \Go{en-eq-2232-1a}{(1\(a\))} and \Go{en-eq-2232-1b}{(1\(b\))} is the same as the one that satisfies the three equations
\[\EqKey{en-eq-2234-x}AB=A'B',\quad AB'=A'B,\quad AA'=BB' \tag{\(x\)}\]
which are the only equations between segments that follow from \Go{en-eq-2232-1a}{(1\(a\))} and \Go{en-eq-2232-1b}{(1\(b\))} and are not identities. But such a figure is always a rectangle, and its four vertices in order \NFolio{MB2}{605}are either \(A\), \(A'\), \(B\), \(B'\) or \(A\), \(B\), \(B'\), \(A'\) or \(A\), \(B\), \(A'\), \(B'\), according as we take the two segments in the first, the second, or the third equation as diagonals.

\Sp{Remark}. From \Go{en-eq-2232-1a}{(1\(a\))} and \Go{en-eq-2232-1b}{(1\(b\))} it follows that
\[AB'BA'=A'BB'A=BA'AB'\]
and so
\[\EqKey{en-eq-2235-1c}\begin{aligned} &ABA'B' \\ ={}&BAB'A'. \end{aligned} \tag{1\(c\)}\]
Let \(\gamma\) be the basis of \Go{en-eq-2235-1c}{(1\(c\))}. Of the three bases \(\alpha\), \(\beta\), \(\gamma\), one is a point and the other two are straight lines that intersect at right angles at one point.

\SecKey{NII-s37}§ 37. \emph{If the two equations} \Go{en-eq-2232-1a}{(1\(a\))} \emph{and} \Go{en-eq-2232-1b}{(1\(b\))} \emph{are to be constructed in space, then by the three equations \Go{en-eq-2234-x}{(\(x\))} of the preceding} section, \emph{the figure is a triangular pyramid \(ABA'B'\) with any two opposite edges equal.} The triangle \(ABA'\) can therefore be drawn arbitrarily, but the point \(B'\) must be chosen so that its distances from \(A\), \(B\), \(A'\) are equal to the sides \(BA'\), \(A'A\), \(AB\).

As for the bases of \Go{en-eq-2232-1a}{(1\(a\))} and \Go{en-eq-2232-1b}{(1\(b\))}, \(\alpha\) can be neither a point nor a plane. In the first case \(AA'\) and \(BB'\) would intersect at the point, and in the second they would be normal to the plane, so in either case they would lie in one plane. Therefore \(\alpha\) must be a straight line, and for the same reason so must \(\beta\) and \(\gamma\). These three lines meet at one point, the center of gravity \(O\) of the figure. Since the center of gravity corresponds to itself, if we imagine \(O\) written before both sides of \Go{en-eq-2232-1a}{(1\(a\))} and likewise of \Go{en-eq-2232-1b}{(1\(b\))}, we get
\[OA=OA',\quad OB=OB',\quad OA'=OB\]
so that the four points lie at equal distances from their center of gravity \(O\). Let \(P\), \(P'\), \(Q\), \(Q'\) denote the midpoints of \(AA'\), \(BB'\), \(A'B\), \(AB'\). In \Go{en-eq-2232-1a}{(1\(a\))}, where each of the segments \(AA'\) and \(BB'\) corresponds to itself and the segments \(A'B\) and \(AB'\) correspond to each other, \(P\) and \(P'\) are self-corresponding points and \(Q\) and \(Q'\) correspond to each other. Hence
\[PP'QQ'=PP'Q'Q. \tag{1\(d\)}\]
Likewise from \Go{en-eq-2232-1b}{(1\(b\))} it follows that
\[PP'QQ'=P'PQQ'. \tag{1\(e\)}\]
Now by these equations (\Go{en-NII-s35}{§ 35}) the segments \(PP'\) and \(QQ'\), which lie on the straight lines \(\alpha\) and \(\beta\) and therefore intersect at \(O\), \NFolio{MB2}{606}are the diagonals of a rhombus. Hence \(\alpha\) and \(\beta\), and for a similar reason each of them and \(\gamma\), intersect at right angles at \(O\).

We can therefore also construct the figure as follows. Choose arbitrarily two lines \(\alpha\) and \(\beta\) intersecting at right angles and a point \(A\) that does not lie in their plane. Then determine the points \(A'\), \(B\), \(B'\) (cf. \Go{en-fig-MB2_606.9}{Fig. 9}) so that, as equations \Go{en-eq-2232-1a}{(1\(a\))} and \Go{en-eq-2232-1b}{(1\(b\))} require, \(A'\) lies symmetrically with \(A\) with respect to \(\alpha\), and \(B'\) and \(B\) lie symmetrically with \(A\) and \(A'\), respectively, with respect to \(\beta\). Then \(B\) will also lie symmetrically with \(B'\) with respect to \(\alpha\). This is clear at once if, after adding the straight line \(\gamma\) through \(O\) normal to \(\alpha\) and \(\beta\), we construct the rectangular parallelepiped with center \(O\), with \(A\) as one vertex, and with faces normal to \(\alpha\), \(\beta\), \(\gamma\). For it follows from the nature of this solid, and from the way in which \(A'\), \(B\), \(B'\) were found from \(A\), that \(A'\), \(B\), \(B'\) are also vertices of the parallelepiped and that \(BB'\) is bisected at right angles by \(\alpha\). We can also see from this how, in accordance with equation \Go{en-eq-2235-1c}{(1\(c\))}, \(A\) and \(B\) as well as \(A'\) and \(B'\) are placed symmetrically with respect to \(\gamma\).

\Figs{\OneFig{MB2_606.9}{9}}
Accordingly, the pyramid \(ABA'B'\) could also be defined by saying that its six edges are diagonals of the six faces of a rectangular parallelepiped.

To conclude these considerations, here is a theorem that follows immediately from them:

\emph{If every two opposite edges of a tetrahedron are equal, then the point where the three straight lines through the midpoints of opposite edges always intersect is the center of the sphere drawn through the vertices, and the three lines are normal to one another and each is normal to the two edges it bisects.}

\SecKey{NII-s38}§ 38. Equations \Go{en-eq-2232-1a}{(1\(a\))} and \Go{en-eq-2232-1b}{(1\(b\))} of \Go{en-NII-s36}{§ 36} show the only way in which each of two equations between the same four points can be composed of two cycles of length two. For if \(A\) and \(A'\) are the two points of one cycle in the first equation and \(A'\) is paired with \(B\) to form a cycle in the second equation, \NFolio{MB2}{607}then the point forming a cycle with \(B\) in the first equation cannot be \(A\), since \(A\) already occurs on each side of that equation. Let it therefore be \(B'\). But the point paired with \(B'\) in the second equation can be \(A\), since \(A\) does not yet occur in that equation. This closes both equations, since we have already determined the point (\(A'\)) to correspond to \(A\) in the first. The equations are
\[\text{(1\(a\))}\quad \begin{aligned} &AA'BB' \\ ={}&A'AB'B \end{aligned}\text{ and }\text{(1\(b\))}\quad \begin{aligned} &A'BB'A \\ ={}&BA'AB'. \end{aligned}\]

In a similar way we can determine the general form of two equations between the same points, each made up of three or more cycles of length two. For in the second of the preceding two equations, let \(B'\) form a cycle of length two with a new point \(C\) instead of \(A\). In the first equation \(C\) must likewise belong with a new point \(C'\), not \(A\). But with this \(C'\) we can pair \(A\) in the second equation, which does not yet contain \(A\). This gives the two equations
\[\EqKey{en-eq-2244-2a}\begin{aligned} &AA'BB'CC' \\ ={}&A'AB'BC'C, \end{aligned} \tag{2\(a\)}\]
\[\EqKey{en-eq-2244-2b}\begin{aligned} &A'BB'CC'A \\ ={}&BA'CB'AC'. \end{aligned} \tag{2\(b\)}\]
In the same way we find the two equations consisting of four cycles of length two
\[\EqKey{en-eq-2244-3a}\begin{aligned} &AA'BB'CC'DD' \\ ={}&A'AB'BC'CD'D, \end{aligned} \tag{3\(a\)}\]
\[\EqKey{en-eq-2244-3b}\begin{aligned} &A'BB'CC'DD'A \\ ={}&BA'CB'DC'AD', \end{aligned} \tag{3\(b\)}\]
and so on.

As for the construction of these pairs of equations, note first that from two such equations, each consisting of \(n\) cycles of length two, we can derive a third made up of two cycles of length \(n\). To show this only for \(n=3\) and \(n=4\), we can write in place of \Go{en-eq-2244-2b}{(2\(b\))}
\[\begin{aligned} &AA'BB'CC' \\ ={}&C'BA'CB'A, \end{aligned}\]
and from this together with \Go{en-eq-2244-2a}{(2\(a\))} it follows that
\[\begin{aligned} &A'AB'BC'C \\ ={}&C'BA'CB'A, \end{aligned}\]
\NFolio{MB2}{608}or, arranged in cycles,
\[\EqKey{en-eq-2245-2c}\begin{aligned} &ABCC'B'A' \\ ={}&BCAB'A'C'. \end{aligned} \tag{2\(c\)}\]
Proceeding in the same way with \Go{en-eq-2244-3b}{(3\(b\))} and \Go{en-eq-2244-3a}{(3\(a\))}, we get
\[\EqKey{en-eq-2245-3c}\begin{aligned} &ABCDD'C'B'A' \\ ={}&BCDAC'B'A'D'. \end{aligned} \tag{3\(c\)}\]

Restricting ourselves now to constructions in a plane, consider the system of six points \(A\), \(A'\), \(\ldots\), \(C'\). By \Go{en-eq-2245-2c}{(2\(c\))}, \(ABC\) and \(C'B'A'\) are two regular triangles (cf. \Go{en-fig-MB2_608.10}{Fig. 10}) with the same center \(O\) --- the basis of \Go{en-eq-2245-2c}{(2\(c\))} ---, the same central angle, and the same sense. Further, by \Go{en-eq-2244-2a}{(2\(a\))} we have \(AB=A'B'\), so the two triangles are equal and their vertices lie on a circle drawn around the point \(O\) serving as a basis. Once we have drawn this circle and chosen \(A\) and \(A'\) arbitrarily on it, the four remaining points \(B\), \(C\), \(B'\), \(C'\) are determined. And we can easily see that such a figure satisfies not only equation \Go{en-eq-2245-2c}{(2\(c\))} but also equation \Go{en-eq-2244-2a}{(2\(a\))}, and with them equation \Go{en-eq-2244-2b}{(2\(b\))}, which conversely follows from \Go{en-eq-2244-2a}{(2\(a\))} and \Go{en-eq-2245-2c}{(2\(c\))}. For of the six equations
\[\begin{aligned} &AB=A'B', &\quad &AB'=A'B, &\quad &AC=A'C', \\ &AC'=A'C, &\quad &BC=B'C', &\quad &BC'=B'C, \end{aligned}\]
which \Go{en-eq-2244-2a}{(2\(a\))} expresses as holding together, the first, third, and fifth are satisfied because of the equality of the two equilateral triangles. The second, fourth, and sixth follow from \Go{en-eq-2245-2c}{(2\(c\))}, which gives \(AB'=BA'\), \(AC'=BB'=CA'\) and \(BC'=CB'\).

\Figs{\OneFig{MB2_608.10}{10}}
Given the freedom in choosing \(A\) and \(A'\), the basis of \Go{en-eq-2244-2a}{(2\(a\))} is a straight line through \(O\) and the midpoint of \(AA'\). \Go{en-fig-MB2_608.10}{Fig. 10} shows that, as required by \Go{en-eq-2244-2a}{(2\(a\))}, not only \(A\) and \(A'\) but also \(B\) and \(B'\), as well as \(C\) and \(C'\), lie symmetrically with respect to this line. Similarly, the basis of \Go{en-eq-2244-2b}{(2\(b\))} is the diameter that bisects all three arcs \(A'B\), \(B'C\), \(C'A\).

Finally, in the same way there is a third diameter with respect to which \(A\) and \(B'\), \(A'\) and \(C\), and \(B\) and \(C'\) are symmetrically placed, and the equation expressing this symmetry can likewise be inferred from \Go{en-eq-2244-2a}{(2\(a\))} and \Go{en-eq-2244-2b}{(2\(b\))}. Indeed, if we set
\[\begin{aligned} &AB'A'CBC'=\alpha, &\quad &A'BAC'B'C=\beta, \\ &BA'C'ACB'=\gamma, &\quad &B'ACA'C'B=\delta, \end{aligned}\]
\NFolio{MB2}{609}then both \(\alpha=\beta\) and \(\gamma=\delta\) are identical with \Go{en-eq-2244-2a}{(2\(a\))}, and \(\beta=\gamma\) is identical with \Go{en-eq-2244-2b}{(2\(b\))}. The equation \(\alpha=\delta\) that follows from these, or
\[\begin{aligned} &AB'A'CBC' \\ ={}&B'ACA'C'B \end{aligned}\]
is the one required.

In a similar way, equations \Go{en-eq-2244-3a}{(3\(a\))} and \Go{en-eq-2244-3b}{(3\(b\))}, by way of their consequence \Go{en-eq-2245-3c}{(3\(c\))}, lead to two concentric squares \(ABCD\) and \(D'C'B'A'\), which have the same sense and, since by \Go{en-eq-2244-3a}{(3\(a\))} we have \(AB=A'B'\), are the same size. This last fact also follows if we write the center of gravity \(O\) of all 8 points \(A\), \(A'\), \(\ldots\), \(D'\), the common center of the squares, before each side of the equations \Go{en-eq-2244-3a}{(3\(a\))} and \Go{en-eq-2244-3b}{(3\(b\))}, since it corresponds to itself in both. For by \Go{en-eq-2244-3a}{(3\(a\))} we then have \(OA=OA'\), \(OB=OB'\), and so on, and by \Go{en-eq-2244-3b}{(3\(b\))} we have \(OA'=OB\), and so on. That is, the vertices of the two squares lie on one and the same circle drawn around \(O\). The basis of \Go{en-eq-2245-3c}{(3\(c\))} is \(O\) itself. The bases of \Go{en-eq-2244-3a}{(3\(a\))} and \Go{en-eq-2244-3b}{(3\(b\))} are two diameters of the circle drawn through \(A\), \(A'\), \(\ldots\), \(D'\), one of which bisects the arc \(AA'\) and the other the arc \(A'B\). There are also two more diameters --- those through the midpoints of \(BC'\) and \(BD'\) --- with respect to which the 8 points of the figure are arranged symmetrically in pairs. The two equations for which these diameters serve as bases follow from \Go{en-eq-2244-3a}{(3\(a\))} and \Go{en-eq-2244-3b}{(3\(b\))} in the same way as equation \(\alpha=\delta\) was derived above from \Go{en-eq-2244-2a}{(2\(a\))} and \Go{en-eq-2244-2b}{(2\(b\))}.

\SecKey{NII-s39}§ 39. In what precedes we combined an equation consisting of cycles of length two with an equation formed from the same points and likewise containing only cycles of length two, and tried to determine the figure corresponding to both at once. Pursuing this path, we could combine an equation with cycles of length two and one with cycles of length three, four, \(\ldots\) \(n\), or, more generally, two equations formed from the same points, one with cycles of length \(m\) and the other with cycles of length \(n\), and try to find the figure satisfying both at once. But attempting this would soon force us to abandon the procedure. On the assumption that no two points denoted differently in an equation become identical in the construction (\Go{en-NII-s8}{§ 8}), we would have to reject most such pairs of equations and could hardly expect to reach general results in this way.

\NFolio{MB2}{610}\emph{Instead of starting, then, with two equations written out in extenso with all their points, we will begin by specifying only the bases of the two equations and try to determine, from one arbitrarily chosen point that the figure is to have, the other points generated from it by the two bases.}

First of all, however, we should note that a figure with two bases at once is in general always symmetric with respect to several other bases as well. Let \(\Sigma\) denote a system of points symmetric with respect to both bases \(b\) and \(\beta\). Add \(b\) and \(\beta\) themselves as elements and regard the resulting system \(b\beta\Sigma\) as the original system from which a system symmetric with respect to both \(b\) and \(\beta\) is to be generated. Now let the basis \(b\) be of the \(n\)th order, and let \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{n-1}\) denote the \(n-1\) figures generated from \(\beta\), and \(\Sigma_1\), \(\Sigma_2\), \(\ldots\), \(\Sigma_{n-1}\) the \(n-1\) figures generated from \(\Sigma\), by \(b\). Then the \(n-1\) systems generated from \(b\beta\Sigma\) by \(b\), since \(b\) corresponds to itself from each system to the next, are
\[b\beta_1\Sigma_1,\quad b\beta_2\Sigma_2,\quad \ldots,\quad b\beta_{n-1}\Sigma_{n-1}.\]
All these \(n-1\) systems are equal and similar to each other, and hence \(\beta_1\) is a basis of \(\Sigma_1\) in the same way as \(\beta_2\) is of \(\Sigma_2\), \(\ldots\), and as \(\beta\) was of \(\Sigma\). But since \(\Sigma\) is already to be symmetric with respect to \(b\), the systems \(\Sigma_1\), \(\Sigma_2\), \(\ldots\), \(\Sigma_{n-1}\) consist of the same points as \(\Sigma\), differing only in the order in which they contain them. We therefore conclude:

\emph{If a system of points is symmetric with respect to two bases (\(b\) and \(\beta\)) at once, then all the elements generated from one basis (\(\beta\)) by the other (\(b\)) are always also bases of the system, of the same kind as the basis (\(\beta\)) from which they were generated.}

Two \Sp{bases} of a system are here called \Sp{of the same kind} if the two figures that result when we add first one basis, then the other as an element of the system, are equal and similar to each other.

Just as \(b\) multiplies \(\beta\) \(n\)-fold, so \(\beta\), if it is of the \(\nu\)th order, multiplies each of the other bases \(b\), \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{n-1}\), and, more generally, each of the bases \(\beta\), \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{n-1}\) multiplies each of the bases \(b\), \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_{n-1}\) other than itself, in each case \(\nu\)-fold. As this process continues, each of the bases then present multiplies every other one \(n\)-fold or \(\nu\)-fold, according as it is of the nature of \(b\) or \(\beta\), \NFolio{MB2}{611}and so, at least in general, infinitely many bases, some of the same kind as \(b\) and some of the same kind as \(\beta\), would arise if the two original bases \(b\) and \(\beta\) were chosen arbitrarily in relative position and order. But with infinitely many such bases, the number of points of the corresponding figure would also be infinite. For even if we took the arbitrary starting point in one of the bases itself, say in \(b\), the corresponding place in every basis of the same kind as \(b\) would have to be a point of the system. Since such a system of infinitely many points is inadmissible, we must always see to it that the orders and relative position of the original bases \(b\) and \(\beta\) are chosen so that among the new bases generated from and by \(b\) and \(\beta\), even though the earlier ones may all differ in position, the later ones coincide with the earlier ones, so that the total number remains finite.

\SecKey{NII-s40}§ 40. A basis is a \Sp{point}, a \Sp{straight line}, or a \Sp{plane}. Thus if we denote these elements briefly by \(p\), \(g\), \(e\), the two original bases can be \(p\) and \(g\), or \(g\) and \(g\), or \(p\) and \(e\), or \(g\) and \(e\), or \(e\) and \(e\). The missing combination \(p\) and \(p\) has been left out because two points serving as bases always coincide. Even if they are of higher order than the second, as is possible with plane figures, together they generate from any point of the plane a plane regular polygon whose number of vertices is the smallest divisible by the orders of both. They therefore have the same effect as a single point serving as a basis of the order given by that smallest number. For example, if one point is of the fourth order and the other of the sixth, the figure generated is a regular dodecagon, which can be viewed as made up of three regular quadrilaterals or of two regular hexagons.

For an analogous reason we will also exclude in what follows the cases where the two bases are two \Sp{coincident straight lines} or two \Sp{coincident planes}.

Likewise, symmetry on a straight line will not be considered here, because for a symmetric figure on a straight line the basis is always just a point and is of the second order, so that two bases would have the same effect as one.

\NFolio{MB2}{612}If the figure lies in a plane, only the first two of the five cases above (\(p\) and \(g\), \(g\) and \(g\)) come into consideration. For figures in space, however, all five cases are possible individually, though we may dispose of the third (\(p\) and \(e\)) right here. Indeed, if the two bases are a plane \(e\) and a point \(p\) on it, each is of the second order, and no new bases are generated from and by them. If \(B\) is the point generated from the arbitrary point \(A\) by \(e\), and \(C\) is the point generated from it by \(p\), then the points generated from \(B\) and \(C\) by \(p\) and \(e\), respectively, are one and the same point \(D\), and the construction is complete. Evidently \(ABCD\) is a rectangle with center \(p\) and with sides \(AB\) and \(CD\) bisected at right angles by \(e\).

\ShortRule
\Head{\HeadMark{NII-h2262}{VIII. On the Plane Symmetric Figures That Arise from Assuming Two Bases}VIII. On the Plane Symmetric Figures That Arise from Assuming Two Bases.}
\SecKey{NII-s41}§ 41. \emph{In a plane the bases of the two equations can be either a point and a straight line or two straight lines.}

In the \Sp{first case}, let \(O\) be the point serving as a basis and let \(P\) be any point distinct from \(O\) of the straight line through \(O\) serving as the other basis. If \(O\) is now of the \(n\)th order, then \(n-1\) other points \(Q\), \(R\), \(S\), \(\ldots\) are generated from \(P\) by \(O\). Together with \(P\) they lie in order on a circle drawn with center \(O\) and radius \(OP\), in such a way that the arcs satisfy
\[PQ=QR=RS=\ldots=\frac{1}{n}360^{\circ}\]
if we assume, as we always can, that \(Q\) is one of the two points of division nearest \(P\). The straight lines \(OQ\), \(OR\), \(OS\), \(\ldots\) are then the bases generated from \(OP\) by \(O\) and, like \(OP\) itself, are of the second order. Now if \(n\) is odd, \(OP\), \(OQ\), \(OR\), \(OS\), \(\ldots\) are \(n\) distinct straight lines. For even \(n\), on the other hand, the points of division lie opposite each other in pairs and the number of lines reduces to \(\frac{1}{2}n\). \emph{These \(n\) straight lines in one case and \(\frac{1}{2}n\) in the other,} \NFolio{MB2}{613}\emph{together with \(O\), form the complete system of bases}, since no two of them can generate from each other any basis not already present. For example, \(OP\) generates from \(OQ\) the line that immediately precedes \(OP\), from \(OR\) the second one before it, and so on.

\SecKey{NII-s42}§ 42. To find the other points generated from an arbitrary point \(A\) of the plane by the bases \(O\) and \(OP\), let us first form the two equations that hold among \(O\), \(P\), \(Q\), \(R\), \(\ldots\) themselves with respect to these bases. First taking \(n=3\) as an example, we have
\[\EqKey{en-eq-2265-I}\EqKey{en-eq-2265-II}\text{(I)}\quad \begin{aligned} &OPQR \\ ={}&OQRP \end{aligned}\text{ and }\text{(II)}\quad \begin{aligned} &OPQR \\ ={}&OPRQ, \end{aligned}\]
where \Go{en-eq-2265-I}{(I)} refers to \(O\) and \Go{en-eq-2265-II}{(II)} to \(OP\) as basis. If \(B\) and \(C\) are then the points generated by \(O\) from the arbitrary point \(A\) (\Go{en-fig-MB2_613.11}{Fig. 11} places it as far from \(O\) as \(P\) for what follows, though this need not be so), and \(A'\) is the point generated from \(A\) by \(OP\), we have
\[\EqKey{en-eq-2265-IS}\begin{aligned} &OPQRABC \\ ={}&OQRPBCA, \end{aligned} \tag{I*}\]
\[\EqKey{en-eq-2265-IIS}\begin{aligned} &OPQRAA' \\ ={}&OPRQA'A. \end{aligned} \tag{II*}\]
From \Go{en-eq-2265-IS}{(I*)} we get \(OPQA=OQRB=ORPC\), and from \Go{en-eq-2265-IIS}{(II*)} \(OPQA=OPRA'\). Thus \(B\) in relation to triangle \(OQR\), \(C\) in relation to \(ORP\), and \(A'\) in relation to \(OPR\) all have the same position, namely that of \(A\) in relation to \(OPQ\). The location of \(A\) thus completely determines the locations of \(B\), \(C\), \(A'\). But this can be done even more simply if we take the arbitrary point \(P\) on the given line serving as a basis to be as far as \(A\) from the point \(O\) serving as the other basis (cf. \Go{en-fig-MB2_613.11}{Fig. 11}). For by \Go{en-eq-2265-IS}{(I*)} and \Go{en-eq-2265-IIS}{(II*)}, \(A\), \(B\), \(C\), \(A'\) then lie with \(P\), \(Q\), \(R\) on the circle drawn around \(O\) and have the same position on it relative to the arcs \(PQ\), \(QR\), \(RP\), \(PR\), respectively.

\Figs{\OneFig{MB2_613.11}{11}}
Now suppose \(VX\) and \(YZ\) are two equal arcs of a circle --- whether they have the same sense or not --- and of two points \(A\) and \(B\) of the circle, \(A\) has the same position relative to \(V\) and \(X\) as \(B\) has relative to \(Y\) and \(Z\), so that \(AVX=BYZ\). Then if we express \(A\), as a point depending in a certain \NFolio{MB2}{614}way on \(V\) and \(X\), by the symbol \(VX\), we must denote the other by \(YZ\).

If, then, we give the arbitrary point \(A\) the symbol \(PQ\), we can conveniently express the other points generated from it by the two bases using similar symbols. For by \Go{en-eq-2265-I}{(I)}, the point \(QR\) corresponds to \(PQ\), the point \(RP\) to \(QR\), and \(PQ\) again to \(RP\). That is, the points \(QR\) and \(RP\) are generated from \(PQ\) by \(O\).

Let us now turn to equation \Go{en-eq-2265-II}{(II)} and find the points generated from the three we have so far by the basis \(OP\). From \(PQ\) comes the point \(PR\) (and conversely from \(PR\) comes \(PQ\)), from \(QR\) comes \(RQ\), and from \(RP\) comes the point \(QP\). But from these three new points \(PR\), \(RQ\), \(QP\), \Go{en-eq-2265-I}{(I)} generates only the same three points again, and the figure is therefore complete.

To construct it, take the point \(PQ\) arbitrarily on the circle (cf. \Go{en-fig-MB2_613.11}{Fig. 11}) divided by \(P\), \(Q\), \(R\) into three equal parts of \(120^{\circ}\) each. Let \(\alpha\) be the distance we must travel from \(P\) toward \(Q\) to reach the point \(PQ\). Then in the same way \(QP\) is to be taken at distance \(\alpha\) from \(Q\) toward \(P\), \(QR\) at the same distance from \(Q\) toward \(R\), and so on.

To work out the two equations with respect to the two bases that must hold among the six points of the figure, denote the six points
\[PQ,\quad QR,\quad RP,\quad QP,\quad RQ,\quad PR\]
for simplicity by
\[A,\quad B,\quad C,\quad C',\quad B',\quad A'\]
and write \(ABCC'B'A'\) on the left or upper side of each equation. The order in which these letters must be placed on the right or lower side follows directly from \Go{en-eq-2265-I}{(I)} and \Go{en-eq-2265-II}{(II)}. For we see from these that to \(A\) or \(PQ\) there corresponds in \Go{en-eq-2265-I}{(I)} the point \(QR\) or \(B\), in \Go{en-eq-2265-II}{(II)} the point \(PR\) or \(A'\), and so on. In this way we get
\[\text{(I*)}\quad \begin{aligned} &ABCC'B'A' \\ ={}&BCAB'A'C', \end{aligned}\quad \text{(II\(_{*}\))}\quad \begin{aligned} &ABCA'B'C' \\ ={}&A'B'C'ABC, \end{aligned}\]
two equations, the first already arranged in cycles, while the second, when arranged in cycles, becomes
\[\EqKey{en-eq-2271-IIS}\begin{aligned} &AA'BB'CC' \\ ={}&A'AB'BC'C. \end{aligned} \tag{II*}\]
The general theorem in \Go{en-NII-s39}{§ 39} shows that the resulting figure must also be symmetric with respect to \(OQ\) and \(OR\), \NFolio{MB2}{615}and it is easy to see (cf. \Go{en-NII-s38}{§ 38}) how the equations representing this symmetry can be derived from \Go{en-eq-2265-I}{(I)} and \Go{en-eq-2265-II}{(II)}. Thus from \Go{en-eq-2265-I}{(I)} and \Go{en-eq-2265-II}{(II)} we have immediately
\[QRP=PRQ \tag{III}\]
which is the equation for the straight line \(OR\) serving as a basis. From this follows the corresponding cyclic equation among the points of the figure
\[\EqKey{en-eq-2271-IIIS}\begin{aligned} &A'BB'CC'A \\ ={}&BA'CB'AC'. \end{aligned} \tag{III*}\]
The same remark applies generally to all figures determined by two cyclic equations, so I will not repeat it below, --- any more than the remark that each point of such a figure generated from \(A\), when taken as a starting point, gives the same system of points.

\SecKey{NII-s43}§ 43. If \(n=4\), divide the circle drawn about \(O\) through the arbitrary starting point of the figure into four equal parts at \(P\), \(Q\), \(R\), \(S\) (cf. \Go{en-fig-MB2_615.12}{Fig. 12}). The equations among these points for the quaternary basis \(O\) and the binary basis \(OP\) are
\[\EqKey{en-eq-2272-I}\EqKey{en-eq-2272-II}\text{(I)}\quad \begin{aligned} &PQRS \\ ={}&QRSP \end{aligned}\text{ and }\text{(II)}\quad \begin{aligned} &PQSR \\ ={}&PSQR, \end{aligned}\]
of which \Go{en-eq-2272-II}{(II)} also holds for the basis \(OR\), or --- as we should say instead --- \Go{en-eq-2272-II}{(II)} is the equation for the binary basis \(POR\), since by the remark already made in \Go{en-NII-s41}{§ 41}, for \(n=4\) the number of bases \(OP\), \(OQ\), \(OR\), \(OS\) reduces to two, \(POR\) and \(QOS\).

From the starting point of the figure, expressed as before by \(PQ\), the three points \(QR\), \(RS\), \(SP\) are now generated by \(O\) according to \Go{en-eq-2272-I}{(I)}. From all four of these points, the four points \(PS\), \(SR\), \(RQ\), \(QP\) are generated by \(OP\) according to \Go{en-eq-2272-II}{(II)}, but \Go{en-eq-2272-I}{(I)} generates no new points from them. The figure therefore consists of the eight points
\[\begin{array}{llll} PQ,&QR,&RS,&SP, \\ QP,&RQ,&SR,&PS, \end{array}\]
and its construction is entirely analogous to the one shown for \(n=3\). Labeling them in order \(A\), \(B\), \(C\), \(D\), \(D'\), \(C'\), \(B'\), \(A'\), we find in just the same way as before the equations representing their symmetry with respect to \(O\) and \(OP\) \NFolio{MB2}{616}\[\text{(I*)}\quad \begin{aligned} &ABCDD'C'B'A' \\ ={}&BCDAC'B'A'D', \end{aligned}\quad \text{(II*)}\quad \begin{aligned} &AA'BB'CC'DD' \\ ={}&A'AB'BC'CD'D. \end{aligned}\]
Finally, to derive from \Go{en-eq-2272-I}{(I)} and \Go{en-eq-2272-II}{(II)} the equation among \(P\), \(Q\), \(R\), \(S\) for the binary basis \(QS\), note that \Go{en-eq-2272-I}{(I)} and \Go{en-eq-2272-II}{(II)} are respectively identical with
\[\begin{aligned} &QRSP \\ ={}&RSPQ \end{aligned}\text{ and }\begin{aligned} &RSPQ \\ ={}&RQPS. \end{aligned}\]
But from \Go{en-eq-2272-I}{(I)} in combination with these last two equations it follows that
\[\begin{aligned} &PQRS \\ ={}&RQPS, \end{aligned} \tag{III}\]
which is the equation we wanted.

\Figs{\OneFig{MB2_615.12}{12}}
There would be no point in giving \(n\) any more particular values. It is already sufficiently clear from the foregoing \emph{that in a plane a point \(O\) and a straight line \(OP\) serving as bases generate in general \(2n-1\) other points from an arbitrary point \(A\), and that all \(2n\) points lie on a circle drawn with center \(O\) and radius \(OA\). If \(P\) is one of the two intersections of the circle with \(OP\) and we divide the circle into \(n\) equal parts starting at \(P\), then the \(2n\) points are at equal distances in pairs from the \(n\) points of division, and these distances are also equal from one point of division to the next. Finally, if \(A\) coincides with one of the \(n\) points of division, the \(n\) points of division themselves form the figure to be constructed from \(A\).}

For \(n=2\) the two points of division \(P\) and \(Q\) are opposite each other, and the four points of the figure form a rectangle, as in \Go{en-NII-s36}{§ 36}, whose sides are alternately parallel to \(PQ\) and normal to \(PQ\). In that case each of the only two possible combinations \(PQ\) and \(QP\) of the two points of division would have expressed two points at once. For if \(P\), \(Q\), \(A\), \(B\) are four points of a circle and \(PQA=PQB\), then \(A\) and \(B\) can be distinct points only if \(PQ=180^{\circ}\), and these two points lie symmetrically with respect to \(PQ\).

\SecKey{NII-s44}§ 44. For plane figures we still have to investigate the case in which the two original bases are \Sp{two straight lines}. The bases generated from and by them will also be straight lines, and all these lines, whose number \(=n\) must be finite, will meet at a point \(O\). Draw a circle with center \(O\) and radius \(OA\), where \(A\) denotes the arbitrary starting point. It will intersect the \(n\) lines in \(2n\) points. Of these \NFolio{MB2}{617}\(2n\) points, call \(P\), \(Q\), \(R\), \(\ldots\) \(n\) consecutive points on the circle, and call the other \(n\) in the same order \(P'\), \(Q'\), \(R'\), \(\ldots\), so that \(PP'\), \(QQ'\), \(RR'\), \(\ldots\) are the \(n\) bases. It is easy to see that of the \(2n\) arcs \(PQ\), \(QR\), \(\ldots\), \(P'Q'\), \(Q'R'\), \(\ldots\) into which the circle is divided by the \(n\) bases, any two consecutive arcs such as \(PQ\) and \(QR\) must be equal. For if they were unequal, say \(PQ<QR\), then the basis generated from \(OP\) by \(OQ\) would be missing. But if all \(2n\) arcs are equal, then for every one of the \(n\) bases, any two bases making equal angles with it on opposite sides are generated from each other by it. Each of the \(2n\) arcs must therefore be \(=360^{\circ}:2n=180^{\circ}:n\). It follows further \emph{that if the number of straight lines serving as bases is to be \(=n\), the angle between the two original bases must be \(=180^{\circ}:n\) or more generally \(m\cdot 180^{\circ}:n\), where \(m\) is relatively prime to \(n\).} For simplicity we take \(m=1\) in what follows, and \(OP\) and \(OQ\) as the original bases.

\SecKey{NII-s45}§ 45. Let us first set \(n=2\). No new bases are added to these two, and the equations between their endpoints with respect to them are
\[\EqKey{en-eq-2278-I}\EqKey{en-eq-2278-II}\text{(I)}\quad \begin{aligned} &PP'QQ' \\ ={}&PP'Q'Q, \end{aligned}\quad \text{(II)}\quad \begin{aligned} &QQ'PP' \\ ={}&QQ'P'P. \end{aligned}\]
From the arbitrary point \(PQ\) on the circle (cf. \Go{en-fig-MB2_617.13}{Fig. 13}), \Go{en-eq-2278-I}{(I)}, that is, the basis to which equation \Go{en-eq-2278-I}{(I)} refers, generates the point \(PQ'\) alone. From \(PQ'\), \Go{en-eq-2278-II}{(II)} generates \(P'Q'\), from this \Go{en-eq-2278-I}{(I)} generates \(P'Q\), and from that \Go{en-eq-2278-II}{(II)} generates \(PQ\) again. The figure therefore consists of the four points \(PQ\), \(PQ'\), \(P'Q'\), \(P'Q\). If we call them \(A\), \(A'\), \(B\), \(B'\), then with respect to \Go{en-eq-2278-I}{(I)} and \Go{en-eq-2278-II}{(II)} the two equations
\[\text{(I*)}\quad \begin{aligned} &AA'BB' \\ ={}&A'AB'B \end{aligned}\text{ and }\text{(II*)}\quad \begin{aligned} &A'BB'A \\ ={}&BA'AB' \end{aligned}\]
hold among them. These are the same equations that came up in \Go{en-NII-s36}{§ 36} and by which the figure \(AB'BA'\) is a rectangle. By \Go{en-NII-s43}{§ 43} the rectangle has as bases its center and the straight line bisecting one pair of opposite sides. But the present argument shows that the line through \NFolio{MB2}{618}the midpoints of the other pair of sides is also a basis.

\Figs{\OneFig{MB2_617.13}{13}}
\SecKey{NII-s46}§ 46. For \(n=3\) we have \(POQ=60^{\circ}\), and the equations among the points that determine the bases, or the \Sp{basis equations}, as we will call them for short, for \(PP'\) and \(QQ'\) are
\[\EqKey{en-eq-2280-I}\EqKey{en-eq-2280-II}\text{(I)}\quad \begin{aligned} &PQRP'Q'R' \\ ={}&PR'Q'P'RQ, \end{aligned}\quad \text{(II)}\quad \begin{aligned} &QRP'Q'R'P \\ ={}&QPR'Q'P'R. \end{aligned}\]
Starting from \(PQ\), the points generated from one another alternately by \Go{en-eq-2280-I}{(I)} and \Go{en-eq-2280-II}{(II)} are
\[PQ,\quad PR',\quad RP',\quad Q'P',\quad Q'R',\quad RQ,\quad PQ\]
which we denote (cf. \Go{en-fig-MB2_618.14}{Fig. 14}) by
\[A,\quad A',\quad B,\quad B',\quad C,\quad C',\quad A.\]
By \Go{en-eq-2280-I}{(I)} and \Go{en-eq-2280-II}{(II)} we find the cyclic equations among them with respect to \(PP'\) and \(QQ'\)
\[\begin{aligned} &AA'BB'CC' \\ ={}&A'AB'BC'C, \end{aligned} \tag{I*}\]
\[\begin{aligned} &A'BB'CC'A \\ ={}&BA'CB'AC', \end{aligned} \tag{II*}\]
Thus they are the same as equations \Go{en-eq-2271-IIS}{(II*)} and \Go{en-eq-2271-IIIS}{(III*)} already found in \Go{en-NII-s42}{§ 42}, which we derived from a straight line and a ternary point as bases.

\Figs{\OneFig{MB2_618.14}{14}}
Likewise, for \(n=4\) and thus for \(POQ=45^{\circ}\), we would obtain the same symmetric figure of eight points that we obtained in \Go{en-NII-s43}{§ 43} among \(A\), \(B\), \(C\), \(D\), \(D'\), \(C'\), \(B'\), \(A'\), on the assumption of a straight line and a quaternary point as bases. But the present derivation of the figure shows that, besides the two lines serving as bases and intersecting at right angles that we already noted there, it has two more, which bisect those right angles.

\emph{In the same way, for higher values of \(n\) too, the figures constructed above with a straight line and a point as bases and now with two straight lines as bases will always be identical. The full set of bases of such a figure consists of a point \(O\) of the \(n\)th order and \(n\) straight lines intersecting at it at equal angles. The figure itself consists of \(2n\) points lying on a circle drawn around \(O\), such that the arcs} \NFolio{MB2}{619}\emph{between any two consecutive points are alternately equal to one another, and that the midpoint of one of these arcs lies on a straight line serving as a basis and hence the midpoints of the remaining arcs also lie on such lines.}

\ShortRule
\Head{\HeadMark{NII-h2285}{IX. On Symmetric Figures in Space Generated by Two Bases of the Second Order}IX. On Symmetric Figures in Space Generated by Two Bases of the Second Order.}
\SecKey{NII-s47}§ 47. The bases of the two equations can be two planes, two straight lines, a point and a straight line, or a straight line and a plane (\Go{en-NII-s40}{§ 40}), since the simple case in which one basis is a point and the other a plane was already considered above. Let us first investigate figures for which both bases are only of the second order. On this assumption the third of the four cases just mentioned, in which the generating bases are a straight line of the second order and a point on it, is settled at once by noting that the figure generated by the two bases is a rectangle. That leaves only three of the four cases. Let us therefore begin by assuming

\Head{\HeadMark{NII-h2287}{A. Two Planes as Bases}A. Two Planes as Bases}
\noindent for the construction. If two points \(A\) and \(B\) lie symmetrically with respect to a plane \(\varphi\), then they are also symmetric with respect to any straight line \(p\) in which the plane is met by a plane drawn through \(A\) and \(B\) and thus intersecting it at right angles. Given, then, two planes \(\varphi\) and \(\chi\) as bases, draw through the arbitrary starting point \(A\) a plane intersecting them both at right angles in the lines \(p\) and \(q\). The point \(B\) generated from \(A\) by \(\varphi\) is the same as the one generated in the plane \(pq\) from \(A\) by \(p\). The point \(C\) generated from \(B\) by \(\chi\) is the same as the one generated in the plane \(pq\) from \(B\) by \(q\), and so on. \emph{All points generated in succession from \(A\) by the planes \(\varphi\) and \(\chi\) will therefore lie in the plane \(pq\) and be the same as those arising from \(A\) through the straight lines \(p\) and \(q\) serving as bases.}

The figure arising from \(A\) is therefore the same as the one already constructed in \Go{en-NII-s44}{§ 44} ff. Thus, for the number of points of the figure to be finite, the angle \NFolio{MB2}{620}between \(q\) and \(p\), that is, the angle between the two planes \(\varphi\) and \(\chi\) serving as bases, must be \(=m\cdot 180^{\circ}:n\), where \(m\) and \(n\) are relatively prime. \emph{Then draw through \(A\) a plane normal to the line of intersection of the two planes and draw in it two regular \(n\)-gons \(ABC\ldots\) and \(A'B'C'\ldots\) with that intersection as their common axis, taking the point \(A\) as one of the \(n\) vertices of the first and the point \(A'\), generated from \(A\) by one of the two planes serving as bases, as one of the vertices of the other. The bases of this figure are \(n\) planes through the axis and making equal angles with one another, including one and therefore the other of the two given planes serving as bases. In addition the axis itself is a straight line serving as a basis of the \(n\)th order.}

\SecKey{NII-s48}§ 48. In the second case we will consider

\Head{\HeadMark{NII-h2291}{B. Two Straight Lines of the Second Order}B. Two Straight Lines of the Second Order}
\noindent as our original bases. Call them \(p\) and \(q\). Then the basis \(r\) generated from \(p\) by \(q\) is a straight line of the second order through the intersection \(O\) of \(p\) and \(q\), and lies in the same plane as \(p\) and \(q\) in such a way that the angle \(p^{\wedge}r\) is bisected by \(q\). The bases \(p\) and \(q\) and all those generated by and from them thus form, as in \Go{en-NII-s44}{§ 44}, a system of straight lines in a plane, intersecting at \(O\) at equal angles. As there, let their number be \(n\), and on the assumption that \(p\) and \(q\) are consecutive among them, set the angle \(p^{\wedge}q=180^{\circ}:n\). But since the point \(A\) will now in general lie \Sp{outside} the plane \(pq\), let us draw a sphere with center \(O\) and radius \(OA\). The \(n\) binary axes then lie in the plane of a great circle of the sphere. As before, let us call their \(2n\) intersections with the sphere \(P\), \(Q\), \(R\), \(\ldots\), \(P'\), \(Q'\), \(R'\), \(\ldots\) in the order in which they follow one another on that great circle. Further, the expression \(PQ\) used above will no longer suffice to denote \(A\). So let us also include the poles of that great circle on the sphere, two points that lie symmetrically with respect to every diameter of the great circle, and thus also with respect to the \(n\) binary axes. Let us call them \(N\) and \(N'\). If we now provisionally assume that with respect to the axis \(p\) or \(OP\) the points \(Q\) and \(A\) correspond to \(X\) and \(B\), respectively, we have
\[NPQA=N'PXB.\]
\NFolio{MB2}{621}Thus the point \(B\) on the sphere has the same position with respect to the spherical triangle \(N'PX\) as \(A\) with respect to the triangle \(NPQ\), so we are to express \(B\) by \(N'PX\) if we denote \(A\) by \(NPQ\).

The basis equations are therefore now the same as in \Go{en-NII-s44}{§ 44} ff., only we prefix \(NN'\) to one side of each and \(N'N\) to the other.

\SecKey{NII-s49}§ 49. In this way for \(n=2\) we have
\[\EqKey{en-eq-2294-I}\EqKey{en-eq-2294-II}\text{(I)}\quad \begin{aligned} &NN'PQP'Q' \\ ={}&N'NPQ'P'Q, \end{aligned}\quad \text{(II)}\quad \begin{aligned} &NN'QP'Q'P \\ ={}&N'NQPQ'P' \end{aligned}\]
and starting from \(NPQ\) we get the points generated alternately by \Go{en-eq-2294-I}{(I)} and \Go{en-eq-2294-II}{(II)}
\[NPQ,\quad N'PQ',\quad NP'Q',\quad N'P'Q\]
among which, when we call them respectively
\[A,\quad A',\quad B,\quad B',\]
the same two equations as in \Go{en-NII-s45}{§ 45} are found
\[\text{(I*)}\quad \begin{aligned} &AA'BB' \\ ={}&A'AB'B, \end{aligned}\quad \text{(II*)}\quad \begin{aligned} &A'BB'A \\ ={}&BA'AB', \end{aligned}\]
\Go{en-fig-MB2_621.15}{Fig. 15} shows the system of these points in stereographic projection, with \(N'\) as the pole of projection and thus the plane of the great circle \(PQP'Q'\) as the projection plane. The relative position of the four points is the one already considered in \Go{en-NII-s37}{§ 37}. They are four vertices of a rectangular parallelepiped, no two of which are the vertices of an edge and no two the vertices of one of the four diagonals of the solid.

\Figs{\OneFig{MB2_621.15}{15}}
\SecKey{NII-s50}§ 50. For \(n=3\) the two basis equations are
\[\EqKey{en-eq-2296-I}\begin{aligned} &NN'PQRP'Q'R' \\ ={}&N'NPR'Q'P'RQ, \end{aligned} \tag{I}\]
\[\EqKey{en-eq-2296-II}\begin{aligned} &NN'QRP'Q'R'P \\ ={}&N'NQPR'Q'P'R. \end{aligned} \tag{II}\]
The points to be derived from \(NPQ\) alternately by \Go{en-eq-2296-I}{(I)} and \Go{en-eq-2296-II}{(II)} are the same as those derived from \(PQ\) in \Go{en-NII-s46}{§ 46}, except that \(N\) and \(N'\) are to be prefixed to them alternately, giving
\[NPQ,\quad N'PR',\quad NRP',\quad N'Q'P',\quad NQ'R',\quad N'RQ.\]
If we call them, as there,
\[A,\quad A',\quad B,\quad B',\quad C,\quad C'\]
\NFolio{MB2}{622}then the two cyclic equations for the figure to be constructed are also the same as there, with \(N\) and \(N'\) prefixed
\[\EqKey{en-eq-2296-IS}\begin{aligned} &NN'AA'BB'CC' \\ ={}&N'NA'AB'BC'C, \end{aligned} \tag{I*}\]
\[\begin{aligned} &NN'A'BB'CC'A \\ ={}&N'NBA'CB'AC', \end{aligned} \tag{II*}\]
from which, by the same procedure as in \Go{en-NII-s38}{§ 38}, we get
\[\EqKey{en-eq-2296-IIIS}\begin{aligned} &NN'ABCC'B'A' \\ ={}&NN'BCAB'A'C'. \end{aligned} \tag{III*}\]
The figure therefore also consists here of two equal equilateral triangles \(ABC\) and \(C'B'A'\) with \(NN'\) as a common axis, and with vertices \(A\) and \(A'\), \(B\) and \(B'\), \(C\) and \(C'\) symmetrically placed with respect to \(PP'\). It differs from the one found in \Go{en-NII-s38}{§§ 38} and \Go{en-NII-s46}{46} in that the starting point \(A\) will now in general lie outside the plane \(POQ\). The bases of the figure, which \Go{en-fig-MB2_622.16}{Fig. 16} shows in stereographic projection, are three binary axes \(PP'\), \(QQ'\), \(RR'\) and a ternary axis \(NN'\).

\Figs{\OneFig{MB2_622.16}{16}}
For \(n=4\) the figure is composed of two equal, regular plane quadrilaterals \(ABCD\) and \(D'C'B'A'\) that have a common axis. That axis is a quaternary axis of the figure. The four binary axes lie in the plane halfway between the planes of the two quadrilaterals and bisect the segments \(A'A\), \(AD'\), \(D'B\), \(BC'\).

There is no need to derive the equations expressing this property of the figure. I will only note that in the equation
\[ABCDD'C'B'A'=BCDAC'B'A'D'\]
which shows the two regular quadrilaterals, \(NN'\) can be written before both sides, so that
\[NA=NB=NC=\ldots\]
as well as
\[ND'=NC'=NB'=\ldots\]
and hence the two regular quadrilaterals are to be constructed as \Sp{plane} figures. --- They would be nonplanar if \(N\) on the one side corresponded to \(N'\) on the other.

Something quite analogous holds for every higher value of \(n\) as well.

\SecKey{NII-s51}\NFolio{MB2}{623}§ 51. Let the two bases now be

\Head{\HeadMark{NII-h2302}{C. A Plane and a Binary Axis}C. A Plane and a Binary Axis.}
On a sphere drawn around \(O\), the intersection of the plane and the axis, take two diameters \(PP'\) and \(QQ'\), which for a clearer picture we may imagine as horizontal, and a diameter \(NN'\) perpendicular to both and therefore vertical. In the horizontal circle make the arcs satisfy \(PQ=QR=RS=ST=\ldots=P'Q'=Q'R'=R'S'=S'T'=\ldots\). Then, as above, \(RR'\) is the diameter generated from \(PP'\) by \(QQ'\), \(SS'\) the one generated from \(QQ'\) by \(RR'\), and so on. Meanwhile, if we take the plane of the vertical circle \(NPN'P'\) as the given plane serving as a basis and \(QQ'\) as the given binary axis, as we always can, then \(NRN'R'\) is the plane generated from \(NPN'P'\) by \(QQ'\), \(SS'\) the axis generated from \(QQ'\) by \(NRN'R'\), \(NTN'T'\) the plane generated from \(NRN'R'\) by \(SS'\), and so on in alternation. Thus for the number of all these planes and axes serving as bases to be finite, the number of diameters \(PP'\), \(QQ'\), \(\ldots\), which we will call \(n\), must also be finite. Hence we have, as in \Go{en-NII-s48}{§ 48},
\[P\hat{O}Q=\frac{m}{n}180^{\circ}\]
where \(m\) is relatively prime to \(n\).

Next, however, we have to distinguish here whether \(n\) is even or odd.

When the number of diameters \(PP'\), \(QQ'\), \(RR'\), \(\ldots\) is \Sp{even}, every even-numbered one in this sequence, that is \(QQ'\), \(SS'\), \(\ldots\), is a binary axis. For every odd-numbered one, that is \(PP'\), \(RR'\), \(TT'\), \(\ldots\), we must substitute the plane through that diameter and \(NN'\), giving a system of \(\frac{1}{2}n\) binary axes and \(\frac{1}{2}n\) planes serving as bases. Then in space, too, a plane and an axis always alternate around the horizontal circle, so that we can simply take the angle \(P\hat{O}Q\) to be \(=\frac{1}{n}180^{\circ}\).

If \(n\) is \Sp{odd}, on the other hand, every one of the \(n\) diameters is an axis and the plane drawn through each of them and \(NN'\) is a plane serving as a basis. This gives a system of \(n\) axes and \(n\) planes. It is clear that here too we can set \(P\hat{O}Q=\frac{1}{n}180^{\circ}\).

\SecKey{NII-s52}\NFolio{MB2}{624}§ 52. Let us now illustrate this with the special cases \(n=2\), \(3\), \(4\)\Fn{For \(n=1\), \(PQ=180^{\circ}\). In this case, and also for \(n=0\), the axis \(QQ'\) lies in the plane serving as the other basis, and neither of these two bases can generate a new basis from the other. Further, if the points generated from the arbitrary point \(A\) alternately by the plane and by the axis are \(A'\), \(B\), \(B'\) (cf. \Go{en-fig-MB2_624.18}{Fig. 18}), then \(B'\) is followed by \(A\) again. The figure \(AA'B'B\) is a rectangle whose sides \(AB\), \(A'B'\) are bisected at right angles by the plane of the horizontal circle and whose diagonals intersect on the axis.}.

For \(n=2\) the arc \(PQ\) of the horizontal circle \(=90^{\circ}\), and there is only one plane \(NPN'P'\) serving as a basis and only one axis \(QQ'\) normal to it, since each basis, acting on the other, generates that other basis again. --- The basis equations for the plane and the axis are
\[\EqKey{en-eq-2308-I}\EqKey{en-eq-2308-II}\text{(I)}\quad \begin{aligned} &NN'PP'QQ' \\ ={}&NN'PP'Q'Q, \end{aligned}\quad \text{(II)}\quad \begin{aligned} &NN'PP'QQ' \\ ={}&N'NP'PQQ'. \end{aligned}\]
Thus, starting from the point \(NPQ\), the points generated from one another alternately by \Go{en-eq-2308-I}{(I)} and \Go{en-eq-2308-II}{(II)} are
\[NPQ,\quad NPQ',\quad N'P'Q',\quad N'P'Q\]
which we call
\[A,\quad A',\quad B,\quad B'\]
(cf. \Go{en-fig-MB2_624.17}{Fig. 17}), and between them we find the two cyclic equations that we have already obtained several times
\[\text{(I*)}\quad \begin{aligned} &AA'BB' \\ ={}&A'AB'B, \end{aligned}\quad \text{(II*)}\quad \begin{aligned} &A'BB'A \\ ={}&BA'AB'. \end{aligned}\]
The figure they form is a rectangle whose diagonals are \(AB\) and \(A'B'\).

\Figs{\OneFig{MB2_624.17}{17}}
\SecKey{NII-s53}§ 53. For \(n=3\), when the arc \(PQ=60^{\circ}\), the basis equations are again the same as in \Go{en-NII-s50}{§ 50}, except that in equation \Go{en-eq-2310-I}{(I)}, which now refers to the basis \(NPN'P'\), the points \(N\) and \(N'\) are prefixed with each corresponding to itself, and in equation \Go{en-eq-2310-II}{(II)} for \(QQ'\) the same points \(N\) and \(N'\) are prefixed, but each corresponds to the other. This gives
\[\EqKey{en-eq-2310-I}\EqKey{en-eq-2310-II}\text{(I)}\quad \begin{aligned} &NN'PQRP'Q'R' \\ ={}&NN'PR'Q'P'RQ, \end{aligned}\quad \text{(II)}\quad \begin{aligned} &NN'QRP'Q'R'P \\ ={}&N'NQPR'Q'P'R. \end{aligned}\]
\NFolio{MB2}{625}Alternating between \Go{en-eq-2310-I}{(I)} and \Go{en-eq-2310-II}{(II)} gives the sequences
\[\begin{array}{lllllll} QQ',&R'R,&P'P,&P'P,&R'R,&QQ',&\ldots, \\ NP,&N'R,&N'Q',&NQ',&NR,&N'P,&\ldots, \end{array}\]
which show that the three lines \(PP'\), \(QQ'\), \(RR'\) and the three planes through them and \(NN'\) all serve as bases, and from which we can also conclude that \(NN'\) is added as a ternary axis.~---

\Figs{\OneFig{MB2_624.18}{18}}
Further, starting from the point \(NPQ\), we get the points
\[\begin{array}{llllll} NPQ,&NPR',&N'RP',&N'Q'P',&NQ'R',&NRQ, \\ N'PQ,&N'PR',&NRP',&NQ'P',&N'Q'R',&N'RQ, \end{array}\]
for which we write
\[\begin{array}{llllll} A,&A',&B,&B',&C,&C', \\ D,&D',&E,&E',&F,&F'. \end{array}\]
Thus eleven other points are generated from the arbitrary point \(A\), so that with respect to the two original bases the equations
\[\begin{aligned} &AA'BB'CC'DD'EE'FF' \\ ={}&A'AB'BC'CD'DE'EF'F \end{aligned} \tag{I*}\]
and
\[\begin{aligned} &A'BB'CC'DD'EE'FF'A \\ ={}&BA'CB'DC'ED'FE'AF' \end{aligned} \tag{II*}\]
hold among the points of the resulting symmetric system.

To get an idea of the position of these twelve points relative to the bases and to one another, suppose first that the starting point \(NPQ\) or \(A\) lies on the horizontal circle itself and thus has the same position relative to \(N\) and \(N'\). We can then omit the letters \(N\) and \(N'\) from its expression and from the expressions of the points generated from it, and from \Go{en-eq-2310-I}{(I)} and \Go{en-eq-2310-II}{(II)} we get the same six points on the horizontal circle
\[PQ,\quad PR',\quad RP',\quad Q'P',\quad Q'R',\quad RQ\]
that we found when the system of bases consisted of three planes intersecting along \(NN'\) at equal angles (\Go{en-NII-s47}{§ 47}), or of three lines meeting in the same way (\Go{en-NII-s50}{§ 50}), in the latter case with the point \(PQ\) taken in the plane of the lines themselves. But now that the system of bases contains both the three planes and the three lines lying in them, each of the six points splits into two. Thus \(PQ\) splits into \(NPQ\) and \(N'PQ\), \(PR'\) into \(NPR'\) and \(N'PR'\), etc. If \(NPQ\) lies above the horizontal circle on the same vertical circle as \(PQ\), \NFolio{MB2}{626}then \(N'PQ\) lies on that same vertical circle equally far below the horizontal circle, and \(NPR'\) and \(N'PR'\) lie above and below \(PR'\) by the same amounts as those two points, and so on (cf. \Go{en-fig-MB2_626.19}{Fig. 19}, which shows the configuration of the twelve points \(A\), \(A'\), \(B\), \(B'\), \(\ldots\), \(F'\) in stereographic projection).

\SecKey{NII-s54}§ 54. For \(n=4\), the basis equations are
\[\begin{aligned} &NN'PQRSP'Q'R'S' \\ ={}&NN'PS'R'Q'P'SRQ, \end{aligned} \tag{I}\]
\[\begin{aligned} &NN'QRSP'Q'R'S'P \\ ={}&N'NQPS'R'Q'P'SR, \end{aligned} \tag{II}\]
and hence the bases themselves are
\[\begin{array}{llllll} NPN'P',&N'RNR',&N'R'NR,&NP'N'P,&NP'N'P,&\ldots \\ QQ',&S'S,&SS',&Q'Q,&Q'Q,&\ldots, \end{array}\]
so that of the four straight lines \(PP'\), \(QQ'\), \(RR'\), \(SS'\) intersecting at angles of \(45^{\circ}\), the second and fourth must be retained as bases, and the first and third replaced by the planes through them and \(NN'\).

\Figs{\OneFig{MB2_626.19}{19}}
The points generated from \(NPQ\) are
\[\begin{array}{llll} NPQ,&NPS',&N'RS,&N'R'Q', \\ NP'Q',&NP'S,&N'R'S',&N'RQ, \end{array}\]
or
\[\begin{array}{llll} A,&A',&B,&B', \\ C,&C',&D,&D', \end{array}\]
and the two equations among them are
\[\text{(I*)}\quad \begin{aligned} &AA'BB'CC'DD' \\ ={}&A'AB'BC'CD'D, \end{aligned}\quad \text{(II*)}\quad \begin{aligned} &A'BB'CC'DD'A, \\ ={}&BA'CB'DC'AD'. \end{aligned}\]
Thus if we denote the spherical orthogonal projection of \(NPQ\) onto the horizontal circle by \(PQ\), as before, the projections of all eight points of the resulting figure are
\[\begin{array}{llll} PQ,&PS',&RS,&R'Q' \\ P'Q',&P'S,&R'S',&RQ, \end{array}\]
the same eight points, one in each of the octants \(PQ\), \(QR\), \(\ldots\), that two planes serving as bases and inclined at \(45^{\circ}\) to each other would give (cf. \Go{en-NII-s47}{§ 47}). To recover from these points the eight of the present system, raise or lower each of them by the same amount on its vertical circle, so that any two consecutive points end up on the same side or on opposite sides of the horizontal circle according as \NFolio{MB2}{627}one of the planes \(NP\) and \(NR\) or one of the straight lines \(QQ'\) and \(SS'\) lies between them (cf. \Go{en-fig-MB2_627.20}{Fig. 20}, which shows the stereographic projection of the system of eight points onto the horizontal plane \(PQR\ldots\)).

\emph{It is clear from what precedes what symmetric figures arising from an arbitrary point \(A\) are possible for larger values of \(n\) as well. According as \(n\) is even or odd, the figure will consist of \(2n\) or \(4n\) points. In both cases the \(2n\) points obtained when \(A\) is taken in the horizontal plane can be regarded as the orthogonal projections of the points of the figure onto that plane.}

\Figs{\OneFig{MB2_627.20}{20}}
\ShortRule
\SecKey{NII-s55}§ 55. The investigations from \Go{en-NII-s47}{§ 47} onward give the complete solution to the problem of \emph{how two equations between the same points that are made up of cycles of length two, that is, two equations of the form}
\[\EqKey{en-eq-2320-I}\EqKey{en-eq-2320-II}\text{(I)}\quad \begin{aligned} & AA'BB'CC'\ldots \\ ={} & A'AB'BC'C\ldots \end{aligned} \qquad \text{(II)}\quad \begin{aligned} & A'BB'CC'D\ldots \\ ={} & BA'CB'DC'\ldots, \end{aligned}\]
\emph{(see also} \Go{en-NII-s38}{§ 38}), \emph{are to be constructed in space.} For the bases of the two equations can be two planes (\Go{en-NII-s47}{§ 47}), two binary axes (\Go{en-NII-s48}{§§ 48}--\Go{en-NII-s50}{50}), or a plane and a binary axis (\Go{en-NII-s51}{§§ 51}--\Go{en-NII-s54}{54}), --- with the exception of the case in which each of the two equations has only two cycles, when a point can also be taken as the basis of one equation (\Go{en-NII-s40}{§§ 40} and \Go{en-NII-s47}{47}).

As already shown in \Go{en-NII-s38}{§ 38} when constructing equations \Go{en-eq-2320-I}{(I)} and \Go{en-eq-2320-II}{(II)} in a plane, we can derive from them a third equation containing only two cycles
\[\EqKey{en-eq-2321-III}\begin{aligned} & ABC\ldots D'C'B' \\ ={} & BCD\ldots C'B'A' \end{aligned}. \tag{III}\]
Thus if \(n\) is the number of cycles of length two in \Go{en-eq-2320-I}{(I)}, and hence in \Go{en-eq-2320-II}{(II)} as well, the figure in space that satisfies \Go{en-eq-2320-I}{(I)} and \Go{en-eq-2320-II}{(II)}, just like the plane figure that satisfies them, must be made up of two equal regular \(n\)-gons \(ABC\ldots\) and \(\ldots C'B'A'\) that have a common axis. Further, by \Go{en-NII-s22}{§ 22}, if the two \(n\)-gons are nonplanar they must also have the same center.

\NFolio{MB2}{628}\emph{Conversely, constructing two such \(n\)-gons always gives a figure that satisfies not only equation} \Go{en-eq-2321-III}{(III)} \emph{but also equation} \Go{en-eq-2320-I}{(I)}, \emph{and with it equation} \Go{en-eq-2320-II}{(II)}, \emph{which conversely follows from} \Go{en-eq-2320-I}{(I)} \emph{and} \Go{en-eq-2321-III}{(III)} \emph{taken together.} For since the \(n\)-gons \(ABC\ldots\) and \(A'B'C'\ldots\) are equal, we have
\[AB=A'B',\quad AC=A'C',\ldots\]
Next, by \Go{en-eq-2321-III}{(III)},
\[AB'=BA',\quad AC'=BB'=CA'\]
likewise
\[AD'=BC'=CB'=DA'\]
and so on. In general, then,
\[AX=A'X' \text{ and } AX'=A'X\]
where \(X\) can denote any of the remaining points \(B\), \(C\), \(\ldots\), \(B'\), \(C'\) \(\ldots\). We can proceed in the same way for the corresponding segments starting at \(B\) and \(B'\), \(C\) and \(C'\), and so on, and prove that they are equal. This completes the proof of \Go{en-eq-2320-I}{(I)} itself.

If \(ABC\ldots\) and \(A'B'C'\ldots\) are thus two equal regular polygons that run in opposite senses about a common axis and necessarily have the same center if they are nonplanar (\Go{en-NII-s22}{§ 22}), then the points \(A\) and \(A'\), \(B\) and \(B'\), \(C\) and \(C'\), etc., lie symmetrically with respect to a plane or a straight line. They cannot be symmetric with respect to a point, for such a point would have to lie on the common axis, and the two polygons would then have the same sense. And since we can take any two vertices of the two polygons as the first points in the expressions for the polygons, one from each, these symmetric positions must hold also for the pairs \(B\) and \(A'\), \(C\) and \(B'\), \(D\) and \(C'\), and so on, as equation \Go{en-eq-2320-II}{(II)} states, and likewise for \(C\) and \(A'\), \(D\) and \(B'\), and so on. As we see, this gives all the binary bases of the figure, so their number \(=n\) and each makes an angle \(=180^{\circ}:n\) with the next.

Thus if the two polygons are \Sp{plane} and their centers, and therefore their planes, coincide, the bases of \Go{en-eq-2320-I}{(I)} and \Go{en-eq-2320-II}{(II)} are \Sp{two straight lines} \(a\) and \(b\). We can also replace these by \Sp{two planes} that intersect the common plane at right angles along \(a\) and \(b\).

If the polygons are \Sp{plane} but their centers do not coincide and their planes are therefore parallel, then, as \NFolio{MB2}{629}we readily see, neither \(AA'\), \(BB'\), \(\ldots\) nor \(BA'\), \(CB'\), \(\ldots\) are parallel lines, and the bases of \Go{en-eq-2320-I}{(I)} and \Go{en-eq-2320-II}{(II)} can therefore only be \Sp{two straight lines}. Thus all \(n\) binary bases of the figure are straight lines, each making an angle \(=180^{\circ}:n\) with its neighbor.

If, on the other hand, \(n\) is even and the two \(n\)-gons are \Sp{nonplanar}, then all \(2n\) points are equally distant from the common midplane \(\mu\) of the two \(n\)-gons. To fix ideas, take \(\mu\) to be horizontal and \(A\) and \(A'\) to lie above \(\mu\). Then \(AA'\), \(BB'\), \(CC'\), \(\ldots\) are parallel to one another and to \(\mu\) and lie alternately above and below \(\mu\). The basis of \Go{en-eq-2320-I}{(I)} is then a \Sp{vertical plane}, and that of \Go{en-eq-2320-II}{(II)} a \Sp{horizontal straight line}. (The relation would be reversed if we had taken \(A\) and \(A'\) on opposite sides of \(\mu\).) Likewise all the remaining bases are alternately planes and straight lines.

In general, that is, when we construct the nonplanar \(n\)-gons as polygons of the \Sp{first kind}, the angle between any two consecutive bases \(=180^{\circ}:n\), as before. The \(\frac{1}{2}n\) planes and the \(\frac{1}{2}n\) straight lines serving as bases alternate, so that the latter and the intersections of the former with \(\mu\) form a system of \(n\) straight lines lying in \(\mu\) and intersecting at equal angles.

If, however, \(n=4i+2\) and the two nonplanar polygons are of the \Sp{second kind}, then that angle \(=360^{\circ}:n\). As a result, the \(\frac{1}{2}n\) straight lines serving as bases are the intersections of the \(\frac{1}{2}n\) planes serving as bases with the midplane.

\SecKey{NII-s56}§ 56. To determine more precisely the nature and relative positions of these polygons, when the bases of equations \Go{en-eq-2320-I}{(I)} and \Go{en-eq-2320-II}{(II)} are \Sp{two planes}, add to the equations two points \(N\) and \(N'\) lying on the intersection of the planes.

Since each point of a basis corresponds to itself, we have in this case
\[\EqKey{en-eq-2330-I}\begin{aligned} & NN'AA'BB'\ldots \\ ={} & NN'A'AB'B\ldots \end{aligned} \tag{I}\]
and
\[\EqKey{en-eq-2330-II}\begin{aligned} & NN'A'BB'C\ldots \\ ={} & NN'BA'CB'\ldots, \end{aligned} \tag{II}\]
from which it follows that
\[\EqKey{en-eq-2330-III}\begin{aligned} & NN'AB\ldots C'B' \\ ={} & NN'BC\ldots B'A' \end{aligned} \tag{III}\]
Thus \(NN'\) is the common axis of the two \(n\)-gons, and since by \Go{en-eq-2330-III}{(III)} \NFolio{MB2}{630}we have
\[NA=NB=NC=\ldots\]
as well as
\[N'A'=N'B'=N'C'=\ldots\]
each of them is plane.

Suppose then, further, that \(N\) is the center of the \(n\)-gon \(ABC\ldots\) and that the angle consequently satisfies \(N'NA=90^{\circ}\). Then by \Go{en-eq-2330-I}{(I)} we also have \(N'NA'=N'NA\), so \(N\) is also the center of the \(n\)-gon \(A'B'C'\ldots\). And since by \Go{en-eq-2330-I}{(I)} we have \(NA=NA'\), the two \(n\)-gons are equal.

\emph{On the assumption, then, that the bases of} \Go{en-eq-2330-I}{(I)} \emph{and} \Go{en-eq-2330-II}{(II)} \emph{are planes, we will get a figure corresponding to these equations by constructing two concentric equal regular \(n\)-gons \(ABC\ldots\) and \(\ldots C'B'A'\) in a plane, with the same sense and central angle. That is, starting from two arbitrary points \(A\) and \(A'\) of a circle, divide it into \(n\) equal parts, once by \(A\), \(B\), \(C\), \(\ldots\) and again in the opposite sense by \(A'\), \(B'\), \(C'\) \(\ldots\). The two planes serving as bases then intersect in the common axis of the \(n\)-gons, that is, the axis of the circle, in such a way that one basis bisects the arc \(AA'\) and the other the arc \(A'B\).}

If this occurs at the points \(P\) and \(Q\), we have
\[AP=PA',\quad A'Q=QB\]
hence
\[PA'+A'Q=AP+QB\]
that is,
\[PQ=AP+QB\]
and, adding \(PQ\) to both sides,
\[2PQ=AP+PQ+QB=AB=360^{\circ}:n\]
from which \(PQ\), or the angle of the two planes serving as bases, \(=180^{\circ}:n\).

Now divide the circle into \(2n\) equal parts starting from \(P\) in the direction of \(Q\). The next point of division will be \(Q\). Call the subsequent ones \(R\), \(S\), \(\ldots\), \(P'\), \(Q'\), \(R'\), \(S'\), \(\ldots\), so that \(PP'\), \(QQ'\), \(RR'\), \(\ldots\) are \(n\) diameters of the circle making equal angles with one another, and call them \(p\), \(q\), \(r\), \(s\), \(\ldots\). Let the planes through the axis \(NN'\) and each of the \(n\) diameters be denoted in order by \(\overline{p}\), \(\overline{q}\), \(\overline{r}\), \(\overline{s}\), \(\ldots\). Of any three consecutive such planes, the middle plane, taken as a basis, generates either of the two outer ones from the other. And since the first two \(\overline{p}\) and \(\overline{q}\) are bases, the remaining \(n-2\) are too (\Go{en-NII-s39}{§ 39}). They form \(2n\) angles around \(NN'\), each \NFolio{MB2}{631}\(=180^{\circ}:n\), and one of the \(2n\) points of the figure falls in each angle. Nor can there be any more planes through \(NN'\) serving as bases, since any new plane would generate a new point from each of the \(2n\) points.

\SecKey{NII-s57}§ 57. We can also take \Sp{two straight lines} as bases of \Go{en-eq-2320-I}{(I)} and \Go{en-eq-2320-II}{(II)}. Call them \(p\) and \(q\) and add a straight line through their intersection \(O\) and normal to the plane \(pq\). Let \(N\) and \(N'\) be two points on this line at equal distances from \(O\) on opposite sides. Then with respect to both \(p\) and \(q\), each of the two points \(N\) and \(N'\) corresponds to the other. Adding these points to equations \Go{en-eq-2320-I}{(I)} and \Go{en-eq-2320-II}{(II)} gives
\[\EqKey{en-eq-2335-I}\begin{aligned} & NN'AA'BB'\ldots \\ ={} & N'NA'AB'B\ldots, \end{aligned} \tag{I}\]
\[\EqKey{en-eq-2335-II}\begin{aligned} & NN'A'BB'C\ldots \\ ={} & N'NBA'CB'\ldots; \end{aligned} \tag{II}\]
but the third equation derived from them is, as before,
\[\begin{aligned} & NN'AB\ldots C'B' \\ ={} & NN'BC\ldots B'A'. \end{aligned} \tag{III}\]

Thus \(ABC\ldots\) and \(\ldots C'B'A'\) are again two regular plane \(n\)-gons of the same axis (\(NN'\)), sense, and central angle, and their planes are parallel to the plane \(pq\), since \(NN'\) is normal to it. Further, since \(O\) always corresponds to itself, by \Go{en-eq-2335-I}{(I)} we have \(ONA=ON'A'\). If \(N\) is therefore chosen so that \(ONA=90^{\circ}\), and hence \(N\) is the center of the \(n\)-gon \(ABC\ldots\), then we also have \(ON'A'=90^{\circ}\) and \(N'\) is the center of the \(n\)-gon \(\ldots C'B'A'\). And since then \(NA=N'A'\) and \(ON=ON'\), both \(n\)-gons are equal and their planes lie at equal distances from the plane \(pq\).

To determine the angle \(p^{\wedge}q\), let \(A\) lie on \(p\) itself so that \(OA\) is identical with \(p\). By \Go{en-eq-2335-I}{(I)}, \(A'\) then coincides with \(A\), and thus \(OA'\) with \(p\), and the two \(n\)-gons \(ABC\ldots\) and \(\ldots C'B'A'\) coincide in the plane \(pq\). But in this plane, by \Go{en-eq-2335-II}{(II)}, \(A'\), now \(A\), corresponds with respect to \(q\) to the point \(B\), and so \(OA^{\wedge}q=OB^{\wedge}q\), hence
\[p^{\wedge}q=OA^{\wedge}q=\frac{1}{2}OA^{\wedge}OB=\frac{m}{n}180^{\circ}\]
where \(m\) is relatively prime to \(n\).

It follows as well, as before, that besides \(p\) and \(q\) the figure has \(n-2\) other \NFolio{MB2}{632}binary axes in the same plane as \(p\) and \(q\), and that all \(n\) axes make equal angles with one another.

\emph{If, then, we are given the two straight lines \(p\) and \(q\) serving as bases, making an angle \(=m\cdot 180^{\circ}:n\) with one another, and the point \(A\), we find the remaining \(2n-1\) points of equations} \Go{en-eq-2335-I}{(I)} \emph{and} \Go{en-eq-2335-II}{(II)} \emph{by first determining the point \(A'\) symmetric to \(A\) with respect to \(p\), then drawing two regular plane \(n\)-gons \(ABC\ldots\) and \(A'B'C'\ldots\) in opposite senses with a central angle \(=2\cdot p^{\wedge}q\) and with the line normal to the plane \(pq\) at the intersection of \(q\) and \(p\) as their common axis.}

\SecKey{NII-s58}§ 58. Finally, the binary bases of \Go{en-eq-2320-I}{(I)} and \Go{en-eq-2320-II}{(II)} can be \Sp{a plane} \(\overline{p}\) \Sp{and a straight line} \(q\). Let us imagine the plane vertical and the straight line, as we can always do in that case, horizontal. Draw a vertical line through the intersection \(O\) of \(\overline{p}\) and \(q\). It therefore lies in \(\overline{p}\) itself and is normal to \(q\). Let \(N\) and \(N'\) be two points on it equally distant from \(O\). With respect to \(\overline{p}\) they each correspond to themselves, but with respect to \(q\) each corresponds to the other. Adding these points, equations \Go{en-eq-2320-I}{(I)} and \Go{en-eq-2320-II}{(II)} therefore become
\[\EqKey{en-eq-2340-I}\begin{aligned} & NN'AA'BB'\ldots \\ ={} & NN'A'AB'B\ldots, \end{aligned} \tag{I}\]
\[\EqKey{en-eq-2340-II}\begin{aligned} & NN'A'BB'C\ldots \\ ={} & N'NBA'CB'\ldots, \end{aligned} \tag{II}\]
from which it follows that
\[\EqKey{en-eq-2340-III}\begin{aligned} & NN'AB\ldots C'B' \\ ={} & N'NBC\ldots B'A' \end{aligned} \tag{III}\]
But the two regular \(n\)-gons \(ABC\ldots\) and \(\ldots C'B'A'\), with the same axis (\(NN'\)), sense, and central angle, are no longer plane, since by \Go{en-eq-2340-III}{(III)}
\[NA=N'B=NC=\ldots\]
and
\[N'A'=NB'=N'C'=\ldots.\]
By \Go{en-NII-s22}{§ 22} they have \(O\) as their common center, and each consists of two plane \(\frac{1}{2}n\)-gons lying in two planes at equal distances from \(O\) and normal to \(NN'\). For this construction to be possible, \(n\) must therefore be even, \(=2i\). And if we assume that of the two plane \(i\)-gons \(ACE\ldots\) and \(BDF\ldots\) \NFolio{MB2}{633}making up the \(2i\)-gon, or \(n\)-gon, \(ABC\ldots\), the point \(N\) is the center of the first, then \(N'\) is the center of the second. Likewise, of the two plane \(i\)-gons that make up the \(2i\)-gon \(A'B'C'\ldots\), one, \(A'C'E'\ldots\), has \(N\) as center, and the other, \(B'D'F'\ldots\), has \(N'\) as center, since by \Go{en-eq-2340-I}{(I)} \(A\) and \(A'\) lie symmetrically with respect to the vertical plane \(\overline{p}\) and hence in the same horizontal plane. Also, by \(NA=NA'\), these last two \(i\)-gons are equal to the first two.

\SecKey{NII-s59}§ 59. To grasp the figure more easily, let us project all its \(2n=4i\) points \(A\), \(B\), \(C\), \(\ldots\), \(A'\), \(B'\), \(C'\), \(\ldots\) vertically onto the horizontal midplane through \(O\) and call the projections \(a\), \(b\), \(c\), \(\ldots\), \(a'\), \(b'\), \(c'\), \(\ldots\). If the two \Sp{nonplanar \(2i\)-gons above are of the first kind}, the projections in this plane form two regular \(2i\)-gons \(abc\ldots\) and \(\ldots c'b'a'\) with the same sense, center \(O\), and central angle \(=\frac{m}{2i}360^{\circ}\), where \(m\) denotes an odd integer relatively prime to \(i\). If \(A\) had been taken at \(a\) to begin with, the other points \(A'\), \(B\), \(\ldots\) would likewise coincide with \(a'\), \(b\), \(\ldots\), respectively. So the projected figure has the same two bases \(\overline{p}\) and \(q\) as the original. But if \(p\) denotes the intersection of the vertical plane \(\overline{p}\) with the horizontal midplane, we can also regard the projection as generated by the straight lines \(p\) and \(q\) serving as bases. By \Go{en-NII-s44}{§ 44} the angle \(p^{\wedge}q\), and hence also \(\overline{p}^{\wedge}q\), is equal to half the central angle of either \(2i\)-gon
\[=\frac{m}{4i}360^{\circ}=\frac{m}{n}180^{\circ}=\frac{m}{i}90^{\circ}.\]
And just as in the place cited a system of \(n\) straight lines serving as bases arose from \(p\) and \(q\), we now get from and by \(\overline{p}\) and \(q\) a system of \(n=2i\) bases \(\overline{p}\), \(q\), \(\overline{r}\), \(s\), \(\ldots\), which are alternately planes and straight lines.

The \(4i\) points \(a\), \(a'\), \(b\), \(\ldots\) lie on a circle in the horizontal plane with center \(O\), one point in each of the \(4i\) equal angles formed by the \(2i\) bases \(\overline{p}\), \(q\), \(\overline{r}\), \(\ldots\). Label the \(4i\) points consecutively around the circle by 1, 2, 3, 4, \(\ldots\). If 1 is \(a\), then \(1\,3\,5\ldots(4i-1)\) is one and \(2\,4\,6\ldots 4i\) the other of the two \(2i\)-gons \(abc\ldots\) and \(\ldots c'b'a'\). The \(4i\) points \(A\), \(A'\), \(B\), \(\ldots\) corresponding to \(a\), \(a'\), \(b\), \(\ldots\) will \NFolio{MB2}{634}be denoted by the same numbers, only with dots above or below them according as the corresponding points \(A\), \(A'\), \(B\), \(\ldots\) lie above or below the circle in the midplane. If we further assume that the point corresponding to 1 lies above that circle and that the basis between 1 and 2 is a plane rather than a straight line, then \(\dot{1}\,\underset{.}{3}\,\dot{5}\ldots\underset{.}{(4i-1)}\) is one and \(\dot{2}\,\underset{.}{4}\,\dot{6}\ldots\underset{.}{4i}\) is the other of the two \(2i\)-gons \(ABC\ldots\) and \(\ldots C'B'A'\), and the order in which the points are passed by a vertical plane turning about \(NN'\) as axis is
\[\dot{1}\,\dot{2}\,\underset{.}{3}\,\underset{.}{4}\,\dot{5}\,\dot{6}\,\underset{.}{7}\,\underset{.}{8}\ldots\overset{.}{(4i-2)}\,\underset{.}{(4i-1)}\,\underset{.}{4i}\]
with the further observation that all these points are equally distant from the midplane, and also equally distant from the center \(O\). Between \(\dot{1}\) and \(\dot{2}\) there is a plane serving as a basis, between \(\dot{2}\) and \(\underset{.}{3}\) a straight line serving as a basis, between \(\underset{.}{3}\) and \(\underset{.}{4}\) a plane serving as a basis, and so on in alternation. Hence the distances between consecutive points of this sequence, just as in the preceding sequence \(1\,2\,3\ldots 4i\), are alternately equal to one another.

If \(i\) is an odd number, \(=2k+1\), we can also construct \(ABC\ldots\) and \(\ldots C'B'A'\) as two \Sp{nonplanar \(2i\)-gons of the second kind}. Each of these \(2i\)-gons likewise consists of two \(i\)-gons in the horizontal planes drawn through \(N\) and \(N'\), except that the vertices of one lie above those of the other. Their projections onto the midplane thus form just one \(i\)-gon in it instead of a \(2i\)-gon, and the projections of both \(2i\)-gons therefore form two \(i\)-gons in the midplane. If we again label the projected vertices consecutively around the circle by 1, 2, 3, \(\ldots\), \(2i\), so that \(1\,3\,5\ldots(2i-1)\) is one and \(2\,4\,6\ldots 2i\) the other \(i\)-gon, then in the preceding notation one nonplanar \(2i\)-gon consists of the points \(\dot{1}\), \(\underset{.}{1}\), \(\dot{3}\), \(\underset{.}{3}\), \(\ldots\), and the other of \(\dot{2}\), \(\underset{.}{2}\), \(\dot{4}\), \(\underset{.}{4}\), \(\ldots\). The two together thus form the system of \(4i\) points
\[\begin{aligned} & \dot{1}\,\dot{2}\,\dot{3}\,\dot{4}\,\dot{5}\ldots\overset{.}{(2i-1)}\,\overset{.}{2i} \\ & \underset{.}{1}\,\underset{.}{2}\,\underset{.}{3}\,\underset{.}{4}\,\underset{.}{5}\ldots\underset{.}{(2i-1)}\,\underset{.}{2i}. \end{aligned}\]
The common central angle of the two plane \(i\)-gons, and likewise of the two nonplanar \(2i\)-gons, is \(\frac{m}{i}360^{\circ}\), so
\[p^{\wedge}q=\frac{m}{i}180^{\circ}.\]
\NFolio{MB2}{635}The number of straight lines \(p\), \(q\), \(r\), \(\ldots\) is therefore \(i\). Since we must alternately retain them as straight lines serving as bases and turn them into planes serving as bases, now that their number \(i\) is odd, we get a system of \(i\) vertical planes \(\overline{p}\), \(\overline{q}\), \(\overline{r}\), \(\ldots\) and \(i\) horizontal straight lines \(p\), \(q\), \(r\), \(\ldots\), the latter being the intersections of the former with the midplane.

If we set \(m=1\) and \(p\) lies symmetrically between 1 and 2, then \(q\) lies symmetrically between 2 and 3, \(r\) between 3 and 4, and so on. Thus also \(p\) lies between \(\dot{1}\) and \(\underset{.}{2}\) and between \(\underset{.}{1}\) and \(\dot{2}\), \(\overline{p}\) lies between \(\dot{1}\) and \(\dot{2}\) and between \(\underset{.}{1}\) and \(\underset{.}{2}\), \(q\) lies between \(\dot{2}\) and \(\underset{.}{3}\) and between \(\underset{.}{2}\) and \(\dot{3}\), and so on. If we further suppose that \(\dot{1}\) lies very close to \(p\), then \(\underset{.}{1}\), \(\dot{2}\), \(\underset{.}{2}\) lie just as close to \(p\), the points \(\dot{3}\), \(\underset{.}{3}\), \(\dot{4}\), \(\underset{.}{4}\) just as close to \(r\), the points \(\dot{5}\), \(\underset{.}{5}\), \(\dot{6}\), \(\underset{.}{6}\) just as close to \(t\), and so on. The number of such groups of four points is \(i\), hence odd.

A figure for which the number of such groups of four points was even, so that the total number of its points was divisible by 8, would likewise be symmetric. But two equations like \Go{en-eq-2340-I}{(I)} and \Go{en-eq-2340-II}{(II)} would no longer suffice to represent this symmetry. We would have to add a third equation expressing that the points of the figure lie symmetrically in pairs with respect to the midplane.

The results can also be expressed as follows:

\emph{For the system of points generated from an arbitrary point by a plane and a binary axis together, satisfying equations} \Go{en-eq-2320-I}{(I)} \emph{and} \Go{en-eq-2320-II}{(II)} \emph{of} \Go{en-NII-s55}{§ 55}, \emph{to be finite, the angle of the axis with the plane must be \(m\cdot 180^{\circ}:n\). If \(n\) is even (odd), the resulting figure consists of two equal nonplanar regular \(n\)-gons of the first kind (\(2n\)-gons of the second kind), with common axis and center. The center is the intersection of the plane with the straight line, and the axis is the line of intersection of the plane with a second plane that passes through the center and is normal to the straight line.}

\NFolio{MB2}{636}\Head{\HeadMark{NII-h2348}{X. On Symmetric Figures in Space That Have Only One Basis of the nth Order (n>2) and Are Generated by It and a Basis of the Second Order}X. On Symmetric Figures in Space That Have Only One Basis of the \(n\)th Order (\(n>2\)) and Are Generated by It and a Basis of the Second Order}
\SecKey{NII-s60}§ 60. We now go on to symmetric figures in space for which only one of the two bases that determine them is of the second order, while the other is of a higher order. Thus the former is a point, a line of the second order, or a plane, and the latter is a line of order higher than the second.

\emph{We have already met figures of this kind.} For from the two equations \Go{en-eq-2320-I}{(I)} and \Go{en-eq-2320-II}{(II)} of \Go{en-NII-s55}{§ 55}, each of which contained \(n\) cycles of length two, we derived a third equation \Go{en-eq-2321-III}{(III)} with two cycles of length \(n\). Conversely, from the third equation and either of the first two we can infer the other. To show this just for \(n=4\), take the equations
\[\EqKey{en-eq-2350-I}\EqKey{en-eq-2350-III}\text{(I)}\quad \begin{aligned} & AA'BB'CC'DD' \\ ={} & A'AB'BC'CD'D \end{aligned} \text{ and } \text{(III)}\quad \begin{aligned} & ABCDD'C'B'A' \\ ={} & BCDAC'B'A'D' \end{aligned}.\]
Equation \Go{en-eq-2350-I}{(I)} is identical with
\[\begin{aligned} & A'BB'CC'DD'A \\ ={} & AB'BC'CD'DA', \end{aligned}\]
and \Go{en-eq-2350-III}{(III)} is identical with
\[\begin{aligned} & AB'BC'CD'DA' \\ ={} & BA'CB'DC'AD'. \end{aligned}\]
From the latter two equations, however, follows
\[\begin{aligned} & A'BB'CC'DD'A \\ ={} & BA'CB'DC'AD', \end{aligned}\]
which is equation \Go{en-eq-2320-II}{(II)}. In the same way, one could derive \Go{en-eq-2350-I}{(I)} from \Go{en-eq-2350-III}{(III)} and \Go{en-eq-2320-II}{(II)}.

The figure determined by \Go{en-eq-2350-III}{(III)} and \Go{en-eq-2350-I}{(I)} or by \Go{en-eq-2350-III}{(III)} and \Go{en-eq-2320-II}{(II)} is therefore the same as the one defined by \Go{en-eq-2350-I}{(I)} and \Go{en-eq-2320-II}{(II)}.

Suppose, then, that equations \Go{en-eq-2350-I}{(I)} and \Go{en-eq-2350-III}{(III)} are given and that we have taken, as the nature of the problem requires, a line \(g_n\) of the \(n\)th order as the basis for \Go{en-eq-2350-III}{(III)}. Let us picture it as vertical. As the basis for \Go{en-eq-2350-I}{(I)} we must take either a plane \(e\) that contains the axis \(g_n\) and is therefore also \NFolio{MB2}{637}vertical, or a line of the second order, \(g_2\), that crosses \(g_n\) at right angles and is therefore horizontal.

Now \(g_n\) generates from \(A\) a regular \(n\)-gon \(ABC\ldots\) with axis \(g_n\). It is planar in general, but when \(n\) is even it may also be a nonplanar \(n\)-gon of the first kind, and when \(n\) is twice an odd number it may be a nonplanar \(n\)-gon of the second kind. From this \(n\)-gon the other basis, \(e\) or \(g_2\), then generates an equal \(n\)-gon \(A'B'C'\ldots\) of opposite sense, lying symmetrically about the same axis \(g_n\). It is easy to see how these two \(n\)-gons always form one of the figures described in \Go{en-NII-s47}{§§ 47}--\Go{en-NII-s59}{59}.

\SecKey{NII-s61}§ 61. \emph{Of the remaining figures in space generated by two bases, one of the second order and the other of a higher order and thus a line \(g_n\), the simplest is the one whose basis of the second order is just a point, namely \(O\), which must lie on \(g_n\) itself.} To find the figure arising from the arbitrary point \(A\), let us imagine, as before, a sphere of radius \(OA\) drawn about \(O\). Let the axis \(g_n\) meet this sphere at \(N\) and \(N'\), let \(h\) be the great circle with these points as poles, and let \(a\) be the foot of the spherical perpendicular from \(A\) to \(h\).

Suppose we first take \(a\) itself as the starting point. Then \(g_n\) generates from \(a\) a regular \(n\)-gon \(abc\ldots\) whose vertices lie in \(h\). It is also symmetric with respect to the basis \(O\) if \(n\) is even, since its vertices then lie opposite one another in pairs. But if \(n\) is \Sp{odd}, \(O\) generates \(n\) new points from \(a\), \(b\), \(c\), \(\ldots\). Let us call them \(a'\), \(b'\), \(c'\), \(\ldots\). Lying opposite \(a\), \(b\), \(c\), \(\ldots\) on the circle, these are the vertices of a second regular \(n\)-gon of the same sense as \(abc\ldots\). They are thus also arranged symmetrically with respect to \(g_n\), so that together with \(a\), \(b\), \(c\), \(\ldots\) they form a figure symmetric with respect to both bases at once.

If we take \(n=3\) by way of example and add the points \(N\) and \(N'\), the two equations expressing this symmetry with respect to \(O\) and \(g_n\) are
\[\EqKey{en-eq-2356-I}\EqKey{en-eq-2356-II}\text{(I)}\quad \begin{aligned} & NN'aa'bb'cc' \\ ={} & N'Na'ab'bc'c, \end{aligned} \qquad \text{(II)}\quad \begin{aligned} & NN'abca'b'c' \\ ={} & NN'bcab'c'a'. \end{aligned}\]
This also gives us the points generated from \(A\) by \(O\) and \(g_n\). For if we express \(A\), which lies in the quadrant \(Na\), \NFolio{MB2}{638}by \(Na\), then \Go{en-eq-2356-I}{(I)} generates from it the point \(N'a'\), that is, a point occupying the same position in the quadrant \(N'a'\) (cf. \Go{en-fig-MB2_638.21}{Fig. 21}). By \Go{en-eq-2356-II}{(II)}, \(Na\) gives rise to the points \(Nb\) and \(Nc\), and \(N'a'\) to the points \(N'b'\) and \(N'c'\). Since applying \Go{en-eq-2356-I}{(I)} to these four new points gives no further new points, the figure is closed. If we call the five points \(Nb\), \(Nc\), \(N'a'\), \(N'b'\), \(N'c'\) generated from \(A\) or \(Na\) by the names \(B\), \(C\), \(A'\), \(B'\), \(C'\), respectively, the equations that hold among them with respect to \(O\) and \(g_n\) are the same as those that held above between \(a\) and \(b\), \(c\), \(a'\), \(b'\), \(c'\), namely
\[\EqKey{en-eq-2356-IS}\EqKey{en-eq-2356-IIS}\text{(I*)}\quad \begin{aligned} & AA'BB'CC' \\ ={} & A'AB'BC'C, \end{aligned} \qquad \text{(II*)}\quad \begin{aligned} & ABCA'B'C' \\ ={} & BCAB'C'A'. \end{aligned}\]
\emph{Yet this has brought us to no new figure.} For from \Go{en-eq-2356-IS}{(I*)} and the equation
\[\begin{aligned} & A'AB'BC'C \\ ={} & B'BC'CA'A, \end{aligned}\]
which is identical with \Go{en-eq-2356-IIS}{(II*)}, follows
\[\begin{aligned} & AA'BB'CC' \\ ={} & B'BC'CA'A, \end{aligned}\]
or, in cyclic order,
\[\EqKey{en-eq-2356-IIIS}\begin{aligned} & AB'CA'BC' \\ ={} & B'CA'BC'A, \end{aligned} \tag{III*}\]
which is the equation of a regular hexagon. Conversely, \Go{en-eq-2356-IS}{(I*)} and \Go{en-eq-2356-IIS}{(II*)} can be derived from \Go{en-eq-2356-IIIS}{(III*)}. For if we set the upper row of \Go{en-eq-2356-IIIS}{(III*)} \(=\alpha\) and the lower \(=\beta\), and further set
\[CA'BC'AB'=\gamma,\quad A'BC'AB'C=\delta,\quad BC'AB'CA'=\varepsilon\]
then \(\beta=\gamma\), \(\gamma=\delta\), \(\delta=\varepsilon\) are identical with \Go{en-eq-2356-IIIS}{(III*)} or \(\alpha=\beta\). Hence we also have \(\alpha=\delta\) and \(\alpha=\varepsilon\), two equations identical with \Go{en-eq-2356-IS}{(I*)} and \Go{en-eq-2356-IIS}{(II*)}, respectively.

\Figs{\OneFig{MB2_638.21}{21}}
\emph{The regular hexagon \(AB'CA'BC'\) therefore always satisfies equations} \Go{en-eq-2356-IS}{(I*)} \emph{and} \Go{en-eq-2356-IIS}{(II*)}, \emph{and it alone satisfies them}. In general, then, we can construct them in three ways, since the hexagon can be planar, nonplanar of the first kind, or nonplanar of the second kind. But since the basis of \Go{en-eq-2356-IS}{(I*)} is to be a point, we can use only the first two constructions \NFolio{MB2}{639}here. In the third, the basis of \Go{en-eq-2356-IS}{(I*)} is a plane, the midplane of the hexagon.

\emph{In the same way, for \(n=5\) we would get a regular decagon that could be either planar or nonplanar of the first kind, and so on.}

\SecKey{NII-s62}§ 62. When \(n\) is \Sp{even}, say \(n=4\), and the starting point \(a\) lies in the great circle \(h\) itself (cf. \Go{en-fig-MB2_639.22}{Fig. 22}), the figure, as we saw in \Go{en-NII-s61}{§ 61}, is a regular quadrilateral inscribed in \(h\). With the poles of \(h\) added, the equations with respect to \(O\) and \(g_4\) are
\[\EqKey{en-eq-2360-I}\EqKey{en-eq-2360-II}\text{(I)}\quad \begin{aligned} & NN'acbd \\ ={} & N'Ncadb, \end{aligned} \qquad \text{(II)}\quad \begin{aligned} & NN'abcd \\ ={} & NN'bcda. \end{aligned}\]
Accordingly, from a point lying anywhere in the quadrant \(Na\) and expressed by \(Na\), \(g_4\) generates the points \(Nb\), \(Nc\), \(Nd\). From these four points \(O\) generates in turn the points \(N'c\), \(N'd\), \(N'a\), \(N'b\), and from these last neither \Go{en-eq-2360-I}{(I)} nor \Go{en-eq-2360-II}{(II)} generates any new points. The figure therefore consists of the eight points \(Na\), \(Nb\), \(Nc\), \(Nd\), \(N'a\), \(N'b\), \(N'c\), \(N'd\). The first four (the last four) lie on the sphere at equal distances from \(N\) (\(N'\)) in the directions \(Na\), \(Nb\), \(\ldots\) (\(N'a\), \(N'b\), \(\ldots\)), and form a planar regular quadrilateral, with the vertices \(Na\), \(Nb\), \(\ldots\) of the first lying opposite the vertices \(N'c\), \(N'd\), \(\ldots\) of the second.

\Figs{\OneFig{MB2_639.22}{22}}
If we call these eight points, in the order just given, \(A\), \(B\), \(C\), \(D\) and \(A'\), \(B'\), \(C'\), \(D'\), it follows from \Go{en-eq-2360-I}{(I)} and \Go{en-eq-2360-II}{(II)} that the equations that hold among them with respect to \(O\) and \(g_4\) are
\[\text{(I*)}\quad \begin{aligned} & AA'BB'CC'DD' \\ ={} & A'AB'BC'CD'D, \end{aligned} \qquad \text{(II*)}\quad \begin{aligned} & ABCDA'B'C'D' \\ ={} & BCDAB'C'D'A'. \end{aligned}\]

Similarly, when the bases are a senary axis \(g_6\) and a point \(O\), they generate from \(A\) two equal planar regular hexagons \(AB\ldots F\) and \(A'B'\ldots F'\), with a common axis \(g_6\). They also lie so that a vertex \(A\) of one and a vertex \(A'\) of the other, and with them the remaining vertices of the two hexagons, are symmetric in pairs with respect to the point \(O\) on this axis. Now the two equations among the twelve points are \NFolio{MB2}{640}\[\EqKey{en-eq-2363-IS}\begin{aligned} & AA'BB'CC'DD'EE'FF' \\ ={} & A'AB'BC'CD'DE'EF'F, \end{aligned} \tag{I*}\]
\[\EqKey{en-eq-2363-IIS}\begin{aligned} & ABCDEFA'B'C'D'E'F' \\ ={} & BCDEFAB'C'D'E'F'A'; \end{aligned} \tag{II*}\]
and the same holds for still larger even values of \(n\).

Notice only that equations \Go{en-eq-2363-IS}{(I*)} and \Go{en-eq-2363-IIS}{(II*)} among \(A\), \(B\), \(\ldots\), \(A'\), \(B'\), \(\ldots\) found in the last few sections differ from the earlier equations \Go{en-eq-2296-IS}{(I*)} and \Go{en-eq-2296-IIIS}{(III*)} among the same points in \Go{en-NII-s47}{§§ 47}--\Go{en-NII-s59}{59} in that the two regular polygons \(ABC\ldots\) and \(A'B'C'\ldots\) now have \Sp{the same sense}, whereas before they had \Sp{opposite senses}.

\ShortRule
\SecKey{NII-s63}§ 63. Let us now work in the other direction. Suppose equations \Go{en-eq-2363-IS}{(I*)} and \Go{en-eq-2363-IIS}{(II*)} found from \Go{en-NII-s61}{§ 61} on are given, and let us try to determine their bases, or rather just the basis of \Go{en-eq-2363-IS}{(I*)}, since the basis of \Go{en-eq-2363-IIS}{(II*)} is always an axis of the \(n\)th order.

When \(n\) is \Sp{odd}, a single equation \Go{en-eq-2356-IIIS}{(III*)} with only one cycle can take the place of \Go{en-eq-2363-IS}{(I*)} and \Go{en-eq-2363-IIS}{(II*)} (\Go{en-NII-s61}{§ 61}). In this case, then, the figure is a regular and, in general, nonplanar \(2n\)-gon, which can be of either the first or the second kind because \(n\) is odd. If we make it of the first kind, the basis of \Go{en-eq-2363-IS}{(I*)} is a point, namely the center of the \(2n\)-gon. If instead we choose a \(2n\)-gon of the second kind, the basis of \Go{en-eq-2363-IS}{(I*)} is the midplane of the polygon, that is, a plane normal to the axis of \Go{en-eq-2363-IIS}{(II*)}.

To discuss the second case, where \(n\) is \Sp{even}, let us also consider the midpoints of \(AA'\), \(BB'\), \(CC'\), \(\ldots\), which we call \(P\), \(Q\), \(R\), \(\ldots\). Since in \Go{en-eq-2363-IIS}{(II*)} \(BB'\) corresponds to \(AA'\), \(CC'\) to \(BB'\), and so on, here \(Q\) corresponds to \(P\), \(R\) to \(Q\), and so on. Thus \Go{en-eq-2363-IIS}{(II*)} becomes
\[\begin{aligned} & PQ\ldots AB\ldots A'B'\ldots \\ ={} & QR\ldots BC\ldots B'C'\ldots. \end{aligned}\]
So \(P\), \(Q\), \(R\), \(\ldots\) likewise form a regular \(n\)-gon with the same axis \(l\) as the \(n\)-gons \(ABC\ldots\) and \(A'B'C'\ldots\). Its center is the center of gravity \(O\) of the \(n\) points \(P\), \(Q\), \(R\), \(\ldots\), that is, of the \(2n\) points \(A\), \(B\), \(\ldots\), \(A'\), \(B'\), \(\ldots\), and lies on \(l\). In the special case where \(P\) lies on the axis \(l\), \(Q\), \(R\), \(\ldots\) lie on it too. Then \(O\) is the common midpoint of \(PQ\), \(QR\), \(RS\), \(\ldots\), and hence \(P\), \(R\), \(\ldots\) coincide on one side of \(O\), \NFolio{MB2}{641}while the points \(Q\), \(S\), \(\ldots\) coincide on the other side, just as far from \(O\). Finally, in the still more special case where \(P\) falls at \(O\) itself, \(Q\), \(R\), \(S\), \(\ldots\) also coincide with \(O\).

Furthermore, the points \(P\), \(Q\), \(\ldots\), being the midpoints of \(AA'\), \(BB'\), \(\ldots\), always lie in the basis of \Go{en-eq-2363-IS}{(I*)}, and by \Go{en-NII-s40}{§ 40} this basis is a point, a line, or a plane. Together with what precedes, this shows that if the basis of \Go{en-eq-2363-IS}{(I*)} is a point or a line, it is the point \(O\) or the axis \(l\), respectively. In the latter case \(AA'\), \(BB'\), \(CC'\), \(\ldots\) are bisected at right angles by \(l\), alternately at \(P\) and \(Q\). Finally, if \(P\), \(Q\), \(R\), \(\ldots\) form a regular \(n\)-gon, this polygon must lie in a plane, the plane serving as the basis of \Go{en-eq-2363-IS}{(I*)}, and have as its center \(O\), the center of gravity of \(P\), \(Q\), \(\ldots\). Conversely, then, if the basis of \Go{en-eq-2363-IS}{(I*)} is a plane, it meets \(l\), the axis of that \(n\)-gon, normally at \(O\). This plane, which we will call \(\varepsilon\), bisects \(AA'\), \(BB'\), \(CC'\), \(\ldots\) at right angles.

The basis of \Go{en-eq-2363-IS}{(I*)} is therefore \(O\), \(l\), or \(\varepsilon\). Call the points of the figure that lie symmetrically to the point \(A\) with respect to these three elements \(F\), \(G\), and \(H\), respectively. With \(A\) they form a rectangle \(AGFH\) (cf. \Go{en-fig-MB2_641.23}{Fig. 23}) whose center is \(O\). One pair of its opposite sides, \(AG\) and \(HF\), is cut at right angles by \(l\), and the other pair, \(AH\) and \(GF\), by \(\varepsilon\).

Since \(n\) is to be even, the vertices of the \(n\)-gon \(ABC\ldots\) lie opposite one another in pairs. They are opposite with respect to \(l\) when the \(n\)-gon is planar or when, provided \(n=4i\), it is nonplanar. They are opposite with respect to \(O\) or \(\varepsilon\) when \(n=4i+2\), according as the \(n\)-gon is nonplanar of the first or second kind. Let \(M\), \(N\), \(\ldots\) be the vertices opposite \(A\), \(B\), \(\ldots\), and likewise let \(M'\), \(N'\), \(\ldots\) be the vertices opposite \(A'\), \(B'\), \(\ldots\).

\Figs{\OneFig{MB2_641.23}{23}}
First construct \(ABC\ldots\) as a planar \(n\)-gon or, provided \(n=4i\), as a nonplanar one. Then \(M\) coincides with \(G\). Under this assumption the basis of \Go{en-eq-2363-IS}{(I*)} cannot be \(l\), for \(A'\) would then also lie at \(G\) and hence coincide with \(M\). So the basis of \Go{en-eq-2363-IS}{(I*)} is now either \(O\) or \(\varepsilon\). In the former case \(F\) and \(H\), and in the latter \(H\) and \(F\), are the positions of \(A'\) and \(M'\).

If, second, \(n=4i+2\), and \(ABC\ldots\) is constructed as a nonplanar polygon of the first kind, then \(F\) is the position of \(M\). The \NFolio{MB2}{642}basis of \Go{en-eq-2363-IS}{(I*)} is therefore either \(l\) or \(\varepsilon\), since if it were \(O\), \(A'\) would be identical with \(M\). Accordingly the positions of \(A'\) and \(M'\) are either \(G\) and \(H\) or \(H\) and \(G\).

If, third, \(n=4i+2\), and we construct \(ABC\ldots\) as a nonplanar polygon of the second kind, as is then possible, \(M\) coincides with \(H\), while \(A'\) and \(M'\) coincide with \(F\) and \(G\), or with \(G\) and \(F\), depending on whether we choose \(O\) or \(l\) as the basis of \Go{en-eq-2363-IS}{(I*)}. For this basis cannot now be \(\varepsilon\), since \(A'\) would then coincide with \(M\) at \(H\).

In every case, then, the points \(A\), \(M\), \(A'\), \(M'\) form a rectangle whose center is \(O\) and whose opposite sides are bisected at right angles by \(l\) and \(\varepsilon\). The same can be proved in the same way for \(B\), \(N\), \(B'\), \(N'\), and so on. By \Go{en-eq-2363-IIS}{(II*)} all these rectangles are equal and make equal angles with one another, with any two neighbors making an angle \(=360^{\circ}:n\). \emph{The simplest way, then, to get the other \(2n-1\) points of the figure from \(A\) is to construct a planar \(n\)-gon with one vertex \(A\) and axis \(l\), and add to these \(n\) points another \(n\) that lie symmetrically with respect to the first, either about \(O\) or, what comes to the same thing, about \(\varepsilon\). Thus all \(2n\) points of the figure are the vertices of a right prism whose bases are two regular \(n\)-gons.}

\ShortRule
\Head{\HeadMark{NII-h2378}{XI. Schematic Overview of the Symmetric Figures in Space Found So Far from Two Assumed Bases}XI. Schematic Overview of the Symmetric Figures in Space Found So Far from Two Assumed Bases}
\SecKey{NII-s64}§ 64. Each of the symmetric figures considered in the last two sections has a \Sp{principal basis} or \Sp{principal axis} \(l\), whose order can be any number, \(=n\). Like every basis of a symmetric figure, the principal axis \(l\) corresponds to itself. This can happen in two ways, however. Either every point of \(l\) corresponds to itself again, or the points of the principal axis correspond in pairs. In the latter case exactly one point of \(l\) corresponds to itself, and it lies midway between the points of every corresponding pair. We will call this point the \Sp{center of the principal axis}, say that \(l\) itself is \NFolio{MB2}{643}\Sp{centered at this point}, and then denote it by \(\dot{l}\) (cf. also \Go{en-NII-s32}{§ 32}). If an uncentered axis of the \(n\)th order is the only basis, an arbitrary point in space always generates a planar regular \(n\)-gon, whether \(n\) is even or odd. A centered axis of the \(n\)th order, on the other hand, generates from an arbitrary point in space a nonplanar \(n\)-gon of the first or second kind, depending on whether \(n\) is even or odd. Among the accompanying figures in stereographic projection, \Go{en-fig-MB2_643.24}{Figs. 24}, \Go{en-fig-MB2_643.25}{25}, and \Go{en-fig-MB2_643.26}{26}, labeled \([l_n]\), illustrate how an uncentered axis behaves, and \Go{en-fig-MB2_643.27}{Figs. 27}, \Go{en-fig-MB2_643.28}{28}, and \Go{en-fig-MB2_643.29}{29}, grouped under \([\dot{l}_n]\), how a centered axis behaves, for the orders \(n=3\), 4, 6.

\Figs{\OneFig{MB2_643.24}{24}}
\Figs{\OneFig{MB2_643.25}{25}}
\Figs{\OneFig{MB2_643.26}{26}}
\Figs{\OneFig{MB2_643.27}{27}}
\Figs{\OneFig{MB2_643.28}{28}}
\Figs{\OneFig{MB2_643.29}{29}}
\emph{Apart from the principal axis, all the other bases of the figures considered from} \Go{en-NII-s47}{§ 47} \emph{on are binary. They are thus planes, binary axes, or even a point, the center of gravity \(O\) of the figure, which must coincide with the center of the principal axis if that axis is centered.} The angle that a plane serving as a basis or a binary axis makes with \(l\) is either zero or a right angle, so a binary basis generates no further axes of the \(n\)th order from \(l\). Likewise, the principal axis \(l\) generates no new bases from a plane normal to it that serves as a basis, from a binary axis coinciding with it, or from \(O\). On the other hand, a plane serving as a basis \NFolio{MB2}{644}and containing the principal axis \(l\), or a binary axis normal to \(l\), never occurs alone. There is always a system of \(n\) planes meeting at equal angles along \(l\), or a system of \(n\) binary axes normal to \(l\) and meeting at equal angles at \(O\), or two such systems together.

The figure that the bases generate from an arbitrary point \(A\) consists of two regular polygons (\(n\)-gons or \(2n\)-gons, respectively) with the common axis \(l\).

\SecKey{NII-s65}§ 65. After these remarks, which hold in general, what we have found so far leaves us essentially four cases to distinguish among the figures generated by two bases each. The last case, however, can itself be divided into two. The formulas below and the accompanying plate (cf. \Go{en-fig-MB2_645.30}{Figs. 30}--\Go{en-fig-MB2_645.44}{44}) illustrate how the symmetric figures \(A\), \(B\), \(C\), \(D\), \(D^{*}\) in question arise from the different kinds of generating bases. We have
\[\begin{aligned} A &= [e, m\cdot 180^{\circ}:n, e']=[l_n, 0^{\circ}, e], \\ B &= [l_2, m\cdot 180^{\circ}:n, l'_2]=[l_n, 90^{\circ}, l_2], \\ C &= [e, m\cdot 180^{\circ}:n, l_2]=[\dot{l}_n, 0^{\circ}, e]=[\dot{l}_n, 90^{\circ}, l_2], \\ D &= [l_n, O], \\ D^{*} &= [\dot{l}_n, O]. \end{aligned}\]
In particular,
\[\begin{aligned} D &= [\dot{l}_{2n}], \text{ if } n=2i+1, \\ &= [l_n, 90^{\circ}, e]=[\dot{l}_n, 90^{\circ}, e], \text{ if } n=2i, \\ &= [\dot{l}_n, O], \text{ if } n=4i; \\ D^{*} &\left.\begin{aligned} &= [\dot{l}_n, 0^{\circ}, l_2]=[l_{2n}, O]=[l_{2n}, 90^{\circ}, e] \\ &= [\dot{l}_{2n}, 90^{\circ}, e]=[\dot{l}_{2n}, 0^{\circ}, l_2], \end{aligned}\right\} \begin{gathered} \text{ if } \\ n=2i+1, \end{gathered} \\ &= [\dot{l}_n, 90^{\circ}, e]=[l_n, 90^{\circ}, e]=[l_n, O], \text{ if } n=4i, \\ &= [\dot{l}_n], \text{ if } n=4i+2. \end{aligned}\]

In these formulas, \(e\) and \(e'\) denote planes serving as bases, \(l\) and \(l'\) lines serving as bases, and \(O\) the center of gravity of the figure as a basis. The symbol \(\dot{l}\) denotes a centered line serving as a basis, and the numbers written below \(l\), \(\dot{l}\), \(l'\) are the orders of the bases. Each expression in brackets stands for the figure that the two bases within the brackets generate from an arbitrary point. The angle they are to make with each other is written between them. Thus the first line means that the \NFolio{MB2}{646}figure \(A\) is generated by two planes serving as bases that meet at an angle of \(m\cdot 180^{\circ}:n\), and that the same figure also arises when we take a line of the \(n\)th order and a plane through it as bases. The same applies to the remaining figures \(B\), \(C\), \(D\), \(D^{*}\).

\Figs{\OneFig{MB2_645.30}{30}}
\Figs{\OneFig{MB2_645.31}{31}}
\Figs{\OneFig{MB2_645.32}{32}}
\Figs{\OneFig{MB2_645.33}{33}}
\Figs{\OneFig{MB2_645.34}{34}}
\Figs{\OneFig{MB2_645.35}{35}}
\Figs{\OneFig{MB2_645.36}{36}}
\Figs{\OneFig{MB2_645.37}{37}}
\Figs{\OneFig{MB2_645.38}{38}}
\Figs{\OneFig{MB2_645.39}{39}}
\Figs{\OneFig{MB2_645.40}{40}}
\Figs{\OneFig{MB2_645.41}{41}}
\Figs{\OneFig{MB2_645.42}{42}}
\Figs{\OneFig{MB2_645.43}{43}}
\Figs{\OneFig{MB2_645.44}{44}}
The accompanying plate shows in stereographic projection the positions of the points of each of the symmetric figures \(A\), \(B\), \(C\), \(D\), \(D^{*}\) generated from an arbitrary point \(A\) by the bases when we take the order \(n\) of the principal axis to have the values 3, 4, 6.

\SecKey{NII-s66}§ 66. All the figures found so far, and thus included in the scheme above, have exactly one basis \(l_n\) that can be of higher order than the second. For that reason we called it the principal axis of the figure. \emph{Conversely, the scheme above also includes all the figures arising from two bases that have just one basis \(l_n\) of higher order than the second.} For either \(l_n\) is one of the two starting bases or it is not. The latter case leads to the figures \(A\), \(B\), and \(C\). In the former, we can add \(O\), \(l_2\), or \(e\) as the second basis to \(l_n\) or \(\dot{l}_n\). If the second basis is a line or a plane, it must make an angle of either \(0^{\circ}\) or \(90^{\circ}\) with the principal axis, since otherwise the figure would have more than one basis of the \(n\)th order. This gives the figures
\[\begin{aligned} a &= [l_n, O], & b &= [\dot{l}_n, O], \\ c &= [l_n, 0^{\circ}, l_2], & d &= [l_n, 90^{\circ}, l_2], \\ e &= [\dot{l}_n, 0^{\circ}, l_2], & f &= [\dot{l}_n, 90^{\circ}, l_2], \\ g &= [l_n, 0^{\circ}, e], & h &= [l_n, 90^{\circ}, e], \\ i &= [\dot{l}_n, 0^{\circ}, e], & k &= [\dot{l}_n, 90^{\circ}, e]. \end{aligned}\]
Among them we have
\[\begin{gathered} a=D; \quad b=D^{*}; \\ c=[l_n] \text{ for } n=2i, \quad c=[l_{2n}] \text{ for } n=2i+1, \\ d=B; \\ e=D^{*} \text{ for } n=2i+1, \quad e=[\dot{l}_n] \text{ for } n=4i, \\ e=D \text{ for } n=4i+2; \\ f=C; \quad g=A; \end{gathered}\]
\NFolio{MB2}{647}\[\begin{gathered} h=[\dot{l}_n] \text{ for } n=2i+1, \quad h=D \text{ for } n=2i; \\ i=C; \\ k=[\dot{l}_n] \text{ for } n=2i+1, \quad k=D \text{ for } n=2i. \end{gathered}\]

Thus all figures with a principal axis that require two bases to generate them are represented by \(A\), \(B\), \(C\), \(D\), \(D^{*}\).

\SecKey{NII-s67}§ 67. \emph{The full list of binary bases accompanying the principal axis in each figure is as follows.}

In figure \(A\) there are \(n\) planes intersecting at equal angles along the principal axis, which is uncentered. Here and in what follows let us picture the principal axis as vertical, and hence the \(n\) planes as vertical too.

In \(B\) there are \(n\) horizontal binary axes intersecting at equal angles at a point \(O\) of the principal axis, which is uncentered.

When \(n\) is odd, figure \(C\) combines the preceding two systems of \(n\) planes and \(n\) axes, with each axis lying in one of the planes. The horizontal plane through \(O\) is a further basis. The principal axis itself can be taken as either centered or uncentered. If \(n\) is even, the figure has \(\frac{1}{2}n\) vertical planes serving as bases that intersect at equal angles, and \(\frac{1}{2}n\) binary axes that pass through \(O\) and bisect those angles and are therefore horizontal. Here too the principal axis can be taken as either centered or uncentered. In the former case it is of the \(n\)th order, in the latter of the \(\frac{1}{2}n\)th order. For \(n=4i+2\), \(O\) is a further basis.

Among the figures \(D\) and \(D^{*}\), \([l_{2i+1}, O]\) is the same as the nonplanar regular \((4i+2)\)-gon of the first kind, or \([\dot{l}_{4i+2}]\). The same holds for the figure \([\dot{l}_{4i+2}, O]\), since \(O\) generates no new points from the nonplanar \((4i+2)\)-gon. Besides the principal axis and the point \(O\), all the other figures included in \(D\) and \(D^{*}\) have the horizontal plane through \(O\) and a binary axis coinciding with the principal axis as bases. The principal axis here can be taken as either centered or uncentered.

\SecKey{NII-s68}§ 68. As for the figures themselves that the various systems of bases generate from an arbitrary point, each consists of two equal regular \(n\)-gons with the principal axis as their common \NFolio{MB2}{648}axis. \emph{Figures \(A\) and \(B\) consist of two planar \(n\)-gons, but differ in that the two \(n\)-gons lie in the same plane in \(A\) and in different planes in \(B\). Figure \(C\) consists of two nonplanar \(n\)-gons with a common center. Once we set \([l_{2i+1}, O]=[\dot{l}_{4i+2}, O]\) aside, the two \(n\)-gons of \(D\) and \(D^{*}\) may be taken as planar, lying in two different planes in such a way that the vertices of one can be joined in pairs to those of the other by lines parallel to the principal axis.}

All the symmetric figures can be pictured very clearly as follows. Construct two equal concentric \(n\)-gons in a horizontal plane. Their \(2n\) vertices will lie on a circle drawn about their common center \(O\), and will divide this circle into \(2n\) parts, with alternate parts equal. Let us call this the \Sp{fundamental figure}. It is also figure \(A\).

Figure \(B\) arises from it if we raise and lower the \(2n\) points of the fundamental figure alternately by the same amount, in the order in which they follow one another around the circle.

We can likewise derive figure \(C\) from the fundamental figure by grouping its \(2n\) points in \(n\) pairs in their order around the circle and raising and lowering these \(n\) pairs alternately by the same amount. If \(n\) is even, \(\frac{1}{2}n\) pairs are raised and just as many lowered, while for an odd \(n\) each of the \(n\) pairs, and therefore each of the \(2n\) points of the fundamental figure, is eventually both raised and lowered. This gives a figure of \(4n\) points (two double \(n\)-gons).

For \(D\) and \(D^{*}\) the fundamental figure is a single regular \(n\)-gon in a horizontal plane, with \(n\) even. The derived figure arises from it when we raise and lower all \(n\) vertices by the same amount. If we do this alternately, we get (when \(n=4i+2\)) the nonplanar regular \(n\)-gon of the first kind, which is also listed under \(D\). The figure arising in the same way for an odd \(n\) is a nonplanar regular \(n\)-gon of the second kind. Besides \(l_n\) or \(\dot{l}_n\) it has a plane normal to \(l_n\) as a basis, but not \(O\).

By their fundamental figure, the figures \(A\), \(B\), \(C\), \(D\) thus fall into two classes, one formed by \(A\), \(B\), \(C\), the other by \(D\) alone. In the first class the fundamental figure consists of two concentric \(n\)-gons in one plane. \NFolio{MB2}{649}In the second it is just one \(n\)-gon. This agrees with the fact that the first three figures were expressed by one and the same pair of equations, and the last by a different pair.

\ShortRule
\Head{\HeadMark{NII-h2420}{XII. On Symmetric Figures That Have More Than One Axis of Order Higher Than the Second}XII. On Symmetric Figures That Have More Than One Axis of Order Higher Than the Second}
\SecKey{NII-s69}§ 69. We have now surveyed all the figures that arise from two starting bases and have only one axis of higher order. To find the figures that arise from two starting bases and have several such axes, we must take at least one of the starting bases of higher order. If both were only of the second order, one of the figures \(A\), \(B\), \(C\) would form, or even just a rectangle (\Go{en-NII-s40}{§ 40}, \Go{en-NII-s47}{§ 47}). For the time being, at least, let us take the other starting basis of the second order, and so choose a binary axis or a plane. A point, together with the first basis, would generate one of the figures \(D\), \(D^{*}\). But this binary axis or plane must make an oblique angle with the first basis. At an angle of \(0^{\circ}\) or \(90^{\circ}\) we would again get one of the figures \(A\), \(B\), \(C\), \(D\).

\emph{Let us first take as the starting bases an axis of the \(n\)th order (where \(n>2\)) and an axis of the second order making an oblique angle with it.} Imagine a sphere drawn about the point \(O\) common to all the bases, and let \(A\) be one of the two points where the first axis crosses the sphere. Of the two intersections of the second axis with the sphere, let \(M\) be the one nearer \(A\), so that the arc \(AM<90^{\circ}\). The two axes themselves are \(OA\) and \(OM\). If we extend \(AM\) by an arc \(MB=AM\), then \(OB\) is the line that \(OM\) generates from \(OA\), so it too is an axis of the \(n\)th order. At \(B\) draw an arc \(BC=BA\) making an angle of \(360^{\circ}:n\) with \(BA\). Then \NFolio{MB2}{650}\(OC\) is one of the \(n-1\) lines generated from \(OA\) by \(OB\), and thus a third axis of the \(n\)th order. Now draw a circle through \(A\), \(B\), \(C\). Since the spherical angle \(ABC<180^{\circ}\), it will be a small circle. Lay off on it the arcs
\[CD=DE=\ldots=AB=BC\]
then \(ABCDE\ldots\) is a regular spherical polygon, and, as is easy to see, \(OD\), \(OE\), \(\ldots\) as well as \(OA\), \(OB\), \(OC\) are axes of the \(n\)th order. Each is generated by its immediate predecessor from the axis two places before it. Further, just as \(OM\) was a binary axis, so too are \(ON\), \(OP\), \(OQ\), \(\ldots\) if \(N\), \(P\), \(Q\), \(\ldots\) denote the midpoints of the sides \(BC\), \(CD\), \(DE\), \(\ldots\) of the polygon. For \(ON\) is one of the \(n-1\) binary axes generated from \(OM\) by \(OB\), and so on. The polygon \(ABCDE\ldots\) itself must be closed, since otherwise the number of axes would be infinite.

\emph{Let us now add the assumption that no binary axis of the figure makes a smaller angle with \(OA\) than \(OM\) does.} Now the point \(M\), the midpoint of the side \(AB\) issuing from \(A\) in the regular polygon \(ABCD\ldots\), lies at least as near the vertex \(A\) as the midpoints \(N\), \(P\), \(\ldots\) of the other sides only if the polygon is ordinary. In an exceptional regular polygon one could find sides whose midpoints lie nearer the vertex \(A\) than the midpoints of the sides that meet at \(A\). \emph{By our last assumption, then, the polygon \(ABC\ldots\) is ordinary, that is, no two of its sides intersect between their endpoints, and its central angle is an aliquot part of \(360^{\circ}\) rather than a multiple of such a part.}

\SecKey{NII-s70}§ 70. The very same considerations apply when we take, in addition to the \Sp{axis \(OA\) of the \(n\)th order}, a \Sp{plane} through \(O\) as the second starting basis. To the great circle on the sphere determined by this plane, add the great circle through \(A\) that meets it at right angles. Of the two intersections of these great circles, let \(M\) be the one closest to \(A\). Extend \(AM\) by an arc \(MB=AM\), and construct the regular polygon \(ABCD\ldots\) as before, with a polygon angle \(=360^{\circ}:n\). Just as \(M\) is the midpoint of the arc \(AB\), let \(N\), \(P\), \(\ldots\) be the midpoints of the arcs \(BC\), \(CD\), \(\ldots\). Then \(OB\), \(OC\), \(OD\), \(\ldots\), like \(OA\), are axes of \NFolio{MB2}{651}the \(n\)th order. And just as \(M\) determines a plane serving as a basis, so do \(N\), \(P\), \(\ldots\). They are the planes of the great circles through \(N\), \(P\), \(\ldots\) that meet \(BC\), \(CD\), \(\ldots\) at right angles, respectively. The polygon must therefore be closed. Finally, suppose no plane serving as a basis of the figure makes a smaller angle with \(OA\) than the one determined by \(M\), for which the angle equals \(AOM\). We infer from this, as before, that the polygon is ordinary, and therefore that its central angle is an aliquot part of \(360^{\circ}\). From this and \Go{en-NII-s69}{§ 69} we conclude the following.

\emph{The possibility of a symmetric figure arising from two bases that make an oblique angle with each other, of which only one is binary and the other is of a higher order, the \(n\)th---this possibility rests on the possibility of a regular spherical polygon of ordinary form in which both the central angle and the polygon angle are aliquot parts of \(360^{\circ}\).}

\SecKey{NII-s71}§ 71. \emph{But this fundamental polygon \(ABC\ldots\) can have no more than five forms.} For if \(m\) is the number of vertices of the polygon \(ABC\ldots\) and \(Z\) is its spherical center, then its central angle is \(AZB=360^{\circ}:m\). And since the axes \(OA\), \(OB\), \(OC\), \(\ldots\) are to be of the \(n\)th order, its polygon angle is \(ABC=360^{\circ}:n\). Since the sum of the angles of every spherical triangle is greater than \(180^{\circ}\), for the sum of the angles of triangle \(AZB\) we have
\[AZB+ZAB+ZBA>180^{\circ}\]
that is,
\[\frac{1}{m}360^{\circ}+\frac{1}{n}360^{\circ}>180^{\circ}\]
or
\[\frac{1}{m}+\frac{1}{n}>\frac{1}{2}\]
where \(m\) and \(n\) must be positive integers, each \(>2\). But there are no more than five pairs of values of \(m\) and \(n\) that satisfy this inequality under the required conditions, namely
\[\begin{array}{ccc} m=3 & \text{and} & n=3, \\ m=4 & \text{-} & n=3, \\ m=3 & \text{-} & n=4, \\ m=5 & \text{-} & n=3, \\ m=3 & \text{-} & n=5. \end{array}\]

\NFolio{MB2}{652}It follows at once \emph{that of the axes of higher order, only ternary, quaternary, and quinary ones are possible. The fundamental polygon itself can only be a triangle, quadrilateral, or pentagon. The polygon angle of the triangle can only be \(=120^{\circ}\), \(=90^{\circ}\), or \(=72^{\circ}\), and that of the quadrilateral or the pentagon can only be \(=120^{\circ}\).}

It is remarkable that these conditions for the possibility of the symmetric figures now in question are necessary and, as we will see, sufficient as well. We can already get some idea why. There are no more than five regular solids, and if, on a sphere drawn about one of them, we join every two vertices at the shortest distance from each other by arcs of great circles, the sphere is divided into equal regular polygons of one of the five forms just given. Conversely, then, there are likewise no more than five ways to cover the sphere with equal regular polygons so that they share sides in pairs without leaving gaps or overlapping\Fn{If triangle \(AZB\) were planar, we would get, in the same way as above, the equation
\[\frac{1}{m}+\frac{1}{n}=\frac{1}{2}\]
which is satisfied only by
\[\begin{array}{ccc} m=3 & \text{and} & n=6, \\ m=4 & \text{-} & n=4, \\ m=6 & \text{-} & n=3. \end{array}\]
So if the plane is to be covered without gaps by equal regular polygons, this is possible only with
\[\begin{array}{l} \text{regular triangles, 6 of which meet at each vertex,} \\ \text{regular quadrilaterals, 4 of which meet at each vertex,} \\ \text{regular hexagons, 3 of which meet at each vertex.} \end{array}\]
}. Indeed, it is easy to see that since \(m\) is the number of vertices of the polygon and \(n\) of its polygon angles make \(360^{\circ}\), so that \(n\) \(m\)-gons must meet at each vertex, the values of \(m\) and \(n\) are 3 and 3 for the tetrahedron, 4 and 3 for the cube, 3 and 4 for the octahedron, 5 and 3 for the dodecahedron, and 3 and 5 for the icosahedron.

Let us now consider in turn the symmetric figures arising from each of these five solids.

\ShortRule
\NFolio{MB2}{653}\Head{\HeadMark{NII-h2431}{XIII. Symmetric Figures Arising from the Tetrahedron}XIII. Symmetric Figures Arising from the Tetrahedron}
\SecKey{NII-s72}§ 72. For these figures \(m=3\) and \(n=3\), so the \Sp{fundamental polygon is a triangle \(ABC\) with each angle} \(=120^{\circ}\). The axes \(OA\), \(OB\), \(OC\) are ternary. Of the two points that \(OA\) generates from \(B\), one is \(C\). If we call the other \(D\), \(OD\) is also a ternary axis and
\[\begin{aligned} & ABCD \\ ={} & ACDB, \end{aligned}\]
hence
\[AB=AC=AD,\quad BC=CD=DB.\]
Since \(AB=BC\) as well, \(BCD\), \(CDA\), \(DAB\), \(ABC\) are four equal regular spherical triangles. The two axes generated from any of the four ternary axes \(OA\), \(\ldots\), \(OD\) by another of them are always the two remaining axes of the four, so their system is complete. \Go{en-fig-MB2_653.45}{Figure 45} gives the stereographic projection, from the antipode of \(A\), of the net formed in this way on the sphere. If we join the points \(A\), \(B\), \(C\), \(D\) by straight lines, the solid \(ABCD\) is a regular tetrahedron.

\Figs{\OneFig{MB2_653.45}{45}}
The two starting bases are the ternary axis \(OA\) and the binary axis \(OM\), where \(M\), as in \Go{en-NII-s69}{§ 69}, denotes the midpoint of \(AB\). To find the figure generated by these two bases from an arbitrary point on the sphere, we must first set up the equations that hold among \(A\), \(B\), \(C\), \(D\) with respect to the two bases. The equation for \(OA\) is the one already given,
\[\EqKey{en-eq-2434-I}\begin{aligned} & ABCD \\ ={} & ACDB. \end{aligned} \tag{I}\]
The equation for \(OM\) is \NFolio{MB2}{654}\[\EqKey{en-eq-2434-II}\begin{aligned} & ABCD \\ ={} & BADC. \end{aligned} \tag{II}\]
First of all, the equation is valid because the six edges \(AB\), \(\ldots\), \(CD\) of the tetrahedron are all equal, so that any two of the 24 permutations of \(A\), \(B\), \(C\), \(D\) can be set equal to each other. Furthermore, the basis of \Go{en-eq-2434-II}{(II)} is binary and hence is a point, a line, or a plane. But it can be neither a point nor a plane, since in either case \(A\), \(B\), \(C\), \(D\) would have to lie in a plane. It is therefore a binary axis, namely \(OM\), because \(A\) and \(B\) are two corresponding points with respect to it.

\SecKey{NII-s73}§ 73. Let us try now to determine the other points generated in succession from an arbitrary point on the sphere by the bases of \Go{en-eq-2434-I}{(I)} and \Go{en-eq-2434-II}{(II)}.

In \Go{en-eq-2434-I}{(I)} the points \(A\), \(B\), \(C\), \(D\) correspond to \(A\), \(C\), \(D\), \(B\). If we denote the arbitrary starting point by \(ABC\), as in \Go{en-NII-s48}{§ 48}, then \(ACD\) is the point that \Go{en-eq-2434-I}{(I)} first generates from it. Likewise \Go{en-eq-2434-I}{(I)} generates \(ADB\) from \(ACD\), and from this last point it gives, as it should, the starting point \(ABC\) again.

The new points generated from the three points \(ABC\), \(ACD\), \(ADB\) now in hand by the binary basis of \Go{en-eq-2434-II}{(II)} are, as we find in the same way, \(BAD\), \(BDC\), \(BCA\), respectively.

From each of these three, \Go{en-eq-2434-I}{(I)} generates two new points, namely
\[\begin{array}{cccccc} \text{from} & BAD & \text{the} & \text{points} & CAB, & DAC, \\ \text{-} & BDC & \text{-} & \text{-} & CBD, & DCB, \\ \text{-} & BCA & \text{-} & \text{-} & CDA, & DBA. \end{array}\]
The figure is now closed, however, since the points generated from these six by \Go{en-eq-2434-II}{(II)} are already present.

\emph{The figure therefore consists of twelve points that lie symmetrically in threes with respect to \(OA\) and in pairs with respect to \(OM\), so that two equations hold among them, one consisting of four ternary cycles, the other of six binary cycles.} To write these equations briefly, let us first represent the twelve points by single letters and set
\[\begin{array}{llll} ABC=a, & ACD=b, & ADB=c, & BAD=d, \\ CAB=e, & DAC=f, & BCA=g, & CDA=h, \\ DBA=i, & CBD=k, & DCB=l, & BDC=m. \end{array}\]
\NFolio{MB2}{655}The two equations are then
\[\EqKey{en-eq-2439-IS}\begin{aligned} & abc\,def\,ghi\,klm \\ ={} & bca\,efd\,hig\,lmk, \end{aligned} \tag{I*}\]
\[\EqKey{en-eq-2439-IIS}\begin{aligned} & ad\,bm\,cg\,ei\,fk\,hl \\ ={} & da\,mb\,gc\,ie\,kf\,lh. \end{aligned} \tag{II*}\]

\SecKey{NII-s74}§ 74. \emph{For particular choices of the position of the starting point, the twelve points of the figure, which we will henceforth call the symmetric point system \(T_1\), can coincide in threes or in pairs and thus reduce to four or six.}

The first happens when we make the starting point \(ABC\) identical with one of the four vertices of the tetrahedron, say \(A\). For then each of the other eleven points will coincide with the vertex that comes first in its expression, just as \(ABC\) coincides with \(A\). Using the abbreviated notation, we have
\[\begin{array}{lcl} a, b, c & \text{with} & A, \\ d, g, m & \text{-} & B, \\ e, h, k & \text{-} & C, \\ f, i, l & \text{-} & D. \end{array}\]

The same happens if we take the point \(ABC\) or \(a\) to coincide with the antipode of one of the four vertices, say the antipode of \(D\), hence with the spherical center \(D'\) of triangle \(ABC\). Then the points \(BCA\) and \(CAB\), or \(g\) and \(e\), coincide with it too. If \(A'\), \(B'\), \(C'\), \(D'\) (cf. \Go{en-fig-MB2_653.45}{Fig. 45} on p. 653) denote the antipodes of \(A\), \(B\), \(C\), \(D\), the following coincide
\[\begin{array}{lcl} a, e, g & \text{with} & D', \\ k, l, m & \text{-} & A', \\ b, f, h & \text{-} & B', \\ c, d, i & \text{-} & C' \end{array}.\]

Finally, let \(ABC\) be the spherical midpoint of one of the six edges of the tetrahedron, say edge \(AB\). Then each of the other eleven points will also be the midpoint of the edge of the tetrahedron denoted by the first two letters of the expression for that point. Consequently, if we denote the spherical midpoints of the edges \(AB\), \(BC\), \(\ldots\) by \(A^{\cdot}B\), \(B^{\cdot}C\), \(\ldots\), respectively, the following points coincide
\[\begin{array}{lcllcl} a, d & \text{with} & A^{\cdot}B, & b, e & \text{with} & A^{\cdot}C, \\ c, f & \text{-} & A^{\cdot}D, & g, k & \text{-} & B^{\cdot}C, \\ i, m & \text{-} & B^{\cdot}D, & h, l & \text{-} & C^{\cdot}D. \end{array}\]

\NFolio{MB2}{656}These special cases can also help us \Sp{picture how the twelve points lie relative to one another} on the sphere. To illustrate this with only the first case, suppose we take \(a\) to lie near \(A\) without coinciding exactly with \(A\). Then the points \(b\) and \(c\) will lie just as near \(A\), and the points \(d\), \(g\), and \(m\) just as near \(B\), and so on. Likewise, the second case shows how the twelve points can lie in threes near the spherical centers of the four triangular faces of the tetrahedron, and the third how they can lie in pairs near the midpoints of its six edges.

Here is another way to picture the distribution of the twelve points. Join the center of each of the four triangles of the tetrahedral net by arcs of great circles to the three vertices of the triangle. Thus each triangle is divided into three, and the whole sphere into twelve equal isosceles triangles. Each contains one of the twelve points, in such a way that if we superpose any two of the twelve triangles, the two points they contain also coincide. \Go{en-fig-MB2_656.46}{Fig. 46} shows the distribution of the points of \(T_1\) on the sphere in this sense in stereographic projection.

\Figs{\OneFig{MB2_656.46}{46}}
\SecKey{NII-s75}§ 75. From now on let \(X\) and \(X'\), \(Y\) and \(Y'\), \(Z\) and \(Z'\) denote the spherical midpoints of the six edges \(AB\) and \(CD\), \(AC\) and \(DB\), \(AD\) and \(BC\), respectively (cf. \Go{en-fig-MB2_653.45}{Fig. 45} again). Since the points \(A\) and \(B\), \NFolio{MB2}{657}as well as \(C\) and \(D\), lie symmetrically with respect to the binary axis of equation \Go{en-eq-2434-II}{(II)}, the axis meets the sphere at \(X\) and \(X'\), which are therefore antipodes. We find in the same way that \(Y\) and \(Y'\), and \(Z\) and \(Z'\), are also antipodes. Further, since by \Go{en-NII-s74}{§ 74} only the five points \(Y\), \(Z\), \(X'\), \(Y'\), \(Z'\) are generated from \(X\) as starting point, \(YY'\) and \(ZZ'\), like \(XX'\), are binary axes, with no others besides them. This is also easy to see from the fact that from each of the three binary axes, each of the four ternary axes generates only the other two binary axes.

\emph{Moreover, the three binary axes meet at right angles at \(O\).} For if we also add the points \(X\), \(Y\), \(\ldots\) to \Go{en-eq-2434-I}{(I)} and \Go{en-eq-2434-II}{(II)}, these equations become
\[\EqKey{en-eq-2448-ISS}\begin{aligned} & ABCDXYZX'Y'Z' \\ ={} & ACDBYZXY'Z'X', \end{aligned} \tag{I**}\]
\[\EqKey{en-eq-2448-IISS}\begin{aligned} & ABCDXX'YY'ZZ' \\ ={} & BADCXX'Y'YZ'Z. \end{aligned} \tag{II**}\]
Now \(X\) is the center of gravity of \(A\) and \(B\), and \(X'\) of \(C\) and \(D\), so the center of gravity of \(A\), \(B\), \(C\), \(D\) is also the center of gravity of \(X\) and \(X'\). Hence \(XX'\) is bisected at \(O\), and \(YY'\) and \(ZZ'\) likewise at \(O\). Thus we can also put \(O\) at the beginning of both sides of equations \Go{en-eq-2448-ISS}{(I**)} and \Go{en-eq-2448-IISS}{(II**)}. By \Go{en-eq-2448-IISS}{(II**)} we then have
\[XOY=XOY'\]
hence each of these two angles equals \(90^{\circ}\), so we also have
\[XX'^{\wedge}YY'=90^{\circ}\]
and likewise
\[XX'^{\wedge}ZZ'=90^{\circ}.\]
By \Go{en-eq-2448-ISS}{(I**)}, however,
\[YY'^{\wedge}ZZ'=ZZ'^{\wedge}XX'=90^{\circ}\]
which proves the assertion above.

\SecKey{NII-s76}§ 76. \Sp{Consequences}. \emph{a}) By equations \Go{en-eq-2439-IS}{(I*)} and \Go{en-eq-2439-IIS}{(II*)}, the twelve points \(a\), \(b\), \(\ldots\) \(m\) lie symmetrically with respect to the ternary axis \(OA\) and the binary axis \(OX\). By \Go{en-NII-s39}{§ 39} they must therefore also lie symmetrically with respect to each of the other three ternary axes and each of the other two binary axes. It must be possible to derive the equations expressing this arrangement from \Go{en-eq-2439-IS}{(I*)} and \Go{en-eq-2439-IIS}{(II*)} in much the same way as we have already shown. \NFolio{MB2}{658}For example, from the equations
\[\text{(I)}\quad \begin{aligned} & ABCD \\ ={} & ACDB \end{aligned} \text{ and } \text{(II)}\quad \begin{aligned} & ABCD \\ ={} & BADC \end{aligned}\]
for the ternary axis \(OA\) and the binary axis \(OX\), we immediately get
\[\begin{aligned} & ACDB \\ ={} & BADC \end{aligned} \text{ or } \begin{aligned} & ABCD \\ ={} & BCAD \end{aligned}\]
that is, the equation for the ternary axis \(OD\) through the center of triangle \(ABC\).

\emph{Thus the point system \(T_1\) derived from an arbitrary point on the sphere by the ternary axis \(OA\) and the binary axis \(OX\), when the fundamental polygon is a triangle, comprises twelve points that lie symmetrically with respect to four ternary and three binary axes.}

\emph{b}) We must get the same system of twelve points \(a\), \(b\), \(\ldots\) \(m\) again if we keep the starting bases \(OA\) and \(OX\) but take as the starting point any one of the eleven points derived from \(a\), say \(h\), in place of \(a\). For, as we see from \Go{en-eq-2439-IS}{(I*)} and \Go{en-eq-2439-IIS}{(II*)}, applying \(OA\) and \(OX\) alternately to \(h\) generates the points \(i\), \(g\); \(e\), \(c\); \(f\), \(d\), \(a\), \(b\); \(k\), \(m\); \(l\).

\emph{c}) The same eleven points as before arise from the point \(ABC\) if we combine the equation for the ternary axis \(OA\) with the equation for one of the other three ternary axes, say \(OB\), and thus start from the two equations
\[(\text{I}_{*})\quad \begin{aligned} & ABCD \\ ={} & ACDB, \end{aligned} \qquad (\text{II}_{*})\quad \begin{aligned} & BCDA \\ ={} & BDAC \end{aligned}.\]
Indeed, from \(ABC=a\) by \((\text{I}_{*})\) we get the points \(ACD=b\), \(ADB=c\), from \(a\) by \((\text{II}_{*})\) the points \(CBD=k\), \(DBA=i\), from \(b\) by \((\text{II}_{*})\) the points \(CDA=h\), \(DAC=f\), and from \(c\) by \((\text{II}_{*})\) the points \(CAB=e\), \(DCB=l\). Finally, from \(l\), \(i\), \(f\) by \((\text{I}_{*})\) come the points \(BDC=m\), \(BCA=g\), \(BAD=d\). But \((\text{I}_{*})\) and \((\text{II}_{*})\) generate from none of the twelve points \(a\), \(b\), \(\ldots\), \(m\) a point outside the twelve already present.

\SecKey{NII-s77}§ 77. Suppose \(OA\) and \(OA'\) are two axes serving as bases, of the \(n\)th and \(n'\)th orders, and that from the point \(P\) they generate the points \(Q\) and \(Q'\), respectively. Then on the sphere we have
\[AP=AQ,\quad P\hat{A}Q=\frac{m}{n}360^{\circ},\quad A'P=A'Q',\quad P\hat{A'}Q'=\frac{m'}{n'}360^{\circ}.\]
Thus for \(Q\) and \(Q'\) to coincide, the triangles \(AA'P\) and \(AA'Q\) must be equal and similar. The angles \NFolio{MB2}{659}\(P\hat{A}Q\) and \(P\hat{A'}Q\) must therefore be bisected by \(AA'\), and so the angles in triangle \(AA'P\) must satisfy
\[\hat{A}=\frac{m}{n}180^{\circ} \text{ and } \hat{A'}=\frac{m'}{n'}180^{\circ}.\]
This, however, imposes two conditions on the point \(A'\), so in general \(Q\) and \(Q'\) will not coincide. In the same way one can show that two points generated from a point by an axis and a plane serving as bases, or by two planes serving as bases, will in general differ from each other.

Now each of the four ternary axes \(AA'\), \(\ldots\), \(DD'\) generates two points from the point \(ABC\), and each of the three binary axes \(XX'\), \(YY'\), \(\ldots\) generates one, making eleven points in all. These will thus all be distinct from one another, and consequently identical with the eleven points generated from \(ABC\) in \Go{en-NII-s73}{§ 73}, since the system consisting of \(ABC\) and those eleven points is symmetric with respect to each of the four ternary and each of the three binary axes. \emph{Thus \(ABC\) lies symmetrically to each of those eleven points with respect to one of the seven axes}. And since the same system of twelve points would have arisen if we had started from any of the other eleven points instead of \(ABC\), \emph{any two of the twelve points of \(T_1\) must lie symmetrically, either together with a third point with respect to one of the four ternary axes, or on their own with respect to one of the three binary axes.}

\SecKey{NII-s78}§ 78. Let us now examine the figure that arises when, \Sp{as the second starting basis}, we take \Sp{a plane} in place of the binary axis \(OX\), specifically the plane that cuts the great circle \(AB\) at right angles at \(X\) (\Go{en-NII-s70}{§ 70}). The equation among \(A\), \(\ldots\), \(D\) for this plane will be
\[\begin{aligned} & ABCD \\ ={} & BACD. \end{aligned}\]
To begin with, the equation holds for the same reason given for the general validity of equation \Go{en-eq-2434-II}{(II)} in \Go{en-NII-s72}{§ 72}. Further, it consists of one cycle \(AB\) of length two and two cycles \(C\) and \(D\) of length one. Its basis is therefore binary. It cannot be a point, since \(C\) and \(D\) would have to coincide there, or a line, since then \(A\), \(B\), \(C\), \(D\) would lie in a plane. The basis of the equation is therefore a plane, namely the one with respect to which \(A\) and \(B\) lie symmetrically, so the equation is the one \NFolio{MB2}{660}we were looking for. We can also see from it that the great circle bisecting \(AB\) at right angles contains the points \(C\) and \(D\), so that the plane serving as the basis can also be defined as the plane of the great circle \(CD\) (cf. \Go{en-fig-MB2_653.45}{Fig. 45} on p. 653).

The two equations from which we are now to derive the points of the figure are therefore
\[\text{(I)}\quad \begin{aligned} & ABCD \\ ={} & ACDB, \end{aligned} \qquad \text{(III)}\quad \begin{aligned} & ABCD \\ ={} & BACD. \end{aligned}\]
\emph{From the arbitrary point \(ABC\) these give us a system of 24 points}, as the scheme below shows.
\[\begin{gathered} ABC \text{ I } ACD \text{ I } ADB; \\ ABC \text{ III } BAC; \quad ACD \text{ III } BCD; \quad ADB \text{ III } BDA; \\ BAC \text{ I } CAD \text{ I } DAB; \\ BCD \text{ I } CDB \text{ I } DBC; \\ BDA \text{ I } CBA \text{ I } DCA; \\ CAD \text{ III } CBD; \quad CDB \text{ III } CDA; \quad CBA \text{ III } CAB; \\ DAB \text{ III } DBA; \quad DBC \text{ III } DAC; \quad DCA \text{ III } DCB; \\ CBD \text{ I } DCB \text{ I } BDC; \\ CDA \text{ I } DBA \text{ I } BCA; \\ CAB \text{ I } DAC \text{ I } BAD; \\ BDC \text{ III } ADC; \quad BCA \text{ III } ACB; \quad BAD \text{ III } ABD. \end{gathered}\]
Here the numerals I and III stand for the bases of the corresponding equations, and the arrangement of the expressions for points and of the bases indicates that each basis generates the next point from the preceding one. The bases of this system, which we will denote by \(T_2\), are first of all the ternary axis \(OA\) and the plane of the great circle \(CD\), but likewise the ternary axes \(OB\), \(OC\), \(OD\) and the planes of the other five great circles \(AB\), \(AC\), \(AD\), \(BC\), \(BD\). It must be possible to set up two equations among its 24 points, one with eight cycles of length three and basis \(OA\), the other with twelve cycles of length two and the plane \(OCD\) as basis. From them it must be possible to derive the analogous equations for the other axes and planes serving as bases.

The expressions for the 24 points are all the ternions that can be formed from the four elements \(A\), \(B\), \(C\), \(D\) by permutation and without repetition. So these 24 points must include the twelve points of the preceding symmetric figure \(T_1\). The remaining twelve points will lie symmetrically to the first twelve with \NFolio{MB2}{661}respect to one of the six planes serving as bases. Also, from one of them, say \(BAC\), we will get the other eleven if we construct the figure symmetric with respect to the axes \(OA\) and \(OX\) from it, as we did from \(ABC\) in \Go{en-NII-s73}{§ 73}.

\emph{Thus the symmetric system \(T_2\) of} 24 \emph{points has as bases not only the four ternary axes \(OA\), \(OB\), \(\ldots\) and the six planes \(OAB\), \(OAC\), \(\ldots\), but also the three binary axes \(OX\), \(OY\), \(\ldots\).}

\SecKey{NII-s79}§ 79. The six great circles \(AB\), \(AC\), \(\ldots\), \(CD\) intersect in threes at the four points \(A\), \(\ldots\), \(D\) and at their antipodes \(A'\), \(\ldots\), \(D'\) at angles of \(60^{\circ}\). They intersect in pairs at right angles at the spherical midpoints \(X\), \(Y\), \(\ldots\), \(Z'\) of the six edges \(AB\), \(AC\), \(\ldots\), \(BC\). They thus divide each of the four spherical triangles \(ABC\), \(\ldots\), \(BCD\) into six triangles whose angles are \(90^{\circ}\), \(60^{\circ}\), \(60^{\circ}\), and hence into six equal and similar triangles. For instance, they divide \(ABC\) into the six triangles that have \(D'\) as their common vertex and \(AX\), \(XB\), \(BZ'\), \(Z'C\), \(CY\), \(YA\) as the opposite sides (cf. \Go{en-fig-MB2_653.45}{Fig. 45} again). Thus they divide the whole sphere into 24 such triangles. These, as is easy to see, can be characterized by the 24 ternions that can be formed from \(A\), \(\ldots\), \(D\). For example, take the ternion \(ABC\) to mean the triangle \(AXD'\), whose vertices are the point \(A\), the midpoint of edge \(AB\), and the center of face \(ABC\). In the same way take the ternion \(DCA\) to mean the triangle \(DX'B'\), whose vertices are the point \(D\), the midpoint of \(DC\), and the center of \(DCA\), and so on.

\Figs{\OneFig{MB2_661.47}{47}}
\emph{It follows at once that of the} 24 \emph{points of} \NFolio{MB2}{662}\emph{figure \(T_2\), one lies in each of the} 24 \emph{triangles.} For since the point \(ABC\) has the same position relative to \(A\), \(B\), \(C\) as the point \(DCA\) has relative to \(D\), \(C\), \(A\), if we assume for simplicity that the first point lies in the triangle corresponding to the ternion \(ABC\), the other must lie inside the triangle corresponding to the ternion \(DCA\), and so on.

\Go{en-fig-MB2_661.47}{Figure 47} (previous page) shows, in stereographic projection, the positions of the 24 points of \(T_2\) on the sphere within the faces of the tetrahedral net.

\SecKey{NII-s80}§ 80. In place of the four vertices of the tetrahedron, which we used above to express the symmetric figures \(T_1\) of 12 points and \(T_2\) of 24 points arising from this solid, we can also use the midpoints \(X\), \(Y\), \(\ldots\), \(Z'\) of its six edges.

This is possible because the system of the six points \(X\), \(\ldots\), \(Z'\) is symmetric with respect to the ternary axis \(OA\), the binary axis \(OX\), and the plane \(OCD\). Thus if we set up the three equations expressing these symmetries, each of which contains all six points in different orders on the two sides of the equality sign, the following holds, just as for the equations among \(A\), \(\ldots\), \(D\). Any combination of three of the six points that do not lie on one great circle and the combination of the three points corresponding to them by one of the three equations can be taken as expressions for two points that correspond with respect to the basis of the equation.

As for the three equations among \(X\), \(\ldots\), \(Z'\) with respect to these three bases, they follow directly from the equations already known among \(A\), \(\ldots\), \(D\) for the same bases (\Go{en-NII-s72}{§§ 72} and \Go{en-NII-s78}{78}).

The equation among \(A\), \(\ldots\), \(D\) with respect to the ternary axis \(OA\) was
\[\EqKey{en-eq-2466-I}\begin{aligned} & ABCD \\ ={} & ACDB. \end{aligned} \tag{I}\]
Now \(X\) is the spherical midpoint of \(AB\), and the points \(A\) and \(B\) correspond under this equation to \(A\) and \(C\). So \(X\) corresponds to the midpoint of \(AC\), that is, \(Y\). Likewise, the midpoint \(Y\) of \(AC\) corresponds to the midpoint of \(AD\), that is, \(Z\), and so on. In this way we get the equation for the ternary axis \(OA\), \NFolio{MB2}{663}\[\EqKey{en-eq-2466-IS}\begin{aligned} & XYZX'Y'Z' \\ ={} & YZXY'Z'X'. \end{aligned} \tag{I*}\]
Similarly, from
\[\EqKey{en-eq-2466-II}\begin{aligned} & ABCD \\ ={} & BADC \end{aligned} \tag{II}\]
we find the equation among \(X\), \(\ldots\), \(Z'\) for the binary axis \(OX\),
\[\begin{aligned} & XYZX'Y'Z' \\ ={} & XY'Z'X'YZ, \end{aligned}\]
or in cyclic order,
\[\EqKey{en-eq-2466-IIS}\begin{aligned} & XX'YY'ZZ' \\ ={} & XX'Y'YZ'Z. \end{aligned} \tag{II*}\]
Finally, from the equation
\[\EqKey{en-eq-2466-III}\begin{aligned} & ABCD \\ ={} & BACD \end{aligned} \tag{III}\]
follows the equation for the plane \(OCD\) serving as a basis,
\[\begin{aligned} & XYZX'Y'Z' \\ ={} & XZ'Y'X'ZY, \end{aligned}\]
or in cyclic order,
\[\EqKey{en-eq-2466-IIIS}\begin{aligned} & XX'YZ'ZY' \\ ={} & XX'Z'YY'Z. \end{aligned} \tag{III*}\]
Now if we take \(XYZ\) as the expression for the starting point, from \Go{en-eq-2466-IS}{(I*)} and \Go{en-eq-2466-IIS}{(II*)} alternately we find the following \Sp{system of twelve points}:
\[\begin{array}{lll} XYZ, & YZX, & ZXY, \\ XY'Z', & Y'Z'X, & Z'XY', \\ YZ'X', & Z'X'Y, & X'YZ', \\ Y'ZX', & ZX'Y', & X'Y'Z. \end{array}\]
Using \Go{en-eq-2466-IS}{(I*)} and \Go{en-eq-2466-IIIS}{(III*)}, however, we get a \Sp{system of 24 points}, since to the twelve above there are added the following twelve new points, which lie symmetrically to them with respect to the plane \(OCD\),
\[\begin{array}{lll} XZ'Y', & Z'Y'X, & Y'XZ', \\ XZY, & ZYX, & YXZ, \\ Z'YX', & YX'Z', & X'Z'Y, \\ ZY'X', & Y'X'Z, & X'ZY' \end{array}.\]

If, for brevity, we denote the three points expressed by the cyclic ternions \(PQR\), \(QRP\), \(RPQ\) together by \([PQR]\), we can write the two systems \(T_1\) and \(T_2\) more clearly as follows.

\NFolio{MB2}{664}\emph{Equations} \Go{en-eq-2466-I}{(I)} \emph{and} \Go{en-eq-2466-II}{(II)} \emph{give the system of twelve points}
\[\EqKey{en-eq-2468-1S}T_1=[XYZ]\quad [XY'Z']\quad [X'YZ']\quad [X'Y'Z] \tag{1*}\]
\emph{to which, by equations} \Go{en-eq-2466-I}{(I)} \emph{and} \Go{en-eq-2466-III}{(III)}, \emph{the twelve points}
\[\EqKey{en-eq-2468-2S}[ZYX]\quad [Z'Y'X]\quad [Z'YX']\quad [ZY'X'] \tag{2*}\]
\emph{are added.}

If we further group the six ternions that can be formed from three elements \(P\), \(Q\), \(R\) under the symbol \(\{PQR\}\), so that, for example, \(\{XYZ\}\) groups the six points \([XYZ]\) and \([ZYX]\), \emph{we can represent the system \(T_2\) as follows}:
\[T_2=\{XYZ\}\quad \{XY'Z'\}\quad \{X'YZ'\}\quad \{X'Y'Z\}.\]
The points \Go{en-eq-2468-1S}{(1*)} lie in alternate octants \(XYZ\), \(XY'Z'\), \(\ldots\) and their expressions have the same sense. The points \Go{en-eq-2468-2S}{(2*)} lie in the same alternate octants, but their expressions have the opposite sense to those of the points \Go{en-eq-2468-1S}{(1*)}.

\ShortRule
\Head{\HeadMark{NII-h2471}{XIV. Symmetric Figures Arising from the Hexahedron}XIV. Symmetric Figures Arising from the Hexahedron}
\SecKey{NII-s81}§ 81. Let \(n=3\) again (\Go{en-NII-s71}{§ 71}), but \(m=4\), so the \Sp{fundamental polygon is a spherical quadrilateral \(AB'CD'\) with each angle} \(=120^{\circ}\). Then \(OA\), \(OB'\), \(OC\), \(OD'\) are four ternary axes. Bisect the exterior angles of the quadrilateral, each \(=240^{\circ}\), by the arcs \(AC'\), \(B'D\), \(CA'\), \(D'B\) and make each equal to \(AB'\). Then \(B'AC'D\), \(CB'DA'\), \(D'CA'B\), \(AD'BC'\) are regular quadrilaterals equal to the quadrilateral \(AB'CD'\). As is easy to see, \(A'BC'D\) is another such quadrilateral. So no quadrilateral equal to these six can be drawn on a side of one of them without already being present. These six quadrilaterals, whose stereographic projection is shown in \Go{en-fig-MB2_665.48}{Fig. 48}, together make up the whole sphere. The six planar quadrilaterals of the same names, however, are squares and therefore form a cube or hexahedron inscribed in the sphere.

The six lines joining the four points \(A\), \(B\), \(C\), \(D\) in pairs are diagonals of the quadrilaterals and are therefore equal. Thus \(ABCD\), as before, is a tetrahedron. Accordingly, \(A\) is one \NFolio{MB2}{665}pole of the small circle \(BCD\). The other is \(A'\), since \(A'B\), \(A'C\), \(A'D\) are sides of the quadrilaterals and hence equal. Thus \(A\) and \(A'\) are antipodes, and for a similar reason so are \(B\) and \(B'\), \(C\) and \(C'\), \(D\) and \(D'\). We can therefore also express the four ternary axes considered above by \(AA'\), \(BB'\), \(CC'\), \(DD'\). The first two generate the last two and no others, since the net of the six quadrilaterals is closed. These are the same four axes as in the figures above arising from the tetrahedron.

\Figs{\OneFig{MB2_665.48}{48}}
\SecKey{NII-s82}§ 82. Since \(AB'CD'\) is the fundamental polygon, our starting bases are now the \Sp{ternary axis} \(OA\) and, if \(N\) denotes the midpoint of the arc \(AB'\), the \Sp{binary axis} \(ON\) or the \Sp{plane} of the great circle that cuts \(AB'\) at right angles at \(N\). First we must work out the \Sp{equations for these bases} that hold among the eight points \(A\), \(B\), \(\ldots\), \(D'\).

Since the triangles \(BCD\) and \(B'C'D'\) are regular and have a common axis \(AA'\) and the same sense, we have (\Go{en-NII-s22}{§ 22})
\[\EqKey{en-eq-2476-I}\begin{aligned} & ABCDA'B'C'D' \\ ={} & ACDBA'C'D'B'. \end{aligned} \tag{I}\]

Furthermore, with respect to the binary axis \(ON\) any two points correspond that lie on a great circle with \(N\) and \NFolio{MB2}{666}are equally far from \(N\) on different sides of it. Thus \(A\) and \(B'\) correspond, as do \(A'\) and \(B\). So do \(C\) and \(C'\), since, as antipodes, they lie on a great circle with \(N\) and clearly \(NC=NC'\). Similarly, \(D\) and \(D'\) correspond, so we have with respect to \(ON\) the equation
\[\EqKey{en-eq-2477-II}\begin{aligned} & ABCDA'B'C'D' \\ ={} & B'A'C'D'BACD \end{aligned}. \tag{II}\]
Finally, if a plane bisects one side of the square at right angles, it does the same to the opposite side. Thus the sides \(AB'\), \(CD'\), \(BA'\), \(DC'\) are bisected at right angles by the plane serving as a basis, and hence \(A\) and \(B'\), \(C\) and \(D'\), \(B\) and \(A'\), \(D\) and \(C'\) lie symmetrically with respect to it. The equation expressing this, that is, the equation among \(A\), \(\ldots\), \(D'\) that has this plane as its basis, is
\[\EqKey{en-eq-2477-III}\begin{aligned} & ABCDA'B'C'D' \\ ={} & B'A'D'C'BADC. \end{aligned} \tag{III}\]

\SecKey{NII-s83}§ 83. As at the end of the last section, let us now express the arbitrary starting point and the points to be derived from it using the midpoints \(X\), \(Y\), \(Z\), \(X'\), \(Y'\), \(Z'\) of \(AB\), \(AC\), \(AD\), \(CD\), \(BD\), \(BC\), in place of the eight points \(A\), \(B\), \(\ldots\), \(D'\) themselves. These are also the centers of the six squares \(AC'BD'\), \(AB'CD'\), \(AB'DC'\), \(CA'DB'\), \(BA'DC'\), \(BA'CD'\) and hence the midpoints of the six diagonals \(C'D'\), \(B'D'\), \(B'C'\), \(A'B'\), \(A'C'\), \(A'D'\). As in \Go{en-NII-s80}{§ 80}, this is possible because these six points lie symmetrically with respect to the axis \(OA\), the axis \(ON\), and the plane through \(N\) serving as a basis. Indeed, the equations representing this symmetry and thus showing that it is possible are
\[\EqKey{en-eq-2478-IS}\begin{aligned} & XYZX'Y'Z' \\ ={} & YZXY'Z'X', \end{aligned} \tag{I*}\]
\[\EqKey{en-eq-2478-IIS}\begin{aligned} & XYZX'Y'Z' \\ ={} & X'ZYXZ'Y', \end{aligned} \tag{II*}\]
\[\EqKey{en-eq-2478-IIIS}\begin{aligned} & XYZX'Y'Z' \\ ={} & X'YZXY'Z'. \end{aligned} \tag{III*}\]
They follow from the corresponding equations \Go{en-eq-2476-I}{(I)}, \Go{en-eq-2477-II}{(II)}, \Go{en-eq-2477-III}{(III)} in the way already discussed in \Go{en-NII-s80}{§ 80}.

\emph{If we again take \(XYZ\) as the expression for the starting point, then by} \Go{en-eq-2478-IS}{(I*)} \emph{and} \Go{en-eq-2478-IIS}{(II*)} \emph{we find the following system \(H_1\) of 24 points, symmetric with \NFolio{MB2}{667}respect to the ternary axis \(OA\) and the binary axis \(ON\)}:
\[\begin{array}{r|lll} a & XYZ & YZX & ZXY \\ a\,\mathrm{II}^{*}\,b & X'ZY & ZYX' & YX'Z \\ b\,\mathrm{I}^{*}\,c & Y'XZ & XZY' & ZY'X \\ c\,\mathrm{I}^{*}\,d & Z'YX & YXZ' & XZ'Y \\ c\,\mathrm{II}^{*}\,e & Z'X'Y & X'YZ' & YZ'X' \\ d\,\mathrm{II}^{*}\,f & Y'ZX' & ZX'Y' & X'Y'Z \\ e\,\mathrm{I}^{*}\,g & Y'Z'X & Z'XY' & XY'Z' \\ g\,\mathrm{II}^{*}\,h & Z'Y'X' & Y'X'Z' & X'Z'Y'. \end{array}\quad [H_1]\]
The second and third points of row \(a\) follow from the first by \Go{en-eq-2478-IS}{(I*)}. From these three points of \(a\) we get row \(b\) by \Go{en-eq-2478-IIS}{(II*)}. From \(b\) by \Go{en-eq-2478-IS}{(I*)} follows row \(c\), and from \(c\) row \(d\). From \(c\) and \(d\) by \Go{en-eq-2478-IIS}{(II*)} follow rows \(e\) and \(f\), respectively. Of the six points that follow from \(e\) by \Go{en-eq-2478-IS}{(I*)}, \(g\) contains one half, and the other three are identical with \(f\). The six points that follow from \(f\) by \Go{en-eq-2478-IS}{(I*)} are already present in \(g\) and \(e\). Finally, from \(g\) by \Go{en-eq-2478-IIS}{(II*)} follow the points of row \(h\), from which \Go{en-eq-2478-IS}{(I*)} gives these same points back again. This completes the operation.

\emph{If we treat equations} \Go{en-eq-2478-IS}{(I*)} \emph{and} \Go{en-eq-2478-IIIS}{(III*)} \emph{in the same way, we get the following system \(H_2\), symmetric with respect to \(OA\) and the plane serving as a basis that bisects \(AB'\) at right angles at \(N\). It too comprises 24 points}:
\[\begin{array}{r|lll} a & XYZ & YZX & ZXY \\ a\,\mathrm{III}^{*}\,b & X'YZ & YZX' & ZX'Y \\ b\,\mathrm{I}^{*}\,c & Y'ZX & ZXY' & XY'Z \\ c\,\mathrm{I}^{*}\,d & Z'XY & XYZ' & YZ'X \\ c\,\mathrm{III}^{*}\,e & Y'ZX' & ZX'Y' & X'Y'Z \\ d\,\mathrm{III}^{*}\,f & Z'X'Y & X'YZ' & YZ'X' \\ e\,\mathrm{I}^{*}\,g & Z'XY' & XY'Z' & Y'Z'X \\ g\,\mathrm{III}^{*}\,h & Z'X'Y' & X'Y'Z' & Y'Z'X'. \end{array}\quad [H_2]\]

Just as with the two symmetric point systems arising from the tetrahedron at the end of \Go{en-NII-s80}{§ 80}, we can give a simpler and clearer representation here of the point systems \(H_1\) and \(H_2\) arising from the hexahedron, by grouping every three cyclic ternions such as \(XYZ\), \(YZX\), \(ZXY\) under one symbol \([XYZ]\). We then get \NFolio{MB2}{668}\[\begin{gathered} H_1= \\{} [XYZ]\,[X'ZY]\,[Y'XZ]\,[Z'YX]\,[Z'X'Y]\,[Y'ZX']\,[Y'Z'X]\,[Z'Y'X'] \end{gathered}\]
and
\[\begin{gathered} H_2= \\{} [XYZ]\,[X'YZ]\,[Y'ZX]\,[Z'XY]\,[Z'X'Y]\,[Y'ZX']\,[Y'Z'X]\,[Z'X'Y']. \end{gathered}\]
Taking the symbols \([XYZ]\), \([X'ZY]\), \(\ldots\) as triangles, they denote the eight triangles into which the sphere is divided by the three great circles whose antipodes are \(X\) and \(X'\), \(Y\) and \(Y'\), \(Z\) and \(Z'\). Each of these triangles contains three points of each of the two symmetric systems.

In \(H_1\) these eight triangles are all of the same sense. In \(H_2\) any two that meet along a side are of opposite senses, and hence any two that have only one vertex in common are of the same sense.

\SecKey{NII-s84}§ 84. To picture the positions of the points in the symmetric point systems \(H_1\) and \(H_2\), we still have to determine the \Sp{complete system of bases}.

The \Sp{system \(H_1\) has four ternary axes} \(AA'\), \(BB'\), \(CC'\), \(DD'\), and it also has binary axes. As equation \Go{en-eq-2477-II}{(II)} says, \(A\) and \(B'\), and \(A'\) and \(B\), lie symmetrically with respect to the binary axis \(ON\) of that equation. Thus \(ON\) joins the midpoints of the opposite edges \(AB'\) and \(A'B\) of the hexahedral net. In the same way, each of the other binary axes of the same kind that the four ternary axes generate from one of them will bisect two opposite edges of the net at right angles. Thus the system \(H_1\) has \Sp{six binary axes}.

Further, by combining equations \Go{en-eq-2478-IS}{(I*)} and \Go{en-eq-2478-IIS}{(II*)} and arranging the terms in cyclic order, we get
\[\begin{aligned} &XYX'Y'ZZ' \\ ={}&YX'Y'XZZ', \end{aligned}\]
the equation for the axis \(ZZ'\) joining the centers of the opposite hexahedral faces \(AB'DC'\) and \(A'BD'C\). As the equation shows, its order is 4. Like \(ZZ'\), \(XX'\) and \(YY'\) are also \Sp{quaternary axes} of \(H_1\). We can therefore state the following proposition.

\emph{The point system \(H_1\) arising from an arbitrary point on the sphere through a ternary axis \(OA\) and a binary axis \(ON\), when the fundamental figure is a quadrilateral, contains} 24 \emph{points that lie symmetrically with respect to three quaternary, four ternary, and six binary axes.}

\SecKey{NII-s85}\NFolio{MB2}{669}§ 85. Imagine the surface of the sphere divided into 24 congruent triangles by the six great circles that contain the opposite edges of the hexahedral net and that intersect in pairs at the endpoints \(X\), \(X'\), \(\ldots\), \(Z'\) of the quaternary axes (cf. \Go{en-fig-MB2_665.48}{Fig. 48} on p. 665). If we take the point \(XYZ\) to lie in one of these triangles, say \(XAD'\), then from the equations combining \Go{en-eq-2476-I}{(I)} with \Go{en-eq-2478-IS}{(I*)} and \Go{en-eq-2477-II}{(II)} with \Go{en-eq-2478-IIS}{(II*)},
\[\begin{aligned} &ABCDA'B'C'D'XYZX'Y'Z' \\ ={}&ACDBA'C'D'B'YZXY'Z'X', \\ &ABCDA'B'C'D'XYZX'Y'Z' \\ ={}&B'A'C'D'BACDX'ZYXZ'Y', \end{aligned}\]
it follows that the points lie
\[\begin{array}{lcccclll}{} [XYZ] & \text{respectively} & \text{in} & \text{the} & \text{triangles} & XAD', & YAB', & ZAC', \\ {[X'ZY]} & \text{-} & \text{-} & \text{-} & \text{-} & X'B'D, & ZB'A, & YB'C, \\ {[Y'XZ]} & \text{-} & \text{-} & \text{-} & \text{-} & Y'C'B, & XC'A, & ZC'D, \\ {[Z'YX]} & \text{-} & \text{-} & \text{-} & \text{-} & Z'D'C, & YD'A, & XD'B, \\ {[Z'X'Y]} & \text{-} & \text{-} & \text{-} & \text{-} & Z'CA', & X'CB', & YCD', \\ {[Y'ZX']} & \text{-} & \text{-} & \text{-} & \text{-} & Y'DC', & ZDB', & X'DA', \\ {[Y'Z'X]} & \text{-} & \text{-} & \text{-} & \text{-} & Y'BA', & Z'BD', & XBC', \\ {[Z'Y'X']} & \text{-} & \text{-} & \text{-} & \text{-} & Z'A'B, & Y'A'D, & X'A'C \end{array}.\]

\Figs{\OneFig{MB2_669.49}{49}}
\emph{Thus in each face of the hexahedron there are four points of \(H_1\). By virtue of the three quaternary axes that} \NFolio{MB2}{670}\emph{join the centers of opposite faces of the hexahedron, they form squares concentric with those faces.} \Go{en-fig-MB2_669.49}{Fig. 49} illustrates in stereographic projection the arrangement of the points of \(H_1\) on the sphere.

\SecKey{NII-s86}§ 86. The \Sp{system} \(H_2\) arose from the ternary axis \(AA'\) and the plane serving as a basis that bisects \(AB'\) at right angles, and with it the three hexahedral edges \(CD'\), \(BA'\), \(DC'\) parallel to \(AB'\). This plane can be denoted by \(YZ'Y'Z\). Along with \(AA'\), \(BB'\), \(CC'\), \(DD'\) are also \Sp{ternary axes} of \(H_2\) (\Go{en-NII-s81}{§ 81}). From the given plane serving as a basis, \(AA'\) generates two more of the same kind, namely \(ZX'Z'X\) and \(XY'X'Y\). From each of these three planes any one of the four ternary axes gives the same planes again.

Now if we put the equation
\[\EqKey{en-eq-2491-IIIS}\begin{aligned} &XYZX'Y'Z' \\ ={}&X'YZXY'Z', \end{aligned}\tag{III*}\]
whose basis is the plane \(YZ'Y'Z\), alongside the equation
\[\EqKey{en-eq-2491-IIISS}\begin{aligned} &XYZX'Y'Z' \\ ={}&XYZ'X'Y'Z \end{aligned}\tag{III**}\]
whose basis is the plane \(XY'X'Y\), the new equation
\[\begin{aligned} &X'YZXY'Z' \\ ={}&XYZ'X'Y'Z \end{aligned}\]
or, in cyclic order,
\[\EqKey{en-eq-2491-IVS}\begin{aligned} &XX'YY'ZZ' \\ ={}&X'XYY'Z'Z, \end{aligned}\tag{IV*}\]
follows immediately. It shows that the line \(YY'\) in which the planes serving as bases of \Go{en-eq-2491-IIIS}{(III*)} and \Go{en-eq-2491-IIISS}{(III**)} intersect is a binary axis of the system \(H_2\). For similar reasons \(ZZ'\) and \(XX'\), too, are \Sp{binary axes} of this system, so that \(H_2\) has three in all.

Finally, from \Go{en-eq-2491-IVS}{(IV*)} and the equation
\[\begin{aligned} &XYZX'Y'Z' \\ ={}&XY'ZX'YZ' \end{aligned}\tag{III***}\]
for the plane \(ZX'Z'X\) serving as a basis, we get the equation
\[\begin{aligned} &XX'YY'ZZ' \\ ={}&X'XY'YZ'Z, \end{aligned}\tag{V*}\]
\NFolio{MB2}{671}which shows that the common point of intersection \(O\) of the binary axes \(XX'\), \(YY'\), \(ZZ'\) is a \Sp{point serving as a basis} of the system \(H_2\). We can also see this at once from the expressions for the points of \(H_2\) given in \Go{en-NII-s83}{§ 83}. For \(H_2\) contains the antipode of every one of its points, along with \([XYZ]\) the antipode \([X'Y'Z']\), along with \([X'YZ]\) the antipode \([XY'Z']\), and so on. We can sum this up in the following proposition.

\emph{From an arbitrary point on the sphere, a ternary axis and a plane serving as a basis, when the fundamental polygon is a quadrilateral, give rise to a system \(H_2\) of} 24 \emph{points that lie symmetrically with respect to four ternary axes, three binary axes, three planes serving as bases, and a point serving as a basis.}

\SecKey{NII-s87}§ 87. The great circles in which the three planes serving as bases meet the sphere divide the hexahedral net into 24 congruent squares. Each has a vertex of the hexahedron and one of the points \(X\), \(Y\), \(\ldots\), \(Z'\) as opposite vertices. Specifying the diagonal that joins these points identifies each square unambiguously. Taking, for example, the point \(XYZ\) to lie in square \(XA\), we can find the positions of the other points of the system by a procedure similar to that in \Go{en-NII-s85}{§ 85}, from the relations combining equations \Go{en-eq-2476-I}{(I)} and \Go{en-eq-2478-IS}{(I*)}, and \Go{en-eq-2477-III}{(III)} and \Go{en-eq-2491-IIIS}{(III*)},
\[\begin{aligned} &ABCDA'B'C'D'XYZX'Y'Z' \\ ={}&ACDBA'C'D'B'YZXY'Z'X', \\ &ABCDA'B'C'D'XYZX'Y'Z' \\ ={}&B'A'D'C'BADCX'YZXY'Z' \end{aligned}.\]
The points lie as follows.
\[\begin{array}{lcccclll}{} [XYZ] & \text{respectively} & \text{in} & \text{the} & \text{squares} & XA, & YA, & ZA, \\ {[X'YZ]} & \text{-} & \text{-} & \text{-} & \text{-} & X'B', & YB', & ZB', \\ {[Y'ZX]} & \text{-} & \text{-} & \text{-} & \text{-} & Y'C', & ZC', & XC', \\ {[Z'XY]} & \text{-} & \text{-} & \text{-} & \text{-} & Z'D', & XD', & YD', \\ {[Y'ZX']} & \text{-} & \text{-} & \text{-} & \text{-} & Y'D, & ZD, & X'D, \\ {[Z'X'Y]} & \text{-} & \text{-} & \text{-} & \text{-} & Z'C, & X'C, & YC, \\ {[Z'XY']} & \text{-} & \text{-} & \text{-} & \text{-} & Z'B, & XB, & Y'B, \\ {[Z'X'Y']} & \text{-} & \text{-} & \text{-} & \text{-} & Z'A', & X'A', & Y'A'. \end{array}\]
\emph{Thus in each of the 24 squares there is one point of \(H_2\), and in each hexahedral face four points. Because the three planes serving as bases are mutually perpendicular, the four points in a face} \NFolio{MB2}{672}\emph{in general form a rectangle}, though not a square, since by \Go{en-NII-s86}{§ 86} the lines \(XX'\), \(YY'\), \(ZZ'\) that pass through the centers of the rectangles are in general axes of the second order. \Go{en-fig-MB2_672.50}{Fig. 50} shows this point system \(H_2\) in stereographic projection.

\Figs{\OneFig{MB2_672.50}{50}}
\ShortRule
\Head{\HeadMark{NII-h2497}{XV. Symmetric Figures Arising from the Octahedron}XV. Symmetric Figures Arising from the Octahedron}
\SecKey{NII-s88}§ 88. In the third of the five cases distinguished in \Go{en-NII-s71}{§ 71}, \(m=3\) and \(n=4\), so the \Sp{fundamental polygon is a triangle \(XYZ\) with each angle} \(=90^{\circ}\). Thus each side also equals \(90^{\circ}\), and the three axes \(OX\), \(OY\), \(OZ\) are perpendicular in pairs. They are identical with the axes \(XX'\), \(YY'\), \(ZZ'\) considered in the preceding two sections if \(X'\), \(Y'\), \(Z'\) denote the antipodes of \(X\), \(Y\), \(Z\). Then \(XY'Z\), \(XY'Z'\), \(XYZ'\), \(X'YZ\), \(X'Y'Z\), \(X'Y'Z'\), \(X'YZ'\) are also right-angled triangles with sides of a quadrant. The regions \NFolio{MB2}{673}of these triangles together make up the whole sphere, so the construction of the net is complete (cf. \Go{en-fig-MB2_665.48}{Fig. 48} on p. 665). The chords of the sides of these eight spherical triangles are the twelve edges of a regular octahedron.

We thus have a \Sp{system of three quaternary axes} \(XX'\), \(YY'\), \(ZZ'\), each generated from one of the other two by the third. For axis \(XX'\) the equation among the six points \(X\), \(Y\), \(\ldots\) \(Z'\) is
\[\begin{aligned} &XX'YZY'Z' \\ ={}&XX'ZY'Z'Y \end{aligned}\]
or
\[\EqKey{en-eq-2499-IS}\begin{aligned} &XYZX'Y'Z' \\ ={}&XZY'X'Z'Y. \end{aligned}\tag{I*}\]

For the \Sp{binary basis} that bisects the side \(XY\) of the fundamental polygon at right angles we first take a \Sp{line}, the bisector of angle \(XOY\). Since \(X\) and \(Y\), \(X'\) and \(Y'\), \(Z\) and \(Z'\) clearly lie symmetrically with respect to this line, the equation for the binary axis is
\[\begin{aligned} &XYZZ'X'Y' \\ ={}&YXZ'ZY'X' \end{aligned}\]
or
\[\EqKey{en-eq-2500-IIS}\begin{aligned} &XYZX'Y'Z' \\ ={}&YXZ'Y'X'Z. \end{aligned}\tag{II*}\]

\SecKey{NII-s89}§ 89. \emph{If \(XYZ\) again denotes an arbitrary point on the sphere, equations} \Go{en-eq-2499-IS}{(I*)} \emph{and} \Go{en-eq-2500-IIS}{(II*)} \emph{generate from it the following symmetric system of points, which we can denote by \(O_1\)}:
\[\begin{array}{r|llll} a & XYZ & XZY' & XY'Z' & XZ'Y \\ a\,\mathrm{II}^{*}\,b & YXZ' & YZ'X' & YX'Z & YZX \\ b\,\mathrm{I}^{*}\,c & ZXY & ZYX' & ZX'Y' & ZY'X \\ c\,\mathrm{I}^{*}\,d & Y'XZ & Y'ZX' & Y'X'Z' & Y'Z'X \\ d\,\mathrm{I}^{*}\,e & Z'XY' & Z'Y'X' & Z'X'Y & Z'YX \\ d\,\mathrm{II}^{*}\,f & X'YZ' & X'Z'Y' & X'Y'Z & X'ZY. \end{array}\quad [O_1]\]
The four points of row \(a\) come from \(XYZ\) by \Go{en-eq-2499-IS}{(I*)}. From this row we get row \(b\) by \Go{en-eq-2500-IIS}{(II*)}, which has only binary cycles, and from it we get in succession by \Go{en-eq-2499-IS}{(I*)} rows \(c\), \(d\), \(e\). The last of these turns back into \(b\) by \Go{en-eq-2499-IS}{(I*)} and into \(c\) by \Go{en-eq-2500-IIS}{(II*)}. So \(c\) also turns into \(e\) by \NFolio{MB2}{674}\Go{en-eq-2500-IIS}{(II*)}, and the only new points we get are those of row \(f\), by applying equation \Go{en-eq-2500-IIS}{(II*)} to \(d\). Finally, since by \Go{en-eq-2499-IS}{(I*)} the points of row \(f\) pass cyclically into one another, the operation is complete.

The 24 points of \(O_1\) can now be grouped in threes so that their designations are cyclically ordered ternions of the letters \(X\), \(Y\), \(\ldots\), \(Z'\). For if \(XYZ\) is a point of \(O_1\), the points \(YZX\) and \(ZXY\) also belong to the same system. Using the symbols of \Go{en-NII-s80}{§ 80}, we can then represent the system \(O_1\) as follows.
\[\begin{gathered} O_1= \\{} [XYZ]\,[X'ZY]\,[Y'XZ]\,[Z'YX]\,[Z'X'Y]\,[Y'ZX']\,[Y'Z'X]\,[Z'Y'X']. \end{gathered}\]
Now the points on the sphere denoted in this section by \(X\), \(Y\), \(\ldots\), \(Z'\) are the same as those considered in the symmetric figures of the last section. Thus a comparison of the expressions for the points of \(O_1\) with those for \(H_1\) shows \emph{that the system \(H_1\) arising from the hexahedron is identical with the system \(O_1\) arising from the octahedron.}

The identity of systems \(O_1\) and \(H_1\) can also be shown as follows.

As was already shown in \Go{en-NII-s84}{§ 84}, from equations
\[\begin{aligned} &XYZX'Y'Z' \\ ={}&YZXY'Z'X' \end{aligned}\tag{I*}\]
and
\[\EqKey{en-eq-2504-IIS}\begin{aligned} &XYZX'Y'Z' \\ ={}&X'ZYXZ'Y', \end{aligned}\tag{II*}\]
which generated the system \(H_1\), we get the equation
\[\begin{aligned} &XYX'Y'ZZ' \\ ={}&YX'Y'XZZ'. \end{aligned}\]
The last of these is the equation for the quaternary axis \(ZZ'\) of the octahedral net. In conjunction with equation \Go{en-eq-2504-IIS}{(II*)} for the binary axis \(ON\), it must give rise to the same system \(O_1\) we have just derived from the equations for the quaternary axis \(XX'\) and the binary axis that bisects the angle \(XOY\).

The \Sp{axes of} \(O_1\), described with reference to the octahedron, are as follows.

1) \Sp{Three quaternary axes}, joining the opposite vertices \(X\) and \(X'\), \(Y\) and \(Y'\), \(Z\) and \(Z'\) of the octahedral net.

\NFolio{MB2}{675}2) \Sp{Four ternary axes} through the centers of pairs of opposite octants \(XYZ\) and \(X'Y'Z'\), etc.

3) \Sp{Six binary axes}, namely the lines through the midpoints of pairs of opposite edges \(YZ\) and \(Y'Z'\), etc., of the octahedron.

\SecKey{NII-s90}§ 90. From the expressions for the points of system \(O_1\) given in the last section, we can see that three of the points lie in each octahedral face. We can get a still clearer picture of how they are situated relative to one another as follows.

Join the centers of the eight triangles \(XYZ\), \(X'ZY\), \(\ldots\) to their vertices by great circles. This gives on the sphere a system of six great circles that bisect the sides of the triangles at right angles and divide each of the eight octahedral faces into six right-angled triangles. The vertices of each are a vertex, a face center, and an edge midpoint of the octahedron. The whole net on the sphere thus now consists of 48 such triangles, with any two that meet along a side having opposite senses. For any one of these 48 triangles there are always 23 others with the same sense, while the other 24 have the same sense as each other and the opposite sense to each of the first triangles.

Now in both equation \Go{en-eq-2499-IS}{(I*)} by \Go{en-NII-s9}{§ 9} and equation \Go{en-eq-2500-IIS}{(II*)} by \Go{en-NII-s25}{§ 25}, \(d\), the characteristic of the equality sign is \(+\) (\Go{en-NII-s3}{§ 3}). If we therefore add the centers of the octahedral faces and the midpoints of the octahedral edges to these equations, then \emph{if we take one of the points of \(O_1\), say \(XYZ\), to lie in one of those 48 triangles, it follows that the other points of \(O_1\) must lie in the 23 triangles of the net that have the same sense as this triangle, in such a way that if we superpose any two of the triangles, the points of \(O_1\) lying in them also coincide.} Thus no two of the 24 points of \(O_1\) lie in triangles with a side in common (cf. \Go{en-fig-MB2_669.49}{Fig. 49} on p. 669).

\SecKey{NII-s91}§ 91. Now let the \Sp{binary basis} be a \Sp{plane} that bisects angle \(XX'^{\wedge}YY'\) and cuts the quadrant \(XY\) at right angles. The equation for the quaternary axis \(XX'\) is as before (\Go{en-NII-s88}{§ 88}).
\[\EqKey{en-eq-2512-IS}\begin{aligned} &XYZX'Y'Z' \\ ={}&XZY'X'Z'Y. \end{aligned}\tag{I*}\]
\NFolio{MB2}{676}With respect to the plane serving as a basis, \(X\) and \(Y\) and \(X'\) and \(Y'\) lie symmetrically, while \(Z\) and \(Z'\), as points in the plane itself, correspond to themselves. The equation for the binary basis is therefore now
\[\EqKey{en-eq-2512-IIIS}\begin{aligned} &XYZX'Y'Z' \\ ={}&YXZY'X'Z'. \end{aligned}\tag{III*}\]

By \Go{en-NII-s39}{§ 39}, if \(b\) and \(\beta\) denote two bases of a symmetric figure and the elements \(\beta_1\), \(\beta_2\), \(\ldots\) are generated from the one, \(\beta\), taken as an element, by the other, \(b\), then \(\beta_1\), \(\beta_2\), \(\ldots\) are also bases of the same figure and of the same kind as \(\beta\). Take now the quaternary axis \(XX'\) of equation \Go{en-eq-2512-IS}{(I*)} and the plane serving as the basis of equation \Go{en-eq-2512-IIIS}{(III*)}, which bisects the angle \(XOY\) at right angles and which we denote briefly by \(\overline{XY}\). The figures that these equations (or rather, their bases) generate from the axis and from the plane are thus likewise ternary axes and binary planes, respectively. Now by \Go{en-eq-2512-IIIS}{(III*)} and \Go{en-eq-2512-IS}{(I*)} we get from \(XX'\) three quaternary axes
\[XX',\quad YY',\quad ZZ'\]
and by \Go{en-eq-2512-IS}{(I*)} and \Go{en-eq-2512-IIIS}{(III*)} from \(\overline{XY}\) six planes serving as bases
\[\overline{XY},\quad \overline{XZ},\quad \overline{XY'},\quad \overline{XZ'},\quad \overline{YZ},\quad \overline{Y'Z}\]
with which the planes that likewise follow from \Go{en-eq-2512-IS}{(I*)} and \Go{en-eq-2512-IIIS}{(III*)},
\[\overline{X'Y'},\quad \overline{X'Z'},\quad \overline{X'Y},\quad \overline{X'Z},\quad \overline{Y'Z'};\quad \overline{YZ'}\]
are plainly identical.

\SecKey{NII-s92}§ 92. If \(XYZ\) is a point of octant \(XYZ\), only the five other points arising from the permutation of \(X\), \(Y\), \(Z\) can also lie in it. But these are all present. For we get from
\[\begin{array}{rrll} & XYZ & \text{ by }\overline{XY}\text{ the point }YXZ, & \\ XYZ, & YXZ & \text{ by }\overline{YZ}\text{ the points }XZY, & ZXY, \\ XZY, & ZXY & \text{ by }\overline{XY}\text{ the points }YZX, & ZYX, \end{array}\]
or from
\[XYZ,\quad YXZ\text{ by }\overline{ZX}\text{ the points }ZYX,\quad YZX.\]
The collection of these six points, which we will denote by \(\{XYZ\}\) as in \Go{en-NII-s80}{§ 80}, is transformed by equation \Go{en-eq-2512-IS}{(I*)}, or the quaternary axis \(XX'\), into \(\{XZY'\}\), \(\{XY'Z'\}\), \(\{XZ'Y\}\) in succession, which lie in the octants of the same names.

\NFolio{MB2}{677}By the plane \(\overline{XY'}\) serving as a basis, \(\{XYZ\}\) becomes \(\{Y'X'Z\}\), and by \Go{en-eq-2512-IS}{(I*)} or the quaternary axis \(XX'\) this symbol in turn becomes \(\{Z'X'Y'\}\), \(\{YX'Z'\}\), \(\{ZX'Y\}\), so that six points come to lie in each of the eight octants.

\emph{Thus the quaternary axis \(XX'\) and the plane \(\overline{XY}\) serving as a basis have generated from one point a system \(O_2\) of 48 points, namely}
\[\begin{gathered} O_2= \\ \{XYZ\}\,\{XZY'\}\,\{XY'Z'\}\,\{XZ'Y\}\,\{Y'X'Z\}\,\{Z'X'Y'\}\,\{YX'Z'\}\,\{ZX'Y\}. \end{gathered}\]
In each of the 48 triangles into which the six great circles described in \Go{en-NII-s90}{§ 90} divide the octahedral net on the sphere, there is one point of the system, as we see from the accompanying stereographic projection of the point system \(O_2\) (cf. \Go{en-fig-MB2_677.51}{Fig. 51}). For each of the 24 triangles of opposite sense to the 24 triangles enclosing the points of \(O_1\) now contains one point too.

\Figs{\OneFig{MB2_677.51}{51}}
Using the square-bracket notation given in \Go{en-NII-s80}{§ 80}, we can represent the system \(O_2\) by the following scheme.
\[\begin{gathered} O_2= \\ \begin{array}{l|l}{} [XYZ]\,[XY'Z']\,[X'YZ']\,[X'Y'Z] & [XZY]\,[XZ'Y']\,[X'Z'Y]\,[X'ZY'] \\ \hline {[X'YZ]}\,[XY'Z]\,[XYZ']\,[X'Y'Z'] & [X'ZY]\,[XZY']\,[XZ'Y]\,[X'Z'Y'] \end{array}. \end{gathered}\]
\NFolio{MB2}{678}From this it is easy to see \emph{that \(O_2\) contains all the systems we have found so far, \(T_1\), \(T_2\), \(H_1=O_1\), \(H_2\).} For if the four parts of the scheme formed by the vertical and horizontal rules, each consisting of twelve points, are named briefly as follows,
\[\begin{array}{c|c} A & \forall \\ \hline A' & \forall' \end{array}\]
then by \Go{en-NII-s80}{§§ 80}, \Go{en-NII-s83}{83}, \Go{en-NII-s89}{89} we have
\[\begin{gathered} A=T_1,\quad A\forall=T_2, \\ A\forall'=H_1=O_1,\quad AA'=H_2. \end{gathered}\]

\SecKey{NII-s93}§ 93. If any other of the 48 points of \(O_2\), say the point \(P=ZXY'\), is taken as the starting point in place of \(XYZ\), the same system \(O_2\) arises. For if we denote \(P\) by \(XYZ\), then \(Z'X'Y\), as the antipode of \(ZXY'\), must now take the designation of the antipode of \(XYZ\), namely \(X'Y'Z'\). But then we can write down at once the symbol that is now to denote each of the other points, by replacing \(X\) with \(Y\), \(Y\) with \(Z'\), \(Z\) with \(X\), \(X'\) with \(Y'\), \(Y'\) with \(Z\), and \(Z'\) with \(X'\). Thus, for example, the point previously denoted by \(Y'X'Z\) now takes the symbol \(ZY'X\). So if \(XYZ\) is the new designation for \(P\), it is easy to see that the new designations of all points whose earlier symbols lie in the same quarter (vertical half, horizontal half) of the scheme above as that of \(P=ZXY'\) are identical with those that lie in the same quarter (vertical half, horizontal half) as \(XYZ\).

From this and the remark at the end of the last section, according to which \(O_2\) comprises the systems \(T_1\), \(T_2\), \(H_1\), \(H_2\), it follows that all the bases of these systems must also be bases of \(O_2\). To show this in just one case, the designations of the points in \(A'\forall\), when we assign one of them the designation \(XYZ\), become the symbols of \(A\forall'\) or \(H_1\), that is, the expressions for points that lie symmetrically with respect to four ternary, three quaternary, and six binary axes and the point \(O\) serving as a basis (\Go{en-NII-s84}{§ 84}).

\SecKey{NII-s94}§ 94. \emph{So far we have met five different symmetric point systems \(T_1\), \(T_2\), \(H_1=O_1\), \(H_2\), \(O_2\) with more than one axis of order higher than the second.} The \Sp{systems of bases} with respect to which these five systems lie symmetrically \NFolio{MB2}{679}are as follows, if we describe them with reference to the hexahedron whose face centers are \(X\), \(Y\), \(\ldots\), \(Z'\).

1) \Sp{Three binary axes}, drawn through the centers of the opposite faces,

2) \Sp{Six binary axes}, joining the midpoints of the opposite edges,

3) \Sp{Four ternary axes} through the opposite vertices,

4) \Sp{Three quaternary axes}, coinciding with the three binary axes of the first kind,

5) \Sp{Three} \Sp{planes serving as bases} parallel to the opposite faces,

6) \Sp{Six planes serving as bases}, containing the opposite edges,

7) \Sp{A point serving as a basis}, the center of the hexahedron.

\noindent In particular, among the different systems,

\(T_1\) has four ternary and three binary axes,

\(T_2\) has four ternary axes, three binary axes, and six planes serving as bases,

\(H_1=O_1\) has three quaternary axes, four ternary axes, six binary axes, and a point serving as a basis,

\(H_2\) has four ternary axes, three binary axes, and three planes serving as bases,

\(O_2\) has three quaternary axes, four ternary axes, six binary axes, three and six planes serving as bases, and a point serving as a basis.

\ShortRule
\Head{\HeadMark{NII-h2536}{XVI. Symmetric Figures Arising from the Dodecahedron}XVI. Symmetric Figures Arising from the Dodecahedron}
\SecKey{NII-s95}§ 95. We now pass to the fourth possible case in \Go{en-NII-s71}{§ 71} and take \(m=5\) and \(n=3\). We will thus deal with \Sp{the symmetric figures arising from a ternary axis with a pentagon as fundamental figure}. Let \(OA\) be the ternary axis and \(ABCDE\) a regular spherical pentagon, each of whose angles is \(120^{\circ}\). Draw on the sphere (cf. \Go{en-fig-MB2_680.52}{Fig. 52} on p. 680) two pentagons \(ABGJ'F\) and \(EAFH'K\) equal and similar to it, on its sides \(AB\) and \(EA\). This gives three pentagons that share a vertex \(A\), and that share in pairs one of the sides \(EA\), \(FA\), \(BA\). Construct another three equal and similar pentagons \(DCHF'J\), \(GJ'D'E'K'\), \(H'KG'B'C'\) on \NFolio{MB2}{680}their sides \(CD\), \(J'G\), \(KH'\). Then the pentagons \(J'FH'C'D'\), \(CBGK'H\), \(KEDJG'\) are likewise equal and similar to the preceding ones. To prove this for the first alone, we have
\[AB=D'J'=J'F=FH'=H'C'\]
and
\[\hat{J'}=\hat{F}=\hat{H'}=120^{\circ}.\]
This leaves only the nine-sided region \(B'C'D'E'K'HF'JG'\) of the sphere, which can likewise be divided into three pentagons equal to the preceding ones. For if we bisect the exterior angles of \(240^{\circ}\) at \(B'\) and \(E'\), and the bisectors meet at \(A'\), then in pentagon \(A'B'C'D'E'\) each of the three sides \(B'C'\), \(C'D'\), \(D'E'\) equals \(AB\), and each of its four angles \(\hat{B'}\), \(\hat{C'}\), \(\hat{D'}\), \(\hat{E'}\) equals \(120^{\circ}\). Hence this pentagon equals the \NFolio{MB2}{681}preceding ones, and the same can be proved in a similar way for pentagons \(A'E'K'HF'\) and \(A'F'JG'B'\).

\Figs{\OneFig{MB2_680.52}{52}}
\emph{The surface of the sphere is thus covered by a closed net of twelve regular pentagons, all equal and similar to one another, with three always sharing a vertex.} The number of vertices of this net is 20 and the number of its lines is 30. The 20 points \(A\), \(B\), \(\ldots\), \(K\), \(A'\), \(B'\), \(\ldots\), \(K'\) are also the 20 vertices of a regular pentagonal dodecahedron.

Now the vertices of the net, and hence the midpoints of its edges and the centers of its faces as well, lie opposite one another in pairs. For the nonplanar decagon \(FABCHF'A'B'C'H'\) is regular. Its sides are equal, and its angles, which lie alternately on one side and on the other of the perimeter, are equal too, each \(120^{\circ}\). Now in such a polygon (\Go{en-NII-s15}{§ 15}) the lines joining the opposite vertices \(F\) and \(F'\), \(A\) and \(A'\), \(\ldots\) meet at the center of the polygon, which here is the center of the sphere. Thus \(F\) and \(F'\), \(A\) and \(A'\), \(B\) and \(B'\), \(C\) and \(C'\), \(H\) and \(H'\) are antipodes on the sphere, and the same can be proved for the other points labeled in the same way, \(D\) and \(D'\), \(E\) and \(E'\), \(\ldots\).

\SecKey{NII-s96}§ 96. Suppose that besides the \Sp{ternary axis} \(OA\) or \(A'A\) we are also given the \Sp{binary axis} joining \(O\) to the midpoint \(M\) of \(AB\), and thus also to the midpoint of \(A'B'\). We turn to the symmetric point system arising from an arbitrary point on the sphere through these two axes, which we will denote by \(D_1\).

It is easy to see that the 20 vertices of the net constructed in \Go{en-NII-s95}{§ 95} lie symmetrically with respect to the ternary axis \(OA\) as well as to the binary axis \(OM\). In other words, given any vertex, we can always find two more (one more) that together with it lie symmetrically with respect to the ternary (binary) axis \(OA\) (\(OM\)).

Let \(D'\) be the given vertex. We can get from \(A\) to \(D'\) in several ways by following only edges, for instance by taking the edges \(AF\), \(FJ'\), \(J'D'\). Of these, the first pair makes an angle of \(120^{\circ}\) on the right, and the second pair makes the same angle on the left. Now the edges \(AF\), \(AB\), \(AE\) meet at \(A\), and so, starting from \(A\), we can follow in two other ways a path along edges of exactly the same kind as the previous one. It is a path along three \NFolio{MB2}{682}edges, of which the first two make an angle of \(120^{\circ}\) to the right and the last two the same angle to the left. These two paths are \(ABCH\) and \(AEKG'\), and they take us to the vertices \(H\) and \(G'\) and thus to the points that lie symmetrically with the given \(D'\) with respect to the ternary axis \(OA\). Just as the endpoints \(D'\), \(H\), \(G'\) of the three paths \(AFJ'D'\), \(ABCH\), \(AEKG'\) form a ternion lying symmetrically with respect to axis \(OA\), so do their predecessors \(J'\), \(C\), \(K\), and the three points \(F\), \(B\), \(E\) immediately following \(A\). The three triangles \(D'HG'\), \(J'CK\), \(FBE\) are therefore regular, have a common axis \(OA\), and have the same sense as well. They have the same sense because we observed the same turns to right and left on the second and third paths as on the first path \(AFJ'D'\). Thus
\[\begin{aligned} &AFBEJ'CKD'HG' \\ ={}&ABEFCKJ'HG'D'. \end{aligned}\]
Complete this equation by finding, in the same way, the corresponding points for each vertex of the net not yet considered, \emph{and we get the following equation, which expresses the symmetry of the positions of the points of the dodecahedral net with respect to the ternary axis \(OA\)}:
\[\EqKey{en-eq-2543-I}\begin{aligned} &ABCDEFGHJKA'B'C'D'E'F'G'H'J'K' \\ ={}&AEKH'FBDG'C'J'A'E'K'HF'B'D'GCJ. \end{aligned}\tag{I}\]

In the same way we can derive the equation among the 20 points \(A\), \(B\), \(\ldots\), \(K'\) for the binary axis \(OM\) that meets the midpoint of \(AB\). Suppose, for example, that we seek the point generated from \(A'\) by axis \(OM\). Go along edges from \(M\) to \(A'\), say by the path \(MBCHF'A'\). The angles \(MBC\), \(BCH\), \(CHF'\), \(HF'A'\) lie alternately on the right and on the left. The point corresponding to \(A'\) is therefore the one we reach when, as is always possible, we go from \(M\) in the opposite direction along a path of exactly the same kind as before, including the turns to right and left. The path is \(MAFH'C'B'\), since here too the angles \(MAF\), \(AFH'\), \(FH'C'\), \(H'C'B'\) still lie alternately on the right and on the left. Hence we have
\[\begin{aligned} &MBACFHH'F'C'A'B' \\ ={}&MABFCH'HC'F'B'A'. \end{aligned}\]
\NFolio{MB2}{683}If we complete this equation by finding the point corresponding to each of the 20 points, we get the equation for the binary axis \(OM\).
\[\EqKey{en-eq-2544-II}\begin{aligned} &ABCDEFGHJKA'B'C'D'E'F'G'H'J'K' \\ ={}&BAFJ'GCEH'D'K'B'A'F'JG'C'E'HDK. \end{aligned}\tag{II}\]
\emph{Thus from each vertex of the dodecahedron, basis \(OA\) and basis \(OM\) each generate a vertex of the dodecahedron again, and together, by equations} \Go{en-eq-2543-I}{(I)} \emph{and} \Go{en-eq-2544-II}{(II)}, \emph{the two bases always generate the other 19.} So, like \(OA\), every line joining a vertex of the dodecahedral net to the center \(O\) of the sphere will be a ternary axis of the symmetric point system \(D_1\) generated from an arbitrary point on the sphere by the axes \(OA\) and \(OM\). And, like \(OM\), every line joining an edge midpoint to \(O\) will be a binary axis of that system. But the vertices of the net, and thus the midpoints of its edges, lie in opposite pairs as antipodes of the sphere (\Go{en-NII-s95}{§ 95}), \emph{so the system \(D_1\) will have only 10 ternary and 15 binary axes.}

\SecKey{NII-s97}§ 97. If \(ABC\) now expresses an arbitrary point on the sphere as before, by equations \Go{en-eq-2543-I}{(I)} and \Go{en-eq-2544-II}{(II)} of the last section we get the symmetric point system \(D_1\). But we can also find it without needing equations \Go{en-eq-2543-I}{(I)} and \Go{en-eq-2544-II}{(II)}, by the following considerations.

For the starting element we take the figure formed by the dodecahedral vertices \(A\), \(B\), \(C\) and an arbitrary fourth point on the sphere, to be denoted by \(ABC\). Suppose the figure formed by the points \(X\), \(Y\), \(Z\), \(XYZ\)\Fn{The points \(X\), \(Y\), \(\ldots\), \(Z'\) of \Go{en-fig-MB2_680.52}{Fig. 52} have a different meaning, which comes into play only in \Go{en-NII-s108}{§ 108}.} is one of those generated from it by the axes \(OA\) and \(OM\). Then first of all \(X\), \(Y\), \(Z\) are dodecahedral vertices because \(A\), \(B\), \(C\) are (\Go{en-NII-s96}{§ 96}). Further, since here everything is generated by axes and a figure generated by an axis can always be superposed on the one it is generated from, \(X\) and \(Z\) must be the dodecahedral vertices nearest to \(Y\), just as \(A\) and \(C\) are those nearest to \(B\). And just as the interior angle \(ABC\) (cf. \Go{en-fig-MB2_680.52}{Fig. 52}) lies to the right of someone going from \(A\) through \(B\) to \(C\), the equal interior angle \(XYZ\) must lie to the right of someone going from \(X\) through \(Y\) to \(Z\). Finally, \NFolio{MB2}{684}\(XYZ\) must be a point with the same position relative to \(X\), \(Y\), \(Z\) as \(ABC\) has relative to \(A\), \(B\), \(C\).

Conversely, any figure on the sphere having the properties stated for \(X\), \(Y\), \(Z\), \(XYZ\), say \(J'\), \(D'\), \(E'\), \(J'D'E'\), will be one of those derived from \(A\), \(B\), \(C\), \(ABC\). For since \(J'\) is a dodecahedral vertex and hence \(OJ'\), just like \(OA\), is one of the ternary axes of the system, there must be at least one figure \(X\), \(Y\), \(Z\), \(XYZ\) that has the same position relative to \(OJ'\) as the figure \(A\), \(B\), \(C\), \(ABC\) has relative to \(OA\). But since \(OJ'\) is ternary, there are three such figures, namely
\[J',F,H',J'FH';\quad J',G,B,J'GB;\quad J',D',E',J'D'E'\]
each of which must belong to the system and one of which must be the given figure. In fact it is the third of those named, and therefore \(J'D'E'\) is one of the points generated from \(ABC\), as we set out to prove.

Now there are 60 figures like \(X\), \(Y\), \(Z\), \(XYZ\), since \(X\) can be any of the 20 dodecahedral vertices, and \(Y\) any of the three dodecahedral vertices nearest to vertex \(X\). The two other points \(Z\) and \(XYZ\) are then determined unambiguously by \(X\) and \(Y\).

\emph{Thus the system \(D_1\) generated from an arbitrary point on the sphere by a ternary and a binary axis, with a pentagon as fundamental polygon, comprises 60 points on the sphere that lie symmetrically with respect to 10 ternary and 15 binary axes.}

\SecKey{NII-s98}§ 98. \emph{The 60 points of the system can also be expressed using just the 12 face centers in place of the 20 dodecahedral vertices.} For the moment, for brevity, let us designate each face of the dodecahedral net by just one of its diagonals (cf. \Go{en-fig-MB2_680.52}{Fig. 52} on p. 680), and let the centers of the faces
\[EB,\quad BF,\quad EF,\quad J'H',\quad KD,\quad CG\]
be denoted, respectively, by
\[P,\quad Q,\quad R,\quad S,\quad T,\quad U\]
and the centers of the opposite pentagons of the net,
\[E'B',\quad B'F',\quad E'F',\quad JH,\quad K'D',\quad C'G'\]
respectively, by
\[P',\quad Q',\quad R',\quad S',\quad T',\quad U'.\]
Now imagine that to the starting figure \(A\), \(B\), \(C\), \(ABC\) we also add the centers \(P\), \(Q\), \(R\) of the three pentagons \NFolio{MB2}{685}meeting at the first vertex named in the figure. Let us put first the center \(P\), lying to the right of someone going from the first vertex \(A\) to the second \(B\), and then the vertex \(Q\) on the left, so that the sense of triangle \(PQR\) is to the left. Then to any other of the 60 figures, such as \(J'\), \(D'\), \(E'\), \(J'D'E'\), we must also add the three face centers \(T'\), \(S\), \(Q\). Of these, \(T'\) and \(S\) are the first on the right and left along the path from \(J'\) to \(D'\), while \(Q\) together with \(T'\) and \(S\) encloses the vertex \(J'\).

Conversely, given any three face centers like \(T'\), \(S\), \(Q\) whose pentagons share one of the 20 dodecahedral vertices, \(J'\), and whose sense is to the left, we can specify one and only one of the 60 figures \(J'\), \(D'\), \(E'\), \(J'D'E'\) determined by three dodecahedral vertices that, in combination with \(T'\), \(S\), \(Q\), is equal and similar to the figure \(A\), \(B\), \(C\), \(ABC\), \(P\), \(Q\), \(R\), and therefore belongs to the system. For the first point of that figure we take the dodecahedral vertex \(J'\) enclosed by \(T'\), \(S\), \(Q\). For the second we take the endpoint \(D'\) of the dodecahedral edge that issues from \(J'\) and lies between \(T'\) and \(S\). The third point \(E'\) is then the nearest dodecahedral vertex to the right of someone going from \(J'\) to \(D'\).

Consequently the number of figures \(T'\), \(S\), \(Q\), etc., generated from the figure \(P\), \(Q\), \(R\) is the same as the number of figures \(J'\), \(D'\), \(E'\), etc., generated from \(A\), \(B\), \(C\). Further, since the point \(J'D'E'\) has the same position relative to \(J'\), \(D'\), \(E'\) as \(ABC\) has relative to \(A\), \(B\), \(C\), the former point will also have the same position relative to \(T'\), \(S\), \(Q\) as the latter has relative to \(P\), \(Q\), \(R\). If we therefore denote the latter point by \(PQR\), the former will be expressed by \(T'SQ\).

Thus every point generated from \(PQR\), like \(PQR\) itself, is to be expressed by the centers of three pentagons that share a dodecahedral vertex. These centers are to be put in an order such that the triangle also expressed by them has the same sense as triangle \(PQR\). Conversely, all points that can be expressed in this way belong to the system of points generated from \(PQR\) by the axes \(OA\) and \(OM\). Their number, counting \(PQR\) itself, is therefore 60.

\SecKey{NII-s99}§ 99. Finally, the system \(D_1\) expressed by the face centers \(P\), \(Q\), \(\ldots\), \(U'\) can also be derived directly, by working out the equations representing the symmetric arrangement of the face centers with respect to the ternary axis \(OA\) and the binary axis \(OM\).

\NFolio{MB2}{686}Since the great circle drawn through a vertex and the center of a regular spherical pentagon bisects the angle at the vertex and bisects the opposite side at right angles, the points
\[S,\quad F,\quad A,\quad P,\quad S',\quad F',\quad A',\quad P'\]
likewise
\[T,\quad E,\quad A,\quad Q,\quad T',\quad E',\quad A',\quad Q'\]
and
\[U,\quad B,\quad A,\quad R,\quad U',\quad B',\quad A',\quad R'\]
lie on great circles. Next, these three sequences of points are equal and similar, since
\[\begin{array}{l} SF=TE=UB, \\ FA=EA=BA, \\ AP=AQ=AR, \\ \hdotsfor{1} \\ \hdotsfor{1} \end{array}\]
Now \(F\), \(E\), \(B\) form a symmetric ternion with respect to the axis \(OA\), so the points
\[S,T,U;\quad P,Q,R;\quad S',T',U';\quad P',Q',R'\]
likewise form symmetric ternions of the same sense. Thus for the ternary basis \(OA\) we have the following equation among the centers of the 12 pentagons of the dodecahedral net.
\[\EqKey{en-eq-2555-IS}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&QRPTUSQ'R'P'T'U'S'. \end{aligned}\tag{I*}\]

Further, since \(U\), \(B\), \(M\), \(A\), \(R\) lie in that order on a great circle and \(MBU=MAR\), the points \(U\) and \(R\) correspond with respect to the binary axis \(OM\), as do their antipodes \(U'\) and \(R'\). Further, \(P\) and \(Q\), and thus also \(P'\) and \(Q'\), lie symmetrically with respect to \(OM\), because \(PQ\) and \(AB\) bisect each other at right angles at \(M\). Next we have
\[MAFS=MBCS'\]
because
\[MA=MB,\quad AF=BC,\quad FS=CS'\]
and because the angles satisfy
\[MAF=MBC,\quad AFS=BCS'=180^{\circ}\]
and the interior angles \(MAF\) and \(MBC\) lie in the same position for someone following the paths \(MAFS\) and \(MBCS'\) on the sphere. Thus just as the points \(A\) and \(B\) \NFolio{MB2}{687}correspond with respect to \(OM\), so \(S\) and \(S'\) correspond with respect to the same axis. In the same way it can be shown that \(T\) and \(T'\) also lie symmetrically with respect to \(OM\). Thus with respect to the binary basis \(OM\), the equation among the face centers \(P\), \(Q\), \(\ldots\) \(U'\) is
\[\EqKey{en-eq-2556-IIS}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&QPUS'T'RQ'P'U'STR'. \end{aligned}\tag{II*}\]
If now, as before, we express any point on the sphere by \(PQR\), the equations \Go{en-eq-2555-IS}{(I*)} and \Go{en-eq-2556-IIS}{(II*)} we have just developed give the following system of points. Here, again as in \Go{en-NII-s80}{§ 80}, each set of three cyclic ternions \(XYZ\), \(YZX\), \(ZXY\) is expressed together by the symbol \([XYZ]\).
\[\begin{gathered} D_1= \\{} [PQR]\,[RQS]\,[SQT']\,[PRT]\,[QPU] \\{} [UPS']\,[US'R']\,[UR'T']\,[QUT']\,[PTS'] \\{} [P'R'Q']\,[R'S'Q']\,[S'TQ']\,[P'T'R']\,[Q'U'P'] \\{} [U'SP']\,[U'RS]\,[U'TR]\,[Q'TU']\,[P'ST']. \end{gathered}\]
The system of 60 points written out here in extenso is the same one that we could have derived at once from \Go{en-fig-MB2_680.52}{Fig. 52} by the results of \Go{en-NII-s98}{§ 98}.

Finally, it is easy to see the following properties concerning the positions on the sphere of the 60 points of system \(D_1\), which \Go{en-fig-MB2_688.53}{Fig. 53} (next page) shows in stereographic projection.

\emph{In each of the 20 regular triangles into which the sphere is divided by the great circles joining the face centers \(P\), \(Q\), \(\ldots\), \(U'\), there lie three of the 60 points of \(D_1\). They in turn form a regular triangle having the same sense and the same center as the triangle of points \(P\), \(Q\), \(\ldots\), \(U'\) that contains them. In each face of the dodecahedral net itself there lie five points of \(D_1\), forming a regular pentagon concentric with that face. Any two faces of the net can be superposed together with the five points of the system each contains.}

\SecKey{NII-s100}§ 100. Let us now replace the binary axis \(OM\), which together with the ternary axis generates the system \(D_1\) considered in \Go{en-NII-s95}{§§ 95}--\Go{en-NII-s99}{99}, by the \Sp{plane serving as a basis} that bisects the side \(AB\) of the fundamental figure at right angles (cf. \Go{en-fig-MB2_680.52}{Fig. 52} again). We turn, therefore, to the symmetric point system \(D_2\) that arises from an arbitrary point on the sphere through a ternary axis and a plane as bases, with a pentagon \NFolio{MB2}{688}as fundamental figure.

\Figs{\OneFig{MB2_688.53}{53}}
\emph{First let us note that the system \(D_1\) of 60 points found above also arises if we choose the two ternary axes \(OA\) and \(OB\) as bases.} For first, as follows from the considerations in \Go{en-NII-s69}{§ 69}, from \(OA\) and \(OB\) and by means of them we generate all eight of the other ternary axes \(OC\), \(OD\), \(\ldots\), \(OK\), and consequently from the dodecahedral vertex \(A\) all of the other 19 vertices of the net and no others. But from this it follows, just as was shown in \Go{en-NII-s97}{§ 97}, that from the point \(ABC\) there arises a system of 60 points whose designations are identical with those found there.

So the same 60 points must arise from \(ABC\) if we choose as generating bases the ternary axis \(OA\) and the plane \(\mu\) that \NFolio{MB2}{689}passes through \(O\) and bisects \(AB\) at \(M\). For \(\mu\) generates from \(OA\) the ternary axis \(OB\). Yet to those 60 points more are added. The 20 dodecahedral vertices lie symmetrically in pairs with respect to \(\mu\). To determine, for example, the point that corresponds to vertex \(D'\) with respect to \(\mu\), we can follow the path \(MAFH'C'D'\) along edges from \(M\), to which the path \(MBGK'E'D'\) corresponds. For this generation is by a plane, and by \Go{en-NII-s25}{§ 25}, \(d\), two figures that lie symmetrically with respect to a plane are equal and similar but of opposite senses. Hence each interior angle of \(120^{\circ}\) on the right of one path must correspond to an equal interior angle on the left of the other. Thus with respect to \(\mu\) the points \(F\) and \(G\), \(H'\) and \(K'\), \(C'\) and \(E'\) lie symmetrically, while \(D'\) corresponds to itself and must therefore be a point of the plane \(\mu\). If we find the corresponding point for each vertex of the net in the same way, \emph{we get the equation}
\[\EqKey{en-eq-2562-III}\begin{aligned} &ABCDEFGHJKA'B'C'D'E'F'G'H'J'K' \\ ={}&BAEDCGFKJHB'A'E'D'C'G'F'K'J'H', \end{aligned}\tag{III}\]
\emph{representing the symmetric arrangement of the vertices of the dodecahedral net with respect to the plane \(\mu\) serving as a basis.}

Thus all figures generated from \(A\), \(B\), \(C\) alternately by \(OA\) and \(\mu\) will consist of three dodecahedral vertices. Since all these figures are equal and similar to the figure \(A\), \(B\), \(C\), the two outer points are two of the dodecahedral vertices nearest to the middle one. The only difference is that a figure is congruent with the one from which it immediately arose when \(OA\) was the generating basis, and fails to be congruent when \(\mu\) was.

All the figures generated therefore consist of dodecahedral vertices and are congruent either with \(A\), \(B\), \(C\) or with \(C\), \(B\), \(A\). That every figure we can list of either kind is actually generated follows from the presence of a single one of each kind, by the argument already used in \Go{en-NII-s97}{§ 97} that the system with respect to one of the generated bases is equal and similar to the system with respect to the basis given directly (\Go{en-NII-s39}{§ 39}).

Now, as we know, there are 60 figures of the kind \(A\), \(B\), \(C\), and thus also 60 figures of the kind \(C\), \(B\), \(A\), since the latter arise from the former by reversing the order of the letters. So the whole system generated from \(A\), \(B\), \(C\) consists of 120 figures, and in the same way the symmetric point system \(D_2\) generated by the bases \(OA\) and \(\mu\) from an arbitrarily \NFolio{MB2}{690}chosen point denoted by \(ABC\) will contain 120 points. This system, just like \(D_1\), has the 10 lines joining opposite vertices of the net as ternary axes, while the 15 binary axes of \(D_1\) are now replaced by the 15 planes serving as bases that bisect the opposite edges of the net at right angles. We can therefore state the following proposition.

\emph{The system \(D_2\) generated from an arbitrary point on the sphere by a ternary axis and a plane serving as a basis, with a pentagon as fundamental figure, comprises 120 points on the sphere, arranged symmetrically with respect to 10 ternary axes and 15 planes serving as bases.}

We may add the following observation here.

Since a spherical triangle and its antipodal triangle are not congruent, no two points of system \(D_1\) can be antipodes of each other. For all the triangles represented by the expressions for points of \(D_1\) are congruent. In the system \(D_2\), on the other hand, every point, say \(ABC\), must occur together with its antipode, \(A'B'C'\). For since triangle \(A'B'C'\) is not congruent with \(ABC\), \(C'B'A'\), the reversal of \(A'B'C'\), is congruent with \(ABC\) and hence, taken as an expression for a point, is included in system \(D_1\) of 60 points. Hence \(A'B'C'\), the reversal of \(C'B'A'\), must be contained in system \(D_2\) of 120 points. So we can also think of system \(D_2\) as consisting of system \(D_1\) and the antipodes of its 60 points. \emph{System \(D_2\) can therefore also be thought of as arising from three bases, namely the ternary axis \(OA\), the binary axis \(OM\) (or the ternary axis \(OB\)), and the point \(O\), the center of the sphere, serving as a basis.}

\SecKey{NII-s101}§ 101. What was said above of the figures and points generated from the figure \(A\), \(B\), \(C\) and the point \(ABC\) applies word for word to those generated from \(P\), \(Q\), \(R\) and \(PQR\), because the 12 points \(P\), \(Q\), \(\ldots\), \(U'\) lie symmetrically with respect both to \(OA\) and to the plane \(\mu\). For with respect to \(\mu\) every dodecahedral vertex corresponds to a dodecahedral vertex. So to every pentagon of the net formed by five dodecahedral vertices there corresponds another such pentagon, and to the center of the first the center of the second. Hence from equation \Go{en-eq-2562-III}{(III)} of \Go{en-NII-s100}{§ 100}, representing the symmetric arrangement of the vertices of the \NFolio{MB2}{691}dodecahedral net with respect to the plane \(\mu\), we can immediately derive equation \Go{en-eq-2569-IIIS}{(III*)}, which gives the point corresponding to each of the centers \(P\), \(Q\), \(\ldots\), \(U'\) with respect to \(\mu\), namely
\[\EqKey{en-eq-2569-IIIS}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&PQUT'S'RP'Q'U'TSR'. \end{aligned}\tag{III*}\]
From this equation and the equation for the ternary axis \(OA\) (\Go{en-NII-s99}{§ 99})
\[\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&QRPTUSQ'R'P'T'U'S' \end{aligned}\tag{I*}\]
follow the expressions below for the 120 points of \(D_2\). Every six of them, namely the points \([XYZ]\) and \([ZYX]\), are grouped \NFolio{MB2}{692}in the same way as in \Go{en-NII-s80}{§ 80} under the symbol \(\{XYZ\}\).
\[\begin{gathered} D_2= \\ \{PQR\}\,\{RQS\}\,\{SQT'\}\,\{PRT\}\,\{QPU\} \\ \{UPS'\}\,\{US'R'\}\,\{UR'T'\}\,\{QUT'\}\,\{PTS'\} \\ \{P'R'Q'\}\,\{Q'R'S'\}\,\{S'TQ'\}\,\{P'T'R'\}\,\{Q'U'P'\} \\ \{U'SP'\}\,\{U'RS\}\,\{U'TR\}\,\{Q'TU'\}\,\{P'ST'\}. \end{gathered}\]

\Figs{\OneFig{MB2_691.54}{54}}
\Go{en-fig-MB2_691.54}{Fig. 54} (previous page) shows the point system \(D_2\) in stereographic projection.

\emph{Thus each spherical triangle also represented by the expressions for the points encloses six points of \(D_2\). As is easy to see, alternate sides of the hexagon they form are equal to one another. The first, third, and fifth, as well as the second, fourth, and sixth, are parallel to the sides of that triangle, whose center is also the center of the circle that can be drawn through the six points of \(D_2\). In each face of the dodecahedral net there are ten points of \(D_2\), and their decagon has the same properties with respect to that face as the hexagon just considered has with respect to its enclosing triangle.}

\ShortRule
\Head{\HeadMark{NII-h2574}{XVII. Symmetric Figures Arising from the Icosahedron}XVII. Symmetric Figures Arising from the Icosahedron}
\SecKey{NII-s102}§ 102. It remains to examine the nets and figures for which (\Go{en-NII-s71}{§ 71}) \(m=3\) and \(n=5\), and which therefore, with a \Sp{triangle as fundamental polygon, arise from a quinary axis and a binary axis or a plane serving as a basis}. Such a net must therefore consist of regular triangles whose angles \(=72^{\circ}\). These triangles are formed in the dodecahedral net made of regular pentagons (cf. \Go{en-fig-MB2_680.52}{Fig. 52} on p. 680) by the centers, such as \(P\), \(Q\), \(R\), of every three pentagons meeting at a vertex. For triangle \(PQR\) is plainly equilateral and therefore equiangular. And since around \(P\) there lie, besides \(PQR\), four other triangles \(PRT\), \(PTS'\), \(PS'U\), \(PUQ\) equal and similar to it, each of their angles \(=72^{\circ}\). There are 20 of these triangles in all, the same as the number of vertices of the dodecahedron, because its vertices are identical with the centers \NFolio{MB2}{693}of the triangles. Finally, the net formed by the 20 triangles is closed, since each side of each triangle is also the side of another of the triangles. The 12 points \(P\), \(Q\), \(\ldots\), \(U'\) lie on the sphere as the vertices of a regular icosahedron inscribed in it.

\SecKey{NII-s103}§ 103. Each of the 12 points \(P\), \(Q\), \(\ldots\), \(U'\) is an endpoint of a quinary axis. But since (\Go{en-NII-s95}{§ 95}) the antipode of each is also among them, the number of quinary axes reduces to six. To see the symmetric arrangement of the vertices of the icosahedral net about one of the quinary axes, say \(PP'\), observe that about \(P\) the five points \(Q\), \(R\), \(T\), \(S'\), \(U\), and hence about \(P'\) their antipodes \(Q'\), \(R'\), \(T'\), \(S\), \(U'\), lie symmetrically. Thus with respect to the \Sp{quinary axis} \(PP'\) the equation
\[\begin{aligned} &PQRTS'UP'Q'R'T'SU' \\ ={}&PRTS'UQP'R'T'SU'Q' \end{aligned}\]
or
\[\EqKey{en-eq-2576-I}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&PRTU'S'QP'R'T'USQ' \end{aligned}\tag{I}\]
holds.

To the quinary axis \(PP'\) let us again add, to begin with, a \Sp{binary axis}, taking the one that passes through \(O\) and bisects the line \(PQ\). Now since it is identical with the binary axis that joins \(O\) to the midpoint \(M\) of the dodecahedral edge \(AB\) (cf. \Go{en-fig-MB2_680.52}{Fig. 52} on p. 680), equation \Go{en-eq-2556-IIS}{(II*)} of \Go{en-NII-s99}{§ 99} for that axis, namely
\[\EqKey{en-eq-2577-II}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&QPUS'T'RQ'P'U'STR', \end{aligned}\tag{II}\]
also holds for the binary axis \(OM\) of the icosahedral net.

If, once again, \(PQR\) denotes an arbitrary point on the sphere, we can develop a system of points from it by applying equations \Go{en-eq-2576-I}{(I)} and \Go{en-eq-2577-II}{(II)} alternately. Let it be denoted by \(I_1\). By actually carrying out the calculation we would see \emph{that this system \(I_1\) comprises 60 points and is identical with the system \(D_1\)} (\Go{en-NII-s99}{§ 99}) \emph{arising from the dodecahedral net.}

\SecKey{NII-s104}§ 104. This identity of systems \(D_1\) and \(I_1\) can be shown as follows without needing equations \Go{en-eq-2576-I}{(I)} and \Go{en-eq-2577-II}{(II)}.

\NFolio{MB2}{694}All the figures derived from \(PQR\) alternately by the axes \(OP\) and \(OM\) are congruent (\Go{en-NII-s25}{§ 25}, \(d\)). So first they must consist of three points of the sequence \(P\), \(Q\), \(\ldots\), \(U'\) that are nearest to one another on the sphere, and no others, since from each of the three points \(P\), \(Q\), \(R\) the axes \(OP\) and \(OM\) generate the other 11 in each case. Second, because they can be superposed, all the derived figures must have the same sense as \(PQR\). Now if we join every three nearest points of the 12 by great circles, the sphere is divided into 20 equal and similar triangles, one of which is \(PQR\) itself. Since each of these triangles gives three figures of the same sense (\(PQR\) gives, for example, \(PQR\), \(QRP\), \(RPQ\)), 60 figures in all are possible. They are possible, and for \(I_1\) to be symmetric they must actually be present. Indeed, the axis \(OP\) generates from \(PQR\) exactly four more figures whose expressions begin with \(P\), namely \(PRT\), \(PTS'\), \(PS'U\), \(PUQ\). Now each of the 12 points \(P\), \(Q\), \(\ldots\), \(U'\) determines a quinary axis, and the system \(I_1\) must have the same position about each of these axes as it has about the axis \(OP\). So none of the figures whose expressions begin with one of these points, say \(S\), can be missing. For they are the five that have the same position with respect to axis \(OS\) as the five beginning with \(P\) have with respect to axis \(OP\).

From this we see the identity of system \(D_1\) with system \(I_1\) at once. For by \Go{en-NII-s98}{§ 98} each point of the former can be expressed by the centers of three pentagons of the dodecahedral net that share a vertex, in an order that gives the same sense to the triangles they express. And every three such face centers are identical with three mutually neighboring vertices of the icosahedral net.

This proof of identity can also be given in analytic form with the help of equations \Go{en-eq-2555-IS}{(I*)} and \Go{en-eq-2556-IIS}{(II*)} of \Go{en-NII-s99}{§ 99}. For system \(D_1\), the relations
\[\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&QRPTUSQ'R'P'T'U'S', \end{aligned}\tag{I*}\]
\[\EqKey{en-eq-2582-IIS}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&QPUS'T'RQ'P'U'STR', \end{aligned}\tag{II*}\]
hold among the centers \(P\), \(Q\), \(R\), \(\ldots\), \(U'\) of the faces of the dodecahedral net. From them there follows immediately the new equation \NFolio{MB2}{695}\[\begin{aligned} &QRPTUSQ'R'P'T'U'S' \\ ={}&QPUS'T'RQ'P'U'STR', \end{aligned}\]
or, in cyclic order,
\[\EqKey{en-eq-2582-III}\begin{aligned} &QQ'RPUT'SR'P'U'TS' \\ ={}&QQ'PUT'SRP'U'TS'R' \end{aligned}\tag{III}\]
This equation \Go{en-eq-2582-III}{(III)} represents the symmetric positions of the vertices \(P\), \(Q\), \(\ldots\), \(U'\) of the icosahedron with respect to the quinary axis \(QQ'\), since \(RPUT'S\) and \(R'P'U'TS'\) are two regular pentagons with the common axis \(QQ'\). Now equation \Go{en-eq-2582-IIS}{(II*)} is identical with equation \Go{en-eq-2577-II}{(II)} of \Go{en-NII-s103}{§ 103}, which expresses the symmetric arrangement of the icosahedral vertices about the binary axis \(OM\) that bisects the icosahedral edge \(QP\) at right angles. So \Go{en-eq-2582-III}{(III)} and \Go{en-eq-2577-II}{(II)} yield the same system \(I_1\) that can be derived from \Go{en-eq-2576-I}{(I)} and \Go{en-eq-2577-II}{(II)} in \Go{en-NII-s103}{§ 103}.

\emph{Thus the point system \(D_1=I_1\) comprises 60 points of the sphere lying in the faces of a dodecahedral net and an icosahedral net whose vertices are the face centers of the former. They are arranged symmetrically about 6 quinary axes, the lines joining the centers of opposite faces of the dodecahedron or the opposite vertices of the icosahedron, further about 10 ternary axes, the lines joining the opposite vertices of the dodecahedron or the centers of opposite faces of the icosahedron, and about 15 binary axes, the lines joining the midpoints of opposite edges of the dodecahedron or the icosahedron.}

\SecKey{NII-s105}§ 105. Just as by \Go{en-NII-s100}{§ 100} the system \(D_1\) arises from an arbitrary point on the sphere through the two ternary bases \(OA\) and \(OB\), so here we find that the system \(I_1\) can also be obtained by choosing \(OP\) and \(OQ\), two neighboring quinary axes, as starting bases. We could also take \(OA\) and \(OP\) as starting bases, since \(OA\) generates from \(OP\) the quinary axis \(OQ\), or, what comes to the same thing, \(OP\) generates the basis \(OB\) from \(OA\).

\emph{But as starting bases for constructing the point system \(D_1=I_1\) we can also choose three of the 15 binary axes that do not lie in a plane.} Let these be three neighboring binary axes, specifically ones that bisect the edges of an icosahedral triangle, say \(PQR\), at the points \(L\), \(M\), \(N\). The symmetric positions of the points \(P\), \(Q\), \(\ldots\), \(U'\) with respect to these axes, which we will denote briefly by \(L\), \(M\), \(N\), are expressed by the following equations. \NFolio{MB2}{696}\[\EqKey{en-eq-2585-lambda}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&QPUS'T'RQ'P'U'STR', \end{aligned}\tag{\(\lambda\)}\]
\[\EqKey{en-eq-2585-mu}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&SRQPT'U'S'R'Q'P'TU, \end{aligned}\tag{\(\mu\)}\]
\[\EqKey{en-eq-2585-nu}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&RTPS'QU'R'T'P'SQ'U. \end{aligned}\tag{\(\nu\)}\]
These equations show directly that the axes \(L\), \(M\), \(N\) generate from any of the twelve points \(P\), \(Q\), \(\ldots\), \(U'\) only points among those same twelve, and that from each they generate every other one. For example, starting from \(P\) and applying \(L\) and \(M\) alternately, we get the sequence of points \(P\), \(Q\), \(R\), \(U\), \(U'\), \(R'\), \(Q'\), \(P'\), \(S'\), \(S\), \(P\), and from \(Q\) and \(Q'\) by \(N\) we get \(T\) and \(T'\), respectively. Every figure derivable from \(PQ\) is therefore of the form \(XY\), where \(X\) and \(Y\), like \(P\) and \(Q\), denote two nearest vertices of the icosahedral net, and where, if \(PQ\) denotes the midpoint of edge \(PQ\), \(XY\) likewise denotes the midpoint of edge \(XY\). In particular, we can derive the figures \(PR\), \(PT\), \(PS'\), \(PU\) from \(PQ\). For if we follow the bases \(L\), \(M\), \(N\) by \(L\), \(M\), \(N\) again, and continue repeating them, equations \Go{en-eq-2585-lambda}{(\(\lambda\))}, \Go{en-eq-2585-mu}{(\(\mu\))}, \Go{en-eq-2585-nu}{(\(\nu\))} give from \(PQ\) the 15 figures
\[\begin{gathered} PQ, QP, RS, PS', QS, RP, PR, QU, \\ RU', PU, QR, RQ, PT, QT', RT, \end{gathered}\]
which include the four just named. From \(PQ\), however, the bases \(L\), \(M\), \(N\) can be used to derive not only these figures but any figure \(XY\) formed by two nearest vertices \(X\) and \(Y\) of the icosahedral net. For, as shown above, by taking the bases \(L\), \(M\), \(N\) in a certain sequence, which we will denote briefly by \([L,M,N]\), it is always possible to go from \(P\) to \(X\). If this takes us from \(Q\) to \(Z\) instead of \(Y\), then \(Z\), like \(Y\), is one of the points \(P\), \(Q\), \(\ldots\), \(U'\) nearest to \(X\). Hence, since in addition to \(Q\) the points \(R\), \(T\), \(S'\), \(U\) are immediate neighbors of \(P\), one of the figures \(PQR\), \(PQT\), \(PQS'\), \(PQU\) will be equal and similar to \(XZY\) and similarly placed. Let \(PQU\) be that figure. Then by the nature of binary axes, which generate figures that are equal and similar and also similarly placed, from \(PQU\) by \([L,M,N]\) we get \(XZY\), and thus from \(PU\) by \([L,M,N]\) we get \(XY\). But, by the above, there is a certain sequence \NFolio{MB2}{697}of \(L\), \(M\), \(N\), which we will indicate by \((L,M,N)\), that takes us from \(PQ\) to \(PU\). So from \(PQ\) the figure \(XY\) is generated by the sequence of bases \(L\), \(M\), \(N\) made up of \((L,M,N)\) followed by \([L,M,N]\). Now if \(Z\) denotes the one of the twelve points \(P\), \(Q\), \(\ldots\), \(U'\) that has the same position with respect to \(X\) and \(Y\) as \(R\) has with respect to \(P\) and \(Q\), the sequence \((L,M,N)\) \([L,M,N]\) will give from \(PQR\) the figure \(XYZ\). But there are 60 figures like \(XYZ\); hence, etc.

\SecKey{NII-s106}§ 106. In deriving system \(I_1\) we had as generating bases the quinary axis \(OP\) and the binary axis \(OM\) that meets the side \(PQ\) of the fundamental triangle \(PQR\) at its midpoint. Let us now replace the latter by the plane \(\nu\) that cuts \(PQ\) at right angles at \(M\) and try to work out the symmetric point system \(I_2\) arising from these two bases. By \(\nu\) the quinary axis \(OQ\) is generated from \(OP\). Through these two quinary axes the other ten vertices \(R\), \(\ldots\), \(U'\) of the icosahedral net are generated from \(P\) and \(Q\), and with them the system \(I_1\) from the arbitrarily chosen point \(PQR\) (\Go{en-NII-s105}{§ 105}). Now \(I_1\) is identical with \(D_1\), and the plane \(\nu\) that contains the dodecahedral edge \(AB\) perpendicularly bisects the dodecahedral edges \(KH'\) and \(K'H\). Thus by the reasoning in \Go{en-NII-s100}{§ 100} the system of 60 points is doubled. This adds the 60 points generated by \(OP\) and \(OQ\) from \(RQP\), or, what comes to the same thing, the 60 antipodes of the points contained in \(I_1=D_1\).

\emph{The system \(I_2\) is therefore identical with the system \(D_2\) and comprises 120 points in the faces of a dodecahedral net and the icosahedral net inscribed in it. They lie symmetrically with respect to the same 6 quinary, 10 ternary, and 15 binary axes as the points of the system \(I_1=D_1\)} (\Go{en-NII-s104}{§ 104}), \emph{and also with respect to 15 planes serving as bases that bisect the opposite edges of the dodecahedron or icosahedron at right angles, and with respect to one point serving as a basis, the center of the sphere.}

The identity of systems \(I_2\) and \(D_2\) can also be shown analytically as follows. The expressions for the points of system \(D_2\) arise from \(PQR\) by the equations (\Go{en-NII-s101}{§ 101})
\[\EqKey{en-eq-2588-IS}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&QRPTUSQ'R'P'T'U'S', \end{aligned}\tag{I*}\]
\[\EqKey{en-eq-2588-IIIS}\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&PQUT'S'RP'Q'U'TSR'. \end{aligned}\tag{III*}\]
\NFolio{MB2}{698}If we give equation \Go{en-eq-2588-IS}{(I*)} the form
\[\begin{aligned} &PRQSUTP'R'Q'S'U'T' \\ ={}&RQPUTSR'Q'P'U'T'S' \end{aligned}\]
and rewrite \Go{en-eq-2588-IIIS}{(III*)} as
\[\begin{aligned} &PRQSUTP'R'Q'S'U'T' \\ ={}&PUQT'RS'P'U'Q'TR'S, \end{aligned}\]
these last two equations give immediately
\[\begin{aligned} &RQPUTSR'Q'P'U'T'S' \\ ={}&PUQT'RS'P'U'Q'TR'S. \end{aligned}\]
Now we can also write this equation as
\[\begin{aligned} &PUQT'RS'P'U'Q'TR'S \\ ={}&QT'UR'PSQ'TU'RP'S'; \end{aligned}\]
so the last two relations give
\[\begin{aligned} &RQPUTSR'Q'P'U'T'S' \\ ={}&QT'UR'PSQ'TU'RP'S', \end{aligned}\]
or, in cyclic order,
\[\EqKey{en-eq-2588-IVS}\begin{aligned} &PUR'Q'TP'U'RQT'SS' \\ ={}&UR'Q'TPU'RQT'P'SS'. \end{aligned}\tag{IV*}\]
But this is the equation for the quinary axis \(SS'\). And since \Go{en-eq-2588-IIIS}{(III*)} concerns the plane \(OPQ\) that bisects edge \(ST'\) of the icosahedron at right angles, the same system \(I_2\) must arise from \(PQR\) by \Go{en-eq-2588-IVS}{(IV*)} and \Go{en-eq-2588-IIIS}{(III*)} as through the quinary axis \(OP\) and the plane \(OAB\) serving as a basis that cuts edge \(PQ\) at right angles at its midpoint.

\SecKey{NII-s107}§ 107. \emph{Like \(I_1\)} (\Go{en-NII-s105}{§ 105}), \emph{the system \(I_2\) can also be developed from three binary bases, namely three of the 15 planes serving as bases}. We choose the planes \(OPQ\), \(OQR\), \(ORP\) (cf. \Go{en-fig-MB2_680.52}{Fig. 52} on p. 680 again) and denote them briefly by \(\varphi\), \(\chi\), \(\psi\). The equations of the same names,
\[\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&PQUT'S'RP'Q'U'TSR', \end{aligned}\tag{\(\varphi\)}\]
\[\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&SQRPU'T'S'Q'R'P'UT, \end{aligned}\tag{\(\chi\)}\]
\[\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&PTRU'QS'P'T'R'UQ'S \end{aligned}\tag{\(\psi\)}\]
show first that the twelve points \(P\), \(Q\), \(\ldots\), \(U'\) lie symmetrically with respect to each of these planes. Accordingly, from \(P\) there can be generated no \NFolio{MB2}{699}point other than one of the twelve points \(P\), \(Q\), \(\ldots\), \(U'\), and each of them does arise from \(P\), as the following scheme shows.
\[\begin{gathered} P\chi S\varphi T'\chi U\varphi R, \\ P\chi S\psi U'\chi T\psi Q, \\ T\varphi S'\chi P', \\ T'\psi Q', \\ U'\varphi R', \end{gathered}\]
Here the basis written between any two points indicates that it generates the point immediately following it from the one immediately preceding it. Now besides the figure \(PQR\) there are nine others equal and similar to it, only some of the same sense, whose expressions begin with \(P\). They can all be developed from \(PQR\) through \(\varphi\) and \(\psi\) as follows.
\[\begin{gathered} PQR\psi PTR\varphi PS'U\psi PUS'\varphi PRT \\ PRT\psi PRQ\varphi PUQ\psi PS'T\varphi PTS' \\ PTS'\psi PQU\varphi PQR. \end{gathered}\]
But we can also derive from \(PQR\) any figure \(XYZ\) equal and similar to the figure \(PQR\), even if it is of opposite sense, where \(X\), \(Y\), \(Z\) denote three of the twelve points \(P\), \(Q\), \(\ldots\), \(U'\). If \(X\) is identical with \(P\), this follows directly from what precedes. But if \(X\) differs from \(P\), let \([\varphi,\chi,\psi]\) denote the sequence of bases that, as above, takes us from \(P\) to \(X\). The reverse sequence of bases then takes us from \(X\) to \(P\), and hence from \(XYZ\) to, say, \(PS'T\), a figure equal and similar to \(XYZ\) or \(PQR\). Thus the original sequence \([\varphi,\chi,\psi]\) must take us from \(PS'T\) to \(XYZ\). So if \((\varphi,\chi,\psi)\) is the sequence of bases by which \(PS'T\) is generated from \(PQR\), the combined sequence \((\varphi,\chi,\psi)\) followed by \([\varphi,\chi,\psi]\) takes us from \(PQR\) to \(XYZ\). Now the icosahedron is bounded by 20 triangles, and the three vertices of each can be arranged in six different ways into a figure like \(XYZ\). Thus \(PQR\) and all the combinations derivable from it by \(\varphi\), \(\chi\), \(\psi\) form a system of 120 figures, and so on.

\ShortRule
\NFolio{MB2}{700}\Head{\HeadMark{NII-h2591}{XVIII. Determination of the Coordinates of the Seven Symmetric Point Systems Derivable from the Regular Polyhedra}XVIII. Determination of the Coordinates of the Seven Symmetric Point Systems Derivable from the Regular Polyhedra}
\SecKey{NII-s108}§ 108. As was shown in \Go{en-NII-s92}{§ 92}, the points of each of the \Sp{first five systems} \(T_1\), \(T_2\), \(H_1=O_1\), \(H_2\), \(O_2\) can be expressed symbolically by the six points \(X\), \(X'\), \(Y\), \(Y'\), \(Z\), \(Z'\) at which three mutually perpendicular diameters of the sphere meet its surface. These diameters are identical with the three binary axes of \(T_1\), \(T_2\), \(H_2\) and the three quaternary axes of \(H_1=O_1\) and \(O_2\). We take them as coordinate axes too, and assign to an arbitrary point of those systems, say the point \(XYZ\), the coordinates \(x\), \(y\), \(z\). \emph{The problem is to express the coordinates of the other points in terms of \(x\), \(y\), \(z\).}

Take, for example, the point \(YZX\). It has the same position with respect to axes \(Y\), \(Z\), \(X\) as \(XYZ\) has with respect to axes \(X\), \(Y\), \(Z\). Thus \(x\), \(y\), \(z\) are also the coordinates of \(YZX\) with respect to axes \(Y\), \(Z\), \(X\). In other words, \(z\), \(x\), \(y\) are the coordinates of \(YZX\) with respect to axes \(X\), \(Y\), \(Z\). In the same way we find for the point \(ZXY\) the coordinates \(y\), \(z\), \(x\).

Let us also determine the coordinates of a point whose expression is made up in part of primed letters, say the point \(Z'XY'\). Its coordinates with respect to axes \(Z'\), \(X\), \(Y'\) are \(x\), \(y\), \(z\), so its coordinates with respect to axes \(X\), \(Y'\), \(Z'\) are \(y\), \(z\), \(x\). Thus with respect to \(X\), \(Y\), \(Z\) as axes, its coordinates are \(y\), \(-z\), \(-x\), or, if for brevity we put the minus sign above the letter in question, \(y\), \(\overline{z}\), \(\overline{x}\). \emph{From this we can infer the rule that the first, second, or third coordinate of a point takes the minus sign according to whether \(X\), \(Y\), or \(Z\) is primed in its expression.}

From the above, it is possible to give the coordinates of any of the 48 points at once. For example, the twelve points that make up system \(T_1\) have the following coordinates.
\[\begin{array}{ccclllll} \text{The} & \text{three} & \text{points} & [XYZ] & x,y,z; & z,x,y; & y,z,x; \\ \text{-} & \text{-} & \text{-} & [XY'Z'] & x,\overline{y},\overline{z}; & z,\overline{x},\overline{y}; & y,\overline{z},\overline{x}; \\ \text{-} & \text{-} & \text{-} & [X'YZ'] & \overline{x},y,\overline{z}; & \overline{z},x,\overline{y}; & \overline{y},z,\overline{x}; \\ \text{-} & \text{-} & \text{-} & [X'Y'Z] & \overline{x},\overline{y},z; & \overline{z},\overline{x},y; & \overline{y},\overline{z},x. \end{array}\]

\SecKey{NII-s109}\NFolio{MB2}{701}§ 109. \Sp{To determine the coordinates of the points of systems \(D_1=I_1\) and \(D_2=I_2\)}, let us first define a rectangular coordinate system. To that end, observe (cf. \Go{en-fig-MB2_680.52}{Fig. 52} on p. 680) that \(RS\) is bisected at right angles by \(QU\), \(PT\) by \(RS\), and \(QU\) by \(PT\). If this happens at the points \(X\), \(Y\), \(Z\) indicated in the figure, then \(XYZ\) is a right-angled triangle with sides of a quadrant. Thus \(OX\), \(OY\), \(OZ\) are three axes meeting at right angles, which we will take as coordinate axes. They meet the sphere a second time at \(X'\), \(Y'\), \(Z'\), which lie in \(R'S'\), \(P'T'\), \(Q'U'\), respectively.

Since \(P\) therefore lies in \(YZ\), we can use the spherical algorithm\Fn{Analytische Sphärik, \Go{en-NII-s11}{§ 11}. I (cf. p. 14 of the present volume).} to set
\[\EqKey{en-eq-2597-1}P=aY+bZ.\tag{1}\]
Since the figures \(YPZ\), \(ZQX\), \(XRY\) are equal and similar to one another, from \Go{en-eq-2597-1}{(1)} follows
\[Q=aZ+bX\tag{2}\]
\[R=aX+bY.\tag{3}\]
Further, \(Y\) is the midpoint of \(PT\) and at the same time of \(ZZ'\), since
\[ZY=YZ'=90^{\circ}.\]
Thus
\[YTZ'=YPZ\]
and likewise
\[ZUX'=ZQX,\quad XSY'=XRY.\]
Accordingly,
\[T=aY+bZ'\]
or
\[T=aY-bZ\tag{4}\]
and likewise
\[U=aZ-bX\tag{5}\]
\[S=aX-bY.\tag{6}\]
Finally, we have
\[\begin{aligned} P'&=-P=-aY-bZ, \\ Q'&=-Q=-aZ-bX, \\ R'&=-R=-aX-bY; \end{aligned}\]
and likewise
\[\begin{aligned} T'&=-aY+bZ, \\ U'&=-aZ+bX, \\ S'&=-aX+bY. \end{aligned}\]

\NFolio{MB2}{702}Since \(YZ\), \(ZX\), and \(XY\) are all quadrants, we can see from each of these equations that
\[a^{2}+b^{2}=1\]
and that since, for example, \(P\) lies between \(Y\) and \(Z\), \(a\) and \(b\) are positive. Now the arcs \(QR\) and \(PS\) have a common midpoint \(W\), so we have
\[\begin{aligned} Q+R&=fW, \\ P+S&=gW, \end{aligned}\]
and hence, setting \(\frac{g}{f}=c\),
\[P+S=cQ+cR.\]
Substituting in this equation the values of \(P\), \(Q\), \(R\), \(S\) just found gives
\[aX+(a-b)Y+bZ=(ac+bc)X+bcY+acZ\]
or
\[(a-ac-bc)X+(a-b-bc)Y+(b-ac)Z=0.\]
Since \(X\), \(Y\), \(Z\) do not lie on one great circle, the coefficients of these points must each be zero. Thus
\[\begin{gathered} a-ac-bc=0,\quad a-b-bc=0, \\ b-ac=0, \end{gathered}\]
from which we get
\[c=\frac{b}{a}\]
and
\[1-c-c^{2}=0\]
hence
\[c=\frac{\sqrt{5}-1}{2}.\]
Thus
\[a^{2}c^{2}=b^{2}=1-a^{2}\]
hence
\[a^{2}=\frac{1}{2-c}=\frac{2}{5-\sqrt{5}},\quad b^{2}=1-a^{2}=\frac{3-\sqrt{5}}{5-\sqrt{5}}\]
or
\[a^{2}=\frac{1}{2}\left(1+\frac{1}{\sqrt{5}}\right),\quad b^{2}=\frac{1}{2}\left(1-\frac{1}{\sqrt{5}}\right).\]
At the same time we have by \Go{en-eq-2597-1}{(1)}
\[a=\cos YP,\quad b=\sin YP\]
\NFolio{MB2}{703}and hence
\[c=\frac{b}{a}=\operatorname{tang}YP=\operatorname{ctg}PZ.\]

\SecKey{NII-s110}§ 110. Let \(x\), \(y\), \(z\) be the respective coordinates of point \(PQR\) with respect to the mutually perpendicular axes \(OX\), \(OY\), \(OZ\). First we are to determine the \Sp{coordinates of the four points lying symmetrically with \(PQR\) with respect to the quinary axis \(PP'\)}, namely \(PRT\), \(PTS'\), \(PS'U\), and \(PUQ\).

By our assumption,
\[\EqKey{en-eq-2600-1}PQR=xX+yY+zZ\tag{1}\]
and therefore, since (\Go{en-NII-s109}{§ 109})
\[2aX=R+S,\quad 2aY=P+T,\quad 2aZ=Q+U,\]
we have
\[\EqKey{en-eq-2600-1S}2aPQR=x(R+S)+y(P+T)+z(Q+U).\tag{1*}\]
Now among the twelve points \(P\), \(Q\), \(\ldots\), \(U'\) the following equation holds with respect to the quinary axis \(PP'\) (\Go{en-NII-s103}{§ 103}).
\[\begin{aligned} &PQRSTUP'Q'R'S'T'U' \\ ={}&PRTU'S'QP'R'T'USQ', \end{aligned}\]
Consequently
\[\begin{gathered} PQRSTU=PRTU'S'Q=PTS'Q'UR \\ =PS'UR'QT=PUQT'RS'. \end{gathered}\]
Thus every relation that holds among \(P\), \(Q\), \(R\), \(S\), \(T\), \(U\) must also hold among the points \(P\), \(R\), \(T\), \(U'\), \(S'\), \(Q\), and likewise among \(P\), \(T\), \(S'\), \(Q'\), \(U\), \(R\), and so on. Equation \Go{en-eq-2600-1S}{(1*)} therefore also implies
\[\begin{aligned} 2aPRT&=x(T+U')+y(P+S')+z(R+Q), \\ 2aPTS'&=x(S'+Q')+y(P+U)+z(T+R), \\ 2aPS'U&=x(U+R')+y(P+Q)+z(S'+T), \\ 2aPUQ&=x(Q+T')+y(P+R)+z(U+S'). \end{aligned}\]
Substitute in these equations for the points \(P\), \(Q\), \(\ldots\), \(U'\) their values expressed in terms of \(X\), \(Y\), \(Z\), after replacing \(b\) in these values by \(ac\), that is,
\[\begin{gathered} P=a(Y+cZ),\quad Q=a(Z+cX),\quad R=a(X+cY), \\ \text{etc.}\quad \text{etc.} \end{gathered}.\]
If, for brevity, we write \(d\) for \(1+c\), we then get \NFolio{MB2}{704}\[\begin{aligned} 2PRT&=x(-dZ+cX+Y)+y(dY+cZ-X)+z(dX+cY+Z), \\ 2PTS'&=x(-dX+cY-Z)+y(dZ-cX+Y)+z(dY-cZ+X), \\ 2PS'U&=x(-dX-cY+Z)+y(dZ+cX+Y)+z(dY-cZ-X), \\ 2PUQ&=x(dZ+cX-Y)+y(dY+cZ+X)+z(-dX+cY+Z), \end{aligned}\]
or finally
\[2PRT=(+dz+cx-y)X+(dy+cz+x)Y+(-dx+cy+z)Z\tag{2}\]
\[2PTS'=(-dx-cy+z)X+(dz+cx+y)Y+(dy-cz-x)Z\tag{3}\]
\[2PS'U=(-dx+cy-z)X+(dz-cx+y)Y+(dy-cz+x)Z\tag{4}\]
\[\EqKey{en-eq-2600-5}2PUQ=(-dz+cx+y)X+(dy+cz-x)Y+(dx+cy+z)Z.\tag{5}\]
From this the sought coordinates follow at once. The coordinates of \(PRT\) are
\[\frac{1}{2}(dz+cx-y),\quad \frac{1}{2}(dy+cz+x),\quad \frac{1}{2}(-dx+cy+z)\]
and so on.

By a special choice of \(PQR\) we can determine the values of \(c\) and \(d\) directly from equations \Go{en-eq-2600-1}{(1)}, \(\ldots\), \Go{en-eq-2600-5}{(5)}. For if we let the arbitrary starting point \(PQR\) coincide with \(X\), then
\[x=1,\quad y=0,\quad z=0\]
hence
\[2PRT=cX+Y-dZ\]
and we must have
\[4=c^{2}+1+d^{2}\]
or, setting \(d=1+c\),
\[4=c^{2}+1+(1+c)^{2}.\]
But from this, as in \Go{en-NII-s109}{§ 109}, follows
\[c^{2}+c=1\]
and hence
\[c=\frac{\sqrt{5}-1}{2},\quad d=\frac{\sqrt{5}+1}{2}.\]

Notice also that, as expected, the full expression for \(PRT\) gives the sum of the squares of its three coordinates \(=1\), so the sum of the squares of the coefficients of \(X\), \(Y\), \(Z\) is 4. For we have
\[\begin{aligned} &(dz+cx-y)^{2}+(dy+cz+x)^{2}+(-dx+cy+z)^{2} \\ ={}&(x^{2}+y^{2}+z^{2})(d^{2}+c^{2}+1)+2(cd+c-d)(yz+zx-xy)=4. \end{aligned}\]
since by
\[PQR=xX+yY+zZ\]
we have
\[x^{2}+y^{2}+z^{2}=1\]
and by the above \NFolio{MB2}{705}\[d^{2}+c^{2}+1=4,\quad cd+c-d=c^{2}-1+c=0.\]
We will find that the same observation holds for the coordinates of the other three points.

Finally, if we also set
\[\begin{array}{rrr} dz+cx-y=2\alpha, & dy+cz+x=2\beta, & -dx+cy+z=2\gamma, \\ -dx-cy+z=2\alpha_1, & dz+cx+y=2\beta_1, & dy-cz-x=2\gamma_1, \\ -dx+cy-z=2\alpha_2, & dz-cx+y=2\beta_2, & dy-cz+x=2\gamma_2, \\ -dz+cx+y=2\alpha_3, & dy+cz-x=2\beta_3, & dx+cy+z=2\gamma_3, \end{array}\]
then, expressing each point by listing its coordinates with respect to the three axes \(OX\), \(OY\), \(OZ\), we get
\[\begin{gathered} PQR=x,y,z,\quad PRT=\alpha,\beta,\gamma,\quad PTS'=\alpha_1,\beta_1,\gamma_1, \\ PS'U=\alpha_2,\beta_2,\gamma_2,\quad PUQ=\alpha_3,\beta_3,\gamma_3. \end{gathered}\]

\SecKey{NII-s111}§ 111. From the coordinates determined above for the five points of system \(D_1=I_1\) that lie symmetrically about the quinary axis \(PP'\) and nearest to the icosahedral vertex \(P\), we can now easily find the coordinates of the other points of that system.

Let us notice first that among the points \(P\), \(Q\), \(\ldots\), \(U'\), \(X\), \(Y\), \(\ldots\), \(Z'\) of the icosahedral net the following equations hold with respect to the ternary axes \(AA'\) and \(JJ'\) (cf. \Go{en-fig-MB2_680.52}{Fig. 52} on p. 680).
\[\begin{aligned} &PQRSTUXYZP'Q'R'S'T'U'X'Y'Z' \\ ={}&QRPTUSYZXQ'R'P'T'U'S'Y'Z'X', \end{aligned}\tag{\(\alpha\)}\]
\[\begin{aligned} &PQRSTUXYZP'Q'R'S'T'U'X'Y'Z' \\ ={}&U'SP'T'Q'RY'Z'XUS'PTQR'YZX'. \end{aligned}\tag{\(\beta\)}\]
Accordingly the 12 figures
\[\begin{aligned} a&=PQRTS'UXYZ, \\ b&=QRPUT'SYZX, \\ c&=RPQSU'TZXY, \\ d&=SP'U'RQT'Z'XY', \\ e&=TQ'S'PRU'X'YZ', \\ f&=UR'T'QPS'Y'ZX', \\ g&=P'U'ST'R'Q'XY'Z', \\ h&=Q'S'TU'P'R'YZ'X', \\ i&=R'T'US'Q'P'ZX'Y', \\ k&=S'TQ'R'UPZ'X'Y, \\ l&=T'UR'P'SQX'Y'Z, \\ m&=U'SP'Q'TRY'Z'X \end{aligned}\]
\NFolio{MB2}{706}are equal and similar to one another and similarly placed, for we have
\[\begin{array}{lcllcl} a=b & \text{from} & (\alpha), & g=h & \text{from} & (\alpha), \\ b=c & \text{-} & (\alpha), & h=i & \text{-} & (\alpha), \\ b=d & \text{-} & (\beta), & h=k & \text{-} & (\beta), \\ d=e & \text{-} & (\alpha), & k=l & \text{-} & (\alpha), \\ e=f & \text{-} & (\alpha), & l=m & \text{-} & (\alpha). \\ c=g & \text{-} & (\beta), & & & \end{array}\]
By the equation \(a=b\), from the five points \(PQR\), \(PRT\), \(\ldots\) nearest to \(P\), whose coordinates were determined in \Go{en-NII-s110}{§ 110}, we get the five points of the system \(QRP\), \(QPU\), \(\ldots\) nearest to vertex \(Q\). Now we had
\[PQR=xX+yY+zZ\]
so
\[QRP=xY+yZ+zX\]
that is, the point \(QRP\) has the coordinates \(z\), \(x\), \(y\) with respect to the axes \(OX\), \(OY\), \(OZ\). Likewise, by equation \(a=b\) there follows from
\[PRT=\alpha X+\beta Y+\gamma Z\]
the equation
\[QPU=\alpha Y+\beta Z+\gamma X\]
that is, the point \(QPU\) has the coordinates \(\gamma\), \(\alpha\), \(\beta\) with respect to the axes \(OX\), \(OY\), \(OZ\), and so on.

So if here, too, as in \Go{en-NII-s110}{§ 110}, we express each point by listing its coordinates with respect to the axes \(OX\), \(OY\), \(OZ\), we get
\[\begin{gathered} QRP=z,x,y,\quad QPU=\gamma,\alpha,\beta,\quad QUT'=\gamma_1,\alpha_1,\beta_1, \\ QT'S=\gamma_2,\alpha_2,\beta_2,\quad QSR=\gamma_3,\alpha_3,\beta_3. \end{gathered}\]
In the same way, equation \(a=c\) gives the expressions
\[\begin{gathered} RPQ=y,z,x,\quad RQS=\beta,\gamma,\alpha,\quad RSU'=\beta_1,\gamma_1,\alpha_1, \\ RU'T=\beta_2,\gamma_2,\alpha_2,\quad RTP=\beta_3,\gamma_3,\alpha_3. \end{gathered}\]
Likewise, by equation \(a=d\) we can derive from
\[\begin{array}{l} PQR=xX+yY+zZ, \\ PRT=\alpha X+\beta Y+\gamma Z, \\ \hdotsfor{1} \end{array}\]
the equations
\[\begin{array}{l} SP'U'=xZ'+yX+zY', \\ SU'R=\alpha Z'+\beta X+\gamma Y', \\ \hdotsfor{1} \end{array}\]
\NFolio{MB2}{707}which can also be given the form
\[\begin{array}{l} SP'U'=yX-zY-xZ, \\ SU'R=\beta X-\gamma Y-\alpha Z, \\ \hdotsfor{1} \end{array}\]
Thus the coordinates of the five points of the system nearest to point \(S\) are
\[\begin{gathered} SP'U'=y,\overline{z},\overline{x},\quad SU'R=\beta,\overline{\gamma},\overline{\alpha},\quad SRQ=\beta_1,\overline{\gamma}_1,\overline{\alpha}_1, \\ SQT'=\beta_2,\overline{\gamma}_2,\overline{\alpha}_2,\quad ST'P'=\beta_3,\overline{\gamma}_3,\overline{\alpha}_3. \end{gathered}\]
We can continue in this way, determining from equations \(a=e\), \(a=f\), \(a=g\), \(\ldots\), \(a=m\) in turn the coordinates of the points of the system neighboring the other icosahedral vertices \(T\), \(U\), \(P'\), \(Q'\), \(\ldots\), \(U'\).

\SecKey{NII-s112}§ 112. The following scheme contains the \Sp{coordinates of the 60 points of system} \(D_1=I_1\). Each horizontal row gives the coordinates of the five points immediately neighboring a vertex of the icosahedron, taken in succession in the same sense about every vertex.
\[\begin{array}{lllll} x,y,z, & \alpha,\beta,\gamma, & \alpha_1,\beta_1,\gamma_1, & \alpha_2,\beta_2,\gamma_2, & \alpha_3,\beta_3,\gamma_3, \\ z,x,y, & \gamma,\alpha,\beta, & \gamma_1,\alpha_1,\beta_1, & \gamma_2,\alpha_2,\beta_2, & \gamma_3,\alpha_3,\beta_3, \\ y,z,x, & \beta,\gamma,\alpha, & \beta_1,\gamma_1,\alpha_1, & \beta_2,\gamma_2,\alpha_2, & \beta_3,\gamma_3,\alpha_3, \\ y,\overline{z},\overline{x}, & \beta,\overline{\gamma},\overline{\alpha}, & \beta_1,\overline{\gamma}_1,\overline{\alpha}_1, & \beta_2,\overline{\gamma}_2,\overline{\alpha}_2, & \beta_3,\overline{\gamma}_3,\overline{\alpha}_3, \\ \overline{x},y,\overline{z}, & \overline{\alpha},\beta,\overline{\gamma}, & \overline{\alpha}_1,\beta_1,\overline{\gamma}_1, & \overline{\alpha}_2,\beta_2,\overline{\gamma}_2, & \overline{\alpha}_3,\beta_3,\overline{\gamma}_3, \\ \overline{z},\overline{x},y, & \overline{\gamma},\overline{\alpha},\beta, & \overline{\gamma}_1,\overline{\alpha}_1,\beta_1, & \overline{\gamma}_2,\overline{\alpha}_2,\beta_2, & \overline{\gamma}_3,\overline{\alpha}_3,\beta_3, \\ x,\overline{y},\overline{z}, & \alpha,\overline{\beta},\overline{\gamma}, & \alpha_1,\overline{\beta}_1,\overline{\gamma}_1, & \alpha_2,\overline{\beta}_2,\overline{\gamma}_2, & \alpha_3,\overline{\beta}_3,\overline{\gamma}_3, \\ \overline{z},x,\overline{y}, & \overline{\gamma},\alpha,\overline{\beta}, & \overline{\gamma}_1,\alpha_1,\overline{\beta}_1, & \overline{\gamma}_2,\alpha_2,\overline{\beta}_2, & \overline{\gamma}_3,\alpha_3,\overline{\beta}_3, \\ \overline{y},\overline{z},x, & \overline{\beta},\overline{\gamma},\alpha, & \overline{\beta}_1,\overline{\gamma}_1,\alpha_1, & \overline{\beta}_2,\overline{\gamma}_2,\alpha_2, & \overline{\beta}_3,\overline{\gamma}_3,\alpha_3, \\ \overline{y},z,\overline{x}, & \overline{\beta},\gamma,\overline{\alpha}, & \overline{\beta}_1,\gamma_1,\overline{\alpha}_1, & \overline{\beta}_2,\gamma_2,\overline{\alpha}_2, & \overline{\beta}_3,\gamma_3,\overline{\alpha}_3, \\ \overline{x},\overline{y},z, & \overline{\alpha},\overline{\beta},\gamma, & \overline{\alpha}_1,\overline{\beta}_1,\gamma_1, & \overline{\alpha}_2,\overline{\beta}_2,\gamma_2, & \overline{\alpha}_3,\overline{\beta}_3,\gamma_3, \\ z,\overline{x},\overline{y}, & \gamma,\overline{\alpha},\overline{\beta}, & \gamma_1,\overline{\alpha}_1,\overline{\beta}_1, & \gamma_2,\overline{\alpha}_2,\overline{\beta}_2, & \gamma_3,\overline{\alpha}_3,\overline{\beta}_3. \end{array}\]
So if we wish to calculate from the coordinates \(x\), \(y\), \(z\) of an arbitrary starting point the coordinates of the other points of the system, first we take the point \(x\), \(y\), \(z\) and permute the coordinates cyclically to get the points \(y\), \(z\), \(x\) and \(z\), \(x\), \(y\). Then from these three points we get another nine by making any two of the three coordinates in the expressions \NFolio{MB2}{708}for the points negative. Next, by the formulas of \Go{en-NII-s110}{§ 110}, find the values of \(\alpha\), \(\beta\), \(\gamma\), \(\alpha_1\), \(\ldots\), \(\gamma_3\). This gives the four points \(\alpha\), \(\beta\), \(\gamma\), \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\alpha_2\), \(\beta_2\), \(\gamma_2\), \(\alpha_3\), \(\beta_3\), \(\gamma_3\), from each of which, just as from \(x\), \(y\), \(z\), eleven other points are derived.

Thus twelve points always go together, determined by the same coordinates taken in different orders and with different signs. \emph{These five partial systems of twelve points each, which form the icosahedral system \(I_1\), are individually symmetric with respect to the four ternary axes that meet the centers of the octant triangles \(XYZ\), \(XY'Z'\), \(\ldots\). Taken individually, they have the symmetry of the tetrahedral system \(T_1\).} This last point follows at once upon comparing the coordinates of the points of each system with those of the points of \(T_1\) (\Go{en-NII-s108}{§ 108}).

\SecKey{NII-s113}§ 113. Now that we have determined the coordinates of the 60 points of system \(D_1=I_1\), we can readily find the \Sp{coordinates of the 120 points of} \(D_2=I_2\). By \Go{en-NII-s100}{§ 100} the latter comprises the 60 points of the former and their antipodes. Any two antipodes have coordinates equal in magnitude and opposite in sign. For example, by equation \(a=i\) (\Go{en-NII-s111}{§ 111}), from
\[PS'U=\alpha_2,\beta_2,\gamma_2\]
we get the point
\[R'Q'P'=\overline{\beta}_2,\overline{\gamma}_2,\alpha_2\]
of \(D_1=I_1\). So the point \(RQP\), as the antipode of \(R'Q'P'\), belongs to system \(D_2=I_2\), and
\[RQP=\beta_2,\gamma_2,\overline{\alpha}_2.\]

\emph{Thus the coordinates of the 60 points added to the 60 points of \(D_1=I_1\) in \(D_2=I_2\) are found from the coordinates of the latter points} (\Go{en-NII-s112}{§ 112}) \emph{simply by reversing the sign of each coordinate.}

\ShortRule
\Center{Printed by Breitkopf \& Härtel in Leipzig.}

\Volume{III}{1}
\DefFig{MB3_024.1}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (10.793,16.793)--(53.963,49.798);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (11.088,49.990)--(55.146,16.834);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (37.553,59.082)--(27.795,6.597);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (32.822,33.635)--(44.649,60.616);\endgroup
\node at (9.610,14.489) {\color[HTML]{00586F}\footnotesize $P$};
\node at (56.624,52.041) {\color[HTML]{00586F}\footnotesize $P'$};
\node at (56.624,14.637) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (9.314,51.746) {\color[HTML]{00586F}\footnotesize $Q'$};
\node at (28.238,33.709) {\footnotesize $A$};
\node at (35.926,61.651) {\footnotesize $R$};
\node at (27.351,4.287) {\footnotesize $R'$};
\node at (45.832,63.130) {\color[HTML]{B25813}\footnotesize $S$};}
\DefFig{MB3_029.2}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (45.700,89.669)--(29.878,2.943);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (45.700,89.669)--(12.117,48.123);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (45.700,89.669)--(67.684,59.722);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (36.352,38.429)--(15.733,12.921);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (36.352,38.429)--(55.105,12.884);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (36.352,38.429)--(21.089,59.222);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (36.352,38.429)--(60.964,68.877);\endgroup
\node at (49.162,91.746) {\footnotesize $A$};
\node at (41.199,38.776) {\footnotesize $A'$};
\node at (36.525,57.471) {\footnotesize $R$};
\node at (34.102,9.694) {\footnotesize $R'$};
\node at (45.008,72.012) {\footnotesize $r$};
\node at (37.218,23.889) {\footnotesize $r'$};
\node at (10.040,45.527) {\color[HTML]{00586F}\footnotesize $P$};
\node at (68.723,56.779) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (32.717,79.629) {\color[HTML]{00586F}\footnotesize $p$};
\node at (57.125,79.282) {\color[HTML]{00586F}\footnotesize $q$};
\node at (12.810,15.406) {\color[HTML]{B25813}\footnotesize $P'$};
\node at (57.990,15.406) {\color[HTML]{B25813}\footnotesize $Q'$};
\node at (25.273,30.640) {\color[HTML]{B25813}\footnotesize $p'$};
\node at (47.258,29.082) {\color[HTML]{B25813}\footnotesize $q'$};}
\DefFig{MB3_031.3}{%
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (22.928,60.396)--(9.748,33.905);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (35.310,33.522)--(22.129,7.030);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (22.928,60.396)--(35.310,33.522);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (9.748,33.905)--(22.129,7.030);\endgroup
\node at (22.848,63.272) {\footnotesize $A$};
\node at (6.551,34.352) {\footnotesize $B$};
\node at (22.049,3.994) {\footnotesize $C$};
\node at (38.187,33.713) {\footnotesize $D$};}
\DefFig{MB3_032.4}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (30.436,43.605)--(25.680,24.949);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (56.921,24.583)--(52.165,5.926);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (30.436,43.605)--(56.921,24.583);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (25.680,24.949)--(52.165,5.926);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (30.436,43.605)--(8.487,59.370);\endgroup
\node at (33.362,45.361) {\footnotesize $A$};
\node at (22.681,25.461) {\footnotesize $B$};
\node at (53.263,3.219) {\footnotesize $C$};
\node at (59.555,25.022) {\footnotesize $D$};
\node at (7.755,62.043) {\footnotesize $E$};
\node at (25.754,36.289) {\color[HTML]{00586F}\footnotesize $p$};
\node at (57.945,16.389) {\color[HTML]{00586F}\footnotesize $p'$};
\node at (46.532,35.996) {\color[HTML]{B25813}\footnotesize $q$};
\node at (35.996,13.901) {\color[HTML]{B25813}\footnotesize $q'$};}
\DefFig{MB3_033.5}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (16.091,5.020)--(7.813,36.965);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (22.739,40.813)--(31.016,8.868);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (49.209,17.025)--(72.543,40.360);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (75.969,28.359)--(52.634,5.024);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (35.216,36.149)--(43.494,4.203);\endgroup
\node at (16.092,2.682) {\color[HTML]{00586F}\footnotesize $A$};
\node at (7.346,39.180) {\color[HTML]{00586F}\footnotesize $B$};
\node at (22.972,43.029) {\color[HTML]{00586F}\footnotesize $C$};
\node at (30.785,6.530) {\color[HTML]{00586F}\footnotesize $D$};
\node at (46.760,15.509) {\color[HTML]{B25813}\footnotesize $E$};
\node at (74.396,42.446) {\color[HTML]{B25813}\footnotesize $F$};
\node at (78.011,30.318) {\color[HTML]{B25813}\footnotesize $G$};
\node at (50.375,3.731) {\color[HTML]{B25813}\footnotesize $H$};
\node at (34.866,38.597) {\color[HTML]{B25813}\footnotesize $K$};
\node at (43.378,2.099) {\color[HTML]{B25813}\footnotesize $L$};}
\DefFig{MB3_034.6}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (38.486,5.576)--(49.287,39.958);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (72.454,62.298)--(61.653,27.917);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (49.287,39.958)--(56.135,61.754);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (61.653,27.917)--(54.806,6.120);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (28.944,12.565)--(7.807,21.236);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (12.647,35.903)--(33.785,27.231);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.45pt] (48.250,40.284)--(50.325,39.632);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.45pt] (60.615,28.243)--(62.691,27.591);\endgroup
\node at (37.806,2.856) {\color[HTML]{00586F}\footnotesize $A$};
\node at (46.238,40.662) {\color[HTML]{00586F}\footnotesize $B$};
\node at (73.029,64.869) {\color[HTML]{00586F}\footnotesize $C$};
\node at (64.597,28.015) {\color[HTML]{00586F}\footnotesize $D$};
\node at (31.415,13.055) {\color[HTML]{B25813}\footnotesize $E$};
\node at (5.712,22.711) {\color[HTML]{B25813}\footnotesize $F$};
\node at (10.336,37.534) {\color[HTML]{B25813}\footnotesize $G$};
\node at (36.447,27.199) {\color[HTML]{B25813}\footnotesize $H$};
\node at (57.118,64.053) {\color[HTML]{B25813}\footnotesize $K$};
\node at (53.582,3.536) {\color[HTML]{B25813}\footnotesize $L$};}
\DefFig{MB3_034.7}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (19.258,6.733)--(72.333,6.261);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (8.671,47.853)--(61.746,47.382);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (19.258,6.733)--(8.671,47.853);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (72.333,6.261)--(61.746,47.382);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (29.873,6.638)--(19.286,47.759);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (16.611,17.013)--(69.686,16.542);\endgroup
\node at (15.657,6.733) {\footnotesize $A$};
\node at (74.840,5.950) {\footnotesize $B$};
\node at (62.471,50.416) {\footnotesize $C$};
\node at (7.985,51.042) {\footnotesize $D$};
\node at (18.788,50.729) {\color[HTML]{B25813}\footnotesize $K$};
\node at (72.022,17.692) {\color[HTML]{B25813}\footnotesize $L$};
\node at (29.905,3.288) {\color[HTML]{B25813}\footnotesize $M$};
\node at (12.839,18.006) {\color[HTML]{B25813}\footnotesize $N$};
\node at (30.218,19.571) {\color[HTML]{B25813}\footnotesize $O$};}
\DefFig{MB3_035.8}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (23.830,51.557)--(10.810,4.383);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (10.810,4.383)--(54.051,4.383);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (54.051,4.383)--(67.071,51.557);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (19.835,37.081)--(63.076,37.081);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (23.830,51.557)--(67.071,51.557);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (22.711,47.502)--(65.952,47.502);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (79.547,35.891)--(70.851,4.383);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (70.851,4.383)--(114.092,4.383);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (114.092,4.383)--(122.788,35.891);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (79.547,35.891)--(122.788,35.891);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (76.137,23.534)--(119.378,23.534);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (77.353,27.942)--(120.594,27.942);\endgroup
\node at (7.450,3.944) {\footnotesize $A$};
\node at (57.557,3.944) {\footnotesize $B$};
\node at (67.053,37.398) {\footnotesize $C$};
\node at (16.654,37.398) {\footnotesize $D$};
\node at (67.783,3.944) {\footnotesize $A$};
\node at (117.744,3.944) {\footnotesize $B$};
\node at (124.902,38.712) {\footnotesize $C$};
\node at (79.032,38.858) {\footnotesize $D$};
\node at (68.367,54.928) {\color[HTML]{00586F}\footnotesize $E$};
\node at (23.373,54.928) {\color[HTML]{00586F}\footnotesize $F$};
\node at (123.149,22.643) {\color[HTML]{00586F}\footnotesize $E$};
\node at (71.727,22.351) {\color[HTML]{00586F}\footnotesize $F$};
\node at (69.974,47.185) {\color[HTML]{B25813}\footnotesize $G$};
\node at (18.699,47.185) {\color[HTML]{B25813}\footnotesize $H$};
\node at (124.756,28.779) {\color[HTML]{B25813}\footnotesize $G$};
\node at (73.334,28.779) {\color[HTML]{B25813}\footnotesize $H$};}
\DefFig{MB3_036.9}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (14.634,18.070)--(8.908,50.392);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (31.686,18.515)--(25.959,50.837);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (14.634,18.070)--(31.686,18.515);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (8.908,50.392)--(25.959,50.837);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (45.683,10.180)--(50.328,61.844);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (55.923,4.871)--(60.568,56.535);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (45.683,10.180)--(55.923,4.871);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (50.328,61.844)--(60.568,56.535);\endgroup
\node at (13.743,15.906) {\color[HTML]{00586F}\footnotesize $A$};
\node at (8.271,52.555) {\color[HTML]{00586F}\footnotesize $B$};
\node at (26.850,53.191) {\color[HTML]{00586F}\footnotesize $C$};
\node at (32.322,16.161) {\color[HTML]{00586F}\footnotesize $D$};
\node at (43.520,8.908) {\color[HTML]{B25813}\footnotesize $G$};
\node at (50.646,64.262) {\color[HTML]{B25813}\footnotesize $H$};
\node at (62.481,57.518) {\color[HTML]{B25813}\footnotesize $I$};
\node at (56.627,2.545) {\color[HTML]{B25813}\footnotesize $K$};}
\DefFig{MB3_037.10}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (26.401,41.791)--(13.954,73.245);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (46.330,60.603)--(33.883,92.057);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (26.401,41.791)--(46.330,60.603);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (13.954,73.245)--(33.883,92.057);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (60.639,65.727)--(56.241,78.848);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (86.383,62.376)--(81.986,75.497);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (60.639,65.727)--(86.383,62.376);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (56.241,78.848)--(81.986,75.497);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (68.528,11.707)--(46.880,7.092);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (46.880,7.092)--(44.708,46.401);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (44.708,46.401)--(66.356,51.016);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (68.528,11.707)--(76.651,13.438);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (76.651,13.438)--(74.479,52.747);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (74.479,52.747)--(66.356,51.016);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (68.528,11.707)--(66.356,51.016);\endgroup
\node at (26.596,38.298) {\color[HTML]{00586F}\footnotesize $A$};
\node at (10.284,73.582) {\color[HTML]{00586F}\footnotesize $B$};
\node at (34.752,95.036) {\color[HTML]{00586F}\footnotesize $C$};
\node at (49.291,60.284) {\color[HTML]{00586F}\footnotesize $D$};
\node at (56.561,62.944) {\color[HTML]{B25813}\footnotesize $E$};
\node at (53.546,81.029) {\color[HTML]{B25813}\footnotesize $F$};
\node at (84.752,79.078) {\color[HTML]{B25813}\footnotesize $G$};
\node at (88.121,58.866) {\color[HTML]{B25813}\footnotesize $H$};
\node at (45.036,3.723) {\footnotesize $I$};
\node at (40.603,47.163) {\footnotesize $K$};
\node at (77.128,55.497) {\footnotesize $L$};
\node at (79.965,13.121) {\footnotesize $M$};
\node at (65.603,54.433) {\footnotesize $N$};
\node at (68.085,7.979) {\footnotesize $O$};}
\DefFig{MB3_040.11}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (23.725,67.423)--(23.725,38.240);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.36pt,dash pattern=on 2.25pt off 1.50pt] (23.725,38.240)--(23.725,8.696);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (52.355,84.040)--(52.355,35.537);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.36pt,dash pattern=on 2.25pt off 1.50pt] (52.355,35.537)--(52.355,15.884);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (95.600,75.579)--(95.600,56.259);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.36pt,dash pattern=on 2.25pt off 1.50pt] (95.600,56.259)--(95.600,26.742);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.45pt] (22.123,38.240)--(25.326,38.240);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.45pt] (50.753,54.857)--(53.956,54.857);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.45pt] (50.753,35.537)--(53.956,35.537);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.45pt] (93.998,56.259)--(97.201,56.259);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (50.953,23.224)--(52.355,23.224);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (12.213,5.806)--(106.311,29.431);\endgroup
\node at (20.021,69.873) {\color[HTML]{00586F}\footnotesize $A$};
\node at (18.820,39.241) {\color[HTML]{00586F}\footnotesize $B$};
\node at (19.420,22.423) {\color[HTML]{00586F}\footnotesize $P$};
\node at (99.704,75.879) {\color[HTML]{00586F}\footnotesize $M$};
\node at (100.305,57.060) {\color[HTML]{00586F}\footnotesize $N$};
\node at (91.495,40.442) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (48.851,85.890) {\color[HTML]{B25813}\footnotesize $D$};
\node at (48.050,55.858) {\color[HTML]{B25813}\footnotesize $C$};
\node at (56.859,55.458) {\color[HTML]{B25813}\footnotesize $L$};
\node at (56.659,35.637) {\color[HTML]{B25813}\footnotesize $K$};
\node at (47.450,26.227) {\color[HTML]{B25813}\footnotesize $R$};
\node at (22.624,4.605) {\footnotesize $F$};
\node at (52.455,12.013) {\footnotesize $H$};
\node at (95.299,22.624) {\footnotesize $G$};}
\DefFig{MB3_043.12}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (41.910,80.910)--(73.537,91.087);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (73.537,91.087)--(74.401,67.504);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (41.910,80.910)--(11.148,47.149);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (11.148,47.149)--(12.012,23.566);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (42.774,57.326)--(11.148,47.149);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (41.910,80.910)--(42.774,57.326);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (42.774,57.326)--(74.401,67.504);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (41.910,80.910)--(41.305,97.418);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (74.401,67.504)--(95.749,74.374);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (73.537,91.087)--(12.012,23.566);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (59.796,28.928)--(58.932,52.511);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (59.796,28.928)--(89.841,38.597);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (59.796,28.928)--(36.724,3.607);\endgroup
\node at (38.276,82.903) {\color[HTML]{00586F}\footnotesize $A$};
\node at (73.554,63.676) {\color[HTML]{00586F}\footnotesize $B$};
\node at (63.147,53.622) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (94.544,41.275) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (73.907,94.544) {\color[HTML]{B25813}\footnotesize $D$};
\node at (11.465,19.579) {\color[HTML]{B25813}\footnotesize $C$};
\node at (33.337,4.586) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (44.979,98.778) {\footnotesize $G$};
\node at (7.232,47.978) {\footnotesize $E$};
\node at (98.425,77.787) {\footnotesize $H$};
\node at (44.626,53.799) {\footnotesize $F$};
\node at (62.971,25.753) {\footnotesize $F'$};}
\DefFig{MB3_046.13}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (25.303,34.430)--(54.281,42.758);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.63pt] (45.218,40.853)--(47.616,40.842);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.63pt] (45.589,39.560)--(47.616,40.842);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (62.284,5.298)--(54.281,42.758);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.63pt] (55.465,33.998)--(55.641,36.389);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.63pt] (56.780,34.279)--(55.641,36.389);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (62.284,5.298)--(8.827,5.581);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.63pt] (17.914,4.860)--(15.616,5.545);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.63pt] (17.921,6.205)--(15.616,5.545);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (25.303,34.430)--(8.827,5.581);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.63pt] (13.962,13.218)--(12.237,11.553);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.63pt] (12.795,13.885)--(12.237,11.553);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (25.303,34.430)--(62.284,5.298);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (8.827,5.581)--(54.281,42.758);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.63pt] (45.255,36.244)--(47.463,37.181);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.63pt] (46.107,35.203)--(47.463,37.181);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.63pt] (17.852,12.094)--(15.645,11.157);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.63pt] (17.001,13.135)--(15.645,11.157);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (75.145,3.894)--(125.675,18.414);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (125.675,18.414)--(120.799,41.234);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (120.799,41.234)--(96.544,41.363);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (96.544,41.363)--(75.145,3.894);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (75.145,3.894)--(120.799,41.234);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (96.544,41.363)--(125.675,18.414);\endgroup
\node at (21.441,37.189) {\footnotesize $A$};
\node at (54.511,47.243) {\footnotesize $B$};
\node at (65.414,4.119) {\footnotesize $C$};
\node at (4.967,5.209) {\footnotesize $D$};
\node at (71.471,3.392) {\footnotesize $a$};
\node at (128.889,18.655) {\footnotesize $b$};
\node at (124.528,43.246) {\footnotesize $c$};
\node at (92.669,43.367) {\footnotesize $d$};
\node at (35.735,41.308) {\color[HTML]{00586F}\footnotesize $p$};
\node at (62.022,25.075) {\color[HTML]{00586F}\footnotesize $q$};
\node at (34.039,2.907) {\color[HTML]{00586F}\footnotesize $r$};
\node at (13.688,22.168) {\color[HTML]{00586F}\footnotesize $s$};
\node at (44.942,30.163) {\color[HTML]{B25813}\footnotesize $t$};
\node at (26.165,14.294) {\color[HTML]{B25813}\footnotesize $u$};}
\DefFig{MB3_048.14}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (24.365,60.578)--(74.597,46.060);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (10.514,38.884)--(60.745,24.365);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (18.858,19.192)--(69.090,4.673);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.47pt] (33.730,15.848)--(33.220,14.085);\endgroup
\node at (21.194,61.246) {\footnotesize $A$};
\node at (77.601,46.227) {\footnotesize $B$};
\node at (7.176,39.551) {\footnotesize $D$};
\node at (64.083,24.699) {\footnotesize $C$};
\node at (17.559,19.271) {\color[HTML]{00586F}\footnotesize $G$};
\node at (72.260,4.506) {\color[HTML]{00586F}\footnotesize $F$};
\node at (31.875,11.515) {\color[HTML]{00586F}\footnotesize $M$};}
\DefFig{MB3_049.15}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (69.618,10.852)--(79.037,47.095);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (34.771,47.871)--(25.352,11.629);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (47.299,56.309)--(85.385,52.214);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (49.523,27.806)--(11.438,31.901);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (106.884,19.247)--(85.589,73.918);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (17.003,63.517)--(38.298,8.847);\endgroup
\node at (68.185,6.757) {\footnotesize $A$};
\node at (74.328,48.733) {\footnotesize $B$};
\node at (44.023,57.128) {\footnotesize $C$};
\node at (88.865,50.780) {\footnotesize $D$};
\node at (107.703,14.947) {\footnotesize $E$};
\node at (82.723,76.375) {\footnotesize $F$};
\node at (34.604,52.009) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (23.343,7.576) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (53.647,27.847) {\color[HTML]{00586F}\footnotesize $C'$};
\node at (7.986,32.966) {\color[HTML]{00586F}\footnotesize $D'$};
\node at (15.971,68.390) {\color[HTML]{00586F}\footnotesize $E'$};
\node at (39.723,4.709) {\color[HTML]{00586F}\footnotesize $F'$};
\node at (35.833,33.580) {\color[HTML]{00586F}\footnotesize $M'$};}
\DefFig{MB3_051.16_a}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (11.076,20.084)--(70.818,19.897);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (11.076,20.084)--(27.358,67.028);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (23.420,55.674)--(66.123,55.541);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (66.123,55.541)--(53.779,19.950);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (11.076,20.084)--(66.123,55.541);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (29.534,5.881)--(53.779,19.950);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (29.534,5.881)--(23.420,55.674);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (29.534,5.881)--(66.123,55.541);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.36pt,dash pattern=on 2.25pt off 1.50pt] (11.076,20.084)--(6.176,5.954);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.36pt,dash pattern=on 2.25pt off 1.50pt] (34.435,20.011)--(29.534,5.881);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.36pt,dash pattern=on 2.25pt off 1.50pt] (6.176,5.954)--(29.534,5.881);\endgroup
\node at (8.541,21.085) {\footnotesize $O$};
\node at (53.513,16.948) {\footnotesize $A$};
\node at (20.418,56.715) {\footnotesize $B$};
\node at (68.992,56.448) {\footnotesize $C$};
\node at (34.430,22.553) {\color[HTML]{B25813}\footnotesize $F$};
\node at (3.870,3.737) {\color[HTML]{B25813}\footnotesize $G$};
\node at (28.825,3.470) {\footnotesize $H$};
\node at (68.592,17.882) {\footnotesize $m$};
\node at (24.021,65.123) {\footnotesize $n$};}
\DefFig{MB3_052.16_b}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (6.456,6.946)--(72.360,7.320);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (6.456,6.946)--(24.871,67.019);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (19.858,50.667)--(71.751,50.962);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (71.751,50.962)--(58.349,7.241);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (6.456,6.946)--(71.751,50.962);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (32.377,34.895)--(58.349,7.241);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (32.377,34.895)--(19.858,50.667);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (32.377,34.895)--(71.751,50.962);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (6.456,6.946)--(32.377,34.895);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.36pt,dash pattern=on 2.25pt off 1.50pt] (23.840,7.045)--(32.377,34.895);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.36pt,dash pattern=on 2.25pt off 1.50pt] (14.993,34.797)--(32.377,34.895);\endgroup
\node at (3.923,3.923) {\footnotesize $O$};
\node at (58.186,3.759) {\footnotesize $A$};
\node at (16.344,51.975) {\footnotesize $B$};
\node at (74.693,51.975) {\footnotesize $C$};
\node at (22.719,3.923) {\color[HTML]{B25813}\footnotesize $F$};
\node at (12.095,35.794) {\color[HTML]{B25813}\footnotesize $G$};
\node at (34.486,39.063) {\footnotesize $H$};
\node at (68.809,4.740) {\footnotesize $m$};
\node at (20.757,63.906) {\footnotesize $n$};}
\DefFig{MB3_063.17}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (48.222,39.570)--(66.271,58.087);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (66.271,58.087)--(30.740,62.678);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (30.740,62.678)--(48.222,39.570);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (48.222,39.570)--(71.062,9.382);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (71.062,9.382)--(12.376,2.795);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (12.376,2.795)--(48.222,39.570);\endgroup
\node at (69.864,59.085) {\color[HTML]{00586F}\footnotesize $B$};
\node at (27.147,64.674) {\color[HTML]{00586F}\footnotesize $C$};
\node at (7.984,4.192) {\color[HTML]{B25813}\footnotesize $A$};
\node at (74.455,9.781) {\color[HTML]{B25813}\footnotesize $D$};}
\DefFig{MB3_064.18}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (9.565,44.993)--(65.718,44.390);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (18.156,5.668)--(74.309,5.066);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (9.565,44.993)--(18.156,5.668);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (65.718,44.390)--(74.309,5.066);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (33.656,35.073)--(9.565,44.993);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (33.656,35.073)--(65.718,44.390);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (33.656,35.073)--(74.309,5.066);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (33.656,35.073)--(18.156,5.668);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.36pt,dash pattern=on 2.25pt off 1.50pt] (33.656,35.073)--(11.681,35.309);\endgroup
\node at (6.554,46.587) {\footnotesize $A$};
\node at (69.260,46.233) {\footnotesize $B$};
\node at (77.054,3.188) {\footnotesize $C$};
\node at (13.817,4.074) {\footnotesize $D$};
\node at (33.833,29.759) {\footnotesize $M$};
\node at (7.971,36.313) {\color[HTML]{B25813}\footnotesize $L$};}
\DefFig{MB3_064.19}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (26.456,29.208)--(34.866,61.781);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (34.866,61.781)--(61.169,70.345);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (61.169,70.345)--(71.262,12.846);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (71.262,12.846)--(26.456,29.208);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (9.175,41.901)--(17.586,74.474);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (8.870,6.270)--(35.172,14.834);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (47.865,83.802)--(57.958,26.303);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (72.027,77.379)--(27.220,93.742);\endgroup
\node at (23.397,29.361) {\color[HTML]{00586F}\footnotesize $A$};
\node at (31.655,63.157) {\color[HTML]{00586F}\footnotesize $B$};
\node at (63.616,72.944) {\color[HTML]{00586F}\footnotesize $C$};
\node at (73.097,9.940) {\color[HTML]{00586F}\footnotesize $D$};
\node at (9.175,38.384) {\footnotesize $A_1$};
\node at (18.810,77.379) {\footnotesize $B_2$};
\node at (6.117,4.282) {\footnotesize $B_1$};
\node at (37.772,12.387) {\footnotesize $C_2$};
\node at (44.806,84.108) {\footnotesize $C_1$};
\node at (54.288,27.220) {\footnotesize $D_2$};
\node at (73.709,80.285) {\color[HTML]{B25813}\footnotesize $D_1$};
\node at (27.526,96.494) {\color[HTML]{B25813}\footnotesize $A_2$};}
\DefFig{MB3_068.20}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (27.012,65.343)--(6.560,4.502);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (27.012,65.343)--(54.410,24.184);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (16.332,33.572)--(76.920,33.443);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (6.560,4.502)--(76.920,33.443);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (27.012,65.343)--(33.829,33.535);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.47pt] (20.311,10.923)--(20.850,9.615);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.47pt] (41.535,19.653)--(42.073,18.345);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.47pt] (31.781,45.916)--(30.624,45.668);\endgroup
\node at (24.311,66.244) {\footnotesize $A$};
\node at (13.249,33.829) {\footnotesize $B$};
\node at (50.294,35.630) {\footnotesize $C$};
\node at (79.364,33.701) {\color[HTML]{B25813}\footnotesize $D$};
\node at (56.725,22.253) {\color[HTML]{B25813}\footnotesize $E$};
\node at (4.502,2.573) {\color[HTML]{B25813}\footnotesize $F$};
\node at (44.119,16.850) {\color[HTML]{B25813}\footnotesize $G$};
\node at (22.896,8.104) {\color[HTML]{B25813}\footnotesize $H$};
\node at (27.655,45.534) {\color[HTML]{00586F}\footnotesize $M$};
\node at (32.672,30.614) {\color[HTML]{00586F}\footnotesize $N$};}
\DefFig{MB3_070.21}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (12.521,3.730)--(41.291,46.886);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (71.261,48.617)--(42.490,5.461);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (8.525,19.047)--(37.296,62.204);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (67.265,63.935)--(38.494,20.779);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (12.521,3.730)--(42.490,5.461);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (12.521,3.730)--(8.525,19.047);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (41.291,46.886)--(71.261,48.617);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (41.291,46.886)--(37.296,62.204);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (37.296,62.204)--(67.265,63.935);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (71.261,48.617)--(67.265,63.935);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (41.291,46.886)--(67.265,63.935);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (71.261,48.617)--(37.296,62.204);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (42.490,5.461)--(38.494,20.779);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (8.525,19.047)--(38.494,20.779);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (12.521,3.730)--(38.494,20.779);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (42.490,5.461)--(8.525,19.047);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (25.507,12.254)--(54.278,55.411);\endgroup
\node at (9.457,2.531) {\color[HTML]{00586F}\footnotesize $A$};
\node at (37.562,48.085) {\color[HTML]{00586F}\footnotesize $B$};
\node at (74.325,48.884) {\color[HTML]{00586F}\footnotesize $C$};
\node at (44.488,3.197) {\color[HTML]{00586F}\footnotesize $D$};
\node at (5.728,19.847) {\color[HTML]{B25813}\footnotesize $E$};
\node at (34.498,63.802) {\color[HTML]{B25813}\footnotesize $F$};
\node at (69.929,65.667) {\color[HTML]{B25813}\footnotesize $G$};
\node at (42.490,21.578) {\color[HTML]{B25813}\footnotesize $H$};
\node at (25.707,8.525) {\footnotesize $M$};
\node at (54.611,59.540) {\footnotesize $N$};}
\DefFig{MB3_071.22}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (44.399,92.150)--(54.787,30.996);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (44.399,92.150)--(76.736,91.312);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (76.736,91.312)--(87.123,30.158);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (54.787,30.996)--(87.123,30.158);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (44.399,92.150)--(59.311,111.250);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (59.311,111.250)--(61.437,98.735);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (61.437,98.735)--(69.699,50.096);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (54.787,30.996)--(69.699,50.096);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (44.399,92.150)--(91.647,110.412);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (91.647,110.412)--(102.035,49.258);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (54.787,30.996)--(84.998,42.673);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (84.998,42.673)--(102.035,49.258);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (9.383,66.013)--(19.268,35.855);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (9.383,66.013)--(31.498,65.845);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (19.268,35.855)--(41.384,35.687);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (31.498,65.845)--(41.384,35.687);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (9.383,66.013)--(41.384,35.687);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (36.692,4.189)--(69.028,3.351);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (36.692,4.189)--(51.604,23.289);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (36.692,4.189)--(83.940,22.451);\endgroup
\node at (41.048,92.820) {\footnotesize $A$};
\node at (50.766,30.158) {\footnotesize $N$};
\node at (32.336,5.026) {\footnotesize $M$};
\node at (7.875,69.364) {\footnotesize $O$};
\node at (80.422,92.820) {\color[HTML]{00586F}\footnotesize $B$};
\node at (90.642,28.985) {\color[HTML]{00586F}\footnotesize $C$};
\node at (58.808,115.103) {\color[HTML]{00586F}\footnotesize $D$};
\node at (65.343,51.771) {\color[HTML]{00586F}\footnotesize $E$};
\node at (72.379,4.356) {\color[HTML]{00586F}\footnotesize $H$};
\node at (52.493,22.451) {\color[HTML]{00586F}\footnotesize $I$};
\node at (15.247,33.844) {\color[HTML]{00586F}\footnotesize $P$};
\node at (33.174,69.028) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (93.490,114.098) {\color[HTML]{B25813}\footnotesize $F$};
\node at (105.888,49.426) {\color[HTML]{B25813}\footnotesize $G$};
\node at (86.956,21.781) {\color[HTML]{B25813}\footnotesize $K$};
\node at (43.227,33.006) {\color[HTML]{B25813}\footnotesize $R$};}
\DefFig{MB3_089.23}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (19.702,7.199)--(57.465,5.936);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (19.702,7.199)--(38.394,17.555);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (19.702,7.199)--(6.694,40.415);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (19.702,7.199)--(76.157,16.292);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (19.702,7.199)--(63.148,49.508);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (38.394,17.555)--(76.157,16.292);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (38.394,17.555)--(25.386,50.771);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (57.465,5.936)--(76.157,16.292);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (76.157,16.292)--(63.148,49.508);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (63.148,49.508)--(25.386,50.771);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (25.386,50.771)--(6.694,40.415);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (6.694,40.415)--(44.456,39.152);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (44.456,39.152)--(57.465,5.936);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (63.148,49.508)--(44.456,39.152);\endgroup
\node at (17.555,5.431) {\footnotesize $O$};
\node at (58.096,3.536) {\color[HTML]{00586F}\footnotesize $P$};
\node at (40.415,20.460) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (4.041,40.667) {\color[HTML]{00586F}\footnotesize $R$};
\node at (78.935,16.166) {\color[HTML]{B25813}\footnotesize $S$};
\node at (65.548,51.150) {\color[HTML]{B25813}\footnotesize $T$};}
\DefFig{MB3_106.24}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (7.126,29.122)--(53.758,29.635);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (11.252,16.503)--(58.759,17.025);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (30.505,29.380)--(30.125,63.885);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (10.752,3.898)--(51.508,56.474);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on .44pt off 1.24pt] (30.204,56.759)--(43.649,46.336);\endgroup
\node at (8.126,17.878) {\color[HTML]{00586F}\footnotesize $P$};
\node at (60.884,17.753) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (56.259,31.005) {\color[HTML]{00586F}\footnotesize $P'$};
\node at (5.126,30.505) {\color[HTML]{00586F}\footnotesize $Q'$};
\node at (32.880,27.004) {\footnotesize $M$};
\node at (30.505,66.385) {\footnotesize $S$};
\node at (53.008,58.634) {\footnotesize $N$};
\node at (9.001,2.000) {\footnotesize $O$};
\node at (28.004,57.634) {\color[HTML]{B25813}\footnotesize $s$};
\node at (45.757,45.132) {\color[HTML]{B25813}\footnotesize $n$};}
\DefFig{MB3_109.25}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (48.658,53.481) .. controls (48.658,41.649) and (39.066,32.057) .. (27.234,32.057) .. controls (15.402,32.057) and (5.811,41.649) .. (5.811,53.481) .. controls (5.811,65.313) and (15.402,74.905) .. (27.234,74.905) .. controls (39.066,74.905) and (48.658,65.313) .. (48.658,53.481);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (80.857,32.879) .. controls (80.857,16.318) and (67.432,2.892) .. (50.871,2.892) .. controls (34.310,2.892) and (20.884,16.318) .. (20.884,32.879) .. controls (20.884,49.440) and (34.310,62.865) .. (50.871,62.865) .. controls (67.432,62.865) and (80.857,49.440) .. (80.857,32.879);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (98.852,53.340) .. controls (98.852,30.347) and (80.213,11.708) .. (57.221,11.708) .. controls (34.228,11.708) and (15.589,30.347) .. (15.589,53.340) .. controls (15.589,76.333) and (34.228,94.972) .. (57.221,94.972) .. controls (80.213,94.972) and (98.852,76.333) .. (98.852,53.340);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (20.884,33.020)--(33.584,73.942);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (20.884,33.020)--(80.857,32.738);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (33.584,73.942)--(93.557,73.660);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (80.857,32.738)--(93.557,73.660);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (20.884,33.020)--(93.557,73.660);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on .44pt off 1.24pt] (20.884,33.020)--(75.668,16.018);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on .44pt off 1.24pt] (20.884,33.020)--(21.077,74.001);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on .44pt off 1.24pt] (20.884,33.020)--(72.390,92.110);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on .44pt off 1.24pt] (20.884,33.020)--(98.851,53.681);\endgroup
\node at (34.713,77.047) {\footnotesize $A$};
\node at (84.526,32.597) {\footnotesize $B$};
\node at (96.661,75.777) {\footnotesize $C$};
\node at (17.498,30.480) {\footnotesize $D$};
\node at (78.317,12.982) {\footnotesize $E$};
\node at (18.062,76.341) {\footnotesize $H$};
\node at (47.272,68.721) {\footnotesize $I$};
\node at (74.507,95.814) {\color[HTML]{B25813}\footnotesize $K$};
\node at (101.882,55.174) {\color[HTML]{B25813}\footnotesize $c$};
\node at (44.168,17.216) {\color[HTML]{B25813}\footnotesize $G$};
\node at (45.438,35.983) {\color[HTML]{00586F}\footnotesize $a$};
\node at (79.022,51.788) {\color[HTML]{00586F}\footnotesize $b$};
\node at (3.528,60.537) {\color[HTML]{00586F}\footnotesize $L$};
\node at (34.149,62.653) {\color[HTML]{00586F}\footnotesize $M$};
\node at (34.713,3.528) {\color[HTML]{00586F}\footnotesize $F$};}
\DefFig{MB3_114.26}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.036,2.730)--(8.862,60.270);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (8.988,18.746)--(59.608,18.520);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (8.988,18.746)--(37.585,28.246);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (37.585,28.246)--(46.865,31.329);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (46.865,31.329)--(56.903,34.664);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (8.898,48.406)--(55.109,63.758);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (37.749,18.618)--(46.865,31.329);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (37.749,18.618)--(37.659,48.278);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (46.865,31.329)--(46.776,60.989);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (46.776,60.989)--(37.659,48.278);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (37.749,18.618)--(46.776,60.989);\endgroup
\node at (6.805,2.696) {\footnotesize $A$};
\node at (6.292,60.989) {\footnotesize $B$};
\node at (58.164,15.921) {\footnotesize $C$};
\node at (58.678,36.465) {\footnotesize $D$};
\node at (56.752,66.125) {\footnotesize $E$};
\node at (5.778,19.773) {\footnotesize $M'$};
\node at (6.548,50.075) {\footnotesize $s'$};
\node at (37.107,15.665) {\color[HTML]{00586F}\footnotesize $M$};
\node at (48.406,29.275) {\color[HTML]{00586F}\footnotesize $O$};
\node at (34.924,48.663) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (46.352,63.942) {\color[HTML]{B25813}\footnotesize $s$};}
\DefFig{MB3_120.27}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (5.927,23.424)--(110.208,23.424);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (110.208,23.424) .. controls (110.208,23.424) and (107.244,22.296) .. (107.244,22.296) .. controls (107.244,22.296) and (107.668,22.719) .. (107.668,22.719) .. controls (107.668,22.719) and (109.502,23.424) .. (109.502,23.424) .. controls (109.502,23.424) and (110.208,23.424) .. (110.208,23.424) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (110.208,23.424) .. controls (110.208,23.424) and (107.244,24.553) .. (107.244,24.553) .. controls (107.244,24.553) and (107.668,24.130) .. (107.668,24.130) .. controls (107.668,24.130) and (109.502,23.424) .. (109.502,23.424) .. controls (109.502,23.424) and (110.208,23.424) .. (110.208,23.424) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (12.700,36.463)--(29.492,1.199);\endgroup
\begingroup\color[HTML]{00586F}\fill (29.492,1.199) .. controls (29.492,1.199) and (27.199,3.390) .. (27.199,3.390) .. controls (27.199,3.390) and (27.763,3.189) .. (27.763,3.189) .. controls (27.763,3.189) and (29.189,1.836) .. (29.189,1.836) .. controls (29.189,1.836) and (29.492,1.199) .. (29.492,1.199) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (29.492,1.199) .. controls (29.492,1.199) and (29.237,4.360) .. (29.237,4.360) .. controls (29.237,4.360) and (29.037,3.796) .. (29.037,3.796) .. controls (29.037,3.796) and (29.189,1.836) .. (29.189,1.836) .. controls (29.189,1.836) and (29.492,1.199) .. (29.492,1.199) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (43.603,47.526)--(5.644,10.478);\endgroup
\begingroup\color[HTML]{B25813}\fill (5.644,10.478) .. controls (5.644,10.478) and (6.977,13.356) .. (6.977,13.356) .. controls (6.977,13.356) and (6.969,12.757) .. (6.969,12.757) .. controls (6.969,12.757) and (6.149,10.971) .. (6.149,10.971) .. controls (6.149,10.971) and (5.644,10.478) .. (5.644,10.478) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\fill (5.644,10.478) .. controls (5.644,10.478) and (8.554,11.740) .. (8.554,11.740) .. controls (8.554,11.740) and (7.955,11.748) .. (7.955,11.748) .. controls (7.955,11.748) and (6.149,10.971) .. (6.149,10.971) .. controls (6.149,10.971) and (5.644,10.478) .. (5.644,10.478) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (102.870,28.012)--(54.328,15.488);\endgroup
\begingroup\color[HTML]{00586F}\fill (54.328,15.488) .. controls (54.328,15.488) and (56.915,17.321) .. (56.915,17.321) .. controls (56.915,17.321) and (56.611,16.806) .. (56.611,16.806) .. controls (56.611,16.806) and (55.011,15.664) .. (55.011,15.664) .. controls (55.011,15.664) and (54.328,15.488) .. (54.328,15.488) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (54.328,15.488) .. controls (54.328,15.488) and (57.479,15.135) .. (57.479,15.135) .. controls (57.479,15.135) and (56.964,15.439) .. (56.964,15.439) .. controls (56.964,15.439) and (55.011,15.664) .. (55.011,15.664) .. controls (55.011,15.664) and (54.328,15.488) .. (54.328,15.488) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (60.396,31.055)--(107.386,16.535);\endgroup
\begingroup\color[HTML]{B25813}\fill (107.386,16.535) .. controls (107.386,16.535) and (104.221,16.331) .. (104.221,16.331) .. controls (104.221,16.331) and (104.750,16.611) .. (104.750,16.611) .. controls (104.750,16.611) and (106.711,16.743) .. (106.711,16.743) .. controls (106.711,16.743) and (107.386,16.535) .. (107.386,16.535) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\fill (107.386,16.535) .. controls (107.386,16.535) and (104.888,18.489) .. (104.888,18.489) .. controls (104.888,18.489) and (105.167,17.959) .. (105.167,17.959) .. controls (105.167,17.959) and (106.711,16.743) .. (106.711,16.743) .. controls (106.711,16.743) and (107.386,16.535) .. (107.386,16.535) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (24.261,28.648) .. controls (27.842,24.979) and (26.753,18.876) .. (22.124,16.672);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (72.793,20.252) .. controls (72.205,22.530) and (72.262,24.926) .. (72.956,27.174);\endgroup
\node at (20.038,30.057) {\footnotesize $A$};
\node at (85.868,26.366) {\footnotesize $A_1$};
\node at (30.339,19.191) {\footnotesize $a$};
\node at (60.396,26.670) {\footnotesize $a_1$};
\node at (44.732,19.614) {\footnotesize $R$};
\node at (20.743,10.019) {\color[HTML]{00586F}\footnotesize $P$};
\node at (72.531,15.804) {\color[HTML]{00586F}\footnotesize $P_1$};
\node at (37.677,47.696) {\color[HTML]{B25813}\footnotesize $Q$};
\node at (30.762,40.640) {\color[HTML]{B25813}\footnotesize $q$};
\node at (74.083,32.032) {\color[HTML]{B25813}\footnotesize $Q_1$};}
\DefFig{MB3_133.28}{%
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (22.477,51.872)--(21.569,1.467);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (38.607,51.605)--(37.712,1.867);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (49.937,51.338)--(49.032,1.067);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (64.938,51.338)--(64.036,1.200);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (5.401,24.745)--(73.941,12.545);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (4.867,14.002)--(78.341,47.580);\endgroup
\node at (61.606,11.868) {\color[HTML]{00586F}\footnotesize $A$};
\node at (65.473,54.539) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (46.671,14.268) {\color[HTML]{00586F}\footnotesize $B$};
\node at (50.672,54.405) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (35.337,16.668) {\color[HTML]{00586F}\footnotesize $C$};
\node at (39.471,54.672) {\color[HTML]{00586F}\footnotesize $C'$};
\node at (61.873,42.938) {\color[HTML]{00586F}\footnotesize $a$};
\node at (47.071,36.270) {\color[HTML]{00586F}\footnotesize $b$};
\node at (35.204,31.070) {\color[HTML]{00586F}\footnotesize $c$};
\node at (19.069,17.602) {\color[HTML]{B25813}\footnotesize $D$};
\node at (23.202,54.805) {\color[HTML]{B25813}\footnotesize $D'$};}
\DefFig{MB3_134.29}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (8.930,6.212)--(85.416,7.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (8.930,6.212)--(8.608,46.397);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (85.416,7.183)--(84.997,59.597);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (84.997,59.597)--(53.103,90.852);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (53.103,90.852)--(8.608,46.397);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (8.608,46.397)--(84.997,59.597);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on .44pt off 1.24pt] (53.579,31.255)--(8.930,6.212);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on .44pt off 1.24pt] (53.579,31.255)--(53.103,90.852);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on .44pt off 1.24pt] (53.579,31.255)--(85.416,7.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (69.050,75.225)--(8.608,46.397);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on .44pt off 1.24pt] (69.498,19.219)--(8.930,6.212);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on .44pt off 1.24pt] (69.050,75.225)--(69.498,19.219);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on .44pt off 1.24pt] (34.175,58.591)--(34.550,11.714);\endgroup
\node at (88.522,5.047) {\footnotesize $A$};
\node at (88.717,60.762) {\footnotesize $a$};
\node at (49.891,33.972) {\footnotesize $B$};
\node at (53.191,95.123) {\footnotesize $b$};
\node at (5.241,4.659) {\footnotesize $C$};
\node at (5.436,47.950) {\footnotesize $c$};
\node at (67.168,15.724) {\color[HTML]{00586F}\footnotesize $F$};
\node at (72.798,78.428) {\color[HTML]{00586F}\footnotesize $f$};
\node at (66.198,47.367) {\color[HTML]{00586F}\footnotesize $q$};
\node at (35.525,8.930) {\color[HTML]{B25813}\footnotesize $G$};
\node at (33.778,62.703) {\color[HTML]{B25813}\footnotesize $g$};
\node at (31.449,39.020) {\color[HTML]{B25813}\footnotesize $p$};}
\DefFig{MB3_135.30}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (50.570,46.636)--(43.827,22.925);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (6.405,3.484)--(43.827,22.925);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (76.529,3.147)--(43.827,22.925);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (50.570,46.636)--(6.405,3.484);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (6.405,3.484)--(76.529,3.147);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (76.529,3.147)--(50.570,46.636);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (46.369,31.864)--(29.719,15.596);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (29.719,15.596)--(56.155,15.468);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (56.155,15.468)--(46.369,31.864);\endgroup
\node at (47.985,48.547) {\color[HTML]{00586F}\footnotesize $A$};
\node at (3.484,3.147) {\color[HTML]{00586F}\footnotesize $B$};
\node at (79.113,2.697) {\color[HTML]{00586F}\footnotesize $C$};
\node at (50.345,33.825) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (29.780,11.912) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (54.952,12.024) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (43.377,19.554) {\footnotesize $N$};}
\DefFig{MB3_146.31}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (13.158,9.869)--(78.400,17.893);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (3.838,40.159)--(76.207,30.390);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (14.387,44.545)--(25.054,2.467);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (32.162,46.601)--(38.037,2.193);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (52.832,45.094)--(51.710,2.056);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (71.326,47.150)--(62.544,2.467);\endgroup
\node at (10.828,10.691) {\color[HTML]{00586F}\footnotesize $t$};
\node at (26.453,8.224) {\color[HTML]{00586F}\footnotesize $A$};
\node at (39.611,10.143) {\color[HTML]{00586F}\footnotesize $B$};
\node at (54.688,11.787) {\color[HTML]{00586F}\footnotesize $C$};
\node at (67.298,13.432) {\color[HTML]{00586F}\footnotesize $D$};
\node at (3.290,43.312) {\color[HTML]{B25813}\footnotesize $t'$};
\node at (19.052,41.530) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (36.596,38.789) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (55.785,36.185) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (72.095,34.403) {\color[HTML]{B25813}\footnotesize $D'$};}
\DefFig{MB3_151.32}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (43.584,60.604)--(8.908,9.703);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (8.908,9.703)--(71.897,9.703);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (71.897,9.703)--(43.584,60.604);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on .44pt off 1.24pt] (45.811,23.223)--(8.908,9.703);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on .44pt off 1.24pt] (45.811,23.223)--(71.897,9.703);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on .44pt off 1.24pt] (45.811,23.223)--(43.584,60.604);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on .44pt off 1.24pt] (8.908,9.703)--(54.595,18.671);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on .44pt off 1.24pt] (71.897,9.703)--(29.766,17.345);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on .44pt off 1.24pt] (45.811,23.223)--(33.952,9.703);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on .44pt off 1.24pt] (43.584,60.604)--(39.160,15.641);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on .44pt off 1.24pt] (33.952,9.703)--(44.816,39.925);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.49pt] (39.570,27.683)--(41.067,27.145);\endgroup
\node at (5.408,8.908) {\footnotesize $A$};
\node at (75.397,8.908) {\footnotesize $B$};
\node at (48.515,25.769) {\footnotesize $C$};
\node at (43.743,64.421) {\footnotesize $D$};
\node at (57.741,21.315) {\footnotesize $F$};
\node at (26.882,20.042) {\footnotesize $G$};
\node at (33.245,6.044) {\footnotesize $H$};
\node at (40.562,12.248) {\footnotesize $I$};
\node at (37.062,30.540) {\footnotesize $K$};
\node at (48.038,40.880) {\footnotesize $L$};}
\DefFig{MB3_161.33}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (12.144,26.024)--(8.029,6.022);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (8.029,6.022)--(30.684,13.621);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (30.684,13.621)--(34.799,33.623);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (34.799,33.623)--(12.144,26.024);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (30.684,13.621)--(53.338,21.221);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (12.144,26.024)--(16.260,46.026);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (16.260,46.026)--(61.568,61.224);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (61.568,61.224)--(53.338,21.221);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (34.799,33.623)--(38.914,53.625);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (34.799,33.623)--(57.453,41.222);\endgroup
\node at (5.592,3.871) {\footnotesize $A$};
\node at (30.971,10.754) {\footnotesize $B$};
\node at (37.423,31.257) {\footnotesize $C$};
\node at (9.033,26.813) {\footnotesize $D$};
\node at (55.346,19.357) {\footnotesize $E$};
\node at (60.364,42.298) {\footnotesize $F$};
\node at (63.662,64.092) {\footnotesize $G$};
\node at (39.143,57.066) {\footnotesize $H$};
\node at (13.621,48.177) {\footnotesize $I$};}
\DefFig{MB3_162.34}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (13.512,7.882)--(31.529,83.889);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (66.811,7.695)--(84.827,83.701);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.38pt,dash pattern=on .44pt off 1.24pt] (48.795,31.904)--(66.811,107.911);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.38pt,dash pattern=on .44pt off 1.24pt] (57.803,19.799)--(75.819,95.806);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.38pt,dash pattern=on .44pt off 1.24pt] (31.153,19.893)--(49.170,95.900);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (40.162,7.788)--(58.178,83.795);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (13.512,7.882)--(66.811,7.695);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on .44pt off 1.24pt] (13.512,7.882)--(48.795,31.904);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on .44pt off 1.24pt] (66.811,7.695)--(48.795,31.904);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on .44pt off 1.24pt] (31.153,19.893)--(57.803,19.799);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on .44pt off 1.24pt] (31.153,19.893)--(40.162,7.788);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (22.521,45.886)--(75.819,45.698);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on .44pt off 1.24pt] (22.521,45.886)--(57.803,69.908);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on .44pt off 1.24pt] (75.819,45.698)--(57.803,69.908);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on .44pt off 1.24pt] (40.162,57.897)--(66.811,57.803);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on .44pt off 1.24pt] (40.162,57.897)--(49.170,45.792);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (31.529,83.889)--(84.827,83.701);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (31.529,83.889)--(66.811,107.911);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (84.827,83.701)--(66.811,107.911);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (49.170,95.900)--(75.819,95.806);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (49.170,95.900)--(58.178,83.795);\endgroup
\node at (9.759,7.695) {\footnotesize $A$};
\node at (70.564,7.132) {\footnotesize $B$};
\node at (52.923,34.531) {\footnotesize $C$};
\node at (61.744,21.395) {\footnotesize $D$};
\node at (26.274,21.770) {\footnotesize $E$};
\node at (38.097,3.753) {\footnotesize $F$};
\node at (17.078,46.730) {\footnotesize $A'$};
\node at (80.323,46.542) {\footnotesize $B'$};
\node at (62.870,72.441) {\footnotesize $C'$};
\node at (72.253,59.679) {\footnotesize $D'$};
\node at (34.907,59.679) {\footnotesize $E'$};
\node at (42.601,41.663) {\footnotesize $F'$};
\node at (26.649,86.141) {\footnotesize $A''$};
\node at (90.645,85.203) {\footnotesize $B''$};
\node at (70.001,112.790) {\footnotesize $C''$};
\node at (82.012,97.589) {\footnotesize $D''$};
\node at (44.478,98.903) {\footnotesize $E''$};
\node at (52.360,79.760) {\footnotesize $F''$};}
\DefFig{MB3_164.35}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (42.504,60.517)--(11.535,7.110);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (11.535,7.110)--(73.315,6.478);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (73.315,6.478)--(42.504,60.517);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (42.188,22.437)--(11.535,7.110);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (42.188,22.437)--(73.315,6.478);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (42.188,22.437)--(42.504,60.517);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (42.346,41.477)--(27.019,33.813);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (42.346,41.477)--(57.910,33.497);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (42.346,41.477)--(26.861,14.774);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (42.346,41.477)--(57.752,14.458);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (26.861,14.774)--(57.752,14.458);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (27.019,33.813)--(57.910,33.497);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (57.910,33.497)--(42.425,6.794);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (26.861,14.774)--(42.425,6.794);\endgroup
\node at (45.506,24.807) {\footnotesize $A$};
\node at (7.742,6.794) {\footnotesize $B$};
\node at (76.633,6.162) {\footnotesize $C$};
\node at (42.504,64.309) {\footnotesize $D$};
\node at (45.506,44.558) {\footnotesize $E$};
\node at (23.543,36.184) {\footnotesize $F$};
\node at (61.149,35.236) {\footnotesize $G$};
\node at (42.188,3.318) {\footnotesize $H$};
\node at (60.833,16.591) {\footnotesize $I$};
\node at (23.385,16.591) {\footnotesize $K$};}
\DefFig{MB3_165.36}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (29.984,92.361)--(67.501,68.405);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (67.501,68.405)--(23.806,6.178);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (23.806,6.178)--(7.986,68.555);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (7.986,68.555)--(29.984,92.361);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (67.501,68.405)--(7.986,68.555);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (23.806,6.178)--(29.984,92.361);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (33.097,47.712)--(35.157,76.440);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.49pt] (31.955,47.794)--(34.240,47.631);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.49pt] (34.014,76.522)--(36.299,76.359);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.49pt] (32.525,55.747)--(34.810,55.583);\endgroup
\node at (71.117,68.706) {\footnotesize $A$};
\node at (22.751,3.164) {\footnotesize $B$};
\node at (4.972,68.857) {\footnotesize $C$};
\node at (30.134,95.827) {\footnotesize $D$};
\node at (24.861,65.241) {\footnotesize $E$};
\node at (37.969,65.090) {\footnotesize $M$};
\node at (32.696,44.448) {\color[HTML]{B25813}\footnotesize $P$};
\node at (38.421,77.596) {\color[HTML]{B25813}\footnotesize $Q$};
\node at (37.065,56.200) {\color[HTML]{B25813}\footnotesize $R$};
\node at (46.708,56.050) {\footnotesize $f$};
\node at (20.642,49.119) {\footnotesize $g$};
\node at (22.450,76.390) {\footnotesize $h$};
\node at (50.023,73.678) {\footnotesize $i$};}
\DefFig{MB3_169.37}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (77.849,30.594) .. controls (77.849,16.400) and (66.342,4.893) .. (52.147,4.893) .. controls (37.952,4.893) and (26.445,16.400) .. (26.445,30.594) .. controls (26.445,44.789) and (37.952,56.296) .. (52.147,56.296) .. controls (66.342,56.296) and (77.849,44.789) .. (77.849,30.594);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (31.859,14.815)--(50.659,4.936);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (50.659,4.936)--(75.541,19.950);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (31.859,14.815)--(75.541,19.950);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (45.268,55.359)--(31.859,14.815);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (45.268,55.359)--(75.541,19.950);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (15.978,62.551)--(6.111,32.714);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (6.111,32.714)--(21.035,15.257);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (45.268,55.359)--(50.659,4.936);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (15.978,62.551)--(21.035,15.257);\endgroup
\node at (44.467,57.968) {\footnotesize $A$};
\node at (28.860,13.873) {\footnotesize $P$};
\node at (50.289,2.230) {\footnotesize $T$};
\node at (78.282,18.951) {\footnotesize $Q$};
\node at (21.924,12.263) {\footnotesize $P'$};
\node at (13.997,65.276) {\footnotesize $Q'$};
\node at (3.097,32.948) {\footnotesize $T'$};}
\DefFig{MB3_171.38_a}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (96.713,7.314)--(28.015,43.565);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.49pt] (45.627,35.643)--(44.495,33.497);\endgroup
\begingroup\color[HTML]{00586F}\fill (36.796,37.634) .. controls (36.796,37.634) and (34.392,40.200) .. (34.392,40.200) .. controls (34.392,40.200) and (37.866,39.663) .. (37.866,39.663) .. controls (37.866,39.663) and (37.657,39.266) .. (37.657,39.266) .. controls (37.657,39.266) and (35.538,39.595) .. (35.538,39.595) .. controls (35.538,39.595) and (37.005,38.031) .. (37.005,38.031) .. controls (37.005,38.031) and (36.796,37.634) .. (36.796,37.634) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (42.868,75.215)--(59.224,6.942);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.49pt] (55.084,19.015)--(57.444,19.580);\endgroup
\begingroup\color[HTML]{00586F}\fill (58.792,13.666) .. controls (58.792,13.666) and (58.451,10.166) .. (58.451,10.166) .. controls (58.451,10.166) and (56.562,13.131) .. (56.562,13.131) .. controls (56.562,13.131) and (56.998,13.236) .. (56.998,13.236) .. controls (56.998,13.236) and (58.150,11.427) .. (58.150,11.427) .. controls (58.150,11.427) and (58.356,13.561) .. (58.356,13.561) .. controls (58.356,13.561) and (58.792,13.666) .. (58.792,13.666) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (10.601,6.460)--(96.713,7.314);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.49pt] (38.928,5.527)--(38.903,7.954);\endgroup
\begingroup\color[HTML]{00586F}\fill (50.177,7.999) .. controls (50.177,7.999) and (53.512,6.885) .. (53.512,6.885) .. controls (53.512,6.885) and (50.200,5.706) .. (50.200,5.706) .. controls (50.200,5.706) and (50.195,6.154) .. (50.195,6.154) .. controls (50.195,6.154) and (52.216,6.873) .. (52.216,6.873) .. controls (52.216,6.873) and (50.181,7.550) .. (50.181,7.550) .. controls (50.181,7.550) and (50.177,7.999) .. (50.177,7.999) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (42.868,75.215)--(10.601,6.460);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.49pt] (14.204,16.993)--(16.401,15.962);\endgroup
\begingroup\color[HTML]{B25813}\fill (15.122,13.393) .. controls (15.122,13.393) and (12.671,10.871) .. (12.671,10.871) .. controls (12.671,10.871) and (13.045,14.367) .. (13.045,14.367) .. controls (13.045,14.367) and (13.452,14.177) .. (13.452,14.177) .. controls (13.452,14.177) and (13.222,12.045) .. (13.222,12.045) .. controls (13.222,12.045) and (14.715,13.583) .. (14.715,13.583) .. controls (14.715,13.583) and (15.122,13.393) .. (15.122,13.393) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (71.150,39.551)--(10.601,6.460);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.49pt] (31.382,19.199)--(32.545,17.070);\endgroup
\begingroup\color[HTML]{B25813}\fill (20.831,10.744) .. controls (20.831,10.744) and (17.364,10.156) .. (17.364,10.156) .. controls (17.364,10.156) and (19.731,12.756) .. (19.731,12.756) .. controls (19.731,12.756) and (19.946,12.362) .. (19.946,12.362) .. controls (19.946,12.362) and (18.502,10.778) .. (18.502,10.778) .. controls (18.502,10.778) and (20.616,11.137) .. (20.616,11.137) .. controls (20.616,11.137) and (20.831,10.744) .. (20.831,10.744) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (28.015,43.565)--(59.224,6.942);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.49pt] (45.684,20.960)--(47.531,22.534);\endgroup
\begingroup\color[HTML]{B25813}\fill (54.225,14.576) .. controls (54.225,14.576) and (55.508,11.302) .. (55.508,11.302) .. controls (55.508,11.302) and (52.480,13.088) .. (52.480,13.088) .. controls (52.480,13.088) and (52.821,13.379) .. (52.821,13.379) .. controls (52.821,13.379) and (54.668,12.289) .. (54.668,12.289) .. controls (54.668,12.289) and (53.884,14.285) .. (53.884,14.285) .. controls (53.884,14.285) and (54.225,14.576) .. (54.225,14.576) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (96.713,7.314)--(42.868,75.215);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.49pt] (67.835,45.683)--(65.934,44.175);\endgroup
\begingroup\color[HTML]{B25813}\fill (49.585,64.900) .. controls (49.585,64.900) and (48.418,68.217) .. (48.418,68.217) .. controls (48.418,68.217) and (51.381,66.325) .. (51.381,66.325) .. controls (51.381,66.325) and (51.030,66.046) .. (51.030,66.046) .. controls (51.030,66.046) and (49.223,67.201) .. (49.223,67.201) .. controls (49.223,67.201) and (49.936,65.179) .. (49.936,65.179) .. controls (49.936,65.179) and (49.585,64.900) .. (49.585,64.900) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (126.951,23.822)--(85.113,45.898);\endgroup
\begingroup\color[HTML]{00586F}\fill (90.926,41.534) .. controls (90.926,41.534) and (88.522,44.099) .. (88.522,44.099) .. controls (88.522,44.099) and (91.997,43.562) .. (91.997,43.562) .. controls (91.997,43.562) and (91.787,43.166) .. (91.787,43.166) .. controls (91.787,43.166) and (89.668,43.494) .. (89.668,43.494) .. controls (89.668,43.494) and (91.136,41.931) .. (91.136,41.931) .. controls (91.136,41.931) and (90.926,41.534) .. (90.926,41.534) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (117.431,63.560)--(126.951,23.822);\endgroup
\begingroup\color[HTML]{00586F}\fill (125.614,34.323) .. controls (125.614,34.323) and (125.273,30.824) .. (125.273,30.824) .. controls (125.273,30.824) and (123.384,33.789) .. (123.384,33.789) .. controls (123.384,33.789) and (123.820,33.893) .. (123.820,33.893) .. controls (123.820,33.893) and (124.971,32.084) .. (124.971,32.084) .. controls (124.971,32.084) and (125.178,34.218) .. (125.178,34.218) .. controls (125.178,34.218) and (125.614,34.323) .. (125.614,34.323) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (93.290,63.321)--(117.431,63.560);\endgroup
\begingroup\color[HTML]{00586F}\fill (110.173,64.635) .. controls (110.173,64.635) and (113.508,63.522) .. (113.508,63.522) .. controls (113.508,63.522) and (110.196,62.342) .. (110.196,62.342) .. controls (110.196,62.342) and (110.191,62.791) .. (110.191,62.791) .. controls (110.191,62.791) and (112.212,63.509) .. (112.212,63.509) .. controls (112.212,63.509) and (110.177,64.187) .. (110.177,64.187) .. controls (110.177,64.187) and (110.173,64.635) .. (110.173,64.635) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (93.290,63.321)--(85.113,45.898);\endgroup
\begingroup\color[HTML]{B25813}\fill (89.028,51.540) .. controls (89.028,51.540) and (86.577,49.018) .. (86.577,49.018) .. controls (86.577,49.018) and (86.951,52.514) .. (86.951,52.514) .. controls (86.951,52.514) and (87.358,52.324) .. (87.358,52.324) .. controls (87.358,52.324) and (87.128,50.192) .. (87.128,50.192) .. controls (87.128,50.192) and (88.621,51.731) .. (88.621,51.731) .. controls (88.621,51.731) and (89.028,51.540) .. (89.028,51.540) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (117.431,63.560)--(85.113,45.898);\endgroup
\begingroup\color[HTML]{B25813}\fill (92.446,48.599) .. controls (92.446,48.599) and (88.980,48.011) .. (88.980,48.011) .. controls (88.980,48.011) and (91.346,50.612) .. (91.346,50.612) .. controls (91.346,50.612) and (91.562,50.218) .. (91.562,50.218) .. controls (91.562,50.218) and (90.117,48.633) .. (90.117,48.633) .. controls (90.117,48.633) and (92.231,48.993) .. (92.231,48.993) .. controls (92.231,48.993) and (92.446,48.599) .. (92.446,48.599) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (93.290,63.321)--(126.951,23.822);\endgroup
\begingroup\color[HTML]{B25813}\fill (120.664,32.967) .. controls (120.664,32.967) and (121.947,29.693) .. (121.947,29.693) .. controls (121.947,29.693) and (118.918,31.479) .. (118.918,31.479) .. controls (118.918,31.479) and (119.260,31.770) .. (119.260,31.770) .. controls (119.260,31.770) and (121.106,30.680) .. (121.106,30.680) .. controls (121.106,30.680) and (120.322,32.676) .. (120.322,32.676) .. controls (120.322,32.676) and (120.664,32.967) .. (120.664,32.967) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (36.930,9.852)--(39.157,11.912);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (36.930,11.912)--(39.157,9.852);\endgroup
\node at (56.172,34.899) {\footnotesize $A$};
\node at (59.329,3.324) {\footnotesize $B$};
\node at (6.814,6.648) {\footnotesize $C$};
\node at (24.263,44.538) {\footnotesize $D$};
\node at (100.544,7.146) {\footnotesize $E$};
\node at (42.544,79.106) {\footnotesize $F$};
\node at (38.722,25.759) {\footnotesize $G$};
\node at (74.785,41.547) {\footnotesize $H$};
\node at (33.238,11.467) {\footnotesize $Z$};
\node at (45.702,38.722) {\color[HTML]{00586F}\footnotesize $P$};
\node at (60.492,19.444) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (37.725,2.825) {\color[HTML]{00586F}\footnotesize $R$};
\node at (11.467,17.948) {\color[HTML]{B25813}\footnotesize $S$};
\node at (28.751,21.106) {\color[HTML]{B25813}\footnotesize $T$};
\node at (42.877,17.782) {\color[HTML]{B25813}\footnotesize $U$};
\node at (70.131,48.195) {\color[HTML]{B25813}\footnotesize $V$};
\node at (129.128,20.441) {\footnotesize $a$};
\node at (120.320,65.146) {\footnotesize $b$};
\node at (90.240,65.478) {\footnotesize $c$};
\node at (82.429,46.200) {\footnotesize $d$};
\node at (100.045,50.355) {\footnotesize $g$};
\node at (102.206,32.573) {\color[HTML]{00586F}\footnotesize $p$};
\node at (124.641,46.699) {\color[HTML]{00586F}\footnotesize $q$};
\node at (104.698,66.974) {\color[HTML]{00586F}\footnotesize $r$};
\node at (86.916,57.667) {\color[HTML]{B25813}\footnotesize $s$};
\node at (110.183,56.172) {\color[HTML]{B25813}\footnotesize $t$};
\node at (115.833,41.879) {\color[HTML]{B25813}\footnotesize $u$};}
\DefFig{MB3_173.38_b}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (48.765,35.742) .. controls (48.765,24.645) and (39.770,15.650) .. (28.673,15.650) .. controls (17.577,15.650) and (8.582,24.645) .. (8.582,35.742) .. controls (8.582,46.838) and (17.577,55.833) .. (28.673,55.833) .. controls (39.770,55.833) and (48.765,46.838) .. (48.765,35.742);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (52.318,18.751) .. controls (52.318,9.781) and (45.046,2.509) .. (36.076,2.509) .. controls (27.106,2.509) and (19.834,9.781) .. (19.834,18.751) .. controls (19.834,27.722) and (27.106,34.994) .. (36.076,34.994) .. controls (45.046,34.994) and (52.318,27.722) .. (52.318,18.751);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (44.226,48.461)--(7.882,65.470);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (44.226,48.461)--(1.769,24.612);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (44.226,48.461)--(51.244,12.942);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (51.244,12.942)--(25.094,45.845);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (51.244,12.942)--(3.539,12.708);\endgroup
\node at (48.419,49.545) {\footnotesize $A$};
\node at (55.175,13.351) {\footnotesize $B$};
\node at (24.772,41.180) {\footnotesize $G$};
\node at (28.955,59.679) {\footnotesize $P$};
\node at (51.636,30.885) {\footnotesize $Q$};
\node at (17.695,9.652) {\footnotesize $R$};
\node at (6.113,30.563) {\footnotesize $T$};
\node at (32.816,30.885) {\footnotesize $U$};
\node at (23.486,20.429) {\footnotesize $Z$};}
\DefFig{MB3_175.39}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (41.804,29.996) .. controls (41.804,19.314) and (33.145,10.655) .. (22.463,10.655) .. controls (11.781,10.655) and (3.122,19.314) .. (3.122,29.996) .. controls (3.122,40.678) and (11.781,49.337) .. (22.463,49.337) .. controls (33.145,49.337) and (41.804,40.678) .. (41.804,29.996);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (78.586,29.860) .. controls (78.586,15.843) and (67.223,4.479) .. (53.205,4.479) .. controls (39.188,4.479) and (27.824,15.843) .. (27.824,29.860) .. controls (27.824,43.878) and (39.188,55.241) .. (53.205,55.241) .. controls (67.223,55.241) and (78.586,43.878) .. (78.586,29.860);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (33.511,45.871)--(33.371,14.024);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (33.511,45.871)--(48.247,4.968);\endgroup
\node at (44.654,25.245) {\footnotesize $A$};
\node at (47.233,2.850) {\footnotesize $B$};
\node at (32.982,49.676) {\footnotesize $P$};
\node at (32.167,10.587) {\footnotesize $Z$};}
\DefFig{MB3_176.40}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (116.003,68.577)--(67.978,104.134);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.49pt] (90.831,84.790)--(93.149,87.921);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (97.027,11.915)--(67.978,104.134);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.49pt] (80.644,57.439)--(84.360,58.610);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (97.027,11.915)--(116.003,68.577);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.49pt] (104.668,40.865)--(108.362,39.628);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (37.274,12.453)--(67.978,104.134);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.49pt] (50.779,58.912)--(54.473,57.675);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (37.274,12.453)--(116.003,68.577);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.49pt] (75.507,42.101)--(77.769,38.929);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (37.274,12.453)--(97.027,11.915);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.49pt] (67.168,14.132)--(67.133,10.236);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (19.320,69.448)--(67.978,104.134);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.49pt] (42.518,88.377)--(44.780,85.205);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (19.320,69.448)--(116.003,68.577);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.49pt] (67.679,70.960)--(67.644,67.065);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (19.320,69.448)--(97.027,11.915);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.49pt] (59.333,42.247)--(57.014,39.116);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (19.320,69.448)--(37.274,12.453);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.49pt] (30.155,41.535)--(26.439,40.365);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (65.757,51.673)--(69.284,54.938);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (65.757,54.938)--(69.284,51.673);\endgroup
\node at (67.652,110.823) {\footnotesize $A$};
\node at (121.352,70.021) {\footnotesize $B$};
\node at (100.293,6.844) {\footnotesize $C$};
\node at (32.905,8.160) {\footnotesize $D$};
\node at (13.162,71.074) {\footnotesize $E$};
\node at (67.652,60.018) {\footnotesize $Z$};
\node at (102.399,90.553) {\color[HTML]{00586F}\footnotesize $A.B$};
\node at (113.94,40.559) {\color[HTML]{00586F}\footnotesize $B.C$};
\node at (66.862,5.528) {\color[HTML]{00586F}\footnotesize $C.D$};
\node at (17.637,41.328) {\color[HTML]{00586F}\footnotesize $D.E$};
\node at (33.168,90.553) {\color[HTML]{00586F}\footnotesize $A.E$};
\node at (93.186,62.387) {\color[HTML]{B25813}\footnotesize $A.C$};
\node at (41.591,62.650) {\color[HTML]{B25813}\footnotesize $A.D$};
\node at (80.814,33.694) {\color[HTML]{B25813}\footnotesize $B.D$};
\node at (67.389,75.549) {\color[HTML]{B25813}\footnotesize $B.E$};
\node at (53.964,33.694) {\color[HTML]{B25813}\footnotesize $C.E$};}
\DefFig{MB3_190.41}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (16.518,3.053) .. controls (15.322,5.358) and (14.341,8.041) .. (13.632,11.005) .. controls (12.922,13.969) and (12.485,17.214) .. (12.350,20.603) .. controls (12.215,23.992) and (12.384,27.524) .. (12.854,31.037) .. controls (13.323,34.550) and (14.092,38.044) .. (15.125,41.357) .. controls (16.157,44.670) and (17.452,47.802) .. (18.943,50.619) .. controls (20.433,53.435) and (22.119,55.936) .. (23.919,58.031);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.35pt,dash pattern=on .44pt off 1.24pt] (43.458,26.204) .. controls (41.817,24.435) and (40.130,22.681) .. (38.434,20.978) .. controls (36.737,19.276) and (35.032,17.626) .. (33.353,16.063) .. controls (31.675,14.500) and (30.024,13.025) .. (28.435,11.665) .. controls (26.846,10.305) and (25.319,9.062) .. (23.882,7.956) .. controls (22.445,6.849) and (21.099,5.880) .. (19.866,5.060) .. controls (18.633,4.240) and (17.512,3.570) .. (16.518,3.053);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (67.801,23.938) .. controls (66.312,21.620) and (64.396,19.317) .. (62.115,17.134) .. controls (59.834,14.950) and (57.187,12.887) .. (54.284,11.041) .. controls (51.380,9.195) and (48.221,7.568) .. (44.947,6.236) .. controls (41.674,4.904) and (38.288,3.869) .. (34.944,3.172) .. controls (31.600,2.475) and (28.300,2.117) .. (25.186,2.102) .. controls (22.072,2.087) and (19.145,2.415) .. (16.518,3.053);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.35pt,dash pattern=on .44pt off 1.24pt] (43.458,26.204) .. controls (45.199,25.996) and (46.910,25.799) .. (48.571,25.614) .. controls (50.232,25.429) and (51.843,25.256) .. (53.386,25.098) .. controls (54.929,24.940) and (56.404,24.795) .. (57.796,24.666) .. controls (59.189,24.538) and (60.498,24.424) .. (61.712,24.327) .. controls (62.927,24.229) and (64.047,24.148) .. (65.064,24.083) .. controls (66.081,24.019) and (66.995,23.970) .. (67.801,23.938);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (23.919,58.031) .. controls (26.619,57.780) and (29.530,57.163) .. (32.533,56.185) .. controls (35.536,55.207) and (38.629,53.869) .. (41.673,52.220) .. controls (44.718,50.571) and (47.711,48.611) .. (50.516,46.430) .. controls (53.320,44.248) and (55.932,41.846) .. (58.238,39.335) .. controls (60.543,36.824) and (62.539,34.207) .. (64.151,31.602) .. controls (65.762,28.997) and (66.989,26.407) .. (67.801,23.938);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.35pt,dash pattern=on .44pt off 1.24pt] (43.458,26.204) .. controls (42.358,28.357) and (41.210,30.537) .. (40.038,32.694) .. controls (38.867,34.851) and (37.672,36.985) .. (36.481,39.048) .. controls (35.290,41.111) and (34.103,43.103) .. (32.946,44.983) .. controls (31.789,46.862) and (30.662,48.629) .. (29.588,50.249) .. controls (28.513,51.868) and (27.492,53.342) .. (26.542,54.645) .. controls (25.592,55.948) and (24.713,57.081) .. (23.919,58.031);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (8.857,13.592) .. controls (8.715,16.343) and (8.911,19.348) .. (9.453,22.485) .. controls (9.996,25.622) and (10.885,28.890) .. (12.092,32.143) .. controls (13.300,35.396) and (14.824,38.633) .. (16.597,41.703) .. controls (18.371,44.773) and (20.393,47.676) .. (22.567,50.281) .. controls (24.741,52.887) and (27.067,55.195) .. (29.436,57.114) .. controls (31.804,59.034) and (34.215,60.566) .. (36.565,61.667);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.35pt,dash pattern=on .44pt off 1.24pt] (43.458,26.204) .. controls (41.289,25.196) and (39.068,24.201) .. (36.846,23.243) .. controls (34.623,22.284) and (32.397,21.360) .. (30.218,20.492) .. controls (28.039,19.624) and (25.906,18.812) .. (23.864,18.071) .. controls (21.822,17.330) and (19.870,16.660) .. (18.047,16.073) .. controls (16.223,15.486) and (14.528,14.982) .. (12.988,14.567) .. controls (11.449,14.153) and (10.066,13.827) .. (8.857,13.592);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (64.412,13.806) .. controls (62.268,12.341) and (59.721,11.033) .. (56.860,9.950) .. controls (53.999,8.866) and (50.825,8.009) .. (47.470,7.425) .. controls (44.115,6.841) and (40.581,6.532) .. (37.030,6.516) .. controls (33.478,6.499) and (29.911,6.776) .. (26.491,7.331) .. controls (23.072,7.885) and (19.802,8.717) .. (16.822,9.780) .. controls (13.843,10.842) and (11.155,12.136) .. (8.857,13.592);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.35pt,dash pattern=on .44pt off 1.24pt] (43.458,26.204) .. controls (44.978,25.333) and (46.469,24.476) .. (47.913,23.641) .. controls (49.357,22.807) and (50.755,21.995) .. (52.090,21.214) .. controls (53.425,20.434) and (54.698,19.685) .. (55.895,18.976) .. controls (57.093,18.267) and (58.216,17.597) .. (59.255,16.973) .. controls (60.293,16.348) and (61.246,15.770) .. (62.107,15.241) .. controls (62.969,14.712) and (63.738,14.233) .. (64.412,13.806);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (36.565,61.667) .. controls (39.041,60.561) and (41.564,59.026) .. (44.025,57.106) .. controls (46.486,55.187) and (48.884,52.883) .. (51.108,50.285) .. controls (53.332,47.688) and (55.381,44.798) .. (57.159,41.744) .. controls (58.937,38.690) and (60.443,35.473) .. (61.612,32.241) .. controls (62.781,29.009) and (63.612,25.763) .. (64.081,22.647) .. controls (64.549,19.530) and (64.655,16.544) .. (64.412,13.806);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.35pt,dash pattern=on .44pt off 1.24pt] (43.458,26.204) .. controls (43.257,28.635) and (43.011,31.091) .. (42.725,33.514) .. controls (42.439,35.937) and (42.114,38.328) .. (41.758,40.635) .. controls (41.401,42.941) and (41.012,45.163) .. (40.601,47.254) .. controls (40.190,49.345) and (39.757,51.305) .. (39.311,53.098) .. controls (38.865,54.891) and (38.407,56.517) .. (37.946,57.952) .. controls (37.485,59.386) and (37.022,60.629) .. (36.565,61.667);\endgroup
\node at (12.645,3.124) {\color[HTML]{00586F}\footnotesize $A$};
\node at (71.261,24.101) {\color[HTML]{00586F}\footnotesize $B$};
\node at (23.059,61.442) {\color[HTML]{00586F}\footnotesize $C$};
\node at (4.761,13.836) {\color[HTML]{B25813}\footnotesize $A_1$};
\node at (68.434,13.687) {\color[HTML]{B25813}\footnotesize $B_1$};
\node at (37.639,65.459) {\color[HTML]{B25813}\footnotesize $C_1$};
\node at (46.565,29.308) {\footnotesize $P$};}
\DefFig{MB3_194.42_a}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.761,4.317)--(75.838,3.942);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (75.838,3.942)--(100.053,47.680);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (100.053,47.680)--(33.977,48.055);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (33.977,48.055)--(9.761,4.317);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (40.453,34.164)--(40.641,90.292);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (60.257,22.901)--(60.371,57.066);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (60.429,74.335)--(60.467,85.786);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (83.440,29.791)--(83.643,90.610);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (60.429,74.335)--(83.612,81.225);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (60.371,57.066)--(83.612,81.225);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (60.257,22.901)--(83.440,29.791);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (60.371,57.066)--(60.429,74.335);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (60.371,57.066)--(83.554,63.955);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (60.257,22.901)--(37.074,16.012);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on .44pt off 1.24pt] (40.540,60.069)--(60.371,57.066);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on .44pt off 1.24pt] (40.599,77.714)--(60.429,74.335);\endgroup
\node at (5.819,4.881) {\footnotesize $M$};
\node at (103.244,51.059) {\footnotesize $N$};
\node at (41.110,30.786) {\footnotesize $A$};
\node at (37.168,91.043) {\footnotesize $B$};
\node at (36.980,61.571) {\footnotesize $F$};
\node at (36.980,79.029) {\footnotesize $G$};
\node at (56.127,53.875) {\footnotesize $P$};
\node at (87.288,82.220) {\footnotesize $Q$};
\node at (64.199,78.653) {\footnotesize $S$};
\node at (87.476,64.387) {\footnotesize $R$};
\node at (34.164,13.891) {\footnotesize $O$};
\node at (60.257,18.584) {\color[HTML]{00586F}\footnotesize $T$};
\node at (84.660,26.843) {\color[HTML]{00586F}\footnotesize $U$};}
\DefFig{MB3_202.43}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (5.555,6.666)--(6.146,63.164);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (5.555,6.666)--(66.179,6.031);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (5.555,6.666)--(60.695,38.447);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (28.567,6.425)--(28.709,20.011);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (50.944,6.191)--(51.224,32.988);\endgroup
\node at (9.047,60.786) {\footnotesize $\Lambda$};
\node at (70.150,6.825) {\color[HTML]{00586F}\footnotesize $\Delta$};
\node at (35.075,3.174) {\color[HTML]{00586F}\footnotesize $D$};
\node at (62.373,41.900) {\color[HTML]{B25813}\footnotesize $\Phi$};
\node at (36.662,28.727) {\color[HTML]{B25813}\footnotesize $Q$};}
\DefFig{MB3_213.44}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (12.006,2.537)--(83.366,2.029);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (83.366,2.029)--(97.740,57.832);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (97.740,57.832)--(26.380,58.340);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (26.380,58.340)--(12.006,2.537);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (41.599,31.960)--(41.764,65.949);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (58.458,51.153)--(58.624,85.141);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (52.590,24.012)--(52.793,65.610);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (24.739,12.767)--(41.599,31.960);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (41.764,65.949)--(58.624,85.141);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (48.701,9.301)--(75.926,8.962);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (41.599,31.960)--(58.458,51.153);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (52.590,24.012)--(38.934,8.466);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (52.793,65.610)--(66.449,81.157);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (52.590,24.012)--(78.399,35.051);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (52.590,24.012)--(68.286,18.190);\endgroup
\node at (8.793,4.904) {\footnotesize $M$};
\node at (100.953,61.045) {\footnotesize $N$};
\node at (52.759,19.447) {\footnotesize $A$};
\node at (48.870,66.118) {\footnotesize $B$};
\node at (22.321,10.146) {\footnotesize $T$};
\node at (45.488,9.301) {\color[HTML]{00586F}\footnotesize $P$};
\node at (78.462,8.624) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (38.555,67.302) {\color[HTML]{00586F}\footnotesize $P'$};
\node at (60.538,88.608) {\color[HTML]{00586F}\footnotesize $Q'$};
\node at (37.540,33.989) {\color[HTML]{B25813}\footnotesize $R$};
\node at (61.383,51.576) {\color[HTML]{B25813}\footnotesize $S$};
\node at (36.695,5.580) {\color[HTML]{B25813}\footnotesize $D$};
\node at (67.809,83.705) {\color[HTML]{B25813}\footnotesize $C$};
\node at (79.984,37.709) {\color[HTML]{B25813}\footnotesize $F$};
\node at (70.853,17.417) {\color[HTML]{B25813}\footnotesize $G$};}
\DefFig{MB3_229.45_a}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (9.349,18.585)--(29.417,50.966);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (9.349,18.585)--(9.168,2.053);\endgroup
\begingroup\color[HTML]{00586F}\fill (9.168,2.053) .. controls (9.075,2.907) and (8.620,3.514) .. (8.175,4.146) .. controls (7.913,4.538) and (8.357,4.822) .. (8.609,4.417) .. controls (9.021,3.610) and (9.140,3.258) .. (9.231,3.131) .. controls (9.212,2.755) and (9.193,2.429) .. (9.168,2.053) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (9.168,2.053) .. controls (9.280,2.905) and (9.749,3.502) .. (10.207,4.124) .. controls (10.478,4.510) and (10.040,4.803) .. (9.779,4.405) .. controls (9.350,3.607) and (9.223,3.257) .. (9.129,3.132) .. controls (9.140,2.756) and (9.152,2.430) .. (9.168,2.053) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (29.417,50.966)--(29.593,67.041);\endgroup
\begingroup\color[HTML]{00586F}\fill (29.593,67.041) .. controls (29.697,66.149) and (30.203,65.514) .. (30.698,64.853) .. controls (30.990,64.443) and (30.496,64.147) .. (30.216,64.569) .. controls (29.757,65.414) and (29.625,65.782) .. (29.523,65.915) .. controls (29.545,66.308) and (29.566,66.648) .. (29.593,67.041) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (29.593,67.041) .. controls (29.469,66.151) and (28.949,65.527) .. (28.440,64.877) .. controls (28.139,64.474) and (28.626,64.167) .. (28.916,64.584) .. controls (29.393,65.418) and (29.533,65.783) .. (29.637,65.913) .. controls (29.625,66.307) and (29.611,66.648) .. (29.593,67.041) -- cycle;\endgroup
\node at (6.727,19.269) {\footnotesize $A_1$};
\node at (32.153,50.852) {\footnotesize $A_2$};
\node at (6.499,8.095) {\color[HTML]{00586F}\footnotesize $P_1$};
\node at (32.381,60.771) {\color[HTML]{00586F}\footnotesize $P_2$};}
\DefFig{MB3_229.45_b}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (19.996,7.445)--(52.967,63.178);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (19.996,7.445)--(20.507,39.987);\endgroup
\begingroup\color[HTML]{B25813}\fill (20.507,39.987) .. controls (20.673,38.321) and (21.516,37.133) .. (22.339,35.897) .. controls (22.824,35.131) and (21.992,34.581) .. (21.526,35.372) .. controls (20.766,36.949) and (20.547,37.638) .. (20.379,37.885) .. controls (20.419,38.619) and (20.458,39.254) .. (20.507,39.987) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\fill (20.507,39.987) .. controls (20.290,38.327) and (19.410,37.167) .. (18.548,35.957) .. controls (18.039,35.206) and (18.853,34.631) .. (19.344,35.406) .. controls (20.153,36.959) and (20.394,37.640) .. (20.570,37.882) .. controls (20.553,38.616) and (20.534,39.253) .. (20.507,39.987) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (52.967,63.178)--(52.399,27.020);\endgroup
\begingroup\color[HTML]{B25813}\fill (52.399,27.020) .. controls (52.257,28.830) and (51.511,30.119) .. (50.784,31.460) .. controls (50.354,32.291) and (51.095,32.891) .. (51.507,32.033) .. controls (52.178,30.321) and (52.371,29.573) .. (52.520,29.305) .. controls (52.482,28.508) and (52.445,27.817) .. (52.399,27.020) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\fill (52.399,27.020) .. controls (52.597,28.825) and (53.383,30.089) .. (54.153,31.407) .. controls (54.608,32.224) and (53.886,32.847) .. (53.447,32.003) .. controls (52.723,30.312) and (52.507,29.571) .. (52.350,29.308) .. controls (52.363,28.510) and (52.377,27.818) .. (52.399,27.020) -- cycle;\endgroup
\node at (14.678,5.318) {\footnotesize $A_1$};
\node at (58.498,62.114) {\footnotesize $A_2$};
\node at (14.890,24.037) {\color[HTML]{B25813}\footnotesize $P_1$};
\node at (57.860,44.671) {\color[HTML]{B25813}\footnotesize $P_2$};}
\DefFig{MB3_233.46}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (40.695,22.293)--(8.875,4.888);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (8.875,4.888)--(20.195,35.244);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (20.195,35.244)--(30.369,16.644);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (40.695,22.293)--(77.258,42.293);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (40.695,22.293)--(20.695,58.856);\endgroup
\node at (6.303,3.087) {\footnotesize $E$};
\node at (31.385,14.278) {\footnotesize $D$};
\node at (41.418,19.809) {\footnotesize $A$};
\node at (20.709,37.817) {\footnotesize $M$};
\node at (14.278,11.191) {\footnotesize $\alpha$};
\node at (77.306,39.103) {\color[HTML]{00586F}\footnotesize $B$};
\node at (19.680,55.567) {\color[HTML]{B25813}\footnotesize $C$};}
\DefFig{MB3_237.42_b}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (5.111,13.574)--(76.870,13.421);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (47.101,14.321)--(47.098,12.649);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (32.050,13.517)--(32.089,32.119);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.42pt,dash pattern=on .44pt off 1.24pt] (17.000,13.549)--(17.040,32.152);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (17.040,32.152)--(17.064,43.439);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (71.903,13.432)--(71.879,2.145);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (56.854,13.464)--(56.830,2.177);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (32.089,32.119)--(32.114,43.407);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (56.830,2.177)--(71.879,2.145);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (32.114,43.407)--(17.064,43.439);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (17.040,32.152)--(32.089,32.119);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (17.064,43.439)--(71.879,2.145);\endgroup
\node at (15.886,10.869) {\footnotesize $E$};
\node at (31.771,10.730) {\footnotesize $A$};
\node at (46.821,10.033) {\footnotesize $C$};
\node at (59.362,16.025) {\footnotesize $A_1$};
\node at (72.739,16.025) {\footnotesize $E_1$};
\node at (14.213,33.583) {\footnotesize $D$};
\node at (34.697,34.001) {\footnotesize $B$};
\node at (32.189,45.706) {\footnotesize $K$};
\node at (16.025,45.706) {\footnotesize $L$};
\node at (54.624,2.648) {\footnotesize $H$};
\node at (74.133,2.926) {\footnotesize $I$};}
\DefFig{MB3_252.47}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (6.503,5.535)--(35.146,13.975);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (35.146,13.975)--(21.390,53.728);\endgroup
\begingroup\color[HTML]{00586F}\fill (21.390,53.728) .. controls (21.849,52.741) and (22.569,52.182) .. (23.290,51.590) .. controls (23.723,51.218) and (23.393,50.716) .. (22.965,51.107) .. controls (22.203,51.921) and (21.932,52.298) .. (21.786,52.416) .. controls (21.645,52.873) and (21.526,53.269) .. (21.390,53.728) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (21.390,53.728) .. controls (21.640,52.669) and (21.419,51.784) .. (21.219,50.873) .. controls (21.108,50.313) and (21.677,50.122) .. (21.772,50.694) .. controls (21.868,51.805) and (21.848,52.269) .. (21.890,52.452) .. controls (21.718,52.898) and (21.567,53.284) .. (21.390,53.728) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (6.503,5.535)--(24.768,18.403);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (24.768,18.403)--(8.388,65.740);\endgroup
\begingroup\color[HTML]{B25813}\fill (8.388,65.740) .. controls (8.847,64.753) and (9.567,64.194) .. (10.288,63.602) .. controls (10.721,63.230) and (10.391,62.728) .. (9.963,63.119) .. controls (9.201,63.933) and (8.930,64.311) .. (8.783,64.428) .. controls (8.643,64.885) and (8.523,65.281) .. (8.388,65.740) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\fill (8.388,65.740) .. controls (8.637,64.681) and (8.416,63.796) .. (8.216,62.885) .. controls (8.106,62.325) and (8.675,62.135) .. (8.770,62.706) .. controls (8.866,63.817) and (8.846,64.282) .. (8.888,64.465) .. controls (8.716,64.910) and (8.565,65.296) .. (8.388,65.740) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (30.158,25.427)--(31.989,26.061);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (27.805,32.227)--(29.636,32.861);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (14.532,45.024)--(16.362,45.657);\endgroup
\node at (3.874,4.290) {\footnotesize $O$};
\node at (26.567,46.908) {\color[HTML]{00586F}\footnotesize $P$};
\node at (32.240,33.901) {\color[HTML]{00586F}\footnotesize $A$};
\node at (34.316,26.567) {\color[HTML]{00586F}\footnotesize $N$};
\node at (37.499,13.560) {\color[HTML]{00586F}\footnotesize $M$};
\node at (13.699,58.116) {\color[HTML]{B25813}\footnotesize $P$};
\node at (11.762,46.354) {\color[HTML]{B25813}\footnotesize $A_1$};
\node at (20.756,19.787) {\color[HTML]{B25813}\footnotesize $M_1$};}
\DefFig{MB3_254.48}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (4.838,5.469)--(79.086,5.889);\endgroup
\begingroup\color[HTML]{00586F}\fill (4.838,5.469) .. controls (5.695,5.568) and (6.299,5.998) .. (6.927,6.418) .. controls (7.317,6.666) and (7.610,6.261) .. (7.207,6.022) .. controls (6.402,5.629) and (6.049,5.513) .. (5.923,5.428) .. controls (5.545,5.440) and (5.216,5.452) .. (4.838,5.469) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (4.838,5.469) .. controls (5.696,5.379) and (6.305,4.956) .. (6.938,4.544) .. controls (7.331,4.300) and (7.618,4.708) .. (7.213,4.943) .. controls (6.403,5.326) and (6.049,5.438) .. (5.923,5.522) .. controls (5.544,5.506) and (5.216,5.490) .. (4.838,5.469) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (79.086,5.889) .. controls (78.193,5.790) and (77.564,5.360) .. (76.909,4.940) .. controls (76.503,4.692) and (76.198,5.097) .. (76.618,5.336) .. controls (77.457,5.729) and (77.824,5.844) .. (77.955,5.930) .. controls (78.350,5.918) and (78.692,5.906) .. (79.086,5.889) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (79.086,5.889) .. controls (78.192,5.979) and (77.558,6.401) .. (76.899,6.814) .. controls (76.490,7.058) and (76.190,6.649) .. (76.612,6.415) .. controls (77.455,6.032) and (77.824,5.920) .. (77.956,5.836) .. controls (78.350,5.852) and (78.692,5.868) .. (79.086,5.889) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (27.022,6.646)--(27.034,4.543);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (57.204,6.817)--(57.216,4.714);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (33.758,5.633)--(33.733,10.050);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (62.574,5.796)--(62.529,13.788);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (33.733,10.050)--(62.529,13.788);\endgroup
\node at (5.784,2.419) {\color[HTML]{00586F}\footnotesize $P$};
\node at (77.824,2.945) {\color[HTML]{00586F}\footnotesize $P'$};
\node at (26.818,2.945) {\footnotesize $A$};
\node at (57.632,2.734) {\footnotesize $A'$};
\node at (33.654,3.365) {\footnotesize $C$};
\node at (62.995,3.786) {\footnotesize $C'$};
\node at (32.707,12.199) {\color[HTML]{B25813}\footnotesize $B$};
\node at (63.521,16.091) {\color[HTML]{B25813}\footnotesize $B'$};}
\DefFig{MB3_255.49}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.375pt] (39.315,19.019)--(51.059,33.316);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (39.315,19.019)--(79.907,6.127);\endgroup
\begingroup\color[HTML]{00586F}\fill (79.907,6.127) .. controls (78.834,6.334) and (77.930,6.018) .. (77.000,5.724) .. controls (76.428,5.558) and (76.244,6.192) .. (76.827,6.342) .. controls (77.959,6.531) and (78.431,6.542) .. (78.618,6.603) .. controls (79.069,6.440) and (79.458,6.296) .. (79.907,6.127) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (79.907,6.127) .. controls (78.911,6.577) and (78.355,7.356) .. (77.765,8.133) .. controls (77.394,8.599) and (76.878,8.187) .. (77.268,7.729) .. controls (78.083,6.921) and (78.462,6.639) .. (78.579,6.482) .. controls (79.041,6.355) and (79.443,6.248) .. (79.907,6.127) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (51.059,33.316)--(45.858,16.941);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (39.315,19.019)--(35.358,61.908);\endgroup
\begingroup\color[HTML]{00586F}\fill (35.358,61.908) .. controls (35.585,60.840) and (36.227,60.130) .. (36.860,59.387) .. controls (37.236,58.925) and (36.723,58.509) .. (36.358,58.988) .. controls (35.743,59.957) and (35.550,60.388) .. (35.421,60.536) .. controls (35.396,61.015) and (35.377,61.429) .. (35.358,61.908) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (35.358,61.908) .. controls (35.331,60.816) and (34.829,60.001) .. (34.343,59.155) .. controls (34.058,58.632) and (34.638,58.317) .. (34.909,58.855) .. controls (35.336,59.920) and (35.448,60.378) .. (35.548,60.548) .. controls (35.485,61.023) and (35.427,61.434) .. (35.358,61.908) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (51.059,33.316)--(38.106,32.121);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (39.315,19.019)--(71.295,34.102);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (39.315,19.019)--(3.319,2.042);\endgroup
\begingroup\color[HTML]{00586F}\fill (3.319,2.042) .. controls (4.246,2.621) and (4.693,3.467) .. (5.175,4.315) .. controls (5.481,4.826) and (6.047,4.486) .. (5.722,3.980) .. controls (5.021,3.071) and (4.682,2.742) .. (4.587,2.570) .. controls (4.146,2.383) and (3.763,2.223) .. (3.319,2.042) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (3.319,2.042) .. controls (4.355,2.390) and (5.292,2.197) .. (6.253,2.029) .. controls (6.842,1.940) and (6.940,2.593) .. (6.342,2.664) .. controls (5.195,2.702) and (4.726,2.650) .. (4.533,2.685) .. controls (4.108,2.464) and (3.741,2.270) .. (3.319,2.042) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (51.059,33.316)--(54.437,26.151);\endgroup
\node at (38.677,15.956) {\footnotesize $A$};
\node at (51.441,36.124) {\footnotesize $B$};
\node at (70.716,11.999) {\color[HTML]{00586F}\footnotesize $P$};
\node at (32.677,54.250) {\color[HTML]{00586F}\footnotesize $P'$};
\node at (13.658,10.467) {\color[HTML]{00586F}\footnotesize $P''$};
\node at (45.187,13.913) {\color[HTML]{B25813}\footnotesize $C$};
\node at (34.847,33.699) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (56.420,23.742) {\color[HTML]{B25813}\footnotesize $C''$};}
\DefFig{MB3_303.50}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (10.840,59.418)--(10.840,4.015);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (10.840,19.271)--(45.567,19.271);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (34.439,3.538)--(68.866,52.211);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (30.713,5.420) .. controls (36.935,9.635) and (42.205,14.518) .. (45.567,19.271) .. controls (48.929,24.023) and (49.983,30.110) .. (50.786,37.136);\endgroup
\node at (6.022,20.274) {\footnotesize $F'$};
\node at (10.840,63.232) {\footnotesize $H$};
\node at (49.983,19.070) {\color[HTML]{B25813}\footnotesize $F$};
\node at (70.257,55.804) {\color[HTML]{B25813}\footnotesize $G$};}
\DefFig{MB3_313.51}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.34pt] (18.399,66.442)--(18.399,1.898);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (7.447,36.947) .. controls (14.943,31.347) and (22.439,31.496) .. (29.936,37.395);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (4.381,29.707) .. controls (14.262,34.146) and (24.143,33.892) .. (34.024,28.944);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (56.499,65.905)--(43.501,8.509);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (38.123,52.197) .. controls (46.203,44.680) and (55.459,42.361) .. (65.893,45.239);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (38.020,44.470) .. controls (48.665,46.959) and (58.139,44.275) .. (66.441,36.419);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.31pt,dash pattern=on 2.25pt off 1.50pt] (18.399,41.834)--(59.133,41.834);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.31pt,dash pattern=on 2.25pt off 1.50pt] (18.399,49.480)--(41.400,49.480);\endgroup
\node at (15.187,29.497) {\color[HTML]{00586F}\footnotesize $A$};
\node at (15.479,36.361) {\color[HTML]{00586F}\footnotesize $B$};
\node at (21.174,36.361) {\color[HTML]{00586F}\footnotesize $C$};
\node at (21.466,15.917) {\color[HTML]{00586F}\footnotesize $c$};
\node at (57.973,38.843) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (45.998,51.109) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (55.490,47.459) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (49.065,17.377) {\color[HTML]{B25813}\footnotesize $c'$};
\node at (15.187,42.494) {\footnotesize $F$};
\node at (15.333,49.941) {\footnotesize $G$};}
\DefFig{MB3_321.52}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (8.937,47.730)--(31.550,58.102);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (32.898,57.238)--(32.898,7.987);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.45pt] (32.898,57.238) .. controls (32.898,56.713) and (32.472,56.287) .. (31.947,56.287) .. controls (31.422,56.287) and (30.996,56.713) .. (30.996,57.238) .. controls (30.996,57.763) and (31.422,58.189) .. (31.947,58.189) .. controls (32.472,58.189) and (32.898,57.763) .. (32.898,57.238);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (19.206,74.923)--(50.271,58.266);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (50.772,57.428)--(50.772,30.806);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.45pt] (50.772,57.428) .. controls (50.772,56.903) and (50.347,56.477) .. (49.822,56.477) .. controls (49.297,56.477) and (48.871,56.903) .. (48.871,57.428) .. controls (48.871,57.953) and (49.297,58.379) .. (49.822,58.379) .. controls (50.347,58.379) and (50.772,57.953) .. (50.772,57.428);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (100.024,77.965)--(88.140,53.662);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (88.044,53.245)--(88.044,16.544);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.45pt] (89.945,53.245) .. controls (89.945,52.719) and (89.520,52.294) .. (88.994,52.294) .. controls (88.469,52.294) and (88.044,52.719) .. (88.044,53.245) .. controls (88.044,53.770) and (88.469,54.195) .. (88.994,54.195) .. controls (89.520,54.195) and (89.945,53.770) .. (89.945,53.245);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (83.290,90.326)--(64.206,80.135);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (63.703,79.296)--(63.703,33.088);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.45pt] (65.605,79.296) .. controls (65.605,78.771) and (65.179,78.346) .. (64.654,78.346) .. controls (64.129,78.346) and (63.703,78.771) .. (63.703,79.296) .. controls (63.703,79.821) and (64.129,80.247) .. (64.654,80.247) .. controls (65.179,80.247) and (65.605,79.821) .. (65.605,79.296);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (32.898,7.987)--(50.772,30.806);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (43.622,21.678)--(88.044,16.544);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (71.963,18.402)--(63.703,33.088);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (66.007,25.866)--(68.669,27.387);\endgroup
\node at (7.226,44.878) {\color[HTML]{00586F}\footnotesize $A$};
\node at (17.114,78.536) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (102.306,82.339) {\color[HTML]{00586F}\footnotesize $A''$};
\node at (88.804,92.607) {\color[HTML]{00586F}\footnotesize $A'''$};
\node at (32.517,61.802) {\footnotesize $F$};
\node at (54.576,61.421) {\footnotesize $F'$};
\node at (82.719,54.766) {\footnotesize $F''$};
\node at (61.421,84.240) {\footnotesize $F'''$};
\node at (32.517,4.183) {\color[HTML]{00586F}\footnotesize $G$};
\node at (46.589,32.327) {\color[HTML]{00586F}\footnotesize $G'$};
\node at (92.607,13.311) {\color[HTML]{00586F}\footnotesize $G''$};
\node at (68.838,34.609) {\color[HTML]{00586F}\footnotesize $G'''$};
\node at (39.743,23.390) {\color[HTML]{B25813}\footnotesize $H$};
\node at (71.119,14.262) {\color[HTML]{B25813}\footnotesize $I$};
\node at (62.752,26.052) {\color[HTML]{B25813}\footnotesize $K$};}
\DefFig{MB3_325.53_a}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (35.904,81.033)--(108.958,96.242);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (108.958,96.242)--(125.164,11.220);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (125.164,11.220)--(11.469,11.220);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (11.469,11.220)--(35.904,81.033);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (68.385,89.833)--(69.198,85.927);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (117.459,62.295)--(113.541,61.549);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (65.166,9.225)--(65.166,13.215);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (24.676,54.992)--(28.442,53.674);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (35.904,81.033)--(125.164,11.220);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (108.958,96.242)--(11.469,11.220);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (35.904,81.033)--(46.837,42.065);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (108.958,96.242)--(86.369,41.563);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (125.164,11.220)--(85.760,76.011);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (11.469,11.220)--(52.669,67.920);\endgroup
\node at (31.416,85.022) {\color[HTML]{00586F}\footnotesize $A$};
\node at (109.706,101.229) {\color[HTML]{00586F}\footnotesize $B$};
\node at (126.660,5.984) {\color[HTML]{00586F}\footnotesize $C$};
\node at (7.729,6.483) {\color[HTML]{00586F}\footnotesize $D$};
\node at (65.325,93.250) {\color[HTML]{00586F}\footnotesize $F$};
\node at (122.173,64.078) {\color[HTML]{00586F}\footnotesize $G$};
\node at (65.076,5.236) {\color[HTML]{00586F}\footnotesize $H$};
\node at (20.695,55.601) {\color[HTML]{00586F}\footnotesize $I$};
\node at (66.821,82.279) {\color[HTML]{00586F}\footnotesize $a$};
\node at (110.205,63.829) {\color[HTML]{00586F}\footnotesize $b$};
\node at (65.824,16.456) {\color[HTML]{00586F}\footnotesize $c$};
\node at (31.416,54.354) {\color[HTML]{00586F}\footnotesize $d$};
\node at (45.129,36.402) {\color[HTML]{B25813}\footnotesize $P$};
\node at (82.279,37.649) {\color[HTML]{B25813}\footnotesize $Q$};
\node at (82.030,80.534) {\color[HTML]{B25813}\footnotesize $R$};
\node at (56.848,72.306) {\color[HTML]{B25813}\footnotesize $S$};
\node at (64.826,52.360) {\footnotesize $Z$};}
\DefFig{MB3_332.53_b}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (44.887,23.765)--(63.271,90.994);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (63.271,90.994)--(93.457,12.418);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (93.457,12.418)--(10.730,31.745);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (10.730,31.745)--(78.669,50.913);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (50.107,42.855)--(70.124,8.704);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (78.669,50.913)--(70.124,8.704);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (93.457,12.418)--(66.251,55.213);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (44.887,23.765)--(66.251,55.213);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (63.271,90.994)--(70.124,8.704);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (10.730,31.745)--(82.818,40.112);\endgroup
\node at (46.604,46.232) {\footnotesize $A$};
\node at (82.439,53.288) {\footnotesize $B$};
\node at (96.550,10.212) {\footnotesize $C$};
\node at (43.447,20.053) {\footnotesize $D$};
\node at (62.386,28.408) {\color[HTML]{00586F}\footnotesize $p$};
\node at (75.569,23.580) {\color[HTML]{00586F}\footnotesize $q$};
\node at (70.556,43.447) {\color[HTML]{00586F}\footnotesize $r$};
\node at (59.044,40.291) {\color[HTML]{00586F}\footnotesize $s$};
\node at (63.314,94.693) {\color[HTML]{B25813}\footnotesize $X$};
\node at (7.241,31.750) {\color[HTML]{B25813}\footnotesize $Y$};
\node at (70.370,4.642) {\color[HTML]{B25813}\footnotesize $T$};
\node at (62.386,57.001) {\color[HTML]{B25813}\footnotesize $U$};
\node at (53.102,31.564) {\color[HTML]{B25813}\footnotesize $V$};
\node at (77.054,32.121) {\color[HTML]{B25813}\footnotesize $W$};}
\DefFig{MB3_336.54}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (22.218,38.351)--(38.820,51.350);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (38.820,51.350)--(56.640,39.523);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (56.640,39.523)--(49.938,17.888);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (49.938,17.888)--(28.475,16.590);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (28.475,16.590)--(22.218,38.351);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (22.218,38.351)--(4.292,41.028);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (38.820,51.350)--(38.212,67.259);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (56.640,39.523)--(72.361,45.480);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (49.938,17.888)--(59.486,1.859);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (28.475,16.590)--(18.455,3.739);\endgroup
\node at (24.831,37.635) {\footnotesize $A$};
\node at (38.411,47.723) {\footnotesize $B$};
\node at (53.543,38.023) {\footnotesize $C$};
\node at (47.335,20.305) {\footnotesize $D$};
\node at (30.263,19.658) {\footnotesize $E$};
\node at (12.674,37.635) {\color[HTML]{00586F}\footnotesize $p$};
\node at (35.954,60.009) {\color[HTML]{00586F}\footnotesize $q$};
\node at (63.243,44.490) {\color[HTML]{00586F}\footnotesize $r$};
\node at (56.905,10.346) {\color[HTML]{00586F}\footnotesize $s$};
\node at (25.607,9.312) {\color[HTML]{B25813}\footnotesize $t$};}
\DefFig{MB3_337.55}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.34pt] (106.922,86.075)--(27.926,8.105);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.34pt] (106.922,86.075)--(32.048,39.536);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.34pt] (5.832,77.280)--(53.810,8.204);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.34pt] (5.832,77.280)--(83.069,8.316);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (106.922,86.075)--(53.810,8.204);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (33.731,52.370)--(27.926,8.105);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (5.832,77.280)--(78.050,43.744);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (27.926,8.105)--(83.069,8.316);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (33.731,52.370)--(109.927,58.649);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (76.331,55.880)--(83.069,8.316);\endgroup
\node at (34.023,18.344) {\color[HTML]{00586F}\footnotesize $p$};
\node at (83.256,66.636) {\color[HTML]{00586F}\footnotesize $p$};
\node at (36.532,45.626) {\color[HTML]{00586F}\footnotesize $q$};
\node at (81.844,74.319) {\color[HTML]{00586F}\footnotesize $q$};
\node at (17.874,55.504) {\color[HTML]{00586F}\footnotesize $r$};
\node at (50.173,18.815) {\color[HTML]{00586F}\footnotesize $r$};
\node at (24.773,63.343) {\color[HTML]{00586F}\footnotesize $s$};
\node at (73.848,13.327) {\color[HTML]{00586F}\footnotesize $s$};
\node at (103.638,72.280) {\footnotesize $(pq)$};
\node at (23.519,22.891) {\footnotesize $(qr)$};
\node at (32.612,68.360) {\footnotesize $(rs)$};
\node at (65.852,5.017) {\footnotesize $(pqr)$};
\node at (95.485,54.563) {\footnotesize $(qrs)$};
\node at (91.252,29.163) {\color[HTML]{B25813}\footnotesize $(pqrs)$};}
\DefFig{MB3_337.56}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (31.337,73.654)--(70.957,76.716);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (70.957,76.716)--(73.578,37.699);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (73.578,37.699)--(28.312,36.758);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (28.312,36.758)--(31.337,73.654);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (51.332,92.434)--(90.998,60.665);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (90.998,60.665)--(50.973,7.897);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (50.973,7.897)--(12.923,56.358);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (12.923,56.358)--(51.332,92.434);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (51.332,92.434)--(47.750,74.922);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (90.998,60.665)--(72.058,60.324);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (50.973,7.897)--(47.563,37.158);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (12.923,56.358)--(30.051,57.967);\endgroup
\node at (27.102,75.204) {\footnotesize $A$};
\node at (74.665,78.614) {\footnotesize $B$};
\node at (77.716,37.692) {\footnotesize $C$};
\node at (23.692,36.076) {\footnotesize $D$};
\node at (50.973,96.562) {\color[HTML]{00586F}\footnotesize $K$};
\node at (94.408,61.204) {\color[HTML]{00586F}\footnotesize $L$};
\node at (51.153,4.128) {\color[HTML]{00586F}\footnotesize $M$};
\node at (9.154,56.896) {\color[HTML]{00586F}\footnotesize $N$};
\node at (46.845,71.255) {\color[HTML]{B25813}\footnotesize $F$};
\node at (68.204,60.306) {\color[HTML]{B25813}\footnotesize $G$};
\node at (48.102,41.102) {\color[HTML]{B25813}\footnotesize $H$};
\node at (32.487,58.153) {\color[HTML]{B25813}\footnotesize $I$};}
\DefFig{MB3_341.57}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (7.554,8.836)--(27.079,61.855);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (27.079,61.855)--(44.752,2.850);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (13.647,25.382)--(36.107,31.712);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (44.752,2.850)--(7.554,8.836);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (27.079,61.855)--(22.521,6.428);\endgroup
\node at (10.262,24.514) {\color[HTML]{00586F}\footnotesize $A$};
\node at (38.909,32.638) {\color[HTML]{00586F}\footnotesize $B$};
\node at (47.175,2.565) {\color[HTML]{00586F}\footnotesize $C$};
\node at (4.418,8.409) {\color[HTML]{00586F}\footnotesize $D$};
\node at (27.079,64.705) {\color[HTML]{00586F}\footnotesize $X$};
\node at (26.652,26.082) {\color[HTML]{B25813}\footnotesize $F$};
\node at (25.369,8.266) {\color[HTML]{B25813}\footnotesize $H$};}
\DefFig{MB3_342.58}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (12.471,83.705)--(64.892,67.640);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (64.892,67.640)--(64.892,24.942);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (64.892,24.942)--(12.471,20.715);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (12.471,20.715)--(12.471,83.705);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (27.568,79.078)--(27.568,58.786);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (29.048,62.168)--(27.568,58.786);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (26.089,62.168)--(27.568,58.786);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (27.568,21.932)--(27.568,42.224);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (26.089,38.842)--(27.568,42.224);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (29.048,38.842)--(27.568,42.224);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (52.468,71.447)--(52.468,91.739);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (50.989,88.357)--(52.468,91.739);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (53.948,88.357)--(52.468,91.739);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (52.468,23.940)--(52.468,3.648);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (53.948,7.030)--(52.468,3.648);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (50.989,7.030)--(52.468,3.648);\endgroup
\node at (12.048,87.087) {\footnotesize $A$};
\node at (68.697,69.542) {\footnotesize $B$};
\node at (67.640,21.772) {\footnotesize $C$};
\node at (7.821,18.390) {\footnotesize $D$};
\node at (27.902,83.705) {\color[HTML]{00586F}\footnotesize $F$};
\node at (52.632,66.583) {\color[HTML]{00586F}\footnotesize $F'$};
\node at (23.251,70.388) {\color[HTML]{00586F}\footnotesize $P$};
\node at (56.860,82.648) {\color[HTML]{00586F}\footnotesize $P'$};
\node at (27.056,17.333) {\color[HTML]{B25813}\footnotesize $H$};
\node at (53.901,28.113) {\color[HTML]{B25813}\footnotesize $H'$};
\node at (24.308,32.340) {\color[HTML]{B25813}\footnotesize $R$};
\node at (57.071,14.374) {\color[HTML]{B25813}\footnotesize $R'$};}
\DefFig{MB3_343.59}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (10.928,69.754)--(79.519,69.289);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (79.519,69.289)--(91.842,27.902);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (91.842,27.902)--(23.251,28.367);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (23.251,28.367)--(10.928,69.754);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (31.163,69.617)--(42.556,92.403);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (39.436,89.803)--(42.556,92.403);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (42.348,88.348)--(42.556,92.403);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (63.743,69.396)--(52.350,46.609);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (55.470,49.209)--(52.350,46.609);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (52.558,50.665)--(52.350,46.609);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (34.843,28.288)--(23.450,5.502);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (26.570,8.101)--(23.450,5.502);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (23.658,9.557)--(23.450,5.502);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (67.424,28.067)--(78.817,50.853);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (75.698,48.254)--(78.817,50.853);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (78.609,46.798)--(78.817,50.853);\endgroup
\node at (7.208,71.846) {\footnotesize $A$};
\node at (83.472,71.149) {\footnotesize $B$};
\node at (95.563,24.879) {\footnotesize $C$};
\node at (17.438,25.111) {\footnotesize $D$};
\node at (29.529,65.336) {\color[HTML]{00586F}\footnotesize $F$};
\node at (64.871,74.172) {\color[HTML]{00586F}\footnotesize $F'$};
\node at (33.249,81.147) {\color[HTML]{00586F}\footnotesize $P$};
\node at (63.476,59.523) {\color[HTML]{00586F}\footnotesize $P'$};
\node at (36.272,32.552) {\color[HTML]{B25813}\footnotesize $H$};
\node at (66.499,23.251) {\color[HTML]{B25813}\footnotesize $H'$};
\node at (31.622,15.346) {\color[HTML]{B25813}\footnotesize $R$};
\node at (67.429,40.690) {\color[HTML]{B25813}\footnotesize $R'$};}
\DefFig{MB3_343.60}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (37.328,6.281)--(54.556,57.428);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (54.556,57.428)--(73.749,6.391);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.521,6.196)--(108.961,6.498);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (46.921,34.759)--(108.961,6.498);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.521,6.196)--(66.422,25.876);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (40.962,17.070)--(61.945,37.781);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (9.521,6.196)--(82.666,18.476);\endgroup
\node at (43.524,36.119) {\footnotesize $A$};
\node at (69.367,27.958) {\footnotesize $B$};
\node at (74.051,3.476) {\footnotesize $C$};
\node at (35.363,3.476) {\footnotesize $D$};
\node at (54.556,60.752) {\footnotesize $U$};
\node at (109.186,8.266) {\footnotesize $X$};
\node at (37.328,19.344) {\color[HTML]{00586F}\footnotesize $M$};
\node at (54.405,34.608) {\color[HTML]{00586F}\footnotesize $F$};
\node at (64.833,39.746) {\color[HTML]{00586F}\footnotesize $V$};
\node at (9.106,7.825) {\color[HTML]{B25813}\footnotesize $N$};
\node at (68.309,12.846) {\color[HTML]{B25813}\footnotesize $G$};
\node at (85.839,20.553) {\color[HTML]{B25813}\footnotesize $W$};}
\DefFig{MB3_345.61}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (8.588,35.971)--(17.986,4.375);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (17.986,4.375)--(56.873,4.051);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (56.873,4.051)--(42.222,53.308);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (8.588,35.971)--(74.373,35.423);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (17.986,4.375)--(42.222,53.308);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (17.986,4.375)--(74.373,35.423);\endgroup
\node at (5.347,36.133) {\footnotesize $A$};
\node at (50.068,38.888) {\footnotesize $B$};
\node at (59.952,3.727) {\footnotesize $C$};
\node at (14.259,3.889) {\footnotesize $D$};
\node at (30.948,38.888) {\color[HTML]{00586F}\footnotesize $F$};
\node at (41.966,57.035) {\color[HTML]{00586F}\footnotesize $V$};
\node at (55.739,21.712) {\color[HTML]{B25813}\footnotesize $G$};
\node at (78.099,36.295) {\color[HTML]{B25813}\footnotesize $W$};}
\DefFig{MB3_346.62}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (54.790,9.309)--(89.446,94.784);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (89.446,94.784)--(10.602,78.379);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (10.602,78.379)--(54.790,9.309);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (47.846,86.128)--(30.425,47.394);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (30.425,47.394)--(69.112,44.633);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (69.112,44.633)--(47.846,86.128);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (45.383,47.968)--(45.150,44.702);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (58.094,62.544)--(61.007,64.037);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (39.630,63.870)--(36.645,65.213);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (47.846,86.128)--(43.012,109.363);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (30.425,47.394)--(9.055,33.723);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (69.112,44.633)--(91.674,35.486);\endgroup
\node at (54.216,4.706) {\footnotesize $L$};
\node at (90.632,99.020) {\footnotesize $M$};
\node at (6.342,79.584) {\footnotesize $N$};
\node at (67.718,94.315) {\footnotesize $l$};
\node at (37.439,28.028) {\footnotesize $m$};
\node at (81.221,66.286) {\footnotesize $n$};
\node at (43.782,90.837) {\color[HTML]{00586F}\footnotesize $A$};
\node at (26.596,41.531) {\color[HTML]{00586F}\footnotesize $B$};
\node at (74.674,46.237) {\color[HTML]{00586F}\footnotesize $C$};
\node at (45.418,40.917) {\color[HTML]{00586F}\footnotesize $F$};
\node at (64.036,66.900) {\color[HTML]{00586F}\footnotesize $G$};
\node at (31.711,65.263) {\color[HTML]{00586F}\footnotesize $H$};
\node at (57.080,48.283) {\color[HTML]{00586F}\footnotesize $a$};
\node at (58.307,76.516) {\color[HTML]{00586F}\footnotesize $b$};
\node at (44.805,72.015) {\color[HTML]{00586F}\footnotesize $c$};
\node at (41.940,113.546) {\color[HTML]{B25813}\footnotesize $S$};
\node at (8.183,38.667) {\color[HTML]{B25813}\footnotesize $T$};
\node at (94.928,37.849) {\color[HTML]{B25813}\footnotesize $U$};}
\DefFig{MB3_351.63}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (12.251,11.617)--(89.767,11.423);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (121.872,9.927)--(43.089,10.125);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (53.533,11.512) .. controls (53.533,11.512) and (55.033,11.512) .. (55.033,11.512) .. controls (55.033,11.512) and (55.033,10.097) .. (55.033,10.097) .. controls (55.033,10.097) and (53.533,10.097) .. (53.533,10.097) .. controls (53.533,10.097) and (53.533,11.512) .. (53.533,11.512) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (78.457,11.449) .. controls (78.457,11.449) and (79.956,11.449) .. (79.956,11.449) .. controls (79.956,11.449) and (79.956,10.034) .. (79.956,10.034) .. controls (79.956,10.034) and (78.457,10.034) .. (78.457,10.034) .. controls (78.457,10.034) and (78.457,11.449) .. (78.457,11.449) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (12.251,11.617)--(62.098,58.516);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (121.872,9.927)--(41.821,53.919);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (51.537,48.580)--(100.167,39.432);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (12.251,11.617)--(100.167,39.432);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (121.872,9.927)--(69.454,81.182);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (51.537,48.580)--(69.325,29.674);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (51.537,48.580)--(69.454,81.182);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (69.454,81.182)--(69.279,11.474);\endgroup
\node at (50.903,42.455) {\footnotesize $A$};
\node at (8.237,11.406) {\footnotesize $B$};
\node at (126.308,9.505) {\footnotesize $C$};
\node at (41.187,14.996) {\footnotesize $a$};
\node at (99.906,5.280) {\footnotesize $a'$};
\node at (94.625,20.277) {\footnotesize $b$};
\node at (29.570,32.105) {\footnotesize $c$};
\node at (53.227,5.703) {\footnotesize $D$};
\node at (78.573,5.703) {\footnotesize $E$};
\node at (104.130,41.610) {\color[HTML]{00586F}\footnotesize $I$};
\node at (81.319,47.101) {\color[HTML]{00586F}\footnotesize $p$};
\node at (42.666,25.769) {\color[HTML]{00586F}\footnotesize $q$};
\node at (90.190,61.253) {\color[HTML]{00586F}\footnotesize $r$};
\node at (68.223,5.703) {\color[HTML]{B25813}\footnotesize $F$};
\node at (73.292,26.191) {\color[HTML]{B25813}\footnotesize $G$};
\node at (70.335,85.543) {\color[HTML]{B25813}\footnotesize $H$};}
\DefFig{MB3_365.64}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (34.900,39.650)--(53.720,37.092);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (53.720,37.092)--(52.989,21.561);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (52.989,21.561)--(32.524,20.830);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (32.524,20.830)--(34.900,39.650);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (10.781,53.354)--(71.992,61.211);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (71.992,61.211)--(65.414,6.395);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (65.414,6.395)--(19.368,6.213);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (19.368,6.213)--(10.781,53.354);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (34.900,39.650)--(10.781,53.354);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (53.720,37.092)--(71.992,61.211);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (52.989,21.561)--(65.414,6.395);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (32.524,20.830)--(19.368,6.213);\endgroup
\node at (38.189,42.939) {\footnotesize $A$};
\node at (51.162,41.478) {\footnotesize $B$};
\node at (56.643,23.754) {\footnotesize $C$};
\node at (29.053,23.754) {\footnotesize $D$};
\node at (6.761,54.999) {\footnotesize $F$};
\node at (76.012,64.500) {\footnotesize $G$};
\node at (68.155,3.654) {\footnotesize $H$};
\node at (15.349,4.020) {\footnotesize $I$};}
\DefFig{MB3_372.65}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (18.368,25.178)--(36.895,44.496);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (36.895,44.496)--(76.958,6.334);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (76.958,6.334)--(16.152,6.651);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (16.152,6.651)--(18.368,25.178);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (18.368,25.178)--(5.701,48.138);\endgroup
\node at (14.885,23.911) {\footnotesize $A$};
\node at (36.895,47.663) {\footnotesize $B$};
\node at (79.333,3.800) {\footnotesize $C$};
\node at (13.618,3.484) {\footnotesize $D$};
\node at (5.701,51.463) {\color[HTML]{B25813}\footnotesize $E$};}
\DefFig{MB3_373.66}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (24.267,95.753)--(116.911,106.234);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (116.911,106.234)--(115.548,4.082);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (115.548,4.082)--(10.125,33.031);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (10.125,33.031)--(24.267,95.753);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (84.246,102.539)--(116.398,67.809);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (116.398,67.809)--(45.888,23.211);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (45.888,23.211)--(15.518,56.950);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (15.518,56.950)--(84.246,102.539);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (84.246,102.539)--(91.338,39.854);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (116.398,67.809)--(58.347,68.583);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (45.888,23.211)--(58.347,68.583);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (15.518,56.950)--(91.338,39.854);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (89.339,105.327)--(89.834,100.958);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (118.525,62.406)--(114.128,62.464);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (39.888,22.578)--(41.052,26.819);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (14.770,63.629)--(19.060,62.662);\endgroup
\node at (44.703,103.331) {\footnotesize $f$};
\node at (120.919,31.756) {\footnotesize $g$};
\node at (75.238,8.306) {\footnotesize $h$};
\node at (17.344,82.078) {\footnotesize $i$};
\node at (80.368,108.461) {\color[HTML]{00586F}\footnotesize $A$};
\node at (121.163,68.643) {\color[HTML]{00586F}\footnotesize $B$};
\node at (46.169,17.344) {\color[HTML]{00586F}\footnotesize $C$};
\node at (9.527,56.429) {\color[HTML]{00586F}\footnotesize $D$};
\node at (102.598,88.185) {\color[HTML]{00586F}\footnotesize $a$};
\node at (69.131,32.489) {\color[HTML]{00586F}\footnotesize $b$};
\node at (29.486,39.574) {\color[HTML]{00586F}\footnotesize $c$};
\node at (43.726,81.590) {\color[HTML]{00586F}\footnotesize $d$};
\node at (91.361,109.438) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (123.606,60.582) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (34.688,19.054) {\color[HTML]{00586F}\footnotesize $C'$};
\node at (9.527,65.712) {\color[HTML]{00586F}\footnotesize $D'$};
\node at (95.025,35.909) {\color[HTML]{B25813}\footnotesize $K$};
\node at (92.582,73.040) {\color[HTML]{B25813}\footnotesize $L$};
\node at (56.185,73.529) {\color[HTML]{B25813}\footnotesize $M$};
\node at (46.658,44.948) {\color[HTML]{B25813}\footnotesize $N$};}
\DefFig{MB3_377.67}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (20.413,96.302)--(13.449,31.940);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (19.597,66.437)--(14.822,66.954);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (7.925,86.696)--(91.979,65.082);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (47.188,79.079)--(45.992,74.427);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (84.774,76.609)--(44.188,4.803);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (66.328,39.094)--(62.147,41.457);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (5.524,52.594)--(58.598,7.685);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (35.947,29.997)--(32.845,26.330);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.32pt] (8.886,88.136) .. controls (7.685,87.416) and (7.685,85.735) .. (9.606,84.054);\endgroup
\node at (20.413,54.755) {\footnotesize $a$};
\node at (60.038,67.243) {\footnotesize $b$};
\node at (68.924,55.956) {\footnotesize $c$};
\node at (28.338,39.866) {\footnotesize $d$};
\node at (24.256,88.377) {\footnotesize $A$};
\node at (76.849,73.727) {\footnotesize $B$};
\node at (56.196,18.012) {\footnotesize $C$};
\node at (9.126,41.547) {\footnotesize $D$};
\node at (11.287,66.763) {\color[HTML]{B25813}\footnotesize $F$};
\node at (48.751,83.093) {\color[HTML]{B25813}\footnotesize $G$};
\node at (69.164,38.425) {\color[HTML]{B25813}\footnotesize $H$};
\node at (30.259,21.374) {\color[HTML]{B25813}\footnotesize $I$};}
\DefFig{MB3_380.68}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (7.543,23.409)--(28.668,23.743);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (30.682,23.774)--(67.107,24.350);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (7.516,25.130)--(29.687,25.480);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (31.701,25.512)--(67.079,26.071);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (67.107,24.350) .. controls (67.582,24.357) and (67.961,24.749) .. (67.953,25.224) .. controls (67.946,25.699) and (67.555,26.078) .. (67.079,26.071);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (7.489,26.823)--(7.570,21.715);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (65.544,6.361)--(54.793,24.155);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (53.763,25.860)--(36.300,54.765);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (64.071,5.471)--(52.801,24.124);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (51.771,25.829)--(34.827,53.875);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (36.300,54.765) .. controls (36.054,55.172) and (35.525,55.302) .. (35.118,55.056) .. controls (34.712,54.811) and (34.581,54.282) .. (34.827,53.875);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (62.621,4.595)--(66.994,7.237);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (52.367,64.167)--(41.657,45.898);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (40.667,44.209)--(23.123,14.284);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (53.852,63.296)--(42.670,44.222);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (41.679,42.533)--(24.608,13.414);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (23.123,14.284) .. controls (22.883,13.874) and (23.021,13.347) .. (23.431,13.107) .. controls (23.841,12.866) and (24.368,13.004) .. (24.608,13.414);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (55.314,62.440)--(50.906,65.024);\endgroup
\node at (37.244,44.236) {\footnotesize $A$};
\node at (31.731,21.109) {\footnotesize $B$};
\node at (55.530,28.236) {\footnotesize $C$};
\node at (42.622,21.244) {\footnotesize $a$};
\node at (4.706,24.336) {\footnotesize $F$};
\node at (50.286,36.975) {\color[HTML]{00586F}\footnotesize $b$};
\node at (66.286,3.227) {\color[HTML]{00586F}\footnotesize $G$};
\node at (32.538,34.286) {\color[HTML]{B25813}\footnotesize $c$};
\node at (55.395,66.421) {\color[HTML]{B25813}\footnotesize $H$};}
\DefFig{MB3_383.69}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (76.717,16.514)--(7.412,6.371);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (7.412,6.371)--(23.925,58.643);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (23.925,58.643)--(40.439,11.205);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (16.695,35.758)--(76.717,16.514);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (23.925,58.643)--(28.346,9.435);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (38.364,17.164)--(76.717,16.514);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (38.364,17.164)--(61.113,1.950);\endgroup
\node at (13.913,36.798) {\footnotesize $A$};
\node at (36.018,32.767) {\footnotesize $B$};
\node at (40.699,8.192) {\footnotesize $C$};
\node at (4.811,5.201) {\footnotesize $D$};
\node at (20.675,56.952) {\footnotesize $K$};
\node at (27.436,56.952) {\footnotesize $L$};
\node at (79.187,16.514) {\footnotesize $O$};
\node at (23.535,30.427) {\color[HTML]{00586F}\footnotesize $F$};
\node at (28.346,6.761) {\color[HTML]{00586F}\footnotesize $H$};
\node at (35.758,17.814) {\color[HTML]{B25813}\footnotesize $Q$};
\node at (62.804,4.161) {\color[HTML]{B25813}\footnotesize $T$};}
\DefFig{MB3_387.70}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (21.651,41.118)--(60.023,54.533);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (60.023,54.533)--(60.023,30.012);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (60.023,30.012)--(21.651,16.597);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (21.651,16.597)--(21.651,41.118);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.44pt] (47.831,50.270)--(47.831,9.821);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (47.831,9.821) .. controls (47.208,9.821) and (46.833,9.234) .. (47.208,8.486) .. controls (45.897,8.610) and (45.835,6.988) .. (47.208,7.113) .. controls (47.208,5.615) and (46.334,4.492) .. (45.897,4.118);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (45.897,4.118)--(45.897,3.619);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (47.831,9.821) .. controls (48.455,9.821) and (48.830,9.234) .. (48.455,8.486) .. controls (49.766,8.610) and (49.828,6.988) .. (48.455,7.113) .. controls (48.455,5.615) and (49.329,4.492) .. (49.766,4.118);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (49.766,4.118)--(49.766,3.619);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (45.897,4.118)--(49.766,4.118);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (45.273,2.433)--(45.273,3.619);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (45.273,3.619)--(50.390,3.619);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (50.390,3.619)--(50.390,2.433);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (41.055,2.433)--(53.784,2.433);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (1.872,33.256)--(8.872,33.256);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.45pt] (9.721,33.256) .. controls (9.721,33.022) and (9.531,32.832) .. (9.297,32.832) .. controls (9.062,32.832) and (8.872,33.022) .. (8.872,33.256) .. controls (8.872,33.490) and (9.062,33.680) .. (9.297,33.680) .. controls (9.531,33.680) and (9.721,33.490) .. (9.721,33.256);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (9.721,33.256)--(21.651,33.256);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (9.297,32.832)--(9.297,30.261);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.46pt] (7.737,26.518) .. controls (7.737,28.639) and (7.674,30.261) .. (9.297,30.261) .. controls (10.919,30.261) and (10.857,28.639) .. (10.857,26.518);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.49pt] (7.737,26.518)--(10.857,26.518);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (60.023,40.057)--(73.076,40.057);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.45pt] (73.925,40.057) .. controls (73.925,39.823) and (73.735,39.633) .. (73.500,39.633) .. controls (73.266,39.633) and (73.076,39.823) .. (73.076,40.057) .. controls (73.076,40.291) and (73.266,40.481) .. (73.500,40.481) .. controls (73.735,40.481) and (73.925,40.291) .. (73.925,40.057);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (73.925,40.057)--(80.738,40.057);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (73.500,39.633)--(73.500,37.062);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.46pt] (71.941,33.319) .. controls (71.941,35.440) and (71.878,37.062) .. (73.500,37.062) .. controls (75.123,37.062) and (75.060,35.440) .. (75.060,33.319);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.49pt] (71.941,33.319)--(75.060,33.319);\endgroup
\node at (19.093,42.927) {\color[HTML]{00586F}\footnotesize $A$};
\node at (62.644,56.779) {\color[HTML]{00586F}\footnotesize $B$};
\node at (62.769,28.202) {\color[HTML]{00586F}\footnotesize $C$};
\node at (19.093,14.850) {\color[HTML]{00586F}\footnotesize $D$};
\node at (24.583,33.319) {\color[HTML]{B25813}\footnotesize $S$};
\node at (57.028,40.307) {\color[HTML]{B25813}\footnotesize $Q$};
\node at (46.546,53.035) {\footnotesize $F$};
\node at (44.674,27.828) {\footnotesize $H$};}
\DefFig{MB3_388.71}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.44pt] (48.832,62.109)--(68.753,62.109);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.44pt] (68.753,62.109)--(78.855,44.675);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.44pt] (78.855,44.675)--(69.471,27.187);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.44pt] (69.471,27.187)--(49.101,27.187);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.44pt] (49.101,27.187)--(38.994,44.417);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.44pt] (38.994,44.417)--(48.832,62.109);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (28.615,62.109)--(48.832,62.109);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (68.753,62.109)--(88.210,62.109);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (88.210,62.109)--(78.855,44.675);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (69.471,27.187)--(59.739,9.051);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (59.739,9.051)--(49.101,27.187);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (38.994,44.417)--(28.615,62.109);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (10.697,92.654)--(28.615,62.109);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (88.210,62.109)--(123.209,62.109);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (10.697,92.654)--(88.210,62.109);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (10.697,92.654)--(123.209,62.109);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (48.832,62.109)--(58.587,79.652);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (68.753,62.109)--(58.587,79.652);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (62.995,72.045)--(38.994,44.417);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.54pt] (74.257,32.277)--(71.066,33.989);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.54pt] (43.748,39.564)--(40.909,37.898);\endgroup
\node at (44.599,66.158) {\color[HTML]{00586F}\footnotesize $A$};
\node at (71.753,65.170) {\color[HTML]{00586F}\footnotesize $B$};
\node at (83.273,42.789) {\color[HTML]{00586F}\footnotesize $C$};
\node at (73.563,26.167) {\color[HTML]{00586F}\footnotesize $D$};
\node at (44.434,26.167) {\color[HTML]{00586F}\footnotesize $E$};
\node at (34.395,42.130) {\color[HTML]{00586F}\footnotesize $F$};
\node at (56.613,57.929) {\color[HTML]{00586F}\footnotesize $G$};
\node at (67.803,34.725) {\color[HTML]{00586F}\footnotesize $H$};
\node at (46.903,39.991) {\color[HTML]{00586F}\footnotesize $I$};
\node at (23.863,61.221) {\footnotesize $K$};
\node at (90.514,58.094) {\footnotesize $L$};
\node at (59.410,5.102) {\footnotesize $M$};
\node at (59.081,84.425) {\color[HTML]{B25813}\footnotesize $N$};
\node at (64.26,74.15) {\color[HTML]{B25813}\footnotesize $O$};
\node at (9.028,93.169) {\color[HTML]{B25813}\footnotesize $P$};
\node at (127.543,61.714) {\color[HTML]{B25813}\footnotesize $G_1$};}
\DefFig{MB3_389.72_a}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (24.371,56.569)--(65.375,48.119);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (65.375,48.119)--(72.668,9.428);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (72.668,9.428)--(12.008,5.959);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (12.008,5.959)--(24.371,56.569);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.54pt] (45.624,53.915)--(44.942,50.604);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.54pt] (70.172,31.795)--(66.850,31.169);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.54pt] (37.945,5.750)--(37.752,9.124);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.54pt] (17.265,34.601)--(20.548,33.799);\endgroup
\node at (21.169,58.882) {\color[HTML]{00586F}\footnotesize $A$};
\node at (68.310,51.054) {\color[HTML]{00586F}\footnotesize $B$};
\node at (75.781,7.649) {\color[HTML]{00586F}\footnotesize $C$};
\node at (8.361,3.558) {\color[HTML]{00586F}\footnotesize $D$};
\node at (45.540,56.391) {\color[HTML]{B25813}\footnotesize $F$};
\node at (72.757,32.198) {\color[HTML]{B25813}\footnotesize $G$};
\node at (38.068,3.558) {\color[HTML]{B25813}\footnotesize $H$};
\node at (14.943,35.222) {\color[HTML]{B25813}\footnotesize $I$};}
\DefFig{MB3_393.72_b}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (10.996,42.077)--(71.794,42.077);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (71.794,42.077)--(71.794,6.452);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (71.794,6.452)--(10.996,6.452);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (10.996,6.452)--(10.996,42.077);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.54pt] (73.612,26.402)--(69.977,26.402);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.54pt] (9.179,24.621)--(12.814,24.621);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (10.996,50.275)--(71.794,38.480);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (10.996,42.077)--(10.996,50.275);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (10.996,14.651)--(71.794,2.856);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (71.794,6.452)--(71.794,2.856);\endgroup
\node at (7.452,43.258) {\color[HTML]{00586F}\footnotesize $A$};
\node at (75.066,43.440) {\color[HTML]{00586F}\footnotesize $B$};
\node at (75.066,6.362) {\color[HTML]{00586F}\footnotesize $C$};
\node at (7.452,6.543) {\color[HTML]{00586F}\footnotesize $D$};
\node at (53.800,45.803) {\footnotesize $F$};
\node at (76.156,27.445) {\footnotesize $G$};
\node at (57.799,9.997) {\footnotesize $H$};
\node at (7.089,25.264) {\footnotesize $I$};}
\DefFig{MB3_395.73}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (4.653,11.487) .. controls (4.666,13.388) and (5.264,15.463) .. (6.543,16.867) .. controls (7.652,18.084) and (9.274,18.797) .. (10.905,19.194) .. controls (12.444,19.567) and (13.993,19.659) .. (15.558,19.484) .. controls (16.840,19.341) and (18.134,19.020) .. (19.194,18.321) .. controls (20.197,17.660) and (20.991,16.662) .. (21.520,15.558) .. controls (22.148,14.249) and (22.402,12.791) .. (22.392,11.363);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (22.392,11.363) .. controls (22.384,10.157) and (21.996,9.012) .. (21.520,7.852) .. controls (21.064,6.740) and (20.526,5.613) .. (19.630,4.944) .. controls (18.974,4.454) and (18.126,4.209) .. (17.303,3.926) .. controls (16.126,3.520) and (15.001,3.035) .. (13.814,2.908) .. controls (12.038,2.718) and (10.122,3.327) .. (8.579,4.362) .. controls (7.351,5.186) and (6.360,6.278) .. (5.671,7.561) .. controls (5.024,8.765) and (4.644,10.135) .. (4.653,11.487);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (22.392,11.363) .. controls (22.405,13.120) and (22.788,15.056) .. (23.847,16.431) .. controls (24.467,17.237) and (25.320,17.850) .. (26.173,18.467) .. controls (27.287,19.272) and (28.402,20.085) .. (29.663,20.502) .. controls (30.847,20.894) and (32.160,20.939) .. (33.443,20.793) .. controls (34.891,20.629) and (36.300,20.222) .. (37.515,19.484) .. controls (38.537,18.863) and (39.422,18.007) .. (40.132,17.012) .. controls (41.333,15.331) and (42.036,13.255) .. (42.022,11.225);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (42.022,11.225) .. controls (42.011,9.617) and (41.794,7.835) .. (40.859,6.543) .. controls (40.194,5.625) and (39.166,4.954) .. (38.096,4.508) .. controls (37.150,4.112) and (36.171,3.892) .. (35.188,3.635) .. controls (33.989,3.322) and (32.784,2.953) .. (31.553,2.908) .. controls (30.007,2.851) and (28.420,3.304) .. (27.045,4.071) .. controls (25.769,4.784) and (24.674,5.769) .. (23.847,6.979) .. controls (22.962,8.273) and (22.382,9.823) .. (22.392,11.363);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (42.022,11.225) .. controls (42.035,13.089) and (42.804,14.972) .. (44.058,16.431) .. controls (44.999,17.526) and (46.213,18.382) .. (47.548,18.757) .. controls (48.478,19.019) and (49.467,19.046) .. (50.456,19.048) .. controls (51.493,19.050) and (52.531,19.024) .. (53.509,18.757) .. controls (54.759,18.417) and (55.913,17.687) .. (56.854,16.722) .. controls (58.321,15.216) and (59.267,13.141) .. (59.253,11.105);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (59.253,11.105) .. controls (59.239,9.162) and (58.359,7.233) .. (57.144,5.671) .. controls (56.437,4.761) and (55.617,3.976) .. (54.673,3.344) .. controls (53.508,2.565) and (52.154,2.020) .. (50.747,1.890) .. controls (49.299,1.757) and (47.794,2.063) .. (46.530,2.763) .. controls (45.413,3.381) and (44.485,4.308) .. (43.767,5.380) .. controls (42.617,7.099) and (42.008,9.192) .. (42.022,11.225);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (59.253,11.105) .. controls (59.269,13.428) and (60.029,16.144) .. (61.797,17.594) .. controls (62.689,18.325) and (63.836,18.735) .. (64.996,19.048) .. controls (66.062,19.336) and (67.139,19.542) .. (68.195,19.484) .. controls (69.476,19.415) and (70.727,18.959) .. (71.976,18.467) .. controls (73.034,18.049) and (74.091,17.606) .. (74.884,16.867) .. controls (76.373,15.481) and (76.934,13.057) .. (76.920,10.981);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (76.920,10.981) .. controls (76.909,9.485) and (76.444,7.952) .. (75.611,6.689) .. controls (74.730,5.352) and (73.438,4.317) .. (71.976,3.635) .. controls (71.139,3.245) and (70.247,2.970) .. (69.359,2.908) .. controls (67.697,2.792) and (66.047,3.421) .. (64.415,4.071) .. controls (63.180,4.563) and (61.956,5.068) .. (61.070,5.962) .. controls (59.813,7.231) and (59.240,9.287) .. (59.253,11.105);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (4.653,11.487)--(10.469,11.446);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (17.012,11.401)--(29.517,11.313);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (34.752,11.276)--(47.402,11.188);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (54.382,11.139)--(65.723,11.060);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (72.703,11.011)--(76.920,10.981);\endgroup
\node at (13.668,11.424) {\footnotesize $m_{\prime}$};
\node at (32.135,11.295) {\footnotesize $m$};
\node at (50.892,11.163) {\footnotesize $m'$};
\node at (69.213,11.035) {\footnotesize $m''$};
\node at (22.102,20.211) {\color[HTML]{B25813}\footnotesize $A$};
\node at (42.168,20.211) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (59.326,20.211) {\color[HTML]{B25813}\footnotesize $A''$};}
\DefFig{MB3_396.74}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (23.119,18.539)--(46.456,26.609);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (46.456,26.609)--(70.884,30.535);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (70.884,30.535)--(95.530,29.444);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (23.119,18.539)--(27.917,7.197);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (46.456,26.609)--(50.164,15.049);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (70.884,30.535)--(71.538,18.757);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (95.530,29.444)--(93.785,17.885);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (27.917,7.197) .. controls (35.160,10.262) and (42.676,12.647) .. (50.164,15.049);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (50.164,15.049) .. controls (57.050,17.258) and (64.318,18.356) .. (71.538,18.757);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (71.538,18.757) .. controls (78.948,19.169) and (86.447,18.992) .. (93.785,17.885);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (22.029,4.144) .. controls (24.022,5.101) and (25.881,6.336) .. (27.917,7.197);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (93.785,17.885) .. controls (96.629,17.455) and (99.334,16.362) .. (102.073,15.485);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (27.917,7.197) .. controls (26.497,6.597) and (24.925,7.521) .. (23.337,7.852) .. controls (21.609,8.212) and (19.860,7.870) .. (18.321,8.288) .. controls (16.560,8.765) and (15.073,10.236) .. (13.741,11.778) .. controls (12.451,13.270) and (11.307,14.829) .. (10.905,16.576) .. controls (10.430,18.645) and (10.997,20.977) .. (11.778,23.119) .. controls (12.366,24.735) and (13.076,26.242) .. (14.177,27.481) .. controls (15.708,29.206) and (17.996,30.412) .. (20.284,30.753) .. controls (21.870,30.989) and (23.456,30.809) .. (25.082,30.535) .. controls (27.371,30.149) and (29.738,29.576) .. (31.407,28.136) .. controls (33.007,26.755) and (33.965,24.576) .. (34.671,22.533);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (34.671,22.533) .. controls (35.320,20.657) and (34.925,18.628) .. (34.679,16.576) .. controls (34.475,14.881) and (34.372,13.171) .. (33.588,11.778) .. controls (33.071,10.859) and (32.259,10.078) .. (31.407,9.379) .. controls (30.326,8.490) and (29.181,7.732) .. (27.917,7.197);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (34.671,22.533) .. controls (33.847,24.917) and (33.921,27.638) .. (34.679,30.098) .. controls (35.406,32.460) and (36.762,34.582) .. (38.605,36.205) .. controls (39.868,37.318) and (41.360,38.196) .. (42.967,38.605) .. controls (44.656,39.034) and (46.472,38.943) .. (48.201,38.605) .. controls (50.048,38.243) and (51.795,37.599) .. (53.436,36.642) .. controls (55.020,35.716) and (56.506,34.498) .. (57.362,32.934) .. controls (58.082,31.617) and (58.356,30.056) .. (58.597,28.560);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (58.597,28.560) .. controls (58.862,26.909) and (58.573,25.259) .. (58.234,23.555) .. controls (57.870,21.726) and (57.448,19.833) .. (56.271,18.539) .. controls (55.623,17.826) and (54.746,17.295) .. (53.872,16.794) .. controls (52.665,16.102) and (51.465,15.466) .. (50.164,15.049);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (50.164,15.049) .. controls (48.224,14.427) and (46.061,14.378) .. (44.057,14.831) .. controls (41.978,15.301) and (40.072,16.312) .. (38.386,17.666) .. controls (36.759,18.975) and (35.338,20.605) .. (34.671,22.533);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (58.597,28.560) .. controls (58.150,31.342) and (58.755,34.328) .. (60.197,36.860) .. controls (61.381,38.939) and (63.130,40.711) .. (65.213,41.658) .. controls (66.882,42.417) and (68.764,42.646) .. (70.666,42.749) .. controls (72.692,42.857) and (74.739,42.821) .. (76.555,42.094) .. controls (78.403,41.354) and (80.011,39.897) .. (81.135,38.168) .. controls (82.707,35.750) and (83.331,32.799) .. (83.207,29.989);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (83.207,29.989) .. controls (83.139,28.465) and (82.815,26.970) .. (82.225,25.518) .. controls (81.562,23.886) and (80.563,22.308) .. (79.172,21.374) .. controls (77.847,20.485) and (76.167,20.179) .. (74.592,19.629) .. controls (73.571,19.274) and (72.595,18.816) .. (71.538,18.757);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (71.538,18.757) .. controls (69.927,18.667) and (68.292,18.919) .. (66.740,19.411) .. controls (65.239,19.888) and (63.814,20.590) .. (62.596,21.592) .. controls (60.506,23.312) and (59.022,25.916) .. (58.597,28.560);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (83.207,29.989) .. controls (83.308,32.271) and (83.536,34.886) .. (84.843,36.642) .. controls (85.985,38.177) and (87.951,39.056) .. (89.859,39.913) .. controls (91.683,40.733) and (93.453,41.533) .. (95.312,41.658) .. controls (96.895,41.765) and (98.543,41.381) .. (100.110,40.786) .. controls (102.228,39.980) and (104.199,38.785) .. (105.563,37.078) .. controls (106.962,35.326) and (107.724,33.034) .. (107.962,30.753) .. controls (108.211,28.370) and (107.889,25.999) .. (106.871,23.773) .. controls (105.982,21.827) and (104.561,19.991) .. (102.727,19.193) .. controls (101.280,18.563) and (99.575,18.580) .. (97.929,18.321) .. controls (96.522,18.100) and (95.158,17.677) .. (93.785,17.885);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (93.785,17.885) .. controls (92.010,18.153) and (90.238,18.815) .. (88.769,19.848) .. controls (87.124,21.004) and (85.858,22.625) .. (84.843,24.428) .. controls (83.867,26.160) and (83.122,28.059) .. (83.207,29.989);\endgroup
\node at (45.148,32.498) {\footnotesize $m$};
\node at (70.666,37.296) {\footnotesize $m'$};
\node at (96.402,34.679) {\footnotesize $m''$};
\node at (30.317,34.897) {\color[HTML]{00586F}\footnotesize $A$};
\node at (56.053,41.004) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (83.970,43.621) {\color[HTML]{00586F}\footnotesize $A''$};
\node at (49.510,10.251) {\color[HTML]{B25813}\footnotesize $B$};
\node at (70.884,13.741) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (92.694,12.868) {\color[HTML]{B25813}\footnotesize $B''$};
\node at (43.185,21.374) {\color[HTML]{B25813}\footnotesize $C$};
\node at (66.522,25.518) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (99.674,26.391) {\color[HTML]{B25813}\footnotesize $C''$};}
\DefFig{MB3_398.75}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (45.329,38.034)--(9.672,31.312);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.672,31.312)--(5.902,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (5.902,2.951)--(41.558,9.672);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (41.558,9.672)--(71.149,3.279);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (71.149,3.279)--(74.920,31.640);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (74.920,31.640)--(45.329,38.034);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (45.329,38.034)--(41.558,9.672);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.46pt] (17.541,22.705)--(43.479,24.117);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.46pt] (43.479,24.117)--(67.215,15.656);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (43.479,24.117)--(65.739,25.328);\endgroup
\node at (41.148,6.066) {\footnotesize $M$};
\node at (45.575,41.640) {\footnotesize $N$};
\node at (7.213,33.771) {\footnotesize $O$};
\node at (78.034,33.115) {\footnotesize $P$};
\node at (16.394,19.509) {\color[HTML]{00586F}\footnotesize $A$};
\node at (39.509,20.656) {\color[HTML]{00586F}\footnotesize $B$};
\node at (67.542,12.459) {\color[HTML]{00586F}\footnotesize $C$};
\node at (69.838,27.378) {\color[HTML]{B25813}\footnotesize $C'$};}
\DefFig{MB3_401.76}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (41.403,5.014)--(24.038,48.425);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (41.403,55.371)--(3.447,40.189);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (41.403,5.014)--(58.768,48.425);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (41.403,55.371)--(78.218,40.645);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.44pt] (41.403,55.371)--(41.403,5.014);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (6.894,36.561) .. controls (11.643,41.756) and (17.504,45.811) .. (24.038,48.425) .. controls (29.561,50.634) and (35.455,51.769) .. (41.403,51.769) .. controls (47.351,51.769) and (53.245,50.634) .. (58.768,48.425) .. controls (64.867,45.985) and (70.384,42.288) .. (74.959,37.573);\endgroup
\node at (5.014,43.246) {\color[HTML]{00586F}\footnotesize $C$};
\node at (22.688,51.017) {\color[HTML]{00586F}\footnotesize $A$};
\node at (59.917,51.017) {\color[HTML]{00586F}\footnotesize $B$};
\node at (78.344,43.246) {\color[HTML]{00586F}\footnotesize $D$};
\node at (41.491,58.789) {\color[HTML]{B25813}\footnotesize $N$};
\node at (41.365,2.507) {\color[HTML]{B25813}\footnotesize $M$};}
\DefFig{MB3_404.77}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.47pt] (24.168,80.711)--(66.660,88.193);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.47pt] (75.361,75.922)--(53.722,26.047);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.47pt] (37.056,25.617)--(16.672,66.013);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (10.472,78.300)--(24.168,80.711);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (66.660,88.193)--(81.844,90.867);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (81.844,90.867)--(75.361,75.922);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (53.722,26.047)--(45.917,8.056);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (45.917,8.056)--(37.056,25.617);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (16.672,66.013)--(10.472,78.300);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.47pt] (66.660,88.193) .. controls (67.694,88.375) and (68.750,88.006) .. (69.761,87.644) .. controls (70.943,87.222) and (72.065,86.811) .. (73.144,86.194) .. controls (73.882,85.773) and (74.600,85.256) .. (75.078,84.583) .. controls (75.716,83.684) and (75.924,82.506) .. (76.044,81.361) .. controls (76.154,80.320) and (76.191,79.306) .. (76.044,78.300) .. controls (75.926,77.487) and (75.689,76.678) .. (75.361,75.922);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (75.361,75.922) .. controls (74.748,74.510) and (73.876,73.128) .. (72.661,72.178) .. controls (71.479,71.254) and (69.973,70.737) .. (68.472,70.567) .. controls (67.394,70.444) and (66.318,70.500) .. (65.250,70.728) .. controls (63.819,71.033) and (62.400,71.646) .. (61.383,72.661) .. controls (60.519,73.525) and (59.945,74.679) .. (59.611,75.883) .. controls (59.202,77.362) and (59.154,78.916) .. (59.450,80.394) .. controls (59.804,82.165) and (60.650,83.827) .. (61.867,85.228) .. controls (63.136,86.689) and (64.810,87.867) .. (66.660,88.193);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.47pt] (53.722,26.047) .. controls (53.272,25.010) and (52.647,24.055) .. (51.878,23.200) .. controls (50.824,22.028) and (49.499,21.042) .. (48.011,20.622) .. controls (46.978,20.331) and (45.867,20.312) .. (44.789,20.461) .. controls (43.049,20.701) and (41.395,21.377) .. (39.956,22.394) .. controls (38.757,23.242) and (37.707,24.327) .. (37.056,25.617);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (37.056,25.617) .. controls (36.590,26.539) and (36.522,27.616) .. (36.572,28.678) .. controls (36.653,30.391) and (37.044,32.063) .. (37.861,33.511) .. controls (38.680,34.962) and (39.928,36.189) .. (41.406,37.056) .. controls (42.502,37.699) and (43.726,38.144) .. (44.950,38.183) .. controls (46.378,38.230) and (47.806,37.725) .. (49.139,37.056) .. controls (50.515,36.364) and (51.789,35.497) .. (52.683,34.317) .. controls (53.671,33.014) and (54.197,31.329) .. (54.294,29.644) .. controls (54.366,28.403) and (54.206,27.161) .. (53.722,26.047);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.47pt] (16.672,66.013) .. controls (16.108,67.131) and (16.388,68.455) .. (16.433,69.761) .. controls (16.486,71.275) and (16.225,72.763) .. (16.594,74.111) .. controls (16.932,75.343) and (17.798,76.458) .. (18.689,77.494) .. controls (19.378,78.296) and (20.083,79.051) .. (20.944,79.589) .. controls (21.900,80.185) and (23.047,80.514) .. (24.168,80.711);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (24.168,80.711) .. controls (25.604,80.964) and (27.066,80.561) .. (28.517,80.233) .. controls (29.632,79.981) and (30.741,79.774) .. (31.739,79.267) .. controls (33.263,78.492) and (34.530,77.016) .. (35.122,75.400) .. controls (35.645,73.973) and (35.642,72.435) .. (35.606,70.889) .. controls (35.569,69.336) and (35.500,67.773) .. (34.961,66.378) .. controls (34.404,64.937) and (33.346,63.674) .. (32.061,62.672) .. controls (30.501,61.456) and (28.608,60.626) .. (26.744,60.578) .. controls (24.767,60.526) and (22.822,61.355) .. (20.944,62.350) .. controls (19.202,63.273) and (17.517,64.338) .. (16.672,66.013);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (44.373,61.309)--(55.251,69.890);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.45pt] (55.251,69.890)--(67.142,79.269);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.64pt] (67.142,79.269) .. controls (65.782,79.120) and (65.245,78.844) .. (64.519,78.432);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.64pt] (67.142,79.269) .. controls (66.680,77.982) and (66.287,77.524) .. (65.717,76.914);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (67.142,79.269)--(81.844,90.867);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (44.373,61.309)--(44.877,43.917);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.45pt] (44.877,43.917)--(45.246,31.194);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.64pt] (45.246,31.194) .. controls (45.937,32.375) and (46.036,32.971) .. (46.137,33.799);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.64pt] (45.246,31.194) .. controls (44.488,32.333) and (44.354,32.922) .. (44.205,33.743);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (45.246,31.194)--(45.917,8.056);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (44.373,61.309)--(37.747,64.630);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.45pt] (37.747,64.630)--(26.513,70.261);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.64pt] (26.513,70.261) .. controls (27.225,69.093) and (27.703,68.723) .. (28.384,68.241);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.64pt] (26.513,70.261) .. controls (27.875,70.389) and (28.457,70.227) .. (29.250,69.970);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (26.513,70.261)--(10.472,78.300);\endgroup
\node at (66.056,91.350) {\color[HTML]{00586F}\footnotesize $A$};
\node at (77.333,73.144) {\color[HTML]{00586F}\footnotesize $B$};
\node at (56.872,24.972) {\color[HTML]{00586F}\footnotesize $C$};
\node at (33.833,24.006) {\color[HTML]{00586F}\footnotesize $D$};
\node at (13.533,63.800) {\color[HTML]{00586F}\footnotesize $E$};
\node at (21.428,83.617) {\color[HTML]{00586F}\footnotesize $F$};
\node at (86.033,93.606) {\footnotesize $G$};
\node at (45.272,3.867) {\footnotesize $H$};
\node at (7.250,79.589) {\footnotesize $I$};
\node at (69.439,77.172) {\footnotesize $l$};
\node at (48.494,29.967) {\footnotesize $m$};
\node at (27.389,74.433) {\footnotesize $n$};
\node at (56.228,76.044) {\color[HTML]{B25813}\footnotesize $p$};
\node at (47.850,41.728) {\color[HTML]{B25813}\footnotesize $q$};
\node at (38.506,69.278) {\color[HTML]{B25813}\footnotesize $r$};}
\DefFig{MB3_406.78}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (28.010,28.486) .. controls (32.213,25.724) and (34.623,20.930) .. (34.333,15.909) .. controls (34.042,10.889) and (31.095,6.404) .. (26.602,4.146) .. controls (22.109,1.887) and (16.752,2.197) .. (12.549,4.958) .. controls (8.347,7.720) and (5.937,12.514) .. (6.227,17.535) .. controls (6.517,22.556) and (9.464,27.040) .. (13.957,29.299) .. controls (18.451,31.557) and (23.807,31.248) .. (28.010,28.486);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (48.795,45.515) .. controls (50.301,41.781) and (50.136,37.582) .. (48.342,33.978) .. controls (46.549,30.373) and (43.298,27.710) .. (39.411,26.660) .. controls (35.525,25.610) and (31.375,26.275) .. (28.010,28.486) .. controls (24.268,30.945) and (21.919,35.038) .. (21.684,39.510) .. controls (21.449,43.983) and (23.355,48.300) .. (26.820,51.138) .. controls (30.284,53.976) and (34.891,54.996) .. (39.230,53.886) .. controls (43.568,52.776) and (47.120,49.668) .. (48.795,45.515);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (48.795,45.515) .. controls (46.914,50.179) and (47.663,55.492) .. (50.762,59.453) .. controls (53.860,63.414) and (58.837,65.421) .. (63.816,64.719) .. controls (68.796,64.016) and (73.022,60.710) .. (74.903,56.046) .. controls (76.785,51.382) and (76.035,46.069) .. (72.936,42.108) .. controls (69.838,38.147) and (64.862,36.140) .. (59.882,36.842) .. controls (54.902,37.545) and (50.676,40.851) .. (48.795,45.515);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (20.280,16.722)--(35.741,40.249);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (35.741,40.249)--(61.849,50.781);\endgroup
\node at (14.956,20.015) {\footnotesize $m_{\prime}$};
\node at (32.771,45.088) {\footnotesize $m$};
\node at (62.024,58.504) {\footnotesize $m'$};
\node at (22.214,13.416) {\color[HTML]{00586F}\footnotesize $C_{\prime}$};
\node at (37.830,36.730) {\color[HTML]{00586F}\footnotesize $C$};
\node at (65.323,48.167) {\color[HTML]{00586F}\footnotesize $C'$};
\node at (19.575,34.531) {\footnotesize $A$};
\node at (45.088,57.405) {\footnotesize $A'$};}
\DefFig{MB3_418.79}{%
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (4.017,28.696)--(31.374,54.809);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (7.078,10.426)--(33.383,67.052);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (10.665,44.957)--(10.665,0.861);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.47pt] (3.826,34.244) .. controls (9.087,35.104) and (13.104,37.370) .. (17.696,41.752);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.47pt] (17.696,41.752) .. controls (18.911,42.913) and (20.071,44.140) .. (21.139,45.435) .. controls (22.237,46.767) and (23.238,48.170) .. (24.296,49.548) .. controls (25.411,51.001) and (26.589,52.427) .. (27.357,54.080);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.47pt] (27.357,54.080) .. controls (27.936,55.327) and (28.512,56.579) .. (28.983,57.870) .. controls (29.528,59.366) and (29.931,60.914) .. (30.322,62.461) .. controls (30.748,64.150) and (31.159,65.839) .. (31.565,67.531);\endgroup
\node at (10.713,46.678) {\footnotesize $I$};
\node at (15.783,42.948) {\color[HTML]{00586F}\footnotesize $N$};
\node at (25.731,56.531) {\color[HTML]{00586F}\footnotesize $N'$};
\node at (12.435,33.670) {\color[HTML]{B25813}\footnotesize $K$};
\node at (12.913,17.409) {\color[HTML]{B25813}\footnotesize $K'$};
\node at (26.209,47.444) {\color[HTML]{B25813}\footnotesize $L$};}
\DefFig{MB3_419.80}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (18.175,6.407)--(75.053,6.407);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (35.042,56.224)--(35.042,6.407);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.45pt] (5.490,63.024) .. controls (6.891,57.392) and (8.292,52.640) .. (9.693,48.543) .. controls (11.094,44.445) and (12.495,41.003) .. (13.896,38.053) .. controls (15.297,35.102) and (16.698,32.643) .. (18.099,30.560) .. controls (19.500,28.476) and (20.901,26.768) .. (22.302,25.354) .. controls (23.703,23.940) and (25.104,22.821) .. (26.505,21.943) .. controls (27.906,21.065) and (29.307,20.429) .. (30.708,20.004) .. controls (32.109,19.579) and (33.510,19.365) .. (34.911,19.352) .. controls (34.955,19.352) and (34.998,19.352) .. (35.042,19.352) .. controls (36.399,19.352) and (37.757,19.540) .. (39.114,19.927) .. controls (40.515,20.325) and (41.916,20.934) .. (43.317,21.782) .. controls (44.394,22.433) and (45.471,23.227) .. (46.549,24.184) .. controls (46.872,24.472) and (47.196,24.774) .. (47.519,25.093) .. controls (48.920,26.469) and (50.321,28.137) .. (51.722,30.173) .. controls (52.656,31.531) and (53.591,33.054) .. (54.525,34.773) .. controls (54.991,35.633) and (55.458,36.542) .. (55.925,37.505) .. controls (57.326,40.394) and (58.727,43.766) .. (60.128,47.782) .. controls (61.529,51.797) and (62.930,56.455) .. (64.331,61.978);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (46.549,24.184)--(46.549,6.407);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (54.525,6.407)--(54.525,61.978);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (54.525,61.978)--(64.331,61.978);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (64.331,61.978)--(64.331,6.407);\endgroup
\node at (73.484,8.761) {\footnotesize $x$};
\node at (35.042,58.839) {\footnotesize $y$};
\node at (34.781,3.792) {\footnotesize $O$};
\node at (51.386,63.808) {\footnotesize $L$};
\node at (32.296,22.751) {\color[HTML]{00586F}\footnotesize $S$};
\node at (45.110,27.328) {\color[HTML]{00586F}\footnotesize $P$};
\node at (57.924,33.865) {\color[HTML]{00586F}\footnotesize $M$};
\node at (67.338,63.808) {\color[HTML]{00586F}\footnotesize $N$};
\node at (46.287,3.269) {\color[HTML]{B25813}\footnotesize $P_1$};
\node at (54.525,3.269) {\color[HTML]{B25813}\footnotesize $M_1$};
\node at (64.985,3.269) {\color[HTML]{B25813}\footnotesize $N_1$};}
\DefFig{MB3_423.81}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (11.515,31.720)--(11.515,2.897);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (61.557,62.136)--(61.557,2.897);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (6.807,2.897)--(67.495,2.897);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.31pt,dash pattern=on 2.25pt off 1.50pt] (11.515,31.720)--(61.557,31.720);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.45pt] (11.515,31.720) .. controls (12.706,29.802) and (13.898,28.149) .. (15.089,26.713) .. controls (16.281,25.278) and (17.472,24.061) .. (18.664,23.028) .. controls (19.855,21.995) and (21.047,21.147) .. (22.238,20.459) .. controls (23.430,19.772) and (24.621,19.245) .. (25.812,18.865) .. controls (27.004,18.484) and (28.195,18.250) .. (29.387,18.156) .. controls (29.788,18.124) and (30.189,18.108) .. (30.590,18.108) .. controls (31.380,18.108) and (32.171,18.170) .. (32.961,18.293) .. controls (34.153,18.480) and (35.344,18.808) .. (36.536,19.285) .. controls (37.727,19.763) and (38.919,20.391) .. (40.110,21.186) .. controls (41.302,21.981) and (42.493,22.944) .. (43.685,24.101) .. controls (44.876,25.259) and (46.068,26.610) .. (47.259,28.193) .. controls (48.061,29.259) and (48.863,30.429) .. (49.665,31.720) .. controls (50.054,32.347) and (50.444,33.002) .. (50.834,33.688) .. controls (52.025,35.785) and (53.217,38.164) .. (54.408,40.891) .. controls (55.599,43.618) and (56.791,46.693) .. (57.982,50.202) .. controls (59.174,53.710) and (60.365,57.652) .. (61.557,62.136);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.46pt] (30.590,19.267)--(30.590,16.949);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.45pt] (11.515,31.720) .. controls (12.706,31.153) and (13.898,30.677) .. (15.089,30.287) .. controls (16.281,29.897) and (17.472,29.593) .. (18.664,29.372) .. controls (19.855,29.151) and (21.047,29.012) .. (22.238,28.956) .. controls (22.648,28.937) and (23.058,28.927) .. (23.467,28.927) .. controls (24.249,28.927) and (25.031,28.962) .. (25.812,29.033) .. controls (27.004,29.140) and (28.195,29.330) .. (29.387,29.603) .. controls (30.578,29.877) and (31.770,30.234) .. (32.961,30.678) .. controls (33.781,30.983) and (34.600,31.330) .. (35.420,31.720) .. controls (35.792,31.897) and (36.164,32.082) .. (36.536,32.277) .. controls (37.727,32.901) and (38.919,33.617) .. (40.110,34.431) .. controls (41.302,35.246) and (42.493,36.160) .. (43.685,37.181) .. controls (44.876,38.202) and (46.068,39.331) .. (47.259,40.578) .. controls (48.451,41.826) and (49.642,43.191) .. (50.834,44.687) .. controls (52.025,46.184) and (53.217,47.811) .. (54.408,49.585) .. controls (55.599,51.360) and (56.791,53.280) .. (57.982,55.365) .. controls (59.174,57.451) and (60.365,59.700) .. (61.557,62.136);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.46pt] (23.467,30.086)--(23.467,27.768);\endgroup
\node at (9.125,34.472) {\footnotesize $A$};
\node at (61.267,65.612) {\footnotesize $B$};
\node at (8.546,5.649) {\footnotesize $C$};
\node at (64.743,5.504) {\footnotesize $D$};
\node at (27.954,14.339) {\color[HTML]{00586F}\footnotesize $S$};
\node at (52.287,28.244) {\color[HTML]{00586F}\footnotesize $U$};
\node at (21.002,25.347) {\color[HTML]{B25813}\footnotesize $S'$};
\node at (33.748,35.196) {\color[HTML]{B25813}\footnotesize $U'$};}
\DefFig{MB3_427.82}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (81.280,120.469)--(81.280,2.419);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (10.644,62.250)--(81.280,106.761);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.45pt] (27.255,62.250) .. controls (28.541,61.262) and (29.827,60.425) .. (31.114,59.723) .. controls (32.400,59.022) and (33.686,58.456) .. (34.973,58.016) .. controls (36.259,57.576) and (37.545,57.263) .. (38.831,57.070) .. controls (39.865,56.915) and (40.899,56.837) .. (41.933,56.837) .. controls (42.186,56.837) and (42.438,56.842) .. (42.690,56.851) .. controls (43.977,56.898) and (45.263,57.065) .. (46.549,57.353) .. controls (47.836,57.642) and (49.122,58.053) .. (50.408,58.593) .. controls (51.695,59.133) and (52.981,59.803) .. (54.267,60.613) .. controls (55.554,61.424) and (56.840,62.375) .. (58.126,63.484) .. controls (59.413,64.593) and (60.699,65.860) .. (61.985,67.306) .. controls (63.272,68.752) and (64.558,70.377) .. (65.844,72.210) .. controls (67.130,74.043) and (68.417,76.084) .. (69.703,78.368) .. controls (70.989,80.652) and (72.276,83.179) .. (73.562,85.993) .. controls (74.848,88.807) and (76.135,91.907) .. (77.421,95.349) .. controls (78.707,98.790) and (79.994,102.572) .. (81.280,106.761);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (10.644,62.250)--(81.280,87.731);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.45pt] (27.255,62.250) .. controls (28.541,60.838) and (29.827,59.604) .. (31.114,58.525) .. controls (32.400,57.446) and (33.686,56.523) .. (34.973,55.739) .. controls (36.259,54.956) and (37.545,54.312) .. (38.831,53.796) .. controls (40.118,53.281) and (41.404,52.894) .. (42.690,52.629) .. controls (43.977,52.364) and (45.263,52.221) .. (46.549,52.197) .. controls (46.678,52.194) and (46.808,52.193) .. (46.937,52.193) .. controls (48.094,52.193) and (49.251,52.290) .. (50.408,52.484) .. controls (51.695,52.700) and (52.981,53.038) .. (54.267,53.502) .. controls (55.554,53.966) and (56.840,54.556) .. (58.126,55.284) .. controls (59.413,56.012) and (60.699,56.877) .. (61.985,57.894) .. controls (63.272,58.911) and (64.558,60.080) .. (65.844,61.422) .. controls (67.130,62.763) and (68.417,64.277) .. (69.703,65.989) .. controls (70.989,67.701) and (72.276,69.612) .. (73.562,71.755) .. controls (74.848,73.898) and (76.135,76.272) .. (77.421,78.919) .. controls (78.707,81.567) and (79.994,84.487) .. (81.280,87.731);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (10.644,62.250)--(81.280,62.250);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.45pt] (27.255,62.250) .. controls (28.541,60.060) and (29.827,58.106) .. (31.114,56.354) .. controls (32.400,54.601) and (33.686,53.050) .. (34.973,51.674) .. controls (36.259,50.298) and (37.545,49.096) .. (38.831,48.048) .. controls (40.118,47.000) and (41.404,46.106) .. (42.690,45.351) .. controls (43.977,44.595) and (45.263,43.978) .. (46.549,43.488) .. controls (47.836,42.999) and (49.122,42.637) .. (50.408,42.396) .. controls (51.695,42.156) and (52.981,42.036) .. (54.267,42.036) .. controls (55.554,42.036) and (56.840,42.156) .. (58.126,42.396) .. controls (59.413,42.637) and (60.699,42.999) .. (61.985,43.488) .. controls (63.272,43.978) and (64.558,44.595) .. (65.844,45.351) .. controls (67.130,46.106) and (68.417,47.000) .. (69.703,48.048) .. controls (70.989,49.096) and (72.276,50.298) .. (73.562,51.674) .. controls (74.848,53.050) and (76.135,54.601) .. (77.421,56.354) .. controls (78.707,58.106) and (79.994,60.060) .. (81.280,62.250);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (10.644,62.250)--(81.280,23.062);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.45pt] (27.255,62.250) .. controls (28.541,58.337) and (29.827,54.806) .. (31.114,51.596) .. controls (32.400,48.385) and (33.686,45.496) .. (34.973,42.877) .. controls (36.259,40.258) and (37.545,37.909) .. (38.831,35.791) .. controls (40.118,33.672) and (41.404,31.783) .. (42.690,30.091) .. controls (43.977,28.400) and (45.263,26.905) .. (46.549,25.581) .. controls (47.836,24.258) and (49.122,23.106) .. (50.408,22.104) .. controls (51.695,21.103) and (52.981,20.253) .. (54.267,19.540) .. controls (55.554,18.826) and (56.840,18.249) .. (58.126,17.798) .. controls (59.413,17.347) and (60.699,17.023) .. (61.985,16.819) .. controls (63.076,16.646) and (64.166,16.560) .. (65.257,16.560) .. controls (65.453,16.560) and (65.648,16.563) .. (65.844,16.569) .. controls (67.130,16.605) and (68.417,16.761) .. (69.703,17.039) .. controls (70.989,17.316) and (72.276,17.716) .. (73.562,18.245) .. controls (74.848,18.774) and (76.135,19.432) .. (77.421,20.230) .. controls (78.707,21.028) and (79.994,21.966) .. (81.280,23.062);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.36pt,dash pattern=on .44pt off 1.24pt] (3.267,46.768) .. controls (4.824,48.997) and (6.380,50.920) .. (7.937,52.588) .. controls (9.494,54.256) and (11.050,55.668) .. (12.607,56.861) .. controls (14.163,58.054) and (15.720,59.026) .. (17.277,59.804) .. controls (18.833,60.582) and (20.390,61.165) .. (21.946,61.567) .. controls (23.503,61.970) and (25.060,62.192) .. (26.616,62.240) .. controls (26.829,62.247) and (27.042,62.250) .. (27.255,62.250) .. controls (28.598,62.250) and (29.942,62.120) .. (31.286,61.857) .. controls (32.843,61.553) and (34.399,61.071) .. (35.956,60.399) .. controls (37.512,59.727) and (39.069,58.864) .. (40.626,57.790) .. controls (41.061,57.490) and (41.497,57.172) .. (41.933,56.837) .. controls (43.054,55.977) and (44.175,55.002) .. (45.295,53.900) .. controls (45.842,53.362) and (46.389,52.793) .. (46.937,52.193) .. controls (47.946,51.085) and (48.956,49.868) .. (49.965,48.529) .. controls (51.399,46.626) and (52.833,44.478) .. (54.267,42.036) .. controls (54.390,41.828) and (54.512,41.617) .. (54.635,41.404) .. controls (56.191,38.699) and (57.748,35.645) .. (59.305,32.163) .. controls (60.861,28.682) and (62.418,24.773) .. (63.974,20.337) .. controls (64.402,19.119) and (64.829,17.861) .. (65.257,16.560) .. controls (66.386,13.125) and (67.515,9.396) .. (68.644,5.322);\endgroup
\node at (6.773,63.218) {\footnotesize $P$};
\node at (29.512,65.637) {\footnotesize $M$};
\node at (85.634,23.545) {\footnotesize $N_{\prime}$};
\node at (84.667,62.734) {\footnotesize $N$};
\node at (85.796,88.698) {\footnotesize $N'$};
\node at (85.796,107.890) {\footnotesize $N''$};
\node at (60.799,10.644) {\color[HTML]{00586F}\footnotesize $S_{\prime}$};
\node at (60.637,38.705) {\color[HTML]{00586F}\footnotesize $S$};
\node at (49.15,54.81) {\color[HTML]{00586F}\footnotesize $S'$};
\node at (42.667,59.645) {\color[HTML]{00586F}\footnotesize $S''$};
\node at (39.672,26.610) {\color[HTML]{00586F}\footnotesize $T$};}
\DefFig{MB3_430.83}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (5.011,1.582)--(13.319,15.166);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (13.319,15.166)--(27.034,22.946);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (27.034,22.946)--(46.156,26.243);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (46.156,26.243)--(65.146,22.946);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (65.146,22.946)--(80.048,12.924);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (13.319,15.166)--(8.572,27.298);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (27.034,22.946)--(26.375,36.793);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (46.156,26.243)--(51.695,38.771);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (65.146,22.946)--(76.619,33.628);\endgroup
\node at (16.089,12.660) {\footnotesize $A_{\prime}$};
\node at (27.430,19.781) {\footnotesize $A$};
\node at (45.101,22.551) {\footnotesize $A'$};
\node at (62.508,19.517) {\footnotesize $A''$};
\node at (5.011,27.166) {\color[HTML]{B25813}\footnotesize $B_{\prime}$};
\node at (23.474,37.716) {\color[HTML]{B25813}\footnotesize $B$};
\node at (46.552,37.452) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (72.795,36.265) {\color[HTML]{B25813}\footnotesize $B''$};
\node at (16.616,22.023) {\color[HTML]{00586F}\footnotesize $T_{\prime}$};
\node at (36.134,27.825) {\color[HTML]{00586F}\footnotesize $T$};
\node at (58.157,27.957) {\color[HTML]{00586F}\footnotesize $T'$};}
\DefFig{MB3_447.84}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (10.962,41.829)--(50.484,41.829);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (30.723,41.829)--(30.723,7.789);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (10.962,41.829)--(30.723,7.789);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (50.484,41.829)--(30.723,7.789);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (12.116,7.789)--(48.176,7.789);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.45pt] (10.962,41.829) .. controls (11.903,41.052) and (12.844,40.340) .. (13.785,39.690) .. controls (14.726,39.039) and (15.667,38.450) .. (16.608,37.919) .. controls (17.549,37.388) and (18.490,36.916) .. (19.431,36.498) .. controls (20.372,36.081) and (21.313,35.718) .. (22.254,35.409) .. controls (23.195,35.100) and (24.136,34.845) .. (25.077,34.641) .. controls (26.018,34.437) and (26.959,34.284) .. (27.900,34.183) .. controls (28.841,34.082) and (29.782,34.031) .. (30.723,34.031) .. controls (31.664,34.031) and (32.605,34.082) .. (33.546,34.183) .. controls (34.487,34.284) and (35.428,34.437) .. (36.369,34.641) .. controls (37.310,34.845) and (38.251,35.100) .. (39.192,35.409) .. controls (40.133,35.718) and (41.074,36.081) .. (42.015,36.498) .. controls (42.956,36.916) and (43.897,37.388) .. (44.838,37.919) .. controls (45.779,38.450) and (46.720,39.039) .. (47.661,39.690) .. controls (48.602,40.340) and (49.543,41.052) .. (50.484,41.829);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.45pt] (10.962,41.829) .. controls (11.903,39.077) and (12.844,36.696) .. (13.785,34.606) .. controls (14.726,32.517) and (15.667,30.720) .. (16.608,29.155) .. controls (17.549,27.591) and (18.490,26.259) .. (19.431,25.116) .. controls (20.372,23.973) and (21.313,23.018) .. (22.254,22.221) .. controls (23.195,21.424) and (24.136,20.784) .. (25.077,20.280) .. controls (26.018,19.777) and (26.959,19.409) .. (27.900,19.165) .. controls (28.841,18.921) and (29.782,18.801) .. (30.723,18.801) .. controls (31.664,18.801) and (32.605,18.921) .. (33.546,19.165) .. controls (34.487,19.409) and (35.428,19.777) .. (36.369,20.280) .. controls (37.310,20.784) and (38.251,21.424) .. (39.192,22.221) .. controls (40.133,23.018) and (41.074,23.973) .. (42.015,25.116) .. controls (42.956,26.259) and (43.897,27.591) .. (44.838,29.155) .. controls (45.779,30.720) and (46.720,32.517) .. (47.661,34.606) .. controls (48.602,36.696) and (49.543,39.077) .. (50.484,41.829);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.45pt] (65.961,63.465) .. controls (66.984,60.051) and (68.007,56.971) .. (69.031,54.172) .. controls (69.061,54.090) and (69.091,54.008) .. (69.121,53.926) .. controls (70.174,51.061) and (71.227,48.491) .. (72.281,46.166) .. controls (73.334,43.841) and (74.387,41.762) .. (75.440,39.889) .. controls (76.494,38.016) and (77.547,36.349) .. (78.600,34.855) .. controls (78.620,34.827) and (78.640,34.799) .. (78.660,34.771) .. controls (79.693,33.313) and (80.727,32.021) .. (81.760,30.873) .. controls (82.813,29.702) and (83.867,28.681) .. (84.920,27.788) .. controls (85.244,27.514) and (85.567,27.252) .. (85.891,27.002) .. controls (86.621,26.438) and (87.350,25.934) .. (88.080,25.485) .. controls (89.133,24.837) and (90.186,24.303) .. (91.240,23.874) .. controls (92.293,23.445) and (93.346,23.121) .. (94.400,22.895) .. controls (95.453,22.669) and (96.506,22.541) .. (97.559,22.509) .. controls (97.734,22.504) and (97.908,22.501) .. (98.083,22.501) .. controls (98.962,22.501) and (99.840,22.568) .. (100.719,22.703) .. controls (101.772,22.864) and (102.826,23.122) .. (103.879,23.482) .. controls (104.932,23.843) and (105.986,24.305) .. (107.039,24.878) .. controls (108.092,25.452) and (109.145,26.136) .. (110.199,26.944);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (98.083,56.109)--(98.083,7.356);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (83.514,7.356)--(111.353,7.356);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (98.083,7.356)--(63.645,55.965);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (98.083,7.356)--(63.263,63.465);\endgroup
\node at (10.962,45.580) {\footnotesize $A$};
\node at (30.434,45.435) {\footnotesize $E$};
\node at (50.051,45.147) {\footnotesize $B$};
\node at (12.549,4.471) {\footnotesize $C$};
\node at (30.002,4.183) {\footnotesize $F$};
\node at (46.301,4.183) {\footnotesize $D$};
\node at (35.194,38.368) {\color[HTML]{00586F}\footnotesize $S_1$};
\node at (34.906,23.799) {\color[HTML]{B25813}\footnotesize $S_2$};
\node at (81.928,3.894) {\footnotesize $X$};
\node at (98.227,3.606) {\footnotesize $O$};
\node at (101.689,26.973) {\footnotesize $S$};
\node at (73.706,33.752) {\footnotesize $N$};
\node at (90.241,27.035) {\color[HTML]{00586F}\footnotesize $M_1$};
\node at (73.129,57.551) {\color[HTML]{B25813}\footnotesize $M_2$};}
\DefFig{MB3_459.85}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (7.945,8.312)--(36.670,20.658);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (36.670,20.658)--(72.607,3.667);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (9.290,15.035)--(24.076,15.245);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.374pt] (47.419,15.576)--(60.995,15.768);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.32pt,dash pattern=on 2.25pt off 1.50pt] (24.076,15.245)--(47.419,15.576);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (5.623,11.735)--(14.666,11.201);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.374pt] (62.666,8.367)--(73.952,7.701);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.32pt,dash pattern=on 2.25pt off 1.50pt] (14.666,11.201)--(62.666,8.367);\endgroup
\node at (6.234,5.989) {\footnotesize $A$};
\node at (36.670,23.713) {\footnotesize $B$};
\node at (75.174,2.078) {\footnotesize $C$};
\node at (22.247,17.724) {\color[HTML]{00586F}\footnotesize $D$};
\node at (49.749,18.213) {\color[HTML]{00586F}\footnotesize $E$};
\node at (10.512,17.602) {\color[HTML]{00586F}\footnotesize $d$};
\node at (60.995,17.968) {\color[HTML]{00586F}\footnotesize $e$};
\node at (14.546,8.067) {\color[HTML]{B25813}\footnotesize $F$};
\node at (61.239,5.745) {\color[HTML]{B25813}\footnotesize $G$};
\node at (3.545,12.101) {\color[HTML]{B25813}\footnotesize $f$};
\node at (76.274,7.701) {\color[HTML]{B25813}\footnotesize $g$};}
\DefFig{MB3_461.86}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (5.827,6.911)--(4.607,12.331);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (4.607,12.331)--(6.369,20.055);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (6.369,20.055)--(10.163,26.560);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (10.163,26.560)--(17.345,32.522);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (17.345,32.522)--(27.102,34.012);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (27.102,34.012)--(36.636,31.542);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (36.636,31.542)--(44.513,26.186);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (44.513,26.186)--(50.138,15.854);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.33pt] (36.636,31.542)--(75.749,21.410);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.33pt] (44.513,26.186)--(77.239,3.930);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.33pt] (75.749,21.410)--(77.239,3.930);\endgroup
\node at (6.098,4.201) {\footnotesize $A$};
\node at (7.317,28.321) {\footnotesize $I$};
\node at (16.532,35.232) {\footnotesize $K$};
\node at (27.102,36.994) {\footnotesize $L$};
\node at (38.891,34.554) {\footnotesize $M$};
\node at (41.465,23.714) {\footnotesize $N$};
\node at (50.544,13.009) {\footnotesize $O$};
\node at (77.375,24.527) {\color[HTML]{B25813}\footnotesize $l$};
\node at (79.001,2.033) {\color[HTML]{B25813}\footnotesize $n$};}
\DefFig{MB3_469.87_a}{%
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.27pt,dash pattern=on 2.25pt off 1.50pt] (17.125,35.424)--(17.125,8.116);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.27pt,dash pattern=on 2.25pt off 1.50pt] (52.025,35.424)--(52.025,8.116);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (25.566,8.116) .. controls (25.144,8.994) and (24.721,9.872) .. (24.304,10.749) .. controls (23.887,11.626) and (23.475,12.502) .. (23.074,13.375) .. controls (22.673,14.248) and (22.283,15.118) .. (21.908,15.985) .. controls (21.533,16.851) and (21.174,17.714) .. (20.833,18.572) .. controls (20.493,19.430) and (20.171,20.282) .. (19.872,21.129) .. controls (19.572,21.975) and (19.294,22.815) .. (19.040,23.648) .. controls (18.787,24.480) and (18.557,25.305) .. (18.352,26.122) .. controls (18.147,26.938) and (17.968,27.745) .. (17.814,28.543) .. controls (17.660,29.341) and (17.532,30.129) .. (17.430,30.905) .. controls (17.328,31.682) and (17.252,32.448) .. (17.201,33.201) .. controls (17.150,33.955) and (17.125,34.696) .. (17.125,35.424);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (52.025,35.424) .. controls (52.025,34.696) and (52.000,33.955) .. (51.950,33.201) .. controls (51.899,32.448) and (51.823,31.682) .. (51.721,30.905) .. controls (51.619,30.129) and (51.491,29.341) .. (51.337,28.543) .. controls (51.183,27.745) and (51.004,26.938) .. (50.799,26.122) .. controls (50.594,25.305) and (50.364,24.480) .. (50.111,23.648) .. controls (49.857,22.815) and (49.579,21.975) .. (49.279,21.129) .. controls (48.980,20.282) and (48.658,19.430) .. (48.318,18.572) .. controls (47.977,17.714) and (47.617,16.851) .. (47.243,15.985) .. controls (46.868,15.118) and (46.478,14.248) .. (46.077,13.375) .. controls (45.676,12.502) and (45.264,11.626) .. (44.847,10.749) .. controls (44.430,9.872) and (44.007,8.994) .. (43.585,8.116);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (17.125,35.424) .. controls (17.125,36.892) and (17.227,38.305) .. (17.423,39.656) .. controls (17.619,41.008) and (17.908,42.297) .. (18.283,43.516) .. controls (18.657,44.736) and (19.115,45.886) .. (19.647,46.959) .. controls (20.179,48.032) and (20.785,49.029) .. (21.452,49.944) .. controls (22.119,50.858) and (22.848,51.690) .. (23.627,52.435) .. controls (24.406,53.180) and (25.234,53.838) .. (26.101,54.404) .. controls (26.967,54.971) and (27.871,55.446) .. (28.800,55.828) .. controls (29.729,56.209) and (30.683,56.497) .. (31.650,56.688) .. controls (32.617,56.880) and (33.596,56.976) .. (34.575,56.976) .. controls (35.555,56.976) and (36.534,56.880) .. (37.501,56.688) .. controls (38.468,56.497) and (39.422,56.209) .. (40.351,55.828) .. controls (41.280,55.446) and (42.184,54.971) .. (43.050,54.404) .. controls (43.916,53.838) and (44.745,53.180) .. (45.524,52.435) .. controls (46.303,51.690) and (47.032,50.858) .. (47.699,49.944) .. controls (48.366,49.029) and (48.972,48.032) .. (49.504,46.959) .. controls (50.035,45.886) and (50.494,44.736) .. (50.868,43.516) .. controls (51.242,42.297) and (51.532,41.008) .. (51.728,39.656) .. controls (51.924,38.305) and (52.025,36.892) .. (52.025,35.424);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.3pt,dash pattern=on 2.25pt off 1.50pt] (25.566,8.116)--(43.585,8.116);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.33pt] (6.331,8.116)--(25.566,8.116);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.76pt] (25.566,8.116) .. controls (24.297,8.246) and (23.289,8.675) .. (21.833,9.415);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.76pt] (25.566,8.116) .. controls (24.297,7.986) and (23.289,7.558) .. (21.833,6.818);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.33pt] (63.307,8.116)--(43.585,8.116);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.76pt] (43.585,8.116) .. controls (44.854,8.246) and (45.862,8.675) .. (47.318,9.415);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.76pt] (43.585,8.116) .. controls (44.854,7.986) and (45.862,7.558) .. (47.318,6.818);\endgroup
\node at (9.090,11.687) {\footnotesize $M$};
\node at (25.485,4.545) {\footnotesize $P$};
\node at (42.854,4.545) {\footnotesize $Q$};
\node at (61.684,12.012) {\footnotesize $N$};
\node at (13.635,35.712) {\footnotesize $R$};
\node at (34.575,60.385) {\footnotesize $S$};
\node at (55.353,35.712) {\footnotesize $T$};}
\DefFig{MB3_469.87_b}{%
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.27pt,dash pattern=on 2.25pt off 1.50pt] (31.448,44.431)--(31.448,8.164);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.27pt,dash pattern=on 2.25pt off 1.50pt] (51.102,44.431)--(51.102,8.164);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (64.256,8.164) .. controls (61.455,9.381) and (58.673,10.598) .. (56.170,11.813) .. controls (53.667,13.027) and (51.437,14.238) .. (49.488,15.443) .. controls (47.540,16.648) and (45.863,17.847) .. (44.395,19.037) .. controls (42.927,20.227) and (41.666,21.408) .. (40.560,22.577) .. controls (39.453,23.746) and (38.500,24.903) .. (37.666,26.046) .. controls (36.831,27.188) and (36.114,28.316) .. (35.491,29.426) .. controls (34.868,30.536) and (34.339,31.629) .. (33.887,32.701) .. controls (33.434,33.773) and (33.058,34.825) .. (32.747,35.854) .. controls (32.435,36.883) and (32.188,37.889) .. (31.996,38.870) .. controls (31.805,39.851) and (31.668,40.806) .. (31.578,41.734) .. controls (31.489,42.662) and (31.448,43.561) .. (31.448,44.431);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (51.102,44.431) .. controls (51.102,43.561) and (51.061,42.662) .. (50.972,41.734) .. controls (50.882,40.806) and (50.745,39.851) .. (50.554,38.870) .. controls (50.362,37.889) and (50.115,36.883) .. (49.803,35.854) .. controls (49.492,34.825) and (49.116,33.773) .. (48.663,32.701) .. controls (48.211,31.629) and (47.682,30.536) .. (47.059,29.426) .. controls (46.436,28.316) and (45.719,27.188) .. (44.884,26.046) .. controls (44.050,24.903) and (43.097,23.746) .. (41.990,22.577) .. controls (40.884,21.408) and (39.623,20.227) .. (38.155,19.037) .. controls (36.687,17.847) and (35.010,16.648) .. (33.062,15.443) .. controls (31.113,14.238) and (28.883,13.027) .. (26.380,11.813) .. controls (23.877,10.598) and (21.095,9.381) .. (18.294,8.164);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (31.448,44.431) .. controls (31.448,45.525) and (31.513,46.571) .. (31.634,47.565) .. controls (31.755,48.559) and (31.932,49.502) .. (32.155,50.390) .. controls (32.379,51.278) and (32.649,52.111) .. (32.958,52.885) .. controls (33.267,53.659) and (33.616,54.375) .. (33.996,55.030) .. controls (34.376,55.685) and (34.789,56.279) .. (35.226,56.809) .. controls (35.663,57.339) and (36.126,57.805) .. (36.607,58.206) .. controls (37.089,58.608) and (37.589,58.944) .. (38.101,59.213) .. controls (38.614,59.482) and (39.139,59.685) .. (39.670,59.820) .. controls (40.201,59.955) and (40.738,60.023) .. (41.275,60.023) .. controls (41.812,60.023) and (42.349,59.955) .. (42.880,59.820) .. controls (43.411,59.685) and (43.936,59.482) .. (44.449,59.213) .. controls (44.961,58.944) and (45.461,58.608) .. (45.943,58.206) .. controls (46.424,57.805) and (46.887,57.339) .. (47.324,56.809) .. controls (47.761,56.279) and (48.174,55.685) .. (48.554,55.030) .. controls (48.934,54.375) and (49.283,53.659) .. (49.592,52.885) .. controls (49.901,52.111) and (50.171,51.278) .. (50.395,50.390) .. controls (50.618,49.502) and (50.795,48.559) .. (50.916,47.565) .. controls (51.037,46.571) and (51.102,45.525) .. (51.102,44.431);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.3pt,dash pattern=on 2.25pt off 1.50pt] (64.256,8.164)--(18.294,8.164);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.33pt] (18.294,8.164)--(3.477,8.164);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.76pt] (3.477,8.164) .. controls (4.403,8.285) and (5.137,8.684) .. (6.199,9.374);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.76pt] (3.477,8.164) .. controls (4.403,8.043) and (5.137,7.644) .. (6.199,6.955);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.33pt] (64.256,8.164)--(79.375,8.164);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.76pt] (79.375,8.164) .. controls (78.450,8.285) and (77.715,8.684) .. (76.654,9.374);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.76pt] (79.375,8.164) .. controls (78.450,8.043) and (77.715,7.644) .. (76.654,6.955);\endgroup
\node at (16.177,4.687) {\footnotesize $Q$};
\node at (30.843,4.687) {\footnotesize $N$};
\node at (50.951,4.687) {\footnotesize $M$};
\node at (65.163,4.687) {\footnotesize $P$};
\node at (27.970,44.904) {\footnotesize $R$};
\node at (41.426,63.198) {\footnotesize $S$};
\node at (54.126,44.299) {\footnotesize $T$};}
\DefFig{MB3_470.88}{%
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (19.541,6.142) .. controls (20.359,6.543) and (21.177,6.945) .. (21.997,7.341) .. controls (22.817,7.737) and (23.639,8.127) .. (24.466,8.505) .. controls (25.292,8.882) and (26.122,9.248) .. (26.958,9.596) .. controls (27.793,9.944) and (28.634,10.275) .. (29.482,10.583) .. controls (30.329,10.891) and (31.182,11.176) .. (32.041,11.434) .. controls (32.900,11.693) and (33.766,11.924) .. (34.636,12.125) .. controls (35.507,12.326) and (36.382,12.497) .. (37.262,12.634) .. controls (38.142,12.772) and (39.025,12.876) .. (39.911,12.946) .. controls (40.797,13.016) and (41.684,13.051) .. (42.572,13.051) .. controls (43.460,13.051) and (44.347,13.016) .. (45.233,12.946) .. controls (46.118,12.876) and (47.002,12.772) .. (47.882,12.634) .. controls (48.761,12.497) and (49.637,12.326) .. (50.508,12.125) .. controls (51.378,11.924) and (52.243,11.693) .. (53.103,11.434) .. controls (53.962,11.176) and (54.815,10.891) .. (55.662,10.583) .. controls (56.509,10.275) and (57.350,9.944) .. (58.186,9.596) .. controls (59.022,9.248) and (59.852,8.882) .. (60.678,8.505) .. controls (61.504,8.127) and (62.327,7.737) .. (63.147,7.341) .. controls (63.967,6.945) and (64.785,6.543) .. (65.603,6.142);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.3pt,dash pattern=on 2.25pt off 1.50pt] (19.541,6.142)--(65.603,6.142);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.33pt] (6.421,6.142)--(19.541,6.142);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.76pt] (19.541,6.142) .. controls (18.829,6.239) and (18.264,6.562) .. (17.447,7.119);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.76pt] (19.541,6.142) .. controls (18.829,6.044) and (18.264,5.721) .. (17.447,5.164);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.33pt] (78.723,6.142)--(65.603,6.142);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.76pt] (65.603,6.142) .. controls (66.314,6.239) and (66.880,6.562) .. (67.696,7.119);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.76pt] (65.603,6.142) .. controls (66.314,6.044) and (66.880,5.721) .. (67.696,5.164);\endgroup
\node at (7.398,3.210) {\footnotesize $M$};
\node at (19.541,3.210) {\footnotesize $P$};
\node at (42.293,16.052) {\footnotesize $S$};
\node at (65.603,3.210) {\footnotesize $Q$};
\node at (77.606,3.210) {\footnotesize $N$};}
\DefFig{MB3_470.89}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (2.804,8.606)--(80.181,8.220);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (5.193,5.904) .. controls (6.078,6.148) and (6.964,6.468) .. (7.849,6.838) .. controls (8.734,7.207) and (9.620,7.625) .. (10.505,8.058) .. controls (10.846,8.225) and (11.187,8.394) .. (11.529,8.563) .. controls (12.073,8.832) and (12.617,9.102) .. (13.161,9.362) .. controls (14.046,9.787) and (14.931,10.188) .. (15.817,10.534) .. controls (16.702,10.879) and (17.587,11.168) .. (18.472,11.377) .. controls (19.358,11.586) and (20.243,11.714) .. (21.128,11.751) .. controls (21.332,11.760) and (21.535,11.764) .. (21.738,11.763) .. controls (22.420,11.759) and (23.102,11.702) .. (23.784,11.593) .. controls (24.670,11.451) and (25.555,11.222) .. (26.440,10.925) .. controls (27.325,10.627) and (28.211,10.261) .. (29.096,9.856) .. controls (29.981,9.451) and (30.867,9.007) .. (31.752,8.560) .. controls (31.817,8.527) and (31.882,8.494) .. (31.948,8.461) .. controls (32.768,8.047) and (33.588,7.632) .. (34.408,7.247) .. controls (35.293,6.831) and (36.178,6.450) .. (37.064,6.133) .. controls (37.949,5.816) and (38.834,5.564) .. (39.720,5.397) .. controls (40.532,5.244) and (41.345,5.163) .. (42.157,5.159) .. controls (42.230,5.158) and (42.303,5.159) .. (42.375,5.160) .. controls (43.261,5.170) and (44.146,5.272) .. (45.031,5.457) .. controls (45.917,5.642) and (46.802,5.910) .. (47.687,6.238) .. controls (48.572,6.567) and (49.458,6.956) .. (50.343,7.373) .. controls (51.018,7.691) and (51.692,8.025) .. (52.367,8.359) .. controls (52.578,8.463) and (52.788,8.567) .. (52.999,8.671) .. controls (53.884,9.107) and (54.770,9.535) .. (55.655,9.917) .. controls (56.540,10.300) and (57.425,10.639) .. (58.311,10.904) .. controls (59.196,11.170) and (60.081,11.363) .. (60.967,11.467) .. controls (61.503,11.530) and (62.040,11.561) .. (62.576,11.558) .. controls (62.925,11.557) and (63.274,11.541) .. (63.622,11.511) .. controls (64.508,11.436) and (65.393,11.270) .. (66.278,11.027) .. controls (67.164,10.784) and (68.049,10.463) .. (68.934,10.092) .. controls (69.820,9.720) and (70.705,9.297) .. (71.590,8.857) .. controls (71.989,8.659) and (72.387,8.458) .. (72.786,8.257) .. controls (73.273,8.011) and (73.759,7.765) .. (74.246,7.525) .. controls (75.131,7.089) and (76.017,6.674) .. (76.902,6.312) .. controls (77.787,5.951) and (78.672,5.644) .. (79.558,5.416);\endgroup
\node at (10.075,10.905) {\footnotesize $F$};
\node at (21.707,14.021) {\footnotesize $G$};
\node at (33.755,10.905) {\footnotesize $H$};
\node at (41.960,2.597) {\footnotesize $I$};
\node at (50.269,10.698) {\footnotesize $K$};
\node at (62.628,13.710) {\footnotesize $L$};
\node at (75.299,10.698) {\footnotesize $M$};}
\DefFig{MB3_501.1}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (6.975,66.844)--(6.975,5.231);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (33.131,67.425)--(33.131,2.209);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (50.336,61.264)--(50.336,3.720);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (8.137,47.430)--(5.812,47.430);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (33.131,46.849)--(50.336,57.776);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (6.975,24.994)--(33.131,12.671);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (33.131,12.671)--(50.336,34.759);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (50.336,34.759)--(6.975,24.994);\endgroup
\node at (4.650,25.459) {\footnotesize $A$};
\node at (4.069,48.941) {\footnotesize $B$};
\node at (30.574,47.197) {\color[HTML]{00586F}\footnotesize $P$};
\node at (52.429,58.706) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (35.921,11.625) {\color[HTML]{B25813}\footnotesize $P'$};
\node at (53.359,35.805) {\color[HTML]{B25813}\footnotesize $Q'$};}
\DefFig{MB3_510.1}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (17.815,64.186)--(17.815,4.883);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (8.150,45.359)--(17.815,64.186);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (17.815,64.186)--(27.481,45.359);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (8.150,45.359)--(17.815,26.533);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (17.815,26.533)--(27.481,45.359);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (6.700,4.883)--(17.815,26.533);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (17.815,26.533)--(28.931,4.883);\endgroup
\node at (17.942,66.586) {\footnotesize $A$};
\node at (5.686,46.118) {\footnotesize $B$};
\node at (20.216,27.039) {\footnotesize $C$};
\node at (29.692,45.612) {\footnotesize $D$};
\node at (5.307,2.780) {\footnotesize $E$};
\node at (28.429,2.653) {\footnotesize $F$};
\node at (10.108,54.962) {\color[HTML]{00586F}\footnotesize $P$};
\node at (25.144,55.215) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (9.350,16.046) {\color[HTML]{B25813}\footnotesize $R$};
\node at (26.154,16.173) {\color[HTML]{B25813}\footnotesize $S$};}
\DefFig{MB3_512.2}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (24.800,8.319)--(12.818,41.040);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (12.818,41.040)--(8.554,52.684);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (23.621,7.887)--(25.979,8.751);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (11.639,40.608)--(13.997,41.472);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (7.375,52.252)--(9.733,53.116);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (26.841,56.821)--(38.823,24.100);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (38.823,24.100)--(43.087,12.456);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (25.662,56.389)--(28.020,57.252);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (37.644,23.668)--(40.002,24.532);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (41.908,12.024)--(44.266,12.888);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (43.322,49.914)--(49.458,60.690);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (42.094,50.613)--(44.549,49.215);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (48.230,61.389)--(50.685,59.991);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (69.732,58.718)--(63.596,47.942);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (68.505,59.417)--(70.960,58.019);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (62.369,48.641)--(64.824,47.243);\endgroup
\node at (23.858,5.337) {\color[HTML]{00586F}\footnotesize $A$};
\node at (16.324,43.165) {\color[HTML]{00586F}\footnotesize $B$};
\node at (25.271,59.960) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (43.322,23.701) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (40.339,45.519) {\color[HTML]{B25813}\footnotesize $C$};
\node at (48.188,65.297) {\color[HTML]{B25813}\footnotesize $D$};
\node at (73.616,62.471) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (66.081,43.322) {\color[HTML]{B25813}\footnotesize $D'$};
\node at (6.122,55.408) {\color[HTML]{B25813}\footnotesize $E$};
\node at (44.734,8.790) {\color[HTML]{B25813}\footnotesize $E'$};}
\DefFig{MB3_512.3}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (10.539,64.434)--(10.720,35.092);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (11.557,64.441)--(9.521,64.428);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (11.738,35.098)--(9.702,35.086);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (25.151,62.279)--(25.331,32.936);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (26.169,62.285)--(24.133,62.272);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (26.349,32.943)--(24.313,32.930);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (34.496,66.288)--(34.676,36.946);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (35.514,66.295)--(33.478,66.282);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (35.694,36.952)--(33.658,36.940);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (7.665,20.720)--(35.847,12.549);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (7.949,21.697)--(7.382,19.742);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (36.131,13.527)--(35.564,11.571);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (7.066,11.138)--(35.249,2.968);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (7.350,12.116)--(6.783,10.161);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (35.532,3.946)--(34.965,1.990);\endgroup
\node at (10.659,32.816) {\color[HTML]{00586F}\footnotesize $A$};
\node at (12.575,64.315) {\color[HTML]{00586F}\footnotesize $B$};
\node at (25.271,64.913) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (25.031,30.301) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (32.097,67.189) {\color[HTML]{B25813}\footnotesize $E$};
\node at (34.613,34.732) {\color[HTML]{B25813}\footnotesize $F$};
\node at (5.389,22.396) {\color[HTML]{B25813}\footnotesize $C$};
\node at (38.086,12.456) {\color[HTML]{B25813}\footnotesize $D$};
\node at (4.431,12.216) {\color[HTML]{B25813}\footnotesize $D'$};
\node at (38.206,2.276) {\color[HTML]{B25813}\footnotesize $C'$};}
\DefFig{MB3_515.4}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (11.481,46.036)--(16.431,68.466);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (16.431,68.466)--(51.620,76.090);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (51.620,76.090)--(46.670,53.660);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (46.670,53.660)--(11.481,46.036);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (85.873,54.991)--(86.930,72.380);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (86.930,72.380)--(104.636,61.298);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (104.636,61.298)--(103.579,43.908);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (103.579,43.908)--(85.873,54.991);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (78.133,7.388)--(48.386,8.754);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (48.386,8.754)--(34.477,34.656);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (34.477,34.656)--(64.224,33.290);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (64.224,33.290)--(76.875,32.710);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (76.875,32.710)--(90.784,6.807);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (90.784,6.807)--(78.133,7.388);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (78.133,7.388)--(64.224,33.290);\endgroup
\node at (8.154,43.365) {\color[HTML]{00586F}\footnotesize $A$};
\node at (12.787,70.236) {\color[HTML]{00586F}\footnotesize $B$};
\node at (54.299,80.429) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (51.334,52.260) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (81.911,55.225) {\color[HTML]{B25813}\footnotesize $C$};
\node at (84.691,76.722) {\color[HTML]{B25813}\footnotesize $D$};
\node at (109.524,62.823) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (106.930,40.770) {\color[HTML]{B25813}\footnotesize $D'$};
\node at (47.071,4.633) {\footnotesize $E$};
\node at (30.392,35.767) {\footnotesize $F$};
\node at (78.946,36.508) {\footnotesize $E'$};
\node at (94.884,5.004) {\footnotesize $F'$};
\node at (79.317,3.150) {\footnotesize $G$};
\node at (63.935,37.064) {\footnotesize $H$};}
\DefFig{MB3_515.5}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.44pt] (6.191,95.966)--(32.755,19.634);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (11.093,81.880)--(38.387,73.428);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (38.387,73.428)--(53.706,29.406);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (53.706,29.406)--(26.413,37.858);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (11.093,81.880)--(22.891,91.564);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (22.891,91.564)--(26.097,82.353);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (26.097,82.353)--(38.211,47.543);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (38.211,47.543)--(26.413,37.858);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (11.093,81.880)--(50.184,83.112);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (50.184,83.112)--(65.504,39.091);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (65.504,39.091)--(50.500,38.618);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (50.500,38.618)--(26.413,37.858);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (11.446,13.382)--(38.739,4.930);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (11.446,13.382)--(23.243,23.067);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (11.446,13.382)--(50.536,14.615);\endgroup
\node at (7.396,82.584) {\footnotesize $A$};
\node at (23.243,38.034) {\footnotesize $N$};
\node at (7.924,13.735) {\footnotesize $M$};
\node at (41.204,74.660) {\color[HTML]{00586F}\footnotesize $B$};
\node at (55.819,27.821) {\color[HTML]{00586F}\footnotesize $C$};
\node at (22.715,95.086) {\color[HTML]{00586F}\footnotesize $D$};
\node at (41.204,48.423) {\color[HTML]{00586F}\footnotesize $E$};
\node at (23.772,26.237) {\color[HTML]{00586F}\footnotesize $I$};
\node at (41.908,4.754) {\color[HTML]{00586F}\footnotesize $H$};
\node at (53.354,84.169) {\color[HTML]{B25813}\footnotesize $F$};
\node at (69.025,39.443) {\color[HTML]{B25813}\footnotesize $G$};
\node at (54.058,14.791) {\color[HTML]{B25813}\footnotesize $K$};}
\DefFig{MB3_574.1}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (55.789,23.781)--(8.675,24.380);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (8.675,24.380)--(27.520,51.750);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (55.789,23.781)--(74.634,51.152);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (74.634,51.152)--(27.520,51.750);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (8.675,24.380)--(74.634,51.152);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (8.675,24.380)--(72.922,2.864);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (55.789,23.781)--(51.218,10.133);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (27.520,51.750)--(17.378,21.465);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (74.634,51.152)--(59.921,7.218);\endgroup
\node at (5.684,24.230) {\footnotesize $D$};
\node at (75.532,2.842) {\footnotesize $x$};
\node at (52.797,26.773) {\color[HTML]{00586F}\footnotesize $A$};
\node at (27.820,54.742) {\color[HTML]{00586F}\footnotesize $B$};
\node at (49.357,6.880) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (16.452,17.649) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (77.476,54.293) {\color[HTML]{B25813}\footnotesize $C$};
\node at (58.930,3.590) {\color[HTML]{B25813}\footnotesize $C'$};}
\DefFig{MB3_578.2}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (6.657,6.790)--(38.209,6.617);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (38.209,6.617)--(48.208,40.778);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (48.208,40.778)--(16.655,40.951);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (16.655,40.951)--(6.657,6.790);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (6.657,6.790)--(48.208,40.778);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (48.208,40.778)--(78.029,40.614);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (38.209,6.617)--(45.710,6.576);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (45.710,6.576)--(55.708,40.737);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (55.708,40.737)--(6.657,6.790);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (6.657,6.790)--(61.654,40.704);\endgroup
\node at (37.677,3.728) {\color[HTML]{00586F}\footnotesize $A$};
\node at (14.645,43.402) {\color[HTML]{00586F}\footnotesize $B$};
\node at (48.860,43.402) {\color[HTML]{00586F}\footnotesize $C$};
\node at (4.260,4.393) {\color[HTML]{00586F}\footnotesize $D$};
\node at (62.307,43.535) {\footnotesize $E$};
\node at (55.384,43.402) {\color[HTML]{B25813}\footnotesize $F$};
\node at (44.467,3.861) {\color[HTML]{B25813}\footnotesize $G$};}
\DefFig{MB3_579.3}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (5.318,6.060)--(15.088,38.833);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (15.088,38.833)--(44.401,38.833);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (44.401,38.833)--(34.631,6.060);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (5.318,6.060)--(34.631,6.060);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (5.318,6.060)--(24.318,34.495);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (24.318,34.495)--(53.630,34.495);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (53.630,34.495)--(34.631,6.060);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (5.318,6.060)--(53.630,34.495);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (44.401,38.833) .. controls (47.677,37.856) and (50.788,36.394) .. (53.630,34.495) .. controls (56.004,32.909) and (58.169,31.032) .. (60.076,28.908);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (5.318,6.060)--(77.053,35.991);\endgroup
\node at (4.205,3.463) {\footnotesize $D$};
\node at (34.260,3.463) {\footnotesize $A$};
\node at (79.156,36.857) {\footnotesize $E$};
\node at (15.089,41.186) {\color[HTML]{00586F}\footnotesize $B$};
\node at (45.267,41.186) {\color[HTML]{00586F}\footnotesize $C$};
\node at (25.849,31.415) {\color[HTML]{B25813}\footnotesize $F$};
\node at (55.162,37.352) {\color[HTML]{B25813}\footnotesize $G$};}
\DefFig{MB3_579.4}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.309,9.309)--(24.307,54.302);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (24.307,54.302)--(74.499,53.653);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (74.499,53.653)--(59.502,8.660);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (49.303,8.792)--(64.301,53.785);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (9.309,9.309)--(64.301,53.785);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (9.309,9.309)--(74.499,53.653);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (19.507,9.177)--(49.303,8.792);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (9.309,9.309)--(19.507,9.177);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (49.303,8.792)--(59.502,8.660);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (19.507,9.177)--(74.499,53.653);\endgroup
\node at (49.131,4.999) {\footnotesize $A$};
\node at (22.238,57.578) {\footnotesize $B$};
\node at (5.861,5.861) {\footnotesize $D$};
\node at (64.990,57.233) {\color[HTML]{00586F}\footnotesize $C$};
\node at (76.540,56.888) {\color[HTML]{B25813}\footnotesize $H$};
\node at (61.543,4.827) {\color[HTML]{B25813}\footnotesize $J$};
\node at (19.307,5.516) {\color[HTML]{B25813}\footnotesize $K$};}

\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}\BookStart{Volume III\\ The Textbook of Statics and Papers}{III. The Textbook of Statics and Papers (1886)}
\UnitStart{P}{FRONT MATTER}{Title page, preface and contents}
\Source{\emph{Gesammelte Werke}~III (1886), pp.~V--IX}
\PaperTitle{\NFolio{MB3}{V}August Ferdinand Möbius, Collected Works.}
\Center{Published at the Initiative of the Royal Saxon Society of Sciences.}
\Center{Third Volume}
\Center{Edited}
\Center{by}
\Center{F. Klein.}
\Center{Leipzig}
\Center{Published by S. Hirzel}
\Center{1886.}
\NFolio{MB3}{VII}\Head{\HeadMark{P-h2604}{Preface}Preface.}
Completing volume III of Möbius's collected works, in which Dr. \Sp{Staude} again gave me considerable help, proved comparatively simple, since it was chiefly a reprint of Möbius's \emph{Textbook of Statics}. We have also appended in chronological order six papers on related subjects, to which one could reasonably add the following two, already included for their geometrical significance in volume I (p. 489--515 and p. 515--570 there, respectively), \emph{Ueber eine besondere Art dualer Verhältnisse zwischen Figuren im Raume} (1833) and \emph{Ueber die Zusammensetzung unendlich kleiner Drehungen}\Qm{8}\Qt{8}{``On the Composition of Infinitesimal Rotations''} (1838). The principles we followed in arranging the reprint are throughout the same as for volume II. In particular, we have again placed the figures in the running text, so readers will look in vain for the copperplates mentioned on the title pages of the two parts of the Textbook of Statics reprinted here. Let me expressly point out here that the years we have added to the individual papers refer to the journal volumes in which they appeared and do not give the dates of the papers themselves. We have kept Möbius's wording wherever possible, even where it differs from current usage. For example, as Mr. Baltzer already emphasizes in the remarks on volume I, \NFolio{MB3}{VIII}Möbius always uses the \Sp{direction} of a force to mean the precisely determined straight line along which the force acts. We have drawn no further special attention to such differences, since they are always quite simple matters that any reader should be able to make sense of easily once they have been expressly pointed out.

\Sp{Leipzig}, February 1886.

\Right{\textbf{Felix Klein.}}
\NFolio{MB3}{IX}\Head{\HeadMark{P-h2608}{Contents of Volume III. Textbook of Statics 1837}Contents of Volume III.\NL Textbook of Statics 1837.}
Part I, 1--270

Part II, 271--497

Proof of a New Theorem in Statics Discovered by Mr. Chasles, with Some Additions 1829. [Crelle's Journal vol. 4], 499--506

Derivation of the Conditions of Equilibrium among Forces Acting on a Free Rigid Body 1831. [Crelle's Journal vol. 7], 507--522

On the Center of Nonparallel Forces 1837. [Crelle's Journal vol. 16], 523--534

Applications of Statics to the Theory of Geometrical Relationships 1840. [Crelle's Journal vol. 21], 535--566

Simple Proof of the Theorem in Statics Communicated by Mr. Schweins, Privy Court Councilor, in Vol. 32, No. 25 of This Journal 1848. [Crelle's Journal vol. 36], 567--570

On a Proof of the Theorem of the Parallelogram of Forces 1850. [Leipziger Sitzungsberichte math.-phys. Classe vol. 2], 571--580

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{1.1}{Textbook of Statics, 1837}
\UnitStart{1.1}{No. 1.1}{1.1. Textbook of Statics, part one}
\Source{Leipzig: Göschen, 1837. \emph{Gesammelte Werke}~III (1886), pp.~1--270}
\PaperTitle{\NFolio{MB3}{1}Textbook of Statics}
\Center{by}
\Center{August Ferdinand Möbius,}
\Center{Professor of Astronomy in Leipzig, Corresponding Member of the Royal Academy of Sciences in Berlin, and Member of the Society of Naturalists in Leipzig.}
\Center{Part One.}
\Center{With Two Copperplates.}
\Center{Leipzig}
\Center{Published by Georg Joachim Göschen}
\Center{1837.}
\NFolio{MB3}{3}\Head{\HeadMark{1.1-h8}{Preface}Preface.}
What first led me to study statics more closely, and so to write this book, was reading \Sp{Poinsot}'s short but substantial and elegantly written work on statics\Fn{Élémens de Statique \(\ldots\) by L. Poinsot, 4th ed., Paris 1824.}. I learned from it how the equations of condition for equilibrium between forces acting on a freely movable rigid body can be derived more simply than by any other method known so far, using the theory of what he calls \emph{couples} (pairs of equal forces acting in parallel but opposite directions). What held my whole attention was the paper appended to the book (\emph{Mémoire sur la composition des momens et des aires}\Qm{1}\Qt{1}{``Memoir on the Composition of Moments and Areas''}), which develops the theory of couples further and uses it to give very simple proofs of several propositions, some of them new, about the properties of the moments of forces.

As I went on working on these subjects, I carried out several investigations of my own and formed views that seemed to me to offer a way both to fill out some of the doctrines of statics and to arrange them somewhat more systematically than in existing textbooks. I therefore felt prompted to publish my investigations together, some of which had already appeared in \Sp{Crelle's} mathematical journal, and so to write a self-contained textbook of pure statics setting out the doctrines of the science as fully and systematically as possible.

The method I have used in this textbook is neither exclusively synthetic nor exclusively analytic. I have generally given the preference to the former, however, when a simple geometric construction was enough to prove a proposition or solve a problem. Quite often I have also tried to use geometric considerations to clarify propositions I had already found by analysis. In both cases the reason is \NFolio{MB3}{4}that in investigations of objects in space, the geometric view is a view of the thing itself and is therefore the most natural one. In an analytic treatment, however elegant it may be, the object hides behind signs that are foreign to it and is more or less lost to our eyes.

There is, in general, a very close connection between statics and geometry. Statics cannot do without the help of geometry, and in return, as if to repay that help, statics furnishes geometry with new propositions that can often be turned to the advantage of statics in their turn. The reader will find plenty of instances of this in the book. Sometimes statics and geometry even have a common aim and differ only in the means of reaching it. One example is the question of how many points two or more bodies must touch one another at if their relative positions are to remain fixed. For this investigation and others like it can be carried out just as well by statical principles as by geometry alone. I hope the reader will therefore not be unpleasantly surprised to be led here from statics into pure geometry in cases where a series of geometric propositions seemed to me either remarkable in themselves or worth attention for their bearing on other investigations.

The work falls into two parts. The first deals with equilibrium in a single body and the second with equilibrium in several bodies connected to one another. Each part opens with a table of contents that should make the order of the topics clear enough. Still, it may be worth saying something here about how they fit together, which will also give me an occasion to make a few remarks for which there was no suitable place in the book itself.

Like \Sp{Poinsot}, I have tried to simplify the first elements by means of the theory of couples just mentioned. But I have gone a step further here. \Sp{Poinsot}, that is, presents this theory only after showing how to compose parallel forces and forces acting at a point. Here the theory of couples follows immediately after the most general propositions on equilibrium, and only then comes the theory of the composition of forces that do not form couples. For once the former theory is in place, the latter can be developed \NFolio{MB3}{5}far more simply than it could otherwise, and, as the reader will see, the former can be presented quite independently of the latter.

I showed in an earlier paper in \Sp{Crelle's} mathematical journal\Fn{Entwickelung der Bedingungen des Gleichgewichtes zwischen Kräften, die auf einen freien festen Körper wirken, \Sp{Crelle's} Journal, vol. 7, pp. 205--216. (Reprinted below in this volume.)} how to develop the theory of couples independently and derive from it at once the six equations of condition for equilibrium between forces acting in arbitrary directions in space on a freely movable body, which give, finally, the three equations of condition for equilibrium between coplanar forces as a special case. Much as the brevity of this approach may recommend it, the immediate passage to the most general case might seem too abrupt to some readers on a first study. So here I have preferred to begin with the theory of equilibrium in a plane, treated in the same way, and thus prepare the reader to understand the theory of equilibrium in space.

The further development of the theory of moments in Chapter 6 of the first part takes up two questions. First, by what laws does the moment of a system of forces in space that are out of equilibrium vary as we pass from one axis to another about which the moment is taken? Second, under what conditions and in what way can we find the moments about other axes from the moments of the system about a number of axes? The investigations prompted by the first of these questions were already carried out by \Sp{Poinsot} and others, with the exception of the representation of moments by chords of spheres, the proof of the parallelogram of forces based on it, and the theory of null planes and null points. I have tried to answer the second question as generally as possible and have found results of which only a few special cases were known before.

In the remaining chapters of the first part, we suppose that a freely movable body acted on by forces is displaced from its position in some way. The forces continue to act at their points of application with the same strength and parallel to their original directions, and we ask how this change of position of the body alters their effect. The simplest possible \NFolio{MB3}{6}case is when the forces have parallel directions and can be reduced to a single force. For then they can still be reduced to a single force after any displacement of the body, and this force always passes through a point whose position relative to the points of application of the original forces remains unchanged, and which is known as the center of parallel forces. I have carried out similar investigations here for systems of nonparallel forces. I believe the results are not unworthy of attention, both for their novelty\Fn{New apart from the investigations made only recently by \Sp{Minding} on the same subject, although in a way quite different from mine, and yielding some remarkable results: Untersuchung betreffend die Frage nach einem Mittelpuncte nicht paralleler Kräfte, \Sp{Crelle's} Journal, vol. 14, p. 289; Ueber den Ort sämmtlicher Resultanten eines der Drehung unterworfenen Systems von Kräften, vol. 15, p. 27; Einige Sätze über die Veränderungen, welche ein System von Kräften durch Drehung derselben erleidet, vol. 15, p. 313. For an overview of the results I found and set out in this work, see the paper Ueber den Mittelpunct nicht paralleler Kräfte, \Sp{Crelle's} Journal, vol. 16, p. 1. (The last paper is reprinted below in this volume.)} and for their relative simplicity, as well as because they may lead to still more fruitful investigations on the subject.

The theory of the stability of equilibrium is closely connected with these investigations. For if the forces balance at first, a change in the position of the body, no matter how slight, generally destroys that equilibrium. The equilibrium is called stable or unstable according as the forces tend to bring the body back to its original position or to move it still farther away. I have therefore not hesitated to present the theory of stability here as far as I could without bringing in dynamics. Drawing on the preceding results, I have derived the function whose sign tells us whether a given equilibrium is stable or unstable. The length at which I have treated this subject is, I think, sufficiently justified by the fact that, although it admits of an elementary treatment, little or nothing about it is to be found in existing textbooks of statics.

There is a great likeness between the state of equilibrium as regards stability and the properties of the greatest or least value of a variable quantity. This suggests that there may be a function of the quantities determining the forces and their points of application that has a maximum or a minimum \NFolio{MB3}{7}at equilibrium. The last chapter of the first part derives this function, whose second differential gives the criteria for stability or instability. The first differential of the same function must be zero by the nature of maxima and minima. This leads to the principle of virtual velocities, which is also treated in that chapter. The first part ends by deriving yet another function that also has a maximum or a minimum at equilibrium, and that \Sp{Gauss} had already established for the case in which the forces are expressed by infinitely small lines\Fn{Cf. the citation at \Go{en-1.1-s185}{§ 185} below.}.

The second part considers equilibrium in several bodies connected to one another. My first aim here was to derive the conditions of such an equilibrium as precisely and generally as possible. I thought I should go into some detail here, since the textbooks of statics I have come across, at any rate, give only particular examples of equilibrium in connected bodies, or at most state its general conditions without a rigorous proof. Without going further into the approach I took, I will say only that I included equilibrium in a single body whose motion is partly constrained, since such a body can be considered as connected to a second, completely immovable one. The principle of virtual velocities now had to be extended to equilibrium in several connected bodies, since earlier it had been proved only for a single freely movable body. I hope the general proof of the principle given here will satisfy on grounds of simplicity as well as rigor.

Of the various ways of connecting two or more bodies, those deserve special attention in which the bodies are connected at so many points that, even though each body is freely movable on its own, there is no relative mobility, and so making one of them immovable makes the whole system immovable. Chapter 4 determines the conditions of this immobility statically by looking for the cases in which, whatever forces are applied to the bodies, no conditions of equilibrium arise.

Yet even when the relative positions of bodies or of the parts of a \NFolio{MB3}{8}figure cannot change, we can always find particular conditions on the relations between the parts under which immobility gives way to infinitesimal mobility. In Chapter 5 I have shown how to find these conditions statically and at the same time determine maxima and minima of the figure, and I have illustrated the method with several examples. If I am not mistaken, this method can be developed further, and its usefulness for geometry makes it worthy of such development.

The simplest way several bodies can be connected is for none to be connected to more than two of the others. Such a system is generally called a chain, and when the bodies are infinitely small, a string. Equilibrium in strings is treated in Chapters 6, 7, and 8. Chapter 6 sets out the theory of equilibrium in a perfectly flexible string; Chapter 7 then draws attention to what seems to be a previously unnoticed perfect analogy between equilibrium in such a string and the motion of a material point. By this analogy every equilibrium of a string can be viewed as an image of the motion of a point, and conversely, and every proposition in the theory of one has a corresponding proposition in the theory of the other. In particular, insofar as the principle of areas, the principle of vis viva, and the principle of least action concern the motion of only one point, I have transferred them from dynamics to string equilibrium and thus found three corresponding propositions, the third of which may be both new and remarkable.

As for Chapter 8, the last, which investigates equilibrium in elastic strings, I should add that the division of elastic strings into elastically extensible, elastically bendable, and torsionally elastic strings, a division well suited to the nature of the subject, comes from a paper by \Sp{Binet} on this topic\Fn{\Sp{Binet}, Mémoire sur l'expression analytique de l'élasticité et de la raideur des courbes à double courbure, Journal de l'école polytechnique, tome X, p. 418.}. And although there is no analogy between equilibrium in an elastic string and the motion of a point, I have succeeded in finding propositions about equilibrium in an elastically bendable string that correspond to the second and third of the three propositions just mentioned about equilibrium in a perfectly flexible string, and hence to the principle of vis viva and the principle of least action.

\ShortRule
\Needspace{13\baselineskip}
\NFolio{MB3}{9}\Head{\HeadMark{1.1-h26}{Contents of Part One. Laws of Equilibrium Between Forces Acting on a Single Rigid Body}Contents of Part One.\NL Laws of Equilibrium Between Forces Acting on a Single Rigid Body.}
\ShortRule
\Head{\HeadMark{1.1-h28}{Chapter One. General Propositions on Equilibrium}Chapter One.\NL General Propositions on Equilibrium.}
\Go{en-1.1-s1}{§ 1}. Definitions of force, equilibrium, and statics. --- \Go{en-1.1-s2}{§ 2}. Here we will investigate the conditions of equilibrium only for \Sp{rigid} bodies. --- \Go{en-1.1-s3}{§ 3}. For each force we consider its point of application, its direction, and its intensity or strength. --- \Go{en-1.1-s4}{§ 4}. Axioms. --- \Go{en-1.1-s5}{§ 5}. Immediate consequences of the axioms. --- \Go{en-1.1-s6}{§ 6}. The concept of equivalent systems of forces and their properties. --- \Go{en-1.1-s7}{§ 7}. The concept of the resultant of a system of forces and the properties of the resultant. --- \Go{en-1.1-s8}{§ 8}. Statics can be considered the science of the conditions under which two systems of forces are equivalent. The relation between statics and dynamics that follows from this. --- \Go{en-1.1-s9}{§§ 9}, \Go{en-1.1-s10}{10}. On the resultant of forces acting at one and the same point. --- \Go{en-1.1-s11}{§ 11}. Finding the ratio of the intensities of two forces. --- \Go{en-1.1-s12}{§ 12}. How forces can be expressed by numbers and lines. --- \Go{en-1.1-s13}{§ 13}. Finding the resultant of forces acting at one and the same point in directions that lie along one and the same straight line. --- \Go{en-1.1-s14}{§ 14}. A force can be transferred to any point on its line of action without changing its effect. Condition for equilibrium between forces acting along one and the same straight line.

\Head{\HeadMark{1.1-h30}{Chapter Two. On Equilibrium Between Couples in a Plane}Chapter Two.\NL On Equilibrium Between Couples in a Plane.}
\Go{en-1.1-s15}{§ 15}. Equilibrium between four equal forces whose lines of action form a rhombus. --- \Go{en-1.1-s16}{§ 16}. Definition of a couple, its arm, and its sense. --- \Go{en-1.1-s17}{§ 17}. A couple can be transferred anywhere in its plane without changing its effect. --- \Go{en-1.1-s18}{§ 18}. A single force cannot balance a couple. --- \Go{en-1.1-s19}{§ 19}. Composition of several couples in a plane with equal forces or equal arms into a single couple. --- \Go{en-1.1-s20}{§§ 20}, \Go{en-1.1-s21}{21}. Two couples in a plane with the same sense and with forces inversely proportional to their arms are equivalent. \NFolio{MB3}{10}--- \Go{en-1.1-s22}{§ 22}. Composition of several arbitrary couples in a plane into a couple equivalent to them. --- \Go{en-1.1-s23}{§ 23}. Definition of the moment of a couple. Two couples in a plane with equal moments are equivalent, and conversely. The condition for equilibrium between two or more couples in a plane.

\Sp{Application of the Theory of Couples to Equilibrium Between Three Forces in a Plane.} \Go{en-1.1-s24}{§§ 24}, \Go{en-1.1-s25}{25}. Conditions for equilibrium between three parallel forces in a plane. --- \Go{en-1.1-s26}{§ 26}. Composition of two parallel forces. Resolution of a force into two forces parallel to it. --- \Go{en-1.1-s27}{§ 27}. Composition of two nonparallel forces in a plane. The parallelogram of forces. --- \Go{en-1.1-s28}{§ 28}. The triangle of forces.

\Sp{Equilibrium Between Four Forces in a Plane.} \Go{en-1.1-s29}{§ 29}. Representation of the conditions of this equilibrium by two quadrilaterals, one determining the lines of action of the forces and the other their intensities.

\Head{\HeadMark{1.1-h34}{Chapter Three. On Equilibrium Between Forces in a Plane in General}Chapter Three.\NL On Equilibrium Between Forces in a Plane in General.}
\Go{en-1.1-s30}{§ 30}. Definition of the moment of a force about a point. --- \Go{en-1.1-s31}{§ 31}. Definition of the moment of a system of forces about a point. The moment of two forces forming a couple has the same value about all points in the plane of the couple. --- \Go{en-1.1-s32}{§ 32}. A system of forces in a plane is either in equilibrium or can be reduced to a couple or a single force. --- \Go{en-1.1-s33}{§ 33}. The conditions for each of these three cases, expressed by relations between moments of the system. --- \Go{en-1.1-s34}{§ 34}. Application to the parallelogram of forces. How three letters at the vertices of a triangle can be used to designate it and at the same time express its positive or negative value. --- \Go{en-1.1-s35}{§ 35}. Expressing the area of a triangle by the coordinates of its vertices. --- \Go{en-1.1-s36}{§ 36}. Determining a force acting in a plane by the coordinates of any point on its line of action and by its projections onto the two coordinate axes. --- \Go{en-1.1-s37}{§ 37}. Analytic expression for the moment of a system of forces in a plane about an arbitrary point in the plane. --- \Go{en-1.1-s38}{§ 38}. The equations of condition for equilibrium of the system. --- \Go{en-1.1-s39}{§ 39}. The equations of condition when the system reduces to a couple. Value of the moment of the resultant couple. --- \Go{en-1.1-s40}{§ 40}. In general the system reduces to a single force. Finding the magnitude and line of action of this force. --- \Go{en-1.1-s41}{§§ 41}, \Go{en-1.1-s42}{42}. Investigation of the special cases in which the lines of action of the forces of the system meet at a point, and --- \Go{en-1.1-s43}{§ 43}. in which they are parallel.

\Sp{Geometric Consequences.} \Go{en-1.1-s44}{§ 44}. Properties of the sum of triangles in a plane with fixed bases and a common but variable apex. --- \Go{en-1.1-s45}{§ 45}. Lemmas on the areas of plane polygons. --- \Go{en-1.1-s46}{§ 46}. Geometric proof of the proposition in \Go{en-1.1-s44}{§ 44}. --- \Go{en-1.1-s47}{§ 47}. Consequences of this proof for statics. Clarifying statical propositions by geometry. --- \Go{en-1.1-s48}{§ 48}. Given the moments of a system of forces about three points in the plane, to find the moment about any fourth point of the plane and the \NFolio{MB3}{11}resultant of the system. --- \Go{en-1.1-s49}{§ 49}. Geometric relations that follow.

\Head{\HeadMark{1.1-h37}{Chapter Four. On Equilibrium Between Couples in Space}Chapter Four.\NL On Equilibrium Between Couples in Space.}
\Go{en-1.1-s50}{§ 50}. A couple can be transferred anywhere in its plane or in any plane parallel to it. --- \Go{en-1.1-s51}{§ 51}. Composition into a third couple of two couples that lie neither in one plane nor in parallel planes. --- \Go{en-1.1-s52}{§ 52}. If three or more couples in space balance one another and their planes meet at a point, then the algebraic sum of the pyramids whose bases are the parallelograms determined by the couples and whose common apex is any point in space is zero. --- \Go{en-1.1-s53}{§ 53}. The composition of couples in space can be reduced to the composition of single forces that meet at a point, are normal to the planes of the couples, and are proportional to the moments of the couples. --- \Go{en-1.1-s54}{§ 54}. Composition of couples in space by projecting them onto three planes that meet at a point. --- \Go{en-1.1-s55}{§ 55}. A system of forces represented by the sides of a polygon is equivalent to a couple. A system of couples represented by the faces of a polyhedron is in equilibrium. Principal plane of a system of couples. Properties of this plane. --- \Go{en-1.1-s56}{§ 56}. The properties of the principal plane stated in purely geometric terms.

\Head{\HeadMark{1.1-h39}{Chapter Five. On Equilibrium Among Forces in Space in General}Chapter Five.\NL On Equilibrium Among Forces in Space in General.}
\Go{en-1.1-s57}{§ 57}. Two forces whose lines of action do not lie in a plane cannot be reduced to a single force. A system of forces in space is either in equilibrium or can be reduced to a couple, to a single force, or to two noncoplanar forces. --- \Go{en-1.1-s58}{§ 58}. When forces in space are in equilibrium, the algebraic sum of the pyramids that have any one straight line as a common edge and the forces as opposite edges is zero. --- \Go{en-1.1-s59}{§ 59}. Definition of the moment of a force and the moment of a system of forces about an axis. If the system is in equilibrium, its moment about every axis is zero. --- \Go{en-1.1-s60}{§ 60}. Proof of the converse. --- \Go{en-1.1-s61}{§ 61}. The corresponding propositions for systems of forces in a plane and along a straight line can be derived in reverse from the propositions of \Go{en-1.1-s59}{§§ 59}, \Go{en-1.1-s60}{60}. --- \Go{en-1.1-s62}{§ 62}. Analytic determination of a force in space by its projections onto three coordinate axes and by the coordinates of a point on its line of action. --- \Go{en-1.1-s63}{§ 63}. Lemmas on the volume of a pyramid and its sign. --- \Go{en-1.1-s64}{§ 64}. To express the volume of a pyramid by the coordinates of its vertices. --- \Go{en-1.1-s65}{§ 65}. Analytic expression for the moment of a system of forces in space. --- \Go{en-1.1-s66}{§ 66}. Setting this expression to zero immediately gives the equations of condition for equilibrium of the system. --- \Go{en-1.1-s67}{§ 67}. Another derivation of these equations. Equations of condition for equilibrium when the lines of action of the forces meet at a point. --- \Go{en-1.1-s68}{§ 68}. If a system of forces in space is in equilibrium, so is the \NFolio{MB3}{12}projection of the system onto an arbitrarily positioned plane or straight line. --- \Go{en-1.1-s69}{§ 69}. Analytic determination of the two forces to which a system of forces in space can in general be reduced. Remarkable relations between the lines of action of the two forces. --- \Go{en-1.1-s70}{§ 70}. Investigation of the case in which the two forces form a couple. --- \Go{en-1.1-s71}{§§ 71}, \Go{en-1.1-s72}{72}. Derivation of the equation of condition under which the system can be reduced to a single force. A remarkable proposition discovered by \Sp{Chasles}.

\Sp{On Equilibrium Between Parallel Forces in Space.} \Go{en-1.1-s73}{§ 73}. A system of parallel forces either reduces to a single force or a couple, or is in equilibrium. Analytic treatment of these cases.

\Head{\HeadMark{1.1-h42}{Chapter Six. Further Development of the Theory of Moments}Chapter Six.\NL Further Development of the Theory of Moments.}
\Go{en-1.1-s74}{§ 74}. Subject of the following investigations.

\Sp{Relations Between Moments About Axes That Meet at a Point.} \Go{en-1.1-s75}{§ 75}. Each of these moments is proportional to the sine of the angle the axis makes with a plane associated with the point. Or, what amounts to the same thing: --- \Go{en-1.1-s76}{§ 76}. Through any point a sphere can be drawn so that the moment about every axis passing through the point is proportional to the part of the axis cut off by the sphere. --- \Go{en-1.1-s77}{§ 77}. The concept of the line of greatest moment. --- \Go{en-1.1-s78}{§ 78}. A property of this line. --- \Go{en-1.1-s79}{§ 79}. The composition of spheres and circles that follows, analogous to the composition of forces. --- \Go{en-1.1-s80}{§ 80}. A new proof of the parallelogram of forces based on this.

\Sp{On the Axes of Greatest Moments.} \Go{en-1.1-s81}{§ 81}. Preliminary considerations. --- \Go{en-1.1-s82}{§ 82}. Derivation of the laws by which the line of greatest moment varies from one point in space to another. Principal line of a system. --- \Go{en-1.1-s83}{§ 83}. To find the equations for the principal line and the value of the least of the greatest moments.

\Sp{On the Axes About Which the Moments Are Zero.} \Go{en-1.1-s84}{§ 84}. All axes through a point about which the moment of the system is zero lie in one plane, the null plane of the point. And all axes in a plane about which the moment is zero meet at one point, the null point of the plane. Deduction of this proposition from \Go{en-1.1-s82}{§ 82}. --- \Go{en-1.1-s85}{§ 85}. A simpler proof of this proposition, after showing first by elementary considerations that for a given system of forces every point has a corresponding plane through it and every plane a corresponding point in it, etc. --- \Go{en-1.1-s86}{§§ 86}, \Go{en-1.1-s87}{87}. Further development of the laws of this reciprocity between points and planes. --- \Go{en-1.1-s88}{§ 88}. Application of the preceding theory to polyhedra circumscribed about and inscribed in one another. One and the same polyhedron can be both circumscribed about and inscribed in another.

\Sp{Relations Between Moments About Axes with Arbitrary Directions.} \Go{en-1.1-s89}{§ 89}. Given the moments about three axes that meet at a point, to find the moment about any fourth axis through the same point. Solution by construction. --- \Go{en-1.1-s90}{§ 90}. Solution by calculation when the three axes about which the moments are given make right angles with one another. --- \Go{en-1.1-s91}{§§ 91}, \Go{en-1.1-s92}{92}. Equation between the four moments for arbitrary angles \NFolio{MB3}{13}between their axes. --- \Go{en-1.1-s93}{§ 93}. Equation between the moments of a system about arbitrary axes, provided only that the axes are positioned relative to one another so that forces can be specified that balance when they act along the axes. --- \Go{en-1.1-s94}{§ 94}. Examples. --- \Go{en-1.1-s95}{§ 95}. Relations between moments about axes that lie in a plane and about axes parallel to one another. --- \Go{en-1.1-s96}{§ 96}. Various methods of finding the moment about any fourth axis in a plane from the moments about three axes in that plane. --- \Go{en-1.1-s97}{§ 97}. The moments of a system about given axes are dependent or independent according as forces that balance one another can or cannot be specified along those axes. Law of this dependence. --- \Go{en-1.1-s98}{§ 98}. Development of the following problems. Given 3, 4, or 5 lines of action, to find a 4th, 5th, or 6th, respectively, that meets 1, 2, or 3 other given straight lines, respectively, in such a way that forces acting along these 4, 5, or 6 lines can be specified that balance one another. For 7 given lines of action, forces that balance one another can in general always be found. --- \Go{en-1.1-s99}{§ 99}. Remarks on these problems. If the lines of action of four forces that balance one another are not contained in a plane, they must have the relative position of lines on a hyperboloid. --- \Go{en-1.1-s100}{§ 100}. Conditions that follow for the relative positions of 2, 3, 4, 5, or 6 axes if there is to be a relation between the moments of a system about them. --- \Go{en-1.1-s101}{§ 101}. Additions. A system is in equilibrium if its moments about six independent axes are all individually zero. --- \Go{en-1.1-s102}{§§ 102}, \Go{en-1.1-s103}{103}. Yet another procedure for finding the conditions on the relative positions of the lines of action of 4, 5, or 6 forces that are to balance one another, and for finding the ratios between the forces. Illustration of this procedure with a system of 4 forces.

\Head{\HeadMark{1.1-h48}{Chapter Seven. On Centers of Forces}Chapter Seven.\NL On Centers of Forces.}
\Go{en-1.1-s104}{§ 104}. General concept of the center of forces.

I. \Sp{On the Center of Parallel Forces.} \Go{en-1.1-s105}{§ 105}. Every system of parallel forces with a single force as resultant has a center. Finding it by construction. --- \Go{en-1.1-s106}{§ 106}. Position of the center of 2, 3, or 4 parallel forces relative to their points of application. --- \Go{en-1.1-s107}{§ 107}. Consideration of the cases in which the system has a couple as its resultant or is in equilibrium. --- \Go{en-1.1-s108}{§ 108}. Analytic determination of the center. --- \Go{en-1.1-s109}{§ 109}. Consequences.

\Sp{On the Center of Gravity.} \Go{en-1.1-s110}{§ 110}. Definitions of center of gravity, gravity, weight, mass, and density. --- \Go{en-1.1-s111}{§ 111}. General expressions for the coordinates of the center of gravity of a body, a surface, and a line. --- \Go{en-1.1-s112}{§ 112}. Elementary determination of the center of gravity of a straight line, a parallelogram, a parallelepiped, a triangle, a triangular prism, and a triangular pyramid by means of Archimedes' axiom that similar figures have similarly situated centers of gravity. --- \Go{en-1.1-s113}{§ 113}. Finding the center of gravity of a plane quadrilateral. Remarkable properties of this center.

II. \Sp{On the Center of Nonparallel Forces} \NFolio{MB3}{14}\Sp{Acting in a Plane.} \Go{en-1.1-s114}{§ 114}. It is assumed here that the displacement of the body only rotates or translates the plane of the forces within itself. --- \Go{en-1.1-s115}{§ 115}. Every system of forces in a plane that can be reduced to a single force has a center. Finding it by construction. --- \Go{en-1.1-s116}{§§ 116}, \Go{en-1.1-s117}{117}. The order in which the forces are taken up in this construction is arbitrary. Geometric propositions that follow from this about circles drawn on a quadrilateral. --- \Go{en-1.1-s118}{§§ 118}, \Go{en-1.1-s119}{119}. Generalization of these propositions by considering a system of points and a system of corresponding circles. --- \Go{en-1.1-s120}{§§ 120}, \Go{en-1.1-s121}{121}. Another method of finding the center by construction. New geometric propositions derived from it. --- \Go{en-1.1-s122}{§§ 122}--\Go{en-1.1-s125}{125}. Analytic determination of how the effect of a system of forces contained in a plane changes when the plane is rotated in itself. Values of the coordinates of the center.

\Head{\HeadMark{1.1-h53}{Chapter Eight. On Axes of Equilibrium}Chapter Eight.\NL On Axes of Equilibrium.}
\Go{en-1.1-s126}{§ 126}. Aim of the investigations that follow. --- \Go{en-1.1-s127}{§ 127}. The equations of condition under which forces acting on a body in arbitrary directions and balancing one another remain in equilibrium even when the position of the body changes and the forces continue to act at their original points of application parallel to their original directions. --- \Go{en-1.1-s128}{§§ 128}, \Go{en-1.1-s129}{129}. Geometric meaning of the auxiliary quantities introduced. --- \Go{en-1.1-s130}{§§ 130}, \Go{en-1.1-s131}{131}. Development of the concept of an axis of equilibrium, an axis with the property that when the body is rotated about it, the original equilibrium persists. Equation of condition for a system of forces to have an axis of equilibrium. --- \Go{en-1.1-s132}{§ 132}. A simple expression for the conditions under which a system has an axis of equilibrium of a given direction. --- \Go{en-1.1-s133}{§ 133}. Geometric proof of these conditions. --- \Go{en-1.1-s134}{§ 134}. If a system has two axes of equilibrium, then all axes parallel to one and the same plane as the first two are axes of equilibrium as well. If a body is in equilibrium in four different positions, in general it is also in equilibrium in any fifth position.

\Go{en-1.1-s135}{§ 135}. How two new forces that do not disturb equilibrium can always be added to a system of forces that is in equilibrium but has no axis of equilibrium, so that the system acquires an axis of equilibrium of a given direction. --- \Go{en-1.1-s136}{§ 136}. Additions and geometric illustrations.

\Go{en-1.1-s137}{§ 137}. How two forces can be added to a system of forces that are not in equilibrium, so as to establish an equilibrium that persists even during rotation about a given axis. --- \Go{en-1.1-s138}{§ 138}. Instead of assuming that the axis is given, we can stipulate that the points of application of the two forces added lie on the axis. Call an axis so determined a principal axis of rotation. A property of this axis. --- \Go{en-1.1-s139}{§ 139}. Every system of forces that is neither in equilibrium nor reducible to a couple has in general either two principal axes of rotation or none. --- \Go{en-1.1-s140}{§§ 140}, \Go{en-1.1-s141}{141}. Finding the two principal axes for a \NFolio{MB3}{15}system consisting of just two forces. --- \Go{en-1.1-s142}{§ 142}. In this way the two principal axes can also be found for three or more forces parallel to a plane. It follows that if forces parallel to the same plane are each resolved along the same two directions parallel to the plane, the center of the forces parallel to one direction and the center of those parallel to the other always lie on the same straight line, however the two directions are chosen. --- \Go{en-1.1-s143}{§ 143}. Proof of this proposition for forces contained in a plane, without using the theory of principal axes. --- \Go{en-1.1-s144}{§ 144}. Extension of the proposition to forces acting in arbitrary directions in space. --- \Go{en-1.1-s145}{§ 145}. This gives rise to the concepts of the central line and central plane of a system. --- \Go{en-1.1-s146}{§ 146}. Central line of the central plane and central point of the central line. --- \Go{en-1.1-s147}{§ 147}. Relations that hold between the central line, the central point, and the two principal axes for a system of forces in a plane. --- \Go{en-1.1-s148}{§ 148}. Analogous relations for a system of forces in space. --- \Go{en-1.1-s149}{§§ 149}, \Go{en-1.1-s150}{150}. Remarkable relations in the special case in which the system in space can be reduced to a single force. Such a system always has two principal axes. For there are two points on the line of action of its resultant and two axes through them with the property that the equilibrium brought about by fixing either point persists when the body rotates about the axis associated with that point.

\Go{en-1.1-s151}{§ 151}. If a system cannot be reduced to fewer than two forces, then for any direction one can find an axis parallel to it that, when fixed, brings about an equilibrium which persists when the body rotates about the axis. --- \Go{en-1.1-s152}{§ 152}. Additions.

\Go{en-1.1-s153}{§§ 153}, \Go{en-1.1-s154}{154}. Investigation of the conditions under which a system equivalent to a couple has principal axes of rotation.

\Head{\HeadMark{1.1-h59}{Chapter Nine. On the Stability of Equilibrium}Chapter Nine.\NL On the Stability of Equilibrium.}
\Go{en-1.1-s155}{§ 155}. The concept of stability and instability of equilibrium. --- \Go{en-1.1-s156}{§§ 156}, \Go{en-1.1-s157}{157}. Equilibrium between just two forces is stable or unstable according as the forces tend to move their points of application apart or draw them together. Permanent equilibrium. --- \Go{en-1.1-s158}{§§ 158}, \Go{en-1.1-s159}{159}. Finding the criteria by which equilibrium between parallel forces is stable, permanent, or unstable. --- \Go{en-1.1-s160}{§§ 160}, \Go{en-1.1-s161}{161}. The same investigation for equilibrium between coplanar forces, with respect to a displacement of the body in which the plane remains parallel to itself.

\Go{en-1.1-s162}{§ 162}. Equilibrium of one and the same system can be both stable and unstable, depending on how the body is displaced. --- \Go{en-1.1-s163}{§ 163}. Analytic determination of the nature of the equilibrium between forces acting on a body in arbitrary directions in space when the body rotates about an axis of given direction. --- \Go{en-1.1-s164}{§ 164}. Proof by construction that the equilibrium is of the same kind as the equilibrium of the forces projected onto a plane normal to the axis of rotation. --- \Go{en-1.1-s165}{§ 165}. On neutral equilibrium. --- \Go{en-1.1-s166}{§§ 166}, \Go{en-1.1-s167}{167}. Derivation of the conditions under which equilibrium is of the same kind for \NFolio{MB3}{16}all axes. --- \Go{en-1.1-s168}{§ 168}. Some further noteworthy relations between the auxiliary quantities introduced here. --- \Go{en-1.1-s169}{§ 169}. In the general case, of all the axes through a point, those of stable equilibrium are separated from those of unstable equilibrium by a conical surface of the second degree. For the axes that form the conical surface itself the equilibrium is neutral. --- \Go{en-1.1-s170}{§§ 170}, \Go{en-1.1-s171}{171}. Investigation of the stability of equilibrium when the system of forces has axes of equilibrium.

\Head{\HeadMark{1.1-h62}{Chapter Ten. On Maxima and Minima at Equilibrium}Chapter Ten.\NL On Maxima and Minima at Equilibrium.}
\Go{en-1.1-s172}{§ 172}. Analogy between the stability and instability of equilibrium and the nature of the greatest and least values of a variable quantity. --- \Go{en-1.1-s173}{§ 173}. For a system of two forces we derive a function of the coordinates of their points of application that has a maximum or a minimum when the system is in equilibrium, the former when the equilibrium is stable and the latter when it is unstable. --- \Go{en-1.1-s174}{§ 174}. Derivation of the analogous functions for a system of several forces in a plane and --- \Go{en-1.1-s175}{§§ 175}, \Go{en-1.1-s176}{176}. for a system of forces in space in general.

\Sp{The Principle of Virtual Velocities.} \Go{en-1.1-s177}{§ 177}. Deduction of this principle from the function that has a maximum or minimum at equilibrium. --- \Go{en-1.1-s178}{§ 178}. Elementary proof of the principle. --- \Go{en-1.1-s179}{§ 179}. Proof of the converse, that equilibrium holds if the equation between the virtual velocities is satisfied for every displacement of the body. --- \Go{en-1.1-s180}{§ 180}. The principle of virtual velocities allows us to set up and solve every problem of statics by calculation. A brief indication of the procedure followed here by \Sp{Lagrange}. --- \Go{en-1.1-s181}{§ 181}. Illustration of this procedure by deriving the conditions for equilibrium of a single freely movable body. --- \Go{en-1.1-s182}{§ 182}. From this we derive, in reverse, the function in \Go{en-1.1-s163}{§ 163} whose positive or negative value tells us whether equilibrium is stable or unstable with respect to a given rotation about an axis. --- \Go{en-1.1-s183}{§ 183}. Theory of the composition of infinitely small rotations derived from the formulas in \Go{en-1.1-s181}{§ 181}. They are composed in exactly the same way as forces are combined into a resultant. Analogy between forces and rotations with respect to couples and moments.

\Sp{The Principle of Least Squares.} \Go{en-1.1-s184}{§ 184}. If we add to the movable system of points of application of forces a second system with the same number of immovable points, so that the distances of the latter from the former express the forces in direction and magnitude, then the sum of the squares of these distances has a maximum or minimum at equilibrium. The converse. --- \Go{en-1.1-s185}{§ 185}. If the distances in question are infinitely small, the sum of their squares is always a minimum. --- \Go{en-1.1-s186}{§ 186}. When the movable system is displaced by an infinitely small amount, this sum increases by the sum of the squares of the paths traced. --- \Go{en-1.1-s187}{§ 187}. Application to the simplest cases.

\ShortRule
\Needspace{13\baselineskip}
\NFolio{MB3}{17}\Head{\HeadMark{1.1-h67}{Part One. Laws of Equilibrium Between Forces Acting on a Single Rigid Body}Part One.\NL Laws of Equilibrium Between Forces Acting on a Single Rigid Body.}
\ShortRule
\NFolio{MB3}{19}\Head{\HeadMark{1.1-h69}{Chapter One. General Propositions on Equilibrium}Chapter One.\NL General Propositions on Equilibrium.}
\SecKey{1.1-s1}§ 1. A body at rest cannot begin to move of itself. The cause of the motion of a body previously at rest must therefore be external. This external cause of motion is called \Sp{force}.

Forces acting on one body or on several bodies connected to one another do not always produce motion. The effects of the forces can also cancel one another. This state of rest, which occurs despite several causes of motion, is called \Sp{equilibrium}, and the science of the conditions under which forces acting on one body or on several connected bodies are in equilibrium is called \Sp{statics}.

\SecKey{1.1-s2}§ 2. Here we will investigate the conditions of equilibrium only for \Sp{rigid} bodies, that is, bodies in which no force can change the distances of their particles from one another. To be sure, this concept of rigidity is only an ideal, for there is no body in nature whose shape is not changed to some degree, however imperceptible, by the action of forces. No experiment, therefore, will fully confirm the results we reach in theory on the assumption of such ideal rigidity. Even so, the less the bodies used fall short of that ideal rigidity, the less experiment will depart from these results.

In this first part of statics we will also consider equilibrium only in a single rigid body that is in \NFolio{MB3}{20}contact with no other and is thus freely movable. Such a body must therefore always be understood in what follows, even when it is not expressly mentioned.

\SecKey{1.1-s3}§ 3. The point of a body that a force acting on the body tends directly to set in motion is called \Sp{the point of application of the force}. The direction in which this point, if it were disconnected from the body, would move under the influence of the force is called \Sp{the direction of the force}.

Along with its point of application and direction, we must also consider each force's \Sp{intensity} or \Sp{strength}. This quantity cannot yet be defined more precisely here. It will be defined as the chapter proceeds, by the principles of equilibrium themselves.

\SecKey{1.1-s4}§ 4. I. \Sp{Axiom.} \emph{At a freely movable point where a force acts, a second force can always be applied to balance the first, and this second force, if there is to be equilibrium, must have a direction opposite to that of the first.}

Not every two forces acting in opposite directions at a freely movable point balance each other. But when they do, the forces are to be called \Sp{equal in intensity} or simply \Sp{equal} to one another.

If the first and second of three forces balance each other when applied in opposite directions at a point, and if the same is true of the second and third, then it is also true of the first and third. Or, more briefly:

II. \Sp{Axiom.} \emph{Two forces each equal to a third are equal to one another.}

III. \Sp{Axiom.} \emph{If two or more systems of forces acting on a body are each in equilibrium on their own, then the forces of all the systems taken together are also in equilibrium.}

IV. \Sp{Axiom.} \emph{If several forces acting on a body are in equilibrium, and some of them are in equilibrium on their own, then the remaining forces, taken on their own, are also in equilibrium.}

\SecKey{1.1-s5}§ 5. \Sp{Consequences.} \emph{a}) If a force \(p\) balances a system \(S\) \NFolio{MB3}{21}of two or more forces, then any other force \(q\) equal to \(p\) is also in equilibrium with \(S\) when applied at the point of application \(A\) of \(p\) in the direction of \(p\). For let \(r\) be a second force equal to \(p\) and therefore, by \Go{en-1.1-s4}{§ 4}, II, also equal to \(q\). Apply \(q\) at \(A\) in the direction of \(p\) and \(r\) at the same point in the opposite direction. Then \(q\) balances \(r\), so the equilibrium between \(p\) and \(S\) is undisturbed (\Go{en-1.1-s4}{§ 4}, III). But in the resulting system of \(p\), \(q\), \(r\), \(S\), \(p\) and \(r\) also balance each other, so \(q\) and \(S\) must also be in equilibrium (\Go{en-1.1-s4}{§ 4}, IV).

\emph{b}) If several forces \(p\), \(q\), \(r\), \(\ldots\) balance one another, then equilibrium also holds between forces \(p'\), \(q'\), \(r'\), \(\ldots\) that are respectively equal to the first set and act at their points of application in opposite directions. For if we let \(p'\), \(q'\), \(r'\), \(\ldots\) act together with \(p\), \(q\), \(r\), \(\ldots\), then \(p'\) balances \(p\), \(q'\) balances \(q\), and so on, each pair on its own. Hence \(p\), \(q\), \(r\), \(\ldots\) and \(p'\), \(q'\), \(r'\), \(\ldots\) are also in equilibrium taken together (\Go{en-1.1-s4}{§ 4}, III). But since \(p\), \(q\), \(r\), \(\ldots\) are in equilibrium on their own, so are \(p'\), \(q'\), \(r'\), \(\ldots\) (\Go{en-1.1-s4}{§ 4}, IV).

By \emph{a}), in the system of \(p'\), \(q'\), \(r'\), \(\ldots\) we can replace \(p'\) with the equal force \(p\) acting in the direction of \(p'\), and likewise substitute \(q\) for \(q'\) in the direction of \(q'\), and so on. The preceding proposition can accordingly also be expressed as follows:

\emph{The equilibrium between several forces is not disturbed if we apply each force at its point of application in the direction opposite to its original direction.}

\emph{c}) Let \(P\) denote a system of forces, and \(P'\) a second system in which the forces have the same points of application and intensities as in the first, but opposite directions. The systems \(Q\) and \(Q'\), and \(S\) and \(S'\), stand in the same relation to one another. Now if 1) \(P\) balances \(Q\) and 2) \(P\) balances \(S\), then \(Q'\) also balances \(S\). For by 1) and \emph{b}), \(P'\) and \(Q'\) are in equilibrium, so by 2) and \Go{en-1.1-s4}{§ 4}, III, \(P'\), \(Q'\), \(P\), \(S\) are together in equilibrium. But the systems \(P\) and \(P'\) are in equilibrium on their own, because together they consist of pairs of equal forces working against each other at the same point. Hence by \Go{en-1.1-s4}{§ 4}, IV, \(Q'\) and \(S\) must also balance each other.

Finally, by \emph{a}), the forces of the system \(Q\) itself, taken in the opposite directions, can be substituted for \(Q'\). \NFolio{MB3}{22}So the proposition we have just proved can be stated as follows:

\emph{If each of two systems of forces (\(Q\) and \(S\)) balances a third (\(P\)), then they also balance each other after the forces of one of them (\(Q\)) have been applied at their points of application in the opposite directions.}

\SecKey{1.1-s6}§ 6. Call two systems of forces acting on a body \Sp{equivalent} if one balances the other after the directions of its forces have been reversed. Thus, in the preceding notation, the systems \(P'\) and \(Q\), or \(P'\) and \(S\), and also \(P\) and \(S'\), are equivalent if \(P\) balances \(Q\) or \(P\) balances \(S\). Similarly, \(Q\) and \(S\) are equivalent if \(Q'\) and \(S\), and thus also \(Q\) and \(S'\), balance one another.

With this term we can state the proposition of \Go{en-1.1-s5}{§ 5}, \emph{c} in several ways:

1) \emph{Two systems of forces (\(Q\) and \(S\)) that each balance a third (\(P\)) are equivalent.}

And conversely:

2) \emph{If two systems (\(P\) and \(S'\)) are equivalent, then the second (\(S'\)) balances any third system (\(Q\)) that the first (\(P\)) balances. That is, equivalent systems can be substituted for one another as far as equilibrium is concerned.}

3) \emph{Two systems (\(Q\) and \(S\)) each equivalent to a third (\(P'\)) are equivalent to one another.}

\SecKey{1.1-s7}§ 7. Single forces, just like whole systems, can be equivalent to one another and to systems. By the preceding definition of equivalent systems, for two single forces to be equivalent, one of them, taken in the opposite direction, must balance the other. Consequently, if both forces act at one and the same point of the body, they must have the same direction and equal intensity.

A single force equivalent to a system of two or more forces is called the \Sp{resultant} of the system.

\emph{Thus, if a system has a resultant and this is added to the system as a new force with its direction reversed, the system is brought into equilibrium. And conversely, if a system is in equilibrium, then any force of the system, taken in the opposite direction, is the resultant of all the others.}

\NFolio{MB3}{23}If the force \(p\) is the resultant of the system \(S\) and the force \(q\) is also to count as a resultant of \(S\), then, by \Go{en-1.1-s6}{§ 6}, 3, \(p\) and \(q\) must be equivalent and therefore, if they act at the same point, must have the same direction and equal intensity.

\emph{A system of forces therefore cannot have two resultants that act at the same point and differ in intensity or direction. Likewise, two forces each acting at the same point and balancing the same system must have equal intensity and the same direction.}

\SecKey{1.1-s8}§ 8. From any system of more than two forces in equilibrium, we can always form two equivalent systems in several ways by taking an arbitrary portion of the forces of the original system in the opposite directions for one system and letting the other consist of the remaining forces with their directions unchanged. We can therefore also consider \Sp{statics} (cf. \Go{en-1.1-s1}{§ 1}) the science that tells us under what conditions two systems of forces are equivalent and how a given system can be transformed into another that is equivalent to it. In this respect it is like mathematical analysis, which tells us how to compare and transform expressions formed from quantities in general.

But if two systems are equivalent in statics, they are equivalent in dynamics too, that is, they produce the same motion. This follows quite readily if we bring in the axiom that the motion of a body is unchanged by adding or removing forces that are in equilibrium among themselves. Statics is thus the necessary preparation for the \Sp{theory of motion}, or \Sp{dynamics}. It tells us how to combine given forces, or transform them into others, so that the resulting motions can be derived as simply as possible by the principles of dynamics.

\SecKey{1.1-s9}§ 9. V. \Sp{Axiom.} \emph{If any number of forces have a common point of application and are not in equilibrium, equilibrium can always be established by adding a new force acting at the same point;}

\noindent or:

\emph{A system of forces that act at one and the same point} \NFolio{MB3}{24}\emph{and are not in equilibrium has a resultant acting at the same point.}

\Sp{Additions.} \emph{a}) The direction and strength of the balancing force, or of the resultant, can be determined from the forces of the system in only one way (\Go{en-1.1-s7}{§ 7}). If the directions of all the forces therefore lie along the same straight line, so does the direction of their resultant. For if the resultant made an angle with this line, any other straight line making the same angle with it could be the direction of the resultant.

\emph{b}) For the same reason, if two forces \(p\) and \(q\) have the same point of application \(A\) and form an angle with each other, the force \(r\) that balances them, and so their resultant as well, lies in the plane of the angle. For let \(AP\), \(AQ\), \(AR\) (cf. \Go{en-fig-MB3_024.1}{Fig. 1}) be the directions of \(p\), \(q\), \(r\). If we extend these lines beyond \(A\) to \(P'\), \(Q'\), \(R'\), the forces \(p\), \(q\), \(r\) must also be in equilibrium in the directions \(AP'\), \(AQ'\), \(AR'\) (\Go{en-1.1-s5}{§ 5}, \emph{b}). Now rotate the system of the last three directions in the plane of the angle \(P'AQ'\) about \(A\) until \(AP'\) coincides with \(AP\). Then \(AQ'\) coincides with \(AQ\), and \(AR'\) must coincide with \(AR\). For if \(AR'\) took a direction \(AS\) other than \(AR\), the forces \(p\) and \(q\) acting in the directions \(AP\) and \(AQ\) could be brought into equilibrium by a force in the direction \(AR\) as well as by one in the direction \(AS\), which is impossible (\Go{en-1.1-s7}{§ 7}). But after the rotation the direction \(AR'\) plainly coincides with \(AR\) if and only if \(AR\) lies in the plane \(PAQ\).

\Figs{\OneFig{MB3_024.1}{1}}
\emph{c}) If two forces \(p\) and \(q\) acting at a point \(A\) are equal, their resultant bisects the angle between their directions \(AP\) and \(AQ\). For interchange the forces by letting \(p\) act along \(AQ\) and \(q\) along \(AP\). The resultant will now make the same angle with \(AQ\) as it previously made with \(AP\). But since \(p\) and \(q\) are assumed equal, the interchange leaves the system of the two forces unchanged, and therefore their resultant as well. The resultant must therefore make equal angles with \(AP\) and \(AQ\), that is, it must bisect the angle \(PAQ\).

\SecKey{1.1-s10}\NFolio{MB3}{25}§ 10. VI. \Sp{Axiom.} \emph{Forces acting at one and the same point in the same direction cannot be in equilibrium.}

The force that balances them therefore acts in the opposite direction, and their resultant acts in the same direction as the forces themselves.

VII. \Sp{Axiom.} \emph{If the directions of two forces acting at a point form an angle, the direction of the force needed for equilibrium lies in the vertically opposite angle, and hence the direction of the resultant lies in the angle itself.}

\SecKey{1.1-s11}§ 11. We call \Sp{the intensity} of one force \Sp{twice}, \Sp{three times}, etc., \Sp{the intensity} of another force, or simply say that one force is twice the other, three times the other, and so on, if it is the resultant of two, three, or more forces each equal to the other force and all acting at a point in the same direction.

Accordingly, we say that two forces \(P\) and \(Q\) are in the ratio of the integers \(p\) and \(q\) if there is a third force such that \(P\) is \(p\) times that force and \(Q\) is \(q\) times it. Or, what amounts to the same thing, if \(q\) times \(P\) equals \(p\) times \(Q\). But since forces can also be in irrational ratios, we give the following further definition of the ratio of forces, modeled on Euclid's familiar definition of the ratio of magnitudes in general:

\emph{Two forces \(P\) and \(Q\) are in the ratio of the numbers \(p\) and \(q\) if, for arbitrary equimultiples taken of \(P\) and \(p\) and arbitrary equimultiples taken of \(Q\) and \(q\), the multiple of \(p\) is equal to, less than, or greater than the multiple of \(q\) according as, when we let the multiples of \(P\) and \(Q\) act in opposite directions at a point, they balance each other, we need to add a force in the direction of the multiple of \(P\) to produce equilibrium, or we need to add one in the direction of the multiple of \(Q\).}

On this basis we can always determine the ratio of two forces \(P\) and \(Q\) numerically, to any desired accuracy. Let \(P=Q+Z\), where \(Q+Z\) is to denote, for the time being, the resultant of two forces \(Q\) and \(Z\) acting in the same direction, and not yet their sum. The equation thus means that an additional force \(Z\) must be applied on the side of \(Q\) to \NFolio{MB3}{26}balance the force \(P\) on the other side. Now take any multiple \(nP\) of \(P\), and, if possible, a multiple \(mQ\) of \(Q\) equal to \(nP\). The forces \(P\) and \(Q\) will then be in the ratio of the numbers \(m\) and \(n\). If there is no multiple of \(Q\) equal to \(nP\), we can still always take a multiple \(mQ\) of \(Q\) such that, in the preceding notation, 1) \(nP=mQ+X\) and 2) \(nP+Y=(m+1)Q\). If \(P\) and \(Q\) are in the ratio of the numbers \(p\) and \(q\), then by the definition we must have \(np>mq\) by 1) and \(np<(m+1)q\) by 2). The ratio sought, \(p:q\), thus lies between the two ratios \(m:n\) and \(m+1:n\). Their difference becomes smaller, smaller than any assignable magnitude, the larger we take \(n\), and consequently \(m\).

\SecKey{1.1-s12}§ 12. Just as the ratio of any two forces can be determined numerically in this way, so, conversely, if the numerical ratio of two forces and one of the forces are given, the other is also given. Thus for two or more forces, all are determined if just one is determined directly and the ratio of each other force to it is determined. Accordingly, it is usual to take a particular force as the unit and express any other force by the \Sp{number} that stands in the same ratio to the numerical unit as that force does to the force fixed as the unit.

Thus when we speak below of the sum or difference of two forces, we mean simply the force whose number equals the sum or difference of the numbers belonging to those forces. Similarly, one force will be called smaller than another if the number for the former is smaller than the number for the latter. This is equivalent, by our definition of ratio, to saying that only when combined with a further force acting in the same direction does the former become equivalent to the latter. For the usual definition, according to which one magnitude is called smaller than another if it equals a part of the other, cannot be applied to forces. Forces are intensive quantities and are not made up of distinguishable parts as extensive quantities are.

In statics it is also very convenient to represent forces by \Sp{lines}. If \(A\) is the point of application of a force, lay off, in the direction in which it acts, a line \(AB\) proportional to its intensity, that is, a line that stands in the same \NFolio{MB3}{27}ratio to the length taken as the unit of length as the force does to the unit of force. In this way the line \(AB\) represents the point of application, the direction, and the intensity of the force all at once.

\SecKey{1.1-s13}§ 13. \Sp{Theorem.} \emph{The resultant of two forces \(P\) and \(Q\) acting at a point in the same direction is equal to their sum.}

\Sp{Proof.} If \(P\) and \(Q\) are in the ratio of two integers \(p\) and \(q\), so that there is a force \(U\) such that \(P\) is \(p\) times it and \(Q\) is \(q\) times it, then for \(P\) we can substitute \(p\) forces and for \(Q\), \(q\) forces, each equal to \(U\) and acting in the same direction as \(P\) or \(Q\). But the resultant of these \(p+q\) forces of the same direction is \((p+q)\) times \(U\), or the force \(p+q\) if \(P\) and \(Q\) are expressed by the proportional numbers \(p\) and \(q\).

This is also clear from the fact that if \(P:Q=p:q\), then \(q\) times \(P\), or \(qP\), can be balanced by \(pQ\), and therefore \(pP\) and \(qP\) (taken in the same direction) can be balanced by \(pP\) and \(pQ\) (taken in the same direction). That is, \((p+q)\) times \(P\) can be balanced by \(p\) times the resultant of \(P\) and \(Q\). This resultant therefore stands to the force \(P\) as \(p+q\) to \(p\).

If the ratio of \(P\) to \(Q\) cannot be expressed by integers, the proof can be given using limiting ratios or in a way similar to Euclid's procedure in his theory of ratios. To avoid going on at length, I will leave this out here.

\Sp{Addition.} In much the same way, the resultant of three or more forces acting at a point in the same direction is also found to equal their sum. The resultant of two unequal forces acting at a point in opposite directions is their difference and has the direction of the larger one. For several forces applied at a point and acting along the same line, some in the same direction and some in opposite directions, give opposite signs to any two that have opposite directions. The resultant then equals the algebraic sum of the forces and acts in the direction of the forces with which it shares a sign. Finally, if this algebraic sum is found to be zero, there is equilibrium.

\SecKey{1.1-s14}\NFolio{MB3}{28}§ 14. VIII. \Sp{Axiom.} \emph{Two forces acting at two points of a freely movable rigid body are in equilibrium if and only if they have equal intensities and exactly opposite directions along the straight line joining the two points.}

\Sp{Consequences.} \emph{a}) If two forces are in equilibrium in the way just stated and the direction of one of them is reversed, we have two forces of equal intensity and the same direction that are equivalent by \Go{en-1.1-s6}{§ 6}. The effect of a force is therefore unchanged if we choose as its point of application any other point on its line of action that is rigidly connected to the original point. Or, as we usually say for short:

\emph{A force can be \Sp{transferred} to any point of its line of action without changing its effect.}

\emph{b}) Thus the equilibrium of a system of forces will also remain undisturbed, and more generally its effect will remain unchanged, if we leave the intensity and direction of each force unchanged but take as its point of application any other point on its line of action rigidly connected to the first. In other words, the direction and intensity of a force are already enough to determine its effect on a rigid body, since any point on the part of its line of action that lies within the body can be taken as its point of application.

\emph{c}) We can now give a more general statement of the proposition that forces acting at a point have a resultant acting at that point. Two or more forces whose lines of action meet at a point have a resultant that passes through that point.

\emph{d}) Similarly, everything proved in \Go{en-1.1-s13}{§ 13} for forces having the same point of application and acting along the same straight line also holds if only the latter condition is fulfilled. \emph{Assume, then, that any two forces with opposite directions are taken with opposite signs. For two or more forces whose lines of action (and hence also whose points of application) lie along the same straight line, the resultant equals the sum of the forces and its direction is the same as the direction of the forces with which it shares a sign. Its point of application can be taken anywhere on the straight line. If the sum of the forces is zero, they are in equilibrium.}

\ShortRule
\NFolio{MB3}{29}\Head{\HeadMark{1.1-h131}{Chapter Two. On Equilibrium Between Couples in a Plane}Chapter Two.\NL On Equilibrium Between Couples in a Plane.}
\SecKey{1.1-s15}§ 15. Let \(p\) and \(q\) be two forces acting at a point \(A\) (cf. \Go{en-fig-MB3_029.2}{Fig. 2}) in the directions \(AP\) and \(AQ\), and let \(r\) be their resultant, whose direction \(AR\) lies in the plane \(PAQ\) (\Go{en-1.1-s9}{§ 9}, \emph{b}). The intensity of this resultant and the angles its direction makes with those of \(p\) and \(q\) can depend only on the intensities of \(p\) and \(q\) and on the angle between their directions. Hence if at any other point \(A'\) we apply two forces \(p'\) and \(q'\) equal to \(p\) and \(q\), respectively, in directions \(A'P'\) and \(A'Q'\) parallel to \(AP\) and \(AQ\), then the resultant \(r'\) of \(p'\) and \(q'\) will be equal to \(r\) and will have direction \(A'R'\) parallel to \(AR\). If \(A'\) is a point on \(AR\) itself, as in \Go{en-fig-MB3_029.2}{Fig. 2}, the lines of action \(AR\) and \(A'R'\) coincide, and the two resultants \(r\) and \(r'\) are equivalent (\Go{en-1.1-s14}{§ 14}, \emph{a}), so \(p'\) and \(q'\) are also equivalent to \(p\) and \(q\). Consequently, if we let the forces \(p'\) and \(q'\) act in the opposite directions \(P'A'\) and \(Q'A'\), they will be in equilibrium together with \(p\) and \(q\). Thus two forces whose lines of action intersect (cf. \Go{en-1.1-s14}{§ 14}, \emph{b}) are brought into equilibrium when two forces respectively equal, parallel, and opposite to them are drawn through a point on the line of action of their resultant. From this we deduce further:

\Figs{\OneFig{MB3_029.2}{2}}
1) Two intersecting forces (\(p\), \(q\)) and a third force (\(p'\)), equal, parallel and opposite to one of them (\(p\)), cannot be in equilibrium. For equilibrium arises only when a fourth force (\(q'\)), equal, parallel and opposite to the other (\(q\)) of the first two, is drawn through the point where the third (\(p'\)) intersects the resultant (\(r\)) of the first two.

The lines of action of \(p\), \(q\), \(p'\), \(q'\) form a parallelogram, \NFolio{MB3}{30}and the resultants \(r\) and \(r'\) act along one of its diagonals. If, in addition, \(p=q\), and thus also \(=p'=q'\), then the direction of that diagonal bisects the angles of \(q\) with \(p\) and of \(q'\) with \(p'\) (\Go{en-1.1-s9}{§ 9}, \emph{c}), and the parallelogram becomes a rhombus. This gives the following proposition:

2) \emph{If \(A\), \(B\), \(C\), \(D\)} (cf. \Go{en-fig-MB3_031.3}{Fig. 3}) \emph{are the four successive vertices of a rhombus, then four equal forces directed along \(AD\), \(AB\), \(CB\), \(CD\) balance one another.}

\SecKey{1.1-s16}§ 16. To express the results of \Go{en-1.1-s15}{§ 15} more simply and so make them easier to use, call two equal forces acting in parallel but opposite directions a \Sp{couple of forces}, or simply a \Sp{couple}. Let the distance between the two lines of action, or the perpendicular drawn from any point of one line to the other, be called the \Sp{arm} of the couple. Call two couples \Sp{equal} if the two forces and the arm of one couple equal the two forces and the arm of the other.

Imagine standing on the plane of the couple between the two forces. If the force you turn to look at appears to be directed from right to left (or from left to right), then after a half-turn of the eye about an axis normal to the plane, the other force will also appear to be directed that way. We then say that the couple has a \Sp{sense} from right to left (or from left to right). We can also call one sense, say from right to left, the \Sp{positive} sense and the other the \Sp{negative} sense. This also explains what it means to say that two couples in one plane, or in two parallel planes, have the \Sp{same} or \Sp{opposite} senses. The sense of a couple defined in this way is also the sense in which each of the two forces tends to rotate the body on which they act, if the body is fixed to an axis normal to the plane of the forces and passing between them.

\SecKey{1.1-s17}§ 17. Of the four equal forces in the second proposition of \Go{en-1.1-s15}{§ 15}, the ones directed along \(AD\) and \(CB\) (cf. \Go{en-fig-MB3_031.3}{Fig. 3}) accordingly form a couple, and those directed along \(AB\) and \(CD\) form a second couple of opposite sense. The two couples, however, are equal, for the four forces are equal and two opposite sides of a rhombus are as far \NFolio{MB3}{31}apart as the other two sides. Conversely, the lines of action of the four forces of two equal couples in a plane form a rhombus, except in the single case in which all four lines are parallel. Setting this case aside for the moment, we can express the preceding proposition as follows:

\emph{Two couples in a plane that are equal to one another and of opposite sense balance each other;}

and therefore also, by \Go{en-1.1-s6}{§ 6}, if we reverse the directions of the forces of one couple:

\Figs{\OneFig{MB3_031.3}{3}}
\emph{Two couples in a plane that are equal to one another and of the same sense are equivalent.}~---

Or, what amounts to the same thing:

\emph{A couple can be transferred anywhere in its plane without changing its effect.}

As for the case we set aside, in which the forces of the two equal couples have parallel directions, imagine adding a third couple in the same plane as the other two, equal to each of them and of the same sense, whose forces intersect the forces of the first two at an arbitrary angle. By what we have just proved, this third couple is equivalent to each of the first two. Hence the first two themselves are equivalent, and our proposition therefore holds without restriction.

\SecKey{1.1-s18}§ 18. From the first proposition of \Go{en-1.1-s15}{§ 15} we deduce:

Three forces (\(p\), \(p'\), \(q\)) in a plane, two of which (\(p\), \(p'\)) form a couple, cannot be in equilibrium. But equilibrium can be established by adding a fourth force (\(q'\)) which, together with the one (\(q\)) of the three forces that does not belong to the couple, forms a second couple in the same plane and of opposite sense to the first. Or, taking \Go{en-1.1-s6}{§ 6} into account:

\emph{If a couple and a single force are given in a plane, the force can be completed by another force in the plane to form a couple equivalent to the given couple. But for the second couple to be equivalent to the given one, it must have the same sense.}

As was just added, two couples that balance must have opposite senses, and therefore two equivalent couples must have \NFolio{MB3}{32}the same sense. This follows readily from axiom VII in \Go{en-1.1-s10}{§ 10}. For if \(ABCD\) (cf. \Go{en-fig-MB3_032.4}{Fig. 4}) is the parallelogram formed by the two couples \(p\), \(p'\) and \(q\), \(q'\), and \(AB\) is the direction of \(p\), then \(CD\) is the direction of \(p'\). The couples then have the same or opposite senses according as \(DA\) or \(AD\) is the direction of one of the forces of the other couple, say \(q\). If the couples are to be in equilibrium and \(q\) were directed along \(DA\) or \(AE\), where \(E\) denotes a point on \(DA\) extended beyond \(A\), then by that axiom the resultant of \(p\) and \(q\) through \(A\) would lie inside the angle \(BAE\). So it could not meet the point \(C\) where \(p'\) and \(q'\) intersect inside the angle \(BAD\), as equilibrium requires (\Go{en-1.1-s15}{§ 15}). It becomes possible for them to meet, however, as soon as \(AD\) is the direction of \(q\) and thus the resultant of \(p\) and \(q\) lies inside the angle \(BAD\).

\Figs{\OneFig{MB3_032.4}{4}}
Note also that according to the first proposition of \Go{en-1.1-s15}{§ 15}, of which the preceding proposition is only a restatement, the given single force \(q\) ought in all cases to intersect the forces \(p\), \(p'\) of the given couple. Here we have assumed only that \(q\) lies in a plane with \(p\) and \(p'\), because if \(q\) is parallel to \(p\) and \(p'\), we can reduce this case to the case assumed in \Go{en-1.1-s15}{§ 15} by transferring the couple \(p\), \(p'\) in its plane so that it lies at an angle to \(q\).

\Sp{Addition.} If two forces \(p\), \(p'\) form a couple, a third force \(q\) in the plane of the couple and not parallel to \(p\) and \(p'\) cannot balance them and therefore cannot be equivalent to them either. For by the proposition in \Go{en-1.1-s17}{§ 17} every straight line in the plane of \(p\), \(p'\) parallel to the line of action of \(q\) is situated with respect to \(p\) and \(p'\) in precisely the same way as \(q\). Thus a force equal to \(q\) and acting along any of those lines would also have to balance \(p\) and \(p'\) if \(q\) did. Such a force would therefore have to be equivalent to \(q\) itself, which is impossible (\Go{en-1.1-s14}{§ 14}).

In exactly the same way, no force \(q\) acting outside the plane of a couple \(p\), \(p'\) and not parallel to its forces can balance it. For every line parallel to \(q\) and contained in the \NFolio{MB3}{33}plane drawn through \(q\) parallel to \(p\) and \(p'\) is situated with respect to \(p\) and \(p'\) in precisely the same way as \(q\).

Finally, if \(q\) is parallel to \(p\) and \(p'\), we can still always find a line that is situated with respect to \(p'\) and \(p\) in precisely the same way as \(q\) is with respect to \(p\) and \(p'\).

\emph{Thus in every case it is impossible for a single force to balance the forces of a couple or to be equivalent to them.}

\SecKey{1.1-s19}§ 19. The proposition on transferring a couple (\Go{en-1.1-s17}{§ 17}) has several consequences that are very important for what follows.

\emph{a}) Representing forces in intensity and direction by straight lines (\Go{en-1.1-s12}{§ 12}), let \(AB\), \(CD\) and \(EF\), \(GH\) (cf. \Go{en-fig-MB3_033.5}{Fig. 5}) be two couples in a plane with the same sense and with all their forces equal. On the side of \(CD\) opposite to that on which \(AB\) lies, draw \(KL\) equal and parallel to \(CD\) and as far from \(CD\) as \(GH\) is from \(FE\). Then the couple \(EF\), \(GH\) is equivalent to the couple \(DC\), \(KL\), and so the couples \(AB\), \(CD\) and \(EF\), \(GH\) together are equivalent to \(AB\), \(CD\), \(DC\), \(KL\), that is, to the couple \(AB\), \(KL\).

\Figs{\OneFig{MB3_033.5}{5}}
\emph{We can therefore substitute for two couples in a plane with the same sense and equal forces a single couple with that sense and those forces, whose arm is equal to the sum of the arms of the original couples.}

It is clear without further discussion that three or more couples in one plane that have the same sense and all have equal forces can be combined in the same way into one couple. Its forces and sense are the same as those of the couples being combined, and its arm is equal to the sum of their arms.

If the arms of the couples being combined are also equal, we have the following proposition:

A couple whose forces equal those of another couple and whose arm is any multiple of the other's arm is equivalent to that many couples acting in its plane with the same sense and each equal to the other couple.

\NFolio{MB3}{34}\emph{b}) Just as couples with equal forces can be composed, so can couples with equal arms. Let \(AB\), \(CD\) and \(EF\), \(GH\) (cf. \Go{en-fig-MB3_034.6}{Fig. 6}) be two such couples in one plane with the same sense. In the directions of \(AB\) and \(CD\) make \(BK\) and \(DL\) respectively equal to the forces \(EF\) and \(GH\) of the other couple. Because the arms are also equal, the couples \(BK\), \(DL\) and \(EF\), \(GH\) are equivalent, and so the couples \(AB\), \(CD\) and \(EF\), \(GH\) together are equivalent to \(AB\), \(BK\), \(CD\), \(DL\), that is, to \(AK\), \(CL\) (\Go{en-1.1-s14}{§ 14}, \emph{d}).

\emph{Thus two couples in a plane with the same sense and equal arms are equivalent to a couple that has the same sense and arm as the two original couples and whose forces equal the sum of the forces of the original couples.}

\Figs{\OneFig{MB3_034.6}{6}}
Likewise, three or more couples lying in one plane with the same sense and equal arms are equivalent to a single couple with the same sense and arm, whose forces are the sums of the forces of the original couples.

So if two couples have equal arms and the forces of one are any multiple of the forces of the other, the former is equivalent to that many couples equal to the latter, lying in the plane of the former and having the same sense as it.

\SecKey{1.1-s20}§ 20. \Sp{Theorem.} \emph{If \(A\), \(B\), \(C\), \(D\)} (cf. \Go{en-fig-MB3_034.7}{Fig. 7}) \emph{are the four successive vertices of a parallelogram, the couples represented by \(AB\), \(CD\) and \(BC\), \(DA\) are equivalent.}

\Sp{Proof.} In the special case where the parallelogram is a rhombus, the proof already follows from \Go{en-1.1-s15}{§ 15}, 2.

Next, suppose the adjacent sides \(AB\), \(AD\) stand in any rational ratio to each other, and let \(m\), \(n\) be the integers expressing that ratio. Along \(AB\) from \(A\) toward \(B\) take a segment \(AM\) equal to the \(m\)th part of \(AB\), and \NFolio{MB3}{35}along \(AD\) from \(A\) toward \(D\) a segment \(AN\) equal to the \(n\)th part of \(AD\). Then \(AM=AN\), and if we draw parallels to \(AD\) and \(AB\) through \(M\) and \(N\), meeting \(DC\) and \(BC\) at \(K\) and \(L\) and each other at \(O\), then \(AMON\) is a rhombus. Accordingly the arm of the couple \(AB\), \(CD\) is \(n\) times the arm of the couple \(AB\), \(LN\), and the forces of the latter are \(m\) times \(AM\), \(ON\). By \Go{en-1.1-s19}{§ 19}, \emph{a}, the couple \(AB\), \(CD\) is therefore equivalent to \(n\) times the couple \(AB\), \(LN\), that is, to \(n\) couples each equal to \(AB\), \(LN\) and of the same sense. But the couple \(AB\), \(LN\) is equivalent to \(m\) times the couple \(AM\), \(ON\) (\Go{en-1.1-s19}{§ 19}, \emph{b}), and so \(AB\), \(CD\) is equivalent to \(n\cdot m\) times \(AM\), \(ON\). Similarly, using the couple \(MK\), \(DA\), we find that the couple \(BC\), \(DA\) is equivalent to \(m\cdot n\) times the couple \(MO\), \(NA\). But since \(AMON\) is a rhombus, the couples \(AM\), \(ON\) and \(MO\), \(NA\) are themselves equivalent. Hence \(m\cdot n\) times these couples, that is, the couples \(AB\), \(CD\) and \(BC\), \(DA\), are also equivalent.

\Figs{\OneFig{MB3_034.7}{7}}
Finally, suppose the ratio \(AB:AD\) (cf. \Go{en-fig-MB3_035.8}{Fig. 8}) is irrational and \(AB\), \(CD\) is not equivalent to \(BC\), \(DA\). Then it would have to be possible to complete \(AB\) by another force to form a couple equivalent to \(BC\), \(DA\) (\Go{en-1.1-s18}{§ 18}). This other force could therefore be represented by a line \(EF\) contained between the parallels \(BC\), \(AD\) and parallel to \(CD\). Since the couple \(AB\), \(EF\), just like \(AB\), \(CD\), must have the same sense as \(BC\), \(DA\) (ibid.), this line would have to lie on the same side of \(AB\) as \(CD\). Now let \(G\) be a point between \(C\) and \(E\) such that \(BG\) is in a rational ratio to \(AB\). Draw a parallel to \(CD\) through \(G\), meeting \(AD\) at \(H\). Then by the preceding argument the couples \(AB\), \(GH\) and \(BG\), \(HA\) are equivalent, or, what amounts to the same thing, the couples \(AB\), \(EF\) and \(FE\), \(GH\) taken together are equivalent to the couples \(BC\), \(DA\) and \(CG\), \(HD\) taken together. By assumption, \NFolio{MB3}{36}however, \(AB\), \(EF\) is to be equivalent to \(BC\), \(DA\), so \(FE\), \(GH\) would also have to be equivalent to \(CG\), \(HD\). That is impossible, since these last two couples have opposite senses.

\Figs{\OneFig{MB3_035.8}{8}}
\SecKey{1.1-s21}§ 21. \Sp{Theorem.} \emph{Two couples in a plane with the same sense and forces inversely proportional to their arms are equivalent.}

Since a couple can be transferred anywhere in its plane, we can always suppose that the forces of one couple intersect those of the other, and hence that the lines of action of the four forces form a parallelogram \(ABCD\) (cf. \Go{en-fig-MB3_035.8}{Fig. 8}). Let \(AB\), \(CD\) be the directions of the forces of one couple and, since both couples are to have the same sense, let \(BC\), \(DA\) be the directions of the forces of the other. We know from geometry that two adjacent sides \(AB\), \(BC\) of a parallelogram are inversely proportional to their distances from the opposite sides, and so inversely proportional to the arms of the couples \(AB\), \(CD\) and \(BC\), \(DA\). Now the forces of the two couples are to stand in that same ratio. Since the length representing the unit of force is arbitrary, the lines \(AB\), \(CD\) can represent the forces of one couple themselves, and then the forces of the other must be represented by \(BC\), \(DA\). But it was shown in \Go{en-1.1-s20}{§ 20} that the forces \(AB\), \(CD\) are equivalent to the forces \(BC\), \(DA\).

\Sp{Addition.} If, in the two parallelograms \(AC\) and \(GI\) lying in one plane (cf. \Go{en-fig-MB3_036.9}{Fig. 9}), a side \(AB\) of the first and a side \(GH\) of the other are inversely proportional to their distances from their opposite sides, then by what we have just proved the couples \(AB\), \(CD\) and \(GH\), \(IK\) are equivalent. Under that assumption, however, the parallelograms \(AC\) and \(GI\) are of equal area, as we know, and conversely. We can therefore also put the proposition very simply as follows:

\Figs{\OneFig{MB3_036.9}{9}}
\emph{If two couples in a plane have the same sense and the parallelograms they determine have equal area, the couples are equivalent.}

\SecKey{1.1-s22}\NFolio{MB3}{37}§ 22. \Sp{Consequences.} Let \(AB\), \(CD\) and \(EF\), \(GH\) (cf. \Go{en-fig-MB3_037.10}{Fig. 10}) be two couples in a plane with the same sense, and construct in their plane a parallelogram \(IKLM\) whose area equals the sum of the areas of the parallelograms \(AC\) and \(EG\). Then the couple \(IK\), \(LM\), which I assume to have the same sense as the original couples, will also be equivalent to them. For divide the parallelogram \(IL\) by a line \(ON\) parallel to \(IK\) into two parallelograms \(IN\) and \(OL\) so that \(IN=AC\) and therefore \(OL=EG\). Then (\Go{en-1.1-s21}{§ 21}) the couples \(AB\), \(CD\) and \(EF\), \(GH\) are respectively equivalent to the couples \(IK\), \(NO\) and \(ON\), \(LM\), that is, together to the couple \(IK\), \(LM\).

It is now easy to see that in the same way three or more couples in a plane with the same sense can also be combined into one. Draw in their plane a parallelogram equal to the sum of the parallelograms formed by the couples to be composed. Then the couple determined by this parallelogram, taken with the same sense as the given couples, will be the resultant couple.

\Figs{\OneFig{MB3_037.10}{10}}
To combine two couples \(IK\), \(LM\) and \(BA\), \(DC\) of opposite senses, construct a parallelogram \(EFGH\) equal to the difference of the parallelograms \(IL\) and \(AC\). Then the couple \(EF\), \(GH\) determined by \(EG\), taken with the same sense as \(IK\), \(LM\), the one of the two given couples whose parallelogram is the larger, will be equivalent to the two given couples. For cut off from the larger parallelogram \(IL\) by a line \(ON\) parallel to \(IK\) a parallelogram \(IN\) equal to the smaller \(AC\). Then the remainder is \(OL=EG\), and \(BA\), \(DC\) is equivalent to \(KI\), \(ON\). Hence \(IK\), \(LM\) and \(BA\), \(DC\) together are equivalent to \(ON\), \(LM\), that is, to \(EF\), \(GH\).

If two couples of opposite senses have equal parallelograms, so that the difference between the parallelograms is zero, the couples are in equilibrium, as follows at once from \Go{en-1.1-s21}{§ 21} together with \Go{en-1.1-s6}{§ 6}. But we can also assert the converse. If two couples in a plane balance each other, they have opposite senses (\Go{en-1.1-s18}{§ 18}) and have \NFolio{MB3}{38}equal parallelograms. For if there were a difference between the parallelograms, the couples would be equivalent to a single couple whose parallelogram was equal to that difference, and so would not be in equilibrium. Consequently, as we can further deduce by \Go{en-1.1-s6}{§ 6}, if two couples in a plane are equivalent, they have the same sense and equal parallelograms.

\emph{Finally, to cover the most general case, three or more couples in a plane that do not all have the same sense can be composed into a single couple.}

To do this, divide them into two groups, each consisting of couples of the same sense, and find the resultant couple for each group. Composing these two couples, which have opposite senses, then gives the resultant couple of the whole system. But if the two couples balance each other, the whole system is also in equilibrium.

\emph{Thus a system of couples in a plane can no more be equivalent to a single force than a single couple can.}

\SecKey{1.1-s23}§ 23. The product of either force of a couple and its arm, taken as positive or negative according as the couple has positive or negative sense (\Go{en-1.1-s16}{§ 16}), is called the \Sp{moment of the couple}. The moment, then, is simply the area, expressed arithmetically, of the parallelogram formed by the forces of the couple when represented geometrically. From what has been proved about these parallelograms in \Go{en-1.1-s21}{§§ 21} and \Go{en-1.1-s22}{22} we can state the following propositions at once:

\emph{Two couples in a plane whose moments are equal (in sign as well) are equivalent.}

And conversely:

\emph{If two couples in a plane are equivalent, their moments are equal.}

\emph{Two or more couples in a plane are equivalent to a single couple in the same plane whose moment equals the (algebraic) sum of the moments of the original couples. But if this sum is zero, the couples balance one another.} From this and the preceding proposition we further deduce the converse:

\emph{If two or more couples in a plane are equivalent to a couple in the same plane, the sum of their moments} \NFolio{MB3}{39}\emph{equals the moment of that couple. But if the couples are in equilibrium, the sum of their moments is zero.}

The results of the theory of couples acting in a plane are thus quite analogous to those that hold for single forces acting along a straight line. Just as a single force can be transferred at will along the straight line in which it acts, the effect of a couple remains unchanged provided its plane and moment remain the same. And just as the sum of the intensities of forces acting along a straight line is equal to the intensity of the resultant and the resultant acts along the same line, the sum of the moments of couples in a plane equals the moment of the resultant couple, and its plane is the same as theirs. Thus the straight line along which a single force acts, its direction along that line, and its intensity correspond, for a couple, to the plane in which it lies, its sense in that plane, and its moment.

\emph{The couple is therefore exactly analogous for the plane to what the single force is for the straight line.}

Nothing analogous exists for space of three dimensions.

\ShortRule
\Head{\HeadMark{1.1-h198}{Equilibrium Between Three Forces in a Plane}Equilibrium Between Three Forces in a Plane.}
\SecKey{1.1-s24}§ 24. The subject whose theory we have just developed may seem very special, since we considered only systems in which every force has a second force equal, parallel, and opposite to it. Yet the theory of these couples is the key to all further investigations of equilibrium.

All investigations in \Sp{statics} can be reduced in their elements to the \Sp{composition of forces} that are either parallel or meet at a point, and to the inverse operation, the \Sp{resolution of forces}. The usefulness of the theory of couples will therefore already be apparent if we show how simply it gives the rules for finding the resultant of two forces, whether they are parallel or intersect.

Let \(AB\), \(CD\) and \(KL\), \(MN\) be two couples in a plane that \NFolio{MB3}{40}balance each other and thus have opposite senses. Transfer them within the plane, as we can always do without disturbing equilibrium (\Go{en-1.1-s17}{§ 17}), so that the lines of action of a force \(CD\) of one couple and a force \(KL\) of the other fall on one and the same line, and the two directions are the same rather than opposite (cf. \Go{en-fig-MB3_040.11}{Fig. 11}), although the latter assumption would also lead to the same result as the former. The original four forces have thus been reduced to three: \(AB\), \(MN\), and \(KL+CD\). The third is equal to the sum of the first two, while the first two, as is easy to see, lie on opposite sides of the third and are directed oppositely to it. Moreover, \(AB\) and \(MN\) are inversely proportional to the arms of the two couples (\Go{en-1.1-s21}{§ 21}), that is, the first two forces are inversely proportional to their distances from the third.

\Figs{\OneFig{MB3_040.11}{11}}
\emph{Thus if, of three parallel forces in a plane,} 1) \emph{the middle one is directed oppositely to the two outer ones and} 2) \emph{is equal to the sum of the outer ones, and if} 3) \emph{the outer ones are inversely proportional to their distances from the middle one, then there is equilibrium.}

For in the manner just shown it will always be possible to resolve such a system into two couples that balance each other.

\SecKey{1.1-s25}§ 25. The three conditions just found for equilibrium of three parallel forces in a plane can be stated somewhat more briefly and so made more convenient to use.

To this end, here and throughout what follows, when we denote a \Sp{segment of a straight line} by placing the letters at its two ends side by side, we take into account the \Sp{direction} indicated in their order. Thus any two segments of one and the same straight line are taken with the same or opposite signs according as the directions expressed by the names of the segments are the same or opposite. We therefore always have
\[AB+BA=0\]
\NFolio{MB3}{41}and if \(A\), \(B\), \(C\) are three points on a straight line, whether \(C\) lies between \(A\) and \(B\) or outside them, on the side of \(A\) or on the side of \(B\), we always have
\[\begin{gathered}AB+BC+CA=0,\\ AB+BC=AB-CB=BC-BA=AC,\end{gathered}\]
and so on.

With that understood, call the two outer forces \(P\) and \(Q\) and the middle force \(R\). Since by the first condition the middle force acts in the opposite direction to \(P\) and \(Q\), take it as negative when \(P\), \(Q\) are taken as positive. Then by the second condition we have
\[P+Q=-R,\quad\text{ or }\quad P+Q+R=0.\]
Now draw a straight line in the plane of the forces that is not parallel to them and meets the lines of action of \(P\), \(Q\), \(R\) at \(F\), \(G\), \(H\), respectively. Then the segments \(HF\) and \(GH\) have the same sign and are proportional to the distances of \(P\) and \(Q\) from \(R\). Thus by the third condition we have
\[P:Q=GH:HF\]
hence also
\[P:(P+Q=-R)=GH:(GH+HF=GF)\]
hence
\[P:R=GH:FG\]
and, with the first proportion,
\[P:Q:R=GH:HF:FG\]
so that each of the three forces is proportional to the distance between the other two.

Since each force and its intersection with the straight line occur here in the same way, namely \(P\) and \(F\) just as \(Q\) and \(G\) or \(R\) and \(H\), it makes no difference which of the three forces we treat as the middle one. We can put our proposition quite simply as follows:

\emph{Three parallel forces \(P\), \(Q\), \(R\) in a plane are in equilibrium if they intersect a straight line at \(F\), \(G\), \(H\) in such a way that}
\[P:Q:R=GH:HF:FG.\]

Indeed, this gives
\[P+Q+R=0\]
because we always have
\[GH+HF+FG=0\]
\NFolio{MB3}{42}whatever the order of \(F\), \(G\), \(H\) along the straight line. Thus one of the three forces must act in the opposite direction to the other two and, in absolute value, be equal to their sum. Let \(R\) again be that force. Then by the proportion \(GH\) and \(HF\) have the same direction, and \(FG\) the opposite direction. So \(H\) must lie between \(F\) and \(G\), and hence \(R\) between \(P\) and \(Q\). Likewise, we would have found \(P\) lying between \(Q\) and \(R\) and equal in absolute value to the sum of \(Q\) and \(R\) if we had let \(P\) act in the opposite direction to \(Q\) and \(R\).

\SecKey{1.1-s26}§ 26. \Sp{Additions}. \emph{a}) A force \(R'=-R=P+Q\) equal and exactly opposite to \(R\) is the resultant of \(P\) and \(Q\).

\emph{To compose two given parallel forces \(P\) and \(Q\) into one}, draw in their plane a straight line at any angle to their lines of action and call its intersections with \(P\) and \(Q\) respectively \(F\) and \(G\). Now divide the straight line \(FG\) at \(H\) so that
\[GH:HF=P:Q.\]
By the rule of signs this point \(H\) lies either between \(F\) and \(G\) or outside them. In the latter case it lies on the side of \(F\) (where in absolute value \(GH>HF\)) or of \(G\) (where in absolute value \(GH<HF\)). This depends on whether \(P\) and \(Q\) have the same signs, that is, the same directions, or opposite ones, and, in the latter case, on whether \(P\) is greater or less than \(Q\) in absolute value. A force \(R'=P+Q\) drawn through \(H\) parallel to \(P\) and \(Q\) will be the required resultant. In the first of the three cases it has the common direction of \(P\) and \(Q\) and equals the sum of \(P\) and \(Q\). In the other two cases it acts in the direction of whichever is greater, \(P\) or \(Q\), and equals the difference between \(P\) and \(Q\).

\emph{b}) Only in the case \(P=-Q\), that is, when the two forces to be composed form a couple, is it impossible to specify the point \(H\) and hence to construct the resultant of \(P\) and \(Q\) (cf. \Go{en-1.1-s18}{§ 18}, Addition). For then \(R'=0\) and \(GH:HF=1:-1\), so \(GH:FH=1:1\). Since \(F\) and \(G\) are assumed distinct, this proportion cannot strictly be satisfied, but we come the closer to it the farther we move \(H\) out along the line \(FG\) on either side. For the ratios \NFolio{MB3}{43}\[GH:FH=P:-Q\]
then come ever closer to unity, and \(R'\) becomes ever smaller relative to \(P\) and \(Q\).

\emph{In the language of analysis, then, the resultant of a couple is a force of zero intensity at an infinite distance.}

\emph{c}) \emph{Conversely, to resolve a given force \(R'=-R\) into two other forces \(P\) and \(Q\) that are parallel to it and in the same plane}, let a straight line intersect the line of action of \(R'\) and the lines of action of \(P\) and \(Q\), which must also be assumed given, at the points \(H\), \(F\), \(G\). Then from the foregoing we have the equations
\[P=\frac{GH}{FG}\cdot R=\frac{HG}{FG}\cdot R',\quad Q=\frac{HF}{FG}\cdot R=\frac{FH}{FG}\cdot R'\]
which, with due regard for the signs of the segments \(FG\), etc., completely determine the intensities of \(P\) and \(Q\) and their directions relative to \(R'\).

\SecKey{1.1-s27}§ 27. Let us now use the theory of couples to find the resultant of two intersecting forces. Let these forces be represented by \(FA\), \(FB\) (cf. \Go{en-fig-MB3_043.12}{Fig. 12}). Let \(FC\) be the force that balances them, whose line of action also passes through \(F\) and lies in the angle vertically opposite \(AFB\) (axioms V and VII).

Complete the angle \(AFB\) to a parallelogram \(AFBD\). Then the couple \(FA\), \(DB\) is equivalent to the couple \(AD\), \(BF\) (\Go{en-1.1-s20}{§ 20}). Hence the forces \(FA\), \(FB\) are also equivalent to the forces \(AD\), \(BD\), and so the resultant of the first two forces through \(F\) is equivalent to the resultant of the latter two through \(D\). Therefore \(FD\) is the common direction of the two resultants. Now since \(FA\), \(FB\), \(FC\) are in equilibrium, \(CF\) represents the resultant of \(FA\), \(FB\), so \(FD\) and \(FC\) must lie along the same straight line. Similarly, if we complete the angle \(AFC\) to a parallelogram \(AFCE\), we can show that \(FB\) must lie along \(EF\) extended.

\Figs{\OneFig{MB3_043.12}{12}}
It follows that \(AD\) is parallel both to \(FB\) and to \(EF\), and \(AE\) \NFolio{MB3}{44}is parallel both to \(FC\) and to \(DF\). Thus \(ADFE\) is also a parallelogram, so \(FD=EA=CF\), equal to the resultant of \(FA\) and \(FB\). Hence \(FD\) expresses both the direction and the magnitude of this resultant. This gives the famous proposition on the parallelogram of forces:

\emph{If the lines of action of two forces intersect, lay off from their point of intersection along their directions lines proportional to the forces and complete these two lines to a parallelogram. The diagonal of the parallelogram through the intersection of the forces then gives the resultant of the two forces in direction and magnitude.}

\SecKey{1.1-s28}§ 28. \Sp{Additions}. \emph{a}) To resolve a given force \(FD\) into two other forces through \(F\) acting in given directions \(FG\), \(FH\), draw through \(D\) parallels to \(FH\) and \(FG\) meeting \(FG\) and \(FH\) respectively at \(A\) and \(B\), and \(FA\), \(FB\) will be the forces sought.

\emph{b}) The forces \(FA\), \(FB\), \(FC\) are respectively equal to the sides \(FA\), \(AD\), \(DF\) of the triangle \(DFA\) and agree with them in direction as well. If three forces are given only in intensity and we wish to let them act at a point \(F'\) in such a way that they balance one another, construct a triangle \(DFA\) from them. The forces \(F'A'\), \(F'B'\), \(F'C'\) drawn through \(F'\) equal and parallel to the sides of the triangle will then be in equilibrium. If no triangle can be constructed from the three forces, so that one force is greater than the sum of the other two, there is also no way in which they can be in equilibrium when they act at a point.

\emph{c}) In the triangle \(DFA\) formed from the three forces, the angles \(ADF\), \(DFA\), \(FAD\) equal the supplements of the respective angles that the forces acting at \(F\) or \(F'\) make with one another, that is, the supplements of \(BFC\), \(CFA\), \(AFB\).

\emph{All the relations between the sides and angles of a triangle known from trigonometry therefore also hold, when three forces acting at a point are in equilibrium, between the forces themselves and the supplements of the angles they form with one another.} Thus at equilibrium we have the proportion
\[FA:FB:FC=\sin BFC:\sin CFA:\sin AFB\]
that is, each force is proportional to the sine of the angle \NFolio{MB3}{45}formed by the other two forces, just as for three parallel forces in equilibrium each force was in proportion to the distance between the other two. This similarity between the laws for the two kinds of equilibrium stems, as we can readily see, from the fact that parallel forces can also be viewed as intersecting at an infinite distance at infinitely small angles, whose sines are to be taken as proportional to the distances between the parallels. We could therefore have derived equilibrium between parallel forces directly from equilibrium between forces meeting at a point, as the limiting case of the latter.

\ShortRule
\Head{\HeadMark{1.1-h226}{Equilibrium Between Four Forces in a Plane}Equilibrium Between Four Forces in a Plane.}
\SecKey{1.1-s29}§ 29. As can be shown, the propositions just found for equilibrium between three forces in a plane suffice to derive the conditions of equilibrium for any system of forces acting on a free body. In reaching these general conditions, however, I will make no direct use of those propositions. Starting instead from the theory of couples, I will follow a more analytic route that will bring us back to these propositions at the end as the most special cases of the general results. Here let us include just one more simple application of the parallelogram of forces, to a system of four forces in a plane.

\emph{Given the lines of action of four forces in a plane, find the ratios of their intensities on the assumption that the forces balance one another.}

Four straight lines in a plane generally determine three quadrilaterals. In one of them no side, or extension of a side, intersects the opposite side between its endpoints. Let \(ABCD\) (cf. \Go{en-fig-MB3_046.13}{Fig. 13}, next page) be this quadrilateral of the three formed by the lines of action of the four forces.

Call the forces along the lines \(AB\), \(BC\), \(CD\), \(DA\) respectively \(p\), \(q\), \(r\), \(s\). Let the resultant of \(p\) and \(q\), which passes through \(B\), be \(t\), and the resultant of \(r\) and \(s\) through \(D\) be \(u\). \NFolio{MB3}{46}Since \(p\), \(q\), \(r\), \(s\), and consequently \(t\) and \(u\), are to balance one another, \(t\) and \(u\) are equal and act in opposite directions along the diagonal \(BD\). Therefore, if we take \(AB\) rather than \(BA\) as the direction of \(p\), then for the resultant \(t\) to lie inside the angle between \(p\) and \(q\), \(CB\) must be the direction of \(q\). Then \(DB\) is the direction of \(t\), and therefore \(BD\) is that of \(u\) and \(CD\), \(AD\) are the directions of \(r\), \(s\).

\Figs{\OneFig{MB3_046.13}{13}}
Now construct a triangle whose sides \(ab\), \(bc\), \(ac\) are parallel to \(AB\), \(CB\), \(DB\), the directions of \(p\), \(q\), \(t\). Then (\Go{en-1.1-s28}{§ 28}, \emph{b})
\[p:q:t=ab:bc:ac\]
and similarly, if we draw on \(ab\) a second triangle whose sides \(da\) and \(db\) are parallel to \(AD\) and \(AC\), the directions of \(s\) and the resultant of \(p\) and \(s\), we have
\[p:s=ab:da\]
hence
\[s:t=da:ac.\]

Further, since \(s\), \(t\), \(r\) balance one another and \(da\), \(ac\) are parallel to the lines of action of \(s\), \(t\) and, as we have shown, proportional to the forces themselves, \(cd\) is parallel to the force \(r\) and we have the proportion
\[s:r=da:cd\]
and thus the ratios of the intensities of the forces are found.

Note also that the quadrilateral \(abcd\) stands in the same relation to the quadrilateral \(ABCD\) as the latter does to the former. And if the direction of \(p\) agrees with that of \(ab\) rather than \(ba\), the direction of \(q\) must be taken to agree with \(bc\) rather than \(cb\), and so on. The result can thus be stated as follows:

\emph{If in two plane quadrilaterals \(ABCD\) and \(abcd\) the diagonals \NFolio{MB3}{47}of one are parallel to the differently named diagonals of the other, that is, \(AC\) to \(bd\) and \(BD\) to \(ac\), and three sides \(DA\), \(AB\), \(BC\) of one are parallel to the like-named sides \(da\), \(ab\), \(bc\) of the other, then the two remaining sides \(CD\) and \(cd\) are also parallel. And four forces balance one another if their intensities are proportional to the sides of one quadrilateral and their lines of action lie along the corresponding sides of the other quadrilateral, and if their directions agree with those that the order of the vertices gives to the sides of the first quadrilateral.}

\ShortRule
\Head{\HeadMark{1.1-h237}{Chapter Three. On Equilibrium Between Forces in a Plane in General}Chapter Three.\NL On Equilibrium Between Forces in a Plane in General.}
\SecKey{1.1-s30}§ 30. In investigating equilibrium of a system of forces in a plane, by \Sp{the moment of a force about a point in the plane} we mean the moment of the couple (cf. \Go{en-1.1-s23}{§ 23}) formed by the force and a force equal, parallel, and opposite to it drawn through that point. The geometric expression of the moment of the force \(AB\) about the point \(M\) is thus the parallelogram to which the triangle \(MAB\) can be completed, or twice that triangle. The numerical value of the moment, however, is the product of the force and its distance from the point. By \Go{en-1.1-s23}{§ 23} and \Go{en-1.1-s16}{§ 16} this product is to be taken as positive or negative according as the direction of the force, viewed from the point, is, for example, from right to left or from left to right. In other words, it depends on which way the force would rotate the plane about the point if the point were immovable.

The moment of one and the same force is thus proportional to its distance from the point about which it is taken, and can have the same value only at points lying on a line parallel to the force. For two points on \NFolio{MB3}{48}opposite sides of the force, the moments have opposite signs, and for a point on the line of action of the force itself the moment is zero. Finally, no force can have moments about three noncollinear points that are equal in magnitude and sign.

\SecKey{1.1-s31}§ 31. What we called the moment of a couple in Chapter Two is simply the sum of the moments of the two forces forming the couple about an arbitrary point in its plane. For if \(AB\), \(CD\) (cf. \Go{en-fig-MB3_048.14}{Fig. 14}) are the two forces of a couple, and \(M\) is the point of their plane about which the moments are to be taken, draw through \(M\) a force \(FG\) equal, parallel and opposite to \(AB\). Then the moment of \(AB\) about \(M\) is equal to the moment of the couple \(AB\), \(FG\), and the moment of \(CD\) about \(M\) equals the moment of the couple \(CD\), \(GF\). Hence the sum of the moments of \(AB\) and \(CD\) about \(M\) equals the sum of the moments of the couples \(AB\), \(FG\) and \(CD\), \(GF\), which equals the moment of the couple \(AB\), \(CD\), since the couples \(AB\), \(FG\) and \(CD\), \(GF\) together are equivalent to the couple \(AB\), \(CD\).

\Figs{\OneFig{MB3_048.14}{14}}
\emph{A couple therefore has the remarkable property that the sum of the moments of its forces is quite independent of the point about which the moments are taken.}

This sum equals the moment of either force itself when that moment is taken about a point on the line of action of the other force.

Just as we called this constant sum of the moments of the forces of a couple the moment of the couple itself, so in what follows we will call the sum of the moments of the forces of an arbitrary system about a given point in the plane containing the system \Sp{the moment of the system} about that point.

\SecKey{1.1-s32}§ 32. With this understood, let \(AB\), \(CD\), \(EF\), \(\ldots\) (cf. \Go{en-fig-MB3_049.15}{Fig. 15}) be several forces acting in arbitrary directions in a plane. Through an arbitrarily chosen point \(M\) of the plane draw \(A'B'\), \(C'D'\), \(E'F'\), \(\ldots\) respectively equal, parallel, and opposite to the forces \(AB\), \NFolio{MB3}{49}\(CD\), \(EF\), \(\ldots\). Then the system of forces \(AB\), \(CD\), \(EF\), \(\ldots\), which we will call \(S\) for short, is equivalent to the system of couples \(AB\), \(A'B'\); \(CD\), \(C'D'\); \(EF\), \(E'F'\); \(\ldots\), which we will call \(W\), combined with the system of forces \(B'A'\), \(D'C'\), \(F'E'\), \(\ldots\) passing through the point \(M\), which we will call \(V\). For in these last two systems the forces \(A'B'\), \(C'D'\), \(\ldots\) cancel \(B'A'\), \(D'C'\), \(\ldots\), leaving only the forces \(AB\), \(CD\), \(\ldots\) of the first system. We now have four possible cases as regards equilibrium:

\Figs{\OneFig{MB3_049.15}{15}}
1) Each of the two systems \(V\) and \(W\) is in equilibrium on its own, and so is \(S\).

2) \(V\) is in equilibrium on its own but \(W\) is not. Then \(S\) is equivalent to \(W\) and therefore has a couple as its resultant (\Go{en-1.1-s23}{§ 23}).

3) \(W\) alone is in equilibrium. Then \(S\) is equivalent to \(V\) and therefore has a single force as its resultant (\Go{en-1.1-s9}{§ 9}, V).

4) Neither \(V\) nor \(W\) is in equilibrium. But the single force that \(V\) now has as its resultant and the couple that \(W\) has as its resultant can in turn be composed into a single force (\Go{en-1.1-s18}{§ 18}), which is the resultant of \(S\), equivalent to \(V\) and \(W\) together.

\emph{We see from this that a system \(S\) of forces in a plane is either in equilibrium or has a couple or a single force as its resultant.} At the same time, this puts us in a position to state the conditions under which each of these three cases occurs.

\SecKey{1.1-s33}§ 33. First, for the system \(S\) to be in equilibrium, the systems \(V\) and \(W\) must each be in equilibrium on their own. But if the couples \(AB\), \(A'B'\); \(CD\), \(C'D'\); \(\ldots\), of which \(W\) consists, are in equilibrium, then the sum of the moments of these couples is zero (\Go{en-1.1-s23}{§ 23}). Now the moment of the couple \(AB\), \(A'B'\) is the same as the moment of the single force \(AB\) about the point \(M\) on \(A'B'\) (\Go{en-1.1-s31}{§ 31}), and the same holds for the other couples. Thus the sum of the moments of \(AB\), \(CD\), \(EF\), or, more briefly, the moment of the system \(S\) (\Go{en-1.1-s31}{§ 31}), is zero about \(M\). Hence:

\NFolio{MB3}{50}A. \emph{If a system of forces acting in arbitrary directions in a plane is in equilibrium, the moment of the system about every point of the plane is zero.}

From two equivalent systems of forces we can always form a system in equilibrium by adding the forces of one of them, with their directions reversed, to the forces of the other. Now two equal and exactly opposite forces obviously also have equal and opposite moments about the same point. We can therefore also express the preceding proposition as follows:

\emph{Two equivalent systems of forces in a plane have equal moments about one and the same point of the plane.} The moment of a system with a couple or a single force as its resultant is therefore equal to the moment of the couple or of the single force. Taking into account the properties of these latter moments (\Go{en-1.1-s30}{§§ 30}, \Go{en-1.1-s31}{31}), we have:

B. \emph{If a system contained in a plane has a couple as its resultant, the moment of the system is zero about no point of the plane but has one and the same value about all of them.}

C. \emph{If the system reduces to a single force, its moments are zero only about those points of the plane that lie on the line of action of the resultant itself. More generally, the moments of the system about any three noncollinear points are never all equal.}

Since there are no other cases besides A, B and C, we can also reason in reverse:

A*. \emph{If we have a system of forces in a plane and its moments about three noncollinear points of the plane are each zero, the system is in equilibrium and its moment about any fourth point of the plane is also zero.}

B*. \emph{If the moments about those three points are nonzero but have the same value, the system reduces to a couple, and its moment about any fourth point of the plane has that same value.}

C*. \emph{If neither of these two conditions is fulfilled, the system has a single force as its resultant.}

\SecKey{1.1-s34}§ 34. To make a simple application of the preceding results that will also be useful later, consider the parallelogram \(OACB\) (cf. \Go{en-fig-MB3_051.16_a}{Fig. 16}, \emph{a}) and the moment of the three forces represented by \NFolio{MB3}{51}\(OA\), \(OB\), \(CO\) about the three points \(O\), \(A\), \(B\).

Since \(O\) lies on the line of action of each of the three forces, the moment of each about it is zero, and so the sum of these moments, or the moment of the three forces, is also zero.

About \(A\) the moments of \(OB\) and \(CO\) have opposite signs and equal absolute values, because the same is true of the triangles \(AOB\) and \(ACO\) whose doubled areas express these moments. Thus the sum of the moments is zero, and since the moment of \(OA\) about \(A\) is zero, the moment of all three forces about \(A\) is likewise zero.

\Figs{\OneFig{MB3_051.16_a}{16, a}}
In the same way, the moment of these forces about the point \(B\) is shown to be zero.

Thus the moment of the three forces about each of the three points \(O\), \(A\), \(B\) is zero, and these points are noncollinear. The forces are therefore in equilibrium and their moment is zero about any fourth point in their plane. Or, what amounts to the same thing, \(OC\) is the resultant of \(OA\) and \(OB\) (\Go{en-1.1-s27}{§ 27}), and for any point \(H\) in the plane of the forces, the sum of the triangles \(HOA\) and \(HOB\) equals the triangle \(HOC\). That is:

\emph{Take three triangles in a plane with a common vertex \(H\). Let the opposite sides of the three triangles be the two adjacent sides \(OA\) and \(OB\) of a parallelogram and the diagonal \(OC\) through the vertex they share. Then the sum of the first two triangles \(HOA\) and \(HOB\) equals the third \(HOC\).}

For this formula to hold in general, however, we must always take due account of the \Sp{signs of the triangles}. Following the rule for moments given in \Go{en-1.1-s30}{§ 30}, take each triangle as \Sp{positive} or \Sp{negative} according as, viewed from the vertex \(H\) written first in its expression, the direction from the second to the third vertex appears to go right, say, or left. Thus in \Go{en-fig-MB3_051.16_a}{Fig. 16}, \emph{a}, the three triangles \(HOA\), \(HOB\), \(HOC\) have the same sign. In \Go{en-fig-MB3_051.16_a}{Fig. 16}, \emph{b} (next page), by contrast, the point \(H\) is situated so that the triangle \(HOB\) has the opposite sign to the other two.

\NFolio{MB3}{52}In what follows as well, whenever triangle areas are expressed by placing the letters denoting their vertices side by side, we must always take account of the order of the letters and judge the sign of the area by it. To put the preceding rule in an equivalent form, rotate a straight line extending from the point named first about that point, so that its endpoint moves from the second point in the expression to the third and the line itself sweeps out the area of the triangle. Assign the \Sp{area} a \Sp{positive} or a \Sp{negative value} according as the sense of this rotation agrees or disagrees with the sense previously fixed as positive in the plane.

\Figs{\OneFig{MB3_052.16_b}{16, b}}
As is easy to see, of the six possible expressions
\[ABC,\quad BCA,\quad CAB,\quad ACB,\quad BAC,\quad CBA\]
for the area of a triangle with vertices \(A\), \(B\), \(C\), the first three accordingly have the same sign and the last three have the opposite sign to the first three.

\SecKey{1.1-s35}§ 35. \Sp{Additions}. \emph{a}) The geometric proposition of \Go{en-1.1-s34}{§ 34} can also be expressed as follows. In the plane of a triangle \(OCH\) draw through a vertex \(O\) two axes \(m\) and \(n\) intersecting at an arbitrary angle, and project one of the other two vertices, \(C\), onto them by drawing parallels to the axes. Then if \(A\) and \(B\) are the projections of \(C\) onto \(m\) and \(n\), the triangle \(OCH\) equals the sum of the triangles \(OAH\) and \(OBH\), which are formed by substituting the projections in turn for the vertex \(C\) in the expression for the first triangle.

\emph{b}) Similarly, if \(F\) and \(G\) are the projections of \(H\) onto the same axes \(m\) and \(n\), we have
\[\begin{aligned}OAH&=OAF+OAG,\\ OBH&=OBF+OBG.\end{aligned}\]

But since \(O\), \(A\), \(F\) lie on a straight line, as do \(O\), \(B\), \(G\), the triangles \(OAF\) and \(OBG\) are each zero, and so
\[OAH=OAG,\quad OBH=OBF\]
\NFolio{MB3}{53}and consequently
\[OCH=OAH+OBH=OAG+OBF=OAG-OFB.\]

\emph{c}) Taking \(m\), \(n\) as two coordinate axes, \(OA\), \(OB\) are the coordinates of \(C\), and \(OF\), \(OG\) are the coordinates of \(H\). From the last formula it is then easy to express the area of a triangle \(OCH\) with one vertex at the origin in terms of the coordinates of its other two vertices. For in the expression \(OAG\) for a triangle let the first letter \(O\) be the origin, the second \(A\) a point on the axis \(m\), and the third \(G\) a point on the axis \(n\). Let \(\alpha\) be the angle through which the positive part of \(m\) must be turned in the sense previously fixed as positive until it coincides with the positive part of \(n\). Then the area of the triangle \(OAG\), in absolute value as well as in sign, is always given by
\[OAG=\frac{1}{2}\cdot OA\cdot OG\cdot \sin\alpha.\]

For if \(A\) and \(G\) lie on the positive sides of the axes \(m\) and \(n\) from \(O\), and \(\alpha<180^{\circ}\), then all the factors of the product giving the value of \(OAG\) are positive. We can see directly that by the rule at the end of \Go{en-1.1-s34}{§ 34} the area of the triangle \(OAG\) then also has a positive value. It is just as easy to see that if \(A\) moves from the positive to the negative side of \(m\) and \(OA\) thus becomes negative, or if \(OG\) becomes negative, or if \(\sin\alpha\) does, the area of \(OAG\) also changes sign in each case. The latter formula thus holds in general.

If, then, we denote the coordinates of \(C\) by \(a\), \(b\) and those of \(H\) by \(f\), \(g\), we have in every case
\[OAG=\frac{1}{2}ag\sin\alpha,\quad\text{ likewise }\quad OFB=\frac{1}{2}fb\sin\alpha\]
and the formula in \emph{b}) gives \emph{the area of the triangle \(OCH\) in terms of the coordinates of its vertices:}
\[OCH=\frac{1}{2}(ag-fb)\sin\alpha.\]

\SecKey{1.1-s36}§ 36. To judge any given system of forces in a plane readily from the results of \Go{en-1.1-s33}{§ 33} and, if it has a resultant, to calculate it, let us refer all points of the plane to two axes of coordinates \(x\) and \(y\). Let the angle the \(y\)-axis makes with the \(x\)-axis be \(\alpha\) (determine this angle as in \NFolio{MB3}{54}\Go{en-1.1-s35}{§ 35} for the angle of the axis \(n\) with \(m\)).

As before, let us express a force \(P\) acting in the plane by a straight line \(AB\) giving its intensity and direction. Let the coordinates of the point \(A\) be \(x\), \(y\) and those of the point \(B\) be \(x+X\), \(y+Y\). Then \(X\) and \(Y\) are the projections of \(AB\) onto the \(x\)- and \(y\)-axes and thus at the same time represent forces to which the force \(P\) stands in the same relation as the line \(AB\) to its projections.

The force is thus completely determined by \(x\), \(y\), \(X\), \(Y\). The coordinates \(x\), \(y\) give one point on its line of action, and \(X\), \(Y\) give its intensity and the angles its direction makes with the coordinate axes, the angles being given already by the ratio \(X:Y\). For let \(\varphi\) be the angle that the force \(AB=P\) makes with the \(x\)-axis, that is, the angle through which we must turn that axis in the sense previously fixed as positive so that it is parallel to \(P\) and its positive direction agrees with the direction of \(P\) itself and not with the opposite direction. Then by considering the triangle formed by \(AB\) and by the lines through \(A\) and \(B\) parallel to the \(x\)- and \(y\)-axes, we find
\[\frac{P}{\sin\alpha}=\frac{X}{\sin(\alpha-\varphi)}=\frac{Y}{\sin\varphi}\]
from which \(X\) and \(Y\) can be found from \(P\) and \(\varphi\), and conversely \(P\) and \(\varphi\) from \(X\) and \(Y\).

In analytic geometry it is usual to denote a point with coordinates \(x\) and \(y\) by \((x,y)\). I will use this abbreviation here too, and similarly denote by \((X,Y)\) a \Sp{force} whose \Sp{projections onto the axes} of \(x\) and \(y\) are respectively \(X\) and \(Y\).

Accordingly, another force \((X',Y')\) is parallel to \((X,Y)\) if \(X':X=Y':Y\), and the two forces have the same or opposite directions according as the common value of these ratios is positive or negative. The forces \((X,Y)\) and \((-X,-Y)\) thus in general form a couple, but they balance each other if their parallel lines of action coincide. \((X,0)\) expresses a force \(X\) acting parallel to the \(x\)-axis, just as \((0,Y)\) represents the force \(Y\) along a line parallel to the \(y\)-axis, and so on.

\SecKey{1.1-s37}§ 37. Let \(O\) denote the origin. As we know from analytic geometry, and as was also proved by statical considerations in \NFolio{MB3}{55}\Go{en-1.1-s35}{§ 35}, twice the area of the triangle \(OAB\), whose vertices \(A\) and \(B\) have coordinates \(x\), \(y\) and \(x+X\), \(y+Y\) respectively, is given by
\[2OAB=(x[y+Y]-y[x+X])\sin\alpha=(xY-yX)\sin\alpha.\]

\emph{This is also the moment about the origin of the force \((X,Y)\) passing through the point \((x,y)\).}

If we want the moment about some other point \(H\) of the plane, with coordinates \(f\), \(g\), instead of about the origin, taking this point as the origin changes the former coordinates \(x\), \(y\) to \(x-f\), \(y-g\). This gives
\[[(x-f)Y-(y-g)X]\sin\alpha.\]

Thus if we have a system of forces \((X,Y)\), \((X',Y')\), \((X'',Y'')\), \(\ldots\) in a plane, passing respectively through the points \((x,y)\), \((x',y')\), \((x'',y'')\), \(\ldots\), we find the moment of the whole system about the point \(H\), or \((f,g)\), by working out the moment of each force separately by the last formula and adding all these moments.

\emph{If we denote the moment of the system about \(H\) by \((H)\) and write the sums independent of the coordinates of this point as}
\[\begin{aligned}X+X'+X''+\ldots&=A\\ Y+Y'+Y''+\ldots&=B\\ xY-yX+x'Y'-y'X'+\ldots&=N\end{aligned}\]
\emph{then we get}
\[(H)=(gA-fB+N)\sin\alpha.\]

With this expression for the moment of a system of forces in a plane, we can now solve all the problems that belong here without difficulty.

\SecKey{1.1-s38}§ 38. First, for the system to be in equilibrium, the moment must satisfy \((H)=0\) for every position of the point \(H\) in the plane, and hence for all values \(f\) and \(g\) can take (\Go{en-1.1-s33}{§ 33}, A). This is possible only if
\[A=0,\quad B=0,\quad N=0\]
and conversely, when these equations are satisfied, \((H)=0\) for every position of \(H\), and there is thus equilibrium (\Go{en-1.1-s33}{§ 33}, A*).

\emph{These three equations are therefore the necessary and sufficient conditions for equilibrium.}

\NFolio{MB3}{56}The first two say that the sum of the projections of the forces onto the \(x\)-axis and the sum of the projections onto the \(y\)-axis are each zero. The third equation tells us that the moment of the system about the origin is zero. For if we place \(H\) at the origin, \(f\) and \(g\) become zero, giving \((H)=N\sin\alpha\).

We would, incidentally, have reached these three equations of condition by setting the moment equal to zero at only three points \((f,g)\), \((f',g')\), \((f'',g'')\) for which the relation
\[f(g'-g'')+f'(g''-g)+f''(g-g')=0\]
does not hold. This agrees with the fact that if the moment is zero about three noncollinear points of the plane, it also vanishes about all the other points of the plane.

\SecKey{1.1-s39}§ 39. Second, for the system to reduce to a couple, \((H)\) must have a constant value for every position of the point \(H\) and thus be independent of \(f\) and \(g\) (\Go{en-1.1-s33}{§ 33}, B). This leads to the two equations \(A=0\), \(B=0\), which give \((H)\) the constant value \(N\sin\alpha\), which must not be zero. Conversely, if \(A\) and \(B\) are zero, \((H)\) has the same value for all values of \(f\) and \(g\), and the system, unless it is in equilibrium, has a couple as its resultant (\Go{en-1.1-s33}{§ 33}, B*). The sense and magnitude of its moment are given by \(N\sin\alpha\).

The conditions that the sums of the projections of the forces onto the \(x\)- and \(y\)-axes are each zero are therefore necessary and sufficient to ensure that the system, provided it is not in equilibrium, reduces to a couple. Note also that if the forces are projected along parallels to the \(y\)-axis (the \(x\)-axis) onto the \(x\)-axis (the \(y\)-axis), and the sum of the projections is zero, it remains zero if we take any other straight line of the plane as the line of projection instead of the \(x\)-axis (the \(y\)-axis). Thus since the position of the line onto which we project does not enter into the result, we can express it as follows without mentioning that line at all:

\emph{If the forces are projected twice, each time along parallels in a different direction in the plane, and the sum of the projections is zero both times, then the forces balance one another or reduce to a couple, and the sum of the} \NFolio{MB3}{57}\emph{projections is zero for every third direction of the projecting parallels as well.}

If we think of the projections as forces acting along the axis itself onto which we project, then, instead of saying the sum of the projections is zero, we can also say by \Go{en-1.1-s14}{§ 14}, \emph{d} that the projections of the forces are in equilibrium with one another.

\SecKey{1.1-s40}§ 40. If the conditions \(A=0\), \(B=0\) are not fulfilled, the system has a single force as resultant. Let it be \((X_1,Y_1)\) and let \((x_1,y_1)\) be any point on its line of action. Since the resultant, taken in the exactly opposite direction, balances the system, to determine it we need only write down the conditions for equilibrium between the forces of the system and a force \((-X_1,-Y_1)\) passing through the point \((x_1,y_1)\). The equations are (\Go{en-1.1-s38}{§ 38}):
\[\begin{gathered}-X_1+A=0,\quad -Y_1+B=0,\\ -x_1Y_1+y_1X_1+N=0.\end{gathered}\]

This gives
\[X_1=A,\quad Y_1=B,\quad x_1B-y_1A=N.\]

By the first two of these three equations, the projections of the resultant onto the \(x\)- and \(y\)-axes are respectively equal to the sums of the projections of the given forces onto the same axes. In other words (cf. \Go{en-1.1-s39}{§ 39}):

\emph{If the forces and their resultant are projected onto one and the same line of the plane, the projection of the resultant is the resultant of the projections of the forces.}

This determines the magnitude of the resultant and the angles it makes with the axes.

The third equation gives each pair of corresponding values of the coordinates of a point on the line of action of the resultant. It is therefore the \Sp{equation of this line}, whose position is fully determined. The coefficients of \(x_1\) and \(y_1\) also show that this line, as it should, makes the same angles with the \(x\)- and \(y\)-axes as those given for the direction of the resultant by the values of \(X_1\) and \(Y_1\). If \(N=0\), the resultant passes through the origin.

\Sp{Addition}. Just as we have now found the resultant of a system with a single force as its resultant, we can treat the case of \Go{en-1.1-s39}{§ 39}, where \(A\) and \(B\) are zero, by trying to establish equilibrium \NFolio{MB3}{58}by adding two forces. For it is immediately clear that the addition of a single force would prevent the sums of the projections from remaining zero, as equilibrium requires. Let \((-X_1,-Y_1)\), \((-X_2,-Y_2)\), then, be the two new forces and \((x_1,y_1)\), \((x_2,y_2)\) points on their lines of action. For these forces to be in equilibrium with the system, we have
\[\begin{gathered}-X_1-X_2+A=0,\quad -Y_1-Y_2+B=0,\\ -x_1Y_1+y_1X_1-x_2Y_2+y_2X_2+N=0,\end{gathered}\]
and since \(A\) and \(B\) are zero, this gives
\[X_2=-X_1,\quad Y_2=-Y_1\]
that is, the two new forces form a couple (\Go{en-1.1-s36}{§ 36}). The third equation merely says that the moment of this couple equals the moment of the given system. It tells us nothing further about the magnitude or directions of the forces, in agreement with the result of \Go{en-1.1-s39}{§ 39} and with the property that couples can be transferred anywhere in their plane.

\SecKey{1.1-s41}§ 41. Two special cases still deserve particular attention: when all the forces of the system meet at a point and when they are all parallel to one another.

For the first case, take the common intersection of the lines of action as the origin for simplicity. The moment of each force about the origin is thus zero since the origin is on its line of action (\Go{en-1.1-s30}{§ 30}). Hence \(N\), or the sum of all the moments about the origin, is also zero, and only
\[A=0\quad\text{ and }\quad B=0\]
remain as equations of condition for equilibrium of such a system. If they are not satisfied, the system has a resultant \((X_1,Y_1)\) passing through the origin, where
\[X_1=A,\quad Y_1=B\]
that is, \emph{if all the forces of the system meet at a point, the system has a resultant \((A,B)\) passing through the common intersection of the forces.}

\SecKey{1.1-s42}§ 42. \Sp{Additions}. \emph{a}) The two equations \(A=0\), \(B=0\) were found in \Go{en-1.1-s38}{§§ 38} and \Go{en-1.1-s39}{39} to be the conditions under which the moment of an arbitrary system of forces in a plane was zero or, more generally, constant about each \NFolio{MB3}{59}point of the plane. In accordance with the result just found, we can express these \Sp{conditions for the constancy of the moment} in the following way as well:

\emph{The forces must balance one another when they are translated so that their lines of action meet at a point.}

The same follows from \Go{en-1.1-s32}{§ 32}, where, if the system \(S\) is to be in equilibrium or reduce to a couple, the system \(V\), that is, the forces drawn parallel to the forces of the system \(S\) through one and the same point, must be in equilibrium.

\emph{b}) If the system consists of only two intersecting forces, take the direction of one force as the \(x\)-axis and that of the other as the \(y\)-axis, and accordingly denote the forces by \((X,0)\), \((0,Y)\). It follows that
\[A=X,\quad B=Y\]
and the resultant is \((X,Y)\). Thus the resultant of two intersecting forces is found just as a line itself is derived from its two projections, by constructing from the two forces a parallelogram, \Sp{the parallelogram of forces} (\Go{en-1.1-s27}{§ 27}), whose diagonal through the intersection of the forces then represents the magnitude and direction of the resultant.

\emph{c}) The projections of a force onto the two axes are therefore simply the two forces we get by resolving the original force at any point on its line of action into two others parallel to the two axes. If the projections are taken in this sense, it becomes clearer in turn why the preceding method gives the resultant of several forces acting at a point. For
\[X_1=X+X'+\ldots\quad\text{ and }\quad Y_1=Y+Y'+\ldots\]
are the resultants acting along the \(x\)- and \(y\)-axes of the two systems formed by resolving each force of the given system along these two axes. The resultant of \(X_1\) and \(Y_1\), or the force \((X_1,Y_1)\), must therefore be the resultant of the whole system.

\SecKey{1.1-s43}§ 43. The second special case to which we will still give some attention is when all the forces of the system are parallel to one another. To get formulas as simple as possible, take the \(x\)-axis parallel to the forces. Then whatever the direction of the \(y\)-axis, \(Y\), \(Y'\), \(Y''\), \(\ldots\) \NFolio{MB3}{60}are zero. Now \(X\), \(X'\), \(X''\), \(\ldots\) express the forces of the system themselves, and we get
\[B=0,\quad N=-yX-y'X'-y''X''-\ldots.\]

The three conditions of equilibrium (\Go{en-1.1-s38}{§ 38}) thus reduce to two:
\[A=0,\quad N=0\]
that is, \emph{if all the forces of the system are parallel and there is to be equilibrium, the sum of the forces and the sum of their moments about an arbitrary point of the plane must both be zero.}

If \(A=0\) alone holds, the system has a couple as its resultant whose moment equals \(N\sin\alpha\).

If \(A\) is not zero, then the system reduces to a single force. Let this be \((X_1,Y_1)\), as in \Go{en-1.1-s40}{§ 40}, and let \((x_1,y_1)\) be a point on its line of action. Then by the formulas there we have
\[X_1=A,\quad Y_1=0,\quad -y_1A=N.\]

The resultant is therefore \((A,0)\), that is, it is parallel to the \(x\)-axis and hence to the forces of the system, and it is equal to their sum. The distance \(y_1\) of the resultant from any point in the plane is given by the third equation in terms of the forces \(X\), \(X'\), \(\ldots\) and their distances \(y\), \(y'\), \(\ldots\) from that same point:
\[y_1=-\frac{N}{A}=\frac{yX+y'X'+y''X''+\ldots}{X+X'+X''+\ldots}.\]

If this point is taken on the line of action of the resultant itself, so that \(y\), \(y'\), \(y''\), \(\ldots\) are the distances of the forces from their resultant, then \(y_1=0\) and
\[yX+y'X'+y''X''+\ldots=0.\]

For just two forces we have
\[yX+y'X'=0\]
hence
\[y:y'=X':-X\]
that is, the distances of two parallel forces from their resultant are inversely proportional to the forces. The resultant in this special case, as in the general case, is parallel to the forces and equal to their sum. If the forces have the same direction, they lie on opposite sides of the resultant (cf. \Go{en-1.1-s26}{§ 26}).

\ShortRule
\NFolio{MB3}{61}\Head{\HeadMark{1.1-h320}{Geometric Consequences}Geometric Consequences.}
\SecKey{1.1-s44}§ 44. The moment of a system of forces in a plane either has a constant value about all points in the plane (\Go{en-1.1-s39}{§ 39}), including zero when there is equilibrium, or varies from one point to another. In the latter case we can find from the forces of the system a new force, the resultant, with the property that about each point in the plane the moment of the system equals the moment of this new force.

Now the moment of a force \(AB\) about a point \(M\) equals twice the area of the triangle \(MAB\) (\Go{en-1.1-s37}{§ 37}), so the preceding proposition on moments can be stated in purely geometric terms as follows:

\emph{Given a system of straight lines \(AB\), \(CD\), \(\ldots\) in a plane, the algebraic} (\Go{en-1.1-s34}{§ 34}) \emph{sum of the triangles \(MAB\), \(MCD\), \(\ldots\) with these lines as bases and one and the same point \(M\) in the plane as their common apex either has the same value at every position of this point or varies from one position to another. In the latter case we can give a further line in the plane, of such a position and length that for every point of the plane that sum of triangles equals the triangle with the same point as apex and this last line as base.}

Let us now try to prove this proposition by geometry itself. This will give a clearer picture of some of the preceding propositions and an occasion to develop some new relations concerning equilibrium. To give the proof in as general a form as possible, however, we need to state the following propositions first.

\SecKey{1.1-s45}§ 45. \Sp{Lemmas}. 1) Let \(A\), \(B\), \(C\) be three points on a straight line and \(D\) a fourth outside that line. Just as in \Go{en-1.1-s25}{§ 25} we had
\[AC=AB+BC=AB-CB\]
and so on, on prefixing \(D\) we have for the triangle
\[DAC=DAB+DBC=DAB-DCB=\text{ etc.}\]
and the proportion
\[AB:BC:CA=DAB:DBC:DCA.\]
We must, of course, always take due account of the signs of the triangles in accordance with the rule given in \Go{en-1.1-s34}{§ 34}.

\NFolio{MB3}{62}2) If \(M\) is an arbitrary point in the plane of the triangle \(ABC\), then we always have
\[MAB+MBC+MCA=ABC.\]

\Sp{Proof}. At least one of the three straight lines joining \(M\) to the vertices of the triangle, say \(AM\), meets the side \(BC\) opposite the vertex \(A\). If this happens at \(Z\), then by 1) we have
\[\begin{aligned}&\left.\begin{aligned}ABC&=ABZ+AZC\\ MBZ&=MBC+MCZ\end{aligned}\right\}\text{ because }B,\ C,\ Z\\ &\left.\begin{aligned}BZA&=BZM+BMA\\ CAZ&=CAM+CMZ\end{aligned}\right\}\text{ because }A,\ M,\ Z\end{aligned}\]
are on a straight line. Add these four equations and note that by \Go{en-1.1-s34}{§ 34},
\[ABZ=BZA\]
and so on. This gives the equation to be proved. It therefore holds whether \(M\) lies inside or outside the triangle \(ABC\), provided the signs of the triangles are duly considered.

3) By what we have just proved, the algebraic sum of the three triangles that have the sides of a triangle as bases and a point \(M\) in its plane as a common apex equals the original triangle itself and is therefore independent of the position of \(M\). In the same way, for any plane polygon with more sides, the algebraic sum of the triangles that rise from the sides and meet at a common apex \(M\) has the same value at every position of \(M\) in the plane of the polygon.

For if \(A\), \(B\), \(C\), \(D\) are the four successive vertices of a quadrilateral, this sum is
\[\begin{aligned}&MAB+MBC+MCD+MDA\\ ={}&MAB+MBC+MCA+MAC+MCD+MDA,\end{aligned}\]
because
\[MCA+MAC=0.\]
By \Go{en-1.1-s45}{§ 45}, 2 the latter expression for the sum reduces to
\[ABC+ACD\]
and so is independent of \(M\).

Further, if \(A\), \(B\), \(C\), \(D\), \(E\) are the five successive vertices of a plane pentagon, the sum of the five triangles is \NFolio{MB3}{63}\[\begin{aligned}&MAB+MBC+MCD+MDE+MEA\\ ={}&MAB+MBC+MCD+MDA+MAD+MDE+MEA\\ ={}&ABC+ACD+ADE,\end{aligned}\]
and thus is likewise independent of \(M\). In the same way we can show that the sum \(MAB+\ldots\) is independent of \(M\) for any polygon with more sides.

Now if the polygon is an ordinary one, that is, no two of its sides intersect between their endpoints, it is immediately clear that the sum
\[ABC+ACD+\ldots\]
gives its area. By analogy, even when the perimeter crosses itself once or several times before closing, this same sum \(MAB+MBC+\ldots\), which is independent of \(M\) but depends on every side in the same way, must be called \Sp{the area of the polygon}.

If, for example, the four vertices \(A\), \(B\), \(C\), \(D\) of a quadrilateral lie so that of the four sides \(AB\), \(BC\), \(CD\), \(DA\) the first and third intersect between their endpoints at \(G\) (cf. \Go{en-fig-MB3_063.17}{Fig. 17}), then the two triangles in the sum
\[ABC+ACD\]
have opposite signs and the sum equals the difference of the triangles
\[GBC-GAD.\]
This difference is therefore to be regarded as the area of such a quadrilateral, so that if \(DB\) is parallel to \(AC\) and consequently \(GBC\) and \(GAD\) are equal, the area is zero.

\Figs{\OneFig{MB3_063.17}{17}}
We can get a very clear picture of the sum of the triangles
\[MAB+MBC+\ldots\]
if, as in \Go{en-1.1-s34}{§ 34}, we imagine each of these triangles being generated by the movement of a straight line about \(M\), one of its endpoints, while the other endpoint runs along the opposite side \(AB\), or \(BC\), \(\ldots\).

\emph{The sum of the triangles \(MAB\), \(MBC\), \(\ldots\), or the area of the polygon, can thus be considered the area generated when a straight line extends from an arbitrarily chosen point \(M\) in the plane of the polygon and its other endpoint \NFolio{MB3}{64}traces the perimeter of the polygon. Parts of the area traced by motion in opposite senses about \(M\) must, however, be taken to cancel one another.}

As usual, we will express the area of a polygon by putting its vertices side by side in the order in which they follow one another around the perimeter. Thus the quadrilateral \(BCDA\), for example, differs from \(ABCD\) neither in magnitude nor in sign. By contrast, \(ADCB\) denotes a quadrilateral of the same absolute magnitude as the first but of opposite sign, while \(ACBD\) denotes a quadrilateral entirely different from \(ABCD\).

4) If, in the expression \(ABC\) for a triangle, one of the three points, say \(B\), is replaced by another point \(E\) that lies with it on a straight line parallel to the opposite side \(CA\), the new triangle \(AEC\) equals the original triangle \(ABC\) in both absolute magnitude and sign.

\Figs{\OneFig{MB3_064.18}{18}}
5) If \(ABCD\) (cf. \Go{en-fig-MB3_064.18}{Fig. 18}) is a parallelogram and \(M\) is an arbitrary point in its plane, then
\[MAB+MCD=MBC+MDA=\frac{1}{2}ABCD.\]

\Sp{Proof}. Draw through \(M\) a parallel to \(AB\) meeting \(DA\) at \(L\). Then, by \Go{en-1.1-s45}{§ 45}, 4,
\[MAB=LAB\quad\text{ and }\quad MCD=LCD=LBD\]
and consequently
\[\begin{gathered}MAB+MCD=LAB+LBD\\ =BDL+BLA=BDA\text{ (§. 45, 1)}\\ =\frac{1}{2}ABCD;\end{gathered}\]
It can be shown in the same way that
\[MBC+MDA=\frac{1}{2}ABCD.\]

From the point of view of statics, this is plainly the proposition already proved in \Go{en-1.1-s31}{§ 31}, that the sum of the moments of the two forces of a couple has the same value about every point in the plane of the couple.

\SecKey{1.1-s46}§ 46. We now give the proof of the proposition in \Go{en-1.1-s44}{§ 44}. Let \(A_1B_2\), \(B_1C_2\), \(C_1D_2\) (cf. \Go{en-fig-MB3_064.19}{Fig. 19}) be a system of straight lines in \NFolio{MB3}{65}a plane, and consider the sum of the triangles with these lines as bases and any point \(M\) of the plane as their common apex. Through any point \(A\) of the plane draw the line \(AB\) equal and parallel to \(A_1B_2\), through \(B\) draw the line \(BC\) equal and parallel to \(B_1C_2\), and through \(C\) draw the line \(CD\) equal and parallel to \(C_1D_2\). Then (\Go{en-1.1-s45}{§ 45}, 5), wherever the point \(M\) is taken, we have
\[MA_1B_2+MBA=AA_1B_2\]
or
\[MA_1B_2=MAB+AA_1B_2\]
and similarly
\[\begin{aligned}MB_1C_2&=MBC+BB_1C_2,\\ MC_1D_2&=MCD+CC_1D_2.\end{aligned}\]

\Figs{\OneFig{MB3_064.19}{19}}
Add these three equations, set
\[MA_1B_2+MB_1C_2+MC_1D_2=S\]
for the sum of the triangles under investigation and
\[AA_1B_2+BB_1C_2+CC_1D_2=\Delta\]
for the other sum, and note that by \Go{en-1.1-s45}{§ 45}, 3,
\[MAB+MBC+MCD+MDA=ABCD\]
This gives
\[S=ABCD+\Delta-MDA.\tag{\emph{a}}\]

If the construction just given yields the special case in which the last point \(D\) of the broken line \(ABCD\) coincides with the first \(A\), then
\[MDA=0\]
and the polygon \(ABCD\) becomes the polygon \(ABC\) with one side fewer. We get
\[S=ABC+\Delta\]
that is, the sum \(S\) has a constant value for every position of \(M\).

If, however, \(D\) does not coincide with \(A\), let \(D_1A_2\) be a line equal and parallel to the line \(DA\). Then we have
\[MD_1A_2=MDA+DD_1A_2\]
and, substituting the resulting value of \(MDA\) in (\emph{a}),
\[S=ABCD+\Delta+DD_1A_2-MD_1A_2.\]

Now choose the as yet arbitrary distance between the lines \(D_1A_2\) and \(DA\) so that the triangle satisfies
\[DA_2D_1=ABCD+\Delta\]
\NFolio{MB3}{66}and then
\[S=MA_2D_1.\]

\emph{We have thus found a line \(A_2D_1\) with the property that for every position of the common apex \(M\) the sum of the triangles on the given lines \(A_1B_2\), \(B_1C_2\), \(C_1D_2\) equals the triangle on \(A_2D_1\).}

\SecKey{1.1-s47}§ 47. \Sp{Additions}. \emph{a}) The equation \(S=MA_2D_1\) shows that \(S\) is zero when \(M\) lies on \(A_2D_1\) itself, that \(S\) has the same value for all points \(M\) on a line parallel to \(A_2D_1\), and that in general the value of \(S\) is proportional to the distance of \(M\) from \(A_2D_1\).

\emph{b}) If \(A_1B_2\), \(B_1C_2\), \(C_1D_2\) represent forces, then \(A_2D_1\) is their resultant. The magnitude of the resultant of a system of forces and the angles it makes with the forces can therefore also be found by taking the lines proportional to the forces in any order and translating them so that the starting point of each coincides with the endpoint of the immediately preceding one, forming a continuous broken line. The straight line drawn from the starting point of this broken line to its endpoint is then equal and parallel to the resultant. But if the starting point and endpoint of the broken line coincide, so that the forces after translation form a closed polygon, then the system has no single resultant force and either reduces to a couple or is in equilibrium.

\emph{c}) \emph{Forces in a plane represented by the sides of a closed polygon \(ABC\ldots\) are therefore always equivalent to a couple or in equilibrium. The moment of the couple equals \(2MAB+2MBC+\ldots\), that is, twice the area of the polygon, and if this area is found to be zero, there is equilibrium.} So if, for example, \(ABC\ldots\) and \(FGH\ldots\) are two polygons placed arbitrarily in a plane and having equal areas, the two systems of forces \(AB\), \(BC\ldots\) and \(FG\), \(GH\ldots\) are equivalent.

\emph{d}) If \(ABCD\) is a plane polygon and \(A'\), \(B'\), \(C'\), \(D'\) are the projections of its vertices onto a straight line in the plane, whatever angle the parallel projecting lines make with it, then the sum of the projections of the sides equals the expression \NFolio{MB3}{67}\[A'B'+B'C'+C'D'+D'A'\]
and so is always zero. Likewise, summing the projections of the parts of a broken line \(ABCD\) gives
\[A'B'+B'C'+C'D'=A'D'\]
that is, the projection of the straight line drawn from the start to the end of the broken line. Now the magnitude of the projection of a line does not change when the line is translated. So if the sum of the triangles in \Go{en-1.1-s46}{§ 46} is the same at all points of the plane, the sum of the projections of the lines of the system onto every straight line of the plane is zero. But if the system has a resultant, the sum of the projections equals the projection of the resultant.

Conversely, suppose the sum of the projections is zero for a certain direction of the projecting lines. If the lines of the system are joined into a broken line by translation, then we conclude that the starting point and endpoint of that broken line lie on a line parallel to the projecting lines. Therefore, if the sum of the projections is zero for each of two different directions of the projecting lines, the start and end of the broken line coincide and we get a closed polygon. Otherwise the line through the starting point and endpoint would have to be parallel to the two different directions of the projecting lines at once. The condition for the sum of the triangles to remain constant from one point of the plane to the next can therefore also be stated by saying that the sum of the projections of the lines of the system is zero for two different directions of the projecting lines, and thus also for all other directions (cf. \Go{en-1.1-s39}{§§ 39} and \Go{en-1.1-s40}{40}).

\emph{e}) If all the lines of the system intersect at a point \(O\), the sum of the triangles is zero for that point and hence also zero for every other point if the sum is constant. But if it varies, the system has a resultant passing through \(O\), since a variable sum is zero only at points on the line of action of the resultant. Thus if we take the point \(O\) as our starting point when constructing the broken line, the line from \(O\) to the end of the broken line is the resultant itself and does not merely run parallel to it. Applied to a system of just two intersecting lines, this leads directly to the geometric proposition of \Go{en-1.1-s34}{§ 34}, as is immediately clear.

\NFolio{MB3}{68}\emph{f}) If all the lines of the system are parallel, the preceding broken line becomes a single straight line parallel to those of the system. The resultant, if there is one, is therefore also parallel to the lines of the system and equal to their algebraic sum.

\SecKey{1.1-s48}§ 48. \Sp{Problem}. \emph{For a system of forces (lines) contained in a plane, the moments of the system (the sums of the triangles) about three points \(A\), \(B\), \(C\)} (cf. \Go{en-fig-MB3_068.20}{Fig. 20}) \emph{of the plane that are not on a straight line are given as \((A)\), \((B)\), \((C)\). To find the resultant and the moment \((M)\) about any fourth point \(M\) of the plane.}

\Sp{Solution}. 1) The moments \((A)\), \((B)\), \((C)\) are proportional to the distances of the points \(A\), \(B\), \(C\) from the resultant (\Go{en-1.1-s47}{§ 47}, \emph{a}). But if the resultant cuts the straight line \(BC\) at \(D\), the distances of the points \(B\) and \(C\) from the resultant are in the ratio of \(BD\) to \(CD\). Divide \(BC\), then, at \(D\) so that, with signs taken into account,
\[BD:CD=(B):(C)\]
and similarly divide \(CA\) at \(E\) so that
\[CE:AE=(C):(A)\]
Then \(D\) and \(E\) are two points on the resultant, whose position is thus found. And if we also divide \(AB\) at \(F\) in the ratio
\[AF:BF=(A):(B),\]
then \(F\) must lie on the resultant, and hence on \(DE\). Now if we take a segment \(GH\) on \(DE\) of such a length that the triangle satisfies
\[AGH=\frac{1}{2}(A),\quad[\text{or }\quad BGH=\frac{1}{2}(B),\quad\text{ or }\quad CGH=\frac{1}{2}(C)]\]
then \(GH\) is the magnitude of the resultant.

\Figs{\OneFig{MB3_068.20}{20}}
2) About the point \(M\) the moment is \((M)=2MGH\). But without first determining the resultant \(GH\), we can also find the moment about the fourth point directly from the relative positions of the four points \(A\), \(B\), \(C\), \(M\) and the moments about the first three. Let \(BC\) be intersected by \(AM\) at \(N\), and let \((N)\) be the moment about the point \(N\). Then, as before, we have the proportion
\[BD:CD:ND=(B):(C):(N).\]

\NFolio{MB3}{69}But we have the identity
\[\begin{aligned}0&=BD(CD-ND)+CD(ND-BD)+ND(BD-CD)\\ &=BD\cdot CN+CD\cdot NB+ND\cdot BC.\end{aligned}\]
If we substitute \((B)\), \((C)\), \((N)\) for the proportional segments \(BD\), \(CD\), \(ND\), we get
\[CN\cdot (B)+NB\cdot (C)+BC\cdot (N)=0\]
the relation between the moments about three points on a straight line. We get it by multiplying each distance in the equation between the distances of the points from one another by the moment about the remaining point in each case.

Similarly, along the straight line \(AMN\) we have
\[MN\cdot (A)+NA\cdot (M)+AM\cdot (N)=0.\]

But we have the proportion
\[CN:NB=MCN:MNB=ACN:ANB\text{ (§. 45, 1),}\]
and hence
\[\begin{aligned}&=CNM-CNA:BMN-BAN\\ &=CAM:BMA=MCA:MAB,\end{aligned}\]
and likewise
\[MN:NA=MBC:ACB.\]

This turns the two preceding equations into
\[\begin{aligned}MCA\cdot (B)+MAB\cdot (C)-(MCA+MAB)(N)&=0,\\ MBC\cdot (A)+ACB\cdot (M)-(MBC+ACB)(N)&=0.\end{aligned}\]

Adding these equations, since the coefficient of \((N)\) drops to zero (\Go{en-1.1-s45}{§ 45}, 2), we get
\[MBC\cdot (A)+MCA\cdot (B)+MAB\cdot (C)=ABC\cdot (M)\]
which is therefore the desired relation between the moments about any four points of the plane. As we see, it arises directly from the equation (\Go{en-1.1-s45}{§ 45}, 2) between the four triangles that can be formed from the four points, by multiplying each of these triangles by the moment about the point it leaves out.

\SecKey{1.1-s49}§ 49. \Sp{Additions}. \emph{a}) From the first part of the solution follows the familiar proposition:

\emph{The product of the three ratios in which the three sides of a triangle \(ABC\) are cut by a fourth straight line \(DEF\),}
\[(BD:CD)(CE:AE)(AF:BF)\]
\emph{is equal to unity.}

\NFolio{MB3}{70}\emph{b}) If in the last equation we substitute the values of the moments \(2AGH\), \(2BGH\), \(\ldots\) for \((A)\), \((B)\), \(\ldots\), we get
\[MBC\cdot AGH+MCA\cdot BGH+MAB\cdot CGH=ABC\cdot MGH\]
an equation that must always hold however the six points \(A\), \(B\), \(C\), \(G\), \(H\), \(M\) lie in the plane.

If \(M\) is allowed to coincide with \(H\), we get
\[HBC\cdot AGH+HCA\cdot BGH+HAB\cdot CGH=0\]
an equation between six triangles having a common apex \(H\) and having as bases the four sides and two diagonals of a quadrilateral \(ABCG\).

\ShortRule
\Head{\HeadMark{1.1-h370}{Chapter Four. On Equilibrium Between Couples in Space}Chapter Four.\NL On Equilibrium Between Couples in Space.}
\SecKey{1.1-s50}§ 50. \Sp{Theorem}. \emph{Two equal couples that lie in two parallel planes and have the same sense are equivalent.}

\Sp{Proof}. Let \(AB\), \(CD\) (cf. \Go{en-fig-MB3_070.21}{Fig. 21}) be one couple and \(EG\) the plane of the other couple \(EF\), \(GH\), parallel to the plane of the first couple. Place the other couple in its plane so that its forces are parallel to those of the first. Assume in addition that the four points \(A\), \(D\), \(E\), \(H\) lie in a plane, so that, since the two couples are equal, their four forces represent four parallel edges of a parallelepiped. Then if \(M\) is the intersection of \(AH\) with \(DE\) and \(N\) the intersection of \(BG\) with \(CF\), \(M\) and \(N\) are also the midpoints of those lines, and \(MN\) is equal and parallel to the four forces.

\Figs{\OneFig{MB3_070.21}{21}}
Now the couple \(AB\), \(CD\) is equivalent to the couples \(AB\), \NFolio{MB3}{71}\(NM\) and \(CD\), \(MN\). The former of these is equivalent to \(MN\), \(GH\), and the latter to \(NM\), \(EF\) (\Go{en-1.1-s17}{§ 17}). Consequently the couple \(AB\), \(CD\) is equivalent to \(MN\), \(GH\), \(NM\), \(EF\), that is, to the couple \(EF\), \(GH\).

\Sp{Consequence}. \emph{A couple can therefore be transferred anywhere in its plane or in any plane parallel to it.}

The conditions for equilibrium between couples lying in parallel planes are also exactly the same as those found above for couples contained in one and the same plane.

\SecKey{1.1-s51}§ 51. \Sp{Theorem}. \emph{Two couples lying in two nonparallel planes cannot balance each other. They are equivalent to a couple whose plane passes through the line of intersection of those planes or} (\Go{en-1.1-s50}{§ 50}) \emph{is parallel to that line.}

\Sp{Proof}. On an arbitrarily chosen segment \(AN\) of the line of intersection (cf. \Go{en-fig-MB3_071.22}{Fig. 22}), draw in the planes of the two couples two parallelograms \(ANCB\) and \(ANED\) equal in sense and area to the moments of the couples. Then \(NC\), \(BA\) and \(NE\), \(DA\) can be taken as the two couples themselves. Now if the resultant of \(NC\) and \(NE\) is \(NG\) and that of \(BA\) and \(DA\) is \(FA\), then, as follows already from \Go{en-1.1-s15}{§ 15}, \(NG\), \(FA\) are equal, parallel, and opposite and therefore form a couple whose plane passes through \(NA\) and which is equivalent to the two given couples.

\Figs{\OneFig{MB3_071.22}{22}}
\Sp{Consequences}. \emph{a}) Three couples can balance one another only if their planes coincide, are parallel to one another, or are all parallel to one and the same straight line, that is, in general, if their planes do not form a solid angle. Two couples, however, are in equilibrium \NFolio{MB3}{72}if and only if they lie in the same plane or in parallel planes, have opposite senses, and have equal moments.

\emph{b}) Since two couples, even if they do not lie in a plane, either have a resultant couple or are in equilibrium, \emph{for any system of couples whatever we can keep composing two of them at a time, which lowers their number by one at each step. The system then either reduces to a single couple or is in equilibrium, the latter if the last two couples to be composed are in equilibrium.}

\SecKey{1.1-s52}§ 52. Without using what was shown about the composition of single forces from \Go{en-1.1-s24}{§ 24} onward, we can draw the following further conclusions from the construction in \Go{en-1.1-s51}{§ 51}.

Take an arbitrary point \(M\) in the plane \(CNEG\) and draw through it \(MH\), \(MI\), \(MK\) equal and parallel to \(NC\), \(NE\), \(NG\). Then \(KM\) is the resultant of \(HM\) and \(IM\), and so the couples \(NC\), \(HM\) and \(NE\), \(IM\) taken together are equivalent to the couple \(NG\), \(KM\). Consequently (\Go{en-1.1-s22}{§ 22}), for the parallelograms we have
\[NCHM+NEIM=NGKM\tag{\emph{a}}\]
and hence for their halves, or the triangles,
\[MNC+MNE=MNG\]
and hence for the pyramids that have these coplanar triangles as bases and the point \(A\) as their common apex,
\[MNCA+MNEA=MNGA\]
We can also regard these three pyramids as having \(M\) for their common apex and bases \(NCA\), \(NEA\), \(NGA\) in the planes of the couples \(NC\), \(BA\); \(NE\), \(DA\); \(NG\), \(FA\) and equal to half their moments. But \(M\) is an arbitrary point in the plane \(CNE\), and this plane is itself arbitrary, because the point \(N\) on the intersection of the planes \(AC\), \(AE\) and the angles \(ANC\), \(ANE\) are arbitrary. Hence \(M\) is an arbitrary point anywhere in space, and we have thus arrived at the following proposition:

If the planes of two couples and of their resultant couple meet at a point \(N\) (and hence along one and the same straight line through that point), take the three pyramids with an arbitrary other point \(M\) as their common apex and with bases in the planes of the couples and proportional to their moments. The \NFolio{MB3}{73}sum of the two pyramids belonging to the two couples to be composed equals the pyramid of the resultant couple.

We must also take due account of the signs of the pyramids. For in equation (\emph{a}) any two parallelograms have the same sign only if the couples to which they belong have the same sense. And according as two such couples, for instance \(NC\), \(HM\) and \(NE\), \(IM\), have the same or opposite senses, the couples \(NC\), \(BA\) and \(NE\), \(DA\) obviously appear to have the same or opposite senses when viewed from \(M\) looking down on the plane of each couple. The signs of the pyramids must therefore follow the senses in which the couples on whose areas they are constructed appear when viewed from \(M\).

The proposition just proved holds for two couples to be composed and for any greater number. For denote two couples briefly by \(p\) and \(p'\) and their resultant couple by \(r\), and let \(Mp\) express the pyramid whose apex is \(M\) and whose base is the parallelogram of the couple \(p\) in both position and magnitude, and so on. If the planes of the three couples pass through one and the same point \(N\), then
\[Mp+Mp'=Mr.\]

Now add to the couples \(p\), \(p'\) a third couple \(p''\) whose plane also passes through \(N\), whether or not its plane also passes through the common line of intersection of \(p\), \(p'\), \(r\). If this couple \(p''\) combined with \(p\) and \(p'\), or with \(r\), gives the couple \(r'\) as its resultant, then, if we draw the plane of \(r'\) through \(N\) as well, we have
\[Mr+Mp''=Mr'\]
and therefore
\[Mp+Mp'+Mp''=Mr'\]
and so on for still more couples drawn through the same point \(N\), provided here too that any two pyramids are taken with the same or opposite signs according as the couples to which they belong appear to have the same or opposite senses when viewed from \(M\).

\emph{Thus given a system of couples in space whose planes meet at one and the same point \(N\), the algebraic sum of the pyramids with any other point \(M\) as their common apex and with bases contained in the planes of the couples and proportional to their moments equals a pyramid with the same apex \(M\) and with a base \NFolio{MB3}{74}contained in the plane of the resultant couple drawn through \(N\) and proportional to its moment.}

\emph{But if the couples are in equilibrium and have no resultant couple, the sum of the pyramids is zero for every position of \(M\).}

For then each couple, for example \(p\), taken in the opposite sense, is the resultant of all the others, and reversing the sense of a couple also reverses the sign of its pyramid. Thus we have
\[-Mp=Mp'+Mp''+\ldots\]
and consequently
\[Mp+Mp'+Mp''+\ldots=0.\]

\SecKey{1.1-s53}§ 53. Let us return once more to the construction in \Go{en-1.1-s51}{§ 51} and suppose the parallelograms \(AC\), \(AE\) (cf. \Go{en-fig-MB3_071.22}{Fig. 22} on p. 71), drawn in the planes of the two couples to be composed on the intersection \(AN\) of those planes and equal to the moments of the couples, have been made right-angled. Then by the construction \(AG\) is also a rectangle, the two couples \(CN\), \(AB\); \(EN\), \(AD\) and their resultant couple \(GN\), \(AF\) have equal arms, all equal to \(AN\), the single forces \(CN\), \(EN\) and \(GN\) are consequently proportional to the moments of the couples, and the angles between these forces equal the angles at which the planes of the couples intersect. To compose two couples lying in two nonparallel planes, we can therefore also place two straight lines proportional to the moments of the couples together at the same angle as the planes make with each other, and find the resultant of these lines considered as forces. The moment of the resultant couple is then proportional to this resultant, and its plane makes the same angles with the planes of the given couples as the resultant makes with the two lines.

Since the angle between two planes is always equal to the angle between two normals to those planes, the rule for composing two couples can also be stated as follows.

Through an arbitrary point \(O\) draw two lines \(OP\), \(OQ\) that meet the planes of the two couples at right angles and are proportional to their moments. Find the resultant of these lines, say \(OR\) (the diagonal of the parallelogram \(POQR\)). A \NFolio{MB3}{75}couple whose plane is perpendicular to \(OR\) and whose moment is proportional to the line \(OR\) will be the required resultant. As for the sense of the couples, note that if we take the directions from \(P\) to \(O\), from \(Q\) to \(O\), and from \(R\) to \(O\) in turn as the direction from the observer's head to their feet, each corresponding couple must appear to have the same sense.

To state this rule for composing two couples more simply, we will call straight lines perpendicular to the planes of the couples, whose lengths are proportional to their moments and whose directions are chosen so that the respective couples have the same sense relative to them, the \Sp{axes of the couples}. If all the axes are drawn through one and the same point, the resultant of the axes of the two couples to be composed is then the axis of the resultant couple. It is easy to see that this same simple rule holds for any greater number of couples to be composed.

\emph{Thus in every case the composition of couples comes down to the composition of single forces that meet at a point.}

If the forces represented by the axes of the couples are in equilibrium, the couples themselves are in equilibrium as well.

\SecKey{1.1-s54}§ 54. Yet another method of composing couples that lie in different planes rests on the following observations.

1) In the parallelogram \(ABCD\), the force \(CA\) is equivalent to the forces \(CB\), \(CD\). Hence \(BC\), \(CA\), \(AB\) are equivalent to \(CD\), \(AB\). That is, three forces represented in direction and magnitude by the three sides of a triangle are equivalent to a couple that lies in the plane of the triangle (or in a plane parallel to it) and whose moment is given by twice the area of the triangle (cf. \Go{en-1.1-s47}{§ 47}, \emph{c}).

2) Let \(A\), \(B\), \(C\), \(D\) be the four vertices of a triangular pyramid. On each of its six edges let two opposite forces proportional to the edge act, \(AB\), \(BA\), \(AC\), \(CA\), etc. These twelve forces balance one another in pairs and thus all together. But we can also group them in threes so as to get four couples acting in the four \NFolio{MB3}{76}faces of the pyramid. First there is the couple to which the three forces \(AB\), \(BC\), \(CA\) in the plane \(ABC\) reduce, whose moment is twice the area of the triangle \(ABC\), and likewise three further couples whose planes and moments are determined by the triangles \(CBD\), \(CDA\), \(ADB\).

Thus four couples acting in the four faces of a pyramid balance one another if their moments are proportional to the faces themselves and if they appear to an observer to have the same sense whenever the direction from their head to their feet goes from the outside of the face to the inside.

3) If the forces of three of these four couples, for example those acting in \(CBD\), \(CDA\), \(ADB\), are reversed so that \(2\cdot DBC\), \(2\cdot DCA\), \(2\cdot DAB\) now express the moments of the couples, these couples together are equivalent to the fourth, whose moment is \(2\cdot ABC\). But the triangles \(DBC\), \(DCA\), \(DAB\) can also be viewed as the projections of the triangle \(ABC\) onto the planes of these three triangles along lines parallel to \(DA\), \(DB\), \(DC\), respectively. In this projection any figure in the plane \(ABC\), for example the parallelogram of a couple, is to its projection onto one of the three planes \(DBC\), etc., as the triangle \(ABC\) is to the triangle \(DBC\), etc.

\emph{Thus if we project a couple onto three planes that meet at a point at arbitrary angles, always taking the projecting lines parallel to the intersection of the other two planes, we get three couples that together are equivalent to the original couple.}

4) To find the resultant couple of several given couples, therefore, project each of them as described onto three planes that meet at a point. In each of these planes the resultant couples are equivalent (\Go{en-1.1-s23}{§ 23}) to a single one whose moment is the sum of their moments. Thus the given couples all reduce to three acting in the three planes, which can in turn be composed into one couple by combining two at a time.

5) If the moment of the projections is zero in each of the three planes, equilibrium holds in each plane and hence among the given couples themselves. Conversely, if the given couples are to be in equilibrium, this must \NFolio{MB3}{77}hold separately among the projections in each plane, and hence the moment of the projections in each plane must be zero. For if the moment of the projections were zero in only two planes, the system would reduce to a couple in the third plane. If the moment were zero in only one or in none of the three planes, we would be left with two couples in two nonparallel planes or three couples whose planes meet at only one point. By \Go{en-1.1-s51}{§ 51}, \emph{a}, equilibrium would be just as impossible in either case.

6) Suppose we have reduced all the couples of the system to three couples in three coordinate planes, with moments \(L\), \(M\), \(N\), and composed these three couples into a single one with moment \(W\). Then by projecting \(W\) onto the three planes we must recover the three moments \(L\), \(M\), \(N\) themselves. For if the projections of \(W\) gave three couples with moments \(L'\), \(M'\), \(N'\) different from the former ones, then since both \(L\), \(M\), \(N\) and \(L'\), \(M'\), \(N'\) are equivalent to \(W\), the three couples whose moments are \(L'-L\), \(M'-M\), \(N'-N\) would have to be in equilibrium. As we just showed, this is possible only if
\[L'-L=0,\quad M'-M=0,\quad N'-N=0\]
hence, etc.

\SecKey{1.1-s55}§ 55. \Sp{Additions}. \emph{a}) If \(ABCD\) is a quadrilateral, whether it lies in a plane or not, the four forces \(AB\), \(BC\), \(CD\), \(DA\) are equivalent to the forces \(AB\), \(BC\), \(CA\) and \(AC\), \(CD\), \(DA\), and thus (\Go{en-1.1-s54}{§ 54}, 1) to two couples whose planes and moments are given by the triangles \(ABC\) and \(ACD\). Hence they are always equivalent to a single couple which, if the quadrilateral is planar, lies in its plane and has for its moment twice the sum of the two triangles, that is, twice the area of the quadrilateral. We can do the same for any polygon with more sides by dividing it into triangles along its diagonals, and can therefore state the following general proposition.

\emph{A system of forces represented in direction and intensity by the sides of any polygon can always be reduced to a couple which, if the polygon is planar, lies in its plane and has a moment equal to twice the area of the polygon.}

\emph{b}) In a similar way the proposition on the triangular pyramid in \Go{en-1.1-s54}{§ 54}, 2 can be generalized and extended to any polyhedron. \NFolio{MB3}{78}Every edge of a polyhedron is a side common to two of its bounding faces. If the sense of each face is chosen to appear the same for all the faces to an eye looking down on their outsides, then for any two adjoining faces their common side has opposite directions in their perimeters. For example, the edge \(BC\) of the pyramid \(ABCD\) above is the side \(BC\) of the face \(ABC\) and the side \(CB\) of the face \(CBD\). Thus if we let every side of each face, taken in the sense just described, represent a force, these forces balance one another in pairs. At the same time all the forces belonging to the perimeter of one and the same face are equivalent to a couple whose moment is proportional to the area of that face. We therefore conclude as follows.

\emph{A system of couples whose planes and moments are represented by the faces of a polyhedron, and which all have the same sense when all the faces are viewed from the same side (from the outside or the inside), is in equilibrium.}

\emph{c}) By \Go{en-1.1-s54}{§ 54}, 6, the moment \(L\) of the projection of a system of couples onto an arbitrary plane equals the moment of the projection of the resultant couple \(W\) onto the same plane. Now the moment of the projection of a couple \(W\) onto a plane parallel to its own plane equals the moment of the couple itself, whatever angle the projecting lines make with the two parallel planes. And if we project a couple \(W\) onto any other plane along lines lying in its own plane, the moment of the projection is always zero. Hence the plane of the couple to which a system of couples can be reduced, which we call \Sp{the principal plane of the system}, has the following two properties.

\emph{First, the moment of the projection of the system onto the principal plane always has the same magnitude, whatever angle the projecting lines make with that plane. Second, if the system is projected along lines parallel to the principal plane onto any other plane that is not parallel to it, the moment of the projection is zero.}

Incidentally, \Go{en-1.1-s50}{§ 50} alone shows that the position of the principal plane is determined only as far as the angles it makes with the planes of the couples in the system. That is, there is a system of parallel planes, any of which can be taken as the principal plane.

\NFolio{MB3}{79}A third noteworthy property of the principal plane is the following.

\emph{If the projecting lines always meet the plane of projection at right angles, the moment of the projection onto the principal plane is greater than the moment of the projection onto any other plane.}

For the moment of the projection of the system always equals the moment of the projection of the resultant couple, and this couple lies in the principal plane. So if projections are perpendicular, the moment of the projection of the system onto any plane equals the moment of the resultant couple multiplied by the cosine of the angle that plane makes with the principal plane. It is therefore greatest when this angle is zero, that is, when the plane of projection is parallel to the principal plane. If this angle is a right angle, so that the projection plane is perpendicular to the principal plane, the cosine of the angle, and hence the moment of the projection of the system, is zero. This also follows directly from the fact that the projecting lines are then parallel to the principal plane. Finally, it is just as easy to see the following.

\emph{For all planes that make equal angles with the principal plane, the moment of the projection has the same magnitude.}

\SecKey{1.1-s56}§ 56. All the preceding propositions can also be expressed \Sp{in purely geometrical terms}, by replacing the system of couples with a system of bounded surfaces in different planes and replacing the moment of the projection onto an arbitrary plane with the sum of the projections of the surfaces onto that plane. Thus if the three algebraic sums of the projections of such a system of surfaces onto three planes that meet at only one point are individually zero, the sum of their projections onto any fourth plane is zero as well. If, however, that sum vanishes in none of the three planes, or at any rate fails to vanish in at least one of them, we can always specify a plane making definite angles with the planes of the system, the principal plane of the system, and a figure of definite area in that plane, the resultant surface. The sum of the projections of the given surfaces onto any plane is then equal to the projection of the resultant surface. Hence, if only perpendicular projections are allowed, the sum of the projections onto the principal plane is the greatest of all and equals the resultant surface itself, and so on.

Finally, a system of forces represented by the sides \NFolio{MB3}{80}of a polygon reduces to a couple even when the polygon is nonplanar (\Go{en-1.1-s55}{§ 55}, \emph{a}). We can thus extend the geometrical propositions just stated still further by replacing surfaces contained in planes with nonplanar polygons or even with closed curves of double curvature. For example, for every such curve there must be a principal plane with the property that when the curve is projected along lines parallel to that plane onto any other plane that is not parallel to it, the area of the projection is zero. Hence the projection must be a closed curve that intersects itself once or more (cf. \Go{en-1.1-s45}{§ 45}, 3).

\Sp{Addition}. If the system consists of bounded planes, then by \Go{en-1.1-s52}{§ 52} we can add the following property of the principal plane. Let all the planes of the system and the principal plane pass through one and the same point. Then the sum of the pyramids with an arbitrary point for their common apex and the bounded planes as bases equals the pyramid with that same apex and the resultant surface in the principal plane as its base.

This equality between pyramids still holds even if the planes of the system do not meet at a point and have any other fixed positions. The principal plane then also has a fully determined position, provided that there is such a plane and that the sum of the pyramids with the surfaces of the system as bases is not the same for every position of the common apex, as can also happen.

This last proposition follows easily from the preceding one by means of the lemma that the algebraic sum of two pyramids on two equal, parallel surfaces of opposite sense is constant for all positions of their common apex. Yet neither this lemma nor the proposition that it establishes has an exact counterpart in statics.

\NFolio{MB3}{81}\Head{\HeadMark{1.1-h422}{Chapter Five. On Equilibrium Among Forces in Space in General}Chapter Five.\NL On Equilibrium Among Forces in Space in General.}
\SecKey{1.1-s57}§ 57. Let \(AB\), \(CD\), \(EF\), \(\ldots\) be several forces acting on a rigid body in arbitrary directions in space. Through any point \(N\) of the body draw \(A'B'\), \(C'D'\), \(E'F'\), \(\ldots\) equal and parallel to \(AB\), \(CD\), \(EF\), \(\ldots\), respectively, and in the opposite directions. Then, as in \Go{en-1.1-s32}{§ 32}, the system of forces \(AB\), \(CD\), \(\ldots\), which we will call \(S\), is equivalent to the system \(V\) of single forces \(B'A'\), \(D'C'\), \(\ldots\) passing through \(N\) together with the system \(W\) of couples (\(AB\), \(A'B'\)), (\(CD\), \(C'D'\)), \(\ldots\). As in the place cited, only four cases can occur. The two systems \(V\) and \(W\) may each be in equilibrium, or only \(V\) may be, or only \(W\) may be, or neither may be. Thus the system \(S\) itself is either in equilibrium, or reduces to a couple \(w\) (\Go{en-1.1-s51}{§ 51}, \emph{b}), or to a single force \(v\), or to a couple \(w\) and a single force \(v\) together.

The last case, which is the most general, calls for further discussion. If \(v\) lies in the plane of \(w\), the two can be reduced to a single force, as in the third case. The same holds if \(v\) runs parallel to the plane of \(w\). For we need only move the couple \(w\) parallel to itself (\Go{en-1.1-s50}{§ 50}) until it lies in the same plane as \(v\), and can then combine it with \(v\) as before.

If, however, \(v\) intersects the plane of \(w\), the single force \(v\) and the two forces of \(w\) cannot be reduced to one force, but they can always be reduced to two. For we can move the couple \(w\) in its plane so that one of its forces passes through the intersection of the plane with \(v\) and thus meets \(v\) itself, and then combine this force with \(v\). The resultant of this combination and the other force of the couple \(w\) are then the two forces equivalent to \(v\) and \(w\). It is also clear that they do not lie in a plane.

Conversely, two forces \(v\) and \(v'\) that \NFolio{MB3}{82}do not lie in a plane can likewise always be turned into a couple and a single force. For through an arbitrary point on the line of action of \(v'\) we can draw two forces equal and parallel to \(v\) and opposite to each other, so that they balance each other. One of them then forms a couple with \(v\), and the other can be composed with \(v'\) into a force that intersects the plane of the couple.

\emph{But two forces that do not lie in a plane, and hence also a couple \(w\) and a force \(v\) intersecting its plane, cannot be reduced to a single force.} Thus this \(w\) and \(v\) cannot be brought into equilibrium with a single force \(v'\). The proof is as follows. Suppose equilibrium among \(w\), \(v\), and \(v'\) were possible. First, the force \(v'\) cannot lie in the same plane as \(v\). For it would then either be in equilibrium with \(v\) or form a couple with \(v\) or combine with \(v\) into a single force. In the first case \(w\) would remain, in the second we would have besides \(w\) a second couple outside the plane of \(w\), and in the third we would have besides \(w\) a single force. Thus there would be equilibrium in none of these three cases. Suppose, second, that \(v\) and \(v'\) do not lie in a plane. As we have just seen, they can be turned into a couple \(w'\) and a single force. The latter would then have to balance the couple formed by composing \(w\) and \(w'\), which is likewise impossible (\Go{en-1.1-s18}{§ 18}, Addition). Hence, etc.

\emph{In view of all this, four cases must be distinguished for a system \(S\) of forces in space. It is either in equilibrium or can be reduced to a couple, to a single force, or to two forces that do not lie in a plane.}

The first of these cases occurs if the systems \(V\) and \(W\) are each in equilibrium on their own. The second occurs if only \(V\) is in equilibrium. The third occurs if only \(W\) is in equilibrium, or if \(W\) reduces to a couple whose plane is parallel to the resultant of \(V\). The fourth occurs if neither \(V\) nor \(W\) is in equilibrium and the resultant of \(V\) intersects the plane of the resultant couple of \(W\).

These relations between \(V\) and \(W\) exhaust all possible cases, so they are both necessary and sufficient conditions for the system \(S\) to be in equilibrium, to reduce to a couple, \NFolio{MB3}{83}and so on. We can therefore infer conversely that for the system \(S\) to be in equilibrium, each of the systems \(V\) and \(W\) must be in equilibrium on its own, and so on.

\SecKey{1.1-s58}§ 58. The system of couples denoted by \(W\) was formed by drawing through an arbitrary point \(N\) forces \(A'B'\), \(C'D'\), \(\ldots\) equal and parallel to the forces \(AB\), \(CD\), \(\ldots\) of the system \(S\), but acting in the opposite directions. The moments of the couples (\(AB\), \(A'B'\)), (\(CD\), \(C'D'\)), \(\ldots\) of which \(W\) consists are therefore twice the areas of the triangles \(NAB\), \(NCD\), \(\ldots\). Moreover, the planes of the couples in the system \(W\) all meet at one and the same point \(N\), so we can apply the proposition from \Go{en-1.1-s52}{§ 52} to it. Thus if the system \(S\), and hence the system \(W\) (\Go{en-1.1-s57}{§ 57}), is to be in equilibrium, then by that proposition the sum of the pyramids whose bases are the \emph{t}riangles \(NAB\), \(NCD\), \(\ldots\) and whose common apex is an arbitrary point \(M\) must be zero. This is the sum of the pyramids \(MNAB\), \(MNCD\), \(\ldots\), that is, of the pyramids with common edge \(MN\) and opposite edges \(AB\), \(CD\), \(\ldots\). We have thus found the following theorem.

\emph{When a system of forces acting on a freely movable body in arbitrary directions in space is in equilibrium, the sum of the pyramids that have a common edge of arbitrary position and length and that have the forces themselves, represented in direction and intensity by straight lines, as the opposite edges is always zero.}

As for the signs of these pyramids, each, for example the sign of \(MNAB\), depends on the sense in which the corresponding couple \(AB\), \(A'B'\) appears to an eye looking down on it from \(M\) (\Go{en-1.1-s52}{§ 52}). Or, since \(N\) is a point on \(A'B'\), it depends on the sense expressed by the order of the letters \(NAB\) when viewed from the same point. So take the direction \(MN\) of the common edge as the direction from head to feet, and determine the sign of each pyramid according as the direction \(AB\) of the opposite edge appears to an eye turned toward it to go to the right or left. Equivalently, imagine the body on which the forces act fastened to \(MN\) as an axis, and assign any two pyramids the same or opposite signs according as the forces represented by the opposite \NFolio{MB3}{84}edges tend to turn the body about \(MN\) to the same or opposite sides.

\SecKey{1.1-s59}§ 59. When a system of forces in a plane was in equilibrium (\Go{en-1.1-s44}{§ 44}), the sum of the triangles with an arbitrary point \(M\) of the plane as their common apex and the forces as their opposite sides was zero. Thus what was a mere point \(M\) there becomes a straight line \(MN\) here, where the forces no longer lie in the same plane, and the triangles \(MAB\), \(\ldots\) there become triangular pyramids \(MNAB\), \(\ldots\). Now, in that simpler case we called twice the areas of the triangles \(MAB\), \(\ldots\), or the parallelograms to which they can be completed, the moments of the forces \(AB\), \(\ldots\) about the point \(M\). In the same way, we will call six times the volumes of the pyramids \(MNAB\), \(\ldots\), or the parallelepipeds whose opposite edges are \(MN\) and \(AB\), etc., each taken with the sign assigned to it by the rule of \Go{en-1.1-s58}{§ 58}, the \Sp{moments} of the forces \(AB\), \(\ldots\) about the straight line or \Sp{axis} \(MN\). As for systems in planes, the sum of the moments of all the forces of the system about the same axis will be called \Sp{the moment of the system} itself about this \Sp{axis}. The proposition of \Go{en-1.1-s58}{§ 58} then reads as follows.

\emph{If a system of forces in space is in equilibrium, the moment of the system is zero about any arbitrary axis.} From this we infer, by the reasoning already used in \Go{en-1.1-s33}{§ 33}, the following.

\emph{Equivalent systems have equal moments about one and the same arbitrary axis.}

\Sp{Addition}. One of the faces of the parallelepiped of which \(MN\) and \(AB\) are opposite edges is the parallelogram whose adjacent edges are \(MN\) and a straight line from \(M\) equal and parallel to \(AB\). The area of this parallelogram is given by
\[MN\cdot AB\cdot \sin(MN^{\wedge}AB).\]
If we take this parallelogram as the base of the parallelepiped, the height of the parallelepiped equals the perpendicular dropped onto the base from a point on the line \(AB\), that is, the shortest distance from the line \(AB\) to \(MN\). Thus if we also take the length of the axis to be \(1\), the volume of the parallelepiped \(MNAB\), or the numerical value of the moment of the force \(AB\) about the axis \(MN\), is the product of the \NFolio{MB3}{85}force, the shortest distance from its line of action to the axis, and the sine of the angle its direction makes with the axis.

As is easy to see, this agrees exactly with the usual definition of the moment of a force about an axis. By that definition we get the moment by projecting the force perpendicularly onto a plane that meets the axis at right angles and multiplying this projection (equal to the force multiplied by the sine of the angle its direction makes with the axis) by the distance from the projection to the axis (equal to the shortest distance from the force to the axis).

In what follows, as long as only the ratios of the moments are at issue, with their absolute values immaterial, for brevity we will take \Sp{the pyramid \(MNAB\) itself} as the moment of \(AB\) about \(MN\), instead of its sixfold volume or the parallelepiped with which it shares two opposite edges.

\SecKey{1.1-s60}§ 60. The moment of a single force \(AB\) about the axis \(MN\), or the pyramid \(MNAB\), is zero only if \(MN\) lies in the same plane as \(AB\). Likewise, for two forces \(AB\), \(CD\) whose lines of action do not coincide, the sum of the moments is not zero about every axis. For example, take the axis to lie in a plane with \(AB\) and to share no plane with \(CD\). Then only the moment of \(AB\) vanishes, while the moment of \(CD\) and hence the sum of the moments are nonzero\Fn{If three forces do not lie in a plane, some axes that meet two of the forces leave the third untouched. For an axis that meets just two of them, the moment of all three forces equals the moment of the third force that it fails to meet, and is therefore nonzero. Thus three forces that do not lie in a plane cannot balance one another, and two forces that do not lie in a plane cannot be reduced to a single force. We already proved the same thing in \Go{en-1.1-s57}{§ 57}, though by a less simple method.}.

Thus if a system of forces is out of equilibrium, and therefore equivalent to a single force, to a couple, or to two forces that do not lie in one plane (\Go{en-1.1-s57}{§ 57}), then by \Go{en-1.1-s59}{§ 59} the moment of the system equals the moment of this one resultant force or these two resultant forces, and so is not zero about every axis. Thus the moment of the system is zero about every axis when its forces are in equilibrium, and is nonzero about some axis otherwise. The propositions of \Go{en-1.1-s59}{§ 59} therefore also hold conversely, as follows.

\NFolio{MB3}{86}\emph{If the moment of a system of forces in space is zero about every axis whatever, the forces balance one another. And if the moments of two systems are equal about every axis whatever to which both are referred, the systems are equivalent.}

\SecKey{1.1-s61}§ 61. The condition that the moment of the system be zero about every axis, that is, that the sum of the pyramids with a common edge and the forces themselves as opposite edges reduce to zero for every position of the common edge, is therefore, for forces acting on a freely movable body, the condition of equilibrium that holds whatever the directions of the forces: it is the \Sp{supreme principle of this equilibrium}. We must therefore be able to deduce from it the conditions found earlier for the special cases where the forces lie in one and the same plane or their lines of action coincide in one and the same straight line.

Indeed, if the forces \(AB\), \(CD\), \(\ldots\) lie in a plane, the pyramids \(MNAB\), \(MNCD\), \(\ldots\) are proportional to the triangles \(NAB\), \(NCD\), \(\ldots\) when we take the arbitrary point \(N\), and thus those triangles, in the plane itself. Hence in equilibrium the sum of these triangles must be zero. If, however, the forces lie in a single straight line, the triangles \(NAB\), \(NCD\), \(\ldots\) again lie in a plane. Both the pyramids \(MNAB\), \(\ldots\) and the forces \(AB\), \(\ldots\) are proportional to those triangles, so the forces too are proportional to the pyramids. In this case equilibrium thus requires only that the sum of the forces themselves be zero.

\SecKey{1.1-s62}§ 62. \emph{We will now refer the forces acting on a body to an arbitrary coordinate system, assume that their magnitudes and directions are expressed by numbers, and try to find what relations between these numbers must hold in equilibrium.}

Take a system of three coordinate axes meeting at arbitrary angles and a straight line \(AB\) that expresses, by its direction and length, the direction and intensity of a force. Let the coordinates of its endpoints \(A\) and \(B\) be, respectively,
\[x, y, z \text{ and } x+X, \quad y+Y, \quad z+Z.\]

Here \(x\), \(y\), \(z\) are the coordinates of an arbitrary \NFolio{MB3}{87}point on the line of action of the force, which we will denote in the usual way by \((x, y, z)\). And \(X\), \(Y\), \(Z\) are the projections of the force \(AB\), similarly denoted by \((X, Y, Z)\), onto the three coordinate axes. These projections do not change in magnitude when \(AB\) is moved parallel to itself, and they determine the magnitude of \(AB\) and the angles it makes with the coordinate axes. Thus \((mX, mY, mZ)\) represents a force that coincides in line of action with the force \((X, Y, Z)\) or is parallel to it, and is to it as \(m\) to \(1\). It therefore balances it or forms a couple with it if \(m=-1\). The symbol for a force acting in or parallel to the plane of the \(x\), \(y\) axes is \((X, Y, 0)\), just as \((0, 0, Z)\) is the symbol for a force whose line of action lies along or is parallel to the \(z\) axis, and so on.

If we also take the coordinates of the endpoints \(M\) and \(N\) of the axis \(MN\) to which the force \(AB\) is to be referred to be, respectively,
\[f, g, h \text{ and } f+F, \quad g+G, \quad h+H\]
then we have to work out the volume of the pyramid \(MNAB\) specified by the coordinates of its vertices, as the moment of \(AB\) about \(MN\). Now the expression for this volume might well be assumed familiar enough from elementary analytic geometry. Still, I want to give a derivation of it here, based on statics itself, like the derivation for the area of a triangle in \Go{en-1.1-s34}{§ 34} and \Go{en-1.1-s35}{§ 35}. It may deserve some attention for the simple account it gives of what the individual terms of the expression mean and how they are connected.

\SecKey{1.1-s63}§ 63. \Sp{Lemmas on the Pyramid}. 1) To decide which sign belongs to the expression \(ABCD\) for a pyramid, follow the rule in \Go{en-1.1-s58}{§ 58} by placing your head toward the first vertex \(A\) in the expression and your feet toward the second, \(B\). Now with your eyes toward \(CD\), if the direction from \(C\) to \(D\) goes from your right hand to your left, and the direction toward the left is invariably taken as positive, \(ABCD\) has the positive sign.

The expression \(ABDC\) for the same pyramid will therefore be negative.

Likewise, the expression \(ACBD\) will have a negative value. For if you leave your head at \(A\) but put your feet toward \NFolio{MB3}{88}\(C\), it is clear that the direction from \(B\) to \(D\) will then appear to go to the right.

Finally, the expression \(BACD\) will also be negative. For if you put your body in the opposite position from that in the first case, with your head toward \(B\) and your feet toward \(A\), the direction \(CD\) will also appear reversed, that is, going to the right.

We see from this that the three permutations \(ABDC\), \(ACBD\), \(BACD\), which result when we interchange any two adjacent letters in \(ABCD\), have the opposite sign from \(ABCD\). Since by repeatedly interchanging two adjacent elements we can get all 24 permutations that can be formed from 4 elements, we can in this way give the signs of all the pyramids expressed by these permutations. Thus if \(ABCD\) is positive, as before, \(ACBD\) is negative, \(CABD\) positive, \(CADB\) negative, \(CDAB\) positive, and so on.

2) Let the pyramid \(ABCD\) be so placed relative to a system of three coordinate axes \(x\), \(y\), \(z\) that \(A\) lies at the origin, or the common intersection of the axes, and \(B\), \(C\), \(D\) lie on the \(x\), \(y\), \(z\) axes, respectively. Let the angle of the \(y\) axis with the \(x\) axis be \(\alpha\), and the angle of the \(z\) axis with the plane of the \(x\), \(y\) axes be \(\beta\). Then, disregarding signs, the area of the triangle \(ABC\) is
\[\frac{1}{2}AB\cdot AC\cdot \sin\alpha\]
the distance of \(D\) from the plane of this triangle is \(AD\cdot \sin\beta\), and hence the volume \(\Pi\) of the pyramid \(ABCD\) is
\[\Pi=\frac{1}{6}r\cdot AB\cdot AC\cdot AD, \quad \text{ where } \quad r=\sin\alpha\sin\beta.\]

Now for each of the two angles \(\alpha\) and \(\beta\), let us choose the sense of the rotation that determines it so that each angle is less than \(180^{\circ}\) and \(r\) is therefore positive. Next, with our head toward \(A\) and our feet toward \(B\), let us take as positive whichever direction (right or left) \(CD\) has when \(B\), \(C\), \(D\) lie on the positive sides of the \(x\), \(y\), \(z\) axes from \(A\). Since each of the three segments \(AB\), \(AC\), \(AD\) is then positive, the expression \(ABCD\) and its numerical value \(\Pi\) agree in sign in this case. It is clear at a glance that whenever one of the vertices \(B\), \(C\), \(D\) passes through \(A\) from the positive to the negative side of its axis, the expression \NFolio{MB3}{89}\(ABCD\) changes sign. But the corresponding factor of \(\Pi\) changes sign at the same time. Hence, under the stated assumptions, the product \(\Pi\) expresses the volume of the pyramid \(ABCD\) in every case, in sign as well as in absolute value.

3) The resultant of two forces \(OP\), \(OQ\) acting on a point \(O\) (cf. \Go{en-fig-MB3_089.23}{Fig. 23}) is the diagonal \(OS\) of the parallelogram constructed from the forces. The resultant of \(OS\) and a third force \(OR\) acting at \(O\), or the resultant of \(OP\), \(OQ\), \(OR\), is the diagonal \(OT\) of the parallelogram constructed from \(OS\) and \(OR\), that is, the diagonal of the parallelepiped constructed from \(OP\), \(OQ\), \(OR\), provided the three forces do not lie in one plane. Thus just as two intersecting forces can be composed by means of a parallelogram, three forces acting at a point can be composed by constructing a parallelepiped.

\Figs{\OneFig{MB3_089.23}{23}}
Combine this with the proposition on the equality of moments of equivalent systems of forces (\Go{en-1.1-s59}{§ 59}). For the axis \(MN\) we get
\[MNOP+MNOQ+MNOR=MNOT.\]
This gives us the following theorem, analogous to the proposition in \Go{en-1.1-s34}{§ 34}.

\emph{The algebraic sum of three pyramids that have a common edge \(MN\) and whose opposite edges issue from a common vertex \(O\) equals a pyramid that has this same edge \(MN\) and whose opposite edge is the diagonal from the vertex \(O\) of the parallelepiped constructed from the former three opposite edges.}

The proposition can also be put as follows. Draw three axes that do not lie in a plane through one vertex \(O\) of a pyramid \(MNOT\), and project one of the other vertices, \(T\), onto each axis along a straight line parallel to the plane of the other two axes. Then the pyramid \(MNOT\) equals the sum of the three pyramids found by replacing the vertex \(T\) in its expression with its three projections (\(P\), \(Q\), \(R\)) \NFolio{MB3}{90}in turn. It is clear, of course, that \(OP\), \(OQ\), \(OR\) are the coordinates of \(T\) with respect to the system of axes drawn through \(O\).

\SecKey{1.1-s64}§ 64. \Sp{Problem}. \emph{To express the volume of a pyramid \(MNAB\) in terms of the coordinates of its vertices.}

\Sp{Solution}. Draw the \(x\), \(y\), \(z\) axes through \(M\) as the origin of the coordinate system, and call \(N_1\), \(N_2\), \(N_3\) the projections of \(N\) onto these axes along lines parallel to the \(yz\), \(zx\), \(xy\) planes, respectively. Likewise let \(A_1\), \(A_2\), \(A_3\) be the projections of \(A\), and \(B_1\), \(B_2\), \(B_3\) be the projections of \(B\) onto the axes. Then by the proposition just proved,
\[MNAB=MN_1AB+MN_2AB+MN_3AB \tag{\emph{a}}\]
and likewise
\[MN_1AB=MN_1A_1B+MN_1A_2B+MN_1A_3B. \tag{\emph{b}}\]

But the first term on the right in (\emph{b}) is zero because \(N_1\) and \(A_1\) lie with \(M\) on a single straight line, the \(x\) axis. The second term is
\[MN_1A_2B=MN_1A_2B_1+MN_1A_2B_2+MN_1A_2B_3=MN_1A_2B_3\]
because \(N_1\), \(B_1\) lie on the \(x\) axis and \(A_2\), \(B_2\) on the \(y\) axis, so that both \(MN_1A_2B_1\) and \(MN_1A_2B_2\) are zero. Likewise we find for the third term in (\emph{b}) that
\[MN_1A_3B=MN_1A_3B_2\]
and consequently
\[MN_1AB=MN_1A_2B_3+MN_1A_3B_2\]
and likewise
\[\begin{aligned} MN_2AB&=MN_2A_3B_1+MN_2A_1B_3, \\ MN_3AB&=MN_3A_1B_2+MN_3A_2B_1. \end{aligned}\]

Add these three equations. On the left we get \(MNAB\) by equation (\emph{a}). On the right rearrange the letters in the expressions so that the indices always follow in the order 1, 2, 3, with the last three vertices of each pyramid on the \(x\), \(y\), \(z\) axes in turn. Taking due account of the sign changes required by the rearrangements according to \Go{en-1.1-s63}{§ 63}, 1, we get
\[\begin{aligned} MNAB&=MN_1A_2B_3+MB_1N_2A_3+MA_1B_2N_3 \\ &-MN_1B_2A_3-MA_1N_2B_3-MB_1A_2N_3. \end{aligned}\]

Now by \Go{en-1.1-s63}{§ 63}, 2, if we write the coordinates of \(N\) as \NFolio{MB3}{91}\[MN_1=n_1, \quad MN_2=n_2, \quad MN_3=n_3\]
those of \(A\) as
\[MA_1=a_1, \quad MA_2=a_2, \quad MA_3=a_3\]
and those of \(B\) as
\[MB_1=b_1, \quad MB_2=b_2, \quad MB_3=b_3\]
we get
\[MN_1A_2B_3=\frac{1}{6}r\cdot n_1a_2b_3\]
and so on, hence
\[MNAB=\frac{1}{6}r[n_1(a_2b_3-a_3b_2)+n_2(a_3b_1-a_1b_3)+n_3(a_1b_2-a_2b_1)]\]
Thus, assuming that \(M\) is the origin of coordinates, we have found the value of the pyramid \(MNAB\) in terms of the coordinates of its other vertices.

If \(M\) is away from the origin, we need only subtract from the coordinates of each of the other vertices the coordinates of \(M\) for the corresponding axes to reduce this case to the one assumed here.

\SecKey{1.1-s65}§ 65. In the notation chosen in \Go{en-1.1-s62}{§ 62} for the coordinates of \(M\), \(N\), \(A\), \(B\), after subtracting those of \(M\), the coordinates are
\[\begin{aligned} &\text{of }N\ldots F, G, H, \\ &\text{of }A\ldots x-f, \quad y-g, \quad z-h, \\ &\text{of }B\ldots x-f+X, \quad y-g+Y, \quad z-h+Z. \end{aligned}\]

Substitute these coordinates for \(n_1\), \(n_2\), \(n_3\), \(a_1\), \(\ldots\) in the formula just found. This gives six times the volume of the pyramid \(MNAB\), or the moment of the force \((X, Y, Z)\) acting on the point \((x, y, z)\) about the axis whose endpoints are \((f, g, h)\) and \((f+F, g+G, h+H)\),
\[\begin{gathered} =rF[(y-g)Z-(z-h)Y] \\ +rG[(z-h)X-(x-f)Z]+rH[(x-f)Y-(y-g)X], \end{gathered}\]
where the symbol \(r\) has the meaning given in \Go{en-1.1-s63}{§ 63}, 2, depending on the positions of the axes relative to one another, and accordingly equals \(1\) for a system of perpendicular axes.

From this it is easy to find the moment of a system with any number of forces. We need only work out the moment of each force separately by the last formula and add all these moments.

\emph{Thus if \((X, Y, Z)\), \((X', Y', Z')\), \((X'', Y'', Z'')\), \(\ldots\) are the forces of the system, and \((x, y, z)\), \((x', y', z')\), \((x'', y'', z'')\), \(\ldots\) are} \NFolio{MB3}{92}\emph{arbitrary points on their respective lines of action, and if we write for brevity}
\[\begin{gathered} X+X'+X''+\ldots=A, \\ Y+Y'+Y''+\ldots=B, \\ Z+Z'+Z''+\ldots=C, \\ yZ-zY+y'Z'-z'Y'+\ldots=L, \\ zX-xZ+z'X'-x'Z'+\ldots=M, \\ xY-yX+x'Y'-y'X'+\ldots=N \end{gathered},\]
\emph{the moment of the system about the axis determined by \(f\), \(g\), \(h\), \(F\), \(G\), \(H\) is given by the expression}
\[rF[L-gC+hB]+rG[M-hA+fC]+rH[N-fB+gA].\]

\SecKey{1.1-s66}§ 66. For the system of forces now under consideration to be in equilibrium, its moment must be zero for every position of the axis \(MN\), independently, therefore, of \(f\), \(g\), \(h\), \(F\), \(G\), \(H\). This gives the following six necessary conditions of equilibrium.
\[\begin{array}{lll} A=0, & B=0, & C=0, \\ L=0, & M=0, & N=0. \end{array}\]

Indeed, if, for example, we set \(g\), \(h\), \(G\), \(H\) equal to zero and thus take the axis \(MN\) to lie on the \(x\) axis and to have length \(F\), the moment of the system equals \(rFL\), and hence in equilibrium \(L=0\). Similarly, \(rGM\) or \(rHN\) is the moment of the system if the axis about which we take the moment coincides with the \(y\) or \(z\) axis and has length \(G\) or \(H\), respectively. Thus in equilibrium \(M=0\) and \(N=0\). If, however, we set only \(h=0\), \(G=0\), \(H=0\), so that the axis about which we take moments lies in the plane of the \(x\), \(y\) axes and parallel to the \(x\) axis, the moment
\[=rF(L-gC)\]
and therefore in equilibrium \(C=0\), since, as we already proved, \(L=0\) in that case.

\emph{But the six equations of condition}
\[\begin{array}{lll} A=0, & B=0, & C=0, \\ L=0, & M=0, & N=0 \end{array}\]
\emph{are both necessary and sufficient for equilibrium.}

For when they are satisfied, the moment is zero for every position of the axis, and thus there is equilibrium.

The first three of these six equations say that the \NFolio{MB3}{93}sums of the projections of the forces onto the \(x\), \(y\), and \(z\) axes are individually zero, and the last three mean that the moment of the system about each of these three axes is zero separately.

\Sp{Addition}. If the directions of the forces of a system are reversed, the six quantities \(A\), \(B\), \(\ldots\) \(N\) that depend on the intensities and directions of the forces become \(-A\), \(-B\), \(\ldots\) \(-N\).

Further, let \(A'\), \(B'\), \(\ldots\) \(N'\) denote, for a second system of forces referred to the same coordinate axes, the same functions of the intensities and directions of its forces as \(A\), \(B\), \(\ldots\) \(N\) were for the previous system. Then for the system formed by composing the two systems, these same functions are given by
\[A+A', \quad \ldots \quad N+N'.\]

Consequently, if the second system is equivalent to the first, the forces of the second, once reversed and combined with those of the first, must be in equilibrium. We then have the six equations
\[A-A'=0, \ldots N-N'=0\]
that is, \emph{the equations}
\[\begin{array}{lll} A=A', & B=B', & C=C', \\ L=L', & M=M', & N=N' \end{array}\]
\emph{are the necessary and sufficient equations of condition for the two systems of forces determined by \(A\), \(B\), \(C\), \(L\), \(M\), \(N\) and \(A'\), \(B'\), \(C'\), \(L'\), \(M'\), \(N'\) to be equivalent.}

\SecKey{1.1-s67}§ 67. The route by which we have now reached the conditions of equilibrium for forces in space is exactly analogous to the one we followed for a system of forces in a plane. There the conditions came from requiring the moment of the system to be zero about every point of the plane to which it was referred. Here we found them by setting the general expression for the moment equal to zero independently of the quantities that determine the axis about which it is taken. And just as the derivation there rested solely on the composition of couples acting in a plane, here we used only the theory of couples in space, so that the two derivations were entirely independent of one another.

Yet there is also an easy way to derive the conditions of equilibrium for a system in space from those for a system in a plane, without first proving that the moment vanishes \NFolio{MB3}{94}about every axis and working out its general expression. It goes as follows.

1) It follows from the nature of projections that if we move a force \(P\) and its projections \(X\), \(Y\), \(Z\) on the \(x\), \(y\), \(z\) axes to a point \(O\), parallel to their directions, the diagonal from \(O\) of the parallelepiped with edges \(X\), \(Y\), \(Z\) is \(P\) itself. By the observation in \Go{en-1.1-s63}{§ 63}, 3, for this arrangement of \(P\), \(X\), \(Y\), \(Z\) the first force is the resultant of the other three. That is, the force \((X, Y, Z)\) is equal and parallel to the resultant of the forces \(X\), \(Y\), \(Z\) acting along the coordinate axes.

2) For a system \(S\) in space to be in equilibrium, each of the two systems \(V\) and \(W\) (\Go{en-1.1-s57}{§ 57}) must be in equilibrium on its own. Now \(V\) consists of the forces of \(S\) drawn through a point \(O\) parallel to their original directions. Taking the point \(O\) to be the origin of coordinates, we find that after being transferred to \(O\), the force \((X, Y, Z)\) of the system \(S\) is equivalent to the forces \(X\), \(Y\), \(Z\) along the \(x\), \(y\), \(z\) axes. The same holds for the other forces \((X', Y', Z')\), \(\ldots\) of the system \(S\). The system \(V\) that results from the transfer is therefore equivalent to the forces \(X\), \(X'\), \(\ldots\) on the \(x\) axis, the forces \(Y\), \(Y'\), \(\ldots\) on the \(y\) axis, and the forces \(Z\), \(Z'\), \(\ldots\) on the \(z\) axis. If this system is to be in equilibrium, each of the three systems (\(X\), \(X'\), \(\ldots\)), (\(Y\), \(Y'\), \(\ldots\)), (\(Z\), \(Z'\), \(\ldots\)) must be in equilibrium on its own. Hence if, as in \Go{en-1.1-s65}{§ 65}, we set
\[X+X'+\ldots=A\]
and so on, each of the three sums \(A\), \(B\), \(C\) must be zero. For two forces that do not act along a single line cannot balance one another, nor can three forces whose lines of action do not lie in one and the same plane. Thus if only two, or one, or none of the three sums \(A\), \(B\), \(C\) were zero, the system would have a resultant.

\emph{The first condition of equilibrium for forces in space, that the forces balance one another when carried parallel to themselves to one and the same point, is therefore met when}
\[A=0, \quad B=0, \quad C=0.\]

3) The second condition for the equilibrium of the system \(S\) is the equilibrium of the system of couples \(W\). By \NFolio{MB3}{95}\Go{en-1.1-s54}{§ 54}, 5, this requires that if the couples are projected onto the \(yz\), \(zx\), and \(xy\) planes, the projected couples in each plane be in equilibrium on their own. Now take the couple belonging to the system \(W\) formed by the force \((X, Y, Z)\) of the system \(S\) acting on the point \((x, y, z)\) and the force \((-X, -Y, -Z)\) passing through \(O\). Its projection onto the \(xy\) plane is a couple whose forces \((X, Y)\) and \((-X, -Y)\) act at the points \((x, y)\) and \(O\), respectively, and the moment of this couple equals the moment of the force \((X, Y)\) about \(O\) (\Go{en-1.1-s31}{§ 31}),
\[=(xY-yX)\sin\alpha\]
(\Go{en-1.1-s37}{§ 37}). The same holds for each of the other couples of the system \(W\). In the notation adopted in \Go{en-1.1-s65}{§ 65}, the moment of all the couples of the system \(W\) projected onto the plane of the \(x\), \(y\) axes is therefore \(N\sin\alpha\), so they are in equilibrium if \(N=0\). Likewise, \(L=0\) and \(M=0\) are the conditions for the projections of \(W\) onto the \(yz\) and \(zx\) planes, respectively, to balance one another. The conditions for equilibrium of the system \(W\) are therefore
\[L=0, \quad M=0, \quad N=0\]
which, taken together with the preceding three equations \(A=0\), etc., give the full conditions of equilibrium of the system \(S\).

\Sp{Addition}. From step 2 of this derivation we also conclude that if the forces of the system originally act at one and the same point, the three equations
\[A=0, \quad B=0, \quad C=0\]
are the only conditions necessary for equilibrium, and if they are not satisfied, the system has a resultant \((A, B, C)\) acting at that same point.

\SecKey{1.1-s68}§ 68. If in the six equations \(A=0\), \(B=0\), \(\ldots\) \(N=0\) we set all the projections \(Z\), \(Z'\), \(\ldots\) and all the coordinates \(z\), \(z'\), \(\ldots\) equal to zero, the equations \(C=0\), \(L=0\), \(M=0\) become identities. We recover
\[A=0, \quad B=0, \quad N=0\]
as in \Go{en-1.1-s38}{§ 38}, as the only conditions of equilibrium in the special case where the forces act in one and the same plane, the plane of the \(x\), \(y\) axes.

Since \((X, Y, 0)\), \(\ldots\) and \((x, y, 0)\), \(\ldots\) are the projections of the forces \((X, Y, Z)\), \(\ldots\) and the points \((x, y, z)\), \(\ldots\) onto the plane of the \(x\), \(y\) \NFolio{MB3}{96}axes, the three equations \(A=0\), \(B=0\), \(N=0\) also show that if a system in space is in equilibrium, its forces projected onto the \(xy\) plane are in equilibrium as well. Likewise, the equations \(B=0\), \(C=0\), \(L=0\) express equilibrium of the projections onto the \(yz\) plane, and the equations \(C=0\), \(A=0\), \(M=0\) express equilibrium of the projections onto the \(zx\) plane. We conclude the following.

\emph{If a system of forces in space is in equilibrium, the projection of the system onto an arbitrarily positioned plane is also in equilibrium. If, however, a system in space is projected onto three planes that intersect at only one point and each projection is in equilibrium on its own, the system itself is also in equilibrium, and hence so is its projection onto any fourth plane.}

By virtue of the three equations
\[A=0, \quad B=0, \quad C=0\]
the first part of this proposition also holds for projections of a system in space onto straight lines.

\emph{Thus when the forces of the system are in equilibrium, the forces projected onto an arbitrary straight line are also in equilibrium. But if each of the three projections of the system onto three straight lines that neither lie in nor are parallel to a common plane is in equilibrium on its own, the projection onto any fourth straight line is in equilibrium as well. This alone still leaves the equilibrium of the system itself undecided.}

\SecKey{1.1-s69}§ 69. \emph{If a system of forces in space is out of equilibrium, it can always be reduced to two forces, which in the more general case cannot be combined any further.}

Let \((X_1, Y_1, Z_1)\), \((X_2, Y_2, Z_2)\) be these two forces, and \((x_1, y_1, z_1)\), \((x_2, y_2, z_2)\) two points on their respective lines of action. To express that the system is equivalent to these two forces, by \Go{en-1.1-s66}{§ 66}, Addition, we must set the six quantities \(A\), \(B\), \(\ldots\), \(N\) that depend on the forces of the system equal to those determined in the same way by the latter two forces. This gives the six equations
\[\begin{array}{ll} A=X_1+X_2, & L=y_1Z_1-z_1Y_1+y_2Z_2-z_2Y_2, \\ B=Y_1+Y_2, & M=z_1X_1-x_1Z_1+z_2X_2-x_2Z_2, \\ C=Z_1+Z_2, & N=x_1Y_1-y_1X_1+x_2Y_2-y_2X_2. \end{array}\]
So if we take the system, and with it the six quantities \(A\), \NFolio{MB3}{97}\(B\), \(\ldots\) \(N\), as given, and seek two forces equivalent to it, we have six equations in twelve unknowns,
\[X_1, \ldots X_2, \ldots x_1, \ldots x_2, \ldots.\]
We can therefore assign arbitrary values to six of the unknowns, determine the other six from them, and so find in infinitely many ways two forces that are equivalent to the given system.

The only proviso is that the six quantities to be chosen arbitrarily must be free of relations that the six equations already impose among them alone. For example, we cannot choose both \(X_1\) and \(X_2\), because by the equation
\[A=X_1+X_2\]
one of these quantities determines the other.

Nor can the six coordinates \(x_1\), \(y_1\), \(z_1\), \(x_2\), \(y_2\), \(z_2\) be chosen arbitrarily. For the last three of the six equations give
\[\begin{gathered} Lx_1+My_1+Nz_1 \\ =X_2(y_1z_2-y_2z_1)+Y_2(z_1x_2-z_2x_1)+Z_2(x_1y_2-x_2y_1) \\ Lx_2+My_2+Nz_2 \\ =X_1(y_2z_1-y_1z_2)+Y_1(z_2x_1-z_1x_2)+Z_1(x_2y_1-x_1y_2) \end{gathered}\]
and from these, using the first three equations, we get
\[\EqKey{en-eq-494-alpha}\begin{gathered} L(x_2-x_1)+M(y_2-y_1)+N(z_2-z_1) \\ =A(y_2z_1-y_1z_2)+B(z_2x_1-z_1x_2)+C(x_2y_1-x_1y_2). \end{gathered} \tag{\(\alpha\)}\]

The six coordinates are therefore not independent of one another. Rather, the last equation shows that if one force \((X_1, Y_1, Z_1)\) passes through a given point \((a_1, b_1, c_1)\), the other lies in a plane determined by and containing that point. For if we substitute the coordinates \(a_1\), \(b_1\), \(c_1\) for \(x_1\), \(y_1\), \(z_1\) in \Go{en-eq-494-alpha}{(\(\alpha\))}, the resulting equation in \(x_2\), \(y_2\), \(z_2\) is the equation of this plane. And since that equation becomes an identity when we also set \(x_2\), \(y_2\), \(z_2\) equal to \(a_1\), \(b_1\), \(c_1\), respectively, the plane passes through the given point.

Conversely, if one force \((X_2, Y_2, Z_2)\) lies in a given plane whose equation is
\[\EqKey{en-eq-496-beta}\frac{x_2}{a_2}+\frac{y_2}{b_2}+\frac{z_2}{c_2}=1, \tag{\(\beta\)}\]
the line of action of the other force \((X_1, Y_1, Z_1)\) passes through a point determined by that plane and lying in it. For comparing \Go{en-eq-496-beta}{(\(\beta\))} with \Go{en-eq-494-alpha}{(\(\alpha\))} gives \NFolio{MB3}{98}\[\begin{aligned} Lx_1+My_1+Nz_1&=a_2(L+Bz_1-Cy_1), \\ Lx_1+My_1+Nz_1&=b_2(M+Cx_1-Az_1), \\ Lx_1+My_1+Nz_1&=c_2(N+Ay_1-Bx_1). \end{aligned}\]
This gives \(x_1\), \(y_1\), \(z_1\) definite values, which are the coordinates of the point through which the force \((X_1, Y_1, Z_1)\) is to be drawn. Finally, if we substitute into \Go{en-eq-496-beta}{(\(\beta\))} the values of \(a_2\), \(b_2\), \(c_2\) that follow from the last three equations and set \(x_2\), \(y_2\), \(z_2\) equal to \(x_1\), \(y_1\), \(z_1\), respectively, \Go{en-eq-496-beta}{(\(\beta\))} becomes an identity. Thus the point \((x_1, y_1, z_1)\) also lies in the plane \Go{en-eq-496-beta}{(\(\beta\))}.

Thus in this relationship each point corresponds to a plane through it, and each plane to a point in it. If, then, we are given the line of action of one of two forces equivalent to the system, the line of action of the other also has a definite position. For it is the line of intersection of two planes corresponding to any two points on the first line of action. It is also the line through two points corresponding to any two planes that intersect in the first line of action. Thus just as a plane corresponds to each point and a point to each plane, so too each straight line has another straight line corresponding to it. We will return to this subject below.

\SecKey{1.1-s70}§ 70. The two forces to which a system out of equilibrium can always be reduced by means of the six equations in \Go{en-1.1-s69}{§ 69} do not in general lie in one plane.

\emph{To see, then, under what conditions the two forces lie in one and the same plane}, consider that in that event they reduce in general to a single force, but form a couple in the more special case. Since any force that forms a couple with \((X_1, Y_1, Z_1)\) has the expression \((-X_1, -Y_1, -Z_1)\), the system will be equivalent to a couple if
\[X_1+X_2=0, \quad Y_1+Y_2=0, \quad Z_1+Z_2=0\]
that is, if (\Go{en-1.1-s69}{§ 69})
\[A=0, \quad B=0, \quad C=0,\]
as is also clear from the fact that then of the two systems \(V\) and \(W\) substituted for the system \(S\) in \Go{en-1.1-s57}{§ 57}, the system \(V\) must be in equilibrium (cf. \Go{en-1.1-s67}{§ 67}, 2).

The values of \(L\), \(M\), \(N\) in \Go{en-1.1-s69}{§ 69} then become, if for brevity we put \NFolio{MB3}{99}\[x_1-x_2=\xi, \quad y_1-y_2=\eta, \quad z_1-z_2=\zeta,\]
\[L=\eta Z_1-\zeta Y_1, \quad M=\zeta X_1-\xi Z_1, \quad N=\xi Y_1-\eta X_1\]
and from these we can determine the plane and moment of the resultant couple. For first we have
\[L\xi+M\eta+N\zeta=0\]
which, if \(\xi\), \(\eta\), \(\zeta\) themselves are taken as coordinates, is the equation of a plane drawn through the origin of coordinates parallel to the plane of the couple. Next we find
\[\begin{gathered} L^{2}+M^{2}+N^{2} \\ =(X_1^{2}+Y_1^{2}+Z_1^{2})(\xi^{2}+\eta^{2}+\zeta^{2})-(X_1\xi+Y_1\eta+Z_1\zeta)^{2}. \end{gathered}\]

Thus take a system of perpendicular coordinates, and choose one of the two points \((x_1, y_1, z_1)\) and \((x_2, y_2, z_2)\) on the lines of action of the forces of the couple so that the straight line joining it to the other meets both lines of action at right angles. Then
\[X_1\xi+Y_1\eta+Z_1\zeta=0\]
the expression
\[\sqrt{\xi^{2}+\eta^{2}+\zeta^{2}}\]
equals the arm, and
\[\sqrt{X_1^{2}+Y_1^{2}+Z_1^{2}}\]
equals either of the two forces of the couple. Hence the expression
\[\sqrt{L^{2}+M^{2}+N^{2}}\]
equals its moment.

This also follows at once from the fact that \(L\), \(M\), \(N\) are the moments about the origin of coordinates of the forces of the system projected onto the three coordinate planes (\Go{en-1.1-s67}{§ 67}, 3). They are therefore also the moments of the projections onto these same three planes of the couple to which we now suppose the system can be reduced. And when a bounded plane is projected onto three mutually perpendicular planes, the sum of the squares of the projections equals the square of the bounded plane itself.

\SecKey{1.1-s71}§ 71. If the two forces equivalent to a given system lie in a plane and can be reduced there to a single force, as is the case in general, we can take the force \((X_1, Y_1, Z_1)\) as this one force and set the other force \((X_2, Y_2, Z_2)\) equal to zero. Then \(X_2\), \(Y_2\), \(Z_2\) are individually zero, and the six equations in \Go{en-1.1-s69}{§ 69} become \NFolio{MB3}{100}\[\begin{gathered} A=X_1, \quad B=Y_1, \quad C=Z_1, \\ L=y_1Z_1-z_1Y_1, \quad M=z_1X_1-x_1Z_1, \quad N=x_1Y_1-y_1X_1. \end{gathered}\]
Eliminating \(X_1\), \(Y_1\), \(Z_1\) from these gives
\[L=Cy_1-Bz_1, \quad M=Az_1-Cx_1, \quad N=Bx_1-Ay_1 \tag{\emph{a}}\]
and if we also eliminate \(x_1\), \(y_1\), \(z_1\), we get
\[AL+BM+CN=0 \tag{\emph{b}}\]
an equation in \(A\), \(B\), \(\ldots\) \(N\) alone, and hence \emph{the equation of condition for the system to be reducible to a single force.} This force itself is \((A, B, C)\), and the three equations (\emph{a}), any one of which follows from the other two by virtue of the relation (\emph{b}), are the equations for the line of action of the force. If then
\[L=0, \quad M=0, \quad N=0\]
the system has a resultant passing through the origin of coordinates, and conversely.

Now equation (\emph{b}) is also satisfied when \(A\), \(B\), \(C\) are zero, that is, when the system is equivalent to a couple. It is clear, then, \emph{that this equation expresses the general condition for the two forces \((X_1, Y_1, Z_1)\) and \((X_2, Y_2, Z_2)\) to lie in a plane}, and that if the system is to have a single force as resultant, we must add to the positive condition expressed by (\emph{b}) the negative condition that the three quantities \(A\), \(B\), \(C\) must not all be zero.

\SecKey{1.1-s72}§ 72. \Sp{Additions}. \emph{a}) There are several other ways of arriving at equation (\emph{b}), perhaps the simplest being the following. As in \Go{en-1.1-s57}{§ 57}, turn the system \(S\) into two others \(V\) and \(W\). The system \(V\) consists of the forces of \(S\) moved parallel to themselves to the origin of coordinates, while \(W\) contains the forces of \(S\) themselves and the direct opposites of those of \(V\). The resultant of \(V\) is then a force \(v\) passing through the origin whose expression is \((A, B, C)\), and so for any point \((x, y, z)\) on its line of action we have the ratios
\[\EqKey{en-eq-505-v}x:y:z=A:B:C. \tag{\(v\)}\]

The resultant of \(W\) is a couple \(w\) whose projections onto the coordinate planes equal \(L\), \(M\), \(N\). Thus when the plane of this couple is drawn through the origin, its equation is (\Go{en-1.1-s70}{§ 70})
\[\EqKey{en-eq-506-w}Lx+My+Nz=0. \tag{\(w\)}\]

Now for the system \(S\) to reduce to a single force, \NFolio{MB3}{101}the line of action of \(v\) must lie in the plane of \(w\) unless \(W\) is already in equilibrium on its own, in which case \(L\), \(M\), \(N\) are zero. Then the values proportional to \(x\), \(y\), \(z\) from \Go{en-eq-505-v}{(\(v\))} must satisfy equation \Go{en-eq-506-w}{(\(w\))} when substituted into it, and so, as before, we must have
\[AL+BM+CN=0.\]

\emph{b}) Here is another derivation of this equation. For the two forces \((X_1, Y_1, Z_1)\) and \((X_2, Y_2, Z_2)\) to which a system in space can always be reduced to lie in one plane, the four points \((x_1, y_1, z_1)\), \((x_1+X_1, y_1+Y_1, z_1+Z_1)\), \((x_2, \ldots)\), \((x_2+X_2, \ldots)\) must lie in a plane (\Go{en-1.1-s62}{§ 62}). In other words, the volume of the pyramid whose vertices are these four points must be zero. We get this volume at once by writing \(x_2\), \(y_2\), \(z_2\), \(X_2\), \(Y_2\), \(Z_2\) for \(f\), \(g\), \(h\), \(F\), \(G\), \(H\) and \(x_1\), \(\ldots\) \(X_1\), \(\ldots\) for \(x\), \(\ldots\) \(X\), \(\ldots\) in the formula of \Go{en-1.1-s65}{§ 65}. It is therefore
\[\begin{aligned} \frac{1}{6}rX_2[(y_1-y_2)Z_1&-(z_1-z_2)Y_1]+\ldots \\ &=\frac{1}{6}r\{X_1(y_2Z_2-z_2Y_2)+X_2(y_1Z_1-z_1Y_1) \\ &\quad +Y_1(z_2X_2-x_2Z_2)+Y_2(z_1X_1-x_1Z_1) \\ &\quad +Z_1(x_2Y_2-y_2X_2)+Z_2(x_1Y_1-y_1X_1)\}. \end{aligned}\]

But from the last three of the six equations in \Go{en-1.1-s69}{§ 69} we get
\[\begin{aligned} X_1L+Y_1M+Z_1N&=X_1(y_2Z_2-z_2Y_2)+\ldots \\ X_2L+Y_2M+Z_2N&=X_2(y_1Z_1-z_1Y_1)+\ldots \end{aligned}\]
The volume of the pyramid thus
\[\begin{aligned} &=\frac{1}{6}r\{(X_1+X_2)L+(Y_1+Y_2)M+(Z_1+Z_2)N\} \\ &=\frac{1}{6}r\{AL+BM+CN\} \end{aligned}\]
by the first three of those six equations. So if this pyramid is to vanish, and the system is therefore to admit reduction to two forces lying in a plane, we must have
\[AL+BM+CN=0.\]

\emph{c}) Remarkably, then, the expression \(\frac{1}{6}r(AL+BM+CN)\), or \(\frac{1}{6}(AL+BM+CN)\) itself if the coordinate system is rectangular, gives in general the volume of the pyramid determined by the two resultant forces \((X_1, \ldots)\) and \((X_2, \ldots)\). We draw the following conclusion.

\emph{However a system of forces in space is} \NFolio{MB3}{102}\emph{reduced to two forces, the pyramid that has these two forces as opposite edges always has the same volume.}

This proposition can also be proved very simply in the following way. Let the system be reduced on one occasion to the two forces \(PQ\), \(RS\) and on another to the two forces \(P'Q'\), \(R'S'\). The former forces are then equivalent to the latter, so for an arbitrarily chosen axis \(MN\) we have (\Go{en-1.1-s59}{§ 59})
\[MNPQ+MNRS=MNP'Q'+MNR'S'.\]

Now let the two arbitrary points \(M\), \(N\) coincide with \(P\), \(Q\), respectively. Then the pyramid is
\[MNPQ=0\]
and we get
\[PQRS=PQP'Q'+PQR'S'.\]

Likewise, on letting \(MN\) coincide in turn with \(RS\), \(P'Q'\), \(R'S'\), we get
\[\begin{aligned} RSPQ&=RSP'Q'+RSR'S', \\ P'Q'PQ+P'Q'RS&=P'Q'R'S', \\ R'S'PQ+R'S'RS&=R'S'P'Q'. \end{aligned}\]

Adding these four equations and noting that
\[PQRS=RSPQ \quad \text{ etc.}\]
(\Go{en-1.1-s63}{§ 63}, 1), we get
\[2PQRS=2P'Q'R'S'\]
and hence
\[PQRS=P'Q'R'S'\]
as was to be proved\Fn{The discoverer of this remarkable theorem is Mr. \Sp{Chasles} (cf. \Sp{Gergonne}, Démonstration d'un théorème de M. Chasles, Gergonne Annales, vol. XVIII, p. 372). I proved it in this latter way in \Sp{Crelle}'s Journal für die reine und angewandte Mathematik, and there used quite similar observations to derive the following much more general proposition. \emph{Let there be any number \((n)\) of forces acting on a free rigid body. If these forces are in equilibrium or can be reduced to a single force, the algebraic sum of the \(\frac{1}{2}n(n-1)\) triangular pyramids formed by representing the forces as lines and taking any pair of them as opposite edges of a pyramid is zero. In the general case, however, where the \(n\) forces cannot be reduced to one force but can always be reduced to two, that sum of pyramids equals the pyramid itself formed by the two resultant forces.} (Beweis eines neuen, von Herrn \Sp{Chasles} in der Statik entdeckten Satzes, Crelle's Journal, vol. 4, p. 179 [reprinted further down in the present volume]).}.

\ShortRule
\NFolio{MB3}{103}\Head{\HeadMark{1.1-h517}{On Equilibrium Among Parallel Forces in Space}On Equilibrium Among Parallel Forces in Space}
\SecKey{1.1-s73}§ 73. Let us apply the general theory of equilibrium just presented to the special case where all the forces of the system are \Sp{parallel} to one and the same straight line. Imagine combining the forces of such a system two at a time. Since the resultant of two parallel forces that do not form a couple is a force parallel to them (\Go{en-1.1-s26}{§ 26}), we see in advance that in general such a system has a single resultant parallel to that straight line, or reduces to a couple whose plane is parallel to it, or finally is in equilibrium. The calculation goes as follows.

Let \(p\) be a segment of a line parallel to the forces of the system, and let the projections of \(p\) onto the three coordinate axes be \(a\cdot p\), \(b\cdot p\), \(c\cdot p\), where \(a\), \(b\), \(c\) are numbers that can be found from the angles that the three coordinate axes and \(p\) make with one another. Then if we denote the forces \((X, Y, Z)\), \((X', Y', Z')\), and so on simply by \(P\), \(P'\), \(\ldots\), we have
\[\begin{array}{lll} X=aP, & Y=bP, & Z=cP, \\ X'=aP', & Y'=bP', & Z'=cP', \end{array}\]
and so on, and with the summation sign \(\sum\) the six quantities determining the state of the system (\Go{en-1.1-s65}{§ 65}) become
\[\begin{gathered} A=a\cdot \sum P, \quad B=b\cdot \sum P, \quad C=c\cdot \sum P, \\ L=c\cdot \sum yP-b\cdot \sum zP, \quad M=a\cdot \sum zP-c\cdot \sum xP, \\ N=b\cdot \sum xP-a\cdot \sum yP. \end{gathered}\]

From this it follows at once that
\[AL+BM+CN=0\]
hence a system of parallel forces must always be reducible to two forces lying in the same plane, as observed at the outset, and therefore in general to a single force. This force is \((a\sum P, b\sum P, c\sum P)\), hence a force \(P_1=\sum P\) parallel to the forces of the system and equal to their algebraic sum. The equation for the projection of this resultant onto the \(yz\) plane (\Go{en-1.1-s71}{§ 71}, \emph{a}) is
\[c\cdot \sum yP-b\cdot \sum zP=(cy_1-bz_1)\sum P\]
\NFolio{MB3}{104}or, if we put
\[\frac{\sum xP}{\sum P}=\xi, \quad \frac{\sum yP}{\sum P}=\eta, \quad \frac{\sum zP}{\sum P}=\zeta,\]
we have
\[c(\eta-y_1)=b(\zeta-z_1)\]
and likewise
\[a(\zeta-z_1)=c(\xi-x_1) \text{ and } b(\xi-x_1)=a(\eta-y_1)\]
are the equations for the projections of the resultant onto the \(zx\) and \(xy\) planes.

If the sum of the forces \(P\), \(P'\), \(\ldots=0\), then \(A\), \(B\), \(C\) are also zero and the system reduces in general to a couple. Its plane, if drawn through the origin of coordinates, has the equation (\Go{en-1.1-s70}{§ 70})
\[\begin{gathered} Lx+My+Nz \\ =(bz-cy)\sum xP+(cx-az)\sum yP+(ay-bx)\sum zP=0 \end{gathered}\]
and therefore lies parallel to the directions of the forces. With perpendicular coordinates, the moment of the couple is
\[\begin{gathered} \sqrt{L^{2}+M^{2}+N^{2}} \\ =\sqrt{(\sum xP)^{2}+(\sum yP)^{2}+(\sum zP)^{2}-(a\cdot \sum xP+b\cdot \sum yP+c\cdot \sum zP)^{2}}, \end{gathered}\]
since in a rectangular coordinate system
\[a^{2}+b^{2}+c^{2}=1.\]

Finally, if \(\sum P=0\), and hence
\[A=0, \quad B=0, \quad C=0\]
and if moreover
\[L=0, \quad M=0, \quad N=0\]
so that the ratios are
\[\sum xP:\sum yP:\sum zP=a:b:c,\]
there is equilibrium. Since this double proportion takes the place of two equations, three equations of condition are necessary and sufficient for a system of parallel forces to be in equilibrium.

\Sp{Addition}. This whole calculation becomes much simpler if we place the coordinate system so that one axis, say the \(z\) axis, is parallel to the forces. We then have
\[a=0, \quad b=0, \quad c=1\]
and the conditions of equilibrium reduce to
\[\sum P=0, \quad \sum xP=0, \quad \sum yP=0.\]

If only the first of these equations is satisfied, the system of forces is equivalent to a couple whose plane has the equation \NFolio{MB3}{105}\[x\cdot \sum yP-y\cdot \sum xP=0\]
and whose moment in perpendicular coordinates is
\[\sqrt{(\sum xP)^{2}+(\sum yP)^{2}}.\]

If \(\sum P\) is nonzero, the forces have a resultant parallel to the \(z\) axis and equal to \(\sum P\), which intersects the \(xy\) plane at a point with coordinates \(\xi\) and \(\eta\).

\ShortRule
\Head{\HeadMark{1.1-h527}{Chapter Six. Further Development of the Theory of Moments}Chapter Six.\NL Further Development of the Theory of Moments.}
\SecKey{1.1-s74}§ 74. If a system of forces in space is out of equilibrium, its moment, or the moment of the two forces to which the system can always be reduced, varies in general from one axis to another. The very remarkable laws governing these changes will be the subject of our next investigations.

In \Go{en-1.1-s30}{§ 30} and \Go{en-1.1-s48}{§ 48} we saw the exceedingly simple relations among the moments of a system, or of its resultant, about different points of the plane when the system lies in that plane and can be reduced to a single force. The investigations we are now about to undertake will be related to those, with the added complexity that attends any geometrical investigation as soon as we carry it from two dimensions into three.

\ShortRule
\Head{\HeadMark{1.1-h531}{Relations Among Moments Whose Axes Meet at a Point}Relations Among Moments Whose Axes Meet at a Point}
\SecKey{1.1-s75}§ 75. All the forces of a system in space can be reduced (\Go{en-1.1-s57}{§ 57}) to a single force \(v\) passing through an arbitrarily chosen point \NFolio{MB3}{106}\(M\) (cf. \Go{en-fig-MB3_106.24}{Fig. 24}) and a couple \(w\), whose forces we take to be \(PQ\) and \(P'Q'\). Take the plane of the couple and its force \(P'Q'\) also to pass through \(M\), which is always possible by \Go{en-1.1-s50}{§ 50}, Corollary. Then about an axis \(MN\) drawn through \(M\), the moments of both \(v\) and \(P'Q'\) are zero. Hence the moment of the system about that same axis equals the moment of \(v\) and \(w\) (\Go{en-1.1-s59}{§ 59}), equals the moment of \(PQ\), equals six times the volume of the pyramid \(MNPQ\),
\[=2MPQ\cdot MN\cdot \sin(MPQ^{\wedge}MN).\]

Thus if we take all the axes to which a system is referred to have the same length, as we will throughout this chapter, we have the following proposition.

\Figs{\OneFig{MB3_106.24}{24}}
\emph{For each point \(M\) there is a plane \(MPQ\) through it such that the moment of the system about any axis meeting the point \(M\) is proportional to the sine of the angle the axis makes with this plane.}

\SecKey{1.1-s76}§ 76. To give ourselves a clearer picture of the relations that thus hold among the moments about axes through \(M\), let us mark off from \(M\) along each axis, such as \(MS\) and \(MN\), segments \(Ms\) and \(Mn\) proportional to the moments belonging to the axes. Thus if \(MS\) is perpendicular to the plane \(MPQ\), we have the ratio
\[Ms:Mn=1:\cos SMN\]
so \(Mns\) is a right angle. That is, the point \(n\) lies on the sphere described on \(Ms\) as diameter, which is therefore tangent to the plane \(MPQ\) at \(M\). In other words, we have the following.

\emph{The moment about any axis through \(M\) is proportional to the part \(Mn\) of the axis cut off by this sphere.}

Just as of all the chords of the sphere through \(M\), the chord perpendicular to the tangent plane at \(M\) is the greatest, being a diameter, and all the chords from \(M\) that make the same angle with it are equal, so among all the axes drawn through \(M\), the perpendicular to the plane \(MPQ\) has the greatest moment, and moments of equal magnitude belong to all axes inclined to it at \NFolio{MB3}{107}equal angles. Further, just as the chords become zero when they come to lie in the tangent plane itself, the moment about every axis in that plane through \(M\) is zero as well. Finally, let \(MN\) and \(MO\) be two axes issuing from \(M\) in directly opposite directions, and let the line on which both lie meet the sphere at \(n\). The moment of each of them is expressed by the same straight line \(Mn\). But since \(n\) falls on the same side of \(M\) as \(N\) and on the opposite side from \(O\), \(Mn\) represents a positive moment for one axis and an equally large negative moment for the other.

Draw an arbitrary plane through \(M\). It cuts the sphere in a circle, and the line where this plane meets the tangent plane to the sphere at \(M\) is tangent to the circle. Clearly, what we just observed for the chords of the sphere holds for the chords of this circle as well. Thus just as a sphere can be described through any point in space, a circle can be described in a plane through any point of that plane with the property that the moment about each axis lying in the plane through the point is proportional to the chord that the circle cuts off from the axis. Of all these axes, the tangent to the circle therefore has zero moment, the axis perpendicular to it has the greatest moment, and so on.

Now six times the volume of the pyramid \(MNPQ\) gives, in the first instance, the moment of the force \(PQ\). Thus what we have said so far about the moments of an entire system also holds for the moments of a single force \(PQ\). That is, the moments of the force \(PQ\) about axes through \(M\) are proportional to the parts of those axes that fall inside a sphere tangent to the plane \(MPQ\) at \(M\).

\SecKey{1.1-s77}§ 77. The greatest of all the moments of a system about axes through \(M\) is \(2MN\cdot MPQ\). The diameter of the sphere from \(M\) perpendicular to \(MPQ\) represents the direction of its axis and its magnitude compared with the moments about the other axes that meet at \(M\). To compare the moments of several systems, or of several individual forces, about axes drawn through \(M\), we must therefore describe just as many spheres through \(M\) whose diameters from \(M\) are perpendicular to the triangles \(MPQ\) belonging to the individual systems or forces \NFolio{MB3}{108}and proportional to the areas of those triangles. Such a diameter, which lies along the axis of greatest moment and is proportional to that moment, shall be called \Sp{the line of greatest moment}.

Thus for a single force \(PQ\), the line of greatest moment with respect to the point \(M\) is a perpendicular erected at \(M\) to the plane \(MPQ\), proportional to that triangle.

\SecKey{1.1-s78}§ 78. When a system of forces \(AB\), \(CD\), \(\ldots\) is reduced to a single force \(v\) through \(M\) and a couple \(PQ\), \(P'Q'\) (\Go{en-1.1-s75}{§ 75}), the latter is formed by composing couples lying in the planes \(MAB\), \(MCD\), \(\ldots\) whose moments are twice the areas of these triangles (\Go{en-1.1-s58}{§ 58}). But by \Go{en-1.1-s53}{§ 53} this composition can be carried out by erecting normals at \(M\) to the planes \(MAB\), \(MCD\), \(\ldots\), taking their lengths proportional to the corresponding triangles, and finding the resultant of these lines regarded as forces. For the resultant is perpendicular to the plane of the required resultant couple \(PQ\), \(P'Q'\) and, if \(P'Q'\) is drawn through \(M\), proportional to the triangle \(MPQ\).

But by the definition in \Go{en-1.1-s77}{§ 77}, these normals also represent the lines of greatest moment for the individual forces and for the system they form with respect to the point \(M\). We therefore conclude the following.

\emph{The line of greatest moment of a system of forces with respect to a given point is the resultant of the lines of greatest moment of the individual forces of the system through that same point.}

\SecKey{1.1-s79}§ 79. A geometrical consequence of some interest follows from the proposition just derived. With respect to the point \(M\), let \(Ms\), \(Ms'\), \(\ldots\) be the lines of greatest moment for the forces \(AB\), \(CD\), \(\ldots\), and let \(Ms_1\) be the line of greatest moment for the system of these forces. Describe spheres on \(Ms\), \(Ms'\), \(\ldots\) and \(Ms_1\) as diameters, and draw an arbitrary axis \(MN\) through \(M\) meeting the surfaces of these spheres, besides at \(M\), again at \(n\), \(n'\), \(\ldots\) and \(n_1\), respectively. Then the segments \(Mn\), \(Mn'\), \(\ldots\) and \(Mn_1\) are the moments about the axis \(MN\) of the individual forces \(AB\), \(CD\), \(\ldots\) and of the system they form. Thus
\[Mn+Mn'+\ldots=Mn_1\]
which gives us the following proposition.

\NFolio{MB3}{109}\emph{Describe several spheres through a point \(M\), draw an arbitrary straight line through \(M\), and mark off on it from \(M\) a segment equal to the algebraic sum of the chords that the spheres cut off on that line. This segment is a chord of a new sphere passing through \(M\), whose diameter drawn through \(M\) is, in the language of statics, the resultant of the diameters of the original spheres drawn through \(M\).}

Thus just as the effects of several forces meeting at a point can be reduced to the effect of a single force through the same point, several spheres meeting at a point can also be composed into a single sphere. And likewise several circles in one plane through the same point can be combined into a new circle.

Thus if \(DA\), \(DB\) (cf. \Go{en-fig-MB3_109.25}{Fig. 25}) are two adjacent sides of a parallelogram and \(DC\) is its diagonal, and circles are described on these three lines as diameters, the third circle can be viewed as arising by composition of the first two. For if an arbitrary line through \(D\) cuts the three circles at \(a\), \(b\), \(c\), respectively, the chord \(Dc\) of the third circle is composed of the chords \(Da\) and \(Db\) of the first two.

\Figs{\OneFig{MB3_109.25}{25}}
To prove this directly, observe that \(DaA\), \(DbB\), \(DcC\) are right angles, since they lie in semicircles. Hence \(Da\), \(Db\), \(Dc\) are the perpendicular projections of \(DA\), \(DB\), \(DC\) onto one and the same straight line. But the projection of \(DC\) always equals the sum of those of \(DA\) and \(AC\), and the projection of \(AC\) equals that of \(DB\), a line equal and parallel to \(AC\). Thus
\[Dc=Da+Db.\]

\SecKey{1.1-s80}§ 80. This composition \NFolio{MB3}{110}of circles grew out of considerations from statics but has now been presented and proved in purely geometrical terms. It can in turn be put to work in statics as the basis of a \Sp{new proof of the parallelogram of forces}, a proof differing from most others in that it gives the direction and magnitude of the resultant together. The proof calls for the following observations.

1) If a straight line through \(D\) cuts the three circles at \(a\), \(b\), \(c\), and a second straight line through \(D\) cuts them at \(a'\), \(b'\), \(c'\), then the three arcs \(aa'\), \(bb'\), \(cc'\) are similar, for each measures half the angle formed by the two straight lines. Conversely, if from three points \(a\), \(b\), \(c\) of the three circles lying on a straight line with \(D\) we cut off on the circles, in the same sense, three similar arcs \(aa'\), \(bb'\), \(cc'\), then \(a'\), \(b'\), \(c'\) also lie on a straight line with \(D\).

2) Now divide each of the three circles, which I will denote briefly by \(A\), \(B\), \(C\) after the endpoints of their diameters, into the same number of equal parts. Do this so that some division point of circle \(A\), one of \(B\), one of \(C\), and \(D\) itself lie on a straight line. Then, by the observation just made, if we count onward from these three points on their respective circles in the same direction, each set of three equally numbered division points will again lie on a straight line with \(D\).

3) Require in addition that the point \(D\) common to the circles be a division point of each of them. Now if \(a\), \(b\), \(c\) are any three corresponding division points, that is, three that lie on a straight line with \(D\), we have
\[Da+Db=Dc.\]
So if \(a\) falls at \(D\) and the line is therefore tangent to circle \(A\) at \(D\), we must have
\[Db=Dc\]
and hence \(b\) must coincide with \(c\). That is, the tangent through \(D\) to circle \(A\) passes through the common intersection \(E\) of circles \(B\) and \(C\). If, as required, \(D\) is a division point of circle \(A\), then \(E\) is a division point of circles \(B\) and \(C\). Thus for \(D\) to be a division point of each of the last two circles, as required, it is necessary and sufficient that each of their arcs \(DFE\) and \(DGE\) stand in a rational ratio to its whole circle.

But \(DEB\) and \(DEC\) are right \NFolio{MB3}{111}angles, as angles in semicircles, and \(E\), \(B\), \(C\) therefore lie on a straight line. So the arc \(DFE\) measures the angle
\[2\cdot DBE=2\cdot ADB\]
and the arc \(DGE\) the angle
\[2\cdot DCE=2\cdot ADC\FnM{en6}.\]\FnT{en6}{More generally, this figure abounds in remarkable relations. The points \(E\), \(H\), \(I\) in which circles \(B\) and \(C\), \(A\) and \(C\), \(A\) and \(B\) meet besides at \(D\) lie on the sides \(BC\), \(AC\) and the diagonal \(AB\) of the parallelogram, respectively, and the normals drawn at \(E\), \(H\), \(I\) to \(BC\), \(AC\), \(AB\) meet at \(D\). Of these normals, \(DE\) is tangent to circle \(A\) and \(DH\) to circle \(B\), and if \(DI\) is extended up to \(K\) on circle \(C\), then \(DI=IK\). Further, just as with the arcs \(DFE\) and \(DGE\) above, all the other arcs into which the three circles divide one another can be expressed by angles in the parallelogram \(AB\). For example, the arcs \(HLD\), \(DFE\), \(HDE\) of circles \(A\), \(B\), \(C\) are similar and measure an angle equal to \(2\cdot ADB\). The arcs \(DaI\), \(EbI\) of circles \(A\), \(B\) are similar and measure an angle equal to \(2\cdot DAB\). The arcs \(IAH\), \(IMD\) of circles \(A\), \(B\) are similar, for each measures an angle equal to \(2\cdot DBA\), and so on.}Thus it is only necessary that in the parallelogram \(DACB\) each of the two angles the diagonal \(DC\) makes with the sides be commensurable with \(360^{\circ}\). Suppose then that \(360^{\circ}\) is divided into \(m\) equal parts, of which \(p\) parts make up the angle \(ADC\) and \(q\) make up \(CDB\). If the circumference of each of the three circles is likewise divided into \(m\) equal parts, the arc \(DFE\) contains \(2(p+q)\) and \(DGE\) contains \(2p\) such parts. And if \(D\) is taken as the first division point in each circle and we count around each in the direction determined by the order \(DBCA\), the \(x\)th division point of circle \(A\), the \((x+2[p+q])\)th of circle \(B\), and the \((x+2p)\)th of circle \(C\) always lie in a straight line with \(D\).

4) Now let us draw straight lines from \(D\) to all the other \(m-1\) division points of circle \(A\), each representing in magnitude and direction a force acting on \(D\). Likewise the division points of circle \(B\) are to determine a second system of forces acting on \(D\), and those of circle \(C\) a third. Because of the equation
\[Da+Db=Dc\]
when \(a\), \(b\), \(c\) are three corresponding division points (as in 3)), the force in circle \(C\) corresponding to these division points is equivalent to the other two. And since the division points of all three circles can be grouped in threes that lie on a straight line with \(D\), the \NFolio{MB3}{112}resultant of the forces of circle \(A\) combined with the resultant of the forces of circle \(B\) will be equivalent to the resultant of the forces of circle \(C\).

5) Now consider the forces of one of the three circles on their own. Any two directed from \(D\) toward division points of the circle lying at equal distances on either side of \(D\) are equal, so they have a resultant directed along the diameter drawn through \(D\). The resultant of all the forces of the circle must therefore have this same direction.

Further, any two circles, together with their chords, or the forces represented by them, are clearly similar figures. We pass from one to the other by changing each force of the one circle in the ratio of its diameter to the diameter of the other. The resultants of all the forces of the one circle and of the other therefore stand in this same ratio. Thus the diameters \(DA\), \(DB\), \(DC\) indicate both the directions and the ratios of the magnitudes of the resultants of the three systems of forces.

6) Thus by what was proved in 4), of the three forces represented by \(DA\), \(DB\), \(DC\), the last is equivalent to the first two. The parallelogram of forces is thereby proved for the case where the diagonal \(DC\) makes angles with the sides each of which stands in a rational ratio to \(360^{\circ}\). I leave it to the reader to complete the proof for irrational ratios.

\ShortRule
\Head{\HeadMark{1.1-h562}{On the Axes of Greatest Moment}On the Axes of Greatest Moment}
\SecKey{1.1-s81}§ 81. If we are given the line of greatest moment for a point \(M\), which by its direction and length gives the axis of greatest moment belonging to that point and the value of the moment (\Go{en-1.1-s77}{§ 77}), we can find the moment about any other axis through \(M\) at once. In \Go{en-1.1-s78}{§ 78} we showed how to determine this line of greatest moment, and we now want to investigate the law by which its \Sp{direction} and \Sp{length} \Sp{vary} from one point to another.

Suppose, then, that a system of forces has been reduced to a single force \(v\) through an arbitrarily chosen point \(M\) and a couple \(w\). Likewise suppose the system has been reduced to a force \(v'\) through \NFolio{MB3}{113}any other point \(M'\) and a couple \(w'\).

Since \(v\) and \(w\) are thus equivalent to \(v'\) and \(w'\), \(v\), \(w\) and \(-w'\) are also equivalent to \(v'\). The force \(v\) must therefore lie in the plane of the couple resulting from \(w\) and \(-w'\), or at least be parallel to that plane (\Go{en-1.1-s57}{§ 57}), and with \(-v'\) it must form a couple that balances that resultant couple (\Go{en-1.1-s15}{§ 15}, 1). Hence the forces \(v\) and \(v'\) are equal and have parallel lines of action, and the planes of the couples \(w\) and \(w'\) cut the plane of these lines of action in parallel straight lines (\Go{en-1.1-s51}{§ 51}). If \(M'\) is a point on the very line of action of \(v\), \(v\) and \(v'\) coincide and so have the same effect. Hence the couples \(w\) and \(w'\) are then equivalent, that is, they lie in parallel planes and have equal moments.

That the direction and intensity of the force \(v\) are unchanged from one point \(M\) to another also follows from the fact that \(v\) is the resultant of the forces of the system moved parallel to their directions to a point \(M\).

Since \(w\) is equivalent to \(w'\) and the couple \(v'\), \(-v\), if we project all three couples onto a plane, the moment of the projection of \(w\) equals the moment of the projections of \(w'\) and of \(v'\), \(-v\) (\Go{en-1.1-s54}{§ 54}, 5). To make the picture more definite, let us imagine the common direction of \(v\) and \(v'\) to be vertically upward. Now if the plane of projection is horizontal and we project onto it perpendicularly, the projection of the couple \(v'\), \(-v\) is zero and the moments of the projections of \(w\) and \(w'\) are equal.

The moment of the projection of the couple \(w\) onto a horizontal plane is therefore the same for all points \(M\), and so the moment of \(w\) itself is smallest at those points \(M\) for which the plane of \(w\) is horizontal.

To find these points, if there are any, let us project the couples \(w\) and \(w'\) perpendicularly onto the plane of the couple \(v'\), \(-v\). By the foregoing proposition on projections, the moment of the projection of \(w\) then equals the sum of the moments of the couple \(v'\), \(-v\) itself, lying in the plane of projection, and of the projection of \(w'\). Now if \(w'\) is horizontal, and thus perpendicular to the plane of projection, the moment of its projection is zero. In that case the projection of the couple \(w\) and the couple \(v'\), \(-v\) therefore have equal moments. And since the lines of intersection of the planes of \(w\) and \(w'\) with the plane of \((v', -v)\) are always parallel, and \(w'\) is now to be horizontal, \NFolio{MB3}{114}the two lines where \(w\) and \(w'\) meet the vertical plane of \((v', -v)\) are now horizontal. This gives the following rule for finding the points \(M'\) for which \(w'\) is horizontal.

Through the force \(v\) belonging to any point \(M\) draw a (vertical) plane that intersects the plane of the couple \(w\) belonging to the same point in a horizontal line. Project the couple perpendicularly onto this plane and complete the force \(-v\) with a second force \(v'\) in the same plane to form a couple having the same moment as the projection of \(w\). Then every couple \(w'\) belonging to a point \(M'\) on the line of action of \(v'\) will be horizontal.

Conversely, suppose \(v'\) and \(w'\) meeting at right angles are given, and through an arbitrary point \(M\) we draw a force \(v\) parallel and equal to \(v'\). Then the couple formed by composing the couple \(w'\) with the couple \(v'\), \(-v\) is the one belonging to \(M\). Its plane intersects the plane of \((v', -v)\) in a horizontal line, while its moment and its angle with the horizontal \(w'\) are greater the greater the moment of the couple \(v'\), \(-v\), and thus the farther \(M\) is from \(v'\).

\SecKey{1.1-s82}§ 82. With these preliminaries it is quite easy to find the line of greatest moment belonging to each point \(M\). By \Go{en-1.1-s77}{§ 77} this line is perpendicular to the couple \(w\) of the point and proportional to the moment of that couple. It is therefore what we called the axis of the couple in \Go{en-1.1-s53}{§ 53}. Now the resultant of the axes of two couples to be composed is the axis of the resultant couple (ibid.). Since the couple \(w\) is now formed by composing the couple \(w'\) with the couple \(v'\), \(-v\), the line of greatest moment for the point \(M\) is the resultant of the line of greatest moment for a point \(M'\) on \(v'\) and the axis, determined to the same scale, of the couple \(v'\), \(-v\). The construction required is the following.

\Figs{\OneFig{MB3_114.26}{26}}
Let \(v'\) be perpendicular to \(w'\), as before, and let \(AB\) (cf. \Go{en-fig-MB3_114.26}{Fig. 26}) represent the line of action of \(v'\). We will call it \Sp{the principal line of the system}, and once again imagine it vertical. For each of its points \(M'\) the line of greatest moment is a length \(M's'\), laid off on it from \NFolio{MB3}{115}\(M'\) and proportional to the moment of \(w'\).

Now let \(M\) be any other point in space and let \(M'\) be the point of the principal line that lies on a horizontal line with \(M\). Then \(MAB\) is the plane of the couple \(v'\), \(-v\), \(M'M\) is its arm, and thus \(M'M\cdot v\) is its moment, and a perpendicular \(MO\) to the plane \(MAB\) proportional to this moment is the axis of the couple. The line of greatest moment for \(M\) is accordingly found as the resultant \(Ms\) of \(MO\) and a line \(MQ\) drawn from \(M\) equal and parallel to \(M's'\). Equivalently, it is the hypotenuse \(Ms\) of the triangle \(MOs\) right-angled at \(O\), in which \(Os\) equals and is parallel to \(M's'\). Hence it is perpendicular to the perpendicular \(M'M\) dropped from \(M\) onto the principal line, and its magnitude and the angle it makes with the principal line depend in one and the same system only on the length of this perpendicular.

Since \(MO\) is proportional to \(M'M\cdot v\), the ratio \(MO:M'M\), or the tangent of the angle \(MM'O\), is proportional to \(v\) and hence constant, because \(v\) is unchanged in magnitude from one point \(M\) to another. Thus for all points on one and the same horizontal line \(M'C\) through \(M'\), the corresponding \(O\) lie on a horizontal line \(M'D\) that also passes through \(M'\). The point \(s\) lies vertically above \(O\) at a height equal to \(M's'\), and thus on a parallel \(s'E\) to \(M'D\) through \(s'\). So if we let the points \(M\) and \(s\) move along \(M'C\) and \(s'E\) in such a way that the line \(Ms\) is always perpendicular to \(M'C\), then \(Ms\) is always the line of greatest moment for \(M\). We plainly see from this that as the distance of \(M\) from \(M'\) grows, both the magnitude of this line and its angle with the principal line continue to increase.

If we denote the angle \(OsM\), or the angle of \(Ms\) with the principal line, by \(\omega\) and write the constant angle as \(CM'D=\alpha\), we have
\[Ms=\sqrt{M's'^{2}+M'M^{2}\operatorname{tang}\alpha^{2}} \text{ and } \operatorname{tang}\omega=\frac{M'M}{M's'}\operatorname{tang}\alpha\]
which shows the same thing.

To conclude, let us gather the results in the following propositions.

1) \emph{For all points on the surface of a cylinder described about the principal line as axis, the lines of greatest moment are equal, are all tangent to the cylinder, and make equal angles with the principal line. Thus for all points on one and the same generating line of the cylinder, these} \NFolio{MB3}{116}\emph{lines are parallel and lie in a plane tangent to the cylinder along that generating line. For all points, by contrast, on the intersection of the cylinder's surface with a plane perpendicular to the principal line, that is, on a circle, the corresponding lines form the surface of a hyperboloid of one sheet generated by revolution about the principal line.}

2) \emph{The farther a point is from the principal line, and hence the greater the diameter of the cylinder, the greater is the corresponding line of greatest moment and the nearer the angle of this line with the principal line comes to a right angle, since its tangent is proportional to the distance of the point from the principal line. For points lying on a straight line perpendicular to the principal line, the corresponding lines form the surface of a hyperbolic paraboloid.}

For as \(M\) moves along \(M'C\), \(Ms\) remains parallel to a plane perpendicular to \(M'C\) and continues to meet both lines \(M'C\) and \(s'E\).

3) \emph{For every point on the principal line, the line of greatest moment lies along the principal line itself and is smaller than for any other point, thus a \Sp{Minimum maximorum}.}

\SecKey{1.1-s83}§ 83. \Sp{Problem}. \emph{To find the equations of the principal line and the value of the smallest of the greatest moments.}

\Sp{Solution}. Let the coordinate system be rectangular. First refer the system of forces to an axis \(t\) through the point \((f, g, h)\), of length \(1\), and making the angles \(\varphi\), \(\chi\), \(\psi\) with the \(x\), \(y\), \(z\) axes. The projections of the axis onto the coordinate axes are then \(\cos\varphi\), \(\cos\chi\), \(\cos\psi\), and we get the moment about this axis by substituting these cosines for \(F\), \(G\), \(H\) in the expression for the moment found in \Go{en-1.1-s65}{§ 65}. Hence if we denote this moment by \(T\) and put, for brevity,
\[\EqKey{en-eq-584-1}\begin{gathered} L-gC+hB=L', \quad M-hA+fC=M', \\ N-fB+gA=N', \end{gathered} \tag{1}\]
we get
\[\EqKey{en-eq-584-2}T=L'\cos\varphi+M'\cos\chi+N'\cos\psi. \tag{2}\]

If we further put
\[\sqrt{L'^{2}+M'^{2}+N'^{2}}=T'\]
and
\[\EqKey{en-eq-585-3}\frac{L'}{T'}=\cos\varphi', \quad \frac{M'}{T'}=\cos\chi', \quad \frac{N'}{T'}=\cos\psi' \tag{3}\]
\NFolio{MB3}{117}then
\[\EqKey{en-eq-585-4}\cos\varphi'^{2}+\cos\chi'^{2}+\cos\psi'^{2}=1 \tag{4}\]
and
\[T=T'(\cos\varphi\cos\varphi'+\cos\chi\cos\chi'+\cos\psi\cos\psi').\]

By \Go{en-eq-585-4}{(4)}, however, we may take \(\varphi'\), \(\chi'\), \(\psi'\) as three angles that a straight line makes with the \(x\), \(y\), \(z\) axes. Call this line \(t'\) and draw it also through \((f, g, h)\). Hence
\[\cos\varphi\cos\varphi'+\cos\chi\cos\chi'+\cos\psi\cos\psi'=\cos t^{\wedge}t'\]
and consequently
\[T=T'\cos t^{\wedge}t'.\]

Thus if we vary only \(\varphi\), \(\chi\), \(\psi\), the greatest value is \(T=T'\), and for it the angle is \(t^{\wedge}t'=0\). In other words, among all the axes \(t\) through the point \((f, g, h)\), \(t'\) is the one with the greatest moment. The angles this axis makes with the coordinate axes are \(\varphi'\), \(\chi'\), \(\psi'\), and the greatest moment itself is \(T'\).

Of the various axes of greatest moment \(t'\) belonging to various points \((f, g, h)\), those that fall on the principal line are the ones parallel to \(v\), that is, to the resultant of \(A\), \(B\), \(C\). For them, therefore, the ratios are
\[\cos\varphi':\cos\chi':\cos\psi'=A:B:C.\]
From \Go{en-eq-585-3}{(3)} and \Go{en-eq-584-1}{(1)} this gives
\[\frac{L-gC+hB}{A}=\frac{M-hA+fC}{B}=\frac{N-fB+gA}{C}\]
which supplies two equations between the coordinates \(f\), \(g\), \(h\) of all the points that lie on the principal line together with their axes. These are therefore the two equations of the principal line itself.

Finally, in the general expression \Go{en-eq-584-2}{(2)} for the moment, take the axis with direction determined by \(\varphi\), \(\chi\), \(\psi\) to be parallel to the principal line, and thus to the resultant of \(A\), \(B\), \(C\). Then
\[\cos\varphi=\frac{A}{D}, \quad \cos\chi=\frac{B}{D}, \quad \cos\psi=\frac{C}{D}\]
where
\[D=\sqrt{A^{2}+B^{2}+C^{2}}\]
and so
\[T=\frac{AL'+BM'+CN'}{D}=\frac{AL+BM+CN}{\sqrt{A^{2}+B^{2}+C^{2}}}\]
by \Go{en-eq-584-1}{(1)}, independently, then, of \(f\), \(g\), \(h\). Hence all axes parallel to the principal line \NFolio{MB3}{118}have equal moments, whose common value is the one just found. This value therefore also belongs to the moment of an axis lying on the principal line itself, that is, to the smallest of the greatest moments.

\Sp{Addition}. It is also easy to see from \Go{en-fig-MB3_114.26}{Fig. 26} that all axes parallel to the principal line have equal moments. For since \(Ms\) is the line of greatest moment for the point \(M\), and \(MQs\) is a right angle, the line \(MQ\) equal and parallel to \(M's'\) is proportional to the moment about the axis that lies along it (\Go{en-1.1-s76}{§ 76}).

\ShortRule
\Head{\HeadMark{1.1-h592}{On the Axes Whose Moments Are Zero}On the Axes Whose Moments Are Zero}
\SecKey{1.1-s84}§ 84. The axes about which the moment of the system is zero deserve particular attention as well. They follow immediately from what precedes. Among all axes through a point \(M\), they are precisely those perpendicular to the line of greatest moment belonging to that point, and hence lying in the plane of the couple \(w\) belonging to \(M\) and drawn through that very point. In this connection we will call the plane of \(w\) drawn through \(M\) \Sp{the null plane of the point} \(M\).

Just as each point has a null plane, so conversely in every plane we can specify a point for which it is the null plane. Such a point may be called \Sp{the null point of the plane}. It has the property that of all the axes in the plane, the moment of the system is zero only about those that meet the point itself.

Suppose the vertical principal line \(AB\) (cf. \Go{en-fig-MB3_114.26}{Fig. 26} again) cuts the plane at the point \(M'\), and let \(M'C\) be a horizontal line in the plane through \(M'\). The null point \(M\) of the plane lies on this line and is at a distance
\[M'M=M's'\frac{\operatorname{tang}\omega}{\operatorname{tang}\alpha}\]
from \(M'\), where \(M's'\) and \(\alpha\) are constant and \(\omega\) denotes the angle of the plane with the horizontal (\Go{en-1.1-s82}{§ 82}). But if the plane is parallel to the principal line and at a distance \(x\) from it, so that it is tangent to a cylinder of radius \(x\) described about the principal line, the axes lying in the plane whose moments are zero are parallel to one another and make with the \NFolio{MB3}{119}horizontal plane an angle whose tangent is \(\frac{x\operatorname{tang}\alpha}{M's'}\) (cf. \Go{en-1.1-s82}{§ 82}). In this case, then, the null point of the plane is to be regarded as infinitely distant.

Once we have found the null point \(M\) of a plane in this way, the moment about another axis \(t\) in the plane that does not pass through \(M\) cannot be zero. For suppose first that the plane is not parallel to the principal line. Under the assumption governing this discussion, that the two forces to which the system can be reduced do not lie in a plane, the system can be reduced to a couple \(w\) in the given plane and a force \(v\) through \(M\) parallel to the principal line. About the axis \(t\) only the moments of the two forces forming the couple are zero. The moment of \(v\), and hence that of the system, is nonzero.

Suppose, second, that the plane is parallel to the principal line. Let \(p\) be one of the parallel axes lying in the plane about which the moment of the system is zero, and \(t\) any other axis in the plane that meets \(p\) at a point \(N\). Then through \(N\) draw a line \(v\) parallel to the principal line (in the plane), and describe a circle in the plane tangent to \(p\) at \(N\). The moments about the axes \(v\) and \(t\) are then in the ratio of the parts of \(v\) and \(t\) that lie inside the circle (\Go{en-1.1-s76}{§ 76}). Now the moment about \(v\) is the smallest of the greatest moments (\Go{en-1.1-s83}{§ 83}, Addition), and this cannot be zero under our assumption. Hence neither can the moment about the axis \(t\) be zero.

\SecKey{1.1-s85}§ 85. We can also derive the properties of null planes and null points quite easily from the propositions proved analytically above (\Go{en-1.1-s69}{§ 69}). They say that in general we can choose arbitrarily the line of action of one of the two forces to which a system is reducible, and that if one of the two forces passes through a given point, the other lies in a plane determined by and containing that point, and conversely. I now want to give another proof of these propositions based on quite simple observations, and then briefly indicate their connection with the properties of null planes and null points.

1) Suppose we have two forces \(P\) and \(P_1\) (cf. \Go{en-fig-MB3_120.27}{Fig. 27}) whose lines of action do not lie in a plane, and a line of action \(q\) lying with one of those two forces, \(P\), in a plane \(a\), and thus, at least in general, having a point \(A\) in common \NFolio{MB3}{120}with \(P\). Then in general the two forces can always be turned into two equivalent forces \(Q\) and \(Q_1\), one of which, \(Q\), has the line of action \(q\).

For \(P\) and \(P_1\) are to be equivalent to \(Q\) and \(Q_1\), so \(P\) and \(-Q\) must be equivalent to \(Q_1\) and \(-P_1\). Now \(P\) and \(-Q\) are two forces whose lines of action lie in a plane \(a\) and meet at its point \(A\). They have a resultant \(R\) passing through the point of intersection \(A\) and lying in the plane \(a\). So this resultant \(R\) must also belong to the forces \(Q_1\) and \(-P_1\), and therefore \(Q_1\) must be the resultant of \(P_1\) and \(R\). Since two forces that do not lie in a plane cannot be reduced to a single force (\Go{en-1.1-s57}{§ 57}), \(P_1\) and \(R\), as well as \(Q_1\), must lie in a plane \(a_1\) and, at least in general, meet at a point \(A_1\) in it. The line of action of \(R\) is thus the intersection of the plane \(a\) in which \(P\) and \(Q\) act with the plane \(a_1\) drawn through \(P_1\) and the point \(A\) where \(P\) and \(Q\) meet. So we are given the lines of action of the three forces \(P\), \(-Q\), \(-R\) in equilibrium and the intensity of the first of them, \(P\). We can therefore find the intensities of \(Q\) and \(R\) (\Go{en-1.1-s28}{§ 28}, \emph{a}), and from these the direction and intensity of \(Q_1\), as a force in equilibrium with \(-R\) and \(-P_1\).

\Figs{\OneFig{MB3_120.27}{27}}
2) From this we go on to infer the following. If we are given only the point \(A\) at which the line of action of the force \(Q\) is to meet the force \(P\), then as for the force \(Q_1\) we know only the plane \(a_1\) in which it must lie with \(P_1\), namely the plane \(a_1\) drawn through \(A\) and \(P_1\). But if for \(Q\) we are given only the plane \(a\) in which it is to lie with \(P\), then as for \(Q_1\) we know only the point \(A_1\) where it must meet \(P_1\), namely the intersection of the plane \(a\) with \(P_1\).

Thus if of any two forces equivalent to two forces \(P\) and \(P_1\) that do not lie in a plane, \NFolio{MB3}{121}one meets \(P\) at a point \(A\), the other lies in the plane determined by \(A\) and \(P_1\). And if one lies with \(P\) in a plane \(a\), the other passes through the intersection of \(a\) with \(P_1\).

3) Even when the given line of action of \(Q\) does not, as before, lie in a plane with that of \(P\), we can in general determine the intensity of \(Q\) and the direction and intensity of \(Q_1\) so that \(Q\) and \(Q_1\) are equivalent to \(P\) and \(P_1\). For draw a straight line \(s\) that meets both lines of action of \(P\) and \(Q\). By what precedes, we can first turn \(P\) and \(P_1\) into two forces \(S\) and \(S_1\), of which \(S\) has the line of action \(s\), and then in the same way derive from \(S\) and \(S_1\) the forces \(Q\) and \(Q_1\) equivalent to them, and hence also to \(P\) and \(P_1\).

4) \emph{Thus if a system of forces can be reduced to two forces that do not lie in a plane, the line of action of one of them can in general be chosen arbitrarily.}

All the more can we impose the still less restrictive requirement that one of the two forces pass through an arbitrarily given point or lie in an arbitrarily given plane. Thus the point \(A\) and the plane \(a\) in the proposition under 2) can also be chosen quite arbitrarily, leading us to the following conclusion.

\emph{For a system of forces that can be reduced to two forces \(P\) and \(P_1\) that do not lie in a plane, there corresponds to each point \(A\) a plane \(a_1\) through it and to each plane \(a\) a point \(A_1\) in it, in such a way that if one of the two forces, \(P\), meets the point \(A\) or acts in the plane \(a\), the other, \(P_1\), lies in the corresponding plane \(a_1\) or meets the corresponding point \(A_1\).}

5) Now if the force \(P\) passes through the point \(A\), so that the force \(P_1\) lies in the plane \(a_1\) corresponding to \(A\), every axis through \(A\) in \(a_1\) meets the lines of action of both \(P\) and \(P_1\). Thus about each of these axes the moment of \(P\) and \(P_1\), and hence that of the system, is zero.

The plane \(a_1\) corresponding to a point \(A\) is therefore the null plane of the point, and likewise the point \(A_1\) corresponding to a plane \(a\) is the null point of the plane.

\Sp{Additions}. \emph{a}) If \(a_1\) is the plane corresponding to the point \(A\), then \(A\) is also the point corresponding to the plane \(a_1\), since \NFolio{MB3}{122}if one force \(P_1\) acts in \(a_1\), the other \(P\) must meet \(A\). It is likewise clear that if the point \(A_1\) corresponds to the plane \(a\), the latter in turn corresponds to the former.

\emph{b}) If \(A\) is a point in the plane \(a\), and we take the arbitrary line of action of the force \(P\) so that it both passes through \(A\) and lies in \(a\), the force \(P_1\) must lie in the plane \(a_1\) because of the first condition and pass through the point \(A_1\) because of the second. Hence \(A_1\) must be a point of the plane \(a_1\). That is, we have the following.

If a point lies in a plane, the plane corresponding to the point passes through the point corresponding to the plane.

\SecKey{1.1-s86}§ 86. These mutual relations between points and planes are a special kind of the so-called dual or reciprocal relationships that have been studied in so many ways of late. In them two systems of points and planes are considered to be related so that each point of the one system corresponds to a plane of the other, and each plane of the one to a point of the other. In the present case there is the further condition that each point lies in the plane corresponding to it, and that, as a consequence, each plane contains the point corresponding to it. This somewhat modifies the relations that hold in duality in general and gives rise to further relations of a peculiar character. The following propositions give a brief survey of these remarkable relations\Fn{I investigated this subject in more detail in the paper ``Ueber eine besondere Art dualer Verhältnisse zwischen Figuren im Raume''\Qm{2} in Crelle's Journal, vol. 10, p. 317 (reprinted in vol. 1 of the present edition, p. 489 ff.).}\Qt{2}{``On a Particular Kind of Dual Relations Between Figures in Space''}.

First, the following propositions are immediate from what precedes.

1) \emph{To each point belongs a null plane containing it, and to each plane a null point lying in it.}

2) \emph{If a plane is the null plane of a point in it, then that point is also the null point of the plane, and conversely.}

3) \emph{If a point lies in a plane, the null plane of the point passes through the null point of the plane.}

Or, equivalently,

\(3'\)) \emph{If a plane passes through a point, the null point of the plane lies in the null plane of the point.}

\NFolio{MB3}{123}Furthermore, it follows from 3) that if several points lie in a plane, the null planes of those points pass through the null point of the plane. In other words, we have the following.

4) \emph{The null planes of several points lying in a plane meet at a point that lies in that plane and is its null point.}

Likewise, the following is a consequence of 3').

4') \emph{The null points of several planes meeting at a point lie in a plane containing that point and constituting its null plane.}

From 4) we further conclude that if several points lie in two planes at once, that is, on a straight line, their null planes pass through both the null point of the one plane and that of the other. That is, they meet along the straight line joining these two null points. Hence we have the following.

5) \emph{The null planes of several points lying on a straight line in turn meet along a straight line.}

Similarly, from 4') we get the following.

5') \emph{The null points of several planes meeting along a straight line in turn lie on a straight line.}

By 5) and 5'), then, each straight line has a second straight line corresponding to it. The null plane of each point on the one line is the plane drawn through the point and the other line, and the null point of every plane drawn through the one line is the point at which the other line cuts it. Any two corresponding straight lines of this kind are at the same time the lines of action of two forces to which the system can be reduced. For let \(a\) and \(b\) be the null planes of the points \(A\) and \(B\). If one of the two forces passes through \(A\) or \(B\), the other must lie in \(a\) or \(b\), respectively. If, therefore, one passes through \(A\) and \(B\) together, the other must have as its line of action the intersection of \(a\) with \(b\), that is, the straight line corresponding to \(AB\).

In the special case where \(B\) lies in \(a\), it follows from 3) that the null plane \(b\) of \(B\) passes through the null point \(A\) of \(a\). That is, \(a\) and \(b\) meet along \(AB\) itself. Thus every straight line drawn in a plane \(a\) through its null point \(A\), or equivalently every straight line through a point \(A\) that also lies in the null plane \(a\) of that point, and hence every axis about which the moment of the system is zero, corresponds to itself. It is therefore impossible to reduce the system to two forces of which one has such a straight line as its line of action.

\NFolio{MB3}{124}To illustrate these propositions with an example, let us try to find the null points of the three coordinate planes to which the system of forces was referred above, and the null plane of the origin of coordinates \(O\).

For an axis in the \(xy\) plane, \(h\) and \(H\) are zero (\Go{en-1.1-s62}{§ 62}), so the moment of the system (\Go{en-1.1-s65}{§ 65}) about such an axis is
\[rF(L-gC)+rG(M+fC).\]
We see at once that if we determine \(f\) and \(g\) by the equations
\[M+fC=0\text{ and }L-gC=0,\]
this moment becomes zero independently of \(F\) and \(G\), that is, for every axis in the \(xy\) plane that passes through the point \((f, g)\). This point, or
\[\left(-\frac{M}{C},\quad \frac{L}{C},\quad 0\right),\]
is therefore the null point of the \(xy\) plane, and likewise we find
\[\left(0,\quad -\frac{N}{A},\quad \frac{M}{A}\right)\text{ and }\left(\frac{N}{B},\quad 0,\quad -\frac{L}{B}\right)\]
for the null points of the \(yz\) and \(zx\) planes.

Further, for an axis drawn through \(O\), if we let its starting point \((f, g, h)\) coincide with \(O\) and hence set \(f\), \(g\), \(h\) equal to zero, the moment is given by
\[rFL+rGM+rHN.\]
Now \((F, G, H)\) is the endpoint of the axis. So if the moment about the axis is zero, this endpoint, and hence the axis itself starting at \(O\), lies in a plane with equation
\[Lx+My+Nz=0\]
which is therefore the equation of the null plane of the point \(O\).

By 4'), the null points of the coordinate planes that meet at \(O\) must lie in this plane. We also find this confirmed by our calculation when we substitute into the equation of the plane the coordinates found above for the null points.

\SecKey{1.1-s87}§ 87. Further consequences follow when we consider systems of planes that are either parallel to one and the same straight line or parallel to one another.

Three or more planes that intersect along parallel lines can \NFolio{MB3}{125}be regarded as meeting at a point at infinity. We therefore conclude from 4') as follows.

6) \emph{The null points of several planes that intersect along parallel lines lie in a plane also parallel to those lines of intersection, whose null point lies at infinity in the direction determined by the parallels.}

Further, since parallel planes can be viewed as planes intersecting along a straight line at infinity, it must follow from 5') that

7) \emph{the null points of several parallel planes lie on a straight line.}

Let \(a\), \(a'\), \(a''\), \(\ldots\) be several mutually parallel planes, and likewise let \(b\), \(b'\), \(b''\), \(\ldots\) form a second system of planes that are mutually parallel but not parallel to the first ones. Let the null points of \(a\), \(a'\), \(\ldots\) be \(A\), \(A'\), \(\ldots\), and those of \(b\), \(b'\), \(\ldots\) be \(B\), \(B'\), \(\ldots\). Then by 7), \(A\), \(A'\), \(\ldots\) lie on a straight line \(\alpha\), and \(B\), \(B'\), \(\ldots\) on a second straight line \(\beta\). Since the planes \(a\), \(a'\), \(\ldots\) are cut by the planes \(b\), \(b'\), \(\ldots\) along mutually parallel straight lines, by 6) all the null points \(A\), \(A'\), \(\ldots\) \(B\), \(B'\), \(\ldots\), and hence the straight lines \(\alpha\) and \(\beta\) as well, lie in a plane. At the same time \(\alpha\) and \(\beta\) cannot have a point in common. For if, for example, \(A\) coincided with \(B\), the null planes \(a\) and \(b\) of these points would have to coincide as well, contrary to our assumption. Hence \(\alpha\) and \(\beta\) are parallel, and we can state the following proposition.

Given several systems of parallel planes, the straight lines that can be drawn through the null points of the planes in each system are all parallel to one another.

As is easy to see, the common direction of the parallel lines is the one that we previously found to be unique for each system of forces and pictured as vertical. Let us again take this direction to be vertical and restate the previous proposition accordingly.

8) \emph{The null points of a system of parallel planes lie on a vertical line.}

From this the converse proposition follows easily.

9) \emph{If two points \(A\) and \(B\) lie on a vertical line, their null planes \(a\) and \(b\) are parallel.}

For if they were not, draw through \(B\) a plane \(b'\) parallel to \(a\). The null point of \(b'\) would then be the point \NFolio{MB3}{126}where \(b'\) is met by a vertical line through \(A\), hence \(B\) itself. Thus \(B\) would have two different null planes, which is impossible.

10) \emph{Every vertical plane \(c\) has a null point at infinity, and every point at infinity \(C\) has a vertical null plane.}

For let \(A\) and \(B\) be two points in \(c\) lying on a vertical line. The null planes \(a\) and \(b\) of \(A\) and \(B\) are therefore parallel (9). And since by 3) the null point of \(c\) lies in both \(a\) and \(b\), it must be at infinity.

To prove the second part of the proposition, draw a plane \(a\) through \(C\) and a plane \(b\) parallel to \(a\), which, since \(C\) is assumed to be at infinity, is also to be regarded as passing through \(C\). By 3'), however, the null plane of \(C\) passes through both the null point \(A\) of \(a\) and the null point \(B\) of \(b\), and thus through the vertical line \(AB\) (8), and so is itself vertical.

Since the null planes of two points on a vertical line are parallel (9), they meet only along a straight line at infinity. Thus the straight line corresponding to a vertical line is at infinity. Hence neither of the two forces to which the system can be reduced can have a vertical line of action (parallel to the principal line), just as neither can coincide with an axis about which the moment of the system is zero (\Go{en-1.1-s86}{§ 86}).

\SecKey{1.1-s88}§ 88. \Sp{Additions}. Let \(ABCD\) be a triangular pyramid, and let the null points of its faces \(BCD\), \(CDA\), \(DAB\), \(ABC\) be \(F\), \(G\), \(H\), \(I\), respectively. Then \(FGHI\) is a pyramid \Sp{inscribed} in \(ABCD\) but at the same time also \Sp{circumscribed} about it. For by \Go{en-1.1-s86}{§ 86}, 4'), the plane through the null points \(G\), \(H\), \(I\) of the planes \(CDA\), \(DAB\), \(ABC\) meeting at \(A\) is the null plane of \(A\), and likewise \(HIF\), \(IFG\), \(FGH\) are the null planes of \(B\), \(C\), \(D\). The two pyramids are therefore related so that the vertices of each are the null points of the other's faces, and the faces of each are the null planes of the other's vertices. In this correspondence, each edge of one pyramid corresponds to an edge of the other. For example, the edge \(AB\) along which the faces \(DAB\) and \(ABC\) meet corresponds to the edge \(HI\) joining the null points of those faces\Fn{For the construction of two such pyramids, see the author's paper ``Kann von zwei dreiseitigen Pyramiden eine jede in Bezug auf die andere um- und eingeschrieben zugleich heissen?''\Qm{3} in Crelle's Journal, vol. 3, p. 273 (reprinted in vol. 1 of the present edition, p. 439 ff.). Cf. also \Sp{Steiner}, Systematische Entwickelungen der Abhängigkeit geometrischer Gestalten von einander (Berlin, 1832), Art. 58.}\Qt{3}{``Can Each of Two Triangular Pyramids Be Both Circumscribed about and Inscribed in the Other?''}.

\NFolio{MB3}{127}The same argument can be applied to any other polyhedron as well. Let \(S\) be a vertex of a polyhedron, \(a\), \(b\), \(c\), \(\ldots\) the faces that meet at the vertex in the order in which they adjoin each other (\(a\) adjoining \(b\), \(b\) adjoining \(c\), etc.), and \(A\), \(B\), \(C\), \(\ldots\) the null points of these faces, which therefore lie in one plane, the null plane of \(S\). Hence \(ABC\ldots\) is a planar polygon, and at every other vertex the null points of the faces surrounding it likewise determine a planar polygon. Now each side of all these polygons, for instance \(AB\), belongs to two polygons at once. For let the edge of the polyhedron at which the faces \(a\) and \(b\) meet have \(S\) as one endpoint and the vertex \(T\) as the other. Then the side \(AB\) of the polygon \(ABC\ldots\) also belongs to the polygon formed in the null plane of \(T\) by the null points of the faces meeting at \(T\). Thus all these polygons are joined as the faces of a second \Sp{polyhedron} that is \Sp{both circumscribed about and inscribed in} the first. It is inscribed because its vertices \(A\), \(B\), \(\ldots\) are the null points of the faces \(a\), \(b\), \(\ldots\) of the first, and circumscribed because its faces \(ABC\ldots\), etc., have the vertices \(S\), etc., of the first as their null points. Each therefore has as many vertices and faces as the other has faces and vertices, respectively. By the well-known theorem of Euler that the number of edges equals the sum of the numbers of vertices and faces diminished by two, the two polyhedra therefore have the same number of edges. This also follows directly from the fact that each edge of one corresponds to an edge of the other. For example, the edge of the first along which the faces \(a\) and \(b\) meet corresponds to the edge \(AB\) of the second.

To make this clearer still with an example, let \(a\) and \(a'\), \(b\) and \(b'\), \(c\) and \(c'\) be the six quadrilaterals, opposite in pairs, of a hexahedron taken in the broader sense. Then the null points \(A\), \(A'\), \(B\), \(B'\), \(C\), \(C'\) of these faces are the vertices of an octahedron inscribed in and circumscribed about the hexahedron. These vertices are likewise opposite in pairs, \(A\) and \(A'\), and so on. Just as the hexahedron has 6 faces and 8 vertices, the octahedron has 8 faces and 6 vertices. The number of edges of each of the two bodies, however, is 12.

If the hexahedron is a parallelepiped, so that \(a'\) is parallel to \(a\), \(b'\) \NFolio{MB3}{128}to \(b\), and \(c'\) to \(c\), the three diagonals \(AA'\), \(BB'\), \(CC'\) of the octahedron are parallel to one another (\Go{en-1.1-s87}{§ 87}, 8). The plane \(AA'BB'\) is parallel to the four edges of the parallelepiped in which the faces \(a\), \(a'\), \(b\), \(b'\) intersect, and so on (\Go{en-1.1-s87}{§ 87}, 6). It certainly takes some effort to picture an octahedron with parallel diagonals. It belongs to a kind of polyhedra not considered until now, those whose faces intersect within the edges that bound them. These polyhedra are analogous to the polygons mentioned in \Go{en-1.1-s45}{§ 45}, 3), whose perimeters likewise meet themselves once or more before closing.

\ShortRule
\Head{\HeadMark{1.1-h655}{Relations Among Moments Whose Axes Have Arbitrary Directions}Relations Among Moments Whose Axes Have Arbitrary Directions}
\SecKey{1.1-s89}§ 89. As we saw in \Go{en-1.1-s76}{§ 76}, the moments of a system about several axes meeting at a point \(M\) are proportional to the parts of those axes cut off by a certain sphere to be described through \(M\). Thus if the moments \(\alpha\), \(\beta\), \(\gamma\) are given for three axes \(MA\), \(MB\), \(MC\) meeting at a point \(M\) and not lying in a plane, the moment \(\delta\) about any fourth axis \(MD\) through \(M\) can be found by the following simple construction.

\emph{On the axes \(MA\), \(MB\), \(MC\) take segments \(Ma\), \(Mb\), \(Mc\) proportional to \(\alpha\), \(\beta\), \(\gamma\), and describe a sphere through the four points \(M\), \(a\), \(b\), \(c\). If it intersects the axis \(MD\) at \(d\), then \(Md\) will be proportional to the required \(\delta\).}

Likewise, from the moments \(Ma\), \(Mb\) about two intersecting axes \(MA\), \(MB\) we can find the moment \(Md\) about any third axis \(MD\) through \(M\) in the same plane as the first two, by describing a circle through \(M\), \(a\), \(b\) which will cut \(MD\) at \(d\).

\SecKey{1.1-s90}§ 90. If the three axes whose moments are given meet at right angles, the problem can be solved very simply by calculation. Let \(MS\) be the axis of greatest moment among all axes through \(M\). Then if the sphere cuts it at \(s\), \(Ms\) is a diameter of the sphere. We then have \NFolio{MB3}{129}\[Ma=Ms\cdot \cos SMA\]
or, if we denote the greatest moment by \(\sigma\) and imagine a second sphere described about \(M\) as center whose radius is the common length of the axes, and on whose surface the points \(S\), \(A\), \(B\), \(C\), \(D\) therefore lie, we can write
\[\alpha=\sigma\cos AS\]
and likewise
\[\beta=\sigma\cos BS,\quad \gamma=\sigma\cos CS,\quad \delta=\sigma\cos DS.\]

Now if, as assumed, the three axes \(MA\), \(MB\), \(MC\) meet at right angles, so that the sides and angles of the spherical triangle are all \(90^{\circ}\), we have
\[\cos DS=\cos AD\cos AS+\cos BD\cos BS+\cos CD\cos CS.\]
Substituting for \(\cos DS\), \(\cos AS\), \(\ldots\) the values \(\delta\), \(\alpha\), \(\ldots\) that are proportional to them by the preceding formulas, we get
\[\delta=\alpha\cos AD+\beta\cos BD+\gamma\cos CD.\tag{A}\]

\emph{Thus from the moments about three axes meeting at right angles at a point, we can find the moment about any fourth axis through the same point by multiplying the former three moments respectively by the cosines of the angles their axes make with the fourth axis, and adding these products.}

Further, under the same assumption that \(BC=CA=AB=90^{\circ}\), we have
\[\cos AS^{2}+\cos BS^{2}+\cos CS^{2}=1\]
and hence
\[\alpha^{2}+\beta^{2}+\gamma^{2}=\sigma^{2}\]
\[\cos AS=\frac{\alpha}{\sqrt{\alpha^{2}+\beta^{2}+\gamma^{2}}},\quad \cos BS=\text{ etc.}\]
formulas by means of which, from the moments about three axes meeting at right angles at a point, we can find both the greatest moment itself and the position of the axis through the same point about which it occurs.

\SecKey{1.1-s91}§ 91. The relation derived in \Go{en-1.1-s90}{§ 90} between four moments, three of whose four axes meet at right angles, was first given by \Sp{Euler}\Fn{Nova Acta Petropolitana, vol. VII, for 1793.}. An equally simple formula is easy \NFolio{MB3}{130}to derive for the more general case where the four axes make arbitrary angles with one another.

1) For a force represented by the straight line \(PQ\), the moment about the axis \(A_1B_1\) is the pyramid \(A_1B_1PQ\) (\Go{en-1.1-s59}{§ 59}, Addition). Let \(A\) and \(B\) be any two other points on \(A_1B_1\). Then the ratio \(A_1B_1PQ:ABPQ\) of the pyramids equals the ratio \(A_1B_1P:ABP\) of the triangles, which equals the ratio \(A_1B_1:AB\) of the straight lines. Therefore, taking the length of the axis \(A_1B_1\) as the unit of measure, we have
\[ABPQ=AB\cdot A_1B_1PQ\]
where the line \(AB\) is to be taken as positive or negative according as it has the same direction as, or the opposite direction to, the axis \(A_1B_1\) that lies on it.

2) Likewise, if we refer other forces \(P'Q'\), \(P''Q''\), \(\ldots\) to the axis \(A_1B_1\), we have
\[ABP'Q'=AB\cdot A_1B_1P'Q'\]
and so on. Adding all these equations, using the summation sign \(\sum\), and denoting by \([AB]\) the moment of the system of forces \(PQ\), \(P'Q'\), \(\ldots\) about an axis that lies on the straight line \(AB\) and whose length is the unit \(A_1B_1\) just fixed in place of \(AB\) itself, we get
\[\sum ABPQ=AB\cdot \sum A_1B_1PQ=AB.[AB].\]

3) Let \(MA_1\), \(MB_1\), \(MC_1\), \(MD_1\) be four axes meeting at a point \(M\), such that at least the first three do not lie in a single plane. Choose an arbitrary point \(D\) on \(MD_1\) and construct a parallelepiped with \(MD\) as its diagonal, whose edges meeting at \(M\) lie on the axes \(MA_1\), \(MB_1\), \(MC_1\). If \(A\), \(B\), \(C\) are the other endpoints of these edges, respectively, and \(PQ\) again denotes a force, then
\[MDPQ=MAPQ+MBPQ+MCPQ\]
(\Go{en-1.1-s63}{§ 63}, 3), and hence also for a system of several forces \(PQ\), \(P'Q'\), and so on,
\[\sum MDPQ=\sum MAPQ+\sum MBPQ+\sum MCPQ\]
and consequently by 2),
\[MD.[MD]=MA.[MA]+MB.[MB]+MC.[MC].\tag{B}\]

\emph{Thus if the moments \([MA]\), \([MB]\), \([MC]\) for the three axes \(MA_1\), \(MB_1\), \(MC_1\) are given and the moment \([MD]\) for the axis \(MD_1\) is required, construct the parallelepiped \(MABCD\) to get the ratios between \(MA\), \(MB\),} \NFolio{MB3}{131}\emph{\(MC\), \(MD\), and the last equation then gives the required moment.}

\SecKey{1.1-s92}§ 92. \Sp{Additions}. \emph{a}) If on the axes \(MA_1\), \(\ldots\), \(MD_1\) we take the lines \(Ma\), \(\ldots\), \(Md\) proportional to the respective moments about those axes, then \(a\), \(b\), \(c\), \(d\) lie with \(M\) on the surface of a sphere (\Go{en-1.1-s76}{§ 76}), giving the following geometrical proposition.

\emph{Suppose we have a sphere and a parallelepiped with one vertex \(M\) on the surface of the sphere, and let \(a\), \(b\), \(c\), \(d\) be the points at which the edges \(MA\), \(MB\), \(MC\) of the parallelepiped meeting at \(M\) and the diagonal \(MD\) cut the sphere, respectively. Then}
\[MD\cdot Md=MA\cdot Ma+MB\cdot Mb+MC\cdot Mc.\]

\emph{b}) If the three axes \(MA_1\), \(MB_1\), \(MC_1\) meet at right angles, we have the proportion
\[MA:MB:MC:MD=\cos A_1MD_1:\cos B_1MD_1:\cos C_1MD_1:1\]
and substituting these ratios into the general equation (\emph{B}) takes us back to the special equation (\emph{A}) in \Go{en-1.1-s90}{§ 90}.

\SecKey{1.1-s93}§ 93. However much the equation (\emph{B}) surpasses Euler's (\emph{A}) in generality, it is itself only a special case of a far more general relation that can be derived in much the same way as (\emph{B}).

Let there be, as before, an arbitrary system of forces \(PQ\), \(P'Q'\), \(P''Q''\), \(\ldots\), which we will call \(S\). Further, let \(AA'\), \(BB'\), \(CC'\), \(\ldots\) be the forces of a second system \(T\), which balance one another. Because \(T\) is in equilibrium, on referring \(T\) successively to all the forces \(PQ\), \(P'Q'\), \(\ldots\) of the system \(S\) as axes, we have (\Go{en-1.1-s58}{§ 58})
\[\begin{aligned}AA'PQ&+BB'PQ&&+CC'PQ&&+\ldots=0\\AA'P'Q'&+BB'P'Q'&&+CC'P'Q'&&+\ldots=0\end{aligned}\]
and so on. Adding all these equations gives
\[\sum AA'PQ+\sum BB'PQ+\sum CC'PQ+\ldots=0\]
and hence by \Go{en-1.1-s91}{§ 91}, 2,
\[AA'.[AA']+BB'.[BB']+CC'.[CC']+\ldots=0\]
where \([AA']\), \([BB']\), \([CC']\), \(\ldots\) denote the moments of the system \(S\) about axes of equal length lying on the straight lines \(AA'\), \(BB'\), \(CC'\), \(\ldots\), respectively. As already noted, \NFolio{MB3}{132}the coefficients \(AA'\), \(BB'\), \(CC'\), \(\ldots\) of these moments are to be taken as positive or negative according as the directions of these lines agree with those of the axes lying on them or not.

\emph{Thus suppose a system of forces \(S\) is referred to several axes (of equal length), and a force can be made to act along each axis with a magnitude such that all these new forces balance one another. Then the sum of the moments of \(S\), with each moment first multiplied by a coefficient proportional to the force belonging to its axis, is zero.}

Likewise, when \(AA'\) is the resultant of \(BB'\), \(CC'\), \(\ldots\), we find
\[AA'.[AA']=BB'.[BB']+CC'.[CC']+\ldots.\]

This already follows from the preceding formula. For in this case \(A'A\), \(BB'\), \(CC'\), \(\ldots\) are in equilibrium with one another, and therefore
\[A'A.[A'A]+BB'.[BB']+CC'.[CC']+\ldots=0.\]

But \(A'A=-AA'\) and \([A'A]=[AA']\), since either bracketed expression represents the moment of the system \(S\) about an axis lying on the straight line through the two points \(A\) and \(A'\). Hence, etc.

\SecKey{1.1-s94}§ 94. \Sp{Examples}. 1) If we have four axes meeting at a point, we can always construct a parallelepiped with three edges meeting at that point and with a diagonal through it, lying along the four axes. Now of four forces represented in magnitude and direction by these three edges and the diagonal, the force along the diagonal is the resultant of the other three. By combining this with the preceding theorem, we return to the proposition in \Go{en-1.1-s91}{§ 91}, which is therefore only a special case of the preceding one.

2) If \(ABCD\) is a parallelogram, the forces \(AB\) and \(AD\) are equivalent to the forces \(BC\) and \(DC\), and therefore
\[AB.[AB]+AD.[AD]=BC.[BC]+DC.[DC].\]

3) Given a planar quadrilateral \(ABCD\) (cf. \Go{en-fig-MB3_046.13}{Fig. 13} on p. 46), construct a second quadrilateral \(abcd\) whose sides \(ab\), \(bc\), \(\ldots\) are parallel to the sides with corresponding names \(AB\), \(BC\), \(\ldots\) of the first, and whose diagonals \(ac\), \(bd\) are parallel to the oppositely named diagonals \(BD\), \(AC\) of the first. Then four forces acting along the four sides of one quadrilateral \NFolio{MB3}{133}with intensities proportional to the corresponding sides of the other are in equilibrium (\Go{en-1.1-s29}{§ 29}). Hence
\[ab.[AB]+bc.[BC]+cd.[CD]+da.[DA]=0\]
and likewise
\[AB.[ab]+BC.[bc]+CD.[cd]+DA.[da]=0\]
two equations each expressing the relation between the moments about any four axes in a plane.

\SecKey{1.1-s95}§ 95. \Sp{Corollaries}. \emph{a}) If in the second example of \Go{en-1.1-s94}{§ 94}, \(D\) is the null point of the plane of the parallelogram \(ABCD\), then \([AD]=0\), \([DC]=0\), and the formula becomes
\[AB.[AB]=BC.[BC]\]
hence the moments \([AB]\) and \([BC]\) are in the ratio of \(BC\) to \(AB\), that is, in the ratio of the distances of the lines \(AB\) and \(BC\) from \(D\). Thus we get the following.

\emph{The moments about any two axes in a plane are proportional to the distances of the axes from the null point of that plane. Thus if circles are described in the plane with the null point as center, all axes tangent to one and the same circle have equal moments, and for axes tangent to different circles the moments are in the ratio of the radii of the circles.}

\emph{b}) Suppose, then, that \(AA'\), \(BB'\) (cf. \Go{en-fig-MB3_133.28}{Fig. 28}) are two parallel axes and we mark off on them lengths \(Aa\), \(Bb\) proportional to the moments about these axes. The null point of the plane of the axes must lie on the line \(DD'\) drawn parallel to the axes through the intersection \(D\) of the straight lines \(AB\) and \(ab\). For the distances of \(AA'\) and \(BB'\) from any point of this line \(DD'\), and from points of this line alone, are in the ratio of \(Aa\) to \(Bb\). Thus the moment about \(DD'\) as axis is zero, and for any two coplanar axes parallel to \(DD'\) the moments are proportional to the distances of the axes from \(DD'\). Hence for a third axis \(CC'\) parallel to \(AA'\) and \(BB'\) and lying in the same plane as they do, cut by \(AB\) at \(C\) and by \(ab\) at \(c\), the moment is proportional to \(Cc\).

\Figs{\OneFig{MB3_133.28}{28}}
\emph{c}) We have just seen how from the moments about two parallel axes one can find the moment about any third axis parallel to them and \NFolio{MB3}{134}lying in the same plane. Similarly, from the moments \(Aa\), \(Bb\), \(Cc\) (cf. \Go{en-fig-MB3_134.29}{Fig. 29}) about three parallel axes that do not lie in a plane, the moment about any fourth axis \(p\) parallel to them can be found in general. Let the plane through \(Aa\) and \(Bb\) and the plane through \(Cc\) and \(p\) intersect along the straight line \(q\), which will be parallel to the four axes \(Aa\), \(Bb\), \(Cc\), \(p\). If, then, \(F\) and \(f\) are the intersections of \(q\) with \(AB\) and \(ab\), \(Ff\) is the moment about \(q\). Likewise, if \(p\) is met by \(CF\) and \(cf\) at \(G\) and \(g\), respectively, \(Gg\) is the moment about \(p\). But \(G\) lies in a plane with \(A\), \(B\), \(C\), and \(g\) in a plane with \(a\), \(b\), \(c\), giving the following still shorter rule. Draw one plane through \(A\), \(B\), \(C\) and a second through \(a\), \(b\), \(c\). If these planes intersect the fourth axis \(p\) at \(G\) and \(g\), respectively, then \(Gg\) is the required moment about \(p\).

\Figs{\OneFig{MB3_134.29}{29}}
Thus if the moments about three parallel axes that do not lie in a plane are equal, the moment about any fourth axis parallel to them is of the same magnitude, since the two planes are then parallel. If the three moments fail to be all equal, however, the two planes intersect. And if through their line of intersection we draw a plane \(\alpha\) parallel to the axes \(Aa\), \(\ldots\), then the moment about every axis parallel to \(Aa\), \(\ldots\) is proportional to the distance of the axis from \(\alpha\). Hence all axes parallel to \(Aa\), \(\ldots\) in one and the same plane parallel to \(\alpha\) have equal moments. Every axis lying in \(\alpha\) itself and parallel to \(Aa\), \(\ldots\) has zero moment. Thus the null point of the plane \(\alpha\) is at infinity in the direction determined by the parallels \(Aa\), \(\ldots\). The plane \(\alpha\) is therefore parallel to the principal line of the system (\Go{en-1.1-s87}{§ 87}, 10).

\SecKey{1.1-s96}§ 96. \Sp{Addition}. From the proposition in \Go{en-1.1-s95}{§ 95} that the moments about axes in a plane are in the ratio of the distances of the axes from the null point of the plane comes an easy method \emph{for finding the null point of the plane and with it the moment about any fourth axis in the plane, given the moments about three axes in a plane that are not all parallel and do not all meet at one point.} Let \(ABC\) (cf. \Go{en-fig-MB3_135.30}{Fig. 30}) be the triangle formed by the lines \NFolio{MB3}{135}of the three axes (one vertex of the triangle may be at infinity), and let the moments about these axes directed along \(BC\), \(CA\), \(AB\) be \(f\), \(g\), \(h\). Construct a second triangle \(A'B'C'\), whose sides \(B'C'\), \(\ldots\) are parallel to the sides with corresponding names \(BC\), \(\ldots\) of the first triangle and at distances from \(BC\), \(\ldots\) proportional to the moments \(f\), \(g\), \(h\). Then the distances of the point \(A'\) from \(CA\) and \(AB\) are in the ratio of \(g\) to \(h\). Since the distances from \(CA\) and \(AB\) of every other point on the line \(AA'\), and only of points on this line, are in the same ratio, by that proposition the null point of the plane must lie on \(AA'\), and for a similar reason on \(BB'\) and \(CC'\) as well. The three lines \(AA'\), \(BB'\), \(CC'\) therefore meet at a point \(N\), the null point of the plane, and the moment about any fourth axis in the plane is, for example, to \(f\) as the distance of the fourth axis from \(N\) is to the distance of the axis \(BC\) from \(N\).

\Figs{\OneFig{MB3_135.30}{30}}
Incidentally, this yields the geometrical proposition, already familiar on other grounds, that for two similar and similarly placed triangles, the three straight lines joining corresponding vertices meet at a point.

The problem of finding the moment about an arbitrary fourth axis in the plane from the moments about three axes in a plane can also be solved by means of either of the two formulas in \Go{en-1.1-s94}{§ 94}, 3, as is plain.

A further solution follows from the construction given at the end of \Go{en-1.1-s89}{§ 89}. For if the axes whose moments are given lie on the sides of the triangle \(ABC\), and \(D\) is an arbitrary point of the fourth axis, that construction gives the moment about the axis along \(AD\) from the moments about the axes along \(AB\) and \(AC\), and the moment about the axis along \(CD\) from the moments about the axes along \(AC\) and \(BC\). Then from the moments about the axes along \(AD\) and \(CD\) we get the moment about the fourth axis itself. This \NFolio{MB3}{136}also yields some geometrical propositions, which I will leave undeveloped here.

\SecKey{1.1-s97}§ 97. The relations previously obtained between the moments of a system about several axes held only when we could find forces acting along the axes that balance one another. The relations themselves were \Sp{linear} in form, with those forces as coefficients of the moments. The question now arises whether, even when such equilibrium is impossible, there are relations between the moments, albeit of \Sp{a form other than linear}.

To investigate this, let us suppose that we have axes in such a number \(n\) and with such positions relative to one another that one equation, and only one, always holds between the moments about them of any system of forces. Let these \(n\) moments for a system \(S\) be \(M\), \(M'\), \(M''\), \(\ldots\), and for any other system \(S'\) let them be \(M+N\), \(M'+N'\), \(M''+N''\), \(\ldots\). By the nature of moments, for a third system consisting of the forces of \(S'\) and the direct opposites of those of \(S\), the moments about the same \(n\) axes will be \(N\), \(N'\), \(N''\), \(\ldots\). Thus if the required equation holds once between \(M\), \(M'\), \(\ldots\) and once between \(M+N\), \(M'+N'\), \(\ldots\), it must also hold between \(N\), \(N'\), \(\ldots\), that is, when we substitute for \(M\), \(M'\), \(\ldots\) the increments that those quantities can have according to the equation. But, as analysis shows, this is possible only if the equation is of the linear form
\[pM+p'M'+p''M''+\ldots=0\]
where \(p\), \(p'\), \(p''\), \(\ldots\) are numbers whose ratios to one another remain constant from one system \(S\) to another\Fn{Indeed, if, for example, three variables \(x\), \(y\), \(z\) are related by an equation \(z=f(x, y)\), the general equation relating their increments \(\Delta x\), \(\Delta y\), \(\Delta z\) is
\[\Delta z=p\Delta x+q\Delta y+\frac{1}{2}r\Delta x^{2}+s\Delta x\Delta y+\frac{1}{2}t\Delta y^{2}+\ldots\]
where \(p\), \(q\), \(r\), \(s\), \(t\), \(\ldots\) denote the derivatives
\[\frac{dz}{dx}, \frac{dz}{dy}, \frac{d^{2}z}{dx^{2}}, \frac{d^{2}z}{dxdy}, \frac{d^{2}z}{dy^{2}}, \ldots\]
to be determined from the equation \(z=f(x, y)\). Now for the same equation to hold between the increments as between \(x\), \(y\), \(z\), so that \(\Delta z\) depends only on \(\Delta x\) and \(\Delta y\), independently of \(x\) and \(y\), the coefficients \(p\), \(q\), \(r\), \(s\), \(t\), \(\ldots\) in that general equation of the increments must also be independent of \(x\) and \(y\), and hence constant. But if \(p\) and \(q\) are constant, all the succeeding coefficients \(r\), \(s\), \(t\), \(\ldots\) are zero. Accordingly, the equation between the increments is
\[\Delta z=p\Delta x+q\Delta y\]
and with it the equation between \(x\), \(y\), \(z\) themselves is
\[z=px+qy\]
where \(p\) and \(q\) are constant.}.

\NFolio{MB3}{137}To determine these constant ratios, suppose that the system \(S\) consists of a single force. Then \(M\), \(M'\), \(\ldots\) are the volumes (multiplied by six) of the pyramids that have this one force \(S\) as their common edge and the \(n\) axes of unit length as the opposite edges. Thus the products \(pM\), \(p'M'\), \(\ldots\) are pyramids we get by taking the edges that coincide with the axes in the former pyramids equal to \(p\), \(p'\), \(\ldots\), respectively, instead of equal to 1. Hence they are also the moments of the forces \(p\), \(p'\), \(\ldots\), which act along the \(n\) axes, about an axis on the line of action of \(S\). Now since the sum of these moments is to be zero for every position of \(S\), the forces \(p\), \(p'\), \(\ldots\) must balance one another.

\emph{Thus suppose we have axes in such a number \(n\) and with such positions relative to one another that the moments \(M\), \(M'\), \(\ldots\) \(M^{(n-2)}\) about \(n-1\) of them can take all possible values as the system referred to them varies, but the moment \(M^{(n-1)}\) about the \(n\)th axis is determined by those \(n-1\) moments. Then the resulting equation between the \(n\) moments is of the linear form}
\[pM+p'M'+\ldots+p^{(n-1)}M^{(n-1)}=0\]
\emph{and forces having the directions of the \(n\) axes and in the ratios of the coefficients \(p\), \(p'\), \(\ldots\) \(p^{(n-1)}\) are in equilibrium with one another.}

Hence we can also conclude the following. If the moments about any \(n-1\) axes are independent of one another, and for the \(n-1\) axes and an \(n\)th axis we can find no forces acting along them that balance one another, the moment about the \(n\)th axis is likewise independent of the moments about the first \(n-1\) axes.

The same conclusion still holds, however, if the moments about the first \(n-1\) axes, or about some of them, are dependent on one another, so that one or more equations \((\alpha)\) hold between them. For if there were an equation \((\beta)\) between the \(n\)th moment and the others, we could \NFolio{MB3}{138}use the equations \((\alpha)\) to eliminate from \((\beta)\) enough of the first \(n-1\) moments that in \((\beta)\) the only moments left apart from the \(n\)th would be independent of one another. Then it would have to be possible for forces acting along the axes of those moments to be in equilibrium with the force along the \(n\)th axis, contrary to our assumption. Thus in general we have the following.

\emph{The moments of a system about given axes are dependent on one another or independent according as it is or is not possible to find forces in equilibrium with one another that act along those axes.}

\SecKey{1.1-s98}§ 98. From the results of \Go{en-1.1-s97}{§ 97}, the question of the dependence among the moments of a system about given axes comes down in every case to the following question. \emph{How must a given number of straight lines lie relative to one another so that we can find forces acting along those lines that balance one another?}

To answer this question, which is of some interest in itself, we start from the six general conditions of equilibrium
\[\left\{\begin{aligned}&A=0,&\quad &B=0,&\quad &C=0,\\&L=0,&\quad &M=0,&\quad &N=0,\end{aligned}\right.\tag{a}\]
where, if \(P\), \(P'\), \(\ldots\) are the forces of the system, \(\varphi\), \(\chi\), \(\psi\) and \(\varphi'\), \(\chi'\), \(\psi'\) and \(\ldots\) denote the angles the respective directions of \(P\), \(P'\), \(\ldots\) make with the three axes of a rectangular coordinate system, and \((x, y, z)\), \((x', y', z')\), \(\ldots\) are arbitrary points on the lines of action of \(P\), \(P'\), \(\ldots\), we have
\[\begin{gathered}A=\sum P\cos\varphi,\quad B=\sum P\cos\chi,\quad C=\sum P\cos\psi,\\L=\sum P(y\cos\psi-z\cos\chi),\quad M=\sum P(z\cos\varphi-x\cos\psi),\\N=\sum P(x\cos\chi-y\cos\varphi).\end{gathered}\]

From what precedes we know that two forces can be in equilibrium only if their lines of action coincide in one and the same straight line (\Go{en-1.1-s4}{§ 4}, I). Three forces can be in equilibrium only if their lines of action lie in one and the same plane (cf. \Go{en-1.1-s85}{§ 85}, 1) and either meet there at a point or are parallel. The same must follow from equations (\emph{a}). But we will pass over the calculations needed for this and go directly to the case where

1) the system consists of four forces. If we eliminate these four \NFolio{MB3}{139}forces from equations (\emph{a}), then since only the ratios of the forces to one another occur in (\emph{a}), three equations, which we will call (\emph{b}), remain among the quantities \(x\), \(y\), \(z\), \(\varphi\), \(\chi\), \(\psi\), \(x'\), \(\ldots\) \(\psi'''\) that determine the lines of action of the four forces. These equations (\emph{b}) therefore give the conditions on the mutual positions of the four lines of action under which four forces acting along them can balance one another.

Now the position of a straight line in space is determined in general by four constants. For example, the line of action of the force \(P\) is determined by the two coordinates \(x\), \(y\) of its intersection with the plane of the \(x\), \(y\) axes and by the two angles \(\varphi\) and \(\chi\) that \(P\) makes with the \(x\) and \(y\) axes. The position of a straight line is thus to be regarded as determined if four equations between these four constants are given. One such equation comes, for instance, from requiring the straight line to intersect another given line. Two such equations arise when it is required to pass through a given point or lie in a given plane.

Thus denote the lines of action of the four forces by \(a\), \(b\), \(c\), \(d\) and let \(a\), \(b\), \(c\) be given arbitrarily. We then have the three equations (\emph{b}) to determine the four constants of \(d\), and so we can add a fourth equation arbitrarily, expressing, for example, the condition that \(d\) meet a given straight line \(l\). This leads to the following definite problem.

\emph{Given three lines of action \(a\), \(b\), \(c\), find a fourth \(d\) intersecting a further given straight line \(l\) so that four forces can be found that are in equilibrium while acting along these four lines.}

2) Let the system consist of five forces. On eliminating them from the six equations (\emph{a}), we get two equations of condition (\emph{b}) between their lines of action. Thus if four of these are given, the fifth must satisfy the two equations (\emph{b}), so to determine the four constants of the fifth line of action completely, we can add two other arbitrary equations between these constants. They express, for example, the condition that the fifth line pass through a given point \(M\) or lie in a given plane \(\mu\). From this we get the following definite problem.

\NFolio{MB3}{140}\emph{Given four lines of action \(a\), \(b\), \(c\), \(d\), find a fifth \(e\) that passes through a given point \(M\) or lies in a given plane \(\mu\), so that forces can be found that act along these five lines and balance one another.}

3) If we have a system of six forces, eliminating them from (\emph{a}) gives a single equation (\emph{b}) between the lines of action. Thus here five lines of action can be given arbitrarily, and three conditions chosen arbitrarily for the sixth, for example, that it meet three given straight lines or that it meet a given point and a given straight line. We therefore have the following problem.

\emph{Given five lines of action \(a\), \(b\), \(c\), \(d\), \(e\), find a sixth \(f\) that lies in a given plane \(\mu\) and meets a given point \(M\) in it, so that forces can be found that act along these six lines and balance one another.}

4) If the system is composed of seven forces, we can eliminate any five of them from (\emph{a}). This gives the ratio of any two forces to one another in terms of the quantities determining the lines of action of the seven forces.

\emph{Thus if seven lines of action are given, it is in general always possible to find forces acting along them that balance one another. The intensity of one of these forces can be chosen arbitrarily.}

Likewise, it is clear that in general we can find forces in equilibrium for eight, nine, etc., given lines of action, and that of these forces we can arbitrarily choose the intensities of two, three, etc., respectively.

\SecKey{1.1-s99}§ 99. \Sp{Additions}. \emph{a}) The first of the three problems posed in \Go{en-1.1-s98}{§ 98} can also be solved by the following construction without using the general formulas (\emph{a}). First, it is easy to see that every straight line \(x\) meeting all three given lines of action \(a\), \(b\), \(c\) must also meet the fourth \(d\). For let \(P\), \(Q\), \(R\), \(S\) be the forces directed along \(a\), \(b\), \(c\), \(d\). Then about \(x\) as axis, the moments of \(P\), \(Q\), \(R\) are individually zero (\Go{en-1.1-s60}{§ 60}). Hence because of equilibrium among \(P\), \(Q\), \(R\), \(S\), the moment of \(S\) about \(x\) must be zero as well. But this is possible only if \(x\) meets the line of action \(d\).

\emph{Thus if four forces balance one another, every} \NFolio{MB3}{141}\emph{straight line that meets the lines of action of three of the four forces also meets the line of action of the fourth.}

It is known, however, that if a straight line \(x\) is moved so as to meet three other straight lines \(a\), \(b\), \(c\) at all times, then every straight line \(d\) meeting three distinct positions \(h\), \(i\), \(k\) of \(x\) also meets any fourth position of \(x\). Hence the surface generated by the motion of \(x\), \Sp{a hyperboloid of one sheet}, is also generated when \(d\) moves along \(h\), \(i\), \(k\).

Thus draw three straight lines \(h\), \(i\), \(k\) each of which meets all three lines of action \(a\), \(b\), \(c\). The problem then comes down to drawing a straight line \(d\) that meets all four straight lines \(h\), \(i\), \(k\), \(l\). In general this is possible in two ways or is impossible altogether, according as the hyperboloid generated by the motion of \(x\) or \(d\) meets the straight line \(l\) at two points or has no point in common with it. In the first case move the straight line \(d\) along \(h\), \(i\), \(k\) until it passes through one or the other point of intersection, and it will then be in the required position. In the second case the problem has no solution.

Once the line of action \(d\) has thus been found, where possible, there is no difficulty in finding the ratios between the forces \(P\), \(Q\), \(R\), \(S\) as well. Move the forces to one and the same point, parallel to their known lines of action \(a\), \(b\), \(c\), \(d\). Since this does not disturb the equilibrium that is to hold between them (\Go{en-1.1-s67}{§ 67}, 2), the resultant of \(P\) and \(Q\), which we will call \(T\), must now be equal and directly opposite to the resultant of \(R\) and \(S\). The line of action of \(T\) is therefore the intersection of the plane in which \(P\) and \(Q\) lie with that in which \(R\) and \(S\) lie. By \Go{en-1.1-s28}{§ 28}, \emph{a}, this gives the ratios among \(P\), \(Q\), \(T\), as well as those among \(R\), \(S\), \(-T\), and hence the ratios among \(P\), \(Q\), \(R\), \(S\) themselves.

\emph{b}) Without going into the solution of the second and third problems, I will only add the following observations about them.

Since for four given lines of action \(a\), \(b\), \(c\), \(d\) we can find a fifth through every point \(M\) and a fifth in every plane \(\mu\), the fifth lines that can be found for four given lines fill all of space, but in such a way that in general no two of them meet, or, equivalently, no two lie in a plane. For if there were two fifth lines \(e\) and \(e_1\) through a single point, every other straight line \(f\) through \NFolio{MB3}{142}\(M\) lying in the plane of \(e\) and \(e_1\) could also be a fifth line. Indeed, suppose \(P\), \(Q\), \(R\), \(S\), \(T\) are forces directed along \(a\), \(b\), \(c\), \(d\), \(e\) that balance one another, and suppose the forces \(P_1\), \(Q_1\), \(R_1\), \(S_1\), \(T_1\) directed along \(a\), \(b\), \(c\), \(d\), \(e_1\) are likewise in equilibrium. Then the forces \(P+P_1\), \(Q+Q_1\), \(R+R_1\), \(S+S_1\) would also be in equilibrium with the resultant of the forces \(T\) and \(T_1\) directed along \(e\) and \(e_1\). But for the first five forces \(P\), \(Q\), \(R\), \(S\), \(T\) as well as for the last five \(P_1\), \(Q_1\), \(R_1\), \(S_1\), \(T_1\), only their ratios to one another matter. We could therefore choose the still arbitrary ratio of \(T\) to \(T_1\) so that the resultant in question would have any line of action \(f\) through \(M\) in the plane of \(e\) and \(e_1\). Thus the problem would have innumerable solutions, contrary to its nature.

If the four given lines of action lie in such a way that we can specify two straight lines \(m\) and \(n\) each of which is met by every one of the four, the fifth line of action \(e\) belonging to a point \(M\) is the one drawn through \(M\) to meet both \(m\) and \(n\). For about \(m\) and \(n\) as axes, the moment of each of the forces acting along \(a\), \(b\), \(c\), \(d\) is zero. Hence the moment of the force directed along \(e\) must also be zero about both \(m\) and \(n\).

\emph{c}) Given five lines of action \(a\), \(b\), \(c\), \(d\), \(e\), all the sixth lines \(f\), \(f_1\), \(f_2\), \(\ldots\) that can be derived from them and pass through one and the same point \(M\) lie in a plane. For suppose \(f\), \(f_1\), \(f_2\) do not lie in a plane. Now three forces acting along three noncoplanar lines that meet at a point \(M\) can always be taken in such ratios to one another that their resultant through \(M\) has any arbitrary direction. By reasoning like that used before, then, we could pass from the five given lines \(a\), \(b\), \(c\), \(d\), \(e\) to all lines through \(M\), and hence also to all the lines through \(M\) contained in the plane \(\mu\), rather than to just one of them as the third problem requires. But if the sixth lines that meet the point \(M\) lie in a plane \(\nu\), the line required in the problem is the intersection of the planes \(\mu\) and \(\nu\).

Likewise, all sixth lines that can be derived from \(a\), \(b\), \(c\), \(d\), \(e\) and lie in one and the same plane \(\mu\) must meet at a point \(N\) of that plane, and the line required in the problem is the straight line \(MN\).

\NFolio{MB3}{143}Finally, if the five lines of action lie in such a way that they are all met by a straight line \(m\), that line \(m\) also meets every line of action that can be derived from them, since it is one of the axes about which the moment of the six forces is zero. Thus in this case the required sixth line is the straight line from \(M\) to the intersection of \(\mu\) and \(m\).

\SecKey{1.1-s100}§ 100. The conditions we have thus found for the lines of action of forces that can balance one another must now also hold for the lines of the axes if there is to be a relation between the moments of any system about these axes. Equivalently, they must hold if the moment about one of these axes is to be derived from the moments about the others. We therefore have the following.

1) \emph{There is a relation between the moments of a system about two axes only if the axes lie on one and the same straight line. The two moments are then equal and have the same or opposite signs according as the axes have the same or opposite directions.}

2) \emph{There is a relation between the moments about three axes, no two of which lie along the same straight line, if and only if the three axes lie in a plane and either meet there at a point} (\Go{en-1.1-s89}{§ 89}) \emph{or are parallel} (\Go{en-1.1-s95}{§ 95}, \emph{b}).

3) \emph{If the moments about three axes are independent of one another, they determine the moment about any fourth axis so placed relative to the first three that every straight line meeting all three also meets the fourth.}

Thus the moment about any fourth axis in a plane depends on the moments about three axes in that plane which do not meet at one point (\Go{en-1.1-s96}{§ 96}). And from the moments about three axes meeting at a point and not lying in a plane, we can find the moment about any fourth axis that meets the point (\Go{en-1.1-s89}{§ 89} and \Go{en-1.1-s91}{§ 91}). If no two of three axes meet, the moment about any fourth axis in a hyperboloidal position relative to the first three depends on their moments (\Go{en-1.1-s99}{§ 99}, \emph{a}).

4) \emph{Given four axes that are independent of one another with respect to the moments about them, for each point there is an axis through} \NFolio{MB3}{144}\emph{it, and for each plane one that lies in it, whose moment can be determined from the moments about the first four axes} (\Go{en-1.1-s99}{§ 99}, \emph{b}).

If each of the four axes is met by the same two straight lines, the axes that depend on the four are precisely those that are also intersected by these lines.

5) \emph{Given five independent axes, for each point there is a plane through it and for each plane there is a point in it, in such a way that from the moments about the first five axes we can find the moment about every axis that both passes through the point and lies in the plane} (\Go{en-1.1-s99}{§ 99}, \emph{c}).

If all five axes are met by one and the same straight line, the axes that depend on the five are precisely those that also meet this line.

6) \emph{From the moments about six independent axes we can find the moment about any seventh} (end of \Go{en-1.1-s98}{§ 98}).

\SecKey{1.1-s101}§ 101. \Sp{Addition}. Since the equation between dependent moments is linear in form and contains no term independent of the moments (\Go{en-1.1-s97}{§ 97}), we further conclude that if each of the \(n-1\) moments from which an \(n\)th can be determined is zero, the \(n\)th must also be zero.

\emph{Thus if the moments about six independent axes are individually zero, the moment about any seventh is zero as well, and there is equilibrium.}

For a system of forces in a plane, the fact that its moments about three points in the plane that are not on a single straight line were zero let us infer that the moment about any other point in the plane would vanish, and hence that the system was in equilibrium (\Go{en-1.1-s33}{§ 33}, A*). Likewise for a system in space we can infer that all moments vanish and hence that there is equilibrium if we know that the moments about any six independent axes are individually zero. The same also follows from the general expression for the moment of a system in space (\Go{en-1.1-s65}{§ 65}),
\[F(L-gC+hB)+G(M-hA+fC)+H(N-fB+gA).\]
For in setting this expression equal to zero for six different axes, and thus for six different sets of corresponding values of \(f\), \(g\), \(h\), \(F\), \(G\), \(H\), we already arrive at the six conditions of equilibrium, \(A=0\), \(\ldots\), \(N=0\).

\NFolio{MB3}{145}Further, if the moments of a system out of equilibrium are individually zero about five independent axes, the moments about all other axes dependent on the first five are also zero. The moment about an axis independent of them cannot be zero, since otherwise the system would be in equilibrium, by what precedes, contrary to our assumption. Thus from five independent axes whose moments are zero we can find all the other axes that have zero moment. Just as all axes through a point whose moments are zero lie in one plane (\Go{en-1.1-s84}{§ 84}), so, more generally, all axes meeting at a point whose moments can be found from those about five independent axes must lie in a plane, and so on (cf. \Go{en-1.1-s100}{§ 100}).

\SecKey{1.1-s102}§ 102. Besides the methods shown above, the conditions under which forces in equilibrium with one another can be found for four, five, or six lines of action, as well as the ratios among the forces that balance one another, can be derived in \Sp{another way}. It rests directly on the principal theorem concerning equilibrium in space (\Go{en-1.1-s58}{§ 58}) and deserves a closer look for the simplicity with which it delivers the required results. It will be enough if I illustrate this method in the case where the system consists of only four forces.

Let \(P\), \(Q\), \(R\), \(S\), then, be four forces that are to be in equilibrium. Represent these forces by lines, denote any other line of a definite length by \(x\), and write \(Px\), \(Qx\), \(\ldots\) for the pyramids that have \(P\) and \(x\), \(Q\) and \(x\), \(\ldots\) as opposite edges. Then by that principal theorem we have
\[Px+Qx+Rx+Sx=0\tag{1}\]
whatever the position and length of \(x\).

Now take segments \(a\), \(b\), \(c\), \(d\) of arbitrary length along the lines of action of \(P\), \(Q\), \(R\), \(S\). Then (\Go{en-1.1-s91}{§ 91}, 1) \(Px=\frac{P}{a}\cdot ax\), \(\ldots\), where \(ax\) represents the pyramid determined by the straight lines \(a\) and \(x\). If for brevity we put
\[\EqKey{en-eq-740-2}\frac{P}{a}=p,\quad \frac{Q}{b}=q,\quad \frac{R}{c}=r,\quad \frac{S}{d}=s,\tag{2}\]
\NFolio{MB3}{146}the preceding equation becomes
\[\EqKey{en-eq-740-3}p\cdot ax+q\cdot bx+r\cdot cx+s\cdot dx=0.\tag{3}\]

Now let the still unspecified straight line \(x\) coincide in turn with \(a\), \(b\), \(c\), \(d\). Since the pyramids \(aa\), \(bb\) are zero and \(ab=ba\), and so on (end of \Go{en-1.1-s72}{§ 72}), we get
\[\EqKey{en-eq-741-4}\left\{\begin{aligned}q\cdot ab+r\cdot ac+s\cdot ad&=0,\\p\cdot ab+r\cdot bc+s\cdot bd&=0,\\p\cdot ac+q\cdot bc+s\cdot cd&=0,\\p\cdot ad+q\cdot bd+r\cdot cd&=0,\end{aligned}\right.\tag{4}\]
four equations that must contain the required conditions of equilibrium.

If we eliminate \(r\) and \(s\) first from the last three of these equations and then from the first, third, and fourth, we get
\[\EqKey{en-eq-742-5}p\cdot (ab\cdot cd-ac\cdot bd-ad\cdot bc)=2q\cdot bc\cdot bd\tag{5}\]
\[2p\cdot ac\cdot ad=q(ab\cdot cd-ac\cdot bd-ad\cdot bc)\tag{6}\]
and if we further eliminate the ratio \(p:q\) from these, we get
\[\EqKey{en-eq-742-7}(ab\cdot cd-ac\cdot bd-ad\cdot bc)^{2}=4ac\cdot bd\cdot ad\cdot bc\tag{7}\]
which is the equation of condition for the positions of the four lines of action relative to one another. By what we already found in \Go{en-1.1-s99}{§ 99}, it can only express the \Sp{hyperboloidal} position of these lines of action. Under the assumption that there are two straight lines \(t\) and \(t'\) each of which meets all four lines of action (ibid.), this can also be shown easily as follows.

Let one of these straight lines, \(t\), meet the lines of action along which the segments \(a\), \(b\), \(c\), \(d\) lie at \(A\), \(B\), \(C\), \(D\), respectively (cf. \Go{en-fig-MB3_146.31}{Fig. 31}), and let the other straight line, \(t'\), meet them at \(A'\), \(B'\), \(C'\), \(D'\), respectively. Further, take the segments \(a\), \(b\), \(c\), \(d\), which we have so far left undetermined, equal to \(AA'\), \(BB'\), \(CC'\), \(DD'\), respectively. This gives the pyramids
\[\begin{aligned}ab=AA'BB'&=-ABA'B',\\bc&=-BCB'C',\end{aligned}\]
etc. But by the addition to \Go{en-1.1-s59}{§ 59}, six times the pyramid \(ABA'B'\) is equal to
\[AB\cdot A'B'\cdot u\sin\varphi,\]
where \(u\) denotes the shortest distance between the two straight lines \(AB\) and \(A'B'\), or \(t\) and \(t'\), and \(\varphi\) denotes the angle of \(t'\) with \(t\). \NFolio{MB3}{147}The pyramids \(ab\), \(bc\), \(\ldots\) are therefore proportional to the products \(AB\cdot A'B'\), \(BC\cdot B'C'\), \(\ldots\). Substituting these proportional values in equation \Go{en-eq-742-7}{(7)} and, for brevity, setting
\[\begin{aligned}AB\cdot CD&=f,&\quad AC\cdot BD&=g,&\quad AD\cdot BC&=h,\\A'B'\cdot C'D'&=f',&\quad A'C'\cdot B'D'&=g',&\quad A'D'\cdot B'C'&=h',\end{aligned}\]
gives the equation
\[(ff'-gg'-hh')^{2}=4gg'hh'.\]

\Figs{\OneFig{MB3_146.31}{31}}
But since \(A\), \(B\), \(C\), \(D\) lie on a straight line, and so do \(A'\), \(B'\), \(C'\), \(D'\), we readily find
\[f=g-h,\quad f'=g'-h'.\tag{a}\]
The preceding equation thus reduces to
\[(gh'-g'h)^{2}=0\]
and hence
\[g:h=g':h'.\tag{b}\]
That is,
\[\frac{AC}{BC}:\frac{AD}{BD}=\frac{A'C'}{B'C'}:\frac{A'D'}{B'D'}.\tag{c}\]
In other words, the ratio between the ratios in which the line \(AB\) is divided first at \(C\) and then at \(D\) equals the ratio determined in the same way by the points \(A'\), \(B'\), \(C'\), \(D'\). As is well known, this is precisely the property that ensures that, besides \(t\) and \(t'\), any third straight line that meets three of the four straight lines \(AA'\), \(BB'\), \(CC'\), \(DD'\) also meets the fourth\Fn{Cf. \Sp{Steiner}, Systematische Entwickelung der Abhängigkeit geometrischer Gestalten von einander, art. 51.}.

The segments \(AB\), \(BC\), \(\ldots\) and \(A'B'\), \(B'C'\), \(\ldots\) also give a very simple expression for the ratios between the forces in question. If we further set
\[BC\cdot BD=i,\quad B'C'\cdot B'D'=i',\]
equation \Go{en-eq-742-5}{(5)} becomes
\[p(ff'-gg'-hh')=2qii'.\]
Substituting in it the values of \(f\), \(f'\), \(h\) from (\emph{a}) and (\emph{b}) gives
\[-pgh'=qii'\]
and therefore
\[p:q=-BC\cdot B'D':AC\cdot A'D',\]
\NFolio{MB3}{148}that is,
\[\frac{P}{AA'}:\frac{Q}{BB'}=-\frac{BC}{AC}:\frac{A'D'}{B'D'}=-\frac{BD}{AD}:\frac{A'C'}{B'C'}\]
by (\emph{c}). By interchanging the letters as needed, we get the ratios between any two of the remaining forces.

It also follows that if the points \(A\), \(B\), \(C\), \(D\) follow one another in the order given on the straight line \(t\), so that \(A'\), \(B'\), \(C'\), \(D'\) is also the order of the points on the straight line \(t'\), and if \(P\) acts in the direction \(AA'\), then \(Q\) has the direction \(-BB'\), that is, \(B'B\). In just the same way, under the same assumptions, \(CC'\) is the direction of \(R\) and \(D'D\) is the direction of \(S\).

\SecKey{1.1-s103}§ 103. \Sp{Additions}. \emph{a}) Some sets of three forces cannot be reduced to a single force and so cannot be balanced by a single force either. Accordingly, if any three of the \Sp{lines of action} of the four forces \(P\), \(Q\), \(R\), \(S\) that are to be in equilibrium are given arbitrarily, say those of \(P\), \(Q\), \(R\), then \(P\), \(Q\), \(R\) \Sp{themselves} cannot also be chosen arbitrarily. There must therefore be a relation between \(P\), \(Q\), \(R\) and the quantities that determine the relative positions of the lines of action of these three forces. This relation, too, follows quite easily from the four equations \Go{en-eq-741-4}{(4)}. Multiply them in order by \(p\), \(q\), \(r\), \(s\) and then subtract the fourth from the sum of the first three. This gives
\[p\cdot q\cdot ab+p\cdot r\cdot ac+q\cdot r\cdot bc=0\]
and, using \Go{en-eq-740-2}{(2)} as well,
\[\frac{P\cdot Q}{a\cdot b}\cdot ab+\frac{P\cdot R}{a\cdot c}\cdot ac+\frac{Q\cdot R}{b\cdot c}\cdot bc=0,\]
which is the equation sought. It says that the sum of the three pyramids with \(P\) and \(Q\), \(P\) and \(R\), \(Q\) and \(R\) as opposite edges is zero. For just as \(\frac{P}{a}\cdot ab\) represents the pyramid with the line \(P\), which lies along \(a\), and the line \(b\) as opposite edges, so \(\frac{P}{a}\cdot\frac{Q}{b}\cdot ab\) represents the pyramid with two lines as opposite edges that lie along \(a\) and \(b\) and have lengths \(P\) and \(Q\), respectively, and so on.

\emph{b}) We can express the ratios between the four forces in a different way from before. Again multiply equations \Go{en-eq-741-4}{(4)} in order by \NFolio{MB3}{149}\(p\), \(q\), \(r\), \(s\) and then subtract from the sum of any two the sum of the other two. This gives
\[\begin{aligned}p\cdot q\cdot ab&=r\cdot s\cdot cd,\\p\cdot r\cdot ac&=q\cdot s\cdot bd,\\p\cdot s\cdot ad&=q\cdot r\cdot bc\text{\FnM{en7}},\end{aligned}\]\FnT{en7}{From what we noted above, these three equations are identical to \(PQ=RS\), \(PR=QS\), \(PS=QR\) and thus express the theorem discovered by \Sp{Chasles} that we already found in \Go{en-1.1-s72}{§ 72}, \emph{c}. The chain of reasoning by which we have now reached this theorem is also essentially the same as the one we used there.}Multiplying any two of these three equations gives
\[\begin{aligned}p^{2}\cdot ac\cdot ad&=q^{2}\cdot bc\cdot bd,\\p^{2}\cdot ab\cdot ad&=r^{2}\cdot bc\cdot cd,\\p^{2}\cdot ab\cdot ac&=s^{2}\cdot bd\cdot cd,\end{aligned}\]
and hence
\[\begin{gathered}p:q:r:s=\\=+\sqrt{bc\cdot bd\cdot cd}:-\sqrt{ac\cdot ad\cdot cd}:+\sqrt{ab\cdot ad\cdot bd}:-\sqrt{ab\cdot ac\cdot bc}.\end{gathered}\]
We need only substitute \(\frac{P}{a}\), \(\frac{Q}{b}\), \(\ldots\) for \(p\), \(q\), \(\ldots\). The signs are chosen as they must be when \(a\), \(b\), \(c\), \(d\) is the order in which a straight line crossing all four of these lines meets them.

Substituting these proportional values of \(p\), \(q\), \(\ldots\) in one of equations \Go{en-eq-741-4}{(4)} gives
\[\sqrt{ab\cdot cd}-\sqrt{ac\cdot bd}+\sqrt{ad\cdot bc}=0,\]
which is the equation of condition for the hyperboloidal arrangement of the four straight lines \(a\), \(b\), \(c\), \(d\). On rationalizing it, we recover equation \Go{en-eq-742-7}{(7)}, as we should.

\emph{c}) Substituting the same values of \(p\), \(q\), \(r\), \(s\) in \Go{en-eq-740-3}{(3)} gives the following geometric theorem.

\emph{If \(a\), \(b\), \(c\), \(d\) are four straight lines of arbitrary lengths, so placed that any other straight line that intersects three of them also meets the fourth, there is always a linear relation between the pyramids \(ax\), \(bx\), \(cx\), \(dx\) that have an arbitrary fifth straight line \(x\) as a common edge and \(a\), \(b\), \(c\), \(d\) as their opposite edges. The relation is}
\[\begin{gathered}\sqrt{bc\cdot bd\cdot cd}\cdot ax-\sqrt{ac\cdot ad\cdot cd}\cdot bx+\sqrt{ab\cdot ad\cdot bd}\cdot cx\\-\sqrt{ab\cdot ac\cdot bc}\cdot dx=0.\end{gathered}\]

\NFolio{MB3}{150}\emph{d}) Let \(K\), \(L\), \(M\), \(N\) be the moments of any system about four axes lying, respectively, along the lines \(a\), \(b\), \(c\), \(d\) arranged on the hyperboloid. We get the relation between these moments by substituting \(a\cdot K\), \(b\cdot L\), \(c\cdot M\), \(d\cdot N\) for \(ax\), \(bx\), \(cx\), \(dx\), respectively, in the last equation.

\ShortRule
\Head{\HeadMark{1.1-h755}{Chapter Seven. On Centers of Forces}Chapter Seven.\NL On Centers of Forces.}
\SecKey{1.1-s104}§ 104. In all our investigations so far of systems of forces acting on a freely movable rigid body, we have considered only the intensities and directions of the forces. We left aside the points of application, that is, the points on their lines of action on which the forces acted directly, since by \Go{en-1.1-s14}{§ 14}, \emph{a} a force could be transferred to any point on its line of action without changing its effect. In the remaining chapters of this first part of statics, however, we will always take the points of application of the forces into account. Imagine, then, that the freely movable rigid body changes its position in some way, or, what amounts to the same thing, that the freely movable system of points of application, whose distances from one another cannot change, changes its position in some way. Meanwhile, the forces continue to act on their points of application with the same intensities and in directions parallel to their original ones. We will then ask whether, and to what extent, this change in the position of the body changes the effect of the forces.

Suppose the forces initially have a single resultant. If it turns out that, under an arbitrary change in the position of the body, the forces, as they continue to act on their original points of application parallel to their original directions, can always be reduced to a single force, and that the line of action of this resultant always meets one and the same point of the body, or more generally a point whose position relative to the points of application \NFolio{MB3}{151}remains fixed, we will call that point the \Sp{center of forces}. Applying a force there equal and opposite to the resultant produces equilibrium, which will persist under any change in the body's position. Likewise, equilibrium will result if we fix the center so that the body can only rotate about that point, since a force directed at an immovable point of a body obviously cannot produce motion.

\ShortRule
\Head{\HeadMark{1.1-h759}{I. On the Center of Parallel Forces}I. On the Center of Parallel Forces.}
\SecKey{1.1-s105}§ 105. Two parallel forces \(P\) and \(Q\) act on two points \(A\) and \(B\) of a body (cf. \Go{en-fig-MB3_151.32}{Fig. 32}). They do not form a couple and therefore have a resultant
\[X=P+Q\]
parallel to their direction. Divide the straight line \(AB\) at \(H\) in the ratio
\[AH:HB=Q:P,\]
where \(H\) lies between or outside \(A\) and \(B\) according as \(P\) and \(Q\) have the same or different signs, that is, the same or opposite directions. The resultant \(X\) then meets the point \(H\) of the body (\Go{en-1.1-s26}{§ 26}, \emph{a}), whatever angle the forces \(P\) and \(Q\) make with the straight line \(AB\) and thus however the position of the body may change, provided the forces \(P\) and \(Q\) continue to act parallel to one another on the points \(A\) and \(B\) of the body. Hence \(H\) is the center of the parallel forces \(P\) and \(Q\), and from this we conclude the following.

\Figs{\OneFig{MB3_151.32}{32}}
\emph{Two parallel forces that do not form a couple have a center. It lies on a straight line with the points of application of the two forces, and its distances from the points of application are in the inverse ratio of the corresponding forces.}

Suppose a third force \(R\), parallel to the two forces \(P\), \(Q\), is added to them, with point of application \(C\) (cf. \Go{en-fig-MB3_151.32}{Fig. 32} again), and \(H\) is, as before, the center of the first two. Then all three forces are equivalent to the two forces \(X\), \NFolio{MB3}{152}which equals \(P+Q\), and \(R\), acting on \(H\) and \(C\). They are therefore equivalent to the single force \(X+R=P+Q+R\) acting on \(I\) if \(HC\) is divided at \(I\) in the ratio
\[HI:IC=R:P+Q.\]
The point \(I\) in the plane \(ABC\), whose position relative to \(A\), \(B\), \(C\) depends only on the relative positions of these points and on the ratios between the intensities of the forces \(P\), \(Q\), \(R\), is therefore the center of these forces.

Given four parallel forces \(P\), \(Q\), \(R\), \(S\) acting on the points \(A\), \(B\), \(C\), \(D\) of a body (cf. \Go{en-fig-MB3_151.32}{Fig. 32} once more), find the center \(I\) of the three forces \(P\), \(Q\), \(R\) as before. Divide the straight line \(ID\), which joins it to the point of application \(D\) of the fourth force \(S\), at \(K\) in the ratio
\[IK:KD=S:P+Q+R.\]
A force equal to \(P+Q+R+S\) and acting through \(K\) parallel to \(P\), \(\ldots\) is then always the resultant of the four forces, so \(K\) itself is their center.

We can proceed in the same way with a system of five or more forces and conclude in general as follows.

\emph{For a system of parallel forces that act on specified points of a rigid body and have a single resultant, there is a point in a fixed position relative to the points of application through which the resultant always passes, however the position of the body relative to the forces may change. This is the center of the parallel forces.}

\SecKey{1.1-s106}§ 106. \Sp{Additions and Consequences}. \emph{a}) Just as the center of two parallel forces lies on a straight line with their points of application, so when the points of application of three or more parallel forces lie on a straight line, the center of the forces always lies on that straight line. Likewise, when the points of application of four or more parallel forces lie in a plane, the center lies in that same plane.

\emph{b}) The order in which we take the forces one by one to find their center is arbitrary. For if a different order could give a different center, then under any change in the position of the body the resultant, which is always parallel to the forces and meets one center, would always have to meet the other as well. This is impossible.

Thus, with three parallel forces \(P\), \(Q\), \(R\) acting on \NFolio{MB3}{153}the points \(A\), \(B\), \(C\), instead of first dividing the line \(AB\) at \(H\) in the ratio
\[AH:HB=Q:P,\]
we can start by finding the center \(F\) of the forces \(Q\) and \(R\) on \(BC\) from the proportion
\[BF:FC=R:Q.\]
The point of the line \(AF\) that divides it in the ratio \(R+Q:P\) must then also be the center \(I\) of all three forces. The lines \(AF\) and \(CH\) therefore intersect at \(I\), and if we further divide \(CA\) at \(G\) in the ratio
\[CG:GA=P:R,\]
the straight line \(GB\) also passes through \(I\).

In the same way, suppose we divide each of the six edges \(AB\), \(BC\), \(\ldots\) of the pyramid \(ABCD\), whose vertices are the points of application of four parallel forces, at \(H\), \(F\), \(\ldots\), respectively, in the inverse ratio of the forces acting on the endpoints of the edge. Then each of the six planes drawn through an edge and the point of division on the opposite edge, such as \(CDH\), \(ADF\), etc., contains the center \(K\) of the four forces, so all six planes intersect at this point.

\emph{c}) The ratio is
\[P:Q=HB:AH\]
and is thus the same as that of the triangles
\[HBC:AHC=HBI:AHI,\]
hence as that of
\[HBC-HBI:AHC-AHI.\]
That is,
\[P:Q=IBC:ICA\]
and likewise
\[Q:R=ICA:IAB.\]
In other words, we have the following result.

\emph{The center of three parallel forces lies in the plane of the points of application, so placed that each of the three triangles that the center forms with two points of application is proportional to the force acting on the third point of application.}

For the four parallel forces \(P\), \(\ldots\), \(S\), the ratio
\[P:Q:R\]
is the same as that of the triangles
\[IBC:ICA:IAB,\]
\NFolio{MB3}{154}as that of the pyramids
\[IDBC:IDCA:IDAB,\]
or as that of the pyramids
\[IKBC:IKCA:IKAB,\]
and hence as that of
\[IDBC-IKBC:IDCA-IKCA:IDAB-IKAB,\]
that is, as that of
\[KDBC:KDCA:KDAB.\]
Likewise,
\[Q:R:S=KACD:KADB:KABC\]
so
\[P:Q:R:S=KBCD:-KCDA:KDAB:-KABC\]
(cf. \Go{en-1.1-s63}{§ 63}, 1). In other words, we have the following result.

\emph{In a system of four parallel forces, each force, apart from its sign, is proportional to the pyramid that the center of the system forms with the points of application of the other three forces.}

Moreover, the resultant of the preceding three forces is proportional to the triangle \(ABC\), and the resultant of these four forces to the pyramid \(ABCD\), these figures being formed by the points of application themselves.

\emph{d}) If the forces \(P\), \(Q\), \(R\), \(S\) are equal to one another and all act in the same direction, none in the opposite one, it follows from the proportions in \Go{en-1.1-s105}{§ 105} that
\[BH=HA,\quad CI=2\cdot IH,\quad DK=3\cdot KI\]
and therefore also
\[CH=3\cdot IH\text{ and }DI=4\cdot KI,\]
from which we draw the following conclusions.

\emph{The center of two equal and parallel forces is the midpoint of the line joining their points of application.}

\emph{The center of three equal and parallel forces lies in the triangle of their points of application at a distance from each side equal to one third of the height of the triangle when that side is taken as the base.}

\emph{With four equal and parallel forces, the distance of the center from each face of the pyramid of the points of application is one fourth of the height of the pyramid when that face is taken as the base.}

Under the same assumption that \(P=Q=R=S\), the proportions found in \emph{c}) give the following theorem.

\emph{Just as the center of two equal and parallel} \NFolio{MB3}{155}\emph{forces bisects the line between their points of application, so the center of three such forces divides the triangle of their points of application into three equal triangles, and the center of four such forces divides the pyramid of their points of application into four equal pyramids.}

\emph{e}) We can also vary the method given in \Go{en-1.1-s105}{§ 105} for finding the center of a system of parallel forces. First divide the system into two or more systems and find the resultant and center of each separately. For any change in the position of the body, the forces of the whole system are then equivalent to these resultants, which are also parallel to one another and have the centers just found as their respective points of application. So we find the center of the whole system by finding the center of the resultants of the individual systems, taking their centers as their points of application.

For example, the center \(K\) of four equal and parallel forces \(P\), \(Q\), \(R\), \(S\) acting on \(A\), \(B\), \(C\), \(D\) (cf. \Go{en-fig-MB3_151.32}{Fig. 32} on p. 151) can also be found by first bisecting the lines \(AB\) and \(CD\) at \(H\) and \(L\). Then \(K\) is the midpoint of the line \(HL\). For \(H\) and \(L\) are the centers belonging to the resultants of \(P\), \(Q\) and of \(R\), \(S\), respectively; hence, etc. It also follows that the three straight lines joining the midpoints of pairs of opposite edges of a triangular pyramid meet at one point and bisect one another there.

\SecKey{1.1-s107}§ 107. In the systems of parallel forces we have so far considered, we have always assumed that the forces have a \Sp{resultant}, so that their sum is nonzero. Let the \Sp{sum of the forces now be zero}. Divide the system into two groups, in neither of which the sum of the forces is zero. This can always be done in more than one way if the system consists of more than two forces. Let the sum of the forces in one group be \(X\), so that the sum for the other is \(-X\), and let \(M\) be the center of the first group and \(N\) that of the second. In every position of the body, the system of forces is then equivalent to a couple whose forces \(X\) and \(-X\) have points of application \(M\) and \(N\). The moment of this couple is equal to \(X\) times the distance of one of the two points \(M\) and \(N\) from a line drawn through the other parallel to the forces, so the moment varies from one position of the body to another. In any position in which the straight line \NFolio{MB3}{156}joining \(M\) and \(N\) becomes parallel to the forces, and there are two such positions, directly opposite to one another, the moment of the couple is zero and there is equilibrium. And however one then divides the system into two groups, the centers of the two groups, and thus also the point of application of each force and the center of all the others, always lie on a straight line parallel to the forces.

If the two centers \(M\) and \(N\) coincide, the forces are in equilibrium in every position of the body. Accordingly, however else we divide such a system into two groups, the center of one group must coincide with that of the other, just as the point of application of each single force must be the center of all the others. To get a system of this kind, we need only add to a system of parallel forces with a center a new force equal and opposite to the resultant of the system.

\SecKey{1.1-s108}§ 108. All the results we have arrived at synthetically can also be derived very easily \Sp{analytically}. Relative to a system of three coordinate axes, let the points of application of the forces \(P\), \(P'\), \(\ldots\) be \((x, y, z)\), \((x', y', z')\), etc., respectively, let \((x_1, y_1, z_1)\) be any point on the resultant, and let \(a\), \(b\), \(c\) be the projections of a line parallel to the forces onto the three axes. Then, if we further set
\[\EqKey{en-eq-786-1}\frac{\sum xP}{\sum P}=\xi,\quad \frac{\sum yP}{\sum P}=\eta,\quad \frac{\sum zP}{\sum P}=\zeta,\tag{1}\]
the equations of the resultant are (\Go{en-1.1-s73}{§ 73})
\[\frac{\xi-x_1}{a}=\frac{\eta-y_1}{b}=\frac{\zeta-z_1}{c}.\tag{2}\]

The resultant therefore meets the point with coordinates \(\xi\), \(\eta\), \(\zeta\). By \Go{en-eq-786-1}{(1)}, these coordinates depend only on the intensities of the forces and the coordinates of the points of application, independently of \(a\), \(b\), \(c\). Thus, if the intensities and points of application stay the same, the resultant always passes through the same point, however the relative positions of the system of points of application and the directions of the parallel forces may change. Hence \((\xi, \eta, \zeta)\) is the center of the forces.

\SecKey{1.1-s109}§ 109. \Sp{Consequences}. \emph{a}) The formulas \Go{en-eq-786-1}{(1)} also give a very simple method of finding the center. \NFolio{MB3}{157}From these formulas, we find the distance of the center from an arbitrary plane by multiplying the forces by the distances of their respective points of application from that plane and dividing the sum of these products by the sum of the forces. Once we have found the distances of the center from three planes that intersect at one point, we have found the center itself.

\emph{b}) The sum of the products of the forces by the distances of their points of application from any plane drawn through the center itself is therefore always zero.

\emph{c}) If the forces are all equal and directed the same way, the distance of their center from an arbitrary plane equals the sum of the distances of their points of application from that plane divided by the number of forces, and hence is the arithmetic mean of those distances.

\emph{d}) If the points of application of all the forces \(P\), \(P'\), \(\ldots\) lie in a plane, and we take it as the plane of \(x\), \(y\), then \(z\), \(z'\), \(\ldots\) are zero, so \(\sum zP\) and \(\zeta\) are also zero and the center lies in that same plane. But if all the points of application lie on a straight line, for instance the \(x\)-axis, then in the same way \(\eta\) and \(\zeta\) are zero and the center also lies on this straight line.

\emph{e}) If we apply at the center \((\xi, \eta, \zeta)\) of a system of parallel forces \(P\), \(P'\), \(\ldots\) a new force equal and opposite to their resultant, equal to \(-\sum P\), we get a system that stays in equilibrium in every position of the body. Since equations \Go{en-eq-786-1}{(1)} give
\[\sum xP+\xi(-\sum P)=0,\]
and so on, for such a system the sum of the products above is zero for every arbitrary plane.

\ShortRule
\Head{\HeadMark{1.1-h794}{On the Center of Gravity}On the Center of Gravity.}
\SecKey{1.1-s110}§ 110. The theory of the center of parallel forces acquires a special interest from the fact that forces are constantly acting on all the particles of bodies at the surface of our Earth, in \Sp{vertical} directions, that is, perpendicular to the surface of the Earth. Thus for one and the same \NFolio{MB3}{158}body, as well as for several bodies whose dimensions and distances apart are insignificant compared with the diameter of the Earth, these forces can be considered parallel to one another. The center of all these forces acting on a body is called \Sp{the center of gravity}, and their resultant \Sp{the weight} of the body. When we think of these forces as parts of a single force extending throughout all parts of bodies, we call that force \Sp{gravity}.

The action of gravity on a body, or its weight, remains the same for all time at one and the same place. It varies only slightly from one place on or near the Earth's surface to another, increasing by only \(1:194\) from a point on the equator to either pole and decreasing, as the body is raised vertically, in inverse proportion to the square of its distance from the center of the Earth. In general, the ratio between the weights of two bodies at the same place on Earth stays the same if both are taken to the same other place. This ratio of their weights, which is independent of the place where the bodies are together, is the same as what we call the ratio of their \Sp{masses}. We can therefore also say that the gravity acting on each part of a body is proportional to the mass of that part.

If every two parts of a body equal in volume also have equal masses, the body is said to be \Sp{uniform in density}. The density of one of two bodies of uniform density is said to be \(m\) times the density of the other if, for two parts of the bodies with equal volumes, the mass of one is \(m\) times the mass of the other. Thus, for equal volumes the mass is proportional to the density, and for unequal volumes it is proportional to the product of the density and the volume. It is even equal to this product outright if, when the volume and mass of a body of uniform density are set equal to 1, we also set its density equal to 1.

\SecKey{1.1-s111}§ 111. We use formulas \Go{en-eq-786-1}{(1)} in \Go{en-1.1-s108}{§ 108} to find the center of gravity of a body. Imagine the body divided into several others of masses \(m\), \(m'\), \(m''\), \(\ldots\). Let parallel forces act in the same direction on the points \((x, y, z)\), \((x', y', z')\), \((x'', y'', z'')\), \(\ldots\) belonging to these masses respectively, the forces being \NFolio{MB3}{159}proportional to the masses. If \((\xi, \eta, \zeta)\) is the center of these forces, those formulas give
\[\xi=\frac{mx+m'x'+m''x''+\ldots}{m+m'+m''+\ldots}\tag{a}\]
and similar equations for \(\eta\) and \(\zeta\). These equations give different values of \(\xi\), \(\eta\), \(\zeta\) as we choose different points of the masses \(m\), \(m'\), \(\ldots\) for \((x, y, z)\), \((x', y', z')\), \(\ldots\). But the values of \(\xi\), \(\eta\), \(\zeta\) stop varying when we divide the body into infinitely many parts, each infinitely small in all its dimensions. For the smaller we make the dimensions of the parts, the smaller the difference between the extreme values that each of the coordinates \(x\), \(y\), \(z\), \(x'\), \(\ldots\) can have. Hence the smaller the possible changes in the products \(mx\), \(m'x'\), \(\ldots\) are compared with the products themselves, and the closer \(\xi\), \(\eta\), \(\zeta\) come to certain limiting values, which they only reach when the particles have become infinitely small. And these limiting values are the coordinates of the center of gravity.

Thus if \(dm\) denotes the mass of an element of the body that is infinitely small in all its dimensions, and \(x\), \(y\), \(z\) are the coordinates of this element, the coordinates of the center of gravity are
\[\xi=\frac{\int xdm}{\int dm},\quad \eta=\frac{\int ydm}{\int dm},\quad \zeta=\frac{\int zdm}{\int dm}.\tag{A}\]

But in a rectangular coordinate system, if we imagine dividing the body by planes parallel to the coordinate planes into infinitely small rectangular parallelepipeds, the volume of the one corresponding to the coordinates \(x\), \(y\), \(z\) is \(dxdydz\). Thus, if \(\varrho\) expresses the density of the body at the point \((x, y, z)\), we have
\[dm=\varrho dxdydz.\]

We now substitute this value of \(dm\) in (\emph{A}) and carry out the indicated integrations within the surfaces bounding the body, whose equations must be given. The density \(\varrho\) is assumed to be given as a function of \(x\), \(y\), \(z\). If the body is uniform in density, so that \(\varrho\) is constant, \(\varrho\) cancels out of the formulas (\emph{A}). The center of gravity then depends only on the shape of the body.

In much the same way, we can also seek the center of gravity of a mere surface, or even a line, by imagining that each element of the surface or line is made up of a mass subject to gravity, a mass \NFolio{MB3}{160}proportional to the size of the element and to the density there. Thus we get the general expressions for the coordinates of the center of gravity of a surface or a line by setting
\[dm=\varrho\sqrt{1+\left(\frac{dz}{dx}\right)^{2}+\left(\frac{dz}{dy}\right)^{2}}\cdot dxdy\]
for the surface and
\[dm=\varrho\sqrt{1+\left(\frac{dy}{dx}\right)^{2}+\left(\frac{dz}{dx}\right)^{2}}\cdot dx\]
for the line in the expressions above. I will pass over the application of these general formulas to particular cases, since there are plenty of such applications in existing textbooks of statics.

\Sp{Addition}. Even if the masses \(m\), \(m'\), \(\ldots\) into which we imagine dividing a body are finite in size rather than infinitely small, formulas (\emph{a}) still give the coordinates of the center of gravity of the body, provided we take the centers of gravity of the individual masses for \((x, y, z)\), \((x', y', z')\), \(\ldots\). For under any displacement of a body, gravity acting on it remains equivalent to a vertical force applied at its center of gravity and proportional to its mass, and the same holds for the mass and center of gravity of each part of the body. Hence vertical forces applied at the centers of gravity of the individual parts of a body and proportional to the masses of the parts must always have the same effect as a force proportional to the mass of the whole body and directed vertically at its center of gravity.

From formulas (\emph{a}), then, we have the following result.

\emph{The sum of the products of the masses of the individual parts of a body by the distances of their centers of gravity from an arbitrary plane equals the product of the mass of the whole body by the distance of its center of gravity from the same plane.}

\SecKey{1.1-s112}§ 112. Assuming uniform density, we can also find the center of gravity of a straight line, a plane region bounded by straight lines, or a body bounded by planes without using infinitesimal calculus or the method of exhaustion that would otherwise take its place. We need only use the theorem at the end of \Go{en-1.1-s111}{§ 111} and the axiom already set down by \Sp{Archimedes}, \emph{that similar figures have similarly situated centers of gravity}\Fn{\Sp{Archimedes}, Vom Gleichgewichte ebener Flächen, 6th postulate.}.

\NFolio{MB3}{161}Let \(AB\) and \(A'B'\) be two parallel straight lines and \(a\), \(b\), \(a'\), \(b'\) the distances of the points \(A\), \(B\), \(A'\), \(B'\) from an arbitrary plane. Then we have the proportion
\[a-b:a'-b'=AB:A'B'.\]

Now suppose we have two similar figures in parallel positions, that is, arranged so that if \(A\), \(B\) are any two points of one and \(A'\), \(B'\) are the corresponding points of the other, the lines \(AB\) and \(A'B'\) are parallel. Suppose further that, as just now, we continue to denote the distances of points from an arbitrary plane by the corresponding lowercase letters, and that \(m:m'\) expresses the constant ratio of each line of one figure to the corresponding line of the other. Then we have the proportion
\[a-b:a'-b'=m:m'.\]

If \(A\) or \(B\) is the center of gravity of one figure, then by Archimedes' axiom \(A'\) or \(B'\) is the center of gravity of the other.

With this in place, to find

1) the center of gravity of a straight line \(AB\) (cf. \Go{en-fig-MB3_161.33}{Fig. 33}), extend it to \(E\) until \(BE=AB\). Let \(P\), \(Q\), \(R\) be the centers of gravity of \(AB\), \(BE\), \(AE\). Then by the theorem of \Go{en-1.1-s111}{§ 111}, since we assume uniform density and so the masses of the lines are proportional to their lengths,
\[p+q=2r.\]
And since by Archimedes' axiom \(P\), \(Q\), \(R\) are similarly situated points on the straight lines \(AB\), \(BE\), \(AE\), which run in the same direction,
\[p-a:q-b:r-a=1:1:2\]
and hence
\[p-a=q-b=\frac{1}{2}(r-a).\]

\Figs{\OneFig{MB3_161.33}{33}}
Using this to eliminate \(q\) and \(r\) from the preceding equation gives
\[p=\frac{1}{2}(a+b).\]

\emph{The center of gravity of a straight line is therefore the same as the center of gravity of its two endpoints considered as two equal masses} (\Go{en-1.1-s109}{§ 109}, \emph{c}), \emph{and is thus the midpoint of the line} (\Go{en-1.1-s106}{§ 106}, \emph{d}).

\NFolio{MB3}{162}2) To find the center of gravity of the area of a parallelogram \(ABCD\). Extend \(AB\) to \(E\) and \(AD\) to \(I\) until \(BE=AB\) and \(DI=AD\) (cf. \Go{en-fig-MB3_161.33}{Fig. 33}), construct the parallelogram \(AEGI\), and then extend \(DC\) to its intersection \(F\) with \(EG\) and \(BC\) to its intersection \(H\) with \(IG\). Let \(P\), \(Q\), \(R\), \(S\), \(T\) be, in order, the centers of gravity of the given parallelogram \(AC\), of the three parallelograms \(BF\), \(CG\), \(DH\), equal and similar to it, that this construction produces, and of the parallelogram \(AG\) made up of all four. The uniform density we always assume here makes the mass of each of these surfaces proportional to its area, so
\[p+q+r+s=4t.\]
Further, all five parallelograms are similar figures in parallel positions, and \(A\), \(B\), \(C\), \(D\), \(A\), just like \(P\), \(Q\), \(R\), \(S\), \(T\), have corresponding positions in them. Thus
\[p-a=q-b=r-c=s-d=\frac{1}{2}(t-a).\]

Using this to express the values of \(q\), \(r\), \(s\), \(t\) in terms of \(p\), \(a\), \(b\), \(c\), \(d\) in the preceding equation gives
\[p=\frac{1}{4}(a+b+c+d).\]

\emph{The center of gravity of a parallelogram is thus found in the same way as the center of gravity of four equal masses placed at the four vertices of the figure, so it is the common midpoint of the two diagonals}. It is therefore also the center of gravity of two equal masses at the two endpoints of a diagonal, that is,
\[p=\frac{1}{2}(a+c)=\frac{1}{2}(b+d).\]

3) To find the center of gravity of a parallelepiped. Extend the three edges that meet at a vertex of the body until the extensions are equal to those edges, and then proceed in much the same way as before. We find that \emph{the center of gravity of a parallelepiped is the common midpoint of the four diagonals, so it is the center of gravity of all eight vertices when they are considered as points of equal weight.}

\Figs{\OneFig{MB3_162.34}{34}}
4) To find the center of gravity of a triangular area \(ABC\) (cf. \Go{en-fig-MB3_162.34}{Fig. 34}). Bisect the sides \(BC\), \(CA\), \(AB\) at \(D\), \(E\), \NFolio{MB3}{163}\(F\), respectively, and draw \(DE\), \(EF\). This gives three similar triangles \(AFE\), \(EDC\), \(ABC\) in parallel positions, whose linear dimensions are in the ratio \(1:1:2\) and in which \(A\), \(E\), \(A\), respectively, are similarly situated. So if we call the centers of gravity of these triangles \(Q\), \(R\), \(S\) and denote by \(P\) the center of gravity of the parallelogram \(BE\), then by Archimedes' axiom we have
\[q-a:r-e:s-a=1:1:2\]
and so
\[q-a=r-e=\frac{1}{2}(s-a)\]
giving
\[q+r=s+e.\]
We also have, by 2),
\[p=\frac{1}{2}(b+e).\]

But by \Go{en-1.1-s111}{§ 111}, since the areas of the figures \(BE\), \(AFE\), \(EDC\) and of the triangle \(ABC\) composed of them are in the ratio \(2:1:1:4\), we have
\[2p+q+r=4s.\]

Eliminating \(p\), \(q\), \(r\) from this gives
\[b+2e=3s\]
and since \(E\) is the midpoint of \(CA\), so that
\[2e=c+a\]
we have
\[s=\frac{1}{3}(a+b+c).\]

\emph{The center of gravity of a triangular area is therefore the same as the center of gravity of the three vertices of the triangle, considered as points of equal weight, and hence is the same as the point from which the triangle can be divided into three equal parts.}

5) To find the center of gravity of a triangular prism \(ABCA''B''C''\). Bisect (cf. \Go{en-fig-MB3_162.34}{Fig. 34}) the parallel lateral edges \(AA''\), \(BB''\), \(CC''\) at \(A'\), \(B'\), \(C'\), and bisect the sides of the three equal and similar triangles \(ABC\), \(A'B'C'\), \(A''B''C''\) in parallel positions, at \(D\), \(E\), \(F\) for the first, \(D'\), \(E'\), \(F'\) for the second, and \(D''\), \(E''\), \(F''\) for the third. We can now divide the prism, whose volume we set equal to \(8\) and whose center of gravity we call \(S\), into a parallelepiped \(BE''\) of volume \(4\) and center of gravity \(P\), and four prisms similar to the given prism and in parallel positions with it,
\[AFEA'F'E',\quad EDCE'D'C',\quad A'F'E'A''F''E'',\quad E'D'C'E''D''C'',\]
all with the same volume \(1\) and with centers of gravity \(Q\), \(R\), \(Q'\), \(R'\), respectively. In these four prisms, \NFolio{MB3}{164}\(A\), \(E\), \(A'\), \(E'\) are the points similarly situated to the point \(A\) in the given prism, so the axiom gives
\[q-a=r-e=q'-a'=r'-e'=\frac{1}{2}(s-a)\]
and hence
\[q+r+q'+r'=2s-a+e+a'+e'=2s+2e'\]
since the lines \(AE'\) and \(EA'\) intersect at their midpoints, and therefore
\[a+e'=a'+e.\]

Further, since the center of gravity \(P\) of the parallelepiped \(BE''\) is the midpoint of the line \(BE''\) and so of the line \(B'E'\) as well, we have
\[p=\frac{1}{2}(b'+e').\]

Next, by \Go{en-1.1-s111}{§ 111} we have
\[4p+q+q'+r+r'=8s.\]

Using the previous equations to eliminate \(p\), \(q\), \(q'\), \(r\), \(r'\) gives
\[4e'+2b'=6s\]
and from this
\[\begin{gathered}2e'=c'+a',\\ s=\frac{1}{3}(a'+b'+c'),\end{gathered}\]
or, since
\[2a'=a+a''\]
etc.,
\[s=\frac{1}{6}(a+b+c+a''+b''+c'').\]

\emph{The center of gravity of a triangular prism therefore coincides with the center of gravity of its six vertices and hence also with the midpoint of the line joining the centers of gravity of the two parallel faces of the prism.}

6) To find the center of gravity of a triangular pyramid \(ABCD\) (cf. \Go{en-fig-MB3_164.35}{Fig. 35}). Bisect the six edges \(AD\), \(BD\), \(CD\), \(BC\), \(CA\), \(AB\) at \(E\), \(F\), \(G\), \(H\), \(I\), \(K\) and draw the three planes \(EFG\), \(EIK\), \(EGHK\). This divides the pyramid \(ABCD\) into two pyramids \(AKIE\), \(EFGD\), similar and parallel to it, and two triangular prisms \(BKHFEG\), \(HGCKEI\). The volumes of these four bodies are to one another and to the volume of the given pyramid as \NFolio{MB3}{165}\(1:1:3:3:8\). Let \(P\), \(Q\), \(R\), \(S\), \(T\) be the centers of gravity of all five bodies. Then we first have
\[p+q+3r+3s=8t.\]
Next, since \(A\), \(E\), \(A\) are similarly situated points in the pyramids \(AKIE\), \(EFGD\), \(ABCD\), respectively, we have
\[p-a=q-e=\frac{1}{2}(t-a)\]
and consequently
\[p+q=t+e.\]
Finally, from the preceding result we have
\[\begin{aligned}r&=\frac{1}{6}(b+f+e+h+g+k),\\ s&=\frac{1}{6}(c+i+e+h+g+k).\end{aligned}\]

\Figs{\OneFig{MB3_164.35}{35}}
But
\[b+d=2f,\quad a+c=2i,\quad \text{etc.}\]
and consequently
\[a+b+c+d=2f+2i=2e+2h=2g+2k.\]
Therefore, if we set each of these four equal sums equal to \(4u\), we have
\[r+s=\frac{1}{6}(b+c+10u)=\frac{1}{6}(2h+10u).\]

With these values of \(p+q\) and \(r+s\), the first equation now becomes
\[8t=t+e+h+5u=t+7u\]
and hence
\[t=u=\frac{1}{4}(a+b+c+d).\]

\emph{The center of gravity of a triangular pyramid is therefore the same as the center of gravity of its four vertices, and hence is the point from which it can be divided into four equal parts}\Fn{\Sp{Poinsot} has already shown how to find the center of gravity of the triangle, prism, and pyramid in much the same way as here, in his \emph{Élémens de Statique, 4ème edit.}\Qm{4}, p. 180 and p. 186.}\Qt{4}{``Elements of Statics''}.

\SecKey{1.1-s113}§ 113. Now that we have learned how to find the center of gravity of a triangle and a triangular pyramid, it is easy to find the center of gravity of any other plane region bounded by straight lines or any other body bounded by planes, since \NFolio{MB3}{166}all these figures can be divided into triangles and pyramids by diagonal lines and diagonal planes.

\Figs{\OneFig{MB3_165.36}{36}}
Suppose, for example, that we want to find the center of gravity of the plane quadrilateral \(ABCD\) (cf. \Go{en-fig-MB3_165.36}{Fig. 36} on p. 165). Divide the quadrilateral by its diagonal \(AC\) into the two triangles \(ABC\), \(CDA\) and find their centers of gravity as before. Call them \(P\), \(Q\). The center of gravity of the quadrilateral is then the center of two parallel forces acting on \(P\), \(Q\) and proportional to the areas of the triangles \(ABC\), \(CDA\). Thus if we divide the straight line \(PQ\) at \(R\) so that
\[PR:RQ=CDA:ABC,\]
then \(R\) is the center of gravity sought (\Go{en-1.1-s105}{§ 105}).

From this we can also find the distance of the center of gravity from any plane given the distances of the vertices of the quadrilateral from that plane. As in \Go{en-1.1-s112}{§ 112}, we denote these distances by the lowercase letters corresponding to the uppercase letters that name the points. Then we have
\[\EqKey{en-eq-837-1}3p=a+b+c,\quad 3q=a+c+d\tag{1}\]
and
\[ABCD\cdot r=ABC\cdot p+CDA\cdot q.\]
Or, if we set the four triangles \(EAB\), \(EBC\), \(ECD\), \(EDA\) into which the quadrilateral is divided by its diagonals equal to \(f\), \(g\), \(h\), \(i\), respectively, and note the proportions
\[ABCD:ABC:CDA=DAB:EAB:EDA=i+f:f:i,\]
we have
\[(i+f)r=fp+iq.\]
Substituting for \(p\) and \(q\) their values from \Go{en-eq-837-1}{(1)} gives
\[\EqKey{en-eq-837-2}(i+f)(3r-a-c)=fb+id.\tag{2}\]

In the same way we find
\[\EqKey{en-eq-838-3}(f+g)(3r-b-d)=gc+fa.\tag{3}\]

By combining these two equations, we can also express the distance \(r\) in terms of just three of the four distances \(a\), \(b\), \(c\), \(d\) and reach some further conclusions that are not without interest. To eliminate \(a\), for instance, first use the proportion
\[f:g=i:h=f+i:g+h\]
to write in place of equation \Go{en-eq-838-3}{(3)}
\[(f+g+h+i)(3r-b-d)=(g+h)c+(i+f)a.\]

\NFolio{MB3}{167}Subtracting equation \Go{en-eq-837-2}{(2)} from this gives
\[3(g+h)r=(g+h+i)b+(g+h-i-f)c+(f+g+h)d.\]
In other words, \(R\) is the center of three parallel forces whose points of application are \(B\), \(C\), \(D\) and which are proportional to the coefficients of \(b\), \(c\), \(d\) in this equation. By \Go{en-1.1-s106}{§ 106}, \emph{c}, the triangles are therefore in the ratio
\[RBC:RCD=f+g+h:g+h+i.\]

Accordingly, let the triangles \(RAB\), \(RBC\), \(RCD\), \(RDA\) that the center of gravity of the quadrilateral forms with its sides be \(F\), \(G\), \(H\), \(I\), respectively, and let the area of the quadrilateral be \(V\). Then the ratios are
\[G:H=V-i:V-f\]
and likewise
\[H:I:F=V-f:V-g:V-h\]
so
\[F:F+G+H+I=V-h:4V-(f+g+h+i).\]
But
\[F+G+H+I=f+g+h+i=V\]
and thus
\[F=\frac{1}{3}(V-h)\]
and in the same way
\[G=\frac{1}{3}(V-i),\quad H=\frac{1}{3}(V-f),\quad I=\frac{1}{3}(V-g)\]
or
\[F=\frac{1}{3}(i+f+g),\quad G=\frac{1}{3}(f+g+h),\quad \text{etc.},\]
from which it also follows that
\[F+G-f-g=\frac{1}{3}(h+i-f-g),\]
that is,
\[RCA=\frac{1}{3}(ABC-CDA).\]

\emph{The center of gravity of a quadrilateral area is thus so placed that the triangle it forms with any side of the quadrilateral is always equal to one third of the sum of the three triangles that the intersection of the diagonals makes with that side and the two adjacent sides. Or}, since \(3F+h=V\), \emph{three times the triangle that the center of gravity forms with a side, plus the triangle that the intersection of the diagonals forms with the opposite side, gives the area of the whole quadrilateral. The triangle that the center of gravity forms with either diagonal also equals one third of the difference between the two triangles into which that diagonal divides the quadrilateral.}

\NFolio{MB3}{168}There is another remarkable relation between the four triangles \(F\), \(G\), \(H\), \(I\) themselves, which the center of gravity forms with the four sides of the quadrilateral. To find it, substitute the values \(V-3H\), \(V-3I\), \(V-3G\), \(V-3F\) for \(f\), \(g\), \(i\), \(h\) in the proportion \(f:g=i:h\). This gives
\[V(F+H-G-I)=3(FH-GI).\]
Since
\[V=F+G+H+I,\]
this reduces to
\[F^{2}-FH+H^{2}=G^{2}-GI+I^{2},\]
an equation that can also be written in the form
\[\begin{gathered}(F+G+H+I)(F-G+H-I)\\ +3(F+G-H-I)(F-G-H+I)=0.\end{gathered}\]

\Sp{Addition}. The equation
\[RCA=\frac{1}{3}(ABC-CDA)\]
found in the preceding calculation can also be derived very simply as follows. We have the proportion
\[PR:RQ=DAC:BCA\]
and since
\[DAC=3QAC\text{ and }BCA=3PCA\]
(\Go{en-1.1-s112}{§ 112}, 4), we have
\[PR:RQ=QAC:PCA=MQ:PM\]
if \(PQ\) is intersected by the diagonal \(AC\) at \(M\). From this last proportion it follows at once that
\[PR=MQ\]
hence
\[RM=PM-MQ\]
and
\[RCA=PCA-QAC=\frac{1}{3}(BCA-DAC),\]
as we wished to show.

The equation \(PR=MQ\) also shows the simplest way to find the center of gravity \(R\) of the quadrilateral from the centers of gravity \(P\) and \(Q\) of the two triangles \(ABC\) and \(CDA\).

\NFolio{MB3}{169}\Head{\HeadMark{1.1-h846}{II. On the Center of Nonparallel Forces Acting in a Plane}II. On the Center of Nonparallel Forces Acting in a Plane.}
\SecKey{1.1-s114}§ 114. Strictly speaking, only a system of \Sp{parallel} forces has a center. We can nevertheless also specify a center for a system of \Sp{nonparallel forces acting in a plane}, provided we require that as the body changes its position the plane of the forces remain parallel to itself, so that the body can only rotate about an axis normal to that plane, while the axis itself is either left in place or moved parallel to itself. If the body's change of position is subject to this condition, and the forces continue to act on their original points of application parallel to their original directions, then the resultant of the forces, if they have one at all, always meets the same point of the body. Accordingly, if that point is fixed, the forces will balance in every position to which the body can be brought by rotation about an axis passing through that point and normal to the plane. This will be readily seen from the following considerations.

\SecKey{1.1-s115}§ 115. Let \(PA\) and \(QA\) (cf. \Go{en-fig-MB3_169.37}{Fig. 37}) be the lines of action of two forces, lying in one plane and intersecting at \(A\). Let \(P\) and \(Q\) be the points of application of the forces and \(TA\) the line of action of their resultant. The two forces may continue to act on the points \(P\) and \(Q\) of the body parallel to their present directions while the body rotates through any angle \(\alpha\) about an axis normal to the plane \(PQA\). Or we may leave the body at rest and rotate the lines of action \(PA\) and \(QA\) in the plane about their points of application \(P\) and \(Q\) in the opposite sense, each through the same angle, equal to \(\alpha\). The relative \NFolio{MB3}{170}positions of the body and the lines of action of the forces are obviously the same in either case. Let the latter be done. The angle of \(QA\) with \(PA\) stays the same, and its vertex \(A\) describes a circle through the points \(P\) and \(Q\). Since the intensities of the two forces and the angles between their directions stay the same, the intensity of the resultant and its angles \(TAP\), \(TAQ\) with the two forces will likewise stay the same. Therefore, if \(T\) is the intersection of the resultant with the circle when the rotation begins, the resultant will continue to meet the circle at \(T\), since the arc \(PT\) measures twice the constant angle \(PAT\). The resultant thus rotates about the point \(T\) through the same angle \(\alpha\) and in the same sense as each of the two forces. So \(T\) is the center of the two forces.

\Figs{\OneFig{MB3_169.37}{37}}
\emph{Thus, given two forces in a plane and their points of application, we find the center of the forces at the intersection of their resultant with the circle drawn through the points of application and the intersection of the lines of action of the two forces.}

If the two forces are parallel to one another, their point of intersection is infinitely far away, the circle to be drawn becomes infinitely large, and its arc through the two points of application becomes a straight line. The center of two parallel forces therefore lies on a straight line with the two points of application, as we already saw above (\Go{en-1.1-s105}{§ 105}).

It is now easy to see how to find the center of three or more forces in a plane. Let \(p\), \(q\), \(r\) be three such forces and \(P\), \(Q\), \(R\) their points of application. First find the resultant \(t\) of \(p\) and \(q\) and the center \(T\) on it. Next find the resultant \(s\) of the forces \(t\) and \(r\), whose points of application are \(T\) and \(R\), and the center \(S\) on it. Then \(S\) is also the center of the three forces \(p\), \(q\), \(r\). For if all the forces \(p\), \(q\), \(r\), \(t\), \(s\) are rotated about the points \(P\), \(Q\), \(R\), \(T\), \(S\) through equal angles in the same sense in the plane, which comes to the same thing as rotating the body in the opposite sense, then after this rotation \(p\) and \(q\) are still equivalent to \(t\), and \(t\) and \(r\) to \(s\). Thus \(p\), \(q\), \(r\) are still equivalent to \(s\), and \(S\) is the center to be found. Given four forces with their points of application, the resultant and center of three of them, in combination with the fourth force and its point of application, give the resultant and center of all four forces, and so on.

\NFolio{MB3}{171}\emph{Every system of forces in a plane that can be reduced to a single force therefore has a center,}

or, to put this theorem another way,

\emph{Given several forces in a plane with a single resultant, if we know their intensities, the angles their directions make with one another, and a point on the line of action of each, we can find the intensity of the resultant, the angle its direction makes with each of the original directions, and a point on its line of action,} namely the center of the system, when the original points are taken as the points of application of the forces.

\SecKey{1.1-s116}§ 116. Like a system of parallel forces, a system of forces in a plane has only one center. For if there were a second, the line of action of the resultant of the system would have to contain both, and if we rotated it first about one and then about the other in the same sense through the same angle of arbitrary size, it would have to have the same effect in both cases. This is impossible. So whatever order we combine the forces in to arrive at their center, in the end we must always find the same point. This observation can lead us to discover several geometric theorems.

To show this by just the simplest example, let \(p\), \(q\), \(r\) be three forces in a plane, \(AD\), \(AB\), \(CB\) their lines of action (cf. \Go{en-fig-MB3_171.38_a}{Fig. 38}, \emph{a}), and the points \(P\), \(Q\), \(R\) of these lines their points of application. Let \(t\) be the resultant of \(p\) and \(q\) and \(AC\) its line of action. Let \(s\) be the resultant of \(t\) and \(r\) and \(DC\) its line of action. Then \(s\) is also the resultant of \(p\), \(q\), \(r\).

\Figs{\OneFig{MB3_171.38_a}{38, a}}
\NFolio{MB3}{172}To find the center of \(p\), \(q\), \(r\) lying on \(DC\), first draw a circle through \(P\), \(Q\), and \(A\) that also intersects \(AC\) at \(T\). Then \(T\) is the center of \(p\) and \(q\), or the point of application of \(t\). Next draw a circle through \(T\), \(R\), and \(C\). Its intersection \(S\) with \(DC\) will be the center of \(t\) and \(r\), that is, of \(p\), \(q\), and \(r\), and thus the center we seek.

But there are two other ways to find this center. Since the four forces \(p\), \(q\), \(r\), \(-s\) are in equilibrium, the resultant of \(q\) and \(r\), which we call \(u\), is the same as the resultant of \(-p\) and \(s\), and their common line of action is \(DB\). Further, let \(E\) denote the intersection of \(AD\) with \(CB\) and \(F\) the intersection of \(AB\) with \(DC\). Then the resultant of \(p\) and \(r\), which we call \(v\), passes through \(E\), and the resultant of \(-q\) and \(s\) passes through \(F\). Since the equilibrium just mentioned means that these two resultants are also identical, \(EF\) is their common line of action.

We can now first combine \(q\) and \(r\) into \(u\) and then compose \(u\) and \(p\) into \(s\). Draw a circle through \(Q\), \(R\), \(B\) that meets \(DB\), the line of action of \(u\), at \(U\), the center of \(q\) and \(r\). Then draw a circle through \(U\), \(P\), \(D\), which likewise intersects \(DC\) at \(S\).

Finally, of the three forces \(p\), \(q\), \(r\), we could first combine \(p\) with \(r\) into \(v\) and then combine \(v\) with \(q\) into \(s\). To do so, draw a circle through \(P\), \(R\), \(E\) that intersects \(EF\), the line of action of \(v\), at \(V\). Then \(V\) is the center of \(p\) and \(r\), and a circle drawn through \(V\), \(Q\), and \(F\) will likewise meet \(DC\) at \(S\).

Now consider that the three lines of action \(AD\), \(AB\), \(CB\) and the points \(P\), \(Q\), \(R\) on them, as well as the lines of action \(CA\), \(DB\) of the resultants passing through \(A\) and \(B\), can be chosen entirely at will. Taking together the three different ways of finding the point \(S\) gives us the following theorem.

\emph{Given a plane quadrilateral \(ABCD\), draw two circles, one through \(A\) and the other through \(C\), which intersect the diagonal \(AC\) at one and the same point \(T\). Let \(P\) and \(Q\) be the intersections of the first circle with the sides \(DA\) and \(AB\), respectively, and \(R\) and \(S\) those of the second circle with \(BC\) and \(CD\). Then the circles \(QBR\) and \(SDP\) also intersect the diagonal \(BD\) at one and the same point \(U\). And if we call the intersections of \(DA\) with \(BC\) and} \NFolio{MB3}{173}\emph{of \(AB\) with \(CD\), \(E\) and \(F\) respectively, the circles \(PER\) and \(QSF\) also pass through one and the same point \(V\) on the diagonal \(EF\).}

But this figure has another remarkable property.

\emph{All six circles drawn through \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) meet at one and the same point \(Z\), and their arcs \(ZA\), \(ZB\), \(\ldots\), \(ZF\), all taken in the same sense starting from \(Z\), are similar to one another.}

To see this, imagine all seven lines of the figure, that is, the lines of action of the forces \(p\), \(q\), \(r\), \(s\) and the resultants \(t\), \(u\), \(v\), beginning to rotate about their points of application \(P\), \(Q\), \(R\), \(S\), \(T\), \(U\), \(V\) in the same sense and with the same angular velocity. Any two forces and their resultant (such as \(p\), \(q\) and \(t\), or \(q\), \(r\) and \(u\)) continue to intersect at a point (\(A\) or \(B\)). This point moves along the circle drawn through the points of application of the two forces and their resultant (\(PQT\) or \(QRU\)). Because the angular velocities of \(p\), \(q\), \(\ldots\) are equal, all these points of intersection \(A\), \(B\), \(\ldots\) describe similar arcs of their circles in equal times and return to their starting positions at the same instant to begin their circular motion again.

Now let \(Z\) be the second intersection of the two circles \(PQT\) and \(QRU\) (cf. \Go{en-fig-MB3_171.38_a}{Fig. 38}, \emph{b}), which already intersect at \(Q\), and suppose the point \(A\) has reached \(Z\) on its circle \(PQT\). Since \(A\), \(Q\), \(B\) are always on a straight line, the line of action of the force \(q\), when \(A\) is at \(Z\) the point \(B\) moving along the circle \(QRU\) must lie on the straight line \(QZ\) and thus be at either \(Q\) or \(Z\). But if \(B\) is at \(Q\), the straight line \(BQ\) becomes tangent to the circle \(QRU\) at \(Q\), and \(A\) is where this tangent intersects the circle \(PQT\) and so is somewhere other than \(Z\). Hence when \(A\) reaches \(Z\), \(B\) must arrive at \(Z\) at the same time. Then the lines of action \(AP\), \(AQ\), \(RB\), \(AT\), \(UB\) of the forces \(p\), \(q\), \(r\) and their resultants \(t\), \(u\), and hence also the lines of action of \(v\) and \(s\) as the resultants of \(p\), \(r\) and of \(p\), \(q\), \(r\), all intersect at one point \(Z\). Besides \(A\) and \(B\), therefore, the remaining intersections \(C\), \(D\), \(E\), \(F\) of two forces and their resultant must also arrive at \(Z\) at the same time. Thus all six circles drawn through the initial positions of \(A\), \(B\), \(\ldots\), \(F\) intersect at one and the same \NFolio{MB3}{174}point \(Z\), and their arcs \(ZA\), \(ZB\), \(\ldots\), \(ZF\) must be similar, for otherwise \(A\), \(B\), \(\ldots\), \(F\) could not arrive at \(Z\) at the same time.

\Figs{\OneFig{MB3_173.38_b}{38, b}}
\SecKey{1.1-s117}§ 117. \Sp{Additions}. \emph{a}) While the resultants \(t\) and \(u\) rotate about their points of application \(T\) and \(U\), their point of intersection, which we call \(G\), describes a circle through \(T\) and \(U\) and also reaches \(Z\) when \(p\), \(q\), \(r\), \(s\) meet at \(Z\). So \(T\), \(U\), \(G\) also lie on a circle with \(Z\), and the arc \(ZG\) is similar to the arcs \(ZA\), \(\ldots\). From this we can draw the following conclusion.

\emph{If three points \(U\), \(T\), \(Q\) are taken at will on the three sides \(BG\), \(GA\), \(AB\) of a triangle \(ABG\) (or on their extensions), the three circles \(ATQ\), \(BQU\), \(GUT\) intersect at a point \(Z\), and their arcs \(ZA\), \(ZB\), \(ZG\) are similar to one another.}

In the same way, if \(AC\) and \(EF\) intersect at \(H\) and \(BD\) and \(EF\) at \(I\), then the points \(T\), \(V\), \(H\) lie on a circle with \(Z\), and so do \(U\), \(V\), \(I\). The arcs \(ZH\), \(ZI\) of these circles are similar to each other and to the arcs \(ZA\), \(\ldots\).

\emph{b}) When the forces \(p\), \(q\), \(r\), \(s\), \(t\), \(u\), \(v\) are rotated about their points of application \(P\), \(\ldots\), \(V\) in the way we have described, the angles between any two forces stay the same. And whenever three forces, such as \(p\), \(q\), \(t\), initially intersect at a point \(A\), they continue to do so during the rotation. Hence each triangle initially formed by the forces remains similar to itself, and the number of these triangles stays the same. Therefore the system of points of intersection \(A\), \(B\), \(\ldots\), \(G\), \(H\), \(I\), and thus the whole figure, also remains similar to itself during the rotation.

This new property of the figure gives us another way to show the preceding one, that all the circles described by the points \(A\), \(\ldots\), \(I\) intersect at one point \(Z\). We have shown that the two points \(A\) and \(B\) arrive at the intersection \(Z\) of their circles at the same time, and then the distance between them becomes zero. All the remaining points \(C\), \(D\), \(\ldots\), \(I\) must then also come together at \(Z\), for otherwise they would form a figure dissimilar to the initial one.

\SecKey{1.1-s118}§ 118. The geometric theorems we have just reached from statical considerations lead to a special kind of \Sp{reciprocity between points and circles}. From this reciprocity, in turn, \NFolio{MB3}{175}those perhaps initially surprising theorems follow in the most natural way, and we can generalize them as far as we like.

Take any number of given points \(A\), \(B\), \(C\), \(\ldots\) in a plane. Join each of them to another given point \(Z\) of the plane by a circle of such a size that each of the arcs \(ZA\), \(ZB\), \(ZC\), \(\ldots\), when viewed from the center of its circle and always reckoned in the same sense, measures one and the same given angle equal to \(2\alpha\). These arcs are therefore all similar to one another. The figure, which is now fully determined, has the following properties.

1) Suppose the two circles drawn through \(A\) and \(B\) intersect not only at \(Z\) but also at \(P\) (cf. \Go{en-fig-MB3_175.39}{Fig. 39}). Then the angles are
\[ZPA=ZPB=\alpha,\]
so \(P\), \(A\), \(B\) lie on a straight line. That is, the circles drawn through two points of the system intersect at a point on the straight line joining those two points.

2) Consequently, if three points \(A\), \(B\), \(C\) of the system, or more, lie on a straight line, their circles intersect at one and the same point \(P\) of that straight line. Thus each straight line \(AB\) has a certain point \(P\) on it that we will call the \Sp{fixed point} of the straight line. We find it as the intersection of the straight line \(AB\) with a second straight line \(ZP\) drawn through \(Z\) so as to make the constant angle \(\alpha\) with the first line in the same sense.

\Figs{\OneFig{MB3_175.39}{39}}
3) Let \(AP\), \(AQ\), \(AR\), \(\ldots\) be several straight lines intersecting at the same point \(A\), and \(P\), \(Q\), \(R\), \(\ldots\) their fixed points. Since \(A\) lies on a straight line whose fixed point is \(P\), the circle belonging to \(A\) must pass through \(P\), and for the same reason it also meets the points \(Q\), \(R\), \(\ldots\). Thus, if two or more straight lines intersect at a point \(A\), this point lies on the circle belonging to \(A\) together with the fixed points of the straight lines and the point \(Z\). In other words, the circle belonging to a point intersects all the straight lines passing through that point at their fixed points.

4) Now let all the points \(A\), \(B\), \(C\), \(\ldots\) of the system \NFolio{MB3}{176}move uniformly along their circles in the same sense, so that each traverses the same part of its circle in the same time, and all return to their starting positions at the same time. Since \(ZA\), \(ZB\), \(\ldots\) are similar arcs, they remain similar to one another during the motion and therefore become zero at the same time. That is, all the points \(A\), \(B\), \(C\), \(\ldots\) reach \(Z\) at the same time.

In 1), we inferred from the similarity of the arcs \(ZA\) and \(ZB\) that the straight line \(AB\) passes through the intersection \(P\) of the circles through \(A\) and \(B\). Thus \(AB\) continues to meet the point \(P\) during the motion. In other words, \(AB\), just like every other straight line joining two points of the system, rotates about its fixed point.

It follows further that the triangle \(ZAB\) always remains similar to itself. For the supplement of the angle \(ZAB\) is measured by the arc \(\frac{1}{2}PZ\) of the circle through \(A\), and the angle \(ZBA\) by the arc \(\frac{1}{2}PZ\) of the circle through \(B\). Likewise, each of the triangles \(ZBC\), \(ZAC\), etc., remains similar to itself. Thus the whole system of the stationary point \(Z\) and the moving points \(A\), \(B\), \(C\), \(\ldots\) also changes only in size, with its shape fixed. The system shrinks to a point when \(A\), \(B\), \(\ldots\) reach \(Z\), and is largest when each of the points \(A\), \(B\), \(\ldots\) is as far from \(Z\) in its circle as the diameter of that circle. Since the midpoints of the lines \(ZA\), \(ZB\), \(\ldots\) then coincide with the centers of the circles, it follows that the system of centers of the circles also forms a figure similar to the system of points \(A\), \(B\), \(\ldots\), and that \(Z\) is a similarly situated point in both.

\SecKey{1.1-s119}§ 119. In the figure just considered, we chose the points \(A\), \(B\), \(C\), \(\ldots\) as well as the point \(Z\) and the angle \(2\alpha\) arbitrarily and used them to construct the circles through \(A\), \(B\), \(C\), \(\ldots\). In place of the point \(Z\) and the angle \(2\alpha\), however, we can also take two of the circles as given, with part of their specification arbitrary, and seek to determine the others from them.

Let a system of points \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) in a plane be given (cf. \Go{en-fig-MB3_176.40}{Fig. 40}), and

\Figs{\OneFig{MB3_176.40}{40}}
1) draw an arbitrary circle through \(A\), taking it as the circle \NFolio{MB3}{177}belonging to the point \(A\). Let it intersect the straight lines \(AB\), \(AC\), \(AD\), \(AE\), \(\ldots\) at points that I will denote by \(A\cdot B\), \(A\cdot C\), \(A\cdot D\), \(A\cdot E\), which will be the fixed points of these lines. The circle to be drawn through \(B\) must also pass through the point \(A\cdot B\) and the point \(Z\) on the circle through \(A\). Therefore,

2) draw an arbitrary second circle through \(B\) and \(A\cdot B\) and let \(Z\) be its intersection with the circle through \(A\). The intersections \(B\cdot C\), \(B\cdot D\), \(B\cdot E\), \(\ldots\) of the circle through \(B\) with the lines \(BC\), \(BD\), \(BE\), \(\ldots\) are the fixed points of these lines.

3) The circle for the point \(C\) must pass through \(C\) as well as the points \(A\cdot C\), \(B\cdot C\), \(Z\) already found, which is more than enough to determine it. As we can readily see, this gives the theorem already found in \Go{en-1.1-s117}{§ 117}, \emph{a}. Let the circle through \(C\) meet the straight lines \(CD\), \(CE\), \(\ldots\) at \(C\cdot D\), \(C\cdot E\), \(\ldots\), their fixed points. Then

4) the five points \(D\), \(A\cdot D\), \(B\cdot D\), \(C\cdot D\), \(Z\) lie on one circle, the one that belongs to the point \(D\), and we have recovered the theorem on the quadrilateral noted in \Go{en-1.1-s116}{§ 116}. Let the circle through \(D\) meet the lines \(DE\), \(\ldots\) at \(D\cdot E\), \(\ldots\). Then

5) the six points \(E\), \(A\cdot E\), \(B\cdot E\), \(C\cdot E\), \(D\cdot E\), \(Z\) must lie on one circle. This is the circle for the point \(E\), from which we proceed in much the same way to the circles of the remaining points. We might express the general result we have reached as follows.

\emph{Given a system of points in a plane, join them in pairs by straight lines. On each of these lines we can specify a further point, so that all the further points on the lines issuing from one and the same point of the system always lie on one circle with that point itself. Three of the points lying on lines that do not all issue from the same point of the system may be chosen at will. Moreover, all these circles intersect at a further point, and their arcs from that point to the points of the system are all similar to one another.}

\SecKey{1.1-s120}§ 120. The construction in \Go{en-1.1-s115}{§ 115} for finding the center of a system of forces in a plane has some relations we have yet to mention, which allow us to find the center in another way.

As in \Go{en-1.1-s115}{§ 115}, let \(PA\), \(QA\), \(TA\) (cf. \Go{en-fig-MB3_169.37}{Fig. 37} on p. 169) be the lines of action of two forces \(p\), \(q\) and their resultant \(t\). Let \(P\), \(Q\) be the \NFolio{MB3}{178}points of application of the two forces and \(T\) the center on the resultant. Because \(T\) lies on a circle with \(P\), \(Q\), \(A\), the angles satisfy \(PAT=PQT\), \(QAT=QPT\), and \(PAQ\) is the supplement of the angle \(PTQ\). If we therefore construct a triangle \(P'Q'T'\) whose sides \(T'Q'\), \(P'T'\), \(P'Q'\) are parallel to the directions of \(p\), \(q\), \(t\), this triangle will be similar to \(PQT\) but will have, as the figure shows, the reverse position of \(PQT\). To bring one triangle into a position in which its sides are parallel to those of the other, rotation in its own plane alone will not do. It must first be given a half-turn about an axis in the plane.

Conversely, suppose we are given the points of application \(P\) and \(Q\) of two forces and the triangle \(P'Q'T'\) whose sides \(T'Q'\), \(P'T'\), and \(P'Q'\) are to be parallel to the directions of the two forces and their resultant. Then to find the center, construct on \(PQ\) the triangle \(PQT\) similar to \(P'Q'T'\) and in the reverse position. Thus \(T\) is the center sought.

Also note that by \Go{en-1.1-s28}{§ 28}, \emph{b} the sides of the triangle \(P'Q'T'\), and hence also those of the triangle \(PQT\), are proportional to the intensities of \(p\), \(q\), \(t\). Now let a force equal and opposite to the resultant \(t\) act on \(T\), and thus act in the direction \(AT\), producing an equilibrium that persists through rotation. We then have the following theorem, not without interest, relating the parts of a triangle to the quantities that determine three forces.

\emph{If the vertices \(P\), \(Q\), \(T\) of a triangle are the points of application of three forces \(p\), \(q\), \(t\), if the angles of the triangle equal the supplements of the angles that the directions of the forces make with one another, \(P=180^{\circ}-q^{\wedge}t\), etc., and if the sides of the triangle are proportional to the intensities of the forces, with \(QT\) proportional to \(p\), etc., then there is equilibrium.}

It is clear from the theorem itself that this equilibrium is undisturbed by rotation, since we can choose one of the three directions at will and determine the angles between the directions independently of this choice.

\SecKey{1.1-s121}§ 121. We will now try to find the center of three forces \(p\), \(q\), \(r\) by this second method. Let the straight lines \(ad\), \(ba\), \(cb\) (cf. \Go{en-fig-MB3_171.38_a}{Fig. 38}, \emph{a} on p. 171) be parallel to their directions. \NFolio{MB3}{179}Let the straight line \(bd\) be parallel to the resultant \(t\) of \(p\) and \(q\), and \(ca\) parallel to the resultant \(u\) of \(q\) and \(r\). Then, as we can show even without the parallelogram of forces, \(cd\) is parallel to the resultant of \(p\), \(q\), \(r\), which we call \(s\)\Fn{Construct a quadrilateral \(ABCD\) whose three sides \(DA\), \(AB\), \(BC\) and two diagonals \(AC\), \(BD\) are parallel, respectively, to the sides \(da\), \(ba\), \(bc\) and diagonals \(bd\), \(ac\) of the quadrilateral \(abcd\), and let \(AD\), \(AB\), \(CB\) represent the lines of action of the forces \(p\), \(q\), \(r\). Then \(AC\), \(DB\) are the lines of action of the resultants \(t\), \(u\). Thus the resultant \(s\) of \(p\), \(q\), \(r\), that is, of \(t\), \(r\) or of \(p\), \(u\), must pass through \(C\) as well as \(D\), and so must lie on \(CD\). Let \(g\) be the intersection of \(ac\) with \(bd\), and \(G\) the intersection of \(BD\) with \(AC\). Because \(DA\) is parallel to \(da\), and so on, the triangles \(gda\) and \(GAD\), \(gab\) and \(GBA\), \(gbc\) and \(GCB\) are similar in pairs, so we have
\[\begin{aligned}gd:ga&=GA:GD,\\ ga:gb&=GB:GA,\\ gb:gc&=GC:GB,\end{aligned}\]
and hence
\[gd:gc=GC:GD.\]
Therefore the triangles \(gcd\) and \(GDC\) are also similar, and \(cd\) is parallel to \(DC\), that is, to the line of action of \(s\). Moreover, the parallelism of \(cd\) and \(DC\), now proved geometrically, was already demonstrated in \Go{en-1.1-s29}{§ 29} by statics, under the same assumptions as here.}. Finally, let \(P\), \(Q\), \(R\) be the given points of application of \(p\), \(q\), \(r\).

Now construct on \(PQ\) a triangle \(PQT\) similar to the triangle \(bda\), that is, to the triangle of the directions of \(p\), \(q\), \(t\). Take its vertex \(T\) on the side of \(PQ\) that makes \(PQT\) lie in the reverse position to the triangle \(pqt\). Likewise, construct on \(RT\) the triangle \(RTS\) similar to the triangle \(rts\), in the reverse position, and we have found \(S\) as the center of \(p\), \(q\), \(r\).

Or draw on \(QR\) the triangle \(QRU\) similar to the triangle \(qru\) and in the reverse position, and on \(PU\) the triangle \(PUS\) similar to the triangle \(pus\) and in the reverse position.

Since both ways must give the same point \(S\), we have the following theorem.

\emph{If \(p\), \(q\), \(r\), \(s\) are the successive sides of a plane quadrilateral, \(t\) the diagonal passing through the intersection of \(p\) with \(s\) and that of \(q\) with \(r\), and \(u\) the other diagonal, then we can add to three arbitrarily chosen points \(P\), \(Q\), \(R\) three others \(S\), \(T\), \(U\) in the same plane, so that the four triangles \(PQT\), \(QRU\), \(RST\), \(SPU\) are similar to the triangles \(pqt\), \(qru\), \(rst\), \(spu\) of the first figure.}

The triangles \(PQT\), etc., may all have the \NFolio{MB3}{180}reverse position of the triangles \(pqt\), etc., as before, or they may all have the direct position. We need only look at the plane of one figure from the other side to change one position into the other straightaway.

We can proceed in the same way with a system of still more forces and arrive at the following general theorem.

\emph{Given a system of \(m\) points in a plane, join every two of them by a straight line. We can assign a point to each of these \(\frac{1}{2}m(m-1)\) straight lines in such a way that each of the \(\frac{1}{6}m(m-1)(m-2)\) triangles whose vertices are three of the original \(m\) points is similar to the triangle whose vertices are the points assigned to the sides of the original triangle. Of the \(\frac{1}{2}m(m-1)\) points, we may choose any \(m-1\) arbitrarily, provided no three or more of their corresponding lines form a closed polygon.}

We find the remaining \(\frac{1}{2}m(m-1)-(m-1)=\frac{1}{2}(m-1)(m-2)\) points by constructing just as many triangles similar to the corresponding triangles in the system of \(m\) points. By the theorem, the remaining \(\frac{1}{6}m(m-1)(m-2)-\frac{1}{2}(m-1)(m-2)=\frac{1}{6}(m-1)(m-2)(m-3)\) triangles of the one figure must then also be similar to the corresponding triangles of the other.

\SecKey{1.1-s122}§ 122. So far we have learned to find, by \Sp{construction}, the center of forces acting in arbitrary directions in a plane. We will now try to find this point by \Sp{calculation}, and in doing so we will also make a few further observations that will be important later.

Let \((X, Y)\), \((X', Y')\), etc., be several forces in a plane, referred to a rectangular coordinate system, that balance one another, and \((x, y)\), \((x', y')\), etc., their points of application. Then equilibrium gives (\Go{en-1.1-s38}{§ 38})
\[\EqKey{en-eq-909-1}\EqKey{en-eq-909-2}\EqKey{en-eq-909-3}\text{(1)}\quad \sum X=0,\qquad \text{(2)}\quad \sum Y=0,\qquad \text{(3)}\quad \sum(xY-yX)=0.\]

Let the body now be displaced, while the forces continue to act on the same points of the body with their directions remaining parallel and with the same intensities. Let the plane of the forces keep its position throughout. Suppose the displacement makes the coordinates of the points of application \(x_1\), \(y_1\) for the first, \(x'_1\), \(y'_1\) for the second, and so on, in the preceding coordinate system, which took no part in the motion. If equilibrium is to \NFolio{MB3}{181}persist now as well, the fourth equation
\[\sum(x_1Y-y_1X)=0\]
must be added to the preceding three.

If the point of the body that initially coincided with the origin of the coordinates now has the coordinates \(a\), \(b\), and if the line of the body that initially coincided with the \(x\)-axis makes an angle \(\alpha\) with it after the displacement, then
\[\begin{aligned}x_1&=a+x\cos\alpha-y\sin\alpha,\\ y_1&=b+x\sin\alpha+y\cos\alpha,\end{aligned}\]
and so on. With these values of \(x_1\), \(y_1\), \(\ldots\), we get
\[\begin{aligned}\sum(x_1Y-y_1X)=a\cdot \sum Y-b\cdot \sum X&+\cos\alpha\cdot \sum(xY-yX)\\ &-\sin\alpha\cdot \sum(xX+yY),\end{aligned}\]
or, using the abbreviations \(A\), \(B\), \(N\) (\Go{en-1.1-s37}{§ 37}) and setting
\[\sum(xX+yY)=h,\]
we get
\[\sum(x_1Y-y_1X)=aB-bA+N\cos\alpha-h\sin\alpha=-h\sin\alpha\]
by \Go{en-eq-909-1}{(1)}, \Go{en-eq-909-2}{(2)}, and \Go{en-eq-909-3}{(3)}. Thus
\[\EqKey{en-eq-911-4}h=0\tag{4}\]
is the equation of condition for the equilibrium to persist.

\SecKey{1.1-s123}§ 123. \Sp{Additions}. \emph{a}) The displacement of the body, as we have assumed it here, is completely determined by \(a\), \(b\), and \(\alpha\). It can accordingly be considered as made up of a \Sp{translation} parallel to the plane of \(x\), \(y\) given by \(a\), \(b\), and a \Sp{rotation} given by \(\alpha\) about an axis normal to that plane.

\emph{b}) Just as \(\sum(xY-yX)\) is the initial moment of the system about the origin of the coordinates, so \(\sum(x_1Y-y_1X)\) is the moment about the same point \Sp{after the displacement}. In initial equilibrium the former moment is zero, and under the same assumption the latter is \(-h\sin\alpha\), which depends only on the angle through which the body has been rotated and is independent of the translation determined by \(a\), \(b\). Thus it is also independent of the axis of rotation, as long as it is perpendicular to the plane of \(x\), \(y\).

\emph{c}) Since \(A\) \NFolio{MB3}{182}and \(B\) are zero both initially and during the subsequent rotation, the system, initially in equilibrium, becomes equivalent to a couple during the rotation (\Go{en-1.1-s39}{§ 39}). Its moment, \(-h\sin\alpha\), therefore has the same magnitude for every point of the plane, just as the moment of a couple does (\Go{en-1.1-s31}{§ 31}).

\emph{d}) The moment after rotation is proportional to the sine of the angle of rotation \(\alpha\) and therefore reaches its greatest magnitude after a rotation through \(90^{\circ}\) or \(270^{\circ}\), when its value is \(\mp h\). On the other hand, it is zero and equilibrium still holds when \(\alpha\) equals a multiple of \(180^{\circ}\), and the body is therefore parallel to its initial position or has been turned halfway around (cf. \Go{en-1.1-s5}{§ 5}, \emph{b}).

Incidentally, we can also see directly that \(-h\) is the value of the moment after a rotation through \(90^{\circ}\). Such a rotation of the system about the origin of the coordinates takes \(x\) to \(-y\) and \(y\) to \(x\), so \(xY-yX\) becomes \(-(xX+yY)\).

\SecKey{1.1-s124}§ 124. Suppose the plane in which the forces \((X, Y)\), \((X', Y')\), \(\ldots\) act also contains a second system of forces that balance one another in the initial position of the body. If after a rotation through \(90^{\circ}\) the moment of this second system equals that of the first, \(-h\), then after a rotation through \(\alpha\) it equals \(-h\sin\alpha\) and thus the second system is always equivalent to the first.

Let the second system consist of only two forces \(P_1\) and \(P_2=-P_1\) whose points of application are \(A_1\) and \(A_2\). Since the position of the coordinate system is arbitrary, we choose it so that at initial equilibrium the point \(A_1\) falls at the origin and the straight line \(A_1A_2\) lies along the \(x\)-axis. Then for the point \(A_2\) we have
\[x=A_1A_2,\quad y=0,\]
and for the force \(P_2\)
\[X=P_2,\quad Y=0,\]
hence
\[h=xX=A_1A_2\cdot P_2,\]
where the direction of \(P_2\) and the initial direction of \(A_1A_2\) must be the same or opposite according as \(h\) is positive or negative.

Thus suppose we have calculated the moment \(h\) for a system of forces in equilibrium in a plane. At two points \(A_1\) and \(A_2\) chosen arbitrarily in the plane, \NFolio{MB3}{183}apply two directly opposed forces \(P_1\) and \(P_2\), each equal to \(\frac{h}{A_1A_2}\), of which \(P_2\) acts on \(A_2\) in the direction \(A_1A_2\) or \(A_2A_1\) according as \(h\) has a positive or negative sign. Thus for positive \(h\) the forces tend to move their points of application farther apart, and for negative values to bring them closer together. Then during the rotation, the couple that these two forces become and the original system itself will always have the same effect. In other words, we have the following result.

\emph{A system of forces that balance one another in a plane becomes equivalent to a couple when the plane rotates in itself. Like the forces of the system, the forces of the couple can be taken to continue to act on the same two points of the plane, their directions staying parallel and their strength remaining unchanged. The two points themselves, or alternatively one point and the force directed at it, can be chosen at will.}

If the system is initially reducible to a couple and out of equilibrium, only the first two of equations \Go{en-eq-909-1}{1)}, \Go{en-eq-909-2}{2)}, \Go{en-eq-909-3}{3)} hold. Thus
\[\sum(x_1Y-y_1X)=N\cos\alpha-h\sin\alpha\]
and if we set
\[\sum(x_1Y-y_1X)=0\]
we get
\[\operatorname{tang}\alpha=\frac{N}{h}.\]
That is, the moment of the system vanishes after a rotation whose angle \(\alpha\) is determined by the last equation and therefore has two values differing by \(180^{\circ}\).

\emph{Thus, if a system of forces in a plane is equivalent to a couple, there are two opposite positions during rotation of the plane in itself in which equilibrium holds. Like the preceding system, a system of this kind must therefore be equivalent during rotation to a couple whose forces act on two points of the plane chosen at will, with their directions remaining parallel.}

\SecKey{1.1-s125}§ 125. Finally, if a system in a plane can be brought into equilibrium by a single force \((X_1, Y_1)\), the point of application \((x_1, y_1)\) of this force on its line of action can always be chosen so that equilibrium persists during rotation as well. For when the force \((X_1, Y_1)\) is added to the forces \NFolio{MB3}{184}of the system, the four equations \Go{en-eq-909-1}{(1)}, \Go{en-eq-909-2}{(2)}, \Go{en-eq-909-3}{(3)}, \Go{en-eq-911-4}{(4)} (\Go{en-1.1-s122}{§ 122}) that govern the persistence of equilibrium under rotation give
\[\begin{array}{ll}X_1+A=0,&x_1Y_1-y_1X_1+N=0,\\ Y_1+B=0,&x_1X_1+y_1Y_1+h=0.\end{array}\]

Eliminating \(X_1\) and \(Y_1\) gives
\[Bx_1-Ay_1=N,\quad Ax_1+By_1=h\]
and from this we further get
\[x_1=\frac{Ah+BN}{A^{2}+B^{2}},\quad y_1=\frac{Bh-AN}{A^{2}+B^{2}}.\]

\emph{A system reducible to a single force \((-X_1, -Y_1)\) therefore remains equivalent to this force during the rotation, and the line of action of this force continues to meet the point of the plane determined by the coordinates \(x_1\), \(y_1\) we have just found, the center of the system.}

In the special case where the forces have parallel directions, \(\varphi\) denotes the angle these directions make with the \(x\)-axis, and \(P\), \(P'\), \(\ldots\) express the intensities of the forces, we have
\[\begin{array}{ll}A=\cos\varphi\cdot \sum P,&N=\sin\varphi\cdot \sum xP-\cos\varphi\cdot \sum yP,\\[9pt] B=\sin\varphi\cdot \sum P,&h=\cos\varphi\cdot \sum xP+\sin\varphi\cdot \sum yP.\end{array}\]

Substituting these values in the expressions above for \(x_1\) and \(y_1\) and simplifying gives
\[x_1=\frac{\sum xP}{\sum P},\quad y_1=\frac{\sum yP}{\sum P},\]
the values already found in \Go{en-1.1-s108}{§ 108} for the coordinates of the center of parallel forces.

\ShortRule
\NFolio{MB3}{185}\Head{\HeadMark{1.1-h929}{Chapter Eight. On Axes of Equilibrium}Chapter Eight.\NL On Axes of Equilibrium.}
\SecKey{1.1-s126}§ 126. We will now extend our investigations in the seventh chapter of systems of parallel forces and of forces acting in a plane to systems of forces in space in general. To this end, let us first ask the following question.

\emph{Forces act in arbitrary directions on a freely movable rigid body and balance one another. Under what conditions does this equilibrium persist when the body changes its position and the forces continue to act on their original points of application parallel to their original directions?}

The answer to this question, which we will give in the next few sections, will form the basis of all the remaining investigations on this subject.

\SecKey{1.1-s127}§ 127. In a rectangular coordinate system whose axes have a fixed position in space, let \((X, Y, Z)\), \((X', Y', Z')\), \(\ldots\) be the forces acting on the body and \((x, y, z)\), \((x', y', z')\), \(\ldots\) their points of application before the displacement of the body. Since the forces are to balance one another (\Go{en-1.1-s66}{§ 66}), we have
\[\EqKey{en-eq-933-1}\EqKey{en-eq-933-2}\text{(1)}\quad \left\{\begin{aligned}\sum X&=0,\\ \sum Y&=0,\\ \sum Z&=0,\end{aligned}\right.\qquad \text{(2)}\quad \left\{\begin{aligned}\sum(yZ-zY)&=0,\\ \sum(zX-xZ)&=0,\\ \sum(xY-yX)&=0.\end{aligned}\right.\]

Imagine a second system of three coordinate axes intersecting at right angles and rigidly attached to the movable body. The coordinates of the points of application in this system therefore stay the same as the body moves. Let this second system initially coincide with the first, so that the coordinates of the points of application are then equal in both systems. The subsequent displacement of the body will now be fully determined if we give the resulting \NFolio{MB3}{186}change in the position of the second system relative to the first.

Let \((a, b, c)\) therefore be the origin of the second system relative to the first after displacement, and let the cosines of the angles with the axes of \(x\), \(y\), \(z\) in the first system that
\[\begin{array}{cccccccl}\text{the}&\text{axis}&\text{of}&x&\text{in}&\text{the second system}&\text{makes,}&=\alpha,\ \beta,\ \gamma,\\ \text{-}&\text{-}&\text{-}&y&\text{-}&\text{-}&\text{-}&=\alpha',\ \beta',\ \gamma',\\ \text{-}&\text{-}&\text{-}&z&\text{-}&\text{-}&\text{-}&=\alpha'',\ \beta'',\ \gamma''.\end{array}\]

Then if we denote the changed coordinates of the points of application in the first system by \(x_1\), \(y_1\), \(z_1\) for the first, \(x'_1\), \(y'_1\), \(z'_1\) for the second, and so on, we have
\[\begin{aligned}x_1&=a+\alpha x+\alpha'y+\alpha''z,\\ y_1&=b+\beta x+\beta'y+\beta''z,\\ z_1&=c+\gamma x+\gamma'y+\gamma''z,\\ x'_1&=a+\alpha x'+\alpha'y'+\alpha''z',\end{aligned}\]
and so on, and so on.

Now equilibrium is still to hold between the forces after displacement, their directions having remained parallel. Thus, besides the six equations \Go{en-eq-933-1}{(1)} and \Go{en-eq-933-2}{(2)} above, the following three
\[\EqKey{en-eq-937-3}\left\{\begin{aligned}\sum(y_1Z-z_1Y)&=0,\\ \sum(z_1X-x_1Z)&=0,\\ \sum(x_1Y-y_1X)&=0,\end{aligned}\right.\tag{3}\]
must also hold.

But if we substitute for \(x_1\), \(y_1\), \(z_1\) their values in terms of \(x\), \(y\), \(z\), we get
\[\begin{aligned}y_1Z-z_1Y=bZ&+\beta xZ+\beta'yZ+\beta''zZ\\ -cY&-\gamma xY-\gamma'yY-\gamma''zY.\end{aligned}\]

So if for brevity and in view of \Go{en-eq-933-2}{(2)} we set
\[\EqKey{en-eq-939-4}\left\{\begin{array}{ll}\sum yZ=\sum zY=F,&\sum xX=l,\\[9pt] \sum zX=\sum xZ=G,&\sum yY=m,\\[9pt] \sum xY=\sum yX=H,&\sum zZ=n,\end{array}\right.\tag{4}\]
and note that by \Go{en-eq-933-1}{(1)}, \(\sum X=0\), etc., the first of equations \Go{en-eq-937-3}{(3)} becomes
\[\EqKey{en-eq-939-5}\left\{\begin{array}{l}(\beta'-\gamma'')F+\beta G-\gamma H-\gamma'm+\beta''n=0;\\ \text{and likewise we get}\\ (\gamma''-\alpha)G+\gamma'H-\alpha'F-\alpha''n+\gamma l=0,\\ (\alpha-\beta')H+\alpha''F-\beta''G-\beta l+\alpha'm=0\end{array}\right.\tag{5}\]
from the other two equations \Go{en-eq-937-3}{(3)}.

\NFolio{MB3}{187}But these equations \Go{en-eq-939-5}{(5)}, which are identical to \Go{en-eq-937-3}{(3)}, can be replaced by three far simpler ones that follow from them. To this end, first recall the well-known relations
\[\text{(A)}\quad \left\{\begin{aligned}\alpha'\alpha''+\beta'\beta''+\gamma'\gamma''&=0,\\ \alpha''\alpha+\beta''\beta+\gamma''\gamma&=0,\\ \alpha\alpha'+\beta\beta'+\gamma\gamma'&=0,\end{aligned}\right.\qquad \text{(B)}\quad \left\{\begin{aligned}\beta\gamma+\beta'\gamma'+\beta''\gamma''&=0,\\ \gamma\alpha+\gamma'\alpha'+\gamma''\alpha''&=0,\\ \alpha\beta+\alpha'\beta'+\alpha''\beta''&=0,\end{aligned}\right.\]
\[\left\{\begin{array}{ll}\alpha^{2}+\alpha'^{2}+\alpha''^{2}=1,&\alpha^{2}+\beta^{2}+\gamma^{2}=1,\\ \beta^{2}+\beta'^{2}+\beta''^{2}=1,&\alpha'^{2}+\beta'^{2}+\gamma'^{2}=1,\\ \gamma^{2}+\gamma'^{2}+\gamma''^{2}=1,&\alpha''^{2}+\beta''^{2}+\gamma''^{2}=1,\end{array}\right.\tag{C}\]
and those that follow from them
\[\left\{\begin{array}{lll}\beta'\gamma''-\beta''\gamma'=\alpha,&\gamma'\alpha''-\gamma''\alpha'=\beta,&\alpha'\beta''-\alpha''\beta'=\gamma,\\ \beta''\gamma-\beta\gamma''=\alpha',&\gamma''\alpha-\gamma\alpha''=\beta',&\alpha''\beta-\alpha\beta''=\gamma',\\ \beta\gamma'-\beta'\gamma=\alpha'',&\gamma\alpha'-\gamma'\alpha=\beta'',&\alpha\beta'-\alpha'\beta=\gamma'',\end{array}\right.\FnM{en8}.\tag{D}\]\par\nobreak \FnT{en8}{To derive these last, less frequently encountered relations (\emph{D}) from the preceding ones, imagine that in relations (\emph{D}) we write on the right of the equals signs in place of \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\ldots\) the temporary abbreviations \(a\), \(b\), \(c\), \(a'\), \(\ldots\) for \(\beta'\gamma''-\beta''\gamma'\), etc. The proof that \(a=\alpha\), \(b=\beta\), \(\ldots\), \(c''=\gamma''\), which still remains to be given, is as follows. \NPar The second and third of equations (\emph{A}) give
\[\alpha:\beta:\gamma=\beta'\gamma''-\beta''\gamma':\gamma'\alpha''-\gamma''\alpha':\alpha'\beta''-\alpha''\beta'\]
that is,
\[\alpha:\beta:\gamma=a:b:c.\]
Similarly, the second and third of equations (\emph{B}) give
\[\alpha:\alpha':\alpha''=a:a':a''.\]
Considering the other pairings of equations in (\emph{A}) and in (\emph{B}) in the same way, we easily see that the nine quantities \(a\), \(b\), \(\ldots\), \(c''\) are proportional to the nine cosines \(\alpha\), \(\beta\), \(\ldots\), \(\gamma''\). Let us therefore set
\[a=m\alpha,\quad b=m\beta,\quad \ldots,\quad c''=m\gamma''\]
where \(m\) is a number that is the same in all these equations. To determine it, take, say, the last three equations of (\emph{D}),
\[\beta\gamma'-\beta'\gamma=m\alpha'',\quad \gamma\alpha'-\gamma'\alpha=m\beta'',\quad \alpha\beta'-\alpha'\beta=m\gamma''\]
and add their squares. A simple rearrangement gives
\[(\alpha^{2}+\beta^{2}+\gamma^{2})(\alpha'^{2}+\beta'^{2}+\gamma'^{2})-(\alpha\alpha'+\beta\beta'+\gamma\gamma')^{2}=m^{2}(\alpha''^{2}+\beta''^{2}+\gamma''^{2})\]
an equation that reduces by equations (\emph{C}) and the third of (\emph{A}) to
\[1=m^{2}\]
so either \(m=+1\) always or \(m=-1\) always. \NPar The choice between these two values of \(m\) is settled by the fact that the two systems of axes whose relative position is determined by \(\alpha\), \(\beta\), \(\ldots\), \(\gamma''\) are to coincide initially, with the positive axes of \(x\), \(y\), \(z\) of the one coinciding with the corresponding positive axes of the other. When the two systems coincide, however, we obviously have
\[\alpha=\beta'=\gamma''=1\]
and each of the other six cosines is zero. Substituting these values of \(\alpha\), \(\ldots\), \(\gamma''\) in the first of equations (\emph{D}),
\[\beta'\gamma''-\beta''\gamma'=m\alpha\]
gives
\[m=+1.\]
Equations (\emph{D}) are therefore correct as written above. \NPar If one system of axes were so placed relative to the other that the two could not be brought into coincidence, but instead, for example, the positive axes of \(z\) pointed in opposite directions when the positive axes of \(x\) and \(y\) of the one coincided with the positive axes of \(x\) and \(y\) of the other, we would have to take \(m=-1\), as we can show in the same way.}

\NFolio{MB3}{188}Now eliminate \(l\) from the last two equations of \Go{en-eq-939-5}{(5)} by multiplying them by \(\beta\) and \(\gamma\), respectively, and adding. Using relations (\emph{D}), we get
\[(\alpha''\gamma-\alpha'\beta)F-(\alpha\beta+\alpha')G+(\alpha\gamma+\alpha'')H+\alpha'\gamma m-\alpha''\beta n=0.\]

The coefficient of \(F\) in this equation, by (\emph{D}),
\[=\gamma''\alpha-\beta'-\alpha\beta'+\gamma''=(1+\alpha)(\gamma''-\beta').\]

If we therefore multiply the first of equations \Go{en-eq-939-5}{(5)} by \(1+\alpha\) and add it to the last equation we found, \(F\) drops out, and after simplifying with (\emph{D}) we get
\[(\beta-\alpha')G+(\alpha''-\gamma)H+(\beta''-\gamma')(m+n)=0.\]
In the same way we find
\[\begin{aligned}(\gamma'-\beta'')H+(\beta-\alpha')F+(\gamma-\alpha'')(n+l)&=0,\\ (\alpha''-\gamma)F+(\gamma'-\beta'')G+(\alpha'-\beta)(l+m)&=0,\end{aligned}\]
by multiplying equations \Go{en-eq-939-5}{(5)} by \(\alpha'\), \(1+\beta'\), \(\gamma'\) the first time and by \(\alpha''\), \(\beta''\), \(1+\gamma''\) the second time, and then adding in each case.

Now set, for brevity,
\[\EqKey{en-eq-944-6}\gamma'-\beta''=\varphi\cdot \tau,\quad \alpha''-\gamma=\chi\cdot \tau,\quad \beta-\alpha'=\psi\cdot \tau\tag{6}\]
\[\EqKey{en-eq-944-7}\left\{\begin{aligned}m+n&=\sum(yY+zZ)=f,\\ n+l&=\sum(zZ+xX)=g,\\ l+m&=\sum(xX+yY)=h,\end{aligned}\right.\tag{7}\]
and the three equations we have just found become
\[\EqKey{en-eq-944-8}\left\{\begin{aligned}\psi G+\chi H&=\varphi f,\\ \varphi H+\psi F&=\chi g,\\ \chi F+\varphi G&=\psi h.\end{aligned}\right.\tag{8}\]

\NFolio{MB3}{189}These, then, are the equations that can take the place of \Go{en-eq-939-5}{(5)} or \Go{en-eq-937-3}{(3)}, and hence are the conditions under which equilibrium continues after the displacement of the body. By \Go{en-eq-939-4}{(4)} and \Go{en-eq-944-7}{(7)}, the directions and intensities of the forces that balance one another and the initial coordinates of their points of application give \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) in these equations. By \Go{en-eq-944-6}{(6)}, the ratios between \(\varphi\), \(\chi\), \(\psi\) are determined by the position of the body after displacement relative to its initial position.

\SecKey{1.1-s128}§ 128. The proportional quantities \(\varphi\), \(\chi\), \(\psi\) have an especially remarkable meaning here. For if we multiply equations \Go{en-eq-944-6}{(6)} by \(\alpha\), \(\beta\), \(\gamma\), respectively, and then add them, we get, using (\emph{D}) again,
\[\alpha\varphi\tau+\beta\chi\tau+\gamma\psi\tau=\gamma'-\beta''=\varphi\tau,\]
that is,
\[\EqKey{en-eq-946-9}\left\{\begin{array}{l}\alpha\varphi+\beta\chi+\gamma\psi=\varphi,\\ \text{and similarly}\\ \alpha'\varphi+\beta'\chi+\gamma'\psi=\chi,\\ \alpha''\varphi+\beta''\chi+\gamma''\psi=\psi.\end{array}\right.\tag{9}\]

Now choose the quantity \(\tau\), which we have so far been free to take arbitrarily in \Go{en-eq-944-6}{(6)}, so that
\[\EqKey{en-eq-947-10}\tau^{2}=(\gamma'-\beta'')^{2}+(\alpha''-\gamma)^{2}+(\beta-\alpha')^{2}.\tag{10}\]

This gives
\[\EqKey{en-eq-948-11}\varphi^{2}+\chi^{2}+\psi^{2}=1\tag{11}\]
and we can now view \(\varphi\), \(\chi\), \(\psi\) as the cosines of the three angles that a straight line \(p\) makes with the three axes of the first coordinate system. Since \(\alpha\), \(\beta\), \(\gamma\) are the cosines of the angles that the \(x\)-axis of the second system makes with the three axes of the first, \(\alpha\varphi+\beta\chi+\gamma\psi\) is the cosine of the angle that the straight line \(p\) makes with the \(x\)-axis of the second system. But the first equation in \Go{en-eq-946-9}{(9)} makes this cosine equal to \(\varphi\). That is, the straight line \(p\) makes the same angle with the \(x\)-axis of the second system as with the \(x\)-axis of the first. Likewise, the second equation of \Go{en-eq-946-9}{(9)} shows that \(p\) makes the same angle with the \(y\)-axes of the two systems, and the third that \(p\) makes the same angle with their \(z\)-axes.

Thus if we assume that the two systems have a common origin, there is always a straight line \(p\) determined by \(\varphi\), \(\chi\), \(\psi\), \NFolio{MB3}{190}passing through that origin and having the same position relative to both systems\Fn{\Sp{Euler} discovered this remarkable theorem. See his paper \emph{Formulae generales pro translatione quacunque corporum rigidorum} in \emph{Nov. Comment. Petrop. Tom.} XX, where the theorem is proved very simply by a geometric construction.}.

\SecKey{1.1-s129}§ 129. Imagine a sphere of arbitrary radius drawn about the common origin of the two systems. Let the \(x\)-, \(y\)-, \(z\)-axes of the first and second systems meet it at \(A_1\), \(B_1\), \(C_1\), respectively, and \(p\) meet it at \(P\) (cf. \Go{en-fig-MB3_190.41}{Fig. 41}). Then, by what we have proved, the arcs satisfy
\[PA_1=PA,\quad PB_1=PB,\quad PC_1=PC\]
and the spherical triangles \(B_1PC_1\), \(C_1PA_1\), \(A_1PB_1\) are therefore equal and similar to the triangles \(BPC\), \(CPA\), \(APB\), respectively. It follows readily that the three angles \(A_1PA\), \(B_1PB\), \(C_1PC\) are equal to one another, and that we can therefore bring one system into coincidence with the other simply by rotating it about the straight line \(p\) through an angle \(A_1PA=B_1PB=C_1PC\).

\Figs{\OneFig{MB3_190.41}{41}}
We must also be able to express the size of this angle in terms of \(\alpha\), \(\ldots\), \(\gamma''\). Indeed, the spherical triangle \(A_1PA\) gives
\[\cos A_1A=\cos PA_1\cdot \cos PA+\sin PA_1\cdot \sin PA\cdot \cos A_1PA.\]
Denote the cosine of \(A_1PA=B_1PB=C_1PC\) by \(\sigma\). Then since
\[\cos A_1A=\alpha,\quad \cos PA_1=\cos PA=\varphi,\]
we have
\[\EqKey{en-eq-952-12}\alpha=\varphi^{2}+(1-\varphi^{2})\sigma.\tag{12}\]
It remains only to use \Go{en-eq-944-6}{(6)} and \Go{en-eq-947-10}{(10)} to express \(\varphi\) in terms of \(\alpha\), \(\ldots\), \(\gamma''\). But to get a symmetric expression for \(\sigma\), work out its value in the same way using the triangles \(B_1PB\), \(C_1PC\). This gives
\[\left\{\begin{aligned}\beta'&=\chi^{2}+(1-\chi^{2})\sigma,\\ \gamma''&=\psi^{2}+(1-\psi^{2})\sigma;\end{aligned}\right.\tag{12}\]
so adding these two equations to the preceding one and using \Go{en-eq-948-11}{(11)} gives
\[\EqKey{en-eq-952-13}\alpha+\beta'+\gamma''=1+2\sigma.\tag{13}\]
\NFolio{MB3}{191}The value of \(\sigma\) is related in a very simple way to the auxiliary quantity \(\tau\). For by equations (\emph{C}),
\[\gamma'^{2}+\beta''^{2}=1+\alpha^{2}-\beta'^{2}-\gamma''^{2}\]
and by (\emph{D}),
\[-2\gamma'\beta''=2\alpha-2\beta'\gamma''.\]

This gives
\[(\gamma'-\beta'')^{2}=(1+\alpha+\beta'+\gamma'')(1+\alpha-\beta'-\gamma'')=4(1+\sigma)(\alpha-\sigma)\]
and likewise
\[\begin{aligned}(\alpha''-\gamma)^{2}&=4(1+\sigma)(\beta'-\sigma),\\ (\beta-\alpha')^{2}&=4(1+\sigma)(\gamma''-\sigma).\end{aligned}\]
Consequently, by \Go{en-eq-947-10}{(10)} and \Go{en-eq-952-13}{(13)}, we have
\[\tau^{2}=4(1+\sigma)(1-\sigma)=4\sin A_1PA^{2}.\tag{14}\]

\emph{Thus, just as \(\varphi\), \(\chi\), \(\psi\) are the cosines of the angles that the axis of rotation makes with the coordinate axes, \(\frac{1}{2}\tau\) is the sine of the angle of the rotation itself}\Fn{Conversely, using the nine equations \Go{en-eq-944-6}{(6)}, \Go{en-eq-946-9}{(9)}, and \Go{en-eq-952-12}{(12)}, we can express all nine cosines \(\alpha\), \(\ldots\), \(\gamma''\) used to transform the coordinates from either system to the other in terms of \(\sigma\), or \(\tau=2\sqrt{1-\sigma^{2}}\), and \(\varphi\), \(\chi\), \(\psi\). Equations \Go{en-eq-952-12}{(12)} immediately give the values of \(\alpha\), \(\beta'\), \(\gamma''\). A short calculation gives the remaining values
\[\begin{array}{ll}\beta''=(1-\sigma)\chi\psi-\frac{1}{2}\tau\varphi,&\gamma'=(1-\sigma)\chi\psi+\frac{1}{2}\tau\varphi,\\[7pt] \gamma=(1-\sigma)\psi\varphi-\frac{1}{2}\tau\chi,&\alpha''=(1-\sigma)\psi\varphi+\frac{1}{2}\tau\chi,\\[7pt] \alpha'=(1-\sigma)\varphi\chi-\frac{1}{2}\tau\psi,&\beta=(1-\sigma)\varphi\chi+\frac{1}{2}\tau\psi.\end{array}\]
\NPar These formulas, too, were found by \Sp{Euler}, \emph{Nov. Comment. Petrop. Tom.} XX, \emph{Nova methodus motum corporum rigidorum determinandi}, § 22. Cf. \Sp{Jacobi}, \emph{Euleri formulae de transformatione coordinatorum}\Qm{5}, Crelle's Journal, vol. 2, p. 188, and \Sp{Grunert}, \emph{Ueber die Verwandlung der Coordinaten im Raume}\Qm{6}, Crelle's Journal, vol. 8, p. 153.}\Qt{5}{``Euler's formulas for the transformation of coordinates''}\Qt{6}{``On the transformation of coordinates in space''}.

\SecKey{1.1-s130}§ 130. To bring the body from its initial position into the later one determined by \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\ldots\), \(\gamma''\), we can also first translate it until the point of the body at the origin of the first coordinate system, which is fixed in space, comes to \((a, b, c)\) relative to that system. Then we rotate the body about that point until the coordinate axes take the directions determined by \(\alpha\), \(\beta\), \(\ldots\), \(\gamma''\). As we have just seen, we can always do this by rotating the body about an axis passing through that point, in the direction determined by \(\varphi\), \(\chi\), \(\psi\), through an angle whose \NFolio{MB3}{192}sine is \(\frac{1}{2}\tau\). Any displacement of a body can therefore be considered as made up of a translation and a rotation about a certain axis. Translation, however, leaves the initial equilibrium undisturbed. For the coordinates \(a\), \(b\), \(c\) have dropped out of the equations of condition \Go{en-eq-939-5}{(5)} or \Go{en-eq-944-8}{(8)} for the persistence of equilibrium, as we can already see from the fact that each force is to continue acting on the same point of the body parallel to its initial direction. In asking whether equilibrium persists, then, we need only consider the values of \(\alpha\), \(\ldots\), \(\gamma''\), or the angles that the coordinate axes in their new position make with the axes in their old position. And by equations \Go{en-eq-944-8}{(8)}, we need only what these angles tell us about the axis of rotation.

Thus, given two nonparallel positions of the body in each of which equilibrium holds, we can find countless other positions that do the same. Attach a rectangular coordinate system rigidly to the body and compare the two positions of the coordinate system in the two different positions of the body. This gives the values of \(\alpha\), \(\ldots\), \(\gamma''\) and, by \Go{en-eq-947-10}{(10)} and \Go{en-eq-944-6}{(6)}, the values of \(\tau\), \(\varphi\), \(\chi\), \(\psi\). Since there is equilibrium, the last three satisfy the three necessary equations of condition \Go{en-eq-944-8}{(8)}. Since these equations are also sufficient, equilibrium will still hold if we keep \(\varphi\), \(\chi\), \(\psi\) and choose a different \(\tau\) at will. In other words, we have the following result.

\emph{Given two nonparallel positions of a body, a direction can always be found such that we can bring the body from one position into a position parallel to the other by rotating it about an axis parallel to that direction. And if the body is in equilibrium in each of those two positions, it is also in equilibrium in any third position to which it is brought by further rotation about that axis and by translation.}

One case we must still mention separately is when all three of the equalities
\[\gamma'=\beta'',\quad \alpha''=\gamma,\quad \beta=\alpha'\]
hold. Formulas \Go{en-eq-944-6}{(6)} then leave the ratios between \(\varphi\), \(\chi\), \(\psi\) undetermined. The quantity \(\tau\), or twice the sine of the angle of rotation, becomes zero, and so the angle itself is zero or \(180^{\circ}\). In the first case, the two \NFolio{MB3}{193}positions of the body are at least parallel, if they are not identical. In the second case, there has indeed been a rotation, and the values of \(\varphi\), \(\chi\), \(\psi\) can be determined by formulas \Go{en-eq-952-12}{(12)}, since \(\sigma\), the cosine of the angle of rotation, becomes \(-1\), giving
\[\varphi^{2}=\frac{1}{2}(1+\alpha),\quad \chi^{2}=\frac{1}{2}(1+\beta'),\quad \psi^{2}=\frac{1}{2}(1+\gamma'').\]
But since \(\tau\) is no longer undetermined in formulas \Go{en-eq-944-6}{(6)}, the initial equilibrium and the equilibrium after a rotation through \(180^{\circ}\) do not imply equilibrium after a rotation about the same axis through any other angle.

\SecKey{1.1-s131}§ 131. If the equilibrium between several forces acting on a body persists when the body is rotated about a certain axis, we will call that axis \Sp{an axis of equilibrium}. For a freely movable body, the only kind we have considered so far, any axis parallel to such an axis is also an axis of equilibrium, since its position is determined solely by the angles it makes with the coordinate axes. For brevity, however, we will speak of this system of parallel axes as if it were a single axis, and understand any one we name to include the others parallel to it.

A system of forces in equilibrium on a freely movable body need not have an axis of equilibrium. For the second and third of equations \Go{en-eq-944-8}{(8)} give
\[\EqKey{en-eq-960-15}\varphi:\chi:\psi=gh-F^{2}:FG+Hh:HF+Gg\tag{15}\]
and substituting these proportional values of \(\varphi\), \(\chi\), \(\psi\) in the first of those equations gives
\[\EqKey{en-eq-960-16}2FGH+F^{2}f+G^{2}g+H^{2}h-fgh=0.\tag{16}\]

This is therefore the equation of condition for an axis of equilibrium to exist. When it holds, we find the ratios between \(\varphi\), \(\chi\), \(\psi\) from \Go{en-eq-960-15}{(15)}, and thus the angles that the axis of equilibrium makes with the coordinate axes.

\SecKey{1.1-s132}§ 132. For a system of forces in equilibrium to have an axis of equilibrium in a direction given by \(\varphi\), \(\chi\), \(\psi\), all three equations \Go{en-eq-944-8}{(8)} must hold individually.

Suppose, for example, that we require the \(z\)-axis to be an axis of equilibrium. \NFolio{MB3}{194}Then \(\varphi\) and \(\chi\) are zero and the three equations reduce to
\[G=0,\quad F=0,\quad h=0,\]
that is,
\[\sum xZ=0,\quad \sum yZ=0,\quad \sum(xX+yY)=0.\]

The first two of these equations, together with the equation \(\sum Z=0\) necessary for initial equilibrium, show (addition to \Go{en-1.1-s73}{§ 73}) that if each force is resolved at its point of application into two forces, one parallel to the plane of \(x\), \(y\) and one parallel to the \(z\)-axis, the forces parallel to the \(z\)-axis must be in equilibrium by themselves. The third equation, together with the equations
\[\sum X=0,\quad \sum Y=0,\quad \sum(xY-yX)=0\]
indicates (\Go{en-1.1-s122}{§ 122}) that if the forces are projected onto the plane of \(x\), \(y\), the equilibrium between these projections must persist when the body rotates about the \(z\)-axis, a rotation that turns the plane of \(x\), \(y\) in itself. We can therefore also state the result as follows.

\emph{For equilibrium to persist when the body on which the forces act is rotated about an axis, it is necessary and sufficient, first, that the projections of the forces onto lines drawn through their points of application parallel to the axis be in equilibrium by themselves and, second, that the equilibrium between the projections of the forces onto a plane intersecting the axis at right angles persist during rotation.}

\SecKey{1.1-s133}§ 133. We can also demonstrate quite vividly \Sp{by construction} that these are the only two conditions necessary for equilibrium to persist, without resorting to the preceding calculation.

\Figs{\OneFig{MB3_194.42_a}{42, a}}
Let \(AB\) (cf. \Go{en-fig-MB3_194.42_a}{Fig. 42}, \emph{a}) be the axis of rotation, which we imagine as vertical, and \(MN\) a plane normal to it and therefore horizontal. Let \(PQ\) be one of the forces of the system and \(P\) its point of application. Likewise, whenever a force is represented in what follows \NFolio{MB3}{195}by a straight line, let the first letter in the designation of the line always denote the point of application.

Let \(TU\) be the orthogonal projection of \(PQ\) onto \(MN\) and \(PR\), \(QS\) two perpendiculars from \(P\), \(Q\) onto \(QU\), \(PT\). Extend \(UT\) to \(O\) so that \(TO=UT\). Then, even under an arbitrary displacement of the body, the force \(PQ\) is equivalent to the forces \(PR\), \(PS\), \(TU\), \(TO\) applied at the points \(P\), \(T\) of the body, that is, to the forces \(TU\), \(PS\) and the couple \(PR\), \(TO\).

Proceed in the same way with each of the remaining forces of the system, thus resolving it into three other systems. There is a system \(H\) whose forces \(TU\), \(\ldots\) lie in the horizontal plane \(MN\), a system \(V\) of vertical forces \(PS\), \(\ldots\), and a system \(W\) consisting of couples \(PR\), \(TO\), \(\ldots\) in vertical planes. Now \(H\), \(V\), \(W\) are to be in equilibrium together. The single horizontal force or horizontal couple to which \(H\) might reduce cannot balance the single vertical force or vertical couple to which \(V\) and \(W\) together might reduce. Thus \(H\) by itself and \(V\) and \(W\) together must be in equilibrium separately. Hence either \(V\) and \(W\) are each in equilibrium separately, or \(V\) must reduce to a couple equal and opposite to \(W\).

Now imagine the body rotated about the axis \(AB\) through an arbitrary angle, while the forces \(PQ\), \(\ldots\) continue to act on the points \(P\), \(\ldots\), or, what amounts to the same thing, the forces \(TU\), \(PS\), \(PR\) and \(TO\), etc., continue to act on the points \(P\) and \(T\), etc., of the body, parallel to their initial directions. The forces of \(H\) stay in the horizontal plane \(MN\), the forces of \(V\) stay vertical, and the planes of the couples of \(W\) stay vertical as well. Since \(H\), \(V\), \(W\) are still to be in equilibrium, \(H\) must be in equilibrium by itself as before. This gives the second of the above conditions. Namely, when a plane intersecting the axis of rotation at right angles rotates in itself, the projections of the forces onto that plane must remain in equilibrium separately.

Further, as before, the system \(V\) must either be in equilibrium by itself or have as its resultant a couple that balances \(W\). Now during rotation of the body about \(AB\), the forces \(PS\), \(\ldots\), which are parallel to \(AB\) and of which \(V\) is composed, keep the same position relative to the body. Accordingly, depending on whether \(V\) was initially in equilibrium or \NFolio{MB3}{196}reduced to a couple, it will now either still be in equilibrium or be equivalent to a couple with the same moment as the first couple but in a plane making an angle with the plane of the first couple equal to the angle of rotation.

The system \(W\) of couples \(PR\) and \(TO\), etc., behaves differently. The vertical plane of each of these couples remains parallel to itself during rotation, and the effect of each couple therefore stays the same (\Go{en-1.1-s50}{§ 50}). Thus, depending on whether \(W\) was initially in equilibrium or reduced to a couple, it will either still be in equilibrium or be equivalent to the very same couple, which also retains its position.

It follows at once that each of the two systems \(V\) and \(W\) must be in equilibrium by itself. For if they had initially reduced to two couples balancing one another, the couple due to \(V\) would have rotated along with the body while the plane of the other would have remained parallel to itself, destroying the equilibrium. Thus the equilibrium of \(V\), or the equilibrium between the forces of the system as measured along lines parallel to the axis, is the second condition for the persistence of equilibrium, the one stated first above. Since equilibrium of \(W\) necessarily follows from it, no third condition is required.

In this proof we took the angle of rotation to be arbitrary. If it is exactly \(180^{\circ}\), the horizontal forces of the system \(H\) take positions directly opposite to their initial ones relative to the body and are thus in equilibrium now as before. So for equilibrium to persist after a rotation through \(180^{\circ}\), it is only necessary that the system \(V\), or the forces of the system as measured along the axis of rotation, be in equilibrium with one another. Thus if equilibrium persists after a rotation through \(180^{\circ}\), we cannot infer that it persists for any other angle of rotation (end of \Go{en-1.1-s130}{§ 130}).

\SecKey{1.1-s134}§ 134. Just as
\[F=0,\quad G=0,\quad h=0\]
are the conditions under which the \(z\)-axis is an axis of equilibrium, so
\[G=0,\quad H=0,\quad f=0\]
\NFolio{MB3}{197}express the conditions under which the body can be rotated about the \(x\)-axis without disturbing equilibrium. Therefore, if \(F\), \(G\), \(H\), \(f\), \(h\) are all zero, the \(z\)-axis and the \(x\)-axis, all axes parallel to them, and indeed all axes parallel to the plane of \(z\), \(x\) in general are axes of equilibrium. For \(\chi=0\) for each of these axes, and the six equations
\[F=0,\quad G=0,\quad H=0,\quad f=0,\quad h=0,\quad \chi=0\]
satisfy the three equations \Go{en-eq-944-8}{(8)}. Thus if two axes make a right angle with each other and each is an axis of equilibrium, then so is any other axis parallel to the plane of that angle.

To investigate the matter more generally, suppose that two arbitrary nonparallel axes determined by \(\varphi\), \(\chi\), \(\psi\) and \(\varphi'\), \(\chi'\), \(\psi'\) are both axes of equilibrium. Then we must have
\[\EqKey{en-eq-977-8}\left\{\begin{aligned}-\varphi f+\chi H+\psi G&=0,\\ \varphi H-\chi g+\psi F&=0,\\ \varphi G+\chi F-\psi h&=0,\end{aligned}\right.\tag{8}\]
and
\[\EqKey{en-eq-977-8S}\left\{\begin{aligned}-\varphi'f+\chi'H+\psi'G&=0,\\ \varphi'H-\chi'g+\psi'F&=0,\\ \varphi'G+\chi'F-\psi'h&=0.\end{aligned}\right.\tag{8*}\]

If for brevity we set
\[\chi\psi'-\chi'\psi=p,\quad \psi\varphi'-\psi'\varphi=q,\quad \varphi\chi'-\varphi'\chi=r\]
and combine the first equation in \Go{en-eq-977-8}{(8)} with the first in \Go{en-eq-977-8S}{(8*)}, it follows that
\[-f:H:G=p:q:r\]
and likewise, by combining the second and third equations in \Go{en-eq-977-8}{(8)} with the second and third in \Go{en-eq-977-8S}{(8*)},
\[\begin{aligned}H:-g:F&=p:q:r,\\ G:F:-h&=p:q:r.\end{aligned}\]

Eliminating the quantities \(p\), \(q\), \(r\), at most one of which can be zero, since otherwise the two axes of equilibrium would be parallel or identical, we get just the following three mutually independent equations
\[fF+GH=0,\quad gG+HF=0,\quad hH+FG=0.\]

These, then, are the equations of condition under which two axes of equilibrium exist at once. If we use them to eliminate \(f\), \(g\), \(h\) from \Go{en-eq-977-8}{(8)} or \Go{en-eq-977-8S}{(8*)}, we get in each case the same equation, \NFolio{MB3}{198}\[\frac{\varphi}{F}+\frac{\chi}{G}+\frac{\psi}{H}=0,\text{ or }\frac{\varphi'}{F}+\frac{\chi'}{G}+\frac{\psi'}{H}=0,\]
the only relation that \(\varphi\), \(\chi\), \(\psi\) for either axis of equilibrium must now satisfy. This equation is satisfied by the preceding two axes and also by all axes of equilibrium parallel to the plane whose equation is
\[\frac{x}{F}+\frac{y}{G}+\frac{z}{H}=0.\]

\emph{Thus, if a body in equilibrium has two nonparallel axes of equilibrium, then all axes parallel to the same plane as these two axes are also axes of equilibrium.}

It is easy to infer further \emph{that if a body has three axes of equilibrium \(a\), \(b\), \(c\) that are not parallel to one and the same plane, then every fourth axis \(d\) is also an axis of equilibrium.}

For imagine that all the axes pass through one and the same point (\Go{en-1.1-s131}{§ 131}). Let the plane through \(a\) and \(b\) be intersected by the plane through \(c\) and \(d\) along the straight line \(e\), so that \(e\) lies in a plane with \(a\) and \(b\), and likewise \(d\) in a plane with \(c\) and \(e\). Since \(a\) and \(b\) are axes of equilibrium, \(e\) must also be one. And since \(e\) and \(c\) are axes of equilibrium, \(d\) must be one too. We can also express the theorem we have just proved as follows. If a body is in equilibrium, and three different displacements leave it in equilibrium, then in general it remains in equilibrium under any fourth displacement too. Or, to put it still another way,

\emph{If a body is in equilibrium in four different positions, in general it is also in equilibrium in any fifth.}

Furthermore, as we can readily see, each of the six quantities \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) is then individually zero.

\SecKey{1.1-s135}§ 135. A body in equilibrium generally has no axis of equilibrium, since the existence of such an axis requires equation of condition \Go{en-eq-960-16}{(16)} to hold.

\emph{Nonetheless, it is always possible to add two new forces to those that initially balance one another, without disturbing that equilibrium. Like the forces already present, the two new ones act at specified points of the body, their directions staying parallel, \NFolio{MB3}{199}and give the body an axis of equilibrium of a given direction.}

For let \(P_1\) and \(P_2\) be the two new forces, or \((X_1, Y_1, Z_1)\) and \((X_2, Y_2, Z_2)\) when resolved along the three coordinate axes, and let \(A_1\) and \(A_2\), or \((x_1, y_1, z_1)\) and \((x_2, y_2, z_2)\), be their points of application. Since adding these two forces is to leave the initial equilibrium of the body undisturbed, they too must balance one another at the start. Hence we must have (\Go{en-1.1-s66}{§ 66})
\[\begin{gathered}X_1+X_2=0,\quad Y_1+Y_2=0,\quad Z_1+Z_2=0,\\ y_1Z_1+y_2Z_2=z_1Y_1+z_2Y_2,\quad z_1X_1+z_2X_2=x_1Z_1+x_2Z_2,\\ x_1Y_1+x_2Y_2=y_1X_1+y_2X_2,\end{gathered}\]
and if we eliminate \(X_1\), \(Y_1\), \(Z_1\) from this,
\[\begin{gathered}(y_2-y_1)Z_2=(z_2-z_1)Y_2,\quad (z_2-z_1)X_2=(x_2-x_1)Z_2,\\ (x_2-x_1)Y_2=(y_2-y_1)X_2.\end{gathered}\]
Consequently, if we take \(r\) to be the straight line drawn from \(A_1\) to \(A_2\) and \(\lambda\), \(\mu\), \(\nu\) to be the cosines of the angles this straight line makes with the coordinate axes, so that
\[x_2-x_1=r\lambda,\quad y_2-y_1=r\mu,\quad z_2-z_1=r\nu\]
we have
\[X_2:Y_2:Z_2=\lambda:\mu:\nu.\]

Thus \(P_2\) acts along the line \(r\), as already follows from the eighth axiom in \Go{en-1.1-s14}{§ 14}. If we take this force to be positive when it acts in the direction \(A_1A_2\) and so tends to move the point \(A_2\) away from \(A_1\), then we have
\[X_2=P_2\lambda,\quad Y_2=P_2\mu,\quad Z_2=P_2\nu.\]

This gives us seven new quantities at our disposal in our system of forces, \(x_1\), \(y_1\), \(z_1\), \(r\), \(P_2\), and the two ratios between \(\lambda\), \(\mu\), \(\nu\). We can choose these quantities in infinitely many ways so as to satisfy the three equations \Go{en-eq-977-8}{(8)}, in which \(\varphi\), \(\chi\), \(\psi\) are to be taken as given. The calculation, whose result will be especially useful to us in the next chapter, is as follows.

Let \(F'\), \(G'\), \(H'\), \(f'\), \(g'\), \(h'\) be the values that \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) take when we add the forces \(P_1\) and \(P_2\) to the given system. By equations \Go{en-eq-939-4}{(4)}, we have
\[F'=F+y_1Z_1+y_2Z_2=F+(y_2-y_1)Z_2=F+rP_2\mu\nu\]
and if for brevity we further set
\[rP_2=Q\tag{a}\]
\NFolio{MB3}{200}this becomes
\[F'=F+Q\mu\nu.\]
Likewise,
\[G'=G+Q\nu\lambda,\quad H'=H+Q\lambda\mu.\]
Further,
\[f'=f+y_1Y_1+y_2Y_2+z_1Z_1+z_2Z_2=f+(y_2-y_1)Y_2+(z_2-z_1)Z_2\]
that is,
\[f'=f+Q(\mu^{2}+\nu^{2})\]
and similarly
\[g'=g+Q(\nu^{2}+\lambda^{2}),\quad h'=h+Q(\lambda^{2}+\mu^{2}).\]

Now if the system augmented by \(P_1\) and \(P_2\) and determined by \(F'\), \(G'\), \(H'\), \(f'\), \(g'\), \(h'\) is to have an axis of equilibrium given by \(\varphi\), \(\chi\), \(\psi\), then by \Go{en-eq-977-8}{(8)} we must have
\[\begin{aligned}G'\psi+H'\chi-f'\varphi&=0,\\ H'\varphi+F'\psi-g'\chi&=0,\\ F'\chi+G'\varphi-h'\psi&=0.\end{aligned}\]

If we substitute the values found for \(F'\), \(G'\), \(H'\), \(f'\), \(g'\), \(h'\), the first of these equations becomes
\[G\psi+H\chi-f\varphi=Q[\varphi(\mu^{2}+\nu^{2})-\lambda(\mu\chi+\nu\psi)]=Q(\varphi-\varkappa\lambda)\]
when we use the relation
\[\lambda^{2}+\mu^{2}+\nu^{2}=1\tag{b}\]
and set
\[\lambda\varphi+\mu\chi+\nu\psi=\varkappa.\tag{c}\]

In the same way, the other two equations become
\[\begin{aligned}H\varphi+F\psi-g\chi&=Q(\chi-\varkappa\mu),\\ F\chi+G\varphi-h\psi&=Q(\psi-\varkappa\nu).\end{aligned}\]

To shorten these formulas and the calculation that follows still further, write the quantities that can be taken as known as
\[\left\{\begin{aligned}G\psi+H\chi-f\varphi&=D\alpha,\\ H\varphi+F\psi-g\chi&=D\beta,\\ F\chi+G\varphi-h\psi&=D\gamma,\end{aligned}\right.\tag{d}\]
and set
\[\alpha^{2}+\beta^{2}+\gamma^{2}=1.\tag{e}\]
From (\emph{d}) we can find the ratios between \(\alpha\), \(\beta\), \(\gamma\), and from these ratios together with (\emph{e}) we can find these quantities themselves as well as \(D\).

The three equations of condition then become \NFolio{MB3}{201}\[\left\{\begin{aligned}D\alpha&=Q(\varphi-\varkappa\lambda),\\ D\beta&=Q(\chi-\varkappa\mu),\\ D\gamma&=Q(\psi-\varkappa\nu).\end{aligned}\right.\tag{f}\]

We must now try to find the values of the five unknowns \(\lambda\), \(\mu\), \(\nu\), \(\varkappa\), \(Q\) from the five equations (\emph{b}), (\emph{c}), (\emph{f}). To this end, multiply the three equations (\emph{f}) by \(\varphi\), \(\chi\), \(\psi\), respectively, and add. Taking account of \Go{en-eq-948-11}{(11)} and (\emph{c}) gives
\[D(\alpha\varphi+\beta\chi+\gamma\psi)=Q(1-\varkappa^{2}).\]

Likewise, multiply equations (\emph{f}) by \(\lambda\), \(\mu\), \(\nu\) and add, assuming \(D\) is nonzero. Otherwise the three quantities \(G\psi+H\chi-f\varphi\), etc., in (\emph{d}) would be zero, so the system would already have the axis given by \(\varphi\), \(\chi\), \(\psi\) as an axis of equilibrium and we would not need to add any forces for that purpose. Using (\emph{b}) and (\emph{c}) then gives
\[\alpha\lambda+\beta\mu+\gamma\nu=0.\tag{g}\]

Finally, multiply equations (\emph{f}) by \(\alpha\), \(\beta\), \(\gamma\) and add. Taking account of (\emph{e}) and (\emph{g}) gives
\[D=Q(\alpha\varphi+\beta\chi+\gamma\psi).\]

It follows at once that
\[Q=\frac{D}{\alpha\varphi+\beta\chi+\gamma\psi}\tag{h}\]
\[1-\varkappa^{2}=(\alpha\varphi+\beta\chi+\gamma\psi)^{2},\tag{i}\]
or, since
\[1=(\alpha^{2}+\beta^{2}+\gamma^{2})(\varphi^{2}+\chi^{2}+\psi^{2}),\]
we have
\[\varkappa^{2}=(\beta\psi-\gamma\chi)^{2}+(\gamma\varphi-\alpha\psi)^{2}+(\alpha\chi-\beta\varphi)^{2}.\tag{i*}\]

We then find the values of \(\lambda\), \(\mu\), \(\nu\) from (\emph{f}), namely
\[\lambda=\frac{Q\varphi-D\alpha}{Q\varkappa}=\frac{\varphi-\alpha(\alpha\varphi+\beta\chi+\gamma\psi)}{\varkappa},\quad \text{etc.}\tag{k}\]

This solves our problem of adding two new forces to a system of forces balancing one another and given by \(F\), \(G\), \(H\), \(f\), \(g\), \(h\), so that the system acquires an axis of equilibrium in the direction given by \(\varphi\), \(\chi\), \(\psi\).

From \(F\), \(G\), \(H\), \(f\), \(g\), \(h\), \(\varphi\), \(\chi\), \(\psi\) calculate the values of \(D\), \(\alpha\), \(\beta\), \(\gamma\) by formulas (\emph{d}) and (\emph{e}), and from these find the values of \(Q\), \(\varkappa\) and \(\lambda\), \(\mu\), \(\nu\) by formulas (\emph{h}), (\emph{i}) or (\emph{i}*), and (\emph{k}). Now on a straight line parallel to the direction \NFolio{MB3}{202}determined by \(\lambda\), \(\mu\), \(\nu\) take any two points \(A_1\) and \(A_2\) and let two equal forces \(P_1\) and \(P_2\) act on them, respectively, in opposite directions along the straight line. Choose them so that by (\emph{a}), \(A_1A_2\cdot P_2=Q\), and so that \(P_2\) has the direction \(A_1A_2\) or \(A_2A_1\). Thus the forces \(P_1\), \(P_2\) tend to stretch or compress the line \(A_1A_2\) according as \(Q\) is positive or negative. With the addition of these two forces, the system will stay in equilibrium when the body rotates about the axis given by \(\varphi\), \(\chi\), \(\psi\).

\SecKey{1.1-s136}§ 136. \Sp{Additions and Explanations}. \emph{a}) We find only the square of \(\varkappa\) directly. By (\emph{i}*) this square is positive, so there is always a value of \(\varkappa\), and the problem therefore always has a solution. It makes no difference whether we choose the positive or negative sign for \(\varkappa\). For changing the sign of \(\varkappa\) changes the signs of the cosines \(\lambda\), \(\mu\), \(\nu\) as well. A straight line determined by \(-\lambda\), \(-\mu\), \(-\nu\), however, has the same position relative to the coordinate system as one determined by \(\lambda\), \(\mu\), \(\nu\), only with the opposite direction. The choice of which way to take as positive makes no difference to the result.

\emph{b}) A little attention to the formulas of \Go{en-1.1-s135}{§ 135} shows that the two principal quantities needed to solve our problem, the initial position of the line \(A_1A_2\) and the quantity \(Q\), can also be found by a very simple construction from the given quantities \(F\), \(G\), \(H\), \(f\), \(g\), \(h\), \(\varphi\), \(\chi\), \(\psi\).

Represent the three quantities
\[G\psi+H\chi-f\varphi,\quad \text{etc.}\]
in (\emph{d}) by lines, lay them off from the origin of the coordinates on the axes of \(x\), \(y\), \(z\), and complete the figure to a parallelepiped. By formulas (\emph{d}) and (\emph{e}), \(D\) equals the diagonal drawn from the origin in this parallelepiped, and \(\alpha\), \(\beta\), \(\gamma\) are the cosines of the angles that \(D\) makes with the axes of \(x\), \(y\), \(z\). Denote the direction of this diagonal by \(\Delta\) (cf. \Go{en-fig-MB3_202.43}{Fig. 43}), the direction of the axis of equilibrium by \(\Phi\), and the initial direction of \(A_1A_2\) by \(\Lambda\). Now since \(\Phi\) and \(\Lambda\) are determined in just the same way \NFolio{MB3}{203}by \(\varphi\), \(\chi\), \(\psi\) and \(\lambda\), \(\mu\), \(\nu\) as \(\Delta\) is by \(\alpha\), \(\beta\), \(\gamma\), we have
\[\begin{aligned} \varkappa=\lambda\varphi+\mu\chi+\nu\psi&=\cos\Lambda\Phi, \\ \alpha\varphi+\beta\chi+\gamma\psi&=\cos\Delta\Phi, \\ \alpha\lambda+\beta\mu+\gamma\nu&=\cos\Delta\Lambda. \end{aligned}\]

\Figs{\OneFig{MB3_202.43}{43}}
Equations (\emph{g}) and (\emph{i}) thus become
\[\cos\Delta\Lambda=0 \text{ and } \sin\Lambda\Phi^{2}=\cos\Delta\Phi^{2}.\]

Accordingly, suppose that all three lines \(\Delta\), \(\Lambda\), and \(\Phi\) pass through one and the same point. Then \(\Delta\) and \(\Lambda\) intersect at right angles, so equation (\emph{i}) can hold only if \(\Phi\) lies in the same plane as \(\Delta\) and \(\Lambda\).

Given the lines \(\Phi\) and \(\Delta\), we therefore find \(\Lambda\) simply by drawing a perpendicular to \(\Delta\) in the plane determined by \(\Phi\) and \(\Delta\). Now draw lines through the endpoints of the segment \(D\) on \(\Delta\), parallel to \(\Lambda\). By equation (\emph{h}), which now becomes
\[Q=D\cdot \sec\Delta\Phi,\]
the part of \(\Phi\) between these parallel lines is equal to \(Q\).

\emph{c}) As soon as the body begins to rotate about the axis of equilibrium, the forces \(P_1\) and \(P_2\), which initially lie along the line \(A_1A_2\) and balance each other, become a couple. This couple is always in equilibrium with the given forces of the system, so the couple \(-P_1\), \(-P_2\) is equivalent to those forces. We can therefore also express the result we reached above as follows.

\emph{If a body on which several forces balance one another is rotated about an axis, in general the equilibrium ceases and the action of the forces reduces to that of a couple. Like the original forces, we may take the forces of the couple to act at two specified points of the body with unchanged direction and intensity.}

\emph{d}) That equilibrium gives way to the action of a couple when the body is displaced already follows from the first three conditions of equilibrium,
\[\Sigma X=0, \quad \Sigma Y=0, \quad \Sigma Z=0\]
which are independent of the points of application and hence of the displacement, and which also hold when the system reduces to a couple (\Go{en-1.1-s70}{§ 70}). But it follows only from the theory just developed that when the body is rotated about one and the same axis the points of application, direction, \NFolio{MB3}{204}and intensity of the forces of the couple can be taken as constant.

\emph{e}) Of the seven quantities \(x_1\), \(y_1\), \(z_1\), \(r\), \(P_2\), \(\lambda:\mu\), \(\mu:\nu\) needed to determine completely the two additional forces \(P_1\), \(P_2\) and their points of application \(A_1\), \(A_2\), only three, or three quantities depending on the seven, can be given definite values by the three equations of condition for the persistence of equilibrium under rotation about a given axis. In fact, our calculation gave only the value of the product \(rP_2\) and the position of \(r\) relative to the coordinate axes as determined by \(\lambda:\mu\) and \(\mu:\nu\). Four quantities were left arbitrary. We can take them to be the three coordinates \(x_1\), \(y_1\), \(z_1\) of the one point of application \(A_1\) and its distance \(r\) from the other point \(A_2\).

It is easy to see from the nature of the matter itself why these four quantities are arbitrary. Let \(s\) be any line parallel to \(r\) and, just like \(r\), rigidly attached to the body, and let two equal and directly opposite forces \(S_1\) and \(S_2\) act on its endpoints so that \(sS_2=Q\). After the body has been rotated, let the line \(r\), and thus also \(s\), which has remained parallel to it, make the angle \(\delta\) with the forces \(P_1\), \(P_2\), \(S_1\), \(S_2\), which have remained parallel to the initial positions of \(r\) and \(s\). Thus \(P_1\) and \(P_2\) have become a couple of moment
\[rP_2\cdot \sin\delta=Q\cdot \sin\delta\]
and likewise \(S_1\) and \(S_2\) have become a couple of moment
\[sS_2\cdot \sin\delta=Q\cdot \sin\delta.\]
The two couples therefore have equal moments. Since, as we can readily see, they also lie in parallel planes, they have the same effect, and either may be put in place of the other.

\SecKey{1.1-s137}§ 137. A system of forces out of equilibrium can always be brought into equilibrium by adding \Sp{two} new forces if \Sp{one} does not already suffice, and this can be done \Sp{in infinitely many ways}. Above we added two new forces to a system already in equilibrium so that the equilibrium survived the addition and even the subsequent rotation about a given axis. Now for a system of forces out of equilibrium, \NFolio{MB3}{205}we will try to determine the two further forces needed for equilibrium so that the equilibrium persists under rotation about a given axis.

We use the same symbols as before for the original forces and the two to be added, as well as for all their points of application. If we further set
\[\EqKey{en-eq-1017-1}\left\{\begin{gathered} \Sigma X=A, \quad \Sigma yZ=F, \quad \Sigma zY=F', \\ \Sigma Y=B, \quad \Sigma zX=G, \quad \Sigma xZ=G', \\ \Sigma Z=C, \quad \Sigma xY=H, \quad \Sigma yX=H', \\ \Sigma(yY+zZ)=f, \quad \Sigma(zZ+xX)=g, \\ \Sigma(xX+yY)=h \end{gathered}\right., \tag{1}\]
initial equilibrium gives us first the six equations
\[\EqKey{en-eq-1017-2}\left\{\begin{aligned} X_1+X_2+A&=0, \\ Y_1+Y_2+B&=0, \\ Z_1+Z_2+C&=0. \end{aligned}\right. \tag{2}\]
\[\EqKey{en-eq-1017-3}\left\{\begin{aligned} y_1Z_1+y_2Z_2+F&=z_1Y_1+z_2Y_2+F'=F'', \\ z_1X_1+z_2X_2+G&=x_1Z_1+x_2Z_2+G'=G'', \\ x_1Y_1+x_2Y_2+H&=y_1X_1+y_2X_2+H'=H''. \end{aligned}\right. \tag{3}\]

If we further set
\[\EqKey{en-eq-1018-4}\left\{\begin{aligned} y_1Y_1+y_2Y_2+z_1Z_1+z_2Z_2+f&=f', \\ z_1Z_1+z_2Z_2+x_1X_1+x_2X_2+g&=g', \\ x_1X_1+x_2X_2+y_1Y_1+y_2Y_2+h&=h', \end{aligned}\right. \tag{4}\]
and the direction of the axis of equilibrium is determined as before by \(\varphi\), \(\chi\), \(\psi\), the persistence of equilibrium requires the three equations
\[\EqKey{en-eq-1018-5}\left\{\begin{aligned} G''\psi+H''\chi&=f'\varphi, \\ H''\varphi+F''\psi&=g'\chi, \\ F''\chi+G''\varphi&=h'\psi; \end{aligned}\right. \tag{5}\]
in addition to the six equations \Go{en-eq-1017-2}{(2)} and \Go{en-eq-1017-3}{(3)}. Thus there are only nine equations for determining the twelve quantities sought, \(X_1\), \(\ldots\), \(Z_2\), \(x_1\), \(\ldots\), \(z_2\), so three of the quantities, or three functions depending on them, can be chosen at will.

To carry out the necessary calculation, start by using \Go{en-eq-1017-2}{(2)} to eliminate \(X_1\), \(Y_1\), \(Z_1\) from \Go{en-eq-1017-3}{(3)} and \Go{en-eq-1018-4}{(4)}. As above, take the straight line drawn from \((x_1, y_1, z_1)\) to \((x_2, y_2, z_2)\) equal to \(r\), and the cosines of the angles this straight line makes with the three coordinate axes equal to \(\lambda\), \(\mu\), \(\nu\), so that \NFolio{MB3}{206}\[\EqKey{en-eq-1019-6}\left\{\begin{gathered} x_2-x_1=r\lambda, \quad y_2-y_1=r\mu, \quad z_2-z_1=r\nu, \\ \lambda^{2}+\mu^{2}+\nu^{2}=1. \end{gathered}\right. \tag{6}\]
Then after eliminating we get
\[\EqKey{en-eq-1019-7}\left\{\begin{aligned} r\mu Z_2-y_1C+F&=r\nu Y_2-z_1B+F'=F'', \\ r\nu X_2-z_1A+G&=r\lambda Z_2-x_1C+G'=G'', \\ r\lambda Y_2-x_1B+H&=r\mu X_2-y_1A+H'=H'', \end{aligned}\right. \tag{7}\]
\[\EqKey{en-eq-1019-8}\left\{\begin{aligned} r\mu Y_2+r\nu Z_2-y_1B-z_1C+f&=f', \\ r\nu Z_2+r\lambda X_2-z_1C-x_1A+g&=g', \\ r\lambda X_2+r\mu Y_2-x_1A-y_1B+h&=h'. \end{aligned}\right. \tag{8}\]

Substituting these values of \(F''\), \(\ldots\), \(h'\) in \Go{en-eq-1018-5}{(5)} would make the calculation too complicated, so we take the coordinate system to be positioned so that the \(z\)-axis coincides with the axis about which the body is to be rotated. This gives \(\varphi=0\), \(\chi=0\), \(\psi=1\), and equations \Go{en-eq-1018-5}{(5)} reduce to
\[G''=0, \quad F''=0, \quad h'=0.\]
By \Go{en-eq-1019-7}{(7)} and \Go{en-eq-1019-8}{(8)} we obtain the following six equations containing the solution of our problem
\[\left\{\begin{aligned} &r\mu Z_2-y_1C+F=0, \\ &r\nu Y_2-z_1B+F'=0, \\ &r\nu X_2-z_1A+G=0, \\ &r\lambda Z_2-x_1C+G'=0, \\ &r\lambda Y_2-x_1B+H=r\mu X_2-y_1A+H', \\ &r\lambda X_2+r\mu Y_2-x_1A-y_1B+h=0, \end{aligned}\right. \tag{\emph{a}}\]
which reduce, on eliminating \(X_2\), \(Y_2\), \(Z_2\), to the following three
\[\left\{\begin{aligned} &\lambda(F-y_1C)-\mu(G'-x_1C)=0, \\ &\lambda(F'-z_1B)-\mu(G-z_1A)+\nu(H'-H+x_1B-y_1A)=0, \\ &\lambda(G-z_1A)+\mu(F'-z_1B)-\nu(h-x_1A-y_1B)=0. \end{aligned}\right. \tag{\emph{b}}\]

We can further eliminate \(\lambda\), \(\mu\), \(\nu\) from these equations, which gives
\[\begin{aligned} 0=&[(F-y_1C)(G-z_1A)-(G'-x_1C)(F'-z_1B)](h-x_1A-y_1B) \\ &-[(F-y_1C)(F'-z_1B)+(G'-x_1C)(G-z_1A)](H'-H+x_1B-y_1A), \end{aligned} \tag{\emph{c}}\]
an equation that is only of the second degree, as we see by expanding it.

The point \((x_1, y_1, z_1)\) therefore lies on a surface of the second order, and the point \((x_2, y_2, z_2)\) lies on the same surface. For equations (\emph{b}), and thus also (\emph{c}), which we derived from \NFolio{MB3}{207}them, are still correct when we substitute \(x_1+r\lambda\), \(y_1+r\mu\), \(z_1+r\nu\) for \(x_1\), \(y_1\), \(z_1\), respectively, as the values of \(x_2\), \(y_2\), \(z_2\). Further, this substitution makes the quantity \(r\) drop out, so it can be chosen entirely at will. It is clear, then, that the surface contains both points \((x_1, y_1, z_1)\) and \((x_2, y_2, z_2)\) themselves, and also every other point on the straight line through them. Thus this surface of the second order can be generated by the motion of a straight line, and is therefore a hyperboloid of one sheet.

\emph{Given a system of forces out of equilibrium, we can therefore add two forces to produce an equilibrium that persists under rotation about a given axis. Or, what amounts to the same thing, the two forces to which the system can be reduced can be chosen so that the system stays reducible to them under rotation about a given axis. We can specify a hyperboloid of one sheet with one of its two generating straight lines so chosen that the points of application of the two forces may be taken at will in any one of the positions of that straight line.}

Once the two points of application have been chosen in this way, the two forces themselves follow from (\emph{a}) and \Go{en-eq-1017-2}{(2)}.

\SecKey{1.1-s138}§ 138. In \Go{en-1.1-s137}{§ 137} we chose the two forces to which a system of forces in general can always be reduced so that if the body on which the forces act is rotated about a given axis, these two forces always remain equivalent to the forces of the system. The effect of the two forces, and hence of the forces of the system, on the axis will generally vary during the rotation, since the positions of the points of application of the two forces relative to the axis generally keep changing during the rotation. The forces of the system will continue to exert the same effect on the axis only when the points of application of the two forces to which they have been reduced lie on the axis itself.

Suppose an axis has the property that when the body rotates about it, the forces acting on the body remain reducible to two forces that meet the axis itself. Consequently, if the two forces are applied on it in the opposite direction, they produce an equilibrium that persists during the rotation as well. We will call such an axis \Sp{a principal axis of rotation}.

In a certain sense it plays the same role for a system of forces \NFolio{MB3}{208}that have no single resultant as the center did for parallel forces that can be reduced to a single force. For just as the same pressure continues to act directly on the center of a system of parallel forces when the body is rotated about that center, so the forces of the system always bear on the principal axis in the same way when the body is rotated about it, and it can be kept in equilibrium by two forces applied to the axis itself.

\SecKey{1.1-s139}§ 139. We can easily find the principal axis of rotation belonging to a given system of forces from the formulas of \Go{en-1.1-s137}{§ 137}. There \(\varphi\), \(\chi\), \(\psi\) determined the direction of the axis of rotation in general, and \(\lambda\), \(\mu\), \(\nu\) the direction of the straight line on which the two forces needed to maintain equilibrium were applied. Now if the axis of rotation is a principal axis, these two directions coincide, so in this case
\[\varphi=\lambda, \quad \chi=\mu, \quad \psi=\nu.\]

Equations \Go{en-eq-1018-5}{(5)} thus become
\[\EqKey{en-eq-1029-5S}\left\{\begin{aligned} H''\mu+G''\nu&=f'\lambda, \\ F''\nu+H''\lambda&=g'\mu, \\ G''\lambda+F''\mu&=h'\nu. \end{aligned}\right. \tag{5*}\]

Substitute in these equations the values of \(f'\), \(g'\), \(h'\) from \Go{en-eq-1019-8}{(8)} and the values of \(F''\), \(G''\), \(H''\) from \Go{en-eq-1019-7}{(7)}. For each of the latter quantities use its first or second value from \Go{en-eq-1019-7}{(7)}, according as it occurs in the first or the second term on the left side of equations \Go{en-eq-1029-5S}{(5*)}. A short simplification gives
\[\begin{aligned} (H-x_1B)\mu+(G'-x_1C)\nu&=(f-y_1B-z_1C)\lambda, \\ (F-y_1C)\nu+(H'-y_1A)\lambda&=(g-z_1C-x_1A)\mu, \\ (G-z_1A)\lambda+(F'-z_1B)\mu&=(h-x_1A-y_1B)\nu, \end{aligned}\]
and if we further multiply equations \Go{en-eq-1019-7}{(7)} by \(\lambda\), \(\mu\), \(\nu\), respectively, and then add, we have
\[\begin{gathered} (F-F'-y_1C+z_1B)\lambda+(G-G'-z_1A+x_1C)\mu \\ +(H-H'-x_1B+y_1A)\nu=0. \end{gathered}\]

These are the equations that remain after eliminating \(X_2\), \(Y_2\), \(Z_2\) from \Go{en-eq-1018-5}{(5)} and \Go{en-eq-1019-7}{(7)}, and from them we must find the remaining unknowns \(x_1\), \(y_1\), \(z_1\), \(\lambda\), \(\mu\), \(\nu\).

For brevity set \NFolio{MB3}{209}\[\EqKey{en-eq-1032-9}\left\{\begin{gathered} f\lambda-H\mu-G'\nu=L, \\ g\mu-F\nu-H'\lambda=M, \\ h\nu-G\lambda-F'\mu=N, \\ (F-F')\lambda+(G-G')\mu+(H-H')\nu=O. \end{gathered}\right. \tag{9}\]
\[\EqKey{en-eq-1032-10}z_1\mu-y_1\nu=\xi, \quad x_1\nu-z_1\lambda=\eta, \quad y_1\lambda-x_1\mu=\zeta, \tag{10}\]
from which
\[\EqKey{en-eq-1032-11}\xi\lambda+\eta\mu+\zeta\nu=0 \tag{11}\]
follows. The four equations we have found then become
\[\EqKey{en-eq-1032-12}\left\{\begin{gathered} L=B\zeta-C\eta, \quad M=C\xi-A\zeta, \quad N=A\eta-B\xi, \\ O=A\xi+B\eta+C\zeta. \end{gathered}\right. \tag{12}\]

This gives
\[\EqKey{en-eq-1033-13}\left\{\begin{aligned} M\nu-N\mu&=-A(\eta\mu+\zeta\nu)+B\xi\mu+C\xi\nu \\ &=(A\lambda+B\mu+C\nu)\xi \text{ by (11)}, \\ N\lambda-L\nu&=(A\lambda+B\mu+C\nu)\eta, \\ L\mu-M\lambda&=(A\lambda+B\mu+C\nu)\zeta, \end{aligned}\right. \tag{13}\]
and from this, together with the fourth of equations \Go{en-eq-1032-12}{(12)}, we have
\[\EqKey{en-eq-1033-14}\begin{gathered} A(M\nu-N\mu)+B(N\lambda-L\nu)+C(L\mu-M\lambda) \\ =(A\lambda+B\mu+C\nu)O. \end{gathered} \tag{14}\]
To this we add the equation that follows at once from the first three of equations \Go{en-eq-1032-12}{(12)},
\[\EqKey{en-eq-1033-15}AL+BM+CN=0. \tag{15}\]

We have thus eliminated \(\xi\), \(\eta\), \(\zeta\), and with them \(x_1\), \(y_1\), \(z_1\), to get two equations relating \(\lambda\), \(\mu\), \(\nu\). Since \(L\), \(M\), \(N\), \(O\) are themselves homogeneous linear functions of \(\lambda\), \(\mu\), \(\nu\) by \Go{en-eq-1032-9}{(9)}, equation \Go{en-eq-1033-14}{(14)} is homogeneous of the second degree and \Go{en-eq-1033-15}{(15)} homogeneous of the first degree. Now suppose for the moment that the axis whose direction is determined by the cosines \(\lambda\), \(\mu\), \(\nu\) passes through the origin. We can then view \(\lambda\), \(\mu\), \(\nu\) as the coordinates of a point on the axis. In that case \Go{en-eq-1033-14}{(14)} is the equation of a cone with vertex at the origin, while \Go{en-eq-1033-15}{(15)} is the equation of a plane through the same point and therefore through the vertex of the cone. The \NFolio{MB3}{210}solution of our problem is possible or impossible according as the conical surface and this plane intersect, which always takes place along two straight lines, or share only that point. In the first case, either line of intersection can give the direction of the axis sought.

\emph{Hence there are either two principal axes of rotation, which may coincide, or none at all.}

Once we have found the two sets of ratios between \(\lambda\), \(\mu\), \(\nu\) in the case where a solution is possible, we get the corresponding values of \(\xi\), \(\eta\), \(\zeta\) by \Go{en-eq-1033-13}{(13)}. Substituting these values, which satisfy equation \Go{en-eq-1032-11}{(11)}, in \Go{en-eq-1032-10}{(10)} gives three equations relating \(x_1\), \(y_1\), \(z_1\), of which any two imply the third. These are thus the equations of a straight line containing the one point of application \((x_1, y_1, z_1)\) and, by \Go{en-eq-1019-6}{(6)}, the other \((x_2, y_2, z_2)\) as well. This line, which is parallel to the direction \((\lambda, \mu, \nu)\) as it should be, is therefore the principal axis sought. We may choose the two points of application on it at will, since there are no further equations to determine their coordinates.

We now find the forces to be applied at the two points from \Go{en-eq-1019-7}{(7)} and \Go{en-eq-1017-2}{(2)}. If we take \(X_2\), \(Y_2\), \(Z_2\) as coordinates, the former equations belong to a straight line in the direction determined by \(\lambda\), \(\mu\), \(\nu\). Thus, if we construct this line using \((x_2, y_2, z_2)\) as the origin of the coordinates, any straight line drawn from \((x_2, y_2, z_2)\) to a point on it can represent the force \((X_2, Y_2, Z_2)\). The other force \((X_1, Y_1, Z_1)\) is then fully determined by equations \Go{en-eq-1017-2}{(2)}.

\SecKey{1.1-s140}§ 140. To illustrate the theory just presented by an example, we will apply it to the simplest possible case and try to find the two principal axes for a system consisting of just two forces.

Let \((X, Y, Z)\), \((X', Y', Z')\) be the two forces of the system and \((x, y, z)\), \((x', y', z')\) their points of application. To shorten the calculation as much as possible, position the plane of \(x\), \(y\) so that the first force lies in it and the second is parallel to it, and therefore \(z\), \(Z\), \(Z'\) are zero. Take the point of application of the first force itself as the origin of the coordinates, so that \(x\), \(y\) are also zero. Let the plane of \(x\), \(z\), which is still arbitrary, pass through the point of application of the second force, giving \(y'=0\).

By \Go{en-eq-1017-1}{(1)}, this gives \NFolio{MB3}{211}\[\begin{array}{lll} A=X+X', & B=Y+Y', & C=0, \\ F=0, & G=z'X', & H=x'Y', \\ F'=z'Y', & G'=0, & H'=0, \\ f=0, & g=h=x'X'; & \end{array}\]
and from this, by \Go{en-eq-1032-9}{(9)},
\[\begin{gathered} L=-H\mu, \quad M=h\mu, \quad N=h\nu-G\lambda-F'\mu, \\ O=-F'\lambda+G\mu+H\nu. \end{gathered}\]

With these values, and since \(C=0\), the two equations \Go{en-eq-1033-14}{(14)} and \Go{en-eq-1033-15}{(15)} to be solved for \(\lambda\), \(\mu\), \(\nu\) reduce, as we can readily see, to
\[\begin{gathered} (AF'-BG)(\lambda^{2}+\mu^{2})-(AH-Bh)\lambda\nu=0, \\ (AH-Bh)\mu=0. \end{gathered}\]
Substituting the values of \(A\), \(B\), \(G\), \(H\), \(F'\), \(h\) in terms of \(X\), \(\ldots\), \(z'\) gives
\[(XY'-X'Y)[z'(\lambda^{2}+\mu^{2})-x'\lambda\nu]=0 \tag*{I.}\]
\[(XY'-X'Y)x'\mu=0. \tag*{II.}\]

In general, that is, without any special assumption about the system, equation II therefore gives
\[\mu=0.\]

This turns equation I, in general, into
\[z'\lambda^{2}-x'\lambda\nu=0,\]
so either
\[\lambda=0, \text{ or } z'\lambda-x'\nu=0.\]

Thus for one of the two principal axes we have
\[\lambda=0, \quad \mu=0, \text{ and hence } \nu=1,\]
while for the other the ratios are
\[\lambda:\mu:\nu=x':0:z'.\]

Thus one principal axis is perpendicular to the plane of \(x\), \(y\), that is, to a plane parallel to the two forces, and the other is parallel to the straight line through the points of application \((0, 0, 0)\) and \((x', 0, z')\) of the two forces.

We can now find the equations of the principal axes as follows. Using the values \(0\), \(0\), \(1\) for \(\lambda\), \(\mu\), \(\nu\), the values already noted for \(L\), \(M\), \(N\), \(O\) in the present system reduce to
\[L=0, \quad M=0, \quad N=h, \quad O=H.\]

With these values, and since \(C=0\), equations \Go{en-eq-1032-12}{(12)} become
\[0=\zeta, \quad h=A\eta-B\xi, \quad H=A\xi+B\eta.\]

\NFolio{MB3}{212}Equations \Go{en-eq-1032-10}{(10)} become
\[\xi=-y_1, \quad \eta=x_1, \quad \zeta=0\]
giving
\[h=Ax_1+By_1, \quad H=-Ay_1+Bx_1\]
as the equations of one principal axis. They describe a straight line intersecting the plane of \(x\), \(y\) at right angles at the point whose coordinates are
\[x_1=\frac{Ah+BH}{A^{2}+B^{2}}, \quad y_1=\frac{Bh-AH}{A^{2}+B^{2}}.\]
Comparing with the formulas in \Go{en-1.1-s125}{§ 125}, we recognize this very point as the center of the system projected onto the plane of \(x\), \(y\). For \(A\), \(B\), \(h\) have the same meaning there as here, and \(N=\Sigma(xY-yX)\) there is the same as \(H-H'=H\) here, since \(H'=0\).

For the other principal axis, \(\mu=0\), and \(\lambda:\nu=x':z'\), or equivalently the ratio is \(h:G\). These give
\[L=0, \quad M=0, \quad N=0\]
and hence by \Go{en-eq-1033-13}{(13)},
\[\xi=0, \quad \eta=0, \quad \zeta=0\]
and by \Go{en-eq-1032-10}{(10)},
\[y_1=0, \quad x_1z'-z_1x'=0,\]
which are the equations of a straight line through the points \((0, 0, 0)\) and \((x', 0, z')\), that is, through the points of application of the two forces.

\emph{A system consisting of only two forces thus has in general two distinct principal axes. One is normal to a plane parallel to the two forces, and meets that plane at the center of the two forces orthogonally projected onto it. The other principal axis passes through the points of application of the two forces.}

There are exceptions in the following cases.

1) If \(x'=0\), that is, if the straight line through the two points of application is normal to both forces. Equation II then becomes an identity and I reduces to \(\lambda^{2}+\mu^{2}=0\), so we always have
\[\lambda=0, \quad \mu=0, \quad \nu=1.\]
In this case the two principal axes therefore coincide with that straight line.

\NFolio{MB3}{213}2) If \(x'\) and \(z'\) are both zero, that is, if the two forces have a common point of application. Equations I and II then hold for all ratios between \(\lambda\), \(\mu\), \(\nu\), and every straight line through the common point of application has the property of a principal axis.

3) If \(XY'=X'Y\), that is, if the two forces have parallel directions. Here too, the ratios between \(\lambda\), \(\mu\), \(\nu\) are left undetermined, and every straight line through the center of the two parallel forces is a principal axis.

If only \(z'\) is zero, so that we have two nonparallel forces acting at two different points in one and the same plane, equation I reduces to \(\lambda\nu=0\). It follows that either
\[\lambda=0, \quad \mu=0, \quad \nu=1\]
or
\[\lambda=1, \quad \mu=0, \quad \nu=0.\]
In this case, then, there are two principal axes, as in general and as one would expect. One is the perpendicular to the plane of the forces drawn at their center. The other is the line joining the two points of application \((0, 0, 0)\) and \((x', 0, 0)\), so it now coincides with the \(x\)-axis.

\SecKey{1.1-s141}§ 141. When a body subject to the action of only two forces is rotated about one of the two axes found in \Go{en-1.1-s140}{§ 140}, the two forces remain equivalent to two forces of fixed position and intensity applied to the axis itself. This is obvious for the axis that passes through the points of application of the two given forces. We can see that the same holds for the other axis, normal to the plane parallel to both forces, without calculation, as follows.

Let \(PQ\) and \(P'Q'\) (cf. \Go{en-fig-MB3_213.44}{Fig. 44}) be the two forces, \(P\) and \(P'\) their points of application, and \(MN\) a plane drawn through \(PQ\) and parallel to \(P'Q'\). Let \(RS\) be the orthogonal projection of \(P'Q'\) onto \(MN\), and take \(RT=SR\) on the extension of \(SR\). Let \(A\) be the center of \(PQ\) and \NFolio{MB3}{214}\(RS\), and \(AF\) their resultant. Then during rotation about an axis \(AB\) drawn at \(A\) normal to \(MN\), the forces \(PQ\) and \(P'Q'\) are equivalent to \(PQ\), \(RS\), \(P'Q'\), and \(RT\), and hence to the force \(AF\) applied on the axis itself and the couple \(P'Q'\), \(RT\). Since the points of application \(P'\), \(R\) of the forces of this couple lie on a parallel to the axis \(AB\), the plane of the couple remains parallel to itself during rotation. Hence its effect stays the same and equals the effect of a couple parallel to it with the same moment and with its forces applied at points on \(AB\). If \(BC\), \(AD\) are the forces of this new couple, then as the body rotates about \(AB\), \(PQ\) and \(P'Q'\) always remain equivalent to the forces \(AF\), \(BC\), \(AD\) applied on \(AB\) itself, that is, to the two forces \(AG\), \(BC\), where \(AG\) is the resultant of \(AF\) and \(AD\) applied at \(A\).

\Figs{\OneFig{MB3_213.44}{44}}
We have now also shown \Sp{synthetically} that the two axes found above by analysis have the properties of principal axes. But it by no means follows from these synthetic considerations that there is \Sp{no third} principal axis \Sp{besides these two}. This very circumstance, however, will lead us straightaway to new conclusions that will prove very fruitful for the theory of principal axes in general.

\SecKey{1.1-s142}§ 142. We can also reduce the more complicated case in which all the forces \(P\), \(P'\), \(P''\), \(\ldots\) acting on the body are parallel to one and the same plane to the case of a system of only two forces, which we considered in detail in \Go{en-1.1-s140}{§§ 140} and \Go{en-1.1-s141}{141}. Draw in this plane two straight lines intersecting at an arbitrary angle and resolve each force at its point of application into two forces parallel to them, \(P\) into \(X\) and \(Y\), \(P'\) into \(X'\) and \(Y'\), and so on. Let \(A\) be the center of the parallel forces \(X\), \(X'\), \(\ldots\), and likewise \(B\) the center of the parallel forces \(Y\), \(Y'\), \(\ldots\), and further set
\[X+X'+\ldots=X_1 \text{ and } Y+Y'+\ldots=Y_1.\]
Then however the body may be displaced, the forces \(P\), \(P'\), \(\ldots\) are equivalent to the forces \(X\), \(X'\), \(\ldots\) and \(Y\), \(Y'\), \(\ldots\), which are always equivalent to the forces \(X_1\) and \(Y_1\) whose points of application are \(A\) and \(B\), respectively. Hence the same two principal axes that belong to the system of the two forces \(X_1\) and \(Y_1\) must also belong to the forces \(P\), \(P'\), \(\ldots\). Thus one principal axis of the forces \(P\), \(P'\), \(\ldots\) is \(AB\). The other is normal to the plane \NFolio{MB3}{215}parallel to the forces and meets this plane at the center of the forces \(X_1\) and \(Y_1\) projected onto it or, what comes to the same thing, at the center of the forces \(P\), \(P'\), \(\ldots\) projected onto the plane.

In addition to these two principal axes there is no third. Hence however we draw the two straight lines in the plane parallel to \(P\), \(P'\), \(\ldots\) along which each force \(P\) is resolved into two others, \(X\) and \(Y\), the center \(A\) of the parallel forces \(X\), \(X'\), \(\ldots\) and the center \(B\) of the parallel forces \(Y\), \(Y'\), \(\ldots\) must always lie on one and the same straight line.

\SecKey{1.1-s143}§ 143. This has led us unexpectedly to a remarkable theorem that is independent of the concept of axes of equilibrium, and so must admit a proof without calling on their theory. We will first give this proof for the simpler case in which the forces lie in a plane. The theorem then reads as follows.

\emph{Given a system of forces in a plane, resolve each force at its point of application into two others parallel to two nonparallel directions in the plane. Then the straight line joining the centers of the forces parallel to the first direction and of the forces parallel to the second is always the same, however the two intersecting directions in the plane are chosen,}

or, to express this theorem another way,

\emph{If lines parallel to an arbitrary direction in the plane of a system of forces are drawn through their points of application, and the forces are projected onto these lines by lines parallel to another direction in the plane, the locus of the center of the projected forces is a straight line.}

\Sp{Proof}. First, it is clear that if several parallel forces \(X\), \(X'\), \(\ldots\), whether or not they lie in a plane, are projected onto lines drawn through their points of application parallel to any other direction, the projected forces \(\Xi\), \(\Xi'\), \(\ldots\) have the same center \(A\) as the original forces. This follows at once from the fact that to find the center of a system of parallel forces, we need only know their points of application and the ratios of their intensities to one another. But the forces \(X\), \(X'\), \(\ldots\) have the same points of application as \(\Xi\), \(\Xi'\), \(\ldots\), respectively, and by the nature of the projections the latter forces stand in the same ratios to one another as the former; hence, etc.

\NFolio{MB3}{216}Now let \(P\), \(P'\), \(\ldots\) be several forces in a plane with arbitrary directions. Resolve each of them at its point of application into two forces parallel to two directions intersecting at an arbitrary angle, \(P\) into \(X\) and \(Y\), \(P'\) into \(X'\) and \(Y'\), etc., and let \(A\) be the center of the parallel forces \(X\), \(X'\), \(\ldots\), and \(B\) the center of \(Y\), \(Y'\), \(\ldots\).

Draw through the points of application lines parallel to an arbitrary third direction in the plane and project onto them all the forces in the three groups \(P\), \(P'\), \(\ldots\), and \(X\), \(X'\), \(\ldots\), and \(Y\), \(Y'\), \(\ldots\), along lines parallel to any fourth direction. Call these projections \(\Pi\), \(\Pi'\), \(\ldots\), and \(\Xi\), \(\Xi'\), \(\ldots\), and \(H\), \(H'\), \(\ldots\), respectively. Then \(\Pi\), \(\Xi\), \(H\) lie on the same straight line and have the same point of application as \(P\). Since \(P\) is the resultant of \(X\) and \(Y\), \(\Pi\) is the resultant of \(\Xi\) and \(H\) (\Go{en-1.1-s40}{§ 40}), and so \(\Pi=\Xi+H\). The same holds for the projections of the remaining forces \(P'\), \(\ldots\). The system of forces \(\Pi\), \(\Pi'\), \(\ldots\) is therefore identical to the system \(\Xi\), \(H\), \(\Xi'\), \(H'\), \(\ldots\) and has the same center. But as we noted above, the center of \(\Xi\), \(\Xi'\), \(\ldots\) is the same as the center \(A\) of \(X\), \(X'\), \(\ldots\), and the center of \(H\), \(H'\), \(\ldots\) is the same as the center \(B\) of \(Y\), \(Y'\), \(\ldots\). Hence the center of \(\Xi\), \(\Xi'\), \(\ldots\) and \(H\), \(H'\), \(\ldots\) taken together, that is, the center of \(\Pi\), \(\Pi'\), \(\ldots\), always lies on the straight line \(AB\) whatever the direction to which \(\Pi\), \(\Pi'\), \(\ldots\) are parallel.

\SecKey{1.1-s144}§ 144. We can already foresee that the theorem in \Go{en-1.1-s143}{§ 143} also extends to a system of forces in space, where it reads as follows.

\emph{Draw lines parallel to any direction \((p)\) through the points of application of forces acting in arbitrary directions in space, and project the forces onto those lines along lines parallel to one and the same plane. Then the locus of the center of the projected forces is a plane.}

The proof is much like the preceding one. Let \(P\) be one of the forces of the system. Resolve it at its point of application into \(X\), \(Y\), \(Z\) parallel to three arbitrary axes, and proceed in the same way with each of the other forces. Let \(A\), \(B\), and \(C\) be the centers of the parallel forces \(X\), of the parallel forces \(Y\), and of the forces \(Z\), respectively.

Let \(\Pi\), \(\Xi\), \(H\), \(\Psi\) be the projections of \(P\), \(X\), \(Y\), \(Z\) onto the line drawn through the common point of application of these four forces parallel to the direction \(p\). Then
\[\Pi=\Xi+H+\Psi,\]
\NFolio{MB3}{217}and thus the center of all the \(\Pi\) is the same as the center of all the \(\Xi\), \(H\), and \(\Psi\). But by the theorem stated right at the start of the proof in \Go{en-1.1-s143}{§ 143}, the forces \(\Xi\) have the same center \(A\) as the forces \(X\). Likewise, \(B\) and \(C\) are the centers of the forces \(H\) and of the forces \(\Psi\). Thus the center of the parallel projections \(\Pi\) must lie in the same plane as \(A\), \(B\), \(C\).

\SecKey{1.1-s145}§ 145. In accordance with the theorems proved in \Go{en-1.1-s143}{§§ 143} and \Go{en-1.1-s144}{144}, for a system of forces in a plane we will call the straight line in the plane on which the center of the projections of the forces parallel to any direction always lies \Sp{the central line}. For forces in space, we will call the plane in which the center of the parallel projections always lies \Sp{the central plane of the system}.

Every system of forces, provided it is neither in equilibrium nor reducible to a couple, thus has a central line or a central plane, according as it is contained in a plane or in space. But it can also happen that for a system in a plane the centers \(A\) and \(B\) of the \(X\) and the \(Y\), and thus also the identical centers of the \(\Xi\) and the \(H\), coincide, so that the center of the parallel projections \(\Pi\) is always the same point. And for a system in space the points \(A\), \(B\), \(C\) may lie on a straight line, if they do not coincide, so that the center of the parallel projections always lies on the same straight line.

The latter occurs, for example, when the forces of the system are parallel to one and the same plane, as in \Go{en-1.1-s142}{§ 142}. For here each force can be resolved into two others in two directions parallel to the plane, and hence the whole system can be resolved into two systems of parallel forces. As above, we then see that the center of the forces of the original system, projected in any other direction, always lies on a straight line with the centers of these two systems.

\emph{For a system of forces parallel to a plane, as for forces acting in one and the same plane, the central line of the system is therefore one of the principal axes.}

\SecKey{1.1-s146}§ 146. In the case of a system of forces in space, there is one line in the central plane that deserves special attention. Resolve each force \(P\) into \(X\), \(Y\), \(Z\) parallel to three axes \(x\), \(y\), \(z\), with \(z\) normal to the central plane and \(x\) and \(y\) \NFolio{MB3}{218}lying in the plane itself. Let \(A\) and \(B\) be the centers of all the \(X\) and of all the \(Y\). These points will then always lie on the same straight line of the plane, however the axes \(x\) and \(y\) are chosen in the plane. This is the central line of the forces \((X, Y, 0)\), \((X', Y', 0)\), etc., parallel to that plane. Call this straight line \Sp{the central line of the central plane}.

Likewise, suppose that one set of the forces \(X\), \(X'\), \(\ldots\) and \(Y\), \(Y'\), \(\ldots\) parallel to the central plane is taken normal to the central line and the other parallel to it. Then we will call the center of the forces parallel to the central line \Sp{the central point of the central line}.

\SecKey{1.1-s147}§ 147. To apply this first to a system of forces \(P\), \(P'\), \(\ldots\) in a plane, resolve each force \(P\) into \(X\) and \(Y\) parallel to two perpendicular coordinate axes. Let the coordinates of the center of the forces \(X\) be \(p\), \(q\), and those of the center of the forces \(Y\) be \(p'\), \(q'\). Then by \Go{en-1.1-s108}{§ 108} we have
\[p=\frac{\Sigma xX}{\Sigma X}, \quad q=\frac{\Sigma yX}{\Sigma X}, \quad p'=\frac{\Sigma xY}{\Sigma Y}, \quad q'=\frac{\Sigma yY}{\Sigma Y}.\]

The straight line through the points \((p, q)\) and \((p', q')\) is the central line of the system. If we take it as the \(x\)-axis, then \(q\) and \(q'\) become zero, so \(\Sigma yX=0\) and \(\Sigma yY=0\), and the central point of the system is the center \((p, 0)\) of the forces \(X\) now parallel to the central line. We will choose it as the origin of the coordinates, so that \(p=0\), and therefore \(\Sigma xX=0\). Thus
\[h=\Sigma(xX+yY)=0\]
and the expressions in \Go{en-1.1-s125}{§ 125} for the coordinates of the center of the forces \(P\), \(P'\), \(\ldots\) reduce to
\[x_1=\frac{BN}{A^{2}+B^{2}}, \quad y_1=\frac{-AN}{A^{2}+B^{2}},\]
where \(A=\Sigma X\), \(B=\Sigma Y\), and \(N=\Sigma xY\). It follows that
\[Ax_1+By_1=0,\]
from which we see \emph{that in a system of forces in a plane, the straight line drawn through the central point \((0, 0)\) and the center \((x_1, y_1)\) of the forces, that is, through the intersection of one principal axis with the plane, meets the resultant \((A, B)\) of the forces at right angles.} The other principal axis, as already noted, is the central line itself.

\SecKey{1.1-s148}\NFolio{MB3}{219}§ 148. Just as the two principal axes are closely connected with the central line and the central point in a system of forces in a plane, we can expect such a connection in a system of forces in space. Our calculation will therefore be much simpler if we base our choice of coordinate axes on the central plane, the central line, and the central point.

As above, let each force \(P\) of the system be resolved at its point of application \((x, y, z)\) into three forces \(X\), \(Y\), \(Z\) along the directions of three coordinate axes intersecting at right angles. Relative to this coordinate system let \((p, q, r)\), \((p', q', r')\), \((p'', q'', r'')\) be the respective centers of the parallel forces \(X\), of the forces \(Y\), and of the forces \(Z\). Then using the notation in \Go{en-eq-1017-1}{(1)} of \Go{en-1.1-s137}{§ 137}, we have
\[\begin{gathered} p=\frac{\Sigma xX}{\Sigma X}=\frac{g+h-f}{2A}, \\ q=\frac{\Sigma yX}{\Sigma X}=\frac{H'}{A}, \quad r=\frac{\Sigma zX}{\Sigma X}=\frac{G}{A}; \end{gathered}\]
and we likewise find
\[\begin{gathered} p'=\frac{H}{B}, \quad q'=\frac{h+f-g}{2B}, \quad r'=\frac{F'}{B}, \\ p''=\frac{G'}{C}, \quad q''=\frac{F}{C}, \quad r''=\frac{f+g-h}{2C}. \end{gathered}\]

We will now place the coordinate system so that first the plane of \(x\), \(y\) coincides with the central plane, and therefore \(r\), \(r'\), \(r''\) are zero. Since the forces \(Z\) are thus normal to the central plane, the straight line through \((p, q, 0)\) and \((p', q', 0)\) is the central line. Take it as the \(x\)-axis, so that \(q\) and \(q'\) are zero. Finally take the central point, now expressed by \((p, 0, 0)\), as the origin of the coordinates, so that \(p\) also vanishes.

With this choice of coordinate system, which in general is always possible, \(p\), \(q\), \(r\), \(q'\), \(r'\), \(r''\) are all zero. From the vanishing of \(r'\), \(r\), \(q\) it follows that
\[F'=0, \quad G=0, \quad H'=0\]
and from \(p\), \(q'\), \(r''\) being zero it follows that
\[f=0, \quad g=0, \quad h=0.\]

The values \Go{en-eq-1032-9}{(9)} of the four auxiliary quantities \(L\), \(M\), \(N\), \(O\) in \Go{en-1.1-s139}{§ 139} then reduce to \NFolio{MB3}{220}\[\begin{gathered} L=-H\mu-G'\nu, \quad M=-F\nu, \quad N=0, \\ O=F\lambda-G'\mu+H\nu. \end{gathered}\]
When we substitute these values into the two equations \Go{en-eq-1033-14}{(14)} and \Go{en-eq-1033-15}{(15)} for the ratios between \(\lambda\), \(\mu\), \(\nu\), they become
\[\EqKey{en-eq-1085-14S}\begin{gathered} AF\lambda^{2}-(BG'-CH)\mu^{2}+(AF-BG'+CH)\nu^{2} \\ +AH\nu\lambda-(AG'-BF)\lambda\mu=0, \end{gathered} \tag{14*}\]
\[\EqKey{en-eq-1085-15S}AH\mu+(AG'+BF)\nu=0. \tag{15*}\]

We can regard the latter as an equation in rectangular coordinates \(\lambda\), \(\mu\), \(\nu\) for the plane drawn through the origin parallel to the two principal axes (\Go{en-1.1-s139}{§ 139}). Since the coefficient of \(\lambda\) in this equation is zero, the \(x\)-axis, that is, the central line, lies in this plane. We conclude as follows.

\emph{In a system of forces in space, the two principal axes of rotation and the central line are parallel to one and the same plane.}

From \(N=0\) together with \Go{en-eq-1032-12}{(12)} we further get
\[A\eta-B\xi=0.\]
At the intersection of either of the two principal axes with the plane of \(x\), \(y\), or the central plane, \(z_1=0\), so \Go{en-eq-1032-10}{(10)} in \Go{en-1.1-s139}{§ 139} gives
\[\xi=-y_1\nu, \quad \eta=x_1\nu.\]
The preceding equation thus becomes
\[Ax_1+By_1=0.\]

The line through the central point \((0, 0, 0)\) and the intersection \((x_1, y_1, 0)\) just considered therefore makes a right angle with the projection of \((A, B, C)\) onto the central plane, and thus also with \((A, B, C)\) itself. Since the same holds for the other principal axis, we conclude as follows.

\emph{The points at which the two principal axes intersect the central plane lie on a straight line with the central point. This straight line is normal to the resultant of all the forces of the system when they are transferred to one and the same point, keeping their directions parallel to their original directions.}

We readily see that this theorem extends the property found in \Go{en-1.1-s147}{§ 147} for a system in a plane.

\SecKey{1.1-s149}§ 149. Without spending more time determining the positions of the two principal axes more precisely, we will investigate the special case in which the forces of the system \NFolio{MB3}{221}have a \Sp{single force} as their \Sp{resultant}. The equation of condition for this (\Go{en-1.1-s71}{§ 71}), expressed in the present notation, is
\[A(F-F')+B(G-G')+C(H-H')=0.\]
In the position we have chosen for the coordinate system, \(F'\), \(G\), \(H'\) are zero, so it reduces to
\[AF-BG'+CH=0.\]
Equation \Go{en-eq-1085-14S}{(14*)} thus becomes
\[AF(\lambda^{2}-\mu^{2})+AH\nu\lambda-(AG'-BF)\lambda\mu=0.\]

Eliminating \(\nu\) from this by the unchanged equation \Go{en-eq-1085-15S}{(15*)} gives
\[\EqKey{en-eq-1093-16}\left(\frac{\mu}{\lambda}\right)^{2}+\frac{A^{2}H^{2}+A^{2}G'^{2}-B^{2}F^{2}}{AF(AG'+BF)}\cdot\frac{\mu}{\lambda}-1=0. \tag{16}\]

When solved for \(\frac{\mu}{\lambda}\), this equation always has two real roots. Hence a system of forces with a single resultant always has two real principal axes of rotation.

By \Go{en-1.1-s139}{§ 139}, when we substitute for \(\zeta\) its value from \Go{en-eq-1033-13}{(13)} in equation
\[y_1\lambda-x_1\mu=\zeta\]
in \Go{en-eq-1032-10}{(10)}, this becomes the equation of the projection of a principal axis onto the plane of \(x\), \(y\). Thus \(\frac{\mu}{\lambda}\) equals the tangent of the angle that projection makes with the \(x\)-axis. Now the product of the two roots of the quadratic equation we found for \(\frac{\mu}{\lambda}\), and thus the product of the tangents of the angles that the projections of the two principal axes make with the \(x\)-axis, equals \(-1\). The difference of the two angles is therefore a right angle, so we have the following result.

\emph{The orthogonal projections of the two principal axes onto the central plane intersect at right angles.}

\SecKey{1.1-s150}§ 150. To learn further properties of the two principal axes of a system with a single resultant, let us take the resultant as one of the coordinate axes, say the \(z\)-axis. We must then have
\[F'-F=0, \quad G'-G=0, \quad H'-H=0, \quad A=0, \quad B=0\]
since the first three equations express the conditions under which the resultant passes through the origin of the coordinates \NFolio{MB3}{222}(\Go{en-1.1-s71}{§ 71}), and the last two express the conditions under which the resultant has the direction of the \(z\)-axis. This gives
\[\begin{aligned} L&=f\lambda-H\mu-G\nu, & \quad M&=g\mu-F\nu-H\lambda, \\ N&=h\nu-G\lambda-F\mu, & \quad O&=0, \end{aligned}\]
and equations \Go{en-eq-1033-14}{(14)} and \Go{en-eq-1033-15}{(15)} thus become
\[L\mu-M\lambda=0 \text{ and } N=0,\]
that is,
\[\begin{gathered} H(\lambda^{2}-\mu^{2})-G\mu\nu+F\lambda\nu+(f-g)\lambda\mu=0, \\ h\nu-G\lambda-F\mu=0. \end{gathered}\]

Eliminating \(\nu\) from these two equations gives
\[\left(\frac{\mu}{\lambda}\right)^{2}-\frac{F^{2}-G^{2}+fh-gh}{FG+Hh}\cdot\frac{\mu}{\lambda}-1=0, \tag{16*}\]
from which we can conclude, as with \Go{en-eq-1093-16}{(16)}, that a system with a single resultant always has two principal axes, and that the projections of these axes onto a plane intersecting the resultant at right angles, such as the present plane of \(x\), \(y\), intersect at right angles.

Equations \Go{en-eq-1032-12}{(12)}, which determine the positions of the principal axes more precisely, now become
\[L=-C\eta, \quad M=C\xi, \quad 0=\zeta.\]
The third, \(\zeta=0\), that is,
\[y_1\lambda-x_1\mu=0,\]
shows that each principal axis intersects the \(z\)-axis, that is, the resultant, as is already clear on other grounds. For the two forces \((X_1, Y_1, Z_1)\) and \((X_2, Y_2, Z_2)\), applied at the points \((x_1, y_1, z_1)\) and \((x_2, y_2, z_2)\) of the principal axis to produce equilibrium and maintain it during rotation about that axis, must balance the single resultant of the system. This is possible only if both forces, and therefore also the principal axis they meet, lie in one plane with the resultant.

Since the two forces do not change their positions as the body rotates about the principal axis, the resultant will also keep its initial position and thus continue to intersect the principal axis at the same point.

For a clearer view, let us put the results of this section and \Go{en-1.1-s149}{§ 149} together in the following theorem.

\emph{If a system of forces acting on a free body has a single force as resultant, we can specify two points on the line of action of this force and two axes through these points} \NFolio{MB3}{223}\emph{with the following property. If the body is rotated about either axis while the forces continue to act at their points of application with unchanged directions and intensities, the system remains equivalent to a single force identical in position and intensity to the initial resultant. Hence fixing the body at either of these points produces an equilibrium that persists when the body is rotated about the axis belonging to that point.}

\emph{Moreover, these two axes are positioned so that \Sp{first} their projections onto a plane intersecting the resultant at right angles, and \Sp{second} their projections onto the central plane, intersect at right angles. \Sp{Third}, a plane parallel to the two axes is also parallel to the central line. And \Sp{fourth}, the two points in which the axes meet the central plane lie on a straight line with the central point, and this line makes right angles with the resultant.}

\SecKey{1.1-s151}§ 151. A system of parallel forces in general has a single resultant that contains a center, that is, a point such that, if it is fixed, the resulting equilibrium persists through any rotation of the body about that point. Likewise, a system of nonparallel forces that can be reduced to a single force has two such centers in this resultant. The difference is that each of them has a particular axis about which the body must be rotated for the equilibrium produced by fixing either point to persist during rotation.

Fixing one point no longer suffices to produce equilibrium when the system can only be reduced to two forces. Two points chosen on the two resultants, or the straight line through them, must then be fixed. According to \Go{en-1.1-s139}{§ 139}, there are either two such axes with the further property that, when the body rotates about the axis, equilibrium persists and the pressures on the axis stay the same in direction and strength, or none at all.

On the other hand, we must point out explicitly that if all we require is that fixing an axis of the \NFolio{MB3}{224}body produce equilibrium and that this equilibrium persist during rotation about the axis, without also requiring the pressure exerted by the forces on the axis during rotation to remain unchanged in direction and strength, then the axis may be parallel to any arbitrary direction.

For let \(MN\) (\Go{en-fig-MB3_194.42_a}{Fig. 42}, \emph{a} on p. 194) be an arbitrary given plane to which the axis is to be normal. Then by \Go{en-1.1-s133}{§ 133} each force \(PQ\) of the system can be replaced by its projection \(TU\) onto \(MN\), its projection \(PS\) onto a line through \(P\) parallel to the axis, and the couple \(PR\), \(TO\) whose forces have points of application \(P\), \(T\) on a parallel to the axis. If the axis is fixed, the force \(PS\) and the couple \(PR\), \(TO\) can produce no motion, even while the body rotates about the axis. For the plane of the couple always remains parallel to the axis and hence the couple is always equivalent to a couple whose forces are applied on the axis itself. Further, let \(AB\) be the axis itself and take \(FG=PS\) along it. Then the couple \(PS\), \(GF\) is equivalent to the couple \(SG\), \(FP\) (\Go{en-1.1-s20}{§ 20}), so \(PS\) is equivalent to \(FG\) and the couple \(SG\), \(FP\). Thus the force \(PS\) cannot produce motion, since \(FG\) acts along the axis itself and the forces \(SG\), \(FP\) of the couple always meet the axis, both initially and during the subsequent rotation.

Thus as the body rotates about the fixed axis \(AB\), the force \(PQ\) applied at \(P\) has the same effect as the force \(TU\) acting on \(T\), that is, as its projection onto any plane \(MN\) intersecting the axis at right angles.

If, then, equilibrium is always to hold when the body rotates about a fixed axis normal to a given plane \(MN\), regardless of whether the pressure exerted on the axis during rotation remains the same, project all the forces together with their points of application onto the plane \(MN\) and find the center \(A\) of these projections. By the property of this point, the normal \(AB\) drawn there to \(MN\) is the axis sought.

\SecKey{1.1-s152}§ 152. \Sp{Additions}. \emph{a}) It is easy to see that the axis thus determined generally experiences a varying pressure during rotation. This pressure is produced by the resultants 1) of the forces \(TU\), 2) of the couples \(PR\), \(TO\), 3) of the forces \(FG\), and 4) of the couples \(SG\), \(FP\). The first three resultants stay the same, as does the pressure they exert on the axis. For by hypothesis the resultant \NFolio{MB3}{225}of all the \(TU\) continues to pass through \(A\) itself and changes neither its direction nor its intensity. During rotation the couples \(PR\), \(TO\) always remain parallel to the axis and to themselves, and therefore always act on the axis in the same way. Likewise, the forces \(FG\), directed along the axis itself, cannot change their effect. The couples \(SG\), \(FP\) and hence their resultant, on the other hand, rotate through the same angle as the body and so bear on the axis in ever-changing directions. Thus the axis is subject to the same pressure throughout only if these last couples \(SG\), \(FP\) balance one another. It is then a principal axis of rotation.

\emph{b}) Of all the directions to which the fixed axis can be parallel, the only exception is the direction of the principal line of the system (\Go{en-1.1-s82}{§ 82}). For the projections of the forces onto a plane intersecting the principal line at right angles generally reduce to a couple. It is therefore impossible to obtain equilibrium by fixing the principal line or an axis parallel to it.

If there is no such couple and the projections balance one another, the system has a single resultant with the direction of the principal line. Then fixing an axis parallel to the principal line does produce an initial equilibrium, but it is lost as soon as the subsequent rotation begins, unless the point of application of each of the balancing projections is the center of all the others. For in this special case, every axis parallel to the principal line has the property that when it is fixed, the resulting equilibrium persists through rotation as well.

\SecKey{1.1-s153}§ 153. For completeness, we still have to investigate whether and when principal axes of rotation can be specified for a system equivalent to a couple. In this case \(A\), \(B\), \(C\) are zero and equations \Go{en-eq-1032-12}{(12)} reduce to
\[L=0, \quad M=0, \quad N=0, \quad O=0,\]
that is, by \Go{en-eq-1032-9}{(9)},
\[\EqKey{en-eq-1113-17}\left\{\begin{gathered} f\lambda-H\mu-G'\nu=0, \\ g\mu-F\nu-H'\lambda=0, \\ h\nu-G\lambda-F'\mu=0, \\ (F-F')\lambda+(G-G')\mu+(H-H')\nu=0. \end{gathered}\right. \tag{17}\]

\NFolio{MB3}{226}We thus have four equations in the two ratios \(\lambda:\mu\) and \(\mu:\nu\) that determine the direction of the principal axis, each of the first degree, while the coordinates of the points of application of the two forces to be added have dropped out entirely. This leads us to the following conclusion.

\emph{A system that reduces to a couple has principal axes of rotation only if the two equations that result from eliminating \(\lambda\), \(\mu\), \(\nu\) from the four equations \Go{en-eq-1113-17}{(17)} hold. If these two equations hold, any straight line parallel to the direction determined by \(\lambda\), \(\mu\), \(\nu\) from two of the four equations can serve as a principal axis.}

We can greatly simplify the necessary calculation by choosing the plane of the couple equivalent to the system as one of the coordinate planes. By \Go{en-1.1-s70}{§ 70}, when drawn through the origin of the coordinates the plane of the resultant couple has the equation
\[(F-F')x+(G-G')y+(H-H')z=0.\]

Thus if we take this plane as the plane of \(x\), \(z\), whose equation is \(y=0\), we get \(F=F'\) and \(H=H'\). The fourth of equations \Go{en-eq-1113-17}{(17)} thus reduces to
\[\mu=0,\]
that is, \emph{the principal axes are parallel to the plane of \(x\), \(z\), and hence to the plane of the resultant couple.} The first three equations become
\[f\lambda-G'\nu=0, \quad F\nu+H\lambda=0, \quad h\nu-G\lambda=0\]
and the three values of the ratio \(\lambda:\nu\) that follow from them must be equal, so that
\[G':f=F:-H=h:G\]
if there are to be any principal axes.

\Sp{Example}. Suppose the system consists of only two forces, which must therefore form a couple by themselves. Take the plane of this couple as the plane of \(x\) and \(z\), and accordingly let the forces be \((X, 0, Z)\) and \((-X, 0, -Z)\) and their points of application \((x, 0, z)\) and \((x', 0, z')\). By \Go{en-eq-1017-1}{(1)} this gives
\[\begin{gathered} G'=(x-x')Z, \quad f=(z-z')Z, \quad F=0, \quad H=0, \\ h=(x-x')X, \quad G=(z-z')X. \end{gathered}\]

Since these values of \(G'\), \(f\), \(F\), \(H\), \(h\), and \(G\) satisfy the preceding double proportion, this system has principal axes. And since
\[\lambda:\nu=x-x':z-z',\]
\NFolio{MB3}{227}they are parallel to the straight line joining the points of application of the two forces.

\SecKey{1.1-s154}§ 154. If a system reducible to a couple is to have principal axes of equilibrium, and if these are to be parallel to a direction given by \(\lambda\), \(\mu\), and \(\nu\), the four equations \Go{en-eq-1113-17}{(17)} are the conditions under which this is possible. Thus, if the principal axes are to be parallel to the \(z\)-axis, for which \(\lambda\) and \(\mu\) are zero, the conditions are
\[G'=0, \quad F=0, \quad h=0, \quad H-H'=0,\]
that is,
\[\Sigma xZ=0, \quad \Sigma yZ=0, \quad \Sigma(xX+yY)=0, \quad \Sigma(xY-yX)=0.\]

By the first two equations, and since \(\Sigma Z=0\) as well, the projections of the forces onto lines drawn through their points of application parallel to the \(z\)-axis, and hence to the principal axes, must be in equilibrium by themselves. The last two equations, together with \(\Sigma X=0\) and \(\Sigma Y=0\), imply that the projections of the forces onto a plane cutting the principal axes at right angles must balance one another, and that this equilibrium must be preserved when the plane rotates within itself, and thus also when the body rotates about one of the principal axes (\Go{en-1.1-s122}{§ 122}).

We have thus found the same two conditions that were required above (\Go{en-1.1-s132}{§ 132}) for the initial equilibrium to persist during rotation about the axis. It is easy to see how these conditions could have been found by the construction used in \Go{en-1.1-s133}{§ 133} in the present case as well as in the earlier one. Finally, much as in \Go{en-1.1-s151}{§ 151}, we see here too that if the axis about which the body is to rotate is fixed, and it does not matter whether the pressure on it is constant in direction and strength, it is enough to satisfy the second condition, that is, for equilibrium to persist among the forces projected onto the normal plane.

\ShortRule
\NFolio{MB3}{228}\Head{\HeadMark{1.1-h1124}{Chapter Nine. On the Stability of Equilibrium}Chapter Nine.\NL On the Stability of Equilibrium.}
\SecKey{1.1-s155}§ 155. When several forces acting on a freely movable body are in equilibrium, and the body is moved from its position by however little, while the forces continue to act at their points of application parallel to their initial directions and with unchanged intensity, the equilibrium in general ceases. The forces then either seek to restore the body to its initial position or tend to move it still farther away. In the first case the equilibrium is called \Sp{secure}, or \Sp{stable}, and in the second \Sp{unstable}, or \Sp{not stable}.

The theory of the stability of equilibrium, taken in its full extent, belongs less to statics than to mechanics. Mechanics shows that if the equilibrium is stable and the forces bring the displaced body back to its position of equilibrium, it still does not stay there. By virtue of the speed it has acquired, it moves just as far to the opposite side, from which it is driven back again, and thus oscillates like a pendulum about the position of equilibrium. In nature these oscillations grow smaller and smaller because of the friction to which a body in motion is always subject. At last they cease entirely, and the body comes to rest again in the position of equilibrium.

Although these motions cannot be a subject for statics, statics can still give rules by which we can tell in each particular case whether the equilibrium is stable or unstable.

\SecKey{1.1-s156}§ 156. To make the matter clear to ourselves first in the simplest example, let only two forces, \(P_1\) and \(P_2\), act on a body. Imagine their points of application lying on a \NFolio{MB3}{229}vertical line, with \(A_1\) the lower and \(A_2\) the higher point. For the two forces to balance, they must be equal, and their directions must likewise be vertical, but opposite. This is possible in two ways. Either the force \(P_2\) applied at the upper point \(A_2\) acts upward and the force \(P_1\) applied at the lower point \(A_1\) acts downward, or \(P_2\) acts downward and \(P_1\) upward. Thus the two forces tend either to move their points of application apart or to bring them closer together.

Now displace the body and so move the line \(A_1A_2\) out of its vertical position, for example by turning it from left to right. The two forces now form a couple whose sense in the first case is from right to left, so that it tends to restore the line \(A_1A_2\) to the vertical position (cf. \Go{en-fig-MB3_229.45_a}{Fig. 45}, \emph{a}). In the second case the couple has a sense from left to right and thus seeks to move the line still farther from the vertical position (cf. \Go{en-fig-MB3_229.45_a}{Fig. 45}, \emph{b}). The initial equilibrium is therefore stable in the first case and unstable in the second. This gives us the theorem that follows.

\emph{The equilibrium between two forces is stable or unstable according as the forces tend to move their points of application apart or to bring them closer together.}

\Figs{\OneFig{MB3_229.45_a}{45, a}}
\SecKey{1.1-s157}§ 157. \Sp{Additions}. \emph{a}) The following consideration may make the preceding theorem still clearer. However the vertical line \(A_1A_2\) is moved out of the vertical position, the distance between its endpoints, measured in the vertical direction, is always reduced. If, then, the two forces acting in vertical directions tend to increase the distance between the endpoints, they will seek to restore the distance reduced by the displacement to its initial greatest value and the line \(A_1A_2\) to its initial position. But if even before the displacement the forces tended to reduce the distance, they will seek to reduce it still more and thus move the line still farther from the vertical line.

\Figs{\OneFig{MB3_229.45_b}{45, b}}
\NFolio{MB3}{230}\emph{b}) We can also express the condition for stable equilibrium between two forces by saying that the direction from one point of application \(A_1\) to the other \(A_2\) must be the same as the direction of the force \(P_2\) acting on the latter, and thus that the direction from \(A_2\) to \(A_1\) must be the same as that of \(P_1\). If these two directions are opposite, the equilibrium is unstable. Or, more briefly, we can express these conditions analytically as follows.

\emph{The equilibrium is stable or unstable according as the product}
\[A_1A_2\cdot P_2=A_2A_1\cdot P_1\]
\emph{has a positive or a negative value.}

\emph{c}) The equilibrium between two forces ceases only under a displacement of the body that changes the direction of the straight line joining their points of application. If instead we rotate the body about this line as an axis, or translate it parallel to itself, the two forces tend neither to restore the displaced body to its initial position nor to move it still farther away. The equilibrium remains unchanged.

\emph{d}) If the two points of application coincide, so that the two forces act at one and the same point of the body, no displacement destroys their equilibrium. We will call such an equilibrium \Sp{permanent}.

\SecKey{1.1-s158}§ 158. The example of the stability of equilibrium treated in \Go{en-1.1-s156}{§§ 156} and \Go{en-1.1-s157}{157}, the simplest that can be given, will also serve as the basis for all the other cases. Using the theories of the center of forces and of the axes of equilibrium presented in the preceding chapters, we will reduce any more complex system to a system of only two forces. Here too we will follow the order in which those theories were developed, and so begin by examining the stability of a system of parallel forces.

Let \(P\), \(P'\), \(P''\), \(\ldots\) be several parallel forces acting on a body and balancing one another, and let \(A\), \(A'\), \(A''\), \(\ldots\) be their points of application. Find the center of all the forces except \(P\), and call it \(A_2\). However the body is displaced, the forces \(P'\), \(P''\), \(\ldots\) are always equivalent to a single force applied at \(A_2\),
\[P_2=P'+P''+\ldots=-P.\]
\NFolio{MB3}{231}Thus under any displacement all the forces of the system \(P\), \(P'\), \(P''\), \(\ldots\) are equivalent to the two forces \(P\) and \(P_2\), whose points of application are \(A\) and \(A_2\). \emph{The equilibrium between \(P\), \(P'\), \(P''\), \(\ldots\) will therefore be stable or unstable according as the equilibrium between \(P\) and \(P_2\) is stable or unstable, that is, according as the direction from \(A_2\) to \(A\) is the same as or opposite to the direction of \(P\).}

Suppose, for example, that \(P'\), \(P''\), \(\ldots\) are the effects of gravity on the individual parts of a body, so that \(A_2\) is the center of gravity and \(P_2\) the weight of the body (\Go{en-1.1-s110}{§ 110}), and that \(P\) is the force acting directly against gravity, and hence upward, to keep the body from falling. Then \(A_2A\) must be directed upward, and consequently the point of application of \(P\) must lie above the center of gravity, if the equilibrium is to be stable and restore itself when the body is displaced.

\SecKey{1.1-s159}§ 159. To get a more symmetrical expression for the condition for stable equilibrium between parallel forces, take the forces parallel to the \(z\)-axis of an arbitrary rectangular or oblique coordinate system and express them accordingly as \((0, 0, Z)\), \((0, 0, Z')\), \((0, 0, Z'')\), etc. Let their points of application be \((x, y, z)\), \((x', y', z')\), etc. First, by equilibrium (\Go{en-1.1-s73}{§ 73}, Additions), we have
\[\Sigma Z=0, \quad \Sigma xZ=0, \quad \Sigma yZ=0,\]
or
\[Z+\Sigma Z'=0, \quad xZ+\Sigma x'Z'=0, \quad yZ+\Sigma y'Z'=0.\]

Next, the resultant of the forces \(Z'\), \(Z''\), \(\ldots\) is
\[P_2=\Sigma Z'=-Z,\]
and the coordinates of their center \(A_2\) are (\Go{en-1.1-s108}{§ 108})
\[x_2=\frac{\Sigma x'Z'}{\Sigma Z'}, \quad y_2=\frac{\Sigma y'Z'}{\Sigma Z'}, \quad z_2=\frac{\Sigma z'Z'}{\Sigma Z'}.\]
The preceding equations give \(x_2\) and \(y_2\) equal to \(x\) and \(y\), respectively. Thus \(A_2\) lies, as it should, on a straight line through the point \(A\), or \((x, y, z)\), parallel to the forces, and we have
\[AA_2=z_2-z=-\frac{\Sigma z'Z'}{Z}-z=-\frac{\Sigma zZ}{Z},\]
and consequently
\[AA_2\cdot P_2=-AA_2\cdot Z=\Sigma zZ.\]
\NFolio{MB3}{232}The equilibrium is therefore stable, permanent, or unstable according as \(\Sigma zZ\) is positive, zero, or negative.

Since the product \(AA_2\cdot P_2\) is independent of the position of the plane of \(x\) and \(y\), and hence the sum \(\Sigma zZ\) does not change however that plane is placed, we can put the result into words as follows.

\emph{If we cut the lines of action of a system of parallel forces in equilibrium by a plane, and multiply each force by the part of its line of action from its intersection with the plane to the point of application of the force, the algebraic sum of these products has the same value for every position of the plane. The equilibrium is stable, permanent, or unstable according as this sum is positive, zero, or negative.}

\SecKey{1.1-s160}§ 160. A system of forces acting in a plane in arbitrary directions and balancing one another becomes, when the plane rotates within itself, equivalent to a couple of forces \(P_1\) and \(P_2\). Their points of application \(A_1\) and \(A_2\) may be chosen arbitrarily in the plane, but their directions and intensities are determined by the requirements that \(P_1\) and \(P_2\) likewise balance one another before the rotation, and that \(A_1A_2\cdot P_2\) and \(h=\Sigma(xX+yY)\), that is, the moments of the couple and of the system after a rotation of the plane through \(270^{\circ}\) or \(-90^{\circ}\), be equal (\Go{en-1.1-s124}{§ 124}). Since the couple and the system are always equivalent, the equilibrium of the system is of the same kind as the equilibrium between \(P_1\) and \(P_2\). \emph{The equilibrium of the system is therefore stable, permanent, or unstable under a displacement of the body in which the plane in which the forces act remains parallel to itself, according as \(A_1A_2\cdot P_2\), that is, \(\Sigma(xX+yY)\), is positive, zero, or negative.}

\Sp{Addition}. There is another way to show how the sign of the product \(A_1A_2\cdot P_2\) is connected with the kind of equilibrium between \(P_1\) and \(P_2\).

After the plane has rotated through \(90^{\circ}\), the two forces \(P_1\) and \(P_2\), which act at \(A_1\) and \(A_2\) and initially balance one another, become a couple whose moment is \(-A_1A_2\cdot P_2\). For \(A_1A_2\) is the arm of the couple, and if \(P_2\) initially has the direction \(A_1A_2\), and so has the same sign as the line \(A_1A_2\), a glance shows that the sense of the \NFolio{MB3}{233}couple formed by rotating the plane is opposite to the sense of the rotation itself. The moment of the couple is therefore negative. In this case, where the product \(A_1A_2\cdot P_2\) is positive, the forces seek to turn the plane back, so the initial equilibrium was stable.

In the same way we see that the equilibrium is unstable when this product has a negative value.

\SecKey{1.1-s161}§ 161. The sum \(h=\Sigma(xX+yY)\) also has a very simple geometrical representation. It is the moment of the system after the plane has rotated within itself through \(-90^{\circ}\), taken about an arbitrary point in the plane, since after the rotation the system is equivalent to a couple. But by \Go{en-1.1-s115}{§ 115} this moment is the same as the moment of the system formed by keeping the plane still and rotating each force, such as \(AB\) (cf. \Go{en-fig-MB3_233.46}{Fig. 46}), about its point of application \(A\) through \(+90^{\circ}\). Let \(AC\) be the position into which \(AB\) is brought. About the point \(M\) of the plane, the moment of \(AC\) is
\[2\cdot MAC=2\cdot DAC,\]
where \(MD\) is a perpendicular dropped from \(M\) to \(AB\) (\Go{en-1.1-s45}{§ 45}, 4). Now
\[DAC:ABC=DA:AB\]
(\Go{en-1.1-s45}{§ 45}, 1), and the expression \(ABC\) for the triangle is positive because the sense in which the side \(AB\) must turn about \(A\) to come into the position \(AC\) and thus sweep out the area of the triangle is the same as the sense just taken as positive in the rotation through \(90^{\circ}\) (\Go{en-1.1-s34}{§ 34}, at the end). The triangle \(DAC\) is therefore positive or negative according as \(DA\) and \(AB\) have the same or opposite directions, and so the moment of \(AC\) is equal, in sign as well, to
\[2\cdot DAC=DA\cdot AB.\]
Thus if from an arbitrary point \(M\) in the plane we drop perpendiculars \(MD\), \(MD'\), \(\ldots\) to the forces \(AB\), \(A'B'\), \(\ldots\) of the system, then \(\Sigma DA\cdot AB\) equals the moment of the system after each force has been rotated through \(90^{\circ}\), and hence equals \(h\).

\Figs{\OneFig{MB3_233.46}{46}}
\NFolio{MB3}{234}Draw straight lines from \(M\) to the lines of action \(AB\), \(A'B'\), \(\ldots\), meeting them at \(E\), \(E'\), \(\ldots\), respectively, and making there, toward the same side, equal angles of \(\alpha\) with them. Thus if we rotate these angles about the common point \(M\) of their sides \(ME\), \(ME'\), \(\ldots\) until these sides fall along one straight line, the other sides \(AB\), \(A'B'\), \(\ldots\) become parallel to one another. Accordingly, the triangles \(MED\), \(ME'D'\), \(\ldots\) are similar. The segments \(ED\) are to the corresponding \(DM\), and thus the products \(ED\cdot AB\) to the products \(DM\cdot AB\), as \(1\) is to \(\operatorname{tang}\alpha\). Consequently,
\[\Sigma ED\cdot AB:\Sigma DM\cdot AB=1:\operatorname{tang}\alpha.\]

This gives
\[\begin{aligned} \Sigma EA\cdot AB&=\Sigma ED\cdot AB+\Sigma DA\cdot AB \\ &=\operatorname{cotang}\alpha\cdot \Sigma DM\cdot AB+\Sigma DA\cdot AB \\ &=2\operatorname{cotang}\alpha\cdot \Sigma MAB+h. \end{aligned}\]

Now if the system is initially in equilibrium, for every position of \(M\) we have \(\Sigma MAB=0\). It follows that \(\Sigma EA\cdot AB=h\) and that the sum is independent of \(\alpha\). But if there is no equilibrium, \(\Sigma MAB\) is not zero, at least not for every position of \(M\), so \(\Sigma EA\cdot AB\) depends on \(\alpha\). Combining this with the properties of the sum \(h\), we find the following theorem, entirely analogous to the one found for parallel forces in \Go{en-1.1-s159}{§ 159}.

\emph{Suppose we have a system of forces in a plane, and draw straight lines from a point \(M\) in the plane to the lines of action of the forces, cutting them toward the same side at equal angles of \(\alpha\). Then if, and only if, the forces balance one another, the sum of the products of each force and the part of its line of action extending from its intersection with the straight line drawn to it to the point of application of the force has the same value for every position of \(M\) and every value of \(\alpha\). The equilibrium is stable, permanent, or unstable according as this quantity is positive, zero, or negative.}

\SecKey{1.1-s162}§ 162. In the investigation just made of the stability of equilibrium between forces contained in a plane, we considered only displacements of the body that left the position of these planes unchanged, that is, rotations of the body about an axis normal to the plane. But the kind of equilibrium found for such an axis does \NFolio{MB3}{235}not in general carry over to every other axis that is not normal to the plane, so that for \Sp{two} axes making an angle with one another, the equilibrium can \Sp{be stable for one} and \Sp{unstable for the other}.

Suppose, for example, that the system consists of four forces \(P\), \(P'\), \(Q\), \(Q'\) that act in one plane and are in equilibrium. Let \(P\) and \(P'\) balance each other by themselves, and hence \(Q\) and \(Q'\) do the same, and let the first equilibrium, taken by itself, be stable and the second unstable. Now let \(A\), \(A'\), \(B\), \(B'\) be the respective points of application of the four forces. If the body is rotated about \(AA'\) as an axis, the equilibrium between the forces \(P\) and \(P'\) acting along the line \(AA'\) remains unchanged, and the forces \(Q\) and \(Q'\) become a couple that tends to move the body still farther from its initial position. If instead we rotate the body about \(BB'\), the equilibrium between \(Q\) and \(Q'\) persists, while the forces \(P\) and \(P'\) seek to restore the body to its first position. The equilibrium between the four forces is therefore unstable for the first rotation and stable for the second. It is clear, incidentally, that the condition imposed here, that all four forces act in one plane, is not essential.

Just as the system of forces we have been considering can exhibit both stability and instability depending on how the body is displaced, the same is true of every other system, with a few special exceptions, the most remarkable of which is a system of parallel forces. In the following sections we will therefore investigate in full generality the criteria for deciding whether the equilibrium of forces acting in arbitrary directions on a freely movable body is stable or unstable for a given displacement of that body. \Go{en-1.1-s135}{Sections 135} and \Go{en-1.1-s136}{136} of Chapter Eight have fully prepared the way for this investigation.

\SecKey{1.1-s163}§ 163. Every displacement of a body can be resolved into a translation parallel to itself and a rotation about a certain axis (\Go{en-1.1-s130}{§ 130}). The translation does not disturb equilibrium, but the rotation in general does. Hence, here too, where we are investigating stability, we need consider only the second part of the displacement, or the rotation.

Now we saw in \Go{en-1.1-s136}{§ 136}, \emph{c}, that as soon as the body is rotated about an \NFolio{MB3}{236}axis, the forces previously in equilibrium become equivalent to a couple whose forces \(-P_1\) and \(-P_2\), like the forces of the system, can be taken to act at two fixed points \(A_1\) and \(A_2\) of the body with constant direction and strength. Thus the equilibrium of the system will likewise be stable or unstable according as the initial equilibrium between these two forces is stable or unstable, that is, according as \(-P_2\cdot A_1A_2\) is positive or negative.

But by formulas (\emph{a}), (\emph{h}), (\emph{d}), and (\emph{e}) in \Go{en-1.1-s135}{§ 135} we have
\[-P_2\cdot A_1A_2=-rP_2=-Q=\frac{D^{2}}{-D(\alpha\varphi+\beta\chi+\gamma\psi)}.\]
The numerator of this fraction,
\[\begin{gathered} D^{2}=(f\varphi-G\psi-H\chi)^{2}+(g\chi-H\varphi-F\psi)^{2} \\ +(h\psi-F\chi-G\varphi)^{2}, \end{gathered}\]
is therefore always positive and is zero only when
\[f\varphi=G\psi+H\chi, \quad g\chi=H\varphi+F\psi, \quad h\psi=F\chi+G\varphi,\]
that is, only in the special case where the system has an axis of equilibrium and is rotated about it. The denominator \(S\) of the fraction is found to be
\[\begin{gathered} S=-D(\alpha\varphi+\beta\chi+\gamma\psi)=(f\varphi-G\psi-H\chi)\varphi \\ +(g\chi-H\varphi-F\psi)\chi+(h\psi-F\chi-G\varphi)\psi. \end{gathered}\]

\emph{The equilibrium of a system given by \(F\), \(G\), \(H\), \(f\), \(g\), \(h\)} (\Go{en-1.1-s127}{§ 127}, 4 \emph{and} \Go{en-1.1-s7}{7}) \emph{is therefore stable or unstable under rotation about an axis whose direction is given by \(\varphi\), \(\chi\), \(\psi\), according as the function of these quantities denoted by \(S\) has a positive or a negative value.}

\SecKey{1.1-s164}§ 164. If we take the axis of rotation parallel to the \(z\)-axis, then \(\varphi=0\), \(\chi=0\), \(\psi=1\), and thus
\[S=h=\Sigma(xX+yY).\]
Together with \Go{en-1.1-s160}{§ 160}, this gives us the following theorem.

\emph{When a freely movable body acted on by forces in arbitrary directions is rotated about an axis, the equilibrium between the forces is stable or unstable according as the equilibrium between their projections onto a plane cutting the axis at right angles is stable or unstable under rotation about the same axis.}

It may be worth looking at how this simple result can also be derived from simple geometrical considerations, without the help of the complicated \NFolio{MB3}{237}expression for \(S\) above.

1) Let \(AB\) (cf. \Go{en-fig-MB3_194.42_a}{Fig. 42}, \emph{a}, on p. 194) be the axis of rotation as in \Go{en-1.1-s133}{§ 133}, and imagine it vertical, as there. Let \(MN\) be a horizontal plane cutting the axis at \(A\), and \(PQ\) one of the forces of the system that balance one another. For \(PQ\), and likewise for every other force of the system, substitute its horizontal projection \(TU\), the couple of horizontal forces \(PR\) and \(TO\) lying in a vertical plane, and the vertical force \(PS\).

2) Since the points of application \(P\) and \(T\) of the forces of each couple \(PR\), \(TO\) lie on a vertical line, by \Go{en-1.1-s136}{§ 136}, \emph{e}, we can substitute for each of these couples another whose forces are also horizontal and have their points of application at two arbitrary places, say \(A\) and \(B\), on the vertical axis. Thus if the horizontal forces \(AC\) and \(BD\) (cf. \Go{en-fig-MB3_194.42_a}{Fig. 42}, \emph{b}) are the resultants of these forces acting at \(A\) and \(B\), they form a couple equivalent to all the couples \(PR\), \(TO\).

\Figs{\OneFig{MB3_237.42_b}{42, b}}
3) Before the rotation the forces \(TU\) in the horizontal plane are in equilibrium by themselves (\Go{en-1.1-s133}{§ 133}). Thus, if the body is to be rotated about \(AB\), we can substitute for all these forces two equal and directly opposite forces in the plane. The only requirement is that the product of one force and the distance from its point of application to that of the other equal the moment of the forces \(TU\) after each has been rotated in the plane through \(90^{\circ}\) about its point of application (\Go{en-1.1-s124}{§§ 124} and \Go{en-1.1-s161}{161}). Since we can thus choose one of the two forces to be substituted for \(TU\) and its point of application arbitrarily, take \(A\) as the point of application of one force and let that force, represented by \(AE\), be equal and opposite to \(AC\). This gives \(A_1\) as the point of application of the other force \(A_1E_1\), which is equal to \(AC\). Thus \(AE\) and \(AC\) are in equilibrium both initially and during the rotation, and can therefore be left out. The couples \(PR\), \(TO\) and the forces \(TU\) are accordingly equivalent throughout to the couple \(A_1E_1\), \(BD\).

4) As for the vertical forces \(PS\), their resultant must be a couple that initially balances the preceding couple \(A_1E_1\), \(BD\). If, therefore, the center of all the vertical forces except \(PS\) itself is \NFolio{MB3}{238}\(P_1\), and their resultant is \(P_1S_1\), then \(PS\) and \(P_1S_1\) form this resultant couple. By equilibrium its plane is initially parallel to the plane \(ABC\), and however the body is displaced it is always equivalent to the vertical forces.

But we can substitute any other couple that is initially equivalent to this one and whose forces are also vertical. For if two couples made up of vertical forces are equivalent and the body on which they act is rotated about a vertical axis, they remain equivalent, since such a rotation does not change the relative position of their forces.

We can therefore substitute for the couple \(PS\), \(P_1S_1\), whose forces act vertically in a plane parallel to \(ABC\), another whose forces are applied at \(A_1\) and \(B\) themselves. Let \(A_1H\) and \(BK\) (cf. \Go{en-fig-MB3_194.42_a}{Fig. 42}, \emph{b}) be these forces, let the resultant of \(A_1E_1\) and \(A_1H\) be \(A_1I\), and let the resultant of \(BD\) and \(BK\) be \(BL\). Then all the forces of the system are always equivalent to \(A_1I\) and \(BL\) during rotation about \(AB\). By the initial equilibrium, however, these last forces must initially be directly opposite, so we can also find the points that determine them outright by drawing verticals through \(E_1\) and \(D\). These will cut \(A_1B\) at \(I\) and \(L\).

5) Now that the forces of the system have been reduced to \(A_1I\) and \(BL\) for rotation about \(AB\), the equilibrium of the system for the same rotation is stable or unstable according as the equilibrium between \(A_1I\) and \(BL\) is stable or unstable, and thus according as \(A_1B\cdot BL\) is positive or negative. And since \(A\) and \(E\) are the projections of \(B\) and \(L\) onto the horizontal plane, it is stable or unstable according as \(A_1A\cdot AE\) is positive or negative, that is, according as the equilibrium between the projections \(TU\) of the forces of the system onto a plane cutting the axis of rotation at right angles is stable or unstable.

\SecKey{1.1-s165}§ 165. \Sp{Additions}. \emph{a}) The following also shows that the stability of the equilibrium of the system depends only on the stability of the equilibrium between \(AE\) and \(A_1E_1\), or between the projections of the forces onto the plane \(MN\). We resolved the forces of the system into the horizontal forces \(TU\), the couples \(PR\), \(TO\), and the vertical forces \(PS\). These three separate systems were equivalent to the three couples formed by \(AE\) and \(A_1E_1\), by \(AC\) and \(BD\), and by \(A_1H\) and \(BK\), respectively. Of these, \NFolio{MB3}{239}the second and third tend both initially and during the rotation about \(AB\) to move the axis \(AB\) itself out of its position, but not to turn the body still farther forward or back after it has been rotated about the axis out of its initial position. Only the forces \(AE\) and \(A_1E_1\) can produce such a rotation about the axis, so it is on them alone that the stability of the equilibrium of the whole system depends.

\emph{b}) Thus if the equilibrium between the horizontal forces \(TU\) turns out to be permanent, so that we can leave these forces out altogether and reduce the forces of the system to just the two couples \(AC\), \(BD\) and \(A_1H\), \(BK\), we can call the equilibrium of the system neither stable nor unstable. But it is also not permanent, since in the rotation those two couples tend to move the axis itself out of its position. This special case thus establishes a new kind of equilibrium, which, to have a name for it, I will call \Sp{neutral equilibrium}.

If we wished to substitute just two forces for all the forces of the system in such an equilibrium, these would have to be infinitely large and parallel to the axis of rotation itself. For the closer the equilibrium among the \(TU\) comes to the permanent state, if as before we always take
\[A_1E_1=-AE=AC,\]
the closer \(A_1\) moves to \(A\). Consequently, \(A_1B\) approaches the vertical position more closely, and
\[BL=-A_1I=\frac{A_1B}{A_1A}\cdot BD\]
increases without bound.

If the system changes gradually so that the point \(A_1\) on the line \(AC\) passes through \(A\) from one side of \(A\) to the other, the equilibrium becomes unstable if it was stable before, and conversely. Just as there are two ways to go from positive to negative, one through zero and the other through the infinitely large, so there are two transitions from stable to unstable equilibrium. One is permanent equilibrium, where no forces at all need to be added if equilibrium is to be preserved when the body rotates. The other is neutral equilibrium, where two infinitely large forces must be added.

\emph{c}) For rotation about an axis given in general by \(\varphi\), \(\chi\), \(\psi\), the equilibrium of the system will be neutral if the function denoted in \NFolio{MB3}{240}\Go{en-1.1-s163}{§ 163} by \(S\) is zero and we do not also have \(D=0\), that is, if it is not also the case that the system has an axis of equilibrium about which the body is rotated. For then
\[Q=P_2\cdot A_1A_2=\infty,\]
so each of the two forces equivalent to the system during the rotation is infinitely large. And by the formula that follows from (\emph{h}) and (\emph{i}) in \Go{en-1.1-s135}{§ 135},
\[D^{2}=Q^{2}(1-\varkappa^{2}), \quad \varkappa=1,\]
the angle whose cosine is \(\varkappa\) is zero, that is, the line along which the two forces are to be applied becomes parallel to the axis of rotation (\Go{en-1.1-s136}{§ 136}, \emph{b}), in agreement with what we found above.

\SecKey{1.1-s166}§ 166. As we already noted in passing in \Go{en-1.1-s162}{§ 162}, the equilibrium of one and the same system of forces can be stable or unstable depending on the position of the axis about which the body is rotated. The function that determines the state of equilibrium in each case,
\[S=f\varphi^{2}+g\chi^{2}+h\psi^{2}-2F\chi\psi-2G\psi\varphi-2H\varphi\chi,\]
shows the same thing. As we vary the values assigned to the quantities \(\varphi\), \(\chi\), \(\psi\) that determine the direction of the axis, keeping \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) unchanged, it takes both positive and negative values in general. To see more closely how this happens, let us first put this function into a simpler form. We have
\[\begin{aligned} f\varphi^{2}-2G\psi\varphi-2H\varphi\chi&=f(\varphi^{2}-2\frac{G\psi+H\chi}{f}\varphi) \\ &=f\varphi'^{2}-\frac{(G\psi+H\chi)^{2}}{f}, \end{aligned}\]
if we put
\[f\varphi-G\psi-H\chi=f\varphi'.\]
This gives
\[fS=f^{2}\varphi'^{2}-g'\psi^{2}-h'\chi^{2}-2F'\chi\psi,\]
where for brevity we have set
\[G^{2}-hf=g', \quad H^{2}-fg=h', \quad Ff+GH=F'.\]
Further,
\[h'\chi^{2}+2F'\chi\psi=h'(\chi+\frac{F'}{h'}\psi)^{2}-\frac{F'^{2}}{h'}\psi^{2}.\]

\NFolio{MB3}{241}So let
\[h'\chi+F'\psi=h'\chi' \text{ and } F'^{2}-g'h'=f''\]
as well. Then
\[S=f\varphi'^{2}-\frac{h'}{f}\chi'^{2}+\frac{f''}{fh'}\psi^{2},\]
and thus, by introducing the variables \(\varphi'\) and \(\chi'\) in place of \(\varphi\) and \(\chi\), we have expressed \(S\) as a sum of three squares.

Now since, as the position of the axis of rotation varies, the values of \(\varphi\), \(\chi\), \(\psi\), and hence those of \(\varphi'\), \(\chi'\), \(\psi\), can stand in every possible ratio to one another, \(S\) is always positive, and consequently the equilibrium \Sp{is stable for every axis of rotation}, if \(f\), \(-h'\), and \(-f''\) are all positive. On the other hand \(S\) is always negative, and the equilibrium \Sp{is unstable for every axis}, if \(f\), \(h'\), \(f''\) are negative. The equilibrium is therefore of the same kind for every axis if \(h'\) and \(f''\) are negative, and it is stable or unstable according as \(f\) is positive or negative.

\SecKey{1.1-s167}§ 167. Form \(f'\), \(G'\), \(H'\), \(g''\), \(h''\) in the same way as \(g'\), \(h'\), \(F'\), \(f''\) were derived from \(f\), \(\ldots\), \(H\), so that in all we have
\[\EqKey{en-eq-1181-4}\EqKey{en-eq-1181-2}\EqKey{en-eq-1181-3}\begin{gathered} \text{(1)}\quad f'=F^{2}-gh, \qquad \text{(4)}\quad F'=Ff+GH, \\ \text{(2)}\quad g'=G^{2}-hf, \qquad \text{(5)}\quad G'=Gg+HF, \\ \text{(3)}\quad h'=H^{2}-fg, \qquad \text{(6)}\quad H'=Hh+FG, \end{gathered}\]
\[\EqKey{en-eq-1181-7}f''=F'^{2}-g'h' \tag{7}\]
\[\EqKey{en-eq-1181-8}g''=G'^{2}-h'f' \tag{8}\]
\[\EqKey{en-eq-1181-9}h''=H'^{2}-f'g'. \tag{9}\]
Substituting for \(g'\), \(h'\), \(F'\) in \Go{en-eq-1181-7}{(7)} their values from \Go{en-eq-1181-2}{(2)}, \Go{en-eq-1181-3}{(3)}, and \Go{en-eq-1181-4}{(4)} gives
\[\EqKey{en-eq-1181-10}f''=Rf, \tag{10}\]
where
\[R=F^{2}f+G^{2}g+H^{2}h+2FGH-fgh\]
is the symmetric function of \(f\), \(g\), \(h\), \(F\), \(G\), \(H\) which, when set equal to zero, expresses the condition for an axis of equilibrium to exist (\Go{en-1.1-s131}{§ 131}).

In the same way we find
\[\EqKey{en-eq-1182-11}\EqKey{en-eq-1182-12}\text{(11)}\quad g''=Rg, \qquad \text{(12)}\quad h''=Rh.\]

Now if \(h'\) and \(f''\) are negative (\Go{en-1.1-s166}{§ 166}), then \(g'\) is also negative by \Go{en-eq-1181-7}{(7)}. Since \(g'\) and \(h'\) are negative, it follows from \Go{en-eq-1181-2}{(2)} and \Go{en-eq-1181-3}{(3)} \NFolio{MB3}{242}that \(f\), \(g\), \(h\) have the same sign. Hence by \Go{en-eq-1181-10}{(10)}, \Go{en-eq-1182-11}{(11)}, and \Go{en-eq-1182-12}{(12)}, \(g''\) and \(h''\) must have the same sign as \(f''\) and so must be negative. By \Go{en-eq-1181-8}{(8)} or \Go{en-eq-1181-9}{(9)} it further follows that \(f'\) is negative, just like \(g'\) and \(h'\).

From this and from the symmetry with which the quantities \(f''\), \(g''\), \(h''\), \(f'\), \(g'\), \(h'\) are formed, we conclude as follows.

\emph{If, of the six quantities \(f'\), \(g'\), \(h'\), \(f''\), \(g''\), \(h''\), one of the first three (for example \(h'\)) and a noncorresponding one of the last three (for example \(f''\)) are negative, the other four are negative as well, and \(f\), \(g\), \(h\) have the same sign. The equilibrium is then of the same kind for every displacement of the body, and is stable or unstable according as the common sign of \(f\), \(g\), \(h\) is positive or negative.}

\SecKey{1.1-s168}§ 168. There are also some other noteworthy relations between the quantities \(F\), \(\ldots\), \(H'\) and \(f\), \(\ldots\), \(h''\). To find them, let us return to equations (\emph{d}) in \Go{en-1.1-s135}{§ 135}, namely
\[\left\{\begin{aligned} -f\varphi+H\chi+G\psi&=D\alpha, \\ H\varphi-g\chi+F\psi&=D\beta, \\ G\varphi+F\chi-h\psi&=D\gamma \end{aligned}\right., \tag{\emph{d}}\]
which express \(\alpha\), \(\beta\), \(\gamma\) in terms of \(\varphi\), \(\chi\), \(\psi\), and try to use them to express \(\varphi\), \(\chi\), \(\psi\) in terms of \(\alpha\), \(\beta\), \(\gamma\). Indeed, to eliminate \(\chi\) and \(\psi\), multiply these equations by \(a\), \(b\), \(c\), add them, and set
\[\begin{aligned} aH-bg+cF&=0, \\ aG+bF-ch&=0 \end{aligned}\]
to determine \(a:b:c\). It follows that
\[(-af+bH+cG)\varphi=D(a\alpha+b\beta+c\gamma).\]
But the first two of these equations give
\[a:b:c=-f':H':G',\]
so substituting these proportional values of \(a\), \(b\), \(c\) in the third gives
\[(ff'+HH'+GG')\varphi=D(-f'\alpha+H'\beta+G'\gamma). \tag{\emph{A}}\]

Substituting them in the first two equations themselves gives the identities
\[-Hf'-gH'+FG'=0, \quad -Gf'+FH'-hG'=0,\]
and we find similar identities when we eliminate \(\psi\), \(\varphi\) and \(\varphi\), \(\chi\) from (\emph{d}).

\NFolio{MB3}{243}Now by (\emph{A}) we have
\[ff'+GG'+HH'=0\]
when \(\alpha\), \(\beta\), \(\gamma\) are zero. On the same assumption, then, setting the function \(ff'+GG'+HH'\) equal to zero gives the result of eliminating \(\varphi\), \(\chi\), \(\psi\) from (\emph{d}), that is, from equations \Go{en-eq-944-8}{(8)} in \Go{en-1.1-s127}{§ 127}. It must therefore be the same, at least up to sign, as the symmetric function of \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) found in \Go{en-1.1-s131}{§ 131}, 16, and denoted above by \(R\). In fact it turns out not to differ from \(R\) even in sign, so
\[ff'+GG'+HH'=R,\]
and likewise by symmetry
\[\begin{aligned} gg'+HH'+FF' &=R, \\ hh'+FF'+GG' &=R. \end{aligned}\]

Thus we have
\[\left\{\begin{aligned} -f'\alpha+H'\beta+G'\gamma &=R\varphi:D, \\ \text{and likewise we find:} & \\ H'\alpha-g'\beta+F'\gamma &=R\chi:D, \\ G'\alpha+F'\beta-h'\gamma &=R\psi:D, \end{aligned}\right. \tag{d*}\]
after eliminating \(\psi\), \(\varphi\) and \(\varphi\), \(\chi\) from (\emph{d}).

But we can form these equations directly from the preceding equations (\emph{d}) by interchanging \(\alpha\), \(\beta\), \(\gamma\) with \(\varphi\), \(\chi\), \(\psi\), replacing \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) by \(F'\), \(G'\), \(H'\), \(f'\), \(g'\), \(h'\), and \(D\) by \(R:D\). Now proceed in the same way with equations (\emph{d}*). Set the function formed from \(F'\), \(G'\), \(H'\), \(f'\), \(g'\), \(h'\) in the same way that \(R\) was formed from \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) equal to \(R'\), so that we write \(R':(R:D)\) for \(R:D\). Then, if \(F''\), \(G''\), \(H''\), \(f''\), \(g''\), \(h''\) denote the same functions of \(F'\), \(G'\), \(H'\), \(f'\), \(g'\), \(h'\) as \(F'\), \(G'\), \(H'\), \(f'\), \(g'\), \(h'\) are of \(F\), \(G\), \(H\), \(f\), \(g\), \(h\), we must also have
\[\left\{\begin{aligned} -f''\varphi+H''\chi+G''\psi &=R'D\cdot \alpha:R, \\ H''\varphi-g''\chi+F''\psi &=R'D\cdot \beta:R, \\ G''\varphi+F''\chi-h''\psi &=R'D\cdot \gamma:R. \end{aligned}\right. \tag{d**}\]

Now since any two of the three quantities \(\varphi\), \(\chi\), \(\psi\) are independent of one another, their coefficients and those of the dependent quantities \(\alpha\), \(\beta\), \(\gamma\) in equations (\emph{d}**) must stand in the same ratios to one another as in (\emph{d}). Consequently,
\[f'':f=H'':H=G'':G=g'':g=F'':F=h'':h=R':R.\]

But by eliminating \(f'\) from the two equations
\[\begin{aligned} R &=ff'+HH'+GG', \\ 0 &=-Hf'-gH'+FG' \end{aligned},\]
\NFolio{MB3}{244}we find
\[RH=h'H'+F'G'=H''.\]

Therefore
\[R'=R^{2}\]
and
\[\begin{aligned} f''&=Rf, & g''&=Rg, & h''&=Rh, \\ F''&=RF, & G''&=RG, & H''&=RH. \end{aligned}\]

\SecKey{1.1-s169}§ 169. If the conditions given at the end of \Go{en-1.1-s167}{§ 167} are not satisfied, \(S\) (\Go{en-1.1-s166}{§ 166}) can take either positive or negative values, and therefore also zero, depending on the choice of \(\varphi\), \(\chi\), \(\psi\). In that case the axes determined by the equation \(S=0\), when drawn through one and the same point, for example the origin of the coordinates, form \Sp{a conical surface of the second degree}. Its vertex is that point, and we find its equation in rectangular coordinates by substituting those coordinates in the equation \(S=0\) for the quantities \(\varphi\), \(\chi\), \(\psi\) to which they are proportional.

Here and in the following sections we consider only axes through the origin of the coordinates, since the equilibrium is of the same kind for any two parallel axes (\Go{en-1.1-s163}{§ 163}). For each axis lying in the surface of the cone itself we have \(S=0\), hence \(Q=\infty\), and the equilibrium is neutral (\Go{en-1.1-s165}{§ 165}, \emph{c}). For all axes lying inside the cone, \(S\) has the same sign, and for all those lying outside it has the opposite sign. Thus the equilibrium is stable for one set of axes and unstable for the other.

\emph{Thus in the general case, where the equilibrium is sometimes stable and sometimes unstable, a conical surface separates the axes of the one from those of the other.}

But we cannot decide straightaway whether the axes inside or those outside this surface are the ones for which the equilibrium is stable. For if we retain the points of application and the intensities of the forces but reverse their directions, which once again produces equilibrium, the values of \(F\), \(G\), \(H\), \(f\), \(g\), \(h\) change to values equally large and opposite in sign, and so does the value of \(S\), since it is a linear function of these quantities. The equation \(S=0\) therefore stays unchanged, and so does the conical surface. But for values of \(\varphi\), \(\chi\), \(\psi\) for which \(S\) formerly had a positive value, it now has a negative one, and conversely. \NFolio{MB3}{245}Thus if in the first equilibrium the axes inside the cone were the ones for which it was stable, in the second it is stable for those outside, and conversely.

\SecKey{1.1-s170}§ 170. The function \(S\), which is of the second degree in \(\varphi\), \(\chi\), \(\psi\), and which by the foregoing can in general be expressed as a sum of \Sp{three squares}, can in special cases be resolved into just \Sp{two squares}. Then the equivalent form
\[f\varphi'^{2}-\frac{h'}{f}\chi'^{2}+\frac{R}{h'}\psi^{2},\]
with the integral rational function \(R\) written in place of the previous \(f'':f\), must also be capable of being resolved into two squares. But since \(\varphi'^{2}\), \(\chi'^{2}\), \(\psi^{2}\) are independent of one another, this is possible only if one of the three coefficients \(f\), \(-h':f\), \(R:h'\) of these squares is zero. Now the first cannot be zero, since the second would then be \(\infty\), nor can the second, since the third would then be \(\infty\). So all that remains is to set the third equal to zero. The condition for \(S\) to be expressible as a sum of two squares is therefore
\[R=0,\]
that is, \emph{the system must have an axis of equilibrium.}

In the expression for \(S\) now made up of only two squares,
\[S=f\varphi'^{2}-\frac{h'}{f}\chi'^{2}=\frac{1}{f}(f^{2}\varphi'^{2}-h'\chi'^{2}),\]
there are three cases to distinguish, according as the coefficients of the two squares are 1) both positive, 2) both negative, or 3) of opposite signs.

In the first case \(f\) is positive and \(h'\) negative. Since \(R=0\), equations \Go{en-eq-1181-10}{(10)} and \Go{en-eq-1182-11}{(11)} in \Go{en-1.1-s167}{§ 167} give \(f''\) and \(g''\) zero, so that by \Go{en-eq-1181-7}{(7)} and \Go{en-eq-1181-8}{(8)} we have \(F'^{2}=g'h'\) and \(G'^{2}=h'f'\). Thus \(g'\) and \(f'\) are also negative, and \(h\) and \(g\) are positive by \Go{en-eq-1181-2}{(2)} and \Go{en-eq-1181-3}{(3)}. The equilibrium is then stable for every axis except the one for which \(\varphi'=0\) and \(\chi'=0\), that is,
\[f\varphi-H\chi-G\psi=0\quad\text{ and }\quad h'\chi+F'\psi=0.\]
Now the first of these two equations is the first of the three equations of condition \Go{en-eq-944-8}{(8)} in \Go{en-1.1-s127}{§ 127} when the axis determined by \(\varphi\), \(\chi\), \(\psi\) is an axis of equilibrium. Since we now have \(R=0\) and hence \NFolio{MB3}{246}\[H''=H'h'+F'G'=0,\]
we can also write the second equation as
\[G'\chi-H'\psi=0,\]
which comes from eliminating \(\varphi\) from the second and third of those three equations. Thus the ratios between \(\varphi\), \(\chi\), \(\psi\) that follow from \(\varphi'=0\) and \(\chi'=0\) belong to the axis of equilibrium that the system has in this case. But when the axis of equilibrium is taken as the axis of rotation, the equilibrium is permanent.

In the second case \(f\) and \(h'\) are both negative, and we find, in much the same way as before, that \(g\), \(h\), \(f'\), \(g'\) are negative as well. The equilibrium is then unstable for every axis except when \(\varphi'\) and \(\chi'\) are both zero, that is, for the axis of equilibrium, for which the equilibrium is permanent.

Finally, in the third case \(h'\) is positive. Since \(G'^{2}=h'f'\) and \(F'^{2}=g'h'\), \(f'\) and \(g'\) are therefore also positive, and we can resolve \(S\) into two factors,
\[S=\frac{1}{f}(f\varphi'+\sqrt{h'}\cdot \chi')(f\varphi'-\sqrt{h'}\cdot \chi').\]

Set each factor separately equal to zero, express \(\varphi'\) and \(\chi'\) in it in terms of \(\varphi\), \(\chi\), \(\psi\), and substitute \(x\), \(y\), \(z\) for \(\varphi\), \(\chi\), \(\psi\). This gives the equations of two planes through the origin of the coordinates. Along the line where they intersect both factors are zero at once, so \(\varphi'=0\) and \(\chi'=0\). Hence this line is the axis of equilibrium.

\emph{The two planes now divide space into four regions which lie opposite one another in pairs. The equilibrium is stable or unstable according as the axis of rotation lies in one or the other of these pairs. For axes lying in either of the two planes themselves the equilibrium is neutral, except for the axis that coincides with the line of intersection of the planes, for which it is permanent.}

\SecKey{1.1-s171}§ 171. It remains to examine the still more special case in which \(S\) reduces to a \Sp{single square}. In the expression for \(S\) already reduced to two squares in \Go{en-1.1-s170}{§ 170}, this happens only if, in addition to that expression's equation \(R=0\), we also have \(h'=0\), which gives
\[S=f\varphi'^{2}=\frac{1}{f}(f\varphi-H\chi-G\psi)^{2}.\]
But with \(R=0\), all six quantities \(F''\), \(G''\), \(H''\), \(f''\), \(g''\), \(h''\) are \NFolio{MB3}{247}zero, so that if \(h'=0\) as well, we can easily infer from the formulas in \Go{en-1.1-s167}{§§ 167} and \Go{en-1.1-s168}{168} that \(F'\), \(G'\), \(H'\), \(f'\), \(g'\) are also zero. By \Go{en-eq-1181-4}{(4)} in \Go{en-1.1-s167}{§ 167} we then have
\[f=-GH:F,\]
which gives \(S\) the symmetric expression
\[S=-FHG\left(\frac{\varphi}{F}+\frac{\chi}{G}+\frac{\psi}{H}\right)^{2}.\]

Here, then, the equilibrium is of the same kind for all axes, stable or unstable according as the product \(FGH\) is negative or positive, or, what comes to the same thing, according as \(f\), \(g\), \(h\), which now have the same sign, are positive or negative. There is an exception, however, for the axes for which \(S=0\), which therefore lie in the plane whose equation is
\[\frac{x}{F}+\frac{y}{G}+\frac{z}{H}=0.\]
For by \Go{en-1.1-s134}{§ 134}, under the conditions \(F'=0\), \(G'=0\), \(H'=0\) that now hold, all axes in this plane are axes of equilibrium, and the equilibrium is therefore permanent for each of them.

\ShortRule
\Head{\HeadMark{1.1-h1208}{Chapter Ten. On Maxima and Minima at Equilibrium}Chapter Ten.\NL On Maxima and Minima at Equilibrium.}
\SecKey{1.1-s172}§ 172. As we saw in Chapter Nine, equilibrium among several forces acting on a freely movable body has the following property. If the body is rotated about an axis, in either sense, while the forces continue to act at their points of application in directions that remain parallel to their original directions, then in both cases the forces tend either to bring the body back toward its position of equilibrium or to move it still farther away. The analogy between this property of equilibrium and the characteristics of \NFolio{MB3}{248}\Sp{the greatest and least values of a variable quantity} is plain. For if, for example, we have a plane curve and move along it in either direction from the point with the greatest ordinate, we approach the axis of abscissas each time. But we move away from it if we start at the point whose ordinate is least. We may therefore expect that at equilibrium too some function of the quantities determining the system of forces will be a maximum or a minimum, and that if this function is, say, a maximum at stable equilibrium, it will turn out to be a minimum at unstable equilibrium.

\SecKey{1.1-s173}§ 173. Indeed, we have already observed (\Go{en-1.1-s157}{§ 157}, \emph{a}) that at equilibrium between two equal and opposite forces \(P_1\) and \(P_2\), the line \(A_1A_2\) joining the points of application of the forces must be so placed that, measured in the direction of the forces, it has its \Sp{greatest possible positive or negative value}. For if the direction of \(P_2\) is taken as positive, the line \(A_1A_2\) measured in that direction, that is, \(A_1A_2\cos(A_1A_2^{\wedge}P_2)\), must be a positive maximum at stable equilibrium and a negative maximum or a minimum at unstable equilibrium.

But if, relative to a rectangular coordinate system, \(P_1\), \(P_2\) and \(A_1\), \(A_2\) are expressed by \((X_1, Y_1, Z_1)\), \((X_2, Y_2, Z_2)\) and \((x_1, y_1, z_1)\), \((x_2, y_2, z_2)\), we have
\[\begin{aligned} A_1A_2\cdot P_2\cdot \cos(A_1A_2^{\wedge}P_2)&=(x_2-x_1)X_2+(y_2-y_1)Y_2+(z_2-z_1)Z_2 \\ &=x_1X_1+x_2X_2+y_1Y_1+y_2Y_2+z_1Z_1+z_2Z_2. \end{aligned}\]

Thus this expression too, if the coordinates of the points of application are allowed to vary so that the distance
\[\sqrt{(x_2-x_1)^{2}+(y_2-y_1)^{2}+(z_2-z_1)^{2}}\]
between these points stays constant, is a maximum at stable equilibrium and a minimum at unstable equilibrium.

If the two forces and their points of application lie in the plane of \(x\) and \(y\), and the body is displaced so that the points remain in this plane, the function
\[x_1X_1+x_2X_2+y_1Y_1+y_2Y_2\]
is the one that has its greatest or least value at equilibrium.

\SecKey{1.1-s174}\NFolio{MB3}{249}§ 174. Just as in Chapter Nine we judged the stability of every other system by the criteria for the stability of the equilibrium of a system of only two forces, so now, from the function just found that is a maximum or a minimum at equilibrium between \Sp{two} forces, we can derive the corresponding function for \Sp{every other system}.

If a system of forces in a plane is in equilibrium and remains so even when the body rotates about an axis normal to the plane, then
\[\sum(xX+yY)=0\]
(\Go{en-1.1-s122}{§ 122}). But this equation holds between the coordinates of the points of application referred to a fixed system of axes, which therefore change as the body rotates, both initially and during the rotation itself. For every new position into which the system of these points is brought relative to the forces brings equilibrium with it and can therefore be taken as an initial position.

In general, however, the initial equilibrium is lost and the system becomes equivalent to two forces \(P_1\) and \(P_2\). We must determine them and their points of application \(A_1\) and \(A_2\) (\Go{en-1.1-s124}{§ 124}) so that they likewise balance one another initially, and so that initially \(h=h_1\), where
\[h=\sum(xX+yY)\]
and
\[h_1=A_1A_2\cdot P_2=x_1X_1+y_1Y_1+x_2X_2+y_2Y_2\]
(\Go{en-1.1-s173}{§ 173}).

Now for the same reason as before, the equation \(h=h_1\) holds also during the rotation, or, to put it more generally, whenever the coordinates of all the points of application are changed so that the distances between them remain constant. For the equilibrium of the new system formed by adding to the previous one the forces \(P_1\) and \(P_2\) acting in the opposite directions at \(A_1\) and \(A_2\) persists during rotation as well.

Thus, since \(h=h_1\) throughout, and since \(h_1\) is a maximum at stable equilibrium between \(P_1\) and \(P_2\), and thus also at stable equilibrium between \((X, Y)\), \((X', Y')\), \(\ldots\), and a minimum at unstable equilibrium, the same must hold for \(h\).

\emph{At equilibrium between forces in a plane, the function} \NFolio{MB3}{250}\[\sum(xX+yY)\]
\emph{is therefore a maximum or a minimum, the former at stable equilibrium and the latter at unstable equilibrium.}

\SecKey{1.1-s175}§ 175. In much the same way, for a system of forces in space we can find a function that is a maximum or a minimum when the forces balance one another. Let \(P_1\) and \(P_2\) be the two forces that, applied at \(A_1\) and \(A_2\), are initially in equilibrium with one another, just as the forces of the system are, and that become equivalent to the system during the subsequent rotation about an axis determined by \(\varphi\), \(\chi\), \(\psi\) (\Go{en-1.1-s136}{§ 136}, \emph{c}). Thus, when added to the system in the opposite directions, these forces produce a system whose equilibrium is preserved during rotation about the same axis. Then we must have (\Go{en-1.1-s127}{§ 127}, 8)
\[\begin{aligned} \varphi\cdot \sum(yY+zZ)&=\psi\cdot \sum xZ+\chi\cdot \sum xY, \\ \chi\cdot \sum(zZ+xX)&=\varphi\cdot \sum yX+\psi\cdot \sum yZ, \\ \psi\cdot \sum(xX+yY)&=\chi\cdot \sum zY+\varphi\cdot \sum zX. \end{aligned}\]
In these equations the summation sign extends over both the forces of the original system and the forces \(-P_1\) and \(-P_2\). And since equilibrium persists between \(-P_1\), \(-P_2\) and the forces of the system, the same reasoning as in \Go{en-1.1-s174}{§ 174} shows that these equations hold both for the initial values of the coordinates and for the values to which the rotation changes them.

Multiply these three equations by \(\varphi\), \(\chi\), \(\psi\), respectively, and add them. Taking into account that
\[\begin{gathered} \varphi^{2}xX+\chi^{2}yY+\psi^{2}zZ+\chi\psi(yZ+zY)+\psi\varphi(zX+xZ)+\varphi\chi(xY+yX) \\ =(\varphi x+\chi y+\psi z)(\varphi X+\chi Y+\psi Z), \end{gathered}\]
and that
\[\varphi^{2}+\chi^{2}+\psi^{2}=1,\]
we find
\[\sum(xX+yY+zZ)=\sum[(\varphi x+\chi y+\psi z)(\varphi X+\chi Y+\psi Z)],\]
an equation that, like the preceding three, holds both initially and during the subsequent rotation.

Now \(\varphi\), \(\chi\), \(\psi\) and the forces \((X, Y, Z)\), \((X', Y', Z')\), \(\ldots\) remain unchanged during the rotation. So do the orthogonal projections of the points of application onto the axis of rotation, since they are the centers of the circles the points of application describe about that axis. Hence the projections onto the same axis of the \NFolio{MB3}{251}straight lines drawn from the origin of the coordinates to the points of application do not change either, and these projections are \(\varphi x+\chi y+\psi z\), \(\varphi x'+\chi y'+\psi z'\), \(\ldots\). It follows from the last equation we found that the sum \(\sum(xX+yY+zZ)\) also stays constant. But if we let the summation sign cover only the forces of the original system, this sum is
\[\sum(xX+yY+zZ)-(x_1X_1+x_2X_2+y_1Y_1+y_2Y_2+z_1Z_1+z_2Z_2),\]
and thus it takes the form of a difference. The two sums forming this constant difference must therefore reach their greatest and least values at the same time.

Now the sum
\[x_1X_1+x_2X_2+y_1Y_1+y_2Y_2+z_1Z_1+z_2Z_2\]
has its greatest positive value at stable equilibrium and its greatest negative value, equal to the positive one in absolute value, at unstable equilibrium between \(P_1\) and \(P_2\) (\Go{en-1.1-s173}{§ 173}). Consequently the same holds at stable or unstable equilibrium between the forces of the system.

\emph{Thus the sum}
\[\sum(xX+yY+zZ)\]
\emph{is likewise a maximum at stable equilibrium between the forces of the system and a minimum at unstable equilibrium.}

\SecKey{1.1-s176}§ 176. We can reach this result still more quickly with the help of the formula found in \Go{en-1.1-s174}{§ 174} for the maximum or minimum at equilibrium of a system in a plane. If the forces \((X, Y, Z)\), \((X', Y', Z')\), \(\ldots\) acting at the points \((x, y, z)\), \((x', y', z')\), \(\ldots\) are in equilibrium, so are their projections onto the plane of \(x\) and \(y\), that is, the forces \((X, Y, 0)\), \(\ldots\) acting at the points \((x, y, 0)\), \(\ldots\) (\Go{en-1.1-s68}{§ 68}). And if we rotate the body about an axis normal to this plane, that is, parallel to the \(z\)-axis, the function \(\sum(xX+yY)\) is a maximum at stable equilibrium and a minimum at unstable equilibrium of the forces \((X, Y, 0)\), \(\ldots\), and consequently of the forces \((X, Y, Z)\), \(\ldots\) as well (\Go{en-1.1-s164}{§ 164}). Further, since the coordinates \(z\), \(\ldots\), and thus also the sum \(\sum zZ\), stay unchanged during this rotation, under the same conditions \(\sum(xX+yY+zZ)\) is also a maximum or a minimum. But if we denote the forces by \(P\), \(P'\), \(\ldots\), their points of application by \(A\), \(A'\), \(\ldots\), and the origin of the coordinates by \(O\), this sum equals
\[\sum OA\cdot P\cdot \cos(OA^{\wedge}P)\]
and is therefore independent of the system of coordinate axes drawn through \(O\). It is thus a maximum or a minimum even if the \NFolio{MB3}{252}body is rotated about another axis that is not parallel to the \(z\)-axis.

\Sp{Addition}. If a perpendicular dropped from \(O\) to the line of action of \(P\) meets it at \(M\) (cf. \Go{en-fig-MB3_252.47}{Fig. 47}), then
\[MA=OA\cdot \cos(OA^{\wedge}P),\]
and the preceding sum is \(\sum MA\cdot P\). Now displace the body, so that \(A\) moves to \(A_1\), and let \(M_1\) be the foot of the perpendicular from \(O\) to the new line of action of \(P\). The sum then becomes \(\sum M_1A_1\cdot P\). But since the lines of action of \(P\) in the first and second positions of the body are parallel, \(OMM_1\) is a plane normal to the line of action of \(P\). Thus we can also find the sum that is a maximum or a minimum at equilibrium by drawing planes through a fixed point \(O\) to cut the lines of action of the forces at right angles, then multiplying each force by the part of its line of action from its intersection with the plane normal to it to its point of application and adding these products.

\Figs{\OneFig{MB3_252.47}{47}}
Since the lines of action of the forces remain parallel to their original positions, the planes drawn through \(O\) are fixed, just as \(O\) itself is. But it is easy to see that we can replace the planes that all meet at \(O\) with any other fixed planes normal to the lines of action of the forces. For if the line of action of \(P\) is cut at \(N\) by a plane normal to it that does not pass through \(O\), the difference is
\[MA\cdot P-NA\cdot P=MN\cdot P,\]
so it is constant because both \(P\) and the distance \(MN\) between the two fixed planes are constant. Hence the difference between the sums \(\sum MA\cdot P\) and \(\sum NA\cdot P\) is also constant, and one is a maximum or a minimum at the same time as the other. Thus we have the following.

\emph{Suppose that several forces acting on a freely movable body balance one another, and that we imagine each force's line of action cut at right angles by a fixed plane and multiply each force by the part of its line of action from its intersection with the plane normal to it to its point of application. Then if we rotate the body about an arbitrary axis, to one side or the other, the sum of those} \NFolio{MB3}{253}\emph{products, which changes with the rotation, has a maximum or a minimum at the initial equilibrium itself. It has a maximum if the equilibrium is stable for that rotation and a minimum if it is unstable.}

\ShortRule
\Head{\HeadMark{1.1-h1231}{The Principle of Virtual Velocities}The Principle of Virtual Velocities}
\SecKey{1.1-s177}§ 177. Every displacement of a body can be resolved into a rotation about an axis and a translation parallel to itself. Now if the forces acting on a body are in equilibrium, and the body is rotated about an axis, the sum \(\sum(xX+yY+zZ)\) is a maximum or a minimum at the equilibrium position itself, as we have just shown. But if the body is translated parallel to itself, and the point that initially coincided with the origin of the coordinates then takes up the position \((a, b, c)\), the sum in question equals
\[\sum[(x+a)X+(y+b)Y+(z+c)Z]=\sum(xX+yY+zZ)\]
because \(\sum X=0\), \(\sum Y=0\), \(\sum Z=0\) (\Go{en-1.1-s66}{§ 66}), and therefore does not change. For this reason, and by the familiar nature of maxima and minima, the sum will not change at all if the body is displaced from the position of equilibrium by an infinitesimal amount in any way. That is,
\[\sum(Xdx+Ydy+Zdz)=0,\]
provided only that the differentials \(dx\), \(dy\), \(dz\), \(dx'\), \(dy'\), \(dz'\), \(\ldots\) are taken so that the distances between the points \((x, y, z)\), \((x', y', z')\), \(\ldots\) remain unchanged.

But \(Xdx+Ydy+Zdz\) is equal to the product of the force \((X, Y, Z)\) and the path taken by its point of application \((x, y, z)\) in the infinitesimal displacement of the body, projected onto the direction of the force. So we can also say the following.

\emph{If a system of forces acting on a freely movable body is in equilibrium and the body is displaced by an infinitesimal amount, the sum of the products of each force and the path of its point of application measured in the direction of the force is always zero.}

The paths traversed in an infinitesimal interval of time by the points of a moving body are proportional to the velocities of the points at that time. Accordingly, these paths, measured in the directions of the forces applied at \NFolio{MB3}{254}the points that describe the paths, are called the \Sp{virtual velocities} of the points. The theorem stating that at equilibrium the sum of the forces multiplied by the virtual velocities of their points of application is zero is accordingly called \Sp{the principle of virtual velocities}.

\SecKey{1.1-s178}§ 178. The chain of reasoning by which we climbed step by step to this principle is fairly complicated. Yet the simplicity of the principle makes a proof of matching simplicity desirable, and it is interesting in its own right to see how the principle is confirmed in the simplest cases. I will therefore add the following proof, \emph{as short as possible and based on the first principles of statics}.

1) Let \(P\) and \(P'\) (cf. \Go{en-fig-MB3_254.48}{Fig. 48}) be two forces balancing one another, and let \(A\) and \(A'\) be their points of application, which an infinitesimal displacement brings to \(B\) and \(B'\), so that \(B\) lies infinitely close to \(A\) and \(B'\) to \(A'\), and \(BB'=AA'\). Let the projections of \(B\) and \(B'\) onto \(AA'\) be \(C\) and \(C'\). Since the angle between \(BB'\) and \(AA'\) is infinitesimal,
\[CC'=BB'=AA',\]
and hence \(AC=A'C'\). But by equilibrium the forces \(P\) and \(P'\) are equal, and their directions along the line \(AA'\) are directly opposite, so \(AC\) and \(A'C'\) are the virtual velocities of their points of application. Thus if we take each force as positive, and the virtual velocities as positive or negative according as they have the same or opposite directions as their corresponding forces, we have
\[P\cdot AC+P'\cdot A'C'=0,\]
which proves the principle for the simplest case.

\Figs{\OneFig{MB3_254.48}{48}}
2) Let \(P\), \(P'\), \(P''\), \(\ldots\) (cf. \Go{en-fig-MB3_255.49}{Fig. 49}) be several forces acting at the same point \(A\) of a body and balancing one another. Let a displacement of the body bring \(A\) to \(B\), and let the projections of \(B\) onto the initial lines of action \NFolio{MB3}{255}of the forces be \(C\), \(C'\), \(C''\), \(\ldots\), so that \(AC\), \(AC'\), \(AC''\), \(\ldots\) are the virtual velocities of \(A\). Now by equilibrium the sum of the projections of the forces onto the straight line through \(A\) and \(B\) equals zero, as follows very simply from the parallelepiped of forces (\Go{en-1.1-s67}{§ 67}, 2). We therefore have
\[P\cos\varphi+P'\cos\varphi'+\ldots=0\]
if \(\varphi\), \(\varphi'\), \(\ldots\) denote the angles made by \(P\), \(P'\), \(\ldots\) with \(AB\). But we also have
\[\cos\varphi=\frac{AC}{AB},\quad\cos\varphi'=\frac{AC'}{AB},\quad\ldots,\]
and consequently here too
\[P\cdot AC+P'\cdot AC'+P''\cdot AC''+\ldots=0.\]

\Figs{\OneFig{MB3_255.49}{49}}
3) If the lines of action of the forces \(P\), \(P'\), \(\ldots\) in equilibrium meet at a point \(A\), but the forces act at arbitrary other points on their lines of action and not directly at that point, then apply at \(A\) the forces \(Q\), \(Q'\), \(\ldots\), equal and directly opposite to \(P\), \(P'\), \(\ldots\), respectively. Then \(Q\) balances \(P\), \(Q'\) balances \(P'\), \(\ldots\), while \(Q\), \(Q'\), \(\ldots\) balance one another, just as \(P\), \(P'\), \(\ldots\) balance one another. Now displace the body by an infinitesimal amount and denote the virtual velocity of the point of application of each force by the lowercase letter corresponding to the uppercase letter used for the force. Then by 1) we have
\[Pp+Qq=0,\quad P'p'+Q'q'=0,\quad\ldots,\]
and by 2)
\[Qq+Q'q'+Q''q''+\ldots=0,\]
and consequently once again
\[Pp+P'p'+P''p''+\ldots=0.\]

4) The last equation gives
\[P'p'+P''p''+\ldots=-Pp.\]
In other words, for several forces acting along lines through a point and not balancing one another, the sum of the forces multiplied by the virtual velocities of their points of application \NFolio{MB3}{256}equals the product of their resultant and the virtual velocity of its point of application.

5) For three forces in equilibrium that are not parallel to one another, by 3) the principle of virtual velocities must always hold, because in that case the lines of action of the forces always meet at a point.

6) If three forces \(P\), \(Q\), \(R\) in equilibrium are parallel to one another, resolve one of them, \(P\), in the plane that must contain all three, into two others \(S\) and \(T\) that are not parallel to one another and hence are not parallel to \(P\), \(Q\), \(R\) either. Let the resultant of \(Q\) and \(S\) be \(U\) and that of \(R\) and \(T\) be \(V\). Then \(U\) and \(V\) balance one another, and by 4) and 5), using the notation chosen in 3), we have
\[Pp=Ss+Tt,\quad Qq+Ss=Uu,\quad Rr+Tt=Vv,\]
and by 1)
\[Uu+Vv=0.\]
Hence adding these four equations gives
\[Pp+Qq+Rr=0,\]
so the principle holds in this case too.

7) Now consider in full generality a system of forces \(P\), \(P'\), \(P''\), \(\ldots\) that act at arbitrary points \(A\), \(A'\), \(A''\), \(\ldots\) of a freely movable body and are in equilibrium. Let \(F\), \(G\), \(H\) be any three other points of the body that do not lie in a straight line. Using the parallelepiped of forces, resolve the force \(P\) along the directions \(AF\), \(AG\), \(AH\) into three other forces \(Q\), \(R\), \(S\). Likewise resolve the force \(P'\) along \(A'F\), \(A'G\), \(A'H\) into \(Q'\), \(R'\), \(S'\), the force \(P''\) along \(A''F\), \(A''G\), \(A''H\) into \(Q''\), \(R''\), \(S''\), and so on. Then combine the forces \(Q\), \(Q'\), \(Q''\), \(\ldots\) directed toward \(F\) into a single force \(Q_1\). In the same way, find the \emph{r}esultant \(R_1\) of the forces \(R\), \(R'\), \(\ldots\) directed toward \(G\), and the resultant \(S_1\) of \(S\), \(S'\), \(\ldots\) directed toward \(H\). This reduces the whole system to the three forces \(Q_1\), \(R_1\), \(S_1\), which must therefore balance one another as well. If the body is now displaced by an infinitesimal amount, by 4) we have the equations
\[\begin{gathered} Pp=Qq+Rr+Ss,\quad P'p'=Q'q'+R'r'+S's',\quad\text{etc.} \\ Qq+Q'q'+\ldots=Q_1q_1, \\ Rr+R'r'+\ldots=R_1r_1, \\ Ss+S's'+\ldots=S_1s_1, \end{gathered}\]
\NFolio{MB3}{257}and by 5) or 6), according as the forces \(Q_1\), \(R_1\), \(S_1\) meet at a point or are parallel to one another,
\[Q_1q_1+R_1r_1+S_1s_1=0.\]

Adding all these equations gives
\[Pp+P'p'+P''p''+\ldots=0,\]
as we were to show.

\SecKey{1.1-s179}§ 179. We can also reverse the theorem proved in \Go{en-1.1-s178}{§ 178}, as follows.

\emph{If the sum \(Pp+P'p'+\ldots\) of the forces multiplied by the virtual velocities is always zero, no matter how the body is displaced by an infinitesimal amount, then the forces \(P\), \(P'\), \(\ldots\) balance one another.}

For if they were not in equilibrium, it would have to be possible to bring them into equilibrium by adding a force \(R\), or, in the more general case, by adding two forces \(S\) and \(T\) that cannot be combined into one force. By \Go{en-1.1-s178}{§ 178} we would then have to have
\[Rr+Pp+P'p'+\ldots=0\]
or
\[Ss+Tt+Pp+P'p'+\ldots=0,\]
so either \(Rr=0\) or \(Ss+Tt=0\), since we are now assuming that
\[Pp+P'p'+\ldots=0.\]

But we do not have \(r=0\) and hence \(Rr=0\) under every displacement of the body, only when the point of application of \(R\) either stays at rest or moves along a path at right angles to the direction of \(R\).

Nor can
\[Ss+Tt=0\]
always hold for the two forces \(S\) and \(T\), which do not balance one another and cannot be reduced to one force. For let \(S_0\) and \(T_0\) be the points of application of \(S\) and \(T\), and rotate the body about an axis through \(S_0\). Then \(s=0\). The path of \(T_0\) is then zero only if the axis also passes through \(T_0\), and perpendicular to \(T\) only if the axis also lies in one plane with \(T\). Under rotation about any other axis through \(S_0\), the path of \(T_0\) makes an oblique angle with \(T\), so we do not have \(t=0\) and hence do not have
\[Ss+Tt=0.\]
\NFolio{MB3}{258}If \(S_0\) and \(T\) do not determine a plane, so that \(S_0\) lies on \(T\), we can reduce \(S\) and \(T\) to a single force, contrary to the assumption.

Thus neither \(Rr\) nor \(Ss+Tt\) can always be zero, as would be required if \(P\), \(P'\), \(\ldots\) were not in equilibrium. So \(P\), \(P'\), \(\ldots\) must be in equilibrium.

\SecKey{1.1-s180}§ 180. For any system of \Sp{several} bodies that are \Sp{connected to one another} in some way and acted on by forces, we can likewise show, as we will see later, that if the forces balance one another, then under every possible displacement of the system, the sum of the forces multiplied by the virtual velocities of their points of application is zero. Conversely, if this sum is zero for every displacement permitted by the connection between the bodies, there is equilibrium. The principle of virtual velocities in its converse form therefore contains the conditions of equilibrium for every possible case, and by using it we must be able to put every problem of statics into equations and solve it without calling on any further theorems of statics.

\Sp{Johann Bernoulli} seems to have been the first to grasp this principle in its great generality and to recognize its usefulness for statics. But it was \Sp{Lagrange} who first showed how to put the principle to use in solving statical problems and how to derive from it analytical formulas that contain the solutions to all problems of equilibrium\Fn{Lagrange, Mécanique analytique, Section I.}. His procedure is essentially as follows.

Every problem in statics gives certain conditions to which the points of application of the forces are subject under every possible displacement of the bodies on which the forces act. We can always express these conditions by a certain number of equations between the coordinates of the points of application. Differentiate these equations, if they are not already differential equations by their nature, and use them to eliminate as many differentials as possible from the equation expressing the principle,
\[\sum(Xdx+Ydy+Zdz)=0.\]
This turns \NFolio{MB3}{259}the equation into another that contains only differentials independent of one another. Then, by setting the coefficient of each of these differentials separately equal to zero, as we should, we find the conditions required for equilibrium.

\SecKey{1.1-s181}§ 181. To illustrate this method, let us try to use it to derive the conditions of equilibrium for a \Sp{single freely movable body}, which we already know from \Go{en-1.1-s66}{§ 66}.

Besides the rectangular coordinate system whose axes have a fixed position in space and relative to which the forces and their points of application are denoted by \((X, Y, Z)\), \((X', Y', Z')\), \(\ldots\) and \((x, y, z)\), \((x', y', z')\), \(\ldots\), refer each point of application to a second coordinate system whose axes also meet at right angles and are fixed to the body. Let the points of application relative to this second system be \((x_1, y_1, z_1)\), \((x_1', y_1', z_1')\), \(\ldots\). Further, let \((a, b, c)\) be the origin of the second system relative to the first, and let \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\ldots\) be, as in \Go{en-1.1-s127}{§ 127}, the cosines of the angles that the axes of one system make with those of the other. Then
\[\begin{aligned} x&=a+x_1\alpha+y_1\alpha'+z_1\alpha'', \\ y&=b+x_1\beta+y_1\beta'+z_1\beta'', \\ z&=c+x_1\gamma+y_1\gamma'+z_1\gamma'', \end{aligned}\]
and similarly for the other points of application. By the nature of the rigid body, \(x_1\), \(y_1\), \(z_1\) are constant in these equations, while \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\ldots\), \(\gamma''\), and with them \(x\), \(y\), \(z\), vary as the body moves. Differentiating these equations therefore gives
\[\left\{\begin{aligned} dx&=da+x_1d\alpha+y_1d\alpha'+z_1d\alpha'', \\ dy&=db+x_1d\beta+y_1d\beta'+z_1d\beta'', \\ dz&=dc+x_1d\gamma+y_1d\gamma'+z_1d\gamma'', \end{aligned}\right. \tag{a}\]
so the virtual velocities of the points of application, however many there are, can be expressed by the twelve differentials \(da\), \(db\), \(dc\), \(d\alpha\), \(\ldots\), \(d\gamma''\).

But by equations (\emph{A}), or (\emph{B}), together with (\emph{C}) in \Go{en-1.1-s127}{§ 127}, only three of the nine cosines \(\alpha\), \(\ldots\), \(\gamma''\) are independent of one another, and so only three of their differentials are. To take this into account while simplifying the required calculation as much as possible, let the axes of \(x_1\), \(y_1\), \(z_1\) initially coincide with those of \(x\), \(y\), \(z\). Therefore set the initial values of \(a\), \(b\), \(c\), \(\alpha'\), \(\alpha''\), \(\beta''\), \(\beta\), \(\gamma\), \(\gamma'\) equal to zero and those \NFolio{MB3}{260}of \(\alpha\), \(\beta'\), \(\gamma''\) equal to \(1\). Now differentiate equations (\emph{A}) and (\emph{C}) and substitute the stated values for \(\alpha\), \(\ldots\), \(\gamma''\). We find
\[\begin{aligned} d\beta''+d\gamma'&=0, & d\gamma+d\alpha''&=0, & d\alpha'+d\beta&=0, \\ d\alpha&=0, & d\beta'&=0, & d\gamma''&=0, \end{aligned}\]
and if we use these equations to eliminate \(d\beta''\), \(d\gamma\), \(d\alpha'\), \(d\alpha\), \(d\beta'\), \(d\gamma''\) from (\emph{a}) and, for greater symmetry, write \(dp\), \(dq\), \(dr\) for \(d\gamma'\), \(d\alpha''\), \(d\beta\), we find
\[\left\{\begin{aligned} dx&=da-ydr+zdq, \\ dy&=db-zdp+xdr, \\ dz&=dc-xdq+ydp. \end{aligned}\right. \tag{b}\]
Here we have also written \(x\), \(y\), \(z\) for \(x_1\), \(y_1\), \(z_1\), since on our assumption we have \(x_1=x\), \(y_1=y\), \(z_1=z\) initially.

With these values of \(dx\), \(dy\), \(dz\) we now have
\[\begin{gathered} Xdx+Ydy+Zdz=Xda+Ydb+Zdc \\ +(yZ-zY)dp+(zX-xZ)dq+(xY-yX)dr. \end{gathered} \tag{c}\]

Form a similar equation for every other force of the system, and then add all these equations. By the principle of virtual velocities,
\[\sum(Xdx+Ydy+Zdz)=0\]
at equilibrium, and \(da\), \(db\), \(dc\), \(dq\), \(dp\), \(dr\) do not depend on one another but only on the arbitrary motion of the body, so they have the same values for all the forces. Thus we find
\[\begin{gathered} \sum X=0,\quad\sum Y=0,\quad\sum Z=0, \\ \sum(yZ-zY)=0,\quad\sum(zX-xZ)=0,\quad\sum(xY-yX)=0, \end{gathered}\]
which are the conditions of equilibrium we sought.

\SecKey{1.1-s182}§ 182. In \Go{en-1.1-s177}{§ 177} we reached the equation between the virtual velocities that holds at equilibrium,
\[\sum(Xdx+Ydy+Zdz)=0,\]
by considering that the function \(S=\sum(Xx+Yy+Zz)\) must be a maximum or a minimum at equilibrium. Since we then confirmed the correctness of this equation in another way (\Go{en-1.1-s178}{§§ 178}, \Go{en-1.1-s179}{179}), we can now argue in reverse from it, by the theory of maxima and minima, that the function \(S\) reaches its greatest or least value at equilibrium, the former if the second differential of the function is negative, the latter if it is positive. \NFolio{MB3}{261}But differentiating equation (\emph{c}) gives for this second differential
\[\begin{aligned} d^{2}S&=Xd^{2}x+Yd^{2}y+Zd^{2}z=Xd^{2}a+Yd^{2}b+Zd^{2}c \\ &+(yZ-zY)d^{2}p+(zX-xZ)d^{2}q+(xY-yX)d^{2}r \\ &+(Zdy-Ydz)dp+(Xdz-Zdx)dq+(Ydx-Xdy)dr. \end{aligned}\]

Substitute in this equation the values of \(dx\), \(dy\), \(dz\) from (\emph{b}), and then sum. At equilibrium \(\sum X\), \(\ldots\) and \(\sum(yZ-zY)\), \(\ldots\) are zero. Using the notation \(F\), \(G\), \(H\) and \(f\), \(g\), \(h\) introduced in \Go{en-1.1-s127}{§ 127} for \(\sum yZ=\sum zY\), \(\ldots\) and for \(\sum(yY+zZ)\), \(\ldots\), we find
\[\begin{gathered} d^{2}S=-fdp^{2}-gdq^{2}-hdr^{2} \\ +2Fdqdr+2Gdrdp+2Hdpdq. \end{gathered} \tag{d}\]

Now by equations (\emph{b}) we have \(dx=da\), \(dy=db\), \(dz=dc\) for all points of the straight line through the origin of the coordinates with equations
\[\frac{dp}{x}=\frac{dq}{y}=\frac{dr}{z},\]
which we will call \(l\). All points of this line \(l\) therefore move through equal distances in parallel directions during the displacement of the body. Thus if we let the whole body share in this translation of \(l\), it need only be rotated through a certain angle about \(l\) to go from its initial position to the new one determined by \(da\), \(db\), \(dc\), \(dp\), \(dq\), \(dr\) (cf. \Go{en-1.1-s130}{§ 130}).

Now if we set
\[dp=\varphi\cdot ds,\quad dq=\chi\cdot ds,\quad dr=\psi\cdot ds\]
and
\[ds^{2}=dp^{2}+dq^{2}+dr^{2},\]
so that
\[\varphi^{2}+\chi^{2}+\psi^{2}=1,\]
it follows from the equations for \(l\) that \(\varphi\), \(\chi\), \(\psi\) are the cosines of the angles of the axis of rotation \(l\) with the axes of \(x\), \(y\), \(z\), and so have the same meaning as above (\Go{en-1.1-s128}{§ 128}).

\emph{Then by equation (d), after substituting our current values for \(dp\), \(dq\), \(dr\), the sum \(S\) is a maximum or a minimum according as the function}
\[f\varphi^{2}+g\chi^{2}+h\psi^{2}-2F\chi\psi-2G\psi\varphi-2H\varphi\chi\]
\emph{is positive or negative.} This agrees with the results already found above, that according as this function has a \NFolio{MB3}{262}positive or a negative value, the equilibrium is stable or unstable, and that at stable equilibrium the sum \(S\) is a maximum and at unstable equilibrium it is a minimum.

\SecKey{1.1-s183}§ 183. \Sp{Additions}. \emph{a}) If the body only rotates, and does so about the axis \(l\) through the origin \(O\) of the coordinates, with no simultaneous translation parallel to itself, then \(da\), \(db\), \(dc\) are zero, and equations (\emph{b}) become
\[dx=zdq-ydr,\quad dy=xdr-zdp,\quad dz=ydp-xdq. \tag{b*}\]

Add their squares after substituting \(\varphi\cdot ds\), \(\ldots\) for \(dp\), \(\ldots\) as before, and let \(r\) denote the straight line from \(O\) to the point \((x, y, z)\). We find
\[\begin{aligned} dx^{2}+dy^{2}+dz^{2}&=(x^{2}+y^{2}+z^{2})ds^{2}-(x\varphi+y\chi+z\psi)^{2}ds^{2} \\ &=r^{2}ds^{2}-(rds\cdot \cos r^{\wedge}l)^{2} \\ &=(rds\cdot \sin r^{\wedge}l)^{2}. \end{aligned}\]
But \(r\cdot \sin r^{\wedge}l\) is the perpendicular dropped from \((x, y, z)\) to the axis \(l\) through \(O\), and \(\sqrt{dx^{2}+dy^{2}+dz^{2}}\) is the path described by \((x, y, z)\) during the rotation. Since by the nature of the case this path is normal to that perpendicular and to the axis of rotation,
\[ds=\sqrt{dx^{2}+dy^{2}+dz^{2}}:r\cdot \sin r^{\wedge}l\]
equals the infinitesimal angle itself through which the body has been rotated.

\emph{b}) If the axis of rotation coincides with the \(x\)-axis, then \(\varphi=1\), \(\chi=0\), \(\psi=0\), so \(dp=ds\) is equal to the angle of rotation, and \(dq\) and \(dr\) are zero. Thus when the body is rotated about the \(x\)-axis through an angle equal to \(dp\), the displacements of the point \((x, y, z)\) measured along the coordinate axes are, by (\emph{b}*),
\[dx=0,\quad dy=-zdp,\quad dz=ydp.\]

Similarly, for a rotation about the \(y\)-axis through an angle equal to \(dq\), we find the displacements
\[dx=zdq,\quad dy=0,\quad dz=-xdq,\]
and likewise for a rotation about the \(z\)-axis through an angle equal to \(dr\),
\[dx=-ydr,\quad dy=xdr,\quad dz=0.\]

Thus if the body is rotated in succession about the axes of \(x\), \(y\), \(z\) through the angles \(dp\), \(dq\), \(dr\), respectively, then by the principles of differential calculus the resulting displacements \NFolio{MB3}{263}of the point \((x, y, z)\) are the sums of those just found, that is,
\[dx=zdq-ydr,\quad dy=xdr-zdp,\quad dz=ydp-xdq.\]
They are therefore the same as in (\emph{b}*). In other words, the three rotations \(dp\), \(dq\), \(dr\) about the axes of \(x\), \(y\), \(z\) are equivalent to a single rotation
\[ds=\sqrt{dp^{2}+dq^{2}+dr^{2}}\]
about an axis \(l\) through \(O\) that makes angles with those axes whose cosines are in the ratios \(dp\), \(dq\), \(dr\).

\emph{Infinitesimal rotations about three axes meeting at right angles at one point can therefore be composed into a single rotation in just the same way as forces, by matching the axes and angles of the rotations to the directions and intensities of the forces.}

\emph{c}) But this remarkable analogy between rotations and forces extends much further. Just as forces acting along one and the same straight line are equivalent to a single force along that line equal to their algebraic sum, or balance one another if their sum is zero, so rotations about one and the same axis are equivalent to a rotation about that axis equal to their sum, or leave the body undisplaced if their sum is zero. Now the rectangular parallelepiped of forces and the theorem on forces acting along the same straight line let us carry out all compositions and resolutions of forces directed toward one and the same point. By suitably combining those operations we can reduce any system of forces to the smallest number of forces, provided it is not in equilibrium. So in the same way as forces, rotations about axes in arbitrary directions must also admit of reduction to one or at most two rotations, and must produce no displacement under the same conditions under which forces are in equilibrium with one another. In other words, we have the following.

\emph{Infinitesimal rotations always cancel one another if forces proportional to them and directed along their axes balance one another, and conversely.}

\emph{d}) The relationship between forces and purely geometrical rotations is also revealed in a very remarkable way by couples of forces and of rotations. A couple of forces tends to rotate the body on which it acts about an axis normal to the plane of the forces. The magnitude of this tendency is measured \NFolio{MB3}{264}by the moment of the couple, that is, by the product of one force and its distance from the other, since couples in one plane with equal moments have equal effects. With two equal and opposite rotations about parallel axes, on the other hand, the body is translated parallel to a normal to the plane of the axes by an amount equal to the product of the angle of rotation and the distance between the two axes. It is clear at once that the pair of axes of the rotations, like the couple of forces, can be transferred at will in its plane or in any parallel plane without changing its effect. And a couple of rotations can no more be equivalent to a single rotation than a couple of forces can be reduced to a single force.

\emph{e}) The moment of a force about an axis of the body can be taken as the measure of the tendency with which the force seeks to rotate the body about that axis if the axis is made fixed. For, as is already clear from what precedes and will be proved explicitly later, two forces on a body that has a fixed axis are equivalent if their moments about that axis are equal. By the reciprocity just noted between rotation and translation, an infinitesimal rotation of the body about an axis will conversely produce a uniform advance relative to another straight line. The amount of this advance, like the moment of a force, will depend on the position of the straight line relative to the axis of rotation and on the magnitude of the rotation.

In fact, this also follows directly from any one of equations (\emph{b}*). For example, \(dz\), or the displacement of the point \((x, y, z)\) measured along the \(z\)-axis, equals \(ydp-xdq\) and is thus independent of \(z\). That is, every point on the straight line cutting the plane of \(x\) and \(y\) normally at \((x, y)\) advances by the same amount along that line when the body is rotated about the axis \(l\) through \(ds\). Now if we substitute for \(dp\) and \(dq\) their values from \Go{en-1.1-s182}{§ 182}, the advance itself is \((y\varphi-x\chi)ds\). Similarly we find (\Go{en-1.1-s65}{§ 65}) that the moment about the same straight line of a force \(P\) whose line of action is the axis \(l\), and which thus passes through the origin \(O\) and makes angles with the axes of \(x\), \(y\), \(z\) whose cosines equal \(\varphi\), \(\chi\), \(\psi\), is \((y\varphi-x\chi)P\). Thus when the body is rotated through an infinitesimal angle, the advance of the points on a straight line, measured along that line, is \NFolio{MB3}{265}nothing other than the moment of the rotation about that line, that is, the product of the rotation, the shortest distance from its axis to the line, and the sine of the angle the two lines make with one another (\Go{en-1.1-s59}{§ 59}, Addition).

Space does not allow me to develop this subject further. I will only add that, by what we have just discussed, everything taught about forces and their moments up to the end of Chapter Six also applies in full to infinitesimal rotations and their moments.

\ShortRule
\Head{\HeadMark{1.1-h1279}{The Principle of Least Squares}The Principle of Least Squares}
\SecKey{1.1-s184}§ 184. Besides the function \(\sum(Xx+Yy+Zz)\), which becomes a maximum or a minimum at equilibrium, there is another function with the same property that can likewise be derived by integration from the equation between the virtual velocities. To this end we will imagine each force represented, as before, in direction and magnitude by a straight line starting from its point of application. For the force \((X, Y, Z)\), therefore, \((x, y, z)\) is the starting point of this line. Let its endpoint be \((\xi, \eta, \zeta)\), so that \(\xi-x\), \(\eta-y\), \(\zeta-z\) are proportional to \(X\), \(Y\), \(Z\). By the principle of virtual velocities, then, at equilibrium we must have
\[\sum[(\xi-x)dx+(\eta-y)dy+(\zeta-z)dz]=0.\]

If we take the coordinates \(\xi\), \(\eta\), \(\zeta\) of the endpoints of the forces as constant, and multiply the equation by \(-2\), the integral of the left side is
\[\sum[(\xi-x)^{2}+(\eta-y)^{2}+(\zeta-z)^{2}]=M.\]
This expression must therefore also be a maximum or a minimum at equilibrium.

\emph{Thus if forces acting on a freely movable body are in equilibrium, and their directions and intensities are represented by straight lines \(AF\), \(A'F'\), \(\ldots\) drawn from their points of application \(A\), \(A'\), \(\ldots\), then, if we take the points \(F\), \(F'\), \(\ldots\) to be fixed during the displacement of the body, the sum of squares \(AF^{2}+A'F'^{2}+\ldots\) is a maximum or a minimum at the equilibrium position of the body.}

Since the principle of virtual velocities can be reversed by \Go{en-1.1-s179}{§ 179}, \NFolio{MB3}{266}the preceding theorem must also admit of reversal, which gives us the following new theorem.

\emph{Suppose we have a movable system of points \(A\), \(A'\), \(\ldots\) at fixed distances from one another, and a fixed system of just as many points \(F\), \(F'\), \(\ldots\), and we bring the former system into such a position relative to the latter that the sum of squares \(AF^{2}+A'F'^{2}+\ldots\) is a maximum or a minimum for any two opposite displacements. In this position the forces applied at \(A\), \(A'\), \(\ldots\) along the directions \(AF\), \(A'F'\), \(\ldots\) and proportional in intensity to those same lines \(AF\), \(A'F'\), \(\ldots\) balance one another.}

\SecKey{1.1-s185}§ 185. For a given system of forces in equilibrium, once the forces have been represented by lines, we can tell from the second differential of \(M\) whether the sum \(M\) of the squares of these lines is a maximum or a minimum for a given displacement. We find
\[d^{2}M=2\sum(dx^{2}+dy^{2}+dz^{2})-2\sum(Xd^{2}x+Yd^{2}y+Zd^{2}z),\]
after finally writing \(X\), \(Y\), \(Z\) again for \(\xi-x\), \(\eta-y\), \(\zeta-z\).

It follows first that if the body on which the forces act is only translated parallel to itself, without rotation, the sum \(M\) is always a minimum. For since the mutually independent differentials \(da\), \(db\), \(dc\), \(ds\) are constant, setting the angle of rotation \(ds\) equal to zero makes \(d^{2}x\), \(d^{2}y\), \(d^{2}z\), \(d^{2}x'\), \(\ldots\) zero as well. Thus
\[d^{2}M=2\sum(dx^{2}+dy^{2}+dz^{2})\]
is a positive quantity; hence, etc.

Likewise \(M\) is a minimum for every motion of the body if the equilibrium is stable. For in this case \(\sum(Xd^{2}x+Yd^{2}y+Zd^{2}z)\) is negative (\Go{en-1.1-s182}{§ 182}, at the end), and thus \(d^{2}M\) is positive.

If, on the other hand, the equilibrium is unstable, then depending on the other circumstances, \(d^{2}M\) can be positive or negative, and the sum \(M\) can accordingly be a maximum or a minimum.

The lines representing the forces can always be taken so small, however, that even at any unstable equilibrium the sum of their squares is always a minimum. For if we let \(X\), \(Y\), \(Z\), \(X'\), \(\ldots\) be infinitesimal, the second term in the expression for \(d^{2}M\) is of the third order and thus vanishes \NFolio{MB3}{267}in comparison with the first term, which is of the second order and is always positive.

\emph{Thus suppose that to the movable system of points of application \(A\), \(A'\), \(\ldots\) of several forces in equilibrium we add a second system of just as many fixed points \(F\), \(F'\), \(\ldots\), lying infinitely close to the former points, respectively, so that the distances \(AF\), \(A'F'\), \(\ldots\) of the latter points from their corresponding points of application represent the forces in direction and magnitude. Then the sum of the squares of these distances always increases under any displacement of the system of points of application from the equilibrium position.}

It is this property of equilibrium that I have called the principle of least squares in the heading of this section. This principle was first stated by \Sp{Gauss} as a special case of a far more general principle he discovered, on which the whole of mechanics can be based\Fn{\Sp{Gauss}, Ueber ein neues allgemeines Grundgesetz der Mechanik, Crelle's Journal, vol. 4, p. 232.}.

\SecKey{1.1-s186}§ 186. To conclude, let us examine how much the sum of the infinitesimal squares grows if the body is moved from the equilibrium position by an infinitesimal amount.

Let \(\Delta M\), \(\Delta x\), \(\Delta y\), \(\Delta z\) be the increments of \(M\), \(x\), \(y\), \(z\) in some displacement of the body. Then (\Go{en-1.1-s184}{§ 184})
\[\begin{gathered} \Delta M=-2\sum[(\xi-x)\Delta x+(\eta-y)\Delta y+(\zeta-z)\Delta z] \\ +\sum(\Delta x^{2}+\Delta y^{2}+\Delta z^{2}). \end{gathered}\]

Now if the increments \(\Delta x\), \(\Delta y\), \(\Delta z\) are taken to be infinitesimal, \(\sum(\Delta x^{2}+\Delta y^{2}+\Delta z^{2})\) is an infinitesimal of the second order, and by the equilibrium assumed before the displacement we have
\[\begin{gathered} \sum[(\xi-x)\Delta x+(\eta-y)\Delta y+(\zeta-z)\Delta z] \\ =\sum(X\Delta x+Y\Delta y+Z\Delta z)=0, \end{gathered}\]
that is, it equals an infinitesimal of higher than the first order as long as \(X\), \(Y\), \(Z\) are finite quantities. So if we let \(X\), \(Y\), \(Z\), \(X'\), \(\ldots\) also be infinitesimal, \(\sum(X\Delta x+\ldots)\) is of higher than the second order and vanishes in comparison with \(\sum(\Delta x^{2}+\ldots)\). The preceding equation reduces to
\[\Delta M=\sum(\Delta x^{2}+\Delta y^{2}+\Delta z^{2}).\]

\NFolio{MB3}{268}Thus if \(A\), \(A'\), \(\ldots\) denote the positions of the points of application at equilibrium and \(B\), \(B'\), \(\ldots\) their positions after an infinitesimal displacement, we have
\[\sum(BF^{2})-\sum(AF^{2})=\sum(AB^{2}),\]
\emph{that is, under an infinitesimal displacement of the movable system, the sum of the squares of the distances from its points to the corresponding fixed points increases by the sum of the squares of the paths described by the points of the movable system.}

\SecKey{1.1-s187}§ 187. \Sp{Additions}. \emph{a}) If all the forces act at a single point \(A\), so that \(A'\), \(A''\), \(\ldots\) coincide with \(A\), and hence \(B'\), \(B''\), \(\ldots\) with \(B\), the preceding equation becomes
\[\sum(BF^{2})-\sum(AF^{2})=n\cdot AB^{2},\]
where \(n\) is the number of forces. Since in this case \Sp{all} the distances between the remaining points \(A\), \(B\), \(F\), \(F'\), \(\ldots\) are infinitesimal, and we are no longer comparing an infinitesimal with a finite quantity, this equation will still hold if we take the points to be at finite distances from one another, the forces thus represented by finite lines, and the displacement \(AB\) to be finite as well. This brings us back to another theorem long known. For if forces acting at \(A\) and represented by the lines \(AF\), \(AF'\), \(\ldots\) are in equilibrium, the sum of the projections of these lines onto any straight line through \(A\) is zero (\Go{en-1.1-s67}{§ 67}, Additions). Thus \(A\) is the center of equal parallel forces acting at \(F\), \(F'\), \(\ldots\) (\Go{en-1.1-s109}{§ 109}, \emph{b}), and so is also the center of gravity of equal masses placed at \(F\), \(F'\), \(\ldots\), or the so-called point of mean distances of \(F\), \(F'\), \(\ldots\). The formula above therefore expresses the following theorem.

\emph{Given a system of \(n\) points, the sum of the squares of their distances from an arbitrary other point \(B\) is always greater than the sum of the squares of their distances from the point \(A\) of mean distances, and is greater by \(n\) times the square of the distance from this latter point to the arbitrarily chosen one}\Fn{This theorem, together with several interesting consequences, can be found, among other places, in \Sp{Carnot's} Geometrie der Stellung, translated by \Sp{Schumacher}, part 2, arts. 274--296.}.

\NFolio{MB3}{269}\emph{b}) If the system consists of only two forces, the general equation in \Go{en-1.1-s186}{§ 186} becomes
\[BF^{2}+B'F'^{2}-AF^{2}-A'F'^{2}=AB^{2}+A'B'^{2}.\]

Under the necessary assumptions that \(A\), \(A'\), \(F\), \(F'\) lie in one straight line, that \(FA=A'F'\), that \(AA'=BB'\), and that \(AF\), \(A'F'\), \(AB\), \(A'B'\) are infinitesimal, this is also easy to show geometrically. Once that is done, we can use this last equation together with the equation in \emph{a}), which is likewise easy to prove geometrically, to derive the principle of least squares from the first principles of statics, much as with the principle of virtual velocities (\Go{en-1.1-s178}{§ 178}).

\selectlanguage{english}\frenchspacing
\UnitStart{1.2}{No. 1.2}{1.2. Textbook of Statics, part two}
\Source{Leipzig: Göschen, 1837. \emph{Gesammelte Werke}~III (1886), pp.~271--497}
\PaperTitle{\NFolio{MB3}{271}Textbook of Statics}
\Center{by}
\Center{August Ferdinand Möbius,}
\Center{Professor of Astronomy in Leipzig, Corresponding Member of the Royal Academy of Sciences in Berlin, and Member of the Natural History Society in Leipzig.}
\Head{\HeadMark{1.2-h1303}{Part Two}Part Two.}
\Center{With a Copperplate}
\ShortRule
\Center{Leipzig}
\Center{Published by Georg Joachim Göschen}
\Center{1837.}
\Needspace{13\baselineskip}
\NFolio{MB3}{273}\Head{\HeadMark{1.2-h1309}{Contents of Part Two Laws of Equilibrium between Forces Acting on Several Connected Rigid Bodies}Contents of Part Two\NL Laws of Equilibrium between Forces Acting on Several Connected Rigid Bodies}
\ShortRule
\Head{\HeadMark{1.2-h1311}{Chapter One. On Equilibrium with Two Connected Bodies}Chapter One.\NL On Equilibrium with Two Connected Bodies.}
\Go{en-1.2-s188}{§ 188}. What it means in general for bodies to be connected. --- \Go{en-1.2-s189}{§ 189}. The only kind of connection to be considered here is contact between the bodies.

\Go{en-1.2-s190}{§ 190}. Axioms. --- \Go{en-1.2-s191}{§ 191}. Conditions of equilibrium between forces acting on a freely movable body and on a point movable on its surface. --- \Go{en-1.2-s192}{§ 192}. Conditions of equilibrium if either the body or the point is taken to be fixed, if forces act on several points movable on the surface of the body, etc. Geometrical consequences. --- \Go{en-1.2-s193}{§ 193}. A body whose surface is constrained to pass through six or more fixed points is in general also fixed. With fewer than six fixed points, some mobility always remains.

\Go{en-1.2-s194}{§ 194}. Conditions of equilibrium for two bodies whose surfaces touch at a point. --- \Go{en-1.2-s195}{§ 195}. The notion of reaction forces. --- \Go{en-1.2-s196}{§§ 196}, \Go{en-1.2-s197}{197}. Condition for equilibrium of two bodies touching at several points.

\Go{en-1.2-s198}{§ 198}. Besides contact between surfaces, two bodies can meet at a point when a vertex or edge of one body meets a vertex, edge, or surface of the other. How these kinds of meeting can always be reduced to contact between surfaces. The direction of the reaction forces becomes partly or wholly indeterminate in these cases. --- \Go{en-1.2-s199}{§ 199}. A more general definition of reaction forces. The condition for equilibrium between two bodies in contact in the most general case. --- \Go{en-1.2-s200}{§ 200}. Agreements and differences between the \NFolio{MB3}{274}reaction forces introduced above and the pressures and tensions that actually occur.

\Sp{Equilibrium of a body that is not completely free to move}. \Go{en-1.2-s201}{§ 201}. The equations of condition for equilibrium if one point of the body is fixed, or if a point is movable along a fixed line or on a fixed surface. --- \Go{en-1.2-s202}{§ 202}. If two points of the body are fixed, or if one or both are movable along fixed lines, etc. --- \Go{en-1.2-s203}{§ 203}. If three points of the body are movable in a fixed plane. If three points of the body are fixed or movable along fixed lines, the body itself is in general fixed. --- \Go{en-1.2-s204}{§ 204}. The six equations of condition for equilibrium of a body correspond to six independent motions of the body. If the body is prevented from making some of these motions, the condition for equilibrium is that the equations corresponding to the motions still possible be satisfied.

\Head{\HeadMark{1.2-h1317}{Chapter Two. On Equilibrium with an Arbitrary Number of Connected Bodies}Chapter Two.\NL On Equilibrium with an Arbitrary Number of Connected Bodies.}
\Go{en-1.2-s205}{§ 205}. The condition for this equilibrium when all bodies of the system are freely movable in themselves. --- \Go{en-1.2-s206}{§ 206}. Further remarks. --- \Go{en-1.2-s207}{§ 207}. The condition for equilibrium of a system of bodies is in every case that it be possible to apply reaction forces at the points of contact of the bodies with such intensity that each body of the system is brought into equilibrium by itself.

\Sp{The equation of virtual velocities for connected bodies}. \Go{en-1.2-s208}{§§ 208}--\Go{en-1.2-s210}{210}. Proof that the equation proved in \Go{en-1.1-s178}{§ 178} for the equilibrium of a single body also holds at equilibrium among several connected bodies. --- \Go{en-1.2-s211}{§ 211}. Proof of the converse theorem following \Sp{Laplace} and \Sp{Poisson}. --- \Go{en-1.2-s212}{§ 212}. Another proof of the converse theorem.

\Go{en-1.2-s213}{§ 213}. For every system of bodies in equilibrium, the sum of the products of each force and the distance of its point of application from an arbitrary fixed point on its line of action is a maximum or a minimum. It is a maximum if the equilibrium is stable, and a minimum if it is unstable. --- \Go{en-1.2-s214}{§ 214}. Elementary proof of this theorem.

\Head{\HeadMark{1.2-h1321}{Chapter Three. Application of the Preceding Theory to Some Examples}Chapter Three.\NL Application of the Preceding Theory to Some Examples.}
\Go{en-1.2-s215}{§ 215}. Outline of the procedure by which every problem that occurs here can be put into equations and solved. --- \Go{en-1.2-s216}{§§ 216}, \Go{en-1.2-s217}{217}. The conditions of equilibrium between forces acting on four spheres in contact. --- \Go{en-1.2-s218}{§§ 218}, \Go{en-1.2-s219}{219}. The conditions \NFolio{MB3}{275}of equilibrium between four forces acting on the vertices of a quadrilateral whose sides are of fixed length and whose angles can vary. --- \Go{en-1.2-s220}{§§ 220}--\Go{en-1.2-s223}{223}. Consideration of the special case when the quadrilateral is planar. --- \Go{en-1.2-s224}{§ 224}. Just as for a quadrilateral, we can find the conditions of equilibrium between forces applied at the vertices of a polygon with more sides, variable angles, and sides of constant length. Geometrical consequences. --- \Go{en-1.2-s225}{§§ 225}, \Go{en-1.2-s226}{226}. Finding the conditions of equilibrium between forces acting on the sides of a quadrilateral whose sides are of constant length and whose angles can vary. --- \Go{en-1.2-s227}{§§ 227}--\Go{en-1.2-s230}{230}. The same problem under some special assumptions. --- \Go{en-1.2-s231}{§§ 231}, \Go{en-1.2-s232}{232}. The conditions of equilibrium between forces acting on three straight lines that can slide at three fixed points and whose intersections with one another can move along three fixed straight lines of a plane. Geometrical consequences. --- \Go{en-1.2-s233}{§ 233}. The conditions of equilibrium between forces acting at the intersections of three straight lines movable about three fixed points.

\Sp{Conditions of equilibrium for figures that remain similar}. \Go{en-1.2-s234}{§§ 234}, \Go{en-1.2-s235}{235}. If three points can move in a plane so that the triangle they form always remains similar to itself, and three forces acting on them in the plane are to balance one another, then the lines of action of the forces must intersect at a point lying on a circle with the first three points. Further consequences. --- \Go{en-1.2-s236}{§ 236}. Extension of this investigation to systems of four or more points.

\Head{\HeadMark{1.2-h1324}{Chapter Four. On the Conditions for Immobility}Chapter Four.\NL On the Conditions for Immobility.}
\Go{en-1.2-s237}{§ 237}. If the equilibrium of a system of connected bodies that are freely movable in themselves, and acted on by forces in arbitrary directions, is governed by no more than six equations, then the bodies cannot have any mobility relative to one another. --- \Go{en-1.2-s238}{§§ 238}, \Go{en-1.2-s239}{239}. How, in general, to judge the relative mobility of a system of connected bodies from the number of bodies and the number and nature of their meetings. --- \Go{en-1.2-s240}{§ 240}. Geometrical proof that the relative position of two bodies is in general fixed if the surface of one body must contain six specified points of the other. --- \Go{en-1.2-s241}{§ 241}. Cases derived from this in which no further motion is allowed to a system of fewer than six points at fixed distances from one another. --- \Go{en-1.2-s242}{§ 242}. If \(n\) bodies connected by contact between their surfaces are to have a fixed position relative to one another, they must have at least \(6(n-1)\) points of contact. Cases in which we can be assured in advance of their relative immobility. --- \Go{en-1.2-s243}{§ 243}. Analogous theorems for curves in planes.

\NFolio{MB3}{276}\Go{en-1.2-s244}{§ 244}. How the preceding considerations help determine how many parts of a geometrical figure must be given for all the rest to be found. --- \Go{en-1.2-s245}{§ 245}. Illustration by a polyhedron whose edge lengths are all assumed given. --- \Go{en-1.2-s246}{§ 246}. The condition under which all the remaining parts of a figure consisting of connected polygons in a plane can be determined from the lengths of its sides alone. --- \Go{en-1.2-s247}{§§ 247}--\Go{en-1.2-s249}{249}. If a figure contains fixed points, at least two for a plane figure and at least three for a figure in space, the relative immobility of its parts becomes complete immobility. Statical investigation of this immobility. Examples.

\Head{\HeadMark{1.2-h1327}{Chapter Five. On Infinitesimal Mobility}Chapter Five.\NL On Infinitesimal Mobility.}
\Go{en-1.2-s250}{§ 250}. If so many parts of a figure are taken to be fixed that the relative position of the parts is in general fixed, we can still find special conditions on how the parts relate to one another under which their relative immobility ceases. --- \Go{en-1.2-s251}{§ 251}. Investigation of the nature of the equations expressing these conditions. --- \Go{en-1.2-s252}{§ 252}. The mobility that a figure has under such an equation of condition is in general infinitesimal. Then each of the parts of the figure taken as fixed has its greatest or least value if we let it vary but keep the others constant. A new method arising from this for using statics to solve geometrical problems about maxima and minima. --- \Go{en-1.2-s253}{§ 253}. Finding the condition under which an angle of a plane quadrilateral whose sides have constant lengths reaches its greatest or least value. --- \Go{en-1.2-s254}{§§ 254}--\Go{en-1.2-s256}{256}. The condition under which a quadrilateral with sides of constant length but variable angles and with vertices movable along fixed lines in its plane becomes movable. Analogous condition for a triangle and polygons with more sides. --- \Go{en-1.2-s257}{§§ 257}, \Go{en-1.2-s258}{258}. Four straight lines of undetermined length, each required to meet the next and the last required to meet the first, lie in a horizontal plane and can turn about fixed points in vertical planes. For this system, which in general is immovable, find the condition for mobility and the condition for equilibrium then required. Dual relationship between this problem and the preceding one. --- \Go{en-1.2-s259}{§ 259}. The same problem for a system of three lines. Solution of a statical paradox. --- \Go{en-1.2-s260}{§ 260}. Condition for mobility of a system of three straight lines that can slide in a plane at three fixed points and whose intersections with one another can move along fixed lines of the plane. --- \Go{en-1.2-s261}{§§ 261}, \Go{en-1.2-s262}{262}. Condition for mobility of a plane quadrilateral with constant side lengths and variable angles, two opposite sides of which contain two fixed points. --- \Go{en-1.2-s263}{§ 263}. Condition for equilibrium of this \NFolio{MB3}{277}quadrilateral. The Roberval balance. --- \Go{en-1.2-s264}{§§ 264}, \Go{en-1.2-s265}{265}. Condition for mobility of a plane hexagon with constant side lengths and variable angles in which every other side contains a fixed point. --- \Go{en-1.2-s266}{§§ 266}, \Go{en-1.2-s267}{267}. Condition for mobility of a plane quadrilateral with constant side lengths and variable angles in which each side can slide at a fixed point.

\Head{\HeadMark{1.2-h1329}{Chapter Six. On Equilibrium in Chains and Perfectly Flexible Strings}Chapter Six.\NL On Equilibrium in Chains and Perfectly Flexible Strings.}
\Go{en-1.2-s268}{§ 268}. Definition of a chain and a string. --- \Go{en-1.2-s269}{§ 269}. The conditions of equilibrium between two forces acting on the beginning and the end of a freely movable chain or --- \Go{en-1.2-s270}{§ 270}. a movable string. --- \Go{en-1.2-s271}{§ 271}. The conditions of equilibrium when the chain or --- \Go{en-1.2-s272}{§ 272}. the string, acted on by forces at its ends, is laid over a fixed surface. Magnitude and direction of the tension of the string. --- \Go{en-1.2-s273}{§§ 273}, \Go{en-1.2-s274}{274}. Determining the pressure exerted by the string on the surface. Conditions concerning the direction of the forces and the side that the surface presents to the string. --- \Go{en-1.2-s275}{§ 275}. Investigation of the cases where the string is only partly laid over the surface and --- \Go{en-1.2-s276}{§ 276}. the surface is movable. --- \Go{en-1.2-s277}{§§ 277}, \Go{en-1.2-s278}{278}. Examples for these cases. --- \Go{en-1.2-s279}{§ 279}. The equilibrium of a string stretched over a surface persists if we remove the surface and let forces act at all points of the string in place of the pressure exerted on it by the surface.

\Go{en-1.2-s280}{§ 280}. The conditions of equilibrium of a freely movable string when forces given in direction and magnitude act at all of its points. Expression of these conditions by two integral equations derived from the principle of tension. --- \Go{en-1.2-s281}{§ 281}. Derivation of the same equations from the principle of moments. Determining the three or five constants introduced by integration, according as the string lies in a plane or in space at large. --- \Go{en-1.2-s282}{§ 282}. The conditions of equilibrium expressed by two differential equations. --- \Go{en-1.2-s283}{§ 283}. Derivation of other noteworthy relations that hold at equilibrium. --- \Go{en-1.2-s284}{§§ 284}, \Go{en-1.2-s285}{285}. The conditions of equilibrium when the string is acted on by forces in all its parts and is movable on a fixed surface. --- \Go{en-1.2-s286}{§ 286}. How to take account of the density and thickness of the string in the preceding formulas.

\Sp{On the catenary}. \Go{en-1.2-s287}{§ 287}. The conditions of equilibrium when the forces acting at all points of the string have parallel directions. Law of tension in this case. --- \Go{en-1.2-s288}{§ 288}. The notion and simplest equation of the catenary. --- \Go{en-1.2-s289}{§ 289}. Equation of the catenary in rectangular coordinates. Parameter and directrix of a catenary. --- \Go{en-1.2-s290}{§ 290}. Rectification and quadrature of the catenary. --- \NFolio{MB3}{278}\Go{en-1.2-s291}{§§ 291}, \Go{en-1.2-s292}{292}. Two equations for the tension of the catenary. Consequences of these equations. Elementary proofs of these equations and thus of the equation of the catenary itself. --- \Go{en-1.2-s293}{§ 293}. A uniformly heavy string of given length is fastened at its ends to two given fixed points. Find the elements of the catenary it forms. --- \Go{en-1.2-s294}{§ 294}. Additions and consequences. --- \Go{en-1.2-s295}{§ 295}. A uniformly heavy string fastened at its ends forms a catenary even if laid on a plane inclined to the horizontal.

\Head{\HeadMark{1.2-h1333}{Chapter Seven. Analogy between Equilibrium in a String and the Motion of a Point}Chapter Seven.\NL Analogy between Equilibrium in a String and the Motion of a Point.}
\Go{en-1.2-s296}{§ 296}. Introduction. --- \Go{en-1.2-s297}{§ 297}. A construction showing how we can infer from equilibrium in a string the motion of a body along the line of the string with a speed everywhere proportional to the tension of the string. --- \Go{en-1.2-s298}{§ 298}. Examples. Motion in a catenary. --- \Go{en-1.2-s299}{§ 299}. Conversely we can infer from the motion of a body the equilibrium of a string that has the shape of the path of the body and whose tension is proportional to the speed of the body. Equilibrium in a string curved into a parabola. --- \Go{en-1.2-s300}{§ 300}. Modifying the passage from motion to equilibrium by using a string whose mass is distributed unevenly. Statical representation of planetary motions. --- \Go{en-1.2-s301}{§ 301}. The preceding theorems also apply in full when the mobility of the string and that of the body are confined to a fixed surface. --- \Go{en-1.2-s302}{§ 302}. Analytical representation of the connection between the equilibrium of a string and the motion of a body.

\Go{en-1.2-s303}{§ 303}. The theorems of dynamics known as the principle of areas, the principle of vis viva, and the principle of least action can also be transferred to the equilibrium of a string. --- \Go{en-1.2-s304}{§ 304}. Transfer of the first of these principles. --- \Go{en-1.2-s305}{§ 305}. Transfer of the second and third. --- \Go{en-1.2-s306}{§ 306}. The latter two still hold when the string is stretched over a surface. --- \Go{en-1.2-s307}{§ 307}. Illustration of the third principle by the catenary. The depth of the center of gravity of a catenary is a maximum. Determining the coordinates of this center of gravity. --- \Go{en-1.2-s308}{§ 308}. Constructing a catenary through two given points lying on a horizontal line and having a different given horizontal line as its directrix. --- \Go{en-1.2-s309}{§ 309}. Maximum and minimum to which the two catenaries solving the preceding problem belong.

\Head{\HeadMark{1.2-h1336}{Chapter Eight. On Equilibrium in Elastic Strings}Chapter Eight.\NL On Equilibrium in Elastic Strings.}
\Go{en-1.2-s310}{§ 310}. The notion of elasticity in general. Definition of an elastic line, surface, and body. --- \Go{en-1.2-s311}{§ 311}. How to determine, for a system of \NFolio{MB3}{279}points in which every pair is elastically connected, the elastic forces produced by the action of external forces and the change in the relative position of the points. --- \Go{en-1.2-s312}{§ 312}. Application of the foregoing to a row of points in a straight line.

\Sp{Equilibrium in an elastically extensible string}. \Go{en-1.2-s313}{§ 313}. The equations of condition for this equilibrium. --- \Go{en-1.2-s314}{§ 314}. Equation of the elastic catenary. By how much each part of the chain is extended in this case. --- \Go{en-1.2-s315}{§ 315}. Extension of a freely hanging elastic string by its own weight and a weight attached to its lower end. A method proposed by \Sp{John Herschel} for determining the ratio in which gravity changes from one place on Earth to another.

\Sp{Equilibrium in an elastically bendable string}. \Go{en-1.2-s316}{§ 316}. Properties of the elastic angle. --- \Go{en-1.2-s317}{§ 317}. We can now derive the conditions of equilibrium in an elastically bendable string directly from those that hold for a perfectly flexible string. --- \Go{en-1.2-s318}{§ 318}. Remarks on the moment of elasticity at an arbitrary point of the string. What must be done to maintain equilibrium if the string is interrupted somewhere. The notion of tension in an elastic string. --- \Go{en-1.2-s319}{§ 319}. Equation for equilibrium in an elastically bendable string when forces lying in one plane act at all its points. We assume that the moment of elasticity is proportional to the curvature of the string. Determining the five arbitrary constants introduced by integrating the equation. --- \Go{en-1.2-s320}{§ 320}. Equation of equilibrium when the first and last elements of the string are fixed in given positions in a plane, but no other forces act on the string, or the equation of the elastic line in a plane. Axis of the line. --- \Go{en-1.2-s321}{§ 321}. Other forms of this equation. Tension of the line. --- \Go{en-1.2-s322}{§ 322}. Equation when the line departs only very slightly from the axis. Elastic force of the line and its law. --- \Go{en-1.2-s323}{§ 323}. The elastic line may also take the shape of a circle. The axis is then infinitely distant and the tension zero everywhere. --- \Go{en-1.2-s324}{§ 324}. The equations for equilibrium of an elastically bendable string in space. --- \Go{en-1.2-s325}{§ 325}. Determining the nine arbitrary constants introduced by integrating these equations. Maintaining equilibrium if the string is interrupted somewhere. Tension of the string. --- \Go{en-1.2-s326}{§ 326}. The equations of the elastic line in space, or of the shape of an elastically bendable string when no external forces act on it and only its first and last elements occupy given positions in space. Remarkable properties of this line. --- \Go{en-1.2-s327}{§ 327}. The cylindrical spiral is also among the various kinds of elastic line in space.

\Go{en-1.2-s328}{§ 328}. How the theorems on vis viva and least action carried over in \Go{en-1.2-s305}{§ 305} to equilibrium in a perfectly flexible string have related theorems for equilibrium in an elastically bendable string as well. --- \Go{en-1.2-s329}{§ 329}. Application to the elastic line. A remarkable theorem of \Sp{Daniel Bernoulli}. \NFolio{MB3}{280}Extension of the preceding investigation to the case where the moment of elasticity at each point of the string is proportional to an arbitrary function of the radius of curvature there.

\Sp{Equilibrium in a torsionally elastic string}. \Go{en-1.2-s330}{§ 330}. The notion of this capacity for twisting. Determining the elasticity of an angle formed by two planes. --- \Go{en-1.2-s331}{§ 331}. The equations of condition for equilibrium in the torsionally elastic string. --- \Go{en-1.2-s332}{§ 332}. Determining the twelve constants introduced by integrating these equations. --- \Go{en-1.2-s333}{§ 333}. Simplifying one of the equations for the case where forces act only at the beginning and the end of the string. In this case, if the initial shape of the string is a circle, its subsequent shape can also be that of a cylindrical spiral.

\ShortRule
\NFolio{MB3}{281}\Head{\HeadMark{1.2-h1343}{Part Two. Laws of Equilibrium between Forces Acting on Several Connected Rigid Bodies}Part Two.\NL Laws of Equilibrium between Forces Acting on Several Connected Rigid Bodies.}
\NFolio{MB3}{283}\Head{\HeadMark{1.2-h1344}{Chapter One. On Equilibrium with Two Connected Bodies}Chapter One.\NL On Equilibrium with Two Connected Bodies.}
\SecKey{1.2-s188}§ 188. Having investigated the laws of equilibrium between forces acting on one and the same body, we will now try to determine the conditions that must hold if forces applied to a \Sp{system of connected bodies} are to balance one another.

In general, we call two or more bodies connected when their relative position is subject to certain conditions that no force can violate, so that when the position of one or several of the bodies is given, that of the others is determined more or less, or even completely. Thus when one body of a system of connected bodies is moved, one or more of the other bodies, if not all, must also change position. Consequently the force producing the motion of the one body also influences the others. So for such a system to be in equilibrium, on each individual body in the system the forces acting directly on it must balance the effects it experiences from the forces applied to the other bodies.

Finding these effects is accordingly the main problem of the second part of statics that now follows. For once they are taken into account, every problem about the equilibrium of a system of connected bodies can be reduced to the equilibrium of isolated bodies, which we treated in the first part.

\SecKey{1.2-s189}\NFolio{MB3}{284}§ 189. The conditions to which we may take the relative position of the bodies to be subject are either entirely arbitrary or grounded in the nature of the bodies themselves. An arbitrary condition, for example, would be that however three bodies change their relative position, the area of the triangle formed by their centers of gravity should remain the same. Even if we can derive laws of equilibrium for such systems, which exist only in thought and cannot readily be realized physically, these derivations could be of interest only from a purely mathematical standpoint. Otherwise they would be of no real use, at least not directly. We will therefore consider here only those connections of bodies that are grounded in their \Sp{general physical properties}.

Of these properties, of which four are commonly counted, \Sp{extension}, \Sp{divisibility}, \Sp{inertia}, and \Sp{impenetrability}, obviously only the last can also cause forces acting on one of two bodies to exert their effect at the same time on the other. And even this happens only if the bodies touch and the forces acting on one of them compel it to penetrate the space occupied by the other, that is, drive it toward the side where the other body touches it and not in some other direction, since otherwise the contact, and with it the action, would cease.

But to simplify our investigation and make it easier, we will depart from this condition found in nature to the extent of treating contact between the bodies as unbreakable. Thus if one of two bodies connected by contact is held fixed, the only motion allowed to the other is one in which it continues to touch the first at as many points as initially. This hypothesis, at least in most cases, conflicts with the nature of things, and nothing prevents two bodies that merely touch from separating as soon as they are driven in opposite directions. Yet in every special case it will be easy to find the conditions that must be added to the other conditions of equilibrium on account of the possible separation of the bodies.

In fact, there are also systems in nature that agree more or less with our hypothesis. This is especially \NFolio{MB3}{285}true of a flexible string. For we can imagine it as a system of infinitely many infinitesimal bodies, each connected to two others by unbreakable contact. This gives us the advantage of being able to investigate equilibrium in a flexible string by the same principles as equilibrium in any other system of bodies in contact.

This \Sp{contact that no force can break} is therefore how we will suppose the bodies to be connected, and how the forces applied to one body will influence the others. For brevity we will drop the adjective ``unbreakable'' in what follows, since we are to understand all contact as unbreakable unless the contrary is stated.

\SecKey{1.2-i1353}\SecKey{1.2-s190}§ 190. \Sp{Axioms}. I. \emph{If there is equilibrium between forces acting on several connected bodies, it persists when the relative position of some or all of these bodies is made fixed.}

Consequently the conditions required for equilibrium of connected bodies must include all those required when some or all of these bodies are taken to have a fixed position relative to one another. In particular, the six equations of condition for equilibrium between forces applied to a single freely movable body (\Go{en-1.1-s66}{§ 66}) must hold also at equilibrium among forces acting on several connected bodies that are freely movable in themselves.

II. \emph{Equilibrium for several connected bodies is not destroyed if one or several of them are made immovable.}

Thus the conditions required for equilibrium of a system made up in part of immovable bodies must also be satisfied when we allow the immovable bodies to move.

III. \emph{If one or several of a number of connected bodies are immovable and there is equilibrium between forces acting on the movable ones, it is always possible to apply forces to the immovable ones in such a way that if the immovable ones \NFolio{MB3}{286}are also taken as movable, the equilibrium is not disturbed.}

Therefore the conditions for equilibrium of a system in which movable bodies are connected to immovable ones must be such that if we allow the immovable bodies to move, it is possible to apply forces to those bodies that balance the forces on the movable ones.

We should also note that axioms III and IV stated in \Go{en-1.1-s4}{§ 4} for a single body apply to any system of bodies as well, and that axiom VIII in \Go{en-1.1-s14}{§ 14} still holds if the two points on which the forces act belong to two different bodies connected in such a way that the distance between those two points is fixed.

\SecKey{1.2-s191}§ 191. With these axioms let us first investigate equilibrium in a system of only two freely movable bodies in contact. To start from the simplest case, let one of them be infinitesimal, or a physical point \(A\). Let us at first imagine the other, on whose surface this point can move in all directions, as spherical. If two forces \(P\) and \(R\) act on \(A\) and on the center \(C\) of the sphere, and the forces are equal and their directions directly opposite and hence normal to the surface, then they balance one another because the distance between their points of application \(A\) and \(C\) is fixed (\Go{en-1.1-s14}{§ 14}, VIII and \Go{en-1.2-s190}{§ 190}).

Since any force can be transferred without changing its effect to any point on its line of action rigidly connected to its initial point of application, equilibrium will still persist if we apply the force \(R\) acting on \(C\) at an arbitrary other point of the diameter of the sphere through \(A\). We can also replace it by two or more other forces acting at arbitrary points of the sphere, as long as it is their resultant. Finally, without destroying the equilibrium we will be able to give the body bounded by a spherical surface any other shape we please, as long as the element of surface in which the movable point \(A\) lies retains the position in which the force \(P\) acting at \(A\) meets it normally. For the equilibrium in question can depend only \NFolio{MB3}{287}on the position of this element of the surface, and on that of no other.

\emph{There is therefore equilibrium between several forces applied to a freely movable body and a force acting on a point \(A\) movable on its surface, if the former forces have a resultant equal and directly opposite to the latter force, and if the line of action of the force acting on \(A\), and hence that of the resultant of the other forces, meets the surface normally at \(A\).}

But these two conditions are both \Sp{sufficient} and \Sp{necessary} for equilibrium. For if the forces are in equilibrium, this will persist even if we make the point on the surface immovable and thus take it to be rigidly connected to the points of application of the other forces (\Go{en-1.2-s190}{§ 190}, I). But then, as for a single rigid body, the force acting on the point must balance the other forces and consequently, when reversed, be their resultant.

To prove the necessity of the second condition, suppose the line of action common to the force \(P\) at \(A\) and the resultant \(R\) of the other forces is inclined to the surface at an arbitrary angle and is not normal to it. Take the point at which this line cuts the surface, that is, the point of the surface above which \(A\) lies, as the point of application of \(R\). Then resolve \(R\) into forces \(R_1\) and \(R_2\) along a direction normal to the surface and a direction tangent to it. In the same directions also resolve \(P\) into \(P_1\) and \(P_2\). It is easy to see that this gives two pairs of equal and directly opposite forces, \(P_1\) and \(R_1\), and \(P_2\) and \(R_2\). Now \(P_1\) and \(R_1\) are normal to the surface and hence in equilibrium. Thus if \(P\) and \(R\) were to balance one another, \(P_2\) and \(R_2\) would have to do so too. But this is impossible, since nothing prevents the point \(A\) movable on the surface and the point of the surface itself above which it lies from following at the same time the opposite tangential directions in which \(P_2\) and \(R_2\) drive them; hence, etc.

\SecKey{1.2-s192}§ 192. \Sp{Additions}. \emph{a}) If there is equilibrium between the forces acting on the freely movable body and on the point movable on its surface, it will not be \NFolio{MB3}{288}interrupted if we make \Sp{the body immovable}. But then the forces applied to it no longer have any effect, from which we see the following.

\emph{If a force meeting a fixed surface normally acts on a point movable on the surface, the point is in equilibrium.}

Conversely, we have the following.

\emph{If a point that is movable on a fixed surface and subject to the action of a force stays at rest, the direction of the force is normal to the surface.}

For if we let the surface become movable, we can restore the equilibrium thus lost by applying forces to the surface (\Go{en-1.2-s190}{§ 190}, III). But by \Go{en-1.2-s191}{§ 191} this new equilibrium is possible only if the force acting on the point meets the surface normally.

\emph{b}) If conversely we make \Sp{the point immovable} instead of the body and thus restrict the mobility of the body so that its surface has to meet a fixed point \(A\), we find the necessary and sufficient condition for equilibrium of the forces acting on the body in much the same way as in the previous case. The forces must have a resultant that passes through \(A\) and meets the surface normally there.

\emph{c}) Suppose there are \Sp{two or more movable points} \(A\), \(B\), \(\ldots\) on the surface of a movable body, and a force acts on each point, \(P\) at \(A\), \(Q\) at \(B\), \(\ldots\), while several forces, or only one, or even none, act on the body. Then for equilibrium all the forces must balance one another just as if their points of application were rigidly connected, and the lines of action of the forces on the movable points must meet the surface normally.

The necessity of the first condition is clear as soon as we let the points \(A\), \(B\), \(\ldots\) become rigidly attached to the surface. That of the second follows from addition \emph{a} if we take the points to be movable on the surface but the body itself to be immovable (\Go{en-1.2-s190}{§ 190}, II). But these two conditions are also the only ones required for equilibrium. For if the forces acting on the body balance the forces \(P\), \(Q\), \(\ldots\) at the movable points just as if the points were fixed on the surface, then we must be able to replace the former forces by forces \(-P\), \(-Q\), \(\ldots\) that are equal and directly opposite to the latter and \NFolio{MB3}{289}act on points of the body itself. Now because by the second condition \(P\), \(Q\), \(\ldots\) are normal to the surface, by \Go{en-1.2-s191}{§ 191} there is equilibrium separately between \(P\) and \(-P\), between \(Q\) and \(-Q\), etc., and hence among all the forces.

\emph{d}) If the \Sp{points} \(A\), \(B\), \(\ldots\) are assumed \Sp{immovable}, but the body is left movable and thus subject to the condition that its surface meet two or more fixed points, then there is only one condition for the equilibrium of the forces acting on the body. It must be possible to replace these forces by others whose lines of action meet the fixed points and are normal to the surface at those points.

This condition is sufficient because, by addition \emph{b}, none of the normal forces obtained by the substitution can produce motion. It is also necessary because if we let the points become movable again, the forces that can be applied to the points to maintain equilibrium, by \Go{en-1.2-s190}{§ 190}, III, must by addition \emph{c} be normal to the surface and, when reversed, equivalent to the forces on the body.

\emph{e}) Suppose the surface of the body can \Sp{slide} at one or more fixed points and one or more movable points lie on the same surface. Then for equilibrium between forces applied at these movable points and at points of the body itself, it is necessary and sufficient that the forces at the movable points meet the surface normally, and that these forces together with the forces acting directly on the body can be replaced by others that meet the surface normally at the fixed points.

I pass over the proof, since it is quite similar to the proofs for the preceding cases in additions \emph{c} and \emph{d}. But I cannot help drawing attention to some \Sp{geometrical consequences} of a peculiar kind that can be drawn from this theorem.

Suppose the surface of a movable body is constrained to pass through a fixed point \(A\) and that on the surface there is a movable point \(B\) on which a force acts with a direction that remains parallel to itself, but that no force is applied to the body itself. By the last theorem, at equilibrium the body and the point \(B\) movable on its surface will take up a position in which the line of action of the force also passes through \(A\) and meets the surface normally at \(A\) \NFolio{MB3}{290}as well as at \(B\). But the body and the point \(B\) will certainly come into such a position, since otherwise the force, whose direction stays parallel to itself, would produce a Perpetuum mobile about the fixed point \(A\), which is impossible. This leads to the following conclusion.

\emph{On every continuously curved surface that closes on itself there is at least one pair of points such that a straight line through them meets the surface normally at both.}

On an ellipsoid, for example, there are three such pairs of points. The lines joining them are the three principal axes. Other than these there is no straight line that cuts the surface of the ellipsoid twice at right angles.

Suppose the surface of a body passes through two fixed points \(A\) and \(B\), and a force acts on a point \(C\) movable on that surface in a direction that remains parallel to itself and hence always makes the same angle with \(AB\). Then, once the body has reached the position of equilibrium, this line of action is normal to the surface at \(C\), lies in a plane with the normals drawn through \(A\) and \(B\), and meets those normals at one and the same point. Now since the body will certainly come into the equilibrium position, we infer the following.

\emph{On a continuously curved surface that closes on itself it is always possible to choose three points so that the normals through them lie in a plane and intersect at one point, the distance between two of the three points is of a given magnitude not exceeding the greatest chord of the surface, and the normal through the third point makes a given angle with the line joining the other two.}

By assuming still more fixed points we can find several other theorems of this kind. But it would be superfluous to set them down, since anyone will easily be able to derive them with the guidance provided by the theorems just given.

\SecKey{1.2-s193}§ 193. The equilibrium considered in \Go{en-1.2-s192}{§ 192}, \emph{d} and \emph{e}, of a body whose surface is constrained to pass through several fixed points requires some further discussion. The condition for this equilibrium was that for the forces applied to the body, which in \Go{en-1.2-s192}{§ 192}, \emph{e} also include the forces acting on the points movable on the surface, for all these forces we could substitute \NFolio{MB3}{291}a system of equivalent forces whose lines of action met the surface normally at the fixed points. But for two systems applied to a body to be equivalent, the quantities determining the intensities and directions of the forces must satisfy six equations (\Go{en-1.1-s66}{§ 66}, Additions). Thus if a given system is to be replaced by another consisting of \(n\) forces whose directions are given, this is in general always possible when \(n>5\). For if \(n=6\), the six unknown intensities can be found from those six equations. If \(n>6\), we can choose the intensities of \(n-6\) forces arbitrarily and use them to determine the other six. If, on the other hand, \(n<6\), then the \(n\) intensities can be eliminated from the six equations, leaving \(6-n\) equations of condition that must be satisfied if the given system is to admit of this reduction.

Thus if the surface of a body is required to pass through \(n\) fixed points, then for \(n>5\) we can always replace the forces acting on the body by \(n\) other forces that meet the surface normally at the \(n\) points. Their intensities have definite values for \(n=6\), but remain partly indeterminate for \(n>6\). Consequently there is always equilibrium here, whatever the forces acting on the body may be. Or, in other words, we have the following.

\emph{A body whose surface is constrained to pass through six or more fixed points is itself also immovable.}

If the number \(n\) of fixed points, and hence of the normal forces, is less than six, then \(6-n\) conditions must be satisfied between the directions of these forces and the directions and intensities of the forces applied to the body if the latter forces are to be reducible to the former. Hence in this case there is not always equilibrium. That is, we have the following.

\emph{The mobility of a body is never wholly removed if its surface is constrained to pass through fewer than six fixed points.}

If the \(6-n\) conditions are satisfied and there is therefore equilibrium, the normal forces have definite values.

These general theorems are, however, subject to several \Sp{exceptions}. First, in certain cases mobility can persist even with six or more fixed points. If the surface is a plane or a sphere \NFolio{MB3}{292}or, more generally, a surface of revolution, or if it is a screw surface, the number of fixed points can be arbitrary without destroying the mobility of the surface, since each of these surfaces can move within itself. Analytically this mobility shows itself in the possibility of eliminating all the normal forces, however many are taken, from the six equations mentioned above. This gives equations independent of those forces, expressing the conditions of equilibrium between the forces originally acting on the body.

Second, even with six or fewer fixed points, it can happen that some or all of the normal forces directed at them remain indeterminate in intensity. This occurs if some or all of the six, five, four, \(\ldots\) normal directions are so placed that forces acting along them can be in equilibrium. Suppose, for example, that for three points the corresponding normals \(\alpha\), \(\beta\), \(\gamma\) lie in a plane and meet at a point, and that we have reduced the given forces to three forces \(P\), \(Q\), \(R\) acting along \(\alpha\), \(\beta\), \(\gamma\). Then the forces
\[P+S\cdot \sin\beta^{\wedge}\gamma,\quad Q+S\cdot \sin\gamma^{\wedge}\alpha,\quad R+S\cdot \sin\alpha^{\wedge}\beta,\]
also directed along \(\alpha\), \(\beta\), \(\gamma\), are equivalent to them, whatever the intensity of \(S\) may be, since the three forces proportional to \(S\) balance one another by themselves.

\SecKey{1.2-s194}§ 194. The investigations that now follow, which concern equilibrium in \Sp{two or more} connected \Sp{bodies}, can always be reduced to the preceding considerations of equilibrium in a \Sp{body} and several \Sp{points} connected to it, some movable and some immovable. To show this at once in the simplest case, suppose the system consists of only two freely movable bodies \(a\) and \(a'\) whose surfaces touch at a point. This contact between their surfaces can plainly also be expressed by requiring that there be a point \(A\) that is movable on both surfaces at once. If we imagine it as a tiny body infinitesimal in all its dimensions, it keeps the bodies \(a\) and \(a'\) an infinitesimal distance apart at the place where they would meet without it.

\NFolio{MB3}{293}Now let the forces acting on the two bodies be in equilibrium, and first make the \Sp{intermediate point} \(A\), as we may call it, fixed in space. Since this does not destroy the equilibrium, and the bodies touch the fixed point \(A\) rather than directly touching one another, and so have no connection with each other, both the forces acting on \(a\) and those applied to \(a'\) must have a resultant along the common normal to the surfaces of the two bodies (\Go{en-1.2-s192}{§ 192}, \emph{b}). The two resultants must moreover be equal and opposite, so that if \(A\) is made movable again and the relative position of the bodies is fixed instead, the forces applied to them balance one another as if applied to a single rigid body.

But these conditions are sufficient as well as necessary. For suppose the forces acting on \(a\) have a resultant \(P\) along the normal at \(A\), and those acting on \(a'\) have a resultant \(P'\) equal and directly opposite to \(P\). Then apply at the intermediate point \(A\) itself two forces \(-P\) and \(-P'\) equal and opposite to these resultants. These latter forces balance one another and so cannot change the state of the system. But now, by \Go{en-1.2-s191}{§ 191}, \(P\) and \(-P\) are in equilibrium by themselves, as are \(P'\) and \(-P'\), so the whole system is also in equilibrium.

\SecKey{1.2-s195}§ 195. We will call two equal and opposite forces \Sp{reaction forces} if one is applied to each of two bodies in contact at their point of contact and their lines of action lie along the common normal there. Two such forces therefore always balance one another, and in terms of them we can also express the \emph{conditions of equilibrium of two bodies in contact at a point} found above as follows.

\emph{It must be possible to apply at the point of contact two reaction forces of such intensity that on each body separately there is equilibrium between the forces originally acting on it and the added reaction force.}

\SecKey{1.2-s196}§ 196. We can treat the more general case in much the same way, when two bodies \(a\) and \(a'\) touch at two or more points \(A\), \(B\), \(C\), \(\ldots\), and there is to be equilibrium between the forces \NFolio{MB3}{294}acting on them. First introduce an intermediate point at each contact and make these points fixed in space. If equilibrium existed initially, it cannot be lost in this way. Rather, there must now be equilibrium on each of the two bodies separately. Thus (\Go{en-1.2-s192}{§ 192}, \emph{d}) it must be possible to replace the forces acting on \(a\) by other forces \(P\), \(Q\), \(R\), \(\ldots\), and those acting on \(a'\) by other forces \(P'\), \(Q'\), \(R'\), \(\ldots\), whose lines of action lie along the normals \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) at the points of contact \(A\), \(B\), \(C\), \(\ldots\). Thus \(P\) and \(P'\) lie along the normal \(\alpha\), \(Q\) and \(Q'\) along the normal \(\beta\), and so on. Further, if we remove the constraint fixing the intermediate points but take the relative position of \(a\) and \(a'\) to be fixed, the original forces, and therefore the forces to which they have been reduced, that is, the forces \(P\) and \(P'\), \(Q\) and \(Q'\), \(R\) and \(R'\), \(\ldots\) along \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), must balance one another as forces acting on a single movable body.

Now when the forces originally acting on \(a\) are replaced by other forces \(P\), \(Q\), \(R\), \(\ldots\) along the directions \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), either the values of \(P\), \(Q\), \(R\), \(\ldots\) can be determined in only one way or they cannot. In the first case,
\[P+P'=0,\quad Q+Q'=0,\quad \ldots,\]
that is, the two forces acting along each of the normals \(\alpha\), \(\beta\), \(\ldots\) are in equilibrium by themselves. For if they were not, then since \(P\), \(Q\), \(\ldots\) and \(P'\), \(Q'\), \(\ldots\) are to be in equilibrium together, and thus \(P\), \(Q\), \(\ldots\) are to be equivalent to \(-P'\), \(-Q'\), \(\ldots\), there would, contrary to our assumption, be two ways to replace the original forces on \(a\) by others along the same directions \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), once by the forces \(P\), \(Q\), \(\ldots\) and once by the different forces \(-P'\), \(-Q'\), \(\ldots\). On the other hand, suppose that one or several, say two, of the forces \(P\), \(Q\), \(\ldots\), and hence just as many of the equivalent forces \(-P'\), \(-Q'\), \(\ldots\) acting along the same directions, can be chosen arbitrarily. If we then choose \(P\) and \(Q\) as we please and set
\[-P'=P,\quad -Q'=Q,\]
so that
\[P+P'=0,\quad Q+Q'=0,\]
then for the same reason as before, when all the forces had definite values, we must also have \(-R'=R\), \(\ldots\), and hence \(R+R'=0\), \(\ldots\).

We can therefore state the following as a necessary condition for equilibrium between \NFolio{MB3}{295}forces acting on two bodies that touch at several points.

\emph{At each point of contact it must be possible to apply two reaction forces} (\Go{en-1.2-s195}{§ 195}) (\emph{\(-P\) and \(-P'\) at \(A\), \(-Q\) and \(-Q'\) at \(B\), \(\ldots\)}) \emph{of such intensity that on each of the two bodies separately there is equilibrium between the original forces and those now added to it.}

But the converse holds as well.

\emph{If, after reaction forces have been added, each of the two bodies is in equilibrium by itself, the bodies, connected by contacts, must be in equilibrium even without the reaction forces.}

For equilibrium of the connected bodies must hold after we add the reaction forces, since this brings each individual body into equilibrium. That equilibrium cannot be lost if we take the reaction forces away again pair by pair, since each corresponding pair is in equilibrium by itself (\Go{en-1.2-s195}{§ 195}).

\Sp{Addition}. It is easy to see how the remarks made in \Go{en-1.2-s193}{§ 193} apply here too. If two bodies touch at six or fewer points, the intensities of the reaction forces in general have definite values. They remain indeterminate with \(7\), \(8\), \(\ldots\) contacts. Moreover, with \(5\), \(4\), \(\ldots\) contacts the bodies can always slide against one another, but in general can no longer do so if they touch at six or more points. Thus with \(6\), \(7\), \(\ldots\) contacts, except for certain simple surface shapes, equilibrium requires only that the forces on the two bodies balance as though they were applied to a single body. Finally, even with \(6\), \(5\), \(\ldots\) contacts the reaction forces can remain indeterminate, namely when the normals along which they act are so placed relative to one another that forces acting along those normals can balance one another.

\SecKey{1.2-s197}§ 197. So far we have assumed that each of the two bodies touching at one or more points is freely movable. Now let one of them be \Sp{immovable}. As before, \NFolio{MB3}{296}insert intermediate points at the contacts and take these points as rigidly connected to the immovable body. It is clear at once that if the forces on the movable body can produce motion, this motion is not impeded, and if they cannot, the resulting rest is not disturbed. Thus the conditions of equilibrium here must be identical to those (\Go{en-1.2-s192}{§ 192}, \emph{d}) that held when the surface of the body was constrained to pass through fixed points.

Thus if a movable body touches an immovable one at one or more points, the forces acting on the former are in equilibrium if and only if they can be replaced by others that meet the surface of the body normally at the points of contact. --- With six or more contacts this substitution is in general always possible, so a body connected by contact at \(6\), \(7\), \(\ldots\) points to an immovable body is also immovable.

\SecKey{1.2-s198}§ 198. Besides the contact between surfaces we have considered up to now, there are several other ways in which two bodies can meet at one or more points. For if each of the two bodies is bounded by several surfaces rather than by a single continuous surface, and so has \Sp{edges} and \Sp{vertices}, the two bodies can also meet at a point when a vertex or edge of one body meets a vertex, edge, or surface of the other.

Without returning to first principles, we can also derive the necessary and sufficient conditions for equilibrium in such meetings of two bodies directly from the conditions just found for contact between surfaces. Suppose two movable bodies are connected in any way at their vertices, edges, and surfaces. If the forces acting on the bodies are in equilibrium, it will not be disturbed if we blunt the meeting vertices and edges by an infinitesimal amount. This amounts to attaching infinitesimal spheres at the vertices and cylindrical bodies of infinitesimal diameter along the edges. But if there is no equilibrium, adding the small spheres and very thin cylinders will not bring it about either.

The added spheres and cylinders reduce the meeting of bodies at vertices and edges to contact between surfaces. Thus the general condition for equilibrium in \Go{en-1.2-s196}{§ 196} applies here too, according to which \NFolio{MB3}{297}it must be possible to apply at the points of contact reaction forces of such intensity that each of the two bodies comes into equilibrium separately. We have only to allow for a few things in determining the directions of these reaction forces, owing to the partly infinitesimal dimensions of the bodies added at the contact.

1) If an \Sp{edge or vertex} of one body \(a\) meets a \Sp{surface} of the other \(a'\) at a point, and we then place an infinitely thin cylinder along the edge or an infinitesimal sphere at the vertex, the resulting contact between surfaces has a completely determinate common normal, or line along which the reaction forces must act. It is the normal to the surface of the body \(a'\) at the point of contact. The same holds if

2) an \Sp{edge} of one body meets an \Sp{edge} of the other at an arbitrary angle. For draw a straight line through the point where they meet, normal to both edges at once. This line, and no other, is also normal to the cylinders at the point of contact of the cylinders fitted to the edges. But if

3) a \Sp{vertex} of one body meets an \Sp{edge} of the other, the direction of the reaction forces is not completely determinate. For if \(A\) is the point at which the vertex meets the edge, contact between the small sphere to be placed at the vertex and the thin cylinder to be attached along the edge can occur at an arbitrary point of the small circle in which the cylinder is cut by the plane drawn at \(A\) normal to its axis, or to the edge. The normal at the point of contact, or the direction of the reaction forces, is therefore any radius of this circle, that is, any one of the straight lines that cut the edge at \(A\) at right angles.

4) The direction of the reaction forces is entirely independent of the relative position of the bodies when a \Sp{vertex} meets a \Sp{vertex}. For if we fit the two vertices with small spheres and let these touch in place of the vertices, their normal at the point of contact, and consequently the line drawn through the meeting point of the vertices for the reaction forces, can have any direction whatsoever.

\SecKey{1.2-s199}§ 199. After these considerations we can express the law of equilibrium for two bodies that meet in any way at one or more points in the same words \NFolio{MB3}{298}as in \Go{en-1.2-s196}{§ 196}, where the bodies touched only at their surfaces. We need only take reaction forces in a slightly more general sense, to mean two equal forces acting in opposite directions at the place where two bodies meet at a point, one on one body and the other on the other. We add the condition that if the point where one body is met by the other is not a vertex or some other specified point of the body but lies on an edge or in general on a certain line or surface of the body, and can move along it as the bodies move relative to one another, then the line along which the reaction forces act is normal to that edge or surface. With reaction forces thus defined, the general result of the investigations so far is as follows.

\emph{Forces acting on two freely movable bodies connected at one or more points are in equilibrium if and only if reaction forces can be applied at those points of such intensity that on each body separately there is equilibrium between the original and the added forces. Or, what amounts to the same thing, the forces on one of the two bodies must be reducible to others whose lines of action meet the points of contact and are normal there to any surfaces or edges that meet, and the forces on both bodies must balance one another just as if they were acting on a single body.}

\emph{If one of the two bodies is immovable, then for equilibrium it is necessary and sufficient that the first of the latter two conditions be satisfied for the movable body.}

\SecKey{1.2-s200}§ 200. The \Sp{nature of the reaction forces} deserves a somewhat closer look. At equilibrium between forces acting on two connected bodies, on each body the original forces must balance the reaction forces to be applied to it. But without these added forces the original forces are in equilibrium with the original forces on the other body. Thus the reaction forces to be applied to one body have the same effect on it as the forces acting directly on the other body. So we can also regard the reaction forces as an expression of the influence exerted by \NFolio{MB3}{299}the forces on one body on the other body.

In real bodies, which are therefore more or less elastic and not perfectly rigid, this influence is revealed by a change, often only a very slight one, in the relative position of their particles, which are brought a little nearer together or moved a little farther apart. The change is greatest at the very places where the bodies are connected, just as if forces acted there directed from outside inward in the one case, and from inside outward in the other. We call such a force compression or pressure in the first case and tension in the second, or we include both under the common name \Sp{pressure}, taking tension as negative pressure.

Still, we must take good care not to regard these pressures as entirely identical with the earlier reaction forces. The reaction forces did not arise as forces actually present, but were introduced only as auxiliary forces to make the proofs easier and the conditions for equilibrium simpler to state. The pressures, by contrast, are forces that reveal their actual presence at equilibrium, like every other force, by changing the relative position of the particles of the bodies. They are therefore always completely determinate in intensity and direction, whereas the intensities of the reaction forces can have definite values only with six or fewer contacts between the surfaces of two bodies, to speak only of this kind of meeting (\Go{en-1.2-s196}{§ 196}, Addition).

\emph{This much is certain. At equilibrium the pressures a body experiences must balance the forces acting originally on it, just as the reaction forces to be applied to it must.}

Consequently, if the reaction forces can be determined in only one way, as is generally the case when two bodies touch at six or fewer points, then the pressure acting at each point of contact must equal the reaction force to be applied there. Otherwise, contrary to the hypothesis, still other forces could be applied at the points of contact that would balance the original ones.

But if two bodies touch at more than six points, \NFolio{MB3}{300}the pressures, substituted for the reaction forces, will indeed also satisfy the six equations that hold between the seven or more reaction forces. However, for elastic bodies there must be a sufficient number of further equations from which, together with the previous six, we can determine all the pressures. Deriving these other equations does not belong to our present purpose, since we are concerned only with perfectly rigid bodies.

One can of course ask whether, for two perfectly rigid bodies touching at more than six points, pressures of definite magnitudes also occur at the points of contact, and what their values are. Yet we cannot answer this question by experiment or by calculation unless we let the law of pressures for elastic bodies continue to hold for perfectly rigid bodies as the limiting state of elasticity, or call on some new law whose grounds, however, could only be metaphysical.

Be that as it may, this uncertainty in determining the pressures need concern us little. Here we are dealing only with auxiliary forces, and not with pressures in the proper sense. To accord with ordinary usage, however, we will henceforth also call these auxiliary forces \Sp{pressures} in place of reaction forces.

\ShortRule
\Head{\HeadMark{1.2-h1425}{Equilibrium of a Body That Is Not Completely Free to Move}Equilibrium of a Body That Is Not Completely Free to Move}
\SecKey{1.2-s201}§ 201. We will conclude by illustrating with some examples the theory just developed of equilibrium for two connected bodies. We will take one of the two bodies to be immovable, since if it too is movable, all that is further required for equilibrium of the whole is that the forces on both bodies balance one another as if acting on a single body (\Go{en-1.2-s199}{§ 199}).

First let the movable body be connected to the immovable one at only one point. Whatever this connection \NFolio{MB3}{301}may be, it is always necessary for equilibrium that the forces acting on the movable body have a single resultant whose line of action passes through the point. Therefore, if relative to three coordinate axes the system of forces acting on the body is given, as before, by \(A\), \(B\), \(C\), \(L\), \(M\), \(N\), if \((a, b, c)\) is the point where the bodies meet, and if \((U, V, W)\) is the resultant whose line of action passes through this point, or the pressure there, then by \Go{en-1.1-s69}{§ 69} we have the equations
\[\begin{aligned} A&=U, & L&=bW-cV, \\ B&=V, & M&=cU-aW, \\ C&=W, & N&=aV-bU. \end{aligned}\]

Eliminating the quantities \(U\), \(V\), \(W\) relating to pressure from these equations gives the equations of condition
\[L=bC-cB,\quad M=cA-aC,\quad N=aB-bA,\]
or more simply
\[L=0,\quad M=0,\quad N=0\]
if we take the point of meeting as the origin of the coordinates. The pressure exerted on that point, however, is \((A, B, C)\). Now if

1) a vertex or, more generally, a specified point of the movable body is connected to a specified point of the immovable body, or, what amounts to the same thing, if a specified point of a body is fixed but the body itself can rotate in any direction about it, then the pressure can have any direction whatsoever (\Go{en-1.2-s198}{§ 198}, 4). The three equations of condition we found,
\[L=0,\quad M=0,\quad N=0,\]
are therefore the only ones in this case. That is, we have the following.

\emph{For equilibrium of a body with a fixed point, it is necessary and sufficient that the moment of the forces about each of three axes intersecting at that point and not lying in one plane be zero.}

2) \emph{If the mobility of a body is restricted by requiring a specified point of it to remain on a fixed line, or a specified line of it to meet a fixed point, then for equilibrium the forces must have a resultant that meets the line at right angles at the point} (\Go{en-1.2-s198}{§ 198}, 3).

Therefore let the point coincide with the origin of the coordinates as before, and the line, or its tangent at that point \NFolio{MB3}{302}if the line is curved, coincide with the \(x\)-axis. With a rectangular coordinate system the resultant lies in the \(yz\)-plane, and so \(U=0\). Thus, since \(A=U\), we must add to the previous three equations of condition
\[L=0,\quad M=0,\quad N=0\]
the fourth
\[A=0.\]
That is, \emph{the sum of the forces measured along the line, or along its tangent at the point of meeting, must also be zero.}

3) \emph{If a specified point of a body can move on a fixed surface, or if a surface of the body has to meet a fixed point, the resultant of the forces must meet the surface normally at the point of meeting.}

Thus if the point is again taken as the origin of a rectangular coordinate system, and the plane of \(x\) and \(y\) is tangent to the surface there, the resultant must lie along the \(z\)-axis, giving \(U=0\) and \(V=0\). Besides the previous equations of condition
\[L=0,\quad M=0,\quad N=0,\]
the two equations
\[A=0,\quad B=0\]
must therefore now also be satisfied. That is, \emph{the sum of the forces must also be zero when measured separately along each of any two intersecting straight lines drawn in the tangent plane.}

\SecKey{1.2-s202}§ 202. If a body is prevented from moving at two of its points \(F\) and \(F'\), then at equilibrium all the forces must be reducible to two forces whose lines of action meet these points. So take \(F'\) as the origin of a rectangular coordinate system and \(F'F\) as the \(x\)-axis, set \(F'F=a\), and denote the resultants directed at \(F\) and \(F'\), or the pressures these points experience, by \((U, V, W)\), \((U', V', W')\). Then we must have
\[\left\{\begin{aligned} A&=U+U', & L&=0, \\ B&=V+V', & M&=-aW, \\ C&=W+W', & N&=aV. \end{aligned}\right.\tag{A}\]

This gives the following cases.

1) If \(F\) and \(F'\) are taken to be wholly immovable, nothing can be determined in advance about the directions of the pressures. Thus there are no relations between \(U\), \(V\), \(W\), \(U'\), \(V'\), \(W'\) \NFolio{MB3}{303}except those that follow from those equations themselves. But they determine only \(V\), \(V'\), \(W\), \(W'\), that is, the components of pressure at \(F\) and \(F'\) normal to \(FF'\). For the pressures \(U\) and \(U'\) directed along the line \(FF'\) itself, we find only the sum \(U+U'=A\). Thus \(L=0\), the only equation free of the pressures, remains as the condition for equilibrium, from which we conclude as follows.

\emph{For equilibrium of a body attached to a fixed axis \((FF')\), it is necessary and sufficient that the moment of the forces about this axis be zero.}

2) If only the point \(F'\) is fixed, while \(F\) can move along a fixed line, and the tangent drawn to that line at \(F\) makes angles \(\alpha\), \(\beta\), \(\gamma\) with the coordinate axes, then since the pressure \((U, V, W)\) must be normal to the line, we have the additional equation
\[U\cos\alpha+V\cos\beta+W\cos\gamma=0.\]
This adds no new condition of equilibrium to the preceding condition \(L=0\), but \(U\) and \(U'\) are no longer indeterminate.

There is an exception, however, if \(\cos\alpha=0\) and the line is therefore normal to \(FF'\). For greater simplicity, then, let the tangent to the line be parallel to the \(y\)-axis, so set \(\cos\gamma=0\) as well. Then \(V=0\), and we get the additional equation of condition \(N=0\). But the indeterminacy of \(U\) and \(U'\) persists, and from this we infer the following.

\emph{If a point \(F'\) of a body is fixed and another point \(F\) of the body can move along a fixed line whose tangent \(FG\)} (cf. \Go{en-fig-MB3_303.50}{Fig. 50}) \emph{is normal to \(F'F\), then at equilibrium the moment of the forces acting on the body must be zero both about the line \(F'F\) and about the normal \(F'H\) erected to the plane \(F'FG\) at \(F'\).}

\Figs{\OneFig{MB3_303.50}{50}}
As in 1), the vanishing of the moment about \(FF'\) prevents the body from rotating about that axis. But it is not immediately clear why the moment about \(F'H\) should also be zero. After all, since the line along which \(F\) can move is fixed, the body cannot rotate about \(F'H\) in general. It can do so only in the special case where the line is an arc of the circle drawn with \(F'\) as center \NFolio{MB3}{304}and \(F'F\) as radius in the plane \(F'FG\). Still, if the line is any other curve touched by \(FG\) as assumed, the element of the curve at the point \(F\) can be treated as an element of a circle drawn from \(F'\) as center. The body can therefore always be rotated about \(F'H\) as axis, even if in general only by an infinitesimal amount. The calculation thus gives us a more precise result than we expected, since it tries to secure the body even against an infinitesimal rotation. Infinitesimal mobility of this kind is of interest especially from a purely geometrical point of view, and we will therefore devote a separate investigation to it later (Chapter V).

3) If both points \(F\) and \(F'\) can move along given lines and the directions of these lines at \(F\) and \(F'\) are given by the angles \(\alpha\), \(\beta\), \(\gamma\) and \(\alpha'\), \(\beta'\), \(\gamma'\), then in addition to the six equations \((A)\) we have the following two.
\[\begin{aligned} &U\cos\alpha+V\cos\beta+W\cos\gamma=0, \\ &U'\cos\alpha'+V'\cos\beta'+W'\cos\gamma'=0; \end{aligned}\]
We can now determine all the pressures completely, and we also get a new equation of condition in addition to \(L=0\). If, for example, \(F\) and \(F'\) can move along the \(x\)-axis, hence along \(FF'\) itself, then \(U=0\) and \(U'=0\), and so the new condition is \(A=0\), that is, the sum of the forces measured in the direction of \(FF'\) must be zero.

If the points \(F\) and \(F'\) on the \(x\)-axis can move along lines parallel to the \(y\)-axis, the pressures are parallel to the plane of \(x\), \(z\), so that \(V=0\) and \(V'=0\), and hence \(B=0\) and \(N=0\). In this special case, then, two equations of condition are added to \(L=0\) in place of one. Satisfying the first, \(B=0\), prevents motion parallel to the \(y\)-axis. The other, \(N=0\), prevents a still possible infinitesimal rotation about the \(z\)-axis, much as in 2).

4) If the body touches a plane at both points, for example the plane of \(x\), \(y\), the pressures are directed normally to that plane. Consequently
\[U=0,\quad V=0,\quad U'=0,\quad V'=0\]
giving
\[A=0,\quad B=0,\quad L=0,\quad N=0\]
as the conditions of equilibrium.

\SecKey{1.2-s203}\NFolio{MB3}{305}§ 203. Let us also consider a body whose motion is constrained at three points \(F\), \(F'\), \(F''\). Let these points be \((a, b, c)\), \((a', b', c')\), \((0, 0, 0)\), so that \(F''\) is the origin of coordinates. Let the pressures at \(F\), \(F'\), \(F''\) be \((U, V, W)\), \((U', V', W')\), \((U'', V'', W'')\). We then have the following six equations.
\[\left\{\begin{aligned} A&=U+U'+U'', \\ B&=V+V'+V'', \\ C&=W+W'+W'', \\ L&=bW-cV+b'W'-c'V', \\ M&=cU-aW+c'U'-a'W', \\ N&=aV-bU+a'V'-b'U'. \end{aligned}\right.\tag{B}\]

\emph{Since the pressures cannot be eliminated from these equations alone, there is in general no condition of equilibrium if the three points are fixed, and the body is itself immobile}. This is already clear from the fact that the rotation about the axis that remains possible with two fixed points is prevented altogether by taking a third fixed point off the axis. The pressures themselves remain partly indeterminate.

If we let the points move in given lines, three new equations are added between the nine quantities \(U\), \(\ldots\), \(W''\). We then have nine equations from which we can determine these nine quantities, hence the intensity and direction of the three pressures. Even so, we still cannot find an equation free of the pressures, and the body therefore remains immobile.

There is an exception when the three lines are parallel to one another, since the body itself can then move parallel to them. If, for example, we take them parallel to the \(z\)-axis, we have
\[W=0,\quad W'=0,\quad W''=0\]
giving the condition \(C=0\), that is, the sum of the forces measured in the directions of the parallel lines must be zero.

Finally, if the body touches a plane at the three points, say the plane of \(x\), \(y\), and the points can therefore move in that plane, we have \(c=0\) and \(c'=0\). Also, since the pressures then meet the plane normally, we have
\[U=0,\quad U'=0,\quad U''=0,\quad V=0,\quad V'=0,\quad V''=0.\]
\NFolio{MB3}{306}From equations \((B)\) we thus find the conditions
\[A=0,\quad B=0,\quad N=0.\]
The remaining three equations become
\[\begin{gathered} C=W+W'+W'', \\ L=bW+b'W',\quad M=-aW-a'W', \end{gathered}\]
and from them the three pressures \(W\), \(W'\), \(W''\) normal to the plane can be determined.

If the three points at which the body touches the plane of \(x\), \(y\) lie on a straight line, for example on the \(x\)-axis, then we must also set \(b=0\) and \(b'=0\). This turns the second equation for the pressures into a fourth condition for equilibrium, \(L=0\). That is, the moment of the forces about the straight line in which the points lie must also be zero. But the two equations that remain for the three pressures no longer suffice to determine them completely.

\SecKey{1.2-s204}§ 204. \Sp{Addition}. If the body can move only parallel to the \(z\)-axis, so that every point of the body traces a line parallel to that axis, then by \Go{en-1.2-s203}{§ 203} the condition of equilibrium is \(C=0\). In the same way, the condition is \(A=0\) or \(B=0\) if the body can be translated only parallel to the \(x\)-axis or the \(y\)-axis.

If the body can only rotate about the \(x\)-axis, so that the only line each of its points can trace is a circle about that axis, then \(L=0\) is the condition of equilibrium (\Go{en-1.2-s202}{§ 202}). In the same way, the condition is \(M=0\) or \(N=0\) if the body can only be rotated about the \(y\)-axis or the \(z\)-axis.

\emph{The six equations}
\[A=0,\quad B=0,\quad C=0,\quad L=0,\quad M=0,\quad N=0\]
\emph{thus correspond respectively to the translations of the body along the \(x\)-, \(y\)-, and \(z\)-axes and the rotations about those axes, in such a way that if the body can undergo only one of these six motions, the equation corresponding to it is the one that governs the equilibrium of the forces acting on the body.}

The three translations and the three rotations are completely independent of one another. That is, we can always connect a body to one or more other bodies that are wholly or partly immobile, in such a way that it can take part in only one of these \NFolio{MB3}{307}six motions, or in whichever several of them we choose, and cannot undergo any of the others.

Just as the equation corresponding to a single possible motion is the condition of equilibrium when the body is capable of only that one of the six motions, so when the body can undergo two or more of the six motions together and is prevented from undergoing the rest, the equations corresponding to the possible motions are the necessary and sufficient conditions of equilibrium.

If, for example, a body touches a fixed plane at three points that do not lie on a straight line, and we take it as the plane of \(x\), \(y\), then the motions prevented are translation parallel to the \(z\)-axis and rotation about the \(x\)- and \(y\)-axes. The body can still be moved parallel to the \(x\)- and \(y\)-axes and rotated about the \(z\)-axis. Thus, of the six equations that must be satisfied for a body that can move entirely freely to be in equilibrium, three,
\[C=0,\quad L=0,\quad M=0\]
can be taken as already satisfied by the constraint the plane puts on the motion of the body. The remaining three,
\[A=0,\quad B=0,\quad N=0\]
stand as conditions to be satisfied (cf. \Go{en-1.2-s203}{§ 203}).

If just one point of the body is fixed, then, taking that point as the origin of coordinates, we can rotate the body about any of the three axes, but we cannot translate it along any of them. The conditions in this case are
\[L=0,\quad M=0,\quad N=0\]
(\Go{en-1.2-s201}{§ 201}).

Conversely, if the body cannot be rotated about any axis but can be translated in any direction parallel to its initial position, we find in the same way that
\[A=0,\quad B=0,\quad C=0\]
are the conditions of equilibrium.

\ShortRule
\NFolio{MB3}{308}\Head{\HeadMark{1.2-h1462}{Chapter Two. On Equilibrium with Any Number of Bodies Connected to One Another}Chapter Two.\NL On Equilibrium with Any Number of Bodies Connected to One Another.}
\SecKey{1.2-s205}§ 205. The theory developed in the first chapter for the equilibrium of forces acting on \Sp{two} bodies connected to one another has prepared us to go straight to the conditions of equilibrium in the fully general case, when \Sp{any number} of bodies connected to one another are subjected to forces. The following considerations will lead us to these conditions.

1) Imagine a system of more than two bodies \(a\), \(b\), \(c\), \(d\), \(\ldots\), each of which, as we will assume for now, can move freely and meets one or more or even all of the others at one or more points. For greater uniformity, let us suppose that the bodies are connected only by the contact of their surfaces, since by \Go{en-1.2-s198}{§ 198} all other ways in which they can meet can be reduced to this one. Finally, let forces be applied to two, several, or all of the bodies, and let the whole be in equilibrium.

2) At the places where one of the bodies, \(a\), touches the others \(b\), \(c\), \(\ldots\), insert intermediate points \(A\), \(A'\), \(A''\), \(\ldots\) between that body and the others (\Go{en-1.2-s194}{§ 194}). Fix these points and then remove the body \(a\). Equilibrium will be preserved, since taking the intermediate points as fixed removes all influence of \(a\) on \(b\), \(c\), \(\ldots\), and vice versa.

3) Let \(b\) be one of the bodies touched by \(a\), and \(A\) one of the intermediate points placed between \(a\) and \(b\). After removing \(a\), let \(A\) move in the surface of \(b\). If this upsets the equilibrium, it must be possible to apply to \(A\) a force \(P\) that restores it (\Go{en-1.2-s190}{§ 190}, III). This force must be normal to the surface of \(b\), \NFolio{MB3}{309}since otherwise, if \(b\) were fixed, \(A\) could not stay at rest on \(b\) (\Go{en-1.2-s192}{§ 192}, \emph{a}). We can also apply the force \(P\) to the surface of \(b\) itself, where \(A\) is, and then remove the intermediate point \(A\), which is now superfluous.

4) Remove, then, the fixed intermediate point \(A\) and where necessary replace it with a force \(P\) normal to \(b\) that restores equilibrium. In the same way, remove all the other intermediate points \(A'\), \(A''\), \(\ldots\) one by one. In place of them apply to the surfaces of \(b\), \(c\), \(\ldots\) where the points were, that is, at the points where these surfaces touch \(a\), the normal forces \(P'\), \(P''\), \(\ldots\) needed to maintain equilibrium.

5) In the system of \(b\), \(c\), \(\ldots\), the forces originally acting on these bodies are now in equilibrium with the added forces \(P\), \(P'\), \(\ldots\). Now in the system of all the bodies \(a\), \(b\), \(c\), \(\ldots\), the original forces on \(b\), \(c\), \(\ldots\) are in equilibrium with the forces on \(a\). Hence the forces on \(a\) are equivalent to \(P\), \(P'\), \(\ldots\), and \(a\) must come into equilibrium on its own if the forces \(P\), \(P'\), \(\ldots\) are also applied to it in the opposite directions. This gives us the following result.

If forces acting on a system of freely movable bodies \(a\), \(b\), \(c\), \(\ldots\) in contact with one another are in equilibrium, it is possible to apply reaction forces (\Go{en-1.2-s195}{§ 195}) at the places where any one of the bodies, \(a\), touches the others \(b\), \(c\), \(\ldots\). These can be given intensities such that the body \(a\) on its own, and the system of mutually touching bodies \(b\), \(c\), \(\ldots\) on its own, both come into equilibrium.

6) Now actually apply these reaction forces to the system of \(a\), \(b\), \(c\), \(d\), \(\ldots\) as it was originally given. Since this puts the system of \(b\), \(c\), \(d\), \(\ldots\) in equilibrium on its own, we can likewise add reaction forces at the places where one of these bodies \(b\) touches the others \(c\), \(d\), \(\ldots\). We can make them such that in addition to \(a\), both \(b\) on its own and the system of \(c\), \(d\), \(\ldots\) on its own are in equilibrium. By repeating the same procedure with the system of \(c\), \(d\), \(\ldots\), we can further ensure that besides \(a\) and \(b\), both \(c\) on its own and the system of the remaining bodies \(d\), \(\ldots\) on its own come into equilibrium. We can continue this operation until each body of the original system is individually in equilibrium. By then, at every place where two bodies of the system touch and where it was deemed necessary under 3), \NFolio{MB3}{310}reaction forces have been added one by one. We have thus found the following condition for the equilibrium of the system, exactly analogous to the one found for just two bodies in \Go{en-1.2-s196}{§ 196}.

\emph{If the forces acting on a system of bodies that touch one another and are themselves freely movable are to balance one another, it must be possible to apply reaction forces of such intensity at the places of contact that for each body separately the original forces are in equilibrium with the ones applied to it there.}

That this \Sp{necessary} condition of equilibrium is also always \Sp{sufficient} is proved just as in \Go{en-1.2-s196}{§ 196}. Suppose reaction forces can be added to the system of mutually touching bodies in such a way that each body comes into equilibrium on its own, and thus the whole system is also in equilibrium. Then the system must be in equilibrium even without the reaction forces. Any two corresponding reaction forces are in equilibrium on their own, so each such pair can be removed again without disturbing the equilibrium of the system.

\SecKey{1.2-s206}§ 206. \Sp{Further Remarks}. \emph{a}) We inserted fixed intermediate points \(A\), \(A'\), \(\ldots\) at the places where \(a\) touches \(b\), \(c\), \(\ldots\), separated the body \(a\), and then allowed \(A\) to move in the surface of \(b\). When allowing \(A\) to move \Sp{upset} the equilibrium, we applied a force \(P\) to \(A\) normal to \(b\) to restore equilibrium.

If the equilibrium is \Sp{not upset} by making \(A\) movable, two cases can arise. Either the remaining fixed points \(A'\), \(A''\), \(\ldots\) are present in such numbers and in such positions that no force applied to \(A\) and directed normally to \(b\) can produce motion, however great it is, or this force can upset the existing equilibrium however small its intensity. The latter case occurs, for example, if \(a\) touches only one of the other bodies, and if the forces originally acting on \(a\) are in equilibrium on their own, so that the original forces on \(b\), \(c\), \(\ldots\) are also in equilibrium with one another.

In the latter case the force to be applied at \(A\) is therefore necessarily zero. In the former, we can apply a force \(P\) of arbitrary intensity at \(A\), and it may likewise be \NFolio{MB3}{311}possible to apply normal forces \(P'\), \(P''\), \(\ldots\) of arbitrary intensity at some of the remaining intermediate points \(A'\), \(A''\), \(\ldots\), once we have made them movable in the surfaces they touch.

In \Go{en-1.2-s205}{§ 205} no forces were applied at those among the points \(A\), \(A'\), \(\ldots\) whose freedom to move does not already upset the equilibrium. For greater generality, apart from the latter of the two cases just mentioned, we can let normal forces \(P\), \(P'\), \(\ldots\) of arbitrary intensity act on these points and use them to determine the intensities of the forces needed at the remaining points to preserve equilibrium. Next apply all the forces \(P\), \(P'\), \(\ldots\) to the surfaces of \(b\), \(c\), \(\ldots\) themselves and the directly opposite forces \(-P\), \(-P'\), \(\ldots\) to the body \(a\) after putting it back. Then, just as before, both \(a\) and the system of \(b\), \(c\), \(\ldots\) are kept in equilibrium, each on its own. We can proceed in the same way with the reaction forces to be applied to \(b\) and \(c\), \(d\), \(\ldots\), and so on. The condition ultimately reached for the equilibrium of the entire system, however, is the same as the one stated in \Go{en-1.2-s205}{§ 205}.

\emph{b}) In \Go{en-1.2-s205}{§ 205}, 4 we showed that when any one of the bodies, \(a\), is removed from the others \(b\), \(c\), \(\ldots\), the others form a system that comes into equilibrium on its own when the forces \(P\), \(P'\), \(\ldots\) are applied. It can happen, however, that the bodies remaining after removing \(a\) make up two or more systems instead of one, having previously been united by \(a\) into a single system. This in no way weakens the reasoning that follows. For just as before, in these cases equilibrium in each of the separate systems formed by removing \(a\) is maintained by the fixed points \(A\), \(A'\), \(\ldots\) and, once those points are removed, by the normal forces \(P\), \(P'\), \(\ldots\). On \(a\) itself, again just as before, the original forces will be in equilibrium with \(-P\), \(-P'\), \(\ldots\).

\SecKey{1.2-s207}§ 207. So far we have taken every body in the system to be freely movable. Let us now suppose that the body \(a\) considered in \Go{en-1.2-s205}{§ 205} is immobile and that each of the others can therefore move only within certain limits. It is clear, just as it was there, that if the system is in equilibrium, at the points where \(a\) touches the other bodies \(b\), \(c\), \(\ldots\), we can apply normal forces \(P\), \(P'\), \(\ldots\) to \(b\), \(c\), \(\ldots\), so that these bodies remain at rest even \NFolio{MB3}{312}after removing \(a\). The same holds if several of the bodies in the system are taken as immobile. Indeed, several immobile bodies can always be considered parts of a single immobile body. Now since the forces \(-P\), \(-P'\), \(\ldots\) have no effect when applied to the immobile body \(a\), the necessary condition of equilibrium found in \Go{en-1.2-s205}{§ 205} applies in full even when one or more of the bodies in the system are immobile. And just as at the end of \Go{en-1.2-s205}{§ 205}, this necessary condition can be shown to be sufficient in the present case as well.

\emph{Whether every body in the system is itself freely movable or one or several of them are immobile, and whether they are joined by contact between their surfaces, as we have assumed so far, or joined in one of the other ways mentioned in} \Go{en-1.2-s198}{§ 198} \emph{for connecting bodies to one another} (\Go{en-1.2-s205}{§ 205}, 1), \emph{the necessary and sufficient condition of equilibrium is always that it be possible to apply reaction forces at the points where the bodies meet} (\Go{en-1.2-s199}{§ 199}) \emph{with such intensities that each movable body comes into equilibrium on its own.}

Finally, here as in \Go{en-1.2-s200}{§ 200}, when the reaction forces have completely determined values, they express the pressures the bodies exert on one another at the points where they meet.

\ShortRule
\Head{\HeadMark{1.2-h1482}{The Equation of Virtual Velocities for Bodies Connected to One Another}The Equation of Virtual Velocities for Bodies Connected to One Another.}
\SecKey{1.2-s208}§ 208. In the first part of the Statics (\Go{en-1.1-s178}{§ 178}) we proved that if forces acting on a freely movable body are in equilibrium, then for any infinitesimal displacement of the body the sum of the products of each force and the virtual velocity of its point of application is always zero. We will now use the condition just developed for the equilibrium of several bodies connected to one another to show that this principle \Sp{applies in full generality to every such system as well}. To this end we will first establish the principle for \Sp{two} reaction forces applied at the point where two bodies meet, which always balance one another.

\NFolio{MB3}{313}1) Let \(a\) and \(b\) be two bodies whose surfaces touch at a point. Call the point in space at which the contact occurs \(C\) (cf. \Go{en-fig-MB3_313.51}{Fig. 51}). Let \(A\) and \(B\) be the two points in the surfaces of the bodies \(a\) and \(b\) that meet at \(C\), and let \(c\) be the common normal to the two surfaces at the point of contact \(C\).

2) Now displace the system of the two bodies by an infinitesimal amount without letting them cease to touch (\Go{en-1.2-s189}{§ 189}). Call the point in space where the contact now occurs \(C'\), and let \(c'\) be the normal at the new point of contact. The two points \(A\) and \(B\) in the surfaces that formerly met at \(C\) will no longer coincide with \(C'\), at least in general, since one surface may also have slid along the other. Let \(A'\) and \(B'\) therefore be the positions in space now occupied by the points \(A\) and \(B\) of the surfaces.

\Figs{\OneFig{MB3_313.51}{51}}
3) Since \(A'\) and \(B'\) are thus infinitesimally close in the surfaces to their point of contact \(C'\) after the displacement, the angle of the straight line \(A'B'\) with \(c'\) is infinitesimally close to a right angle. And since \(c'\) makes only an infinitesimal angle with \(c\), the angle of \(A'B'\) with \(c\) also differs from a right angle by an infinitesimal amount. Hence if \(F\) and \(G\) are the orthogonal projections of \(A'\) and \(B'\) onto \(c\), we may treat \(FG\) as vanishing or zero compared with \(A'B'\) and with the other small quantities that determine the displacement.

4) Now let two equal forces act on the points \(A\) and \(B\) of the bodies, which coincide initially at \(C\), in opposite directions along the normal \(c\). These forces, called \(P\) and \(-P\), balance one another by \Go{en-1.2-s195}{§ 195}. The virtual velocities of their points of application, that is, the displacements \(AA'\) and \(BB'\) of these points projected along the directions of the forces, are \(CF\) and \(CG\). Hence the sum of the products of the forces and the virtual velocities is
\[CF\cdot P-CG\cdot P=GF\cdot P=0.\]

5) \emph{This proves the principle of virtual velocities for the equilibrium of two} \NFolio{MB3}{314}\emph{reaction forces applied at a contact between surfaces. It is proved in exactly the same way for two reaction forces that come into play when a surface meets a line or a point, or when two lines meet.}

For in all these cases the normal at the contact, along which the reaction forces act, has a position determined completely by the elements in contact. It can be shown as before that after an infinitesimal displacement the two points \(A\) and \(B\), which coincide initially, come to lie at a distance from one another that, measured along the normal, is of higher order.

6) When a given point \(B\) of one body can move along a given line of the other, let \(A\) be the point of the line where \(B\) lies. If after the displacement of the two bodies \(A\) reaches \(A'\) and \(B\) reaches \(B'\), then \(A'B'\) is an element of the line in its second position. It is therefore infinitesimally close to being perpendicular to the normal plane to this line through \(A'\), and hence also to the normal plane through the point \(A\) of the line in its first position. The orthogonal projection of \(A'B'\) onto any straight line drawn through \(A\) in this latter normal plane is of the second or a higher order. Now the directions of two reaction forces acting on \(A\) and \(B\) must always lie along one of the normals to the curve through \(A\). So in this case as well the projection of \(A'B'\) in the direction of the reaction forces is always of order higher than the first, and the rest follows as in 4).

7) Finally, if \(A\) and \(B\) are two inseparable points of two bodies, then after the displacement \(A'\) and \(B'\) also coincide. Whatever the direction of the reaction forces, which here remains undetermined for now, the projections of \(A'\) and \(B'\) along it always coincide. The principle therefore holds here too.

\SecKey{1.2-s209}§ 209. Once again let two bodies \(a\) and \(b\), freely movable in themselves, be connected at a point. Let the point \(A\) of \(a\) meet the point \(B\) of \(b\) there, and let the connection be of any one of the kinds already listed. Let the forces \(P_1\), \(P_2\), \(\ldots\) act on the points \(A_1\), \(A_2\), \(\ldots\) of \(a\) and the forces \(Q_1\), \(Q_2\), \(\ldots\) on the points \(B_1\), \(B_2\), \(\ldots\) of \(b\), and let the system of both bodies be in equilibrium. As this requires, let \(P\) and \(Q\) be the two reaction forces to be applied at \(A\) and \(B\) so that \NFolio{MB3}{315}each of the three systems 1) \(P\), \(P_1\), \(P_2\), \(\ldots\), 2) \(Q\), \(Q_1\), \(Q_2\), \(\ldots\), and 3) \(P\), \(Q\) is in equilibrium on its own. Now displace one of the two bodies arbitrarily and the other in any way its connection to the first allows. If \(p\), \(p_1\), \(p_2\), \(\ldots\), \(q\), \(q_1\), \(q_2\), \(\ldots\) denote the resulting virtual velocities of the points of application \(A\), \(A_1\), \(A_2\), \(\ldots\), \(B\), \(B_1\), \(B_2\), \(\ldots\), then by \Go{en-1.1-s178}{§ 178} we have
\[\begin{aligned} &Pp+P_1p_1+P_2p_2+\ldots=0, \\ &Qq+Q_1q_1+Q_2q_2+\ldots=0, \end{aligned}\]
and
\[0=Pp+Qq\]
since \(Q=-P\) and since by \Go{en-1.2-s208}{§ 208} we have \(p=q\) for every kind of connection. But adding these three equations gives
\[P_1p_1+P_2p_2+\ldots+Q_1q_1+Q_2q_2+\ldots=0.\]

\emph{This proves the principle for two bodies that meet at one point.}

Suppose two or more points \(A\), \(A'\), \(\ldots\) of one body are connected in any way to as many points \(B\), \(B'\), \(\ldots\) of the other, \(A\) to \(B\), \(A'\) to \(B'\), \(\ldots\). Let \(P\), \(P'\), \(\ldots\) and \(Q\), \(Q'\), \(\ldots\) be the respective reaction forces to be applied there at equilibrium, and \(p\), \(p'\), \(\ldots\) and \(q\), \(q'\), \(\ldots\) the virtual velocities of the points. The condition that on each body the original forces must be in equilibrium with the added reaction forces leads to the two equations
\[\begin{aligned} &Pp+P'p'+\ldots+P_1p_1+P_2p_2+\ldots=0, \\ &Qq+Q'q'+\ldots+Q_1q_1+Q_2q_2+\ldots=0. \end{aligned}\]

For the same reason as before, here too we have
\[Pp+Qq=0\]
and likewise
\[P'p'+Q'q'=0,\quad \ldots\]
so adding the two equations gives the same equation of virtual velocities as before.

If either body, say \(b\), is immobile, \(q\), \(q'\), \(\ldots\), \(q_1\), \(q_2\), \(\ldots\) are zero. The second of those equations is then satisfied automatically. But since we always have \(p=q\), \(p'=q'\), \(\ldots\), the quantities \(p\), \(p'\), \(\ldots\) are zero as well. This reduces the first equation to
\[P_1p_1+P_2p_2+\ldots=0\]
which thus expresses the principle of virtual velocities for the case just assumed.

\SecKey{1.2-s210}\NFolio{MB3}{316}§ 210. In much the same way we can establish the principle for a system \Sp{of three or more} freely movable bodies connected to one another. First, for each body separately, set up the equation of virtual velocities expressing the equilibrium of the forces originally acting on it and the reaction forces to be applied to it where it meets the other bodies (\Go{en-1.2-s207}{§ 207}). Then add all these equations. Since the two reaction forces at any one meeting are in equilibrium on their own, any two terms in the resulting sum containing paired reaction forces will cancel one another, leaving only the terms from the original forces. The sum of these terms, that is, the sum of the products of each original force and the virtual velocity of its point of application, will therefore be zero here as well.

If one or several of the bodies in the system are immobile, the only change in the argument just outlined is that we set up equations only for the movable bodies. In these equations we leave out the terms containing the reaction forces applied to the movable bodies where they meet the immobile ones, since, as we already saw in \Go{en-1.2-s209}{§ 209}, the virtual velocities are always zero at these places. In the sum of all the equations, the terms from places where two movable bodies meet cancel in pairs as before. Once again we find that the sum of the forces multiplied by their virtual velocities is zero for every possible infinitesimal displacement of the system.

\emph{This proves the principle for all possible ways in which bodies in any number can be connected to one another by meeting directly. Even flexible lines or strings and flexible surfaces are covered, since such a line or surface can be taken as a system of infinitesimal rigid bodies connected to one another.}

\SecKey{1.2-s211}§ 211. It remains to prove the converse.

\emph{If the equation of virtual velocities is satisfied for every displacement consistent with the way the bodies are connected, then the forces are in equilibrium.}

\NFolio{MB3}{317}This proof can be given as follows, after \Sp{Laplace}\Fn{Traité de mécanique céleste, tome I, livre I, Chap. III.} and \Sp{Poisson}\Fn{Traité de mécanique, sec. édit., tome I, Art. 336.}

Suppose that for every possible displacement of the system we had
\[P_1p_1+P_2p_2+\ldots=0\]
and that motion nevertheless occurred, with the result that the points of application \(A_1\), \(A_2\), \(\ldots\) began to move in the directions \(A_1B_1\), \(A_2B_2\), \(\ldots\). Then it would have to be possible to apply to \(A_1\), \(A_2\), \(\ldots\) forces of suitable intensities \(Q_1\), \(Q_2\), \(\ldots\) in the opposite directions \(B_1A_1\), \(B_2A_2\), \(\ldots\), so as to prevent these motions and bring about equilibrium. Let \(q_1\), \(q_2\), \(\ldots\) denote the paths of \(A_1\), \(A_2\), \(\ldots\) in some displacement of the system, measured in the directions of \(Q_1\), \(Q_2\), \(\ldots\). The equilibrium of \(P_1\), \(P_2\), \(\ldots\) and \(Q_1\), \(Q_2\), \(\ldots\) would then require
\[P_1p_1+P_2p_2+\ldots+Q_1q_1+Q_2q_2+\ldots=0\]
and thus, by the assumed equation,
\[Q_1q_1+Q_2q_2+\ldots=0.\]

But that is impossible. For if we take as the infinitesimal displacements of \(A_1\), \(A_2\), \(\ldots\) the very lines that these points would trace in the directions \(A_1B_1\), \(A_2B_2\), \(\ldots\) in the first element of time because equilibrium is absent, the virtual velocities \(q_1\), \(q_2\), \(\ldots\) are identical with these lines and have directions directly opposite to those of \(Q_1\), \(Q_2\), \(\ldots\). Hence every product \(Q_1q_1\), \(Q_2q_2\), \(\ldots\) would be negative, or at least some would be negative and the rest zero, according as all the points of application began to move or only some of them. The sum of these products could therefore not be zero.

Simple as this proof is, it seems to me hardly admissible in \Sp{statics}. The proposition it calls on at the very outset can become fully evident only in \Sp{dynamics}, where we consider both the forces and their points of application and the velocities of those points produced by the forces. So it may be as well to add a proof that, though less simple, has in its favor the fact that it rests only on the axioms used so far.

\SecKey{1.2-s212}\NFolio{MB3}{318}§ 212. Imagine a system of \(n\) movable bodies \(a\), \(b\), \(c\), \(\ldots\) connected in any way to one another and, if we wish, also to other immobile bodies. The forces \(P_1\), \(P_2\), \(\ldots\), \(Q_1\), \(Q_2\), \(\ldots\), \(R_1\), \(R_2\), \(\ldots\) act on these bodies, and \(p_1\), \(p_2\), \(\ldots\), \(q_1\), \(q_2\), \(\ldots\), \(r_1\), \(r_2\), \(\ldots\) are the virtual velocities of the points of application. We will now prove the following propositions about this system in order.

\SecKey{1.2-i1508}I. \emph{If the forces \(P_1\), \(P_2\), \(\ldots\) act on just one body \(a\) of the system, and if}
\[\sum P_1p_1=0\]
\emph{then there is equilibrium.}

\Sp{Proof}. Either the forces \(P_1\), \(P_2\), \(\ldots\) are in equilibrium on their own, that is, even when \(a\) is isolated from the other bodies, or they can be reduced to one force \(P\) or to two forces \(P\), \(Q\) that cannot be reduced any further.

In the first case the proposition to be proved is clear in itself.

In the second case, for every possible displacement of the body \(a\) when it is entirely free (\Go{en-1.1-s178}{§ 178}), and hence also when its mobility is partly constrained by immobile bodies, we have
\[\sum P_1p_1=Pp\]
so \(p=0\). That is, the point of application \(A\) of the force \(P\), a point of the body \(a\), is either fixed or can move in a fixed line or surface normal to the direction of \(P\). The force \(P\) can therefore never set the point \(A\) in motion (\Go{en-1.2-s192}{§ 192}, \emph{a}), and consequently cannot set the system in motion either. The forces \(P_1\), \(P_2\), \(\ldots\) that are equivalent to \(P\) cannot do so either.

In the third case we have
\[\sum P_1p_1=Pp+Qq\]
and hence
\[Pp+Qq=0.\]
Take the point of application \(B\) of the force \(Q\) to be fixed. Then \(q=0\), and so \(p=0\) as well. That is, the force \(P\), the only one of \(P\) and \(Q\) that can still act when \(B\) is taken as fixed, can produce no motion (2nd case). It must therefore be possible to apply at \(B\) a force \(Q'\) that balances \(P\) if \(B\) is made movable again and \(Q\) is left out (\Go{en-1.2-s190}{§ 190}, III). Accordingly,
\[Pp+Q'q'=0\]
\Go{en-1.2-s210}{§ 210}), and hence
\[Qq-Q'q'=0.\]
\NFolio{MB3}{319}Now \(Q\) and \(-Q'\) act at the very same point \(B\) and can therefore be reduced to a single force. By the last equation they balance one another (2nd case). Hence \(P\), \(Q'\), \(Q\), \(-Q'\), that is, \(P\) and \(Q\), are also in equilibrium, and so are the equivalent forces \(P_1\), \(P_2\), \(\ldots\).

II. \emph{If the forces \(P_1\), \(P_2\), \(\ldots\) and \(Q_1\), \(Q_2\), \(\ldots\) act respectively on two bodies \(a\) and \(b\) of the system, and if}
\[\sum P_1p_1+\sum Q_1q_1=0\]
\emph{then there is equilibrium.}

\Sp{Proof}. Take \(b\) to be immobile. Then \(q_1\), \(q_2\), \(\ldots\) are zero, and the equation reduces to \(\sum P_1p_1=0\), so there is equilibrium \Go{en-1.2-i1508}{(I)}. Next make \(b\) movable again, still without letting the forces \(Q_1\), \(Q_2\), \(\ldots\) act on \(b\). It must then be possible to apply one or two forces \(Q\) and \(Q'\) to \(b\) that preserve equilibrium. Now that the system's original mobility has been restored, we therefore have
\[\sum P_1p_1+Qq+Q'q'=0\]
(\Go{en-1.2-s210}{§ 210}), and hence
\[\sum Q_1q_1-Qq-Q'q'=0\]
from which we conclude that the forces \(Q_1\), \(Q_2\), \(\ldots\), \(-Q\), \(-Q'\) acting on \(b\) are in equilibrium on their own. Now the forces \(P_1\), \(P_2\), \(\ldots\), \(Q\), \(Q'\) on \(a\) and \(b\) are also in equilibrium. So all these forces taken together, that is, \(P_1\), \(P_2\), \(\ldots\), \(Q_1\), \(Q_2\), \(\ldots\), cannot produce any motion of the system.

III. \emph{If the forces \(P_1\), \(P_2\), \(\ldots\) and \(Q_1\), \(Q_2\), \(\ldots\) and \(R_1\), \(R_2\), \(\ldots\) act on three bodies \(a\), \(b\), and \(c\) of the system, and if}
\[\sum P_1p_1+\sum Q_1q_1+\sum R_1r_1=0\]
\emph{then there is equilibrium.}

\Sp{Proof}. Make \(c\) immobile. Then
\[r_1=0,\quad r_2=0,\quad \ldots\]
and hence
\[\sum P_1p_1+\sum Q_1q_1=0\]
and the system is in equilibrium by the preceding proposition. Now make \(c\) movable again while removing the forces \(R_1\), \(R_2\), \(\ldots\) originally acting on \(c\). We can then preserve equilibrium by applying to \(c\) two forces \(R\) and \NFolio{MB3}{320}\(R'\), or even just one. Accordingly, for every displacement of the system,
\[\sum P_1p_1+\sum Q_1q_1+Rr+R'r'=0\]
and so
\[\sum R_1r_1-Rr-R'r'=0.\]
The forces \(R_1\), \(R_2\), \(\ldots\), \(-R\), \(-R'\) on \(c\) must therefore be in equilibrium on their own. Combined with the equilibrium of \(P_1\), \(P_2\), \(\ldots\), \(Q_1\), \(Q_2\), \(\ldots\), \(R\), \(R'\), this gives the equilibrium of \(P_1\), \(P_2\), \(\ldots\), \(Q_1\), \(Q_2\), \(\ldots\), \(R_1\), \(R_2\), \(\ldots\) that we had to prove.

IV. \emph{If forces act on several or all of the bodies in the system and satisfy the equation of virtual velocities, then the system is in equilibrium.}

\Sp{Proof}. In I, II, and III this proposition was proved for the special cases where forces act on one, two, or three bodies in the system. Just as we went from one body to two and from two to three, so we can reason from three to four, and so on, until we reach all the bodies of the system.

\SecKey{1.2-s213}§ 213. In \Go{en-1.1-s182}{§ 182} and \Go{en-1.1-s184}{§ 184}, by integrating the equation of virtual velocities as it applied to a single freely movable body, we derived two functions that each reached their \Sp{greatest} or \Sp{least} value at equilibrium. Now that we have proved that the equation of virtual velocities also applies to every system of bodies connected to one another, the functions found there will be \Sp{maxima} or \Sp{minima} in the present case as well.

\emph{Thus, to mention just the first of these functions, in any system of bodies in equilibrium the sum of the products of each force and the distance of its point of application from a fixed plane normal to the direction of the force} (\Go{en-1.1-s176}{§ 176}, Addition), \emph{or, what amounts to the same thing, from any fixed point chosen on its line of action, is a maximum or a minimum. That is, for any two displacements of which one is made in the opposite sense to the other, this sum decreases in both cases or increases in both cases.}

We saw further (\Go{en-1.1-s182}{§§ 182}, \Go{en-1.1-s155}{189}) that depending on whether this sum proved to be a maximum or a minimum when a free body was displaced from its position of equilibrium, the forces tended either to return the body to its initial position \NFolio{MB3}{321}or to carry it still farther away. We accordingly called the equilibrium \Sp{stable} in the first case and \Sp{unstable} in the second. The same property of equilibrium holds for several bodies connected to one another. \Sp{Lagrange} gave a very elementary proof of this proposition and of the principle of virtual velocities itself\Fn{\Sp{Lagrange} Mécanique analytique, tome I, sect. II. III.}. Starting from the simplest properties of equilibrium in a perfectly flexible string, he uses a string of this kind passed around pulley blocks to represent all the forces acting on the bodies by a single force. The next section, \Go{en-1.2-s214}{§ 214}, contains a similar proof, only here the theory of the center of parallel forces has been used in addition to the propositions on equilibrium in a string.

\SecKey{1.2-s214}§ 214. Forces \(P\), \(P'\), \(P''\), \(\ldots\) act in the directions \(AF\), \(A'F'\), \(A''F''\), \(\ldots\) on the points \(A\), \(A'\), \(A''\), \(\ldots\) (cf. \Go{en-fig-MB3_321.52}{Fig. 52}) of one or more bodies connected to one another in any way. The points \(F\), \(F'\), \(F''\), \(\ldots\) are chosen arbitrarily on the lines of action. Instead of letting the forces act directly on \(A\), \(A'\), \(\ldots\), let us put infinitesimal fixed rings at \(F\), \(F'\), \(\ldots\) and tie strings to the movable points \(A\), \(A'\), \(\ldots\). Pass these strings through the rings at \(F\), \(F'\), \(\ldots\) respectively, and let the forces \(P\), \(P'\), \(\ldots\) act as suspended weights at the other ends \(G\), \(G'\), \(\ldots\) of the strings in the vertical directions \(FG\), \(F'G'\), \(\ldots\). For we will prove later that the points \(A\), \(A'\), \(\ldots\) are then driven just as if the forces \(P\), \(P'\), \(\ldots\) were applied to the points themselves in the directions \(AF\), \(A'F'\), \(\ldots\). Take the points \(G\), \(G'\), \(\ldots\) to lie in a horizontal plane, so that when they move infinitesimally up or down in the vertical direction, their distances \(GG'\), \(\ldots\) from one another can be regarded as remaining constant.

\Figs{\OneFig{MB3_321.52}{52}}
Instead of attaching the weights \(P\) and \(P'\) at \(G\) and \(G'\), we can also connect \(G\) and \(G'\) by a rigid straight line and apply a single weight \(Q=P+P'\) at its point \(H\), the center of gravity of \(P\) \NFolio{MB3}{322}and \(P'\). Do this, and then likewise join the points \(H\) and \(G''\) by a rigid straight line. At the point \(I\) of this line, the center of gravity of the weights \(Q\) and \(P''\) at \(H\) and \(G''\), substitute a single weight \(R=Q+P''\) for these weights, and hence for \(P\), \(P'\), and \(P''\). Next replace the weights \(R\) and \(P'''\) by a weight \(S\) at the point \(K\) that is the center of gravity of \(R\) and \(P'''\) on a rigid straight line drawn from \(I\) to \(G'''\). Continue in this way until we finally reach a weight \(P_1\) that, applied at the center of gravity \(G_1\) of all the original weights \(P\), \(P'\), \(P''\), \(\ldots\), can take their place.

Suppose now that the forces \(P\), \(P'\), \(\ldots\) acting on the system of bodies are in equilibrium and that the equivalent weight \(P_1\) can therefore produce no motion either. If we displace the system by an infinitesimal amount in any way consistent with the connections between the bodies, the weight \(P_1\) will neither fall nor rise. It cannot fall, because in tending to fall it would itself produce the displacement that would make it fall, contrary to the assumed equilibrium. Nor can the weight rise, for any two directly opposite displacements are equally possible. In the displacement opposite to one in which it rises, the weight would fall by just as much, which we have just seen is impossible.

The depth of the weight \(P_1\) below any horizontal plane above it is therefore in general either a maximum or a minimum at equilibrium. It is the former if the weight begins to rise when the system is displaced still further in the same sense or in the directly opposite sense, and the latter if it begins to fall under the same circumstances. Now in its constant tendency to fall, in the first case it tends to return to its original greatest depth and thus to bring the system back to its initial position. In the second case, it tends to move ever farther from its original highest position, and thus to carry the system ever farther from the position of equilibrium. Equilibrium is therefore stable at a maximum of depth and unstable at a minimum.

Now suppose that an infinitesimal displacement of the system takes the points \(A\), \(A'\), \(\ldots\), \(G\), \(G'\), \(\ldots\), \(H\), \(I\), \(\ldots\), \(G_1\) to \NFolio{MB3}{323}\(a\), \(a'\), \(\ldots\), \(g\), \(g'\), \(\ldots\), \(h\), \(i\), \(\ldots\), \(g_1\). First, it is clear that if the points \(G\), \(G'\), \(\ldots\) had no rigid lines \(GG'\), \(HG''\), \(\ldots\) connecting them and the weights \(P\), \(P'\), \(\ldots\) were attached directly to them, the infinitesimal motions \(Gg\), \(G'g'\), \(\ldots\) would be vertical. They will still be vertical when the rigid lines have been added to the system and a single weight \(P_1\) has replaced the weights \(P\), \(P'\), \(\ldots\). For this weight pulls the points \(G\), \(G'\), \(\ldots\) downward with the same forces as the weights \(P\), \(P'\), \(\ldots\). And because the strings \(FG\), \(F'G'\), \(\ldots\) make right angles with the rigid connecting lines, those lines do not obstruct the vertical motion of \(G\), \(G'\), \(\ldots\). The motions \(Gg\), \(G'g'\), \(\ldots\), and hence also \(Hh\), \(Ii\), \(\ldots\) and \(G_1g_1\) itself, are therefore vertical.

It is also clear that just as \(G_1\) is the center of gravity of the weights \(P\), \(P'\), \(\ldots\) applied at \(G\), \(G'\), \(\ldots\), so \(g_1\) is the center of gravity of the same weights after they have been moved to \(g\), \(g'\), \(\ldots\). Accordingly, since \(G\), \(G'\), \(\ldots\) lie in a plane, we have (\Go{en-1.1-s108}{§ 108})
\[\sum Gg\cdot P=G_1g_1\cdot \sum P=G_1g_1\cdot P_1.\]

But we have
\[AF+FG=aF+Fg\]
with both sides equal to the constant length of the string attached at \(A\), and therefore
\[Gg=Fg-FG=AF-aF\]
so that
\[\sum(AF-aF)P=G_1g_1\cdot P_1.\]

Now \(AF-aF\) is clearly equal to the displacement \(Aa\) of the point \(A\) measured in the direction \(AF\) of the force \(P\) acting on \(A\), and thus equal to the virtual velocity of \(A\). We saw earlier that at equilibrium the weight \(P_1\) suspended at \(G_1\) remains at rest for every displacement, so that \(G_1g_1=0\). This last formula therefore proves the \Sp{principle of virtual velocities}.

But the sum
\[\sum(AF-aF)P=\sum(Fa-FA)P\]
(\Go{en-1.1-s25}{§ 25}) can also be taken as the increment of \(\sum FA\cdot P\), that is, of the sum of the forces after each force \(P\) has been multiplied by the distance of its point of application \(A\) from a fixed point \(F\) on its line of action. The increment of this sum is therefore proportional to the increment \(G_1g_1\) of the depth of the weight \(P_1\). \NFolio{MB3}{324}Since the two increments also have the same sign, the sum is a maximum or a minimum along with the depth of \(P_1\), and thus a maximum at stable equilibrium and a minimum at unstable equilibrium of the system, as we had to prove.

\ShortRule
\Head{\HeadMark{1.2-h1533}{Chapter Three. Application of the Preceding Theory to Some Examples}Chapter Three.\NL Application of the Preceding Theory to Some Examples.}
\SecKey{1.2-s215}§ 215. By the second chapter, solving the most general problem of statics, to find the conditions of equilibrium for a system of bodies connected to one another, comes down to finding the conditions under which it is possible to apply reaction forces at the points of connection that bring each body of the system into equilibrium on its own. But it is easy to see how these latter conditions, and thus the former as well, \Sp{can always be found with the aid of analysis}. First imagine adding two reaction forces at each point connecting two bodies, with their intensities unknown and their directions perhaps partly or wholly unknown as well. Then set up, for each body separately, the equations of condition for the equilibrium of the forces acting directly on it and the added reaction forces. Eliminate from these equations the unknown quantities that come from the reaction forces. The equations that result give the sought conditions for the equilibrium of the system. The following examples will show this procedure in full light.

\SecKey{1.2-s216}§ 216. \Sp{Problem}. \emph{To find the conditions of equilibrium for forces acting on four spheres \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), where \(\alpha\) and \(\beta\), \(\beta\) and \(\gamma\), \(\gamma\) and \(\delta\), and \(\delta\) and \(\alpha\) touch one another.}

\Sp{Solution}. Let \(A\), \(B\), \(C\), \(D\) (cf. \Go{en-fig-MB3_325.53_a}{Fig. 53}, \emph{a}) be the centers \NFolio{MB3}{325}of \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), and \(F\), \(G\), \(H\), \(I\) the four points of contact in the stated order. Then \(AI=AF\), that is, both are equal to the radius of \(\alpha\), and \(BF=BG\), that is, both are equal to the radius of \(\beta\), and so on. Further, \(F\) lies together with \(A\) and \(B\) on the common normal to the spheres \(\alpha\) and \(\beta\) at their contact at \(F\). Likewise the straight line \(BC\) goes through \(G\) and is the common normal to \(\beta\) and \(\gamma\), which touch at \(G\), and so on. The reaction forces to be applied at \(F\) to \(\alpha\) and \(\beta\), or the pressures that \(\alpha\) receives from \(\beta\) and \(\beta\) from \(\alpha\) at \(F\), therefore have the directions \(FA\) and \(FB\). Let the intensity of each be \(a\). It is to be counted as negative if the directions are opposite to the ones just given and therefore are \(AF\) and \(BF\). Likewise let \(b\) be the common intensity of the two reaction forces to be applied at \(G\) to \(\beta\) and \(\gamma\) in the directions \(GB\) and \(GC\). The quantities \(c\) and \(d\) have the same meaning for the contacts at \(H\) and \(I\).

\Figs{\OneFig{MB3_325.53_a}{53, a}}
Now on the sphere \(\alpha\), the forces acting on it directly must be in equilibrium with the pressures \(d\) and \(a\) it receives at \(I\) and \(F\) in the directions \(IA\) and \(FA\). But since these lines of action meet at \(A\), the forces acting directly on \(\alpha\) must likewise be capable of being composed into a force \(p\) passing through \(A\). Because it is in equilibrium with \(d\) and \(a\), this force \(p\) must lie in the plane \(DAB\). And if \(AP\) is its direction, the following proportion must hold (\Go{en-1.1-s28}{§ 28}, \emph{c}).
\[d:a:p=\sin PAB:\sin DAP:\sin DAB.\tag{\(\alpha\)}\]

For the same reasons the three systems of forces acting on the spheres \(\beta\), \(\gamma\), \(\delta\) must each have a single resultant, \(q\), \(r\), \(s\), passing respectively through \(B\), \(C\), \(D\) and lying in the planes \(ABC\), \(BCD\), \(CDA\). If \(BQ\), \(CR\), \(DS\) are their directions, the following proportions must hold.
\[a:b:q=\sin QBC:\sin ABQ:\sin ABC\tag{\(\beta\)}\]
\[b:c:r=\sin RCD:\sin BCR:\sin BCD\tag{\(\gamma\)}\]
\[c:d:s=\sin SDA:\sin CDS:\sin CDA.\tag{\(\delta\)}\]

Eliminating \(a\), \(b\), \(c\), \(d\) first gives an equation of condition for the directions of the forces \(p\), \(q\), \(r\), \(s\).
\[\EqKey{en-eq-1540-I}\frac{\sin PAB}{\sin DAP}\cdot\frac{\sin QBC}{\sin ABQ}\cdot\frac{\sin RCD}{\sin BCR}\cdot\frac{\sin SDA}{\sin CDS}=1\tag{I}\]
\NFolio{MB3}{326}It then gives the ratio of the forces \(p\) and \(q\).
\[\EqKey{en-eq-1540-II}p:q=\frac{\sin DAB}{\sin DAP}:\frac{\sin ABC}{\sin QBC}\tag{II}\]
By interchanging the letters as appropriate we likewise find the ratios \(q:r\) and \(r:s\).

Putting this all together, we have the following four conditions of equilibrium. 1) For each of the four spheres the forces acting on it must have a resultant passing through its center. 2) Each such resultant must lie in a plane with the centers of the two adjacent spheres. 3) Relation \Go{en-eq-1540-I}{(I)} must also hold between the directions of the resultants. 4) The proportions \Go{en-eq-1540-II}{(II)} must hold between their intensities.

\SecKey{1.2-s217}§ 217. \Sp{Additions}. \emph{a}) If \Sp{one} of the four spheres, for example \(\delta\), is \Sp{immobile}, we no longer have to consider the equilibrium of \(\delta\) separately. Of the four proportions \((\alpha)\), \((\beta)\), \((\gamma)\), \((\delta)\), only the first three are therefore needed. From them we find the ratios between \(p\), \(q\), and \(r\) as in \Go{en-eq-1540-II}{(II)}, while equation of condition \Go{en-eq-1540-I}{(I)} drops out. We can then replace the sphere \(\delta\) by any other immobile body touching the spheres \(\alpha\) and \(\gamma\), and the points \(I\) and \(H\) where they touch it may be so placed that the normals \(AI\) and \(CH\) no longer meet at a point \(D\). Of course, \(IAB\) and \(BCH\) are then the planes in which \(p\) and \(r\) must lie. Likewise, in the proportions \Go{en-eq-1540-II}{(II)}, we have to replace the letter \(D\) by \(I\) in the angles \(DAB\) and \(DAP\), and \(D\) by \(H\) in \(RCD\) and \(BCD\).

\emph{b}) Suppose \Sp{two} spheres \(\delta\) and \(\gamma\) are \Sp{immobile}, or suppose more generally that two movable spheres \(\alpha\) and \(\beta\) touch two fixed surfaces, or even just one, at \(I\) and \(G\), and each other at \(F\). Then at equilibrium the forces \(p\) and \(q\) acting on \(\alpha\) and \(\beta\) must pass through \(A\) and \(B\) respectively and lie in the planes \(IAB\) and \(ABG\). By the proportions \((\alpha)\) and \((\beta)\), the following must hold.
\[p:q=\frac{\sin IAB}{\sin IAP}:\frac{\sin ABG}{\sin QBG}.\]

\SecKey{1.2-s218}§ 218. \Sp{Problem}. \emph{To find the conditions of equilibrium for four forces \(p\), \(q\), \(r\), \(s\) acting on the vertices of a quadrilateral \(ABCD\) whose sides have fixed lengths but whose angles can vary.}

\NFolio{MB3}{327}\Sp{Solution}. The centers of the four spheres just considered obviously form such a quadrilateral. As the spheres change their positions relative to one another in the possible ways, the angles \(DAB\), \(\ldots\) change in general, but the sides \(AB\), \(\ldots\) remain constant, since \(AB\) is equal to the sum of the radii of \(\alpha\) and \(\beta\), and so on. The conditions of equilibrium we seek will therefore be identical to those just found for the forces \(p\), \(q\), \(r\), \(s\). For although the sides of the quadrilateral formed by the centers \(A\), \(B\), \(C\), \(D\) of the four spheres always satisfy the relation
\[AB+CD=BC+DA\]
we can easily see that this peculiarity can have no influence on the conditions of equilibrium.

To solve the present problem independently of the equilibrium of the spheres, take the quadrilateral \(ABCD\) as a system of eight parts, four points and four lines, \(A\), \(AB\), \(B\), \(BC\), \(C\), \(CD\), \(D\), \(DA\), connected in the order just given, each to the next and the last to the first. The four forces \(p\), \(q\), \(r\), \(s\) are now applied directly at the four points \(A\), \(B\), \(C\), \(D\). Thus only pressures act on the four lines, two on the two ends of each. On each line these two pressures must balance one another and so must be equal and directly opposite. Thus if \(a\) is the pressure the line \(AB\) receives at its end \(A\) in the direction \(AB\), a pressure \(a\) acts on the other end \(B\) in the direction \(BA\). Likewise let \(b\) be each of the two pressures on the ends \(B\) and \(C\) of \(BC\), and let \(BC\) and \(CB\) be their directions, and so on.

Having thus expressed the equilibrium of the four lines, we still have to consider the equilibrium of each of the four points. By the law of reaction forces, two pressures \(d\) and \(a\) act on the point \(A\) connected to the lines \(DA\) and \(AB\), in the directions \(DA\) and \(BA\). These must be in equilibrium with the force \(p\) applied directly at that point. The direction of \(p\), which we will call \(AP\), must therefore lie in the plane \(DAB\), and the proportion \((\alpha)\) above must hold. The equilibrium of the other three points \(B\), \(C\), \(D\) works in much the same way, so we are led to the same conditions of equilibrium for the whole system as before.

\SecKey{1.2-s219}\NFolio{MB3}{328}§ 219. \Sp{Additions}. \emph{a}) Suppose the quadrilateral \(ABCD\) and the directions \(AP\), \(BQ\), \(CR\) of \(p\), \(q\), \(r\) are given arbitrarily, with the respective lines of action passing through \(A\), \(B\), \(C\) and lying in the planes \(DAB\), \(ABC\), \(BCD\). Then equation \Go{en-eq-1540-I}{(I)} gives the direction of \(s\), whose line of action must be drawn through \(D\) in the plane \(CDA\), and proportions \Go{en-eq-1540-II}{(II)} give the ratios between the intensities of \(p\), \(q\), \(r\), \(s\).

We can do the same thing easily by a \Sp{construction} (cf. \Go{en-fig-MB3_325.53_a}{Fig. 53}, a again). For at the point \(A\) the forces \(d\), \(a\), \(p\) acting in the directions \(DA\), \(BA\), \(AP\) are in equilibrium. Taking an arbitrary intensity for \(p\), we can therefore find the intensities of \(d\) and \(a\) by constructing a parallelogram (\Go{en-1.1-s28}{§ 28}, \emph{a}). At the point \(B\) the forces \(a\), \(b\), \(q\) in the directions \(AB\), \(CB\), \(BQ\) are in equilibrium. Using the intensity found for \(a\), we therefore get the intensities of \(b\) and \(q\) by constructing a second parallelogram. In the same way, from \(b\) we get the intensities of \(c\) and \(r\) at \(C\), and finally the intensity and direction of \(s\) at \(D\), where \(c\) and \(d\), whose intensities and directions we now know, balance \(s\).

\emph{b}) Since the four forces \(p\), \(q\), \(r\), \(s\) remain in equilibrium even when the parts of the system they act on cannot change their positions relative to one another, their lines of action must be arranged as on a hyperboloid, so that every straight line meeting three of them also meets the fourth (\Go{en-1.1-s99}{§ 99}, \emph{a}). This gives a very simple way of finding the direction \(DS\) from the directions \(AP\), \(BQ\), \(CR\) without first determining the ratios between the forces \(p\), \(q\), \(r\) and the pressures \(a\), \(b\), \(c\), \(d\). Draw a straight line \(l\) that intersects \(AP\), \(BQ\), \(CR\), and let \(S\) be the intersection of \(l\) with the plane \(CDA\). Now \(l\) must likewise meet the line of action of \(s\), and \(s\) acts in the plane \(CDA\). Hence \(DS\) is the required direction of \(s\).

Since the direction of the force \(s\) is uniquely determined by the given data, every other straight line \(l'\) meeting all three of the lines \(AP\), \(BQ\), \(CR\) must meet the plane \(CDA\) at a point of \(DS\). The same thing follows easily from the nature of the hyperboloid of one sheet. For such a surface can be generated by the motion of a straight line in two ways (\Go{en-1.1-s99}{§ 99}, \emph{a}), so that there are two families of straight lines, each filling the entire surface. Thus any straight line that meets three straight lines of one family also intersects all the other straight lines of that family and belongs to the other \NFolio{MB3}{329}family. Now each of the three straight lines \(AC\), \(BD\), \(l\) is clearly intersected by each of the four straight lines \(AP\), \(BQ\), \(CR\), \(DS\). Taking the first three as three lines of one family, the last four belong to the other. Hence every other straight line \(l'\) that intersects \(AP\), \(BQ\), \(CR\) belongs to the first family and therefore also intersects the fourth straight line \(DS\) of the second family. That is, it meets the plane \(CDA\) at a point of \(DS\).

\emph{c}) Let \(P\) and \(R\) be the points at which \(BD\) is cut by \(AP\) and \(CR\) lying in the planes \(DAB\) and \(BCD\), and likewise let \(AC\) be cut by \(BQ\) and \(DS\) at \(Q\) and \(S\). The four lines \(AP\), \(BQ\), \(CR\), \(DS\), arranged as on a hyperboloid, thus meet \(AC\) at \(A\), \(Q\), \(C\), \(S\) and \(BD\) at \(P\), \(B\), \(R\), \(D\). Hence we have the following proportion (\Go{en-1.1-s102}{§ 102}, \emph{c}).
\[\EqKey{en-eq-1552-IS}\frac{AQ}{QC}:\frac{AS}{SC}=\frac{PB}{BR}:\frac{PD}{DR}=\frac{BP}{PD}:\frac{BR}{RD}\tag{I*}\]
That is, \(AC\) is divided by the lines of action of \(q\), \(s\) in the same cross-ratio as \(BD\) by the lines of action of \(p\), \(r\). From this too, given any three of the directions of the forces, hence three of the four points \(P\), \(Q\), \(R\), \(S\), we can find the fourth point and thus the direction of the fourth force. This proportion also follows directly from equation \Go{en-eq-1540-I}{(I)}, since
\[\sin PAB:\sin DAP=\frac{BP}{AB}:\frac{PD}{AD}.\]

We can express the remaining ratios in \Go{en-eq-1540-I}{(I)} in a similar way, and combining all these ratios brings us back to proportion \Go{en-eq-1552-IS}{(I*)}.

In addition, by \Go{en-1.1-s102}{§ 102} the forces \(p\) and \(q\) satisfy the ratio
\[\frac{p}{AP}:\frac{q}{BQ}=\frac{QC}{AC}:\frac{PD}{BD}.\]

The same ratio also follows from proportions \Go{en-eq-1540-II}{(II)}. For since
\[\sin DAB:\sin DAP=\frac{BD}{AB}:\frac{PD}{AP}\]
and
\[\sin ABC:\sin QBC=\frac{AC}{AB}:\frac{QC}{QB}\]
by \Go{en-eq-1540-II}{(II)} we have
\[\EqKey{en-eq-1555-IIS}p:q=\frac{BD\cdot AP}{PD}:\frac{AC\cdot QB}{QC}\tag{II*}\]
in agreement with the preceding result.

\NFolio{MB3}{330}\emph{d}) \emph{As we can easily see, the conditions of equilibrium for the forces \(p\), \(q\), \(r\), \(s\) on the quadrilateral \(ABCD\) can also be stated as follows. 1) The directions and intensities of the four forces must satisfy the same conditions as if the forces were applied to a single body. In particular, every straight line that meets three or four of their lines of action must also meet the fourth. 2) Two such straight lines must be the two diagonals of the quadrilateral. Thus the points of application of the first and third forces must lie on one of these straight lines, and those of the second and fourth forces on the other.}

Suppose, then, that four forces \(p\), \(q\), \(r\), \(s\) balance one another on a single body. Draw two straight lines, each meeting three of these forces and so always the fourth as well. Let the points where one of the straight lines meets \(p\), \(q\), \(r\), \(s\) be \(A\), \(Q\), \(C\), \(S\) respectively, and those for the other straight line \(P\), \(B\), \(R\), \(D\). Now take the four forces in any order. For the points of application of the first and third, choose the intersections of their lines of action with one of the two straight lines, and for those of the second and fourth, choose the intersections of their lines of action with the other. There will be equilibrium when the four points are completely immobile relative to one another. It will also hold if we take the points in the same order as we took the forces acting on them and connect each point to the next, and the last to the first, by straight lines of fixed length, leaving the angles of the resulting quadrilateral free to vary.

Thus the forces \(p\), \(q\), \(r\), \(s\) are in equilibrium on both the quadrilateral \(ABCD\) and the quadrilateral \(PQRS\), the forces \(p\), \(q\), \(s\), \(r\) are in equilibrium on each of the two quadrilaterals \(ABSR\) and \(PQDC\), and the forces \(p\), \(r\), \(q\), \(s\) on the quadrilaterals \(ARQD\) and \(PCBS\).

\SecKey{1.2-s220}§ 220. Let us look more closely at the special case where the quadrilateral \(ABCD\) is \Sp{plane}. Since the planes \(DAB\), \(ABC\), \(\ldots\) in which the lines of action of the forces must lie then coincide with the plane of the quadrilateral, all the lines of action must lie in this plane as well. The equations \Go{en-eq-1540-I}{(I)} or \Go{en-eq-1552-IS}{(I*)} for the directions and the proportions \Go{en-eq-1540-II}{(II)} or \Go{en-eq-1555-IIS}{(II*)} between the intensities of the forces remain unchanged. For the sake of later investigations, though, it will be useful to add the following derivation of these formulas for the case where the quadrilateral is plane.

\NFolio{MB3}{331}Let \(\mathrm{p}\), \(\mathrm{q}\), \(\mathrm{r}\), \(\mathrm{s}\) denote the angles made by the directions of the forces \(p\), \(q\), \(r\), \(s\) with a line or axis drawn arbitrarily in the plane. Likewise, let \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) be the angles made by the lines \(AB\), \(BC\), \(CD\), \(DA\) with this axis. Let \(a\), \(b\), \(c\), \(d\) be the respective pressures these same lines \(AB\), \(BC\) receive at the ends \(A\), \(B\), \(C\), \(D\) in the directions \(AB\), \(BC\), \(\ldots\). Thus \(-a\), \(-b\), \(-c\), \(-d\) are the pressures on the other ends \(B\), \(C\), \(D\), \(A\) of the lines \(AB\), \(BC\), \(\ldots\) in the same directions \(AB\), \(BC\), \(\ldots\). The forces \(p\), \(-a\), \(d\) acting on the point \(A\) accordingly make the angles \(\mathrm{p}\), \(\mathrm{a}\), \(\mathrm{d}\) with the axis. Since these forces must balance one another at \(A\), we have the two equations (\Go{en-1.1-s41}{§ 41})
\[\begin{gathered} p\cos\mathrm{p}-a\cos\mathrm{a}+d\cos\mathrm{d}=0, \\ p\sin\mathrm{p}-a\sin\mathrm{a}+d\sin\mathrm{d}=0; \end{gathered}\]
and eliminating the pressure \(d\) once and the pressure \(a\) the other time gives
\[\begin{gathered} p\sin(\mathrm{p}-\mathrm{d})-a\sin(\mathrm{a}-\mathrm{d})=0, \\ p\sin(\mathrm{p}-\mathrm{a})-d\sin(\mathrm{a}-\mathrm{d})=0. \end{gathered}\]

Similarly, the equilibrium of the forces \(q\), \(-b\), \(a\) at the point \(B\) gives the two equations
\[\begin{gathered} q\sin(\mathrm{q}-\mathrm{a})-b\sin(\mathrm{b}-\mathrm{a})=0, \\ q\sin(\mathrm{q}-\mathrm{b})-a\sin(\mathrm{b}-\mathrm{a})=0, \end{gathered}\]
and likewise two more pairs of equations for equilibrium at \(C\) and \(D\). We still have to eliminate the four pressures \(a\), \(b\), \(c\), \(d\) from these eight equations. Eliminating \(a\) gives
\[\frac{p\sin(\mathrm{p}-\mathrm{d})}{\sin(\mathrm{a}-\mathrm{d})}=\frac{q\sin(\mathrm{q}-\mathrm{b})}{\sin(\mathrm{b}-\mathrm{a})}\]
and in the same way, eliminating \(b\), \(c\), \(d\) gives
\[\begin{gathered} \frac{q\sin(\mathrm{q}-\mathrm{a})}{\sin(\mathrm{b}-\mathrm{a})}=\frac{r\sin(\mathrm{r}-\mathrm{c})}{\sin(\mathrm{c}-\mathrm{b})},\quad \frac{r\sin(\mathrm{r}-\mathrm{b})}{\sin(\mathrm{c}-\mathrm{b})}=\frac{s\sin(\mathrm{s}-\mathrm{d})}{\sin(\mathrm{d}-\mathrm{c})}, \\ \frac{s\sin(\mathrm{s}-\mathrm{c})}{\sin(\mathrm{d}-\mathrm{c})}=\frac{p\sin(\mathrm{p}-\mathrm{a})}{\sin(\mathrm{a}-\mathrm{d})}. \end{gathered}\]
These four equations therefore contain the required conditions of equilibrium, in full agreement with \Go{en-eq-1540-I}{(I)} and \Go{en-eq-1540-II}{(II)} found above.

If the forces \(p'\), \(q'\), \(r'\), \(s'\) are also applied respectively at the points \(A\), \(B\), \(C\), \(D\) in addition to the forces \(p\), \(q\), \(r\), \(s\), and they make the angles \(\mathrm{p}'\), \(\mathrm{q}'\), \(\mathrm{r}'\), \(\mathrm{s}'\) with the axis drawn in the \NFolio{MB3}{332}plane, then in the previous equations we need only replace \(p\sin\mathrm{p}\), \(p\cos\mathrm{p}\), \(\ldots\) respectively by
\[p\sin\mathrm{p}+p'\sin\mathrm{p}',\quad p\cos\mathrm{p}+p'\cos\mathrm{p}',\quad \ldots\]
and the four conditions of equilibrium become
\[\frac{p\sin(\mathrm{p}-\mathrm{d})+p'\sin(\mathrm{p}'-\mathrm{d})}{\sin(\mathrm{a}-\mathrm{d})}=\frac{q\sin(\mathrm{q}-\mathrm{b})+q'\sin(\mathrm{q}'-\mathrm{b})}{\sin(\mathrm{b}-\mathrm{a})},\quad \ldots\]
The formulas can be changed in the same way if still more forces are applied at the points \(A\), \(B\), \(C\), \(D\).

\SecKey{1.2-s221}§ 221. Since formulas \Go{en-eq-1540-I}{(I)} and \Go{en-eq-1540-II}{(II)} also hold for the plane quadrilateral, in this case too we must be able to start with arbitrarily chosen directions of \Sp{three} of the four forces \(p\), \(q\), \(r\), \(s\) and determine the direction of the \Sp{fourth} force and the ratios between the intensities. The graphical method given in \Go{en-1.2-s219}{§ 219}, \emph{b} for finding just the direction of the fourth force can no longer be used. Still, we can substitute another method, which in turn ceases to apply once the quadrilateral ceases to lie in a plane.

At the point \(A\) the forces \(p\), \(d\), \(a\) are in equilibrium in the directions \(AP\), \(DA\), \(BA\), and at \(B\) the forces \(q\), \(a\), \(b\) are in equilibrium in the directions \(BQ\), \(AB\), \(CB\). Thus all six forces are in equilibrium together, and since \(a\) and \(a\) cancel one another, \(p\), \(q\) and the forces \(d\), \(b\) acting in the directions \(DA\), \(CB\) are in equilibrium as well. Hence, as soon as we imagine the parts of the quadrilateral as a rigid whole, the resultant of \(p\) and \(q\) must be identical to the resultant of \(d\) and \(b\) acting in the directions \(AD\) and \(BC\). This common resultant therefore passes through the intersection of the lines of action of \(p\) and \(q\), which we will call \(T\) (cf. \Go{en-fig-MB3_325.53_a}{Fig. 53}, \emph{b}), and through the intersection \(X\) of the lines \(AD\) and \(BC\). Finally, since \(p\), \(q\), \(r\), \(s\) are in equilibrium, and the resultant of \(r\) and \(s\) is therefore directly opposite to that of \(p\) and \(q\), the intersection \(U\) of the lines of action of \(r\) and \(s\) must also lie on the straight line \(TX\).

\Figs{\OneFig{MB3_332.53_b}{53, b}}
Suppose, then, that the plane quadrilateral \(ABCD\) is given, along with the directions of the forces \(p\), \(q\), \(r\), whose lines of action pass through \(A\), \(B\), \NFolio{MB3}{333}\(C\) and lie in the plane of the quadrilateral. Extend \(AD\), \(BC\) to their intersection \(X\) and the lines of action of \(p\), \(q\) to their intersection \(T\). Draw the straight line \(TX\), which the line of action of \(r\) meets at \(U\). Then \(DU\) is the required direction of \(s\).

\SecKey{1.2-s222}§ 222. \Sp{Additions}. \emph{a}) Just as we proved that the intersection \(X\) of \(DA\) and \(BC\), \(T\) of \(p\) and \(q\), and \(U\) of \(r\) and \(s\) lie on a straight line, so too must the intersection \(Y\) of \(AB\) and \(CD\), \(V\) of \(s\) and \(p\), and \(W\) of \(q\) and \(r\) lie on a straight line. With the directions of \(p\), \(q\), \(r\) given, we can therefore also find the direction of \(s\) by joining the points \(W\) and \(Y\) determined by those directions and the quadrilateral. If the line of action of \(p\) intersects this straight line at \(V\), then \(DV\) is the required direction of \(s\).

\emph{b}) The diagonals \(TU\) and \(VW\) of the quadrilateral \(UVTW\) formed by the four forces therefore pass through the intersections \(X\) and \(Y\) of the two respective pairs of opposite sides of the quadrilateral \(ABCD\) at whose vertices the forces act. This gives us the following geometrical proposition.

\emph{If a quadrilateral \(UVTW\) is circumscribed about a plane quadrilateral \(ABCD\) in its plane so that one diagonal \(TU\) of the outer quadrilateral passes through the intersection \(X\) of one pair of opposite sides of the inner quadrilateral, then the other diagonal \(VW\) of the outer quadrilateral meets the intersection \(Y\) of the other pair of opposite sides of the inner quadrilateral.}

\emph{c}) Just as in \Go{en-1.2-s219}{§ 219}, \emph{d}, here too, where the figure is plane, the forces \(p\), \(q\), \(r\), \(s\) are in equilibrium on the quadrilateral \(PQRS\), the forces \(p\), \(q\), \(s\), \(r\) on the quadrilateral \(ABSR\), and so on. The proof given there no longer applies here, to be sure, since it assumes quadrilaterals that are not plane. But it is easy to see why the plane polygons are in equilibrium. Proportion \Go{en-eq-1552-IS}{(I*)}, which holds here too, shows that the two rows of points \(A\), \(Q\), \(C\), \(S\) and \(P\), \(B\), \(R\), \(D\) can be brought into such positions relative to one another that the four straight lines \(AP\), \(QB\), \(CR\), \(SD\) intersect at one point\Fn{\Sp{Steiner}, Systematische Entwickelung der Abhängigkeit geometrischer Gestalten, Art. 14.}.

\emph{We can therefore give the following two necessary and sufficient conditions for the equilibrium of forces acting on the vertices of the plane quadrilateral} \NFolio{MB3}{334}\emph{\(ABCD\). 1) The forces must lie in the plane of the quadrilateral and balance in that plane when the shape of the quadrilateral is assumed fixed. 2) It must be possible to bring the two diagonals of the quadrilateral into such positions relative to one another that the four straight lines joining the four points where the forces meet one diagonal to the corresponding points on the other intersect at a point.}

Thus if the forces \(p\), \(q\), \(r\), \(s\) are in equilibrium on the quadrilateral \(ABCD\), the forces \(p\), \(q\), \(s\), \(r\) are also in equilibrium on the quadrilateral \(ABSR\). For the lines of action of \(p\), \(q\), \(s\), \(r\) meet the diagonals \(AS\) and \(BR\) of the latter quadrilateral at \(A\), \(Q\), \(S\), \(C\) and \(P\), \(B\), \(D\), \(R\) respectively. That these two rows of points can be brought into the required positions follows from the assumed equilibrium on the quadrilateral \(ABCD\).

\emph{d}) Since four forces directed along \(AP\), \(BQ\), \(DS\), \(CR\) can be in equilibrium on the quadrilateral \(ABSR\), by \emph{b}) the intersection of the two opposite sides \(RA\) and \(BS\), or the point \(RA\cdot BS\), as we will write the intersection of two lines for brevity, must lie on a straight line with the points \(AP\cdot BQ\) and \(RC\cdot SD\), that is, with \(T\) and \(U\). Likewise the point \(AB\cdot SR\) must lie on a straight line with \(BQ\cdot SD\) and \(AP\cdot RC\). In the same way, because of equilibrium on the quadrilateral \(PQRS\), the point \(PS\cdot QR\) lies on the straight line \(TU\) and the point \(QP\cdot RS\) on the straight line \(VW\).

We see how the equilibrium of the quadrilaterals \(PQRS\), \(ABSR\), \(\ldots\) thus leads to the discovery of still more relations in the figure.

\SecKey{1.2-s223}§ 223. The following special cases of our present problem may also deserve mention.

1) If the forces \(q\) and \(s\) acting on \(B\) and \(D\) meet at a point on the diagonal \(AC\), so that \(S\) coincides with \(Q\), then
\[AQ:QC=AS:SC\]
and hence by \Go{en-eq-1552-IS}{(I*)} also
\[BP:PD=BR:RD\]
Therefore \(P\) and \(R\) coincide as well, that is, \emph{the forces \(p\) and \(r\) acting on \(A\) and \(C\) then intersect at a point of the diagonal \(BD\).}

\NFolio{MB3}{335}If the quadrilateral is not plane, the same result already follows from the fact that the forces must balance as on a single body. For if \(S\) coincides with \(Q\), then \(s\) and \(q\) have a resultant passing through \(Q\). Therefore \(p\) and \(r\) must also be capable of being combined into a force equal and opposite to this resultant, and must consequently lie in a plane. If this plane intersects the diagonal \(BD\) at the point \(P\), then since \(p\) and \(r\) must lie in the planes \(DAB\) and \(BCD\) respectively, \(AP\) and \(CP\) are the directions of \(p\) and \(r\).

2) If the quadrilateral is plane and the lines of action of three of the four forces pass through the intersection \(Z\) of the diagonals, then by the preceding proposition the line of action of the fourth must also pass through this intersection. In that case \(p\) and \(r\), and likewise \(q\) and \(s\), are directly opposite. The four points \(P\), \(Q\), \(R\), \(S\) coincide with \(Z\), and by \Go{en-eq-1555-IIS}{(II*)} the ratios are
\[p:q=\frac{AZ\cdot ZC}{AC}:\frac{BZ\cdot ZD}{BD}\]
or
\[\frac{1}{p}:\frac{1}{q}=\frac{1}{AZ}+\frac{1}{ZC}:\frac{1}{BZ}+\frac{1}{ZD}\]
and likewise
\[\frac{1}{q}:\frac{1}{r}=\frac{1}{BZ}+\frac{1}{ZD}:\frac{1}{CZ}+\frac{1}{ZA}.\]

\emph{So the opposite forces \(p\) and \(r\) are equal, and likewise \(q\) and \(s\) must also be equal.}

This equality also follows directly from the fact that equilibrium must persist when the relative positions of \(A\), \(B\), \(C\), \(D\) are taken as completely fixed. More generally, it follows that if three of the four forces intersect at a point, the fourth must also pass through that point. If we take this point to be the intersection of the diagonals, the forces \(p\), \(r\) and hence also their resultant lie along the diagonal \(AC\), and the forces \(q\), \(s\) and their resultant lie along the diagonal \(BD\). But these two resultants can be in equilibrium only if each is zero. Therefore \(p\) and \(r\), and likewise \(q\) and \(s\), must be equal and directly opposite.

3) If the quadrilateral is a parallelogram, the ratio of the forces directed toward its center becomes
\[(p=r):(q=s)=AC:BD.\]

\SecKey{1.2-s224}§ 224. Much as with a quadrilateral, for a \Sp{polygon with more sides} whose sides have \NFolio{MB3}{336}fixed lengths but whose angles can vary, we can express the conditions that forces applied at the vertices of the polygon must satisfy at equilibrium. Each force must be in equilibrium separately with the two pressures that the vertex it acts on directly receives from the two adjacent sides. On each side the two pressures on its ends must balance one another.

\emph{The conditions that follow are 1) that each force must lie in a plane with its two adjacent sides, and 2) that if each force is resolved into two forces along its two adjacent sides, any two of the resulting forces acting on the two ends of a side must be equal and opposite.}

Thus if the polygon and all but one of the directions of the forces are given, we can determine the remaining direction and the ratios of all the forces to one another, just as in \Go{en-1.2-s219}{§ 219}, \emph{a}.

If only the missing direction is wanted and the polygon lies in a plane, we can find the direction just by drawing straight lines, much as in \Go{en-1.2-s221}{§ 221}. Since we can always do this in several ways, it leads to new geometrical propositions about points lying on straight lines.

For example, suppose we are given the pentagon \(ABCDE\) (cf. \Go{en-fig-MB3_336.54}{Fig. 54}) and the directions of the forces \(p\), \(q\), \(r\), \(s\) acting on \(A\), \(B\), \(C\), \(D\), and we want the direction of the force \(t\) to be applied at \(E\). For brevity, denote the resultant of \(p\) and \(q\) by \((pq)\), the resultant of \(p\), \(q\), \(r\) by \((pqr)\), and so on. Then for much the same reason as for the quadrilateral in \Go{en-1.2-s221}{§ 221}, the lines of action are as follows.
\[\begin{array}{rl} (pq)\text{ through the points } & p\cdot q\text{ and }EA\cdot BC, \\ (pqr)\quad\text{-}\quad\text{-}\quad\text{-}\quad & (pq)\cdot r\text{ and }EA\cdot CD, \\ (pqrs)\text{, and hence also }t\text{, through the points } & (pqr)\cdot s\text{ and }E. \end{array}\]

\Figs{\OneFig{MB3_336.54}{54}}
We can thus find the directions of \((pq)\), \((pqr)\), and \(t\) in turn by drawing straight lines. We can also work in reverse, determining \((sr)\) first, then \((srq)\) from it, then \((srqp)\) or \(t\) from that.

\NFolio{MB3}{337}Yet another procedure is to find \((qr)\) and \((rs)\) in the same way as \((pq)\), then to draw \((pqr)\) through \((pq)\cdot r\) and \(p\cdot (qr)\) and \((qrs)\) through \((qr)\cdot s\) and \(q\cdot (rs)\), and finally to determine two of the three points \((pqr)\cdot s\), \((pq)\cdot (rs)\), \(p\cdot (qrs)\). For these three points lie on the required line of action of \(t\) or \((pqrs)\).

The reader may put into words the geometrical propositions that follow from these various constructions.

It is also quite remarkable that we can reach geometrical propositions of this kind already by considering a \Sp{single} body and using the single proposition that, of three straight lines lying in a plane and intersecting at a point, any one we choose can be taken as the line of action of the resultant of two forces acting along the other two.

For example, let \(p\), \(q\), \(r\), \(s\) be any four straight lines in a plane. Draw three other straight lines \((pq)\), \((qr)\), \((rs)\) arbitrarily in the same plane through the points \(p\cdot q\), \(q\cdot r\), \(r\cdot s\). We can always take these straight lines as the lines of action of the resultants of forces having the directions \(p\) and \(q\), etc. From them we can determine the resultants \((pqr)\) and \((qrs)\) as before, and with these find three points that must each lie on the line of action of the resultant of all four forces, hence three points on a straight line. The geometrical proposition that arises here, like the one in \Go{en-1.2-s222}{§ 222}, \emph{b}, leads to an inscribed and a circumscribed polygon, as \Go{en-fig-MB3_337.55}{Fig. 55} shows. The diagonals of the latter pass through the intersections of the opposite sides of the former.

\Figs{\OneFig{MB3_337.55}{55}}
\Figs{\OneFig{MB3_337.56}{56}}
\SecKey{1.2-s225}§ 225. \Sp{Problem}. \emph{To find the conditions of equilibrium for four forces \(P\), \(Q\), \(R\), \(S\) acting on the sides of a} \NFolio{MB3}{338}\emph{quadrilateral \(ABCD\)} (cf. \Go{en-fig-MB3_337.56}{Fig. 56}), \emph{whose sides have fixed lengths but whose angles can vary.}

\Sp{Solution}. Let \(F\), \(G\), \(H\), \(I\) be the points of application of the forces on the sides \(AB\), \(BC\), \(CD\), \(DA\), and \(FK\), \(GL\), \(HM\), \(IN\) their directions. In equilibrium two equal and opposite pressures, which we will call \(n\) and \(-n\) respectively, act on the sides \(DA\) and \(AB\) at the point \(A\) where they are connected. Similarly, two equal and opposite pressures \(k\) and \(-k\) act on \(AB\) and \(BC\) at \(B\). Now on every part of the system, the forces and pressures acting on it are in equilibrium on their own. Hence on the line \(AB\) the pressures \(-n\) and \(k\) balance the force \(P\), so the lines of action of the two pressures must meet the line of action of the force at one and the same point. If \(K\) is this point, then \(-n\) and \(k\), and hence \(n\) and \(-k\) too, act along \(AK\) and \(BK\). For the same reason it is clear that the line \(AK\) must meet the line of action \(IN\) at a point \(N\), and \(BK\) the line of action \(GL\) at a point \(L\), and that \(DN\) and \(CL\) must intersect at a point \(M\) on the straight line \(HM\). The pressures acting on the sides \(BC\) and \(CD\) at \(C\) then lie along \(LM\), and the pressures on the sides \(CD\) and \(DA\) at \(D\) lie along \(MN\).

1) The first condition of equilibrium therefore rests on the possibility of drawing a quadrilateral \(KLMN\) whose sides pass through the vertices of the quadrilateral \(ABCD\) and whose vertices lie on the lines of action \(FK\), \(GL\), \(HM\), \(IN\) of the forces. Suppose the quadrilateral \(ABCD\) and the lines of action \(FK\), \(\ldots\) are given. If the figure lies in a plane, the requirement to draw the quadrilateral \(KLMN\) leads to an equation of the second degree, so in general it can be met in two ways or not at all. If the figure is not plane, the construction of \(KLMN\) is possible only for certain special positions of the lines of action \(FK\), \(\ldots\) relative to the quadrilateral \(ABCD\). Now by resolving the forces \(P\), \(Q\), \(R\), \(S\) through the vertices of \(KLMN\) along the sides of that quadrilateral, we find the pressures acting on \(A\), \(B\), \(C\), \(D\). For example, resolving the force \(P\) directed along \(FK\) into components along \(NK\) and \(KL\) gives the pressures \(n\) and \(k\). And since any two of these pressures that act along the same side cancel, the second condition of equilibrium is that with the lengths of the sides of the quadrilateral \(KLMN\) taken as fixed and its angles as variable, the forces \(P\), \(Q\), \(R\), \(S\) applied at the vertices of that \NFolio{MB3}{339}quadrilateral are in equilibrium. It follows (\Go{en-1.2-s219}{§ 219}, \emph{d}) that

2) the forces must be in equilibrium when the relative positions of the parts on which they act are assumed fixed. This condition is sufficient if the quadrilateral \(KLMN\) is not plane. For the further condition then required, that the lines of action \(FK\), \(GL\), \(\ldots\) lie in the planes \(NKL\), \(KLM\), \(\ldots\) respectively, is already satisfied here, since \(FK\) lies in the plane \(AKB\) and hence also in the plane \(NKL\), and so on. But if the quadrilateral \(ABCD\) and the forces acting on it, hence also the quadrilateral \(KLMN\), lie in a plane, then

3) the diagonals of the quadrilateral formed by the forces must meet the intersections of the opposite sides of the quadrilateral \(KLMN\) (\Go{en-1.2-s221}{§ 221}).

Clearly these conditions are always sufficient for equilibrium. For if the forces are in equilibrium on the quadrilateral \(KLMN\) at whose vertices they act, by what was said at the beginning of this section they are also in equilibrium when applied to the sides of any quadrilateral inscribed in \(KLMN\), at the points where they meet those sides.

\SecKey{1.2-s226}§ 226. Let us now try to express the conditions of this equilibrium on the quadrilateral by \Sp{equations}, considering only the case in which the quadrilateral and the forces lie \Sp{in one and the same plane}. The simplest way to proceed is to replace the forces applied to the sides with other forces acting on the vertices. We can then use the formulas already obtained in \Go{en-1.2-s220}{§ 220} directly.

For this purpose, let
\[\begin{array}{llll} AB=a, & BC=b, & CD=c, & DA=d; \\ AF=a_1, & FB=a_2, & BG=b_1, & GC=b_2,\quad \ldots \end{array}\]
so that
\[a_1+a_2=a,\quad b_1+b_2=b,\quad \ldots\]
Now resolve the force \(P\) applied at \(F\) into two forces parallel to it, \(\frac{a_2}{a}\cdot P\) and \(\frac{a_1}{a}\cdot P\), acting on the endpoints \(A\) and \(B\) of the side \(AB\) (\Go{en-1.1-s26}{§ 26}, \emph{c}). Likewise replace the force \(S\) applied at \(I\) by two forces parallel to it, \(\frac{d_2}{d}\cdot S\) \NFolio{MB3}{340}and \(\frac{d_1}{d}\cdot S\), acting on \(D\) and \(A\), and proceed in the same way with the forces \(Q\) and \(R\).

Denote the angles that the directions of the forces \(P\), \(Q\), \(R\), \(S\) and the lines \(AB\), \(BC\), \(CD\), \(DA\) make with an arbitrary axis in the plane by \(\mathrm{P}\), \(\mathrm{Q}\), \(\mathrm{R}\), \(\mathrm{S}\) and \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) respectively. The two forces \(S\cdot\frac{d_1}{d}\) and \(P\cdot\frac{a_2}{a}\) now act on \(A\) in the directions given by the angles \(\mathrm{S}\) and \(\mathrm{P}\), the forces \(P\cdot\frac{a_1}{a}\) and \(Q\cdot\frac{b_2}{b}\) on \(B\) in the directions given by \(\mathrm{P}\) and \(\mathrm{Q}\), and so on. In the equation at the end of \Go{en-1.2-s220}{§ 220}, replace the forces \(p\), \(p'\), \(q\), \(q'\) by \(S\cdot\frac{d_1}{d}\), \(P\cdot\frac{a_2}{a}\), \(P\cdot\frac{a_1}{a}\), \(Q\cdot\frac{b_2}{b}\) respectively, and the angles \(\mathrm{p}\), \(\mathrm{p}'\), \(\mathrm{q}\), \(\mathrm{q}'\) by \(\mathrm{S}\), \(\mathrm{P}\), \(\mathrm{P}\), \(\mathrm{Q}\) respectively. We then have
\[\begin{gathered} S\frac{d_1}{d}\frac{\sin(\mathrm{S}-\mathrm{d})}{\sin(\mathrm{a}-\mathrm{d})}+P\left(\frac{a_2}{a}\frac{\sin(\mathrm{P}-\mathrm{d})}{\sin(\mathrm{a}-\mathrm{d})}+\frac{a_1}{a}\frac{\sin(\mathrm{P}-\mathrm{b})}{\sin(\mathrm{a}-\mathrm{b})}\right) \\ +Q\frac{b_2}{b}\frac{\sin(\mathrm{Q}-\mathrm{b})}{\sin(\mathrm{a}-\mathrm{b})}=0, \end{gathered}\]
and likewise three more equations, which can also be found from this one by successively replacing the letters as appropriate. Together with this equation, they give the conditions of equilibrium.

These four equations involve only the angles of the sides of the quadrilateral with one another and with the forces, and the ratios in which the points of application divide the sides. The sides themselves do not occur. It is clear, then, that if there is equilibrium on a quadrilateral in the way now under discussion, the same forces will also be in equilibrium on any other quadrilateral merely equiangular with the first, without being similar to it, provided that its sides make the same angles with the forces and are divided by the points of application in the same ratios as in the first quadrilateral.

We can eliminate the four forces from all four equations, leaving an equation that gives the direction of the fourth force when, for example, the quadrilateral, the points of application on its sides, and the directions of three forces are given. This equation expresses the condition under which the quadrilateral \(KLMN\), if it can be circumscribed about the quadrilateral \(ABCD\) and inscribed in the quadrilateral formed by the forces, has such a position that \NFolio{MB3}{341}the intersections of its opposite sides lie on the diagonals of the quadrilateral of the forces. The ratios between the four forces can then be determined as well.

\SecKey{1.2-s227}§ 227. To conclude the investigation of equilibrium on a quadrilateral, here are a few noteworthy special cases. They are so simple that to consider them it will be more appropriate to return to the principles themselves than to use the formulas just developed.

\Sp{Problem}. \emph{To find the conditions of equilibrium for two forces \(P\) and \(R\) applied at \(F\) and \(H\)} (cf. \Go{en-fig-MB3_341.57}{Fig. 57}) \emph{to two opposite sides \(AB\) and \(CD\) of a quadrilateral with fixed side lengths and variable angles.}

\Sp{Solution}. Since no force is applied to the side \(DA\), the pressures acting on \(DA\) at \(D\) and \(A\) must balance one another on their own, and their lines of action must therefore lie along \(DA\). The pressure that \(AB\) receives at \(A\) therefore likewise acts along \(DA\), and for much the same reason the pressure on \(AB\) at the point \(B\) acts along \(BC\). Now on \(AB\) the force \(P\) applied at \(F\) must be in equilibrium with the pressures at \(A\) and \(B\). Thus \(DA\), \(BC\), and the line of action of \(P\) must intersect at one point \(X\), from which it also follows that 1) the quadrilateral must be plane. Furthermore, equilibrium must persist when the sides of the quadrilateral are assumed immobile relative to one another. Hence 2) the forces \(P\) and \(R\) must be equal and directly opposite and so must lie on the straight line \(FH\), and this straight line must 3) meet the intersection \(X\) of \(DA\) and \(BC\), since \(FX\) was the direction of \(P\). It is clear without any further discussion that these three necessary conditions are also sufficient.

\Figs{\OneFig{MB3_341.57}{57}}
\SecKey{1.2-s228}§ 228. \Sp{Additions}. \emph{a}) If the side \(CD\) is assumed fixed and just one force \(P\) acts on \(AB\) at \(F\), the same reasoning shows that there is equilibrium always and only when the quadrilateral is plane and the line of action of \(P\) passes through the intersection \(X\) of the two remaining sides.

\emph{b}) If the quadrilateral \(ABCD\) is displaced in its plane while \(CD\) remains fixed, each point \(F\) on the side \(AB\) describes a certain curve, with the points \(A\) and \(B\) describing circles about \(D\) and \(C\) as their \NFolio{MB3}{342}centers. So in place of thinking of the point of application \(F\) as a given point on the moving straight line \(AB\), we can think of it as a point moving along a fixed curve, namely the one it describes. From this point of view the force must be normal to the curve. We conclude the following.

\emph{If a plane quadrilateral \(ABCD\) whose side lengths are fixed but whose angles can vary is displaced in its plane while one side \(CD\) is held fixed, the normals to all the curves traced by the points on the opposite side \(AB\) always meet at one point, namely the point where the two other sides \(DA\) and \(BC\) intersect as normals to the circles traced by \(A\) and \(B\)}\Fn{We can also see this property of the quadrilateral geometrically as follows. Let \(A'\), \(B'\), \(F'\) be the positions of \(A\), \(B\), \(F\) after an infinitesimal displacement. Then \(DAA'\) and \(CBB'\), and so also \(XAA'\) and \(XBB'\), are right angles. Hence \(XA'=XA\) and \(XB'=XB\). And since \(A'B'=AB\) as well, the triangles \(XAB\) and \(XA'B'\) are equal and similar. The line \(AB\) can therefore also be brought into position \(A'B'\) by rotating the triangle \(XAB\) about \(X\). Just like \(A\) and \(B\), any other point \(F\) of the line \(AB\) then describes an element \(FF'\) that is normal to the line \(FX\) joining it to \(X\).}.

c) Let \(CD\) be movable again as in \Go{en-1.2-s227}{§ 227}, and let \(P\) and \(R\) be two forces balancing one another. Suppose moreover that \(BC\) and \(DA\) are parallel (cf. \Go{en-fig-MB3_342.58}{Fig. 58}), so their intersection is infinitely far away. Then \(FH\) must be parallel to them too. Draw a second line \(F'H'\) parallel to \(BC\) and \(DA\) that intersects \(AB\) and \(CD\) at \(F'\) and \(H'\), and apply at these points two forces \(P'\) and \(R'\) respectively equal and opposite to \(P\) and \(R\). Their lines of action therefore lie along \(F'H'\), and they balance one another. The four forces \(P\), \(P'\), \(R\), \(R'\) thus also stand in equilibrium. Now \(P\), \(P'\) form a couple, and \(R\), \(R'\) a second couple that lies in the same plane as the first and has a moment equal and opposite to it. A couple may be transferred at will in its plane and on the body to which it is applied without changing its effect, provided that its moment remains the same in both sense and absolute magnitude. We therefore conclude the following.

\Figs{\OneFig{MB3_342.58}{58}}
\NFolio{MB3}{343}\emph{In a quadrilateral \(ABCD\) with fixed side lengths and variable angles, two of whose sides \(BC\) and \(DA\) are parallel, two couples \(P\), \(P'\) and \(R\), \(R'\) applied in the plane of the quadrilateral to its other two sides \(AB\) and \(CD\) balance one another under the same conditions as on a single body.}

\emph{d}) Let \(AB\) also be parallel to \(CD\), making the quadrilateral a parallelogram (cf. \Go{en-fig-MB3_343.59}{Fig. 59}). Choose two arbitrary points \(F\), \(F'\) on \(AB\) and an arbitrary point \(H\) on \(CD\), and lay off a line from \(H\) to \(H'\) equal to \(FF'\). Apply four equal forces \(P\), \(P'\), \(R\), \(R'\) at \(F\), \(F'\), \(H\), \(H'\) in the plane of the quadrilateral, with \(P\) and \(R'\) in the same direction, and \(P'\) and \(R\) in the opposite direction. By the preceding proposition these four forces are in equilibrium. For \(P\), \(P'\) and \(R\), \(R'\) are two couples acting on \(AB\) and \(CD\) with equal and opposite moments. Hence \(P\) and \(R\) are equivalent to \(-P'\) and \(-R'\). That is,

\Figs{\OneFig{MB3_343.59}{59}}
\emph{the effect of a couple whose forces are applied at two opposite sides and in the plane of a parallelogram with fixed side lengths and variable angles is unchanged if the forces remain parallel to their original directions while their points of application are displaced along their respective sides by the same amount in the same sense.}

\SecKey{1.2-s229}§ 229. \Sp{Problem}. \emph{Let a quadrilateral \(ABCD\)} (cf. \Go{en-fig-MB3_343.60}{Fig. 60}) \emph{have fixed side lengths and variable angles, with one vertex \(D\) fixed. Find the conditions of equilibrium for two forces \(P\) and \(Q\) acting at \(F\) and \(G\) on the two sides \(AB\) and \(BC\) that do not adjoin that vertex.}

\Sp{Solution}. On the side \(DA\), one of whose endpoints \(D\) is connected to a fixed point, the pressure on \(D\) must be in equilibrium with the pressure on the other endpoint \(A\). Both pressures, \NFolio{MB3}{344}and therefore the pressure on \(A\) as one endpoint of \(AB\) as well, act along \(DA\).

\Figs{\OneFig{MB3_343.60}{60}}
On the side \(AB\) the pressures at its endpoints \(A\) and \(B\) are in equilibrium with the force \(P\). Now since the pressure on \(A\) acts along \(DA\), \(P\) must lie in a plane with \(DA\). Accordingly, if the line of action of \(P\) intersects \(DA\) at \(M\), then the pressure on \(B\) acts along \(BM\).

The pressure on \(B\) as one endpoint of \(BC\) therefore also acts along \(BM\). The pressure on the other endpoint \(C\) of \(BC\) acts along \(CD\) because of the fixed point to which \(CD\) is attached at its end \(D\). The force \(Q\) is in equilibrium with those two pressures together. Hence \(BM\) and \(CD\) must lie in a plane, and the line of action of \(Q\) must meet the intersection \(N\) of these straight lines.

This gives the following initial conditions of equilibrium. 1) The quadrilateral \(ABCD\) must be plane. 2) The lines of action of the forces \(P\) and \(Q\) must lie in this plane. 3) The points \(M\) and \(N\) where these lines of action meet the sides \(DA\) and \(CD\) respectively must lie on a straight line with the vertex \(B\).

If the plane quadrilateral \(ABCD\), the two points of application \(F\), \(G\), and the direction \(MF\) of one force \(P\) are given, then we can also find the direction \(GN\) of the other force \(Q\). If we also know the intensity of the first force \(P\), the intensity of the other force \(Q\) follows from the fact that, when we resolve \(P\) along \(MA\) and \(MB\) and \(Q\) along \(BN\) and \(CN\), the two forces falling along \(MB\) must cancel one another.

Writing \(Z\) and \(-Z\) for the forces along \(MB\) that result from resolving \(P\) and \(Q\), we have
\[\begin{gathered} P:Z=\sin AMB:\sin AMF=\frac{AB}{MB}:\frac{AF}{MF}, \\ Q:-Z=\sin BNC:\sin GNC=\frac{BC}{NB}:\frac{GC}{NG}; \end{gathered}\]
and hence
\[P:Q=-\frac{AB}{MB}\cdot\frac{MF}{AF}:\frac{BC}{NB}\cdot\frac{NG}{GC}.\]

This proportion is therefore the fourth and final condition of equilibrium.

\SecKey{1.2-s230}§ 230. \Sp{Additions}. \emph{a}) Let \(U\), \(V\) be the intersections of \(BC\) with \(MA\), \(MF\), and \(W\), \(X\) the intersections of \(AB\) with \(NG\) and \(NC\). Then just as before we find \NFolio{MB3}{345}\[P:Z=\frac{UB}{MB}:\frac{UV}{MV},\quad Q:-Z=\frac{BX}{NB}:\frac{WX}{NW}\]
and hence
\[P:Q=-\frac{UB}{MB}\cdot\frac{MV}{UV}:\frac{BX}{NB}\cdot\frac{NW}{WX}.\]

\emph{b}) If the quadrilateral \(ABCD\) is a parallelogram, \(U\) and \(X\) are infinitely distant points, so that \(UB:UV=1\) and \(BX:WX=1\), and therefore in this case
\[P:Q=-\frac{MV}{MB}:\frac{NW}{NB}.\]

\emph{c}) If the point \(M\) at which the line of action of \(P\) meets the side \(DA\) falls at \(D\), then \(N\) coincides with it as well. If the quadrilateral is also a parallelogram (cf. \Go{en-fig-MB3_345.61}{Fig. 61}), this gives
\[P:Q=-DV:DW\]
or, since
\[DV=DC\frac{\sin C}{\sin V}\]
and
\[DW=DA\frac{\sin A}{\sin W},\]
we have
\[P\cdot BC\cdot \sin P^{\wedge}BC+Q\cdot AB\cdot \sin Q^{\wedge}AB=0.\]

\Figs{\OneFig{MB3_345.61}{61}}
\emph{d}) To let the previously fixed point \(D\) move, we must apply to it a force that balances \(P\) and \(Q\), or two forces \(P'\) and \(Q'\) equal and parallel but opposite to \(P\) and \(Q\) respectively. If the quadrilateral is a parallelogram, then by \Go{en-1.2-s228}{§ 228}, \emph{d}, we can move the points of application of the couple \(P\), \(P'\) along \(AB\) and \(DC\) by the same amount in the same sense, and similarly move those of \(Q\) and \(Q'\) along \(CB\) and \(DA\), without losing equilibrium. This gives the conditions under which, in the parallelogram \(ABCD\), a couple with its points of application on two opposite sides is in equilibrium with another couple acting on the two other sides.

If the lines of action of \(P\) and \(Q\) meet the point \(D\), then \(P'\) and \(Q'\) are directly opposite to them, and we get the following result.

\emph{In a parallelogram \(ABCD\) with fixed side lengths and variable angles, two equal and directly opposite forces \(P\), \(P'\) acting on the opposite sides \(AB\), \(CD\) are in equilibrium with two \NFolio{MB3}{346}forces \(Q\), \(Q'\) acting on the other two sides \(BC\), \(DA\), if the latter are likewise equal and directly opposite and if, moreover,}
\[P\cdot BC\cdot \sin P^{\wedge}BC+Q\cdot AB\cdot \sin Q^{\wedge}AB=0\]
\emph{holds.}

\SecKey{1.2-s231}§ 231. \Sp{Problem}. \emph{Three points \(A\), \(B\), \(C\)} (cf. \Go{en-fig-MB3_346.62}{Fig. 62}) \emph{can move along three fixed straight lines \(l\), \(m\), \(n\) in a plane. In that same plane the forces \(P\), \(Q\), \(R\) act respectively on three straight lines \(a\), \(b\), \(c\) constrained to pass through the points \(B\) and \(C\), \(C\) and \(A\), \(A\) and \(B\) respectively. Find the conditions of equilibrium for these forces.}

\Sp{Solution}. The given system consists of six movable parts, three points \(A\), \(B\), \(C\) and three lines \(a\), \(b\), \(c\). We must consider the equilibrium of each separately.

The point \(A\), which we will consider first, can move along the line \(l\), and the lines \(b\), \(c\) can move while passing through it. It receives three normal pressures from these three lines, and the pressures must balance one another. Let \(p\), \(b_1\), \(c_1\) be these three pressures. Since their directions make the same angles with one another as \(l\), \(b\), \(c\), which are normal to them, we have
\[p:b_1:c_1=\sin bc:\sin cl:\sin lb\]
or, if \(L\), \(M\), \(N\) are the intersections of \(l\), \(m\), \(n\) with one another,
\[b_1:c_1=\sin BAN:\sin MAC.\]

\Figs{\OneFig{MB3_346.62}{62}}
Likewise if \(c_2\) and \(a_2\) denote the pressures exerted normally on the point \(B\) by the lines \(c\) and \(a\), we have
\[c_2:a_2=\sin CBL:\sin NBA\]
and if \(a_3\), \(b_3\) are the normal pressures on \(C\) from \(a\) and \(b\),
\[a_3:b_3=\sin ACM:\sin LCB.\]

Let us now turn to the equilibrium of the three lines \(a\), \(b\), \(c\). The line \(a\), subject only to the condition that it pass through the two points \(B\) and \(C\), receives from these points the normal pressures \(-a_2\) and \(-a_3\). These must be in equilibrium with the force \(P\) applied to the line. The line of action of this force must therefore also intersect the line at a right angle, and if \(F\) is the point of application of \(P\), we must have \NFolio{MB3}{347}\[P:a_2:a_3=BC:FC:BF.\]

For the same reasons \(Q\) and \(R\) are normal to \(b\) and \(c\). If \(G\) and \(H\) denote the points of application of these forces, we have
\[\begin{gathered} Q:b_3:b_1=CA:GA:CG, \\ R:c_1:c_2=AB:HB:AH. \end{gathered}\]

Eliminating the six pressures from these three simple and three double proportions first gives the ratios of the three forces.
\[\EqKey{en-eq-1642-I}\left\{\begin{aligned} Q:R&=CA\cdot HB\cdot \sin BAN:AB\cdot CG\cdot \sin MAC, \\ R:P&=AB\cdot FC\cdot \sin CBL:BC\cdot AH\cdot \sin NBA, \\ P:Q&=BC\cdot GA\cdot \sin ACM:CA\cdot BF\cdot \sin LCB; \end{aligned}\right.\tag{I}\]
Combining these ratios gives
\[\EqKey{en-eq-1642-II}\frac{BF}{FC}\cdot\frac{CG}{GA}\cdot\frac{AH}{HB}=\frac{MA}{AN}\cdot\frac{NB}{BL}\cdot\frac{LC}{CM}\tag{II}\]
since \(\sin BAN:\sin NBA=BN:AN\), etc.

If the triangle \(LMN\) formed by the three fixed straight lines, the inscribed triangle \(ABC\) formed by the three movable straight lines, and two of the three points of application \(F\), \(G\), \(H\) are given, equation \Go{en-eq-1642-II}{(II)} determines the third point and proportions \Go{en-eq-1642-I}{(I)} give the ratios between the forces themselves. Their directions must be normal to the sides of the triangle \(ABC\).

\SecKey{1.2-s232}§ 232. \Sp{Additions}. \emph{a}) The system remains in equilibrium if we remove two of the three forces, say \(Q\) and \(R\), and in their place put two fixed curves \(\beta\) and \(\gamma\) in the plane, which the straight lines \(b\) and \(c\) are required to touch and which they are now touching at \(G\) and \(H\).

Suppose, then, that the mobility of three straight lines \(a\), \(b\), \(c\) in a plane is constrained in such a way that their intersections \(A\), \(B\), \(C\) must lie on three fixed straight lines \(MN\), \(NL\), \(LM\) in the plane, and that two of them, \(b\) and \(c\), are required to touch two fixed curves \(\beta\) and \(\gamma\) in the plane. Then a force acting in the plane on the third straight line \(a\) will produce no motion only if its direction is normal to \(a\) and its point of application \(F\) on \(a\) and the two points of contact \(G\) and \(H\) on \(b\) and \(c\) are so placed that equation \Go{en-eq-1642-II}{(II)} is satisfied.

\emph{b}) If the straight lines \(b\) and \(c\) move while touching the curves \(\beta\) and \(\gamma\) and their intersection \(A\) travels along \(MN\), then \NFolio{MB3}{348}the straight line \(a\) drawn through the intersections \(C\) and \(B\) of the tangents \(b\) and \(c\) with \(LM\) and \(NL\) moves as a tangent to a third curve \(\alpha\). Clearly the mobility of \(a\) is undiminished if we actually add this third curve and require \(a\) to touch it. Nor is the mobility of \(a\) increased if we then disconnect \(a\) from \(b\) and \(c\). Hence a force acting normally to \(a\) at \(F\) must still leave the system at rest. This is possible only if \(F\) is the point of contact of \(a\) with \(\alpha\). Taking equation \Go{en-eq-1642-II}{(II)} into account, we conclude the following.

A) \emph{If three points \(A\), \(B\), \(C\) move arbitrarily along the sides of a fixed triangle \(LMN\), the product of the three ratios in which the points divide the sides of that triangle is always equal to the product of the three ratios in which the sides of the triangle \(ABC\) formed by the points are divided at the points of contact \(F\), \(G\), \(H\) with the three curves those sides generate as tangents in the motion we have imagined.}

\emph{c}) If \(l\), \(m\), \(n\) meet at one point, and hence \(L\), \(M\), \(N\) coincide there, so that \(A\), \(B\), \(C\) can move along three straight lines intersecting at that point, then the three ratios are all equal to minus one: \(MA:AN\), \(NB:BL\), \(LC:CM=-1\). Hence by \Go{en-eq-1642-II}{(II)} we also have
\[(BF:FC)(CG:GA)(AH:HB)=-1.\]
It follows that \(F\), \(G\), \(H\) lie on a straight line\Fn{Cf. the author's Baryc. Calcul \GoV{I}{en-1.2-s198}{§ 198}, 2 (p. 239 of vol. I of the present edition.)}, and we have the following proposition.

\emph{If three points \(A\), \(B\), \(C\) move in any way along three straight lines that intersect at a point, then at every instant the three points \(F\), \(G\), \(H\) at which the three straight lines \(BC\), \(CA\), \(AB\) touch the curves they generate as tangents lie on a straight line.}

\emph{d}) Proposition A) can be stated more generally by letting the points \(A\), \(B\), \(C\) move in arbitrary fixed curves \(\lambda\), \(\mu\), \(\nu\) to which \(MN\), \(NL\), \(LM\) are the tangents at \(A\), \(B\), \(C\), \(\ldots\). It then reads as follows.

B) \emph{Suppose a triangle \(ABC\) is changing continuously in a plane. Then at each instant the product of the ratios in which its sides are divided at the points of contact \(F\), \(G\), \(H\) with the curves \(\alpha\), \(\beta\), \(\gamma\) that those sides generate as tangents equals the product of the ratios in which} \NFolio{MB3}{349}\emph{the sides of a second triangle \(LMN\), which are the tangents to the curves \(\lambda\), \(\mu\), \(\nu\) traced by the vertices \(A\), \(B\), \(C\) of the first triangle, are divided by the vertices \(A\), \(B\), \(C\) as points of contact.}

This more general proposition can in turn be specialized by replacing the curves \(\alpha\), \(\beta\), \(\gamma\) along which \(BC\), \(CA\), \(AB\) move as tangents with mere points. It then reads as follows.

C) \emph{If the sides of a triangle \(ABC\) in a plane rotate about fixed points \(F\), \(G\), \(H\) in that plane, the product of the ratios in which these points divide the sides is always equal to the product of the ratios in which the vertices of the same triangle \(ABC\) divide the sides of a second triangle \(LMN\), whose sides touch the curves \(\lambda\), \(\mu\), \(\nu\) traced by the vertices of the first.}

As we see at once, this proposition corresponds to proposition A) above by the familiar law of \Sp{duality}. For just as there the points \(A\), \(B\), \(C\) moved along fixed straight lines \(l\), \(m\), \(n\), and the straight lines \(a\), \(b\), \(c\) joining these points generated by their motion curves that \(a\), \(b\), \(c\) themselves touched at \(F\), \(G\), \(H\), so here the straight lines \(a\), \(b\), \(c\) rotate about fixed points \(F\), \(G\), \(H\). The intersections \(A\), \(B\), \(C\) of the straight lines trace the curves that have the straight lines \(l\), \(m\), \(n\) as tangents at the points \(A\), \(B\), \(C\) themselves. Thus the points \(A\), \(B\), \(C\), \(F\), \(G\), \(H\) on the one hand correspond to the straight lines \(a\), \(b\), \(c\), \(l\), \(m\), \(n\) on the other, and conversely.

By the law of duality and the proposition in \emph{c}), it follows that if in C) the three points \(F\), \(G\), \(H\) lie on a straight line, then the three tangents to the curves traced by \(A\), \(B\), \(C\) must intersect at one point\Fn{It follows easily that if the two lines traced by \(A\) and \(B\) are straight, the third, traced by \(C\), is also straight and passes through the intersection of the first two. This leads to the familiar proposition. \NPar \emph{If the three intersections \(BC\cdot B'C'\), etc., of the corresponding sides of two triangles \(ABC\) and \(A'B'C'\) lie on a straight line, then the three straight lines \(AA'\), etc., that join the corresponding vertices intersect at a point.} \NPar Likewise it follows from \emph{c}) that if the straight lines \(a\) and \(b\) rotate about fixed points \(F\) and \(G\), then the third, \(c\), also rotates about a fixed point \(H\) that lies on a straight line with \(F\) and \(G\). This gives the converse of the preceding proposition.}.

\NFolio{MB3}{350}As can easily be shown, propositions A), B), C) stated for a \Sp{triangle} hold word for word for any \Sp{polygon with more sides}.

\SecKey{1.2-s233}§ 233. Proposition C) of \Go{en-1.2-s232}{§ 232}, like proposition A), can also be derived directly from statics. For this purpose, in \Go{en-1.2-s231}{§ 231}, we need only take the forces acting on the straight lines \(a\), \(b\), \(c\) at \(F\), \(G\), \(H\) to be pressures on those lines from fixed points \(F\), \(G\), \(H\) through which they must pass, and the pressures on the points \(A\), \(B\), \(C\) from the fixed straight lines \(l\), \(m\), \(n\), along which we allowed them to move, to be forces applied at those points. This leads to the following

\Sp{Problem}. \emph{Three straight lines \(a\), \(b\), \(c\) can move about three fixed points \(F\), \(G\), \(H\) in their plane. Find the conditions of equilibrium for three forces \(p\), \(q\), \(r\) acting in that plane on the intersections \(A\), \(B\), \(C\) of the three straight lines, that is, on points that can move along both \(b\) and \(c\), both \(c\) and \(a\), and both \(a\) and \(b\) respectively.}

The solution to this problem follows directly from the formulas in \Go{en-1.2-s231}{§ 231}. For if \(AS\), \(BT\), \(CU\) are the still unknown directions of \(p\), \(q\), \(r\) (cf. \Go{en-fig-MB3_346.62}{Fig. 62} there) and \(l\), \(m\), \(n\) are straight lines drawn at right angles to them, we have, as before,
\[\begin{aligned} p:b_1:c_1&=\sin bc:\sin cl:\sin lb \\ &=\sin CAB:\cos BAS:\cos SAC, \end{aligned}\]
and likewise
\[\begin{aligned} q:c_2:a_2&=\sin ABC:\cos CBT:\cos TBA, \\ r:a_3:b_3&=\sin BCA:\cos ACU:\cos UCB. \end{aligned}\]

Eliminating the pressures using the proportions already found above,
\[\begin{gathered} a_2:a_3=FC:BF,\quad b_3:b_1=GA:CG, \\ c_1:c_2=HB:AH, \end{gathered}\]
gives
\[\EqKey{en-eq-1660-IS}\left\{\begin{aligned} q:r&=CA\cdot FC\cdot \cos ACU:AB\cdot BF\cdot \cos TBA, \\ r:p&=AB\cdot GA\cdot \cos BAS:BC\cdot CG\cdot \cos UCB, \\ p:q&=BC\cdot HB\cdot \cos CBT:CA\cdot AH\cdot \cos SAC, \end{aligned}\right.\tag{I*}\]
and hence the equation
\[\EqKey{en-eq-1660-IIS}\frac{BF}{FC}\cdot\frac{CG}{GA}\cdot\frac{AH}{HB}=\frac{\cos CBT}{\cos UCB}\cdot\frac{\cos ACU}{\cos SAC}\cdot\frac{\cos BAS}{\cos TBA}\tag{II*}\]
which contains only the directions of the forces. Given the directions of two forces, we can use this equation to find the direction \NFolio{MB3}{351}of the third. The ratios between the forces themselves then follow from the proportions \Go{en-eq-1660-IS}{(I*)}.

If these conditions are met and the system is therefore in equilibrium, we can also let the points \(A\) and \(B\) move along fixed curves in place of letting the forces \(p\) and \(q\) act on them. The curves are normal to the directions of \(p\) and \(q\) and therefore have \(l\) and \(m\) as tangents. The third point \(C\) can then move along a third curve, which must be normal to the direction of \(r\) and therefore have \(n\) as tangent, since otherwise the point \(C\) could not stay at rest. The only equation we still have to consider here is \Go{en-eq-1660-IIS}{(II*)}. As can easily be checked, it is identical to equation \Go{en-eq-1642-II}{(II)} above, which proves proposition C) above.

\ShortRule
\Head{\HeadMark{1.2-h1663}{Conditions of Equilibrium for Figures That Remain Similar}Conditions of Equilibrium for Figures That Remain Similar.}
\SecKey{1.2-s234}§ 234. \Sp{Problem}. \emph{Two straight lines \(a\) and \(c\) (cf. \Go{en-fig-MB3_351.63}{Fig. 63}) are rigidly joined at \(B\) at an angle of fixed size. Two other straight lines \(a'\) and \(b\) are likewise joined at \(C\) at a fixed angle. The legs \(a\) and \(a'\) are to coincide and be able to slide along each other, and the angles themselves are to lie in the same plane. In that plane the forces \(q\), \(r\), \(p\) act respectively on the vertices \(B\) and \(C\) of the angles and on the intersection of their legs \(b\) and \(c\), or rather on a point \(A\) that can move along both \(b\) and \(c\). What are the conditions of equilibrium?}

\Figs{\OneFig{MB3_351.63}{63}}
\Sp{Solution}. The given system consists of three movable parts, the angle \(ac\), the angle \(a'b\), and the point \(A\). We must now examine the equilibrium of each of these three parts separately.

1) The force acting on the vertex \(B\) of the angle \(ac\) must be in equilibrium with the normal pressure \(c_1\) that its leg \(c\) receives from the point \(A\) that can move along it, and with the pressure on \NFolio{MB3}{352}its other leg \(a\) from \(a'\), which can slide along \(a\). We can arrange for this sliding by choosing two arbitrary points \(D\) and \(E\) on \(a'\) and requiring \(a\) to pass through them. Thus the pressure of \(a'\) on \(a\) may be taken as equivalent to two pressures normal to \(a\) at \(D\) and \(E\). Since these two forces are parallel, they can be composed into a single force \(f\), which likewise meets the leg \(a\) at a right angle, say at \(F\). The line of action of \(q\) and the normals drawn to \(c\) at \(A\) and to \(a\) at \(F\) must therefore intersect at a point \(G\). If we take the direction \(BG\) of \(q\) as given arbitrarily and erect a normal \(AG\) to \(BA\) at \(A\) that intersects \(BG\) at \(G\), then the foot of the perpendicular from \(G\) to \(BC\) will be the point \(F\) we have in mind. This also lets us find the intensities of \(c_1\) and \(f\) if that of \(q\) is given as well.

2) For the angle \(a'b\), the force \(r\) at its vertex \(C\) is in equilibrium with the normal pressure \(b_1\) of the point \(A\) on its leg \(b\) and with the normal pressures from \(a\) on the points \(D\) and \(E\) of its leg \(a'\), or the equivalent single pressure \(-f\) on \(a'\) at the point \(F\). Hence the lines of action of \(r\), \(b_1\), and \(-f\) must meet at one point. If a normal to \(AC\) erected at \(A\) meets \(FG\), already drawn, at \(H\), then \(CH\) is the direction of \(r\). Using the known intensity of \(-f\), we can determine the intensities of \(r\) and \(b_1\).

3) At the point \(A\) the force \(p\) that acts on it directly must balance the pressures \(-b_1\) and \(-c_1\) that it receives from the lines \(b\) and \(c\), so we can find it directly. It is easier still to use the fact that \(p\) is also in equilibrium with \(q\) and \(r\), so the line of action of \(p\) must pass through both \(A\) and the intersection \(I\) of the lines of action \(BG\) and \(CH\) of \(q\) and \(r\). The intensity of \(p\) then follows from those of \(q\) and \(r\).

Putting all this together, the conditions of equilibrium we seek are as follows. 1) The forces acting on \(A\), \(B\), \(C\) must be in equilibrium just as if these points were rigidly joined, and must therefore intersect at a point \(I\). 2) The respective intersections \(G\) and \(H\) of the perpendiculars to \(AB\) and \(AC\) at \(A\) with the lines of action \(BI\) and \(CI\) must lie on a straight line normal to \(BC\).

\SecKey{1.2-s235}\NFolio{MB3}{353}§ 235. The triangle \(ABC\) formed by the two angles \(ac\) and \(a'b\) is movable in the following ways. First, it can take any position in the plane without changing its side lengths. Second, any side we choose can be given any length by sliding the legs \(a\) and \(a'\) along each other. In doing so the triangle always remains similar to itself, because the two fixed angles \(ac\) and \(a'b\) are also angles of the triangle. We can accordingly state the preceding problem as follows.

\emph{To find the conditions of equilibrium for three forces acting in a plane on three points that can move in the plane in such a way that the triangle they form always remains similar to itself.}

We can therefore expect the position of the point \(I\) where the forces acting on \(A\), \(B\), \(C\) intersect to depend symmetrically on the relative positions of \(A\), \(B\), \(C\). This is confirmed by examining the curve containing every position of \(I\) that can be constructed under the condition found in \Go{en-1.2-s234}{§ 234}. The condition is that \(GH\), \(HA\), \(AG\) are respectively normal to \(BC\), \(CA\), \(AB\). The triangles \(ABC\) and \(AGH\) are therefore similar and \(AB:AG=AC:AH\). Hence the right triangles \(BAG\) and \(CAH\) are also similar, and so the angles \(ABI\) and \(ACI\) are equal. Therefore the three points of application \(A\), \(B\), \(C\) of the forces and the point \(I\) where their lines of action intersect lie on a circle.

This will recall the investigations in Chapter 7 of the first part into the center of nonparallel forces in a plane. The center of the two forces \(p\) and \(q\), which act on the points \(A\) and \(B\) and intersect at \(I\), is accordingly the point \(C\) on the line of action \(CI\) of their resultant \(-r\) where the circle drawn through \(A\), \(B\), \(I\) intersects it (\Go{en-1.1-s115}{§ 115}). This point \(C\) has the following property. If the triangle \(ABC\) is displaced arbitrarily in its plane without changing its size or shape, and the forces \(p\), \(q\) continue to act on \(A\), \(B\) in directions parallel to their original ones, their resultant, with its magnitude and direction unchanged, will always pass through \(C\) (\Go{en-1.1-s114}{§ 114}). Accordingly, if a force \(r\) equal and opposite to this resultant is applied at \(C\), the forces \(p\), \(q\), \(r\) (whose intensities must be in the same ratios as the sides \(BC\), \(CA\), \(AB\) of the triangle, by \Go{en-1.1-s120}{§ 120}) will remain in equilibrium for every displacement \NFolio{MB3}{354}of the triangle in its plane. Together with the preceding result, this gives the following noteworthy conclusions.

\emph{If three points can move in a plane in such a way that the triangle they form always remains similar to itself, and three forces acting on them balance one another, then equilibrium also holds in any other positions the points can take within their allowed motion, provided only that the forces remain parallel to their original directions,}

\noindent and conversely,

\emph{if three forces acting on three rigidly joined points in a plane are in equilibrium, and the equilibrium persists when the system of three points is displaced arbitrarily in its plane while the forces continue to act parallel to their original directions, then equilibrium persists even if we allow the points to move relative to one another in such a way that the triangle they form always remains similar to itself.}

\SecKey{1.2-s236}§ 236. It is equally easy to apply forces that balance one another to four, five, or more points in a plane that can move in such a way that the figure they determine always remains similar to itself. Let \(A\), \(B\), \(C\), \(D\) be four such points on which the forces \(p\), \(q\), \(r\), \(s\) are to balance one another, and let two of them, say \(p\) and \(q\), be given. Through \(A\), \(B\) and the intersection \(N\) of the lines of action of \(p\) and \(q\), draw a circle that meets the line of action of the resultant \(x\) of \(p\) and \(q\) at a point \(X\) besides \(N\). Now imagine \(X\) as a new point of the system, connected to \(A\), \(B\), \(C\), \(D\) in such a way that its position relative to them always remains similar, and apply to \(X\) the forces \(x\) and \(-x\), which cancel one another. Then \(p\), \(q\), \(-x\) are in equilibrium on \(A\), \(B\), \(X\). Hence \(x\), \(r\), \(s\) must also be in equilibrium at \(X\), \(C\), \(D\), and we can use the known force \(x\) and a circle drawn through \(X\), \(C\), \(D\) to find the intensities and directions of \(r\), \(s\).

Next let \(A\), \(B\), \(C\), \(D\), \(E\) be five points in a plane that are to remain in similar positions relative to one another, and \(p\), \(q\), \(r\), \(s\), \(t\) the forces acting on them, of which \(p\), \(q\), \(r\) are given. Find as before the center \(X\) of the forces \(p\), \(q\) on the line of action of their resultant \(x\), and imagine this as a point likewise belonging to the system and carrying the forces \(x\) and \(-x\). Now \(p\), \(q\), \(-x\) are in equilibrium at \(A\), \(B\), \(X\). Hence \(x\), \(r\), \(s\), \(t\) must be in equilibrium at \NFolio{MB3}{355}\(X\), \(C\), \(D\), \(E\) if there is to be equilibrium between \(p\), \(q\), \(r\), \(s\), \(t\). The problem has thus been reduced to the previous one, which concerned a system of four points.

In general, then, since we can reason in the same way from five points to six, and so on, if \(n\) points can move in a plane so that they always remain in similar positions relative to one another, and arbitrary given forces in the plane act on \(n-2\) of them, we can always add at the two remaining points two forces that balance the given ones.

At the same time it is clear that the same construction used to find these two forces also applies if the \(n\) points are taken to have fixed positions relative to one another. It gives the same two forces that must be applied at the \((n-1)\)th and \(n\)th points so that equilibrium is attained and persists for arbitrary displacements of the system in the plane, provided only that all \(n\) forces remain parallel to their original directions. The conditions between the \(n\) forces are thus the same in both cases, and we draw the following conclusion.

\emph{The two propositions at the end of} \Go{en-1.2-s235}{§ 235} \emph{extend from three points to any number of points in a plane.}

I will add only that, just as we formed a triangle that remains similar to itself in the problem of \Go{en-1.2-s234}{§ 234}, we can easily construct a system of any greater number of points that remain in similar positions. For in a plane we have only to connect a system of straight lines meeting at a point at fixed angles with a second such system, so that one straight line of the first coincides with, and can slide along, one straight line of the other. All intersections of two straight lines, one from each system, as well as each of the two points at which all the straight lines of one and the same system meet, will then always remain in similar positions relative to one another.

\ShortRule
\NFolio{MB3}{356}\Head{\HeadMark{1.2-h1685}{Chapter Four. On the Conditions of Immobility}Chapter Four.\NL On the Conditions of Immobility.}
\SecKey{1.2-s237}§ 237. By axiom \Go{en-1.2-i1353}{(I)} in \Go{en-1.2-s190}{§ 190}, the equations expressing the conditions of equilibrium for forces acting on a system of bodies connected to one another, each freely movable in itself, always include those equations that must be satisfied when the relative positions of the bodies are taken as fixed and \Sp{all the bodies thus form a single freely movable body}.

\emph{In the most general case there are six of the latter equations. If we know, then, from any source that the equilibrium of a system of bodies connected to one another, each freely movable in itself and acted on by arbitrary forces, always depends on just six equations, these can only be the six equations required for the equilibrium of a single body. And more than that, the bodies cannot have any mobility relative to one another.}

To make quite sure of this last conclusion, apply arbitrary forces to the connected bodies. We can always add two forces to one of the bodies, call it \(a\), or to points rigidly attached to it, such that together with the original forces they satisfy the six equations. If the six equations are the only conditions needed for equilibrium, and equilibrium has accordingly been brought about by adding the two forces, it must persist when we make \(a\) immobile. If, however, as soon as one of the bodies is assumed immobile, no forces acting on the others can produce motion, there is no relative mobility.

\SecKey{1.2-s238}§ 238. Can bodies connected to one another in a given way still change their positions relative to one another? The answer to this question can often be of interest both in mechanics \NFolio{MB3}{357}and in purely geometrical investigations. Statics offers us a very simple means of answering it in the proposition of \Go{en-1.2-s237}{§ 237} that there are at most six equations of equilibrium in the case of relative immobility. I think it worthwhile, then, to try to develop this principle a little further, all the more so since geometry may not always have equally simple means of judging mobility.

To find the conditions of equilibrium for a system of \(n\) bodies connected to one another, by \Go{en-1.2-s215}{§ 215} we have to set up the equations of equilibrium for each body separately, generally six, between the forces acting on it directly and the pressures to which it is subjected. We then eliminate from these \(6n\) equations the intensities of the pressures, and their directions too if these are unknown. The resulting equations, at least \(6n-p\) if \(p\) is the number of unknown quantities from the pressures, are the conditions of equilibrium we seek. So let the number of these equations of condition be \(6n-p+q\), where \(q\) is a positive integer or zero.

If each body of the system is itself freely movable, there are at least six equations of condition. If there are just six, so that \(6n-p+q=6\), that is, \(6(n-1)+q=p\), then by \Go{en-1.2-s237}{§ 237} the bodies cannot change their positions relative to one another. If instead \(6(n-1)+q>p\), the system has relative mobility.

\emph{We conclude, finally, that if \(p<6(n-1)\), there is always relative mobility, and that relative immobility requires \(p=\) or \(>6(n-1)\). This condition is always necessary for immobility, though it is not always sufficient.}

\SecKey{1.2-s239}§ 239. If any two bodies of the system touch at their surfaces, or an edge or vertex of one body touches the surface of another, or the edges of two bodies cross at an arbitrary finite angle, then the direction of the pressures occurring there is known beforehand, and \(p\) is equal to the number of the pressures themselves, that is, to the number of points where the bodies meet.

\emph{If, therefore, \(n\) bodies meet in one or another of the ways just considered at fewer than \(6(n-1)\) points, their relative positions can always be changed without losing any of the} \NFolio{MB3}{358}\emph{contacts. This is no longer always possible if they meet at \(6(n-1)\) or more points.}

We already saw above (\Go{en-1.2-s193}{§ 193}) that two bodies touching at five or fewer points can always be slid along one another. In general they can no longer do so if there are six or more contacts. Likewise, in general there is no further freedom to slide when six vertices of one body meet the surface of the other, or when a curve touches a surface at six points, or when two curves (of double curvature) pass across one another at six points. The last six points can also coincide in pairs, so that the two curves have simple contact at three points. We can also let the six points coincide in threes, so that the curves touch at two points and have a common plane of curvature at each, and so on. In none of these cases can the curves be slid along one another without losing the kinds of contact they have.

If six points of one body are joined to six points of the other by six straight lines of fixed length instead of being joined directly, then once again the positions of the two bodies relative to one another can in general no longer be changed. For in equilibrium of the whole system each of the six straight lines exerts two opposite but equal pressures at its endpoints. Here, then, only the intensities of the six pressures are unknown. Eliminating these from the two sets of six equations for the equilibrium of the two bodies leaves six equations of condition.

\SecKey{1.2-s240}§ 240. \emph{The following argument also shows that the relative positions of two bodies can in general no longer vary if the surface \(O\) of one is to contain six vertices, or more generally six given points \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) of the other body \(k\).}

1) If only \(A\), \(B\), and \(C\) are to lie on the surface \(O\), the position of \(A\) can be chosen arbitrarily on \(O\). Then \(B\) is any point in the intersection of \(O\) with the sphere drawn about \(A\) with radius \(AB\), and \(C\) is the intersection of \(O\) with the two spheres drawn about \(A\) and \(B\) with radii \(AC\) and \(BC\). If the body \(k\) is then rotated about \(A\) in such a way that \(B\) and \(C\) remain on \(O\), the fourth point \(D\) traces a particular curve. Once \(D\) has moved along this \NFolio{MB3}{359}curve to where it is intersected by \(O\), then

2) the four points \(A\), \(B\), \(C\), \(D\) all lie on \(O\). Thus for every arbitrary position of \(A\) on \(O\) there are in general one or several positions of the body \(k\) with \(B\), \(C\), \(D\) as well as \(A\) on \(O\). So if any curve \(a\) on \(O\) is given along which \(A\) is to move, the points \(B\), \(C\), \(D\) can move along curves determined along with \(a\) and lying on \(O\). Once the fifth point \(E\) of the body \(k\) has reached the surface \(O\) in this motion, then

3) the five points \(A\), \(B\), \(C\), \(D\), \(E\) all lie on \(O\). For every curve \(a_0\) on \(O\) there is accordingly a point \(A_0\) on the curve (or a number of them, or none) such that if \(A\) coincides with that point, \(B\), \(C\), \(D\), \(E\) can also be brought onto \(O\). Similarly, let \(A_1\), \(A_2\), \(\ldots\) be these positions of \(A\) for any other curves \(a_1\), \(a_2\), \(\ldots\) on \(O\). Now imagine \(a_0\), \(a_1\), \(a_2\), \(\ldots\) as curves lying right next to one another, for example those in which \(O\) is cut by successive parallel planes. Then \(A_0\), \(A_1\), \(A_2\), \(\ldots\) are consecutive points of some particular curve \(\alpha\). Thus if the five points \(A\), \(B\), \(C\), \(D\), \(E\) are to lie together on \(O\) and remain there while \(k\) moves, \(A\) must lie on the curve \(\alpha\) and travel along it. The remaining points \(B\), \(C\), \(D\), \(E\), like \(A\), will then trace curves determined by the shape of the surface \(O\) and the relative positions of the five points \(A\), \(B\), \(C\), \(D\), \(E\), so these curves are no longer arbitrary.

4) Finally, if in this particular motion of \(k\) the sixth point \(F\) has reached \(O\), the requirement that \(F\) also remain on \(O\) completely removes the mobility of \(k\).

\SecKey{1.2-s241}§ 241. \emph{The preceding considerations readily give some cases in which, in general, no further motion is possible for a system of fewer than six points whose distances from one another are fixed.}

These cases are the following.

1) In a system of three points, if one is fixed, a second can move along a given line, and the third can move on a given surface, or

2) if the three points can move along given lines (cf. \Go{en-1.2-s203}{§ 203}).

3) In a system of four points, if one point is fixed and the other three can move on given surfaces, or

\NFolio{MB3}{360}4) if two points can move along given lines and the remaining two can move on given surfaces.

5) In a system of five points, if one point can move along a given line and the other four can move on given surfaces.

The first two cases follow from 1), the third and fourth from 2), and the fifth from 3) of \Go{en-1.2-s240}{§ 240}.

\SecKey{1.2-s242}§ 242. If a system of \(n\) bodies connected to one another by contact, each freely movable in itself, is to have fixed relative positions, the bodies must touch at least at \(6(n-1)\) points (\Go{en-1.2-s238}{§ 238}). In general there seems to be no way to decide whether their positions really are fixed in a particular case without eliminating the \(6(n-1)\) pressures at the contacts from the \(6n\) original equations of equilibrium. For their relative positions are fixed or variable depending on whether six equations remain or more than six. Still, as long as circumstances like those noted in \Go{en-1.2-s193}{§ 193} do not arise, there are several special cases where we can determine the relative mobility without first calculating. For example, three bodies must touch at least at \(6\times 2=12\) points if they are no longer to be able to slide along one another. Indeed they are immobile relative to one another, at least in general, if the first meets the second at six points and the second likewise meets the third at six points. This no longer holds if the first touches the second at seven points and the second touches the third at five. For even if the first and second bodies are then rigidly connected, the third can slide along the second.

In general it is clear that the more evenly the \(6(n-1)\) or more contacts are distributed among the \(n\) bodies, the more reason we have to expect them to be immobile relative to one another. We can therefore in general be sure of relative immobility if, among the \(n\) bodies touching at \(6(n-1)\) or more points, every two touch at the same number of points.

If every two of \(n\) bodies touch at \(m\) points, the number of all the contacts \(=\frac{1}{2}mn(n-1)\). Hence if for this system \(\frac{1}{2}mn(n-1)=\) or \(>6(n-1)\), and therefore \(mn=\) or \(>12\), the relative positions of the bodies are fixed. \NFolio{MB3}{361}\[\begin{array}{rcccccccccccl} \text{\emph{If, then,}} & \text{\emph{among}} & 12 & \text{\emph{or}} & \text{\emph{more}} & \text{\emph{bodies}} & \text{\emph{each}} & \text{\emph{pair}} & \text{\emph{touches}} & \text{\emph{at}} & 1 & \text{\emph{point}} \\ \text{\emph{or}} & \text{-} & 6 & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & 2 & \text{\emph{points}} \\ \text{-} & \text{-} & 4 & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & 3 & \text{-} \\ \text{-} & \text{-} & 3 & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & 4 & \text{-} \\ \text{-} & \text{-} & 2 & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & \text{-} & 6 & \text{-} \end{array},\]
\emph{the bodies cannot change their positions relative to one another without losing contacts.}

\SecKey{1.2-s243}§ 243. We can reason similarly about a system of \Sp{curves} that can move in a \Sp{plane}. For equilibrium, forces acting in a plane on a system of rigidly joined points movable in that plane, or on a curve of fixed shape movable in the plane, must satisfy three equations. For a system of \(n\) curves touching at \(p\) points, we thus have \(3n\) equations containing \(p\) unknown pressures. From these \(3n\) equations we can first deduce three equations for the equilibrium of all \(n\) curves considered as rigidly joined. If besides these three there are other equations free of pressures, these are the conditions of equilibrium arising from the curves' relative mobility in the plane. There is therefore always such mobility if \(3n-p>3\) and thus \(p<3(n-1)\), that is, if the \(n\) curves touch at fewer than \(3(n-1)\) points. With \(3(n-1)\) or more contacts, on the other hand, if every two curves touch at the same number of points, then in general there is relative immobility, by reasoning similar to that in \Go{en-1.2-s242}{§ 242}. Thus if every two curves touch at \(m\) points and so the number of all contacts is \(\frac{1}{2}mn(n-1)\), there is no further relative mobility if \(\frac{1}{2}mn(n-1)=\) or \(>3(n-1)\), that is, if \(mn=\) or \(>6\). We draw the following conclusion.

\emph{If in a plane every two of six curves touch at one point, or every two of three curves touch at two points, or two curves touch at three points, then neither the six curves, nor the three, nor the two can be slid along one another in the plane while continuing to touch at as many points as they did at first. Particular shapes of the curves are exceptions.}

If, for example, one of two curves is a circle, there is still relative mobility, however many points the other curve touches it at.

\SecKey{1.2-s244}\NFolio{MB3}{362}§ 244. The method for deciding whether bodies connected to one another can move relative to one another can be particularly useful in deciding how many parts of a geometrical figure must be given to find all the others. For the parts of the figure can have a definite, and hence fixed, position relative to one another only when there are enough independent parts to determine the rest. If the number of given parts falls short of what is needed to determine the others, their relative positions too remain undetermined and can vary, at least in part.

\emph{If, then, on letting forces act on the figure and taking the given parts as fixed in size and shape, we find only six conditions of equilibrium or three, according as the figure occupies three-dimensional space or is confined to a plane, those parts suffice to determine the others.}

\SecKey{1.2-s245}§ 245. To illustrate this with some \Sp{examples}, let us first take all the edges of a polyhedron as given in length. Call their number \(k\), the number of vertices \(e\), and the number of faces \(f\). We thus imagine the polyhedron as a system of \(e\) points, \(k\) lines, and \(f\) planes, all freely movable in themselves. They are connected in such a way that each of the \(e\) points has to remain in three or more specified planes among the \(f\) planes at once, while each of the \(k\) lines has a given length and holds two of the \(e\) points, one at each end, at a fixed distance from one another. If we now let forces act on the \(e\) vertices and the whole is in equilibrium, then each vertex, each edge, and each face must be in equilibrium separately.

On each vertex there act the forces applied directly to it, the pressures of the adjacent edges, and the pressures of the faces in which it lies. The equilibrium of all these forces at each vertex is expressed by three equations, hence by \(3e\) equations at all \(e\) vertices.

The equilibrium of each edge is already expressed if we take the two pressures that each edge exerts on the two vertices at its ends to be equal and opposite.

Finally, the equilibrium of each face under the pressures it receives from the vertices on it leads \NFolio{MB3}{363}to three equations (\Go{en-1.1-s73}{§ 73}), since these pressures are normal to the face and therefore parallel to one another. For all \(f\) faces, then, equilibrium gives \(3f\) equations.

We have in all \(3e+3f\) equations, from which we still have to eliminate the pressures they contain. These are first the \(k\) pressures of as many edges, and second the \(2k\) pressures of the faces. For each face receives as many pressures as it has vertices, hence as many as it has edges. And since each edge belongs to two faces, the total number of pressures on the faces is twice the number of edges. There are thus \(3k\) pressures in all. The number of equations remaining after their elimination is consequently
\[3e+3f-3k=6\]
since by \Sp{Euler's} theorem
\[e+f-k=2.\]
Thus the parts of the system have no relative mobility, and we conclude the already familiar proposition.

\emph{If all the edges of a polyhedron are given, all its remaining parts can be determined from them.}

There are, however, special exceptions to that immobility, and hence to this proposition. A prism, for example, is an exception. For if only its edges are fixed in length, then when one base is taken as fixed, the parallel lateral edges may have any direction.

\SecKey{1.2-s246}§ 246. A polyhedron is a system of connected plane polygons in space. If we now project such a system onto a plane, or, what amounts to the same thing, construct a system of polygons in a plane in which, just as on the polyhedron, each edge always belongs to two polygons at once, then again
\[e+f-k=2.\]
Here, however, the edges alone determine all the rest only in special cases. For if we again take the edges to have fixed lengths, and the forces applied in the plane at the vertices are to be in equilibrium, we have two equations for each vertex between the forces acting on it directly and the pressures from the adjacent edges, hence \(2e\) equations altogether, if from the outset we take the two pressures that \NFolio{MB3}{364}each edge exerts on its two adjacent vertices to be equal and opposite. Eliminating the \(k\) pressures of the edges from these \(2e\) equations must then leave three equations. Hence
\[2e-k=3\]
must hold if the parts of the figure are to have no relative mobility. This also follows from the fact that in a system of \(e\) points in a plane, \(2e-3\) independent parts suffice to determine the rest\Fn{In a system of \(e\) points in space, at most \(3e-6\) parts are independent of one another, and all the rest depend on them. Though the edge lengths of a polyhedron suffice to determine all the other parts, as we just showed, in general \(3e-6=k\) does not hold. If a polyhedron has quadrilaterals, pentagons, etc., among its bounding faces as well as triangles, the conditions that the fourth vertex of each quadrilateral and the fourth and fifth vertices of each pentagon, etc., lie in the plane of the first, second, and third vertices must also be counted as given parts. The equation \(3e-6=k\), hence also the equivalent equations \(2k=3f\) and \(2e=f+4\), therefore hold only for polyhedra bounded entirely by triangles.}.

Since
\[e+f-k=2\]
we can also express the condition
\[2e-k=3\]
as
\[e=f+1\text{ and }2f=k+1\]
that is,

\emph{if in a system of connected polygons in a plane all the edges are to be independent of one another and all the remaining parts are to depend on them, the number of vertices must be one more than the number of faces. Equivalently, the number of edges must be one less than twice the number of faces.}

If the system in the plane consists of \(\gamma\) triangles, \(\delta\) quadrilaterals, \(\varepsilon\) pentagons, and so on, then the following relations clearly hold.
\[f=\gamma+\delta+\varepsilon+\ldots\text{ and }2k=3\gamma+4\delta+5\varepsilon+\ldots\]
This turns the equation \(2f=k+1\) into
\[\gamma=2+\varepsilon+2\zeta+3\eta+\ldots\]
from which we conclude that the faces of the system under the same requirement must include at least two triangles, and just two if all the remaining faces are quadrilaterals. For example, this is the case if from six points \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) we construct two triangles \(ABC\), \(DEF\) and three quadrilaterals \(ABDE\), \NFolio{MB3}{365}\(BCEF\), \(CAFD\), so that \(e=6\), \(k=9\), and \(f=5\). Two triangles \(ABC\) and \(DEF\) in a plane whose vertices are connected by three straight lines \(AD\), \(BE\), and \(CF\) of fixed length therefore have fixed positions relative to one another. More generally,

if three points of one of two figures in a plane and movable in it are connected to three points of the other by three straight lines of fixed length, this removes their relative mobility. In the case of two figures in space it took six connecting lines to do this (\Go{en-1.2-s239}{§ 239}, at the end).

Here is another example of this kind. Given two quadrilaterals \(ABCD\) and \(FGHI\) (cf. \Go{en-fig-MB3_365.64}{Fig. 64}) in a plane, join the vertices of one to those of the other by the four straight lines \(AF\), \(BG\), \(CH\), \(DI\). This gives four new quadrilaterals \(AG\), \(BH\), \(CI\), \(DF\). Together with the two original quadrilaterals, with all twelve lines assumed to have fixed lengths, they form a system that can still change, since there are no triangles. But if we add a diagonal of one of these quadrilaterals as a line of fixed length, for example the diagonal \(AC\) of the quadrilateral \(ABCD\), then this quadrilateral becomes two triangles and the figure becomes fixed. This already fixes the system of four points \(A\), \(B\), \(C\), \(D\), and if we make this system immobile, the four points \(F\), \(G\), \(H\), \(I\) also become immobile. This gives the following proposition.

\Figs{\OneFig{MB3_365.64}{64}}
\emph{If a movable quadrilateral in a plane has fixed side lengths, and its four vertices are connected to four fixed points in the plane by four lines that likewise have fixed lengths, the quadrilateral itself becomes immobile.}

That this proposition also holds for a triangle follows directly from the preceding argument. As we can easily see, it also holds for any polygon with more sides.

\SecKey{1.2-s247}§ 247. If the system under investigation contains fixed points, as we assumed in the last example, and there are at least two or three of them according as the system lies in a plane or not, the relative immobility of its parts becomes \Sp{absolute immobility}.

\NFolio{MB3}{366}In the statical investigation of absolute immobility the six equations for the equilibrium of the system as a rigid whole drop out. We have only to see whether the pressures can be eliminated from the equations for the equilibrium of the parts that were not assumed immobile outright. In the first case, where eliminating the pressures gives the conditions to be satisfied at equilibrium, mobility must still be present. In the second case, where the number of pressures is equal to or greater than that of the equations, the system is immobile.

If, for example, two bodies touch at several points and one body is immobile, we have only the six equations of equilibrium for the other body, and as many pressures as there are contacts. At six or more contacts, then, the other body becomes immobile as well.

Or suppose, as in \Go{en-1.2-s246}{§ 246}, that in a plane we have a polygon \(ABC\ldots\) with fixed side lengths and variable angles, and connect each vertex to a fixed point of the plane by a line of fixed length, \(A\) to \(A'\), \(B\) to \(B'\), and so on. If a force is applied at each vertex, equilibrium at each vertex, for example \(B\), gives two equations between the applied force and the pressures on \(B\) from the lines \(AB\), \(BC\), and \(BB'\). For the sides \(AB\), \(BC\), \(\ldots\) to be in equilibrium, the two pressures each side exerts on the vertices at its ends must be equal and opposite and therefore act along the sides themselves. Because the lines \(AA'\), \(BB'\), \(\ldots\) are in equilibrium, their pressures must likewise act along the lines themselves. Hence if the polygon has \(n\) vertices, there are \(2n\) equations in all and as many unknown pressures, namely those of the \(n\) sides and the \(n\) lines from the vertices to the fixed points. The system is therefore immobile.

If there were still mobility, \(A\), \(B\), \(\ldots\) would move in circles with centers \(A'\), \(B'\), \(\ldots\).

\emph{A polygon in a plane whose sides have fixed lengths is therefore immobile if its vertices can move along fixed circles, and generally also if they can move along fixed lines in the plane, since the elements of the lines where the vertices lie at the time can always be treated as elements of circles.}

The same follows directly from the fact that if points move along given lines so that the first stays at a fixed distance from the second, the second from the third, etc., and the next-to-last from the \NFolio{MB3}{367}last, then in general the distance from the last to the first will not also remain constant.

\Sp{Addition}. The same reason also gives the immobility of a plane polygon with an even number of sides whose lengths are fixed, if every other side, say the first, third, fifth, etc., contains a fixed point. Each of these sides can then rotate about its fixed point in the plane, though it cannot slide past it. For here too the vertices of the polygon can move along fixed lines, namely circles centered at those fixed points.

\SecKey{1.2-s248}§ 248. \emph{Much the same reasoning shows the immobility of a polygon \(ABC\ldots\) whose vertices can move along fixed straight lines \(l\), \(m\), \(n\), \(\ldots\) in a plane and whose sides have variable lengths and are required to pass through fixed points \(F\), \(G\), \(\ldots\) in the plane.}

This immobility still holds if the figure is no longer plane but the straight lines \(l\), \(m\), \(n\), \(\ldots\) form any polygon in space, and each of the points \(F\), \(G\), \(H\), \(\ldots\) lies in the plane of the two consecutive sides of the polygon \(lmn\ldots\) along which the vertices of the side of the polygon \(ABC\ldots\) through that point can move.

A special case of this is when the straight lines \(l\), \(m\), \(n\), \(\ldots\) are parallel. Imagine them vertical and, for simplicity, assume the points \(F\), \(G\), \(H\), \(\ldots\) lie in one and the same horizontal plane \(\mu\), so that they lie in the intersections of \(\mu\) with the vertical planes \(lm\), \(mn\), etc. Let the sides of the polygon \(ABC\ldots\) also coincide with these intersections initially. To prove statically that the figure is immobile in this case, let forces act on the sides of the polygon in vertical directions as well. Then there are two equations for each side of the polygon, giving \(2n\) equations in all, and the same number of vertical pressures, namely \(n\) pressures the sides receive from the fixed points, and the same number of pressures at the \(n\) vertices. The figure is therefore immobile.

\SecKey{1.2-s249}§ 249. In \Go{en-1.2-s247}{§§ 247} and \Go{en-1.2-s248}{248} we let the vertices of a polygon move along fixed straight lines and also assumed in one case that the sides of the polygon were of fixed \NFolio{MB3}{368}length, and in the other that the sides passed through fixed points.

\emph{If we now remove the fixed straight lines and impose these two conditions together, so that the sides of a polygon are of fixed length and are constrained to pass through fixed points, the polygon, if confined to a plane, is likewise immobile.}

For the equilibrium of each side we have three equations between the forces applied to it in the plane of the polygon and the three pressures it then receives, one from the fixed point it has to pass through and one at each end from the adjoining side. The first pressure, due to the fixed point, is normal to the side and unknown only in intensity. For the other two pressures, the directions are also unknown. Hence the total number of quantities due to the latter pressures is \(2n\), the number due to the former pressures is \(n\), and the number of equations is \(3n\). There is therefore immobility.

If, further, the polygon does not lie in a plane, the number of unknown quantities (intensities and angles) due to the pressures exerted by the fixed points on the sides that can move at them is clearly \(2n\), and the number due to the pressures at the vertices is \(3n\). The number of equations, however, is \(5n\), five for each side. For as we can easily show, equilibrium of forces in space acting on points that lie on a straight line depends on just five equations. The polygon is therefore immobile in this case too.

\ShortRule
\Head{\HeadMark{1.2-h1750}{Chapter Five. On Infinitesimal Mobility}Chapter Five.\NL On Infinitesimal Mobility.}
\SecKey{1.2-s250}§ 250. Take a system of connected bodies, or more generally a figure whose parts can move relative to one another when considered individually. For the individual parts we can set up equations of equilibrium between the forces applied to them and the pressures thus produced. If from these equations \NFolio{MB3}{369}we can find either no equations free of pressures or only the six or three equations needed for equilibrium of the figure as a rigid whole, then, as we saw in the fourth chapter, the figure is either entirely immobile or at least the relative positions of its parts are fixed. Even so, in every such case we can find special conditions on how the parts are disposed relative to one another under which the immobility ceases. These conditions often lead to other noteworthy properties of the figure and may therefore deserve a closer look.

To keep the investigation within bounds, we will consider only the case where the number of unknown quantities from the pressures equals the number of equations. Thus for there to be immobility, every unknown must be determinable from the equations and no equation entirely free of the unknowns can be found.

If the direction of a pressure is unknown as well as its intensity, one or two angles determining the direction in a given plane or in space also appear as unknowns. For greater uniformity, so that we deal only with unknown intensities, let us replace a pressure whose unknown direction lies in a given plane by two pressures applied at the same point as the first and acting in two arbitrarily chosen directions in that plane. And if no plane is given that contains the direction, let us imagine the pressure resolved along three arbitrary directions, so that in place of one pressure we put three acting in given directions. The number of unknowns duly remains the same.

Now suppose, as this remark allows us to say, that there are as many pressures as equations and that all but one pressure can be eliminated. Carry out this elimination. Since all the initial equations are linear in the pressures and in the forces that act directly, the equation obtained by elimination will be linear too. Denote the coefficient of the sole remaining pressure in this equation by \(\alpha\) and set it equal to zero. This leaves only forces in the equation, with no pressures. Since the forces applied to the \NFolio{MB3}{370}figure now balance one another only if this equation between those forces alone is satisfied, we conclude the following.

\emph{If the equation \(\alpha=0\) holds between the parts of the figure, the otherwise immobile figure is movable.}

\SecKey{1.2-s251}§ 251. \Sp{To examine the nature of the equation of condition} \(\alpha=0\) for mobility and of the equation then needed for equilibrium, let us suppose that there are just three pressures \(p\), \(q\), \(r\) in the system. Let the same number of equations for the equilibrium of the individual parts of the figure be
\[\EqKey{en-eq-1756-1}\left\{\begin{aligned} S+ap+bq+cr&=0, \\ S'+a'p+b'q+c'r&=0, \\ S''+a''p+b''q+c''r&=0, \end{aligned}\right. \tag{1}\]
where \(S\), \(S'\), \(S''\) represent linear functions of the forces acting on the figure and \(a\), \(b\), \(\ldots\), \(c''\) are given coefficients of the pressures. To eliminate two of the three pressures, say \(q\) and \(r\), multiply the three equations respectively by \(f\), \(g\), \(h\) and add them. To determine the ratios between \(f\), \(g\), \(h\), set
\[\EqKey{en-eq-1756-2}\EqKey{en-eq-1756-3}\text{(2)}\quad bf+b'g+b''h=0, \qquad \text{(3)}\quad cf+c'g+c''h=0.\]
This gives
\[\EqKey{en-eq-1756-4}Sf+S'g+S''h+(af+a'g+a''h)p=0, \tag{4}\]
which contains only the single pressure \(p\). If we set its coefficient equal to zero, we get
\[\EqKey{en-eq-1756-5}af+a'g+a''h=0 \tag{5}\]
and with it
\[\EqKey{en-eq-1756-6}Sf+S'g+S''h=0. \tag{6}\]
The first of these two equations is the condition \(\alpha=0\) for the mobility of the figure, and the second is the condition for equilibrium when that mobility is present. We can therefore also view the equation \(\alpha=0\) as the result of eliminating \(f\), \(g\), \(h\) from \Go{en-eq-1756-2}{(2)}, \Go{en-eq-1756-3}{(3)}, and \Go{en-eq-1756-5}{(5)}. Consequently, we must always reach the same equation \(\alpha=0\), whichever pressure is left after eliminating the rest. The same thing also follows by taking \(\alpha=0\) as the condition under which \(p\), \(q\), \(r\) can be eliminated together from the three equations \Go{en-eq-1756-1}{(1)}. We can also see it from the fact that \(\alpha\) is made up solely of the coefficients \(a\), \(b\), \(\ldots\), \(c''\) of \(p\), \(q\), \(r\). \NFolio{MB3}{371}The equation \(\alpha=0\) must therefore follow from the three equations \Go{en-eq-1756-1}{(1)} when we set the forces, hence \(S\), \(S'\), \(S''\), equal to zero in them and then eliminate the two ratios between the three pressures from \Go{en-eq-1756-1}{(1)}.

Notice, too, that splitting \Go{en-eq-1756-4}{(4)} into the two equations \Go{en-eq-1756-5}{(5)} and \Go{en-eq-1756-6}{(6)}, and thus assuming \(\alpha=0\), makes the value of \(p\) to be inferred from \Go{en-eq-1756-4}{(4)} indeterminate, and with it the values of the other two pressures \(q\) and \(r\).

Clearly the same reasoning also applies to any greater number of initial equations containing an equal number of pressures. We therefore always reach the same equation of condition for mobility and the same equation of condition to be satisfied for equilibrium in that case, whichever pressure is left when we eliminate all the others. If we mean to find just the condition for mobility, we can simplify the calculation further by leaving out from the start the terms containing the forces rather than the pressures, and eliminating the pressures, or rather their ratios, from the equations thus shortened. Finally, the pressures themselves are always indeterminate at equilibrium of the figure that has become movable.

\SecKey{1.2-s252}§ 252. When the number of pressures in the equations equals the number of equations themselves, the immobility is of such a kind that it ceases as soon as just one of the parts of the figure taken as fixed, call it \(a\), is allowed to vary. Now imagine the figure set in the motion made possible by letting \(a\) vary. Any two successive values of \(a\) will in general differ and will be equal only if \(a\) has attained a \Sp{maximum} or \Sp{minimum}. Therefore, if \(a\) is made fixed again as soon as it reaches this greatest or least value, the figure will retain some mobility, though it will be infinitesimal.

\emph{The equation of condition \(\alpha=0\), under which the otherwise immobile figure is to acquire mobility, can therefore, at least in general, express only the relation between the parts of the figure in which \(a\) has its greatest or least value and the figure can still be displaced by an infinitesimal amount.}

\NFolio{MB3}{372}The mobility of the figure at \(\alpha=0\) is therefore in general infinitesimal, and each of the parts of the figure taken as fixed, such as \(a\), has its greatest or least value under the relation \(\alpha=0\) if we allow it to vary while keeping the others constant. This shows how statics can often be used to advantage in solving geometrical problems about maxima and minima. Suppose any two variable parts of the figure depend on one another, so that whenever a value of one of the variable parts is given, the simultaneous values of the others are determined. Take the variable part whose greatest or least value is sought as fixed, and fix two or three points of the figure, according as it lies in a plane or in space, unless it already contains that many or more fixed points. The first step keeps the figure from changing, and the second from moving. Now apply forces to the figure, set up the equations for the equilibrium of its individual parts, and eliminate all but one of the pressures in them, which will always be as numerous as the equations. Setting the coefficient of the remaining pressure equal to zero then gives the condition under which the variable part attains a maximum or a minimum.

The following examples will illustrate these considerations.

\SecKey{1.2-s253}§ 253. \Sp{Problem}. \emph{To find the condition under which an angle \(C\) of a plane quadrilateral \(ABCD\)} (cf. \Go{en-fig-MB3_372.65}{Fig. 65}), \emph{whose sides have fixed lengths, attains its greatest or least value.}

\Sp{Solution}. Let the angle \(C\) be invariable, fix the vertices \(C\) and \(D\) and hence \(B\) as well, and see in what special case the vertex \(A\) can still move. For this purpose, apply a force \(P\) at \(A\) in an arbitrary direction \(AE\) in the plane of the quadrilateral. If the pressures on the vertex \(A\) from the sides \(AB\) and \(AD\) are \(b\) and \(d\), we have the following two equations for the equilibrium of \(A\). \NFolio{MB3}{373}\[P\cdot \sin DAE=b\cdot \sin BAD, \quad P\cdot \sin EAB=d\cdot \sin BAD.\]

\Figs{\OneFig{MB3_372.65}{65}}
The pressures \(b\) and \(d\) can disappear from these equations only when \(\sin BAD=0\), that is, when \(A\) lies on a straight line with \(B\) and \(D\). This, then, is the condition under which the vertex \(A\) can still move, though only infinitesimally, and under which the angle \(C\), if treated as variable, consequently reaches its greatest or least value. It is also easy to see that \(C\) is a maximum or a minimum according as \(A\) lies on the straight line \(BD\) between \(B\) and \(D\) or outside them.

Notice also that if \(\sin BAD=0\), each of the two equations of equilibrium reduces to \(P=0\). That is, if a movable point \(A\) is joined to two fixed points \(B\) and \(D\) by lines of constant length, and if \(A\) lies on a straight line with \(B\) and \(D\), the smallest force is enough to move \(A\) off the straight line \(BD\), although only by an infinitesimal amount.

\SecKey{1.2-s254}§ 254. \Sp{Problem}. \emph{The vertices of a plane quadrilateral \(ABCD\)} (cf. \Go{en-fig-MB3_373.66}{Fig. 66}) \emph{with sides of constant length and variable angles can move along fixed lines \(f\), \(g\), \(h\), \(i\) in the plane of the quadrilateral, so the quadrilateral itself is in general immovable} (\Go{en-1.2-s247}{§ 247}). \emph{Find the condition under which it can move and hence the condition under which a side of the quadrilateral attains its greatest or least value if that side is allowed to vary.}

\Sp{Solution}. Apply forces \(P\), \(Q\), \(R\), \(S\) at the vertices \(A\), \(B\), \(C\), \(D\) respectively, and call their directions \(p\), \(q\), \(r\), \(s\). Let \(T\), \(U\), \(V\), \(W\) be the pressures that the lines along which the vertices can move exert on the vertices, and \(t\), \(u\), \(v\), \(w\) their directions, which are therefore normal to the lines themselves. If we now denote the sides \(AB\), \(BC\), \(CD\), \(DA\) of the quadrilateral by \(a\), \(b\), \(c\), \(d\) respectively, the equations for equilibrium between the forces and pressures acting on the vertices are (end of \Go{en-1.2-s220}{§ 220})
\[\frac{P\cdot \sin dp+T\cdot \sin dt}{\sin da}=\frac{Q\cdot \sin bq+U\cdot \sin bu}{\sin ab}\]
or, since \(t\), \(u\), \(v\), \(w\) are normal to \(f\), \(g\), \(h\), \(i\), \NFolio{MB3}{374}\[\frac{P\cdot \sin dp+T\cdot \cos df}{\sin da}=\frac{Q\cdot \sin bq+U\cdot \cos bg}{\sin ab}\]
and likewise
\[\begin{gathered} \frac{Q\cdot \sin aq+U\cdot \cos ag}{\sin ab}=\frac{R\cdot \sin cr+V\cdot \cos ch}{\sin bc}, \\ \frac{R\cdot \sin br+V\cdot \cos bh}{\sin bc}=\frac{S\cdot \sin ds+W\cdot \cos di}{\sin cd}, \\ \frac{S\cdot \sin cs+W\cdot \cos ci}{\sin cd}=\frac{P\cdot \sin ap+T\cdot \cos af}{\sin da}. \end{gathered}\]

\Figs{\OneFig{MB3_373.66}{66}}
If we now set the forces \(P\), \(Q\), \(R\), \(S\) equal to zero in these four equations, as prescribed in \Go{en-1.2-s251}{§ 251}, and then eliminate the pressures \(T\), \(U\), \(V\), \(W\), we find
\[\frac{\cos af}{\cos ag}\cdot\frac{\cos bg}{\cos bh}\cdot\frac{\cos ch}{\cos ci}\cdot\frac{\cos di}{\cos df}=1 \tag{\emph{a}}\]
as the required condition.

\SecKey{1.2-s255}§ 255. \Sp{Additions}. \emph{a}) Draw at \(A\), \(B\), \(C\), \(D\) the four normals \(AK\), \(BL\), \(CM\), \(DN\) to \(f\), \(g\), \(h\), \(i\). Let the first meet the second at \(L\), the second the third at \(M\), the third the fourth at \(N\), and the fourth the first at \(K\) (cf. \Go{en-fig-MB3_373.66}{Fig. 66} again). Then
\[\cos af=\sin LAB, \quad \cos ag=\sin ABL,\]
so that
\[\cos af:\cos ag=BL:AL,\]
and likewise
\[\cos bg:\cos bh=CM:BM,\]
etc. The equation of condition thus becomes
\[\frac{AK}{AL}\cdot\frac{BL}{BM}\cdot\frac{CM}{CN}\cdot\frac{DN}{DK}=1.\]
\emph{That is, if we circumscribe about the quadrilateral \(ABCD\) a second quadrilateral \(KLMN\) whose sides are normal to the lines along which the vertices of the first can move, the product of the ratios in which the vertices of the first divide the sides of the second must equal unity.}

\emph{b}) The correctness of this equation is also easy to show by purely geometric means. Take points \(A'\), \(B'\), \(C'\), \(D'\) on \(f\), \(g\), \(h\), \(i\), infinitesimally close to \(A\), \(B\), \(C\), \(D\) and such that
\[\begin{gathered} \text{I.}\quad A'B'=AB, \qquad \text{II.}\quad B'C'=BC, \\ \text{III.}\quad C'D'=CD. \end{gathered}\]
\NFolio{MB3}{375}If the quadrilateral \(ABCD\) with constant side lengths is to admit an infinitesimal displacement in the quadrilateral \(fghi\), we must also have
\[\text{IV.}\quad D'A'=DA.\]
Now
\[A'B'=AB,\]
and, because \(A'AL\) and \(B'BL\) are right angles,
\[A'L=AL \text{ and } B'L=BL.\]
The angles therefore satisfy \(A'LB'=ALB\), and hence
\[ALA'=BLB'.\]
It follows that
\[AA':BB'=AL:BL.\]

Likewise, II, III, and IV give the proportions
\[\begin{aligned} BB':CC'&=BM:CM, \\ CC':DD'&=CN:DN, \\ DD':AA'&=DK:AK. \end{aligned}\]
Mobility requires all four equations I--IV to hold together, so all four proportions derived from them must hold together as well. Combining these proportions leads to the equation found in \emph{a}).

\emph{c}) The angle \(A'B'C'\) into which \(ABC\) passes when the quadrilateral is displaced is
\[A'B'C'=A'B'L+LB'M+MB'C'.\]
By \emph{b}), however, the triangles \(A'B'L\) and \(MB'C'\) are equal and similar to the triangles \(ABL\) and \(MBC\). This gives the angle
\[A'B'C'=ABL+LB'M+MBC=ABC+LB'M.\]
The angle \(ABC\) thus gains the increment \(LB'M\) on displacement and remains unchanged only if \(M\) coincides with \(L\). The same proof shows that the angle \(BCD\) remains unchanged only if \(N\) coincides with \(M\), and so on. If, therefore, the quadrilateral is to admit displacement with its angles unchanged, the four perpendiculars to \(f\), \(g\), \(h\), \(i\) drawn at \(A\), \(B\), \(C\), \(D\) must intersect in a point, which we will call \(O\). Conversely, if this condition holds, mobility always follows. This is clear at once from the formula in \emph{a}), for in this case
\[AL=AK, \quad BM=BL, \quad CN=CM, \quad DK=DN.\]
It is also clear from the fact that if the quadrilateral is rotated by an infinitesimal amount about \(O\) with its angles kept constant, the vertices \(A\), \(B\), \(\ldots\) trace normals to \(OA\), \(OB\), \(\ldots\) and thus move along \(f\), \(g\), \(\ldots\).

\NFolio{MB3}{376}\emph{d}) Results like those we have just found for a quadrilateral follow for every other polygon as well. In particular, if a triangle \(ABC\) of constant side lengths is to be movable with its vertices on the sides \(f\), \(g\), \(h\) of a fixed triangle, then, since holding the sides of a triangle constant also makes its angles invariable, the three perpendiculars drawn at \(A\), \(B\), \(C\) to \(f\), \(g\), \(h\) must meet in a point \(O\). The triangle \(ABC\) can then rotate about \(O\) by an infinitesimal amount.

In much the same way, if two curves in a plane touch at three points and are therefore immovable relative to each other (\Go{en-1.2-s243}{§ 243}), infinitesimal mobility arises in the case where the normals at the three points of contact meet at a point.

\SecKey{1.2-s256}§ 256. \emph{The problem just treated also covers the case mentioned in} \Go{en-1.2-s247}{§ 247} \emph{where the vertices of a plane polygon whose angles can vary are joined by lines of invariable length to fixed points in its plane}, for example, the vertices \(ABCD\) of the quadrilateral \(AC\) (cf. \Go{en-fig-MB3_365.64}{Fig. 64} on p. 365) to the points \(F\), \(G\), \(H\), \(I\). For \(A\), \(B\), \(C\), \(D\) can then move individually on circles with centers \(F\), \(G\), \(H\), \(I\), and the infinitesimal mobility, if it is possible at all, consists in \(A\), \(B\), \(\ldots\) moving along lines normal to the joining lines \(AF\), \(BG\), \(\ldots\). Now by \Go{en-1.2-s255}{§ 255}, \emph{a}, this mobility exists when the product of the ratios in which the sides of the polygon formed by the successive joining lines are divided at the vertices of the movable polygon lying on them equals unity.

If the joining lines, when extended, meet at a point \(O\), the polygon can rotate about \(O\) by an infinitesimal amount, and its angles remain unchanged. If, however, the fixed points themselves coincide in a single point \(O\), the polygon can be turned all the way around \(O\), and the infinitesimal mobility becomes finite.

If the vertices of a triangle are joined to three fixed points, the three joining lines must intersect in a point for the triangle still to admit an infinitesimal displacement. More generally, then, if we have two figures movable in a plane, and join three specified points of one to three specified points of the other by three straight lines of invariable length (\Go{en-1.2-s246}{§ 246}), \NFolio{MB3}{377}some infinitesimal relative mobility remains only if the three lines or their extensions meet at a point.

\SecKey{1.2-s257}§ 257. \Sp{Problem}. \emph{Four straight lines \(a\), \(b\), \(c\), \(d\)} (cf. \Go{en-fig-MB3_377.67}{Fig. 67}) \emph{of indefinite length, each constrained to meet the next and the last to meet the first, lie in a horizontal plane and can rotate respectively about the fixed points \(F\), \(G\), \(H\), \(I\) of that plane. For this system, which is in general immovable} (\Go{en-1.2-s248}{§ 248}), \emph{find the condition for mobility and the condition then needed for equilibrium.}

\Sp{Solution}. Let \(A\), \(B\), \(C\), \(D\) be the points of intersection of \(a\) and \(b\), \(b\) and \(c\), \(c\) and \(d\), \(d\) and \(a\), respectively. Since \(a\), \(b\), \(c\), \(d\) can move in vertical planes, these points move along vertical lines if the system is movable. At arbitrary points \(P\), \(Q\), \(R\), \(S\) of the lines \(a\), \(b\), \(c\), \(d\) let forces \(p\), \(q\), \(r\), \(s\) act in vertical directions. Let \(t\), \(u\), \(v\), \(w\) be the pressures exerted at \(A\), \(B\), \(C\), \(D\) on the lines \(a\), \(b\), \(c\), \(d\) by the lines \(b\), \(c\), \(d\), \(a\) (in vertical directions), so that \(-t\), \(-u\), \(-v\), \(-w\) are the pressures at \(A\), \(B\), \(C\), \(D\) exerted by \(a\), \(b\), \(c\), \(d\) on \(b\), \(c\), \(d\), \(a\). The equations for the equilibrium of the lines \(a\), \(b\), \(c\), \(d\) that move about \(F\), \(G\), \(H\), \(I\) are then
\[\begin{aligned} FP\cdot p-FD\cdot w+FA\cdot t&=0, \\ GQ\cdot q-GA\cdot t+GB\cdot u&=0, \\ HR\cdot r-HB\cdot u+HC\cdot v&=0, \\ IS\cdot s-IC\cdot v+ID\cdot w&=0. \end{aligned}\]

\Figs{\OneFig{MB3_377.67}{67}}
We eliminate the pressures \(t\), \(u\), \(v\) by substituting the value of \(t\) from the second equation in the first, then the value of \(u\) from the third equation in the resulting equation, and so on. If for brevity we also denote the moments \(FP\cdot p\), \(GQ\cdot q\), \(\ldots\) of the forces \(p\), \(q\), \(\ldots\) by \(p_1\), \(q_1\), \(r_1\), \(s_1\), we find
\[p_1-FD\cdot w+\frac{FA}{GA}\left(q_1+\frac{GB}{HB}\left(r_1+\frac{HC}{IC}\left(s_1+ID\cdot w\right)\right)\right)=0.\]

Setting the coefficient of the remaining pressure \(w=0\) in this equation gives the condition for mobility
\[\frac{FA}{GA}\cdot\frac{GB}{HB}\cdot\frac{HC}{IC}\cdot\frac{ID}{FD}=1. \tag{\emph{A}}\]
\NFolio{MB3}{378}The remaining equation
\[p_1+\frac{FA}{GA}\left(q_1+\frac{GB}{HB}\left(r_1+\frac{HC}{IC}s_1\right)\right)=0\]
or
\[f\cdot p\cdot FP+g\cdot q\cdot GQ+h\cdot r\cdot HR+i\cdot s\cdot IS=0, \tag{\emph{B}}\]
with
\[f:g=GA:FA, \quad g:h=HB:GB, \quad h:i=IC:HC,\]
is the condition then needed for equilibrium.

\SecKey{1.2-s258}§ 258. \Sp{Additions}. \emph{a}) The equation of condition for the mobility of the quadrilateral \(ABCD\) can be found more simply still. If rotating the lines \(a\), \(b\), \(c\) about \(F\), \(G\), \(H\) brings the points \(A\), \(B\), \(C\), \(D\) along the vertical lines on which they can move to \(A'\), \(B'\), \(C'\), \(D'\), then clearly
\[\begin{aligned} DD':AA'&=FD:FA, \\ AA':BB'&=GA:GB, \\ BB':CC'&=HB:HC. \end{aligned}\]

If the line \(d\), which can rotate about \(I\), is also to pass through \(C'\) and \(D'\), we must have
\[CC':DD'=IC:ID.\]

Combining this with the preceding three proportions gives the equation of condition above. --- Notice also that the new positions \(A'\), \(B'\), \(C'\), \(D'\) of \(A\), \(B\), \(C\), \(D\) fall alternately above and below the horizontal plane if, as in the figure, the fixed points \(F\), \(G\), \(H\), \(I\) on the lines \(a\), \(b\), \(c\), \(d\) lie between their points of intersection \(A\), \(B\), \(C\), \(D\) and never outside them. It is also easy to see that where mobility exists here, it is finite. Given the assumed indefinite length of the lines \(a\), \(b\), \(c\), \(d\), the points \(A\), \(B\), \(C\), \(D\) can reach any distance from the horizontal plane.

\emph{b}) The equation of condition for equilibrium can also be derived from the \Sp{principle of virtual velocities}. For if \(P'\), \(Q'\), \(R'\), \(S'\) are the positions that the points of application \(P\), \(Q\), \(R\), \(S\) of the forces \(p\), \(q\), \(r\), \(s\) take up after an infinitesimal displacement of the system, then \(PP'\), \(QQ'\), \(RR'\), \(SS'\) are vertical, so they coincide with the lines of action of \(p\), \(q\), \(r\), \(s\) and consequently in equilibrium
\[PP'\cdot p+QQ'\cdot q+RR'\cdot r+SS'\cdot s=0.\]

\NFolio{MB3}{379}Now
\[\begin{aligned} PP':AA'&=FP:FA, \\ AA':QQ'&=GA:GQ, \end{aligned}\]
so that
\[PP':QQ'=GA\cdot FP:FA\cdot GQ,\]
and so on, in agreement with what we have already found.

\emph{c}) We reach quite analogous results if three or more than four lines are joined as before and can rotate about fixed points. In particular, for three lines \(BC\), \(CA\), \(AB\) that can rotate about the points \(F\), \(G\), \(H\) respectively, the condition for mobility is
\[\frac{FB}{FC}\cdot\frac{GC}{GA}\cdot\frac{HA}{HB}=1.\]

The triangle \(ABC\), then, can move only if \(F\), \(G\), \(H\) lie on a straight line (cf. \Go{en-1.2-s232}{§ 232}, \emph{c}). And indeed, it can then rotate about the straight line \(FGH\) as an axis. The virtual velocities \(PP'\), \(QQ'\), \(RR'\) are then proportional to the distances of the points \(P\), \(Q\), \(R\) from this axis, and the equation
\[PP'\cdot p+QQ'\cdot q+RR'\cdot r=0,\]
the equation of condition for equilibrium, says, as we would expect, that the moment of the forces about the straight line around which the triangle can rotate must be zero.

\emph{d}) Like the triangle, the quadrilateral and every other polygon can rotate about a straight line as soon as the fixed points of their sides lie on it. The equation of condition shows the same thing, since the product of the ratios in which the sides of a plane polygon are cut by an arbitrary straight line always equals (negative) unity. For polygons with more than three sides, however, this mobility is only a special case, further distinguished by the fact that the polygon, which is plane to begin with, remains plane during the motion and keeps its shape when the motion is merely infinitesimal.

\emph{e}) In a certain sense the present problem and the preceding one stand in a \Sp{dual relationship}. For just as the vertices of a polygon could move along fixed straight lines there, the sides of a polygon can rotate about fixed points here. This duality of the two problems also appears in the similarity of the equations of condition (\emph{a}) and (\emph{A}). \NFolio{MB3}{380}For we get the former equation from the latter by replacing the capital letters with their corresponding lowercase letters and taking the cosines of the angles denoted by \(af\), \(ag\), \(\ldots\).

In the same way, from equation (\emph{B}) for the equilibrium of the forces \(p\), \(q\), \(\ldots\) acting at arbitrary points \(P\), \(Q\), \(\ldots\) on the lines \(a\), \(b\), \(\ldots\) and perpendicular to their plane, we can derive the equation for the equilibrium of the forces \(P\), \(Q\), \(\ldots\) acting at the points \(A\), \(B\), \(\ldots\) in arbitrary directions \(p\), \(q\), \(\ldots\) within their plane. The equation is
\[F\cdot P\cos fp+G\cdot Q\cos gq+H\cdot R\cos hr+I\cdot S\cos is=0, \tag{\emph{b}}\]
where \(F:G=\cos ga:\cos fa\), \(G:H=\cos hb:\cos gb\), \(\ldots\). The reader can easily work out the proof for themselves.

\Go{en-1.2-s259}{Section 259} contains one more consideration that applies equally to both problems, but for brevity I will pursue it only for the latter.

\SecKey{1.2-s259}§ 259. Let \(ABC\) (cf. \Go{en-fig-MB3_380.68}{Fig. 68}) be the triangle considered above, formed by the lines \(a\), \(b\), \(c\) with the fixed points \(F\), \(G\), \(H\) on \(a\), \(b\), \(c\). These points are not to lie on one straight line, so the triangle, which we can picture as horizontal, is immovable. If \(p\), \(q\), \(r\) are the forces applied at the points \(P\), \(Q\), \(R\) of \(a\), \(b\), \(c\), and \(t\), \(u\), \(v\) the pressures they produce at \(A\), \(B\), \(C\) from \(b\), \(c\), \(a\) on \(c\), \(a\), \(b\), and if we further put
\[\begin{array}{lll} \frac{FB}{FC}=f, & \frac{GC}{GA}=g, & \frac{HA}{HB}=h, \\[7pt] \frac{FP}{FC}=f', & \frac{GQ}{GA}=g', & \frac{HR}{HB}=h', \end{array}\]
we have, as in \Go{en-1.2-s257}{§ 257}, the equations
\[f'p-v+fu=0, \quad g'q-t+gv=0, \quad h'r-u+ht=0.\]
This gives
\[g'q-t+g(f'p+f(h'r+ht))=0,\]
that is,
\[\left.\begin{aligned} gf'p+g'q+fgh'r&=(1-m)t, \\ \text{where } m=fgh\text{, and likewise}& \\ hg'q+h'r+ghf'p&=(1-m)u, \\ fh'r+f'p+hfg'q&=(1-m)v. \end{aligned}\right\} \tag{M}\]

\Figs{\OneFig{MB3_380.68}{68}}
Let us now look more closely at how, according to these formulas, the forces \(p\), \(q\), \(r\) distribute the resulting pressures \NFolio{MB3}{381}\(t\), \(u\), \(v\) among \(A\), \(B\), \(C\). To focus our attention on a particular case, let us suppose that, as in the figure, the points \(F\), \(G\), \(H\) lie outside the intervals between \(B\) and \(C\), \(C\) and \(A\), \(A\) and \(B\), on the side of \(B\), \(C\), \(A\) respectively. Then \(f\), \(g\), \(h\) and hence \(m\) lie between \(0\) and \(1\), so \(f\), \(g\), \(h\) and \(1-m\) are positive. Let us also suppose that the points \(P\), \(Q\), \(R\) lie on the same side of \(F\), \(G\), \(H\) as \(B\) and \(C\), \(C\) and \(A\), \(A\) and \(B\) respectively, so that \(f'\), \(g'\), \(h'\) are positive. Finally, let us take the forces \(p\), \(q\), \(r\) to have the same sign and thus to be directed the same way, say from above downward. By equations (M), the pressures \(t\), \(u\), \(v\) will then also be directed downward.

For this case the lines \(a\), \(b\), \(c\) are drawn in \Go{en-fig-MB3_380.68}{Fig. 68} as rods crossing over one another at \(A\), \(B\), \(C\) in such a way that the downward pressures \(t\), \(u\), \(v\) cause them to press against one another there without tending to separate. We therefore need not assume that they are inseparably joined (\Go{en-1.2-s189}{§ 189}).

First let \(p=0\), \(r=0\), \(g'=1\), so that a force equal to \(q\) acts only on the rod \(b\) at the point \(A\). Equations (M) then become
\[q=(1-m)t, \quad hq=(1-m)u, \quad hfq=(1-m)v,\]
so \(t>q\). This difference between the pressure \(t\) and the force \(q\) seems to involve a contradiction. For one would think that if a force \(q\) acts at the point \(A\) of the rod \(b\) and nowhere else on the system, the resulting pressure at \(A\) from \(b\) on \(c\), and the pressure exerted back by \(c\) on \(b\), would have to be as great as \(q\) itself. This conclusion would indeed be right if the rods \(b\) and \(c\) were joined only at \(A\). But they are also joined by the rod \(a\), which touches \(b\) and \(c\) at \(C\) and \(B\). The pressure \(t'\) first produced at \(A\) by \(b\) on \(c\), which must accordingly be set equal to \(q\), therefore produces at \(B\) a pressure \(u'\) from \(c\) on \(a\). This in turn produces at \(C\) a pressure \(v'\) from \(a\) on \(b\), which produces at \(A\) a new pressure \(t''\) from \(b\) on \(c\), and so it goes around without end. The actual pressures \(t\), \(u\), \(v\) at \(A\), \(B\), \(C\) will then be the sums of those partial pressures at the same points.

The agreement between the total values for \(t\), \(u\), \(v\) that follow from this picture and those found above bears it out. In fact we have \NFolio{MB3}{382}\[\begin{gathered} \begin{array}{lll} u'=ht', & v'=fu', & t''=gv', \\ u''=ht'', & v''=fu'', & t'''=gv'', \\ u'''=ht''', & v'''=fu''', & t''''=gv''', \end{array} \\ \text{etc.} \end{gathered},\]
and consequently
\[\begin{gathered} t''=fght'=mt', \quad t'''=mt''=m^{2}t', \quad t''''=m^{3}t', \quad \text{etc.} \\ \begin{aligned} t&=t'+t''+t'''+\ldots=t'(1+m+m^{2}+\ldots)=\frac{t'}{1-m}, \\ u&=u'+u''+u'''+\ldots=h(t'+t''+t'''+\ldots)=ht, \\ v&=v'+v''+v'''+\ldots=f(u'+u''+u'''+\ldots)=fht, \end{aligned} \end{gathered}.\]
If, in accordance with what we observed above, we now set \(t'=q\), we get
\[t=\frac{q}{1-m}, \quad u=\frac{hq}{1-m}, \quad v=\frac{fhq}{1-m},\]
the values of the pressures found above.

If, for example, we take \(A\), \(B\), \(C\) as the midpoints of \(HB\), \(FC\), \(GA\) and press on \(b\) at \(A\) with a force equal to \(1\), then the pressure from \(b\) on \(c\) is initially also \(1\). The resulting pressure from \(c\) on \(a\) is \(\frac{1}{2}\), that from \(a\) on \(b\) is \(\frac{1}{4}\), the new pressure thus produced from \(b\) on \(c\) is \(\frac{1}{8}\), that from \(c\) on \(a\) is \(\frac{1}{16}\), and so on. The total pressure from \(b\) on \(c\) is thus \(1+\frac{1}{8}+\frac{1}{64}+\ldots=\frac{8}{7}\), which is \(\frac{1}{7}\) greater than the direct pressure on \(c\). The total pressure from \(c\) on \(a\) is half the preceding one and hence \(\frac{4}{7}\), and that from \(a\) on \(b\) is again half that from \(c\) on \(a\), hence \(\frac{2}{7}\).

If the force \(q\) is applied at any other point \(Q\) of the rod \(b\) than \(A\) itself, it is equivalent to a force \(\frac{GQ}{GA}q=g'q\) whose point of application is \(A\). The pressures are then the earlier values \(\frac{q}{1-m}\), etc., each multiplied by \(g'\). We find the pressures at \(A\), \(B\), \(C\) in a similar way when a force \(p\) acts on a point \(P\) of the rod \(a\) or a force \(r\) acts on a point \(R\) of the rod \(c\). If, therefore, forces act on all three rods at once, we have only to add the pressures from each force separately at each of the points \(A\), \(B\), \(C\) to find the total pressure there, bringing us back to equations (M).

Anyone can see how to reason similarly for quadrilaterals, pentagons, etc.

\SecKey{1.2-s260}\NFolio{MB3}{383}§ 260. \Sp{Problem}. \emph{Three straight lines \(a\), \(b\), \(c\) of indefinite length lie in a plane and can slide past three fixed points \(F\), \(G\), \(H\) (cf. Fig.} 62 \emph{on p.} 346), \emph{but their mutual intersections \(A\), \(B\), \(C\) can move only along the sides \(l\), \(m\), \(n\) of the fixed triangle \(LMN\). Find the condition under which this system, which is in general immovable} (\Go{en-1.2-s248}{§ 248}), \emph{acquires infinitesimal mobility.}

\Sp{Solution}. The required condition is evidently the same as the one under which the sides of the triangle \(ABC\) turn about the points \(F\), \(G\), \(H\) while its vertices move along curves whose tangents are \(l\), \(m\), \(n\). But by \Go{en-1.2-s232}{§ 232} C), that condition, and hence the former one as well, consists in the equation
\[\frac{BF}{FC}\cdot\frac{CG}{GA}\cdot\frac{AH}{HB}=\frac{MA}{AN}\cdot\frac{NB}{BL}\cdot\frac{LC}{CM}.\]

\SecKey{1.2-s261}§ 261. \Sp{Problem}. \emph{We have a quadrilateral \(ABCD\) movable in a plane} (cf. \Go{en-fig-MB3_383.69}{Fig. 69}) \emph{with constant side lengths and variable angles. Two points \(F\) and \(H\) on two opposite sides \(AB\) and \(CD\) are fixed, so the quadrilateral itself is in general immovable} (\Go{en-1.2-s247}{§ 247}, \emph{Addition}). \emph{Determine the position of the points \(F\) and \(H\) so that the quadrilateral retains infinitesimal mobility.}

\Sp{Solution}. Let forces act on arbitrary points of the side \(AB\), with moment about \(F\) equal to \(p_1\). Similarly, apply forces somewhere on \(CD\) and let their moment about \(H\) be \(r_1\). Let \(t\) and \(-t\) be the resulting pressures that the side \(DA\) exerts at \(D\) and \(A\) on the sides \(CD\) and \(AB\). They are equal and opposite along the line \(DA\). Likewise, let the pressures from \(BC\) on the ends \(B\) and \(C\) of \(AB\) and \(CD\) be \(v\) and \(-v\). Then for equilibrium we have
\[\begin{aligned} \text{of side }AB:p_1-FA\cdot t\cdot \sin A+FB\cdot v\cdot \sin B&=0, \\ \text{of side }CD:r_1-HC\cdot v\cdot \sin C+HD\cdot t\cdot \sin D&=0. \end{aligned}\]

\Figs{\OneFig{MB3_383.69}{69}}
From these two equations, which express equilibrium of the whole system, eliminate one of \NFolio{MB3}{384}the two pressures \(t\) and \(v\) and set the coefficient of the other to zero. Or set \(p_1\) and \(r_1\) to zero and then eliminate the ratio \(t:v\). The result is
\[FA\cdot HC\cdot \sin A\cdot \sin C=FB\cdot HD\cdot \sin B\cdot \sin D,\]
the required condition for mobility.

\SecKey{1.2-s262}§ 262. \Sp{Additions}. \emph{a}) The condition we found can be expressed much more simply. For if \(DA\) cuts \(FH\) at \(K\) and \(BC\) cuts it at \(L\), then
\[\begin{array}{ll} FA\cdot \sin A=FK\cdot \sin K, & FB\cdot \sin B=FL\cdot \sin L, \\ HC\cdot \sin C=HL\cdot \sin L, & HD\cdot \sin D=HK\cdot \sin K. \end{array}\]
The equation of condition thus becomes
\[FK\cdot HL=FL\cdot HK,\]
so
\[FK:HK=FL:HL.\]
The points \(K\) and \(L\) must therefore coincide. In other words, the two sides \(DA\), \(BC\) and the straight line \(FH\) through the two fixed points must intersect at one point \(K\).

\emph{b}) That the quadrilateral can move by an infinitesimal amount only under this condition can also be deduced from the theorem proved in \Go{en-1.2-s228}{§ 228}, \emph{b}. It says that if we fix \(C\) and \(D\) in place of \(F\) and \(H\), then, on an infinitesimal displacement of the quadrilateral, every point \(F\) of the side \(AB\) traces a line element normal to the straight line drawn from \(F\) to the intersection \(K\) of the other two sides. For if the quadrilateral can move about \(F\) and \(H\), then, if \(F\) is released, it must also be able to move with \(C\) and \(D\) fixed in such a way that the length of \(HF\) stays unchanged. So \(F\) must trace an element normal to \(HF\), and since by the theorem cited this element is normal to \(FK\) as well, \(H\), \(F\) and \(K\) must lie on a straight line.

\emph{c}) The quadrilateral \(ABCD\) with the two points \(F\), \(H\) on the sides \(AB\), \(CD\) is completely determined and can be constructed if the lengths of the seven lines \(AB\), \(BC\), \(CD\), \(DA\), \(AF\), \(DH\), \(FH\) are given. If only six of these lengths are given, and we use them to construct the quadrilateral so that \(DA\), \(BC\), \(FH\) intersect at a point, the seventh length, left undetermined, has its greatest or least value (\Go{en-1.2-s252}{§ 252}). This leads us to the following two theorems.

1) \emph{In a quadrilateral \(FBCH\) with constant side lengths and variable angles, the distance \(AD\) between two given \NFolio{MB3}{385}points \(A\) and \(D\) on two opposite sides \(FB\) and \(CH\) is a maximum or a minimum if the straight line \(AD\) passes through the intersection \(K\) of the other pair of opposite sides \(BC\) and \(HF\).}

2) \emph{Let a quadrilateral \(FBCH\) have constant side lengths and variable angles, and let a point \(D\) on the side \(CH\) move as the angles vary so that its distance \(AD\) from a specified point \(A\) on the opposite side \(FB\) stays invariable. Then \(HD\), as well as \(CD\), is a maximum or a minimum if \(AD\), \(BC\), and \(HF\) meet at a point.}

\SecKey{1.2-s263}§ 263. For the quadrilateral \(ABCD\), movable about \(F\) and \(H\), let us now also examine the condition for equilibrium.

1) If forces act on \(AB\) and \(CD\) and their moments about the points \(F\) and \(H\) are \(p_1\) and \(r_1\), then by \Go{en-1.2-s261}{§ 261}, when the quadrilateral is movable, equilibrium requires that
\[p_1\cdot HD\cdot \sin D+r_1\cdot FA\cdot \sin A=0,\]
or more briefly that
\[p_1\cdot HK+r_1\cdot FK=0.\]

To begin with, it follows that if one of the two moments \(p_1\) and \(r_1\) is zero, the other must also be zero. If, then, no force at all acts on one of the two lines \(AB\) and \(CD\), say \(CD\), the moment of the forces applied to \(AB\) about the fixed point \(F\) of \(AB\) must be zero. This is clear already from the fact that the rest of the system does not hinder the infinitesimal motion of \(AB\) about \(F\). Consequently, if forces act only on \(AB\), they are in equilibrium under the same conditions as if the other sides of the quadrilateral were absent.

Conversely, this simple observation makes it very easy to derive the condition for mobility of the quadrilateral. For if it is movable and two forces \(p\) and \(p'\) in equilibrium are applied to \(AB\) at \(A\) and \(B\) in the directions \(AD\) and \(BC\), they must be in the ratio of the perpendiculars dropped from \(F\) to \(BC\) and \(AD\), that is, \(FB\cdot \sin B\) to \(FA\cdot \sin A\). The forces \(p\) and \(p'\) will still be in equilibrium if we apply them in the same directions \(AD\) and \(BC\) at \(D\) and \(C\). Since for the same reason as before they must then be in the ratio of \(HC\cdot \sin C\) to \(HD\cdot \sin D\), we must have \NFolio{MB3}{386}\[FB\cdot \sin B:FA\cdot \sin A=HC\cdot \sin C:HD\cdot \sin D,\]
which gives the equation found at the end of \Go{en-1.2-s261}{§ 261}.

2) Suppose a force \(q\) is applied on one of the two sides \(DA\) and \(BC\) of the quadrilateral, say \(BC\), at an arbitrary point \(Q\) in the direction \(QT\). To determine its effect, resolve it into two forces \(q'\) and \(q''\) along \(BC\) and \(QO\), where \(O\) is the intersection of \(AB\) with \(CD\). The force \(q''\) along \(QO\) can in turn be resolved into two others acting on \(B\) and \(C\) along \(BO\) and \(CO\). It therefore has no effect, since the fixed points \(F\) and \(H\) lie on \(BO\) and \(CO\). The force \(q\) directed along \(QT\) is consequently equivalent to the force \(q'=q\frac{\sin TQO}{\sin CQO}\) directed along \(BC\).

3) In the special case where \(AB\) and \(CD\) are parallel, \(QO\) also becomes parallel to \(AB\), and hence \(q'=q\cdot \sin(AB^{\wedge}q):\sin B\). The intensity of \(q'\) then depends only on the intensity of \(q\) and the angle \(AB^{\wedge}q\). That is, a force \(q\) applied to \(BC\) at the point \(Q\) has the same effect if it is transferred parallel to its direction to any other point of \(BC\).

This also follows directly from the theory of couples. For if two forces \(q\) and \(q_1\) that make up a couple act on two points of the side \(BC\), or more generally on two points in the plane of the quadrilateral rigidly attached to that side, we can replace the couple by a second one whose moment equals that of the first and whose forces, applied at \(B\) and \(C\), lie along the parallels \(AB\) and \(CD\). But the latter couple has no effect, because \(AB\) and \(CD\) contain the fixed points \(F\) and \(H\). The former couple, therefore, cannot produce any motion either, and so \(q\) is equivalent to \(-q_1\).

The same proof shows that two parallel forces whose points of application are rigidly attached to \(AD\) have equal effects. --- Thus for forces whose points of application are rigidly attached partly to \(BC\) and partly to \(AD\) to be in equilibrium, all that is required is that their combined moment about \(F\) be zero after the first group is transferred to \(B\) and the second to \(A\), each parallel to its direction.

4) If \(AB\) is parallel to \(CD\) and \(BC\) is also parallel to \(DA\), the quadrilateral becomes a parallelogram and can move if the line through the fixed points is likewise parallel to \(BC\) and \(DA\). This mobility \NFolio{MB3}{387}is now finite, because after an infinitesimal rotation about \(F\) and \(H\) the quadrilaterals \(AC\), \(AH\), and \(FC\) are still parallelograms, so the rotation leaves the condition for mobility intact.

Two forces acting on \(A\) and \(B\) along \(AD\) and \(BC\), and thus also two forces parallel to them acting on two points rigidly attached to \(AD\) and \(BC\), are in equilibrium in this case if they are in the ratio of \(BF\) to \(FA\). So if we set \(FH\), and with it the sides \(DA\) and \(BC\), vertically, fasten horizontal arms to those sides at any points \(S\) and \(Q\), and hang from them two weights proportional to \(BF\) and \(FA\) respectively, the weights balance and can be slid back and forth along the arms without disturbing equilibrium (cf. \Go{en-fig-MB3_387.70}{Fig. 70}). This arrangement is called the \Sp{Roberval balance}, after its inventor \Sp{Roberval}, a seventeenth-century French mathematician. Once two weights on it are in equilibrium, they stay that way at any distances from the fixed points, whereas equilibrium in an ordinary balance occurs only if the weights are inversely proportional to their distances from the pivot. This is why the machine has been put forward as a \Sp{statical paradox}.

\Figs{\OneFig{MB3_387.70}{70}}
The simplest way to explain the law of equilibrium here is through the principle of virtual velocities. For as the parallelogram \(AC\) rotates about \(F\) and \(H\), any point rigidly attached to the side \(AD\) or \(BC\) traces a path equal and parallel to the path of \(A\) or \(B\), respectively. If the equation of virtual velocities holds for two forces applied at \(A\) and \(B\), it therefore also holds if the forces are transferred, parallel to their original directions, to arbitrary other points whose position relative to \(AD\) and \(BC\) is invariable.

\SecKey{1.2-s264}§ 264. \Sp{Problem}. \emph{Find the condition for infinitesimal mobility of a plane hexagon with constant side lengths and variable angles, in which every other side contains a fixed point.}

\NFolio{MB3}{388}\Sp{Solution}. Let \(ABCDEF\) (cf. \Go{en-fig-MB3_388.71}{Fig. 71}) be the hexagon. Fix the points \(G\), \(H\), \(I\) on the sides \(AB\), \(CD\), \(EF\), so that the hexagon itself is in general immovable (\Go{en-1.2-s247}{§ 247}, Addition). Apply forces in the plane at arbitrary other points of those three sides. Let their moments about \(G\), \(H\), \(I\) be \(p_1\), \(q_1\), \(r_1\), so that \(p_1\) is the moment about \(G\) of the forces acting on \(AB\), and so on. Let the pressures that the intervening sides \(BC\), \(DE\), \(FA\) exert at their endpoints on the former sides be \(t\), \(u\), \(v\) at \(B\), \(D\), \(F\), and hence \(-t\), \(-u\), \(-v\) at \(C\), \(E\), \(A\). The equations for the equilibrium of the sides \(AB\), \(CD\), \(EF\) are then
\[\begin{aligned} p_1-v\cdot GA\cdot \sin A+t\cdot GB\cdot \sin B&=0, \\ q_1-t\cdot HC\cdot \sin C+u\cdot HD\cdot \sin D&=0, \\ r_1-u\cdot IE\cdot \sin E+v\cdot IF\cdot \sin F&=0. \end{aligned}\]
If we set \(p_1\), \(q_1\), \(r_1\) to zero and then eliminate the two ratios between \(t\), \(u\), \(v\), we at once find the required condition for mobility
\[\frac{GA}{GB}\cdot\frac{HC}{HD}\cdot\frac{IE}{IF}=\frac{\sin B}{\sin A}\cdot\frac{\sin D}{\sin C}\cdot\frac{\sin F}{\sin E}.\]

\Figs{\OneFig{MB3_388.71}{71}}
\SecKey{1.2-s265}§ 265. \Sp{Additions}. \emph{a}) If we remove the side \(FA\), the figure becomes fully movable, and the equation we found now gives the condition under which the distance between the points \(F\) and \(A\) is greatest or least. If we put back the line \(FA\) of constant length, allowing its endpoint \(A\) to move along the line \(BG\) instead of keeping it fixed to that line at \(A\), the figure once again acquires mobility, and the line \(AG\), as well as \(AB\), becomes a \Sp{maximum} or \Sp{minimum} under the same equation of condition.

\emph{b}) If \(K\), \(L\), \(M\) are the mutual intersections of \(AB\), \(CD\), \(EF\), we have
\[\frac{\sin F}{\sin A}=\frac{AK}{FK}, \quad \frac{\sin B}{\sin C}=\frac{CL}{BL}, \quad \frac{\sin D}{\sin E}=\frac{EM}{DM}.\]
\NFolio{MB3}{389}With these we can write the equation of condition as
\[\frac{KA}{AG}\cdot\frac{GB}{BL}\cdot\frac{LC}{CH}\cdot\frac{HD}{DM}\cdot\frac{ME}{EI}\cdot\frac{IF}{FK}=1.\]

If, then, we determine three points \(G_1\), \(H_1\), \(I_1\) on \(AB\), \(CD\), \(EF\), of which \(G_1\) forms what is called a geometric involution with \(K\), \(A\), \(G\), \(B\), \(L\); \(H_1\) with \(L\), \(C\), \(H\), \(D\), \(M\); and \(I_1\) with \(M\), \(E\), \(I\), \(F\), \(K\), that is, if we place them so that
\[\begin{gathered} \frac{KA}{AG}\cdot\frac{GB}{BL}\cdot\frac{LG_1}{G_1K}=-1, \quad \frac{LC}{CH}\cdot\frac{HD}{DM}\cdot\frac{MH_1}{H_1L}=-1, \\ \frac{ME}{EI}\cdot\frac{IF}{FK}\cdot\frac{KI_1}{I_1M}=-1, \end{gathered}\]
the equation of condition reduces to
\[\frac{KG_1}{G_1L}\cdot\frac{LH_1}{H_1M}\cdot\frac{MI_1}{I_1K}=-1\]
and thus shows that \(G_1\), \(H_1\), \(I_1\) must lie on a straight line\Fn{The three points \(G_1\), \(H_1\), \(I_1\) can be found by the following construction. Let \(N\) and \(O\) be the intersections of \(BC\) with \(FA\) and \(FG\), and \(P\) the intersection of \(EF\) with \(LO\). Then \(G_1\) is the intersection of \(AB\) with \(NP\). For the sides of the triangle \(OPF\) cut \(AB\) at \(K\), \(G\), \(L\), and the three straight lines from \(N\) to its three vertices \(O\), \(P\), \(F\) meet \(AB\) at \(B\), \(G_1\), \(A\) (Baryc. Calcul, \GoV{I}{en-1.3-s291}{§ 291}, p. 380 of the first volume of the present edition). The points \(H_1\) and \(I_1\) can be found in much the same way. \NPar Conversely, given \(G_1\) we can determine the point \(G\) by drawing the straight lines \(G_1NP\), \(POL\), and \(OGF\). If, therefore, any two of the three fixed points \(G\), \(H\), \(I\) are given, say \(H\) and \(I\), and we are to determine the third so that the hexagon can move, use \(H\) and \(I\) to determine the points \(H_1\) and \(I_1\), join these by a straight line cutting \(AB\) at \(G_1\), and use \(G_1\) to find the point \(G\).}.

\SecKey{1.2-s266}§ 266. \Sp{Problem}. \(ABCD\) (cf. \Go{en-fig-MB3_389.72_a}{Fig. 72}, \emph{a}) \emph{is a quadrilateral movable in a plane with constant side lengths and variable angles. The sides \(AB\), \(BC\), \(CD\), \(DA\) are constrained to meet four fixed points \(F\), \(G\), \(H\), \(I\) in the plane, respectively, so that each side can both rotate about and slide past its corresponding point. This makes the quadrilateral itself in general immovable} (\Go{en-1.2-s249}{§ 249}). \emph{Find the condition under which it can undergo an infinitesimal motion.}

\Figs{\OneFig{MB3_389.72_a}{72, a}}
\Sp{Solution}. Let \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) be the angles made with an arbitrary fixed axis in the plane by the sides \NFolio{MB3}{390}\(AB\), \(BC\), \(CD\), \(DA\), taken in the directions indicated by their letters. Apply forces \(p\), \(q\), \(r\), \(s\) in the plane to the four vertices \(A\), \(B\), \(C\), \(D\), respectively. The sides \(AB\), \(BC\), \(CD\), \(DA\) then experience pressures at \(F\), \(G\), \(H\), \(I\) from the fixed points there, normal to the sides themselves and hence making the angles \(90^{\circ}+\alpha\), \(90^{\circ}+\beta\), \(90^{\circ}+\gamma\), \(90^{\circ}+\delta\) with the fixed axis. Denote these pressures by \(2t\), \(2u\), \(2v\), \(2w\), respectively, taking the pressure \(2t\) as positive if its direction is indeed given by \(90^{\circ}+\alpha\), negative if it is the opposite direction, and so on.

Equilibrium persists if we remove the fixed points \(F\), \(G\), \(\ldots\) and instead apply forces equal to the pressures \(2t\), \(2u\), \(\ldots\) in the directions \(90^{\circ}+\alpha\), \(90^{\circ}+\beta\), \(\ldots\) at the same places \(F\), \(G\), \(\ldots\) on the sides. It still persists if we resolve each of these forces into two parallel to it, acting on the endpoints of its side. We therefore resolve \(2t\) into the two parallel forces at \(A\) and \(B\)
\[\frac{FB}{AB}\cdot 2t=(1+a)t \text{ and } \frac{AF}{AB}\cdot 2t=(1-a)t.\]
Here we set
\[\frac{FB}{AB}=\frac{1}{2}(1+a), \text{ consequently } \frac{AF}{AB}=\frac{1}{2}(1-a),\]
so that
\[\frac{FB-AF}{AB}=a.\]
If we likewise put
\[\frac{GC-BG}{BC}=b, \quad \frac{HD-CH}{CD}=c, \quad \frac{IA-DI}{DA}=d,\]
the force \(2u\) is equivalent to the two forces \((1+b)u\) and \((1-b)u\) parallel to it at \(B\) and \(C\), and so on.

We now have a quadrilateral whose vertices alone are subject to forces. The forces \(p\), \((1-d)w\), \((1+a)t\) act on \(A\), the forces \(q\), \((1-a)t\), \((1+b)u\) act on \(B\), and so on. We must now derive the equations for equilibrium of this system. But since we seek only the condition for infinitesimal mobility, we can omit the original forces \(p\), \(q\), \(r\), \(s\) from these equations and take only the forces \((1-d)w\) and \((1+a)t\) to act at \(A\) in the directions \(90^{\circ}+\delta\) and \(90^{\circ}+\alpha\), only \((1-a)t\) and \((1+b)u\) to act at \(B\) in the directions \(90^{\circ}+\alpha\) and \(90^{\circ}+\beta\), and so on. Eliminating \NFolio{MB3}{391}\(t\), \(u\), \(v\), \(w\) from the equations for equilibrium of these forces will then lead us to the required condition. The equations themselves are, by the end of \Go{en-1.2-s220}{§ 220},
\[\begin{gathered} \left((1-d)w\sin(90^{\circ}+\delta-\delta)+(1+a)t\sin(90^{\circ}+\alpha-\delta)\right)\sin(\beta-\alpha) \\ = \\ \left((1-a)t\sin(90^{\circ}+\alpha-\beta)+(1+b)u\sin(90^{\circ}+\beta-\beta)\right)\sin(\alpha-\delta). \end{gathered}\]

\Center{d. i.}
\begingroup\predisplaypenalty=10000\noindent \[\EqKey{en-eq-1841-1}\begin{gathered} t[\sin(\beta-2\alpha+\delta)+a\sin(\beta-\delta)] \\ =(1+b)u\sin(\alpha-\delta)-(1-d)w\sin(\beta-\alpha), \end{gathered} \tag{1}\]
is accompanied by three more equations that follow at once from \Go{en-eq-1841-1}{(1)} by suitably interchanging the letters, namely
\[\EqKey{en-eq-1841-2}\begin{gathered} u[\sin(\gamma-2\beta+\alpha)+b\sin(\gamma-\alpha)] \\ =(1+c)v\sin(\beta-\alpha)-(1-a)t\sin(\gamma-\beta), \end{gathered} \tag{2}\]
and so on. In place of the third and fourth equations, however, we will use the two much simpler equations expressing that the eight forces \((1\pm a)t\), \((1\pm b)u\), etc., when brought to one and the same point parallel to their directions \(90^{\circ}+\alpha\), \(90^{\circ}+\beta\), etc., balance one another, although strictly speaking they balance the forces \(p\), \(q\), \(r\), \(s\). These two equations, which must also follow from those four equations by suitable combination, are
\[\begin{aligned} t\sin\alpha+u\sin\beta+v\sin\gamma+w\sin\delta&=0, \\ t\cos\alpha+u\cos\beta+v\cos\gamma+w\cos\delta&=0. \end{aligned}\]
Eliminating \(w\) in one case and \(v\) in the other, we can write them as
\[\EqKey{en-eq-1841-3}\EqKey{en-eq-1841-4}\begin{aligned} \text{(3)}\quad v\sin(\delta-\gamma)&=t\sin(\alpha-\delta)+u\sin(\beta-\delta), \\ \text{(4)}\quad w\sin(\delta-\gamma)&=t\sin(\gamma-\alpha)+u\sin(\gamma-\beta). \end{aligned}\]\par\endgroup

All that remains now is to eliminate the three ratios between \(t\), \(u\), \(v\), \(w\) from \Go{en-eq-1841-1}{(1)}, \Go{en-eq-1841-2}{(2)}, \Go{en-eq-1841-3}{(3)}, \Go{en-eq-1841-4}{(4)}. Substituting the values of \(w\) and \(v\) from \Go{en-eq-1841-4}{(4)} and \Go{en-eq-1841-3}{(3)} in \Go{en-eq-1841-1}{(1)} and \Go{en-eq-1841-2}{(2)} turns the latter two equations into
\[\EqKey{en-eq-1842-5}\EqKey{en-eq-1842-6}\text{(5)}\quad Tt+Uu=0, \qquad \text{(6)}\quad T't+U'u=0,\]
where
\[\begin{gathered} T=[\sin(\beta-2\alpha+\delta)+a\sin(\beta-\delta)]\sin(\delta-\gamma) \\ +(1-d)\sin(\gamma-\alpha)\sin(\beta-\alpha), \\ U=-(1+b)\sin(\alpha-\delta)\sin(\delta-\gamma)+(1-d)\sin(\gamma-\beta)\sin(\beta-\alpha), \\ T'=-(1+c)\sin(\alpha-\delta)\sin(\beta-\alpha)+(1-a)\sin(\gamma-\beta)\sin(\delta-\gamma), \\ U'=[\sin(\gamma-2\beta+\alpha)+b\sin(\gamma-\alpha)]\sin(\delta-\gamma) \\ -(1+c)\sin(\beta-\delta)\sin(\beta-\alpha). \end{gathered}\]
\NFolio{MB3}{392}But by the familiar formula
\[\EqKey{en-eq-1842-S}\sin f\sin(g-h)+\sin g\sin(h-f)=\sin h\sin(g-f) \tag{*}\]
we have
\[\begin{aligned} &\sin(\gamma-\alpha)\sin(\beta-\alpha)+\sin(\beta-2\alpha+\delta)\sin(\delta-\gamma) \\ &\quad=\sin(\delta-\alpha)\sin(\beta-\alpha+\delta-\gamma), \\ &\sin(\gamma-\beta)\sin(\beta-\alpha)+\sin(\gamma-\delta)\sin(\alpha-\delta) \\ &\quad=\sin(\alpha-\delta+\gamma-\beta)\sin(\beta-\delta), \\ &\sin(\delta-\gamma)\sin(\gamma-\beta)+\sin(\delta-\alpha)\sin(\beta-\alpha) \\ &\quad=\sin(\beta-\alpha+\delta-\gamma)\sin(\gamma-\alpha), \\ &\sin(\delta-\gamma)\sin(\gamma-2\beta+\alpha)+\sin(\delta-\beta)\sin(\beta-\alpha) \\ &\quad=\sin(\beta-\alpha+\delta-\gamma)\sin(\gamma-\beta). \end{aligned}\]

If for brevity we put
\[\begin{aligned} &\sin(\alpha-\beta)=A, \quad \sin(\beta-\gamma)=B, \quad \sin(\gamma-\delta)=C, \quad \sin(\delta-\alpha)=D, \\ &\sin(\alpha-\gamma)=F, \quad \sin(\beta-\delta)=G, \quad \sin(\alpha-\beta+\gamma-\delta)=M, \end{aligned}\]
we therefore have
\[\begin{aligned} T&=-MD-aCG-dAF, \\ U&=MG-bCD-dAB, \\ T'&=MF-aBC-cAD, \\ U'&=MB+bCF+cAG. \end{aligned}\]
Eliminating the ratio \(t:u\) from \Go{en-eq-1842-5}{(5)} and \Go{en-eq-1842-6}{(6)} now gives
\[\EqKey{en-eq-1843-7}T'U-TU'=0. \tag{7}\]

But the values of \(T\), \(U\), \(T'\), \(U'\) just established give
\[\begin{gathered} T'U-TU'=(M^{2}+ab\cdot C^{2}+cd\cdot A^{2})(FG+BD) \\ +(ac\cdot G^{2}+ad\cdot B^{2}+bc\cdot D^{2}+bd\cdot F^{2})AC, \end{gathered}\]
and since, as we readily find with the aid of formula \Go{en-eq-1842-S}{(*)},
\[FG+BD=CA,\]
equation \Go{en-eq-1843-7}{(7)} reduces to
\[0=M^{2}+cd\cdot A^{2}+ad\cdot B^{2}+ab\cdot C^{2}+bc\cdot D^{2}+bd\cdot F^{2}+ac\cdot G^{2}.\]

If we divide further by \(abcd\) and substitute for \(M\), \(A\), \(B\), \(\ldots\) the sines they denote, we find the following equation, remarkable indeed for its form,
\[\begin{gathered} 0=\frac{\sin(\alpha-\beta+\gamma-\delta)^{2}}{abcd}+\frac{\sin(\alpha-\beta)^{2}}{ab}+\frac{\sin(\beta-\gamma)^{2}}{bc}+\frac{\sin(\gamma-\delta)^{2}}{cd} \\ +\frac{\sin(\delta-\alpha)^{2}}{da}+\frac{\sin(\alpha-\gamma)^{2}}{ac}+\frac{\sin(\beta-\delta)^{2}}{bd}, \end{gathered}\]
as the condition under which the quadrilateral can move by an infinitesimal amount.

\SecKey{1.2-s267}\NFolio{MB3}{393}§ 267. \Sp{Additions}. \emph{a}) If the quadrilateral is a parallelogram, we have \(\gamma=180^{\circ}+\alpha\), \(\delta=180^{\circ}+\beta\), and the equation becomes
\[0=\frac{\sin 2(\alpha-\beta)^{2}}{abcd}+\left(\frac{1}{ab}+\frac{1}{bc}+\frac{1}{cd}+\frac{1}{da}\right)\sin(\alpha-\beta)^{2},\]
that is,
\[0=4\cos(\alpha-\beta)^{2}+(a+c)(b+d).\]

If the parallelogram is a rectangle, we also have \(\alpha-\beta=90^{\circ}\), so
\[0=(a+c)(b+d)\]
is the condition for mobility, and therefore either \(a+c=0\) or \(b+d=0\).

\emph{b}) Since
\[a=\frac{FB-AF}{AB}=\frac{AB-2AF}{AB} \text{ and } c=\frac{2HD-CD}{CD},\]
we have
\[a+c=\frac{2HD}{CD}-\frac{2AF}{AB}.\]
If we take the lines \(AB\) and \(CD\) with the same sign in the directions indicated by their letters, then in the rectangle (as in the parallelogram) \(AB\) and \(CD\) are equal, including in sign. The equation for mobility, \(a+c=0\), thus becomes identical with \(HD=AF\) and shows that the straight line \(FH\) must be parallel to the sides \(BC\) and \(DA\) (cf. \Go{en-fig-MB3_389.72_a}{Fig. 72}, \emph{b}). It is easy to see that this condition lets the rectangle undergo an infinitesimal displacement. For if we rotate the side \(AB\) through an infinitesimal angle about the point \(F\), \(BC\) and \(DA\) slide past \(G\) and \(I\) without rotating, and so move along their own lines, while the side \(CD\) turns about \(H\) through the same angle and in the same direction as \(AB\).

\Figs{\OneFig{MB3_393.72_b}{72, b}}
Likewise, the equation \(b+d=0\) expresses that \(GI\) is parallel to \(AB\) and \(CD\). In this case displacing the quadrilateral makes \(BC\) and \(DA\) rotate about \(G\) and \(I\) while \(AB\) and \(CD\) slide past \(F\) and \(H\).

\emph{c}) If \(F\), \(G\), \(H\), \(I\) are the midpoints of the sides \(AB\), \(BC\), \(CD\), \(DA\), then
\[a=0, \quad b=0, \quad c=0, \quad d=0.\]
In this case the general equation reduces to
\[\sin(\alpha-\beta+\gamma-\delta)=0,\]
\NFolio{MB3}{394}showing that the sum of two opposite angles of the quadrilateral must equal two or four right angles and that it must therefore be possible to circumscribe a circle about the quadrilateral. And indeed, if \(ABCD\) is a quadrilateral inscribed in a circle and we take the arcs \(AA'\), \(BB'\), \(CC'\), \(DD'\) in the same sense around the circle to be equal and infinitesimal, then the straight lines \(AB\) and \(A'B'\), \(BC\) and \(B'C'\), etc., are equal in pairs and bisect one another.

\ShortRule
\Head{\HeadMark{1.2-h1853}{Chapter Six. On Equilibrium in Chains and Perfectly Flexible Strings}Chapter Six.\NL On Equilibrium in Chains and Perfectly Flexible Strings.}
\SecKey{1.2-s268}§ 268. The simplest way to join several bodies together is to take them in a certain order and join each to the one immediately before and the one immediately after it, so that none is joined to more than two of the others. Such a system is called a \Sp{chain}, and the bodies themselves its \Sp{links}. We are also to assume that any two bodies joined to one another can still move relative to one another, since otherwise they would count as a single body. If the last body is also joined to the first, the chain is called \Sp{closed}.

We have already considered such systems often. For every polygon, as a system of straight lines joined in pairs in a given order, is such a chain. What primarily distinguishes the considerations that follow from those earlier ones is that we now take the links of a chain to be infinitesimal in all dimensions and infinite in number, so that the chain passes into an infinitely thin and perfectly flexible \Sp{string}.

\SecKey{1.2-s269}§ 269. \Sp{Problem}. \emph{We have a series of freely movable bodies, each joined at a point to the one immediately before and the one immediately after it. Find the conditions for equilibrium \NFolio{MB3}{395}when a force \(P\) acts on the first body of the series and a force \(Q\) on the last.}

\Sp{Solution}. Let \(m_{\prime}\), \(m\), \(m'\), \(m''\), \(\ldots\) (cf. \Go{en-fig-MB3_395.73}{Fig. 73}) be successive bodies of the series, and \(A\), \(A'\), \(A''\), \(\ldots\) the points of contact of \(m_{\prime}\) with \(m\), of \(m\) with \(m'\), \(\ldots\). Apply at \(A\) to \(m_{\prime}\) and \(m\) the pressures or reaction forces \(T\) and \(-T\), at \(A'\) to \(m\) and \(m'\) the reaction forces \(T'\) and \(-T'\), at \(A''\) to \(m'\) and \(m''\) the reaction forces \(T''\) and \(-T''\), and so on. Since \(m\) is subject to no force other than the pressures \(-T\) and \(T'\), \(-T\) and \(T'\) must balance on their own and thus be equal and directly opposite. The same holds for the pressures \(-T'\) and \(T''\) on \(m'\), and likewise for the pressures acting on \(m''\), and so on. All the pressures \(T\), \(T'\), \(T''\), \(\ldots\) are therefore equal, and their lines of action, together with the points of contact \(A\), \(A'\), \(A''\), \(\ldots\), lie on one and the same straight line. If, for instance, \(m_{\prime}\) is the first body and \(m''\) the last in the series, the pressure \(T\) on \(m_{\prime}\) must balance the force \(P\), and the pressure \(-T''\) on \(m''\) must balance the force \(Q\). This leads to the following two conditions for equilibrium of the whole system.

\Figs{\OneFig{MB3_395.73}{73}}
1) The points of contact of the bodies must lie on a straight line.

2) The two forces \(P\) and \(Q\) must act along this straight line in opposite directions and be equal.

\SecKey{1.2-s270}§ 270. The equilibrium of each link of the chain we have just considered, and hence of the whole chain itself, is stable or unstable according as the two forces at its beginning and end tend to draw the links away from one another or press them against one another. In the latter case the instability of equilibrium increases with the number of links, so that with physical bodies, though they touch over small surfaces instead of at mathematical points and are subject also to friction between them, such equilibrium can last only if there are very few of them. For a series of infinitely many infinitesimal bodies, that is, for a perfectly flexible string, unstable equilibrium is therefore out of the question.

\NFolio{MB3}{396}\emph{The conditions for equilibrium of a perfectly flexible and freely movable string with two forces acting on its ends are therefore}

1) \emph{that the string form a straight line, and}

2) \emph{that the forces be equal and, acting in opposite directions along the line of the string, tend to draw the ends of that line apart.}

In this equilibrium, by \Go{en-1.2-s269}{§ 269}, the pressures or forces that any two consecutive elements of the string exert on each other equal the forces at the ends of the string and are directed so that the elements tend to separate along the line of the string instead of pressing against one another. The forces are therefore tensions rather than pressures proper (\Go{en-1.2-s200}{§ 200}). --- And so with any other system of forces that are in equilibrium on a string, the elements can only exert tension on one another, because unstable equilibrium is impossible.

\emph{In equilibrium between two forces applied to the ends of a free and perfectly flexible string, then, there is a tension at every point of the string, directed along the line of the string and equal in intensity to the common intensity of the two forces.}

\SecKey{1.2-s271}§ 271. Let the chain examined in \Go{en-1.2-s269}{§ 269} now be \Sp{no longer completely free to move} and subject to the condition that its links \Sp{touch a fixed surface}. Keeping the preceding notation, let \(B\), \(B'\), \(\ldots\) (cf. \Go{en-fig-MB3_396.74}{Fig. 74}) be the points of contact of the links \(m\), \(m'\), \(\ldots\) with the surface, and \(R\), \(R'\), \(\ldots\) the pressures exerted there by the surface on the links. If two forces acting on the first and last links balance, then on each intermediate link separately the tensions it experiences from the preceding and the following link and the pressure the surface exerts on it must be in equilibrium. Accordingly, the three normals to the surface of \(m\) drawn at \(A\), \(A'\), and \(B\), being the lines of action of the forces \(T\), \(T'\), and \(R\) acting on \(m\), must intersect at one point \(C\) and lie in a plane, and we must have
\[T:T':R=\sin BCA':\sin ACB:\sin ACA'.\]
\NFolio{MB3}{397}In the same way, because \(m'\) is in equilibrium, the three normals to \(m'\) at \(A'\), \(A''\), and \(B'\) meet at one point \(C'\) and lie in a plane, and we have
\[T':T'':R'=\sin B'C'A'':\sin A'C'B':\sin A'C'A''.\]
Combining this with the ratio of \(T\) to \(T'\) gives
\[\frac{T}{T''}=\frac{\sin BCA'}{\sin ACB}\cdot\frac{\sin B'C'A''}{\sin A'C'B'},\]
and in a similar way
\[\frac{T}{T'''}=\frac{\sin BCA'}{\sin ACB}\cdot\frac{\sin B'C'A''}{\sin A'C'B'}\cdot\frac{\sin B''C''A'''}{\sin A''C''B''}.\]
The ratio of any two other tensions follows in the same way, and hence so does the ratio of \(P\) to \(Q\), since the tension of the first link of the chain due to a preceding link stands for the force \(P\), and the tension of the last link due to a following one for the force \(Q\). So if \(m\) is the first link and \(m^{(\mathrm{n})}\) the last, \(CA\) the direction of \(P\) and \(C^{(\mathrm{n})}A^{(\mathrm{n}+1)}\) the direction of \(Q\), we have
\[\frac{P}{Q}=\frac{\sin BCA'}{\sin ACB}\cdot\frac{\sin B'C'A''}{\sin A'C'B'}\cdots\frac{\sin B^{(\mathrm{n})}C^{(\mathrm{n})}A^{(\mathrm{n}+1)}}{\sin A^{(\mathrm{n})}C^{(\mathrm{n})}B^{(\mathrm{n})}}.\]

\Figs{\OneFig{MB3_396.74}{74}}
\emph{The conditions for equilibrium in the present case are therefore}

1) \emph{that the normals at the contact of the first (last) link with the fixed surface and with the second (next-to-last) link, and the line of action of the force \(P\) (\(Q\)), lie in a plane and intersect at one point,}

2) \emph{that likewise the normals at the contact of every intermediate link with the preceding and following links and with the surface lie in a plane and meet at one point, and}

3) \emph{that the ratio just found between the sines of the angles formed by the normals and the directions of \(P\) and \(Q\) hold between the intensities of \(P\) and \(Q\).}

\SecKey{1.2-s272}§ 272. To pass from the chain we have just considered to \Sp{a string laid over a fixed surface and stretched by forces at its ends}, it will be simplest to picture the links of the chain as \Sp{infinitesimal equal spheres}. For if the links are spherical, the condition that the normals at the three points where each link touches the surface and its two neighbors meet at one point need not be \NFolio{MB3}{398}stated explicitly, since all the normals to the surface of a sphere meet at its center. For the relative positions of the spheres, the only condition left is that these three normals lie in a plane for each sphere, or, what comes to the same thing, that the centers \(C\), \(C'\), \(C''\) of any three successive spheres \(m\), \(m'\), \(m''\) lie in a plane with the point \(B'\) at which the middle sphere \(m'\) touches the surface.

By taking the spheres to be infinitesimal and equal, we can regard \(CC'\), \(C'C''\), \(\ldots\) as elements of a curve everywhere at a distance from the surface equal to the radius of the spheres, that is, of a string laid over the surface. The latter condition then says that any two successive elements of the string lie in a plane with the normal to the surface at the same place. In other words, at every point of the curve formed by the string, its plane of curvature is perpendicular to the surface. This, as is well known, is the characteristic property of the shortest line that can be drawn on a given surface between two given points of it\Fn{This is true at least in general. In any case we can divide a curve having that characteristic property into parts each of which is a minimum between its endpoints, even if the whole curve is not the shortest possible between its endpoints. If, for example, we divide an arc of a great circle on a sphere that is larger than a semicircle into parts each smaller than a semicircle, each part is the shortest line on the sphere between its endpoints. The whole arc, by contrast, is the longest of all simply curved lines that can be drawn on the sphere between its ends, and the arc that completes it to a whole circle is the shortest on the sphere. \NPar We can show geometrically as follows that the plane of curvature of the shortest curve that can be drawn on a given surface between two points of it is everywhere perpendicular to the surface. Let \(AB\), \(BC\) (cf. \Go{en-fig-MB3_398.75}{Fig. 75}) be two successive elements of the curve, and \(MO\), \(MP\) the elements of the surface containing them. Let us picture the elements of the curve as straight and those of the surface as plane, and let \(MN\) be the straight line in which the latter intersect. Since the whole curve is to be the shortest line that can be drawn on the surface between its endpoints, its part \(ABC\) must likewise be the shortest of all lines going straight from \(A\) to a point on \(MN\) and from there straight to \(C\). The length of this broken line stays the same if either or both surface elements \(MO\) and \(MP\), together with the line elements \(AB\) and \(BC\) they contain, are rotated about \(MN\) as axis. Thus the shortest line \(ABC\) is the one that becomes a single straight line after the rotation that brings \(MP\) into the extended plane of \(MO\), since a straight line is the shortest line between two points in a plane. If this rotation takes \(C\) to \(C'\), then \(B\) must lie on the straight line \(AC'\). Now during this rotation the straight line \(BC\) traces the surface of a right cone whose axis is \(MN\). One element of this conical surface is the angle \(CBC'\). Accordingly the planes \(MBC\) and \(MBC'\) through the axis must make angles infinitesimally close to right angles with the plane of the angle \(CBC'\). That is, since \(BC'\) is the straight continuation of \(AB\), the tangent planes \(MO\) and \(MP\) of the surface must be perpendicular to the plane of curvature \(ABC\) of the curve.}.

\Figs{\OneFig{MB3_398.75}{75}}
\NFolio{MB3}{399}\emph{Hence the string must lie between its two endpoints so that it is the shortest line that can be drawn on the surface from one of its endpoints to the other, or at least so that sufficiently small parts of it are the shortest lines between their endpoints.}

This is the first condition for equilibrium.

Next, because the spheres are equal and infinitesimal, the angles \(ACB\), \(BCA'\), \(A'C'B'\), etc. differ from right angles by infinitesimal amounts, so their sines differ from unity by infinitesimals of the second order. By the proportion \(T:T'=\sin BCA':\sin ACB\), the difference between any two successive tensions is therefore only an infinitesimal of the second order. The difference is of the first order only for two tensions with infinitely many others between them, that is, for tensions at two places separated by a finite portion of the string. In other words, \emph{the tension of the string is everywhere of the same magnitude, and its direction is that of the tangent to the curve of the string.}

Now at the first (last) element the force \(P\) (\(Q\)) must balance the tension exerted on it by the second (next-to-last) element, and this element, like the rest, can move along the fixed surface. We therefore find the following second condition for equilibrium of the string.

\emph{Each of the two forces acting on the beginning and the end of the string must lie in a plane with the normal to the surface and the tangent to the string there. If we resolve the forces along these directions, the tangential forces must be equal to each other (and to the tension of the string) and tend to pull the string in opposite directions.}

\SecKey{1.2-s273}§ 273. \Sp{The pressure exerted by the string on the surface} deserves a closer look. By \Go{en-1.2-s271}{§ 271}, the pressure \NFolio{MB3}{400}that the surface experiences from one of the infinitesimal equal spheres of which we picture the string as composed is
\[R=T\frac{\sin ACA'}{\sin BCA'}=T\sin ACA'\]
(cf. \Go{en-fig-MB3_396.74}{Fig. 74} on p. 396), since, up to an infinitesimal, \(BCA'\) \(=90^{\circ}\). Now
\[\sin ACA'=\sin C_{\prime}C^{\wedge}CC',\]
and the sine of the angle made by two equal elements \(C_{\prime}C\) and \(CC'\) of the curve is equal to one of the elements divided by the radius of curvature of the curve. Hence \(R=Tk:r\), if \(r\) denotes the radius of curvature and \(k\) the length of one of the elements or, what comes to the same thing, the diameter of one of the spheres.

Take \(n\) successive spheres occupying so small a portion (equal to \(nk\)) of the string that the radius of curvature can be treated as invariable from point to point within it and the pressures produced by the individual spheres do not differ appreciably in magnitude or direction. By the principle for composing parallel forces, the total pressure from \(n\) such spheres is therefore
\[nTk:r=T\frac{ds}{r},\]
if we put the length of the portion of string equal to \(ds\). This result is the more accurate the smaller we take \(ds\), and it depends on \(k\) only in that \(ds\) is a certain multiple of \(k\). But nothing prevents us from taking \(k\) to be infinitesimal relative even to \(ds\), and therefore of the second order, while we treat \(ds\) as an infinitesimal line of the first order. As such, \(ds\) can have any length.

\emph{The pressure produced by an element of the string therefore stands to the tension of the string in the same ratio as the length of the element to its radius of curvature.}

\SecKey{1.2-s274}§ 274. \Sp{Additions}. \emph{a}) The result just found can also be reached by the following simple argument. The equal tensions \(T\) act on the two ends of each element \(AB\) (cf. \Go{en-fig-MB3_401.76}{Fig. 76}) of the string stretched over a surface, along the tangential directions \(AC\) and \(BD\), and their resultant must balance the pressures that the element experiences from the surface. If we now regard \(AB\) as an \NFolio{MB3}{401}infinitesimal arc of a circle, with center \(M\) and with \(N\) the intersection of the tangents, the straight line \(NM\) bisects the angle \(CND\) and is therefore the line of action of that resultant. Its intensity is
\[\begin{aligned} T\cdot\frac{\sin CND}{\sin CNM}&=T\sin AMB \\ &=T\frac{ds}{r}, \end{aligned}\]
where again \(ds\) denotes the length of the element \(AB\) and \(r\) its radius of curvature \(MA\). Thus the resultant of the pressures on the element is of the same magnitude and opposite in direction.

\Figs{\OneFig{MB3_401.76}{76}}
\emph{b}) The coefficient of \(ds\) in the expression for the pressure of this element is simply the \Sp{total pressure} of a line of unit length when any two equal parts of it experience equal pressures in parallel directions, with each element equal to the string element \(ds\) experiencing the same pressure as that element. This coefficient, which we can call the pressure for a point of the string belonging to the element \(ds\), varies from one point of the string to another. Its product with a string element containing the point gives the pressure of that element. --- In much the same way, for a body of nonuniform density we find the mass of an element of volume by multiplying the density at a given place by the element there. And for a point moving with varying speed we find the element of space it describes during an interval of time by multiplying its speed at a certain instant by an element of time containing that instant.

\emph{c}) \emph{Since the tension of the string is everywhere of the same magnitude, the pressures for different points of the string are inversely proportional to the radii of curvature, hence directly proportional to the curvatures themselves. Thus where the string runs straight, it neither experiences nor exerts any pressure.}

\emph{d}) If the curvature of the string has the same magnitude everywhere, its pressure is also the same from one place to another. This happens, for example, for a string stretched over a sphere or \NFolio{MB3}{402}over a right cylinder with a circular base. For in the first case the curve is a great circle of the sphere, and in the second it is in general a cylindrical spiral (helix). As is easy to show, we find the radius of curvature of such a spiral by dividing the radius of the cylinder by the square of the sine of the angle that the elements of the spiral make with the axis of the cylinder. At the same tension, therefore, the pressure of the spiral string is proportional to that square. The closer the angle the spiral makes with the axis is to a right angle, the stronger the pressure. It is strongest when the angle is a right angle and the spiral thus becomes a circle normal to the axis, and weakest, or rather zero, when the string is parallel to the axis and hence straight.

\emph{e}) The two forces at the beginning and end of the string must be directed so as to put the string in tension, that is, so that they tend to pull its elements apart, not to press them together. Otherwise the instability of equilibrium in each element would prevent the equilibrium of the whole from lasting. Moreover, since in reality the string is simply laid over the surface and can separate from it, the pressure the string and surface exert on each other must be a mutual compression, so the string must turn its concave side toward the surface. --- If the string turned its convex side toward the surface and the forces put it in tension, it would separate from the surface, but its equilibrium would be stable if the separation could somehow be prevented. --- If, on the other hand, the convex side faced the surface and the forces pressed on both ends, they would press the string against the surface, but the equilibrium could not last because it would be unstable. --- Finally, if the concave side faced the surface and the forces pressed on both ends, the string would both separate from the surface and be in unstable equilibrium. --- As regards the directions of the forces and the position of the string relative to the surface, then, four cases in all are conceivable, of which only the first can occur in reality.

\SecKey{1.2-s275}§ 275. Suppose two forces \(P\) and \(Q\) acting on the ends \(C\) and \(D\) (cf. \Go{en-fig-MB3_401.76}{Fig. 76}) of a string \(CABD\) are to balance, and \Sp{only the part} \(AB\) of the string is \Sp{laid over a surface}, the parts \(CA\) and \(BD\) being \Sp{free}. Then \NFolio{MB3}{403}by the general law that the individual parts are in equilibrium on their own, the part \(AB\) must form the shortest line that can be drawn on the surface from \(A\) to \(B\). The parts \(CA\) and \(BD\) must be straight, and the forces \(P\) and \(Q\) applied at \(C\) and \(D\) must have the directions \(AC\) and \(BD\). Further, on the assumption that the surface acts on the string solely by virtue of its impenetrability, \(CA\) and \(BD\) must be tangents to the curve \(AB\) at \(A\) and \(B\), and the forces \(P\) and \(Q\) must be equal. --- For let \(T\) denote the tension of the part \(AB\). If \(AC\) did not continue the tangent \(NA\) to \(AB\), then, by the equilibrium of the tensions \(P\) and \(T\) directed along \(AC\) and \(AN\) at the endpoint \(A\) of \(AB\), the line of action \(AC\) would still have to lie in a plane with the tangent \(AN\) and the surface normal \(AM\). And if we resolved the tension \(P\) at \(A\) in the tangential and normal directions, the tangential force would have to be equal and opposite to the tension \(T\) (\Go{en-1.2-s272}{§ 272}). But since the direction \(AC\) cannot go into the body bounded by the surface, the normal force would also be directed outward and so would drive the point \(A\) away from the body and destroy equilibrium. The normal force must therefore be zero, and consequently the tension \(P\) is equal and opposite to the tension \(T\) at \(A\). The same argument applies to the tensions \(T\) and \(Q\) at the point \(B\). Hence \(CA\) and \(BD\) are the tangents to \(AB\) at \(A\) and \(B\), and \(P=T=Q\).

\SecKey{1.2-s276}§ 276. We have so far regarded the surface over which a string is stretched as \Sp{fixed}. If it is \Sp{not fixed} and can move \Sp{in part} or \Sp{with complete freedom}, we must also consider the equilibrium on the body bounded by the surface between the pressure exerted on it by the string and the other forces acting on it. But the pressure that the string experiences from the surface balances the tensions at the two points where the string leaves the surface tangentially. In place of the pressure of the string against the surface, then, we may put these two tensions, that is, two forces equal to each other and to the tension, acting at those two points in the directions in which the string continues straight. This is also clear at once from the fact that we can let the part of the string lying on the surface become rigidly joined to it without affecting equilibrium of the whole. For then \NFolio{MB3}{404}there is no question of pressures any longer, and only the two tensions mentioned enter into consideration. The following problem may clarify this further.

\SecKey{1.2-s277}§ 277. \Sp{Problem}. \emph{A string \(ABCDEF\) closed on itself} (cf. \Go{en-fig-MB3_404.77}{Fig. 77}) \emph{is laid around three freely movable bodies \(l\), \(m\), \(n\). Find the conditions for equilibrium between three forces \(P\), \(Q\), \(R\) acting on these bodies.}

\Sp{Solution}. Let \(BC\), \(DE\), \(FA\) be the free and hence straight portions of the string lying between and touching the bodies \(l\) and \(m\), \(m\) and \(n\), \(n\) and \(l\), respectively. Let \(T\) be the constant tension of the string, and \(p\), \(q\), \(r\) the lines of action of the forces \(P\), \(Q\), \(R\). Thus, on the body \(l\), two forces each equal to \(T\) and acting in the directions \(AF\) and \(BC\) are in equilibrium with the force \(P\) acting along \(p\). Hence the three straight lines \(AF\), \(BC\), \(p\) must lie in one plane and intersect at one point, and the third must bisect the angle formed by the first two. The same holds for the other two bodies \(m\) and \(n\). All three straight portions of the string must therefore lie in a plane and so form a triangle \(GHI\), and the lines of action of the forces must pass through the vertices of this triangle and bisect the angles there. The ratios in which the forces must stand to the tension of the string and to one another are
\[\begin{gathered} P:T=\sin G:\sin\frac{1}{2}G=2\cos\frac{1}{2}G:1, \\ Q:T=2\cos\frac{1}{2}H:1, \quad R:T=2\cos\frac{1}{2}I:1. \end{gathered}\]

\Figs{\OneFig{MB3_404.77}{77}}
For the forces actually to stretch the string, moreover, they must be directed outward from the interior of the triangle \(GHI\).

\SecKey{1.2-s278}§ 278. \Sp{Additions}. \emph{a}) Since equilibrium persists when the relative positions of the parts of the system are taken to be invariable, \(p\), \(q\), \(r\) must intersect at one point. This leads to the familiar theorem of elementary geometry that the three straight lines bisecting the angles of a triangle meet at one point.

\NFolio{MB3}{405}\emph{b}) If we similarly examine equilibrium between four forces acting on four freely movable bodies around which a string is wound, then any two consecutive ones of the four free and hence straight portions of the string must lie in a plane. The line of action of the force on the body between them must bisect the angle they form. Thus these four portions, in their order and extended far enough, form a quadrilateral that is in general nonplanar, whose angles are bisected by the lines of action of the forces. And since four forces in equilibrium on a free body, if they do not lie in a plane, have a hyperboloidal arrangement (\Go{en-1.1-s99}{§ 99}, \emph{a}), we find the following theorem.

\emph{The four straight lines bisecting the angles of a nonplanar quadrilateral are so situated relative to one another that every straight line meeting three of them meets the fourth as well.}

\SecKey{1.2-s279}§ 279. The equilibrium of a string stretched over a surface is \Sp{not disturbed} if we \Sp{remove} the surface and replace the \Sp{pressures} it exerted on the string by \Sp{forces} acting in the same directions and with the same intensities. The directions of these forces, then, are everywhere normal to the string, lie in its plane of curvature, and go from its concave to its convex side. Their intensity at each single point of the string is to be treated as vanishing, for the resultant of all the forces acting on an infinitesimal portion \(ds\) of the string is likewise infinitesimal, equal to \(Pds\), where \(P\) denotes the tension divided by the radius of curvature (\Go{en-1.2-s273}{§ 273}).

Conversely, suppose a freely movable string is to be in equilibrium when its beginning and endpoint are fixed and a force \(Pds\) acts normally to each of its elements \(ds\), with \(P\) a quantity varying from one point of the string to the next by a law yet to be determined. The direction of the force must then lie in the plane of curvature of the element, and \(P\) must be inversely proportional to the radius of curvature. For on the element \(ds\) or \(AB\) (cf. \Go{en-fig-MB3_401.76}{Fig. 76} on p. 401) the force \(Pds\) and the two tensions at its endpoints \(A\) and \(B\) balance. The force \(Pds\) must therefore lie in a plane with the tangents \(AC\) and \(BD\) drawn at \(A\) and \(B\) to the curve of the string, these being the directions of the tensions, and hence \NFolio{MB3}{406}in the plane of curvature of the element. Further, it must pass through the intersection \(N\) of these tangents and, since it is also to be normal to the element, through its center of curvature \(M\). Thus the line of action of \(Pds\) bisects the angle \(CND\), and so the tensions at \(A\) and \(B\), and likewise at any two other successive points infinitesimally close together, are equal in magnitude. The tension is thus of constant magnitude at all points of the string. This tension, however, stands to the force \(Pds\) as \(\sin ANM\) to \(\sin AMB\) (\Go{en-1.2-s274}{§ 274}, \emph{a}), that is, as \(AM\), the radius of curvature, to \(AB=ds\), from which the rest follows at once.

\ShortRule
\SecKey{1.2-s280}§ 280. We will now generalize the argument just made about equilibrium of a string subject to normal forces everywhere.

\emph{We will try to determine the conditions for equilibrium when a force \(Pds\) acts on each element \(ds\) of a perfectly flexible string free to move except at its two fixed endpoints, the force being proportional to the length of the element and otherwise arbitrary in its given intensity and direction.}

Let the force \(P\), referred to a rectangular coordinate system, be composed of the three forces \(X\), \(Y\), \(Z\) parallel to the coordinate axes, and let these forces be arbitrary functions of the coordinates \(x\), \(y\), \(z\) of a point of the element \(ds\). As above, let us picture the string as formed from equal spheres touching one another, each with a diameter equal to \(ds\). Let \(m\) (cf. \Go{en-fig-MB3_406.78}{Fig. 78}) be one of these spheres, touching the preceding sphere \(m_{\prime}\) at \(A\) and the next one \(m'\) at \(A'\). If the centers of \(m_{\prime}\), \(m\), \(m'\) are \(C_{\prime}\), \(C\), \(C'\), then
\[AA'=C_{\prime}C=CC'=ds,\]
and if \(x\), \(y\), \(z\) denote the coordinates of \(C\), then \(x+dx\), \(y+dy\), \(z+dz\) are the coordinates of \(C'\). We must picture the force \(Pds\) acting on the portion \(AA'=ds\) of the string, and hence in our present picture on the sphere \(m\), as applied at the center \(C\) of the sphere. It must balance the tensions exerted on the sphere \(m\) by its neighbors \(m_{\prime}\) and \(m'\) at \(A\) and \(A'\). Set the tension exerted by \(m\) on \(m_{\prime}\) at \(A\) \NFolio{MB3}{407}along \(C_{\prime}C\) equal to \(T\), and that exerted by \(m'\) on \(m\) at \(A'\) along \(CC'\) equal to \(T'\). Given the generality of the present investigation, these tensions are no longer to be taken as equal, as before, but as functions of the coordinates of \(A\) and \(A'\). Thus since \(AA'=ds\), \(T'\) depends on \(x+dx\), \(y+dy\), \(z+dz\) just as \(T\) depends on \(x\), \(y\), \(z\), and hence \(T'=T+dT\). Let the tension \(T\) when resolved along the coordinate axes give the forces \(U\), \(V\), \(W\). Since \(T\) has the direction of the element \(C_{\prime}C\), these forces are
\[\EqKey{en-eq-1904-1}U=T\frac{dx}{ds}, \quad V=T\frac{dy}{ds}, \quad W=T\frac{dz}{ds} \tag{1}\]
and so are likewise functions of \(x\), \(y\), \(z\). The tension \(T'\) resolved along the same axes will therefore give the forces \(U+dU\), \(V+dV\), \(W+dW\).

\Figs{\OneFig{MB3_406.78}{78}}
The forces in equilibrium on the sphere \(m\) are therefore, first, the force \(Pds\) or \((Xds, Yds, Zds)\), second, the tension \(T'\) or \((U+dU, V+dV, W+dW)\) exerted by \(m'\) in the direction \(CC'\), and third, the tension exerted by \(m_{\prime}\) in the direction \(CC_{\prime}\), expressed by \((-U, -V, -W)\), since it is equal and opposite to the tension \(T\) or \((U, V, W)\). The lines of action of all three forces, as required, intersect at one point \(C\), so by \Go{en-1.1-s67}{§ 67}, Addition, we have the three equations of condition
\[Xds+U+dU-U=0, \ldots,\]
that is,
\[\EqKey{en-eq-1906-2}Xds+dU=0, \quad Yds+dV=0, \quad Zds+dW=0, \tag{2}\]
or
\[\begin{gathered} Xds+d\left(T\frac{dx}{ds}\right)=0, \quad Yds+d\left(T\frac{dy}{ds}\right)=0, \\ Zds+d\left(T\frac{dz}{ds}\right)=0. \end{gathered}\]

As with any other problem of statics involving a system of bodies joined to one another, we must still eliminate the tensions from equations \Go{en-eq-1906-2}{(2)} and the earlier equations \Go{en-eq-1904-1}{(1)}. Here this can only be done by infinitesimal calculus. Indeed, integrating \Go{en-eq-1906-2}{(2)} gives
\[\int Xds+U=0, \quad \int Yds+V=0, \quad \int Zds+W=0, \tag{3}\]
where the constants still to be added are included under the sign \(\int\). Combining this with \Go{en-eq-1904-1}{(1)} gives the two conditions for equilibrium
\[\EqKey{en-eq-1907-4}\frac{dx}{\int Xds}=\frac{dy}{\int Yds}=\frac{dz}{\int Zds}. \tag{4}\]

\SecKey{1.2-s281}\NFolio{MB3}{408}§ 281. \Sp{Additions}. \emph{a}) The assumption that the elements \(ds\) are of equal length need no longer be observed in the equations we found, since they contain only differentials of the first order. Thus we can take the first differential of one of the other variables, in place of \(ds\), to be constant, so that any two consecutive \(ds\) differ by an infinitesimal of the second order. It is also easy to see that allowing the diameters of any two adjacent spheres to differ by a quantity of the second order takes nothing away from the conclusions drawn at the beginning of \Go{en-1.2-s280}{§ 280}.

\emph{b}) We can also clear the fractions in equations \Go{en-eq-1907-4}{(4)} and integrate once more to give them the form of three integral equations
\[\EqKey{en-eq-1909-4S}\left\{\begin{aligned} \int dz\int Yds-\int dy\int Zds&=0, \\ \int dx\int Zds-\int dz\int Xds&=0, \\ \int dy\int Xds-\int dx\int Yds&=0, \end{aligned}\right. \tag{4*}\]
each following from the other two, with the new constants of integration included under the new integral signs.

These equations can also be given a particular interpretation. For example, using the familiar reduction formula \(\int udv=uv-\int vdu\), we can write the third equation --- the only condition for equilibrium when the forces, and hence the curve of the string, lie in one plane (that of \(x\), \(y\)) --- as
\[y\int Xds-\int yXds-x\int Yds+\int xYds=0. \tag{\emph{a}}\]

Here the coordinates \(x\), \(y\) outside the sign \(\int\) belong to the point of the curve up to which we integrate, while \(x\), \(y\) under the sign refer to all the intermediate points along the curve from its beginning to that point. If we therefore denote the former coordinates by \(x'\), \(y'\) to distinguish them from the latter, we can also write (\emph{a}) as
\[\int[(x-x')Yds-(y-y')Xds]=0.\]

Now \(x\), \(y\) are the coordinates of the element \(ds\), so the expression in brackets is simply the moment about the point \((x', y')\) of the force \((Xds, Yds)\) acting on \(ds\). In this form, therefore, the equation says that the \Sp{moment of all the forces acting on the string from its beginning up to the} \NFolio{MB3}{409}\Sp{point \((x', y')\)} is zero about that point.

If the curve is not plane, or at least is not in the plane of \(x\), \(y\), the same equation shows that the moment of the forces acting on the string from its beginning to the point \((x', y', z')\), up to which we extend the integration, is zero about an axis drawn through that point parallel to the \(z\)-axis. The first two equations in \Go{en-eq-1909-4S}{(4*)} have analogous meanings for the \(x\)- and \(y\)-axes.

\emph{The immediate reason for this result is clearly that, when the string is in equilibrium, on every part of it the forces acting on the elements of the part and the tensions at its beginning and end must be in equilibrium with one another, just as on a freely movable rigid body.}

It also follows that we must add to the three integrals \(\int Xds\), \(\int Yds\), \(\int Zds\), as constants, the components along the three coordinate axes of the tension at the point where we start the integrals.

\emph{c}) Conversely, using the principle that for each portion measured from the beginning of the string the forces on its elements balance the tensions at its beginning and end, we can derive equations of condition \Go{en-eq-1909-4S}{(4*)} quite easily. For, to show this only for the case where the forces act in one and the same plane, by \Go{en-1.1-s38}{§ 38} the equilibrium in question is subject to the three equations
\[\begin{gathered} \int Xds+U=0, \quad \int Yds+V=0, \\ \int xYds+xV-\int yXds-yU=0, \end{gathered}\]
where \((U, V)\) is the tension at the undetermined endpoint \((x, y)\) of the part, while the tension at the specified beginning is included under the sign \(\int\). If we now eliminate \(U\) and \(V\) and simplify, we get the equation we already found,
\[\int dy\int Xds-\int dx\int Yds=0.\]

That the tension \((U, V)\) at the point \((x, y)\) acts in the tangential direction is an immediate consequence of these equations. For by them
\[dx:dy=\int Xds:\int Yds=U:V.\]

\emph{d}) Each of the three integrals \(\int Xds\), \(\int Yds\), \(\int Zds\) contains an arbitrary constant. Thus the equation for the curve of the string in a \NFolio{MB3}{410}plane contains three arbitrary constants, and the two independent equations for the curve in space contain five.

One way to determine the three constants for a curve in a plane, or the five for a curve in space, is to specify two points the curve must pass through and the length of the portion between them. For the requirement that the curve contain a given point means that one or two equations of condition between the coordinates of that point and the constants in the one or two equations of the curve must hold, depending on whether the curve is plane. And the requirement that the portion between two given points of the curve have a given length, whether the curve is plane or not, leads to a single equation between the given length and the constants of the curve. In each case, then, there are as many equations as constants to be determined.

\SecKey{1.2-s282}§ 282. In \Go{en-1.2-s280}{§ 280} the equations for equilibrium of the string were derived from equations \Go{en-eq-1904-1}{(1)} and \Go{en-eq-1906-2}{(2)} by eliminating the tension. We can eliminate the tension by differentiation as well as by the integration used there. For this purpose, put the differential quotients
\[\EqKey{en-eq-1920-5}\frac{dx}{ds}=\xi, \quad \frac{dy}{ds}=\eta, \quad \frac{dz}{ds}=\zeta, \tag{5}\]
so that
\[\EqKey{en-eq-1920-6}\left\{\begin{aligned} &\xi^{2}+\eta^{2}+\zeta^{2}=1, \\ &\xi d\xi+\eta d\eta+\zeta d\zeta=0. \end{aligned}\right. \tag{6}\]
Differentiating \Go{en-eq-1904-1}{(1)} gives \(dU=Td\xi+\xi dT\), etc., and substituting these values of \(dU\), \(dV\), \(dW\) in \Go{en-eq-1906-2}{(2)} gives
\[\EqKey{en-eq-1920-2S}\left\{\begin{aligned} &Xds+Td\xi+\xi dT=0, \\ &Yds+Td\eta+\eta dT=0, \\ &Zds+Td\zeta+\zeta dT=0. \end{aligned}\right. \tag{2*}\]

To eliminate \(T\) and \(dT\) from these equations at once, first multiply them respectively by the coefficients \(l\), \(m\), \(n\), add them, and choose the coefficients so that
\[\left\{\begin{aligned} &l\xi+m\eta+n\zeta=0, \\ &ld\xi+md\eta+nd\zeta=0. \end{aligned}\right. \tag{\emph{a}}\]
Then we also have
\[lX+mY+nZ=0. \tag{\emph{b}}\]
\NFolio{MB3}{411}But (\emph{a}) gives
\[l:m:n=\eta d\zeta-\zeta d\eta:\zeta d\xi-\xi d\zeta:\xi d\eta-\eta d\xi,\]
and hence
\[\EqKey{en-eq-1921-7}X(\eta d\zeta-\zeta d\eta)+Y(\zeta d\xi-\xi d\zeta)+Z(\xi d\eta-\eta d\xi)=0, \tag{7}\]
an equation free of tension, which shows \emph{that the direction of the force \((X, Y, Z)\) or \(P\) must lie in the plane of curvature of the string curve.} For if we take the point \((x, y, z)\) as the origin of coordinates, this plane passes through the three consecutive points of the curve, namely \((0, 0, 0)\), \((dx, dy, dz)\) or \((\xi ds, \eta ds, \zeta ds)\), and \((2dx+d^{2}x, 2dy+d^{2}y, 2dz+d^{2}z)\) or \((2\xi ds+d\xi ds+\xi d^{2}s, \ldots)\). So if we put the equation of the plane of curvature through our present origin in the form
\[lu+mv+nw=0,\]
where \(u\), \(v\), \(w\) denote the coordinates, we must have
\[\begin{gathered} l\xi ds+m\eta ds+n\zeta ds=0, \\ l[\xi(2ds+d^{2}s)+d\xi ds]+\ldots=0, \end{gathered}\]
and these two equations, as one sees at once, reduce to equations (\emph{a}). By equation (\emph{b}), however, the direction of \((X, Y, Z)\) also lies in this plane.

The statical reason why the force \(P\) must lie in the plane of curvature is plainly that the plane of curvature of the element \(ds\) is determined by the two tangents drawn at the beginning and endpoint of the element, and that the force \(Pds\) balances the two tensions of the element acting along those tangents.

Besides equation \Go{en-eq-1921-7}{(7)}, we can find another equation free of \(T\) and \(dT\) from \Go{en-eq-1920-2S}{(2*)} by determining \(T\) and \(dT\) separately and then equating the value of \(dT\) to the differential of the value of \(T\). The resulting equation therefore still contains the differentials of \(X\), \(Y\), \(Z\). Together with \Go{en-eq-1921-7}{(7)} it takes the place of the two integral equations \Go{en-eq-1907-4}{(4)}.

\SecKey{1.2-s283}§ 283. \Sp{Additions}. \emph{a}) To find the values of \(T\) and \(dT\) from the three equations \Go{en-eq-1920-2S}{(2*)}, we need consider only two of them in each case. If we also want these values to be symmetric in form, we can proceed as follows. Multiply equations \Go{en-eq-1920-2S}{(2*)} respectively by \(\xi\), \(\eta\), \(\zeta\) and add them. Then \Go{en-eq-1920-5}{(5)} and \Go{en-eq-1920-6}{(6)} give
\[\EqKey{en-eq-1924-8}Xdx+Ydy+Zdz+dT=0. \tag{8}\]

\NFolio{MB3}{412}Similarly, by first multiplying the same equations by \(d\xi\), \(d\eta\), \(d\zeta\) and then adding, we find
\[(Xd\xi+Yd\eta+Zd\zeta)ds+T(d\xi^{2}+d\eta^{2}+d\zeta^{2})=0,\]
or, if \(r\) denotes the radius of curvature,
\[Xd\xi+Yd\eta+Zd\zeta+T\frac{ds}{r^{2}}=0, \tag{9}\]
for as we know
\[r=\frac{ds}{\sqrt{d\xi^{2}+d\eta^{2}+d\zeta^{2}}}\text{ \FnM{en9}}.\]\par\nobreak \FnT{en9}{Perhaps the simplest proof of this formula for the radius of curvature is as follows. --- Let \(ds\) and \(ds'\) be two successive elements of the curve, their lengths therefore differing by at most an infinitesimal of the second order. Picture them as straight, and call \(\omega\) the infinitesimal angle that \(ds'\) makes with the extension of \(ds\). Then, as we know, \(r=\frac{ds}{\omega}\). Now draw a sphere with radius \(=1\) about the origin of coordinates as center, and draw parallels to \(ds\) and \(ds'\) through its center, meeting the surface of the sphere at \(S\) and \(S'\). Then \(SS'=\omega\). Since by equation \Go{en-eq-1920-5}{(5)} of \Go{en-1.2-s282}{§ 282} \(\xi\), \(\eta\), \(\zeta\) are the cosines of the angles that the element \(ds\) forms with the coordinate axes, \(\xi\), \(\eta\), \(\zeta\) are also the coordinates of \(S\), and likewise \(\xi+d\xi\), \(\eta+d\eta\), \(\zeta+d\zeta\) are the coordinates of \(S'\). Hence \(\omega=SS'=\sqrt{d\xi^{2}+d\eta^{2}+d\zeta^{2}}\), from which the above expression for \(r\) follows.}

\emph{b}) If we also calculate the squares of \(X\), \(Y\), \(Z\) from \Go{en-eq-1920-2S}{(2*)} and add them, we get
\[(X^{2}+Y^{2}+Z^{2})ds^{2}=T^{2}(d\xi^{2}+d\eta^{2}+d\zeta^{2})+dT^{2},\]
or, more simply, since \(X^{2}+Y^{2}+Z^{2}=P^{2}\) and on introducing \(r\),
\[\EqKey{en-eq-1926-10}P^{2}=\frac{T^{2}}{r^{2}}+\frac{dT^{2}}{ds^{2}}. \tag{10}\]

\emph{c}) Since \(X\), \(Y\), \(Z\) equal \(P\) multiplied respectively by the cosines of the angles the direction of \(P\) makes with the coordinate axes, and \(dx\), \(dy\), \(dz\) equal \(ds\) multiplied respectively by the cosines of the angles \(ds\) makes with those axes, if \(\varphi\) denotes the angle between \(P\) and \(ds\), we have \(Xdx+Ydy+Zdz=P\cos\varphi ds\). Thus equation \Go{en-eq-1924-8}{(8)} reduces to
\[\EqKey{en-eq-1927-11}P\cos\varphi ds+dT=0. \tag{11}\]
Substituting the value of \(dT\) that follows from this into \Go{en-eq-1926-10}{(10)} and taking the square root gives
\[\EqKey{en-eq-1927-12}P\sin\varphi=\frac{T}{r}. \tag{12}\]

\emph{d}) Eliminating \(T\) from \Go{en-eq-1927-11}{(11)} and \Go{en-eq-1927-12}{(12)} gives \NFolio{MB3}{413}\[Pr\sin\varphi+\int P\cos\varphi ds=0. \tag{13}\]

\emph{This equation and equation \Go{en-eq-1921-7}{(7)}, or the proposition that the direction of the force must lie everywhere in the plane of curvature of the string curve, therefore likewise give all the conditions for equilibrium of the string.}

\emph{e}) It is easy to see how to arrive at the very simple equations \Go{en-eq-1927-11}{(11)} and \Go{en-eq-1927-12}{(12)} directly as well. If \(C_{\prime}C\) and \(CC'\) (cf. \Go{en-fig-MB3_406.78}{Fig. 78} on p. 406) are two successive elements of the string and we denote the infinitesimal angle between \(C_{\prime}C\) and \(CC'\) by \(\omega\), then at \(C\) in the plane \(C_{\prime}CC'\) the three forces \(Pds\), \(T\), \(T'\), whose directions make the angles \(\varphi\), \(180^{\circ}+\omega\), \(0\) with \(CC'\) respectively, must be in equilibrium. This leads to the two equations
\[\begin{aligned} &P\cos\varphi ds-T\cos\omega+T'=0, \\ &P\sin\varphi ds-T\sin\omega=0. \end{aligned}\]
Observing that \(T\cos\omega\) differs from \(T\) only by an infinitesimal of the second order and that
\[ds:\sin\omega=ds:\omega=r,\]
we see that these equations become \Go{en-eq-1927-11}{(11)} and \Go{en-eq-1927-12}{(12)}.

\emph{f}) In the special case where each force \(Pds\) is normal to its element, so that \(\varphi\) is always \(90^{\circ}\), \Go{en-eq-1927-11}{(11)} gives
\[dT=0\]
and \Go{en-eq-1927-12}{(12)} gives
\[P=T:r.\]
Thus \(T\) is constant and \(P\) inversely proportional to \(r\), both in agreement with the results already found above (\Go{en-1.2-s279}{§ 279}) for this case.

Conversely, if we put \(dT=0\), then \Go{en-eq-1927-11}{(11)} gives \(\varphi=90^{\circ}\) and \Go{en-eq-1927-12}{(12)} gives \(P=T:r\). That is, \(P\) is normal to the string curve and inversely proportional to \(r\). From this follows a theorem that deserves notice in analytic geometry.

\emph{If \(x\), \(y\), \(z\) are the rectangular coordinates of a curve in space, and \(X\), \(Y\), \(Z\) are functions of \(x\), \(y\), \(z\) satisfying the equations}
\[\begin{gathered} Xdx+Ydy+Zdz=0, \\ \frac{dx}{\int Xds}=\frac{dy}{\int Yds}=\frac{dz}{\int Zds} \end{gathered},\]
\emph{then a straight line drawn through the point \((x, y, z)\) of the curve, of which \(X\), \(Y\), \(Z\) are the orthogonal projections on the three coordinate planes, has the direction of the radius of curvature \NFolio{MB3}{414}there and is inversely proportional to it in length. The length of this radius is therefore \(=a:\sqrt{X^{2}+Y^{2}+Z^{2}}\), if \(a\) denotes a certain constant still to be determined.}

If the curve lies in a plane and we take it to be the plane of \(x\), \(y\), then \(z\) and \(Z\) become zero and the preceding equations reduce to
\[\begin{gathered} Xdx+Ydy=0, \\ dx\int Yds=dy\int Xds. \end{gathered}\]

Now put \(X=-P\frac{dy}{ds}\). By the first of these equations we then have \(Y=P\frac{dx}{ds}\), hence \(P=\sqrt{X^{2}+Y^{2}}\), and the second equation becomes
\[dx\int Pdx+dy\int Pdy=0.\]

This simple equation therefore has the remarkable property that the value of \(P\) it determines is inversely proportional to the radius of curvature of the plane curve whose rectangular coordinates are \(x\) and \(y\)\Fn{This is also easy to show directly. To do so, let \(dy=pdx\). The equation then becomes
\[-\int Pdx=p\int Ppdx,\]
and on differentiating,
\[-Pdx=dp\int Ppdx+Pp^{2}dx.\]
Putting this equation in the form
\[\frac{Ppdx}{\int Ppdx}=-\frac{pdp}{1+p^{2}}\]
and integrating again gives
\[\log\int Ppdx=\log C-\frac{1}{2}\log(1+p^{2}),\]
where \(\log C\) is the constant to be added. If we first put the last equation in the form
\[\int Ppdx=\frac{C}{\sqrt{1+p^{2}}}\]
and differentiate once more, we finally obtain
\[-\frac{C}{P}=(1+p^{2})^{\frac{3}{2}}\frac{dx}{dp}.\]
\NPar But this expression, inversely proportional to \(P\), is, as we know, the expression for the radius of curvature.}.

\SecKey{1.2-s284}§ 284. Let us also examine the conditions for equilibrium when a string acted on by forces in all its parts is \Sp{no longer free} as in the preceding sections \NFolio{MB3}{415}and instead is \Sp{movable on a given surface}. Then each element \(ds\) is subject to the pressure of the surface as well as to the force \(Pds\). This pressure is perpendicular to the surface and, since it is likewise proportional to the length of the element, can be set equal to \(Rds\). From the formulas given above for equilibrium of a free string, we can therefore derive those for the present case at once by putting the resultant of \(Pds\) and \(Rds\) in place of \(Pds\).

If \(F=0\) is the equation of the given surface, \(\frac{dF}{dx}\), \(\frac{dF}{dy}\), \(\frac{dF}{dz}\) are proportional to the cosines of the angles that the normal to the surface, and hence the direction of \(Rds\), makes with the \(x\)-, \(y\)-, and \(z\)-axes. These partial differential quotients, divided by the square root of the sum of their squares, are therefore the cosines themselves. As functions of \(x\), \(y\), \(z\) determined by \(F\), let us set them equal to \(u\), \(v\), \(w\), respectively. The force \(Rds\), resolved along the three axes, therefore gives the forces \(Ruds\), \(Rvds\), \(Rwds\), and equations \Go{en-eq-1906-2}{(2)} in \Go{en-1.2-s280}{§ 280} thus become
\[\EqKey{en-eq-1938-14}\left\{\begin{aligned} &Xds+Ruds+d\left(T\frac{dx}{ds}\right)=0, \\ &Yds+Rvds+d\left(T\frac{dy}{ds}\right)=0, \\ &Zds+Rwds+d\left(T\frac{dz}{ds}\right)=0. \end{aligned}\right. \tag{14}\]

If we eliminate \(R\) and \(T\) from these three equations --- which is most advantageously done separately in each special case --- we find the equation of condition for equilibrium. If \(X\), \(Y\), \(Z\) are given functions of \(x\), \(y\), \(z\), then this equation, together with the equation of the surface, tells us the curve the string must have for equilibrium.

\SecKey{1.2-s285}§ 285. \Sp{Addition}. From the equation of the surface, \(F=0\), we get
\[\frac{dF}{dx}dx+\frac{dF}{dy}dy+\frac{dF}{dz}dz=0,\]
and hence, since \(u\), \(v\), \(w\) are proportional to the partial differential quotients of \(F\) with respect to \(x\), \(y\), \(z\), we also have
\[udx+vdy+wdz=0.\]

If therefore we multiply equations \Go{en-eq-1938-14}{(14)} respectively by \(dx\), \(dy\), \(dz\) \NFolio{MB3}{416}and then add them, we get, as in \Go{en-1.2-s283}{§ 283}, \emph{a}, for a free string,
\[Xdx+Ydy+Zdz+dT=0.\]

Consequently, if the only forces putting the string laid over the surface in tension act on its beginning and end, so that \(X\), \(Y\), \(Z\) equal zero, then also \(dT=0\). That is, \emph{the tension is constant from one point of the string to the next.} In this case equations \Go{en-eq-1938-14}{(14)} can be written
\[\EqKey{en-eq-1942-14S}Ruds=-Td\xi, \quad Rvds=-Td\eta, \quad Rwds=-Td\zeta, \tag{14*}\]
where \(\xi\), \(\eta\), \(\zeta\) have the meaning given in \Go{en-1.2-s282}{§ 282}. It follows that
\[u(\eta d\zeta-\zeta d\eta)+v(\zeta d\xi-\xi d\zeta)+w(\xi d\eta-\eta d\xi)=0.\]

The straight line through the point \((x, y, z)\) whose projections on the \(x\)-, \(y\)-, and \(z\)-axes are in the ratio \(u\), \(v\), \(w\), that is, the normal to the surface at the point \((x, y, z)\), therefore lies in the plane of curvature of the string curve (\Go{en-1.2-s282}{§ 282}). In other words, \emph{at every point of the string its plane of curvature is normal to the surface.}

Finally, if we add the squares of equations \Go{en-eq-1942-14S}{(14*)}, then, since \(u\), \(v\), \(w\) are the cosines of the three angles a straight line makes with the coordinate axes and hence \(u^{2}+v^{2}+w^{2}=1\), we get
\[R^{2}=\frac{T^{2}(d\xi^{2}+d\eta^{2}+d\zeta^{2})}{ds^{2}}=\frac{T^{2}}{r^{2}}\text{ (§. 283, \emph{a})},\]
that is, \emph{the pressure of the surface is equal to the tension divided by the radius of curvature}. --- All this agrees with the results already found in \Go{en-1.2-s272}{§ 272} and \Go{en-1.2-s273}{§ 273}.

\SecKey{1.2-s286}§ 286. The force \(P\) in the expression \(Pds\) is, as we already observed (\Go{en-1.2-s274}{§ 274}, \emph{b}), the resultant of forces acting in parallel directions on a line of length \(1\), such that every element of that line of the same length as the element \(ds\) of the string is subject to the same force as this \(ds\). But in reality every element of the string is a small \Sp{physical body} and as such has a certain \Sp{mass}. And since gravity and the other forces found in nature are distributed over all the particles of a body in proportion to their masses, we usually determine the force acting on an element of the string by specifying the strength of the force for a mass equal to \(1\). That is, we assume that in a body whose mass equals \(1\), every particle of the same mass as the string element experiences \NFolio{MB3}{417}a force equal in magnitude to that on this element, acting in a parallel direction, and we find the resultant of all these parallel forces.

If the force \(P\) has this latter meaning, we must multiply it by the mass of the element to find its effect on the element \(ds\). If the element has \Sp{density} \(\varrho\) and its cross section perpendicular to its length is \(\varepsilon\), its mass is \(\varrho\varepsilon ds\). Thus \(P\varrho\varepsilon ds\) is the expression to substitute for the previous \(Pds\). Likewise, we must replace the earlier \(X\), \(Y\), \(Z\) by the same quantities multiplied by \(\varrho\varepsilon\). Here \(\varrho\) and \(\varepsilon\), being quantities that in general vary from one point of the string to the next, are functions of the length \(s\) of the string measured from its beginning to the point \((x, y, z)\), and so are functions of \(x\), \(y\), \(z\) themselves.

\ShortRule
\Head{\HeadMark{1.2-h1948}{On the Catenary}On the Catenary}
\SecKey{1.2-s287}§ 287. Let us now apply the general theory of equilibrium of a perfectly flexible string that we have developed so far to the simple case \emph{where all the forces acting on the elements of the string are parallel, and the string itself is free to move except at its two fixed endpoints.} For this purpose, set the coordinate system so that the \(y\)-axis is parallel to the forces. Then \(X=0\), \(Z=0\) throughout, and therefore \(\int Xds=A\), \(\int Zds=C\), where \(A\) and \(C\) are constants still to be determined. By formulas \Go{en-eq-1907-4}{(4)} in \Go{en-1.2-s280}{§ 280} we get
\[\frac{dx}{A}=\frac{dy}{\int Yds}=\frac{dz}{C}.\]
Integrating once more gives
\[Az=Cx+D,\]
that is, \emph{the curve of the string lies in a plane parallel to the \(y\)-axis and hence to the forces.} Take this plane to be that of \(x\), \(y\). Since \(z=0\) is its equation, we have \(C=0\) and \(D=0\), and need consider only the equation
\[\frac{dx}{A}=\frac{dy}{\int Yds}\text{ or }\int Yds=Ap,\text{ where }p=\frac{dy}{dx}.\]
If \(Y\) is given as a function of \(x\) and \(y\), this equation yields the equation of the curve of the string, or, conversely, if the curve is given, it yields the function \(Y\).

\NFolio{MB3}{418}The tension \(T\) of the string at the point \((x, y)\) is composed of the two parts \(U=-\int Xds=-A\) and \(V=-\int Yds=-Ap\) parallel to the \(x\)- and \(y\)-axes (\Go{en-1.2-s280}{§ 280}). Hence
\[T=-A\sqrt{1+p^{2}}=-A\frac{ds}{dx}.\]

The tension at any point is therefore inversely proportional to the sine of the angle that the tangent to the string there makes with the \(y\)-axis, that is, with the direction of the forces.

Let \(NK\) and \(N'K'\) (cf. \Go{en-fig-MB3_418.79}{Fig. 79}) be tangents to the string at two points \(N\) and \(N'\). If they meet a straight line \(IKK'\) drawn parallel to the forces at \(K\) and \(K'\), and meet one another at \(L\), then the tensions at \(N\) and \(N'\) are in the ratio of the sines of \(IK'N'\) and \(IKN\), and hence also in the ratio of \(KL\) and \(K'L\). This is the following proposition.

\emph{In a triangle two of whose sides touch a string in equilibrium under the action of parallel forces, with the third side parallel to those forces, the two sides are in the ratio of the tensions of the string at the points of contact.}

\Figs{\OneFig{MB3_418.79}{79}}
\SecKey{1.2-s288}§ 288. The commonest and most interesting case in practice is that of a string with the same thickness and density everywhere, acted on by gravity. The curve the string forms under these circumstances is \Sp{the catenary} par excellence. As gravity acts equally on equal masses, vertically from above downward, if we call its effect on a portion of the string of length \(1\), or the weight of that portion, \(g\), then \(g\) is a constant quantity. Taking the positive direction of the \(y\)-axis to be vertically upward, we must put \(Y=-g\). This gives \(\int Yds=-gs+B\), and the equation of condition above becomes
\[-gs+B=Ap.\]

We are still free to choose the point from which the length of the string is measured, positively in one direction and negatively in the other. Let us take the point \(S\) (cf. \Go{en-fig-MB3_419.80}{Fig. 80}) where the tangent to the curve is horizontal, and thus \(p=0\). \NFolio{MB3}{419}Since \(s\) and \(p\) are thus to vanish together, we also have \(B=0\) for the constant, and the equation reduces to
\[hs=p\]
if we further put \(-\frac{g}{A}=h\).

This, then, is the equation of the catenary in its simplest possible form. It relates the arc \(s\) measured from \(S\) to the trigonometric tangent \(p\) of the angle between the tangent to the curve and the horizontal \(x\)-axis. Since according to the equation any two equal and opposite values of \(s\) go with equal and opposite values of \(p\), a vertical through \(S\) clearly divides the curve into two symmetric halves. Thus \(S\) is the \Sp{vertex} of the catenary in the same sense as for other geometric curves.

\Figs{\OneFig{MB3_419.80}{80}}
In words, then, the equation \(hs=p\) would read as follows.

\emph{Any arc of a catenary measured from its vertex is proportional to the trigonometric tangent of the angle between the tangent at the endpoint of the arc and the tangent at the vertex.}

Moreover, since the curve of a string in equilibrium always turns its convex side in the direction in which the forces act (cf. \Go{en-1.2-s274}{§ 274}, \emph{e}), the catenary is convex downward, and the vertex \(S\), where the tangent is horizontal, must be the lowest point of the curve.

\SecKey{1.2-s289}§ 289. To be able to construct the catenary, let us also derive its equation in the rectangular coordinates \(x\) and \(y\). For this purpose, let the angle that the tangent to the curve at the point \((x, y)\) makes with the \(y\)-axis be \(\psi\). Then
\[dx=ds\cdot \sin\psi, \quad dy=ds\cdot \cos\psi, \quad p=\operatorname{cotg}\psi.\]

The differential equation \(hds=dp\) of the preceding equation \(hs=p\) thus becomes \NFolio{MB3}{420}\[\frac{hdx}{\sin\psi}=\frac{hdy}{\cos\psi}=-\frac{d\psi}{\sin\psi^{2}},\]
and hence
\[hdx=-\frac{d\psi}{\sin\psi}, \quad hdy=-\frac{d\sin\psi}{\sin\psi^{2}},\]
from which by integration we get
\[hx=-\log\operatorname{tang}\frac{1}{2}\psi+c, \quad hy=\frac{1}{\sin\psi}+c'.\]
The values of the constants \(c\) and \(c'\) depend on the choice of origin of coordinates. For simplicity, choose it so that \(c\) and \(c'\) become zero. Thus at \(\psi=90^{\circ}\), that is, at the vertex, we have \(x=0\) and \(y=1:h\), so that the origin \(O\) lies vertically below the vertex at a distance \(OS=1:h\) from it. The two preceding equations now become
\[hx=-\log\operatorname{tang}\frac{1}{2}\psi\text{ or }\operatorname{tang}\frac{1}{2}\psi=e^{-hx},\]
where \(e\) denotes the base of natural logarithms, and
\[hy=1:\sin\psi=\frac{1}{2}(\operatorname{cotg}\frac{1}{2}\psi+\operatorname{tang}\frac{1}{2}\psi).\]
Hence, if we eliminate \(\psi\),
\[hy=\frac{1}{2}\left(e^{hx}+e^{-hx}\right),\]
or in still simpler form,
\[hy=\cos(hx\sqrt{-1}).\]

This, then, is the desired equation of the catenary between \(x\) and \(y\). The line \(1:h\) --- for \(h\) has dimension \(-1\) --- expresses the \Sp{parameter} of the curve. We will call the present \(x\)-axis, the horizontal line lying one parameter below the vertex, the \Sp{directrix} of the catenary.

\SecKey{1.2-s290}§ 290. \Sp{Additions}. \emph{a}) Since changing the value of \(x\) to its opposite leaves the value of \(y\) unchanged in the equation we found, this confirms the observation above (\Go{en-1.2-s288}{§ 288}) that the \(y\)-axis divides the curve symmetrically.

\emph{b}) The catenary is a rectifiable curve. For the arc \(s\) measured from the vertex we have
\[hs=p=\operatorname{cotg}\psi=\frac{1}{2}(\operatorname{cotg}\frac{1}{2}\psi-\operatorname{tang}\frac{1}{2}\psi),\]
hence
\[hs=\frac{1}{2}\left(e^{hx}-e^{-hx}\right),\]
\NFolio{MB3}{421}or
\[hs=-\sqrt{-1}\cdot \sin(hx\sqrt{-1}).\]

Thus, with the parameter taken as the unit of length, just as the ordinate \(y\) is the cosine of the abscissa taken as imaginary, so the arc \(s\) is the sine of that same imaginary quantity taken with a negative imaginary factor\Fn{This observation leads to countless relations for the catenary, for it lets us turn any trigonometric formula into such a relation. For example, from the formulas expressing the sine and cosine of the difference of two arcs in terms of the sines and cosines of the arcs themselves, we find the following theorem. \NPar Let \(O\) (cf. \Go{en-fig-MB3_419.80}{Fig. 80}) be the point of the directrix below the vertex \(S\), let \(M_1\) and \(N_1\) be any two other points on the directrix, and let \(P_1\) be a third point on it positioned so that \(OP_1=M_1N_1\). If \(M\), \(N\), \(P\) are the points on the catenary above \(M_1\), \(N_1\), \(P_1\), we have
\[\begin{aligned} SO\cdot SP&=SN\cdot MM_1-SM\cdot NN_1, \\ SO\cdot PP_1&=MM_1\cdot NN_1-SM\cdot SN. \end{aligned}\]
\NPar Similarly, the trigonometric formula \(\cos a^{2}+\sin a^{2}=1\) gives the equation \(MM_1^{2}-SM^{2}=SO^{2}\), and so on.}.

From the values of \(y\) and \(s\) expressed in terms of \(x\) we also find
\[h(y+s)=e^{hx}, \quad h(y-s)=e^{-hx},\]
and from these
\[h^{2}(y^{2}-s^{2})=1.\]
In other words,

\emph{The square of an arc of a catenary measured from the vertex is equal to the square of the distance of the endpoint of the arc from the directrix less the square of the parameter.}

\emph{c}) Differentiating the last equation gives
\[ydy=sds,\]
and since
\[hsdx=dy\text{ (§. 288)},\]
we also have
\[hydx=ds\]
and
\[h\int ydx=s.\]
In other words,

\emph{The area bounded by an arc of a catenary, the perpendiculars dropped from the endpoints of the arc to the directrix, and the portion of the directrix between them equals the product of the arc and the parameter and is therefore proportional to the arc itself.}

\SecKey{1.2-s291}\NFolio{MB3}{422}§ 291. The tension \(T\) of the catenary at the point \((x, y)\) is \(=-A\sqrt{1+p^{2}}\) (\Go{en-1.2-s287}{§ 287}). But by \Go{en-1.2-s288}{§ 288} we have \(A=-g:h\), and \(p=hs=\operatorname{cotg}\psi\) (\Go{en-1.2-s289}{§ 289}), hence
\[T=\frac{g}{h}\sqrt{1+h^{2}s^{2}}=\frac{g}{h\sin\psi}=gy.\]

At the vertex \(s=0\), and so the tension there \(=g:h\). If we denote it by \(\tau\), then
\[T^{2}=\tau^{2}+g^{2}s^{2}.\]

\emph{The tension is therefore least at the vertex, and the difference between the squares of the tensions at the vertex and at any other point of the catenary equals the square of the weight of the part of the chain between the two points.}

The correctness of this equation is also clear from the fact that all the forces acting on a portion \(SM\) of the catenary starting at the vertex \(S\) (cf. \Go{en-fig-MB3_419.80}{Fig. 80} on p. 419) still balance when they are brought to one and the same point parallel to their directions. These forces are the tensions \(\tau\) and \(T\) at \(S\) and \(M\), and the resultant \(gs\) of all the effects of gravity on the portion of string between \(S\) and \(M\). But the lines of action of \(\tau\) and \(gs\) meet at right angles. Hence, etc.

The other equation for the tension, \(T=gy\), shows \emph{that the tension at any point \(M\) of the catenary equals the weight of a part of the string whose length is the distance of \(M\) from the directrix. The equilibrium of the string forming the catenary is therefore undisturbed if we pass it over an infinitesimal pulley placed at \(M\) and let it hang freely down to the directrix.}

\emph{If, therefore}, as we can infer conversely, \emph{a string laid over two infinitesimal pulleys is in equilibrium with both ends hanging freely, the two ends lie on a horizontal line, namely on the directrix of the catenary formed by the middle portion of the string between the pulleys.}

\SecKey{1.2-s292}§ 292. \Sp{Additions}. \emph{a}) It follows immediately from the last theorem \emph{that if we hang a string closed on itself over two infinitesimal pulleys \(A\) and \(B\)} (cf. \Go{en-fig-MB3_423.81}{Fig. 81}), \emph{the two catenaries \(ASB\) and \(AS'B\) that it thus forms have a common directrix.} For if we let a string hang freely from one of the two pulleys, \(A\), with a length \NFolio{MB3}{423}\(AC\) such that its weight equals the tension at the point \(A\) of the closed string, then, since \(A\) must be regarded as a point common to the two catenaries, the horizontal line \(CD\) through \(C\) will be the directrix of both catenaries.

\emph{b}) Let \(D\) be the foot of the perpendicular dropped from the other pulley \(B\) to the common directrix, and \(S\), \(S'\) the vertices of the two catenaries. Then
\[CA^{2}-AS^{2}=DB^{2}-SB^{2}\]
is equal to the square of the parameter of the catenary \(ASB\) (\Go{en-1.2-s290}{§ 290}, \emph{b}), and likewise
\[CA^{2}-AS'^{2}=DB^{2}-S'B^{2},\]
so
\[(SB+AS)(SB-AS)=(S'B+AS')(S'B-AS').\]

\Figs{\OneFig{MB3_423.81}{81}}
If we now draw through the lower of the two pulleys, say \(A\), a horizontal line that meets the catenaries \(ASB\) and \(AS'B\) at \(U\) and \(U'\), the arcs satisfy \(AS=SU\) and \(AS'=S'U'\). The last equation we found then becomes
\[ASB\cdot UB=AS'B\cdot U'B.\]
In other words,

\emph{If a string closed on itself is hung over two infinitesimal pulleys, the lengths of the two catenaries it forms are inversely proportional to those of the parts above the horizontal line drawn through the lower pulley.}

\emph{c}) Just as at the point \((x, y)\) of the catenary the tension is \(T=gy\), at any other point \((x', y')\) of the curve it is \(gy'\). Hence, if we call the latter tension \(T'\), we have
\[T'-T=g(y'-y),\]
an equation that also follows directly by integrating equation \Go{en-eq-1924-8}{(8)} in \Go{en-1.2-s283}{§ 283} if, as in the present case, we put \(X=0\), \(Y=-g\), \(Z=0\) in it. The equation states that the difference between the tensions at two points of the string forming the catenary equals the weight of a portion of that same string whose length measures the height of one point above the other.

\NFolio{MB3}{424}This theorem can also be shown without using the theory developed so far, by a simple argument. --- Let \(M\) and \(N\) (cf. \Go{en-fig-MB3_419.80}{Fig. 80} on p. 419) be two points of a catenary, \(M\) the lower and \(N\) the higher, and let \(L\) be a third point on the vertical through \(M\) and on the horizontal through \(N\). Fix three infinitesimal pulleys at \(M\), \(N\), and \(L\), and lay a straight horizontal support from \(L\) to \(N\). Then pass the part of the string beyond \(N\) over the pulley \(N\) and the support \(NL\) as far as \(L\), and take the part extending beyond \(M\) underneath the pulley \(M\) and vertically as far as \(L\) as well. Join it to the first part over the pulley at \(L\), so that we have a string closed on itself and laid over three pulleys. Now if this string, left to itself, is at rest --- for to suppose that it moves continuously would contradict the impossibility of such a motion --- then each of its three parts will still have its previous shape. This is obvious for \(LN\). And if the part hanging freely from \(L\) to \(M\) were curved, then, since \(L\) and \(M\) lie on a vertical, part of \(LM\) would have to turn its concave side downward, which is impossible because gravity acts downward. The free portion from \(M\) to \(N\) will therefore still have its original length and hence its original shape. For we may surely grant as an axiom that a heavy string of given length suspended by its ends at two points has only one shape in which it is in equilibrium.

Since the portion \(MN\) of the string still has its original shape, its tensions at \(M\) and \(N\), which we call \(T\) and \(T'\), are also unchanged. By \Go{en-1.2-s270}{§ 270}, the tension at every point of \(LN\), including \(L\), is as great as at \(N\) itself and therefore equals \(T'\). For the gravity acting on the portion \(NL\) is counteracted by the horizontal support on which it lies, and so it cannot affect the tension. On the other hand, the tension at \(L\), as at every other point of \(ML\), would be as great as at \(M\) and hence equal to \(T\) if the portion \(ML\) of the string had no weight. But because gravity acts on it as well, the tension at \(L\) equals the tension at \(M\) plus the weight of \(ML\). Thus \(T'=T+g\cdot ML\), as was to be shown.

\emph{d}) Let \(\tau\), as in \Go{en-1.2-s291}{§ 291}, be the tension at the vertex \(S\) and \(T\) the tension at any other point \(M\). If, relative to \NFolio{MB3}{425}an arbitrary horizontal line drawn below \(S\) in the plane of the catenary and taken as the \(x\)-axis, the ordinates of \(S\) and \(M\) are \(f\) and \(y\), then \(T-\tau=g(y-f)\). Further, if we put the arc \(SM=s\), we have \(T^{2}=\tau^{2}+g^{2}s^{2}\). Eliminating \(T\) from these two equations gives
\[[\tau+g(y-f)]^{2}=\tau^{2}+g^{2}s^{2},\]
or, more simply, if we place the horizontal axis of abscissae so that \(gf=\tau\),
\[y^{2}=f^{2}+s^{2}.\]

Now, as just shown and as shown in \Go{en-1.2-s291}{§ 291}, the two equations for \(T\) can be derived directly from the nature of the catenary without using infinitesimal calculus. Thus we have reached the equation of the catenary itself between \(y\) and \(s\) in just as simple a way. It hardly needs saying that \(f\) is the parameter expressed above by \(1:h\).

\emph{e}) The fundamental equation \(hs=p\) (\Go{en-1.2-s288}{§ 288}) can also be derived in an entirely elementary way. For the tension \(T\), which makes the angle \(\psi\) with the \(y\)-axis, is the resultant of the tension \(\tau\) and the force \(gs\), if we take the latter two to act in the positive directions of the \(x\)- and \(y\)-axes. Thus
\[T\sin\psi=\tau, \quad T\cos\psi=gs,\]
and hence
\[\cot\psi=\frac{gs}{\tau},\text{ i.e. }p=\frac{s}{f}=hs.\]

\emph{f}) From equation \Go{en-eq-1927-12}{(12)} in \Go{en-1.2-s283}{§ 283}, since \(P=-g\), \(\varphi=-\psi\), and \(T\sin\psi=\tau\), we have
\[r=\frac{T}{P\sin\varphi}=\frac{T^{2}}{g\tau}=\frac{T^{2}}{h\tau^{2}}.\]

\emph{The catenary therefore has the further remarkable property that at each of its points the radius of curvature is proportional to the square of the tension.}

\emph{At the vertex, where \(T=\tau\), we have \(r=1:h\)}, that is, \emph{the radius of curvature at the vertex equals the parameter.}

\SecKey{1.2-s293}§ 293. \Sp{Problem}. \emph{A string of uniform weight per unit length and of given length \(l\) is fastened by its ends to two given fixed points \(M\) and \(N\)} (cf. \Go{en-fig-MB3_419.80}{Fig. 80} on p. 419). \emph{Determine the elements of the catenary it forms.}

\Sp{Solution}. The curve lies in the vertical plane through \(M\) and \(N\). Take a rectangular coordinate system in this plane, with the directrix of the catenary \NFolio{MB3}{426}as the axis of abscissae and the point \(O\) on the directrix vertically below the vertex \(S\) as the origin of abscissae. In this system let \(x\), \(y\) be the coordinates of \(M\) and \(x+a\), \(y+b\) the coordinates of \(N\). Further, let the parameter of the catenary be \(1:h\) and set the arc \(SM=s\), so that the arc \(SN=s+l\), taking the arcs \(s\) and \(l\) to be positive if their projections on the \(x\)-axis are positive. Then by \Go{en-1.2-s290}{§ 290}, \emph{b}, for the point \(M\) we have
\[\left\{\begin{aligned} &h(y+s)=e^{hx}, \\ &h(y-s)=e^{-hx}, \end{aligned}\right. \tag{\emph{a}}\]
and likewise for the point \(N\)
\[\left\{\begin{aligned} &h(y+b+s+l)=e^{h(x+a)}, \\ &h(y+b-s-l)=e^{-h(x+a)}. \end{aligned}\right. \tag{\emph{b}}\]

Now the given relative position of \(M\) and \(N\) determines \(a\) and \(b\). They are the coordinates of \(N\) in a system whose origin is \(M\) and whose axis of abscissae is the horizontal line through \(M\) in the vertical plane through \(MN\). In the same system \(-x\) and \(-y\) are the coordinates of \(O\), and thus \(-x\) and \(-y+(1:h)\) are the coordinates of the vertex. If, therefore, we eliminate the arc \(s\) from the four equations (\emph{a}) and (\emph{b}) and express the three unknowns \(h\), \(x\), \(y\) in terms of the given quantities \(l\), \(a\), \(b\), we can determine the size and position of the catenary and thereby solve the problem. The calculation is as follows.

Subtracting equations (\emph{a}) from (\emph{b}) gives
\[\left\{\begin{aligned} &h(b+l)=e^{hx}(e^{ha}-1), \\ &h(b-l)=e^{-hx}(e^{-ha}-1), \end{aligned}\right. \tag{\emph{c}}\]
and from these
\[h^{2}(l^{2}-b^{2})=e^{-ha}(e^{ha}-1)^{2},\]
or, if we set
\[\text{(\emph{d})}\quad \frac{\sqrt{l^{2}-b^{2}}}{a}=c\text{ and }\text{(\emph{e})}\quad ah=z,\]
\[c=\frac{1}{z}(e^{\frac{1}{2}z}-e^{-\frac{1}{2}z}). \tag{\emph{f}}\]

To find the unknown \(z\) from the quantity \(c\) given by \(l\), \(a\), \(b\), we must either proceed by trial or construct a table giving the corresponding value of \(z\) for each value of \(c\).

Once we have thus solved the transcendental equation (\emph{f}), determining the unknowns \(h\), \(x\), and \(y\) presents no difficulty \NFolio{MB3}{427}any longer. For \(h\) then follows from (\emph{e}), \(x\) from one of equations (\emph{c}), and \(y\) from the equation \(2hy=e^{hx}+e^{-hx}\) (\Go{en-1.2-s289}{§ 289}), which follows by adding equations (\emph{a}).

\SecKey{1.2-s294}§ 294. \Sp{Additions}. \emph{a}) Expanding the transcendental function of \(z\) in a series gives
\[1+\frac{z^{2}}{1\cdot 2\cdot 3\cdot 2^{2}}+\frac{z^{4}}{1\cdot 2\cdot 3\cdot 4\cdot 5\cdot 2^{4}}+\ldots.\]

By equation (\emph{f}), therefore, we must have \(c>1\), and so, by (\emph{d}), \(l^{2}>a^{2}+b^{2}\). This also follows from the fact that \(\sqrt{a^{2}+b^{2}}\) is the chord of the arc \(l\).

\emph{b}) If we put \(b=0\) and \(a=1\), then by (\emph{d}) and (\emph{e}) we have \(l=c\) and \(h=z\). The table to be constructed from (\emph{f}) therefore gives first and directly the parameter \(1:z\) of a catenary whose length equals \(c\) and whose points of suspension, because \(b=0\), lie on a horizontal line at a distance \(a=1\) from each other. Thus determining the parameter of a chain suspended at any two points always reduces to the simple case in which the straight line through the two points of suspension is horizontal.

\emph{c}) More generally, we see from equations (\emph{d}), (\emph{e}), and (\emph{f}) that the required parameter \(1:h\) depends only on \(a\) and \(\sqrt{l^{2}-b^{2}}\). Hence the catenary determined by \(l\), \(a\), \(b\) has the same parameter as another whose points of suspension lie on a horizontal line a distance \(a\) apart and whose length is \(\sqrt{l^{2}-b^{2}}\).

Suppose, then, that several strings of uniform weight per unit length are fastened at a point \(P\) (cf. \Go{en-fig-MB3_427.82}{Fig. 82}) and run straight from there to points \(\ldots\) \(N_{\prime}\), \(N\), \(N'\), \(N''\) \(\ldots\) on a vertical line. If we then move the point \(P\) in a horizontal plane closer to this vertical, say to \(M\), the catenaries into which the strings now curve have \Sp{equal parameters}. If imagined extended indefinitely, they are therefore \Sp{equal and similar}. For if the horizontal plane containing \(P\) and \(M\) meets the vertical at \NFolio{MB3}{428}\(N\), then for the different catenaries we have \(a=MN\) and \(l^{2}-b^{2}=PN_{\prime}^{2}-NN_{\prime}^{2}=PN^{2}=PN'^{2}-NN'^{2}=\ldots\).

\Figs{\OneFig{MB3_427.82}{82}}
The vertices of all these catenaries themselves lie on a catenary whose vertex is \(M\) and whose parameter is the same as theirs, but whose position is inverted, so that \(M\) is the highest point. A very simple argument, quite independent of the nature of the catenary, shows this. If we turn the arc \(S_{\prime}TM\) of a catenary whose vertex is \(S_{\prime}\) through half a revolution in its plane about the midpoint of its chord \(S_{\prime}M\) until it reaches the position \(MSS_{\prime}\), then \(S_{\prime}\) and \(M\) exchange places and the vertex is now at \(M\). Consequently, if we draw in the plane of a catenary \(S_{\prime}TM\) a second catenary with the same parameter, inverted relative to the first and having any point \(M\) of the first as its vertex, this second catenary passes through the vertex \(S_{\prime}\) of the first.

\SecKey{1.2-s295}§ 295. In the general theory of equilibrium of a string developed above, \Go{en-1.2-s284}{§ 284} also considered the case of a string lying on a fixed surface and therefore lacking complete freedom to move. To give an easy example of the use of the formulas developed for this case, let us suppose that a string of uniform weight per unit length lies on a plane inclined to the horizontal. For simplicity of calculation, take this plane to be the plane of \(x\), \(y\). Let the \(x\)-axis in it be horizontal, so that the plane of \(y\), \(z\) is vertical and the angle between a vertical line and the plane of the string equals that between the vertical and the \(y\)-axis. Call this angle \(\alpha\), taking the upward vertical direction as positive, and let \(-g\), as before, denote gravity.

Resolved along the \(x\)-, \(y\)-, and \(z\)-axes, gravity accordingly gives the three forces \(X=0\), \(Y=-g\cos\alpha\), \(Z=-g\sin\alpha\). Now the equation of the plane of \(x\), \(y\), in which the string lies, is \(z=0\), so (\Go{en-1.2-s284}{§ 284}) \(F=z\) and \(u=0\), \(v=0\), \(w=1\). With these values of \(X\), \(Y\), \(Z\), \(u\), \(v\), \(w\), the equations there become
\[\begin{gathered} d\left(T\frac{dx}{ds}\right)=0, \quad -g\cos\alpha\cdot ds+d\left(T\frac{dy}{ds}\right)=0, \\ -g\sin\alpha\cdot ds+Rds=0. \end{gathered}\]

The first two are the same as those we find for a string that is free and does not lie on a surface, when the \(y\)-axis is vertical, except that the constant \NFolio{MB3}{429}\(g\) here has the additional factor \(\cos\alpha\). But by \Go{en-1.2-s293}{§ 293} the shape of the curve of a string hanging freely from two points is independent of the value of this constant. We therefore conclude as follows.

\emph{If the ends of a string of uniform weight per unit length lying on an inclined plane are fastened to two points of the plane, the curve it forms on the plane is the same catenary it takes up when the plane is rotated about a horizontal line in it into a vertical position, ending its action on the string.}

Rotating the plane about a horizontal axis drawn in it therefore leaves the string curve unchanged. This is clear already from the fact that at every instant of the rotation equal elements \(ds\) of the string are acted on in the plane by equal forces \(-g\cos\alpha\cdot ds\) normal to the axis of rotation. For the same reason, at every inclination of the plane produced by the rotation, the tensions at the different points of the string (given by \(gy\) when the plane is vertical) stand in the same ratios to one another. But from one inclination to the next the tension at one and the same point is proportional to the sine of the inclination to the horizontal, \((90^{\circ}-\alpha)\), and therefore vanishes altogether when the plane is horizontal.

Finally, notice that by the third equation the inclined plane experiences from each element \(ds\) of the curve a pressure normal to it equal to the weight \(gds\) of the element multiplied by the cosine of the inclination.

\ShortRule
\Head{\HeadMark{1.2-h2012}{Chapter Seven. Analogy between the Equilibrium of a String and the Motion of a Point}Chapter Seven.\NL Analogy between the Equilibrium of a String and the Motion of a Point.}
\SecKey{1.2-s296}§ 296. Surely many people will already have noticed a resemblance in several respects \Sp{between the equilibrium of a string and the motion of a material point}. For example, just as a string acted on by forces only at its ends extends \NFolio{MB3}{430}in a straight line, so a point acted on only by an initial impulse proceeds in a straight line. In the same way, just as a string stretched over a curved surface forms the shortest line that can be drawn on the surface from one point to another, so a point set in motion on a surface by an impulse chooses the shortest line in its motion, and from one point to the next its speed remains constant, just as the tension does in the other case, and so on. Yet I do not remember coming across a comparison of these theories of equilibrium and motion anywhere. Such a comparison is interesting in itself, and it also seems to me that each theory can gain from the other, especially the theory of equilibrium from that of motion. In this chapter I will therefore develop more fully the connection between the two theories and show how each theorem of one has its counterpart in the other.

\SecKey{1.2-s297}§ 297. Let \(A_{\prime}A\), \(AA'\), \(A'A''\), \(\ldots\) (cf. \Go{en-fig-MB3_430.83}{Fig. 83}) be several successive elements of a string on which forces are in equilibrium. Let the forces acting on these elements be \(P_{\prime}\cdot A_{\prime}A\), \(P\cdot AA'\), \(P'\cdot A'A''\), \(\ldots\), respectively (\Go{en-1.2-s280}{§ 280}). Because the elements are infinitesimal, we can picture these forces as applied at any points of the elements. Thus let \(A_{\prime}\), \(A\), \(A'\), \(\ldots\) be the respective points of application of the forces and \(A_{\prime}B_{\prime}\), \(AB\), \(A'B'\), \(\ldots\) their directions. Finally, let \(T_{\prime}\), \(T\), \(T'\), \(\ldots\) be the tensions of the elements \(A_{\prime}A\), \(AA'\), \(A'A''\), \(\ldots\).

\Figs{\OneFig{MB3_430.83}{83}}
Accordingly, at the point \(A\) the forces \(T_{\prime}\), \(P\cdot AA'\), and \(T\) in the directions \(AA_{\prime}\), \(AB\), and \(AA'\) are in equilibrium. Consequently, the first two forces taken in the directions \(A_{\prime}A\), \(BA\) are equivalent to the third in the direction \(AA'\). Suppose, then, that a body treated as a material point is moving in the direction \(A_{\prime}A\) and receives at \(A\) an impulse imparting to it a velocity in the direction \(BA\) whose magnitude stands to its speed along \(A_{\prime}A\) as \(T_{\prime}\) stands to \(P\cdot AA'\). The body then proceeds along \(AA'\) with a speed proportional to the tension \(T\). In the same way, a new impulse received at \(A'\), imparting a velocity in the direction \(B'A'\) proportional to \(P'\cdot A'A''\) in the same ratio as before, will cause the body \NFolio{MB3}{431}to move along \(A'A''\) with a speed proportional to the tension \(T'\), and so on. Thus, if new impulses keep acting according to the same law as the preceding ones, the point will describe one element of the string after another with a speed everywhere proportional to the tension.

The ratios of the lengths of the elements to one another are ours to choose and have no influence on the final result. To simplify the argument, let us make each element proportional to the tension in it, and hence also to the speed at which the point describes it. Then the time elements in which they are described are equal, each equal to \(dt\). The impulses, which now become proportional to \(P\cdot T\), \(P'\cdot T'\), \(\ldots\), follow one another at equal intervals of time \(dt\), and can therefore be regarded as the effects of an accelerating force proportional to \(P\cdot T\).

Now if \(Q\) denotes the accelerating force at \(A\), the velocity it produces in the first time element of its action is \(Qdt\). By the argument above, the ratio of this to the velocity of the body along \(A_{\prime}A\), which we call \(v\), is that of \(P\cdot AA'=Pds\) to \(T_{\prime}\) or \(T\). We therefore have
\[\frac{Qdt}{v}=\frac{Pds}{T},\]
so, since \(\frac{ds}{dt}=v\),
\[Q=\frac{Pv^{2}}{T}\]
and
\[\frac{Q}{v}:P=v:T.\]
This lets us find the force accelerating the body from the force on the string, its tension, and the speed of the body moving along the curve of the string.

Now if the initial direction and speed of motion of a body and the accelerating force are given, its subsequent path and its speed along that path are completely determined. Hence we conclude as follows.

\emph{If forces acting on a string along its whole length are in equilibrium, a body that starts moving in the curve of the string will continue along it, and its speed at every place will be proportional to the tension there, if the body is acted on in a direction opposite to the force on the string} \NFolio{MB3}{432}\emph{by an accelerating force which, when divided by the speed, stands to the force on the string as the speed does to the tension.}

\Sp{Addition}. We can also express the latter proportion as follows. \emph{The accelerating force must stand to the square of the speed as the force on the string stands to the tension.} Thus to have a greater speed we must have a greater accelerating force, in the duplicate ratio. --- More generally, if a body \(b\) moves in the same curve as another body \(a\), but at every point its speed is \(m\) times the speed \(a\) has there, the accelerating force driving \(b\) is \(mm\) times the force acting on \(a\).

\SecKey{1.2-s298}§ 298. From every equilibrium between forces acting on a string we can therefore infer a motion of a body, by putting the path of the body in place of the curve of the string, the speed of the body in place of the tension of the string, and the accelerating force on the body divided by its speed in place of the force on the string.

The simplest example of this is a string with forces acting and balancing only at its ends. Just as such a string takes the shape of a straight line and its tension has the same magnitude at every point, so a body driven by an instantaneous impulse proceeds in a straight line at constant speed.

Again, a string having any curve whatever as its shape is in equilibrium and everywhere has the same tension \(T\) if a force \(P=T:r\) acts on each of its points in the direction of the radius of curvature \(r\) from the concave to the convex side of the curve (\Go{en-1.2-s279}{§ 279}). Likewise, a body moves along any given curve at a constant speed \(v\) if an accelerating force \(Q\) drives it along the radius of curvature \(r\) from the convex to the concave side, with a magnitude such that \(Q:v=v:r\), and thus \(Q=v^{2}:r\).

Another remarkable example is provided by the curve called the catenary par excellence. The forces acting on the individual points of this curve are equal in magnitude and parallel to one another. So a body will move along a catenary if the accelerating force \(Q\) remains parallel to itself and \(Q:v\) is constant, that is, if \(Q\) is proportional to \(v\). From this and the other circumstances attending equilibrium of a chain we infer the following result.

\NFolio{MB3}{433}\emph{If a body is driven by an accelerating force directed vertically upward and proportional to its speed at each instant, the body describes a vertical catenary whose vertex is its lowest point. The speed of the body is then proportional to the tension of the chain and thus to the secant of the angle that a tangent to the curve makes with the horizontal} (\Go{en-1.2-s287}{§ 287}).

Further, since \(T=g:h\) at the vertex (\Go{en-1.2-s291}{§ 291}), where \(g\) denotes the now constant force \(P\), at the vertex of the catenary produced by motion we have \(v=Q:vh\) and consequently \(v^{2}:Q=1:h\). That is, \emph{the square of the speed at the vertex, divided by the accelerating force there, gives the parameter of the catenary.}

It is also very easy to confirm these results by direct calculation. For the assumed force, taking its direction parallel to the \(y\)-axis, the fundamental equations are
\[\frac{d^{2}x}{dt^{2}}=0, \quad \frac{d^{2}y}{dt^{2}}=av=\frac{ads}{dt}.\]
Integrating gives
\[\frac{dx}{dt}=b, \quad \frac{dy}{dt}=as+c,\text{ and hence }v=\frac{bds}{dx},\]
from which follows the proportionality of the speed to the secant of the inclination of the tangent. If we further put \(c=0\), and so measure the arc \(s\) from the point where \(dy=0\) and the tangent is therefore horizontal, we get
\[\frac{dy}{dx}=\frac{as}{b}.\]

But this is the differential equation of a catenary whose parameter is \(b:a\) and whose vertex is its lowest point (\Go{en-1.2-s288}{§ 288}). Since \(dy=0\) there and hence \(ds=dx\), giving \(v=b\), at the vertex we have \(Q=a\frac{ds}{dt}=ab\). Thus \(v^{2}:Q=b:a\), so the ratio equals the parameter. --- This too agrees with the result above.

\SecKey{1.2-s299}§ 299. Just as we can pass from the equilibrium of a string to the motion of a body, we can always infer from any curvilinear motion of a body the equilibrium of a string curved in the same way. In \Go{en-1.2-s297}{§ 297}, we inferred from the equilibrium of the forces \(T_{\prime}\), \(P\cdot AA'\), and \(T\) acting at the point \(A\) (cf. \Go{en-fig-MB3_430.83}{Fig. 83} on p. 430) in the directions \(AA_{\prime}\), \(AB\), and \(AA'\) that a body moving along \(A_{\prime}A\) with velocity \(v_{\prime}=cT_{\prime}\) and given at \NFolio{MB3}{434}\(A\) a velocity \(Qdt=cP\cdot AA'\) in the direction \(BA\) would proceed along \(AA'\) with velocity \(v=cT\), where \(c\) denotes a constant and \(dt\) the element of time in which the body traverses the element of space \(AA'\) \((=vdt)\). Conversely, from the fact that \(v\) is the resultant of the velocities \(v_{\prime}\) and \(Qdt\), we can infer equilibrium between \(T_{\prime}\), \(P\cdot AA'\), and \(T\). Further, just as the motion of a body is completely determined by its initial direction and speed and by the accelerating force, so the shape of a string and its tension at each point are completely determined if the position and tension of one element, and the forces acting on all of them, are given. Accordingly we can reverse the result found in \Go{en-1.2-s297}{§ 297} as follows.

\emph{If a body moves under an accelerating force, a string is in equilibrium in the curve described by the body and its tension at every place is proportional to the speed of the body, if an element of the string coincides with an element of the path of the body, if the force on the string everywhere acts in the opposite direction to the accelerating force, and if (\(PT:Q=T^{2}:v^{2}\), that is) the product of the force on the string and its tension stands to the accelerating force in a constant ratio equal to the duplicate ratio of the tension to the speed.}

For example, we know that a body under the action of gravity, which is constant and directed vertically downward, describes a parabola whose vertex is its highest point. We also know that at each point of the parabola the speed is proportional to the secant of the angle that the tangent drawn there makes with the horizontal, and that the square of the speed at the vertex, divided by gravity, equals half the parameter of the parabola.

\emph{Hence a string in the shape of a vertical parabola whose vertex is its highest point will be in equilibrium if at each of its points a force acts vertically upward and is inversely proportional to the tension. The tension of each element will then be proportional to the secant of the angle that the element makes with the horizontal, and the tension at the vertex divided by the force at the vertex (\(T:P=v^{2}:Q\)) will give half the parameter.}

If we want to confirm these results directly, we need only return to the formulas in \Go{en-1.2-s287}{§ 287} \NFolio{MB3}{435}\[\int Yds=A\frac{dy}{dx}\text{ and }T=-A\frac{ds}{dx},\]
which refer to the equilibrium of a string when forces \(Y\) parallel to the \(y\)-axis act on its points. The second equation already expresses the law of tension. Further, by our present hypothesis \(Y\) is to be inversely proportional to \(T\), so if we accordingly set \(Y=a:T\), we get
\[A\frac{dy}{dx}=a\int\frac{ds}{T}=-\frac{a}{A}\int dx=-\frac{ax}{A}+B,\]
and integrating once more gives
\[A^{2}y=C+ABx-\frac{1}{2}ax^{2},\]
or
\[A^{2}y=-\frac{1}{2}ax^{2},\]
if we take the point of the curve where \(dy:dx=0\) as the origin of coordinates. But this is the equation of a parabola with parameter \(2A^{2}:a\) and axis parallel to the \(y\)-axis, and whose branches extend toward the negative side of the \(y\)-axis if \(a\) is positive, that is, if the forces are directed toward the positive side of that axis.

Finally, since at the vertex \(ds=dx\), so that the tension there is \(T=-A\) and the accelerating force is \(Y=-a:A\), half the parameter is \(A:(a:A)\), that is, the tension at the vertex divided by the accelerating force there, as before.

\SecKey{1.2-s300}§ 300. If in what precedes we put the force acting on the element \(ds\) of the string equal to \(Pds\), and if, as usual, \(P\) is understood to be the total action on a mass equal to \(1\) (\Go{en-1.2-s286}{§ 286}), then we must imagine the mass of the string as distributed uniformly along its length so that parts of equal length are also equal in mass. If the mass is distributed nonuniformly, however, then with the same meaning of \(P\) we must put the force on the element \(ds\) equal to \(P\varrho\varepsilon ds\), where \(\varrho\varepsilon ds\) expresses the mass of the element (ibid.).

Using such a string with mass distributed nonuniformly, we can put the inference from motion to equilibrium made in \Go{en-1.2-s299}{§ 299} in a slightly different form. \NFolio{MB3}{436}For since \(P\varrho\varepsilon ds\) must now be in a constant ratio to \(Qdt\) (\Go{en-1.2-s299}{§ 299}), we can take \(P\) directly proportional to \(Q\), if we also take \(\varrho\varepsilon ds\) proportional to \(dt\), that is, the mass of the element of string proportional to the element of time and, more generally, the mass of each part of the string proportional to the time in which that part is described by the body. We thus get the following theorem.

\emph{From every motion of a body driven by an accelerating force, we can derive an equilibrium on a string by taking the curve described by the body as the curve of the string, taking the mass of each part of the string proportional to the time in which the body traverses it, and letting a force act at every point of the string proportional to the force accelerating the body there and directed oppositely. The tension of the string is then in a constant ratio to the speed of the body.}

\emph{If, therefore, a string suspended at two points has the shape of a vertical parabola with its vertex turned downward, and} (since in parabolic projectile motion the times are proportional to the horizontal projections of the arcs traversed) \emph{if the weight of each part of the string is in a constant ratio to the horizontal projection of that part, then the string is in equilibrium under the action of gravity.}

The planets revolving around the sun can serve as one more example. Each planet moves in an ellipse at one of whose foci the sun is situated. Its motion is such that the straight line drawn from the sun to the planet sweeps out equal areas of the ellipse in equal times. From this \Sp{Newton} inferred that the sun attracts the planet with a force inversely proportional to the square of the distance. We can therefore conclude as follows.

\emph{If a string closed on itself has an elliptical form, and the mass of each part is proportional to the area bounded by that part and by the straight lines drawn from its endpoints to one focus of the ellipse, and if a force acts away from that same focus on every point of the string in inverse proportion to the square of the distance of the point from the focus, then equilibrium holds. The tension at every point of the string is then inversely proportional to the perpendicular dropped from the focus to a tangent to the ellipse at that point.}

\SecKey{1.2-s301}\NFolio{MB3}{437}§ 301. Finally, let us examine the case where the string in equilibrium and the body in motion are \Sp{no longer completely free} and can move \Sp{on a given surface}. If a string is constrained to remain on a fixed surface and is in equilibrium there under the influence of the forces \(P\), we can also treat it as freely movable, with an additional force \(R\) everywhere normal to the surface and equal to the pressure of the surface. Now this equilibrium between all the forces \(P\) and \(R\) can be represented dynamically by a free motion along the curve of the string, with a speed \(v\) proportional to the tension \(T\) of the string and produced by two accelerating forces \(-Pv^{2}:T\) and \(-Rv^{2}:T\) proportional to \(PT\) and \(RT\). If we now introduce the fixed surface again for this motion, the motion is unhindered on the one hand because the surface contains the curve of the string and the path of the body is identical with it. On the other hand, we may omit the force \(-Rv^{2}:T\) normal to the surface. It thus becomes clear that the theorem in \Go{en-1.2-s297}{§ 297} still applies in full when the motion of the string and the motion of the body are confined to a fixed surface.

The same reasoning in reverse order shows that the theorems in \Go{en-1.2-s299}{§ 299} and \Go{en-1.2-s300}{§ 300}, in which we infer equilibrium from motion, still hold when movement is confined to a surface. In this case as in the preceding one, there is just one further point to notice. Just as the force on the string must act in the direction opposite to the force accelerating the body, so the pressure of the surface on the string and its pressure on the moving body must be opposite, and therefore the string and the body must be on opposite sides of the surface.

Take, for example, a string stretched over a convex surface, with no forces acting on it other than the equal tensions at its ends. Its tension is equal to those tensions at every other point too, and the string lies so that the whole of it, or at least each sufficiently small portion of it, is the shortest line that can be drawn on the surface between its endpoints (\Go{en-1.2-s272}{§ 272}). In the same way, a body set in motion on a concave surface by an initial impulse alone, without any accelerating forces, proceeds at constant speed and along the shortest path.

\NFolio{MB3}{438}To give an example for the converse case as well, let the path of a body driven by gravity along the upper side of a curved surface be known. Let its initial speed be zero, so that at every other point its speed is proportional to the square root of the distance traversed, measured vertically. Now turn the surface through half a revolution about a horizontal axis and, on the side now facing upward, lay a string of uniform thickness along the path of the body. Let the density of the string at each point vary inversely as the square root of the distance of that point from a horizontal plane passing through the starting point of the motion\Fn{For in this comparison \(dt\) is made proportional to \(\varrho\varepsilon ds\) (\Go{en-1.2-s300}{§ 300}), and since the string is to be of uniform thickness, with \(\varepsilon\) therefore constant, \(\varrho\) or the density becomes proportional to \(dt:ds\), that is, inversely proportional to the speed.}. Then, once its highest point has been fixed, the string will be in equilibrium under gravity, and its tension will everywhere be inversely proportional to its density.

\SecKey{1.2-s302}§ 302. The connection between equilibrium of a string and motion of a body, whose basis we clarified above by \Sp{geometric} reasoning, can also be expressed very simply with the aid of \Sp{analysis}.

By \Go{en-1.2-s280}{§ 280}, the equations for equilibrium of a string when the force \(Pds\) or \((Xds, Yds, Zds)\) acts on each element \(ds\), and \(T\) is the tension of the element, are
\[\int Xds+T\frac{dx}{ds}=0, \quad \int Yds+T\frac{dy}{ds}=0, \ldots.\]
For the motion of a body acted on by the accelerating force \(Q\) or \((X', Y', Z')\), on the other hand, the equations are
\[\frac{d^{2}x}{dt^{2}}=X', \ldots\text{ or }\frac{dx}{dt}=\int X'dt, \ldots,\]
that is,
\[-\int X'dt+v\frac{dx}{ds}=0, \ldots,\]
where \(v\) denotes the speed, equal to \(ds:dt\).

Thus in the equilibrium of a string the tension, always directed along the tangent to the curve of the string, is expressed by the integrals \(-\int Xds\), \(-\int Yds\), \(-\int Zds\) when resolved along the three coordinate axes. Similarly, in the motion of a \NFolio{MB3}{439}body, resolving the velocity, which by its nature has the tangential direction of the curve described by the body, leads to the three integrals \(\int X'dt\), \(\ldots\). Hence if the curve of the string is the same as the one described by the body, then for one and the same point of the curve, with the constants added by integration suitably determined,
\[\frac{\int Xds}{\int X'dt}=\frac{\int Yds}{\int Y'dt}=\frac{\int Zds}{\int Z'dt}=-\frac{T}{v}.\]

If we further take the speed on the one hand to be proportional to the tension on the other at each point, so that \(v=cT\), we also have
\[\int X'dt=-c\int Xds, \ldots,\]
hence
\[X'dt=-cXds, \ldots,\]
that is,
\[X'=-cXv, \ldots..\]
The directions of \((X, Y, Z)\) and \((X', Y', Z')\), that is, of \(P\) and \(Q\), therefore lie along the same straight line, and \(Q=-cPv\). Thus \(Q:v\) is proportional to \(P\), and \(Pv\) or \(PT\) to \(Q\). Finally, eliminating \(c\) from the equations \(v=cT\) and \(Q=-cPv\) gives the proportion
\[Q:v^{2}=-P:T.\]

We can likewise treat analytically the case where movement of the string and of the body is confined to a surface. I think there is no need to go into this further, since the argument here is quite similar to the preceding one.

\ShortRule
\SecKey{1.2-s303}§ 303. In the dynamics of a system of bodies there are some theorems that follow directly from the general equations of motion and are known as \Sp{the principle of areas, the principle of vis viva}, and \Sp{the principle of least action}. For the motion of \Sp{one} body these theorems can be stated as follows.

I. \emph{If the force accelerating a body is directed toward a fixed point or center, the body moves in a plane containing the center and the straight line drawn from the center} \NFolio{MB3}{440}\emph{to the body sweeps out areas proportional to time. Or, what comes to the same thing, the speed at each point of the path varies inversely as the perpendicular dropped from the center to the tangent drawn to the path at that point.}

II. \emph{If \((X, Y, Z)\) is the accelerating force at the point \((x, y, z)\) and \(Xdx+Ydy+Zdz\), that is, the product of the element of the path and the accelerating force reckoned in the direction of that element, is an exact differential, then its integral, together with the knowledge of two points of the path, suffices to give the difference between the squares of the speeds at those points without any further knowledge of the path itself.}

III. \emph{Under the same condition that \(Xdx+Ydy+Zdz\) is an exact differential, the integral of the product of the square of the speed and the differential of time, or, what expresses the same thing, the integral of the product of the speed and the differential of the distance traveled, is a minimum for the path actually described by the body.}

The latter two theorems also hold when the motion of the body is confined to a fixed surface.

Given the connection we have now come to know between the motion of a body and the equilibrium of a string, it must be possible to derive analogous theorems from the general equations for equilibrium of a string.

\SecKey{1.2-s304}§ 304. By \Go{en-eq-1920-2S}{(2*)} in \Go{en-1.2-s282}{§ 282}, the equations of condition for equilibrium of a freely movable string are
\[\begin{aligned} &Xds+Td\xi+\xi dT=0, \\ &Yds+Td\eta+\eta dT=0, \\ &Zds+Td\zeta+\zeta dT=0, \end{aligned}\]
where \(\xi\), \(\eta\), \(\zeta\) have the meaning given there.

Let us take the forces \((X, Y, Z)\) first to be directed toward one and the same point \(O\), say the origin of coordinates. We therefore put \(X:Y:Z=x:y:z\) and hence
\[yZ-zY=0, \quad zX-xZ=0, \quad xY-yX=0.\]
If we substitute in these three equations the values of \(X\), \(Y\), \(Z\) from the preceding equations, we get
\[T(yd\zeta-zd\eta)+(y\zeta-z\eta)dT=0,\]
or, since \(\zeta dy=\eta dz\),
\[d[T(y\zeta-z\eta)]=0.\]
\NFolio{MB3}{441}Hence
\[T(y\zeta-z\eta)=\text{ a constant }a\]
and likewise
\[T(z\xi-x\zeta)=b, \quad T(x\eta-y\xi)=c,\]
and therefore
\[ax+by+cz=0.\]
That is, the string lies in a plane through the point \(O\). Further,
\[\begin{gathered} \sqrt{(ydz-zdy)^{2}+(zdx-xdz)^{2}+(xdy-ydx)^{2}} \\ =\sqrt{(y\zeta-z\eta)^{2}+(z\xi-x\zeta)^{2}+(x\eta-y\xi)^{2}}\cdot ds \end{gathered}\]
expresses twice the area of the triangle with vertex \(O\) and with the element of the curve \(ds\) as its base. Hence if we set the area of this triangle equal to \(\frac{1}{2}qds\), with \(q\) denoting the perpendicular dropped from \(O\) onto the extension of \(ds\), we get
\[Tq=\sqrt{a^{2}+b^{2}+c^{2}}.\]

This gives the following theorem corresponding to theorem I.

\emph{If a string is kept in equilibrium by central forces, it lies in a plane passing through the center, and its tension at each point varies inversely as the perpendicular dropped from the center to the tangent drawn to the string at that point.}

\Sp{Addition}. The tension at the point \(M\) of the string is therefore also inversely proportional to \(OM\cdot \sin\varphi\), where \(\varphi\) denotes the angle between \(OM\) and the tangent at \(M\).

If the center \(O\) is infinitely distant, the forces become parallel. Then \(OM\) can be treated as constant from one point of the string to the next, so the tension is proportional simply to \(1:\sin\varphi\). Thus we return to the theorems already proved in \Go{en-1.2-s287}{§ 287} for the case of parallel forces. The string lies in a plane, and the tension of each of its elements is inversely proportional to the sine of the angle that the element makes with the forces.

\SecKey{1.2-s305}§ 305. As for carrying the other two dynamical theorems over to equilibrium of a string, we already found in \Go{en-1.2-s283}{§ 283}, \emph{a}, that
\[Xdx+Ydy+Zdz+dT=0.\]

If, therefore, \(Xdx+Ydy+Zdz\) is \Sp{the exact differential of a function} \(V\) of \(x\), \(y\), \(z\), and if \(V_1\) and \(V_2\) are the values of that function at the coordinates \(x_1\), \(y_1\), \(z_1\) and \(x_2\), \(y_2\), \(z_2\) of any two \NFolio{MB3}{442}points \(M_1\) and \(M_2\) of the curve of the string, with \(T_1\) and \(T_2\) the tensions there, then integrating from \(M_1\) to \(M_2\) gives
\[V_2-V_1+T_2-T_1=0.\]

\emph{Thus, if we know the function \(V\) and the coordinates of any two points on the string curve, we can determine the difference between the tensions there.}

This, then, is the theorem corresponding to II. The catenary gives an example, since the difference in tensions is proportional to the difference in vertical coordinates (\Go{en-1.2-s292}{§ 292}, \emph{c}).

Now draw an arbitrary curve \(l\) from \(M_1\) to \(M_2\) and determine for each of its points \((x, y, z)\) the value of \(T\) from the same equation
\[V-V_1+T-T_1=0 \tag{\emph{a}}\]
that gives, on the string itself, the tension at every other point from the tension \(T_1\) at \(M_1\). With these values of \(T\), which will be equal for the two curves at \(M_1\), \(M_2\) and at every other point that the curve \(l\) happens to have in common with the curve of the string, calculate the integral \(\int Tds\) along the curve \(l\) from \(M_1\) to \(M_2\). This integral will have its greatest or least value when the curve is that of the string in equilibrium.

As with the corresponding theorem III, the proof uses the calculus of variations. We let the arbitrary curve \(l\) drawn from \(M_1\) to \(M_2\) vary by an infinitesimal amount, keeping these two points as its endpoints. We then show that the resulting change \(\delta\int Tds\) in the integral is zero when the curve coincides with that of the string. The calculation goes as follows.~---

First we have
\[\delta\int Tds=\int\delta\cdot Tds \tag{\emph{b}}\]
and
\[\delta\cdot Tds=\delta T\cdot ds+T\delta ds.\]

But by (\emph{a}) we have
\[\delta T=-\delta V=-\frac{dV}{dx}\delta x-\frac{dV}{dy}\delta y-\frac{dV}{dz}\delta z,\]
so the values of the partial derivatives give
\[\begin{gathered} \frac{dV}{dx}=X, \quad \frac{dV}{dy}=Y, \quad \frac{dV}{dz}=Z, \\ \delta T=-X\delta x-Y\delta y-Z\delta z. \end{gathered}\]

\NFolio{MB3}{443}Further,
\[ds^{2}=dx^{2}+dy^{2}+dz^{2},\]
and so
\[ds\delta ds=dx\delta dx+dy\delta dy+dz\delta dz,\]
that is,
\[\begin{gathered} \delta ds=\xi\delta dx+\eta\delta dy+\zeta\delta dz\text{ (§. 282)}, \\ \delta ds=\xi d\delta x+\eta d\delta y+\zeta d\delta z. \end{gathered}\]
This gives
\[\delta\cdot Tds=-Xds\delta x-\ldots+T\xi d\delta x+\ldots.. \tag{\emph{c}}\]

If now the curve to be varied is the string curve, then
\[Xds=-d(T\xi), \ldots,\]
so in this case
\[\delta\cdot Tds=d(T\xi)\delta x+\ldots+T\xi d\delta x+\ldots=d(T\xi\delta x)+\ldots.. \tag{\emph{d}}\]

From this, by integration using (\emph{b}), we get
\[\delta\int Tds=T\xi\delta x+T\eta\delta y+T\zeta\delta z+\text{const.},\]
and if we extend the integral from \(M_1\) to \(M_2\) and denote the values of \(T\xi\), \(T\eta\), \(T\zeta\) at \(M_1\) and \(M_2\) by \(A_1\), \(B_1\), \(C_1\) and \(A_2\), \(B_2\), \(C_2\), respectively, we get
\[\delta\int Tds=A_2\delta x_2-A_1\delta x_1+B_2\delta y_2-B_1\delta y_1+C_2\delta z_2-C_1\delta z_1.\]

But this sum is zero, since the points \(M_1\) and \(M_2\) are to stay fixed and so \(\delta x_1\), \(\delta x_2\), \(\delta y_1\), \(\ldots\) are zero. \emph{Hence the integral \(\int Tds\) is a maximum or a minimum when its limits are two specified points of the string curve and the curve along which it is taken is the string curve itself.}

\SecKey{1.2-s306}§ 306. The principle of vis viva and the principle of least action hold for a freely moving body as well as when the body's motion is \Sp{confined to a given surface}. Likewise, the theorems analogous to those principles proved in \Go{en-1.2-s305}{§ 305} still hold when the string is stretched over a surface.

For the first theorem this follows at once from the fact that the equation
\[Xdx+Ydy+Zdz+dT=0,\]
from which it was inferred, also holds by \Go{en-1.2-s285}{§ 285} for a string that can move on a surface.

As for the second theorem, concerning the maximum and minimum of \(\int Tds\), when it is applied to a string stretched over a surface the arbitrary curves drawn from one \NFolio{MB3}{444}point \(A\) of the string curve to another \(B\) may only be curves lying in the surface itself. Now suppose that, as in \Go{en-1.2-s284}{§ 284}, \(F=0\) is the equation of the surface, \(u\), \(v\), \(w\) are the partial differential quotients of \(F\) with respect to \(x\), \(y\), \(z\) divided by the square root of the sum of their squares, and \(R\) denotes the pressure of the surface on the string. Then in equation (\emph{c}) of \Go{en-1.2-s305}{§ 305}, when the curve to be varied is the string curve itself, we must now put \(-Ruds-d(T\xi)\) in place of \(Xds\), and so on (\Go{en-1.2-s284}{§ 284}). This adds the terms \(Rds(u\delta x+v\delta y+w\delta z)\) to the right-hand side of equation (\emph{d}). But they cancel one another because the variation is to take place in the surface itself, and consequently
\[u\delta x+v\delta y+w\delta z=0\]
(\Go{en-1.2-s285}{§ 285}). Equation (\emph{d}) therefore stays the same, and so in this case too we have
\[\delta\int Tds=0.\]
That is, of all the values the integral \(\int Tds\) takes for the different curves that can be drawn on the surface from \(A\) to \(B\), its value for the string curve itself is the greatest or the least.

As special consequences of these theorems, if the only forces acting on the string laid over the surface are the tensions at its two ends, the tension has the same magnitude everywhere and the string curve is the shortest line that can be drawn on the surface from one end to the other. For then \(X\), \(Y\), \(Z\) are zero and hence \(T\) is constant. The integral \(\int Tds\) is thus proportional to the length of the curve itself drawn from one end to the other.

\SecKey{1.2-s307}§ 307. It may be worth clarifying by an example the theorem concerning \Sp{the greatest or least value of the integral of} \(Tds\). For this purpose we choose the catenary, which we already used in \Go{en-1.2-s305}{§ 305} to illustrate the law of the differences in tension.

Refer a heavy chain hanging from two points \(A\) and \(B\) to a rectangular coordinate system whose \(y\)-axis is directed vertically upward and whose horizontal plane of \(x\), \(z\) contains the directrix of the curve formed by the chain. Then at each point \((x, y, z)\) of the curve the tension \(T\) is proportional to \(y\) and hence \(Tds\) to \(yds\). \emph{Thus, given a horizontal plane as the plane of \(x\), \(z\) and two points \(A\) and \(B\) above it, among all curves that can be drawn from \(A\) to \(B\), it is the catenary \NFolio{MB3}{445}whose directrix lies in the plane for which the integral \(\int yds\) taken from \(A\) to \(B\)}, that is, \emph{the product of the length \((\int ds)\) of the curve and the distance \(\left(\frac{\int yds}{\int ds}\right)\) of its center of gravity from the plane, has its greatest or least value.}

The same follows, as it should, by varying the integral of \(yds\). For
\[\begin{aligned} \delta\int yds&=\int ds\delta y+\int y(\xi d\delta x+\eta d\delta y+\zeta d\delta z) \\ &=\int ds\delta y+y(\xi\delta x+\eta\delta y+\zeta\delta z) \\ &-\int[d(y\xi)\delta x+d(y\eta)\delta y+d(y\zeta)\delta z]. \end{aligned}\]
Hence if the integral \(\int yds\) is to be a maximum or a minimum, by the familiar rules we must put
\[\EqKey{en-eq-2082-1}d(y\xi)=0, \quad d(y\eta)-ds=0, \quad d(y\zeta)=0. \tag{1}\]
Integrating gives
\[\EqKey{en-eq-2082-2}ydx=ads, \quad ydy=(b+s)ds, \quad ydz=cds, \tag{2}\]
and hence
\[adz=cdx,\]
which on integration once more gives
\[\EqKey{en-eq-2082-3}az=cx+c'. \tag{3}\]
If we also add the squares of the three equations \Go{en-eq-2082-2}{(2)}, we get the equation in finite quantities
\[y^{2}=a^{2}+(b+s)^{2}+c^{2},\]
or, more simply, if we put \(a^{2}+b^{2}+c^{2}=f^{2}\) and measure the arc \(s\) from the point where the tangent is horizontal, so that \(dy:ds=0\),
\[\EqKey{en-eq-2082-4}y^{2}=f^{2}+s^{2}. \tag{4}\]
Now multiply the three equations \Go{en-eq-2082-1}{(1)} respectively by \(\xi\), \(\eta\), \(\zeta\) and add them. Since \(\xi^{2}+\eta^{2}+\zeta^{2}=1\) and \(\xi d\xi+\eta d\eta+\zeta d\zeta=0\), this gives
\[dy=\eta ds,\]
an identity. Each of the three equations \Go{en-eq-2082-1}{(1)} is therefore a consequence of the other two. Thus any two independent equations that follow from \Go{en-eq-2082-1}{(1)} can take the place of the three and be treated as the result of the calculation. Choose \Go{en-eq-2082-3}{(3)} and \Go{en-eq-2082-4}{(4)} as such a pair. The former shows that the required curve must lie in a plane normal to the plane of \(x\), \(z\), and hence vertical. In conjunction with this, the latter equation \Go{en-eq-2082-4}{(4)} shows that the curve is a catenary whose directrix lies in the horizontal plane of \(x\), \(z\) (\Go{en-1.2-s290}{§ 290}, \emph{b}).

\NFolio{MB3}{446}It is easy to see how from the property of the catenary thus proved we can derive, as a special consequence, the familiar theorem that the center of gravity of a chain fastened at its endpoints lies lowest when the chain hangs freely in equilibrium. For if a curve gives a maximum or minimum for the integral \(\int yds\) among all curves drawn from \(A\) to \(B\), then the same integral, and hence also \(\int yds:l\), must be a maximum or a minimum for that curve among all curves from \(A\) to \(B\) of the same length \(l\). That is, for a heavy chain hung by its ends at \(A\) and \(B\), among all lines from \(A\) to \(B\) having the same length as the chain, the height of the center of gravity above the horizontal plane containing the directrix of the chain, and hence also its height above any other horizontal plane, is a maximum or a minimum. But the height of the center of gravity of the catenary above a horizontal plane can only be a minimum. For if we rotate any portion of the catenary, however small, slightly about the straight line joining its endpoints, its center of gravity evidently rises, and therefore so does that of the whole curve, while the length of the curve stays the same.

\emph{Of all curves of equal length drawn from one given point to another, then, the catenary is the one whose center of gravity lies lowest.}

This is a good place to derive as simply as possible the expressions for the coordinates of the center of gravity of a catenary.

Let \(f\) denote the parameter of the curve and let the arc \(s\) be measured from the vertex. Then by \Go{en-1.2-s290}{§ 290}, \emph{b} and \emph{c}, we have
\[y^{2}-f^{2}=s^{2}\text{ and }sdx=fdy,\]
and hence
\[\begin{gathered} ydy=sds, \quad ydx=fds, \\ sydy=s^{2}ds=(y^{2}-f^{2})ds=y^{2}ds-fydx, \\ sdy=yds-fdx\text{ and }d(sy)=2yds-fdx. \end{gathered}\]

So if \(x_1\) and \(y_1\) are the coordinates of the center of gravity of \(s\), and we choose the constants of integration for an arc \(s\) beginning at the vertex, then (\Go{en-1.1-s111}{§ 111})
\[\begin{aligned} &sx_1=\int xds=sx-\int sdx=sx-fy+f^{2}, \\ &sy_1=\int yds=\frac{1}{2}(sy+fx). \end{aligned}\]

With this we can also easily find the center of gravity of any other arc by \Go{en-1.1-s111}{§ 111}.

\SecKey{1.2-s308}\NFolio{MB3}{447}§ 308. Consider the problem of drawing, from one given point (cf. \Go{en-fig-MB3_447.84}{Fig. 84}) to another given point \(B\), a curve for which the integral \(\int yds\) is a maximum or a minimum when a given straight line \(CD\) coplanar with \(A\) and \(B\) is taken as the \(x\)-axis. By \Go{en-1.2-s307}{§ 307} its solution comes down to constructing a catenary that passes through \(A\) and \(B\) with \(CD\) as its directrix. This construction is easiest in the special case where \(A\) and \(B\) are equally distant from \(CD\).

\Figs{\OneFig{MB3_447.84}{84}}
For this purpose, picture the catenary in its natural position, so that the plane \(ABCD\) is vertical and the straight line \(CD\) is horizontal, as is \(AB\), with the latter above the former. Draw a vertical line through the midpoint \(E\) of \(AB\), meeting \(CD\) at \(F\). This line will contain the vertex of the catenary to be constructed.

Now draw a catenary \(SN\) with a parameter of any magnitude and any horizontal line \(OX\) as directrix. Let \(S\) be its vertex and \(O\) the point of the directrix below \(S\), so that \(OS\) is the parameter. Draw a tangent to the catenary from \(O\) and let \(N\) be the point of contact. Further, draw \(FA\), and through \(O\) on the same side of \(OS\) as \(N\) draw a straight line \(OP\) making with \(OS\) an angle equal to \(EFA\).

If, first, this angle is smaller than \(SON\), \(OP\) will cut the catenary at two points, one, \(M_1\), between \(S\) and \(N\), and the other, \(M_2\), outside \(SN\) on the side of \(N\). Then from \(F\) toward \(E\) set off a line \(FS_1\) in the same ratio to \(FA\) as \(OS\) to \(OM_1\), and draw a curve from \(S_1\) to \(A\) similar to the arc \(SM_1\). Thus the angles \(SOM_1\) and \(S_1FA\) bounded by arcs are similar figures. Since \(SM_1\) is an arc of a catenary with vertex \(S\) and parameter \(OS\), \(S_1A\) will also be an arc of a catenary, \(S_1\) its vertex and \(FS_1\) its parameter. It is clear at once that this arc, extended past \(S_1\), will go through \(B\). Similarly, if we set off along \(FE\) from \(F\) to \(S_2\) the fourth proportional to \(OM_2\), \(OS\), and \NFolio{MB3}{448}\(FA\), the catenary drawn with \(S_2\) as vertex and \(FS_2\) as parameter will likewise meet the points \(A\) and \(B\). In the present case, then, there are two catenaries passing through \(A\) and \(B\) with \(CD\) as directrix.

If, second, the angle \(EFA\) equals \(SON\), the straight line \(OP\) coincides with the tangent, and the points \(M_1\) and \(M_2\) coincide with \(N\). There is only \Sp{one} catenary that satisfies the condition of the problem, with parameter the fourth proportional to \(ON\), \(OS\), and \(FA\).

If, third, \(EFA\) is greater than \(SON\), then \(OP\) meets the catenary \(SN\) at no point and there is no solution.

These conclusions hold because the catenary belongs to the curves with only \Sp{one} parameter, so that all catenaries are similar to one another. For the same reason the angle \(SON\), on which the matter particularly depends here, must have a constant value for all catenaries. To determine it numerically, recall that \(p\), the trigonometric tangent of the angle made with the \(x\)-axis by the tangent drawn at the endpoint \((x, y)\) of the arc \(s\), equals \(hs\) (\Go{en-1.2-s288}{§ 288}). If this tangent also passes through the origin \(O\) of coordinates, as \(ON\) does, then also \(p=y:x\). So for the point \(N\) we have the equation \(y=hxs\), or, expressing \(y\) and \(s\) in terms of \(x\) (\Go{en-1.2-s289}{§ 289} and \Go{en-1.2-s290}{§ 290}, \emph{b}),
\[e^{hx}+e^{-hx}=hx(e^{hx}-e^{-hx}),\]
and if we put \(hx=u\),
\[(u+1)e^{-u}=(u-1)e^{u},\]
or
\[\log(u+1)-\log(u-1)=2u.\]
From this we find \(u=1,19969\),
\[\operatorname{tang}XON=hs=\frac{e^{u}-e^{-u}}{2}=1,5088=\operatorname{tang}56^{\circ}\,28',\]
and hence \(SON=33^{\circ}\,32'\). Thus we can draw two, just one, or no catenaries through \(A\) and \(B\) with \(CD\) as directrix, according as the angle \(EFA\) is less than, equal to, or greater than \(33^{\circ}\,32'\). Equivalently, it depends on whether \(FE\), the distance of the horizontal line \(AB\) from the directrix, is greater than, equal to, or less than \(0,7544\) \(AB\) \((=\frac{1}{2}\cdot 1,5088AB)\).

\SecKey{1.2-s309}§ 309. Leaving aside the case where the two points \(A\) and \(B\) through which the catenary is to be drawn \NFolio{MB3}{449}do not lie on a horizontal line, we will look more closely only at \Sp{the maxima and minima} represented by the two catenaries just constructed. We make the simple assumption that all the curves to be drawn from \(A\) to \(B\) are likewise catenaries in their natural position, that is, catenaries whose vertices all lie on the vertical \(EF\), including its extension beyond \(F\).

On this assumption, suppose the first of those three cases occurs, so that two distinct catenaries \(AS_1B\) and \(AS_2B\) can be drawn from \(A\) to \(B\) with \(CD\) as their directrix. Then among all possible catenaries from \(A\) to \(B\), one of these two is the one for which the integral \(\int yds\) is a maximum and the other is the one for which it is a minimum. For if the integral were a maximum (minimum) for both curves, there would have to be a third catenary with vertex between \(S_1\) and \(S_2\) for which the integral would have a least (greatest) value and whose directrix would therefore also be \(CD\). But there can be no third such catenary because the straight line \(OP\) can cut the catenary \(SN\) at no more than two points.

It is also easy to see that this integral, or equivalently the product of the length of the catenary and the distance of its center of gravity from \(CD\), is a maximum for the lower-hanging catenary \(AS_2B\) and hence a minimum for the higher one \(AS_1B\). For the lower the vertex of a catenary running from \(A\) to \(B\) lies, the lower its center of gravity plainly lies too, with no assignable limit. So when the vertex \(S\) lies sufficiently far below \(CD\), the center of gravity will fall on \(CD\) itself and the product will be zero. If we now imagine this catenary growing shorter and shorter, its vertex \(S\) and its center of gravity both rise, the latter starting at \(CD\). The product must therefore become positive and so increase, reaching its greatest value when \(S\) has reached \(S_2\). If \(S\) rises still higher, the product decreases again, becomes a minimum when \(S\) coincides with \(S_1\), and so begins to increase again if \(S\) continues to rise from \(S_1\) to \(E\).

If \(S_1\) and \(S_2\) coincide, so that there is only \Sp{one} catenary through \(A\) and \(B\) whose distance from \(CD\) is equal to its parameter, the increase in the product as the vertex \(S\) moves from \(F\) to \(S_2\) is followed immediately by a further increase as the vertex moves from \(S_1\) to \(E\). The maximum and minimum therefore disappear.

\NFolio{MB3}{450}Finally, the product likewise increases continuously if \(A\) and \(B\) lie so close to \(CD\) that even that \Sp{one} catenary can no longer be constructed.

\ShortRule
\Head{\HeadMark{1.2-h2103}{Chapter Eight. On Equilibrium in Elastic Strings}Chapter Eight.\NL On Equilibrium in Elastic Strings.}
\SecKey{1.2-s310}§ 310. As we pointed out at the very beginning of this work, there is no body in nature whose particles are held together with perfect rigidity. Every body we call rigid is also \Sp{elastic}. That is, when forces act on it, its shape changes a little, but that very change creates new forces that tend to restore the particles to their original positions relative to one another, with an intensity all the greater the more the distances between the particles have changed. These newly arising forces, incidentally, balance one another. Otherwise, if the particles of the body were joined together in their new positions by inelastic bands and the external forces removed, the elastic forces, which are still uncanceled, would set the body in continuous motion, and that is impossible. It follows directly that the conditions for equilibrium among the external forces are the same for elastic bodies as for inelastic ones.

Thus, in a system of just two points, elasticity consists in this: if external forces increase or decrease the distance between the points, they generate two forces that act on the points like pressures and are therefore equal and directly opposite. In the first case they drive the points toward one another, and in the second they tend to drive them apart. And when forces acting on the two points are in equilibrium, at each \NFolio{MB3}{451}point separately the forces applied there must balance the elastic force driving it.

We can think of an \Sp{elastic line}, \Sp{surface}, or \Sp{body} as an aggregate of physical points lying infinitely close to one another. Each point is elastically connected in the way just described to every other point, or at least to all the points around it up to a certain distance. If external forces act on such a system and are in equilibrium after the original distances between the points have changed in accordance with the law of elasticity, then, just as in the preceding system of only two points, at each point separately the external forces must balance the elastic forces.

\SecKey{1.2-s311}§ 311. The \Sp{elastic force} is a \Sp{function} of a change \(x\) in the distance between two elastically connected points. In general we can say only that this function, too, must be zero when \(x=0\) and must change sign at the same time as \(x\). The simplest hypothesis we can make about this function, then, is that it is simply proportional to the change \(x\). This assumption also agrees very well with experience, as long as \(x\) is small. We leave open the question of how the function also depends on the initial distance between the two points.

Now let \(A\) and \(B\) be the two points. Let the force \(P\) act on \(A\) and the force \(Q\) on \(B\), and let the two balance one another. Let the distance \(AB\) thereby receive the increment \(x\), and let the elastic forces thus generated and acting on \(A\) and \(B\) along \(AB\) be \(ex\) and \(-ex\), respectively. If the direction from \(A\) to \(B\) is taken as positive, \(e\) is a positive constant. Then at \(A\) the forces \(P\) and \(ex\) must balance one another, and at \(B\) the forces \(Q\) and \(-ex\) must do the same. The forces \(P\) and \(Q\) must therefore be equal and directly opposite, just as if the distance between the points were invariable. The increment \(x\) comes to \(-P:e=Q:e\) and is thus greater the greater the forces \(P\) and \(Q\). It is an actual increment or a shortening of the line \(AB\) according as \(P\) is negative or positive, that is, according as the forces \(P\) and \(Q\) tend to drive the points \(A\) and \(B\) apart or to draw them together.

Next let \(A\), \(B\), \(C\) be \Sp{three} points on a straight line, with \(B\) between \(A\) and \(C\), and let every two of them be elastically \NFolio{MB3}{452}connected. Let the forces \(P\), \(Q\), \(R\) act on them along this same straight line and balance one another. Let the resulting increments in the distances \(AB\), \(BC\), and \(AC\) be \(x\), \(y\), and \(z=x+y\), since the points stay on the original straight line. Let the elastic forces proportional to these increments be \(fx\), \(gy\), \(hz\), so that the forces \(fx\) and \(-fx\) act on \(A\) and \(B\) along \(AB\), and so on. The equations for equilibrium at \(A\), \(B\), and \(C\) are therefore, respectively,
\[P+fx+hz=0, \quad Q-fx+gy=0, \quad R-gy-hz=0\]
or, since \(z=x+y\),
\[P+(f+h)x+hy=0, \quad Q-fx+gy=0, \quad R-hx-(g+h)y=0.\]

From this we get first the familiar equation of condition for the equilibrium of the whole system,
\[P+Q+R=0\]
and then the values of the increments,
\[x=\frac{Qh-Pg}{fg+gh+hf}, \quad y=\frac{Rf-Qh}{fg+gh+hf}\]
and
\[z=x+y=\frac{Rf-Pg}{fg+gh+hf}.\]

Thus, if besides the forces \(P\), \(Q\), \(R\) we take as given the quantities \(f\), \(g\), \(h\) that express the strength of the elasticity for the lines \(AB\), \(BC\), \(AC\), we can calculate separately the changes \(x\), \(y\), \(z\) in those lines and at the same time their pressures \(fx\), \(gy\), \(hz\).

Notice that these three pressures would have remained undetermined if we had assumed that the points \(A\), \(B\), \(C\) were connected rigidly and inelastically. For two distances, such as \(AB\) and \(BC\), are enough to determine the relative positions of three points \(A\), \(B\), \(C\) on a straight line, and the third, \(AC\), is superfluous.

The same holds for any other system of connected points when the number of connecting lines is more than enough to determine the relative positions of the points. As long as we assume that these lines have invariable lengths, some of their pressures remain undetermined. But each of them can be found individually if we allow the lines to vary elastically.

Thus if forces are applied to \(n\) elastically connected \NFolio{MB3}{453}points on a straight line and their lines of action coincide with that line, we have \(n\) equations for equilibrium, one for each of the \(n\) points. From these \(n\) equations we can first derive the condition of equilibrium that says the sum of the applied forces is zero. In addition to those external forces, the remaining \(n-1\) equations, independent of that condition, contain the elastic forces and with them the changes in the distances between the points, which are proportional to the elastic forces. Now in a system of \(n\) points on a straight line all such changes can be found from \(n-1\) independent ones. So from those \(n-1\) equations we can calculate all the changes that occur in the system and with them the elastic forces themselves, or the pressures.

If the \(n\) points and the external forces acting on them are all in the same plane, we have two equations for the equilibrium of each point, making \(2n\) equations in all. Eliminating the elastic forces from them must give the three familiar equations for the equilibrium of a system of points in a plane. That leaves \(2n-3\) equations independent of those three, containing the elastic forces, that is, quantities proportional to the changes in the distances between the points. Consequently, here too all these changes and with them the elastic forces, or pressures, can be determined. For in a system of \(n\) points in a plane the number of independent distances from which all the others can be derived, and hence the number of their independent changes, is also \(2n-3\).

For a system of forces acting on \(n\) points in space, we begin with three equations for the equilibrium of each point, or \(3n\) equations in all. After setting aside the six conditions for the equilibrium of the whole system, we still have \(3n-6\) equations. But for \(n\) points in space there are just as many independent changes in the distances. Hence, etc.

\SecKey{1.2-s312}§ 312. Let us now return to the \Sp{system of three elastically connected points} \(A\), \(B\), \(C\) examined more closely in \Go{en-1.2-s311}{§ 311}, and suppose that the elastic connections are only between \(A\) and \(B\) and between \(B\) and \(C\), with none between \(A\) and \(C\), and that only \(A\) and \(C\) are acted on by the forces \(P\) and \(R\). The three equations for equilibrium then become
\[P+fx=0, \quad -fx+gy=0, \quad R-gy=0\]
\NFolio{MB3}{454}from which we can conclude, just as in \Go{en-1.2-s269}{§ 269}, that even if the three points are not initially required to lie on a straight line, they do so when the forces \(P\) and \(R\) acting on \(A\) and \(C\) are in equilibrium, and that these two forces must then be equal and directly opposite. The increments in the distances \(AB\) and \(BC\) are \(x=-P:f\) and \(y=-P:g\), respectively.

We arrive at an entirely analogous result for a series of \Sp{four} or \Sp{more} points \(A\), \(B\), \(C\), \(D\), \(\ldots\), each elastically connected to the next, so that when \(AB\), \(BC\), \(CD\), \(\ldots\) change by \(x\), \(y\), \(z\), \(\ldots\), respectively, the elastic forces \(fx\), \(gy\), \(hz\), \(\ldots\) are generated. For if two forces \(P\) and \(Q\) acting on the first and last points of the series are to be in equilibrium, all the points must lie on a straight line and the two forces must be equal and directly opposite. The increments in the individual distances, however, become
\[x=-\frac{P}{f},\quad y=-\frac{P}{g},\quad z=-\frac{P}{h},\ldots\]
so the increase in the length of the entire series
\[=-P\left(\frac{1}{f}+\frac{1}{g}+\frac{1}{h}+\ldots\right).\]

Suppose that all the distances \(AB\), \(BC\), \(CD\), \(\ldots\) are equal, and let the constants \(f\), \(g\), \(h\), \(\ldots\) all be equal too. Then, if \(n\) is the number of distances and hence \(n\cdot AB\) is the initial length of the series, its length increases by \(-nP:f=nQ:g\). The increase is thus proportional to the initial length and to the external forces applied at the beginning and the end.

\ShortRule
\Head{\HeadMark{1.2-h2121}{Equilibrium in an Elastically Extensible String}Equilibrium in an Elastically Extensible String.}
\SecKey{1.2-s313}§ 313. The smaller we make the equal distances in the series of elastically connected points we have just considered, the closer we come to the idea of a \Sp{string of uniform density and uniform elasticity along its length}. Suppose, then, that such a string has length \(1\) and is stretched by an amount \(E\) by two forces applied at its ends, each equal to \(1\). It follows from what we proved above about the series that a string of the same physical character and of length \(a\) will, under \NFolio{MB3}{455}two forces each equal to \(P\) pulling it taut, increase in length by \(aPE\). We see at once that as the initial length \(a\) of the string thus changes to \(a(1+PE)\), its initial density must decrease in the ratio \(1+PE:1\).

With these principles we can now easily examine the equilibrium of an elastically extensible string when external forces \((X, Y, Z)\) act at all its other points \((x, y, z)\) as well as at its beginning and end. For if, in equilibrium, \(\varrho\) is the density of the string element \(ds\) and hence \(\varrho ds\) is its mass, and if \(T\) denotes the tension of the element, then whether it is elastic or inelastic, we have the three equations for its equilibrium (\Go{en-1.2-s280}{§ 280} and \Go{en-1.2-s286}{§ 286})
\[\begin{gathered} X\varrho ds+d\left(T\frac{dx}{ds}\right)=0,\quad Y\varrho ds+d\left(T\frac{dy}{ds}\right)=0,\\ Z\varrho ds+d\left(T\frac{dz}{ds}\right)=0. \end{gathered}\]

Now suppose that before the forces act, the string has a uniform density of \(1\) and a uniform elasticity along its length, specified by \(E\). Then the subsequent density of the element \(ds\) is \(1:(1+ET)\), and the three equations for equilibrium become
\[\begin{aligned} Xds+(1+ET)d\left(T\frac{dx}{ds}\right)&=0,\\ Yds+(1+ET)d\left(T\frac{dy}{ds}\right)&=0,\\ Zds+(1+ET)d\left(T\frac{dz}{ds}\right)&=0, \end{aligned}\]
from which, if \(X\), \(Y\), \(Z\) are given as functions of \(x\), \(y\), \(z\), the two equations for the curve of the string can be found by eliminating \(T\) and integrating.

If further \(d\sigma\) is the original length of the element \(ds\), we have
\[d\sigma=\frac{ds}{1+ET}\]
from which, using the value of \(T\) given by the preceding equations, we can calculate the extension \NFolio{MB3}{456}\(s-\sigma\) produced by the forces in the entire string or in any part of it.

Along these lines, notice that if we multiply the preceding three equations by \(\frac{dx}{ds}\), \(\frac{dy}{ds}\), \(\frac{dz}{ds}\), respectively, and then add them, we get the equation
\[Xdx+Ydy+Zdz+(1+ET)dT=0\]
(\Go{en-1.2-s283}{§ 283}, \emph{a}). Expressing \(T\) and \(dT\) in it in terms of the ratio \(ds:d\sigma\) and its differential gives
\[Xdx+Ydy+Zdz+\frac{1}{2E}d\left(\frac{ds^{2}}{d\sigma^{2}}\right)=0\]
a formula that gives the extension of the string directly.

\SecKey{1.2-s314}§ 314. To illustrate the theory of \Go{en-1.2-s313}{§ 313} with an example, let \Sp{gravity} \(g\) be what acts on the string. The string, like the inelastic catenary considered earlier, lies in a vertical plane. If we take this as the plane of \(x\), \(y\), we need consider only the first two of the three main equations. If we take the \(y\) axis to be vertical and positive upward, then \(X=0\) and \(Y=-g\), and the two equations themselves reduce to
\[d\left(T\frac{dx}{ds}\right)=0,\quad gds=(1+ET)d\left(T\frac{dy}{ds}\right).\]

From the first of these equations it follows, as in \Go{en-1.2-s287}{§ 287}, that
\[T=A\frac{ds}{dx}\]
and the second then becomes, if as in \Go{en-1.2-s289}{§ 289} we let the angle the tangent to the curve makes with the \(y\) axis be \(\psi\),
\[gds=\left(1+\frac{AE}{\sin\psi}\right)d\cdot A\operatorname{cotg}\psi.\]

From this it follows further that
\[\begin{aligned} gdx&=gds\cdot \sin\psi=(\sin\psi+AE)d\cdot A\operatorname{cotg}\psi,\\ gdy&=gds\cdot \cos\psi=(\cos\psi+AE\operatorname{cotg}\psi)d\cdot A\operatorname{cotg}\psi, \end{aligned}\]
and on integrating and writing \(Ah\) for \(g\) we get
\[\begin{aligned} hx&=-\log\operatorname{tang}\frac{1}{2}\psi+AE\cdot \operatorname{cotg}\psi,\\ hy&=\frac{1}{\sin\psi}+\frac{1}{2}AE\cdot \operatorname{cotg}\psi^{2}. \end{aligned}\]

\NFolio{MB3}{457}The constants in these two integrations were set to zero, so that here, just as for the inelastic catenary, for \(\psi=90^{\circ}\), that is, at the lowest point or vertex of the curve, we have \(x=0\) and \(hy=1\).

Eliminating \(\psi\) from the last two equations gives the equation of the curve between \(x\) and \(y\). But we will do this only when the elasticity of the string is so slight, and hence \(E\) so small, that the second and higher powers of \(E\) can be neglected. Now put
\[AE\cdot \operatorname{cotg}\psi=-i,\quad \frac{1}{2}AE\cdot \operatorname{cotg}\psi^{2}=-k \tag{\emph{a}}\]
so that \(i\) and \(k\) are small quantities of the same order as \(E\). The two equations then become
\[hx+i=-\log\operatorname{tang}\frac{1}{2}\psi,\quad hy+k=\frac{1}{\sin\psi} \tag{\emph{b}}\]
from which, as in \Go{en-1.2-s289}{§ 289}, we get
\[2(hy+k)=e^{hx+i}+e^{-hx-i}\]
and consequently
\[2hy=e^{hx}+e^{-hx}+i\left(e^{hx}-e^{-hx}\right)-2k. \tag{\emph{c}}\]
Further, from (\emph{b}) we get
\[\operatorname{cotg}\psi=\frac{1}{2}(\operatorname{cotg}\frac{1}{2}\psi-\operatorname{tang}\frac{1}{2}\psi)=\frac{1}{2}\left(e^{hx}-e^{-hx}\right)\]
if we keep only the term free of \(i\). If we now substitute this value of \(\operatorname{cotg}\psi\) into (\emph{a}) and insert the resulting values of \(i\) and \(k\) into (\emph{c}), we find
\[2hy=e^{hx}+e^{-hx}-\frac{1}{4}AE\left(e^{hx}-e^{-hx}\right)^{2}\]
as the equation of the elastic catenary.

As for the extension of the string, on the same assumption that higher powers of \(E\) can be neglected, the value of \(T\) above gives
\[\begin{aligned} d\sigma&=\frac{ds}{1+ET}=ds-ETds=ds-AE\frac{ds^{2}}{dx}\\ &=ds-AEhyds=ds-Egyds, \end{aligned}\]
since \(hydx=ds\) (\Go{en-1.2-s290}{§ 290}, \emph{c}) and \(Ah=g\).

The extension of the arc \(\sigma\) is therefore
\[s-\sigma=Eg\cdot \int yds.\]

\emph{It follows, since \((\int yds):s\) is the distance of the center of gravity of the arc \(s\) from the directrix, that the extension of an arc \NFolio{MB3}{458}is proportional to its length and to the distance of its center of gravity from the directrix.}

\SecKey{1.2-s315}§ 315. In the special case where \Sp{only one end} \(B\) of the elastically extensible string is fixed and the other, \(A\), hangs free, so that the string itself forms a vertical line, the tension at any point \(P\) of the string is equal to the weight of the part \(AP\) below \(P\). So if we put \(AP\) equal to \(s\) and the original length of \(AP\) equal to \(\sigma\), we have \(T=g\sigma\) and
\[ds=(1+ET)d\sigma=(1+Eg\sigma)d\sigma\]
and on integrating from \(A\) to \(P\) we get
\[s=\sigma+\frac{1}{2}Eg\sigma^{2}\]
where \(\sigma\) and \(s\) can also stand for the original and the subsequent length of the entire string \(AB\).

If a weight of mass \(M\) is attached to the hanging end \(A\), then \(T=g(M+\sigma)\), and we find in the same way that
\[s=\sigma+Eg\sigma(M+\frac{1}{2}\sigma).\]

This is the basis of a method proposed by \Sp{John Herschel}\Fn{A Treatise on Astronomy, Chap. III, Art. 189.} for measuring the ratio in which gravity on the surface of the earth increases from the equator to the poles. In place of the pendulum observations used until now, the method uses an extensible string or a helically coiled spring in its place to make a static measurement. The idea is to make small additions to or subtractions from the mass \(M\) hung from the string, whose original length is \(\sigma\), finding these adjustments by trial so that the string always stretches to the same length \(s\), even though gravity is not quite the same from one place to another. Then in the above expression for \(s\), not only \(\sigma\) and \(E\) but also \(s\) are constant. So from one place on earth to another, gravity \(g\) varies inversely as the mass suspended in each case plus half the mass of the string.

\ShortRule
\NFolio{MB3}{459}\Head{\HeadMark{1.2-h2139}{Equilibrium in an Elastically Bendable String}Equilibrium in an Elastically Bendable String.}
\SecKey{1.2-s316}§ 316. In a string the force of elasticity can show itself not only by tending to prevent \Sp{extension}, but also by resisting the \Sp{bending} of the string, that is, by opposing the forces that tend to change its original curvature. To examine this form of elasticity as well, and to proceed as simply as possible, we will now leave the first kind of elasticity inactive. We will take the elements of the string to be of invariable length and the initial shape of the string to be a straight line.

So let \(AB\) and \(BC\) (cf. \Go{en-fig-MB3_459.85}{Fig. 85}) be two successive elements of the string. As soon as \(BC\) is no longer the straight continuation of \(AB\) but makes an angle with \(AB\), elastic forces are to arise that tend to restore the initial straight arrangement. These elastic forces have no effect once we join any two points \(D\) and \(E\) on the two legs in their present positions by a line \(DE\) of invariable length. They therefore balance the tensions of this line at \(D\) and \(E\), and so can be regarded as two equal forces acting in directly opposite directions on two arbitrary points \(D\) and \(E\) on the legs.

\Figs{\OneFig{MB3_459.85}{85}}
Thus the elasticity of the angle \(ABC\) is given if we know the common magnitude of the two directly opposite forces for any two points on its legs. From it we must be able to determine the common magnitude of the equivalent forces to be applied in directly opposite directions at any two other points on the legs.

Indeed, take two equal forces \(Dd\) and \(Ee\) applied in directly opposite directions at points \(D\) and \(E\) on the legs of an angle \(ABC\) that is freely movable and can vary at will. If they are to have the same effect \NFolio{MB3}{460}as two other forces \(Ff\) and \(Gg\) applied at the points \(F\) and \(G\) of the legs, and hence be in equilibrium with \(fF\) and \(gG\), the latter two, too, must be equal and directly opposite. Otherwise equilibrium could not hold if the distance between \(D\) and \(E\) were fixed and the effect of the forces \(Dd\) and \(Ee\) thus canceled. Further, the forces \(Dd\) and \(fF\) must have equal and opposite moments about \(B\), so that if \(B\) is fixed they cannot rotate the leg \(AB\). The same holds for the forces \(Ee\) and \(gG\) on the other leg \(BC\).

Conversely, suppose \(Dd\) and \(Ee\) are equal and directly opposite, and so are \(fF\) and \(gG\), and suppose \(Dd\) and \(fF\), and consequently \(Ee\) and \(gG\) as well, have equal and opposite moments about \(B\). Then there is equilibrium. For because of the equal moments, each pair, \(Dd\) and \(fF\) as well as \(Ee\) and \(gG\), has a resultant through \(B\). The two resultants, however, are equal and opposite, because \(Dd\) and \(fF\) stand in that same relation to \(Ee\) and \(gG\).

Thus if the elasticity of the angle \(ABC\) can be represented by the forces \(Dd\) and \(Ee\), it can also be represented by the forces \(Ff\) and \(Gg\), provided that each of the latter forces matches the corresponding former force in moment about the vertex \(B\) of the angle. The elasticity of the angle \(ABC\) is therefore fully given by this moment, since for any two points \(D\) and \(E\) chosen on the legs we can use it to find the forces equivalent to the elasticity that are to be applied there. For if \(u\) denotes the moment of the force to be applied to the leg \(BC\), and hence \(-u\) the moment of the force on the leg \(AB\), we have
\[dD=Ee=\frac{BEe}{BDE}\cdot DE=\frac{u\cdot DE}{2BDE}=\frac{u}{DB\cdot \sin EDB}.\]

The two forces, incidentally, must be directed so that if their points of application both fall on the legs of the angle itself, or both on their extensions beyond the vertex, they tend to drive the points apart. If one falls on one leg and the other on the extension of the other leg beyond the vertex, they tend to draw the points together.

\SecKey{1.2-s317}§ 317. We are now in a position to derive the \Sp{equations for equilibrium in an elastically bendable string} from the equations developed earlier for \NFolio{MB3}{461}equilibrium among forces in a perfectly flexible string. For if a string of this kind, originally straight, has been bent by external forces into the curve \(A\ldots IKLMN\) (cf. \Go{en-fig-MB3_461.86}{Fig. 86}), we can think of the tendency of any two successive elements, such as \(IK\) and \(KL\), to fall into line with each other as produced by two equal forces. These act at any two points on the elements themselves, say \(I\) and \(L\), in the directly opposite directions \(LI\) and \(IL\). Thus, by substituting such pairs of forces for the elasticity of the angles formed by every two successive elements, we are dealing once again with a perfectly flexible string. Besides the external forces, other forces determined by the elasticity act on its elements just as the external forces do. We can now apply to the present case the equations given above for equilibrium among external forces alone.

\Figs{\OneFig{MB3_461.86}{86}}
The moment equations given in \Go{en-1.2-s281}{§ 281}, \emph{b} are best suited to this. For if, as we will first assume, the string and the external forces acting on it all lie in the same plane, we need only express that the moment of all the forces acting on the string from its beginning \(A\) to any other point \(M\) on it is zero about that point. Now if the plane of the string is taken as the plane of \(x\), \(y\), if the external force \((Xds, Yds)\) acts on each element \(ds\), and if \(x\), \(y\) are the coordinates of \(M\), this moment
\[=\int dy\int Xds-\int dx\int Yds.\]

We must therefore add to this moment the moment about \(M\) of all the forces substituted for elasticity from \(A\) to \(M\) and set the sum equal to zero. But the moment of these latter forces reduces to that of the force alone which acts on the last element \(LM\) and, together with an equal and directly opposite force on the element \(MN\) outside the arc \(AM\), takes the place of the elasticity of the angle \(LMN\). For all the other forces to be substituted for elasticity from \(A\) to \(M\) are in pairs that are \NFolio{MB3}{462}equal and directly opposite, and their moment about \(M\), or about any other point of the plane, is therefore zero. So of the two forces representing the elasticity of the angle \(LMN\), let the moment about \(M\) of the one acting on the leg \(MN\) be \(u\), and hence the moment of the one acting on \(LM\) be \(-u\). Then
\[\int dy\int Xds-\int dx\int Yds=u \tag{\emph{A}}\]
is the required equation of equilibrium.

\SecKey{1.2-s318}§ 318. \Sp{Additions}. \emph{a}) If \(L\) and \(N\) are taken as the points of application of the two elastic forces at the angle \(LMN\), the directions of these forces are \(NL\) and \(LN\), respectively. So the moment \(u\) has the same sign as the area of the triangle \(MLN\) and hence as the infinitely small angle \(MN^{\wedge}LM\) through which the element \(MN\) must be turned to fall in the direction of the element \(LM\). It therefore has the opposite sign to the angle \(LM^{\wedge}MN\), or \(d\psi\), if \(\psi\) denotes the angle of \(LM\) with the \(x\) axis and consequently \(\psi+d\psi\) the angle of \(MN\) with the same axis. Thus the moment \(u\) is positive or negative according as this angle \(\psi\) decreases or increases.

\emph{b}) Under the same assumption that \(L\) and \(N\) are the points of application of the two elastic forces of the angle \(LMN\), the common intensity of these forces is \(u:LM\cdot \sin NLM\) (\Go{en-1.2-s316}{§ 316}), and so is an infinite quantity of the second order, because \(u\) is a finite quantity by the last equation in \Go{en-1.2-s317}{§ 317}.

If we wish to represent the elasticity of the angle by finite forces, take as the point of application of the force acting on \(LM\) a point \(l\) lying on the straight extension of \(LM\) at a finite distance from \(M\). Draw a straight line through \(l\) at a finite angle to \(LM\), meeting the extension of \(MN\) at \(n\), and let \(n\) be the point of application of the force on \(MN\). Then the two forces have directions \(ln\) and \(nl\), and their common magnitude is \(u:Ml\cdot \sin Mln\) and hence finite.

\emph{c}) Suppose a part \(MO\) is cut off from the elastic string \(AMO\) in equilibrium and the part \(AM\) that is left is to remain in equilibrium. Here, unlike the perfectly flexible string, it is not enough to fix the endpoint \(M\) of this part. For the part \(MO\) acts on the part \(AM\) by the pressure exerted at \(M\) and also by one of the two elastic forces of the angle \(LMN\). This force has its point of application somewhere on \(LM\), say at \(L\), but never at \NFolio{MB3}{463}\(M\) itself. So if the part \(AM\) is still to be in equilibrium after the part \(MO\) is removed, we must either add two forces to take the place of that pressure and this elastic force, or fix the points of application \(M\) and \(L\) of these two forces, and so fix the element \(LM\) itself.

\emph{d}) The two forces to be added to the element \(LM\) can in general be composed into a single force. Then to maintain equilibrium it is enough to apply that one force, call it \(R\), at any point on its line of action that is rigidly connected to the element \(LM\), or to fix such a point. Since the part \(AM\) of the string must still remain in equilibrium if we take it to be rigid, the force \(R\) and the external forces on \(AM\) must be in equilibrium just as for a rigid body. The expression for \(R\) is therefore \((-\int Xds, -\int Yds)\), and the moment of \(R\) about \(M\) is \(-u\), since the moment of the external forces about the same point was \(u\). This fully determines the magnitude and line of action of \(R\).

\emph{e}) Suppose the force \(R\) is applied at the point \(m\) on its line of action where that line meets the extension of the element \(LM\), that is, the tangent to the curve at \(M\). Resolve it there into two forces \(T\) and \(V\), of which \(T\) acts in the direction of the tangent and \(V\) makes \(90^{\circ}\) with that direction. Let the angle of \(R\) with the \(x\) axis be \(\varphi\) and the angle of the element \(ds\) with the same axis be \(\psi\). Then we have
\[\begin{aligned} R\cos\varphi&=-\int Xds,\quad & R\sin\varphi&=-\int Yds,\\ ds\cos\psi&=dx,\quad & ds\sin\psi&=dy, \end{aligned}\]
and hence
\[\begin{gathered} T=R\cos(\varphi-\psi)=-\frac{dx}{ds}\int Xds-\frac{dy}{ds}\int Yds,\\ V=R\sin(\varphi-\psi)=-\frac{dx}{ds}\int Yds+\frac{dy}{ds}\int Xds=\frac{du}{ds}. \end{gathered}\]

Now about the point \(M\) the moment of \(T\) is zero and the moment of \(V\) is \(Mm\cdot V\), so the moment of the resultant \(R\) of \(T\) and \(V\) is also \(Mm\cdot V\). But by \emph{d}) the moment of \(R\) is \(-u\), and therefore
\[Mm=-\frac{u}{V}=-\frac{ds(\int dy\int Xds-\int dx\int Yds)}{dy\int Xds-dx\int Yds}=-\frac{uds}{du}\]
\NFolio{MB3}{464}which determines the point \(m\) on the line of action of \(R\). Thus, instead of assuming the element \(LM\) to be immovable, it is enough to fix the point \(m\) that lies on the straight extension of \(LM\).

\emph{f}) If the string is inelastic, a force acting on \(M\) in the direction of the tangent is enough to maintain equilibrium of the part \(AM\) cut off at \(M\). It is the force we called the tension of the string above. But in the elastic string the force \(T\), whose line of action lies along the tangent and for which \(M\) itself can be taken as the point of application, is not yet enough to maintain equilibrium. The force \(V\) normal to the tangent at \(m\) must be added, or, which amounts to the same thing, the element \(LM\) must be made to move only along its own line by some means, say by two fixed points past which it can slide. So if we wish to speak of the \Sp{tension} of an \Sp{elastic} string as we do for a perfectly flexible one, we have to \Sp{define it as the force} which, if the string is cut at some point and the last element there can move only in the direction of the tangent, must be applied in that same direction at the last point to maintain equilibrium.

The force \(T\) is thus the tension of the elastic line, and is either actual tension, as in perfectly flexible strings, or pressure, according as \(T\) is positive or negative.

The same expression we have just found for the tension in the elastic string also gives the tension in the perfectly flexible string if we multiply the equations that hold for the latter,
\[\int Xds+T\xi=0,\text{ and }\int Yds+T\eta=0\quad\text{(§. 280)}\]
where \(\xi=dx:ds\) and \(\eta=dy:ds\), by \(\xi\) and \(\eta\), respectively, and then add them.

\SecKey{1.2-s319}§ 319. In equation (\emph{A}) for the equilibrium of the elastic string, given at the end of \Go{en-1.2-s317}{§ 317}, the value of the \Sp{moment} \(u\) still has to be determined. It varies from one point of the string to another. Notice first that, in a uniformly elastic string whose elements are all taken to have equal lengths, the variation of the moment \(u\) from one point \(M\) of the string to another can depend only on the variation of the angle \(d\psi\) by which the element \(MN\) is deflected from the direction of the preceding element \NFolio{MB3}{465}\(LM\). One thing is certain in general about this dependence: as the angle \(d\psi\) increases, the moment \(u\) must increase too. For if of the two elements \(LM\) and \(MN\) we fix \(LM\) and apply a force \(p\) normal to the other element \(MN\) at a specified point \(N'\), strong enough to keep it at the inclination it is to have to the first, the force \(p\) and hence its moment about \(M\), that is, \(MN'\cdot p\), must be greater the greater the inclination \(d\psi\) of \(MN\) to \(LM\).

The simplest assumption, and one that agrees very well with experience, is that with the point of application \(N'\) unchanged, the force \(p\), and hence its moment, which by \Go{en-1.2-s316}{§ 316} is the same as the moment \(u\) of the elasticity of the angle \(LMN\), is proportional to the angle \(d\psi\). Accordingly, since by equation (\emph{A}) \(u\) is a finite quantity with the same sign as \(-d\psi\) (\Go{en-1.2-s318}{§ 318}, \emph{a}), and since \(ds\) was taken as constant, we must put
\[u=-\frac{\varepsilon d\psi}{ds},\]
where \(\varepsilon\) is a positive constant depending on the elasticity of the string. The constancy of \(ds\) no longer matters, since only the ratio of \(d\psi\) to \(ds\) is now at issue.

Other expressions for \(u\) are
\[u=-\frac{2\varepsilon\Delta}{ds^{3}}=\frac{\varepsilon}{r}=\varepsilon\frac{dyd^{2}x-dxd^{2}y}{ds^{3}}.\]

Here \(\Delta\) denotes the elementary triangle \(LMN=\frac{1}{2}ds^{2}d\psi\), and \(r\) the radius of curvature at \(M\) (\Go{en-1.2-s273}{§ 273}), to be taken as positive or negative according as the angle \(\psi\) decreases or increases. The fourth expression for \(u\) follows directly from the first by differentiating the equation \(\operatorname{tang}\psi=dy:dx\).

Substituting the fourth expression for \(u\) in equation (\emph{A}) gives
\[\int dy\int Xds-\int dx\int Yds=\varepsilon\frac{dyd^{2}x-dxd^{2}y}{ds^{3}} \tag{\emph{B}}\]
as the differential equation for equilibrium in an elastically bendable string in a plane. It says \emph{that the moment, about any point of the string, of all the external forces acting on the string from its beginning to that point is proportional to the curvature of the string at that same point.}

This equation gives the equation of the curve of the string if \(X\) and \(Y\) are given \NFolio{MB3}{466}functions of \(x\) and \(y\), so that a force acts at each point of the string whose magnitude and direction depend in a given way on the location of that point in the plane. The necessary integrations introduce five arbitrary constants: three from the left-hand side of the equation, as for the perfectly flexible string (\Go{en-1.2-s281}{§ 281}, \emph{d}), and two from the right-hand side, since it still contains second-order differentials. Three of these five constants can be determined, as for the inelastic string in \Go{en-1.2-s281}{§ 281}, by requiring that the string pass through two given points and that the part of the string between them have a given length. The fourth and fifth constants can be determined by prescribing the directions of the elements of the string at the two points.

So for an elastically bendable string in a plane, if forces acting in that plane are to balance one another on it, we can choose at will two points the string is to pass through, the directions of the tangents to the string at those points, and the length of the string from one point to the other. Once these are specified, the shape of the string in equilibrium is fully determined.

\SecKey{1.2-s320}§ 320. We will now apply equation (\emph{B}) from \Go{en-1.2-s319}{§ 319} to the simplest possible case. No forces act on the individual elements of the string. Only the beginning and end of the string occupy given locations, and the string is required to touch given lines there, or, which amounts to the same thing, the first and last elements of the string are fixed in given positions. The curve formed under this condition by an originally straight, uniformly elastic, elastically bendable string is called \Sp{the elastic line} in the special sense.

Instead of taking one or the other of the two end elements to be immovable, we can let two forces act on two points of the element itself, or apply a single force, their resultant, at a point rigidly connected to the element (\Go{en-1.2-s318}{§ 318}, \emph{d}). Then by \Go{en-1.2-s319}{§ 319} we must express that the moment of the two forces on the first element, and thus also the moment of their resultant, about the point \((x, y)\) of the curve is inversely proportional to the radius of curvature at that point.

\NFolio{MB3}{467}Thus if \((A, B)\) is the resultant of the forces acting on the first element and \((a, b)\) is a point on the line of action of the resultant that is rigidly connected to the element, the equation of the elastic line is
\[B(a-x)-A(b-y)=\frac{\varepsilon}{r}\]
an equation that could also have been derived directly from the general equation (\emph{B}) by putting \(X=0\), \(Y=0\), taking the resulting constant quantities \(\int Xds\), \(\int Yds\) equal to \(A\), \(B\), respectively, and setting the constant still to be added on the left after the last integration equal to \(Ba-Ab\).

The force \((A, B)\) acting on a point connected to the first element and the resultant of the forces acting on the last element are the only external forces acting on the string, so they must be equal and directly opposite. Call the straight line that contains both their lines of action \Sp{the axis} of the elastic line. If we make the \(x\) axis coincide with this axis, then \(B=0\), \(b=0\), and the equation takes the very simple form
\[Ay=\frac{\varepsilon}{r}.\]

\emph{The elastic line thus has the characteristic property that its curvature at each point is proportional to the distance of that point from the axis.}

Accordingly, at points equally far from the axis the curvature has equal magnitude, and at points at different distances it differs, being greater at the farther point and smaller at the nearer one. Where the curve turns from one side of the axis to the other, the curvature passes through zero from positive to negative or the other way around. That is, the curve has a point of inflection wherever it crosses the axis. Nor can it have such a point anywhere else, since the radius of curvature \(r\) can become infinite only for \(y=0\).

Finally, it is clear that if the first or last point of the string lies on the axis, the force \(A\) to be connected with the element there can be applied at that point itself without having to apply it at another point connected to it. For example, in the case of an elastic bow pulled taut by a chord, the chord itself is the axis, and its tension is equal to the force denoted by \(A\). Thus the curvature of the bow is zero at both ends and is \NFolio{MB3}{468}greatest at the point farthest from the chord. Similarly, if the first element of an elastic rod is fixed in some position and a string with a weight hanging from it is attached to its last element, the vertical line of the string is the axis of the elastic curve formed by the rod.

\SecKey{1.2-s321}§ 321. To derive an equation between \(x\) and \(y\) from the equation of the curve between \(y\) and \(r\), first replace \(r\) with the angle \(\psi\) that the element \(ds\) makes with the axis. Then (\Go{en-1.2-s319}{§ 319})
\[Ay=\frac{\varepsilon}{r}=-\frac{\varepsilon d\psi}{ds}.\]
Differentiating this equation gives
\[Ady=A\sin\psi ds=-\varepsilon d\left(\frac{d\psi}{ds}\right).\]
Multiplying this by \(\frac{d\psi}{ds}\) and then integrating gives
\[A\cos\psi+C=\frac{1}{2}\varepsilon\left(\frac{d\psi}{ds}\right)^{2}=\frac{A^{2}y^{2}}{2\varepsilon}.\]

The constant \(C\) can be determined, among other ways, from the greatest deviation of the curve from the axis, that is, from the greatest value of \(y\), call it \(h\). This occurs for \(\psi=0\) or for \(\psi=180^{\circ}\) according as we take one direction or the other on the \(x\) axis, that is, the axis of the elastic line, as positive. Choose as the positive direction of this axis the one for which \(\psi\) is zero at the greatest value of \(y\). Then we have
\[A+C=\frac{A^{2}}{2\varepsilon}h^{2}\]
and hence
\[2\varepsilon(1-\cos\psi)=A(h^{2}-y^{2})\]
from which we can also see that the force \(A\) acting along the axis at the beginning of the curve acts in the chosen positive direction of the axis, since both \(\varepsilon\) and \(h^{2}-y^{2}\) are positive.

If we now also put
\[\frac{A}{2\varepsilon}(h^{2}-y^{2})=z^{2}\]
then
\[\frac{dx}{ds}=\cos\psi=1-z^{2}\]
and \NFolio{MB3}{469}\[\frac{dx}{dy}=\frac{\cos\psi}{\sin\psi}=\frac{\cos\psi}{\sqrt{1-\cos\psi}\sqrt{1+\cos\psi}}\]
that is,
\[dx=\frac{1-z^{2}}{z\sqrt{2-z^{2}}}dy.\]

Since \(z\) is a known function of \(y\), the variables in this equation are separated, and the integration thus made possible gives the required equation between \(x\) and \(y\). This integration, however, depends on the rectification of conic sections and so cannot be carried out in closed form.

As for the tension of the elastic line, since here \(\int Xds=A\) and \(\int Yds=B=0\), we have
\[T=-A\frac{dx}{ds}=-A\cos\psi\quad\text{(§. 318, \emph{e})}.\]

\emph{The tension at any point of the elastic line is thus proportional to the cosine of the angle the tangent there makes with the axis. It is pressure or actual tension according as \(dx\) is positive or negative. That is, when we follow the curve from beginning to end and reckon the direction of travel by the direction of the force \(A\) acting at the beginning, the tension is pressure if the direction agrees with this direction, the positive direction of the \(x\) axis, and actual tension if it is opposite to it.}

Thus at the point farthest from the axis, where \(dx=ds\), the tension is always a pressure and, of all the pressures and actual tensions, it has the greatest absolute value, \(A\).

Consider for example the elastic line \(PRSTQ\) (cf. \Go{en-fig-MB3_469.87_a}{Fig. 87}, \emph{a} and \emph{b}), at whose beginning \(P\) and end \(Q\) equal and opposite forces act in the directions \(MP\) and \(NQ\). Here \(PQ\) is therefore the axis and \(MP\) its positive direction, and the tangents to the curve at \(R\) and \(T\) meet the axis at right angles. Then \(x\) decreases from \(P\) to \(R\), increases from \(R\) to \(T\), and \NFolio{MB3}{470}decreases again from \(T\) to \(Q\). So there is actual tension from \(P\) to \(R\) and from \(T\) to \(Q\), but pressure from \(R\) to \(T\). At \(R\) and \(T\), where \(dx=0\), one passes through zero into the other.

\Figs{\OneFig{MB3_469.87_a}{87, a}}
\Figs{\OneFig{MB3_469.87_b}{87, b}}
In the less curved line \(PSQ\) (cf. \Go{en-fig-MB3_470.88}{Fig. 88}), \(x\) increases continuously from \(P\) to \(Q\), so pressure prevails everywhere. In both kinds of curve, however, \(S\) denotes the point farthest from the axis, where the pressure is strongest.

\Figs{\OneFig{MB3_470.88}{88}}
\SecKey{1.2-s322}§ 322. If we expand the coefficient of \(dy\) in the differential equation obtained in \Go{en-1.2-s321}{§ 321} into a series in increasing powers of \(z\), this series will converge rapidly when the curve deviates only a little from its axis, and hence when \(h\), and with it \(z\), is small. For a very slight deviation it can be enough to retain only the first term of the series. We then have
\[dx=\frac{dy}{\sqrt{2}\cdot z}=\sqrt{\frac{\varepsilon}{A}}\cdot\frac{dy}{\sqrt{h^{2}-y^{2}}}\]
and on integrating,
\[y=h\sin\left(\sqrt{\frac{A}{\varepsilon}}\cdot x\right)\]
where we have dropped the new constant on the assumption that \(y\) and \(x\) are to vanish together. The line this represents runs in waves above and below the axis (cf. \Go{en-fig-MB3_470.89}{Fig. 89}) and crosses it at points \(F\), \(H\), \(K\), \(M\), each separated from the next by an interval equal to \(\pi\sqrt{\varepsilon:A}\), where \(\pi\) is half the circumference of a circle of radius \(1\). Midway between any two such points the curve deviates most from the axis, by an amount equal to \(h\).

\Figs{\OneFig{MB3_470.89}{89}}
If we let \(l\) be the length of the arc \(FGH\) of the curve between two successive intersections with the axis, then \(l\) is greater than the portion \(\pi\sqrt{\varepsilon:A}\) of the axis that it spans, and hence \NFolio{MB3}{471}\[A>\frac{\pi^{2}\varepsilon}{l^{2}}.\]

Now if the arc \(FGH\) is to be in equilibrium on its own, the two equal and directly opposite forces \(A\) must be applied directly at the beginning and end of the arc. So we draw the remarkable conclusion:

\emph{If an elastic straight line is to be bent into an arc by two equal, opposing forces applied at its ends, their common intensity must exceed a certain minimum. This minimum intensity, also called \Sp{the elastic force of the straight line}, is directly proportional to the coefficient of elasticity \(\varepsilon\) and inversely proportional to the square of the length \(l\) of the straight line.}

For example, the least force needed to bend a straight line two or three times as long is just a fourth or a ninth of the least force needed to bend the straight line of the original length.

Extend the elastic line \(FGH\) beyond \(H\) until it meets the axis again at \(K\), \(M\), \(\ldots\). Then the straight segments \(FH\), \(HK\), \(KM\), \(\ldots\) are all equal, and the arcs \(FGH\), \(HIK\), \(\ldots\) are all equal too. We can apply the force equal and opposite to \(A\) at \(K\) or at \(M\), \(\ldots\) instead of at \(H\). So the least force needed to bend a straight line of length \(2l\), or \(3l\), \(\ldots\), or \(il=k\) into a double arc such as \(FK\), or a triple arc such as \(FM\), \(\ldots\), or an \(i\)-fold arc, must be just as great as the least force needed to turn a straight line \(=l=k:i\) into a single arc \(FGH\). The force must therefore be proportional to \(i^{2}:k^{2}\), that is, directly proportional to the square of the number of arcs into which the straight line is to be divided, and inversely proportional to the square of its length.

\SecKey{1.2-s323}§ 323. The many forms the elastic line can take\Fn{\Sp{Euler} counts nine species of these forms. See his Methodus inveniendi lineas curvas etc. Additam. I., de curvis elasticis.} include the \Sp{circular form}. For imagine that a closed circle becomes uniformly elastic and tends to straighten out. Since the curvature of the circle is everywhere the same, there is no reason \NFolio{MB3}{472}why any part of it, if it changes its curvature at all, should change it more or less than another part. But a uniform change in curvature would make the circle itself either larger or smaller, and that cannot happen, since the line is to have an invariable length. So the circle remains unchanged.

\emph{The axis of the elastic circle must be taken to be a straight line at an infinite distance in the plane of the circle.} For only on this assumption can the distance of each point of the circle from the axis be taken as proportional to the curvature of the circle, which is constant from point to point.

So if a part of the elastic circle, separated from the rest, is to retain its circular arc unchanged, we must either fix the first and last elements of the arc or, if one or both of these elements are left movable, apply a force at an infinitely distant point rigidly connected to the movable element. The moment of this force about the endpoint left movable must be equal to the finite moment of the elasticity. The force is thus infinitely small, since its moment would otherwise be infinitely large if the force were finite. But we know from \Go{en-1.1-s26}{§ 26}, \emph{b} that an infinitely small force acting at an infinitely distant point has the effect of a couple. So at two points rigidly connected to the movable end element of the arc we must apply two equal, parallel, and opposite forces whose moment, of the same magnitude about all points in the plane (\Go{en-1.1-s31}{§ 31}), is equal to the moment of the elasticity.

Conversely, if only a couple can keep the free end of the elastic line in equilibrium, the line is a circular arc. For at each point \(M\) of the elastic line, the moment about it of the forces connected with the free end element is proportional to the curvature at \(M\), and the moment of a couple is of equal magnitude about all points in its plane. Thus on the stated assumption the curvature must be constant from point to point, and the curve must therefore be a circle.

Since a couple can, moreover, be transferred anywhere in its plane (\Go{en-1.1-s17}{§ 17}), let the directions of the forces of that couple be normal to the tangent at the end of the arc. Then it is clear \emph{that in an elastic circle or circular arc the tension is zero.}

\SecKey{1.2-s324}\NFolio{MB3}{473}§ 324. We now turn to the equilibrium of an \Sp{elastically bendable string in space}. For the equilibrium of a perfectly flexible string, when a force with components \(Xds\), \(Yds\), \(Zds\) acts on each element \(ds\), we have by \Go{en-1.2-s281}{§ 281}, \emph{b} the three equations
\[\begin{aligned} \int dz\int Yds-\int dy\int Zds&=0,\\ \int dx\int Zds-\int dz\int Xds&=0,\\ \int dy\int Xds-\int dx\int Yds&=0, \end{aligned}\]
each of which follows from the other two. The last, for example, says that if we project the curve of the string and the forces acting on it onto the plane of \(x\), \(y\), then the moment of all the projected forces acting on the curve from its beginning to the point \((x, y, z)\), taken about the projection \((x, y)\) of the point \((x, y, z)\), is zero.

If the string is not perfectly flexible and its elasticity resists bending, we can picture it as in \Go{en-1.2-s317}{§ 317} by adding two equal and directly opposite forces to every two successive elements of the curve, such as \(LM\) and \(MN\) (cf. \Go{en-fig-MB3_461.86}{Fig. 86} on p. 461). They tend to undo the bend \(LMN\), and the one acting on \(MN\) has a moment about \(M\) of
\[u=-2\varepsilon\cdot LMN:LM^{3}\quad\text{(§. 319)},\]
where \(\varepsilon\) again denotes the constant coefficient of elasticity. The moment of the force acting on \(LM\) about the same point \(M\) is \(-u\). Any two forces paired in this way are equal and directly opposite in every projection as well. So if \(A\) is the beginning of the string, \(M\) the point \((x, y, z)\), and \(A'\), \(L'\), \(M'\), \(N'\) are the projections of \(A\), \(L\), \(M\), \(N\) on one of the three coordinate planes, then just as in \Go{en-1.2-s317}{§ 317} the moment about \(M'\) of all the elastic forces acting in the projection from \(A'\) to \(M'\) reduces to the moment of the force alone exerted by the element \(M'N'\) on the element \(L'M'\). This moment, call it \(-u'\), has to be added to the left-hand side of the first, second, or third of the equations above, as we take for the coordinate plane the plane of \(yz\), \(zx\), or \(xy\) in succession.

But if \(p\) is any force in the plane \(LMN\) and \(p'\) is the projection of that force on the plane \(L'M'N'\), the moment of \(p\) about \(M\) is to the moment of \(p'\) about \(M'\) as the triangle determined by \(p\) and \(M\) is to the one determined by \(p'\) \NFolio{MB3}{474}and \(M'\), and hence as \(LMN\) is to \(L'M'N'\), since every triangle in one plane is in the same ratio to its projection on the other. We therefore also have \(u:u'=LMN:L'M'N'\), and hence
\[u'=-2\varepsilon\cdot L'M'N':LM^{3}.\]

So if we let the projections of the area of the triangle \(LMN\) onto the planes of \(yz\), \(zx\), and \(xy\) be \(\Delta_1\), \(\Delta_2\), and \(\Delta_3\), respectively, then
\[\frac{2\varepsilon\Delta_1}{ds^{3}},\quad \frac{2\varepsilon\Delta_2}{ds^{3}},\quad \frac{2\varepsilon\Delta_3}{ds^{3}}\]
are the quantities still to be added to the left-hand sides of the three equations. Finally, since by \Go{en-1.2-s319}{§ 319}
\[2\Delta_3=dxd^{2}y-dyd^{2}x\]
and likewise
\[\begin{aligned} 2\Delta_1&=dyd^{2}z-dzd^{2}y,\\ 2\Delta_2&=dzd^{2}x-dxd^{2}z \end{aligned},\]
the equations for equilibrium in an elastically bendable string in space, when a force \((Xds, Yds, Zds)\) acts on each element \(ds\), become
\[\begin{aligned} \int dz\int Yds-\int dy\int Zds&=\varepsilon\frac{dzd^{2}y-dyd^{2}z}{ds^{3}},\\ \int dx\int Zds-\int dz\int Xds&=\varepsilon\frac{dxd^{2}z-dzd^{2}x}{ds^{3}},\\ \int dy\int Xds-\int dx\int Yds&=\varepsilon\frac{dyd^{2}x-dxd^{2}y}{ds^{3}}, \end{aligned}\]
three equations, each of which, as with those for the inelastic line, must follow from the other two. And this is confirmed at once if we differentiate the equations, multiply them by \(dx\), \(dy\), \(dz\), respectively, and finally add them. For this gives the identity \(0=0\).

\SecKey{1.2-s325}§ 325. \Sp{Additions}. \emph{a}) Since each of the three equations just established follows from the other two, any two of them already suffice to determine the shape of the string in equilibrium if \(X\), \(Y\), \(Z\) are given as functions of \(x\), \(y\), \(z\). In the calculation this requires, the integral expressions on the left of the two equations selected give five constants, as noted for the inelastic line in \Go{en-1.2-s281}{§ 281}, \emph{d}. The \NFolio{MB3}{475}second-order differentials on the right of the two equations give four more. Thus the two equations, when fully integrated, contain \Sp{nine constants}.

To determine these constants, we can, as in the place cited, fix the values of five of them by taking the coordinates of the beginning and the end of the string, and its length, as given. Now for a curve in space expressed by its two equations to have a given straight line passing through one of its points as its tangent there, two equations relating the coordinates of that point to the angles that determine the direction of the line must be satisfied. So we can take as given the directions of the tangents at the beginning and end of the string to determine the other four constants.

The same theorem we stated in \Go{en-1.2-s319}{§ 319} for the elastic curve in a plane therefore also holds for this curve in space. If two points of an elastically bendable string occupy given locations, if its elements there have given directions, and if, moreover, all the elements of the string are acted on by forces whose intensities and directions are given functions of their points of application, then the shape of the string is fully determined.

\emph{b}) If the elastic string in space is cut at any point \(M\), equilibrium can, just as in \Go{en-1.2-s318}{§ 318}, \emph{c}, be secured either by fixing the last remaining element \(LM\) or by applying certain forces to it. The moment of these forces about \(LM\) as axis is therefore zero. Hence the moment about \(LM\) of all the external forces acting on the string up to \(M\) must also be zero, since they balance the forces to be applied at \(LM\). The same can be seen from the three main equations. For the moments on their left-hand sides, taken for the projections of the external forces about the projections of \(M\), can also be regarded as moments of those forces themselves about three lines drawn through \(M\) parallel to the \(x\), \(y\), and \(z\) axes (\Go{en-1.2-s281}{§ 281}, \emph{b}). The last element \(LM\) makes angles with these parallels whose cosines are \(\frac{dx}{ds}\), \(\frac{dy}{ds}\), \(\frac{dz}{ds}\). If we multiply the three moments by these cosines and then add them, we get the moment of the external forces about \(LM\) (\Go{en-1.1-s90}{§ 90}). But this moment reduces to zero when we \NFolio{MB3}{476}replace the other three moments by their values on the right-hand sides of the equations.

\emph{c}) For an elastically bendable string in space, the forces to be applied to the last element \(LM\), or \(ds\), in general cannot be reduced to a single force. If each is resolved into two forces, one normal to \(ds\) and one acting along \(ds\), then by the definition of tension in \Go{en-1.2-s318}{§ 318}, \emph{f}, the sum of the forces acting along \(ds\) is the \Sp{tension} of the element \(ds\). The points of application do not matter when composing these forces into the tension, and the forces to be applied to \(ds\) are in equilibrium with the external forces acting on the string from its beginning to the element \(ds\). So we can also find the tension by transferring the latter forces to one and the same point, keeping them parallel but reversing their directions, and then projecting their resultant, which is \((-\int Xds, -\int Yds, -\int Zds)\), onto the direction of the element \(ds\). That is, multiply by the cosine of the angle the resultant makes with the element \(ds\). The tension thus comes to
\[T=-\frac{dx}{ds}\int Xds-\frac{dy}{ds}\int Yds-\frac{dz}{ds}\int Zds\]
and, as in \Go{en-1.2-s318}{§ 318}, \emph{f}, it is actual tension or pressure according as the value found for \(T\) is positive or negative.

It is also easy to see that the same considerations that have just led us to the expression for \(T\) in the elastic string give that same expression for \(T\) in the inelastic string as well. Indeed, the expression follows from combining equations \Go{en-eq-1904-1}{(1)} and \Go{en-eq-1906-2}{(2)} in \Go{en-1.2-s280}{§ 280}.

\SecKey{1.2-s326}§ 326. After these general considerations on the elastically bendable string in space, let us look more closely at the special case where \Sp{no external forces} act on the string and only its first and last elements are \Sp{fixed} at given locations and in given directions.

If one of the two end elements is freed and the shape of the string is to stay the same, forces of specified \NFolio{MB3}{477}direction and intensity must be applied at points on the element or at points rigidly connected to it. Forces can likewise replace the fixed constraint on the other end element. These last forces must balance the first ones, just as for a rigid body.

We will reduce the forces to be applied in this way to the first element, now movable, to a single force \(A\) and a couple, as can always be done in the general case. We will do so in such a way that the single force is normal to the plane of the couple. Now take the line of action of \(A\) as the \(x\) axis, and hence the plane of the couple, or a plane parallel to it, as the plane of \(y\), \(z\). Then if we set the moment of the couple about a point in its plane equal to \(m\), its moment about the \(x\) axis, or any axis parallel to it, is also \(m\). But about the \(y\) axis, the \(z\) axis, or any axis parallel to either, it is zero. Further, the moments of the force \(A\) about three axes drawn through the point \((x, y, z)\) of the curve parallel to the \(x\), \(y\), \(z\) axes are respectively \(0\), \(-Az\), \(+Ay\)\Fn{In general, the moments about these same three axes of a force \((A, B, C)\) with point of application \((a, b, c)\) are
\[\begin{gathered} C(b-y)-B(c-z),\quad A(c-z)-C(a-x),\\ B(a-x)-A(b-y) \end{gathered}\]
(\Go{en-1.1-s65}{§§ 65} and \Go{en-1.1-s66}{66}).}. The moments about these three axes of all the forces acting on the first element of the string are therefore, respectively,
\[m,\quad -Az,\quad +Ay\]
and since no forces other than these are to act on the string up to the point \((x, y, z)\), we have to substitute these three moments for the integral expressions on the left-hand sides of the three main equations. If we also take \(dx\) to be constant for greater simplicity, we get the three equations
\[\left\{\begin{gathered} m=\varepsilon\frac{dzd^{2}y-dyd^{2}z}{ds^{3}},\\ -Az=\varepsilon\frac{dxd^{2}z}{ds^{3}},\quad Ay=-\varepsilon\frac{dxd^{2}y}{ds^{3}}, \end{gathered}\right. \tag{\emph{A}}\]
or alternatively
\[m=-\frac{2\varepsilon\Delta_1}{ds^{3}},\quad -Az=-\frac{2\varepsilon\Delta_2}{ds^{3}},\quad Ay=-\frac{2\varepsilon\Delta_3}{ds^{3}}\]
where \(\Delta_1\), \(\Delta_2\), \(\Delta_3\) are the projections of the elementary triangle \(LMN\) on the three coordinate planes (\Go{en-1.2-s324}{§ 324}). But if we \NFolio{MB3}{478}set this triangle \(LMN\) equal to \(\Delta\) and let \(r\) denote the radius of curvature at \(M\), then \(r=-ds^{3}:2\Delta\) (\Go{en-1.2-s319}{§ 319}). So we can also write the last three equations as
\[m=\frac{\varepsilon}{r}\frac{\Delta_1}{\Delta},\quad -Az=\frac{\varepsilon}{r}\frac{\Delta_2}{\Delta},\quad Ay=\frac{\varepsilon}{r}\frac{\Delta_3}{\Delta}. \tag{\emph{B}}\]

From them we can derive the following remarkable properties of \Sp{the elastic line in space} (cf. \Go{en-1.2-s320}{§ 320}). Let us call the present \(x\) axis, the straight line that is the principal line of the system of forces acting on the first element of the curve (\Go{en-1.1-s82}{§ 82}), \Sp{the axis} of the curve in the special sense. Now \(\Delta_1\) is the projection of the triangle \(\Delta\) on the plane of \(y\), \(z\). Hence \(\Delta_1:\Delta\) is the cosine of the angle that the plane of the triangle \(\Delta\) makes with the plane of \(y\), \(z\), or \(\sin\chi\), if \(\chi\) denotes the angle that the plane of \(\Delta\), that is, the plane of curvature, makes with the axis of the curve. So in place of the first of equations (\emph{B}) we can also write
\[m=\frac{\varepsilon}{r}\sin\chi. \tag{\emph{a}}\]

Further, by the property of orthogonal projections, \(\Delta_1^{2}+\Delta_2^{2}+\Delta_3^{2}=\Delta^{2}\), so that squaring the three equations (\emph{B}) and adding gives
\[m^{2}+A^{2}(y^{2}+z^{2})=\frac{\varepsilon^{2}}{r^{2}} \tag{\emph{b}}\]
which, combined with (\emph{a}), gives
\[A\sqrt{y^{2}+z^{2}}=\frac{\varepsilon}{r}\cos\chi \tag{\emph{c}}\]
and
\[A\sqrt{y^{2}+z^{2}}=m\operatorname{cotg}\chi. \tag{\emph{d}}\]

Now the first of these equations, (\emph{a}), tells us \emph{that the curvature of the elastic line is inversely proportional to the sine of the angle that the plane of curvature makes with the axis of the line.}

The second equation, (\emph{b}), is analogous to the equation \(Ay=\varepsilon:r\) for the elastic line in a plane (\Go{en-1.2-s320}{§ 320}) and says \emph{that the curvature at each point is proportional to the hypotenuse of a right triangle, one of whose legs has constant length (\(=m:A\)) and the other is equal to the distance of the point from the axis.}

So here too, as in \Go{en-1.2-s320}{§ 320}, the closer the curve comes to the axis, the weaker the curvature becomes. And since by (\emph{a}) \(\sin\chi\) increases with \(r\), the \NFolio{MB3}{479}plane of curvature gets ever closer to being normal to the axis. If the curve meets the axis anywhere, the curvature there is weakest (but is not zero as in \Go{en-1.2-s320}{§ 320}), and the plane of curvature, and hence the curve itself, is normal to the axis. The curve can become parallel to the axis only at an infinite distance from it. For if it does, the plane of curvature also becomes parallel to the axis, so \(\chi=0\), and hence \(r=0\) by (\emph{a}) and \(y^{2}+z^{2}=\infty\) by (\emph{b}).

The same follows directly from equation (\emph{d}), which shows \emph{that the distance of a point of the curve from the axis is proportional to the cotangent of the angle the plane of curvature makes with the axis.}

If we multiply the three equations (\emph{A}) by \(dx\), \(dy\), \(dz\), respectively, and add, we get
\[mdx+A(ydz-zdy)=0. \tag{\emph{e}}\]

Let \(F\), \(G\) be two points of the curve, \(F'\), \(G'\) their projections on the \(x\) axis, and \(F_1\), \(G_1\) their projections on the plane of \(y\), \(z\). Let \(O\) be the intersection of that axis with this plane. Then on integrating equation (\emph{e}) from \(F\) to \(G\) we get
\[m\cdot F'G'+A\cdot OF_1G_1=0\]
where \(OF_1G_1\) denotes the area in the plane of \(y\), \(z\) bounded by the straight lines \(OF_1\), \(OG_1\) and the projection \(F_1G_1\) of the arc \(FG\) of the curve. We can think of the curve as traced by the endpoint \(F\) of the straight line \(F'F\), which stays at right angles to the axis as it moves along it and at the same time rotates about it. Calling this line the \Sp{radius vector}, we can state the equation we have found as follows:

\emph{Each segment of the axis along which the radius vector moves stands in a constant ratio to the area swept out by the projection of the radius on a plane that meets the axis at right angles. This is the same ratio as that of the cotangent of the angle the plane of curvature at any point makes with the axis to the distance of the point from the axis.}

In the special case where \(m=0\), so that the forces acting on the first element can be reduced to a single force \(A\), equation (\emph{e}) gives \(ydz-zdy=0\) and thus \(y=az\). That is, the curve lies in a plane containing the axis and therefore the line of action of the force \(A\). Its curvature at the point \((x, y, z)\) is then, as equation (\emph{b}) shows and as we already know from \Go{en-1.2-s320}{§ 320}, proportional to \(\sqrt{y^{2}+z^{2}}\), that is, to the distance of the point from the axis.

\NFolio{MB3}{480}If, on the other hand, the forces to be applied to the first element can be reduced to a couple, so that \(A=0\), equations (\emph{b}) and (\emph{e}) become \(m=\varepsilon:r\) and \(mdx=0\), or \(x=\text{Const.}\). That is, the curve lies in a plane parallel to or coinciding with the plane of the couple, which by \Go{en-1.1-s50}{§ 50} amounts to the same thing. And the curvature is constant, so the curve itself is a circle, in agreement with what we already found in \Go{en-1.2-s323}{§ 323}.

\SecKey{1.2-s327}§ 327. In place of the three equations (\emph{A}), the two equations (\emph{b}) and (\emph{e}) can also be taken as the equations of the elastic line in space. So a line that satisfies these two equations is an elastic line with the \(x\) axis as its axis.

This includes, among others, \Sp{the cylindrical spiral}, or \Sp{helix}, and \Sp{the axis of the cylinder} will be \Sp{the axis of the curve}. First, every point of this spiral is at the same distance from the axis, and the curvature is constant as well, so equation (\emph{b}) is satisfied. Further, a cylindrical spiral is traced by the endpoint of a radius normal to the axis when that radius is rotated about the axis and at the same time moved along it, so that its advance is always proportional to its simultaneous rotation. So the condition expressed by equation (\emph{e}) is also satisfied.

If the form and size of a spiral are given and we are to find the forces needed to maintain it, or conversely if its form and size are to be determined from the forces, we need only combine equations (\emph{A}) of the elastic line with those of the spiral. For this purpose let \(a\) be the radius of the cylinder of the spiral, or the length of the radius vector just described, and \(b\) the distance it advances along the axis during one complete turn. If this axis is taken as the \(x\) axis, and if, on advancing in the positive direction of this axis, the simultaneous rotation takes place in the sense in which the \(z\) axis makes with the \(y\) axis an angle equal to \(90^{\circ}\) and not to \(270^{\circ}\), the equations of the spiral are
\[y=a\cos\frac{2\pi x}{b},\quad z=a\sin\frac{2\pi x}{b}.\]
Differentiation gives \NFolio{MB3}{481}\[dy=-\frac{2\pi z}{b}dx,\quad dz=\frac{2\pi y}{b}dx\]
and hence
\[ds=\frac{l}{b}dx,\text{ where }l=\sqrt{b^{2}+4\pi^{2}a^{2}}\]
that is, equal to the part of the spiral generated during one complete turn of the radius.

Differentiating once more and taking \(dx\) as constant, as in equations (\emph{A}), we get
\[d^{2}y=-\frac{4\pi^{2}y}{b^{2}}dx^{2},\quad d^{2}z=-\frac{4\pi^{2}z}{b^{2}}dx^{2}.\]

If we substitute these values of \(y\) and \(z\) and their differentials in the three equations (\emph{A}), the first gives
\[m=-\frac{8\pi^{3}\varepsilon a^{2}}{l^{3}}\]
and each of the other two gives
\[A=\frac{4\pi^{2}\varepsilon b}{l^{3}}\]
and this gives us the relations between the forces and the parameters of the curve.

The negative value found here for \(m\) shows that the sense of this moment must be opposite to the one in which the angle of the \(z\) axis with the \(y\) axis is \(90^{\circ}\), and hence also opposite to the sense in which the radius rotates when it advances in the positive direction along the \(x\) axis. So imagine this axis vertical, for example, and let the spiral wind upward from right to left around the axis. Take its lowest element as the first, the one to which the single force \(A\) and the forces of the couple are connected. Then the force \(A\) acting along the axis must point upward, and the sense of the horizontal couple must be from left to right.

From the values found for \(A\) and \(m\) we get the proportion
\[-m:A=2\pi a^{2}:b.\]

It shows that if the force \(A\) acting along the axis is represented geometrically by the distance \(b\) that the radius \(a\) travels along the axis in one turn, the moment \(m\) of the couple acting normal to the axis is represented by twice the base area of the cylinder, whose base is normal to the axis.

\NFolio{MB3}{482}If we make the arm of the couple equal to \(a\) and put \(m:a=B\), so that \(+B\) and \(-B\) are the forces of the couple, then
\[-B:A=2\pi a:b=\sqrt{dy^{2}+dz^{2}}:dx.\]

We can then position the couple so that its forces act perpendicularly to a radius at its two endpoints. Thus one force \(+B\) meets some element of the curve, and the other \(-B\) meets the axis, and so also the force \(A\). By the last proportion, \(-B\) and \(A\) can then be composed into a force parallel to the element, hence a force whose moment about the element is zero. Now the force \(+B\) that meets the element also has zero moment about it. This makes it quite easy to see that, as we could already infer from \Go{en-1.2-s325}{§ 325}, \emph{b}, the moment of the forces \(A\), \(B\), \(-B\) about each element of the curve is zero.

Finally, as for the tension of the spiral, since \(\int Xds=A\), \(\int Yds=0\), and \(\int Zds=0\), it is
\[T=-A\frac{dx}{ds}=-A\frac{b}{l}\]
and so is constant from point to point on the curve. The negative sign shows that it is pressure rather than actual tension.

\ShortRule
\SecKey{1.2-s328}§ 328. Before I leave the theory of equilibrium in an elastically bendable string, I want to show how the theorems called \Sp{the principle of vis viva} and \Sp{the principle of least action} in dynamics, which were carried over to equilibrium in a perfectly flexible string in \Go{en-1.2-s305}{§ 305}, can with due modification be applied \Sp{to an elastically bendable string as well}. To keep the calculation from becoming too long, however, I will restrict myself to the case where the string and the forces acting on it lie in a plane.

For this case the equation for equilibrium is
\[\int dy\int Xds-\int dx\int Yds=\varepsilon p\quad\text{(§. 319)}\]
where \(p\) denotes the reciprocal of the radius of curvature \(r\). The equation for tension, on the other hand, is
\[dx\int Xds+dy\int Yds=-Tds\quad\text{(§. 318, \emph{e})}.\]
\NFolio{MB3}{483}Put
\[\EqKey{en-eq-2237-1}dx=\xi ds,\quad dy=\eta ds,\quad dp=\varrho ds \tag{1}\]
so that
\[\xi^{2}+\eta^{2}=1\text{ and }\xi d\xi+\eta d\eta=0\]
and the two equations then become, after we differentiate the first,
\[\begin{aligned} \eta\int Xds-\xi\int Yds&=\varepsilon\varrho,\\ \xi\int Xds+\eta\int Yds&=-T. \end{aligned}\]
From this it follows that
\[\EqKey{en-eq-2237-2}\left\{\begin{aligned} \int Xds&=-T\xi+\varepsilon\varrho\eta,\\ \int Yds&=-T\eta-\varepsilon\varrho\xi; \end{aligned}\right. \tag{2}\]
and if we differentiate these two equations again, multiply them by \(\xi\) and \(\eta\), respectively, and add, we get
\[Xdx+Ydy=-dT+\varepsilon\varrho(\xi d\eta-\eta d\xi).\]

Now if \(\psi\), as before, denotes the angle that the tangent to the curve makes with the \(x\) axis, then
\[\EqKey{en-eq-2238-3}dx=\cos\psi\cdot ds,\quad dy=\sin\psi\cdot ds \tag{3}\]
consequently
\[\xi=\cos\psi,\quad \eta=\sin\psi \tag{3}\]
and hence
\[\xi d\eta-\eta d\xi=d\psi\]
further,
\[\EqKey{en-eq-2238-4}\frac{d\psi}{ds}=-\frac{1}{r}\text{ (§. 319) }=-p. \tag{4}\]
This gives
\[Xdx+Ydy=-dT-\varepsilon pdp.\]

Thus if \(Xdx+Ydy\) is \Sp{the exact differential of a function \(V\) of \(x\) and \(y\)}, if \(V'\) is the same function of the coordinates of the point \((x', y')\) of the curve of the string, and if \(T'\) is the tension and \(p'\) the reciprocal of the radius of curvature there, integrating the last equation from the point \((x', y')\) to the point \((x, y)\) of the curve gives
\[V-V'+T-T'+\frac{1}{2}\varepsilon(p^{2}-p'^{2})=0. \tag*{I.}\]

\emph{Consequently, if we know the function \(V\), the coordinates and radii of curvature at any two points of the curve of the string, and the tension at one of them, we can calculate the tension at the other at once.}

This is the \Sp{first} of the theorems to be proved here. To work out the \Sp{second}, which corresponds to the principle of least action, imagine any curve drawn in the plane of the string from an arbitrary \NFolio{MB3}{484}point \(M_1\) of that plane to another arbitrary point \(M_2\). Again suppose that \(Xdx+Ydy\) is the differential of a given function \(V\) of \(x\) and \(y\). At each point \((x, y)\) of this curve, use its radius of curvature \(1:p\) at \((x, y)\) to calculate \(T\) from equation I, taking the quantities \(V'\), \(T'\), \(p'\) for the point \((x', y')\) of the string to be given constants. Then form the integral \(\int Tds\) from \(M_1\) to \(M_2\). Now let the curve change by an infinitely small amount and examine the change \(\delta\int Tds\) that the integral undergoes.

By I,
\[\begin{aligned} \delta T&=-\delta V-\varepsilon p\delta p\\ &=-X\delta x-Y\delta y-\varepsilon p\delta p\quad\text{(cf. § 305)} \end{aligned}\]
and hence
\[\begin{aligned} \delta(Tds)&=\delta T\cdot ds+T\cdot \delta ds\\ &=-Xds\delta x-Yds\delta y-\varepsilon pds\delta p\\ &\quad+T\xi d\delta x+T\eta d\delta y\quad\text{(in the same place)}. \end{aligned}\]

Taking the integral of this from \(M_1\) to \(M_2\) gives the required change, since \(\int\delta(Tds)=\delta\int Tds\).

Now suppose the curve to be varied is the elastic string in equilibrium itself, so that \(M_1\) and \(M_2\) are two points on it. For the string, \(Xds\) and \(Yds\) have the values found by differentiating \Go{en-eq-2237-2}{(2)}. This gives
\[\begin{aligned} \delta(Tds)&=d(T\xi-\varepsilon\varrho\eta)\cdot \delta x+d(T\eta+\varepsilon\varrho\xi)\cdot \delta y\\ &\quad-\varepsilon pds\delta p+T\xi d\delta x+T\eta d\delta y\\ &=d(T\xi\delta x)+d(T\eta\delta y)+\varepsilon\Omega, \end{aligned}\]
where
\[\begin{aligned} \Omega&=-d(\varrho\eta)\delta x+d(\varrho\xi)\delta y-pds\delta p\\ &=-d(\varrho\eta\delta x)+d(\varrho\xi\delta y)+\Psi, \end{aligned}\]
where
\[\Psi=\varrho\eta\delta dx-\varrho\xi\delta dy-pds\delta p.\]

But by formulas \Go{en-eq-2238-3}{(3)} we have
\[\begin{aligned} \eta\delta dx-\xi\delta dy&=\sin\psi\cdot \delta(\cos\psi\cdot ds)-\cos\psi\cdot \delta(\sin\psi\cdot ds)\\ &=-ds\cdot \delta\psi; \end{aligned}\]
and consequently by \Go{en-eq-2237-1}{(1)} and \Go{en-eq-2238-4}{(4)},
\[\begin{aligned} \Psi&=-dp\delta\psi+d\psi\delta p=-d(p\delta\psi)+\delta(pd\psi)\\ &=-d(p\delta\psi)-\delta(p^{2}ds). \end{aligned}\]

\NFolio{MB3}{485}Thus putting
\[T\xi-\varepsilon\varrho\eta=F\text{ and }T\eta+\varepsilon\varrho\xi=G\]
gives
\[\delta(Tds)=d(F\delta x)+d(G\delta y)-\varepsilon d(p\delta\psi)-\varepsilon\delta(p^{2}ds)\]
and if we integrate from the point \(M_1\) to the point \(M_2\) of the curve of the string and put the value of
\[F\delta x+G\delta y-\varepsilon p\delta\psi\]
equal to \(A_1\) at \(M_1\) and to \(A_2\) at \(M_2\), we get
\[\delta\int(Tds+\varepsilon p^{2}ds)=A_2-A_1.\]

Now suppose that when the part \(M_1M_2\) of the curve of the string is varied, the points \(M_1\) and \(M_2\) stay in their places, so that \(\delta x\) and \(\delta y\) are zero at both points. Suppose also that the varied curve has the same tangents as the original at \(M_1\) and \(M_2\). Then \(\delta\psi\), being the variation of the angle the tangent makes with the \(x\) axis, is also zero at both points. Thus the quantities \(A_1\) and \(A_2\), which depend on the values of the variations \(\delta x\), \(\delta y\), and \(\delta\psi\) at \(M_1\) and \(M_2\), are likewise zero, and the last equation reduces to
\[\delta\int(Tds+\varepsilon p^{2}ds)=0 \tag*{II.}\]
that is,

\emph{If forces \((X, Y)\) are in equilibrium in an elastically bendable string and \(Xdx+Ydy\) is the exact differential of a function \(V\) of \(x\) and \(y\), consider all the curves that run from an arbitrary point \(M_1\) of the string to another arbitrary point \(M_2\) of it and at the same time touch the string at \(M_1\) and \(M_2\). It is the curve of the string itself, between \(M_1\) and \(M_2\), for which the integral taken from \(M_1\) to \(M_2\)}
\[\int\left(Tds+\varepsilon\frac{ds}{r^{2}}\right)\]
\emph{has its greatest or least value. Here \(T\) is to be calculated from the equation}
\[V-V'+T-T'+\frac{1}{2}\varepsilon\left(\frac{1}{r^{2}}-\frac{1}{r'^{2}}\right)=0,\]
\emph{where \(V'\), \(T'\), and \(r'\) denote the values of the function \(V\), the tension, and the radius of curvature at any one point of the curve of the string.}

\SecKey{1.2-s329}§ 329. \Sp{Additions}. \emph{a}) If \(X\) and \(Y\) are zero, so that no forces act on the string and only its first and last \NFolio{MB3}{486}elements are fixed in given positions, then \(V\) is constant, so \(V=V'\) and
\[T-T'+\frac{1}{2}\varepsilon(p^{2}-p'^{2})=0\]
that is,

\emph{In the elastic line} (\Go{en-1.2-s320}{§ 320}) \emph{the difference of the tensions at any two points is proportional to the difference of the squares of the reciprocals of the radii of curvature at the two points.}

\emph{b}) If we substitute the value of \(T\) given by the last equation into the integral that is a maximum or a minimum, the integral then
\[=\int[T'+\frac{1}{2}\varepsilon(p^{2}+p'^{2})]ds=C\cdot l+\frac{1}{2}\varepsilon\int p^{2}ds\]
where \(C\) is the constant quantity \(T'+\frac{1}{2}\varepsilon p'^{2}\) and \(l\) is the length of the curve drawn from \(M_1\) to \(M_2\). If we add the condition that \(l\) is constant, so that all the curves drawn from \(M_1\) to \(M_2\) are to have the same length, then \(\int p^{2}ds\) itself is a minimum. It cannot be a maximum, because here the integral can plainly grow beyond every bound with the length of the curve. This brings us to the remarkable theorem already discovered by \Sp{Daniel Bernoulli}\Fn{See the beginning of \Sp{Euler}'s paper de curvis elasticis, already cited in \Go{en-1.2-s323}{§ 323}. Euler relates that Bernoulli told him that he could express the total force contained in an elastic plate (lamina) by the simple expression \(\int(ds:r^{2})\), and that this expression, which he calls the vis potentialis of the plate, had to be a minimum for the elastic line.}:

\emph{Of all lines of equal length drawn from one given point to another, and touched at those points by straight lines whose positions are given, it is the elastic line for which the integral from one point to the other of the line element divided by the square of the radius of curvature is least.}

\emph{c}) In the investigations so far of the elastically bendable string, we have followed everyone who has written on the subject in taking the moment \(u\) of the elasticity at each point of the string to be proportional to the curvature there. This is the simplest hypothesis, and it agrees well with experience (\Go{en-1.2-s319}{§ 319}). Without consulting experience more closely, all we can assert is that the moment \(u\) is a function of the curvature, one that rises and falls with the curvature and passes through \NFolio{MB3}{487}zero to the opposite sign. For on the assumption that all the elements of the string have the same length, the moment \(u\) of the angle \(d\psi\) formed by the directions of two successive elements can depend only on this angle. And since \(u\) is a finite quantity and \(ds\) was taken as constant, \(u\) must be a function of \(d\psi:ds\), that is, of the curvature. That \(u\) must decrease and increase with the curvature, and so on, follows from the nature of the matter itself.

I make this remark here because, as I want to add, the calculation in \Go{en-1.2-s328}{§ 328} can also be carried out on the assumption that the moment \(u\) is a function of the curvature in general, and thus of \(r\) or \(p\) (\(=1:r\)).

Indeed, let \(P\) stand for any given function of \(p\), and accordingly let the more general equation for equilibrium in the elastic string be
\[\int dy\int Xds-\int dx\int Yds=P.\]

Then if we put \(dP=\Pi dp\), equations \Go{en-eq-2237-2}{(2)} become
\[\begin{aligned} \int Xds&=-T\xi+\Pi\varrho\eta,\\ \int Yds&=-T\eta-\Pi\varrho\xi. \end{aligned}\]

If we combine these equations in the way indicated above and put \(\int\Pi pdp=Q\), and take the value that \(Q\) assumes when \(x=x'\) and \(y=y'\) to be \(Q'\), in place of equation I we get
\[V-V'+T-T'+Q-Q'=0\]
and here too we can determine the tension \(T\) from the function \(V\) and the radius of curvature alone, since \(Q\) is a given function of the latter.

Continuing the calculation in the same way and noting that \(\delta Q=\Pi p\delta p\) and \(\delta P=\Pi\delta p\), we get
\[\begin{aligned} \Psi&=-dP\cdot \delta\psi+\delta P\cdot d\psi=-d(P\delta\psi)+\delta(Pd\psi)\\ &=-d(P\delta\psi)-\delta(Ppds), \end{aligned}\]
and so arrive at the integral
\[\int(Tds+Ppds)\]
which, under the same assumptions as in \Go{en-1.2-s328}{§ 328}, must be a maximum or a minimum.

\ShortRule
\NFolio{MB3}{488}\Head{\HeadMark{1.2-h2260}{Equilibrium in a Torsionally Elastic String}Equilibrium in a Torsionally Elastic String.}
\SecKey{1.2-s330}§ 330. We can take a curved line in space as given in size and shape if we are given the lengths of its elements, the angles between every two successive elements, and the angles that the planes of every two successive angles of the former kind make with one another. We began in this chapter by allowing all three kinds of quantities that determine a line of double curvature to vary, and let elastic forces arise from the \Sp{change in the lengths} of the elements (\Go{en-1.2-s313}{§§ 313}--\Go{en-1.2-s315}{315}). Next we took the lengths of the elements as constant and let only the two kinds of angles vary, with elastic forces generated by \Sp{changes in the angles of the first kind} (\Go{en-1.2-s316}{§ 316} to \Go{en-1.2-s329}{§ 329}).

Continuing in this way, as the third and last case we will take the lengths of the elements and the angles of the first kind as constant, and allow only \Sp{those of the second kind} to vary and generate elastic forces when they change. For simplicity, in the last investigation we set all the angles of the first kind equal to zero in the initial state of the line, so that it was a straight line. Likewise, as long as no forces act on the line, we will now take the angles of the second kind to be zero and thus assume a curve of single curvature.

Let \(L\), \(M\), \(N\), \(O\) be any four successive points of the curve, so that \(LM\), \(MN\), \(NO\) are three successive elements and \(LMN\), \(MNO\) are two successive angles of the first kind. Their planes originally coincide, and if external forces make them form an angle (of the second kind) with one another at their common element \(MN\), elastic forces are to drive them together again. If we remove the external forces but still wish to keep the dihedral angle unchanged, we can do so by joining any two points, say \(L\) and \(O\), one in each plane and neither on their common element \(MN\), by a rigid straight line \NFolio{MB3}{489}\(LO\) of invariable length. That fixes the position of each plane relative to the other. The pressures of the line \(LO\) therefore balance the elastic forces. So we can picture the elastic forces as two equal forces acting in the directions \(LO\) and \(OL\) on the planes \(LMN\) and \(MNO\), just as well as two forces directed along \(L'O'\) and \(O'L'\) if \(L'\) and \(O'\) are any other two points in the planes \(LMN\) and \(MNO\). Let \(p\) and \(-p\) denote the first two forces, and \(p'\) and \(-p'\) the last two. Then by the same reasoning as in \Go{en-1.2-s316}{§ 316}, if the element \(MN\) is taken to be immovable, the forces \(p\) and \(p'\) acting in the directions \(LO\) and \(L'O'\) on the plane \(LMN\), which can rotate about \(MN\), must be equivalent. Their moments, those of \(p\) and \(p'\) about \(MN\) as axis, must therefore be equal. We will call their common magnitude the moment of elasticity of the dihedral angle \(LMN^{\wedge}MNO\) and denote it by \(v\) if the axis has length \(1\). Knowing this moment, we can find the intensity of the force \(p\) or \(p'\) for each given direction of that force. For the moment about the line \(MN\) as axis of a force represented in magnitude and direction by \(LO\) is six times the volume of the pyramid \(MNLO\) (\Go{en-1.1-s59}{§ 59}), which is equal to the pyramid \(LMNO\) (\Go{en-1.1-s63}{§ 63}, 1). Hence by \Go{en-1.1-s91}{§ 91} the moment of a force \(p\) directed along \(LO\) about an axis having direction \(MN\) and length \(1\) is
\[v=\frac{6\cdot LMNO}{LO\cdot MN}p,\text{ hence }p=\frac{LO\cdot MN}{6\cdot LMNO}\cdot v.\]
So here, just as for the angle between lines in \Go{en-1.2-s316}{§ 316}, the moment of elasticity fully determines the effect of the elasticity.

Finally, as for the magnitude of the moment \(v\), here too the most natural hypothesis is surely to take it as proportional to the dihedral angle in question in a uniformly elastic string once the elements of the string are taken to be equal. Thus in general, whether or not \(ds\) is taken as constant, we put
\[v=\vartheta\frac{d\chi}{ds},\]
where \(d\chi\) denotes the infinitely small dihedral angle and \(\vartheta\) a constant that depends on the elasticity of the string.

\NFolio{MB3}{490}Finally, since
\[\begin{aligned} 6LMNO&=2LMN\cdot\frac{2MNO}{MN}\cdot\sin LMN^{\wedge}MNO\\ &=4\frac{LMN^{2}}{ds}d\chi=4LMN^{2}\cdot\frac{v}{\vartheta}, \end{aligned}\]
on the same hypothesis the moment \(v\) can also be taken equal to
\[\vartheta\cdot 6LMNO:4LMN^{2}.\]
Here \(\vartheta\) is a positive quantity, because the moment \(v\) has the same sign as the pyramid \(LMNO\).

\SecKey{1.2-s331}§ 331. With this established, we now go on to derive the \Sp{differential equations} that put our problem into a form we can calculate with. Here, as in the previous investigation, we will take the equations for equilibrium in a perfectly flexible string established in \Go{en-1.2-s281}{§ 281}, \emph{b} as our starting point. This perfect flexibility is now limited by two conditions. What we called the angles of the first kind in \Go{en-1.2-s330}{§ 330} are invariable, and those of the second kind are elastic. We therefore have to add two other kinds of forces to those already appearing in the equations. To let these new forces act on the string itself, just as the forces already present do, and so enter into the calculation in the same way, we imagine fixing the angles of the first kind by connecting the first and third of every three successive points of the string, such as \(L\), \(M\), \(N\), by a straight line \(LN\) of invariable length. In keeping with the preceding explanations, we imagine the elasticity of the angles of the second kind, or dihedral angles, to consist in two equal and directly opposite forces acting on the first and fourth of every four successive points, such as \(L\), \(M\), \(N\), \(O\). The forces that are now to balance one another in the string are thus:

1) The external forces \((Xds, Yds, Zds)\) acting on the individual elements \(LM\), \(MN\), \(NO\), \(\ldots\), including the finite forces active at the beginning and the end of the string;

2) the pressures exerted by the rigid straight lines \(LN\), \(MO\), \(\ldots\) on the points of the string that bound them;

3) the elastic forces whose lines of action coincide with \(LO\), \(\ldots\).

\NFolio{MB3}{491}Following the general equations in \Go{en-1.2-s281}{§ 281}, we must first express analytically that the moment of all the forces acting on the string from the beginning \(A\) to the point \(M\) is zero about each of the three axes drawn through an arbitrary point \((x, y, z)\), or \(M\), of the string parallel to the coordinate axes. In this way we get three equations, or rather only two, since after differentiation any two of them give the third.

The pressures acting on the string from \(A\) to \(M\) come in equal and directly opposite pairs, except for the two driving the points \(L\) and \(M\) in the directions \(LN\) and \(MO\). The pressures opposite to these act on the points \(N\) and \(O\), which no longer belong to the part \(AM\) of the string. And because the pressure directed along \(MO\) meets every axis drawn through \(M\), the moment of all those pressures about such an axis reduces to the moment of the pressure directed along \(LN\) alone. Let the moments of this pressure about the three axes drawn through \(M\) parallel to the \(x\), \(y\), \(z\) axes be \(p\), \(q\), \(r\), respectively.

In exactly the same way, if \(K\) is the point immediately preceding \(L\), the moments of all the elastic forces from \(A\) to \(M\) reduce to the moments of the two forces acting on \(K\) and \(L\) in the directions \(KN\) and \(LO\). Let the moments of the first of these two forces about the three axes be \(f_{\prime}\), \(g_{\prime}\), \(h_{\prime}\), and those of the second \(f\), \(g\), \(h\). If we also write \((X)\), \((Y)\), \((Z)\) for the moments of the external forces from \(A\) to \(M\) about the same three axes, the three equations mentioned above are
\[\left\{\begin{aligned} (X)+p+f_{\prime}+f&=0,\\ (Y)+q+g_{\prime}+g&=0,\\ (Z)+r+h_{\prime}+h&=0, \end{aligned}\right. \tag{\emph{a}}\]
and all that remains is to eliminate from these equations the pressure that determines the values of \(p\), \(q\), \(r\). The easiest way to find the two resulting equations is to form the sum of the three equations twice, first after multiplying them by the cosines \(\xi_{\prime}\), \(\eta_{\prime}\), \(\zeta_{\prime}\) of the angles that the element \(LM\) makes with the coordinate axes, and then after multiplying them by the cosines \(\xi\), \(\eta\), \(\zeta\) of the angles the element \(MN\) makes with the same three axes. In this way we get
\[\left\{\begin{aligned} (X)\xi_{\prime}+(Y)\eta_{\prime}+(Z)\zeta_{\prime}+f_{\prime}\xi_{\prime}+g_{\prime}\eta_{\prime}+h_{\prime}\zeta_{\prime}&=0,\\ (X)\xi+(Y)\eta+(Z)\zeta+f\xi+g\eta+h\zeta&=0. \end{aligned}\right. \tag{\emph{b}}\]
\NFolio{MB3}{492}For the sums \(p\xi_{\prime}+q\eta_{\prime}+r\zeta_{\prime}\) and \(f\xi_{\prime}+g\eta_{\prime}+h\zeta_{\prime}\) are, by \Go{en-1.1-s90}{§ 90}, the moments about \(LM\) as axis of the pressure directed along \(LN\) and the elastic force directed along \(LO\). Each moment is zero because the axis \(LM\) meets the lines of action of the pressure and the elastic force at \(L\). We can likewise see that \(p\xi+q\eta+r\zeta\) and \(f_{\prime}\xi+g_{\prime}\eta+h_{\prime}\zeta\), the moments of the pressure directed along \(LN\) and the elastic force directed along \(KN\) about \(MN\) as axis, are also zero.

Of the two equations (\emph{b}), the first says that the moment of all forces acting on the string from \(A\) to \(L\) (or \(M\)) is zero about the element \(LM\) as axis. The second says that the moment of all forces from \(A\) to \(M\) (or \(N\)) about the axis \(MN\) is zero. So both equations say one and the same thing, only for two different points on the curve. Since these two points are infinitely close to one another, one of these equations must follow by differentiating the other. Strictly speaking, then, by eliminating the pressure from (\emph{a}) we have found only one equation. This was also easy to foresee, since after differentiation each of the three equations (\emph{a}) follows from the other two.

It remains to substitute the values we already know for the moments in one of the two equations (\emph{b}). We choose the second. For we have (cf. \Go{en-1.2-s281}{§ 281}, \emph{b})
\[\begin{aligned} (X)&=\int dz\int Yds-\int dy\int Zds,\\ (Y)&=\int dx\int Zds-\int dz\int Xds,\\ (Z)&=\int dy\int Xds-\int dx\int Yds. \end{aligned}\]

Further, \(f\xi+g\eta+h\zeta\) is the moment \(v\) of the elastic force directed along \(LO\) about an axis directed along \(MN\), and is equal to
\[\vartheta\cdot 6LMNO:4LMN^{2}\quad\text{(§. 330)}.\]

But we know from analytic geometry that
\[\begin{aligned} 6LMNO&=(dyd^{2}z-dzd^{2}y)d^{3}x+(dzd^{2}x-dxd^{2}z)d^{3}y\\ &\quad+(dxd^{2}y-dyd^{2}x)d^{3}z\FnM{en10} \end{aligned}\]\par\nobreak \FnT{en10}{This expression can also easily be derived from the formula in \Go{en-1.1-s64}{§ 64} for the volume of a pyramid in terms of the coordinates of its vertices.}

\noindent and
\[\begin{gathered} 4LMN^{2}=4(\Delta_1^{2}+\Delta_2^{2}+\Delta_3^{2})\quad\text{(§. 324)}\\ =(dyd^{2}z-dzd^{2}y)^{2}+(dzd^{2}x-dxd^{2}z)^{2}+(dxd^{2}y-dyd^{2}x)^{2}. \end{gathered}\]
Finally, \(\xi=dx:ds\), \(\ldots\), so if we also take \(dx\) as constant for \NFolio{MB3}{493}simplicity, the required equation for equilibrium is
\[\begin{gathered} dx(\int dz\int Yds-\int dy\int Zds)+dy(\int dx\int Zds-\int dz\int Xds)\\ +dz(\int dy\int Xds-\int dx\int Yds)\\ =\vartheta ds\frac{dx(d^{2}zd^{3}y-d^{2}yd^{3}z)}{(dzd^{2}y-dyd^{2}z)^{2}+dx^{2}(d^{2}y^{2}+d^{2}z^{2})}. \end{gathered}\]

But we must add to this equation the condition that at every point the curve of double curvature into which the plane curve has been twisted has the same radius of curvature \(r\) as the plane curve at the corresponding point. That is, besides the last equation we need the equation between \(r\) and \(s\) that holds for the plane curve, which is also to hold for the doubly curved line. To this end, if \(y=f(x)\) is the equation of the plane curve, determine from it the ratio \(ds:dx\) and the radius \(r\) as functions of \(x\). This also gives the ratio \(\frac{dr}{ds}=\frac{dr}{dx}:\frac{ds}{dx}\) as a function of \(x\). Then eliminate \(x\) from the values of \(r\) and \(dr:ds\) to get the required equation between \(r\) and \(dr:ds\). It remains only to substitute for \(ds\), \(r\), and \(dr\) their general values expressed by the first, second, and third differentials of \(x\), \(y\), \(z\).

If, for example, the given curve is a circle of radius \(a\), we have the equation of condition
\[a=\frac{ds^{3}}{\sqrt{(dzd^{2}y-dyd^{2}z)^{2}+(dxd^{2}z-dzd^{2}x)^{2}+(dyd^{2}x-dxd^{2}y)^{2}}}.\]

This second equation, together with the moment equation previously derived, determines the character of the curve once \(X\), \(Y\), \(Z\) are given as functions of \(x\), \(y\), \(z\).

\SecKey{1.2-s332}§ 332. \Sp{Additions}. \emph{a}) Deriving the two finite equations between \(x\), \(y\), \(z\) from the two differential equations of \Go{en-1.2-s331}{§ 331} requires twelve integrations and thus introduces \Sp{twelve arbitrary constants}. For first there are the three integrals \(\int Xds\), \(\int Yds\), \(\int Zds\) with three arbitrary constants. Three new constants arise when the three expressions \(dz\int Yds-dy\int Zds,\ \ldots\) are integrated. The integrals of these expressions, after multiplication by \(dx\), \(dy\), \(dz\), respectively, must then be added and their \NFolio{MB3}{494}sum set equal to an expression containing differentials of the first through the third order. So complete integration of this first differential equation introduces three more constants. These nine constants are increased by three when we integrate the second equation, which in general is of the third order (and only for the circle is of the second), bringing the total number of constants to twelve.

Thus suppose we are given a plane curve, two points \(A'\) and \(B'\) on it, and the locations \(A\) and \(B\) that these points occupy in space once the curve has acquired a second curvature under the influence of external forces and its own elasticity associated with the second curvature. If we are also given the tangents and planes of curvature of the doubly curved line at these two locations, then the latter curve itself is fully determined. For the number of equations the constants in the two equations of the curve must satisfy, if the curve is to meet the conditions just stated, is equal to the number of arbitrary constants (twelve).

Indeed, the condition that the curve pass through the point \(A\) gives two equations. The prescribed direction of its tangent at \(A\) leads to a third and fourth equation (\Go{en-1.2-s325}{§ 325}, \emph{a}), the prescribed position of the plane of curvature containing this tangent to a fifth, and the condition that the point \(A\) of the doubly curved line was originally the point \(A'\) of the plane curve, so that the former curve at \(A\) and the latter at \(A'\) have equal radii of curvature, leads to a sixth. In the same way, the point \(B\) and the tangent, the plane of curvature, and the radius of curvature there give six equations. So there are twelve equations in the twelve constants in all, and we can thereby determine the constants completely.

For one of the two equations for the radii of curvature at \(A\) and \(B\) we can also substitute the equation that says that the length of the doubly curved line from \(A\) to \(B\) is equal to that of the original curve of single curvature from \(A'\) to \(B'\).

In the special case where the original curve is a circle, of these two equations, one for the radius of curvature and one for the length from \(A\) to \(B\), only the latter is needed, since the radius of curvature, now constant, appears in \NFolio{MB3}{495}the second differential equation itself. So in this case the number of equations of condition drops to eleven. On the other hand, as it should be, the number of constants introduced by integration is also one less than in the general case, since for the circle the second differential equation is only of the second order.

\emph{b}) If the curve is cut at a point \(M\) and equilibrium is still to be maintained, it is not enough here, as it was in \Go{en-1.2-s318}{§ 318}, \emph{c} and \Go{en-1.2-s325}{§ 325}, \emph{b}, simply to fix the last element \(LM\). To replace the two elastic forces directed along \(KN\) and \(LO\) and lost by cutting the curve at \(M\), we have to fix the last \Sp{two} elements \(KL\) and \(LM\), or, what amounts to the same thing, the last tangent and the last plane of curvature.

\SecKey{1.2-s333}§ 333. To conclude, let us consider the simplest case, where \(X\), \(Y\), \(Z\) are zero and the second curvature of the string is produced only by forces applied at \Sp{the beginning} and \Sp{the end of the string}. Let the forces at the beginning, that is, the finite forces acting at points rigidly connected to the first two elements, be reduced, as in \Go{en-1.2-s326}{§ 326}, to a single force \(A\) and a couple of moment \(m\) whose plane is normal to \(A\). And just as there, let the line of action of \(A\) be taken as the \(x\) axis. The moments of these forces about three axes drawn through the point \((x, y, z)\) parallel to the \(x\), \(y\), \(z\) axes are then
\[(X)=m,\quad (Y)=-Az,\quad (Z)=Ay\]
and the first differential equation of the curve becomes
\[mdx+A(ydz-zdy)=-vds=-\vartheta d\chi.\]

\emph{We see from this, among other things, that if only a couple acts on the beginning of the string, the second curvature, equal to \(d\chi:ds\), is proportional at each point to \(dx:ds\), that is, to the cosine of the angle the tangent to the curve makes with the \(x\) axis, and hence to the sine of the angle the tangent makes with the plane of the couple. Consequently, the second curvature vanishes where the tangent to the curve is parallel to the plane of the couple and is greatest where the tangent is normal to that plane.}

\NFolio{MB3}{496}\Sp{Addition}. If the string acted on by forces only at its beginning and end is \Sp{originally circular}, its subsequent shape can also be that of a \Sp{cylindrical spiral}. If the forces at the beginning have been reduced, as above, to a single force \(A\) and a couple normal to the line of action of \(A\), the axis of the spiral coincides with the line of action of \(A\). First, like a circle, this spiral has a constant radius of curvature, which here must be equal to the radius of the original circle. Second, the equations of a cylindrical spiral with the \(x\) axis as its axis also satisfy the moment equation. Indeed, let \(a\) denote the radius of the cylinder of the spiral and \(b\) its pitch, and for brevity put \(2\pi:b=h\). Then these equations are (\Go{en-1.2-s327}{§ 327})
\[y=a\cos hx,\quad z=a\sin hx.\]

Differentiating these equations on the assumption that \(dx\) is constant gives
\[\begin{aligned} dy&=-hzdx, & dz&=+hydx,\\ d^{2}y&=-h^{2}ydx^{2}, & d^{2}z&=-h^{2}zdx^{2},\\ d^{3}y&=+h^{3}zdx^{3}, & d^{3}z&=-h^{3}ydx^{3}; \end{aligned}\]
and hence
\[ds^{2}=(1+h^{2}a^{2})dx^{2}\]
and if we put
\[\begin{gathered} ydz-zdy=t,\quad dyd^{2}z-dzd^{2}y=t',\\ d^{2}y\,d^{3}z-d^{2}z\,d^{3}y=t''\text{ and }d^{2}y^{2}+d^{2}z^{2}=u \end{gathered}\]
we get
\[t=ha^{2}dx,\quad t'=h^{3}a^{2}dx^{3},\quad t''=h^{5}a^{2}dx^{5},\quad u=h^{4}a^{2}dx^{4}.\]

But the moment equation, which in the notation now adopted can be written
\[mdx+At=-\vartheta ds\frac{t''dx}{t'^{2}+udx^{2}},\]
becomes
\[m+Aha^{2}=-\frac{\vartheta h}{\sqrt{1+h^{2}a^{2}}}=-\frac{2\pi\vartheta}{l}\]
where \(l\) denotes the length of one turn of the spiral (\Go{en-1.2-s327}{§ 327}). This equation contains only constants, and that very fact shows that under the assumed conditions the string can take the spiral form. From this we are entitled to conclude:

\NFolio{MB3}{497}\emph{If, as is always possible, a torsionally elastic and originally circular string is brought into the shape of a cylindrical spiral, and if the first two and last two elements of the string are fixed in the positions they have thus taken, the string between them will remain in the spiral form on its own.}

We can also note that the radius of curvature of the spiral, and thus also the radius of the original circle, is
\[r=\frac{ds^{3}}{\sqrt{t'^{2}+udx^{2}}}=\frac{1+h^{2}a^{2}}{h^{2}a}=\frac{l^{2}}{4\pi^{2}a}.\]

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{2}{Papers}
\UnitStart{2}{No. 2}{2. Proof of a New Theorem in Statics Discovered by Mr. Chasles, with Some Additions (1829)}
\Source{\emph{Crelle’s Journal}~4 (1829). \emph{Gesammelte Werke}~III (1886), pp.~499--506}
\PaperTitle{\NFolio{MB3}{499}Proof of a New Theorem in Statics Discovered by Mr. Chasles, with Some Additions.}
\Center{[Crelle's Journal, 1829, vol. 4, p. 179--184.]}
\SecKey{2-s1}\NFolio{MB3}{501}§ 1. \emph{However the forces acting on a free system of invariable shape may be reduced to two forces, the tetrahedron whose opposite edges are the straight lines representing the two resulting forces in strength and direction always has the same volume.}

I found this remarkable theorem of statics cited in de Férussac, Bulletin des sciences mathématiques etc., September 1828, p. 187, in a notice of Gergonne's Annales mathématiques pures et appliquées, vol. XVIII, p. 372. The notice mentions that Mr. Gergonne, to whom Mr. Chasles had communicated the theorem without proof, had proved it there.

I do not know that proof, as that issue of Gergonne's Annales has not yet come my way. I have tried to find a proof myself, and will give it here, since it may deserve some attention for the new way of looking at statical moments used in it and for the brevity this achieves.

\SecKey{2-s2}§ 2. As is well known, to find the moment of a force about a given axis, we project the force onto a plane intersecting the axis at right angles and multiply this projection by its distance from the axis. Let the straight line \(PQ\) (cf. \Go{en-fig-MB3_501.1}{Fig. 1}), then, represent a force in strength and direction. Draw a plane perpendicular to the axis \(AB\) through any point \(A\) on it, and let \(P'\) and \(Q'\) be the feet of the perpendiculars dropped onto this plane from \(P\) and \(Q\). Then the moment of the force \(PQ\) is twice the area of the triangle \(AP'Q'\). \NFolio{MB3}{502}Now wherever the point \(B\) is taken on the axis, the product \(AP'Q'\cdot AB\) is three times the volume of the tetrahedron \(ABP'Q'\), and \(ABP'Q'=ABP'Q\), because the two tetrahedra have a common base \(ABP'\) and their vertices \(Q'\), \(Q\) lie on a line parallel to this base. Likewise \(ABP'Q=ABPQ\), because the line through the vertices \(P'P\) of these two tetrahedra is parallel to their common base \(ABQ\).

\Figs{\OneFig{MB3_501.1}{1}}
We therefore have \(AP'Q'\cdot AB=3\cdot ABQP\), and the moment of the force \(PQ\) about the axis \(AB\) is represented by
\[2\cdot AP'Q'=6\frac{ABPQ}{AB}\]
and likewise the moment of another force \(RS\) about the same axis is represented by
\[6\frac{ABRS}{AB}.\]
But since what matters for the moments is their ratio to one another more than their absolute magnitude, we can simply set the moments of \(PQ\), \(RS\) about \(AB\) equal to the tetrahedra \(ABPQ\), \(ABRS\). In just the same way, the moments of the same forces about any other axis \(CD\) can be expressed by the tetrahedra \(CDPQ\), \(CDRS\). If we want to compare these latter moments with the former as well as with one another, we must also take the segment \(CD\) on the other axis to be equal to the segment \(AB\) on the first.

\emph{Thus for a system of forces in a plane, the moments about a given point of the plane are represented by triangles with that point as their common vertex and the forces themselves as their bases. In the same way, for a system of forces in space the moments about a given axis can be expressed by tetrahedra with an arbitrary segment of that axis, taken to be of invariable length, as their common edge, and the forces themselves as opposite edges.}

\SecKey{2-s3}§ 3. Thus, if there is equilibrium in a system of forces \(PQ\), \(RS\), \(TU\), \(\ldots\) acting on a free rigid body, however the two points \(A\) and \(B\) are chosen, we must always have for the algebraic sum of the tetrahedra
\[ABPQ+ABRS+ABTU+\ldots=0\]
\NFolio{MB3}{503}because under the assumption of equilibrium the sum of the moments about every axis must be zero.

As for the signs with which these tetrahedra are to be taken, we can imagine each of them, such as \(ABPQ\) or \(ABRS\), being generated by a triangle with base \(AB\) and a movable vertex. Rotate it about \(AB\) as axis so that its vertex, going from \(P\) to \(Q\), traces the straight line \(PQ\), or, going from \(R\) to \(S\), traces the straight line \(RS\). Thus any two tetrahedra, such as \(ABPQ\) and \(ABRS\), are to be taken with the same or opposite signs according as the rotations generating them in the stated way have the same or opposite directions.

Further, if the forces \(PQ\), \(RS\), \(\ldots\) are equivalent to the forces \(P'Q'\), \(R'S'\), \(\ldots\), then in every possible position of the axis the sum of the moments of the first forces is equal to the sum of the moments of the second. Hence for every position of the points \(A\) and \(B\) we have the equation
\[ABPQ+ABRS+\ldots=ABP'Q'+ABR'S'+\ldots\]
with the same consideration about the signs as before.

I will report on another occasion the investigations I have been carrying out for some time with the aid of this new way of viewing moments as tetrahedra, and the results they have yielded, some of them new\Fn{Cf. Lehrbuch der Statik, Part I, Chap. V (p. 81 ff. of the present volume).}. For now I will only show how this view applies to Mr. Chasles's theorem. As we can already see, it makes the theorem very easy to prove.

\SecKey{2-s4}§ 4. Suppose a system of forces acting on a free rigid body has been reduced, in one instance, to two forces \(PQ\) and \(RS\), and in another to two forces \(P'Q'\) and \(R'S'\). We are to prove that the two tetrahedra \(PQRS\) and \(P'Q'R'S'\) have equal volume.

Since the first two forces are equivalent to the last two, for every position and length of the axis \(AB\) we have the equation
\[ABPQ+ABRS=ABP'Q'+ABR'S'.\]

Now let the arbitrary points \(A\) and \(B\) coincide respectively with \NFolio{MB3}{504}\(P\) and \(Q\). Then the tetrahedron \(ABPQ\) is zero and we get
\[\EqKey{en-eq-2308-1}PQRS=PQP'Q'+PQR'S'.\tag{1}\]
Similarly, if we let \(AB\) coincide in succession with \(RS\), \(P'Q'\), \(R'S'\), we get
\[RSPQ=RSP'Q'+RSR'S'\tag{2}\]
\[P'Q'PQ+P'Q'RS=P'Q'R'S'\tag{3}\]
\[\EqKey{en-eq-2308-4}R'S'PQ+R'S'RS=R'S'P'Q'.\tag{4}\]
It is easy to see that the two expressions \(PQRS\) and \(RSPQ\) for the same tetrahedron, which differ only in the order of the letters, have the same sign. For suppose we take \(PQ\) as the axis and imagine it vertical, with \(P\) above and \(Q\) below. If the triangle generating the tetrahedron \(PQRS\) turns from right to left as it moves from position \(PQR\) to position \(PQS\), then, as we can see directly, when we take \(RS\) as the axis in accordance with the expression \(RSPQ\), with \(R\) above and \(S\) below, the triangle now generating it by rotating about \(RS\) must likewise turn from right to left to take its vertex from \(P\) to \(Q\). The same holds for the other pairs of expressions in equations \Go{en-eq-2308-1}{(1)} through \Go{en-eq-2308-4}{(4)} whose first two and last two letters have been exchanged. (Cf. Baryc. Calcul, \GoV{I}{en-1.1-s20}{§ 20}, \emph{a}.)\Fn{Cf. p. 42 of vol. I of the present edition.}

So if we add those four equations and drop equal terms from both sides of the equality, we get
\[2\cdot PQRS=2\cdot P'Q'R'S'\]
and consequently
\[PQRS=P'Q'R'S'\]
as was to be proved.

\ShortRule
\SecKey{2-s5}§ 5. \Sp{Additions}. Since \(PQ\) and \(RS\) are equivalent to \(P'Q'\) and \(R'S'\), the four forces \(PQ\), \(RS\), \(Q'P'\), \(S'R'\) balance one another. On this assumption we therefore have
\[PQRS=P'Q'R'S'=Q'P'S'R'\]
\NFolio{MB3}{505}with equality of signs too, as can be shown in much the same way as before. Thus Mr. Chasles's theorem can also be expressed as follows:

\emph{If four forces are in equilibrium with one another, the tetrahedron formed from any two of them equals the tetrahedron formed from the other two.}

To make the previous calculation easier to handle, and thus easy to extend to more forces, I will denote the forces, or rather the lines that represent them, by \(p\), \(q\), \(r\), \(\ldots\), the axis \(AB\) about which their moments are taken by \(a\), and the tetrahedra with \(a\) and \(p\), \(a\) and \(q\), \(p\) and \(q\), and so on, as opposite edges by \(ap\), \(aq\), \(pq\), and so on. Then for equilibrium among the four forces \(p\), \(q\), \(r\), \(s\), we have
\[ap+aq+ar+as=0\]
and when \(a\) is made to coincide successively with \(p\), \(q\), \(r\), \(s\),
\[pq+pr+ps=0\tag{1}\]
\[pq+qr+qs=0\tag{2}\]
\[\EqKey{en-eq-2313-3}pr+qr+rs=0\tag{3}\]
\[\EqKey{en-eq-2313-4}ps+qs+rs=0\tag{4}\]
since the tetrahedra \(pp\), \(qq\), \(rr\), \(ss\) are zero. Half the sum of these four equations gives
\[\EqKey{en-eq-2313-I}pq+pr+ps+qr+qs+rs=0\tag{I}\]
that is, \emph{if four forces are in equilibrium, the sum of the six tetrahedra formed by combining the forces in pairs is zero.}

Subtracting equation \Go{en-eq-2313-4}{(4)} from \Go{en-eq-2313-I}{(I)} gives
\[\EqKey{en-eq-2314-II}pq+pr+qr=0\tag{II}\]
that is, \emph{if three forces (\(p\), \(q\), \(r\)) have a single resultant (\(-s\)), the sum of the three tetrahedra obtained by combining the three forces in pairs is zero.}

Finally, subtracting equation \Go{en-eq-2313-3}{(3)} from \Go{en-eq-2314-II}{(II)} gives
\[pq-rs=0\tag{III}\]
which is Mr. Chasles's theorem expressed in the way just stated.

Let us now treat in much the same way a system of five forces \(p\), \(q\), \(r\), \(s\), \(t\) in equilibrium with one another. From the equation
\[ap+aq+ar+as+at=0\]
\NFolio{MB3}{506}by making the axis \(a\) coincide in succession with \(p\), \(q\), \(r\), \(s\), \(t\), we get
\[pq+pr+ps+pt=0\tag{1}\]
\[pq+qr+qs+qt=0\tag{2}\]
\[pr+qr+rs+rt=0\tag{3}\]
\[\EqKey{en-eq-2316-4}ps+qs+rs+st=0\tag{4}\]
\[\EqKey{en-eq-2316-5}pt+qt+rt+st=0\tag{5}\]
half the sum of these five equations is
\[pq+pr+ps+pt+qr+qs+qt+rs+rt+st=0.\tag{I}\]

Subtracting equation \Go{en-eq-2316-5}{(5)} from this gives
\[pq+pr+ps+qr+qs+rs=0\tag{II}\]
and then subtracting equation \Go{en-eq-2316-4}{(4)} from that gives
\[pq+pr+qr=st.\tag{III}\]

From this it is clear enough what the formulas will be for a still greater number of forces, and so we can state the following general theorem without further calculation:

\emph{Take an arbitrary number \(n\) of forces acting on a free rigid body. If these forces are in equilibrium (like the five forces \(p\), \(q\), \(r\), \(s\), \(t\) in} I), \emph{or can be reduced to a single force (like the four forces \(p\), \(q\), \(r\), \(s\) in} II, \emph{which reduce to the force \(-t\)), then the algebraic sum of the \(\frac{1}{2}n(n-1)\) tetrahedra is zero, where the tetrahedra are formed by representing the forces by lines and taking every two of these as opposite edges of a tetrahedron. But in the general case, where the \(n\) forces cannot be reduced to one but can always be reduced to two (like the three forces \(p\), \(q\), \(r\) in} III, \emph{whose resultants are \(-s\) and \(-t\)), that sum of tetrahedra equals the tetrahedron itself formed from the two resulting forces.}

The latter therefore has constant volume however the \(n\) forces are reduced to two, which is again Chasles's theorem.

\selectlanguage{english}\frenchspacing
\UnitStart{3}{No. 3}{3. Derivation of the Conditions of Equilibrium among Forces Acting on a Free Rigid Body (1831)}
\Source{\emph{Crelle’s Journal}~7 (1831). \emph{Gesammelte Werke}~III (1886), pp.~507--522}
\PaperTitle{\NFolio{MB3}{507}Derivation of the Conditions of Equilibrium among Forces Acting on a Free Rigid Body.}
\Center{[Crelle's Journal, 1831. Vol. 7, p. 205--216.]}
\SecKey{3-s1}\NFolio{MB3}{509}§ 1. In the second issue of vol. IV of this journal\Fn{Beweis eines neuen, von Herrn Chasles in der Statik entdeckten Satzes, nebst einigen Zusätzen, \Go{en-2-s2}{§ 2} (p. 501 of the present volume).} I gave a new way to express the moment of a force about a given axis. It uses the triangular pyramid whose two opposite edges are the axis and the force, the latter represented by a line giving its direction and intensity. So if a system of forces acting on a free rigid body is in equilibrium, the algebraic sum of the pyramids that have a common edge and the forces in turn as their opposite edges is always zero, whatever the position and length of the common edge or axis. Conversely, if this sum is zero for every axis, there is equilibrium. It is easy to see that all the other laws of equilibrium that belong here must follow from this theorem as from a common source. In these pages I have tried to derive it from the first principles of statics. For that purpose I have used the \Sp{Couples}, introduced some time ago by \Sp{Poinsot} with great advantage into the elements of statics. These are systems of two equal forces acting in parallel but opposite directions, and in what follows I call them \Sp{couples of forces}.

In his Elemente der Statik, Poinsot bases his beautiful theory of couples, which greatly simplifies the more complicated investigations of the subject, on the composition of parallel forces and of forces acting at a point, which he treats first. It seems to me, however, that there is a further advantage in having the elements of statics begin at once with the theory of couples \NFolio{MB3}{510}after setting out the fundamental notions of force, equilibrium, equivalent forces, and so on. The simple way in which couples present themselves, almost of their own accord, right at the entrance to statics, and the brevity with which I have proved their most important properties here and thus arrived at the general theorem of equilibrium just cited, will, I hope, justify this claim well enough. From that theorem and the familiar analytic expression for the volume of a pyramid, I then derived the six familiar general equations of condition, which are the ultimate aim of this short paper.

I will only add that, to be as brief as possible, I have omitted several properties of couples which, though by no means unimportant in themselves, would not have advanced that aim. For those who are less familiar with Poinsot's Elemente der Statik, I should also mention that the argument in the last section showing that a system of forces in space can in general be reduced to a single force and a couple belongs to Poinsot, not to me.

\ShortRule
\Head{\HeadMark{3-h2326}{The Concept and Main Properties of Couples}The Concept and Main Properties of Couples.}
\SecKey{3-s2}§ 2. Two equal forces \(P\), \(Q\) act at the point \(A\) (cf. \Go{en-fig-MB3_510.1}{Fig. 1}) in the directions \(AB\), \(AD\). Let their resultant, which lies in their plane and bisects the angle \(BAD\), have direction \(AC\). Now the intensity of the resultant can depend only on the intensities of the forces themselves and the angle they make with one another. So if at any other point \(C\) on \(AC\), the line of action of the resultant of \(P\), \(Q\), we apply two other forces \(R\), \(S\) equal and parallel to the first two, directed along \(CE\), \(CF\), the resultant of the latter forces will have the same direction and intensity as the resultant of the former. Hence the forces \(R\), \(S\) are equivalent to the forces \(P\), \(Q\). Extend the lines of action \(CE\), \(CF\) backward until they meet \NFolio{MB3}{511}\(AD\), \(AB\). Since \(AC\) bisects the angles \(BAD\), \(BCD\), the resulting parallelogram is a rhombus. We thus have the following theorem:

\Figs{\OneFig{MB3_510.1}{1}}
\emph{If \(A\), \(B\), \(C\), \(D\) are the four successive vertices of a rhombus, then of four equal forces \(P\), \(Q\), \(R\), \(S\) with directions \(AB\), \(AD\), \(DC\), \(BC\), respectively, \(P\) and \(Q\) are equivalent to \(R\) and \(S\).}

This very simple theorem, which follows from the very first principles of statics, will serve as the basis for all the investigations that follow, once it has been put a little differently. For if \(P\), \(Q\) are equivalent to \(R\), \(S\), then \(P\) and \(-R\) are also equivalent to \(-Q\) and \(S\). That is, if \(ABCD\) again represents a rhombus, then of four equal forces directed along \(AB\), \(CD\), \(DA\), \(BC\), the first two have the same effect as the last two.

To state this theorem in a more convenient form and so make better use of it, we call two equal forces such as \(P\) and \(-R\), acting in parallel but opposite directions \(AB\) and \(CD\), a \Sp{couple of forces}, or simply a \Sp{couple}. Let the distance between their parallel lines of action be called the \Sp{arm} of the couple. And if for a moment we imagine that the plane in which the two forces act is fixed at some point between them, the sense in which either force would rotate the plane about this point is called the \Sp{sense} of the couple. In our figure each of the two couples \(P\), \(-R\) and \(-Q\), \(S\) has a sense from right to left. The two senses are therefore the same, not opposite.

Now in a plane the lines of action of the four forces of two couples with equal arms plainly always form a rhombus, except in the single case where the forces of one couple are parallel to those of the other. Setting this case aside for the moment, we can state the preceding theorem briefly like this:

\emph{Two couples in a plane, with equal forces and arms and the same sense, are equivalent;}

or more briefly still:

\emph{Just as the effect of a single force stays the same whichever point of its line of action is taken as its point of application, so a couple can be transferred anywhere in its plane.}

As for the case set aside, where the forces of the two equal couples have parallel directions, \NFolio{MB3}{512}imagine a third couple in the same plane as the other two, equal to each of them and having the same sense, whose forces meet theirs at any angle. By what we have just proved, this couple is equivalent to each of the first two. Hence the first two are themselves equivalent, and our theorem holds without restriction.

\ShortRule
\Head{\HeadMark{3-h2338}{Composition of Couples in a Plane}Composition of Couples in a Plane.}
\SecKey{3-s3}§ 3. Let each force be represented in intensity and direction by the length and direction of a straight line. Let \(AB\), \(A'B'\) and \(CD\), \(C'D'\) (cf. \Go{en-fig-MB3_512.2}{Fig. 2}) be two couples in a plane with equal arms and the same sense. On the extensions of \(AB\) and \(A'B'\) beyond \(B\) and \(B'\), put \(BE=B'E'=CD=C'D'\). From what precedes, the couple \(CD\), \(C'D'\) is equivalent to the couple \(BE\), \(B'E'\). Hence the two couples \(AB\), \(A'B'\) and \(CD\), \(C'D'\) are equivalent to \(AB\), \(BE\), \(A'B'\), \(B'E'\), that is, to the couple \(AE\), \(A'E'\). This has the same sense and arm as each of the first two, but its forces are the sums of theirs.

\Figs{\OneFig{MB3_512.2}{2}}
\Figs{\OneFig{MB3_512.3}{3}}
Secondly, let \(AB\), \(A'B'\) and \(CD\), \(C'D'\) (cf. \Go{en-fig-MB3_512.3}{Fig. 3}) be two couples in a plane with the same sense and equal forces. On the side of \(A'B'\) where \(AB\) does not \NFolio{MB3}{513}lie, draw \(EF\) equal and parallel to \(A'B'\), as far from \(A'B'\) as \(D'C'\) is from \(CD\). Then the couple \(CD\), \(C'D'\) is equivalent to the couple \(B'A'\), \(EF\). Thus the two couples \(AB\), \(A'B'\) and \(CD\), \(C'D'\) are equivalent to \(AB\), \(A'B'\), \(B'A'\), \(EF\), that is, to the couple \(AB\), \(EF\). This has the same sense and forces as the first two and an arm equal to the sum of their arms.

We now see easily how what we said about composing two couples can be extended to any greater number. A system of couples in a plane with the same sense and all having either the same arm or the same forces is always equivalent to a single couple in the same plane and with the same sense. In the first case this couple has the same arm as the couples to be composed, and its forces are equal to the sums of their forces. In the second it has the same forces as the couples of the system, and an arm equal to the sum of all their arms.

Thus if we have a system of \(m\) equal couples with the same sense, each force equal to \(P\) and each arm equal to \(p\), this system is equivalent to a couple each of whose forces is \(mP\) and whose arm is \(p\). It is also equivalent to a couple whose forces are each \(P\) and whose arm is \(mp\).

Thus, conversely, a couple with forces equal to \(mP\) and arm \(np\) can be resolved into \(m\) other couples, each with forces equal to \(P\) and arm \(np\). Each of these \(m\) couples can in turn be resolved into \(n\) others, each with forces equal to \(P\) and arm \(p\). The couple with forces \(mP\) and arm \(np\) is therefore equivalent to \(m\cdot n\) couples, each with forces \(P\) and arm \(p\), and hence is also equivalent to a couple whose forces are \(nP\) and whose arm is \(mp\). That is,

\emph{If the forces of two couples in the same plane with the same sense are in the inverse ratio of their arms, the couples are equivalent.}

Admittedly, what precedes proves this theorem only for commensurable ratios of the forces and arms. To prove it rigorously for incommensurable ratios as well, we need a few more theorems, which are not hard to prove. A third force cannot be equivalent to two forces that make up a \NFolio{MB3}{514}couple, but if the third lies in the plane of the couple, it is always possible to add a fourth force in that plane which together with the third forms a second couple equivalent to the first. And of two equivalent couples, the one with the greater forces has the smaller arm. I will not go into this further. I will only note that the theorem that a single third force cannot be equivalent to a couple, which we will use again later, follows quite easily from the fact that we can always specify at least \Sp{one} fourth force that differs in direction from the third but has the same position relative to the couple. So if we give this fourth force the intensity of the third, it too would have to be equivalent to the couple, and therefore to the third force itself, which is impossible for forces whose directions do not coincide.

The same principles also prove the converse of the preceding theorem: \emph{If two couples in a plane are equivalent, their forces are in the inverse ratio of their arms.}

\SecKey{3-s4}§ 4. There is another, very readily visualized way to state these theorems. If, as before, the lines \(AB\), \(A'B'\) denote the two forces of a couple, then \(A\), \(B\), \(A'\), \(B'\) are the four successive vertices of a parallelogram. If either of the two forces is taken as its base, the arm of the couple is its height. So from the familiar properties of the parallelogram we can also say:

\emph{Two couples \(AB\), \(A'B'\) and \(CD\), \(C'D'\) that lie in one plane and have the same sense are equivalent if the parallelograms \(ABA'B'\) and \(CDC'D'\) have equal areas. Conversely, if two couples in a plane are equivalent, the parallelograms they form have equal areas.}

It is therefore always very easy to compose two or more couples in a plane into a single couple. Suppose the two couples to be combined, \(AB\), \(A'B'\) and \(CD\), \(C'D'\) (cf. \Go{en-fig-MB3_515.4}{Fig. 4}), have the same sense. Construct in their plane a parallelogram \(EFE'F'\) equal to the sum of the parallelograms \(AA'\) and \(CC'\). Then the couple \(EF\), \(E'F'\), which I take to have the same sense as the first two, will also be equivalent to them. For \NFolio{MB3}{515}if we divide the parallelogram \(EE'\) by a line \(GH\) drawn parallel to \(EF\) into two parallelograms \(EH\) and \(GE'\), so that \(EH=AA'\) and hence \(GE'=CC'\), the couples \(AB\), \(A'B'\) and \(CD\), \(C'D'\) are equivalent, respectively, to the couples \(EF\), \(HG\) and \(GH\), \(E'F'\), that is, to the couple \(EF\), \(E'F'\).

Any other couple whose parallelogram is unequal to \(EE'\), and thus also unequal to \(AA'+CC'\), cannot be equivalent to the couple \(EF\), \(E'F'\) or therefore to the couples \(AB\), \(A'B'\) and \(CD\), \(C'D'\). From this we conclude conversely: \emph{If two couples in a plane have the same sense, the parallelogram of a third couple equivalent to them is equal to the sum of their parallelograms.}

\Figs{\OneFig{MB3_515.4}{4}}
If the two couples to be combined have opposite senses, it is easy to see that we must take the difference of their parallelograms instead of the sum, and that the resultant couple has the same sense as the one of the first two whose parallelogram is larger.

\ShortRule
\Head{\HeadMark{3-h2356}{Composition of Couples in Different Planes}Composition of Couples in Different Planes.}
\SecKey{3-s5}§ 5. Let \(NB\), \(ND\) (cf. \Go{en-fig-MB3_515.5}{Fig. 5}) be the planes of two couples \(p\) and \(p'\) to be composed. Let \(N\) and \(A\) be any two points on the line of intersection of the planes, and \(NC\), \(NE\) two straight lines drawn in those planes through \(N\) in arbitrary directions. Determine their lengths so that the parallelograms \(ANCB\) and \(ANED\) are equal to those of \(p\) and \(p'\), respectively, and we can thus substitute the couples \(NC\), \(BA\) and \(NE\), \(DA\) for the couples \(p\) and \(p'\) to be composed.

\Figs{\OneFig{MB3_515.5}{5}}
Now let the resultant of \(NC\), \(NE\) be \(NG\) and the resultant of \(BA\), \NFolio{MB3}{516}\(DA\) be \(FA\). Then since \(BA\) is equal and parallel to \(NC\), and so on, \(NG\) and \(FA\) are two equal, parallel forces lying in the parallel planes \(CNE\), \(BAD\) and acting in opposite directions. They therefore form a couple, call it \(r\), that results from the given couples, and we conclude: \emph{Two couples lying in two intersecting planes can be composed into a couple whose plane passes through the line of intersection of the first two planes.}

Now take an arbitrary point \(M\) in the plane \(CNE\) and draw through it \(MH\), \(MI\), \(MK\) equal and parallel to \(NC\), \(NE\), \(NG\), respectively. Then since \(NG\) was the resultant of \(NC\) and \(NE\), \(KM\) is the resultant of \(HM\) and \(IM\). Hence the couples \(NC\), \(HM\) and \(NE\), \(IM\) are equivalent to the couple \(NG\), \(KM\). And since these three couples lie in one plane, we have for the parallelograms
\[\EqKey{en-eq-2360-1}MNCH+MNEI=MNGK\tag{1}\]
and likewise for their halves, the triangles,
\[MNC+MNE=MNG\tag{2}\]
and consequently for the pyramids with these coplanar triangles as their bases and the point \(A\) as their common vertex,
\[\EqKey{en-eq-2360-3}MNCA+MNEA=MNGA.\tag{3}\]
But these three pyramids can also be taken to have a common vertex \(M\) and the triangles \(NCA\), \(NEA\), \(NGA\) as their bases. In other words, they are three pyramids with the point \(M\) as their common vertex and with bases lying in the planes of the couples \(p\), \(p'\), \(r\) and equal to half their parallelograms. Now \(M\) is an arbitrary point in space altogether, since it could be taken at will in the plane \(CNE\), whose position can itself be chosen at will.

So if for brevity we write \(Mp\) for a pyramid with vertex \(M\) and a base that coincides in position and size with the parallelogram of a couple \(p\), we have
\[\EqKey{en-eq-2361-4}Mp+Mp'=Mr\tag{4}\]
wherever \(M\) lies, provided we duly account for the signs. For in equation \Go{en-eq-2360-1}{(1)} any two parallelograms have the same sign only if the couples they belong to have the same sense. And plainly, according as two such couples, for instance \(NC\), \(HM\) and \(NE\), \(IM\), have the same or opposite \NFolio{MB3}{517}senses, the couples \(NC\), \(BA\) and \(NE\), \(DA\) appear from \(M\) to have the same or opposite senses. Thus the signs of the pyramids in \Go{en-eq-2360-3}{(3)} and \Go{en-eq-2361-4}{(4)} also depend on the senses in which the couples \(p\), \(p'\), \(r\) appear when viewed from \(M\).

Let \(p''\) be any other couple whose plane also passes through \(N\). Let \(r'\) be the resultant couple of \(r\) and \(p''\). Its plane passes through the intersection of the planes of \(r\) and \(p''\) and hence also through \(N\). Then \(r'\) is also the resultant couple of \(p\), \(p'\), \(p''\), and we have
\[Mr+Mp''=Mr'\]
and hence in combination with the preceding equation
\[Mp+Mp'+Mp''=Mr'\]
and so on for still more couples whose planes pass through the same point \(N\), if here too every two pyramids are taken with the same or opposite signs according as the couples they belong to have the same or opposite senses when seen from \(M\).

If the couples \(p\), \(p'\), \(p''\), \(\ldots\) have no resultant couple and balance one another, then for the sum we have
\[Mp+Mp'+Mp''+\ldots=0.\]
For then each of the couples, say \(p\), becomes, as soon as it is made to act in the sense opposite to its original one, the resultant of the remaining couples in each case. Hence
\[Mp'+Mp''+\ldots=-Mp\]
hence, etc.

\emph{Thus if we have a system of couples in equilibrium with one another whose planes intersect in one and the same point \(N\), the algebraic sum of the pyramids whose common vertex is any other point and whose bases are the parallelograms of the couples is always zero.}

\NFolio{MB3}{518}\Head{\HeadMark{3-h2365}{On Equilibrium among Forces Acting in Arbitrary Directions}On Equilibrium among Forces Acting in Arbitrary Directions.}
\SecKey{3-s6}§ 6. Let the forces be represented as before by the straight lines \(AB\), \(CD\), \(EF\), \(\ldots\), and call the system they form \(S\). Through an arbitrary point \(N\) draw \(A'B'\), \(C'D'\), \(E'F'\), \(\ldots\) equal and parallel to \(AB\), \(CD\), \(EF\), \(\ldots\), respectively, but in the opposite directions. Then the system \(S\) is equivalent to the system of couples \(AB\), \(A'B'\); \(CD\), \(C'D'\); \(\ldots\), whose planes all pass through \(N\), together with the system of single forces \(B'A'\), \(D'C'\), \(F'E'\), \(\ldots\) that meet at \(N\). Denote the latter system by \(V\) and the system of couples by \(W\).

Now \(V\) is either in equilibrium or has a single force as resultant. Likewise, \(W\) is either in equilibrium or reduces to a couple. Hence the system \(S\), which is equivalent to \(V\) and \(W\) together, is either in equilibrium or can be reduced to a single force, to a couple, or to a single force and a couple together. Now, as shown above, a single force cannot be equivalent to a couple, and therefore there can be no equilibrium between them. So if \(S\) is to be in equilibrium, each of the two systems \(V\) and \(W\) must be in equilibrium on its own. But if \(W\) is in equilibrium, it follows from what precedes that for the sum of the pyramids we have
\[MNAB+MNCD+\ldots=0\]
wherever \(M\) lies. For \(NAB\), \(NCD\) are plainly half the parallelograms of the couples \(AB\), \(A'B'\); \(CD\), \(C'D'\); \(\ldots\), that make up \(W\).

But \(N\), just like \(M\), is a point independent of the system, so we conclude:

\emph{If several forces acting on a free body are in equilibrium, the algebraic sum of the pyramids that have a straight line \(MN\) of arbitrary position and length as their common edge and the forces, represented by straight lines, as opposite edges is always zero.}

The signs of the pyramids can be determined either as before or, in a way better suited to our present \NFolio{MB3}{519}purpose, by taking any two pyramids with the same or opposite signs according as the forces belonging to them would rotate the body about the straight line \(MN\) in the same or opposite directions if it were fixed to that line.

If a system of forces is out of equilibrium but equivalent to a second system, and so is in equilibrium with the forces of the second system taken in the opposite directions, then for one and the same axis \(MN\) the sums of the pyramids of the two systems are equal. Hence for a system of forces out of equilibrium, the sum of the pyramids, call it \(\pi\), is not zero for every position of \(MN\). For such a system is equivalent either to a single force \(p\), or to a couple \(q\), \(q'\), or to a couple \(q\), \(q'\) and a single force \(p\) that does not lie in the plane of the couple, since otherwise \(p\), \(q\), \(q'\) could be reduced to a single force. We therefore have either
\[\pi=mp\]
or
\[\pi=mq+mq'\]
or
\[\pi=mp+mq+mq'\]
where \(m\) stands for \(MN\) and \(mp\) denotes the pyramid with \(m\) and \(p\) as opposite edges. It is now easy to see that the axis \(m\) can always be placed, in infinitely many ways, in a position in which \(\pi\) is not zero. In the third case, for example, put \(m\) in the plane of the couple \(q\), \(q'\) in such a way that \(m\) and \(p\) are not in the same plane. Then \(mq\) and \(mq'\) are zero, and \(\pi\) reduces to \(mp\), which is not zero.

Thus the sum of the pyramids vanishes for every position of the axis \(m\) if the system of forces is in equilibrium, and fails to vanish for at least one position otherwise. Conversely, then, we conclude:

\emph{If the algebraic sum of the pyramids whose common edge is an axis and whose opposite edges are the forces is zero for every possible position of the common edge or axis, the forces balance one another.}

\SecKey{3-s7}§ 7. Let us now try to express this condition of equilibrium analytically. To that end refer the system of \NFolio{MB3}{520}forces \(AB\), \(CD\), \(\ldots\) to a system of parallel coordinates. For the force \(AB\) let \(x\), \(y\), \(z\) be the coordinates of the point \(A\), and \(x+X\), \(y+Y\), \(z+Z\) the coordinates of \(B\). Thus \(x\), \(y\), \(z\) are the coordinates of any point on the line of action of the force, and \(X\), \(Y\), \(Z\) are the projections of \(AB\) on the \(x\), \(y\), \(z\) axes, or rather three forces whose intensities are in the same ratios to the intensity of the force represented by \(AB\) as the projections of \(AB\) to \(AB\) itself. Further, let \(f\), \(g\), \(h\) be the coordinates of \(M\) and \(f+F\), \(g+G\), \(h+H\) those of \(N\). Finally, let \(r\) denote one sixth of the product of the sine of the angle the \(y\) axis makes with the \(x\) axis and the sine of the angle the \(z\) axis makes with the plane of \(x\), \(y\). Then the volume of the pyramid \(MNAB\) is
\[\begin{aligned} MNAB&=r[(gH-hG)X+(hF-fH)Y+(fG-gF)Z\\ &+F(yZ-zY)+G(zX-xZ)+H(xY-yX)]. \end{aligned}\]
So if the force \(AB\) is specified by \(x\), \(y\), \(z\), \(X\), \(Y\), \(Z\), the next force \(CD\) by \(x'\), \(y'\), \(z'\), \(X'\), \(Y'\), \(Z'\), and so on, then using the summation sign \(\sum\), we have for the sum of the pyramids \(MNAB\), \(MNCD\), \(\ldots\)
\[\begin{aligned} MNAB+MNCD+\ldots&=r[(gH-hG)\sum X+(hF-fH)\sum Y\\ &+(fG-gF)\sum Z+F\cdot \sum(yZ-zY)+G\cdot \sum(zX-xZ)\\ &+H\cdot \sum(xY-yX)]. \end{aligned}\]

Now if the forces are to balance one another, the sum must be zero for every possible position of \(MN\) and hence for all arbitrary values of the six quantities \(f\), \(g\), \(h\), \(F\), \(G\), \(H\). This is possible only if
\[\EqKey{en-eq-2375-I}\begin{gathered} \sum X=0,\quad \sum Y=0,\quad \sum Z=0,\\ \sum(yZ-zY)=0,\quad \sum(zX-xZ)=0,\quad \sum(xY-yX)=0. \end{gathered}\tag{I}\]
And conversely, if these six equations are satisfied, the sum of the pyramids is zero for all possible values of \(f\), \(g\), \(h\), \(F\), \(G\), \(H\), and thus for every position of \(MN\), so that there is equilibrium. It follows:

\emph{Equations} \Go{en-eq-2375-I}{(I)} \emph{are the necessary and sufficient conditions for equilibrium.}

\SecKey{3-s8}§ 8. \Sp{Additions}. 1) If all the forces are directed at a point and we take it as the origin of the coordinates, we can set \(x\), \(y\), \(z\), \(x'\), \(y'\), \(z'\), \(\ldots\) all equal to zero. \NFolio{MB3}{521}The last three of the six equations then become identities, and only the first three remain,
\[\sum X=0,\quad \sum Y=0,\quad \sum Z=0\]
as conditions for equilibrium.

Suppose such a system consists of only four forces \(P\), \(Q\), \(R\), \(S\), of which \(P\), \(Q\), \(R\) act along the \(x\), \(y\), \(z\) axes, respectively, and \(S\) has any other direction and has projections \(X\), \(Y\), \(Z\). Then the conditions under which \(P\), \(Q\), \(R\), \(S\) are in equilibrium become
\[P+X=0,\quad Q+Y=0,\quad R+Z=0\]
or
\[P=-X,\quad Q=-Y,\quad R=-Z.\]
The force \(S\) is therefore in equilibrium with \(-X\), \(-Y\), \(-Z\) and hence equivalent to its projections on the three coordinate axes when the projections are applied parallel to the axes at any point on the line of action of the force. This is the familiar theorem of the \Sp{parallelepiped of forces}.

It hardly needs pointing out that taking \(Z=0\) leads us in the same way to the \Sp{parallelogram of forces}.

2) We can also derive the parallelogram of forces directly from the theory of couples, without first developing the general conditions for equilibrium. Let \(EF\), \(EG\) (cf. \Go{en-fig-MB3_515.4}{Fig. 4} on p. 515) be two forces acting on a point \(E\). Complete the parallelogram \(GEFH\). Then the couples \(EF\), \(HG\) and \(FH\), \(GE\) are equivalent, since they have the same sense and belong to the same parallelogram. So the forces \(EF\), \(EG\) are also equivalent to \(FH\), \(GH\). The first two forces, applied at \(E\), therefore have the same resultant as the last two, acting at \(H\). Thus its direction is \(EH\). How we can go on to infer that the diagonal \(EH\), which gives the direction of the resultant, also represents its magnitude is well enough known from the textbooks of statics.

\selectlanguage{english}\frenchspacing
\UnitStart{4}{No. 4}{4. On the Center of Nonparallel Forces (1837)}
\Source{\emph{Crelle’s Journal}~16 (1837). \emph{Gesammelte Werke}~III (1886), pp.~523--534}
\PaperTitle{\NFolio{MB3}{523}On the Center of Nonparallel Forces.}
\Center{[Crelle's Journal, 1837, vol. 16, p. 1--10.]}
\SecKey{4-s1}\NFolio{MB3}{525}§ 1. In a very perceptive paper in the fourth issue of vol. 14 of this journal, Dr. \Sp{Minding} has tried to extend the theory of the center of parallel forces to a system of nonparallel forces. Since I too have considered this subject, in the course of investigations in statics that I have been occupied with for some time, it may perhaps not be unwelcome to Dr. Minding and the readers of his paper if I briefly present my results here. I am saving a fuller account for a work on the statics of rigid bodies that I intend to publish shortly.

\ShortRule
The main problem at issue here can be put into words as follows:

\emph{A freely movable rigid body is subject to the action of forces. Determine the change in this action when the body is displaced at will from its position, while each force continues to act at its point of application with unchanged intensity and parallel to its original direction.}

Now the forces acting on the body can either balance one another or be reducible to one or two forces. Further, as for their position, they can be parallel or nonparallel, and in the latter case can lie in a plane or in space at large. I will now go through the cases that these possibilities yield, one at a time. First I will only point out that for brevity I will not repeat the condition to be assumed throughout, that each force retains its point of application and its intensity and remains parallel to its original direction. This is to be understood in every displacement.

\SecKey{4-s2}\NFolio{MB3}{526}§ 2. First let us consider \Sp{a system of parallel forces}.

\emph{a}) If the parallel forces have a single force as resultant, it is parallel to them. Under every displacement of the body the forces remain reducible to a resultant of the same intensity and direction. There is a point rigidly connected to their points of application through which the resultant always passes, the \Sp{center of the parallel forces}. Under all displacements of the body, therefore, the parallel forces are equivalent to one and the same force, parallel to them and to be applied at this center.

\emph{b}) If the parallel forces balance one another, let \(A\) be the center of some of them and \(R\) their resultant, and \(B\) the center of the others and \(S\) their resultant. Then the forces \(R\) and \(S\) are equal and directly opposite, and so act along the straight line \(AB\), which is parallel to the forces of the system themselves. If the body is now displaced, the forces \(R\) and \(S\) \((=-R)\) form what is called a couple of forces, except in three cases. First, the new position may be parallel to the initial one. Second, the displacement may consist of rotation about an axis parallel to the forces. Third, \(A\) and \(B\) may coincide, in which case the point of application of each force of the system is the center of the rest.

Thus when a body on which parallel forces are in equilibrium is displaced, equilibrium is lost apart from the three cases just mentioned. The forces become equivalent to a couple whose forces are parallel to the original forces and act on two specified points of the body. We can also put this theorem as follows:

\emph{If parallel forces on a body are in equilibrium, we can always add two new forces (\(-R\) at \(A\) and \(+R\) at \(B\)) at two points of the body on a line parallel to the forces. The new forces are likewise parallel to the original ones and balance each other, so they do not disturb the original equilibrium. This ensures that however the position of the body changes, the initial equilibrium is not interrupted.}

The theory of couples also shows that instead of the forces \(R\) to be applied at \(A\) and \(B\), we can apply two equal and directly opposite forces \(R'\) at any other two points of the body lying on a line parallel to the \NFolio{MB3}{527}original forces. This is possible provided \(A'B'\cdot R'=AB\cdot R\) and the forces \(R'\) tend to draw \(A'\) and \(B'\) together or drive them apart according as the forces \(R\) do one or the other for the points \(A\) and \(B\).

\emph{c}) Since the forces, if initially in equilibrium, in general reduce to a couple after displacement of the body, the third possible case, where the forces are already equivalent to a couple in the initial position of the body, is not essentially different from the one just considered and needs no further discussion.

\SecKey{4-s3}§ 3. Next let us consider a \Sp{system of forces in a plane}.

\emph{a}) For every system of forces in a plane, if it has a resultant, we can specify on the line of action of that resultant a \Sp{center}, that is, a point of the body through which the resultant always passes under any displacement of the body that leaves the plane parallel to itself, hence under any translation and any rotation about an axis normal to the plane. So after any such displacement the system remains equivalent to a single force to be applied at a specified point of the body.

If the system consists of only two forces, the center is the second point of intersection of the line of action of their resultant with the circle drawn through the points of application and the intersection of the lines of action of the two forces. (The first point of intersection of the line of action of the resultant and the circle is the intersection of the lines of action itself.)

Repeated application of this rule also gives the center of a system of more than two forces. First, for any two forces of the system and their points of application we can substitute a single force and its point of application, the former their resultant and the latter their center. In this way, if the system initially consisted of \(n\) forces, it has been reduced to \(n-1\). We can similarly reduce this system of \(n-1\) forces to \(n-2\), and so on until we reach the resultant and the center of the whole system. Since the system has only one center, the order in which the forces are combined makes no difference. This gives rise \NFolio{MB3}{528}to some elegant geometric theorems, but I will not dwell on them here.

\emph{b}) From the case just considered, in which the forces acting in a plane have a resultant, we can derive the circumstances of the second case, where they balance one another, in exactly the same way as for parallel forces above. This brings us to the following theorem:

\emph{When a plane is rotated in itself, a system of mutually balancing forces in that plane becomes in general equivalent to a couple. As with the forces of the system, the forces of the couple can be taken to keep acting on the same two points of the plane. We can choose one of the forces and its point of application at will, or, if we prefer, the points of application of both forces. The only quantity given by the nature of the system is the product of the distance between the two points of application and the common intensity of the two forces.}

Or in other words:

\emph{To a system of forces in a plane and in equilibrium we can always add two forces at any two points of the plane, themselves balancing each other, of such intensity that equilibrium persists when the plane is rotated in itself.}

If equilibrium persists in this way without our having to add two forces, the point of application of each force is the center of the rest.

\emph{c}) The third case, in which the forces are equivalent to a couple, reduces here to the second case just considered, as it did above for parallel forces.

\SecKey{4-s4}§ 4. Finally, let us consider a \Sp{system of forces in space at large}.

Here we will begin by stating the theorems concerning a system in equilibrium. They are as follows:

\emph{A}, 1) For two nonparallel positions of a body, it is always possible to find a direction such that by rotation about an axis parallel to this direction the body can be brought from one position into a position parallel to the other. And if the body under the action of forces with arbitrary directions in space is in equilibrium in each of these positions, \NFolio{MB3}{529}it is also in equilibrium in any third position to which it is brought by further rotation about that axis and by translation.

If rotation of the body about an axis does not destroy equilibrium, we will call the axis an \Sp{axis of equilibrium}\Fn{Cf. Textbook of Statics, Part I, Chap. VIII (p. 185 ff. of the present volume).}. Any other axis parallel to such an axis is also an axis of equilibrium. For example, for a system of parallel forces that balance one another, every straight line parallel to the forces is such an axis (cf. \Go{en-4-s2}{§ 2}, \emph{b}).

\emph{A}, 2) For an axis of the body to be such an axis of equilibrium, two conditions are necessary and sufficient. First, if the forces and their points of application are projected onto a plane intersecting the axis at right angles, equilibrium of the projected forces must persist as the body rotates about the axis. Second, the projections of the forces onto lines drawn through their points of application parallel to the axis must be in equilibrium on their own\Fn{If each force of the system is resolved into three others \(X\), \(Y\), \(Z\) parallel to the three axes of a rectangular coordinate system, and \(x\), \(y\), \(z\) are the coordinates of the point of application of the force, then from the assumed equilibrium we have
\[\sum Yz-\sum Zy=0,\quad \sum Zx-\sum Xz=0,\quad \sum Xy-\sum Yx=0.\]
If we put
\[\sum Yz=\sum Zy=F,\quad \sum Zx=\sum Xz=G,\quad \sum Xy=\sum Yx=H\]
and
\[\sum Yy+\sum Zz=f,\quad \sum Zz+\sum Xx=g,\quad \sum Xx+\sum Yy=h\]
then
\[2FGH+FFf+GGg+HHh-fgh=0\]
is the condition for the system to have an axis of equilibrium. \NPar If this equation is satisfied, the cosines \(p\), \(q\), \(r\) of the angles that the axis of equilibrium makes with the axes \(x\), \(y\), \(z\) are found by combining two of the three equations
\[Gr+Hq=fp,\quad Hp+Fr=gq,\quad Fq+Gp=hr\]
from which the equation of condition follows when all three of \(p\), \(q\), \(r\) are eliminated.}.

\emph{A}, 3) If a system has two nonparallel axes of equilibrium, any third axis parallel to the same plane as the first two is also an axis of equilibrium.

\NFolio{MB3}{530}It is easy to infer further that if a system has three axes of equilibrium that are not parallel to any one plane, every fourth axis is also an axis of equilibrium. In other words, if a body is in equilibrium and three different displacements of the body do not destroy it, it in general also persists after any fourth displacement. Or, put still another way, if a body is in equilibrium in four different positions, it is in general also in equilibrium in any fifth.

\emph{A}, 4) A system in equilibrium in general has no axis of equilibrium. It is always possible, however, to add to the forces that initially balance one another two new forces, equal and directly opposite, which therefore do not disturb equilibrium. Like the forces already present, they act on specified points of the body in directions that stay parallel to their original directions. In this way the body acquires an axis of equilibrium of given direction.

When the body rotates, the two new forces that balance one another cease to be directly opposite, come to act along parallel lines, and form a couple. So the preceding theorem can also be expressed as follows:

If a body acted on by several forces that balance one another is rotated about an axis, equilibrium ceases in general, and the effect of the forces reduces to that of a couple. Its forces \(R\) and \(-R\), like the original forces, can be taken to act with unchanged direction and intensity on two specified points \(A\), \(B\) of the body.

Here, as in \Go{en-4-s2}{§ 2}, \emph{b}, one of the points \(A\), \(B\) and their distance \(AB\) can be chosen at will. The nature of the system and the direction of the axis of equilibrium determine only the direction to which \(AB\) must be parallel and the product \(AB\cdot R\).

\emph{B}, 1) The second case we will consider is the one where the forces acting on the body are out of equilibrium and can be brought into equilibrium only by adding two new forces that do not lie in one plane. It is always possible, and in infinitely many ways, to determine the two forces so as to bring about equilibrium that persists even during rotation about a given axis. For we can specify a \NFolio{MB3}{531}hyperboloid of one sheet determined by the nature of the system and the position of the axis of rotation. Of the two straight lines that generate its surface, one has the property that the points of application of the two forces can be chosen at will on that generating line in any one of its positions.

\emph{B}, 2) There are either two ways or no way to determine the two forces to be added for such a system to come into equilibrium, together with their points of application, so that the straight line through the two points of application is itself an axis of equilibrium. Then if we take this axis to be immovable and the body to be rigidly connected to it, we bring about equilibrium that lasts even during rotation about the axis without having to add two forces. And the pressures on the axis remain unchanged in direction and strength during rotation. Call such an axis a \Sp{principal axis of equilibrium}.

For example, in a system of two forces that do not lie in one plane, one of the two principal axes passes through their two points of application themselves. The other is normal to the plane parallel to the two forces and meets it at the center of the forces projected onto it. The same holds if the two forces are nonparallel but lie in the same plane, and we take into account not only the rotations of the plane in itself considered in \Go{en-4-s3}{§ 3} but all the other rotations as well.

Any other system whose forces are parallel to a plane or act in a plane itself reduces to just such a simple system of two forces. Draw any two straight lines \(a\) and \(b\) in the plane and resolve each force \(P\) of the system at its point of application into two others \(X\) and \(Y\) parallel to these lines. For the parallel forces \(X\) determine the resultant, call it \(X_1\), and the center, call it \(A\), and for the parallel forces \(Y\) determine the resultant \(Y_1\) and the center \(B\). Then under any displacement the system is equivalent to the forces \(X_1\) and \(Y_1\) acting on \(A\) and \(B\), and so has two principal axes. One is the line joining \(A\) to \(B\), and the other intersects the plane at right angles at the center of the forces \(X_1\) and \(Y_1\) projected onto it if they do not already lie in the plane itself. Since the system cannot have more than two principal axes and yet the straight lines \(a\) and \(b\) can be drawn in the plane entirely at will, we draw the remarkable conclusion:

\NFolio{MB3}{532}\(\alpha\)) Suppose we have a system of forces parallel to one and the same plane, neither balancing one another nor equivalent to a couple, and we resolve each force at its point of application into two others \(X\) and \(Y\) parallel to two intersecting straight lines \(a\) and \(b\) in that plane. Then the center of the parallel forces \(X\) and that of the parallel forces \(Y\) are contained in a straight line independent of the position of the lines \(a\) and \(b\). Call it the \Sp{central line} of the system of forces parallel to a plane. Or in other words:

Draw lines parallel to any straight line of a plane through the points of application of forces acting parallel to the plane. Project the forces onto these parallels along lines parallel to any other straight line of the plane. Then the locus of the center of the projected forces, whenever they have one, is a straight line, the central line.

This theorem, which is easy to prove even without the preceding theory, can also be extended to a system in space, and then reads as follows:

\(\beta\)) Suppose we have a system of forces in space that neither balance one another nor reduce to a couple, and we resolve each force, at its point of application, into three others \(X\), \(Y\), \(Z\) parallel to three arbitrary straight lines \(a\), \(b\), \(c\) that are not parallel to any one plane. Then the centers of the forces \(X\), of the forces \(Y\), and of the forces \(Z\) lie in a plane independent of the position of the straight lines \(a\), \(b\), \(c\), which we will call the \Sp{central plane} of the system. Or:

Draw lines parallel to any straight line \(a\) through the points of application of forces acting in arbitrary directions in space. Project the forces onto these lines by lines parallel to any chosen plane that intersects the straight line \(a\). Then the locus of the center of the projected forces, whenever it exists, is a plane, the central plane.

If the preceding three lines \(a\), \(b\), \(c\) are placed relative to the central plane so that \(a\) and \(b\) are parallel to it and \(c\) is normal to it, then by \(\alpha\)) the centers of the forces \(X\) and \(Y\) lie on a particular straight line, which by \(\beta\)) lies in the central plane itself. Call it the \Sp{central line of the system of forces acting arbitrarily in space}. If, moreover, with \(a\), \(b\), \(c\) so placed relative to the central plane, the straight line \(a\) is parallel to the central line and \(b\) is normal to \(a\), then in the same way we will call the center of the \NFolio{MB3}{533}forces \(X\) parallel to \(a\), which by \(\alpha\)) lies on the central line itself, the \Sp{central point of the system}.

Relative to the central point, central line, and central plane just determined, the two principal axes have the following remarkable position:

\emph{B}, 3) The two principal axes of equilibrium, when they are possible at all, and the central line of the system are parallel to one and the same plane. The points where the two principal axes intersect the central plane lie on a straight line with the central point. This line is normal to the resultant of all the forces when they are transferred to one and the same point parallel to their original directions.

\emph{C}, 1) If a system of forces in space having a single force as resultant undergoes a rotation about an axis, it in general becomes, like the systems considered so far, equivalent to two forces that can be taken to act with unchanged intensity and direction on two specified points of the body. These two forces can be reduced to a single force, the original resultant, only in the initial position of the body and after a half-turn.

\emph{C}, 2) In a system in space reducible to a single force, the two principal axes are always possible. There are two axes intersecting the line of action of that force such that if the body is rotated about either axis, the system continues to be reducible to a single force identical in position and intensity to the original resultant. So if the body is fixed at the point where either axis intersects the resultant, equilibrium will persist even as the body rotates about the corresponding axis. These two intersections can thus be regarded as true centers of the system, though each only for rotation about a particular axis.

These two principal axes, incidentally, are so positioned that 1) their projections onto a plane perpendicular to the resultant intersect at right angles, as do 2) their projections onto the central plane. Further, 3) a plane parallel to both axes is also parallel to the central line, and 4) the two points where the axes meet the central plane lie on a straight line with the central point, a line that 5) meets the resultant at right angles.

\emph{D}) A system in space reducible to a couple \NFolio{MB3}{534}in general has no principal axes. But if there are any, there are infinitely many, since then every axis parallel to a certain direction is a principal axis.

\SecKey{4-s5}§ 5. One final remark. Suppose a body acted on by forces is mounted on a fixed axis and is to remain in equilibrium as it rotates about the axis. If we do not also require the axis, like a principal axis of equilibrium, to sustain a \Sp{constant pressure} in direction and intensity during rotation, the axis can be parallel to any given direction, provided the forces reduce to a single force or to two forces that do not lie in one plane. For project the forces onto a plane intersecting the given direction at right angles and determine the center of the projected forces (\Go{en-4-s3}{§ 3}, \emph{a}). An axis drawn through that center parallel to the given direction will then have the desired property. An exception occurs if the forces have a single force as resultant, the axis is to be parallel to that resultant, and the point of application fails to be the center of the rest for at least one of the forces projected onto a plane at right angles to the resultant. If each such point is the center of the rest, however, any straight line parallel to the resultant can in turn be taken as the axis in question.

\selectlanguage{english}\frenchspacing
\UnitStart{5}{No. 5}{5. Applications of Statics to the Theory of Geometrical Relationships (1840)}
\Source{\emph{Crelle’s Journal}~21 (1840). \emph{Gesammelte Werke}~III (1886), pp.~535--566}
\PaperTitle{\NFolio{MB3}{535}Applications of Statics to the Theory of Geometrical Relationships.}
\Center{[Crelle's Journal, 1840, vol. 21, p. 64--73; p. 156--176.]}
\NFolio{MB3}{537}Of the problems of elementary statics, the most important is undoubtedly to find the conditions of equilibrium between forces acting in given directions on given points of a freely movable rigid body, that is, between forces whose points of application remain at fixed distances from one another. We can also express this condition on the points of application by saying that the figure they form must always remain equal and similar to itself. This may lead us to ask for the conditions of equilibrium when the points of application are connected only in such a way that they can also be brought into any other figure merely similar to the original one.

I have already tried to solve the problem that thus arises, for the case in which the points and the forces acting on them lie in one plane, in my Textbook of Statics\Fn{Part II, chap. III (cf. p. 351 of the present volume).}. I imagined a system of straight lines meeting at fixed angles at a movable point, joined to another system of the same kind in such a way that one straight line of the first system coincided with a straight line of the second and could slide along it. I then sought the conditions of equilibrium between forces that I let act at the intersections of the straight lines of the two systems with each other. For with the mobility assumed, these points obviously had to form a figure that remained similar to itself.

But as I showed in my Barycentrischer Calcul, besides equality and similarity together and similarity alone, there are several other relationships that figures can bear to one another and that likewise belong to elementary geometry, namely mere \Sp{equality}, \Sp{affinity}, and the relationship of \Sp{collineation}. We can therefore try to find the conditions of equilibrium in the same \NFolio{MB3}{538}way when the mobility of the points of application of the forces is governed by the requirement that the figure they form always remain merely equal to itself, or affine to itself, or related to itself by collineation. Since any two figures that are equal and similar also stand in each more remote relationship to one another, the familiar conditions of equilibrium that hold when the distances between the points of application are fixed will recur for each more remote relationship to which the mobility of those points is subject. But new conditions will be added to them, depending on the nature of the particular relationship, and the more remote the relationship, and hence the greater the mobility of the points, the more of them there will be.

I later extended the investigation mentioned above, concerning plane figures that remain similar to themselves, to similarity in space and to the more remote relationships. I did so chiefly because I could expect in this way to arrive at some new properties of the relationships themselves. I now publish these investigations in the hope that others, too, may be glad to learn the conditions of equilibrium that are added for the more remote relationships and the geometrical conclusions, if any, drawn from them. Throughout I have used the principle of virtual velocities, the simplest means available here, and have used it to carry out anew the earlier investigation of figures that remain similar to themselves.

\ShortRule
\Head{\HeadMark{5-h2438}{I. Conditions of Equilibrium for Figures That Remain Similar}I. Conditions of Equilibrium for Figures That Remain Similar.}
\SecKey{5-s1}§ 1. Let \(x\), \(y\) and \(t\), \(u\) be the coordinates of a point in a plane with respect to two rectangular coordinate systems in that plane. Then we have
\[\begin{aligned} x&=f+t\cos\alpha-u\sin\alpha,\\ y&=g+t\sin\alpha+u\cos\alpha, \end{aligned}\]
where \(f\) and \(g\) are the coordinates of the origin of the system of \(t\) and \(u\) with respect to the system of \(x\) and \(y\), and \(\alpha\) is the angle that the \(t\) axis makes with the \(x\) axis.

Now suppose that several other points in the plane are referred in the same way to both coordinate systems, that \NFolio{MB3}{539}these points have a fixed position relative to the system of axes \(t\) and \(u\), but that this system of axes, together with the points, can change its position at will relative to the system of axes \(x\) and \(y\), which stays at rest in the plane. In the equations above, \(t\) and \(u\) are then constant, whereas \(f\), \(g\), \(\alpha\) can vary arbitrarily, and so \(x\) and \(y\) can vary as well.

We now allow the position of the points relative to the axes of \(t\) and \(u\) to vary, but only so that the figure they form with the axes always remains similar to itself. To do this we need only write \(\frac{t}{n}\) and \(\frac{u}{n}\) in place of \(t\) and \(u\), respectively, where \(n\), like \(f\), \(g\), and \(\alpha\), has the same value from one point to another, but can vary arbitrarily with time. If we also write \(a\) and \(b\) for \(nf\) and \(ng\), the equations above become
\[\left\{\begin{aligned} nx&=a+t\cos\alpha-u\sin\alpha,\\ ny&=b+t\sin\alpha+u\cos\alpha. \end{aligned}\right.\tag{1}\]
These equations, in which only \(t\) and \(u\) are constant, therefore determine points \((x, y)\) in the plane that can change their position in every possible way consistent with the figure they form always remaining similar to itself.

Differentiating these equations gives
\[\EqKey{en-eq-2442-2}\left\{\begin{aligned} ndx+xdn&=da-(ny-b)d\alpha,\\ ndy+ydn&=db+(nx-a)d\alpha. \end{aligned}\right.\tag{2}\]
Now suppose a force \((X, Y)\) acts on every point \((x, y)\) of the system, that is, a force that gives the forces \(X\) and \(Y\) when resolved along the axes of \(x\), \(y\). By the principle of virtual velocities, the condition for equilibrium among all the forces is the equation \(\sum(Xdx+Ydy)=0\). Substituting for \(dx\) and \(dy\) their values from \Go{en-eq-2442-2}{(2)} gives
\[\begin{gathered} (da+bd\alpha)\sum X+(db-ad\alpha)\sum Y+nd\alpha\sum(Yx-Xy)\\ -dn\sum(Xx+Yy)=0. \end{gathered}\]
But since the differentials \(da\), \(db\), \(d\alpha\), and \(dn\) are quite independent of one another, this equation splits into the following four separate equations.
\[\sum X=0,\quad \sum Y=0,\quad \sum(Yx-Xy)=0,\quad \sum(Xx+Yy)=0.\]
The first three are the familiar conditions of equilibrium when the relative positions of the points of application of the forces are fixed. The fourth is added because we assumed that the relative positions of the points may change, but only so that the figure they form always remains similar to itself.

\SecKey{5-s2}\NFolio{MB3}{540}§ 2. \Sp{Addition}. According to \Go{en-1.1-s122}{§ 122} of my Textbook of Statics, these four equations also arise as the conditions of equilibrium between forces acting on points in a plane when the relative positions of the points are fixed and equilibrium holds at a particular position of the system of points in the plane and persists under any rotation in the plane, while the forces continue to act on the same points with their directions remaining parallel and their intensities unchanged. We can accordingly state the following two propositions (ibid., \Go{en-1.2-s235}{§§ 235} and \Go{en-1.2-s236}{236}).

\emph{If several points in a plane can move in such a way that the figure they form always remains similar to itself, and forces acting on them in the plane balance one another, there is still equilibrium in any other position that the points can take by virtue of their mobility, provided only that the forces remain parallel to their original directions.}

\noindent And conversely,

\emph{If forces acting on points rigidly connected in a plane are in equilibrium, and equilibrium persists when the system of points is displaced arbitrarily in its plane while the forces continue to act parallel to their original directions, equilibrium is also undisturbed if the points are given the further freedom to move relative to one another so that the figure they form always remains similar to itself.}

\SecKey{5-s3}§ 3. To apply this theory to the simplest cases, let us first suppose that the system consists of only two points \((x, y)\) and \((x_1, y_1)\), on which the forces \((X, Y)\) and \((X_1, Y_1)\) act, respectively. The four conditions of equilibrium are then
\[\begin{gathered} X+X_1=0,\quad Y+Y_1=0,\quad Yx-Xy+Y_1x_1-X_1y_1=0, \\ Xx+Yy+X_1x_1+Y_1y_1=0. \end{gathered}\]
Eliminating \(X_1\) and \(Y_1\) from these equations gives
\[Y(x-x_1)-X(y-y_1)=0,\quad X(x-x_1)+Y(y-y_1)=0\]
and eliminating \(X\) and \(Y\) as well gives
\[(x-x_1)^2+(y-y_1)^2=0\]
hence \(x_1=x\) and \(y_1=y\). That is, the two points of application must coincide. This follows already from the nature of the case. For a system of two distinct points \NFolio{MB3}{541}remains similar to itself under any change in their relative position. But two forces applied at two points whose relative position can vary arbitrarily cannot be in equilibrium.

Things are different if we add a third point \((x_2, y_2)\) to the two, acted on by the force \((X_2, Y_2)\). In this case the four equations of condition are
\[\EqKey{en-eq-2448-3}\left\{\begin{aligned} &X+X_1+X_2=0,\quad Y+Y_1+Y_2=0, \\ &Yx-Xy+Y_1x_1-X_1y_1+Y_2x_2-X_2y_2=0, \\ &Xx+Yy+X_1x_1+Y_1y_1+X_2x_2+Y_2y_2=0. \end{aligned}\right. \tag{3}\]

Multiply the first, second, and fourth of these equations by \(-f\), \(-g\), and \(1\), respectively, then add them. If, to determine \(f\) and \(g\), we set
\[\EqKey{en-eq-2449-4}X(x-f)+Y(y-g)=0,\quad X_1(x_1-f)+Y_1(y_1-g)=0 \tag{4}\]
then we also have
\[\EqKey{en-eq-2449-5}X_2(x_2-f)+Y_2(y_2-g)=0. \tag{5}\]
Now take \(f\), \(g\) as the coordinates of a point and denote the points \((x, y)\), \((x_1, y_1)\), \((x_2\ y_2)\), \((f, g)\) by \(A\), \(A_1\), \(A_2\), \(F\) and the three forces \((X, Y)\), \((X_1, Y_1)\), \((X_2, Y_2)\) by \(P\), \(P_1\), \(P_2\). By \Go{en-eq-2449-4}{(4)} the lines \(FA\) and \(FA_1\) are perpendicular to \(P\) and \(P_1\), respectively. That is, \(F\) is the intersection of the perpendiculars to \(P\) and \(P_1\) erected at \(A\) and \(A_1\). But by \Go{en-eq-2449-5}{(5)} the perpendicular to \(P_2\) erected at \(A_2\) must also pass through the point \(F\) so determined. The condition due to the continuing similarity, then, is that the three perpendiculars erected to the forces at their points of application meet at a point \(F\).

This condition can be expressed in yet another way if we recall that the lines of action of three forces in equilibrium meet at a point (a property that can also be derived directly from the first three of the four equations \Go{en-eq-2448-3}{(3)} above). Now if \(K\) is this common point of the lines of action of \(P\), \(P_1\), \(P_2\), then by what precedes \(FAK\), \(FA_1K\), \(FA_2K\) are right angles, so \(K\) lies on a circle with \(A\), \(A_1\), \(A_2\).

\emph{Thus, if three forces in a plane are to be in equilibrium at three points constrained to form a triangle that remains similar to itself, then in addition to the conditions of equilibrium for the case in which the points are at fixed distances from one another, the three points and the point where the lines of action of the three forces meet must also lie on a circle.}

\NFolio{MB3}{542}It follows easily that the angles the forces make with one another are the supplements of the angles of the triangle \(AA_1A_2\), the angle between the forces at \(A_1\) and \(A_2\) being \(180^{\circ}-A_1AA_2\), and so on. From this, and from the fact that when three forces are in equilibrium each force is proportional to the sine of the angle made by the other two, it follows that the forces are in the same ratio as the sides of the triangle \(AA_1A_2\) opposite their points of application \(A\), \(A_1\), \(A_2\).

Notice, too, how the persistence of equilibrium when the triangle \(AA_1A_2\) is rotated in its plane follows directly from the fact that the common intersection of the three forces lies on a circle with their points of application. We may rotate the triangle while each force remains parallel to its original direction, or leave the triangle at rest and rotate each force through an equal angle about its starting point. Here, where only relative position matters, the two clearly come to the same thing. But if three straight lines through \(A\), \(A_1\), \(A_2\) are rotated through equal angles about those points, their intersections with the circle drawn through \(A\), \(A_1\), \(A_2\) advance by equal arcs. Thus if these three straight lines originally met at a point \(K\) of the circle, they will still do so after the rotation. Hence, etc.

\SecKey{5-s4}§ 4. We now extend the investigations we have made for a plane to space. Given a system of points in space, let \(x\), \(y\), \(z\) and \(t\), \(u\), \(v\) be the coordinates of one of them with respect to two rectangular systems of axes. We can write
\[\begin{aligned} x&=f+\alpha t+\alpha'u+\alpha''v, \\ y&=g+\beta t+\beta'u+\beta''v, \\ z&=h+\gamma t+\gamma'u+\gamma''v, \end{aligned}\]
where \(\alpha=\cos x^{\wedge}t\), \(\alpha'=\cos x^{\wedge}u\), etc., while \(f\), \(g\), \(h\) are the coordinates of the origin of the system of \(t\), \(u\), \(v\) with respect to the system of \(x\), \(y\), \(z\).

As above, we can go on to conclude that if we set
\[\EqKey{en-eq-2455-1}\left\{\begin{aligned} nx&=a+\alpha t+\alpha'u+\alpha''v, \\ ny&=b+\beta t+\beta'u+\beta''v, \\ nz&=c+\gamma t+\gamma'u+\gamma''v \end{aligned}\right. \tag{1}\]
and take \(t\), \(u\), \(v\) as constant, but \(n\), \(a\), \(b\), \(c\) and \(\alpha\), \(\beta'\), \(\gamma''\), on which the remaining \(\alpha'\), \(\alpha''\), \(\beta\), \(\ldots\) depend in the familiar way, as variable, \NFolio{MB3}{543}then the system of points to which \(x\), \(y\), \(z\) belongs can change both its position and its size arbitrarily as \(n\), \(a\), \(b\), \(c\), \(\alpha\), \(\beta'\), \(\gamma''\) vary arbitrarily, while it always remains similar to itself.

Now let \((X, Y, Z)\) be the force acting on the point \((x, y, z)\). If there is to be equilibrium between it and the forces applied at the other points of the system, for every displacement the system can undergo we must have
\[\sum(Xdx+Ydy+Zdz)=0.\]
But substituting for \(dx\), \(dy\), \(dz\) their values from differentiating \Go{en-eq-2455-1}{(1)} gives
\[\EqKey{en-eq-2456-2}\begin{gathered} \sum(Xx+Yy+Zz)dn-\sum X(da+td\alpha+ud\alpha'+vd\alpha'') \\ -\sum Y(db+td\beta+ud\beta'+vd\beta'')-\sum Z(dc+td\gamma+ud\gamma'+vd\gamma'')=0. \end{gathered} \tag{2}\]

Since the differential \(dn\) is independent of the other differentials that occur here, the first condition of equilibrium is
\[\sum(Xx+Yy+Zz)=0.\]

To find the remaining equations of condition, we must use \Go{en-eq-2455-1}{(1)} to express the coordinates \(t\), \(u\), \(v\) in terms of \(x\), \(y\), \(z\) in the rest of equation \Go{en-eq-2456-2}{(2)}, and then reduce the nine differentials \(d\alpha\), \(d\alpha'\), \(\ldots\), \(d\gamma''\) to three independent ones. But even without carrying out this rather lengthy calculation, we can see in advance that the resulting equations of condition can only be the familiar six that must hold when the relative positions of the points of application are fixed. For the rest of equation \Go{en-eq-2456-2}{(2)} is independent of \(n\), so the equations that follow from it must be identical with those we get by holding \(n\) constant. But when \(n\) is constant, the system of points \((x, y, z)\) remains both equal and similar to itself. Hence, etc.

There are thus seven equations of condition in all for equilibrium at a system of points in space that remains similar to itself, namely the familiar six
\[\begin{array}{lll} \sum X=0, & \sum Y=0, & \sum Z=0, \\[9pt] \sum(Yz-Zy)=0, & \sum(Zx-Xz)=0, & \sum(Xy-Yx)=0, \end{array}\]
and the one we found first above,
\[\sum(Xx+Yy+Zz)=0.\]

\SecKey{5-s5}§ 5. \Sp{Additions}. \emph{a}) Let \(A\) denote the point \((x, y, z)\) of the system, \(P\) the force \((X, Y, Z)\) acting on it, and \(O\) the origin of \NFolio{MB3}{544}the coordinates. Then the sum is
\[\sum(Xx+Yy+Zz)=\sum OA\cdot P\cdot \cos OA^{\wedge}P\]
so it is independent of the system of coordinate axes drawn through \(O\), whatever forces \(P\) may act on the points \(A\). But here, where we also require \(\sum X=0\), \(\sum Y=0\), \(\sum Z=0\), the expression is independent of the origin of the coordinates as well. For at a new origin whose coordinates with respect to the old one are \(a\), \(b\), \(c\), the expression becomes
\[\sum[X(x-a)+Y(y-b)+Z(z-c)]\]
and this differs from the previous expression \(\sum(Xx+Yy+Zz)\) by \(a\cdot \sum X+b\cdot \sum Y+c\cdot \sum Z\), that is, by nothing at all.

The special condition under which forces are in equilibrium at a system of points that is to remain similar to itself can accordingly be stated as follows.

\emph{Choose an arbitrary point (\(O\)) and multiply each force (\(P\)) by the distance \(OA\cdot \cos OA^{\wedge}P\) of its point of application (\(A\)) from the plane drawn through the first point (\(O\)) perpendicular to the direction of the force. The sum of these products must be zero.}

\emph{b}) If all the forces are parallel to one another and we take the \(z\) axis parallel to them, \(X\) and \(Y\) become zero and the seven equations of condition above reduce to the following four.
\[\sum Z=0,\quad \sum Zx=0,\quad \sum Zy=0,\quad \sum Zz=0\]
that is, the point of application of each force is the center of the remaining forces.

For if besides \(Z\) the other forces are \(Z_1\), \(Z_2\), \(\ldots\) and their points of application are \((x_1, y_1, z_1)\), \((x_2, y_2, z_2)\), \(\ldots\), we can also write the last four equations as
\[\begin{gathered} Z+\sum Z_1=0,\quad Zx+\sum Z_1x_1=0,\quad Zy+\sum Z_1y_1=0, \\ Zz+\sum Z_1z_1=0. \end{gathered}\]

From this it follows that
\[x=\frac{\sum Z_1x_1}{\sum Z_1},\quad y=\frac{\sum Z_1y_1}{\sum Z_1},\quad z=\frac{\sum Z_1z_1}{\sum Z_1}.\]

But the values of \(x\), \(y\), \(z\) thus found are the coordinates of the center of the forces \(Z_1\), \(Z_2\), \(\ldots\).

\emph{c}) Thus if the points of application of all the parallel forces except one lie in a plane, the last point must also lie in that plane if the system is to remain in equilibrium under the condition of continued \NFolio{MB3}{545}similarity. For the center of a system of parallel forces whose points of application lie in a plane lies in that plane as well.

It is clear, moreover, how the conclusions we have just drawn apply, with the appropriate modifications, to the earlier case in which the points and the forces acting on them lay in one and the same plane.

\SecKey{5-s6}§ 6. Let us look in particular at the simple case in which the system consists of four forces \(P\), \(P_1\), \(P_2\), \(P_3\) acting on four points \(A\), \(A_1\), \(A_2\), \(A_3\) that do not lie in a plane. Through an arbitrary fifth point \(O\) draw four planes perpendicular to the directions of \(P\), \(P_1\), \(P_2\), \(P_3\) and call \(D\), \(D_1\), \(D_2\), \(D_3\) the intersections of these planes with the lines of action of \(P\), \(P_1\), \(P_2\), \(P_3\). Then by \Go{en-5-s5}{§ 5}, \emph{a}, the special condition of equilibrium that must be met when the system of points of application is assumed to remain similar to itself is
\[DA\cdot P+D_1A_1\cdot P_1+D_2A_2\cdot P_2+D_3A_3\cdot P_3=0.\]

Now choose for \(O\) the point where the three planes drawn perpendicular to \(P\), \(P_1\), \(P_2\) at \(A\), \(A_1\), \(A_2\), respectively, intersect. Then \(DA\), \(D_1A_1\), \(D_2A_2\) are each zero. By the equation of condition, for \(O\) so determined \(D_3A_3\) must also be zero. That is, the plane drawn through \(O\) perpendicular to \(P_3\) must meet \(P_3\) at \(A_3\). From this we conclude as follows.

\emph{If four points in space can move in such a way that the figure they form always remains similar to itself, and four forces acting on them are to balance one another, then besides the requirements for equilibrium when the points are rigidly connected, the four planes drawn through the four points, each perpendicular to the direction of the force acting on its point, must also meet at a point (\(O\)).}

For equilibrium between four forces whose points of application are rigidly connected, it is required, among other things, that every straight line meeting the lines of action of three of the four forces also meet the line of action of the fourth (Textbook of Statics, \Go{en-1.1-s99}{§ 99}, \emph{a}). Consequently, if three lines of action that do not lie in a plane intersect at a point \(K\), the fourth line of action must also pass through \(K\). In this particular arrangement of the lines of action, the special condition of equilibrium \NFolio{MB3}{546}due to similarity can be expressed in much the same way as above for equilibrium between three forces. For the four angles \(OAK\), \(OA_1K\), \(OA_2K\), \(OA_3K\) must be right angles, that is, \emph{the common intersection of the four lines of action must lie on the sphere drawn through the four points of application.}

\ShortRule
\Head{\HeadMark{5-h2474}{II. On Equilibrium for Figures That Remain Equal}II. On Equilibrium for Figures That Remain Equal.}
\SecKey{5-s7}§ 7. Two systems of points in planes are called equal if to every point of the one system there corresponds a point of the other in such a way that any two rectilinear figures whose vertices are corresponding points have the same area.

Suppose, then, that we want to construct a system of points \(F'\), \(G'\), \(H'\), \(A'\), \(A_1'\), \(\ldots\) in one plane corresponding to a system \(F\), \(G\), \(H\), \(A\), \(A_1\), \(\ldots\) in the other. Choose \(F'\) and \(G'\) quite arbitrarily, and choose \(H'\) at such a distance from \(F'G'\) that the triangle \(F'G'H'\) has the same area as \(FGH\). The point \(A'\) corresponding to \(A\) is then determined by making the triangles \(A'F'G'\) and \(A'G'H'\) equal in area to \(AFG\) and \(AGH\), respectively. In the same way we can find the point \(A_1'\) that is to correspond to \(A_1\), and so on. Then besides the triangles we made equal, any two other triangles whose vertices are corresponding points will also have the same area, and thus the two figures will be equal.

To show this, refer the points in each of the two planes to two arbitrary axes drawn in that plane and meeting at right angles. Let the coordinates of \(A\) be \(x\), \(y\) and those of \(A'\) be \(t\), \(u\). The condition that the triangles \(AFG\) and \(A'F'G'\) have the same area leads to an equation of the form
\[\alpha+\beta x+\gamma y+\delta t+\varepsilon u=0\]
whose coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) are functions of the coordinates of \(F\), \(G\), \(F'\), \(G'\). From the equality of the triangles \(AGH\) and \(A'G'H'\) we get an equation of the same form whose coefficients are functions of the coordinates of \(G\), \(H\), \(G'\), \(H'\). If we eliminate \NFolio{MB3}{547}first \(y\) and then \(x\) from these two equations, we get two equations of the form
\[\EqKey{en-eq-2477-1}\left\{\begin{aligned} x&=at+bu+f, \\ y&=a't+b'u+f', \end{aligned}\right. \tag{1}\]
whose coefficients \(a\), \(b\), \(f\), \(a'\), \(b'\), \(f'\) depend on the coordinates of \(F\), \(G\), \(H\), \(F'\), \(G'\), \(H'\) and must satisfy a certain further relation because the triangles \(FGH\) and \(F'G'H'\) are equal.

Now if \(x_1\), \(y_1\) and \(x_2\), \(y_2\) are the coordinates of \(A_1\) and \(A_2\), and \(t_1\), \(u_1\) and \(t_2\), \(u_2\) those of the corresponding points \(A_1'\) and \(A_2'\), we have in the same way
\[\begin{array}{ll} x_1=at_1+bu_1+f, & x_2=at_2+bu_2+f, \\ y_1=a't_1+b'u_1+f', & y_2=a't_2+b'u_2+f'. \end{array}\]
Substituting these values of \(x\), \(y\), \(x_1\), \(y_1\), \(x_2\), \(y_2\) into
\[x(y_1-y_2)+x_1(y_2-y)+x_2(y-y_1)\]
the expression for twice the area of the triangle \(AA_1A_2\), and reducing, we get
\[\begin{gathered} x(y_1-y_2)+x_1(y_2-y)+x_2(y-y_1) \\ =(ab'-a'b)\{t(u_1-u_2)+t_1(u_2-u)+t_2(u-u_1)\}, \end{gathered}\]
that is,
\[AA_1A_2=(ab'-a'b)A'A_1'A_2'.\]

Thus, when we assign to every point \((t, u)\) in one plane a point \((x, y)\) in the other according to the law expressed by equations \Go{en-eq-2477-1}{(1)}, any two corresponding triangles will have a constant ratio. If we also impose the relation
\[\EqKey{en-eq-2479-2}ab'-a'b=1 \tag{2}\]
among the coefficients of equations \Go{en-eq-2477-1}{(1)}, any two corresponding figures will be equal.

Taking the points \((t, u)\) of one plane as given, we can therefore find any system of points \((x, y)\) equal to this system by determining the new points from the given ones by means of equations \Go{en-eq-2477-1}{(1)} and assigning arbitrary constant values to the coefficients \(a\), \(b\), \(f\), \(a'\), \(b'\), \(f'\) subject to relation \Go{en-eq-2479-2}{(2)}. In other words, take the coordinates of the points \((t, u)\) as constant, and take the coefficients \(a\), \(b\), \(f\), \(a'\), \(b'\), \(f'\) as constant from one of these points to another at a given instant, but as varying arbitrarily from one instant to another, provided only that the function continues to satisfy \NFolio{MB3}{548}\(ab'-a'b=1\), or at least retains a constant value. Then the points \((x, y)\) determined by equations \Go{en-eq-2477-1}{(1)} can move in every possible way consistent with the figure they form always remaining equal to itself.

\SecKey{5-s8}§ 8. Let us now have forces \((X, Y)\), whose lines of action lie in the same plane, act on the points \((x, y)\) that can move in this way in a plane, and let us examine the conditions of equilibrium between the forces. These conditions follow at once from expanding the equation \(\sum(Xdx+Ydy)=0\), substituting for \(dx\) and \(dy\) their values from differentiating \Go{en-eq-2477-1}{(1)}, but in that differentiation holding \(t\) and \(u\) constant and varying \(a\), \(\ldots\), \(f'\) in such a way that \(ab'-a'b\) remains constant. This gives
\[\begin{aligned} dx&=df+tda+udb, \\ dy&=df'+tda'+udb', \end{aligned}\]
or, since \Go{en-eq-2477-1}{(1)} together with \Go{en-eq-2479-2}{(2)} gives
\[\begin{aligned} t&=b'(x-f)-b(y-f') \\ u&=a(y-f')-a'(x-f) \end{aligned},\]
we have
\[\begin{aligned} dx&=df-(x-f)(a'db-b'da)+(y-f')(adb-bda), \\ dy&=df'-(x-f)(a'db'-b'da')+(y-f')(adb'-bda'); \end{aligned}\]
and if by \Go{en-eq-2479-2}{(2)} we put
\[adb'-bda'=a'db-b'da=dp\]
and also put
\[adb-bda=dq,\quad a'db'-b'da'=dq',\]
we have
\[\begin{aligned} dx&=df-(x-f)dp+(y-f')dq, \\ dy&=df'-(x-f)dq'+(y-f')dp, \end{aligned}\]
where \(df\), \(df'\), \(dp\), \(dq\), \(dq'\) are five independent differentials. Hence
\[\begin{gathered} \sum(Xdx+Ydy)=(df+fdp-f'dq)\sum X+(df'-f'dp+fdq')\sum Y \\ -dp\cdot \sum(Xx-Yy)+dq\cdot \sum Xy-dq'\cdot \sum Yx, \end{gathered}\]
and since the differentials \(df\), \(df'\), \(dp\), \(dq\), \(dq'\) are independent, we get the following five conditions of equilibrium.
\[\begin{gathered} \sum X=0,\quad \sum Y=0,\quad \sum Xy=0,\quad \sum Yx=0, \\ \sum(Xx-Yy)=0. \end{gathered}\]

As expected, these include the three conditions that hold \NFolio{MB3}{549}when the distances between the points of application are fixed, namely \(\sum X=0\), \(\sum Y=0\), \(\sum(Xy-Yx)=0\). But two further conditions must hold, \(\sum Xy=0\) or \(\sum Yx=0\), and \(\sum(Xx-Yy)=0\).

We can also see in advance that the five equations we found must be independent of the position of the coordinate axes. This is easily confirmed by calculation. For suppose that \(x\), \(y\), \(X\), \(Y\) become \(x'\), \(y'\), \(X'\), \(Y'\) for a different system of axes and that the \(x'\) axis makes an angle \(\alpha\) with the \(x\) axis. With the origin unchanged, we have
\[\begin{array}{ll} x'=x\cos\alpha+y\sin\alpha, & X'=X\cos\alpha+Y\sin\alpha, \\ y'=-x\sin\alpha+y\cos\alpha, & Y'=-X\sin\alpha+Y\cos\alpha; \end{array}\]
from which it follows that
\[\begin{aligned} &\sum X'y'=-\sin\alpha\cdot \cos\alpha\cdot \sum(Xx-Yy)+\cos\alpha^2\cdot \sum Xy-\sin\alpha^2\cdot \sum Yx, \\ &\sum Y'x'=-\sin\alpha\cdot \cos\alpha\cdot \sum(Xx-Yy)-\sin\alpha^2\cdot \sum Xy+\cos\alpha^2\cdot \sum Yx, \\ &\sum(X'x'-Y'y')=\cos 2\alpha\cdot \sum(Xx-Yy)+\sin 2\alpha\cdot (\sum Xy+\sum Yx). \end{aligned}\]
Consequently, by the last three of the five equations of condition, we also have
\[\sum X'y'=0,\quad \sum Y'x'=0,\quad \sum(X'x'-Y'y')=0.\]
Finally, it needs no explanation that \(\sum X'=0\) and \(\sum Y'=0\) also hold, and that changing the origin of the coordinates leaves the form of the equations of condition unchanged.

\SecKey{5-s9}§ 9. The simplest example to which we can apply the theory just set out is a system of three points, since with only two points there can be no question yet of equality of figures in the sense defined here.

For three points the five conditions of equilibrium become
\[\begin{gathered} X+X_1+X_2=0,\quad Y+Y_1+Y_2=0, \\ Xy+X_1y_1+X_2y_2=0,\quad Yx+Y_1x_1+Y_2x_2=0, \\ Xx-Yy+X_1x_1-Y_1y_1+X_2x_2-Y_2y_2=0. \end{gathered}\]

Using the first two equations to eliminate \(X_2\) and \(Y_2\) from these equations gives
\[\begin{gathered} X(y-y_2)+X_1(y_1-y_2)=0,\quad Y(x-x_2)+Y_1(x_1-x_2)=0, \\ X(x-x_2)-Y(y-y_2)+X_1(x_1-x_2)-Y_1(y_1-y_2)=0; \end{gathered}\]
and eliminating \(X_1\) and \(Y_1\) from these in turn gives
\[X(x_1-x_2)+Y(y_1-y_2)=0\]
an equation which shows that the direction of the force \((X, Y)\) applied at the point \((x, y)\) must be perpendicular to the straight line \NFolio{MB3}{550}joining the other two points \((x_1, y_1)\) and \((x_2, y_2)\). Since the same must hold by analogy for each of the other two forces, we reach the following conclusion.

\emph{If three points in a plane can move in such a way that the area of the triangle they form always remains the same, and three forces acting on them in the plane are to balance one another, then besides the conditions required when the relative positions of the points are fixed, each force must meet the side of the triangle opposite its point of application at right angles.}

\SecKey{5-s10}§ 10. \Sp{Additions}. \emph{a}) Since three forces in equilibrium meet at a point, the familiar proposition follows that the three perpendiculars dropped from the vertices of a triangle to its opposite sides meet at a point.

\emph{b}) We can also show, without any calculation, why each force must be normal to the side of the triangle opposite its point of application. Call the three points \(A\), \(B\), \(C\) and the forces in equilibrium at them \(P\), \(Q\), \(R\). Let two of the points, say \(B\) and \(C\), become immovable. This leaves the assumed equilibrium undisturbed, the forces \(Q\) and \(R\) lose their effect, and the force \(P\) must be such that it cannot set its point of application \(A\), the only one still movable, in motion. But since the triangle \(ABC\) is always to remain equal to itself and \(B\) and \(C\) are now fixed, \(A\) can move along a line parallel to \(BC\). Hence the direction of \(P\) must be perpendicular to this parallel line and therefore to \(BC\) itself.

\emph{c}) If the directions of \(P\), \(Q\), \(R\) are perpendicular to \(BC\), \(CA\), \(AB\), respectively, then the angles \(Q^{\wedge}R\), \(R^{\wedge}P\), \(P^{\wedge}Q\) are the supplements of the triangle's angles \(A\), \(B\), \(C\), each pair adding to \(180^{\circ}\). Now in equilibrium the forces \(P\), \(Q\), \(R\) are in the same ratio as the sines of \(Q^{\wedge}R\), \(R^{\wedge}P\), \(P^{\wedge}Q\), and the sines of \(A\), \(B\), \(C\) are proportional to the sides \(BC\), \(CA\), \(AB\) of the triangle. Thus in the present case the forces are proportional to the sides opposite their points of application.

\emph{d}) The conditions of equilibrium stated in the proposition above are necessary and sufficient. For the conditions under which the forces are in equilibrium \NFolio{MB3}{551}when the relative positions of the three points are fixed are expressed by three equations, and the condition that two of the forces, and hence the third as well, are perpendicular to the sides opposite their starting points leads to two equations. Thus we have five equations in all, as required.

\SecKey{5-s11}§ 11. Suppose the positions of a system of \(n\) points are given by their coordinates. Of the \(2n\) quantities \(X\), \(Y\), \(X_1\), \(Y_1\), \(\ldots\) that determine the \(n\) forces acting on the \(n\) points, any \(2n-5\) can still be chosen at will. The five equations of condition give the other five. Hence of the \(n\) forces \((X, Y)\), \((X_1, Y_1)\), \(\ldots\), both the strength and the direction of \(n-3\) can be given quite arbitrarily, along with either the strength or the direction of the \((n-2)\)th force. From this we can determine the \(n\)th and \((n-1)\)th forces and the direction or strength of the \((n-2)\)th force that is still unknown.

For example, take a system of four points \(A\), \(B\), \(C\), \(D\) at which the forces \(P\), \(Q\), \(R\), \(S\) are to be in equilibrium. We can choose the whole force \(P\) and, say, the direction of \(Q\) at will, and from these find the strength of \(Q\) and the forces \(R\) and \(S\). Repeated application of the proposition in \Go{en-5-s10}{§ 10} gives the following procedure.

Apply at \(A\), \(B\), \(C\) three forces \(P'\), \(Q'\), \(R'\) that are in equilibrium on their own, that is, three forces whose directions are perpendicular to \(BC\), \(CA\), \(AB\), respectively, and whose intensities are proportional to those lines. Likewise, apply at \(A\), \(B\), \(D\) the forces \(P''\), \(Q''\), \(S''\), which are in equilibrium on their own, and at \(B\), \(C\), \(D\) the forces \(Q'''\), \(R'''\), \(S'''\), which are also in equilibrium on their own. All these forces taken together will therefore be in equilibrium at \(A\), \(B\), \(C\), \(D\). But in each of these three triples of forces the intensity of one force can be chosen at will. Choose, then, as is always possible, the intensities of \(P'\) and \(P''\) so that their resultant has the intensity and direction of a given force \(P\). This also fixes the intensities of \(Q'\), \(R'\), \(Q''\), \(S''\), and thus the resultant of \(Q'\) and \(Q''\), which we can call \(Q_1\). Finally, give the force \(Q'''\) an intensity such that, when combined with \(Q_1\), it produces a force \(Q\) in the given direction. This, too, is always possible. The intensities of \(R'''\) and \(S'''\) are now also determined. Combine \(R'\), \(R'''\) into a single force \(R\), and \(S''\), \(S'''\) into a single force \(S\), and the problem is solved.

\SecKey{5-s12}\NFolio{MB3}{552}§ 12. It is easy to see how the same procedure can also be applied to a system of five or more points, and there is no need to dwell on it. But we are led to some noteworthy results if we treat the problem for four or more points analytically, as we did above for three points.

To this end, for a system of four points we first set up the five equations of condition between \(x\), \(y\), \(\ldots\), \(x_3\), \(y_3\) and \(X\), \(Y\), \(\ldots\), \(X_3\), \(Y_3\) and seek the equation that results from eliminating \(X\), \(Y\), \(X_1\), \(Y_1\). To make the calculation as simple as possible, we take the point \((x, y)\) as the origin of the coordinates and draw the \(x\) axis through the point \((x_1, y_1)\), thus setting \(x\), \(y\), and \(y_1\) equal to zero. This is allowed because by \Go{en-5-s8}{§ 8} the five equations are independent of the position of the coordinate axes. The five equations then become
\[\begin{gathered} X+X_1+X_2+X_3=0,\quad Y+Y_1+Y_2+Y_3=0, \\ X_2y_2+X_3y_3=0,\quad Y_1x_1+Y_2x_2+Y_3x_3=0, \\ X_1x_1+X_2x_2-Y_2y_2+X_3x_3-Y_3y_3=0. \end{gathered}\]
Of these, the third equation, \(X_2y_2+X_3y_3=0\), can already be taken as the result of eliminating \(X\), \(Y\), \(X_1\), \(Y_1\), which saves us any further calculation. Let us use \(A\), \(B\), \(C\), \(D\) as short names for the points \((x, y)\), \((x_1, y_1)\), \(\ldots\) and \(P\), \(Q\), \(R\), \(S\) for the forces \((X, Y)\), \((X_1, Y_1)\), \(\ldots\). The equation says that if we resolve each of the two forces \(R\) and \(S\) acting on \(C\) and \(D\) into two forces, one parallel to \(AB\) and the other perpendicular to \(AB\), and multiply the two forces parallel to \(AB\) by the distances of their points of application \(C\) and \(D\) from \(AB\), the sum of these products is zero.

It is easy to see directly that this proposition is true. As in the case of three points, let the two points \(A\) and \(B\) become immovable. Since the areas of the triangles \(ABC\) and \(ABD\) cannot change, \(C\) and \(D\) can then move only along lines parallel to \(AB\). Resolve the forces \(R\) and \(S\), the only ones we now need to consider, in directions perpendicular to \(AB\) and parallel to \(AB\). The forces perpendicular to \(AB\) can then have any magnitude. But the forces parallel to \(AB\), which we call \(R'\) and \(S'\), respectively, must satisfy a relation determined by the fact that the area of the triangle \(ACD\) does not change. The triangle \NFolio{MB3}{553}\(BCD\) will then also retain its area, because the areas of \(ABC\), \(ABD\) are constant. Now the area of the triangle \(ACD\) is
\[ACD=\frac{1}{2}(x_2y_3-x_3y_2).\]
If it is to remain constant while \(C\) and \(D\) move along lines parallel to \(AB\), that is, to the \(x\) axis, so that \(y_2\) and \(y_3\) stay constant and \(x_2\) and \(x_3\) change, say, by \(c\) and \(d\), then \(cy_3-dy_2=0\) must hold. The paths \(c\) and \(d\) of the points \(C\) and \(D\) parallel to \(AB\) must therefore be in the same ratio as their distances \(y_2\) and \(y_3\) from \(AB\). But by the principle of virtual velocities, multiplying the paths \(c\) and \(d\), which \(C\) and \(D\) can trace simultaneously by virtue of their connection, by the forces \(X_2\) and \(X_3\) acting along these paths must give a sum equal to zero. Consequently \(X_2c+X_3d=0\) must hold, as was to be shown.

\SecKey{5-s13}§ 13. Proceed in the same way for a system of five points \(A\), \(B\), \(C\), \(D\), \(E\). Take the first of them, \(A\) or \((x, y)\), as the origin of the coordinates, and draw the \(x\) axis through the second, \(B\) or \((x_1, y_1)\). We are then led to the equation
\[X_2y_2+X_3y_3+X_4y_4=0\]
which can be taken as the result of eliminating \(X\), \(Y\), \(X_1\), \(Y_1\). It shows that if we project the forces \(R\), \(S\), \(T\) acting on \(C\), \(D\), \(E\) onto \(AB\) and multiply these projections by the respective distances of the points \(C\), \(D\), \(E\) from \(AB\), the sum of these products must be zero.

To see the reason for this too directly from the principle of virtual velocities, again take \(A\) and \(B\) as immovable. Since the figure \(ABCDE\), and hence both quadrilaterals \(ABCD\) and \(ABDE\), are always to remain equal to themselves, it follows from what precedes that the points \(CDE\) can move only along lines parallel to \(AB\). If \(c\), \(d\), \(e\) are the paths they trace simultaneously, then the ratios are \(c:d=y_2:y_3\) and \(d:e=y_3:y_4\). That is, the paths traced by \(C\), \(D\), \(E\) parallel to \(AB\) are proportional to the distances of these points from \(AB\). Since the forces acting on \(C\), \(D\), \(E\), measured in the directions of these paths, are \(X_2\), \(X_3\), \(X_4\), it follows that in equilibrium we must have \(X_2y_2+X_3y_3+X_4y_4=0\).

\emph{In general, then} --- for the same reasoning extends to any system of several points --- \emph{in} \NFolio{MB3}{554}\emph{a system of \(n\) points, the distances of \(n-2\) of them from the straight line joining the other two, each multiplied by the force acting on the corresponding point measured parallel to that straight line, must give a sum equal to zero.} The reason can be seen directly by applying the principle of virtual velocities to the proposition that in a system of points in a plane which is always to remain equal to itself, once two of the points are made immovable the others can still move along lines parallel to the straight line joining those two points, and the paths they trace simultaneously are in the same ratio as their distances from that straight line.

\SecKey{5-s14}§ 14. In addition to the system of rectangular coordinates \(x\) and \(y\), choose two other such systems arbitrarily in the plane. Let \(x'\), \(y'\) and \(x''\), \(y''\) be the coordinates of the point \((x, y)\) with respect to the new systems, \((X', Y')\) and \((X'', Y'')\) the expressions for the force \((X, Y)\) referred to them, and finally \(\alpha\) and \(\alpha'\) the angles that the axes of \(x'\) and \(x''\) make with the \(x\) axis. Then by \Go{en-5-s8}{§ 8} we have
\[\begin{aligned} \sum X'y'&=-\sin\alpha\cdot \cos\alpha\cdot \sum(Xx-Yy)+\cos\alpha^2\cdot \sum Xy-\sin\alpha^2\cdot \sum Yx, \\ \sum X''y''&=-\sin\alpha'\cdot \cos\alpha'\cdot \sum(Xx-Yy)+\cos\alpha'^2\cdot \sum Xy-\sin\alpha'^2\cdot \sum Yx. \end{aligned}\]

Setting \(\sum Xy=0\), \(\sum X'y'=0\), and \(\sum X''y''=0\), we get
\[\begin{aligned} 0&=\sin\alpha\cdot \cos\alpha\cdot \sum(Xx-Yy)+\sin\alpha^2\cdot \sum Yx, \\ 0&=\sin\alpha'\cdot \cos\alpha'\cdot \sum(Xx-Yy)+\sin\alpha'^2\cdot \sum Yx, \end{aligned}\]
and from this
\[\begin{aligned} 0&=\sin\alpha\cdot \sin\alpha'\cdot \sin(\alpha'-\alpha)\cdot \sum Yx, \\ 0&=\sin\alpha\cdot \sin\alpha'\cdot \sin(\alpha'-\alpha)\cdot \sum(Xx-Yy); \end{aligned}\]
so \(\sum Yx=0\) and \(\sum(Xx-Yy)=0\), provided that none of \(\alpha\), \(\alpha'\), \(\alpha'-\alpha\) is a multiple of \(180^{\circ}\), that is, provided no two of the three axes of \(x\), \(x'\), and \(x''\) are parallel. Thus in place of the five conditions of equilibrium above we can also use the following five.
\[\sum X=0,\quad \sum Y=0,\quad \sum Xy=0,\quad \sum X'y'=0,\quad \sum X''y''=0\]
that is, \emph{for a system of forces lying in a plane and acting on points in that plane which can move in such a way that the figure they form always remains equal to itself, the necessary and sufficient conditions for equilibrium are first that the forces, when carried to one and the same point \NFolio{MB3}{555}with their directions kept parallel, balance one another, and second that for each of three axes in the plane, no two of which are parallel, the sum of the distances of the points from the axis, each distance first multiplied by the force acting on that point measured in the direction of the axis, is zero.}

\Sp{Additions}. \emph{a}) If these conditions are met, the relation that holds for each of the three axes also holds for any fourth axis.

\emph{b}) The necessity of this relation for every axis in the plane can be proved directly, much as above, by treating the axis as part of the system of points and taking it to be immovable. Then the points can move only parallel to that axis, and their simultaneous velocities are in the same ratio as their distances from the axis.

\emph{c}) If the system actually does have an immovable axis, or equivalently two immovable points, it is enough for equilibrium that the relation just mentioned hold for that axis alone.

\SecKey{5-s15}§ 15. A system of four or more points \Sp{in space} remains equal to itself if every pyramid formed by any four of the points keeps the same volume. This raises a further question about the conditions of equilibrium between forces acting on points that can move in space in such a way that every pyramid formed by any four points keeps the same volume. The calculation is much like that for the case just considered, in which the system lay in one plane, so we will only sketch it.

If the system of points \((x, y, z)\) is equal to the system of points \((t, u, v)\), the coordinates of each point of the one system and those of the corresponding point of the other satisfy equations of the form
\[\begin{aligned} x&=at+bu+cv+f, \\ y&=a't+b'u+c'v+f', \\ z&=a''t+b''u+c''v+f''. \end{aligned}\]
while among the numbers \(a\), \(b\), \(\ldots\), \(c''\), which are constant from one point to another, we have the relation
\[\EqKey{en-eq-2507-1}a(b'c''-b''c')+b(c'a''-c''a')+c(a'b''-a''b')=1. \tag{1}\]
Now suppose the points \((t, u, v)\) stay as they are, but the points \((x, y, z)\) change their positions by an infinitesimal amount in such a way \NFolio{MB3}{556}that the figure they form remains equal to the figure of the points \((t, u, v)\) and hence also to itself. To find the resulting changes in \(x\), \(y\), \(z\), differentiate the expressions for these coordinates above, holding only \(t\), \(u\), \(v\) constant and requiring the differentials of \(a\), \(b\), \(\ldots\), \(c''\) to satisfy the equation that comes from differentiating \Go{en-eq-2507-1}{(1)}. In these values of \(dx\), \(dy\), \(dz\), replace \(t\), \(u\), \(v\) by their expressions in terms of \(x\), \(y\), \(z\). The result is
\[\begin{aligned} dx&=df+(x-f)d\alpha+(y-f')d\beta+(z-f'')d\gamma, \\ dy&=df'+(x-f)d\alpha'+(y-f')d\beta'+(z-f'')d\gamma', \\ dz&=df''+(x-f)d\alpha''+(y-f')d\beta''+(z-f'')d\gamma'', \end{aligned}\]
where \(d\alpha\), \(d\beta\), \(\ldots\), \(d\gamma''\) are functions of \(a\), \(b\), \(\ldots\), \(c''\) and their differentials, and are quite independent of one another apart from the relation
\[\EqKey{en-eq-2507-2}d\alpha+d\beta'+d\gamma''=0 \tag{2}\]
between \(d\alpha\), \(d\beta'\), and \(d\gamma''\) that follows from \Go{en-eq-2507-1}{(1)}.

Now let \((X, Y, Z)\) be the force acting on the point \((x, y, z)\). Expand \(\sum(Xdx+Ydy+Zdz)\) by substituting for \(dx\), \(dy\), \(dz\) the values just given. Since this sum must be zero for every possible displacement of the points \((x, y, z)\), by \Go{en-eq-2507-2}{(2)} and the independence of the differentials \(d\alpha\), \(d\beta\), \(\ldots\), \(d\gamma''\) apart from that relation, we get the following eleven equations as conditions of equilibrium.
\[\begin{gathered} \begin{array}{lll} \sum X=0, & \sum Y=0, & \sum Z=0, \\[9pt] \sum Yz=0, & \sum Zx=0, & \sum Xy=0, \\[9pt] \sum Zy=0, & \sum Xz=0, & \sum Yx=0, \end{array} \\ \sum Xx=\sum Yy=\sum Zz. \end{gathered}\]
Here, just as for a system of points in a plane, we can show that these equations are independent of the position of the coordinate system, and this follows already from the nature of the case. If we pass the plane of \(x\), \(y\) through the points \((x, y, z)\), \((x_1, y_1, z_1)\), \((x_2, y_2, z_2)\), then \(z\), \(z_1\), \(z_2\) become zero and the equations \(\sum Xz=0\) and \(\sum Yz=0\) reduce to
\[\EqKey{en-eq-2508-3}X_3z_3+X_4z_4+\ldots=0\text{ and }Y_3z_3+Y_4z_4+\ldots=0. \tag{3}\]
These can be taken as the result of eliminating the nine forces \(X\), \(Y\), \(Z\), \(X_1\), \(Y_1\), \(Z_1\), \(X_2\), \(Y_2\), \(Z_2\) from the eleven equations.

\SecKey{5-s16}§ 16. If the system consists of only four points, the last two equations give \(X_3=0\) and \(Y_3=0\), that is, the force at the point \((x_3, y_3, z_3)\) must be perpendicular to the plane of \(x\), \(y\), and thus to the plane drawn \NFolio{MB3}{557}through the other three points. If \(A\), \(B\), \(C\), \(D\) are the four points and \(P\), \(Q\), \(R\), \(S\) the forces acting on them, then \(S\) must be perpendicular to the plane \(ABC\) and for the same reason \(P\) to \(BCD\), \(Q\) to \(CDA\), and \(R\) to \(DAB\). Each of these four conditions gives two equations, which, with the three equations \(\sum X=0\), \(\sum Y=0\), \(\sum Z=0\) independent of them, make eleven in all, as required.

\emph{Thus for equilibrium between four forces whose points of application form a pyramid that always keeps the same volume, it is necessary and sufficient that the direction of each force be perpendicular to the face of the pyramid opposite that force's point of application and that all four forces, when carried to one point with their directions kept parallel, balance one another.}

We can see why the first of these two conditions is necessary, just as for the triangle above, by letting three or four points become immovable. For then the fourth point can move only in a plane parallel to the plane drawn through the first three points. Hence, etc.

\Sp{Addition}. The eleven equations of condition of course include the familiar six \(\sum X=0\), \(\ldots\), \(\sum(Yz-Zy)=0\), \(\ldots\), which are the only ones that must hold when the relative positions of the points of application are fixed. Now in that case equilibrium between four forces requires that every straight line meeting the lines of action of three forces also meet the line of action of the fourth, and this gives us the following geometrical proposition.

\emph{If perpendiculars are dropped from the vertices of a triangular pyramid onto the opposite faces, every straight line meeting three of these perpendiculars also meets the fourth. As is well known, in general no two of these four perpendiculars meet.}

\SecKey{5-s17}§ 17. For a system of five points equations \Go{en-eq-2508-3}{(3)} reduce to
\[X_3z_3+X_4z_4=0,\quad Y_3z_3+Y_4z_4=0\]
hence
\[X_3:X_4=Y_3:Y_4=-z_4:z_3.\]

Thus let \(A\), \(B\), \(C\), \(D\), \(E\) be the five points and \(P\), \(Q\), \(R\), \(S\), \(T\) the forces acting on them, respectively, and let \(S'\) and \(T'\) be the components of \(S\), \(T\) parallel to the plane \NFolio{MB3}{558}\(ABC\). Then \(S'\), \(T'\) must be parallel to one another and we must have \(S'z_3+T'z_4=0\), where \(z_3\), \(z_4\) are the distances of the points \(D\), \(E\) from the plane \(ABC\).

Let us try to see the reason for this from geometrical considerations like those we used for points in a plane. Let \(A\), \(B\), \(C\), \(D\), \(E\) be five points in space, with \(A\), \(B\), \(C\) immovable and \(D\), \(E\) free to move in such a way that the system of five points always remains equal to itself, and every pyramid formed from them therefore retains its volume. Now let \(D'\), \(E'\) be two other positions that the points \(D\), \(E\) can take by virtue of their mobility. First we see that, since the volumes of the pyramids \(ABCD\), \(ABCE\) do not change, the straight lines \(DD'\), \(EE'\) must be parallel to the plane \(ABC\). Next imagine drawing the straight lines \(DE\), \(D'E'\), which meet the plane \(ABC\) at \(K\), \(K'\). Then \(K\) and \(K'\) are corresponding points in the two equal systems \(A\), \(B\), \(C\), \(D\), \(E\) and \(A\), \(B\), \(C\), \(D'\), \(E'\), so for the pyramids we have \(ABKD=ABK'D'=ABK'D\), hence for the triangles \(ABK=ABK'\) and similarly \(BCK=BCK'\). This is possible only if \(K'\) coincides with \(K\). Thus the straight lines \(DE\) and \(D'E'\) meet the plane \(ABC\) at one and the same point. From this we conclude further that the points \(K\), \(D\), \(E\), \(D'\), \(E'\) lie in one plane. Consequently the paths \(DD'\) and \(EE'\) that \(D\) and \(E\) can trace simultaneously are parallel both to the plane \(ABC\) and to one another, and are in the same ratio as \(KD\) and \(KE\) and thus as their distances \(z_3\) and \(z_4\) from the plane \(ABC\).

Accordingly, if one of the two paths \(DD'\) and \(EE'\) is given, the other can be found at once. For if the projections of \(DD'\) onto the \(x\) and \(y\) axes are \(mz_3\) and \(nz_3\), respectively, where \(m\) and \(n\) are two arbitrary numbers, then the projections of \(EE'\) onto the same axes are \(mz_4\) and \(nz_4\). The projections onto the \(z\) axis, however, are zero in both cases.

Now if the forces \((X_3, Y_3, Z_3)\) and \((X_4, Y_4, Z_4)\) act on \(D\) and \(E\), then by the principle of virtual velocities, in equilibrium we have
\[X_3\cdot mz_3+Y_3\cdot nz_3+X_4\cdot mz_4+Y_4\cdot nz_4=0\]
hence, since the numbers \(m\) and \(n\) are independent of one another,
\[X_3z_3+X_4z_4=0,\quad Y_3z_3+Y_4z_4=0\]
as before.

\SecKey{5-s18}\NFolio{MB3}{559}§ 18. Suppose a third point \(F\) that can move according to the law of equality is added to \(D\) and \(E\), so that the system of six points \(A\), \(B\), \(C\), \(D\), \(E\), \(F\), in which \(A\), \(B\), \(C\) are immovable, now always remains equal to itself. Then each of the two systems \(ABCDE\) and \(ABCEF\) must also remain equal to itself separately. The paths of \(D\) and \(E\) must therefore, as before, be parallel to the plane \(ABC\) and to one another, and be in the same ratio as their distances from that plane. The same must hold for the paths of \(E\) and \(F\). So the paths traced simultaneously by all three points \(D\), \(E\), \(F\) must be parallel to one another and to the plane \(ABC\) and proportional to their distances from the plane. But these conditions are necessary and sufficient. For once the path of one of the three points, \(D\), is chosen arbitrarily (it need only be parallel to \(ABC\)), the conditions completely determine the paths of the other two points. And if two systems of four points \(A\), \(B\), \(C\), \(D\) and \(A\), \(B\), \(C\), \(D'\) are equal, for any fifth point of one system a corresponding point in the other can be found unambiguously.

\SecKey{5-s19}§ 19. It is clear how these considerations can be extended to systems of still more points. In general we have the following.

Suppose we have a system consisting of an immovable plane and several points that can move in such a way that the system always remains equal to itself. Then the paths of the points are parallel to one another and to the plane and are in the same ratio as their distances from the plane. Conversely, if the points move in accordance with these conditions, the system remains equal to itself.

Now suppose forces applied at points movable in this way are to balance one another. Multiply each force, measured in one and the same direction parallel to the immovable plane but otherwise arbitrary, by the distance of its point of application from the plane. The sum of these products must be zero. And if the sum is zero for any two such directions, then it is zero for any third direction parallel to the plane, and there is equilibrium.

If the system has no immovable plane, in equilibrium the condition just given for an immovable plane must hold for each of four arbitrary planes. In addition, the forces, transferred to one and the same point, must balance one another.

\NFolio{MB3}{560}For the first requirement gives four times two equations and the second gives three, making eleven in all, as required for equilibrium. The only restriction is that no two of the four planes be parallel to one another and no three be parallel to one and the same straight line. In other words, the four planes must be parallel to the faces of a triangular pyramid.

\ShortRule
\Head{\HeadMark{5-h2526}{III. On Equilibrium for Figures That Remain Affine}III. On Equilibrium for Figures That Remain Affine.}
\SecKey{5-s20}§ 20. Two systems of points in planes are related by affinity if the area of each triangle that can be formed from the points of one system bears a constant ratio to the area of the corresponding triangle in the other. Thus if, of three plane figures, the first is equal to the second, so that this constant ratio is the ratio of equality, and the second is similar to the third, then the first is related by affinity to the third. Conversely, for two affine figures we can always construct a third that is equal to one of them and similar to the other. Thus if points in a plane can move in such a way that the figure they form can pass both into any figure similar to it and into any figure equal to it, then the original figure can also change into any figure affine to it, and all the figures that a system of points with this twofold mobility can take on are affine to one another even where they are neither similar nor equal. In just the same way, the conditions of equilibrium for such a system will be made up of the conditions we found for similarity and those we found for equality.

The conditions of equilibrium between forces at points in a plane that form a figure which always remains affine to itself are thus the following six.
\[\begin{gathered} \sum X=0,\quad \sum Y=0,\quad \sum Xy=0,\quad \sum Yx=0, \\ \sum(Xx-Yy)=0,\quad \sum(Xx+Yy)=0, \end{gathered}\]
where in place of the last two we can write, more simply,
\[\sum Xx=\sum Yy=0.\]

\SecKey{5-s21}\NFolio{MB3}{561}§ 21. Since all triangles are affine to one another, there can be no equilibrium here between three forces, though there can be between four. In that case, if for greater simplicity we draw the \(x\) axis through the points \((x, y)\) and \((x_1, y_1)\), the third and sixth of the six equations become
\[X_2y_2+X_3y_3=0\text{ and }Y_2y_2+Y_3y_3=0\]
hence
\[X_2:X_3=Y_2:Y_3\]
that is, the two forces \((X_2, Y_2)\) and \((X_3, Y_3)\) are parallel to one another. The same must hold for any other two of the four forces, so all four forces must be parallel to one another. If we now take the \(x\) axis parallel to the forces, all the \(Y\) become zero, the second, fourth, and sixth of the six equations become identities, and we need consider only the first, third, and fifth,
\[\sum X=0,\quad \sum Xy=0,\quad \sum Xx=0.\]
The first two of these are the familiar equations of condition for the equilibrium of parallel forces acting on rigidly connected points. The third, together with the first two, shows that the center of any three of the four forces is also the point of application of the remaining fourth force (cf. \Go{en-5-s5}{§ 5}, \emph{b}).

\emph{Thus if forces are to balance one another at four points in a plane which can move in such a way that the figure they form always remains affine to itself, all four forces must be parallel to one another. Besides the two conditions required for equilibrium between parallel forces at rigidly connected points, the center of one group of three forces must also be the fourth force's point of application. Then the center of any other three of the four forces will likewise be the point of application of the remaining force.}

\SecKey{5-s22}§ 22. If an immovable straight line, or equivalently two immovable points, is added to the system of points that can move in a plane according to the law of affinity, the number of equations of condition for equilibrium drops to two. For example, suppose the \(x\) axis is to be immovable, and to that end add two immovable points \((x', 0)\) and \((x'', 0)\) on it. If there is equilibrium, it will persist if we allow these last two points to move with the points of the system according to \NFolio{MB3}{562}the law of affinity and apply at them two forces \((X', Y')\) and \((X'', Y'')\) which, together with the forces \((X, Y)\), etc., satisfy the six equations above. Thus we have
\[\begin{array}{rr} X'+X''+\sum X=0, & Y'+Y''+\sum Y=0, \\[9pt] \sum Xy=0, & Y'x'+Y''x''+\sum Yx=0, \\[9pt] \sum Yy=0, & X'x'+X''x''+\sum Xx=0. \end{array}\]

But if the points \((x', 0)\) and \((x'', 0)\) are immovable, the forces applied at them no longer enter into consideration. The equations of condition for equilibrium are the two that remain after eliminating \(X'\), \(Y'\), \(X''\), \(Y''\) from the last six equations, namely
\[\sum Xy=0,\quad \sum Yy=0.\]

These show that if we measure each force in one and the same direction, chosen arbitrarily, and multiply it by the distance of its point of application from the immovable line, the sum of these products must be zero. For in place of the last two equations we can also write the single equation
\[\cos\alpha\cdot \sum Xy+\sin\alpha\cdot \sum Yy=0\]
where \(\alpha\) denotes a constant angle that can be chosen at will. If we now set \(X=P\cos\varphi\), \(Y=P\sin\varphi\), so that \(P\) is the intensity of the force \((X, Y)\) and \(\varphi\) the angle its direction makes with the \(x\) axis, that equation becomes
\[\sum P\cos(\varphi-\alpha)\cdot y=0\]
and in this form expresses the stated condition.

If the system has no immovable line, this condition must hold for three straight lines in the plane if there is to be equilibrium. The only restrictions are that the three must have no common point and must not all be parallel to one another. We are thus led to three pairs of equations, whose simplest form is just the six we set up above.

\SecKey{5-s23}§ 23. Let us reverse the course we followed for a system of points that can move according to the law of equality. We have just found the condition of equilibrium for a system consisting of movable points and an immovable straight line, all in the same plane, with the system remaining affine to itself. From that condition we will try to determine the nature of the mobility itself.

\NFolio{MB3}{563}To do this we need only compare the equation just found
\[\sum Xy\cdot \cos\alpha+\sum Yy\cdot \sin\alpha=0\]
with the one that follows from the principle of virtual velocities
\[\sum Xdx+\sum Ydy=0.\]
So if we set \(dx=iy\cdot \cos\alpha\), with \(i\) a factor of proportionality, we must have \(dy=iy\cdot \sin\alpha\), \(dx_1=iy_1\cdot \cos\alpha\), \(dy_1=iy_1\sin\alpha\), etc., hence \(\sqrt{dx^2+dy^2}=iy\), etc., and \(\frac{dy}{dx}=\operatorname{tang}\alpha\), etc.

\emph{Thus if two or more points in a plane can move in such a way that together with an immovable straight line in the plane (the \(x\) axis) they form a figure that remains affine to itself, then the paths they trace simultaneously (\(\sqrt{dx^2+dy^2}\)) are proportional to their distances (\(y\)) from the straight line and are parallel to one another (since each makes with the \(x\) axis an angle \(\alpha\) that is constant from point to point).}

To show this geometrically, we need only prove that if two quadrilaterals \(ABCD\) and \(ABC'D'\) in a plane share a side \(AB\) and are affine to one another, then the lines \(CC'\) and \(DD'\) are parallel to one another and are in the same ratio as the distances of their corresponding endpoints, \(C\) and \(D\) or \(C'\) and \(D'\), from the common side \(AB\). But I omit the proof, since it is much like the proof given above of the analogous proposition for equal figures.

Finally, when the system has no immovable line, the condition of equilibrium that holds in the presence of an immovable line must hold for three lines in the plane. From this we can infer the following porism.

\emph{Given two affine systems of points in a plane and three straight lines which neither meet at a common point nor are all parallel to one another, it is always possible to bring the points of one system into coincidence with the corresponding points of the other. Move them along parallel segments proportional to their distances (the distances of the points) from one of the three straight lines and repeat the same operation for each of the other two.}

\SecKey{5-s24}§ 24. Now let a system of points \NFolio{MB3}{564}\Sp{in space} be required to remain affine to itself, that is, let the ratios between the pyramids that can be formed from the points remain unchanged as the points move. For the same reason as for a system of points in a plane, the conditions of equilibrium are then made up of those that must hold for the system to remain similar to itself and those that must hold for it to remain equal to itself. For a system of points in space remaining affine to itself, there are accordingly the following twelve conditions of equilibrium (cf. \Go{en-5-s4}{§ 4} and \Go{en-5-s15}{§ 15}).
\[\begin{array}{llll} \sum X=0, & \sum Xy=0, & \sum Xz=0, & \sum Xx=0, \\[9pt] \sum Y=0, & \sum Yz=0, & \sum Yx=0, & \sum Yy=0, \\[9pt] \sum Z=0, & \sum Zx=0, & \sum Zy=0, & \sum Zz=0. \end{array}\]

First, it follows from this, just as for four points in a plane, that if the system in space consists of only five points, the directions of the forces acting on them must be parallel to one another. Second, the conditions required for equilibrium when the distances between the points are taken to be fixed must be satisfied. Third, the center of any four of the five parallel forces must coincide with the point of application of the fifth force.

We may also observe that in a system of parallel forces, whether in a plane or in space, if each of two points of application is the center of the remaining forces, the same holds for any third point of application. The forces balance one another both when their points of application are rigidly connected and when they can move according to the law of affinity.

For --- to prove the proposition just for a plane system --- if the point of application \((x, y)\) of the force \((X, Y)\) is the center of the remaining forces, and the forces are taken to be parallel to the \(x\) axis, so that \(Y\), \(Y_1\), \(\ldots\) are zero, we have
\[x=\frac{X_1x_1+X_2x_2+\ldots}{X_1+X_2+\ldots}=\frac{-Xx+\sum Xx}{-X+\sum X}\]
hence
\[\EqKey{en-eq-2544-1}\left.\begin{aligned} &x\sum X=\sum Xx, \\ \text{and likewise }& \\ &y\sum X=\sum Xy. \end{aligned}\right\} \tag{1}\]

If the point of application \((x_1, y_1)\) of the force \(X_1\) is also the center of the remaining forces, we likewise have
\[\EqKey{en-eq-2545-2}x_1\sum X=\sum Xx\text{ and }y_1\sum X=\sum Xy. \tag{2}\]

\NFolio{MB3}{565}But from \Go{en-eq-2544-1}{(1)} and \Go{en-eq-2545-2}{(2)} it follows that
\[(x_1-x)\sum X=0,\quad (y_1-y)\sum X=0.\]

Since \(x_1-x\) and \(y_1-y\) cannot both be zero, we must have \(\sum X=0\), hence also \(\sum Xy=0\) and \(\sum Xx=0\), from which the rest follows at once.

Thus in place of the last two of the three conditions above for equilibrium at a system of five points remaining in an affine configuration in space (or at four points in a plane), we can use the single condition that each of two of the points be the center of the parallel forces acting on all the other points.

\SecKey{5-s25}§ 25. Finally, much as for a system of any number of points in a plane that remains affine to itself, we can state the following propositions when the system lies in space.

\emph{If such a system is in equilibrium, the sum of the products formed by multiplying each force, measured in one and the same arbitrary direction, by the distance of its point of application from one and the same arbitrary plane is zero. --- If for the same plane this sum is zero for any three directions of measurement that are not all parallel to one plane, then it is zero for any fourth direction as well. --- And if the same is true for three other planes that form a pyramid with the first, it is true for any fifth plane as well, and there is equilibrium. --- If the system contains an immovable plane, this condition need hold only for that plane for there to be equilibrium.}

We can add the following propositions.

If the system contains an immovable line or an immovable point, then in equilibrium the stated condition must hold for each of two planes that intersect in the line, or for each of three planes that meet at the point.

In a system of points that remains affine to itself and also contains an immovable plane, the points can move only in such a way that the paths they trace simultaneously are parallel to one another and proportional to their distances from the plane.

By moving all the points of a system along parallel segments in the same ratio as the distances of those points from a plane that remains \NFolio{MB3}{566}at rest, we can bring the system into congruence with any other system that is affine to it and has that plane in common with it.

By repeating the same operation for two planes, or for three planes that do not meet along one and the same straight line, even at infinity, or for four planes that do not have one and the same point in common, even at infinity, we can bring the given system into congruence with any other system affine to it which, in the first case, has the line of intersection of the two planes in common with the given system, or, in the second case, has the point of intersection of the three planes in common with it, but in the third case can have any position relative to the given system.

I leave the investigation of equilibrium for the still more remote relationship of collineation for another time. I note here only that the equations of condition for this relationship include all those we found for affinity --- for any two affine figures also stand in the relationship of collineation --- but the remaining equations of condition contain the squares and products of the second degree of the coordinates of the points of application.

\selectlanguage{english}\frenchspacing
\UnitStart{6}{No. 6}{6. Simple Proof of the Theorem in Statics Communicated by Mr. Schweins, Privy Court Councilor, in Vol … (1848)}
\Source{\emph{Crelle’s Journal}~36 (1848). \emph{Gesammelte Werke}~III (1886), pp.~567--570}
\PaperTitle{\NFolio{MB3}{567}Simple Proof of the Theorem in Statics Communicated by Mr. Schweins, Privy Court Councilor, in Vol. 32, No. 25 of This Journal.}
\Center{[Crelle's Journal, 1848, vol. 36, p. 89--90.]}
\SecKey{6-s1}\NFolio{MB3}{569}§ 1. Two forces \(p\), \(q\) that do not act in one plane can be transformed into a couple and a single force whose line of action does not lie in the plane of the couple. Call the single force \(t\), and let \(u\), \(v\) be the forces of the couple. Since \(p\), \(q\) are then to have the same effect as \(t\), \(u\), \(v\), the sum of the moments of \(p\), \(q\) about any axis must equal the sum of the moments of \(t\), \(u\), \(v\) about the same axis. Now let a plane drawn parallel to the plane of the couple \(u\), \(v\) meet the lines of action \(p\), \(q\), \(t\) at the points \(P\), \(Q\), \(T\), respectively, and take the straight line \(PQ\) as the axis. The moments of \(p\) and \(q\) are then each zero because \(PQ\) meets both \(p\) and \(q\). Further, a couple can be transferred at will in the plane in which it acts without changing its effect, and \(PQ\) is also parallel to the plane of the couple, since it is a straight line in a plane parallel to that plane. We can therefore take the forces \(u\), \(v\) of the couple to be parallel to \(PQ\). Then the moments of \(u\) and \(v\) about \(PQ\) are also each zero. The moment of \(t\) about \(PQ\) must therefore also be zero. Thus \(t\) must lie in one plane with \(PQ\), and \(T\) must therefore be a point of the straight line \(PQ\).

\emph{Thus if two forces \(p\), \(q\) that do not act in one plane are transformed into a couple \(u\), \(v\) and a single force \(t\), the points \(P\), \(Q\), \(T\) where any plane parallel to the plane of the couple \(u\), \(v\) meets \(p\), \(q\), \(t\) lie on a straight line.}

\SecKey{6-s2}§ 2. Among the infinitely many ways this transformation can be made, there is, as is well known, one in which the plane of the couple \(u\), \(v\) is normal to \(t\). Denote the position then occupied by \(t\) by \(\tau\) and, as in Mr. \Sp{Schweins}'s paper, call it the \Sp{principal line of rotation} of the system of forces \(p\), \(q\) \NFolio{MB3}{570}(and of any other system of forces that can be reduced to \(p\), \(q\)). For this particular case the preceding proposition reads as follows.

\emph{The points \(T\), \(P\), \(Q\) at which a plane normal to \(\tau\) meets the principal line of rotation \(\tau\) of a system of forces and the two forces \(p\), \(q\) to which that system can be reduced lie on a straight line. In other words, a straight line that meets the lines of action \(p\) and \(q\) and runs at right angles to the direction of \(\tau\) also meets the line of action \(\tau\).}

\SecKey{6-s3}§ 3. From here there is just one step left to Mr. Schweins's theorem. For the straight line that meets both \(p\) and \(q\) at right angles, and is consequently normal to any plane parallel to both \(p\) and \(q\), also runs at right angles to the direction of \(\tau\), because \(p\), \(q\), \(\tau\) are parallel to one and the same plane. Hence we conclude as follows.

\emph{If a system of forces has two forces that do not act in one plane as its resultants, then the straight line that meets the two forces at right angles also meets the principal line of rotation of the system at right angles.}

That \(p\), \(q\), and \(\tau\), or the direction of \(t\), are parallel to one and the same plane is immediately clear from the fact that \(p\), \(q\) and \(t\), \(u\), \(v\) must still have equal effects when the five forces are carried to one and the same point with their directions kept parallel. For then \(u\) and \(v\), being equal and directly opposite, cancel one another, so \(p\) and \(q\) must have the same effect as \(t\), and hence \(p\), \(q\), \(t\) must lie in one plane; hence, etc.

\selectlanguage{english}\frenchspacing
\UnitStart{7}{No. 7}{7. On a Proof of the Theorem of the Parallelogram of Forces (1850)}
\Source{\emph{Leipziger Sitzungsberichte math.-phys. Classe}~2 (1850). \emph{Gesammelte Werke}~III (1886), pp.~571--580}
\PaperTitle{\NFolio{MB3}{571}On a Proof of the Theorem of the Parallelogram of Forces.}
\Center{[Berichte über die Verhandlungen der Königl. Sächs. Gesellschaft der Wissenschaften, math.-phys. Klasse, 1850, vol. II, p. 10--15\Fn{Reprinted in Grunert's Archiv der Mathematik und Physik, 1851, part XVII, p. 475--480. Reprinted with a postscript (cf. below) in Crelle's Journal für die Mathematik, 1851, vol. 42, p. 179--184.}.]}
\NFolio{MB3}{573}Apart from the proofs of this theorem that have been recognized as inadequate, which people have tried to base on the composition of motions, the remaining proofs fall into two classes. To see the distinction, put the theorem in the form of a problem. Given two forces acting on a freely movable point --- let us call it \(D\) --- find a third which, applied at the same point, produces the same effect as the first two combined. One class of proofs of the familiar solution to this problem comprises all those in which every auxiliary force brought into consideration has the same point \(D\) as its point of application. In the other class of proofs, auxiliary forces are also made to act on other points that stand at fixed distances from \(D\) and from one another.

Calling in other points of application for the forces cannot detract from the rigor of the proof, for the principle of transfer of forces, which comes into play here, is as evident as any of the other axioms of statics and is indispensable in the further development of the subject. Yet proofs of the first class are usually preferred to those of the second, since the nature of the problem does not seem to call for those points of application other than \(D\). On the other hand, it is undeniable that on the whole the proofs of the second class are far more elementary in character than those of the first, which often use some fairly deep reasoning from higher analysis. Think only of the proofs of the theorem, admirable in their own right, given by French mathematicians, especially d'Alembert, Laplace, Poisson, and Pontécoulant\Fn{In his Théorie analytique du système du monde, vol. I, p. 4 ff.}. But I must confess frankly that, for so elementary a subject as the one before us, devices \NFolio{MB3}{574}borrowed from higher analysis seem to me even more foreign to the problem, and thus less admissible, than those auxiliary points of application.

In these circumstances I thought it might not be quite superfluous to publish a proof I found for the parallelogram of forces. It calls for neither extraneous auxiliary points nor methods foreign to elementary mathematics, rests directly on the nature of the parallelogram, and also differs from most other proofs of the theorem in that it gives the magnitude and the direction of the diagonal force simultaneously instead of in succession. I gave this proof already in my Textbook of Statics, published 13 years ago (part I, \Go{en-1.1-s80}{§ 80}\Fn{Cf. p. 109 of the present volume.}). But as I noticed later, it can be made considerably simpler and easier to follow than it was there. May it therefore be allowed to appear once more here, in what may be its simplest possible form.

For now I need only recall that all the lines and points that come into consideration below are to be understood as lying in one and the same plane.

\ShortRule
\SecKey{7-s1}§ 1. Let \(DB\) and \(AC\) (cf. \Go{en-fig-MB3_574.1}{Fig. 1}) be two straight segments with the same direction and the same length, and let \(A'\), \(B'\), \(C'\) be the perpendicular projections of the points \(A\), \(B\), \(C\) onto an arbitrary straight line through \(D\), which for brevity we will call \(x\). Then the segments \(DB'\) and \(A'C'\) of this straight line \(x\), being the perpendicular projections of \(DB\) and \(AC\) onto \(x\), also have the same direction (not opposite directions) and the same length, and consequently
\[DC'=DA'+A'C'=DA'+DB'\]
that is, if the two sides \(DA\), \(DB\) of a parallelogram issuing from the same vertex \(D\) and the diagonal \(DC\) issuing from that vertex are projected \NFolio{MB3}{575}perpendicularly onto an arbitrary straight line through \(D\), the sum of the projections of the two sides always equals the projection of the diagonal.

\Figs{\OneFig{MB3_574.1}{1}}
This relation holds, moreover, whatever the position of the straight line \(x\) through \(D\) relative to the parallelogram, as long as any two segments of \(x\) are taken with the same or different signs according as their directions, indicated by the order of the letters, are the same or opposite. For then we always have, with signs taken into account,
\[DB'=A'C'\text{ and }DC'=DA'+A'C'\]
whether \(A'\) lies between \(D\) and \(C'\), as in \Go{en-fig-MB3_574.1}{Fig. 1}, or not.

\SecKey{7-s2}§ 2. Let us also suppose that each of the two angles the diagonal makes with the two sides is in a rational ratio to a right angle, and write the two ratios as
\[\begin{aligned} ADC:180^{\circ}&=a:m, \\ CDB:180^{\circ}&=b:m, \end{aligned}\]
where \(a\), \(b\), and \(m\) are positive integers. Draw \(m\) straight lines through \(D\) making equal angles with one another, so that there are \(2m\) angles around \(D\), each equal to \(180^{\circ}:m\). Let \(DC\) fall on one of the \(m\) lines. Then \(DA\) and \(DB\) will also fall on such lines, \(DA\) on the \(a\)th line on one side of \(DC\) and \(DB\) on the \(b\)th line on the other. Finally, project each of the three segments \(DA\), \(DB\), \(DC\) perpendicularly onto each of the \(m\) lines and take all these projections, in magnitude and direction, as forces acting on the point \(D\). Thus three forces act along each of the \(m\) lines. For example, on the line \(x\) above, if \(x\) is one of these lines, the three forces are those represented by \(DA'\), \(DB'\), \(DC'\). Now by the preceding proposition (in \Go{en-7-s1}{§ 1}) we have
\[DA'+DB'=DC',\]
so of the three forces lying along any one of the \(m\) lines, the two expressed by the projections of \(DA\) and \(DB\) always have the same effect as the force expressed by the projection of \(DC\). Let us therefore denote by \(S(DA')\) the system of all the forces represented by the projections of \(DA\) onto the \(m\) lines, including \(DA\) itself, and interpret \(S(DB')\) and \(S(DC')\) in the same way. The systems \(S(DA')\) and \(S(DB')\) combined will then be equivalent \NFolio{MB3}{576}to the system \(S(DC')\). Or more briefly, if we call the resultants of these three systems, also to be applied at \(D\), \(\alpha\), \(\beta\), \(\gamma\), respectively, then \(\gamma\) will be the resultant of \(\alpha\) and \(\beta\).

\SecKey{7-s3}§ 3. As is well known, it is easy to show from the first principles of statics that if two or more forces acting on one point each change in magnitude in the same ratio while keeping their directions, their resultant also changes in magnitude in that ratio while its direction remains unchanged.

Now the three systems \(S(DA')\), \(S(DB')\), \(S(DC')\), considered as geometrical figures, are similar to one another. Each is formed by laying off a segment of a certain length from \(D\) on one of the \(m\) lines that meet at \(D\) at equal angles, then projecting the segment perpendicularly onto the other \(m-1\) lines. The system \(S(DB')\) is therefore obtained from the system of forces \(S(DA')\) by first leaving the directions of its forces unchanged and changing the magnitude of each in the ratio \(DA:DB\), then rotating the whole system about \(D\) to the left (in \Go{en-fig-MB3_574.1}{Fig. 1}) through an angle equal to \(ADB\). If we also suppose that the resultant \(\alpha\) of the system \(S(DA')\) is given in magnitude and direction, then by the proposition just cited we get the magnitude and direction of the resultant \(\beta\) of the system \(S(DB')\) by changing the magnitude of \(\alpha\) in the ratio \(DA:DB\) and rotating the direction of \(\alpha\) about \(D\) to the left through an angle equal to \(ADB\). Likewise, the magnitude of \(\gamma\) will be \(\alpha\cdot DC:DA\), and we find the direction of \(\gamma\) by making the angle that \(\gamma\) makes with \(\alpha\) equal to the angle that \(DC\) makes with \(DA\), on the left of \(\alpha\).

In general, then, the magnitudes of the forces \(\alpha\), \(\beta\), \(\gamma\) are in the same ratio as the lengths \(DA\), \(DB\), \(DC\), and the relative positions of the directions of the first three are the same as those of the last three. So if the forces \(\alpha\), \(\beta\), \(\gamma\) are represented in magnitude and direction by the lines \(DA_1\), \(DB_1\), \(DC_1\), the figure \(DA_1C_1B_1\) is similar to the figure \(DACB\) and is thus also a parallelogram, in which the angles of the diagonal \(DC_1\) with the sides are in rational ratios to a right angle.

Now \(\gamma\) was the resultant of \(\alpha\) and \(\beta\), and we accordingly conclude as follows. To find the resultant of two forces acting on a point \(D\) and represented in magnitude and direction by the lines \(DA_1\) and \(DB_1\), \NFolio{MB3}{577}complete the angle \(A_1DB_1\) to a parallelogram. Its diagonal \(DC_1\) then expresses the magnitude and direction of the required resultant --- provided that the ratios of the angles \(A_1DC_1\) and \(C_1DB_1\) to a right angle are rational. --- But the same construction must also hold for irrational angle ratios, since by taking \(m\) large enough we can find rational ratios as close as we like to the irrational ones. A more rigorous proof in this case by deductio ad absurdum\Qm{7}\Qt{7}{``reduction to absurdity''} would hardly be in place here.

\ShortRule
\SecKey{7-s4}§ 4. \Sp{Additions}. \emph{a}) The directions of \(\alpha\), \(\beta\), \(\gamma\) make the same angles with one another as the directions of \(DA\), \(DB\), \(DC\), and indeed the directions themselves are identical. For the projections of \(DA\) onto two of the \(m\) lines that lie on opposite sides of \(DA\) and make equal angles with \(DA\) are obviously equal, so the resultant of these two projections has \(DA\) itself for its direction. And since the system \(S(DA')\) is made up of \(DA\) and such pairs of projections, the direction of the resultant \(\alpha\) of this system is also \(DA\). In the same way we see that \(DB\) and \(DC\) are the directions of \(\beta\) and \(\gamma\).

\emph{b}) Since the angle \(DA'A\) is a right angle, \(A'\) is a point on the circle drawn with \(DA\) as its diameter. Likewise, the projection of \(B\) (or \(C\)) onto an arbitrary straight line through \(D\) is the intersection of that line with a circle whose diameter is \(DB\) (or \(DC\)). Suppose, then, that circles are drawn with the sides \(DA\), \(DB\) and the diagonal \(DC\) of a parallelogram \(DACB\) as their three diameters. Whenever a straight line through \(D\) meets these three circles again at \(A'\), \(B'\), \(C'\), respectively, \(DC'\) equals the sum of \(DA'\) and \(DB'\). Conversely, if we draw an arbitrary straight line through one intersection \(D\) of two intersecting circles so that the line meets the circles again at \(A'\) and \(B'\), and choose a fourth point \(C'\) on the line so that
\[DC'=DA'+DB'\]
then the locus of \(C'\) is a third circle through \(D\) whose size and position are such that its diameter \(DC\) is the \NFolio{MB3}{578}diagonal of a parallelogram with the diameters \(DA\) and \(DB\) of the first two circles as adjacent sides.

Accordingly, for any three chords of the three circles issuing from \(D\) and lying on the same straight line, the chord of the third circle is always composed of the chords of the first two. Thus we can say that the third circle is composed of the first two. Just as two circles, so three or more circles through one and the same point \(D\) can be composed into a new one. In the language of statics, the diameter of the new circle issuing from \(D\) is the resultant of the diameters of the given circles issuing from \(D\).

I only add that what has been said about the composition of circles applies just as well to the composition of two or more spherical surfaces through one and the same point (cf. my Textbook of Statics, part I, \Go{en-1.1-s79}{§ 79}).

\ShortRule
\Head{\HeadMark{7-h2585}{Postscript to the Preceding Paper}Postscript to the Preceding Paper.}
\Center{[Crelle's Journal für die Mathematik, 1851, vol. 42, p. 184--186.]}
\SecKey{7-s5}§ 5. Above, as in my Textbook of Statics, the theorem of the parallelogram of forces was proved rigorously only for the case in which the angles that the resultant of two forces makes with those forces are \Sp{rational}, that is, commensurable with a right angle. If they are irrational, the preceding proof can be supplemented, for example, as follows.

Let \(ADBC\) (cf. \Go{en-fig-MB3_578.2}{Fig. 2}) again be the parallelogram of forces, and first suppose each of the angles \(ADC\) and \(CDB\) is individually \Sp{irrational}, but their sum \(ADB\) is \Sp{rational}. Suppose then that the direction of the resultant of \(DA\) and \(DB\) were other than \(DC\) and lay, like \(DE\), inside the angle \(ADC\). It would meet \(BC\) at a point \(E\) on the continuation of that line beyond \(C\). Choose a point \(F\) on this line between \(C\) \NFolio{MB3}{579}and \(E\) so that the angle \(ADF\), and hence \(FDB\) also, is rational, as can always be done. Let a line through \(F\) parallel to \(BD\) meet \(DA\) at \(G\). Then by what has been proved, \(DF\) is the resultant of \(DB\) and \(DG\), that is, of \(DB\), \(DA\), and \(AG\), or of a force directed along \(DE\) and a force directed along \(DA\) equal to \(AG\). But this is impossible, because the direction of the resultant of two forces always lies \Sp{inside} the angle they form. We can likewise see that the direction of the resultant of \(DA\) and \(DB\) cannot lie inside the angle \(CDB\) either. Hence \(DC\) itself is its direction.

\Figs{\OneFig{MB3_578.2}{2}}
Now suppose, secondly, that the sum \(ADB\) of the angles \(ADC\) and \(CDB\) is irrational. If the forces \(DA\) and \(DB\) are equal, and the parallelogram is therefore a rhombus, it needs no proof here that its diagonal \(DC\) has the direction of the resultant. But if the forces are unequal, say \(DB\) (cf. \Go{en-fig-MB3_579.3}{Fig. 3}) is the greater, and \(DE\), which lies inside the angle \(ADC\), were the direction of the resultant, draw a circle with center \(A\) and radius \(AC\). On the arc of this circle inside the angle \(CDE\) choose a point \(G\), as can always be done, so that the angle \(DAG\) is rational. Complete this angle to the parallelogram \(DAGF\), and the angle \(ADF\) is then rational as well. Then by what precedes, \(DG\) is the direction of the resultant of the forces \(DA\) and \(DF\). But we can readily use the proposition already mentioned, that the resultant of two forces lies inside the angle between the forces, to see what follows. The two forces \(DB\) and \(DF\) are equal by construction, and the first makes a larger angle with the smaller force \(DA\) than the second makes. Thus, with that same force \(DA\), the resultant of \(DB\) and \(DA\) must make the larger angle and the resultant \(DG\) of \(DF\) and \(DA\) the smaller one. Hence \(DE\) cannot be the direction of the resultant of \(DA\) and \(DB\). And since, as similar reasoning \NFolio{MB3}{580}shows, this direction cannot lie inside the angle \(CDB\) either, it must be \(DC\) itself.

\Figs{\OneFig{MB3_579.3}{3}}
\Figs{\OneFig{MB3_579.4}{4}}
Once we have proved that the resultant always has the direction of the diagonal, it follows at once and very easily that the same diagonal also represents the magnitude of the resultant in every case. Indeed, let the resultant be expressed in direction and magnitude by \(DC'\), where \(C'\) denotes a point lying in the direction from \(D\) to \(C\). Choose an arbitrary point \(H\) on the line \(BC\) (cf. \Go{en-fig-MB3_579.4}{Fig. 4} on p. 579), draw through it a line parallel to \(BD\) that meets \(DA\) at \(J\), and lay off on \(DA\) the segment \(DK\) equal to \(AJ\) and with the same direction. Then by what has been proved, \(DH\) is the direction of the resultant of \(DJ\) and \(DB\), that is, of \(DK\), \(DA\), and \(DB\), or of \(DK\) and \(DC'\). This is possible only if \(C'\) coincides with \(C\). For suppose that \(C'\) differed from \(C\), and let a line through \(C'\) parallel to \(DA\) meet \(KH\) at \(H'\). By construction \(KH\) is parallel to \(DC\), so \(DKH'C'\) is a parallelogram. The direction of the resultant of \(DK\) and \(DC'\) would then be \(DH'\) and not \(DH\). Hence \(DC\) also expresses the magnitude of the resultant of \(DA\) and \(DB\).

\ShortRule
\Center{Printed by Breitkopf \& Härtel in Leipzig.}

\Volume{IV}{1}
\DefFig{MB4_019.1}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (15.944,15.389)--(43.394,9.358);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (28.005,24.817)--(55.456,18.786);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (28.421,43.949)--(55.872,37.918);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (8.734,61.695)--(36.185,55.664);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (15.944,15.389)--(28.005,24.817);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (28.005,24.817)--(28.421,43.949);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (28.421,43.949)--(8.734,61.695);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (8.734,61.695)--(15.944,15.389);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.38pt] (15.944,15.389)--(28.421,43.949);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (43.394,9.358)--(55.456,18.786);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (55.456,18.786)--(55.872,37.918);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (55.872,37.918)--(36.185,55.664);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (36.185,55.664)--(43.394,9.358);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (43.394,9.358)--(55.872,37.918);\endgroup
\node at (14.696,12.062) {\color[HTML]{00586F}\footnotesize $A$};
\node at (31.194,27.312) {\color[HTML]{00586F}\footnotesize $B$};
\node at (29.808,46.999) {\color[HTML]{00586F}\footnotesize $C$};
\node at (7.348,64.884) {\color[HTML]{00586F}\footnotesize $D$};
\node at (42.701,6.239) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (59.199,18.439) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (59.615,39.097) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (37.294,58.783) {\color[HTML]{B25813}\footnotesize $D'$};}
\DefFig{MB4_020.2}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (42.261,12.762)--(59.835,33.683);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (59.835,33.683)--(53.350,67.994);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (53.350,67.994)--(15.900,86.405);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (15.900,86.405)--(42.261,12.762);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (42.261,12.762)--(53.350,67.994);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (83.686,53.350)--(89.544,60.323);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (89.544,60.323)--(87.382,71.760);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (87.382,71.760)--(74.899,77.897);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (74.899,77.897)--(83.686,53.350);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.38pt] (83.686,53.350)--(87.382,71.760);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (81.175,36.612)--(75.317,29.639);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (75.317,29.639)--(77.479,18.202);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (77.479,18.202)--(89.962,12.065);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (89.962,12.065)--(81.175,36.612);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.38pt] (81.175,36.612)--(77.479,18.202);\endgroup
\node at (41.006,7.741) {\footnotesize $A$};
\node at (63.810,32.637) {\footnotesize $B$};
\node at (55.232,71.970) {\footnotesize $C$};
\node at (13.180,91.008) {\footnotesize $D$};
\node at (83.267,49.165) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (93.728,59.626) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (90.590,74.062) {\color[HTML]{00586F}\footnotesize $C'$};
\node at (74.480,80.966) {\color[HTML]{00586F}\footnotesize $D'$};
\node at (81.384,40.378) {\color[HTML]{B25813}\footnotesize $A_1$};
\node at (71.133,29.499) {\color[HTML]{B25813}\footnotesize $B_1$};
\node at (73.434,15.482) {\color[HTML]{B25813}\footnotesize $C_1$};
\node at (89.125,8.159) {\color[HTML]{B25813}\footnotesize $D_1$};}
\DefFig{MB4_021.3_und_3*}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (17.965,52.985)--(14.895,75.498);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (14.895,75.498)--(18.647,91.644);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (18.647,91.644)--(45.481,102.901);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (17.965,52.985)--(45.481,102.901);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.32pt,dash pattern=on 2.25pt off 1.50pt] (14.895,75.498)--(41.729,86.755);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.32pt,dash pattern=on 2.25pt off 1.50pt] (41.729,86.755)--(45.481,102.901);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (66.630,51.621)--(63.560,74.134);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (64.714,51.360)--(68.545,51.882);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (61.644,73.873)--(65.475,74.395);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (88.233,48.437)--(91.985,64.583);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (86.461,48.849)--(90.005,48.025);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (90.213,64.995)--(93.757,64.171);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (75.953,67.084)--(102.787,78.341);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (75.118,69.077)--(76.789,65.092);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (101.951,80.333)--(103.623,76.349);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (27.061,11.598)--(44.117,40.933);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (44.117,40.933)--(71.633,11.825);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (27.061,11.598)--(71.633,11.825);\endgroup
\node at (16.146,48.437) {\footnotesize $O$};
\node at (10.006,74.361) {\footnotesize $P$};
\node at (14.554,93.918) {\footnotesize $Q$};
\node at (46.391,108.017) {\footnotesize $R$};
\node at (46.618,86.414) {\footnotesize $Q'$};
\node at (66.402,47.073) {\color[HTML]{00586F}\footnotesize $A$};
\node at (62.536,78.682) {\color[HTML]{00586F}\footnotesize $B$};
\node at (86.641,43.889) {\color[HTML]{00586F}\footnotesize $C$};
\node at (93.463,68.904) {\color[HTML]{00586F}\footnotesize $D$};
\node at (71.633,65.038) {\color[HTML]{00586F}\footnotesize $E$};
\node at (107.108,80.501) {\color[HTML]{00586F}\footnotesize $F$};
\node at (26.379,7.050) {\color[HTML]{B25813}\footnotesize $A$};
\node at (67.994,7.277) {\color[HTML]{B25813}\footnotesize $B$};
\node at (23.195,15.918) {\color[HTML]{00586F}\footnotesize $C$};
\node at (39.114,42.297) {\color[HTML]{00586F}\footnotesize $D$};
\node at (49.347,42.525) {\color[HTML]{00586F}\footnotesize $E$};
\node at (75.498,15.691) {\color[HTML]{00586F}\footnotesize $F$};}
\DefFig{MB4_022.4}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (9.463,13.535)--(44.320,43.960);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (9.463,13.535)--(39.648,25.394);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (9.463,13.535)--(42.283,13.296);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (39.648,25.394)--(23.957,5.390);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (39.648,25.394)--(44.320,43.960);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (51.926,20.483)--(76.121,20.306);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (51.926,20.483)--(66.860,39.521);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (51.926,20.483)--(58.297,45.806);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (61.463,32.641) .. controls (62.696,31.673) and (63.781,30.517) .. (64.667,29.224) .. controls (65.554,27.932) and (66.243,26.504) .. (66.701,25.005) .. controls (67.160,23.506) and (67.389,21.937) .. (67.377,20.370);\endgroup
\node at (6.828,13.895) {\footnotesize $A$};
\node at (42.164,25.154) {\footnotesize $B$};
\node at (31.503,10.780) {\footnotesize $C$};
\node at (44.200,46.595) {\footnotesize $D$};
\node at (44.679,13.176) {\footnotesize $E$};
\node at (22.639,3.114) {\footnotesize $F$};
\node at (72.588,18.207) {\color[HTML]{00586F}\footnotesize $a$};
\node at (62.047,37.492) {\color[HTML]{00586F}\footnotesize $b$};
\node at (68.156,28.628) {\color[HTML]{00586F}\footnotesize $\varepsilon$};
\node at (53.782,38.570) {\color[HTML]{B25813}\footnotesize $c$};}
\DefFig{MB4_023.5}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (11.088,6.593)--(64.128,7.044);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (11.088,6.593)--(39.117,42.117);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (33.310,15.895)--(71.432,30.824);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (26.071,6.720)--(33.310,15.895);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (52.591,6.945)--(71.432,30.824);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (18.327,15.768)--(59.830,16.121);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (29.929,30.471)--(71.432,30.824);\endgroup
\node at (31.765,19.029) {\footnotesize $A$};
\node at (74.319,34.013) {\footnotesize $B$};
\node at (62.931,15.433) {\footnotesize $C$};
\node at (25.322,3.446) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (51.244,3.446) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (66.527,7.192) {\color[HTML]{00586F}\footnotesize $a$};
\node at (14.834,16.782) {\color[HTML]{B25813}\footnotesize $A''$};
\node at (26.671,32.065) {\color[HTML]{B25813}\footnotesize $B''$};
\node at (40.306,45.250) {\color[HTML]{B25813}\footnotesize $b$};}
\DefFig{MB4_024.6}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (20.128,5.032) .. controls (21.031,7.419) and (22.345,9.425) .. (23.805,11.225) .. controls (28.515,17.031) and (35.869,21.031) .. (43.933,22.063) .. controls (51.997,23.096) and (62.900,21.354) .. (71.028,18.580) .. controls (73.386,17.775) and (75.480,16.386) .. (77.802,14.709);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (23.805,11.225)--(43.933,22.063);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (43.933,22.063)--(71.028,18.580);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (12.967,31.353) .. controls (13.870,33.740) and (15.184,35.746) .. (16.644,37.546) .. controls (21.354,43.352) and (28.708,47.352) .. (36.772,48.384) .. controls (44.836,49.417) and (55.739,47.675) .. (63.867,44.901) .. controls (66.225,44.096) and (68.319,42.707) .. (70.641,41.030);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (16.644,37.546)--(36.772,48.384);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (36.772,48.384)--(63.867,44.901);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (23.805,11.225)--(16.644,37.546);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (43.933,22.063)--(36.772,48.384);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (71.028,18.580)--(63.867,44.901);\endgroup
\node at (27.095,6.967) {\color[HTML]{00586F}\footnotesize $A_0$};
\node at (45.288,17.805) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (71.803,13.548) {\color[HTML]{00586F}\footnotesize $A_2$};
\node at (12.967,42.772) {\color[HTML]{B25813}\footnotesize $B_0$};
\node at (35.030,52.642) {\color[HTML]{B25813}\footnotesize $B_1$};
\node at (65.609,49.159) {\color[HTML]{B25813}\footnotesize $B_2$};}
\DefFig{MB4_024.7}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (13.275,26.214) .. controls (15.627,26.998) and (18.162,28.127) .. (20.459,28.356) .. controls (23.259,28.636) and (27.432,28.356) .. (30.793,27.600) .. controls (34.154,26.844) and (37.780,25.696) .. (41.421,24.071) .. controls (43.205,23.275) and (44.978,22.349) .. (46.546,21.341);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (8.066,45.202) .. controls (9.354,47.107) and (11.450,48.716) .. (13.149,50.117) .. controls (17.294,53.534) and (22.139,56.811) .. (28.020,59.443) .. controls (33.902,62.076) and (41.925,64.260) .. (48.815,65.325) .. controls (50.606,65.601) and (52.428,65.647) .. (54.276,65.703);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (61.502,23.525) .. controls (63.238,22.293) and (65.036,20.859) .. (66.753,19.870) .. controls (70.842,17.518) and (76.471,14.969) .. (81.792,13.569) .. controls (87.114,12.169) and (91.216,11.833) .. (95.025,11.721) .. controls (96.854,11.667) and (98.694,11.483) .. (100.486,11.595);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (55.116,40.833) .. controls (56.517,40.889) and (58.085,41.435) .. (59.443,41.631) .. controls (64.877,42.415) and (71.178,43.424) .. (79.020,45.412) .. controls (86.861,47.401) and (95.361,50.397) .. (102.419,52.974) .. controls (104.607,53.773) and (106.592,55.116) .. (108.552,56.461);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (20.459,28.356)--(13.149,50.117);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (30.793,27.600)--(28.020,59.443);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (41.421,24.071)--(48.815,65.325);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (66.753,19.870)--(59.443,41.631);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (81.792,13.569)--(79.020,45.412);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (95.025,11.721)--(102.419,52.974);\endgroup
\node at (21.341,23.525) {\color[HTML]{00586F}\footnotesize $A_0$};
\node at (30.415,22.853) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (41.169,18.820) {\color[HTML]{00586F}\footnotesize $A_2$};
\node at (9.578,55.116) {\color[HTML]{00586F}\footnotesize $B_0$};
\node at (28.062,63.854) {\color[HTML]{00586F}\footnotesize $B_1$};
\node at (49.571,69.232) {\color[HTML]{00586F}\footnotesize $B_2$};
\node at (64.526,15.291) {\color[HTML]{B25813}\footnotesize $C_0$};
\node at (81.498,9.578) {\color[HTML]{B25813}\footnotesize $C_1$};
\node at (94.437,7.394) {\color[HTML]{B25813}\footnotesize $C_2$};
\node at (59.821,45.706) {\color[HTML]{B25813}\footnotesize $D_0$};
\node at (78.810,49.403) {\color[HTML]{B25813}\footnotesize $D_1$};
\node at (101.495,59.149) {\color[HTML]{B25813}\footnotesize $D_2$};}
\DefFig{MB4_025.8}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (41.333,9.871)--(47.926,28.323);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (68.749,9.941)--(75.342,28.393);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (27.451,5.860)--(27.695,33.799);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (68.749,9.941)--(68.993,37.880);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (17.336,6.871)--(8.406,33.625);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (68.749,9.941)--(59.820,36.694);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (68.749,9.941)--(41.333,9.871);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (47.926,28.323)--(75.342,28.393);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (41.333,9.871)--(27.451,5.860);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (75.342,28.393)--(68.993,37.880);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (47.926,28.323)--(34.043,24.312);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (34.043,24.312)--(27.695,33.799);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (34.043,24.312)--(27.451,5.860);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (4.290,13.185) .. controls (8.022,10.185) and (12.959,7.939) .. (17.336,6.871) .. controls (20.196,6.174) and (23.684,5.686) .. (27.451,5.860) .. controls (31.218,6.034) and (35.962,7.150) .. (41.333,9.871) .. controls (43.052,10.742) and (44.682,11.859) .. (46.356,13.185);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (56.297,34.532) .. controls (57.448,35.369) and (58.630,36.218) .. (59.820,36.694) .. controls (63.657,38.229) and (66.203,38.787) .. (68.993,37.880) .. controls (71.784,36.973) and (74.853,33.625) .. (75.342,28.393) .. controls (75.474,26.980) and (75.656,25.637) .. (75.656,24.277);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (3.976,32.753) .. controls (5.406,33.102) and (6.933,33.441) .. (8.406,33.625) .. controls (15.103,34.462) and (21.138,34.532) .. (27.695,33.799) .. controls (34.253,33.067) and (42.066,30.834) .. (47.926,28.323) .. controls (49.039,27.846) and (50.158,27.346) .. (51.274,26.788);\endgroup
\node at (42.589,6.906) {\color[HTML]{00586F}\footnotesize $A_0$};
\node at (27.625,3.139) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (17.475,4.081) {\color[HTML]{00586F}\footnotesize $A_2$};
\node at (78.690,28.776) {\color[HTML]{00586F}\footnotesize $B_0$};
\node at (69.482,40.810) {\color[HTML]{00586F}\footnotesize $B_1$};
\node at (58.076,39.450) {\color[HTML]{00586F}\footnotesize $B_2$};
\node at (49.181,31.602) {\color[HTML]{B25813}\footnotesize $P_0$};
\node at (28.044,36.520) {\color[HTML]{B25813}\footnotesize $P_1$};
\node at (7.743,36.101) {\color[HTML]{B25813}\footnotesize $P_2$};
\node at (36.311,22.393) {\color[HTML]{B25813}\footnotesize $X$};
\node at (68.121,7.534) {\footnotesize $F$};}
\DefFig{MB4_027.9}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (22.541,24.545)--(30.692,41.803);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (30.692,41.803)--(21.448,70.446);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (84.700,9.107)--(92.851,26.366);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (84.517,46.266)--(75.273,74.909);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (45.583,21.949)--(41.803,41.348);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (41.803,41.348)--(57.058,72.404);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (84.700,9.107)--(80.920,28.506);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (84.517,46.266)--(99.772,77.323);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (11.111,18.397) .. controls (14.754,20.765) and (18.689,23.092) .. (22.541,24.545) .. controls (29.948,27.338) and (39.026,25.349) .. (45.583,21.949) .. controls (48.599,20.385) and (51.305,18.215) .. (53.916,15.483);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (19.308,45.355) .. controls (22.829,43.959) and (27.003,42.458) .. (30.692,41.803) .. controls (34.457,41.135) and (37.917,41.166) .. (41.803,41.348) .. controls (44.912,41.494) and (47.966,41.894) .. (51.002,42.623);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (14.572,67.031) .. controls (16.758,68.185) and (19.151,69.738) .. (21.448,70.446) .. controls (31.891,73.664) and (45.036,74.712) .. (57.058,72.404) .. controls (58.381,72.151) and (59.867,71.888) .. (61.202,71.585);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (71.767,36.248) .. controls (74.378,33.273) and (77.860,30.012) .. (80.920,28.506) .. controls (84.745,26.624) and (88.783,25.577) .. (92.851,26.366) .. controls (96.227,27.021) and (100.122,29.265) .. (103.097,31.694);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (69.581,68.853) .. controls (71.342,71.160) and (73.379,73.262) .. (75.273,74.909) .. controls (83.166,81.770) and (91.758,82.483) .. (99.772,77.323) .. controls (101.375,76.290) and (102.793,75.106) .. (104.372,73.771);\endgroup
\node at (22.222,19.308) {\color[HTML]{00586F}\footnotesize $A_0$};
\node at (44.627,16.393) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (94.536,32.423) {\color[HTML]{00586F}\footnotesize $B_0$};
\node at (81.967,33.880) {\color[HTML]{00586F}\footnotesize $B_1$};
\node at (72.860,80.874) {\color[HTML]{00586F}\footnotesize $C_0$};
\node at (101.822,81.603) {\color[HTML]{00586F}\footnotesize $C_1$};
\node at (24.044,38.434) {\color[HTML]{B25813}\footnotesize $P_0$};
\node at (47.905,36.976) {\color[HTML]{B25813}\footnotesize $P_1$};
\node at (20.583,75.774) {\color[HTML]{B25813}\footnotesize $Q_0$};
\node at (59.563,77.049) {\color[HTML]{B25813}\footnotesize $Q_1$};
\node at (83.971,4.554) {\footnotesize $F$};
\node at (84.517,41.348) {\footnotesize $G$};}
\DefFig{MB4_036.10}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (66.528,35.200) .. controls (66.528,20.256) and (54.413,8.142) .. (39.469,8.142) .. controls (24.525,8.142) and (12.410,20.256) .. (12.410,35.200) .. controls (12.410,50.144) and (24.525,62.259) .. (39.469,62.259) .. controls (54.413,62.259) and (66.528,50.144) .. (66.528,35.200);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (12.411,35.304)--(66.527,35.096);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (39.573,62.259)--(39.365,8.142);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (39.469,35.200)--(62.446,49.491);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (62.391,35.112)--(62.446,49.491);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (39.524,49.579)--(62.446,49.491);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (39.469,35.200)--(32.638,46.183);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (32.596,35.227)--(32.638,46.183);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (39.511,46.157)--(32.638,46.183);\endgroup
\node at (8.624,35.319) {\footnotesize $N$};
\node at (70.486,35.081) {\footnotesize $M$};
\node at (39.586,65.701) {\footnotesize $R$};
\node at (39.352,4.699) {\footnotesize $S$};
\node at (42.383,32.091) {\footnotesize $O$};
\node at (66.066,50.854) {\color[HTML]{00586F}\footnotesize $P$};
\node at (62.378,31.842) {\color[HTML]{00586F}\footnotesize $A$};
\node at (36.255,49.936) {\color[HTML]{00586F}\footnotesize $B$};
\node at (29.195,46.196) {\color[HTML]{B25813}\footnotesize $H$};
\node at (31.895,31.959) {\color[HTML]{B25813}\footnotesize $F$};
\node at (42.609,45.973) {\color[HTML]{B25813}\footnotesize $G$};}
\DefFig{MB4_041.11}{%
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.36pt,dash pattern=on 2.25pt off 1.50pt] (5.564,50.700)--(15.692,65.514);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.36pt,dash pattern=on 2.25pt off 1.50pt] (21.964,51.359)--(15.692,65.514);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (11.836,36.546)--(5.564,50.700);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (11.836,36.546)--(21.964,51.359);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (15.692,65.514)--(7.980,7.578);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.47pt] (8.875,7.458)--(7.085,7.697);\endgroup
\node at (9.152,35.997) {\footnotesize $A$};
\node at (3.661,51.738) {\color[HTML]{00586F}\footnotesize $B$};
\node at (23.672,50.395) {\color[HTML]{00586F}\footnotesize $C$};
\node at (15.619,67.600) {\color[HTML]{B25813}\footnotesize $D$};
\node at (7.199,4.149) {\color[HTML]{B25813}\footnotesize $E$};}
\DefFig{MB4_043.12}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (8.374,7.813)--(40.001,21.050);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (40.001,21.050)--(75.492,3.995);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (40.001,21.050)--(53.205,26.577);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (26.796,15.524)--(42.693,7.884);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (42.693,7.884)--(55.898,13.411);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (40.001,21.050)--(42.693,7.884);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (53.205,26.577)--(55.898,13.411);\endgroup
\node at (5.540,7.601) {\color[HTML]{00586F}\footnotesize $M$};
\node at (24.992,17.649) {\color[HTML]{00586F}\footnotesize $A$};
\node at (39.292,23.704) {\color[HTML]{00586F}\footnotesize $B$};
\node at (58.745,15.717) {\color[HTML]{00586F}\footnotesize $C$};
\node at (78.326,3.092) {\color[HTML]{00586F}\footnotesize $N$};
\node at (42.384,4.638) {\color[HTML]{B25813}\footnotesize $E$};
\node at (53.463,29.115) {\color[HTML]{B25813}\footnotesize $D$};}
\DefFig{MB4_044.13}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (8.218,77.652)--(14.321,85.259);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (14.321,85.259)--(24.602,90.429);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (24.602,90.429)--(37.813,92.548);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (37.813,92.548)--(54.127,89.092);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (54.127,89.092)--(71.435,77.672);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (71.435,77.672)--(76.142,71.111);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (14.321,85.259)--(27.532,87.378);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (24.602,90.429)--(27.532,87.378);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (24.602,90.429)--(40.916,86.973);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (37.813,92.548)--(40.916,86.973);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (37.813,92.548)--(55.121,81.128);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (54.127,89.092)--(55.121,81.128);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (8.917,51.826)--(47.566,71.260);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (8.917,51.826)--(58.579,59.790);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (8.917,51.826)--(70.244,38.835);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (8.917,51.826)--(73.980,8.896);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (47.566,71.260)--(58.579,59.790);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (58.579,59.790)--(70.244,38.835);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (70.244,38.835)--(73.980,8.896);\endgroup
\node at (10.631,88.110) {\color[HTML]{00586F}\footnotesize $A_0$};
\node at (23.428,94.286) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (36.975,96.070) {\color[HTML]{00586F}\footnotesize $A_2$};
\node at (54.127,92.782) {\color[HTML]{00586F}\footnotesize $A_3$};
\node at (73.615,81.026) {\color[HTML]{00586F}\footnotesize $A_4$};
\node at (29.041,83.856) {\color[HTML]{B25813}\footnotesize $B_1$};
\node at (41.252,83.451) {\color[HTML]{B25813}\footnotesize $B_2$};
\node at (55.457,77.606) {\color[HTML]{B25813}\footnotesize $B_3$};
\node at (5.563,51.826) {\footnotesize $O$};
\node at (48.237,74.782) {\color[HTML]{00586F}\footnotesize $H_0$};
\node at (62.772,60.964) {\color[HTML]{00586F}\footnotesize $H_1$};
\node at (74.437,39.003) {\color[HTML]{00586F}\footnotesize $H_2$};
\node at (75.657,5.038) {\color[HTML]{00586F}\footnotesize $H_3$};}
\DefFig{MB4_047.10}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (66.434,35.280) .. controls (66.434,19.954) and (54.010,7.530) .. (38.685,7.530) .. controls (23.359,7.530) and (10.935,19.954) .. (10.935,35.280) .. controls (10.935,50.605) and (23.359,63.029) .. (38.685,63.029) .. controls (54.010,63.029) and (66.434,50.605) .. (66.434,35.280);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (10.936,35.464)--(66.434,35.095);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (38.869,63.029)--(38.501,7.530);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (38.685,35.280)--(62.289,49.869);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (62.191,35.124)--(62.289,49.869);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (38.782,50.025)--(62.289,49.869);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (38.685,35.280)--(31.711,46.563);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (31.636,35.326)--(31.711,46.563);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (38.759,46.516)--(31.711,46.563);\endgroup
\node at (7.074,35.489) {\footnotesize $N$};
\node at (70.471,35.069) {\footnotesize $M$};
\node at (38.892,66.539) {\footnotesize $R$};
\node at (38.477,4.020) {\footnotesize $S$};
\node at (41.647,32.100) {\footnotesize $O$};
\node at (65.984,51.249) {\color[HTML]{00586F}\footnotesize $P$};
\node at (62.169,31.789) {\color[HTML]{00586F}\footnotesize $A$};
\node at (35.450,50.398) {\color[HTML]{00586F}\footnotesize $B$};
\node at (28.200,46.586) {\color[HTML]{B25813}\footnotesize $H$};
\node at (30.912,31.996) {\color[HTML]{B25813}\footnotesize $F$};
\node at (41.917,46.319) {\color[HTML]{B25813}\footnotesize $G$};}
\DefFig{MB4_047.13}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (8.164,77.479)--(14.045,85.080);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (14.045,85.080)--(24.380,90.281);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (24.380,90.281)--(37.724,92.451);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (37.724,92.451)--(54.106,89.016);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (54.106,89.016)--(71.444,77.561);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (71.444,77.561)--(76.313,71.147);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (14.045,85.080)--(27.389,87.249);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (24.380,90.281)--(27.389,87.249);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (24.380,90.281)--(40.762,86.846);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (37.724,92.451)--(40.762,86.846);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (37.724,92.451)--(55.062,80.996);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (54.106,89.016)--(55.062,80.996);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (8.851,51.625)--(47.595,71.125);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (8.851,51.625)--(58.873,59.758);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (8.851,51.625)--(70.264,38.747);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (8.851,51.625)--(73.847,8.682);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (47.595,71.125)--(58.873,59.758);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (58.873,59.758)--(70.264,38.747);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (70.264,38.747)--(73.847,8.682);\endgroup
\node at (10.380,87.912) {\color[HTML]{00586F}\footnotesize $A_0$};
\node at (23.214,94.114) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (36.891,95.950) {\color[HTML]{00586F}\footnotesize $A_2$};
\node at (54.106,92.681) {\color[HTML]{00586F}\footnotesize $A_3$};
\node at (73.610,80.893) {\color[HTML]{00586F}\footnotesize $A_4$};
\node at (28.889,83.750) {\color[HTML]{B25813}\footnotesize $B_1$};
\node at (41.095,83.347) {\color[HTML]{B25813}\footnotesize $B_2$};
\node at (55.395,77.497) {\color[HTML]{B25813}\footnotesize $B_3$};
\node at (5.518,51.625) {\footnotesize $O$};
\node at (48.261,74.624) {\color[HTML]{00586F}\footnotesize $H_0$};
\node at (63.039,60.924) {\color[HTML]{00586F}\footnotesize $H_1$};
\node at (74.429,38.914) {\color[HTML]{00586F}\footnotesize $H_2$};
\node at (75.513,4.850) {\color[HTML]{00586F}\footnotesize $H_3$};}
\DefFig{MB4_049.14}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (58.848,31.282) .. controls (58.848,16.661) and (46.995,4.808) .. (32.374,4.808) .. controls (17.753,4.808) and (5.900,16.661) .. (5.900,31.282) .. controls (5.900,45.903) and (17.753,57.756) .. (32.374,57.756) .. controls (46.995,57.756) and (58.848,45.903) .. (58.848,31.282);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (16.553,52.508)--(32.374,31.282);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (32.374,31.282)--(32.511,46.982);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (32.511,46.982)--(32.605,57.755);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (16.553,52.508)--(32.511,46.982);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (32.511,46.982)--(48.563,52.229);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (16.553,52.508)--(32.605,57.755);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (32.605,57.755)--(48.563,52.229);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (48.563,52.229)--(57.934,38.179);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (57.934,38.179)--(56.903,21.322);\endgroup
\node at (11.380,54.041) {\color[HTML]{00586F}\footnotesize $A_0$};
\node at (32.413,62.544) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (53.927,53.187) {\color[HTML]{00586F}\footnotesize $A_2$};
\node at (63.106,38.753) {\color[HTML]{00586F}\footnotesize $A_3$};
\node at (61.883,19.023) {\color[HTML]{00586F}\footnotesize $A_4$};
\node at (37.163,44.059) {\color[HTML]{B25813}\footnotesize $B_1$};
\node at (31.608,27.202) {\footnotesize $O$};}
\DefFig{MB4_052.13}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (8.707,77.357)--(14.945,85.190);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (14.945,85.190)--(25.199,90.407);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (25.199,90.407)--(38.500,92.629);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (38.500,92.629)--(54.890,89.282);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (54.890,89.282)--(72.275,77.932);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (72.275,77.932)--(77.190,71.329);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (14.945,85.190)--(28.247,87.412);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (25.199,90.407)--(28.247,87.412);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (25.199,90.407)--(41.589,87.060);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (38.500,92.629)--(41.589,87.060);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (38.500,92.629)--(55.885,81.278);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (54.890,89.282)--(55.885,81.278);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (9.887,51.514)--(48.511,71.165);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (9.887,51.514)--(59.994,59.884);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (9.887,51.514)--(71.626,38.908);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (9.887,51.514)--(75.374,8.758);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (48.511,71.165)--(59.994,59.884);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (59.994,59.884)--(71.626,38.908);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (71.626,38.908)--(75.374,8.758);\endgroup
\node at (11.262,88.037) {\color[HTML]{00586F}\footnotesize $A_0$};
\node at (24.027,94.258) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (37.663,96.145) {\color[HTML]{00586F}\footnotesize $A_2$};
\node at (54.890,92.966) {\color[HTML]{00586F}\footnotesize $A_3$};
\node at (74.452,81.281) {\color[HTML]{00586F}\footnotesize $A_4$};
\node at (29.754,83.896) {\color[HTML]{B25813}\footnotesize $B_1$};
\node at (41.923,83.544) {\color[HTML]{B25813}\footnotesize $B_2$};
\node at (56.220,77.762) {\color[HTML]{B25813}\footnotesize $B_3$};
\node at (6.538,51.514) {\footnotesize $O$};
\node at (49.181,74.681) {\color[HTML]{00586F}\footnotesize $H_0$};
\node at (64.180,61.056) {\color[HTML]{00586F}\footnotesize $H_1$};
\node at (75.812,39.076) {\color[HTML]{00586F}\footnotesize $H_2$};
\node at (77.048,4.907) {\color[HTML]{00586F}\footnotesize $H_3$};}
\DefFig{MB4_053.10}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (64.678,35.281) .. controls (64.678,20.367) and (52.588,8.277) .. (37.674,8.277) .. controls (22.760,8.277) and (10.670,20.367) .. (10.670,35.281) .. controls (10.670,50.195) and (22.760,62.285) .. (37.674,62.285) .. controls (52.588,62.285) and (64.678,50.195) .. (64.678,35.281);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (10.671,35.450)--(64.678,35.111);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (37.844,62.284)--(37.505,8.277);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (37.674,35.281)--(60.640,49.487);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (60.550,35.137)--(60.640,49.487);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.36pt] (37.764,49.630)--(60.640,49.487);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (37.674,35.281)--(30.884,46.258);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (30.815,35.324)--(30.884,46.258);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.36pt] (37.743,46.215)--(30.884,46.258);\endgroup
\node at (6.962,35.474) {\footnotesize $N$};
\node at (68.555,35.087) {\footnotesize $M$};
\node at (37.865,65.656) {\footnotesize $R$};
\node at (37.483,4.906) {\footnotesize $S$};
\node at (40.521,32.229) {\footnotesize $O$};
\node at (64.188,50.813) {\color[HTML]{00586F}\footnotesize $P$};
\node at (60.530,31.934) {\color[HTML]{00586F}\footnotesize $A$};
\node at (34.564,49.988) {\color[HTML]{00586F}\footnotesize $B$};
\node at (27.513,46.279) {\color[HTML]{B25813}\footnotesize $H$};
\node at (30.121,32.125) {\color[HTML]{B25813}\footnotesize $F$};
\node at (40.776,46.027) {\color[HTML]{B25813}\footnotesize $G$};}
\DefFig{MB4_055.15}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (40.167,26.258) .. controls (29.141,20.685) and (16.175,20.452) .. (4.955,25.624);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (21.905,62.388)--(7.341,24.616);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (21.905,62.388)--(21.298,21.910);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (21.905,62.388)--(35.329,24.196);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (35.329,24.196)--(35.003,2.432);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (35.329,24.196)--(42.102,4.927);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (35.329,24.196)--(28.230,21.700);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (42.102,4.927)--(35.003,2.432);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (28.230,21.700)--(35.003,2.432);\endgroup
\node at (22.044,65.715) {\footnotesize $F$};
\node at (5.684,22.044) {\footnotesize $N$};
\node at (20.935,19.132) {\footnotesize $O$};
\node at (37.433,28.005) {\footnotesize $M$};
\node at (41.038,17.053) {\color[HTML]{00586F}\footnotesize $g'$};
\node at (31.887,19.964) {\color[HTML]{00586F}\footnotesize $g''$};
\node at (37.017,9.843) {\color[HTML]{B25813}\footnotesize $g$};}
\DefFig{MB4_057.16}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.46pt] (7.927,23.539) .. controls (33.062,70.507) and (58.197,65.196) .. (83.332,7.607);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (49.117,79.201)--(49.117,8.718);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (49.117,53.710)--(91.069,36.774);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (49.117,79.201)--(79.517,15.946);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (79.517,15.946)--(49.117,28.218);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (79.517,15.946)--(79.517,41.438);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (105.443,76.790)--(105.443,3.445);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (89.708,59.422)--(105.443,53.070);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (89.708,59.422)--(105.443,26.682);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (104.294,39.412)--(106.591,39.412);\endgroup
\node at (43.921,49.806) {\color[HTML]{00586F}\footnotesize $A_0$};
\node at (75.498,11.913) {\color[HTML]{00586F}\footnotesize $A$};
\node at (45.500,27.989) {\footnotesize $B$};
\node at (79.660,45.500) {\footnotesize $C$};
\node at (47.653,83.105) {\footnotesize $D$};
\node at (67.317,50.810) {\footnotesize $E$};
\node at (49.232,5.454) {\footnotesize $x$};
\node at (94.444,35.596) {\footnotesize $y$};
\node at (87.124,62.006) {\footnotesize $O$};
\node at (109.228,68.034) {\footnotesize $h$};
\node at (110.233,52.963) {\footnotesize $H_0$};
\node at (110.233,38.897) {\footnotesize $H_1$};
\node at (109.084,24.831) {\footnotesize $H$};}
\DefFig{MB4_059.17}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.46pt] (8.135,67.084) .. controls (35.781,110.336) and (62.419,97.639) .. (88.051,28.994);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (8.411,69.109)--(24.696,88.013);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (103.817,62.365)--(120.102,81.269);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (24.696,88.013)--(40.745,93.779);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (103.817,62.365)--(119.866,68.132);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (40.745,93.779)--(56.557,86.408);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (103.817,62.365)--(119.629,54.995);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (56.557,86.408)--(72.132,65.900);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (103.817,62.365)--(119.393,41.858);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (72.132,65.900)--(87.471,32.255);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (103.817,62.365)--(119.156,28.721);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (120.492,102.945)--(118.664,1.395);\endgroup
\node at (4.974,73.557) {\color[HTML]{B25813}\footnotesize $E_0$};
\node at (19.746,91.796) {\color[HTML]{B25813}\footnotesize $E_1$};
\node at (39.793,97.976) {\color[HTML]{B25813}\footnotesize $E_2$};
\node at (61.650,89.234) {\color[HTML]{B25813}\footnotesize $E_3$};
\node at (77.326,68.131) {\color[HTML]{B25813}\footnotesize $E_4$};
\node at (92.097,31.654) {\color[HTML]{B25813}\footnotesize $E_5$};
\node at (11.456,82.149) {\color[HTML]{00586F}\footnotesize $A_0$};
\node at (30.599,95.564) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (50.646,95.263) {\color[HTML]{00586F}\footnotesize $A_2$};
\node at (69.638,78.984) {\color[HTML]{00586F}\footnotesize $A_3$};
\node at (84.862,53.811) {\color[HTML]{00586F}\footnotesize $A_4$};
\node at (99.936,63.458) {\footnotesize $O$};
\node at (124.053,95.715) {\footnotesize $h$};
\node at (125.560,82.451) {\color[HTML]{B25813}\footnotesize $H_0$};
\node at (125.108,68.583) {\color[HTML]{B25813}\footnotesize $H_1$};
\node at (124.806,55.168) {\color[HTML]{B25813}\footnotesize $H_2$};
\node at (124.505,41.451) {\color[HTML]{B25813}\footnotesize $H_3$};
\node at (124.203,28.036) {\color[HTML]{B25813}\footnotesize $H_4$};}
\DefFig{MB4_060.18}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (4.703,6.793)--(75.770,6.793);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (17.767,53.823)--(17.767,1.698);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (17.767,6.793)--(32.529,13.456);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (32.529,13.456)--(32.529,6.793);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (32.529,13.456)--(17.767,13.456);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (32.529,13.456)--(48.075,24.560);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (48.075,24.560)--(48.075,6.793);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (48.075,24.560)--(17.767,24.560);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (48.075,24.560)--(53.692,38.669);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (53.692,38.669)--(53.692,6.793);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (53.692,38.669)--(17.767,38.669);\endgroup
\node at (15.285,4.180) {\footnotesize $O$};
\node at (78.383,6.793) {\footnotesize $R$};
\node at (30.961,16.330) {\color[HTML]{00586F}\footnotesize $A$};
\node at (44.809,27.434) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (56.044,41.412) {\color[HTML]{00586F}\footnotesize $A_2$};
\node at (32.398,3.658) {\color[HTML]{B25813}\footnotesize $B$};
\node at (47.552,3.527) {\color[HTML]{B25813}\footnotesize $B_1$};
\node at (54.345,3.527) {\color[HTML]{B25813}\footnotesize $B_2$};
\node at (15.023,13.456) {\color[HTML]{B25813}\footnotesize $C$};
\node at (14.370,24.691) {\color[HTML]{B25813}\footnotesize $C_1$};
\node at (14.501,38.669) {\color[HTML]{B25813}\footnotesize $C_2$};}
\DefFig{MB4_069.19}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.531,15.718)--(72.487,23.693);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.531,15.718)--(72.471,7.618);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (62.202,22.390) .. controls (62.767,17.925) and (62.763,13.406) .. (62.188,8.941);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (72.487,23.693) .. controls (73.163,18.356) and (73.158,12.954) .. (72.471,7.618);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (55.516,3.344) .. controls (57.690,4.849) and (60.031,7.023) .. (62.188,8.941) .. controls (65.867,12.286) and (70.313,19.011) .. (72.487,23.693) .. controls (73.490,25.867) and (74.244,27.925) .. (74.913,29.932);\endgroup
\node at (63.041,5.184) {\color[HTML]{00586F}\footnotesize $A$};
\node at (76.084,23.410) {\color[HTML]{00586F}\footnotesize $B$};
\node at (62.037,25.919) {\color[HTML]{B25813}\footnotesize $C$};
\node at (75.248,5.351) {\color[HTML]{B25813}\footnotesize $D$};
\node at (6.521,15.718) {\footnotesize $O$};}
\DefFig{MB4_072.20}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (26.532,5.166)--(41.559,41.324);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (26.532,5.166)--(26.884,56.704);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (26.532,5.166)--(4.579,64.569);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (26.532,5.166)--(19.253,49.190);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (26.532,5.166)--(4.509,54.389);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (41.559,41.324)--(26.884,56.704);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (26.884,56.704)--(4.579,64.569);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (4.579,64.569)--(19.253,49.190);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (41.559,41.324)--(4.509,54.389);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (4.579,64.569)--(4.509,54.389);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (26.884,56.704)--(19.253,49.190);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (19.253,49.190)--(26.833,49.138);\endgroup
\node at (25.593,2.700) {\footnotesize $O$};
\node at (28.998,43.907) {\footnotesize $F$};
\node at (2.818,54.473) {\footnotesize $G$};
\node at (43.907,41.677) {\color[HTML]{00586F}\footnotesize $A$};
\node at (27.354,59.521) {\color[HTML]{00586F}\footnotesize $B$};
\node at (5.166,67.857) {\color[HTML]{00586F}\footnotesize $C$};
\node at (17.610,46.960) {\color[HTML]{B25813}\footnotesize $D$};
\node at (28.998,49.777) {\color[HTML]{B25813}\footnotesize $E$};}
\DefFig{MB4_072.20*}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (21.598,7.113)--(36.601,42.550);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (21.598,7.113)--(21.986,53.414);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (21.598,7.113)--(7.308,56.684);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (21.598,7.113)--(7.372,64.277);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (36.601,42.550)--(21.986,53.414);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (21.986,53.414)--(7.308,56.684);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (21.986,53.414)--(7.372,64.277);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (7.372,64.277)--(7.308,56.684);\endgroup
\node at (21.081,3.492) {\footnotesize $O$};
\node at (7.243,66.864) {\footnotesize $H$};
\node at (39.058,42.550) {\color[HTML]{00586F}\footnotesize $A$};
\node at (24.055,56.388) {\color[HTML]{00586F}\footnotesize $B$};
\node at (4.268,56.517) {\color[HTML]{00586F}\footnotesize $C$};}
\DefFig{MB4_073.21}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (30.127,6.807)--(43.597,47.942);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (30.127,6.807)--(29.694,58.418);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (30.127,6.807)--(10.170,63.328);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (43.597,47.942)--(29.694,58.418);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (29.694,58.418)--(10.170,63.328);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (43.597,47.942)--(29.764,50.090);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (29.764,50.090)--(15.715,47.622);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (14.484,10.139)--(14.414,18.467);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (14.414,18.467)--(8.938,25.845);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (14.484,10.139)--(8.938,25.845);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (14.414,18.467)--(14.285,33.892);\endgroup
\node at (46.494,48.376) {\footnotesize $A$};
\node at (30.706,62.281) {\footnotesize $B$};
\node at (8.690,65.902) {\footnotesize $C$};
\node at (29.837,3.621) {\footnotesize $O$};
\node at (17.815,30.996) {\footnotesize $K$};
\node at (33.168,46.928) {\color[HTML]{00586F}\footnotesize $D$};
\node at (12.311,47.652) {\color[HTML]{00586F}\footnotesize $E$};
\node at (14.194,6.952) {\color[HTML]{B25813}\footnotesize $F$};
\node at (17.526,16.801) {\color[HTML]{B25813}\footnotesize $G$};
\node at (8.546,28.099) {\color[HTML]{B25813}\footnotesize $H$};}
\DefFig{MB4_078.22}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (64.353,34.537) .. controls (64.395,20.451) and (52.406,8.995) .. (37.574,8.950) .. controls (22.741,8.906) and (10.683,20.289) .. (10.641,34.376) .. controls (10.599,48.463) and (22.588,59.919) .. (37.421,59.963) .. controls (52.253,60.008) and (64.311,48.624) .. (64.353,34.537);\endgroup
\begingroup\color[HTML]{00586F}\fill (48.850,56.977) .. controls (48.850,56.977) and (46.097,58.623) .. (46.097,58.623) .. controls (46.097,58.623) and (49.294,58.360) .. (49.294,58.360) .. controls (49.294,58.360) and (49.160,57.942) .. (49.160,57.942) .. controls (49.160,57.942) and (47.346,58.222) .. (47.346,58.222) .. controls (47.346,58.222) and (48.984,57.395) .. (48.984,57.395) .. controls (48.984,57.395) and (48.850,56.977) .. (48.850,56.977) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (10.641,34.376)--(64.353,34.537);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (37.421,59.963)--(37.574,8.950);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (29.091,34.432)--(57.866,51.086);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (37.497,34.457)--(57.866,51.086);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (37.497,34.457)--(43.018,30.479);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (45.903,34.482)--(43.018,30.479);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (45.903,34.482)--(74.685,19.314);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (45.903,34.482)--(57.866,51.086);\endgroup
\node at (6.925,34.376) {\footnotesize $A$};
\node at (68.238,34.537) {\footnotesize $P$};
\node at (37.421,63.679) {\footnotesize $C$};
\node at (37.236,5.403) {\footnotesize $D$};
\node at (27.064,37.810) {\footnotesize $F$};
\node at (33.781,31.079) {\footnotesize $M$};
\node at (51.984,37.353) {\footnotesize $S$};
\node at (60.907,54.464) {\footnotesize $L$};
\node at (42.512,26.594) {\footnotesize $N$};
\node at (77.556,17.456) {\footnotesize $B$};}
\DefFig{MB4_078.22*}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.834,9.745)--(68.671,9.981);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (9.838,8.677)--(9.830,10.813);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (39.257,8.795)--(39.248,10.931);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (68.675,8.913)--(68.667,11.048);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (34.552,9.844)--(67.654,29.114);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (48.654,9.900)--(74.078,24.701);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (59.976,24.645)--(74.078,24.701);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.45pt] (59.976,24.645)--(62.314,28.723);\endgroup
\node at (9.834,5.402) {\footnotesize $A$};
\node at (32.742,5.863) {\footnotesize $R$};
\node at (39.976,5.882) {\footnotesize $M$};
\node at (48.835,5.919) {\footnotesize $S$};
\node at (73.014,9.981) {\footnotesize $P$};
\node at (59.252,20.120) {\footnotesize $O$};
\node at (62.857,32.885) {\footnotesize $L$};
\node at (77.879,25.425) {\footnotesize $Q$};}
\DefFig{MB4_082.22}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (63.372,33.832) .. controls (63.428,19.942) and (51.617,8.634) .. (36.992,8.576) .. controls (22.366,8.517) and (10.465,19.730) .. (10.410,33.621) .. controls (10.354,47.511) and (22.165,58.819) .. (36.790,58.877) .. controls (51.416,58.936) and (63.317,47.723) .. (63.372,33.832);\endgroup
\begingroup\color[HTML]{00586F}\fill (48.064,55.944) .. controls (48.064,55.944) and (45.347,57.564) .. (45.347,57.564) .. controls (45.347,57.564) and (48.500,57.308) .. (48.500,57.308) .. controls (48.500,57.308) and (48.368,56.896) .. (48.368,56.896) .. controls (48.368,56.896) and (46.579,57.170) .. (46.579,57.170) .. controls (46.579,57.170) and (48.195,56.356) .. (48.195,56.356) .. controls (48.195,56.356) and (48.064,55.944) .. (48.064,55.944) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (10.410,33.621)--(63.372,33.832);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (36.790,58.877)--(36.992,8.576);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (28.602,33.693)--(56.960,50.144);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (36.891,33.726)--(56.960,50.144);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (36.891,33.726)--(42.339,29.809);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (45.180,33.760)--(42.339,29.809);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (45.180,33.760)--(73.575,18.832);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (45.180,33.760)--(56.960,50.144);\endgroup
\node at (6.746,33.621) {\footnotesize $A$};
\node at (67.203,33.832) {\footnotesize $P$};
\node at (36.790,62.541) {\footnotesize $C$};
\node at (36.658,5.078) {\footnotesize $D$};
\node at (26.604,37.024) {\footnotesize $F$};
\node at (33.227,30.395) {\footnotesize $M$};
\node at (51.175,36.591) {\footnotesize $S$};
\node at (59.958,53.475) {\footnotesize $L$};
\node at (41.840,25.979) {\footnotesize $N$};
\node at (76.406,17.000) {\footnotesize $B$};}
\DefFig{MB4_082.22_*}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.028,9.138)--(67.733,9.314);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (9.031,8.075)--(9.024,10.201);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (38.384,8.163)--(38.377,10.289);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (67.737,8.251)--(67.730,10.377);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (33.690,9.212)--(66.738,28.406);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (47.761,9.254)--(73.144,23.996);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (59.073,23.954)--(73.144,23.996);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.45pt] (59.073,23.954)--(61.409,28.021);\endgroup
\node at (9.028,4.813) {\footnotesize $A$};
\node at (31.888,5.247) {\footnotesize $R$};
\node at (39.101,5.262) {\footnotesize $M$};
\node at (47.941,5.290) {\footnotesize $S$};
\node at (72.058,9.314) {\footnotesize $P$};
\node at (58.352,19.449) {\footnotesize $O$};
\node at (61.950,32.165) {\footnotesize $L$};
\node at (76.928,24.717) {\footnotesize $Q$};}
\DefFig{MB4_086.23}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (3.047,7.614) .. controls (5.857,8.441) and (8.706,9.183) .. (11.583,9.835) .. controls (14.460,10.488) and (17.366,11.052) .. (20.289,11.524) .. controls (23.212,11.997) and (26.152,12.378) .. (29.099,12.666) .. controls (32.797,13.028) and (36.504,13.244) .. (40.199,13.313) .. controls (43.893,13.382) and (47.575,13.304) .. (51.223,13.080) .. controls (54.870,12.857) and (58.483,12.489) .. (62.041,11.979) .. controls (64.946,11.563) and (67.815,11.053) .. (70.636,10.452) .. controls (73.456,9.851) and (76.230,9.159) .. (78.945,8.380) .. controls (79.506,8.219) and (80.064,8.055) .. (80.619,7.886);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (17.001,24.200) .. controls (18.656,24.263) and (20.339,24.263) .. (22.046,24.198) .. controls (23.753,24.132) and (25.486,24.002) .. (27.239,23.806) .. controls (29.244,23.582) and (31.278,23.270) .. (33.334,22.870) .. controls (35.390,22.470) and (37.469,21.981) .. (39.565,21.403) .. controls (41.662,20.825) and (43.775,20.157) .. (45.900,19.399) .. controls (48.572,18.446) and (51.262,17.350) .. (53.957,16.113) .. controls (56.652,14.875) and (59.351,13.497) .. (62.041,11.979) .. controls (64.396,10.651) and (66.745,9.216) .. (69.077,7.679) .. controls (71.408,6.141) and (73.723,4.501) .. (76.012,2.763) .. controls (76.504,2.389) and (76.995,2.011) .. (77.485,1.628);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (27.239,23.806) .. controls (27.399,23.032) and (27.575,22.107) .. (27.767,21.027) .. controls (27.958,19.947) and (28.165,18.712) .. (28.387,17.319) .. controls (28.609,15.926) and (28.847,14.375) .. (29.099,12.666);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (78.684,7.466)--(79.207,9.293);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (75.437,2.006)--(76.586,3.520);\endgroup
\begingroup\color[HTML]{B25813}\fill (47.696,18.047) .. controls (47.696,18.047) and (45.900,19.399) .. (45.900,19.399) .. controls (45.900,19.399) and (48.146,19.310) .. (48.146,19.310) .. controls (48.146,19.310) and (48.049,19.036) .. (48.049,19.036) .. controls (48.049,19.036) and (46.749,19.096) .. (46.749,19.096) .. controls (46.749,19.096) and (47.793,18.320) .. (47.793,18.320) .. controls (47.793,18.320) and (47.696,18.047) .. (47.696,18.047) -- cycle;\endgroup
\node at (13.054,12.508) {\footnotesize $C$};
\node at (29.099,10.095) {\footnotesize $H$};
\node at (59.694,9.520) {\footnotesize $K$};
\node at (79.504,11.286) {\footnotesize $B$};
\node at (79.477,4.440) {\footnotesize $B'$};
\node at (28.357,26.265) {\footnotesize $L$};}
\DefFig{MB4_088.22}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (64.315,33.695) .. controls (64.343,19.773) and (52.482,8.463) .. (37.823,8.434) .. controls (23.165,8.404) and (11.259,19.667) .. (11.231,33.589) .. controls (11.203,47.512) and (23.064,58.822) .. (37.723,58.851) .. controls (52.382,58.880) and (64.287,47.618) .. (64.315,33.695);\endgroup
\begingroup\color[HTML]{00586F}\fill (48.999,55.899) .. controls (48.999,55.899) and (46.296,57.518) .. (46.296,57.518) .. controls (46.296,57.518) and (49.436,57.257) .. (49.436,57.257) .. controls (49.436,57.257) and (49.304,56.846) .. (49.304,56.846) .. controls (49.304,56.846) and (47.523,57.123) .. (47.523,57.123) .. controls (47.523,57.123) and (49.131,56.309) .. (49.131,56.309) .. controls (49.131,56.309) and (48.999,55.899) .. (48.999,55.899) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (11.231,33.589)--(64.315,33.695);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (37.723,58.851)--(37.823,8.434);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (29.465,33.626)--(57.921,50.057);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (37.773,33.642)--(57.921,50.057);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (37.773,33.642)--(43.226,29.705);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (46.081,33.659)--(43.226,29.705);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (46.081,33.659)--(74.511,18.640);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (46.081,33.659)--(57.921,50.057);\endgroup
\node at (7.581,33.589) {\footnotesize $A$};
\node at (68.131,33.695) {\footnotesize $P$};
\node at (37.723,62.501) {\footnotesize $C$};
\node at (37.492,4.950) {\footnotesize $D$};
\node at (27.475,36.944) {\footnotesize $F$};
\node at (34.123,30.325) {\footnotesize $M$};
\node at (52.053,36.479) {\footnotesize $S$};
\node at (60.907,53.375) {\footnotesize $L$};
\node at (42.728,25.890) {\footnotesize $N$};
\node at (77.331,16.815) {\footnotesize $B$};}
\DefFig{MB4_088.22_*}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (10.133,9.518)--(68.713,9.459);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (10.132,8.462)--(10.134,10.574);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (39.422,8.432)--(39.424,10.545);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (68.712,8.403)--(68.714,10.516);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (34.743,9.493)--(67.796,28.514);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (48.783,9.479)--(74.170,24.088);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (60.129,24.102)--(74.170,24.088);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.45pt] (60.129,24.102)--(62.477,28.151);\endgroup
\node at (6.279,4.521) {\footnotesize $A$};
\node at (32.952,5.555) {\footnotesize $R$};
\node at (40.139,5.550) {\footnotesize $M$};
\node at (48.962,5.541) {\footnotesize $S$};
\node at (73.010,9.459) {\footnotesize $P$};
\node at (59.413,19.626) {\footnotesize $O$};
\node at (63.014,32.269) {\footnotesize $L$};
\node at (77.930,24.804) {\footnotesize $Q$};}
\DefFig{MB4_089.24}{%
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (75.929,5.724) .. controls (75.992,13.110) and (73.720,20.328) .. (69.437,26.346) .. controls (65.563,31.790) and (60.214,36.013) .. (54.019,38.518) .. controls (49.937,40.169) and (45.579,41.036) .. (41.176,41.073) .. controls (34.956,41.126) and (28.835,39.523) .. (23.439,36.429) .. controls (17.312,32.915) and (12.389,27.632) .. (9.316,21.271) .. controls (7.062,16.607) and (5.870,11.500) .. (5.826,6.320);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (75.547,1.652) .. controls (76.887,9.081) and (74.686,16.660) .. (69.407,22.791) .. controls (65.525,27.299) and (60.169,30.801) .. (53.971,32.882) .. controls (49.886,34.253) and (45.528,34.977) .. (41.124,35.014) .. controls (34.905,35.067) and (28.786,33.750) .. (23.395,31.199) .. controls (17.273,28.301) and (12.357,23.938) .. (9.294,18.682) .. controls (7.047,14.827) and (5.862,10.605) .. (5.826,6.320);\endgroup
\begingroup\color[HTML]{00586F}\fill (55.533,31.710) .. controls (55.533,31.710) and (53.971,32.882) .. (53.971,32.882) .. controls (53.971,32.882) and (55.923,32.874) .. (55.923,32.874) .. controls (55.923,32.874) and (55.827,32.588) .. (55.827,32.588) .. controls (55.827,32.588) and (54.709,32.634) .. (54.709,32.634) .. controls (54.709,32.634) and (55.628,31.995) .. (55.628,31.995) .. controls (55.628,31.995) and (55.533,31.710) .. (55.533,31.710) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (5.826,6.320)--(75.929,5.724);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.37pt] (40.878,6.022)--(69.437,26.346);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (69.437,26.346)--(69.262,5.780);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (60.577,5.854)--(69.437,26.346);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (60.577,5.854)--(69.407,22.791);\endgroup
\node at (3.163,6.320) {\footnotesize $A$};
\node at (78.477,5.608) {\footnotesize $P$};
\node at (38.446,8.338) {\footnotesize $M$};
\node at (60.114,3.307) {\footnotesize $S$};
\node at (69.147,3.233) {\footnotesize $I$};
\node at (71.522,28.778) {\footnotesize $K$};
\node at (71.376,15.611) {\footnotesize $L$};}
\DefFig{MB4_093.23}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (2.403,7.851) .. controls (5.164,8.644) and (7.964,9.354) .. (10.791,9.977) .. controls (13.619,10.600) and (16.474,11.136) .. (19.347,11.583) .. controls (22.220,12.030) and (25.109,12.387) .. (28.005,12.654) .. controls (31.639,12.990) and (35.282,13.182) .. (38.913,13.231) .. controls (42.543,13.281) and (46.162,13.186) .. (49.746,12.951) .. controls (53.331,12.715) and (56.881,12.338) .. (60.378,11.824) .. controls (63.233,11.404) and (66.052,10.892) .. (68.824,10.291) .. controls (71.596,9.691) and (74.321,9.002) .. (76.990,8.229) .. controls (77.541,8.069) and (78.089,7.906) .. (78.635,7.739);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (16.115,23.969) .. controls (17.742,24.022) and (19.396,24.014) .. (21.074,23.942) .. controls (22.752,23.870) and (24.454,23.735) .. (26.177,23.535) .. controls (28.148,23.306) and (30.146,22.992) .. (32.167,22.592) .. controls (34.187,22.191) and (36.230,21.704) .. (38.290,21.130) .. controls (40.350,20.555) and (42.427,19.893) .. (44.515,19.143) .. controls (47.142,18.200) and (49.785,17.118) .. (52.433,15.897) .. controls (55.082,14.676) and (57.734,13.318) .. (60.378,11.824) .. controls (62.693,10.516) and (65.000,9.104) .. (67.292,7.592) .. controls (69.583,6.081) and (71.858,4.469) .. (74.107,2.762) .. controls (74.591,2.394) and (75.074,2.022) .. (75.555,1.646);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (26.177,23.535) .. controls (26.335,22.778) and (26.507,21.875) .. (26.695,20.820) .. controls (26.883,19.765) and (27.087,18.559) .. (27.305,17.198) .. controls (27.523,15.838) and (27.757,14.323) .. (28.005,12.654);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (76.733,7.340)--(77.248,9.117);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (73.548,2.024)--(74.667,3.499);\endgroup
\begingroup\color[HTML]{B25813}\fill (46.261,17.822) .. controls (46.261,17.822) and (44.515,19.143) .. (44.515,19.143) .. controls (44.515,19.143) and (46.703,19.052) .. (46.703,19.052) .. controls (46.703,19.052) and (46.607,18.785) .. (46.607,18.785) .. controls (46.607,18.785) and (45.341,18.847) .. (45.341,18.847) .. controls (45.341,18.847) and (46.357,18.089) .. (46.357,18.089) .. controls (46.357,18.089) and (46.261,17.822) .. (46.261,17.822) -- cycle;\endgroup
\node at (12.237,12.574) {\footnotesize $C$};
\node at (28.005,10.151) {\footnotesize $H$};
\node at (58.092,9.429) {\footnotesize $K$};
\node at (77.534,11.059) {\footnotesize $B$};
\node at (77.482,4.394) {\footnotesize $B'$};
\node at (27.266,25.930) {\footnotesize $L$};}
\DefFig{MB4_115.25}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (40.262,1.897) .. controls (38.431,10.085) and (39.636,18.660) .. (43.653,26.025) .. controls (47.671,33.391) and (54.227,39.047) .. (62.103,41.941) .. controls (69.978,44.836) and (78.637,44.771) .. (86.468,41.759) .. controls (94.299,38.747) and (100.769,32.993) .. (104.676,25.568) .. controls (108.583,18.142) and (109.659,9.551) .. (107.706,1.391);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (8.233,9.741)--(108.657,9.298);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (8.233,9.741)--(69.909,47.509);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (8.233,9.741)--(91.893,39.108);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (8.233,9.741)--(89.912,44.235);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (41.571,21.444)--(41.519,9.594);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (41.571,21.444)--(74.042,9.451);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (74.042,9.451)--(66.732,30.276);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (41.571,21.444)--(40.782,23.487);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.36pt] (91.893,39.108)--(89.912,44.235);\endgroup
\node at (6.030,9.741) {\footnotesize $P$};
\node at (37.340,7.306) {\footnotesize $A$};
\node at (110.976,9.161) {\footnotesize $B$};
\node at (73.520,6.378) {\footnotesize $C$};
\node at (65.171,27.483) {\footnotesize $D$};
\node at (42.326,7.074) {\footnotesize $E$};
\node at (55.546,41.283) {\footnotesize $T$};
\node at (43.950,17.278) {\color[HTML]{00586F}\footnotesize $F$};
\node at (91.031,35.137) {\color[HTML]{00586F}\footnotesize $f$};
\node at (37.108,24.816) {\color[HTML]{B25813}\footnotesize $G$};
\node at (40.819,26.555) {\color[HTML]{B25813}\footnotesize $F'$};
\node at (85.696,45.341) {\color[HTML]{B25813}\footnotesize $f'$};
\node at (91.263,46.153) {\color[HTML]{B25813}\footnotesize $g$};}
\DefFig{MB4_118.26}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (77.087,28.427) .. controls (77.087,14.897) and (66.119,3.930) .. (52.590,3.930) .. controls (39.060,3.930) and (28.092,14.897) .. (28.092,28.427) .. controls (28.092,41.956) and (39.060,52.924) .. (52.590,52.924) .. controls (66.119,52.924) and (77.087,41.956) .. (77.087,28.427);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (8.695,47.991)--(41.096,31.795);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (41.096,31.795)--(65.210,19.742);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (8.695,47.991)--(44.419,38.064);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (44.419,38.064)--(69.521,31.088);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (8.695,47.991)--(40.249,35.766);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (40.249,35.766)--(63.723,26.671);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (41.096,31.795)--(44.419,38.064);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (44.419,38.064)--(40.249,35.766);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (40.249,35.766)--(41.096,31.795);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (65.210,19.742)--(69.521,31.088);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (69.521,31.088)--(63.723,26.671);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (63.723,26.671)--(65.210,19.742);\endgroup
\node at (6.521,49.663) {\footnotesize $P$};
\node at (40.132,27.758) {\color[HTML]{00586F}\footnotesize $A$};
\node at (44.814,41.303) {\color[HTML]{00586F}\footnotesize $B$};
\node at (38.800,37.950) {\color[HTML]{00586F}\footnotesize $C$};
\node at (65.214,16.889) {\color[HTML]{B25813}\footnotesize $a$};
\node at (72.070,31.938) {\color[HTML]{B25813}\footnotesize $b$};
\node at (63.877,29.765) {\color[HTML]{B25813}\footnotesize $c$};}
\DefFig{MB4_126.27}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.48pt] (9.615,28.655)--(37.516,58.819);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.48pt] (23.565,43.737)--(67.491,33.745);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.48pt] (38.207,40.406)--(55.991,8.106);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (8.369,29.807)--(10.860,27.503);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (38.761,57.667)--(36.270,59.971);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (67.114,32.091)--(67.867,35.400);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (54.505,7.288)--(57.477,8.925);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (43.974,33.059)--(41.332,31.604);\endgroup
\node at (6.787,25.262) {\footnotesize $A$};
\node at (39.401,62.589) {\footnotesize $B$};
\node at (71.073,32.991) {\footnotesize $C$};
\node at (56.745,4.147) {\footnotesize $D$};
\node at (19.606,46.188) {\color[HTML]{00586F}\footnotesize $S'$};
\node at (39.778,44.868) {\color[HTML]{00586F}\footnotesize $S''$};
\node at (36.385,32.049) {\color[HTML]{B25813}\footnotesize $S'''$};}
\DefFig{MB4_130.28}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.385pt] (7.566,39.720)--(21.970,5.383);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.385pt] (22.842,35.937)--(21.970,5.383);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.385pt] (53.687,44.085)--(21.970,5.383);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (7.566,39.720)--(22.842,35.937);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (22.842,35.937)--(53.687,44.085);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (53.687,44.085)--(7.566,39.720);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (3.637,41.902) .. controls (4.973,41.160) and (6.226,40.390) .. (7.566,39.720) .. controls (12.221,37.392) and (17.750,35.937) .. (22.842,35.937) .. controls (33.173,35.937) and (45.248,40.156) .. (53.687,44.085) .. controls (55.656,45.001) and (57.624,45.813) .. (59.652,46.703);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (16.208,19.118)--(22.319,17.605);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (22.319,17.605)--(34.657,20.864);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (34.657,20.864)--(16.208,19.118);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (11.639,21.824) .. controls (13.193,20.904) and (14.625,19.909) .. (16.208,19.118) .. controls (18.070,18.187) and (20.282,17.605) .. (22.319,17.605) .. controls (26.451,17.605) and (31.281,19.292) .. (34.657,20.864) .. controls (36.391,21.671) and (37.998,22.650) .. (39.720,23.570);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.385pt] (68.527,36.955)--(100.280,16.342);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.385pt] (90.060,44.085)--(83.915,10.924);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.385pt] (105.046,36.228)--(72.526,16.895);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (68.527,36.955)--(90.060,44.085);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (90.060,44.085)--(105.046,36.228);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (105.046,36.228)--(68.527,36.955);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (64.745,33.900) .. controls (66.031,34.939) and (67.257,35.948) .. (68.527,36.955) .. controls (72.747,40.302) and (82.058,44.230) .. (90.060,44.085) .. controls (98.208,43.939) and (103.882,40.738) .. (105.046,36.228) .. controls (105.339,35.092) and (105.334,33.923) .. (105.483,32.736);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (100.280,16.342)--(83.915,10.924);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (83.915,10.924)--(72.526,16.895);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (72.526,16.895)--(100.280,16.342);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (102.573,19.351) .. controls (101.793,18.328) and (101.268,17.125) .. (100.280,16.342) .. controls (97.073,13.799) and (89.996,10.813) .. (83.915,10.924) .. controls (77.723,11.034) and (73.410,13.467) .. (72.526,16.895) .. controls (72.332,17.644) and (72.383,18.420) .. (72.310,19.205);\endgroup
\node at (3.928,36.955) {\color[HTML]{00586F}\footnotesize $A_0$};
\node at (26.916,32.445) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (57.615,41.902) {\color[HTML]{00586F}\footnotesize $A_2$};
\node at (62.853,37.683) {\color[HTML]{00586F}\footnotesize $A_0$};
\node at (90.642,47.431) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (109.411,36.373) {\color[HTML]{00586F}\footnotesize $A_2$};
\node at (12.221,17.023) {\color[HTML]{B25813}\footnotesize $B_0$};
\node at (25.316,14.840) {\color[HTML]{B25813}\footnotesize $B_1$};
\node at (37.828,17.896) {\color[HTML]{B25813}\footnotesize $B_2$};
\node at (104.755,14.695) {\color[HTML]{B25813}\footnotesize $B_0$};
\node at (83.804,7.566) {\color[HTML]{B25813}\footnotesize $B_1$};
\node at (68.382,15.568) {\color[HTML]{B25813}\footnotesize $B_2$};
\node at (21.242,2.619) {\footnotesize $S$};
\node at (92.097,25.025) {\footnotesize $S$};}
\DefFig{MB4_135.29}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (25.867,35.615)--(17.709,79.278);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (60.939,28.525)--(86.555,88.290);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (41.064,32.543)--(47.541,83.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (25.867,35.615)--(60.939,28.525);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (20.961,61.871)--(76.343,64.464);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (17.709,79.278)--(86.555,88.290);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (10.797,16.626)--(45.870,9.537);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (10.797,16.626)--(66.178,19.219);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (45.870,9.537)--(66.178,19.219);\endgroup
\node at (21.126,34.232) {\color[HTML]{00586F}\footnotesize $A_0$};
\node at (16.627,61.814) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (13.106,83.135) {\color[HTML]{00586F}\footnotesize $A_2$};
\node at (65.530,26.408) {\color[HTML]{00586F}\footnotesize $B_0$};
\node at (81.375,64.552) {\color[HTML]{00586F}\footnotesize $B_1$};
\node at (89.786,91.742) {\color[HTML]{00586F}\footnotesize $B_2$};
\node at (40.492,28.168) {\color[HTML]{B25813}\footnotesize $S_0$};
\node at (48.708,58.293) {\color[HTML]{B25813}\footnotesize $S_1$};
\node at (48.708,88.221) {\color[HTML]{B25813}\footnotesize $S_2$};
\node at (46.360,4.499) {\color[HTML]{B25813}\footnotesize $D_0$};
\node at (72.181,18.779) {\color[HTML]{B25813}\footnotesize $D_1$};
\node at (5.868,17.214) {\footnotesize $C$};}
\DefFig{MB4_138.30}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (38.703,5.259)--(31.421,37.489);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (38.703,5.259)--(59.871,37.051);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (38.703,5.259)--(41.130,20.363);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (38.703,5.259)--(69.580,19.925);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (38.703,5.259)--(38.163,59.740);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (38.703,5.259)--(76.323,42.176);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (5.124,37.893)--(31.421,37.489);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (31.421,37.489)--(59.871,37.051);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (31.421,37.489)--(41.130,20.363);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (31.421,37.489)--(38.163,59.740);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (41.130,20.363)--(69.580,19.925);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (69.580,19.925)--(59.871,37.051);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (38.163,59.740)--(76.323,42.176);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (76.323,42.176)--(69.580,19.925);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (31.421,37.489)--(69.580,19.925);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (31.421,37.489)--(76.323,42.176);\endgroup
\node at (12.946,40.456) {\footnotesize $A$};
\node at (29.263,40.321) {\footnotesize $F$};
\node at (38.163,2.427) {\footnotesize $O$};
\node at (62.032,38.837) {\color[HTML]{00586F}\footnotesize $G$};
\node at (43.557,22.925) {\color[HTML]{00586F}\footnotesize $H$};
\node at (38.433,62.437) {\color[HTML]{00586F}\footnotesize $K$};
\node at (71.741,19.554) {\color[HTML]{B25813}\footnotesize $I$};
\node at (78.889,42.613) {\color[HTML]{B25813}\footnotesize $L$};}
\DefFig{MB4_139.31}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.31pt] (9.775,38.311)--(47.656,52.859);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.31pt] (67.775,60.586)--(75.045,63.378);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.31pt] (5.676,24.279)--(33.257,18.874);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.31pt] (63.508,12.945)--(76.464,10.405);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.31pt] (43.855,43.887)--(38.153,30.429);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (47.656,52.859)--(67.775,60.586);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (67.210,62.058)--(68.340,59.114);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (33.257,18.874)--(63.508,12.945);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (63.811,14.492)--(63.205,11.397);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (47.656,52.859)--(43.855,43.887);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (45.306,43.272)--(42.403,44.502);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (33.257,18.874)--(38.153,30.429);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (36.701,31.044)--(39.604,29.814);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (49.158,4.099) .. controls (49.158,3.768) and (48.889,3.500) .. (48.558,3.500) .. controls (48.228,3.500) and (47.959,3.768) .. (47.959,4.099) .. controls (47.959,4.430) and (48.228,4.698) .. (48.558,4.698) .. controls (48.889,4.698) and (49.158,4.430) .. (49.158,4.099) -- cycle;\endgroup
\node at (21.126,46.824) {\footnotesize $A$};
\node at (15.293,18.919) {\footnotesize $B$};
\node at (47.613,55.968) {\footnotesize $F$};
\node at (32.320,15.450) {\footnotesize $P$};
\node at (45.090,4.414) {\footnotesize $O$};
\node at (67.004,64.482) {\color[HTML]{00586F}\footnotesize $G$};
\node at (62.590,8.829) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (47.613,43.040) {\color[HTML]{B25813}\footnotesize $H$};
\node at (41.779,29.640) {\color[HTML]{B25813}\footnotesize $R$};}
\DefFig{MB4_141.32}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (15.107,42.329)--(36.486,62.995);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (16.248,14.822)--(34.775,6.128);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (21.806,25.511)--(62.140,28.932);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (16.792,15.984)--(15.703,13.661);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (35.320,7.290)--(34.231,4.967);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.355pt,dash pattern=on 2.25pt off 1.50pt] (15.107,42.329)--(21.806,25.511);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.355pt,dash pattern=on 2.25pt off 1.50pt] (36.486,62.995)--(62.140,28.932);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.355pt,dash pattern=on 2.25pt off 1.50pt] (35.916,41.616)--(15.107,42.329);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.355pt,dash pattern=on 2.25pt off 1.50pt] (35.916,41.616)--(36.486,62.995);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.355pt,dash pattern=on 2.25pt off 1.50pt] (35.916,41.616)--(21.806,25.511);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.355pt,dash pattern=on 2.25pt off 1.50pt] (35.916,41.616)--(62.140,28.932);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.355pt,dash pattern=on 2.25pt off 1.50pt] (49.028,19.241)--(21.806,25.511);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.355pt,dash pattern=on 2.25pt off 1.50pt] (49.028,19.241)--(62.140,28.932);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (52.177,17.245) .. controls (52.177,17.001) and (51.980,16.803) .. (51.736,16.803) .. controls (51.492,16.803) and (51.294,17.001) .. (51.294,17.245) .. controls (51.294,17.489) and (51.492,17.687) .. (51.736,17.687) .. controls (51.980,17.687) and (52.177,17.489) .. (52.177,17.245) -- cycle;\endgroup
\node at (11.972,41.616) {\color[HTML]{00586F}\footnotesize $A_0$};
\node at (36.913,66.415) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (12.684,16.248) {\color[HTML]{00586F}\footnotesize $B_0$};
\node at (37.341,4.133) {\color[HTML]{00586F}\footnotesize $B_1$};
\node at (19.383,23.801) {\color[HTML]{B25813}\footnotesize $S_0$};
\node at (64.990,27.792) {\color[HTML]{B25813}\footnotesize $S_1$};
\node at (38.909,44.039) {\footnotesize $O$};
\node at (48.173,16.105) {\footnotesize $O'$};}
\DefFig{MB4_147.33}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (45.494,27.468)--(100.716,15.737);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (16.881,56.366)--(81.545,92.990);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (16.881,56.366)--(45.494,27.468);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (16.881,56.366)--(100.716,15.737);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (45.494,27.468)--(81.545,92.990);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (45.494,27.468)--(26.323,104.721);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (26.323,104.721)--(81.545,92.990);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (81.545,92.990)--(100.716,15.737);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (16.881,56.366)--(26.323,104.721);\endgroup
\node at (44.635,20.887) {\color[HTML]{00586F}\footnotesize $A_0$};
\node at (105.580,8.584) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (9.728,53.791) {\color[HTML]{00586F}\footnotesize $B_0$};
\node at (86.982,98.141) {\color[HTML]{00586F}\footnotesize $B_1$};
\node at (24.607,110.444) {\color[HTML]{B25813}\footnotesize $Q$};}
\DefFig{MB4_148.33*}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (12.393,9.804)--(70.845,8.324);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (19.792,18.127)--(64.371,21.457);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (12.393,9.804)--(19.792,18.127);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (19.792,18.127)--(19.577,9.622);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (70.845,8.324)--(64.371,21.457);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.34pt] (64.371,21.457)--(64.043,8.496);\endgroup
\node at (9.064,7.029) {\color[HTML]{00586F}\footnotesize $A_0$};
\node at (19.792,22.567) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (72.880,4.994) {\color[HTML]{00586F}\footnotesize $B_0$};
\node at (66.591,25.896) {\color[HTML]{00586F}\footnotesize $B_1$};}
\DefFig{MB4_158.34}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (7.351,27.983)--(54.898,62.843);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (29.644,27.704)--(54.898,62.843);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (29.644,27.704)--(54.780,47.073);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (7.351,27.983)--(54.780,47.073);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (7.351,27.983)--(64.265,27.271);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (7.351,27.983)--(47.784,5.217);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (45.888,27.501)--(54.780,47.073);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (54.780,47.073)--(54.898,62.843);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (29.644,27.704)--(21.717,38.515);\endgroup
\node at (4.743,27.983) {\footnotesize $S$};
\node at (29.406,25.137) {\footnotesize $P$};
\node at (55.017,66.044) {\footnotesize $P'$};
\node at (49.563,3.557) {\footnotesize $O$};
\node at (57.270,46.954) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (45.650,24.900) {\color[HTML]{00586F}\footnotesize $R$};
\node at (19.090,39.958) {\color[HTML]{B25813}\footnotesize $p$};}
\DefFig{MB4_166.35}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.45pt] (36.215,24.591) .. controls (36.215,16.429) and (29.598,9.813) .. (21.437,9.813) .. controls (13.275,9.813) and (6.659,16.429) .. (6.659,24.591) .. controls (6.659,32.753) and (13.275,39.369) .. (21.437,39.369) .. controls (29.598,39.369) and (36.215,32.753) .. (36.215,24.591);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.35pt,dash pattern=on 2.25pt off 1.50pt] (21.437,58.995)--(21.437,46.729);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (36.215,24.591)--(32.476,24.591);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.48pt] (32.476,24.591)--(33.645,24.083);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.48pt] (32.476,24.591)--(33.645,25.099);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (31.143,14.885)--(32.630,13.398);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (31.886,14.141)--(28.169,10.424);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.48pt] (28.169,10.424)--(29.354,10.891);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.48pt] (28.169,10.424)--(28.636,11.610);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (21.437,9.813)--(21.437,2.687);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.48pt] (21.437,2.687)--(21.945,4.089);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.48pt] (21.437,2.687)--(20.929,4.089);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (11.731,14.885)--(10.244,13.398);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (10.987,14.141)--(14.704,10.424);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.48pt] (14.704,10.424)--(14.238,11.610);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.48pt] (14.704,10.424)--(13.519,10.891);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (6.659,24.591)--(10.397,24.591);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.48pt] (10.397,24.591)--(9.229,25.099);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.48pt] (10.397,24.591)--(9.229,24.083);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (11.731,34.297)--(10.244,35.784);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (10.987,35.040)--(14.704,38.758);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.48pt] (14.704,38.758)--(13.519,38.291);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.48pt] (14.704,38.758)--(14.238,37.572);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (21.437,39.369)--(21.437,46.495);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.48pt] (21.437,46.495)--(20.929,45.093);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.48pt] (21.437,46.495)--(21.945,45.093);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (31.143,34.297)--(32.630,35.784);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (31.886,35.040)--(28.169,38.758);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.48pt] (28.169,38.758)--(28.636,37.572);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.48pt] (28.169,38.758)--(29.354,38.291);\endgroup
\node at (21.378,36.916) {\color[HTML]{00586F}\footnotesize $N$};
\node at (38.201,24.416) {\color[HTML]{00586F}\footnotesize $L$};
\node at (21.729,12.149) {\color[HTML]{00586F}\footnotesize $V$};
\node at (4.322,24.649) {\color[HTML]{00586F}\footnotesize $E$};
\node at (20.911,23.014) {\footnotesize $\mathit{Earth}$};
\node at (21.262,64.485) {\footnotesize $\rotatebox{90}{\textit{Sun}}$};}
\DefFig{MB4_168.36_a}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (13.420,65.759)--(13.420,16.775);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (12.212,65.759)--(14.628,65.759);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (12.212,16.775)--(14.628,16.775);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (12.212,27.243)--(14.628,27.243);\endgroup
\node at (9.931,65.088) {\footnotesize $S$};
\node at (13.420,13.957) {\color[HTML]{00586F}\footnotesize $T$};
\node at (9.931,27.243) {\color[HTML]{B25813}\footnotesize $L$};}
\DefFig{MB4_168.b}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (6.307,65.759)--(6.307,6.307);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (5.100,65.759)--(7.515,65.759);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (5.100,16.775)--(7.515,16.775);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (5.100,6.307)--(7.515,6.307);\endgroup
\node at (9.797,65.088) {\footnotesize $S$};
\node at (9.797,16.775) {\color[HTML]{00586F}\footnotesize $T$};
\node at (6.307,3.489) {\color[HTML]{B25813}\footnotesize $L$};}
\DefFig{MB4_169.37_und_37*}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (10.229,91.081)--(10.229,23.653);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (10.229,91.081)--(35.330,32.327);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (10.229,9.734)--(10.229,23.653);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (35.330,32.327)--(35.330,46.246);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (26.465,53.077)--(26.465,39.158);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (10.229,23.653)--(26.465,53.077);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (26.465,53.077)--(35.330,46.246);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (10.229,9.734)--(26.465,39.158);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (35.330,32.327)--(26.465,39.158);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (10.229,9.734)--(35.330,32.327);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (51.550,90.961)--(51.550,20.988);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (51.550,90.961)--(84.854,15.792);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (51.550,8.745)--(51.550,20.988);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (84.854,15.792)--(84.854,28.035);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (79.894,26.986)--(79.894,14.743);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (51.550,20.988)--(84.854,28.035);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (51.550,8.745)--(79.894,14.743);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (84.854,15.792)--(79.894,14.743);\endgroup
\node at (10.165,94.928) {\footnotesize $S$};
\node at (9.017,5.574) {\footnotesize $T$};
\node at (37.873,30.331) {\footnotesize $L$};
\node at (28.855,56.235) {\footnotesize $M$};
\node at (6.722,22.297) {\color[HTML]{00586F}\footnotesize $U$};
\node at (38.201,47.710) {\color[HTML]{00586F}\footnotesize $O$};
\node at (22.953,38.856) {\color[HTML]{B25813}\footnotesize $N$};
\node at (52.136,95.092) {\footnotesize $S$};
\node at (49.677,5.246) {\footnotesize $T$};
\node at (87.714,13.280) {\footnotesize $L$};
\node at (74.926,29.019) {\footnotesize $M$};
\node at (48.038,20.658) {\color[HTML]{00586F}\footnotesize $U$};
\node at (86.402,30.987) {\color[HTML]{00586F}\footnotesize $O$};
\node at (78.861,11.477) {\color[HTML]{B25813}\footnotesize $N$};}
\DefFig{MB4_175.38}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (57.040,28.798) .. controls (57.040,15.969) and (45.500,5.569) .. (31.264,5.569) .. controls (17.029,5.569) and (5.489,15.969) .. (5.489,28.798) .. controls (5.489,41.628) and (17.029,52.028) .. (31.264,52.028) .. controls (45.500,52.028) and (57.040,41.628) .. (57.040,28.798);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (31.821,28.798)--(57.040,28.798);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (30.708,28.798)--(5.489,28.798);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (31.264,28.241)--(31.264,5.569);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (31.264,29.355)--(31.264,52.028);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.45pt] (31.821,28.798) .. controls (31.821,28.491) and (31.572,28.241) .. (31.264,28.241) .. controls (30.957,28.241) and (30.708,28.491) .. (30.708,28.798) .. controls (30.708,29.106) and (30.957,29.355) .. (31.264,29.355) .. controls (31.572,29.355) and (31.821,29.106) .. (31.821,28.798);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (31.264,83.213)--(31.264,54.414);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (36.038,53.046) .. controls (32.856,53.396) and (29.673,53.396) .. (26.491,53.046);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.48pt] (26.491,53.046)--(28.634,52.482);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.48pt] (26.491,53.046)--(28.460,54.063);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (26.491,4.550) .. controls (29.673,4.200) and (32.856,4.200) .. (36.038,4.550);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.48pt] (36.038,4.550)--(33.895,5.115);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.48pt] (36.038,4.550)--(34.069,3.534);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (15.183,45.471)--(13.526,47.189);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (11.410,41.799)--(9.413,43.106);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (15.183,12.126)--(13.526,10.408);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (11.410,15.798)--(9.413,14.491);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (47.346,45.471)--(49.003,47.189);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (51.119,41.799)--(53.115,43.106);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (47.346,12.126)--(49.003,10.408);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (51.119,15.798)--(53.115,14.491);\endgroup
\node at (14.001,43.118) {\footnotesize $A$};
\node at (15.592,15.274) {\footnotesize $B$};
\node at (48.846,14.956) {\footnotesize $C$};
\node at (47.255,43.913) {\footnotesize $D$};
\node at (12.729,51.073) {\color[HTML]{00586F}\footnotesize $M$};
\node at (12.569,7.160) {\color[HTML]{00586F}\footnotesize $M$};
\node at (50.119,7.160) {\color[HTML]{00586F}\footnotesize $M$};
\node at (50.755,50.914) {\color[HTML]{00586F}\footnotesize $M$};
\node at (8.114,46.300) {\color[HTML]{B25813}\footnotesize $W$};
\node at (7.319,11.774) {\color[HTML]{B25813}\footnotesize $W$};
\node at (57.119,12.251) {\color[HTML]{B25813}\footnotesize $W$};
\node at (56.483,46.459) {\color[HTML]{B25813}\footnotesize $W$};
\node at (24.662,25.616) {\footnotesize $\mathit{Earth}$};
\node at (31.026,90.532) {\footnotesize $\rotatebox{90}{\textit{Sun}}$};}
\DefFig{MB4_195.39}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (9.383,5.462)--(76.466,4.762);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.48pt] (76.466,4.762)--(74.236,5.765);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.48pt] (76.466,4.762)--(74.215,3.805);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (9.383,5.462)--(45.655,50.695);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (9.383,5.462)--(61.817,38.401);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (63.398,32.911) .. controls (63.398,27.211) and (58.778,22.591) .. (53.078,22.591) .. controls (47.378,22.591) and (42.758,27.211) .. (42.758,32.911) .. controls (42.758,38.611) and (47.378,43.231) .. (53.078,43.231) .. controls (58.778,43.231) and (63.398,38.611) .. (63.398,32.911);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (48.110,40.820)--(47.067,42.480);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (58.046,25.002)--(59.089,23.342);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (9.383,5.462)--(56.538,42.634);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (56.538,42.634)--(53.078,32.911);\endgroup
\node at (6.302,4.762) {\footnotesize $T$};
\node at (70.864,7.423) {\footnotesize $X$};
\node at (47.056,53.358) {\footnotesize $S$};
\node at (53.218,30.390) {\color[HTML]{00586F}\footnotesize $c$};
\node at (64.422,40.054) {\color[HTML]{00586F}\footnotesize $C_0$};
\node at (44.675,44.675) {\color[HTML]{00586F}\footnotesize $C_1$};
\node at (43.135,23.388) {\color[HTML]{00586F}\footnotesize $C_2$};
\node at (61.341,21.147) {\color[HTML]{00586F}\footnotesize $C_3$};
\node at (56.859,45.375) {\color[HTML]{B25813}\footnotesize $C$};}
\DefFig{MB4_212.40}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (6.742,1.942)--(5.627,1.960);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (8.562,117.097)--(7.447,117.115);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.44pt] (6.185,1.951)--(8.004,117.106);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (7.030,20.185)--(5.915,20.203);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (7.319,38.428)--(6.204,38.446);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (7.607,56.671)--(6.492,56.688);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (7.895,74.914)--(6.780,74.931);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (8.183,93.156)--(7.068,93.174);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (8.472,111.399)--(7.357,111.417);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (6.832,7.640)--(5.717,7.658);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (7.070,22.718)--(5.955,22.735);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (7.329,39.061)--(6.214,39.079);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (7.905,75.547)--(6.790,75.564);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (8.223,95.689)--(7.108,95.706);\endgroup
\node at (3.335,1.951) {\color[HTML]{00586F}\footnotesize ${}_3A$};
\node at (10.854,117.106) {\color[HTML]{B25813}\footnotesize $B_3$};
\node at (3.623,20.194) {\color[HTML]{00586F}\footnotesize ${}_2A$};
\node at (3.912,38.437) {\color[HTML]{00586F}\footnotesize ${}_1A$};
\node at (4.200,56.680) {\color[HTML]{00586F}\footnotesize $A$};
\node at (4.488,74.922) {\color[HTML]{00586F}\footnotesize $A_1$};
\node at (4.776,93.165) {\color[HTML]{00586F}\footnotesize $A_2$};
\node at (5.065,111.408) {\color[HTML]{00586F}\footnotesize $A_3$};
\node at (9.124,7.649) {\color[HTML]{B25813}\footnotesize ${}_3B$};
\node at (9.362,22.726) {\color[HTML]{B25813}\footnotesize ${}_2B$};
\node at (9.621,39.070) {\color[HTML]{B25813}\footnotesize ${}_1B$};
\node at (10.197,75.556) {\color[HTML]{B25813}\footnotesize $B_1$};
\node at (10.515,95.698) {\color[HTML]{B25813}\footnotesize $B_2$};}
\DefFig{MB4_215.37_und_37*}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (11.422,92.189)--(10.615,23.486);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (10.615,23.486)--(10.443,8.811);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (11.422,92.189)--(35.407,33.286);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (27.444,52.842)--(27.272,38.167);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (35.407,33.286)--(35.579,47.961);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (10.443,8.811)--(35.407,33.286);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (10.443,8.811)--(27.272,38.167);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (10.615,23.486)--(27.444,52.842);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (27.444,52.842)--(35.579,47.961);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (35.407,33.286)--(27.272,38.167);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (53.192,91.700)--(52.082,20.745);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (52.082,20.745)--(51.887,8.322);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (53.192,91.700)--(85.826,15.664);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (80.963,26.993)--(80.769,14.570);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (85.826,15.664)--(86.020,28.087);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (51.887,8.322)--(80.769,14.570);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (52.082,20.745)--(86.020,28.087);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (85.826,15.664)--(80.769,14.570);\endgroup
\node at (11.095,95.942) {\footnotesize $S$};
\node at (29.370,56.293) {\footnotesize $M$};
\node at (9.301,5.221) {\footnotesize $T$};
\node at (53.682,95.616) {\footnotesize $S$};
\node at (75.546,29.860) {\footnotesize $M$};
\node at (50.745,4.895) {\footnotesize $T$};
\node at (7.016,22.028) {\color[HTML]{00586F}\footnotesize $U$};
\node at (38.181,49.603) {\color[HTML]{00586F}\footnotesize $O$};
\node at (48.624,20.885) {\color[HTML]{00586F}\footnotesize $U$};
\node at (87.457,30.675) {\color[HTML]{00586F}\footnotesize $O$};
\node at (23.986,38.834) {\color[HTML]{B25813}\footnotesize $N$};
\node at (38.018,31.002) {\color[HTML]{B25813}\footnotesize $L$};
\node at (79.299,11.095) {\color[HTML]{B25813}\footnotesize $N$};
\node at (88.273,12.238) {\color[HTML]{B25813}\footnotesize $L$};}
\DefFig{MB4_219.41}{%
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.44pt] (7.276,6.437) .. controls (22.285,17.768) and (40.596,23.863) .. (59.402,23.788) .. controls (78.207,23.712) and (96.468,17.469) .. (111.385,6.017);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.44pt] (7.276,6.437) .. controls (23.454,14.513) and (41.300,18.683) .. (59.381,18.610) .. controls (77.462,18.537) and (95.274,14.224) .. (111.385,6.017);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (10.495,30.505) .. controls (23.943,31.615) and (37.467,29.632) .. (50.031,24.708) .. controls (62.595,19.784) and (73.865,12.050) .. (82.979,2.099);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (29.880,29.971) .. controls (31.464,25.333) and (32.973,20.670) .. (34.405,15.983);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (52.816,23.561) .. controls (53.445,21.947) and (53.756,20.227) .. (53.732,18.495);\endgroup
\node at (30.365,33.024) {\footnotesize $E$};
\node at (5.877,3.358) {\footnotesize $M$};
\node at (111.525,3.358) {\footnotesize $N$};
\node at (35.682,23.229) {\color[HTML]{B25813}\footnotesize $L$};
\node at (53.034,26.447) {\color[HTML]{B25813}\footnotesize $K$};
\node at (34.423,12.454) {\color[HTML]{00586F}\footnotesize $L_0$};
\node at (61.989,14.973) {\color[HTML]{00586F}\footnotesize $K_0$};
\node at (53.733,15.532) {\color[HTML]{00586F}\footnotesize $O$};}
\DefFig{MB4_228.42}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (94.541,52.340) .. controls (94.541,27.923) and (74.748,8.130) .. (50.331,8.130) .. controls (25.914,8.130) and (6.120,27.923) .. (6.120,52.340) .. controls (6.120,76.757) and (25.914,96.551) .. (50.331,96.551) .. controls (74.748,96.551) and (94.541,76.757) .. (94.541,52.340);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.44pt] (84.713,80.133) .. controls (73.516,85.106) and (60.875,85.764) .. (49.221,81.982) .. controls (37.567,78.199) and (27.723,70.241) .. (21.581,59.639) .. controls (15.439,49.038) and (13.433,36.539) .. (15.948,24.548);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (22.538,86.723)--(78.123,17.958);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (50.331,52.340)--(94.540,51.942);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (50.331,52.340)--(49.933,8.131);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (68.725,90.930)--(69.982,93.568);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (50.331,52.340)--(69.342,40.134);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (69.342,40.134)--(60.207,40.122);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (69.342,40.134)--(63.811,35.664);\endgroup
\node at (52.797,56.085) {\footnotesize $E$};
\node at (19.548,89.883) {\footnotesize $F$};
\node at (81.844,16.077) {\footnotesize $H$};
\node at (97.738,51.701) {\footnotesize $O$};
\node at (49.509,4.385) {\footnotesize $X$};
\node at (74.720,95.181) {\footnotesize $S$};
\node at (89.517,81.114) {\color[HTML]{00586F}\footnotesize $K$};
\node at (11.875,21.375) {\color[HTML]{00586F}\footnotesize $K'$};
\node at (32.519,68.691) {\color[HTML]{00586F}\footnotesize $G$};
\node at (56.451,38.547) {\color[HTML]{00586F}\footnotesize $p$};
\node at (72.527,40.922) {\color[HTML]{B25813}\footnotesize $P$};
\node at (61.383,32.519) {\color[HTML]{B25813}\footnotesize $Q$};}
\DefFig{MB4_277.43}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (3.812,42.788) .. controls (10.513,47.801) and (18.580,50.660) .. (26.943,50.985) .. controls (35.306,51.310) and (43.570,49.086) .. (50.641,44.608) .. controls (57.711,40.129) and (63.254,33.609) .. (66.535,25.909) .. controls (69.816,18.210) and (70.679,9.695) .. (69.011,1.493);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (3.812,40.206) .. controls (10.123,46.849) and (18.454,51.218) .. (27.507,52.632) .. controls (36.560,54.047) and (45.827,52.427) .. (53.863,48.025) .. controls (61.900,43.623) and (68.254,36.687) .. (71.937,28.297) .. controls (75.620,19.906) and (76.424,10.534) .. (74.225,1.638);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (28.894,9.836)--(37.501,12.910);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (37.501,12.910)--(40.943,20.779);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (40.943,20.779)--(28.894,9.836);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (28.894,9.836)--(75.370,9.222);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (37.501,12.910)--(75.370,9.222);\endgroup
\node at (26.066,9.467) {\footnotesize $E$};
\node at (40.452,15.246) {\footnotesize $P$};
\node at (42.050,23.730) {\footnotesize $P'$};
\node at (15.861,52.255) {\footnotesize $K$};
\node at (67.747,6.639) {\color[HTML]{00586F}\footnotesize $O$};
\node at (78.444,8.976) {\color[HTML]{B25813}\footnotesize $O_1$};}
\DefFig{MB4_280.44}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (56.219,13.162)--(17.301,8.325);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (56.219,13.162)--(38.191,57.606);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (56.219,13.162)--(26.220,29.365);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (17.301,8.325)--(38.191,57.606);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (8.902,11.885)--(49.464,52.828);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (17.301,8.325)--(8.902,11.885);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (38.191,57.606)--(49.464,52.828);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (17.301,8.325)--(49.464,52.828);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (38.191,57.606)--(8.902,11.885);\endgroup
\node at (15.982,4.137) {\color[HTML]{00586F}\footnotesize $P$};
\node at (39.297,63.176) {\color[HTML]{00586F}\footnotesize $P'$};
\node at (6.017,9.589) {\color[HTML]{B25813}\footnotesize $Q$};
\node at (52.835,53.399) {\color[HTML]{B25813}\footnotesize $Q'$};
\node at (24.067,30.836) {\footnotesize $N$};
\node at (59.980,12.974) {\footnotesize $E$};}
\DefFig{MB4_290.45}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (28.230,63.151)--(60.683,20.950);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (33.179,56.717)--(72.331,56.717);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (28.230,63.151)--(9.163,51.993);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (9.770,50.954)--(8.555,53.031);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (60.683,20.950)--(32.392,4.394);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (33.000,3.356)--(31.785,5.433);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.62pt] (73.801,55.513) .. controls (73.801,57.118) and (73.133,58.588) .. (72.464,57.920);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (72.785,57.987) .. controls (72.785,57.861) and (72.684,57.759) .. (72.558,57.759) .. controls (72.432,57.759) and (72.331,57.861) .. (72.331,57.987) .. controls (72.331,58.112) and (72.432,58.214) .. (72.558,58.214) .. controls (72.684,58.214) and (72.785,58.112) .. (72.785,57.987) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.62pt] (73.801,55.513) .. controls (73.801,57.118) and (74.470,58.588) .. (75.138,57.920);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (75.272,57.987) .. controls (75.272,57.861) and (75.170,57.759) .. (75.045,57.759) .. controls (74.919,57.759) and (74.817,57.861) .. (74.817,57.987) .. controls (74.817,58.112) and (74.919,58.214) .. (75.045,58.214) .. controls (75.170,58.214) and (75.272,58.112) .. (75.272,57.987) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.71pt] (73.801,56.449)--(73.801,55.380);\endgroup
\node at (28.344,65.779) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (63.774,20.590) {\color[HTML]{00586F}\footnotesize $Q'$};
\node at (6.016,49.736) {\color[HTML]{B25813}\footnotesize $P$};
\node at (29.280,3.476) {\color[HTML]{B25813}\footnotesize $P'$};
\node at (30.349,55.886) {\footnotesize $S$};}
\DefFig{MB4_306.46}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (7.084,5.809)--(23.943,62.902);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (23.943,62.902)--(30.035,16.717);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (30.035,16.717)--(7.084,5.809);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (34.639,24.368)--(23.943,62.902);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (30.035,16.717)--(34.639,24.368);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (34.639,24.368)--(29.121,23.640);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (30.035,16.717)--(11.887,22.076);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (34.639,24.368)--(14.334,30.363);\endgroup
\node at (5.525,3.258) {\footnotesize $S$};
\node at (32.726,15.017) {\footnotesize $P$};
\node at (24.509,66.869) {\footnotesize $P'$};
\node at (37.260,24.226) {\footnotesize $Q$};
\node at (25.926,22.809) {\color[HTML]{B25813}\footnotesize $F$};
\node at (9.067,21.959) {\color[HTML]{B25813}\footnotesize $G$};
\node at (11.759,30.885) {\color[HTML]{B25813}\footnotesize $H$};}
\DefFig{MB4_315.47}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (68.976,43.975)--(55.418,58.522);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (68.976,43.975)--(29.897,7.552);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (68.976,43.975)--(56.339,63.530);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (68.976,43.975)--(8.779,5.071);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (55.418,58.522)--(56.339,63.530);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (68.976,43.975)--(45.819,4.944);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (46.545,4.513)--(45.093,5.374);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (29.897,7.552)--(24.110,14.979);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (29.897,7.552)--(16.444,10.025);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (29.897,7.552)--(8.779,5.071);\endgroup
\node at (53.054,56.912) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (32.315,6.511) {\color[HTML]{00586F}\footnotesize $M$};
\node at (56.671,66.438) {\color[HTML]{B25813}\footnotesize $R$};
\node at (6.270,5.185) {\color[HTML]{B25813}\footnotesize $M'$};
\node at (71.382,44.252) {\footnotesize $P$};
\node at (13.746,11.575) {\footnotesize $N$};
\node at (22.186,16.881) {\footnotesize $O$};
\node at (44.614,2.532) {\footnotesize $S$};}
\DefFig{MB4_317.48}{%
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.47pt] (20.158,5.155)--(21.662,11.502);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (21.662,11.502)--(32.823,58.594);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.56pt] (19.202,5.382)--(21.113,4.929);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.47pt] (21.662,11.502)--(22.356,17.988);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (22.356,17.988)--(26.816,59.669);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.56pt] (20.694,11.668)--(22.630,11.337);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.48pt] (32.823,58.594) .. controls (30.842,59.063) and (28.837,59.422) .. (26.816,59.669);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.47pt] (22.356,17.988)--(22.076,24.505);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (22.076,24.505)--(20.553,59.931);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.56pt] (21.375,18.019)--(23.338,17.957);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.48pt] (26.816,59.669) .. controls (24.736,59.891) and (22.644,59.979) .. (20.553,59.931);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (22.076,24.505)--(14.240,59.178);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.56pt] (21.095,24.463)--(23.057,24.547);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.48pt] (20.553,59.931) .. controls (18.432,59.840) and (16.322,59.588) .. (14.240,59.178);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.48pt] (32.823,58.594) .. controls (34.266,58.252) and (35.694,57.851) .. (37.105,57.394);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.48pt] (14.240,59.178) .. controls (12.297,58.739) and (10.395,58.137) .. (8.553,57.379);\endgroup
\node at (14.589,62.143) {\color[HTML]{00586F}\footnotesize $P_3$};
\node at (20.481,63.125) {\color[HTML]{00586F}\footnotesize $P_2$};
\node at (27.494,62.564) {\color[HTML]{00586F}\footnotesize $P_1$};
\node at (34.228,61.161) {\color[HTML]{00586F}\footnotesize $P_0$};
\node at (17.114,24.829) {\color[HTML]{B25813}\footnotesize $M_3$};
\node at (16.974,18.236) {\color[HTML]{B25813}\footnotesize $M_2$};
\node at (16.553,12.064) {\color[HTML]{B25813}\footnotesize $M_1$};
\node at (15.290,5.611) {\color[HTML]{B25813}\footnotesize $M_0$};}
\DefFig{MB4_318.49}{%
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.46pt,dash pattern=on 2.25pt off 1.50pt] (66.143,34.124) .. controls (66.143,18.040) and (53.105,5.002) .. (37.021,5.002) .. controls (20.937,5.002) and (7.899,18.040) .. (7.899,34.124) .. controls (7.899,50.208) and (20.937,63.247) .. (37.021,63.247) .. controls (53.105,63.247) and (66.143,50.208) .. (66.143,34.124);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.45pt] (42.206,34.124) .. controls (42.206,31.260) and (39.885,28.939) .. (37.021,28.939) .. controls (34.157,28.939) and (31.836,31.260) .. (31.836,34.124) .. controls (31.836,36.988) and (34.157,39.309) .. (37.021,39.309) .. controls (39.885,39.309) and (42.206,36.988) .. (42.206,34.124);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.51pt] (41.248,34.898)--(43.005,35.219);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.51pt] (37.021,38.421)--(37.021,40.207);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.51pt] (32.794,33.351)--(31.037,33.029);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.51pt] (37.021,29.827)--(37.021,28.041);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (37.079,48.570) .. controls (37.079,48.570) and (37.330,47.508) .. (37.330,47.508) .. controls (37.330,47.508) and (38.375,47.821) .. (38.375,47.821) .. controls (38.375,47.821) and (37.581,47.073) .. (37.581,47.073) .. controls (37.581,47.073) and (38.375,46.325) .. (38.375,46.325) .. controls (38.375,46.325) and (37.330,46.638) .. (37.330,46.638) .. controls (37.330,46.638) and (37.079,45.576) .. (37.079,45.576) .. controls (37.079,45.576) and (36.828,46.638) .. (36.828,46.638) .. controls (36.828,46.638) and (35.783,46.325) .. (35.783,46.325) .. controls (35.783,46.325) and (36.577,47.073) .. (36.577,47.073) .. controls (36.577,47.073) and (35.783,47.821) .. (35.783,47.821) .. controls (35.783,47.821) and (36.828,47.508) .. (36.828,47.508) .. controls (36.828,47.508) and (37.079,48.570) .. (37.079,48.570) -- cycle;\endgroup
\node at (35.631,65.854) {\color[HTML]{00586F}\footnotesize $A$};
\node at (5.697,39.300) {\color[HTML]{00586F}\footnotesize $B$};
\node at (37.851,2.704) {\color[HTML]{00586F}\footnotesize $C$};
\node at (68.461,28.775) {\color[HTML]{00586F}\footnotesize $D$};
\node at (44.707,35.534) {\color[HTML]{B25813}\footnotesize $a$};
\node at (37.079,42.100) {\color[HTML]{B25813}\footnotesize $b$};
\node at (29.161,33.120) {\color[HTML]{B25813}\footnotesize $c$};
\node at (37.272,26.071) {\color[HTML]{B25813}\footnotesize $d$};
\node at (33.796,47.604) {\footnotesize $S$};}
\DefFig{MB4_322.1}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (126.564,3.244) .. controls (128.325,8.703) and (129.210,14.403) .. (129.187,20.135) .. controls (129.131,34.630) and (123.280,48.509) .. (112.923,58.718) .. controls (102.565,68.927) and (88.550,74.631) .. (73.959,74.574) .. controls (66.497,74.544) and (59.119,73.007) .. (52.274,70.056) .. controls (45.428,67.105) and (39.259,62.801) .. (34.140,57.406) .. controls (24.467,47.211) and (19.104,33.715) .. (19.159,19.704) .. controls (19.180,14.229) and (20.030,8.787) .. (21.679,3.563);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.43pt,dash pattern=on 2.25pt off 1.50pt] (129.187,20.135) .. controls (126.537,30.689) and (120.307,39.950) .. (111.363,46.629) .. controls (102.419,53.309) and (91.204,57.076) .. (79.278,57.407) .. controls (64.719,57.811) and (50.084,53.069) .. (38.338,44.144) .. controls (29.747,37.615) and (23.106,29.153) .. (19.159,19.704);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (19.159,19.704)--(129.187,20.135);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (73.959,74.574)--(74.173,19.920);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (34.140,57.406)--(34.288,19.764);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (34.140,57.406)--(86.944,7.961);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (86.944,7.961)--(98.379,20.014);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (34.140,57.406)--(98.379,20.014);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (49.967,19.825)--(61.403,31.878);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.37pt] (34.140,57.406)--(8.631,30.520);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.51pt] (8.046,31.068)--(9.215,29.973);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (73.959,74.574)--(79.278,57.407);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (79.278,57.407)--(74.173,19.920);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (79.278,57.407)--(98.379,20.014);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (34.140,57.406)--(38.338,44.144);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (38.338,44.144)--(34.288,19.764);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (38.338,44.144)--(49.967,19.825);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (38.338,44.144)--(98.379,20.014);\endgroup
\node at (15.215,19.920) {\footnotesize $A$};
\node at (33.633,15.916) {\footnotesize $M$};
\node at (50.049,15.916) {\footnotesize $F$};
\node at (71.270,15.916) {\footnotesize $C$};
\node at (101.700,16.216) {\footnotesize $S$};
\node at (133.231,19.920) {\footnotesize $B$};
\node at (30.830,60.360) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (5.606,27.427) {\color[HTML]{00586F}\footnotesize $R$};
\node at (61.861,25.825) {\color[HTML]{00586F}\footnotesize $K$};
\node at (87.586,3.604) {\color[HTML]{00586F}\footnotesize $L$};
\node at (74.073,77.276) {\color[HTML]{00586F}\footnotesize $E$};
\node at (39.569,48.478) {\color[HTML]{B25813}\footnotesize $P$};
\node at (81.227,58.765) {\color[HTML]{B25813}\footnotesize $D$};}
\DefFig{MB4_446.unnumbered}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (6.410,88.371) .. controls (25.432,99.670) and (47.192,105.528) .. (69.316,105.306) .. controls (91.440,105.084) and (113.078,98.790) .. (131.869,87.111);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (35.142,95.697) .. controls (41.944,97.732) and (48.917,99.137) .. (55.976,99.897);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (55.976,99.897)--(56.090,97.528);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (56.090,97.528)--(57.120,97.528);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (57.120,97.528)--(57.120,94.667);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (57.120,94.667)--(55.289,94.667);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (55.289,94.667)--(55.174,95.468);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (55.174,95.468)--(41.553,93.636);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (41.553,93.636)--(41.553,91.461);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (41.553,91.461)--(39.721,91.461);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (39.721,91.461)--(39.721,85.738);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (39.721,85.738)--(35.142,85.738);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (35.142,85.738)--(35.142,95.697);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,95.487)--(35.441,95.786);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,94.961)--(36.185,96.003);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,94.435)--(36.921,96.213);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,93.909)--(37.650,96.416);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,93.383)--(38.372,96.612);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,92.857)--(39.087,96.801);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,92.330)--(39.796,96.984);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,91.804)--(40.498,97.160);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,91.278)--(41.195,97.331);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,90.752)--(41.885,97.495);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,90.226)--(42.569,97.653);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,89.700)--(43.248,97.806);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,89.174)--(43.922,97.954);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,88.648)--(44.590,98.096);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,88.121)--(45.253,98.232);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,87.595)--(45.911,98.365);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,87.069)--(41.553,93.479);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (41.734,93.661)--(46.565,98.492);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,86.543)--(39.721,91.122);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (40.061,91.461)--(41.553,92.953);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (42.342,93.742)--(47.213,98.614);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.142,86.017)--(39.721,90.596);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (40.587,91.461)--(41.553,92.427);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (42.949,93.824)--(47.857,98.731);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.389,85.738)--(39.721,90.070);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (41.113,91.461)--(41.553,91.901);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (43.557,93.906)--(48.496,98.845);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (35.915,85.738)--(39.721,89.543);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (44.165,93.988)--(49.131,98.953);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (36.442,85.738)--(39.721,89.017);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (44.773,94.069)--(49.761,99.058);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (36.968,85.738)--(39.721,88.491);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (45.381,94.151)--(50.387,99.158);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (37.494,85.738)--(39.721,87.965);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (45.989,94.233)--(51.009,99.253);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (38.020,85.738)--(39.721,87.439);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (46.597,94.314)--(51.628,99.345);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (38.546,85.738)--(39.721,86.913);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (47.204,94.396)--(52.242,99.433);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (39.072,85.738)--(39.721,86.387);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (47.812,94.478)--(52.852,99.518);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (39.598,85.738)--(39.721,85.861);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (48.420,94.560)--(53.458,99.598);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (49.028,94.641)--(54.061,99.674);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (49.636,94.723)--(54.660,99.747);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (50.244,94.805)--(55.256,99.817);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (50.852,94.887)--(55.848,99.883);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (51.459,94.968)--(55.995,99.504);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (52.067,95.050)--(56.019,99.002);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (52.675,95.132)--(56.043,98.500);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (53.283,95.213)--(56.067,97.998);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (53.891,95.295)--(56.124,97.528);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (54.499,95.377)--(56.650,97.528);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (55.106,95.459)--(57.120,97.473);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (55.233,95.059)--(57.120,96.946);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (55.367,94.667)--(57.120,96.420);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (55.893,94.667)--(57.120,95.894);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (56.419,94.667)--(57.120,95.368);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (56.945,94.667)--(57.120,94.842);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (82.533,99.695) .. controls (89.681,98.816) and (96.733,97.272) .. (103.595,95.085);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (103.595,95.085)--(103.595,85.394);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (103.595,85.394)--(98.787,85.394);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (98.787,85.394)--(98.787,91.347);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (98.787,91.347)--(96.956,91.347);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (96.956,91.347)--(96.956,93.064);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (96.956,93.064)--(83.563,95.239);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (83.563,95.239)--(83.448,94.438);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (83.448,94.438)--(81.731,94.438);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (81.731,94.438)--(81.731,97.414);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (81.731,97.414)--(82.533,97.414);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (82.533,97.414)--(82.533,99.695);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (82.533,99.209)--(82.964,99.641);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (82.533,98.683)--(83.430,99.581);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (81.731,97.356)--(81.790,97.414);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (82.533,98.157)--(83.895,99.519);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (81.731,96.830)--(82.316,97.414);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (82.533,97.631)--(84.357,99.455);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (81.731,96.303)--(84.818,99.390);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (81.731,95.777)--(85.278,99.324);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (81.731,95.251)--(85.736,99.255);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (81.731,94.725)--(86.192,99.185);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (81.970,94.438)--(86.646,99.114);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (82.496,94.438)--(87.099,99.041);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (83.022,94.438)--(83.520,94.935);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (83.787,95.202)--(87.551,98.966);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (84.240,95.129)--(88.000,98.890);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (84.692,95.055)--(88.449,98.812);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (85.145,94.982)--(88.895,98.732);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (85.598,94.908)--(89.341,98.651);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (86.050,94.835)--(89.784,98.569);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (86.503,94.761)--(90.226,98.485);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (86.956,94.688)--(90.667,98.400);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (87.408,94.614)--(91.106,98.313);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (87.861,94.541)--(91.544,98.224);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (88.313,94.467)--(91.981,98.135);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (88.766,94.394)--(92.415,98.043);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (89.219,94.320)--(92.849,97.951);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (89.671,94.247)--(93.281,97.856);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (90.124,94.173)--(93.711,97.761);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (90.577,94.100)--(94.140,97.664);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (91.029,94.026)--(94.568,97.566);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (91.482,93.953)--(94.995,97.466);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (91.934,93.879)--(95.420,97.365);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (92.387,93.806)--(95.844,97.262);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (92.840,93.732)--(96.266,97.159);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (93.292,93.659)--(96.687,97.054);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (93.745,93.585)--(97.107,96.947);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (94.197,93.512)--(97.525,96.839);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (94.650,93.438)--(97.942,96.730);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (95.103,93.365)--(98.358,96.620);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (95.555,93.291)--(98.772,96.508);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (96.008,93.218)--(99.185,96.395);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (96.461,93.144)--(99.597,96.281);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (96.913,93.071)--(100.007,96.165);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (96.956,92.587)--(100.417,96.048);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (96.956,92.061)--(100.825,95.930);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (96.956,91.535)--(101.232,95.811);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (97.294,91.347)--(101.637,95.690);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (97.820,91.347)--(102.041,95.568);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (98.346,91.347)--(102.445,95.445);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (98.787,91.262)--(102.846,95.321);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (98.787,90.736)--(103.247,95.196);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (98.787,90.210)--(103.595,95.018);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (98.787,89.684)--(103.595,94.492);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (98.787,89.158)--(103.595,93.965);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (98.787,88.632)--(103.595,93.439);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (98.787,88.105)--(103.595,92.913);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (98.787,87.579)--(103.595,92.387);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (98.787,87.053)--(103.595,91.861);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (98.787,86.527)--(103.595,91.335);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (98.787,86.001)--(103.595,90.809);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (98.787,85.475)--(103.595,90.283);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (99.233,85.394)--(103.595,89.756);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (99.759,85.394)--(103.595,89.230);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (100.285,85.394)--(103.595,88.704);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (100.812,85.394)--(103.595,88.178);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (101.338,85.394)--(103.595,87.652);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (101.864,85.394)--(103.595,87.126);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (102.390,85.394)--(103.595,86.600);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (102.916,85.394)--(103.595,86.074);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (103.442,85.394)--(103.595,85.547);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (61.699,97.494)--(63.474,97.482);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (63.474,97.482)--(63.474,94.609);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (63.474,94.609)--(61.699,94.609);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (61.699,94.609)--(61.699,97.494);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (61.699,97.316)--(61.876,97.493);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (61.699,96.790)--(62.398,97.489);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (61.699,96.264)--(62.921,97.486);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (61.699,95.738)--(63.444,97.483);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (61.699,95.212)--(63.474,96.986);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (61.699,94.686)--(63.474,96.460);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (62.149,94.609)--(63.474,95.934);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (62.675,94.609)--(63.474,95.408);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (63.201,94.609)--(63.474,94.882);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (75.264,97.448)--(76.981,97.437);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (76.981,97.437)--(76.981,94.380);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (76.981,94.380)--(75.264,94.380);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (75.264,94.380)--(75.264,97.448);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (75.264,97.202)--(75.509,97.447);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (75.264,96.676)--(76.031,97.443);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (75.264,96.149)--(76.554,97.440);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (75.264,95.623)--(76.981,97.340);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (75.264,95.097)--(76.981,96.814);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (75.264,94.571)--(76.981,96.288);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (75.599,94.380)--(76.981,95.762);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (76.125,94.380)--(76.981,95.236);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.24pt] (76.652,94.380)--(76.981,94.710);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (57.120,97.528)--(61.699,97.507);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (57.120,95.777)--(61.699,95.727);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (63.474,97.499)--(75.264,97.444);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (63.474,95.707)--(75.264,95.577);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (76.981,97.436)--(81.731,97.414);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (76.981,95.558)--(81.731,95.506);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.18pt] (55.976,99.897) .. controls (64.807,100.846) and (73.717,100.779) .. (82.533,99.695);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (6.907,82.761) .. controls (6.907,82.613) and (6.787,82.494) .. (6.639,82.494) .. controls (6.491,82.494) and (6.371,82.613) .. (6.371,82.761) .. controls (6.371,82.909) and (6.491,83.029) .. (6.639,83.029) .. controls (6.787,83.029) and (6.907,82.909) .. (6.907,82.761) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (8.522,83.758) .. controls (8.522,83.610) and (8.402,83.491) .. (8.254,83.491) .. controls (8.106,83.491) and (7.986,83.610) .. (7.986,83.758) .. controls (7.986,83.906) and (8.106,84.026) .. (8.254,84.026) .. controls (8.402,84.026) and (8.522,83.906) .. (8.522,83.758) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (10.152,84.729) .. controls (10.152,84.581) and (10.032,84.461) .. (9.884,84.461) .. controls (9.736,84.461) and (9.616,84.581) .. (9.616,84.729) .. controls (9.616,84.877) and (9.736,84.997) .. (9.884,84.997) .. controls (10.032,84.997) and (10.152,84.877) .. (10.152,84.729) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (11.798,85.672) .. controls (11.798,85.525) and (11.678,85.405) .. (11.531,85.405) .. controls (11.383,85.405) and (11.263,85.525) .. (11.263,85.672) .. controls (11.263,85.820) and (11.383,85.940) .. (11.531,85.940) .. controls (11.678,85.940) and (11.798,85.820) .. (11.798,85.672) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (13.460,86.589) .. controls (13.460,86.441) and (13.340,86.321) .. (13.192,86.321) .. controls (13.044,86.321) and (12.924,86.441) .. (12.924,86.589) .. controls (12.924,86.737) and (13.044,86.857) .. (13.192,86.857) .. controls (13.340,86.857) and (13.460,86.737) .. (13.460,86.589) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (15.136,87.478) .. controls (15.136,87.330) and (15.016,87.211) .. (14.868,87.211) .. controls (14.720,87.211) and (14.600,87.330) .. (14.600,87.478) .. controls (14.600,87.626) and (14.720,87.746) .. (14.868,87.746) .. controls (15.016,87.746) and (15.136,87.626) .. (15.136,87.478) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (16.827,88.340) .. controls (16.827,88.192) and (16.707,88.072) .. (16.559,88.072) .. controls (16.411,88.072) and (16.291,88.192) .. (16.291,88.340) .. controls (16.291,88.488) and (16.411,88.608) .. (16.559,88.608) .. controls (16.707,88.608) and (16.827,88.488) .. (16.827,88.340) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (18.531,89.174) .. controls (18.531,89.026) and (18.411,88.906) .. (18.263,88.906) .. controls (18.115,88.906) and (17.995,89.026) .. (17.995,89.174) .. controls (17.995,89.322) and (18.115,89.442) .. (18.263,89.442) .. controls (18.411,89.442) and (18.531,89.322) .. (18.531,89.174) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (20.249,89.980) .. controls (20.249,89.832) and (20.129,89.712) .. (19.981,89.712) .. controls (19.833,89.712) and (19.713,89.832) .. (19.713,89.980) .. controls (19.713,90.128) and (19.833,90.248) .. (19.981,90.248) .. controls (20.129,90.248) and (20.249,90.128) .. (20.249,89.980) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (21.980,90.758) .. controls (21.980,90.610) and (21.860,90.490) .. (21.712,90.490) .. controls (21.564,90.490) and (21.444,90.610) .. (21.444,90.758) .. controls (21.444,90.906) and (21.564,91.026) .. (21.712,91.026) .. controls (21.860,91.026) and (21.980,90.906) .. (21.980,90.758) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (23.723,91.507) .. controls (23.723,91.359) and (23.603,91.239) .. (23.455,91.239) .. controls (23.307,91.239) and (23.187,91.359) .. (23.187,91.507) .. controls (23.187,91.655) and (23.307,91.775) .. (23.455,91.775) .. controls (23.603,91.775) and (23.723,91.655) .. (23.723,91.507) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (25.478,92.228) .. controls (25.478,92.080) and (25.358,91.960) .. (25.210,91.960) .. controls (25.062,91.960) and (24.942,92.080) .. (24.942,92.228) .. controls (24.942,92.376) and (25.062,92.496) .. (25.210,92.496) .. controls (25.358,92.496) and (25.478,92.376) .. (25.478,92.228) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (27.245,92.920) .. controls (27.245,92.772) and (27.125,92.652) .. (26.977,92.652) .. controls (26.829,92.652) and (26.709,92.772) .. (26.709,92.920) .. controls (26.709,93.068) and (26.829,93.188) .. (26.977,93.188) .. controls (27.125,93.188) and (27.245,93.068) .. (27.245,92.920) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (29.023,93.583) .. controls (29.023,93.435) and (28.903,93.315) .. (28.755,93.315) .. controls (28.607,93.315) and (28.487,93.435) .. (28.487,93.583) .. controls (28.487,93.731) and (28.607,93.851) .. (28.755,93.851) .. controls (28.903,93.851) and (29.023,93.731) .. (29.023,93.583) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (30.812,94.216) .. controls (30.812,94.068) and (30.692,93.948) .. (30.544,93.948) .. controls (30.396,93.948) and (30.276,94.068) .. (30.276,94.216) .. controls (30.276,94.364) and (30.396,94.484) .. (30.544,94.484) .. controls (30.692,94.484) and (30.812,94.364) .. (30.812,94.216) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (32.610,94.821) .. controls (32.610,94.673) and (32.490,94.553) .. (32.342,94.553) .. controls (32.194,94.553) and (32.075,94.673) .. (32.075,94.821) .. controls (32.075,94.969) and (32.194,95.089) .. (32.342,95.089) .. controls (32.490,95.089) and (32.610,94.969) .. (32.610,94.821) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (34.419,95.396) .. controls (34.419,95.248) and (34.299,95.128) .. (34.151,95.128) .. controls (34.003,95.128) and (33.883,95.248) .. (33.883,95.396) .. controls (33.883,95.544) and (34.003,95.663) .. (34.151,95.663) .. controls (34.299,95.663) and (34.419,95.544) .. (34.419,95.396) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (36.236,95.941) .. controls (36.236,95.793) and (36.116,95.673) .. (35.968,95.673) .. controls (35.820,95.673) and (35.700,95.793) .. (35.700,95.941) .. controls (35.700,96.089) and (35.820,96.209) .. (35.968,96.209) .. controls (36.116,96.209) and (36.236,96.089) .. (36.236,95.941) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (38.062,96.456) .. controls (38.062,96.308) and (37.942,96.188) .. (37.794,96.188) .. controls (37.647,96.188) and (37.527,96.308) .. (37.527,96.456) .. controls (37.527,96.604) and (37.647,96.724) .. (37.794,96.724) .. controls (37.942,96.724) and (38.062,96.604) .. (38.062,96.456) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (39.897,96.942) .. controls (39.897,96.794) and (39.777,96.674) .. (39.629,96.674) .. controls (39.481,96.674) and (39.361,96.794) .. (39.361,96.942) .. controls (39.361,97.090) and (39.481,97.209) .. (39.629,97.209) .. controls (39.777,97.209) and (39.897,97.090) .. (39.897,96.942) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (41.739,97.397) .. controls (41.739,97.249) and (41.619,97.129) .. (41.471,97.129) .. controls (41.323,97.129) and (41.203,97.249) .. (41.203,97.397) .. controls (41.203,97.545) and (41.323,97.665) .. (41.471,97.665) .. controls (41.619,97.665) and (41.739,97.545) .. (41.739,97.397) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (43.588,97.822) .. controls (43.588,97.674) and (43.468,97.554) .. (43.320,97.554) .. controls (43.172,97.554) and (43.052,97.674) .. (43.052,97.822) .. controls (43.052,97.970) and (43.172,98.090) .. (43.320,98.090) .. controls (43.468,98.090) and (43.588,97.970) .. (43.588,97.822) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (45.444,98.217) .. controls (45.444,98.069) and (45.324,97.949) .. (45.176,97.949) .. controls (45.028,97.949) and (44.908,98.069) .. (44.908,98.217) .. controls (44.908,98.365) and (45.028,98.485) .. (45.176,98.485) .. controls (45.324,98.485) and (45.444,98.365) .. (45.444,98.217) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (47.306,98.581) .. controls (47.306,98.433) and (47.186,98.313) .. (47.038,98.313) .. controls (46.890,98.313) and (46.770,98.433) .. (46.770,98.581) .. controls (46.770,98.729) and (46.890,98.849) .. (47.038,98.849) .. controls (47.186,98.849) and (47.306,98.729) .. (47.306,98.581) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (49.174,98.915) .. controls (49.174,98.767) and (49.054,98.647) .. (48.906,98.647) .. controls (48.758,98.647) and (48.638,98.767) .. (48.638,98.915) .. controls (48.638,99.063) and (48.758,99.183) .. (48.906,99.183) .. controls (49.054,99.183) and (49.174,99.063) .. (49.174,98.915) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (51.047,99.219) .. controls (51.047,99.071) and (50.927,98.951) .. (50.779,98.951) .. controls (50.631,98.951) and (50.511,99.071) .. (50.511,99.219) .. controls (50.511,99.366) and (50.631,99.486) .. (50.779,99.486) .. controls (50.927,99.486) and (51.047,99.366) .. (51.047,99.219) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (52.925,99.491) .. controls (52.925,99.343) and (52.805,99.223) .. (52.657,99.223) .. controls (52.509,99.223) and (52.389,99.343) .. (52.389,99.491) .. controls (52.389,99.639) and (52.509,99.759) .. (52.657,99.759) .. controls (52.805,99.759) and (52.925,99.639) .. (52.925,99.491) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (54.807,99.733) .. controls (54.807,99.585) and (54.687,99.465) .. (54.539,99.465) .. controls (54.391,99.465) and (54.271,99.585) .. (54.271,99.733) .. controls (54.271,99.881) and (54.391,100.001) .. (54.539,100.001) .. controls (54.687,100.001) and (54.807,99.881) .. (54.807,99.733) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (56.693,99.944) .. controls (56.693,99.796) and (56.573,99.676) .. (56.425,99.676) .. controls (56.277,99.676) and (56.157,99.796) .. (56.157,99.944) .. controls (56.157,100.092) and (56.277,100.212) .. (56.425,100.212) .. controls (56.573,100.212) and (56.693,100.092) .. (56.693,99.944) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (58.582,100.124) .. controls (58.582,99.976) and (58.462,99.856) .. (58.314,99.856) .. controls (58.166,99.856) and (58.046,99.976) .. (58.046,100.124) .. controls (58.046,100.272) and (58.166,100.392) .. (58.314,100.392) .. controls (58.462,100.392) and (58.582,100.272) .. (58.582,100.124) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (60.473,100.273) .. controls (60.473,100.125) and (60.353,100.006) .. (60.205,100.006) .. controls (60.058,100.006) and (59.938,100.125) .. (59.938,100.273) .. controls (59.938,100.421) and (60.058,100.541) .. (60.205,100.541) .. controls (60.353,100.541) and (60.473,100.421) .. (60.473,100.273) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (62.367,100.392) .. controls (62.367,100.244) and (62.247,100.124) .. (62.099,100.124) .. controls (61.951,100.124) and (61.831,100.244) .. (61.831,100.392) .. controls (61.831,100.540) and (61.951,100.659) .. (62.099,100.659) .. controls (62.247,100.659) and (62.367,100.540) .. (62.367,100.392) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (64.263,100.479) .. controls (64.263,100.331) and (64.143,100.211) .. (63.995,100.211) .. controls (63.847,100.211) and (63.727,100.331) .. (63.727,100.479) .. controls (63.727,100.627) and (63.847,100.747) .. (63.995,100.747) .. controls (64.143,100.747) and (64.263,100.627) .. (64.263,100.479) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (66.159,100.535) .. controls (66.159,100.387) and (66.039,100.267) .. (65.891,100.267) .. controls (65.744,100.267) and (65.624,100.387) .. (65.624,100.535) .. controls (65.624,100.683) and (65.744,100.803) .. (65.891,100.803) .. controls (66.039,100.803) and (66.159,100.683) .. (66.159,100.535) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (68.057,100.560) .. controls (68.057,100.412) and (67.937,100.292) .. (67.789,100.292) .. controls (67.641,100.292) and (67.521,100.412) .. (67.521,100.560) .. controls (67.521,100.708) and (67.641,100.828) .. (67.789,100.828) .. controls (67.937,100.828) and (68.057,100.708) .. (68.057,100.560) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (69.954,100.554) .. controls (69.954,100.406) and (69.834,100.286) .. (69.686,100.286) .. controls (69.538,100.286) and (69.418,100.406) .. (69.418,100.554) .. controls (69.418,100.702) and (69.538,100.822) .. (69.686,100.822) .. controls (69.834,100.822) and (69.954,100.702) .. (69.954,100.554) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (71.851,100.517) .. controls (71.851,100.369) and (71.731,100.250) .. (71.583,100.250) .. controls (71.436,100.250) and (71.316,100.369) .. (71.316,100.517) .. controls (71.316,100.665) and (71.436,100.785) .. (71.583,100.785) .. controls (71.731,100.785) and (71.851,100.665) .. (71.851,100.517) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (73.748,100.449) .. controls (73.748,100.302) and (73.628,100.182) .. (73.480,100.182) .. controls (73.332,100.182) and (73.212,100.302) .. (73.212,100.449) .. controls (73.212,100.597) and (73.332,100.717) .. (73.480,100.717) .. controls (73.628,100.717) and (73.748,100.597) .. (73.748,100.449) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (75.643,100.350) .. controls (75.643,100.203) and (75.523,100.083) .. (75.375,100.083) .. controls (75.227,100.083) and (75.107,100.203) .. (75.107,100.350) .. controls (75.107,100.498) and (75.227,100.618) .. (75.375,100.618) .. controls (75.523,100.618) and (75.643,100.498) .. (75.643,100.350) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (77.536,100.221) .. controls (77.536,100.073) and (77.416,99.953) .. (77.268,99.953) .. controls (77.120,99.953) and (77.000,100.073) .. (77.000,100.221) .. controls (77.000,100.368) and (77.120,100.488) .. (77.268,100.488) .. controls (77.416,100.488) and (77.536,100.368) .. (77.536,100.221) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (79.426,100.060) .. controls (79.426,99.912) and (79.306,99.792) .. (79.158,99.792) .. controls (79.010,99.792) and (78.891,99.912) .. (78.891,100.060) .. controls (78.891,100.208) and (79.010,100.327) .. (79.158,100.327) .. controls (79.306,100.327) and (79.426,100.208) .. (79.426,100.060) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (81.314,99.868) .. controls (81.314,99.720) and (81.194,99.600) .. (81.046,99.600) .. controls (80.898,99.600) and (80.778,99.720) .. (80.778,99.868) .. controls (80.778,100.016) and (80.898,100.136) .. (81.046,100.136) .. controls (81.194,100.136) and (81.314,100.016) .. (81.314,99.868) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (83.198,99.645) .. controls (83.198,99.497) and (83.079,99.377) .. (82.931,99.377) .. controls (82.783,99.377) and (82.663,99.497) .. (82.663,99.645) .. controls (82.663,99.793) and (82.783,99.913) .. (82.931,99.913) .. controls (83.079,99.913) and (83.198,99.793) .. (83.198,99.645) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (85.079,99.392) .. controls (85.079,99.244) and (84.959,99.124) .. (84.811,99.124) .. controls (84.663,99.124) and (84.543,99.244) .. (84.543,99.392) .. controls (84.543,99.540) and (84.663,99.659) .. (84.811,99.659) .. controls (84.959,99.659) and (85.079,99.540) .. (85.079,99.392) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (86.955,99.107) .. controls (86.955,98.959) and (86.835,98.840) .. (86.687,98.840) .. controls (86.539,98.840) and (86.419,98.959) .. (86.419,99.107) .. controls (86.419,99.255) and (86.539,99.375) .. (86.687,99.375) .. controls (86.835,99.375) and (86.955,99.255) .. (86.955,99.107) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (88.826,98.792) .. controls (88.826,98.645) and (88.706,98.525) .. (88.558,98.525) .. controls (88.410,98.525) and (88.291,98.645) .. (88.291,98.792) .. controls (88.291,98.940) and (88.410,99.060) .. (88.558,99.060) .. controls (88.706,99.060) and (88.826,98.940) .. (88.826,98.792) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (90.692,98.447) .. controls (90.692,98.299) and (90.572,98.179) .. (90.424,98.179) .. controls (90.276,98.179) and (90.156,98.299) .. (90.156,98.447) .. controls (90.156,98.595) and (90.276,98.715) .. (90.424,98.715) .. controls (90.572,98.715) and (90.692,98.595) .. (90.692,98.447) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (92.552,98.071) .. controls (92.552,97.923) and (92.432,97.803) .. (92.284,97.803) .. controls (92.136,97.803) and (92.016,97.923) .. (92.016,98.071) .. controls (92.016,98.219) and (92.136,98.339) .. (92.284,98.339) .. controls (92.432,98.339) and (92.552,98.219) .. (92.552,98.071) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (94.405,97.665) .. controls (94.405,97.517) and (94.286,97.397) .. (94.138,97.397) .. controls (93.990,97.397) and (93.870,97.517) .. (93.870,97.665) .. controls (93.870,97.813) and (93.990,97.933) .. (94.138,97.933) .. controls (94.286,97.933) and (94.405,97.813) .. (94.405,97.665) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (96.252,97.228) .. controls (96.252,97.080) and (96.132,96.960) .. (95.984,96.960) .. controls (95.836,96.960) and (95.716,97.080) .. (95.716,97.228) .. controls (95.716,97.376) and (95.836,97.496) .. (95.984,97.496) .. controls (96.132,97.496) and (96.252,97.376) .. (96.252,97.228) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (98.091,96.761) .. controls (98.091,96.613) and (97.971,96.494) .. (97.823,96.494) .. controls (97.675,96.494) and (97.556,96.613) .. (97.556,96.761) .. controls (97.556,96.909) and (97.675,97.029) .. (97.823,97.029) .. controls (97.971,97.029) and (98.091,96.909) .. (98.091,96.761) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (99.923,96.265) .. controls (99.923,96.117) and (99.803,95.997) .. (99.655,95.997) .. controls (99.507,95.997) and (99.387,96.117) .. (99.387,96.265) .. controls (99.387,96.413) and (99.507,96.532) .. (99.655,96.532) .. controls (99.803,96.532) and (99.923,96.413) .. (99.923,96.265) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (101.746,95.738) .. controls (101.746,95.590) and (101.626,95.470) .. (101.478,95.470) .. controls (101.330,95.470) and (101.210,95.590) .. (101.210,95.738) .. controls (101.210,95.886) and (101.330,96.006) .. (101.478,96.006) .. controls (101.626,96.006) and (101.746,95.886) .. (101.746,95.738) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (103.560,95.182) .. controls (103.560,95.034) and (103.440,94.914) .. (103.292,94.914) .. controls (103.144,94.914) and (103.024,95.034) .. (103.024,95.182) .. controls (103.024,95.329) and (103.144,95.449) .. (103.292,95.449) .. controls (103.440,95.449) and (103.560,95.329) .. (103.560,95.182) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (105.364,94.595) .. controls (105.364,94.448) and (105.244,94.328) .. (105.097,94.328) .. controls (104.949,94.328) and (104.829,94.448) .. (104.829,94.595) .. controls (104.829,94.743) and (104.949,94.863) .. (105.097,94.863) .. controls (105.244,94.863) and (105.364,94.743) .. (105.364,94.595) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (107.159,93.980) .. controls (107.159,93.832) and (107.039,93.712) .. (106.891,93.712) .. controls (106.743,93.712) and (106.624,93.832) .. (106.624,93.980) .. controls (106.624,94.128) and (106.743,94.248) .. (106.891,94.248) .. controls (107.039,94.248) and (107.159,94.128) .. (107.159,93.980) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (108.944,93.335) .. controls (108.944,93.187) and (108.824,93.067) .. (108.676,93.067) .. controls (108.528,93.067) and (108.408,93.187) .. (108.408,93.335) .. controls (108.408,93.483) and (108.528,93.603) .. (108.676,93.603) .. controls (108.824,93.603) and (108.944,93.483) .. (108.944,93.335) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (110.718,92.661) .. controls (110.718,92.513) and (110.598,92.393) .. (110.450,92.393) .. controls (110.302,92.393) and (110.182,92.513) .. (110.182,92.661) .. controls (110.182,92.809) and (110.302,92.929) .. (110.450,92.929) .. controls (110.598,92.929) and (110.718,92.809) .. (110.718,92.661) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (112.480,91.958) .. controls (112.480,91.811) and (112.360,91.691) .. (112.212,91.691) .. controls (112.064,91.691) and (111.945,91.811) .. (111.945,91.958) .. controls (111.945,92.106) and (112.064,92.226) .. (112.212,92.226) .. controls (112.360,92.226) and (112.480,92.106) .. (112.480,91.958) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (114.231,91.227) .. controls (114.231,91.079) and (114.111,90.959) .. (113.963,90.959) .. controls (113.815,90.959) and (113.695,91.079) .. (113.695,91.227) .. controls (113.695,91.375) and (113.815,91.495) .. (113.963,91.495) .. controls (114.111,91.495) and (114.231,91.375) .. (114.231,91.227) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (115.970,90.467) .. controls (115.970,90.319) and (115.850,90.199) .. (115.702,90.199) .. controls (115.554,90.199) and (115.434,90.319) .. (115.434,90.467) .. controls (115.434,90.615) and (115.554,90.735) .. (115.702,90.735) .. controls (115.850,90.735) and (115.970,90.615) .. (115.970,90.467) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (117.696,89.678) .. controls (117.696,89.530) and (117.576,89.410) .. (117.428,89.410) .. controls (117.280,89.410) and (117.160,89.530) .. (117.160,89.678) .. controls (117.160,89.826) and (117.280,89.946) .. (117.428,89.946) .. controls (117.576,89.946) and (117.696,89.826) .. (117.696,89.678) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (119.408,88.862) .. controls (119.408,88.714) and (119.288,88.594) .. (119.141,88.594) .. controls (118.993,88.594) and (118.873,88.714) .. (118.873,88.862) .. controls (118.873,89.010) and (118.993,89.130) .. (119.141,89.130) .. controls (119.288,89.130) and (119.408,89.010) .. (119.408,88.862) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (121.108,88.017) .. controls (121.108,87.869) and (120.988,87.749) .. (120.840,87.749) .. controls (120.692,87.749) and (120.572,87.869) .. (120.572,88.017) .. controls (120.572,88.165) and (120.692,88.285) .. (120.840,88.285) .. controls (120.988,88.285) and (121.108,88.165) .. (121.108,88.017) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (122.793,87.145) .. controls (122.793,86.997) and (122.673,86.877) .. (122.525,86.877) .. controls (122.377,86.877) and (122.257,86.997) .. (122.257,87.145) .. controls (122.257,87.293) and (122.377,87.413) .. (122.525,87.413) .. controls (122.673,87.413) and (122.793,87.293) .. (122.793,87.145) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (124.464,86.245) .. controls (124.464,86.097) and (124.344,85.978) .. (124.196,85.978) .. controls (124.048,85.978) and (123.928,86.097) .. (123.928,86.245) .. controls (123.928,86.393) and (124.048,86.513) .. (124.196,86.513) .. controls (124.344,86.513) and (124.464,86.393) .. (124.464,86.245) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (126.119,85.319) .. controls (126.119,85.171) and (125.999,85.051) .. (125.851,85.051) .. controls (125.703,85.051) and (125.584,85.171) .. (125.584,85.319) .. controls (125.584,85.466) and (125.703,85.586) .. (125.851,85.586) .. controls (125.999,85.586) and (126.119,85.466) .. (126.119,85.319) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (127.760,84.365) .. controls (127.760,84.217) and (127.640,84.097) .. (127.492,84.097) .. controls (127.344,84.097) and (127.224,84.217) .. (127.224,84.365) .. controls (127.224,84.513) and (127.344,84.633) .. (127.492,84.633) .. controls (127.640,84.633) and (127.760,84.513) .. (127.760,84.365) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (129.384,83.384) .. controls (129.384,83.236) and (129.264,83.116) .. (129.116,83.116) .. controls (128.968,83.116) and (128.848,83.236) .. (128.848,83.384) .. controls (128.848,83.532) and (128.968,83.652) .. (129.116,83.652) .. controls (129.264,83.652) and (129.384,83.532) .. (129.384,83.384) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (130.992,82.377) .. controls (130.992,82.229) and (130.872,82.109) .. (130.725,82.109) .. controls (130.577,82.109) and (130.457,82.229) .. (130.457,82.377) .. controls (130.457,82.525) and (130.577,82.645) .. (130.725,82.645) .. controls (130.872,82.645) and (130.992,82.525) .. (130.992,82.377) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (35.142,85.738)--(35.142,81.159);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (39.721,85.738)--(39.721,81.159);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (98.787,85.394)--(98.787,80.701);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (103.595,85.394)--(103.595,80.701);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (24.153,78.183)--(35.142,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (35.142,78.183)--(35.142,81.159);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (35.142,81.159)--(39.721,81.159);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (39.721,81.159)--(39.721,78.068);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (39.721,78.068)--(42.926,78.068);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (42.926,78.068)--(44.872,75.779);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (44.872,75.779)--(44.758,67.194);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (44.758,67.194)--(26.557,67.194);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (26.557,67.194)--(26.443,60.326);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (26.443,60.326)--(30.907,60.211);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (30.907,60.211)--(30.678,53.686);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (30.678,53.686)--(27.015,49.336);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (27.015,49.336)--(34.341,43.155);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (34.341,43.155)--(38.118,44.643);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (38.118,44.643)--(39.835,40.434);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (39.835,40.434) .. controls (38.113,39.539) and (36.432,38.565) .. (34.799,37.516);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (34.799,37.516)--(16.026,54.030);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (16.026,54.030)--(14.538,52.885);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (14.538,52.885)--(11.905,55.134);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (11.905,55.134) .. controls (15.688,58.159) and (19.707,60.876) .. (23.924,63.259);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (23.924,63.259)--(24.153,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (20.891,54.774)--(24.096,56.834);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (24.096,56.834)--(24.096,51.855);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (24.096,51.855)--(20.891,54.774);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.145,77.650)--(24.678,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.137,77.116)--(25.204,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.129,76.582)--(25.730,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.120,76.047)--(26.256,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.112,75.513)--(26.782,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.104,74.979)--(27.308,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.096,74.444)--(27.834,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.088,73.910)--(28.360,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.079,73.376)--(28.887,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.071,72.841)--(29.413,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.063,72.307)--(29.939,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.055,71.773)--(30.465,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.047,71.238)--(30.991,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.038,70.704)--(31.517,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.030,70.170)--(32.043,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.022,69.635)--(32.569,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (35.142,80.756)--(35.546,81.159);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.014,69.101)--(33.096,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (35.142,80.230)--(36.072,81.159);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.006,68.567)--(33.622,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (35.142,79.703)--(36.598,81.159);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (23.997,68.032)--(34.148,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (35.142,79.177)--(37.124,81.159);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (23.989,67.498)--(34.674,78.183);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (35.142,78.651)--(37.650,81.159);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (12.038,55.020)--(13.058,56.041);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (23.981,66.964)--(38.176,81.159);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (12.321,54.778)--(15.168,57.624);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (23.973,66.430)--(38.702,81.159);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (12.605,54.536)--(16.978,58.909);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (23.965,65.895)--(39.229,81.159);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (12.889,54.293)--(18.599,60.003);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (23.956,65.361)--(39.721,81.125);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (13.173,54.051)--(20.084,60.962);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (23.948,64.827)--(39.721,80.599);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (13.456,53.809)--(21.467,61.819);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (23.940,64.292)--(26.552,66.904);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (26.842,67.194)--(39.721,80.073);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (13.740,53.566)--(22.768,62.594);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (23.932,63.758)--(26.543,66.369);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (27.368,67.194)--(39.721,79.547);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (14.024,53.324)--(26.534,65.834);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (27.894,67.194)--(39.721,79.021);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (14.308,53.081)--(26.525,65.299);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (28.420,67.194)--(39.721,78.495);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (14.970,53.217)--(26.517,64.764);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (28.946,67.194)--(39.821,78.068);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (16.176,53.898)--(26.508,64.229);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (29.472,67.194)--(40.347,78.068);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (16.456,53.651)--(26.499,63.694);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (29.998,67.194)--(40.873,78.068);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (16.736,53.405)--(26.490,63.159);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (30.524,67.194)--(41.399,78.068);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (17.016,53.159)--(26.481,62.624);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (31.051,67.194)--(41.925,78.068);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (17.296,52.913)--(26.472,62.089);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (31.577,67.194)--(42.451,78.068);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (17.576,52.666)--(26.463,61.554);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (32.103,67.194)--(42.950,78.041);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (17.855,52.420)--(26.454,61.019);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (32.629,67.194)--(43.191,77.756);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (18.135,52.174)--(26.445,60.484);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (33.155,67.194)--(43.433,77.472);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (18.415,51.928)--(21.085,54.597);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (21.928,55.441)--(26.804,60.316);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (33.681,67.194)--(43.675,77.187);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (18.695,51.682)--(21.360,54.346);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (23.401,56.388)--(27.317,60.303);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (34.207,67.194)--(43.917,76.903);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (18.975,51.435)--(21.635,54.096);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.096,56.556)--(27.830,60.290);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (34.733,67.194)--(44.158,76.619);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (19.255,51.189)--(21.911,53.845);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.096,56.030)--(28.343,60.277);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (35.260,67.194)--(44.400,76.334);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (19.535,50.943)--(22.186,53.594);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.096,55.504)--(28.856,60.264);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (35.786,67.194)--(44.642,76.050);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (19.815,50.697)--(22.461,53.343);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.096,54.978)--(29.369,60.251);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (36.312,67.194)--(44.872,75.754);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (20.095,50.450)--(22.737,53.093);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.096,54.452)--(29.882,60.237);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (36.838,67.194)--(44.865,75.221);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (20.375,50.204)--(23.012,52.842);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.096,53.926)--(30.395,60.224);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (37.364,67.194)--(44.858,74.687);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (20.654,49.958)--(23.287,52.591);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.096,53.399)--(30.907,60.210);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (37.890,67.194)--(44.850,74.154);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (20.934,49.712)--(23.563,52.340);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.096,52.873)--(30.888,59.665);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (38.416,67.194)--(44.843,73.621);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (21.214,49.466)--(23.838,52.090);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.096,52.347)--(30.869,59.120);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (38.942,67.194)--(44.836,73.088);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (21.494,49.219)--(30.849,58.575);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (39.469,67.194)--(44.829,72.554);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (21.774,48.973)--(30.830,58.029);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (39.995,67.194)--(44.822,72.021);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (22.054,48.727)--(30.811,57.484);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (40.521,67.194)--(44.815,71.488);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (22.334,48.481)--(30.792,56.939);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (41.047,67.194)--(44.808,70.955);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (22.614,48.234)--(30.773,56.394);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (41.573,67.194)--(44.801,70.421);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (22.894,47.988)--(30.754,55.848);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (42.099,67.194)--(44.794,69.888);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (23.174,47.742)--(30.735,55.303);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (42.625,67.194)--(44.787,69.355);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (23.454,47.496)--(30.716,54.758);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (43.151,67.194)--(44.779,68.822);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (23.733,47.250)--(30.696,54.213);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (43.678,67.194)--(44.772,68.288);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.013,47.003)--(30.580,53.570);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (44.204,67.194)--(44.765,67.755);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.293,46.757)--(27.774,50.238);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.573,46.511)--(27.223,49.161);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (24.853,46.265)--(27.508,48.920);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (25.133,46.018)--(27.794,48.679);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (25.413,45.772)--(28.079,48.439);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (25.693,45.526)--(28.364,48.198);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (25.973,45.280)--(28.650,47.957);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (26.253,45.034)--(28.935,47.716);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (26.532,44.787)--(29.221,47.475);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (26.812,44.541)--(29.506,47.235);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (27.092,44.295)--(29.791,46.994);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (27.372,44.049)--(30.077,46.753);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (27.652,43.802)--(30.362,46.512);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (27.932,43.556)--(30.647,46.272);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (28.212,43.310)--(30.933,46.031);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (28.492,43.064)--(31.218,45.790);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (28.772,42.818)--(31.503,45.549);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (29.052,42.571)--(31.789,45.309);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (29.332,42.325)--(32.074,45.068);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (29.611,42.079)--(32.359,44.827);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (29.891,41.833)--(32.645,44.586);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (30.171,41.587)--(32.930,44.345);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (30.451,41.340)--(33.216,44.105);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (30.731,41.094)--(33.501,43.864);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (31.011,40.848)--(33.786,43.623);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (31.291,40.602)--(34.072,43.382);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (31.571,40.355)--(34.390,43.174);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (31.851,40.109)--(35.258,43.516);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (32.131,39.863)--(36.126,43.858);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (32.410,39.617)--(36.994,44.200);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (32.690,39.371)--(37.862,44.542);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (32.970,39.124)--(38.226,44.380);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (33.250,38.878)--(38.378,44.006);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (33.530,38.632)--(38.531,43.633);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (33.810,38.386)--(38.683,43.259);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (34.090,38.139)--(38.836,42.885);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (34.370,37.893)--(38.988,42.511);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (34.650,37.647)--(39.140,42.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (35.470,37.941)--(39.293,41.764);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (36.811,38.756)--(39.445,41.390);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (38.052,39.470)--(39.598,41.017);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (39.213,40.106)--(39.750,40.643);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (93.751,77.839)--(98.787,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (98.787,77.839)--(98.787,80.701);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (98.787,80.701)--(103.595,80.701);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (103.595,80.701)--(103.595,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (103.595,77.839)--(114.012,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (114.012,77.839)--(114.241,64.399);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (114.241,64.399) .. controls (119.146,61.591) and (123.783,58.336) .. (128.092,54.678);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (128.092,54.678)--(124.772,52.656);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (124.772,52.656)--(123.284,53.801);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (123.284,53.801)--(102.908,37.735);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (102.908,37.735) .. controls (101.492,38.632) and (100.041,39.472) .. (98.558,40.254);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (98.558,40.254)--(100.047,43.956);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (100.047,43.956)--(103.481,42.697);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (103.481,42.697)--(111.608,49.222);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (111.608,49.222)--(107.602,53.915);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (107.602,53.915)--(107.602,66.736);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (107.602,66.736)--(93.751,66.736);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (93.751,66.736)--(93.751,69.483);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (93.751,69.483)--(96.841,69.483);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (96.841,69.483)--(96.841,75.207);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (96.841,75.207)--(93.751,75.207);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (93.751,75.207)--(93.751,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (114.184,55.747)--(117.389,53.686);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (117.389,53.686)--(114.184,51.225);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (114.184,51.225)--(114.184,55.747);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (93.751,77.281)--(94.309,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (93.751,76.755)--(94.835,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (93.751,76.229)--(95.361,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (93.751,75.703)--(95.887,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (93.781,75.207)--(96.413,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (98.787,80.214)--(99.275,80.701);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (94.307,75.207)--(96.939,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (98.787,79.687)--(99.801,80.701);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (94.833,75.207)--(97.466,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (98.787,79.161)--(100.327,80.701);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (95.359,75.207)--(97.992,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (98.787,78.635)--(100.853,80.701);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (95.885,75.207)--(98.518,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (98.787,78.109)--(101.380,80.701);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (96.411,75.207)--(101.906,80.701);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (96.841,75.111)--(102.432,80.701);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (96.841,74.585)--(102.958,80.701);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (96.841,74.059)--(103.484,80.701);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (96.841,73.532)--(103.595,80.286);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (96.841,73.006)--(103.595,79.760);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (93.751,69.390)--(93.844,69.483);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (96.841,72.480)--(103.595,79.234);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (93.751,68.863)--(94.371,69.483);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (96.841,71.954)--(103.595,78.708);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (93.751,68.337)--(94.897,69.483);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (96.841,71.428)--(103.595,78.182);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (93.751,67.811)--(95.423,69.483);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (96.841,70.902)--(103.779,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (93.751,67.285)--(95.949,69.483);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (96.841,70.376)--(104.305,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (93.751,66.759)--(96.475,69.483);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (96.841,69.850)--(104.831,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (94.254,66.736)--(105.357,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (94.780,66.736)--(105.884,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (95.306,66.736)--(106.410,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (95.832,66.736)--(106.936,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (96.358,66.736)--(107.462,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (96.885,66.736)--(107.988,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (97.411,66.736)--(108.514,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (97.937,66.736)--(109.040,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (98.463,66.736)--(109.566,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (98.989,66.736)--(110.093,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (99.515,66.736)--(110.619,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (100.041,66.736)--(111.145,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (100.567,66.736)--(111.671,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (101.094,66.736)--(112.197,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (101.620,66.736)--(112.723,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (102.146,66.736)--(113.249,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (102.672,66.736)--(113.775,77.839);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (103.198,66.736)--(114.017,77.555);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (103.724,66.736)--(114.026,77.037);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (104.250,66.736)--(114.034,76.520);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (104.776,66.736)--(114.043,76.003);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (105.303,66.736)--(114.052,75.485);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (105.829,66.736)--(114.061,74.968);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (106.355,66.736)--(114.070,74.451);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (106.881,66.736)--(114.078,73.933);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.407,66.736)--(114.087,73.416);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,66.404)--(114.096,72.899);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,65.878)--(114.105,72.382);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,65.352)--(114.114,71.864);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,64.826)--(114.123,71.347);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,64.300)--(114.131,70.830);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,63.774)--(114.140,70.312);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,63.248)--(114.149,69.795);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,62.721)--(114.158,69.278);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,62.195)--(114.167,68.760);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,61.669)--(114.175,68.243);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,61.143)--(114.184,67.726);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,60.617)--(114.193,67.208);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,60.091)--(114.202,66.691);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,59.565)--(114.211,66.174);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,59.039)--(114.219,65.656);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,58.512)--(114.228,65.139);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,57.986)--(114.237,64.622);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,57.460)--(114.431,64.290);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,56.934)--(114.765,64.097);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,56.408)--(115.097,63.903);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,55.882)--(115.428,63.708);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,55.356)--(115.757,63.512);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,54.830)--(116.086,63.314);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.602,54.303)--(116.414,63.115);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.665,53.841)--(116.740,62.916);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (107.907,53.557)--(117.065,62.715);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (108.150,53.273)--(117.389,62.512);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (108.392,52.989)--(117.712,62.309);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (108.634,52.706)--(118.034,62.105);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (99.802,43.347)--(100.313,43.859);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (108.877,52.422)--(118.354,61.899);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (99.448,42.467)--(100.698,43.717);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (109.119,52.138)--(118.673,61.692);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (99.094,41.587)--(101.083,43.576);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (109.361,51.854)--(118.992,61.485);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (98.741,40.707)--(101.468,43.435);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (109.603,51.570)--(119.309,61.276);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (98.725,40.166)--(101.853,43.294);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (109.846,51.286)--(114.184,55.624);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (114.258,55.699)--(119.625,61.066);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (99.068,39.982)--(102.238,43.153);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (110.088,51.003)--(114.184,55.098);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (114.578,55.493)--(119.940,60.854);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (99.409,39.797)--(102.623,43.012);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (110.330,50.719)--(114.184,54.572);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (114.899,55.287)--(120.254,60.642);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (99.748,39.610)--(103.008,42.870);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (110.573,50.435)--(114.184,54.046);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (115.219,55.081)--(120.566,60.429);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (100.086,39.422)--(103.393,42.729);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (110.815,50.151)--(114.184,53.520);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (115.539,54.875)--(120.878,60.214);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (100.421,39.231)--(105.543,44.353);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (111.057,49.867)--(114.184,52.994);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (115.859,54.669)--(121.188,59.998);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (100.755,39.039)--(108.211,46.495);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (111.300,49.583)--(114.184,52.467);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (116.180,54.464)--(121.498,59.781);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (101.088,38.846)--(110.879,48.637);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (111.542,49.300)--(114.184,51.941);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (116.500,54.258)--(121.806,59.564);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (101.418,38.650)--(114.184,51.415);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (116.820,54.052)--(122.113,59.345);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (101.747,38.453)--(115.632,52.337);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (117.140,53.846)--(122.419,59.124);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (102.075,38.254)--(122.724,58.903);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (102.400,38.053)--(123.028,58.681);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (102.724,37.851)--(123.330,58.457);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (103.975,38.576)--(123.632,58.233);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (106.462,40.537)--(123.932,58.007);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (108.950,42.498)--(124.232,57.781);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (111.437,44.460)--(124.530,57.553);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (113.924,46.421)--(124.827,57.324);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (116.412,48.382)--(125.123,57.094);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (118.899,50.344)--(125.419,56.863);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (121.387,52.305)--(125.712,56.631);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (123.355,53.747)--(126.005,56.397);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (123.652,53.518)--(126.297,56.163);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (123.949,53.289)--(126.588,55.928);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (124.247,53.060)--(126.878,55.691);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (124.544,52.832)--(127.166,55.454);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (125.086,52.847)--(127.454,55.215);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (126.432,53.667)--(127.740,54.975);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (127.778,54.487)--(128.025,54.734);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (49.451,49.336)--(51.397,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (51.397,50.138)--(58.837,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (58.837,50.138)--(58.837,51.225);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (58.837,51.225)--(61.012,51.225);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (61.012,51.225)--(61.012,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (61.012,50.138)--(62.386,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (62.386,50.138)--(62.386,47.214);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (62.386,47.214) .. controls (58.667,46.822) and (54.989,46.101) .. (51.397,45.060);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (51.397,45.060)--(49.451,49.336);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (49.465,49.306)--(49.527,49.368);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (49.630,48.944)--(50.422,49.736);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (49.794,48.582)--(51.316,50.105);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (49.959,48.221)--(51.876,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (50.123,47.859)--(52.402,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (50.288,47.498)--(52.928,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (50.452,47.136)--(53.454,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (50.617,46.774)--(53.980,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (50.781,46.413)--(54.506,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (50.946,46.051)--(55.032,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (51.110,45.690)--(55.559,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (51.275,45.328)--(56.085,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (51.588,45.115)--(56.611,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (52.319,45.319)--(57.137,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (53.037,45.511)--(57.663,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (53.743,45.691)--(58.189,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (58.837,50.786)--(59.277,51.225);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (54.437,45.860)--(58.715,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (58.837,50.260)--(59.803,51.225);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (55.121,46.018)--(60.329,51.225);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (55.796,46.166)--(60.855,51.225);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (56.460,46.304)--(61.012,50.857);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (57.115,46.433)--(61.012,50.330);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (57.761,46.553)--(61.346,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (58.400,46.665)--(61.872,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (59.030,46.769)--(62.386,50.126);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (59.652,46.866)--(62.386,49.600);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (60.267,46.955)--(62.386,49.073);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (60.875,47.037)--(62.386,48.547);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (61.477,47.112)--(62.386,48.021);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (62.071,47.180)--(62.386,47.495);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (75.779,50.081)--(77.324,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (77.324,50.081)--(77.324,51.168);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (77.324,51.168)--(79.557,51.168);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (79.557,51.168)--(79.557,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (79.557,50.081)--(85.280,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (85.280,50.081)--(87.569,49.108);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (87.569,49.108)--(86.081,45.223);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (86.081,45.223) .. controls (82.708,46.167) and (79.262,46.829) .. (75.779,47.202);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (75.779,47.202)--(75.779,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (75.779,49.839)--(76.020,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (75.779,49.313)--(76.546,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (77.324,50.859)--(77.634,51.168);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (75.779,48.787)--(77.072,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (77.324,50.332)--(78.160,51.168);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (75.779,48.261)--(78.686,51.168);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (75.779,47.735)--(79.212,51.168);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (75.779,47.209)--(79.557,50.986);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (76.247,47.150)--(79.557,50.460);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (76.717,47.094)--(79.703,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (77.184,47.035)--(80.229,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (77.648,46.973)--(80.755,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (78.109,46.908)--(81.281,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (78.567,46.840)--(81.808,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (79.022,46.769)--(82.334,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (79.474,46.695)--(82.860,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (79.924,46.618)--(83.386,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (80.370,46.539)--(83.912,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (80.814,46.456)--(84.438,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (81.255,46.371)--(84.964,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (81.693,46.283)--(85.428,50.018);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (82.129,46.193)--(85.797,49.861);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (82.562,46.099)--(86.166,49.704);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (82.992,46.004)--(86.535,49.547);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (83.420,45.905)--(86.905,49.390);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (83.845,45.805)--(87.274,49.233);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (84.268,45.701)--(87.504,48.938);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (84.688,45.595)--(87.178,48.085);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (85.106,45.487)--(86.851,47.232);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (85.522,45.377)--(86.524,46.379);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (85.935,45.264)--(86.198,45.526);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.54pt] (59.925,51.740)--(59.925,50.023);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.48pt] (59.330,50.779)--(60.520,50.779);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.54pt] (78.458,51.740)--(78.458,50.023);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.48pt] (77.862,50.779)--(79.053,50.779);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (38.118,44.643)--(49.451,49.336);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (39.183,42.033)--(50.657,46.685);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (39.835,40.434)--(51.397,45.060);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.4pt] (87.569,49.108)--(100.047,43.956);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (86.647,46.699)--(99.124,41.661);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (86.081,45.223)--(98.558,40.254);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (62.386,50.138)--(75.779,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (62.386,47.214) .. controls (66.838,47.684) and (71.328,47.680) .. (75.779,47.202);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.36pt,dash pattern=on 2.25pt off 1.50pt] (20.032,24.356) .. controls (24.235,29.489) and (29.218,33.930) .. (34.799,37.516);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.36pt,dash pattern=on 2.25pt off 1.50pt] (102.908,37.735) .. controls (108.577,34.144) and (113.638,29.675) .. (117.904,24.496);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (6.067,50.040) .. controls (7.939,51.821) and (9.887,53.520) .. (11.905,55.134);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (128.092,54.678) .. controls (129.382,53.583) and (130.641,52.452) .. (131.869,51.288);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (5.952,45.277) .. controls (8.640,48.038) and (11.508,50.618) .. (14.538,53.000);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (124.772,52.828) .. controls (127.086,50.923) and (129.302,48.901) .. (131.411,46.771);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (9.387,41.094) .. controls (19.564,51.730) and (32.424,59.420) .. (46.610,63.353) .. controls (60.796,67.285) and (75.780,67.314) .. (89.981,63.437) .. controls (104.182,59.559) and (117.072,51.919) .. (127.290,41.323);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (79.034,93.071)--(85.001,93.071);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (85.001,93.071)--(85.001,87.104);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (85.001,87.104)--(79.034,87.104);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (79.034,87.104)--(79.034,93.071);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (79.034,92.554)--(79.552,93.071);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (79.034,92.028)--(80.078,93.071);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (79.034,91.501)--(80.604,93.071);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (79.034,90.975)--(81.130,93.071);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (79.034,90.449)--(81.656,93.071);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (79.034,89.923)--(82.182,93.071);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (79.034,89.397)--(82.708,93.071);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (79.034,88.871)--(83.235,93.071);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (79.034,88.345)--(83.761,93.071);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (79.034,87.819)--(84.287,93.071);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (79.034,87.292)--(84.813,93.071);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (79.372,87.104)--(85.001,92.734);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (79.898,87.104)--(85.001,92.208);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (80.424,87.104)--(85.001,91.681);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (80.950,87.104)--(85.001,91.155);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (81.476,87.104)--(85.001,90.629);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (82.002,87.104)--(85.001,90.103);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (82.528,87.104)--(85.001,89.577);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (83.054,87.104)--(85.001,89.051);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (83.581,87.104)--(85.001,88.525);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (84.107,87.104)--(85.001,87.999);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (84.633,87.104)--(85.001,87.472);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (78.977,78.534)--(84.944,78.534);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (84.944,78.534)--(84.944,72.566);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (84.944,72.566)--(78.977,72.566);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (78.977,72.566)--(78.977,78.534);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (78.977,78.291)--(79.219,78.534);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (78.977,77.765)--(79.746,78.534);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (78.977,77.239)--(80.272,78.534);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (78.977,76.713)--(80.798,78.534);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (78.977,76.187)--(81.324,78.534);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (78.977,75.660)--(81.850,78.534);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (78.977,75.134)--(82.376,78.534);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (78.977,74.608)--(82.902,78.534);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (78.977,74.082)--(83.428,78.534);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (78.977,73.556)--(83.955,78.534);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (78.977,73.030)--(84.481,78.534);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (79.039,72.566)--(84.944,78.471);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (79.565,72.566)--(84.944,77.945);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (80.092,72.566)--(84.944,77.419);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (80.618,72.566)--(84.944,76.893);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (81.144,72.566)--(84.944,76.367);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (81.670,72.566)--(84.944,75.840);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (82.196,72.566)--(84.944,75.314);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (82.722,72.566)--(84.944,74.788);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (83.248,72.566)--(84.944,74.262);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (83.774,72.566)--(84.944,73.736);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (84.301,72.566)--(84.944,73.210);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (84.827,72.566)--(84.944,72.684);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (60.370,83.448) .. controls (60.370,81.949) and (59.774,80.511) .. (58.714,79.451) .. controls (57.654,78.391) and (56.216,77.795) .. (54.717,77.795) .. controls (53.217,77.795) and (51.779,78.391) .. (50.719,79.451) .. controls (49.659,80.511) and (49.063,81.949) .. (49.063,83.448) .. controls (49.063,84.948) and (49.659,86.386) .. (50.719,87.446) .. controls (51.779,88.506) and (53.217,89.102) .. (54.717,89.102) .. controls (56.216,89.102) and (57.654,88.506) .. (58.714,87.446) .. controls (59.774,86.386) and (60.370,84.948) .. (60.370,83.448);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (50.269,86.938)--(51.227,87.896);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (49.512,85.655)--(52.510,88.653);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (49.242,84.859)--(53.306,88.923);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (49.114,84.205)--(53.960,89.051);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (49.066,83.631)--(54.534,89.099);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (49.073,83.112)--(55.053,89.092);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (49.122,82.635)--(55.530,89.043);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (49.205,82.191)--(55.974,88.960);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (49.316,81.777)--(56.389,88.849);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (49.453,81.387)--(56.778,88.712);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (49.612,81.020)--(57.145,88.553);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (49.791,80.673)--(57.492,88.374);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (49.990,80.346)--(57.819,88.175);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (50.208,80.038)--(58.127,87.957);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (50.443,79.747)--(58.418,87.722);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (50.696,79.474)--(58.691,87.469);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (50.967,79.218)--(58.947,87.198);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (51.254,78.979)--(59.186,86.911);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (51.560,78.759)--(59.406,86.605);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (51.883,78.556)--(59.609,86.282);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (52.226,78.373)--(59.792,85.939);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (52.590,78.211)--(59.955,85.575);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (52.975,78.070)--(60.095,85.190);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (53.386,77.954)--(60.211,84.779);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (53.824,77.866)--(60.299,84.341);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (54.295,77.811)--(60.354,83.870);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (54.806,77.796)--(60.369,83.359);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (55.369,77.833)--(60.332,82.796);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (56.007,77.944)--(60.221,82.159);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (56.770,78.181)--(59.984,81.396);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.24pt] (57.873,78.758)--(59.407,80.292);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (57.807,76.466)--(57.578,67.194);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (80.243,76.466)--(80.243,66.736);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (54.259,62.272)--(54.144,50.138);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (83.964,62.272)--(83.964,50.081);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (8.717,16.198)--(129.322,16.011);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.43pt] (8.717,15.145)--(129.322,14.958);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (8.717,16.198)--(8.717,15.145);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (10.601,16.195)--(10.601,15.142);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (12.486,16.192)--(12.486,15.139);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (14.370,16.189)--(14.370,15.136);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (16.255,16.186)--(16.255,15.133);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (23.793,16.174)--(23.793,15.121);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (31.330,16.163)--(31.330,15.110);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (38.868,16.151)--(38.868,15.098);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (46.406,16.139)--(46.406,15.086);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (53.944,16.128)--(53.944,15.075);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (61.482,16.116)--(61.482,15.063);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (69.020,16.104)--(69.020,15.051);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (76.557,16.093)--(76.557,15.040);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (84.095,16.081)--(84.095,15.028);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (91.633,16.069)--(91.633,15.016);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (99.171,16.058)--(99.171,15.004);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (106.709,16.046)--(106.709,14.993);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (114.247,16.034)--(114.247,14.981);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (121.784,16.023)--(121.784,14.969);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.37pt] (129.322,16.011)--(129.322,14.958);\endgroup
\node at (48.077,73.375) {\footnotesize $A$};
\node at (92.949,72.230) {\footnotesize $B$};
\node at (43.270,58.494) {\footnotesize $C$};
\node at (92.949,58.151) {\footnotesize $D$};
\node at (68.796,44.071) {\footnotesize $E$};
\node at (31.823,90.660) {\color[HTML]{00586F}\footnotesize $F$};
\node at (68.338,103.023) {\color[HTML]{00586F}\footnotesize $G$};
\node at (106.457,90.202) {\color[HTML]{00586F}\footnotesize $H$};
\node at (48.421,39.721) {\footnotesize $K$};
\node at (90.889,39.378) {\footnotesize $L$};
\node at (75.436,89.973) {\color[HTML]{B25813}\footnotesize $P$};
\node at (75.550,75.436) {\color[HTML]{B25813}\footnotesize $Q$};
\node at (63.760,83.563) {\color[HTML]{B25813}\footnotesize $R$};
\node at (59.982,69.598) {\footnotesize $a$};
\node at (77.725,69.712) {\footnotesize $b$};
\node at (56.548,57.807) {\footnotesize $c$};
\node at (81.502,58.609) {\footnotesize $d$};
\node at (59.982,54.373) {\footnotesize $k$};
\node at (78.183,54.488) {\footnotesize $l$};
\node at (32.509,83.448) {\color[HTML]{00586F}\footnotesize $n$};
\node at (105.999,82.876) {\color[HTML]{00586F}\footnotesize $s$};
\node at (16.255,11.996) {\footnotesize $\mathit{0}$};
\node at (53.944,11.938) {\footnotesize $\mathit{5}$};
\node at (91.633,11.880) {\footnotesize $\mathit{10}$};
\node at (129.322,11.821) {\footnotesize $\mathit{15}$};
\node at (69.483,5.609) {\footnotesize $\mathit{Leipzig\enspace{}ells.}$};}
\DefFig{MB4_533.1}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.41pt] (3.798,6.808)--(129.125,7.009);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.44pt] (3.798,7.549)--(3.798,6.067);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.44pt] (15.701,7.568)--(15.701,6.086);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.44pt] (25.149,7.583)--(25.149,6.101);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.44pt] (32.883,7.596)--(32.883,6.114);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.44pt] (53.076,7.628)--(53.076,6.146);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.44pt] (62.247,7.643)--(62.247,6.161);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.44pt] (69.796,7.655)--(69.796,6.173);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.44pt] (79.290,7.670)--(79.290,6.188);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.44pt] (85.589,7.680)--(85.589,6.198);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.44pt] (101.104,7.705)--(101.104,6.223);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.44pt] (107.913,7.716)--(107.913,6.234);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.44pt] (117.175,7.731)--(117.175,6.249);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.44pt] (129.125,7.750)--(129.125,6.268);\endgroup
\node at (3.798,10.791) {\footnotesize $X$};
\node at (15.701,2.844) {\color[HTML]{B25813}\footnotesize $F''$};
\node at (25.149,2.859) {\color[HTML]{00586F}\footnotesize $F$};
\node at (32.883,10.838) {\footnotesize $P$};
\node at (53.076,10.870) {\footnotesize $Q$};
\node at (62.247,2.919) {\color[HTML]{00586F}\footnotesize $G$};
\node at (69.796,10.897) {\footnotesize $Y$};
\node at (79.290,2.946) {\color[HTML]{00586F}\footnotesize $F'$};
\node at (85.589,10.922) {\footnotesize $P'$};
\node at (101.104,10.947) {\footnotesize $Q'$};
\node at (107.913,2.992) {\color[HTML]{00586F}\footnotesize $G'$};
\node at (117.175,3.007) {\color[HTML]{B25813}\footnotesize $G''$};
\node at (129.125,10.992) {\footnotesize $Z$};}
\DefFig{MB4_544.unnumbered}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (72.268,5.297) .. controls (70.552,9.445) and (69.669,13.889) .. (69.669,18.378) .. controls (69.669,19.824) and (69.761,21.268) .. (69.944,22.702) .. controls (70.337,25.789) and (71.149,28.807) .. (72.359,31.675);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (11.459,18.378)--(115.672,18.378);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (44.647,25.924)--(120.969,16.202);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.4pt] (24.540,13.436)--(69.944,22.702);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.4pt,dash pattern=on 2.25pt off 1.50pt] (69.944,22.702)--(108.645,30.600);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.74pt] (108.645,30.600)--(107.266,30.870);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.74pt] (108.645,30.600)--(107.482,29.811);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.4pt,dash pattern=on 2.25pt off 1.50pt] (5.405,16.670)--(69.944,22.702);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.4pt] (69.944,22.702)--(113.077,26.733);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.74pt] (113.077,26.733)--(111.736,27.151);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.74pt] (113.077,26.733)--(111.836,26.074);\endgroup
\node at (9.189,19.351) {\footnotesize $a$};
\node at (118.591,19.026) {\footnotesize $a$};
\node at (41.837,25.945) {\footnotesize $c$};
\node at (123.564,16.216) {\footnotesize $c$};
\node at (65.728,15.567) {\footnotesize $D$};
\node at (103.456,15.027) {\footnotesize $C$};
\node at (66.484,26.486) {\footnotesize $E$};
\node at (26.066,12.393) {\color[HTML]{00586F}\footnotesize $p$};
\node at (111.564,31.134) {\color[HTML]{00586F}\footnotesize $p$};
\node at (49.296,15.027) {\color[HTML]{00586F}\footnotesize $P$};
\node at (2.919,15.135) {\color[HTML]{B25813}\footnotesize $p_1$};
\node at (117.077,26.486) {\color[HTML]{B25813}\footnotesize $p_1$};
\node at (25.866,20.822) {\color[HTML]{B25813}\footnotesize $P_1$};}
\DefFig{MB4_555.unnumbered}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (11.437,10.203)--(120.305,11.270);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (14.199,14.435)--(42.982,6.476);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (42.982,6.476)--(80.690,14.638);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (80.690,14.638)--(118.217,6.989);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (14.240,10.231)--(14.199,14.435);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (42.943,10.512)--(42.982,6.476);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (80.727,10.882)--(80.690,14.638);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (118.175,11.249)--(118.217,6.989);\endgroup
\node at (13.679,7.288) {\color[HTML]{00586F}\footnotesize $P$};
\node at (13.904,17.604) {\color[HTML]{00586F}\footnotesize $p$};
\node at (42.608,13.455) {\color[HTML]{B25813}\footnotesize $P_1$};
\node at (42.832,3.252) {\color[HTML]{B25813}\footnotesize $p_1$};
\node at (80.730,7.512) {\color[HTML]{B25813}\footnotesize $P_2$};
\node at (80.730,17.828) {\color[HTML]{B25813}\footnotesize $p_2$};
\node at (118.517,14.352) {\color[HTML]{B25813}\footnotesize $P_3$};
\node at (118.180,3.812) {\color[HTML]{B25813}\footnotesize $p_3$};
\node at (28.480,13.455) {\footnotesize $C_1$};
\node at (59.427,13.791) {\footnotesize $C_2$};
\node at (98.895,14.128) {\footnotesize $C_3$};}
\DefFig{MB4_568.unnumbered}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (4.307,12.681)--(111.260,12.681);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (59.458,26.918)--(59.458,12.681);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (101.091,26.918)--(101.091,12.681);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (101.091,26.918) .. controls (101.091,15.421) and (91.771,6.101) .. (80.275,6.101) .. controls (68.778,6.101) and (59.458,15.421) .. (59.458,26.918) .. controls (59.458,38.414) and (68.778,47.734) .. (80.275,47.734) .. controls (91.771,47.734) and (101.091,38.414) .. (101.091,26.918);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (14.117,12.681)--(97.355,38.817);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (97.355,38.817)--(105.561,12.681);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.34pt,dash pattern=on 2.25pt off 1.50pt] (97.355,38.817)--(80.275,6.101);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (58.023,26.918)--(60.894,26.918);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (58.132,27.467)--(60.785,26.368);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (58.443,27.933)--(60.474,25.903);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (58.909,28.244)--(60.008,25.591);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (59.458,28.353)--(59.458,25.482);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (60.008,28.244)--(58.909,25.591);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (60.474,27.933)--(58.443,25.903);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (60.785,27.467)--(58.132,26.368);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (59.817,26.918) .. controls (59.817,26.720) and (59.657,26.559) .. (59.458,26.559) .. controls (59.260,26.559) and (59.099,26.720) .. (59.099,26.918) .. controls (59.099,27.116) and (59.260,27.277) .. (59.458,27.277) .. controls (59.657,27.277) and (59.817,27.116) .. (59.817,26.918) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (99.656,26.918)--(102.527,26.918);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (99.765,27.467)--(102.418,26.368);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (100.076,27.933)--(102.106,25.903);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (100.542,28.244)--(101.641,25.591);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (101.091,28.353)--(101.091,25.482);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (101.641,28.244)--(100.542,25.591);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (102.106,27.933)--(100.076,25.903);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (102.418,27.467)--(99.765,26.368);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (101.450,26.918) .. controls (101.450,26.720) and (101.289,26.559) .. (101.091,26.559) .. controls (100.893,26.559) and (100.732,26.720) .. (100.732,26.918) .. controls (100.732,27.116) and (100.893,27.277) .. (101.091,27.277) .. controls (101.289,27.277) and (101.450,27.116) .. (101.450,26.918) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (78.839,6.101)--(81.710,6.101);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (78.948,6.651)--(81.601,5.552);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (79.260,7.116)--(81.290,5.086);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (79.725,7.428)--(80.824,4.775);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (80.275,7.537)--(80.275,4.666);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (80.824,7.428)--(79.725,4.775);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (81.290,7.116)--(79.260,5.086);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.24pt] (81.601,6.651)--(78.948,5.552);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (80.634,6.101) .. controls (80.634,5.903) and (80.473,5.742) .. (80.275,5.742) .. controls (80.077,5.742) and (79.916,5.903) .. (79.916,6.101) .. controls (79.916,6.300) and (80.077,6.460) .. (80.275,6.460) .. controls (80.473,6.460) and (80.634,6.300) .. (80.634,6.101) -- cycle;\endgroup
\node at (13.160,9.930) {\footnotesize $P$};
\node at (58.860,9.810) {\footnotesize $F$};
\node at (80.873,16.151) {\footnotesize $S$};
\node at (100.254,9.810) {\footnotesize $G$};
\node at (107.551,9.331) {\footnotesize $P_1$};
\node at (54.912,29.789) {\footnotesize $F'$};
\node at (106.116,28.234) {\footnotesize $G'$};
\node at (79.916,2.393) {\footnotesize $H$};
\node at (100.852,40.795) {\footnotesize $X$};}
\DefFig{MB4_584.unnumbered}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (52.523,5.955)--(10.124,30.966);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (52.523,5.955)--(71.222,30.966);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (52.523,5.955)--(33.824,30.966);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (52.523,5.955)--(52.523,30.966);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.374pt] (52.523,5.955)--(41.917,58.835);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (10.124,30.966)--(10.124,8.337);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (71.222,30.966)--(71.222,53.595);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (52.523,30.966)--(52.523,39.744);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.33pt,dash pattern=on 2.25pt off 1.50pt] (5.358,4.807)--(77.332,58.121);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (2.978,30.966)--(79.440,30.966);\endgroup
\node at (9.766,34.777) {\color[HTML]{B25813}\footnotesize $K_2$};
\node at (33.348,33.824) {\color[HTML]{B25813}\footnotesize $K$};
\node at (39.899,34.301) {\color[HTML]{B25813}\footnotesize $C$};
\node at (55.262,28.108) {\color[HTML]{B25813}\footnotesize $P$};
\node at (75.271,35.254) {\color[HTML]{B25813}\footnotesize $K_1$};
\node at (6.789,11.434) {\color[HTML]{00586F}\footnotesize $L_2$};
\node at (67.887,56.453) {\color[HTML]{00586F}\footnotesize $L_1$};
\node at (50.260,42.876) {\color[HTML]{00586F}\footnotesize $Q$};
\node at (38.827,57.406) {\footnotesize $X$};
\node at (52.523,2.620) {\footnotesize $O$};}
\DefFig{MB4_616.1}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (4.035,120.027)--(121.112,120.027);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (4.035,120.027)--(4.035,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (4.035,113.140)--(121.112,113.140);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (10.922,120.027)--(10.922,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (4.035,106.253)--(121.112,106.253);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (17.809,120.027)--(17.809,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (4.035,99.366)--(121.112,99.366);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (24.696,120.027)--(24.696,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (4.035,92.480)--(121.112,92.480);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (31.583,120.027)--(31.583,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (4.035,85.593)--(121.112,85.593);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (38.470,120.027)--(38.470,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (4.035,78.706)--(121.112,78.706);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (45.357,120.027)--(45.357,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (4.035,71.819)--(121.112,71.819);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (52.243,120.027)--(52.243,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (4.035,64.932)--(121.112,64.932);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (59.130,120.027)--(59.130,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (4.035,58.045)--(121.112,58.045);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (66.017,120.027)--(66.017,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (4.035,51.158)--(121.112,51.158);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (72.904,120.027)--(72.904,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (4.035,44.272)--(121.112,44.272);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (79.791,120.027)--(79.791,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (4.035,37.385)--(121.112,37.385);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (86.678,120.027)--(86.678,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (4.035,30.498)--(121.112,30.498);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (93.565,120.027)--(93.565,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (4.035,23.611)--(121.112,23.611);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (100.451,120.027)--(100.451,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (4.035,16.724)--(121.112,16.724);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (107.338,120.027)--(107.338,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (4.035,9.837)--(121.112,9.837);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.26pt] (114.225,120.027)--(114.225,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (4.035,2.951)--(121.112,2.951);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (121.112,120.027)--(121.112,2.951);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (9.022,115.763) .. controls (11.545,114.331) and (13.175,112.899) .. (13.911,111.467);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (13.911,107.927) .. controls (13.175,106.495) and (11.545,105.062) .. (9.022,103.630);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (9.022,116.056) .. controls (13.824,114.369) and (17.387,112.682) .. (19.710,110.995);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (22.568,107.927) .. controls (23.110,106.811) and (23.110,105.695) .. (22.568,104.580);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (19.710,101.512) .. controls (17.387,99.825) and (13.824,98.138) .. (9.022,96.451);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (9.022,116.192) .. controls (10.339,115.853) and (11.606,115.514) .. (12.823,115.176);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (14.104,114.814) .. controls (19.199,113.352) and (23.363,111.891) .. (26.597,110.429);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (29.682,108.877) .. controls (32.205,107.444) and (33.835,106.012) .. (34.571,104.580);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (34.571,101.040) .. controls (33.835,99.608) and (32.205,98.175) .. (29.682,96.743);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (26.597,95.191) .. controls (22.346,93.270) and (16.488,91.348) .. (9.022,89.427);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (9.022,116.272) .. controls (10.319,116.008) and (11.586,115.744) .. (12.823,115.479);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (15.874,114.814) .. controls (20.879,113.698) and (25.341,112.582) .. (29.262,111.467);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (29.682,111.346) .. controls (31.013,110.964) and (32.280,110.581) .. (33.484,110.199);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (36.569,109.169) .. controls (41.372,107.482) and (44.934,105.795) .. (47.257,104.108);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (50.115,101.040) .. controls (50.657,99.924) and (50.657,98.809) .. (50.115,97.693);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (47.257,94.625) .. controls (44.934,92.938) and (41.372,91.251) .. (36.569,89.564);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (33.484,88.534) .. controls (27.115,86.510) and (18.961,84.485) .. (9.022,82.461);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (9.022,116.325) .. controls (10.309,116.107) and (11.577,115.890) .. (12.823,115.673);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (15.908,115.127) .. controls (22.714,113.907) and (28.870,112.687) .. (34.379,111.467);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (36.569,110.974) .. controls (37.875,110.675) and (39.142,110.376) .. (40.371,110.077);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (43.456,109.305) .. controls (44.773,108.967) and (46.040,108.628) .. (47.257,108.289);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (48.538,107.927) .. controls (53.633,106.465) and (57.797,105.004) .. (61.031,103.542);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (64.116,101.990) .. controls (66.640,100.557) and (68.270,99.125) .. (69.006,97.693);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (69.006,94.153) .. controls (68.270,92.721) and (66.640,91.289) .. (64.116,89.856);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (61.031,88.304) .. controls (56.780,86.383) and (50.922,84.462) .. (43.456,82.541);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (40.371,81.769) .. controls (31.810,79.686) and (21.361,77.604) .. (9.022,75.521);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (9.022,116.362) .. controls (10.304,116.177) and (11.571,115.992) .. (12.823,115.808);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (15.908,115.348) .. controls (24.853,114.001) and (33.007,112.654) .. (40.371,111.307);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (43.456,110.734) .. controls (44.749,110.490) and (46.016,110.246) .. (47.257,110.003);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (50.343,109.385) .. controls (51.640,109.121) and (52.907,108.857) .. (54.144,108.592);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (57.195,107.927) .. controls (64.096,106.388) and (69.966,104.850) .. (74.805,103.312);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (77.890,102.282) .. controls (82.693,100.595) and (86.255,98.908) .. (88.578,97.221);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (91.436,94.153) .. controls (91.978,93.037) and (91.978,91.922) .. (91.436,90.806);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (88.578,87.738) .. controls (86.255,86.051) and (82.693,84.364) .. (77.890,82.677);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (74.805,81.647) .. controls (68.436,79.623) and (60.282,77.598) .. (50.343,75.574);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (47.257,74.957) .. controls (36.470,72.837) and (23.724,70.717) .. (9.022,68.597);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (9.022,116.390) .. controls (10.300,116.229) and (11.567,116.068) .. (12.823,115.907);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (15.908,115.509) .. controls (17.188,115.343) and (18.455,115.176) .. (19.710,115.010);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (21.183,114.814) .. controls (30.558,113.561) and (39.249,112.309) .. (47.257,111.057);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (50.343,110.569) .. controls (51.628,110.363) and (52.895,110.158) .. (54.144,109.952);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (57.230,109.438) .. controls (58.517,109.221) and (59.784,109.003) .. (61.031,108.786);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (64.116,108.240) .. controls (73.505,106.557) and (81.659,104.874) .. (88.578,103.190);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (91.664,102.419) .. controls (99.130,100.498) and (104.988,98.576) .. (109.239,96.655);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (112.324,95.103) .. controls (114.848,93.671) and (116.477,92.238) .. (117.214,90.806);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (117.214,87.266) .. controls (116.477,85.834) and (114.848,84.402) .. (112.324,82.969);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (109.239,81.417) .. controls (104.988,79.496) and (99.130,77.575) .. (91.664,75.654);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (88.578,74.882) .. controls (80.018,72.799) and (69.568,70.717) .. (57.230,68.634);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.41pt,dash pattern=on 2.25pt off 1.50pt] (54.144,68.120) .. controls (41.109,65.974) and (26.068,63.828) .. (9.022,61.682);\endgroup
\node at (7.479,116.584) {\footnotesize $\mathit{0}$};
\node at (14.366,116.584) {\footnotesize $\mathit{1}$};
\node at (21.253,116.584) {\footnotesize $\mathit{2}$};
\node at (28.139,116.584) {\footnotesize $\mathit{3}$};
\node at (35.026,116.584) {\footnotesize $\mathit{4}$};
\node at (41.913,116.584) {\footnotesize $\mathit{5}$};
\node at (48.800,116.584) {\footnotesize $\mathit{6}$};
\node at (55.687,116.584) {\footnotesize $\mathit{7}$};
\node at (62.574,116.584) {\footnotesize $\mathit{8}$};
\node at (69.461,116.584) {\footnotesize $\mathit{9}$};
\node at (76.347,116.584) {\footnotesize $\mathit{10}$};
\node at (83.234,116.584) {\footnotesize $\mathit{11}$};
\node at (90.121,116.584) {\footnotesize $\mathit{12}$};
\node at (97.008,116.584) {\footnotesize $\mathit{13}$};
\node at (103.895,116.584) {\footnotesize $\mathit{14}$};
\node at (110.782,116.584) {\footnotesize $\mathit{15}$};
\node at (117.669,116.584) {\footnotesize $\mathit{16}$};
\node at (7.479,109.697) {\footnotesize $\mathit{1}$};
\node at (14.366,109.697) {\footnotesize $\mathit{1}$};
\node at (21.253,109.697) {\footnotesize $\mathit{1}$};
\node at (28.139,109.697) {\footnotesize $\mathit{1}$};
\node at (35.026,109.697) {\footnotesize $\mathit{1}$};
\node at (41.913,109.697) {\footnotesize $\mathit{1}$};
\node at (48.800,109.697) {\footnotesize $\mathit{1}$};
\node at (55.687,109.697) {\footnotesize $\mathit{1}$};
\node at (62.574,109.697) {\footnotesize $\mathit{1}$};
\node at (69.461,109.697) {\footnotesize $\mathit{1}$};
\node at (76.347,109.697) {\footnotesize $\mathit{1}$};
\node at (83.234,109.697) {\footnotesize $\mathit{1}$};
\node at (90.121,109.697) {\footnotesize $\mathit{1}$};
\node at (97.008,109.697) {\footnotesize $\mathit{1}$};
\node at (103.895,109.697) {\footnotesize $\mathit{1}$};
\node at (110.782,109.697) {\footnotesize $\mathit{1}$};
\node at (117.669,109.697) {\footnotesize $\mathit{1}$};
\node at (7.479,102.810) {\footnotesize $\mathit{2}$};
\node at (21.253,102.810) {\footnotesize $\mathit{2}$};
\node at (35.026,102.810) {\footnotesize $\mathit{2}$};
\node at (48.800,102.810) {\footnotesize $\mathit{2}$};
\node at (62.574,102.810) {\footnotesize $\mathit{2}$};
\node at (76.347,102.810) {\footnotesize $\mathit{2}$};
\node at (90.121,102.810) {\footnotesize $\mathit{2}$};
\node at (103.895,102.810) {\footnotesize $\mathit{2}$};
\node at (117.669,102.810) {\footnotesize $\mathit{2}$};
\node at (7.479,95.923) {\footnotesize $\mathit{3}$};
\node at (28.139,95.923) {\footnotesize $\mathit{3}$};
\node at (48.800,95.923) {\footnotesize $\mathit{3}$};
\node at (69.461,95.923) {\footnotesize $\mathit{3}$};
\node at (90.121,95.923) {\footnotesize $\mathit{3}$};
\node at (110.782,95.923) {\footnotesize $\mathit{3}$};
\node at (7.479,89.036) {\footnotesize $\mathit{4}$};
\node at (35.026,89.036) {\footnotesize $\mathit{4}$};
\node at (62.574,89.036) {\footnotesize $\mathit{4}$};
\node at (90.121,89.036) {\footnotesize $\mathit{4}$};
\node at (117.669,89.036) {\footnotesize $\mathit{4}$};
\node at (7.479,82.149) {\footnotesize $\mathit{5}$};
\node at (41.913,82.149) {\footnotesize $\mathit{5}$};
\node at (76.347,82.149) {\footnotesize $\mathit{5}$};
\node at (110.782,82.149) {\footnotesize $\mathit{5}$};
\node at (7.479,75.262) {\footnotesize $\mathit{6}$};
\node at (48.800,75.262) {\footnotesize $\mathit{6}$};
\node at (90.121,75.262) {\footnotesize $\mathit{6}$};
\node at (7.479,68.376) {\footnotesize $\mathit{7}$};
\node at (55.687,68.376) {\footnotesize $\mathit{7}$};
\node at (103.895,68.376) {\footnotesize $\mathit{7}$};
\node at (7.479,61.489) {\footnotesize $\mathit{8}$};
\node at (62.574,61.489) {\footnotesize $\mathit{8}$};
\node at (117.669,61.489) {\footnotesize $\mathit{8}$};
\node at (7.479,54.602) {\footnotesize $\mathit{9}$};
\node at (69.461,54.602) {\footnotesize $\mathit{9}$};
\node at (7.479,47.715) {\footnotesize $\mathit{10}$};
\node at (76.347,47.715) {\footnotesize $\mathit{10}$};
\node at (7.479,40.828) {\footnotesize $\mathit{11}$};
\node at (83.234,40.828) {\footnotesize $\mathit{11}$};
\node at (7.479,33.941) {\footnotesize $\mathit{12}$};
\node at (90.121,33.941) {\footnotesize $\mathit{12}$};
\node at (7.479,27.054) {\footnotesize $\mathit{13}$};
\node at (97.008,27.054) {\footnotesize $\mathit{13}$};
\node at (7.479,20.168) {\footnotesize $\mathit{14}$};
\node at (103.895,20.168) {\footnotesize $\mathit{14}$};
\node at (7.479,13.281) {\footnotesize $\mathit{15}$};
\node at (110.782,13.281) {\footnotesize $\mathit{15}$};
\node at (7.479,6.394) {\footnotesize $\mathit{16}$};
\node at (117.669,6.394) {\footnotesize $\mathit{16}$};}
\DefFig{MB4_638.unnumbered}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (6.732,36.382)--(60.732,36.382);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (6.732,33.804)--(60.732,33.804);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (6.732,31.225)--(60.732,31.225);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (6.732,28.647)--(60.732,28.647);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (6.732,26.069)--(60.732,26.069);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=1.05pt] (43.973,36.382)--(43.973,32.371);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=1.05pt] (43.973,31.225)--(43.973,26.069);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (6.732,13.034)--(60.732,13.034);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (6.732,10.456)--(60.732,10.456);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (6.732,7.878)--(60.732,7.878);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (6.732,5.300)--(60.732,5.300);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (6.732,2.721)--(60.732,2.721);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=1.05pt] (43.973,13.034)--(43.973,2.721);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (84.366,36.382)--(130.631,36.382);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (84.366,33.804)--(130.631,33.804);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (84.366,31.225)--(130.631,31.225);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (84.366,28.647)--(130.631,28.647);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (84.366,26.069)--(130.631,26.069);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=1.05pt] (113.872,36.382)--(113.872,26.069);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (84.366,13.034)--(130.631,13.034);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (84.366,10.456)--(130.631,10.456);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (84.366,7.878)--(130.631,7.878);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (84.366,5.300)--(130.631,5.300);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.35pt] (84.366,2.721)--(130.631,2.721);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=1.05pt] (113.872,13.034)--(113.872,2.721);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (9.740,27.215) .. controls (8.021,28.217) and (8.881,30.509) .. (11.172,31.082) .. controls (14.610,32.228) and (14.467,25.782) .. (10.743,25.926) .. controls (7.735,25.926) and (5.729,29.363) .. (8.451,32.658) .. controls (10.313,34.950) and (11.889,36.525) .. (10.743,37.957) .. controls (9.740,39.103) and (9.024,36.668) .. (9.740,34.233) .. controls (8.737,35.952) and (9.024,39.103) .. (10.456,38.817) .. controls (12.032,38.387) and (12.175,35.522) .. (10.027,32.371) .. controls (6.732,28.361) and (8.021,26.212) .. (10.886,26.212) .. controls (13.751,26.069) and (13.751,30.939) .. (11.172,30.223) .. controls (9.454,29.936) and (8.737,28.361) .. (9.883,27.358) .. controls (9.883,27.215) and (9.740,27.215) .. (9.740,27.215) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (9.740,34.520) .. controls (10.599,31.225) and (12.032,27.931) .. (11.459,25.353) .. controls (11.172,24.064) and (9.454,22.488) .. (8.308,23.634) .. controls (8.021,23.920) and (8.021,24.493) .. (8.451,24.637) .. controls (9.310,22.631) and (11.029,24.207) .. (11.172,25.496) .. controls (11.602,27.931) and (10.456,31.225) .. (9.454,34.663) .. controls (9.454,34.806) and (9.740,34.806) .. (9.740,34.520) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (9.540,24.207) .. controls (9.540,23.764) and (9.180,23.405) .. (8.737,23.405) .. controls (8.294,23.405) and (7.935,23.764) .. (7.935,24.207) .. controls (7.935,24.650) and (8.294,25.009) .. (8.737,25.009) .. controls (9.180,25.009) and (9.540,24.650) .. (9.540,24.207) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (7.162,10.313) .. controls (5.873,12.605) and (9.597,13.751) .. (11.172,11.172) .. controls (12.605,8.737) and (10.027,6.016) .. (6.732,5.873) .. controls (7.019,6.302) and (10.027,6.446) .. (10.456,9.597) .. controls (10.886,12.318) and (8.164,13.178) .. (7.448,11.459) .. controls (7.305,11.172) and (7.448,10.599) .. (7.162,10.313) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (8.107,10.456) .. controls (8.107,10.013) and (7.748,9.654) .. (7.305,9.654) .. controls (6.862,9.654) and (6.503,10.013) .. (6.503,10.456) .. controls (6.503,10.899) and (6.862,11.258) .. (7.305,11.258) .. controls (7.748,11.258) and (8.107,10.899) .. (8.107,10.456) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (13.464,11.602) .. controls (13.464,11.286) and (13.208,11.029) .. (12.891,11.029) .. controls (12.575,11.029) and (12.318,11.286) .. (12.318,11.602) .. controls (12.318,11.919) and (12.575,12.175) .. (12.891,12.175) .. controls (13.208,12.175) and (13.464,11.919) .. (13.464,11.602) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (13.464,9.167) .. controls (13.464,8.851) and (13.208,8.594) .. (12.891,8.594) .. controls (12.575,8.594) and (12.318,8.851) .. (12.318,9.167) .. controls (12.318,9.484) and (12.575,9.740) .. (12.891,9.740) .. controls (13.208,9.740) and (13.464,9.484) .. (13.464,9.167) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (22.130,36.239)--(22.130,22.345);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (24.469,30.862) .. controls (24.829,30.425) and (24.619,29.658) .. (23.999,29.146) .. controls (23.380,28.635) and (22.586,28.575) .. (22.226,29.011) .. controls (21.866,29.447) and (22.076,30.215) .. (22.696,30.726) .. controls (23.315,31.237) and (24.109,31.298) .. (24.469,30.862) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (24.469,33.440) .. controls (24.829,33.004) and (24.619,32.236) .. (23.999,31.725) .. controls (23.380,31.214) and (22.586,31.153) .. (22.226,31.589) .. controls (21.866,32.025) and (22.076,32.793) .. (22.696,33.304) .. controls (23.315,33.815) and (24.109,33.876) .. (24.469,33.440) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (24.469,37.307) .. controls (24.829,36.871) and (24.619,36.103) .. (23.999,35.592) .. controls (23.380,35.081) and (22.586,35.020) .. (22.226,35.456) .. controls (21.866,35.893) and (22.076,36.661) .. (22.696,37.172) .. controls (23.315,37.683) and (24.109,37.744) .. (24.469,37.307) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (24.469,11.382) .. controls (24.829,10.945) and (24.619,10.177) .. (23.999,9.666) .. controls (23.380,9.155) and (22.586,9.095) .. (22.226,9.531) .. controls (21.866,9.967) and (22.076,10.735) .. (22.696,11.246) .. controls (23.315,11.757) and (24.109,11.818) .. (24.469,11.382) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (22.130,10.313)--(22.130,4.297);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (35.021,36.239)--(35.021,22.345);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (37.360,30.862) .. controls (37.720,30.425) and (37.510,29.658) .. (36.891,29.146) .. controls (36.271,28.635) and (35.477,28.575) .. (35.117,29.011) .. controls (34.757,29.447) and (34.968,30.215) .. (35.587,30.726) .. controls (36.206,31.237) and (37.000,31.298) .. (37.360,30.862) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (37.360,34.729) .. controls (37.720,34.293) and (37.510,33.525) .. (36.891,33.014) .. controls (36.271,32.503) and (35.477,32.442) .. (35.117,32.878) .. controls (34.757,33.314) and (34.968,34.082) .. (35.587,34.594) .. controls (36.206,35.105) and (37.000,35.165) .. (37.360,34.729) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (37.360,37.307) .. controls (37.720,36.871) and (37.510,36.103) .. (36.891,35.592) .. controls (36.271,35.081) and (35.477,35.020) .. (35.117,35.456) .. controls (34.757,35.893) and (34.968,36.661) .. (35.587,37.172) .. controls (36.206,37.683) and (37.000,37.744) .. (37.360,37.307) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (37.360,8.803) .. controls (37.720,8.367) and (37.510,7.599) .. (36.891,7.088) .. controls (36.271,6.577) and (35.477,6.516) .. (35.117,6.953) .. controls (34.757,7.389) and (34.968,8.157) .. (35.587,8.668) .. controls (36.206,9.179) and (37.000,9.240) .. (37.360,8.803) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (35.021,7.735)--(35.021,1.719);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (32.658,40.393)--(32.658,32.371);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (33.804,40.393)--(33.804,32.371);\endgroup
\begingroup\color[HTML]{00586F}\fill (31.942,37.814) .. controls (31.942,37.814) and (34.520,38.530) .. (34.520,38.530) .. controls (34.520,38.530) and (34.520,37.528) .. (34.520,37.528) .. controls (34.520,37.528) and (31.942,36.812) .. (31.942,36.812) .. controls (31.942,36.812) and (31.942,37.814) .. (31.942,37.814) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (31.942,35.236) .. controls (31.942,35.236) and (34.520,35.952) .. (34.520,35.952) .. controls (34.520,35.952) and (34.520,34.950) .. (34.520,34.950) .. controls (34.520,34.950) and (31.942,34.233) .. (31.942,34.233) .. controls (31.942,34.233) and (31.942,35.236) .. (31.942,35.236) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (50.491,37.528)--(50.491,23.634);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (52.829,32.151) .. controls (53.189,31.715) and (52.979,30.947) .. (52.360,30.436) .. controls (51.741,29.924) and (50.947,29.864) .. (50.587,30.300) .. controls (50.227,30.736) and (50.437,31.504) .. (51.056,32.015) .. controls (51.675,32.526) and (52.469,32.587) .. (52.829,32.151) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (52.829,34.729) .. controls (53.189,34.293) and (52.979,33.525) .. (52.360,33.014) .. controls (51.741,32.503) and (50.947,32.442) .. (50.587,32.878) .. controls (50.227,33.314) and (50.437,34.082) .. (51.056,34.594) .. controls (51.675,35.105) and (52.469,35.165) .. (52.829,34.729) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (52.829,38.596) .. controls (53.189,38.160) and (52.979,37.392) .. (52.360,36.881) .. controls (51.741,36.370) and (50.947,36.309) .. (50.587,36.746) .. controls (50.227,37.182) and (50.437,37.950) .. (51.056,38.461) .. controls (51.675,38.972) and (52.469,39.033) .. (52.829,38.596) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (52.829,12.671) .. controls (53.189,12.235) and (52.979,11.467) .. (52.360,10.955) .. controls (51.741,10.444) and (50.947,10.384) .. (50.587,10.820) .. controls (50.227,11.256) and (50.437,12.024) .. (51.056,12.535) .. controls (51.675,13.046) and (52.469,13.107) .. (52.829,12.671) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (50.491,11.602)--(50.491,5.586);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (94.321,32.658)--(94.321,42.398);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (94.225,33.440) .. controls (94.585,33.004) and (94.374,32.236) .. (93.755,31.725) .. controls (93.136,31.214) and (92.342,31.153) .. (91.982,31.589) .. controls (91.622,32.025) and (91.832,32.793) .. (92.451,33.304) .. controls (93.071,33.815) and (93.865,33.876) .. (94.225,33.440) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (94.225,37.307) .. controls (94.585,36.871) and (94.374,36.103) .. (93.755,35.592) .. controls (93.136,35.081) and (92.342,35.020) .. (91.982,35.456) .. controls (91.622,35.893) and (91.832,36.661) .. (92.451,37.172) .. controls (93.071,37.683) and (93.865,37.744) .. (94.225,37.307) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (94.225,13.960) .. controls (94.585,13.524) and (94.374,12.756) .. (93.755,12.245) .. controls (93.136,11.734) and (92.342,11.673) .. (91.982,12.109) .. controls (91.622,12.545) and (91.832,13.313) .. (92.451,13.824) .. controls (93.071,14.335) and (93.865,14.396) .. (94.225,13.960) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (91.886,12.891)--(91.886,6.875);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (107.355,30.080)--(107.355,42.398);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (107.259,30.862) .. controls (107.619,30.425) and (107.409,29.658) .. (106.790,29.146) .. controls (106.170,28.635) and (105.377,28.575) .. (105.016,29.011) .. controls (104.656,29.447) and (104.867,30.215) .. (105.486,30.726) .. controls (106.105,31.237) and (106.899,31.298) .. (107.259,30.862) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (107.259,37.307) .. controls (107.619,36.871) and (107.409,36.103) .. (106.790,35.592) .. controls (106.170,35.081) and (105.377,35.020) .. (105.016,35.456) .. controls (104.656,35.893) and (104.867,36.661) .. (105.486,37.172) .. controls (106.105,37.683) and (106.899,37.744) .. (107.259,37.307) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (107.259,8.803) .. controls (107.619,8.367) and (107.409,7.599) .. (106.790,7.088) .. controls (106.170,6.577) and (105.377,6.516) .. (105.016,6.953) .. controls (104.656,7.389) and (104.867,8.157) .. (105.486,8.668) .. controls (106.105,9.179) and (106.899,9.240) .. (107.259,8.803) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (104.920,7.735)--(104.920,1.719);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (102.557,40.393)--(102.557,32.371);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (103.703,40.393)--(103.703,32.371);\endgroup
\begingroup\color[HTML]{00586F}\fill (101.841,37.814) .. controls (101.841,37.814) and (104.419,38.530) .. (104.419,38.530) .. controls (104.419,38.530) and (104.419,37.528) .. (104.419,37.528) .. controls (104.419,37.528) and (101.841,36.812) .. (101.841,36.812) .. controls (101.841,36.812) and (101.841,37.814) .. (101.841,37.814) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (101.841,35.236) .. controls (101.841,35.236) and (104.419,35.952) .. (104.419,35.952) .. controls (104.419,35.952) and (104.419,34.950) .. (104.419,34.950) .. controls (104.419,34.950) and (101.841,34.233) .. (101.841,34.233) .. controls (101.841,34.233) and (101.841,35.236) .. (101.841,35.236) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (122.825,31.369)--(122.825,42.398);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (122.728,32.151) .. controls (123.089,31.715) and (122.878,30.947) .. (122.259,30.436) .. controls (121.640,29.924) and (120.846,29.864) .. (120.486,30.300) .. controls (120.126,30.736) and (120.336,31.504) .. (120.955,32.015) .. controls (121.575,32.526) and (122.368,32.587) .. (122.728,32.151) -- cycle;\endgroup
\begingroup\color[HTML]{00586F}\fill (122.728,38.596) .. controls (123.089,38.160) and (122.878,37.392) .. (122.259,36.881) .. controls (121.640,36.370) and (120.846,36.309) .. (120.486,36.746) .. controls (120.126,37.182) and (120.336,37.950) .. (120.955,38.461) .. controls (121.575,38.972) and (122.368,39.033) .. (122.728,38.596) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (122.728,12.671) .. controls (123.089,12.235) and (122.878,11.467) .. (122.259,10.955) .. controls (121.640,10.444) and (120.846,10.384) .. (120.486,10.820) .. controls (120.126,11.256) and (120.336,12.024) .. (120.955,12.535) .. controls (121.575,13.046) and (122.368,13.107) .. (122.728,12.671) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.34pt] (120.390,11.602)--(120.390,5.586);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (24.637,28.217) .. controls (27.891,27.286) and (31.654,27.286) .. (34.806,28.217) .. controls (31.654,26.355) and (27.891,26.355) .. (24.637,28.217) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (39.103,33.231) .. controls (42.358,32.300) and (46.121,32.300) .. (49.273,33.231) .. controls (46.121,31.369) and (42.358,31.369) .. (39.103,33.231) -- cycle;\endgroup
\node at (27.645,48.700) {\large $\displaystyle \left(\frac{135}{128}\right)$};
\node at (43.400,48.700) {\large $\displaystyle \left(\frac{16}{15}\right)$};
\node at (99.119,48.700) {\large $\displaystyle \left(\frac{135}{128}\right)$};
\node at (115.018,48.700) {\large $\displaystyle \left(\frac{16}{15}\right)$};
\node at (72.477,26.928) {\large $\displaystyle \mathrm{or}$};}
\DefFig{MB4_667.1}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (30.981,6.088)--(5.547,6.088);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (5.547,6.088)--(5.547,54.792);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.43pt] (5.547,54.792)--(30.981,6.088);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (28.952,28.411)--(28.952,53.845);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (28.952,53.845)--(77.656,53.845);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (77.656,53.845)--(28.952,28.411);\endgroup
\node at (31.522,3.382) {\color[HTML]{00586F}\footnotesize $A$};
\node at (4.600,3.382) {\color[HTML]{00586F}\footnotesize $B$};
\node at (5.141,57.904) {\color[HTML]{00586F}\footnotesize $C$};
\node at (29.222,25.705) {\color[HTML]{B25813}\footnotesize $F$};
\node at (28.952,56.956) {\color[HTML]{B25813}\footnotesize $G$};
\node at (78.197,56.821) {\color[HTML]{B25813}\footnotesize $H$};}
\DefFig{MB4_668.2}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.372,40.465)--(9.596,8.629);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (54.598,40.584)--(54.821,8.748);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (72.748,56.428)--(72.971,24.592);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (27.522,56.309)--(27.745,24.473);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (9.372,40.465)--(54.598,40.584);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (54.598,40.584)--(72.748,56.428);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (9.372,40.465)--(27.522,56.309);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (27.522,56.309)--(72.748,56.428);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.43pt] (9.372,40.465)--(72.748,56.428);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (9.596,8.629)--(54.821,8.748);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (54.821,8.748)--(72.971,24.592);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (9.596,8.629)--(27.745,24.473);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (27.745,24.473)--(72.971,24.592);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.43pt,dash pattern=on 2.25pt off 1.50pt] (9.596,8.629)--(72.971,24.592);\endgroup
\node at (9.224,5.356) {\footnotesize $M$};
\node at (6.100,39.573) {\footnotesize $N$};
\node at (51.474,37.341) {\footnotesize $O$};
\node at (27.076,59.508) {\footnotesize $P$};
\node at (74.385,59.656) {\footnotesize $Q$};
\node at (55.491,5.356) {\footnotesize $O_1$};
\node at (23.506,25.588) {\footnotesize $P_1$};
\node at (77.211,23.357) {\footnotesize $Q_1$};}
\DefFig{MB4_672.3}{%
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (11.390,13.539)--(46.419,26.003);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (46.419,26.003)--(67.909,13.539);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.42pt] (11.390,13.539)--(67.909,13.539);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (15.366,52.759)--(50.395,65.223);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (50.395,65.223)--(71.885,52.759);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (71.885,52.759)--(15.366,52.759);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (11.390,13.539)--(15.366,52.759);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (46.419,26.003)--(50.395,65.223);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (67.909,13.539)--(71.885,52.759);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (102.589,3.712)--(86.942,47.686);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (83.247,28.248)--(103.053,62.396);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (101.004,62.518)--(101.004,3.653);\endgroup
\node at (10.100,9.456) {\footnotesize $A$};
\node at (50.072,28.797) {\footnotesize $B$};
\node at (67.480,9.671) {\footnotesize $C$};
\node at (11.605,54.156) {\footnotesize $F$};
\node at (51.362,68.984) {\footnotesize $G$};
\node at (75.861,53.941) {\footnotesize $H$};
\node at (52.651,17.407) {\color[HTML]{00586F}\footnotesize $a$};
\node at (41.261,9.456) {\color[HTML]{00586F}\footnotesize $b$};
\node at (28.367,24.069) {\color[HTML]{00586F}\footnotesize $c$};
\node at (106.377,8.166) {\color[HTML]{B25813}\footnotesize $A'$};
\node at (84.027,40.617) {\color[HTML]{B25813}\footnotesize $B'$};
\node at (107.022,58.669) {\color[HTML]{B25813}\footnotesize $C'$};
\node at (92.193,54.156) {\color[HTML]{B25813}\footnotesize $a'$};
\node at (105.732,36.748) {\color[HTML]{B25813}\footnotesize $b'$};
\node at (90.474,22.350) {\color[HTML]{B25813}\footnotesize $c'$};}
\DefFig{MB4_679.4}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (38.190,30.960)--(9.115,8.487);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (9.115,8.487)--(75.436,8.487);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (38.190,30.960)--(50.631,40.577);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (38.190,30.960)--(38.190,8.487);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (75.436,8.487)--(50.631,40.577);\endgroup
\node at (5.815,8.172) {\color[HTML]{00586F}\footnotesize $F$};
\node at (37.404,34.418) {\color[HTML]{00586F}\footnotesize $G$};
\node at (78.265,8.329) {\color[HTML]{00586F}\footnotesize $H$};
\node at (38.347,4.715) {\color[HTML]{B25813}\footnotesize $G'$};
\node at (52.019,43.533) {\color[HTML]{B25813}\footnotesize $H'$};}
\DefFig{MB4_680.5}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (7.480,11.328)--(110.497,10.579);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (83.908,9.276)--(83.929,12.269);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (105.747,9.118)--(105.769,12.110);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (16.671,42.532)--(56.210,53.859);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (56.210,53.859)--(72.667,83.781);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (16.671,42.532)--(72.667,83.781);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (16.671,42.532)--(16.444,11.262);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (56.210,53.859)--(55.899,10.976);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.38pt] (72.667,83.781)--(72.138,10.858);\endgroup
\node at (12.610,43.173) {\footnotesize $A$};
\node at (60.912,53.432) {\footnotesize $B$};
\node at (72.881,88.269) {\footnotesize $C$};
\node at (15.816,6.626) {\footnotesize $A'$};
\node at (55.783,6.626) {\footnotesize $B'$};
\node at (72.240,6.412) {\footnotesize $C'$};
\node at (82.926,15.602) {\footnotesize $D$};
\node at (105.154,15.388) {\footnotesize $E$};
\node at (94.467,14.533) {\footnotesize $f$};
\node at (37.830,44.241) {\color[HTML]{00586F}\footnotesize $a$};
\node at (66.683,64.332) {\color[HTML]{00586F}\footnotesize $b$};
\node at (42.318,67.751) {\color[HTML]{B25813}\footnotesize $s$};}
\DefFig{MB4_681.6}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (29.199,56.643)--(75.311,56.882);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (75.311,56.882)--(61.749,30.555);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (29.199,56.643)--(15.637,30.316);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (15.637,30.316)--(61.749,30.555);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (15.637,30.316)--(7.635,14.783);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.42pt] (15.637,30.316)--(75.311,56.882);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (37.177,7.659)--(37.059,30.427);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (37.177,7.659)--(25.196,34.572);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.37pt,dash pattern=on 2.25pt off 1.50pt] (37.177,7.659)--(10.930,21.180);\endgroup
\node at (12.446,30.954) {\footnotesize $A$};
\node at (61.111,27.604) {\footnotesize $B$};
\node at (76.588,60.313) {\footnotesize $C$};
\node at (29.199,60.153) {\footnotesize $D$};
\node at (36.858,4.308) {\footnotesize $M$};
\node at (40.368,27.604) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (7.180,22.338) {\color[HTML]{00586F}\footnotesize $D'$};
\node at (25.051,38.134) {\color[HTML]{B25813}\footnotesize $C'$};}
\DefFig{MB4_683.7}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (6.492,56.267)--(31.689,56.267);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (46.374,67.087)--(46.374,39.263);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (6.956,18.086)--(29.216,18.086);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (29.216,18.086)--(29.216,50.393);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (6.956,18.086)--(29.216,50.393);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (36.481,8.038)--(67.551,8.038);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (67.551,8.038)--(67.551,21.487);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.42pt] (36.481,8.038)--(67.551,21.487);\endgroup
\node at (18.859,58.895) {\color[HTML]{00586F}\footnotesize $u$};
\node at (48.847,53.484) {\color[HTML]{B25813}\footnotesize $v$};
\node at (6.338,15.613) {\footnotesize $F$};
\node at (31.689,51.166) {\footnotesize $G$};
\node at (28.906,15.613) {\footnotesize $H$};
\node at (16.385,37.099) {\footnotesize $a$};
\node at (36.635,5.101) {\footnotesize $F'$};
\node at (68.942,24.269) {\footnotesize $G'$};
\node at (67.706,5.101) {\footnotesize $H'$};
\node at (51.320,17.777) {\footnotesize $a'$};}
\DefFig{MB4_691.8}{%
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (11.138,5.676)--(17.777,15.421);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (11.138,5.676)--(26.238,14.029);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (11.138,5.676)--(10.924,29.665);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (17.777,15.421)--(32.878,23.775);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,line width=0.39pt,dash pattern=on 2.25pt off 1.50pt] (17.777,15.421)--(17.563,39.410);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (26.238,14.029)--(32.878,23.775);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (26.238,14.029)--(26.024,38.018);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (32.878,23.775)--(32.663,47.764);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (10.924,29.665)--(17.563,39.410);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (10.924,29.665)--(26.024,38.018);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (17.563,39.410)--(32.663,47.764);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (26.024,38.018)--(32.663,47.764);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (42.302,11.031)--(70.682,5.569);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (70.682,5.569)--(79.463,16.707);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (79.463,16.707)--(42.302,11.031);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (93.278,9.853)--(121.658,4.391);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (121.658,4.391)--(130.440,15.529);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (130.440,15.529)--(93.278,9.853);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (42.302,11.031)--(70.467,11.566);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (70.467,11.566)--(59.865,20.455);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (59.865,20.455)--(42.302,11.031);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (70.247,36.275)--(59.683,40.845);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (70.467,11.566)--(70.247,36.275);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (59.865,20.455)--(59.683,40.845);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (42.302,11.031)--(42.096,34.060);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (100.606,38.228)--(93.278,9.853);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (93.278,9.853)--(100.775,19.277);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.39pt] (100.775,19.277)--(100.606,38.228);\endgroup
\node at (9.531,2.784) {\footnotesize $D$};
\node at (14.350,17.563) {\footnotesize $F_1$};
\node at (27.204,11.972) {\footnotesize $G_1$};
\node at (35.662,49.691) {\footnotesize $C$};
\node at (6.104,29.665) {\color[HTML]{B25813}\footnotesize $H_1$};
\node at (41.124,7.175) {\footnotesize $D$};
\node at (74.216,36.840) {\footnotesize $A$};
\node at (59.223,44.658) {\footnotesize $B$};
\node at (68.004,8.996) {\footnotesize $A'$};
\node at (55.367,23.132) {\footnotesize $B'$};
\node at (40.344,35.225) {\color[HTML]{B25813}\footnotesize $H_1$};
\node at (71.252,4.159) {\color[HTML]{00586F}\footnotesize $F'$};
\node at (84.068,17.349) {\color[HTML]{00586F}\footnotesize $G'$};
\node at (90.065,8.889) {\color[HTML]{00586F}\footnotesize $J$};
\node at (125.085,3.106) {\color[HTML]{00586F}\footnotesize $F$};
\node at (133.545,16.171) {\color[HTML]{00586F}\footnotesize $G$};
\node at (103.988,39.303) {\color[HTML]{B25813}\footnotesize $H$};
\node at (104.416,18.848) {\color[HTML]{B25813}\footnotesize $K$};}
\DefFig{MB4_707.1}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (59.942,56.833)--(10.365,6.219);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (10.365,6.219)--(75.489,6.737);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (75.489,6.737)--(59.942,56.833);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (45.975,6.502)--(68.978,27.719);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (68.978,27.719)--(33.423,29.760);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.39pt] (33.423,29.760)--(45.975,6.502);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (59.942,56.833)--(45.975,6.502);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (10.365,6.219)--(68.978,27.719);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes,line width=0.38pt,dash pattern=on 2.25pt off 1.50pt] (75.489,6.737)--(33.423,29.760);\endgroup
\node at (60.115,60.288) {\footnotesize $A$};
\node at (6.392,6.219) {\footnotesize $B$};
\node at (77.735,6.392) {\footnotesize $C$};
\node at (45.432,3.109) {\color[HTML]{00586F}\footnotesize $A'$};
\node at (72.898,28.676) {\color[HTML]{00586F}\footnotesize $B'$};
\node at (30.403,32.130) {\color[HTML]{00586F}\footnotesize $C'$};
\node at (56.833,31.785) {\color[HTML]{B25813}\footnotesize $A''$};
\node at (34.549,19.347) {\color[HTML]{B25813}\footnotesize $B''$};
\node at (63.570,17.620) {\color[HTML]{B25813}\footnotesize $C''$};
\node at (51.478,16.411) {\color[HTML]{B25813}\footnotesize $Z$};}
\DefFig{MB4_708.2}{%
\begingroup\color[HTML]{00586F}\draw[hair,line width=0.41pt] (17.139,64.586)--(7.758,6.675);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (17.139,64.586)--(46.365,42.894);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (46.365,42.894)--(7.758,6.675);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (46.365,42.894)--(13.625,42.894);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,line width=0.39pt] (46.365,42.894)--(11.426,29.318);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair,line width=0.41pt] (17.139,64.586)--(26.096,23.879);\endgroup
\node at (16.598,67.292) {\color[HTML]{00586F}\footnotesize $A$};
\node at (7.216,3.789) {\color[HTML]{00586F}\footnotesize $B$};
\node at (9.922,42.937) {\color[HTML]{00586F}\footnotesize $D$};
\node at (7.518,29.127) {\color[HTML]{00586F}\footnotesize $E$};
\node at (48.710,43.117) {\footnotesize $C$};
\node at (24.896,45.824) {\color[HTML]{B25813}\footnotesize $D'$};
\node at (27.061,31.900) {\color[HTML]{B25813}\footnotesize $E'$};
\node at (27.422,20.566) {\color[HTML]{B25813}\footnotesize $B'$};}

\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-top}\BookStart{Volume IV\\ Celestial Mechanics, Optics and Analysis}{IV. Celestial Mechanics, Optics and Analysis (1887)}
\UnitStart{P}{FRONT MATTER}{Title page, preface and contents}
\Source{\emph{Gesammelte Werke}~IV (1887), pp.~V--XII}
\PaperTitle{\NFolio{MB4}{V}August Ferdinand Möbius, Collected Works.}
\Center{Published at the Initiative of the Royal Saxon Society of Sciences.}
\Center{Fourth Volume}
\Center{Edited}
\Center{by}
\Center{W. Scheibner.}
\Center{With a Supplement}
\Center{Edited by}
\Center{F. Klein.}
\Center{Leipzig}
\Center{Published by S. Hirzel}
\Center{1887.}
\NFolio{MB4}{VII}\Head{\HeadMark{P-h2724}{Preface}Preface.}
This fourth and final volume of \Sp{Möbius}'s collected works contains, besides the \emph{Elemente der Mechanik des Himmels}, a number of papers, some on astronomy and dioptrics, others on mathematics, in German as well as Latin. Several university programs in particular are written in Latin. The order of these papers is somewhat arbitrary, although chronology and the relation between their subjects have both been taken into account. In certain places the editor has allowed himself to add notes, marked as such, chiefly in the \emph{Elemente der Mechanik des Himmels}, where notes of this kind could easily have been multiplied. Indeed, advances in astronomy since the work appeared in 1843 have made it possible to improve or supplement a number of details, especially numerical data and references to the literature. The editor therefore asked himself whether it might be desirable to revise such details throughout, or to recalculate the values in light of more recent research and measurements. He nevertheless decided against such a revision and confined himself to the most necessary remarks and references to more recent results. Two considerations settled the matter. For one, no one will take up the book to look up or learn from it the latest and most accurate astronomical \NFolio{MB4}{VIII}values. Where all that essentially matters is explaining the methods and showing that they can be applied, the figures chosen by \Sp{Möbius} himself are entirely sufficient. For another, if the numerical values used 50 years ago were replaced by those now regarded as most accurate, the new data would be just as antiquated and as much in need of revision in another 50 years as \Sp{Möbius}'s figures are today.

Since the other principles followed in editing the volume have stayed the same as in the earlier volumes, there is little to add here. Once again the figures are placed throughout in the text, and here and there they could have been a little more accurate. Three additional sections could be added to the author's habilitation thesis of 1815 from the original manuscript found among the papers left by \Sp{Möbius}. Otherwise, the only thing taken from the estate is the treatment of a problem in acoustics that gave rise to a correspondence between \Sp{Möbius} and \Sp{Grassmann}, which seemed of some interest to present. The geometric appendix of the short work on the \emph{Leipziger Universitätssternwarte} from 1823 has already been printed in vol. I and has therefore been left out here on p. 476. Of the two astronomical writings for a wider public by \Sp{Möbius}, on \emph{Halley's Comet} and the \emph{Hauptsätze der Astronomie}, only the titles and some summaries of the contents have been included at the end of the volume, in view of the works' popular character. Finally, a few isolated observations published from time to time in astronomical journals have been left out, as has a note on the value \(0^{0}\) (\emph{Beweis der Gleichung \(0^{0}=1\), nach J. F. Pfaff}, \Sp{Crelle}'s Journal, vol. XII, pp. 134--136, to be compared with the comments of two anonymous writers in the same journal, vol. XI, p. 272, and vol. XII, p. 292). The same applies to a comment, printed in the \emph{Leipziger Berichte} of July 1, 1856, pp. 113--115, about the roots of fourth-degree equations, on an article by \Sp{Drobisch} \emph{über die im fünften Buche der Conica des Apollonius behandelte Aufgabe.}\Qm{78}\Qt{78}{``on the problem treated in the fifth book of the Conics of Apollonius''}

\NFolio{MB4}{IX}In proofreading this volume I received thorough assistance from Dr. C. \Sp{Reinhardt}, now a senior teacher at the princely school in Meissen, for which I owe him my sincere thanks.

\Sp{Leipzig}, Christmas 1886.

\Right{Wilh. Scheibner.}
By resolution of the Royal Saxon Society of Sciences, a supplement has been added to the present volume containing several contributions and compilations edited by Dr. \Sp{Reinhardt}. It contains first, from Möbius's papers, fragments of two previously unknown papers that appear interesting in several respects. Above all it gives the report, already announced in the preface to the second volume of the collected works, on how Möbius's principal writings arose and how they are related. Finally it gives a chronological register of the writings and papers arranged by subject in vols. I--IV.

\Sp{Göttingen}, November 1887.

\Right{F. Klein.}
\NFolio{MB4}{XI}\Head{\HeadMark{P-h2733}{Contents of the Fourth Volume}Contents of the Fourth Volume.}
The Elements of Celestial Mechanics. Leipzig 1843, 1--318

Elementary Derivation of Newton's Law from Kepler's Laws of Planetary Motion 1845. [Crelle's Journal, vol. 31], 319--324

Variationum quas elementa motus perturbati planetarum subeunt nova et facilis evolutio\Qm{79}\Qt{79}{``A New and Easy Derivation of the Variations Undergone by the Elements of the Perturbed Motion of the Planets''}. Lipsiae 1844. [Crelle's Journal, vol. 32], 325--342

De computandis occultationibus fixarum per planetas\Qm{80}\Qt{80}{``On Calculating Occultations of Fixed Stars by Planets''}. Lipsiae 1815., 343--379

A Contribution to the Theory of Solving Numerical Equations 1852. [Leipziger Sitzungsberichte, math.-phys. Classe, vol. 4], 381--386

De peculiaribus quibusdam aequationum trigonometricarum affectionibus disquisitio analytica\Qm{81}\Qt{81}{``An Analytical Investigation of Certain Peculiar Properties of Trigonometric Equations''}. Lipsiae 1815., 387--415

De minima variatione azimuthi stellarum circulos parallelos\Qm{82}\Qt{82}{``On the Minimum Variation of Azimuth for Stars Moving Uniformly Along Parallel Circles''} uniformiter describentium commentatio. Lipsiae 1816., 417--434

Author's Notice of the Preceding Paper 1817. [Zeitschrift für Astronomie by Lindenau and Bohnenberger, vol. 3], 435--440

Observations at the Royal University Observatory. Leipzig 1823., 441--476

A Brief Account of the Principal Properties of a System of Lenses 1829. [Crelle's Journal, vol. 5], 477--501

Contributions to the Theory of Continued Fractions, with an Appendix on Dioptrics 1831. [Crelle's Journal, vol. 6], 503--539

Development of the Theory of Dioptric Images by Means of Collineation 1855. [Leipziger Sitzungsberichte, mathem.-phys. Classe, vol. 7], 541--568

Geometrical Development of the Properties of Infinitely Thin Pencils of Rays 1862. [Leipziger Sitzungsberichte, math.-phys. Classe, vol. 14], 569--588

On a Special Kind of Inversion of Series 1831. [Crelle's Journal, vol. 9], 589--612

Geometric Properties of a Table of Factors 1841. [Crelle's Journal, vol. 22], 613--624

\NFolio{MB4}{XII}On the Phoronomic Interpretation of Taylor's Theorem 1846. [Leipziger Sitzungsberichte, vol. 1, Crelle's Journal, vol. 36], 625--630

On a Problem in Acoustics. [From the papers left at his death], 631--639

The True and Apparent Paths of Halley's Comet. Leipzig 1834. [Summary of contents], 641--642

The Principal Propositions of Astronomy. Five editions, Leipzig 1836--1868. [Summary of contents], 643--644

\ShortRule
\Head{\HeadMark{P-h2754}{SUPPLEMENT}SUPPLEMENT.}
On Calculating the Reserve Fund of a Life Insurance Company. [From the papers left at his death], 647--658

On Geometric Addition and Multiplication. [From the papers left at his death], 659--697

On When Möbius's Most Important Writings and Papers Were Written and How They Are Related. [By Dr. C. Reinhardt], 699--728

Chronological Register of the Writings and Papers Published in Vols. I--IV of Möbius's Collected Works, 729--731

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{1}{The Elements of Celestial Mechanics, 1843}
\UnitStart{1}{No. 1}{1. The Elements of Celestial Mechanics}
\Source{Leipzig: Weidmann, 1843. \emph{Gesammelte Werke}~IV (1887), pp.~1--318}
\PaperTitle{\NFolio{MB4}{1}The Elements of Celestial Mechanics}
\Center{Presented in a New Way Without the Aid of Higher Methods of Calculation}
\Center{By}
\Center{August Ferdinand Möbius}
\Center{Professor of Astronomy in Leipzig, Corresponding Member of the Royal Academy of Sciences in Berlin and Member of the Society of Naturalists in Leipzig.}
\Center{Leipzig}
\Center{Weidmann'sche Buchhandlung}
\Center{1843.}
\NFolio{MB4}{3}\Head{\HeadMark{1-h7}{Preface}Preface.}
This book is about the motion of the heavenly bodies along their paths and the forces that produce that motion. It thus deals with the branch of natural inquiry founded by \Sp{Newton} and worked out to the finest detail by the foremost mathematicians and astronomers since his time. Surely there have always been many lovers of astronomy and the natural sciences who wished to learn not only the highly interesting results of these investigations but also how they are connected and how they follow from first principles, and who wanted to see that derivation grounded in strict mathematics rather than merely explained in outline. Yet few of them have been able to satisfy this wish, for studying the works in which those investigations are set down takes no little time and requires considerable knowledge of higher analysis. I believe, then, that I am doing many of them a welcome service by showing them in this book a way to become familiar in a short time with the secrets of planetary motion, with no more mathematics than is already taught in schools.

The book is divided into four sections.

The \Sp{first} contains the principles of dynamics needed to understand what follows. It may differ from previous accounts of this science chiefly in that I have taken more than the usual pains to make the concepts and propositions clear by simple geometric considerations, and then in that, so far as was needed for the immediate purpose, I have developed from the very concept of motion the elements of differential calculus, \NFolio{MB4}{4}indispensable in dynamics, and have accordingly presented them as a way of calculating with the rates at which quantities depending on time change.

The composition of line segments, which is taken up at the very beginning, plays an especially important part in this account of dynamics. Since velocities and forces can be represented in direction and magnitude by line segments, the composition of line segments explains at the same time how to compose velocities and forces. The composition of any motions of points also reduces quite simply to that of line segments. Later, the theory of the center of gravity is founded on the same principles, and finally they yield the composition of plane areas as well. Thus the main subjects of dynamics appear to be linked by the concept of geometric composition as if by a thread. I believe the sometimes novel ways of presenting them to which this thread has led me deserve some consideration for their simplicity and clarity.

With the aid of \Sp{Fourier}'s theorem that any function of a variable can be expanded in a series proceeding by sines or cosines of multiples of the variable, it is easy to show that any motion of a point can be represented as closely as one pleases by composing uniform circular motions. In particular, we can thus express the nearly circular and nearly uniform motion of a planet by composing a uniform circular motion, which represents the mean motion of the planet, with other motions of the same kind whose circles, however, have far smaller radii than the first. As preparation for the study of planetary motion, I have therefore brought the \Sp{theory of epicycles} back to life at the end of the first section, though it is obsolete and despised in astronomy, if only in appearance. And I believe I have done so not without good success. For the formulas for the forces that produce epicyclic motion follow very easily and then provide the means to work the other way and determine the inequalities produced in planetary motions by the disturbing forces without resorting to any further devices.

\NFolio{MB4}{5}The \Sp{second} section applies the fundamentals of dynamics developed in the first to the courses of the planets around the Sun and of the secondary planets around their primary planets, governed by \Sp{Kepler}'s laws, and determines the forces that produce these motions. \Sp{Newton}'s law of universal attraction is the final result of this investigation. It would be superfluous to go further into the details here. I will only point out the observation in \Go{en-1-s43}{§ 43}, which may not have been made elsewhere, that \Sp{Ptolemy} and \Sp{Copernicus} both represented the elliptic inequality of planetary motion correctly through the first power of the eccentricity.

This section ends with the three principles that hold for every system of bodies that attract or repel one another, the conservation of the center of gravity, of areas, and of vis viva. I have tried to develop the first two principles, together with the theory of the invariable plane connected with the second, by geometric considerations without the infinitesimal calculus usually employed for the purpose.

The two remaining sections contain the most interesting part of physical astronomy, the theory of perturbations, or the small departures from \Sp{Kepler}'s laws which can be explained by the fact that every planet is attracted not only by the Sun, and every satellite not only by its primary planet, but each by all the other bodies of the system as well. In the \Sp{third} section I have introduced this theory with the perturbations of the Moon by the Sun, partly because here, as long as we stop at a first approximation, scarcely any series expansion is required and the whole calculation is thus quite simple, and partly because the few perturbations of the Moon, both those depending on its position at the time (the variation, the annual equation, and the evection) and those independent of it (the advance of the apsides and the regression of the nodes), may be taken as faithful models of just as many different kinds of planetary perturbations. I have already mentioned the means I used to derive the perturbations. The fact that a first attempt to determine the motion of the lunar apsides gives only half the actual value prompts me to add some details on refining the results by taking into account the higher powers of the disturbing mass that were neglected at first. \NFolio{MB4}{6}Applying this to the case at hand gives me the motion of the apsides correctly to within a thirteenth of its true value.

In the \Sp{fourth} section, the perturbations that the planets exert on one another and that depend on the first powers of the disturbing mass, the eccentricities, and the inclination are derived in just the same way as the perturbations of the Moon by the Sun, except that here I no longer hesitated to use differential calculus in its usual form. The revelations these calculations offer about the stability of our planetary system and its pendulum-like oscillations over the centuries will sufficiently repay the somewhat greater effort that this and the requisite series expansions may cost the less practiced reader in studying this section. It scarcely needs saying that the final results agree, for both the periodic and the secular perturbations, with the familiar formulas in the second book of the \emph{Mécanique céleste}.

Two essays have been added in an appendix. They are connected in that both treat the perturbed motion of a planet as perfectly elliptic, with elements that change continuously. With the aid of this way of looking at the motion, which, as is well known, \Sp{Euler} was the first to use, and by applying the device invented by \Sp{Lagrange} and known as the disturbing function, the first essay proves \Sp{Lagrange}'s beautiful theorem on the invariability of the major axes.

The second essay tries to give a general idea of how the so-called special perturbations are calculated, a method used chiefly for the very eccentric orbits of comets, which are inclined at all angles to the ecliptic.

The related proposition given at the end shows how the center of the orbit shifts, and thus how its elements change, when the planet receives a small extraneous impulse. I found this proposition while reading \Sp{Airy}'s short but substantial and ingenious book \emph{Gravitation}\Fn{The fuller title is \emph{Gravitation, an elementary explanation of the principal perturbations in the solar system \ldots{} London} 1834. K. L. von \Sp{Littrow} provided a German translation, \emph{Airy's populäre physische Astronomie \ldots{} Stuttgart} 1839.} and comparing the changes, \NFolio{MB4}{7}worked out there in quite accessible terms, that the elements of the perturbed planet undergo depending on its position in its orbit and on the direction of the disturbing force, and trying to bring them together in a single result.

Let me add here that \Sp{Airy}'s book seems to have fulfilled the wish expressed as early as 1815 by \Sp{Baron von Lindenau} in the \emph{Zeitschrift für Astronomie}\Fn{Vol. I, pp. 33 and 34.}, which he edited jointly with \Sp{Bohnenberger}, ``that although the perturbations could only be worked out in detail by analytical and numerical means, the course of the investigation, the striking results, and the identification of the points where the effects reach a maximum should still be a matter of reasoning and construction, \ldots{} and that it might therefore be left to geometers to judge whether constructions could be devised, for the possible combinations of the positions of two planets, that would give an overview of the main features of their mutual perturbations.''

Indeed, in the work just named \Sp{Airy} explained the perturbations with no calculation at all, by simple considerations based on the principle of variation of the elements alone. He thus gave his readers an insight into the workings of the whole that calculation, much superior though it is in other respects, cannot provide.

In a few especially simple cases in the present book, I too have tried, for perturbations previously found by calculation, to show why they must exist and what their general character is simply by considering the nature of the disturbing force. The motion of a planet in a resisting medium, investigated at the very end with the aid of the proposition mentioned earlier, also belongs here. It was against the plan of the book to add more of this kind.

\NFolio{MB4}{8}\Head{\HeadMark{1-h23}{Contents. First Section. The Fundamentals of Dynamics. First Chapter. On the Motion of Points}Contents.\NL First Section.\NL The Fundamentals of Dynamics.\NL First Chapter.\NL On the Motion of Points.}
\Go{en-1-s1}{§ 1}. Propositions on the relative position of points. --- \Go{en-1-s2}{§ 2}. Composition of line segments. --- \Go{en-1-s3}{§ 3}. Decomposition of a line segment into two or more. Determinate problems that can arise here. --- \Go{en-1-s4}{§ 4}. Definitions and propositions on the relative motion of points. \Go{en-1-s5}{§ 5}. Composition of two and --- \Go{en-1-s6}{§ 6}. of several motions. --- \Go{en-1-s7}{§ 7}. Decomposition of a motion into two or more.

\Sp{On Velocity.} \Go{en-1-s8}{§§ 8}, \Go{en-1-s9}{9}. Determining the velocity of points moving uniformly in a straight line. --- \Go{en-1-s10}{§ 10}. Determining it for a nonuniform motion. --- On uniformly accelerated motion. --- \Go{en-1-s11}{§ 11}. Determining the rate of change of any quantity that varies with time. First propositions of the calculus of fluxions, or differential calculus. --- \Go{en-1-s12}{§ 12}. Propositions about velocity in the composition, decomposition, and projection of motions. --- \Go{en-1-s13}{§ 13}. How to infer the motion itself from the velocity of a moving point. --- \Go{en-1-s14}{§ 14}. Projection of a uniform circular motion onto a diameter of the circle.

\Head{\HeadMark{1-h26}{Second Chapter. On the Effects of Forces}Second Chapter.\NL On the Effects of Forces.}
\Go{en-1-s15}{§ 15}. On the nature of the investigations that now follow. Law of inertia. --- \Go{en-1-s16}{§ 16}. Definitions and propositions borrowed from statics. --- \Go{en-1-s17}{§ 17}. Fundamental principle of dynamics. --- \Go{en-1-s18}{§§ 18}, \Go{en-1-s19}{19}. Consequences of this principle for forces that act by impulses. --- \Go{en-1-s20}{§§ 20}, \Go{en-1-s21}{21}. On accelerating forces, particularly in rectilinear motion. --- \Go{en-1-s22}{§ 22}. In curvilinear motion. Expressing the accelerating force by the rate of change of the moving body's velocity. --- \Go{en-1-s23}{§ 23}. Force in uniform circular motion and in uniform motion in general. Normal force, tangential force. General proposition. --- \Go{en-1-s24}{§ 24}. Propositions about force in the composition, decomposition, and projection of motions. Example of an elliptic motion in which the radius drawn from the center of the ellipse sweeps out areas proportional to time. --- \Go{en-1-s25}{§ 25}. How \NFolio{MB4}{9}to work back from the force accelerating a body to its motion. Application to the case where the force is proportional to the distance of the body from a fixed point. --- \Go{en-1-s26}{§ 26}. Theory of the simple pendulum derived from this. --- \Go{en-1-s27}{§ 27}. Parabolic motion of a body when the force accelerating it changes neither in direction nor in magnitude. Remarkable relations that hold in this case.

\Head{\HeadMark{1-h28}{Third Chapter. Theory of Epicyclic Motion}Third Chapter.\NL Theory of Epicyclic Motion.}
\Go{en-1-s28}{§§ 28}--\Go{en-1-s30}{30}. The concept of epicyclic motion. Formulas for the rectangular coordinates of a body moving epicyclically in a plane and for the forces that produce this motion. --- \Go{en-1-s31}{§§ 31}, \Go{en-1-s32}{32}. Transformation of these formulas when polar coordinates are used. --- \Go{en-1-s33}{§§ 33}, \Go{en-1-s34}{34}. Approximate formulas for motion that is very nearly circular and uniform. Geometric considerations. --- \Go{en-1-s35}{§ 35}. Formulas for the rates of change of the polar coordinates, for the areal velocity of the radius, and for the velocity of the moving body itself. --- \Go{en-1-s36}{§ 36}. Exact formulas for the forces that produce motion in a plane given by polar coordinates. --- \Go{en-1-s37}{§ 37}. Simple relation between the force perpendicular to the radius and the rate of change of the areal velocity. The case where the rate of change of the areal velocity is zero and the radius consequently sweeps out areas proportional to time. Geometric proof of the formulas in \Go{en-1-s36}{§ 36}. --- \Go{en-1-s38}{§ 38}. Determining the forces on a body whose motion does not lie in a plane.

\ShortRule
\Head{\HeadMark{1-h31}{Second Section. On the Forces That Produce the Motions of the Heavenly Bodies. First Chapter. On the Elliptic Motion of the Planets}Second Section.\NL On the Forces That Produce the Motions of the Heavenly Bodies.\NL First Chapter.\NL On the Elliptic Motion of the Planets.}
\Go{en-1-s39}{§ 39}. \Sp{Kepler}'s three laws. --- \Go{en-1-s40}{§§ 40}, \Go{en-1-s41}{41}. Explanation of technical terms. --- \Go{en-1-s42}{§ 42}. The small eccentricity of the planetary orbits. --- \Go{en-1-s43}{§§ 43}--\Go{en-1-s45}{45}. Polar coordinates of a planet in its orbital plane when only the first power of the eccentricity is taken into account. Planetary motion had already been represented to this accuracy by \Sp{Ptolemy} and \Sp{Copernicus}. Relation between the mean distance and the mean motion. --- \Go{en-1-s46}{§ 46}. The small inclination of the orbital planes to one another. --- \Go{en-1-s47}{§§ 47}, \Go{en-1-s48}{48}. Formulas for calculating the three polar coordinates of a planet in space, its longitude, latitude, and radius vector. For this one needs to know six quantities, the elements of the motion. Reduction of a planet's longitude in its orbit to the reference plane.

\Go{en-1-s49}{§ 49}. Formulas and \NFolio{MB4}{10}propositions on perfectly elliptic motion. Polar equation of the ellipse. --- \Go{en-1-s50}{§ 50}. Finding the mean anomaly from the true anomaly. --- \Go{en-1-s51}{§ 51}. The converse problem and its solution by series. --- \Go{en-1-s52}{§ 52}. Determining the rates of change of the variable quantities that enter into the motion of a planet. --- \Go{en-1-s53}{§ 53}. Finding the six elements of a planet's motion given its position and velocity at a certain time.

\Head{\HeadMark{1-h34}{Second Chapter. Determining the Forces That Produce the Elliptic Motion of the Planets}Second Chapter.\NL Determining the Forces That Produce the Elliptic Motion of the Planets.}
\Go{en-1-s54}{§ 54}. Determining these forces on the assumption that the planetary orbits are circles with the Sun at their center. --- \Go{en-1-s55}{§ 55}. Determining the forces in elliptic motion and in motion on a conic section in general. Converse inference. --- \Go{en-1-s56}{§ 56}. Some planets are accompanied by satellites that also obey Kepler's laws in their motions around those planets. --- \Go{en-1-s57}{§ 57}. Determining the forces acting on the satellites.

\Head{\HeadMark{1-h36}{Third Chapter. On the Force of Universal Attraction}Third Chapter.\NL On the Force of Universal Attraction.}
\Go{en-1-s58}{§ 58}. The attractive force of the Sun and of the planets accompanied by satellites, inferred from the motions of the bodies that orbit them. --- \Go{en-1-s59}{§ 59}. With two bodies motion can never be merely one-sided and is always mutual. --- \Go{en-1-s60}{§ 60}. Forces that are equal according to the definition in statics do not give equal velocities to every pair of bodies. --- \Go{en-1-s61}{§ 61}. How the concept of mass arises. Difference between accelerating force and moving force. Application to bodies that attract one another. --- \Go{en-1-s62}{§ 62}. Any two heavenly bodies attract one another. The law according to which this happens. --- \Go{en-1-s63}{§ 63}. The force with which one heavenly body attracts another extends to all the individual particles of the bodies. Any two particles of the same body also attract one another. --- \Go{en-1-s64}{§ 64}. Law of universal attraction discovered by \Sp{Newton}.

\Head{\HeadMark{1-h38}{Fourth Chapter. Immediate Consequences of the Law of Universal Attraction}Fourth Chapter.\NL Immediate Consequences of the Law of Universal Attraction.}
\Go{en-1-s65}{§ 65}. Proportion between the mean distances, periods of revolution, and masses of different pairs of bodies revolving around one another. --- \Go{en-1-s66}{§ 66}. Using this proportion to find the mass ratios for the bodies in the planetary system that have companions. Calculating the masses of the Earth and Jupiter relative to the mass of the Sun. Values of the remaining planetary masses. --- \Go{en-1-s67}{§ 67}. On density. --- \Go{en-1-s68}{§ 68}. Densities of the Sun and planets relative to that of the Earth. The latest determination of the mass and density of Mercury.

\Go{en-1-s69}{§ 69}. Attraction exerted by a material spherical surface of uniform density on a material point outside it. --- \Go{en-1-s70}{§ 70}. Additions. The \NFolio{MB4}{11}attraction of the spherical surface on a point anywhere inside it is zero. --- \Go{en-1-s71}{§ 71}. Attraction exerted on an external point by a sphere whose density is the same at equal distances from its center. Mutual attraction of two such spheres. Application to the heavenly bodies. --- \Go{en-1-s72}{§ 72}. Calculating the distance a body falls at the Earth's surface from the motion of the Moon. Agreement of the result with the distance fallen as observed directly. Universal gravity. Distances fallen and weights of bodies on the surfaces of the Moon and the Sun.

\Head{\HeadMark{1-h41}{Fifth Chapter. General Laws of Motion in a System of Attracting Bodies}Fifth Chapter.\NL General Laws of Motion in a System of Attracting Bodies.}
\Go{en-1-s73}{§ 73}. Introduction. --- I. \Sp{The principle of conservation of the center of gravity.} \Go{en-1-s74}{§ 74}. On the center of a system of points. Its main properties. --- \Go{en-1-s75}{§ 75}. Methods for determining the center and its property under projection. --- \Go{en-1-s76}{§ 76}. Motion of the center of a system of moving points. How the velocity of the center and the force accelerating it depend on the velocities of the points and the forces accelerating them. --- \Go{en-1-s77}{§ 77}. Additions on multiplying motions and on motions similar to one another. How the four operations of arithmetic can be applied to the concept of motion. --- \Go{en-1-s78}{§ 78}. Passing from the center to the center of gravity. Center of gravity of a single body. Methods of finding the center of gravity of a system of bodies. --- \Go{en-1-s79}{§ 79}. Motion of the center of gravity in a system of moving bodies, particularly in one whose bodies are acted on only by their mutual attractions. General principle. Application to the planetary system. --- \Go{en-1-s80}{§§ 80}, \Go{en-1-s81}{81}. Illustration of the principle of the center of gravity with a system of only two bodies. Basic properties of the hyperbolic paraboloid inferred from this.

II. \Sp{The principle of conservation of areas.} \Go{en-1-s82}{§§ 82}, \Go{en-1-s83}{83}. Development of the principle for a system of two and --- \Go{en-1-s84}{§ 84}. of several bodies moving in a plane and attracting one another, --- \Go{en-1-s85}{§ 85}. and for a system of mutually attracting bodies in space in general. --- \Go{en-1-s86}{§ 86}. Concise expression of the principle by introducing the concept of the moment. How the moment of a system of moving bodies changes when the point or --- \Go{en-1-s87}{§ 87}. the plane to which the system is referred is changed. Composition of areas. --- \Go{en-1-s88}{§ 88}. Invariable plane of the system when its center of gravity is at rest, --- \Go{en-1-s89}{§ 89}. when it is in motion. Position of the invariable plane of the planetary system. --- \Go{en-1-s90}{§ 90}. Determining the invariable plane of a system from the relative motions of its bodies.

III. \Sp{The principle of conservation of vis viva.} \Go{en-1-s91}{§ 91}. Explanation of the principle and proof for a system of only two bodies attracting one another. Addition on extending the principle to a system of several bodies.

\ShortRule
\NFolio{MB4}{12}\Head{\HeadMark{1-h46}{Third Section. On the Perturbations of the Moon by the Sun. First Chapter. The Problem of Three Bodies}Third Section.\NL On the Perturbations of the Moon by the Sun.\NL First Chapter.\NL The Problem of Three Bodies.}
\Go{en-1-s92}{§ 92}. On perturbations in general. --- \Go{en-1-s93}{§ 93}. Every problem concerning perturbations involves at least three bodies that attract one another. --- \Go{en-1-s94}{§ 94}. Determining the forces that produce the motion of one of the three bodies relative to one of the other two. --- \Go{en-1-s95}{§§ 95}, \Go{en-1-s96}{96}. Reducing these forces to three mutually perpendicular forces. --- \Go{en-1-s97}{§ 97}. Passing to the theory of the Moon.

\Head{\HeadMark{1-h48}{Second Chapter. On the Forces That Perturb the Motion of the Moon Around the Earth}Second Chapter.\NL On the Forces That Perturb the Motion of the Moon Around the Earth.}
\Go{en-1-s98}{§ 98}. The perturbations of the Moon are produced almost exclusively by the Sun. Why, despite the very large mass of the Sun, they cannot be too considerable. --- \Go{en-1-s99}{§ 99}. Deriving expressions for the three mutually perpendicular forces disturbing the Moon. --- \Go{en-1-s100}{§ 100}. On the different orders of the numbers occurring in these expressions. --- \Go{en-1-s101}{§ 101}. Magnitude and direction of the force disturbing the Moon in its orbital plane, according to its position relative to the Sun. --- \Go{en-1-s102}{§ 102}. How the perturbation changes the mean distance and mean motion of the Moon. --- \Go{en-1-s103}{§ 103}. Deriving the results of \Go{en-1-s101}{§ 101} from geometric considerations.

\Head{\HeadMark{1-h50}{Third Chapter. On the Principal Perturbations of the Moon’s Motion, Especially the Variation}Third Chapter.\NL On the Principal Perturbations of the Moon's Motion, Especially the Variation.}
\Go{en-1-s104}{§ 104}. Sketch of the method to be used in deriving the perturbations below. --- \Go{en-1-s105}{§§ 105}, \Go{en-1-s106}{106}. Deriving the perturbations of the Moon's radius vector and longitude when the eccentricities of the orbits of the Moon and Sun are left out of account. --- \Go{en-1-s107}{§ 107}. A closer look at the perturbations obtained. --- \Go{en-1-s108}{§ 108}. How to see that these results hold in general even without calculation. --- \Go{en-1-s109}{§ 109}. Perturbation equations. Coefficient, argument, and period of an equation. The equation for longitude just found is called the variation. --- \Go{en-1-s110}{§ 110}. Equation of the horizontal parallax derived from the equation for the radius vector. --- \Go{en-1-s111}{§ 111}. Values of the equations independent of the eccentricities according to \Sp{Damoiseau}. The parallactic equation.

\Head{\HeadMark{1-h52}{Fourth Chapter. On the Annual Equation}Fourth Chapter.\NL On the Annual Equation.}
\Go{en-1-s112}{§ 112}. General formulas for finding the perturbed motion itself from the disturbing forces in the orbital plane. --- \Go{en-1-s113}{§§ 113}, \Go{en-1-s114}{114}. Applying \NFolio{MB4}{13}these formulas to derive the perturbations arising from the eccentricity of the Sun's orbit. --- \Go{en-1-s115}{§ 115}. The most considerable among them is called the annual equation. How this equation manifests itself in the motion of the Moon. --- \Go{en-1-s116}{§ 116}. Explanation of this phenomenon in general.

\Head{\HeadMark{1-h54}{Fifth Chapter. On Evection}Fifth Chapter.\NL On Evection.}
\Go{en-1-s117}{§ 117}. Introductory remarks. --- \Go{en-1-s118}{§§ 118}--\Go{en-1-s121}{121}. Deriving the periodic perturbations that arise from the eccentricity of the Moon's orbit. Here the approximate formulas in \Go{en-1-s112}{§ 112} can no longer be used. We must go back to the exact formulas in \Go{en-1-s36}{§ 36}. --- \Go{en-1-s122}{§ 122}. The largest of the perturbations found is called the evection. How it acts. Its discovery by \Sp{Ptolemy}. --- \Go{en-1-s123}{§ 123}. The evection can be viewed as a second equation of the center and on this basis --- \Go{en-1-s124}{§ 124}. explained by a circular motion of the center of the Moon's orbit.

\Head{\HeadMark{1-h56}{Sixth Chapter. On the Advance of the Apsides of the Moon’s Orbit}Sixth Chapter.\NL On the Advance of the Apsides of the Moon's Orbit.}
\Go{en-1-s125}{§ 125}. As a result of the perturbation terms found in the preceding chapter with the Moon's mean anomaly as argument, the Moon's radius vector and longitude must be calculated with different eccentricities. A constant that also occurs in these terms points to an advance of the apsides. --- \Go{en-1-s126}{§ 126}. A distinctive way to present these two results together. --- \Go{en-1-s127}{§ 127}. \Sp{Newton}'s procedure for determining the motion of the apsides.

\Go{en-1-s128}{§ 128}. The motion of the apsides just found is only half as great as it actually is. Historical remarks. --- \Go{en-1-s129}{§ 129}. How perturbation terms of higher orders can be found from those already derived for the preceding lower orders. --- \Go{en-1-s130}{§§ 130}, \Go{en-1-s131}{131}. Applying this to improve the value of the motion of the apsides by taking the evection into account. Close agreement of the result with nature.

\Head{\HeadMark{1-h59}{Seventh Chapter. On the Secular Equation of the Moon}Seventh Chapter.\NL On the Secular Equation of the Moon.}
\Go{en-1-s132}{§ 132}. It consists in an acceleration of the mean motion of the Moon and arises from the decreasing eccentricity of the Earth's orbit. --- \Go{en-1-s133}{§ 133}. Analytical and numerical development of this equation. --- \Go{en-1-s134}{§ 134}. Illustration of its effect. The present acceleration will someday turn into a deceleration. Similar secular equations for the motion of the apsides and the nodes of the Moon.

\Head{\HeadMark{1-h61}{Eighth Chapter. On Perturbations in the Moon’s Latitude}Eighth Chapter.\NL On Perturbations in the Moon's Latitude.}
\Go{en-1-s135}{§ 135}. How the force perpendicular to the orbital plane acts. --- \Go{en-1-s136}{§ 136}. Determining the \NFolio{MB4}{14}force perpendicular to the mean plane of the Moon's orbit. --- \Go{en-1-s137}{§ 137}. Investigating the latitude of the Moon caused by this force, or its departure from the mean plane. --- \Go{en-1-s138}{§§ 138}, \Go{en-1-s139}{139}. Periodic change in this latitude while the line of nodes of the mean plane with the ecliptic rotates uniformly backward in the ecliptic, the inclination of the two planes remaining unchanged. --- \Go{en-1-s140}{§ 140}. Latitude of the Moon with respect to the ecliptic. --- \Go{en-1-s141}{§ 141}. The cause of the motion of the nodes is most easily explained by referring the motion of the Moon directly to the ecliptic. --- \Go{en-1-s142}{§ 142}. How to explain the periodic perturbation of latitude by periodic changes of inclination and longitude of the node, and how to represent these changes by a circular motion of the poles of the Moon's orbit.

\Head{\HeadMark{1-h63}{Ninth Chapter. On Determining the Elements of the Moon’s Motion}Ninth Chapter.\NL On Determining the Elements of the Moon's Motion.}
\Go{en-1-s143}{§ 143}. Introduction. --- \Go{en-1-s144}{§ 144}. Summary of the reasons for the correctness of the formulas derived so far for the perturbed motion of the Moon. --- \Go{en-1-s145}{§ 145}. Method for determining the elements of the perturbed motion. --- \Go{en-1-s146}{§ 146}. Further remarks. --- \Go{en-1-s147}{§ 147}. Apart from the longitude of perihelion and the longitude of the nodes, all the other elements are constant. --- \Go{en-1-s148}{§ 148}. Brief survey of the principal tables and theories of the Moon published so far. --- \Go{en-1-s149}{§ 149}. Values of the elements and the principal equations of the Moon's motion according to \Sp{Damoiseau}. Note on the equations arising from the flattened shape of the Earth.

\ShortRule
\Head{\HeadMark{1-h66}{Fourth Section. On the Mutual Perturbations of the Planets. First Chapter. On Perturbations Independent of the Eccentricities and the Inclination}Fourth Section.\NL On the Mutual Perturbations of the Planets.\NL First Chapter.\NL On Perturbations Independent of the Eccentricities and the Inclination.}
\Go{en-1-s150}{§ 150}. The procedure for calculating planetary perturbations will be the same as the one used above for the Moon. --- \Go{en-1-s151}{§§ 151}, \Go{en-1-s152}{152}. Formulas for the forces acting on the perturbed planet. --- \Go{en-1-s153}{§ 153}. Form of these formulas when the eccentricities are left out of account. --- \Go{en-1-s154}{§ 154}. Expanding a negative power of the distance between two planets in a series proceeding by cosines of multiples of the difference in longitude of the two planets. --- \Go{en-1-s155}{§ 155}. Trigonometric formulas and propositions to be introduced here. --- \Go{en-1-s156}{§ 156}. The law governing how the coefficients of that series depend on one another in general and --- \Go{en-1-s157}{§ 157}. in the particular cases to be considered here. Determining the derivatives of the coefficients. --- \Go{en-1-s158}{§ 158}. Expressing the disturbing forces with the aid of the series developed, and deriving from these series, using the formulas in \Go{en-1-s112}{§ 112}, the perturbations of the radius vector and longitude independent of the eccentricities.

\NFolio{MB4}{15}\Head{\HeadMark{1-h68}{Second Chapter. Expansion of the Perturbations That Depend on the Eccentricities and the Inclination}Second Chapter.\NL Expansion of the Perturbations That Depend on the Eccentricities and the Inclination.}
\Go{en-1-s159}{§§ 159}--\Go{en-1-s161}{161}. The periodic perturbations depending on the eccentricities of the perturbed and disturbing planets, derived using the formulas in \Go{en-1-s36}{§ 36}. --- \Go{en-1-s162}{§ 162}. Deriving the periodic perturbations of latitude. --- \Go{en-1-s163}{§ 163}. How to calculate the perturbation exerted on a planet by two or more other planets at the same time.

\Head{\HeadMark{1-h70}{Third Chapter. Theory of Secular Perturbations}Third Chapter.\NL Theory of Secular Perturbations.}
\Go{en-1-s164}{§§ 164}, \Go{en-1-s165}{165}. The coefficients of the initial terms in the series found above for the planet's coordinates cannot be determined. For the radius vector and longitude this indeterminacy disappears if we take the longitude of perihelion and the eccentricity to be variable. Rates of these changes. --- \Go{en-1-s166}{§ 166}. Difference between the eccentricities and the longitudes of perihelion to be used in calculating the radius vector on the one hand and the planet's longitude on the other. --- \Go{en-1-s167}{§ 167}. To determine the initial term for the latitude, we assume that the orbital plane of the perturbed planet moves uniformly along that of the disturbing planet at a constant inclination. Rate of this motion. --- \Go{en-1-s168}{§ 168}. Rates at which the inclination and the longitude of the node change relative to an arbitrarily chosen fixed plane. --- \Go{en-1-s169}{§ 169}. Secular as opposed to periodic perturbations. The secular perturbation of the mean distance is zero. In what sense a secular change can be assigned to the mean longitude at the epoch. --- \Go{en-1-s170}{§§ 170}, \Go{en-1-s171}{171}. Secular motion of the orbital poles of two planets that perturb one another, derived from a geometric consideration. --- \Go{en-1-s172}{§ 172}. Analytical derivation of this motion. --- \Go{en-1-s173}{§ 173}. Application of the formulas to Jupiter and Saturn. --- \Go{en-1-s174}{§ 174}. The secular changes in the eccentricities and perihelia of two planets that perturb one another, derived by a similar analysis. --- \Go{en-1-s175}{§ 175}. Application to Jupiter and Saturn. Motion of the centers of their orbits. --- \Go{en-1-s176}{§ 176}. Remarkable relation between the squares of the eccentricities of all the planets. --- \Go{en-1-s177}{§ 177}. Similar relation between the squares of the inclinations, which also includes the proposition concerning the invariable plane.

\Head{\HeadMark{1-h72}{Fourth Chapter. On the Stability of the Planetary System}Fourth Chapter.\NL On the Stability of the Planetary System.}
\Go{en-1-s178}{§ 178}. It rests on the invariability of the mean distances and on the continued smallness of the eccentricities and the inclinations of the orbits to the invariable plane. They remain small because all the planets move around the Sun in the same direction. --- \Go{en-1-s179}{§ 179}. Why no periodic perturbation can attain too large a value. --- \Go{en-1-s180}{§ 180}. The great equations of Jupiter and Saturn according to \Sp{Bouvard}. --- \Go{en-1-s181}{§ 181}. Proof that \NFolio{MB4}{16}through the mutual action of two planets the mean motion of one decreases when that of the other increases, and conversely. Approximate expression for the ratio between the coefficients of the great equations of Jupiter and Saturn. --- \Go{en-1-s182}{§ 182}. Perturbations of long duration in other pairs of planets. --- \Go{en-1-s183}{§ 183}. Determining the elements of a perturbed planet.

\ShortRule
\Head{\HeadMark{1-h75}{Appendix. I. Proof of the Invariability of the Mean Distances, after Lagrange}Appendix.\NL I. Proof of the Invariability of the Mean Distances, after Lagrange.}
Change in the elements of the elliptic motion of a planet when its velocity is changed by an impulse. --- The perturbed motion can be thought of as elliptic, its elements changing continually. --- \Sp{Lagrange}'s procedure for finding the disturbing force reckoned in an arbitrary direction. The disturbing function and its expansion. The rate of change of the mean distance inferred from it is composed of periodic terms alone, so the mean distance itself undergoes only periodic perturbations.

\Head{\HeadMark{1-h77}{II. On the Method of Special Perturbations}II. On the Method of Special Perturbations.}
General idea of this method. Its first aim is to calculate the rates at which the elements change, the rate of change of the parameter serving as an example. --- A new proposition that gives a clear picture of the changes the elements undergo through a small impulse. Illustration of this proposition by the motion of a planet in a resisting medium.

\ShortRule
\NFolio{MB4}{17}\Head{\HeadMark{1-h80}{First Section. The Fundamentals of Dynamics}First Section.\NL The Fundamentals of Dynamics.}
\NFolio{MB4}{19}\Head{\HeadMark{1-h81}{First Chapter. On the Motion of Points}First Chapter.\NL On the Motion of Points.}
\SecKey{1-s1}§ 1. The position of a point \(B\) (\Go{en-fig-MB4_019.1}{Fig. 1}) relative to another point \(A\) is given if its distance from \(A\) and the direction of the segment \(AB\) joining them are given. A third point \(B'\) accordingly has the same position relative to a fourth point \(A'\) as \(B\) has relative to \(A\) if the two line segments \(AB\) and \(A'B'\) have equal lengths and the same direction.

To say that two line segments \(AB\) and \(A'B'\) have equal lengths and the same direction (rather than opposite directions), we will use the shorthand
\[AB\equiv A'B'.\]
With this notation we can at once state the following propositions, which follow from the first elements of geometry.

\Figs{\OneFig{MB4_019.1}{1}}
I. If
\[AB\equiv A'B',\]
then also
\[AA'\equiv BB'.\]

II. If
\[AA'\equiv BB'\text{ and }BB'\equiv CC',\]
then also
\[AA'\equiv CC'.\]

\NFolio{MB4}{20}III. If
\[AB\equiv A'B'\text{ and }BC\equiv B'C',\]
then also
\[AC\equiv A'C',\]
and likewise \(AD\equiv A'D'\) if in addition \(CD\equiv C'D'\), and so on.

Similarly, if we take the formula
\[AB\equiv m\cdot A'B'\]
to mean that the segments \(AB\) and \(A'B'\) have the same direction and that the length of the first is \(m\) times that of the second, where \(m\) can be any positive integer or fraction, we can generalize proposition III as follows.

IV. If
\[AB\equiv m\cdot A'B',\quad BC\equiv m\cdot B'C',\quad CD\equiv m\cdot C'D',\quad \text{etc.,}\]
then also
\[\begin{aligned}AC&\equiv m\cdot A'C',\\ AD&\equiv m\cdot A'D',\quad \text{etc.}\end{aligned}.\]
(See \Go{en-fig-MB4_020.2}{Fig. 2}, where \(m=3\).) In this case the figures \(ABCD..\) and \(A'B'C'D'..\) are merely similar, in the ratio \(m:1\), whereas in III they were equal and similar. In both cases, however, they have directly similar positions. We can add one more proposition.

\Figs{\OneFig{MB4_020.2}{2}}
V. If
\[AB\equiv m\cdot B_1A_1,\quad BC\equiv m\cdot C_1B_1,\quad CD\equiv m\cdot D_1C_1,\quad \text{etc.,}\]
then also
\[AC\equiv m\cdot C_1A_1,\quad AD\equiv m\cdot D_1A_1,\quad \text{etc.}\]
Here too the figures \(ABC\ldots\) and \(A_1B_1C_1\ldots\) are similar in the ratio \(m:1\), but they have reversely similar positions.

\SecKey{1-s2}§ 2. Suppose several line segments \(AB\), \(CD\), \(EF\) (\Go{en-fig-MB4_021.3_und_3*}{Fig. 3}) are given in magnitude and direction. Starting at an arbitrary point \(O\), lay them end to end parallel to their directions, thus making
\[OP\equiv AB,\quad PQ\equiv CD,\quad QR\equiv EF.\]
The line segment \(OR\) that joins the starting point to the endpoint of the resulting broken line \(OPQR\) \NFolio{MB4}{21}is said to be \Sp{composed} of the segments \(AB\), \(CD\), \(EF\), or again, the \Sp{position} of \(R\) relative to \(O\) is said to be \Sp{composed} of the \Sp{positions} of \(B\) relative to \(A\), of \(D\) relative to \(C\), and of \(F\) relative to \(E\).

\Sp{Consequences}. \emph{a}) The segment \(OR\) remains the same if any other equal and parallel segments are taken in place of \(AB\), \(CD\), \(EF\) (\Go{en-1-s1}{§ 1}, II). Thus \(OR\) can also be thought of as composed of \(OP\), \(PQ\), \(QR\) themselves, and in general each side of a polygon as composed of all its other sides, provided only that each of the others is taken in the direction in which a point tracing the perimeter of the polygon traverses it, and that the first side is taken in the opposite direction. So, for example, of the three sides \(BC\), \(CA\), \(AB\) of a triangle, \(CB\) is composed of \(CA\) and \(AB\), \(AC\) of \(AB\) and \(BC\), and \(BA\) of \(BC\) and \(CA\).

\Figs{\OneFig{MB4_021.3_und_3*}{3 and 3*}}
\emph{b}) If we start at some other point \(O'\) instead of \(O\) and lay the given segments \(AB\), \(CD\), \(EF\) end to end parallel to their directions, forming the broken line \(O'P'Q'R'\), then
\[O'R'\equiv OR\quad \text{(§ 1, III)}.\]

\emph{c}) Suppose we have started at \(O\) and made
\[OP\equiv AB,\quad PQ\equiv CD,\quad QR\equiv EF.\]
We will also arrive at the same point \(R\) if, for example, we start at \(P\) and lay off first \(EF\) and then \(CD\) parallel to themselves. For if we make \(PQ'\equiv EF\), then we also have
\[PQ'\equiv QR,\]
and hence (\Go{en-1-s1}{§ 1}, I)
\[Q'R\equiv PQ\equiv CD.\]
Thus any two consecutive segments to be composed can be interchanged. Now from a given ordering of several elements we can derive all other orderings by successive interchanges of adjacent pairs, for example the orderings \(acb\), \(cab\), \(cba\), etc., from the ordering \(abc\). Thus the given segments can be composed one after another in any order whatsoever.

Finally, since by \emph{b}) a change in the choice of starting point \NFolio{MB4}{22}\(O\) has no effect on the magnitude or direction of the composite segment, we conclude as follows.

\emph{A line segment composed of several line segments remains the same in magnitude and direction, whatever the starting point and whatever the order in which the constituent segments are laid end to end.}

\emph{d}) If \(AB\) is composed of \(CD\) and \(EF\), then \(CD\) is composed of \(AB\) and \(FE\), \(EF\) of \(AB\) and \(DC\), \(BA\) of \(DC\) and \(FE\), and so on. A look at \Go{en-fig-MB4_021.3_und_3*}{Fig. 3}* makes this clear, and it is plain how the same sort of thing must also hold for systems of still more segments.

\emph{e}) We can also infer from \Go{en-1-s1}{§ 1}, IV that if one segment is composed of several others (\(A'D'\) of \(A'B'\), \(B'C'\), \(C'D'\)), then \(m\) times the first is composed of \(m\) times those other segments (\(AD\) of \(AB\), \(BC\), \(CD\)).

\SecKey{1-s3}§ 3. To \Sp{decompose} a line segment into two or more line segments is to specify segments whose composition gives back the first segment. Evidently this problem is one of the indeterminate kind and can become determinate only by adding certain conditions. Here are the three simplest determinate problems of this kind.

I. Decompose a segment \(AB\) (\Go{en-fig-MB4_022.4}{Fig. 4}) into two others parallel to two lines \(a\) and \(b\) that lie in a plane parallel to \(AB\) and intersect in that plane.

\Sp{Solution}. Draw through \(A\) a parallel \(AE\) to \(a\) and through \(B\) a parallel \(BF\) to \(b\), which will intersect \(AE\). If it does so at \(C\), then \(AC\) and \(CB\) are the segments sought. But \(AB\) cannot also be decomposed into two other segments parallel to \(a\) and \(b\) and differing in length from \(AC\) and \(CB\). Otherwise there would have to be a point besides \(C\) such that the lines drawn from it to \(A\) and \(B\) were parallel to \(a\) and \(b\), respectively.

\Figs{\OneFig{MB4_022.4}{4}}
II. Decompose a segment \(AD\) into two, one parallel to a plane \(\varepsilon\) and the other parallel to a line \(c\) cutting the plane \(\varepsilon\).

\NFolio{MB4}{23}\Sp{Solution}. Pass a plane parallel to \(\varepsilon\) through \(A\) and draw a line parallel to \(c\) through \(D\), meeting that plane at \(B\). Then \(AB\) and \(BD\) are the segments sought. An argument like the one just given makes it clear that here too there is only one way to carry out the decomposition.

III. Decompose a segment \(AD\) into three that are parallel to three lines \(a\), \(b\), \(c\) that meet at a point and do not lie in the same plane.

\Sp{Solution}. By II, decompose the segment \(AD\) into two others \(AB\) and \(BD\), parallel respectively to the plane determined by the lines \(a\) and \(b\) and to the line \(c\). Then by I decompose the segment \(AB\) into two segments \(AC\) and \(CB\) parallel to \(a\) and \(b\), and \(AC\), \(CB\), and \(BD\) will be the segments required. Since each of these two decompositions can be done in just one way, here too there are no other segments with the same directions but different lengths to take the place of the three we found.

\Sp{Addition}. If the segment \(AB\) lies in the very plane determined by the lines \(a\) and \(b\), it can also be decomposed along \(a\) and \(b\) by projecting its endpoints \(A\), \(B\) along lines parallel to \(b\) and to \(a\) onto \(a\) and \(b\) (\Go{en-fig-MB4_023.5}{Fig. 5}). For, as the figure shows, the resulting projections \(A'B'\) and \(A''B''\) of \(AB\) onto \(a\) and \(b\) are respectively \(\equiv\) to the earlier \(AC\) and \(CB\) and are therefore the segments sought.

A segment is similarly decomposed along the plane \(\varepsilon\) and the line \(c\) by projecting its endpoints along lines parallel to \(c\) onto the plane \(\varepsilon\), and along planes parallel to \(\varepsilon\) onto the line \(c\). Finally, a segment can be decomposed in the same way along the three lines \(a\), \(b\), \(c\) by projecting its endpoints onto each of the three lines (for example onto \(c\)) along planes parallel to the plane determined by the other two lines in each case (\(a\) and \(b\)).

\Figs{\OneFig{MB4_023.5}{5}}
\SecKey{1-s4}§ 4. \Sp{The motion of a point} is given if its location in space is given at each instant. In what follows we will use \(T_0\), \(T_1\), \(T_2\), \(\ldots\) to denote successive instants at unspecified intervals, and the sequences \(A_0\), \(A_1\), \(A_2\), \(\ldots\) and \(B_0\), \(B_1\), \NFolio{MB4}{24}\(B_2\), \(\ldots\) and so on to denote the locations that the moving points \(A\), \(B\), etc., occupy at those instants.

The motion of a point \Sp{relative to another} is given if the position of one relative to the other (\Go{en-1-s1}{§ 1}) is given at each instant.

Two points \(A\) and \(B\) are said to have \Sp{equal} motions if the position of one relative to the other remains unchanged, that is, if (\Go{en-fig-MB4_024.6}{Fig. 6})
\[A_0B_0\equiv A_1B_1\equiv A_2B_2\equiv \text{etc.}\]
It follows that
\[A_0A_1\equiv B_0B_1,\quad A_1A_2\equiv B_1B_2,\quad \text{etc.,}\]
so the equality of the motions of \(A\) and \(B\) may also be defined by saying that the position of \(A_0\), the location of the point \(A\) at any instant \(T_0\), relative to its location \(A_1\) at any other instant \(T_1\) is always the same as the position of \(B_0\), the location of the point \(B\) at the first instant, relative to its location \(B_1\) at the second.

\Figs{\OneFig{MB4_024.6}{6}}
A point \(D\) is said to have the \Sp{same} motion relative to another point \(C\) as a third point \(B\) has relative to a fourth point \(A\) if \(D\) always has the same position relative to \(C\) as \(B\) has relative to \(A\), that is, if
\[C_0D_0\equiv A_0B_0,\quad C_1D_1\equiv A_1B_1,\quad \text{etc.}\quad \text{(Fig. 7)}\]
and in general
\[CD\equiv AB.\]
From this it follows that
\[CA\equiv DB,\]
so \(D\) also has the same motion relative to \(B\) as \(C\) has relative to \(A\). The four points \(A\), \(B\), \(D\), \(C\) then always form a parallelogram.

\Sp{Consequences}. \emph{a}) If two points have equal motions and coincide at any one instant, then they coincide at every other instant as well.

\Figs{\OneFig{MB4_024.7}{7}}
\emph{b}) If \(D\) has the same motion relative to \(C\) as \(B\) has relative to \(A\), and if \(A\) and \(C\) are points at rest or their motions are equal, then the motions of \(B\) and \(D\) are also equal. \NFolio{MB4}{25}For then \(BD\equiv AC\equiv\) a segment whose magnitude and direction do not change.

\SecKey{1-s5}§ 5. The motion of a point \(P\) (\Go{en-fig-MB4_025.8}{Fig. 8}) is said to be \Sp{composed} of the motions of two other points \(A\) and \(B\) if the position of \(P\) relative to a fixed point \(F\) chosen anywhere is always composed of the positions of \(A\) and \(B\) relative to \(F\). Equivalently, the fourth point \(F\), with which the moving points \(A\), \(P\), \(B\) in that order form a parallelogram, must be at rest. For \(FP\) is to be composed of \(FA\) and \(FB\), and \(FP\) is always composed of \(FA\) and \(AP\). Thus we must have
\[AP\equiv FB,\]
and so \(APBF\) must be a parallelogram.

\Figs{\OneFig{MB4_025.8}{8}}
Accordingly, if the locations of \(A\) and \(B\) are given for various instants \(T_0\), \(T_1\), \(T_2\), \(\ldots\), and the location \(P_0\) of \(P\) is given for one of them, \(T_0\), we can find the locations of \(P\) at the other instants by first making
\[B_0F\equiv P_0A_0\]
and, having thus determined \(F\), then making
\[A_1P_1\equiv FB_1,\quad A_2P_2\equiv FB_2,\quad \text{etc.}\]

Without going back to \(F\) we can also find any of the other locations of \(P\), for instance \(P_1\), from \(P_0\) by making
\[P_0X\equiv A_0A_1\text{ and }XP_1\equiv B_0B_1,\]
that is, by composing \(P_0P_1\) from \(A_0A_1\) and \(B_0B_1\). In fact, by this construction we have
\[A_1X\equiv A_0P_0\equiv FB_0\]
and at the same time
\[XP_1\equiv B_0B_1,\]
hence (\Go{en-1-s1}{§ 1}, III)
\[A_1P_1\equiv FB_1,\]
as before. In the same way we can find \(P_2\) by composing \NFolio{MB4}{26}\(P_0P_2\) from \(A_0A_2\) and \(B_0B_2\) or else \(P_1P_2\) from \(A_1A_2\) and \(B_1B_2\), and so on.

The position of \(P\) relative to \(P_0\) is thus always fully determined from the simultaneous positions of \(A\) relative to \(A_0\) and of \(B\) relative to \(B_0\). Thus all the motions of \(P\) we get by making different choices of \(P_0\), and hence of \(F\), that is, all the motions composed of the motions of \(A\) and \(B\), must be equal to one another.

\Sp{Additions}. \emph{a}) Using the formula
\[AP\equiv FB,\]
we can also define the motion of \(P\) composed of the motions of \(A\) and \(B\) as the motion in which \(P\) moves relative to one (\(A\)) of the two points \(A\) and \(B\) just as the other (\(B\)) moves relative to a fixed point \(F\). To see this more clearly, imagine that while \(B\) retains its motion relative to \(F\) without change, \(F\) is given the motion of \(A\). Or imagine that while \(B\) goes on along its original path, the path itself is moved parallel to itself so that one of its points, and with it all the rest, is given a motion equal to that of \(A\). For this gives \(B\) a motion composed of its original motion and that of \(A\).

\emph{b}) Conversely, if the motions of \(A\) and \(P\) are given, we can construct from them the motion of \(B\) relative to a fixed point chosen anywhere. Thus, for any motions of two points \(A\) and \(P\), we can always treat the motion of one, \(P\), as composed of that of the other, \(A\), and of the motion of \(P\) relative to \(A\), that is, of the motion (of \(B\)) that \(P\) would have if, in its motion relative to \(A\), the latter point were at rest. The motion of the Moon, for example, is composed of the Earth's motion and its own motion relative to the Earth.

\SecKey{1-s6}§ 6. The motions of three or more points \(A\), \(B\), \(C\), \(\ldots\) (\Go{en-fig-MB4_027.9}{Fig. 9}) can be composed just as those of two can. Refer the second point and those that follow it to arbitrary fixed points \(F\), \(G\), \(\ldots\), then let the points \(P\), \(Q\), \(\ldots\) move in such a way that \(P\) has the same motion relative to \(A\) as \(B\) has relative to \(F\), \(Q\) has the same motion relative to \(P\) as \(C\) has relative to \(G\), and so on. For then the motion of \(P\) is composed of those of \(A\) and \(B\), that of \(Q\) of those of \(P\) and \(C\), that is, of those of \(A\), \(B\), \NFolio{MB4}{27}and \(C\), and so on. Here as before, for any two instants \(T_0\) and \(T_1\) the segment \(P_0P_1\) is composed of \(A_0A_1\) and \(B_0B_1\), and \(Q_0Q_1\) in turn is composed of \(P_0P_1\) and \(C_0C_1\), that is, of \(A_0A_1\), \(B_0B_1\), and \(C_0C_1\), and so on.

We can also use this last property of composite motion as its very definition and thus \emph{call the motion of \(X\) \Sp{composed} of the motions of \(A\), \(B\), \(C\), \(\ldots\) if, for any two instants, the position of the location of the point \(X\) at one instant relative to its location at the other is composed of the positions that the locations of the points \(A\), \(B\), \(C\), \(\ldots\) at the first instant have relative to their respective locations at the second.}

\Figs{\OneFig{MB4_027.9}{9}}
To construct the motion of \(X\) from this definition, we are free to choose the location of \(X\) at one particular instant. This fully determines the locations of \(X\) at all other instants, and all the motions that result from different choices of that arbitrary location are equal to one another. The definition also shows that several motions, like several line segments (\Go{en-1-s2}{§ 2}), may be composed one after another in any order whatsoever.

Finally, by \Go{en-1-s5}{§ 5}, \emph{b}), the motion of \(P\) is composed of that of \(A\) and that of \(P\) relative to \(A\), and likewise that of \(Q\) is composed of that of \(P\) and that of \(Q\) relative to \(P\). Thus the motion of \(Q\) is composed of that of \(A\) and of the motions of \(P\) relative to \(A\) and of \(Q\) relative to \(P\). The same holds for still more motions, whatever they may be.

\SecKey{1-s7}§ 7. \emph{To \Sp{decompose} the motion of a point \(P\) into two or more motions is to find motions of points \(A\), \(B\), \(C\), \(\ldots\) whose composition gives back the motion of \(P\).} Given the locations \(A_0\), \(B_0\), \(\ldots\) that \(A\), \(B\), \(\ldots\) occupy at any instant \(T_0\), we must determine their locations \(A_1\), \(B_1\), \(\ldots\) at any other instant \(T_1\) so that the segments \(A_0A_1\), \(B_0B_1\), \(\ldots\), when composed, give the segment \(P_0P_1\) (\Go{en-1-s6}{§ 6}), that is, we must decompose \(P_0P_1\) into \(A_0A_1\), \(B_0B_1\), \(\ldots\) (\Go{en-1-s3}{§ 3}). The problem of decomposing a given motion \NFolio{MB4}{28}will therefore, just like the problem of decomposing a line segment, be indeterminate in general, and adding the same conditions that made the latter problem determinate will make the former one determinate too.

First, it follows that a motion of the point \(P\) lying in a plane can always be decomposed in one and only one way into two rectilinear motions whose directions \(a\) and \(b\) lie in the same plane and are not parallel to one another. Indeed, if \(A\) and \(B\) are the projections of \(P\) onto \(a\) and \(b\) along parallels to \(b\) and \(a\), then the motions of \(A\) and \(B\) are given along with the motion of \(P\). And since for any two instants \(T_0\), \(T_1\) the segment \(P_0P_1\) is composed of \(A_0A_1\) and \(B_0B_1\) (\Go{en-1-s3}{§ 3}, Addition), the motions of \(A\) and \(B\) are those sought.

Similarly, the motion of a point in space in general is decomposed into two motions, one in a plane \(\varepsilon\) and the other along a line \(c\) not parallel to \(\varepsilon\), or into three motions along three lines \(a\), \(b\), \(c\) that intersect at a point and do not lie in one plane, by projecting the point as described in \Go{en-1-s3}{§ 3}, Addition, onto \(\varepsilon\) and \(c\) in the first case and onto \(a\), \(b\), and \(c\) in the second. For here too, as before, it is these projections that have the motions sought, which can be determined in only one way.

\ShortRule
\Head{\HeadMark{1-h136}{On Velocity}On Velocity.}
\SecKey{1-s8}§ 8. \emph{The motion of a point is called \Sp{uniform} if every two portions of the path it describes stand in the same ratio as the times in which they are described.}

If two points \(A\) and \(B\) moving uniformly traverse paths of equal length in the same time, they are said to move with the same \Sp{velocity}. But if the distance traversed by \(A\) is \(m\) times that covered by \(B\) in the same time, we say that \(A\) has a velocity \(m\) times as great as that of \(B\), and thus understand the ratio of the velocities of the two points to mean the ratio of the distances they traverse in the same time. Thus by assigning to a certain uniform motion a velocity equal to \(1\) \NFolio{MB4}{29}we can express the velocity of every other uniform motion by a number. The usual practice, however, once the units of time and length have been fixed, is to set the velocity \(=1\) for a motion in which a distance \(=1\) is traversed in every interval of time \(=1\).

Accordingly, a point that traverses a distance \(=c\) in each unit of time has a velocity \(=c\), and in any time \(=t\) it covers a distance
\[s=ct.\]
It follows further that we get the velocity \(c\) of a point moving uniformly by dividing the number \(s\) representing any distance covered by the point by the number \(t\) representing the time it took to cover that distance.

Since the velocity and the distance covered in a unit of time are expressed by the same number, the velocity is also commonly given directly by the length of that distance, that is, by a number with a unit attached, as when we speak of a velocity of one meter, \(30\) feet, \(4\) miles, and so on.

\SecKey{1-s9}§ 9. \emph{The simplest of all motions is uniform motion in a straight line.} If the locations \(A_0\) and \(A_1\) that a point \(A\) moving in this way occupies at the instants \(T_0\) and \(T_1\) are given, we can then find its location \(A_2\) at any third instant \(T_2\). For \(A_2\) is on the same straight line as \(A_0\) and \(A_1\), and we have
\[A_0A_1:A_1A_2=T_0T_1:T_1T_2\]
(where \(T_0T_1\) denotes the interval bounded by the instants \(T_0\) and \(T_1\)). Both facts are expressed at once by the formula
\[T_1T_2\cdot A_0A_1\equiv T_0T_1\cdot A_1A_2,\]
which is therefore the characteristic expression for the rectilinear and uniform motion of the point \(A\), provided that the three instants \(T_0\), \(T_1\), and \(T_2\) in it can be chosen quite arbitrarily.

In what follows we will always include in the concept of the velocity of a point moving uniformly in a straight line both its magnitude and the direction in which the point moves. We will therefore represent velocity by a line segment with the direction of the motion and with length equal to the distance covered in a unit of time. Accordingly, we will call a velocity \Sp{composed} of two or \NFolio{MB4}{30}more velocities if the segment that represents the first is composed of the segments that represent the others.

\SecKey{1-s10}§ 10. If the motion of a point \(A\) is nonuniform, or is not rectilinear, or is neither uniform nor rectilinear, we can still always imagine time divided into parts so small that the motion during each of these tiny parts, or elements of time as they are called, can individually be treated as rectilinear and uniform. We will therefore understand the velocity of the point \(A\) at time \(T_0\) to be the velocity with which it moves in a straight line and uniformly in the element of time just after or just before \(T_0\). If \(T_0T_1\) is such an element of time, then \(A_0A_1\) is the direction of the velocity of \(A\) at time \(T_0\), and its magnitude (\Go{en-1-s8}{§ 8})
\[=\frac{A_0A_1}{T_0T_1},\quad \text{or also }=m\cdot A_0A_1,\]
where \(m\) is the (infinitely large) number of elements contained in the unit of time and equal to \(T_0T_1\).

To put it differently and more precisely, the closer another instant \(T_1\) is taken to a given instant \(T_0\), and hence the closer the location \(A_1\) comes to \(A_0\), the more nearly, and without limit, the quotient \(A_0A_1:T_0T_1\) approaches a definite value and the line \(A_0A_1\) approaches a definite direction. These are the magnitude and direction of the velocity of the point \(A\) at time \(T_0\). At the same time we see that the direction of the velocity is the same as the direction of the straight line tangent to the path of \(A\) at \(A_0\).

To illustrate with an example how the magnitude of the velocity is determined, let us consider a rectilinear motion in which the distance \(s\) covered from a certain instant \(\Theta\) to any other instant \(T_0\) is always proportional to the square of the time \(\Theta T_0\) elapsed since \(\Theta\), which we will call \(t\). Thus
\[s=at^{2},\]
where \(a\) accordingly denotes the distance covered in the first unit of time after \(\Theta\). Now set the interval \(T_0T_1=\tau\) for brevity. The distance covered during \(\Theta T_1\) or \(t+\tau\) then equals \(a(t+\tau)^{2}\), and consequently the distance covered during \(T_0T_1\) or \(\tau\) is
\[A_0A_1=a(t+\tau)^{2}-at^{2}=2at\tau+a\tau^{2}.\]
Dividing it by \(\tau\) gives \(2at+a\tau\) as the velocity the point would have had if it had covered the distance \(A_0A_1\) uniformly \NFolio{MB4}{31}during \(\tau\). The smaller the interval \(\tau\) is taken, the closer this value comes to \(2at\), and for an infinitely small or vanishing \(\tau\) it becomes \(2at\) itself, which is therefore the velocity at the instant \(T_0\). Thus the velocity is proportional to the time elapsed since \(\Theta\), so at \(\Theta\) itself it is zero, and at the end of the first unit of time after \(\Theta\) it equals \(2a\), that is, twice the distance covered during that unit.

Such a motion, in which the velocity increases in proportion to the time and hence by equal amounts in equal times (by \(2a\) in each unit of time), is called \Sp{uniformly accelerated} motion. Every freely falling body shows such a motion. Its velocity at the end of the first second after the fall begins is \(30\) Paris feet (approximately at least\Fn{More precisely, in a vacuum this velocity \(g\) at the equator is \(30\cdot 108\) and at the poles is \(30\cdot 264\) Paris feet. \emph{Allgemeine Uebersicht des Sonnensystems}\Qm{1} in \Sp{Schumacher}'s \emph{Jahrbuch für} 1837, p. 97. Most of the numerical data given later are also taken from this article by \Sp{Hansen}. [According to \Sp{Helmert} (\emph{Geodäsie}, vol. II, p. 241), at latitude \(B\) in meters \(g=9^{\text{m}}7800(1+0\cdot 005310\sin B^{2})\). Cf. the editor's preface.]}\Qt{1}{``General Survey of the Solar System''}), at the end of the second it is \(60\) feet, at the end of the third \(90\) feet, etc. The distance fallen, however, is \(\frac{1}{2}\cdot 30=15\) feet in the first second, \(2\cdot 2\cdot 15=60\) feet in the first two seconds, \(3\cdot 3\cdot 15=135\) feet in the first three, and so on.

\Sp{Addition}. In much the same way as we proceeded for the motion represented by the formula \(s=at^{2}\), we can also find the velocity in any other case if the portion \(s\) of the path described by a point \(A\), from an arbitrarily chosen starting point on it to the location that \(A\) occupies at the end of time \(t\), is given as an analytic function of \(t\).

The simplest function of \(t\) is \(a+bt\). If we set
\[s=a+bt,\]
then \(s\) increases by \(b\tau\) when \(t\) increases by \(\tau\). The velocity is therefore equal to \(b\) and thus constant. The other constant \(a\) is the value of \(s\) for \(t=0\).

In the more complicated motion expressed by
\[s=a+bt+ct^{2},\]
the increase in \(s\) during the interval \(\tau\) following \(t\) is
\[b\tau+2ct\tau+c\tau^{2}=(b+2ct+c\tau)\tau.\]
\NFolio{MB4}{32}The velocity therefore equals the limit of \(b+2ct+c\tau\) for vanishing \(\tau\), that is,
\[=b+2ct.\]
Here, then, the velocity increases in proportion to time, by \(2c\) in each unit of time, as above. Its value for \(t=0\) is \(b\), and the constant \(a\) is the value of \(s\) at the same instant.

In the same way we find for
\[s=a+bt+ct^{2}+dt^{3}\]
the velocity
\[=b+2ct+3dt^{2},\]
and so on.

\Sp{Remark}. As is easy to see in advance, the form \(s=a+bt+ct^{2}\) must reduce to the simpler form \(s_1=ct_1^{2}\), where \(s_1\) and \(t_1\) still denote distance and time, only reckoned from different points. More precisely, \(t_1\) is reckoned from the instant at which the velocity, equal to \(b+2ct\), is zero, and \(s_1\) from the point in space occupied by the moving point when \(t_1=0\). Indeed, the first form turns into the second if we set
\[s=s_1+a-\frac{b^{2}}{4c}\text{ and }t=t_1-\frac{b}{2c}.\]

\SecKey{1-s11}§ 11. We can ask how fast something changes not just for the motion of a point but for any quantity \(x\) that varies with time and can therefore be expressed as a function of \(t\). If \(x\) changes uniformly, that is, by equal amounts in equal times, we take the rate of change of \(x\) to be the change in a unit of time and find its constant value by dividing the change in \(x\), equal to \(\Delta x\), corresponding to any interval \(T_0T_1=\Delta t\) by \(\Delta t\). If \(x\) varies nonuniformly, this quotient takes different values for different choices of the instants \(T_0\) and \(T_1\). But if we keep \(T_0\) fixed and take \(T_1\) nearer and nearer to \(T_0\), so that \(\Delta t\) is smaller and smaller, the quotient approaches a limit independent of \(\Delta t\), and this limit is to be taken as the rate of change at time \(T_0\).

Let \(x\), \(y\), \(z\), \(\ldots\) denote the values of several variable quantities at time \(t\), and \(x'\), \(y'\), \(z'\), \(\ldots\) the values of their rates of change at the same time. \NFolio{MB4}{33}Now if \(x\), \(y\), \(z\), \(\ldots\) are related by an algebraic equation that holds for every value of \(t\), we can always derive an equation between \(x'\), \(y'\), \(z'\), \(\ldots\) without difficulty. To do so, let \(\Delta x\), \(\Delta y\), \(\ldots\) be the increments of \(x\), \(y\), \(\ldots\) when \(t\) increases by \(\Delta t\). The given equation therefore still holds if we substitute \(x+\Delta x\), \(y+\Delta y\), \(\ldots\) for \(x\), \(y\), \(\ldots\), respectively, and thus pass from time \(t\) to time \(t+\Delta t\). Subtract the original equation from the one as thus modified and divide the remaining equation by \(\Delta t\). Now let the increment \(\Delta t\) become smaller without limit, accordingly omit all terms that vanish in this process, and write \(x'\), \(y'\), \(\ldots\) for \(\frac{\Delta x}{\Delta t}\), \(\frac{\Delta y}{\Delta t}\), \(\ldots\), respectively. We then have the equation between the rates of change.

\Sp{Examples}. Suppose \(x\), \(y\), \(z\), \(\ldots\) are related by the equation
\[\EqKey{en-eq-154-1}z=a+bx+cy+\ldots. \tag{1}\]
From it follow in succession the equations
\[\begin{gathered}z+\Delta z=a+b(x+\Delta x)+c(y+\Delta y)+\ldots,\\ \Delta z=b\Delta x+c\Delta y+\ldots,\quad \frac{\Delta z}{\Delta t}=b\frac{\Delta x}{\Delta t}+c\frac{\Delta y}{\Delta t}+\ldots,\end{gathered}\]
and hence finally
\[\EqKey{en-eq-154-1S}z'=bx'+cy'+\ldots. \tag{1*}\]

Similarly, from the equation
\[\EqKey{en-eq-155-2}z=xy, \tag{2}\]
we find, after performing the operations described, that
\[\frac{\Delta z}{\Delta t}=x\frac{\Delta y}{\Delta t}+y\frac{\Delta x}{\Delta t}+\frac{\Delta x}{\Delta t}\Delta y.\]

If we now let \(\Delta t\) become infinitely small, the last term vanishes compared with the others, and we get
\[\EqKey{en-eq-156-2S}z'=xy'+yx'. \tag{2*}\]
We can also express this result by saying that if \(x'\) and \(y'\) are the rates at which \(x\) and \(y\) change, or, in short, the rates of change of \(x\) and \(y\), then \(xy'+yx'\) is the rate of change of the product \(xy\).

If we set \(y=x\) in \Go{en-eq-155-2}{(2)}, we get \(z=x^{2}\), and \Go{en-eq-156-2S}{(2*)} becomes
\[z'=2xx',\]
that is, \(2xx'\) is the rate of change of \(x^{2}\).

\NFolio{MB4}{34}If the given equation is \(1=xy\), so that the previous \(z\) is constant and equal to \(1\), then \(z'=0\), and hence
\[xy'+yx'=0\text{ and }y'=-\frac{yx'}{x}=-\frac{x'}{x^{2}},\]
since \(y=\frac{1}{x}\). That is, \(-\frac{x'}{x^{2}}\) is the rate of change of \(\frac{1}{x}\).

The further development of this subject belongs to differential calculus, as most of my readers will already know. \Sp{Newton}, who based this science on the concepts of time and motion much as we have done here, called the function of \(t\) that expresses the rate of change of another function of \(t\) the \Sp{fluxion} of the other function. More recent geometers simply call it the \Sp{derivative} of the other function [its first differential quotient].

\SecKey{1-s12}§ 12. \Sp{Theorem}. \emph{If the motion of a point \(P\) is composed of the motions of several other points \(A\), \(B\), \(\ldots\), then at every instant \(T_0\) the velocity of \(P\) is also composed of the velocities of \(A\), \(B\), \(\ldots\).}

\Sp{Proof}. By \Go{en-1-s6}{§ 6} the line segment \(P_0P_1\) is composed of the segments \(A_0A_1\), \(B_0B_1\), \(\ldots\), and consequently we may also compose (\Go{en-1-s2}{§ 2}, \emph{e})
\[m\cdot P_0P_1\text{ from }m\cdot A_0A_1,\quad m\cdot B_0B_1,\quad \ldots.\]
But if we take \(T_0T_1\) as an element of time and \(m\), as in \Go{en-1-s10}{§ 10}, denotes the number of elements contained in the unit of time, then \(m\cdot A_0A_1\equiv\) the velocity of \(A\) at time \(T_0\), \(m\cdot B_0B_1\equiv\) the velocity of \(B\) at the same time, etc. Hence, etc.

\Sp{Consequences}. \emph{a}) If the velocities of \(A\), \(B\), \(\ldots\) change neither in direction nor in magnitude over time, the velocity of \(P\) will also be constant in direction and magnitude. In other words, we have the following.

\emph{If several points move in straight lines and uniformly, the motion composed of their motions is likewise rectilinear and uniform.}

\emph{b}) If a motion in a plane is decomposed along two lines \(a\) and \(b\) that intersect in the plane, the velocities of the motions along \(a\) and \(b\) are found by decomposing the velocity of the original motion along the same lines. For by the theorem above, when the velocities of the two motions resulting from the decomposition are composed, they must give back the velocity of the original \NFolio{MB4}{35}motion. It must therefore be possible to decompose that velocity into those two velocities. But a line segment in the plane, and hence also the velocity it represents, can be decomposed along the two lines \(a\) and \(b\) of the plane in only one way (\Go{en-1-s3}{§ 3}).

Similarly, when a motion is decomposed along a plane and a line that intersects it, or along three lines that intersect at one point and do not lie in a plane, the velocities of the resulting motions are found by decomposing the velocity of the given motion along the same plane and line, or along the same three lines.

\emph{c}) Since in each of the three cases mentioned we can decompose a motion as well as a line segment by projection (\Go{en-1-s3}{§§ 3} and \Go{en-1-s7}{7}), the consequence we have just drawn can also be expressed as follows. If a motion is projected onto a line or a plane, the velocity of the projected motion is found by projecting the velocity of the original motion onto the same line or plane. In short, we have the following.

\emph{The velocity of the projected motion equals the projection of the velocity of the original motion.}

The same thing is clear directly and even more simply as follows. If the point \(A\) is the projection of the point \(P\), then for any two instants \(T_0\) and \(T_1\), \(A_0A_1\) is the projection of \(P_0P_1\) and \(m\cdot A_0A_1\) the projection of \(m\cdot P_0P_1\). But if we take \(T_0T_1\) as an element of time and \(m\) in the sense used above, then the latter segments are \(\equiv\) to the velocities of \(A\) and \(P\) at time \(T_0\). Hence, etc.

\SecKey{1-s13}§ 13. \Sp{Theorem}. \emph{If the velocities of two moving points \(A\) and \(B\) are always equal (both in direction and in magnitude} (\Go{en-1-s9}{§ 9})\emph{), then their motions themselves are equal.}

\Sp{Proof}. Let \(T_0T_1\), \(T_1T_2\), \(\ldots\) be several successive elements of time. Then during the first, the velocities of \(A\) and \(B\) are \(\equiv\frac{A_0A_1}{T_0T_1}\) and \(\equiv\frac{B_0B_1}{T_0T_1}\), respectively. Since these are to be equal and have the same direction, \(A_0A_1\) and \(B_0B_1\) themselves must be equal and have the same direction, so that
\[A_0A_1\equiv B_0B_1,\quad \text{hence }A_0B_0\equiv A_1B_1.\]
In the same way we prove that \(A_1B_1\equiv A_2B_2\), and so on. The segment \(AB\) \NFolio{MB4}{36}thus always remains equal and parallel to itself, and the motions of \(A\) and \(B\) are consequently equal (\Go{en-1-s4}{§ 4}).

\Sp{Consequence}. If two points always have equal velocities and coincide at any one instant, then they will also coincide at every other instant (\Go{en-1-s4}{§ 4}).

\Sp{Example}. Let \(A\) move in a straight line according to the law
\[\EqKey{en-eq-172-1}s=a+bt+ct^{2}. \tag{1}\]
Let the point \(B\) move along the same line and at \(t=0\) be at a distance \(a\) from the starting point of the line. Let its velocity at that instant be equal to \(b\) and increase by \(2c\) in each unit of time. From what was said in \Go{en-1-s10}{§ 10} about the motion expressed by \Go{en-eq-172-1}{(1)}, \(A\) and \(B\) therefore coincide at \(t=0\), have equal velocities at \(t=0\), and also have equal velocities at every other time, because the velocity of \(A\) also increases by \(2c\) in each unit of time. The motions of \(A\) and \(B\) are thus identical, and we infer conversely that if a point moves along a straight line so that at \(t=0\) it is at a distance \(a\) from the starting point of the line and has a velocity equal to \(b\), and that velocity increases by \(2c\) in each unit of time, then its distance from the starting point at time \(t\)
\[=a+bt+ct^{2}.\]

\SecKey{1-s14}§ 14. After rectilinear and uniform motion, the simplest motions are rectilinear motion in which the magnitude of the velocity changes in proportion to time, and uniform motion in which the direction of the velocity changes in proportion to time, through equal angles in equal times. We have already considered the former in \Go{en-1-s10}{§§ 10} and \Go{en-1-s13}{13}. The latter, or \Sp{uniform circular motion}, will serve to illustrate what was said in \Go{en-1-s12}{§ 12} about the projection of a motion.

Let \(P\) (\Go{en-fig-MB4_036.10}{Fig. 10}), then, move from right to left with constant velocity \(c\) around the fixed point \(O\) on a circle of radius \(OP=a\). If the period of revolution in the circle, equal to \(2U\), is given, we find
\[c=\frac{\pi a}{U},\]
where \(\pi\) denotes Ludolph's number.

\Figs{\OneFig{MB4_036.10}{10}}
\NFolio{MB4}{37}Now project this motion orthogonally onto a diameter \(MN\) of the circle and call the point whose motion is the projected motion \(A\). Thus \(A\) is the foot of the perpendicular dropped from \(P\) onto \(MN\), moves back and forth between \(M\) and \(N\), and takes half the period of revolution, \(U\), for each passage in either direction.

The direction in which \(P\) moves is that of the tangent drawn to the left at \(P\) on the circle (perpendicular to \(OP\)). If, then, we lay off a segment \(OH=c\) toward the same side perpendicular to \(OP\), and drop the perpendicular \(HF\) from \(H\) onto \(MN\), the velocity of \(P\), in magnitude and direction, is represented by \(OH\), and that of \(A\) by \(OF\), the projection of \(OH\) onto \(MN\). Since the triangles \(OPA\) and \(HOF\) have the same angles, we have
\[AP:OF=OP:OH=a:c.\]
The velocity of \(A\) thus equals \(AP\cdot c:a\) and is consequently proportional to the perpendicular \(AP\). It is therefore zero when \(A\) is at \(M\) or at \(N\), and greatest, equal to \(c\), when \(A\) is at the midpoint \(O\) of its path.

The motion and the velocity of \(A\) can also readily be expressed by trigonometric functions. To do so, denote the number \(\frac{c}{a}=\frac{\pi}{U}\) by \(n\) for short. It is the arc through which \(P\) travels in a unit of time, expressed in units of the radius. Thus if we take the angle
\[57^{\circ}\,17'\,44''8=206264''8,\]
which is measured by an arc equal to the radius, as the unit for angles, this same number \(n\) also denotes the angle through which the radius \(OP\) turns in a unit of time, and is therefore called the \Sp{angular velocity} of \(P\). Now, reckoning all angles from right to left, let \(\alpha\) be the angle that the rotating radius \(OP\) makes with the fixed radius \(OM\) at time \(t=0\). At the end of time \(t\) this angle thus equals \(\alpha+nt\), and at that same time we have
\[OA=OP\cdot \cos MOP=a\cos(\alpha+nt)\]
and
\[OF=OH\cos MOH,\]
or, since
\[OH=c=na\text{ and }MOH=MOP+POH=\alpha+nt+90^{\circ},\]
\[OF=-na\sin(\alpha+nt).\]
\NFolio{MB4}{38}So if at time \(t\) we set the value of \(OA\) equal to \(x\) and the velocity of \(A\) equal to \(x'\), and take the direction from \(N\) to \(M\) as positive, we have the formulas
\[x=a\cos(\alpha+nt)\text{ and }x'=-na\sin(\alpha+nt) \tag*{I.}\]
for determining the location and velocity of the point \(A\) at any instant. As the values of \(x\) and \(x'\) turn out to be positive or negative, the direction \(OA\) and the direction of the velocity of \(A\) are the same as the direction \(NM\) or opposite to it.

Similarly, project the motion of \(P\) onto the diameter \(RS\), which intersects the previous diameter \(MN\) at right angles, by dropping the perpendiculars \(PB\) and \(HG\) from \(P\) and \(H\) onto \(RS\). Then \(B\) is the point with the projected motion and \(OG\) is its velocity. If we further take as positive the direction of the new diameter that makes an angle of \(90^{\circ}\) with \(NM\), rather than \(270^{\circ}\), that is, the direction \(SR\), we have
\[OB=OP\cos POR\text{ and }OG=OH\cos ROH.\]
Then, since
\[POR=90^{\circ}-MOP\text{ and }ROH=MOP=\alpha+nt,\]
setting \(OB=y\) and \(OG=y'\) as before gives
\[y=a\sin(\alpha+nt)\text{ and }y'=na\cos(\alpha+nt). \tag*{II.}\]
These turn into the preceding formulas when we change \(y\) and \(y'\) to \(x\) and \(x'\) and increase \(\alpha\) by \(90^{\circ}\).

Notice also that in projecting the motion of \(P\) orthogonally onto two lines that intersect at right angles, we have at the same time decomposed it along those two lines.

\Sp{Addition}. Much the same formulas hold when \(P\) moves nonuniformly in the circle. In general, if \(l\) is the function of \(t\) giving the value of the angle \(MOP\) at the end of time \(t\), and \(l'\) is the rate of change of that function (\Go{en-1-s11}{§ 11}), then at the same time the arc is \(MP=al\), so the rate at which it changes, or the velocity of \(P\), is equal to \(al'\), and the tangent drawn to the circle at \(P\) gives its direction. Thus if, as before, we make \(OH\) parallel to this direction and equal to \(al'\), and project both \(P\) and \(H\) orthogonally onto \(MN\) and \(RS\), then \(OF\) and \(OG\) are the velocities of \(A\) and \(B\). If we again set \NFolio{MB4}{39}\(OA=x\) and \(OB=y\) and put their velocities equal to \(x'\) and \(y'\), we get the following formulas for the motion of these points.
\[\begin{aligned} x&=a\cos l, & x'&=-al'\sin l, \\ y&=a\sin l, & y'&=al'\cos l. \end{aligned}\]

Let us also conclude from this that in general, if \(l\) denotes a variable number and \(l'\) its rate of change, the rates of change of the trigonometric functions \(\cos l\) and \(\sin l\) are respectively \(-l'\sin l\) and \(l'\cos l\). One of these two results turns into the other when \(l\) is changed to \(90^{\circ}-l\) and hence \(l'\) to \(-l'\).

\ShortRule
\Head{\HeadMark{1-h184}{Second Chapter. On the Effects of Forces}Second Chapter.\NL On the Effects of Forces.}
\SecKey{1-s15}§ 15. Let us now apply our investigations of motion, which until now have been purely mathematical, to the world of bodies around us. In place of moving mathematical points, we will consider the motion of physical bodies, which for the time being at least we will likewise take to be mere points, or at least so small that their dimensions can be left entirely out of account.

Here we immediately encounter the relation between cause and effect, which is foreign to pure mathematics. A physical body at rest cannot begin to move without an external cause, and likewise a body in motion cannot change the direction and velocity of its motion without an external cause. Without any influence from outside, a body at rest will remain at rest, and a moving body will go on without end in a straight line and with unchanged velocity. This general property of bodies, by virtue of which they cannot of their own accord change their state, whether of rest or motion, is called the \Sp{inertia} of bodies.

We will inquire no further here into what causes a body's state to change, and will consider only the effects of those causes. We therefore ask ourselves questions of roughly \NFolio{MB4}{40}the following kind. Given two or more motions, what will the motion of a body be if the causes that separately impart the given motions act on it at the same time? Or suppose that a body which up to now has moved uniformly along a straight line suddenly changes its direction and its velocity. In what direction and with what velocity will it move if the cause that brought about those changes acts on that same body when it is at rest or moving in some other way?

Clearly, these and similar problems cannot be solved without bringing in a new principle, one drawn from experience and containing the solution of the simplest of these problems. The following sections will develop this principle and its immediate consequences.

\SecKey{1-s16}§ 16. The cause that sets a body at rest in motion and can change the direction and velocity of a moving body is called a \Sp{force}. The direction in which a body previously at rest begins to move under the action of a force is called the \Sp{direction} of the force.

Two forces are said to be equal if they balance one another when acting on a body in opposite directions. One force is said to be \(n\) times another if \(n\) forces equal to the second and acting on a body in the same direction balance the first when it is applied to the body in the opposite direction.

The ratio between forces can thus always be expressed by numbers as closely as we please. For we say that two forces are in the ratio of the numbers \(m\) and \(n\) if there is a third force such that the first is \(m\) times it and the second \(n\) times it. Forces can therefore quite aptly be represented by line segments that have the directions of the forces and whose lengths are proportional to their numerical values. Accordingly we call a force \Sp{composed} of two or more other forces if the segment that represents the first is composed of the segments that represent the others.

With this said, statics shows that if any number of forces balance \NFolio{MB4}{41}one another on a body \(A\), we can substitute the force composed of any two or more of them for those forces without upsetting equilibrium. Thus, for two forces acting in the same direction or in opposite directions we can substitute a force equal in the first case to their sum, in the second to their difference, and having the direction of the greater force. If, however, two of the forces acting on \(A\), \(AB\) and \(AC\) (\Go{en-fig-MB4_041.11}{Fig. 11}), make an angle with one another, complete it to a parallelogram \(BACD\). The diagonal \(AD\) drawn from \(A\) then represents the force to be put in place of \(AB\) and \(AC\). For \(AD\) is composed of \(AB\) and \(BD\), so, since \(BD\equiv AC\), it is also composed of \(AB\) and \(AC\) [the parallelogram theorem for forces].

It also follows that a force \(AE\) that is to balance \(AB\) and \(AC\) must be equal and opposite to the force \(AD\). In general, if several forces acting on a body are to balance one another, each must be equal and opposite to the one composed of all the others, or, equivalently, composing all the forces must give zero.

\Figs{\OneFig{MB4_041.11}{11}}
Suppose several forces acting on a body \(A\) are out of equilibrium and move it, and \(AB\) and \(AC\) are any two of them. Add the force composed of these last two and the force \(AE\) equal and opposite to it. Since \(AD\) and \(AE\) balance one another on their own, adding them does not change the motion of \(A\). Nor will we change it by removing \(AB\), \(AC\), and \(AE\), three forces that balance one another on their own, leaving \(AD\) in place of the original \(AB\) and \(AC\). Thus just as in the case of equilibrium before, the motion of a body produced by several forces is unchanged if for two of them, or for three, etc., or even for all of them, we substitute the force composed of them.

\SecKey{1-s17}§ 17. Every force acts continuously on a body for a longer or shorter time. To make the investigation easier, however, let us first imagine that every force acts only instantaneously, or by impulses. From the instant a body previously at rest receives such an impulse, it will therefore move in the direction of the impulse with a \NFolio{MB4}{42}constant velocity depending on its strength, and continue until another impulse changes its motion or cancels it completely.

Now does the velocity imparted to a body by an impulse stand in direct proportion to the impulse, so that, for example, an impulse twice the strength of another, or two impulses each equal to that other impulse and both acting in the same direction, produce a velocity twice as great as that produced by the other? Or does the velocity depend on the strength of the impulse according to some other, less simple law? We cannot decide this a priori, but only from experience. Experience, however, agrees in fact with all the results reached in theory by assuming the simplest relation between impulse and velocity. Thus we state the following proposition as a true law of nature and at the same time as the \Sp{axiom} still needed according to \Go{en-1-s15}{§ 15}.

\emph{The velocities imparted to a body by different forces are proportional to the forces themselves.}

\SecKey{1-s18}§ 18. \Sp{Consequences}. \emph{a}) If a body at rest receives several impulses \(a\), \(b\), \(c\), \(\ldots\) at the same time, whether in the same or in different directions, the velocity with which it starts to move is composed of the velocities that the impulses give it individually. For the impulses \(a\), \(b\), \(c\), \(\ldots\) have (\Go{en-1-s16}{§ 16}, at the end) the same effect as a single impulse \(x\) composed of them, and by the fundamental principle, the velocities produced by \(a\), \(b\), \(c\), \(\ldots\) and \(x\) are proportional to the impulses \(a\), \(b\), \(c\), \(\ldots\) and \(x\) themselves. Hence, etc.

\emph{b}) Suppose a body initially at rest receives impulses at successive instants \(T_0\), \(T_1\), \(T_2\), \(\ldots\) instead of all at once, and that each impulse acting separately would impart to the body at rest the corresponding velocity \(c_0\), \(c_1\), \(c_2\), \(\ldots\) (given in magnitude and direction). The body will then move during the interval \(T_0T_1\) with velocity \(c_0\). For its subsequent motion it clearly makes no difference how long before \(T_1\) it has had the velocity \(c_0\), so for this purpose we can also assume that it does not receive this velocity until time \(T_1\). The velocity \(c_1\) imparted to it at the same time is combined with this, and the body accordingly moves during \(T_1T_2\) with the velocity composed of \(c_0\) and \(c_1\). Likewise its velocity during \(T_2T_3\) is composed of \(c_0\), \(c_1\), \(c_2\), and so on. The path thus described by the body is in general a broken line, and is a single straight line only if \NFolio{MB4}{43}the impulses act in the same direction, or if some of them act in the opposite direction. In this case the velocities during \(T_0T_1\), \(T_1T_2\), \(T_2T_3\), etc., are
\[c_0,\quad c_0+c_1,\quad c_0+c_1+c_2,\quad\text{etc.},\]
where those \(c\) produced by impulses in the opposite direction must be taken with negative signs. If all the impulses have both the same direction and the same strength, then \(c_0=c_1=c_2=\text{etc.}\), and the successive velocities are \(c_0\), \(2c_0\), \(3c_0\), \(4c_0\), etc.

\SecKey{1-s19}§ 19. Let us now try to solve the converse problem and determine the impulse that must act if a body initially moving along the line \(MB\) (\Go{en-fig-MB4_043.12}{Fig. 12}) with velocity equal to \(AB\) continues from \(B\) in the direction \(BN\) with velocity equal to \(BC\). By what precedes, the impulse sought must impart to the body when it is at \(B\) a velocity which, composed with the velocity \(AB\), gives \(BC\). For this purpose lay off the segment \(BD=AB\) on the extension of \(MB\). Then the segment \(DC\), since it gives \(BC\) when composed with \(AB\equiv BD\), will represent the velocity to be produced by the impulse in both magnitude and direction. Or make \(AE\equiv BC\). Then \(BC\) is composed of \(AB\) and \(BE\), so \(BE\) (\(\equiv DC\)) is the velocity sought.

\Figs{\OneFig{MB4_043.12}{12}}
The latter construction can also be justified by imagining that the body, on reaching \(B\), receives an impulse \(BA\) that cancels its initial velocity and another impulse \(BC\) that imparts its subsequent velocity. The impulse sought is consequently composed of these two and hence will be the diagonal \(BE\) of the parallelogram formed by completing the angle \(ABC\).

In the particular case when \(MB\) and \(BN\) make up a straight line, \(D\) and \(E\) also lie on this line, and the velocity the impulse at \(B\) imparts to the body is equal to
\[DC=BE=BC-AB\]
and directed toward \(N\) or \(M\) according as \(BC\) or \(AB\) is the greater velocity.

\SecKey{1-s20}\NFolio{MB4}{44}§ 20. In the motions to be considered from now on, direction and velocity change continuously instead of all at once as before. But as already noted, we can also imagine the changes of a continuous motion as happening suddenly if only the instants at which they occur are taken to follow infinitely closely on one another. We accordingly imagine time divided into equal elements \(T_0T_1\), \(T_1T_2\), \(T_2T_3\), \(\ldots\), the same number \(m\) of them always fitting into a unit of time. For the actual motion of a body \(A\) we substitute another in which \(A\) occupies at the instants \(T_0\), \(T_1\), \(T_2\), \(\ldots\) the same locations \(A_0\), \(A_1\), \(A_2\), \(\ldots\) (\Go{en-fig-MB4_044.13}{Fig. 13}) as in the actual motion, but moves from each to the next in a straight line and uniformly. Thus the velocities of \(A\) during \(T_0T_1\), \(T_1T_2\), etc., are \(\equiv m\cdot A_0A_1\), \(m\cdot A_1A_2\), etc. Now make
\[\begin{aligned} A_0B_1&\equiv A_1A_2, \\ A_1B_2&\equiv A_2A_3, \\ A_2B_3&\equiv A_3A_4,\quad\text{etc.} \end{aligned}.\]
Then (\Go{en-1-s19}{§ 19}) \(m\cdot A_1B_1\) is the velocity that must be imparted to the body by an impulse at \(A_1\), and hence at time \(T_1\), to turn its previous velocity \(m\cdot A_0A_1\) into its subsequent velocity \(m\cdot A_1A_2\). Likewise, the body must receive impulses at \(A_2\), \(A_3\), \(\ldots\) that impart to it the velocities \(m\cdot A_2B_2\), \(m\cdot A_3B_3\), \(\ldots\).

\Figs{\OneFig{MB4_044.13}{13}}
First suppose that all these velocities, and hence the impulses given at the beginning of each of the equal elements of time, are equal and have the same direction. We then say that a \Sp{constant accelerating force} acts on the body in that same direction. If initially at rest, the body will then move in a straight line in the direction of the force, and its velocities during the second, third, \(\ldots\) \(m\)th elements of time will be \(2\gamma\), \(3\gamma\), \(\ldots\) \(m\gamma\), where \(\gamma\) denotes the velocity during the first element, or the velocity imparted by a single impulse (\Go{en-1-s18}{§ 18}). The velocity will therefore increase in proportion to time, by \(m\gamma\) in each unit of time, and the body's motion will be uniformly accelerated (\Go{en-1-s10}{§ 10}).

\NFolio{MB4}{45}We call two constant accelerating forces equal if every impulse of one force is equal to every impulse of the other. The body initially at rest then acquires the same uniformly accelerated motion under one force as under the other, that is, in each unit of time its velocity increases by the same amount in either case.

By \Go{en-1-s16}{§ 16} a constant accelerating force \(P\) is to be called \(p\) times another force \(Q\) of the same kind if \(p\) forces equal to the other and acting in the same direction produce the same motion as \(P\) alone. But if the \(p\) forces act in concert, the body receives \(p\) impulses at the beginning of each element of time that together impart a velocity \(p\) times as great as any single impulse would. Thus under the action of the force \(P\), if it is \(p\) times \(Q\) and the body is again assumed to be at rest in each case, the constant increase of velocity in each unit of time will be \(p\) times as great as under the action of the force \(Q\). Constant accelerating forces are therefore in the same ratio as the increments of velocity they produce in one unit of time (or in any equal intervals). And if, as is customary and as we will do here, we set a constant force \(=1\) when it produces an increment of velocity \(=1\) in each unit of time, then every other constant force is to be expressed by the same number that expresses the increment of velocity produced by the force in each unit of time, hence by \(m\gamma\) if \(\gamma\) is the velocity produced by a single impulse, or by \(mm\cdot A_1B_1\), where \(A_1B_1\) stands for the distance that the body driven by a single impulse covers (at the velocity \(\gamma=m\cdot A_1B_1\)) in each element of time.

Thus for example when bodies fall freely, moving straight downward with a velocity that increases in each second by \(30\) feet, a constant downward force equal to \(30\) is at work if we take the second as the unit of time and the foot as the unit of length. This force is called the \Sp{force of gravity}.

\SecKey{1-s21}§ 21. In general, for a given motion \(A_0A_1A_2\ldots\) the velocities \(m\cdot A_1B_1\), \(m\cdot A_2B_2\), \(\ldots\), and therefore also the impulses that have to be imparted \NFolio{MB4}{46}to the body in succession at equal elements of time to produce that motion, vary from one element to the next in direction, in magnitude, or in both. We then say that the body is driven by a \Sp{variable accelerating force}, and determine its direction and magnitude at a given time from the impulse occurring then, just as we determine the direction and magnitude of a constant force from one of its impulses, which in that case are equal and have the same direction. Accordingly, the variable force driving the body \(A\) has at the instants \(T_1\), \(T_2\), \(\ldots\) the directions \(A_1B_1\), \(A_2B_2\), \(\ldots\) and the values \(mm\cdot A_1B_1\), \(mm\cdot A_2B_2\), \(\ldots\).

If the motion of \(A\) is rectilinear, \(A_0\), \(A_1\), \(A_2\), \(\ldots\) and hence \(B_1\), \(B_2\), \(\ldots\) all lie on the same straight line, and we have
\[A_1B_1=A_1A_2-A_0A_1.\]
The direction of the accelerating force then lies along the same line in which the body moves, and its magnitude at time \(T_1\) equals
\[mm\cdot A_1B_1=m(m\cdot A_1A_2-m\cdot A_0A_1),\]
that is, \(m\) times the increase in \(m\cdot A_0A_1\) during the element \(T_0T_1\), and thus the rate at which \(m\cdot A_0A_1\) increases (\Go{en-1-s11}{§ 11}). In other words, we have the following.

\emph{In the motion of a body in a straight line, the accelerating force is always equal to the rate at which the velocity of the body changes.}

Thus if the distance \(x\) of the body at time \(t\) from an arbitrarily chosen starting point of the line is given as a function of \(t\), and if, as in \Go{en-1-s11}{§ 11}, \(x'\) denotes the resulting rate of change of \(x\) and \(x''\) the rate of change of \(x'\), then \(x'\) is the velocity of the body at time \(t\), and \(x''\) the force that accelerates it at the same time.

\Sp{Examples}. 1) Let
\[x=a+bt+ct^{2}.\]
Then
\[x'=b+2ct\text{ and }x''=2c,\]
so the force is constant and equal to the increase of \(x'\) in the unit of time, as we already knew.

2) If a body \(A\) (\Go{en-fig-MB4_036.10}{Fig. 10}) moves back and forth between the points \(M\) and \(N\) according to the law represented geometrically in \Go{en-1-s14}{§ 14} and expressed by the formula
\[x=a\cos(\alpha+nt),\]
\NFolio{MB4}{47}then
\[x'=-na\sin(\alpha+nt).\]
And since by formulas II in the same section the rate of change of \(a\sin(\alpha+nt)\) is \(na\cos(\alpha+nt)\), we have
\[x''=-nna\cos(\alpha+nt)=-nnx=-nn\cdot OA=nn\cdot AO.\]
Thus the force always drives the body \(A\) toward the center \(O\) and is proportional to the distance of \(A\) from \(O\).

The same follows from the formula
\[y=a\sin(\alpha+nt)\]
for the body \(B\) moving between \(R\) and \(S\). For its velocity is given by
\[y'=na\cos(\alpha+nt),\]
and hence its accelerating force by
\[y''=-nna\sin(\alpha+nt)=-nny=nn\cdot BO.\]

\Figs{\OneFig{MB4_047.10}{10}}
\SecKey{1-s22}§ 22. For curvilinear motion we get a result quite analogous to the one found in the preceding section for rectilinear motion. To this end, let a point \(H\) (\Go{en-fig-MB4_044.13}{Fig. 13}) move so that the segment \(OH\) from a fixed point \(O\) is always equal in length and direction to the segment representing the velocity of the body \(A\), so that
\[\begin{gathered} OH_0\equiv m\cdot A_0A_1, \\ OH_1\equiv m\cdot A_1A_2\equiv m\cdot A_0B_1,\quad\text{etc.} \end{gathered}.\]

It follows from this (\Go{en-1-s1}{§ 1}, IV) that
\[H_0H_1\equiv m\cdot A_1B_1\]
and
\[m\cdot H_0H_1\equiv mm\cdot A_1B_1.\]
In other words, \emph{the force accelerating a body in any motion is represented in magnitude and direction by the velocity of a point \(H\) which moves in such a way that the line from a fixed point \(O\) to it is always equal in length and direction to the body's velocity.}

\Figs{\OneFig{MB4_047.13}{13}}
Thus in \Go{en-1-s14}{§ 14}, for the body \(P\) moving uniformly to the left in a circle around \(O\) (\Go{en-fig-MB4_036.10}{Fig. 10}), we made the segment \NFolio{MB4}{48}\(OH\equiv\) the constant velocity of \(P\), and thus the angle \(POH=90^{\circ}\) and \(OH=c\). In the uniform circular motion of \(P\), the point \(H\) will therefore move uniformly to the left about \(O\) in a circle with radius \(c\), taking the same time as \(P\). Since with equal periods of revolution the velocities of uniform circular motions (of \(P\) and \(H\)) are plainly in the same ratio as the radii of the circles (\(a\) and \(c\)), and since the velocity of \(P\) is \(c\), that of \(H\) is \(cc:a\). Its direction is perpendicular to \(OH\) toward the left, and hence parallel to \(PO\). By the preceding theorem, the motion of a body with constant velocity \(c\) in a circle of radius \(a\) is thus produced by a force equal to
\[\frac{cc}{a}=\frac{\pi\pi}{UU}a=nna\quad\text{(§. 14)},\]
which always drives the body toward the center of the circle.

\Sp{Remark}. As follows from \Go{en-1-s10}{§§ 10} and \Go{en-1-s11}{11}, the rate of change of a quantity \(x\) that varies with time is \(m\) times the change of \(x\) during one element of time. Now suppose that what changes is a line segment \(OH\), which changes both in magnitude and in direction, and that it is \(\equiv OH_0\) at time \(T_0\) and \(\equiv OH_1\) at time \(T_1\). If we take both magnitude and direction into account, the change during the element \(T_0T_1\) is understood to be the segment \(H_0H_1\), which, when composed geometrically with \(OH_0\), gives \(OH_1\), rather than the excess of \(OH_1\) over \(OH_0\) that can be found by arithmetic alone. The rate at which the segment \(OH\) changes (at time \(T_0\) or \(T_1\)) will therefore be \(\equiv m\cdot H_0H_1\), and thus will be a segment that in general again changes in direction as well as in magnitude. But \(OH\equiv\) the velocity of \(A\), and
\[m\cdot H_0H_1\equiv\text{ the force to which }A\text{ is subject;}\]
Thus, with this understanding, we can say of every curvilinear motion as of every rectilinear motion \emph{that the accelerating force producing it is equal in magnitude and direction to the rate at which the body's velocity changes.}

\SecKey{1-s23}§ 23. \Sp{Additions}. \emph{a}) The proposition we just obtained, which is very important for all that follows,

\emph{that in uniform circular motion the accelerating force is always directed toward the center of the circle and equals the square of the velocity \(c\) divided by the radius \(a\) of the circle,}

\noindent can be demonstrated a little more clearly as follows. Because the motion is uniform, \(A_0A_1\), \(A_1A_2\), \(\ldots\) have \NFolio{MB4}{49}equal lengths. The path \(A_0A_1A_2\ldots\) can therefore be considered a regular polygon inscribed in the circle (\Go{en-fig-MB4_049.14}{Fig. 14}), so the line \(A_1O\) to the center \(O\) of the circle bisects the angle \(A_0A_1A_2\). Moreover, here the parallelogram \(A_0A_1A_2B_1\) is a rhombus, so the diagonal \(A_1B_1\), or the direction of the force, likewise bisects the angle \(A_0A_1A_2\) and therefore points toward the center \(O\). The triangles \(A_1A_0B_1\) and \(A_0OA_1\) are similar, being isosceles and having the angle \(A_0A_1B_1\) in common. Thus we have the proportion
\[OA_0:A_0A_1=A_0A_1:A_1B_1\]
and hence also
\[OA_0:m\cdot A_0A_1=m\cdot A_0A_1:mm\cdot A_1B_1\]
hence, etc.

\Figs{\OneFig{MB4_049.14}{14}}
\emph{b}) Precisely the same reasoning shows that in any other curvilinear motion too, if it is uniform, so that \(A_0A_1=A_1A_2=\ldots\), the force at \(A_1\) is directed toward the center \(O\) of the circle drawn through \(A_0\), \(A_1\), \(A_2\), and the force
\[=mm\cdot\frac{A_0A_1^{2}}{OA_0}.\]
That is, in uniform curvilinear motion the accelerating force is directed toward the center of the circle of curvature drawn at the point of the path occupied by the body at the given instant. Thus it lies in the plane of curvature and, in that plane, points normal to the path from the convex toward the concave side. In strength it equals the square of the velocity divided by the radius of curvature, and so is proportional to the curvature itself.

\emph{c}) If the curvilinear motion is nonuniform, then in addition to the force determined at the point \(A_1\) in just the same way as before, a second force must be acting. For although the first would make the body move in the changed direction \(A_1A_2\) in the next element of time, the magnitude of the velocity would have remained unchanged at \(m\cdot A_0A_1\). Thus there must also be a force acting in the direction \(A_1A_2\), that is, in the tangential direction, to change the magnitude of the velocity to \(m\cdot A_1A_2\). That force
\[=mm(A_1A_2-A_0A_1).\]
\NFolio{MB4}{50}This leads us to the following result.

\emph{The accelerating force that produces a continuously changing motion always lies in the plane of curvature of the path. Decompose this force as it is at a given time \(T_1\) into two forces, one normal to the path and hence called the \Sp{normal force}, and the other acting in the tangential direction and hence called the \Sp{tangential force}. Then the normal force is as great as if from \(T_1\) onward only the direction continued to change and the speed ceased to change, that is, as great as in motion with the same speed on a circle with the same curvature as the path at time \(T_1\). The tangential force, however, is as great as if from \(T_1\) onward only the speed continued to change and the direction ceased to change, that is, as great as in rectilinear motion whose speed changes according to the same law as in the curvilinear motion.}

\SecKey{1-s24}§ 24. \Sp{Theorem}. \emph{If a motion (of \(A\)) is composed of two or more motions (of \(C\), \(D\), \(\ldots\)), then at every instant the force that produces the first motion is also composed of the forces that produce the others.}

\Sp{Proof}. The force acting on \(A\) at time \(T_1\) \(\equiv mm\cdot A_1B_1\equiv\) \(mm\) times a segment, call it \(a\), composed of \(A_1A_0\) and \(A_0B_1\) or \(A_1A_2\) (\Go{en-1-s21}{§ 21}). Likewise, the forces acting on \(C\), \(D\), \(\ldots\) at the same time are \(\equiv\) to \(mm\) times the segments \(c\), \(d\), \(\ldots\), of which \(c\) is composed of \(C_1C_0\) and \(C_1C_2\), and \(d\) of \(D_1D_0\) and \(D_1D_2\). Thus we need only prove that the segment \(a\) composed of \(A_1A_0\) and \(A_1A_2\) is found by composing \(c\), \(d\), \(\ldots\), that is, \(C_1C_0\), \(C_1C_2\), \(D_1D_0\), \(D_1D_2\), \(\ldots\). But this follows at once from the assumption that \(A_1A_0\) is composed of \(C_1C_0\), \(D_1D_0\), \(\ldots\) and \(A_1A_2\) of \(C_1C_2\), \(D_1D_2\), \(\ldots\) (\Go{en-1-s6}{§ 6}).

\Sp{Another Proof}. Since the motion of \(A\) is composed of those of \(C\), \(D\), \(\ldots\), the velocity of \(A\) is likewise composed of the velocities of \(C\), \(D\), \(\ldots\) (\Go{en-1-s12}{§ 12}). So let the points \(H\), \(K\), \(L\), \(\ldots\) move in such a way that the segments from a fixed point \(O\) to them are always equal in length and direction to the velocities of \(A\), \(C\), \(D\), \(\ldots\), respectively. Then \(OH\) is always composed of \(OK\), \(OL\), \(\ldots\), and consequently the motion of \(H\) is composed of the motions of \(K\), \(L\), \(\ldots\). Hence the velocity of \(H\) is also always composed of the velocities of \(K\), \(L\), \(\ldots\) (\Go{en-1-s12}{§ 12}), that is (\Go{en-1-s22}{§ 22}), the force acting on \(A\) is composed of the forces acting on \(C\), \(D\), \(\ldots\).

\NFolio{MB4}{51}\Sp{Consequences}. \emph{a}) If \(B\) (\Go{en-fig-MB4_025.8}{Fig. 8}, p. 25) has the same motion relative to a fixed point \(F\) as \(P\) has relative to \(A\), then (\Go{en-1-s5}{§ 5}) the motion of \(P\) is composed of the motions of \(A\) and \(B\), and consequently \(p\) is also composed of \(a\) and \(b\) if \(a\), \(b\), \(p\) denote the forces that produce the motions of \(A\), \(B\), \(P\). Hence \(b\) is composed of \(p\) and the force \(a\) taken in the opposite direction (\Go{en-1-s2}{§ 2}, \emph{d}). Thus suppose we are given the forces \(a\) and \(p\) that produce the motions of two bodies \(A\) and \(P\), and take \(A\) to be at rest while leaving the motion of \(P\) relative to \(A\) unchanged. The force that must then act on \(P\) is found by composing \(p\) with the force \(a\) taken in the opposite direction.

\emph{b}) If a motion is decomposed into two or three in one of the three ways discussed in \Go{en-1-s12}{§ 12}, \emph{b}), the forces that produce the resulting motions are found by decomposing the force needed for the original motion in the same way. Using the theorem above, we prove this much as we proved the corresponding proposition on decomposing a velocity in \Go{en-1-s12}{§ 12}.

Similarly, applying the idea of projection, we may conclude that \emph{the force in a motion projected onto a line or plane equals the force in the original motion projected onto that same line or plane.}

\Sp{Examples}. 1) A body \(P\) (\Go{en-fig-MB4_036.10}{Fig. 10}, p. 53) moving uniformly in a circle is always driven toward the center \(O\) of the circle by the force that accelerates it. If we therefore represent this force simply by \(PO\), then \(AO\), the orthogonal projection of \(PO\) onto the diameter \(MN\), is the force driving the body \(A\) in its motion between \(M\) and \(N\) considered in \Go{en-1-s14}{§ 14}. But the first force was equal to \(nn\cdot PO\) (\Go{en-1-s22}{§ 22}), so the second equals \(nn\cdot AO\), as was already found in another way in \Go{en-1-s21}{§ 21}, 2).

2) Let us project the same uniform circular motion of \(P\) orthogonally, instead of onto \(MN\), onto a plane passing through \(MN\) and making an oblique angle \(=i\) with the plane of the circle. Then the projection of \(P\), which we again call \(A\), moves in an ellipse whose center is \(O\) and whose major axis is given by
\[MN=2a,\quad\text{and whose minor axis }=2a\cos i.\]
The force acting on \(A\), as before,
\[=nn\cdot AO=\pi\pi\cdot\frac{AO}{UU}.\]

\NFolio{MB4}{52}The law according to which \(A\) moves in the ellipse can be determined in a particular way here. Since \(P\) moves uniformly in the circle, the portions of the area of the circle swept out in equal times by the radius \(OP\) are also equal. Moreover, whenever any two equal portions of a plane are projected onto another plane, the portions in the projection are also equal. So \(A\) describes the ellipse in such a way that the line segment \(OA\) sweeps out equal areas in equal times. From this, and since any ellipse can be viewed as the orthogonal projection of a circle, we can state the following proposition.

\emph{If a body \(A\) moves in an ellipse in such a way that the line segment \(OA\) drawn to it from the center \(O\) of the ellipse sweeps out equal areas in equal times, then the force acting on the body is always directed toward \(O\) and proportional to its distance from \(O\), namely equal to \(\pi\pi\cdot AO:UU\), where \(U\) denotes half the period of revolution (in the circle and hence also) in the ellipse.}

\SecKey{1-s25}§ 25. \Sp{Theorem}. \emph{If the location \(A_0\) of a moving body \(A\) and its velocity are given at a certain instant \(T_0\), and for every instant the force accelerating it is given in magnitude and direction, whether as a quantity depending directly on time or as one depending at each instant on its location or on its velocity, then the motion of the body is completely determined.}

\Sp{Proof}. The body's location \(A_0\) and velocity at time \(T_0\) completely determine the path \(A_0A_1\) it covers during the element \(T_0T_1\), and hence its location \(A_1\) at time \(T_1\) as well. By hypothesis, the magnitude and direction of the force at time \(T_1\) are also given, and hence so are those of the diagonal \(A_1B_1\) of the parallelogram \(A_0A_1A_2B_1\) (\Go{en-fig-MB4_044.13}{Fig. 13}). We can therefore construct this parallelogram and thus find the path \(A_1A_2\) during \(T_1T_2\). In the same way, from this and from the force then given at time \(T_2\) we can determine the path during \(T_2T_3\), and so on.

\Figs{\OneFig{MB4_052.13}{13}}
\NFolio{MB4}{53}\Sp{Consequence}. If from the given motion of a body we have determined the law according to which the force accelerating it acts, we can conversely infer that if a force drives the body according to the law we have found, and if at some time \(T_0\) it has the velocity it should have according to the given motion, then its actual motion is equal to the given one.

\Sp{Examples}. 1) From the theory of uniform circular motion, in which the accelerating force was \(p=cc:a\) and was always directed toward the center (\Go{en-1-s22}{§ 22}), we infer the following. Suppose a force of constant magnitude equal to \(p\) acts on a body toward a fixed point \(O\), and the direction of its initial velocity is perpendicular to the line joining the body's initial location \(A_0\) to \(O\), while the velocity itself
\[=\sqrt{p\cdot OA_0}.\]
Then the body describes a circle with \(O\) as center and with constant velocity.

Since the body always remains at the same distance from \(O\), we can in this case also assume, instead of taking the force to be constant, that its value depends in any way on the distance of the body from \(O\), that is, that it is any function of that distance.

2) The projection of a uniform circular motion onto a diameter of the circle considered in \Go{en-1-s14}{§ 14} and \Go{en-1-s24}{§ 24}, 1) leads us to the following proposition.

\emph{Suppose a body \(A\) is driven by a force that is always directed toward a fixed point \(O\)} (\Go{en-fig-MB4_036.10}{Fig. 10}) \emph{and proportional to the distance of \(A\) from \(O\), and which may thus be set \(=nn\cdot AO\), where \(n=\pi:U\) denotes a constant number. Then, if the body was initially at rest at \(M\), it moves in a straight line toward \(O\), then goes just as far beyond \(O\), as far as \(N\), then back through \(O\) to \(M\), and keeps oscillating back and forth between \(M\) and \(N\) in this way. The duration of an oscillation, that is, the duration of one such passage in either direction,}
\[=U=\frac{\pi}{n}\]
\NFolio{MB4}{54}\emph{and is therefore independent of the span \(MN\) of the oscillation. The velocity of \(A\) is then equal to}
\[n\cdot AP=n\sqrt{OM^{2}-OA^{2}},\]
\emph{so it is zero when \(A\) is at \(M\) or \(N\) itself, and greatest, namely \(=n\cdot OM\), when \(A\) is at \(O\).}

\Figs{\OneFig{MB4_053.10}{10}}
3) Suppose the body \(A\), on which the force \(nn\cdot AO\) directed toward \(O\) acts, is initially at \(A\) with a velocity \(\equiv AC\) instead of at rest. If the direction of that velocity passes through \(O\), then by the same law as before it will oscillate in a straight line, each oscillation taking a time \(=\pi:n\), and will move away from \(O\) on both sides by a distance
\[=\sqrt{OA^{2}+\frac{AC^{2}}{nn}}.\]
But if the direction of the initial velocity \(AC\) does not meet the point \(O\), then, as can be inferred from \Go{en-1-s24}{§ 24}, 2), the body will move according to the law stated there in an ellipse centered at \(O\), passing through \(A\) and touched there by \(AC\)\Fn{As in \Go{en-1-s24}{§ 24}, we can consider this elliptic motion as the projection of a uniform circular motion. The circle itself has center \(O\), meets the perpendicular erected at \(A\) to the plane \(OAC\), say at \(Z\), and is tangent there to the plane \(ZAC\) perpendicular to \(OAC\). The segment \(AZ\) that we still need to know to construct this circle, and thus the ellipse as well, is found from the equation
\[n^{2}z^{2}(z^{2}+r^{2})=c^{2}(z^{2}+r^{2}\cos\alpha^{2}),\]
where
\[z=AZ,\quad r=OA,\quad c=AC\text{ and }\alpha=OAC.\]
Solved for \(z^{2}\), this equation has two real roots, one positive and the other negative and hence giving no real value for \(z\) itself. But the two equal and opposite values of \(z\) that come from the positive \(z^{2}\) clearly lead to one and the same ellipse.}. The period of revolution in the ellipse \(=2\pi:n\).

\SecKey{1-s26}§ 26. The examples appended to \Go{en-1-s25}{§ 25} contain the first principles of the theory of \Sp{pendulum motion}, so important to physics. Imagine a body with weight joined to a fixed point \(F\) (\Go{en-fig-MB4_055.15}{Fig. 15}) by a weightless line segment of fixed length, so that the body is free to move on the surface of a sphere with center \(F\) and radius equal to the length of the segment, which we call \(l\). We then have the concept of a \Sp{mathematical} or \Sp{simple \NFolio{MB4}{55}pendulum}. Owing to the force of gravity that acts on it, the body will be in stable equilibrium only when it is at the point \(O\) of the spherical surface, vertically below \(F\). But if it is at any other point \(M\) of the surface, then the force of gravity drives it back toward \(O\) along the arc \(MO\) drawn about \(F\). For if we call this constant force \(g\) and decompose it along the direction \(FM\) and the tangent drawn at \(M\) to the arc \(MO\), we get the forces
\[g'=g\cos MFO\text{ and }g''=g\sin MFO.\]
Now since the body cannot move at all in the first direction and is perfectly free to move in the second, \(g'\) has no effect, while the force \(g''\) acts with its full strength on the motion of the body.

\Figs{\OneFig{MB4_055.15}{15}}
Let us also take the angle \(MFO\) so small that the arc \(MO\) can be treated as a straight line. We then have
\[\sin MFO=\frac{MO}{l},\]
so when the body is at \(M\), a force equal to \(g\cdot MO:l\) acts on it in the direction \(MO\). The force is thus proportional to its distance from \(O\), and the same happens at any other location it can occupy near \(O\). So if the body is brought to \(M\) and then left to itself, it will begin to oscillate according to the law just described, with span \(2OM=NM\) and duration given by
\[U=\pi\sqrt{\frac{l}{g}},\]
since the previous \(nn\) is here \(g:l\). Owing to the resistance of the air and, if we replace the mathematical line by a fine thread, say, to the stiffness of the thread, which constantly resists bending at the point of suspension \(F\), the span of these oscillations will become smaller and smaller and the body will finally come to rest at \(O\). But the duration of the oscillations will remain unchanged to the last, since it is independent of the span.

This shows how a pendulum of this kind can be used to determine the magnitude of the force of gravity \(g\) with extraordinary \NFolio{MB4}{56}precision. Once we have measured its length \(l\) and determined the duration \(U\) of one of its oscillations by observing the time taken by a very large number of successive oscillations, we find
\[g=\frac{\pi\pi l}{UU}.\]

Thus according to \Sp{Bessel}'s measurements, for example, the length of the seconds pendulum, that is, a pendulum whose oscillation lasts \(1\) second, is \(440\cdot8147\) Paris lines\Fn{\Sp{Bessel}, \emph{Untersuchungen über die Länge des einfachen Secundenpendels}\Qm{2}, p. 55.}\Qt{2}{``Investigations of the Length of the Simple Seconds Pendulum''} or \(3\cdot0612\) feet at the Königsberg Observatory. Taking the second as the unit of time, we get \(U=1\), and thus for Königsberg we find
\[g=(3\cdot14159)^{2}\cdot 3\cdot0612=30\cdot213\text{ feet.}\]

We may also note that if, after displacing the body suspended at \(F\) a small distance from \(O\), we give it a small horizontal impulse to the side instead of leaving it to itself, it will start to describe an ellipse, or even a circle, with center \(O\), according to the law explained in \Go{en-1-s25}{§ 25}, in the horizontal plane\Fn{Bearing in mind, of course, that the oscillations are small enough for \(MO\) to have been treated as a straight line. Ed.} in which it is free to move around \(O\). The period of revolution in the ellipse will be twice the duration of a single oscillation, so that a seconds pendulum, for example, needs two seconds to describe its ellipse.

\SecKey{1-s27}§ 27. According to \Go{en-1-s25}{§ 25}, the motion of a body \(A\) is completely determined if the accelerating force is given at each instant and the velocity and location of \(A\) at a certain instant \(T_0\). When the force is given directly as a function of time and so can be determined in advance for every instant, this follows directly from the corresponding proposition in \Go{en-1-s13}{§ 13}. For suppose, as in \Go{en-1-s22}{§ 22}, that we introduce a point \(H\) (\Go{en-fig-MB4_044.13}{Fig. 13}, p. 52) that moves in such a way that the line segment from a fixed point \(O\) to it equals the velocity of \(A\). Then the velocity of \(H\equiv\) the force acting on \(A\) and is therefore given at every instant by hypothesis. Further, the segment \(OH_0\equiv\) the velocity of \(A\) at time \(T_0\), and is thus also given. By \Go{en-1-s13}{§ 13}, the motion of \(H\) relative to \(O\), or the magnitude and direction \NFolio{MB4}{57}of \(OH\) at every instant, is consequently completely determined, and hence so is the velocity of \(A\). And since the location of \(A\) at time \(T_0\) is also assumed to be given, by the same proposition the motion of \(A\) itself is completely determined.

Suppose, for example, that the force, and hence the velocity of \(H\) too, is constant in direction and magnitude, so that \(H\) moves uniformly along a straight line \(h\) (\Go{en-fig-MB4_057.16}{Fig. 16}). If \(H_0\) and \(H_1\) are then given as the locations of \(H\) at two arbitrary instants \(T_0\) and \(T_1\), and the locations of \(O\) and \(A_0\) are also given, the motion of \(A\) is completely determined. To consider only the more general case here, let \(O\) lie outside \(h\). Draw through \(A_0\) the lines \(x\) and \(y\) parallel to \(h\) and \(OH_0\). Then \(A\) moves in the plane \(xy\), since \(OH\), which is \(\equiv\) to the velocity of \(A\), lies in the parallel plane determined by \(OH_0\) and \(h\). Now imagine \(A\) projected onto \(x\) and \(y\) along parallels to \(y\) and \(x\), and call these projections \(B\) and \(C\). The velocities of \(B\) and \(C\equiv\) the velocity \(OH\) of \(A\) projected onto \(x\) and \(y\), and hence \(\equiv H_0H\) and \(OH_0\). Since \(H_0H\) changes in proportion to time, if we reckon time \(t\) from \(T_0\) and take \(T_0T_1\) as the unit of time, then \(H_0H\), the velocity of \(B\), equals \(H_0H_1\cdot t\). And since this velocity becomes zero for \(t=0\), when \(B\) coincides with \(A_0\), we have (\Go{en-1-s13}{§ 13})
\[\EqKey{en-eq-258-1}A_0B=\frac{1}{2}H_0H_1\cdot t^{2}. \tag{1}\]

\Figs{\OneFig{MB4_057.16}{16}}
The velocity of \(C\) is constant, \(\equiv OH_0\), and since \(C\) also coincides with \(A_0\) at \(t=0\), we have
\[\EqKey{en-eq-260-2}A_0C=OH_0\cdot t. \tag{2}\]

These two equations determine the motions of \(B\) and \(C\), and with them the motion of \(A\). Eliminating \(t\) from them gives
\[A_0C^{2}=2\frac{OH_0^{2}}{H_0H_1}\cdot A_0B, \tag{3}\]
\NFolio{MB4}{58}the equation relating the coordinates \(A_0B\) and \(A_0C\) of the curve described by \(A\).

\emph{Thus a body acted on by a constant accelerating force \(\equiv H_0H_1\), for example the force of gravity, and whose initial velocity, \(\equiv OH_0\), is not parallel to the force, moves in a \Sp{parabola}. Its axis is parallel to the direction of the force, and its tangent at the starting point of the motion is in the direction of the initial velocity. Taking the starting point as vertex, the parameter}
\[=\frac{2OH_0^{2}}{H_0H_1}.\]

\Sp{Additions}. \emph{a}) Since the starting point of time can be chosen arbitrarily, it is clear what happens if we choose any other point on the curve described by \(A\) for \(A_0\), draw through it a line \(x\) parallel to \(h\) and a line \(y\) tangent to the curve there, and decompose the motion of \(A\) along these lines \(x\) and \(y\) into the motions of \(B\) and \(C\). In this new system too, the segment \(A_0B\) will be proportional to the square of the time elapsed since the body passed through \(A_0\), and the segment \(A_0C\) proportional to the time itself. Thus, as before, the abscissa \(A_0B\) will be proportional to the square of the ordinate \(A_0C\), a familiar property of the parabola that is thus demonstrated very simply.

\emph{b}) Draw a tangent to the parabola at \(A\), intersecting \(A_0B\) at \(D\) and \(A_0C\) at \(E\). Since the velocity at \(A\equiv OH\), \(DA\) is parallel to \(OH\) and so the sides of the triangles \(ABD\) and \(OH_0H\) are parallel to one another. We therefore have the proportion
\[DB:BA=H_0H:OH_0=H_0H_1\cdot t:OH_0,\]
or by \Go{en-eq-258-1}{(1)} and \Go{en-eq-260-2}{(2)}
\[DB:BA=2A_0B:A_0C=2A_0B:BA,\]
hence
\[DB=2A_0B,\]
which is likewise a familiar property of the parabola. It also follows that just as \(DB\) is bisected at \(A_0\), so \(DA\) is bisected at \(E\) and \(A_0C\) at \(E\).

\emph{c}) The velocities at \(A_0\) and \(A\) are in the ratio
\[OH_0:OH=BA:DA=A_0E:DE=A_0E:EA,\]
that is, the ratio of the portions of the tangents drawn at \(A_0\) and \(A\) between these points and the intersection of the two tangents.

\emph{d}) If \(A_1\), \(B_1\), \(C_1\), \(E_1\) denote the locations of \(A\), \(B\), \(C\), \(E\) for \(t=1\), then by equation \Go{en-eq-260-2}{(2)} we have \NFolio{MB4}{59}\[A_0C_1=OH_0,\text{ hence }A_0E_1=E_1C_1=\frac{1}{2}OH_0\]
and, by the similarity of triangles \(E_1C_1A_1\) and \(OH_0H_1\),
\[E_1A_1=\frac{1}{2}OH_1.\]
If then on the line \(h\) (\Go{en-fig-MB4_059.17}{Fig. 17}) we make
\[H_0H_1=H_1H_2=H_2H_3=\ldots,\]
where \(H_0\), \(H_1\), \(H_2\), \(\ldots\) are the locations of \(H\) for \(t=0\), \(1\), \(2\), \(\ldots\), and we draw the tangents through \(A_0\), \(A_1\), \(A_2\), \(\ldots\), the corresponding locations of \(A\), so that the first and second meet at \(E_1\), the second and third at \(E_2\), the third and fourth at \(E_3\), etc., we have
\[A_0E_1\equiv\frac{1}{2}OH_0,\quad E_1A_1\equiv\frac{1}{2}OH_1,\]
and similarly
\[A_1E_2\equiv\frac{1}{2}OH_1,\quad E_2A_2\equiv\frac{1}{2}OH_2,\]
and so on. Hence
\[E_1E_2\equiv OH_1,\text{ and likewise }E_2E_3\equiv OH_2,\text{ etc.},\]
which yields the following proposition.

\emph{If \(H_0\), \(H_1\), \(H_2\), \(\ldots\)} (\Go{en-fig-MB4_059.17}{Fig. 17}) \emph{are a sequence of points at equal intervals along a straight line \(h\), and \(O\) is a point outside that line, then laying the segments \(OH_0\), \(OH_1\), \(OH_2\), \(\ldots\) end to end in order, parallel to themselves, and thus making}
\[\begin{gathered} E_0E_1\equiv OH_0, \\ E_1E_2\equiv OH_1, \\ E_2E_3\equiv OH_2, \\ \ldots \end{gathered},\]
\emph{we find that at their midpoints \(A_0\), \(A_1\), \(A_2\), \(\ldots\) they touch a parabola whose axis is parallel to \(h\). A body that describes this parabola under the action of a constant force parallel to \(h\) traverses its portions \(A_0A_1\), \(A_1A_2\), \(\ldots\) in equal intervals. If we take one such interval as the unit of time, the segments \(E_0E_1\), \(E_1E_2\), \(\ldots\) represent the velocities at \(A_0\), \(A_1\), \(\ldots\) and \(H_0H_1\) represents the accelerating force.}

\Figs{\OneFig{MB4_059.17}{17}}
\ShortRule
\NFolio{MB4}{60}\Head{\HeadMark{1-h270}{Third Chapter. Theory of Epicyclic Motion}Third Chapter.\NL Theory of Epicyclic Motion.}
\SecKey{1-s28}§ 28. \Sp{Problem}. Let a body \(A\) move uniformly in a circle centered at a fixed point \(O\) (\Go{en-fig-MB4_060.18}{Fig. 18}). At the same time let a second body \(A_1\) move uniformly in a circle in the plane of this circle, with \(A\) as center, likewise a third body \(A_2\) around the second, a fourth \(A_3\) around the third, and so on. Let the radii
\[\begin{aligned} OA&=a, \\ AA_1&=a_1, \\ A_1A_2&=a_2,\quad\text{etc.} \end{aligned}\]
of these circles be given, as well as the constant angular velocities \(n\), \(n_1\), \(n_2\), \(\ldots\) of the bodies \(A\), \(A_1\), \(A_2\), \(\ldots\) in their circular motions, and also the angles \(\alpha\), \(\alpha_1\), \(\alpha_2\), \(\ldots\) that the radii \(OA\), \(AA_1\), \(A_1A_2\), \(\ldots\) make at a certain instant \(T\) with a fixed line \(OR\) drawn in the plane through \(O\). In a system of rectangular axes with \(OR\) as its \(x\)-axis, find the coordinates (\(x\), \(y\)), (\(x_1\), \(y_1\)), \(\ldots\) of the bodies \(A\), \(A_1\), \(\ldots\) at the end of an interval \(t\) elapsed since \(T\).

\Figs{\OneFig{MB4_060.18}{18}}
\Sp{Solution}. Assume that all angles in the plane are reckoned in the same sense, say from right to left, and that accordingly each of the angular velocities \(n\), \(n_1\), \(\ldots\) is taken to be positive or negative according as the circular motion it belongs to goes to the left or to the right about the center of the circle. Then the angles made by \(OA\), \(AA_1\), \(A_1A_2\), \(\ldots\) with \(OR\), which were \(\alpha\), \(\alpha_1\), \(\alpha_2\), \(\ldots\) at time \(T\), are equal to
\[\alpha+nt,\quad\alpha_1+n_1t,\quad\alpha_2+n_2t,\quad\ldots\]
at the end of time \(t\). For brevity set these last angles equal to \(\lambda\), \(\lambda_1\), \(\lambda_2\), \(\ldots\).

Now let \(B\), \(B_1\), \(B_2\), \(\ldots\) be the projections of the locations of \(A\), \(A_1\), \(A_2\), \(\ldots\) at time \(t\) onto \(OR\), or the \(x\)-axis, and let \(C\), \(C_1\), \(C_2\), \(\ldots\) be the projections of the same locations onto the \(y\)-axis. Let the latter's positive direction be chosen to make an angle of \(90^{\circ}\), rather than \(270^{\circ}\), with \NFolio{MB4}{61}the \(x\)-axis. Then evidently
\[\begin{aligned} OB&=a\cos\lambda, & BB_1&=a_1\cos\lambda_1, & B_1B_2&=a_2\cos\lambda_2, & &\ldots \\ OC&=a\sin\lambda, & CC_1&=a_1\sin\lambda_1, & C_1C_2&=a_2\sin\lambda_2, & &\ldots \end{aligned}.\]

This at once gives us the coordinates sought for \(A\), \(A_1\), \(A_2\), \(\ldots\). For, taking due account of the signs of the trigonometric functions, we have
\[\begin{gathered} \begin{aligned} x&=OB=a\cos\lambda, \\ y&=OC=a\sin\lambda; \\ x_1&=OB_1=OB+BB_1=a\cos\lambda+a_1\cos\lambda_1, \\ y_1&=OC_1=OC+CC_1=a\sin\lambda+a_1\sin\lambda_1; \\ x_2&=OB_2=OB_1+B_1B_2=a\cos\lambda+a_1\cos\lambda_1+a_2\cos\lambda_2, \\ y_2&=OC_2=OC_1+C_1C_2=a\sin\lambda+a_1\sin\lambda_1+a_2\sin\lambda_2; \end{aligned} \\ \text{u. s. w., u. s. w.} \end{gathered}.\]

\Sp{Additions}. \emph{a}) The formulas found also represent the motion of the bodies, since, after we substitute the values of \(\lambda\), \(\lambda_1\), \(\lambda_2\), \(\ldots\) expressed in terms of \(t\), we can use the formulas to calculate the locations of the bodies at every instant.

Eliminating \(t\) from the formulas for the two coordinates of a body gives the equation of the orbit described by the body. Thus eliminating \(t\) from the equations
\[x=a\cos(\alpha+nt)\text{ and }y=a\sin(\alpha+nt)\]
leads to the equation
\[xx+yy=aa,\]
which, as it should, belongs to the circle described by \(A\) around \(O\).

We get another equally simple example by assuming that the body \(A_1\) moves around \(A\) with angular velocity equal and opposite to that with which \(A\) moves around \(O\), so that \(n_1=-n\). Since in such a motion the angle \(OAA_1\) successively takes all possible values, let us suppose for simplicity that at \(t=0\), \(OA\) and \(AA_1\) have the same direction, namely that of the fixed line \(OR\). This gives \(\alpha=\alpha_1=0\), hence \(\lambda=nt\), \(\lambda_1=-nt\), and
\[\begin{aligned} x_1&=a\cos nt+a_1\cos nt, \\ y_1&=a\sin nt-a_1\sin nt. \end{aligned}\]

Eliminating \(t\) from this gives
\[\frac{x_1^{2}}{(a+a_1)^{2}}+\frac{y_1^{2}}{(a-a_1)^{2}}=1.\]

\NFolio{MB4}{62}\emph{Under this assumption, then, \(A_1\) describes an \Sp{ellipse} with center \(O\), semimajor axis equal to \(a+a_1\), and semiminor axis equal to \(a-a_1\).}

\emph{b}) The circles added to the one described by \(A\), in which the subsequent bodies \(A_1\), \(A_2\), \(\ldots\) move, each with the preceding body as center, are called \Sp{epicycles}, and accordingly the absolute orbits of these bodies are called \Sp{epicycloids}. The more circular motions we compose into such an epicyclic motion, the more independent constants there are, and the freer we are to prescribe the motion of the body describing the last circle if we are free to choose these quantities at will. Indeed, it can also be shown that we can represent in this way any motion whatsoever, or at least any portion of it taking place within a finite interval, as closely as we please.

\SecKey{1-s29}§ 29. \Sp{Problem}. \emph{Determine the accelerating forces that produce the epicyclic motions of the bodies \(A_1\), \(A_2\), \(\ldots\).}

\Sp{Solution}. The force acting on the body \(A\) in its circular motion about \(O\) equals \(n^{2}a\) and has the direction \(AO\) (\Go{en-1-s22}{§ 22}). Similarly, a force equal to \(n_1^{2}a_1\) would act on the body \(A_1\) in the direction \(A_1A\) on account of its relative motion around \(A\), if \(A\) were at rest. But the absolute motion of \(A_1\) is composed of the absolute motion of \(A\) and the motion of \(A_1\) relative to \(A\) (\Go{en-1-s5}{§ 5}, \emph{b}), and is therefore produced (\Go{en-1-s24}{§ 24}) by the combined action of a force \(n^{2}a\) parallel to \(AO\) and the force \(n_1^{2}a_1\) directed along \(A_1A\). In the same way, the absolute motion of \(A_2\) is produced by these two forces acting on \(A_1\), transferred parallel to themselves to the third body \(A_2\), together with the force \(n_2^{2}a_2\) directed toward \(A_1\) that is needed for the relative motion of \(A_2\) around \(A_1\), and so on.

Now substitute for each of these forces the two obtained by decomposing it along directions parallel to the \(x\)-axis and the \(y\)-axis. In this way all the forces acting on one of the bodies reduce to two parallel to the two axes, since we can replace all the forces acting along the same axis by a single one equal to their sum.

But at time \(t\) the angles of \(OA\), \(AA_1\), \(\ldots\) with the \(x\)-axis equal \(\lambda\), \(\lambda_1\), \(\ldots\). Thus the angles of the opposite \NFolio{MB4}{63}directions \(AO\), \(A_1A\), \(\ldots\) with that same axis equal \(\lambda+180^{\circ}\), \(\lambda_1+180^{\circ}\), etc. If we therefore decompose the forces \(n^{2}a\), \(n_1^{2}a_1\), \(\ldots\), which at time \(t\) have these latter directions, along the \(x\)-axis and the \(y\)-axis, we get
\[n^{2}a\cos(\lambda+180^{\circ})\text{ and }n^{2}a\sin(\lambda+180^{\circ}),\]
that is,
\[\begin{aligned} -n^{2}a\cos\lambda&\text{ and }-n^{2}a\sin\lambda; \\ -n_1^{2}a_1\cos\lambda_1&\text{ and }-n_1^{2}a_1\sin\lambda_1;\quad\text{etc.} \end{aligned}.\]
If we now set the forces sought that act at time \(t\) on the bodies \(A\), \(A_1\), \(A_2\), \(\ldots\) in the directions of the two axes equal to \(X\) and \(Y\), \(X_1\) and \(Y_1\), \(X_2\) and \(Y_2\), etc., respectively, we get
\[\begin{gathered} \begin{aligned} X&=-n^{2}a\cos\lambda, \\ Y&=-n^{2}a\sin\lambda; \\ X_1&=-n^{2}a\cos\lambda-n_1^{2}a_1\cos\lambda_1, \\ Y_1&=-n^{2}a\sin\lambda-n_1^{2}a_1\sin\lambda_1; \\ X_2&=-n^{2}a\cos\lambda-n_1^{2}a_1\cos\lambda_1-n_2^{2}a_2\cos\lambda_2, \\ Y_2&=-n^{2}a\sin\lambda-n_1^{2}a_1\sin\lambda_1-n_2^{2}a_2\sin\lambda_2; \end{aligned} \\ \text{u. s. w., u. s. w.} \end{gathered}.\]

\SecKey{1-s30}§ 30. The results of the two preceding sections may be summarized as follows.

If a body \(M\) moves in a plane so that with respect to two axes intersecting at right angles its coordinates are
\[\begin{aligned} x&=a\cos\lambda+a_1\cos\lambda_1+a_2\cos\lambda_2+\ldots, \\ y&=a\sin\lambda+a_1\sin\lambda_1+a_2\sin\lambda_2+\ldots \end{aligned},\]
where \(a\), \(a_1\), \(a_2\), \(\ldots\) denote segments of constant length and \(\lambda\), \(\lambda_1\), \(\lambda_2\), \(\ldots\) angles changing in proportion to time, then the force accelerating it is composed of the two forces
\[\begin{aligned} X&=-n^{2}a\cos\lambda-n_1^{2}a_1\cos\lambda_1-n_2^{2}a_2\cos\lambda_2-\ldots, \\ Y&=-n^{2}a\sin\lambda-n_1^{2}a_1\sin\lambda_1-n_2^{2}a_2\sin\lambda_2-\ldots \end{aligned}\]
parallel to the \(x\)-axis and \(y\)-axis, where \(n\), \(n_1\), \(n_2\), \(\ldots\) are the rates at which the angles \(\lambda\), \(\lambda_1\), \(\lambda_2\), \(\ldots\) change.

A very simple way to arrive at this result is to notice that the motion of the body is composed of the two motions represented by the formulas for \(x\) and \(y\), which take place along the \(x\)-axis and the \(y\)-axis. The motion along either axis is itself composed of the motions expressed \NFolio{MB4}{64}by the individual terms \(a\cos\lambda\), \(\ldots\) and \(a\sin\lambda\), \(\ldots\), and by \Go{en-1-s21}{§ 21}, 2) the forces that produce these motions are respectively
\[=-nna\cos\lambda,\quad\ldots\text{ and }=-nna\sin\lambda,\quad\ldots.\]

\SecKey{1-s31}§ 31. In view of the astronomical applications soon to follow, we will specify the location of the body \(M\) moving in a plane by polar coordinates instead of the rectangular ones used before, namely by its distance \(r=OM\) from the fixed point \(O\) and by the angle \(l=ROM\) that the segment giving this distance makes with the fixed line \(OR\) from which the angles \(\alpha\), \(\alpha_1\), \(\ldots\), \(\lambda\), \(\lambda_1\), \(\ldots\) were reckoned. This gives
\[x=r\cos l\text{ and }y=r\sin l.\]
Similarly, if in place of the forces \(X\) and \(Y\) we introduce the force composed of them, set it equal to \(P\), and set the angle its direction makes with \(OR\) equal to \(\varphi\), we get
\[X=P\cos\varphi\text{ and }Y=P\sin\varphi.\]
The formulas for the motion and the force producing it thus become
\[\EqKey{en-eq-289-1}r\cos l=a\cos\lambda+a_1\cos\lambda_1+\ldots \tag{1}\]
\[\EqKey{en-eq-289-2}r\sin l=a\sin\lambda+a_1\sin\lambda_1+\ldots \tag{2}\]
\[\EqKey{en-eq-289-3}P\cos\varphi=-n^{2}a\cos\lambda-n_1^{2}a_1\cos\lambda_1-\ldots \tag{3}\]
\[\EqKey{en-eq-289-4}P\sin\varphi=-n^{2}a\sin\lambda-n_1^{2}a_1\sin\lambda_1-\ldots.. \tag{4}\]

Let us apply these formulas to the example given in \Go{en-1-s28}{§ 28}, \emph{a}) of an elliptic motion composed of two opposite circular motions. Since \(n_1=-n\) and \(a_2\), \(a_3\), \(\ldots=0\), we get
\[\begin{aligned} P\cos\varphi&=-n^{2}(a\cos\lambda+a_1\cos\lambda_1)=-n^{2}r\cos l, \\ P\sin\varphi&=-n^{2}(a\sin\lambda+a_1\sin\lambda_1)=-n^{2}r\sin l, \end{aligned}\]
and hence
\[\varphi=l\text{ and }P=-n^{2}r.\]
That is, the force is directed toward the center \(O\) of the ellipse and proportional to the body's distance from it.

\SecKey{1-s32}§ 32. To put equations \Go{en-eq-289-1}{(1)} through \Go{en-eq-289-4}{(4)} in a form even more convenient for later use, add \Go{en-eq-289-1}{(1)} and \Go{en-eq-289-2}{(2)} after first multiplying \Go{en-eq-289-1}{(1)} by \(\cos l\) and \Go{en-eq-289-2}{(2)} by \(\sin l\). Then subtract \Go{en-eq-289-1}{(1)} from \Go{en-eq-289-2}{(2)} after multiplying \Go{en-eq-289-1}{(1)} by \(\sin l\) and \Go{en-eq-289-2}{(2)} by \(\cos l\). This gives, in place of \Go{en-eq-289-1}{(1)} and \Go{en-eq-289-2}{(2)}, the equations \NFolio{MB4}{65}\[\EqKey{en-eq-291-a}r=a\cos(\lambda-l)+a_1\cos(\lambda_1-l)+\ldots \tag{\(a\)}\]
\[\EqKey{en-eq-291-b}0=a\sin(\lambda-l)+a_1\sin(\lambda_1-l)+\ldots.. \tag{\(b\)}\]

Treating equations \Go{en-eq-289-3}{(3)} and \Go{en-eq-289-4}{(4)} in just the same way gives in their place
\[\EqKey{en-eq-292-c}T=-n^{2}a\cos(\lambda-l)-n_1^{2}a_1\cos(\lambda_1-l)-\ldots \tag{\(c\)}\]
\[\EqKey{en-eq-292-d}V=-n^{2}a\sin(\lambda-l)-n_1^{2}a_1\sin(\lambda_1-l)-\ldots, \tag{\(d\)}\]
where \(T\) and \(V\) stand for \(P\cos(\varphi-l)\) and \(P\sin(\varphi-l)\). Since \(\varphi-l\) is evidently the angle that the force \(P\) makes with the radius \(r\), \(T\) and \(V\) are the projections of \(P\) onto \(r\) and onto a line in the plane of the motion making an angle of \(90^{\circ}\) with \(r\). Equivalently, they are the two forces obtained by decomposing \(P\) in those two directions.

Equations \Go{en-eq-291-a}{(\(a\))} through \Go{en-eq-292-d}{(\(d\))} can also be derived very simply from \Go{en-eq-289-1}{(1)} through \Go{en-eq-289-4}{(4)} by letting the \(x\)-axis, which can be drawn arbitrarily through \(O\) and previously coincided with the fixed line \(OR\), now make an angle equal to \(l\) with it. For the angles that \(r\), \(a\), \(a_1\), \(\ldots\) and the direction of \(P\) make with the \(x\)-axis are thereby all reduced by \(l\), so that \(l\), \(\lambda\), \(\lambda_1\), \(\ldots\), \(\varphi\) become \(0\), \(\lambda-l\), \(\lambda_1-l\), \(\ldots\), \(\varphi-l\), and equations \Go{en-eq-289-1}{(1)} through \Go{en-eq-289-4}{(4)} turn into \Go{en-eq-291-a}{(\(a\))} through \Go{en-eq-292-d}{(\(d\))}.

\SecKey{1-s33}§ 33. The celestial motions we will deal with are all very nearly circular and very nearly uniform. Now the epicyclic motion of the body \(M\) considered so far will be of this kind if, compared with one of the radii \(a\), \(a_1\), \(a_2\), \(\ldots\), say \(a\), all the rest are very small, and hence \(\frac{a_1}{a}\), \(\frac{a_2}{a}\), \(\ldots\) are very small fractions. For then the body \(M\) can never get far from the point \(A\), which describes a circle about \(O\) at distance \(a\) with constant angular velocity \(n\). It can get at most \(a_1+a_2+\ldots\) away, so the coordinates \(r\) and \(l\) of the body \(M\) can never differ much from the coordinates \(a\) and \(\lambda\) of the point \(A\).

For our immediate needs we can and will take these fractions to be so small that their squares and higher powers, as well as their products with one another, can be left entirely out of account. Denote the fractions in order by \(f_1\), \(f_2\), \(\ldots\), so that \(a_1=af_1\), \(a_2=af_2\), \(\ldots\). Using these to eliminate \(a_1\), \(a_2\), \(\ldots\) first from the equations \Go{en-eq-291-a}{(\(a\))} and \Go{en-eq-291-b}{(\(b\))} for the motion of the body gives \NFolio{MB4}{66}\[\begin{aligned} r&=a\cos(\lambda-l)+af_1\cos(\lambda_1-l)+af_2\cos(\lambda_2-l)+\ldots, \\ 0&=\sin(\lambda-l)+f_1\sin(\lambda_1-l)+f_2\sin(\lambda_2-l)+\ldots. \end{aligned}\]

By the second of these equations, \(\sin(\lambda-l)\) is a fraction as small as \(f_1\), \(f_2\), \(\ldots\). So, neglecting \(\sin(\lambda-l)^{2}\), \(\sin(\lambda-l)^{3}\), \(\ldots\), we can simply substitute \(\lambda-l\) and \(1\) for \(\sin(\lambda-l)\) and \(\cos(\lambda-l)\), respectively. And since we must also be allowed to drop the products of \(\lambda-l\) with \(f_1\), \(f_2\), \(\ldots\), by taking into account the equation
\[\begin{aligned} f_1\sin(\lambda_1-l)&=f_1\sin[\lambda_1-\lambda+(\lambda-l)] \\ &=f_1\sin(\lambda_1-\lambda)\cos(\lambda-l)+f_1\cos(\lambda_1-\lambda)\sin(\lambda-l), \end{aligned}\]
we may put \(f_1\sin(\lambda_1-\lambda)\) in place of \(f_1\sin(\lambda_1-l)\) and in the same way write \(\lambda\) everywhere in place of \(l\) in the remaining products \(f_1\cos(\lambda_1-l)\), \(f_2\sin(\lambda_2-l)\), etc. We thus get
\[\EqKey{en-eq-296-aP}r=a+af_1\cos(\lambda_1-\lambda)+af_2\cos(\lambda_2-\lambda)+\ldots \tag{\(a'\)}\]
\[\EqKey{en-eq-296-bP}l=\lambda+f_1\sin(\lambda_1-\lambda)+f_2\sin(\lambda_2-\lambda)+\ldots, \tag{\(b'\)}\]
two equations giving the body's polar coordinates \(r\) and \(l\) expressed directly in terms of the constants \(a\), \(f_1\), \(f_2\), \(\ldots\) and the angles \(\lambda\), \(\lambda_1\), \(\lambda_2\), \(\ldots\), which increase in proportion to time.

In the same way as \Go{en-eq-291-a}{(\(a\))} and \Go{en-eq-291-b}{(\(b\))}, the formulas \Go{en-eq-292-c}{(\(c\))} and \Go{en-eq-292-d}{(\(d\))} for the accelerating force reduce to
\[T=-n^{2}a-n_1^{2}af_1\cos(\lambda_1-\lambda)-n_2^{2}af_2\cos(\lambda_2-\lambda)-\ldots \tag{\(c'\)}\]
\[V=-n^{2}a(\lambda-l)-n_1^{2}af_1\sin(\lambda_1-\lambda)-\ldots,\]
or, substituting for the difference \(\lambda-l\) its value from \Go{en-eq-296-bP}{(\(b'\))}, to
\[\EqKey{en-eq-297-dP}V=-(n_1^{2}-n^{2})af_1\sin(\lambda_1-\lambda)-(n_2^{2}-n^{2})af_2\sin(\lambda_2-\lambda)-\ldots. \tag{\(d'\)}\]

To express these formulas a little more simply, set the angle differences
\[\lambda_1-\lambda=\lambda',\quad\lambda_2-\lambda=\lambda'',\quad\text{etc.}\]
The new angles \(\lambda'\), \(\lambda''\), \(\ldots\) likewise change in proportion to time, at the rates \(n_1-n\), \(n_2-n\), etc., which we put equal to \(n'\), \(n''\), \(\ldots\). Introducing these new angles and their rates of change turns \Go{en-eq-296-aP}{(\(a'\))} \(\ldots\) \Go{en-eq-297-dP}{(\(d'\))} into
\[\EqKey{en-eq-298-aPP}r=a+af_1\cos\lambda'+af_2\cos\lambda''+\ldots \tag{\(a''\)}\]
\[l=\lambda+f_1\sin\lambda'+f_2\sin\lambda''+\ldots \tag{\(b''\)}\]
\[T=-n^{2}a-(n+n')^{2}af_1\cos\lambda'-(n+n'')^{2}af_2\cos\lambda''-\ldots \tag{\(c''\)}\]
\[\EqKey{en-eq-298-dPP}V=-(2nn'+n'^{2})af_1\sin\lambda'-(2nn''+n''^{2})af_2\sin\lambda''-\ldots.. \tag{\(d''\)}\]

\SecKey{1-s34}\NFolio{MB4}{67}§ 34. We can put the formulas \Go{en-eq-298-aPP}{(\(a''\))} \(\ldots\) \Go{en-eq-298-dPP}{(\(d''\))} just obtained into a somewhat more general form as follows. Set
\[\lambda''=-\lambda',\quad\text{and hence also }n''=-n'.\]
This gives
\[\begin{aligned} r&=a+a(f_1+f_2)\cos\lambda'+\ldots, \\ l&=\lambda+(f_1-f_2)\sin\lambda'+\ldots, \\ T&=-n^{2}a-[(n+n')^{2}f_1+(n-n')^{2}f_2]a\cos\lambda'-\ldots, \\ V&=-[(2nn'+n'^{2})f_1+(2nn'-n'^{2})f_2]a\sin\lambda'-\ldots. \end{aligned}\]
Therefore, if we also set
\[f_1+f_2=f'\text{ and }f_1-f_2=g',\]
we get
\[\left\{\begin{aligned} r&=a+af'\cos\lambda'+\ldots, \\ l&=\lambda+g'\sin\lambda'+\ldots, \end{aligned}\right. \tag{\(A\)}\]
\[\left\{\begin{aligned} T&=-n^{2}a-[(n^{2}+n'^{2})f'+2nn'g']a\cos\lambda'-\ldots, \\ V&=-[2nn'f'+n'^{2}g']a\sin\lambda'-\ldots. \end{aligned}\right. \tag{\(B\)}\]

In the same way we can combine the subsequent terms in the series \Go{en-eq-298-aPP}{(\(a''\))} through \Go{en-eq-298-dPP}{(\(d''\))} in pairs. We thus reach the result that a nearly circular and nearly uniform motion given by the polar coordinates
\[\begin{aligned} r&=a+af'\cos\lambda'+af''\cos\lambda''+\ldots, \\ l&=\lambda+g'\sin\lambda'+g''\sin\lambda''+\ldots \end{aligned}\]
is produced by a force which, when decomposed in the direction of \(r\) and perpendicular to it in the sense of the motion, gives precisely the forces
\[\begin{aligned} T&=-n^{2}a-F'a\cos\lambda'-F''a\cos\lambda''-\ldots, \\ V&=-G'a\sin\lambda'-G''a\sin\lambda''-\ldots \end{aligned}\]
through the first powers of the small fractions \(f'\), \(g'\), \(f''\), \(g''\), \(\ldots\). Here \(F''\) and \(G''\) depend on \(f''\), \(g''\), \(n\) and \(n''\) (the rate at which the angle \(\lambda''\) changes) just as \(F'\) and \(G'\) depend, by formulas (\(B\)), on \(f'\), \(g'\), \(n\) and \(n'\), and so on.

\Sp{Addition}. The leading terms \(a\) and \(\lambda\) in the series for \(r\) and \(l\) express a uniform circular motion. Of these first terms, which are also by far the most considerable, \(a\) remains constant and \(\lambda\) increases in proportion to time, while the terms added to both series decrease and increase periodically over time. In particular, the terms after \(a\) represent the departure from the circular shape and those after \(\lambda\) represent the nonuniformity of the motion. \NFolio{MB4}{68}Thus, owing to the term \(af'\cos\lambda'\), the body can depart from the circle by a distance up to \(=af'\) on either side, and, seen from \(O\), owing to the term \(g'\sin\lambda'\), it appears now ahead of and now behind the point it would occupy with uniform motion in its orbit, by up to an angle \(=g'\). The two kinds of departure are related in such a way that when one is at its greatest, the other is at its least, and conversely. Thus by virtue of the terms \(af'\cos\lambda'\) and \(g'\sin\lambda'\) the body moves around the so-called \Sp{mean} position determined by \(a\) and \(\lambda\) alone in a small \Sp{ellipse} with two principal axes. One, equal to \(2af'\), lies along the radius \(a\) in its position at that instant, and the other, equal to \(2ag'\), is perpendicular to it. The time in which this ellipse is described, or the \Sp{period} of the \Sp{inequality} brought about by those terms, is \(2\pi:n'\). A second inequality of the same kind, represented by the next terms \(af''\cos\lambda''\) and \(g''\sin\lambda''\), is combined with this one, a third with that one, and so on.

On the series for \(T\) and \(V\), we may note that for \(f'\), \(g'\), \(\ldots=0\), that is, in uniform circular motion, \(T\) and \(V\) reduce to \(-n^{2}a\) and \(0\) and so, as they should, express a constant force directed toward the center of the circle. And if \(f'\), \(g'\), \(\ldots\) are nonzero, a corresponding pair of terms is added to the series for \(T\) and \(V\) for every pair of corresponding terms in the series for \(r\) and \(l\). This changes that constant force a little in both direction and strength, in periods of the same duration as in the periodically nonuniform motion.

\SecKey{1-s35}§ 35. By \Go{en-1-s14}{§ 14}, I) and II), the rates of change of
\[\cos\lambda',\quad\sin\lambda',\quad\cos\lambda'',\quad\ldots\]
are respectively
\[-n'\sin\lambda',\quad n'\cos\lambda',\quad -n''\sin\lambda'',\quad\ldots.\]
So by equations \Go{en-eq-154-1}{(1)} and \Go{en-eq-154-1S}{(1*)} in \Go{en-1-s11}{§ 11} the rates at which the polar coordinates
\[r=a+af'\cos\lambda'+\ldots\text{ and }l=\lambda+g'\sin\lambda'+\ldots\]
change are
\[\left\{\begin{aligned} r'&=-a[n'f'\sin\lambda'+n''f''\sin\lambda''+\ldots] \\ l'&=n+n'g'\cos\lambda'+n''g''\cos\lambda''+\ldots \end{aligned}\right.. \tag{\(C\)}\]

\NFolio{MB4}{69}We also quite often consider the rate at which the area swept out by the radius \(r\) changes. To determine this rate, which we will set equal to \(\frac{1}{2}c\), in full generality rather than only for a nearly circular and nearly uniform motion, let \(AB\) (\Go{en-fig-MB4_069.19}{Fig. 19}) be the path traversed by the body in the element of time following \(t\). Since in that same interval the area swept out by \(r=OA\) increases by the triangle \(OAB\), the areal velocity, if \(m\) elements of time make up the unit of time, is
\[\frac{1}{2}c=m\cdot OAB,\]
just as \(m\) times the angle \(AOB\) expresses the angular velocity \(l'\).

\Figs{\OneFig{MB4_069.19}{19}}
Draw arcs of circles about \(O\) with radii \(OA\) and \(OB\), cutting \(OB\) and \(OA\) at \(C\) and \(D\). Then \(AC\) equals the angle \(AOB\) multiplied by \(OA\), or \(r\), so
\[m\cdot AC=rl'.\]
But because \(AOB\) is infinitely small, the quadrilateral \(ACBD\) may be treated as a rectilinear rectangle, and consequently for the triangle we have
\[OAB=\frac{1}{2}OA\cdot DB=\frac{1}{2}r\cdot AC.\]
Hence \(m\cdot OAB=\frac{1}{2}r\cdot m\cdot AC\), that is,
\[c=rrl'.\]

Finally, the velocity with which the body moves in the path itself, which we will call \(u\), is equal to
\[m\cdot AB=\sqrt{m^{2}\cdot CB^{2}+m^{2}\cdot AC^{2}}.\]
But
\[m\cdot CB=m(OB-OA)=r',\]
equal to the rate at which \(r\) changes, and
\[m\cdot AC=rl'.\]
Consequently
\[u=\sqrt{r'^{2}+r^{2}l'^{2}}.\]

\SecKey{1-s36}§ 36. In what follows, when deriving the forces \(T\) and \(V\) from the series given for \(r\) and \(l\), we will sometimes also need to take into account the squares of the small fractions \(f'\), \(g'\), \(f''\), \(g''\), \(\ldots\) and their products with one another. In such cases, where the formulas (\(B\)) given in \Go{en-1-s34}{§ 34} do not suffice, the \NFolio{MB4}{70}simplest procedure is to first derive the rates of change \(r'\) and \(l'\) from the series for \(r\) and \(l\), and then the rates of change \(r''\) and \(l''\) from \(r'\) and \(l'\) in turn. For the forces \(T\) and \(V\) depend on these rates in a very simple way, whatever the motion of the body may be.

To find this dependence we return to the exact formulas in \Go{en-1-s32}{§ 32}
\[\EqKey{en-eq-309-a}r=a\cos(\lambda-l)+a_1\cos(\lambda_1-l)+\ldots \tag{\(a\)}\]
\[\EqKey{en-eq-309-b}0=a\sin(\lambda-l)+a_1\sin(\lambda_1-l)+\ldots \tag{\(b\)}\]
\[\EqKey{en-eq-309-c}T=-n^{2}a\cos(\lambda-l)-n_1^{2}a_1\cos(\lambda_1-l)-\ldots \tag{\(c\)}\]
\[\EqKey{en-eq-309-d}V=-n^{2}a\sin(\lambda-l)-n_1^{2}a_1\sin(\lambda_1-l)-\ldots. \tag{\(d\)}\]
Since \(n\) is the rate of change of \(\lambda\), \(l'\) that of \(l\), and hence \(n-l'\) that of \(\lambda-l\), it follows (\Go{en-1-s14}{§ 14}, Addition) that
\[-(n-l')\sin(\lambda-l)\text{ is that of }\cos(\lambda-l),\quad\text{etc.}\]
The equation between the rates of change of the variables in \Go{en-eq-309-a}{(\(a\))} derived from it is therefore
\[r'=-(n-l')a\sin(\lambda-l)-(n_1-l')a_1\sin(\lambda_1-l)-\ldots,\]
which by \Go{en-eq-309-b}{(\(b\))} reduces to
\[\EqKey{en-eq-309-e}r'=-na\sin(\lambda-l)-n_1a_1\sin(\lambda_1-l)-\ldots. \tag{\(e\)}\]
Similarly, from \Go{en-eq-309-b}{(\(b\))} we get
\[0=(n-l')a\cos(\lambda-l)+(n_1-l')a_1\cos(\lambda_1-l)+\ldots,\]
that is,
\[\EqKey{en-eq-309-f}rl'=na\cos(\lambda-l)+n_1a_1\cos(\lambda_1-l)+\ldots, \tag{\(f\)}\]
by \Go{en-eq-309-a}{(\(a\))}. Proceeding in the same way with \Go{en-eq-309-e}{(\(e\))} and \Go{en-eq-309-f}{(\(f\))} gives, by \Go{en-eq-309-c}{(\(c\))} and \Go{en-eq-309-f}{(\(f\))},
\[\begin{aligned} r''&=-n(n-l')a\cos(\lambda-l)-n_1(n_1-l')a_1\cos(\lambda_1-l)-\ldots \\ &=T+rl'^{2}, \end{aligned}\]
and likewise by \Go{en-eq-309-d}{(\(d\))} and \Go{en-eq-309-e}{(\(e\))},
\[\begin{aligned} (rl')'&=-n(n-l')a\sin(\lambda-l)-n_1(n_1-l')a_1\sin(\lambda_1-l)-\ldots \\ &=V-r'l'. \end{aligned} \tag{\(\alpha\)}\]

From this, and since \((rl')'\), or the rate of change of \(rl'\),
\[=r'l'+rl''\quad\text{(§. 11, 2*)},\]
we finally have
\[T=r''-rl'^{2}\text{ and }V=2r'l'+rl'' \tag{\(D\)}\]
as the expressions sought for \(T\) and \(V\). Although derived only from the theory of compound circular motion, \NFolio{MB4}{71}these formulas will hold in general, since any motion in a plane may be regarded as composed of uniform circular motions (\Go{en-1-s28}{§ 28}, \emph{b}).

\SecKey{1-s37}§ 37. \Sp{Additions}. \emph{a}) There is a very simple relation between the force \(V\) perpendicular to the radius \(r\) and the rate of change \(\frac{1}{2}c'\) of the areal velocity \(\frac{1}{2}c\). For by \Go{en-1-s35}{§ 35} we have
\[c=r\cdot rl',\]
but the rate of change of \(r\cdot rl'\) equals
\[r(rl')'+r'\cdot rl'=rV\quad\text{(§ 36, eq. \(\alpha\)),}\]
so
\[c'=rV.\]

It follows further that if \(c'=0\), so that the areal velocity \(\frac{1}{2}c\) remains constant, then also \(V=0\), and thus the force \(P\) reduces to \(T\) alone, and conversely. To put it more clearly, we have the following.

\emph{If a body \(M\) moves in a plane so that the radius \(OM\) sweeps out areas proportional to time, then the force acts along the radius. Conversely, if the direction of the force acting on \(M\) always passes through the same fixed point \(O\), then (\(M\) moves in a plane and) the radius \(OM\) sweeps out equal areas in equal times.}

Thus in the elliptic motion composed of two circular motions (\Go{en-1-s28}{§ 28}, \emph{a}), for example, the areal velocity relative to the center of the ellipse must be constant, since the force is always directed toward that point (\Go{en-1-s31}{§ 31}). This motion therefore takes place according to the same law as the one considered in \Go{en-1-s24}{§ 24}, 2), just as the force in both motions acts according to one and the same law.

\emph{b}) The relation \(c'=rV\) and the remarkable consequence drawn from it can also easily be shown by construction. Let \(AB\) and \(BC\) (\Go{en-fig-MB4_072.20*}{Fig. 20}) be the paths described by the body in two successive equal elements of time, \(m\) of which make up the unit of time. Complete the parallelogram \(ABCD\). Then the force driving the body at \(B\) \(\equiv mm\cdot BD\), and if we drop the perpendicular \(DE\) from \(D\) onto \(OB\), we have
\[T\equiv mm\cdot BE\text{ and }V\equiv mm\cdot ED.\]
\NFolio{MB4}{72}Further, the areal velocity is
\[\frac{1}{2}c=m\cdot OAB,\]
and the rate \(\frac{1}{2}c'\) at which it changes equals
\[m(m\cdot OBC-m\cdot OAB).\]

Now if \(BO\) intersects \(AD\) at \(F\), and a parallel to \(BO\) through \(C\) intersects it at \(G\), then
\[DG=AF.\]
So for the triangles we have
\[\begin{aligned} OBC&=OBG \\ &=OBD+ODG+DBG, \\ OAB&=OAF+ABF \\ &=ODG+DBG, \end{aligned}\]
hence
\[OBC-OAB=OBD\FnM{en23}\]\FnT{en23}{If several triangles lie in a plane and are expressed by writing the letters designating their vertices next to one another, and the area of each, such as \(OAB\), is taken as positive or negative according as the direction from the second vertex \(A\) to the third \(B\), viewed from the vertex \(O\) written first in the expression, appears to go, say, to the left or to the right, then the equation above holds whatever the position of the point \(O\) relative to the parallelogram \(ABCD\), and can if desired also be written as
\[OBC+OBA=OBD.\]
\NPar In this form it expresses the remarkable proposition that \emph{if three triangles in a plane share a vertex \(O\) and have as their opposite sides two adjoining sides \(BC\) and \(BA\) of a parallelogram and the diagonal \(BD\) through their common vertex, then the sum of the first two triangles equals the third.} \NPar See the author's \emph{Lehrbuch der Statik}\Qm{3}, \GoV{III}{en-1.1-s34}{§ 34} [\GoV{III}{en-f-MB3-51}{Ges. Werke, vol. III, p. 51}].}\Qt{3}{``Textbook of Statics''} and thus
\[\frac{1}{2}c'=mm\cdot OBD=\frac{1}{2}mm\cdot ED\cdot OB=\frac{1}{2}Vr,\]
as was to be proved.

\Figs{\OneFig{MB4_072.20*}{20*}}
\Figs{\OneFig{MB4_072.20}{20}}
If the areal velocity stays unchanged, so that
\[OAB=OBC,\]
then \(OBD=0\), and the point \(D\), and hence the \NFolio{MB4}{73}direction of the force, lies on the radius. This is even clearer if we make
\[BH=AB\]
on the extension of \(AB\) (\Go{en-fig-MB4_072.20*}{Fig. 20}*), which gives
\[OAB=OBH.\]
Then \(HC\) is parallel to the direction of the force at \(B\) (\Go{en-1-s19}{§ 19}), and with constant areal velocity we have
\[OBC=OAB,\]
hence equality with \(OBH\) as well, so \(HC\) is parallel to \(BO\).

\emph{c}) There are several other ways to show that the general expressions found for \(T\) and \(V\) are correct. The following proof, which for brevity I will only sketch, rests on a geometric consideration and seems to me worth giving because it shows at the same time the meaning of the individual terms of \(T\) and \(V\).

Let \(O\), \(A\), \(B\), \(C\) (\Go{en-fig-MB4_073.21}{Fig. 21}) have the same meaning as before. Lay off \(OA\) along \(OB\) and \(OC\) from \(O\) to \(D\) and \(E\), and starting from an arbitrary point \(F\), make
\[FG\equiv DB\text{ and }FH\equiv EC.\]
The motion \(ABC\) is thus decomposed into two, \(ADE\) and \(FGH\), of which the first takes place in a circle about \(O\) and the second is normal to the first. Let \(N\) and \(M\) be the normal force and the tangential force in the motion \(ADE\), and \(N_1\) and \(M_1\) the corresponding forces in the motion \(FGH\). Then it is these four forces that also produce the motion \(ABC\) composed of \(ADE\) and \(FGH\), and in fact we will have
\[T=N+M_1\text{ and }V=M+N_1.\]
But
\[N=-rl'^{2},\quad M_1=r'',\quad M=rl'',\quad N_1=2r'l'.\]

\Figs{\OneFig{MB4_073.21}{21}}
It is easy to see from \Go{en-1-s23}{§ 23} that the first three of these four equations are correct. The fourth rests on the easily proved proposition that in any motion the normal force equals the velocity of the body multiplied by the angular velocity of the tangent drawn to the path through the body. But in the motion \(FGH\) the velocity equals
\[m\cdot FG=m\cdot DB=r',\]
\NFolio{MB4}{74}and the angular velocity of the tangent equals
\[m\cdot FG^{\wedge}GH=2m\cdot BOC=2l',\]
for to an infinitely close approximation we have
\[OC-OB=OB-OA,\]
hence
\[EC=2DB,\quad\text{i.e. }FH=2FG,\]
and so
\[FG^{\wedge}GH=KGH=2F=2BOC.\]

\SecKey{1-s38}§ 38. So far in this chapter we have considered only motions that take place in one and the same plane. To conclude, let us also try to determine the force driving a body that moves in any way in space. Let the previous coordinates \(x\) and \(y\) or \(r\) and \(l\) now denote the coordinates of the body projected onto a fixed plane. Let its distance from the plane at time \(t\), by analogy with the preceding coordinate expressions, be
\[z=h'\sin\beta'+h''\sin\beta''+h'''\sin\beta'''+\ldots,\]
where \(h'\), \(h''\), \(h'''\), \(\ldots\) denote segments of constant length and \(\beta'\), \(\beta''\), \(\beta'''\), \(\ldots\) angles changing in proportion to time. We have thus decomposed the motion of the body into two, one in the fixed plane and the other along a straight line intersecting the plane at right angles. By \Go{en-1-s24}{§ 24} the accelerating force will consequently be composed of two forces parallel and equal to the forces \(X\) and \(Y\) or \(T\) and \(V\) that produce the motion in the plane, and a force perpendicular to the plane that produces the rectilinear motion expressed by \(z\). All that remains, therefore, is to determine this last force, which we will call \(W\). Set the rates at which the angles \(\beta'\), \(\beta''\), \(\ldots\) change equal to \(p'\), \(p''\), \(\ldots\), respectively. Then by the remark at the end of \Go{en-1-s30}{§ 30} we find
\[W=-p'^{2}h'\sin\beta'-p''^{2}h''\sin\beta''-\ldots..\]

\Needspace{13\baselineskip}
\NFolio{MB4}{75}\Head{\HeadMark{1-h325}{Second Section}Second Section.}
\ShortRule
\Head{\HeadMark{1-h327}{On the Forces That Produce the Motions of the Heavenly Bodies}On the Forces That Produce the Motions of the Heavenly Bodies.}
\NFolio{MB4}{77}\Head{\HeadMark{1-h328}{First Chapter. On the Elliptic Motion of the Planets}First Chapter.\NL On the Elliptic Motion of the Planets.}
\SecKey{1-s39}§ 39. In the preceding section we acquainted ourselves with the fundamentals of dynamics as far as seemed necessary for the moment. We now pass to the main subject of our investigations, the application of these principles to the motion of the heavenly bodies. The laws these motions follow, if we leave the small anomalies that occur in them out of account for now, are very simple and everywhere the same. This suggests that the forces active in these motions will also follow a very simple law that holds everywhere in the same way. The purpose of the present section is to develop this law and its immediate consequences.

To this end let us first consider the motions of the planets around the Sun. From observations and calculations based on them, KEPLER (born 1571, died 1630) found

1) \Sp{that each planet describes an ellipse with the Sun at one of its foci},

2) \Sp{that each planet moves along the ellipse in such a way that the line drawn from the Sun to it sweeps out areas proportional to time, and}

3) \Sp{that the squares of the periods of revolution of any two planets are in the same ratio as the cubes of their mean distances from the Sun}.

These three laws, which are the foundation of all physical astronomy, are named after their discoverer and called \Sp{Kepler's laws}.

\NFolio{MB4}{78}\Sp{Remark}. The Sun and the planets are very nearly spherical, and what has just been said about the relative motion of these spheres refers, strictly speaking, to the motion of their centers. Their diameters, however, are so small compared with the distances between them that on the scale of these distances the spheres can almost be considered physical points. For example, the diameter of the Sun is \(10\) times as large as that of the largest planet, Jupiter, yet is only about a \(42\)nd of its distance from Mercury, the planet nearest to it. It is less than a \(2000\)th of the distance from the Sun to the planet Uranus\Fn{The planet Neptune, discovered only in 1846, is more than \(3200\) solar diameters from the Sun. Editor's note.}.

\SecKey{1-s40}§ 40. The two foci \(F\) and \(S\) (\Go{en-fig-MB4_078.22}{Fig. 22}) of an ellipse are, as is well known, points on its major axis \(AP\), on opposite sides of and equally distant from the center \(M\). The distance from either focus to either endpoint of the minor axis \(CD\) is the semimajor axis, so for example
\[SC=MP.\]
They have the remarkable property that the sum of their distances from any point of the ellipse always equals the major axis, as follows at a glance from the given definition for the four endpoints of the two axes.

\Figs{\OneFig{MB4_078.22}{22}}
\Figs{\OneFig{MB4_078.22*}{22*}}
The fraction of the semimajor axis represented by the distance from either focus to the center is called the \Sp{eccentricity}. If we denote it by \(e\) and the semimajor axis by \(a\), then
\[MS=ae,\]
and the semiminor axis is
\[\begin{aligned} MC=\sqrt{SC^{2}-MS^{2}}=\sqrt{a^{2}-a^{2}e^{2}}&=a\sqrt{1-e^{2}} \\ &=a(1-\frac{1}{2}e^{2}-\frac{1}{8}e^{4}-\ldots), \end{aligned}\]
so the difference between the two axes, that is, between the greatest and the least diameter of the ellipse,
\[=a(e^{2}+\frac{1}{4}e^{4}+\ldots).\]

All ellipses for which the eccentricity \(e\) has the same value are similar, so \(e\) determines the shape of the ellipse. \NFolio{MB4}{79}The closer \(e\) is to \(1\), the more elongated the ellipse, and the smaller \(e\) is, the more nearly it approaches a circle, which it becomes when \(e=0\).

\SecKey{1-s41}§ 41. Let the ellipse in the figure represent the orbit of a planet, with the Sun at the focus \(S\). Of the two endpoints of the major axis, the point \(P\) nearer to \(S\) is also the point of the orbit at which the planet comes nearest the Sun. It is therefore called the \Sp{perihelion}, or the \Sp{nearest point to the Sun}. When the planet is at the other endpoint \(A\), it is farthest from the Sun, so the point \(A\) is called the \Sp{aphelion}, or the \Sp{farthest point from the Sun}. The two points are also called the \Sp{apsides}, and the line \(AP\), when we consider its position alone and leave its length out of account, is called the \Sp{line of apsides}.

The least distance of the planet from the Sun is accordingly
\[SP=MP-MS=a(1-e),\]
the greatest is
\[SA=MA+SM=a(1+e),\]
and hence the mean distance \(=a=\) the semimajor axis. By \Go{en-1-s40}{§ 40} the planet is at this mean distance when it passes through either endpoint of the minor axis.

\SecKey{1-s42}§ 42. The orbits of the planets have such small eccentricities that at first sight most of them appear to be circles. Of the orbits of the older planets, those of Mercury and Mars have the greatest eccentricities, namely \(\frac{1}{5}\) and \(\frac{1}{11}\). After these comes the orbit of Saturn, with the next greatest eccentricity \(=\frac{1}{18}\). Then come the eccentricities of the orbits of Jupiter (and the nearly equal eccentricity of Uranus), the Earth, and Venus, \(=\frac{1}{21}\), \(\frac{1}{60}\), and \(\frac{1}{146}\). They are on average greater for the so-called minor planets or asteroids, discovered only in this century\Fn{Their eccentricities go as high as \(0,4\), whereas Neptune's eccentricity is only \(\frac{1}{118}\). Editor's note.}.

Given how small the eccentricities \(e\) are, it will suffice as a first approximation to planetary motion to take into account only the first power of \(e\) and to neglect the second and higher powers. We will therefore begin by leaving aside the difference between the greatest and the least diameter of an elliptic orbit, \(=ae^{2}+\ldots\) (\Go{en-1-s40}{§ 40}), and \NFolio{MB4}{80}treat the orbit accordingly as a circle with \(MA\) or \(MC\), equal to \(a\), as radius, and \(M\) as center. The Sun \(S\) is at a distance \(ae\) from that center, small in comparison with \(a\). As before, the line \(MS\) will meet the orbit at its nearest and farthest points from the Sun, \(P\) and \(A\).

\SecKey{1-s43}§ 43. Let the planet be at an arbitrary point \(L\) of its orbit. The line \(SL\) drawn from the Sun to the planet is called the \Sp{radius vector}. The angle \(PSL\) through which the line \(SP\) drawn from the Sun to perihelion must be turned in the sense of the planet's motion (to the left in the figure) until it coincides with the radius vector is called the planet's \Sp{true anomaly}. These two quantities are the planet's polar coordinates with respect to the Sun as origin and the line of apsides as baseline. Leaving out the second and higher powers of \(e\) (\Go{en-1-s42}{§ 42}), we will now try to determine them from the time \(t\) elapsed since the planet last passed through perihelion.

Set the radius vector \(SL=r\), the true anomaly \(PSL=v\), and the angle \(SLM=i\), and drop the perpendicular \(MN\) from \(M\) onto \(SL\). Then in the triangle \(MNS\) we have
\[MS=ae,\quad MSN=v,\]
hence
\[NM=ae\sin v,\quad NS=ae\cos v.\]

But in the triangle \(MNL\), where \(ML=MP=a\), we have
\[NM=a\sin i,\quad NL=a\cos i\]
and hence
\[\sin i=e\sin v\text{ and }a\cos i=ae\cos v+r.\]

By the first of these equations, \(\sin i\), like \(e\), is a very small number whose second and higher powers may be neglected. For this reason, if here as in what follows we take as the unit for angles the angle (\(=57^{\circ}296\), \Go{en-1-s14}{§ 14}) measured by an arc equal to the radius, we can also write in place of these two equations
\[i=e\sin v\text{ and }a=ae\cos v+r,\]
that is,
\[r=a(1-e\cos v).\]

In the time \(t\) the radius vector sweeps out the area \(SPL\), and in the period of revolution, which we will call \(U\), it sweeps out the entire area of the orbit, that is, the area of a circle described with radius \(=a\), \NFolio{MB4}{81}\(=\pi aa\). By Kepler's second law we must therefore have the proportion
\[\text{area }SPL:\pi aa=t:U.\]

But the angle is
\[PML=v-i=v-e\sin v,\]
hence the area is
\[MPL=\frac{1}{2}aa(v-e\sin v).\]
Further,
\[MSL=\frac{1}{2}NM\cdot SL=\frac{1}{2}ae\sin v\cdot a(1-e\cos v)=\frac{1}{2}aae\sin v,\]
and the area is therefore
\[SPL=MPL-MSL=\frac{1}{2}aa(v-2e\sin v).\]
This turns the proportion above into
\[v-2e\sin v:2\pi=t:U.\]

Thus if we also set \(2\pi:U=n\), so that \(n\) denotes the planet's \Sp{mean motion}, that is, the angular velocity the radius vector would have if it turned \Sp{uniformly} around the Sun once in time \(U\), we get
\[v-2e\sin v=nt.\]
From the angle \(v\) we can thus find the time \(t\) in which it was described. But to calculate the angle from the time, as was asked, we have conversely
\[v=nt+2e\sin v=nt+2e\sin(nt+2e\sin v),\]
that is,
\[\EqKey{en-eq-351-1}v=nt+2e\sin nt.\tag{1}\]

Similarly we find, expressed in terms of \(t\),
\[r=a[1-e\cos(nt+2e\sin v)],\]
that is,
\[\EqKey{en-eq-352-2}r=a(1-e\cos nt).\tag{2}\]

Here \(nt\) is the angle the radius vector describes with mean motion during time \(t\). When, as here, time is reckoned from passage through perihelion, this angle is called the \Sp{mean anomaly}, and the location determined by it the \Sp{mean position} of the planet.

The difference between the mean and true anomalies, or the difference between the mean and true positions, that is, the angle
\[v-nt=2e\sin nt,\]
is called the \Sp{equation of the center}. Its greatest value is \(\pm 2e\) and occurs at \(nt=90^{\circ}\) and \(=270^{\circ}\), that is, at the two points halfway \NFolio{MB4}{82}between perihelion and aphelion. At perihelion and aphelion themselves, however, the true position coincides with the mean position and the equation of the center is zero.

\Sp{Additions}. \emph{a}) Since we may neglect \(e^{2},\ldots\), we can also set
\[i=e\sin(v-i),\quad\text{that is, the angle }MLS=e\sin SML.\]
Similarly, if we also draw \(FL\), we have
\[MLF=e\sin FML;\quad\text{hence }FLM=MLS=i\]
and
\[\begin{aligned}PFL=v-FLS=v-2i&=v-2e\sin v\\=nt&=\text{the mean anomaly.}\end{aligned}.\]
The angle \(PFL\) therefore increases in proportion to time, that is,

\emph{The motion, viewed from the focus that does not contain the Sun, appears uniform, at least very nearly so.}

A line \(\Lambda S\) drawn from \(S\) parallel to \(FL\) is therefore directed toward the mean position, and the angle \(\Lambda SL=FLS\) equals the equation of the center.

\emph{b}) For the planet to appear to move uniformly when viewed from \(F\), its true velocity must decrease and increase in the same proportion as it approaches \(F\) and recedes from \(F\). It is therefore greatest at perihelion and least at aphelion, and its greatest value is to its least as \(FP\) is to \(FA\), that is, as \(1+e\) is to \(1-e\).

\Sp{Remark}. Equations \Go{en-eq-352-2}{(2)} and \Go{en-eq-351-1}{(1)} can also be given the forms
\[\begin{aligned}r&=a+\frac{3}{2}ae\cos(180^{\circ}-\lambda)+\frac{1}{2}ae\cos(2\lambda-\lambda),\\v&=\lambda+\frac{3}{2}e\sin(180^{\circ}-\lambda)+\frac{1}{2}e\sin(2\lambda-\lambda),\end{aligned}\]
where \(\lambda=nt\). Comparing these forms with the equations for \(r\) and \(l\) in \Go{en-1-s33}{§ 33} \Go{en-eq-296-aP}{(\(a'\))} and \Go{en-eq-296-bP}{(\(b'\))}, we see that the motion of \(L\) around \(S\) can be represented epicyclically as follows. In \Go{en-fig-MB4_078.22}{Fig. 22}*, let \(Q\) revolve around \(S\), \(O\) around \(Q\), and \(L\) around \(O\), at the distances
\[SQ=a,\quad QO=\frac{3}{2}ae\]
and
\[OL=\frac{1}{2}ae,\]
in such a way that at time \(t\) the angles these segments make with \(SP\) equal \(nt\), \(180^{\circ}\), and \(2nt\), respectively. Or, equivalently, lay off a segment
\[SR(\equiv QO)=\frac{3}{2}SM\]
extending beyond \(M\). Let a point \(O\) describe a circle around \(R\) at the mean distance \(a\) and with mean \NFolio{MB4}{83}motion \(n\), and let the planet \(L\) describe a circle about \(O\) at a distance equal to \(\frac{1}{3}SR\) and with twice the mean motion. Do this so that when \(RO\) has the same direction as \(RP\), \(OL\) also has the same direction as \(RP\).

\Figs{\OneFig{MB4_082.22}{22}}
\Figs{\OneFig{MB4_082.22_*}{22.*}}
This is exactly the same construction by which \Sp{Copernicus} has the planets move around the Sun. \emph{Copern. de revolut. orbium coelest.}\Qm{4}\Qt{4}{``Copernicus, On the Revolutions of the Heavenly Spheres''} lib. V. cap. 4.\Fn{Let me add here, as an afterthought, that the hypothesis of \Sp{Copernicus} explained above becomes a little simpler if we interchange the two circular motions he used. Let \(S\) (\Go{en-fig-MB4_078.22}{Fig. 22}) be the Sun and \(M\) the center of the orbit as well as the midpoint of \(FS\). Let a point \(G\) describe uniformly, in half the period of revolution of the planet \(L\) and in the same direction as \(L\), the circle whose diameter is \(FM\), and let \(G\) pass through \(M\) when \(L\) is at perihelion or aphelion. Then \(L\) itself describes a circle uniformly about \(G\) as center, whose radius equals the mean distance of \(L\) from \(S\). \NPar In this construction the force driving the planet is composed of the two forces that produce the circular motions of \(G\) and \(L\). If we actually carry out this composition, whether by applying formulas (\(A\)) and (\(B\)) in \Go{en-1-s34}{§ 34} or by a geometric method, we will find that the force, very nearly at least, is directed toward \(S\) and is inversely proportional to the square of \(SL\). [In the original this afterthought is given in a note to p. VI of the preface. Ed.]} The construction given in the preceding addition, in which \(L\) moves around \(M\) at a distance equal to \(a\) so that the motion appears uniform when viewed from \(F\), is due to \Sp{Ptolemy}, except that he takes the Earth to be at rest at \(S\) instead of the Sun. \emph{Almagest.} lib. IX. cap. 5. Both astronomers therefore represented the motion in question accurately through the first power of the eccentricity.

\SecKey{1-s44}§ 44. The sidereal period of the Earth around the Sun is \(365\cdot256\) days of mean time. If such a day is taken as the unit of time and, as usual, the Earth's mean distance from the Sun as the unit of length, then by Kepler's third law, when we compare the Earth with another planet whose mean daily motion, expressed in parts of the radius, is \(n\), whose period is therefore \(2\cdot \frac{3\cdot14159}{n}\) days, and whose mean distance from the Sun is \(a\), we have the proportion
\[(365\cdot256)^{2}:\left(2\cdot \frac{3\cdot14159}{n}\right)^{2}=1:a^{3}.\]

If we therefore set
\[2\cdot \frac{3\cdot14159}{365\cdot256}=0\cdot017202=k,\]
we get
\[a^{3}n^{2}=k^{2},\]
\NFolio{MB4}{84}which lets us find either of the two quantities \(a\) and \(n\) from the other for any planet.

\SecKey{1-s45}§ 45. For the baseline of the polar coordinates we will now take, in place of the line of apsides used for this purpose in \Go{en-1-s43}{§ 43}, any other straight line \(SB\) drawn through the Sun \(S\) in the plane of the orbit. Let the angle that the straight line drawn from \(S\) to any point in the plane of the orbit makes with this new baseline be called the \Sp{longitude} of the point, and let it be reckoned, as before, in the sense of the planet's motion. Thus \(BSP\) is the \Sp{longitude of perihelion}, \(BSL\) is the longitude of the planet's true position, or its \Sp{true longitude}, and if \(\Lambda\) denotes the mean position, \(BS\Lambda\) is the planet's \Sp{mean longitude}. If we set these three longitudes equal to \(\omega\), \(l\) and \(\lambda\), respectively, we have
\[\begin{aligned}l&=BSP+PSL=\omega+\text{ the true anomaly,}\\\lambda&=BSP+PS\Lambda=\omega+\text{ the mean anomaly.}\end{aligned}.\]

The mean longitude therefore increases, just like the mean anomaly, in proportion to time, by an angle equal to \(n\) in each unit of time.

If we further reckon the time \(t\) from any other instant, called the \Sp{epoch}, instead of from the planet's passage through perihelion, and set the \Sp{mean longitude at the epoch} equal to \(\varepsilon\), then by what we have just observed, the mean longitude at time \(t\) is
\[\lambda=\varepsilon+nt,\]
so the mean anomaly is \(\varepsilon+nt-\omega\) and hence the true anomaly is (\Go{en-1-s43}{§ 43})
\[v=\varepsilon+nt-\omega+2e\sin(\varepsilon+nt-\omega).\]

This gives the expressions for the coordinates
\[\begin{aligned}r&=a[1-e\cos(\varepsilon+nt-\omega)],\\l&=\omega+v=\varepsilon+nt+2e\sin(\varepsilon+nt-\omega),\end{aligned}\]
formulas that refer the motions of all the planets to a common starting point in time and, provided the motions take place in one and the same plane, to a common baseline. The constants that must therefore be given separately for each planet are \(a\), \(\varepsilon\), \(e\) and \(\omega\), since the constant \(n\) is determined by \(a\) in the way described in \Go{en-1-s44}{§ 44}.

\SecKey{1-s46}§ 46. Since each planet moves in a plane that also contains the Sun, the planes of any two planetary orbits, if they do not coincide, will intersect in a \NFolio{MB4}{85}straight line passing through the Sun. Observations show that the angles at which they intersect, or the mutual \Sp{inclinations} of the orbital planes, amount to only a few degrees. Among the older planets, the orbits of Mercury and Venus have the greatest inclinations to the plane of the Earth's orbit, namely \(7^{\circ}0\) and \(3^{\circ}4\). For Mars, Jupiter and Saturn they are \(1^{\circ}9\), \(1^{\circ}3\) and \(2^{\circ}5\), and for Uranus only \(0^{\circ}8\)\Fn{[For Neptune \(1^{\circ}8\).]}. With the minor planets, on the other hand, the inclinations to the Earth's orbit, like the eccentricities, are considerably greater than for the others. They amount, for example, to \(10^{\circ}6\), \(34^{\circ}6\), \(13^{\circ}0\) and \(7^{\circ}1\) for Ceres, Pallas, Juno and Vesta, respectively.

Besides the fact that their motions are all nearly circular and take place in planes inclined only slightly to one another, the planets also have this in common. They all revolve around the Sun in one and the same direction, a direction that appears to go from right to left when viewed from the north side of the orbital planes.

\SecKey{1-s47}§ 47. To take account of the different planes in which the various planets move around the Sun, we will refer all these motions to one and the same reference plane drawn arbitrarily through the Sun and to one and the same baseline drawn arbitrarily from the Sun in this plane. The position of a planet will then be determined if, in addition to the length of the radius vector, we are given the angle it makes with the reference plane, or equivalently with its projection onto the reference plane, and the angle that this projection makes with the baseline. This last angle is called the \Sp{longitude} of the planet \Sp{in the reference plane}. It is counted in the sense of the planet's motion, just as the \Sp{longitude in the orbit} was in \Go{en-1-s45}{§ 45}. The angle that the radius vector makes with the reference plane is called the \Sp{latitude} of the planet. It is \Sp{north} or \Sp{south} according as the planet lies north or south of the reference plane.

To calculate the longitude in the reference plane and the latitude of the planet at a given time \(t\), we must first of all be given the position of its orbital plane relative to the reference plane, hence the angle or \Sp{inclination} of the former plane to the latter, and the position of the \Sp{line of nodes}, that is, the intersection of the two planes. The two points at which a planet's orbit is cut by the reference plane are called the \Sp{nodes} of the orbit. The planet crosses from the \NFolio{MB4}{86}south side of the orbit to the north side at the \Sp{ascending} node, and the other node is the \Sp{descending} one. Both nodes, with the Sun between them, lie on the intersection of the orbital plane and the reference plane. This intersection is therefore called the line of nodes, and its position in the reference plane is determined by the longitude of either node, the two longitudes differing by \(180^{\circ}\).

To make this easier to picture, imagine a sphere of arbitrary radius drawn with the Sun as center. Let \(BC\) and \(B'L\) (\Go{en-fig-MB4_086.23}{Fig. 23}) be the two great circles in which the reference plane and the orbital plane cut this sphere. The two points where these circles intersect are the same as those where the line of nodes meets the sphere. They are thus the nodes projected onto the sphere from the Sun, or the spherical positions of the nodes. Let \(K\) be the spherical position of the ascending node. If the baseline drawn from the Sun in the reference plane meets the sphere at point \(B\) of the circle \(BC\), then the arc \(BK\) represents the longitude of the ascending node. The inclination of the orbit, meanwhile, is the angle \(CKL\).

\Figs{\OneFig{MB4_086.23}{23}}
Finally, let the point \(L\) on the circle \(KL\) be the spherical position of the planet. The spherical perpendicular \(LH\) drawn from \(L\) to the circle \(BC\) is its latitude, and the arc \(BH\) is its longitude in the reference plane. The longitudes in the orbit are reckoned from a point \(B'\) on the orbit, which lies just as far behind \(K\) as \(B\) does. The longitude of the node is therefore the same whether it is counted in the orbit or in the reference plane. The longitude of the planet in the orbit, meanwhile, is the arc
\[B'L=BK+KL.\FnM{en24}\]\par\nobreak \FnT{en24}{[Since the arc \(KL\) is also sometimes called the \Sp{argument of latitude}, the longitude in the orbit is the sum of the longitude of the node and the argument of latitude.]}

Now if, besides the four quantities \(a\) or \(n\), \(\varepsilon\), \(e\) and \(\omega\) (\Go{en-1-s45}{§ 45}), of which the longitudes \(\varepsilon\) and \(\omega\) are now reckoned from \(B'\), we are also given the \Sp{longitude of the ascending node}
\[BK=B'K=\vartheta\]
and the \Sp{inclination}
\[CKL=\iota,\]
\NFolio{MB4}{87}it is easy to see how to calculate the planet's longitude \(BH\) in the reference plane and its latitude \(HL\) for any time \(t\) reckoned from the epoch. First, the true longitude in the orbit is (\Go{en-1-s45}{§ 45})
\[B'L=l=\varepsilon+nt+2e\sin(\varepsilon+nt-\omega).\]

From this it follows that \(KL=l-\vartheta\), and from the formulas for the spherical triangle \(KHL\), which is right-angled at \(H\),
\[\begin{aligned}\operatorname{tang}KH&=\operatorname{tang}(l-\vartheta)\cos\iota,\\\sin HL&=\sin(l-\vartheta)\sin\iota,\end{aligned}\]
we find the arcs \(KH\) and \(HL\). If \(\iota<90^{\circ}\), then \(KH\) falls in the same quadrant as \(KL\), while \(HL\) is positive or negative, so that \(L\) lies north or south of \(BC\), according as \(l-\vartheta\) is less or greater than \(180^{\circ}\). We have thus found the longitude in the reference plane, \(BH=\vartheta+KH\), and the latitude \(HL\).

As for the radius vector, it is calculated as before from the formula
\[r=a[1-e\cos(\varepsilon+nt-\omega)],\]
and with this we have everything needed to determine the position of the planet in space. The six quantities needed to determine it, \emph{the mean distance \(a\)} and \emph{the mean longitude at the epoch \(\varepsilon\), the eccentricity \(e\)} and \emph{the longitude of perihelion \(\omega\), the inclination \(\iota\)} and \emph{the longitude of the ascending node \(\vartheta\)}, are called the six \Sp{elements} of planetary motion.

\SecKey{1-s48}§ 48. Since the mutual inclinations of the orbital planes amount to only a few degrees, we can always choose the reference plane so that the inclinations of the orbital planes to it are likewise very small. If we then allow ourselves to retain only the first power of the inclinations, just as we did before for the eccentricities, and so put \(\iota\) and \(1\) in place of \(\sin\iota\) and \(\cos\iota\), respectively, the formulas above give
\[\operatorname{tang}KH=\operatorname{tang}(l-\vartheta),\quad\text{so }KH=l-\vartheta,\]
and the longitude in the reference plane is
\[\begin{aligned}BH=\vartheta+KH=l&=\text{the longitude in the orbit}\\&=\varepsilon+nt+2e\sin(\varepsilon+nt-\omega).\end{aligned}\]

The latitude, meanwhile, becomes
\[HL=\iota\sin(l-\vartheta)=\iota\sin(\varepsilon+nt-\vartheta),\]
since the product \(\iota e\) can also be dropped.

\NFolio{MB4}{88}\Sp{Remark}. If the longitude in the reference plane is to be found from the longitude in the orbit, then because \(\iota\) is small, even in a more accurate calculation it will always suffice to go only as far as the second power of \(\iota\). --- Set the longitude \(BH\) in the reference plane equal to \(L\). Then
\[\operatorname{tang}(L-\vartheta)=\cos\iota\operatorname{tang}(l-\vartheta),\]
so
\[\begin{aligned}\operatorname{tang}(L-l)&=\frac{\operatorname{tang}(L-\vartheta)-\operatorname{tang}(l-\vartheta)}{1+\operatorname{tang}(L-\vartheta)\operatorname{tang}(l-\vartheta)}\\&=-\frac{(1-\cos\iota)\operatorname{tang}(l-\vartheta)}{1+\cos\iota\operatorname{tang}(l-\vartheta)^{2}},\end{aligned}\]
and hence, if we stop at the second power of \(\iota\),
\[\begin{aligned}L-l&=-\frac{2\sin\frac{1}{2}\iota^{2}\operatorname{tang}(l-\vartheta)}{1+\operatorname{tang}(l-\vartheta)^{2}}\\&=-\sin\frac{1}{2}\iota^{2}\sin 2(l-\vartheta).\end{aligned}\]
The right-hand side of the equation must still be divided by \(\sin 1''\) if \(L-l\) is to be expressed in seconds. In that case, therefore,
\[L=l-\frac{\sin\frac{1}{2}\iota^{2}\sin 2(l-\vartheta)}{\sin 1''}.\]

The term that must accordingly be added to \(l\) to turn \(l\) into \(L\) \Sp{is called the reduction to the reference plane}.

Thus, for example, the inclination of the Moon's orbit to the ecliptic is
\[\iota=5^{\circ}\,8'\,47''9.\]
With this value of \(\iota\) we find \(\frac{\sin\frac{1}{2}\iota^{2}}{\sin 1''}=415''8\), so the longitude of the Moon in the ecliptic is
\[L=l-6'\,55''8\sin 2(l-\vartheta),\]
where \(l\) denotes its longitude in its orbit and \(\vartheta\) the longitude of the ascending node of that orbit in the ecliptic.

\SecKey{1-s49}§ 49. Partly for the sake of some cases that come up later, where the formulas for elliptic motion that we have so far developed only \emph{approximately} do not suffice, and partly because the subject is important and engaging in its own right, we will give at the end of this chapter the principal formulas and propositions concerning \emph{exact elliptic motion}.

\Figs{\OneFig{MB4_088.22}{22}}
\Figs{\OneFig{MB4_088.22_*}{22.*}}
In the triangle \(FSL\) (\Go{en-fig-MB4_078.22}{Fig. 22}) we have
\[FL^{2}=FS^{2}+SL^{2}-2FS\cdot SL\cos FSL.\]
\NFolio{MB4}{89}But
\[FSL=180^{\circ}-v,\quad FS=2ae,\quad SL=r,\]
and by the property of the foci noted in \Go{en-1-s40}{§ 40},
\[FL=2a-r.\]
The preceding equation thus becomes
\[(2a-r)^{2}=4a^{2}e^{2}+r^{2}+4aer\cos v,\]
and on simplifying we get
\[\EqKey{en-eq-387-1S}a(1-e^{2})=r+er\cos v,\tag{1*}\]
or, if we set
\[\EqKey{en-eq-387-2}a(1-e^{2})=p,\tag{2}\]
we get
\[\EqKey{en-eq-387-1}\frac{p}{r}=1+e\cos v,\tag{1}\]
the polar equation of the ellipse when one focus is taken as the pole and the major axis as the baseline, provided that \(e<1\). For \(e=1\) it is the polar equation of the parabola, and for \(e>1\) that of the hyperbola. So in every case it is the polar equation of a conic section. The constant \(2p\) is called the \Sp{parameter} of the conic section. If we always take it to be positive, then by \Go{en-eq-387-2}{(2)} the constant \(a\) is positive for the ellipse, infinitely large for the parabola and negative for the hyperbola.

\SecKey{1-s50}§ 50. \Sp{Problem}. Given the true anomaly \(v=PSL\) (\Go{en-fig-MB4_089.24}{Fig. 24}), find the time \(t\) in which the planet describes it.

\Sp{Solution}. The ratio of \(t\) to the period \(U\) is the ratio of the portion \(SPL\) to the area of the whole ellipse. To calculate the latter ratio we use what is called the eccentric circle, a circle drawn in the plane of the ellipse on the major axis \(AP\) as diameter. Let the perpendicular \(LI\) dropped from \(L\) to \(AP\) meet the circle at \(K\). The angle \(PMK\) at the center \(M\) is called the \Sp{eccentric anomaly} and will be denoted by \(E\). Then
\[SI=MI-MS,\]
that is, \NFolio{MB4}{90}\[r\cos v=a\cos E-ae.\tag{3}\]

\Figs{\OneFig{MB4_089.24}{24}}
Substituting for \(r\cos v\) in this equation its value from the polar equation \Go{en-eq-387-1S}{(1*)} and simplifying gives
\[r=a-ae\cos E.\tag{4}\]

Adding these two equations in one case and subtracting one from the other in the other case gives
\[\begin{aligned}r(1+\cos v)&=a(1-e)(1+\cos E),\\r(1-\cos v)&=a(1+e)(1-\cos E).\end{aligned}\]

The last two equations give
\[\EqKey{en-eq-393-5}\operatorname{tang}\frac{1}{2}v=\sqrt{\frac{1+e}{1-e}}\operatorname{tang}\frac{1}{2}E\tag{5}\]
and
\[\EqKey{en-eq-393-6}r\sin v=a\sqrt{1-e^{2}}\sin E.\tag{6}\]
if we divide one by the other in the first case, multiply them together in the second, and then take the square root each time.

From \Go{en-eq-393-6}{(6)} follows the familiar proportionality between the ordinates of an ellipse and of a circle drawn on its major (or minor) axis. For by \Go{en-eq-393-6}{(6)} we have
\[r\sin v:a\sin E=\sqrt{1-e^{2}}:1,\]
that is, \(IL\) is to \(IK\) as the minor axis is to the major (\Go{en-1-s40}{§ 40}). So imagine turning the circle about \(AP\) until the orthogonal projection of its diameter perpendicular to \(AP\) onto the stationary plane of the ellipse coincides with the minor axis of the ellipse. Then \(L\) becomes the projection of \(K\), and every other point of the ellipse likewise becomes the projection of a point on the circle. Hence the whole area of the ellipse, which we will call \(G\), is the projection of the whole area \(=\pi a^{2}\) of the circle, just as the portion \(SPL\) of the former is the projection of the portion \(SPK\) of the latter. Now since any two portions of a plane are in the same ratio as their projections onto another plane, we have
\[U:t=G:SPL=\pi a^{2}:SPK.\]

But
\[\begin{aligned}SPK&=MPK-MSK=\frac{1}{2}MP\cdot PK-\frac{1}{2}MS\cdot IK\\&=\frac{1}{2}a\cdot aE-\frac{1}{2}ae\cdot a\sin E,\end{aligned}\]
so
\[U:t=2\pi:E-e\sin E,\]
or, since \(2\pi:U=n\),
\[\EqKey{en-eq-395-7}nt=E-e\sin E.\tag{7}\]

\NFolio{MB4}{91}From \(v\), or the true anomaly, we therefore find \(t\) by first calculating the eccentric anomaly \(E\) from \(v\) by \Go{en-eq-393-5}{(5)}, and then the mean anomaly \(nt\) (\Go{en-1-s43}{§ 43}) from \(E\) by \Go{en-eq-395-7}{(7)}. Dividing this by \(n\) gives the required \(t\).

\SecKey{1-s51}§ 51. \Sp{Additions}. \emph{a}) To find the true anomaly from \(t\) or from the mean anomaly proportional to it, we must go the other way, though the transcendental form of equation \Go{en-eq-395-7}{(7)} lets us calculate \(E\) from \(nt\) only indirectly [Kepler's problem]. We can instead express both \(v\) and \(r\) in terms of \(nt\) by means of series that proceed in powers of \(e\) and converge rapidly for the planets, where \(e\) is a small fraction. We have already seen the beginnings of these series (\Go{en-1-s43}{§ 43}, eqs. \Go{en-eq-351-1}{(1)} and \Go{en-eq-352-2}{(2)}). The exact formulas we now have must let us extend them as far as we like.

Without working out these expansions here, I will only point out that the polar equation of the ellipse alone lets us find the term depending on \(e^{2}\) and add it to the start of the series for \(r\). For from \Go{en-eq-387-1S}{(1*)} we have, accurately through the second power of \(e\),
\[\begin{aligned}r=\frac{a(1-e^{2})}{1+e\cos v}&=a(1-e^{2})(1-e\cos v+e^{2}\cos v^{2})\\&=a(1-e\cos v-e^{2}\sin v^{2}).\end{aligned}\]

But on setting the mean anomaly
\[nt=\alpha\text{ and }2\sin\alpha=x,\]
we had, accurately through the first power of \(e\) (\Go{en-1-s43}{§ 43}),
\[v=\alpha+ex.\]
Hence, accurately through the second power as before,
\[r=a[1-e\cos(\alpha+ex)-e^{2}\sin\alpha^{2}],\]
in which we must substitute for \(\cos(\alpha+ex)\) its value through the first power,
\[=\cos\alpha-ex\sin\alpha=\cos\alpha-2e\sin\alpha^{2}.\]
This gives
\[\begin{aligned}r&=a(1-e\cos\alpha+e^{2}\sin\alpha^{2})\\&=a(1+\frac{1}{2}e^{2}-e\cos\alpha-\frac{1}{2}e^{2}\cos 2\alpha).\FnM{en25}\end{aligned}\]\par\nobreak \FnT{en25}{In general \(r\) and \(v\) can be represented by series proceeding in the cosines and sines of multiples of \(\alpha\). To be accurate through the \(n\)th power of \(e\), they must include the cosine and sine of the \(n\)th multiple of \(\alpha\). --- Through the third power these series are
\[\begin{aligned}r&=a(1+\frac{1}{2}e^{2}-(e-\frac{3}{8}e^{3})\cos\alpha-\frac{1}{2}e^{2}\cos 2\alpha-\frac{3}{8}e^{3}\cos 3\alpha),\\v&=\alpha+(2e-\frac{1}{4}e^{3})\sin\alpha+\frac{5}{4}e^{2}\sin 2\alpha+\frac{13}{12}e^{3}\sin 3\alpha,\end{aligned}\]
[so that the value of the difference \(v-\alpha\) gives the equation of the center].}

\NFolio{MB4}{92}\emph{b}) With the plane of the eccentric circle inclined to the plane of the ellipse as we arranged it above, the constant ratio between any part of the former plane and its projection onto the latter
\[=IK:IL=1:\sqrt{1-e^{2}}=\sqrt{a}:\sqrt{p}\]
by \Go{en-eq-387-2}{(2)}. The area of the eccentric circle itself, or \(\pi a^{2}\), therefore stands in the same ratio to the area of the ellipse. The latter thus
\[=\pi a\sqrt{ap}.\]

\SecKey{1-s52}§ 52. Let us now try to determine the rates of change of the various quantities that vary in the motion of the planet.

The areal velocity \(\frac{1}{2}c\), or the area swept out by the radius vector in a unit of time, is constant by Kepler's second law and therefore equals the area of the ellipse divided by the period, so
\[=\frac{\pi a\sqrt{ap}}{U},\]
that is (\Go{en-1-s44}{§ 44}),
\[c=na^{\frac{3}{2}}\sqrt{p}=k\sqrt{p}.\tag{8}\]

By Kepler's third law, therefore, \emph{the areal velocity from one planetary orbit to another is proportional to the square root of the parameter.}

By \Go{en-1-s35}{§ 35} we have in general
\[c=rrv'.\]
Together with the value of \(c\) just found, this gives the rate of change of the true anomaly,
\[\EqKey{en-eq-404-9}v'=\frac{k\sqrt{p}}{rr}.\tag{9}\]

Further, since the rates of change of \(\frac{1}{r}\) and \(\cos v\) are, by \Go{en-1-s11}{§ 11} and \Go{en-1-s14}{§ 14}, Addition, respectively
\[=-\frac{r'}{rr}\text{ and }=-v'\sin v,\]
from equation \Go{en-eq-387-1}{(1)} relating \(r\) and \(v\) we get the equation relating the rates of change of \(r\) and \(v\), \NFolio{MB4}{93}\[\frac{pr'}{rr}=ev'\sin v.\]

Substituting the value of \(v'\) from \Go{en-eq-404-9}{(9)} in this equation gives the rate of change of the radius vector,
\[\EqKey{en-eq-406-10}r'=\frac{ke}{\sqrt{p}}\sin v.\tag{10}\]

With \Go{en-eq-404-9}{(9)} and \Go{en-eq-406-10}{(10)} we finally get the square of the velocity along the orbit (\Go{en-1-s35}{§ 35}),
\[u^{2}=r^{2}v'^{2}+r'^{2}=\frac{k^{2}}{pr^{2}}(p^{2}+e^{2}r^{2}\sin v^{2}).\]

But by \Go{en-eq-387-1}{(1)} we have
\[er\cos v=p-r,\]
so
\[\begin{aligned}p^{2}+e^{2}r^{2}\sin v^{2}&=p^{2}+e^{2}r^{2}-(p-r)^{2}=2pr-(1-e^{2})r^{2}\\&=pr\left(2-\frac{r}{a}\right)\end{aligned}\]
and
\[\EqKey{en-eq-408-11}u^{2}=\frac{k^{2}}{a}\cdot \frac{2a-r}{r}=k^{2}\left(\frac{2}{r}-\frac{1}{a}\right).\tag{11}\]

\emph{The square of a planet's velocity is therefore inversely proportional to the planet's distance \(r\) from the Sun and directly proportional to its distance \(2a-r\) from the other focus.}

\SecKey{1-s53}§ 53. \Sp{Problem}. Take the Earth's mean distance from the Sun and a day of mean time as the units of length and time. For a given instant \(T\), let the radius vector \(r\), the longitude \(L\) in the reference plane, and the latitude \(b\) of a planet be given, along with the rates \(r'\), \(L'\) and \(b'\) at which \(r\), \(L\) and \(b\) change at that same time. Determine from these six quantities the six elements \(a\), \(\varepsilon\), \(e\), \(\omega\), \(\iota\) and \(\vartheta\) of the planet's motion.

\Sp{Solution}. 1) In the spherical triangle \(KHL\) (\Go{en-fig-MB4_086.23}{Fig. 23}), right-angled at \(H\), we have (\Go{en-1-s47}{§ 47})
\[\begin{aligned}KH&=L-\vartheta,&\quad HL&=b,\\KL&=l-\vartheta,&\quad HKL&=\iota,\end{aligned}\]
and hence
\[\EqKey{en-eq-411-alpha}\operatorname{tang}b=\operatorname{tang}\iota\sin(L-\vartheta),\tag{\(\alpha\)}\]
\NFolio{MB4}{94}from which it follows\Fn{Because the rate of change of \(\operatorname{tang}b\) \(=b':\cos b^{2}\). For if we set \(\operatorname{tang}b=x\), then \(\sin b=x\cos b\), and thus
\[b'\cos b=x'\cos b-xb'\sin b,\]
which readily simplifies to give the value just stated for \(x'\).} that
\[\frac{b'}{\cos b^{2}}=\operatorname{tang}\iota\cdot L'\cos(L-\vartheta),\]
and, on eliminating \(\operatorname{tang}\iota\), that
\[\operatorname{tang}(L-\vartheta)=\frac{L'}{b'}\sin b\cos b.\]

\Figs{\OneFig{MB4_093.23}{23}}
This gives two values for \(L-\vartheta\) differing by \(180^{\circ}\). By \Go{en-eq-411-alpha}{(\(\alpha\))}, we must take the one that falls in the first or second semicircle according as \(b\) is positive or negative (north or south). The longitude of the node \(\vartheta\) is then found by taking the difference \(L-(L-\vartheta)\), and the inclination \(\iota\), always reckoned positive, by the formula
\[\operatorname{cotg}\iota=\operatorname{cotg}b\sin(L-\vartheta).\]

2) In the triangle \(KHL\) we also have
\[\operatorname{tang}(L-\vartheta)=\cos\iota\operatorname{tang}(l-\vartheta),\]
so
\[\frac{L'}{\cos(L-\vartheta)^{2}}=\frac{l'\cos\iota}{\cos(l-\vartheta)^{2}},\]
or
\[L'\cos b^{2}=l'\cos\iota,\]
by the relation
\[\cos(l-\vartheta)=\cos b\cos(L-\vartheta).\]
Thus for the longitude \(l\) in the orbit and its rate of change \(l'\) we have the formulas
\[\operatorname{cotg}(l-\vartheta)=\cos\iota\operatorname{cotg}(L-\vartheta)\]
and
\[l'=\frac{L'\cos b^{2}}{\cos\iota},\]
where, as already noted (\Go{en-1-s47}{§ 47}), \(l-\vartheta\) and \(L-\vartheta\) fall in one and the same quadrant.

3) With \(l'\) and the given \(r\) and \(r'\) we find the square of the velocity along the orbit (\Go{en-1-s35}{§ 35}),
\[u^{2}=r^{2}l'^{2}+r'^{2}.\]
Then by \Go{en-eq-408-11}{(11)} the semimajor axis is
\[a=1:\left(\frac{2}{r}-\frac{u^{2}}{k^{2}}\right),\quad\text{where }k=0\cdot017202\text{ (§. 44)}.\]

Remarkably, then, \emph{the length of the major axis is already} \NFolio{MB4}{95}\emph{determined by the radius vector and the magnitude of the planet's velocity, and remains the same whatever the direction of that velocity.}

4) From \(l'\) and \(a\) we find, by \Go{en-eq-404-9}{(9)} and \Go{en-eq-387-2}{(2)}, the semilatus rectum and the eccentricity,
\[p=\frac{r^{4}l'^{2}}{k^{2}}\text{ and }e=\sqrt{1-\frac{p}{a}},\]
since \(v=l-\omega\) gives \(v'=l'\).

With these, calculate \(v\) by the formula that follows from \Go{en-eq-387-1}{(1)},
\[\cos v=\frac{p-r}{er},\]
taking \(v\) in the first or second semicircle according as \(r'\) is positive or negative. For by \Go{en-eq-406-10}{(10)}, \(\sin v\) must have the same sign as \(r'\). We can also use formula \Go{en-eq-406-10}{(10)} to check the calculation of \(v\). --- We then find the longitude of perihelion from
\[\omega=l-v.\]

5) Use \(e\) and \(v\) to calculate the mean anomaly by \Go{en-eq-393-5}{(5)} and \Go{en-eq-395-7}{(7)}, and add \(\omega\) to it. This gives the mean longitude \(\lambda\) at time \(T\). From this we find \(\varepsilon\), or the mean longitude at the epoch, by multiplying the time elapsed from the epoch to \(T\) by \(n=ka^{-\frac{3}{2}}\) and subtracting the product from \(\lambda\).

\Sp{Addition}. If we apply the preceding problem to the planets themselves instead of to an imagined case, then since they move in ellipses, we will always find the major axis \(2a\) positive (\Go{en-1-s49}{§ 49}), and hence
\[ru^{2}<2k^{2}.\]
If, on the other hand, we let the six quantities \(r\), \(L\), \(b\), \(r'\), \(L'\) and \(b'\) be given arbitrarily, we might just as well find \(ru^{2}\) equal to or greater than \(2k^{2}\). But we soon see that the solution can be adapted to these latter cases as well, as soon as we make the more general assumption \emph{that the planets move in conic sections around the Sun as one focus, each with a constant areal velocity, and that from one orbit to another this velocity is proportional to the square root of the parameter.} This last assumption, or the formula (\Go{en-1-s52}{§ 52})
\[c=k\sqrt{p},\]
must replace Kepler's third law, since in a parabolic or hyperbolic orbit there can be no question of a period, and hence none of a mean motion or mean longitude.

\NFolio{MB4}{96}On this assumption the orbit itself is an ellipse, parabola or hyperbola according as \(a\) is positive, infinitely large or negative, that is, according as \(ru^{2}\) is less than, equal to or greater than \(2k^{2}\). The position and dimensions of the orbit, and thus the five elements \(a\), \(e\), \(\omega\), \(\iota\), \(\vartheta\), are determined in every case by the same formulas as before. And although the motion in the orbit thus found certainly cannot be calculated in the same way as for the ellipse if the orbit is a parabola or a hyperbola, at least the given quantities plainly make such a calculation possible. For the fact that at time \(T\) the planet occupies the position determined by \(r\), \(L\) and \(b\), and that its radius vector sweeps out an area equal to \(\frac{1}{2}k\sqrt{p}\) in each unit of time, fully determines its position in the orbit at any other instant, and hence its motion.

Therefore, however the six quantities \(r\), \(L\), \(\ldots\), \(b'\) determine the position of a planet and the magnitude and direction of its velocity at a given instant, we can always deduce from them, in one way only, a motion in a conic section that follows the laws just mentioned.

\ShortRule
\Head{\HeadMark{1-h424}{Second Chapter. Determining the Forces That Produce the Elliptic Motion of the Planets}Second Chapter.\NL Determining the Forces That Produce the Elliptic Motion of the Planets.}
\SecKey{1-s54}§ 54. Since a circle can be viewed as an ellipse whose foci coincide with its center, by the first of Kepler's three laws a planet can also describe a circle with the Sun at its center. And since, when a point moves in a circle, the area swept out by the radius vector drawn from the center is proportional to the arc described by the point, by Kepler's second law a planet in circular motion describes arcs proportional to time, that is, it moves uniformly around the circle.

The forces that produce these circular motions, which are possible in nature and, given the small eccentricities, differ little \NFolio{MB4}{97}from what actually happens, follow directly from \Go{en-1-s22}{§ 22}. In this case the force acting on each planet is directed toward the center of its circle, and thus toward the Sun, and equals \(nna\), where \(a\) denotes the planet's distance from the Sun and \(n\) its constant angular velocity. But by Kepler's third law, \(nna^{3}\) equals \(kk\), which is constant from one planet to another (\Go{en-1-s44}{§ 44}). The force thus
\[=kk:aa,\]
so that on the assumption of uniform circular motion, each planet is driven toward the Sun by a force inversely proportional to the square of its distance from the Sun.

\SecKey{1-s55}§ 55. Let us now see whether and how the result we reached above under the simplest possible assumption changes in nature, where the planets' orbits are ellipses. We will therefore use the general formulas (\(D\)) in \Go{en-1-s36}{§ 36} for the forces \(T\) and \(V\) in a motion given by its polar coordinates, and combine them with the exact formulas for elliptic motion developed at the end of the last chapter.

Since the areal velocity of the radius \(r\) is constant (\Go{en-1-s52}{§ 52}), we have \(V=0\). That is, the force sought acts in the direction of \(r\) (\Go{en-1-s37}{§ 37}, \emph{a}) and reduces to
\[T=r''-rv'^{2}\]
alone, where \(v'\), like \(l'\) in \Go{en-1-s36}{§ 36}, denotes the angular velocity of \(r\). Now by formulas \Go{en-eq-404-9}{(9)} and \Go{en-eq-406-10}{(10)} in \Go{en-1-s52}{§ 52} we have
\[v'=\frac{k\sqrt{p}}{rr}\text{ and }r'=\frac{ke}{\sqrt{p}}\sin v,\]
and hence
\[r''=\frac{ke}{\sqrt{p}}v'\cos v=\frac{kke}{rr}\cos v=\frac{kk(p-r)}{r^{3}},\]
since from \Go{en-eq-387-1}{(1)} in \Go{en-1-s49}{§ 49} we have
\[e\cos v=\frac{p-r}{r}.\]
With these values for \(r''\) and \(v'\) we get
\[T=\frac{kk(p-r)}{r^{3}}-\frac{kkp}{r^{3}}=-\frac{kk}{rr}=-\frac{n^{2}a^{3}}{rr}=-\frac{cc}{prr}.\]

From this we conclude:

1) \emph{that the force driving a planet is always directed toward the Sun}, and, given the negative value of \(T\), cannot point away from it,

\NFolio{MB4}{98}2) \emph{that at different distances of one and the same planet from the Sun, this force is inversely proportional to the square of the distance,}

3) \emph{but also that}, since the product \(n^{2}a^{3}\) or \(kk\) has the same value for all planets, \emph{the forces with which different planets are driven toward the Sun are in the inverse ratio of the squares of their distances from the Sun, and that for two planets equally far from the Sun these forces are thus equal to each other.}\Fn{Compare the paper \emph{Elementare Herleitung des Newton'schen Gesetzes aus den Kepler'schen Gesetzen der Planetenbewegung}\Qm{5}, reprinted in this volume. Editor's note.}\Qt{5}{``Elementary Derivation of Newton's Law from Kepler's Laws of Planetary Motion''}

\Sp{Additions}. \emph{a}) Since the polar equation of the curve from which the value of \(T\) was derived applies to the parabola and the hyperbola as well as to the ellipse (\Go{en-1-s49}{§ 49}), the three conclusions just drawn must also hold when the planets move in conic sections generally, according to the laws stated in \Go{en-1-s53}{§ 53}, Addition.

\emph{b}) We can, however, also assert the converse. \emph{If the planets are driven toward the Sun by forces inversely proportional to the squares of their distances from the Sun, they must describe conic sections at constant areal velocities around the Sun as one focus, and the parameters of those conic sections are proportional to the squares of the areal velocities.}

To prove this, suppose that at the given time \(T\) a planet occupies the given position \(L\) and has the velocity \(u\), given in magnitude and direction. These data and the law of the force acting on it fully determine its motion (\Go{en-1-s25}{§ 25}). So if we know a motion in which the planet at time \(T\) has the position \(L\) and the velocity \(u\), and the force driving it is always directed toward the Sun and equal to \(kk:rr\), there cannot be a second motion with the same circumstances at time \(T\) and a force acting according to the very same law. Now we know from \Go{en-1-s53}{§ 53}, Addition, that whatever the position \(L\) and the velocity \(u\) at time \(T\), we can always specify one and no more than one motion in a conic section that meets these conditions at time \(T\) and conforms to the laws stated there. We know further that the force to be inferred from this motion is directed toward the Sun and equal to \(kk:rr\). Thus under the influence of a \NFolio{MB4}{99}force of this kind, the only motion the planet can follow is the motion in a conic section that is fully determined by the given quantities \(T\), \(L\), \(u\) and \(k\).

\SecKey{1-s56}§ 56. Some planets are accompanied on their paths around the Sun by small secondary planets, also called moons or satellites. Their motions about their primary planets likewise follow Kepler's laws. For each of them describes an ellipse about its planet with that planet at one focus, the straight line drawn from the planet to the satellite sweeps out areas proportional to time, and where several satellites orbit the same planet, the squares of the periods are in the same ratio as the cubes of the mean distances. The orbits of the satellites, like those of the planets themselves, are also only very slightly eccentric, and their inclinations to the orbits of their planets likewise appear to be small, with the exception of the system of Uranian satellites\Fn{Neptune's moon is retrograde, like the Uranian satellites, since its inclination to the ecliptic is \(145^{\circ}\) (for Uranus \(98^{\circ}\)). Editor's note.}. The distance of a satellite from its planet, however, is in every case very small compared with the latter's distance from the Sun.\Fn{For the Earth's Moon, for example, the mean distance from the Earth is the \(399\)th part, for the fourth moon of Jupiter the mean distance from Jupiter is the \(413\)th, for the seventh moon of Saturn the mean distance from Saturn is the \(395\)th, and for the sixth moon of Uranus the mean distance from Uranus is the \(1167\)th part of the mean distance of the respective primary planet from the Sun.}

\SecKey{1-s57}§ 57. If the Sun is taken to be at rest, the absolute motion of a satellite is composed of its relative motion around its primary planet and the motion of the latter around the Sun (\Go{en-1-s6}{§ 6}). So we should also think of the force acting on a satellite as composed of two forces, \emph{one} of which produces the motion around the primary planet, while the \emph{other} is equal and parallel to the force producing the planet's motion around the Sun. --- If the Sun is moving, then by the same principle a third force must act on the planet as well as on its satellite, equal and parallel to the force producing the motion of the Sun.~---

Now since the satellites follow the same laws in their motions around their planets as the planets do in their motions around the Sun, the same reasoning that we \NFolio{MB4}{100}used for planetary motions in \Go{en-1-s55}{§ 55} shows that the first of these two forces will be directed toward the primary planet and will be inversely proportional to the square of the distance from the planet, both for one and the same satellite and from one satellite to another when several orbit the same planet. Furthermore, because the distances of the satellites from their planets are always very small compared with the distances of those planets from the Sun, the two lines drawn to the Sun from a satellite and from its planet differ only slightly in direction and length. So the second of the two forces will always be directed nearly toward the Sun and be nearly inversely proportional to the square of the satellite's distance from the Sun. This holds both for one and the same satellite and from a satellite to any other satellite or even to any planet. Given several small departures from Kepler's laws, which appear particularly in the motion of the Moon around the Earth, it might perhaps also be possible to resolve the force acting on a satellite into two forces, one directed toward the primary planet and the other toward the Sun, that follow the stated ratios exactly.

\ShortRule
\Head{\HeadMark{1-h440}{Third Chapter. On the Force of Universal Attraction}Third Chapter.\NL On the Force of Universal Attraction.}
\SecKey{1-s58}§ 58. As we saw in the previous chapter, the motions of the planets and their satellites around the Sun are produced by forces that, at least in the case of the planets, are always directed exactly toward the Sun. So we cannot help seeing the Sun itself as the cause of these motions. If the Sun were destroyed, the motions of the planets and their satellites around the point occupied by the Sun would cease with it. We therefore attribute to the Sun an \Sp{attractive force} that extends to all the bodies orbiting it, and that decreases in the same ratio as the square of the distance of the attracted body increases.

\NFolio{MB4}{101}And since every satellite is driven toward its planet by the same law as the planets are driven toward the Sun, we are compelled to ascribe to every planet accompanied by satellites an attractive force that decreases in the ratio of the square of the distance. We can conclude by analogy that the other planets, which have no satellites orbiting them, also have attractive forces.

\SecKey{1-s59}§ 59. The attractive force of the planets also appears from another line of reasoning altogether independent of the motion of satellites. --- Imagine a rigid rod of length \(SP\) placed between the Sun \(S\) and a planet \(P\), with both bodies fastened to its ends. Now suppose that only \(P\) were attracted by \(S\), so that \(P\) were acted on by incessant, repeated impulses in the direction \(PS\). Then the system of the two bodies, which make up a single body once joined by the rod, would move in the direction \(PS\) through a force proceeding from \(S\), a part of the system itself, without any external cause. This goes against the principle in \Go{en-1-s15}{§ 15} that a body at rest cannot set itself in motion. Therefore a force must act on \(S\) that balances the force on \(P\) and so has the direction \(SP\), that is, \(S\) is in turn attracted by \(P\).

We conclude in the same way that since every satellite is attracted by its primary planet and by the Sun, every satellite in turn attracts its planet and the Sun.

In general, then, there can never be a merely one-sided attraction between two bodies, nor can there be a merely one-sided repulsion. The action is always mutual. And the two forces with which the bodies act on each other must balance if the distance between the bodies is held fixed.

\SecKey{1-s60}§ 60. So far we have measured forces solely by the velocities they produce. By the principle in \Go{en-1-s17}{§ 17} we can do so directly only when the forces in question are applied to one and the same body. This ceases to be true when comparing forces that act on different bodies. Otherwise, forces that are equal by the definition borrowed from statics in \Go{en-1-s16}{§ 16} would have to impart equal velocities to any two bodies, which is of course untrue. Still, \NFolio{MB4}{102}we will draw no false conclusions from simply taking the forces to be proportional to the velocities even for different bodies, so long as we always remember that by the ratio of the forces we mean the ratio of the velocities they produce and not their statical ratio.

So when we said, for example, that two planets equally far from the Sun are driven toward it with equal forces, we really meant only that the two planets start to fall toward it with equal velocities. We made no claim that the forces producing these equal velocities are also statically equal, that is, that they can balance each other.

Things stand differently in the argument in \Go{en-1-s59}{§ 59}, where we already know in advance that the forces acting on the Sun and a planet are statically equal. Let us first see what we can infer about the nature of the two bodies themselves from the ratio, as yet unknown, between the velocities these two forces impart to the Sun and the planet.

\SecKey{1-s61}§ 61. To say briefly that two statically equal forces impart equal velocities to two bodies, we say that the two bodies have equal \Sp{mass}. Of a body composed of two, three, etc. bodies of equal mass, we say that its mass is two, three, etc. times the mass of each individual body. It is thus clear how the ratio of the masses of two bodies can always be expressed in numbers.

Now imagine a system of \(m\) bodies that can move quite freely and have equal masses. Let each body receive an impulse at the same time, with all these impulsive forces statically equal and parallel in direction. The \(m\) bodies will then begin to move along parallel lines with equal velocities and so will not change their positions relative to one another. The same thing will therefore still happen if the \(m\) bodies cannot change their relative positions from the very start and thus form a single rigid body. It will now move on, without rotating, in the same direction and with the same velocity as each individual body. But then, \NFolio{MB4}{103}by a familiar proposition of statics, we can replace the \(m\) forces by a single one. Its line of action is parallel to those of the \(m\) individual forces and passes through the center of gravity of the \(m\) bodies joined together, and it is \(m\) times (\Go{en-1-s16}{§ 16}) each of the \(m\) individual forces.

If, then, the ratio of the forces is measured in the sense of statics, or by the velocities they impart to one and the same body, then to impart equal velocities to two bodies whose masses are \(1\) and \(m\), we need \(m\) times as much force for the latter as for the former. That is, for equal velocities of two bodies of different masses, the required forces are in the same ratio as the masses. If the velocities also differ, the forces are in the same ratio as the products of the masses and the velocities, because to impart \(n\) times the velocity to the same mass takes \(n\) times the force.

By \Go{en-1-s20}{§§ 20} and \Go{en-1-s21}{21}, what we have just said about impulsive forces must also apply to forces that act continuously, as they do in nature. Here we should also note that we keep the term \Sp{accelerating force}, used for them up to now, for the case where we judge a continuous force solely by the velocity it produces, and that we call a continuous force a \Sp{moving force} when we also measure it by the mass it moves. The ratio of the moving forces is therefore compounded of the ratio of the velocities, that is, of the accelerating forces, and the ratio of the masses. So if, as in \Go{en-1-s20}{§ 20}, we take as the unit the accelerating force that produces a velocity \(=1\) in a unit of time, and set the moving force \(=1\) when it imparts to a mass \(=1\) in a time \(=1\) a velocity \(=1\), then in a given motion \emph{the moving force is equal to the product of the accelerating force and the mass moved.}

When we speak of a continuous force without further qualification in what follows, we will always mean, as before, the accelerating force as distinct from the moving force.

With these points settled, it is easy to answer the question raised at the end of \Go{en-1-s60}{§ 60} about the mutual attraction of the Sun \(S\) and a planet \(P\). For \(S\) and \(P\) are driven toward each other by two forces that balance, and so by two equal moving forces. The product of the accelerating force acting on \(S\) and the mass of \(S\) is thus equal to the product of \NFolio{MB4}{104}the force accelerating the body \(P\) and the mass of \(P\). In this case, then, the accelerating forces are inversely proportional to the masses on which they act. Or we might say that \emph{the force with which each of the two bodies \(S\) and \(P\) attracts the other is directly proportional to the mass of the attracting body.}

\Sp{Corollary}. If a body \(P\) is attracted by another \(S\) in inverse proportion to the square of the distance between them, or in any other ratio depending on distance, then \(S\) is likewise attracted by \(P\) in the same ratio.

\SecKey{1-s62}§ 62. If we now bring together the conclusions drawn in the preceding sections, every planet and every satellite is attracted by the Sun, and every satellite by its planet. Conversely, every planet and every satellite attracts the Sun, and every satellite attracts its planet. The (accelerating) force with which this happens, so far as we can judge it, follows two laws. For one and the same attracting body it is inversely proportional to the square of the distance of the attracted body, and for two bodies attracting one another it is proportional to the mass of the attracting body. Given so many cases in which the attraction makes itself felt, it is now extremely probable that any two bodies of our solar system, hence any two planets, or a planet and a satellite that does not belong to it, and so forth, exert an influence on one another according to the same two laws. The influence is less conspicuous and takes less simple reasoning to recognize than in the cases we considered earlier, yet we can at least glimpse it in the various small departures from Kepler's laws that can be observed in the motions of the planets. So until we come upon phenomena that clearly speak against it, we will take the mutual attraction of celestial bodies to hold universally.

It is also easy to combine the two laws of attraction just mentioned into one. The accelerating force with which the Sun attracts a planet or satellite at a distance \(r\) is equal to \(kk:rr\) (\Go{en-1-s55}{§ 55} and \Go{en-1-s57}{§ 57}). If we take the mass of the Sun as the unit and set the mass of the latter body equal to \(m\), then the force with which this body in turn attracts the Sun, and thus also any \NFolio{MB4}{105}other body of the system at a distance \(r\) from it,
\[=\frac{kkm}{rr}.\]
That is, \emph{the attractive force of a celestial body is directly proportional to its mass and inversely proportional to the square of the distance of the attracted body.}

\SecKey{1-s63}§ 63. But the force with which one celestial body attracts another acts on the bodies as wholes and also extends to all their individual parts, as the following argument confirms.

Let \(A\) and \(B\) denote two planets at equal distances from the Sun \(S\). Imagine \(A\) made up of \(a\) particles, all equal in mass. Similarly, let \(B\) consist of \(b\) particles, with the same mass as one another and as the preceding particles. So the masses of \(A\) and \(B\) themselves are in the ratio of the numbers \(a\) and \(b\).

Now the dimensions of \(A\) and \(B\) are small compared with the equal distances \(SA\) and \(SB\), so we may regard all these \(a\) and \(b\) particles as equally far from \(S\). If they are driven toward \(S\) with statically equal forces, then, in agreement with \Go{en-1-s55}{§ 55}, the velocities with which \(A\) and \(B\) start to move toward \(S\) are equal (cf. \Go{en-1-s61}{§ 61}).

Suppose, on the other hand, that only one of the \(a\) particles of \(A\), which we will call \(\alpha\), and only one of the \(b\) particles of \(B\), which we will call \(\beta\), were attracted directly by \(S\), and that the other parts were driven toward \(S\) because they are connected to \(\alpha\) and \(\beta\). Then because the velocities of \(A\) and \(B\) are equal, the forces acting on \(\alpha\) and \(\beta\), measured in the sense of statics, would have to be in the ratio of the masses of \(A\) and \(B\), or of the numbers \(a\) and \(b\). But it would then be impossible to see why the other parts of \(A\) and \(B\) should have any influence on the forces that set \(\alpha\) and \(\beta\) in motion. We come up against something equally impossible to understand if we suppose the attractive force of \(S\) to act more strongly on some of the \(a\) and \(b\) particles and more weakly on others. We are therefore driven to the hypothesis that any two parts of \(A\) and \(B\), however small, are attracted by \(S\) with statically equal force, provided only that they have the same mass.

\NFolio{MB4}{106}Now if \(S\) attracts every particle of \(A\), such as \(\alpha\), then \(S\) is in turn attracted by \(\alpha\) with an accelerating force smaller in the same ratio as the mass of \(\alpha\) is smaller than the mass of \(S\). But with this same accelerating force \(\alpha\) also attracts any other body \(T\) whose distance from \(\alpha\) is equal to that of \(S\). From this we conclude, in the same way as before, that every particle of \(S\) and \(T\) is also attracted by \(\alpha\) with the same force. Thus for any two bodies \(A\) and \(S\), each particle of the one acts on each particle of the other with an attractive accelerating force proportional to the mass of the attracting particle.

Finally, the spherical shape of the celestial bodies, as well as phenomena on our Earth that we will discuss in the next chapter, lead us to conclude that any two particles of one and the same body attract one another, just as any two particles belonging to two different celestial bodies do. For if the body was initially in a fluid state, as is extremely probable at least for our Earth, and if its parts formed some shape other than a sphere or were even scattered through space, only their mutual attraction could have made them draw as close together as possible and keep moving and redistributing themselves until they formed a body uniform on all sides, hence a sphere.

\SecKey{1-s64}§ 64. All this leads us to assume \emph{\Sp{that any two particles of matter attract one another, and that they do so according to the law that the attractive force of a particle is directly proportional to its mass and inversely proportional to the square of its distance from the particle attracted.}}

Admittedly, looking back over what precedes, we may still have doubts about the completely general validity of this proposition. We drew several of the conclusions above only by analogy, considered only the most conspicuous laws of motion in our solar system, leaving aside the small departures from them, and entirely passed over a number of phenomena that might likewise have served to test the proposition. But if the great simplicity of the proposition already makes it highly probable that it states a true law of nature, the investigations soon to follow will go further still toward dispelling those doubts. We will take the opposite route. We will start from the law of universal attraction, taking it \NFolio{MB4}{107}as a law of nature, and we will determine what phenomena must occur according to it, and try to investigate them down to their finer details. The agreement of the results thus found with the phenomena will then convince us more and more that the law, in the general and precise form stated above and published by its discoverer NEWTON (born 1642, died 1727) in his immortal work ``\emph{\Sp{Principia philosophiae naturalis}}''\Qm{6}\Qt{6}{``Principles of Natural Philosophy''} (Londini 1687), can account most satisfactorily for every motion observable in the heavens.

\ShortRule
\Head{\HeadMark{1-h467}{Fourth Chapter. Immediate Consequences of the Law of Universal Attraction}Fourth Chapter.\NL Immediate Consequences of the Law of Universal Attraction.}
\SecKey{1-s65}§ 65. In the motion of a planet around the Sun, by the law of universal attraction the attractive force exerted by the Sun on the planet is at work, and so is the planet's attraction on the Sun. To take their combined effect into account, let \(M\) and \(m\) be any two masses that attract one another, \(r\) their distance apart, and \(K\) the force with which a mass \(=1\) attracts a body at a distance \(=1\) from it. The forces acting on \(m\) and \(M\) then
\[=\frac{KM}{rr}\text{ and }=\frac{Km}{rr}\]
and are directed from \(m\) to \(M\) and from \(M\) to \(m\), respectively. Now in the motions of \(M\) and \(m\) that these forces produce, the force producing the motion of \(m\) relative to \(M\) is composed (\Go{en-1-s24}{§ 24}, \emph{a}) of the force acting on \(m\) and the force acting on \(M\) taken in the opposite direction. It is thus composed of the forces \(KM:rr\) and \(Km:rr\), acting in the same direction \(mM\). That is, a force directed toward \(M\),
\[=\frac{K(M+m)}{rr},\]
\NFolio{MB4}{108}produces the motion of \(m\) relative to \(M\) as it would occur if \(M\) were at rest. The motion itself takes place in a conic section (\Go{en-1-s55}{§ 55}, \emph{b}). If it is an ellipse, and \(a\) denotes its semimajor axis and \(n\) the mean motion, then (\Go{en-1-s55}{§ 55}) \(n^{2}a^{3}:rr\) is the expression for the force directed toward \(M\) that produces the relative motion of \(m\) around \(M\). So we have
\[K(M+m)=n^{2}a^{3},\]
and likewise for any other two bodies that attract one another according to Newton's law and move around one another, for which \(M'\), \(m'\), \(a'\) and \(n'\) mean the same as \(M\), \(m\), \(a\) and \(n\) did for the first pair, we have
\[K(M'+m')=n'^{2}a'^{3}.\]
Hence the ratio is
\[n^{2}a^{3}:n'^{2}a'^{3}=M+m:M'+m',\]
or, if \(U\) and \(U'\) denote the periods in the two systems,
\[\EqKey{en-eq-468-alpha}a^{3}:a'^{3}=(M+m)U^{2}:(M'+m')U'^{2},\tag{\(\alpha\)}\]
that is,

\emph{For different pairs of bodies moving around one another, the cubes of the mean distances are in the same ratio as the squares of the periods multiplied by the sums of the masses.}

Let us first apply this proposition, which follows from the law of universal attraction, to the planets \(m\), \(m'\), \(\ldots\) orbiting the Sun \(M\). Then the cube of the mean distance of a planet from the Sun is proportional to the square of the period, as Kepler's law requires, and also to the sum of the masses of the Sun and the planet. So for the two laws to agree, we must assume either that the sums \(M+m\), \(M+m'\), \(\ldots\) are equal to one another and hence that the masses \(m\), \(m'\), \(\ldots\) of the individual planets are also equal, or that these masses are exceedingly small compared with the Sun's mass. In the latter case the ratios among \(M+m\), \(M+m'\), \(\ldots\) differ extremely little from equality, by an amount that goes entirely unnoticed in comparing the observed periods with the mean distances, which are moreover very difficult to determine from observations. The very great differences in volume among the planets and the extraordinary smallness of these bodies compared with the Sun already make the latter hypothesis by far the more probable, and, as we are about to see, it is confirmed in another way as well.

\SecKey{1-s66}\NFolio{MB4}{109}§ 66. Like the planets compared with the Sun, the satellites are very small compared with their planets in volume and thus very probably also in mass. This arrangement of nature gives us a way to find approximate ratios between the masses of the bodies in our solar system that have companions. For from proportion \Go{en-eq-468-alpha}{(\(\alpha\))}, if we neglect \(m\) compared with \(M\) and \(m'\) compared with \(M'\), it follows that
\[M:M'=\frac{a^{3}}{U^{2}}:\frac{a'^{3}}{U'^{2}}.\FnM{en26}\]\par\nobreak \FnT{en26}{If we assume that \(m\) moves in a circle around \(M\) and \(m'\) around \(M'\), this proportion follows already from the fact that the forces with which \(m\) and \(m'\) are driven toward \(M\) and \(M'\) are, by Newton's law, in the ratio of \(\frac{M}{a^{2}}\) to \(\frac{M'}{a'^{2}}\), but by the theory of circular motion are in the ratio of \(\frac{a}{U^{2}}\) to \(\frac{a'}{U'^{2}}\) (\Go{en-1-s22}{§ 22}).}

Let us illustrate this with a few examples, taking, as in \Go{en-1-s44}{§ 44}, the Earth's mean distance from the Sun as the unit of length and a day of mean time as the unit of time.

Since the sidereal year is \(365\cdot256\) days long, we have first, for the motion of the Earth around the Sun,
\[\frac{a^{3}}{U^{2}}=\frac{1}{(365\cdot256)^{2}}=\mu.\]
The mean values of the horizontal parallaxes\Fn{That is, the angles subtended by the Earth's radius at the mean distances of the Sun and the Moon. \NPar For the numerical values used here, cf. the preface. The value given above for the solar parallax (due to \Sp{Encke}) is to be increased by \emph{about} \(0''3\). In particular, see the numerical results of \Sp{Hansen} in arts. 127, 159 and 266--70 of his lunar theory (1862--64), where, among other things, the mean distance of the Moon is given as \(\frac{1}{381\cdot31}\). Editor's note.} of the Sun and the Moon at the equator are \(8''5776\) and \(57'\,1''\), so the Moon's mean distance from the Earth
\[=\frac{8\cdot5776\sin 1''}{\sin 57'\,1''}=\frac{1}{398\cdot811}.\]
Further, since the sidereal month contains \(27\cdot3217\) days, for the motion of the Moon around the Earth we have
\[\frac{a^{3}}{U^{2}}=\frac{1}{(398\cdot811)^{3}(27\cdot3217)^{2}}=\mu'.\]

\NFolio{MB4}{110}Jupiter's mean distance from the Sun \(=5\cdot20277\), and the radius of the orbit of its fourth satellite, as seen from the Sun, is on average \(8'\,18''\). Hence the mean distance of this satellite from Jupiter
\[=5\cdot20277\sin 8'\,18''.\]
Its sidereal period is \(16\cdot6890\) days. So for its motion around Jupiter we have
\[\frac{a^{3}}{U^{2}}=\frac{(5\cdot20277\sin 8'\,18'')^{3}}{(16\cdot6890)^{2}}=\mu''.\]

Accordingly, the masses of the Sun, the Earth and Jupiter are in the same ratio as \(\mu\), \(\mu'\) and \(\mu''\). Or, if we set the Sun's mass equal to \(1\), the Earth's mass
\[=\frac{\mu'}{\mu}=\left(\frac{365\cdot256}{27\cdot3217}\right)^{2}\frac{1}{(398\cdot811)^{3}}=\frac{1}{354912}\]
and Jupiter's mass
\[=\frac{\mu''}{\mu}=\left(\frac{365\cdot256}{16\cdot689}\right)^{2}(5\cdot20277\sin 8'\,18'')^{3}=\frac{1}{1053},\]
at least very nearly. Strictly speaking, if we denote the masses of the Sun, the Earth, the Moon, Jupiter and its fourth satellite by \(S\), \(T\), \(L\), \(J\) and \(j\), respectively, then by proportion \Go{en-eq-468-alpha}{(\(\alpha\))} of \Go{en-1-s65}{§ 65} the numbers \(\mu\), \(\mu'\) and \(\mu''\) are proportional to the sums \(S+T\), \(T+L\) and \(J+j\), hence
\[\begin{aligned}\frac{\mu'}{\mu}&=\frac{T+L}{S+T}=\frac{1}{354912},\\\frac{\mu''}{\mu}&=\frac{J+j}{S+T}=\frac{1}{1053}.\end{aligned}\]

But the first of these equations still needs a small correction on account of the perturbation the Sun produces in the Moon's motion around the Earth, which diminishes the mutual attraction of the Earth and the Moon on average in the ratio \(358\cdot45:357\cdot45\) (\Go{en-1-s101}{§ 101}). The sum \(T+L\) of their masses inferred from this motion, which is proportional to the mutual attraction, is therefore too small in the same ratio and must be increased in the inverse ratio. This gives
\[\frac{T+L}{S+T}=\frac{1}{353922}.\]

Now \(L\), or the mass of the Moon, as determined by Baron \Sp{von Lindenau} from the wobble it produces in the Earth's axis, is the \(88\cdot448\)th part of the Earth's mass \(T\). Thus the latter becomes \NFolio{MB4}{111}\[\frac{T}{S}=\frac{1}{353921}\cdot \frac{88\cdot448}{89\cdot448}=\frac{1}{357922}.\]

As for the mass of Jupiter, equal to \(J:S\), \(T\) is small compared with \(S\), as is \(j\) compared with \(J\). From the mutual perturbations of the satellites we have found \(j=\frac{1}{23442}J\), and the Sun also causes no appreciable perturbations in this system. So \(J:S\) does not differ appreciably from \(J+j:S+T=\frac{1}{1053}\).

\Sp{Addition}. The masses of Saturn and Uranus can be found from the motions of their satellites, just as those of the Earth and Jupiter can. In this way the masses
\[\text{of Saturn}=\frac{1}{3500},\quad\text{of Uranus}=\frac{1}{17918}\FnM{en27}\]\par\nobreak \FnT{en27}{\Sp{Bessel} finds \(\frac{1}{1048}\) and \(\frac{1}{3502}\) for Jupiter and Saturn, respectively, while \Sp{Newcomb} finds \(\frac{1}{22600}\) for Uranus and \(\frac{1}{19380}\) for Neptune. From the newly discovered moons of Mars, the mass of that planet has been determined to be one three-millionth of the mass of the Sun and its density about three quarters of the Earth's. The investigations of \Sp{Hansen} and \Sp{Leverrier} have also given the masses of Venus and the Earth as \(\frac{1}{410000}\) and \(\frac{1}{320000}\), respectively, while the ratio of the masses of the Moon and the Earth cannot differ substantially from \(\frac{1}{80}\). Editor's note.}

\noindent were found. Astronomers have tried to determine the masses of the other planets, which have no satellites, from the small perturbations their attractive force produces in the motions of the planets that come closest to them. Thus the perturbations of the Earth by Venus and Mars have given the masses
\[\text{of Venus}=\frac{1}{401847},\quad\text{of Mars}=\frac{1}{2680337}.\]
The mass \(=\frac{1}{2025810}\) of Mercury that has appeared in lists of planetary masses up to now, on the other hand, is only hypothetical. The others were derived from observations.

\SecKey{1-s67}§ 67. A body is said to be \Sp{uniformly dense} if every two of its parts with equal volumes also have equal masses. Given two bodies \(A\) and \(B\), each uniformly dense, we call the density of \(A\) \(m\) times that of \(B\) if, of two parts of \(A\) and \(B\) of equal volume, the mass of the part of \(A\) is \(m\) times \NFolio{MB4}{112}the mass of the part of \(B\). Thus if we set the density \(=1\) for a body in which every part with volume \(=1\) has mass \(=1\), then a uniformly dense body with mass \(=m\) and volume \(=1\) has density \(=m\). If, however, the volume \(=v\), its density equals the mass of a part of the body with volume \(=1\), and so equals \(m:v\). In other words, \emph{the density is found by dividing the mass by the volume, and conversely the mass is equal to the product of the density and the volume.}

If a body is not uniformly dense, the quotient found by dividing its mass by its volume is called its \Sp{mean density}. This is thus the same as the density of a uniformly dense body with the same mass and volume as the first body.

\SecKey{1-s68}§ 68. The volumes of spheres are in the ratio of the cubes of their radii. The mean densities of the celestial bodies are therefore in the ratio of their masses divided by the cubes of their radii. So, for example, the ratio of the Sun's density to the Earth's is
\[\frac{357922}{(\sin 16'\,1'')^{3}}:\frac{1}{(\sin 8''5682)^{3}}.\]

For the apparent radius of the Sun at its mean distance from the Earth is \(16'\,1''\), and as seen from the Sun at the same distance, the radius of a sphere with the same volume as the Earth, flattened in the ratio \(301:302=p:1\), subtends an angle of
\[\sqrt[3]{p}\cdot 8''5776=\frac{8''5776}{1\cdot0011}=8''5682\text{\FnM{en28}}.\]\par\nobreak \FnT{en28}{An ellipsoid whose three principal axes are \(2a\), \(2b\) and \(2c\) has the volume of a sphere with radius \(=\sqrt[3]{abc}\). The Earth is an ellipsoid whose two largest principal axes, call them \(2a\) and \(2b\), are equal. The Earth is thus equal in volume to a sphere with radius \(\sqrt[3]{a^{2}c}=a\sqrt[3]{p}\) if we set \(c:a=p\). --- Note also that \(8''5776\) is the angle subtended by \(a\), or the radius of the Earth's equator, as seen from the Sun (\Go{en-1-s66}{§ 66}).}

Taking the mean density of the Earth \(=1\), the mean density of the Sun therefore \NFolio{MB4}{113}\[=357922\left(\frac{8\cdot5682\sin 1''}{\sin 16'\,1''}\right)^{3}=0\cdot2537,\]
or roughly a quarter of the Earth's density.\Fn{The latter, as is well known, is on \Sp{average} \(5\cdot6\) times the density of water, while the average density of the \Sp{uppermost} (solid) layers of the Earth barely reaches half that figure (cf. \Sp{Reich} in the first volume of the \emph{Abhandlungen der K. Sächs. Gesellschaft der Wissenschaften}, Leipzig 1852, or \Sp{Helmert}, \emph{Geodäsie}, vol. II, p. 277). Editor's note.}

In the same way, the densities of the other planets have been calculated from their masses and radii and found to be
\[\begin{aligned}\text{of the Moon}&=0\cdot619,&\quad\text{of Jupiter}&=0\cdot238,\\\text{of Venus}&=0\cdot923,&\quad\text{of Saturn}&=0\cdot138,\\\text{of Mars}&=0\cdot948,&\quad\text{of Uranus}&=0\cdot242\end{aligned},\]
all lower than the density of the Earth, which again is taken to be \(=1\). Particularly striking is the low density of the three planets that are farthest from the Sun and are also the largest\Fn{The density of Neptune too seems to differ little from \(0\cdot2\) (\Sp{Newcomb}, \emph{Astronomy}). Editor's note.}, while Venus and Mars are not much less dense than the Earth itself.

Comparing the densities of the Earth, Jupiter and Saturn, we see that they are nearly in the inverse ratio of the mean distances of these bodies from the Sun. From this law, which, however, is not confirmed for Venus, Mars and Uranus, \Sp{Laplace} inferred that Mercury's density \(=2\cdot94\) and on this basis determined the mass of that planet mentioned above. Only a few years ago did it become possible for astronomers to test this estimate of the mass. Toward the end of 1838, the comet named for \Sp{Encke} came so close to Mercury that Mercury exerted a very appreciable influence on the comet's motion. This influence must have been all the more conspicuous to us since the comet was then fairly close to the Earth. Observations of the comet made in Berlin at the time have now shown that Laplace's mass and density must be multiplied by \(\frac{4}{7}\). ``This result, however, can only be considered a first approximation found by a rough estimate''\Fn{\emph{Astronomische Nachrichten}, vol. XVI, p. 244. [According to \Sp{Leverrier}'s investigations, the mass of Mercury is \(\frac{1}{5310000}\) and may be estimated to be accurate to about a fifth of its value. This would reduce the density to \emph{about} \(1\cdot2\). Editor's note.]}.

\SecKey{1-s69}\NFolio{MB4}{114}§ 69. So far we have determined the mutual attraction of the celestial bodies solely from the distances between their centers and from their masses, just as if each body's mass were concentrated at its center. But since the total attraction of two bodies is composed of the separate attractions of their individual particles (\Go{en-1-s63}{§ 63}), the question arises whether the attraction thus found for two celestial bodies might still need a small correction once we account for the attractions of their individual particles and so also take into account the shape and size of each body and the distribution of its mass.

The celestial bodies depart only very slightly from a spherical shape, some quite imperceptibly. And after what we said in \Go{en-1-s63}{§ 63} about how these spheres presumably formed, it is hard to imagine anything other than that within each sphere equal distances from the center also mean equal densities. So if we imagine dividing such a sphere by concentric spherical surfaces into sufficiently thin shells, each of these shells will itself be uniformly dense, apart from irregularities insignificant in comparison with the whole, even if the density changes from shell to shell and, as seems most likely, increases from the surface of the sphere toward its center.

To determine exactly the mutual attraction of two celestial spheres, let us first try to find the attraction that a uniformly dense spherical shell of infinitely small thickness, or more directly a uniformly dense material spherical surface, exerts on a material point outside it. Without using higher calculus, this may be done most simply as follows.

1) Let \(P\) (\Go{en-fig-MB4_115.25}{Fig. 25}) be the material point and \(C\) the center of the material spherical surface. Let the straight line \(PC\) meet the surface at \(A\) and \(B\), and let a plane through \(PC\) cut it in the great circle \(ATB\). Let \(FF'\) be an element of this circle. As the semicircle \(AFB\) generates the spherical surface by turning about \(AB\), the points \(F\) and \(F'\) describe two parallel circles and the element \(FF'\) a zone bounded by them. Divide this zone into equal elements by lines that, like \(FF'\), are perpendicular to the two circles. Each of them \NFolio{MB4}{115}is thus a rectangle of height \(FF'\) and width equal to the \(2n\)th part of the circle described by \(F\) or \(F'\), where \(2n\) denotes the infinite number of elements. If we therefore drop the perpendicular \(FE\) from \(F\) to \(AB\) and set the density of the spherical surface \(=e\), then each element has area
\[\frac{\pi\cdot EF}{n}\cdot FF'=i\]
and mass \(ei\) (\Go{en-1-s67}{§ 67}).

\Figs{\OneFig{MB4_115.25}{25}}
2) Since the point \(P\) is equally distant from all these elements, namely by a line segment equal to \(PF\), each element attracts it with a force
\[v=\frac{Kei}{PF^{2}}\]
whose direction makes an angle \(=CPF\) with \(PC\). Resolve each of these \(2n\) forces into two, one in the direction \(PC\) and the other normal to \(PC\). Each of the former is equal to \(v\cdot PE:PF\), so their resultant, likewise directed along \(PC\), is
\[\begin{aligned}V&=2nv\cdot \frac{PE}{PF}=\frac{2nKei\cdot PE}{PF^{3}}\\&=\frac{2\pi Ke\cdot PE\cdot EF\cdot FF'}{PF^{3}}.\end{aligned}\]

Each of the latter forces is equal to \(v\cdot EF:PF\), and their directions are parallel to the \(2n\) radii that divide the circle described by \(F\) into \(2n\) equal parts. These forces therefore cancel in pairs, namely any two whose directions are parallel to two opposite radii. So the attraction of the entire zone reduces to the single force \(V\) directed along \(PC\).

3) Drop the perpendicular \(CD\) from \(C\) to \(PF\). Then \NFolio{MB4}{116}\[\frac{PE}{PF}=\frac{PD}{PC}\text{ and }\frac{EF}{PF}=\frac{CD}{PC},\]
which gives
\[V=2\pi Ke\cdot \frac{PD\cdot CD\cdot FF'}{PC^{2}\cdot PF}.\]

Next lay off \(PF\) along \(PF'\), from \(P\) to \(G\). Then \(DFG\) and \(FGF'\) are infinitely close to right angles, and \(CFF'\) is also a right angle. Hence the triangles \(FGF'\) and \(FDC\) are equiangular, and
\[FF':GF'=CF:CD.\]
Thus
\[CD\cdot FF'=r\cdot GF'\]
if we set the radius of the circle \(ATB\) equal to \(r\). This gives
\[V=2N\cdot \frac{PD\cdot GF'}{PF},\quad\text{where }N=\frac{\pi Ker}{PC^{2}}.\]

4) Extend the lines \(PF\) and \(PF'\) until they meet the circle \(ATB\) a second time at \(f\) and \(f'\), and lay off \(Pf\) along \(Pf'\) from \(P\) to \(g\). Then the angles \(FF'G\) and \(ff'g\) are equal, so the triangles of the same names are equiangular, and
\[PF:Pf=FG:fg=GF':f'g,\]
hence
\[PF:GF'=PF+Pf:GF'+f'g=2PD:Ff-F'f',\]
since \(D\) is the midpoint of the chord \(Ff\), and \(Ff=Gg\). This yields
\[V=N(Ff-F'f').\]

5) In the same way we can show that the attraction of the point \(P\) by the zone generated by \(ff'\) when the semicircle \(ATB\) is turned likewise
\[=N(Ff-F'f')\]
and has the direction \(PC\). This already follows from the fact that \(N\) is independent of the elements \(FF'\) and \(ff'\), and the difference \(Ff-F'f'\) depends on them in the same way.

6) Let \(F'F''\), \(F''F'''\), \(\ldots\) be further elements following \(FF'\) on the circle \(ATB\), and let \(f''\), \(f'''\), \(\ldots\) be the points at which the straight lines \(PF''\), \(PF'''\), \(\ldots\) cut the circle a second time. Then each of the two zones \([F'F'']\) and \([f'f'']\), that is, the \NFolio{MB4}{117}zones generated by the elements \(F'F''\) and \(f'f''\), attracts the point \(P\) with a force
\[V'=N(F'f'-F''f''),\]
each of the two zones \([F''F''']\) and \([f''f''']\) with a force
\[V''=N(F''f''-F'''f'''),\]
and so on. From this we get the attractive force of each of the two zones \([FF'']\) and \([ff'']\),
\[=V+V'=N(Ff-F''f''),\]
and the attractive force of each of the two zones \([FF''']\) and \([ff''']\),
\[=V+V'+V''=N(Ff-F'''f'''),\]
and similarly when more elementary zones are joined together, however near the first of the lines \(PFf\), \(PF'f'\), \(\ldots\) \(PF^{(\mathrm{m})}f^{(\mathrm{m})}\) lies to the line \(PAB\) and the last to the tangent \(PT\) drawn from \(P\) to the circle. Going as far as these two limits themselves, we find that the attraction of each of the two zones \([AT]\) and \([BT]\)
\[=N\cdot AB,\]
since the chord \(F^{(\mathrm{m})}f^{(\mathrm{m})}\) becomes zero at the tangent. And since these two zones make up the whole spherical surface, the attraction it exerts on \(P\)
\[=2N\cdot AB=4Nr=\frac{4\pi Ker^{2}}{PC^{2}}.\]

But \(4\pi r^{2}\) is the area of the spherical surface and \(4\pi er^{2}\) is therefore its mass. If we set that mass \(=m\), the attraction we found then
\[=\frac{Km}{PC^{2}}.\]
We infer from this the remarkable proposition \emph{that a uniformly dense spherical surface attracts a point \(P\) outside it just as if its mass \(m\) were concentrated at its center \(C\).}

\SecKey{1-s70}§ 70. \Sp{Additions}. \emph{a}) If \(FF'\) is an element of a circle, \(P\) a point in the plane of the circle, and the straight lines \(PF\) and \(PF'\) also cut the circle at \(f\) and \(f'\), then the triangles \(PFF'\) and \(Pf'f\) are equiangular, and so
\[FF':ff'=PF:Pf'\text{ or }Pf.\]
The same will hold when \(P\) is a point in space and \(F\) and \(F'\) are two infinitely close points on a spherical surface, since the section of this surface by the plane \(PFF'\) \NFolio{MB4}{118}is a circle. So if \(ABC\) (\Go{en-fig-MB4_118.26}{Fig. 26}) is an elementary triangle on a spherical surface, \(P\) a point in space, and the surface is also cut by \(PA\), \(PB\) and \(PC\) at \(a\), \(b\) and \(c\), then \(a\), \(b\) and \(c\) form a second elementary triangle. Each side of it is to the corresponding side of the triangle \(ABC\) as the distance of the triangle \(abc\) from \(P\) is to the distance of the triangle \(ABC\) from \(P\). The triangles \(ABC\) and \(abc\) are therefore similar and their areas are in the ratio
\[AB^{2}:ab^{2}=PA^{2}:Pa^{2},\]
that is, in the ratio of the squares of their distances from \(P\). Thus if the spherical surface is uniformly dense, the two triangular areas attract the point \(P\) equally strongly.

\Figs{\OneFig{MB4_118.26}{26}}
\emph{b}) We can see from this how to generalize the result we reached earlier about the equal attraction of zones such as \([FF']\) and \([ff']\). Divide any finite part \(Z\) of the spherical surface into elementary triangles, and for each such triangle, say \(ABC\), determine a second \(abc\) on the spherical surface so that \(Aa\), \(Bb\) and \(Cc\) meet at \(P\). Then the region \(Z\) and the aggregate \(z\) of triangles \(abc\), that is, any two parts \(Z\) and \(z\) of the spherical surface whose boundaries lie on one and the same conical surface with vertex \(P\), attract this point equally strongly.

\emph{c}) The proposition at the start of \emph{a}) remains true when the point \(P\) lies inside the circle, instead of outside as in the figure. Likewise, the conclusion drawn from it that the parts \(Z\) and \(z\) of a spherical surface exert equal attractive forces will still hold when \(P\) is inside the spherical surface. The only difference between the two cases is that the attractive forces of \(Z\) and \(z\) act in one and the same direction in the former case, so together they give twice the force, while in the latter they act in opposite directions and so cancel. It also follows that \emph{the effect of the whole spherical surface on a point \(P\) anywhere inside it must be zero}, since we can divide the entire surface into parts that, like \(Z\) and \(z\), lie opposite one another relative to \(P\), so that the point is attracted equally strongly in every direction.

\SecKey{1-s71}§ 71. \Sp{Corollaries}. \emph{a}) What we proved in \Go{en-1-s69}{§ 69} about a uniformly dense spherical surface will obviously also hold for a \NFolio{MB4}{119}uniformly dense, infinitely thin spherical shell. And since every sphere can be divided into infinitely thin spherical shells concentric with it, a uniformly dense sphere, or indeed one in which any two particles at the same distance from the center have equal densities, will likewise attract a point outside it just as if its mass were concentrated at its center. Thus if \(M\) denotes the mass of such a sphere and \(C\) its center, it attracts the material point \(P\) with a force
\[=\frac{K\cdot M}{PC^{2}}\FnM{en29}.\]\par\nobreak \FnT{en29}{If \(P\) is a point inside the sphere, divide the sphere into a smaller sphere and a spherical shell by a concentric spherical surface drawn through \(P\). Since \(P\) lies on the surface of the smaller sphere and therefore outside it, it is attracted by the smaller sphere just as if its mass were concentrated at \(C\). This is also the attraction of the whole sphere, since by \Go{en-1-s70}{§ 70}, \emph{c}), each of the infinitely thin concentric shells into which the whole shell can be divided exerts zero attraction.}

\emph{b}) If \(p\) denotes the mass of the material point \(P\), the moving force with which \(P\) is driven toward the sphere is the product of \(p\) and the accelerating force (\Go{en-1-s61}{§ 61}), hence
\[=\frac{K\cdot M\cdot p}{PC^{2}},\]
and it is directed along \(PC\). It is composed of the moving forces with which \(P\) is driven toward the individual particles of mass in the sphere. But attraction is always mutual, and for two particles that attract one another, the moving forces with which they are driven toward one another are equal (ibid.). So the resultant of the moving forces with which the particles of the sphere are driven toward \(P\) is likewise equal to \(KMp:PC^{2}\) and directed along \(CP\). The attraction of \(P\) therefore gives rise to an accelerating force on the sphere that is directed along \(CP\) and
\[=\frac{K\cdot p}{CP^{2}}.\]

\emph{c}) If the sphere is attracted not only by \(P\) but by several other points \(P'\), \(P''\), \(\ldots\) with masses \(=p'\), \(p''\), \(\ldots\), then forces directed along \(CP\), \(CP'\), \(CP''\), \(\ldots\) act on the sphere at the same time, and these forces, respectively, \NFolio{MB4}{120}\[=\frac{Kp}{CP^{2}},\quad\frac{Kp'}{CP'^{2}},\quad\frac{Kp''}{CP''^{2}},\ldots.\]
Now suppose that all these material points form a second sphere, in which, as in the first, the density is the same at equal distances from the center. Denote the mass of this second sphere, \(=p+p'+p''+\ldots\), by \(M_1\) and its center by \(C_1\). Then by what we noted in \emph{a}), all these forces, whose directions meet at \(C\), can be combined into a single force
\[=\frac{K\cdot M_1}{CC_1^{2}}\]
in the direction \(CC_1\). That is, the first sphere is attracted by the second, and hence the second by the first, just as if the masses of both spheres were concentrated at their centers.

\emph{If, then, two or more spheres, each with equal densities at equal distances from its center, are acted on only by their mutual attraction, the centers move as if they alone were present and the masses of the spheres were concentrated at them.}

We can see how this immediately applies to the motion of the celestial bodies, and that in calculating the orbits of their centers we may continue to leave the dimensions of the bodies entirely out of account, just as before.

Admittedly, some of them do depart slightly from a spherical shape. But at the great distances separating them, the effect of this departure on the motions of bodies they attract must be too small to observe, except for the still perceptible perturbations produced by the flattened shape of Jupiter in the motions of its satellites and the small effect of the Earth's flattening on the motion of the Moon.

\SecKey{1-s72}§ 72. By \Go{en-1-s71}{§ 71}, the force with which a celestial body attracts another body is inversely proportional to the square of the latter's distance from the center of the former. This holds at greater distances and even when the two bodies are close enough to touch. It will therefore be of particular interest to us to \NFolio{MB4}{121}calculate the Earth's attraction on bodies near its surface from the force with which the Earth attracts its orbiting Moon, since we can observe the effects of the former force directly.

Let \(a\) denote the Moon's mean distance from the Earth and \(n\) its mean motion. The force with which the Moon is driven toward the Earth, supposed at rest, from the distance \(a\), or twice the distance (\Go{en-1-s10}{§ 10}) it falls toward the Earth in the first unit of time, is then equal to \(nna\). This is the value of \(T\) in \Go{en-1-s55}{§ 55} for \(r=a\). Now (\Go{en-1-s66}{§ 66})
\[\begin{aligned} a=\frac{1}{\sin 57'\,1''} &= 60\cdot 296 \text{ radii of the Earth's equator} \\ &= 60\cdot 296\times 19 630638 \text{ Paris feet,} \end{aligned},\]
and if we choose the minute as the unit of time,
\[n=\frac{2\pi}{27\cdot 3217\times 24\times 60}.\]

This gives the distance fallen by the Moon in the first minute,
\[\frac{1}{2}nna=15\cdot 094 \text{ feet}.\]

But because the Earth and the Moon attract one another, the Moon falls toward the Earth and the Earth toward the Moon, with velocities in inverse proportion to their masses, hence in the ratio \(88:1\). The share of the distance fallen that belongs to the Moon alone, or the distance fallen by a body at the Moon's mean distance with a mass quite negligible compared with the Earth's, is therefore the fraction \(\frac{88}{89}\) of the whole. We still have to multiply this by \(\frac{358}{357}\) to remove the disturbing influence of the Sun, which weakens the mutual attraction of the Earth and the Moon in the ratio \(358:357\) (\Go{en-1-s66}{§ 66}). This gives us the corrected distance fallen,
\[=\frac{88}{89}\times\frac{358}{357}\times 15\cdot 094=14\cdot 966 \text{ feet}.\]

To derive from this an average value for the distance fallen at the Earth's surface, let us replace the flattened Earth with a sphere of the same volume and mass. The Moon is at a distance of
\[1\cdot 0011\times 60\cdot 296=60\cdot 363\]
radii of this sphere from its center (\Go{en-1-s68}{§ 68}), so at the surface of the sphere the distance fallen in the first minute \NFolio{MB4}{122}\[=60\cdot 363^{2}\times 14\cdot 966 \text{ feet,}\]
and hence in the first second,
\[=\frac{60\cdot 363^{2}}{60^{2}}\times 14\cdot 966=15\cdot 148 \text{ feet}.\]

Now according to a very large number of pendulum observations made at widely different places on the Earth (\Go{en-1-s26}{§ 26}), the distance fallen in the first second (\Go{en-1-s10}{§ 10}) amounts to \(15\cdot 132\) feet at the poles and \(15\cdot 054\) at the equator, or rather
\[\frac{288}{287}\times 15\cdot 054=15\cdot 106 \text{ feet},\]
since the centrifugal force produced by the Earth's rotation on its axis diminishes gravity at the equator by its \(288\)th part, and we must disregard the effect of this force here. The close agreement between these numbers and the result we just inferred from the motion of the Moon\Fn{We get even closer agreement if we use \Sp{Laplace}'s estimate of the Moon's mass, equal to \(\frac{1}{75}\) of the Earth's mass [according to \Sp{Hansen}, \(\frac{1}{80}\), \Go{en-1-s66}{§ 66}], in the calculation above. For this gives \(15\cdot 119\) feet instead of the earlier \(15\cdot 148\). But according to pendulum observations, on a nonrotating sphere that has the same volume and mass as the Earth, the distance fallen in the first second is \(15\cdot 106\) feet.} shows very clearly that the force that produces the free fall of bodies, their pressure on supporting surfaces, and so forth, and is called gravity, is exactly the same as the force with which the Earth acts on the Moon and on still more distant celestial bodies. It is for this reason that this force of the Earth, which extends without limit, as well as the similar force of every other celestial body and the mutual attraction of matter generally, has also been called \Sp{universal gravitation}.

\Sp{Addition}. From the distance fallen at the Earth's surface, we can easily derive the distance fallen on another celestial body using the ratios of the masses and radii of the two bodies. For by the expression for the attractive force, it is directly proportional to the mass and inversely proportional to the square of the radius. Thus if \(M\), \(R\) and \(F\) denote the mass of the Earth taken as a sphere, its radius and the distance fallen at the Earth's surface in the first second, and \(M'\), \(R'\) and \(F'\) denote the same for any other celestial body, then \NFolio{MB4}{123}\[F'=\frac{M'}{M}\cdot \frac{R^{2}}{R'^{2}}\cdot F.\]

For the Moon, for example, we have approximately
\[\frac{M'}{M}=\frac{1}{88},\quad \frac{R}{R'}=\frac{11}{3},\]
from which
\[F'=\frac{11}{72}\cdot F=\frac{1}{6\cdot 55}\cdot F\]
follows.

For the Sun, \(\frac{M'}{M}=357922\), \(\frac{R}{R'}=\frac{1}{112}\), and hence
\[F'=28\cdot 53\cdot F.\]

So in the first second a body falls \(\frac{15\cdot 12}{6\cdot 55}=2\cdot 31\) feet on the Moon and \(28\cdot 53\times 15\cdot 12=431\cdot 4\) feet on the Sun. --- A body that weighs \(6\frac{1}{2}\) pounds here presses no harder on the Moon than a weight of \(1\) pound does here, and a weight of \(1\) pound bears down on the Sun just as heavily as one of \(28\frac{1}{2}\) pounds does here.

\ShortRule
\Head{\HeadMark{1-h522}{Fifth Chapter. General Laws of Motion in a System of Attracting Bodies}Fifth Chapter.\NL General Laws of Motion in a System of Attracting Bodies.}
\SecKey{1-s73}§ 73. We have already pointed out that because all bodies attract one another, the planets in their motions around the Sun do not follow the laws Kepler discovered with perfect exactness. They could do so only if the mass of each planet were infinitely small compared with the mass of the Sun. For then we could treat the effects of the planets on the Sun and on each other as vanishing in comparison with the effect of the Sun on the planets. Apart from a presumed common motion of the whole system, the Sun would then remain at rest and the planets would move around it in perfect ellipses. But since \NFolio{MB4}{124}the masses of the planets, though very small, are still not quite imperceptible compared with the mass of the Sun, the Sun cannot remain at rest and the planets' paths cannot be exactly elliptic.

However complicated the motions of the Sun and the planets, as well as of the secondary planets accompanying the latter, may in fact be when taken in full detail, mechanics lets us state some general laws they always follow with the greatest exactness. They would follow these laws even if the attractive force depended on the distance in some way other than inverse proportionality to its square. The next few sections will acquaint us with these laws.

\Head{\HeadMark{1-h525}{I. The Principle of Conservation of the Center of Gravity}I. The Principle of Conservation of the Center of Gravity.}
\SecKey{1-s74}§ 74. The concept and the principal properties of the center of gravity follow very simply from the theory of the composition of line segments. Since the propositions of dynamics set out at the beginning of the first section were developed from the same theory, before proceeding to the principle named in the heading I think it fitting to show how the theory of the center of gravity, too, can be founded on it, even though I may assume that my readers already know its main propositions.

1) If \(S\) is the midpoint between two points \(A\) and \(B\), then the line segments \(SA\) and \(SB\) are equal and opposite, so the line segment composed of them is zero. And conversely, if a point \(S\) is so placed relative to two other points \(A\) and \(B\) that composing \(SA\) and \(SB\) gives zero, then it is the midpoint of \(AB\).

Similarly, we may call a point \(S\) the \Sp{center of a system} of three or more points \(A\), \(B\), \(C\), \(\ldots\) if it is so placed relative to them that the line segment composed of the line segments \(SA\), \(SB\), \(SC\), \(\ldots\) is zero. That is, the end of the broken line formed by this composition (\Go{en-1-s2}{§ 2}) coincides with its starting point, thus making a closed polygon.

2) \emph{A system of several points can have no more than one center, just like a system of only two points.} For suppose, if it were possible, that the \(n\) points \(A\), \(B\), \(C\), \(\ldots\) had a second center \(S'\) besides \(S\). Now \(S'A\) is \NFolio{MB4}{125}composed of \(S'S\) and \(SA\) (\Go{en-1-s2}{§ 2}, \emph{a}), or, as we will write it for brevity and clarity,
\[S'A\equiv S'S+SA,\]
where the sign (\(\equiv\)) used in place of (\(=\)) indicates that the addition or composition indicated by (\(+\)) is to be carried out in the geometric sense as distinct from the arithmetic sense, that is, with the positions of the line segments being composed also taken into account (cf. \Go{en-1-s22}{§ 22}, Remark). Likewise,
\[S'B\equiv S'S+SB,\quad S'C\equiv S'S+SC,\quad \text{etc.}\]

If we add all these formulas, as the nature of geometric composition allows, we get
\[S'A+S'B+\ldots\equiv n\cdot S'S+SA+SB+\ldots..\]

But since \(S\) is supposed to be the center of \(A\), \(B\), \(\ldots\), the line segment composed of \(SA\), \(SB\), \(\ldots\) is zero, or
\[SA+SB+SC+\ldots\equiv 0.\]

With this the previous formula reduces to
\[\EqKey{en-eq-532-n}S'A+S'B+\ldots\equiv n\cdot S'S.\tag{\(n\)}\]
That is, composing the line segments drawn from \(S'\) to the points of the system gives \(n\) times the line segment drawn from \(S'\) to the center \(S\) of the system. So it does not give zero, as it would have to if \(S'\) were also a center.

3) Now add any further points \(A'\), \(B'\), \(\ldots\) to the \(n\) points \(A\), \(B\), \(\ldots\) whose center is \(S\), and let \(S'\) be the center of all these points \(A\), \(B\), \(\ldots\), \(A'\), \(B'\), \(\ldots\). First, the relation \Go{en-eq-532-n}{(\(n\))} holds for the points \(A\), \(B\), \(\ldots\) alone, and then we also have
\[S'A+S'B+\ldots+S'A'+S'B'+\ldots\equiv 0,\]
which by \Go{en-eq-532-n}{(\(n\))} reduces to
\[n\cdot S'S+S'A'+S'B'+\ldots\equiv 0.\]
If we imagine the sum \(S'S+S'S+\ldots\) of \(n\) terms written in place of \(n\cdot S'S\) in this formula, it expresses that \(S'\) is also the center of \(A'\), \(B'\), \(\ldots\) and of \(n\) points gathered at \(S\). That is,

\emph{The center of a system of points remains unchanged if we let some of the points come together at the center they have by themselves.}

4) If the system consists of \(p+q\) points, of which \(p\) are gathered at \(P\) \NFolio{MB4}{126}and \(q\) at \(Q\), and \(S\) is the center of the system, then we must have
\[p\cdot SP+q\cdot SQ\equiv 0.\]
In other words, \(p\) times the line segment \(SP\) and \(q\) times the line segment \(SQ\) must be equal and opposite. So if the points \(P\), \(Q\) and the numbers \(p\), \(q\) are given, we will find \(S\) by dividing the line segment \(PQ\) at \(S\) so that
\[PS:SQ=q:p.\]

\SecKey{1-s75}§ 75. With the last two propositions of the previous section it is always easy to determine the center of any number of points. To find the center of three points \(A\), \(B\), \(C\) (\Go{en-fig-MB4_126.27}{Fig. 27}), first bisect \(AB\) at \(S'\). The center \(S''\) of \(A\), \(B\), \(C\) is then the same as the center of \(C\) and of two points gathered at \(S'\). It is therefore found by dividing \(S'C\) at \(S''\) in the ratio \(1:2\).

If we add a fourth point \(D\) to \(A\), \(B\), \(C\), the center of all four is the same as the center of \(D\) and of three points coinciding at \(S''\). So we find it by dividing \(S''D\) in the ratio \(1:3\), and so on for more points.

\Figs{\OneFig{MB4_126.27}{27}}
The order, incidentally, in which we consider the points of a system one by one to find its center is arbitrary, since the system has no more than one center.

The center of a system can also be found very simply using coordinates. To understand this procedure, however, we must first introduce a few propositions about projections.

Let \(A\), \(B\), \(C\), \(\ldots\) be several points in space. Project them either along parallel lines onto a plane or along parallel planes onto a straight line, and call the projected points \(A'\), \(B'\), \(C'\), \(\ldots\). It is then clear from the most elementary facts that in either case, if \(AB\equiv CD\), then \(A'B'\equiv C'D'\) as well. In other words, \emph{if two line segments are equal and parallel, so are their projections.}

\emph{If, further, a line segment \(GH\) is composed of several other line segments \(AB\), \(CD\), \(EF\), then the projection of the first is also composed of the projections \NFolio{MB4}{127}of the others.} For imagine moving each of the line segments \(AB\), \(CD\), \(EF\) parallel to itself until \(A\) coincides with \(G\), \(C\) with \(B\) and \(E\) with \(D\). Then by hypothesis \(F\) must also coincide with \(H\). In this position the four line segments form a closed quadrilateral, and their projections do the same, and so the projection of \(GH\) is composed of the projections of the other three. The same relation between the projections must therefore have held when the line segments were in their original positions, since by the previous proposition moving the line segments parallel to themselves did not change the direction or magnitude of their projections.

It follows at once that if the composition of several line segments gives zero, the composition of their projections also reduces to zero. Thus if
\[SA+SB+SC+\ldots\equiv 0,\]
then also
\[S'A'+S'B'+S'C'+\ldots\equiv 0.\]
That is, \emph{the projection \(S'\) of the center \(S\) of several points \(A\), \(B\), \(C\), \(\ldots\) is also the center of the projections \(A'\), \(B'\), \(C'\), \(\ldots\) of those points.}

Now add a system of three coordinate axes \(X\), \(Y\), \(Z\) and let the coordinates relative to it be \(\sigma\), \(\sigma'\), \(\sigma''\) for \(S\), \(\alpha\), \(\alpha'\), \(\alpha''\) for \(A\), \(\beta\), \(\beta'\), \(\beta''\) for \(B\), etc. Take \(S'\), \(A'\), \(B'\), \(\ldots\), further, as the projections of \(S\), \(A\), \(B\), \(\ldots\) onto \(X\) along planes parallel to \(YZ\). Then if \(O\) denotes the origin of the coordinates, or the common intersection of \(X\), \(Y\), \(Z\), we have
\[OS'=\sigma,\quad OA'=\alpha,\quad OB'=\beta,\quad \text{etc.;},\]
and hence
\[S'A'=\alpha-\sigma,\quad S'B'=\beta-\sigma,\quad \text{etc.}\]
Since the latter line segments all lie on the same straight line \(X\), the line segment composed of them equals their algebraic sum, hence
\[=(\alpha+\beta+\ldots)-n\sigma,\]
where \(n\), as before, is the number of points \(A\), \(B\), \(\ldots\). Since this sum must be zero, we get
\[\sigma=\frac{1}{n}(\alpha+\beta+\ldots).\]

Now precisely the same relation must also hold among the coordinates relative to each of the other two axes, so \NFolio{MB4}{128}\[\sigma'=\frac{1}{n}(\alpha'+\beta'+\ldots)\text{ and }\sigma''=\frac{1}{n}(\alpha''+\beta''+\ldots),\]
which gives the coordinates of the center.

If the system consists of \(a+b+\ldots\) points, with \(a\) gathered at \(A\), \(b\) at \(B\), etc., then by the same formulas the coordinates of the center \(S\) are
\[\begin{gathered} \sigma=\frac{a\alpha+b\beta+\ldots}{a+b+\ldots},\quad \sigma'=\frac{a\alpha'+b\beta'+\ldots}{a+b+\ldots}, \\ \sigma''=\frac{a\alpha''+b\beta''+\ldots}{a+b+\ldots}. \end{gathered}\]

Note also that for this system the geometric relation between \(S\), \(A\), \(B\), \(\ldots\) is expressed by the formula
\[a\cdot SA+b\cdot SB+\ldots\equiv 0.\]

\SecKey{1-s76}§ 76. Now let the \(n\) points \(A\), \(B\), \(C\), \(\ldots\) begin to move arbitrarily, and let us try to determine how the motion of their center \(S\) depends on their motions. To that end, let \(S_0\), \(A_0\), \(B_0\), \(C_0\), \(\ldots\) and \(S_1\), \(A_1\), \(B_1\), \(C_1\), \(\ldots\) be the positions that \(S\), \(A\), \(B\), \(C\), \(\ldots\) occupy at two arbitrary instants \(T_0\) and \(T_1\). Now however the four points \(A_0\), \(S_0\), \(S_1\), \(A_1\) may lie, we have (\Go{en-1-s2}{§ 2}, \emph{a})
\[A_0A_1\equiv A_0S_0+S_0S_1+S_1A_1,\]
and likewise
\[\begin{gathered} B_0B_1\equiv B_0S_0+S_0S_1+S_1B_1, \\ C_0C_1\equiv C_0S_0+S_0S_1+S_1C_1, \\ \text{etc.} \end{gathered}.\]

Add these \(n\) formulas and note that since \(S\) is to be the center of \(A\), \(B\), \(C\), \(\ldots\) at every instant, we have
\[S_1A_1+S_1B_1+S_1C_1+\ldots\equiv 0\text{ and }S_0A_0+S_0B_0+\ldots\equiv 0,\]
and so also
\[A_0S_0+B_0S_0+C_0S_0+\ldots\equiv 0.\]
This gives
\[\EqKey{en-eq-549-a}A_0A_1+B_0B_1+C_0C_1+\ldots\equiv n\cdot S_0S_1.\tag{\(a\)}\]

To understand what this result means, imagine adding a point \(P\) whose motion is composed of the motions of \(A\), \(B\), \(C\), \(\ldots\). By the definition of compound motion in \Go{en-1-s6}{§ 6}, we have for the instants \(T_0\) and \(T_1\) \NFolio{MB4}{129}\[P_0P_1\equiv A_0A_1+B_0B_1+C_0C_1+\ldots,\]
and hence by \Go{en-eq-549-a}{(\(a\))} also
\[P_0P_1\equiv n\cdot S_0S_1\equiv S_0S_1+S_0S_1+\ldots..\]

So the motion composed of the motions of the \(n\) points \(A\), \(B\), \(C\), \(\ldots\) equals the motion we get by composing \(n\) copies of the motion of the center \(S\) of the \(n\) points, since both equal the motion of \(P\). Or briefly, \(n\) times the motion of \(S\) is composed of the motions of \(A\), \(B\), \(C\), \(\ldots\).

It follows further that at every instant the velocity composed of the velocities of \(A\), \(B\), \(C\), \(\ldots\) and \(n\) times the velocity of \(S\) have the same direction and magnitude, namely the direction and magnitude of the velocity of \(P\) at that instant (\Go{en-1-s12}{§ 12}). That is, \(n\) times the velocity of \(S\) is composed of the velocities of \(A\), \(B\), \(C\), \(\ldots\). And the same holds word for word for the accelerating forces that produce the motions of \(S\), \(A\), \(B\), \(C\), \(\ldots\) (\Go{en-1-s24}{§ 24}).

Let us now think of \(A\), \(B\), \(C\), \(\ldots\) as the centers of subsystems of \(a\), \(b\), \(c\), \(\ldots\) points, respectively, instead of as individual points of the system. Let the whole system be composed of these subsystems and call its center \(S\), as before. If all these \(a+b+c+\ldots\) points now take on arbitrary motions, and \(A\), \(B\), \(C\), \(\ldots\) and \(S\) thus also start to move, the motion of \(S\) will depend on the motions of \(A\), \(B\), \(C\), \(\ldots\) in such a way that for any two instants \(T_0\) and \(T_1\) we have
\[\EqKey{en-eq-553-aS}a\cdot A_0A_1+b\cdot B_0B_1+\ldots\equiv(a+b+\ldots)S_0S_1.\tag{\(a^{*}\)}\]

This is immediately clear from \Go{en-1-s74}{§ 74}, 3). We find the same position, and therefore the same motion, for \(S\) if we suppose the \(a\) points with center \(A\) gathered at \(A\), the next \(b\) points likewise gathered at their center \(B\), and so forth, and let them move on together like this with \(A\), \(B\), \(\ldots\). For on this assumption \Go{en-eq-553-aS}{(\(a^{*}\))} expresses the same relation for the system of \(a+b+c+\ldots\) points as \Go{en-eq-549-a}{(\(a\))} expressed above for the system of \(n\) points.

But from \Go{en-eq-553-aS}{(\(a^{*}\))} we conclude just as we did before from \Go{en-eq-549-a}{(\(a\))} that \((a+b+\ldots)\) times the motion of \(S\) is composed of \(a\) times the motion of \(A\), \(b\) times the motion of \(B\), and so forth. The same relation holds among the corresponding multiples of the velocities \NFolio{MB4}{130}of \(S\), \(A\), \(B\), \(\ldots\), and among the corresponding multiples of the forces that produce these motions.

\SecKey{1-s77}§ 77. \Sp{Additions}. \emph{a}) By what precedes, the motion of a point \(P\) is said to be \(a\) times the motion of another point \(A\) if it is composed of \(a\) motions equal to one another and to the motion of \(A\), and if, therefore, for any two instants \(T_0\) and \(T_1\),
\[P_0P_1\equiv a\cdot A_0A_1.\]
Here the number \(a\) is a positive integer. But we soon see that the definition given by the last formula applies without contradiction even when \(a\) is any positive fraction or even a negative integer or fraction. In this last case the line segments \(A_0A_1\) and \(P_0P_1\) must always point in opposite directions.

Suppose that in this more general sense \(a\) times the motion of \(A\) is equal to \(b\) times the motion of \(B\). Then for any three instants \(T_0\), \(T_1\) and \(T_2\) we have
\[a\cdot A_0A_1\equiv b\cdot B_0B_1\text{ and }a\cdot A_1A_2\equiv b\cdot B_1B_2.\]

The triangles \(A_0A_1A_2\) and \(B_0B_1B_2\) (\Go{en-fig-MB4_130.28}{Fig. 28}) are therefore similar in the ratio \(b:a\) and are in directly or oppositely similar positions according as the scale factor \(b:a\) is positive or negative. Since this also holds for any other three instants, we conclude:

\emph{If \(a\) times the motion of \(A\) equals \(b\) times the motion of \(B\), the paths of \(A\) and \(B\) themselves are similar in the ratio \(b:a\) and lie in directly or oppositely similar positions according as \(b:a\) is positive or negative, and \(A\) and \(B\) are at similarly situated points of their paths at every instant.}

\Figs{\OneFig{MB4_130.28}{28}}
A further consequence is \emph{that the velocities of \(A\) and \(B\) are also in the ratio of \(b\) to \(a\) and have the same or opposite directions according as \(b:a\) is positive or negative. And the same holds for the forces that produce the motions of \(A\) and \(B\).} For if we take \(T_0T_1\) and \(T_1T_2\) to be two equal elements of time, the forces acting at time \(T_1\) \NFolio{MB4}{131}and the velocities at that time are simply line segments determined in the same way from the figures \(A_0A_1A_2\) and \(B_0B_1B_2\), which are similar in the ratio \(b:a\) and similarly situated. The line segments must therefore likewise be in the ratio \(b:a\) to one another and have similar, that is, parallel, positions.

\emph{b}) If the motions of two points \(A\) and \(B\) are in the ratio \(1:-1\) and are thus equal and opposite, so that for any two instants \(A_0A_1\equiv B_1B_0\), then the motion composed of them is zero, and hence so is the motion of the midpoint of \(A\) and \(B\). That is, the midpoint is at rest.

If \(a\) and \(b\) are positive integers and \(a\) times the motion of \(A\) is equal and opposite to \(b\) times the motion of \(B\), then for the same reason the center of \(A\) and \(B\) must be at rest, provided that \(A\) is taken as a point counted \(a\) times and \(B\) as a point counted \(b\) times. That is,

\emph{If the motions of two points \(A\) and \(B\) stand in the numerical ratio \(-b:a\), then all successive positions of the line segment \(AB\) intersect at one and the same point \(S\), where they are divided in the ratio \(b:a\).}

We readily see that this proposition also holds if the ratio \(-b:a\) is irrational, as well as when it is positive, in which case \(S\) lies outside the interval between \(A\) and \(B\). We also see that this point \(S\) in every case has a similar position relative to the two curves described by \(A\) and \(B\).

\emph{c}) Two \Sp{motions} that stand in a numerical ratio to one another in the way just explained may more aptly be said to be \Sp{similar} in that ratio. Further, just as by \Go{en-1-s4}{§ 4} \(A\) has the same motion relative to \(F\) as \(B\) has relative to \(G\) when \(FA\equiv GB\) always holds, we may call the \Sp{relative motions} of \(A\) with respect to \(F\) and of \(B\) with respect to \(G\) \Sp{similar} in the ratio \(b:a\) when we always have
\[a\cdot FA\equiv b\cdot GB.\]
If \(F\) and \(G\) are fixed points, the absolute motions of \(A\) and \(B\) are also similar in the same ratio.

So, for example, the motions of a point counted \(a\) times and a point counted \(b\) times about their center are always similar in the ratio \(-b:a\). If the center is at rest, their absolute motions are similar as well.

\NFolio{MB4}{132}\Sp{Remark}. From what precedes, we see how all four operations of arithmetic can be applied to the concept of motion. The \Sp{addition} or composition of motions has already been explained in \Go{en-1-s6}{§ 6}. To \Sp{subtract} the motion of a point \(B\) from that of a point \(A\) simply means determining the motion of a point \(C\) that we must add to the motion being subtracted to get back to the original motion. So for any two instants we must have
\[A_0A_1\equiv B_0B_1+C_0C_1,\]
which may also be written
\[A_0A_1-B_0B_1\equiv C_0C_1\text{ or }A_0A_1+B_1B_0\equiv C_0C_1.\]
--- The \Sp{multiplication} of a motion by any real number has been explained above. To \Sp{divide} a motion by a number \(a\) is the same as multiplying it by the number \(\frac{1}{a}\).

\SecKey{1-s78}§ 78. The center of a system of material points all having equal masses is called the \Sp{center of gravity of the system}.

We can always think of a material body of finite extent as an aggregate of particles all equal in mass and so small that their dimensions are insignificant compared with those of the body, so that the particles themselves may be treated as material points. The center of all these particles is to be called \Sp{the center of gravity of the body}.

For a sphere with equal densities at equal distances from its center, the center of gravity coincides with the center. For the particles of equal mass into which we imagine dividing such a sphere may be grouped in pairs so that the two particles in each pair have the center of the sphere midway between them. The center of all the pairs taken together will therefore also coincide with the center of the sphere. --- In the same way, any other body that has a center of figure and whose mass is distributed symmetrically about that point will have the same point as its center of gravity. In particular, for every celestial body (\Go{en-1-s69}{§ 69}) its geometric center and its center of gravity must therefore be one and the same point.

Let \(A\), \(B\), \(C\), \(\ldots\) be the centers of gravity of several bodies. Imagine these bodies divided into infinitely small particles of equal mass, with the first consisting of \(a\) such particles, the second of \(b\), the third of \(c\), and so on. The numbers \(a\), \(b\), \(c\), \(\ldots\) are therefore in the same ratio as the masses of the bodies. To find the center of gravity \(S'\) of all the particles in the first two bodies, or, more briefly, their common \NFolio{MB4}{133}center of gravity, we must by \Go{en-1-s74}{§ 74}, 3) and 4) divide the line segment \(AB\) at \(S'\) in the ratio \(b:a\). In other words, \emph{the common center of gravity of two bodies lies on the straight line joining their individual centers of gravity and divides it in the inverse ratio of the masses of the bodies.}

We can then treat the first two bodies as a single body with center of gravity \(S'\) and mass consisting of \(a+b\) particles. We will thus find the common center of gravity \(S''\) of the first three bodies by dividing \(S'C\) at \(S''\) in the ratio \(c:a+b\), that is, in the ratio of the mass of the third body to the sum of the masses of the first two, and so on for more bodies. The center of gravity thus found, however, will always be the same whatever order we consider the bodies in. For neither an individual body nor a system of bodies can have more than one center of gravity, just as a system of points cannot have more than one center.

\Sp{Addition}. Instead of this graphical procedure for finding the center of gravity \(S\), we can also use the formulas developed in \Go{en-1-s75}{§ 75} to calculate the coordinates of \(S\) from those of \(A\), \(B\), \(\ldots\). It goes without saying that in these formulas we now take the coefficients \(a\), \(b\), \(\ldots\) to be the masses of the bodies.

It is just as clear that, if we take \(a\), \(b\), \(\ldots\) in the same sense, the formula
\[a\cdot SA+b\cdot SB+\ldots\equiv 0\]
set up in \Go{en-1-s75}{§ 75} for the center holds for the center of gravity, and that, just as we found there for the center, the projection of the center of gravity of a system of bodies, whether onto a plane or onto a straight line, is the center of gravity of the projected bodies.

\SecKey{1-s79}§ 79. Let \(A\), \(B\), \(C\), \(\ldots\) again denote the centers of gravity of several bodies consisting of \(a\), \(b\), \(c\), \(\ldots\) particles, respectively, all of equal mass. For arbitrary motions of these bodies, \((a+b+c+\ldots)\) times the motion of their common center of gravity \(S\) is composed of \(a\) times the motion of \(A\), \(b\) times the motion of \(B\), \(c\) times the motion of \(C\), and so on (\Go{en-1-s76}{§ 76}). Or, since only the ratios among the numbers \(a\), \(b\), \(c\), \(\ldots\) matter here, and they are in the same ratio as the masses of the bodies:

\emph{For a system of bodies moving arbitrarily, the motion of their common center of gravity multiplied by the} \NFolio{MB4}{134}\emph{sum of their masses is composed of the motions of the centers of gravity of the individual bodies multiplied by their respective masses.}

And the same relation that holds among the motions of the centers of gravity also holds among their velocities and their accelerating forces. But since the product of the mass and the accelerating force is called the moving force (\Go{en-1-s61}{§ 61}), we can also express our proposition, as far as the forces are concerned, as follows.

\emph{The center of gravity of a system of bodies moving in any manner moves as if the masses of the bodies were concentrated at it and a moving force composed of those producing the motions of the bodies themselves acted on this combined mass.} Or, what amounts to the same thing, \emph{the center of gravity moves as if forces equal and parallel to the moving forces of the bodies acted on the mass concentrated at it.}

\Sp{Corollaries}. \emph{a}) \emph{The center of gravity of several bodies moving uniformly in straight lines either moves uniformly in a straight line as well or is at rest.} For since the velocity of each body is to have the same direction and magnitude at all times, the velocity composed of these velocities multiplied by their respective masses must also be constant in direction and magnitude. In the special case where the composition gives zero, the center of gravity is at rest.

\emph{b}) Since in a system of bodies that attract one another the moving forces with which any two are driven toward one another are equal and opposite (\Go{en-1-s61}{§ 61}), they do not change the motion of the center of gravity. We therefore conclude:

\emph{The center of gravity of a system of bodies acted on only by their mutual attractions either moves uniformly in a straight line or is at rest.}

This proposition, which, incidentally, must hold for bodies that repel one another just as for bodies that attract one another, is called \Sp{the principle of conservation of the center of gravity}. By this principle we can treat the motion of the center of gravity of all bodies belonging to our solar system as uniform and in a straight line, at least for a long time to come. For the forces with which these bodies may be attracted by other suns are so small, given the immense distances from us to those suns, that their effects may become perceptible to us only \NFolio{MB4}{135}after thousands of years. Up to now, at least, barely a trace of the direction in which our solar system is moving has been discernible.

\emph{c}) If several bodies attracting one another, and therefore also their center of gravity, are initially at rest, the center of gravity will remain at rest during the ensuing motions produced by the attraction, and the bodies, drawn closer and closer together by their attraction, will ultimately all meet there at the same time.

\SecKey{1-s80}§ 80. It will be worth illustrating the principle of the center of gravity with the simplest possible case, a system of just two bodies. Let us first suppose that they do not attract one another and that their centers of gravity, call them \(A\) and \(B\), therefore move uniformly in straight lines. Let a point \(D\) have the same motion relative to a fixed point \(C\) (\Go{en-fig-MB4_135.29}{Fig. 29}), chosen arbitrarily, as \(B\) has relative to \(A\), so that \(CD\equiv AB\) always holds (\Go{en-1-s4}{§ 4}). Since no forces are to act on \(A\) and \(B\), the force in the motion of \(D\) is also zero (\Go{en-1-s24}{§ 24}, \emph{a}), and this motion too is therefore uniform and in a straight line. The line segment \(CD\) thus describes a plane, and the line segment \(AB\equiv CD\) is always parallel to this plane. Hence,

\Figs{\OneFig{MB4_135.29}{29}}
\emph{If two points \(A\) and \(B\) move uniformly in straight lines, the straight line joining them is always parallel to one and the same plane.}

To determine the position of this plane, let \(A_0\), \(B_0\) and \(A_1\), \(B_1\) be the positions of \(A\), \(B\) at any two instants \(T_0\) and \(T_1\). The required plane must be so placed that it is parallel to both \(A_0B_0\) and \(A_1B_1\), two successive positions of \(AB\).

If we set \(T_0T_1\) equal to the unit of time, \(A_0A_1\) and \(B_0B_1\) represent the velocities of \(A\) and \(B\). And if we also take \(CD_0\equiv A_0B_0\) and \(CD_1\equiv A_1B_1\), then \(D_0D_1\) is the velocity of \(D\), or likewise of \(B\) in its motion relative to \(A\).

Let \(a\) and \(b\) be the masses of the two bodies and \(S\) their common center of gravity. Then if we divide \(A_0B_0\) at \(S_0\), \(A_1B_1\) at \NFolio{MB4}{136}\(S_1\), and so forth, in the ratio \(b:a\), \(S_0\), \(S_1\), etc. are the positions of \(S\) at instants \(T_0\), \(T_1\), etc. Since \(A\) and \(B\) move uniformly in straight lines, \(S\) also moves uniformly in a straight line (\Go{en-1-s79}{§ 79}, \emph{a}). Taken together with the preceding facts, this gives the following geometric propositions.

\emph{If two line segments \(A_0A_2\) and \(B_0B_2\) are divided at \(A_1\) and \(B_1\) in equal ratios (\(=T_0T_1:T_1T_2\)), the three line segments \(A_0B_0\), \(A_1B_1\), \(A_2B_2\) are parallel to one and the same plane.}

\emph{Any three points \(S_0\), \(S_1\), \(S_2\) that divide these three line segments in equal ratios (\(=b:a\)) lie on a straight line, in such a way that \(S_0S_2\) is divided at \(S_1\) in the same ratio as \(A_0A_2\) at \(A_1\) or \(B_0B_2\) at \(B_1\).}

\emph{The three line segments \(A_0A_2\), \(B_0B_2\) and \(S_0S_2\) are likewise parallel to one and the same plane.}

The third proposition follows from the first, since \(A_0B_0\) and \(A_2B_2\) are divided at \(S_0\) and \(S_2\) in equal ratios\Fn{These propositions arise from the uniform straight-line motion of two bodies and their center of gravity. As we see, they also contain the basic properties of the hyperbolic paraboloid, or the surface generated by a straight line that moves parallel to a plane while always intersecting the same two straight lines.}.

\SecKey{1-s81}§ 81. Let us now suppose that the two bodies with centers of gravity \(A\) and \(B\) and masses \(a\) and \(b\) attract one another according to Newton's law, and thus that the forces
\[\frac{Kb}{AB^{2}}\text{ and }\frac{Ka}{AB^{2}}\]
act on \(A\) and \(B\), directed toward \(B\) and \(A\), respectively. At time \(T_0\) let \(A_0\) and \(B_0\) be the positions of \(A\) and \(B\), and \(A_0A_1\) and \(B_0B_1\) their velocities. To determine from these (\Go{en-1-s25}{§ 25}) the motions of \(A\) and \(B\), suppose as before that a point \(D\) has the same motion about a fixed point \(C\) as \(B\) has relative to \(A\), and determine \(D_0\) and \(D_1\) by setting
\[CD_0\equiv A_0B_0\text{ and }CD_1\equiv A_1B_1.\]
Thus at time \(T_0\), \(D_0\) is the position and \(D_0D_1\) the velocity of \(D\). The force acting on \(D\) (\Go{en-1-s65}{§ 65})
\[=\frac{K(a+b)}{AB^{2}}=\frac{K(a+b)}{CD^{2}}\]
\NFolio{MB4}{137}and is directed toward \(C\). The point \(D\) therefore describes, with a constant areal velocity equal to \(CD_0D_1\), a conic section with \(C\) as one focus. The line \(D_0D_1\) is tangent to the conic at \(D_0\), where \(D\) is at time \(T_0\), and the semilatus rectum of the conic (\Go{en-1-s55}{§ 55})
\[=\frac{cc}{Trr}=\frac{cc}{K(a+b)}=\frac{(2\cdot CD_0D_1)^{2}}{K(a+b)}.\]

We may therefore regard the position of \(D\) as known at every instant. The same holds for the position of the center of gravity \(S\) of the two bodies. For \(S\) moves uniformly in a straight line, and its motion is found from the positions \(A_0\), \(B_0\) of \(A\), \(B\) and their velocities \(A_0A_1\), \(B_0B_1\) at time \(T_0\) exactly as in \Go{en-1-s80}{§ 80}, since their mutual attraction has no effect on its motion.

But with the positions of \(D\) and \(S\) we also find those of \(A\) and \(B\) at once. For since \(AB\equiv CD\) and since \(S\) divides the line segment in the ratio \(b:a\), we need only set
\[SA\equiv\frac{b}{a+b}DC\text{ and }SB\equiv\frac{a}{a+b}CD.\]

The motions of \(A\) and \(B\) relative to \(S\) are therefore similar to one another and to the motion of \(D\) relative to \(C\), or of \(B\) relative to \(A\), in the ratios \(-b:a:a+b\) (\Go{en-1-s77}{§ 77}, \emph{c}). To picture these motions, imagine a plane drawn through \(S\) parallel to \(CD_0D_1\). As it moves uniformly in a straight line with \(S\), remaining parallel to itself, \(A\) and \(B\) move in it about the point \(S\) between them as their common focus, in similar but oppositely situated conic sections whose dimensions are in the inverse ratio of the masses of \(A\) and \(B\).

\Head{\HeadMark{1-h599}{II. The Principle of Conservation of Areas}II. The Principle of Conservation of Areas.}
\SecKey{1-s82}§ 82. This principle generalizes the proposition already proved in \Go{en-1-s37}{§ 37} that the areal velocity of a body's radius vector is unchanged by a force acting in the direction of the radius. To develop the principle in full generality, let us first imagine a body \(A\) moving uniformly in a straight line and refer this motion \NFolio{MB4}{138}to a fixed point \(O\) (\Go{en-fig-MB4_138.30}{Fig. 30}) chosen anywhere. Since the areas of triangles of the same height are proportional to their bases, in the motion we are imagining the radius \(OA\) drawn from \(O\) to the body will sweep out areas proportional to time. In each unit of time it sweeps out an area equal to \(OFG\) if \(FG\) is the path described by \(A\) in a unit of time. In other words, \(OFG\) will be the constant areal velocity of the radius if \(FG\) is the constant velocity of the body.

\Figs{\OneFig{MB4_138.30}{30}}
Now suppose that when the body reaches \(F\) it receives an impulse that imparts to it a velocity \(\equiv FH\) lying in the plane \(OFG\). Construct the parallelogram \(HFGI\). From the instant of the impulse, \(FI\) is the velocity of the body and \(OFI\) is the areal velocity of the radius. But by \Go{en-1-s37}{§ 37}, \emph{b}), \emph{with due regard for the signs}, which must never be overlooked in what follows either, the triangle is given by
\[OFI=OFG+OFH.\]
That is, the new areal velocity is the sum of the initial one and the one that would arise from the impulse alone.

\Sp{Addition}. Draw any further line segment \(FK\) from \(F\) in the plane \(OFG\) and construct the parallelogram \(IFKL\). Then the triangle is given by
\[OFL=OFI+OFK=OFG+OFH+OFK.\]
Here \(FL\) is composed of \(FI\) and \(FK\), that is, of \(FG\), \(FH\) and \(FK\), since \(FI\) is composed of \(FG\) and \(FH\). Thus if, among several coplanar line segments issuing from a point \(F\), one, \(FL\), is composed of the others \(FG\), \(FH\), \(FK\), then of the triangles with these segments as bases and an arbitrary point \(O\) of the plane as their common vertex, the one on the first segment equals the sum of those on the other segments. --- If composing the line segments \(FG\), \(FH\), \(\ldots\) gives zero, the sum of the triangles \(OFG\), \(OFH\), \(\ldots\) is likewise zero.

\SecKey{1-s83}\NFolio{MB4}{139}§ 83. Let us now consider two bodies \(A\) and \(B\) moving uniformly in straight lines in a plane. Let \(FG\) and \(PQ\) (\Go{en-fig-MB4_139.31}{Fig. 31}) be their velocities, and hence \(OFG\) and \(OPQ\) their areal velocities with respect to an arbitrary point \(O\) of the plane. Further, let \(F\) and \(P\) be two simultaneous positions of the bodies. On reaching these positions they are to receive two (statically) equal impulses in directly opposite directions, that is, impulses that impart to them velocities \(FH\) and \(PR\) directed along \(FP\) and \(PF\) and inversely proportional to the masses \(a\) and \(b\) of \(A\) and \(B\). From the instant of the impulses onward, by \Go{en-1-s82}{§ 82} the areal velocities
\[=OFG+OFH\text{ and }=OPQ+OPR.\]
But in absolute value the triangles \(OFH\) and \(OPR\) are in the ratio
\[FH:PR=b:a,\]
and they have opposite signs because \(FH\) and \(PR\) point in opposite directions. We therefore have
\[a\cdot OFH+b\cdot OPR=0\]
and hence
\[a(OFG+OFH)+b(OPQ+OPR)=a\cdot OFG+b\cdot OPQ.\]
In other words, the sum of the areal velocities, each multiplied by the mass of its body, is unchanged by the impulses.

\Figs{\OneFig{MB4_139.31}{31}}
This sum will likewise stay the same if the bodies receive several more pairs of equal and directly opposite impulses, simultaneous each time, and hence if they attract one another as well (cf. \Go{en-1-s61}{§ 61}). So if we have two bodies moving in a plane, acted on by no continuous forces other than their mutual attraction, and if we multiply the areal velocity of each with respect to any fixed point of the plane by its mass, the sum of the products remains constant throughout the motion, however the attraction depends on the distance between the bodies. Or, in other words, since every quantity changing at a constant rate increases or decreases in proportion to time:

\NFolio{MB4}{140}\emph{The sum of the areas swept out from any given time onward by the radii of the two bodies and multiplied by their masses grows in proportion to time.}

\SecKey{1-s84}§ 84. The result of \Go{en-1-s83}{§ 83} is easily extended to three or more bodies moving in a plane. For suppose first that the three bodies \(A\), \(B\), \(C\) do not attract one another, so that each moves uniformly in a straight line. The areal velocities of the radii \(OA\), \(OB\), \(OC\) are then each constant, and so is the sum of their products with the respective masses of the bodies. And by \Go{en-1-s83}{§ 83} this sum will stay unchanged if any two of the three bodies are given two simultaneous, equal and directly opposite impulses. Thus it remains unchanged when such impulses are repeated, whether for the same pair of bodies or for different pairs in succession, and hence also when the three bodies attract one another. For we can plainly also picture the mutual attraction of \(A\), \(B\) and \(C\) as follows. In successive, infinitely small intervals, equal impulses drive first, say, \(A\) and \(B\) toward each other, then \(A\) and \(C\), then \(B\) and \(C\), then \(A\) and \(B\) again, and so on in this order.

The proof proceeds in a similar way when still more bodies attract one another.

\SecKey{1-s85}§ 85. If the bodies \(A\), \(B\), \(C\), \(\ldots\) that attract one another do not move in a plane, let \(A'\), \(B'\), \(C'\), \(\ldots\) be bodies equal to them in mass that move in an arbitrarily chosen plane as the orthogonal projections of \(A\), \(B\), \(C\), \(\ldots\) onto that plane. By \Go{en-1-s24}{§ 24}, \emph{b}), the forces that produce these latter motions equal the forces acting on \(A\), \(B\), \(C\), \(\ldots\) projected onto the plane. Now the mutual attraction of, say, \(A\) and \(B\) gives rise to two equal moving forces acting on \(A\) and \(B\) in the directions \(AB\) and \(BA\). So \(A'\) and \(B'\) are also driven toward one another by two equal moving forces, namely the forces acting on \(A\) and \(B\) multiplied by the cosine of the inclination of the line segment \(AB\) to the plane. The bodies \(A'\), \(B'\), \(C'\), \(\ldots\) thus also move in the plane as bodies attracting one another, hence according to the law developed above. We conclude from this:

\emph{Suppose we have a system of moving bodies acted on only by their mutual attractions. If we draw radii from an arbitrary} \NFolio{MB4}{141}\emph{fixed point to the individual bodies and project these radii onto an arbitrary fixed plane through that point, then the sum of the products of the mass of each body and the areal velocity of the projection of its radius is constant}, or:

\emph{The sum of the products of the mass of each body and the area swept out in the plane by the projection of its radius increases in proportion to time.}

This is the proposition called the \Sp{principle of conservation of areas}.

\SecKey{1-s86}§ 86. By this principle the sum of products is constant from one instant to the next for any system of attracting bodies. Let us call it the \Sp{moment of the system} for short. It depends on the choice of the fixed plane and of the fixed point \(O\) in that plane, and will in general have different values for different choices of plane and point.

Let us first examine how the moment changes when we refer it to different points of the same plane. For this, let \(A_0\), \(B_0\), \(\ldots\) and \(S_0\) (\Go{en-fig-MB4_141.32}{Fig. 32}) be the orthogonal projections of the attracting bodies \(A\), \(B\), \(\ldots\) and their center of gravity \(S\) onto the plane at a certain time, and \(A_0A_1\), \(B_0B_1\), \(\ldots\), \(S_0S_1\) the projections of the velocities of \(A\), \(B\), \(\ldots\) and \(S\) at that time. Now wherever the point \(O\) lies in the plane, the area of the quadrilateral is given by
\[A_0A_1S_1S_0=OA_0A_1+OA_1S_1+OS_1S_0+OS_0A_0.\]

\Figs{\OneFig{MB4_141.32}{32}}
This equation is immediately evident when the two diagonals \(A_0S_1\) and \(A_1S_0\) of the quadrilateral cross between their endpoints, and the point \(O\) lies inside the quadrilateral. But with due regard for the signs it also holds for any other positions of \(A_0\), \(A_1\), \(\ldots\) and \(O\).

The area of the next quadrilateral is likewise given by
\[B_0B_1S_1S_0=OB_0B_1+OB_1S_1+OS_1S_0+OS_0B_0,\]
and so on. Multiply these equations by the respective masses \(a\), \(b\), \(\ldots\) of the bodies, add them, and set
\[a\cdot A_0A_1S_1S_0+b\cdot B_0B_1S_1S_0+\ldots=Q\]
\NFolio{MB4}{142}and
\[a\cdot OA_0A_1+b\cdot OB_0B_1+\ldots=M.\]
Thus \(M\) denotes the moment of the system with respect to the point \(O\) of the plane, and we get
\[Q=M+(a+b+\ldots)OS_1S_0.\]

For since \(S\) is the center of gravity of the masses \(a\), \(b\), \(\ldots\) at \(A\), \(B\), \(\ldots\), in the projection \(S_0\) is likewise the center of gravity of the masses at \(A_0\), \(B_0\), \(\ldots\) (\Go{en-1-s78}{§ 78}, Addition). Hence
\[a\cdot S_0A_0+b\cdot S_0B_0+\ldots\equiv 0,\]
and therefore (\Go{en-1-s82}{§ 82}, Addition)
\[a\cdot OS_0A_0+b\cdot OS_0B_0+\ldots=0,\]
and similarly
\[a\cdot OS_1A_1+b\cdot OS_1B_1+\ldots=0.\]

If we now refer the system to the point \(O'\) of the plane and set its moment about that point equal to \(M'\), we likewise find
\[Q=M'+(a+b+\ldots)O'S_1S_0,\]
hence
\[\begin{aligned} M'-M &= (a+b+\ldots)(OS_1S_0-O'S_1S_0) \\ &= s(OS_1S_0+O'S_0S_1)=s\cdot OS_1O'S_0, \end{aligned}\]
where \(s=a+b+\ldots\). This gives the remarkable proposition \emph{that for any two points in the same plane, the difference between the moments of the system with respect to them equals the sum of the masses times the area of the quadrilateral whose diagonals are the line segment joining the two points and the line segment representing the velocity of the center of gravity.}

\Sp{Corollary}. If \(S_0S_1=0\), then \(M=M'\). That is,

\emph{If the center of gravity is at rest, the moment has the same value for every point in one and the same plane.}

\SecKey{1-s87}§ 87. Now let us keep the point \(O\) fixed but let the plane through it change its position, and try to determine the relation between the moments with respect to these different planes.

To do this, let us first consider a system of line segments \(f\), \(g\), \(h\), \(\ldots\) with given directions and magnitudes, the first \(f\) being composed of the others \(g\), \(h\), \(\ldots\). To picture them more easily, we imagine them all issuing from \NFolio{MB4}{143}one and the same point \(O\). Project them orthogonally onto an arbitrary straight line \(\gamma\) through \(O\), and call the projections \(f_1\), \(g_1\), \(h_1\), \(\ldots\). Then by hypothesis and \Go{en-1-s75}{§ 75},
\[\EqKey{en-eq-624-a}f_1=g_1+h_1+\ldots.\tag{\(a\)}\]

Now add to this system of lines \(\gamma\), \(f\), \(g\), \(h\), \(\ldots\) a system of planes \(\Gamma\), \(F\), \(G\), \(H\), \(\ldots\) through \(O\), perpendicular to the lines of the same names. Imagine \(F\), \(G\), \(H\), \(\ldots\) as bounded plane regions with areas proportional to the lengths of \(f\), \(g\), \(h\), \(\ldots\), so that if we take the length \(F:f\) as the unit of length and therefore set \(F=f\), we have \(G=g\), \(H=h\), \(\ldots\) as well.

Just as we projected \(f\), \(g\), \(h\), \(\ldots\) onto \(\gamma\), now project the regions \(F\), \(G\), \(H\), \(\ldots\) onto the plane \(\Gamma\) and call these projections \(F_1\), \(G_1\), \(H_1\), \(\ldots\). Since \(f\) is perpendicular to \(F\) and \(\gamma\) to \(\Gamma\), or \(f_1\) to \(F_1\), the angle between \(f\) and \(f_1\) equals that between \(F\) and \(F_1\). Thus the line segment \(f\) is to its projection \(f_1\) as the area \(F\) is to its projection \(F_1\). And since we have taken \(F=f\), we also have \(F_1=f_1\), and for the same reason \(G_1=g_1\), \(H_1=h_1\), etc. Thus by \Go{en-eq-624-a}{(\(a\))},
\[F_1=G_1+H_1+\ldots..\]

\emph{So suppose that} --- we conclude conversely --- \emph{several bounded plane regions \(G\), \(H\), \(\ldots\) are given, and that we erect perpendiculars \(g\), \(h\), \(\ldots\) on them proportional to their areas and determine the line segment \(f\) composed of these perpendiculars. Then a plane region \(F\) perpendicular to \(f\) and in the same proportion to \(f\) as \(G\) is to \(g\), etc., has the property that the sum of the projections of the given areas \(G\), \(H\), \(\ldots\) onto an arbitrary plane \(\Gamma\) is always equal to the projection of \(F\) onto the same plane.}

We can call the region \(F\) the \Sp{composed area} formed from the areas \(G\), \(H\), \(\ldots\), since it has the same property with respect to \(G\), \(H\), \(\ldots\) as the line segment \(f\) composed of the line segments \(g\), \(h\), \(\ldots\) has with respect to them.

Now, to apply this reasoning to the determination of moments, suppose \(A^{0}A^{1}\), \(B^{0}B^{1}\), \(\ldots\) represent the velocities of the bodies \(A\), \(B\), \(\ldots\) in space at a certain time. We need only multiply the areas \(OA^{0}A^{1}\), \(OB^{0}B^{1}\), \(\ldots\) by the numbers \(a\), \(b\), \(\ldots\), respectively, proportional to the masses of \(A\), \(B\), \(\ldots\), then compose them into a single area \(F\). The sum \(\Sigma\) of the projections of \(a\cdot OA^{0}A^{1}\), \NFolio{MB4}{144}\(b\cdot OB^{0}B^{1}\), \(\ldots\) onto any plane \(\Gamma\) through \(O\), or the moment of the system with respect to that plane, will then always equal the projection of \(F\) onto the same plane, hence
\[\Sigma=F\cos\Gamma^{\wedge}F.\]

Of all the moments with respect to the same point \(O\), the greatest is therefore the one whose plane coincides with \(F\), namely \(F\) itself. So we will call \(F\) the \Sp{principal moment} for the point \(O\). For any plane perpendicular to \(F\), where therefore \(\Gamma^{\wedge}F=90^{\circ}\), the moment is zero. It is just as clear that the moments have the same value for all planes making the same angle with \(F\).

We still have to show how to take due account of the signs in composing areas. We passed over this before to make the main point easier to grasp. --- Let \(OQ\), \(OR\), \(\ldots\) be line segments proportional and perpendicular to the areas \(a\cdot OA^{0}A^{1}\), \(b\cdot OB^{0}B^{1}\), \(\ldots\) (the segments previously denoted by \(g\), \(h\), \(\ldots\)). Choose each on the side of its area for which, when we bring the direction from our feet to our head successively into the positions \(OQ\), \(OR\), \(\ldots\), the respective perpendicular line segments \(A^{0}A^{1}\), \(B^{0}B^{1}\), \(\ldots\) are seen to point toward the same side each time, say from right to left. Now if \(OP\) (previously \(f\)) is the line segment composed of \(OQ\), \(OR\), \(\ldots\), draw a plane through \(O\) perpendicular to it, and draw a line segment \(K^{0}K^{1}\) in that plane so that with our head toward \(P\) and our feet toward \(O\) it appears to point to the left. Choose its length to give, for the triangle \(OK^{0}K^{1}\),
\[OK^{0}K^{1}:a\cdot OA^{0}A^{1}:\ldots=OP:OQ:\ldots.\]
This triangle will be the required area \(F\). For if \(A_0A_1\), \(B_0B_1\), \(\ldots\) and \(K_0K_1\) are the projections of \(A^{0}A^{1}\), \(B^{0}B^{1}\), \(\ldots\) and \(K^{0}K^{1}\) onto any plane \(\Gamma\) through \(O\), then with due regard for the signs (\Go{en-1-s37}{§ 37}, Remark) we will have
\[a\cdot OA_0A_1+b\cdot OB_0B_1+\ldots=OK_0K_1.\]

\SecKey{1-s88}§ 88. Let \(\Gamma\) and \(\Gamma'\) be two parallel planes, \(O\) a point in the first, \(O'\) a point in the second, and the line segment \(OO'\) perpendicular to both. The two moments of the system, when referred first to \(\Gamma\) and \(O\) and then to \(\Gamma'\) and \(O'\), are equal. For under this assumption, the two projections \NFolio{MB4}{145}of any line segment of the system, such as \(A^{0}A^{1}\), onto \(\Gamma\) and \(\Gamma'\) are evidently equal and parallel and have the same position relative to \(O\) and \(O'\), respectively.

When the center of gravity is at rest, the moment for a plane \(\Gamma\) is independent of the position of the point \(O\) in it (\Go{en-1-s86}{§ 86}, Corollary) and is thus determined by \(\Gamma\) alone. For such a system, then, the moments for any two parallel planes are equal, and if the moment has its greatest value for a certain plane, it also has that value for every other plane parallel to it. Thus if the center of gravity is at rest, the area \(F\) composed of the areas \(a\cdot OA^{0}A^{1}\), etc. is always found to have the same magnitude and orientation wherever in space we choose the point \(O\) and, we may add by \Go{en-1-s85}{§ 85}, at whatever time we take the velocities used to determine \(F\). The plane of \(F\), or rather the family of parallel planes in any of which \(F\) may lie, is therefore called \Sp{the invariable plane of the system}.

\SecKey{1-s89}§ 89. If the center of gravity is not at rest and therefore moves uniformly in a straight line, then choosing a different \(O\) will in general also change the orientation and magnitude of the principal moment \(F\) for that point. Even in this case, however, we can easily specify an invariable plane independent of \(O\). For a system with a moving center of gravity can be viewed as a system with its center of gravity at rest relative to a space moving in the same direction and with the same velocity. So everything just shown about the moments of a system of the latter kind will hold for the moments of a system of the former kind, provided we refer them to planes which remain parallel to themselves and move so that each of their points has the same motion as the center of gravity. Or, equivalently, we take into account the motions of the bodies relative to the center of gravity in place of their actual motions.

Accordingly, for a system of just two bodies, the plane drawn through the center of gravity and carried along by it parallel to itself, in which the two bodies move (\Go{en-1-s81}{§ 81}), is to be taken as the invariable plane.

Since so far at least there has been no trace of the effects of other suns on our solar system, it too must have an invariable plane \NFolio{MB4}{146}that we can identify. This is a plane that remains continuously parallel to itself while, owing to the mutual perturbations of all these bodies, the planes in which the planets and comets move around the Sun and the moons about their planets continually change their orientations, however slowly. Since the orientation of this plane can be recovered comparatively easily at any time, it is particularly well suited as a reference plane for the orbital planes of those bodies and for determining their gradual changes.

Relative to the position of the ecliptic at the start of 1750, the longitude of the ascending node of the invariable plane, reckoned from the vernal equinox of that time, \(=102^{\circ}\,57'\,30''\), and its inclination \(=1^{\circ}\,35'\,31''\). (\Sp{Laplace}, \emph{Mécanique céleste}, vol. III, p. 163.)\Fn{The controversy over \Sp{Laplace}'s determination of the invariable plane of our solar system is well known. It arose after \Sp{Poinsot} pointed out in 1828 that, strictly speaking, the areas swept out in the motions of the satellites around their primary planets and in the rotation of the celestial bodies about their own axes must also enter into the determination of the invariable plane. Cf., for example, \Sp{Poinsot}'s \emph{Théorie et détermination de l'équateur du système solaire}\Qm{7} in the appendix to his treatise on statics (\emph{Éléments de Statique}\Qm{8}, 9th ed., 1848, pp. 381--420). Editor's note.}\Qt{7}{``Theory and Determination of the Equator of the Solar System''}\Qt{8}{``Elements of Statics''}

\SecKey{1-s90}§ 90. To find the invariable plane of our solar system, or more generally of a system of attracting bodies whose center of gravity moves, according to what precedes we would first have to determine the motion of the center of gravity, since the motions of the bodies must be referred to it. But the expression for the moment can be put in another form that dispenses altogether with the need to determine the center of gravity.

Let \(A_0A_1\), \(B_0B_1\), \(C_0C_1\), \(\ldots\) again denote the velocities of the masses \(a\), \(b\), \(c\), \(\ldots\) at a certain time projected onto the very plane whose moment we seek. Then the moment for the point \(O\) in the plane is
\[M=a\cdot OA_0A_1+b\cdot OB_0B_1+c\cdot OC_0C_1+\ldots..\]

First suppose the center of gravity of the system is at rest. Then \(M\) is independent of \(O\), so if we let \(O\) coincide successively with \(A_0\), \(B_0\), \(C_0\), \(\ldots\) we have \NFolio{MB4}{147}\[\begin{aligned} M &= b\cdot A_0B_0B_1+c\cdot A_0C_0C_1+\ldots, \\ M &= a\cdot B_0A_0A_1+c\cdot B_0C_0C_1+\ldots, \\ M &= a\cdot C_0A_0A_1+b\cdot C_0B_0B_1+\ldots, \end{aligned}\]
and so on, since the triangles \(A_0A_0A_1\), \(B_0B_0B_1\), \(\ldots\) are zero. Multiply these equations in turn by \(a\), \(b\), \(c\), \(\ldots\) and add them to get
\[\begin{gathered} (a+b+c+\ldots)M=ab(A_0B_0B_1+B_0A_0A_1)+ \\ +ac(A_0C_0C_1+C_0A_0A_1)+bc(B_0C_0C_1+C_0B_0B_1)+\ldots \end{gathered}.\]

But if we set \(A_0Q\equiv A_1B_1\) (\Go{en-fig-MB4_147.33}{Fig. 33}), \(A_0A_1B_1Q\) is a parallelogram, so (\Go{en-1-s37}{§ 37}, Remark)
\[B_0A_0B_1=B_0A_0Q+B_0A_0A_1,\]
or, what comes to the same thing,
\[A_0B_0Q=A_0B_0B_1+B_0A_0A_1,\]
that is, the area multiplied by \(ab\) in the preceding equation. In this construction \(B_0Q\) is the velocity of \(B\) projected onto the plane if \(A\) is taken to be at rest and the motion of \(B\) relative to \(A\) is taken to remain the same (cf. \Go{en-1-s81}{§ 81}). So this area \(A_0B_0Q\) is the areal velocity of the radius \(AB\) under the same conditions, projected onto the plane. The same holds for the other terms on the right-hand side of the equation. Thus when the center of gravity is at rest, we get the following rule for calculating the moment of the system with respect to a given plane.

\Figs{\OneFig{MB4_147.33}{33}}
\emph{Join each pair of bodies in the system by a radius, determine its areal velocity by treating one of the two bodies as at rest while retaining their relative motion, and multiply this areal velocity by the product of their masses. The sum of the projections of these multiplied areas onto the given plane, divided by the sum of all the masses, gives the required moment.}

\emph{The area composed of the multiplied areas, in turn,} (\Go{en-1-s88}{§ 88}) \emph{once divided by the sum of the masses, will be the principal moment, and the plane in which it lies will be the invariable plane of the system.}

If the center of gravity moves, the same rules hold \NFolio{MB4}{148}provided the plane of projection, and so also the plane of the principal moment, moves with the center of gravity while remaining parallel to itself. We thus get the result sought in \Go{en-1-s89}{§ 89}, because these rules take into account only the relative motions of the bodies and leave the absolute motion of the center of gravity entirely out of account.

\Head{\HeadMark{1-h646}{III. The Principle of Conservation of Living Forces}III. The Principle of Conservation of Living Forces.}
\SecKey{1-s91}§ 91. By the \Sp{living force} of a moving body we mean the product of its mass and the square of its velocity. Suppose we have a system of bodies acted on only by their mutual attraction, where the attraction of any two bodies is a function of their distance from each other. Then the principle named in the heading states that we can always specify a certain function depending on the masses of the bodies and the distances between them, from which the sum of all the living forces of the system, or, more briefly, the living force of the system itself, always differs by the same amount. So if we know the masses of the bodies and their positions relative to each other at any two instants, we can determine directly the difference between the values of the living force of the system at those two instants.

Since we will make no use of this principle in what follows, though it can be of great use in investigations that go further into celestial mechanics, I will prove it here only for a system of two bodies \(A\) and \(B\) attracting one another by Newton's law, with masses \(a\) and \(b\).

Let \(A_0A_1\) and \(B_0B_1\) (\Go{en-fig-MB4_147.33}{Fig. 33}*) be the paths of \(A\) and \(B\) during the element of time \(T_0T_1\). Now \(A_0B_0\) equals the sum of the projections of \(A_0A_1\), \(A_1B_1\) and \(B_1B_0\) onto \(A_0B_0\). So if we set
\[\cos B_0A_0A_1=P,\quad \cos A_0B_0B_1=Q,\]
and note that the cosine of the angle between \(A_1B_1\) and \(A_0B_0\) is \(1\) on account of the infinite smallness of the angle, we have
\[A_0B_0=P\cdot A_0A_1+A_1B_1+Q\cdot B_0B_1.\]

\Figs{\OneFig{MB4_148.33*}{33*}}
\NFolio{MB4}{149}Set \(A_0B_0=r\) and \(m\cdot T_0T_1=1\) (\Go{en-1-s10}{§ 10}), and let the velocities of \(A\) and \(B\) at time \(T_0\) be \(v\) and \(w\). Then
\[m\cdot A_0A_1=v,\quad m\cdot B_0B_1=w,\]
and
\[m(A_1B_1-A_0B_0)=r'\]
is the rate at which \(r\) changes in length. The previous equation thus becomes
\[\EqKey{en-eq-651-1}Pv+Qw=-r'.\tag{1}\]

The force with which \(a\) is attracted by \(b\) equals \(Kb:rr\), so the tangential force directed along \(A_0A_1\) \(=KPb:rr\). The latter is also equal to the force in straight-line motion whose velocity changes according to the same law as in curvilinear motion (\Go{en-1-s23}{§ 23}, \emph{c}), so it equals \(v'\) (\Go{en-1-s21}{§ 21}). Hence
\[\EqKey{en-eq-652-2}\frac{PKb}{rr}=v',\tag{2}\]
and likewise
\[\EqKey{en-eq-652-3}\frac{QKa}{rr}=w'\tag{3}\]
is the tangential force acting on \(B\).

Multiply \Go{en-eq-652-2}{(2)} by \(av\) and \Go{en-eq-652-3}{(3)} by \(bw\), and add these equations. In combination with \Go{en-eq-651-1}{(1)}, this gives
\[avv'+bww'+Kab\frac{r'}{rr}=0.\]

But the left-hand side of this equation is (\Go{en-1-s11}{§ 11}) the rate of change of
\[\frac{1}{2}avv+\frac{1}{2}bww-K\frac{ab}{r},\]
and according to the same equation this rate of change is zero. Therefore
\[\EqKey{en-eq-654-4}avv+bww-2K\frac{ab}{r}=\text{ an invariable quantity;}\tag{4}\]
that is, the living force of the system always differs from the function \(2Kab:r\) by the same amount.

\Sp{Additions}. \emph{a}) If the center of gravity of the system is at rest, \(v\) and \(w\) are in opposite directions and \(av=bw\) (\Go{en-1-s77}{§ 77}). The velocity of either body relative to the other, however, equals \(v+w\), which we will call \(u\). It follows that
\[v=\frac{b}{a+b}u\text{ and }w=\frac{a}{a+b}u,\]
and \Go{en-eq-654-4}{(4)} becomes \NFolio{MB4}{150}\[uu-2K\frac{a+b}{r}=\text{ a constant quantity}.\]
Since this equation contains no quantities pertaining to the absolute motions of the two bodies, it must also hold when the center of gravity is moving. It is, in fact, identical to equation \Go{en-eq-408-11}{(11)} already found in \Go{en-1-s52}{§ 52}, since (\Go{en-1-s44}{§ 44} and \Go{en-1-s65}{§ 65}) we had there
\[k^{2}=a^{3}n^{2}=K(M+m).\]
The constant quantity in the equation just derived is, by \Go{en-1-s52}{§ 52}, equal to \(-K(a+b)\) divided by the semimajor axis of the conic section that one body describes around the other.

\emph{b}) By reasoning that rests on precisely the same grounds, we find that the living force of a system of three or more bodies \(A\), \(B\), \(C\), \(\ldots\), attracting one another according to Newton's law and with masses \(a\), \(b\), \(c\), \(\ldots\),
\[=2K\left(\frac{a\cdot b}{AB}+\frac{a\cdot c}{AC}+\frac{b\cdot c}{BC}+\ldots\right)+\text{ a constant quantity.}\]

\emph{c}) Starting at an arbitrary point \(\mathrm{O}\), take \(\mathrm{OA}\), \(\mathrm{OB}\), \(\mathrm{OC}\), \(\ldots\) \(\equiv\) the velocities of \(A\), \(B\), \(C\), \(\ldots\), and \(\mathrm{OS}\equiv\) the velocity of the center of gravity \(S\) of \(A\), \(B\), \(C\), \(\ldots\). Then by \Go{en-1-s79}{§ 79}, \((a+b+c+\ldots)\mathrm{OS}\) is composed of \(a\cdot \mathrm{OA}\), \(b\cdot \mathrm{OB}\), \(c\cdot \mathrm{OC}\), \(\ldots\), so (\Go{en-1-s74}{§ 74})
\[\begin{aligned} (a+b+\ldots)\mathrm{OS} &\equiv a\cdot \mathrm{OA}+b\cdot \mathrm{OB}+\ldots \\ &\equiv a(\mathrm{OS}+\mathrm{SA})+b(\mathrm{OS}+\mathrm{SB})+\ldots, \end{aligned}\]
and hence
\[0\equiv a\cdot \mathrm{SA}+b\cdot \mathrm{SB}+\ldots.\]
That is, \(\mathrm{S}\) is the center of gravity of the masses \(a\), \(b\), \(c\), \(\ldots\) located at \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\ldots\) (\Go{en-1-s78}{§ 78}, Addition).

But by a familiar proposition in the theory of the center of gravity, wherever the point \(\mathrm{O}\) is chosen, we have
\[\EqKey{en-eq-658-alpha}\begin{aligned} a\cdot \mathrm{OA}^{2}+b\cdot \mathrm{OB}^{2}+\ldots &= (a+b+\ldots)\mathrm{OS}^{2} \\ &+a\cdot \mathrm{SA}^{2}+b\cdot \mathrm{SB}^{2}+\ldots \end{aligned}.\tag{\(\alpha\)}\]

In this formula let \(\mathrm{O}\) coincide successively with \(\mathrm{A}\), \(\mathrm{B}\), \(\ldots\), multiply the resulting equations by \(a\), \(b\), \(\ldots\), respectively, and add them. Then divide by \(2\) and set
\[\EqKey{en-eq-659-beta}\frac{ab\cdot \mathrm{AB}^{2}+ac\cdot \mathrm{AC}^{2}+bc\cdot \mathrm{BC}^{2}+\ldots}{a+b+c+\ldots}=\mathrm{L}.\tag{\(\beta\)}\]
This gives \NFolio{MB4}{151}\[\mathrm{L}=a\cdot \mathrm{SA}^{2}+b\cdot \mathrm{SB}^{2}+c\cdot \mathrm{SC}^{2}+\ldots,\]
and from this, together with \Go{en-eq-658-alpha}{(\(\alpha\))}, we get
\[a\cdot \mathrm{OA}^{2}+b\cdot \mathrm{OB}^{2}+\ldots=(a+b+\ldots)\mathrm{OS}^{2}+\mathrm{L}.\]

By this construction, the left-hand side is the living force of the system of bodies \(A\), \(B\), \(C\), \(\ldots\). The line segments \(\mathrm{AB}\), \(\mathrm{AC}\), \(\mathrm{BC}\), \(\ldots\) appearing on the right-hand side in \(\mathrm{L}\), by \Go{en-eq-659-beta}{(\(\beta\))}, express the relative velocities of \(B\) with respect to \(A\), \(C\) with respect to \(A\), \(C\) with respect to \(B\), \(\ldots\). We thus see how the living force of a system can be represented by the velocity \(\mathrm{OS}\) of its center of gravity and by the velocities of the bodies in the system relative to one another.

For a system of bodies attracting one another by Newton's law, we therefore have
\[\begin{gathered} \frac{ab\cdot \mathrm{AB}^{2}+ac\cdot \mathrm{AC}^{2}+bc\cdot \mathrm{BC}^{2}+\ldots}{a+b+c+\ldots}=2K\left(\frac{ab}{AB}+\frac{ac}{AC}+\frac{bc}{BC}+\ldots\right) \\ +\text{ a constant quantity,} \end{gathered},\]
since the mutual attraction makes the line segment \(\mathrm{OS}\) constant, so the term \((a+b+\ldots)\mathrm{OS}^{2}\) is absorbed into the constant quantity at the end.

\Needspace{13\baselineskip}
\NFolio{MB4}{153}\Head{\HeadMark{1-h662}{Third Section. On the Perturbations of the Moon by the Sun}Third Section.\NL On the Perturbations of the Moon by the Sun.}
\ShortRule
\NFolio{MB4}{155}\Head{\HeadMark{1-h664}{First Chapter. The Problem of Three Bodies}First Chapter.\NL The Problem of Three Bodies.}
\SecKey{1-s92}§ 92. The main business of mechanics applied to the heavens is to determine the small departures, or \Sp{perturbations}, that must arise in the otherwise elliptical paths of the planets around the Sun and of the satellites around their primary planets, because every one of these bodies is attracted by the body around which it moves and also at all times by all the other bodies. A complete solution of this complicated problem is simply impossible in the present state of analysis. Nevertheless, methods have been found that solve it by approximation and are quite sufficient for practical needs. Such an approximation is possible chiefly because the forces perturbing the purely elliptic motion of a planet around the Sun or of a satellite around its planet are always very small compared with the forces that produce the elliptic motions themselves, partly because the masses of the perturbing bodies are small compared with that of the Sun or the primary planet, and partly because those bodies are so far away. The approximate solution is helped in particular by the fact that the orbits of the planets and their satellites depart very little from circles and that the planes of those orbits make only small angles with one another.

\SecKey{1-s93}§ 93. Every problem involving perturbations therefore involves at least three bodies at once, a primary body \(S\), a body \(P\) orbiting it, and a body \(P'\) perturbing this motion.

\NFolio{MB4}{156}If only two bodies \(S\) and \(P\) are present, attracting one another according to Newton's law, then \(P\) describes a conic section around \(S\) with \(S\) at one focus, and the radius vector \(SP\) sweeps out areas proportional to time. But when the third body \(P'\) is added and attracts the first two by the same law, the motion of \(P\) around \(S\) is perturbed. The orbit of \(P\) around \(S\) is no longer an exact conic section, and the area swept out by the radius \(SP\) no longer increases exactly in proportion to time. The problem of working out these perturbations due to just one body is called \Sp{the problem of three bodies}. Even this problem, however, still presents such difficulties that we must make do with approximation methods.

\SecKey{1-s94}§ 94. We begin the necessary investigations by determining more precisely the forces at work. Let the masses of the bodies \(S\), \(P\), \(P'\) be \(M\), \(m\), \(m'\), respectively, and their distances
\[SP=r,\quad SP'=r',\quad PP'=\varrho,\]
where \(S\), \(P\), \(P'\) denote only the centers of the bodies they stand for. Finally, let \(K\) be the force with which a body of mass \(=1\) attracts another body at a distance \(=1\) from it. Then by the law of universal gravitation and the proposition about spheres attracting one another (\Go{en-1-s71}{§ 71}, \emph{c}), we have
\[\begin{aligned} &\text{on }S\text{ act the forces }\frac{Km}{r^{2}}\text{ and }\frac{Km'}{r'^{2}}\text{ along }SP\text{ and }SP', \\ &\text{on }P\text{ act the forces }\frac{KM}{r^{2}}\text{ and }\frac{Km'}{\varrho^{2}}\text{ along }PS\text{ and }PP', \\ &\text{on }P'\text{ act the forces }\frac{KM}{r'^{2}}\text{ and }\frac{Km}{\varrho^{2}}\text{ along }P'S\text{ and }P'P. \end{aligned}\]

But we are concerned only with the relative motions of \(P\) and \(P'\) around \(S\), as distinct from the absolute motions of \(S\), \(P\) and \(P'\). So let us imagine the body \(S\) at rest and accordingly transfer the forces acting on it to \(P\) and \(P'\) in the opposite directions (\Go{en-1-s24}{§ 24}, \emph{a}). On \(P\), then, in addition to the two forces \(KM:r^{2}\) and \(Km':\varrho^{2}\) directed along \(PS\) and \(PP'\), there act the two forces \(Km:r^{2}\) and \(Km':r'^{2}\) along \(PS\) and in a direction parallel to \(P'S\). That is, the three forces acting are \NFolio{MB4}{157}\[\frac{K(M+m)}{r^{2}},\quad \frac{Km'}{\varrho^{2}}\text{ and }\frac{Km'}{r'^{2}}\text{ along }PS,\quad PP'\text{ and parallel to }P'S,\]
and likewise the three forces on \(P'\) are
\[\frac{K(M+m')}{r'^{2}},\quad \frac{Km}{\varrho^{2}}\text{ and }\frac{Km}{r^{2}}\text{ along }P'S,\quad P'P\text{ and parallel to }PS.\]

Our problem is thus reduced to determining how \(P\) moves around the body \(S\), taken to be at rest, under the three forces acting on it.

This evidently assumes that the motion of \(P'\) is known, but to determine it we need, for the same reason, to know the motion of \(P\). Still, the effects of \(P'\) on \(P\), or the perturbations that \(P'\) produces in the orbit of \(P\), are relatively weak, so we need not know the motion of \(P'\) with the utmost precision. In particular, we can therefore neglect the perturbations that \(P\) produces in the motion of \(P'\), at least to a first approximation, and often altogether, without fear of an error appreciable in the observations. So we may treat the motion of \(P'\) as produced solely by the force \(K(M+m'):r'^{2}\), that is, as a purely elliptic motion around \(S\).

\SecKey{1-s95}§ 95. Now from the three forces just found to act on \(P\) we must determine the motion of \(P\), or rather the perturbations that the second and third of these forces produce in the elliptic motion of \(P\) generated by the much stronger first force. The means for doing this lie in the general relations between motions and the forces producing them found in \Go{en-1-s34}{§§ 34}, \Go{en-1-s36}{36} and \Go{en-1-s38}{38}. To use these we must first resolve the three forces in question into three others \(T\), \(V\), \(W\), of which \(T\) acts in the direction of the radius vector \(SP\), \(V\) normal to the radius in the plane in which \(P\) moves around \(S\), and \(W\) normal to this plane. The first of these forces, \(T\), is positive if it tends to move \(P\) away from \(S\). The second, \(V\), is positive if it acts in the plane toward the same side of \(PS\) as that toward which \(P\) is moving. Let the third, \(W\), be positive if it tends to lift \(P\) above the north side of the plane.

Of the three forces \(K(M+m):r^{2}\), etc. found above, the first is therefore part of \(T\). Now drop a perpendicular \(P'Q\) (\Go{en-fig-MB4_158.34}{Fig. 34}) from \(P'\) to the plane of motion, and a perpendicular \(QR\) from \(Q\) to \(SP\). Then the second force, directed along \(PP'\), \NFolio{MB4}{158}namely \(Km':\varrho^{2}\), splits into three forces directed along \(PR\), \(RQ\), \(QP'\) and thus belonging to \(T\), \(V\), \(W\) respectively,
\[\frac{Km'}{\varrho^{2}}\cdot\frac{PR}{\varrho},\quad \frac{Km'}{\varrho^{2}}\cdot\frac{RQ}{\varrho},\quad \frac{Km'}{\varrho^{2}}\cdot\frac{QP'}{\varrho}.\]

Likewise the third force \(Km':r'^{2}\), directed along \(P'S\), or the force \(-Km':r'^{2}\) directed along \(SP'\), splits into the three forces
\[-\frac{Km'}{r'^{2}}\cdot\frac{SR}{r'},\quad -\frac{Km'}{r'^{2}}\cdot\frac{RQ}{r'},\quad -\frac{Km'}{r'^{2}}\cdot\frac{QP'}{r'},\]
along the directions \(SR\), \(RQ\), \(QP'\) and thus also parts of \(T\), \(V\), \(W\). Putting all this together, we have
\[\begin{aligned} T &= -\frac{K(M+m)}{r^{2}}+\frac{Km'}{\varrho^{3}}\cdot PR \\ &\quad -\frac{Km'}{r'^{3}}\cdot SR, \\ V &= \frac{Km'}{\varrho^{3}}\cdot RQ-\frac{Km'}{r'^{3}}\cdot RQ, \\ W &= \frac{Km'}{\varrho^{3}}\cdot QP'-\frac{Km'}{r'^{3}}\cdot QP'. \end{aligned}\]

\Figs{\OneFig{MB4_158.34}{34}}
Now let \(SO\) be the line from which longitudes are reckoned in the plane of the motion of \(P\) (\Go{en-1-s45}{§ 45}). Set the angles \(OSP\), \(OSQ\), the longitudes of \(P\), \(P'\), equal to \(l\), \(l'\), respectively, giving \(PSQ=l'-l\), and set the angle \(QSP'\), the latitude of \(P'\), equal to \(b'\). This gives
\[\begin{aligned} QP' &= r'\sin b',\quad SQ=r'\cos b', \\ RQ &= SQ\sin(l'-l)=-r'\cos b'\sin(l-l'), \\ SR &= SQ\cos(l'-l)=r'\cos b'\cos(l-l'), \\ PR &= r'\cos b'\cos(l-l')-r, \end{aligned}\]
and the values of \(T\), \(V\), \(W\) become
\[\begin{aligned} T &= -\frac{K(M+m)}{r^{2}}+Km'\left(\frac{1}{\varrho^{3}}-\frac{1}{r'^{3}}\right)r'\cos b'\cos(l-l')-\frac{Km'}{\varrho^{3}}r, \\ V &= -Km'\left(\frac{1}{\varrho^{3}}-\frac{1}{r'^{3}}\right)r'\cos b'\sin(l-l'), \\ W &= Km'\left(\frac{1}{\varrho^{3}}-\frac{1}{r'^{3}}\right)r'\sin b'. \end{aligned}\]

As we see, the first term of the force \(T\) produces the purely elliptic motion, while the other two \NFolio{MB4}{159}terms of \(T\) and the forces \(V\) and \(W\) produce the perturbations, since all have \(m'\) as a factor. More precisely, \(T\) and \(V\) together produce the perturbations of the radius vector and of the longitude, while \(W\) produces the perturbations of the latitude.

\SecKey{1-s96}§ 96. Since \(r\) and \(l\) determine the position of \(P\), and \(r'\), \(l'\), \(b'\) the position of \(P'\), these quantities will also determine the distance between \(P\) and \(P'\). Indeed, we have
\[\varrho^{2}=PQ^{2}+QP'^{2}=PR^{2}+RQ^{2}+QP'^{2},\]
and if we substitute the values given above for \(PR\), \(RQ\), \(QP'\) and simplify, we get
\[\varrho=\sqrt{[r^{2}-2rr'\cos b'\cos(l-l')+r'^{2}]}.\]

We must therefore substitute this expression for \(\varrho\) in the formulas for \(T\), \(V\), \(W\) before making further calculations with them.

Let us also note here that in what follows we will always set the cosine of \(b'\) that occurs in \(T\), \(V\), \(W\) and \(\varrho\) equal to \(1\). For since the mutual inclinations of the orbits are small, we will consider only the first powers of the inclinations in calculating the perturbations. Now the greatest possible value of \(b'\) is the inclination \(\iota\) of the orbit of \(P'\) to the orbit of \(P\), so the greatest possible value of \(1-\cos b'\) is
\[1-\cos\iota=2\sin\frac{1}{2}\iota^{2}<\frac{1}{2}\iota^{2}\]
hence, etc.

But if we neglect the square of the inclination and so set \(\cos b'=1\), then \(T\) and \(V\) are evidently quite independent of the inclination. The same then holds for the perturbations of the radius vector and the longitude produced by \(T\) and \(V\). That is, in calculating these perturbations, we can take the orbital planes of the perturbing and the perturbed body, which are already only slightly inclined to each other, to coincide without appreciable error.

Things stand differently for the perturbations of latitude produced by \(W\). Since \(W\) contains the factor \(\sin b'\), they depend already on the first power of the inclination.

\SecKey{1-s97}§ 97. The expressions for \(T\), \(V\) and \(W\) after we substitute the value for \(\varrho\) cannot yet be used directly in this form \NFolio{MB4}{160}to determine the perturbations. They must first be put into a suitable form. This is one of the most laborious tasks in the whole calculation of perturbations, even if we make do with a first approximation. The only case that dispenses with this laborious expansion is the calculation of the perturbations the Sun causes in the Moon's motion around the Earth, and then only if we stop at a first approximation. For when the lunar perturbations are wanted with enough accuracy to match the observations, calculating them takes, on the contrary, far more work and care than any other perturbation calculation.

So if we keep only the first terms, expanding \(T\), \(V\) and \(W\) for the theory of the Moon is easy, and the lunar perturbations we get are so large that even the earlier astronomers observed them, so they are also of historical interest. For these reasons we will begin here with lunar theory to get an overview of how perturbations are calculated.

\ShortRule
\Head{\HeadMark{1-h686}{Second Chapter. On the Forces That Perturb the Motion of the Moon Around the Earth}Second Chapter.\NL On the Forces That Perturb the Motion of the Moon Around the Earth.}
\SecKey{1-s98}§ 98. In the perturbations that the Sun produces in the Moon's orbit around the Earth\Fn{The perturbations of the Moon by the planets are extremely slight. According to \Sp{Damoiseau's} lunar tables, the perturbation of the Moon's longitude by Venus, the planet that can come closest to it, can reach only \(1''3\), and that by Jupiter, the most massive planet, only \(0''8\). [In \Sp{Hansen's} lunar tables there are also two perturbation terms due to Venus with very long periods, reaching \(15''\) and \(21''\), respectively, though the latter coefficient was determined only empirically. See the introduction to \Sp{Hansen's} ``\emph{Darlegung der theoretischen Berechnung der in den Mondtafeln angewandten Störungen},''\Qm{9} first paper, p. 99. Editor's note.]}\Qt{9}{``Exposition of the Theoretical Calculation of the Perturbations Used in the Lunar Tables''}, we have the peculiar case in which the mass of the Sun as the perturbing body is more than \NFolio{MB4}{161}\(300000\) times that of the Earth (\Go{en-1-s66}{§ 66}), which plays the part of the primary body. In the perturbations of the planets, on the other hand, the Sun is the primary body and its mass far outweighs that of the perturbing planet. But since the Sun is about \(400\) times as far from the Earth as the Moon and therefore acts on Earth and Moon with nearly equal force, we can see in advance that the perturbations to be worked out, which consist only in the difference between these effects, cannot be too large in spite of the size of the perturbing mass. The calculation that follows will confirm this.

\SecKey{1-s99}§ 99. To this end we must first adapt the general formulas derived above for the problem of three bodies to the present case. They were based on the assumption that the absolute motion of the primary body is transferred in the opposite direction to the other two. Accordingly, in what follows we must imagine the Earth, now the primary body, at rest, and the Moon and Sun, just as they appear to our senses, moving around the Earth in periods of one month and one year, in nearly circular orbits lying nearly in the same plane.

Since the bodies previously denoted by \(S\), \(P\) and \(P'\) are now the Earth, Moon and Sun, in those formulas we now have

\(M\), \(m\), \(m'\) for the masses of the Earth, Moon and Sun,

\(r\), \(r'\) for the distances of the Moon and the Sun from the Earth,

\(\varrho\) for the distance of the Sun from the Moon,

\(l\), \(l'\) for the longitudes of the Moon and Sun reckoned in the Moon's orbit,

\(b'\) for the latitude of the Sun with respect to the Moon's orbit,

\(T\), \(V\), \(W\) for the mutually perpendicular forces acting on the Moon, of which \(T\), \(V\) act in the plane of the Moon's orbit itself, with \(T\) acting in the direction of the Moon's radius vector.

What makes it particularly easy to develop these formulas further in lunar theory is the smallness of the ratio \(r:r'\). For since this is only about \(1:400\), \NFolio{MB4}{162}we can neglect its second and higher powers entirely, at least for now. Thus, if we always set \(\cos b'=1\) (\Go{en-1-s96}{§ 96}), we get
\[\begin{gathered} \varrho=r'\sqrt{\left[1-2\frac{r}{r'}\cos(l-l')+\frac{r^{2}}{r'^{2}}\right]} \\ =r'\sqrt{\left[1-2\frac{r}{r'}\cos(l-l')\right]}=r'\left[1-\frac{r}{r'}\cos(l-l')\right],\FnM{en30} \end{gathered}\]\par\nobreak \FnT{en30}{\(=r'-r\cos(l-l')\). As is easy to see, this value of \(\varrho\) can also be found simply by dropping a perpendicular \(Pp\) from \(P\) (\Go{en-fig-MB4_158.34}{Fig. 34}, p. 158) to \(SP'\) and treating the line segments \(pP'\) and \(PP'\) as equal in length because of the very small angle \(SP'P\) at the Sun.}

\noindent and hence
\[\varrho^{-3}=r'^{-3}\left[1+3\frac{r}{r'}\cos(l-l')\right]\]
and
\[\frac{1}{\varrho^{3}}-\frac{1}{r'^{3}}=3\frac{r}{r'^{4}}\cos(l-l').\]

Substituting these into the expressions for \(T\), \(V\), \(W\) (\Go{en-1-s95}{§ 95}) gives
\[\begin{aligned} T &= -\frac{K(M+m)}{r^{2}}+3\frac{Km'r}{r'^{3}}\cos(l-l')^{2}-\frac{Km'r}{r'^{3}} \\ &\quad -3\frac{Km'r}{r'^{3}}\cdot \frac{r}{r'}\cos(l-l'), \\ V &= -3\frac{Km'r}{r'^{3}}\cos(l-l')\sin(l-l'), \\ W &= 3\frac{Km'r}{r'^{3}}\cos(l-l')\sin b', \end{aligned}\]
or, after familiar trigonometric transformations and with the fourth term of \(T\) dropped in comparison with the second and third,
\[\begin{aligned} T &= -\frac{K(M+m)}{r^{2}}+\frac{1}{2}\frac{Km'r}{r'^{3}}[1+3\cos 2(l-l')], \\ V &= -\frac{3}{2}\frac{Km'r}{r'^{3}}\sin 2(l-l'). \end{aligned}\]

Finally, let \(n\) and \(n'\) be the mean motions of the Moon and Sun as found from observations, and \(a\) and \(a'\) their mean distances from the Earth as inferred from those motions by the theory of elliptic motion. Then (\Go{en-1-s65}{§ 65})
\[K(M+m)=n^{2}a^{3}\]
and, very nearly,
\[K(m'+M)=n'^{2}a'^{3}=Km',\]
\NFolio{MB4}{163}since \(M\) is less than a \(300000\)th part of \(m'\) (\Go{en-1-s66}{§ 66}). Thus if we also set
\[n'^{2}=n^{2}w,\]
we get
\[Km'=n^{2}a'^{3}w.\]

Introducing these values of \(K(M+m)\) and \(Km'\) into the equations for \(T\), \(V\), \(W\), dividing each equation by \(n^{2}a\), and using for brevity the abbreviations
\[\frac{T}{n^{2}a}=T_1,\quad \frac{V}{n^{2}a}=V_1,\quad \frac{W}{n^{2}a}=W_1\]
for the quotients proportional to \(T\), \(V\), \(W\), we find
\[\begin{aligned} T_1 &= -\frac{a^{2}}{r^{2}}+\frac{1}{2}\cdot \frac{r}{a}\cdot \frac{a'^{3}}{r'^{3}}w[1+3\cos 2(l-l')], \\ V_1 &= -\frac{3}{2}\cdot \frac{r}{a}\cdot \frac{a'^{3}}{r'^{3}}w\sin 2(l-l'), \\ W_1 &= 3\frac{r}{a}\cdot \frac{a'^{3}}{r'^{3}}w\cos(l-l')\sin b'. \end{aligned}\]

\SecKey{1-s100}§ 100. The last expressions show very clearly how the forces and their parts compare. Along with the trigonometric functions, they contain three numbers \(\frac{a}{r}\), \(\frac{a'}{r'}\) and \(w\). The first two differ only slightly from unity, but the last, by which the disturbing forces are multiplied, is very small. For (\Go{en-1-s66}{§ 66}) the ratio is
\[n:n'=365\cdot 256:27\cdot 322=13\cdot 36875:1=1:0\cdot 074801,\]
which gives
\[w=\frac{n'^{2}}{n^{2}}=\frac{1}{178\cdot 72}.\]

The difference of the numbers \(\frac{a}{r}\) and \(\frac{a'}{r'}\) from unity is due mainly to the eccentricities \(e\) and \(e'\) of the orbits of the Moon and the Sun. We will treat these eccentricities (roughly \(\frac{1}{18}\) and \(\frac{1}{60}\)), the mutual inclination of the orbits \(\iota=5^{\circ}\,9'\) (\(=\frac{1}{11}\) in parts of the radius), and the value of the ratio \(n':n=\frac{1}{13}\) as small quantities of the first order. \NFolio{MB4}{164}Thus the differences between any powers of \(\frac{a}{r}\) and \(\frac{a'}{r'}\) and unity will also be of the first order, while \(w\) will be of the second order. So every term arising from the perturbation has \(w\) as a factor and will likewise be of the second or a higher order.

To keep our investigation within the necessary bounds, however, with a few special exceptions we will take the perturbation terms only through the \Sp{third} order in what follows. So we will consider only terms having as a factor either \(w\) alone or \(ew\), \(e'w\), \(\iota w\). This excludes, for example, terms multiplied by \(\iota^{2}w\), in keeping with our earlier choice to set \(\cos b'=1\).

In the equation for \(W_1\), in particular, since \(\sin b'\) is of the same order as \(\iota\) (\Go{en-1-s96}{§ 96}), we can leave the factors \(\frac{r}{a}\) and \(\frac{a'^{3}}{r'^{3}}\) out of account. This reduces the equation to
\[W_1=3w\cos(l-l')\sin b'.\]

\SecKey{1-s101}§ 101. We will first try to work out the perturbations of the radius vector and longitude, that is, those arising from the forces \(T\) and \(V\). Since the slight mutual inclination of the Moon's orbit and the Sun's orbit does not enter here (\Go{en-1-s96}{§ 96}), in these calculations we will imagine both bodies moving around the Earth in one and the same plane. But before we start calculating, we would do well to get an overview of how the values of the disturbing forces change with the Moon's position relative to the Sun.

If we take as the unit the force with which the Moon is driven toward the Earth in the absence of the Sun's perturbation, then by \Go{en-1-s99}{§ 99}, and because the ratios \(a:r\) and \(a':r'\) differ so little from \(1:1\), the disturbing forces in the direction of the radius vector and in the direction perpendicular to it approximately
\[=\frac{1}{2}w[1+3\cos 2(l-l')]\text{ and }=-\frac{3}{2}w\sin 2(l-l').\]

The first of these forces has a constant part and a varying part. The constant part, which is also the mean value of this force, equals \(\frac{1}{2}w=\frac{1}{357}\). Since \NFolio{MB4}{165}the force acting along the radius is taken as positive when it tends to move the Moon away from the Earth and so diminish its gravity toward the Earth, we conclude \emph{that the Sun diminishes the Moon's gravity toward the Earth on average by a \(357\)th part of its value.}

The varying part can grow to three times the constant part with either sign, so that one case gives a reduction in gravity four times the mean reduction, and the other an increase in gravity equal to twice the mean reduction. The first happens when \(\cos 2(l-l')=1\) and thus for
\[l-l'=0\text{ and }=180^{\circ},\]
that is, at new and full moon, or at the \Sp{syzygies}. The second happens when \(\cos 2(l-l')=-1\) and thus when
\[l-l'=90^{\circ}\text{ and }=270^{\circ},\]
that is, at the first and last quarters, or at the \Sp{quadratures}. The mean value occurs for \(\cos 2(l-l')=0\) and thus for
\[l-l'=45^{\circ},\quad 135^{\circ},\quad 225^{\circ},\quad 315^{\circ},\]
that is, at the points midway between the syzygies and quadratures, or at the \Sp{octants}.

As for the force
\[=-\frac{3}{2}w\sin 2(l-l')\]
perpendicular to the radius vector, it is zero at the syzygies and quadratures, since there \(\sin 2(l-l')=0\). Its greatest value, \(\frac{3}{2}w=\frac{1}{119}\), is reached at the octants and is alternately negative and positive, that is, directed against the sense of the Moon's motion and in agreement with it (\Go{en-1-s95}{§ 95}), since \(-\sin 2(l-l')\) for
\[l-l'=45^{\circ},\quad 135^{\circ},\quad 225^{\circ},\quad 315^{\circ},\]
respectively,
\[=-1,\quad +1,\quad -1,\quad +1.\]
Thus the force perpendicular to the radius tends to bring the Moon still closer to whichever syzygy it is nearest, namely closer to the new-moon point from the last to the first quarter and closer to the full-moon point from the first to the last quarter. This tendency is greatest at the octants, where it is three times the mean value of the disturbing force in the direction of the radius.

\NFolio{MB4}{166}What we have just noted separately about the two disturbing forces can be brought together in a single proposition. We need only combine the two forces into one. Its direction and strength are as follows.

\emph{During each synodic revolution of the Moon around the Earth, the direction of the disturbing force also turns once around the Moon, only in the opposite sense (from left to right). Thus at the syzygies the force is directed away from the Earth, and at the quadratures toward it. It has its greatest value \(=\frac{4}{2}w\) at the syzygies and its least \(=\frac{2}{2}w\) at the quadratures. At the octants it is nearly \(=\frac{3}{2}w\), or more precisely \(=\frac{1}{2}\sqrt{10}\cdot w\).}

See \Go{en-fig-MB4_166.35}{Fig. 35}, in which \(N\), \(V\), \(E\), \(L\) are the points of new and full moon and of the first and last quarters, and the direction and strength of the disturbing force are shown by the directions and lengths of small arrows.

\Figs{\OneFig{MB4_166.35}{35}}
\SecKey{1-s102}§ 102. \Sp{Additions}. \emph{a}) The Sun's weakening of the Moon's gravity toward the Earth by a \(357\)th part is equivalent to reducing the sum of the masses \(M+m\), to which this gravity is proportional, by the same fraction. For the perturbed Moon, the product of the square of its mean motion and the cube of its mean distance from the Earth accordingly takes the value
\[=K(M+m)(1-\frac{1}{2}w),\]
a decrease from \(K(M+m)\) (\Go{en-1-s65}{§ 65}) in the ratio from \(1\) to \(1-\frac{1}{2}w\). So if we take the mean motion of the perturbed Moon to have the same value \(n\) as for the unperturbed Moon (\Go{en-1-s99}{§ 99}) and set the unperturbed mean distance equal to \(a\) and the perturbed one equal to \(a_{\prime}\), we have
\[n^{2}a_{\prime}^{3}=(1-\frac{1}{2}w)n^{2}a^{3},\]
from which
\[a_{\prime}=(1-\frac{1}{6}w)a=\frac{1071}{1072}\cdot a\]
follows.

We will soon find this small decrease in the mean distance confirmed in another way.

\emph{b}) It plainly makes no difference whether we account for the decrease in the product \(n^{2}a^{3}\) by a \NFolio{MB4}{167}decrease in \(a\) alone or in \(n\) alone, or by changing both \(a\) and \(n\) at the same time. In general, if we call the mean motion and mean distance of the perturbed Moon \(n_{\prime}\) and \(a_{\prime}\), we will have
\[n_{\prime}^{2}a_{\prime}^{3}=(1-\frac{1}{2}w)n^{2}a^{3},\]
or, if we suppose the ratios \(n_{\prime}:n\) and \(a_{\prime}:a\) to differ very little from unity and therefore set
\[n_{\prime}=(1+pw)n\text{ and }a_{\prime}=(1+cw)a,\]
we have
\[(1+pw)^{2}(1+cw)^{3}=1-\frac{1}{2}w,\]
that is,
\[2p+3c=-\frac{1}{2}.\tag{$\alpha$}\]

From this it follows as before, if \(n_{\prime}\) is assumed to have the same value as \(n\), and so \(p=0\), that \(c=-\frac{1}{6}\) and hence
\[a_{\prime}=(1-\frac{1}{6}w)a.\]

If, on the other hand, we took the mean distances \(a\) and \(a_{\prime}\) to be equal for the two motions, we would have \(c=0\), hence \(p=-\frac{1}{4}\) and
\[n_{\prime}=(1-\frac{1}{4}w)n.\]

To give an example in which \(n\) and \(a\) both change, let us stipulate that the area swept out by the radius is always as large in the perturbed motion as in the unperturbed motion. Since in the motion determined by \(a\) and \(n\) the area swept out by the radius in a unit of time equals \(\frac{1}{2}na^{2}\), on our assumption we have
\[na^{2}=n_{\prime}a_{\prime}^{2}=(1+pw)n\cdot (1+2cw)a^{2},\]
so \(p+2c=0\). Taken together with the relation \((\alpha)\), this gives \(p=-1\) and \(c=\frac{1}{2}\), hence
\[n_{\prime}=(1-w)n\text{ and }a_{\prime}=(1+\frac{1}{2}w)a.\]

We can further conclude that if the force perturbing the Moon consisted only of its mean part, pulling the Moon directly away from the Earth and thus leaving the areal velocity unchanged, then in the absence of this perturbation the Moon's mean distance would be smaller by a \(357\)th part and its mean motion greater by a \(179\)th part.

\SecKey{1-s103}\NFolio{MB4}{168}§ 103. To gain a still better understanding of the nature of the disturbing forces, let us try to use geometry to prove directly from the basic conditions of the problem the results we derived in \Go{en-1-s101}{§ 101} from the analytic expressions for \(T\) and \(V\).

Denote the Sun, Earth and Moon by \(S\), \(T\) and \(L\). Set the force with which \(T\) is attracted by \(S\) equal to \(A\), and the line segments
\[ST=1,\quad TL=\alpha,\]
so that \(\alpha\) is nearly \(\frac{1}{400}\). First let \(L\) be between \(S\) and \(T\) (\Go{en-fig-MB4_168.36_a}{Fig. 36}, \emph{a}), that is, let it be at new moon. Then
\[SL=1-\alpha,\]
so the force with which \(L\) is attracted by \(S\)
\[=\frac{A}{(1-\alpha)^{2}}=(1+2\alpha+3\alpha^{2}+\ldots)A.\]

\Figs{\OneFig{MB4_168.36_a}{36 a}}
\Figs{\OneFig{MB4_168.b}{36 b}}
At new moon, then, the forces with which \(T\) and \(L\) are attracted by \(S\) point in the same direction. If they also had equal strength, they would leave the relative positions of \(T\) and \(L\) unchanged, and the motion of \(L\) around \(T\) would be undisturbed. But the force acting on \(L\) is greater by \((2\alpha+3\alpha^{2}+\ldots)A\) than the force \(A\) acting on \(T\). This excess, slightly more than \(2\alpha A=\frac{1}{200}A\), tends to pull \(L\) away from \(T\) toward \(S\), and for that very reason it is the disturbing force exerted by the Sun on the Moon at new moon.

Second, when \(L\) is at full moon, it is again on the same straight line as \(S\) and \(T\), but outside the interval between \(S\) and \(T\), on the side of \(T\) (\Go{en-fig-MB4_168.36_a}{Fig. 36}, \emph{b}). Then
\[SL=1+\alpha.\]
So the force with which \(L\) is attracted by \(S\)
\[=\frac{A}{(1+\alpha)^{2}}=(1-2\alpha+3\alpha^{2}-\ldots)A,\]
less than the force with which \(T\) is driven in the same direction. Consequently \(T\) is drawn away from \(L\). Or rather, since we are concerned only with the motion of \(L\) relative to the Earth taken as at rest, \(L\) is drawn away from \(T\), \NFolio{MB4}{169}and with a force equal to the difference between those forces, that is, \(=(2\alpha-3\alpha^{2}+\ldots)A\), which is slightly less than \(\frac{1}{200}A\).

Thus at full moon as well as at new moon the Sun tends to pull the Moon away from the Earth. In both cases this disturbing force acts with nearly the same strength, a \(200\)th part of the whole force \(A\) with which the Sun attracts the Earth. Yet the disturbing force at new moon exceeds that at full moon by \(6\alpha^{2}A\), that is, by \(\frac{3}{80000}A\).

If \(L\) is in any other position relative to \(T\) and \(S\), lay off (\Go{en-fig-MB4_169.37_und_37*}{Fig. 37}) a line \(TU=A\) from \(T\) toward \(S\) and a line \(LM\) from \(L\) toward \(S\) in the same ratio to \(TU\) as \(TS^{2}\) to \(LS^{2}\). The second line is therefore greater than, equal to, or less than \(TU\) according as \(TS\) is greater than, equal to, or less than \(LS\). The lines \(TU\) and \(LM\) then represent the forces with which \(T\) and \(L\) are attracted by \(S\). Now make
\[TN\equiv UM\text{ and }LO\equiv NM\equiv TU\]
and thus resolve the force \(LM\) into \(LN\) and \(LO\). But the equal and parallel forces \(TU\) and \(LO\) acting on \(T\) and \(L\) produce no change in the relative position of \(T\) and \(L\). It is therefore the remaining force \(LN\) alone that acts to disturb \(L\).

\Figs{\OneFig{MB4_169.37_und_37*}{37 and 37*}}
Let us first assume that \(T\) and \(L\) are equally far from \(S\), which is at least very nearly the case at the quadratures. Then \(TU=LM\) as well, so \(UM\) is parallel to \(TL\) and \(N\) is a point on \(TL\) (\Go{en-fig-MB4_169.37_und_37*}{Fig. 37}*). Hence
\[1:\alpha=TS:TL=NM:NL=A:NL\]
from which
\[NL=\alpha A\]
follows. In agreement with what we found above, the disturbing force \(LN\) at the quadratures is thus directed toward the Earth and is half as great as the force \(2\alpha A\) that draws the Moon away from the Earth at the syzygies.

If \(LS=TS\) does not hold, the point \(N\) does not lie on \(TL\), though it still lies in the plane \(TLS\). It lies on the same side of \(TL\) as \(S\), \NFolio{MB4}{170}or on the opposite side, according as \(LS<\) or \(>TS\). For if \(TS>LS\) (\Go{en-fig-MB4_169.37_und_37*}{Fig. 37}) and \(UM\) were parallel to \(TL\), we would have \(LM<TU\). But in that case \(LM>TU\), so \(TL\) and \(UM\) must diverge and \(N\) must lie on the same side of \(TL\) as \(S\). The proposition is proved similarly for the second case. We thus see, in agreement with what we found above, how the force \(LN\) turns to the right about \(L\) while \(L\) moves to the left about \(T\).

Finally, the forces with which \(T\) is attracted by \(S\) and \(L\) by \(T\) are on average in the ratio (\Go{en-1-s22}{§ 22})
\[n'^{2}a':n^{2}a=w:\alpha,\]
so if, as in \Go{en-1-s101}{§ 101}, we choose the attraction exerted by \(T\) on \(L\) as the unit of force, we have
\[A=w:\alpha\]
which, as it should, turns the expressions \(2\alpha A\) and \(\alpha A\) just found for the disturbing force at the syzygies and quadratures into the expressions \(2w\) and \(w\) previously found for that same force.

Since the forces with which \(S\) acts on \(T\) and \(L\) are nearly equal, it follows also that the forces with which \(L\) is attracted by \(S\) and \(T\) are nearly in the ratio
\[w:\alpha=400:179=2\frac{1}{4}:1\]
so the Moon is drawn toward the Sun with more than twice the force that draws it toward the Earth. That the Moon nevertheless does not leave the Earth and hurry toward the Sun can no longer be a paradox to us.

\ShortRule
\Head{\HeadMark{1-h735}{Third Chapter. On the Principal Perturbations of the Moon’s Motion, Especially the Variation}Third Chapter.\NL On the Principal Perturbations of the Moon's Motion, Especially the Variation.}
\SecKey{1-s104}§ 104. The principal perturbations of the Moon's radius vector and longitude, which we will now work out, are of three kinds. They either are entirely independent of the eccentricities of the Sun's and Moon's orbits, or depend on the former eccentricity, or depend on the latter. Accordingly \NFolio{MB4}{171}they are called the \Sp{variation}, the \Sp{annual equation}, and the \Sp{evection}, respectively. Since the Sun and Moon are assumed to move in the same plane in these perturbations produced by the forces \(T\) and \(V\) (\Go{en-1-s101}{§ 101}), we will begin by using the formulas found in \Go{en-1-s34}{§ 34}. Given a nearly circular and uniform motion of a body in a plane, specified by the polar coordinates \(r\) and \(l\), those formulas determine the forces \(T\) and \(V\) that produce the motion. If \(r\) and \(l\) had the form
\[\begin{aligned}r&=a(1+f'\cos\lambda'+f''\cos\lambda''+\ldots),\\ l&=\lambda+g'\sin\lambda'+g''\sin\lambda''+\ldots,\end{aligned}\]
where \(a\) and \(\lambda\) are the mean values of \(r\) and \(l\), \(f'\), \(g'\), \(\ldots\) are small fractions whose squares could be neglected, and \(\lambda\), \(\lambda'\), \(\lambda''\), \(\ldots\) are angles growing in proportion to the time, then \(T\) and \(V\) turned out to have the form
\[\begin{aligned}T&=-a(n^{2}+F'\cos\lambda'+F''\cos\lambda''+\ldots),\\ V&=-a(G'\sin\lambda'+G''\sin\lambda''+\ldots),\end{aligned}\]
where \(F'\), \(G'\), \(\ldots\) are small fractions depending on \(f'\), \(g'\), \(\ldots\) and on the rates \(n\), \(n'\), \(n''\), \(\ldots\) at which \(\lambda\), \(\lambda'\), \(\lambda''\), \(\ldots\) change.

Here we are to proceed in the opposite direction and find the coordinates \(r\) and \(l\) from the forces \(T\) and \(V\). It is soon clear, however, how those formulas can be used to solve the inverse problem as well. The series for \(r\) and \(T\) have the same form, as do the series for \(l\) and \(V\), and on the whole they differ only in their constant coefficients. So for any two terms in \(T\) and \(V\) for which the term in \(T\) contains as a factor the cosine of an angle growing in proportion to the time and the term in \(V\) contains the sine of the same angle, we must infer two terms with the same cosine and sine in \(r\) and \(l\). This determines the forms of \(r\) and \(l\). To find the still unknown coefficients of the cosines and sines in them, we use those formulas to derive the forces \(T\) and \(V\) from the assumed forms for \(r\) and \(l\) and compare them with the given values of \(T\) and \(V\). Whatever else needs to be said on this point will be clearest from the calculations that follow.

\SecKey{1-s105}§ 105. To make the beginning of our investigation as easy as possible, we will for now leave aside the motion that the Moon, \NFolio{MB4}{172}under the Sun's perturbation, actually has. We will try instead to determine which of all the orbits it can possibly have under this perturbation departs least from circular form and uniform motion, so that the amounts by which \(r\) and \(l\) differ from their mean values arise solely from the perturbation and therefore contain the small perturbation coefficient \(w\) as a factor.

Let \(\lambda\) be the mean value of \(l\). The constant rate at which \(\lambda\) changes is \(n\), and the mean value of \(r\) that follows from this according to the elliptic theory was denoted by \(a\) in \Go{en-1-s99}{§ 99}. As we already know from \Go{en-1-s102}{§ 102}, the mean value of \(r\) in the perturbed motion differs slightly from this. As there, let the latter value be \(a_{\prime}\) and let its difference from \(a\), since it arises from the perturbation, be \(acw\), so that
\[a_{\prime}=a(1+cw)\]
where \(c\) is a constant number still to be determined (equal to \(-\frac{1}{6}\) according to \Go{en-1-s102}{§ 102}).

Also, to keep things as simple as possible, we will leave the eccentricity of the Sun's orbit out of account at first and therefore set \(r'=a'\) and take the longitude \(l'\) to be equal to its mean value, say \(\lambda'\).

Now if we also consider that only the first power of \(w\) is to be taken into account here, and hence that we can put the mean values \(a(1+cw)\) and \(\lambda\), or simply \(a\) and \(\lambda\), in place of \(r\) and \(l\) in the terms multiplied by \(w\), the values found in \Go{en-1-s99}{§ 99} for \(T_{1}\) and \(V_{1}\) reduce to
\[\EqKey{en-eq-741-1}\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{1}{2}w[1+3\cos 2(\lambda-\lambda')],\\ V_{1}&=-\frac{3}{2}w\sin 2(\lambda-\lambda').\end{aligned}\tag{1}\]

From the observation in \Go{en-1-s104}{§ 104}, we may now expect that, as in \(T_{1}\) and \(V_{1}\), there will also be terms in \(r\) and \(l\) multiplied by \(w\cos 2(\lambda-\lambda')\) and \(w\sin 2(\lambda-\lambda')\), respectively, and that \(r\) and \(l\) will therefore equal their mean values plus such terms. We accordingly set
\[\EqKey{en-eq-742-2}\begin{aligned}r&=a(1+cw)[1+fw\cos\lambda_{1}],\\ l&=\lambda+gw\sin\lambda_{1},\end{aligned}\tag{2}\]
where \(f\) and \(g\) are finite constant numbers and \(\lambda_{1}\) has been written for \(2(\lambda-\lambda')\) for brevity. The first consequence is \NFolio{MB4}{173}\[\frac{a^{2}}{r^{2}}=1-2cw-2fw\cos\lambda_{1}\]
and substituting this value in \Go{en-eq-741-1}{(1)} gives
\[\EqKey{en-eq-742-3}\begin{aligned}T_{1}&=-1+(\frac{1}{2}+2c)w+(\frac{3}{2}+2f)w\cos\lambda_{1},\\ V_{1}&=-\frac{3}{2}w\sin\lambda_{1}.\end{aligned}\tag{3}\]

The formulas in \Go{en-1-s34}{§ 34}, on the other hand, give from \Go{en-eq-742-2}{(2)}
\[\begin{aligned}T&=-a(1+cw)\{n^{2}+[(n^{2}+n_{1}^{2})f+2nn_{1}g]w\cos\lambda_{1}\},\\ V&=-a(1+cw)[2nn_{1}f+n_{1}^{2}g]w\sin\lambda_{1},\end{aligned}\]
where \(n_{1}\) denotes the rate of change of \(\lambda_{1}\). Dividing by \(n^{2}a\) (\Go{en-1-s99}{§ 99}) and setting \(n_{1}=kn\) gives
\[\EqKey{en-eq-743-4}\begin{aligned}T_{1}&=-1-cw-[(1+k^{2})f+2kg]w\cos\lambda_{1},\\ V_{1}&=-[2kf+k^{2}g]w\sin\lambda_{1}.\end{aligned}\tag{4}\]

Now if assumption \Go{en-eq-742-2}{(2)} was indeed correct, it must be possible by properly determining the constants \(c\), \(f\), and \(g\) to make these values of \(T_{1}\) and \(V_{1}\) deduced directly from \Go{en-eq-742-2}{(2)} identical with the values \Go{en-eq-742-3}{(3)} of the same quantities. The coefficients of \(\cos\lambda_{1}\) and \(\sin\lambda_{1}\) and the remaining constant term in \Go{en-eq-743-4}{(4)} must then equal the corresponding quantities in \Go{en-eq-742-3}{(3)}, so that
\[\begin{gathered}-c=\frac{1}{2}+2c,\\ -(1+k^{2})f-2kg=\frac{3}{2}+2f,\\ 2kf+k^{2}g=\frac{3}{2}.\end{gathered}\]

In fact \(c\), \(f\), and \(g\) can be determined from these equations without contradiction. We find
\[c=-\frac{1}{6}\]
as we already did in \Go{en-1-s102}{§ 102}, \emph{a}), and
\[\begin{aligned}f&=-\frac{3}{2}\cdot \frac{k+2}{k(k^{2}-1)},\\ g&=\frac{3}{2}\cdot \frac{k^{2}+2k+3}{k^{2}(k^{2}-1)}.\end{aligned}\]

The form assumed for \(r\) and \(l\) in \Go{en-eq-742-2}{(2)} is therefore the right one, and the constants \(c\), \(f\), and \(g\) introduced there must have the values just found if the forces derived from \Go{en-eq-742-2}{(2)} are to agree, as required, with those given in \Go{en-eq-741-1}{(1)}.

\SecKey{1-s106}\NFolio{MB4}{174}§ 106. It remains to calculate the numerical values of \(fw\) and \(gw\). The rate at which \(\lambda_{1}=2(\lambda-\lambda')\) changes is
\[n_{1}=2(n-n')\]
so (\Go{en-1-s100}{§ 100})
\[\begin{aligned}k&=\frac{n_{1}}{n}=2\frac{n-n'}{n}=2\cdot\frac{12\cdot 36875}{13\cdot 36875}\\ &=1\cdot 8504.\end{aligned}\]

This gives
\[f=-1\cdot 2876,\quad g=1\cdot 8297\]
so (\Go{en-1-s100}{§ 100})
\[\begin{aligned}fw&=-\frac{1\cdot 2876}{178\cdot 72}=-\frac{1}{138\cdot 80}=-0\cdot 007204,\\ gw&=\frac{1\cdot 8297}{178\cdot 72}=\frac{1}{97\cdot 677}=0\cdot 010238.\end{aligned}\]

This value of \(gw\) assumes that the longitude \(l\) in which it occurs is expressed in units of the radius. But if, as usual, \(l\) is to be given in degrees, minutes, and seconds, then \(gw\) must be given in those units as well. Now in seconds
\[w=\frac{1}{178\cdot 72}\cdot\frac{1''}{\sin 1''}=1154''1=19'\,14''1\]
and hence
\[gw=1\cdot 8297\times 1154''1=35'\,12''.\]

Putting this all together gives
\[\begin{aligned}r&=a_{\prime}[1-0\cdot 007204\cos 2(\lambda-\lambda')],\\ l&=\lambda+35'\,12''\sin 2(\lambda-\lambda').\end{aligned}\]

\SecKey{1-s107}§ 107. The motion of the Moon thus found departs from its mean uniform circular motion in such a way that its true distance from the Earth is sometimes greater, sometimes less, than the mean distance by a \(139\)th part of that distance, and that, as seen from the Earth, the Moon's true place runs ahead of its mean place or falls behind it by as much as \(35'\).

The distance is greatest, namely \(\frac{140}{139}a_{\prime}\), when \(\cos 2(\lambda-\lambda')=-1\), hence at the quadratures (\Go{en-1-s101}{§ 101}). It is least, namely \(\frac{138}{139}a_{\prime}\), when \(\cos 2(\lambda-\lambda')=1\), hence at the syzygies. The Moon thus describes a kind of ellipse with the Earth at its center and its shortest diameter lying along the line of syzygies (see \Go{en-fig-MB4_175.38}{Fig. 38}).

\NFolio{MB4}{175}In longitude, the true place of the Moon coincides with its mean place when \(\sin 2(\lambda-\lambda')=0\), hence at the syzygies and quadratures. The true place \(W\) is farthest ahead of the mean place \(M\), by \(35'\), when \(\sin 2(\lambda-\lambda')=1\), that is, at the midpoints \(A\) and \(C\) of the first and third quadrants. It is the same amount behind the mean place when \(\sin 2(\lambda-\lambda')=-1\), that is, at the midpoints \(B\) and \(D\) of the second and fourth quadrants. Hence from \(D\) to \(A\) and from \(B\) to \(C\) the Moon's true velocity is greater than its mean velocity, while from \(A\) to \(B\) and from \(C\) to \(D\) it is less.

The equation for \(l\) gives the same result if we find the rate at which \(l\) increases. According to \Go{en-1-s35}{§ 35} \((C)\) that rate
\[\begin{aligned}&=n+n_{1}gw\cos\lambda_{1}\\ &=n[1+kgw\cos 2(\lambda-\lambda')],\end{aligned}\]
where
\[kgw=\frac{1\cdot 8504}{97\cdot 677}=\frac{1}{52\cdot 8}.\]
The greatest and least values of this rate thus differ from its mean value \(n\) by a \(53\)rd part of the mean. It is greatest at the syzygies and least at the quadratures, and it has its mean value at the octants. In agreement with what we found before, it therefore decreases in the first quadrant, increases in the second, and continues to alternate in this way.

\Figs{\OneFig{MB4_175.38}{38}}
\SecKey{1-s108}§ 108. It is not hard to see that these results are correct in general even without calculation. To begin with, the alternately decreasing and increasing velocity of the Moon from one quadrant to the next is explained at once by the fact that the part of the disturbing force perpendicular to the radius vector, and therefore acting nearly in the direction of the orbit, tends to bring the Moon still closer to whichever of the two syzygies it is nearest (\Go{en-1-s101}{§ 101}). Moreover, even if the force driving the Moon toward the Earth were everywhere the same, the orbit would be least curved at the syzygies and most curved at the quadratures simply because the velocity is greatest at the former points and least at the latter. For the greater a body's velocity, the less a force perpendicular to its path deflects it \NFolio{MB4}{176}from that path. But since the Sun weakens the force drawing the Moon toward the Earth at the syzygies and strengthens it at the quadratures, the curvature must be still less at the syzygies compared with the quadratures. This is possible only if the Moon goes farther from the Earth at the quadratures than at the syzygies. Similarly, in the elliptic motion of a body considered in \Go{en-1-s24}{§ 24}, 2), the force directed toward the center of the ellipse was strongest when the body was farthest from the center and weakest when it was closest.

\SecKey{1-s109}§ 109. The terms that must be added to the mean values of the radius vector and longitude to get the true values of these quantities are called \Sp{equations}\Fn{[also sometimes \Sp{inequalities} (\emph{inégalités})].}. They are generally products of constants with the cosines (for the radius) and the sines (for the longitude) of angles that depend on the mean positions of the disturbed and disturbing bodies relative to each other and to their apsides, and hence grow in proportion to the time. These equations are therefore periodic, and the perturbations they express are \Sp{periodic perturbations}. The time it takes the angle to increase by \(360^{\circ}\) is the \Sp{period} of the equation or perturbation, and is found by dividing \(360^{\circ}\) by the rate of increase (\Go{en-1-s34}{§ 34}, Addition). The angle itself is called the \Sp{argument}, and the constant multiplied by its cosine or sine is called the \Sp{coefficient} of the equation. This coefficient also gives the greatest value the equation can reach on either the positive or the negative side.

In the values of \(r\) and \(l\) worked out in \Go{en-1-s105}{§§ 105} and \Go{en-1-s106}{106}, we have thus found two equations, one for \(r\) and one for \(l\), each of which has twice the angular distance of the Moon from the Sun as its argument and hence half a synodic month as its period. The coefficients of these equations are \(-0\cdot 007204a_{\prime}\) and \(35'\,12''\). We will see that, although the Moon's motion is not as simple as the values just found for \(r\) and \(l\) make it out to be, the two equations we have just found still occur among the many that must be added to the mean values of \(r\) and \(l\). Of these two, the equation of longitude is especially noticeable in observations, since its value can rise \NFolio{MB4}{177}to more than half a degree. It is called the \Sp{variation} and was discovered through observation by \Sp{Tycho Brahe} (born 1546, died 1601).

\SecKey{1-s110}§ 110. Changes in the Moon's radius vector can be detected by observing its apparent radius and its horizontal parallax, since these are inversely proportional to the radius vector. For just this reason, every equation of the radius vector will also give rise to an equation of the apparent radius and the horizontal parallax. Indeed, let \(p\) be the horizontal parallax, or the angle subtended by the radius of the Earth's equator as seen from the center of the Moon when the Moon is at a distance \(r\) from the Earth. The mean value of this angle, or the value it has when \(r=a_{\prime}\), is \(57'\,1''\). Hence
\[p=\frac{a_{\prime}}{r}\cdot 57'\,1''.\]

Substituting the value of \(r\) found in \Go{en-1-s106}{§ 106} gives
\[\begin{aligned}p&=[1+0\cdot 007204\cos 2(\lambda-\lambda')]\cdot 57'\,1''\\ &=57'\,1''+24''6\cos 2(\lambda-\lambda'),\end{aligned}\]
and so we have found the term \(24''6\cos 2(\lambda-\lambda')\) as the equation of the horizontal parallax.

In the same way, the Moon's apparent radius
\[\begin{aligned}&=[1+0\cdot 007204\cos 2(\lambda-\lambda')]\cdot 15'\,33''5\\ &=15'\,33''5+6''7\cos 2(\lambda-\lambda');\end{aligned}\]
for \(15'\,33''5\) is the apparent radius of the Moon at its mean distance from the Earth.

Since the Moon's horizontal parallax is used more often in astronomical calculations than its radius vector, the tables drawn up to calculate the Moon's motion give the horizontal parallax \(p\) directly. From this we can derive the radius when necessary by the formula \(r=a_{\prime}\cdot\frac{57'\,1''}{p}\).

\SecKey{1-s111}§ 111. In allowing ourselves here to neglect higher powers of \(\frac{r}{r'}\) and \(w\) (\Go{en-1-s99}{§§ 99} and \Go{en-1-s100}{100}), we cannot expect the coefficients of the equations already found and those yet to be worked out to agree exactly with the coefficients found when those powers are taken into account. For the same reason, a more precise \NFolio{MB4}{178}calculation must yield a far greater number of equations than we find here. In \Sp{Damoiseau's} lunar tables, which differ from observations by only a few seconds, the equations of longitude and horizontal parallax whose argument is \(2(\lambda-\lambda')\) have coefficients \(39'\,29''7\) and \(28''5\) in place of \(35'\,12''\) and \(24''6\), which we found here. The full set of equations in these tables that are independent of the eccentricities of the Moon's and Sun's orbits is
\[\begin{aligned}\text{of longitude: }&-2'\,2''1\sin\delta+39'\,29''7\sin 2\delta\\ &+0''4\sin 3\delta+14''2\sin 4\delta,\\ \text{of horizontal parallax: }&-1''0\cos\delta+28''5\cos 2\delta\\ &+0''2\cos 4\delta,\end{aligned}\]
where \(\delta=\lambda-\lambda'\).\Fn{More accurate values for the lunar perturbations were given by \Sp{Hansen}. See the notes to \Go{en-1-s148}{§§ 148} and \Go{en-1-s149}{149}. Ed.}

It should also be mentioned, as a point of history, that the first of these equations, with the considerable coefficient of \(122''\), arises because the Moon is pulled away from the Earth a little more strongly at new Moon than at full Moon. The ratio of these pulls depends on the ratio of the distances of the Moon and Sun from the Earth (\Go{en-1-s103}{§ 103}). Since that ratio is the same as the ratio of the horizontal parallaxes of the Sun and Moon, the equation is also called the \Sp{parallactic equation}.

\ShortRule
\Head{\HeadMark{1-h766}{Fourth Chapter. On the Annual Equation}Fourth Chapter.\NL On the Annual Equation.}
\SecKey{1-s112}§ 112. In the preceding discussion, the terms of \(T\) and \(V\) multiplied by \(w\) with the argument \(2(\lambda-\lambda')\) pointed to the existence of perturbation equations with that same argument. In the same way, the arguments of all the remaining equations can only be brought to light by expanding these terms multiplied by \(w\) further. The same method by which we determined the coefficients of the equations with argument \(2(\lambda-\lambda')\) can also serve to find \NFolio{MB4}{179}the coefficients of the other equations, as long as we still assume, as in \Go{en-1-s105}{§ 105}, that the Moon's motion departs from perfectly circular and uniform motion solely because of the perturbation by the Sun.

Indeed, suppose further expansion of the terms multiplied by \(w\) has given
\[\EqKey{en-eq-768-1}\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{1}{2}w+F_{1}w\cos\lambda_{1}+F_{2}w\cos\lambda_{2}+\ldots\\ V_{1}&=G_{1}w\sin\lambda_{1}+G_{2}w\sin\lambda_{2}+\ldots\end{aligned}\tag{1}\]
where \(F_{1}\), \(G_{1}\), \(F_{2}\), \(G_{2}\), \(\ldots\) denote finite constants, and \(\lambda_{1}\), \(\lambda_{2}\), \(\ldots\) denote angles changing at the constant rates \(n_{1}\), \(n_{2}\), \(\ldots\). The coordinates \(r\) and \(l\) will accordingly also contain periodic terms with the factor \(w\) whose arguments are \(\lambda_{1}\), \(\lambda_{2}\), \(\ldots\), and no others. For this reason, and because of the expected change in the elliptic relation between \(n\) and \(a\) (\Go{en-1-s102}{§ 102}), we set
\[\EqKey{en-eq-768-2}\begin{aligned}r&=a(1+cw)[1+f_{1}w\cos\lambda_{1}+f_{2}w\cos\lambda_{2}+\ldots],\\ l&=\lambda+g_{1}w\sin\lambda_{1}+g_{2}w\sin\lambda_{2}+\ldots\end{aligned}\tag{2}\]

The first of these equations gives
\[\frac{a^{2}}{r^{2}}=1-2cw-2f_{1}w\cos\lambda_{1}-2f_{2}w\cos\lambda_{2}-\ldots\]
and thus
\[\EqKey{en-eq-769-3}\begin{aligned}T_{1}&=-1+(\frac{1}{2}+2c)w+(F_{1}+2f_{1})w\cos\lambda_{1}+\ldots,\\ V_{1}&=G_{1}w\sin\lambda_{1}+G_{2}w\sin\lambda_{2}+\ldots\end{aligned}\tag{3}\]

If, on the other hand, we expand according to \Go{en-1-s34}{§ 34} the forces that produce the motion expressed by \Go{en-eq-768-2}{(2)}, divide them by \(n^{2}a\), and write for brevity
\[n_{1}=k_{1}n,\quad n_{2}=k_{2}n,\quad\text{etc.}\]
we get (cf. \Go{en-1-s105}{§ 105})
\[\EqKey{en-eq-770-4}\begin{aligned}T_{1}&=-1-cw-[(1+k_{1}^{2})f_{1}+2k_{1}g_{1}]w\cos\lambda_{1}-\ldots\\ V_{1}&=-[2k_{1}f_{1}+k_{1}^{2}g_{1}]w\sin\lambda_{1}-[2k_{2}f_{2}+k_{2}^{2}g_{2}]w\sin\lambda_{2}-\ldots\end{aligned}\tag{4}\]

Since these values of \(T_{1}\) and \(V_{1}\) have the same form as those in \Go{en-eq-769-3}{(3)}, the motion represented by \Go{en-eq-768-2}{(2)}, just as it is a consequence of the forces \Go{en-eq-770-4}{(4)}, can also be taken as a consequence of the forces \Go{en-eq-769-3}{(3)} or \Go{en-eq-768-1}{(1)}, provided we determine the coefficients in \Go{en-eq-768-2}{(2)} so that the coefficients of the corresponding \NFolio{MB4}{180}terms in \Go{en-eq-769-3}{(3)} and \Go{en-eq-770-4}{(4)} are equal, and hence
\[\begin{aligned}-c&=\frac{1}{2}+2c,\\ -(1+k_{1}^{2})f_{1}-2k_{1}g_{1}&=F_{1}+2f_{1},\\ -2k_{1}f_{1}-k_{1}^{2}g_{1}&=G_{1},\\ -(1+k_{2}^{2})f_{2}-2k_{2}g_{2}&=F_{2}+2f_{2},\\ -2k_{2}f_{2}-k_{2}^{2}g_{2}&=G_{2},\end{aligned}\]
etc. The first of these equations gives, as in \Go{en-1-s105}{§ 105},
\[c=-\frac{1}{6}\]
the next two give
\[f_{1}=-\frac{k_{1}F_{1}-2G_{1}}{k_{1}(k_{1}^{2}-1)},\quad g_{1}=\frac{2k_{1}F_{1}-(3+k_{1}^{2})G_{1}}{k_{1}^{2}(k_{1}^{2}-1)}\]
the two after that give
\[f_{2}=-\frac{k_{2}F_{2}-2G_{2}}{k_{2}(k_{2}^{2}-1)},\quad g_{2}=\frac{2k_{2}F_{2}-(3+k_{2}^{2})G_{2}}{k_{2}^{2}(k_{2}^{2}-1)}\]
and so on. This completely determines the coefficients in \Go{en-eq-768-2}{(2)} and with them the motion we sought.

\SecKey{1-s113}§ 113. In the previous chapter, when determining the simplest orbit the Moon perturbed by the Sun can describe, we assumed that the Sun's motion was exactly circular and uniform. We will now take into account the departure from this hypothesis that occurs in nature and investigate the influence that the eccentricity \(e'\) of the Sun's orbit has on the Moon's motion.

Since \(r\) and \(l\) are still to differ from their mean values \(a\) and \(\lambda\) only by terms arising from the perturbation, and therefore having \(w\) as a factor, and since we still take only the first power of \(w\) into account, we have
\[\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{a'^{3}}{2r'^{3}}w[1+3\cos 2(\lambda-l')],\\ V_{1}&=-\frac{3a'^{3}}{2r'^{3}}w\sin 2(\lambda-l'),\end{aligned}\]
where the elliptic values of \(r'\) and \(l'\) must be substituted. If \(\alpha'\) denotes the Sun's mean anomaly (\Go{en-1-s43}{§ 43}), these are
\[r'=a'(1-e'\cos\alpha')\text{ and }l'=\lambda'+2e'\sin\alpha'.\]

It follows that
\[\frac{a'^{3}}{r'^{3}}=1+3e'\cos\alpha'\]
\NFolio{MB4}{181}\[2(\lambda-l')=\lambda_{1}-4e'\sin\alpha'\]
if again we set \(2(\lambda-\lambda')=\lambda_{1}\), and hence
\[\begin{aligned}\cos 2(\lambda-l')&=\cos\lambda_{1}+4e'\sin\alpha'\sin\lambda_{1}\text{\FnM{en31}}\\ &=\cos\lambda_{1}+2e'\cos(\lambda_{1}-\alpha')-2e'\cos(\lambda_{1}+\alpha'),\\ \sin 2(\lambda-l')&=\sin\lambda_{1}-4e'\sin\alpha'\cos\lambda_{1}\text{*)}\\ &=\sin\lambda_{1}+2e'\sin(\lambda_{1}-\alpha')-2e'\sin(\lambda_{1}+\alpha'),\\ \frac{a'^{3}}{r'^{3}}\cos 2(\lambda-l')&=\cos\lambda_{1}+2e'\cos(\lambda_{1}-\alpha')-2e'\cos(\lambda_{1}+\alpha')\\ &\quad+3e'\cos\alpha'\cos\lambda_{1}\\ &=\cos\lambda_{1}+\frac{7}{2}e'\cos(\lambda_{1}-\alpha')-\frac{1}{2}e'\cos(\lambda_{1}+\alpha')\end{aligned}\]\FnT{en31}{By the formulas
\[\cos(x-\xi)=\cos x+\xi\sin x\]
and
\[\sin(x-\xi)=\sin x-\xi\cos x\]
when only the first power of \(\xi\) is retained.}and similarly
\[\frac{a'^{3}}{r'^{3}}\sin 2(\lambda-l')=\sin\lambda_{1}+\frac{7}{2}e'\sin(\lambda_{1}-\alpha')-\frac{1}{2}e'\sin(\lambda_{1}+\alpha').\]

Substituting these into the values of \(T_{1}\) and \(V_{1}\) above gives
\[\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{1}{2}w+\frac{3}{2}w\cos\lambda_{1}+\frac{3}{2}e'w\cos\alpha'\\ &\quad+\frac{21}{4}e'w\cos(\lambda_{1}-\alpha')-\frac{3}{4}e'w\cos(\lambda_{1}+\alpha'),\\ V_{1}&=-\frac{3}{2}w\sin\lambda_{1}-\frac{21}{4}e'w\sin(\lambda_{1}-\alpha')+\frac{3}{4}e'w\sin(\lambda_{1}+\alpha').\end{aligned}\]

This brings the expressions for \(T_{1}\) and \(V_{1}\) to the form \Go{en-eq-768-1}{(1)} assumed in \Go{en-1-s112}{§ 112}, and we can now easily determine the resulting motion from the formulas developed there.

First, the arguments in those formulas are
\[\lambda_{1}=\lambda_{1},\quad\lambda_{2}=\alpha',\quad\lambda_{3}=\lambda_{1}-\alpha',\quad\lambda_{4}=\lambda_{1}+\alpha'\]
so (\Go{en-1-s106}{§ 106})
\[n_{1}=2(n-n'),\quad n_{2}=n'\]
since \(\alpha'=\lambda'-\omega'\) (\Go{en-1-s45}{§ 45}) and the longitude \(\omega'\) of the perigee of the Sun's orbit is constant, or can at least be taken as constant here, and also
\[n_{3}=n_{1}-n_{2},\quad n_{4}=n_{1}+n_{2}.\]
\NFolio{MB4}{182}Further, the coefficients in those formulas are
\[\begin{array}{llll}F_{1}=\frac{3}{2},&F_{2}=\frac{3}{2}e',&F_{3}=\frac{21}{4}e',&F_{4}=-\frac{3}{4}e',\\[7pt] G_{1}=-\frac{3}{2},&G_{2}=0,&G_{3}=-\frac{21}{4}e',&G_{4}=\frac{3}{4}e'.\end{array}\]

With these values of \(F_{1}\), \(G_{1}\), \(F_{2}\), \(G_{2}\), \(\ldots\) and the values that follow from \(n_{1}\), \(n_{2}\), \(\ldots\), namely
\[k_{1}=2\left(1-\frac{n'}{n}\right),\quad k_{2}=\frac{n'}{n},\quad k_{3}=k_{1}-k_{2},\quad k_{4}=k_{1}+k_{2}\]
we now find for \(f_{1}\) and \(g_{1}\) the expressions already found in \Go{en-1-s105}{§ 105}. We then find
\[\begin{array}{ll}f_{2}=\frac{3}{2}e'\cdot\frac{1}{1-k_{2}^{2}},&g_{2}=-3e'\cdot\frac{1}{k_{2}(1-k_{2}^{2})},\\[7pt] f_{3}=-\frac{21}{4}e'\cdot\frac{2+k_{3}}{k_{3}(k_{3}^{2}-1)},&g_{3}=\frac{21}{4}e'\cdot\frac{3+2k_{3}+k_{3}^{2}}{k_{3}^{2}(k_{3}^{2}-1)},\\[7pt] f_{4}=\frac{3}{4}e'\cdot\frac{2+k_{4}}{k_{4}(k_{4}^{2}-1)},&g_{4}=-\frac{3}{4}e'\cdot\frac{3+2k_{4}+k_{4}^{2}}{k_{4}^{2}(k_{4}^{2}-1)};\end{array}\]
and thus the coordinates we sought
\[\begin{aligned}r&=a_{\prime}[1+f_{1}w\cos\lambda_{1}+f_{2}w\cos\alpha'\\ &\quad+f_{3}w\cos(\lambda_{1}-\alpha')+f_{4}w\cos(\lambda_{1}+\alpha')],\\ l&=\lambda+g_{1}w\sin\lambda_{1}+g_{2}w\sin\alpha'\\ &\quad+g_{3}w\sin(\lambda_{1}-\alpha')+g_{4}w\sin(\lambda_{1}+\alpha').\end{aligned}\]

\SecKey{1-s114}§ 114. The eccentricity of the Sun's orbit thus adds three equations to the radius vector as well as to the longitude. The arguments of these equations are the Sun's anomaly and twice the angular distance of the Moon from the Sun, once diminished by the Sun's anomaly and once increased by it. Their coefficients are the eccentricity \(e'\) of the Sun's orbit multiplied by certain functions of the ratio \(n':n\) between the mean motions of the Sun and Moon. To find the coefficients numerically, we now have
\[e'=0\cdot 016792,\quad k_{2}=\frac{n'}{n}=0\cdot 074801\]
and hence
\[\begin{aligned}k_{1}&=2(1-k_{2})=1\cdot 8504,\\ k_{3}&=k_{1}-k_{2}=1\cdot 7756,\\ k_{4}&=k_{1}+k_{2}=1\cdot 9252.\end{aligned}\]

\NFolio{MB4}{183}With these values of \(e'\), \(k_{2}\), \(\ldots\) and with \(w=k_{2}^{2}=0\cdot 005595\) we find
\[f_{2}w=0\cdot 000142,\quad f_{3}w=-0\cdot 000487,\quad f_{4}w=0\cdot 000053.\]

Further, taking for \(w\) its value \(=1154''1\) expressed in seconds (\Go{en-1-s106}{§ 106}) gives
\[g_{2}w=-13'\,2'',\quad g_{3}w=2'\,25'',\quad g_{4}w=-15''\]
and from this and \Go{en-1-s106}{§ 106} we get
\[\begin{aligned}\frac{r}{a_{\prime}}&=1-0\cdot 007204\cos\lambda_{1}+0\cdot 000142\cos\alpha'\\ &\quad-0\cdot 000487\cos(\lambda_{1}-\alpha')+0\cdot 000053\cos(\lambda_{1}+\alpha'),\\ l&=\lambda+35'\,12''\sin\lambda_{1}-13'\,2''\sin\alpha'\\ &\quad+2'\,25''\sin(\lambda_{1}-\alpha')-15''\sin(\lambda_{1}+\alpha').\end{aligned}\]

From the value of \(r\) we also get the horizontal parallax (\Go{en-1-s110}{§ 110}), or \(\frac{a_{\prime}}{r}\cdot 57'\,1''\)
\[\begin{aligned}&=57'\,1''+24''6\cos\lambda_{1}-0''5\cos\alpha'\\ &\quad+1''7\cos(\lambda_{1}-\alpha')-0''2\cos(\lambda_{1}+\alpha').\end{aligned}\]

According to \Sp{Damoiseau}, the coefficients of the last three terms for longitude are
\[-11'\,13''0;\quad+2'\,45''5;\quad-24''6\]
and for horizontal parallax they are
\[-0''3;\quad+1''9;\quad-0''3.\]

\SecKey{1-s115}§ 115. Of the equations just found that arise from the eccentricity of the Sun's orbit, by far the most considerable is the equation of longitude whose argument is the Sun's mean anomaly and whose coefficient is \(-13'\) by our calculation, or more accurately \(-11'\). It was discovered by \Sp{Tycho Brahe}, as was the variation, and is called the \Sp{annual equation} because its period is an (anomalistic) year.

The argument of this equation is the same as that of the Sun's equation of the center, \(+2e'\sin\alpha'\), but the sign is opposite. If we leave the other equations out of account, then according to the annual equation, the farther the true place of the Sun falls \NFolio{MB4}{184}behind or advances ahead of its mean place, the farther the true place of the Moon advances ahead of or falls behind its own mean place, by as much as \(11'\). Accordingly, the Moon's true angular velocity will be greater or less than its mean velocity according as the Sun's true angular velocity is less or greater than its mean velocity.

The same thing is shown directly by the rate of change that follows from the longitude \(\lambda-11'\,13''\sin\alpha'\) according to \Go{en-1-s35}{§ 35}, namely
\[=n-11'\,13''\cdot \sin 1''\cdot n'\cos\alpha'=n(1-0\cdot 000244\cos\alpha')\]
The greatest and least values of the true rate are therefore \(=1\pm 0\cdot 000244\) times the mean. They occur at \(\alpha'=180^{\circ}\) and \(=0^{\circ}\), that is, when the Sun is farthest from and nearest to the Earth and consequently has its least and greatest velocities.

Much the same holds for the Moon's radius vector. The equation for it with the same argument as the annual equation is \(+0\cdot 000142\cos\alpha'\). The Moon's radius is therefore greatest when \(\alpha'=0^{\circ}\) and hence when the Sun's radius is least. The Moon's radius is least when \(\alpha'=180^{\circ}\), when the Sun's radius is greatest.

\emph{Thus in the half year in which the Sun recedes from the Earth and its velocity decreases (from January 1 to July 2), the Moon approaches the Earth and its velocity increases. In the following half year, when the Sun approaches the Earth again and its velocity increases, the Moon recedes from the Earth and its velocity decreases.}

\SecKey{1-s116}§ 116. To see the reason for this phenomenon directly from the nature of the disturbing force, we need only consider that, apart from any particular position of the Moon in its orbit, this force tends to draw the Moon away from the Earth (\Go{en-1-s102}{§ 102}), and obviously does so all the more strongly the nearer the Sun is to the Earth. This force, which is independent of any particular position of the Moon, is represented by the term \(\frac{a'^{3}}{2r'^{3}}w\) in \(T_{1}\) (\Go{en-1-s113}{§ 113}). The term shows that the force is inversely proportional to the cube of the distance of the Sun from the Earth.

Accordingly, the Moon's radius must increase or decrease according as the Sun approaches or recedes from the Earth. Since the force that produces this change acts in the direction of the radius and so leaves the Moon's areal velocity unchanged, \NFolio{MB4}{185}its angular velocity decreases in the former case and increases in the latter.

\Sp{Addition}. It is also easy to see from the formulas
\[r=a_{\prime}[1+f_{2}w\cos\alpha']\text{ and }l=\lambda+g_{2}w\sin\alpha'\]
for this perturbed motion that the areal velocity does not change in the inequality now under discussion. For if, as in \Go{en-1-s35}{§ 35}, \(l'\) denotes the rate of change of \(l\), then
\[l'=n+n'g_{2}w\cos\alpha'=n(1+k_{2}g_{2}w\cos\alpha')\]
and so twice the areal velocity is (ibid.)
\[\begin{aligned}=rrl'&=a_{\prime}^{2}n(1+2f_{2}w\cos\alpha')(1+k_{2}g_{2}w\cos\alpha')\\ &=a_{\prime}^{2}n[1+(2f_{2}+k_{2}g_{2})w\cos\alpha']=a_{\prime}^{2}n,\end{aligned}\]
and is therefore constant, since \(2f_{2}+k_{2}g_{2}=0\) by the values found in \Go{en-1-s113}{§ 113} for \(f_{2}\) and \(g_{2}\).

\ShortRule
\Head{\HeadMark{1-h793}{Fifth Chapter. On Evection}Fifth Chapter.\NL On Evection.}
\SecKey{1-s117}§ 117. In what precedes we found a very nearly circular and uniform motion that the Moon can possibly have when the Sun perturbs its course around the Earth. The Moon would in fact have that motion if at any one time its radius vector and longitude, and the rates at which they change, had the values that follow from the expressions found above (\Go{en-1-s114}{§ 114}) for \(r\) and \(l\) (\Go{en-1-s25}{§ 25}).

This motion differs from a perfectly circular and uniform one only in terms containing \(w\). But observations show clearly enough that the basic form of the Moon's orbit is an ellipse. The eccentricity of this ellipse \(=\frac{1}{18}\), and the equation of the center that follows from it (\Go{en-1-s43}{§ 43}) has a coefficient, \(=6^{\circ}\,17'\), considerably greater than \NFolio{MB4}{186}that of any perturbation equation. In what follows we will therefore base our calculation on this elliptic form in place of the circular one and investigate whether any new inequalities turn up on this hypothesis, and if so what kind. Only in this way can we hope to bring the formulas of the theory into the desired agreement with observations.

\SecKey{1-s118}§ 118. Let \(e\) denote the eccentricity of the Moon's orbit and \(\alpha\) the Moon's mean anomaly. Then its elliptic place, omitting the second and higher powers of \(e\), is determined by
\[r=a(1-e\cos\alpha)\text{ and }l=\lambda+2e\sin\alpha\]
To find the perturbations in the Moon's elliptic course, we will therefore first substitute these elliptic values of \(r\) and \(l\) into the terms of \(T\) and \(V\) multiplied by \(w\). Then \(T\) and \(V\) will still be accurate through the first power of \(w\), and so they will be able to give all the perturbations that have \(w\) and \(ew\), as well as \(e'w\), as factors. Furthermore, the term with factor \(ee'w\) is of higher order and is left out of account here (\Go{en-1-s100}{§ 100}), so even if we took \(e'\) into account now, we would find no terms other than those already worked out in \Go{en-1-s113}{§§ 113} and \Go{en-1-s114}{114}. We therefore simply take the mean values \(a'\) and \(\lambda'\) for the solar coordinates \(r'\) and \(l'\) and write the following in place of the formulas given in \Go{en-1-s99}{§ 99} for \(T_{1}\) and \(V_{1}\).
\[\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{r}{2a}w[1+3\cos 2(l-\lambda')],\\ V_{1}&=-\frac{3r}{2a}w\sin 2(l-\lambda').\end{aligned}\]

Using the elliptic values of \(r\) and \(l\), we now have (cf. \Go{en-1-s113}{§ 113})
\[\begin{aligned}2(l-\lambda')&=\lambda_{1}+4e\sin\alpha,\quad\text{where }\lambda_{1}=2(\lambda-\lambda'),\\ \cos 2(l-\lambda')&=\cos\lambda_{1}-2e\cos(\lambda_{1}-\alpha)+2e\cos(\lambda_{1}+\alpha),\\ \sin 2(l-\lambda')&=\sin\lambda_{1}-2e\sin(\lambda_{1}-\alpha)+2e\sin(\lambda_{1}+\alpha),\\ \frac{r}{a}\cos 2(l-\lambda')&=\cos\lambda_{1}-\frac{5}{2}e\cos(\lambda_{1}-\alpha)+\frac{3}{2}e\cos(\lambda_{1}+\alpha),\\ \frac{r}{a}\sin 2(l-\lambda')&=\sin\lambda_{1}-\frac{5}{2}e\sin(\lambda_{1}-\alpha)+\frac{3}{2}e\sin(\lambda_{1}+\alpha).\end{aligned}\]

\NFolio{MB4}{187}This gives
\[\EqKey{en-eq-798-1}\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{1}{2}w-\frac{1}{2}ew\cos\alpha+\frac{3}{2}w\cos\lambda_{1}\\ &\quad-\frac{15}{4}ew\cos(\lambda_{1}-\alpha)+\frac{9}{4}ew\cos(\lambda_{1}+\alpha),\end{aligned}\tag{1}\]
\[\EqKey{en-eq-798-2}V_{1}=-\frac{3}{2}w\sin\lambda_{1}+\frac{15}{4}ew\sin(\lambda_{1}-\alpha)-\frac{9}{4}ew\sin(\lambda_{1}+\alpha).\tag{2}\]

From this we see that, when we take the eccentricity of the Moon's orbit into account, \(r\) and \(l\) acquire, in addition to the terms we already know with argument \(\lambda_{1}\) and factor \(w\), perturbation terms multiplied by \(ew\) whose arguments are \(\alpha\), \(\lambda_{1}-\alpha\), and \(\lambda_{1}+\alpha\). Adding all these terms to the elliptic values of \(r\) and \(l\) and increasing the mean value of \(r\) by the constant \(acw\) (\Go{en-1-s105}{§ 105}), we set
\[\EqKey{en-eq-799-3}\begin{aligned}\frac{r}{a}&=1-e\cos\alpha+cw+f_{0}ew\cos\alpha+f_{1}w\cos\lambda_{1}\\ &\quad+f_{5}ew\cos(\lambda_{1}-\alpha)+f_{6}ew\cos(\lambda_{1}+\alpha),\end{aligned}\tag{3}\]
\[\EqKey{en-eq-799-4}\begin{aligned}l&=\lambda+2e\sin\alpha+g_{0}ew\sin\alpha+g_{1}w\sin\lambda_{1}\\ &\quad+g_{5}ew\sin(\lambda_{1}-\alpha)+g_{6}ew\sin(\lambda_{1}+\alpha),\end{aligned}\tag{4}\]
and now try to determine the numbers \(c\), \(f_{0}\), \(g_{0}\), \(\ldots\) so that the forces deduced from \Go{en-eq-799-3}{(3)} and \Go{en-eq-799-4}{(4)} are identical to \Go{en-eq-798-1}{(1)} and \Go{en-eq-798-2}{(2)}. But the formulas developed in \Go{en-1-s34}{§ 34} and used so far no longer suffice, because the terms added to the mean values of \(r\) and \(l\) are no longer all so small that their products with one another can be neglected, as we assumed there. For \(r\) and \(l\) both have the form
\[A+Be+Cw+Dew\]
and so the product of \(Be\) and \(Cw\) cannot be disregarded in comparison with the last term \(Dew\). Moreover, since by the assumption in \Go{en-1-s100}{§ 100} \(e\) is of the first order and \(w\) of the second, and hence \(ew\) of the third, we would also have to take the square and cube of \(Be\) into account. But since the terms without \(w\) belong to the purely elliptic motion, and here we are only expanding terms that arise from the perturbation and are therefore multiplied by \(w\), we need take no account of higher powers of \(e\).

Following these observations, to expand first the term \(-\frac{a^{2}}{r^{2}}\) in \Go{en-eq-798-1}{(1)}, we set
\[-e\cos\alpha+cw+f_{0}ew\cos\alpha+f_{1}w\cos\lambda_{1}+\ldots=x\]
\NFolio{MB4}{188}and thus
\[\frac{r}{a}=1+x.\]

It follows, accurately through the second power of \(x\), that
\[\frac{a^{2}}{r^{2}}=1-2x+3x^{2}.\]
But omitting the second powers of \(e\) and \(w\) gives
\[\begin{aligned}3x^{2}&=-6e\cos\alpha(cw+f_{1}w\cos\lambda_{1})\\ &=-6cew\cos\alpha-3f_{1}ew[\cos(\lambda_{1}-\alpha)+\cos(\lambda_{1}+\alpha)],\end{aligned}\]
and hence
\[\begin{aligned}\frac{a^{2}}{r^{2}}&=1+2e\cos\alpha-2cw-(6c+2f_{0})ew\cos\alpha-2f_{1}w\cos\lambda_{1}\\ &\quad-(3f_{1}+2f_{5})ew\cos(\lambda_{1}-\alpha)-(3f_{1}+2f_{6})ew\cos(\lambda_{1}+\alpha).\end{aligned}\]

Substituting this in \Go{en-eq-798-1}{(1)} and setting \(\lambda_{1}-\alpha=\lambda_{5}\) and \(\lambda_{1}+\alpha=\lambda_{6}\) for brevity, we find
\[\EqKey{en-eq-802-1S}\begin{aligned}T_{1}&=-1+(2c+\frac{1}{2})w-2e\cos\alpha+(6c+2f_{0}-\frac{1}{2})ew\cos\alpha\\ &\quad+(2f_{1}+\frac{3}{2})w\cos\lambda_{1}+(3f_{1}+2f_{5}-\frac{15}{4})ew\cos\lambda_{5}\\ &\quad+(3f_{1}+2f_{6}+\frac{9}{4})ew\cos\lambda_{6},\end{aligned}\tag{1*}\]
\[\EqKey{en-eq-802-2S}V_{1}=-\frac{3}{2}w\sin\lambda_{1}+\frac{15}{4}ew\sin\lambda_{5}-\frac{9}{4}ew\sin\lambda_{6}.\tag{2*}\]

\SecKey{1-s119}§ 119. We now have to derive \(T_{1}\) and \(V_{1}\) from the values assumed in \Go{en-eq-799-3}{(3)} and \Go{en-eq-799-4}{(4)} for \(r\) and \(l\). For the reasons given, we cannot use the method of \Go{en-1-s112}{§ 112} here, so we will use the generally valid formulas \((D)\) in \Go{en-1-s36}{§ 36}. Accordingly, in this section as there, let \(r'\) and \(l'\) denote the rates of change of \(r\) and \(l\), and \(r''\) and \(l''\) those of \(r'\) and \(l'\). Let us set the constant rates at which the arguments
\[\lambda,\quad\alpha,\quad\lambda_{1},\quad\lambda_{5},\quad\lambda_{6}\]
change, respectively,
\[=n,\quad k_{0}n,\quad k_{1}n,\quad k_{5}n,\quad k_{6}n\]
with the further observation that \(k_{0}\) is either \(=1\) or differs very little from \(1\). For if \(\omega\) denotes the longitude of the Moon's perigee, then (\Go{en-1-s45}{§ 45})
\[\alpha=\lambda-\omega.\]
But in the elliptic theory \(\omega\) is of constant longitude, so \NFolio{MB4}{189}the rates \(n\) and \(k_{0}n\) of \(\lambda\) and \(\alpha\) are equal, and hence \(k_{0}=1\). If, therefore, \(k_{0}\) differed from \(1\), so that \(\omega\) changed, this could happen only as a result of the perturbation, and so the difference between \(k_{0}\) and \(1\), if there is indeed one, must be of the same order as \(w\). It follows further that in all terms that already contain \(w\) as a factor, \(k_{0}\) can simply be set \(=1\).

We thus find
\[\begin{aligned}\frac{r'}{na}&=k_{0}e\sin\alpha-f_{0}ew\sin\alpha-k_{1}f_{1}w\sin\lambda_{1}\\ &\quad-k_{5}f_{5}ew\sin\lambda_{5}-k_{6}f_{6}ew\sin\lambda_{6},\\ \frac{r''}{nna}&=k_{0}^{2}e\cos\alpha-f_{0}ew\cos\alpha-k_{1}^{2}f_{1}w\cos\lambda_{1}\\ &\quad-k_{5}^{2}f_{5}ew\cos\lambda_{5}-k_{6}^{2}f_{6}ew\cos\lambda_{6},\\ \frac{l'}{n}&=1+2k_{0}e\cos\alpha+g_{0}ew\cos\alpha+k_{1}g_{1}w\cos\lambda_{1}\\ &\quad+k_{5}g_{5}ew\cos\lambda_{5}+k_{6}g_{6}ew\cos\lambda_{6},\\ \frac{l''}{nn}&=-2k_{0}^{2}e\sin\alpha-g_{0}ew\sin\alpha-k_{1}^{2}g_{1}w\sin\lambda_{1}\\ &\quad-k_{5}^{2}g_{5}ew\sin\lambda_{5}-k_{6}^{2}g_{6}ew\sin\lambda_{6}.\end{aligned}\]

From this, taking into account that
\[\begin{aligned}\cos\alpha\cos\lambda_{1}&=\frac{1}{2}\cos\lambda_{5}+\frac{1}{2}\cos\lambda_{6},\\ \sin\alpha\cos\lambda_{1}&=-\frac{1}{2}\sin\lambda_{5}+\frac{1}{2}\sin\lambda_{6},\\ \cos\alpha\sin\lambda_{1}&=\frac{1}{2}\sin\lambda_{5}+\frac{1}{2}\sin\lambda_{6}\end{aligned}\]
we get
\[\begin{aligned}\frac{l'^{2}}{nn}&=1+4k_{0}e\cos\alpha+2g_{0}ew\cos\alpha+2k_{1}g_{1}w\cos\lambda_{1}\\ &\quad+2(k_{1}g_{1}+k_{5}g_{5})ew\cos\lambda_{5}+2(k_{1}g_{1}+k_{6}g_{6})ew\cos\lambda_{6},\\ \frac{rl'^{2}}{nna}&=1+cw+(4k_{0}-1)e\cos\alpha+(4c+f_{0}+2g_{0})ew\cos\alpha\\ &\quad+(f_{1}+2k_{1}g_{1})w\cos\lambda_{1}+(f_{5}+2f_{1}+k_{1}g_{1}+2k_{5}g_{5})ew\cos\lambda_{5}\\ &\quad+(f_{6}+2f_{1}+k_{1}g_{1}+2k_{6}g_{6})ew\cos\lambda_{6};\end{aligned}\]
and hence
\[\EqKey{en-eq-805-5}\begin{aligned}T_{1}=\frac{r''-rl'^{2}}{nna}&=-1-cw+F_{0}e\cos\alpha+F_{1}w\cos\lambda_{1}\\ &\quad+F_{5}ew\cos\lambda_{5}+F_{6}ew\cos\lambda_{6},\end{aligned}\tag{5}\]
where
\[\begin{aligned}F_{0}&=-4k_{0}+1+k_{0}^{2}-2(2c+f_{0}+g_{0})w,\\ F_{1}&=-(1+k_{1}^{2})f_{1}-2k_{1}g_{1},\\ F_{5}&=-2f_{1}-k_{1}g_{1}-(1+k_{5}^{2})f_{5}-2k_{5}g_{5},\\ F_{6}&=-2f_{1}-k_{1}g_{1}-(1+k_{6}^{2})f_{6}-2k_{6}g_{6};\end{aligned}\]
\NFolio{MB4}{190}and after expanding \(\frac{rl''}{nna}\) and \(\frac{r'l'}{nna}\) in the same way,
\[\EqKey{en-eq-805-6}\begin{aligned}V_{1}=\frac{2r'l'+rl''}{nna}&=G_{0}e\sin\alpha+G_{1}w\sin\lambda_{1}\\ &\quad+G_{5}ew\sin\lambda_{5}+G_{6}ew\sin\lambda_{6},\end{aligned}\tag{6}\]
where
\[\begin{aligned}G_{0}&=2k_{0}-2f_{0}w-2k_{0}^{2}-g_{0}w-2cw,\\ G_{1}&=-2k_{1}f_{1}-k_{1}^{2}g_{1},\\ G_{5}&=-2k_{5}f_{5}-2k_{1}f_{1}-k_{1}g_{1}-k_{5}^{2}g_{5}+\frac{1}{2}k_{1}^{2}g_{1}+f_{1},\\ G_{6}&=-2k_{6}f_{6}-2k_{1}f_{1}+k_{1}g_{1}-k_{6}^{2}g_{6}+\frac{1}{2}k_{1}^{2}g_{1}-f_{1}.\end{aligned}\]

\SecKey{1-s120}§ 120. To determine the coefficients in the expressions \Go{en-eq-799-3}{(3)} and \Go{en-eq-799-4}{(4)} for \(r\) and \(l\), which is the aim of our problem, and to make sure that the forms we have assumed for \(r\) and \(l\) are indeed the right ones, we must compare the values of \(T_{1}\) and \(V_{1}\) now expressed in two ways, taking each of the arguments \(\alpha\), \(\lambda_{1}\), \(\lambda_{5}\), \(\lambda_{6}\) in turn.

Comparing the two values of \(T_{1}\) in \Go{en-eq-802-1S}{(1*)} and \Go{en-eq-805-5}{(5)} gives
\[-c=2c+\frac{1}{2}\tag*{[1]}\]
\[F_{0}=-2+(6c+2f_{0}-\frac{1}{2})w\tag*{[2]}\]
\[F_{1}=2f_{1}+\frac{3}{2}\tag*{[3]}\]
\[F_{5}=3f_{1}+2f_{5}-\frac{15}{4}\tag*{[4]}\]
\[F_{6}=3f_{1}+2f_{6}+\frac{9}{4}\tag*{[5]}\]
and comparing the two values of \(V_{1}\) in \Go{en-eq-802-2S}{(2*)} and \Go{en-eq-805-6}{(6)} gives
\[\begin{array}{llll}\text{[6]}&G_{0}=0,&\text{[8]}&G_{5}=\frac{15}{4},\\[7pt] \text{[7]}&G_{1}=-\frac{3}{2},&\text{[9]}&G_{6}=-\frac{9}{4}.\end{array}\]

The first of these nine equations gives \(c=-\frac{1}{6}\), as we already found. In the other eight equations, the values for \(F_{0}\), \(\ldots\) and \(G_{0}\), \(\ldots\) from \Go{en-1-s119}{§ 119} are to be substituted. Of these, [3] and [7] give the coefficients \(f_{1}\) and \(g_{1}\) of the variation, already worked out in \Go{en-1-s105}{§ 105}. We will look at equations [2] and [6] more closely in the next chapter. For now let us try to determine the coefficients of the arguments \(\lambda_{5}\) and \(\lambda_{6}\) from the four equations still left. This \NFolio{MB4}{191}is quite easy. For after making the substitution just indicated and setting the numbers
\[\left.\begin{aligned}\frac{15}{4}-5f_{1}-k_{1}g_{1}&=p_{5},\\ -\frac{15}{4}+f_{1}-2k_{1}f_{1}-k_{1}g_{1}+\frac{1}{2}k_{1}^{2}g_{1}&=q_{5},\\ -\frac{9}{4}-5f_{1}-k_{1}g_{1}&=p_{6},\\ \frac{9}{4}-f_{1}-2k_{1}f_{1}+k_{1}g_{1}+\frac{1}{2}k_{1}^{2}g_{1}&=q_{6}\end{aligned}\right\}\tag{M}\]
we get the equations
\[p_{5}=(3+k_{5}^{2})f_{5}+2k_{5}g_{5}\tag*{[4]}\]
\[q_{5}=2k_{5}f_{5}+k_{5}^{2}g_{5}\tag*{[8]}\]
\[p_{6}=(3+k_{6}^{2})f_{6}+2k_{6}g_{6}\tag*{[5]}\]
\[q_{6}=2k_{6}f_{6}+k_{6}^{2}g_{6}.\tag*{[9]}\]

The first two of these give
\[\left.\begin{aligned}&f_{5}=-\frac{k_{5}p_{5}-2q_{5}}{k_{5}(1-k_{5}^{2})},\quad g_{5}=\frac{2k_{5}p_{5}-(3+k_{5}^{2})q_{5}}{k_{5}^{2}(1-k_{5}^{2})},\\ &\text{and the last two give:}\\ &f_{6}=-\frac{k_{6}p_{6}-2q_{6}}{k_{6}(1-k_{6}^{2})},\quad g_{6}=\frac{2k_{6}p_{6}-(3+k_{6}^{2})q_{6}}{k_{6}^{2}(1-k_{6}^{2})}.\end{aligned}\right\}\tag{N}\]

\SecKey{1-s121}§ 121. To determine the values of \(f_{5}\), \(g_{5}\), \(f_{6}\), \(g_{6}\) numerically from the formulas just found, we need to know the numerical values of \(f_{1}\), \(g_{1}\), \(k_{1}\), \(k_{5}\), \(k_{6}\). The first three of these were already calculated in \Go{en-1-s106}{§ 106}, namely
\[f_{1}=-1\cdot 2876,\quad g_{1}=1\cdot 8297,\quad k_{1}=1\cdot 8504.\]

Further, since \(\lambda_{5}=\lambda_{1}-\alpha\), \(\lambda_{6}=\lambda_{1}+\alpha\), and here \(k_{0}=1\), we have
\[k_{5}=k_{1}-1=0\cdot 8504,\quad k_{6}=k_{1}+1=2\cdot 8504.\]
By \((M)\) this gives the numbers
\[\begin{array}{ll}p_{5}=6\cdot 8023,&p_{6}=p_{5}-6=0\cdot 8023,\\ q_{5}=-0\cdot 5257,&q_{6}=14\cdot 8209.\end{array}\]
With these values of \(k\), \(p\), \(q\), we get from \((N)\)
\[\begin{array}{ll}f_{5}=-29\cdot 039,&f_{6}=-1\cdot 3469,\\ g_{5}=67\cdot 568,&g_{6}=2\cdot 7692.\end{array}\]

Now the eccentricity of the Moon's orbit is \NFolio{MB4}{192}\[e=0\cdot 054844\]
and \(w=0\cdot 0055952\), or \(1154''1\) in seconds (\Go{en-1-s106}{§ 106}), whence
\[\begin{array}{ll}f_{5}ew=-0\cdot 008911,&f_{6}ew=-0\cdot 000413\\ g_{5}ew=1^{\circ}\,11'\,17'',&g_{6}ew=2'\,55''.\end{array}\]

In taking the eccentricity of the Moon's orbit into account, we thus add the following new perturbation equations to those we have already found.
\[\begin{aligned}&\text{for longitude: }&&+1^{\circ}\,11'\,17''\sin\lambda_{5}+2'\,55''\sin\lambda_{6},\\ &\text{for the radius vector: }&&-0\cdot 008911\cos\lambda_{5}-0\cdot 000413\cos\lambda_{6}.\end{aligned}\]

Finally, to determine the parallax, we have (\Go{en-1-s118}{§ 118})
\[\frac{a}{r}=\frac{1}{1+x}=1-x+x^{2}.\]
But if in \(x\) and \(x^{2}\) we take into account only the terms with arguments \(\lambda_{5}\) and \(\lambda_{6}\), we have
\[\begin{aligned}x&=f_{5}ew\cos\lambda_{5}+f_{6}ew\cos\lambda_{6},\\ x^{2}&=-f_{1}ew\cos\lambda_{5}-f_{1}ew\cos\lambda_{6}.\end{aligned}\]

The corresponding equations of the parallax are therefore
\[\begin{aligned}&-57'\,1''\cdot ew[(f_{5}+f_{1})\cos\lambda_{5}+(f_{6}+f_{1})\cos\lambda_{6}]\\ &\quad=+31''9\cos\lambda_{5}+2''8\cos\lambda_{6},\end{aligned}\]
where
\[\lambda_{5}=2(\lambda-\lambda')-\alpha\text{ and }\lambda_{6}=2(\lambda-\lambda')+\alpha.\]

In \Sp{Damoiseau's} work the coefficients of these equations are
\[\begin{array}{lrr}\text{for longitude:}&+1^{\circ}\,16'\,28''2,&+3'\,12''2,\\ \text{for parallax:}&+34''4,&+3''1.\end{array}\]

\SecKey{1-s122}§ 122. The largest of the equations thus found, and indeed of all the perturbation equations, is the equation of longitude whose argument is \(2(\lambda-\lambda')-\alpha\), that is, twice the mean angular distance of the Moon from the Sun diminished by the Moon's mean anomaly. It is called the \Sp{evection} and can change the Moon's longitude by up to \(1^{\circ}\,16'\,28''\) (according to \Sp{Damoiseau}).

At new and full Moon \(2(\lambda-\lambda')=0\) and \(=360^{\circ}\), so \(\sin\lambda_{5}=-\sin\alpha\), and the evection
\[=-1^{\circ}\,16'\sin\alpha.\]
\NFolio{MB4}{193}At the syzygies, then, the evection blends with the equation of the center \(=6^{\circ}\,17'\sin\alpha\), which is reduced in this way to \(5^{\circ}\,1'\sin\alpha\), and thus diminished by the full amount of the evection. At the quadratures, on the other hand, where \(2(\lambda-\lambda')=180^{\circ}\) and \(=360^{\circ}+180^{\circ}\), the evection
\[=+1^{\circ}\,16'\sin\alpha\]
and the equation of the center consequently appears to have become \(7^{\circ}\,33'\sin\alpha\), and thus to have increased by the full amount of the evection.

In the earliest times astronomers determined the Moon's motion only from eclipses, and thus from observations of new and full Moons, so they found the equation of the center to be too small by the full amount of the evection. \Sp{Hipparchus}, an astronomer of the Alexandrian school in the second century before our era, seems to have been the first to observe the Moon at the quadratures as well, and found great departures from the theory accepted up to that time. \Sp{Ptolemy}, an astronomer of the same school in the second century after Christ, determined the law and magnitude of these departures and thus became the discoverer of the evection.

\SecKey{1-s123}§ 123. Just as the evection is the greatest of the perturbation equations of longitude, so the equation of the radius vector with the same argument as the evection stands out as the greatest of the equations of the radius. As I will show, the effect these two equations produce together can be pictured as a change in the form and position of the Moon's ellipse according to a very simple law.

Since \(\alpha=\lambda-\omega\), the argument is
\[2(\lambda-\lambda')-\alpha=\lambda-(2\lambda'-\omega).\]
Now \(2\lambda'-\omega\), which we will set equal to \(\omega_{\prime}\), changes at a rate that is not very great compared with that of \(\lambda\). Further, by our calculation the ratio is
\[g_{5}:f_{5}=-2\cdot 33:1\]
and so does not differ much from the ratio \(-2:1\). The difference is just as small according to \Sp{Damoiseau}, for whom
\[f_{5}ew=-\frac{32''8}{57'\,1''}=-\frac{1}{104\cdot 3}\]
and \NFolio{MB4}{194}\[g_{5}ew=1^{\circ}\,16'\,28''2\cdot \sin 1''=\frac{1}{45\cdot 0}\]
so that
\[g_{5}:f_{5}=-2\cdot 32:1.\]
If we therefore set
\[g_{5}ew=2e_{\prime},\text{ then approximately }f_{5}ew=-e_{\prime}\]
the two equations of longitude and radius in question become
\[2e_{\prime}\sin(\lambda-\omega_{\prime})\text{ and }-e_{\prime}\cos(\lambda-\omega_{\prime})\]
and thus have the same form as in a purely elliptic motion where the eccentricity \(=e_{\prime}\) and the longitude of perigee \(=\omega_{\prime}\).

Leaving aside all the other perturbations, we therefore have
\[\begin{aligned}\frac{r}{a_{\prime}}&=1-e\cos(\lambda-\omega)-e_{\prime}\cos(\lambda-\omega_{\prime}),\\ l&=\lambda+2e\sin(\lambda-\omega)+2e_{\prime}\sin(\lambda-\omega_{\prime});\end{aligned}\]
that is, because of the evection, a second elliptic inequality is added to the one whose eccentricity is \(e\) and whose longitude of perigee is \(\omega\). Its elements are
\[e_{\prime}=\frac{1}{90}=\frac{1}{5}\cdot\frac{1}{18}=\frac{1}{5}e,\text{ and }\omega_{\prime}=2\lambda'-\omega.\]

But these two elliptic inequalities are easily combined into a single one. For if we expand the cosines and sines in the usual way and then set
\[\begin{aligned}e\cos\omega+e_{\prime}\cos\omega_{\prime}&=E\cos\Omega,\\ e\sin\omega+e_{\prime}\sin\omega_{\prime}&=E\sin\Omega,\end{aligned}\tag{$\alpha$}\]
we get
\[\frac{r}{a_{\prime}}=1-E\cos(\lambda-\Omega)\text{ and }l=\lambda+2E\sin(\lambda-\Omega).\]

The evection, combined with the Moon's original elliptic motion determined by \(e\) and \(\omega\), therefore again produces an elliptic motion determined by \(E\) and \(\Omega\), except that these last two elements change fairly rapidly and nonuniformly, while \(e\) is constant and \(\omega\), as the next chapter will show, increases slowly and in proportion to the time.

\SecKey{1-s124}§ 124. The law of change of \(E\) and \(\Omega\) expressed by the formulas \((\alpha)\) is easy to show graphically. \NFolio{MB4}{195}Let the Earth be at \(T\) (\Go{en-fig-MB4_195.39}{Fig. 39}), let \(TX\) be the fixed line drawn in the plane of motion from which longitudes are counted, and let \(c\) be the center of the ellipse the Moon describes about \(T\) without the influence of the evection. Then \(XTc=180^{\circ}+\omega\) and, if we set \(a_{\prime}=1\), \(Tc=e\). Further, let
\[TX^{\wedge}cC=180^{\circ}+\omega_{\prime}\]
and
\[cC=e_{\prime}\]
Then projecting the sides of the triangle \(TcC\) first onto \(TX\) and then onto a line crossing \(TX\) at right angles gives
\[\begin{aligned}TC\cos XTC&=-e\cos\omega-e_{\prime}\cos\omega_{\prime}=-E\cos\Omega,\\ TC\sin XTC&=-e\sin\omega-e_{\prime}\sin\omega_{\prime}=-E\sin\Omega,\end{aligned}\]
and hence
\[TC=E\text{ and }XTC=180^{\circ}+\Omega\]
so \(C\) is the center of the ellipse changed by the evection.

\Figs{\OneFig{MB4_195.39}{39}}
But we have
\[cC=e_{\prime}=\frac{1}{5}e=\frac{1}{5}Tc\]
and, by \(\omega_{\prime}=2\lambda'-\omega\),
\[Tc^{\wedge}cC=TX^{\wedge}cC-XTc=\omega_{\prime}-\omega=2(\lambda'-\omega)\]
and we therefore conclude as follows.

\emph{The form and position of the ellipse described by the Moon about the Earth \(T\), which lies at one of its foci, appear to vary under the influence of the evection in such a way that its center \(C\) describes a circle at a distance \(cC=\frac{1}{5}Tc\) around the center \(c\) of the ellipse that would occur without the influence of the evection. It does so in such a way that the angle \(cC\) makes with \(Tc\) is always twice the angle \((\lambda'-\omega)\) that the Sun's radius vector makes with \(Tc\), and hence that \(C\) describes the circle twice relative to \(Tc\) during each revolution of the Sun.}

To examine more closely the principal cases that can accordingly occur during one revolution of the Sun, let \(C_{0}\) be the point where the line \(Tc\) extended beyond \(c\) intersects the circle in question. Starting from \(C_{0}\) and going around to the left, divide the circle at \(C_{1}\), \(C_{2}\), \(C_{3}\) into four \NFolio{MB4}{196}equal parts. Let \(S\) also be the place of the Sun. Then in general
\[C_{0}cC=2cTS.\]
So if

1) \(cTS=0\) or \(=180^{\circ}\), that is, if \(S\) lies on the Moon's line of apsides \(Tc\) and hence the times when the Moon is nearest to and farthest from the Earth coincide with the times of the syzygies, then \(C\) is at \(C_{0}\). The eccentricity \(TC\) is then at its greatest value
\[=TC_{0}=\frac{6}{5}\cdot\frac{1}{18}=\frac{1}{15}\]
and the line of apsides has its mean position \(Tc\). But if

2) \(cTS=90^{\circ}\) or \(=270^{\circ}\), so that \(TS\) is perpendicular to \(Tc\) and hence the times of closest and greatest distance from the Earth fall at the times of the quadratures, then \(C_{2}\) is the place of \(C\). The eccentricity is then least, namely
\[=TC_{2}=\frac{4}{5}\cdot\frac{1}{18}=\frac{1}{22\cdot 5}\]
and the line of apsides is again in its mean position.

3) When \(cTS\) is equal to \(1\), \(3\), \(5\), or \(7\) times \(45^{\circ}\), that is, at the times when the closest and greatest distances from the Earth occur midway between the syzygies and quadratures, \(C\) is alternately at \(C_{1}\) and \(C_{3}\). The eccentricity, equal to \(TC_{1}=TC_{3}\), then has, at least approximately, its mean value \(=\frac{1}{18}\), while the line of apsides is as far as it can be on one side or the other from its mean position \(Tc\). The sine of the angle by which it can depart from \(Tc\) is \(cC:Tc=\frac{1}{5}\), so the angle itself \(=11\frac{1}{2}^{\circ}\).

It also follows from the prograde circular motion of \(C\) that when the eccentricity is greatest (least), the line of apsides goes forward (backward) fastest, and that when the line of apsides has gone farthest forward (backward) from its mean position, the eccentricity decreases (increases) fastest.

To this periodic forward and backward motion of the line of apsides we must add its uniform advance, which we are about to examine more closely. It amounts to \(3^{\circ}\,3'\) in a sidereal month. As a result, relative to \(Tc\) the Sun takes \(411\cdot 78\) days to complete its revolution. The point \(C\) therefore describes its circle in \(205\cdot 89\) days and so describes an arc of \(47^{\circ}77\) in one sidereal month. Seen from \(T\), this arc subtends an angle \NFolio{MB4}{197}of \(7\frac{3}{4}^{\circ}\) when \(C_{0}\) is its midpoint, and an angle of \(11^{\circ}\) when \(C_{2}\) is its midpoint. Relative to \(Tc\), then, the line \(TC\) advances by \(7\frac{3}{4}^{\circ}\) in a sidereal month when it moves forward fastest, and its fastest backward motion amounts to \(11^{\circ}\) in the same interval. But since the line \(Tc\) advances by \(3^{\circ}\) among the stars in this time, the greatest prograde motion of the apsides relative to the stars is \(10\frac{3}{4}^{\circ}\) in a sidereal month, and the greatest retrograde motion, \(103\) days later, is \(8^{\circ}\) in a sidereal month.

\ShortRule
\Head{\HeadMark{1-h836}{Sixth Chapter. On the Advance of the Apsides of the Moon’s Orbit}Sixth Chapter.\NL On the Advance of the Apsides of the Moon's Orbit.}
\SecKey{1-s125}§ 125. In the previous chapter, taking the eccentricity of the Moon's orbit into account, we substituted the elliptic values of \(r\) and \(l\) into the terms of \(T_{1}\) and \(V_{1}\) multiplied by \(w\), and the analysis showed us that there were three new inequalities with arguments
\[\alpha,\quad 2(\lambda-\lambda')-\alpha\text{ and }2(\lambda-\lambda')+\alpha.\]
Of these inequalities, we have so far considered only those belonging to the last two arguments and calculated their coefficients. It remains to determine the coefficients \(f_{0}\) and \(g_{0}\) of the terms that have \(\alpha\), or the Moon's mean anomaly itself, as their argument.

The equations for this purpose are [2] and [6] in \Go{en-1-s120}{§ 120}. Substituting for \(F_{0}\) and \(G_{0}\) their values from \Go{en-1-s119}{§ 119} and setting \(c=-\frac{1}{6}\) gives
\[-4k_{0}+3+k_{0}^{2}-(4f_{0}+2g_{0}-\frac{13}{6})w=0\tag*{[2]}\]
\[2k_{0}-2k_{0}^{2}-(2f_{0}+g_{0}-\frac{1}{3})w=0.\tag*{[6]}\]

But these equations determine only the sum \(2f_{0}+g_{0}\), which we will call \(h\), and do not determine \(f_{0}\) and \(g_{0}\) separately. It would have been easy to foresee that this \NFolio{MB4}{198}had to happen. To see it, set
\[e-f_{0}ew=e_{\prime}\text{ and }2e+g_{0}ew=2e_{\prime\prime}\]
and equations \Go{en-eq-799-3}{(3)} and \Go{en-eq-799-4}{(4)} of \Go{en-1-s118}{§ 118} become
\[\frac{r}{a}=1-e_{\prime}\cos\alpha+\ldots\text{ and }l=\lambda+2e_{\prime\prime}\sin\alpha+\ldots\]
So adding the terms \(f_{0}ew\cos\alpha\) and \(g_{0}ew\sin\alpha\) to the terms \(-e\cos\alpha\) and \(2e\sin\alpha\) in the formulas for \(r\) and \(l\) amounts to using one eccentricity \(e_{\prime}\) to calculate \(r\) and another eccentricity \(e_{\prime\prime}\) to calculate \(l\). But the theory of perturbations can determine no more than the difference between these eccentricities, which amounts to
\[e_{\prime\prime}-e_{\prime}=(f_{0}+\frac{1}{2}g_{0})ew=\frac{1}{2}hew.\]
In other words, we have assumed one too many constants to be determined in the formulas for \(r\) and \(l\) (\(e\), \(f_{0}\), \(g_{0}\) instead of \(e_{\prime}\), \(e_{\prime\prime}\)). Consequently, one of the numbers \(f_{0}\) and \(g_{0}\) can be chosen at will, for example \(f_{0}=0\). The two eccentricities then become \(=e\) and \(=e+\frac{1}{2}g_{0}ew\), so \(\frac{1}{2}g_{0}ew\) is the difference to be determined.

As for the number \(k_{0}\) still contained in equations [2] and [6], it is clear at once that it cannot equal unity as it does in elliptic motion, since that would reduce the equations to the contradictory equations
\[-(2h-\frac{13}{6})w=0\text{ and }(h-\frac{1}{3})w=0\]
Hence \(k_{0}\) differs from \(1\), and the two equations from which we initially expected to determine \(f_{0}\) and \(g_{0}\) will serve instead to determine the sum \(2f_{0}+g_{0}=h\) and the difference \(k_{0}-1\).

Indeed, since this difference arises only from the perturbation, if we set it equal to \(pw\), so that
\[k_{0}=1+pw\]
we have
\[-4k_{0}+3+k_{0}^{2}=-2pw\text{ and }2k_{0}-2k_{0}^{2}=-2pw\]
and equations [2] and [6] thereby become
\[-(2p+2h-\frac{13}{6})w=0\tag*{[2*]}\]
\[-(2p+h-\frac{1}{3})w=0\tag*{[6*]}\]
\NFolio{MB4}{199}from which \(h=\frac{11}{6}\) and \(p=-\frac{3}{4}\) follow, and so
\[e_{\prime\prime}=e_{\prime}(1+\frac{11}{12}w)\text{ and }k_{0}=1-\frac{3}{4}w.\]
But \(\omega=\lambda-\alpha\), and hence the rate of change of the angle \(\omega\), or of the line of apsides, is the rate of change of \(\lambda-\alpha\), that is,
\[=n-k_{0}n=\frac{3}{4}nw.\]
The apsides thus have a uniform and positive motion, that is, they move forward, and their period (\Go{en-1-s99}{§ 99})
\[\begin{aligned}&=360^{\circ}:\frac{3}{4}nw=\frac{4}{3}\cdot\frac{360^{\circ}}{n}\cdot\frac{n^{2}}{n'^{2}}=\frac{4}{3}\cdot\frac{n}{n'}\cdot\frac{360^{\circ}}{n'}\\ &=\frac{4}{3}\cdot\frac{n}{n'}\text{ sidereal years }=17\cdot 825\text{ sidereal years},\end{aligned}\]
since \(\frac{360^{\circ}}{n'}\) is the Sun's sidereal period, and \(\frac{n}{n'}=13\cdot 369\) (\Go{en-1-s100}{§ 100}).

\SecKey{1-s126}§ 126. Leaving aside inequalities that depend on the apparent position of the Moon relative to the Sun, or on the angle \(\lambda-\lambda'\), we have according to \Go{en-1-s125}{§§ 125} and \Go{en-1-s118}{118}
\[\begin{aligned}r&=a(1-\frac{1}{6}w-e_{\prime}\cos\alpha),\\ l&=\lambda+2e_{\prime}(1+\frac{11}{12}w)\sin\alpha;\end{aligned}\]
or, if we set
\[e_{\prime}=e_{0}(1-\frac{1}{6}w)\]
and thus
\[e_{\prime}(1+\frac{11}{12}w)=e_{0}(1-\frac{1}{6}w)(1+\frac{11}{12}w)=e_{0}(1+\frac{3}{4}w),\]
we have
\[r=a(1-\frac{1}{6}w)(1-e_{0}\cos\alpha)\tag{a}\]
\[l=\lambda+2e_{0}(1+\frac{3}{4}w)\sin\alpha\]
Owing to the eccentricity of the Sun's orbit, which we are leaving out of account for now, a term with argument \(\alpha'\) is added in both \(r\) and \(l\) (\Go{en-1-s114}{§ 114}). Just as those inequalities have their origin in the parts of the disturbing force that depend on the angle \(l-l'\), the terms multiplied by \(w\) in the expressions just written for \(r\) and \(l\) arise from the part of the force independent of that angle, namely the term \(\frac{r}{2a}\cdot\frac{a'^{3}}{r'^{3}}w\) in \(T_{1}\) (\Go{en-1-s99}{§ 99}).

\NFolio{MB4}{200}The part of the disturbing force that is independent of the relative positions of the Sun and Moon therefore has three effects. First, it reduces, in the ratio \(1\) to \(1-\frac{1}{6}w\), the mean distance \(a\) of the Moon that follows from its mean motion \(n\). Second, it produces a difference of \(\frac{3}{4}e_{0}w\) between the eccentricities with which the Moon's radius vector and longitude are to be calculated. Third, it causes the apsides of the Moon's orbit to advance at a rate of \(\frac{3}{4}nw\).

But the latter two effects can be represented together in a curious way. For since \(\lambda=\varepsilon+nt\) (\Go{en-1-s45}{§ 45}) and \(k_{0}=1-\frac{3}{4}w\), we have
\[l=\varepsilon+\frac{1}{k_{0}}[k_{0}nt+2e_{0}\sin\alpha].\tag{b}\]

Now \(k_{0}n\) is the rate of change of \(\alpha\) (\Go{en-1-s119}{§ 119}), and a purely elliptic motion is therefore represented by equation (\emph{a}) and by
\[l_{0}=\varepsilon+k_{0}nt+2e_{0}\sin\alpha\tag{c}\]
But the rates at which \(l\) and \(l_{0}\) change are clearly in the constant ratio \(1:k_{0}\). We can therefore picture the difference between the rates of change of \(\lambda\) and \(\alpha\), or the uniform rotation of the line of apsides, and the difference between the eccentricities for \(r\) and \(l\) in the purely elliptic motion, as produced at one stroke by increasing the angular velocity of the radius vector in the elliptic motion expressed by (\emph{a}) and (\emph{c}) in the ratio
\[k_{0}:1=1:1+\frac{3}{4}w\]
so that it becomes \(l_{0}'+\frac{3}{4}wl_{0}'\), where \(l_{0}'\) denotes the angular velocity in the elliptic motion.

We can therefore also picture the Moon moving elliptically around the Earth according to formulas (\emph{a}) and (\emph{c}), while the ellipse itself is rotated in the same direction around the Earth with a velocity \(\frac{3}{4}wl_{0}'\) that is always proportional to the velocity \(l_{0}'\) of the radius.

\SecKey{1-s127}§ 127. \Sp{Additions}. \emph{a}) Consider, in general, two bodies \(A_{0}\) and \(A\) moving in a plane around a fixed point \(O\) in that plane in such a way that their radii \(OA_{0}\) and \(OA\) are always equal and turn about \(O\) with constant areal velocities \NFolio{MB4}{201}\(\frac{1}{2}c_{0}\) and \(\frac{1}{2}c\). Let \(r\) be the common value of the radii, and \(l_{0}'\) and \(l'\) their angular velocities. Then (\Go{en-1-s35}{§ 35})
\[c_{0}=rrl_{0}'\text{ and }c=rrl'\tag{$\alpha$}\]
Thus the angular velocities are also in the constant ratio of the areal velocities. Let this ratio be \(=k_{0}:1\). Then we can picture the motion of the one body \(A\) as arising from that of the other \(A_{0}\) by rotating the orbit in which \(A_{0}\) proceeds about \(O\) with an angular velocity that is to the angular velocity of \(A_{0}\) as \(1-k_{0}\) to \(k_{0}\).

Let \(T_{0}\) and \(T\) also denote the forces that produce the motions of \(A_{0}\) and \(A\). They are directed toward \(O\) (\Go{en-1-s37}{§ 37}), and (\Go{en-1-s36}{§ 36})
\[T_{0}=r''-rl_{0}'^{2}=r''-\frac{c_{0}^{2}}{r^{3}}\]
by \((\alpha)\), and similarly \(T=r''-\frac{c^{2}}{r^{3}}\), hence
\[T-T_{0}=-\frac{c^{2}-c_{0}^{2}}{r^{3}}.\tag{A}\]

``\emph{If, then, a body \(A_{0}\) moves in a plane about a fixed point \(O\) in it with constant areal velocity, and a second motion is derived from this one by letting the orbit itself turn about \(O\), while \(A_{0}\) proceeds along it, at an angular velocity proportional to that of \(A_{0}\), then the difference between the two forces that produce these two motions of \(A_{0}\), both directed toward \(O\), is inversely proportional to the cube of the radius \(OA_{0}\).}'' --- \emph{Princ. philos. nat.}, lib. I. propos. 44.

\emph{b}) It is easy to see that relation \((A)\) must also allow us to determine the motion of the Moon's apsides. For the actual lunar orbit, that is, for the rotating ellipse of \Go{en-1-s126}{§ 126}, twice the areal velocity is
\[c=na_{\prime}^{2};\text{\FnM{en32}}\]\FnT{en32}{Strictly speaking, \(c=na_{\prime}^{2}\sqrt{\frac{p}{a_{\prime}}}\) (\Go{en-1-s52}{§ 52}). But the factor \(\sqrt{\frac{p}{a_{\prime}}}\) can be omitted here because it differs from unity by only \(\frac{1}{2}e^{2}\) (\Go{en-1-s49}{§ 49}).}for the stationary ellipse, on the other hand, it is
\[c_{0}=k_{0}c=k_{0}na_{\prime}^{2}\]
and the force required for motion in this ellipse is (\Go{en-1-s55}{§ 55})
\[T_{0}=-\frac{k_{0}^{2}n^{2}a_{\prime}^{3}}{r^{2}}.\]
\NFolio{MB4}{202}From this and \((A)\) we find the force for the rotating ellipse, and hence the force driving the Moon,
\[T=-\frac{k_{0}^{2}n^{2}a_{\prime}^{3}}{r^{2}}+(k_{0}^{2}-1)\frac{n^{2}a_{\prime}^{4}}{r^{3}}\]
or, if we set \(k_{0}=1+pw\) as in \Go{en-1-s125}{§ 125},
\[T=-(1+2pw)\frac{n^{2}a_{\prime}^{3}}{r^{2}}+2pw\frac{n^{2}a_{\prime}^{4}}{r^{3}}.\]

But according to \Go{en-1-s99}{§ 99}, the same force is
\[T=-\frac{K(M+m)}{r^{2}}+\frac{Km'r}{2a'^{3}}\]
or, since \(\frac{m'}{M+m}=\frac{a'^{3}}{a_{\prime}^{3}}w\) (ibid.),
\[T=-K(M+m)\left(\frac{1}{r^{2}}-\frac{r}{2a_{\prime}^{3}}w\right).\]

This gives the equation
\[n^{2}a_{\prime}^{3}\left[1+2pw\left(1-\frac{a_{\prime}}{r}\right)\right]=K(M+m)\left(1-\frac{r^{3}}{2a_{\prime}^{3}}w\right)\tag{a}\]
which must hold independently of any particular value of \(r\). For \(r=a_{\prime}\) it becomes
\[n^{2}a_{\prime}^{3}=K(M+m)(1-\frac{1}{2}w)\tag{b}\]
in agreement with what was already observed in \Go{en-1-s102}{§ 102}.

Now divide (\emph{a}) by (\emph{b}). This gives
\[1+2pw\left(1-\frac{a_{\prime}}{r}\right)=1+\frac{1}{2}w\left(1-\frac{r^{3}}{a_{\prime}^{3}}\right)\]
and from this
\[p=-\frac{r}{4a_{\prime}^{3}}\cdot\frac{r^{3}-a_{\prime}^{3}}{r-a_{\prime}}=-\frac{r^{3}+a_{\prime}r^{2}+a_{\prime}^{2}r}{4a_{\prime}^{3}}\]
or, since the motion is nearly circular and hence nearly \(r=a_{\prime}\), we have \(p=-\frac{3}{4}\). The rest follows from this as in \Go{en-1-s125}{§ 125}.

This gives some idea of the highly ingenious procedure by which \Sp{Newton} tried to determine the motion of the apsides. \emph{Princ. philos. nat.}, lib. I, sect. IX.

\SecKey{1-s128}§ 128. The advance of the Moon's apsides is a fact observed since the earliest times. Curiously, however, the period of the apsides found from observations is only \(8\cdot 850\) sidereal years, or very nearly half the period we found above, \NFolio{MB4}{203}which is also what \Sp{Newton} found, and after him \Sp{Clairaut}, \Sp{Euler}, and \Sp{d'Alembert}, the most distinguished geometers of their day, when they began to investigate the matter theoretically. \Sp{Clairaut}, who was the first to undertake (in 1743) to work out the lunar perturbations by analysis, was led by this striking difference between theory and observation to conjecture that the law of attraction was less simple than had been assumed since \Sp{Newton}. He thought that a second term should be added to the one inversely proportional to the square of the distance in its expression. This second term would have a considerable effect only on the motion of the apsides, and no appreciable effect on the other inequalities of the Moon or on the motions of the planets. But when he went through all the calculations again with still greater precision to pin down this term, he made an important discovery. If only the expansion is carried far enough, and quantities that at first seem so small as to have almost no effect are retained, the motion of the Moon's apsides turns out to be just as great as it is in nature.

The following sections will try to give some idea of this more precise calculation.

\SecKey{1-s129}§ 129. The values of the coordinates \(r\) and \(l\) found by the calculations so far are correct through the first power of the perturbation coefficient \(w\) and thus through perturbation terms of the third order (\Go{en-1-s100}{§ 100}). To find these values, we began with the terms of \(T_{1}\) and \(V_{1}\) multiplied by \(w\), or with \(P\) and \(Q\) if we set
\[T_{1}=-\frac{a^{2}}{r^{2}}+wP\text{ and }V_{1}=wQ\]
and substituted for \(r\), \(l\), \(r'\), \(l'\), on which \(P\) and \(Q\) depend, the values of these coordinates that are correct through the first order, that is, through the first power of the eccentricities \(e\) and \(e'\). For this made \(T_{1}\) and \(V_{1}\) themselves accurate through \(ew\) and \(e'w\), hence through the third power.

We thus found values of \(r\) and \(l\) correct through the third order from values correct only through the first. Similarly, by repeating the process with these latter values of \(r\) and \(l\) and the values of \(r'\) and \(l'\) accurate through the third order, \NFolio{MB4}{204}and substituting them in \(P\) and \(Q\), we will achieve accuracy through the fifth order.

But before making this substitution, we must expand \(P\) and \(Q\) themselves more accurately than in \Go{en-1-s99}{§ 99}, namely through the third order. We must therefore add to the values of \(P\) and \(Q\) given there first a term arising from the further expansion of \(\varrho\), multiplied by \(\frac{a}{a'}=\frac{1}{399}\), and second, because of the factor \(\cos b'\) in \(T\), \(V\), and \(\varrho\) (\Go{en-1-s96}{§ 96}), a term multiplied by \(\iota^{2}=\frac{1}{121}\). For \(\frac{a}{a'}\) and \(\iota^{2}\) are to be treated as quantities of the second order. Finally, when substituting \(r\), \(l\), \(r'\), \(l'\) in \(P\) and \(Q\), we must also include the second- and third-order terms in the elliptic parts of these coordinates, that is, in the series arranged in powers of the eccentricities that express \(r\), \(l\), etc. in terms of the mean anomalies (\Go{en-1-s51}{§ 51}).

These substitutions and expansions already entail a somewhat lengthy calculation, as one can see. Yet a far longer and more involved calculation is needed to derive, from the values of \(wP\) and \(wQ\) thus determined accurately through the fifth order, the values of \(r\) and \(l\) themselves to the same order, and hence through the second power of \(w\). Even so, we cannot dispense with a calculation carried this far and perhaps farther still if it is to reach its ultimate aim, an accuracy that keeps pace with observations.

One circumstance makes these calculations particularly difficult. In general, the higher the order to which a perturbation term's coefficient belongs by its analytical expression, the smaller it is. But there are frequent exceptions to this rule, so we must take the greatest care in judging which terms to omit because of their high order.

The evection worked out above already gives us an example of such an exception. Its coefficient, which we found to be \(=1^{\circ}\,11'\,17''\), belongs to the third order because of its factor \(ew\), but is nearly twice as large as the coefficient of the variation, \(=35'\,12''\), found in \Go{en-1-s106}{§ 106}, even though the latter is of the second order because its only factor of this kind is \(w\).

\SecKey{1-s130}\NFolio{MB4}{205}§ 130. The evection, the greatest of all the perturbation equations, also increases the rate of motion of the apsides so considerably. Indeed, the numerical values of the coefficients of the evection are nearly of the same order as \(e\). For if we set these coefficients
\[f_{5}ew=Fe\text{ and }g_{5}ew=Ge\]
then
\[\begin{aligned}F&=f_{5}w=-\frac{29\cdot 039}{178\cdot 72}=-0\cdot 16248=-\frac{1}{6\cdot 15}\text{ very nearly},\\ G&=g_{5}w=+\frac{67\cdot 568}{178\cdot 72}=+0\cdot 37806=+\frac{1}{2\cdot 64}\text{ very nearly},\end{aligned}\]
so it is only \(FF\), \(GG\), and \(FG\) that are of roughly the same order as \(e=\frac{1}{18}\). We can therefore expect to get substantially closer to the Moon's true motion, and in particular to find the motion of the apsides much more accurately, if in a second approximation, meant to give the terms of order \(w^{2}\), we correct the elliptic values of \(r\) and \(l\) to be substituted in \(P\) and \(Q\) by the evection alone, as if it were a second equation of the center, leaving out every other term depending on \(w\). We then carry on with the calculation just as if we meant to find only the terms of order \(w\).

We therefore set
\[\begin{aligned}\frac{r}{a}&=1-e\cos\alpha+Fe\cos(\lambda_{1}-\alpha),\\ l&=\lambda+2e\sin\alpha+Ge\sin(\lambda_{1}-\alpha).\end{aligned}\]

This gives
\[\begin{aligned}2(l-\lambda')&=\lambda_{1}+4e\sin\alpha+2Ge\sin(\lambda_{1}-\alpha),\\ \cos 2(l-\lambda')&=\cos\lambda_{1}-2e\cos(\lambda_{1}-\alpha)+2e\cos(\lambda_{1}+\alpha)\\ &\quad-Ge\cos\alpha+Ge\cos(2\lambda_{1}-\alpha);\end{aligned}\]
and hence, if from here on we attend only to the terms with argument \(\alpha\),
\[\frac{r}{a}\cos 2(l-\lambda')=-(G-\frac{1}{2}F)e\cos\alpha\]
and similarly
\[\frac{r}{a}\sin 2(l-\lambda')=-(G-\frac{1}{2}F)e\sin\alpha\]
whence (\Go{en-1-s99}{§ 99}) \NFolio{MB4}{206}\[\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{1}{2}w-\frac{1}{2}ew\cos\alpha-\frac{3}{2}(G-\frac{1}{2}F)ew\cos\alpha,\\ V_{1}&=\frac{3}{2}(G-\frac{1}{2}F)ew\sin\alpha.\end{aligned}\]

We see from this that on the right sides of equations [2] and [6] in \Go{en-1-s120}{§ 120}, which came from comparing the two expressions for the values of \(T_{1}\) and \(V_{1}\) for the argument \(\alpha\), we must add, respectively,
\[-\frac{3}{2}(G-\frac{1}{2}F)w\text{ and }+\frac{3}{2}(G-\frac{1}{2}F)w.\]
The same terms must therefore be added to equations [2*] and [6*] of \Go{en-1-s125}{§ 125}. These become
\[-(2p+2h-\frac{13}{6})w=-\frac{3}{2}(G-\frac{1}{2}F)w\tag*{[2**]}\]
\[-(2p+h-\frac{1}{3})w=\frac{3}{2}(G-\frac{1}{2}F)w\tag*{[6**]}\]
and eliminating \(h\) gives
\[p=-\frac{3}{4}-\frac{9}{4}(G-\frac{1}{2}F)=-1\cdot 7834.\]
This gives (\Go{en-1-s125}{§ 125}) a period of the apsides of
\[\frac{13\cdot 369}{1\cdot 7834}=7\cdot 496\text{ sidereal years}\]
which differs from the true period, \(=8\cdot 850\) years (\Go{en-1-s128}{§ 128}), by less than a sixth of the latter.

\SecKey{1-s131}§ 131. The calculation just made shows at least how strongly the evection can increase the motion of the apsides. For the accuracy with which we have now found this motion is almost a matter of chance. We have taken into account only the influence of the evection on \(P\) and \(Q\), and left unchanged the expansions in \Go{en-1-s119}{§§ 119} and \Go{en-1-s118}{118} of \(r''-rl'^{2}\), \(2r'l'+rl''\), and of the term \(-a^{2}:r^{2}\) of \(T_{1}\). Yet new terms with the argument \(\alpha\) must arise in those expansions too once we take the evection into account as an inequality of the first order. It is soon clear that these new terms can arise only by multiplying the evection by the variation. To find the extra terms due to the evection in those expansions, and so determine the motion of the apsides still more accurately, it will suffice \NFolio{MB4}{207}to set
\[\begin{aligned} \frac{r}{a}&=1+f_1w\cos\lambda_1+Fe\cos(\lambda_1-\alpha)=1+x, \\ l&=\lambda+g_1w\sin\lambda_1+Ge\sin(\lambda_1-\alpha) \end{aligned}.\]
This first gives
\[x^{2}=\ldots+2Ff_1ew\cos(\lambda_1-\alpha)\cos\lambda_1=\ldots+Ff_1ew\cos\alpha\]
and hence
\[\frac{a^{2}}{r^{2}}=1-2x+3x^{2}=\ldots+3Ff_1ew\cos\alpha.\]

Further, we get
\[\begin{aligned} \frac{r'}{na}&=-k_1f_1w\sin\lambda_1-k_5Fe\sin(\lambda_1-\alpha), \\ \frac{l'}{n}&=1+k_1g_1w\cos\lambda_1+k_5Ge\cos(\lambda_1-\alpha), \\ \frac{l''}{nn}&=-k_1^{2}g_1w\sin\lambda_1-k_5^{2}Ge\sin(\lambda_1-\alpha), \\ \frac{l'^{2}}{nn}&=1+2k_1g_1w\cos\lambda_1+2k_5Ge\cos(\lambda_1-\alpha)+k_1k_5Gg_1ew\cos\alpha, \\ \frac{rl'^{2}}{nna}&=\ldots+(k_1Fg_1+k_5Gf_1+k_1k_5Gg_1)ew\cos\alpha, \\ \frac{r'l'}{nna}&=\ldots+\frac{1}{2}k_1k_5(Fg_1-Gf_1)ew\sin\alpha, \\ \frac{rl''}{nna}&=\ldots-\frac{1}{2}(k_1^{2}Fg_1-k_5^{2}Gf_1)ew\sin\alpha. \end{aligned}\]

From this, and since \(r''\) contains no term with argument \(\alpha\), we find
\[\begin{aligned} T_1&=\frac{r''-rl'^{2}}{nna}=\ldots-Aew\cos\alpha, \\ V_1&=\frac{2r'l'+rl''}{nna}=\ldots-Bew\sin\alpha, \end{aligned}\]
where
\[A=k_1Fg_1+k_5Gf_1+k_1k_5Gg_1\]
and
\[\begin{aligned} B&=(\frac{1}{2}k_1-k_5)k_1Fg_1+(k_1-\frac{1}{2}k_5)k_5Gf_1 \\ &=\frac{1}{2}(1-k_5)k_1Fg_1+\frac{1}{2}(1+k_1)k_5Gf_1, \end{aligned}\]
because \(k_1-k_5=1\) (\Go{en-1-s121}{§ 121}). To equations [2] and [6] in \Go{en-1-s120}{§ 120}, and therefore to [2*] and [6*] in \Go{en-1-s125}{§ 125} and to [2**] and [6**] in \Go{en-1-s130}{§ 130}, which the evection has already corrected, if only partly, we must thus add \NFolio{MB4}{208}\(-Aw\) and \(-Bw\) respectively on the left, and \(-3Ff_1w\) (because \(T_1=-a^{2}r^{-2}+\ldots\)) and 0 respectively on the right. The latter equations thereby become
\[\begin{aligned} -2p-2h+\frac{13}{6}-A&=-\frac{3}{2}(G-\frac{1}{2}F)-3Ff_1, \\ -2p-h+\frac{1}{3}-B&=\frac{3}{2}(G-\frac{1}{2}F), \end{aligned}\]
and eliminating \(h\) gives
\[p=-\frac{3}{4}-\frac{9}{4}(G-\frac{1}{2}F)+\frac{1}{2}A-B-\frac{3}{2}Ff_1\]
that is, to the value of \(p\) calculated in \Go{en-1-s130}{§ 130} we must still add the correction
\[\frac{1}{2}A-B-\frac{3}{2}Ff_1=\frac{1}{2}k_1k_5[G(g_1-f_1)+Fg_1]-\frac{3}{2}Ff_1.\]
But with the values found in \Go{en-1-s106}{§§ 106}, \Go{en-1-s121}{121}, and \Go{en-1-s130}{130}, namely
\[\begin{aligned} k_1&=1\cdot8504, & k_5&=0\cdot8504, \\ f_1&=-1\cdot2876, & F&=-0\cdot1625, \\ g_1&=1\cdot8297, & G&=0\cdot3781, \end{aligned}\]
this correction \(=0\cdot3795\) and hence
\[p=-1\cdot7834+0\cdot3795=-1\cdot4039\]
from which we find a period of the apsides of \(=9\cdot522\) years, exceeding the true period of \(8\cdot850\) years by only a thirteenth of the latter\Fn{\Sp{Hansen} puts the annual motion of the line of apsides (for 1800) at \(=146435\cdot6016\) seconds, with a period of \(3232\cdot574\) days. Ed.}.

\ShortRule
\Head{\HeadMark{1-h871}{Seventh Chapter. On the Secular Equation of the Moon}Seventh Chapter.\NL On the Secular Equation of the Moon.}
\SecKey{1-s132}§ 132. To close what could fittingly be said here about the inequalities of the Moon's radius vector and longitude, let us give a brief account of the theory of one further \NFolio{MB4}{209}inequality. In itself it is one of the least noticeable, but it has attracted great interest because it has acted in the same sense for as long as observations exist and because geometers long tried in vain to explain it from the law of universal gravitation. Comparing observations several centuries apart, astronomers found that in each successive century the Moon describes an arc about 21 seconds longer than in the preceding one. The English astronomer \Sp{Halley} (born 1656, died 1742) was the first to call attention to this acceleration of the Moon's motion (in 1693). But it was only through the efforts of \Sp{Laplace} (born 1749, died 1827) that this phenomenon too was traced back to the law of gravitation (in 1787). He showed that its cause lay in the eccentricity of the Earth's orbit, which changes gradually under the influence of the planets.

Indeed, as soon as we also take the second power of this eccentricity into account, the radius vector of the Sun is (\Go{en-1-s51}{§ 51})
\[r'=a'(1-e'\cos\alpha'+e'^{2}\sin\alpha'^{2})=a'(1+x)\]
and hence
\[\begin{aligned} \frac{a'^{3}}{r'^{3}}&=(1+x)^{-3}=1-3x+6x^{2} \\ &=1+3e'\cos\alpha'-3e'^{2}\sin\alpha'^{2}+6e'^{2}\cos\alpha'^{2} \\ &=1+3e'\cos\alpha'+\frac{3}{2}e'^{2}(1+3\cos2\alpha'). \end{aligned}\]

Accordingly, if in
\[T_1=-\frac{a^{2}}{r^{2}}+wP\text{ and }V_1=wQ\]
we take into account only the nonperiodic terms of \(P\) and \(Q\) (\Go{en-1-s99}{§ 99}), we have
\[P=\frac{r}{2a}\cdot\frac{a'^{3}}{r'^{3}}=\frac{1}{2}(1+\frac{3}{2}e'^{2})\text{ and }Q=0.\]

The eccentricity of the Earth's orbit therefore increases by \(\frac{3}{4}e'^{2}w\) the mean value of the disturbing force tending to remove the Moon from the Earth. The mean value of the force acting perpendicular to the radius vector in the plane of the orbit remains zero, as before. If this eccentricity is therefore gradually diminishing, as it has been up to now, then the disturbing force tending on average to draw the Moon away from the Earth will also keep diminishing. Accordingly, the \NFolio{MB4}{210}distance of the Moon from the Earth will gradually diminish, but its angular velocity will increase (cf. \Go{en-1-s116}{§ 116}).

\SecKey{1-s133}§ 133. The value of \(e'\) at the beginning of 1800
\[=0\cdot01679226=C\]
and the decrease of \(e'\) every hundred years
\[=0\cdot00004299=N\]
so if we take the beginning of 1800 as the epoch and let \(t\) denote the number of centuries since then,
\[e'=C-Nt.\]

Neglecting the square and higher powers of \(N\), we can then set
\[\begin{aligned} e'^{2}&=C^{2}-2CNt=C^{2}-2C\sin Nt \\ &=C^{2}+2C\cos(90^{\circ}+Nt) \end{aligned},\]
which gives (\Go{en-1-s132}{§ 132})
\[T_1=-\frac{a^{2}}{r^{2}}+\frac{1}{2}w(1+\frac{3}{2}C^{2})+\frac{3}{2}Cw\cos(90^{\circ}+Nt),\quad V_1=0.\]

From the form thus given to the expression for \(T_1\), we can now deduce the motion we seek in exactly the same way as in \Go{en-1-s113}{§ 113}. There we derived the terms with argument \(\alpha'\) in \(r\) and \(l\) from the term \(\frac{3}{2}e'w\cos\alpha'\) in \(T_1\), the coefficient of \(\sin\alpha'\) in \(V_1\) being zero. We get
\[\begin{aligned} r&=a_{\prime}[1+fw\cos(90^{\circ}+Nt)], \\ l&=\lambda+gw\sin(90^{\circ}+Nt), \end{aligned}\]
where
\[f=\frac{3}{2}C\frac{1}{1-K^{2}},\quad g=-3C\frac{1}{K(1-K^{2})},\quad K=\frac{N}{n}.\]

But omitting the second and higher powers of \(N\), and hence also of \(K\), gives
\[\begin{aligned} f\cos(90^{\circ}+Nt)&=-f\sin Nt=-\frac{3}{2}CNt, \\ g\sin(90^{\circ}+Nt)&=g\cos Nt=-\frac{3Cn}{N}\left(1+\frac{N^{2}}{n^{2}}-\frac{1}{2}N^{2}t^{2}\right), \end{aligned}\]
and thus
\[\begin{aligned} r&=a_{\prime}[1-\frac{3}{2}CNwt], \\ l&=\lambda-\frac{3Cn}{N}w-\frac{3CN}{n}w+\frac{3}{2}CNnw\cdot t^{2}. \end{aligned}\]

\NFolio{MB4}{211}By the first of these equations, \(r\) decreases by \(\frac{3}{2}CNw\cdot a_{\prime}\) in each unit of time. By the second, the rate at which \(l\) changes (\Go{en-1-s10}{§ 10})
\[=n+3CNnw\cdot t\]
and therefore increases by \(3CNnw\) in each unit of time. The decrease of \(r\) is imperceptible in observations, but the increase in the rate of change of \(l\) is perceptible. Since our unit of time here is one century, and therefore \(n\) denotes the Moon's mean motion in 100 Julian years or 36525 days, we have (\Go{en-1-s66}{§ 66})
\[n=\frac{360\times60\times60}{27\cdot3217}\times36525\text{ seconds.}\]

With this value of \(n\) and the values of \(C\) and \(N\) given above, we find the increase in the Moon's motion over a century to be
\[3CNnw=21''00.\]

\Sp{Addition}. The same result can also be reached directly from the proposition that if the force driving the Moon toward the Earth decreases or increases in the ratio \(1:1\mp\frac{1}{2}w\), the mean distance and mean motion change in the ratios \(1:1\pm\frac{1}{2}w\) and \(1:1\mp w\) (\Go{en-1-s102}{§ 102}, \emph{b}). For in each century \(e'^{2}\) decreases by \(2CN\) and hence
\[-T_1=\frac{a^{2}}{r^{2}}-\frac{1}{2}w(1+\frac{3}{2}e'^{2})\]
increases by \(\frac{3}{2}CNw\), so that the force increases in the ratio \(1:1+\frac{3}{2}CNw\). Thus in each century \(a_{\prime}\) must decrease by \(\frac{3}{2}a_{\prime}CNw\) and \(n\) increase by \(3nCNw\).

\SecKey{1-s134}§ 134. The always positive term
\[\frac{3}{2}CNnwt^{2}=10''50\cdot t^{2}\]
by which the mean longitude of the Moon must be corrected according to \Go{en-1-s133}{§ 133} is called the \Sp{secular equation of the Moon}. At the end of the first, second, third, etc. century after the epoch and at the beginning of the corresponding century before it, it is \(10''5\), \(42''0\), \(1'\,34''5\), etc. Setting it \(=1^{\circ}\) gives \(t=\sqrt{\frac{3600}{10\cdot50}}=18\cdot5\). That is, if the mean longitude of the Moon is calculated \NFolio{MB4}{212}using the elements at the epoch for a time \(18\frac{1}{2}\) centuries before or after it, a whole degree must be added.

To see the effect of this equation still more clearly, imagine the mean path of the Moon over several centuries stretched out into a straight line. Let the Moon be at \(A\) at the epoch (\Go{en-fig-MB4_212.40}{Fig. 40}). Let \(A_1\), \(A_2\), \(A_3\), \(\ldots\) and \({}_1A\), \({}_2A\), \({}_3A\), \(\ldots\) be its places, the former 1, 2, 3, \(\ldots\) centuries after the epoch and the latter the same lengths of time before it, if it always had the same velocity as at the epoch itself, so that the parts into which these points divide the line are all of equal length. Now lay off in the direction of motion
\[\begin{gathered} A_1B_1={}_1A_1B=x,\quad A_2B_2={}_2A_2B=4x, \\ A_3B_3={}_3A_3B=9x,\text{ etc., where }x=10''5, \end{gathered}\]
Then \(\ldots{}_2B\), \({}_1B\), \(A\), \(B_1\), \(B_2\), \(\ldots\) are the places of the Moon in the motion accelerated by the secular equation. It is easy to see how, among the lengths traversed in successive centuries,
\[\ldots{}_3B_2B,\quad{}_2B_1B,\quad{}_1BA,\quad AB_1,\quad B_1B_2,\quad B_2B_3,\ldots\]
each is greater than the one before it by \(2x\).

The theory of planetary perturbations shows, however, that although the eccentricity of the Earth's orbit can be taken to change in proportion to the time over several centuries, the square and still higher powers of the time must be taken into account for longer intervals. The eccentricity alternately increases and decreases within certain fairly narrow limits in periods lasting many thousands of years. The same therefore holds for the change in the Moon's mean motion, in which that change of eccentricity is reflected as if in a mirror that magnifies many times. The present acceleration of this motion will one day become a deceleration.

According to \Sp{Damoiseau}, the secular equation, accurate through the third power of the time and taking the beginning of 1801 as the epoch, is \NFolio{MB4}{213}\[10''8786\cdot t^{2}+0''015981\cdot t^{3}\]
The second term is by its nature negative for times before the epoch. It must be taken into account if, for example, one wishes to go back to the lunar eclipse observed by the Chaldeans 720 years before Christ and preserved for us by Ptolemy.

\Figs{\OneFig{MB4_212.40}{40}}
It may also be mentioned that, according to \Sp{Laplace's} further researches (\emph{Mécan. cél.}, vol. III, p. 175), the decrease in the eccentricity of the Earth's orbit also produces secular changes in the longitudes of the Moon's apsides and nodes. This slows the forward motion of the apsides and the backward motion of the nodes, while the Moon's own motion accelerates. The secular equations of these three motions are in the ratios \(3:0\cdot74:1\) to one another.

\Sp{Editor's Note}. The secular change in the Moon's mean longitude gave rise to some very interesting controversies among astronomers a hundred years ago and again in recent decades. \Sp{Hansen} based his lunar tables on the value
\[+12''180t^{2}+0''013473t^{3}\FnM{en33}\]\FnT{en33}{In his later ``\emph{Darlegung der theoretischen Berechnung der in den Mondtafeln angewandten Störungen}'' he calculates
\[+12''557t^{2}+0''012561t^{3}\]
together with the corresponding secular terms for the motion of the line of apsides and the line of nodes, respectively,
\[-38''577t^{2}-0''038590t^{3}\]
and
\[+6''623t^{2}+0''006625t^{3}.\]
}and showed that this represents the solar eclipses used in ancient chronology remarkably well. \Sp{Adams} and \Sp{Delaunay} concluded that \Sp{Hansen}'s value for the coefficient of \(t^{2}\), which agrees closely with the calculations of \Sp{Laplace} and \Sp{Damoiseau}, had to be reduced by \emph{about} \(6''\), or to nearly half its value. \Sp{Hansen} himself became convinced that there was indeed such a reduction as soon as the third-order terms from the element \(\Xi\) (Art. 298 of the ``\emph{Darlegung}'') that he had omitted from the lunar tables were taken into account (the editor saw the result of \Sp{Hansen's} extensive calculation at the beginning of 1863). The influence of this reduction, at least for the eclipses used in chronology, must be offset by other perturbation terms, otherwise those eclipses cannot be represented satisfactorily. This leaves open the question of where such terms come from. \Sp{Hansen} himself pointed out that it would suffice to assume a minute slowing of the Earth's rotation, such that from the age of \Sp{Hipparchus} to the present, or in 2000 years, the length of the sidereal day had increased by an eighty-fourth of a second of time, to offset the differences \NFolio{MB4}{214}under discussion (see the paper ``\emph{Einige Bemerkungen über die Säcularänderung der mittleren Länge des Mondes}''\Qm{10}\Qt{10}{``Some Remarks on the Secular Change in the Mean Longitude of the Moon''} in the \emph{Berichten der mathem.-physischen Classe der Sächs. Gesellschaft der Wiss.} of April 15, 1863). There is no denying that influences capable of acting in the way indicated do exist. We need only recall, for example, the ebb and flow of the tides and the possibility of frictional resistance from the ether.

\ShortRule
\Head{\HeadMark{1-h891}{Eighth Chapter. On Perturbations in the Moon’s Latitude}Eighth Chapter.\NL On Perturbations in the Moon's Latitude.}
\SecKey{1-s135}§ 135. In seeking to determine the principal perturbations of the Moon's longitude and radius vector, we have so far assumed that the Moon and Sun move in the same plane. For at the accuracy intended here, the small inclination of the orbital planes of the Sun and Moon to each other had no effect on these perturbations. But we can no longer leave the inclination of the two orbits out of account when we want to determine the perturbations in the Moon's latitude. They arise precisely because in its annual revolution about the Earth, the Sun is above the plane of the Moon's orbit during one half of the year and below it during the other. Thus to the two forces \(T\) and \(V\) acting in the plane itself is added a third, \(W\), perpendicular to it, which tends to drive the Moon away from the plane, now to one side, now to the other.

The value of this force to the accuracy needed here, after division by \(n^{2}a\), is (\Go{en-1-s100}{§ 100})
\[W_1=3w\cos(l-l')\sin b'\]
where \(b'\) denotes the latitude of the Sun relative to the Moon's orbit. Since \(\cos(l-l')\) is negative from \(l-l'=90^{\circ}\) to \(270^{\circ}\), that is, from first to last quarter, \(W_1\) has the opposite sign from \(b'\) during this time. In other words, in the half of its orbit farther from the Sun, the Moon is driven toward the side of its orbital plane on which the Sun does not lie. From last to first quarter, on the other hand, when the Moon moves in the half of its orbit nearer the Sun, the force \(W\) drives it toward the Sun's side.

\NFolio{MB4}{215}To see the reason for this directly, imagine the orbital plane horizontal and the Sun above it. Of the forces with which any two bodies \(A\) and \(B\) in the plane are attracted by the Sun \(S\), resolved vertically, the greater is the force on the body nearer the Sun, call it \(A\). This is because \(A\) is drawn directly toward \(S\) with a greater force than \(B\), and also because of the two directions \(AS\) and \(BS\), the former makes a smaller angle with the vertical than the latter. Now from first to last quarter the Earth is nearer the Sun, and from last to first the Moon is nearer. Accordingly the Earth is driven upward more strongly in the first interval, and the Moon in the second. But the disturbing force \(W\) is the difference of these two vertical forces (cf. \Go{en-1-s103}{§ 103}), and it therefore drives the Moon upward only in the second interval and downward in the first\Fn{These conclusions are expressed analytically by the expression found in \Go{en-1-s95}{§ 95} for \(W\),
\[W=Km'\left(\frac{1}{\varrho^{3}}-\frac{1}{r'^{3}}\right)z\]
where \(z\), the same as \(QP'\) there, is the distance of the Sun from the plane of the Moon's orbit, \(\varrho\) and \(r'\) are the distances of the Moon and the Earth from the Sun, and thus \(\frac{Km'}{\varrho^{2}}\cdot \frac{z}{\varrho}\) and \(\frac{Km'}{r'^{2}}\cdot \frac{z}{r'}\) are the components along the direction of \(z\) of the forces with which the Moon and the Earth are attracted by the Sun. As the difference of these forces, \(W\) thus has either the same sign as \(z\) or the opposite sign according as \(\varrho\) is less or greater than \(r'\).}.

The same conclusion follows readily from the result found in \Go{en-1-s103}{§ 103}, that the whole force \(LN\) disturbing the Moon \(L\) (\Go{en-fig-MB4_169.37_und_37*}{Fig. 37}) acts in the plane \(TLS\) and tends to drive the Moon away from its radius \(TL\) toward the side on which the Sun \(S\) lies, or toward the opposite side, according as \(T\) or \(L\) is the body farther from \(S\). For if we also picture the plane of the Moon's orbit passing through \(TL\), then in the former case \(L\) is driven away from this plane toward the side on which \(S\) lies; hence, etc.

\Figs{\OneFig{MB4_215.37_und_37*}{37 and 37*}}
\SecKey{1-s136}\NFolio{MB4}{216}§ 136. Before turning to the effects produced by the force \(W\), we must try to put the analytical expression for \(W\) in a form better suited to that purpose.

If, as before, \(\iota\) is the inclination of the orbital planes of the Sun and Moon to each other, and \(\vartheta'\) is the longitude of the ascending node of the Sun's orbit on the Moon's orbit, then
\[\sin b'=\sin\iota\sin(l'-\vartheta')\]
(\Go{en-1-s47}{§ 47}) and hence
\[W_1=3w\sin\iota\cos(l-l')\sin(l'-\vartheta').\]

But since \(\iota w\) is of the third order and we are not to go beyond quantities of the third order here, in this formula we can put \(\iota\) in place of \(\sin\iota\) and put the mean values \(\lambda\) and \(\lambda'\) in place of \(l\) and \(l'\). This gives
\[\begin{aligned} W_1&=3\iota w\cos(\lambda-\lambda')\sin(\lambda'-\vartheta') \\ &=\frac{3}{2}\iota w(\sin\Lambda_1-\sin\Lambda_2), \end{aligned}\]
where for brevity \(\Lambda_1\) and \(\Lambda_2\) have been written for \(\lambda-\vartheta'\) and \(\lambda-2\lambda'+\vartheta'\).

The force \(W\) now drives the Moon to one side or the other of the plane in which it tends to proceed at each instant, whose position is determined by the direction of its velocity at that instant and the position of the Earth. Thus the position of the plane itself changes continually. But among all the different planes into which the Moon's orbit is brought in succession, there will be a certain mean plane that, at least at first sight, seems to remain unchanged. The Moon departs from it by periodically decreasing and increasing quantities, which are only of order \(\iota w\). Thus both its latitude relative to this plane, which we will call \(b\), and the angle its orbital plane at any given instant makes with it, which we will call \(I\), have \(\iota w\) as a factor. To determine the effect of the force \(W\), we will therefore refer the Moon's motion to this mean plane as the reference plane and try to find its latitude \(b\) relative to it.

The force that produces this latitude is perpendicular to the reference plane. Let it be denoted by \(U\). Since the total force on the Moon is made up of \(T\), \(V\), \(W\), \(U\) is the sum of the projections of \(T\), \(V\), \(W\) onto a perpendicular to the reference plane. That is, it is the sum of \(T\), \(V\), \(W\) after each of these forces is multiplied by the sine of the angle its direction makes with the reference plane.

\NFolio{MB4}{217}For the force \(T\) acting in the direction of the radius, this angle \(=b\). For the force \(V\), let the angle be \(=I'\). It is less than \(I\), since the direction of \(V\) lies in the plane of the Moon's orbit and the greatest angle a line in this plane can make with the reference plane is \(I\). Finally, the force \(W\) is perpendicular to the plane of the Moon's orbit and so makes an angle \(=90^{\circ}+I\) with the reference plane. This gives
\[U=T\sin b+V\sin I'+W\cos I\]
and hence, setting
\[\frac{U}{n^{2}a}=U_1,\]
we also have
\[U_1=T_1\sin b+V_1\sin I'+W_1\cos I.\]

But (\Go{en-1-s118}{§ 118})
\[T_1=-a^{2}r^{-2}+\ldots=-1-2e\cos\alpha+\ldots.\]
Further, \(e\) is of the first order, \(V_1\) of the second, and \(W_1\), as well as \(b\), \(I\), and \(I'\), of the third. Since we are to neglect all quantities of the fourth order and higher, the formula reduces to
\[U_1=-b+W_1\]
The term \(-b\) added to \(W_1\) thus arises from the force of the Earth attracting the Moon and so driving it back toward the reference plane. Substituting for \(W_1\) its value above gives
\[\EqKey{en-eq-903-1}U_1=-b+\frac{3}{2}\iota w(\sin\Lambda_1-\sin\Lambda_2)\tag{1}\]
where the angle \(\iota\) and the arc \(\vartheta'\), on which \(\Lambda_1\) and \(\Lambda_2\) depend, are now to be understood as the inclination and longitude of the node of the Sun's orbit relative to the reference plane, or the mean lunar orbit. For the same elements relative to the actual orbit, that is, \(\iota\) and \(\vartheta'\) in their original senses, can clearly differ from these only by quantities of order \(\iota w\).

\SecKey{1-s137}§ 137. From this last expression for \(U_1\) and by reasoning quite similar to that by which we found the perturbations in radius vector and longitude from the expressions for \(T_1\) and \(V_1\), the expression for the motion produced by the force \(U\), and therefore for the latitude \(b\), will consist of terms with arguments \(\Lambda_1\) and \(\Lambda_2\) and factor \(\iota w\). \NFolio{MB4}{218}We therefore set
\[\EqKey{en-eq-904-2}b=h_1\iota w\sin\Lambda_1+h_2\iota w\sin\Lambda_2.\tag{2}\]

On the one hand, this gives
\[\EqKey{en-eq-905-3}U_1=(\frac{3}{2}-h_1)\iota w\sin\Lambda_1-(\frac{3}{2}+h_2)\iota w\sin\Lambda_2.\tag{3}\]

On the other hand, it gives for the distance of the Moon from the reference plane
\[r\sin b=ab=ah_1\iota w\sin\Lambda_1+ah_2\iota w\sin\Lambda_2\]
and hence, by \Go{en-1-s38}{§ 38}, the force perpendicular to the plane that produces the motion thus expressed is
\[U=-n^{2}q_1^{2}ah_1\iota w\sin\Lambda_1-n^{2}q_2^{2}ah_2\iota w\sin\Lambda_2\]
where \(nq_1\) and \(nq_2\) denote the rates at which the arguments \(\Lambda_1\) and \(\Lambda_2\) change, and consequently
\[U_1=-q_1^{2}h_1\iota w\sin\Lambda_1-q_2^{2}h_2\iota w\sin\Lambda_2.\tag{4}\]

Comparing this expression for \(U_1\) with \Go{en-eq-905-3}{(3)} above gives
\[\EqKey{en-eq-907-5}\frac{3}{2}-h_1=-q_1^{2}h_1\tag{5}\]
\[\EqKey{en-eq-907-6}\frac{3}{2}+h_2=+q_2^{2}h_2\tag{6}\]
from which \(h_1\) and \(h_2\) are now to be determined.

\SecKey{1-s138}§ 138. On the hypothesis that the mean position of the Moon's orbit taken as the reference plane remains unchanged, and since the plane of the Sun's orbit, or rather the Earth's, changes its position only extremely slowly, the nodes of the Sun's orbit on the reference plane must likewise be taken as fixed and the arc \(\vartheta'\) as constant. Hence the rates of change of \(\lambda-\vartheta'\) and \(\lambda-2\lambda'+\vartheta'\), or \(\Lambda_1\) and \(\Lambda_2\), are \(n\) and \(n-2n'\), and thus (\Go{en-1-s100}{§ 100})
\[q_1=1\text{ and }q_2=1-\frac{2n'}{n}=0\cdot85040.\]

Therefore by equation \Go{en-eq-907-6}{(6)}
\[h_2=-\frac{3}{2(1-q_2^{2})}=-5\cdot4185\]
and since the observed mean value of the inclination is \(\iota=5^{\circ}\,8'\,48''=18528''\), and \(w=0\cdot005595\),
\[h_2\iota w=-562''=-9'\,22''\]
\NFolio{MB4}{219}so the second term in expression \Go{en-eq-904-2}{(2)} for \(b\) is
\[-9'\,22''\sin(\lambda-2\lambda'+\vartheta').\]

On the other hand, with \(q_1=1\), equation \Go{en-eq-907-5}{(5)} becomes
\[\frac{3}{2}-h_1=-h_1\]
This is a contradiction and is, as we may already suspect, a consequence of the hypothesis on which we proceeded, contrary to nature, that the mean position of the Moon's orbit remains unchanged. For the ancient Chaldeans already observed that while the inclination of the Moon's orbit to the Sun's orbit is on average unchanged, the nodes of the former orbit on the latter have a retrograde motion in which they complete a revolution about every 19 years.

To take this motion into account now, let \(KE\) (\Go{en-fig-MB4_219.41}{Fig. 41}) be the ecliptic, \(K_0L_0\) the mean position of the Moon's orbit at the epoch, and \(KL\) its mean position at a later time separated from the epoch by an interval \(t\). Then
\[L_0K_0E=LKE=\iota\]
and \(K_0K\) is the motion (assumed prograde in the figure) of the Moon's node in the ecliptic during the time \(t\). Since this motion arises from the perturbation by the Sun and must therefore depend on the coefficient \(w\), we take its rate to be \(Qnw\), and hence
\[K_0K=Qnwt.\]

\Figs{\OneFig{MB4_219.41}{41}}
Now let the mean position of the Moon's orbit at the epoch be chosen as the reference plane. Let the interval \(t\), which can increase without bound, for the time being be taken only so large that \(Qntw\), or \(K_0K\), remains of the same order as \(w\). Apart from all periodic perturbations of latitude, at the end of \(t\) the Moon will be at a point \(L\) in the mean position \(KL\) of its orbit at that time. At this point erect a spherical perpendicular \(LE\) to \(KL\), which, owing to the smallness of \(K_0K\), will also cross \(K_0L_0\) at \(L_0\) very nearly at right angles. Then, accurately through quantities of the second order,
\[\begin{gathered} L_0E=\iota\sin K_0E, \\ LE=\iota\sin KE=\iota\sin(K_0E-K_0K), \end{gathered}\]
\NFolio{MB4}{220}Hence the latitude \(L_0L\), independent of the periodic perturbations and arising from the motion of the nodes, becomes
\[L_0L=\iota\sin K_0E-\iota\sin(K_0E-K_0K)\]
or, since we can put in place of \(K_0E\) the arc
\[K_0L_0=\lambda-\vartheta'=\Lambda_1\]
which differs from it by a quantity of the second order,
\[L_0L=\iota\sin\Lambda_1-\iota\sin(\Lambda_1-Qntw)\]
and thus
\[\EqKey{en-eq-913-2S}\begin{aligned} b&=h_1\iota w\sin\Lambda_1+\iota\sin\Lambda_1-\iota\sin(\Lambda_1-Qntw) \\ &=h_1\iota w\sin\Lambda_1+Qnt\iota w\cos\Lambda_1, \end{aligned}\tag{2*}\]
if the term with argument \(\Lambda_2\) is now left out of account.

With this value of \(b\), equation \Go{en-eq-903-1}{(1)} can indeed be satisfied completely. First, the equation itself becomes
\[\EqKey{en-eq-914-3S}U_1=(\frac{3}{2}-h_1)\iota w\sin\Lambda_1-Qnt\iota w\cos\Lambda_1.\tag{3*}\]

Further, since the squares of the rates at which the arcs \(\Lambda_1\) and \(\Lambda_1-Qntw\) change are
\[n^{2}\text{ and }(n-Qnw)^{2}=n^{2}(1-2Qw)\]
the force that follows directly from \Go{en-eq-913-2S}{(2*)}, after division by \(n^{2}a\), is
\[U_1=-(\iota+h_1\iota w)\sin\Lambda_1+\iota(1-2Qw)\sin(\Lambda_1-Qntw),\]
that is,
\[\EqKey{en-eq-915-4S}U_1=-(2Q+h_1)\iota w\sin\Lambda_1-Qnt\iota w\cos\Lambda_1.\tag{4*}\]

This value of \(U_1\) becomes identical to the preceding value \Go{en-eq-914-3S}{(3*)} as soon as we set
\[-2Q=\frac{3}{2},\text{ hence }Q=-\frac{3}{4}\]
and thus assign the Moon's nodes a rate of \(-\frac{3}{4}nw\). The absolute value of this rate is the same as the one we initially found (\Go{en-1-s125}{§ 125}) for the apsides. The nodes thus have a period of \(17\cdot825\) sidereal years (ibid.), which does not differ considerably from the period found by observation of \(6793\cdot3911\) days, or \NFolio{MB4}{221}\(18\cdot599\) sidereal years\Fn{\Sp{Hansen} puts the annual motion of the nodes for the epoch 1800 at \(=-69679\cdot6191\) seconds, with a period of \(6793\cdot436\) days. Ed.}. Finally, since the rate has a negative sign, the nodes have retrograde motion, which also agrees with nature.

As for the coefficient \(h_1\), it remains undetermined when \Go{en-eq-915-4S}{(4*)} is compared with \Go{en-eq-914-3S}{(3*)}. We could have foreseen this too, since the term \(h_1\iota w\sin\Lambda_1\) is by its nature not to be counted as a perturbation. For if it alone were present, so that
\[b=h_1\iota w\sin\Lambda_1\]
the Moon would move on a great circle making an angle \(h_1\iota w\) with the circle drawn through the nodes to which its motion is referred. Since \(\iota\) is the angle the Sun's orbit makes with the latter circle, \(\iota-h_1\iota w\) would now express the angle to be called the inclination and denoted simply by \(\iota\). We can therefore set \(h_1\) directly equal to zero.

\Sp{Addition}. According to the preceding, the time \(t\) from the epoch can increase only so long as \(Qnwt\) remains of the same order as \(w\), hence for about one month. For when \(t=1\) month, \(nt\), or the mean apparent path traversed by the Moon during \(t\), equals a full circle, so that \(nt=3\cdot14\), and hence
\[Qnwt=-\frac{3}{4}\cdot 3\cdot14\cdot w=-2\cdot36w.\]
But this short duration of \(t\) does not impair the conclusion just drawn that the motion of the nodes continues without interruption and uniformly. To follow the Moon's course for longer than a month, we need only take the beginning of the next month as a new epoch, the beginning of the third month as a new epoch again, and so on. Just as the rate of the nodes from the first to the second epoch, or during the first month, was found to be \(-\frac{3}{4}nw\), it will have the same value during the second, third, and subsequent months.

\SecKey{1-s139}§ 139. Expression \Go{en-eq-903-1}{(1)} for \(U_1\) is therefore completely satisfied if the Moon's spherical distance from the reference plane at time \(t\) after the epoch, or its latitude, is set to \NFolio{MB4}{222}\[b=Qnt\iota w\cos(\lambda-\vartheta')+h_2\iota w\sin(\lambda-2\lambda'+\vartheta'),\]
where
\[Q=-\frac{3}{4}\text{ and }h_2w=-\frac{3n^{2}w}{8n'(n-n')}=-\frac{3n'}{8(n-n')}.\]

To calculate the first term, we must renew the epoch about once a month. This term is independent of the position of the Moon relative to the Sun and expresses a uniform backward motion of the mean lunar orbit along the Sun's orbit with unchanged inclination.

The second term, which is purely periodic, can be taken as the latitude of the Moon relative to the position of the mean orbit at time \(t\). By what we said above, \(\vartheta'\) in this term is the longitude of the node of the Sun's orbit on the mean lunar orbit at the epoch. But since the calculation clearly becomes more accurate the more often the epoch is renewed, it will be better still to take \(\vartheta'\) as the longitude of the node at time \(t\) itself.

\Sp{Additions}. \emph{a}) Extend the arcs \(K_0L_0\) and \(KL\) on both sides to their intersections \(M\) and \(N\) (\Go{en-fig-MB4_219.41}{Fig. 41}, p. 219). Then the angle
\[MK_0K=\iota=MKE=K_0KN\]
and hence also
\[MKK_0=NK_0K.\]
The spherical triangles \(K_0KM\) and \(KK_0N\) are thus congruent, and therefore
\[K_0M=NK\text{ and }KM=NK_0\]
and also
\[K_0M+KM=NK+KM=180^{\circ}.\]
So if \(K_0K\) is very small, and hence the arcs \(K_0M\) and \(KM\) are nearly equal, each of them is nearly equal to \(90^{\circ}\). The points where two successive positions of the mean lunar orbit intersect are therefore \(90^{\circ}\) from the nodes.

\emph{b}) If we drop the perpendicular \(KO\) from \(K\) onto \(K_0L_0\), then
\[OK=K_0K\sin\iota=\iota\cdot Qntw\]
and we have the ratio
\[OK:L_0L=\sin OM:\sin L_0M=1:\cos K_0L_0\]
hence
\[L_0L=OK\cos K_0L_0=Qnt\iota w\cos\Lambda_1\]
as was deduced above in a different way.

\SecKey{1-s140}\NFolio{MB4}{223}§ 140. The ascending node \(K\) of the Sun's orbit on the Moon's orbit and the ascending node of the Moon's orbit on the Sun's orbit are clearly two points \(180^{\circ}\) apart. If, therefore, we set the longitude of the latter node equal to \(\vartheta\), then
\[\vartheta'=\vartheta+180^{\circ}\]
and the periodic inequality in latitude found in \Go{en-1-s138}{§ 138} becomes
\[=+9'\,22''\sin(\lambda-2\lambda'+\vartheta).\]

Since \(\iota\) is small, we can also refer this inequality to the Sun's orbit itself in place of the Moon's orbit. That is, we can regard it as changing by the same amount the spherical distance from the ecliptic that the Moon would have if its nodes moved uniformly.

Accordingly, let \(\vartheta_0\) and \(\vartheta\) denote the mean longitudes of the Moon's ascending node at the epoch and at time \(t\), counted on the ecliptic. For the latter time and relative to the ecliptic, let \(\beta\) be the latitude the Moon would have in its mean orbit and \(b\) its true or perturbed latitude, and let \(l\) be the Moon's true longitude in its orbit (\Go{en-1-s47}{§ 47}). Then
\[\vartheta=\vartheta_0+Qnw\cdot t\tag{1}\]
where the interval \(t\) can be of any length, and where, if it is expressed in days,
\[Qnw=-\frac{360^{\circ}}{6793\cdot3911}=-3'\,10''774.\]
Further,
\[\EqKey{en-eq-926-2}\sin\beta=\sin\iota\sin(l-\vartheta)\tag{2}\]
for which we can also write, to sufficient accuracy here,
\[\beta=\iota\sin(l-\vartheta)=5^{\circ}\,8'\,48''\sin(l-\vartheta)\FnM{en34},\]\FnT{en34}{For it follows from \Go{en-eq-926-2}{(2)}, accurately through the cube of \(\iota\), with \(\iota\) and \(\beta\) expressed in seconds, that
\[\begin{aligned} \beta&=\iota\sin(l-\vartheta)-\frac{1}{24}\iota^{3}(\sin1'')^{2}[\sin(l-\vartheta)+\sin3(l-\vartheta)] \\ &=5^{\circ}\,8'\,41''7\sin(l-\vartheta)-6''2\sin3(l-\vartheta). \end{aligned}\]
\NPar Similarly, if \(L\) denotes the Moon's longitude on the ecliptic, then
\[\operatorname{tang}\beta=\operatorname{tang}\iota\sin(L-\vartheta)\]
from which
\[\begin{aligned} \beta&=\iota\sin(L-\vartheta)+\frac{1}{12}\iota^{3}(\sin1'')^{2}[\sin(L-\vartheta)+\sin3(L-\vartheta)] \\ &=5^{\circ}\,9'\,0''3\sin(L-\vartheta)+12''4\sin3(L-\vartheta) \end{aligned}\]
follows.}and hence, according to \Sp{Damoiseau}, \NFolio{MB4}{224}\[b=\beta+8'\,47''8\sin(l-2\lambda'+\vartheta)\tag{3}\]
omitting the equations belonging to the fourth and higher orders, the largest of which reaches only \(26''\). The equation developed here, whose argument is twice the Moon's distance from the Sun less the Moon's distance from its ascending node, is therefore by far the largest of all the equations of latitude. Like the variation and the annual equation, it was discovered by \Sp{Tycho Brahe}.

\SecKey{1-s141}§ 141. Since the mean lunar orbit moves uniformly along the Sun's orbit with unchanged inclination to it, it seems that the theory of this motion, though not the theory of the periodic perturbations in latitude, can be developed a little more simply by taking the fixed plane of the Sun's orbit itself as the reference plane.

To this end we will return to the forces originally acting on the Moon. These are (\Go{en-1-s94}{§ 94}) first a force \(=K(M+m):r^{2}\) driving it toward the Earth, second a force \(=Km':\varrho^{2}\) driving it toward the Sun, and third a force \(=Km':r'^{2}\) whose direction is parallel to the direction from the Sun to the Earth. We resolve each of these forces into two, one parallel and the other perpendicular to the plane of the ecliptic. Only the latter concerns us here. Now let the Moon's distance from this plane be \(z\), positive when it is north of the plane. Then the three forces, resolved along a direction perpendicular to the plane and taken as positive when they drive the Moon north, are
\[-\frac{K(M+m)}{r^{2}}\cdot\frac{z}{r},\quad-\frac{Km'}{\varrho^{2}}\cdot\frac{z}{\varrho},\text{ and }0.\]

If, then, we denote by \(Z\) the total force acting on the Moon in the same direction, we have
\[Z=-K(M+m)\frac{z}{r^{3}}-Km'\frac{z}{\varrho^{3}}\]
or, since \(m'=(M+m)\frac{a'^{3}}{a^{3}}w\) and the quotient \(a'^{3}:\varrho^{3}\) differs from unity by a quantity of only the second order (\Go{en-1-s99}{§ 99}),
\[Z=-K(M+m)\left(\frac{z}{r^{3}}+\frac{z}{a^{3}}w\right)\tag{\emph{A}}\]
\NFolio{MB4}{225}from which we must be able to determine the Moon's motion in latitude just as accurately as before.

But we have (\Go{en-1-s118}{§ 118})
\[r=a(1-\frac{1}{6}w)+\text{ a sum of periodic terms.}\]
Since these latter terms can give rise only to periodic terms in the expression we seek for latitude, and since we are now leaving the periodic perturbations in latitude out of account, we must simply set
\[r=a(1-\frac{1}{6}w)=a_{\prime},\]
from which
\[Z=-K(M+m)(1+w)\frac{z}{a_{\prime}^{3}}\tag{\emph{a}}\]
follows.

Now suppose the Moon, at distance \(a_{\prime}\) from the Earth, were subject to no perturbation at all, so that \(w=0\). Its orbital plane, inclined to the ecliptic, would remain unchanged. Consequently the period \(P\) of its motion perpendicular to the ecliptic, produced by \(Z\), would equal its period of revolution \(U\) in its orbital plane, or along the ecliptic, and we would have the equation for \(U\) and \(P\) (\Go{en-1-s65}{§ 65})
\[\EqKey{en-eq-931-1}K(M+m)=n^{2}a_{\prime}^{3}=\frac{4\pi^{2}a_{\prime}^{3}}{U^{2}}=\frac{4\pi^{2}a_{\prime}^{3}}{P^{2}}.\tag{1}\]

If, then, the Moon at distance \(a_{\prime}\) from the Earth is acted on by a force driving it perpendicularly toward the ecliptic,
\[Z=-K(M+m)\frac{z}{a_{\prime}^{3}}\tag{\emph{b}}\]
its motion resolved along that same direction has a period \(P\) determined by equation \Go{en-eq-931-1}{(1)}. This can also be deduced directly from the theory of oscillatory motion given in \Go{en-1-s25}{§ 25}.

But the force \(Z\) in (\emph{a}) exceeds the force \(Z\) in (\emph{b}) in the ratio \(1+w:1\). In this respect, therefore, the Sun acts just as if the sum of the mutually attracting masses \(M\) and \(m\) had been increased in that same ratio. Hence for the period \(P\) in the motion perturbed by the Sun we have
\[K(M+m)(1+w)=\frac{4\pi^{2}a_{\prime}^{3}}{P^{2}}.\]

\NFolio{MB4}{226}On the other hand, for the period of revolution \(U\) in the motion measured along the ecliptic itself and perturbed by the Sun, we have (\Go{en-1-s102}{§ 102})
\[K(M+m)(1-\frac{1}{2}w)=n^{2}a_{\prime}^{3}=\frac{4\pi^{2} a_{\prime}^{3}}{U^{2}}.\]

With the addition of the solar perturbation, then, \(U\) and \(P\) are in the proportion
\[U^{2}:P^{2}=1+w:1-\frac{1}{2}w=1:1-\frac{3}{2}w\]
so
\[U:P=1:1-\frac{3}{4}w\]
That is, the period \(P\), or the Moon's period of revolution relative to the nodes, is shorter than its period of revolution relative to a fixed point on the ecliptic in the ratio \(1-\frac{3}{4}w:1\). The nodes must therefore move to meet the Moon, their rate of motion being to that of the Moon as \(\frac{3}{4}w\) to 1.

The backward motion of the nodes can perhaps be explained most simply without calculation in the following way, which rests on the same reasoning we have just used. The nearly circular motion of the Moon in a plane inclined to the ecliptic, when resolved along a direction perpendicular to the plane of the ecliptic, can be compared to the swings of a pendulum. So long as the position of the orbital plane remains unchanged, each swing lasts half a sidereal period of the Moon. The swings are produced by the Earth's attractive force resolved along the same perpendicular direction. But the Sun's attraction, when likewise resolved along that direction, always drives the Moon toward the plane of the ecliptic. This increases the force and thus shortens the duration of a swing, just as a pendulum swings faster as gravity increases. Hence the Moon must return to the same node sooner than to the same star; hence, etc.

\Sp{Note}. To find the periodic perturbations in latitude by equation (\emph{A}), we must, as already mentioned, take into account the periodic terms in \(r\). But the calculation this requires is much greater than in the method used for the same purpose in \Go{en-1-s137}{§ 137}. Without going into it more closely here, I will only note that the periodic perturbation whose argument is
\[2(\lambda-\lambda')-(\lambda-\vartheta)\]
\NFolio{MB4}{227}arises from the variation, or the perturbation of longitude and radius vector whose argument is \(2(\lambda-\lambda')\).

\SecKey{1-s142}§ 142. The inclination \(\iota\) and the longitude \(\vartheta\) of the node are to latitude what the eccentricity \(e\) and the longitude of perigee were to longitude. For just as the mean longitude \(\lambda\) had to be corrected on account of eccentricity by the equation of the center
\[=2e\sin(\lambda-\omega),\]
so the Moon's place, which without inclination of the orbit would always fall on the ecliptic, acquires a latitude
\[=\iota\sin(l-\vartheta).\]
In the same way, the advance of the apsides and the regression of the nodes are corresponding motions for longitude and latitude. Both are independent of the Moon's position relative to the Sun and take place uniformly. Finally, the equation of latitude just found is to latitude what the evection was to longitude. For the argument of the former equation is
\[2(\lambda-\lambda')-(\lambda-\vartheta)\]
that of the latter is
\[2(\lambda-\lambda')-(\lambda-\omega)\]
and \(\iota w\) is a factor of the former equation and \(ew\) a factor of the latter. Just as the latter could also be represented by a continual change in the eccentricity and the position of the line of apsides, or briefly by a motion of the center of the ellipse (\Go{en-1-s123}{§§ 123} and \Go{en-1-s124}{124}), by similar means the former equation can also be explained by a change in the inclination and longitude of the node, and hence by a motion of the plane of the Moon's orbit.

Indeed, the latitude perturbed by the former equation is (\Go{en-1-s140}{§ 140})
\[b=\iota\sin(l-\vartheta)+h_2\iota w\sin(l-2\lambda'+\vartheta).\]

If we set
\[\EqKey{en-eq-940-alpha}\begin{aligned} \iota\cos\vartheta+h_2\iota w\cos(2\lambda'-\vartheta)&=J\cos\Theta, \\ \iota\sin\vartheta+h_2\iota w\sin(2\lambda'-\vartheta)&=J\sin\Theta \end{aligned},\tag{\(\alpha\)}\]
it becomes
\[b=J\sin(l-\Theta).\]

We can therefore find the perturbed latitude directly by calculating it in the same way as the unperturbed latitude, using the elements \(J\) and \(\Theta\) in place of \(\iota\) and \(\vartheta\). We can accordingly also picture the \NFolio{MB4}{228}perturbation in latitude as produced by the inclination \(J\) and the longitude \(\Theta\) of the node varying according to the law expressed by \Go{en-eq-940-alpha}{(\(\alpha\))}.

To make this law visible, we will try to find the change it produces in the position of the Moon's orbit, or what amounts to the same thing, the change in the position of its poles. In the projection on the surface of a sphere, let the circle \(OKF\) (\Go{en-fig-MB4_228.42}{Fig. 42}) be the ecliptic, \(O\) its starting point, \(E\) its north pole, \(p\) the north pole of the mean lunar orbit, and \(KGK'\) the northern half of that orbit, so that \(K\) is its ascending node. Through the midpoints \(F\) and \(G\) of the semicircles \(KFK'\) and \(KGK'\) draw a great circle \(FGH\). Its arc \(FG\) will measure the angle \(FKG\), or inclination \(\iota\), and it will pass through \(E\) and \(p\), so that \(FE=Gp=90^{\circ}\). Hence
\[Ep=FG=\iota\]
and, counting the angle to the left,
\[OEp=OK+KF+FK'H=\vartheta+270^{\circ}.\]

\Figs{\OneFig{MB4_228.42}{42}}
Similarly, if \(P\) denotes the pole of the perturbed or true lunar orbit, we have
\[EP=J\text{ and }OEP=270^{\circ}+\Theta.\]

Now the spherical triangle \(EpP\) is so small that it can be treated as plane here. If we also make the angle \(OEX=270^{\circ}\), so that
\[XEp=\vartheta\text{ and }XEP=\Theta\]
and project the triangle orthogonally first onto \(EX\) and then onto \(EO\), we get
\[\begin{aligned} \iota\cos\vartheta+pP\cos EX^{\wedge}pP&=J\cos\Theta, \\ \iota\sin\vartheta+pP\sin EX^{\wedge}pP&=J\sin\Theta. \end{aligned}\]

Comparing these formulas with \Go{en-eq-940-alpha}{(\(\alpha\))} gives
\[pP=h_2\iota w=8'\,48''=\frac{5^{\circ}\,8'\,48''}{35\cdot091}\]
\NFolio{MB4}{229}and
\[EX^{\wedge}pP=2\lambda'-\vartheta\]
hence
\[EX^{\wedge}pP-EX^{\wedge}Ep=2\lambda'-2\vartheta\]
that is,
\[Ep^{\wedge}pP=HpP=2(\lambda'-\vartheta)=2KS\]
if \(S\) is the Sun's mean place on the ecliptic.

\emph{Thus the true pole \(P\) of the Moon's orbit describes a circle around the mean pole \(p\) with a radius equal to a thirty-fifth of the distance of the mean pole \(p\) from the pole \(E\) of the ecliptic, and at an angular velocity relative to the line of nodes twice that of the Sun relative to the same line. The period of \(P\) about \(p\) relative to this line is therefore \(173\cdot31\) days, being half the Sun's period of revolution relative to the nodes. When the Sun passes through either node, \(P\) lies on the side of \(p\) opposite \(E\), and hence toward \(H\).}

For when \(KS=0\) or \(=180^{\circ}\), we have \(HpP=0\). At these times the true inclination \(EP\) clearly has its greatest value
\[=5^{\circ}\,8'\,48''+8'\,48''=5^{\circ}\,17'\,36''.\]

Similarly, it is clear that when the Sun is midway between the two nodes, that is, at \(F\) or \(H\), the true inclination is least,
\[=5^{\circ}\,8'\,48''-8'\,48''=5^{\circ}\,0'\,0''.\]

In both cases we have \(pEP=0\), and the true node therefore coincides with the mean one. On the other hand, this angle reaches its greatest value
\[=\frac{pP}{Ep\sin1''}=\frac{8'\,48''}{5^{\circ}\,8'\,48''\cdot \sin1''}=1^{\circ}\,37'\,58''\]
and consequently the true node is farthest ahead of (behind) the mean node, by \(1^{\circ}\,38'\), when the Sun has gone \(45^{\circ}\) ahead of (fallen \(45^{\circ}\) behind) either of the nodes. In these latter cases the inclination has its mean value.

\Sp{Addition}. If we treat equations \Go{en-eq-940-alpha}{(\(\alpha\))} much as we treated equations \Go{en-eq-289-1}{(1)} \(\ldots\) \Go{en-eq-289-4}{(4)} in \Go{en-1-s32}{§ 32}, we get
\[\begin{aligned} \iota+h_2\iota w\cos2(\lambda'-\vartheta)&=J\cos(\Theta-\vartheta), \\ h_2\iota w\sin2(\lambda'-\vartheta)&=J\sin(\Theta-\vartheta). \end{aligned}\]

\NFolio{MB4}{230}By the first of these equations \(J\) is of the same order as \(\iota\), and by the second \(J\sin(\Theta-\vartheta)\) is of the same order as \(\iota w\), and hence \(\Theta-\vartheta\) of the same order as \(w\). We can therefore also write, in place of these equations,
\[\begin{aligned} J-\iota&=h_2\iota w\cos2(\lambda'-\vartheta), \\ \Theta-\vartheta&=h_2w\sin2(\lambda'-\vartheta). \end{aligned}\]

Accordingly, the inclination and the longitude of the node change in such a way that the inequality in the former is proportional to the cosine, and that in the latter to the sine, of twice the Sun's distance from the ascending node. The former inequality can grow to \(8'\,48''\) and the latter to \(1^{\circ}\,37'\,58''\).

The same result follows easily from the construction above. For if we drop the perpendicular \(PQ\) from \(P\) onto \(Ep\), the inequality of the inclination equals
\[EP-Ep=pQ=pP\cos HpP\]
and the inequality in the motion of the line of nodes, or of \(EP\) perpendicular to it, equals
\[\begin{aligned} \angle HEP&=QP:EQ \\ \text{that is, very nearly }&=QP:Ep=pP\sin HpP:Ep. \end{aligned}\]
But we had \(HpP=2KS\); hence, etc.

\ShortRule
\Head{\HeadMark{1-h956}{Ninth Chapter. On Determining the Elements of the Moon’s Motion}Ninth Chapter.\NL On Determining the Elements of the Moon's Motion.}
\SecKey{1-s143}§ 143. We have so far had the satisfaction of seeing how all the lunar perturbations known from observations before \Sp{Newton} could be worked out fairly accurately by starting from Newton's law of attraction, even when we retained only the first power of the perturbation coefficient \(w\). We took the elliptic elements of the Moon's and Sun's motions as historically given and substituted them in the expressions for the Moon's coordinates found from the theory.

\NFolio{MB4}{231}How the elements of a purely elliptic motion can be found from observations was shown in \Go{en-1-s53}{§ 53}. But that method clearly cannot be applied directly to the Moon, precisely because its perturbations are considerable. So that nothing remains that cannot be drawn directly from theory or from observations, and so that we gain as complete an understanding as possible of the calculation of the Moon's motion, we have still to learn how to determine from observations the elliptic elements of the Moon's motion, which owing to the perturbations is no longer exactly elliptic. Before doing so, it will be good to set out clearly in one place the reasons we are convinced of the correctness of the analytical formulas we have found for the Moon's perturbed course, starting from Newton's law.

\SecKey{1-s144}§ 144. If the law by which the forces driving a moving body depend on its position at each instant, on time, or on both at once is given, and if its position and the magnitude and direction of its velocity are also given for a certain instant, then its position at any instant is completely determined (\Go{en-1-s25}{§ 25}). If the motion of the Sun around the Earth is given, therefore, and for a certain instant the Moon's position and velocity, as well as the ratios between the masses of Sun, Moon, and Earth, then the Moon's motion around the Earth is completely determined, provided Newton's law is correct. The three coordinates of the Moon must thus be expressible as functions of time in one way only. Conversely, suppose we are given three functions of time as the coordinates of the Moon. Suppose first that the forces derived from them in the usual way are the same as those required by Newton's law. Suppose also that the constants in the functions can be assigned numerical values such that the Moon's calculated position and velocity at a certain instant coincide with those given directly by observation at the same instant. Then we can be sure that these functions, and no others, give the Moon's correct coordinates.

\NFolio{MB4}{232}Both requirements are now met by the values of the coordinates \(r\), \(l\), and \(b\) developed above, subject to the stipulated restriction to the first powers of \(w\), \(e\), \(e'\), and \(\iota\). The first is met, as is clear from the comparisons we always made in those calculations to determine the coefficients in the assumed forms for the coordinates. We compared the values of the forces that follow directly from those forms with the values given by Newton's law. The second requirement can be met because if we omit the perturbation terms from the coordinates, the constants in the remaining terms, which represent a purely elliptic motion, can always be determined numerically so that the Moon's position and velocity calculated from the coordinates for a given instant agree with those found by observation at the same instant. Even when the perturbation terms are taken into account, since they contain the same constants, we can therefore always bring about such agreement between observation and calculation by assigning slightly different values to the constants, or elements of the Moon's motion.

\SecKey{1-s145}§ 145. As for the method itself for determining the elements of the Moon's perturbed motion, it follows from what we have just said that, just as in purely elliptic motion, it suffices to have the values of the three coordinates \(r\), \(l\), \(b\) found by observation for a certain instant \(T_0\) and the values of the rates \(r'\), \(l'\), \(b'\) at which they change at that time. There are then six equations of the form
\[\begin{aligned} r&=R+\delta R, & l&=L+\delta L, & b&=B+\delta B, \\ r'&=R'+\delta R', & l'&=L'+\delta L', & b'&=B'+\delta B', \end{aligned}\]
where \(R\), \(L\), \(B\), \(R'\), \(L'\), \(B'\) are the elliptic parts of \(r\), \(l\), \(\ldots\) \(b'\) to be calculated for the time \(T_0\) from the Moon's elements, while \(\delta R\), \(\delta L\), \(\ldots\) \(\delta B'\) are the sums of the perturbations that must be added. The theory thus gives them as known functions of the time elapsed from the epoch to \(T_0\), of the Moon's elements, and of the elements of the Sun's motion, assumed to be known.

First calculate the six elements of the Moon from \(r\), \(l\), \(\ldots\) \(b'\), as for a purely elliptic motion, by the method in \Go{en-1-s53}{§ 53}. Since we should actually have used \NFolio{MB4}{233}the quantities \(R\), \(L\), \(\ldots\) \(B'\), which differ from \(r\), \(l\), \(\ldots\) \(b'\) by \(\delta R\), \(\delta L\), \(\ldots\) \(\delta B'\), the elements found will contain small errors of order \(w\). With these elements, calculate the perturbations \(\delta R\), \(\delta L\), \(\ldots\). The resulting values, say \(\delta R_1\), \(\delta L_1\), \(\ldots\), will be correct up to and including the first power of \(w\). So if we calculate the elements again by the same method using \(r-\delta R_1\), \(l-\delta L_1\), \(\ldots\) in place of \(r-\delta R\), \(l-\delta L\), \(\ldots\), or \(R\), \(L\), \(\ldots\), their errors will now be only of order \(w^{2}\). Repeating the same procedure, and assuming that \(\delta R\), \(\delta L\), \(\ldots\) have themselves been worked out accurately through order \(w^{2}\), we will then find elements with errors only of order \(w^{3}\). Repeating the calculation yet again gives the elements accurately apart from deviations of order \(w^{4}\), and so on.

\SecKey{1-s146}§ 146. The following observations still need to be added to this procedure for determining the elements of the Moon's motion.

1) The method explained in \Go{en-1-s53}{§ 53} for determining a planet's elements, and used as a basis here, also used the formula \(k^{2}=n^{2}a^{3}\), where \(k^{2}\) denotes a number that is practically constant from one planet to another. For (\Go{en-1-s62}{§§ 62} and \Go{en-1-s65}{65})
\[k^{2}=K(M+m)\]
where \(K\) is a number that is the same for every pair of mutually attracting bodies, and \(M\) and \(m\) denote the masses of those two bodies relative to the Sun's mass, if the latter was taken as the unit of mass in determining \(K\). In \Go{en-1-s53}{§ 53}, therefore, \(M+m\) is a number very little greater than unity. Here, however, \(M\) and \(m\) are the masses of the Earth and Moon, and so in addition to the three coordinates and their rates of change we must also be given a seventh quantity, the sum of the masses of the Earth and Moon relative to that of the Sun. Instead of trying to find that sum of masses, it will be simpler, when using the method of \Go{en-1-s53}{§ 53}, to drop the formula
\[k^{2}=n^{2}a^{3}\]
altogether and try to find the value of \(n\) directly from observations. A preliminary value accurate enough for our purposes can already be found \NFolio{MB4}{234}by comparing two observations of the Moon's true longitude very far apart in time, by a decade or a century, and dividing the total distance traversed in the meantime by the elapsed time. With the mean motion \(n\) determined in this way, we then find \(a\) by solving the cubic equation
\[\frac{1}{a}=\frac{2}{r}-\frac{u^{2}}{n^{2}a^{3}}.\]

2) The values found in these calculations for the elements \(\omega\) and \(\vartheta\), which change in proportion to the time, are their values at time \(T_0\). The rates of these changes are given functions of the ratio \(n':n\). We can thus convert approximately the two true longitudes used to determine \(n\) into the mean longitudes we should have used in their place, and so find a more accurate value of \(n\). In general, we see from this how the quantity \(n\), which is to be counted as a seventh element, can be corrected at the same time as we gradually refine the six elements \(a\), \(\varepsilon\), \(\ldots\) \(\vartheta\).

The procedure just used to determine the elements may not be the best for practical use. In particular, because of the small errors affecting all observations, we would use as many observations at other times as possible in addition to the one at time \(T_0\) assumed here and the two used to determine \(n\). Still, what has been said will suffice to give a general idea of the possibility and nature of such calculations.

\SecKey{1-s147}§ 147. We should point out in particular that, according to the expressions for the Moon's three coordinates developed here, and even in the much more extensive expansions by \Sp{Laplace} and others, only the longitude of the perigee and the longitude of the ascending node are subject to changes in proportion to the time. The other elements stay constant, apart from the small variations that the change in the eccentricity of the Earth's orbit produces in the Moon's mean motion and in its mean distance, which depends on that motion, and in the uniform motion of its apsides and nodes (\Go{en-1-s134}{§ 134}). In particular, then, the inclination of the Moon's orbit to the Earth's is perfectly constant, \NFolio{MB4}{235}although one might expect it to undergo small changes too, because the position of the Earth's orbit is not perfectly constant. But as \Sp{Laplace} showed theoretically, in agreement with observations from all periods, as the position of the Earth's orbit changes, the action of the Sun continually brings the Moon's orbit back to the same inclination to the Earth's orbit.

\SecKey{1-s148}§ 148. In \Go{en-1-s129}{§ 129} we already drew attention to the difficulties of working out the coefficients of the individual perturbation equations theoretically to an accuracy that satisfies observations. After the first attempts by \Sp{Clairaut}, \Sp{Euler}, and \Sp{d'Alembert} to determine the inequalities of the Moon's motion by theory alone, it was found that the tables calculated in this way still differed considerably from observations at times. Astronomers therefore contented themselves with using theory mainly to work out the arguments of the equations, and determined the coefficients by comparing the equations, whose form alone was thus known, with as many observations as possible. In this way came the excellent lunar tables of \Sp{Tobias Mayer},\Fn{After the author's death, the English Parliament crowned his work with a prize of \pounds{}3000. Ed.} \Sp{Mason}, \Sp{Bürg}, and \Sp{Burckhardt}, the last of which are still used today\Fn{That is, until the appearance of \Sp{Hansen}'s lunar tables in 1857. Ed.} to predict the Moon's motion in the \emph{Berliner astronomischen Jahrbüchern} and in the \emph{Connaissance des Temps}\Qm{11}\Qt{11}{``Knowledge of the Times, the French astronomical almanac''} of the Paris Bureau of Longitudes.

Despite the great refinement of these tables, the theory of the Moon still had to appear imperfect as long as observations were needed for anything beyond the six or seven elements of the motion. In 1820 the Academy of Sciences in Paris therefore offered a prize for a lunar theory in which only those elements would be derived from observation, and everything else from the law of universal gravitation. Two theories were awarded the prize, one by \Sp{Plana} and \Sp{Carlini}, the other by \Sp{Damoiseau}. The author of the latter accompanied it with the tables on which we have based our account,\Fn{[\Sp{Plana}, \emph{Théorie du mouvement de la Lune}\Qm{12}, 3 vols., Turin 1832. \Sp{Damoiseau}, \emph{Mémoire sur la théorie de la Lune}\Qm{13}, in the \emph{Mémoires des Savans étrangers}, vol. I. 1827.] \emph{Tables de la Lune, formées par la seule théorie de l'attraction}\Qm{14}, \(\ldots\) par \Sp{Damoiseau}, \(\ldots\) Paris 1828.}\Qt{12}{``Theory of the Motion of the Moon''}\Qt{13}{``Memoir on the Theory of the Moon''}\Qt{14}{``Tables of the Moon, Formed by the Theory of Attraction Alone''} \NFolio{MB4}{236}which leave little to be desired for its full completion.

Yet another lunar theory appeared in 1838, by \Sp{Hansen}, \emph{Fundamenta nova investigationis orbitae verae, quam luna perlustrat}, etc. The author uses highly ingenious methods quite different from the earlier ones to simplify this laborious calculation. He has also promised tables calculated by these methods, which are still awaited.\Fn{\emph{Tables de la Lune, construites d'après le principe Newtonien de la gravitation universelle, par P. A. \Sp{Hansen} (imprimées aux frais du gouvernement Britannique)}. Londres 1857. \emph{Darlegung der theoretischen Berechnung der in den Mondtafeln angewandten Störungen}, by P. A. \Sp{Hansen}. Two papers in the \emph{Schriften der K. Sächs. Gesellschaft der Wiss.} Leipzig 1862 and 1864. A further extensive lunar theory is due to \Sp{Delaunay}, who published his \emph{Théorie du Mouvement de la Lune} in the \emph{Memoiren der Pariser Akademie}, vols. 28 and 29, 1860 and 1867. Unfortunately, the author's death prevented him from completing the work. Ed.}

It would be out of place to describe the distinctive features of these various methods more closely here, since they rely on techniques of higher analysis that I have chosen not to assume my readers know. To close this section I will instead set out the elements from which \Sp{Damoiseau} calculated his lunar tables, together with the principal equations of longitude, horizontal parallax at the equator, and latitude according to the same tables.

\SecKey{1-s149}§ 149. Let \(\lambda\), as above, denote the Moon's mean longitude, \(\alpha\) its mean anomaly, and \(\vartheta\) the longitude of its ascending node, with every longitude counted from the mean vernal equinoctial point. Then according to \Sp{Damoiseau's} tables, taking as the epoch the mean Paris midnight between December 31 and January 1, 1801, we have
\[\begin{array}{rrrl} \lambda=&111^{\circ}&36'&42''8, \\ \alpha=&205&29&58\cdot4, \\ \vartheta=&13&54&54\cdot2. \end{array}\]

In 100 Julian years, that is, in 36525 days, the increase is
\[\begin{array}{lrlrrl} \text{of }\lambda\ldots&1336&\text{revolutions }+&307^{\circ}&52'&41''6, \\ \text{of }\alpha\ldots&1325&\text{revolutions }+&198&49&55\cdot0; \end{array}\]
But \(\vartheta\) decreases, or the nodes move backward, by
\[5\text{ revolutions }+134^{\circ}\,9'\,57''5.\]

\NFolio{MB4}{237}To these must be added the secular equations
\[\begin{array}{lrl} \text{of }\lambda\ldots&10''8786\cdot t^{2}&+0''015981\cdot t^{3}, \\ \text{of }\alpha\ldots&50\cdot0592\cdot t^{2}&+0\cdot073539\cdot t^{3}, \\ \text{of }\vartheta\ldots&6\cdot6690\cdot t^{2}&+0\cdot009797\cdot t^{3}, \end{array}\]
where \(t\) is the number of centuries since the epoch.

Finally, if \(\lambda'\) and \(\alpha'\) denote the mean longitude and mean anomaly of the Sun, at the epoch we have
\[\begin{array}{rrrr} \lambda'=&280^{\circ}&9'&32''0, \\ \alpha'=&0&39&7\cdot0, \end{array}\]
and the increase over a century is
\[\begin{array}{lrlrrl} \text{of }\lambda'\ldots&100&\text{revolutions }+&0^{\circ}&45'&53''0, \\ \text{of }\alpha'\ldots&99&\text{revolutions }+&359&2&43\cdot0. \end{array}\]

From this we can calculate the values of \(\lambda\), \(\alpha\), \(\vartheta\), \(\lambda'\), and \(\alpha'\) for any given time. Then if, for brevity, we set
\[\lambda-\lambda'=\delta\text{ and }\lambda-\vartheta=\zeta,\]
the Moon's true longitude measured on the ecliptic is
\[\begin{array}{rrrrl} \lambda+&6^{\circ}&17'&19''7&\sin\alpha \\ +&&12&48\cdot8&\sin2\alpha \\ +&&&36\cdot1&\sin3\alpha \\ +&1&16&28\cdot2&\sin(2\delta-\alpha) \\ +&&&31\cdot0&\sin(4\delta-2\alpha) \\ -&&2&2\cdot1&\sin\delta \\ +&&39&29\cdot7&\sin2\delta \\ -&&11&13\cdot0&\sin\alpha' \\ -&&6&51\cdot8&\sin2\zeta \\ -&&3&31\cdot9&\sin(2\alpha-2\delta) \\ +&&3&12\cdot2&\sin(2\delta+\alpha) \\ +&&3&26\cdot7&\sin(2\delta-\alpha'-\alpha) \\ +&&2&45\cdot5&\sin(2\delta-\alpha') \\ +&&2&28\cdot0&\sin(\alpha-\alpha') \\ -&&1&49\cdot4&\sin(\alpha+\alpha') \\ -&&&45\cdot2&\sin(2\zeta+\alpha) \\ -&&&39\cdot4&\sin(2\zeta-\alpha) \\ -&&&56\cdot5&\sin(2\zeta-2\delta) \\ +&&&38\cdot5&\sin(4\delta-\alpha) \\ -&&&29\cdot0&\sin(2\delta+\alpha'-\alpha) \\ -&&&24\cdot6&\sin(2\delta+\alpha'), \end{array}\]
\NFolio{MB4}{238}to which 65 further equations are added, namely 6 whose coefficients lie between \(20''\) and \(10''\), and 59 whose coefficients are less than \(10''\). The 21 equations given here therefore suffice only to find the true longitude to about half a minute. The first three make up the equation of the center, and the fourth and fifth the evection. The sixth is the parallactic equation (\Go{en-1-s111}{§ 111}), the seventh the variation, and the eighth the annual equation. The ninth is the principal equation used to reduce the Moon's longitude in its orbit to the ecliptic (\Go{en-1-s48}{§ 48}, Note).

According to the same tables, the horizontal parallax is
\[\begin{array}{rrrl} 57'\,0''9+&3'&6''5&\cos\alpha \\ +&&10\cdot2&\cos2\alpha\text{ (equation of the center)} \\ +&&34\cdot4&\cos(2\delta-\alpha) \\ +&&3\cdot1&\cos(2\delta+\alpha)\text{ (§. 121)} \\ -&&1\cdot0&\cos\delta \\ +&&28\cdot5&\cos2\delta\text{ (§. 111)} \\ +&&1\cdot9&\cos(2\delta-\alpha')\text{ (§. 114)} \\ +&&1\cdot4&\cos(2\delta-\alpha'-\alpha) \\ +&&1\cdot2&\cos(\alpha-\alpha') \end{array}\]
\(+\) 13 further equations whose coefficients are \(<1''\).

Finally, let \(A\), \(\Delta\), \(Z\) denote the values of \(\alpha\), \(\delta\), \(\zeta\) after the sum of the equations of longitude has been added to each of the latter. Then the Moon's latitude is
\[\begin{array}{rrrrl} &5^{\circ}&8'&59''8&\sin Z \\ +&&8&47\cdot8&\sin(2\Delta-Z)\text{ (§. 140)} \\ +&&&25\cdot8&\sin(2A-Z) \\ +&&&22\cdot0&\sin(2\Delta-Z-\alpha') \\ +&&&23\cdot8&\sin(Z+\alpha') \\ -&&&25\cdot1&\sin(Z-\alpha') \end{array}\]
\(+\) 13 equations whose coefficients are \(<20''\).

\Sp{Note}. Among the equations left out here because of their small size, two are especially noteworthy. They arise from the Earth's flattened shape (\Go{en-1-s71}{§ 71}, at the end). One, which concerns longitude, is \(7''3\) multiplied by the sine of the longitude of the ascending node. The other, an equation of latitude, is \(-8''6\) multiplied by the sine of the Moon's true longitude. The coefficients of these equations, each in its own right, can serve to determine the flattening if they are determined directly from observations. \NFolio{MB4}{239}\Sp{Bürg} found the coefficients \(=6''8\) and \(=-8''0\) from a large number of observations. From these \Sp{Laplace} inferred flattenings \(=\frac{1}{305\cdot05}\) and \(=\frac{1}{304\cdot6}\) respectively, two results that agree very closely with one another and with the flattening inferred from arc measurements. Thus \Sp{Damoiseau}, who determined his coefficients theoretically, must have assumed a greater flattening, \(=\frac{1}{294}\), as I find from his coefficients using the formulas in the \emph{Méc. cél.}, vol. III, p. 251 ff.

\Sp{Editor's Note}. From \Sp{Hansen}'s lunar tables we take the following numerical values for 1800 Jan. 0.0 Greenwich mean time, that is, noon on December 31, 1799.
\[\begin{aligned} \lambda&=335^{\circ}\,43'\,26''70+(13\times360^{\circ}+477644''1961)100t+13''301t^{2}+0''013473t^{3}, \\ \alpha&=110^{\circ}\,19'\,33''64+(13\times360^{\circ}+331158''3715)100t+49''435t^{2}+0''050073t^{3}, \\ \vartheta&=33^{\circ}\,16'\,31''15-69629''3961\times100t+8''189t^{2}+0''007159t^{3}, \\ \lambda'&=279^{\circ}\,54'\,49''65+(360^{\circ}+27''6630)100t+1''1098t^{2}, \\ \alpha'&=0^{\circ}\,24'\,28''22+(360^{\circ}-33''9218)100t-0''5612t^{2}. \end{aligned}\]

To reduce these values to the epoch of \Sp{Damoiseau}'s tables, we therefore substitute \(t=\frac{365\cdot4935}{36525}\). For the Moon's eccentricity and inclination, \Sp{Hansen} takes
\[e=0\cdot05490807,\quad J=5^{\circ}\,8'\,39''96\]
and for the general precession contained in the longitudes above,
\[+50''2230\times100t+1''121t^{2}.\]

For ease in comparing the perturbed values of the lunar coordinates in \Sp{Hansen} and \Sp{Damoiseau}\Fn{\Sp{Hansen} himself made such a comparison in § 10 of his ``\emph{Darlegung}''.}, we use the expression for the perturbed longitude \(l\) in the orbit from the \emph{Berichten der Sächs. Gesellschaft der Wissenschaften} of December 12, 1863 (\Sp{Hansen}, \emph{Analyse der ecliptischen Tafeln}\Qm{15}\Qt{15}{``Analysis of the Ecliptic Tables''}, p. 144 ff.), with all terms \(<2''\) and the inequalities of very long period omitted.
\[\begin{array}{rrl} l=\lambda+&8''&\sin\vartheta \\ +&22639&\sin\alpha \\ +&770&\sin2\alpha \\ +&36&\sin3\alpha \\ +&2&\sin4\alpha \\ -&8&\sin(2\alpha+\alpha') \\ -&110&\sin(\alpha+\alpha') \\ -&668&\sin\alpha' \\ +&148&\sin(\alpha-\alpha') \\ +&10&\sin(2\alpha-\alpha') \\ -&8&\sin2\alpha' \\ +&3&\sin(\alpha-2\alpha') \end{array}\]
\NFolio{MB4}{240}\[\begin{array}{rrl} -&2''&\sin(2\delta-\alpha+2\alpha') \\ +&3&\sin(2\delta-2\alpha+\alpha') \\ -&29&\sin(2\delta-\alpha+\alpha') \\ -&25&\sin(2\delta+\alpha') \\ -&3&\sin(2\delta+\alpha+\alpha') \\ +&13&\sin(2\delta-3\alpha) \\ +&212&\sin(2\delta-2\alpha) \\ +&4583&\sin(2\delta-\alpha) \\ +&2393&\sin2\delta \\ +&195&\sin(2\delta+\alpha) \\ +&15&\sin(2\delta+2\alpha) \\ +&9&\sin(2\delta-2\alpha-\alpha') \\ +&206&\sin(2\delta-\alpha-\alpha') \\ +&167&\sin(2\delta-\alpha') \\ +&15&\sin(2\delta+\alpha-\alpha') \\ +&7&\sin(2\delta-\alpha-2\alpha') \\ +&8&\sin(2\delta-2\alpha') \\ +&31&\sin(4\delta-2\alpha) \\ +&39&\sin(4\delta-\alpha) \\ +&14&\sin4\delta \\ +&2&\sin(4\delta+\alpha) \\ +&3&\sin(4\delta-2\alpha-\alpha') \\ +&4&\sin(4\delta-\alpha-\alpha') \\ +&18&\sin(\delta+\alpha') \\ -&19&\sin(\delta-\alpha) \\ -&126&\sin\delta \\ -&9&\sin(\delta+\alpha) \\ -&3&\sin(3\delta-\alpha) \\ -&84&\sin(2\zeta-\alpha) \\ -&3&\sin(2\zeta-2\delta+\alpha') \\ +&7&\sin(2\zeta-2\delta-\alpha) \\ -&81&\sin(2\zeta-2\delta) \\ -&9&\sin(2\zeta-2\delta+\alpha) \\ +&2&\sin(2\zeta-2\delta-\alpha'). \end{array}\]

The Moon's true longitude \(L\) measured on the ecliptic follows from this by the equation
\[L=l+R\]
where the so-called reduction to the ecliptic is given by
\[\begin{array}{rrl} R=-&2''&\sin\alpha' \\ +&3&\sin(2\delta-\alpha) \\ -&23&\sin2\delta \\ -&3&\sin(2\delta+\alpha) \end{array}\]
\NFolio{MB4}{241}\[\begin{array}{rrl} +&45''&\sin(2\zeta-\alpha) \\ -&410&\sin2\zeta \\ -&45&\sin(2\zeta+\alpha) \\ -&4&\sin(2\zeta+2\alpha) \\ +&26&\sin(2\zeta-2\delta) \\ +&9&\sin(2\zeta-2\delta+\alpha) \\ -&9&\sin(2\zeta+2\delta-\alpha) \\ -&6&\sin(2\zeta+2\delta) \end{array}.\]

\Sp{Hansen} finds the Moon's latitude \(B\) by the formula
\[\sin B=\sin J\sin(l-\vartheta)+s\]
and determines the perturbations \(s\) from (\emph{Mondtafeln}, p. 12, \emph{Darlegung}, Art. 141)
\[\begin{array}{rrl} s=-&8''8&\sin(l-10^{\circ}\,9') \\ -&0\cdot6&\sin(\zeta-\alpha+\alpha') \\ +&23\cdot6&\sin(\zeta+\alpha') \\ +&1\cdot3&\sin(\zeta+\alpha+\alpha') \\ -&1\cdot3&\sin(\zeta-3\alpha) \\ -&24\cdot8&\sin(\zeta-2\alpha) \\ +&21\cdot8&\sin(\zeta-\alpha) \\ +&6\cdot4&\sin\zeta \\ -&1\cdot1&\sin(\zeta+\alpha) \\ +&1\cdot8&\sin(\zeta-\alpha-\alpha') \\ -&24\cdot8&\sin(\zeta-\alpha') \\ -&1\cdot4&\sin(\zeta+\alpha-\alpha') \\ +&0\cdot8&\sin(\zeta-2\delta-\alpha-\alpha') \\ +&11\cdot2&\sin(\zeta-2\delta-\alpha') \\ -&2\cdot0&\sin(\zeta-2\delta-2\alpha) \\ -&30\cdot6&\sin(\zeta-2\delta-\alpha) \\ -&522\cdot6&\sin(\zeta-2\delta) \\ +&44\cdot0&\sin(\zeta-2\delta+\alpha) \\ +&5\cdot5&\sin(\zeta-2\delta+2\alpha) \\ -&1\cdot6&\sin(\zeta-2\delta-\alpha+\alpha') \\ -&22\cdot8&\sin(\zeta-2\delta+\alpha') \\ +&1\cdot8&\sin(\zeta-2\delta+\alpha+\alpha') \\ -&0\cdot8&\sin(\zeta-2\delta+2\alpha') \\ +&0\cdot8&\sin(3\zeta-2\delta) \\ -&3\cdot5&\sin(\zeta-4\delta) \\ -&6\cdot0&\sin(\zeta-4\delta+\alpha) \\ +&0\cdot5&\sin(\zeta-\delta-\alpha) \\ -&0\cdot8&\sin(\zeta-\delta) \\ -&0\cdot8&\sin(\zeta-\delta+\alpha) \\ +&0\cdot6&\sin(\zeta+\delta-\alpha), \end{array}\]
if terms \(<0''5\) are neglected.

\NFolio{MB4}{242}Finally, the Moon's equatorial horizontal parallax is (\emph{Berichte}, p. 165)
\[\begin{array}{rrl} \pi=+&3422''3& \\ +&186\cdot5&\cos\alpha \\ +&10\cdot2&\cos2\alpha \\ +&0\cdot6&\cos3\alpha \\ -&1\cdot0&\cos(\alpha+\alpha') \\ -&0\cdot4&\cos\alpha' \\ +&1\cdot2&\cos(\alpha-\alpha') \\ -&0\cdot2&\cos(2\delta-\alpha+\alpha') \\ -&0\cdot3&\cos(2\delta+\alpha') \\ -&0\cdot1&\cos(2\delta-3\alpha) \\ -&0\cdot3&\cos(2\delta-2\alpha) \\ +&34\cdot3&\cos(2\delta-\alpha) \\ +&28\cdot4&\cos2\delta \\ +&3\cdot1&\cos(2\delta+\alpha) \\ +&0\cdot3&\cos(2\delta+2\alpha) \\ +&1\cdot5&\cos(2\delta-\alpha-\alpha') \\ +&1\cdot9&\cos(2\delta-\alpha') \\ +&0\cdot2&\cos(2\delta+\alpha-\alpha') \\ +&0\cdot4&\cos(4\delta-2\alpha) \\ +&0\cdot6&\cos(4\delta-\alpha) \\ +&0\cdot3&\cos4\delta \\ +&0\cdot1&\cos(\delta+\alpha') \\ -&1\cdot0&\cos\delta \\ -&0\cdot1&\cos(\delta+\alpha) \\ -&0\cdot7&\cos(2\zeta-\alpha) \\ -&0\cdot1&\cos(2\zeta-2\delta); \end{array}\]
while the solar parallax is given by
\[\pi'=8''9+0''2\cos\alpha'.\]

The two terms \(+8''\sin\vartheta\) in longitude and \(-8''8\sin(l-10^{\circ}\,9')\) in latitude, which depend on the Earth's flattening, are treated in detail in §§ 11 and 21 of the ``\emph{Darlegung}'' (cf. Art. 14 and 15). According to \Sp{Hansen}, they correspond to a flattening of \(\frac{1}{296}\). Cf. \Sp{Helmert}, \emph{Geodäsie}, vol. II, chap. 6, §§ 6 and 7. A more recent work by G. W. \Sp{Hill} on these inequalities is entitled \emph{Determination of the inequalities of the Moon's motion which are produced by the figure of the earth: a supplement to Delaunay's lunar theory}, Washington 1884 (\emph{Astronom. Papers} III, 2). Ed.

\ShortRule
\NFolio{MB4}{243}\Head{\HeadMark{1-h988}{Fourth Section. On the Mutual Perturbations of the Planets}Fourth Section.\NL On the Mutual Perturbations of the Planets.}
\NFolio{MB4}{245}\Head{\HeadMark{1-h989}{First Chapter. On the Perturbations Independent of the Eccentricities and the Inclination}First Chapter.\NL On the Perturbations Independent of the Eccentricities and the Inclination.}
\SecKey{1-s150}§ 150. Hardly any problem has presented astronomers with greater difficulties than working out the perturbations of the Moon by the Sun. The main reason is the size of the disturbing force, which can rise to an eighty-ninth of the principal force drawing the Moon toward the Earth (\Go{en-1-s103}{§ 103}). The disturbing forces the planets exert on one another are incomparably smaller in relation to the forces that make them circle the Sun. Thus, although the procedure used above to calculate the lunar perturbations is by no means the best for actual calculation where the accuracy is to satisfy observations, and was used only because it was easiest to understand, the same procedure will suffice almost completely for planetary perturbations, at least for the planets known earlier, whose eccentricities and inclinations are generally small. It will easily give us all the perceptible small departures from elliptic motion, with the exception of a few that require a deeper calculation.

\SecKey{1-s151}§ 151. The three basic formulas found in \Go{en-1-s95}{§ 95} for the problem of three bodies will also serve as our starting point in the theory of the planets.
\[\begin{gathered} T=-\frac{K(M+m)}{r^{2}}+Km'\cdot P, \\ V=Km'\cdot Q,\quad W=Km'\cdot R \end{gathered}\]
Here \(M\), \(m\), and \(m'\) now denote the masses of the Sun, the disturbed planet, and the disturbing planet. \NFolio{MB4}{246}The quantities \(P\), \(Q\), and \(R\) depend, in a way that can be seen from \Go{en-1-s95}{§ 95}, on the radius vectors \(r\), \(r'\) of planets \(m\), \(m'\), their heliocentric longitudes \(l\), \(l'\), both measured in the orbit of \(m\), and the heliocentric latitude \(b'\) of \(m'\) relative to the same orbit. Finally, \(T\), \(V\), and \(W\) are the three forces acting on \(m\) in the directions given there. The terms in their expressions multiplied by \(m'\) are the disturbing forces, and the term in \(T\) having \(M+m\) as a factor is the force driving planet \(m\) toward the Sun. The reason the former are now so small compared with the latter is the extraordinary smallness of \(m'\) compared with \(M\). In the case of the Moon perturbed by the Sun, the disturbing force was so small compared with the principal force governing the Moon's motion because the Moon and Sun are so far apart relative to the Moon's distance from the Earth.

\SecKey{1-s152}§ 152. Let \(n\) denote the mean motion of \(m\), specifically at the epoch if this motion should prove not to be entirely constant. Let \(a\) be the mean distance from the Sun of planet \(m\) that corresponds to \(n\) according to the elliptic theory, so that
\[K(M+m)=n^{2}a^{3}.\]

Substituting the value of \(K\) that follows from this in the equations for \(T\), \(V\), \(W\) gives
\[\begin{aligned} T&=-\frac{n^{2}a^{3}}{r^{2}}+\frac{m'}{M+m}\cdot n^{2}a^{3}P, \\ V&=\frac{m'}{M+m}\cdot n^{2}a^{3}Q, \\ W&=\frac{m'}{M+m}\cdot n^{2}a^{3}R. \end{aligned}\]

Now \(\frac{m}{M}\) and \(\frac{m'}{M}\) are very small fractions whose product, as well as whose second and higher powers, can always be neglected except in special cases. If we also set the Sun's mass \(M=1\), we can simply write \(m'\) for \(\frac{m'}{M+m}\). If, further, as in \Go{en-1-s99}{§ 99}, we divide the formulas by \(n^{2}a\) and set
\[\frac{T}{n^{2}a}=T_1,\quad\frac{V}{n^{2}a}=V_1,\quad\frac{W}{n^{2}a}=W_1,\]
\NFolio{MB4}{247}that is, take as the unit the force (\(=n^{2}a\)) that makes a body at distance \(a\) from the Sun describe a circle around it with angular velocity \(n\), the formulas become
\[T_1=-\frac{a^{2}}{r^{2}}+m'a^{2}P,\quad V_1=m'a^{2}Q,\quad W_1=m'a^{2}R.\]

\SecKey{1-s153}§ 153. In these formulas we must first substitute for \(P\), \(Q\), \(R\) their values expressed in terms of the coordinates \(r\), \(l\), \(r'\), \(l'\), \(b'\). But each of these coordinates has two parts. One is purely elliptic, while the other contains the perturbations and therefore has \(m'\) as a factor. Since we are to retain only the first power of \(m'\), it suffices to substitute only the elliptic parts of the coordinates into \(P\), \(Q\), \(R\).

But to begin with, we will also leave the eccentricities of the two orbits out of account. That is, we assume \(m'\) moves in a circle around the Sun, and the orbit of \(m\) would likewise be circular if there were no perturbation. Further, since the inclination of the two orbits to each other is small, we will neglect the second and higher powers of that inclination. If we then set the mean distance of planet \(m'\) from the Sun equal to \(a'\) and the mean longitudes of \(m\) and \(m'\) equal to \(\lambda\) and \(\lambda'\), we have
\[r=a,\quad l=\lambda,\quad r'=a',\quad l'=\lambda'\]
and if for brevity we also write \(u\) in place of \(\lambda-\lambda'\), we get
\[\begin{aligned} P&=\left(\frac{1}{\varrho^{3}}-\frac{1}{a'^{3}}\right)a'\cos u-\frac{a}{\varrho^{3}}=\frac{a'\cos u-a}{\varrho^{3}}-\frac{\cos u}{a'^{2}}, \\ Q&=-\left(\frac{1}{\varrho^{3}}-\frac{1}{a'^{3}}\right)a'\sin u, \\ R&=\left(\frac{1}{\varrho^{3}}-\frac{1}{a'^{3}}\right)a'\sin b', \end{aligned}\]
where (\Go{en-1-s96}{§ 96})
\[\frac{1}{\varrho^{3}}=(a^{2}-2aa'\cos u+a'^{2})^{-\frac{3}{2}}.\]

To make this last expression usable for the calculations that follow, we must expand it in a series whose terms have multiples of \(u\) as their arguments.

In the theory of the Moon, where \(\frac{a}{a'}\) was a very small fraction \(=\frac{1}{399}\), this series converged so rapidly that the first two terms sufficed completely for our purpose. Things are different \NFolio{MB4}{248}here. Depending on the two planets under consideration, and on whether the ratio \(a:a'\) accordingly differs more or less from unity, the series sometimes converges quite rapidly as well and sometimes so slowly that we must work out a considerable number of terms to find a sufficiently accurate result. This expansion is certainly one of the most laborious parts of the perturbation calculations, but also one of the most interesting because of the remarkable relations that arise in it. The following will give us the ideas we need.

\SecKey{1-s154}§ 154. Let us set
\[a^{2}-2aa'\cos u+a'^{2}=U\]
and first ask quite generally for the expansion of the function \(U^{-s}\).

Set \(a=a'b\) and thus
\[U=a'^{2}(1-2b\cos u+b^{2})\]
and now imagine factoring the trinomial \(1-2b\cos u+b^{2}\) as a polynomial in \(b\) into \(1-bx\) and \(1-by\), so that
\[1-2b\cos u+b^{2}=1-b(x+y)+b^{2}xy.\]

This gives
\[x+y=2\cos u\text{ and }xy=1,\text{ hence }y=\frac{1}{x}\tag{\emph{a}}\]
and thus
\[U^{-s}=a'^{-2s}(1-bx)^{-s}(1-by)^{-s}.\]

But
\[(1-bx)^{-s}=1+\alpha bx+\beta b^{2}x^{2}+\gamma b^{3}x^{3}+\ldots\]
where
\[\alpha=s,\quad\beta=\frac{s\cdot s+1}{1\cdot 2},\quad\gamma=\frac{s\cdot s+1\cdot s+2}{1\cdot 2\cdot 3},\quad\text{etc.}\]
and similarly
\[(1-by)^{-s}=1+\frac{\alpha b}{x}+\frac{\beta b^{2}}{x^{2}}+\frac{\gamma b^{3}}{x^{3}}+\ldots\]
so
\[\begin{aligned} a'^{2s}U^{-s}=1&+\alpha^{2}b^{2}+\beta^{2}b^{4}+\gamma^{2}b^{6}+\ldots \\ &+(\alpha b+\alpha\beta b^{3}+\beta\gamma b^{5}+\ldots)\left(x+\frac{1}{x}\right) \\ &+(\beta b^{2}+\alpha\gamma b^{4}+\ldots)\left(x^{2}+\frac{1}{x^{2}}\right) \\ &+(\gamma b^{3}+\ldots)\left(x^{3}+\frac{1}{x^{3}}\right)+\ldots. \end{aligned}\tag{\emph{b}}\]

\NFolio{MB4}{249}Now by (\emph{a})
\[x+\frac{1}{x}=2\cos u\]
and hence
\[\begin{aligned} x^{2}+\frac{1}{x^{2}}&=\left(x+\frac{1}{x}\right)^{2}-2=4\cos u^{2}-2=2\cos2u, \\ x^{3}+\frac{1}{x^{3}}&=\left(x^{2}+\frac{1}{x^{2}}\right)\left(x+\frac{1}{x}\right)-x-\frac{1}{x} \\ &=4\cos2u\cos u-2\cos u=2\cos3u, \\ x^{4}+\frac{1}{x^{4}}&=\left(x^{3}+\frac{1}{x^{3}}\right)\left(x+\frac{1}{x}\right)-x^{2}-\frac{1}{x^{2}} \\ &=4\cos3u\cos u-2\cos2u=2\cos4u, \end{aligned}\]
etc. So if in (\emph{b}) we substitute for \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) their values expressed in terms of \(s\), and then set
\[\begin{aligned} &2a'^{-2s}\left[1+s^{2}b^{2}+\left(\frac{s\cdot s+1}{1\cdot 2}\right)^{2}b^{4}+\left(\frac{s\cdot s+1\cdot s+2}{1\cdot 2\cdot 3}\right)^{2}b^{6}+\ldots\right]=\mathfrak{A}_0, \\ &2a'^{-2s}\left[sb+\frac{s}{1}\cdot\frac{s\cdot s+1}{1\cdot 2}b^{3}+\frac{s\cdot s+1}{1\cdot 2}\cdot\frac{s\cdot s+1\cdot s+2}{1\cdot 2\cdot 3}b^{5}+\ldots\right]=\mathfrak{A}_1, \\ &2a'^{-2s}\left[\frac{s\cdot s+1}{1\cdot 2}b^{2}+\frac{s}{1}\cdot\frac{s\cdot s+1\cdot s+2}{1\cdot 2\cdot 3}b^{4}+\ldots\right]=\mathfrak{A}_2, \\ &2a'^{-2s}\left[\frac{s\cdot s+1\cdot s+2}{1\cdot 2\cdot 3}b^{3}+\ldots\right]=\mathfrak{A}_3, \end{aligned}\]
etc., we obtain
\[\frac{1}{U^{s}}=\frac{1}{2}\mathfrak{A}_0+\mathfrak{A}_1\cos u+\mathfrak{A}_2\cos2u+\mathfrak{A}_3\cos3u+\ldots\]
or, if we further assume
\[\mathfrak{A}_{-1}=\mathfrak{A}_1,\quad\mathfrak{A}_{-2}=\mathfrak{A}_2,\quad\text{etc.:}\]
\[\begin{aligned} \frac{1}{U^{s}}=\ldots&+\frac{1}{2}\mathfrak{A}_{-2}\cos(-2u)+\frac{1}{2}\mathfrak{A}_{-1}\cos(-u) \\ &+\frac{1}{2}\mathfrak{A}_0+\frac{1}{2}\mathfrak{A}_1\cos u+\frac{1}{2}\mathfrak{A}_2\cos2u+\ldots, \end{aligned}\]
so, with the summation sign \(\sum\),
\[U^{-s}=\frac{1}{2}\sum\mathfrak{A}_i\cos iu\]
where for \(i\) we take every positive and negative integer in turn, including zero.

\SecKey{1-s155}§ 155. To make the calculations that follow easier, it will be good to insert a few trigonometric formulas and related \NFolio{MB4}{250}propositions concerning sums of the form we have just found.

I. If \(A_i\), \(B_i\), \(\ldots\) are arbitrary functions of \(i\), and \(l\), \(m\), \(\ldots\) denote arbitrary constants and \(k\) a constant integer, then, taking for \(i\) in turn all the numbers in the sequence \(\ldots\) \(-2\), \(-1\), 0, 1, 2, 3, \(\ldots\) in turn, we have
\[\sum A_{i+l}B_{i+m}\ldots=\sum A_{i+k+l}B_{i+k+m}\ldots.\]
For each expression represents a series continued to infinity on both sides, with \(A_lB_m\ldots\) as one of its terms, in which each successive term is obtained from the preceding one by increasing the indices of \(A\), \(B\), \(\ldots\) by 1.

II. If \(F_i\) is an odd function of \(i\), for example \(ai+bi^{3}\), then
\[F_{-i}=-F_i,\text{ and hence }\sum F_i=0\]
and thus also, for example,
\[\sum F_i\cos iu=0\]
since \(\cos iu\) is an even function of \(i\).

From now on, \(A_i\), \(B_i\), \(C_i\), \(\ldots\) without further qualification are to mean only even functions of \(i\), so that
\[A_{-i}=A_i,\quad B_{-i}=B_i,\quad\text{etc.}\]
Then, for example, \(iA_i\) and \(A_i\sin iu\) are odd functions of \(i\), and hence
\[\sum iA_i=0\text{ and }\sum A_i\sin iu=0.\]

III. We have
\[\cos(iu+v)=\cos iu\cos v-\sin iu\sin v\]
and thus also
\[\sum A_i\cos(iu+v)=\cos v\sum A_i\cos iu-\sin v\sum A_i\sin iu\]
and
\[\sum iA_i\cos(iu+v)=\cos v\sum iA_i\cos iu-\sin v\sum iA_i\sin iu.\]
But by II,
\[\sum A_i\sin iu=0\text{ and }\sum iA_i\cos iu=0\]
and hence
\[\cos v\sum A_i\cos iu=\sum A_i\cos(iu+v)\tag{\emph{a}}\]
\[\sin v\sum iA_i\sin iu=-\sum iA_i\cos(iu+v).\tag{\emph{b}}\]

\NFolio{MB4}{251}In the same way, expanding \(\sin(iu+v)\) gives
\[\sin v\sum A_i\cos iu=\sum A_i\sin(iu+v).\tag{\emph{c}}\]
\[\cos v\sum iA_i\sin iu=\sum iA_i\sin(iu+v).\tag{\emph{d}}\]

IV. If \(u\) is a variable and \(A_i\) is constant for a given value of \(i\), and if we find
\[\sum A_i\cos iu=0\]
then we must conclude
\[A_0=0,\quad A_1=0,\quad A_2=0,\quad A_3=0,\quad\text{etc.}\]
From
\[\sum iA_i\sin iu=0,\]
on the other hand, we infer
\[A_1=0,\quad A_2=0,\quad\text{etc.,}\quad\text{but not necessarily }A_0=0.\]

Under the same assumptions, with \(k\) denoting a constant, from
\[\sum A_{k+i}\cos iu=0\]
we must conclude
\[A_k=0,\quad A_{k+1}+A_{k-1}=0,\quad A_{k+2}+A_{k-2}=0,\ldots\]
and in general \(A_{k+i}+A_{k-i}=0\), or equivalently,
\[A_{i+k}+A_{i-k}=0.\]
For the series expressed by \(\sum A_{k+i}\cos iu\) is
\[A_k+(A_{k+1}+A_{k-1})\cos u+(A_{k+2}+A_{k-2})\cos2u+\ldots.\]

The same follows from
\[\sum iA_{k+i}\sin iu=0\]
except that we need not have \(A_k=0\) as well.

From \(\sum A_{k+i}\sin iu=0\) and also from \(\sum iA_{k+i}\cos iu=0\), we infer
\[A_{k+i}-A_{k-i}=0\]
for every value of \(i\).

From
\[\sum A_i\cos iu=\sum B_{i+l}\cos iu\quad\text{follows:}\]
\[2A_i=B_{i+l}+B_{i-l}\]
and from
\[\sum iA_i\sin iu=\sum B_{i+l}\sin iu\quad\text{follows:}\]
\[2iA_i=B_{i+l}-B_{i-l}\]
and so on.

\SecKey{1-s156}\NFolio{MB4}{252}§ 156. We will now return to the formula developed in \Go{en-1-s154}{§ 154},
\[\EqKey{en-eq-1015-1}U^{-s}=\frac{1}{2}\sum\mathfrak{A}_{i}\cos iu \tag{1}\]
where
\[\EqKey{en-eq-1015-2}U=a^{2}-2aa'\cos u+a'^{2}, \tag{2}\]
and try to determine the law according to which its coefficients \(\mathfrak{A}\) depend on one another. To that end, when \(s\) is replaced by \(s+1\), let \(\mathfrak{B}_{i}\) take the place of \(\mathfrak{A}_{i}\), so that
\[U^{-s-1}=\frac{1}{2}\sum\mathfrak{B}_{i}\cos iu. \tag{3}\]

It follows that
\[\begin{gathered}\frac{1}{2}\sum\mathfrak{A}_{i}\cos iu=\frac{1}{2}U\sum\mathfrak{B}_{i}\cos iu \\ =\frac{1}{2}(a^{2}+a'^{2}-2aa'\cos u)\sum\mathfrak{B}_{i}\cos iu.\end{gathered}\]

Now by \Go{en-1-s155}{§ 155}, III (\emph{a}),
\[\begin{aligned}\cos u\sum\mathfrak{B}_{i}\cos iu&=\sum\mathfrak{B}_{i}\cos(i+1)u \\ &=\sum\mathfrak{B}_{i-1}\cos iu\end{aligned}\]
where the last equality is by I, and hence
\[\frac{1}{2}\sum\mathfrak{A}_{i}\cos iu=\frac{1}{2}\sum[(a^{2}+a'^{2})\mathfrak{B}_{i}-2aa'\mathfrak{B}_{i-1}]\cos iu\]
so by IV,
\[\EqKey{en-eq-1017-4}\mathfrak{A}_{i}=(a^{2}+a'^{2})\mathfrak{B}_{i}-aa'(\mathfrak{B}_{i-1}+\mathfrak{B}_{i+1}). \tag{4}\]

Further, differentiation gives
\[\EqKey{en-eq-1018-5}d\cdot U^{-s}=-sdU\cdot U^{-s-1} \tag{5}\]
and differentiating \Go{en-eq-1015-1}{(1)} and \Go{en-eq-1015-2}{(2)} with respect to \(u\) gives
\[\frac{d\cdot U^{-s}}{du}=-\frac{1}{2}\sum i\mathfrak{A}_{i}\sin iu,\quad \frac{dU}{du}=2aa'\sin u\]
hence
\[\frac{1}{2}\sum i\mathfrak{A}_{i}\sin iu=saa'\sin u\sum\mathfrak{B}_{i}\cos iu\]
or, by III (\emph{c}) and I,
\[\frac{1}{2}\sum i\mathfrak{A}_{i}\sin iu=saa'\sum\mathfrak{B}_{i}\sin(i+1)u=saa'\sum\mathfrak{B}_{i-1}\sin iu\]
and so by IV,
\[\EqKey{en-eq-1018-6}i\mathfrak{A}_{i}=saa'(\mathfrak{B}_{i-1}-\mathfrak{B}_{i+1}). \tag{6}\]

Eliminating \(\mathfrak{A}_{i}\) from \Go{en-eq-1017-4}{(4)} and \Go{en-eq-1018-6}{(6)} now gives an equation between the coefficients \(\mathfrak{B}\) alone.
\[\EqKey{en-eq-1019-7}(i+s)aa'\mathfrak{B}_{i-1}+(i-s)aa'\mathfrak{B}_{i+1}=i(a^{2}+a'^{2})\mathfrak{B}_{i} \tag{7}\]
\NFolio{MB4}{253}Since \(\mathfrak{A}_{i}\) depends on \(a\), \(a'\), \(i\), and \(s\) in the same way as \(\mathfrak{B}_{i}\) depends on \(a\), \(a'\), \(i\), and \(s+1\), we get
\[\EqKey{en-eq-1019-8}(i+s-1)aa'\mathfrak{A}_{i-1}+(i-s+1)aa'\mathfrak{A}_{i+1}=i(a^{2}+a'^{2})\mathfrak{A}_{i} \tag{8}\]
which is the relation we sought between the coefficients \(\mathfrak{A}\).

\Sp{Additions}. \emph{a}) Just as in \Go{en-eq-1017-4}{(4)} and \Go{en-eq-1018-6}{(6)} the coefficients \(\mathfrak{A}\) are expressed in terms of the coefficients \(\mathfrak{B}\), so the latter can in turn be expressed in terms of the former. For combining \Go{en-eq-1018-6}{(6)} and \Go{en-eq-1017-4}{(4)} gives
\[\EqKey{en-eq-1020-9}(i+s)\mathfrak{A}_{i}=s(a^{2}+a'^{2})\mathfrak{B}_{i}-2saa'\mathfrak{B}_{i+1} \tag{9}\]
\[\EqKey{en-eq-1020-10}(i-s)\mathfrak{A}_{i}=-s(a^{2}+a'^{2})\mathfrak{B}_{i}+2saa'\mathfrak{B}_{i-1} \tag{10}\]
or, if in \Go{en-eq-1020-10}{(10)} we substitute \(i+1\) for \(i\),
\[\EqKey{en-eq-1020-11}(i-s+1)\mathfrak{A}_{i+1}=-s(a^{2}+a'^{2})\mathfrak{B}_{i+1}+2saa'\mathfrak{B}_{i} \tag{11}\]
and on eliminating \(\mathfrak{B}_{i+1}\) from \Go{en-eq-1020-9}{(9)} and \Go{en-eq-1020-11}{(11)},
\[\EqKey{en-eq-1020-12}(i+s)(a^{2}+a'^{2})\mathfrak{A}_{i}-(i-s+1)2aa'\mathfrak{A}_{i+1}=s(a'^{2}-a^{2})^{2}\mathfrak{B}_{i} \tag{12}\]
or, if we replace \(i\) by \(-i\), by \Go{en-1-s155}{§ 155}, II,
\[\EqKey{en-eq-1020-13}-(i-s)(a^{2}+a'^{2})\mathfrak{A}_{i}+(i+s-1)2aa'\mathfrak{A}_{i-1}=s(a'^{2}-a^{2})^{2}\mathfrak{B}_{i}. \tag{13}\]

\emph{b}) If we also differentiate \Go{en-eq-1015-1}{(1)} and \Go{en-eq-1015-2}{(2)} partially with respect to \(a\), we get
\[\begin{gathered}\frac{\partial\cdot U^{-s}}{\partial a}=\frac{1}{2}\sum\frac{\partial\mathfrak{A}_{i}}{\partial a}\cos iu, \\ \frac{\partial U}{\partial a}=2(a-a'\cos u),\end{gathered}\]
and equation \Go{en-eq-1018-5}{(5)} becomes
\[\begin{aligned}\frac{1}{2}\sum\frac{\partial\mathfrak{A}_{i}}{\partial a}\cos iu&=-s(a-a'\cos u)\sum\mathfrak{B}_{i}\cos iu \\ &=-sa\sum\mathfrak{B}_{i}\cos iu+sa'\sum\mathfrak{B}_{i-1}\cos iu;\end{aligned}\]
so by IV,
\[\EqKey{en-eq-1021-14}\frac{\partial\mathfrak{A}_{i}}{\partial a}=-2sa\mathfrak{B}_{i}+sa'(\mathfrak{B}_{i-1}+\mathfrak{B}_{i+1}). \tag{14}\]

Combining this with \Go{en-eq-1018-6}{(6)} gives
\[\EqKey{en-eq-1022-15}\frac{i\mathfrak{A}_{i}}{a}+\frac{\partial\mathfrak{A}_{i}}{\partial a}=2sa'\mathfrak{B}_{i-1}-2sa\mathfrak{B}_{i} \tag{15}\]
and combining it with \Go{en-eq-1017-4}{(4)} gives
\[s\mathfrak{A}_{i}+\frac{a\partial\mathfrak{A}_{i}}{\partial a}=s(a'^{2}-a^{2})\mathfrak{B}_{i}\]
so if in this last formula we substitute for \(\mathfrak{B}_{i}\) its value from \Go{en-eq-1020-13}{(13)}, we get
\[\EqKey{en-eq-1022-16}a(a'^{2}-a^{2})\frac{\partial\mathfrak{A}_{i}}{\partial a}=2(i+s-1)aa'\mathfrak{A}_{i-1}-[(i-2s)a^{2}+ia'^{2}]\mathfrak{A}_{i}. \tag{16}\]

\NFolio{MB4}{254}\emph{c}) We find, in the same way as \Go{en-eq-1021-14}{(14)}, by differentiating \Go{en-eq-1015-1}{(1)} and \Go{en-eq-1015-2}{(2)} with respect to \(a'\),
\[\EqKey{en-eq-1023-17}\frac{\partial\mathfrak{A}_{i}}{\partial a'}=-2sa'\mathfrak{B}_{i}+sa(\mathfrak{B}_{i-1}+\mathfrak{B}_{i+1}). \tag{17}\]

But \Go{en-eq-1021-14}{(14)} and \Go{en-eq-1023-17}{(17)}, together with \Go{en-eq-1017-4}{(4)}, give
\[\EqKey{en-eq-1024-18}a\frac{\partial\mathfrak{A}_{i}}{\partial a}+a'\frac{\partial\mathfrak{A}_{i}}{\partial a'}=-2s\mathfrak{A}_{i} \tag{18}\]
an equation that also follows from a known property of homogeneous functions. For by equations \Go{en-eq-1015-1}{(1)} and \Go{en-eq-1015-2}{(2)}, \(\mathfrak{A}_{i}\) is a homogeneous function of the quantities \(a\) and \(a'\) of degree \(-2s\).

\SecKey{1-s157}§ 157. Now set \(s=\frac{1}{2}\), and for this particular value of \(s\) write \(\mathrm{A}\) and \(\mathrm{B}\) instead of the earlier \(\mathfrak{A}\) and \(\mathfrak{B}\). Equations \Go{en-eq-1019-7}{(7)}, \Go{en-eq-1019-8}{(8)}, \Go{en-eq-1020-12}{(12)}, and \Go{en-eq-1020-13}{(13)} of the preceding section then become
\[(2i+1)aa'\mathrm{B}_{i-1}+(2i-1)aa'\mathrm{B}_{i+1}=2i(a^{2}+a'^{2})\mathrm{B}_{i} \tag*{[1]}\]
\[(2i-1)aa'\mathrm{A}_{i-1}+(2i+1)aa'\mathrm{A}_{i+1}=2i(a^{2}+a'^{2})\mathrm{A}_{i} \tag*{[2]}\]
\[(2i+1)[(a^{2}+a'^{2})\mathrm{A}_{i}-2aa'\mathrm{A}_{i+1}]=(a'^{2}-a^{2})^{2}\mathrm{B}_{i} \tag*{[3]}\]
\[(2i-1)[2aa'\mathrm{A}_{i-1}-(a^{2}+a'^{2})\mathrm{A}_{i}]=(a'^{2}-a^{2})^{2}\mathrm{B}_{i}. \tag*{[4]}\]

Further, from \Go{en-1-s154}{§ 154}, for \(s=\frac{1}{2}\) we get
\[\begin{aligned}\mathrm{A}_{0}&=\frac{2}{a'}\left[1+\left(\frac{1}{2}\right)^{2}b^{2}+\left(\frac{1\cdot 3}{2\cdot 4}\right)^{2}b^{4}+\left(\frac{1\cdot 3\cdot 5}{2\cdot 4\cdot 6}\right)^{2}b^{6}+\ldots\right], \\ \mathrm{A}_{1}&=\frac{2b}{a'}\left[\frac{1}{2}+\left(\frac{1}{2}\right)^{2}\frac{3}{4}b^{2}+\left(\frac{1\cdot 3}{2\cdot 4}\right)^{2}\frac{5}{6}b^{4}+\left(\frac{1\cdot 3\cdot 5}{2\cdot 4\cdot 6}\right)^{2}\frac{7}{8}b^{6}+\ldots\right].\end{aligned}\]

Both series converge and so can be summed if \(b=\frac{a}{a'}\) is a proper fraction. In summing these series, therefore, let \(a\) denote the mean distance from the Sun of the nearer of the two planets \(m\) and \(m'\), and \(a'\) that of the farther one.

Once we have calculated the values of \(\mathrm{A}_{0}\) and \(\mathrm{A}_{1}\) in this way, the values of \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) follow easily from [2]. For setting \(i=1\), \(2\), \(\ldots\) in it gives
\[\begin{gathered}\mathrm{A}_{2}=\frac{2(a^{2}+a'^{2})\mathrm{A}_{1}-aa'\mathrm{A}_{0}}{3aa'}, \\ \mathrm{A}_{3}=\frac{4(a^{2}+a'^{2})\mathrm{A}_{2}-3aa'\mathrm{A}_{1}}{5aa'},\end{gathered}\]
and so on.

We can then go on to calculate the coefficients \(\mathrm{B}\) by applying formula [3] or [4]. Putting everything together, we have \NFolio{MB4}{255}\[\begin{aligned}\frac{1}{\varrho}&=U^{-\frac{1}{2}}=\frac{1}{2}\sum\mathrm{A}_{i}\cos iu=\frac{1}{2}\mathrm{A}_{0}+\mathrm{A}_{1}\cos u+\mathrm{A}_{2}\cos 2u+\ldots, \\ \frac{1}{\varrho^{3}}&=U^{-\frac{3}{2}}=\frac{1}{2}\sum\mathrm{B}_{i}\cos iu=\frac{1}{2}\mathrm{B}_{0}+\mathrm{B}_{1}\cos u+\mathrm{B}_{2}\cos 2u+\ldots.\end{aligned}\]

It is easy to see from the expansion given in \Go{en-1-s154}{§ 154} for \(U^{-s}\) that the series \(\mathrm{A}_{0}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) also converges. The series \(\mathrm{B}_{0}\), \(\mathrm{B}_{1}\), \(\mathrm{B}_{2}\), \(\ldots\) converges more slowly than this one, and the closer the fraction \(b\) is to unity, the more slowly both series converge.

These series may be found already calculated in \Sp{Laplace}, \emph{Mécan. cél.}, vol. III, pp. 66--85\Fn{Cf. \Sp{Le Verrier}, \emph{Recherches astronomiques}, chap. VIII, in vol. 2 of the \emph{Annales de l'Observatoire de Paris}, pp. 67--86 (1856), and the \emph{New Tables} ... by \Sp{John D. Runkle} in the \emph{Smithsonian Contributions to knowledge}, 1855 (with supplement for the minor planets). Ed.}. Thus, for example, for Venus and the Earth, the two planets for which the fraction
\[b=0\cdot723\]
comes closest to unity, the values of \(\mathrm{A}_{0}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) multiplied by the mean distance of the Earth from the Sun
\[\begin{aligned}=\;&2\cdot386;\quad 0\cdot942;\quad 0\cdot528;\quad 0\cdot323;\quad 0\cdot207; \\ &0\cdot136;\quad 0\cdot090;\quad 0\cdot061;\quad 0\cdot042;\quad \text{etc.}\end{aligned}\]
For Mercury and Saturn, on the other hand, where
\[b=0\cdot041,\]
the values of \(\mathrm{A}_{0}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) multiplied by the distance of Saturn
\[=2\cdot001;\quad 0\cdot041;\quad 0\cdot001.\]

\Sp{Addition}. In what follows we will need the values of the derivatives \(\frac{\partial\mathrm{A}_{i}}{\partial a}\), \(\frac{\partial\mathrm{A}_{i}}{\partial a'}\), and \(\frac{\partial^{2}\mathrm{A}_{i}}{\partial a^{2}}\). Assuming the values of \(\mathrm{A}_{i}\) and \(\mathrm{B}_{i}\) have been found, the first two follow by setting \(s=\frac{1}{2}\) in \Go{en-eq-1021-14}{(14)}, \Go{en-eq-1022-15}{(15)} or \Go{en-eq-1022-16}{(16)}, and in \Go{en-eq-1024-18}{(18)} of \Go{en-1-s156}{§ 156}, namely
\[\frac{\partial\mathrm{A}_{i}}{\partial a}=-a\mathrm{B}_{i}+\frac{1}{2}a'(\mathrm{B}_{i-1}+\mathrm{B}_{i+1}) \tag*{[5]}\]
\[\frac{i\mathrm{A}_{i}}{a}+\frac{\partial\mathrm{A}_{i}}{\partial a}=a'\mathrm{B}_{i-1}-a\mathrm{B}_{i} \tag*{[6]}\]
\[a\frac{\partial\mathrm{A}_{i}}{\partial a}+a'\frac{\partial\mathrm{A}_{i}}{\partial a'}=-\mathrm{A}_{i}. \tag*{[7]}\]

\NFolio{MB4}{256}Further, setting \(s=\frac{3}{2}\) in \Go{en-eq-1022-16}{(16)} and thus \(\mathfrak{A}=\mathrm{B}\) gives
\[a(a'^{2}-a^{2})\frac{\partial\mathrm{B}_{i}}{\partial a}=(2i+1)aa'\mathrm{B}_{i-1}-[(i-3)a^{2}+ia'^{2}]\mathrm{B}_{i}. \tag*{[8]}\]

We can accordingly find \(\frac{\partial^{2}\mathrm{A}_{i}}{\partial a^{2}}\) by differentiating [5] once more with respect to \(a\) and substituting the values from [8] for the resulting derivatives of \(\mathrm{B}\) with respect to \(a\).

Thus for \(i=0\) we get
\[\frac{\partial\mathrm{A}_{0}}{\partial a}=-a\mathrm{B}_{0}+a'\mathrm{B}_{1}\]
and hence
\[\frac{\partial^{2}\mathrm{A}_{0}}{\partial a^{2}}=-\mathrm{B}_{0}-a\frac{\partial\mathrm{B}_{0}}{\partial a}+a'\frac{\partial\mathrm{B}_{1}}{\partial a}.\]
But by [8],
\[\begin{gathered}a(a'^{2}-a^{2})\frac{\partial\mathrm{B}_{0}}{\partial a}=aa'\mathrm{B}_{1}+3a^{2}\mathrm{B}_{0}, \\ a(a'^{2}-a^{2})\frac{\partial\mathrm{B}_{1}}{\partial a}=3aa'\mathrm{B}_{0}+(2a^{2}-a'^{2})\mathrm{B}_{1}.\end{gathered}\]
This gives
\[a'\frac{\partial\mathrm{B}_{1}}{\partial a}-a\frac{\partial\mathrm{B}_{0}}{\partial a}=3\mathrm{B}_{0}-\frac{a'}{a}\mathrm{B}_{1} \tag*{[9]}\]
and therefore
\[\frac{\partial^{2}\mathrm{A}_{0}}{\partial a^{2}}=2\mathrm{B}_{0}-\frac{a'}{a}\mathrm{B}_{1}. \tag*{[10]}\]

For \(i=1\) we further have
\[\frac{\partial\mathrm{A}_{1}}{\partial a}=-a\mathrm{B}_{1}+\frac{1}{2}a'(\mathrm{B}_{0}+\mathrm{B}_{2})\]
or, since by [1]
\[aa'\mathrm{B}_{2}=2(a^{2}+a'^{2})\mathrm{B}_{1}-3aa'\mathrm{B}_{0}, \tag*{[1*]}\]
\[\frac{\partial\mathrm{A}_{1}}{\partial a}=\frac{a'^{2}}{a}\mathrm{B}_{1}-a'\mathrm{B}_{0}\]
and hence by [9],
\[\begin{aligned}\frac{\partial^{2}\mathrm{A}_{1}}{\partial a^{2}}&=\frac{a'}{a}\left(a'\frac{\partial\mathrm{B}_{1}}{\partial a}-a\frac{\partial\mathrm{B}_{0}}{\partial a}\right)-\frac{a'^{2}}{a^{2}}\mathrm{B}_{1}, \\ &=3\frac{a'}{a}\mathrm{B}_{0}-2\frac{a'^{2}}{a^{2}}\mathrm{B}_{1}\end{aligned}\]
which reduces by [1*] to
\[\frac{\partial^{2}\mathrm{A}_{1}}{\partial a^{2}}=2\mathrm{B}_{1}-\frac{a'}{a}\mathrm{B}_{2} \tag*{[11]}\]

\NFolio{MB4}{257}The numerical values of these and still higher derivatives are also given in the passage cited in \emph{Mécan. cél.}.

\SecKey{1-s158}§ 158. We now take up the thread of our investigation of perturbations independent of the eccentricities where we left it in \Go{en-1-s153}{§ 153}. To find the perturbations of the radius vector and longitude first, we substitute the series found in \Go{en-1-s157}{§ 157} for \(\varrho^{-3}\) into the expressions for \(P\) and \(Q\) given in \Go{en-1-s153}{§ 153}. This gives
\[\begin{aligned}P&=\frac{1}{2}(a'\cos u-a)\sum\mathrm{B}_{i}\cos iu-\frac{1}{a'^{2}}\cos u \\ &=\frac{1}{2}\sum(a'\mathrm{B}_{i-1}-a\mathrm{B}_{i})\cos iu-\frac{1}{a'^{2}}\cos u, \\ Q&=-\frac{1}{2}a'\sin u\sum\mathrm{B}_{i}\cos iu+\frac{1}{a'^{2}}\sin u \\ &=-\frac{1}{2}\sum a'\mathrm{B}_{i-1}\sin iu+\frac{1}{a'^{2}}\sin u,\end{aligned}\]
(cf. \Go{en-1-s156}{§ 156}), and applying formula [6] gives
\[\begin{aligned}P&=\frac{1}{2}\sum\left(\frac{i\mathrm{A}_{i}}{a}+\frac{\partial\mathrm{A}_{i}}{\partial a}\right)\cos iu-\frac{1}{a'^{2}}\cos u, \\ Q&=-\frac{1}{2}\sum\left(a\mathrm{B}_{i}+\frac{i\mathrm{A}_{i}}{a}+\frac{\partial\mathrm{A}_{i}}{\partial a}\right)\sin iu+\frac{1}{a'^{2}}\sin u;\end{aligned}\]
or, since
\[\sum i\mathrm{A}_{i}\cos iu,\quad \sum\mathrm{B}_{i}\sin iu\text{ and }\sum\frac{\partial\mathrm{A}_{i}}{\partial a}\sin iu\]
are zero (\Go{en-1-s155}{§ 155}, II),
\[\begin{aligned}P&=\frac{1}{2}\sum\frac{\partial\mathrm{A}_{i}}{\partial a}\cos iu-\frac{1}{a'^{2}}\cos u, \\ Q&=-\frac{1}{2}\sum\frac{i\mathrm{A}_{i}}{a}\sin iu+\frac{1}{a'^{2}}\sin u,\end{aligned}\]
that is,
\[\begin{aligned}P&=\frac{1}{2}\frac{\partial\mathrm{A}_{0}}{\partial a}+\left(\frac{\partial\mathrm{A}_{1}}{\partial a}-\frac{1}{a'^{2}}\right)\cos u+\frac{\partial\mathrm{A}_{2}}{\partial a}\cos 2u+\ldots, \\ Q&=-\left(\frac{\mathrm{A}_{1}}{a}-\frac{1}{a'^{2}}\right)\sin u-\frac{2\mathrm{A}_{2}}{a}\sin 2u-\frac{3\mathrm{A}_{3}}{a}\sin 3u+\ldots\end{aligned}\]

To simplify these expressions a little further, set
\[\mathrm{A}_{0}=A_{0},\quad \mathrm{A}_{1}-\frac{a}{a'^{2}}=A_{1},\quad \mathrm{A}_{2}=A_{2},\quad \mathrm{A}_{3}=A_{3},\text{ etc.}\]
and hence also
\[\frac{\partial\mathrm{A}_{0}}{\partial a}=\frac{\partial A_{0}}{\partial a},\quad \frac{\partial\mathrm{A}_{1}}{\partial a}-\frac{1}{a'^{2}}=\frac{\partial A_{1}}{\partial a},\quad \frac{\partial\mathrm{A}_{2}}{\partial a}=\frac{\partial A_{2}}{\partial a},\quad \text{etc.}\]
\NFolio{MB4}{258}For this gives
\[P=\frac{1}{2}\sum\frac{\partial A_{i}}{\partial a}\cos iu,\quad Q=-\frac{1}{2}\sum\frac{iA_{i}}{a}\sin iu\]
and finally we have (\Go{en-1-s152}{§ 152})
\[\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{1}{2}m'a^{2}\sum\frac{\partial A_{i}}{\partial a}\cos iu, \\ V_{1}&=-\frac{1}{2}m'a\sum iA_{i}\sin iu,\end{aligned}\]
or, if from now on we take for \(i\) only the \Sp{positive} integers \(1\), \(2\), \(3\), \(\ldots\),
\[\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+\frac{1}{2}m'a^{2}\frac{\partial A_{0}}{\partial a}+m'a^{2}\sum\frac{\partial A_{i}}{\partial a}\cos iu, \\ V_{1}&=-m'a\sum iA_{i}\sin iu.\end{aligned}\]

From these expressions for the forces acting on planet \(m\) in the plane of its orbit, we can derive its coordinates \(r\) and \(l\) directly by the general formulas already developed in \Go{en-1-s112}{§ 112}. For a very nearly circular and uniform motion produced by the forces
\[T_{1}=-\frac{a^{2}}{r^{2}}+\frac{1}{2}w+w\sum F_{i}\cos\lambda_{i}\]
and
\[V_{1}=w\sum G_{i}\sin\lambda_{i},\]
those formulas give the coordinates
\[\frac{r}{a}=1-\frac{1}{6}w+w\sum f_{i}\cos\lambda_{i}\]
and
\[l=\lambda+w\sum g_{i}\sin\lambda_{i}\]
where
\[f_{i}=-\frac{k_{i}F_{i}-2G_{i}}{k_{i}(k_{i}^{2}-1)}\text{ and }g_{i}=\frac{2k_{i}F_{i}-(3+k_{i}^{2})G_{i}}{k_{i}^{2}(k_{i}^{2}-1)}.\]

For comparing the latter expressions for \(T_{1}\) and \(V_{1}\) with the preceding ones gives the factors occurring in them as
\[\begin{gathered}w=m'a^{2}\frac{\partial A_{0}}{\partial a},\quad wF_{i}=m'a^{2}\frac{\partial A_{i}}{\partial a}, \\ wG_{i}=-m'aiA_{i},\quad \lambda_{i}=iu.\end{gathered}\]

Further, let \(n'\) be the mean motion of \(m'\) and set
\[n-n'=kn.\]
\NFolio{MB4}{259}Then the rate of change of \(\lambda-\lambda'\), or \(u\), \(=n-n'=kn\), and hence that of \(iu=ikn\). Thus, since the rate of change of \(\lambda_{i}\) was set \(=k_{i}n\) in \Go{en-1-s112}{§ 112}, we have for the quantity used there
\[k_{i}=ik.\]
Finally, here let us write in place of \(wf_{i}\) and \(wg_{i}\) from that section
\[m'C_{i}\text{ and }m'F_{i}.\]

Substituting these values of \(w\), \(wF_{i}\), \(wG_{i}\), \(\lambda_{i}\), \(k_{i}\), \(wf_{i}\), and \(wg_{i}\) into the expressions there for \(r\) and \(l\) gives, as the final result for the eccentricity-independent perturbations of the radius vector and longitude,
\[\begin{gathered}\frac{r}{a}=1-\frac{1}{6}m'a^{2}\frac{\partial A_{0}}{\partial a}+m'\sum C_{i}\cos iu, \\ l=\lambda+m'\sum F_{i}\sin iu,\end{gathered}\]
where
\[C_{i}=-\frac{2aA_{i}+ka^{2}\frac{\partial A_{i}}{\partial a}}{k(i^{2}k^{2}-1)}\]
and
\[F_{i}=\frac{(i^{2}k^{2}+3)aA_{i}+2ka^{2}\frac{\partial A_{i}}{\partial a}}{ik^{2}(i^{2}k^{2}-1)}.\]
Or, if we again take for \(i\) all the negative as well as all the positive integers,
\[\frac{r}{a}=1+\frac{1}{2}m'\sum C_{i}\cos iu\]
and
\[l=\lambda+\frac{1}{2}m'\sum F_{i}\sin iu\]
bearing in mind that \(C_{0}\) is not to be determined from the general expression for \(C_{i}\) and that we must set
\[C_{0}=-\frac{1}{3}a^{2}\frac{\partial A_{0}}{\partial a}.\]

For what follows, let us also note that the formula in \Go{en-1-s112}{§ 112}
\[-2k_{i}f_{i}-k_{i}^{2}g_{i}=G_{i}\]
gives, when translated into our present notation, the relation
\[2kC_{i}+ik^{2}F_{i}=aA_{i}.\]

\ShortRule
\NFolio{MB4}{260}\Head{\HeadMark{1-h1046}{Second Chapter. Expansion of the Perturbations That Depend on the Eccentricities and the Inclination}Second Chapter.\NL Expansion of the Perturbations That Depend on the Eccentricities and the Inclination.}
\SecKey{1-s159}§ 159. Following the observation in \Go{en-1-s153}{§ 153}, we begin working out the perturbations that \(m'\) exerts on \(m\) by taking the quantities \(P\), \(Q\), \(R\) in the formulas set up in \Go{en-1-s152}{§ 152} for the forces \(T_{1}\), \(V_{1}\), \(W_{1}\) and expressing them in terms of the elliptic values of the coordinates of \(m\) and \(m'\), on which they depend. In place of these elliptic values, in the previous chapter we used the mean values \(a\), \(\lambda\), \(a'\), \(\lambda'\) of the coordinates \(r\), \(l\), \(r'\), \(l'\) and thus found
\[\EqKey{en-eq-1047-1}\begin{aligned}P&=\frac{1}{2}\sum\frac{\partial A_{i}}{\partial a}\cos iu \\ Q&=-\frac{1}{2}\sum\frac{iA_{i}}{a}\sin iu\end{aligned}, \tag{1}\]
where \(A_{i}\) is a function of \(a\), \(a'\) and the index \(i\), and we set \(u=\lambda-\lambda'\).

Now denote the quantities \(P\) and \(Q\) as functions of the elliptic coordinates by \((P)\) and \((Q)\), and use \(P\) and \(Q\) themselves in the sense assigned them by equations \Go{en-eq-1047-1}{(1)}. It is clear at once that \((P)\) and \((Q)\) become \(P\) and \(Q\) when we set the coordinates in the former equal to their mean values instead of their elliptic values. But as the coordinates \(r\), \(l\), \(r'\), \(l'\) are independent of one another, we will find \((P)\) and \((Q)\), which we now need, by reversing the procedure and replacing the mean values of the coordinates in \(P\) and \(Q\) with their elliptic values. The simplest way to carry out the calculation needed for this is as follows.

Let \(e\) and \(e'\) denote the eccentricities, and \(\omega\) and \(\omega'\) the longitudes of the perihelia of \(m\) and \(m'\). If we set
\[\lambda-\omega=\alpha\text{ and }\lambda'-\omega'=\alpha'\]
then the elliptic values of the coordinates, accurate through the first powers of \(e\) and \(e'\), are
\[\begin{aligned}r&=a(1-e\cos\alpha),&\quad l&=\lambda+2e\sin\alpha, \\ r'&=a'(1-e'\cos\alpha'),&\quad l'&=\lambda'+2e'\sin\alpha',\end{aligned}\]
\NFolio{MB4}{261}or, if we set
\[\begin{aligned}-ae\cos\alpha&=x,&\quad 2e\sin\alpha&=y, \\ -a'e'\cos\alpha'&=x',&\quad 2e'\sin\alpha'&=y'\end{aligned},\]
\[r=a+x,\quad l=\lambda+y,\quad r'=a'+x',\quad l'=\lambda'+y'.\]

We will thus find \((P)\) and \((Q)\) by increasing the mean values \(a\), \(\lambda\), \(a'\), \(\lambda'\) in \(P\) and \(Q\), as determined by \Go{en-eq-1047-1}{(1)}, by \(x\), \(y\), \(x'\), \(y'\), respectively. This gives
\[\begin{aligned}(P)&=P+x\frac{\partial P}{\partial a}+y\frac{\partial P}{\partial\lambda}+x'\frac{\partial P}{\partial a'}+y'\frac{\partial P}{\partial\lambda'}, \\ (Q)&=Q+x\frac{\partial Q}{\partial a}+y\frac{\partial Q}{\partial\lambda}+x'\frac{\partial Q}{\partial a'}+y'\frac{\partial Q}{\partial\lambda'}.\end{aligned}\]
But \Go{en-eq-1047-1}{(1)} gives
\[\begin{aligned}\frac{\partial P}{\partial a}&=\frac{1}{2}\sum\frac{\partial^{2}A_{i}}{\partial a^{2}}\cos iu,&\quad \frac{\partial P}{\partial\lambda}&=-\frac{1}{2}\sum i\frac{\partial A_{i}}{\partial a}\sin iu, \\ \frac{\partial P}{\partial a'}&=\frac{1}{2}\sum\frac{\partial^{2}A_{i}}{\partial a\partial a'}\cos iu,&\quad \frac{\partial P}{\partial\lambda'}&=\frac{1}{2}\sum i\frac{\partial A_{i}}{\partial a}\sin iu.\end{aligned}\]
Hence (\Go{en-1-s155}{§ 155}, III)
\[\begin{aligned}x\frac{\partial P}{\partial a}&=-\frac{1}{2}ae\sum\frac{\partial^{2}A_{i}}{\partial a^{2}}\cos(iu+\alpha), \\ y\frac{\partial P}{\partial\lambda}&=e\sum i\frac{\partial A_{i}}{\partial a}\cos(iu+\alpha), \\ x'\frac{\partial P}{\partial a'}&=-\frac{1}{2}a'e'\sum\frac{\partial^{2}A_{i}}{\partial a\partial a'}\cos(iu+\alpha'), \\ y'\frac{\partial P}{\partial\lambda'}&=-e'\sum i\frac{\partial A_{i}}{\partial a}\cos(iu+\alpha').\end{aligned}\]

So if for brevity we set
\[\EqKey{en-eq-1051-2}\begin{gathered}(2i+1)A_{i}-a\frac{\partial A_{i}}{\partial a}=M_{i} \\ \text{and} \\ -2iA_{i}-a'\frac{\partial A_{i}}{\partial a'}=N_{i-1},\end{gathered} \tag{2}\]
from which
\[\EqKey{en-eq-1051-2S}\begin{gathered}2i\frac{\partial A_{i}}{\partial a}-a\frac{\partial^{2}A_{i}}{\partial a^{2}}=\frac{\partial M_{i}}{\partial a} \\ \text{and} \\ -2i\frac{\partial A_{i}}{\partial a}-a'\frac{\partial^{2}A_{i}}{\partial a\partial a'}=\frac{\partial N_{i-1}}{\partial a}\end{gathered} \tag{2*}\]
follows, we get
\[(P)=\frac{1}{2}\sum\left\{\frac{\partial A_{i}}{\partial a}\cos iu+e\frac{\partial M_{i}}{\partial a}\cos(iu+\alpha)+e'\frac{\partial N_{i-1}}{\partial a}\cos(iu+\alpha')\right\}.\]

\NFolio{MB4}{262}In a similar way, using the partial derivatives of \(Q\),
\[\frac{\partial Q}{\partial a}=\frac{1}{2}\sum i\left(\frac{A_{i}}{a^{2}}-\frac{\partial A_{i}}{a\partial a}\right)\sin iu,\quad \text{etc.}\]
we get
\[(Q)=-\frac{1}{2a}\sum i\{A_{i}\sin iu+eM_{i}\sin(iu+\alpha)+e'N_{i-1}\sin(iu+\alpha')\}.\]

For what follows, also set
\[u+\alpha'=(\lambda-\lambda')+(\lambda'-\omega')=\lambda-\omega'=\beta.\]
The term \(\frac{1}{2}\sum e'\frac{\partial N_{i-1}}{\partial a}\cos(iu+\alpha')\) in \((P)\) then
\[\begin{aligned}&=\frac{1}{2}\sum e'\frac{\partial N_{i-1}}{\partial a}\cos[(i-1)u+\beta] \\ &=\frac{1}{2}\sum e'\frac{\partial N_{i}}{\partial a}\cos(iu+\beta),\end{aligned}\]
and similarly the corresponding term in \((Q)\) then
\[=-\frac{1}{2a}\sum(i+1)e'N_{i}\sin(iu+\beta).\]

Thus we find finally
\[\begin{aligned}T_{1}&=-\frac{a^{2}}{r^{2}}+m'a^{2}(P) \\ &=-\frac{a^{2}}{r^{2}}+\frac{1}{2}m'a^{2}\sum\left\{\frac{\partial A_{i}}{\partial a}\cos iu+e\frac{\partial M_{i}}{\partial a}\cos(iu+\alpha)+\right. \\ &\qquad\left.+e'\frac{\partial N_{i}}{\partial a}\cos(iu+\beta)\right\},\end{aligned} \tag{3}\]
\[\EqKey{en-eq-1054-4}\begin{aligned}V_{1}=m'a^{2}(Q)&=-\frac{1}{2}m'a\sum\{iA_{i}\sin iu+eiM_{i}\sin(iu+\alpha)+ \\ &\qquad+e'(i+1)N_{i}\sin(iu+\beta)\}.\end{aligned} \tag{4}\]

\SecKey{1-s160}§ 160. In accordance with the values just found for \(T_{1}\) and \(V_{1}\), we can take the perturbed elliptic values of the radius vector and longitude of \(m\) to be (cf. \Go{en-1-s158}{§ 158} and \Go{en-1-s118}{§ 118})
\[r=a(1+z)\]
together with
\[\begin{aligned}z&=-e\cos\alpha+m'\sum\left\{\frac{1}{2}C_{i}\cos iu+eD_{i}\cos(iu+\alpha)+\right. \\ &\qquad\left.+e'E_{i}\cos(iu+\beta)\right\}, \\ l&=\lambda+2e\sin\alpha+m'\sum\left\{\frac{1}{2}F_{i}\sin iu+eG_{i}\sin(iu+\alpha)+\right. \\ &\qquad\left.+e'H_{i}\sin(iu+\beta)\right\},\end{aligned}\]
\NFolio{MB4}{263}where \(C_{i}\), \(D_{i}\), \(E_{i}\), \(F_{i}\), \(G_{i}\), \(H_{i}\) are functions of \(a\), \(a'\) and the index \(i\) still to be determined.

From this we get first
\[z^{2}=-m'e\cos\alpha\sum C_{i}\cos iu=-m'e\sum C_{i}\cos(iu+\alpha)\]
hence
\[\begin{gathered}\frac{a^{2}}{r^{2}}=1-2z+3z^{2}=1+2e\cos\alpha \\ -m'\sum\{C_{i}\cos iu+e(3C_{i}+2D_{i})\cos(iu+\alpha)+2e'E_{i}\cos(iu+\beta)\},\end{gathered}\]
and thus
\[\EqKey{en-eq-1056-3S}\begin{aligned}T_{1}=-1-2e\cos\alpha&+m'\sum\left\{\left(\frac{1}{2}a^{2}\frac{\partial A_{i}}{\partial a}+C_{i}\right)\cos iu+\right. \\ &+e\left(\frac{1}{2}a^{2}\frac{\partial M_{i}}{\partial a}+3C_{i}+2D_{i}\right)\cos(iu+\alpha)+ \\ &\left.+e'\left(\frac{1}{2}a^{2}\frac{\partial N_{i}}{\partial a}+2E_{i}\right)\cos(iu+\beta)\right\}.\end{aligned} \tag{3*}\]

Next, differentiate \(r\) and \(l\). As before, let us denote the rates of change \(\frac{dr}{dt}\), \(\frac{dl}{dt}\), \(\frac{d^{2}r}{dt^{2}}\), \(\frac{d^{2}l}{dt^{2}}\) by \(r'\), \(l'\), \(r''\), \(l''\), and set, as in \Go{en-1-s158}{§ 158},
\[n-n'=kn\text{ and also }ik+1=g.\]
This gives
\[\frac{diu}{dt}=ikn\]
and, by \(\frac{d\alpha}{dt}=\frac{d\beta}{dt}=n\),
\[\frac{d(iu+\alpha)}{dt}=\frac{d(iu+\beta)}{dt}=gn.\]
The differentiation gives
\[\begin{aligned}\frac{r'}{na}&=e\sin\alpha-m'\sum\left\{\frac{1}{2}ikC_{i}\sin iu+egD_{i}\sin(iu+\alpha)+\right. \\ &\qquad\left.+e'gE_{i}\sin(iu+\beta)\right\}, \\ \frac{l'}{n}&=1+2e\cos\alpha+m'\sum\left\{\frac{1}{2}ikF_{i}\cos iu+egG_{i}\cos(iu+\alpha)+\right. \\ &\qquad\left.+e'gH_{i}\cos(iu+\beta)\right\}, \\ \frac{l'^{2}}{n^{2}}&=1+4e\cos\alpha+m'\sum\{ikF_{i}\cos iu+2e(ikF_{i}+gG_{i})\cos(iu+\alpha)+ \\ &\qquad+2e'gH_{i}\cos(iu+\beta)\}, \\ \frac{l''}{n^{2}}&=-2e\sin\alpha-m'\sum\left\{\frac{1}{2}i^{2}k^{2}F_{i}\sin iu+eg^{2}G_{i}\sin(iu+\alpha)+\right. \\ &\qquad\left.+e'g^{2}H_{i}\sin(iu+\beta)\right\};\end{aligned}\]
\NFolio{MB4}{264}\[\begin{aligned}\frac{r''}{n^{2}a}&=e\cos\alpha-m'\sum\left\{\frac{1}{2}i^{2}k^{2}C_{i}\cos iu+\right. \\ &\qquad\left.+eg^{2}D_{i}\cos(iu+\alpha)+e'g^{2}E_{i}\cos(iu+\beta)\right\}, \\ \frac{rl'^{2}}{n^{2}a}&=1+3e\cos\alpha+m'\sum\left\{(\frac{1}{2}C_{i}+ikF_{i})\cos iu+\right. \\ &\qquad\left.+e(2C_{i}+D_{i}+ikF_{i}+2gG_{i})\cos(iu+\alpha)+e'(E_{i}+2gH_{i})\cos(iu+\beta)\right\}, \\ \frac{rl''}{n^{2}a}&=-2e\sin\alpha-m'\sum\left\{\frac{1}{2}i^{2}k^{2}F_{i}\sin iu+\right. \\ &\qquad\left.+e(C_{i}-\frac{1}{2}i^{2}k^{2}F_{i}+g^{2}G_{i})\sin(iu+\alpha)+e'g^{2}H_{i}\sin(iu+\beta)\right\}, \\ \frac{r'l'}{n^{2}a}&=e\sin\alpha-m'\sum\left\{\frac{1}{2}ikC_{i}\sin iu+\right. \\ &\qquad\left.+e(ikC_{i}+gD_{i}-\frac{1}{2}ikF_{i})\sin(iu+\alpha)+e'gE_{i}\sin(iu+\beta)\right\}.\end{aligned}\]

The forces that follow from the assumed forms for \(r\) and \(l\) are thus (cf. \Go{en-1-s119}{§ 119})
\[\EqKey{en-eq-1058-5}\begin{aligned}T_{1}&=\frac{r''-rl'^{2}}{n^{2}a}=-1-2e\cos\alpha-m'\sum[\frac{1}{2}(i^{2}k^{2}+1)C_{i}+ikF_{i}]\cos iu \\ &\quad-m'e\sum[2C_{i}+(g^{2}+1)D_{i}+ikF_{i}+2gG_{i}]\cos(iu+\alpha) \\ &\quad-m'e'\sum[(g^{2}+1)E_{i}+2gH_{i}]\cos(iu+\beta), \\ V_{1}&=\frac{rl''+2r'l'}{n^{2}a}=-m'\sum[ikC_{i}+\frac{1}{2}i^{2}k^{2}F_{i}]\sin iu \\ &\quad-m'e\sum[(2ik+1)C_{i}+2gD_{i}-ik(\frac{1}{2}ik+1)F_{i}+g^{2}G_{i}]\sin(iu+\alpha) \\ &\quad-m'e'\sum(2gE_{i}+g^{2}H_{i})\sin(iu+\beta).\end{aligned} \tag{5}\]

\SecKey{1-s161}§ 161. Comparing these values of \(T_{1}\) and \(V_{1}\) with those in \Go{en-eq-1056-3S}{(3*)} and \Go{en-eq-1054-4}{(4)}, we will first find from the terms independent of \(e\) and \(e'\) the equations needed to determine \(C_{i}\) and \(F_{i}\). We need not dwell on these because those coefficients have already been worked out in \Go{en-1-s158}{§ 158}. For the coefficients \(D_{i}\), \(E_{i}\), \(G_{i}\), \(H_{i}\) contained in the terms of \(r\) and \(l\) multiplied by \(e\) and \(e'\), we get the following four equations.
\[\frac{1}{2}a^{2}\frac{\partial M_{i}}{\partial a}=-5C_{i}-(g^{2}+3)D_{i}-ikF_{i}-2gG_{i} \tag*{[1]}\]
\[\frac{1}{2}iaM_{i}=(2ik+1)C_{i}+2gD_{i}-ik(\frac{1}{2}ik+1)F_{i}+g^{2}G_{i} \tag*{[2]}\]
\[\frac{1}{2}a^{2}\frac{\partial N_{i}}{\partial a}=-(g^{2}+3)E_{i}-2gH_{i} \tag*{[3]}\]
\[\frac{1}{2}(i+1)aN_{i}=2gE_{i}+g^{2}H_{i}. \tag*{[4]}\]

\NFolio{MB4}{265}To find from these, first, the coefficients \(D_{i}\) and \(G_{i}\) multiplied by \(e\), set the quantities that can be taken as known in [1] and [2] as follows.
\[\EqKey{en-eq-1060-alpha}\begin{gathered}\frac{1}{2}a^{2}\frac{\partial M_{i}}{\partial a}+5C_{i}+ikF_{i}=K, \\ \frac{1}{2}iaM_{i}-(2ik+1)C_{i}+ik(\frac{1}{2}ik+1)F_{i}=L,\end{gathered} \tag{\(\alpha\)}\]
Then those equations become
\[K=-(g^{2}+3)D_{i}-2gG_{i} \tag*{[1*]}\]
\[L=2gD_{i}+g^{2}G_{i} \tag*{[2*]}\]
where
\[g=ik+1.\]

Now if in equations \Go{en-eq-1051-2}{(2)} and \Go{en-eq-1051-2S}{(2*)} in \Go{en-1-s159}{§ 159} we replace \(a\frac{\partial A_{i}}{\partial a}\) with its value from the equation for \(C_{i}\) in \Go{en-1-s158}{§ 158},
\[a\frac{\partial A_{i}}{\partial a}=-\frac{2}{k}A_{i}-\frac{(i^{2}k^{2}-1)C_{i}}{a},\]
we have
\[\begin{gathered}M_{i}=\frac{2(ik+1)+k}{k}A_{i}+\frac{i^{2}k^{2}-1}{a}C_{i}, \\ \frac{\partial M_{i}}{\partial a}=-\frac{4i}{ka}A_{i}-\frac{2i(i^{2}k^{2}-1)}{a^{2}}C_{i}-a\frac{\partial^{2}A_{i}}{\partial a^{2}}.\end{gathered}\]
Further, at the end of \Go{en-1-s158}{§ 158} we have
\[ik^{2}F_{i}=aA_{i}-2kC_{i}.\]

With these, equations \Go{en-eq-1060-alpha}{(\(\alpha\))} become
\[\begin{aligned}K&=-\frac{2i-1}{k}aA_{i}-(i^{3}k^{2}-i-3)C_{i}-\frac{1}{2}a^{3}\frac{\partial^{2}A_{i}}{\partial a^{2}}, \\ \frac{L}{ik+1}&=\frac{i+1}{k}aA_{i}+\frac{1}{2}(i^{2}k-i-6)C_{i},\end{aligned}\]
and by equations [1*] and [2*] we then have
\[\begin{aligned}{}[(ik+1)^{2}-1]D_{i}&=-K-\frac{2L}{ik+1} \\ &=-\frac{3a}{k}A_{i}+[i^{2}k(ik-1)+3]C_{i}+\frac{1}{2}a^{3}\frac{\partial^{2}A_{i}}{\partial a^{2}},\end{aligned} \tag*{I.}\]
\[(ik+1)G_{i}=\frac{i+1}{k}aA_{i}+\frac{1}{2}[i(ik-1)-6]C_{i}-2D_{i} \tag*{II.}\]
which determine \(D_{i}\) and \(G_{i}\).

As for determining the coefficients \(E_{i}\) and \(H_{i}\), equations [3] and [4] give
\[[(ik+1)^{2}-1]E_{i}=-\frac{i+1}{ik+1}aN_{i}-\frac{1}{2}a^{2}\frac{\partial N_{i}}{\partial a}.\]
\NFolio{MB4}{266}But we had (\Go{en-1-s159}{§ 159}, \Go{en-eq-1051-2}{(2)})
\[N_{i}=-2(i+1)A_{i+1}-a'\frac{\partial A_{i+1}}{\partial a'}\]
and by \Go{en-1-s157}{§ 157}, [7],
\[a'\frac{\partial\mathrm{A}_{i+1}}{\partial a'}+a\frac{\partial\mathrm{A}_{i+1}}{\partial a}=-\mathrm{A}_{i+1}.\]
Also, if we temporarily set \(\frac{a}{a'^{2}}=\mathfrak{A}\), so that
\[A_{1}=\mathrm{A}_{1}-\mathfrak{A}\]
(\Go{en-1-s158}{§ 158}), we have
\[a'\frac{\partial\mathfrak{A}}{\partial a'}+a\frac{\partial\mathfrak{A}}{\partial a}=-\mathfrak{A}.\]
Thus for every value of \(i\) we also have (ibid.)
\[a'\frac{\partial A_{i+1}}{\partial a'}+a\frac{\partial A_{i+1}}{\partial a}=-A_{i+1}.\]
This gives
\[N_{i}=-(2i+1)A_{i+1}+a\frac{\partial A_{i+1}}{\partial a}\]
and
\[\frac{\partial N_{i}}{\partial a}=-2i\frac{\partial A_{i+1}}{\partial a}+a\frac{\partial^{2}A_{i+1}}{\partial a^{2}}.\]

From this we find
\[\begin{gathered}{}[(ik+1)^{2}-1]E_{i}=\frac{(i+1)(2i+1)}{ik+1}aA_{i+1} \\ +\frac{i^{2}k-1}{ik+1}a^{2}\frac{\partial A_{i+1}}{\partial a}-\frac{1}{2}a^{3}\frac{\partial^{2}A_{i+1}}{\partial a^{2}},\end{gathered} \tag*{III.}\]
and equation [4] gives
\[(ik+1)H_{i}=-\frac{(i+1)a}{2(ik+1)}\left[(2i+1)A_{i+1}-a\frac{\partial A_{i+1}}{\partial a}\right]-2E_{i}. \tag*{IV.}\]

With these formulas I, \(\ldots\) IV we can calculate the values of \(D_{i}\), \(\ldots\) \(H_{i}\) for \(i=1\), \(2\), \(3\), \(\ldots\) and \(i=-1\), \(-2\), \(-3\), \(\ldots\). We then have the eccentricity-dependent \Sp{perturbations of the radius vector}
\[\begin{aligned}&=m'e[D_{1}\cos(u+\alpha)+D_{2}\cos(2u+\alpha)+\ldots \\ &\qquad+D_{-1}\cos(u-\alpha)+D_{-2}\cos(2u-\alpha)+\ldots] \\ &\quad+m'e'[E_{1}\cos(u+\beta)+\ldots+E_{-1}\cos(u-\beta)+\ldots]\end{aligned}\]
and the \Sp{perturbations of longitude}
\[\begin{aligned}&=m'e[G_{1}\sin(u+\alpha)+G_{2}\sin(2u+\alpha)+\ldots \\ &\qquad-G_{-1}\sin(u-\alpha)-G_{-2}\sin(2u-\alpha)-\ldots] \\ &\quad+m'e'[H_{1}\sin(u+\beta)+\ldots-H_{-1}\sin(u-\beta)-\ldots].\end{aligned}\]

\NFolio{MB4}{267}Determining the terms for which \(i=0\) requires a separate investigation, reserved for the next chapter. For by formulas I, \(\ldots\) IV the coefficients \(D_{i}\), \(\ldots\) \(H_{i}\) are expressed as fractions whose denominators, equal to \((ik+1)^{2}-1\), also vanish for \(i=0\).

\SecKey{1-s162}§ 162. We still have to determine the effect of the force \(W\), whose direction is perpendicular to the orbital plane of \(m\) and which arises because \(m\) and \(m'\) do not move around the Sun in the same plane. It generally has the effect of making the orbital plane of \(m\) sway, or, what amounts to the same thing, of making the planet depart now to one side and now to the other of a certain mean plane through the Sun. Taking the latter plane as the reference plane, as we did with the Moon in \Go{en-1-s136}{§ 136}, we set the inclination and longitude of the ascending node of \(m'\) relative to it equal to \(\iota\) and \(\vartheta\). Let the latitudes of \(m\) and \(m'\) relative to the same plane be \(b\) and \(b'\). The former, since it vanishes for both \(m'=0\) and \(\iota=0\), must be of order \(m'\iota\). For the latitude \(b'\) we have
\[\sin b'=\sin\iota\sin(l'-\vartheta)\]
and multiplying by \(m'\) and leaving out quantities beyond order \(m'\iota\),
\[m'\sin b'=m'\iota\sin(\lambda'-\vartheta)\]
where \(b'\) can also mean the latitude relative to the actual orbital plane of \(m\), since the difference between this latitude and the latitude of \(m'\) relative to the reference plane is evidently of order \(m'\iota\).

Now, as in the theory of the Moon in \Go{en-1-s136}{§ 136}, let the force acting on \(m\) perpendicular to the reference plane, after division by \(n^{2}a\), be \(U_{1}\). By the reasoning there and by \Go{en-1-s152}{§ 152}, we have
\[U_{1}=-b+W_{1}=-b+m'a^{2}R\]
and hence (\Go{en-1-s153}{§ 153})
\[\begin{aligned}U_{1}&=-b+m'a^{2}\left(\frac{1}{\varrho^{3}}-\frac{1}{a'^{3}}\right)a'\sin b' \\ &=-b+m'\iota a^{2}a'\left(\frac{1}{2}\sum \mathrm{B}_{i}\cos iu-\frac{1}{a'^{3}}\right)\sin(\lambda'-\vartheta)\end{aligned}\]
(\Go{en-1-s157}{§ 157}), or if we set \NFolio{MB4}{268}\[\frac{1}{2}\mathrm{B}_{0}-\frac{1}{a'^{3}}=\frac{1}{2}B_{0},\quad \mathrm{B}_{1}=B_{1},\quad \mathrm{B}_{2}=B_{2},\quad \text{etc.}\]
(cf. \Go{en-1-s158}{§ 158}), we get
\[U_{1}=-b+\frac{1}{2}m'\iota a^{2}a'\sin(\lambda'-\vartheta)\sum B_{i}\cos iu.\]

Now
\[\begin{aligned}\sin(\lambda'-\vartheta)&\sum B_{i}\cos iu=\sum B_{i}\sin(iu+\lambda'-\vartheta) \\ &=\sum B_{i}\sin[(i-1)u+\lambda-\vartheta]=\sum B_{i+1}\sin(iu+\gamma),\end{aligned}\]
if we set
\[\lambda-\vartheta=\gamma,\]
so
\[U_{1}=-b+\frac{1}{2}m'\iota a^{2}a'\sum B_{i+1}\sin(iu+\gamma).\]
It is clear from this that we should take \(b\) in the form
\[b=m'\iota\sum K_{i}\sin(iu+\gamma).\]
This makes the previous expression
\[U_{1}=m'\iota\sum(\frac{1}{2}a^{2}a'B_{i+1}-K_{i})\sin(iu+\gamma).\]

But from this form for \(b\) it also follows directly that the force driving the planet in the direction perpendicular to the reference plane is \(a\frac{d^{2}b}{dt^{2}}\), and thus
\[U_{1}=\frac{d^{2}b}{n^{2}dt^{2}}=-m'\iota\sum(ik+1)^{2}K_{i}\sin(iu+\gamma).\]

Comparing the two expressions gives
\[\frac{1}{2}a^{2}a'B_{i+1}-K_{i}=-(ik+1)^{2}K_{i}\]
and hence
\[[(ik+1)^{2}-1]K_{i}=-\frac{1}{2}a^{2}a'B_{i+1} \tag*{V.}\]
After using this to calculate the values of \(K_{i}\) for \(i=1\), \(2\), \(3\), \(\ldots\) and \(-1\), \(-2\), \(-3\), \(\ldots\), we have
\[\begin{aligned}b&=m'\iota[K_{1}\sin(u+\gamma)+K_{2}\sin(2u+\gamma)+\ldots \\ &\qquad-K_{-1}\sin(u-\gamma)-K_{-2}\sin(2u-\gamma)-\ldots].\end{aligned}\]

By V, \(K_{i}\) becomes infinitely large for \(i=0\), which cannot be. What change must therefore be made to the form assumed for \(b\) is a question we reserve for the next chapter.

\SecKey{1-s163}§ 163. In the preceding discussion we learned to calculate the perturbations that a single planet produces in the course of another, whereas in nature each planet is perturbed by every one \NFolio{MB4}{269}of the others at once. Nevertheless, we need to develop no new formulas on that account as long as we restrict ourselves, as we have so far, to the first power of the disturbing masses. For to calculate the course of \(m\) perturbed by \(m'\), we start from the elliptic motion of \(m\) and seek the terms multiplied by \(m'\) that must be added to the elliptic coordinates of \(m\) on account of the perturbation by \(m'\). Similarly, to find the motion of \(m\) simultaneously perturbed by \(m'\) and \(m''\), we take as our basis the motion of \(m\) perturbed by \(m'\) in place of its elliptic motion, and seek the terms to be added on account of the perturbation by \(m''\), which are therefore multiplied by \(m''\). If we now neglect the higher powers of \(m'\) and \(m''\), and with them the product \(m'm''\), these latter terms can only be those that result from the perturbation of the elliptic motion of \(m\) by \(m''\) alone. The same holds for any greater number of disturbing masses.

In general, then, to calculate the perturbed course of a planet we must determine, by the formulas developed above, the perturbations each of the other planets produces on its own, and add the sum of all these perturbations to the elliptic place of the first planet.

\ShortRule
\Head{\HeadMark{1-h1076}{Third Chapter. Theory of Secular Perturbations}Third Chapter.\NL Theory of Secular Perturbations.}
\SecKey{1-s164}§ 164. The difficulties we met in the previous chapter in determining the inequalities of radius vector, longitude, and latitude are very much like those we encountered in the theory of the Moon in \Go{en-1-s125}{§§ 125} and \Go{en-1-s138}{138}. In the previous chapter the coefficients of the terms for which \(i=0\), and whose arguments are therefore \(\alpha\), \(\beta\) (\Go{en-1-s161}{§ 161}), and \(\gamma\) (\Go{en-1-s162}{§ 162}), were found to be infinitely large, which cannot be. In the theory of the Moon too we were unable to determine directly the coefficients of the perturbation terms that had as their arguments the Moon's longitude reckoned from perigee and from the node. \NFolio{MB4}{270}Let us therefore try to remove our present difficulties much as we did for the Moon, by taking the apsides and nodes to move at constant rates, instead of keeping them stationary as before. We will begin with the motion of the apsides and first try to determine the forces required for this motion.

To that end set
\[\EqKey{en-eq-1078-1}e\cos\omega=f\text{ and }e\sin\omega=g. \tag{1}\]
The coordinates in purely elliptic motion, since we are now setting all other perturbations aside, become
\[\begin{aligned}\frac{r}{a}&=1-e\cos(\lambda-\omega)=1-f\cos\lambda-g\sin\lambda, \\ l&=\lambda+2e\sin(\lambda-\omega)=\lambda+2f\sin\lambda-2g\cos\lambda,\end{aligned}\]
where, because of the motion of the apsides, we must now take \(f\) and \(g\) to vary in addition to \(\lambda\). The rates of these latter changes, since they vanish for both \(m'=0\) and \(e=0\), will have the small quantities \(m'\) and \(e\) as factors and hence will be of order \(m'e\).

Setting these rates after division by \(n\), or \(\frac{df}{ndt}\) and \(\frac{dg}{ndt}\), equal to \(f_{1}\) and \(g_{1}\) respectively, we get by differentiating \(r\) and \(l\)
\[\begin{aligned}\frac{dr}{nadt}&=(f-g_{1})\sin\lambda-(g+f_{1})\cos\lambda, \\ \frac{dl}{ndt}&=1+2(f-g_{1})\cos\lambda+2(g+f_{1})\sin\lambda.\end{aligned}\]

Since \(f_{1}\) and \(g_{1}\) are of order \(m'e\), and changes in them too can be produced only by \(m'\), their rates of change, or \(\frac{df_{1}}{dt}\) and \(\frac{dg_{1}}{dt}\), will be of order \(m'^{2}e\) and thus can be neglected here. Hence differentiating the latter equations once more gives
\[\begin{aligned}\frac{d^{2}r}{n^{2}adt^{2}}&=(f-2g_{1})\cos\lambda+(g+2f_{1})\sin\lambda, \\ \frac{d^{2}l}{n^{2}dt^{2}}&=-2(f-2g_{1})\sin\lambda+2(g+2f_{1})\cos\lambda.\end{aligned}\]

If we take into account only the terms arising from the perturbation, and thus multiplied by \(f_{1}\) and \(g_{1}\), and omit products such as \(fg_{1}\) and the like, which are of order \(e^{2}m'\), it follows that \NFolio{MB4}{271}\[\begin{aligned}T_{1}&=\frac{-rdl^{2}+d^{2}r}{n^{2}adt^{2}}=2g_{1}\cos\lambda-2f_{1}\sin\lambda, \\ V_{1}&=\frac{2drdl+rd^{2}l}{n^{2}adt^{2}}=2g_{1}\sin\lambda+2f_{1}\cos\lambda.\end{aligned}\]

These, then, are the quantities to be added to the right sides of equations \Go{en-eq-1058-5}{(5)} in \Go{en-1-s160}{§ 160} because \(f\) and \(g\) vary. Thus, retaining in those equations only the terms in which \(i=0\) (and hence \(g=1\) in that section), which alone concern us here, we get
\[\begin{aligned}T_{1}&=-2m'e(C_{0}+D_{0}+G_{0})\cos\alpha-2m'e'(E_{0}+H_{0})\cos\beta \\ &\qquad+2g_{1}\cos\lambda-2f_{1}\sin\lambda, \\ V_{1}&=-m'e(C_{0}+2D_{0}+G_{0})\sin\alpha-m'e'(2E_{0}+H_{0})\sin\beta \\ &\qquad+2g_{1}\sin\lambda+2f_{1}\cos\lambda.\end{aligned}\]

The values of \(T_{1}\) and \(V_{1}\) to be compared with these, from \Go{en-eq-1056-3S}{(3*)} in \Go{en-1-s160}{§ 160} and \Go{en-eq-1054-4}{(4)} in \Go{en-1-s159}{§ 159}, reduce in the same way to
\[\begin{aligned}T_{1}&=m'e\left(\frac{1}{2}a^{2}\frac{\partial M_{0}}{\partial a}+3C_{0}+2D_{0}\right)\cos\alpha+m'e'\left(\frac{1}{2}a^{2}\frac{\partial N_{0}}{\partial a}+2E_{0}\right)\cos\beta, \\ V_{1}&=-\frac{1}{2}m'e'aN_{0}\sin\beta.\end{aligned}\]

Now equate these two expressions for each of \(T_{1}\) and \(V_{1}\), since all the other terms omitted here have already been matched. If for brevity we set
\[\EqKey{en-eq-1084-2}\begin{aligned}D&=\frac{1}{2}a^{2}\frac{\partial M_{0}}{\partial a}+5C_{0}+4D_{0}+2G_{0}, \\ E&=\frac{1}{2}a^{2}\frac{\partial N_{0}}{\partial a}+4E_{0}+2H_{0}, \\ G&=C_{0}+2D_{0}+G_{0}, \\ H&=-\frac{1}{2}aN_{0}+2E_{0}+H_{0}\end{aligned} \tag{2}\]
and write \(\lambda-\omega\) and \(\lambda-\omega'\) for \(\alpha\) and \(\beta\), we get
\[\begin{aligned}m'eD\cos(\lambda-\omega)+m'e'E\cos(\lambda-\omega')&=2g_{1}\cos\lambda-2f_{1}\sin\lambda, \\ m'eG\sin(\lambda-\omega)+m'e'H\sin(\lambda-\omega')&=2g_{1}\sin\lambda+2f_{1}\cos\lambda.\end{aligned}\]

Each of these equations can be brought to the form
\[A\cos\lambda=B\sin\lambda\]
where \(A\) and \(B\) are functions of the elements of the orbits of \(m\) and \(m'\). Hence \(A\) and \(B\) can be taken as constant at least during one revolution of \(m\), that is, while \(\lambda\) \NFolio{MB4}{272}increases from \(0\) to \(360^{\circ}\). The equation \(A\cos\lambda=B\sin\lambda\) must therefore hold independently of \(\lambda\), so \(A\) and \(B\) must each be zero. Thus each of the two equations splits into two, which we get by setting \(\lambda=0\) in one case and \(\lambda=90^{\circ}\) in the other. If we also write \(f\) and \(g\) for \(e\cos\omega\) and \(e\sin\omega\), and likewise set
\[\EqKey{en-eq-1085-1S}e'\cos\omega'=f'\text{ and }e'\sin\omega'=g', \tag{1*}\]
we get the four equations
\[\EqKey{en-eq-1085-3}m'Df+m'Ef'=2g_{1},\quad m'Dg+m'Eg'=-2f_{1} \tag{3}\]
\[m'Gf+m'Hf'=2g_{1},\quad m'Gg+m'Hg'=-2f_{1}. \tag{4}\]

From this we obtain first
\[\begin{gathered}(D-G)f+(E-H)f'=0, \\ (D-G)g+(E-H)g'=0,\end{gathered}\]
and hence
\[(D-G)(fg'-f'g)=0.\]
But since
\[fg'-f'g=ee'\sin(\omega'-\omega)\]
is nonzero, at least in general, we have
\[D=G,\quad \text{and hence also}\quad E=H\]
and substituting in these equations for \(D\), \(\ldots\) \(H\) their values from \Go{en-eq-1084-2}{(2)} gives
\[\EqKey{en-eq-1086-5}\begin{aligned}2D_{0}+G_{0}&=-\frac{1}{2}a^{2}\frac{\partial M_{0}}{\partial a}-4C_{0}, \\ 2E_{0}+H_{0}&=-\frac{1}{2}a^{2}\frac{\partial N_{0}}{\partial a}-\frac{1}{2}aN_{0}.\end{aligned} \tag{5}\]

Thus the assumption that \(f\) and \(g\) vary has led us to the four equations \Go{en-eq-1085-3}{(3)} and \Go{en-eq-1086-5}{(5)}, in the first two of which \(D\) and \(E\) have the values found from \Go{en-eq-1084-2}{(2)} together with \Go{en-eq-1086-5}{(5)}, namely
\[\begin{aligned}D&=-\frac{1}{2}a^{2}\frac{\partial M_{0}}{\partial a}-3C_{0}, \\ E&=-\frac{1}{2}a^{2}\frac{\partial N_{0}}{\partial a}-aN_{0}\end{aligned}.\]

\SecKey{1-s165}§ 165. The values last found for \(D\) and \(E\) can be reduced to very simple forms. From \Go{en-eq-1051-2S}{(2*)} in \Go{en-1-s159}{§ 159} we have
\[\frac{\partial M_{0}}{\partial a}=-a\frac{\partial^{2}A_{0}}{\partial a^{2}}\]
\NFolio{MB4}{273}and at the end of \Go{en-1-s158}{§ 158} we have
\[C_{0}=-\frac{1}{3}a^{2}\frac{\partial A_{0}}{\partial a}.\]
Since \(A_{0}=\mathrm{A}_{0}\) (\Go{en-1-s158}{§ 158}), we get
\[D=\frac{1}{2}a^{3}\frac{\partial^{2}\mathrm{A}_{0}}{\partial a^{2}}+a^{2}\frac{\partial\mathrm{A}_{0}}{\partial a}\]
and substituting the values from \Go{en-1-s157}{§ 157} for the derivatives of \(\mathrm{A}_{0}\) gives
\[D=\frac{1}{2}a^{2}a'\mathrm{B}_{1}.\]

Further, by \Go{en-1-s161}{§ 161},
\[N_{0}=-A_{1}+a\frac{\partial A_{1}}{\partial a}\]
and since \(A_{1}=\mathrm{A}_{1}-\frac{a}{a'^{2}}\),
\[\begin{aligned}N_{0}&=-\mathrm{A}_{1}+a\frac{\partial\mathrm{A}_{1}}{\partial a} \\ &=aa'\mathrm{B}_{2}-a^{2}\mathrm{B}_{1},\end{aligned}\]
if we set \(i=-1\) in [6] of \Go{en-1-s157}{§ 157}. Hence
\[\frac{\partial N_{0}}{\partial a}=a\frac{\partial^{2}\mathrm{A}_{1}}{\partial a^{2}}=2a\mathrm{B}_{1}-a'\mathrm{B}_{2}\]
by [11] in the same section. This gives
\[E=-\frac{1}{2}a^{2}a'\mathrm{B}_{2}.\]

In the previous section we assumed that the variation of \(f\) and \(g\) arose solely from the variation in the longitude of perihelion. Under this assumption, differentiating \Go{en-eq-1078-1}{(1)} gives
\[\begin{aligned}f_{1}ndt&=-e\sin\omega d\omega=-gd\omega, \\ g_{1}ndt&=e\cos\omega d\omega=fd\omega,\end{aligned}\]
and hence
\[ff_{1}+gg_{1}=0.\]
But according to \Go{en-eq-1085-3}{(3)} this sum
\[=\frac{1}{2}m'E(gf'-fg')\]
and so is not zero, since \(\mathrm{B}_{2}\) does not vanish, and hence neither does \(E\). We are therefore obliged to take the eccentricity \(e\) to vary as well as \(\omega\). On this hypothesis we get
\[\begin{aligned}f_{1}ndt&=\cos\omega\cdot de-\sin\omega\cdot ed\omega, \\ g_{1}ndt&=\sin\omega\cdot de+\cos\omega\cdot ed\omega.\end{aligned}\]

\NFolio{MB4}{274}With this, equations \Go{en-eq-1085-3}{(3)}, after substituting for \(f\), \(\ldots\) \(g'\) their values from \Go{en-eq-1078-1}{(1)} and \Go{en-eq-1085-1S}{(1*)}, become
\[\begin{aligned}\sin\omega\cdot de+\cos\omega\cdot ed\omega&=\frac{1}{2}m'ndt(De\cos\omega+Ee'\cos\omega'), \\ -\cos\omega\cdot de+\sin\omega\cdot ed\omega&=\frac{1}{2}m'ndt(De\sin\omega+Ee'\sin\omega');\end{aligned}\]
and hence
\[\begin{aligned}de&=\frac{1}{2}m'ndt\cdot Ee'\sin(\omega-\omega'), \\ ed\omega&=\frac{1}{2}m'ndt[De+Ee'\cos(\omega-\omega')],\end{aligned}\]
which, after we substitute the values just found for \(D\) and \(E\), gives the rates \(\frac{de}{dt}\) and \(\frac{d\omega}{dt}\) at which \(e\) and \(\omega\) change.

\SecKey{1-s166}§ 166. To determine the four coefficients \(D_{0}\), \(E_{0}\), \(G_{0}\), \(H_{0}\) in the perturbation terms of \(r\) and \(l\), whose arguments are \(\alpha\) and \(\beta\) or \(\lambda-\omega\) and \(\lambda-\omega'\), only equations \Go{en-eq-1086-5}{(5)} remain. Substituting the values given in the previous section for
\[C_{0},\quad \frac{dM_{0}}{da},\quad N_{0}\text{ and }\frac{dN_{0}}{da}\]
makes them
\[\EqKey{en-eq-1092-5S}\begin{aligned}2D_{0}+G_{0}&=\frac{4}{3}a^{2}\frac{\partial A_{0}}{\partial a}+\frac{1}{2}a^{3}\frac{\partial^{2}A_{0}}{\partial a^{2}}, \\ 2E_{0}+H_{0}&=\frac{1}{2}aA_{1}-\frac{1}{2}a^{2}\frac{\partial A_{1}}{\partial a}-\frac{1}{2}a^{3}\frac{\partial^{2}A_{1}}{\partial a^{2}}.\end{aligned} \tag{5*}\]

Thus only the two sums
\[2D_{0}+G_{0}\text{ and }2E_{0}+H_{0}\]
can be determined, and not the four coefficients separately. That one of the two coefficients \(D_{0}\) and \(G_{0}\) can accordingly be chosen at will, and likewise one of \(E_{0}\) and \(H_{0}\), lies in the nature of the matter, just as was shown for the Moon in \Go{en-1-s125}{§ 125}. For if in the forms assumed in \Go{en-1-s160}{§ 160} for \(r\) and \(l\) we take into account only the terms with arguments \(\lambda-\omega\) and \(\lambda-\omega'\), we have
\[\begin{aligned}\frac{r}{a}&=1-(e-m'eD_{0})\cos(\lambda-\omega)+m'e'E_{0}\cos(\lambda-\omega'), \\ l&=\lambda+(2e+m'eG_{0})\sin(\lambda-\omega)+m'e'H_{0}\sin(\lambda-\omega').\end{aligned} \tag{\emph{a}}\]

Now set \NFolio{MB4}{275}\[\begin{aligned}(2e+m'eG_{0})\cos\omega+m'e'H_{0}\cos\omega'&=2e_{\prime}\cos\omega_{\prime}, \\ (2e+m'eG_{0})\sin\omega+m'e'H_{0}\sin\omega'&=2e_{\prime}\sin\omega_{\prime},\end{aligned} \tag{\emph{b}}\]
and
\[\begin{aligned}(e-m'eD_{0})\cos\omega-m'e'E_{0}\cos\omega'&=e_{\prime\prime}\cos\omega_{\prime\prime}, \\ (e-m'eD_{0})\sin\omega-m'e'E_{0}\sin\omega'&=e_{\prime\prime}\sin\omega_{\prime\prime},\end{aligned} \tag{\emph{c}}\]
where \(e_{\prime}\) and \(\omega_{\prime}\), as well as \(e_{\prime\prime}\) and \(\omega_{\prime\prime}\), will differ from \(e\) and \(\omega\) only by quantities of order \(m'e\) or \(m'e'\). Then
\[\begin{aligned}l&=\lambda+2e_{\prime}\sin(\lambda-\omega_{\prime}), \\ \frac{r}{a}&=1-e_{\prime\prime}\cos(\lambda-\omega_{\prime\prime}).\end{aligned} \tag{\emph{d}}\]

Adding terms with the arguments \(\lambda-\omega\) and \(\lambda-\omega'\) to the purely elliptic values of \(r\) and \(l\) therefore amounts to taking the two elements \(e_{\prime}\) and \(\omega_{\prime}\), or \(e_{\prime}\cos\omega_{\prime}\) and \(e_{\prime}\sin\omega_{\prime}\), with which longitude was calculated, and changing them slightly in calculating the radius vector. The theory of gravitation can accordingly tell us how to determine only these two changes. In introducing the four constants \(D_{0}\), \(\ldots\) \(H_{0}\) to be determined by the theory, we thus assumed two too many.

The changes themselves follow from (\emph{b}) and (\emph{c}).
\[\begin{aligned}e_{\prime\prime}\cos\omega_{\prime\prime}-e_{\prime}\cos\omega_{\prime}&=-m'e(D_{0}+\frac{1}{2}G_{0})\cos\omega-m'e'(E_{0}+\frac{1}{2}H_{0})\cos\omega', \\ e_{\prime\prime}\sin\omega_{\prime\prime}-e_{\prime}\sin\omega_{\prime}&=-m'e(D_{0}+\frac{1}{2}G_{0})\sin\omega-m'e'(E_{0}+\frac{1}{2}H_{0})\sin\omega',\end{aligned} \tag{\emph{e}}\]
Here, since the square of \(m'\) is neglected, we can also use \(e_{\prime}\) and \(\omega_{\prime}\) or \(e_{\prime\prime}\) and \(\omega_{\prime\prime}\) in place of \(e\) and \(\omega\). It follows from this, in agreement with \Go{en-eq-1092-5S}{(5*)}, that \(2D_{0}+G_{0}\) and \(2E_{0}+H_{0}\) are the only constants the theory can determine.

For astronomical purposes, it is most convenient to take \(e_{\prime}\) and \(\omega_{\prime}\) as the elements of the orbit and therefore to omit the perturbation terms with arguments \(\lambda-\omega\) and \(\lambda-\omega'\) from the longitude. Then, if we eliminate \(e_{\prime\prime}\cos\omega_{\prime\prime}\) and \(e_{\prime\prime}\sin\omega_{\prime\prime}\) from (\emph{d}) by means of (\emph{e}), we get for the radius vector
\[\begin{aligned}\frac{r}{a}&=1-[e_{\prime}-m'e_{\prime}(D_{0}+\frac{1}{2}G_{0})]\cos(\lambda-\omega_{\prime}) \\ &\qquad+m'e'(E_{0}+\frac{1}{2}H_{0})\cos(\lambda-\omega'),\end{aligned}\]
a result we also reach directly by setting the coefficients \(G_{0}\) and \(H_{0}\) in \Go{en-eq-1092-5S}{(5*)} and (\emph{a}) equal to zero at once, given the indeterminacy among the four quantities \(D_{0}\), \(\ldots\) \(H_{0}\).

\SecKey{1-s167}\NFolio{MB4}{276}§ 167. In the previous chapter, when we worked out the perturbations in latitude, just as for radius vector and longitude, the coefficient of the term for which \(i=0\), and whose argument was therefore \(\lambda-\vartheta\), was found to be infinitely large. To remove this result, which is contrary to the nature of the matter, let us assume, as in the very similar case of the Moon, that the mean orbital plane of planet \(m\) is not fixed, but that as its inclination to the orbit of \(m'\) remains unchanged, the nodes it makes with that orbit move uniformly along it. Referring the latitude to the position of the mean orbit of \(m\) at the epoch, we must then, by \Go{en-1-s138}{§ 138}, add to the expression assumed for latitude in \Go{en-1-s162}{§ 162} a term of the form
\[m'\iota Hnt\cos(\lambda-\vartheta),\]
in which \(m'Hn\) expresses the constant rate of motion of the nodes. Omitting the perturbation terms in which \(i\) is nonzero, we therefore set
\[b=m'\iota Hnt\cos(\lambda-\vartheta)+m'\iota K_{0}\sin(\lambda-\vartheta).\]

From this we have the two expressions for the force \(U_{1}\) (\Go{en-1-s162}{§ 162}).
\[\begin{aligned}U_{1}&=-b+\frac{1}{2}m'\iota a^{2}a'\mathrm{B}_{1}\sin(\lambda-\vartheta) \\ &=-m'\iota Hnt\cos(\lambda-\vartheta)+m'\iota(\frac{1}{2}a^{2}a'\mathrm{B}_{1}-K_{0})\sin(\lambda-\vartheta), \\ U_{1}&=\frac{ad^{2}b}{an^{2}dt^{2}}=-m'\iota Hnt\cos(\lambda-\vartheta)-m'\iota(2H+K_{0})\sin(\lambda-\vartheta).\end{aligned}\]

To make them identical, we need only set
\[H=-\frac{1}{4}a^{2}a'\mathrm{B}_{1},\]
from which the rate of motion of the nodes follows as
\[m'Hn=-\frac{1}{4}m'na^{2}a'\mathrm{B}_{1}.\]
Since \(\mathrm{B}_{1}\) is positive for every pair of planets, as is clear from the series developed in \Go{en-1-s154}{§ 154}, the motion itself is retrograde. The constant \(K_{0}\) remains undetermined for the same reason as \(h_{1}\) in \Go{en-1-s138}{§ 138}, and can be set equal to zero.

\SecKey{1-s168}§ 168. Although the orbit of \(m\) does not change its inclination to the orbit of \(m'\), its inclination \NFolio{MB4}{277}to any other fixed plane will vary because of the backward motion of its nodes on the latter orbit. To examine this more closely, let \(P\) and \(P'\) (\Go{en-fig-MB4_277.43}{Fig. 43}) be the north poles of the orbits of \(m\) and \(m'\) on the surface of the celestial sphere, so that the arc \(PP'=\iota\) (cf. \Go{en-1-s142}{§ 142}). Let \(E\) be the north pole of the fixed plane, or of the great circle in which the plane cuts the sphere. Take it close enough to the poles \(P\) and \(P'\) for its distances from them to be of the same order as \(PP'\), and hence for the spherical triangle \(EPP'\) to be treated as plane. Let \(O\) be the point from which longitudes on the fixed circle are counted, \(O_{1}\) the starting point for the longitudes counted in the orbit of \(m\), and \(K\) one of the two nodes of that orbit on the fixed circle. By the convention in \Go{en-1-s47}{§ 47} we are to take
\[O_{1}K=OK.\]
Because the angle \(OKO_{1}=EP\) is small, and because \(EOK=90^{\circ}\), \(O_{1}\) will coincide with the intersection of \(EO\) and the orbit of \(m\).

\Figs{\OneFig{MB4_277.43}{43}}
Now let \(J\) and \(J'\) be the inclinations of the orbits of \(m\) and \(m'\) to the fixed plane, and \(\Theta\) and \(\Theta'\) the longitudes of their ascending nodes. Then
\[EP=J,\quad EP'=J',\]
and (\Go{en-1-s142}{§ 142})
\[\begin{gathered}OEP=270^{\circ}+\Theta=\Theta-90^{\circ}, \\ OEP'=\Theta'-90^{\circ},\quad \text{as well as}\quad O_{1}PP'=\vartheta-90^{\circ}.\end{gathered}\]
So if we refer \(P\) and \(P'\) to a rectangular coordinate system in the plane \(EPP'\), with origin \(E\) and axis of abscissas in the direction \(EO\), and call their coordinates \(p\), \(q\) and \(p'\), \(q'\), then
\[p=J\cos(\Theta-90^{\circ}),\quad q=J\sin(\Theta-90^{\circ})\]
that is,
\[\begin{gathered}p=J\sin\Theta,\quad q=-J\cos\Theta, \\ \text{and similarly} \\ p'=J'\sin\Theta'\quad q'=-J'\cos\Theta'.\end{gathered} \tag{\emph{a}}\]

Further, since \(PO_{1}\) can be taken as parallel to \(EO\), \NFolio{MB4}{278}the projections of \(PP'\) onto the two axes are
\[p'-p=\iota\cos(\vartheta-90^{\circ}),\quad q'-q=\iota\sin(\vartheta-90^{\circ})\]
that is,
\[p'-p=\iota\sin\vartheta,\quad q'-q=-\iota\cos\vartheta. \tag{\emph{b}}\]

The question now is how \(J\) and \(\Theta\), or \(p\) and \(q\), the elements determining the position of the orbit of \(m\) relative to the fixed plane, change when the orbit of \(m\) moves along that of \(m'\) by \(d\vartheta\) while the inclination \(\iota\) of the former to the latter stays constant. Differentiating equations (\emph{b}) with respect to \(p\), \(q\), and \(\vartheta\) gives
\[\begin{aligned}dp&=-\iota\cos\vartheta d\vartheta=(q'-q)d\vartheta, \\ dq&=-\iota\sin\vartheta d\vartheta=-(p'-p)d\vartheta,\end{aligned} \tag{\emph{c}}\]
and substituting the values from (\emph{a}) for \(p\), \(q\) and \(p'\), \(q'\) and the differentials of \(p\) and \(q\) gives
\[\begin{aligned}dJ\cdot \sin\Theta+Jd\Theta\cdot \cos\Theta&=(J\cos\Theta-J'\cos\Theta')d\vartheta, \\ -dJ\cdot \cos\Theta+Jd\Theta\cdot \sin\Theta&=(J\sin\Theta-J'\sin\Theta')d\vartheta.\end{aligned}\]

From this we get
\[\begin{aligned}dJ&=-J'd\vartheta\cdot \sin(\Theta-\Theta'), \\ Jd\Theta&=Jd\vartheta-J'd\vartheta\cdot \cos(\Theta-\Theta'),\end{aligned}\]
and thus the rates \(\frac{dJ}{dt}\) and \(\frac{d\Theta}{dt}\) at which \(J\) and \(\Theta\) change, by dividing these equations by \(dt\) and substituting for \(\frac{d\vartheta}{dt}\) the value found in \Go{en-1-s167}{§ 167},
\[\frac{d\vartheta}{dt}=-\frac{1}{4}m'na^{2}a'\mathrm{B}_{1}.\]

\SecKey{1-s169}§ 169. The changes found in \Go{en-1-s165}{§§ 165} and \Go{en-1-s168}{168}, which the elements \(e\), \(\omega\), \(J\) and \(\Theta\) undergo through the action of \(m'\), are called \Sp{secular perturbations} because of the slowness with which they take place. Their distinguishing feature is that they depend only on the elements of the orbits of \(m\) and \(m'\). The perturbations developed in the two preceding chapters depended on the positions of these planets in their orbits. They return to the same values whenever the two planets again occupy the same positions relative to each other or to their perihelia and nodes, and are therefore called \NFolio{MB4}{279}\Sp{periodic perturbations} (\Go{en-1-s109}{§ 109}). While the latter are short-lived and have only a passing effect, secular perturbations gradually change the elements themselves, and with them the shape of the orbits and their position in space. Strictly speaking, of course, even secular perturbations are periodic in nature. But their periods often run to tens of thousands, or even hundreds of thousands, of years, so that for a long time their effects may be taken to be proportional to time and calculated from the formulas found in \Go{en-1-s165}{§§ 165} and \Go{en-1-s168}{168}.

As for the two remaining elements \(a\) and \(\varepsilon\), the same reasoning as in the lunar theory (\Go{en-1-s144}{§§ 144} and \Go{en-1-s147}{147}) shows that the secular perturbations of \(a\) and \(\varepsilon\) are zero, at least as long as we disregard the squares and higher powers of the eccentricities and masses. However, the constant
\[\frac{1}{2}m'aC_{0}=-\frac{1}{6}m'a^{3}\frac{\partial A_{0}}{\partial a}\]
to be added to \(a\) according to \Go{en-1-s158}{§ 158} can be converted, in whole or in part, into a secular perturbation of the element \(\varepsilon\). For since
\[\lambda=nt+\varepsilon=n_{1}t+\varepsilon+(n-n_{1})t\]
it makes no difference whether we take \(n\) as the mean motion and keep \(\varepsilon\) constant, or take \(n_{1}\) as the mean motion and add to the element \(\varepsilon\) the quantity \((n-n_{1})t\), which is proportional to time. Now replace \(n\) by \(n_{1}\) and let \(a_{1}\) be the mean distance corresponding to \(n_{1}\), so that
\[a_{1}^{3}n_{1}^{2}=a^{3}n^{2}=K(M+m)\]
If we treat \(n-n_{1}\) and \(a-a_{1}\) as small quantities of order \(m'\), we have
\[3n_{1}(a-a_{1})+2a_{1}(n-n_{1})=0\]
Hence, setting
\[n-n_{1}=-3m'n_{1}g\]
gives
\[a-a_{1}=2m'a_{1}g.\]
The motion expressed by
\[r=a+\frac{1}{2}m'aC_{0}\text{ and }l=nt+\varepsilon\]
is therefore identical with that expressed by
\[r=a_{1}+2m'ga_{1}+\frac{1}{2}m'a_{1}C_{0}\text{ and }l=n_{1}t+\varepsilon-3m'gn_{1}t\]
where \(g\) is an arbitrary number whose choice determines \NFolio{MB4}{280}the value of \(a_{1}\). If we set it \(=-\frac{1}{4}C_{0}\), we have
\[r=a_{1}\text{ and }l=n_{1}t+\varepsilon+\frac{3}{4}m'C_{0}n_{1}t\]
and the last term of \(l\) can be taken as the secular change of \(\varepsilon\).

\SecKey{1-s170}§ 170. As we have already noted, the rates at which the elements \(e\), \(\omega\), \(J\) and \(\Theta\) change may be taken as constant, at least for a long time. But the expressions for these rates contain the changing elements themselves as well as the elements of the disturbing planet \(m'\), and these latter elements also undergo secular changes through the action of \(m\) on \(m'\). The rates will therefore take on different values as time goes on. This combined effect is easiest to see in the elements \(J\) and \(\Theta\).

If, as in \Go{en-1-s168}{§ 168}, \(P\) and \(P'\) (\Go{en-fig-MB4_280.44}{Fig. 44}) are the north poles of the orbits of \(m\) and \(m'\), then by \Go{en-1-s167}{§ 167} the inclination \(PP'=\iota\) is constant, and the nodes of the orbit of \(m\) move backward along that of \(m'\) at the constant rate \(\frac{1}{4}m'na^{2}a'\mathrm{B}_{1}\), which we will call \(C\). Thus if \(Q\) is the position of \(P\) at the end of the next element of time \(dt\), then \(PQ\) is normal to \(PP'\) and the angle is
\[PP'Q=Cdt\]
If the position of the orbital plane of \(m'\), and with it \(P'\), were to remain unchanged, \(P\) would trace a circle backward at angular velocity \(C\), with \(P'\) as its center. But because of the perturbation that \(m'\) undergoes through the action of \(m\), \(P'\) likewise moves backward around \(P\) with an angular velocity \(C'\). This is found from \(C\) by interchanging the elements of \(m\) and \(m'\) and is therefore equal to \(\frac{1}{4}mn'a'^{2}a\mathrm{B}_{1}\). For \(\mathrm{B}_{1}\), the coefficient of a term in the expansion of the function \(U^{-\frac{3}{2}}\) in cosines of multiples of \(u\) (\Go{en-1-s157}{§ 157}), must depend on \(a\) and \(a'\) in the same way, just as \(U\) itself does. During the next interval \(dt\), \(P'\) thus moves normal to \(PP'\) by a segment \(P'Q'\), so that the angle is
\[P'PQ'=C'dt\]

\Figs{\OneFig{MB4_280.44}{44}}
\NFolio{MB4}{281}We can therefore think of the two poles as moving from their initial positions \(P\), \(P'\) to the subsequent positions \(Q\), \(Q'\) by a rotation of the line \(PP'\) about its intersection \(N\) with \(QQ'\). Since \(Q\) and \(Q'\) lie on opposite sides of \(PP'\), \(N\) falls between \(P\) and \(P'\) in such a way that
\[PN:NP'=PQ:P'Q'=C:C'=m'na:mn'a'=m'\sqrt{a'}:m\sqrt{a}\]
for, if we neglect the masses of the planets relative to that of the Sun, \(n^{2}a^{3}=n'^{2}a'^{3}\) (\Go{en-1-s65}{§ 65}) and hence
\[na:n'a'=\sqrt{a'}:\sqrt{a}\]
The angle of rotation, meanwhile, is
\[PNQ=PP'Q+P'QQ'=(C+C')dt.\]

We can now repeat the same reasoning for each succeeding \(dt\), and so arrive at the remarkable result

\emph{that the poles of the orbits of \(m\) and \(m'\) trace circles backward, with equal angular velocities \(=C+C'\), about a fixed point \(N\). They lie on opposite sides of that point at distances in the ratio of \(C\) to \(C'\), that is, inversely as the products of the masses and the square roots of the major axes},

\noindent or in other words,

\emph{that the common line of nodes of the two orbits rotates backward at angular velocity \(C+C'\) in a fixed plane (whose pole is \(N\)). The two orbits make constant angles with this plane on opposite sides of it, in the ratio of \(C\) to \(C'\).}

\SecKey{1-s171}§ 171. \Sp{Additions}. \emph{a}) Let \(E\), as in \Go{en-1-s168}{§ 168}, be a fixed point on the celestial sphere at a small distance from \(P\) and \(P'\), to which the motions of \(P\) and \(P'\) are referred, and let
\[EP=J,\quad EP'=J'.\]
By a well-known theorem of geometry we have
\[NP'\cdot EP^{2}+PN\cdot EP'^{2}=PP'\cdot EN^{2}+PP'\cdot PN\cdot NP'.\]

Since the circular motions of \(P\) and \(P'\) about the fixed point \(N\) leave only constant quantities on the right-hand side of this equation, the left-hand side must also be constant. Now the constant segments \(NP'\) and \(PN\) are in the ratio
\[C':C=m\sqrt{a}:m'\sqrt{a'}\]
\NFolio{MB4}{282}so we find the following remarkable relation between the inclinations \(J\) and \(J'\):
\[m\sqrt{a}\cdot J^{2}+m'\sqrt{a'}\cdot J'^{2}=\text{ a constant quantity.}\]

\emph{The inclinations \(J\) and \(J'\) therefore cannot grow beyond certain limits, and when one decreases the other must increase}. Both conclusions, however, already follow from the circular motions of \(P\) and \(P'\).

\emph{b}) \emph{The fixed plane with pole \(N\) is the invariable plane of the system of the three bodies \(M\) (the Sun), \(m\) and \(m'\).} For let \(F\), \(F'\) and \(f\) be the areal velocities of the radii \(Mm\), \(Mm'\) and \(mm'\) when one body in each pair belonging to a radius is taken to be at rest and their relative motion is left unchanged. Then the position of the invariable plane is found by composing the areas \(M\cdot m\cdot F\), \(M\cdot m'\cdot F'\) and \(m\cdot m'\cdot f\) (\Go{en-1-s90}{§ 90}), or by composing the two areas \(m\cdot F\) and \(m'\cdot F'\) alone, since only their relative proportions matter here and the third is almost negligible beside the first two. Thus the axis of the invariable plane is found by composing two line segments perpendicular to the areas \(F\) and \(F'\) and in the ratio of \(m\cdot F\) to \(m'\cdot F'\) (\Go{en-1-s87}{§ 87}).

Now \(P\) and \(P'\) are evidently the poles of the areas \(F\) and \(F'\). So if \(Z\) is the center of the celestial sphere, the two line segments to be composed have the directions \(ZP\) and \(ZP'\). Hence the axis of the invariable plane drawn through \(Z\) must lie in the same plane as \(ZP\) and \(ZP'\). The sines of the angles the axis makes with \(ZP\) and \(ZP'\), or even the angles themselves, since \(PP'\) is small, must be in the ratio of \(m'\cdot F'\) to \(m\cdot F\), just as in the composition of two forces. But
\[F=\frac{1}{2}na^{2},\quad F'=\frac{1}{2}n'a'^{2}\]
(\Go{en-1-s127}{§ 127}, \emph{b}), and hence
\[\begin{gathered}m'F':mF=m'n'a'^{2}:mna^{2}=m'\sqrt{a'}:m\sqrt{a} \\ =C:C'=PN:NP'.\end{gathered}\]
Thus \(N\) itself is the pole of the invariable plane.

\SecKey{1-s172}§ 172. The result found geometrically in \Go{en-1-s170}{§ 170} can also be found by analysis without difficulty. For the motion of the pole \(P\) or \((p, q)\), we have equations (\emph{c}) in \Go{en-1-s168}{§ 168}, or, writing \(-Cdt\) in place of \(d\vartheta\), \NFolio{MB4}{283}\[\EqKey{en-eq-1122-alpha}dp=-(q'-q)Cdt,\quad dq=(p'-p)Cdt \tag{\(\alpha\)}\]
and likewise for the motion of the pole \(P'\) or \((p', q')\), if we interchange in \Go{en-eq-1122-alpha}{(\(\alpha\))} the quantities relating to \(m\) and \(m'\),
\[\EqKey{en-eq-1122-beta}dp'=(q'-q)C'dt,\quad dq'=-(p'-p)C'dt. \tag{\(\beta\)}\]

From these four equations it follows that
\[C'dp+Cdp'=0,\quad C'dq+Cdq'=0.\]
So if we set
\[\EqKey{en-eq-1123-gamma}C'p+Cp'=(C+C')p_{1},\quad C'q+Cq'=(C+C')q_{1} \tag{\(\gamma\)}\]
then \(dp_{1}\) and \(dq_{1}\) are zero, and thus \(p_{1}\) and \(q_{1}\) are constant.

It also follows from \Go{en-eq-1122-alpha}{(\(\alpha\))} and \Go{en-eq-1122-beta}{(\(\beta\))} that
\[\EqKey{en-eq-1124-delta}\begin{aligned}dp'-dp&=(q'-q)(C+C')dt, \\ dq'-dq&=-(p'-p)(C+C')dt,\end{aligned} \tag{\(\delta\)}\]
and hence
\[\begin{aligned}&(p'-p)d(p'-p)+(q'-q)d(q'-q)= \\ &=\frac{1}{2}d[(p'-p)^{2}+(q'-q)^{2}]=\frac{1}{2}d\cdot PP'^{2}=0.\end{aligned}\]

Thus \(PP'\), or \(\iota\), remains constant, so if we set
\[\EqKey{en-eq-1125-varepsilon}p'-p=\iota\cos\varphi,\quad \text{hence}\quad q'-q=\iota\sin\varphi \tag{\(\varepsilon\)}\]
we have
\[dp'-dp=-\iota\sin\varphi d\varphi,\quad dq'-dq=\iota\cos\varphi d\varphi.\]

With this, either of the two equations \Go{en-eq-1124-delta}{(\(\delta\))} becomes
\[d\varphi=-(C+C')dt\]
so we can set
\[\EqKey{en-eq-1126-deltaP}\varphi=-(C+C')t+D \tag{\(\delta'\)}\]
where \(D\) denotes a constant angle.

But \Go{en-eq-1125-varepsilon}{(\(\varepsilon\))} together with \Go{en-eq-1123-gamma}{(\(\gamma\))} gives
\[\EqKey{en-eq-1127-zeta}\begin{aligned}p&=p_{1}-\frac{C}{C+C'}\iota\cos\varphi,&\quad p'&=p_{1}+\frac{C'}{C+C'}\iota\cos\varphi, \\ q&=q_{1}-\frac{C}{C+C'}\iota\sin\varphi,&\quad q'&=q_{1}+\frac{C'}{C+C'}\iota\sin\varphi,\end{aligned} \tag{\(\zeta\)}\]
where the value of \(\varphi\) from \Go{en-eq-1126-deltaP}{(\(\delta'\))} still has to be substituted.

In agreement with \Go{en-1-s170}{§ 170}, the poles \((p, q)\) and \((p', q')\), or \(P\) and \(P'\), therefore describe circles about the fixed pole \((p_{1}, q_{1})\), or \(N\), which always lies between them. The circles have radii \NFolio{MB4}{284}\(\frac{C}{C+C'}\iota\) and \(\frac{C'}{C+C'}\iota\), and the common constant angular velocity is \(-(C+C')\). We also see how the latter formulas determine the positions of \(P\) and \(P'\) at any time \(t\) from the six constants \(C\), \(C'\), \(p_{1}\), \(q_{1}\), \(\iota\) and \(D\). The last four can always be found easily from the positions that \(P\) and \(P'\) occupy at the epoch.

\SecKey{1-s173}§ 173. To show how the formulas just found can be used, let us try to calculate from them the secular motions of the poles of the orbits of Jupiter and Saturn. These two planets are by far the most massive in our system. The perturbations they undergo from the other planets are therefore slight compared with those they exert on each other, and we will find their motions with fair accuracy by taking only their mutual perturbations into account.

If the unprimed letters refer to Jupiter and the primed ones to Saturn, then
\[m=\frac{1}{1053\cdot9},\quad m'=\frac{1}{3500\cdot2}.\]
Further, according to the \emph{Mécan. cél.}, vol. III, p. 82,
\[\begin{gathered}(a'^{2}-2aa'\cos u+a^{2})^{-\frac{3}{2}}= \\ =\frac{1}{a'^{3}}(2\cdot179193+3\cdot185493\cos u+2\cdot082131\cos 2u+\ldots),\end{gathered}\]
so, taking \(a'\) as the unit of length,
\[\frac{1}{2}\mathrm{B}_{0}=2\cdot179193,\quad \mathrm{B}_{1}=3\cdot185493,\quad \mathrm{B}_{2}=2\cdot082131.\]
Then, in the place cited, on p. 81 we have
\[\frac{a}{a'}=a=0\cdot54531725\]
and on p. 64 the annual motions in decimal seconds:
\[n=337210''78,\quad n'=135792''34.\]

With this we find
\[\begin{gathered}C=\frac{1}{4}m'na^{2}\mathrm{B}_{1}=22''816,\quad C'=\frac{1}{4}mn'a\mathrm{B}_{1}=55''955, \\ C+C'=78\cdot771\text{ dec. sec. }=25\cdot522\text{ sexag. sec.},\end{gathered}\]
and thus the period of revolution of the poles \(P\) and \(P'\) about \(N\), or the period of revolution \NFolio{MB4}{285}of the common line of nodes of the two orbits in the invariable plane,
\[=\frac{400\cdot 100\cdot 100}{78\cdot771}=50780\text{ years.}\]

Now on January 1, 1800, the inclinations of the two orbits to the ecliptic in sexagesimal measure were
\[J=1^{\circ}\,18'\,51''6,\quad J'=2^{\circ}\,29'\,35''9\]
and the longitudes of their ascending nodes in the ecliptic were
\[\Theta=98^{\circ}\,25'\,45'',\quad \Theta'=111^{\circ}\,56'\,7''.\]

This gives the rectangular coordinates of \(P\) and \(P'\) for that instant, taken as the epoch, if we take the pole of the ecliptic and the vernal equinoctial point at the epoch as the points \(E\) and \(O\) (\Go{en-1-s168}{§ 168}):
\[\begin{aligned}p=J\sin\Theta&=4680''5,&\quad q=-J\cos\Theta&=693''6, \\ p'&=8326\cdot1,&\quad q'&=3353\cdot1,\end{aligned}\]
Then by \Go{en-eq-1125-varepsilon}{(\(\varepsilon\))} we have for the epoch, when \(\varphi=D\),
\[\begin{aligned}\iota\cos D&=p'-p=3645''6, \\ \iota\sin D&=q'-q=2659\cdot5,\end{aligned}\]
which gives the constants
\[D=36^{\circ}\,6'\,40''\]
and
\[\iota=4512''6=1^{\circ}\,15'\,12''6.\]

From this we also find the radii
\[\begin{aligned}NP&=\frac{C}{C+C'}\cdot\iota=1307''0=21'\,47''0, \\ NP'&=\frac{C'}{C+C'}\cdot\iota=3205\cdot5=53\,25\cdot5,\end{aligned}\]
and by \Go{en-eq-1127-zeta}{(\(\zeta\))} the coordinates of \(N\):
\[\begin{aligned}p_{1}&=p+NP\cdot \cos D=5736''4, \\ q_{1}&=q+NP\cdot \sin D=1463\cdot9.\end{aligned}\]

By \Go{en-eq-1127-zeta}{(\(\zeta\))} the coordinates of \(P\) and \(P'\) after \(t\) years have elapsed since 1800 are then
\[\begin{aligned}p&=5736''4-1307''0\cos\varphi, \\ q&=1463\cdot9-1307\cdot0\sin\varphi, \\ p'&=5736\cdot4+3205\cdot5\cos\varphi, \\ q'&=1463\cdot9+3205\cdot5\sin\varphi,\end{aligned}\]
\NFolio{MB4}{286}where
\[\varphi=36^{\circ}\,6'\,40''-25''522t.\]

\Sp{Additions}. \emph{a}) If \(J_{1}\) and \(\Theta_{1}\) denote the inclination and the longitude of the node, with respect to the ecliptic, of the plane whose pole is \(N\), that is, the invariable plane of the system of the Sun, Jupiter and Saturn, we have
\[J_{1}\sin\Theta_{1}=p_{1},\quad J_{1}\cos\Theta_{1}=-q_{1}\]
From this, with the values of \(p_{1}\) and \(q_{1}\) above, we find
\[J_{1}=EN=1^{\circ}\,38'\,40''2\text{ and }\Theta_{1}=104^{\circ}\,18'\,58''\]
values which, because of the preponderant masses of Jupiter and Saturn, differ little from those given in \Go{en-1-s89}{§ 89} for the invariable plane of all the bodies of our solar system.

\emph{b}) The greatest and least inclinations to the ecliptic are
\[\begin{aligned}\text{for Jupiter: }EN\pm NP&=2^{\circ}\,0'\,27''&\text{ and }&1^{\circ}\,16'\,53'', \\ \text{for Saturn: }EN\pm NP'&=2\,32\,6&\text{ and }&0\,45\,15.\end{aligned}\]

When the inclination of one orbit is greatest, that of the other is least. The line \(PP'\), when extended, then passes through \(E\), and the nodes of the two orbits coincide.

\SecKey{1-s174}§ 174. We will now apply an analysis like that in \Go{en-1-s172}{§ 172} to the secular changes in the eccentricities and perihelia of \(m\) and \(m'\), or in the quantities \(f\), \(g\), \(f'\), \(g'\) that they determine.

In \Go{en-1-s164}{§ 164}, \Go{en-eq-1085-3}{(3)}, we found
\[2f_{1}=-m'Dg-m'Eg',\quad 2g_{1}=m'Df+m'Ef'\]
that is (\Go{en-1-s165}{§ 165}),
\[\begin{aligned}df&=-\frac{1}{4}m'a^{2}a'n(\mathrm{B}_{1}g-\mathrm{B}_{2}g')dt, \\ dg&=\frac{1}{4}m'a^{2}a'n(\mathrm{B}_{1}f-\mathrm{B}_{2}f')dt;\end{aligned}\]
and likewise, since \(\mathrm{B}_{2}\) as well as \(\mathrm{B}_{1}\) is a symmetric function of \(a\) and \(a'\), the secular changes in \(f'\) and \(g'\) produced by \(m\) are
\[\begin{aligned}df'&=-\frac{1}{4}ma'^{2}an'(\mathrm{B}_{1}g'-\mathrm{B}_{2}g)dt, \\ dg'&=\frac{1}{4}ma'^{2}an'(\mathrm{B}_{1}f'-\mathrm{B}_{2}f)dt;\end{aligned}\]
or, if for brevity we set the constants \NFolio{MB4}{287}\[\begin{aligned}\frac{1}{4}m'a^{2}a'n\mathrm{B}_{1}&=Gbh,&\quad \frac{1}{4}m'a^{2}a'n\mathrm{B}_{2}&=Gh, \\ \frac{1}{4}ma'^{2}an'\mathrm{B}_{1}&=Gb,&\quad \frac{1}{4}ma'^{2}an'\mathrm{B}_{2}&=G,\end{aligned}\]
so that
\[\EqKey{en-eq-1140-alpha}b=\frac{\mathrm{B}_{1}}{\mathrm{B}_{2}}\text{ and }h=\frac{m'an}{ma'n'}=\frac{m'\sqrt{a'}}{m\sqrt{a}} \tag{\(\alpha\)}\]
we have
\[\begin{aligned}df&=-Gh(bg-g')dt,&\quad df'&=-G(bg'-g)dt, \\ dg&=Gh(bf-f')dt,&\quad dg'&=G(bf'-f)dt.\end{aligned}\]

It follows that
\[\begin{aligned}df+idf'&=-Gg(bh-i)dt+Gg'(h-bi)dt, \\ dg+idg'&=Gf(bh-i)dt-Gf'(h-bi)dt.\end{aligned}\]
Now set
\[\EqKey{en-eq-1141-beta}G(bh-i)=H\text{ and }G(h-bi)=-Hi \tag{\(\beta\)}\]
These two equations determine the quantity \(i\), left undetermined before, and also \(H\). We thus get
\[\EqKey{en-eq-1141-gamma}\begin{aligned}df+idf'&=-H(g+ig')dt, \\ dg+idg'&=H(f+if')dt,\end{aligned} \tag{\(\gamma\)}\]
two equations that will give the solution of the problem in much the same way as the equations \Go{en-eq-1124-delta}{(\(\delta\))} of similar form in \Go{en-1-s172}{§ 172}.

But eliminating \(H\) from \Go{en-eq-1141-beta}{(\(\beta\))} gives
\[\EqKey{en-eq-1142-delta}i^{2}+b(1-h)i-h=0. \tag{\(\delta\)}\]

By this equation \(i\) has \Sp{two} values determined by the constants \(b\) and \(h\). Call them \(i_{1}\) and \(i_{2}\), and let the corresponding values of \(H\) be
\[H_{1}=G(bh-i_{1})\text{ and }H_{2}=G(bh-i_{2}).\]
Now introduce the first of these two values of \(i\) into equations \Go{en-eq-1141-gamma}{(\(\gamma\))} and set
\[f+i_{1}f'=x,\quad g+i_{1}g'=y\]
to get
\[\EqKey{en-eq-1143-varepsilon}dx=-H_{1}ydt,\quad dy=H_{1}xdt \tag{\(\varepsilon\)}\]
and therefore
\[xdx+ydy=\frac{1}{2}d(x^{2}+y^{2})=0.\]
Thus \(x^{2}+y^{2}\) is a constant. Set it equal to \(l_{1}^{2}\) and accordingly put \NFolio{MB4}{288}\[x=l_{1}\cos\psi_{1},\quad y=l_{1}\sin\psi_{1}\]
from which it follows that
\[dx=-yd\psi_{1},\quad dy=xd\psi_{1}\]
Substitution in either of equations \Go{en-eq-1143-varepsilon}{(\(\varepsilon\))} gives
\[d\psi_{1}=H_{1}dt\text{ and hence }\psi_{1}=H_{1}t+L_{1}\]
where \(L_{1}\) denotes the value of \(\psi_{1}\) at \(t=0\). Hence
\[\begin{aligned}f+i_{1}f'&=x=l_{1}\cos\psi_{1}=l_{1}\cos(H_{1}t+L_{1}), \\ g+i_{1}g'&=y=l_{1}\sin\psi_{1}=l_{1}\sin(H_{1}t+L_{1}).\end{aligned} \tag{\(\zeta_{1}\)}\]

In the same way, using the second value of \(i\) given by \Go{en-eq-1142-delta}{(\(\delta\))}, we find from \Go{en-eq-1141-gamma}{(\(\gamma\))} that
\[\begin{aligned}f+i_{2}f'&=l_{2}\cos(H_{2}t+L_{2}), \\ g+i_{2}g'&=l_{2}\sin(H_{2}t+L_{2}),\end{aligned} \tag{\(\zeta_{2}\)}\]
where \(l_{2}\) and \(L_{2}\), just like \(l_{1}\) and \(L_{1}\), are constants to be determined from the values of \(f\), \(f'\), \(g\), \(g'\) at a given time. For if we denote these values at \(t=0\) by \(f_{0}\), \(f_{0}'\), etc., we have
\[\EqKey{en-eq-1144-eta}\begin{aligned}f_{0}+i_{1}f_{0}'&=l_{1}\cos L_{1},&\quad f_{0}+i_{2}f_{0}'&=l_{2}\cos L_{2}, \\ g_{0}+i_{1}g_{0}'&=l_{1}\sin L_{1},&\quad g_{0}+i_{2}g_{0}'&=l_{2}\sin L_{2},\end{aligned} \tag{\(\eta\)}\]
from which \(l_{1}\), \(\ldots\) \(L_{2}\) can be found in the usual way. The values of \(f\), \(\ldots\) \(g'\) at time \(t\) are then given by combining (\(\zeta_{1}\)) and (\(\zeta_{2}\)). Thus, if we set
\[H_{1}t+L_{1}=\psi_{1},\quad \text{also}\quad H_{2}t+L_{2}=\psi_{2}\]
and the constants
\[\frac{l_{1}}{i_{2}-i_{1}}=k_{1},\quad \frac{l_{2}}{i_{2}-i_{1}}=k_{2}\]
we have
\[\EqKey{en-eq-1144-vartheta}\begin{aligned}f&=i_{2}k_{1}\cos\psi_{1}-i_{1}k_{2}\cos\psi_{2}, \\ g&=i_{2}k_{1}\sin\psi_{1}-i_{1}k_{2}\sin\psi_{2}, \\ f'&=-k_{1}\cos\psi_{1}+k_{2}\cos\psi_{2}, \\ g'&=-k_{1}\sin\psi_{1}+k_{2}\sin\psi_{2}.\end{aligned} \tag{\(\vartheta\)}\]

\SecKey{1-s175}§ 175. Let us use these formulas to calculate the secular perturbations that Jupiter and Saturn exert on each other's perihelia and eccentricities.

With the values given in \Go{en-1-s173}{§ 173} for \(m\), \(m'\), \(a\), \(a'=1\), \(n\), \(n'\), \(\mathrm{B}_{1}\), \(\mathrm{B}_{2}\), we find \NFolio{MB4}{289}\[b=\frac{\mathrm{B}_{1}}{\mathrm{B}_{2}}=1\cdot52993,\quad h=\frac{m'}{m\sqrt{a}}=0\cdot40776\]
and with them the equation \Go{en-eq-1142-delta}{(\(\delta\))}
\[i^{2}+0\cdot90609i-0\cdot40776=0\]
from which it follows that
\[i_{1}=0\cdot32990,\quad i_{2}=-1\cdot23598\]

Further, in sexagesimal seconds we find
\[\begin{aligned}\log G&=\log\frac{1}{4}man'\mathrm{B}_{2}=1\cdot07371, \\ H_{1}&=Gbh-Gi_{1}=3''483, \\ H_{2}&=Gbh-Gi_{2}=22''038.\end{aligned}\]
Now on January \(1\), \(1800\), we had
\[\begin{aligned}e&=0\cdot048162,&\quad \omega&=11^{\circ}\,7'\,38'', \\ e'&=0\cdot056150,&\quad \omega'&=89\,8\,20,\end{aligned}\]
so that
\[\begin{aligned}f_{0}=e\cos\omega&=0\cdot047257,&\quad g_{0}=e\sin\omega&=0\cdot009295, \\ \log f_{0}'&=6\cdot92627-10,&\quad \log g_{0}'&=8\cdot74930-10,\end{aligned}\]
and hence by \Go{en-eq-1144-eta}{(\(\eta\))}
\[\begin{aligned}l_{1}\cos L_{1}&=0\cdot047535,&\quad l_{2}\cos L_{2}&=0\cdot046214, \\ l_{1}\sin L_{1}&=0\cdot027817,&\quad l_{2}\sin L_{2}&=-0\cdot060097.\end{aligned}\]

From this it follows that
\[\begin{gathered}\begin{aligned}L_{1}&=30^{\circ}\,20'\,10'',&\quad \log l_{1}&=8\cdot74096-10, \\ L_{2}&=307\,33\,34,&\quad \log l_{2}&=8\cdot87973-10,\end{aligned} \\ k_{1}=\frac{l_{1}}{i_{2}-i_{1}}=-0\cdot035172, \\ k_{2}=\frac{l_{2}}{i_{2}-i_{1}}=-0\cdot048414,\end{gathered}\]
and hence finally, by \Go{en-eq-1144-vartheta}{(\(\vartheta\))},
\[\begin{aligned}f&=0\cdot043472\cos\psi_{1}+0\cdot015972\cos\psi_{2}, \\ g&=0\cdot043472\sin\psi_{1}+0\cdot015972\sin\psi_{2}, \\ f'&=0\cdot035172\cos\psi_{1}-0\cdot048414\cos\psi_{2}, \\ g'&=0\cdot035172\sin\psi_{1}-0\cdot048414\sin\psi_{2},\end{aligned}\]
where
\[\begin{aligned}\psi_{1}&=30^{\circ}\,20'\,10''+3''483t, \\ \psi_{2}&=307\,33\,34+22\cdot038t,\end{aligned}\]
\NFolio{MB4}{290}with \(t\) denoting the time elapsed since January 1, 1800, expressed in years.

\Sp{Additions}. \emph{a}) The rectangular coordinates of the center of the ellipse that Jupiter describes about the Sun are
\[ae\cos(\omega+180^{\circ})=-af,\quad ae\sin(\omega+180^{\circ})=-ag\]
and the same coordinates for Saturn are \(-a'f'\), \(-a'g'\). But the expressions for \(f\), \(\ldots\) \(g'\) give
\[\begin{aligned}-af&=p\cos\chi_{1}+q\cos\chi_{2}, \\ -ag&=p\sin\chi_{1}+q\sin\chi_{2}, \\ -a'f'&=p'\cos\chi_{1}-q'\cos\chi_{2}, \\ -a'g'&=p'\sin\chi_{1}-q'\sin\chi_{2},\end{aligned}\]
where, if we again take \(a'\) as the unit of length (\Go{en-1-s173}{§ 173}),
\[\begin{gathered}p=0\cdot545317\times0\cdot043472=0\cdot023706, \\ q=0\cdot545317\times0\cdot015972=0\cdot008710, \\ p'=0\cdot035172,\quad q'=0\cdot048414,\end{gathered}\]
and in addition
\[\begin{aligned}\chi_{1}&=\psi_{1}+180^{\circ}=210^{\circ}\,20'\,10''+3''483t, \\ \chi_{2}&=\psi_{2}+180^{\circ}=127\,33\,34+22\cdot038t.\end{aligned}\]

From the Sun \(S\) (\Go{en-fig-MB4_290.45}{Fig. 45}), then, draw in the plane of the ecliptic, with which the orbital planes of Jupiter and Saturn may for now be taken to coincide, a line \(SQ=q\) making an angle \(=\chi_{2}\) with the axis of abscissas, that is, with the line from \(S\) to the vernal equinox on January 1, 1800. In the direction opposite to \(SQ\) draw a line \(SQ'=q'\). Draw also the lines \(QP=p\) and \(Q'P'=p'\) at an angle \(=\chi_{1}\) to the axis of abscissas. Then \(P\) and \(P'\) are the positions of the centers of the ellipses traced by Jupiter and Saturn at time \(t\). As time goes on, the lines keep their lengths, and \(SQ\) and \(SQ'\) rotate about \(S\), \(QP\) about \(Q\), and \(Q'P'\) about \(Q'\), uniformly and in the same direction as the planets revolve about the Sun. Hence \(Q\) and \(Q'\) always lie on a straight line with \(S\), and \(QP\) \NFolio{MB4}{291}and \(Q'P'\) always remain parallel. The periods of revolution of the line \(Q'SQ\) and of the lines \(QP\) and \(Q'P'\) will be, respectively,
\[\frac{360^{\circ}}{22''038}\text{ and }\frac{360^{\circ}}{3''483},\text{ that is, approximately }58800\text{ and }372000\text{ years}.\]

\Figs{\OneFig{MB4_290.45}{45}}
\emph{b}) The same relation that we found in \Go{en-1-s171}{§ 171}, \emph{a}), between the squares of the inclinations of two planets that perturb each other also holds between the squares of their eccentricities. For formulas \Go{en-eq-1144-vartheta}{(\(\vartheta\))} of \Go{en-1-s174}{§ 174} give
\[\begin{aligned}e^{2}&=f^{2}+g^{2}=i_{2}^{2}k_{1}^{2}+i_{1}^{2}k_{2}^{2}-2i_{1}i_{2}k_{1}k_{2}\cos(\psi_{2}-\psi_{1}), \\ e'^{2}&=f'^{2}+g'^{2}=k_{1}^{2}+k_{2}^{2}-2k_{1}k_{2}\cos(\psi_{2}-\psi_{1}),\end{aligned}\]
and hence
\[e^{2}-i_{1}i_{2}e'^{2}=\text{ a quantity independent of time.}\]
But by equations \Go{en-eq-1142-delta}{(\(\delta\))} and \Go{en-eq-1140-alpha}{(\(\alpha\))} we have
\[-i_{1}i_{2}=h=\frac{m'\sqrt{a'}}{m\sqrt{a}}.\]
Therefore we also have
\[m\sqrt{a}\cdot e^{2}+m'\sqrt{a'}\cdot e'^{2}=\text{ a constant quantity.}\]

\emph{Like the inclinations, then, the eccentricities of the orbits of two planets that perturb each other cannot exceed certain limits, and when one grows the other must decrease.}

\SecKey{1-s176}§ 176. Our observation in \Go{en-1-s163}{§ 163} about periodic perturbations, that the perturbation of a planet by several others equals the sum of the perturbations that each of the others produces on its own, provided that the squares and higher powers of the disturbing masses are neglected, plainly applies to secular inequalities as well.

Thus in \Go{en-1-s165}{§ 165} we found, for the secular rate at which the eccentricity of the orbit of \(m\) changes through the action of \(m'\),
\[de=-\frac{1}{4}m'na^{2}a'\mathrm{B}_{2}e'dt\cdot \sin(\omega-\omega')\]
Here \(\mathrm{B}_{2}\), and hence also \(-\frac{1}{4}aa'\mathrm{B}_{2}\), is a symmetric function of the elements \(a\) and \(a'\), which remain constant. We will now denote this function by \((0,1)\), and the functions formed in the same way from \(a\) and \(a''\), from \(a'\) and \(a''\), etc., by \((0,2)\), \((1,2)\), etc.

\NFolio{MB4}{292}If, then, \(m\) is perturbed not only by \(m'\) but also by the planets \(m''\), etc., with elements at time \(t\ldots a''\), \(e''\), \(\omega''\), etc., we have
\[de=andt\{m'e'(0,1)\sin(\omega-\omega')+m''e''(0,2)\sin(\omega-\omega'')+\ldots\}.\]

Likewise, for perturbations of the same elements of the planets \(m'\), \(m''\), \(\ldots\) by the others in each case, we have
\[\begin{aligned} de'&=a'n'dt\{me(1,0)\sin(\omega'-\omega)+m''e''(1,2)\sin(\omega'-\omega'')+\ldots\}, \\ de''&=a''n''dt\{me(2,0)\sin(\omega''-\omega)+m'e'(2,1)\sin(\omega''-\omega')+\ldots\}, \end{aligned}\]
and so on. From these equations, together with the corresponding ones for \(d\omega\), \(d\omega'\), \(d\omega''\), \(\ldots\), the secular inequalities themselves to which \(e\), \(e'\), \(\ldots\) and \(\omega\), \(\omega'\), \(\ldots\) are subject can be found by tricks like those in \Go{en-1-s174}{§ 174}. But instead of carrying out this rather lengthy calculation here, let us just show how the equations found for \(de\), \(de'\), \(\ldots\) make it possible to extend to the system of \Sp{all} the planets the remarkable relation we found above between the squares of the eccentricities of \Sp{two} planets that perturb each other.

For if we multiply these equations by \(\frac{me}{an}\), \(\frac{m'e'}{a'n'}\), \(\frac{m''e''}{a''n''}\), \(\cdots\), respectively, then add them and note that the function \((0,1)\), by its symmetry, is also \(=(1,0)\), and that likewise
\[(0,2)=(2,0),\quad (1,2)=(2,1)\]
etc., we find
\[\frac{m}{an}ede+\frac{m'}{a'n'}e'de'+\frac{m''}{a''n''}e''de''+\ldots=0\]
or, since
\[a\sqrt{a}\cdot n=a'\sqrt{a'}\cdot n'=a''\sqrt{a''}\cdot n''=\text{etc.}\tag{a}\]
we have
\[m\sqrt{a}\cdot ede+m'\sqrt{a'}\cdot e'de'+\ldots=0.\]

From this, however, it follows that
\[\begin{gathered} m\sqrt{a}\cdot e^{2}+m'\sqrt{a'}\cdot e'^{2}+m''\sqrt{a''}\cdot e''^{2}+\ldots= \\ \text{a constant quantity }C. \end{gathered}\tag{A}\]

Because all the planets revolve about the Sun in the same direction, and hence \(n\), \(n'\), \(n''\), \(\ldots\) all have the same sign, the radicals \(\sqrt{a}\), \(\sqrt{a'}\), \(\ldots\) must be taken with the same sign in equations (\emph{a}) and hence also in (\emph{A}). Let this be the positive sign. The terms on the left-hand side of (\emph{A}) are then \NFolio{MB4}{293}all positive, so none of them can become greater than the constant \(C\) on the right, which is likewise positive. Thus when the eccentricities of some planets grow, those of others must decrease at the same time. Moreover, since the eccentricities of all the planets are now very small, and so is \(C\), at least the eccentricities of Jupiter, Saturn and Uranus will always remain very small, since these are the planets with the greatest masses and the greatest distances, and thus with the largest terms in (\emph{A}). Other investigations have shown that the same holds for the eccentricities of the remaining planets. \emph{Mécan. cél.}, vol. I, p. 305.

\SecKey{1-s177}§ 177. The expression for the secular rate at which the inclination of the orbit of \(m\) changes under the perturbation of \(m'\) (\Go{en-1-s168}{§ 168}),
\[\frac{dJ}{dt}=\frac{1}{4}m'na^{2}a'\mathrm{B}_{1}J'\sin(\Theta-\Theta')\]
closely resembles the one for the eccentricity. So the calculations and conclusions we have just made for the eccentricity also apply to the inclination. The relation found in \Go{en-1-s171}{§ 171}, \emph{a}), between the squares of the inclinations of two planetary orbits to a fixed plane can therefore also be extended to the system of all the planets, and we will have
\[\begin{gathered} m\sqrt{a}\cdot J^{2}+m'\sqrt{a'}\cdot J'^{2}+m''\sqrt{a''}\cdot J''^{2}+\ldots= \\ \text{a constant quantity }C' \end{gathered}\tag{B}\]
The inclinations, then, will always remain very small, as they are now.

The striking point here is that the fixed plane to which the inclinations in (\emph{B}) are referred can be chosen arbitrarily, provided only that it makes very small angles with one orbit and therefore with the others too. Formula (\emph{B}) will therefore express another remarkable relation as well. To find it, denote the north poles of the orbits of \(m\), \(m'\), \(m''\), \(\ldots\) by \(P\), \(P'\), \(P''\), \(\ldots\), as in \Go{en-1-s168}{§ 168}, and denote the north pole of the fixed plane by \(E\). For brevity set also
\[m\sqrt{a}=c,\quad m'\sqrt{a'}=c',\quad \text{etc.}\]
so that formula (\emph{B}) becomes
\[c\cdot EP^{2}+c'\cdot EP'^{2}+c''\cdot EP''^{2}+\ldots=C'.\]

Now let \(A\) be any point in the small portion of the spherical surface \NFolio{MB4}{294}that contains the points \(E\), \(P\), \(P'\), \(\ldots\) and that we may take here as plane. Relative to a rectangular system of axes in this plane with origin \(A\), let the coordinates of \(E\), \(P\), \(P'\), \(\ldots\) be \(f\), \(g\); \(x\), \(y\); \(x'\), \(y'\); \(\ldots\), respectively. Then
\[\begin{aligned} EP^{2}&=(x-f)^{2}+(y-g)^{2}, \\ EP'^{2}&=(x'-f)^{2}+(y'-g)^{2},\quad \text{etc.} \end{aligned}\]
and hence
\[\begin{aligned} &c[(x-f)^{2}+(y-g)^{2}]+c'[(x'-f)^{2}+(y'-g)^{2}]+\ldots \\ &=c(x^{2}+y^{2})+c'(x'^{2}+y'^{2})+\ldots+(c+c'+\ldots)(f^{2}+g^{2}) \\ &\quad -2f(cx+c'x'+\ldots)-2g(cy+c'y'+\ldots)=C' \end{aligned}\tag{b}\]
that is, equal to a quantity that stays constant for all time, whatever values may be assigned to the constants \(f\) and \(g\).

The necessary and sufficient condition for this is that each of the three sums
\[\begin{gathered} c(x^{2}+y^{2})+c'(x'^{2}+y'^{2})+\ldots, \\ cx+c'x'+\ldots,\quad cy+c'y'+\ldots \end{gathered}\]
be constant on its own. Now (\Go{en-1-s75}{§ 75})
\[\frac{cx+c'x'+\ldots}{c+c'+\ldots}\text{ and }\frac{cy+c'y'+\ldots}{c+c'+\ldots}\]
are the coordinates of the center of gravity of the points \(P\), \(P'\), \(\ldots\) when these points are assigned the masses \(c\), \(c'\), \(\ldots\). This center of gravity, and hence the plane of which it is the pole, must therefore remain at rest throughout all the motions of the poles \(P\), \(P'\), \(\ldots\).

Thus formula (\emph{B}) for the inclinations also contains the proof that there is a plane whose position does not change, specifically the very plane that in \Go{en-1-s89}{§ 89} is singled out as the \Sp{unchanging} or \Sp{invariable plane}. For if \(Z\) is the center of the celestial sphere, the axis of this plane is found by composing line segments with directions \(ZP\), \(ZP'\), \(\ldots\) and lengths in the ratios of \(m\sqrt{a}\), \(m'\sqrt{a'}\), \(\ldots\), that is, of \(c\), \(c'\), \(\ldots\), and hence by composing the line segments \(c\cdot ZP\), \(c'\cdot ZP'\), \(\ldots\) (\Go{en-1-s171}{§ 171}, \emph{b}). But by \Go{en-1-s74}{§ 74}, 2), if \(S\) is the center of gravity of the \(n\) points of equal weight \(P\), \(P'\), \(\ldots\), we have
\[ZP+ZP'+\ldots\equiv n\cdot ZS\]
\NFolio{MB4}{295}wherever \(Z\) may lie. And so when \(c\) points of equal weight are brought together at \(P\), \(c'\) of the same weight at \(P'\), etc., that is, when the masses at \(P\), \(P'\), \(\ldots\) are in the ratios of \(c\), \(c'\), \(\ldots\), and \(S\) again denotes the center of gravity, we likewise have
\[c\cdot ZP+c'\cdot ZP'+\ldots\equiv(c+c'+\ldots)ZS.\]

Thus the line composed of \(c\cdot ZP\), \(c'\cdot ZP'\), \(\ldots\), which is the axis of the invariable plane when \(Z\) is again taken as the center of the sphere, has direction \(ZS\) and hence has the center of gravity \(S\) of the masses \(c\), \(c'\), \(\ldots\) as its pole, as we set out to prove.

\Sp{Addition}. If we choose \(S\) as the origin of coordinates, then
\[cx+c'x'+\ldots=0\text{ and }cy+c'y'+\ldots=0\]
and equation (\emph{b}) reduces to
\[c\cdot EP^{2}+c'\cdot EP'^{2}+\ldots=c\cdot SP^{2}+c'\cdot SP'^{2}+\ldots+(c+c'+\ldots)SE^{2}\]
a relation already noted in \Go{en-1-s91}{§ 91}, \emph{c}), between the squares of the distances of the masses \(c\), \(c'\), \(\ldots\) from their center of gravity \(S\) and from another arbitrary point \(E\). We can also see from it that the constant \(C'=c\cdot EP^{2}+\ldots\) is least if we make \(E\) coincide with \(S\), that is, if we refer the inclinations of the orbits to the invariable plane itself.

\ShortRule
\Head{\HeadMark{1-h1169}{Fourth Chapter. On the Stability of the Planetary System}Fourth Chapter.\NL On the Stability of the Planetary System.}
\SecKey{1-s178}§ 178. In the previous chapter we reached results of the highest importance for the endurance of the planetary system:

\emph{that, \Sp{first}, the mean distances of the planets from the Sun, and hence also their periods of revolution, remain unchanged for all time; that, \Sp{second}, the eccentricities of their orbits always remain small fractions, and thus the orbits themselves always remain nearly circular; and that, \Sp{third}, there is a plane of invariable position with which the orbits always make only small angles.}

\NFolio{MB4}{296}So although the lines of apsides and the lines of nodes with that plane can change their positions considerably, and even turn through whole circles, the system as a whole will never depart appreciably from a certain mean state and will fluctuate only slightly about it.

The most important of these three grounds for the lasting stability of the system is undoubtedly the first, the constancy of the mean distances. Above (\Go{en-1-s169}{§ 169}), to be sure, we established this constancy only by indirect reasoning and considered only the first powers of the disturbing masses, eccentricities and inclinations. But \Sp{Laplace}, the discoverer of this important truth, showed already when he first made it known in 1773 that it still holds when the second and third powers of the eccentricities and inclinations are taken into account. A few years later (1776), \Sp{Lagrange} proved that no secular perturbations appear in the mean distances even if all higher powers of the eccentricities and inclinations are taken into account, provided only the first power of the masses is included. Finally \Sp{Poisson} (1808) showed that the same holds even when the squares of the masses are taken into account.

The eccentricities and inclinations always remain small chiefly because all the planets revolve about the Sun in the same direction. With this arrangement all the terms on the left-hand side of equations (\emph{A}) and (\emph{B}) (\Go{en-1-s176}{§§ 176} and \Go{en-1-s177}{177}) have the same sign. But consider only the perturbations that two planets exert on each other's eccentricities \(e\) and \(e'\). If the motion of one planet were opposite to that of the other, the two terms on the left-hand side of the equation
\[m\sqrt{a}\cdot e^{2}+m'\sqrt{a'}\cdot e'^{2}=\text{a constant quantity}\]
would have opposite signs, and \(e\) and \(e'\) would decrease together and grow together. Under conditions that are easy to state there might even be unlimited growth. For when the two motions are in opposite directions, the value of the ratio
\[m'\sqrt{a'}:m\sqrt{a}=h\]
in \Go{en-1-s174}{§ 174} becomes negative, and the roots \(i_{1}\) and \(i_{2}\) of equation \Go{en-eq-1142-delta}{(\(\delta\))},
\[=-\frac{1}{2}b(1-h)\pm\sqrt{[h+\frac{1}{4}b^{2}(1-h)^{2}]}\]
\NFolio{MB4}{297}can then even become imaginary. But for such values of \(i_{1}\) and \(i_{2}\), the quantities \(f\), \(g\), \(f'\), \(g'\), and hence the eccentricities \(\sqrt{(f^{2}+g^{2})}\) and \(\sqrt{(f'^{2}+g'^{2})}\) as well, are expressed no longer by trigonometric functions of time but by exponential ones such as \(A\cdot \alpha^{t}\), and so they can go on increasing without limit.

\SecKey{1-s179}§ 179. We must still mention a circumstance that at first sight seems quite accidental, which contributes in particular to keeping the system from ever departing appreciably from a mean state, and especially to keeping the periodic perturbations from ever growing too large. It is the arrangement by which the planets' periods of revolution, and hence their mean motions, stand to one another in incommensurable ratios, none of which fails even to come very close to a simple commensurable ratio.

To explain this as far as we can here, let us return to the perturbations of longitude and radius vector found in \Go{en-1-s158}{§ 158}, which are independent of the eccentricities. For both kinds of perturbation the coefficient of the general term has the divisor
\[i^{2}k^{2}-1=[(i+1)n-in'][(i-1)n-in']:n^{2}\]
since \(k=(n-n'):n\). Now all integers are to be substituted in turn for \(i\). Thus if the ratio of the mean motions \(n:n'\) were very nearly equal to one of the ratios \(i:i+1\) or \(i:i-1\), that is, \(1:2\), \(2:3\), \(3:4\), etc., or \(2:1\), \(3:2\), \(4:3\), etc., the corresponding coefficient would become very large and produce a very considerable perturbation.

It is likewise clear that among the perturbations depending on the first powers of the eccentricities and the inclination, whose general coefficient (\Go{en-1-s161}{§§ 161}, \Go{en-1-s162}{162}) has the quantity
\[(ik+1)^{2}-1=i(n-n')[(i+2)n-in']:n^{2}\]
as its divisor, there must be considerable ones if the ratio \(n:n'\) differs little from \(i:i+2\), and thus from one of the ratios \(\ldots\) \(5:3\), \(4:2\), \(3:1\), \(1:3\), \(2:4\), \(3:5\), \(\ldots\). But the ratios of the mean motions found in nature differ far too much from these for us to have any reason to fear even a moderately considerable perturbation from this source.

\SecKey{1-s180}§ 180. Of all the ratios between the mean motions of the planets, the one that comes closest to a simple rational ratio \NFolio{MB4}{298}is that between the motions of Jupiter and Saturn, and thus, remarkably, between the motions of the two largest planets in our system. For if \(U\) and \(U'\) are their periods of revolution and \(n\) and \(n'\) their mean motions, then
\[U=11\cdot 86197\text{ and }U'=29\cdot 45714\text{ Julian years}\]
from which it follows that
\[\frac{U}{U'}=\frac{n'}{n}\text{ extremely nearly }=\frac{60}{149},\text{ and already very nearly }=\frac{2}{5}\]
so that five times Saturn's motion differs from twice Jupiter's by only a small fraction of either motion itself. Indeed, using the almost exactly correct ratio \(60:149\) gives
\[\frac{5U}{2U'}=\frac{5n'}{2n}=\frac{150}{149}\text{ and }5n'-2n=\frac{1}{74\cdot 5}n=\frac{1}{30}n'.\]

And indeed, if we carry the expansion of the mutual periodic perturbations of Jupiter and Saturn as far as the third power of the eccentricities inclusive, we find terms whose coefficients have the square of \(5n'-2n\) as their divisor. Despite the high power of the eccentricities, the terms thus turn out to be very large, larger than any other periodic perturbation in the entire planetary system.\Fn{The greatest periodic perturbation in longitude is experienced (\emph{Méc. cél.}, vol. III, pp. 95--146) by
\[\begin{array}{lccr} \text{Mercury through Venus;} & \text{it} & \text{amounts to} & 8''5, \\ \text{Venus through Earth;} & \text{-} & \text{-} & 11\cdot 4, \\ \text{Earth through Jupiter;} & \text{-} & \text{-} & 6\cdot 8, \\ \text{Mars through Jupiter;} & \text{-} & \text{-} & 25\cdot 0, \\ \text{Uranus through Saturn;} & \text{-} & \text{-} & 149\cdot 7. \end{array}\]
\NPar The perturbations of Jupiter and Saturn that come next in magnitude after those given in the text are
\[\begin{array}{lrr} \text{for Jupiter by Saturn:} & 3' & 29''0, \\ \text{for Saturn by Jupiter:} & 11 & 9\cdot 4. \end{array}\]
}

According to \Sp{Bouvard's} astronomical tables (Paris, 1821), these two so-called \Sp{great equations} of Jupiter and Saturn are calculated as follows. First take as the epoch the mean midnight at Paris with which January 1, 1800, begins. The mean longitudes \(\lambda\) and \(\lambda'\) of Jupiter and Saturn, always reckoned from the mean vernal equinoctial point at the epoch, are \NFolio{MB4}{299}\[\begin{aligned} \lambda&=81^{\circ}\,52'\,19''3+30^{\circ}\,20'\,56''718\cdot t, \\ \lambda'&=123\quad 5\quad 29\cdot 4+12\quad 13\quad 16\cdot 127\cdot t, \end{aligned}\]
where \(t\) denotes the time elapsed since the epoch, expressed in Julian years. With this we determine the arguments
\[\begin{aligned} \Lambda&=5\lambda'-2\lambda+4^{\circ}\,10'\,4''8-1'\,16''403\cdot t+0''013\cdot t^{2} \\ &=95^{\circ}\,52'\,53''0+23'\,10''795\cdot t+0''013\cdot t^{2}, \\ \Lambda'&=\Lambda-29''8-0''270\cdot t; \end{aligned}\]
and the equations for the longitude are then
\[\begin{aligned} \text{of Jupiter: }&+(19'\,46''619-0''0347\cdot t+0''000033\cdot t^{2})\sin\Lambda \\ &\quad -12''014\sin 2\Lambda, \\ \text{of Saturn: }&-(47'\,52''649-0''0803\cdot t+0''000082\cdot t^{2})\sin\Lambda' \\ &\quad +(30''504-0''0017\cdot t)\sin 2\Lambda'. \end{aligned}\]

The period of each of these two equations is (\Go{en-1-s109}{§ 109})
\[\frac{360^{\circ}}{23'\,11''}=932\text{ years}.\]

The beginning of such a period, that is, one of the instants when the arguments of the equations were zero and hence, according to these equations alone, Jupiter's velocity was greatest and Saturn's was least, occurred
\[\frac{95^{\circ}\,52'\,53''}{23'\,11''}=248\text{ years}\]
before the epoch, thus about the year 1552. From then on, for 466 years, that is, until the year 2018, Jupiter's velocity decreases and Saturn's increases. Astronomers of the past few centuries had learned from observations of this slowing of one planet and acceleration of the other. Unaware of their period, they must have found these anomalies all the more striking because the periods of revolution of all the other planets had proved to be quite constant. After several unsuccessful attempts to find the cause of this peculiar phenomenon, \Sp{Laplace} succeeded (in 1786) in bringing it too under the law of universal gravitation and in finding the theoretical explanation outlined above.\Fn{\Sp{Hansen} worked out the theory of Jupiter and Saturn in his prize essay ``\emph{Untersuchungen über die gegenseitigen Störungen des Jupiters und Saturns},''\Qm{16} Berlin 1831, and later in his posthumous paper ``\emph{Ueber die Störungen der grossen Planeten, insbesondere des Jupiter},''\Qm{17} Leipzig 1875. \Sp{Le Verrier} treats the motion of Jupiter and Saturn in the \emph{Annales de l'Observatoire de Paris}, which contain the theory of all the major planets, together with tables. In addition, tables for the Sun (Earth) were published in 1853 by \Sp{Hansen} and \Sp{Olufsen}, and tables for Uranus and Neptune by \Sp{Newcomb} in Washington. Ed.}\Qt{16}{``Investigations of the Mutual Perturbations of Jupiter and Saturn''}\Qt{17}{``On the Perturbations of the Major Planets, in Particular of Jupiter''}

\SecKey{1-s181}\NFolio{MB4}{300}§ 181. \Sp{Additions}. \emph{a}) The principle of conservation of vis viva makes it easy to show that, through the mutual action of two planets, the mean velocity of one decreases when that of the other increases, and vice versa. For let the bodies denoted in \Go{en-1-s91}{§ 91}, \emph{b}), by \(A\), \(B\), \(C\) be the Sun and the two planets. Accordingly set their masses \(a=1\), \(b=m\), \(c=m'\), their radii \(AB=r\), \(AC=r'\), and let the relative velocities of \(B\) and \(C\), expressed by \(\mathrm{AB}\) and \(\mathrm{AC}\) when \(A\) is taken to be at rest, equal \(u\) and \(u'\). Then, dropping the squares and the product of the masses \(m\) and \(m'\), we find that the equation at the end of \Go{en-1-s91}{§ 91}, \emph{c}), becomes
\[mu^{2}+m'u'^{2}=2K\left(\frac{m}{r}+\frac{m'}{r'}\right)+\text{const}.\]

But if \(a\) and \(a'\) denote the \Sp{instantaneous} semimajor axes of the orbits of \(m\) and \(m'\), that is, those derived from the respective values of \(r\), \(u\) and \(r'\), \(u'\) and therefore changing from one instant to the next because of the mutual perturbation, then by \Go{en-eq-408-11}{(11)} in \Go{en-1-s52}{§ 52} we have
\[u^{2}=K\left(\frac{2}{r}-\frac{1}{a}\right)\text{ and }u'^{2}=K\left(\frac{2}{r'}-\frac{1}{a'}\right)\]
(cf. \Go{en-1-s146}{§ 146}). This changes the previous equation to
\[\frac{m}{a}+\frac{m'}{a'}=\text{const.}\]
and, since \(n^{2}a^{3}=n'^{2}a'^{3}=K\), to
\[m\cdot n^{\frac{2}{3}}+m'\cdot n'^{\frac{2}{3}}=\text{const.}\]

Thus when \(n\) grows, \(n'\) must decrease, and vice versa.

\emph{b}) In the last equation \(n\) and \(n'\) are the instantaneous mean motions. Since they, like \(a\) and \(a'\), are free of secular perturbations, we can set \(n=\nu+x\) and \(n'=\nu'+x'\), where \(\nu\) and \(\nu'\) are constant for all time, and \(x\) and \(x'\) are small quantities of a periodic nature. The previous equation thus becomes
\[m(\nu+x)^{\frac{2}{3}}+m'(\nu'+x')^{\frac{2}{3}}=\text{const.}\]
\NFolio{MB4}{301}and hence, dropping the higher powers of \(x\) and \(x'\), we have
\[m\cdot \nu^{-\frac{1}{3}}x+m'\cdot \nu'^{-\frac{1}{3}}x'=m\cdot n^{-\frac{1}{3}}x+m'\cdot n'^{-\frac{1}{3}}x'=\text{const.}\]
or
\[\EqKey{en-eq-1186-alpha}m\sqrt{a}\cdot x+m'\sqrt{a'}\cdot x'=\text{const.}\tag{\(\alpha\)}\]

Let us apply this to Jupiter and Saturn. Since the great equations \(+19'\,47''\sin\Lambda\) and \(-47'\,53''\sin\Lambda\) have a long period, the mean longitudes corrected by them appear as the instantaneous mean longitudes themselves. Consequently the rates at which these equations change,
\[(5n'-2n)19'8\cos\Lambda\text{ and }-(5n'-2n)47'9\cos\Lambda\]
will be the periodic terms \(x\) and \(x'\) of the mean motions, or at least the principal ones among these terms. Equation \Go{en-eq-1186-alpha}{(\(\alpha\))} thus becomes
\[(m\sqrt{a}\cdot 19'8-m'\sqrt{a'}\cdot 47'9)\cos\Lambda=\text{const.}\]

But this is possible only if the quantity multiplied by \(\cos\Lambda\) is zero, so that
\[m\sqrt{a}\cdot 19'8=m'\sqrt{a'}\cdot 47'9.\]

The coefficients of the great equations of Jupiter and Saturn must therefore be in the inverse ratio of the products of the masses and the square roots of the mean distances, at least approximately. This is borne out by the values (\Go{en-1-s175}{§ 175})
\[\frac{m'\sqrt{a'}}{m\sqrt{a}}=h=0\cdot 408\text{ and }\frac{19'\,47''}{47'\,53''}=0\cdot 413.\]

\SecKey{1-s182}§ 182. Besides the perturbation between Jupiter and Saturn just discussed, there are a few others whose periods are long because the ratio of two mean motions \(n\) and \(n'\) is not too far from a simple rational ratio. For every periodic perturbation of longitude that the planet \(m'\) exerts on the planet \(m\) is of the form
\[\EqKey{en-eq-1190-p}A\sin(int-i'n't+\alpha)\tag{p}\]
where \(i\) and \(i'\) are two integers. Each such perturbation has its counterpart among the perturbations exerted by \(m\) on \(m'\):
\[\EqKey{en-eq-1190-pP}A'\sin(i'n't-int+\alpha')=-A'\sin(int-i'n't-\alpha')\tag{$p'$}\]
\NFolio{MB4}{302}where \(i\) and \(i'\) denote the same numbers as before. The period of either perturbation
\[=\pm\frac{360^{\circ}}{in-i'n'}=\pm\frac{UU'}{iU'-i'U}\]
and is therefore very long compared with the periods of revolution \(U\) and \(U'\) if \(iU'-i'U\) is very small compared with \(U\) and \(U'\).

For example, if \(n\) and \(n'\) refer to Venus and Earth, then \(U=0\cdot 6152\) years and \(U'=1\) year, so that
\[\begin{aligned} \frac{UU'}{2U'-3U}&=\frac{0\cdot 6152}{0\cdot 1544}=4\cdot 0\text{ years}, \\ \frac{UU'}{5U-3U'}&=\frac{0\cdot 6152}{0\cdot 0760}=8\cdot 1\text{ years}. \end{aligned}\]
Thus among the mutual perturbations of Venus and Earth there are two pairs with the long periods of 4 and 8 years. The former has \((2n-3n')t\) and the latter \((5n'-3n)t\) as the variable part of its argument.

Likewise, because the period of revolution of Mars, \(1\cdot 8808\) years, is nearly twice that of Earth, there arises in the motions of Earth and Mars a pair of perturbations with a period of nearly 16 years, and so on.

Moreover, for two corresponding perturbations \Go{en-eq-1190-p}{(\(p\))} and \Go{en-eq-1190-pP}{(\(p'\))} of long period, it follows just as we showed for Jupiter and Saturn that we always have approximately
\[A:A'=m'\sqrt{a'}:m\sqrt{a}.\]

Finally all other long-period perturbations, like those of Jupiter and Saturn, stand out distinctly from the rest by the size of their coefficients.

\SecKey{1-s183}§ 183. \Sp{Concluding Remark}. What we said in \Go{en-1-s145}{§ 145} about determining the mean elements of the Moon's motion applies on the whole also to the planets, with the disturbing masses appearing here as additional unknowns, except when the disturbing planet is one of those that have satellites and its mass can therefore be determined in the way shown in \Go{en-1-s66}{§ 66}.

Since planetary perturbations are relatively slight, it is possible to determine the elements of the motion very nearly correctly just by assuming \NFolio{MB4}{303}that the motion is purely elliptic. So set each element equal to this nearly correct value \(+\) a correction still unknown, to be treated as of the order of the masses. With the planet's elements composed in this way, as well as those of Earth, use the given formulas for the perturbed motion to calculate the heliocentric coordinates of the planet and of Earth for the time at which the planet was observed. Here the masses appear as unknowns in the perturbation terms, and the corrections to the elements as unknowns in the elliptic part. Then calculate the planet's geocentric longitude and latitude from these heliocentric coordinates and equate them to the observed longitude and latitude. This gives two equations in which the corrections to the elements and the masses are the unknowns, and only the first powers of either are ever retained. Each further observation gives another pair of such equations, and the more of them we form, the more precisely we will be able to determine the unknowns by the method of least squares.

\NFolio{MB4}{304}\Head{\HeadMark{1-h1197}{Appendix. I. Proof of the Invariability of the Mean Distances, after Lagrange}Appendix.\NL I. Proof of the Invariability of the Mean Distances, after Lagrange.}
The theorem that the mean distances of the planets from the Sun undergo no secular changes is of great importance to astronomy, and the proof that \Sp{Lagrange} gave for the case in which only the first powers of the masses are taken into account is so simple and elegant that I cannot help trying to make it understandable to my readers. This will also give us an opportunity to discuss a few more very fertile ideas and concepts about calculating perturbations that we have left untouched so far.

1) Suppose that no body other than the Sun \(M\) exerts attraction on a planet \(m\), so that its motion is perfectly elliptic. At time \(T\), when its coordinates are \(r\), \(l\), \(b\) and their rates of change are \(r'\), \(l'\), \(b'\), let it receive an impulse from somewhere, giving the rates the increments \(\Delta r'\), \(\Delta l'\), \(\Delta b'\), respectively. As a result, from \(T\) on it will travel in a different ellipse from before. For just as the elements of its previous elliptic motion are determined from \(r\), \(l\), \(b\) and \(r'\), \(l'\), \(b'\) by the method explained in \Go{en-1-s53}{§ 53}, so the elements of its subsequent motion are determined from \(r\), \(l\), \(b\) and \(r'+\Delta r'\), \(l'+\Delta l'\), \(b'+\Delta b'\).

2) To apply what we have said to the element \(a\) alone, let \(u\) be the speed of the planet in its orbit at time \(T\) before the impulse, \(u+\Delta u\) the speed changed by the impulse at that same instant, \NFolio{MB4}{305}and \(a+\Delta a\) the value of \(a\) changed as a result. We then have (\Go{en-1-s53}{§ 53}, 3)
\[\frac{1}{a}=\frac{2}{r}-\frac{u^{2}}{\mu}\tag{a}\]
where \(\mu=k^{2}=K(M+m)\). We also have
\[\frac{1}{a+\Delta a}=\frac{2}{r}-\frac{(u+\Delta u)^{2}}{\mu}\tag{b}\]
and if we subtract (\emph{b}) from (\emph{a}),
\[\frac{\Delta a}{a^{2}}-\frac{(\Delta a)^{2}}{a^{3}}+\ldots=\frac{2u\Delta u+(\Delta u)^{2}}{\mu}.\tag{c}\]

If we assume that the impulse, and hence \(\Delta u\) and therefore also \(\Delta a\), are infinitesimal, with the increments equal to \(du\) and \(da\), the relation (\emph{c}) between these increments becomes
\[\frac{da}{a^{2}}=\frac{2udu}{\mu}\tag{d}\]
and so follows directly by differentiating (\emph{a}) with respect to \(a\) and \(u\) while treating \(r\) as constant.

3) Let \(A_{0}\), \(A_{1}\), \(A_{2}\), \(\ldots\) be the positions of a planet at successive instants separated by equal, infinitesimal intervals, of which \(m\) make up the unit of time. Then \(m\cdot A_{0}A_{1}\), \(m\cdot A_{1}A_{2}\), etc., are its velocities at these instants (\Go{en-1-s10}{§ 10}). Now if the planet is attracted only by the Sun and its motion is therefore purely elliptic, we will always find the same six elements of its motion, whether we derive them from the position \(A_{0}\) and velocity \(m\cdot A_{0}A_{1}\) or from the position \(A_{1}\) and velocity \(m\cdot A_{1}A_{2}\), and so on, according to the rules given in \Go{en-1-s53}{§ 53}. But if the planet's motion about the Sun is perturbed by the attraction of one or more other bodies, these sets of elements will differ slightly from one instant to the next. So we can also think of the perturbed motion as an elliptic one in which the elements change continuously. We will call these elements the \Sp{instantaneous elements}, to distinguish them from the \Sp{mean elements} used up to now, which are affected only by secular perturbations.

4) Let the planet's motion be perturbed and let the force disturbing it at time \(T\) be \(=X\). This \(X\) equals the increment of the planet's velocity if the force has acted upon it without changing for one unit of time. So if we imagine the disturbing force driving the planet by impulses \NFolio{MB4}{306}repeated at every element of time \(dt\) (\Go{en-1-s20}{§§ 20} and \Go{en-1-s21}{21}), then \(Xdt\) is the velocity imparted to the planet by the impulse at time \(T\), \(X_{1}dt\) the velocity imparted by the next impulse, which comes one element of time later, if \(X_{1}\) denotes the disturbing force at this later instant, and so on. But each of these impulses changes the instantaneous elements by an infinitesimal amount at the same time.

To find the change in \(a\) in particular, resolve the force \(X\) into two components, of which \(U\) has the direction of motion and the other, \(V\), is perpendicular to it. This resolves the velocity \(Xdt\) imparted by the impulse at \(T\) into velocities \(Udt\) and \(Vdt\) in the same directions, so that the speed \(u\) in the orbit acquires the increment
\[du=Udt.\]
But by 2), this change in \(u\) caused by an external impulse gives the mean distance, if it was \(a\) at time \(T\), the increment
\[da=\frac{2a^{2}}{\mu}udu=\frac{2a^{2}}{\mu}uUdt\]
and \(a\) undergoes a similar change at the beginning of each new element of time \(dt\). Hence the rate at which \(a\) changes at time \(T\)
\[=\frac{da}{dt}=\frac{2a^{2}}{\mu}uU.\]

5) To calculate this rate of change of \(a\), we first have to determine the disturbing force \(U\) resolved in the direction of motion. We will use the procedure that \Sp{Lagrange} gave for this purpose, a procedure whose generality has made it of great use to all of higher mechanics, and which may perhaps be presented most simply and intelligibly for the case at hand as follows.

If the Sun is at \(S\) (\Go{en-fig-MB4_306.46}{Fig. 46}), the disturbed planet at \(P\) and the disturbing planet at \(P'\), and if the mass of the latter is again denoted by \(m'\), the disturbing force consists of two components. One, equal to \(Km':PP'^{2}\), has the direction \(PP'\), and the other, equal to \(Km':SP'^{2}\), has a direction parallel to \(P'S\) (\Go{en-1-s94}{§ 94}). Thus the disturbing force resolved in an arbitrary direction \(PQ\) equals the sum of these \NFolio{MB4}{307}two after the former has been multiplied by \(\cos PQ^{\wedge}PP'\) and the latter by
\[\cos PQ^{\wedge}P'S=-\cos PQ^{\wedge}SP'\]
That is, it
\[=\frac{Km'}{PP'^{2}}\cdot\frac{PF}{PQ}-\frac{Km'}{SP'^{2}}\cdot\frac{GH}{PQ}=Z\]
if \(F\), \(G\), \(H\) are the feet of the perpendiculars dropped from \(Q\) to \(PP'\) and from \(P\), \(Q\) to \(SP'\).

\Figs{\OneFig{MB4_306.46}{46}}
Now take \(PQ\) to be infinitesimal. Then
\[\frac{PF}{PP'^{2}}=\frac{1}{FP'}-\frac{1}{PP'}=\frac{1}{QP'}-\frac{1}{PP'}\]
and with this
\[Z=\frac{Km'}{PQ}\left(\frac{1}{QP'}-\frac{1}{PP'}-\frac{1}{SP'^{2}}(SH-SG)\right).\]

But \(Km'(\ldots)\) expresses the increment in the quantity
\[Km'\left(\frac{1}{PP'}-\frac{1}{SP'^{2}}\cdot SG\right)\]
when \(P\) moves to \(Q\). This quantity is called the \Sp{disturbing function} [perturbation function]. To find from it the disturbing force resolved in an arbitrary direction, we must therefore determine its increment when \(P\) moves through an infinitesimal distance \(PQ\) in that direction, and divide the increment by this distance.

Set, as in \Go{en-1-s95}{§ 95},
\[SP=r,\quad SP'=r',\quad PP'=\varrho\]
Then
\[\cos S=\frac{r^{2}+r'^{2}-\varrho^{2}}{2rr'},\quad SG=r\cos S=\frac{r^{2}+r'^{2}-\varrho^{2}}{2r'}\]
and hence the disturbing function, which we will call \(\Omega\), is
\[\Omega=Km'\left(\frac{1}{\varrho}-\frac{r^{2}+r'^{2}-\varrho^{2}}{2r'^{3}}\right).\]

6) Now let \(PQ\) be the path itself that the planet travels in the interval \(dt\) following \(T\). Then the disturbing force resolved in the direction of that path, denoted earlier by \(U\),
\[=\frac{(d\Omega)}{PQ}\]
where \((d\Omega)\) is to denote the change in the function \(\Omega\) caused by the actual displacement of the planet \(P\) during the element \NFolio{MB4}{308}\(dt\) following \(T\). But at the same time the speed is \(u=PQ:dt\), and therefore
\[\frac{da}{dt}=\frac{2a^{2}}{\mu}\cdot\frac{PQ}{dt}\cdot\frac{(d\Omega)}{PQ}=\frac{2a^{2}}{\mu}\cdot\frac{(d\Omega)}{dt}.\]

7) The first thing now is to calculate the function \(\Omega\) for time \(T\). If for that time \(l\) and \(l'\) denote the longitudes of \(P\) and \(P'\) reckoned in the orbit of \(P\), and \(b'\) denotes the latitude of \(P'\) with respect to that same orbit, then (\Go{en-1-s96}{§ 96})
\[\varrho^{2}=r^{2}+r'^{2}-2rr'\cos b'\cos(l-l')\]
and hence
\[\Omega=Km'\left(\frac{1}{\varrho}-\frac{r}{r'^{2}}\cos b'\cos(l-l')\right)\FnM{en35}\]\par\nobreak \FnT{en35}{It is easy to see how to derive from this formula the expressions found in \Go{en-1-s95}{§ 95} for the three mutually perpendicular components of the disturbing force. First, the force resolved in the direction of \(r\) equals the partial derivative
\[\frac{\partial\Omega}{\partial r}=-Km'\left(\frac{1}{\varrho^{2}}\frac{\partial\varrho}{\partial r}+\frac{1}{r'^{2}}\cos b'\cos(l-l')\right).\]
\NPar Substituting here the value given by the equation for \(\varrho\),
\[\frac{\partial\varrho}{\partial r}=\frac{r}{\varrho}-\frac{r'}{\varrho}\cos b'\cos(l-l')\]
yields the part of the force \(T\) in \Go{en-1-s95}{§ 95} multiplied by \(m'\). \NPar Likewise, the force denoted there by \(V\) is found by displacing the planet by \(rdl\) while \(r\) remains unchanged. Thus
\[V=\frac{\partial\Omega}{r\partial l}.\]
\NPar Finally, to find the force \(W\), assign the planet a latitude \(b\) with respect to its orbit. This gives
\[\varrho^{2}=r^{2}+r'^{2}-2rr'[\sin b\sin b'+\cos b\cos b'\cos(l-l')]\]
and we get
\[W=\frac{\partial\Omega}{r\partial b}\]
after setting \(b=0\) in the expansion of this partial derivative.}

\noindent where for the coordinates \(r\), \(l\), \(r'\), \(l'\), \(b'\) we must still substitute their elliptic values, expressed in terms of the elements of the two orbits at time \(T\).

If for the time being we disregard the eccentricities and the mutual inclination of the two orbits, then
\[\varrho^{2}=a^{2}+a'^{2}-2aa'\cos(\lambda-\lambda')\]
\NFolio{MB4}{309}\[\Omega=Km'\left(\frac{1}{\varrho}-\frac{a}{a'^{2}}\cos(\lambda-\lambda')\right)=\frac{1}{2}Km'\sum A_{i}\cos i(\lambda-\lambda')\FnM{en36}\]\par\nobreak \FnT{en36}{From this mean value of \(\Omega\) we get, by the previous note, the eccentricity-independent disturbing forces along the radius,
\[\frac{\partial\Omega}{\partial a}=\frac{1}{2}Km'\sum\frac{\partial A_{i}}{\partial a}\cos i(\lambda-\lambda')\]
and perpendicular to it in the orbital plane,
\[\frac{\partial\Omega}{a\partial\lambda}=-\frac{1}{2}Km'\sum iA_{i}\sin i(\lambda-\lambda')\]
expressions that agree exactly with those found in an entirely different way in \Go{en-1-s158}{§ 158}.}

\noindent where \(A_{i}\) is a function of \(a\), \(a'\) and the index \(i\) (\Go{en-1-s157}{§§ 157} and \Go{en-1-s158}{158}).

To determine from this the value of \(\Omega\) insofar as it depends on the eccentricities, we have to replace the mean values of the two radii and the two longitudes by their elliptic values
\[r=a+x,\quad l=\lambda+y,\quad r'=a'+x',\quad l'=\lambda'+y'\]
(\Go{en-1-s159}{§ 159}), where
\[\begin{aligned} x&=-ae\cos(\lambda-\omega)+\frac{1}{2}ae^{2}[1-\cos 2(\lambda-\omega)]+\ldots, \\ y&=2e\sin(\lambda-\omega)+\frac{5}{4}e^{2}\sin 2(\lambda-\omega)+\ldots, \\ x'&=-a'e'\cos(\lambda'-\omega')+\frac{1}{2}a'e'^{2}[1-\cos 2(\lambda'-\omega')]+\ldots, \\ y'&=2e'\sin(\lambda'-\omega')+\frac{5}{4}e'^{2}\sin 2(\lambda'-\omega')+\ldots \end{aligned}\]
(\Go{en-1-s51}{§ 51}). The beginning of the necessary calculation is like the one carried out in \Go{en-1-s159}{§ 159}. For if we set that mean value of \(\Omega\) equal to \(O\), the elliptic value is
\[\begin{aligned} \Omega=O&+x\frac{\partial O}{\partial a}+y\frac{\partial O}{\partial\lambda}+x'\frac{\partial O}{\partial a'}+y'\frac{\partial O}{\partial\lambda'} \\ &+\frac{1}{2}x^{2}\frac{\partial^{2}O}{\partial a^{2}}+xy\frac{\partial^{2}O}{\partial a\partial\lambda}+xx'\frac{\partial^{2}O}{\partial a\partial a'}+\ldots+\frac{1}{6}x^{3}\frac{\partial^{3}O}{\partial a^{3}}+\ldots \end{aligned}\]

But without beginning that calculation here, let alone carrying it further, we can already see from the calculation there and from earlier ones like it that, no matter how far we go in order of eccentricity, all terms in the series expansion of \(\Omega\) will be of the form \NFolio{MB4}{310}\[Km'\cdot C\cos(i\lambda-i'\lambda'+\gamma)\]
where \(C\) and \(\gamma\) are functions of the elements of the two orbits, while \(i\) and \(i'\) denote integers that can take all positive and negative values, including zero.

Finally, it is clear that a series of the same form must result for \(\Omega\) even when we account for the factor \(\cos b'\) omitted before. For
\[\begin{aligned} \cos b'&=1-\frac{1}{2}\sin b'^{2}+\ldots=1-\frac{1}{2}\sin\iota^{2}\sin(\lambda'-\vartheta)^{2}+\ldots \\ &=1-\frac{1}{4}\iota^{2}[1-\cos 2(\lambda'-\vartheta)]+\ldots, \end{aligned}\]
and some of the terms in the previous expansion of \(\Omega\) must be multiplied by this series, which proceeds in even powers of the inclination. Plainly, however, this can produce no terms of a form other than the one already noted.

It follows from all this that the series formed for \(\Omega\) can be expressed by
\[\Omega=Km'[A+\sum C\cos(i\lambda-i'\lambda'+\gamma)]\]
bearing in mind that \(i\) and \(i'\) in the summation term are not to be taken as both \(=0\), since the term that would arise from that choice, independent of \(\lambda\) and \(\lambda'\) and depending only on the elements, is already represented by \(A\).

8) In the series for \(\Omega\), the quantities that vary with \(T\) itself are, strictly speaking, not only the mean longitudes \(\lambda\) and \(\lambda'\) but also \(A\), \(C\) and \(\gamma\), as functions of the elements of the two planets at time \(T\). But the changes of the elements, coming from the mutual perturbations, have \(m'\) or \(m\) as a factor, and \(\Omega\) is a quantity multiplied by \(m'\). So if we include only the first power of the masses, we must treat \(A\), \(C\) and \(\gamma\) as constant.

Under this assumption, which we will keep from now on, \(\lambda\) is the only quantity in \(\Omega\) that changes as the planet \(P\) moves, so we will find the change in \(\Omega\) due to that motion during \(dt\) by differentiating \(\Omega\) only with respect to \(\lambda\). Thus
\[(d\Omega)=-Km'd\lambda\sum iC\sin(i\lambda-i'\lambda'+\gamma).\]

With this, and since \NFolio{MB4}{311}\[d\lambda=ndt\text{ and }\mu=K(M+m),\]
we find by 6) the rate of change of \(a\):
\[\frac{da}{dt}=-\frac{m'}{M+m}\cdot 2a^{2}n\sum iC\sin(i\lambda-i'\lambda'+\gamma).\]

But \(n\) and \(n'\) are the rates of change of \(\lambda\) and \(\lambda'\), so
\[\sin(i\lambda-i'\lambda'+\gamma)\text{ is the rate of change of }-\frac{\cos(i\lambda-i'\lambda'+\gamma)}{in-i'n'}\]
and consequently we must have
\[a=\frac{m'}{M+m}\cdot 2a^{2}\sum\frac{in}{in-i'n'}C\cos(i\lambda-i'\lambda'+\gamma)+\text{const.}\]
The part of \(a\) that varies with \(T\) thus consists of periodic terms depending on the positions of the two planets at each instant relative to one another and to their apsides and nodes. Moreover, none of these terms can take the indeterminate form \(\frac{0}{0}\) or become infinitely large, because \(i\) and \(i'\) are never both zero and the ratio \(n:n'\) is incommensurable.

\emph{Thus, however far we carry the approximation in the eccentricities and the inclination, the perturbations of the mean distance that depend on the first power of the disturbing mass are only periodic perturbations and are not secular.}

Finally, since for two or more disturbing planets the total perturbation is simply equal to the sum of the perturbations produced by the individual planets as long as only the first powers of the masses are considered (\Go{en-1-s163}{§ 163}), \emph{the theorem proved for just one disturbing planet must also hold for any number of such bodies.}

\Head{\HeadMark{1-h1226}{II. On the Method of Special Perturbations}II. On the Method of Special Perturbations.}
The method presented in the third and fourth parts for calculating the perturbations that one celestial body produces in the course of another rests on expansions in powers of the eccentricities and mutual inclination of the two bodies' orbits. So for this method to be applicable, the eccentricities and the inclination have to be small enough for the series \NFolio{MB4}{312}to converge sufficiently fast. When these conditions are not met, as is notably the case for comets and to a greater or lesser extent for the minor planets, we must look for another method that dispenses with series expansions. One such method is that of \Sp{special perturbations}. Its essentials are these. Given the instantaneous elements of the perturbed planet at a certain instant (Appendix I, 3), take an interval starting at that instant, during which the changes themselves do not yet have any appreciable effect on the rates at which the elements change, and divide it into equal parts by taking instants close enough together. Using the elements at the initial instant, calculate the rates at which the elements change at that instant and at the ensuing points of division. Then derive the values of the elements at each of the remaining points of division from these rates and from the values of the elements at the initial instant, by a procedure known as \Sp{mechanical quadrature}. This makes it possible to calculate by interpolation the values of the elements at any intervening instant and from these, by the usual rules, the coordinates of the perturbed body at that same instant.

Thus the former method gives general formulas for the corrections that must be made, on account of the perturbations, to the coordinates calculated from certain mean elements by elliptic theory, and from these formulas the corrections for any instant can be calculated directly. The latter method can express only the rates of change of the elements by general formulas. It can pass from the elements given for one instant to those at a later instant only step by step, by calculating the changes as they occur.

I do not mean to give more detailed instructions here on calculating these special perturbations. Everything one needs to know for the purpose is collected in two papers by \Sp{Encke} in the \emph{Berliner Jahrbücher} for 1837 and 1838, \emph{Ueber mechanische Quadratur} and \emph{Ueber die Berechnung der speciellen Störungen}\Qm{18}\Qt{18}{``On the Calculation of Special Perturbations''}. In them the author publishes the formulas and methods that \Sp{Gauss} had communicated to him earlier on these subjects and that he himself later used so often for comets and the minor planets. He accompanies them with numerous remarks on their practical \NFolio{MB4}{313}application and with a detailed example.\Fn{\Sp{Encke}'s paper \emph{Ueber die Variation der Constanten bei der Planetenbewegung}\Qm{19}, in the \emph{Berliner Jahrbuche} for 1855, is a supplement to the paper cited above. In more recent times it is generally preferred to calculate the perturbations of the three coordinates directly in place of the perturbations of the six orbital elements. The relevant rules were first developed for rectangular coordinates by \Sp{Encke} (\emph{Berliner Monatsbericht} for Nov. 1851 and \emph{Berliner Jahrbuch} for 1858) and by G. P. \Sp{Bond}, \emph{On some applications of the method of mechanical Quadratures}, May 1849 (in the \emph{Memoirs of the American Academy of arts and sciences}, vol. IV), and for polar coordinates by \Sp{Brünnow} (\emph{Astronomische Nachrichten}, No. 808) and, in his own distinctive form, by \Sp{Hansen} (\emph{Astron. Nachrichten}, Nos. 799--801, and also Nos. 823--826). Eds.}\Qt{19}{``On the Variation of Constants in the Motion of the Planets''}

For our present purpose I will add only that the formulas for the rates at which the instantaneous elements of the perturbed planet change can be found with the aid of the same principle we used above when determining the rate of change of the mean distance. Each equation that gives the elements in terms of the coordinates and their rates of change (\Go{en-1-s53}{§ 53}) is differentiated with respect to the elements and the rates. For the differential of each rate we then substitute the force acting in its direction multiplied by the differential of time. Dividing each of these equations by that last differential gives the desired expressions for the rates of change of the elements.

For example, the rate at which the longitude \(l\) of the planet changes
\[=l'=\frac{\sqrt{\mu p}}{rr}\]
so the velocity with which the planet moves perpendicular to the radius in the plane of its orbit
\[=rl'=\frac{\sqrt{\mu p}}{r}.\]
The differential of this velocity is equal to \(\frac{1}{2}\sqrt{\frac{\mu}{p}}\cdot \frac{dp}{r}\). Thus, if we set the force acting in the same direction, previously denoted by \(V\), equal to \(Km'Q\), where \(Q\) is a known function of the coordinates of the perturbed and disturbing planets from \Go{en-1-s95}{§ 95}, we have
\[\frac{1}{2}\sqrt{\frac{\mu}{p}}\cdot\frac{dp}{r}=Km'Qdt\]
\NFolio{MB4}{314}and hence the rate of change of the semilatus rectum is
\[\frac{dp}{dt}=2Km'\sqrt{\frac{p}{\mu}}\cdot rQ=\frac{m'}{M+m}\cdot 2n\sqrt{a^{3}p}\cdot rQ\]
since \(\mu=K(M+m)=n^{2}a^{3}\).

In place of a further treatment of this subject, I will close the whole work by developing one more theorem. Even if it is of no use in the actual calculation, it will at least give a very clear picture of the changes that the various elements of a planet undergo through an instantaneous perturbation.

1) If the Sun is at \(S\) and the planet at \(P\) at a certain time \(T\), its elliptic motion is given if we are also given the second focus \(F\) of the ellipse or its center \(M\) midway between \(S\) and \(F\). First, the plane of the ellipse is the plane of the triangle \(SPF\), which gives its position. Then its major axis is \(SP+FP\), its eccentricity is \(SF:(SP+FP)\), and its perihelion lies in the direction \(FS\) from \(S\). This gives its size, shape and position in the plane \(SPF\). Finally, the major axis also gives the period of revolution. From this and the fact that the planet is at \(P\) at time \(T\), we can determine its position in the ellipse at any other instant.

2) Now if the planet receives an external impulse at \(P\), the point it has reached in the ellipse determined by \(S\), \(P\) and \(F\), it will begin to trace a different ellipse. Let its second focus be \(F'\) and its center \(M'\). The elements of this ellipse will be determined by \(S\), \(P\) and \(F'\) in just the same way as the elements of the former ellipse are determined by \(S\), \(P\) and \(F\). So we will be able to specify completely the change in the planet's elements caused by the impulse if we can determine the displacement of the second focus, or the parallel displacement of the center of the ellipse, which is half as large. For example, the major axis will change by \(F'P-FP\), and the line of apsides will pass from the direction \(FS\) to \(F'S\).

3) To determine the displacement of \(F\) or \(M\) more closely, let the line segment \(PQ\) (\Go{en-fig-MB4_315.47}{Fig. 47}) in the plane \(SPM\) represent the planet's velocity at \(P\) before the impulse. Let the velocity imparted to the planet by the impulse be very small in comparison and \(\equiv QR\), so that \(PR\) is its velocity immediately after \NFolio{MB4}{315}the impulse. Assume, further, that the eccentricity of the ellipse is so small that its square can be neglected and hence that the ellipse itself can be taken as a circle (\Go{en-1-s42}{§ 42}), whose center before the impulse is \(M\) and whose radius \(MP\), by the nature of the circle, is perpendicular to \(PQ\) in the plane \(SPQ\). For the same reason the center \(M'\) after the impulse will lie in the plane \(SPR\) on a line perpendicular to \(PR\).

4) We thus know the direction in which \(M'\) lies from \(P\), and all that remains is to determine the length of \(PM'\). To this end, recall that, from one planetary orbit to another, the areal velocity is proportional to the square root of the latus rectum (\Go{en-1-s52}{§ 52}). Now the areal velocities before and after the impulse are equal to the areas of the triangles \(SPQ\) and \(SPR\), and the semilatus rectum in each case equals the corresponding mean distance \(MP\) or \(M'P\), or the radii of the two circles, since we are neglecting the square of the eccentricity (\Go{en-1-s49}{§ 49}). Thus
\[\sqrt{MP}:\sqrt{M'P}=SPQ:SPR.\]

\Figs{\OneFig{MB4_315.47}{47}}
But
\[SPQ=\frac{1}{2}SP\cdot PQ\cdot \sin SPQ\]
and
\[SPR=\frac{1}{2}SP\cdot PR\cdot \sin SPR.\]

Further, the angles \(SPQ\) and \(SPR\) differ very little from each other and, since the eccentricity is small, differ little from \(90^{\circ}\) as well. So their sines are to be taken as equal, and hence
\[\sqrt{MP}:\sqrt{M'P}=PQ:PR\]
Or if we cut off from \(PM'\) a segment \(PN\) of such a length that
\[PM:PN=PQ:PR\tag{a}\]
then \NFolio{MB4}{316}\[\sqrt{PM}:\sqrt{PM'}=PM:PN\]
and hence
\[PM:PN=PN:PM'\]
If we also lay off a segment \(PO=PM\) on \(PM'\),
\[PO:ON=PN:NM'\]
so that \(ON=NM'\), because \(PO\) and \(PN\) differ very little from each other.

5) Now assume also that the direction \(QR\) of the impulse, and hence \(M'\) as well, lies in the plane \(SPQM\). Because of the right angles \(MPQ\) and \(NPR\), the angles \(MPN\) and \(QPR\) are then equal. Because of this and (\emph{a}), the triangles \(MPN\) and \(QPR\) are similar, so that \(MN\) is perpendicular to \(QR\).

\emph{Thus suppose we are given the center \(M\) of a nearly circular planetary orbit, the position \(P\) of the planet, its velocity \(PQ\) very nearly perpendicular to \(MP\), and a velocity \(QR\) imparted to it by an impulse at \(P\) in the plane of the orbit and very small compared with \(PQ\). We find the displacement of the center from \(M\) to \(M'\) caused by the impulse by drawing in the orbital plane through \(P\) and \(M\) two lines perpendicular to \(PR\) and \(QR\), respectively. If these meet at \(N\), lay off a segment \(PO=PM\) from \(P\) toward \(N\), and make \(NM'=ON\) so that \(M'\) and \(O\) lie on opposite sides of \(N\).}

6) If the direction \(QR\) of the impulse is perpendicular to the orbital plane \(SPQ\), this plane changes its position and becomes \(SPR\), in which the new center \(M'\) has the same position relative to \(S\) and \(P\) as \(M\) did.

\Sp{Additions}. \emph{a}) For what follows, let us agree that the impulse, as in 5), takes place in the orbital plane itself. First take the special case in which its direction in that plane is perpendicular to \(PQ\). Then \(MN\) is also perpendicular to \(PM\). In that case \(O\) and \(M'\) coincide with \(N\), so \(MM'\) too is at right angles to \(QR\).

\emph{b}) If \(QR\) lies along \(PQ\) itself, whether toward \(P\) or toward the opposite side, \(PQ\) and \(PR\) have the same direction, and so do \(PM\) and \(PM'\). Hence in this case too, \(MM'\) is at right angles to \(QR\).

\emph{c}) In every other case, \(MM'\) deviates from the position \(MN\) perpendicular to \(QR\). But the greatest deviation \NFolio{MB4}{317}can amount to only \(19^{\circ}\,28'\) (\(=\operatorname{arc}\operatorname{tang}\frac{1}{2}\sqrt{\frac{1}{2}}\)). For that is the maximum of the angle at the vertex \(M\) of a triangle \(NMM'\) for which the foot \(O\) of the perpendicular from the vertex to the base \(NM'\) falls outside the base, while \(ON=NM'\).

\emph{d}) If the triangle \(PQR\) is rotated about \(P\) in the sense of the planet's motion (to the left) through \(90^{\circ}\), it comes to lie on the triangle \(PMN\) with its sides in the same directions, and \(QR\) takes the same direction as \(MN\). So we can also say that \emph{the direction in which \(M\) moves never deviates too far, and at most by \(19\frac{1}{2}^{\circ}\), from the direction of the impulse after it has been rotated through \(90^{\circ}\) in the sense of the planet's motion.}

With the theorem expressed this way, it is always easy to see the nature of the changes in the elements in general, whether and which of them increase, and which decrease.

For example, if the planet \(P\) moves in a resisting medium and hence a disturbing force constantly acts on it in the direction opposite to its motion, then by this theorem the center \(M\) moves steadily toward \(P\). The mean distance \(MP\) therefore grows smaller and smaller, and so does the period of revolution. To look at this a little more closely, let \(M_{0}\), \(M_{1}\), \(M_{2}\), \(\ldots\) (\Go{en-fig-MB4_317.48}{Fig. 48}) denote the positions of \(M\) at instants separated by equal elements of time, and \(P_{0}\), \(P_{1}\), \(P_{2}\), \(\ldots\) the simultaneous positions of \(P\). Then \(M_{1}\) lies in the direction from \(M_{0}\) toward \(P_{0}\), \(M_{2}\) in the direction from \(M_{1}\) toward \(P_{1}\), and so on. And since \(P_{0}P_{1}\), \(P_{1}P_{2}\), \(\ldots\) are elements of arc with centers \(M_{0}\), \(M_{1}\), \(\ldots\), the motion of \(P\) can be compared with the motion of the end of a taut thread winding onto the curve \(M_{0}M_{1}M_{2}\ldots\) and thus growing shorter and shorter.

\Figs{\OneFig{MB4_317.48}{48}}
Further, since the speed of \(P\) is nearly constant, the disturbing force that depends on it remains nearly constant, so the resulting displacements \(M_{0}M_{1}\), \(M_{1}M_{2}\), \(\ldots\) of the center will be nearly equal. And since the direction in which \(M\) moves is moreover perpendicular to that of the planet \(P\), the motion of \(M\) will be nearly similar to that of \(P\) in the ratio of \(M_{0}M_{1}\) to \(P_{0}P_{1}\). Hence during each revolution of a planet moving in a resisting medium, the center of its orbit \NFolio{MB4}{318}will trace a small circle and will always be \(90^{\circ}\) behind the simultaneous position of the planet in its orbit. During each revolution the mean distance \(MP\) will decrease by the circumference of the small circle, since that is how much of the thread we imagined before is wound up. See \Go{en-fig-MB4_318.49}{Fig. 49}, where \(A\), \(B\), \(C\), \(D\) and \(a\), \(b\), \(c\), \(d\) represent simultaneous positions of \(P\) and \(M\).

From this circular motion of \(M\) it is also clear that as the planet goes from perihelion \(A\) to aphelion \(C\), the line of apsides \(MS\) turns backward from the position \(aS\) to \(cS\) and moves forward again during the other half of the period of revolution. Finally, the eccentricity, equal to \(MS:MP\), is least, equal to \(bS:bB\), and greatest, equal to \(dS:dD\), when the planet is midway between perihelion and aphelion, at \(B\) and \(D\), respectively.

\Figs{\OneFig{MB4_318.49}{49}}
\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{2}{Papers}
\UnitStart{2}{No. 2}{2. Elementary Derivation of Newton’s Law from Kepler’s Laws of Planetary Motion (1845)}
\Source{\emph{Crelle’s Journal}~31 (1846). \emph{Gesammelte Werke}~IV (1887), pp.~319--324}
\PaperTitle{\NFolio{MB4}{319}Elementary Derivation of Newton's Law from Kepler's Laws of Planetary Motion.}
\Center{[Crelle's Journal, vol. 31, pp. 174--177. 1845.]}
\NFolio{MB4}{321}An ellipse can be regarded as the orthogonal projection of a circle onto a plane, and hence the motion of a planet \(P\) in an ellipse can be regarded as the projection of the motion of another body \(Q\) in a circle onto the plane of the planetary orbit. By a well-known theorem of mechanics, the accelerating force \(V\) that produces the elliptic motion of \(P\) will then likewise be the projection onto the plane of the planetary orbit of the accelerating force \(W\) that produces the circular motion of \(Q\).

This consideration gives us an easy means of determining, with the help of quite elementary theorems, the force \(V\) driving a planet \(P\). Let \(AB\) (\Go{en-fig-MB4_322.1}{Fig. 1}) be the major axis, equal to \(2a\), and let \(C\) be the center, \(CD\) the semiminor axis, \(e\) the eccentricity and \(p\) the semilatus rectum of the ellipse in which the planet \(P\) revolves around the Sun, at rest at one focus \(S\). Describe a circle on \(AB\) as diameter and give it an inclination \(i\) to the plane of the ellipse such that the orthogonal projection onto that plane of the radius \(CE\) normal to \(AB\) is identical with \(CD\). For then the projection of the circle onto the same plane will be the ellipse itself. Since \(CDE\) is then a right angle, and since by the principal properties of the foci
\[CE=CB=SD,\]
triangles \(CDE\) and \(DCS\) are equal and similar. Hence
\[DE=CS,\text{ and }\frac{DE}{CE}=\frac{CS}{CB}\text{ or }\sin i=e\]
that is, \emph{for the ellipse to be the orthogonal projection of the circle described on its major axis, the circle must be inclined to the plane of the ellipse so that the sine of the inclination equals the eccentricity of the ellipse.}

\NFolio{MB4}{322}We have, in addition,
\[\cos i^{2}=\frac{CD^{2}}{CE^{2}}=\frac{CD^{2}}{CB}\cdot\frac{1}{CB}=\frac{p}{a}.\]

\Figs{\OneFig{MB4_322.1}{1}}
As \(P\) moves in the ellipse and \(Q\) in the circle, \(P\) is always to be the projection of \(Q\) and hence the line \(SP\) the projection of the line \(SQ\). Set the areal velocity of \(SP\), that is, the area swept out by \(SP\) in unit time, equal to \(\frac{1}{2}c\), and set the areal velocity of \(SQ\) equal to \(\frac{1}{2}k\). The area \(c\) is then the projection of the area \(k\), so
\[c=k\cos i,\quad k^{2}=\frac{c^{2}}{\cos i^{2}}=\frac{a}{p}c^{2},\text{ hence }\frac{k^{2}}{a}=\frac{c^{2}}{p}.\]

Since \(c\) is constant by Kepler's second law, and hence by the familiar argument the force \(V\) acting on \(P\) is directed toward \(S\), \(k\) will also be constant. The force \(W\) acting on \(Q\) will have direction \(QS\), and \(V\), as the projection of \(W\), will equal \(\frac{SP}{SQ}\cdot W\).

Let us now try to determine the force \(W\) by representing the velocity of \(Q\) by the line segment \(QR\) tangent to the circle at \(Q\). Thus \(k\) will equal twice the area of the triangle \(SQR\). So if \(L\) denotes the foot of the perpendicular from \(S\) to \(CQ\),
\[k=LQ\cdot QR,\text{ consequently }QR=\frac{k}{LQ}.\]

\NFolio{MB4}{323}But when the force producing the motion of a body moving in any way along a curve is resolved into a tangential force and a normal force, the latter always equals the square of the speed divided by the radius of curvature. Thus the normal force acting on \(Q\) in the direction \(QC\) is
\[N=\frac{QR^{2}}{a}=\frac{k^{2}}{a\cdot LQ^{2}}=\frac{c^{2}}{p\cdot LQ^{2}}.\]
At the same time \(N\), as the component of \(W\) in direction \(QC\), equals \(\frac{LQ}{SQ}\cdot W\), and therefore
\[W=\frac{SQ}{LQ}\cdot N=\frac{c^{2}}{p}\cdot\frac{SQ}{LQ^{3}}\]
and finally the required force acting on \(P\) is
\[V=\frac{SP}{SQ}\cdot W=\frac{c^{2}}{p}\cdot\frac{SP}{LQ^{3}}.\]

But it is easy to show that \(LQ=SP\). For if we drop the perpendicular \(QM\) from \(Q\) to \(AB\), then
\[MQ:LS=CQ:CS=CE:DE=MQ:PQ\]
and hence \(LS=PQ\). The triangles \(QLS\) and \(SPQ\), with right angles at \(L\) and \(P\), are therefore equal and similar, so that
\[LQ=SP.\]
This gives
\[V=\frac{c^{2}}{p}\cdot\frac{1}{SP^{2}}.\]

\emph{The force that drives a planet toward the Sun is therefore inversely proportional to the square of its distance from the Sun, and this holds both for one and the same planet and from one planet to another}, since by Kepler's third law the ratio \(c^{2}:p\) is constant from one planetary orbit to another.

\Sp{Addition}. The construction we have just made is also remarkable in that, if we define the ellipse as the orthogonal projection of a circle onto a plane, we can derive from it a very simple synthetic proof of the principal properties of the foci of an ellipse.

For let \(S\) be a fixed point in the plane of a circle and \(Q\) any point on its circumference. Drop from \(Q\) and \(S\) to the diameters of the circle that pass through \(S\) and \(Q\) the perpendiculars \(QM\) and \(LS\). These perpendiculars are in the ratio \NFolio{MB4}{324}\[MQ:LS=CQ:CS\]
where \(C\) denotes the center of the circle. That is, the distances of the points \(Q\) and \(S\) from the diameters drawn through \(S\) and \(Q\) are in a constant ratio.

Now project the circle orthogonally onto a plane through \(CS\). Let \(P\) be the projection of \(Q\) and \(D\) the projection of \(E\), the endpoint of the radius perpendicular to \(CS\). Then
\[PQ:MQ=DE:CE\]
and, by composing this proportion with the preceding one,
\[PQ:LS=DE:CS\]
That is, take an arbitrary point \(Q\) on the circumference and a fixed point \(S\) in the plane of a circle. The distance of \(Q\) from a fixed plane drawn through \(S\) and the center \(C\) of the circle and the distance of \(S\) from a straight line drawn through \(Q\) and \(C\) are in a constant ratio.

If, then, we choose the position of the plane of projection so that \(DE=CS\), or better, reverse the procedure and choose the point \(S\) on the diameter \(AB\) along which the plane of projection cuts the circle, in such a way that
\[CS=DE\]
and hence, since triangles \(CDE\) and \(DCS\) are then congruent,
\[SD=CE=\frac{1}{2}AB\]
then \(PQ=LS\). The triangles \(SPQ\) and \(QLS\) are therefore congruent, giving
\[SP=LQ.\]

We can show in the same way that, if on \(AB\) we lay off the segment \(DE\) from \(C\) to \(F\) on the other side of \(C\), or again make
\[FD=\frac{1}{2}AB\]
and drop from \(F\) to \(CQ\) the perpendicular \(FK\), then \(FP=KQ\). But since \(FC=CS\), we also have \(KC=CL\), and hence
\[FP+SP=KQ+LQ=2CQ=AB\]
which is the property to be proved for the foci \(F\) and \(S\).

\selectlanguage{english}\frenchspacing
\UnitStart{3}{No. 3}{3. A New and Easy Derivation of the Variations Undergone by the Elements of the Perturbed Motion of … (1844)}
\Source{Leipzig, 1844; \emph{Crelle’s Journal}~32 (1846). \emph{Gesammelte Werke}~IV (1887), pp.~325--342}
\PaperTitle{\NFolio{MB4}{325}A New and Easy Derivation of the Variations Undergone by the Elements of the Perturbed Motion of the Planets.}
\Center{[Crelle's Journal, vol. 32, pp. 106--118. 1844.]}
\NFolio{MB4}{326}\Sp{August Ferdinand Möbius}, the designated full professor, most respectfully invites you by this program to a public lecture \emph{on the structure of our solar system}, to be given in his native language in the university hall at Leipzig at eleven o'clock on the twenty-fourth of October, 1844, on taking up the duties of his full professorship. Printed in Leipzig by C. P. Melzer.

\ShortRule
\NFolio{MB4}{327}Everyone familiar with astronomical calculations knows that there are two methods of taking into account the mutual perturbations of celestial bodies. The first, called the \emph{method of absolute perturbations}, supplies formulas expressing the polar coordinates of the perturbed body, namely its longitude, latitude, and radius vector, in terms of time and constant quantities. To find the position of the body at a given time, all that is needed is to substitute that particular value of the time into these general formulas. But such formulas can be worked out with sufficient precision only if the eccentricity and inclination of the perturbed body's orbit are small, as is the case only for the major planets and their satellites. So for the minor planets and for comets one generally uses another method, known as the \emph{method of special perturbations}, although in our own time the illustrious \Name{Hansen} has made a successful attempt to apply the first method to the perturbations of these bodies as well\Fn{\Sp{Hansen}, \emph{Ermittelung der absoluten Störungen in Ellipsen von beliebiger Excentricität und Neigung}\Qm{20}. Gotha 1843. [\emph{Mémoire sur le calcul des perturbations qu'éprouvent les comètes}\Qm{21}, Paris prize essay 1846, and three further papers \emph{über die Berechnung der absoluten Störungen der kleinen Planeten}\Qm{22} 1856, 57, 59, together with the \emph{Tafeln der Egeria}\Qm{23} 1867, in the \emph{Schriften der K. Sächs. Gesellschaft der Wissenschaften zu Leipzig}.]}\Qt{20}{``Determination of the Absolute Perturbations in Ellipses of Arbitrary Eccentricity and Inclination''}\Qt{21}{``Memoir on the Calculation of the Perturbations Undergone by Comets''}\Qt{22}{``on the calculation of the absolute perturbations of the minor planets''}\Qt{23}{``Tables of Egeria''}.

This second method rests on the following consideration. If the disturbing force were suddenly to cease, the perturbed body would continue around the primary body, say a planet around the Sun, in elliptic motion according to Kepler's laws, fully determined by the last bit of the former orbit. Since the impulses of that force recur continuously, however, the elements of the elliptic motion that the body tends to follow at any given moment are continually changing. The second method therefore aims to derive the elliptic elements at one moment from those that held at an earlier moment. From the later elements, the body's position at that time can be calculated by the familiar rules \NFolio{MB4}{328}for elliptic motion. Now if the two moments were very close together, all that would be needed would be to derive the differential formulas giving the variations in the elements of elliptic motion produced, so to speak, by a single impulse of the disturbing force. But the interval often spans years, sometimes indeed a long series of years, so these differential formulas must be integrated from the earlier moment to the later one. The formulas are too complicated for this integration to be carried out directly, and it must therefore be done by what is called mechanical quadrature.

The great geometer \Name{Euler} laid the first foundations of both methods. In particular, he worked out the differential formulas for calculating the variations of the elements by the second method in a paper included in vol. XII of the \emph{Nov. Comment. Petrop.} for 1768, \emph{Methodus facilis motus corporum coelestium utcunque perturbatos ad rationem calculi astronomici revocandi}. Others have since derived the same formulas in various ways, though in a slightly altered form, among them \Name{Lagrange}, \Name{Laplace}, and \Name{Bessel}. Most recently, \Name{Encke} gave them in the \emph{Ephemerides Berolinenses} for 1837, in the form in which \Name{Gauss} had once communicated them to him. Now that I have had this occasion to write, I have set out the same formulas once more because, while working on the book I published last year (\emph{Die Elemente der Mechanik des Himmels etc.}\Qm{24}\Qt{24}{``The Elements of Celestial Mechanics''}), I came upon a way of arriving at them more simply and easily, at least as it seems to me, than by the methods others have followed.

After deriving these formulas, by way of an epilogue I investigated the variation in the position of the center of the perturbed ellipse. As I showed at the end of that book, the variations of the elements of motion can be derived very easily from the variation of the center. And in orbits of small eccentricity there is a remarkable connection between the direction of the disturbing force and the direction in which the center moves. So it seemed worth my while to use analytical formulas to determine more accurately that variation of the center which I investigated in the passage cited by elementary geometry alone and by approximation. But let me come to the matter itself and set it out so that even those less familiar with calculations in physics and astronomy can easily understand it.

\SecKey{3-s1}§ 1. Let \(S\) and \(P\) be the positions of the Sun and the planet. We take the planet at first to be free of perturbations and therefore to be moving in an ellipse, \NFolio{MB4}{329}with the Sun at one focus. Let \(F\) be the other focus. If we set the semimajor axis of the ellipse \(=a\), the eccentricity \(=e\), the longitude of perihelion measured in the plane of the orbit \(=\omega\) and hence the longitude of the point \(F\) \(=\omega+180^{\circ}\), the true longitude of the planet in the orbit \(=l\), and the planet's radius vector \(=r\), the sides of the triangle \(SFP\) will be
\[SF=2ae,\quad SP=r,\quad FP=2a-r\]
by the well-known property of the ellipse, and the angle will be
\[PSF=\omega+180^{\circ}-l\]
Hence
\[(2a-r)^{2}=4aaee+rr-4aer\cos(\omega+180^{\circ}-l)\]
which easily reduces to
\[\EqKey{en-eq-1276-1}a(1-ee)=r+er\cos(l-\omega)\tag{1}\]
or, if we set
\[\EqKey{en-eq-1276-2}a(1-ee)=p\tag{2}\]
where the line \(p\) is the third proportional to the semimajor and semiminor axes and is called the semiparameter of the ellipse, we have
\[\EqKey{en-eq-1276-1S}\frac{p}{r}=1+e\cos(l-\omega).\tag{1*}\]

For brevity, also set
\[\EqKey{en-eq-1277-3}e\cos(\omega+180^{\circ}-l)=-e\cos(l-\omega)=x\tag{3}\]
\[\EqKey{en-eq-1277-4}e\sin(\omega+180^{\circ}-l)=+e\sin(l-\omega)=y\tag{4}\]
so that \(ax\) and \(ay\) are the projections of the line \(ae\) drawn from the Sun to the center of the ellipse, one onto the radius vector and the other onto a line normal to the radius. Formula \Go{en-eq-1276-1S}{(1*)}, which gives the polar equation of the ellipse, then becomes
\[\EqKey{en-eq-1277-1SS}\frac{p}{r}=1-x.\tag{1**}\]

\SecKey{3-s2}§ 2. Having found the relation between the planet's polar coordinates \(r\) and \(l\), let us find the differential quotients \(\frac{dr}{dt}\) and \(\frac{dl}{dt}\), or the velocities with which these coordinates change as time \(t\) goes on. First, the relation between these velocities, which we will call \(r_{\prime}\) and \(l_{\prime}\)\Fn{In \emph{Elementa mech. coel.} \Go{en-1-s43}{§ 43} we wrote \(r'\) and \(l'\).}, follows at once by differentiating formula \Go{en-eq-1276-1S}{(1*)}.
\[\EqKey{en-eq-1278-5}\frac{pr_{\prime}}{rr}=e\sin(l-\omega)\cdot l_{\prime}=yl_{\prime}.\tag{5}\]

To find each of the velocities separately, however, we must also use Kepler's second law, which says that the areas swept out by the radius vector \NFolio{MB4}{330}are proportional to the time. For it follows from elementary geometry that the sector swept out by the radius in the short interval \(dt\) has the area \(=\frac{1}{2}rrdl\). Thus, if we denote the ratio of the circumference to the diameter by \(\pi\) and the planet's mean motion by \(n\), the area of the ellipse is \(=\pi a\sqrt{ap}\) and the planet's period of revolution is \(=\frac{2\pi}{n}\), and Kepler's law gives us the proportion
\[\frac{1}{2}rrdl:\pi a\sqrt{ap}=dt:\frac{2\pi}{n}\]
from which it follows that
\[rrl_{\prime}=na\sqrt{ap}\]
and if we further put
\[\EqKey{en-eq-1279-6}\mu=nna^{3}\tag{6}\]
we have
\[\EqKey{en-eq-1279-7}l_{\prime}=\frac{\sqrt{\mu p}}{rr}\tag{7}\]
and, substituting this value of \(l_{\prime}\) in \Go{en-eq-1278-5}{(5)},
\[\EqKey{en-eq-1279-8}r_{\prime}=\sqrt{\frac{\mu}{p}}\cdot y.\tag{8}\]

It is also known from elementary celestial physics that
\[\EqKey{en-eq-1280-9}nna^{3}=K(M+m)\tag{9}\]
where \(M\) and \(m\) denote the masses of the Sun and the planet, and \(K\) denotes the accelerating force with which a body of mass \(=1\) attracts another body at a distance \(=1\) from it.

\SecKey{3-s3}§ 3. If the elements of motion \(a\), \(n\), \(e\), \(\omega\) and one of the coordinates \(r\) and \(l\) are given, the formulas derived so far allow us to calculate the other coordinate and the velocities \(r_{\prime}\) and \(l_{\prime}\). Conversely, these same formulas allow us to determine the elements of motion if both coordinates and their velocities are given at a particular moment and the quantity \(\mu\) is assumed known. For then we find \(p\) from \Go{en-eq-1279-7}{(7)}, \(x\) from \Go{en-eq-1277-1SS}{(1**)}, \(y\) from \Go{en-eq-1278-5}{(5)} or \Go{en-eq-1279-8}{(8)}, \(e\) and \(\omega\) from \Go{en-eq-1277-3}{(3)} and \Go{en-eq-1277-4}{(4)} together, \(a\) from \Go{en-eq-1276-2}{(2)}, and \(n\) from \Go{en-eq-1279-6}{(6)}.

Particularly noteworthy is the formula expressing the element \(a\) in terms of \(r\), \(r_{\prime}\), and \(l_{\prime}\). From formulas \Go{en-eq-1276-2}{(2)}, \Go{en-eq-1277-3}{(3)}, \Go{en-eq-1277-4}{(4)}, and \Go{en-eq-1277-1SS}{(1**)} we get
\[\frac{p}{a}=1-ee=1-xx-yy=1-\left(1-\frac{p}{r}\right)^{2}-yy\]
and on dividing by \(p\),
\[\EqKey{en-eq-1282-10}\frac{1}{a}=\frac{2}{r}-\frac{p}{rr}-\frac{yy}{p}\tag{10}\]
\NFolio{MB4}{331}and using formulas \Go{en-eq-1279-7}{(7)} and \Go{en-eq-1279-8}{(8)} we have
\[\EqKey{en-eq-1282-11}\frac{1}{a}=\frac{2}{r}-\frac{rrl_{\prime}^{2}+r_{\prime}^{2}}{\mu}\tag{11}\]
from which follows this remarkable theorem.

\emph{To determine the semimajor axis, or mean distance of the planet from the Sun, the radius vector and the magnitude of the velocity with which the planet moves in its orbit suffice. The direction of that velocity is quite unnecessary.}

For if we resolve the planet's velocity into two others, one in the direction of the radius and the other normal to that direction, they are plainly the velocities \(r_{\prime}\) and \(rl_{\prime}\). Thus the magnitude of the planet's velocity (\(=\sqrt{(r_{\prime}^{2}+rrl_{\prime}^{2})}\)) and \(r\) together determine the element \(a\), as formula \Go{en-eq-1282-11}{(11)} tells us.

Furthermore, since an accelerating force directed normally to a body's orbit leaves the magnitude of its velocity unchanged, from the theorem just given we can also conclude the following.

\emph{The major axis of the ellipse in which the perturbed planet moves will remain unchanged in magnitude if the disturbing force is always normal to the planet's orbit.}

\SecKey{3-s4}§ 4. Suppose now that at the moment when the planet occupies the position given by the coordinates \(r\) and \(l\) and moves with a velocity fully specified in magnitude and direction by \(r_{\prime}\) and \(l_{\prime}\), it receives an infinitely small impulse from some source in a direction lying in the plane of its orbit. Because of this impulse, the velocities \(r_{\prime}\) and \(l_{\prime}\) acquire infinitely small increments \(dr_{\prime}\) and \(dl_{\prime}\). Thus the planet, which before that moment was moving in an ellipse whose elements can be calculated from \(r\), \(l\), \(r_{\prime}\), and \(l_{\prime}\) as just explained, will after the impulse begin to move in a slightly different ellipse, whose elements are to be calculated from the quantities \(r\), \(l\), \(r_{\prime}+dr_{\prime}\), and \(l_{\prime}+dl_{\prime}\) at that same moment.

We will therefore find the variations the elements of motion undergo because of the impulse if we differentiate the formulas connecting the elements to \(r\), \(l\), \(r_{\prime}\), \(l_{\prime}\) with respect to the elements and the velocities \(r_{\prime}\), \(l_{\prime}\), while leaving the coordinates \(r\), \(l\) and the quantity \(\mu\), which is constant by nature, unchanged. From \Go{en-eq-1279-7}{(7)}, \Go{en-eq-1277-1SS}{(1**)}, \Go{en-eq-1279-8}{(8)}, and \Go{en-eq-1282-11}{(11)} we thus get
\[\EqKey{en-eq-1288-12}\sqrt{\frac{\mu}{p}}dp=2rrdl_{\prime}\tag{12}\]
\[\begin{gathered} dx=-\frac{dp}{r},\quad dr_{\prime}=\sqrt{\frac{\mu}{p}}dy-\frac{1}{2}\sqrt{\frac{\mu}{p^{3}}}\cdot ydp, \\ \frac{\mu da}{aa}=2rrl_{\prime}dl_{\prime}+2r_{\prime}dr_{\prime}; \end{gathered}\]
\NFolio{MB4}{332}and on substituting the values from \Go{en-eq-1288-12}{(12)}, \Go{en-eq-1279-7}{(7)}, and \Go{en-eq-1279-8}{(8)} for \(dp\), \(l_{\prime}\), and \(r_{\prime}\) in these formulas,
\[\EqKey{en-eq-1288-13}\sqrt{\frac{\mu}{p}}dx=-2rdl_{\prime}\tag{13}\]
\[\sqrt{\frac{\mu}{p}}dy=dr_{\prime}+\frac{rry}{p}dl_{\prime}\tag{14}\]
\[\sqrt{\frac{\mu}{p}}da=2\frac{aa}{p}ydr_{\prime}+2aadl_{\prime}.\tag{15}\]

Once \(dx\) and \(dy\) have been found, the variations of the elements \(e\) and \(\omega\) can be given at once. For by \Go{en-eq-1277-3}{(3)} and \Go{en-eq-1277-4}{(4)} we have
\[ee=xx+yy,\quad \operatorname{tang}(l-\omega)=-\frac{y}{x}\]
and then by differentiation,
\[ede=xdx+ydy\tag{16}\]
\[\frac{d\omega}{\cos(l-\omega)^{2}}=\frac{xdy-ydx}{xx}\]
or
\[\EqKey{en-eq-1289-17}eed\omega=xdy-ydx.\tag{17}\]

\SecKey{3-s5}§ 5. Let us now investigate the effect of an impulse that imparts to the planet an infinitely small velocity normal to the plane of the orbit. Call it \(dw\) and take it as positive if it is directed upward, that is, northward. Combining this velocity with the velocity \(rl_{\prime}\), which lies in the plane of the orbit and is normal to the radius vector, gives a new velocity \(=rl_{\prime}\) that is likewise normal to the radius and makes with the former velocity \(rl_{\prime}\) an angle \(=\frac{dw}{rl_{\prime}}\), which for brevity we will denote by \(d\sigma\). An impulse of this kind therefore turns the plane of the orbit about the radius vector as axis through this same angle \(d\sigma\), while the velocities \(rl_{\prime}\) and \(r_{\prime}\), and hence the motion in the plane, do not change at all.

It is well known how the position of the plane of the orbit relative to some reference plane, say the plane of the ecliptic, is determined by the \emph{inclination} and the \emph{longitude of the ascending node}. Let us see, then, how much these two elements, which I will call \(\iota\) and \(\vartheta\), vary when the orbit turns through the angle \(d\sigma\). To this end, project the positions of the planet and of the ascending node before and after the impulse onto the celestial sphere, taking the Sun as center, at \(P\), \(N\), and \(N'\). Draw the three great circles \(NN'\), \(NP\), and \(N'P\), in which the sphere cuts the reference plane, the plane of the orbit before the impulse, and that same plane after it. Then the angles the circles \NFolio{MB4}{333}\(NP\) and \(N'P\) make with the circle \(NN'\)
\[=\iota\text{ and }\iota+d\iota,\text{ the angle }NPN'=d\sigma\]
Finally, if you call \(A\) the point of the reference circle \(NN'\) from which longitudes are measured on that circle, the arcs will be
\[AN=\vartheta,\quad AN'=\vartheta+d\vartheta,\text{ hence }NN'=d\vartheta\]
and the broken arc is \(AN+NP=l\), so that \(NP=l-\vartheta\).

Thus in the spherical triangle \(NN'P\) the sides are
\[NN'=d\vartheta,\quad NP=l-\vartheta\]
their opposite angles
\[=d\sigma,\quad 180^{\circ}-\iota-d\iota\]
and the third angle is \(=\iota\). Hence
\[\cos(\iota+d\iota)=\cos(d\sigma)\cos\iota-\sin(d\sigma)\sin\iota\cos(l-\vartheta)\]
and
\[\sin(\iota+d\iota):\sin(d\sigma)=\sin(l-\vartheta):\sin(d\vartheta)\]
from which it follows, neglecting higher powers of the differentials \(d\iota\) and \(d\vartheta\) as we should, that
\[\EqKey{en-eq-1292-18}d\iota=\cos(l-\vartheta)d\sigma\text{ and }d\vartheta=\frac{\sin(l-\vartheta)}{\sin\iota}d\sigma.\tag{18}\]
These formulas determine the variations that the elements \(\iota\) and \(\vartheta\) undergo because the orbit turns through the angle \(d\sigma\), or because of the impulse normal to the orbit.

One further point needs particular attention. When the position of the orbit varies, the longitude \(l\) also varies. For this is represented by the broken arc \(AN+NP\), and as the node moves from \(N\) to \(N'\) it changes to \(AN'+N'P\) and so gains the increment
\[dl=AN'-AN-(NP-N'P)\]
or, if we drop the perpendicular \(N'R\) from \(N'\) onto \(NP\),
\[dl=NN'-NR.\]
But
\[NR=NN'\cos N'NP=d\vartheta\cdot \cos\iota\]
and hence
\[dl=(1-\cos\iota)d\vartheta.\]
Finally, it is clear in itself that the same increment must be added to the longitude of the planet and to that of any other point in the plane of the orbit, and thus also to the longitude \(\omega\) of perihelion.

\SecKey{3-s6}§ 6. Now that we have shown how much the elements of elliptic motion vary if at some moment the planet's velocity changes by an infinitely small amount because of some external \NFolio{MB4}{334}cause, which we have called an impulse, it is easy to see how to investigate the effect of a force that continually perturbs the planet. For such a force, like any other accelerating force, must be understood to act in the following way. At the beginning of each element of time, the planet's velocity measured in any direction gains an increment equal to the force measured in that same direction multiplied by the element of time.

Let the position of the planet at a given moment be specified as before by \(r\) and \(l\), and the velocity it has at that moment by \(r_{\prime}\) and \(l_{\prime}\). Now resolve the force perturbing the planet at that same moment into three forces, to be called \(P\), \(Q\), \(R\), along the radius vector, in the direction normal to the radius in the plane drawn through the radius and the direction of the velocity, and in the direction normal to that plane. The velocities found by resolving the planet's velocity in those same directions, namely \(=r_{\prime}\), \(rl_{\prime}\), and \(0\), will then acquire increments \(Pdt\), \(Qdt\), and \(Rdt\) and thus become \(r_{\prime}+Pdt\), \(rl_{\prime}+Qdt\), and \(Rdt\), provided that we count the forces \(P\), \(Q\), and \(R\) as positive or negative under the same conditions under which we took the velocities \(r_{\prime}\), \(rl_{\prime}\), and \(dw\) (\Go{en-3-s5}{art. 5}) as positive or negative.

Thus during the element \(dt\) immediately before the moment in question, the planet was moving in an ellipse to be determined from the quantities \(r\), \(l\), \(r_{\prime}\), and \(l_{\prime}\). During the element \(dt\) immediately after it, the planet will move in an ellipse whose elements follow from
\[r,\quad l,\quad r_{\prime}+Pdt,\quad l_{\prime}+\frac{Q}{r}dt\]
and whose plane cuts the plane of the first ellipse along the radius vector at the angle
\[d\sigma=\frac{dw}{rl_{\prime}}=\frac{Rdt}{rl_{\prime}}\]
Hence, if the elements of the first ellipse and the auxiliary quantities that depend on them are denoted by \(p\), \(x\), \(y\), \(a\), \(e\), \(\omega\), \(\iota\), \(\vartheta\), and those of the second by \(p+dp\), \(x+dx\), \(\ldots\), the increments \(dp\), \(dx\), \(\ldots\) will be found by substituting in formulas \Go{en-eq-1288-12}{(12)}, \Go{en-eq-1288-13}{(13)}, \(\ldots\) \Go{en-eq-1289-17}{(17)}
\[Pdt\text{ and }\frac{Q}{r}dt\text{ for }dr_{\prime}\text{ and }dl_{\prime}\]
and in \Go{en-eq-1292-18}{(18)}
\[\frac{R}{rl_{\prime}}dt=\frac{rR}{\sqrt{\mu p}}dt\text{ for }d\sigma.\]

\NFolio{MB4}{335}Once this is done, if we further put, for brevity,
\[\EqKey{en-eq-1297-19}\sqrt{\frac{p}{\mu}}\cdot P=P_{1},\quad \sqrt{\frac{p}{\mu}}\cdot Q=Q_{1},\quad \sqrt{\frac{p}{\mu}}\cdot R=R_{1}\tag{19}\]
we get
\[dp=2rQ_{1}dt,\quad dx=-2Q_{1}dt,\quad dy=P_{1}dt+\frac{ry}{p}Q_{1}dt\]
\[\EqKey{en-eq-1297-20}da=2\frac{aa}{p}yP_{1}dt+\frac{2aa}{r}Q_{1}dt\tag{20}\]
\[\EqKey{en-eq-1297-21}ede=xdx+ydy=yP_{1}dt+\left(\frac{ryy}{p}-2x\right)Q_{1}dt\tag{21}\]
\[\EqKey{en-eq-1297-22}eed\omega=xdy-ydx=xP_{1}dt+\left(\frac{rx}{p}+2\right)yQ_{1}dt.\tag{22}\]

But from \Go{en-eq-1282-10}{(10)} and \Go{en-eq-1277-1SS}{(1**)} it follows that
\[\begin{gathered} \frac{ryy}{p}-2x=2-\frac{p}{r}-2x-\frac{r}{a}=\frac{p}{r}-\frac{r}{a}, \\ \frac{rx}{p}+2=\frac{r}{p}+1. \end{gathered}\]

Using these transformations and setting the true anomaly
\[l-\omega=v\]
so that
\[x=-e\cos v\text{ and }y=e\sin v\]
we get
\[da=2\frac{aae}{p}\sin v\cdot P_{1}dt+2\frac{aa}{r}Q_{1}dt\tag*{I.}\]
\[de=\sin v\cdot P_{1}dt+\frac{1}{e}\left(\frac{p}{r}-\frac{r}{a}\right)Q_{1}dt\tag*{II.}\]
\[d\omega=-\frac{1}{e}\cos v\cdot P_{1}dt+\frac{p+r}{pe}\sin v\cdot Q_{1}dt+(1-\cos\iota)d\vartheta\tag*{III.}\]
(cf. \Go{en-3-s5}{art. 5}). Finally, formulas \Go{en-eq-1292-18}{(18)} give us
\[d\iota=\frac{r}{p}\cdot\cos(l-\vartheta)\cdot R_{1}dt\tag*{IV.}\]
\[d\vartheta=\frac{r}{p}\cdot\frac{\sin(l-\vartheta)}{\sin\iota}\cdot R_{1}dt.\tag*{V.}\]

\SecKey{3-s7}§ 7. A few words are needed on how to calculate the disturbing forces \(P\), \(Q\), \(R\) that occur in these formulas. Since these forces, like the total disturbing force, are proportional to the mass of the disturbing planet and otherwise depend on the relative positions of the Sun, the perturbed planet, and the disturbing planet, they can necessarily be equated to the products \(Km'P_{0}\), \(Km'Q_{0}\), \(Km'R_{0}\). In these products \(m'\) denotes that mass, \(K\), as above, the attractive force of a unit mass on a body at a unit distance from it, and \NFolio{MB4}{336}\(P_{0}\), \(Q_{0}\), \(R_{0}\) are quantities that depend only on the coordinates of the perturbed and disturbing planets. Taking these functions as given\Fn{Set the radius vector of the disturbing planet \(=r'\), its longitude measured in the orbit of the perturbed planet \(=l'\), and its latitude referred to that same orbit \(=b'\), and let
\[\sqrt{[r^{2}+r'^{2}-2rr'\cos b'\cos(l-l')]}=\varrho\]
which is the distance between the two planets. Then
\[\begin{aligned} P_{0}&=\left(\frac{1}{\varrho^{3}}-\frac{1}{r'^{3}}\right)r'\cos b'\cos(l-l')-\frac{r}{\varrho^{3}}, \\ Q_{0}&=-\left(\frac{1}{\varrho^{3}}-\frac{1}{r'^{3}}\right)r'\cos b'\sin(l-l'), \\ R_{0}&=\left(\frac{1}{\varrho^{3}}-\frac{1}{r'^{3}}\right)r'\sin b'. \end{aligned}\]
} we have
\[P_{1}=\sqrt{\frac{p}{\mu}}\cdot P=\sqrt{\frac{p}{\mu}}\cdot Km'P_{0}\]
or, since it follows from \Go{en-eq-1279-6}{(6)} and \Go{en-eq-1280-9}{(9)} that
\[\frac{K}{\sqrt{\mu}}=\frac{na\sqrt{a}}{M+m}\]
we have
\[P_{1}=\frac{m'}{M+m}na\sqrt{ap}\cdot P_{0}\]
and in the same way
\[\begin{aligned} Q_{1}&=\frac{m'}{M+m}na\sqrt{ap}\cdot Q_{0}, \\ R_{1}&=\frac{m'}{M+m}na\sqrt{ap}\cdot R_{0}. \end{aligned}\]

\SecKey{3-s8}§ 8. The variation of one element still remains to be determined, namely the mean longitude at the epoch, or, if you prefer, the time at which the planet passes through perihelion. For this we must first derive the formulas that give the planet's position in the ellipse at a given moment. The easiest way to do so is to examine the relation between \(r\) and \(r_{\prime}=\frac{dr}{dt}\), for once it has been integrated it will supply the desired relation between \(r\) and \(t\).

The relation between \(r\) and \(r_{\prime}\) is found at once by combining formulas \Go{en-eq-1279-8}{(8)} and \Go{en-eq-1282-10}{(10)}.
\[\frac{r_{\prime}^{2}}{\mu}=\frac{2}{r}-\frac{p}{rr}-\frac{1}{a}\]
And if we substitute the values from \Go{en-eq-1279-6}{(6)} and \Go{en-eq-1276-2}{(2)} for \(\mu\) and \(p\), we have
\[\EqKey{en-eq-1302-23}\frac{rrr_{\prime}^{2}}{nnaa}=2ar-aa(1-ee)-rr=aaee-(a-r)^{2}.\tag{23}\]

\NFolio{MB4}{337}In place of \(r\) let us now introduce another variable \(E\) such that
\[\EqKey{en-eq-1303-24}a-r=ae\cos E \tag{24}\]
and hence
\[\EqKey{en-eq-1303-25}aaee-(a-r)^{2}=aaee\sin E^{2} \tag{25}\]
and
\[r_{\prime}=\frac{dr}{dt}=ae\sin E\frac{dE}{dt}.\]

In this way formula \Go{en-eq-1302-23}{(23)} becomes
\[\frac{rr}{nnaa}\frac{dE^{2}}{dt^{2}}=1\]
or, by \Go{en-eq-1303-24}{(24)},
\[ndt=\frac{r}{a}dE=(1-e\cos E)dE\]
and performing the integration gives
\[n(t-t_0)=E-e\sin E\]
where \(t_0\) denotes the value of the time \(t\) at which
\[E=0,\quad \text{hence}\quad r=a(1-e)\quad \text{and}\quad l=\omega\]
as can be gathered from \Go{en-eq-1303-24}{(24)} and \Go{en-eq-1276-1}{(1)}. Thus \(t_0\) means the time when the planet passes through perihelion, and \(n(t-t_0)\) is the planet's mean motion from its passage through perihelion up to time \(t\). This motion is called the \emph{mean anomaly}. Adding it to the longitude of perihelion gives what is called the planet's \emph{mean} \emph{longitude}. So if we denote the planet's mean anomaly and mean longitude at time \(t\) by \(M\) and \(\lambda\), and its mean longitude at the epoch, that is, for \(t=0\), by \(\varepsilon\), we have
\[\EqKey{en-eq-1304-26}\begin{aligned} &\omega+M=\omega+n(t-t_0)=\lambda, \\ &\omega-nt_0=\varepsilon, \end{aligned} \tag{26}\]
and hence
\[\EqKey{en-eq-1304-27}\lambda=\varepsilon+nt \tag{27}\]
and
\[\EqKey{en-eq-1304-28}M=E-e\sin E=\varepsilon+nt-\omega. \tag{28}\]

By this formula, if the elements \(n\), \(e\), \(\varepsilon\), and \(\omega\) are known, we will be able to calculate the angle \(E\), called the \emph{eccentric anomaly}, for any time \(t\). Once this anomaly has been found, formulas \Go{en-eq-1303-24}{(24)} and \Go{en-eq-1276-1}{(1)} give us the coordinates \(r\) and \(l\) that determine the planet's position in the orbit.

\SecKey{3-s9}§ 9. To find the variation of the element \(\varepsilon\), or mean longitude at the epoch, let us first see how much the mean anomaly \(M\) changes owing to the variations of the elements \(a\) and \(e\). This anomaly is determined by \(E\) and \(e\), and therefore, by \Go{en-eq-1303-24}{(24)}, by \(r\), \(a\), and \(e\).

\NFolio{MB4}{338}Differentiating formulas \Go{en-eq-1304-28}{(28)} and \Go{en-eq-1303-24}{(24)} with respect to \(M\), \(E\), \(e\), and \(a\) gives
\[\begin{gathered} dM=(1-e\cos E)dE-\sin Ede, \\ (1-e\cos E)da=a\cos Ede-ae\sin EdE; \end{gathered}\]
and hence, after eliminating \(dE\),
\[ae\sin EdM+(1-e\cos E)^{2}da=a(\cos E-e)de.\]

Now from \Go{en-eq-1303-24}{(24)} it follows that
\[1-e\cos E=\frac{r}{a}\]
\[\cos E-e=\frac{a-r}{ae}-e=\frac{p-r}{ae}=-\frac{rx}{ae} \tag{1**}\]
and from \Go{en-eq-1303-25}{(25)} and \Go{en-eq-1302-23}{(23)} together that
\[aaee\sin E^{2}=\frac{rrr_{\prime}^{2}}{nnaa}=\frac{arryy}{p}\]
by \Go{en-eq-1279-6}{(6)} and \Go{en-eq-1279-8}{(8)}. Hence
\[\sqrt{\frac{a}{p}}\cdot ydM+\frac{r}{aa}da=-\frac{x}{e}de.\]

Substituting the values from \Go{en-eq-1297-20}{(20)} and \Go{en-eq-1297-21}{(21)} for \(da\) and \(de\) in this formula gives
\[\sqrt{\frac{a}{p}}\cdot ydM=-\left(\frac{2r}{p}+\frac{x}{ee}\right)yP_1dt-\left[2+\frac{x}{ee}\left(\frac{ryy}{p}-2x\right)\right]Q_1dt\]
or, a little more simply, if in the coefficient of \(Q_1\) we put \(ee-yy\) for \(xx\) and then \(\frac{r}{p}+1\) for \(\frac{rx}{p}+2\) (\Go{en-3-s6}{art. 6}),
\[dM=-\sqrt{\frac{p}{a}}\cdot\left(\frac{2r}{p}+\frac{x}{ee}\right)P_1dt-\sqrt{\frac{p}{a}}\cdot\frac{y}{ee}\left(\frac{r}{p}+1\right)Q_1dt.\]

\SecKey{3-s10}§ 10. Since by \Go{en-eq-1304-26}{(26)}
\[M+\omega=\lambda\]
adding the variation of the longitude of perihelion given in \Go{en-eq-1297-22}{(22)} to the variation of the mean anomaly we have just found gives the variation of the mean longitude
\[=\left[\frac{x}{ee}-\sqrt{\frac{p}{a}}\cdot\left(\frac{2r}{p}+\frac{x}{ee}\right)\right]P_1dt+\frac{y}{ee}\left(1-\sqrt{\frac{p}{a}}\right)\left(\frac{r}{p}+1\right)Q_1dt.\]

This is the variation that the mean longitude undergoes during the element of time \(dt\), arising from the simultaneous variations of the elements \(a\), \(e\), \(\omega\), as distinct from the planet's mean advance (\(=ndt\)) during that same short interval. It is from those elements and from \(r\) that the mean longitude can be derived \NFolio{MB4}{339}(cf. \Go{en-3-s8}{art. 8}). Thus if we denote this partial variation of \(\lambda\) by \((d\lambda)\) and the total variation by \(d\lambda\), we have
\[\EqKey{en-eq-1311-29}d\lambda=(d\lambda)+ndt. \tag{29}\]

This partial variation \((d\lambda)\) will also be the variation \(d\varepsilon\) of the mean longitude at the epoch, provided that, in view of the continual variation of the mean motion \(n\), we define this longitude by
\[\varepsilon=\lambda-\int_{0}^{t}ndt \tag{30}\]
in place of \(\varepsilon=\lambda-nt\) as in \Go{en-eq-1304-27}{(27)}. For this formula agrees exactly with the earlier one if the planet is unperturbed and \(n\) is therefore constant. From this formula, I say, we get by differentiation
\[d\varepsilon=d\lambda-ndt=(d\lambda)\]
by \Go{en-eq-1311-29}{(29)}, while from the earlier formula we would have had to conclude that
\[d\varepsilon=d\lambda-ndt-tdn=(d\lambda)-tdn.\]

Using this latter definition, then, we have from the formula giving the value of \((d\lambda)\),
\[\begin{aligned} d\varepsilon=&-\left[\left(1-\sqrt{\frac{p}{a}}\right)\frac{\cos v}{e}+2\sqrt{\frac{p}{a}}\cdot\frac{r}{p}\right]P_1dt \\ &+\left(1-\sqrt{\frac{p}{a}}\right)\left(\frac{r}{p}+1\right)\frac{\sin v}{e}Q_1dt, \end{aligned} \tag*{VI.}\]
to which the term \((1-\cos\iota)d\vartheta\) must be added for the reasons given above.

\SecKey{3-s11}§ 11. The principal problem of the method of perturbations under discussion is this. From the six elliptic elements of the planet given at some time \(t_0\), say \(a_0\), \(e_0\), \(\omega_0\), \(\iota_0\), \(\vartheta_0\), \(\varepsilon_0\), and from \(p_0\), \(n_0\), which depend on them, find the elliptic elements \(a_1\), \(e_1\), \(\omega_1\), etc., at some other time \(t_1\). Then use them to calculate the position of the planet at time \(t_1\). To solve this problem, first integrate the expressions I, II, \(\ldots\) VI, which we derived for \(da\), \(de\), \(\ldots\) \(d\varepsilon\), from \(t=t_0\) to \(t=t_1\). This gives the differences \(a_1-a_0\), \(e_1-e_0\), etc.

Now to find the position of the planet at time \(t_1\) from the elements \(a_1\), \(e_1\), \(\ldots\) thus found, we must first find the mean longitude \(\lambda_1\) at the same time. Since this longitude is
\[\lambda_1=\varepsilon_1+\int_{t_0}^{t_1}ndt\]
we still have a double integration to do. For we have \NFolio{MB4}{340}\[n=n_0+\int_{t_0}^{t}\frac{dn}{dt}dt\]
and hence
\[\int_{t_0}^{t_1}ndt=n_0(t_1-t_0)+\int_{t_0}^{t_1}dt\int_{t_0}^{t}\frac{dn}{dt}dt.\]

The expression for \(dn\) needed for this follows at once from differentiating formula \Go{en-eq-1279-6}{(6)} and using I.
\[dn=-\frac{3}{2}\frac{n}{a}da=-3\frac{ane}{p}\sin v\cdot P_1dt-3\frac{an}{r}Q_1dt.\]

Once the mean longitude \(\lambda_1\) has been found in this way, the radius vector and true longitude can be found as indicated in \Go{en-3-s8}{art. 8}. The integrations indicated cannot actually be carried out. This is not the place to say how to perform them by mechanical quadratures.

\SecKey{3-s12}§ 12. To conclude what I have said so far about the variations of the elements, let me add a few words about the relations between these variations. Although none of the six elements of elliptic motion depends on the rest, there are still relations between the variations caused by an impulse. The reason is that the two ellipses in which the planet moves before and after the impulse share a focus, the Sun, and also a point, the position the planet occupies at the instant of the impulse.

To look into this further, it helps to recall first a lemma that follows directly from the construction of the ellipse. An ellipse is completely determined if its two foci \(S\) and \(F\) and any point \(P\) on its circumference can be taken as given. Accordingly, with the Sun at \(S\) and the planet at \(P\) at the instant of the impulse, and with the other focus at \(F\) before the impulse and \(F'\) after it, the orbit before the impulse will be known from \(S\), \(P\), \(F\), and the orbit after it from \(S\), \(P\), \(F'\). Thus the variation of the orbit will be given by the variation of the focus as it moves from \(F\) to \(F'\), and so by the variations of the three coordinates determining the point \(F\) in space. From these three variations, then, we can derive the variations of the six elements. We finally conclude that the remaining three of the six variations depend on three of them, though not on just any three. The same thing also follows from the fact that the variations \(da\), \(de\), \(d\omega\), \(d\varepsilon\) depend only on \(dr_{\prime}\), \(dl_{\prime}\), and the variations \(d\iota\), \(d\vartheta\) on \(d\sigma\) alone.

\SecKey{3-s13}§ 13. Since the variations of the six elements can be found from the variations of the coordinates of the focus \(F\), it will not be out of place to find expressions for these three variations, or indeed for the variations \NFolio{MB4}{341}of the coordinates of the center of the ellipse, which are plainly half as large. Take three coordinate axes with a common origin at the Sun. The first is in the direction of the radius vector, the second is in the plane of the orbit and normal to the radius, and the third is normal to the plane itself. Relative to these axes the three coordinates of the center of the orbit are \(ax\), \(ay\), \(0\) (cf. \Go{en-3-s1}{art. 1}). The variations of the center of the orbit along the first and second axes are thus
\[adx+xda\quad \text{and}\quad ady+yda\]
or, substituting the values from \Go{en-3-s6}{art. 6} for \(dx\), \(dy\), \(da\),
\[\begin{aligned} d\cdot ax&=2\frac{ax\cdot ay}{p}P_1dt-2a\left(1-\frac{ax}{r}\right)Q_1dt, \\ d\cdot ay&=\left(a+2\frac{ay\cdot ay}{p}\right)P_1dt+\left(\frac{2a}{r}+\frac{r}{p}\right)ayQ_1dt. \end{aligned}\]

The variation parallel to the third axis follows without difficulty from \Go{en-3-s5}{art. 5}. For in the short interval \(dt\) the plane of the orbit turns through the angle \(d\sigma\) about the radius vector, and the center of the orbit is at a distance (\(=ay\)) from the radius. So during this interval \(dt\) the center of the orbit will move through the small distance \(=ayd\sigma\) in the direction normal to the plane. Thus if for symmetry we express this small distance by \(d\cdot az\), since
\[d\sigma=\frac{Rr}{\sqrt{\mu p}}dt=\frac{r}{p}R_1dt\]
(\Go{en-3-s6}{art. 6}), we have
\[d\cdot az=\frac{r}{p}ayR_1dt.\]

\SecKey{3-s14}§ 14. The values just given for \(d\cdot ax\) and \(d\cdot ay\) lead to some rather remarkable consequences when the eccentricity of the orbit is very small. For if the eccentricity is neglected altogether, these values take the very simple forms
\[d\cdot ax=-2aQ_1dt,\quad d\cdot ay=aP_1dt\]
or, since by \Go{en-eq-1297-19}{(19)}
\[P_1=\sqrt{\frac{p}{\mu}}\cdot P,\quad Q_1=\sqrt{\frac{p}{\mu}}\cdot Q\]
and with the eccentricity neglected, by \Go{en-eq-1279-6}{(6)},
\[\sqrt{\frac{p}{\mu}}=\sqrt{\frac{a}{\mu}}=\frac{1}{na}\]
we have
\[nd\cdot ax=-2Qdt,\quad nd\cdot ay=Pdt.\]

\NFolio{MB4}{342}To make it easier to understand what these formulas say, set the velocity with which the center of the ellipse moves \(=u\), the disturbing force \(=T\), and the angles that the directions of \(u\) and \(T\) make with the radius vector \(=v\) and \(\tau\). Finally suppose the direction of the disturbing force, and hence that of the velocity \(u\) as well, lies in the plane of the orbit itself. Then
\[\begin{gathered} d\cdot ax=u\cos v\cdot dt,\quad d\cdot ay=u\sin v\cdot dt, \\ P=T\cos\tau,\quad Q=T\sin\tau, \end{gathered}\]
and these formulas become
\[nu\cos v=-2T\sin\tau,\quad nu\sin v=T\cos\tau\]
or, if we set \(\tau+90^{\circ}=\tau'\),
\[nu\cos v=2T\cos\tau',\quad nu\sin v=T\sin\tau'.\]

From this we see first that if we set the angle \(\tau'\) \(=0\), \(=90^{\circ}\), \(180^{\circ}\), or \(270^{\circ}\), then the angle \(v\) will have the same value. For any other value of \(\tau'\), the value of \(v\) will differ from it, but the two angles will still fall in the same quadrant, and their difference will never exceed \(19^{\circ}\,28'=\operatorname{arc}(\operatorname{tang}=\frac{1}{2}\sqrt{\frac{1}{2}})\). For this is the greatest possible difference between the angles \(\tau'\) and \(v\) linked by the equation
\[2\operatorname{tang} v=\operatorname{tang}\tau'\]
From this follows the theorem I gave on p. 315 of ``\emph{Elementa mechanicae coelestis}''.

\emph{The direction in which the center of an orbit of small eccentricity moves deviates little from the direction of the disturbing force turned forward through a quadrant. The angle of deviation is at most nineteen and a half degrees.}

Finally, the same formulas show the following.

\emph{The velocity with which the center moves reaches its maximum value}, \(=\frac{2T}{n}\), at \(\tau=90^{\circ}\) \emph{and} \(270^{\circ}\), that is, \emph{when the disturbing force is normal to the radius vector. It reaches its minimum value, equal to half the maximum}, \(=\frac{T}{n}\), at \(\tau=0\) and \(180^{\circ}\), that is, \emph{when the disturbing force is directed along the radius. The ratio of this minimum value to the disturbing force is the same as that of the planet's distance from the Sun \((a)\) to the planet's velocity \((na)\).}

Leipzig, 1844.

\selectlanguage{english}\frenchspacing
\UnitStart{4}{No. 4}{4. On Calculating Occultations of Fixed Stars by Planets (1815)}
\Source{Leipzig, 1815. \emph{Gesammelte Werke}~IV (1887), pp.~343--379}
\PaperTitle{\NFolio{MB4}{343}On Calculating Occultations of Fixed Stars by Planets.}
\Center{[Astronomical dissertation presented by \Sp{August Ferdinand Möbius}, Doctor of Philosophy, Master of Liberal Arts. Leipzig, C. H. Reclam, 1815.]}
\NFolio{MB4}{344}By the happiest chance I was awarded the stipend that \Sp{Kregel von Sternbach}, a most generous supporter of mathematical and especially astronomical studies, bequeathed for the sake of those very studies. The years in which I benefited from his generosity have now passed. One of them, set aside for astronomical travel in accordance with the wishes of the most generous testator, I spent in Göttingen, where the celebrated \Sp{Gauss}, a man I hold in the highest esteem, directed my studies (in 1813). It now falls to me to publish a short work in which I give an account of my progress.

This little work is offered as a token of deep gratitude to the most distinguished Faculty of Philosophy of the University of Leipzig by

\Right{\Sp{the author}.}
\SecKey{4-s1}\NFolio{MB4}{345}§ 1. Occultations of fixed stars by planets clearly belong among the same celestial phenomena as occultations of fixed stars by the Moon, transits of the Moon and the inferior planets across the Sun's disk, and the like. For in all these appearances two celestial bodies, observed from the surface of the Earth, seem to reach one and the same place in the sky. From observations of the former occultations we may therefore expect the same advantages that the latter phenomena have long been known to afford. They allow us to determine terrestrial longitudes, correct the elements of the occulting planet, and above all learn the planetary parallaxes. Everyone who pursues this science knows very well how much these parallaxes matter to astronomy as a whole, and how far we still are from determining them with sufficient rigor. Occultations of fixed stars by planets can plainly be observed with by far the greatest certainty, since the planets' disks are small and at the same time precisely bounded. They may therefore be deemed worthy of particular care and attention from astronomers. It may seem all the more surprising that, although many conjunctions of fixed stars and planets have been observed, the occultations themselves, which alone can yield the greatest advantages of all, seem nowhere to have been observed as yet, at least so far as we know. The rarity of their occurrence, however, may almost entirely excuse this apparent neglect. In view, then, of the many advantages that recommend occultations of this kind, and lest future occurrences escape the eyes of observers, anyone who attempts to find the times of occultations for each planet and each fixed star, at least for the principal stars, must certainly be thought to have undertaken a highly commendable task. To make at least some contribution ourselves, we have taken this welcome opportunity to develop a more general theory of these occultations, and in particular to give a method for finding the times when a given planet occults a given fixed star. Finally, we have added some examples of fixed stars to be occulted by Venus to show how the method is used.

\SecKey{4-s2}\NFolio{MB4}{346}§ 2. It is clear, however, that a given planet cannot occult just any fixed star. Each planet has its own zodiac, or zone on the celestial sphere, whose limits it is never seen from the Earth to cross on either side. To avoid uncertainty, then, when choosing fixed stars, as to whether a given planet will ever actually occult them, we must first of all find the limits of the occulting planet, or its greatest and least latitudes for any given geocentric longitude. A calculation carried far enough would of itself settle the question, but often we would have started it to no purpose. For this purpose the great \Sp{Gauss} gave a formula as brief as it is elegant (\emph{Monatl. Corresp. Bd. X. Ueber die Grenzen der geometrischen Oerter der Planeten}). Denote the eccentricity, semiparameter, and heliocentric distance of the aphelion from the ascending node for the Earth's orbit by \(e'\), \(k'\), \(g'\), and the same elements for the planet by \(e\), \(k\), \(g\). Then the planet's distances from that same node \(=t\) can be found from the Earth's heliocentric distances from the ascending node \(=t'\), or vice versa, by the formula
\[\frac{k'}{\cos t'-e'\cos g'}=\frac{k}{\cos t-e\cos g}\]
Combining these heliocentric positions of the Earth and the planet then gives geocentric latitudes of the planet that are the maxima and minima at the corresponding geocentric longitudes.

\SecKey{4-s3}§ 3. Once the planet's limits have been found in this way and the fixed stars that fall within them properly selected, let us proceed to the method of calculating their occultations itself. First, since the times of the occultations are still unknown, let us place the observer at the center of the Earth, remove the perturbations of the orbits, and remove all deviations of light as well, so that the centers of the Earth and the planet describe perfect ellipses about the Sun and appear to do so. Once these assumptions are in place, it is immediately clear that if a fixed star is ever observed from the Earth behind the planet, the same occultation will occur again whenever the Earth and the planet are observed simultaneously in the same positions in their orbits as when the first occultation occurred. First, then, we must determine these relative positions of the Earth and the planet in their orbits. Then we must find the times when both bodies are in the positions found above at once. These are the matters we will try to explain in the following two sections.

\ShortRule
\NFolio{MB4}{347}\Head{\HeadMark{4-h1337}{Section One. Determining the Positions the Earth and the Planet Must Occupy to Occult a Fixed Star}Section One.\NL Determining the Positions the Earth and the Planet Must Occupy to Occult a Fixed Star.}
\SecKey{4-s4}§ 4. Imagine a cone whose base is the orbit of the planet and whose vertex is the center of the fixed star. The surface of this cone will cut the plane of the Earth's orbit, or the ecliptic, in one straight line, in two straight lines, or in an ellipse or even a circle, according as the star lies in the extended plane of the planet's orbit, in which case the cone itself becomes a plane, in the plane of the Earth's orbit, or elsewhere. No other conic section can occur, for on account of the fixed star's immense distance from our solar system, the cone must simply be taken as a cylinder. These lines, in turn, will cut the Earth's orbit itself either nowhere, at two points, or at four points, as is evident enough from the theory of conic sections. Now for either a conjunction or an opposition of the fixed star and the planet, three points, namely the centers of the Earth, the fixed star, and the planet, must lie on one and the same straight line. In a conjunction the center of the planet must be between the other two, and in an opposition the center of the Earth must be between them. For the same reason the generators of that cone are the loci of conjunctions and oppositions. So if the cone's surface nowhere cuts the Earth's orbit, there is never a conjunction or an opposition. But if it does cut the orbit, these appearances can indeed be observed, provided that the Earth is at one of the points of intersection and the planet lies on the generator of the cone that passes through that point. A conjunction further requires that the latitudes of the fixed star and the planet be both north or both south. An opposition requires that they lie on opposite sides of the ecliptic.

\SecKey{4-s5}§ 5. Leaving aside the cases where the fixed star appears in the extended plane of the orbit of either the Earth or the planet, which we will treat separately below, let us for now add a few words on the elliptic projection of the planetary orbit onto the plane of the ecliptic by the surface of the cone. These observations can considerably ease the calculations that we will shortly base on these geometrical inquiries. The line of nodes cuts the orbit of the planet into two parts, in one of which the planet has a north latitude and in the other a south latitude. So this same line \NFolio{MB4}{348}in the plane of the ecliptic will separate the points of conjunction for any fixed star from those that give oppositions. To get a still clearer idea of how these points lie relative to one another, let us suppose, what is not far from the truth, that the orbits of the Earth and the planet are circles with the Sun at their common center. The projection of the planet's orbit onto the plane of the ecliptic by the cone, or rather by the cylinder, will then be an ellipse whose center likewise coincides with the center of the Sun. This ellipse will either have no point in common with the circular orbit of the Earth, touch it at two points separated by half the circumference, or cut it at four points opposite one another in pairs across a diameter. Evidently the same happens if the Earth's orbit is similarly projected onto the plane of the planet's orbit. Hence even when the eccentricities of the Earth and the planet are allowed for, the four points of intersection will be so arranged that in either orbit they are paired off at about half a circumference from one another. If there is a conjunction at one of a pair, there is an opposition at the other. Thus two points of conjunction fall on one side of the line of nodes, and two points of opposition on the other. But if two points of conjunction or two of opposition come together, the other two will likewise coincide, be absent altogether, or be close together. Lastly, a point of conjunction can coincide with a point of opposition only on the line of nodes itself, in which case the other two must coincide on the same line.

\SecKey{4-s6}§ 6. Having made these general observations about the positions the Earth and the planet must occupy to occult a fixed star, let us now see how to calculate those positions from the given elements of the Earth's and the planet's orbits and the given longitude and latitude of the fixed star. For this purpose take a system of three axes intersecting at right angles at the center of the Sun. Two of them, \(x\), \(y\), are to lie in the plane of the ecliptic. The positive part of the third, \(z\), passes through the north pole of the ecliptic, and the negative part through the south pole. Now denote the coordinates of the fixed star parallel to these axes by \(X\), \(Y\), \(Z\), the coordinates of the planet's orbit by \(x\), \(y\), \(z\), and finally the coordinates of that same orbit projected onto the ecliptic by the cone by \(\xi\), \(\eta\). The latter are determined from the former by
\[\xi=\frac{xZ-zX}{Z-z},\quad \eta=\frac{yZ-zY}{Z-z}\]
or rather, since \(z\) is quite negligible compared with \(Z\) on account of the immense distance of the fixed star from the Sun, by
\[\xi=x-z\frac{X}{Z},\quad \eta=y-z\frac{Y}{Z}.\]
\NFolio{MB4}{349}Let \(x'\), \(y'\) be the coordinates of the Earth's orbit. The points where the projected orbit cuts this orbit will be determined by the equations \(x'=\xi\), \(y'=\eta\), or
\[\EqKey{en-eq-1340-1}x'=x-z\frac{X}{Z},\quad y'=y-z\frac{Y}{Z} \tag{1}\]
These equations contain only two unknown quantities, the argument of the Earth's position in the coordinates \(x'\), \(y'\) and the argument of the planet's position in \(x\), \(y\), \(z\). Thus the positions the Earth and the planet must occupy for a conjunction or opposition to occur can be found by solving those equations.

\SecKey{4-s7}§ 7. The eccentric anomalies are the most suitable arguments for the positions, since they allow the coordinates of a position in the orbit to be given in a particularly neat form. For if we put
\[\begin{array}{ll} \text{semimajor axis of the Earth's orbit} & =1, \\ \text{eccentricity} & =\sin\varphi', \\ \text{eccentric anomaly of the Earth} & =E'; \end{array}\]
and further, to give the Earth's coordinates the shortest possible form, take the axis of positive \(x\) through the perihelion of the Earth's orbit, whose longitude we will call \(\pi'\), and the axis of positive \(y\) toward a point \(90^{\circ}\) away from the first in the order of the signs, we plainly have
\[\EqKey{en-eq-1341-2}\begin{aligned} x'&=\cos E'-\sin\varphi', \\ y'&=\cos\varphi'\sin E'. \end{aligned} \tag{2}\]
The coordinates of the planet, with its eccentric anomaly denoted by the letter \(E\), can be expressed as follows.
\[\EqKey{en-eq-1341-3}\begin{aligned} x&=\alpha\sin E+\alpha'\cos E-\alpha'', \\ y&=\beta\sin E+\beta'\cos E-\beta'', \\ z&=\gamma\sin E+\gamma'\cos E-\gamma'', \end{aligned} \tag{3}\]
Here the quantities \(\alpha\), \(\alpha'\), \(\alpha''\), \(\beta\), \(\ldots\) depend on the longitude of the Earth's perihelion \(=\pi'\) and the elements of the planet's orbit. Specifically, if we put
\[\begin{array}{ll} \text{semimajor axis of the planet's orbit} & =a, \\ \text{eccentricity} & =\sin\varphi, \\ \text{longitude of perihelion} & =\pi, \\ \text{longitude of the ascending node} & =\ascnode, \\ \text{inclination of the orbit to the ecliptic} & =i, \end{array}\]
\NFolio{MB4}{350}the expressions are as follows\Fn{These expressions are easily found from the formulas that the celebrated \Sp{Gauss} gave for the same coordinates in \emph{Theoria mot. corp. coel.}\Qm{25} art. 53.
\[\begin{aligned} x&=r\cos(N-\ascnode)\cos u+r\cos i\sin(N-\ascnode)\sin u, \\ y&=r\cos i\cos(N-\ascnode)\sin u-r\sin(N-\ascnode)\cos u, \\ z&=r\sin i\sin u, \end{aligned}\]
Substitute \(\pi'\) and \(v+\pi-\ascnode\) for \(N\) and \(u\) (\(v\) denoting the true anomaly), then put \(a\cos\varphi\sin E\) and \(a\cos E-a\sin\varphi\) for \(r\sin v\) and \(r\cos v\). See art. 58 of the work cited.}\Qt{25}{``Theory of the Motion of the Heavenly Bodies''}.
\[\EqKey{en-eq-1341-4}\begin{aligned} \alpha&=a\cos\varphi\{\sin(\pi'-\ascnode)\cos(\pi-\ascnode)\cos i-\cos(\pi'-\ascnode)\sin(\pi-\ascnode)\}, \\ \alpha'&=a\{\sin(\pi'-\ascnode)\sin(\pi-\ascnode)\cos i+\cos(\pi'-\ascnode)\cos(\pi-\ascnode)\}, \\ \alpha''&=a\sin\varphi\{\sin(\pi'-\ascnode)\sin(\pi-\ascnode)\cos i+\cos(\pi'-\ascnode)\cos(\pi-\ascnode)\}, \\ \beta&=a\cos\varphi\{\cos(\pi'-\ascnode)\cos(\pi-\ascnode)\cos i+\sin(\pi'-\ascnode)\sin(\pi-\ascnode)\}, \\ \beta'&=a\{\cos(\pi'-\ascnode)\sin(\pi-\ascnode)\cos i-\sin(\pi'-\ascnode)\cos(\pi-\ascnode)\}, \\ \beta''&=a\sin\varphi\{\cos(\pi'-\ascnode)\sin(\pi-\ascnode)\cos i-\sin(\pi'-\ascnode)\cos(\pi-\ascnode)\}, \\ \gamma&=a\cos\varphi\cos(\pi-\ascnode)\sin i, \\ \gamma'&=a\sin(\pi-\ascnode)\sin i, \\ \gamma''&=a\sin\varphi\sin(\pi-\ascnode)\sin i. \end{aligned} \tag{4}\]
Finally, if we call the longitude of the fixed star measured from the Earth's perihelion \(l\) and its latitude \(b\), we have
\[\begin{aligned} \frac{X}{Z}&=\cot b\cos l, \\ \frac{Y}{Z}&=\cot b\sin l. \end{aligned} \tag{5}\]

\SecKey{4-s8}§ 8. Substituting these coordinate values into equations \Go{en-eq-1340-1}{(1)} gives
\[\begin{aligned} \cos E'-\sin\varphi'&=\alpha\sin E+\alpha'\cos E-\alpha'' \\ &-\{\gamma\sin E+\gamma'\cos E-\gamma''\}\cot b\cos l, \\ \cos\varphi'\sin E'&=\beta\sin E+\beta'\cos E-\beta'' \\ &-\{\gamma\sin E+\gamma'\cos E-\gamma''\}\cot b\sin l, \end{aligned}\]
and these equations can conveniently be reduced to the forms
\[\EqKey{en-eq-1342-6}\begin{aligned} \cos E'&=A\sin E+A'\cos E-A'', \\ \sin E'&=B\sin E+B'\cos E-B'', \end{aligned} \tag{6}\]
by setting \NFolio{MB4}{351}\[\EqKey{en-eq-1342-7}\begin{aligned} A&=\alpha-\gamma\cot b\cos l, \\ A'&=\alpha'-\gamma'\cot b\cos l, \\ A''&=\alpha''-\gamma''\cot b\cos l-\sin\varphi', \\ B&=\frac{\beta}{\cos\varphi'}-\frac{\gamma}{\cos\varphi'}\cot b\sin l, \\ B'&=\frac{\beta'}{\cos\varphi'}-\frac{\gamma'}{\cos\varphi'}\cot b\sin l, \\ B''&=\frac{\beta''}{\cos\varphi'}-\frac{\gamma''}{\cos\varphi'}\cot b\sin l. \end{aligned} \tag{7}\]

\SecKey{4-s9}§ 9. If we are to investigate occultations of several fixed stars by the same planet, the coefficients \(A\), \(A'\), \(A''\), \(B\), \(B'\), \(B''\) in equations \Go{en-eq-1342-6}{(6)} can certainly be calculated easily by formulas \Go{en-eq-1342-7}{(7)}, since the quantities \(\alpha\), \(\alpha'\), \(\ldots\) retain the same values for the same planet. But if these values have yet to be found and we are looking for occultations of only one or a few fixed stars by the planet, it is better to derive the values of the coefficients \(A\), \(A'\), \(\ldots\) directly from the elements of the Earth and the planet, leaving out the auxiliary quantities \(\alpha\), \(\alpha'\), \(\ldots\). This can be done by the following formulas.
\[\begin{aligned} \cot b\cos l&=m\sin\mu, \\ \sin(\pi'-\ascnode)&=m\cos\mu, \\ \cos(\pi'-\ascnode)&=s\sin\sigma, \\ m\cos(i+\mu)&=s\cos\sigma, \\ \cot b\sin l&=n\sin\nu, \\ \cos(\pi'-\ascnode)&=n\cos\nu, \\ \sin(\pi'-\ascnode)&=t\sin\tau, \\ n\cos(i+\nu)&=t\cos\tau. \end{aligned}\]
For once \(s\), \(\sigma\), \(t\), \(\tau\) have been found in this way, we have at once
\[\begin{aligned} A&=as\cos\varphi\cos(\pi-\ascnode+\sigma), \\ A'&=as\sin(\pi-\ascnode+\sigma), \\ A''&=as\sin\varphi\sin(\pi-\ascnode+\sigma)-\sin\varphi', \\ B&=\frac{a}{\cos\varphi'}t\cos\varphi\cos(\pi-\ascnode-\tau), \\ B'&=\frac{a}{\cos\varphi'}t\sin(\pi-\ascnode-\tau), \\ B''&=\frac{a}{\cos\varphi'}t\sin\varphi\sin(\pi-\ascnode-\tau). \end{aligned}\]
\NFolio{MB4}{352}The following formula can also be used to check the calculation.
\[st\sin(\sigma+\tau)=\cos i-\cot b\sin i\sin(l+\pi'-\ascnode).\]
We get these formulas by substituting the values of the quantities \(\alpha\), \(\alpha'\ldots\) \Go{en-eq-1341-4}{(4)} into equations \Go{en-eq-1342-7}{(7)}. Since this substitution presents no difficulty at all, it would be quite superfluous to spend more time explaining the formulas here.

\SecKey{4-s10}§ 10. Let us now take up by far the most important task in this whole calculation of occultations, finding the values of the eccentric anomalies \(E\) and \(E'\) from equations \Go{en-eq-1342-6}{(6)}, just given. The first method that suggests itself for solving these equations is to combine them so as to eliminate the anomaly of either the Earth or the planet. This leaves an equation of degree four involving the sine or cosine of the remaining anomaly. With a few simple trigonometric operations it can be given the following form, which is better suited to calculation.
\[\cos(2E-\zeta)-g\cos(E-\eta)+h=0.\]
Once this quartic equation has been solved, substituting the resulting four or two real values of \(E\) or \(E'\) into equations \Go{en-eq-1342-6}{(6)} will give the four or two corresponding values of the other anomaly.

But the coefficients of the quartic equation are too complicated, and calculating them is not particularly easy. It is better to keep equations \Go{en-eq-1342-6}{(6)} separate and use them to find the values of \(E\) and \(E'\) together by approximation. Let us now explain this second method more carefully.

\SecKey{4-s11}§ 11. \Go{en-4-s5}{Section 5} has already shown how to find the first approximate values of \(E\) and \(E'\). For if the eccentricities are neglected, the Earth's orbit becomes a circle and the projected orbit of the planet an ellipse cutting that circle at four points opposite one another in pairs across a diameter. These four points determine the required anomalies and can be found by solving only a quadratic equation. So set \(\sin\varphi'\) and \(\sin\varphi=0\), which also makes \(\alpha''\), \(\beta''\), \(\gamma''\), \(A''\), \(B''\) equal to zero. Equations \Go{en-eq-1342-6}{(6)} then become
\[\begin{aligned} \cos E'&=A\sin E+A'\cos E, \\ \sin E'&=B\sin E+B'\cos E, \end{aligned}\]
\NFolio{MB4}{353}and adding their squares gives
\[\begin{aligned} (A'^{2}+B'^{2}-A^{2}-B^{2})\cos 2E&+2(AA'+BB')\sin 2E \\ &=2-A'^{2}-B'^{2}-A^{2}-B^{2}. \end{aligned}\]
Thus if we put
\[\begin{aligned} A'^{2}+B'^{2}-A^{2}-B^{2}&=f\cos\zeta, \\ 2(AA'+BB')&=f\sin\zeta, \\ 2-A'^{2}-B'^{2}-A^{2}-B^{2}&=g, \end{aligned} \tag{8}\]
we have
\[\cos(2E-\zeta)=\frac{g}{f}\]
and from this, if we set
\[\operatorname{arc}\cos\frac{g}{f}=\psi\]
we get the following four approximate values of \(E\).
\[\frac{1}{2}(\zeta+\psi),\quad \frac{1}{2}(\zeta+\psi)+180^{\circ},\quad \frac{1}{2}(\zeta-\psi),\quad \frac{1}{2}(\zeta-\psi)+180^{\circ}. \tag{9}\]

This first search for the values of \(E\) can, moreover, be carried out without difficulty. So little precision is needed that logarithms to five decimal places are more than enough.

\SecKey{4-s12}§ 12. It is now possible to decide at once which values of \(E\) belong to conjunctions and which to oppositions. For, as we saw above (\Go{en-4-s4}{§ 4}), in a conjunction the latitudes of the fixed star and the planet must have the same sign. Now whether the planet's latitude is north or south can be determined from what is called the argument of latitude (\(=\) true anomaly \(+\pi-\ascnode\)). If the eccentric anomaly is substituted for the true anomaly, the following criterion will almost always suffice for picking out the positions of the planet that give occultations.

\emph{If the latitude of the fixed star is north, an occultation requires \(E+\pi-\ascnode<180^{\circ}\), and if south, \(E+\pi-\ascnode>180^{\circ}\).}

This rule can fail if \(E+\pi-\ascnode\) differs little from \(0^{\circ}\) or \(180^{\circ}\), that is, if the planet is close to either the ascending or the descending node. Then use formulas \Go{en-eq-1342-6}{(6)} to find a rough value of the Earth's anomaly \(E'\) as well. In a conjunction the arcs \(E'+\pi'-\ascnode\), \(l+\pi'-\ascnode\) must then fall on opposite sides of a diameter. This will become clear shortly (\Go{en-4-s16}{§ 16}), when we discuss the case where the fixed star lies in the plane of the ecliptic. But if these arcs too are near the nodes, the fixed star is not far from the line of nodes. For this case see \Go{en-4-s17}{§ 17} below.

\SecKey{4-s13}\NFolio{MB4}{354}§ 13. Having found the first approximate values of \(E\) in this way and selected those that give occultations, let us now show how to get the true values from them by further approximation. To this end determine the quantities \(m\), \(\mu\), \(\mu'\), \(n\), \(\nu\), \(\nu'\) by the equations
\[\begin{array}{ll} A=m\cos\mu, & B=n\cos\nu, \\ A'=m\sin\mu, & B'=n\sin\nu, \\ A''=m\sin\mu', & B''=n\sin\nu', \end{array} \tag{10}\]
Then equations \Go{en-eq-1342-6}{(6)} take the following form, more convenient for logarithmic calculation.
\[\EqKey{en-eq-1351-11}\begin{aligned} m\sin(E+\mu)&-m\sin\mu'= \\ &=2m\sin\frac{1}{2}(E+\mu-\mu')\cos\frac{1}{2}(E+\mu+\mu')=\cos E', \\ n\sin(E+\nu)&-n\sin\nu'= \\ &=2n\sin\frac{1}{2}(E+\nu-\nu')\cos\frac{1}{2}(E+\nu+\nu')=\sin E'. \end{aligned} \tag{11}\]
In these equations substitute the first approximate value of \(E\), which we will call \(e\), and denote the different values of \(E'\) that result by the letters \(e'\) and \(\varepsilon'\). If they were the same, the equations would already have been satisfied. So we have
\[\EqKey{en-eq-1351-12}\begin{aligned} m\sin(e+\mu)-m\sin\mu'&=\cos e', \\ n\sin(e+\nu)-n\sin\nu'&=\sin\varepsilon'. \end{aligned} \tag{12}\]
Since these anomalies of the Earth differ little from the required \(E'\), they will almost always fall in the same quadrant of the circle, which is determined by taking the given sine and cosine together.

Now from equations \Go{en-eq-1351-11}{(11)}, written in this way,
\[\begin{aligned} m\sin(e+\mu+E-e)-m\sin\mu'&=\cos(e'+E'-e'), \\ n\sin(e+\nu+E-e)-n\sin\nu'&=\sin(\varepsilon'+E'-\varepsilon'), \end{aligned}\]
subtract the respective equations \Go{en-eq-1351-12}{(12)}. Neglecting higher powers of the differences \(E-e\), \(E'-e'\), \(E'-\varepsilon'\) gives these differential equations.
\[\begin{aligned} m(E-e)\cos(e+\mu)&=-(E'-e')\sin e', \\ n(E-e)\cos(e+\nu)&=(E'-\varepsilon')\cos\varepsilon', \end{aligned}\]
Combining them gives the second approximate value of \(E\).
\[E=e+\frac{e'-\varepsilon'}{m\cos(e+\mu)\operatorname{cosec}e'+n\cos(e+\nu)\sec\varepsilon'}. \tag{13}\]
\NFolio{MB4}{355}Thus the difference \(e'-\varepsilon'\) of the Earth's anomalies, divided by the quantity
\[m\cos(e+\mu)\operatorname{cosec}e'+n\cos(e+\nu)\sec\varepsilon'=c\]
gives the correction to the first approximate value of the planet's anomaly. Similarly we can find the corrections to the resulting second value, the third, etc., until one of these corrections is zero, or the Earth's anomalies obtained from the same planetary anomaly by equations \Go{en-eq-1351-11}{(11)} are equal.

\SecKey{4-s14}§ 14. Clearly, if the quantity \(c\) is very small or even vanishes, the approximation can succeed only with difficulty or not at all. This happens when the fixed star lies near the limits of the planet's zodiac or on the limits themselves. In these cases the projected planetary orbit either cuts the Earth's orbit at points close together or touches it. And since the tangents of the angles that the tangent lines to the projected planetary orbit and the Earth's orbit make with the \(x\) axis are, respectively (\Go{en-4-s25}{§ 25}),
\[\frac{n\cos\varphi'\cos(E+\nu)}{m\cos(E+\mu)},\quad -\cos\varphi'\cot E'\]
when these tangent lines to the orbits coincide we will have
\[\frac{n\cos\varphi'\cos(E+\nu)}{m\cos(E+\mu)}=-\cos\varphi'\cot E'\]
or
\[m\cos(E+\mu)\operatorname{cosec}E'+n\cos(E+\nu)\sec E'=0.\]

Thus if \(c=0\), this method becomes quite useless. And if \(c\) is small, a slight change in it can greatly alter the correction to the planet's anomaly. Even otherwise, this divisor would have to be calculated afresh at least twice for the subsequent approximate values, and while the calculation is simple enough in itself, repeating it several times would cause some trouble. Once the first and second approximate values of \(E\) have been found as shown, it is therefore better to find the further values in the following way.

\SecKey{4-s15}§ 15. Let the difference between the Earth's anomalies corresponding to the planetary anomaly \(e\) be \(e'-\varepsilon'=\delta\). Take the second approximate value of \(E\) (\(=f\)) and the corresponding difference between the values of \(E'\) (\(=\delta'\)). Now find by interpolation the planet's anomaly \(g\) for which this difference vanishes. We get
\[g=f+(f-e)\frac{\delta'}{\delta-\delta'}\]
which is the third approximate value of \(E\). With the corresponding \NFolio{MB4}{356}difference between the Earth's anomalies (\(=\delta''\)), the fourth approximate value follows in the same way.
\[h=g+(g-f)\frac{\delta''}{\delta'-\delta''}\]
Or, using the first difference \(\delta\) as well, we get the still more accurate value
\[\begin{aligned} h&=g+(g-f)\left\{\frac{\delta''}{\delta'-\delta''}+\frac{\delta''^{2}}{(\delta-\delta'')(\delta'-\delta'')}\right\} \\ &=g+(g-f)\frac{\delta''\delta}{(\delta'-\delta'')(\delta-\delta'')}; \end{aligned}\]
and the fifth approximate value is
\[i=h+(h-g)\left\{\frac{\delta'''\delta'\delta}{(\delta''-\delta''')(\delta'-\delta''')(\delta-\delta''')}+\frac{\delta'''\delta''}{(\delta'-\delta''')(\delta-\delta''')}\right\}\]
and so on\Fn{[See the following paper, entitled \emph{Beitrag zu der Lehre von der Auflösung numerischer Gleichungen.}\Qm{26}]}\Qt{26}{``A Contribution to the Theory of Solving Numerical Equations''}. It will very rarely be necessary to go beyond the fourth. For since the elements of the planets vary continuously, and the times at which occultations occur are still unknown, it is more than enough to calculate the anomalies from the elements at the epoch to the nearest second. Nor is there any need to use coefficients in the interpolation formulas beyond the simple ones \(\frac{\delta'}{\delta-\delta'}\), \(\frac{\delta''}{\delta'-\delta''}\), \(\cdots\), except perhaps in the most difficult case of all to calculate, when the fixed star is near the limits of the zodiac and two points of occultation nearly coincide. In that case the divisor \(c\) must also be found with greater care than is otherwise needed. If it turns out to be too small or even zero, our only recourse is to use equations \Go{en-eq-1351-11}{(11)} to find the differences between the Earth's anomalies for several planetary anomalies close to the first approximations. Then, by the usual method of interpolation, we calculate from these differences the two anomalies of the Earth at which the differences vanish, or the single anomaly if the fixed star is on the limits themselves.

\SecKey{4-s16}§ 16. But we think we have already said enough about solving the quartic equation that, as we have shown, generally contains the positions of the Earth and the planet required for an occultation. Let us consider two more cases in which only a quadratic equation is needed to give the required anomalies in place of the quartic. We have already seen above that when fixed stars lie in the plane of either the Earth's or the planet's orbit, the projections of the planet's \NFolio{MB4}{357}orbit onto the plane of the ecliptic are straight lines. Their intersections with an ellipse can, as we know, be found by solving a quadratic equation.

Let us suppose first, then, that the fixed star lies in the plane of the ecliptic, or that its latitude is zero. For an occultation to occur, the planet must therefore be in the same plane and hence on the line of nodes. The positions of the planet are thus already known, and those of the Earth remain to be found. This could be done quite easily using formulas \Go{en-eq-1342-6}{(6)} or \Go{en-eq-1351-11}{(11)}, were it not for the fact that their coefficients \(A\), \(A'\), \(A''\), \(B\), \(B'\), \(B''\) all involve the cotangent of the latitude of the fixed star, which here is infinitely large, so that \(\cos E'\) and \(\sin E'\) come out undefined. To avoid the \(\cot b\) arising from the value of the coordinate \(Z\), eliminate \(Z\) itself from equations \Go{en-eq-1340-1}{(1)}. We get
\[y'-x'\frac{Y}{X}=y-x\frac{Y}{X}\]
where \(x'\), \(y'\), \(\frac{Y}{X}\) keep the same analytical values as before. The coordinates \(x\), \(y\) of the planet, however, are determined by its longitude \(=\ascnode-\pi'\) if it is at its ascending node, or \(=\ascnode-\pi'+180^{\circ}\) if it is at its descending node, and by the radii vectors \(r\) for these positions, so that
\[x=\pm r\cos(\ascnode-\pi'),\quad y=\pm r\sin(\ascnode-\pi').\]

Thus if the values just indicated are substituted for the coordinates, the previous equation becomes
\[\begin{gathered} \cos\varphi'\sin E'-\operatorname{tang}l\cos E'+\sin\varphi'\operatorname{tang}l \\ =\pm r\sin(\ascnode-\pi')\mp r\cos(\ascnode-\pi')\operatorname{tang}l=\pm\frac{r\sin(\ascnode-l-\pi')}{\cos l}, \end{gathered}\]
and since in general
\[r=\frac{a\cos\varphi^{2}}{1+\sin\varphi\cos v}\]
with \(v=\ascnode-\pi-90^{\circ}\pm 90^{\circ}\) denoting the true anomaly of the planet in this case, substituting gives
\[\begin{gathered} \sin E'\cos\varphi'-\cos E'\operatorname{tang}l+ \\ +\frac{a\cos\varphi^{2}\sin(l-\ascnode+\pi')}{[\sin\varphi\cos(\pi-\ascnode)\pm 1]\cos l}+\sin\varphi'\operatorname{tang}l=0. \end{gathered}\]
Hence if we set
\[\begin{gathered} \cos\varphi'=t\cos\tau,\quad \operatorname{tang}l=t\sin\tau, \\ \frac{a\cos\varphi^{2}\sin(l-\ascnode+\pi')}{[\sin\varphi\cos(\pi-\ascnode)\pm 1]\cos l}+\sin\varphi'\operatorname{tang}l=u, \end{gathered}\]
\NFolio{MB4}{358}the equation takes the form
\[t\sin(E'-\tau)+u=0\]
from which it follows at once that
\[E'=\tau-\operatorname{arc}\sin\frac{u}{t}.\]

Of the four anomalies \(E'\) of the Earth found in this way, since \(u\) and the arcsine each have two values, it will be easy to tell which belong to conjunctions and which to oppositions. For in a conjunction the Earth and the fixed star must lie on opposite sides of the line of nodes, while in an opposition they must lie on the same side. For if \(S\), \(T\), \(P\), \(F\) denote the centers of the Sun, Earth, planet, and fixed star, the last three points will lie on a straight line in the order \(T\), \(P\), \(F\) in a conjunction, and \(P\), \(T\), \(F\) in an opposition. So wherever \(S\) is taken, it is evident that the lines \(ST\), \(SF\) lie on opposite sides of the line \(SP\) extended both ways in a conjunction, and on the same side in an opposition. Since \(SP\) here is the line of nodes, the preceding statement immediately follows.

\SecKey{4-s17}§ 17. Secondly, if the fixed star lies in the plane of the planet's orbit, the Earth must now lie on the line of nodes, just as the planet did before, which determines its true anomaly (\(=\ascnode-\pi'-90^{\circ}\pm 90^{\circ}\)). Now since we do not have \(b=0\), formulas \Go{en-eq-1351-11}{(11)} can indeed be used here to find the planet's positions. Nevertheless, we can make a calculation like the one we were forced to use in the previous case. Imagine the system of the Earth's orbit, the planet's orbit, and the fixed star rotated about the line of nodes as axis until the planet's orbit falls in the plane of the ecliptic. Once this is done, plainly the planet's orbit takes the place of the Earth's, and vice versa. A node that was ascending or descending before becomes descending or ascending, and the longitude of the fixed star in the planet's orbit must be substituted for its longitude in the ecliptic. Thus if the former is denoted by \(l'\), we have
\[l'=\ascnode-\pi+\operatorname{arc}\operatorname{tang}\frac{\operatorname{tang}(l+\pi'-\ascnode)}{\cos i}.\]
With these points duly considered, it is easy to see that the previous formula now becomes
\[\begin{gathered} \sin E\cos\varphi-\cos E\operatorname{tang}l'+ \\ +\frac{\cos\varphi'^{2}\sin(l'-\ascnode+\pi)}{a[\sin\varphi'\cos(\pi'-\ascnode)\pm 1]\cos l'}+\sin\varphi\operatorname{tang}l'=0, \end{gathered}\]
from which the eccentric anomalies of the planet will be found just as the Earth's were above. To decide which of these belong to occultations, since here \NFolio{MB4}{359}\(ST\) is the line of nodes, require that the planet and the fixed star lie on the same side of this line.

Finally, let us not pass over the easiest case of all, in which the fixed star whose occultation we seek lies on the line of nodes itself. Clearly the Earth and the planet must be on the line of nodes at the same time. If the planet is inferior, the Earth must be at the node opposite the one where the fixed star lies. If the planet is superior, it must be at the same node as the fixed star.

\ShortRule
\Head{\HeadMark{4-h1363}{Section Two. Finding the Times of Occultations}Section Two.\NL Finding the Times of Occultations.}
\SecKey{4-s18}§ 18. We have now explained how, from the elements of the Earth and the planet given for a certain epoch and the longitude and latitude of the fixed star, one can determine the relative positions of the Earth and the planet in their orbits that give an occultation. Let us now find the times when the Earth and the planet are in these positions at once. The numbers expressing the ratio of the revolutions of the Earth and the planet, on which these times plainly depend, are incommensurable. Thus if we were to demand the utmost precision in the calculation before us, we would find no times at all, or times separated by almost inconceivably long intervals. But the elements vary continually and the positions we have found can certainly not be taken as exact. We must also replace the centers of the Earth and the planet, which we adopted above for simplicity, by points on the surfaces of these bodies. It is therefore enough at first to find times at each of which the Earth and the planet are only a short distance from their calculated positions.

\SecKey{4-s19}§ 19. For this purpose let the mean anomalies corresponding to the eccentric anomalies \(E'\), \(E\) be \(M'\), \(M\), which as we know are derived from them by the formula
\[M=E-\sin\varphi\sin E\]
Further let the mean anomalies at the epoch be \(N'\), \(N\), the mean daily sidereal motions \(m'\), \(m\), and finally the number of days from the epoch until the Earth is at the required position \(=t'\), and the same number for the planet \(=t\). Evidently \NFolio{MB4}{360}\[\begin{aligned} t'&=\frac{M'-N'}{m'}+\frac{360^{\circ}}{m'}x', \\ t&=\frac{M-N}{m}+\frac{360^{\circ}}{m}x, \end{aligned}\]
with \(x'\), \(x\) denoting any integers. To make these times equal, then, \(x'\) and \(x\) must be determined so that they satisfy the arithmetical equation
\[\frac{360^{\circ}}{m'}x'-\frac{360^{\circ}}{m}x=\frac{M-N}{m}-\frac{M'-N'}{m'}\]
or, if we set the periods of revolution
\[\frac{360^{\circ}}{m'}=P',\quad \frac{360^{\circ}}{m}=P\]
and also
\[\frac{M-N}{m}-\frac{M'-N'}{m'}=Q\]
the equation
\[P'x'-Px=Q\]
Once the relation between \(P'\), \(P\), \(Q\) has been expressed in integers, the solution is known to depend on solving the equation
\[P'\xi'-P\xi=\pm 1\]
For once \(\xi'\), \(\xi\) are found,
\[x'=\pm\xi'Q,\quad x=\pm\xi Q.\]

To satisfy this second equation as nearly as possible, use continued fractions to find approximate values of the incommensurable ratio \(P':P\). Let these be, in succession,
\[p':p,\quad p_1':p_1,\quad p_2':p_2,\quad \text{etc.}\]
They stand in the well-known relation to one another that
\[p_1'p-p_1p'=\pm 1,\quad p_2'p_1-p_2p_1'=\mp 1,\quad \text{etc.}\]
Thus if one of these ratios, say \(p_1':p_1\), is substituted for the ratio \(P':P\), we have at once \(\xi'=p\), \(\xi=p'\). Now in place of \(Q\) we must put the number nearest to either of the fractions \(\frac{p_1'}{P'}Q\) and \(\frac{p_1}{P}Q\). Call it \(q\). Then
\[x'=\pm pq+np_1,\quad x=\pm p'q+np_1'\]
where \(n\) denotes an integer to be chosen so that the numbers \(x'\), \(x\) are as small as possible. Use the foregoing equations to find the values of \(t'\), \(t\) corresponding to these very values of \(x'\), \(x\). The less these times differ, the closer the planet will be to the fixed star at that time.

\SecKey{4-s20}\NFolio{MB4}{361}§ 20. If the difference \(t-t'\) does not seem small enough, we can find other times still closer to one another from \(t'\), \(t\). For \(p':p\) differs little from the ratio \(P':P\), so \(p\) revolutions of the Earth are nearly equal to \(p'\) revolutions of the planet. Thus \(t'+pP'\) may be nearly equal to \(t+p'P\), or again \(t'+\alpha pP'\) to \(t+\alpha p'P\), with \(\alpha\) denoting an integer of no great size. In other words, we want
\[t-t'+\alpha d=0\]
where the difference is
\[p'P-pP'=d.\]
If this cannot be done, also use the closer approximation \(p_1':p_1\), denote the smaller difference of the opposite sign by
\[p_1'P-p_1P'=d_1\]
and put
\[t-t'+\alpha d+\beta d_1=0\]
Integers \(\alpha\) and \(\beta\) that satisfy this equation as nearly as possible are easily found by trial. Each way of doing this gives a pair of times
\[t'+(\alpha p+\beta p_1)P'\quad \text{nearly equal to}\quad t+(\alpha p'+\beta p_1')P\]
at which the planet will be seen to pass close to the fixed star, even if it does not occult it. We have called finding the numbers \(\alpha\) and \(\beta\) easy because they must be only a few units in magnitude. Otherwise the times would be too remote from the epoch for the elements at the epoch still to be used to find the occultations. For the same reason we need not add further terms \(\gamma d_2\), \(\delta d_3\), etc., to the binomial \(\alpha d+\beta d_1\). These can also safely be omitted because all the subsequent differences \(d_2\), \(d_3\), etc., can be reduced to the form \(md+nd_1\), with \(m\) and \(n\) denoting integers. For it is in the nature of continued fractions that
\[p_{\varkappa}'=mp'+np_1',\quad p_{\varkappa}=mp+np_1\]
and so we also have
\[d_{\varkappa}=p_{\varkappa}'P-p_{\varkappa}P'=(mp'+np_1')P-(mp+np_1)P'=md+nd_1.\]

\SecKey{4-s21}§ 21. Having found each of the times of conjunction approximately in this way, we still need to take the variations of the elements and the aberration of light into account in order to determine exactly the times at which the planet comes closest to the fixed star and the minimum distances themselves. But the procedure for making this calculation with astronomical tables is exactly like the one that arises in eclipses \NFolio{MB4}{362}of the Sun and in occultations of fixed stars by the Moon, so we do not wish to explain it further here.

Now taking the Earth's mean distance from the Sun as unit, let
\[\begin{gathered} \text{semidiameter of the Earth}=\varrho',\quad \text{of the planet}=\varrho, \\ \text{distance of the planet from the Earth at the time of minimum distance}=\Delta; \end{gathered}\]
Then evidently \(\frac{\varrho+\varrho'}{\Delta}=\nabla\) is the greatest apparent distance of the center of the planet from the fixed star, as seen from the center of the Earth, at which contact with the planetary disk can be observed from some point on the Earth's surface. If the calculated minimum distance is smaller than this greatest distance, we will be sure that an occultation will actually occur. If it is greater, the planet and the fixed star will appear apart from each other, from whatever place on the Earth they are seen.

\SecKey{4-s22}§ 22. Still leaving aside variations of the elements, we can also find the minimum distance and its time directly from the difference between the times \(t'\), \(t\) at which the Earth and the planet occupy the positions previously determined. For the choice of a moment to serve as the epoch makes no difference. Plainly, then, the quantities sought can depend on no other function of the times \(t'\), \(t\) than their difference. Thus if the minimum distance and its time reckoned from the epoch are called \(\delta\) and \(\tau\), then \(\delta\), \(\tau-t'\), \(\tau-t\) are functions of \(t-t'\). Hence, since \(\delta\), \(\tau-t'\), \(\tau-t\) vanish whenever \(t-t'\) vanishes, and since \(t-t'\) is very small besides, we may put these functions in the form \(k(t-t')^{m}\). Once the coefficients \(k\), which depend only on the elements of the orbits and the position of the fixed star, have been found, the minimum apparent distance of the fixed star from the planet and the time of that distance can be given at once for any conjunction whose time has been roughly indicated by the two times \(t'\), \(t\). These determinations cannot be regarded as exact, since we have neglected the variations of the elements, but they will serve very well to give advance knowledge of the appearances. We derived the actual coefficients of the difference \(t-t'\) from the elements of the Earth and the planet and the position of the fixed star as follows.

\SecKey{4-s23}§ 23. Let the notation be
\[\begin{array}{rl} \text{coordinates of the Earth at time }t' & \ldots x', y', \\ \text{at time }\tau & \ldots \xi', \eta', \\ \text{coordinates of the planet at time }t & \ldots x, y, z, \\ \text{at time }\tau & \ldots \xi, \eta, \zeta. \end{array}\]
Now the portions of the orbits of the Earth and the planet described in the intervals \(\tau-t'\), \(\tau-t\) can quite properly be taken as straight, so we can set \NFolio{MB4}{363}\[\begin{aligned} \xi'&=x'+(\tau-t')\frac{dx'}{d\tau}, \\ \eta'&=y'+(\tau-t')\frac{dy'}{d\tau}, \\ \xi&=x+(\tau-t)\frac{dx}{d\tau}, \\ \eta&=y+(\tau-t)\frac{dy}{d\tau}, \\ \zeta&=z+(\tau-t)\frac{dz}{d\tau}. \end{aligned}\]
Then if we put
\[\EqKey{en-eq-1371-1}\begin{aligned} (\tau-t)\frac{dx}{d\tau}-(\tau-t')\frac{dx'}{d\tau}&=\mathfrak{a}, \\ (\tau-t)\frac{dy}{d\tau}-(\tau-t')\frac{dy'}{d\tau}&=\mathfrak{b}, \\ (\tau-t)\frac{dz}{d\tau}&=\mathfrak{c}, \end{aligned} \tag{1}\]
we have
\[\EqKey{en-eq-1371-2}\begin{aligned} \xi-\xi'&=x-x'+\mathfrak{a}, \\ \eta-\eta'&=y-y'+\mathfrak{b}, \\ \zeta&=z+\mathfrak{c}. \end{aligned} \tag{2}\]

Now call the longitude of the fixed star measured from the Earth's perihelion \(l\) and its latitude \(b\). At time \(\tau\) call the geocentric longitude of the planet measured from the same point on the ecliptic \(\lambda\), its latitude \(\beta\), and the minimum distance \(\delta\). Further, denote the distance of the Earth at time \(t'\) from the planet at time \(t\) by \(D\), and the distance of the Earth from the planet at time \(\tau\) by \(\Delta\). Then
\[\EqKey{en-eq-1372-3}\begin{aligned} x-x'&=D\cos b\cos l, \\ y-y'&=D\cos b\sin l, \\ z&=D\sin b, \end{aligned} \tag{3}\]
\[\begin{aligned} \xi-\xi'&=\Delta\cos\beta\cos\lambda, \\ \eta-\eta'&=\Delta\cos\beta\sin\lambda, \\ \zeta&=\Delta\sin\beta, \end{aligned} \tag{4}\]
and by equations \Go{en-eq-1371-2}{(2)},
\[\EqKey{en-eq-1372-5}\begin{aligned} \Delta\cos\beta\cos\lambda&=D\cos b\cos l+\mathfrak{a}, \\ \Delta\cos\beta\sin\lambda&=D\cos b\sin l+\mathfrak{b}, \\ \Delta\sin\beta&=D\sin b+\mathfrak{c}. \end{aligned} \tag{5}\]

Multiply the first of these equations by \(\sin l\) and the second by \(\cos l\), then subtract to get \NFolio{MB4}{364}\[\EqKey{en-eq-1373-6}\Delta\sin(l-\lambda)\cos\beta=\mathfrak{a}\sin l-\mathfrak{b}\cos l. \tag{6}\]
From the third, on the other hand, it follows that
\[\Delta(\sin b-\sin\beta)=(\Delta-D)\sin b-\mathfrak{c}.\]

Now add the squares of equations \Go{en-eq-1372-5}{(5)}, neglecting powers above the first of \(\tau-t\), \(\tau-t'\) and hence of \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), as we will shortly also do for \(l-\lambda\), \(b-\beta\), \(\delta\), since these quantities are infinitely small. If we put
\[\EqKey{en-eq-1374-7}\mathfrak{a}\cos b\cos l+\mathfrak{b}\cos b\sin l+\mathfrak{c}\sin b=u \tag{7}\]
we have
\[\Delta=D+u\]
and consequently
\[\EqKey{en-eq-1374-8}\Delta(b-\beta)\cos b=u\sin b-\mathfrak{c}. \tag{8}\]
Now set
\[\EqKey{en-eq-1374-9}\begin{aligned} \frac{dx}{d\tau}-\frac{dz}{d\tau}\cot b\cos l&=v\cos\psi, \\ \frac{dy}{d\tau}-\frac{dz}{d\tau}\cot b\sin l&=v\sin\psi, \\ \frac{dx'}{d\tau}&=v'\cos\psi', \\ \frac{dy'}{d\tau}&=v'\sin\psi', \end{aligned} \tag{9}\]
From \Go{en-eq-1371-1}{(1)} we then have
\[\begin{aligned} \mathfrak{a}&=(\tau-t)\{v\cos\psi+\frac{dz}{d\tau}\cot b\cos l\}-(\tau-t')v'\cos\psi', \\ \mathfrak{b}&=(\tau-t)\{v\sin\psi+\frac{dz}{d\tau}\cot b\sin l\}-(\tau-t')v'\sin\psi', \end{aligned}\]
and substituting these values into equations \Go{en-eq-1374-7}{(7)}, \Go{en-eq-1373-6}{(6)}, and \Go{en-eq-1374-8}{(8)} gives
\[u=(\tau-t)v\cos b\cos(l-\psi)-(\tau-t')v'\cos b\cos(l-\psi')+\frac{\tau-t}{\sin b}\frac{dz}{d\tau}\]
\[\EqKey{en-eq-1374-10}\begin{aligned} &\Delta(l-\lambda)\cos b=(\tau-t)v\sin(l-\psi)-(\tau-t')v'\sin(l-\psi'), \\ &\Delta(b-\beta)=\{(\tau-t)v\cos(l-\psi)-(\tau-t')v'\cos(l-\psi')\}\sin b. \end{aligned} \tag{10}\]

So if we put
\[\EqKey{en-eq-1375-11}\begin{aligned} \cos\chi&=\cos b\cos(l-\psi), \\ \cos\chi'&=\cos b\cos(l-\psi'), \end{aligned} \tag{11}\]
\[\EqKey{en-eq-1375-12}\begin{aligned} v\sin\chi&=c, \\ v'\sin\chi'&=c', \end{aligned} \tag{12}\]
\NFolio{MB4}{365}\[\EqKey{en-eq-1375-13}\frac{\cos(\psi-\psi')-\cos\chi\cos\chi'}{\sin\chi\sin\chi'}=\cos\omega \tag{13}\]
and duly reduce the expressions, we get
\[\EqKey{en-eq-1375-14}\begin{aligned} \Delta^{2}\delta^{2}&=\Delta^{2}\{(l-\lambda)^{2}\cos b^{2}+(b-\beta)^{2}\} \\ &=(\tau-t)^{2}c^{2}+(\tau-t')^{2}c'^{2}-2(\tau-t)(\tau-t')cc'\cos\omega. \end{aligned} \tag{14}\]

Now for \(\delta\) to be a minimum, its differential with respect to \(\tau\) must be made zero, and hence so must the differential of \(\Delta^{2}\delta^{2}\). For the other part of this differential, \(2\delta^{2}\Delta\frac{d\Delta}{d\tau}\), vanishes of itself because \(\delta^{2}\) is infinitely small of the second order. Differentiating equation \Go{en-eq-1375-14}{(14)} thus gives
\[0=(\tau-t)c^{2}+(\tau-t')c'^{2}-(2\tau-t-t')cc'\cos\omega\]
from which follows the time of minimum distance.
\[\EqKey{en-eq-1376-15}\begin{aligned} \tau&=t'+(t-t')\frac{c^{2}-cc'\cos\omega}{c^{2}+c'^{2}-2cc'\cos\omega} \\ &=t-(t-t')\frac{c'^{2}-cc'\cos\omega}{c^{2}+c'^{2}-2cc'\cos\omega}, \end{aligned} \tag{15}\]
Substituting it into \Go{en-eq-1375-14}{(14)} gives the minimum distance itself.
\[\EqKey{en-eq-1376-16}\delta=\frac{(t-t')cc'\sin\omega}{D\sqrt{c^{2}+c'^{2}-2cc'\cos\omega}}. \tag{16}\]
Finally, if we substitute these values of \(\tau-t'\) and \(\tau-t\) from \Go{en-eq-1376-15}{(15)} into equations \Go{en-eq-1374-10}{(10)}, we get
\[\EqKey{en-eq-1376-17}\begin{aligned} l-\lambda&=(t-t')\frac{vv'\sin b^{2}\sin(\psi-\psi')[v'\cos(l-\psi')-v\cos(l-\psi)]}{D\cos b(c^{2}+c'^{2}-2cc'\cos\omega)}, \\ b-\beta&=(t-t')\frac{vv'\sin b\sin(\psi-\psi')[v\sin(l-\psi)-v'\sin(l-\psi')]}{D(c^{2}+c'^{2}-2cc'\cos\omega)}, \end{aligned} \tag{17}\]
These formulas thus determine the apparent positions of the planet and the fixed star relative to each other and to the ecliptic at the time of minimum distance.

Combining equations \Go{en-eq-1375-11}{(11)} and \Go{en-eq-1375-13}{(13)} also gives the following formula without difficulty.
\[\EqKey{en-eq-1377-18}\sin\omega=\frac{\sin b\sin(\psi-\psi')}{\sin\chi\sin\chi'} \tag{18}\]
Though it leaves the sign of \(\cos\omega\) uncertain, it can serve to check the calculation.

\SecKey{4-s24}§ 24. Formulas \Go{en-eq-1374-10}{(10)} can also be used to find the time at which the fixed star and the planet have the same longitude, that is, the time of \NFolio{MB4}{366}what is commonly called conjunction, and the difference between their latitudes at that time. For if we put \(l=\lambda\), the first of equations \Go{en-eq-1374-10}{(10)} gives
\[\EqKey{en-eq-1378-19}\begin{aligned} \tau&=t'+\frac{(t-t')v\sin(l-\psi)}{v\sin(l-\psi)-v'\sin(l-\psi')} \\ &=t+\frac{(t-t')v'\sin(l-\psi')}{v\sin(l-\psi)-v'\sin(l-\psi')}, \end{aligned} \tag{19}\]
and the second, once we have substituted, gives
\[\EqKey{en-eq-1378-20}b-\beta=\frac{(t-t')vv'\sin(\psi-\psi')\sin b}{D[v\sin(l-\psi)-v'\sin(l-\psi')]} \tag{20}\]
Since the angles between circles of latitude and the apparent orbits of planets generally differ very little from right angles, these values plainly also give approximate values of the time of minimum distance and the distance itself. Furthermore, the expressions for all these quantities relating to minimum distance, \(\tau-t'\), \(\tau-t\), \(l-\lambda\), \(b-\beta\), \(\delta\), make evident the proportionality to \(t-t'\) that we indicated above.

\SecKey{4-s25}§ 25. It remains to show how to derive the quantities \(v'\), \(v\), \(\psi'\), \(\psi\), given above in \Go{en-eq-1374-9}{(9)} in terms of the differentials of the coordinates, from the elements and anomalies themselves. Clearly \(v'\) and \(v\) express the velocities of the Earth and of the planet as they move in their orbits projected onto the ecliptic, and \(\psi'\) and \(\psi\) the angles their directions make with the line of abscissas. Comparing formulas \Go{en-eq-1340-1}{(1)}, \Go{en-eq-1341-2}{(2)}, and \Go{en-eq-1342-6}{(6)} of the first section gives (\Go{en-4-s13}{§ 13})
\[\begin{aligned} \frac{dx}{d\tau}-\frac{dz}{d\tau}\cot b\cos l&=\{A\cos E-A'\sin E\}\frac{dE}{d\tau} \\ &=m\cos(E+\mu)\frac{dE}{d\tau}, \\ \frac{dy}{d\tau}-\frac{dz}{d\tau}\cot b\sin l&=\{B\cos E-B'\sin E\}\cos\varphi'\frac{dE}{d\tau} \\ &=n\cos(E+\nu)\cos\varphi'\frac{dE}{d\tau}, \\ \frac{dx'}{d\tau}&=-\sin E'\frac{dE'}{d\tau}, \\ \frac{dy'}{d\tau}&=\cos E'\cos\varphi'\frac{dE'}{d\tau}. \end{aligned}\]

The following relation is known between the time \(\tau\) reckoned from the planet's passage through perihelion and the eccentric anomaly \(E\). \NFolio{MB4}{367}\[\tau=\frac{a^{\frac{3}{2}}}{k}(E-\sin\varphi\sin E)\]
Here \(k\) denotes a number that is constant for all planets if their masses are neglected in comparison with the mass of the Sun, with logarithm \(=8\cdot 2355814-10\) (\Sp{Gauss}, \emph{Theoria motus corp. coelest.} art. 1 and 6). By differentiation it follows that
\[\frac{dE}{d\tau}=\frac{k}{a^{\frac{3}{2}}(1-\sin\varphi\cos E)}\]
and since we have taken the Earth's mean distance from the Sun as unit,
\[\frac{dE'}{d\tau}=\frac{k}{1-\sin\varphi'\cos E'}.\]
Substituting these into \Go{en-eq-1374-9}{(9)} above gives
\[\EqKey{en-eq-1380-21}\begin{aligned} v\cos\psi&=\frac{km\cos(E+\mu)}{a^{\frac{3}{2}}(1-\sin\varphi\cos E)}, \\ v\sin\psi&=\frac{kn\cos\varphi'\cos(E+\nu)}{a^{\frac{3}{2}}(1-\sin\varphi\cos E)}, \end{aligned} \tag{21}\]
\[\EqKey{en-eq-1380-22}\begin{aligned} v'\cos\psi'&=\frac{-k\sin E'}{1-\sin\varphi'\cos E'}, \\ v'\sin\psi'&=\frac{k\cos\varphi'\cos E'}{1-\sin\varphi'\cos E'}. \end{aligned} \tag{22}\]

\SecKey{4-s26}§ 26. Finally, to calculate the distance \(D\) of the planet from the Earth, which is needed to find the apparent distance \(\delta\), we can use any one of formulas \Go{en-eq-1372-3}{(3)}, since once the anomalies are found the coordinates \(x\), \(y\), \(z\), \(x'\), \(y'\) are also known from formulas \Go{en-eq-1341-2}{(2)} and \Go{en-eq-1341-3}{(3)} of the first section. Or, more reliably, we can use the analytical expansion of
\[D^{2}=(x-x')^{2}+(y-y')^{2}+z^{2}\]
by those same formulas into the form
\[\begin{gathered} I+K\cos(E'+\varkappa)+L\cos(E+\lambda)+M\cos(E+E'+\mu) \\ +N\cos(E-E'+\nu)+P\cos 2E'+Q\cos 2E \end{gathered}\]
in which \(I\), \(K\), \(L\), \(\ldots\) \(\varkappa\), \(\lambda\), \(\ldots\) keep constant values for the same planet, given by \NFolio{MB4}{368}\[\begin{aligned} I&=1+\frac{1}{2}\sin\varphi'^{2}+a^{2}(1+\frac{1}{2}\sin\varphi^{2})-2\alpha''\sin\varphi', \\ K\cos\varkappa&=2\alpha''-2\sin\varphi', \\ K\sin\varkappa&=-2\beta''\cos\varphi', \\ L\cos\lambda&=2\alpha'\sin\varphi'-2a^{2}\sin\varphi, \\ L\sin\lambda&=-2\alpha\sin\varphi', \\ M\cos\mu&=\beta\cos\varphi'-\alpha', \\ M\sin\mu&=\beta'\cos\varphi'+\alpha, \\ N\cos\nu&=-\alpha'-\beta\cos\varphi', \\ N\sin\nu&=\alpha-\beta'\cos\varphi', \\ P&=\frac{1}{2}\sin\varphi'^{2}, \\ Q&=\frac{1}{2}a^{2}\sin\varphi^{2}. \end{aligned}\]

\SecKey{4-s27}§ 27. Once the planet's distance from the Earth has been found in this way, the remaining formulas for calculating the values of \(\tau\) and \(\delta\) are used in the following order.

\noindent \Go{en-eq-1380-21}{(21)}, \Go{en-eq-1380-22}{(22)}, [\Go{en-eq-1375-11}{(11)}, \Go{en-eq-1375-13}{(13)}, \Go{en-eq-1377-18}{(18)}, \Go{en-eq-1375-12}{(12)}, \Go{en-eq-1376-15}{(15)}, \Go{en-eq-1376-16}{(16)}, or approximately \Go{en-eq-1378-19}{(19)}, \Go{en-eq-1378-20}{(20)}].

\noindent Now since the greatest value of the minimum apparent distance is (\Go{en-4-s21}{§ 21})
\[\nabla=\frac{\varrho+\varrho'}{\Delta}\]
an occultation can occur only if
\[\pm\frac{(t-t')cc'\sin\omega}{\sqrt{c^{2}+c'^{2}-2cc'\cos\omega}}<\varrho+\varrho'\]
or
\[(t-t')<\pm(\varrho+\varrho')\frac{\sqrt{c^{2}+c'^{2}-2cc'\cos\omega}}{cc'\sin\omega}\]
So the difference between the times alone, whose maximum or limits we now know, will enable us to judge with sufficient certainty whether occultations occur.

\SecKey{4-s28}§ 28. Knowing these limits will be especially useful for making a rough estimate of the periods in which the same occultation is likely to recur. It is clear in general that if, after time \(T\), the Earth after \(P'\) complete revolutions and the planet after \(P\) complete revolutions are again at the same positions \(A'\), \(A\) in their orbits as at the beginning of that interval, then during time \(T\) and precisely at the moments when the Earth occupies point \(A'\), the planet will be found equally often in equal arcs of the mean anomaly it describes, since the numbers \(P'\), \(P\) are infinitely large. \NFolio{MB4}{369}Hence if two arcs \(\alpha\) and \(\beta\) of the planet's mean anomaly stand in the ratio of the integers \(a\) and \(b\), the numbers of times at those same moments that the planet falls in the arcs \(\alpha\) and \(\beta\) will be in the ratio \(a:b\). Thus if we set \(\alpha=\) the whole circumference, and therefore \(a=P'\), because during time \(T\) the Earth occurs \(P'\) times at point \(A'\), we have
\[b=\frac{\beta P'}{360^{\circ}}.\]

All this, however, will hold only with probability if a finite time is substituted for the infinite time \(T\) and hence fractional numbers for \(P'\), \(P\). So let
\[b=1,\quad \text{which gives }P'=\frac{360^{\circ}}{\beta}\]
and consequently take \(T\) to equal \(\frac{360^{\circ}}{\beta}\) years. Then within an interval of \(\frac{360^{\circ}}{\beta}\) years it is probable that, with the Earth at \(A'\), the planet will be found once within the bounds of arc \(\beta\). Now we ask how often it happens that, while the Earth is at \(A'\), the planet is no more than an arc \(\pm(t-t')m\) away from point \(A\), where \(t-t'\) gives that limiting value and \(m\), as above (\Go{en-4-s19}{§ 19}), is the planet's daily motion. So in the present case we have
\[\text{arc }\beta=2(t-t')m\]
and the number of years within which the occultation is likely to recur
\[=\frac{180^{\circ}}{(t-t')m}.\]

\Head{\HeadMark{4-h1387}{Occultations of Six of the Principal Fixed Stars by Venus}Occultations of Six of the Principal Fixed Stars by Venus.}
The following elements of the orbits of Earth and Venus were taken from \Sp{Laplace}, \emph{Exposition du système du monde}\Qm{27}\Qt{27}{``Exposition of the System of the World''}, third ed., p. 116, after converting the centesimal division of the circle used by that illustrious man to the sexagesimal division.

\Center{Epoch, December 31, 1800, \(12^{\text{h}}\) Paris mean time.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{lrrrrrr} & \multicolumn{3}{c}{\text{Earth}} & \multicolumn{3}{c}{\text{Venus}} \\ \text{Sidereal revolution} & \multicolumn{3}{r}{365^{\text{d}}25638350} & \multicolumn{3}{r}{224^{\text{d}}70082399} \\ \text{Semimajor axis} & \multicolumn{3}{r}{1\cdot 0000000} & \multicolumn{3}{r}{0\cdot 7233323} \\ \text{Eccentricity} & \multicolumn{3}{r}{0\cdot 0168532} & \multicolumn{3}{r}{0\cdot 0068530} \\ \text{Mean long. at epoch} & 100^{\circ} & 9' & 13''0 & 10^{\circ} & 44' & 34''7 \\ \text{Long. of perihelion} & 99 & 30 & 5\cdot 0 & 128 & 37 & 0\cdot 9 \\ \text{Long. of asc. node} & & & & 74 & 52 & 39 \\ \text{Inclination} & & & & 3 & 23 & 33. \end{array}\]\par\endgroup

\NFolio{MB4}{370}From these elements the zodiac of Venus was first calculated by the formula given in \Go{en-4-s2}{§ 2}. For those who may wish to choose more fixed stars for calculating occultations by Venus, we have taken care to give this zodiac for every ten degrees of geocentric longitude in the following table. The columns marked \(B\) and \(A\) give the north and south limits of the geocentric latitudes.

\Head{\HeadMark{4-h1392}{The Zodiac of Venus}The Zodiac of Venus.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{|r|rr|rr|r|rr|rr|} \hline \text{Long.} & & & & & \text{Long.} & & & & \\ \text{geoc.} & \multicolumn{2}{c|}{B} & \multicolumn{2}{c|}{A} & \text{geoc.} & \multicolumn{2}{c|}{B} & \multicolumn{2}{c|}{A} \\ \hline 0^{\circ} & 8^{\circ} & 37' & 1^{\circ} & 34' & 180^{\circ} & 1^{\circ} & 33' & 8^{\circ} & 36' \\ 10 & 8 & 22 & 1 & 47 & 190 & 1 & 47 & 8 & 25 \\ 20 & 8 & 1 & 2 & 4 & 200 & 2 & 8 & 8 & 9 \\ 30 & 7 & 35 & 2 & 28 & 210 & 2 & 34 & 7 & 47 \\ 40 & 7 & 4 & 2 & 57 & 220 & 3 & 5 & 7 & 20 \\ 50 & 6 & 30 & 3 & 30 & 230 & 3 & 40 & 6 & 49 \\ 60 & 5 & 54 & 4 & 4 & 240 & 4 & 18 & 6 & 14 \\ 70 & 5 & 16 & 4 & 40 & 250 & 4 & 58 & 5 & 37 \\ 80 & 4 & 38 & 5 & 17 & 260 & 5 & 37 & 4 & 58 \\ 90 & 4 & 1 & 5 & 54 & 270 & 6 & 15 & 4 & 19 \\ 100 & 3 & 26 & 6 & 30 & 280 & 6 & 51 & 3 & 41 \\ 110 & 2 & 54 & 7 & 3 & 290 & 7 & 24 & 3 & 6 \\ 120 & 2 & 26 & 7 & 32 & 300 & 7 & 53 & 2 & 35 \\ 130 & 2 & 2 & 7 & 57 & 310 & 8 & 16 & 2 & 9 \\ 140 & 1 & 44 & 8 & 17 & 320 & 8 & 33 & 1 & 49 \\ 150 & 1 & 32 & 8 & 32 & 330 & 8 & 44 & 1 & 35 \\ 160 & 1 & 26 & 8 & 40 & 340 & 8 & 48 & 1 & 27 \\ 170 & 1 & 26 & 8 & 41 & 350 & 8 & 45 & 1 & 27 \\ 180 & 1 & 33 & 8 & 36 & 360 & 8 & 37 & 1 & 34 \\ \hline \end{array}\]\par\endgroup

Within these limits of the zodiac fall the fixed stars Regulus, Spica, and Antares of the first magnitude, and \(\alpha\) Librae and \(\beta\) Scorpii of the second. To these we add Alcyone, of the third magnitude, which stands out because of the many smaller fixed stars surrounding it. We chose the occultations of these stars by Venus to illustrate the preceding method. For Antares we will explain the calculation of the occultations more fully. For the other fixed stars we will give only the final results of the calculation.

From the elements of the Earth and Venus given above, the following values of the constant quantities \(\alpha\), \(\alpha'\), \(\ldots\) are found by the formulas (\Go{en-4-s7}{§ 7}, 4). \NFolio{MB4}{371}\[\begin{aligned} \alpha&=-0\cdot 3522578 \\ \frac{\beta}{\cos\varphi'}&=+0\cdot 6313253 \\ \log\gamma&=8\cdot 4033952 \\ \alpha'&=+0\cdot 6315061 \\ \frac{\beta'}{\cos\varphi'}&=+0\cdot 3510743 \\ \log\gamma'&=8\cdot 5379972 \\ \alpha''-\sin\varphi'&=-0\cdot 0125255 \\ \frac{\beta''}{\cos\varphi'}&=+0\cdot 0024059 \\ \log\gamma''&=6\cdot 3738779 \\ \log\cos\varphi'&=9\cdot 9999383. \end{aligned}\]
At the epoch the longitude of Antares is
\[\begin{gathered} l+\pi'=246^{\circ}\,59'\,6'',\quad \text{hence}\quad l=147^{\circ}\,29'\,1'', \\ \text{latitude }b=-4^{\circ}\,32'\,32''. \end{gathered}\]

From these a simple calculation by formulas (\Go{en-4-s8}{§ 8}, 7) gives
\[\begin{array}{ll} A=-0\cdot 6209706, & B=+0\cdot 8026467, \\ A'=+0\cdot 2651611, & B'=+0\cdot 5846424, \\ A''=-0\cdot 0150361, & B''=+0\cdot 0040065. \end{array}\]
and as it follows from these (\Go{en-4-s13}{§ 13}, 10) that
\[\begin{array}{rlrl} \log m & =9\cdot 8294418, & \log n & =9\cdot 9969491, \\ \mu & =156^{\circ}\,52'\,37''2, & \nu & =36^{\circ}\,4'\,9''6, \\ \mu' & =-1\,16\,33\cdot 6, & \nu' & =+0\,13\,52\cdot 2, \end{array}\]
we get the following equations to solve (\Go{en-4-s13}{§ 13}, 11).
\[\begin{aligned} \text{number with }\log 0\cdot 1304718\sin(\frac{1}{2}E+79^{\circ}\,4'\,35''4)&\times \\ \cos(\frac{1}{2}E+77^{\circ}\,48'\,1''8)&=\cos E', \\ \text{number with }\log 0\cdot 2979791\sin(\frac{1}{2}E+17^{\circ}\,55'\,8''7)&\times \\ \cos(\frac{1}{2}E+18^{\circ}\,9'\,0''9)&=\sin E'. \end{aligned}\]

The first approximate values of \(E\) are now found by formulas (\Go{en-4-s11}{§ 11}, 8, 9).
\[42^{\circ}\,43',\quad 92^{\circ}\,41',\quad 222^{\circ}\,43',\quad 272^{\circ}\,41'\]
If to them we add \NFolio{MB4}{372}\[\pi-\ascnode=53^{\circ}\,44'\]
the first two become less than \(180\) degrees, and the latter two greater. Since the latitude of Antares is south, the first two are to be omitted as they belong to oppositions. The latter two belong to conjunctions, so we must now find their corrections (\Go{en-4-s12}{§ 12}). First, then, set (\Go{en-4-s13}{§ 13})
\[e=222^{\circ}\,43',\quad \text{hence}\quad \frac{1}{2}e=111^{\circ}\,21'5\]
and substituting this value into the equations to be solved gives
\[e'=283^{\circ}\,58',\quad \varepsilon'=282^{\circ}\,1',\quad \delta=e'-\varepsilon'=1^{\circ}\,57'.\]

The divisor used for the correction is now found from (\Go{en-4-s13}{§ 13}, 13).
\[c=-1\cdot 58\]
From this follows the second approximate value.
\[f=e+\frac{\delta}{c}=222^{\circ}\,43'-1^{\circ}\,13'=221^{\circ}\,30'\]
Substituting again and using logarithms to seven decimal places gives the Earth's anomalies.
\[283^{\circ}\,10'\,26''5,\quad 283^{\circ}\,9'\,45''8,\quad \text{hence}\quad \delta'=+40''7\]
From this follows the third approximate value of \(E\).
\[g=f+(f-e)\frac{\delta'}{\delta-\delta'}=221^{\circ}\,30'-25''6=221^{\circ}\,29'\,34''4\]
To it correspond the Earth's anomalies
\[283^{\circ}\,10'\,9''7,\quad 283^{\circ}\,10'\,9''8\]
which differ by only a tenth of a second of arc, so we may disregard the fractional seconds and put
\[E'=283^{\circ}\,10'\,10'',\quad E=221^{\circ}\,29'\,34''.\]

It is worth pointing out that, since the second approximate value usually differs from the true value by only a few minutes of arc, the calculation can be done a little more conveniently if we also take the increments of the logarithms of the sines and cosines from the tables, say for one second of arc. For then the remaining corrections can be found without using the tables again. Indeed these differences of logarithms alone suffice for the whole approximation. For in general it is clear that if
\[\log\sin\alpha=A\]
and \(A\) has the increment (\(=a\)) for one second of arc, then \NFolio{MB4}{373}\[\log\sin(\alpha+x'')=A+ax\]
Conversely, a given logarithm of a sine (\(=A+bx\)) gives its corresponding arc (\(=\alpha+\frac{bx''}{a}\)).

To illustrate this second method with the same example, then, set the correction to the anomaly \(222^{\circ}\,43'\) equal to \(2x\) minutes of arc, so that
\[E=222^{\circ}\,43'+2x',\quad \frac{1}{2}E=111^{\circ}\,21'5+x'\]
and we have the following calculation.
\[\begin{array}{l|l|llr} \multicolumn{1}{l}{111^{\circ}\,21'5+x'} & \multicolumn{1}{l}{} & & 0\cdot 13047 & \\ \cline{1-1} 79\,4\cdot 5 & 190^{\circ}\,26'+x' & \log\sin & 9\cdot 25790n & +68x\FnM{en37} \\ 77\,48 & 189\,9\cdot 5+x' & \log\cos & 9\cdot 99443n & -2x \\ \cline{3-5} & & \log\cos E' & 9\cdot 38280 & +66x \\ 17\,55 & 129\,16\cdot 5+x' & \log\sin & 9\cdot 88881 & -10x \\ 18\,9 & 129\,30\cdot 5+x' & \log\cos & 9\cdot 80359n & +15x \\ \multicolumn{1}{l}{} & \multicolumn{1}{l}{} & & 0\cdot 29798 & \\ \cline{3-5} \multicolumn{1}{l}{} & \multicolumn{1}{l}{} & \log\sin E' & 9\cdot 99038n & +5x \end{array}\]\FnT{en37}{Here \(n\) indicates the logarithm of a negative number.}From this we have
\[\begin{aligned} \text{from }\cos E',\ E'&=283^{\circ}\,58'+(\frac{66}{+51}=1\cdot 29)x, \\ \text{from }\sin E',\ E'&=282^{\circ}\,1'+(\frac{5}{-3}=-1\cdot 67)x, \end{aligned}\]
and since the arcs must be equal, we get the equation
\[1^{\circ}\,57'+2\cdot 96x=0\]
and hence
\[x=-0^{\circ}\,39'5,\quad \frac{1}{2}E=110^{\circ}\,42'.\]

Now add a correction of \(x\) seconds of arc to this second approximate value and repeat the calculation with the larger tables.
\[\begin{array}{l|l|llr} \multicolumn{1}{l}{110^{\circ}\,42'+x''} & \multicolumn{1}{l}{} & & 0\cdot 1304718 & \\ \cline{1-1} 79\,4\,35\cdot 4 & 189^{\circ}\,46'\,35''4+x'' & \log\sin & 9\cdot 2299513n & +122\cdot 2x \\ 77\,48\,1\cdot 8 & 188\,30\,1\,8+x'' & \log\cos & 9\cdot 9952027n & -3\cdot 2x \\ \cline{3-5} & & \log\cos E' & 9\cdot 3556258 & +119\cdot 0x \\ 17\,55\,8\cdot 7 & 128\,37\,8\,7+x'' & \log\sin & 9\cdot 8928249 & -16\cdot 8x \\ 18\,9\,0\cdot 9 & 128\,51\,0\,9+x'' & \log\cos & 9\cdot 7974663n & +26\cdot 1x \\ \multicolumn{1}{l}{} & \multicolumn{1}{l}{} & & 0\cdot 2979791 & \\ \cline{3-5} \multicolumn{1}{l}{} & \multicolumn{1}{l}{} & \log\sin E' & 9\cdot 9882703n & +9\cdot 3x \end{array}\]
\NFolio{MB4}{374}We find
\[\begin{gathered} E'=283^{\circ}\,6'\,29''6+\frac{1190}{905}x. \\ E'=283\,15\,23\cdot 8-\frac{93}{50}x, \\ 0=8'\,54''2-3\cdot 19x,\quad x=2'\,47''5, \end{gathered}\]
and from this
\[\begin{aligned} E'&=283^{\circ}\,6'\,29''6+3'\,40''2=283^{\circ}\,10'\,9''8, \\ E&=221^{\circ}\,24'+5'\,35''0=221\,29\,35\cdot 0, \end{aligned}\]
which values differ scarcely appreciably from those previously found.

We would now have to find the corrections for the other pair of anomalies too. But since the calculation proceeds in the same way as for the first pair, it would be superfluous to dwell on it any longer here. Let us pass, then, to finding the times when the Earth and Venus are simultaneously in the positions just found.

From the eccentric anomalies we derive the mean anomalies (\Go{en-4-s19}{§ 19}).
\[M'=284^{\circ}\,6'\,35'',\quad M=221^{\circ}\,45'\,11''\]
From these in turn, using the constants
\[\begin{array}{ll} N'=0^{\circ}\,39'\,8'', & \log m'=3\cdot 5500072, \\ N=242\,7\,34, & \log m=3\cdot 7610003, \end{array}\]
we find
\[\frac{M'-N'}{m'}=287\cdot 596,\quad \frac{M-N}{m}=211\cdot 985,\quad Q=-75\cdot 611.\]

Expand the fraction
\[\frac{P'}{P}=\frac{365\cdot 256\,38350}{224\cdot 700\,82399}\]
as a continued fraction and take the following two successive approximations.
\[p':p=13:8,\quad p_1':p_1=382:235\]
Since
\[p_1'p-p_1p'=+1\]
for all fixed stars to be occulted by Venus we will have
\[\begin{gathered} x'=8q+n\cdot 235, \\ x=13q+n\cdot 382, \\ \log\left(\frac{p_1'}{P'}\text{ or }\frac{p_1}{P}\right)=0\cdot 01946, \\ d=p'P-pP'=-0\cdot 940, \\ d_1=p_1'P-p_1P'=+0\cdot 465, \end{gathered}\]
\NFolio{MB4}{375}and accordingly (\Go{en-4-s20}{§ 20})
\[t-t'-0\cdot 940\alpha+0\cdot 465\beta=0\]
To make this general equation for all occultations by Venus easier to use for any particular value of \(t-t'\), we have constructed the following table. It gives several values of \(\alpha\) and \(\beta\) in the first column (with \(\beta\) always positive), the resulting values of the quantity
\[T=-0\cdot 940\alpha+0\cdot 465\beta\]
in the second, and the numbers of revolutions of the Earth
\[R=8\alpha+235\beta\]
in the third.
\[\begin{array}{|rr|r|r|rr|r|r|} \hline \alpha, & \beta & \multicolumn{1}{c|}{T} & \multicolumn{1}{c|}{R} & \alpha, & \beta & \multicolumn{1}{c|}{T} & \multicolumn{1}{c|}{R} \\ \hline +1 & 0 & -0\cdot 940 & 8 & +3 & +2 & -1\cdot 890 & 494 \\ +2 & 0 & -1\cdot 880 & 16 & 0 & +3 & +1\cdot 395 & 705 \\ -1 & +1 & +1\cdot 405 & 227 & +1 & +3 & +0\cdot 455 & 713 \\ 0 & +1 & +0\cdot 465 & 235 & +2 & +3 & -0\cdot 485 & 721 \\ +1 & +1 & -0\cdot 475 & 243 & +3 & +3 & -1\cdot 425 & 729 \\ +2 & +1 & -1\cdot 415 & 251 & 0 & +4 & +1\cdot 860 & 940 \\ -1 & +2 & +1\cdot 870 & 462 & +1 & +4 & +0\cdot 920 & 948 \\ 0 & +2 & +0\cdot 930 & 470 & +2 & +4 & -0\cdot 020 & 956 \\ +1 & +2 & -0\cdot 010 & 478 & +3 & +4 & -0\cdot 960 & 964 \\ +2 & +2 & -0\cdot 950 & 486 & +4 & +4 & -1\cdot 900 & 972 \\ \hline \end{array}\]

Now to return to our Antares, from \(Q\), dropping the decimal fraction \(0\cdot 075\), we find
\[q=-79\]
and so if we set \(n=3\), we get
\[\begin{gathered} x'=73,\quad x=119, \\ t'=287^{\text{d}}596+73\times 365^{\text{d}}256..=26951^{\text{d}}312, \\ t=211\cdot 985+119\times 224\cdot 700..=26951\cdot 383, \\ t-t'=+0^{\text{d}}071. \end{gathered}\]
The conjunction of Venus and Antares will take place near these times \(t'\), \(t\), since the difference between them is small. To find other times of this sort from them, add to or subtract from the time
\[t'=73^{\text{r}}287^{\text{d}}596\]
(where \(r\) denotes sidereal revolutions of the Earth) the numbers of revolutions from the third column of the preceding table. In the same way add the corresponding numbers from the second column to the difference \(0\cdot 071\). The former \NFolio{MB4}{376}sums then give the values of \(t'\), and the latter the differences \(t-t'\). Plainly, in general, the smaller these differences are found to be, the closer the planet comes to the fixed star. We get
\[\begin{array}{r|rr||r|r} 73^{\text{r}} & \multicolumn{2}{c||}{t'} & 0\cdot 071 & t-t' \\ \hline\hline -478 & -405^{\text{r}} & +287^{\text{d}}596 & +0\cdot 010 & +0\cdot 081 \\ -243 & -170 & +287\cdot 596 & +0\cdot 475 & +0\cdot 546 \\ -235 & -162 & +287\cdot 596 & -0\cdot 465 & -0\cdot 394 \\ +235 & +308 & +287\cdot 596 & +0\cdot 465 & +0\cdot 536 \\ +243 & +316 & +287\cdot 596 & -0\cdot 475 & -0\cdot 404 \\ +478 & +551 & +287\cdot 596 & -0\cdot 010 & +0\cdot 061 \end{array}\]

But how small these differences must be for an occultation actually to occur, and what the times of the occultations themselves are, can be known only from their coefficients (\Go{en-4-s22}{§ 22}), which we now proceed to calculate. For this purpose first find the distance of the planet from the Earth from the eccentric anomalies by the formula given in \Go{en-4-s26}{§ 26}. With the constants calculated for Venus the formula is
\[\begin{aligned} D^{2}=1\cdot 5232181&+\text{number with }\log 0\cdot 1599511\cos(E-E'+209^{\circ}\,6'\,56'') \\ &+\text{number with }\log 8\cdot 4066881\cos(E'+190\,52\,12) \\ &+\text{number with }\log 8\cdot 2658661\cos(E+40\,4\,15) \\ &+\text{number with }\log 7\cdot 1247550\cos(E+E'+254\,19\,18) \\ &+\text{number with }\log 6\cdot 15233\cos 2E' \\ &+\text{number with }\log 5\cdot 08941\cos 2E. \end{aligned}\]
From this we find
\[\log D=9\cdot 73338\]
and since the semidiameters of the Earth and the planet expressed in seconds of arc are
\[\varrho'=8''6,\quad \varrho=8''0\]
the greatest apparent distance of the fixed star from the center of the planet, as seen from the center of the Earth, is (\Go{en-4-s21}{§ 21})
\[\nabla=30''7.\]

The constant logarithms needed to calculate the coefficients are now
\[\begin{array}{llll} \multicolumn{2}{c}{\text{for use in formula (21):}} & \multicolumn{2}{c}{\text{for use in formula (22):}} \\ \log(ka^{-\frac{3}{2}}) & =8\cdot 4465747, & \log k & =8\cdot 2355814, \\[7pt] \log(k\cos\varphi'a^{-\frac{3}{2}}) & =8\cdot 4465130, & \log(k\cos\varphi') & =8\cdot 2355197, \\[7pt] \log\sin\varphi & =7\cdot 8358807, & \log\sin\varphi' & =8\cdot 2266824. \end{array}\]

\NFolio{MB4}{377}From this we find for Antares
\[\begin{array}{llll} \text{(21)} & \log v=8\cdot 27400, & \text{(22)} & \log v'=8\cdot 23725, \\ & \psi=341^{\circ}\,32'\,46'', & & \psi'=13^{\circ}\,10'\,3'', \\ \text{(11)} & \chi=165\ 13\ 10, & & \chi'=134\ 8\ 26, \\ \text{(13) and (18)} & \omega=13^{\circ}\,7'\,24'', & & \\ \text{(12)} & \log c=7\cdot 68027, & & \log c'=8\cdot 09315, \end{array}\]
and from these by formulas \Go{en-eq-1376-15}{(15)} and \Go{en-eq-1376-16}{16)} we finally get
\[\tau=t'-(t-t')\,0\cdot 572, \quad \delta=-(t-t')\,10'\,58''.\]
The differences of longitude and latitude follow from formulas \Go{en-eq-1376-17}{(17)}.
\[l-\lambda=-(t-t')\,41'', \quad b-\beta=-(t-t')\,10'\,57''.\]

The time of conjunction is found from formula \Go{en-eq-1378-19}{(19)},
\[\tau=t'-(t-t')\,0\cdot 586\]
and the difference between the latitudes at that time from \Go{en-eq-1378-20}{(20)}.
\[b-\beta=-(t-t')\,10'\,59''.\]

Thus multiplying the differences found above by \(10'\,58''\) and \(0\cdot 572\) gives the following minimum distances and their times.
\[\begin{array}{rcrr} & & \overbrace{\hphantom{-405^{\mathrm{r}}+287^{\mathrm{d}}550}}^{\tau} & \overbrace{\hphantom{-0'\,53''}}^{\delta} \\ -405^{\mathrm{r}}+287^{\mathrm{d}}596-0\cdot 046 & = & -405^{\mathrm{r}}+287^{\mathrm{d}}550 & -0'\,53'' \\ -170+287\cdot 596-0\cdot 313 & = & -170+287\cdot 283 & -5'\,59 \\ -162+287\cdot 596+0\cdot 226 & = & -162+287\cdot 822 & +4\ 19 \\ +73+287\cdot 596-0\cdot 041 & = & +73+287\cdot 555 & -0\ 47 \\ +308+287\cdot 596-0\cdot 307 & = & +308+287\cdot 289 & -5\ 53 \\ +316+287\cdot 596+0\cdot 231 & = & +316+287\cdot 827 & +4\ 26 \\ +551+287\cdot 596-0\cdot 035 & = & +551+287\cdot 561 & -0\ 40 \end{array}\]
Since all these values of \(\delta\) have turned out greater than the maximum previously found, it is clear that no occultation of Antares by Venus occurs within this interval of nearly a thousand years if the elements of Venus are kept unchanged. For the period of these occultations we find about 2400 years by \Go{en-4-s28}{§ 28}.

We decided to put in one table the elements we have found for occultations of this fixed star, those still to be worked out from the other pair of anomalies, and the elements for occultations of the other stars indicated above. The table is arranged as follows. \NFolio{MB4}{378}After the fixed stars in the first column come first the mean longitudes \(L'\), \(L\) of the Earth and Venus needed for occultations of the stars, then the logarithms of the distance of Venus from the Earth, and then the times when the Earth occupies the assigned positions. Adding the differences \(t-t'\) to these times gives the times for Venus. For each position of the Earth and Venus we have included only the times \(t'\), \(t\) that are as close as possible to the epoch and at the same time differ little from each other, since one can easily derive as many other pairs as one likes from these by the method explained in the preceding example. Next, in the columns marked \(\mathrm{C}\delta\) and \(\mathrm{C}\tau\), come the coefficients of \(t-t'\), from which we can find the differences of latitude \(b-\beta\) at conjunction and the differences of time \(\tau-t'\), with \(\tau\) giving the time of conjunction. These coefficients were calculated by formulas \Go{en-eq-1378-19}{(19)}, \Go{en-eq-1378-20}{(20)} of \Go{en-4-s24}{§ 24}. Since higher powers of \(t-t'\) and \(b-\beta\) have been neglected in these formulas, the larger these coefficients are, the less exact they can be taken to be. Finally, the arcs and times in columns \(M\delta\) and \(M(t-t')\) give the greatest values of \(\delta\) and \(t-t'\) (\Go{en-4-s27}{§ 27}). Using them with the differences \(t-t'\) that we have found, we can tell with sufficient certainty whether an actual occultation or only a conjunction occurs. \NFolio{MB4}{379}\Wide{\fontsize{6.6}{8.4}\selectfont}{1.3pt}{\[\begin{array}{|c|r|r|r|c|r|r|r|r|r|r|} \hline & \text{Long. and lat. of fixed star} & L' & L & \log D & t' & t-t' & C\delta & C\tau & M\delta & M(t-t') \\ \hline \eta\,\Taurus & 57^{\circ}\,12'\,48'' & 190^{\circ}\,7'\,44'' & 155^{\circ}\,37'\,5'' & 9\cdot 77659 & -8^{\mathrm{r}}+91^{\mathrm{d}}289 & +0^{\mathrm{d}}077 & +0^{\circ}\,10'\,40'' & -0\cdot 343 & 27''8 & 0^{\mathrm{d}}043 \\ & +4\ 1\ 53 & 227\ 57\ 53 & 225\ 31\ 43 & & & & & & & \\ \hline \alpha\,\Leo & 147\ 4\ 1 & 7\ 22\ 18 & 87\ 52\ 45 & 0\cdot 05973 & +16+271\cdot 120 & -0\cdot 154 & +0\ 1\ 38 & +0\cdot 437 & 14\cdot 5 & 0\cdot 148 \\ & +0\ 27\ 35 & 282\ 48\ 44 & 247\ 57\ 49 & 9\cdot 76429 & -77+185\cdot 326 & -0\cdot 121 & -0\ 9\ 15 & -0\cdot 478 & 28\cdot 6 & 0\cdot 051 \\ \hline \alpha\,\Virgo & 201\ 3\ 57 & 49\ 34\ 15 & 60\ 17\ 12 & 9\cdot 50127 & -18+313\cdot 935 & -0\cdot 019 & -9\ 34\ 32 & +41\cdot 131 & 52\cdot 3 & 0\cdot 002 \\ & -2\ 2\ 20 & 336\ 32\ 42 & 290\ 20\ 28 & 9\cdot 84927 & +161+239\cdot 843 & +0\cdot 011 & -0\ 8\ 5 & +0\cdot 016 & 23\cdot 5 & 0\cdot 048 \\ \hline \alpha\,\Libra & 222\ 18\ 25 & 30\ 39\ 55 & 240\ 9\ 43 & 0\cdot 21856 & -67+294\cdot 753 & +0\cdot 283 & -0\ 1\ 4 & +0\cdot 531 & 10\cdot 0 & 0\cdot 157 \\ & +0\ 21\ 34 & 68\ 11\ 55 & 78\ 3\ 44 & 9\cdot 48480 & +153+332\cdot 835 & +0\cdot 163 & -4\ 37\ 56 & +21\cdot 962 & 54\cdot 4 & 0\cdot 003 \\ \hline \beta\,\Scorpio & 240\ 24\ 39 & 80\ 33\ 12 & 212\ 31\ 23 & 0\cdot 19621 & +283+345\cdot 370 & +0\cdot 099 & -0\ 1\ 14 & +0\cdot 522 & 10\cdot 6 & 0\cdot 143 \\ & +1\ 2\ 7 & 76\ 32\ 13 & 82\ 13\ 44 & 9\cdot 44165 & +105+341\cdot 295 & -0\cdot 054 & -1\ 56\ 47 & +9\cdot 187 & 59\cdot 6 & 0\cdot 009 \\ \hline \alpha\,\Scorpio & 246\ 59\ 6 & 51\ 13\ 57 & 43\ 49\ 45 & 9\cdot 45470 & +121+315\cdot 621 & -0\cdot 229 & -1\ 28\ 37 & +10\cdot 044 & 58\cdot 3 & 0\cdot 011 \\ & -4\ 32\ 32 & 23\ 56\ 40 & 350\ 22\ 12 & 9\cdot 73338 & +73+287\cdot 596 & +0\cdot 071 & -0\ 10\ 59 & -0\cdot 586 & 30\cdot 7 & 0\cdot 047 \\ \hline \end{array}\]}

The second pair of longitudes of Earth and Venus for \(\eta\) Tauri differs by only \(2^{\circ}\,26'\), so the apparent distance of Venus from the Sun is too small to allow the fixed stars it occults to be observed. We have therefore omitted the remaining elements of these occultations.

Since \(\eta\,\Taurus\) is surrounded by a great number of stars of fainter magnitudes, there will almost always be several occultations well worth observing when the planet is near it. We may therefore take a much larger maximum apparent distance here, say \(\pm 30'\). This will raise the maximum \(t-t'\) for the first pair of longitudes to about three days.

At the time \(+16^{\mathrm{r}}\,271^{\mathrm{d}}120\) given for Regulus, the difference \(t-t'=-0^{\mathrm{d}}154\) only slightly exceeds the maximum difference \(0^{\mathrm{d}}148\). I therefore calculated this conjunction of Regulus and Venus more carefully, taking account of perturbations and the aberration of light, from the latest solar tables of the celebrated \Name{de Zach} and the tables of Venus of the celebrated \Name{de Lindenau}. I found the minimum distance \(18''8\) and, for the Seeberg meridian, its time, September 29, 1817, \(4^{\mathrm{h}}\,4'\,6''\) in the morning. From this table itself, however, the resulting figures are \(15''1\) for the distance and September 29, 1817, \(4^{\mathrm{h}}\,17\) for the time.

\selectlanguage{english}\frenchspacing
\UnitStart{5}{No. 5}{5. A Contribution to the Theory of Solving Numerical Equations (1852)}
\Source{\emph{Leipziger Sitzungsberichte, math.-phys. Classe}~4 (1852). \emph{Gesammelte Werke}~IV (1887), pp.~381--386}
\PaperTitle{\NFolio{MB4}{381}A Contribution to the Theory of Solving Numerical Equations.}
\Center{[Berichte über die Verhandlungen der K. S. Gesellschaft der Wissenschaften zu Leipzig, Mathem.-physische Classe, vol. 4, pp. 1--4. Session of February 21, 1852.]}
\NFolio{MB4}{383}Let \(X\) denote a given real function of \(x\), and suppose we seek a real value of \(x\) satisfying the equation
\[X=0.\]
If we already know two values \(a\) and \(b\) of \(x\) that differ little from each other and for which \(X\) takes two values \(A\) and \(B\) that differ little from zero, then, as we know, the differences among \(a\), \(b\) and the required value of \(x\), which we will call \(c\), are very nearly proportional to the corresponding differences among \(A\), \(B\) and \(0\). Thus, very nearly,
\[a-c:b-c:a-b=A:B:A-B\]
and with it
\[\EqKey{en-eq-1416-1}c=b+(b-a)\frac{B}{A-B}.\tag{1}\]

If for the value \(c\) of \(x\) calculated in this way we find that \(X\) equals \(C\) instead of zero, we find in the same way a value of \(x\) considerably closer to the one we seek,
\[\EqKey{en-eq-1417-2}d=c+(c-b)\frac{C}{B-C}\tag{2}\]
and in the same way, if \(x=d\) gives \(X=D\), a value of \(x\) still one degree more accurate,
\[\EqKey{en-eq-1417-3}e=d+(d-c)\frac{D}{C-D}\tag{3}\]
and so on. But the fourth approximation \(d\) and the following ones \(e\), and so on, can be found with considerably greater accuracy than that given by formulas \Go{en-eq-1417-2}{(2)}, \Go{en-eq-1417-3}{(3)}, etc. For when we come to calculate \(d\), we already know three pairs of corresponding values of \(x\) and \(X\), namely \(a\) and \(A\), \(b\) and \(B\), \(c\) and \(C\). We will therefore find \(d\) with a good deal more accuracy if, besides taking account of the second and third pairs as before, we also include the first. Likewise, \NFolio{MB4}{384}we will find the fifth approximation \(e\) far more accurately than by \Go{en-eq-1417-3}{(3)} if, besides \(d\) and \(D\), \(c\) and \(C\), we also take into account the pair \(b\) and \(B\), or even the pair \(a\) and \(A\) as well, and so on.

What is remarkable here is the very simple form to which the formulas needed for this more precise calculation can be reduced. I already collected these simple formulas in \Go{en-4-s15}{§ 15}\Fn{[Page 355 of this volume.]} of the occasional paper \emph{De computandis occultationibus fixarum per planetas} that I published in 1815. If I now take the liberty of returning to them, it is chiefly because, at least at first sight, they do not seem there to have the general applicability of which they are indeed capable, and because they are given there without a derivation, which I will now supply.

To find the more accurate value of \(d\) first, turn things around and regard \(x\) as a function of \(X\) taking the values \(a\), \(b\), \(c\) for \(X=A\), \(B\), \(C\), respectively. Then by the well-known interpolation formula given by \Sp{Lagrange}, the value of \(x\) corresponding to any other value of \(X\) is
\[x=a\frac{(X-B)(X-C)}{(A-B)(A-C)}+b\frac{(X-A)(X-C)}{(B-A)(B-C)}+c\frac{(X-A)(X-B)}{(C-A)(C-B)}\]
and hence, setting \(X=0\), for which we want \(x=d\), we have
\[\EqKey{en-eq-1419-4}d=a\frac{BC}{(A-B)(A-C)}+b\frac{AC}{(B-A)(B-C)}+c\frac{AB}{(C-A)(C-B)}.\tag{4}\]
But the following identity holds among \(A\), \(B\) and \(C\):
\[\EqKey{en-eq-1419-5}1=\frac{BC}{(A-B)(A-C)}+\frac{AC}{(B-A)(B-C)}+\frac{AB}{(C-A)(C-B)}.\tag{5}\]

Multiplying this equation by \(c\) and subtracting it from \Go{en-eq-1419-4}{(4)} gives the somewhat simpler formula for calculating \(d\),
\[\EqKey{en-eq-1420-6}d=c+(a-c)\frac{BC}{(A-B)(A-C)}+(b-c)\frac{AC}{(B-A)(B-C)}\tag{6}\]
which admits of further simplification if we account for relation \Go{en-eq-1416-1}{(1)}, which already holds among \(a\), \(b\), \(c\) and \(A\), \(B\). Indeed, with this equation, which can also be written \NFolio{MB4}{385}\[a-c=(b-c)\frac{A}{B}\tag{7}\]
equation \Go{en-eq-1420-6}{(6)} reduces to
\[d=c+(b-c)AC\left[\frac{1}{(A-B)(A-C)}+\frac{1}{(B-A)(B-C)}\right]\]
that is,
\[\EqKey{en-eq-1420-2S}d=c+(c-b)\frac{C}{B-C}\cdot\frac{A}{A-C}\tag{2*}\]
by the identity
\[\frac{1}{(A-B)(A-C)}+\frac{1}{(B-A)(B-C)}+\frac{1}{(C-A)(C-B)}=0.\]

As we see, this more accurate value of \(d\) comes from the earlier formula \Go{en-eq-1417-2}{(2)} by multiplying its second term for \(d\) by the additional fraction \(\frac{A}{A-C}\), a fraction that, because \(C\) is small compared with \(A\), will differ only slightly from unity.

Similarly, if we take the pair \(b\) and \(B\) into account in addition to the pairs \(d\) and \(D\), \(c\) and \(C\), we find as the fifth approximation
\[e=d+(d-c)\frac{D}{C-D}\cdot\frac{B}{B-D}.\tag{3*}\]

This approximation, however, can be made still more accurate by taking the first pair \(a\) and \(A\) into account as well. Even if practice does not call for it, it might be worth the trouble, for the sake of theory, to carry out the additional calculation this requires.

First, by \Sp{Lagrange}, from the four pairs of corresponding values \(a\) and \(A\), \(\ldots\), \(d\) and \(D\), we find for any fifth pair \(x\) and \(X\),
\[x=a\frac{(X-B)(X-C)(X-D)}{(A-B)(A-C)(A-D)}+\ldots+d\frac{(X-A)(X-B)(X-C)}{(D-A)(D-B)(D-C)}\]
and hence for \(X=0\),
\[\EqKey{en-eq-1424-8}e=-a\frac{BCD}{(A-B)(A-C)(A-D)}-\ldots-d\frac{ABC}{(D-A)(D-B)(D-C)}.\tag{8}\]

Setting \(a=b=c=d=e=1\) here gives an identity among \(A\), \(B\), \(C\), \(D\). If we multiply it by \(d\) and subtract it from \Go{en-eq-1424-8}{(8)}, we get \NFolio{MB4}{386}\[\EqKey{en-eq-1425-9}\begin{aligned} e=d&-(a-d)\frac{BCD}{(A-B)(A-C)(A-D)} \\ &-(b-d)\frac{ACD}{(B-A)(B-C)(B-D)}-(c-d)\frac{ABD}{(C-A)(C-B)(C-D)}. \end{aligned}\tag{9}\]

Much as before, let us now eliminate the differences \(a-d\) and \(b-d\) using relations \Go{en-eq-1419-4}{(4)} and \Go{en-eq-1420-2S}{(2*)}, which already hold among \(a\), \(b\), \(c\), \(d\).

Subtracting equation \Go{en-eq-1419-5}{(5)} multiplied by \(d\) from equation \Go{en-eq-1419-4}{(4)} leaves
\[\begin{aligned} 0=(a-d)\frac{BC}{(A-B)(A-C)}&+(b-d)\frac{AC}{(B-A)(B-C)} \\ &+(c-d)\frac{AB}{(C-A)(C-B)}, \end{aligned}\]
and with this \Go{en-eq-1425-9}{(9)} reduces to
\[\EqKey{en-eq-1427-10}\begin{aligned} e=d&+(b-d)\frac{ACD}{(B-C)(A-D)(B-D)} \\ &-(c-d)\frac{ABD}{(B-C)(A-D)(C-D)}. \end{aligned}\tag{10}\]
Further, by \Go{en-eq-1420-2S}{(2*)}
\[\begin{aligned} b-d=b-c+c-d&=(c-d)\frac{(B-C)(A-C)}{CA}+c-d \\ &=(c-d)\left[\frac{B}{C}-\frac{B-C}{A}\right], \end{aligned}\]
and with this value of \(b-d\), a simple reduction turns \Go{en-eq-1427-10}{(10)} into
\[e=d+(d-c)\left[\frac{D}{C-D}\cdot\frac{B}{B-D}\cdot\frac{A}{A-D}+\frac{DC}{(B-D)(A-D)}\right]\tag{3**}\]
which is the desired formula.

\selectlanguage{english}\frenchspacing
\UnitStart{6}{No. 6}{6. An Analytical Investigation of Certain Peculiar Properties of Trigonometric Equations (1815)}
\Source{Leipzig, 1815. \emph{Gesammelte Werke}~IV (1887), pp.~387--415}
\PaperTitle{\NFolio{MB4}{387}An Analytical Investigation of Certain Peculiar Properties of Trigonometric Equations.}
\Center{Leipzig, 1815.}
\Center{\emph{With a Manuscript Addition from the Author's Estate.}}
\NFolio{MB4}{388}A dissertation that \Sp{August Ferdinand Möbius}, Doctor of Philosophy, Master of Liberal Arts, will defend publicly on April 19, 1815, by authority of the most distinguished Faculty of Philosophy of Leipzig, with \Sp{August Lang}, a law student from Collmen near Freiberg, as associate.

\ShortRule
\Head{\HeadMark{6-h1432}{Theses}Theses.}
I. The only general and absolute definition of powers is the one based on the analytical expansion of the quantity \(e^{x}\) into a series, where \(e\) denotes the base of natural logarithms.

II. Those who maintain that the logarithms of quantities of the form \(a^{m}\) equal \(m\) times the logarithms of \(a\) are mistaken.

III. Although angles of contact cannot be compared with rectilinear angles and vanish altogether in comparison with them, they can nevertheless stand to one another in any assignable ratios.

IV. The theory of the motion of bodies is rightly counted as part of pure mathematics.

V. It is wrong to define an axiom as a proposition that you must acknowledge as true as soon as you grasp it.

VI. The division of definitions into verbal and real definitions is wholly meaningless.

VII. Jurisprudence today benefits more from a sound knowledge of mathematics than from a deep knowledge of Roman antiquities.

VIII. There is reason to support the opinion of the celebrated \Sp{Jacob Bernoulli} that all disciplines need mathematics, while mathematics needs none and suffices entirely for itself.

\NFolio{MB4}{389}\Head{\HeadMark{6-h1441}{On Trigonometric Equations in General}On Trigonometric Equations in General.}
\SecKey{6-s1}§ 1. One may wonder how it came about that algebra was defined as the science that teaches us how to find the values of unknown quantities in general from the relations between them and other, known quantities, while a function of a variable was called algebraic if, when set equal to zero, it admits only a limited number of values of that variable. This contradiction in the definitions arises from the weakness of algebra itself. Although it begins by proudly promising to solve all equations, it extends only to investigating the properties of those with finitely many roots, and cannot even supply us with a general method for solving those. Equations constructed from infinitely many roots must indeed have the same properties as those algebra usually treats. Yet if definite laws are assumed to hold among the infinitely many roots, for otherwise an equation made up of infinitely many terms could neither be conceived nor solved in any way, the unknown will necessarily be found involved in transcendental functions. Many of these have been studied more closely with higher analysis, but they can be connected and combined in so many ways that any more general account of the nature of equations of this sort seems far beyond the powers of algebra in its present state.

Yet if it seems worth attempting to bring transcendental functions under the sway of algebra as well, we think we must begin with trigonometric equations. They suggest themselves naturally when the roots assumed are infinite in number but governed by definite laws.

For take the general term of some series \(=y=f(x)\), from which the individual roots of the equation are to be derived by successively substituting the integers for \(x\). \NFolio{MB4}{390}The equation that results will then be
\[\EqKey{en-eq-1444-1}\ldots[y-f(-2)][y-f(-1)][y-f(0)][y-f(1)][y-f(2)]\ldots=0.\tag{1}\]

Now introduce the inverse of the function \(f\), which we will denote by the letter \(\mathrm{F}\), so that the equations
\[y=f(x), \quad \mathrm{F}(y)=x\]
can be taken as identical. Equation \Go{en-eq-1444-1}{(1)} can then be written
\[\ldots[\mathrm{F}(y)+2][\mathrm{F}(y)+1]\mathrm{F}(y)[\mathrm{F}(y)-1][\mathrm{F}(y)-2]\ldots=0\tag{2}\]
or in the form
\[\pi\mathrm{F}(y)\left(1-\frac{\pi\mathrm{F}(y)}{\pi}\right)\left(1+\frac{\pi\mathrm{F}(y)}{\pi}\right)\left(1-\frac{\pi\mathrm{F}(y)}{2\pi}\right)\left(1+\frac{\pi\mathrm{F}(y)}{2\pi}\right)\ldots=0\]
with \(\pi\) denoting the half circumference of the circle of unit radius. But since this product is the sine of the arc \(\pi\mathrm{F}(y)\), the equation can be reduced to the very short form
\[\sin[\pi\mathrm{F}(y)]=0.\]

Now if the roots of the equation are the terms of several series, whose general terms we will call \(f(x)\), \(f'(x)\), \(f''(x)\), \(\ldots\), form the individual equations as before.
\[\sin[\pi\mathrm{F}(y)]=0, \quad \sin[\pi\mathrm{F}'(y)]=0, \quad \sin[\pi\mathrm{F}''(y)]=0, \quad \text{etc.}\]
The product thus takes in all the given roots of the individual equations.
\[\sin[\pi\mathrm{F}(y)]\sin[\pi\mathrm{F}'(y)]\sin[\pi\mathrm{F}''(y)]\ldots=0\]
By the familiar rules of trigonometry it can finally be reduced to the form
\[\EqKey{en-eq-1446-3}a\sin Y+b\sin Y'+c\sin Y''+\ldots=0\tag{3}\]
where \(Y\), \(Y'\), \(Y''\), \(\ldots\) denote functions of the unknown quantity \(y\), easily derived from the foregoing \(\mathrm{F}(y)\), \(\mathrm{F}'(y)\), \(\mathrm{F}''(y)\), \(\ldots\).

\SecKey{6-s2}§ 2. A few examples will help illustrate what precedes.

\SecKey{6-i1448}1) Find the equation whose roots form the following arithmetic progression.
\[\ldots, a-2b, \quad a-b, \quad a, \quad a+b, \quad a+2b, \ldots\]

Its general term gives the following.
\[y=a+bx, \quad \text{we have at once} \quad x=\frac{y-a}{b}\]
\NFolio{MB4}{391}The required equation is therefore
\[\sin\left(\pi\frac{y-a}{b}\right)=0\]

2) Let \(y=x^{2}\). The roots of the equation
\[\sin(\pi\sqrt{y})=0\]
will be all the square numbers, \(0\), \(1\), \(4\), \(9\), \(16\), \(\ldots\)

3) If we were to construct an equation whose roots are all the triangular numbers, we would have
\[y=\frac{x\cdot x-1}{2}, \quad \text{and consequently} \quad x=\frac{1\pm\sqrt{1+8y}}{2}.\]
Hence the equation itself is
\[\sin\frac{\pi}{2}\left(1\pm\sqrt{1+8y}\right)=\cos\left(\frac{\pi}{2}\sqrt{1+8y}\right)=0.\]

4) The equation whose roots are the terms of a geometric progression with general term \(y=a^{x}\) is
\[\sin\left(\pi\frac{ly}{la}\right)=0.\]

5) If the general terms for the roots are given as
\[\frac{x+2}{x}, \quad \frac{x+3}{x}, \quad \frac{x+5}{x}\]
the individual equations formed from them will be
\[\sin\frac{2\pi}{1-y}=0, \quad \sin\frac{3\pi}{1-y}=0, \quad \sin\frac{5\pi}{1-y}=0\]
and their product,
\[\sin\frac{10\pi}{1-y}+\sin\frac{6\pi}{1-y}+\sin\frac{4\pi}{1-y}=0\]
or
\[\sin\frac{10\pi y}{1-y}+\sin\frac{6\pi y}{1-y}+\sin\frac{4\pi y}{1-y}=0\]
will give us the required equation.

\SecKey{6-s3}§ 3. Of all the equations that can be included in form \Go{en-eq-1446-3}{(3)} of \Go{en-6-s1}{art. 1}, the simplest are certainly those whose roots form arithmetic progressions. For since such equations arise by multiplying the factors
\[\sin\frac{\pi(y-a)}{b}, \quad \sin\frac{\pi(y-a')}{b'}, \quad \sin\frac{\pi(y-a'')}{b''}, \quad \text{etc.}\]
\NFolio{MB4}{392}the functions that we denoted above by the letters \(Y\), \(Y'\), \(Y''\), \(\ldots\) will all have the form \(my+\mathrm{A}\). Here \(m\) will be a numerical quantity formed by combining the fractions \(\frac{\pi}{b}\), \(\frac{\pi}{b'}\), \(\frac{\pi}{b''}\), \(\ldots\) by addition and subtraction, and \(\mathrm{A}\) similarly by combining the fractions \(\frac{a\pi}{b}\), \(\frac{a'\pi}{b'}\), \(\frac{a''\pi}{b''}\), \(\ldots\). Thus to make the equation as simple as possible, take each of the quantities \(b\), \(b'\), \(b''\), \(\ldots\), or common differences of the arithmetic progressions, equal to the full circumference of the circle. The number \(m\) is then either an integer or an integer increased by half a unit, according as the number of factors is even or odd. The individual factors take the forms
\[\sin\frac{1}{2}(\varphi-\alpha), \quad \sin\frac{1}{2}(\varphi-\beta), \ldots\]
if in place of \(y\) we introduce the letter \(\varphi\), which is more usual for denoting circular arcs. Finally, the general terms of the progressions can be given by the expressions
\[\alpha+2\varkappa\pi, \quad \beta+2\varkappa\pi, \quad \ldots\]
If we substitute all integers for \(\varkappa\) in these expressions, all the roots of the equation will come out in succession.

These are the equations whose properties we mean to investigate more closely in the following pages of this little work. To distinguish them from other trigonometric equations we call them \Sp{periodic}, after the nature of their roots. For it is clear from what precedes that between any endpoints spaced \(=2\pi\) apart, the roots always recur in the same order.

\ShortRule
\Head{\HeadMark{6-h1457}{On the Relations Between the Coefficients and Roots of Periodic Equations}On the Relations Between the Coefficients and Roots of Periodic Equations.}
\SecKey{6-s4}§ 4. \Sp{Problem}. \emph{Expand the periodic equation whose roots are \(\alpha+2\varkappa\pi\), \(\beta+2\varkappa\pi\), \(\gamma+2\varkappa\pi\), \(\ldots\) \(\mu+2\varkappa\pi\).}

We know from what has already been said that it will be the product of the individual equations
\[\sin\frac{1}{2}(\varphi-\alpha)=0, \quad \sin\frac{1}{2}(\varphi-\beta)=0, \quad \ldots \quad \sin\frac{1}{2}(\varphi-\mu)=0.\]
So it remains to expand the product \NFolio{MB4}{393}\[\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi-\beta)\ldots\sin\frac{1}{2}(\varphi-\mu)\]
into a series proceeding by sines or cosines of multiples of \(\frac{1}{2}\varphi\). This could of course be done by repeated use of the familiar rules for multiplying sines and cosines. But we thought the work could be carried through much more conveniently and generally by bringing in imaginary quantities. For if, to be brief, \(\sqrt{-1}\) is denoted by the letter \(i\), we have
\[\begin{aligned} 2i\sin\frac{1}{2}(\varphi-\alpha)&=\cos\frac{1}{2}(\varphi-\alpha)+i\sin\frac{1}{2}(\varphi-\alpha)-\cos\frac{1}{2}(\alpha-\varphi)-i\sin\frac{1}{2}(\alpha-\varphi) \\ &=\frac{\cos\frac{1}{2}\varphi+i\sin\frac{1}{2}\varphi}{\cos\frac{1}{2}\alpha+i\sin\frac{1}{2}\alpha}-\frac{\cos\frac{1}{2}\alpha+i\sin\frac{1}{2}\alpha}{\cos\frac{1}{2}\varphi+i\sin\frac{1}{2}\varphi}. \end{aligned}\]
Thus if we set
\[\cos\frac{1}{2}\varphi+i\sin\frac{1}{2}\varphi=x, \quad \cos\frac{1}{2}\alpha+i\sin\frac{1}{2}\alpha=\mathfrak{a}\]
and in the same way
\[\cos\frac{1}{2}\beta+i\sin\frac{1}{2}\beta=\mathfrak{b}, \quad \cos\frac{1}{2}\gamma+i\sin\frac{1}{2}\gamma=\mathfrak{c}, \ldots \quad \cos\frac{1}{2}\mu+i\sin\frac{1}{2}\mu=\mathfrak{m}\]
and if the number of quantities \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\mu\) is \(m\), then
\Wide{\footnotesize}{2.6pt}{\[\begin{aligned} &2^{m}i^{m}\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi-\beta)\ldots\sin\frac{1}{2}(\varphi-\mu)=\left(\frac{x}{\mathfrak{a}}-\frac{\mathfrak{a}}{x}\right)\left(\frac{x}{\mathfrak{b}}-\frac{\mathfrak{b}}{x}\right)\cdots\left(\frac{x}{\mathfrak{m}}-\frac{\mathfrak{m}}{x}\right) \\ &=\frac{x^{2m}-(\mathfrak{a}^{2}+\mathfrak{b}^{2}+\mathfrak{c}^{2}+\ldots)x^{2m-2}+(\mathfrak{a}^{2}\mathfrak{b}^{2}+\mathfrak{a}^{2}\mathfrak{c}^{2}+\mathfrak{b}^{2}\mathfrak{c}^{2}+\ldots)x^{2m-4}-(\mathfrak{a}^{2}\mathfrak{b}^{2}\mathfrak{c}^{2}+\ldots)x^{2m-6}+\ldots\pm\mathfrak{a}^{2}\mathfrak{b}^{2}\mathfrak{c}^{2}..\mathfrak{m}^{2}}{\mathfrak{a}\mathfrak{b}\mathfrak{c}..\mathfrak{m}\,x^{m}} \\ &=\frac{x^{m}}{\mathfrak{a}\mathfrak{b}\mathfrak{c}..\mathfrak{m}} \\ &-x^{m-2}\left[\frac{1}{\mathfrak{a}^{-1}\mathfrak{b}\mathfrak{c}..\mathfrak{m}}+\frac{1}{\mathfrak{a}\mathfrak{b}^{-1}\mathfrak{c}..\mathfrak{m}}+\frac{1}{\mathfrak{a}\mathfrak{b}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}}+\ldots\right] \\ &+x^{m-4}\left[\frac{1}{\mathfrak{a}^{-1}\mathfrak{b}^{-1}\mathfrak{c}..\mathfrak{m}}+\frac{1}{\mathfrak{a}^{-1}\mathfrak{b}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}}+\frac{1}{\mathfrak{a}\mathfrak{b}^{-1}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}}+\ldots\right] \\ &-x^{m-6}\left[\frac{1}{\mathfrak{a}^{-1}\mathfrak{b}^{-1}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}}+\ldots\right] \\ &\text{etc.} \quad \text{etc.} \\ &\mp\frac{1}{x^{m-6}}\left[\mathfrak{a}^{-1}\mathfrak{b}^{-1}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}+\ldots\right] \\ &\pm\frac{1}{x^{m-4}}\left[\mathfrak{a}^{-1}\mathfrak{b}^{-1}\mathfrak{c}..\mathfrak{m}+\mathfrak{a}^{-1}\mathfrak{b}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}+\mathfrak{a}\mathfrak{b}^{-1}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}+\ldots\right] \\ &\mp\frac{1}{x^{m-2}}\left[\mathfrak{a}^{-1}\mathfrak{b}\mathfrak{c}..\mathfrak{m}+\mathfrak{a}\mathfrak{b}^{-1}\mathfrak{c}..\mathfrak{m}+\mathfrak{a}\mathfrak{b}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}+\ldots\right] \\ &\pm\frac{1}{x^{m}}\mathfrak{a}\mathfrak{b}\mathfrak{c}..\mathfrak{m} \end{aligned}\]}
\NFolio{MB4}{394}\[\begin{aligned} &=\frac{x^{m}}{\mathfrak{a}\mathfrak{b}\mathfrak{c}..\mathfrak{m}}\pm\frac{\mathfrak{a}\mathfrak{b}\mathfrak{c}..\mathfrak{m}}{x^{m}} \\ &-\left[\frac{x^{m-2}}{\mathfrak{a}^{-1}\mathfrak{b}\mathfrak{c}..\mathfrak{m}}\pm\frac{\mathfrak{a}^{-1}\mathfrak{b}\mathfrak{c}..\mathfrak{m}}{x^{m-2}}\right]-\left[\frac{x^{m-2}}{\mathfrak{a}\mathfrak{b}^{-1}\mathfrak{c}..\mathfrak{m}}\pm\frac{\mathfrak{a}\mathfrak{b}^{-1}\mathfrak{c}..\mathfrak{m}}{x^{m-2}}\right]-\ldots \\ &+\left[\frac{x^{m-4}}{\mathfrak{a}^{-1}\mathfrak{b}^{-1}\mathfrak{c}..\mathfrak{m}}\pm\frac{\mathfrak{a}^{-1}\mathfrak{b}^{-1}\mathfrak{c}..\mathfrak{m}}{x^{m-4}}\right]+\left[\frac{x^{m-4}}{\mathfrak{a}^{-1}\mathfrak{b}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}}\pm\frac{\mathfrak{a}^{-1}\mathfrak{b}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}}{x^{m-4}}\right]+\ldots \\ &-\left[\frac{x^{m-6}}{\mathfrak{a}^{-1}\mathfrak{b}^{-1}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}}\pm\frac{\mathfrak{a}^{-1}\mathfrak{b}^{-1}\mathfrak{c}^{-1}\mathfrak{d}..\mathfrak{m}}{x^{m-6}}\right]-\ldots \\ &+\text{ etc.} \end{aligned}\]
where the upper signs apply if \(m\) is even and the lower if it is odd.

Now replacing \(x\), \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{m}\) by the quantities \(\varphi\), \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\mu\) gives
\[\begin{aligned} &2^{m}i^{m}\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi-\beta)\ldots\sin\frac{1}{2}(\varphi-\mu)= \\ &=\left\{\begin{aligned} &\cos\frac{1}{2}[m\varphi-(\alpha+\beta+\ldots\mu)]+i\sin\frac{1}{2}[m\varphi-(\alpha+\beta+\ldots\mu)] \\ &\pm\cos\frac{1}{2}[\alpha+\beta+\ldots+\mu-m\varphi]\pm i\sin\frac{1}{2}[\alpha+\beta+\ldots+\mu-m\varphi] \end{aligned}\right\} \\ &-\left\{\begin{aligned} &\cos\frac{1}{2}[(m-2)\varphi-(-\alpha+\beta+\ldots\mu)]+i\sin\frac{1}{2}[(m-2)\varphi-(-\alpha+\beta+\ldots\mu)] \\ &\pm\cos\frac{1}{2}[-\alpha+\beta+\ldots+\mu-(m-2)\varphi]\pm i\sin\frac{1}{2}[-\alpha+\beta+\ldots+\mu-(m-2)\varphi] \end{aligned}\right\}-\ldots \\ &+\left\{\begin{aligned} &\cos\frac{1}{2}[(m-4)\varphi-(-\alpha-\beta+\gamma+\ldots\mu)]+i\sin\frac{1}{2}[(m-4)\varphi-(-\alpha-\beta+\gamma+\ldots\mu)] \\ &\pm\cos\frac{1}{2}[-\alpha-\beta+\gamma+\ldots+\mu-(m-4)\varphi]\pm i\sin\frac{1}{2}[-\alpha-\beta+\gamma+\ldots+\mu-(m-4)\varphi] \end{aligned}\right\}+\ldots \\ &-\text{ etc.} \quad \text{etc.} \end{aligned}\]
So taking \(m\) first to be even, \(=2n\), we get
\[\begin{aligned} &\pm 2^{2n-1}\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi-\beta)\ldots\sin\frac{1}{2}(\varphi-\mu)= \\ &=\cos[n\varphi-\frac{1}{2}(\alpha+\beta+\gamma+\ldots+\mu)] \\ &-\cos[(n-1)\varphi-\frac{1}{2}(-\alpha+\beta+\ldots+\mu)]-\cos[(n-1)\varphi-\frac{1}{2}(\alpha-\beta+\ldots+\mu)]-\ldots \\ &+\cos[(n-2)\varphi-\frac{1}{2}(-\alpha-\beta+\gamma+\ldots+\mu)]+\cos[(n-2)\varphi-\frac{1}{2}(\alpha-\beta-\gamma+\ldots+\mu)]+\ldots \\ &-\cos[(n-3)\varphi-\frac{1}{2}(-\alpha-\beta-\gamma+\ldots+\mu)]-\ldots \\ &+\text{ etc.} \\ &\mp\cos[\varphi-\frac{1}{2}(-\alpha-\beta-\ldots-\varepsilon+\zeta+\ldots+\mu)]\mp\ldots \\ &\pm\frac{1}{2}\cos\frac{1}{2}[-\alpha-\beta-\ldots-\zeta+\ldots+\mu]\pm\ldots\pm\frac{1}{2}\cos\frac{1}{2}[\alpha+\beta+\ldots+\zeta-\ldots-\mu], \end{aligned}\]
where the \((n-1)\)th and \(n\)th of the quantities \(\alpha\), \(\beta\), \(\ldots\) \(\mu\) are called \(\varepsilon\), \(\zeta\).

Secondly, if \(m\) is taken to be odd and the first \(\frac{m-1}{2}\) of the quantities \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\mu\) are \(\alpha\), \(\beta\), \(\ldots\) \(\varepsilon\), \(\zeta\), the same method gives \NFolio{MB4}{395}\[\begin{aligned} &\pm 2^{m-1}\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi-\beta)\ldots\sin\frac{1}{2}(\varphi-\mu)= \\ &=\sin\frac{1}{2}[m\varphi-(\alpha+\beta+\gamma+\ldots+\mu)] \\ &-\sin\frac{1}{2}[(m-2)\varphi-(-\alpha+\beta+\ldots+\mu)]-\sin\frac{1}{2}[(m-2)\varphi-(\alpha-\beta+\ldots+\mu)]-\ldots \\ &+\sin\frac{1}{2}[(m-4)\varphi-(-\alpha-\beta+\gamma+\ldots+\mu)]+\sin\frac{1}{2}[(m-4)\varphi-(-\alpha+\beta-\gamma+\ldots+\mu)]+\ldots \\ &-\text{ etc.} \\ &\mp\sin\frac{1}{2}[3\varphi-(-\alpha-\beta-\ldots-\varepsilon+\zeta+\ldots+\mu)]\mp\ldots \\ &\pm\sin\frac{1}{2}[\varphi-(-\alpha-\beta-\ldots-\zeta+\ldots+\mu)]\pm\ldots\pm\sin\frac{1}{2}[\varphi-(\alpha+\beta+\ldots+\zeta+\eta-\ldots-\mu)]. \end{aligned}\]

Put, then,
\[\begin{aligned} \sin\Sigma&=\sin\frac{1}{2}(\alpha+\beta+\gamma+\ldots+\mu) \\ \cos\Sigma&=\cos\frac{1}{2}(\alpha+\beta+\gamma+\ldots+\mu) \\ a\sin A&=\sin\frac{1}{2}(-\alpha+\beta+\gamma+\ldots+\mu)+\sin\frac{1}{2}(\alpha-\beta+\gamma+\ldots+\mu) \\ &\quad+\sin\frac{1}{2}(\alpha+\beta-\gamma+\ldots+\mu)+\ldots \\ a\cos A&=\cos\frac{1}{2}(-\alpha+\beta+\gamma+\ldots+\mu)+\cos\frac{1}{2}(\alpha-\beta+\gamma+\ldots+\mu) \\ &\quad+\cos\frac{1}{2}(\alpha+\beta-\gamma+\ldots+\mu)+\ldots \\ b\sin B&=\sin\frac{1}{2}(-\alpha-\beta+\gamma+\ldots+\mu)+\sin\frac{1}{2}(-\alpha+\beta-\gamma+\ldots+\mu) \\ &\quad+\sin\frac{1}{2}(\alpha-\beta-\gamma+\ldots+\mu)+\ldots \\ b\cos B&=\cos\frac{1}{2}(-\alpha-\beta+\gamma+\ldots+\mu)+\cos\frac{1}{2}(-\alpha+\beta-\gamma+\ldots+\mu) \\ &\quad+\cos\frac{1}{2}(\alpha-\beta-\gamma+\ldots+\mu)+\ldots \\ c\sin C&=\sin\frac{1}{2}(-\alpha-\beta-\gamma+\ldots+\mu)+\ldots \\ c\cos C&=\cos\frac{1}{2}(-\alpha-\beta-\gamma+\ldots+\mu)+\ldots \end{aligned}\]
or, what comes to the same thing,
\[\begin{aligned} a\sin(\Sigma-A)&=\sin\alpha+\sin\beta+\sin\gamma+\ldots+\sin\mu \\ a\cos(\Sigma-A)&=\cos\alpha+\cos\beta+\cos\gamma+\ldots+\cos\mu \\ b\sin(\Sigma-B)&=\sin(\alpha+\beta)+\sin(\alpha+\gamma)+\sin(\beta+\gamma)+\ldots \\ b\cos(\Sigma-B)&=\cos(\alpha+\beta)+\cos(\alpha+\gamma)+\cos(\beta+\gamma)+\ldots \\ c\sin(\Sigma-C)&=\sin(\alpha+\beta+\gamma)+\ldots \\ c\cos(\Sigma-C)&=\cos(\alpha+\beta+\gamma)+\ldots \\ &\quad\text{etc.} \quad \text{etc.} \\ e\sin(\Sigma-E)&=\sin(\alpha+\beta+\gamma+\ldots+\varepsilon)+\ldots \\ e\cos(\Sigma-E)&=\cos(\alpha+\beta+\gamma+\ldots+\varepsilon)+\ldots \end{aligned}\]
with, in the case where \(m\) is odd, \NFolio{MB4}{396}\[\begin{aligned} f\sin(\Sigma-F)&=\sin(\alpha+\beta+\gamma+\ldots+\zeta)+\ldots, \\ f\cos(\Sigma-F)&=\cos(\alpha+\beta+\gamma+\ldots+\zeta)+\ldots, \end{aligned}\]
and when \(m\) is even,
\[\begin{aligned} f\sin\Sigma&=\frac{1}{2}\sin(\alpha+\beta+\gamma+\ldots+\zeta)+\ldots+\frac{1}{2}\sin(\eta+\ldots+\mu), \\ f\cos\Sigma&=\frac{1}{2}\cos(\alpha+\beta+\gamma+\ldots+\zeta)+\ldots+\frac{1}{2}\cos(\eta+\ldots+\mu), \end{aligned}\]
The required equation can then be given in one of these two forms
\[\begin{aligned} \cos[n\varphi-\Sigma]-a\cos[(n-1)\varphi-A]+b\cos[(n-2)\varphi-B]-\ldots \\ \mp e\cos[\varphi-E]\pm f=0, \end{aligned}\tag{$\Sun$}\]
\[\begin{aligned} \sin[\frac{1}{2}m\varphi-\Sigma]-a\sin[\frac{1}{2}(m-2)\varphi-A]+b\sin[\frac{1}{2}(m-4)\varphi-B]-\ldots \\ \mp e\sin[\frac{3}{2}\varphi-E]\pm f\sin[\frac{1}{2}\varphi-F]=0, \end{aligned}\tag{$\Moon$}\]
according as \(m\) is even \(=2n\) or odd.

\SecKey{6-s5}§ 5. \Sp{Theorem}. \emph{Any function of \(\varphi\) contained in either of the forms} (\(\Sun\)), (\(\Moon\)) \emph{can be resolved, and in just one way, into as many factors of the form \(\sin\frac{1}{2}(\varphi-\alpha)\), \(\sin\frac{1}{2}(\varphi-\beta)\), \(\ldots\) as there are units in twice the highest coefficient of \(\varphi\).}

For, putting as before
\[\cos\frac{1}{2}\varphi+i\sin\frac{1}{2}\varphi=x, \quad \cos\frac{1}{2}\alpha+i\sin\frac{1}{2}\alpha=\mathfrak{a}, \quad \cos\frac{1}{2}\beta+i\sin\frac{1}{2}\beta=\mathfrak{b}, \ldots\]
and also
\[\begin{gathered} \cos\Sigma+i\sin\Sigma=\mathfrak{S}, \quad \cos A+i\sin A=\mathfrak{A}, \quad \cos B+i\sin B=\mathfrak{B}, \ldots \\ \cos E+i\sin E=\mathfrak{E}, \end{gathered}\]
to begin with the first form (\(\Sun\)) we must prove that the function of \(x\)
\[\begin{gathered} \frac{x^{2n}}{\mathfrak{S}}+\frac{\mathfrak{S}}{x^{2n}}-a\left(\frac{x^{2n-2}}{\mathfrak{A}}+\frac{\mathfrak{A}}{x^{2n-2}}\right)+b\left(\frac{x^{2n-4}}{\mathfrak{B}}+\frac{\mathfrak{B}}{x^{2n-4}}\right)-\ldots \\ \mp e\left(\frac{x^{2}}{\mathfrak{E}}+\frac{\mathfrak{E}}{x^{2}}\right)\pm 2f \end{gathered}\]
can be viewed as the product of \(2n\) factors
\[\pm\left(\frac{x}{\mathfrak{a}}-\frac{\mathfrak{a}}{x}\right)\left(\frac{x}{\mathfrak{b}}-\frac{\mathfrak{b}}{x}\right)\cdots\left(\frac{x}{\mathfrak{m}}-\frac{\mathfrak{m}}{x}\right)\]
or, on multiplying both expressions by \(x^{2n}\), that \NFolio{MB4}{397}\[\begin{aligned} \frac{1}{\mathfrak{S}}x^{4n}-\frac{a}{\mathfrak{A}}x^{4n-2}+\frac{b}{\mathfrak{B}}x^{4n-4}-\ldots+b\mathfrak{B}x^{4}-a\mathfrak{A}x^{2}+\mathfrak{S}= \\ =\pm\frac{(x^{2}-\mathfrak{a}^{2})(x^{2}-\mathfrak{b}^{2})\ldots(x^{2}-\mathfrak{m}^{2})}{\mathfrak{a}\mathfrak{b}..\mathfrak{m}}, \end{aligned}\]
In other words, since \(\mathfrak{S}=\pm\mathfrak{a}\mathfrak{b}\ldots\mathfrak{m}\) follows from this, we must prove that the series
\[x^{4n}-\mathfrak{S}\frac{a}{\mathfrak{A}}x^{4n-2}+\mathfrak{S}\frac{b}{\mathfrak{B}}x^{4n-4}-\ldots+\mathfrak{S}b\mathfrak{B}x^{4}-\mathfrak{S}a\mathfrak{A}x^{2}+\mathfrak{S}^{2}\]
can be resolved in only one way into \(2n\) factors
\[(x^{2}-\mathfrak{a}^{2})(x^{2}-\mathfrak{b}^{2})\ldots(x^{2}-\mathfrak{m}^{2}).\]
This, however, follows with certainty from elementary algebra.

The factorization of the other form (\(\Moon\)) can be proved by exactly the same reasoning.

\SecKey{6-s6}§ 6. \Sp{Theorem}. \emph{If \(\sin\Sigma\), \(\cos\Sigma\), \(a\sin A\), \(a\cos A\), \(\ldots\), \(f\), \(\sin\Sigma'\), \(\cos\Sigma'\), \(a'\sin A'\), \(a'\cos A'\), \(\ldots\) \(f'\) are held fixed and for every value of \(\varphi\) we have}
\[\begin{aligned} &\cos[n\varphi-\Sigma]-a\cos[(n-1)\varphi-A]+\ldots\pm f= \\ &=\cos[n\varphi-\Sigma']-a'\cos[(n-1)\varphi-A']+\ldots\pm f', \end{aligned}\]
\emph{then}
\[\begin{gathered} \sin\Sigma=\sin\Sigma', \quad \cos\Sigma=\cos\Sigma', \quad a\sin A=a'\sin A', \\ a\cos A=a'\cos A', \quad \ldots \quad f=f'. \end{gathered}\]

Put once again
\[\begin{gathered} \cos\frac{1}{2}\varphi+i\sin\frac{1}{2}\varphi=x, \quad \cos\Sigma+i\sin\Sigma=\mathfrak{S}, \quad \cos A+i\sin A=\mathfrak{A}, \ldots \\ \cos\Sigma'+i\sin\Sigma'=\mathfrak{S}', \quad \cos A'+i\sin A'=\mathfrak{A}', \ldots \end{gathered}\]
and make the substitutions. The periodic equation in the proposition then becomes
\[\frac{x^{4n}}{\mathfrak{S}}-\frac{a}{\mathfrak{A}}x^{4n-2}+\ldots-a\mathfrak{A}x^{2}+\mathfrak{S}=\frac{x^{4n}}{\mathfrak{S}'}-\frac{a'}{\mathfrak{A}'}x^{4n-2}+\ldots-a'\mathfrak{A}'x^{2}+\mathfrak{S}'\]
and from this by a familiar argument of analysis we conclude that
\[\mathfrak{S}=\mathfrak{S}', \quad \frac{a}{\mathfrak{A}}=\frac{a'}{\mathfrak{A}'}, \quad a\mathfrak{A}=a'\mathfrak{A}', \ldots\]
and therefore either
\[a=a' \quad \text{and} \quad \mathfrak{A}=\mathfrak{A}'\]
or
\[a=-a' \quad \text{and} \quad \mathfrak{A}=-\mathfrak{A}'.\]
But from the equality of \(\mathfrak{S}\), \(\mathfrak{S}'\) we find
\[\cos\Sigma-\cos\Sigma'=i(\sin\Sigma'-\sin\Sigma)\]
\NFolio{MB4}{398}and on squaring both sides of the equation and doing a little rearrangement,
\[1=\cos(\Sigma'-\Sigma); \quad \text{hence} \quad \Sigma'=\Sigma+2\varkappa\pi\]
and from this
\[\sin\Sigma=\sin\Sigma', \quad \cos\Sigma=\cos\Sigma'.\]

In the same way the equations
\[\mathfrak{A}=\mathfrak{A}' \quad \text{or} \quad \mathfrak{A}=-\mathfrak{A}'\]
will give
\[\cos A=\cos A', \quad \sin A=\sin A'\]
or
\[\cos A=-\cos A', \quad \sin A=-\sin A'\]
and consequently
\[a\sin A=a'\sin A', \quad a\cos A=a'\cos A'\]
etc. The very same arguments prove that the theorem holds if the other form (\(\Moon\)) is put in place of (\(\Sun\)).

\SecKey{6-s7}§ 7. Having established these theorems about periodic equations, we can also prove the following, just as in the theory of algebraic equations.

\emph{If \(\alpha\) is one of the roots of a periodic equation, the equation must be divisible by \(\sin\frac{1}{2}(\varphi-\alpha)\).}

\noindent And conversely,

\emph{If either of the expressions} (\(\Sun\)), (\(\Moon\)) \emph{is divisible by \(\sin\frac{1}{2}(\varphi-\alpha)\), it vanishes when \(\alpha\) is put in place of \(\varphi\).}

We therefore thought it quite superfluous to give any further explanation of these propositions here.

But let us now look more closely at the most convenient way of actually dividing a periodic equation by \(\sin\frac{1}{2}(\varphi-\alpha)\), on the assumption that \(\alpha\) is one of its roots. To begin with, the division plainly reduces the number of progressions \(\alpha+2\varkappa\pi\), \(\beta+2\varkappa\pi\), \(\ldots\) \(\mu+2\varkappa\pi\) by one, and so changes it from odd to even or from even to odd. The equation will therefore pass from one of the forms (\(\Sun\)), (\(\Moon\)) to the other when the division is complete. Suppose, then, that the quantities \(\Sigma'\), \(a'\sin A'\), \(a'\cos A'\), \(b'\sin B'\), \(b'\cos B'\), \(\ldots\) are derived from the roots \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) in the same way as we showed above for forming \(\Sigma\), \(a\sin A\), \(a\cos A\), \(b\sin B\), \(b\cos B\), \(\ldots\) from the roots \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\). The equation \NFolio{MB4}{399}\[\cos[n\varphi-\Sigma]-a\cos[(n-1)\varphi-A]+b\cos[(n-2)\varphi-B]-\ldots=0\tag{1}\]
divided by \(\sin\frac{1}{2}(\varphi-\alpha)\) will then take the following form.
\[\EqKey{en-eq-1474-2}\sin[\frac{1}{2}(2n-1)\varphi-\Sigma']-a'\sin[\frac{1}{2}(2n-3)\varphi-A']+b'\sin[\frac{1}{2}(2n-5)\varphi-B']-\ldots=0\tag{2}\]
In the same way, the equation in which \(m\) is odd,
\[\EqKey{en-eq-1474-3}\sin[\frac{1}{2}m\varphi-\Sigma]-a\sin[\frac{1}{2}(m-2)\varphi-A]+b\sin[\frac{1}{2}(m-4)\varphi-B]-\ldots=0\tag{3}\]
when divided by \(\sin\frac{1}{2}(\varphi-\alpha)\), will become
\[\EqKey{en-eq-1474-4}\cos[\frac{1}{2}(m-1)\varphi-\Sigma']-a'\cos[\frac{1}{2}(m-3)\varphi-A']+b'\cos[\frac{1}{2}(m-5)\varphi-B']-\ldots=0.\tag{4}\]

Now to uncover the relations by which the still unknown quantities \(\Sigma'\), \(a'\sin A'\), \(a'\cos A'\), \(\ldots\) can be determined from the given \(\alpha\), \(\Sigma\), \(a\sin A\), \(a\cos A\), \(\ldots\), multiply the quotient, whose form is given, by the divisor. This gives
\[\begin{gathered} -2\sin\frac{1}{2}(\varphi-\alpha)\Big[\sin[\frac{1}{2}(2n-1)\varphi-\Sigma']-a'\sin[\frac{1}{2}(2n-3)\varphi-A']+ \\ +b'\sin[\frac{1}{2}(2n-5)\varphi-B']-\ldots\Big]= \\ =\cos[n\varphi-\Sigma'-\frac{1}{2}\alpha]-\cos[(n-1)\varphi-\Sigma'+\frac{1}{2}\alpha] \\ -a'\cos[(n-1)\varphi-A'-\frac{1}{2}\alpha]+a'\cos[(n-2)\varphi-A'+\frac{1}{2}\alpha] \\ +b'\cos[(n-2)\varphi-B'-\frac{1}{2}\alpha]-\ldots, \end{gathered}\]
and since this must agree with the equation assumed earlier,
\[\cos[n\varphi-\Sigma]-a\cos[(n-1)\varphi-A]+b\cos[(n-2)\varphi-B]-\ldots=0\]
comparing them as in \Go{en-6-s6}{art. 6} gives the following relations.
\[\EqKey{en-eq-1475-5}\begin{aligned} \sin\Sigma&=\sin(\Sigma'+\frac{1}{2}\alpha) \\ \cos\Sigma&=\cos(\Sigma'+\frac{1}{2}\alpha) \\ a\sin A&=\sin(\Sigma'-\frac{1}{2}\alpha)+a'\sin(A'+\frac{1}{2}\alpha) \\ a\cos A&=\cos(\Sigma'-\frac{1}{2}\alpha)+a'\cos(A'+\frac{1}{2}\alpha) \\ b\sin B&=a'\sin(A'-\frac{1}{2}\alpha)+b'\sin(B'+\frac{1}{2}\alpha) \\ b\cos B&=a'\cos(A'-\frac{1}{2}\alpha)+b'\cos(B'+\frac{1}{2}\alpha) \end{aligned}\tag{5}\]
In the same way,
\[\begin{aligned} c\sin C&=b'\sin(B'-\frac{1}{2}\alpha)+c'\sin(C'+\frac{1}{2}\alpha) \\ c\cos C&=b'\cos(B'-\frac{1}{2}\alpha)+c'\cos(C'+\frac{1}{2}\alpha) \\ &\text{etc.} \quad \text{etc.} \end{aligned}\]

\NFolio{MB4}{400}From these relations we can easily make the determinations below by a lemma from the very elements of trigonometry. If
\[0=p\sin P+q\sin Q+\ldots+z\sin Z\]
and at the same time
\[0=p\cos P+q\cos Q+\ldots+z\cos Z\]
which we may henceforth write briefly as
\[0=p\operatorname{sc}P+q\operatorname{sc}Q+\ldots+z\operatorname{sc}Z\]
then we will also have
\[0=p\operatorname{sc}(P+\omega)+q\operatorname{sc}(Q+\omega)+\ldots+z\operatorname{sc}(Z+\omega)\]
whatever the value of \(\omega\). By this lemma, then, we easily get
\[\EqKey{en-eq-1476-6}\begin{aligned} \operatorname{sc}\Sigma'&=\operatorname{sc}(\Sigma-\frac{1}{2}\alpha) \\ a'\operatorname{sc}A'&=a\operatorname{sc}(A-\frac{1}{2}\alpha)-\operatorname{sc}(\Sigma-\frac{3}{2}\alpha) \\ b'\operatorname{sc}B'&=b\operatorname{sc}(B-\frac{1}{2}\alpha)-a\operatorname{sc}(A-\frac{3}{2}\alpha)+\operatorname{sc}(\Sigma-\frac{5}{2}\alpha) \\ c'\operatorname{sc}C'&=c\operatorname{sc}(C-\frac{1}{2}\alpha)-b\operatorname{sc}(B-\frac{3}{2}\alpha)+a\operatorname{sc}(A-\frac{5}{2}\alpha)-\operatorname{sc}(\Sigma-\frac{7}{2}\alpha) \\ &\text{etc.} \quad \text{etc.} \end{aligned}\tag{6}\]
Substituting these values into equations \Go{en-eq-1474-2}{(2)} or \Go{en-eq-1474-4}{(4)} gives the required quotients at once. That the same relations would have resulted if we had multiplied equation \Go{en-eq-1474-4}{(4)} by \(2\sin\frac{1}{2}(\varphi-\alpha)\) and compared it with equation \Go{en-eq-1474-3}{(3)} is suggested by the nature of the matter and will be confirmed by calculation.

\ShortRule
\Head{\HeadMark{6-h1478}{On Certain Special Forms of Periodic Equations}On Certain Special Forms of Periodic Equations.}
\SecKey{6-s8}§ 8. \Sp{Problem}. \emph{Find the form of a periodic equation whose roots are equal and opposite in pairs.}

Take one of the roots (\(=\alpha\)), so the other is its opposite (\(=-\alpha\)). The rest can similarly be expressed by \(\beta\), \(-\beta\), \(\gamma\), \(-\gamma\), \(\ldots\). Thus the required equation comes from multiplying the following even number of factors.
\[\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi+\alpha)\sin\frac{1}{2}(\varphi-\beta)\sin\frac{1}{2}(\varphi+\beta)\sin\frac{1}{2}(\varphi-\gamma)\sin\frac{1}{2}(\varphi+\gamma)\ldots\]
\NFolio{MB4}{401}Since the value of this product is unchanged if \(-\varphi\) is written everywhere in place of \(+\varphi\), its expansion must have the same property. So if the expansion is set down as
\[=\cos[n\varphi-\Sigma]-a\cos[(n-1)\varphi-A]+b\cos[(n-2)\varphi-B]-\ldots\pm f\]
it must also be
\[=\cos[n\varphi+\Sigma]-a\cos[(n-1)\varphi+A]+b\cos[(n-2)\varphi+B]-\ldots\pm f\]
From this we conclude by \Go{en-6-s6}{art. 6} that
\[\sin\Sigma=-\sin\Sigma, \quad a\sin A=-a\sin A, \quad b\sin B=-b\sin B, \ldots\]
and hence
\[\sin\Sigma=0, \quad a=0\text{ or }\sin A=0, \quad b=0\text{ or }\sin B=0, \quad \text{etc.}\]
Thus the form of the required equation is
\[\cos n\varphi-a\cos(n-1)\varphi+b\cos(n-2)\varphi-\ldots\pm f=0.\]

\SecKey{6-s9}§ 9. \Sp{Problem}. \emph{Find the periodic equation whose roots are}
\[\alpha+2\varkappa\pi, \quad \alpha+\frac{2\pi}{p}+2\varkappa\pi, \quad \alpha+\frac{4\pi}{p}+2\varkappa\pi, \ldots \alpha+\frac{2(p-1)\pi}{p}+2\varkappa\pi\]
\emph{where \(p\) denotes a given integer.}

All the roots plainly form a single arithmetic progression, with general term \(=\alpha+\frac{2\varkappa\pi}{p}\). Hence by \Go{en-6-s2}{art. 2}, \Go{en-6-i1448}{(1)}, the required equation is
\[\sin\frac{1}{2}p(\varphi-\alpha)=0.\]

\Sp{Corollary}. Since the roots
\[\alpha+2\varkappa\pi, \quad \alpha+\frac{2\pi}{p}+2\varkappa\pi, \ldots, \quad \alpha+\frac{2(p-1)\pi}{p}+2\varkappa\pi\]
which are plainly all distinct, give the respective equations
\[\sin\frac{1}{2}(\varphi-\alpha)=0, \quad \sin\frac{1}{2}\left(\varphi-\alpha-\frac{2\pi}{p}\right)=0, \ldots, \quad \sin\frac{1}{2}\left(\varphi-\alpha-\frac{2(p-1)\pi}{p}\right)=0\]
it follows that \(\sin\frac{1}{2}p(\varphi-\alpha)\) is divisible by each of the sines \(\sin\frac{1}{2}(\varphi-\alpha)\), \(\ldots\) \(\sin\frac{1}{2}\left(\varphi-\alpha-\frac{2(p-1)\pi}{p}\right)\) and also by their product. So we can set \NFolio{MB4}{402}\[\begin{gathered} \sin\frac{1}{2}p(\varphi-\alpha)= \\ A\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}\left(\varphi-\alpha-\frac{2\pi}{p}\right)\ldots\sin\frac{1}{2}\left(\varphi-\alpha-\frac{2(p-1)\pi}{p}\right), \end{gathered}\]
where \(A\) denotes a numerical factor found from \Go{en-6-s4}{art. 4} to be
\[=\pm 2^{p-1}\FnM{en38}.\]\par\nobreak \FnT{en38}{The same formula appears in \Sp{Euler}'s \emph{Introd. in anal. infin.} vol. I, ch. 14, § 240. In that chapter there are also many other most remarkable relations that we can bring to bear on our subject.}

\SecKey{6-s10}§ 10. \Sp{Problem}. \emph{Investigate the nature of the roots of equations of the following forms.}
\[\EqKey{en-eq-1484-1}a-b\cos(p\varphi-B)+c\cos(2p\varphi-C)-d\cos(3p\varphi-D)\pm\ldots=0\tag{1}\]
\[\EqKey{en-eq-1484-2}\sin(\frac{1}{2}p\varphi-A)-b\sin(\frac{3}{2}p\varphi-B)+c\sin(\frac{5}{2}p\varphi-C)\mp\ldots=0\tag{2}\]
\emph{Here \(p\) denotes a given integer.}

It is clear from \Go{en-6-s5}{art. 5} that either of these equations can be resolved into factors of the form
\[\sin\frac{1}{2}(p\varphi-\alpha)=\sin\frac{1}{2}p\left(\varphi-\frac{\alpha}{p}\right).\]
Now as we saw in the preceding article, the roots of the equation \(\sin\frac{1}{2}p\left(\varphi-\frac{\alpha}{p}\right)=0\) form an arithmetic progression with common difference \(=\frac{2\pi}{p}\). It follows that all the roots of equation \Go{en-eq-1484-1}{(1)} or \Go{en-eq-1484-2}{(2)} are the terms of as many such progressions as there are units in twice the highest coefficient of \(p\varphi\).

\SecKey{6-s11}§ 11. \Sp{Problem}. \emph{From the given coefficients of a periodic equation whose roots are}
\[\alpha+2\varkappa\pi, \quad \beta+2\varkappa\pi, \ldots, \quad \mu+2\varkappa\pi\]
\emph{find the coefficients of another equation whose roots are}
\[p\alpha+2\varkappa\pi, \quad p\beta+2\varkappa\pi, \ldots, \quad p\mu+2\varkappa\pi\]
\emph{where \(p\) denotes a given integer.}

The given equation, then, is produced by multiplying the sines
\[\EqKey{en-eq-1487-1}\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi-\beta)\ldots\sin\frac{1}{2}(\varphi-\mu)\tag{1}\]
and the required equation by multiplying the sines \NFolio{MB4}{403}\[\EqKey{en-eq-1487-2}\sin\frac{1}{2}(\psi-p\alpha)\sin\frac{1}{2}(\psi-p\beta)\ldots\sin\frac{1}{2}(\psi-p\mu).\tag{2}\]
It is clear from \Go{en-6-s9}{art. 9} that \(\sin\frac{1}{2}(\psi-p\alpha)\) can be resolved into the factors
\[\sin\frac{1}{2}\left(\frac{\psi}{p}-\alpha\right)\sin\frac{1}{2}\left(\frac{\psi}{p}-\alpha-\frac{2\pi}{p}\right)\ldots\sin\frac{1}{2}\left(\frac{\psi}{p}-\alpha-\frac{2(p-1)\pi}{p}\right).\]
Resolving the other factors \(\sin\frac{1}{2}(\psi-p\beta)\), \(\ldots\) \(\sin\frac{1}{2}(\psi-p\mu)\) in the same way, we can transform product \Go{en-eq-1487-2}{(2)} into
\[\begin{gathered} \sin\frac{1}{2}\left(\frac{\psi}{p}-\alpha\right)\sin\frac{1}{2}\left(\frac{\psi}{p}-\beta\right)\ldots\sin\frac{1}{2}\left(\frac{\psi}{p}-\mu\right) \\ \times\sin\frac{1}{2}\left(\frac{\psi}{p}-\alpha-\frac{2\pi}{p}\right)\sin\frac{1}{2}\left(\frac{\psi}{p}-\beta-\frac{2\pi}{p}\right)\ldots\sin\frac{1}{2}\left(\frac{\psi}{p}-\mu-\frac{2\pi}{p}\right) \\ \text{etc.} \quad \text{etc.} \\ \times\sin\frac{1}{2}\left(\frac{\psi}{p}-\alpha-\frac{2(p-1)\pi}{p}\right)\sin\frac{1}{2}\left(\frac{\psi}{p}-\beta-\frac{2(p-1)\pi}{p}\right)\cdots\sin\frac{1}{2}\left(\frac{\psi}{p}-\mu-\frac{2(p-1)\pi}{p}\right), \end{gathered}\]
The factors in each horizontal line of this product are obtained by substituting successively \(\frac{\psi}{p}\), \(\frac{\psi}{p}-\frac{2\pi}{p}\), \(\ldots\) \(\frac{\psi}{p}-\frac{2(p-1)\pi}{p}\) for \(\varphi\) in \Go{en-eq-1487-1}{(1)}. Thus if we substitute these same values for \(\varphi\) in the given equation, the product of all the equations formed in this way will give the required equation.

To illustrate the matter with examples, suppose

1) that from the given coefficients of the equation
\[\cos(\varphi-\Sigma)-a=0\]
whose roots \(\alpha+2\varkappa\pi\), \(\beta+2\varkappa\pi\) are still assumed unknown, we are to derive an equation with roots \(3\alpha+2\varkappa\pi\), \(3\beta+2\varkappa\pi\).

We then have the equation
\[0=\sin\frac{1}{2}(\psi-3\alpha)\sin\frac{1}{2}(\psi-3\beta)\]
or
\[\begin{gathered} 0=\sin\frac{1}{2}\left(\frac{\psi}{3}-\alpha\right)\sin\frac{1}{2}\left(\frac{\psi}{3}-\beta\right)\sin\frac{1}{2}\left(\frac{\psi}{3}-\alpha-\frac{2\pi}{3}\right)\sin\frac{1}{2}\left(\frac{\psi}{3}-\beta-\frac{2\pi}{3}\right) \\ \times\sin\frac{1}{2}\left(\frac{\psi}{3}-\alpha-\frac{4\pi}{3}\right)\sin\frac{1}{2}\left(\frac{\psi}{3}-\beta-\frac{4\pi}{3}\right), \end{gathered}\]
Since the equation \(\cos(\varphi-\Sigma)-a=0\) is equivalent to
\[\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi-\beta)=0\]
\NFolio{MB4}{404}the required formula will be the product of the factors
\[\left[\cos\left(\frac{\psi}{3}-\Sigma\right)-a\right]\left[\cos\left(\frac{\psi}{3}-\frac{2}{3}\pi-\Sigma\right)-a\right]\left[\cos\left(\frac{\psi}{3}-\frac{4}{3}\pi-\Sigma\right)-a\right]\]
Actually expanding this product gives us the equation
\[\cos(\psi-3\Sigma)-4a^{3}+3a=0.\]

2) Find the equation whose roots are \(2\alpha+2\varkappa\pi\), \(2\beta+2\varkappa\pi\), \(2\gamma+2\varkappa\pi\), \(2\delta+2\varkappa\pi\), taking \(\alpha+2\varkappa\pi\), \(\beta+2\varkappa\pi\), \(\gamma+2\varkappa\pi\), \(\delta+2\varkappa\pi\) to be the roots of the equation
\[\cos(2\varphi-\Sigma)-a\cos(\varphi-A)+b=0\]
We get
\[[\cos(\psi-\Sigma)-a\cos(\frac{1}{2}\psi-A)+b][\cos(\psi-\Sigma)+a\cos(\frac{1}{2}\psi-A)+b]=0\]
or, on actually multiplying out,
\[\cos(2\psi-2\Sigma)-a^{2}\cos(\psi-2A)+4b\cos(\psi-\Sigma)+2b^{2}-a^{2}+1=0.\]

\SecKey{6-s12}§ 12. Denote the coefficients of the equation with roots \(p\alpha+2\varkappa\pi\), \(p\beta+2\varkappa\pi\), \(\ldots\) by
\[\sin\Sigma_{\prime}, \quad \cos\Sigma_{\prime}, \quad a_{\prime}\sin A_{\prime}, \quad a_{\prime}\cos A_{\prime}, \quad b_{\prime}\sin B_{\prime}, \quad b_{\prime}\cos B_{\prime}, \ldots\]
In the preceding article we showed clearly how to find them from the given coefficients
\[\sin\Sigma, \quad \cos\Sigma, \quad a\sin A, \quad a\cos A, \quad b\sin B, \quad b\cos B, \ldots\]
of the equation whose roots are \(\alpha+2\varkappa\pi\), \(\beta+2\varkappa\pi\), \(\ldots\). Now since (\Go{en-6-s4}{art. 4})
\[\begin{gathered} a\operatorname{sc}(\Sigma-A)=\operatorname{sc}\alpha+\operatorname{sc}\beta+\operatorname{sc}\gamma+\ldots, \\ b\operatorname{sc}(\Sigma-B)=\operatorname{sc}(\alpha+\beta)+\operatorname{sc}(\alpha+\gamma)+\ldots, \\ \text{etc.} \quad \text{etc.} \end{gathered}\]
and similarly
\[\begin{gathered} a_{\prime}\operatorname{sc}(\Sigma_{\prime}-A_{\prime})=\operatorname{sc}p\alpha+\operatorname{sc}p\beta+\operatorname{sc}p\gamma+\ldots, \\ b_{\prime}\operatorname{sc}(\Sigma_{\prime}-B_{\prime})=\operatorname{sc}p(\alpha+\beta)+\operatorname{sc}p(\alpha+\gamma)+\ldots, \\ \text{etc.} \quad \text{etc.} \end{gathered}\]
in solving the preceding problem we have also found a method for finding the corresponding sums for the same multiple of each quantity, given the sums of the sines and cosines of several quantities and of their sums taken two, three, etc. at a time.

\NFolio{MB4}{405}For example, comparing the equations
\[\begin{gathered} \cos(2\psi-2\Sigma)-a^{2}\cos(\psi-2A)+4b\cos(\psi-\Sigma)+2b^{2}-a^{2}+1=0, \\ \cos(2\psi-\Sigma_{\prime})-a_{\prime}\cos(\psi-A_{\prime})+b_{\prime}=0, \end{gathered}\]
gives the following relations.
\[\begin{gathered} \sin\Sigma_{\prime}=\sin 2\Sigma, \quad \cos\Sigma_{\prime}=\cos 2\Sigma, \\ a_{\prime}\sin A_{\prime}=a^{2}\sin 2A-4b\sin\Sigma, \\ a_{\prime}\cos A_{\prime}=a^{2}\cos 2A-4b\cos\Sigma, \\ b_{\prime}=2b^{2}-a^{2}+1, \end{gathered}\]
With the lemma recalled in \Go{en-6-s7}{art. 7} we can transform them as follows.
\[\begin{aligned} a_{\prime}\sin(\Sigma_{\prime}-A_{\prime})&=a^{2}\sin 2(\Sigma-A)-4b\sin\Sigma \\ &=2\cdot a\sin(\Sigma-A)\cdot a\cos(\Sigma-A)-4b\sin\Sigma, \\ a_{\prime}\cos(\Sigma_{\prime}-A_{\prime})&=a^{2}\cos 2(\Sigma-A)-4b\cos\Sigma \\ &=[a\cos(\Sigma-A)]^{2}-[a\sin(\Sigma-A)]^{2}-4b\cos\Sigma, \\ b_{\prime}\sin\Sigma_{\prime}&=2b^{2}\sin 2\Sigma+(1-a^{2})\sin 2\Sigma \\ &=4\cdot b\sin\Sigma\cdot b\cos\Sigma+\left(1-[a\sin(\Sigma-A)]^{2}-[a\cos(\Sigma-A)]^{2}\right)\sin 2\Sigma, \\ b_{\prime}\cos\Sigma_{\prime}&=2b^{2}\cos 2\Sigma+(1-a^{2})\cos 2\Sigma \\ &=2(b\cos\Sigma)^{2}-2(b\sin\Sigma)^{2}+\left(1-[a\sin(\Sigma-A)]^{2}-[a\cos(\Sigma-A)]^{2}\right)\cos 2\Sigma. \end{aligned}\]

Now introducing the quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), we finally get
\[\begin{gathered} \sin 2\alpha+\sin 2\beta+\sin 2\gamma+\sin 2\delta= \\ =2[\sin\alpha+\sin\beta+\sin\gamma+\sin\delta][\cos\alpha+\cos\beta+\cos\gamma+\cos\delta] \\ -2[\sin(\alpha+\beta)+\sin(\alpha+\gamma)+\sin(\alpha+\delta)+\sin(\beta+\gamma)+\sin(\beta+\delta)+\sin(\gamma+\delta)], \\ \cos 2\alpha+\cos 2\beta+\cos 2\gamma+\cos 2\delta= \\ =[\cos\alpha+\cos\beta+\ldots]^{2}-[\sin\alpha+\sin\beta+\ldots]^{2}-2[\cos(\alpha+\beta)+\ldots], \\ \sin 2(\alpha+\beta)+\ldots=2[\sin(\alpha+\beta)+\ldots][\cos(\alpha+\beta)+\ldots] \\ +2[1-(\sin\alpha+\sin\beta+\ldots)^{2}-(\cos\alpha+\cos\beta+\ldots)^{2}]\sin(\alpha+\beta+\gamma+\delta), \\ \cos 2(\alpha+\beta)+\ldots=[\cos(\alpha+\beta)+\ldots]^{2}-[\sin(\alpha+\beta)+\ldots]^{2} \\ +2[1-(\sin\alpha+\sin\beta+\ldots)^{2}-(\cos\alpha+\cos\beta+\ldots)^{2}]\cos(\alpha+\beta+\gamma+\delta). \end{gathered}\]

\SecKey{6-s13}\NFolio{MB4}{406}§ 13. Putting, as we did above,
\[\cos\frac{1}{2}\varphi+i\sin\frac{1}{2}\varphi=x, \quad \cos\frac{1}{2}\alpha+i\sin\frac{1}{2}\alpha=\mathfrak{a}\]
and also
\[\cos\frac{1}{2}\psi+i\sin\frac{1}{2}\psi=y\]
we have
\[2i\sin\frac{1}{2}(\varphi-\alpha)=\frac{x}{\mathfrak{a}}-\frac{\mathfrak{a}}{x}, \quad 2i\sin\frac{1}{2}(\psi-p\alpha)=\frac{y}{\mathfrak{a}^{p}}-\frac{\mathfrak{a}^{p}}{y}\]
from which it is easy to see that the problem treated in \Go{en-6-s11}{art. 11} differs only in form from the familiar problem in the theory of algebraic equations of finding an equation for the \(p\)th powers of the roots of another, given equation. So there will also be a method for solving this problem quite like the one explained in \Go{en-6-s11}{art. 11} for periodic equations. For if the roots of the given algebraic equation are \(a\), \(b\), \(c\), \(\ldots\) and those of the required equation \(a^{p}\), \(b^{p}\), \(c^{p}\), \(\ldots\), the first comes from multiplying the factors \((x-a)(x-b)(x-c)\ldots\) and the second from multiplying the factors \((y-a^{p})(y-b^{p})(y-c^{p})\ldots\). Now since \(y-a^{p}\) can be resolved into \(p\) factors
\[\begin{gathered} y^{\frac{1}{p}}-a, \quad y^{\frac{1}{p}}-a\left(\cos\frac{2\pi}{p}+i\sin\frac{2\pi}{p}\right), \quad y^{\frac{1}{p}}-a\left(\cos\frac{4\pi}{p}+i\sin\frac{4\pi}{p}\right), \ldots \\ y^{\frac{1}{p}}-a\left(\cos\frac{2(p-1)\pi}{p}+i\sin\frac{2(p-1)\pi}{p}\right), \end{gathered}\]
substitute successively
\[\begin{gathered} y^{\frac{1}{p}}, \quad \frac{y^{\frac{1}{p}}}{\cos\frac{2\pi}{p}+i\sin\frac{2\pi}{p}}=y^{\frac{1}{p}}\left(\cos\frac{2\pi}{p}-i\sin\frac{2\pi}{p}\right), \ldots \\ y^{\frac{1}{p}}\left(\cos\frac{2(p-1)\pi}{p}-i\sin\frac{2(p-1)\pi}{p}\right), \end{gathered}\]
for \(x\) in the given equation. Then the product of all the resulting equations will be the required equation.

Thus from the sum of any number of given quantities and the sums of their products in pairs, triples, etc., we can also derive in this way, independently, the sums of the same combinations formed from the \(p\)th powers of those quantities. When all we need are sums of powers, however, the methods analysts have used up to now seem to us to reach the desired end much more easily and quickly. And the space within these few pages does not allow us to present that more extensive inquiry clearly. It will therefore be well, for now, to choose one of the better-known \NFolio{MB4}{407}methods and adapt it to periodic equations to find the sums of sines and cosines of multiples of arcs.

\SecKey{6-s14}§ 14. A slight change to formulas \Go{en-eq-1476-6}{(6)} of \Go{en-6-s7}{art. 7}, which serve to divide the equation by \(\sin\frac{1}{2}(\varphi-\alpha)\), gives the following.
\[\begin{aligned} \operatorname{sc}(\Sigma'-\frac{1}{2}\alpha)&=\operatorname{sc}(\Sigma-\alpha) \\ a'\operatorname{sc}(A'-\frac{1}{2}\alpha)&=a\operatorname{sc}(A-\alpha)-\operatorname{sc}(\Sigma-2\alpha) \\ b'\operatorname{sc}(B'-\frac{1}{2}\alpha)&=b\operatorname{sc}(B-\alpha)-a\operatorname{sc}(A-2\alpha)+\operatorname{sc}(\Sigma-3\alpha) \\ &\text{etc.} \quad \text{etc.} \end{aligned}\]

In the same way, dividing successively by \(\sin\frac{1}{2}(\varphi-\beta)\), \(\sin\frac{1}{2}(\varphi-\gamma)\), \(\ldots\) \(\sin\frac{1}{2}(\varphi-\mu)\) gives the relations
\[\begin{aligned} \operatorname{sc}(\Sigma''-\frac{1}{2}\beta)&=\operatorname{sc}(\Sigma-\beta) \\ a''\operatorname{sc}(A''-\frac{1}{2}\beta)&=a\operatorname{sc}(A-\beta)-\operatorname{sc}(\Sigma-2\beta) \\ &\text{etc.} \quad \text{etc.} \\ \operatorname{sc}(\Sigma'''-\frac{1}{2}\gamma)&=\operatorname{sc}(\Sigma-\gamma) \\ a'''\operatorname{sc}(A'''-\frac{1}{2}\gamma)&=a\operatorname{sc}(A-\gamma)-\operatorname{sc}(\Sigma-2\gamma) \\ &\text{etc.} \quad \text{etc.} \end{aligned}\]
where \(\operatorname{sc}\Sigma''\), \(a''\operatorname{sc}A''\), \(b''\operatorname{sc}B''\), \(\ldots\) are formed from \(\alpha\), \(\gamma\), \(\delta\), \(\ldots\) \(\mu\), and \(\operatorname{sc}\Sigma'''\), \(a'''\operatorname{sc}A'''\), \(b'''\operatorname{sc}B'''\), \(\ldots\) from \(\alpha\), \(\beta\), \(\delta\), \(\ldots\) \(\mu\), and so on, in the same way as \(\operatorname{sc}\Sigma'\), \(a'\operatorname{sc}A'\), \(b'\operatorname{sc}B'\), \(\ldots\) are formed from \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) \(\mu\). So on adding we have
\[\begin{gathered} \operatorname{sc}(\Sigma'-\frac{1}{2}\alpha)+\operatorname{sc}(\Sigma''-\frac{1}{2}\beta)+\operatorname{sc}(\Sigma'''-\frac{1}{2}\gamma)+\ldots= \\ =\operatorname{sc}(\Sigma-\alpha)+\operatorname{sc}(\Sigma-\beta)+\operatorname{sc}(\Sigma-\gamma)+\ldots, \\ a'\operatorname{sc}(A'-\frac{1}{2}\alpha)+a''\operatorname{sc}(A''-\frac{1}{2}\beta)+\ldots= \\ =a[\operatorname{sc}(A-\alpha)+\operatorname{sc}(A-\beta)+\ldots]-\operatorname{sc}(\Sigma-2\alpha)-\operatorname{sc}(\Sigma-2\beta)-\ldots, \\ \text{etc.} \quad \text{etc.} \end{gathered}\]
\NFolio{MB4}{408}and for brevity we will write these formulas as follows.
\[\begin{aligned} S\operatorname{sc}(\Sigma'-\frac{1}{2}\alpha)&=S\operatorname{sc}(\Sigma-\alpha) \\ Sa'\operatorname{sc}(A'-\frac{1}{2}\alpha)&=aS\operatorname{sc}(A-\alpha)-S\operatorname{sc}(\Sigma-2\alpha) \\ Sb'\operatorname{sc}(B'-\frac{1}{2}\alpha)&=bS\operatorname{sc}(B-\alpha)-aS\operatorname{sc}(A-2\alpha)+S\operatorname{sc}(\Sigma-3\alpha) \\ &\text{etc.} \quad \text{etc.} \end{aligned}\]

Now if we actually expand the sums
\[S\operatorname{sc}(\Sigma'-\frac{1}{2}\alpha), \quad Sa'\operatorname{sc}(A'-\frac{1}{2}\alpha), \quad Sb'\operatorname{sc}(B'-\frac{1}{2}\alpha), \ldots\]
into individual terms of the form \(\operatorname{sc}\frac{1}{2}(\pm\alpha\pm\beta\pm\gamma\pm\ldots)\), it is easy to see the following.

1) The only terms that occur in these sums are those found in \(a\operatorname{sc}A\), \(b\operatorname{sc}B\), \(c\operatorname{sc}C\), respectively.

2) The terms of the sum \(S\operatorname{sc}(\Sigma'-\frac{1}{2}\alpha)\) are all different from one another. Each term in the sum \(Sa'\operatorname{sc}(A'-\frac{1}{2}\alpha)\) occurs twice. An example is \(\sin\frac{1}{2}(-\alpha+\beta-\gamma+\delta+\ldots)\), which belongs to the expansions of both \(a'\sin(A'-\frac{1}{2}\alpha)\) and \(a'''\sin(A'''-\frac{1}{2}\gamma)\). In the same way, each term of the sum \(Sb'\operatorname{sc}(B'-\frac{1}{2}\alpha)\), for example \(\sin\frac{1}{2}(-\alpha-\beta-\gamma+\delta+\ldots)\), occurs three times, because it is part of the three terms \(b'\sin(B'-\frac{1}{2}\alpha)\), \(b''\sin(B''-\frac{1}{2}\beta)\), \(b'''\sin(B'''-\frac{1}{2}\gamma)\). And so on.

We therefore have
\[\begin{gathered} S\operatorname{sc}(\Sigma'-\frac{1}{2}\alpha)=a\operatorname{sc}A, \quad Sa'\operatorname{sc}(A'-\frac{1}{2}\alpha)=2b\operatorname{sc}B, \\ Sb'\operatorname{sc}(B'-\frac{1}{2}\alpha)=3c\operatorname{sc}C, \quad \text{etc.} \end{gathered}\]
Substituting these expressions into the preceding formulas gives
\[\begin{aligned} a\operatorname{sc}A&=S\operatorname{sc}(\Sigma-\alpha) \\ 2b\operatorname{sc}B&=aS\operatorname{sc}(A-\alpha)-S\operatorname{sc}(\Sigma-2\alpha) \\ 3c\operatorname{sc}C&=bS\operatorname{sc}(B-\alpha)-aS\operatorname{sc}(A-2\alpha)+S\operatorname{sc}(\Sigma-3\alpha) \\ &\text{etc.} \quad \text{etc.} \end{aligned}\]
\NFolio{MB4}{409}from which we get the following recurrence relations between the sums of sines and cosines of multiples of arcs.
\[\begin{aligned} S\operatorname{sc}\alpha&=a\operatorname{sc}(\Sigma-A) \\ S\operatorname{sc}2\alpha&=a\operatorname{sc}(\Sigma-A)S\cos\alpha+a\operatorname{cs}(A-\Sigma)S\sin\alpha-2b\operatorname{sc}(\Sigma-B) \\ S\operatorname{sc}3\alpha&=a\operatorname{sc}(\Sigma-A)S\cos 2\alpha+a\operatorname{cs}(A-\Sigma)S\sin 2\alpha \\ &-b\operatorname{sc}(\Sigma-B)S\cos\alpha-b\operatorname{cs}(B-\Sigma)S\sin\alpha+3c\operatorname{sc}(\Sigma-C) \\ S\operatorname{sc}4\alpha&=a\operatorname{sc}(\Sigma-A)S\cos 3\alpha+a\operatorname{cs}(A-\Sigma)S\sin 3\alpha \\ &-b\operatorname{sc}(\Sigma-B)S\cos 2\alpha-b\operatorname{cs}(B-\Sigma)S\sin 2\alpha \\ &+c\operatorname{sc}(\Sigma-C)S\cos\alpha+c\operatorname{cs}(C-\Sigma)S\sin\alpha-4d\operatorname{sc}(\Sigma-D) \\ &\text{etc.} \quad \text{etc.} \end{aligned}\]

From these follow the independent formulas below.
\[\begin{aligned} S\operatorname{sc}\alpha&=a\operatorname{sc}(\Sigma-A) \\ S\operatorname{sc}2\alpha&=a^{2}\operatorname{sc}(2\Sigma-2A)-2b\operatorname{sc}(\Sigma-B) \\ S\operatorname{sc}3\alpha&=a^{3}\operatorname{sc}(3\Sigma-3A)-3ab\operatorname{sc}(2\Sigma-A-B)+3c\operatorname{sc}(\Sigma-C) \\ S\operatorname{sc}4\alpha&=a^{4}\operatorname{sc}(4\Sigma-4A)-4a^{2}b\operatorname{sc}(3\Sigma-2A-B) \\ &+2b^{2}\operatorname{sc}(2\Sigma-2B)+4ac\operatorname{sc}(2\Sigma-A-C)-4d\operatorname{sc}(\Sigma-D) \\ &\text{etc.} \quad \text{etc.} \end{aligned}\]

The resemblance of these formulas to those giving sums of powers in algebraic equations is plain at first sight. For if we leave out the sines and cosines, the remaining expressions \(a\), \(a^{2}-2b\), \(a^{3}-3ab+3c\), etc., give the sums of the roots and of their squares, cubes, etc., for the equation
\[x^{m}-ax^{m-1}+bx^{m-2}-\ldots=0.\]

The rule for the sines and cosines entering these expressions is that, in general, to the term \(a^{p}b^{q}c^{r}\ldots\) we attach
\[\operatorname{sc}\{(p+q+r+\ldots)\Sigma-pA-qB-rC-\ldots\}.\]

\SecKey{6-s15}§ 15. We must take care, however, not to apply these formulas more widely than their nature allows. First, for equations of the form (\(\Sun\)) double the value of the last term \(f\) (\Go{en-6-s4}{art. 4}) must be substituted for it in these formulas. Secondly, if the number of \NFolio{MB4}{410}progressions \(\alpha+2\varkappa\pi\), \(\beta+2\varkappa\pi\), \(\ldots\) is either \(=2n\) or \(=2n+1\), the formulas can be used as far as the expansion of the sum \(S\operatorname{sc}n\alpha\). But if we also need to express \(S\operatorname{sc}(n+1)\alpha\), \(S\operatorname{sc}(n+2)\alpha\), etc., we must go about it a little differently, since the equation lacks terms that the formulas require.

Multiply the equation of form (\(\Sun\))
\[\cos[n\varphi-\Sigma]-a\cos[(n-1)\varphi-A]+b\cos[(n-2)\varphi-B]-\ldots=0\]
by \(\operatorname{sc}(p\varphi+\Sigma)\). This gives
\[\begin{aligned} 0=\operatorname{sc}(p+n)\varphi&+\operatorname{sc}[(p-n)\varphi+2\Sigma] \\ -a\operatorname{sc}[(p+n-1)\varphi+\Sigma-A]&-a\operatorname{sc}[(p-n+1)\varphi+\Sigma+A] \\ +b\operatorname{sc}[(p+n-2)\varphi+\Sigma-B]&+b\operatorname{sc}[(p-n+2)\varphi+\Sigma+B] \\ \text{etc.}& \quad \text{etc.} \end{aligned}\]
and substituting \(\alpha\), \(\beta\), \(\gamma\) \(\ldots\) \(\mu\) successively for \(\varphi\) and adding, we get
\[\begin{gathered} S\operatorname{sc}(p+n)\alpha= \\ =a\operatorname{sc}(\Sigma-A)S\cos(p+n-1)\alpha+a\operatorname{cs}(A-\Sigma)S\sin(p+n-1)\alpha-\ldots \\ -\operatorname{sc}2\Sigma S\cos(p-n)\alpha-\operatorname{cs}(-2\Sigma)S\sin(p-n)\alpha+\ldots \end{gathered}\]
By taking successively \(p=1\), \(2\), \(3\), \(\ldots\) we therefore get at once the recurrence formulas for \(S\operatorname{sc}(n+1)\alpha\), \(S\operatorname{sc}(n+2)\alpha\), \(\ldots\). Using the preceding formulas we can derive just as many independent relations from them.

If the given equation is of the form (\(\Moon\)), multiply it by \(\operatorname{sc}[(p-\frac{1}{2})\varphi+\Sigma]\). From this, in just the same way as before, recurrence and independent formulas can be derived.

\SecKey{6-s16}§ 16. Here it will be useful to draw readers' attention to the special case already mentioned above, when the roots of the given equation are equal and opposite in pairs. For then, since \(\sin\Sigma\), \(a\sin A\), \(b\sin B\), \(\ldots\) vanish, we have
\[\begin{gathered} S\cos\alpha=a, \quad S\cos 2\alpha=a^{2}-2b, \quad S\cos 3\alpha=a^{3}-3ab+3c, \quad \text{etc.} \\ S\sin\alpha=S\sin 2\alpha=S\sin 3\alpha=\text{ etc. }=0. \end{gathered}\]

Take, then, two equations, one periodic and one algebraic.
\[\begin{gathered} \cos n\varphi-a\cos(n-1)\varphi+b\cos(n-2)\varphi-\ldots\pm f=0, \\ x^{n}-ax^{n-1}+bx^{n-2}-\ldots\pm 2f=0, \end{gathered}\]
\NFolio{MB4}{411}The cosines in the first have the same coefficients as the powers of \(x\) in the second, except for the last terms \(f\) and \(2f\). If, further, the \(2n\) roots of the periodic equation are taken to be \(\pm\alpha\), \(\pm\beta\), \(\ldots\) \(\pm\nu\) and the \(n\) roots of the algebraic equation \(\alpha'\), \(\beta'\), \(\ldots\) \(\nu'\), we have
\[\begin{aligned} 2(\cos\alpha+\cos\beta+\ldots+\cos\nu)&=\alpha'+\beta'+\ldots+\nu' \\ 2(\cos 2\alpha+\cos 2\beta+\ldots+\cos 2\nu)&=\alpha'^{2}+\beta'^{2}+\ldots+\nu'^{2} \\ 2(\cos 3\alpha+\cos 3\beta+\ldots+\cos 3\nu)&=\alpha'^{3}+\beta'^{3}+\ldots+\nu'^{3} \\ \text{etc.}& \quad \text{etc.} \\ 2(\cos n\alpha+\cos n\beta+\ldots+\cos n\nu)&=\alpha'^{n}+\beta'^{n}+\ldots+\nu'^{n}. \end{aligned}\]

But let us now bring our investigations to an end. We have looked into more questions about equations of this kind, and there remains a great store of formulas that seem to add considerably to goniometry. But time is pressing, and we thought it wiser to keep this short and leave the rest for another occasion, if one should arise.\Fn{The original manuscript of the 1815 habilitation dissertation was found among the papers left by \Sp{Möbius}. After the part printed at the time, it contains a further section on the corresponding differential expressions (arts. 17--19), published here for the first time. Ed.}

\ShortRule
\Head{\HeadMark{6-h1513}{On the Relations Between the Differential Variations of the Roots and Coefficients of a Periodic Equation}On the Relations Between the Differential Variations of the Roots and Coefficients of a Periodic Equation.}
\SecKey{6-s17}§ 17. \Sp{Problem}. \emph{Find the differentials of the coefficients from the given differentials of the roots.}

Differentiating formulas \Go{en-eq-1475-5}{(5)} of \Go{en-6-s7}{art. 7} with respect to the roots \(\alpha+2\varkappa\pi\) gives at once
\[\begin{aligned} \frac{\partial\Sigma}{\partial\alpha}&=\frac{1}{2}, \\ \frac{\partial\cdot a\operatorname{sc}A}{\partial\alpha}&=-\frac{1}{2}\operatorname{cs}(\frac{1}{2}\alpha-\Sigma')+\frac{1}{2}a'\operatorname{cs}(-\frac{1}{2}\alpha-A'), \\ \frac{\partial\cdot b\operatorname{sc}B}{\partial\alpha}&=-\frac{1}{2}a'\operatorname{cs}(\frac{1}{2}\alpha-A')+\frac{1}{2}b'\operatorname{cs}(-\frac{1}{2}\alpha-B'), \\ \frac{\partial\cdot c\operatorname{sc}C}{\partial\alpha}&=-\frac{1}{2}b'\operatorname{cs}(\frac{1}{2}\alpha-B')+\frac{1}{2}c'\operatorname{cs}(-\frac{1}{2}\alpha-C'), \\ &\text{etc.} \quad \text{etc.} \end{aligned}\tag{1}\]
\NFolio{MB4}{412}and then, eliminating \(\operatorname{cs}\Sigma'\), \(a'\operatorname{cs}A'\), \(b'\operatorname{cs}B'\), \(c'\operatorname{cs}C'\), etc., by formulas \Go{en-eq-1476-6}{(6)} of \Go{en-6-s7}{art. 7}, we get
\[\begin{aligned} \frac{\partial\cdot a\operatorname{sc}A}{\partial\alpha}&=\frac{1}{2}a\operatorname{cs}(-A)-\operatorname{cs}(\alpha-\Sigma), \\ \frac{\partial\cdot b\operatorname{sc}B}{\partial\alpha}&=\frac{1}{2}b\operatorname{cs}(-B)-a\operatorname{cs}(\alpha-A)+\operatorname{cs}(2\alpha-\Sigma), \\ \frac{\partial\cdot c\operatorname{sc}C}{\partial\alpha}&=\frac{1}{2}c\operatorname{cs}(-C)-b\operatorname{cs}(\alpha-B)+a\operatorname{cs}(2\alpha-A)-\operatorname{cs}(3\alpha-\Sigma), \\ &\text{etc.} \quad \text{etc.} \end{aligned}\tag{2}\]
Clearly the same formulas will hold equally if \(\beta\), \(\gamma\), \(\ldots\) \(\mu\) are successively substituted for \(\alpha\).

Putting them all together, we thus get
\[\EqKey{en-eq-1516-3}\begin{aligned} d\Sigma&=\frac{1}{2}(d\alpha+d\beta+d\gamma+\ldots+d\mu), \\ d\cdot a\operatorname{sc}A&=\{\frac{1}{2}a\operatorname{cs}(-A)-\operatorname{cs}(\alpha-\Sigma)\}d\alpha+\{\frac{1}{2}a\operatorname{cs}(-A)-\operatorname{cs}(\beta-\Sigma)\}d\beta+\ldots \\ d\cdot b\operatorname{sc}B&=\{\frac{1}{2}b\operatorname{cs}(-B)-a\operatorname{cs}(\alpha-A)+\operatorname{cs}(2\alpha-\Sigma)\}d\alpha \\ &+\{\frac{1}{2}b\operatorname{cs}(-B)-a\operatorname{cs}(\beta-A)+\operatorname{cs}(2\beta-\Sigma)\}d\beta+\ldots \\ &\text{etc.} \quad \text{etc.} \end{aligned}\tag{3}\]

\SecKey{6-s18}§ 18. \Sp{Problem}. \emph{Find the differentials of the roots given the differentials of the coefficients.}

Differentiate the equation of form (\(\Sun\)) (\Go{en-6-s4}{art. 4})
\[\begin{aligned} &\cos(n\varphi-\Sigma)-a\cos[(n-1)\varphi-A]+b\cos[(n-2)\varphi-B]-\ldots \\ &\mp e\cos(\varphi-E)\pm f=\pm 2^{2n-1}\sin\frac{1}{2}(\varphi-\alpha)\sin\frac{1}{2}(\varphi-\beta)\ldots\sin\frac{1}{2}(\varphi-\mu) \end{aligned}\]
with respect to all its coefficients and roots, then substitute \(\alpha\), \(\beta\), \(\ldots\) \(\mu\) successively for \(\varphi\). This gives
\[\EqKey{en-eq-1518-1}\begin{aligned} &\sin(n\alpha-\Sigma)d\Sigma-\cos(n-1)\alpha\,d\cdot a\cos A-\sin(n-1)\alpha\,d\cdot a\sin A+\ldots\pm df \\ &\quad=\mp 2^{2n-2}\sin\frac{1}{2}(\alpha-\beta)\sin\frac{1}{2}(\alpha-\gamma)\ldots\sin\frac{1}{2}(\alpha-\mu)d\alpha, \\ &\sin(n\beta-\Sigma)d\Sigma-\cos(n-1)\beta\,d\cdot a\cos A-\sin(n-1)\beta\,d\cdot a\sin A+\ldots\pm df \\ &\quad=\mp 2^{2n-2}\sin\frac{1}{2}(\beta-\alpha)\sin\frac{1}{2}(\beta-\gamma)\ldots\sin\frac{1}{2}(\beta-\mu)d\beta, \\ &\text{etc.} \quad \text{etc.} \end{aligned}\tag{1}\]
But since \(\mp 2^{2n-2}\sin\frac{1}{2}(\alpha-\beta)\sin\frac{1}{2}(\alpha-\gamma)\ldots\sin\frac{1}{2}(\alpha-\mu)\) is also obtained by differentiating the given equation with respect to \(\varphi\) and then substituting \(\alpha\) for \(\varphi\), we get in the end \NFolio{MB4}{413}\[d\alpha=\frac{\sin(n\alpha-\Sigma)d\Sigma-\cos(n-1)\alpha\,d\cdot a\cos A-\sin(n-1)\alpha\,d\cdot a\sin A+\ldots\pm df}{n\sin(n\alpha-\Sigma)-(n-1)a\sin[(n-1)\alpha-A]+(n-2)b\sin[(n-2)\alpha-B]-\ldots\mp e\sin(\alpha-E)}\tag{2}\]
If the remaining roots \(\beta\), \(\gamma\), \(\ldots\) \(\mu\) are put in place of \(\alpha\) in this formula, it gives the values of their differentials.

Treating equation (\(\Moon\)) in a similar way gives
\[\EqKey{en-eq-1519-3}\begin{aligned} &\pm 2^{m-2}\sin\frac{1}{2}(\alpha-\beta)\sin\frac{1}{2}(\alpha-\gamma)\ldots\sin\frac{1}{2}(\alpha-\mu)d\alpha= \\ &=\cos(\frac{1}{2}m\alpha-\Sigma)d\Sigma+\sin\frac{1}{2}(m-2)\alpha\,d\cdot a\cos A-\cos\frac{1}{2}(m-2)\alpha\,d\cdot a\sin A \\ &\quad-\ldots\mp\sin\frac{1}{2}\alpha\,d\cdot f\cos F\pm\cos\frac{1}{2}\alpha\,d\cdot f\sin F, \end{aligned}\tag{3}\]
or
\[d\alpha=\frac{\cos(\frac{1}{2}m\alpha-\Sigma)d\Sigma+\ldots\pm\cos\frac{1}{2}\alpha\,d\cdot f\sin F}{\frac{1}{2}m\cos(\frac{1}{2}m\alpha-\Sigma)-\frac{1}{2}(m-2)a\cos[\frac{1}{2}(m-2)\alpha-A]+\ldots\pm\frac{1}{2}f\cos(\frac{1}{2}\alpha-F)}\tag{4}\]
and \(d\beta\), \(d\gamma\), \(\ldots\) \(d\mu\) are given similarly by substituting \(\beta\), \(\gamma\), \(\ldots\) \(\mu\) successively for \(\alpha\).

\SecKey{6-s19}§ 19. By suitably combining the relations that the preceding problems (arts. \Go{en-6-s17}{17}, \Go{en-6-s18}{18}) showed to hold between the differentials of the roots and coefficients of a periodic equation, we get a truly large and almost astonishing number of new trigonometric formulas. For although we cannot pass over in silence the fact that \Sp{Euler} has already found formulas differing from the following only in having no trigonometric functions, we are almost persuaded that we can claim for ourselves both the transfer to these functions and the method we will now teach for deriving the formulas, which can be adapted with no less ease to Euler's formulas as well.

From formulas \Go{en-eq-1518-1}{(1)} of \Go{en-6-s18}{art. 18} follow the partial differential quotients
\[\begin{aligned} \frac{\partial\alpha}{\partial f}&=\frac{1}{-2^{2n-2}\sin\frac{1}{2}(\alpha-\beta)\sin\frac{1}{2}(\alpha-\gamma)\ldots\sin\frac{1}{2}(\alpha-\mu)} \\ \frac{\partial\beta}{\partial f}&=\frac{1}{-2^{2n-2}\sin\frac{1}{2}(\beta-\alpha)\sin\frac{1}{2}(\beta-\gamma)\ldots\sin\frac{1}{2}(\beta-\mu)} \\ &\text{etc.} \quad \text{etc.} \\ \frac{\partial\mu}{\partial f}&=\frac{1}{-2^{2n-2}\sin\frac{1}{2}(\mu-\alpha)\sin\frac{1}{2}(\mu-\beta)\ldots\sin\frac{1}{2}(\mu-\lambda)}. \end{aligned}\]
Adding these equations, since by \Go{en-6-s17}{art. 17}, \Go{en-eq-1516-3}{(3)},
\[\frac{\partial\alpha}{\partial f}+\frac{\partial\beta}{\partial f}+\ldots+\frac{\partial\mu}{\partial f}=\frac{2\partial\Sigma}{\partial f} \quad \text{and} \quad d\Sigma=0\]
\NFolio{MB4}{414}because in differentiating the roots \(\alpha\), \(\beta\), \(\ldots\) \(\mu\) only the coefficient \(f\) was taken as variable, and hence \(\Sigma\) was held fixed, we have, for an even number of arbitrary quantities \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\mu\),
\[\begin{gathered} \frac{1}{\sin\frac{1}{2}(\alpha-\beta)\sin\frac{1}{2}(\alpha-\gamma)\ldots\sin\frac{1}{2}(\alpha-\mu)}+\frac{1}{\sin\frac{1}{2}(\beta-\alpha)\sin\frac{1}{2}(\beta-\gamma)\ldots\sin\frac{1}{2}(\beta-\mu)} \\ +\ldots+\frac{1}{\sin\frac{1}{2}(\mu-\alpha)\sin\frac{1}{2}(\mu-\beta)\ldots\sin\frac{1}{2}(\mu-\lambda)}=0. \end{gathered}\]

Similarly, adding the equations
\[\begin{aligned} \frac{\partial\alpha}{\partial\cdot e\operatorname{sc}E}&=\frac{\operatorname{sc}\alpha}{2^{2n-2}\sin\frac{1}{2}(\alpha-\beta)\sin\frac{1}{2}(\alpha-\gamma)\ldots\sin\frac{1}{2}(\alpha-\mu)} \\ \frac{\partial\beta}{\partial\cdot e\operatorname{sc}E}&=\frac{\operatorname{sc}\beta}{2^{2n-2}\sin\frac{1}{2}(\beta-\alpha)\sin\frac{1}{2}(\beta-\gamma)\ldots\sin\frac{1}{2}(\beta-\mu)} \\ &\text{etc.} \quad \text{etc.} \\ \frac{\partial\mu}{\partial\cdot e\operatorname{sc}E}&=\frac{\operatorname{sc}\mu}{2^{2n-2}\sin\frac{1}{2}(\mu-\alpha)\sin\frac{1}{2}(\mu-\beta)\ldots\sin\frac{1}{2}(\mu-\lambda)}, \end{aligned}\]
since again
\[\frac{\partial\alpha}{\partial\cdot e\operatorname{sc}E}+\frac{\partial\beta}{\partial\cdot e\operatorname{sc}E}+\ldots+\frac{\partial\mu}{\partial\cdot e\operatorname{sc}E}=\frac{2\partial\Sigma}{\partial\cdot e\operatorname{sc}E}=0\]
gives
\[\begin{aligned} \frac{\operatorname{sc}\alpha}{\sin\frac{1}{2}(\alpha-\beta)\ldots\sin\frac{1}{2}(\alpha-\mu)}&+\frac{\operatorname{sc}\beta}{\sin\frac{1}{2}(\beta-\alpha)\ldots\sin\frac{1}{2}(\beta-\mu)} \\ &+\ldots+\frac{\operatorname{sc}\mu}{\sin\frac{1}{2}(\mu-\alpha)\ldots\sin\frac{1}{2}(\mu-\lambda)}=0, \end{aligned}\]
and hence also
\[\begin{aligned} \frac{\cos(\alpha-A)}{\sin\frac{1}{2}(\alpha-\beta)\ldots\sin\frac{1}{2}(\alpha-\mu)}&+\frac{\cos(\beta-A)}{\sin\frac{1}{2}(\beta-\alpha)\ldots\sin\frac{1}{2}(\beta-\mu)} \\ &+\ldots+\frac{\cos(\mu-A)}{\sin\frac{1}{2}(\mu-\alpha)\ldots\sin\frac{1}{2}(\mu-\lambda)}=0, \end{aligned}\]
where \(A\) denotes a quantity to be chosen at will.

By continuing in this way we find in general that
\[\begin{aligned} \frac{\cos(p\alpha-P)}{\sin\frac{1}{2}(\alpha-\beta)\ldots\sin\frac{1}{2}(\alpha-\mu)}&+\frac{\cos(p\beta-P)}{\sin\frac{1}{2}(\beta-\alpha)\ldots\sin\frac{1}{2}(\beta-\mu)} \\ &+\ldots+\frac{\cos(p\mu-P)}{\sin\frac{1}{2}(\mu-\alpha)\ldots\sin\frac{1}{2}(\mu-\lambda)}=0, \end{aligned}\]
provided \(p\) is an integer less than \(n\).

\NFolio{MB4}{415}Now if we add all these formulas, after first multiplying them by the respective arbitrary factors \(z\), \(a\), \(b\), \(\ldots\), we get the still more general formula
\[\begin{aligned} &\frac{z+a\cos(\alpha-A)+b\cos(2\alpha-B)+\ldots+\cos(p\alpha-P)}{\sin\frac{1}{2}(\alpha-\beta)\sin\frac{1}{2}(\alpha-\gamma)\ldots\sin\frac{1}{2}(\alpha-\mu)} \\ +&\frac{z+a\cos(\beta-A)+b\cos(2\beta-B)+\ldots+\cos(p\beta-P)}{\sin\frac{1}{2}(\beta-\alpha)\sin\frac{1}{2}(\beta-\gamma)\ldots\sin\frac{1}{2}(\beta-\mu)} \\ &\text{etc.} \quad \text{etc.} \\ +&\frac{z+a\cos(\mu-A)+b\cos(2\mu-B)+\ldots+\cos(p\mu-P)}{\sin\frac{1}{2}(\mu-\alpha)\sin\frac{1}{2}(\mu-\beta)\ldots\sin\frac{1}{2}(\mu-\lambda)}=0, \end{aligned}\]
Or, factoring the numerator of each fraction into \(2p\) factors of the form \(\sin\frac{1}{2}(\alpha-a)\) (\Go{en-6-s5}{art. 5}) and then doubling each arc, we have
\[\begin{aligned} &\frac{\sin(\alpha-a)\sin(\alpha-b)\sin(\alpha-c)\ldots\sin(\alpha-q)}{\sin(\alpha-\beta)\sin(\alpha-\gamma)\sin(\alpha-\delta)\ldots\sin(\alpha-\mu)} \\ +&\frac{\sin(\beta-a)\sin(\beta-b)\sin(\beta-c)\ldots\sin(\beta-q)}{\sin(\beta-\alpha)\sin(\beta-\gamma)\sin(\beta-\delta)\ldots\sin(\beta-\mu)} \\ &\text{etc.} \quad \text{etc.} \\ +&\frac{\sin(\mu-a)\sin(\mu-b)\sin(\mu-c)\ldots\sin(\mu-q)}{\sin(\mu-\alpha)\sin(\mu-\beta)\sin(\mu-\gamma)\ldots\sin(\mu-\lambda)}=0, \end{aligned}\]
provided the numbers of elements \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\mu\) and \(a\), \(b\), \(c\), \(\ldots\) \(q\) are both even and the first is greater than the second.

That the same formula also holds when both numbers of elements are odd and the first is greater than the second can be seen by using differential equation \Go{en-eq-1519-3}{(3)} of \Go{en-6-s18}{art. 18} in the same way as we treated equations \Go{en-eq-1518-1}{(1)} of \Go{en-6-s18}{art. 18} above.

\selectlanguage{english}\frenchspacing
\UnitStart{7}{No. 7}{7. On the Minimum Variation of Azimuth for Stars Moving Uniformly Along Parallel Circles (1816)}
\Source{Leipzig, 1816. \emph{Gesammelte Werke}~IV (1887), pp.~417--434}
\PaperTitle{\NFolio{MB4}{417}On the Minimum Variation of Azimuth for Stars Moving Uniformly Along Parallel Circles.}
\Center{Leipzig, 1816.}
\Center{\emph{Together with the Author's Own Notice in the Third Volume of the Zeitschrift für Astronomie of \Sp{Lindenau} and \Sp{Bohnenberger}, Tübingen 1817, pp. 82--87.}}
\NFolio{MB4}{418}\Center{A paper inviting readers most respectfully to hear the address \emph{on the advances in analysis arising from astronomy}, to be delivered on May 1, 1816, on taking up the duties of professor extraordinary of astronomy, issued by}
\Center{M. \Sp{August Ferdinand Möbius}, designated professor extraordinary of astronomy.}
\SecKey{7-s1}\NFolio{MB4}{419}§ 1. Among the various operations used of late to measure the Earth more accurately, finding the azimuth of a terrestrial object from its observed distance from the Sun or some star claims a place of some importance. For with the time of this observation also known, the apparent distance of the star from the zenith and its azimuth calculated from that time, and the zenith distance of the object finally observed, the three sides of the spherical triangle formed by the zenith, the apparent position of the star, and the object are known. Adding the angle at the zenith found from them to the star's azimuth, or subtracting it from that azimuth, gives the required azimuth of the terrestrial object. It is generally clear that the time particularly suited to these observations is when the star's azimuth varies least. The azimuth of the object will then also be subject to smaller errors than it would otherwise be.

The celebrated \Sp{Delambre} discussed at some length how to choose the most suitable position of the star for determining the azimuth of a terrestrial object, in the \emph{Base du Système métrique}\Qm{28}\Qt{28}{``Basis of the Metric System''}, pp. 151--156. Denoting the pole, the zenith, the true position of the star, and the terrestrial object by \(P\), \(Z\), \(S\), \(G\), respectively, the azimuth of the object measured from the northern part of the meridian will be
\[PZG=PZS\pm SZG.\]
Now \Sp{Delambre} found the errors to which the azimuth \(PZS\) of the star may be subject by differentiating the equation.
\[\EqKey{en-eq-1531-A}\begin{gathered} \sin ZS\cdot \sin PZS=\sin ZPS\cdot \sin PS, \\ dPZS=dZPS\cdot \cot ZPS\cdot \operatorname{tang}PZS \\ -dZS\cdot \cot ZS\cdot \operatorname{tang}PZS+dPS\cdot \cot PS\cdot \operatorname{tang}PZS. \end{gathered}\tag{A}\]

Bringing together these errors and those that affect the angle \(SZG\), he then argues as follows.

\emph{Le terme le plus important est celui qui dépend de l'angle horaire \(P\): or, la seule inspection du terme \(dP\cdot \cot P\cdot \operatorname{tang}Z\) fait voir qu'il}\Qm{29}\Qt{29}{``The most important term is the one that depends on the hour angle P. Now simply looking at the term dP·cot P·tang Z shows that one should avoid observations near the prime vertical. For then Z differs little from 90°, so the factor tang Z would be very large and the slightest error dP would become quite perceptible. … When the angle P differs little from 90°, this term must be very small, and as it changes sign at 6ʰ, we see that in observations near the six-hour circle, the clock errors are very small and of opposite signs before and after, so that they must balance and cancel out.''} \NFolio{MB4}{420}\emph{faut éviter les observations aux environs du premier vertical; car alors \(Z\) différant peu de \(90^{\circ}\) le facteur \(\operatorname{tang}Z\) seroit très-considérable et la moindre erreur \(dP\) deviendroit très sensible; \(\ldots\) Quand l'angle \(P\) diffère peu de \(90^{\circ}\), ce terme doit être fort petit, et comme il change de signe à \(6^{h}\), on voit que dans les observations voisines du cercle de \(6^{h}\), les erreurs de la pendule sont très-petites et de signes contraires avant et après, en sorte qu'elles doivent se compenser et s'anéantir.}

But the celebrated man seems to have overlooked that, since the zenith distance \(ZS\) is calculated from the hour angle \(ZPS\), the differentials of these quantities must also depend on each other. Their relation is found by differentiating the equation
\[\begin{gathered} \cos ZS=\cos ZPS\cdot \sin ZP\cdot \sin SP+\cos ZP\cdot \cos SP, \\ dZS\cdot \sin ZS=dZPS\cdot \sin ZPS\cdot \sin ZP\cdot \sin SP, \\ dZS=dZPS\cdot \sin ZP\cdot \sin PZS, \end{gathered}\]
Substituting this into \Go{en-eq-1531-A}{(A)} gives
\[dPZS=dZPS\cdot \operatorname{tang}PZS\{\cot ZPS-\cot ZS\cdot \sin PZS\cdot \sin ZP\}+\cdots\]
Now the coefficient of \(dZPS\) here expresses the relation of the variation of azimuth to the variation of the hour angle. It cannot be said to become infinite for \(PZS=90^{\circ}\), for in this case the expression in braces vanishes. Nor can it be said always to have its minimum value for \(ZPS=90^{\circ}\), as will become clear in what follows.

The celebrated \Sp{Biot} makes a similar claim in \emph{Astronomie physique}, vol. I, p. 318. In explaining that geodetic operation there, he adds that the most suitable time for observing the distance of the object from the star is when the star reaches the hour angle \(=90^{\circ}\). For then the star's azimuth, he says, varies little because at this point the star is farthest from the plane of the meridian. But who can fail to see the weakness of this argument? It is true that in our regions, for stars no more than about forty degrees from the equator, the hour angle corresponding to the minimum variation of azimuth differs from a quadrant by only a few degrees either way. Yet the same does not hold for places on Earth near the equator or the poles. Moreover, if the altitude of the pole exceeds the star's declination by only a little, this hour angle becomes very small and even vanishes when the declination equals the altitude.

Observing, then, that the minimum variation of azimuth was not clear enough to everyone, I resolved to look into the matter a little more closely. The more elegant relations and formulas the subject itself furnished, the less I hesitated to publish \NFolio{MB4}{421}these investigations.

\SecKey{7-s2}§ 2. \Sp{Problem}. \emph{Given the altitude of the pole and the declination of a parallel circle, find the points on the parallel at which the azimuth of a star describing it uniformly varies most slowly, or gains the smallest increments in equal elements of time.}

Use the following notation.
\[\begin{array}{llc} \text{altitude of the pole} & & \varphi \\ \text{of the star} & \text{declination} & \delta \\ \text{»} & \text{altitude} & \eta \\ \text{»} & \text{hour angle} & \tau \\ \text{»} & \text{azimuth measured from the south in the direction of diurnal motion} & \alpha \\ \text{»} & \text{parallactic angle} & \pi \end{array}\]
Then in the spherical triangle whose sides are
\[90^{\circ}-\varphi, \quad 90^{\circ}-\delta, \quad 90^{\circ}-\eta\]
and whose angles opposite those sides are respectively
\[\pi, \quad 180^{\circ}-\alpha, \quad \tau\]
we have
\[\EqKey{en-eq-1538-I}\sin\varphi\cos\tau=\operatorname{tang}\delta\cos\varphi+\cot\alpha\sin\tau\tag{I}\]
\[\EqKey{en-eq-1538-II}\cos\pi=\sin\varphi\sin\alpha\sin\tau+\cos\alpha\cos\tau\tag{II}\]
\[\EqKey{en-eq-1538-III}\sin\alpha\cos\eta=\cos\delta\sin\tau\tag{III}\]
\[\EqKey{en-eq-1538-IV}\sin\varphi=\cos\pi\cos\eta\cos\delta+\sin\eta\sin\delta\tag{IV}\]
\[\EqKey{en-eq-1538-V}\sin\eta=\cos\tau\cos\varphi\cos\delta+\sin\varphi\sin\delta.\tag{V}\]

Now take \(\delta\) and \(\varphi\) as constants, \(\tau\) as variable, and \(\alpha\), \(\eta\), \(\pi\) as depending on the variable \(\tau\), whose first differential is to be taken as constant. Differentiating formula \Go{en-eq-1538-I}{(I)} and using \Go{en-eq-1538-II}{(II)}, \Go{en-eq-1538-III}{(III)}, \Go{en-eq-1538-IV}{(IV)} gives
\[\begin{aligned} d\alpha&=\frac{\sin\alpha}{\sin\tau}(\sin\varphi\sin\alpha\sin\tau+\cos\alpha\cos\tau)d\tau \\ &=\frac{\sin\alpha}{\sin\tau}\cos\pi d\tau \\ &=\frac{\cos\delta}{\cos\eta}\cos\pi d\tau \\ &=\frac{\sin\varphi-\sin\delta\sin\eta}{\cos\eta^{2}}d\tau \end{aligned}\]
and differentiating again gives \NFolio{MB4}{422}\[d^{2}\alpha=\frac{2\sin\varphi\sin\eta-\sin\delta-\sin\delta\sin\eta^{2}}{\cos\eta^{4}}\cos\eta d\eta d\tau.\]
Differentiating formula \Go{en-eq-1538-V}{(V)}, however, gives
\[\cos\eta d\eta=-\sin\tau\cos\varphi\cos\delta d\tau\]
which, substituted into the preceding formula, finally gives the second differential quotient.
\[\frac{d^{2}\alpha}{d\tau^{2}}=\frac{\sin\delta\sin\eta^{2}-2\sin\varphi\sin\eta+\sin\delta}{\cos\eta^{4}}\sin\tau\cos\varphi\cos\delta\]
This, as is well known, is zero if the variation of azimuth \(d\alpha\) attains a maximum or a minimum. Setting the quotient to zero, then, we have either \(\sin\tau=0\) or
\[\EqKey{en-eq-1539-1}\sin\delta\sin\eta^{2}-2\sin\varphi\sin\eta+\sin\delta=0\tag{1}\]
The first of these equations puts the star on the meridian, where, as everyone knows, the variation of azimuth is greatest. The second gives the sine of the altitude corresponding to the minimum variation.
\[\EqKey{en-eq-1539-2}\sin\eta=\frac{\sin\varphi}{\sin\delta}\left\{1\pm\sqrt{1-\frac{\sin\delta^{2}}{\sin\varphi^{2}}}\right\}.\tag{2}\]

\SecKey{7-s3}§ 3. Now for the value of \(\sin\eta\) given by this formula to be real, we must have in absolute value
\[\sin\varphi>\sin\delta, \quad \text{or} \quad \varphi>\delta.\]
It follows further that to keep \(\sin\eta\) within the limits \(\pm 1\), only the negative sign prefixed to the radical may be taken. These limits, however, certainly do not suffice here. The bounds on \(\sin\eta\) are tighter, namely the values it attains on the meridian.
\[\sin(\delta+90^{\circ}-\varphi)=\cos(\varphi-\delta)\text{ and }\sin[\delta-(90^{\circ}-\varphi)]=-\cos(\varphi+\delta);\FnM{en39}\]\FnT{en39}{The same thing can also be deduced from the fact that of the three sides of the triangle, \(90^{\circ}-\varphi\), \(90^{\circ}-\delta\), \(90^{\circ}-\eta\), the sum of any two must be greater than the third.}So we have
\[\sin\eta<\cos(\varphi-\delta), \quad \sin\eta>-\cos(\varphi+\delta).\]

Let us see what further relations must therefore hold between \(\varphi\) and \(\delta\) if \(\sin\eta\) is to stay within these bounds. Since the differences
\[\sin\eta-\cos(\varphi-\delta), \quad \sin\eta+\cos(\varphi+\delta)\]
\NFolio{MB4}{423}must have opposite signs, their product gives
\[\{\sin\eta-\cos(\varphi-\delta)\}\{\sin\eta+\cos(\varphi+\delta)\}<0\]
and multiplying out,
\[\sin\eta^{2}-2\sin\varphi\sin\delta\sin\eta-\cos\varphi^{2}+\sin\delta^{2}<0.\]
But from \Go{en-7-s2}{§ 2}, \Go{en-eq-1539-1}{(1)} it is clear that
\[\sin\delta^{2}\sin\eta^{2}-2\sin\varphi\sin\delta\sin\eta+\sin\delta^{2}=0\]
Subtracting this equation from the preceding one gives
\[\cos\delta^{2}\sin\eta^{2}-\cos\varphi^{2}<0.\]

From this we find two other bounds on \(\sin\eta\).
\[\sin\eta<\frac{\cos\varphi}{\cos\delta}, \quad \sin\eta>-\frac{\cos\varphi}{\cos\delta}\]
Comparing these with the earlier bounds gives
\[\frac{\cos\varphi}{\cos\delta}>-\cos(\varphi+\delta), \quad -\frac{\cos\varphi}{\cos\delta}<\cos(\varphi-\delta)\]
or
\[\frac{\cos\varphi}{\cos\delta}+\cos(\varphi+\delta)>0, \quad \frac{\cos\varphi}{\cos\delta}+\cos(\varphi-\delta)>0\]
and on dividing by \(\cos\varphi\cos\delta\),
\[\operatorname{tang}\delta^{2}+2-\operatorname{tang}\varphi\operatorname{tang}\delta>0, \quad \operatorname{tang}\delta^{2}+2+\operatorname{tang}\varphi\operatorname{tang}\delta>0\]
hence
\[(\operatorname{tang}\varphi\operatorname{tang}\delta-2-\operatorname{tang}\delta^{2})(\operatorname{tang}\varphi\operatorname{tang}\delta+2+\operatorname{tang}\delta^{2})<0\]
and on dividing each factor by \(\operatorname{tang}\delta\),
\[(\operatorname{tang}\varphi-2\cot\delta-\operatorname{tang}\delta)(\operatorname{tang}\varphi+2\cot\delta+\operatorname{tang}\delta)<0.\]

From this we conclude that if \(\eta\) lies within the limits \(\delta\pm(90^{\circ}-\varphi)\), then \(\operatorname{tang}\varphi\) lies within the limits \(\pm(2\cot\delta+\operatorname{tang}\delta)\). A similar argument shows that if \(\eta\) goes beyond those limits, so that \(\sin\eta\) is either greater than both the cosines \(-\cos(\varphi+\delta)\), \(\cos(\varphi-\delta)\) or less than both, then
\[(\operatorname{tang}\varphi-2\cot\delta-\operatorname{tang}\delta)(\operatorname{tang}\varphi+2\cot\delta+\operatorname{tang}\delta)>0\]
and therefore \(\operatorname{tang}\varphi\) will lie outside the limits \(\pm(2\cot\delta+\operatorname{tang}\delta)\). This finally shows that for there to be a minimum variation of azimuth for the given \(\varphi\) and \(\delta\), the following must hold in absolute value.
\[\varphi>\delta \quad \text{and} \quad \operatorname{tang}\varphi<2\cot\delta+\operatorname{tang}\delta.\]

\SecKey{7-s4}\NFolio{MB4}{424}§ 4. On setting
\[2\cot\delta+\operatorname{tang}\delta=\operatorname{tang}\psi\]
we see that \(\psi\) takes the same values positively for positive \(\delta\) as it takes negatively for negative \(\delta\), and can never be reduced to zero. Thus \(\operatorname{tang}\psi\) has two values of least magnitude, equal and opposite, which are found by solving the equation
\[\operatorname{tang}\delta^{2}-\operatorname{tang}\delta\operatorname{tang}\psi+2=0.\]
For since this gives
\[2\operatorname{tang}\delta=\operatorname{tang}\psi\pm\sqrt{\operatorname{tang}\psi^{2}-8}\]
it follows that the least value is
\[\operatorname{tang}\psi=\sqrt{8},\quad\text{ hence }\quad\psi=70^{\circ}\,31'\,44''\]
to which corresponds
\[\operatorname{tang}\delta=\sqrt{2},\quad\delta=54^{\circ}\,44'\,8''.\]
Now since in general we must have
\[\operatorname{tang}\varphi<\operatorname{tang}\psi\]
it is clear that if \(\varphi\) is less than this least value of \(\psi\), there will indeed be a minimum variation of azimuth for any star whose declination is less than \(\varphi\).

But if \(\varphi>70^{\circ}\,31'\,44''\), first resolve the expression
\[\operatorname{tang}\delta^{2}-\operatorname{tang}\delta\operatorname{tang}\varphi+2\]
into factors
\[(\operatorname{tang}\delta-\operatorname{tang}\delta')(\operatorname{tang}\delta-\operatorname{tang}\delta'').\]
Then there will be a minimum variation of azimuth for declinations falling outside \(\delta'\) and \(\delta''\), provided they do not exceed the altitude of the pole. There will be none for declinations within those limits. For suppose first that the declination \(D\) is either greater or less than both \(\delta'\), \(\delta''\). The differences
\[\operatorname{tang}D-\operatorname{tang}\delta',\quad\operatorname{tang}D-\operatorname{tang}\delta''\]
will have the same sign, so their product gives
\[\operatorname{tang}D^{2}-\operatorname{tang}D\operatorname{tang}\varphi+2>0\]
and hence
\[\operatorname{tang}\varphi<2\cot D+\operatorname{tang}D.\]
But if \(D\) falls between \(\delta'\) and \(\delta''\), those differences will have opposite signs, and so their product gives
\[\operatorname{tang}D^{2}-\operatorname{tang}D\operatorname{tang}\varphi+2<0\]
from which follows
\[\operatorname{tang}\varphi>\operatorname{tang}D+2\cot D.\]
\NFolio{MB4}{425}It hardly needs saying that these arguments concern the absolute values of \(\varphi\), \(\delta'\), \(\delta''\), \(D\).

To solve the equation
\[\operatorname{tang}\delta^{2}-\operatorname{tang}\delta\operatorname{tang}\varphi+2=0\]
numerically, it is better to reduce it to the following form, which is more suited to logarithmic calculation.
\[3\cos\varphi=-\cos(\varphi+2\delta)=\cos[180^{\circ}-(\varphi+2\delta)]=\cos(\varphi+2\delta-180^{\circ}).\]
For if we put
\[3\cos\varphi=\cos\chi\]
the two values of \(\delta\) follow at once.
\[\delta'=90^{\circ}-\frac{1}{2}(\varphi+\chi),\quad\delta''=90^{\circ}-\frac{1}{2}(\varphi-\chi).\FnM{en40}\]\par\nobreak \FnT{en40}{The sum of these values follows at once, \(\delta'+\delta''=180^{\circ}-\varphi\). The same result also follows from the nature of the quadratic equation, which gives
\[\operatorname{tang}\delta'+\operatorname{tang}\delta''=\operatorname{tang}\varphi,\quad\operatorname{tang}\delta'\operatorname{tang}\delta''=2.\]
Therefore
\[\operatorname{tang}(\delta'+\delta'')=\frac{\operatorname{tang}\delta'+\operatorname{tang}\delta''}{1-\operatorname{tang}\delta'\operatorname{tang}\delta''}=-\operatorname{tang}\varphi=\operatorname{tang}(180^{\circ}-\varphi).\]
}

\noindent Using this formula, we calculated the accompanying table, which gives, as \(\varphi\) increases in steps of two degrees from \(70^{\circ}\,32'\) to \(90^{\circ}\), the values of the declinations \(\delta'\), \(\delta''\) between which there is no minimum variation of azimuth.
\[\begin{array}{|rr|rr|rr|}\hline \varphi & & \delta' & & \delta'' & \\ \hline 70^{\circ} & 32' & 54^{\circ} & 44' & 54^{\circ} & 44' \\ 72 & 0 & 43 & 0 & 65 & 0 \\ 74 & 0 & 35 & 54 & 70 & 6 \\ 76 & 0 & 30 & 16 & 73 & 44 \\ 78 & 0 & 25 & 18 & 76 & 42 \\ 80 & 0 & 20 & 42 & 79 & 18 \\ 82 & 0 & 16 & 21 & 81 & 39 \\ 84 & 0 & 12 & 9 & 83 & 51 \\ 86 & 0 & 8 & 3 & 85 & 57 \\ 88 & 0 & 4 & 1 & 87 & 59 \\ 90 & 0 & 0 & 0 & 90 & 0 \\ \hline\end{array}\]

\SecKey{7-s5}§ 5. Now that we have shown how to find the altitude corresponding to the minimum variation of azimuth, let us go on to determine the remaining parts of the triangle, namely the hour angle, the azimuth, and the parallactic angle. Once this altitude has been found, the three sides are indeed known, and the angles can be calculated from them by the usual rules of trigonometry. Yet the relation between the parts of the triangle arising from the very nature of the minimum variation \NFolio{MB4}{426}of azimuth gives us much neater formulas for solving the triangle in this way.

For this purpose introduce the star's altitude in the prime vertical, which we will call \(H\), and its hour angle at that time, \(T\). Solving the right spherical triangle between the pole, the zenith, and the star in the prime vertical gives these quantities in terms of \(\varphi\) and \(\delta\) as follows.
\[\EqKey{en-eq-1549-I}\sin H=\frac{\sin\delta}{\sin\varphi}\tag{I}\]
\[\cos T=\operatorname{tang}\delta\cot\varphi\tag{II}\]
And we also have
\[\EqKey{en-eq-1549-III}\cos H=\cos\delta\sin T\tag{III}\]
\[\EqKey{en-eq-1549-IV}\sin H=\frac{\cos\delta}{\cos\varphi}\cos T.\tag{IV}\]

\SecKey{7-s6}§ 6. From this we get first for \(\sin\eta\), by \Go{en-7-s2}{§ 2}, \Go{en-eq-1539-2}{(2)}, the simplest relation of all.
\[\sin\eta=\frac{1-\cos H}{\sin H}=\operatorname{tang}\frac{1}{2}H.\tag{1}\]

\emph{The sine of the altitude corresponding to the minimum variation of azimuth is thus equal to the tangent of half the altitude in the prime vertical.}

Next, for \(\tau\) we know that
\[\cos\tau=\frac{\sin\eta-\sin\varphi\sin\delta}{\cos\varphi\cos\delta}\]
and if the expressions
\[\sin\eta=\frac{1-\cos H}{\sin H},\quad\sin\varphi\sin\delta=\frac{\sin\delta^{2}}{\sin H}\]
are substituted and \(\cos H\), \(\sin H\) then replaced by their values from \Go{en-7-s5}{§ 5}, \Go{en-eq-1549-III}{(III)}, \Go{en-eq-1549-IV}{(IV)}, we get
\[\begin{aligned}\cos\tau&=\frac{\cos\delta-\sin T}{\cos\delta\cos T}=\frac{\cos\delta-\sin T}{\sin\delta}\operatorname{tang}\varphi\\ &=\frac{2\sin[45^{\circ}-\frac{1}{2}(T-\delta)]\sin[45^{\circ}-\frac{1}{2}(T+\delta)]\operatorname{tang}\varphi}{\sin\delta}.\end{aligned}\tag{2}\]
Furthermore, we find the cosine of the azimuth \NFolio{MB4}{427}\[\EqKey{en-eq-1552-3}\begin{aligned}\cos\alpha&=\frac{\sin\varphi\sin\eta-\sin\delta}{\cos\varphi\cos\eta}=\frac{\sin\eta-\sin H}{\cos\eta}\operatorname{tang}\varphi\\ &=\frac{\cos H(\cos H-1)}{\sin H\cos\eta}\operatorname{tang}\varphi=-\cos H\operatorname{tang}\eta\operatorname{tang}\varphi\\ &=\frac{-\operatorname{tang}\eta\operatorname{tang}\varphi}{1+2\operatorname{tang}\eta^{2}}=-\sin\frac{1}{2}H\sqrt{\cos H}\operatorname{tang}\varphi,\end{aligned}\tag{3}\]
and finally the cosine of the parallactic angle.
\[\EqKey{en-eq-1552-4}\begin{aligned}\cos\pi&=\frac{\sin\varphi-\sin\eta\sin\delta}{\cos\eta\cos\delta}=\frac{1-\sin\eta\sin H}{\cos\eta\sin H}\operatorname{tang}\delta\\ &=\frac{\operatorname{tang}\delta}{\cos\eta\operatorname{tang}H}=\frac{1}{2}\operatorname{tang}\delta\cot\eta=\frac{\sqrt{\cos H}}{2\sin\frac{1}{2}H}\operatorname{tang}\delta.\end{aligned}\tag{4}\]

\SecKey{7-s7}§ 7. The quantities \(\eta\), \(\tau\), \(\alpha\), \(\pi\) can be expressed nearly as neatly by using the parallactic angle of the prime vertical as an auxiliary angle. But as deriving these expressions presents no difficulty at all, let it suffice for now to derive a few more formulas from the preceding ones. They seemed particularly worthy of mention in themselves, and they can also conveniently serve to check the calculation based on the earlier formulas.

From formula \Go{en-eq-1552-3}{(3)} we have
\[\EqKey{en-eq-1554-5}\begin{aligned}\cot\alpha&=-\frac{\cos H\sin\eta\operatorname{tang}\varphi}{\sin\alpha\cos\eta}=-\frac{\cos H\sin\eta\operatorname{tang}\varphi}{\cos\delta\sin\tau}\\ &=-\frac{\sin T}{\sin\tau}\sin\eta\operatorname{tang}\varphi,\end{aligned}\tag{5}\]
[\Go{en-7-s5}{§ 5}, \Go{en-eq-1549-III}{(III)}], and also from formula \Go{en-eq-1552-4}{(4)},
\[\EqKey{en-eq-1554-6}\begin{aligned}\cot\pi&=\frac{\operatorname{tang}\delta}{\sin\pi\cos\eta\operatorname{tang}H}=\frac{\operatorname{tang}\delta}{\sin\tau\cos\varphi\operatorname{tang}H}\\ &=\frac{\sin T}{\sin\tau}\operatorname{tang}\varphi\end{aligned}\tag{6}\]
[\Go{en-7-s5}{§ 5}, \Go{en-eq-1549-I}{(I)}, \Go{en-eq-1549-III}{(III)}], so dividing \Go{en-eq-1554-5}{(5)} by \Go{en-eq-1554-6}{(6)} gives
\[\operatorname{tang}\pi\cot\alpha=-\sin\eta.\tag{7}\]
We get another expression for \(\cot\alpha\) from \Go{en-7-s2}{§ 2}, \Go{en-eq-1538-I}{(I)},
\[\cot\alpha=(\cos\tau-\operatorname{tang}\delta\cot\varphi)\frac{\sin\varphi}{\sin\tau}=\frac{\cos\tau-\cos T}{\sin\tau}\sin\varphi\tag{8}\]
and from \Go{en-eq-1554-5}{(5)} a very similar expression for \(\sin\eta\). \NFolio{MB4}{428}\[\sin\eta=\frac{\cos T-\cos\tau}{\sin T}\cos\varphi.\tag{9}\]

\SecKey{7-s8}§ 8. To explain more clearly what has been said so far about the points of minimum variation of azimuth, it seemed advisable to say a little about the curve drawn through those points of the parallels for a given altitude of the pole. Azimuth and altitude are the most suitable coordinates for the curve, since we have seen that they satisfy the equation
\[\EqKey{en-eq-1555-1}\cos\alpha=\frac{-\operatorname{tang}\eta}{1+2\operatorname{tang}\eta^{2}}\operatorname{tang}\varphi=\frac{-\operatorname{tang}\varphi}{\cot\eta+2\operatorname{tang}\eta}\tag{1}\]
which, when solved, gives
\[\EqKey{en-eq-1555-2}\operatorname{tang}\eta=-\frac{\operatorname{tang}\varphi}{4\cos\alpha}\left\{1\pm\sqrt{1-\frac{8\cos\alpha^{2}}{\operatorname{tang}\varphi^{2}}}\right\}.\tag{2}\]

Then differentiating equation \Go{en-eq-1555-1}{(1)} gives for the angle \(\omega\) at which the vertical circle meets the curve
\[\EqKey{en-eq-1556-3}\begin{aligned}\operatorname{tang}\omega&=\cos\eta\frac{d\alpha}{d\eta}=\frac{1-2\operatorname{tang}\eta^{2}}{(1+2\operatorname{tang}\eta^{2})^{2}}\cdot\frac{\operatorname{tang}\varphi}{\sin\alpha\cos\eta}\\ &=\frac{3\cos\eta^{2}-2}{(2-\cos\eta^{2})^{2}}\cdot\frac{\cos\eta\operatorname{tang}\varphi}{\sin\alpha}.\end{aligned}\tag{3}\]

First, it is easy to see from equation \Go{en-eq-1555-1}{(1)} that each of the circles, the horizon, the meridian, and the prime vertical, divides the curve into two equal and similar parts. Next, if we take the altitude of the pole to be north, it is plain that for positive altitude the azimuth falls in the northern quadrants of the horizon and for negative altitude in the southern ones. Thus the curve occupies only the northern part of the upper hemisphere and only the southern part of the lower one. Denote the eastern, northern, and western points of the horizon by \(O\), \(N\), \(W\), and the zenith by \(Z\). Since \(\cos\alpha=0\) when \(\eta=0\) and when \(\eta=90^{\circ}\), the part of the curve above the horizon, which alone need be considered here, passes through \(O\), \(Z\), \(W\). Now for \(\eta=0\) and \(\alpha=\pm90^{\circ}\), \Go{en-eq-1556-3}{(3)} gives
\[\operatorname{tang}\omega=\pm\operatorname{tang}\varphi\]
and for \(\eta=90^{\circ}\) and \(\alpha=\pm90^{\circ}\) it gives
\[\operatorname{tang}\omega=0\]
Thus the prime vertical \(OZW\) cuts the curve at \(O\) and \(W\) at an angle equal to the altitude of the pole, and touches it at \(Z\).

Having shown these facts about the curve in general, to know its form more \NFolio{MB4}{429}closely we will need to distinguish five cases, according as
\[\operatorname{tang}\varphi=0,\quad<\sqrt{8},\quad=\sqrt{8},\quad>\sqrt{8},\quad=\infty.\]

\emph{A}) If \(\operatorname{tang}\varphi=0\), that is, at the equator, then \(\cos\alpha=0\) for any \(\eta\), so the curve coincides with the vertical circle \(OZW\).

\emph{B}) If
\[\operatorname{tang}\varphi<\sqrt{8},\quad\text{ or }\quad\varphi<70^{\circ}\,31'\,44''\]
the negative value of \(\cos\alpha\) greatest in magnitude is seen from \Go{en-eq-1555-2}{(2)} to be
\[=-\frac{\operatorname{tang}\varphi}{\sqrt{8}}\]
and to this azimuth corresponds just one value of \(\operatorname{tang}\eta\), independent of the altitude of the pole.
\[\operatorname{tang}\eta=\sqrt{\frac{1}{2}},\quad\eta=35^{\circ}\,15'\,52''.\]
Substituting this value into \Go{en-eq-1556-3}{(3)} gives \(\operatorname{tang}\omega=0\). The two points \(M\), \(M'\) have the same altitude (\(=35^{\circ}\,15'\,52''\)) and are at equal distances on either side of the circle \(ZN\). Thus the vertical circles drawn through \(M\), \(M'\) touch the curve at those points. Since at these points
\[\cos\alpha=-\frac{\operatorname{tang}\varphi}{\sqrt{8}}\]
it is plain that the distance of \(M\), \(M'\) from \(ZN\) is smaller the closer \(\varphi\) comes to the limit \(70^{\circ}\,31'\,44''\). For any other negative value of \(\cos\alpha\), smaller in magnitude than that greatest value \(-\frac{\operatorname{tang}\varphi}{\sqrt{8}}\), equation \Go{en-eq-1555-2}{(2)} gives two positive values of \(\operatorname{tang}\eta\), one \(<\sqrt{\frac{1}{2}}\) and the other \(>\sqrt{\frac{1}{2}}\).

Thus after crossing the horizon at point \(O\) at an angle equal to the altitude of the equator, the curve first starts northward. Then, having reached its greatest distance from the prime vertical at point \(M\), it turns toward the zenith, draws near the prime vertical again, and reaches it by touching it at the zenith itself. It then returns by the reverse course through point \(M'\) to point \(W\) on the horizon.

\emph{C}) If
\[\operatorname{tang}\varphi=\sqrt{8}\]
the negative value of \(\cos\alpha\) greatest in magnitude is in this case \(=-1\), and to it corresponds, as above, \NFolio{MB4}{430}\[\operatorname{tang}\eta=\sqrt{\frac{1}{2}}.\]
But if these values are substituted into \Go{en-eq-1556-3}{(3)}, the expression for \(\operatorname{tang}\omega\) becomes indeterminate, since its numerator contains the factor \(1-2\operatorname{tang}\eta^{2}\) and its denominator the factor \(\sin\alpha\). Thus to find the true value of the quantity
\[\frac{1-2\operatorname{tang}\eta^{2}}{\sin\alpha}\]
which we will call \(z\), eliminate \(\operatorname{tang}\eta\) by combining the equations
\[\frac{1-2\operatorname{tang}\eta^{2}}{\sin\alpha}=z,\quad\cos\alpha=\frac{-\operatorname{tang}\eta}{1+2\operatorname{tang}\eta^{2}}\sqrt{8}\]
and after reducing everything and finally dividing by \(\sin\alpha^{2}\) we find
\[z^{2}\cos\alpha^{2}+4z\sin\alpha-4=0\]
From this, for \(\alpha=180^{\circ}\), follows
\[z=\pm2\]
and substituting in \Go{en-eq-1556-3}{(3)} gives
\[\operatorname{tang}\omega=\pm\sqrt{3},\quad\omega=60^{\circ}\text{ and }120^{\circ}.\]

From this it is clear that the points \(M\), \(M'\) of the curve in this case come together in a single point on the vertical circle \(ZN\), again at altitude \(=35^{\circ}\,15'\,52''\). At this point the curve acquires cusps, so that its branches \(ZM\), \(OM\), \(ZM'\), \(WM'\) form six equal angles around the point with one another and with the meridian \(ZN\).

\emph{D}) If the altitude of the pole now increases beyond \(70^{\circ}\,31'\,44''\), \(\eta\) takes two values for \(\alpha=180^{\circ}\).
\[\eta'<35^{\circ}\,15'\,52''<\eta''.\]
Of the values that \(\eta\) takes for any other azimuth, one will be \(>\eta''\) and the other \(<\eta'\). Thus denote the points on the meridian corresponding to these altitudes by \(m\), \(m'\), so that
\[Nm=\eta',\quad Nm'=\eta''\]
In the preceding case the curve could also be viewed as consisting of one part \(OMW\) and another, \(ZMZ\), that closes on itself. With those parts, previously touching at \(M\), now separated, it splits into the parts \(OmW\) and \(Zm'Z\). Further, for \(\alpha=180^{\circ}\), since in this case we do not also have \(\operatorname{tang}\eta^{2}=\frac{1}{2}\), we get
\[\operatorname{tang}\omega=\infty\]
\NFolio{MB4}{431}and so the meridian \(NZ\) cuts the curve at right angles at \(m\), \(m'\). Thus none of the parallels between the points \(m\), \(m'\) has a minimum variation of azimuth.

This agrees with what we said above (\Go{en-7-s4}{§ 4}) about this case, that there is no minimum variation of azimuth on parallels whose declination is \(>\delta'\) and \(<\delta''\). We should therefore have
\[\eta'=\delta'+\varphi-90^{\circ},\quad\eta''=\delta''+\varphi-90^{\circ}\]
and hence
\[\eta'+\delta''=\eta''+\delta'=\delta'+\delta''+\varphi-90^{\circ}=90^{\circ}\]
(see the note to \Go{en-7-s4}{§ 4}), and from this
\[\cot\eta'=\operatorname{tang}\delta''\text{ and }\cot\eta''=\operatorname{tang}\delta'.\]
The equations that hold here show at once that this is indeed the case.
\[\begin{gathered}\operatorname{tang}\delta^{2}-\operatorname{tang}\delta\operatorname{tang}\varphi+2=0,\\ \cot\eta^{2}-\cot\eta\operatorname{tang}\varphi+2=0.\end{gathered}\]
Now the nearer the altitude of the pole comes to \(90^{\circ}\), the nearer point \(m'\) comes to the zenith and point \(m\) to the horizon, until

\emph{E}) at the pole itself the circular part \(Zm'Z\) of the curve contracts to the zenith or pole, and the other part \(OmW\) coincides with the horizon.

\SecKey{7-s9}§ 9. We think enough has been said about finding the position on the sphere of the minimum variation of azimuth. It remains to find the amount of the variation itself, say in one second of time.

Now we saw in general that the variation of azimuth in the element of time \(d\tau\) (\Go{en-7-s2}{§ 2}) is
\[d\alpha=\frac{\cos\delta\cos\pi}{\cos\eta}d\tau.\]
To find the minimum variation and also the maximum, which we will consider here as well, we must substitute in this formula the values of \(\pi\) and \(\eta\) for the positions where these variations occur. First, for the maximum variation, which occurs on the meridian, we have
\[\pi=0,\quad\eta=\delta\pm(90^{\circ}-\varphi)\]
from which \NFolio{MB4}{432}\[\EqKey{en-eq-1568-1}\text{at upper culmination: }\quad d\alpha=\frac{\cos\delta}{\sin(\varphi-\delta)}d\tau\tag{1}\]
\[\text{at lower culmination: }\quad d\alpha=\frac{\cos\delta}{\sin(\varphi+\delta)}d\tau.\tag{2}\]

For the minimum variation, however, since by \Go{en-7-s6}{§ 6}, \Go{en-eq-1552-4}{(4)},
\[\cos\pi=\frac{1}{2}\operatorname{tang}\delta\cot\eta\]
we get
\[d\alpha=\frac{\sin\delta}{2\sin\eta}d\tau=\frac{\sin\delta}{2\operatorname{tang}\frac{1}{2}H}d\tau.\tag{3}\]

Now with the altitude of the pole constant, the function
\[\frac{\sin\delta}{\sin\eta}=\sin\varphi\left(1+\sqrt{1-\frac{\sin\delta^{2}}{\sin\varphi^{2}}}\right)\]
attains its greatest value for \(\delta=0\). In this case
\[\frac{\sin\delta}{\sin\eta}=2\sin\varphi\text{ and }d\alpha=\sin\varphi d\tau.\]
It is worth noting that this variation of azimuth, which occurs at the eastern and western points of the horizon, is the same at the rising and setting of every other star. For on setting \(\eta=0\) we get (\Go{en-7-s2}{§ 2}, \Go{en-eq-1538-IV}{(IV)})
\[\cos\pi=\frac{\sin\varphi}{\cos\delta}\]
and hence the variation of azimuth
\[d\alpha=\cos\delta\cos\pi\sec\eta d\tau=\sin\varphi d\tau\]
is independent of declination.

The least value of \(\frac{\sin\delta}{\sin\eta}\) is seen to be
\[=\sin\varphi\text{ for }\delta=\varphi\text{ and }\eta=90^{\circ}.\]
Thus the least of the minimum variations is
\[d\alpha=\frac{1}{2}\sin\varphi d\tau\]
and it occurs at the zenith, and therefore at the same place as the maximum variation of azimuth on the same parallel. But formula \Go{en-eq-1568-1}{(1)} gives an infinite value for the latter (\(=\infty d\tau\)). The reason for this discrepancy is that in finding \NFolio{MB4}{433}the maximum variation, the zenith must be taken to be a point of the meridian, and so its azimuth must be set \(=0\) or \(=180^{\circ}\). For the minimum variation, on the other hand, we saw (\Go{en-7-s8}{§ 8}) that the zenith is a point of the prime vertical, giving it the azimuth \(=90^{\circ}\) or \(=270^{\circ}\). It follows that the maximum variation here differs from the minimum by a whole quadrant, so the true value of \(\infty d\tau\)
\[=90^{\circ}\pm\frac{1}{2}\sin\varphi d\tau.\]

\SecKey{7-s10}§ 10. Let a table conclude this paper. It gives the maximum and minimum variations of azimuth in one second of time for the altitude of the pole at Leipzig, \(\varphi=51^{\circ}\,19'\,14''\), and for declinations in steps of five degrees. We have divided the table into three parts. The first contains the maximum variations for south or negative declinations, the minima occurring below the horizon. For positive declinations less than the altitude of the pole, the second part contains the maximum and minimum variations along with the angles \(\eta\), \(\tau\), \(\alpha\), \(\pi\) that determine the points of minimum variation on the parallels. The third, finally, gives the maximum variations of azimuth for stars whose declinations exceed the altitude of the pole and for which, as we showed above, there is no minimum variation.

The letters \(S\), \(I\) distinguish the maximum variations at upper culmination from those at lower culmination. Thus from the greatest negative declination that can still be observed at Leipzig up to the equal positive declination, the lower transits have been left out of the table because they occur below the horizon. They can, however, be supplied very easily, since for \(\pm\delta\) the variation at upper transit is equal to the variation for \(\mp\delta\) at lower transit. Thus for a parallel \(10^{\circ}\) from the equator, the maximum variations are \(22''4\), \(16''8\) and the minimum is \(11''6\).

A negative sign has been given to the maximum variations at upper culmination for \(\delta>\varphi\) because the azimuth decreases at those places. For two tangent vertical circles can be drawn to the parallel that passes between the pole and the zenith, and the variation of azimuth will be positive on the lower part of the parallel between these tangents and negative on the upper part. At the points of tangency themselves, therefore, the variation is zero and can be taken as a minimum in absolute value, though not algebraically. For algebraically the minimum variation of these parallels is the greatest negative variation at upper culmination.

\NFolio{MB4}{434}\Head{\HeadMark{7-h1575}{Table for φ = 51° 19′ 14′′}Table for \(\varphi=51^{\circ}\,19'\,14''\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{|r|r|r|r|rr|rr|rr|rr|}\hline  & \multicolumn{2}{c|}{\text{Maximum}} & & & & & & & & & \\ \cline{2-3} \delta & \text{S.} & \text{I.} & & & & & & & & & \\ \hline -35^{\circ} & +12''3 & + & & & & & & & & & \\ 30 & 13\cdot1 & \text{below the horizon} & & & & & & & & & \\ 25 & 14\cdot0 & & & & & & & & & & \\ 20 & 14\cdot9 & & & & & & & & & & \\ 15 & 15\cdot8 & & & & & & & & & & \\ 10 & 16\cdot8 & & & & & & & & & & \\ 5 & 18\cdot0 & & & & & & & & & & \\ 0 & 19\cdot2 & & \text{Min.} & \tau & & \eta & & \alpha & & \pi & \\ \hline +0^{\circ} & +19''2 & \text{below the horizon} & +11''7 & 90^{\circ} & 0' & 0^{\circ} & 0' & 90^{\circ} & 0' & 38^{\circ} & 41' \\ 5 & 20\cdot7 & & 11\cdot7 & 91 & 6 & 3 & 13 & 94 & 0 & 38 & 44 \\ 10 & 22\cdot4 & & 11\cdot6 & 92 & 8 & 6 & 28 & 97 & 56 & 38 & 56 \\ 15 & 24\cdot5 & & 11\cdot4 & 92 & 52 & 9 & 49 & 101 & 46 & 39 & 18 \\ 20 & 27\cdot1 & & 11\cdot1 & 93 & 32 & 13 & 20 & 105 & 26 & 39 & 52 \\ 25 & 30\cdot7 & & 10\cdot8 & 93 & 38 & 17 & 6 & 108 & 51 & 40 & 44 \\ 30 & 35\cdot7 & & 10\cdot4 & 92 & 58 & 21 & 14 & 111 & 53 & 42 & 2 \\ 35 & 43\cdot7 & & 9\cdot8 & 91 & 7 & 25 & 58 & 114 & 22 & 44 & 1 \\ 40 & 58\cdot5 & +11''5 & 9\cdot2 & 87 & 11 & 31 & 41 & 115 & 57 & 47 & 11 \\ 45 & 96\cdot4 & 10\cdot7 & 8\cdot3 & 79 & 1 & 39 & 30 & 115 & 53 & 52 & 40 \\ 50 & 418\cdot4 & 9\cdot8 & 7\cdot0 & 55 & 58 & 55 & 22 & 110 & 23 & 65 & 42 \\ \varphi & & 9\cdot6 & 5\cdot8 & 0 & 0 & 90 & 0 & 90 & 0 & 90 & 0 \\ \hline +55^{\circ} & -134''1 & +9''0 & & & & & & & & & \\ 60 & 49\cdot7 & 8\cdot1 & & & & & & & & & \\ 65 & 26\cdot8 & 7\cdot1 & & & & & & & & & \\ 70 & 16\cdot0 & 6\cdot0 & & & & & & & & & \\ 75 & 9\cdot7 & 4\cdot8 & & & & & & & & & \\ 80 & 5\cdot4 & 3\cdot5 & & & & & & & & & \\ 85 & 2\cdot4 & 1\cdot9 & & & & & & & & & \\ 90 & 0\cdot0 & 0\cdot0 & & & & & & & & & \\ \hline\end{array}\]\par\endgroup

\selectlanguage{english}\frenchspacing
\UnitStart{8}{No. 8}{8. Author’s Notice of the Preceding Paper by A. F. Möbius on the Smallest Changes in Azimuth (1817)}
\Source{\emph{Zeitschrift für Astronomie von Lindenau und Bohnenberger}~3 (1817). \emph{Gesammelte Werke}~IV (1887), pp.~435--440}
\PaperTitle{\NFolio{MB4}{435}Author's Notice of the Preceding Paper by A. F. Möbius on the Smallest Changes in Azimuth}
\Center{in the third volume of the \emph{Zeitschrift für Astronomie und verwandte Wissenschaften}, edited by B. von \Sp{Lindenau} and J. G. F. \Sp{Bohnenberger}, Tübingen 1817. (Issue 1, pp. 82--87.)}
What led me to take up the subject treated in the little work \emph{De minima variatione Azimuthi commentatio}, \emph{Lipsiae} 1816, were some particulars given by Messrs. \Sp{Delambre} and \Sp{Biot} that were not quite correct. In explaining the method of determining the azimuth of a terrestrial object by observations of its distance from a celestial body, they assume that the body's azimuth changes most slowly, as is most advantageous for this purpose, when it passes through the hour circle of \(90^{\circ}\)\Fn{\Sp{Delambre}, \emph{Base du système métrique}, pp. 151--156; \Sp{Biot}, \emph{Astronomie physique}, vol. I, p. 318.}. I therefore took my investigations on this subject as material for the little occasional paper mentioned above. In it I showed that those claims about the position of the smallest changes in azimuth were unfounded, then gave formulas to determine exactly that position and the slowest change in azimuth occurring there, and finally added a table of these determinations for the altitude of the pole at Leipzig.

Encouraged by the highly esteemed gentlemen who edit this journal, to whom I had the honor of submitting the paper last year, I give here a brief account of its results and how they are derived in more detail.

Clearly, the smallest change in azimuth for a given altitude of the pole and declination is found by taking the altitude of the pole, the declination and the first differential of the hour angle to be constant, and setting the second differential of the azimuth to zero. This second differential was already worked out in a similar way in the excellent paper of the tax councilor Mr. \NFolio{MB4}{436}\Sp{Soldner}, \emph{Neue Methode beobachtete Azimuthe zu reduciren}, which I did not yet know when I wrote my paper. The only difference is that I also made use of the parallactic angle to shorten the calculation. For let \(\varphi\) denote the altitude of the pole and \(\delta\), \(\eta\), \(\tau\), \(\alpha\), \(\pi\) the star's declination, altitude, hour angle, azimuth (reckoned from the south point) and parallactic angle. Then
\[\operatorname{tang}\delta\cos\varphi+\cot\alpha\sin\tau=\sin\varphi\cos\tau.\]

Differentiating this formula with respect to \(\tau\) and \(\alpha\) gives
\[d\alpha=\frac{\sin\alpha}{\sin\tau}(\sin\varphi\sin\alpha\sin\tau+\cos\alpha\cos\tau)d\tau\]
and if we set
\[\frac{\sin\alpha}{\sin\tau}=\frac{\cos\delta}{\cos\eta}\]
in it and substitute for
\[\sin\varphi\sin\alpha\sin\tau+\cos\alpha\cos\tau\]
the equal quantity
\[\cos\pi=\frac{\sin\varphi-\sin\eta\sin\delta}{\cos\eta\cos\delta}\]
we get
\[d\alpha=\frac{\sin\varphi-\sin\delta\sin\eta}{\cos\eta^{2}}d\tau.\]

A second differentiation gives
\[d^{2}\alpha=-\frac{\sin\delta\sin\eta^{2}-2\sin\varphi\sin\eta+\sin\delta}{\cos\eta^{4}}\cos\eta d\eta d\tau\]
and so, on substituting for \(\cos\eta d\eta\) its value derived by differentiating the formula
\[\sin\eta=\cos\tau\cos\varphi\cos\delta+\sin\varphi\sin\delta,\]
namely
\[\cos\eta d\eta=-\sin\tau\cos\varphi\cos\delta d\tau,\]
we have
\[\frac{d^{2}\alpha}{d\tau^{2}}=\frac{\sin\delta\sin\eta^{2}-2\sin\varphi\sin\eta+\sin\delta}{\cos\eta^{4}}\sin\tau\cos\varphi\cos\delta.\]

Now setting this second derivative to zero gives either \(\sin\tau=0\), placing the star on the meridian, where, as is well known, the change in azimuth is a maximum, or
\[\sin\delta\sin\eta^{2}-2\sin\varphi\sin\eta+\sin\delta=0\tag{\(\Sun\)}\]
a formula for determining the position of the slowest change, which was taken as the basis for the rest of the investigation.

\NFolio{MB4}{437}First, after a few easy transformations, this gives us for calculating the altitude
\[\operatorname{tang}(45^{\circ}-\frac{1}{2}\eta)=\sqrt[4]{\operatorname{tang}\frac{1}{2}(\varphi-\delta)\cot\frac{1}{2}(\varphi+\delta)}\tag{1}\]
or, more briefly still, if we introduce the star's altitude in the prime vertical, equal to \(H\), with \(\sin H=\frac{\sin\delta}{\sin\varphi}\),
\[\sin\eta=\operatorname{tang}\frac{1}{2}H\tag{2}\]
or
\[\EqKey{en-eq-1584-3}\operatorname{tang}(45^{\circ}-\frac{1}{2}\eta)=\sqrt{\operatorname{tang}(45^{\circ}-\frac{1}{2}H)}.\tag{3}\]

To calculate the angles of the parallactic triangle easily, without going on to introduce the auxiliary angles of this triangle when the star is in the prime vertical, as I did there, give equation (\(\Sun\)) the following forms:
\[\EqKey{en-eq-1585-A}\sin\eta(\sin\varphi-\sin\eta\sin\delta)+\sin\varphi\sin\eta-\sin\delta=0\tag{A}\]
\[\EqKey{en-eq-1585-B}\sin\delta\cos\eta^{2}+2(\sin\varphi\sin\eta-\sin\delta)=0.\tag{B}\]
Substituting for
\[\sin\varphi-\sin\eta\sin\delta\text{ and }\sin\varphi\sin\eta-\sin\delta\]
the known values
\[\cos\pi\cos\eta\cos\delta\text{ and }\cos\alpha\cos\varphi\cos\eta\]
we get from \Go{en-eq-1585-A}{(A)} and \Go{en-eq-1585-B}{(B)}, respectively,
\[\EqKey{en-eq-1585-4}\sin\eta\cos\pi\cos\delta+\cos\alpha\cos\varphi=0\tag{4}\]
\[\EqKey{en-eq-1585-5}\sin\delta\cos\eta+2\cos\alpha\cos\varphi=0\tag{5}\]
and hence, dividing \Go{en-eq-1585-5}{(5)} by \Go{en-eq-1585-4}{(4)},
\[\EqKey{en-eq-1585-6}\operatorname{tang}\delta=2\cos\pi\operatorname{tang}\eta\tag{6}\]
and, by putting
\[\frac{\cos\delta}{\cos\varphi}=\frac{\sin\alpha}{\sin\pi}\text{ and }\frac{\cos\eta}{\cos\varphi}=\frac{\sin\tau}{\sin\pi}\]
in \Go{en-eq-1585-4}{(4)} and \Go{en-eq-1585-5}{(5)}, respectively,
\[\sin\eta\operatorname{tang}\alpha+\operatorname{tang}\pi=0\tag{7}\]
\[\sin\delta\sin\tau+2\cos\alpha\sin\pi=0.\tag{8}\]

As for the relations that must hold between \(\varphi\) and \(\delta\) for the quantities \(\eta\), \(\tau\), \(\alpha\), \(\pi\) calculated from them by the formulas given to have real values, it is clear first \NFolio{MB4}{438}from (\(\Sun\)) that for \(\eta\) to be real it is required only that \(\sin\varphi^{2}>\sin\delta^{2}\), or that the altitude of the pole be greater in absolute value than the declination. Second, as to the condition for the angles \(\tau\), \(\alpha\), \(\pi\) of the parallactic triangle to be real, it suffices to work it out for only one angle, say \(\alpha\), since it must necessarily be the same for the other two.

To this end, substitute in the well-known equation
\[\cos\alpha=\frac{\sin\varphi\sin\eta-\sin\delta}{\cos\varphi\cos\eta}\]
the value of \(\sin\delta\) from formula (\(\Sun\)), which gives
\[\cos\alpha=-\frac{\operatorname{tang}\varphi}{\cot\eta+2\operatorname{tang}\eta}.\]

Thus \(\operatorname{tang}\varphi\) must lie between the two equal and opposite limits \(\pm(\cot\eta+2\operatorname{tang}\eta)\). When \(\operatorname{tang}\varphi\) reaches them, \(\cos\alpha=\pm1\), and hence \(\cos\pi=\pm1\), so that by formula \Go{en-eq-1585-6}{(6)}
\[\cot\eta=\pm2\cot\delta.\]
On making this substitution, we find that the limits become
\[\pm(\operatorname{tang}\delta+2\cot\delta)\]
so that \(\operatorname{tang}\varphi\) must be smaller in absolute value than \((\operatorname{tang}\delta+2\cot\delta)\) if the angles of the triangle are to take real values.

From this we see that for
\[\operatorname{tang}\varphi<\sqrt{8}\text{ or }\varphi<70^{\circ}\,31'\,44''\]
the condition is always met. At altitudes of the pole exceeding the stated limit, however, according as the declinations taken in absolute value lie outside or between the roots of the equation
\[\operatorname{tang}\delta^{2}-\operatorname{tang}\delta\operatorname{tang}\varphi+2=0\text{\FnM{en41}}\]\FnT{en41}{If \(\operatorname{tang}\delta'\) and \(\operatorname{tang}\delta''\) are the roots of this equation, we find \(\delta'+\delta''=180^{\circ}-\varphi\). If we further denote the altitudes belonging to these declinations by \(\eta'\), \(\eta''\), then in this case, where
\[\alpha=180^{\circ},\quad\eta'=\delta'+\varphi-90^{\circ},\quad\eta''=\delta''+\varphi-90^{\circ}\]
we also have
\[\eta'+\delta''=\eta''+\delta'=\delta'+\delta''+\varphi-90^{\circ}=90^{\circ}\]
and hence
\[\cot\eta'=\operatorname{tang}\delta'',\quad\cot\eta''=\operatorname{tang}\delta'\]
which likewise shows the identity of the two conditions
\[\operatorname{tang}\varphi<\cot\eta+2\operatorname{tang}\eta\text{ and }\operatorname{tang}\varphi<\operatorname{tang}\delta+2\cot\delta.\]
}, \NFolio{MB4}{439}there is or is not a slowest change in azimuth.

Finally, as for the value of the slowest change itself, its general expression is
\[d\alpha=\cos\delta\cos\pi\sec\eta d\tau.\]
If for \(\cos\pi\) we substitute its value from \Go{en-eq-1585-6}{(6)},
\[\cos\pi=\frac{1}{2}\operatorname{tang}\delta\cot\eta\]
we get
\[d\alpha=\frac{\sin\delta}{2\sin\eta}d\tau\]
and if for \(\sin\eta\) we substitute the value taken from equation (\(\Sun\)), we find
\[d\alpha=\frac{1}{2}\sin\varphi\left\{1+\sqrt{1-\frac{\sin\delta^{2}}{\sin\varphi^{2}}}\right\}d\tau.\]

The greatest value of this \(d\alpha\) is therefore \(\sin\varphi d\tau\) for \(\delta=0\), and the smallest is \(\frac{1}{2}\sin\varphi d\tau\) for \(\delta=\varphi\).

Now that we have set out in full what is needed to determine the smallest change in azimuth, we can judge the degree of error in placing it on the hour circle of \(90^{\circ}\), as \Sp{Delambre} and \Sp{Biot} did in the places cited. The foregoing does indeed show that for \(\delta=0\), and when \(\cos\delta=\cot\varphi\) (thus, at the Leipzig altitude of the pole \(\varphi=51^{\circ}\,19'\), for \(\delta=36^{\circ}\,49'\)), the slowest change is on the hour circle of \(90^{\circ}\) itself, and that for intermediate declinations the position in our part of the world lies only a few degrees north of this hour circle\Fn{For a given altitude of the pole, the declination for the position farthest to the north is found by solving the equation
\[\operatorname{tang}\delta^{6}+3\operatorname{tang}\delta^{2}\operatorname{tang}\varphi^{2}+\operatorname{tang}\varphi^{2}-\operatorname{tang}\varphi^{4}=0\]
and then the hour angle itself from the formula
\[\cos\tau=-\frac{\operatorname{tang}\delta^{3}}{\operatorname{tang}\varphi}.\]
For \(\varphi=51^{\circ}\,19'\) we have \(\delta=23^{\circ}\,19'\) and \(\tau=93^{\circ}\,40'\).}. For declinations exceeding the latter value, however, the hour angle of that position steadily diminishes and finally vanishes when the declination equals the altitude of the pole itself. And in countries near the equator or the poles, the position is by no means so close to the hour angle \NFolio{MB4}{440}of \(90^{\circ}\), even for declinations that are not too large.

I must also mention that, contrary to what I had supposed, I learned only recently that \Sp{de Moivre} had already investigated the position of the slowest change in azimuth in his \emph{Miscellan. analyt.}, book VII, ch. 2, prob. 3. He uses a stereographic projection, and his result is formula \Go{en-eq-1584-3}{(3)} above.

\selectlanguage{english}\frenchspacing
\UnitStart{9}{No. 9}{9. Observations at the Royal University Observatory in Leipzig (1823)}
\Source{Leipzig, 1823. \emph{Gesammelte Werke}~IV (1887), pp.~441--476}
\PaperTitle{\NFolio{MB4}{441}Observations at the Royal University Observatory in Leipzig}
\Center{Preceded by a Description of the Present Arrangement of the Observatory}
\Center{and with an Appendix on Geometrical Subjects}
\Center{by}
\Center{August Ferdinand Möbius}
\Center{Extraordinary Professor of Astronomy and Observer.}
\Center{With a Copperplate.}
\Center{Leipzig}
\Center{Published by Carl Cnobloch}
\Center{1823.}
\NFolio{MB4}{442}\Center{The geometrical appendix is printed in the first volume of the \Sp{Gesammelten Werke}, pp. 389--398.}
\NFolio{MB4}{443}One of the many splendid monuments our exalted King has raised to his wise care and generosity toward the sciences is the Leipzig University Observatory. It was built between 1787 and 1790 on the tower of \Sp{Pleissenburg} Castle, at the southwestern end of the city\Fn{As early as 1711 the faculty of philosophy had proposed building an \emph{Observatorium mathematicum}\Qm{30}. But as no suitable site for it could be found, the project was delayed. \NPar We owe the first idea of putting an observatory on the Pleissenburg tower to the celebrated astronomer Abbé \Sp{Hell}. On his way through Leipzig in 1769 he climbed the tower and declared that he had never seen a more suitable place for building an observatory. \NPar For more on this, see \Sp{Schulze}, \emph{Abriss einer Geschichte der Leipziger Universität}\Qm{31}. Leipzig 1802, p. 106. \Sp{Dolz}, \emph{Versuch einer Geschichte Leipzigs}\Qm{32}. Leipzig 1818, p. 433.}\Qt{30}{``a mathematical observatory''}\Qt{31}{``Outline of a History of Leipzig University''}\Qt{32}{``Attempt at a History of Leipzig''}. The tower rises \(63\frac{1}{2}\) Leipzig ells above the castle courtyard, excluding the observatory building. Before it reaches even half this height, it rises above the adjoining buildings as a perfect cylinder, 30 ells in diameter, with walls \(4\frac{1}{2}\) ells thick.

On this tower the observatory itself was built as a round hall 23 ells 14 inches in diameter and 11 ells 17 inches high, with eight exits facing the four cardinal and four principal intercardinal points. These open onto a gallery 3 ells 8 inches wide with an iron railing. Six small rooms were fitted out around the hall, two each to the south, east and west. The last four were to house the larger astronomical instruments, namely a northern and a southern mural quadrant, a zenith sector and a transit telescope. The hall was roofed with a dome, and on top of it was set a smaller hall, likewise cylindrical, meant more for enjoying the view than for astronomical observations. Its platform, the highest readily \NFolio{MB4}{444}accessible point in Leipzig, stands 94 ells above the level of the castle courtyard.

The design for this building was drawn up by Professors \Sp{Borz} and \Sp{Hindenburg}, and the director of works \Sp{Dauthe} oversaw its construction.

At the beginning of 1794 the observatory was handed over to the University. Professor \Sp{Rüdiger} was appointed observer, two students were appointed assistants, one of whom, Mr. \Sp{Wechsler}, still carries out the duties of this post with zeal, and an attendant was appointed\Fn{A fuller account of the whole arrangement can be found in \Sp{Hindenburg}'s \emph{Archiv der reinen und angewandten Mathem.}, vol. 1, p. 119 ff.}.

The new observatory's next requirement was good instruments. The meridian instruments mentioned were not purchased, probably in part because, over the next few years, the advantages of full circles over quadrants and other sectors were increasingly recognized. Instead, a 17-inch circle by \Sp{Troughton} was procured and, after that, a reflecting sextant by the same maker, a pendulum clock by \Sp{Vulliamy}, achromatic telescopes by \Sp{Cary} and \Sp{Berge}, a comet finder by \Sp{Ramsden}, and other instruments. The observatory was also enriched by several instruments from the Mathematical Salon in Dresden, chiefly telescopes.

The year 1803 was an exceptionally fortunate time for the Leipzig observatory. Privy Councilor Count \Sp{Hanns Moritz von Brühl}, then serving as Saxon envoy in London, most generously made it a gift, in his own lifetime, of a large part of his excellent collection of astronomical instruments and books from two observatories he owned in England\Fn{Cf. \emph{Monatl. Corresp.}, vol. VII, p. 167, and vol. VIII, p. 270.}. The finest of these instruments are a four-foot transit telescope by \Sp{Ramsden} and a two-foot circle by \Sp{Troughton}, and all that remained to complete the arrangement of our observatory was to give these instruments a solid mounting.

But the years of war that proved so fateful for Leipzig in particular followed soon afterward, and the unhappy circumstances they brought hampered things here as well. As a result, the excellent instruments had to remain unused for a long time. Neither the late \Sp{Rüdiger} (who died in 1809) nor my distinguished predecessor (1811--1816) and esteemed friend, the \NFolio{MB4}{445}present Professor of Mathematics \Sp{Mollweide}, had the pleasure of seeing the observatory put into the desired condition.

Only in 1817 could active steps be taken toward the construction needed to mount the instruments. I had been appointed professor and observer the year before, and by a rescript of January 22, 1817, I was instructed to submit proposals ``as to how the observatory might now be brought into fuller operation and rendered more useful for its purpose.'' In this I had the benefit of the experience and observations I had gained on an astronomical journey undertaken in 1816 at the King's behest and expense. This had also given me the rare good fortune of meeting most of Germany's distinguished mathematicians and astronomers in person, and I am glad to have this opportunity to express my gratitude to them publicly for the many things they taught me and for their practical suggestions.

As mentioned already, providing permanent mountings for \Sp{Ramsden}'s transit telescope and \Sp{Troughton}'s circle was the main consideration in preparing the proposals. The two piers for the former and the column for the latter had to be set into the tower wall itself without any connection to the floor of the hall. To allow the meridian slits to run without interruption, the supports had to stand on either the east or the west side of the wall. It had therefore already been proposed to mount the transit telescope on the east side and the circle on the west, because the tower wall is not broad enough to mount the two instruments side by side, as is usual elsewhere. But separating the two meridian instruments by the full diameter of the tower was bound to bring disadvantages of several kinds. I therefore thought it more advisable to mount both instruments on one side, choosing the east side because of the frequent storms from the west, with one diagonally behind the other so that each had its own meridian slit.

I communicated my ideas about this and various other alterations to the observatory building that seemed necessary to me to several astronomers. Among the instructive replies they sent me so readily, I particularly welcomed the suggestion of the tax councilor Mr. \Sp{Soldner}, director of the observatory at Bogenhausen near Munich, that the two main instruments in question should be mounted directly behind \NFolio{MB4}{446}one another instead of diagonally. Experience has fully borne out the excellence of this suggestion. For the drawback I feared before \Sp{Soldner}'s reassurance, that in observations near the horizon one instrument would often get in the way of the other, occurs only rarely and is far outweighed by the advantage of the two instruments now sharing a meridian slit. Director \Sp{Soldner} was kind enough to accompany the detailed account of his proposal with several practical remarks. For this I will always consider myself gratefully indebted to him, as to the other gentlemen astronomers who supported me with their valuable advice.

My plan, improved by Director \Sp{Soldner}'s suggestion, was approved and was carried out in the following years, 1818 to 1821, under the supervision of Messrs. \Sp{Barth}, chief state architect, and \Sp{Königsdörfer}, state building overseer. At the same time the entire observatory underwent substantial repairs because of damage suffered from the weather in quite a few places.

\Figs{\OneFig{MB4_446.unnumbered}{}}
To give a clear picture of the room fitted out for meridian observations, I have included its ground plan. In it \(A\) and \(B\) are the parts of the eastern wall of the building that formerly approached one another as far as \(a\) and \(b\) \NFolio{MB4}{447}and there formed the eastern exit to the gallery. \(C\) and \(D\) were two rooms, with their entrances at \(c\) and \(d\). The former, \(C\), was meant for a northern mural quadrant, and \(D\) for a transit telescope, to be used, of course, only in the southern half of the meridian. These two rooms were made into one by removing the walls at \(c\) and \(d\). The resulting room was given an entrance at \(E\) and extended across the gallery to the iron railing at \(G\) by adding the walls \(F\), \(G\), \(H\). To make the position of the instruments less liable to be disturbed by people walking back and forth, a plank floor was laid 8 inches above the stone floor of the tower wall. The height of the front part \(CD\) of the room above this plank floor is \(6\frac{3}{4}\) ells. The 13-ell-high main eastern wall of the building, which was opened up from \(A\) to \(B\), was joined again at a height of \(3\frac{5}{8}\) ells by a depressed arch. The new addition is \(6\frac{1}{6}\) ells high in the middle and flattens somewhat to the sides. At \(n\) and \(s\) the meridian slit rises \(2\frac{1}{2}\) ells above the plank floor and continues without interruption through the ceiling. Two vertical shutters and two roof shutters serve to close it. The latter can be wound up and down by means of two cranks at \(k\) and \(l\), acting through a lever mechanism above the ceiling. At \(G\) is a three-part window, which is usually covered with waxed cloth. The room can also be lit through the two windows \(K\) and \(L\) opening onto the hall, which can be closed with shutters.

At \(P\) and \(Q\) stand the piers for the transit telescope, and at \(R\) the column for the circle. The former are two truncated pyramids with square bases. The sides of the lower faces are 19 inches, and those of the upper faces 12 inches. The pyramids are \(4\frac{1}{2}\) ells high, of which 3 ells rise above the plank floor and hence \(1\frac{1}{6}\) ells are set into the tower wall. The cylinder is \(1\frac{1}{2}\) ells in diameter, its full height is \(2\frac{1}{2}\) ells, and its upper face stands 1 ell 14 inches above the floor. All three columns are made of sound, solid sandstone from Mannsdorf (not far from Zeitz), and were sunk with every possible care into the tower wall, which extends from the circle through \(G\) as far as the circle \(CD\). The clock stands in the recess \(B\), and its back was fastened as firmly as possible to the building wall with screws.

I had one more alteration made on the south side of the observatory. There, to the right and left of the main exit \NFolio{MB4}{448}to the gallery, were two rooms in the same position and of the same size as \(C\) and \(D\) mentioned before. The room on the right was joined with the intervening space to form a larger room. Observations of the southern sky that require no permanently mounted instruments can be made in it, such as observations of eclipses, occultations of stars, and so on. The room on the left, which has a small draft stove, was kept as a study for the astronomer during longer stays in the tower.

\ShortRule
I now come to the instruments themselves. I will describe first those installed in the eastern room, as they are the finest.

\Sp{Ramsden's Transit Telescope}. (B.)\Fn{This instrument and the following ones marked (B.) are part of Count \Sp{Brühl}'s gift.}. Its objective is 3 inches in diameter and has a focal length of \(45\cdot3\) inches. In the objective cap is a smaller opening, which can also be closed, \(\frac{6}{8}\) inch in diameter. I use it at night with stars of the first to third magnitude. It cuts out their excessively bright and incompletely concentrated light, allowing the wire crossings to be observed more precisely. The reticle at the focus of the objective consists of one horizontal and three vertical silver wires. Their intervals, in round numbers, amount to \(39''\) of time for stars on the equator. I found myself obliged several times to have new wires fitted.

Of the two eyepieces belonging to the telescope, one magnifies 40 times and the other 73 times\Fn{I found these magnifications, as well as those to be given later, by a method like the one that \Sp{Littrow}, in the first part of his \emph{Astronomie}, p. 356, credits to Mr. \Sp{Hebel}, a young mathematician in Vienna. Since not all readers of these pages are likely to have this textbook at hand, and since the method is worth recommending for its simplicity and accuracy, a brief account of it may be welcome to some. \NPar Point the telescope at a distant object on the horizon. Immediately in front of the eyepiece place a piece of unsilvered mirror glass vertically and at an angle of about \(45^{\circ}\) to the axis of the telescope. With your eye placed close between the eyepiece and the glass, you must see the image of the object that falls on the glass through the telescope and is reflected by it at the very same magnified angle as you would see it directly through the telescope. It is now easy to determine the size of this angle. Looking through the glass, mark the endpoints of the projection of the image on a vertical board placed some distance behind it and parallel to the telescope. Half the distance between these points on the board divided by the distance from the board to the eyepiece gives the tangent of half the required angle. This tangent divided by the tangent of half the angle at which the object appears to the naked eye gives the magnification. As \Sp{Littrow} also notes, the best thing to take as the object is the diameter of the apparent field of the telescope itself.}. But I use only the \NFolio{MB4}{449}lower magnification, because with the higher one the two outer wires appear colored and seem to curve away from the middle wire toward their ends. Moreover, during the day the stars appear nowhere near as clearly as with the lower magnification, and often do not appear at all. At the lower magnification the field of view is one degree in diameter. The optical power of the telescope is so great that I can see Polaris fairly well even at noon. On November 28 of last winter I was still able to observe \(\beta\) Aquilae, a star of the third to fourth magnitude, at its culmination, that is, at 3:19 p.m. Cf. \emph{Königsberger Beobachtungen}, first part, p. III.

The horizontal axis of the telescope is 34 inches long, and its pivots are \(0\cdot8\) inch thick. Both the pivots and the bearing cups are of gunmetal. To reduce friction as much as possible, the axis is lifted by two counterweights made by Inspector \Sp{Blochmann}. In spite of this the cups are already somewhat worn, which was not the case at the start of my observations, and it may soon be necessary to have them lined with stones.

The graduated semicircle is mounted on the western pier. On it one can read polar distances to within \(1'\) with the aid of the vernier. A lamp illuminates the wires through the eastern pier and the eastern part of the axis.

To check that the axis is horizontal, we hang a spirit level from it, in which one division of the scale is \(0\cdot054\) inch long. To find the angle corresponding to such a division, I observed Polaris several times, after first shifting the axis on each occasion, and found the values
\[0''38,\quad0''36,\quad0''40,\quad0''41,\quad0''39,\quad0''39\]
with a mean of \(0''39\) of time, or \(5''8\) of arc.

The first part of the \emph{Königsberger Beobachtungen} shows how to use the level to check whether the diameters of the pivots are equal. I have applied this method here \NFolio{MB4}{450}as well, but found virtually no difference between them.

\Sp{Trougthon's Astronomical Circle} (B.), by far the most beautiful and most finished instrument in our observatory\Fn{Some information on this circle can be found in \Sp{Hindenburg}'s \emph{Archiv der reinen und angewandten Mathematik}, issue III, 1795: \emph{Ueber die Untersuchung astronomischer Kreise; vom Herrn Grafen \Sp{von Brühl} \(\ldots\) Aus dem Englischen übersetzt, und mit einem Anhange und Anmerkungen begleitet, vom Herrn Obristwachtmeister \Sp{von Zach}.}}.

Its stand is a solid horizontal ring 6 inches in diameter, from which three very stout double spokes extend. Three screws pass through their ends, 15 inches from the center of the ring, and serve as the feet of the instrument.

On this stand, firmly attached to it, rests a horizontal disk 20 inches in diameter, with an opening matching the ring. The upright edge of the disk carries a limb graduated in steps of 10 minutes, the azimuth circle.

Inside the limb a disk turns about a vertical axis and carries two opposite verniers, by which the limb is divided in steps of 10 seconds. The vertical axis is an inverted cone 15 inches long, attached to the underside of the disk. It turns in the ring just mentioned and in a conical sleeve fastened below the ring.

Four columns, 20 inches high, stand on this movable disk. If we suppose, now and for the rest of the description, that the disk is set so that the graduated face of the vertical circle looks east, then the feet of the columns lie along the east--west diameter of the disk.

On the two outer columns are the pivot bearings for the vertical circle, each consisting of two planes meeting at right angles. A tube is also attached to the western column, in which a 25-inch plumb line with a lead bob hangs. It plays in a vessel to be filled with spirit of wine, and its position is observed with two microscopes at right angles to one another. On this column is also mounted the stand for the lamp that illuminates the field of view through the axis.

Two rollers project from the upper ends of the two inner columns. Springs press them upward, and the rollers, by \NFolio{MB4}{451}supporting the horizontal axis of the circle, lessen the pressure of the pivots on the bearings.

The main part of the whole instrument, the vertical circle, consists of two rings \(3\frac{1}{4}\) inches apart. Each is connected to the horizontal axis by six spokes worked from the faces of the rings themselves. The circles are joined to each other by 34 small rods set between the rings and their spokes. The axis is cylindrical between the rings and tapers conically toward both ends. It is 16 inches long, and its pivots are \(\frac{3}{4}\) inch thick. The telescope passes through the axis between the rings and is attached to both as firmly as possible. It has a focal length of 33 inches and an aperture of \(2\cdot2\) inches. It has three eyepieces, giving magnifications of 100, 57 and 43 times. The last eyepiece is prismatic. At the focus of the objective is a reticle of three vertical wires and as many horizontal ones. Despite the small objective, I have been able to find Polaris with this telescope at any hour of the day. Its images are sharper than those of the transit telescope.

The graduations of the vertical circle, which in the position assumed above are carried on the eastern ring, run from \(90^{\circ}\) to \(90^{\circ}\) in an unchanging sense from right to left, so that any two opposite points of the circle belong to the same degree between 0 and 90. Each degree is divided in steps of 10 minutes.

On the inner eastern column, near the lowest point of the circle, is an index connected to the mechanism for clamping and moving the circle gently. If the line of collimation of the telescope is horizontal, the index points to \(0^{\circ}\) or \(90^{\circ}\). In general, as follows from the graduations just described, it directly gives the zenith distance or altitude to within 10 minutes, depending on whether the graduated face of the circle is to the observer's right or left.

To read the individual minutes and seconds as well, there is a second circle inside that scale, formed by very fine dots \(5'\) apart. On the inner eastern column there also rests a fitting with two horizontal arms, which carry two micrometer microscopes at their ends and, for greater rigidity, are further supported by rods extending diagonally from the column. Through these microscopes one sees none of the numbers or strokes of the first scale mentioned, only the fine dots, which here appear to be about \(\frac{3}{8}\) inch \NFolio{MB4}{452}apart. At the focus of each microscope there is a fixed horizontal wire. It must be adjusted so that it covers a graduation dot when the index falls on a graduation line or exactly midway between two lines. If, as generally happens, the index points elsewhere and the wire therefore covers no dot, the distance from the fixed wire to the dot that appears nearest above it in the right microscope and nearest below it in the left is measured by a second, movable wire. The latter is brought into coincidence with the dot by means of a screw. A toothed strip at the side of each microscope then gives, by the number of its teeth falling between the two wires, the minutes to be added to what the index shows on the limb. An index at the head of each screw gives the seconds on a disk that turns with the screw and is divided into 60 equal parts. The screw threads are perfectly uniform, and the screws themselves are free of all backlash thanks to \Sp{Ramsden}'s arrangement of a spring and chain.\Fn{The first detailed description of the micrometer microscope, an invention of \Sp{Ramsden}'s, was given by General \Sp{Roy} in vol. 80 of the Philosophical Transactions: \emph{An Account of the Trigonometrical Operation, whereby the Distance between the Meridians of the Royal Observatories of \Sp{Greenwich} and \Sp{Paris} has been determined. By Major-General \Sp{William Roy}}, \(\ldots\) The instrument built by \Sp{Ramsden} to measure angles in this triangulation had micrometers of this kind. Cf. \Sp{Vince}, \emph{Treatise on practical Astronomy}, p. 170. As Count \Sp{Brühl} attests in the paper mentioned above, \Sp{Troughton} followed \Sp{Roy}'s description in making the micrometer microscopes. In all other parts of the circle he borrowed nothing from other makers.}

The maker's name alone is a guarantee that the circle has no gross errors of graduation. I have yet to make a general investigation of this. But it is clear that the circle is not quite free of errors of graduation, since repeated measurements with the movable wire have taught me that the intervals between dots (\(5'\)) are not all exactly equal. Differences of up to 4 seconds showed up in these measurements.

Nor are all the dots the same size. Their diameters range between 34 and 12 seconds. In my hands the probable error in placing the wire over a graduation dot is over half a second. I found \NFolio{MB4}{453}it by fixing the limb, bringing the wire over the same dot several times, and comparing the different readings. This error would be smaller still, I think, if there were lines instead of dots, as on other circles. If the wire is inclined at a very small angle to the lines, it can surely be set more precisely and with less strain on the eye so that the graduation line always crosses it at the same place.

As is well known, the movable wire and the microscope objective between it and the limb must be so positioned relative to each other that the image of the limb falls in the plane drawn through the wire parallel to the limb, and that five turns of the screw correspond to the interval between two successive dots on the limb. Because the intervals are not everywhere exactly equal, as already noted, the latter condition cannot be met exactly for every interval. The only expedient I could find was to make this adjustment as nearly as I could, bring the movable wire over \Sp{both} dots nearest the fixed one in most observations, and distribute the excess or shortfall of the interval so measured from five minutes in proportion to the two distances from the fixed wire.

I found the eccentricity of the circle to be \(4''\). But it is unnecessary to know it when calculating the observations, since it cancels of itself when the readings from the two micrometers are combined. The same holds for the collimation error, since I usually observe each star twice, once before its culmination in one position of the circle, and once after its culmination in the opposite position.

The instrument also has two levels. One serves mainly to adjust the axis of the vertical circle. For this purpose it is placed with its two feet, cut out at right angles, on the ends of the pivots. It is also arranged so that it can be placed on the horizontal disk to adjust the position of the vertical axis. The other level hangs from the two micrometer supports and is of excellent quality. There are 70 divisions of its scale to an inch, and one division corresponds to \(1\cdot18\) seconds. It saves me the trouble of setting the vertical axis exactly before each series of observations. Its readings in the opposite positions \NFolio{MB4}{454}of the circle, when compared, give the deviation of the axis from the vertical, and this is then used to correct the observed zenith distances.

\Sp{Vulliamy's Pendulum Clock}. It has a \Sp{Graham} deadbeat escapement. The pallet faces and pivot holes of the anchor, and the pivot holes of the escape wheel as well, are fitted with chalcedony. The pendulum is of the gridiron form and consists of three steel rods and two zinc rods. This clock formerly showed mean time. Since its present installation it has been regulated to sidereal time. It runs for five weeks after winding, and I have every reason to be satisfied with its rate, since the variations in the daily rate amount to one or two tenths of a second and only rarely more.

The three instruments described so far, the finest and most important in our observatory, were installed at the end of 1820. The circle and transit telescope were installed by Mr. \Sp{Blochmann}, inspector of the Mathematical Salon in Dresden, and the clock by Mr. \Sp{Zademach}, clockmaker to the local town council. As already noted, the counterweights for the transit telescope and their fittings are \Sp{Blochmann}'s work. He has also made a very fine micrometer with a movable wire for the telescope on the circle. The circumference of the screw is divided into 100 parts, and one turn corresponds to \(42''3\). Here the backlash of the screw is eliminated by a springy sheet of metal alone, an invention of \Sp{Reichenbach}'s, instead of by a clock spring and chain as in \Sp{Ramsden}'s arrangement.

Mr. \Sp{Zademach} also did good service to the \Sp{Vulliamy} clock by attaching the bracket for the pendulum suspension to the back of the case, making it considerably more rigid. I have also called on the skill of this maker several times since for the other instruments, as he was present when they were installed and thus became familiar with their internal construction and how to handle them. The many services he has thus rendered to the observatory and to me as observer deserve grateful acknowledgment.

The same eastern room also contains:

\Sp{A Barometer by Troughton} (B.), with a thermometer attached. A vernier gives the level of the mercury in the barometer tube to within \(0\cdot002\) of an English inch. The \NFolio{MB4}{455}level in the cistern is observed through a slit provided there and adjusted by means of a screw.

\Sp{Two Thermometers}, one in the northern vertical meridian slit and the other in the clock.

\Sp{A Seconds Counter}, which I use chiefly for observations in the northern meridian, when the clock is behind me.

Let us now go to the room on the south side. Here, mounted on

\Sp{a parallactic mounting by Dollond} (B.), which gives the declination and hour angle to within \(30''\),

is \Sp{a four-foot telescope}, also by \Sp{Dollond} (B.). The telescope originally belonging to the mounting was a different one of somewhat less value. I made the exchange on the advice of Mr. \Sp{Blochmann}, who also supplied a micrometer for it, built along the same lines as the one described above, only on a larger scale. One turn of the screw, whose circumference is divided into 100 parts, corresponds to \(28''7\). The telescope now attached to the mounting, the best the observatory has, has an objective 4 inches in diameter. Besides a terrestrial eyepiece tube, it has three astronomical eyepieces giving magnifications of 70, 150 and 260 times.

\Sp{A Pendulum Clock by Naumann}. It is regulated to mean time, has a wooden pendulum, and runs very regularly, although the wall to which it is attached is much more exposed to the weather than in the case of the clock in the eastern room.

\ShortRule
Besides those described so far, the observatory has a considerable number of other instruments. The following stand out:

\Sp{A 17-inch Circle by Troughton}. On the whole it resembles the larger one described above, except that the vertical circle has verniers instead of micrometers, with which the readings can be taken directly to within \(10''\). Likewise the verniers of the azimuth circle give the arc to be measured to within \(10''\).

\Sp{An Equatorial by Ramsden} (B.), very beautifully and accurately made. The objective of its telescope has a diameter of \(2\frac{1}{2}\) inches and a focal length of only \(16\frac{1}{4}\) inches. The declination circle, the equator and the horizon are all 12 inches in diameter.

\Sp{An 11-inch Reflecting Sextant by Troughton}, with several artificial horizons.

\NFolio{MB4}{456}\Sp{Two Achromatic Telescopes by Cary and Berge}. Their lengths are \(45\cdot3\) and 46 inches, respectively.

\Sp{Three Two-foot Gregorian Reflecting Telescopes}. One of them (B.) is by \Sp{Mudge}, a surgeon by profession and the brother of the celebrated clockmaker \Sp{Thomas Mudge}. (\emph{Monatl. Corresp.} VII, 169.) I do not know who made the other two.

\Sp{A Two-foot Newtonian Reflecting Telescope}.

\Sp{Two Two-foot Comet Finders by Ramsden}, one from Count \Sp{Brühl}.

\Sp{Two Traveling Barometers by Haas}. (B.)

\Sp{A Celestial Globe Designed by Bode and a Terrestrial Globe Designed by Sotzmann}, both 13 inches in diameter.

\Sp{A Declinometer by Weikhardt}.

It would be superfluous to name all the remaining instruments to be found here. Most are of an earlier period, such as two movable quadrants and several non-achromatic telescopes of considerable length, and so on. They are of interest at least in that respect for the history of astronomy. Others are intended more for teaching than for actual observations. The instruments already listed show amply how well equipped the Leipzig observatory is and how, even though it still lacks the products of a \Sp{Reichenbach}, in its present arrangement it can serve the progress of science in many different ways.

Finally I must say a word about the very comprehensive astronomical and mathematical library belonging to the observatory. By the end of 1821 it had grown to 1436 volumes. It contains almost all the more outstanding works of recent times, as well as very many older and often quite rare ones. A substantial part of them (365), including particularly many valuable English works, is the gift of Count \Sp{von Brühl}. Several other excellent books came to the library through a bequest from the provincial chamber councilor \Sp{Kregel von Sternbach}, through the appeals councilor D. \Sp{Trier}, and through other generous friends and supporters of science. I will add only that more than 200 thalers a year have been allotted to enlarge the library and to purchase and repair instruments.

\ShortRule
\NFolio{MB4}{457}\Head{\HeadMark{9-h1669}{Observations}Observations.}
It is with some misgivings that I venture to offer the public the first fruits of my astronomical activity. Before my appointment here I seldom had an opportunity to improve myself in the practical part of the science, and so I may still lack some experience and some skill in the art of observation, which has now reached so high a level. What lets me overcome these misgivings is chiefly the wish at last to answer in practice the complaints astronomers have made several times about the fine \Sp{Brühl} instruments going unused, and the hope that the present attempt will be received with indulgence as a beginning. My most earnest endeavor will be to come ever closer to the degree of accuracy these instruments can attain, to meet as actively as I can the demands that science can now make of the observatory, and thus to fulfill the intentions of the exalted founder of the institution.

\Head{\HeadMark{9-h1671}{I. Determining the Meridian Line}I. Determining the Meridian Line.}
The four main walls of the observatory building itself are already aligned fairly well with the four points of the compass. For greater accuracy in mounting the transit telescope, use was made of the azimuth of the church tower at Cröbern, a village \(\frac{5}{4}\) German miles away (\(13^{\circ}\,21'\,38''\) east), which Major \Sp{Aster} had observed from the center of the observatory. Once I had begun observing, I had a white board 17 inches high and 30 inches long with one diagonal and four vertical black lines attached, as a temporary meridian mark, to a house on the meridian line in Connewitz, \(\frac{1}{2}\) German mile from Leipzig. We tried to locate the meridian line on this board as accurately as possible by many observations of Polaris and other stars. Then, at the end of October 1821, a permanent meridian mark was erected \NFolio{MB4}{458}a short distance in front of that house. It consists of a truncated square pyramid \(3\frac{1}{2}\) ells high. The side of the lower square is \(1\frac{1}{4}\) ells and that of the upper \(\frac{3}{4}\) ells. The pyramid rests on a square base projecting \(\frac{1}{2}\) ell above a small mound, with sides \(1\frac{1}{2}\) ells long. At the top the pyramid is covered by a roof. Immediately beneath it, on the side facing the observatory, a vertical panel 19 inches high has been cut out, on which two black stripes are drawn at right and left as boundaries. Between them is a rectangle \(13\frac{1}{4}\) inches wide, which from the position of the transit telescope subtends an angle of \(19''2\). The central wire of the transit telescope is then brought onto this rectangle, and its deviation from the center of the rectangle is judged from the ratio of the two sections it cuts off.

One other element needed for this estimate is the thickness of the wire. To get it, I fitted two threads of the same wire to Blochmann's micrometer on Dollond's telescope. Using the screw, I brought the wire moved by it into contact with the fixed one. I then turned the screw further until the movable wire touched the fixed one at the opposite edges. The difference between the readings at the first and second contacts thus gave twice the apparent wire thickness in the Dollond. This was then reduced to the transit telescope using the fact that the apparent thicknesses of the same wire in two different telescopes are inversely proportional to their focal lengths. Thus from several repeated measurements that agreed well with one another, I found the apparent wire thickness in the transit telescope to be \(=7''1\).

To estimate the ratio of the two sections of the panel cut off by the wire as accurately and easily as possible, I have drawn the white rectangle with its black borders, about 2 inches wide, on a sheet of paper. I slide the drawing on a board under a strip of black paper that stands for the wire and is fastened at both ends to the board (its width thus being in the ratio \(7\cdot1:19\cdot2\) to that of the rectangle), until this image is exactly like the one seen through the telescope. An index on the board then gives me, on a scale drawn on the sheet, the deviation of the wire from the center of the mark directly in tenths of a second of time, and by estimation to \NFolio{MB4}{459}hundredths, though I by no means wish to claim that these hundredths are perfectly accurate.

Many observations had already convinced me that the error made in setting up the meridian mark, or the azimuth of the vertical center line of the white panel, must be very small. It now remained to find how large this error was. A task of no little difficulty! For over and above the difficulties that naturally attend the precise determination of a very small error, there is this further one. On clear days favorable for observation, the mark can be seen clearly and without shimmering only around sunset, and even then not always. At every other time of day, and especially early in the morning, it appears unsteady and lacks the clarity required for observations of this kind. Only under a cloudy sky, especially after rain, can the position of the wire relative to the mark be determined precisely. I have also noticed that on clear days this position is subject to small changes, for in the evening the wire appears slightly farther east than in the morning. This probably comes from the uneven expansion of the tower in the heat of the Sun, a circumstance to which I intend to pay particular attention in the future.

In these circumstances I could not use original observations, by which I mean observations of circumpolar stars at upper and lower culmination, to determine the error precisely, and had to make do with the method of differences in right ascension. I chose Polaris at its lower culmination and \(\alpha\) Virginis. Their culminations are only \(19'\) apart, so a small deviation of the clock's rate from sidereal time has no appreciable effect. The choice also has the advantage that one star is close to the pole and the other is not far from the equator. I also combined with these some observations of \(\alpha\) Cassiopejae at lower culmination, which precedes that of Polaris by \(27'\).

For these observations, in keeping with what I have said, I chose the season when these stars pass through the meridian in the evening hours. I began on April 15, when this happens at about \(10\frac{1}{2}\) p.m. But I could continue the observations only until near the end of May, because after that the grain grew so high in the fields \NFolio{MB4}{460}between the observatory and the mark that the mark could no longer be seen well.

My procedure was as follows. Let \(z\) be the azimuth of the mark, \(a\) the azimuth of the instrument, or the angle between a plane perpendicular to the axis of rotation and the plane of the meridian, and \(c\) the collimation error, or the angle of the line of collimation with that former plane. Let all three errors be expressed in seconds of time and taken as positive when they lie eastward from south. It is then easy to see that the observed deviation of the wire from the center line of the mark will be \(=a+c-z\) in the ordinary position of the instrument, and \(=a-c-z\) after its reversal. Half the difference of these deviations gives the collimation error. In this way \(c\) was determined several times in the afternoon under a cloudy sky.
\[\begin{array}{lr}\text{April 19, 1822} & a+c-z=-0''07 \\ \text{after reversing the instrument:} & a-c-z=+0\cdot17 \\ \text{and then again in the ordinary position:} & a+c-z=-0\cdot05\end{array}\]
from which
\[c=-0''11\]
follows.
\[\text{April 24: }\left.\begin{aligned}a+c-z&=-0''19\\ a-c-z&=+0\cdot03\\ a+c-z&=-0\cdot16\end{aligned}\right\}c=-0''10.\]

On April 29, just before the observation of Polaris, the objective cap fell shut and jammed so that it took some force to push it back. The position of the axis of rotation, and hence \(a\), probably remained unchanged, but, as was to be expected, \(c\) did change. For I found
\[\text{on May 1: }\left.\begin{aligned}a+c-z&=+0''05\\ a-c-z&=+0\cdot06\\ a+c-z&=+0\cdot07\end{aligned}\right\}c=0''00\]
\[\text{on May 11: }\left.\begin{aligned}a+c-z&=+0\cdot03\\ a-c-z&=+0\cdot03\\ a+c-z&=+0\cdot03\end{aligned}\right\}c=0''00\]

on May 23, when the air was shimmering slightly, however:
\[\left.\begin{aligned}a+c-z&=-0''05\\ a-c-z&=+0\cdot03\end{aligned}\right\}c=-0''04.\]

The intervals used to reduce the readings from the outer wires to the middle wire were \(39''017\) and \(38''315\) for stars on the equator. After \NFolio{MB4}{461}correcting the observed times of culmination of the stars named above by this means, I subtracted these times, with the corrections required because the axis was not horizontal and because of the collimation error, from the right ascensions given in \Sp{Schumacher}'s \emph{Hülfstafeln}. The remainders, which thus include the clock correction and the correction for the instrument's azimuth, are given in the table below.
\[\begin{array}{r|r|r|r}1822 & \alpha\text{ Cassiop.} & \text{Polar.} & \alpha\text{ Virg.} \\ \hline\hline 15.\text{ Apr.} & & -53''7 & \\ 18\cdot \phantom{\text{ Apr.}} & & -53\cdot3 & \\ 25.\text{\FnM{en42}} & & -1\cdot5 & +5''53 \\ 29\cdot \phantom{\text{ Apr.}} & & +5\cdot1 & +2\cdot76 \\ 2.\text{ May} & -1''84 & -3\cdot4 & -1\cdot52 \\ 3\cdot \phantom{\text{ May}} & -3\cdot02 & -6\cdot3 & -2\cdot63 \\ 5\cdot \phantom{\text{ May}} & -5\cdot37 & -8\cdot5 & -5\cdot15 \\ 16\cdot \phantom{\text{ May}} & -12\cdot56 & -15\cdot6 & -12\cdot38 \\ 21\cdot \phantom{\text{ May}} & -15\cdot67 & -18\cdot3 & -14\cdot94 \\ 22\cdot \phantom{\text{ May}} & -15\cdot16 & -16\cdot9 & -14\cdot97\end{array}\]\par\nobreak \FnT{en42}{On April 24 the clock was set back by \(1'\).}

On April 15 and 18 the clock correction was \(-46''1\) and \(-49''2\). Now let \(C\), \(P\), \(V\) be the corresponding numbers in the table for any day, and \(u\) the clock correction for that day. Then
\[C=u+1\cdot69a,\quad P=u+22\cdot60a,\quad V=u+0\cdot89a\]
and hence
\[a=\frac{P-V}{21\cdot7},\quad a=\frac{P-C}{20\cdot9},\quad a=\frac{C-V}{0\cdot80}.\]

In this way I first sought the values of \(a\) from Polaris and, except for the first two days, from \(\alpha\) Virg. If we add \(c\) to this and subtract from the sum the deviation of the wire \(=a+c-z\) observed toward evening on each observing day, \(z\) remains. The following table gives the results of this calculation:
\[\begin{array}{r|r|r|r|r}1822 & a & c & a+c-z & z \\ \hline\hline 15.\text{ Apr.} & -0''34 & -0''11 & -0''40 & -0''05 \\ 18\cdot \phantom{\text{ Apr.}} & -0\cdot18 & -0\cdot11 & -0\cdot18 & -0\cdot11 \\ 25\cdot \phantom{\text{ Apr.}} & -0\cdot32 & -0\cdot10 & -0\cdot30 & -0\cdot12 \\ 29\cdot \phantom{\text{ Apr.}} & +0\cdot10 & 0\cdot00 & +0\cdot22 & -0\cdot12 \\ 2.\text{ May} & -0\cdot09 & 0\cdot00 & -0\cdot07 & -0\cdot02 \\ 3\cdot \phantom{\text{ May}} & -0\cdot17 & 0\cdot00 & 0\cdot00 & -0\cdot17 \\ 5\cdot \phantom{\text{ May}} & -0\cdot16 & 0\cdot00 & +0\cdot09 & -0\cdot25 \\ 16\cdot \phantom{\text{ May}} & -0\cdot15 & 0\cdot00 & -0\cdot11 & -0\cdot04 \\ 21\cdot \phantom{\text{ May}} & -0\cdot16 & 0\cdot00 & +0\cdot05 & -0\cdot21 \\ 22\cdot \phantom{\text{ May}} & -0\cdot09 & 0\cdot00 & +0\cdot13 & -0\cdot21\end{array}\]

\NFolio{MB4}{462}The values of \(z\) found in this way differ more than I had expected. The main reason is probably the unsteadiness with which the image of the mark appears under a clear sky, often shifting its position relative to the wire before one's very eyes. The mean of all the values is \(=-0''13\).

The six observations of \(\alpha\) Cassiop., combined in the same way with the corresponding observations of Polaris, give the values of \(z\):
\[-0\cdot01,\quad-0\cdot16,\quad-0\cdot24,\quad-0\cdot03,\quad-0\cdot17,\quad-0\cdot21\]
from which follows the same mean \(-0''14\), as was to be expected. In contrast, combining \(\alpha\) Virg. with \(\alpha\) Cassiop., excluding the observations of May 21 which differ too much from one another, gives the values of \(z\):
\[-0\cdot33,\quad-0\cdot49,\quad-0\cdot36,\quad-0\cdot11,\quad-0\cdot37\]
whose mean is \(-0''33\).

If I may assume that the tables used for the right ascensions are correct, the large difference between this value of \(z\) and the preceding one might be due to some irregularity in the shape of the pivots. Taking into account that the wire crossings for \(\alpha\) Cassiop. and \(\alpha\) Virg. can be observed much more precisely than for Polaris, for the present I will give the former determination \(-0\cdot13\) twice the weight of the latter \(-0\cdot33\), and thus take as a mean
\[z=-0''20\]
according to which the meridian mark would be \(0\cdot20\) seconds of time, that is, 2 inches, too far west.

To close this section, a few more remarks on the transit telescope.

I can keep the collimation error unchanged for a long time. This is borne out by the observations cited above, which can also serve as evidence of the accuracy of my method of estimating the position of the wire relative to the mark. The changes in the error in azimuth are small, and only very rarely does the wire move away from the center of the panel as far as the black borders. If the constancy of the collimation error shows that the instrument is solidly built, the small deviations in azimuth show that the mounting too may be regarded as very solid despite its height of 63 ells above the ground. The position of the axis relative to the horizon changes more, so that even when two observations are only a couple of hours apart, I am almost always obliged to check it before each.

\NFolio{MB4}{463}\Head{\HeadMark{9-h1689}{II. Determining the Altitude of the Pole}II. Determining the Altitude of the Pole.}
It may be of some interest, at least historically, if, before setting out my own observations for this purpose, I give the earlier estimates of the altitude of the pole at Leipzig that have come to my attention. To be sure, they do not agree particularly well. Besides this, most of them give no place of observation, and the city proper, excluding the suburbs, is about half a minute across in the direction of the meridian.

The earliest determination of the altitude of the pole at Leipzig is probably the one that \Sp{Tycho} has preserved for us in his \emph{Progymnasmatis}. In book I, ch. IX, p. 380 of the edition published in Frankfurt in 1648, he discusses the observations of the new star in Cassiopeia made at Wittenberg and seeks to derive the altitude of the pole at Wittenberg from that at Leipzig by using the distance between the two cities and their position angle. He says: ``\emph{Elevationem Poli Lipsensem praestantiss. olim ejus Academiae Mathematicus Johannes Homelius}\Fn{\Sp{Joh. Hommel}, who was called the Euclid of his time, was a son-in-law of the celebrated \Sp{Joachim Camerarius}. He (\dag\ 1564) and \Sp{Moriz Steinmetz} (\dag\ 1584) were the first professors of mathematics in Leipzig and both gave public lectures during the same period. \Sp{Schulze}, \emph{Abriss einer Geschichte der Leipz. Univ.}, pp. 302 and 48.} \emph{adinvenit esse P. 51. I. 17.}''\Qm{33}\Qt{33}{``Johannes Homelius, formerly the most distinguished mathematician of that university, found the altitude of the pole at Leipzig to be 51° 17′.''} And shortly afterward: ``\emph{Esse autem cum Homeliana Lipsensi elevatione \(\ldots\) standum, magna diligentia, quam idem Homelius in fabricandis et tractandis Organis Mathematicis Mechanicè adhibuit \(\ldots\) probabile reddit; et is per Solis Altitudinem maximam atque minimam hanc sedulò perscrutatus est, ut ipsemet cognovi, cum ante annos plus minus} 25\Fn{1562 to 65.}, \emph{Lipsiae studiorum gratia commemorarer \(\ldots\) Altitudinem Solis maximam in Solstitio aestivo adinvenit P. 62. I. 11. Minimam in hyberno P. 15. I. 15 \(\ldots\)}''\Qm{34}\Qt{34}{``That one should abide by Homelius's altitude of the pole at Leipzig … is made probable by the great diligence he applied … to making and handling mathematical instruments with mechanical skill. He carefully investigated this altitude from the greatest and least altitude of the Sun, as I myself learned while I was staying in Leipzig to pursue my studies about 25 years ago … He found the greatest altitude of the Sun at the summer solstice to be 62° 11′ and the least at the winter solstice to be 15° 15′ …''} Neglecting parallax and refraction, this gives the altitude of the pole already mentioned, \(51^{\circ}\,17'\). \Sp{Tycho} then derives the altitude of the pole at Leipzig \(=51^{\circ}\,19'\) from the greatest altitude of the Sun alone, to which he adds \(1\frac{1}{3}\) minutes as solar parallax, together with the greatest declination of the Sun that he himself found, \(23^{\circ}\,31\frac{1}{2}'\). For he takes the horizontal parallax of the Sun at apogee (p. 40) to be \(2'\,54''\). For the Sun, however, by the table on p. 39, above an altitude of \(45^{\circ}\) (and for stars above \(19^{\circ}\), p. 216), he allows no further \NFolio{MB4}{464}refraction. Cf. \Sp{Kästner}'s \emph{Geschichte der Mathematik}\Qm{35}\Qt{35}{``History of Mathematics''}, vol. 2, p. 620.

Although these assumptions depart a great deal from the truth, the very same result \(51^{\circ}\,19'\) is found if we calculate both of \Sp{Hommel's} observations with the correct refraction. This gives an obliquity of the ecliptic of \(23^{\circ}\,29'5\), which comes closer than the one used by \Sp{Tycho} to the true obliquity that must have held at the time, \(23^{\circ}\,30'0\).

The altitude of the pole is stated much less accurately in the \emph{Rudolphinischen Tafeln}, begun by \Sp{Tycho} but published by \Sp{Kepler} only in 1627, after Tycho's death in 1601. There it is given as \(=51^{\circ}\,24'\).

In his \emph{Geographia reformata} (Venetiis 1672, p. 301), \Sp{Riccioli} takes as his starting point \Sp{Hommel's} observation of the greatest altitude of the Sun, which he says was made in 1560. Using a parallax in altitude of \(6''\) and an obliquity of the ecliptic of \(23^{\circ}\,30'\,20''\), he deduces the altitude of the pole \(=51^{\circ}\,19'\,14''\).

Most astronomers followed this \Sp{Hommel--Riccioli} determination for a long time. It is found, for example, in the astronomical tables of \Sp{de la Hire} (1st ed. 1702, 2nd ed. 1727) and \Sp{Cassini} (1740). Indeed, in the catalog of longitudes and latitudes in the \emph{Connaissance des tems} it was retained unchanged from the issue for 1764, in which the catalog first appeared, right down to the one \emph{pour l'an} X (1802).

\Sp{Heinsius}, professor of mathematics in Leipzig from 1745 to 1769 (\dag), was also a very diligent observer. From the summer solstice of 1746 and the meridian altitudes of several stars he found a mean altitude of the pole \(=51^{\circ}\,22'\,10''\). \emph{Nov. Comment. Acad. sc. Petrop.}, vol. I (ad ann. 1747 et 48), p. 468. From the summer and winter solstices of 1748 he found it to be \(=51^{\circ}\,22'\,34''\). Ibid., vol. III (ad ann. 1750 et 51), p. 437.

Several estimates of the altitude of the pole at Leipzig are found in the very complete and critically sifted geographical list in the first volume of the \emph{Sammlung astronomischer Tafeln}, Berlin 1776. They are:

\(51^{\circ}\,20'\,0''\), according to the list given in \Sp{Doppelmayr's} \emph{Atlas coelestis}, table 15. \Sp{Rivinus} and \Sp{Junius}, observers.

\(51^{\circ}\,19'\,41''\) and \(51^{\circ}\,22'\,15''\), from more recent observations. \Sp{Heinsius} is named as the observer for the latter.

\(51^{\circ}\,19'\), from \Sp{Mayer's} \emph{Mappa Germaniae critica}.

\(51^{\circ}\,21'\,32''\), from geographical surveys from Hesse to Silesia.

\NFolio{MB4}{465}I come now to more recent determinations, which differ by only a few seconds and refer to the site of the observatory itself.

The first of these, it seems to me, is the revised determination in the \emph{Connaissance des tems pour l'an XI} (1803, published in 1800), and retained in it up to now: \(51^{\circ}\,20'\,16''\). I have been unable, however, to find out who made this determination.

On April 1, 1804, Baron \Sp{von Zach}, who was here at the time, took 50 altitudes of the Sun with a \Sp{Lenoir} repeating circle. He did so in a garden at the Peter Gate because he could find no firm place to set it up at the observatory. The altitude of the pole calculated from these observations and reduced to the observatory is \(51^{\circ}\,20'\,14''2\). See \emph{Monatl. Corresp.}, vol. X, p. 391. It is added, however, that this determination may be uncertain by a couple of seconds, partly due to the unsettled weather and partly to some uncertainty in determining the time.

The following two estimates also appear there on p. 392. With a ten-inch \Sp{Borda} circle, from observations of the Sun and several stars in the years 1802 to 1804, \Sp{Goldbach} found \(51^{\circ}\,20'\,10''6\).

Prof. \Sp{Rüdiger} found \(51^{\circ}\,20'\,44''\) from observations of the Sun with the \Sp{Troughton} sextant.

We owe the most recent determination of latitude to Major \Sp{Aster}. From eight circummeridian altitudes of the Sun taken with a reflecting sextant on March 20, 1816, he found \(51^{\circ}\,20'\,21''6\). \emph{Zeitschrift für Astronomie}, vol. III, p. 346.

\ShortRule
I now give the observations that I made with the two-foot \Sp{Troughton} circle to determine this element, so important for an observatory. I always followed exactly the same procedure, and will set it out by giving the following example of a fully calculated observation.

Observations of \(\alpha\) \emph{Ursae minoris} at upper culmination on February 1, 1822.

Before culmination, at \(t=0^{\text{h}}\,50'\,56''\) sidereal time, the altitudes observed were
\[\begin{array}{c|c} \text{on the left microm.} & \text{on the right microm.} \\ 53^{\circ}\,0'\,10''3 & 52^{\circ}\,59'\,54''4 \end{array}\]

\NFolio{MB4}{466}After culmination and after giving the instrument a half turn, at \(t''=1^{\text{h}}\,3'\,36''\) I found the respective zenith distances
\[\begin{array}{c|c} 37^{\circ}\,1'\,56''0 & 37^{\circ}\,1'\,43''0. \end{array}\]

The mean of the two altitude readings is \(53^{\circ}\,0'\,2''35\), and its complement to \(90^{\circ}\) is
\[z'=36^{\circ}\,59'\,57''65.\]

The mean of the zenith distances read off gives
\[z''=37^{\circ}\,1'\,49''50\]
and hence
\[\frac{1}{2}(z'+z'')=37^{\circ}\,0'\,53''57=z.\]

\Sp{First Correction}, or reduction to the meridian. The culmination of Polaris observed with the transit telescope between times \(t\) and \(t''\) occurred at \(t'=0^{\text{h}}\,56'\,59''\).

Consequently
\[t'-t=6'\,3'',\quad t''-t'=6'\,37''.\]

The numbers corresponding to these differences in the reduction tables (\emph{Hülfstafeln für Zeit- und Breitenbestimmung}\Qm{36}\Qt{36}{``Auxiliary Tables for the Determination of Time and Latitude''} by \Sp{Schumacher}, 1820) are \(71\cdot9\) and \(86\cdot0\) (the squares of the differences expressed in seconds, multiplied by \(\frac{1}{2}\cdot 15^{2}\cdot\sin 1''\)). Half their sum \(=78\cdot95\), multiplied by \(\frac{\cos\varphi\cos\delta}{\sin(\varphi-\delta)}=-0\cdot0296\) (where the altitude of the pole is \(\varphi=51^{\circ}\,20'\) and the declination \(\delta=88^{\circ}\,22'\)), gives \(-2''34\) as the required reduction.

If we also wish to find the collimation error, we must reduce \(z'\) and \(z''\) separately to the meridian and take half the difference of the distances thus reduced. In our example the reductions of \(z'\) and \(z''\) are \(-2''13\) and \(-2''54\), respectively, and the reduced values are \(z'=36^{\circ}\,59'\,55''52\) and \(z''=37^{\circ}\,1'\,46''96\). Half their difference \(=55''7\) equals the collimation error, the amount by which the circle gave too large a value for both the altitude and the zenith distance.

I have included this error with the following observations of Polaris. They show that it remained fairly constant up to January. Its considerable changes in February are because those observations were still made in daylight, when I could no longer bisect the star and instead merely brought it into contact with the wire \NFolio{MB4}{467}(on the same side of the wire for every two corresponding observations).

\Sp{Second Correction}, for refraction. For this I use \Sp{Brinkley}'s refraction tables, likewise given in \Sp{Schumacher}'s \emph{Hülfstafeln}, where the calculation is done by the formula
\[b\,t\operatorname{tang} z-c.\]
Now the readings were
\[\begin{array}{ll} \text{of the barometer} & 29\cdot759\text{ English inches} \\ \begin{array}{l} \text{of the thermometer attached to the circle} \\ \text{of the thermometer in the meridian slit} \\ \text{hence on average} \end{array} & \left.\begin{array}{l} 37^{\circ}5 \\ 37\cdot0 \\ 37\cdot25 \end{array}\right\}\text{ Fahrenheit}, \end{array}\]
\[\begin{array}{lr} & \log\operatorname{tang} z=9\cdot8773 \\ \text{for the barometer:} & \log b=1\cdot4736 \\ \text{for the thermometer:} & \log t=0\cdot3018 \\ \hline & 1\cdot6527 \end{array}\]
so \(b\,t\operatorname{tang} z=44''95\) is the refraction, since \(c=0\).

\Sp{Third Correction}, for deviation of the vertical axis. In one position of the instrument in the meridian, the ends of the air bubble in the hanging level stood at
\[57\text{ S.},\quad 56\text{ N.}\]
and in the opposite position at
\[53\text{ N.},\quad 60\text{ S.}\]

The sum of these four readings, with north and south taken as opposite quantities, is 8 south, which multiplied by \(\frac{1''18}{4}\) gives \(2''36\) south. This is how far the axis deviated southward from the nadir and thus northward from the zenith. The correction is therefore \(=+2''36\).

The true zenith distance is therefore
\[37^{\circ}\,0'\,53''57-2''34+44''95+2''36=37^{\circ}\,1'\,38''54.\]

But by the \emph{Hülfstafeln} for 1822, the declination of Polaris for the same time was
\[\delta=88^{\circ}\,21'\,58''49\]
and hence the altitude of the pole at the observatory was
\[\varphi=51^{\circ}\,20'\,19''95.\]

\ShortRule
\NFolio{MB4}{468}\Head{\HeadMark{9-h1726}{α Ursae minoris. A) At Upper Culmination}\(\alpha\) Ursae minoris.\NL A) At Upper Culmination.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|r|r|r|r|r} \text{Dates.} & \text{Zenith dist.} & \text{Decl.} & \text{Alt. of pole} & \text{Dev. from mean} & \text{Coll. error} \\ \hline\hline 1821 & 37^{\circ}\,1' & 88^{\circ}\,21' & 51^{\circ}\,20' & & \\ 30.\text{ Nov.} & 31''6 & 53''3 & 21''7 & +1''0 & 44''0 \\ 4.\text{ Dec.} & 33\cdot9 & 54\cdot2 & 20\cdot3 & -0\cdot4 & 45\cdot8 \\ 10.\text{ - } & 36\cdot2 & 55\cdot6 & 19\cdot4 & -1\cdot3 & 41\cdot5 \\ 13.\text{ - } & 37\cdot0 & 56\cdot3 & 19\cdot3 & -1\cdot4 & 43\cdot7 \\ 14.\text{ - } & 34\cdot3 & 56\cdot5 & 22\cdot2 & +1\cdot5 & 46\cdot2 \\ 15.\text{ - } & 37\cdot6 & 56\cdot7 & 19\cdot1 & -1\cdot6 & 45\cdot7 \\ 16.\text{ - } & 37\cdot8 & 56\cdot8 & 19\cdot0 & -1\cdot7 & 47\cdot5 \\ 17.\text{ - } & 38\cdot3 & 57\cdot0 & 18\cdot7 & -2\cdot0 & 45\cdot5 \\ 27.\text{ - } & 37\cdot7 & 58\cdot5 & 20\cdot8 & +0\cdot1 & 47\cdot3 \\ 28.\text{ - } & 37\cdot2 & 58\cdot7 & 21\cdot5 & +0\cdot8 & 44\cdot5 \\ 29.\text{ - } & 35\cdot9 & 58\cdot8 & 22\cdot9 & +2\cdot2 & 46\cdot7 \\ 1822 & & & & & \\ 1.\text{ Jan.} & 36\cdot7 & 58\cdot9 & 22\cdot2 & +1\cdot5 & 46\cdot1 \\ 2.\text{ - } & 38\cdot9 & 59\cdot0 & 20\cdot1 & -0\cdot6 & 44\cdot6 \\ 4.\text{ - } & 38\cdot1 & 59\cdot1 & 21\cdot0 & +0\cdot3 & 46\cdot1 \\ 6.\text{ - } & 36\cdot0 & 59\cdot3 & 23\cdot3 & +2\cdot6 & 47\cdot2 \\ 1.\text{ Feb.} & 38\cdot6 & 58\cdot5 & 19\cdot9 & -0\cdot8 & 55\cdot7 \\ 8.\text{ - } & 38\cdot9 & 57\cdot7 & 18\cdot8 & -1\cdot9 & 58\cdot8 \\ 10.\text{ - } & 36\cdot4 & 57\cdot3 & 20\cdot9 & +0\cdot2 & 48\cdot2 \\ 14.\text{ - } & 34\cdot3 & 56\cdot5 & 22\cdot2 & +1\cdot5 & 48\cdot2 \\ 16.\text{ - } & 36\cdot3 & 56\cdot2 & 19\cdot9 & -0\cdot8 & 58\cdot3 \\ \cline{2-4} \end{array}\]
\[\text{Mean }\varphi=51^{\circ}\,20'\,20''7\]\par\endgroup

\Head{\HeadMark{9-h1728}{B) At Lower Culmination}B) At Lower Culmination.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|r|r|r|r|r} 1821 & 40^{\circ}\,17' & 88^{\circ}\,21' & 51^{\circ}\,20' & & \\ 2.\text{ Dec.} & 44''4 & 53''9 & 21''6 & +0''9 & 41''0 \\ 6.\text{ - } & 43\cdot9 & 54\cdot7 & 21\cdot4 & +0\cdot7 & 42\cdot4 \\ 9.\text{ - } & 44\cdot2 & 55\cdot5 & 20\cdot3 & -0\cdot4 & 45\cdot5 \\ 10.\text{ - } & 42\cdot6 & 55\cdot7 & 21\cdot7 & +1\cdot0 & 50\cdot9 \\ 14.\text{ - } & 43\cdot3 & 56\cdot6 & 20\cdot1 & -0\cdot6 & 46\cdot5 \\ 16.\text{ - } & 43\cdot5 & 56\cdot9 & 19\cdot6 & -1\cdot1 & 45\cdot6 \\ 17.\text{ - } & 42\cdot4 & 57\cdot1 & 20\cdot5 & -0\cdot2 & 47\cdot4 \\ \cline{2-4} \end{array}\]
\[\text{Mean }\varphi=51^{\circ}\,20'\,20''7\]\par\endgroup

\NFolio{MB4}{469}\Head{\HeadMark{9-h1730}{ϰ Draconis}\(\varkappa\) Draconis.}
The seconds in the \Sp{Reduct}. column here and for the next circumpolar star comprise the corrections for precession, aberration, and lunar and solar nutation. They reduce the apparent declination and hence the apparent zenith distance to the mean value for the beginning of 1822.

\Head{\HeadMark{9-h1732}{A) At Upper Culmination}A) At Upper Culmination.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|r|r|r|r} \text{Dates} & \text{Zenith dist.} & \text{Reduct.} & \text{Mean zenith dist.} & \text{Dev. from mean} \\ \hline\hline 1821 & 19^{\circ}\,25' & & 19^{\circ}\,25' & \\ 9.\text{ Dec.} & 35''1 & +20''4 & 55''5 & -1''0 \\ 14.\text{ - } & 35\cdot5 & 21\cdot5 & 57\cdot0 & +0\cdot5 \\ 15.\text{ - } & 35\cdot9 & 21\cdot7 & 57\cdot6 & +1\cdot1 \\ 16.\text{ - } & 33\cdot5 & 21\cdot9 & 55\cdot4 & -1\cdot1 \\ 17.\text{ - } & 34\cdot9 & 22\cdot0 & 56\cdot9 & +0\cdot4 \\ \cline{2-4} \end{array}\]
\[\text{Mean }z=19^{\circ}\,25'\,56''5\]\par\endgroup

\Head{\HeadMark{9-h1734}{B) At Lower Culmination}B) At Lower Culmination.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|r|r|r|r} 1821 & 57^{\circ}\,53' & & 57^{\circ}\,53' & \\ 10.\text{ Dec.} & 49''3 & -20''6 & 28''7 & -0\cdot6 \\ 13.\text{ - } & 50\cdot6 & 21\cdot3 & 29\cdot3 & -0\cdot0 \\ 14.\text{ - } & 51\cdot5 & 21\cdot4 & 30\cdot1 & +0\cdot8 \\ 15.\text{ - } & 51\cdot1 & 21\cdot7 & 29\cdot4 & +0\cdot1 \\ 16.\text{ - } & 49\cdot8 & 21\cdot8 & 28\cdot0 & -1\cdot3 \\ 17.\text{ - } & 52\cdot7 & 22\cdot1 & 30\cdot6 & +1\cdot3 \\ 27.\text{ - } & 51\cdot8 & 23\cdot6 & 28\cdot2 & -1\cdot1 \\ 28.\text{ - } & 54\cdot6 & 23\cdot7 & 30\cdot9 & +1\cdot6 \\ 1822 & & & & \\ 1.\text{ Jan.} & 50\cdot1 & 24\cdot1 & 26\cdot0\text{\FnM{en43}} & \\ 2.\text{ - } & 52\cdot8 & 24\cdot2 & 28\cdot6 & -0\cdot7 \\ \cline{2-4} \end{array}\]\FnT{en43}{This observation was left out in calculating the mean.}\[\text{Mean }z=57^{\circ}\,53'\,29''3\]\par\endgroup

Thus for January 1, 1822, we had
\[\begin{array}{rrrr} \text{mean zenith distance at upper culmination} & =19^{\circ} & 25' & 56\cdot5 \\ \text{-\quad -\quad -\quad -\quad lower\quad -} & =57 & 53 & 29\cdot3 \\ \cline{2-4} \text{half the sum, or altitude of the equator} & =38 & 39 & 42\cdot9 \\ \text{altitude of the pole} & =51 & 20 & 17\cdot1 \\ \text{declination} & =70 & 46 & 13\cdot6 \end{array}\]

\NFolio{MB4}{470}According to the catalog of \Sp{Bradley's} and \Sp{Piazzi's} stars in the \emph{Hülfstafeln} for 1821, the declination is \(=70^{\circ}\,46'\,13''0\), and thus only \(0''6\) smaller than the preceding value.

\Head{\HeadMark{9-h1738}{ε Cassiopejae. A) At Upper Culmination}\(\varepsilon\) Cassiopejae.\NL A) At Upper Culmination.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|r|r|r|r} \text{Dates} & \text{Zenith dist.} & \text{Reduct.} & \text{Mean zenith dist.} & \text{Dev. from mean} \\ \hline\hline 1821 & 11^{\circ}\,27' & & 11^{\circ}\,26' & \\ 29.\text{ Dec.} & 20''6 & -22''8 & 57''8 & +0''4 \\ 1822 & & & & \\ 1.\text{ Jan.} & 19\cdot2 & 23\cdot1 & 56\cdot1 & -1\cdot3 \\ 2.\text{ - } & 21\cdot1 & 23\cdot1 & 58\cdot0 & +0\cdot6 \\ 1.\text{ Feb.} & 20\cdot4 & 22\cdot8 & 57\cdot6 & +0\cdot2 \\ \cline{2-4} \end{array}\]
\[\text{Mean }z=11^{\circ}\,26'\,57''4\]\par\endgroup

\Head{\HeadMark{9-h1740}{B) At Lower Culmination}B) At Lower Culmination.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{r|r|r|r|r} 1822 & 65^{\circ}\,52' & & 65^{\circ}\,52' & \\ 1.\text{ Jan.} & 6''5 & +23''1 & 29''6 & +2''0 \\ 3.\text{ - } & 4\cdot7 & 23\cdot0 & 27\cdot7 & +0\cdot1 \\ 10.\text{ Apr.} & 13\cdot9 & 9\cdot0 & 22\cdot9 & \\ 12.\text{ - } & 19\cdot0 & 8\cdot5 & 27\cdot5 & -0\cdot1 \\ 15.\text{ - } & 18\cdot5 & 7\cdot8 & 26\cdot3 & -1\cdot3 \\ 18.\text{ - } & 19\cdot9 & 7\cdot2 & 27\cdot1 & -0\cdot5 \\ \cline{2-4} \end{array}\]
\[\text{Mean\FnM{en44} }z=65^{\circ}\,52'\,27''6\]\par\nobreak \FnT{en44}{The zenith distance for April 10 was omitted because it differed too much.}\par\endgroup

Thus on January 1, 1822, we had
\[\begin{array}{rrrr} \text{mean zenith distance at upper culmination} & =11^{\circ} & 26' & 57''4 \\ \text{-\quad -\quad -\quad -\quad lower\quad -} & =65 & 52 & 27\cdot6 \\ \cline{2-4} \text{hence the altitude of the equator} & =38 & 39 & 42\cdot5 \\ \text{altitude of the pole} & =51 & 20 & 17\cdot5 \\ \text{declination} & =62 & 47 & 14\cdot9 \\ \text{Declination according to \Sp{Bradley} and \Sp{Piazzi}} & =62 & 47 & 15\cdot1 \\ \cline{2-4} \text{difference} & = & & 0''2 \end{array}\]

\NFolio{MB4}{471}\Head{\HeadMark{9-h1743}{α Leonis}\(\alpha\) Leonis.}
I observed this star for this year's opposition of Mars. The apparent declinations are taken from the ephemeris in the \emph{Hülfstafeln} for 1822.
\[\begin{array}{r|r|r|r|r} \text{Dates} & \text{Zenith dist.} & \text{Decl.} & \text{Alt. of pole} & \text{Dev. from mean} \\ \hline\hline 1822 & 38^{\circ}\,30' & 12^{\circ}\,49' & 51^{\circ}\,20' & \\ 6.\text{ Feb.} & 23''7 & 53''3 & 17''0 & 0''0 \\ 8.\text{ - } & 22\cdot8 & 53\cdot2 & 16\cdot0 & -1\cdot0 \\ 9.\text{ - } & 24\cdot5 & 53\cdot1 & 17\cdot6 & +0\cdot6 \\ 10.\text{ - } & 22\cdot6 & 53\cdot1 & 15\cdot7 & -1\cdot3 \\ 14.\text{ - } & 25\cdot0 & 53\cdot0 & 18\cdot0 & +1\cdot0 \\ 15.\text{ - } & 25\cdot0 & 52\cdot9 & 17\cdot9 & +0\cdot9 \\ \cline{2-5} \end{array}\]
\[\text{Mean }\varphi=51^{\circ}\,20'\,17''0\]

\Head{\HeadMark{9-h1745}{Summary of the Results}Summary of the Results.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{l|l|r} \alpha\text{ Ursae min.}\left\{\begin{array}{l} \text{A} \\ \text{B} \end{array}\right. & \begin{array}{l} 20\text{ obs.} \\ \phantom{2}7 \end{array} & \begin{array}{r} 51^{\circ}\,20'\,20''7 \\ \ldots 20\cdot7 \end{array} \\ \varkappa\text{ Draconis}\left\{\begin{array}{l} \text{A} \\ \text{B} \end{array}\right. & \begin{array}{r} 5 \\ 9 \end{array} & \left.\begin{array}{l} \\ \\ \end{array}\right\}\ldots 17\cdot1 \\ \varepsilon\text{ Cassiop.}\left\{\begin{array}{l} \text{A} \\ \text{B} \end{array}\right. & \begin{array}{r} 4 \\ 5 \end{array} & \left.\begin{array}{l} \\ \\ \end{array}\right\}\ldots 17\cdot5 \\ \alpha\text{ Leonis} & 6 & \ldots 17\cdot0 \\ \cline{2-2} & 56 & \end{array}\]\par\endgroup

It would probably be inadvisable to take a mean of all these determinations. The altitudes of the pole derived from each of the two culminations of Polaris agree remarkably well with one another, yet differ by more than 3 seconds from those for the other three stars, which also agree closely among themselves. This seems to point to errors of graduation at the places on the circle where the readings for Polaris were taken. But the number of stars observed is still too small to say anything more definite. I will later report many other observations for this purpose, some that I have already made but not yet calculated, and some that I still intend to make.

\NFolio{MB4}{472}\Head{\HeadMark{9-h1748}{III. Observation and Calculation of the Opposition of Mars in 1822}III. Observation and Calculation of the Opposition of Mars in 1822.}
The altitude of the pole used here is that deduced from the contemporaneous observations of Regulus, \(\varphi=51^{\circ}\,20'\,17''0\), since Mars passed quite close to that star. The calculation was made with \Sp{Lindenau}'s tables for Mars and \Sp{Carlini}'s tables for the Sun. From these I calculated the geocentric right ascensions and declinations of Mars at four-day intervals, and from them I derived the positions at the times of observation by careful interpolation.
\[\begin{array}{rrrr|rrr|r|rrr|r} \multicolumn{4}{c|}{\text{Mean Leipzig time}} & \multicolumn{3}{c|}{\text{Obs. R.A.}} & d\mathrm{AR}. & \multicolumn{3}{c|}{\text{Obs. decl.}} & d\mathrm{D} \\ \hline\hline 6.\text{ Feb.} & 13^{\text{h}} & 26' & 44''0 & 158^{\circ} & 15' & 15''6 & +3''6 & 13^{\circ} & 51' & 58''9 & +6''4 \\ 8.\text{ - } & 13 & 16 & 16\cdot1 & 157 & 36 & 8\cdot2 & -0\cdot6 & 14 & 8 & 52\cdot2 & +4\cdot3 \\ 9.\text{ - } & 13 & 10 & 58\cdot9 & 157 & 15 & 45\cdot4 & +1\cdot5 & 14 & 17 & 23\cdot0 & +5\cdot5 \\ 10.\text{ - } & 13 & 5 & 39\cdot7 & 156 & 54 & 53\cdot2 & +5\cdot6 & & & & \\ 14.\text{ - } & 12 & 44 & 9\cdot3 & 155 & 27 & 57\cdot6 & -2\cdot2 & 15 & 0 & 22\cdot0 & +4\cdot4 \\ 15.\text{ - } & 12 & 38 & 43\cdot2 & 155 & 5 & 19\cdot9 & +3\cdot4 & 15 & 8 & 53\cdot4 & +4\cdot5 \\ 22.\text{ - } & 12 & 0 & 27\cdot1 & 152 & 23 & 42\cdot7 & +2\cdot3 & 16 & 5 & 45\cdot7 & +6\cdot3 \\ 23.\text{ - } & 11 & 54 & 58\cdot7 & 152 & 0 & 32\cdot2 & +6\cdot8 & 16 & 13 & 16\cdot5 & +6\cdot9 \\ 28.\text{ - } & 11 & 27 & 50\cdot5 & 150 & 8 & 4\cdot5 & +1\cdot3 & 16 & 47 & 41\cdot6 & +6\cdot3 \\ 1.\text{ Mar.} & 11 & 22 & 28\cdot6 & 149 & 46 & 30\cdot1 & -1\cdot9 & 16 & 53 & 55\cdot8 & +2\cdot3 \\ 2.\text{ - } & 11 & 17 & 8\cdot1 & 149 & 25 & 18\cdot4 & -4\cdot4 & 16 & 59 & 48\cdot9 & +3\cdot3 \\ 4.\text{ - } & 11 & 6 & 31\cdot7 & 148 & 44 & 3\cdot0 & +0\cdot4 & 17 & 10 & 46\cdot4 & +5\cdot5 \\ 5.\text{ - } & 11 & 1 & 16\cdot4 & 148 & 24 & 8\cdot0 & +3\cdot7 & 17 & 15 & 51\cdot6 & +5\cdot0 \end{array}\]

\(d\mathrm{AR}\) and \(d\mathrm{D}\) are the errors of the tables in right ascension and declination. The former are somewhat irregular. This may be due less to poor determination of the time than to the fact that I did not always succeed in estimating exactly the moments when the center of the disk of Mars was behind the wires of the transit telescope. Excluding the observations of February 23 and March 2, which deviate too much, we have on average
\[d\mathrm{AR}=+1''55.\]

The errors in declination agree better. The mean of them all is
\[d\mathrm{D}=+5''06.\]

\NFolio{MB4}{473}From this we find in turn the errors of the tables:
\[\begin{array}{lll} \text{in geocentric} & \text{longitude} & =-0''59 \\ \text{-\quad -} & \text{latitude} & =+5\cdot19 \\ \text{in heliocentric} & \text{longitude} & =-0\cdot24 \\ \text{-\quad -} & \text{latitude} & =+2\cdot12 \end{array}\]

Calculating the opposition itself with these results, I find
\[\begin{array}{l} \text{time of opposition: }1822,\text{ Feb. }18,\ 19^{\text{h}}\,23'\,33''1\text{ mean Leipzig time} \\ \text{true longitude of Mars (without aberration and nutation)}=5^{\text{s}}\,0^{\circ}\,6'\,28''9 \end{array}\]
\[\begin{array}{lrrr} \text{true heliocentric latitude} & =1^{\circ} & 48' & 39''5 \\ \text{-\quad geocentric\quad -} & =4 & 27 & 18\cdot7. \end{array}\]

\Head{\HeadMark{9-h1754}{IV. An Observation of a Comet}IV. An Observation of a Comet.}
The third comet of 1822, which \Sp{Pons} discovered in Cassiopeia at Marlia on July 13, was first seen at this observatory on September 4. From then on I observed it for several evenings in succession with a ring micrometer. But I am withholding these observations because I do not believe I took every precaution to secure a firm mounting for the instrument. A couple of weeks later I tried another method, that of altitudes and azimuths, warmly recommended by Baron von \Sp{Zach} in the \emph{Monatl. Corresp.} XXIV, 528. The 17-inch \Sp{Troughton} circle, with which both elements can be found to within \(5''\), seemed to me very well suited to this purpose. Because the comet was too faint to bear illumination of the field of view, I had two thin strips of tin foil fitted in place of the silver wires, one vertical and the other horizontal. The nucleus of the comet, or a star, would necessarily remain invisible behind one of them for several seconds. The diameter of the field of view is \(1^{\circ}\,27'\), and the width of the strips \(4'\,42''\).

The usual way of observing altitudes and azimuths is to take them alternately and then reduce them all to one and the same instant. To proceed more quickly and spare himself the laborious reductions, von \Sp{Zach}, in the place cited, modified the method. He observed the altitudes himself on a vertical circle. Since the azimuth circle attached to that instrument gave only whole minutes, his assistant used a theodolite to observe the azimuths \NFolio{MB4}{474}simultaneously at a given signal. The accuracy that can be attained this way is evidently at any rate no greater than if a single observer at a single instrument able to give both angles with equal precision tries to bring the star to the intersection of the wires, which is always difficult. So I have used yet another procedure. It works as quickly as the method of simultaneous altitudes and azimuths and needs only a slight reduction calculation. Since I have not yet come across this procedure elsewhere, I will briefly describe it here.

Once the star enters the field, set the telescope so that the star must pass fairly close to the intersection of the wires. Now observe the two instants when the star reaches the horizontal and the vertical wire. The altitude read on the vertical circle will then belong to the first instant, and the azimuth read on the azimuth circle to the second. Let the interval between the two instants be \(=t\), and the declination, angle of variation and altitude of the celestial body be \(=\delta\), \(v\), \(h\). Then during \(t\) we have
\[\begin{aligned} \text{change in altitude}&=15\,t\cos\delta\sin v, \\ \text{change in azimuth}&=15\,t\cos\delta\cos v\sec h. \end{aligned}\]

One of the two elements is then reduced to the instant corresponding to the other by adding its change with the proper sign.

It is clearly safest to reduce the element whose change is the smaller of the two. For the trigonometric calculation of this change, no more than four decimal places will ever be needed. I pass over the special cases where the star is near the pole or the zenith, and other corrections have to be made.

If the strips described above are used in place of the wires, we can observe the entries and exits at both strips, provided the star's path through the field of view makes an angle with either strip that is not too small. The means of each corresponding pair then give the times when the star was behind the center lines of the strips, which here take the place of the wires. We can then also derive \(v\) directly from the observation, since the tangent of that angle equals the time the star spent behind the vertical strip divided by the time it spent behind the horizontal one. If one cannot or does not wish to note all four \NFolio{MB4}{475}instants, two observations already give a satisfactory result, one at an edge of one strip and one at an edge of the other, since these edges themselves are then taken for the wires.

This is the method by which I set out to follow the comet farther, though I had no luck with it. I made the first attempt, which also proved to be the last, on September 21. To find the collimation errors of the instrument I observed \(\alpha\) Ophiuchi on the same occasion, but started with the comet, since nearby bands of cloud threatened to cover it before long. These are the observations:
\[\begin{array}{rrr|rrr|rrr|c} \multicolumn{3}{c|}{\text{mean time}} & \multicolumn{3}{c|}{\text{altitudes}} & \multicolumn{3}{c|}{\text{azimuths}} & \\ \hline \multicolumn{3}{c|}{21.\text{ Sept.}} & & & & & & & \\ 8^{\text{h}} & 13' & 18'' & 22^{\circ} & 6' & 15'' & & & & \text{comet} \\ & 14 & 2 & & & & 134^{\circ} & 28' & 30'' & \\ \hline & 20 & 6 & 21 & 7 & 15 & & & & \text{comet} \\ & 20 & 49 & & & & 135 & 58 & 10 & \\ \hline & 29 & 46 & 35 & 30 & 30 & & & & \alpha\text{ Oph.} \\ & 30 & 23 & & & & 127 & 34 & 0 & \\ \hline & 36 & 40 & 34 & 33 & 55 & & & & \alpha\text{ Oph.} \\ & 36 & 45 & & & & 129 & 9 & 55 & \\ \hline & 44 & & \multicolumn{6}{c|}{\text{too indistinct behind clouds}} & \text{comet} \\ \hline & 49 & 32 & 32 & 45 & 15 & & & & \alpha\text{ Oph.} \\ & 50 & 16 & & & & 132 & 27 & 0 & \end{array}\]

The comet had disappeared behind the clouds.

For the times of observation of \(\alpha\) Oph. I then calculated the apparent altitudes and azimuths from its right ascension and declination as given in the ephemeris of the \emph{Hülfstafeln}, and found the following corrections:
\[\begin{array}{lrrrrrr} & \multicolumn{3}{c}{\text{altitudes:}} & \multicolumn{3}{c}{\text{azimuths:}} \\ & +1^{\circ} & 5' & 42'' & -66^{\circ} & 43' & 2'' \\ & 1 & 5 & 24 & 66 & 43 & 27 \\ & 1 & 5 & 24 & 66 & 43 & 23 \\ \cline{2-4}\cline{5-7} \text{mean} & +1 & 5 & 30 & -66 & 43 & 17 \end{array}\]

I corrected the observed altitudes and azimuths of the comet using these mean values, then added the refraction (\(-2'\,12''\), \(-2'\,19''\)) to the former and the reductions to the times of observation of the \NFolio{MB4}{476}altitudes (\(-9'\,32''\), \(-9'\,13''\)) to the latter. This gave the comet's true
\[\begin{array}{rrr|rrr|rrr} & & & \multicolumn{3}{c}{\text{altitudes:}} & \multicolumn{3}{c}{\text{azimuths:}} \\ 8^{\text{h}} & 13' & 18'' & 23^{\circ} & 9' & 33'' & 67^{\circ} & 35' & 41'' \\ & 20 & 6 & 22 & 10 & 26 & 69 & 5 & 40 \end{array}\]
and by further calculation from these,
\[\begin{array}{rrr|rrr|rrr} & & & \multicolumn{3}{c}{\text{R.A.}} & \multicolumn{3}{c}{\text{decl.}} \\ 8 & 13 & 18 & 244 & 50 & 51 & +5 & 3 & 30 \\ & 20 & 6 & 244 & 50 & 48 & 5 & 3 & 52 \end{array}\]
and thus, as a mean and the final result,
\[\begin{array}{r|r|r} 8^{\text{h}}\,16'\,42'' & 244^{\circ}\,50'\,50'' & +5^{\circ}\,3'\,41''. \end{array}\]

The following evenings brought incidental interruptions. Later, as the comet stood lower and lower in the west and the moonlight grew stronger, I had to give up the observations altogether, as the light of the comet was not bright enough for the small telescope of the circle.

\selectlanguage{english}\frenchspacing
\UnitStart{10}{No. 10}{10. A Brief Account of the Principal Properties of a System of Lenses (1829)}
\Source{\emph{Crelle’s Journal}~5 (1830). \emph{Gesammelte Werke}~IV (1887), pp.~477--501}
\PaperTitle{\NFolio{MB4}{477}A Brief Account of the Principal Properties of a System of Lenses}
\Center{[Crelle's Journal für Mathematik, vol. V, pp. 113--132. 1829.]}
\NFolio{MB4}{479}By the principal properties of a system of lenses I mean here those that belong to such a system apart from the deviations due to the spherical shape and the dispersion of colors. I had already begun to occupy myself with this interesting subject when I came across a paper on it by \Sp{Gabrio Piola} in the \emph{Mailänder Ephemeriden} for 1822, \emph{Sulla Teorica dei Cannocchiali}\Qm{37}\Qt{37}{``On the Theory of Telescopes''}. As the author remarks at the outset, he was led to write it by studying two papers on similar subjects by \Sp{Lagrange} in the \emph{Berliner Memoiren} for 1778 and 1803. His paper differs from theirs chiefly in treating the equations found by \Sp{Lagrange's} calculus as linear equations in finite differences, which leads him to no small number of new relations. Reading \Sp{Piola}'s paper acquainted me with the methods \Sp{Lagrange} used and the investigations \Sp{Piola} carried further, and I then found it easy to give my earlier results a more general and simpler form, in which I venture to present them in this paper. I first derive the general equations for any system of lenses from the familiar formula for a single lens by forming a continued fraction and using the known properties of continued fractions. This derivation appears to be new, and its simplicity may perhaps recommend it. With the relations thus found, I then make several comparisons between single lenses and systems composed of them that seem to me new. These show that the phenomena in the latter are governed entirely by the laws that hold in the former. A separate section at the end is devoted to \Sp{telescopes}, a remarkable special kind of system of lenses.

\NFolio{MB4}{480}I have not thought it necessary to add figures, although I have very often used letters to designate individual points. All I need add on this score is that whenever a line segment is expressed by the two letters at its endpoints, the order of those letters must be taken into account throughout. Thus if \(A\), \(B\), \(C\), \(\ldots\) are points placed arbitrarily on a straight line, we always have
\[AB+BA=0,\quad AB+BC=AB-CB=AC\]
etc.

\ShortRule
\SecKey{10-s1}§ 1. Imagine a system of \(n\) lenses whose axes lie on one and the same straight line. Call the lens the ray strikes first the first lens, the one immediately following it the second, and so on. Let
\[P_1,\ P_2,\ P_3,\ \ldots\ P_n\]
be, in this order, the centers of the lenses on the common axis.

Let \(A\) further be the meeting point of the rays incident on the first lens. Depending on whether \(A\) lies in front of or behind the lens, the rays either actually issue from \(A\) or strike the lens in such a way that they would meet at \(A\) were it not for the intervening lens. Let \(A_1\) be their meeting point after refraction by the first lens, so that they either actually converge toward \(A_1\) or diverge as though they came from a point \(A_1\) in front of the lens. In the same way, let \(A_2\), \(A_3\), \(\ldots\) \(A_n\) be the meeting points of the rays after refraction by the second, third, \(\ldots\) \(n\)th lens. To begin with, we will assume that the point \(A\), and with it all the others \(A_1\), \(\ldots\) \(A_n\), lies on the axis itself.

The problem to solve is now the following.

\emph{The system of lenses is given, that is, their distances from one another and their focal lengths. For an arbitrary position on the axis of the meeting point \(A\) of the rays incident on the first lens, find where they meet, \(A_n\), after refraction by the last lens.}

\SecKey{10-s2}§ 2. Let the distances between the lenses be
\[P_1P_2=h_1,\quad P_2P_3=h_2,\quad \ldots\quad P_{n-1}P_n=h_{n-1}\]
\NFolio{MB4}{481}and the reciprocals of their focal lengths, positive for convex lenses and negative for concave ones, be
\[g_1,\ g_2,\ g_3,\ \cdots\ g_n.\]
Finally, let
\[\begin{array}{llll} AP_1=a_1, & A_1P_2=a_2, & \ldots & A_{n-1}P_n=a_n, \\ P_1A_1=b_1, & P_2A_2=b_2, & \ldots & P_nA_n=b_n, \end{array}\]
where these line segments are to be taken as positive or negative according as the order of the two letters designating their endpoints in their expressions (for instance, \(P_2\) following \(A_1\) in the expression \(A_1P_2=a_2\)) agrees with or is opposite to the direction of the light. Thus \(h_1\), \(h_2\), \(\ldots\) \(h_{n-1}\) are all positive.

To find, as the problem requires, the \(b_n\) corresponding to any \(a_1\) from the given \(h_1\), \(h_2\), \(\ldots\) and \(g_1\), \(g_2\), \(\ldots\), we must solve the equations
\[\begin{array}{c} \frac{1}{a_1}+\frac{1}{b_1}=g_1, \\[7pt] \frac{1}{a_2}+\frac{1}{b_2}=g_2, \\[7pt] \frac{1}{a_3}+\frac{1}{b_3}=g_3, \\[7pt] \ldots \\ \frac{1}{a_n}+\frac{1}{b_n}=g_n, \end{array}\quad \begin{array}{c} b_1+a_2=h_1, \\ b_2+a_3=h_2, \\ \ldots \\ b_{n-1}+a_n=h_{n-1}, \end{array}\]
of which those on the right are self-evident and those on the left are familiar from elementary dioptrics. Starting from any given \(a_1\), we can use them to calculate \(b_1\), \(a_2\), \(b_2\), \(a_3\), \(b_3\), \(\ldots\) \(b_{n-1}\), \(a_n\) in turn, and so finally \(b_n\) itself. But this rather lengthy calculation would have to be repeated for each new choice of \(a_1\), and yet the values of \(b_1\), \(a_2\), \(\ldots\) \(a_n\) need not be known beyond this, at least in general. So we will try to derive an equation between \(a_1\) and \(b_n\) directly by eliminating those quantities.

\SecKey{10-s3}§ 3. From the equations above it follows that
\[b_1=\frac{1}{g_1-\frac{1}{a_1}}\]
\NFolio{MB4}{482}\[\begin{aligned} b_2&=\frac{1}{g_2-\frac{1}{a_2}}=\frac{1}{g_2-\frac{1}{h_1-b_1}}=\frac{1}{g_2-\frac{1}{h_1-\frac{1}{g_1-\frac{1}{a_1}}}} \\ b_3&=\frac{1}{g_3-\frac{1}{h_2-b_2}}=\frac{1}{g_3-\frac{1}{h_2-\frac{1}{g_2-\frac{1}{h_1-\frac{1}{g_1-\frac{1}{a_1}}}}}} \end{aligned}\]
etc. The nature of continued fractions makes it easy to see that if we form the expressions
\[\begin{aligned}{} [a,\ b]&=ab-1, \\{} [a,\ b,\ c]&=[a,\ b]\,c-a, \\{} [a,\ b,\ c,\ d]&=[a,\ b,\ c]\,d-[a,\ b], \\{} [a,\ b,\ c,\ d,\ e]&=[a,\ b,\ c,\ d]\,e-[a,\ b,\ c], \end{aligned}\]
etc. from the elements \(a\), \(b\), \(c\), \(d\), \(\ldots\) and likewise set
\[\begin{aligned}{} [b,\ c]&=bc-1, \\{} [b,\ c,\ d]&=[b,\ c]\,d-b, \end{aligned}\]
etc., then the continued fraction is
\[\frac{1}{a-\frac{1}{b-\frac{1}{c-\text{etc.}\frac{}{-\frac{1}{k}}}}}=\frac{[b,\ c,\ \ldots\ k]}{[a,\ b,\ c,\ \ldots\ k]}.\]

These expressions also have two properties that are not difficult to prove, namely that
\[[a,\ b,\ \ldots\ i]\,[b,\ c,\ \ldots\ i,\ k]-[a,\ b,\ \ldots\ i,\ k]\,[b,\ c,\ \ldots\ i]=1\]
and that
\[[a,\ b,\ \ldots\ i,\ k]=[k,\ i,\ \ldots\ b,\ a]\]
so the elements can also be taken in reverse order without changing the value of the expression\Fn{Cf. \Sp{Euler}, \emph{Specimen algorithmi singularis} in \emph{Nov. Comment. Petropol.}, vol. IX.}.

\NFolio{MB4}{483}Accordingly, we now have
\[\begin{aligned} b_1&=\frac{a_1}{[g_1,\ a_1]}, \\ b_2&=\frac{[h_1,\ g_1,\ a_1]}{[g_2,\ h_1,\ g_1,\ a_1]}, \\ b_3&=\frac{[h_2,\ g_2,\ h_1,\ g_1,\ a_1]}{[g_3,\ h_2,\ g_2,\ h_1,\ g_1,\ a_1]}, \end{aligned}\]
and in general
\[\begin{aligned} b_n&=\frac{[h_{n-1},\ g_{n-1},\ h_{n-2},\ \ldots\ h_1,\ g_1,\ a_1]}{[g_n,\ h_{n-1},\ g_{n-1},\ h_{n-2},\ \ldots\ h_1,\ g_1,\ a_1]} \\ &=\frac{[h_{n-1},\ \ldots\ h_1,\ g_1,]\,a_1-[h_{n-1},\ \ldots\ h_1]}{[g_n,\ h_{n-1}\ \ldots\ h_1,\ g_1]\,a_1-[g_n,\ h_{n-1}\ \ldots\ h_1]} \\ &=\frac{[g_1,\ \ldots\ h_{n-1}]\,a_1-[h_1,\ \ldots\ h_{n-1}]}{[g_1,\ \ldots\ h_{n-1},\ g_n]\,a_1-[h_1,\ \ldots\ h_{n-1},\ g_n]}. \end{aligned}\]

If then, to retain \Sp{Lagrange}'s notation, we set
\[\begin{array}{ll}{} [g_1,\ h_1,\ \ldots\ h_{i-1}]=H_i; & -[h_1,\ g_2,\ \ldots\ h_{i-1}]=L_i, \\ {[g_1,\ h_1,\ \ldots\ g_{i-1}]}=M_i; & -[h_1,\ g_2,\ \ldots\ g_{i-1}]=N_i, \end{array}\]
we get
\[b_n=\frac{H_na_1+L_n}{M_{n+1}a_1+N_{n+1}}\]
from which we can easily find the corresponding \(b_n\) for every given \(a_1\) once we have calculated the four quantities \(H_n\), \(\ldots\) \(N_{n+1}\), which depend solely on the structure of the system of lenses.

\SecKey{10-s4}§ 4. The four quantities \(H_n\), \(\ldots\) \(N_{n+1}\) can easily be calculated in several ways, of which the following two may be the best.

We have
\[H_{i+1}=[g_1,\ \ldots\ h_{i-1},\ g_i,\ h_i]=[g_1,\ \ldots\ h_{i-1},\ g_i]\,h_i-[g_1,\ \ldots\ h_{i-1}]\]
that is,
\[H_{i+1}=h_iM_{i+1}-H_i\]
and likewise
\[\begin{aligned} L_{i+1}&=h_iN_{i+1}-L_i, \\ M_{i+1}&=g_iH_i-M_i, \\ N_{i+1}&=g_iL_i-N_i. \end{aligned}\]

\NFolio{MB4}{484}Hence for a system of two lenses we have
\[\begin{gathered} H_2=[g_1,\ h_1]=g_1h_1-1,\quad L_2=-[h_1]=-h_1, \\ M_3=g_2H_2-M_2,\quad \text{where}\quad M_2=[g_1]=g_1, \\ N_3=-[h_1,\ g_2]=1-h_1g_2; \end{gathered}\]
for a system of three lenses,
\[\begin{array}{ll} H_3=h_2M_3-H_2, & L_3=h_2N_3-L_2, \\ M_4=g_3H_3-M_3, & N_4=g_3L_3-N_3, \end{array}\]
and so on. Notice also that working backward with these formulas gives
\[\begin{gathered} H_1=h_1M_2-H_2=1,\quad M_1=g_1H_1-M_2=0, \\ N_2=g_2L_2-N_3=-1,\quad L_1=h_1N_2-L_2=0, \\ N_1=g_1L_1-N_2=1 \end{gathered}.\]

\SecKey{10-s5}§ 5. There is another way to calculate the values of \(H\), \(\ldots\) \(N\), which \Sp{Piola} develops in the paper mentioned at the beginning, though in a different way from the one I will now use. We have
\[\begin{aligned} H_{i+1}&=[h_i,\ g_i,\ h_{i-1},\ \ldots\ g_2,\ h_1,\ g_1] \\ &=\frac{[h_i,\ g_i,\ \ldots\ g_1]}{[g_i\ \ldots\ g_1]}\cdot\frac{[g_i,\ h_{i-1},\ \ldots\ g_1]}{[h_{i-1},\ \ldots\ g_1]}\ldots\frac{[g_2,\ h_1,\ g_1]}{[h_1,\ g_1]}\cdot\frac{[h_1,\ g_1]}{g_1}\cdot g_1 \\ &=(h_i,\ g_i,\ \ldots\ g_1)\,(g_i,\ h_{i-1},\ \ldots\ g_1)\ldots(g_2,\ h_1,\ g_1)\,(h_1,\ g_1)\,g_1, \end{aligned}\]
if we set the quotient
\[\frac{[a,\ b,\ c,\ \ldots\ k]}{[b,\ c,\ \ldots\ k]}=(a,\ b,\ c,\ \ldots\ k).\]
But by \Go{en-10-s3}{§ 3} this quotient equals the continued fraction
\[a-\frac{1}{b-\frac{1}{c-\text{etc.}}},\]
so
\[(a,\ b,\ c,\ \ldots\ k)=a-\frac{1}{(b,\ c,\ \ldots\ k)}\]
From this each of the factors into which we have resolved \(H_i\) is very easy to calculate from the one immediately before it. Specifically,
\[(h_1,\ g_1)=h_1-\frac{1}{g_1},\quad (g_2,\ h_1,\ g_1)=g_2-\frac{1}{(h_1,\ g_1)},\text{ etc.}\]

\NFolio{MB4}{485}Thus if we set
\[h_1-\frac{1}{g_1}=\alpha,\quad g_2-\frac{1}{\alpha}=\beta,\quad h_2-\frac{1}{\beta}=\gamma,\quad g_3-\frac{1}{\gamma}=\delta,\text{ etc.}\]
we get
\[H_2=\alpha g_1,\quad H_3=\gamma\beta\alpha g_1,\quad \text{etc.}\]

Omitting the first factor of \(H_{i+1}\) gives \(M_{i+1}\), and so
\[M_2=g_1,\quad M_3=\beta\alpha g_1,\quad \text{etc.}\]

Similarly, we find
\[\begin{gathered} -N_3=\mu h_1,\quad -N_4=\pi\nu\mu h_1,\quad \text{etc.} \\ -L_2=h_1,\quad -L_3=\nu\mu h_1,\quad -L_4=\varrho\pi\nu\mu h_1,\text{ etc.}, \end{gathered}\]
if we set
\[g_2-\frac{1}{h_1}=\mu,\quad h_2-\frac{1}{\mu}=\nu,\quad g_3-\frac{1}{\nu}=\pi,\quad \text{etc.}\]

\SecKey{10-s6}§ 6. Until now we have placed the meeting point of the rays before refraction by the first lens on the axis itself. Let us now take it off the axis and call it \(C\). With it, all the other meeting points, which we may call
\[C_1,\ C_2,\ \ldots\ C_n\]
in order, will also be off the axis. The points \(C\) and \(C_1\) lie on a straight line with \(P_1\), the points \(C_1\) and \(C_2\) on a straight line with \(P_2\), and so on (by the familiar proposition of dioptrics that the object, the image, and the center of the lens always lie on one straight line). Assume further that \(C\) is as far from the first lens as \(A\), so that \(CA\) is perpendicular to the axis. Then \(A_1C_1\), \(A_2C_2\), and so on, will also be perpendicular to the axis. Call these perpendiculars \(AC\), \(A_1C_1\), \(\ldots\) \(A_nC_n\) respectively \(c\), \(c_1\), \(c_2\), \(\ldots\) \(c_n\). They all lie in a plane through the axis and are to be taken as positive or negative according as they lie on one side of the axis or the other in that plane.

To solve the problem completely, we must find from the position of \(C\) determined by \(a_1\) and \(c\) the position of \(C_n\) determined by \(b_n\) and \(c_n\) (or, what amounts to the same thing, from the position and size of the object \(AC\) the position and size of the \NFolio{MB4}{486}image \(A_nC_n\) formed by all the lenses). It remains only to show how \(c_n\) depends on \(a_1\) and \(c\), since we already know how \(a_1\) and \(b_n\) are related.

\SecKey{10-s7}§ 7. Since \(AC\) and \(A_1C_1\) are parallel and \(AA_1\) and \(CC_1\) intersect at \(P_1\), we have
\[AC:A_1C_1=AP_1:A_1P_1=AP_1:-P_1A_1,\]
that is,
\[c:c_1=a_1:-b_1\text{ and likewise }c_1:c_2=a_2:-b_2\]
etc. Combining all these \(n\) ratios gives
\[\frac{c}{c_n}=(-1)^{n}\frac{a_1a_2\ldots a_n}{b_1b_2\ldots b_n}.\]

In general, however, we have (\Go{en-10-s3}{§ 3})
\[b_i=\frac{H_ia_1+L_i}{M_{i+1}a_1+N_{i+1}}\]
hence
\[\begin{aligned} a_{i+1}=h_i-b_i&=\frac{(h_iM_{i+1}-H_i)a_1+h_iN_{i+1}-L_i}{M_{i+1}a_1+N_{i+1}} \\ &=\frac{H_{i+1}a_1+L_{i+1}}{M_{i+1}a_1+N_{i+1}} \end{aligned}\]
(\Go{en-10-s4}{§ 4}), and likewise
\[a_i=\frac{H_ia_1+L_i}{M_ia_1+N_i}\]
hence
\[\frac{a_i}{b_i}=\frac{M_{i+1}a_1+N_{i+1}}{M_ia_1+N_i}\]
and likewise
\[\frac{a_{i-1}}{b_{i-1}}=\frac{M_ia_1+N_i}{M_{i-1}a_1+N_{i-1}}\]
and so on. Consequently
\[\frac{a_i}{b_i}\cdot\frac{a_{i-1}}{b_{i-1}}\cdots\frac{a_1}{b_1}=\frac{M_{i+1}a_1+N_{i+1}}{M_1a_1+N_1}=M_{i+1}a_1+N_{i+1}\]
since \(M_1=0\) and \(N_1=1\) (\Go{en-10-s4}{§ 4}). This gives
\[c_n=\frac{(-1)^{n}c}{M_{n+1}a_1+N_{n+1}}\]
so that if the denominator of this expression has already been calculated for \(b_n\), we get the value of \(c_n\) at once. Its sign tells us whether the image is upright or inverted, according as it is positive or negative.

\SecKey{10-s8}\NFolio{MB4}{487}§ 8. Although finding the position and size of the image is far more complicated in a system of several lenses than with a single lens, some very remarkable analogies can be drawn between what happens with one lens and what happens with several in combination. These make the laws that hold in such a system very easy to survey.

Let \(P\) be the center of a lens, \(A\) the position of the object on its axis, and \(B\) that of the image. If we set
\[AP=a,\quad PB=b,\quad \text{the \Sp{focal length} of the lens equal to }f\]
then
\[\frac{1}{a}+\frac{1}{b}=\frac{1}{f},\text{ or }(a+b)f=ab\]
that is,
\[(a-f)(b-f)=f^{2}\]
and \(a:b\) equals the ratio of the diameters of the object and the image. Now set
\[\alpha=a-f,\quad \beta=b-f\]
and on eliminating \(a\) and \(b\) we find
\[\alpha\beta=f^{2}\text{ and }a:b=\alpha:f=f:\beta=\sqrt{\alpha}:\sqrt{\beta}.\]

Accordingly, choose two points \(F\) and \(G\) on the axis such that \(FP=PG=f\), so that \(F\) and \(G\) are the two focal points, with \(F\) on the side of the lens receiving the light, or the front, and \(G\) on the back, or the other way round, according as \(f\) is positive or negative, that is, the lens is convex or concave. Then
\[AF=AP-FP=a-f=\alpha\]
and
\[GB=PB-PG=b-f=\beta\]
hence
\[AF\cdot GB=f^{2}\]
and
\[AP:PB=AF:FP=PG:GB=\sqrt{AF}:\sqrt{GB}.\]

Since \(AF=0\) gives \(GB=\infty\) and \(GB=0\) gives \(AF=\infty\), let us call the position \(F\), where the object must lie for the image to be infinitely far away, the \Sp{first focal point}, and the position \(G\) of the image when the object is infinitely far away the \Sp{second focal point}. Then the formulas we found can be expressed in the following proposition.

\NFolio{MB4}{488}\emph{The mean proportional between the distance of the object from the first focal point and that of the image from the second is equal to the focal length. And} (since \(AF\) and \(GB\) must be either both positive or both negative) \emph{the image lies to the right of the second focal point when the object lies to the left of the first, and vice versa. The diameters of the object and image are also in the ratio of the square roots of these distances.}

\SecKey{10-s9}§ 9. Now this proposition also applies word for word to any system of \Sp{several} lenses. To show this, let us first try to put the relation between \(a_1\) and \(b_n\) in \Go{en-10-s3}{§ 3} in the form \(\alpha\beta=f^{2}\). To this end, let
\[a_1=p+\alpha,\quad b_n=q+\beta\]
where \(\alpha\) and \(\beta\), like \(a_1\) and \(b_n\), vary with the position of the object and image, and \(p\) and \(q\) are quantities that depend on the structure of the system and are therefore constant. Substituting these values for \(a_1\) and \(b_n\) in the relation in question,
\[M_{n+1}a_1b_n-H_na_1+N_{n+1}b_n=L_n\]
gives
\[\begin{gathered} M_{n+1}\alpha\beta+(M_{n+1}q-H_n)\alpha+(M_{n+1}p+N_{n+1})\beta= \\ =L_n-M_{n+1}pq+H_np-N_{n+1}q. \end{gathered}\]

Accordingly, if we choose \(p\) and \(q\) so that
\[M_{n+1}p+N_{n+1}=0\text{ and }M_{n+1}q-H_n=0\]
our equation reduces to
\[M_{n+1}\alpha\beta=L_n+H_np\]
and after eliminating \(p\) becomes
\[\begin{gathered} M_{n+1}^{2}\alpha\beta=L_nM_{n+1}-H_nN_{n+1} \\ =-[h_1,\ \ldots\ h_{n-1}][g_1,\ h_1,\ \ldots\ h_{n-1},\ g_n]+[g_1,\ h_1,\ \ldots\ h_{n-1}][h_1,\ \ldots\ h_{n-1},\ g_n] \\ =1 \end{gathered}\]
(\Go{en-10-s3}{§ 3}), or
\[\alpha\beta=f^{2},\quad \text{if}\quad \frac{1}{M_{n+1}}=f.\]
If then, as in \Go{en-10-s1}{§ 1}, \(P_1\) and \(P_n\) designate the centers of the first and last lenses, and we take along the axis
\[FP_1=p=-\frac{N_{n+1}}{M_{n+1}},\quad P_nG=q=\frac{H_n}{M_{n+1}}\]
\NFolio{MB4}{489}then
\[\begin{gathered} AF=AP_1-FP_1=a_1-p=\alpha, \\ GA_n=P_nA_n-P_nG=b_n-q=\beta, \end{gathered}\]
hence
\[AF\cdot GA_n=f^{2}.\]

Let us again call \(F\) and \(G\) the \Sp{first} and \Sp{second focal point}, these being the two points at which the object and image respectively lie when the other is infinitely far away. Then \emph{for every system of lenses the mean proportional between the distances of the object and the image from the first and the second focal point, respectively, has a constant length \(=f\)}. As before, this is called \Sp{the focal length of the system}, and its reciprocal
\[=g=[g_1,\ h_1,\ \ldots\ h_{n-1},\ g_n].\]

As for the ratio between the diameters of the object and the image, it (\Go{en-10-s7}{§ 7})
\[\begin{aligned} =(-1)^{n}c:c_n&=M_{n+1}a_1+N_{n+1}:1 \\ &=M_{n+1}(\alpha+p)+N_{n+1}:1 \\ &=M_{n+1}\alpha:1,\quad \text{since}\quad M_{n+1}p+N_{n+1}=0, \\ &=\alpha:f=f:\beta=\sqrt{\alpha}:\sqrt{\beta} \\ &=\sqrt{AF}:\sqrt{GA_n}, \end{aligned}\]
just as for the single lens in the preceding section.

From these formulas it is easy to get an overall picture of how the image travels and changes in size as the object is moved along the axis. Let \(X\) and \(Y\) be two infinitely distant points on the axis, \(X\) lying toward the side from which the light comes and \(Y\) toward the side to which it goes. Now if the object \(A\) is at \(X\), the image \(B\) (in place of \(A_n\)) is at \(G\) and is infinitely small. If \(A\) is then moved from \(X\) to \(F\), \(B\) goes from \(G\) to \(Y\) with an ever-growing diameter, becoming infinitely large there. Then \(B\) takes a leap through infinity from \(Y\) to \(X\), reverses its orientation, and goes back from \(X\) to \(G\) with decreasing velocity and decreasing diameter, while \(A\) is carried on from \(F\) to \(Y\).

\NFolio{MB4}{490}Admittedly, by far the greater part of this latter path of \(A\), where \(A\) is behind the first lens (and perhaps part of the former path of \(A\) too, if \(F\) lies behind the first lens), is not directly possible, since the rays coming from \(A\) are to strike the first lens first as they travel from \(X\) to \(Y\). But it is clear how we can meet this seeming impossibility. We have only to use other lenses, or even mirrors, to make the rays from the object placed in front of the first lens fall on it while converging. They would meet only behind the first lens to form an image, which now takes the place of the object. Notice also the general law easily drawn from what precedes, that the object and the image always move along the axis in the same direction.

\SecKey{10-s10}§ 10. Besides the two focal points \(F\), \(G\), every system of lenses has four other remarkable points\Fn{As is well known, the fundamental points introduced here for which \(c=c_n\) were called \Sp{principal points} by \Sp{Gauss} (\emph{Dioptrische Untersuchungen}, p. 13, 1841). The points for which \(c=-c_n\), on the other hand, are not identical with the \Sp{nodal points} of \Sp{Listing and Moser} (\emph{Beitrag zur physiologischen Optik}\Qm{38}, p. 10, 1845, \emph{Dove's Repertorium}, vol. V, p. 372, 1844). Ed. note.}\Qt{38}{``Contribution to Physiological Optics''}. I will call them \(Q\), \(Q'\), \(R\), \(R'\). They lie in pairs at a distance equal to the focal length of the system from the two focal points, so that
\[Q'F=FQ=RG=GR'=f.\]

Since then
\[QF\cdot GR=Q'F\cdot GR'=f^{2}\]
it follows from \Go{en-10-s9}{§ 9} that \(R\) and \(R'\) are the positions of the image when the object is at \(Q\) and \(Q'\), respectively. In both cases the image is the same size as the object, but it is upright in one and inverted in the other. For when the object is at \(Q\) we have
\[c:c_n=(-1)^{n}(\alpha=QF):f=(-1)^{n+1}:1\]
and when it is at \(Q'\) we have
\[c:c_n=(-1)^{n}Q'F:f=(-1)^{n}:1.\]
Thus when the object is at \(Q\) (\(Q'\)), the image is upright or inverted according as the number of lenses is odd or even (even or odd).

To find any two corresponding positions of the object \(A\) and the image \(B\) from their distances from these points, \NFolio{MB4}{491}we have
\[f^{2}=AF\cdot GB=(AQ+QF)(GR+RB)=(AQ-f)(RB-f)\]
from which
\[\frac{1}{AQ}+\frac{1}{RB}=\frac{1}{f}\]
follows. Likewise for \(Q'\) and \(R'\) we get
\[\frac{1}{Q'A}+\frac{1}{BR'}=\frac{1}{f}.\]
The first of these two equations further gives
\[\frac{AQ}{RB}=\frac{AQ-f}{f}=\frac{AF}{f}\]
and the second gives
\[\frac{Q'A}{BR'}=-\frac{AF}{f}\]
hence
\[\frac{AQ}{RB}=-\frac{Q'A}{BR'}=\frac{\alpha}{f}=\frac{(-1)^{n}c}{c_n}\]
and
\[\frac{QA}{AQ'}=-\frac{RB}{BR'}.\]

Thus the line segments \(QQ'\) and \(RR'\), the former divided by the object and the latter by the image, are divided in ratios whose values are equal and opposite. So when the object lies inside or outside \(QQ'\), the image lies outside or inside \(RR'\), respectively. Further, the diameters of the object and image are in the ratio of their respective distances from \(Q\) and \(R\), or from \(Q'\) and \(R'\).

With only one lens, since \(FG=2f\) here, the points \(Q\) and \(R\) coincide with the center \(P\) of the lens. Writing \(P\) for both \(Q\) and \(R\) above, then, we get the formulas already familiar from elementary dioptrics,
\[\begin{gathered} \frac{1}{AP}+\frac{1}{PB}\left(=\frac{1}{Q'A}+\frac{1}{BR'}\right)=\frac{1}{f}, \\ -\frac{c}{c_1}=\frac{AP}{PB}=-\frac{Q'A}{BR'}, \end{gathered}\]
where
\[Q'P=PR'=2f.\]

We see, then, how these formulas too, which hold only for a single lens, can be extended to any system of lenses.

\ShortRule
\NFolio{MB4}{492}\Head{\HeadMark{10-h1809}{On Telescopes}On Telescopes}
\SecKey{10-s11}§ 11. Here a telescope is to mean, in general, a system of lenses in which rays incident in parallel on the first lens also emerge in parallel from the last. Equivalently, for an infinitely distant object the image is also infinitely distant, so both focal points of the system are infinitely far away, hence the focal length \(f\) is infinitely large and \(M_{n+1}=0\). And indeed, the general equation between \(a_1\) and \(b_n\) (\Go{en-10-s3}{§ 3}) becomes, when \(M_{n+1}=0\),
\[b_n=\frac{H_na_1+L_n}{N_{n+1}}\]
in which \(a_1=\infty\) also gives \(b_n=\infty\). \emph{The equation}
\[M_{n+1}=0\]
\emph{is therefore the necessary and sufficient condition for a system of lenses to serve as a telescope.}

\SecKey{10-s12}§ 12. For a telescope, then, the equation between the elements \(a_1\) and \(b_n\) that determine the positions of the object and its image is of the first degree, or linear. For any other system of lenses it was of the second degree, or, to put it more precisely, hyperbolic, since the equation between these elements (\(a_1\) and \(b_n\) in \Go{en-10-s3}{§ 3}, or \(\alpha\) and \(\beta\) in \Go{en-10-s9}{§ 9}, or \(AQ\) and \(RB\) in \Go{en-10-s10}{§ 10}), taken as abscissa and ordinate, was that of a hyperbola.

So if we imagine the object moving along the axis, the velocity of the image in the telescope is proportional to that of the object. For if \(A\) and \(B\), \(A'\) and \(B'\), are two pairs of corresponding positions of object and image, we have
\[\begin{aligned} N_{n+1}\cdot P_nB&=H_n\cdot AP_1+L_n, \\ N_{n+1}\cdot P_nB'&=H_n\cdot A'P_1+L_n, \end{aligned}\]
and hence, after subtracting the lower equation from the upper,
\[N_{n+1}\cdot B'B=H_n\cdot AA'\]
or
\[AA':BB'=-N_{n+1}:H_n=N_{n+1}^{2}:1=1:H_n^{2}\]
\NFolio{MB4}{493}since the equation of \Go{en-10-s9}{§ 9},
\[L_nM_{n+1}-H_nN_{n+1}=M_{n+1}^{2}f^{2}=1\]
becomes
\[-H_nN_{n+1}=1\]
for the telescope. From this we see at the same time that in a telescope, just as in a system of lenses in general (\Go{en-10-s9}{§ 9}), the object and image always move in the same direction.

The same ratio also holds between the distances of the object and the image from the telescope if one, and hence the other, is infinitely far away. For the more these distances increase, the closer we come to
\[N_{n+1}:H_n=AP_1:P_nB=AD:DB=AD:-BD\]
and therefore to
\[AD:BD=N_{n+1}^{2}:1=1:H_n^{2}\]
where \(D\) designates any point in or near the telescope itself.

\SecKey{10-s13}§ 13. For the telescope, the equation between the diameters of the object and the image (\Go{en-10-s7}{§ 7}) becomes
\[N_{n+1}c_n=(-1)^{n}c\]
from which we conclude \emph{that however far the object may be from the telescope, its image always retains the same size.}

If the object and image are infinitely far away, the ratio of their \Sp{apparent} diameters
\[=\frac{c}{AD}:\frac{c_n}{BD}=\frac{c}{c_n}\cdot\frac{BD}{AD}=\frac{N_{n+1}}{(-1)^{n}}\cdot\frac{1}{N_{n+1}^{2}}=1:(-1)^{n}N_{n+1}.\]

If, then, the absolute value of \(N_{n+1}\) is greater than 1, the telescope will show distant objects clearly and also magnified, as its practical purpose requires, with the magnification given by the number \(N_{n+1}\). The image is upright or inverted according as, for an even (odd) number of lenses, \(N_{n+1}\) is found to be positive or negative (negative or positive).

If by \Sp{magnification} in the broader sense we mean the value of the ratio of the apparent diameters of the image and the object when both are infinitely far away, we can sum up what precedes in the following proposition.

\NFolio{MB4}{494}\emph{The velocity of the object divided by the velocity of the image equals the square of the magnification when both velocities are measured along the axis of the telescope. But when they are measured in a direction perpendicular to the axis, this quotient equals the magnification itself.} Or again,

\emph{The diameter of the object divided by the diameter of the image gives the square of the magnification if both diameters are parallel to the axis, and the magnification itself if the diameters perpendicular to the axis are taken.}

There is scarcely any need to point out that the diameters meant above are only those perpendicular to the axis, since those alone can be seen clearly. Thus although the image diameter is always smaller than the object diameter by a factor of \(N_{n+1}\), even when the object is very far away, in this case the former nevertheless appears \(N_{n+1}\) times as large as the latter, because the distance of the image is then smaller than that of the object by a factor of \(N_{n+1}^{2}\).

The proposition that the diameter of the object divided by that of the image gives the magnification is also the principle behind the \Sp{Auzometer} invented by \Sp{Adams}, in which the objective lens itself, or rather its mount, serves as the object.\Fn{In \Sp{Gehler's} \emph{Physikalischen Wörterbuche}, under \Sp{Auzometer}, there is a small error in the explanation of the principle on which the instrument rests, and it has passed into the \Sp{new} edition of the dictionary as well. In the case of the astronomical telescope with two lenses, the only one considered in the explanation of the principle there, the image of the objective mount is said to fall on the eyepiece itself. Yet, as is also remarked there later, it falls where the eye normally has to be placed.}

\SecKey{10-s14}§ 14. We have shown above how the principal properties of an arbitrary system of lenses are quite analogous to those that every single convex or concave lens already has. From the position and size of the object, the position and size of its image can be found by means of the focal length and the focal points, using the same formulas for single lenses and for entire systems. In the same way, the special case we are considering now, in which the system has an infinitely large focal length, will also have its counterpart among single lenses, namely a lens with an equally infinite focal length, that is, a piece of glass whose two sides are parallel. The telescope therefore has the same place among systems of lenses as this glass has among single lenses. Just as in a \NFolio{MB4}{495}telescope the image is of the same size at every position of the object and moves uniformly when the object is moved through equal distances, the very same properties are found in the glass with parallel sides, since the image and object always coincide here, so the magnification \(=1\).

Notice also that it is impossible to construct a telescope out of concave lenses alone. For if \(g_1\), \(g_2\), \(g_3\), \(\ldots\) are all negative (\(h_1\), \(h_2\), \(\ldots\) are by their nature always positive), then the formulas in \Go{en-10-s4}{§ 4} as well as in \Go{en-10-s5}{§ 5} give \(M_2\) negative, \(M_3\) positive, \(M_4\) negative, and so on alternately. Thus \((-1)^{n}M_{n+1}\) is always positive and never zero.

\SecKey{10-s15}§ 15. For completeness, it remains to show how to find the lens apertures required for a given field of view of a telescope and the best position for the eye. To this end, let us first look more closely, in a system of lenses in general, at the path of a ray that meets the axis at \(A\) before refraction by the first lens. Let this ray meet the \(1\)st, \(2\)nd, \(\ldots\) \(n\)th lenses at \(S_1\), \(S_2\), \(\ldots\) \(S_n\), respectively.

Since all the rays issuing from the point \(A\) on the axis have the point \(A_1\) on the axis as their meeting point after refraction by the first lens, \(S_1S_2\) must also pass through \(A_1\), since \(S_1S_2\) is the path of our ray from \(A\) immediately after it passes through the first lens. For similar reasons \(S_2\) and \(S_3\) must lie on a straight line with \(A_2\), and so on, and after refraction by the last lens the ray will meet the axis at \(A_n\). Thus if the parallel line segments \(P_1S_1\), \(P_2S_2\), \(P_3S_3\), \(\ldots\) are taken as positive or negative according as the points \(S_1\), \(S_2\), \(S_3\), \(\ldots\) lie on one side of the axis or the other, we must have
\[P_1S_1:P_2S_2=A_1P_1:A_1P_2=-P_1A_1:A_1P_2\]
and so, if we also set
\[P_1S_1=s_1,\quad P_2S_2=s_2,\quad \text{etc.}\]
we get
\[s_1:s_2=-b_1:a_2\]
and likewise
\[s_2:s_3=-b_2:a_3,\quad \text{and so on up to}\quad s_{n-1}:s_n=-b_{n-1}:a_n.\]

\NFolio{MB4}{496}Multiplying these \(n-1\) proportions together gives
\[s_1:s_n=(-1)^{n-1}b_1b_2\ldots b_{n-1}:a_2a_3\ldots a_n\]
and
\[\begin{aligned} b_ns_1:a_1s_n&=(-1)^{n-1}b_1\ldots b_n:a_1\ldots a_n \\ &=(-1)^{n-1}:M_{n+1}a_1+N_{n+1} \end{aligned}\]
(\Go{en-10-s7}{§ 7}). If we further substitute for \(b_n\) its value from \Go{en-10-s3}{§ 3}, we get
\[(-1)^{n-1}a_1s_n=(H_na_1+L_n)s_1\]
from which, given \(a_1\) and \(s_1\), we can find the values of \(s_2\), \(s_3\), \(\ldots\) \(s_n\) independently of one another simply by taking \(n\) in turn \(=2\), \(3\), \(\ldots\).

Finally, let
\[t,\quad t_1,\quad t_2,\quad \ldots\quad t_{n-1},\quad t_n\]
be the angles made with the axis by the portions
\[AS_1,\quad S_1S_2,\quad S_2S_3,\quad \ldots\quad S_{n-1}S_n,\quad S_nA_n\]
of the ray. Let each angle, say \(t_1\), be positive or negative according as the line \(S_1S_2\), extended straight beyond \(S_2\), diverges from the axis toward \Sp{the} side on which the positive or negative \(s\) lie. Then, because these angles are small,
\[\begin{gathered} t=\frac{P_1S_1}{AP_1}=\frac{s_1}{a_1},\quad t_1=\frac{P_1S_1}{A_1P_1}=\frac{P_2S_2}{A_1P_2}=-\frac{s_1}{b_1}=\frac{s_2}{a_2}, \\ t_2=-\frac{s_2}{b_2}=\frac{s_3}{a_3},\quad \text{etc.},\quad t_{n-1}=-\frac{s_{n-1}}{b_{n-1}}=\frac{s_n}{a_n},\quad t_n=-\frac{s_n}{b_n}, \end{gathered}\]
and substituting the resulting values of \(a_1\) and \(b_n\) in the equations above gives
\[\begin{aligned} (-1)^{n}t_n&=M_{n+1}s_1+N_{n+1}t, \\ (-1)^{n-1}s_n&=H_ns_1+L_nt. \end{aligned}\]

For the telescope, the first of these two formulas becomes
\[(-1)^{n}t_n=N_{n+1}t\]
which shows that parallel rays that cross the axis at an angle \(=t\) before entering the first lens emerge parallel again after the last refraction, making an angle \(=N_{n+1}t\) with the axis, so that \(N_{n+1}\) is the magnification, as was already shown in a different way in \Go{en-10-s13}{§ 13}.

\NFolio{MB4}{497}The second formula tells us that if the ray that crosses the axis at an angle \(=t\) \Sp{before} entering the first lens and strikes this lens at a distance \(=s_1\) from the axis is also to be able to meet the other lenses, the radii of the second, third, and subsequent lenses must be at least
\[H_2s_1+L_2t,\quad H_3s_1+L_3t,\quad \text{etc.}\]

But if the ray would cross the axis at the angle \(t\) only \Sp{after} entering the first lens, in the absence of refraction by it, the smallest possible radii are
\[-H_2s_1+L_2t,\quad -H_3s_1+L_3t,\quad \text{etc.}\]

For a ray incident parallel to the axis and striking the first lens at a distance \(=s_1\) from the axis, these radii become, respectively,
\[H_2s_1,\quad H_3s_1,\quad H_4s_1,\quad \text{etc.}\]
and for a ray passing through the very center of the first lens and making an angle \(=t\) with the axis, they become
\[L_2t,\quad L_3t,\quad L_4t,\quad \text{etc.}\]

\SecKey{10-s16}§ 16. Let us apply these results for any system of lenses to the telescope. Here all the rays issuing from one and the same point of the object are to be regarded as parallel and hence as crossing the axis at the same angle, say \(=t\). If all the rays incident on the first lens, of radius \(=s_1\), are to strike the second, its radius must be at least the greater in absolute value of the two quantities
\[H_2s_1+L_2t,\quad -H_2s_1+L_2t\]
and so on for the following lenses. But among all the rays that strike the first lens, those incident close about its center meet most perfectly at a point of the image. We are therefore satisfied if only the axis of the cylinder of rays striking the first lens, or the \Sp{chief ray}, can pass unhindered through the following lenses. If a point at an angular distance \(t\) from the axis of the telescope is still to be seen clearly through it, that is, if \(t\) is to be the apparent radius of the field of view, then the radii \NFolio{MB4}{498}of the second, third, and subsequent lenses, independently of the radius of the first, must have the values
\[L_2t,\quad L_3t,\quad \ldots\quad L_nt.\]

\SecKey{10-s17}§ 17. All chief rays come from one and the same point, namely the center of the first lens. They therefore have, after refraction by the last lens, a meeting point whose distance \(=b_n\) from the last lens is found by setting \(a_1=0\) in the equation between \(a_1\) and \(b_n\) (\Go{en-10-s3}{§ 3}). This gives
\[b_n=\frac{L_n}{N_{n+1}}.\]
If this gives a positive \(b_n\), the meeting point, or image of the first lens, lies \Sp{behind} the last lens. This is the best position for the eye, since only here can it receive all the chief rays at once, and at a greater or smaller distance from the last lens the lens mounts cut down its field of view. If we find a negative \(b_n\), the meeting point of the chief rays lies \Sp{in front of} the last lens, and there is nothing to do but bring the eye as close to that point as possible. There, of course, it can only receive chief rays from objects whose angular distance from the axis equals the radius of the pupil divided by \(b_n\).

If the telescope is composed entirely of convex lenses, so that \(g_1\), \(g_2\), \(\ldots\) as well as \(h_1\), \(h_2\), \(\ldots\) are all positive, the meeting point of all the chief rays always lies behind the last lens, or, in other words, for \(a_1=0\), \(b_n\) is always positive. This can be shown as follows.

Using the notation \((a,\penalty300 \ b,\penalty300 \ c,\penalty300 \ \ldots)\) for the continued fraction \(a-\frac{1}{b-\text{etc.}}\) as in \Go{en-10-s5}{§ 5}, and assuming that \(a\), \(b\), \(c\), \(d\), \(\ldots\) are all positive quantities, we have
\[a>a-\frac{1}{b}=(a,\ b),\text{ and likewise }b>(b,\ c)\]
hence
\[(a,\ b)=a-\frac{1}{b}>a-\frac{1}{(b,\ c)}=(a,\ b,\ c),\text{ and likewise }(b,\ c)>(b,\ c,\ d)\]
\NFolio{MB4}{499}hence
\[(a,\ b,\ c)=a-\frac{1}{(b,\ c)}>a-\frac{1}{(b,\ c,\ d)}=(a,\ b,\ c,\ d),\text{ etc.}\]
and so
\[a>(a,\ b)>(a,\ b,\ c)>(a,\ b,\ c,\ d)>\ldots.\]

Now in the telescope
\[M_{n+1}=[g_n,\ h_{n-1},\ \ldots\ h_1,\ g_1]=0\]
and therefore also
\[\frac{[g_n,\ h_{n-1},\ \ldots\ h_1,\ g_1]}{[h_{n-1},\ \ldots\ h_1,\ g_1]}=(g_n,\ h_{n-1},\ \ldots\ h_1,\ g_1)=0.\]
But at the same time, since the quantities \(g_1\), \(h_1\), \(g_2\), \(\ldots\) are all positive, what was proved above gives
\[(g_n,\ h_{n-1},\ \ldots\ h_1)>(g_n,\ \ldots\ h_1,\ g_1)\]
so \((g_n,\ h_{n-1},\ \ldots\ h_1)\) is positive, that is,
\[\frac{[g_n,\ h_{n-1},\ \ldots\ h_1]}{[h_{n-1},\ \ldots\ h_1]}=\frac{N_{n+1}}{L_n}=\frac{1}{b_n}\]
is a positive quantity.

\SecKey{10-s18}§ 18. We encounter here another remarkable form of the condition for a system of lenses to make a telescope. \emph{If a telescope is to be constructed from lenses whose focal lengths have the reciprocals \(=g_1\), \(g_2\), \(\ldots\) \(g_n\), they must be placed at distances \(=h_1\), \(h_2\), \(\ldots\) \(h_{n-1}\) from one another such that \((g_n,\ \ldots\ h_1,\ g_1)=0\), or, what comes to the same thing because \([g_n,\ \ldots\ g_1]=[g_1,\ \ldots\ g_n]\), such that \((g_1,\ h_1,\ \ldots\ g_n)=0\), so that}
\[0=g_n-\frac{1}{h_{n-1}-\frac{1}{g_{n-1}-\text{etc.}-\frac{1}{h_1-\frac{1}{g_1}}}}\]
\emph{or}
\[0=g_1-\frac{1}{h_1-\frac{1}{g_2-\text{etc.}-\frac{1}{h_{n-1}-\frac{1}{g_n}}}}.\]
\NFolio{MB4}{500}These are two identical equations, the first of which also follows directly from the continued fractions in \Go{en-10-s3}{§ 3} if we set both \(a_1\) and \(b_n\) equal to infinity there.

The magnification of a telescope can also be expressed readily in continued fraction form. For since
\[-H_nN_{n+1}=1\]
the square of the magnification
\[\begin{gathered} =N_{n+1}^{2}=-\frac{N_{n+1}}{H_n}=-\frac{N_{n+1}}{L_n}:\frac{H_n}{L_n} \\ =\frac{[g_n,\ h_{n-1},\ \ldots\ h_1]}{[h_{n-1},\ \ldots\ h_1]}:\frac{[g_1,\ h_1,\ \ldots\ h_{n-1}]}{[h_1,\ \ldots\ h_{n-1}]}=(g_n,\ \ldots\ h_1):(g_1,\ \ldots\ h_{n-1}). \end{gathered}\]

\emph{The magnification is therefore the mean proportional between the two continued fractions}
\[g_n-\frac{1}{h_{n-1}-\text{etc.}-\frac{1}{g_2-\frac{1}{h_1}}}\quad \text{\emph{and}}\quad \frac{1}{g_1-\frac{1}{h_1-\text{etc.}-\frac{1}{g_{n-1}-\frac{1}{h_{n-1}}}}}\]
\emph{the first of which also gives the reciprocal of the distance of the eye from the last lens.}

\SecKey{10-s19}§ 19. The two equations for the telescope condition,
\[(g_n,\ h_{n-1},\ \ldots\ g_1)=0\text{ and }(g_1,\ h_1,\ \ldots\ g_n)=0\]
are identical, the one arising from the other by reversing the order of the elements. This is connected with the fact that any system of lenses arranged as a telescope can serve as a telescope in two ways, according as we let the light pass through from one side or the other. Similarly, in a system of lenses in general, the object and image exchange positions and sizes if the direction of the rays is reversed. These phenomena rest on the familiar proposition that the refracted path of a ray passing from one transparent medium into another can also serve as the path of a ray from the latter medium into the former. The formulas developed above agree with this, as they should. For the equation \NFolio{MB4}{501}in \Go{en-10-s3}{§ 3} between \(a_1\) and \(b_n\) must remain the same if we exchange \(g_1\), \(h_1\), \(\ldots\) \(g_n\) with \(g_n\), \(\ldots\) \(h_1\), \(g_1\), and also exchange \(a_1\) and \(b_n\).

Indeed, under this interchange,
\[H_n=[g_1,\ \ldots\ h_{n-1}]\text{ becomes }[g_n,\ \ldots\ h_1]=-N_{n+1}\]
and vice versa. The quantities \(L_n\) and \(M_{n+1}\) are unchanged, and the equation thus becomes
\[a_1=\frac{-N_{n+1}b_n+L_n}{M_{n+1}b_n-H_n}\]
which, as is easy to see, is identical to the expression for \(b_n\) there.

In the same way, the relation in \Go{en-10-s7}{§ 7} between \(c_n\), \(c\), \(a_1\) must lead to an equivalent one if we replace these quantities by \(c\), \(c_n\), \(b_n\) and \(g_1\), \(\ldots\) \(g_n\) by \(g_n\), \(\ldots\) \(g_1\). This gives
\[(M_{n+1}b_n-H_n)c=(-1)^{n}c_n\]
and combining this equation with the one there gives
\[(M_{n+1}a_1+N_{n+1})(M_{n+1}b_n-H_n)=1\]
a new form of the equation between \(a_1\) and \(b_n\) in \Go{en-10-s3}{§ 3}. Either form can be converted into the other with the help of the equation
\[L_nM_{n+1}-H_nN_{n+1}=1\]

When the system is reversed, its two focal points (\Go{en-10-s9}{§ 9}) keep their positions relative to the lenses and merely exchange names, so that the former first becomes the second, and vice versa. This follows readily both from the definition of these points there and from the values given there for their distances from the first and last lenses.

Finally, it is clear that reversing a system changes \(H_n\) into \(-N_{n+1}\), and vice versa. Since in a telescope \(-H_nN_{n+1}=1\), and \((-1)^{n}N_{n+1}\) is the magnification (\Go{en-10-s12}{§§ 12}, \Go{en-10-s13}{13}), reversing a telescope turns its magnification into a reduction by the same factor, and vice versa. In both cases, however, the images must appear in the same (upright or inverted) orientation. The first part of this proposition also follows directly by considering the magnification expressed by means of the two continued fractions, each of which is turned into the reciprocal of the other by exchanging \(g_1\), \(\ldots\) \(g_n\) with \(g_n\), \(\ldots\) \(g_1\).

\selectlanguage{english}\frenchspacing
\UnitStart{11}{No. 11}{11. Contributions to the Theory of Continued Fractions, with an Appendix on Dioptrics (1831)}
\Source{\emph{Crelle’s Journal}~6 (1830). \emph{Gesammelte Werke}~IV (1887), pp.~503--539}
\PaperTitle{\NFolio{MB4}{503}Contributions to the Theory of Continued Fractions, with an Appendix on Dioptrics}
\Center{[Crelle's Journal für die reine und angewandte Mathematik, vol. VI, pp. 215--243. 1830.]}
\NFolio{MB4}{505}In writing the preceding paper on the principal properties of a system of lenses, printed in the second issue of the fifth volume of \Sp{Crelle}'s Journal, I tried to derive these properties from those of continued fractions. The close connection between the theory of continued fractions and the properties of systems of lenses led me to several observations about the former that seemed to me new and, elementary though they were, not entirely unworthy of being communicated later. In that paper I proved that the effect of every system of lenses, just like that of a single lens, is fully determined by two given points (the focal points) and a line segment of given length (the focal length). When a system of lenses is divided into several separate systems, it is easy to find how to tell the effect of the whole from the effects and relative positions of its parts. These facts led me to break up a continued fraction in like manner into several separate fractions, so that by calculating these and combining them again I might reach a shorter form of the original fraction, as well as some remarkable properties of continued fractions in general.

The results of these investigations are given in the following pages. I begin by developing the principal properties of continued fractions and of the integral rational expressions formed from arbitrary elements that are especially important to this theory. Here, as in the paper just mentioned, these expressions are indicated by enclosing the elements in brackets. Their relations to one another were already investigated by \Sp{Euler} in a separate paper (\emph{Specimen algorithmi singularis} in \emph{Nov. comment. Petrop.}, vol. IX). But I believe that I have proved these relations here (\Go{en-11-s5}{§§ 5}--\Go{en-11-s7}{7}) somewhat more rigorously than \Sp{Euler}, who often \NFolio{MB4}{506}relies on induction alone. I managed this in part by the division of a continued fraction into two or more parts mentioned earlier, and in part by trying to form an algorithm for the continued fractions themselves in much the same way as \Sp{Euler} did for those expressions. This may be of some use both for proving the relations that \Sp{Euler} discovered and for the elementary theory of continued fractions in general.

In closing, I have also proved in a new and entirely elementary way, in keeping with the simplicity of the propositions, the results mentioned above about the two focal points and the focal length that can in general be specified for every system of lenses, about the effects of the system that can be calculated from them, and about the principal properties of telescopes.

\ShortRule
\SecKey{11-s1}§ 1. A continued fraction is formed from a succession of fractions by adding the second to the denominator of the first, then in this aggregate increasing the denominator of the second by the third fraction, and so on. It follows at once that a continued fraction does not change in value when we multiply both the numerator and denominator of any of the individual fractions, as well as the numerator of the next fraction, by one and the same number. Thus if
\[\frac{\alpha}{a},\quad \frac{\beta}{b},\quad \frac{\gamma}{c},\quad \frac{\delta}{d},\ \ldots \tag{\emph{a}}\]
are the individual fractions that make up the continued fraction,
\[\frac{p\alpha}{pa},\quad \frac{pq\beta}{qb},\quad \frac{qr\gamma}{rc},\quad \frac{rs\delta}{sd},\ \ldots \tag{\emph{b}}\]
when combined also give the same continued fraction, whatever the values of \(p\), \(q\), \(r\), \(s\), \(\ldots\) may be. We can therefore always transform the original fractions (\emph{a}) so that the numerators (or the denominators) in the new fractions (\emph{b}) take any given values \(A\), \(B\), \(C\), \(D\), \(\ldots\), by determining the arbitrary factors \(p\), \(q\), \(r\), \(\ldots\) from the equations \(p\alpha=A\), \(pq\beta=B\), \(qr\gamma=C\), etc. (or \(pa=A\), \(qb=B\), \(rc=C\), etc.).

We can therefore always set the numerators of all the individual fractions equal to positive unity without loss of generality, as is usually done in elementary investigations \NFolio{MB4}{507}of continued fractions. Here, however, for reasons that will become clear later, only the numerator of the first fraction is to be set \(=+1\), while those of the others are to be set \(=-1\), so that in the sequence \((a)\) we have
\[\alpha=1,\quad \beta=\gamma=\delta=\cdots=-1.\]
If we then take
\[p=1,\quad q=-1,\quad r=1,\quad s=-1\]
and so on alternately, the transformed sequence \((b)\) becomes
\[\frac{1}{a},\quad \frac{1}{-b},\quad \frac{1}{c},\quad \frac{1}{-d},\ldots\]
This shows that, in the form with negative numerators that we will use here, the denominators of the \(2\)nd, \(4\)th, \(6\)th, etc. fractions must be taken with the opposite sign to reduce this form to the usual one, in which every numerator \(=+1\).

To save space, let continued fractions of the stated form, such as
\[\frac{1}{a},\quad \frac{1}{a-\frac{1}{b}},\quad \frac{1}{a-\frac{1}{b-\frac{1}{c}}},\quad \frac{1}{a-\frac{1}{b-\frac{1}{c-\frac{1}{d}}}},\text{ etc.}\]
be written \((a)\), \((a, b)\), \((a, b, c)\), \((a,\penalty300  b,\penalty300  c,\penalty300  d)\), etc. Accordingly,
\[\EqKey{en-eq-1852-1}(a, b)=\frac{1}{a-(b)},\quad (a, b, c)=\frac{1}{a-(b, c)},\quad (a, b, c, d)=\frac{1}{a-(b, c, d)},\text{ etc.}\tag{1}\]
as well as
\[a-(b)=\frac{1}{(a, b)},\quad a-(b, c)=\frac{1}{(a, b, c)},\text{ etc.}\]
Likewise, if we set \((c,\penalty300  d,\penalty300  e,\penalty300  \ldots)=p\), we have
\[\EqKey{en-eq-1852-2}\begin{gathered}(a, b, c, d, e, \ldots)=(a, b-p)=(a, b-(c, d, e, \ldots)),\\ \text{and in the same way:}\\ =(a, b, c-(d, e, \ldots))=(a, b, c, d-(e, \ldots)),\text{ etc.}\end{gathered}\tag{2}\]

It is also clear that if, for example, the last element \(d\) in \((a,\penalty300  b,\penalty300  c,\penalty300  d)\) is taken infinitely large, the continued fraction becomes \NFolio{MB4}{508}\((a, b, c)\). But if we set \(d=0\), the last and the next-to-last elements both drop out. That is,
\[\EqKey{en-eq-1853-3}\begin{gathered}(a, b, c, 0)=(a, b),\text{ and likewise }(a, b, c, d, 0)=(a, b, c),\text{ etc.}\\ \text{as well as}\\ (a, b, c, \infty)=(a, b, c),\quad (a, b, c, d, \infty)=(a, b, c, d),\text{ etc.}\end{gathered}\tag{3}\]

\SecKey{11-s2}§ 2. \Sp{Problem}. \emph{\(x\) is given in terms of \(y\) and the constants \(a\), \(b\), \(c\), \(d\), \(e\) by the continued fraction}
\[\EqKey{en-eq-1854-4}x=(a, b, c, d, e, y).\tag{4}\]
\emph{Conversely, find \(y\) expressed in terms of \(x\).}

\Sp{Solution}. From \Go{en-eq-1854-4}{(4)} it follows by \Go{en-eq-1852-1}{(1)} that
\[x=\frac{1}{a-(b, \ldots y)}\]
hence
\[(b, \ldots y)=a-\frac{1}{x}=a-(x)\]
or
\[\frac{1}{(a, x)}=(b, \ldots y)=\frac{1}{b-(c, \ldots y)}\]
and consequently
\[(c, \ldots y)=b-(a, x)\]
or
\[\frac{1}{(b, a, x)}=(c, \ldots y)=\frac{1}{c-(d, e, y)}\]
From this we likewise get
\[\frac{1}{(c, b, a, x)}=(d, e, y),\quad \frac{1}{(d, \ldots a, x)}=(e, y),\quad \frac{1}{(e, \ldots a, x)}=(y)\]
or
\[\EqKey{en-eq-1855-5}y=(e, d, c, b, a, x).\tag{5}\]

\SecKey{11-s3}§ 3. \Sp{Problem}. \emph{Express the relation between \(x\) and \(y\) assumed in the previous section by an equation in which neither \(x\) nor \(y\) occurs inside a continued fraction.}

\Sp{Solution}. Of the two identical equations \Go{en-eq-1854-4}{(4)} and \Go{en-eq-1855-5}{(5)},
\[x=(a, b, c, d, e, y)\text{ and }y=(e, d, c, b, a, x)\]
the first assigns to each value of \(y\) only one value of \(x\), and the second assigns to every \(x\) only one \(y\). The equation sought between \(x\) and \(y\) must therefore have the form
\[A+Bx+Cy+Dxy=0.\tag{\(a\)}\]
\NFolio{MB4}{509}Now by \Go{en-eq-1853-3}{(3)}, setting \(y=\infty\) in \Go{en-eq-1854-4}{(4)} gives \(x=(a,\penalty300  b,\penalty300  c,\penalty300  d,\penalty300  e)\). But for the same value of \(y\), \((a)\) reduces to
\[C+Dx=0.\]
Hence
\[C:D=-(a, b, c, d, e).\tag{\(b\)}\]
Likewise for \(y=0\), from \Go{en-eq-1854-4}{(4)} we get \(x=(a,\penalty300  b,\penalty300  c,\penalty300  d)\), and from \((a)\),
\[A+Bx=0\]
hence
\[A:B=-(a, b, c, d).\tag{\(c\)}\]
Similarly, setting first \(x=\infty\) and then \(x=0\) in \Go{en-eq-1855-5}{(5)} and \((a)\) gives
\[B:D=-(e, d, c, b, a)\tag{\(d\)}\]
\[A:C=-(e, d, c, b)\tag{\(e\)}\]
and multiplying \((b)\) by \((e)\) and \((c)\) by \((d)\) gives
\[A:D=(a, \ldots e)(e, \ldots b)=(e, \ldots a)(a, \ldots d).\tag{\(f\)}\]

At the same time we have found one of the most remarkable relations between continued fractions,
\[\EqKey{en-eq-1858-6}(a, \ldots e)(e, \ldots b)=(e, \ldots a)(a, \ldots d)\tag{6}\]
in which, when it is extended to any number of elements, \(a\) and \(b\) designate the first and second elements, and \(e\) and \(d\) the last and next-to-last.

Now substituting the ratios found for \(A\), \(B\), \(C\), \(D\) in \((a)\) gives
\[\EqKey{en-eq-1859-7}\begin{gathered}(a, \ldots e)(e, \ldots b)-(e, \ldots a)x-(a, \ldots e)y+xy=0,\\ \text{or}\\ (e, \ldots a)(a, \ldots d)-(e, \ldots a)x-(a, \ldots e)y+xy=0,\end{gathered}\tag{7}\]
two equations that can also be given the form
\[\EqKey{en-eq-1859-7S}\begin{aligned}\{x-(a, \ldots e)\}\{y-(e, \ldots a)\}&=(a, \ldots e)\{(e, \ldots a)-(e, \ldots b)\}\\ &=(e, \ldots a)\{(a, \ldots e)-(a, \ldots d)\}\end{aligned}.\tag{7*}\]

\SecKey{11-s4}§ 4. \Sp{Additions and Consequences}

\emph{a}) Substituting for \(x\) in \Go{en-eq-1859-7S}{(7*)} its value from \Go{en-eq-1854-4}{(4)} gives the identity \NFolio{MB4}{510}\[\frac{(a, \ldots e, y)-(a, \ldots e)}{(y, e, \ldots a)}=(e, \ldots a)\{(a, \ldots e)-(a, \ldots d)\}\]
where we have also substituted \(\frac{1}{(y, e, \ldots a)}\) for \(y-(e, \ldots a)\) by \Go{en-eq-1852-1}{(1)}.

Now write \(f\) for \(y\) and denote the differences
\[(a, \ldots f)-(a, \ldots e),\quad (a, \ldots e)-(a, \ldots d),\text{ etc.}\]
by \(\Delta(a, \ldots e)\), \(\Delta(a, \ldots d)\), and so on, respectively. Then we have
\[\Delta(a, \ldots e)=(f, \ldots a)(e, \ldots a)\Delta(a, \ldots d)\]
and likewise
\[\begin{aligned}\Delta(a, \ldots d)&=(e, \ldots a)(d, \ldots a)\Delta(a, b, c),\\ \Delta(a, b, c)&=(d, \ldots a)(c, b, a)\Delta(a, b),\\ \Delta(a, b)&=(c, b, a)(b, a)\Delta(a),\end{aligned}\]
Hence, since
\[(a, b)=\frac{b}{ab-1},\quad (b, a)=\frac{a}{ab-1}\]
and therefore
\[\Delta(a)=(a, b)-(a)=(b, a)(a)^{2}\]
we get
\[\EqKey{en-eq-1862-8}\begin{gathered}\begin{aligned}\Delta(a, b)&=(c, b, a)(b, a)^{2}(a)^{2},\\ \Delta(a, b, c)&=(d, c, b, a)(c, b, a)^{2}(b, a)^{2}(a)^{2},\\ \Delta(a, \ldots d)&=(e, \ldots a)(d, \ldots a)^{2}(c, b, a)^{2}(b, a)^{2}(a)^{2},\end{aligned}\\ \text{etc.}\end{gathered}\tag{8}\]

\emph{b}) Equation \Go{en-eq-1859-7S}{(7*)} can therefore also be written
\[\EqKey{en-eq-1863-9}\{x-(a, \ldots e)\}\{y-(e, \ldots a)\}=(e, \ldots a)^{2}(d, \ldots a)^{2}\ldots(a)^{2}\tag{9}\]
from which we draw the conclusion below.

\emph{If one of two variable quantities \(x\) and \(y\) depends on the other in such a way that \(x=(a, \ldots e, y)\), and hence also \(y=(e, \ldots a, x)\), then according as \(x\) is taken greater or less than \((a, \ldots e)\), \(y\) is also greater or less than \((e, \ldots a)\), since the product of the differences \(x-(a, \ldots e)\) and \(y-(e, \ldots a)\) equals a square that is independent of either \(x\) or \(y\).}

\emph{c}) Each of the two expressions, which are identical by \Go{en-eq-1859-7S}{(7*)},
\[(e, \ldots a)\{(a, \ldots e)-(a, \ldots d)\}\text{ and }(a, \ldots e)\{(e, \ldots a)-(e, \ldots b)\}\]
arises from the other by taking the elements \(a\), \(b\), \NFolio{MB4}{511}\(c\), \(d\), \(e\) in reverse order. Thus the product of squares that we found equal to the first of these expressions will also retain its value if we exchange \(a, \ldots e\) with \(e, \ldots a\). Taking square roots, then, we have
\[(e, \ldots a)(d, \ldots a)\ldots(b, a)(a)=\pm(a, \ldots e)(b, \ldots e)\ldots(d, e)(e).\]

To decide between the two signs, it is easy to see that if sometimes one and sometimes the other were to hold, the sign could only change when the number of elements changes and could never change with their values while their number stays the same. Now take all the elements equal. Then
\[\begin{gathered}(e, \ldots a)=(a, \ldots e),\quad (d, \ldots a)=(b, \ldots e),\text{ etc.}\\ \text{up to }(b, a)=(d, e),\quad (a)=(e),\end{gathered}\]
whatever the number of elements. Hence only the upper sign can ever hold in that equation, so
\[\EqKey{en-eq-1866-10}(e, \ldots a)(d, \ldots a)\ldots(b, a)(a)=(a, \ldots e)(b, \ldots e)\ldots(d, e)(e).\tag{10}\]

\emph{d}) The same result can also be derived directly from equation \Go{en-eq-1858-6}{(6)} and its analogues, as anyone will find without difficulty. We could also have gone straight from that very equation to equations \Go{en-eq-1859-7}{(7)} and \Go{en-eq-1859-7S}{(7*)}. For by \Go{en-eq-1858-6}{(6)}, if \(y\) is added as a new element to \(a, \ldots e\), we have
\[(a, \ldots e, y)(y, e, \ldots b)=(y, e, \ldots a)(a, \ldots e)\]
or by \Go{en-eq-1852-1}{(1)},
\[\frac{(a, \ldots e, y)}{y-(e, \ldots b)}=\frac{(a, \ldots e)}{y-(e, \ldots a)}.\]

Writing \(x\) for \((a, \ldots e, y)\) here gives the first of equations \Go{en-eq-1859-7}{(7)}, and with it the others as well.

\SecKey{11-s5}§ 5. Set the function formed from the elements \(a, \ldots e\) to be
\[\EqKey{en-eq-1869-11}\frac{1}{(a, \ldots e)(b, \ldots e)(c, d, e)(d, e)(e)}=[a, b, c, d, e]\tag{11}\]
Then by equation \Go{en-eq-1866-10}{(10)}, \NFolio{MB4}{512}\[\EqKey{en-eq-1869-12}[a, b, c, d, e]=[e, d, c, b, a]\tag{12}\]
and likewise for any smaller or larger number of elements.

These new expressions composed of the elements \(a\), \(b\), \(c\), \(\ldots\) and indicated by brackets play a very important part in the theory of continued fractions and have no small number of remarkable properties.

The properties that follow directly from what precedes are these.

\emph{a}) The value of such a function does not change when the elements are taken in reverse order \Go{en-eq-1869-12}{(12)}.

\emph{b}) Since by \Go{en-eq-1869-11}{(11)}
\[\frac{1}{(b, \ldots e)\ldots(d, e)(e)}=[b, \ldots e],\]
dividing this equation by \Go{en-eq-1869-11}{(11)} gives
\[\EqKey{en-eq-1873-13}(a, \ldots e)=\frac{[b, \ldots e]}{[a, \ldots e]}\tag{13}\]
and also
\[(e, \ldots a)=\frac{[d, \ldots a]}{[e, \ldots a]}=\frac{[a, \ldots d]}{[a, \ldots e]}\]
Thus every continued fraction of the form adopted in \Go{en-11-s1}{§ 1} can be represented as the quotient of two such functions.

\emph{c}) Likewise,
\[(d, \ldots a)=\frac{[a, \ldots c]}{[a, \ldots d]}.\]
With these values for \((e, \ldots a)\) and \((d, \ldots a)\), equation \Go{en-eq-1852-1}{(1)},
\[(e, \ldots a)=\frac{1}{e-(d, \ldots a)}\]
becomes
\[\EqKey{en-eq-1874-14}[a, \ldots e]=[a, \ldots d]e-[a, \ldots c]\tag{14}\]
and in the same way we have
\[\begin{gathered}{}[a, \ldots d]=[a, b, c]d-[a, b],\\{} [a, b, c]=[a, b]c-[a],\text{ where }[a]=\frac{1}{(a)}=a.\end{gathered}\]

Finally,
\[[a, b]=\frac{1}{(a, b)(b)}=ab-1\]
\NFolio{MB4}{513}so that, since by analogy with the preceding formulas we should have
\[[a, b]=[a]b-[\,],\]
we can conclude that when no element is left inside the brackets, such an expression equals unity itself.

The new functions are therefore all integral rational functions of their elements, namely
\[[a]=a,\quad [a, b]=ab-1,\quad [a, b, c]=abc-a-c,\text{ etc.}\]
and with their help every continued fraction can be converted by \Go{en-eq-1873-13}{(13)} into an ordinary fraction whose numerator and denominator are integral and rational.

\emph{d}) If the bracketed expressions are substituted for the continued fractions in equations \Go{en-eq-1862-8}{(8)}, we get
\[\begin{gathered}(e, \ldots a)(d, \ldots a)^{2}\ldots(a)^{2}=\frac{(e, \ldots a)}{[d, \ldots a]^{2}}=\frac{1}{[a, \ldots d][a, \ldots e]}\\ =\Delta(a, \ldots d)=(a, \ldots e)-(a, \ldots d)=\frac{[b, \ldots e]}{[a, \ldots e]}-\frac{[b, \ldots d]}{[a, \ldots d]},\end{gathered}\]
and with this the remarkable relation
\[\EqKey{en-eq-1877-15}[a, \ldots d][b, \ldots e]-[a, \ldots e][b, \ldots d]=1\FnM{en45}.\tag{15}\]\par\nobreak \FnT{en45}{\Sp{Euler} combines the individual fractions \(\frac{1}{a}\), \(\frac{1}{b}\), \(\frac{1}{c}\), \(\ldots\) into a continued fraction by addition, where I have used subtraction, so the expressions \([a,\penalty300  b,\penalty300  c,\penalty300  \ldots]\) also have a somewhat different meaning for him. The products into which these expressions can be resolved are joined here alternately by addition and subtraction, and there by addition alone. Likewise, the relations between such expressions themselves that are set up here differ from those there in their signs. It is true that formula \Go{en-eq-1869-12}{(12)} is exactly the same in \Sp{Euler}. But to turn formulas \Go{en-eq-1874-14}{(14)} into \Sp{Euler}'s, the minus signs on the right must be replaced with plus signs. In \Go{en-eq-1877-15}{(15)}, however, we must replace the \(1\) on the right with \(\pm 1\), taking \(+1\) when the number of elements \(a, \ldots e\) is odd and \(-1\) when it is even. Likewise, in the later formulas \Go{en-eq-1887-20}{(20)} and \Go{en-eq-1890-24}{(24)}, the term on the right must be taken as positive or negative depending on the number of elements. \NPar Now these double signs disappear everywhere in the formation of continued fractions by subtraction that I have adopted. Because of the greater simplicity this brings to what follows, I thought I should give this way of forming them the preference.}

Finally, the very simple form \NFolio{MB4}{514}\[\EqKey{en-eq-1878-16}\{x-(a, \ldots e)\}\{y-(e, \ldots a)\}=\frac{1}{[a, \ldots e]^{2}}\tag{16}\]
can be given to equation \Go{en-eq-1863-9}{(9)} between \(x\) and \(y\). Or, if we express the continued fractions by functions with brackets and use \Go{en-eq-1877-15}{(15)}, we get
\[\EqKey{en-eq-1878-16S}[a, \ldots e]xy-[a, \ldots d]x-[b, \ldots e]y+[b, \ldots d]=0.\tag{16*}\]

\SecKey{11-s6}§ 6. To discover some less evident properties of continued fractions and the functions related to them, let us return to equation \Go{en-eq-1854-4}{(4)}, where an arbitrary number of constant elements and a variable element \(y\), combined in a continued fraction, determined the value of another variable \(x\). We will think of the sequence of elements as consisting of \Sp{two} groups and accordingly write
\[x=(a, b, \ldots d, e, f, a', b', \ldots d', e', y)\tag{\(a\)}\]
Here \(a\), \(b\) and \(a'\), \(b'\) are the first two elements, and \(d\), \(e\), \(f\) and \(d'\), \(e'\), \(y\) the last three elements, of the first and second groups, respectively. The number of elements in each group is arbitrary.

Now set
\[w=(a', \ldots e', y)\tag{\(b\)}\]
Then by \Go{en-eq-1852-2}{(2)},
\[x=(a, \ldots e, f-w)\]
so if we set
\[f=v+w\tag{\(c\)}\]
we get
\[x=(a, \ldots e, v).\tag{\(d\)}\]

Equation \((a)\) can thus be seen as the result of eliminating \(v\) and \(w\) from \((b)\), \((c)\), and \((d)\). To carry out this elimination, set
\[\begin{gathered}(a, \ldots e)=\alpha,\quad (e, \ldots a)=\beta,\quad \frac{1}{[a, \ldots e]}=\gamma,\\ (a', \ldots e')=\alpha',\quad (e', \ldots a')=\beta',\quad \frac{1}{[a', \ldots e']}=\gamma',\end{gathered}\]
Then by \Go{en-eq-1878-16}{(16)} equations \((d)\) and \((b)\) become
\[\{x-\alpha\}\{v-\beta\}=\gamma^{2},\quad \{w-\alpha'\}\{y-\beta'\}=\gamma'^{2}\]
and combining them with \((c)\) gives
\[\frac{\gamma^{2}}{x-\alpha}+\frac{\gamma'^{2}}{y-\beta'}=\delta,\text{ where }\delta=f-\beta-\alpha'\tag{\(e\)}\]
as the result we sought by elimination.

\NFolio{MB4}{515}But \((a)\) leads directly to an equation between \(x\) and \(y\) in which neither variable remains involved in a continued fraction. For if we set
\[(a, \ldots e')=\alpha'',\quad (e', \ldots a)=\beta'',\quad \frac{1}{[a, \ldots e']}=\gamma''\]
then
\[\{x-\alpha''\}\{y-\beta''\}=\gamma''^{2}.\tag{\(f\)}\]
Hence \((e)\) and \((f)\) must be identical equations. But from \((f)\) it follows that
\[y=\infty\text{ when }x=\alpha'',\text{ and }x=\infty\text{ when }y=\beta''.\]
Substituting these two pairs of corresponding values of \(x\) and \(y\) in \((e)\) gives
\[\gamma^{2}=\{\alpha''-\alpha\}\delta,\quad \gamma'^{2}=\{\beta''-\beta'\}\delta.\tag{\(g\)}\]

Further, since \(\alpha\) and \(\beta'\) are corresponding values of \(x\) and \(y\) in equation \((e)\), we have by \((f)\)
\[\{\alpha-\alpha''\}\{\beta'-\beta''\}=\gamma''^{2}.\tag{\(h\)}\]

The three equations \((g)\) and \((h)\) determine the three constants \(\alpha''\), \(\beta''\), \(\gamma''\) in \((f)\) from the constants in \((e)\). Comparing \((e)\) with \((f)\) can therefore yield no further equations beyond those that already follow from \((g)\) and \((h)\).

Combining the three formulas \((g)\) and \((h)\) readily gives the following.
\[\{\alpha''-\alpha\}^{2}=\frac{\gamma^{2}\gamma''^{2}}{\gamma'^{2}},\quad \{\beta''-\beta'\}^{2}=\frac{\gamma'^{2}\gamma''^{2}}{\gamma^{2}},\quad \delta^{2}=\frac{\gamma^{2}\gamma'^{2}}{\gamma''^{2}}.\tag{\(i\)}\]

Take the square roots of these expressions, keeping only the positive signs, as we will shortly justify, and finally substitute for \(\alpha\), \(\alpha''\), \(\beta'\), \(\beta''\), \(\gamma\), \(\ldots\) \(\delta\) their values from above. This gives the relations
\[\EqKey{en-eq-1886-17}(a, \ldots e')-(a, \ldots e)=\frac{[a', \ldots e']}{[a, \ldots e][a, \ldots e']}\tag{17}\]
\[(e', \ldots a)-(e', \ldots a')=\frac{[e, \ldots a]}{[e', \ldots a'][e', \ldots a]}\tag{18}\]
\[\EqKey{en-eq-1886-19}f-(e, \ldots a)-(a', \ldots e')=\frac{[a, \ldots e']}{[e, \ldots a][a', \ldots e']}\tag{19}\]
of which the first two differ only in the reverse \NFolio{MB4}{516}order of their elements, and thus in no essential way.

Expressing the continued fractions that still occur in \Go{en-eq-1886-17}{(17)} and \Go{en-eq-1886-19}{(19)} by functions with brackets using \Go{en-eq-1873-13}{(13)} gives, after an easy reduction,
\[\EqKey{en-eq-1887-20}[a, \ldots e][b, \ldots e']-[a, \ldots e'][b, \ldots e]=[a', \ldots e']\tag{20}\]
\[\EqKey{en-eq-1887-21}\begin{gathered}{}[a, \ldots e]f[a', \ldots e']-[a, \ldots e, f, a', \ldots e']=\\ =[a, \ldots d][a', \ldots e']+[a, \ldots e][b', \ldots e'],\end{gathered}\tag{21}\]
or, more simply still, since by \Go{en-eq-1874-14}{(14)}
\[[a, \ldots e]f-[a, \ldots d]=[a, \ldots f],\]
\[\EqKey{en-eq-1887-22}[a, \ldots f][a', \ldots e']-[a, \ldots e']=[a, \ldots e][b', \ldots e'].\tag{22}\]

To make sure of the signs we took on extracting the roots, it is enough, as mentioned in \Go{en-11-s4}{§ 4}, to show that they are correct for some definite values of the elements and an arbitrary number of them. Set all the elements equal, each equal to \(2\). By \Go{en-eq-1874-14}{(14)} we get
\[[2]=2,\quad [2, 2]=3,\quad [2, 2, 2]=4,\quad [2, 2, 2, 2]=5,\text{ etc.}\]
and by \Go{en-eq-1873-13}{(13)}
\[(2, 2, 2, \ldots)=\frac{m}{m+1}\]
where \(m\) designates the number of elements. Thus \((2,\penalty300  2,\penalty300  2,\penalty300  \ldots)\) is a positive proper fraction and comes closer to unity the greater the number of elements. We now see at once that (if every element \(=2\), however many there may be) what stands on either side of the equals sign in each of the equations \Go{en-eq-1886-17}{(17)} through \Go{en-eq-1886-19}{(19)} is a positive quantity. Hence the signs of the terms in these equations, and therefore also in \Go{en-eq-1887-20}{(20)} and \Go{en-eq-1887-21}{(21)} derived from them, are correct.

\SecKey{11-s7}§ 7. We can regard equation \Go{en-eq-1887-20}{(20)} as a generalization of \Go{en-eq-1877-15}{(15)}, since the former becomes the latter if we let \(e'\) follow \(e\) immediately. But \Go{en-eq-1887-20}{(20)} itself can be generalized considerably if we divide the sequence of elements into more than two groups.

\NFolio{MB4}{517}Let it first consist of \Sp{three} groups, and let the order of the elements, in notation analogous to the earlier notation, be
\[a, \ldots e,\quad f,\quad a', \ldots e',\quad f',\quad a'', \ldots e''\]
Then as in \Go{en-eq-1886-17}{(17)} we have
\[\begin{aligned}(a, \ldots e')-(a, \ldots e)&=\frac{[a', \ldots e']}{[a, \ldots e][a, \ldots e']},\\ (a, \ldots e'')-(a, \ldots e')&=\frac{[a'', \ldots e'']}{[a, \ldots e'][a, \ldots e'']},\\ (a, \ldots e'')-(a, \ldots e)&=\frac{[a', \ldots e'']}{[a, \ldots e][a, \ldots e'']},\end{aligned}\]
hence
\[\EqKey{en-eq-1890-23}\frac{[a', \ldots e']}{[a, \ldots e][a, \ldots e']}+\frac{[a'', \ldots e'']}{[a, \ldots e'][a, \ldots e'']}=\frac{[a', \ldots e'']}{[a, \ldots e][a, \ldots e'']}\tag{23}\]
or
\[\EqKey{en-eq-1890-24}[a, \ldots e'][a', \ldots e'']-[a, \ldots e''][a', \ldots e']=[a, \ldots e][a'', \ldots e'']\tag{24}\]
The rule for forming this relation is very easy to recognize by comparing it with the order of the elements above and therefore needs no further discussion.

From this general relation we return to \Go{en-eq-1887-20}{(20)} by omitting the elements \(a, \ldots e\), leaving \(f\), \(a', \ldots e'\), \(f'\), \(a'', \ldots e''\). Then
\[[a, \ldots e]=1\]
(cf. \Go{en-11-s5}{§ 5}), and \Go{en-eq-1890-24}{(24)} becomes
\[[f, \ldots e'][a', \ldots e'']-[f, \ldots e''][a', \ldots e']=[a'', \ldots e''].\]

Likewise we return to \Go{en-eq-1887-20}{(20)} if we strike out the last elements \(a'', \ldots e''\) and take those remaining in reverse order.

But if we remove the middle elements \(a', \ldots e'\), leaving
\[a, \ldots e,\quad f,\quad f',\quad a'', \ldots e''\]
as the order of the elements, we must set
\[[a', \ldots e']=1\]
and \Go{en-eq-1890-24}{(24)} becomes
\[[a, \ldots f][f', \ldots e'']-[a, \ldots e'']=[a, \ldots e][a'', \ldots e'']\]
which comes to \Go{en-eq-1887-22}{(22)}.

\NFolio{MB4}{518}In particular, equation \Go{en-eq-1887-22}{(22)} can be used to resolve products of functions with brackets into sums of them, just as a product of several sines and cosines can be converted into a sum made up of these functions. For example,
\[\begin{aligned}{}[a, b, c][a', b', c']&=[a, b, c, a', b', c']+[a, b][b', c'],\\{} [a, b][b', c']&=[a, b, b', c']+[a][c'],\\{} [a][c']&=[a, c']+1,\end{aligned}\]
hence
\[[a, b, c][a', b', c']=[a, b, c, a', b', c']+[a, b, b', c']+[a, c']+1.\]

Now divide the system of elements into \Sp{four} groups, making it
\[a, \ldots e,\quad f,\quad a', \ldots e',\quad f',\quad a'', \ldots e'',\quad f'',\quad a''', \ldots e'''\]
Then in much the same way as we arrived at \Go{en-eq-1890-23}{(23)} before, we get the relation
\[\begin{gathered}\frac{[a', \ldots e']}{[a, \ldots e][a, \ldots e']}+\frac{[a'', \ldots e'']}{[a, \ldots e'][a, \ldots e'']}+\frac{[a''', \ldots e''']}{[a, \ldots e''][a, \ldots e''']}=\\ =\frac{[a', \ldots e''']}{[a, \ldots e][a, \ldots e''']},\end{gathered}\tag{25}\]
from which the equations that hold for still more groups are apparent.

\SecKey{11-s8}§ 8. Having developed the most remarkable relations between continued fractions and the functions related to them, I also want to show how dividing the elements of a continued fraction into several groups can often help simplify its form and its calculation.

For this purpose, let \(x\) be given in terms of \(y\) and several constant elements by a continued fraction, as in \Go{en-eq-1854-4}{(4)}. Form several groups from the elements, four, for example, and thus take
\[\EqKey{en-eq-1897-26}x=(a, \ldots e, f, a', \ldots e', f', a'', \ldots e'', f'', a''', \ldots e''', y).\tag{26}\]
Now set
\[\begin{aligned}(a', \ldots e', f', a'', \ldots y)&=x',\\ (a'', \ldots e'', f'', a''', \ldots y)&=x'',\\ (a''', \ldots e''', y)&=x''',\end{aligned}\]
\NFolio{MB4}{519}Then by \Go{en-eq-1852-2}{(2)},
\[x=(a, \ldots e, f-x'),\quad x'=(a', \ldots e', f'-x''),\quad x''=(a'', \ldots e'', f''-x''')\]
and by \Go{en-eq-1878-16}{(16)}, if we also set
\[\begin{gathered}(a, \ldots e)=\alpha,\quad (e, \ldots a)=\beta,\quad \frac{1}{[a, \ldots e]}=\gamma,\\ (a', \ldots e')=\alpha',\quad (e' \ldots a')=\beta',\text{ etc.}\end{gathered}\]
we get
\[\begin{gathered}\{x-\alpha\}\{f-x'-\beta\}=\gamma^{2},\quad \{x'-\alpha'\}\{f'-x''-\beta'\}=\gamma'^{2},\\ \{x''-\alpha''\}\{f''-x'''-\beta''\}=\gamma''^{2},\quad \{x'''-\alpha'''\}\{y-\beta'''\}=\gamma'''^{2},\end{gathered}\tag{\(a\)}\]
hence
\[x=\alpha+\frac{\gamma^{2}}{f-\beta-x'},\quad x'=\alpha'+\frac{\gamma'^{2}}{f'-\beta'-x''},\text{ etc.}\]
Eliminating \(x'\), \(x''\), \(x'''\) in succession then gives
\[x=\alpha+\frac{\gamma^{2}}{f-\beta-\alpha'-\frac{\gamma'^{2}}{f'-\beta'-\alpha''-\frac{\gamma''^{2}}{f''-\beta''-\alpha'''-\frac{\gamma'''^{2}}{y-\beta'''}}}}.\]

The value of \(x\) thus appears again in the form of a continued fraction, but this time it consists only of as many terms as there were groups into which we divided the elements of the original fraction.

But this new continued fraction can be put in a form even more convenient for calculation. Set
\[x-\alpha=z,\quad x'-\alpha'=z',\text{ etc.}\]
Then equations \((a)\) become
\[\begin{gathered}z\{f-\beta-\alpha'-z'\}=\gamma^{2},\quad z'\{f'-\beta'-\alpha''-z''\}=\gamma'^{2},\\ z''\{f''-\beta''-\alpha'''-z'''\}=\gamma''^{2},\quad z'''\{y-\beta'''\}=\gamma'''^{2}.\end{gathered}\tag{\(b\)}\]

By \Go{en-eq-1886-19}{(19)}, however,
\[f-\beta-\alpha'=f-(e, \ldots a)-(a', \ldots e')=\frac{[a, \ldots e']}{[a, \ldots e][a', \ldots e']}\]
and likewise
\[f'-\beta'-\alpha''=\frac{[a', \ldots e'']}{[a', \ldots e'][a'', \ldots e'']},\text{ etc.}\]
Further, we had
\[\gamma^{2}=\frac{1}{[a, \ldots e]^{2}},\text{ etc.},\quad \beta'''=(e''', \ldots a''')=\frac{[a''', \ldots d''']}{[a''', \ldots e''']}.\]
\NFolio{MB4}{520}Substituting all this in \((b)\) and then also setting, for brevity,
\[[a, \ldots e]z=v,\quad [a', \ldots e']z'=v',\text{ etc.}\]
turns equations \((b)\) into
\[\begin{aligned}v\{[a, \ldots e']-[a, \ldots e]v'\}&=[a', \ldots e'],\\ v'\{[a', \ldots e'']-[a', \ldots e']v''\}&=[a'', \ldots e''],\\ v''\{[a'', \ldots e''']-[a'', \ldots e'']v'''\}&=[a''', \ldots e'''],\\ v'''\{[a''', \ldots e''']y-[a''', \ldots d''']\}&=1.\end{aligned}\]

Finally,
\[x=\alpha+z=\frac{1}{[a, \ldots e]}\{[b, \ldots e]+v\}\]
and substituting here the value of \(v\) that follows from the preceding equations after we eliminate \(v'\), \(v''\), \(v'''\) gives
\[\EqKey{en-eq-1901-27}\begin{gathered}x=\\ \frac{1}{[a, \ldots e]}\left\{[b, \ldots e]+\frac{[a', \ldots e']}{[a, \ldots e']-\frac{[a, \ldots e][a'', \ldots e'']}{[a', \ldots e'']-\frac{[a', \ldots e'][a''', \ldots e''']}{[a'', \ldots e''']-\frac{[a'', \ldots e'']}{[a''', \ldots e''']y-[a''', \ldots d''']}}}}\right..\end{gathered}\tag{27}\]

\SecKey{11-s9}§ 9. It is clear how this formula continues for a still greater number of groups. Its use is best explained by applying it to some particular cases. If we take the number of elements in each group, up to now left undetermined, to be the same, say \(=m\), then \Go{en-eq-1901-27}{(27)} solves the problem of \emph{converting a continued fraction of the form adopted in} \Go{en-11-s1}{§ 1} \emph{into one with the number of terms reduced by a factor of \(m\).}

For example, to transform the continued fraction
\[(a, f, a', f', a'', f'', a''', \ldots)\]
into another with half as many terms, we must consider the elements \(b, \ldots e\), \(b', \ldots e'\), \(b'', \ldots e''\), and so on, to have been omitted, compared with \Go{en-eq-1897-26}{(26)}. Then
\[[b, \ldots e]=1,\quad [a, \ldots e]=a,\quad [a', \ldots e']=a',\text{ etc.}\]
and further by \Go{en-11-s5}{§ 5}, \emph{c}),
\[\begin{aligned}{}[a, \ldots e']=[a, f, a']&=afa'-a-a',\\{} [a', \ldots e'']&=a'f'a''-a'-a'',\end{aligned}\]
\NFolio{MB4}{521}etc. Hence by \Go{en-eq-1901-27}{(27)},
\[\EqKey{en-eq-1903-28}\frac{1}{a-\frac{1}{f-\frac{1}{a'-\frac{1}{f'-\text{ etc.}}}}}=\frac{1}{a}\left\{1+\frac{a'}{afa'-a-a'-\frac{aa''}{a'f'a''-a'-a''-\frac{a'a'''}{a''f''a'''-a''-a'''-\text{ etc.}}}}\right.\tag{28}\]
and also, if we take \(f\), \(f'\), \(f''\), \(\ldots\) with opposite signs,
\[\EqKey{en-eq-1903-29}\frac{1}{a+\frac{1}{f+\frac{1}{a'+\frac{1}{f'+\text{ etc.}}}}}=\frac{1}{a}\left\{1-\frac{a'}{afa'+a+a'-\frac{aa''}{a'f'a''+a'+a''-\text{ etc.}}}\right.\tag{29}\]

For example, if we set
\[a=f=a'=f'=\cdots=2\]
then by \Go{en-eq-1903-29}{(29)},
\[\begin{gathered}\sqrt{2}=1+\frac{1}{2+\frac{1}{2+\frac{1}{2+\frac{1}{2+\text{ etc.}}}}}=1+\frac{1}{2}\left\{1-\frac{2}{12-\frac{4}{12-\frac{4}{12-\text{ etc.}}}}\right.\\ =1+\frac{1}{2}\left\{1-\frac{1}{6-\frac{1}{6-\frac{1}{6-\text{ etc.}}}}\right.\end{gathered}\]
so that calculating \(\sqrt{2}\) by the latter continued fraction requires only half as many terms as calculating \(\sqrt{2}\) by the former. Since further, by \Go{en-eq-1903-28}{(28)},
\[\frac{1}{6-\frac{1}{6-\frac{1}{6-\text{ etc.}}}}=\frac{1}{6}\left\{1+\frac{1}{34-\frac{1}{34-\frac{1}{34-\text{ etc.}}}}\right.\]
we have
\[\sqrt{2}=1+\frac{1}{2}-\frac{1}{12}\left\{1+\frac{1}{34-\frac{1}{34-\text{ etc.}}}\right.\]
again doubling the speed of convergence, which is now four times as fast as in the original continued fraction.

\NFolio{MB4}{522}To reduce a continued fraction to one with a third as many terms, omit the elements \(c, \ldots e\), \(c', \ldots e'\), and so on, from \Go{en-eq-1897-26}{(26)} and \Go{en-eq-1901-27}{(27)}, and for brevity set
\[\begin{gathered}{}[a, b]=ab-1=\alpha,\quad [a', b']=\alpha',\quad [a'', b'']=\alpha'',\text{ etc.},\\{} [a, b, f, a', b']=abfa'b'-aa'b'-abb'-abf-fa'b'+a+f+b'=A,\\{} [a', b', f', a'', b'']=A',\quad [a'', \ldots b''']=A'',\text{ etc.}\end{gathered}\]
This gives
\[\frac{1}{a-\frac{1}{b-\frac{1}{f-\frac{1}{a'-\text{ etc.}}}}}=\frac{1}{\alpha}\left\{b+\frac{\alpha'}{A-\frac{\alpha\alpha''}{A'-\frac{\alpha'\alpha'''}{A''-\text{ etc.}}}}\right.\tag{30}\]

To have the individual fractions in the continued fraction on the left joined by addition, take the elements in the even-numbered places, that is, \(b\), \(a'\), \(f'\), \(b''\), \(a'''\), \(f'''\), \(\ldots\), with opposite signs. Thus let
\[\begin{gathered}{}[a, -b]=-ab-1=-\beta,\\{} [-a', b']=[a', -b']=-\beta',\\{} [a'', -b'']=-\beta'',\text{ etc.}\end{gathered}\]
Further, as is easy to see, the expansions of
\[[a, -b, f, -a', b']\text{ and }[-a, b, -f, a', -b']\]
are obtained by taking all the terms of the expansion of \([a,\penalty300  b,\penalty300  f,\penalty300  a',\penalty300  b']\) above with positive signs in one case and negative signs in the other. So set
\[\begin{gathered}{}[a, -b, f, \ldots]=B,\quad [-a', b', \ldots]=-[a', -b', \ldots]=-B',\\{} [a'', -b'', \ldots]=B'',\text{ etc.},\end{gathered}\]
and the previous equation becomes
\[\EqKey{en-eq-1906-31}\begin{gathered}\frac{1}{a+\frac{1}{b+\frac{1}{f+\frac{1}{a'+\text{ etc.}}}}}=\frac{1}{-\beta}\left\{-b-\frac{\beta'}{B-\frac{\beta\beta''}{-B'-\frac{\beta'\beta'''}{B''-\frac{\beta''\beta^{\text{IV}}}{-B'''-\text{ etc.}}}}}\right.\\ =\frac{1}{\beta}\left\{b+\frac{\beta'}{B+\frac{\beta\beta''}{B'+\frac{\beta'\beta'''}{B''+\text{ etc.}}}}\right.\end{gathered}\tag{31}\]

\NFolio{MB4}{523}Applying this to the numerical example above, in which every element was equal to \(2\), gives
\[\beta=\beta'=\cdots=5,\quad B=B'=\cdots=70\]
and hence
\[\begin{gathered}\sqrt{2}=1+\frac{1}{2+\frac{1}{2+\frac{1}{2+\text{ etc.}}}}=1+\frac{1}{5}\left\{2+\frac{5}{70+\frac{25}{70+\frac{25}{70+\text{ etc.}}}}\right.\\ =1+\frac{1}{5}\left\{2+\frac{1}{14+\frac{1}{14+\frac{1}{14+\text{ etc.}}}}\right.\end{gathered}\]
We thus have a continued fraction whose first \(m\) terms give the value of \(\sqrt{2}\) with the same accuracy as the first \(3m\) terms of the original.

\SecKey{11-s10}§ 10. It often happens in a continued fraction like \Go{en-eq-1897-26}{(26)} that between certain elements chosen arbitrarily the other elements recur always in the same way.

Let \(f\), \(f'\), \(f''\), \(\ldots\) be the elements between which the others repeat periodically, so that
\[a=a'=a''=\cdots,\quad b=b'=b''=\cdots,\text{ etc.},\quad e=e'=e''=\cdots\]
and therefore
\[[a, \ldots e]=[a', \ldots e']=[a'', \ldots e'']=\cdots\]
The reduced continued fraction \Go{en-eq-1901-27}{(27)}, in which a new term begins with each new period, can then be written a little more simply. For by \Go{en-eq-1887-21}{(21)} we get
\[[a, \ldots e']=[a, \ldots e]^{2}f-\{[a, \ldots d]+[b, \ldots e]\}[a, \ldots e]=A\{Af-D-B\}\]
if we set
\[[a, \ldots e]=A,\quad [b, \ldots e]=B,\quad [a, \ldots d]=D\]
and likewise
\[[a', \ldots e'']=A[Af'-D-B],\text{ etc.}\]
Hence after an easy reduction, \NFolio{MB4}{524}\[\EqKey{en-eq-1909-32}\begin{gathered}(a, \ldots e, f, a, \ldots e, f', a, \ldots e, f'', a, \ldots)=\\ =\frac{1}{A}\left\{B+\frac{1}{Af-D-B-\frac{1}{Af'-D-B-\frac{1}{Af''-\text{ etc.}}}}\right.\end{gathered}\tag{32}\]

For example, we get already from \Go{en-eq-1903-28}{(28)} and \Go{en-eq-1903-29}{(29)}
\[\frac{1}{a\mp\frac{1}{f\mp\frac{1}{a\mp\frac{1}{f'\mp\text{ etc.}}}}}=\frac{1}{a}\left\{1\pm\frac{1}{af\mp 2-\frac{1}{af'\mp 2-\frac{1}{af''\mp 2-\text{ etc.}}}}\right.\tag{33}\]
Further, for the expansion of \((a,\penalty300  b,\penalty300  f,\penalty300  a,\penalty300  b,\penalty300  f',\penalty300  a,\penalty300  b,\penalty300  f'',\penalty300  \ldots)\) we have
\[A=[a, b]=ab-1,\quad B=b,\quad D=a\]
and hence
\[\EqKey{en-eq-1910-34}\frac{1}{a-\frac{1}{b-\frac{1}{f-\frac{1}{a-\text{ etc.}}}}}=\frac{1}{ab-1}\left\{b+\frac{1}{(ab-1)f-a-b-\frac{1}{(ab-1)f'-a-b-\frac{1}{(ab-1)f''-\text{ etc.}}}}\right.\tag{34}\]

If only plus signs are to occur in the continued fraction on the left, so that the fraction to be reduced is
\[(a, -b, f, -a, b, -f', a, -b, f'', \ldots)\]
then because of the change in signs of \(a\) and \(b\) it seems necessary to go back to the general formula \Go{en-eq-1906-31}{(31)} to learn which \(a\) and which \(b\) on the left in \Go{en-eq-1910-34}{(34)} need to be taken with the opposite sign. We can, however, find the result directly from \Go{en-eq-1910-34}{(34)} as follows. As is easy to see,
\[(a, b, c, d, e, \ldots)=i\left(ai, \frac{b}{i}, ci, \frac{d}{i}, ei, \ldots\right)\]
for any value of \(i\). If we first set \(i=\sqrt{-1}\), then \(\frac{1}{i}=-i\), and
\[(a, b, c, d, e, \ldots)=i(ai, -bi, ci, -di, ei, \ldots)\]
and if we take \(b\), \(d\), \(f\), \(\ldots\) with opposite signs,
\[(a, -b, c, -d, e, \ldots)=i(ai, bi, ci, di, ei, \ldots).\]

\NFolio{MB4}{525}If further we set \(i=-1\), we get
\[(a, b, c, d, \ldots)=-(-a, -b, -c, -d, \ldots)\]
and with negative values of \(b\), \(d\), \(f\), \(\ldots\),
\[(a, -b, c, -d, \ldots)=-(-a, b, -c, d, \ldots).\]

Multiply equation \Go{en-eq-1910-34}{(34)} on both sides by \(i=\sqrt{-1}\) and write \(ai\), \(bi\), \(fi\), \(f'i\), \(\ldots\) in place of \(a\), \(b\), \(f\), \(f'\), \(\ldots\). The relations just established then give
\[\frac{1}{a+\frac{1}{b+\frac{1}{f+\frac{1}{a+\text{ etc.}}}}}=\frac{1}{ab+1}\left\{b+\frac{1}{(ab+1)f+a+b+\frac{1}{(ab+1)f'+a+b+\text{ etc.}}}\right.\tag{35}\]

\SecKey{11-s11}§ 11. If in \Go{en-eq-1909-32}{(32)} we take the recurring elements \(a, \ldots e\) in reverse order,
\[A=[a, \ldots e]=[e, \ldots a]\]
remains unchanged,
\[B=[b, \ldots e]\]
becomes
\[[d, \ldots a]=[a, \ldots d]=D\]
and \(D\) likewise becomes \(B\). Thus just as we have
\[(a, \ldots e, f, a, \ldots e, f', \ldots)=\frac{1}{A}\{B+(Af-D-B, Af'-D-B, \ldots)\}\]
in the same way we have
\[(e, \ldots a, f, e, \ldots a, f', \ldots)=\frac{1}{A}\{D+(Af-B-D, Af'-B-D, \ldots)\}\]
and consequently the difference is
\[\EqKey{en-eq-1914-36}\begin{gathered}(a, \ldots e, f, a, \ldots e, f', \ldots)-(e, \ldots a, f, e, \ldots a, f', \ldots)=\\ =\frac{B}{A}-\frac{D}{A}=(a, \ldots e)-(e, \ldots a),\end{gathered}\tag{36}\]
so this difference remains, remarkably enough, completely independent of the values of the elements \(f\), \(f'\), \(f''\), \(\ldots\). But notice that there must be infinitely many of them. That is, neither continued fraction on the left can ever terminate.

If the elements \(f\), \(f'\), \(f''\), \(\ldots\) are also equal to one another in inf., so that the continued fraction is wholly periodic, it can, as is well known, be regarded as the root of a quadratic equation \NFolio{MB4}{526}whose coefficients are rational functions of its elements \(a, \ldots e\), \(f\). For if we set
\[\EqKey{en-eq-1915-37}(a, \ldots e, f, a, \ldots e, f, a, \ldots)=x\tag{37}\]
then by \Go{en-eq-1852-2}{(2)} we also have
\[x=(a, \ldots e, f-x)\]
and hence by \Go{en-eq-1878-16}{(16)}, writing \(f-x\) for \(y\) there,
\[\EqKey{en-eq-1915-38}\{x-(a, \ldots e)\}\{f-x-(e, \ldots a)\}=\frac{1}{[a, \ldots e]^{2}}\tag{38}\]
or, since
\[f-(e, \ldots a)=\frac{1}{(f, \ldots a)}=\frac{[a, \ldots f]}{[a, \ldots e]},\text{ and }(a, \ldots e)=\frac{[b, \ldots e]}{[a, \ldots e]}\]
\[\EqKey{en-eq-1915-39}\{[a, \ldots e]x-[b, \ldots e]\}\{[a, \ldots f]-[a, \ldots e]x\}=1\tag{39}\]
or again, with the help of relation \Go{en-eq-1877-15}{(15)},
\[\EqKey{en-eq-1915-40}[a, \ldots e]x^{2}-\{[a, \ldots f]+[b, \ldots e]\}x+[b, \ldots f]=0\tag{40}\]
This is a quadratic equation from which, working backward by \Go{en-eq-1915-39}{(39)} and in agreement with \Go{en-eq-1909-32}{(32)}, we get
\[\begin{aligned}{}[a, \ldots e]x&=[b, \ldots e]+\frac{1}{[a, \ldots f]-[a, \ldots e]x}\\ &=[b, \ldots e]+\frac{1}{[a, \ldots f]-[b, \ldots e]-\frac{1}{[a, \ldots f]-\text{ etc.}}}\end{aligned}.\]

By \Go{en-eq-1915-38}{(38)}, the sum of the two roots
\[=(a, \ldots e)+f-(e, \ldots a).\]
Now since one root \(=(a,\penalty300  \ldots e,\penalty300  f,\penalty300  a,\penalty300  \ldots)\), the other
\[=f+(a, \ldots e)-(e, \ldots a)-(a, \ldots e, f, a, \ldots)\]
and hence by \Go{en-eq-1914-36}{(36)},
\[=f-(e, \ldots a, f, e, \ldots a, f, \ldots)=\frac{1}{(f, e, \ldots a, f, e, \ldots a, f, \ldots)}.\]

We conclude from this that \emph{the quadratic equation to which a periodic continued fraction of the form} \Go{en-eq-1915-37}{(37)} \emph{leads, and of which it is therefore one root, has as its other root the reciprocal of the continued fraction formed by reversing the elements of the first.}

\NFolio{MB4}{527}The same theorem can be derived directly from \Go{en-eq-1915-40}{(40)}. For since the value of \(x\) in \Go{en-eq-1915-37}{(37)} is one root of this equation, exchanging \(a, \ldots e\), \(f\) with \(f\), \(e, \ldots a\) makes \((f,\penalty300  e,\penalty300  \ldots b,\penalty300  a,\penalty300  f,\penalty300  e,\penalty300  \ldots b,\penalty300  a,\penalty300  f,\penalty300  \ldots)\) one root of the equation
\[[b, \ldots f]y^{2}-\{[a, \ldots f]+[b, \ldots e]\}y+[a, \ldots e]=0\]
But as we see at once, the roots of this equation are the reciprocals of the roots of \Go{en-eq-1915-40}{(40)}. So the reciprocal of \((f,\penalty300  \ldots a,\penalty300  f,\penalty300  \ldots a,\penalty300  \ldots)\) must also be a root of \Go{en-eq-1915-40}{(40)}.

The product of the two roots of equation \Go{en-eq-1915-40}{(40)} is
\[\frac{[b, \ldots f]}{[a, \ldots e]}=\frac{[b, \ldots f]}{[a, \ldots f]}\cdot\frac{[a, \ldots f]}{[a, \ldots e]}=\frac{(a, \ldots f)}{(f, \ldots a)}\]
and so we have the no less remarkable relation
\[\frac{(a, \ldots f, a, \ldots f, a, \ldots f, a, \ldots)}{(f, \ldots a, f, \ldots a, f, \ldots a, f, \ldots)}=\frac{(a, \ldots f)}{(f, \ldots a)}.\tag{41}\]

If the continued fraction is of the form \((a,\penalty300  -b,\penalty300  c,\penalty300  -d,\penalty300  \ldots)\), so that the individual fractions are joined by addition to the denominators that immediately precede them, we must distinguish whether the number of elements forming a period is even or odd. In the first case, in this form the elements of the same name always recur with the same signs, and the last element \(f\) of every period has a negative sign. Thus the second root corresponding to \((a,\penalty300  -b,\penalty300  \ldots e,\penalty300  -f,\penalty300  a,\penalty300  -b,\penalty300  \ldots)\) is
\[\frac{1}{(-f, e, \ldots -b, a, -f, e, \ldots)}=\frac{-1}{(f, -e, \ldots b, -a, f, -e, \ldots)}.\]

The same holds in the second case, when the number of periodic terms is odd. Then we must always count two periods as one, so that the elements recur periodically in sign as well as in absolute value.

Accordingly, for the quadratic equation to which a periodic continued fraction with only plus signs leads, we find the other root by taking the elements in reverse order and then dividing negative unity by the continued fraction. For instance, \NFolio{MB4}{528}\[x'=\frac{1}{a+\frac{1}{b+\frac{1}{c+\frac{1}{a+\frac{1}{b+\text{ etc.}}}}}}\text{ and }x''=-c-\frac{1}{b+\frac{1}{a+\frac{1}{c+\frac{1}{b+\text{ etc.}}}}}\]
are the two roots of the quadratic equation
\[(ab+1)x^{2}+(abc+a-b+c)x-bc-1=0.\]

If \(a\), \(b\), \(c\) are taken to be positive integers, as usual, then the root \(x'\) is a positive proper fraction, and \(x''\) is negative and greater than unity in absolute value.

The reciprocals of \(x'\) and \(x''\) are
\[y'=a+\frac{1}{b+\frac{1}{c+\text{ etc.}}}\text{ and }y''=\frac{-1}{c+\frac{1}{b+\frac{1}{a+\text{ etc.}}}}\]
and these are the roots of the equation
\[(bc+1)y^{2}-(abc+a-b+c)y-ab-1=0.\]

If here again we take \(a\), \(b\), \(c\) to be positive integers, then \(y'\) is greater than \(1\), and \(y''\) lies between \(0\) and \(-1\).

\SecKey{11-s12}§ 12. The way in which two periodic continued fractions go together as roots of a quadratic equation, as explained here, was discovered by \Sp{Galois} and made known in \Sp{Gergonne's} \emph{Annales}, vol. XIX. But I have seen only the notice in \Sp{de Férussac's} \emph{Bulletin des sciences mathém.}, April 1829, p. 254.

If we drop the condition imposed by \Sp{Galois}, though it was not expressly stated in the place cited, that \(a\), \(b\), \(c\), \(\ldots\) be positive integers, then the roots of a quadratic equation, provided they are real, can always be approximated by two continued fractions of this form.

To do this in the simplest possible way, we see that from the quadratic equation
\[x^{2}-px+q=0\]
it follows immediately that \NFolio{MB4}{529}\[x=\frac{q}{p-x}=\frac{q}{p-\frac{q}{p-\frac{q}{p-\text{ etc.}}}}=\left(\frac{p}{q}, p, \frac{p}{q}, p, \ldots\right).\]
Now if the equation has two real roots, so that \(p^{2}>4q\), this continued fraction converges and gives the \Sp{smaller} of the two roots in absolute value as accurately as desired. The \Sp{larger} in absolute value is
\[1:\left(p, \frac{p}{q}, p, \frac{p}{q}, \ldots\right)=p-\frac{q}{p-\frac{q}{p-\text{ etc.}}}.\]

To show this behavior of the roots, which we will call \(a\) and \(b\), write
\[p=a+b,\quad q=ab\]
The first continued fraction then becomes
\[\frac{ab}{a+b-\frac{ab}{a+b-\frac{ab}{a+b-\text{ etc.}}}}=\frac{am}{1+m-\frac{m}{1+m-\frac{m}{1+m-\text{ etc.}}}}=aM\]
if we also set \(b=am\) and put the continued fraction divided by \(a\) equal to \(M\). The approximations to \(M\) will be, in order,
\[M'=\frac{m}{1+m},\quad M''=\frac{m}{1+m-M'},\quad M'''=\frac{m}{1+m-M''}\]
and so on. Accordingly, if we set
\[M'=1-N',\quad M''=1-N'',\quad M'''=1-N'''\]
and so on, then
\[N'=\frac{1}{1+m},\quad N''=\frac{N'}{m+N'},\quad N'''=\frac{N''}{m+N''}\]
and so on, from which we further get
\[N'=\frac{1}{1+m},\quad N''=\frac{1}{1+m+m^{2}},\quad N'''=\frac{1}{1+m+m^{2}+m^{3}}\]
with the rest following the same rule. Now let \(b\) be the root of greater absolute value, so that \(m\) is greater than \(1\) in absolute value. Then as the terms progress, the \(N''^{\cdots}\) come closer and closer to zero, as close as we like, and the \(M''^{\cdots}\) consequently approach positive unity, so that \(M\) itself \NFolio{MB4}{530}equals \(1\). Thus the limit that the continued fraction above approaches is \(aM=a=\) the root of smaller absolute value.

\SecKey{11-s13}§ 13. Among continued fractions with recurring elements, those in which the recurring element is unity itself may deserve some further attention. It is easy to find that
\[(1, y)=\frac{y}{y-1},\quad (1, 1, y)=1-y,\quad (1, 1, 1, y)=\frac{1}{y},\quad (1, 1, 1, 1, y)=\frac{y}{y-1}\]
and so on, cycling through the three values. From this it follows that
\[(1, 1, a, 1, 1, b)=(1, 1, a-(1, 1, b))=(1, 1, a+b-1)=2-a-b\]
and likewise
\[(1, 1, a, 1, 1, b, 1, 1, c)=3-a-b-c,\text{ etc.}\]
We also have
\[\begin{gathered}(a, b, 1, 1, 1, c, d, e)=\left(a, b-(1, 1, 1, c-(d, e))\right)\\ =\left(a, b-\frac{1}{c-(d, e)}\right)=(a, b-(c, d, e))=(a, b, c, d, e).\end{gathered}\]

So if three elements equal to unity occur immediately one after another in the expression for a continued fraction, we can omit them without changing its value. For example,
\[(1, 1, 1, a, 1, 1, 1, b, 1, 1, 1, c)=(a, b, c).\]

There are countless other cases in which several consecutive elements can be struck out of the expression for a continued fraction without changing its value. For, as is already clear from the preceding special case, to omit the elements \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\lambda\), \(\mu\), \(\nu\) from a continued fraction such as \((a,\penalty300  b,\penalty300  \alpha,\penalty300  \beta,\penalty300  \ldots \nu,\penalty300  c,\penalty300  d,\penalty300  \ldots)\), it is only necessary that for every value of \(y\) we have
\[(\alpha, \beta, \ldots \mu, \nu, y)=(y)=\frac{1}{y}\]
or, expanding this equation by \Go{en-eq-1878-16S}{(16*)},
\[[\alpha, \ldots \nu]-[\alpha, \ldots \mu]\frac{1}{y}-[\beta, \ldots \nu]y+[\beta, \ldots \mu]=0\]
Since \(y\) is undetermined, this gives the three conditions \NFolio{MB4}{531}\[[\alpha, \ldots \nu]+[\beta, \ldots \mu]=0\tag{\(a\)}\]
\[[\alpha, \ldots \mu]=0\tag{\(b\)}\]
\[[\beta, \ldots \nu]=0\tag{\(c\)}\]
which can be put in a still more convenient form for use, as follows. By \Go{en-eq-1877-15}{(15)} we have
\[[\alpha, \ldots \mu][\beta, \ldots \nu]-[\alpha, \ldots \nu][\beta, \ldots \mu]=1\]
and hence by \((a)\), \((b)\), \((c)\),
\[[\beta, \ldots \mu]=\pm 1.\tag{\(d\)}\]

With this we get, by \((b)\),
\[[\alpha, \ldots \mu]=\alpha[\beta, \ldots \mu]-[\gamma, \ldots \mu]=0\]
and hence
\[\alpha=\pm[\gamma, \ldots \mu]\tag{\(e\)}\]
and likewise by \((c)\),
\[\nu=\pm[\beta, \ldots \lambda].\tag{\(f\)}\]

So choose all but one of the elements \(\beta, \ldots \mu\) at will and determine that one with the help of equation \((d)\), whereupon \(\alpha\) and \(\nu\) follow from \((e)\) and \((f)\).

Thus for five elements \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), for example, if we take \(\beta\) and \(\delta\) arbitrarily and keep only the upper of the paired signs, we have
\[\gamma=\frac{1+\beta+\delta}{\beta\delta},\quad \alpha=\frac{1+\delta}{\beta},\quad \varepsilon=\frac{1+\beta}{\delta}.\]
So if we set \(\beta=\delta=1\), then \(\gamma=3\), \(\alpha=\varepsilon=2\), and
\[(\ldots a, b, 2, 1, 3, 1, 2, c, d, \ldots)=(\ldots a, b, c, d, \ldots).\]

\Head{\HeadMark{11-h1936}{Application of the Theory of Continued Fractions to Dioptrics}Application of the Theory of Continued Fractions to Dioptrics}
\SecKey{11-s14}§ 14. In a system of three lenses with a common axis, let \(a\) be the reciprocal of the focal length of the first lens, that is, the one that receives the light first. Let \(c\) and \(e\) be the reciprocals of the focal lengths of the second and third lenses, \(b\) the distance of the second lens from the first, and \(d\) the distance of the third from the second. Both distances are positive, since we take the positive direction of the axis \NFolio{MB4}{532}of the lenses to be the one in which the light travels. The quantities \(a\), \(c\), \(e\) are positive or negative according as the lenses to which they belong are convex or concave. Finally let \(x\) be the distance of the first lens from an object and \(y\) the distance of the image formed by the three lenses from the last lens. It follows from the basic formulas of dioptrics (cf. the paper\Fn{pp. 479--501 of this volume.} \emph{Ueber die Haupteigenschaften eines Systems von Linsengläsern}\Qm{39}\Qt{39}{``On the principal properties of a system of lenses''}, \Go{en-10-s3}{§ 3}) that
\[y=(e, d, c, b, a, x)\tag{5}\]
and the equation between \(x\) and \(y\) is similar for any other number of lenses. But we can also give this equation the form
\[\EqKey{en-eq-1937-16}\{x-\alpha\}\{y-\beta\}=\gamma^{2}\tag{16}\]
where
\[\alpha=(a, \ldots e),\quad \beta=(e, \ldots a),\quad \gamma=\frac{1}{[a, \ldots e]}.\]
So if \(P\) designates the center of the first lens, \(Q\) the center of the last, \(X\) the position of the object, and \(Y\) the position of the image, and we choose two points \(F\), \(G\) on the axis so that
\[FP=\alpha,\quad QG=\beta\]
then
\[x-\alpha=XP-FP=XF,\quad y-\beta=QY-QG=GY\]
and \Go{en-eq-1937-16}{(16)} becomes
\[XF\cdot GY=\gamma^{2}.\]

Thus if \(X\) is at \(F\), \(Y\) is infinitely far away, and if \(X\) is moved out to infinity, \(Y\) moves to \(G\).

\emph{In general, though, the negative of the product of the distances of the object and the image from the points \(F\) and \(G\)} (negative, since \(XF\cdot GY=-FX\cdot GY\)) \emph{is equal to a constant square.}

By analogy with the properties of a single lens, I therefore called \(F\) and \(G\) the \Sp{two focal points} of the system of lenses in that paper (\Go{en-10-s8}{§ 8}), and \(\gamma\) its \Sp{focal length}. But there I called \(F\) the first and \(G\) the second focal point. It may be more descriptive and therefore more fitting to call \(F\), the position of the object for an infinitely distant image, \Sp{the object focal point}, and likewise to call \(G\) the \Sp{image focal point}.

Now suppose \(Q\) is no longer the last lens but is followed on the same axis by a second system of lenses, which is determined by the constants \(a', \ldots e'\) just as the first system is \NFolio{MB4}{533}by \(a, \ldots e\). Call the centers of the first and last lenses of the second system \(P'\) and \(Q'\), and let its focal points be \(F'\), \(G'\) and its focal length \(=\gamma'\). Then (\Go{en-fig-MB4_533.1}{Fig. 1}),
\[F'P'=(a', \ldots e')=\alpha',\quad Q'G'=(e', \ldots a')=\beta',\quad \gamma'=\frac{1}{[a', \ldots e']}.\]

\Figs{\OneFig{MB4_533.1}{1}}
But if we also set \(QP'\), the distance of the first lens of the second system from the last lens of the first, equal to \(f\), then \(a, \ldots e\), \(f\), \(a', \ldots e'\) are the constants of both systems taken as a single system. Its focal points \(F''\), \(G''\) and focal length \(\gamma''\) are determined by the equations
\[F''P=(a, \ldots e')=\alpha'',\quad Q'G''=(e', \ldots a)=\beta'',\quad \gamma''=\frac{1}{[a, \ldots e']}.\]

Once the focal points and focal lengths of the two separate systems are given, these focal points and the focal length of the whole system can be found very easily from the relations between \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\ldots\) \(\gamma''\) found in \Go{en-11-s6}{§ 6}. For we have
\[\begin{gathered}\delta=f-\beta-\alpha'=QP'-QG-F'P'=GF',\\ \alpha''-\alpha=F''P-FP=F''F,\quad \beta''-\beta'=Q'G''-Q'G'=G'G'',\end{gathered}\]
and with these equations \((g)\) and \((h)\) in \Go{en-11-s6}{§ 6} become
\[F''F=\frac{\gamma^{2}}{GF'},\quad G'G''=\frac{\gamma'^{2}}{GF'},\quad \gamma''=\sqrt{F''F\cdot G'G''}=\frac{\gamma\gamma'}{GF'}\]
as required.

\SecKey{11-s15}§ 15. These equations are so simple that we may hope to find them even without appealing to the relations borrowed from the theory of continued fractions. Indeed, let \(F\), \(G\) be the two focal points of a single lens, \(\gamma\) its focal length, and let the object be at \(X\) and the image at \(Y\). Then from the familiar basic formula for a single lens (\emph{Haupt-Eigensch.}, \Go{en-10-s8}{§ 8}) it follows without difficulty that
\[XF\cdot GY=\gamma^{2}.\tag{\(a\)}\]

We need not take account of the fact that \(\gamma=\frac{1}{2}FG\) for a single lens. Let the light leaving this lens fall \NFolio{MB4}{534}on a second lens with the same axis as the first, whose focal points and focal length we designate by \(F'\), \(G'\), and \(\gamma'\). For this second lens \(Y\) serves as the object. Let the image formed by the second lens from \(Y\), or by both lenses from \(X\), be \(Z\). Then
\[YF'\cdot G'Z=\gamma'^{2}.\tag{\(b\)}\]

Now let \(F''\), \(G''\) be the two focal points of the two lenses taken as \Sp{one} system. By the definition given above, when \(X\) is at \(F''\), \(Z\) must lie infinitely far away. Then by \((b)\), \(Y\) must coincide with \(F'\), and hence by \((a)\),
\[F''F\cdot GF'=\gamma^{2}.\tag{\(c\)}\]

If, secondly, \(X\) is infinitely far away, so that by \((a)\), \(Y\) moves to \(G\), then \(Z\) must be at \(G''\). With this, by \((b)\),
\[GF'\cdot G'G''=\gamma'^{2}.\tag{\(d\)}\]

But combining \((a)\) and \((c)\) gives
\[XF:GF'=F''F:GY=XF-F''F:GF'-GY=XF'':YF'\tag{\(e\)}\]
and likewise from \((b)\) and \((d)\) we have
\[YF':G'G''=GF':G'Z=GF'-YF':G'Z-G'G''=GY:G''Z\tag{\(f\)}\]
and further from these
\[F''F:XF''=GY:YF'=G''Z:G'G''\]
hence
\[XF''\cdot G''Z=F''F\cdot G'G''=\frac{\gamma^{2}\gamma'^{2}}{GF'^{2}}.\tag{\(g\)}\]

A system of two lenses therefore also has the property of a single lens that the negative of the product of the distances of object and image from their focal points is a constant square. If then by analogy we call the root of this square the focal length of the system and designate it by \(\gamma''\), we have
\[F''F\cdot G'G''=\gamma''^{2}.\tag{\(h\)}\]

This proves our proposition for a system of two lenses and for one of any greater number. For from what we proved about two lenses, \(F\), \(G\), \(\gamma\) in \((a)\) can now designate the focal points and focal length of a system of two lenses, and \(F'\), \(G'\), \(\gamma'\) can belong to a third lens following the first two, or to a third and fourth lens in \NFolio{MB4}{535}combination. The proposition thus also holds for a system of three or four lenses, and so on.

In general, then, we can refer \(F\), \(G\), \(\gamma\) to a system of any number of lenses, and likewise \(F'\), \(G'\), \(\gamma'\) to a second system of the same kind following the first. The focal points \(F''\), \(G''\) and focal length \(\gamma''\) for both systems combined then follow from formulas \((c)\), \((d)\), and \((h)\), the same formulas we found at the end of the last section by the theory of continued fractions.

We can combine three successive systems by first combining the first and second and adding the third to their combination, or by beginning with the combination of the second and third and adding the first at the end. Both ways must give the same focal points and the same focal length for the three systems taken as a single system. If there are still more systems to combine, there are also more ways to combine them all. The one proviso to keep in mind is that a lens that belongs to neither of the two systems being combined must never lie between them.

\SecKey{11-s16}§ 16. These combinations of systems bear some resemblance to the way we find the center of gravity of a system of weighted points. What are single points there are pairs of points here, namely pairs of corresponding focal points. The weights of the points there correspond to the focal lengths belonging to the pairs of focal points here. And just as gradually combining weighted points, in whatever order, always gives the same center of gravity with the same weight, the different possible ways of combining the systems here always give the same two focal points and the same focal length. A telescope corresponds to the case in which the sum of the weights, which can be negative as well as positive, equals zero and the center of gravity therefore lies infinitely far away. For in a system of lenses forming a telescope, both focal points are likewise infinitely far away. Finally, the still more special case in which the positive and negative weights are in equilibrium can be compared with a telescope whose magnification equals \(1\), and which therefore shows near \NFolio{MB4}{536}and distant objects at their natural size. The effects of the lenses cancel each other here, just as the effects of the forces do there.

Such a dioptric equilibrium, though not a quite perfect one, occurs in a system of two lenses with equal positive focal lengths separated by twice this focal length. For here the image is always the same size as the object, though inverted, and always closer to the eye than the object by four times the focal length of either lens.

A more perfect equilibrium, in which the image and object have the same size and the same distance from the eye, can be brought about by placing a third lens midway between those two lenses, with a focal length one-quarter of theirs. Or, more generally, if in a system of three lenses the letters \(a\), \(b\), \(c\), \(d\), \(e\), \(x\), \(y\) are taken in the same sense as in \Go{en-11-s14}{§ 14}, the distance of the image from the object equals \(x+b+d+y\). So if we give the equation \(x=(a, \ldots e, y)\) the form \Go{en-eq-1878-16S}{(16*)} of \Go{en-11-s5}{§ 5} and set
\[y=-(b+d+x)\]
in it, since the image is always to coincide with the object, we get an equation quadratic in \(x\). Because it must hold for every value of \(x\), it yields the three conditions
\[[a, \ldots e]=0,\quad [a, \ldots d]-[b, \ldots e]=0,\quad [b, \ldots e](b+d)+[b, \ldots d]=0\]
which by relation \Go{en-eq-1877-15}{(15)} reduce to
\[[a, \ldots d]=[b, \ldots e]=\pm 1,\quad b+d\pm[b, \ldots d]=0.\]
If we take the lower signs here, since the upper signs, as is easy to find, lead to a system of three plane glass plates, further calculation gives the focal lengths of the three lenses in terms of their distances from one another,
\[\frac{1}{a}=\frac{b(b+d)}{2d},\quad \frac{1}{c}=\frac{bd}{2(b+d)},\quad \frac{1}{e}=\frac{d(b+d)}{2b}\]
from which we can find the focal lengths \(\frac{1}{a}\), etc., given the distances \(b\) and \(d\). Eliminating \(b\) and \(d\) gives the not uninteresting relation between the focal lengths alone, \NFolio{MB4}{537}\[\frac{1}{\sqrt{ae}}=\frac{1}{\sqrt{ac}}+\frac{1}{\sqrt{ce}}.\]

This system of lenses is a telescope, since by the relation \(x+b+d+y=0\), \(x=\infty\) also gives \(y=\infty\), as the equation \([a, \ldots e]=0\) also shows (\emph{H.-E.}, \Go{en-10-s11}{§ 11}). The ratio between the diameters of the object and the image in a telescope constructed from the elements \(a, \ldots e\)
\[=-[b, \ldots e]:(-1)^{3}\]
(\emph{H.-E.}, \Go{en-10-s13}{§ 13}), hence in the present case \(=1:-1\), that is, the image is the same size as the object but inverted.

For the effects of the lenses to cancel each other completely, so that the image always appears the same size as the object, at the same distance from the eye, and in the same orientation as the object, at least four lenses are needed if none of the distances between them is to be zero.

\SecKey{11-s17}§ 17. The general proposition (proved in \emph{H.-E.}, \Go{en-10-s9}{§ 9}) \emph{that in a system of lenses that do not form a telescope the diameters of the object and image are in the ratio of the square roots of their distances from their focal points} can also be proved very simply by what we developed just before.

For a single lens this follows readily from the basic formulas of dioptrics (\emph{H.-E.}, \Go{en-10-s8}{§ 8}). So if, as before, \(F\), \(G\) and \(F'\), \(G'\) are the focal points of two lenses, and \(x\), \(y\), \(z\) are the respective diameters of the object at \(X\), the image formed by the first lens at \(Y\), and the image formed by both together at \(Z\), we have
\[x:y=\sqrt{XF}:\sqrt{GY},\quad y:z=\sqrt{YF'}:\sqrt{G'Z}\]
hence
\[x:z=\sqrt{XF\cdot YF'}:\sqrt{GY\cdot G'Z}.\tag{\(i\)}\]

But if \(F''\), \(G''\) are the focal points of the system formed by the two lenses, then by \((e)\) and \((f)\) in \Go{en-11-s15}{§ 15} we have
\[XF:GF'=XF'':YF',\text{ and }GF':G'Z=GY:G''Z\]
and hence
\[XF:G'Z=XF''\cdot GY:YF'\cdot G''Z\]
and
\[x:z=\sqrt{XF''}:\sqrt{G''Z}.\tag{\(k\)}\]
\NFolio{MB4}{538}Our proposition therefore holds also for a system of two lenses, and consequently for systems of three, four, and so on, if we take \(F\), \(G\) in turn as the focal points of a system of two, three, and so on.

\SecKey{11-s18}§ 18. If two systems of lenses determined by \(F\), \(G\), \(\gamma\) and \(F'\), \(G'\), \(\gamma'\) are to form a telescope, then when the object (image) is infinitely far away the position \(G''\) (\(F''\)) of the image (object) must also be infinitely far away. The focal points \(F''\), \(G''\) of a telescope are therefore two infinitely distant points, and hence by \((c)\) or \((d)\), \(GF'=0\). That is,

\emph{When two systems together form a telescope, the image focal point of the first system coincides with the object focal point of the second.}

With this we have
\[YF'=YG=-GY\]
and therefore by equations \((a)\) and \((b)\),
\[XF:ZG'=\gamma^{2}:\gamma'^{2}\]
so also, if \(X'\), \(Z'\) are two other corresponding positions of object and image,
\[XX':ZZ'=\gamma^{2}:\gamma'^{2}.\]
Proportion \((i)\), however, becomes
\[x:z=\sqrt{XF}:\sqrt{ZG'}=\pm\gamma:\gamma'.\]
From this we deduce the propositions proved in \emph{H.-E.}, \Go{en-10-s13}{§ 13}.

\emph{In a telescope the ratio \(\gamma':\gamma\) of the true} (rather than apparent) \emph{diameters of the image and the object, as well as the ratio \(\gamma'^{2}:\gamma^{2}\) of their velocities when the object is moved along the axis, is constant, and the latter ratio equals the square of the former.}

The ratio of the apparent diameters of image and object is compounded of the ratio of their true diameters and the inverse ratio of their distances from the eye. Hence the \Sp{magnification} of the telescope, or the ratio of the apparent diameters of image and object when both are infinitely far away and thus the distances of the points \(F\), \(G'\) from the eye are negligible compared with those of the points \(X\) and \(Z\),
\[=(\gamma':\gamma):(\gamma'^{2}:\gamma^{2})=\gamma:\gamma'.\]

\NFolio{MB4}{539}\emph{The magnification of a telescope is therefore equal to the inverse ratio of the true diameters of image and object.}

\Sp{Additions}. \emph{a}) \emph{If we imagine a system of lenses forming a telescope divided into two systems} (which can be done in \(n-1\) ways if the telescope consists of \(n\) lenses), \emph{then the image focal point of the first system always coincides with the object focal point of the second, and the focal length of the first system divided by the focal length of the second always equals the magnification}. These two properties are quite analogous to those long known for a telescope consisting of only two lenses. Thus for a telescope with two or more eyepiece lenses, too, we find the magnification by dividing the focal length of the objective by that of the system of eyepiece lenses.

\emph{b}) If the magnification of a telescope equals unity, then
\[\gamma=\gamma',\text{ hence }x=z\text{ and }XF=ZG'\]
that is, the image is always the same size as the object and is always separated from it by a distance \(=FG'\). So if the image is always to coincide with the object as well, we must have \(FG'=0\). It follows that if such a telescope (cf. \Go{en-11-s16}{§ 16}) is divided into two systems, these always have equal focal lengths and the unlike focal points of the two systems coincide, \(F'\) with \(G\) and \(G'\) with \(F\).

\selectlanguage{english}\frenchspacing
\UnitStart{12}{No. 12}{12. Development of the Theory of Dioptric Images by Means of Collineation (1855)}
\Source{\emph{Leipziger Sitzungsberichte, mathem.-phys. Classe}~7 (1855). \emph{Gesammelte Werke}~IV (1887), pp.~541--568}
\PaperTitle{\NFolio{MB4}{541}Development of the Theory of Dioptric Images by Means of Collineation}
\Center{[Berichte der K. Sächs. Gesellschaft der Wissenschaften zu Leipzig, Math.-phys. Classe, vol. 7, pp. 8--32, meeting of February 10, 1855.]}
\NFolio{MB4}{543}In 1830, in a paper published in volume 5 of \Sp{Crelle}'s \emph{Journal für Mathematik}, I worked out the principal properties of a system of lenses using continued fractions. I supplied an addendum at the end of a paper in volume 6 of the same journal, which conversely deduces several properties and transformations of continued fractions from those propositions of dioptrics.

But as I have lately convinced myself, the principal properties of a system of lenses and the theory of dioptric images in general can be derived far more simply by purely geometrical means, using the theory of collineation in place of continued fractions. The purpose of this paper is to show this. I have gone back to the law of refraction itself, for it can be recast so that the principal proposition about dioptric images follows immediately from its new form. At the same time the collineation between a range of objects and the corresponding range of images becomes plain, as does the service it may render to the foundations of dioptrics in general.

I have also treated the subject much more generally here than in those earlier works. There I investigated only systems of lenses and took the thicknesses of the lenses to be vanishingly small. Here I first considered how images arise from a range of objects in a system of media adjoining each other at spherical surfaces, and only then moved to the more special case in which the media are alternately air and glass, that is, a system of lenses of arbitrary thickness. On the whole, the results of my earlier investigations are unchanged by \NFolio{MB4}{544}this more general treatment, as could already be foreseen from the excellent works on the same subject published in 1841 by \Sp{Gauss} (\emph{Dioptrische Untersuchungen}) and \Sp{Bessel} (\emph{Astron. Nachr.}, vol. 18, p. 97).

\ShortRule
\SecKey{12-s1}§ 1. When a ray of light passes from one transparent medium into another, let \(p\) be the incident ray, \(E\) the point of incidence, \(c\) the normal at that point, and \(p_1\) the refracted ray. The three straight lines \(c\), \(p\), \(p_1\) that intersect at \(E\) then lie in a plane, the \Sp{plane of refraction}. Choose the positive sense of rotation in this plane and the positive direction of \(c\) arbitrarily. Provided the positive directions of \(p\) and \(p_1\) are taken in the direction in which the light travels (or both opposite to it), and if \(m:1\) designates the ratio of refraction, we have
\[\EqKey{en-eq-1975-1}\sin pc:\sin p_1c=m:1.\tag{1}\]

Now draw an arbitrary straight line \(a\) in the plane of refraction that does not pass through \(E\) and meets \(c\), \(p\), \(p_1\) at \(C\), \(P\), \(P_1\), respectively. Then the lines
\[\begin{array}{l}p, a, c\text{ form a triangle, the corresponding opposite vertices being }C, E, P,\\ p_1, a, c\quad\text{-}\quad\text{-}\quad\text{-}\quad\text{-}\quad\text{-}\quad C, E, P_1,\end{array}\]
and thus, taking the positive direction of \(a\) arbitrarily, we have, with the signs included,
\[\frac{\sin pc}{\sin ca}=\frac{CP}{PE}\text{ and }\frac{\sin p_1c}{\sin ca}=\frac{CP_1}{P_1E}\]
which in combination with \Go{en-eq-1975-1}{(1)} yields
\[\EqKey{en-eq-1976-2}\frac{CP}{PE}:\frac{CP_1}{P_1E}=m:1.\tag{2}\]
\NFolio{MB4}{545}This proportion, like \Go{en-eq-1975-1}{(1)}, can be taken as an expression of the \Sp{law of refraction}.\Fn{If we draw the straight line \(a\) in the plane of refraction parallel to \(c\), \(C\) moves to infinity, the ratio \(CP:CP_1\) then \(=1:1\), and \Go{en-eq-1976-2}{(2)} reduces to
\[P_1E:PE=m:1\]
which is the form \Sp{Snell} found for the law of refraction.}

\Figs{\OneFig{MB4_544.unnumbered}{}}
\SecKey{12-s2}§ 2. Now consider only the case in which \(\sin pc\), and hence also \(\sin p_1c\), is very small. Place the arbitrary straight line \(a\) so that \(\sin ca\) is also very small. As is then most natural, take the positive directions of \(a\) and \(c\) to be very nearly in the direction of the light itself, as opposed to the reverse direction. Let \(D\) be the foot of the perpendicular from \(E\) to \(a\). Then the line segments \(PE\), \(P_1E\), \(CE\) differ from \(PD\), \(P_1D\), \(CD\), respectively, only by quantities of the second order. Neglecting these, we can write
\[\EqKey{en-eq-1978-3}\frac{CP}{PD}:\frac{CP_1}{P_1D}=m:1\tag{3}\]
instead of \Go{en-eq-1976-2}{(2)}.

\SecKey{12-s3}§ 3. Proportion \Go{en-eq-1978-3}{(3)} will form the basis of all the following investigations. The first thing that follows from it is that the points \(P\), \(C\), \(D\) on the straight line \(a\) also determine the point \(P_1\) on it, so as long as the first three retain their positions, the last also stays where it is. Thus all rays passing through \(P\) and making very small angles with \(a\) will after refraction meet the straight line \(a\) at \(P_1\), provided only that the normal at the point of incidence of every ray passes through \(C\) and that the distance of the point of incidence from \(C\) always equals \(CE=CD\). That is, the normal to every surface element at which a ray is refracted must meet the point \(C\), and every such element must be at distance \(CD\) from \(C\). In other words, all these elements must belong to a sphere of center \(C\) and radius \(CD\).

\emph{Thus when light passes from one transparent medium into another, if the common boundary of the two media is part of a spherical surface, a pencil of rays whose center is \(P\) and whose rays are incident nearly perpendicularly on the boundary surface is transformed into another pencil. Its center \(P_1\) lies on a straight line with \(P\) and with the center \(C\) of the sphere, and lies,} \NFolio{MB4}{546}\emph{by} \Go{en-eq-1978-3}{(3)}, \emph{in such a way that if this straight line meets the boundary surface at \(D\), the ratio of the ratios in which the segment \(CD\) is divided, once at \(P\) and once at \(P_1\), equals the ratio of refraction.}

\SecKey{12-s4}§ 4. As is customary in dioptrics, let us call the center of the pencil of incident rays the \Sp{object}, and the center of the pencil of refracted rays the \Sp{image}. With this and with the assumptions and notation made before, let \(P\), \(Q\), \(R\), \(\ldots\) be several objects lying on a straight line \(a\) with \(C\). Then their images \(P_1\), \(Q_1\), \(R_1\), \(\ldots\) also lie on \(a\), and
\[\frac{CP}{PD}:\frac{CP_1}{P_1D}=\frac{CQ}{QD}:\frac{CQ_1}{Q_1D}=\frac{CR}{RD}:\frac{CR_1}{R_1D}=\text{ etc.}=m:1\]
hence also
\[\frac{CP}{PD}:\frac{CQ}{QD}=\frac{CP_1}{P_1D}:\frac{CQ_1}{Q_1D},\quad \frac{CP}{PD}:\frac{CR}{RD}=\frac{CP_1}{P_1D}:\frac{CR_1}{R_1D},\text{ etc.}\]

Thus the ratio of the ratios in which \(CD\) is divided, once at \(P_1\) and once at \(Q_1\), or, to put it briefly, the \Sp{cross-ratio} of \(C\), \(D\), \(P_1\), \(Q_1\), equals the cross-ratio of \(C\), \(D\), \(P\), \(Q\). The cross-ratio of \(C\), \(D\), \(P_1\), \(R_1\) equals that of \(C\), \(D\), \(P\), \(R\), and so on. Or more briefly still, the cross-ratios that the three points \(C\), \(D\), \(P_1\) form in turn with \(Q_1\), \(R_1\), \(\ldots\) equal those of \(C\), \(D\), \(P\) with \(R\), \(Q\), \(\ldots\), respectively.

\SecKey{12-s5}§ 5. It is well known that four straight lines in a plane that intersect at one point cut every other straight line in the plane in one and the same cross-ratio. Thus if the four lines cut a fifth at \(F\), \(G\), \(H\), \(I\) and a sixth at \(F_1\), \(G_1\), \(H_1\), \(I_1\), respectively, then
\[\frac{FH}{HG}:\frac{FI}{IG}=\frac{F_1H_1}{H_1G_1}:\frac{F_1I_1}{I_1G_1}.\]

The converse is just as well known. If the proportion just mentioned holds between four points \(F, \ldots I\) on one straight line and four points \(F_1, \ldots I_1\) on another, and we place the two lines relative to \NFolio{MB4}{547}one another so that two points of the same name, say \(F\) and \(F_1\), coincide, then the straight lines \(GG_1\), \(HH_1\), \(II_1\) joining the three remaining pairs of points of the same name always intersect at one point.

Suppose, then, that we have a system of \(n\) points \(F\), \(G\), \(H\), \(I\), \(K\), \(\ldots\) on one straight line and that the \(n\) points \(F_1\), \(G_1\), \(H_1\), \(I_1\), \(K_1\), \(\ldots\), likewise lying on a straight line, correspond to them so that the \(n-3\) cross-ratios of some three points \(F\), \(G\), \(H\) of the one system with each of the \(n-3\) remaining points \(I\), \(K\), \(\ldots\) of that system equal in turn the cross-ratios between the corresponding points of the other system. Then by the latter proposition, if the two straight lines are placed so that two corresponding points such as \(F\) and \(F_1\) coincide, all the straight lines \(GG_1\), \(HH_1\), \(II_1\), \(KK_1\), \(\ldots\) intersect at one point. Applying the former proposition, we conclude further that under these assumptions every other cross-ratio between four points of one system also equals the cross-ratio between the corresponding points of the other, for instance, the cross-ratio of \(K\), \(H\), \(I\), \(G\) equals that of \(K_1\), \(H_1\), \(I_1\), \(G_1\).

Now these assumptions hold for the two systems
\[C, D, P, Q, R, \ldots\text{ and }C, D, P_1, Q_1, R_1, \ldots\]
of the last section. Thus, for example, the cross-ratios of \(D\), \(P_1\), \(Q_1\), \(R_1\), of \(R_1\), \(Q_1\), \(P_1\), \(S_1\), etc., equal the cross-ratios of \(D\), \(P\), \(Q\), \(R\), of \(R\), \(Q\), \(P\), \(S\), etc., respectively.

\SecKey{12-s6}§ 6. Two systems of points, each lying on a straight line, are said to be \Sp{related by a collineation} if every cross-ratio in one system equals the cross-ratio between the corresponding points in the other.

By what we have just proved, the two systems \(C\), \(D\), \(P\), \(Q\), \(R\), \(\ldots\) and \(C\), \(D\), \(P_1\), \(Q_1\), \(R_1\), \(\ldots\) thus stand in this relationship. That is,

\emph{If the common boundary of two adjoining transparent media is part of a spherical surface, then for a range of objects lying on a straight line \(a\) with the center \(C\) of the spherical surface, the range of images also lies on \(a\) and is related to the range of objects by a collineation. Further, \(C\) and the point \(D\) at which \(a\) meets the boundary surface correspond} \NFolio{MB4}{548}\emph{to themselves, so that the image of an object at \(C\) or \(D\) is likewise at \(C\) or \(D\), respectively.}

\SecKey{12-s7}§ 7. Now imagine a third transparent medium immediately after the second, a fourth immediately after the third, and so on. Let the common boundary of the second and third, that of the third and fourth, and so on, be parts of spherical surfaces, just like that of the first and second. And let the centers of all these spherical surfaces lie on the straight line \(a\), which we accordingly call the \Sp{axis of the media}. As the light goes on from the second medium into the third, the previous images \(P_1\), \(Q_1\), \(R_1\), \(\ldots\) take the place of objects, and a range of images \(P_2\), \(Q_2\), \(R_2\), \(\ldots\) is formed. Since \(P_1\), \(Q_1\), \(\ldots\) and the center of the second spherical surface are on \(a\), this range also lies on \(a\) and is related by a collineation to the range \(P_1\), \(Q_1\), \(\ldots\). But the definition given above of a collineation between two systems of points on straight lines shows at once that if two such systems are each related by a collineation to one and the same third system, they are related by a collineation to each other. Consequently the range of images \(P_2\), \(Q_2\), \(R_2\), \(\ldots\) is also related by a collineation to the range of objects \(P\), \(Q\), \(R\), \(\ldots\).

The same holds for the entry of the light into each of the following media, so we conclude as follows.

\emph{All the ranges of images produced from a range of objects on the axis by the successive passage of light from the first into the following media likewise lie on the axis and are related by collineations to one another and to the range of objects.}

\SecKey{12-s8}§ 8. For the range of objects and any one of the ranges of images that follow it, let the point of the axis at which an object must lie for its image to be infinitely far away be the \Sp{object focal point}, and let the position of the image of an infinitely distant object on the axis be the \Sp{image focal point}. Let \(F\) designate the first focal point, \(G\) the second, and \(U\) the infinitely distant point on the axis. If the images of any two other points \(P\) and \(Q\) on the axis, taken as objects, are at \(P_1\) and \(Q_1\), then \(P\) and \(P_1\), \(Q\) and \(Q_1\), \(F\) and \(U\), \(U\) and \(G\) are four pairs of corresponding points of the two ranges. By the collineation between the ranges, and by the definition of this relationship given in \Go{en-12-s6}{§ 6}, we must have \NFolio{MB4}{549}\[\frac{PF}{FQ}:\frac{PU}{UQ}=\frac{P_1U}{UQ_1}:\frac{P_1G}{GQ_1}.\]
But since the point \(U\) is infinitely far away,
\[\frac{PU}{UQ}=-1\text{ and }\frac{P_1U}{UQ_1}=-1\]
and hence
\[FQ\cdot GQ_1=PF\cdot P_1G=FP\cdot GP_1.\]

\emph{The product of the distance of an object \(P\) from the object focal point \(F\) and the distance of its image \(P_1\) from the image focal point \(G\) is thus constant from one object \(P\) to another \(Q\).}

Let \(-f^{2}\) designate this quantity, which, as we will see, is always negative, and call \(f^{2}\) the \Sp{square of the focal length}. We then have the equation
\[\EqKey{en-eq-1995-4}PF\cdot GP_1=f^{2}\tag{4}\]
which allows us to find the position \(P_1\) of the image for each position \(P\) of an object on the axis, given the two focal points and the square of the focal length for the range of objects and any one of the ranges of images. We will call these three quantities \Sp{the three elements of the pair of ranges}.

The same equation also holds for any two ranges of images, since we can take the images of the earlier range as the objects for the images of the later one.

\SecKey{12-s9}§ 9. With only one refraction, that is, for two immediately successive ranges, finding their three elements is very simple. For then proportion \Go{en-eq-1978-3}{(3)} holds, and substituting for \(P\) and \(P_1\) in one case \(F\) and \(U\) and in the other \(U\) and \(G\) gives, since
\[CU:UD=-1,\]
\[\frac{CF}{FD}=-m\text{ and }\frac{GD}{CG}=-m\]
hence
\[\frac{CD}{FD}=\frac{CF+FD}{FD}=1-m\text{ and }\frac{CD}{CG}=\frac{CG+GD}{CG}=1-m\]
and consequently \NFolio{MB4}{550}\[\EqKey{en-eq-1997-5}FD=-\frac{1}{m-1}\cdot CD,\quad GD=\frac{m}{m-1}\cdot CD\tag{5}\]
which determines the positions of the two focal points relative to \(D\), and
\[\EqKey{en-eq-1997-6}CF=\frac{m}{m-1}\cdot CD,\quad CG=-\frac{1}{m-1}\cdot CD\tag{6}\]
which determines their positions relative to \(C\).

This also gives
\[FD=CG\text{ and }CF=GD\tag{7}\]
two identical equations, since each says that the two line segments \(FG\) and \(DC\) have a common midpoint. The ratio of these segments, moreover, as is easy to find, is
\[FG:DC=m+1:m-1.\tag{8}\]

Finally, since object and image coincide at \(C\) as at \(D\) (\Go{en-12-s6}{§ 6}), we have by \Go{en-eq-1995-4}{(4)}
\[CF\cdot GC=f^{2}\]
and substituting for \(CF\) and \(GC\), or \(-CG\), their values from \Go{en-eq-1997-6}{(6)} gives
\[\EqKey{en-eq-1999-9}f^{2}=\frac{m}{(m-1)^{2}}CD^{2}\tag{9}\]
which gives the square of the focal length.

\SecKey{12-s10}§ 10. Once we have found the three elements for every two immediately successive ranges in this way, we can find in turn the successive images \(P_1\), \(P_2\), \(\ldots\) of any point \(P\) on the axis taken as an object, by the equations
\[\EqKey{en-eq-2000-10}PF_1\cdot G_1P_1=f_1^{2}\tag{10}\]
\[\EqKey{en-eq-2000-11}P_1F_2\cdot G_2P_2=f_2^{2},\quad P_2F_3\cdot G_3P_3=f_3^{2}\tag{11}\]
and so on. If now and in what follows we use \(\varrho\) for the range of objects, \(\varrho_1\) for the first range of images, \(\varrho_2\) for the second, and so on, for brevity, then in these equations \(F_1\), \(G_1\), \(f_1^{2}\) mean the three elements for the ranges \(\varrho\) and \(\varrho_1\), \(F_2\), \(G_2\), \(f_2^{2}\) the three for \(\varrho_1\) and \(\varrho_2\), and so on.

\NFolio{MB4}{551}If the images of a large number of objects are to be found in a range later than the first, say in \(\varrho_2\) to begin with, it is better to find the three elements for the range of objects and the later range of images (\(\varrho_2\)) beforehand. Let these elements be \(F\), \(G\), \(f^{2}\). Then the second image \(P_2\) of every object \(P\) is given directly by the equation
\[\EqKey{en-eq-2001-12}PF\cdot GP_2=f^{2}.\tag{12}\]
The three new elements \(F\), \(G\), \(f^{2}\) follow, however, from the earlier ones \(F_1\), \(G_1\), \(f_1^{2}\) and \(F_2\), \(G_2\), \(f_2^{2}\), assumed already calculated, by the following simple argument.

If \(P_2\) is infinitely far away, \(P\) coincides with \(F\) by \Go{en-eq-2001-12}{(12)}, and \(P_1\) with \(F_2\) by \Go{en-eq-2000-11}{(11)}. Thus \(F\) and \(F_2\) are corresponding positions of \(P\) and \(P_1\), so by \Go{en-eq-2000-10}{(10)},
\[\EqKey{en-eq-2002-13}FF_1\cdot G_1F_2=f_1^{2}.\tag{13}\]

Likewise if we let \(P\) be infinitely far away, we see from \Go{en-eq-2000-10}{(10)} and \Go{en-eq-2001-12}{(12)} that \(G_1\) and \(G\) are corresponding positions of \(P_1\) and \(P_2\), and that therefore by \Go{en-eq-2000-11}{(11)},
\[\EqKey{en-eq-2003-14}G_1F_2\cdot G_2G=f_2^{2}.\tag{14}\]

Further, if \(P_1\) is infinitely far away, \(P\) coincides with \(F_1\) and \(P_2\) with \(G_2\), as we see from \Go{en-eq-2000-10}{(10)} and \Go{en-eq-2000-11}{(11)}, and consequently by \Go{en-eq-2001-12}{(12)},
\[\EqKey{en-eq-2004-15}F_1F\cdot GG_2=f^{2}.\tag{15}\]
Finally, combining \Go{en-eq-2002-13}{(13)}, \Go{en-eq-2003-14}{(14)}, and \Go{en-eq-2004-15}{(15)} gives
\[\EqKey{en-eq-2004-16}(G_1F_2)^{2}\cdot f^{2}=f_1^{2}f_2^{2}.\tag{16}\]

This solves our problem, for by \Go{en-eq-2002-13}{(13)}, \Go{en-eq-2003-14}{(14)}, and \Go{en-eq-2004-16}{(16)} the elements \(F\), \(G\), and \(f^{2}\) sought for \(\varrho\) and \(\varrho_2\) are determined by the elements assumed given for \(\varrho\) and \(\varrho_1\) and for \(\varrho_1\) and \(\varrho_2\).

The elements for \(\varrho\) in combination with \(\varrho_3\) or \(\varrho_4\), etc., can also be found in a similar way. For the equations \Go{en-eq-2000-10}{(10)}, \Go{en-eq-2000-11}{(11)}, and \Go{en-eq-2001-12}{(12)}, from which we started in the preceding argument, still hold, as we remarked about equation \Go{en-eq-1995-4}{(4)}, if \(P\), \(P_1\), \(P_2\) belong to any three different ranges, with \(P_1\), as the image of \(P\), in a later range than \(P\), and \(P_2\), as the image of \(P_1\), in a still later one, and if accordingly \NFolio{MB4}{552}the elements \(F_1\), \(G_1\), \(f_1^{2}\) refer to the first and second of these three ranges, the elements \(F_2\), \(G_2\), \(f_2^{2}\) to the second and third, and the elements \(F\), \(G\), \(f^{2}\) to the first and third. Thus with the help of the same equations \Go{en-eq-2002-13}{(13)}, \Go{en-eq-2003-14}{(14)}, and \Go{en-eq-2004-16}{(16)}, only with the meaning of their letters changed, we can determine the elements for \(\varrho\) and \(\varrho_3\), and so on, from those already determined for \(\varrho\) and \(\varrho_2\) and those assumed calculated for \(\varrho_2\) and \(\varrho_3\).

\Sp{Additions}. \emph{a}) Let \(F\), \(G\) designate the two focal points of any pair of ranges. Then the product \(PF\cdot GP_1\), which is constant from one pair \(P\), \(P_1\) of corresponding points of the two ranges to another, always has a positive value, as we remarked in anticipation in \Go{en-12-s8}{§ 8}, and can therefore be expressed by a square \(f^{2}\). If the two ranges follow each other immediately, this follows from \Go{en-eq-1999-9}{(9)}, since the ratio of refraction \(m:1\) is always positive. For two ranges that do not immediately follow each other, we see the same thing from \Go{en-eq-2004-16}{(16)}, referring \(f_1\) at first to the \(n\)th and \((n+1)\)th ranges, \(f_2\) to the \((n+1)\)th and \((n+2)\)th, hence \(f\) to the \(n\)th and \((n+2)\)th, then \(f_1\) to the \(n\)th and \((n+2)\)th ranges, and so on.

Moreover, from the constant positive value of \(PF\cdot GP_1\) we can also conclude as follows.

\emph{If the object moves along the axis, and with it each of its images, such as \(P_1\), then all these motions take place in the same direction. And the velocities of any two of these points (\(P\) and \(P_1\)) are in the ratio of their distances (\(PF\) and \(GP_1\)) from the focal points of the pair of ranges to which they belong.}

\emph{b}) With four or more successive ranges, we can always find the elements for the first and the last range in several ways from those for every two immediately successive ranges. If the number of ranges equals \(n+1\), calculate, as above, the three elements for the first and third of any three immediately successive ranges from their two triples of elements. This eliminates the second of them and leaves a system of only \(n\) ranges, for which the elements are likewise known for any two immediately successive ranges. In the same way we can eliminate one of the \(n\) ranges, except the first and last, to reduce this system to a system of \(n-1\) ranges, reduce that to one of \(n-2\) ranges, and so on, until after \(n-1\) \NFolio{MB4}{553}such operations we arrive at the elements for the first and last ranges.\Fn{I have already pointed out the analogy between this procedure and the one by which we find the center of gravity of three or more weighted points in \Sp{Crelle's} \emph{Journal}, vol. VI, p. 240. [See above, p. 535.]}

\SecKey{12-s11}§ 11. Continued fractions also make it easy to solve the problem treated in the last section, namely to find the elements \(F\), \(G\), \(f^{2}\) for the first and last of all the ranges from the elements for every two immediately successive ones. For if we set the line segments on the axis assumed known to be
\[\EqKey{en-eq-2011-17}G_1F_2=g_1,\quad G_2F_3=g_2,\quad \text{etc.}\tag{17}\]
then we also have
\[G_1P_1+P_1F_2=g_1,\quad G_2P_2+P_2F_3=g_2,\quad \text{etc.}\]
Using these equations and equations \Go{en-eq-2000-10}{(10)}, \Go{en-eq-2000-11}{(11)}, etc., to eliminate \(G_1P_1\), \(P_1F_2\), \(P_2G_2\), \(P_2F_3\), etc., in turn, and taking just four ranges of images by way of example, we get
\[\EqKey{en-eq-2011-18}\begin{aligned}PF_1&=\frac{f_1^{2}}{g_1-P_1F_2}=\frac{f_1^{2}}{g_1-}\frac{f_2^{2}}{g_2-P_2F_3}\\&=\frac{f_1^{2}}{g_1-}\frac{f_2^{2}}{g_2-}\frac{f_3^{2}}{g_3-P_3F_4}\\&=\frac{f_1^{2}}{g_1-}\frac{f_2^{2}}{g_2-}\frac{f_3^{2}}{g_3-}\frac{f_4^{2}}{G_4P_4};\end{aligned}\tag{18}\]
and likewise if we carry out the same elimination in the reverse order,
\[\EqKey{en-eq-2011-19}G_4P_4=\frac{f_4^{2}}{g_3-}\frac{f_3^{2}}{g_2-}\frac{f_2^{2}}{g_1-}\frac{f_1^{2}}{PF_1}.\tag{19}\]

By these two equations, and by the definition of \(F\) and \(G\) as the positions of \(P\) and \(P_4\) when \(P_4\) in the first case and \(P\) in the other is taken to be infinitely far away, we have
\[\EqKey{en-eq-2012-20}FF_1=\frac{f_1^{2}}{g_1-}\frac{f_2^{2}}{g_2-}\frac{f_3^{2}}{g_3}\tag{20}\]
\[\EqKey{en-eq-2012-21}G_4G=\frac{f_4^{2}}{g_3-}\frac{f_3^{2}}{g_2-}\frac{f_2^{2}}{g_1}\tag{21}\]
which determine the positions of \(F\) and \(G\).

With these we then find \(f^{2}\) by the equation \NFolio{MB4}{554}\[f^{2}=PF\cdot GP_4\]
if for \(P\) and \(P_4\) we substitute any two positions of these points that correspond by \Go{en-eq-2011-18}{(18)} or \Go{en-eq-2011-19}{(19)}. We can also eliminate one of the points, say \(P_4\), and so express \(f^{2}\) using only the remaining elements and the point \(P\), whose position can be chosen arbitrarily. Indeed,
\[PF\cdot GP_4=(PF_1-FF_1)(G_4P_4-G_4G)\]
and if we substitute the values of \(G_4P_4\), \(FF_1\), \(G_4G\) from \Go{en-eq-2011-19}{(19)}, \Go{en-eq-2012-20}{(20)}, and \Go{en-eq-2012-21}{(21)} and write \(x\) for \(PF_1\), we get
\[\EqKey{en-eq-2013-22}\begin{gathered}f^{2}=\\=\left(x-\frac{f_1^{2}}{g_1-}\frac{f_2^{2}}{g_2-}\frac{f_3^{2}}{g_3}\right)\left(\frac{f_4^{2}}{g_3-}\frac{f_3^{2}}{g_2-}\frac{f_2^{2}}{g_1-}\frac{f_1^{2}}{x}-\frac{f_4^{2}}{g_3-}\frac{f_3^{2}}{g_2-}\frac{f_2^{2}}{g_1}\right),\end{gathered}\tag{22}\]
an expression for \(f^{2}\) independent of \(x\), which must also have the form of a square, as can be inferred from \Go{en-eq-2004-16}{(16)}. We can also derive directly from \Go{en-eq-2004-16}{(16)} another expression for \(f^{2}\), much simpler and better suited to numerical calculation. For let the elements of the pairs of ranges to which \(P\) and \(P_2\), \(P\) and \(P_3\), \(P\) and \(P_4\) belong be designated, respectively, by \(F''\), \(G''\), \(f''^{2}\) for the first, \(F'''\), \(\ldots\) for the second, and \(F''''\), \(\ldots\) for the third. If we disregard the signs for the moment, it follows that
\[f''=\frac{f_1f_2}{G_1F_2},\quad f'''=\frac{f''f_3}{G''F_3},\quad f''''=\frac{f'''f_4}{G'''F_4}\]
and consequently
\[f''''=\frac{f_1\cdot f_2\cdot f_3\cdot f_4}{G_1F_2\cdot G''F_3\cdot G'''F_4}.\]

Further, we have by \Go{en-eq-2011-17}{(17)}, \(G_1F_2=g_1\), and by \Go{en-eq-2012-21}{(21)},
\[G''F_3=G_2F_3-G_2G''=g_2-\frac{f_2^{2}}{g_1}\]
\[G'''F_4=G_3F_4-G_3G'''=g_3-\frac{f_3^{2}}{g_2-}\frac{f_2^{2}}{g_1}\]
and hence if for brevity we set
\[\EqKey{en-eq-2014-23}g_2-\frac{f_2^{2}}{g_1}=h_2,\quad g_3-\frac{f_3^{2}}{h_2}=h_3\tag{23}\]
we get
\[\EqKey{en-eq-2014-24}f''''=\frac{f_1f_2f_3f_4}{g_1h_2h_3}\tag{24}\]
\NFolio{MB4}{555}an equation that, after squaring, is identical to \Go{en-eq-2013-22}{(22)} above for \(f^{2}\), as further calculation shows.

It is clear how the formulas just developed for five successive ranges are to be adapted to a greater or smaller number of ranges. They must also hold if, instead of immediately succeeding one another, the ranges are chosen arbitrarily, provided we always take them in the order in which they are formed.

\SecKey{12-s12}§ 12. Let us now also try to determine the positions of the successive images \(p_1\), \(p_2\), \(\ldots\) of an object \(p\) that lies \Sp{off} the axis but very near it, so that those rays from \(p\) that are incident nearly perpendicularly on the first refracting surface also strike the subsequent surfaces nearly at right angles.

As before, let \(C_1\), \(C_2\), \(\ldots\) be the centers of the spherical surfaces of which the first, second, etc. refracting surfaces are parts. Then by the proposition in \Go{en-12-s3}{§ 3}, \(p\) and \(p_1\) lie on a straight line with \(C_1\), \(p_1\) and \(p_2\) on a straight line with \(C_2\), and so on. Thus all the images \(p_1\), \(p_2\), \(\ldots\) lie in the plane determined by the object \(p\) and the axis \(C_1C_2\ldots\).

Further, let \(P_1\), \(P_2\), \(\ldots\) be the successive images of a point \(P\) on the axis taken as an object, and let \(PC_1\), or the axis, meet the first refracting surface at \(D_1\), and \(pC_1\) meet it at \(d_1\). Then
\[\frac{C_1p}{pd_1}:\frac{C_1p_1}{p_1d_1}=\frac{C_1P}{PD_1}:\frac{C_1P_1}{P_1D_1}\]
since by the same proposition both these ratios are equal to the ratio of refraction for the passage from the first to the second medium. Assume also that \(P\) is as far from the first refracting surface as \(p\) and lies on the same side of it as \(p\), so that \(Pp\) can be regarded as a line perpendicular to the axis. Because \(C_1d_1=C_1D_1\), the first and third terms of that proportion are equal. Hence the second equals the fourth, and it follows conversely that \(P_1p_1\) is also perpendicular to the axis. \NFolio{MB4}{556}We conclude from this in the same way that \(P_2p_2\), etc., also lie at right angles to the axis.

\Figs{\OneFig{MB4_555.unnumbered}{}}
Accordingly, to find the successive images \(p_1\), \(p_2\), \(\ldots\) of the object \(p\) off the axis, first find the successive images \(P_1\), \(P_2\), \(\ldots\) of the foot \(P\) of the perpendicular from \(p\) to the axis. At these points erect perpendiculars to the axis in the plane through \(p\) and the axis. The intersection of the first perpendicular with the straight line \(pC_1\) then gives the point \(p_1\), the intersection of the second with \(p_1C_2\) gives \(p_2\), the intersection of the third with \(p_2C_3\) gives \(p_3\), and so on.

\SecKey{12-s13}§ 13. Following the construction just given, let us also try to express the ratios of the small line segments \(P_1p_1\), \(P_2p_2\), etc., to \(Pp\) in terms of the position of \(P\) and the constants that determine the system of refracting media.

Denote these line segments by \(x_1\), \(x_2\), etc., and \(x\), respectively, the former being regarded as successive images of the latter line segment \(Pp\). By that construction we have
\[x:x_1=C_1P:C_1P_1\]
with the signs included. For according as the directions of \(C_1P\) and \(C_1P_1\) are the same or opposite, \(x\) and \(x_1\) have the same or different signs, and \(p\) and \(p_1\) lie on the same or different sides of the axis.

But by \Go{en-eq-2000-10}{(10)},
\[PF_1\cdot G_1P_1=f_1^{2}=C_1F_1\cdot G_1C_1\]
since an object at \(C_1\) coincides with its image (\Go{en-12-s6}{§ 6}). Consequently
\[\frac{G_1P_1-G_1C_1}{G_1C_1}=\frac{C_1F_1-PF_1}{PF_1},\quad \text{i.e.}\quad \frac{C_1P_1}{G_1C_1}=\frac{C_1P}{PF_1}\]
and hence
\[\EqKey{en-eq-2023-25}x:x_1=PF_1:G_1C_1\tag{25}\]
and likewise
\[x_1:x_2=P_1F_2:G_2C_2\tag{\(a\)}\]
\[x_2:x_3=P_2F_3:G_3C_3,\quad \text{etc.}\tag{\(a^{*}\)}\]

\NFolio{MB4}{557}It further follows from \Go{en-eq-2000-10}{(10)} and \Go{en-eq-2002-13}{(13)}, using the notation of \Go{en-12-s11}{§ 11}, that
\[PF_1\cdot G_1P_1=F''F_1\cdot G_1F_2\]
hence
\[\frac{G_1F_2-G_1P_1}{G_1F_2}=\frac{PF_1-F''F_1}{PF_1}\]
that is,
\[\frac{P_1F_2}{G_1F_2}=\frac{PF''}{PF_1}\tag{\(b\)}\]
and similarly (cf. the remark in \Go{en-12-s10}{§ 10}),
\[\frac{P_2F_3}{G''F_3}=\frac{PF'''}{PF''},\quad \text{etc.}\]
Combining proportions \Go{en-eq-2023-25}{(25)} and (\emph{a}) therefore gives
\[\EqKey{en-eq-2024-25S}x:x_2=PF''\cdot G_1F_2:G_1C_1\cdot G_2C_2\tag{25*}\]
and combining this with proportion (\emph{a}*) gives
\[\EqKey{en-eq-2024-25SS}x:x_3=PF'''\cdot G_1F_2\cdot G''F_3:G_1C_1\cdot G_2C_2\cdot G_3C_3,\text{ etc.}\tag{25**}\]

\Sp{Addition}. These proportions show that \emph{the value of the ratio of the object \(x\) to its \(n\)th image \(x_n\) is proportional to the distance \(PF^{(n)}\) of the object from the object focal point belonging to the range of objects and the \(n\)th range of images}. We can also conclude this from the following simple argument. Through any two points \(P\) and \(Q\) of the axis draw two straight lines in one plane that cut the axis at right angles. Through \(F^{(n)}\) draw a third straight line \(l\) in the same plane making a very small angle with the axis and meeting the first two lines at \(p\) and \(q\), respectively. Then
\[Pp:Qq=PF^{(n)}:QF^{(n)}.\]

Now a ray of light which, while in the first medium, coincides with \(l\) and thus meets the points \(p\), \(q\), and \(F^{(n)}\) will after \(n\) refractions pass through the \(n\)th images of these points, that is, through \(p_n\), \(q_n\), and the infinitely distant point of the axis. Hence \(p_n\) and \(q_n\) are equally far from the axis, so instead of the previous proportion we can write
\[\frac{Pp}{P_np_n}:\frac{Qq}{Q_nq_n}=PF^{(n)}:QF^{(n)}.\]

\NFolio{MB4}{558}This proves that the ratio is proportional to \(PF^{(n)}\) once we also note that the ratio of the object \(Pp\) to its \(n\)th image \(P_np_n\) depends solely on the object's position \(P\) on the axis and is independent of its size \(Pp\).

\SecKey{12-s14}§ 14. The values of the ratios of \(x\) to \(x_1\), \(x_2\), etc., developed in \Go{en-12-s13}{§ 13} can be simplified considerably by introducing the focal lengths. But to do this we must first adopt a convention, arbitrary in itself, for the signs of the focal lengths, since up to now only their squares have figured in the calculation.

Accordingly, for two immediately successive ranges suppose that the focal length
\[=\frac{\sqrt{m}}{m-1}DC=-\frac{\sqrt{m}}{m-1}CD\]
in accordance with formula \Go{en-eq-1999-9}{(9)}, with \(\sqrt{m}\) understood to mean the \Sp{positive} square root of \(m\).

Further, in accordance with \Go{en-eq-2004-16}{(16)}, let there be three ranges, the third following immediately after the second, and the first preceding the second, whether immediately or otherwise. Suppose that the focal length for the first and third ranges
\[=\frac{f_1\cdot f_2}{F_2G_1}=-\frac{f_1\cdot f_2}{G_1F_2}.\]

Accordingly, taking \Go{en-eq-1997-6}{(6)} into account,
\[\begin{gathered}G_1C_1=\frac{1}{m_1-1}C_1D_1=-\frac{1}{\sqrt{m_1}}f_1,\\G_2C_2=-\frac{1}{\sqrt{m_2}}f_2,\quad G_3C_3=-\frac{1}{\sqrt{m_3}}f_3,\quad \text{etc.}\\G_1F_2=-\frac{f_1\cdot f_2}{f''},\quad G''F_3=-\frac{f''\cdot f_3}{f'''},\quad \text{etc.}\end{gathered}\]
(cf. \Go{en-12-s11}{§ 11}). Once we have fixed the positive direction of the axis, this determines the signs of the segments \(G_1C_1\), \(\ldots\) \(G_1F_2\), \(\ldots\) of the axis, and with them the signs of the focal lengths \(f_1\), \(\ldots\) \(f''\), \(\ldots\).

With this, and if we further set for brevity
\[\frac{1}{\sqrt{m_1}}=\mu_1,\quad \frac{1}{\sqrt{m_2}}=\mu_2,\text{ etc.}\tag{26}\]
proportions \Go{en-eq-2023-25}{(25)}, \Go{en-eq-2024-25S}{(25*)}, and \Go{en-eq-2024-25SS}{(25**)} reduce to \NFolio{MB4}{559}\[\begin{gathered}x:x_1=F_1P:\mu_1f_1,\quad x:x_2=F''P:\mu_1\mu_2f'',\\x:x_3=F'''P:\mu_1\mu_2\mu_3f''',\end{gathered}\]
and in general we have
\[\EqKey{en-eq-2032-27}x:x_n=F^{(n)}P:\mu_1\mu_2\ldots\mu_nf^{(n)}\tag{27}\]
a proportion that, given the conventions we have adopted, is valid in its signs as well. For \(x_n\) has the same or the opposite orientation as \(x\) according as \(F^{(n)}P\) and \(f^{(n)}\) have the same or different signs.

Since by \Go{en-eq-1995-4}{(4)},
\[PF^{(n)}\cdot G^{(n)}P_n=f^{(n)}f^{(n)},\]
we can also write, in place of \Go{en-eq-2032-27}{(27)},
\[\EqKey{en-eq-2033-28}x:x_n=f^{(n)}:\mu_1\ldots\mu_n\cdot P_nG^{(n)}\tag{28}\]
as well as
\[\EqKey{en-eq-2033-29}x:x_n=\sqrt{F^{(n)}P}:\mu_1\ldots\mu_n\sqrt{P_nG^{(n)}}.\tag{29}\]

\SecKey{12-s15}§ 15. It is a fundamental law of dioptrics that the ratio of refraction \(m:1\) for two immediately successive transparent media becomes its reciprocal \(1:m\) if the light passes through the two media in reverse order. Thus the refracted path of a ray passing through two or more media can also serve as the path of a ray passing through the media in the opposite direction.

Suppose, then, that in \(n+1\) successive media the rays still in the first medium form an object \(x\) at position \(P\) on the axis, producing in the last medium an image \(x_n\) at \(P_n\). Now suppose that the light passes through the \(n+1\) media in reverse order. Rays in the last medium that produce an object \(x_n\) at \(P_n\) will on arriving in the first medium produce an image \(x\) at \(P\). The focal points for the two outermost media or ranges remain the same and merely exchange names, so that \(G^{(n)}\) is now the object focal point and \(F^{(n)}\) the image focal point. But for the ratios of refraction and the numbers \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_n\) depending on them, we must substitute the reciprocals in reverse order. If we simply designate by \(f\) the focal length for the present range of objects in the last medium and the final range of images in the first medium, then by \Go{en-eq-2032-27}{(27)}, \NFolio{MB4}{560}\[\EqKey{en-eq-2035-27S}x_n:x=G^{(n)}P_n:\frac{1}{\mu_n\cdot \mu_{n-1}\ldots\mu_1}\cdot f.\tag{27*}\]

From this and \Go{en-eq-2033-28}{(28)} it follows first that \(f\) has the same absolute value as \(f^{(n)}\). Suppose further, for example, that on its way from the first to the last medium the light passes first through \(P_n\) and then through \(G^{(n)}\), so that \(P_nG^{(n)}\) gives its direction, and \(G^{(n)}P_n\) its direction on the subsequent reverse path. In both cases take the positive direction of the axis to agree with the direction of the light. Then \(P_nG^{(n)}\) in \Go{en-eq-2033-28}{(28)} and \(G^{(n)}P_n\) in \Go{en-eq-2035-27S}{(27*)} are both positive, so \(f^{(n)}\) and \(f\) have the same sign. Taking all this together, we conclude as follows.

\emph{The focal length belonging to any two media or ranges is the same in absolute value and in sign, whichever way the light passes through the media, provided the direction of the light (or always the opposite direction) is taken as the positive direction of the axis.}

\SecKey{12-s16}§ 16. Let \(\varrho\), \(\varrho_1\), \(\varrho_2\) be any three ranges in the order in which they are formed, whether immediately one after another or otherwise. Designate the images of these three ranges and the elements for any two of them as in \Go{en-12-s10}{§ 10} and \Go{en-12-s11}{§ 11}, where the three ranges followed one another immediately. If \(M_1\) and \(M_2\) stand for the products of the numbers \(\mu\) for the refractions taking place from \(\varrho\) to \(\varrho_1\) and from \(\varrho_1\) to \(\varrho_2\), then by \Go{en-eq-2032-27}{(27)},
\[x:x_1=F_1P:M_1\cdot f_1,\quad x_1:x_2=F_2P_1:M_2\cdot f_2\]
and
\[x:x_2=F''P:M_1\cdot M_2\cdot f''\]
hence
\[F_1P\cdot F_2P_1:f_1\cdot f_2=F''P:f''.\]

With the help of equation (\emph{b}) in \Go{en-12-s13}{§ 13}, which by its derivation must hold for any three successive ranges \(\varrho\), \(\varrho_1\), \(\varrho_2\), the latter proportion reduces to
\[F_2G_1:f_1\cdot f_2=1:f''\]
From this we see that equation
\[f''=\frac{f_1\cdot f_2}{F_2G_1}\]
\NFolio{MB4}{561}still holds when \(\varrho_1\) and \(\varrho_2\) are two ranges that do not follow each other immediately. In \Go{en-12-s14}{§ 14}, under the assumption that \(\varrho_2\) followed immediately after \(\varrho_1\), we used it to define both the absolute value and the sign of the focal length of the pair of ranges \(\varrho\), \(\varrho_2\) in terms of the elements of the pairs \(\varrho\), \(\varrho_1\) and \(\varrho_1\), \(\varrho_2\).

We can further conclude that the remark added in \Go{en-12-s10}{§ 10} about the different ways of finding the elements for the first and last ranges from those for any two immediately successive ranges also applies word for word if, for the third element in each case, we take the focal length itself with its proper sign in place of its square.

To illustrate this with the simplest example of four immediately successive ranges \(\varrho_0\), \(\varrho_1\), \(\varrho_2\), \(\varrho_3\), let us, for ease of understanding, designate the three elements for the ranges \(\varrho_i\) and \(\varrho_k\) by \(F_{ik}\), \(G_{ik}\), \(f_{ik}\). In one case we have
\[f_{02}=-\frac{f_{01}\cdot f_{12}}{G_{01}F_{12}}\]
and hence
\[f_{03}=-\frac{f_{02}\cdot f_{23}}{G_{02}F_{23}}=\frac{f_{01}\cdot f_{12}\cdot f_{23}}{G_{01}F_{12}\cdot G_{02}F_{23}}\]
and in the other case
\[f_{13}=-\frac{f_{12}\cdot f_{23}}{G_{12}F_{23}}\]
and hence
\[f_{03}=-\frac{f_{01}\cdot f_{13}}{G_{01}F_{13}}=\frac{f_{01}\cdot f_{12}\cdot f_{23}}{G_{01}F_{13}\cdot G_{12}F_{23}}\]
This also gives the relation between the focal points for a system of four ranges,
\[G_{01}F_{12}\cdot G_{02}F_{23}=G_{01}F_{13}\cdot G_{12}F_{23}.\]

\Head{\HeadMark{12-h2042}{Properties of a System of Lenses}Properties of a System of Lenses}
\SecKey{12-s17}§ 17. In practice the case that comes into consideration almost exclusively is the one in which the first, third, fifth, etc. media are atmospheric air, while the second, fourth, sixth, etc. are transparent solid bodies \NFolio{MB4}{562}called \Sp{lenses} or \Sp{lens glasses} because their shape is bounded by two portions of spherical surfaces. In such a system of media, the only images that can be observed are those formed in the subsequent layers of air, that is, in the third, fifth, etc. media, from objects in the first layer of air. To calculate the effects of such a system, we will therefore start by eliminating the second, fourth, etc. media. That is (\Go{en-12-s10}{§ 10}, Addition \emph{b}), we will try to find the elements for any two immediately successive layers of air, which we will call the \Sp{elements of the lens} itself lying between the two layers. We first set ourselves the following problem.

\emph{Find the three elements of a lens from its shape and refracting power.}

Let \(C\) and \(C'\) be the centers of the spherical surfaces of which the front and back faces of the lens are parts, \(D\) and \(D'\) the intersections of the front and back faces with \(CC'\), or the axis of the lens, and \(m:1\) and \(m':1=1:m\) the ratios of refraction as light passes from the air into the lens and from the lens into the air. Finally, let the three elements for the front layer of air and the lens material be \(F\), \(G\), \(f\), those for the lens material and the back layer of air be \(F'\), \(G'\), \(f'\), and those we seek for the lens itself be \(F_1\), \(G_1\), \(f_1\). Then by formulas \Go{en-eq-1997-5}{(5)} and the convention in \Go{en-12-s14}{§ 14},
\[\begin{aligned}FD&=-\frac{1}{m-1}CD,&\quad GD&=\frac{m}{m-1}CD,&\quad f&=-\frac{\sqrt{m}}{m-1}CD,\\F'D'&=-\frac{1}{m'-1}C'D',&\quad G'D'&=\frac{m'}{m'-1}C'D',&\quad f'&=-\frac{\sqrt{m'}}{m'-1}C'D',\\&=\frac{m}{m-1}C'D',&&=-\frac{1}{m-1}C'D',&&=\frac{\sqrt{m}}{m-1}C'D';\end{aligned}\]
and by \Go{en-eq-2002-13}{(13)}, \Go{en-eq-2003-14}{(14)}, and \Go{en-eq-2004-16}{(16)}, taking \Go{en-12-s14}{§ 14} into account,
\[F_1F\cdot GF'=f^{2},\quad GF'\cdot G'G_1=f'^{2},\quad f_1=\frac{ff'}{F'G}.\]

It follows that if we set
\[DD'=d,\quad DC=r\text{ and }C'D'=r'\]
that is, if we designate the thickness of the lens by \(d\) and the radii of curvature of its front and back surfaces by \(r\) and \(r'\), and take these radii as positive when the lens is \NFolio{MB4}{563}biconvex, then
\[\begin{gathered}F'G=F'D'+D'D+DG=\frac{m}{m-1}r'-d+\frac{m}{m-1}r,\\f=\frac{\sqrt{m}}{m-1}r,\quad f'=\frac{\sqrt{m}}{m-1}r',\end{gathered}\]
\[\begin{gathered}F_1D=F_1F+FD=-\frac{f^{2}}{F'G}+\frac{r}{m-1}=\\=\frac{r}{m-1}\cdot\frac{mr'-(m-1)d}{m(r+r')-(m-1)d},\end{gathered}\tag{30}\]
\[\begin{gathered}D'G_1=D'G'+G'G_1=\frac{r'}{m-1}-\frac{f'^{2}}{F'G}=\\=\frac{r'}{m-1}\cdot\frac{mr-(m-1)d}{m(r+r')-(m-1)d},\end{gathered}\tag{31}\]
\[f_1=\frac{m}{m-1}\cdot\frac{rr'}{m(r+r')-(m-1)d}.\tag{32}\]

Thus as required we have found the distances of the two focal points \(F_1\) and \(G_1\) from the front and back surfaces of the lens, respectively, and the focal length \(f_1\). These are all three elements of the lens, expressed in terms of the lines \(d\), \(r\), \(r'\) that determine its shape and the ratio of refraction \(m:1\).

\SecKey{12-s18}§ 18. Once the three elements for each individual lens of the system have been found in this way, we must calculate the elements \(F^{(n)}\), \(G^{(n)}\), \(f^{(n)}\) of the whole system, that is, the elements for the two ranges in the first and last layers of air. We can do so, for example, by \Go{en-eq-2011-17}{(17)}, \Go{en-eq-2012-20}{(20)}, \Go{en-eq-2012-21}{(21)}, \Go{en-eq-2014-23}{(23)}, and \Go{en-eq-2014-24}{(24)} developed in \Go{en-12-s11}{§ 11}, taking \(F_1\), \(G_1\), \(f_1\) as the elements of the first lens, \(F_2\), \(G_2\), \(f_2\) as those of the second, and so on. Finally, for an object given by its position \(P\) and its size \(x\), we can determine the position \(P_n\) and the size \(x_n\) of the image produced by the system of lenses by proportions \Go{en-eq-2032-27}{(27)}, \Go{en-eq-2033-28}{(28)}, and \Go{en-eq-2033-29}{(29)}, which now reduce to
\[\EqKey{en-eq-2048-33}F^{(n)}P:f^{(n)}=f^{(n)}:P_nG^{(n)}=\sqrt{F^{(n)}P}:\sqrt{P_nG^{(n)}}=x:x_n.\tag{33}\]
For now the first, third, fifth, etc., and last media are layers of air, and thus all of the same kind. \NFolio{MB4}{564}So by the law mentioned in \Go{en-12-s15}{§ 15}, in these proportions we have
\[\mu_1\mu_2=1,\quad \mu_3\mu_4=1,\quad \text{etc.}\]
hence also the product
\[\mu_1\mu_2\mu_3\ldots=1\]
since the number of its factors is the number of refractions, twice the number of lenses, and is therefore even.

\emph{Thus in a system of lenses the ratio of the distance of the object from the object focal point to the focal length equals the ratio, shown in} \Go{en-12-s8}{§ 8} \emph{to be the same, of the focal length to the distance of the image focal point from the image. The ratio of the square roots of these two distances equals both of those ratios, and all are equal to the ratio of the dimensions of the object and image perpendicular to the axis.}

\Head{\HeadMark{12-h2050}{On Telescopes}On Telescopes}
\SecKey{12-s19}§ 19. The properties of \Sp{telescopes} deserve special consideration. These are systems of lenses in which rays incident in parallel on the first lens emerge parallel to one another from the last lens, so that the image of an infinitely distant object is likewise infinitely distant. By the definition of the focal points, this puts one of a telescope's focal points at infinity, and the other with it. Its focal length is infinite, since by the fundamental formula \Go{en-eq-1995-4}{(4)} only then can both focal points be infinitely far away.

Since a telescope's focal points and focal length are consequently of no use in calculations, let us suppose its lenses divided into two systems of consecutive lenses. If \(n\) is the total number of lenses, this can be done in \(n-1\) different ways. Let us call the system the light passes through first the \Sp{objective system}, and the other the \Sp{eyepiece system}. Suppose that one of them is not a telescope on its own, and that therefore the other is not one either. Let \(F_1\), \(G_1\), \(f_1\) be the elements of the objective system, and \(F_2\), \(G_2\), \(f_2\) those of the eyepiece system. Let \(P_1\) be the image that the first system forms from the object \(P\), and \(P_2\) the image that the second forms from \(P_1\), or that the telescope itself forms from \(P\). Then we have \NFolio{MB4}{565}\[PF_1\cdot G_1P_1=f_1^{2},\quad P_1F_2\cdot G_2P_2=f_2^{2}\tag{\(a\)}\]
and by \Go{en-eq-2048-33}{(33)}, if \(x\), \(x_1\), \(x_2\) denote the diameters of \(P\), \(P_1\), \(P_2\) measured perpendicular to the axis, we have
\[x:x_1=F_1P:f_1,\quad x_1:x_2=f_2:P_2G_2.\tag{\(b\)}\]

Now if \(P\) is infinitely distant, \(P_1\) falls at \(G_1\). Since then, by the nature of the telescope, \(P_2\) is also infinitely distant, \(P_1\) must fall at \(F_2\) at the same time. Thus \(G_1\) and \(F_2\) are two coinciding points, and consequently
\[G_1P_1=-P_1F_2\]
from which, combining equations (\emph{a}), we get the proportion
\[\EqKey{en-eq-2053-34}F_1P:G_2P_2=f_1^{2}:f_2^{2}\tag{34}\]
Hence if \(Q\) and \(Q_2\) are another pair of points on the axis corresponding as object and image, we also have
\[\EqKey{en-eq-2053-35}PQ:P_2Q_2=f_1^{2}:f_2^{2}.\tag{35}\]

Combining proportion \Go{en-eq-2053-34}{(34)} with the two proportions (\emph{b}) gives
\[\EqKey{en-eq-2054-36}x:x_2=-f_1:f_2.\tag{36}\]

If the object \(P\), and hence its image \(P_2\), is infinitely distant, then, with \(O\) denoting the position of the eye placed on the axis behind the last lens, their apparent diameters are in the ratio
\[=\frac{x}{OP}:\frac{x_2}{OP_2}\text{ i.e. }=\frac{x}{F_1P}:\frac{x_2}{G_2P_2}\]
since then \(OF_1\) and \(OG_2\) are vanishingly small compared to \(OP\) and \(OP_2\). By \Go{en-eq-2053-34}{(34)} and \Go{en-eq-2054-36}{(36)} the latter ratio reduces to \(-f_2:f_1\).

The \Sp{principal properties of a telescope} can thus be summed up in the following propositions.

1) \emph{However the system of lenses forming a telescope is divided into an objective system and an eyepiece system, the object focal point of the latter always coincides with the image focal point of the former.}

2) \emph{The focal lengths of the two systems are always in the same ratio for the same telescope}, since the ratio \(x:x_2\), which equals the quotient \(-f_1:f_2\) by \Go{en-eq-2054-36}{(36)}, is independent of the division.

\NFolio{MB4}{566}3) \emph{If the ratio of the focal length of the objective system to that of the eyepiece system, which is thus constant, is set \(=c:1\), then the two ranges on the axis, of objects and their final images, are similar in the ratio \(cc:1\)} \Go{en-eq-2053-35}{(35)} \emph{and in the same direction. The image falls at the image focal point of one of the eyepiece systems when the object is at the object focal point of the corresponding objective system} \Go{en-eq-2053-34}{(34)}.

4) \emph{The true sizes of the object and the image, measured in a direction perpendicular to the axis, are in the ratio \(-c:1\)} \Go{en-eq-2054-36}{(36)}. \emph{In a telescope, then, the size of the image depends solely on the size of the object and is independent of its position on the axis.}

This remarkable property of a telescope is also very simply explained by the fact that a ray incident on the first lens parallel to the axis emerges from the last lens parallel to the axis. For if \(p_2\) and \(q_2\) are the final images of two objects \(p\) and \(q\) off the axis, then an incident ray through both \(p\) and \(q\) will after the last refraction meet the points \(p_2\) and \(q_2\). Consequently if \(pq\) is parallel to the axis, \(p_2q_2\) is too. Then
\[Pp=Qq\text{ and }P_2p_2=Q_2q_2\]
where \(P\), \(\ldots\) \(Q_2\) are the feet of the perpendiculars from \(p\), \(\ldots\) \(q_2\) to the axis. Thus if the object \(Pp\) is moved parallel to the axis from \(P\) to \(Q\), its image \(P_2p_2\) moves parallel to the axis from \(P_2\) to \(Q_2\) without changing its size.

We can also notice here that in the two rectangles \(Pq\) and \(P_2q_2\) the bases are in the ratio
\[PQ:P_2Q_2=cc:1\]
and the heights in the ratio
\[Pp:P_2p_2=-c:1\]
so that the bases are in the ratio of the squares of the heights.

5) \emph{The apparent sizes of the object and the image are in the ratio \(-1:c\) if one, and with it the other, is infinitely far away. The constant \(c\) therefore also gives the magnification of the telescope when an infinitely distant object appears magnified through it.}

In the opposite case we have only to reverse the telescope. This changes \(c\) into \(1:c\) and turns the previous reduction into a magnification by the same factor. Cf. \Go{en-12-s15}{§ 15}.

\SecKey{12-s20}\NFolio{MB4}{567}§ 20. \Sp{Concluding Remarks}. By \Go{en-12-s7}{§ 7} a range of objects lying on the axis is related by a collineation to each of the subsequent ranges of images, which likewise lie on the axis. The same relationship extends to all objects off the axis but very near it, and to their images. This can already be inferred from two facts. If three objects lie on a straight line inclined only slightly to the axis, a ray of light lying along this line will, after one or more refractions, always also meet the three images of the objects in each subsequent system of images. And a collineation between two systems of points in planes or in space in general can be defined by the condition that for any three points of one system on a straight line, the corresponding points of the other also lie on a straight line.

But the collineation between objects and their images has the further feature readily seen from \Go{en-12-s12}{§ 12} that whenever a system of objects lies in a plane perpendicular to the axis, each corresponding system of images likewise lies in a plane cutting the axis at right angles, is similar to the first, and occupies a similar position. Thus all straight lines joining the corresponding object and image points of the two systems meet at one point, the center of similitude of the systems.

In a telescope the objects and their final images are related still more closely. Besides the similarity and similar position of two corresponding plane systems perpendicular to the axis, just discussed, the ranges of objects and their final images lying on the axis itself are also similar. This is also evident from the fact that the collineation between two systems on straight lines becomes a similarity when, as in a telescope, the infinitely distant point of one system corresponds to that of the other. But because of this double similarity, one in every direction perpendicular to the axis and the other in the direction parallel to it, and because the ratios of the two similarities (\(-c\) and \(cc\)) generally differ, the two systems stand in the relationship already noted by \Sp{Euler} and called \Sp{affinity} by him (\emph{Baryc. Calc.}, p. 195).\Fn{[\GoV{I}{en-f-MB1-180}{Ges. Werke, vol. I, p. 180}.]}

\NFolio{MB4}{568}As an appendix I will add a construction based on proportions \Go{en-eq-2048-33}{(33)}. If the object and image focal points \(F\) and \(G\) and the focal length \(f\) of a system of lenses are given for the system of objects and a system of images, this construction gives the image of each object.

In a plane through the straight line \(FG\), or the axis, erect the perpendiculars
\[FF'=GG'=f\]
on the axis and on the same side of it. Then the image \(P_1\) of an object \(P\) on the axis is the intersection of the axis with the perpendicular from \(G'\) to \(PF'\). Or, what amounts to the same thing, describe a circle on \(F'G'\) as diameter. The straight lines drawn from any point \(X\) of this circle to \(F'\) and \(G'\) meet the axis at corresponding positions \(P\) and \(P_1\). If \(P\) falls at either of the intersections of the circle with the axis, provided these intersections exist, \(P_1\) is identical with \(P\).

\Figs{\OneFig{MB4_568.unnumbered}{}}
Further, take \(FG\) as positive or negative according as \(FG\) or \(GF\) is the direction of the light. Let \(H\) be one of the two endpoints of the diameter of the circle perpendicular to \(FG\), the one nearer the axis or the one farther from it according as \(FG\) and \(f\) have the same or different signs. Then the straight line \(XH\) meets the axis at the center of similitude \(S\) of the object \(P\) and the image \(P_1\) that the straight lines \(XF'\) and \(XG'\) determine on the axis. So if we pass two planes through \(P\) and \(P_1\) cutting the axis at right angles, each straight line through \(S\) meets them in two points \(p\) and \(p_1\) that correspond as object and image.

\selectlanguage{english}\frenchspacing
\UnitStart{13}{No. 13}{13. Geometrical Development of the Properties of Infinitely Thin Pencils of Rays (1862)}
\Source{\emph{Leipziger Sitzungsberichte, math.-phys. Classe}~14 (1862). \emph{Gesammelte Werke}~IV (1887), pp.~569--588}
\PaperTitle{\NFolio{MB4}{569}Geometrical Development of the Properties of Infinitely Thin Pencils of Rays}
\Center{[Berichte über die Verhandlungen der K. S. Gesellschaft der Wissenschaften zu Leipzig. Mathem.-physische Classe, vol. 14, pp. 1--16. Meeting of March 15, 1862.]}
\NFolio{MB4}{571}Mr. E. E. \Sp{Kummer} has published in volume 57 of the \emph{Borchardt-Crelleschen Journals} a paper on systems of straight rays equally distinguished for the generality of its treatment and the richness of its contents. At the outset he remarks that optics gave the first impetus to the study of this subject, that this is why work up to then had been confined almost entirely to systems of rays in which all the rays occur as normals to a surface, and that \Sp{Hamilton}, in his paper published in volume 16 of the \emph{Transactions of the Royal Irish Academy}, was the first to develop the more general geometrical properties of systems of rays, though he still started from physical principles. In his paper he (Mr. \Sp{Kummer}) sought to give \Sp{Hamilton}'s theory a new foundation in the analytic geometry of space and to complete it in several essential points.

The calculus \Sp{Kummer} uses for this purpose is closely related to the one \Sp{Gauss} used in his paper \emph{Disquisitiones generales circa superficies curvas}\Qm{40}\Qt{40}{``General Investigations of Curved Surfaces''}, and in point of analytic elegance it may well leave nothing to be desired. But it seems to me that the subject can be treated a good deal more simply and more intuitively, without any loss of generality, if we appeal to some geometrical considerations in place of the calculus, and in particular if we start from a purely geometrical definition of an infinitely thin pencil of rays. Setting out these considerations and using them to derive the properties of infinitely thin pencils of rays, with which the greater part of \Sp{Kummer}'s paper is concerned and from which the properties of whole systems of rays follow without further calculation, \NFolio{MB4}{572}makes up the present paper. It therefore contains no new results. The author claims as his own only the form of the exposition, some purely geometrical deductions, and perhaps equations \Go{en-eq-2117-5}{(5)} and \Go{en-eq-2127-6}{(6)} in \Go{en-13-s9}{§ 9} and \Go{en-13-s11}{§ 11}.

\SecKey{13-s1}§ 1. If a system of rays is to fill all of space, and do so according to the law of continuity, then every point of space must be reached by a ray of the system, and, at least in general, by only one. All rays that meet an arbitrary continuous curve \(p\) drawn in space must also form a continuous surface generated by the motion of a straight line. If any other surface cuts this surface in the curve \(p_1\), then if \(p\) returns on itself without crossing itself, \(p_1\) will also return on itself without crossing itself. And if in this case all the chords of the curve \(p\) are infinitely small, all the chords of \(p_1\) will be so too. We can then take the curves \(p\) and \(p_1\), because of their infinitesimal size, to lie in two planes \(\varepsilon\) and \(\varepsilon_1\). If \(e\) and \(e_1\) designate the elementary portions of these planes enclosed by \(p\) and \(p_1\), every ray that meets the region \(e\) will also cut the region \(e_1\).

Calling the two intersections of a ray with the planes \(\varepsilon\) and \(\varepsilon_1\) corresponding points of \(\varepsilon\) and \(\varepsilon_1\), we have for every point of the curve \(p\) a corresponding point of the curve \(p_1\), for every point of the region \(e\) a corresponding point of the region \(e_1\), and for every \Sp{straight} chord of \(p\) a corresponding \Sp{straight} chord of \(p_1\). The last holds because we can think of the two chords as corresponding elementary portions of two corresponding curves lying in \(\varepsilon\) and \(\varepsilon_1\). If the curvature of one is finite, the other in general has finite curvature too. Thus for any three points of the region \(e\) on a straight line, their three corresponding points in \(e_1\) also lie on a straight line, and the points of these two surface elements therefore correspond according to the law of \Sp{collineation}.

But they also correspond according to the law of the closer relationship of \Sp{affinity}. So if \(P\), \(Q\), \(R\) are three points on a straight line in one surface element, the corresponding points \(P_1\), \(Q_1\), \(R_1\) of the other likewise lie on a straight line, and we also have \NFolio{MB4}{573}\[P_1Q_1:Q_1R_1=PQ:QR\]
(\emph{Baryc. Calc.}, \GoV{I}{en-1.2-s149}{§ 149}, \emph{c}), \GoV{I}{en-f-MB1-183}{Werke, vol. I, p. 183}). For in general, if the points of one plane are related by a collineation to the points of another plane, then for any two corresponding elementary portions of the planes, the points of one portion and their correspondents in the other always form two affine systems of points as well.

\SecKey{13-s2}§ 2. Consider all rays of the system continuously filling space that are enclosed by the closed curve \(p\), and with it by \(p_1\) as well. This \Sp{infinitely thin pencil of rays} is the subject of the following investigations. To make them as easy as possible, we will assume that the two planes \(\varepsilon\) and \(\varepsilon_1\) that contain \(p\) and \(p_1\) are parallel. We will also extend the law of affinity between the points inside \(p\) and those inside \(p_1\) to the whole planes \(\varepsilon\) and \(\varepsilon_1\). That is, in place of the infinitely thin pencil we will investigate the system filling all of space that arises when we assume the relation above between the triples \(P\), \(Q\), \(R\) and \(P_1\), \(Q_1\), \(R_1\) in \(\varepsilon\) and \(\varepsilon_1\) to hold both when the points of each triple are infinitely close to one another and when they are finite distances apart. For it is clear that all the properties of such a system must also belong to an infinitely thin pencil.

Now a system of rays of this kind is given if, in addition to the two parallel planes \(\varepsilon\) and \(\varepsilon_1\), we are given their intersections \(A\), \(B\), \(C\) and \(A_1\), \(B_1\), \(C_1\) with three rays of the system, provided neither the first three nor the last three intersections lie on one straight line. For to find the point \(D_1\) in \(\varepsilon_1\) corresponding to any fourth point \(D\) in the plane \(\varepsilon\), and with it the ray \(DD_1\) to be drawn through \(D\), first find the intersection \(S\) of the straight lines \(AD\) and \(BC\). Then divide the line segment \(B_1C_1\) at \(S_1\) in the ratio
\[B_1S_1:S_1C_1=BS:SC\]
and the line segment \(A_1S_1\) at \(D_1\) in the ratio
\[A_1D_1:D_1S_1=AD:DS\]
which yields \(D_1\).

\NFolio{MB4}{574}The areas of the triangles are accordingly in the ratios
\[ABC:A_1B_1C_1=BCD:B_1C_1D_1\]
and likewise
\[=CDE:C_1D_1E_1=DEF:D_1E_1F_1\]
if \(E\) and \(E_1\), \(F\) and \(F_1\) are further pairs of corresponding points in \(\varepsilon\) and \(\varepsilon_1\). We can therefore also express the law of affinity that is to hold between the points of the planes \(\varepsilon\) and \(\varepsilon_1\) by saying that any two corresponding triangle areas in \(\varepsilon\) and \(\varepsilon_1\) stand in a constant ratio to one another (\emph{Baryc. Calcul}, \GoV{I}{en-1.2-s145}{§ 145}, \GoV{I}{en-f-MB1-179}{Werke, vol. I, p. 179}).

\SecKey{13-s3}§ 3. A principal property of the system of rays now under consideration is that the rays also cut any other plane \(\varepsilon_2\) parallel to \(\varepsilon\) and \(\varepsilon_1\) in a system of points affine to the systems in \(\varepsilon\) and \(\varepsilon_1\). This can be shown very easily by the proposition of mechanics that the center of gravity of two weighted points moving uniformly in straight lines likewise moves uniformly in a straight line.

Indeed, if three parallel planes \(\varepsilon\), \(\varepsilon_1\), \(\varepsilon_2\) cut two straight lines, one at \(A\), \(A_1\), \(A_2\), the other at \(B\), \(B_1\), \(B_2\), then
\[AA_1:A_1A_2=BB_1:B_1B_2\]
so we can regard \(A\) and \(B\), \(A_1\) and \(B_1\), \(A_2\) and \(B_2\) as three pairs of simultaneous positions of two points moving uniformly in straight lines. Now divide \(AB\), \(A_1B_1\), \(A_2B_2\) at \(C\), \(C_1\), \(C_2\) in equal ratios, say \(\beta:\alpha\), and imagine the two moving points \(A\) and \(B\) as weighted points whose masses are in the ratio of \(\alpha\) to \(\beta\). Then \(C\), \(C_1\), \(C_2\) are the centers of gravity of \(A\) and \(B\), of \(A_1\) and \(B_1\), and of \(A_2\) and \(B_2\), and by that proposition they lie on a straight line. From this we conclude further that if \(A\), \(B\), \(C\) lie on a straight line in the plane \(\varepsilon\), and \(A_1\), \(B_1\), \(C_1\) on a straight line in a plane \(\varepsilon_1\) parallel to \(\varepsilon\), and if
\[A_1B_1:B_1C_1=AB:BC\]
then the intersections \(A_2\), \(B_2\), \(C_2\) of \(AA_1\), \(BB_1\), \(CC_1\) with any other plane \(\varepsilon_2\) parallel to \(\varepsilon\) also lie on a straight line, and
\[A_2B_2:B_2C_2=AB:BC.\]

\NFolio{MB4}{575}From this and the definition of affinity given in \Go{en-13-s1}{§ 1}, the proposition we wished to prove follows at once. \emph{If two of the three systems of points in which rays cut three parallel planes are affine to one another, the third is affine to those two as well.}

\SecKey{13-s4}§ 4. Let \(a\), \(b\), \(c\) be any three rays of the system whose intersections with the plane \(\varepsilon\), which we will now call the \Sp{reference plane}, are not on a straight line. Draw through an arbitrary point \(Q\) three rays parallel to them, and let a plane \(\zeta\) of variable position, but always parallel to \(\varepsilon\), cut these rays at \(F\), \(G\), \(H\). Then for all positions of \(\zeta\) the triangle \(FGH\) remains similar to itself and retains the same sense, and it has the same sense even for two planes \(\zeta\) on opposite sides of \(Q\). Further, let \(A\), \(B\), \(C\) be the intersections of \(a\), \(b\), \(c\) with \(\zeta\). In general the triangle \(ABC\) is similar to the triangle \(FGH\) and has the same sense only when \(\zeta\) is infinitely far away. Thus if we designate the two positions of \(\zeta\) infinitely far away on opposite sides of \(\varepsilon\) by \(\zeta_u\) and \(\zeta_v\), the two triangles \(ABC\) in \(\zeta_u\) and \(\zeta_v\) have the same sense. As we move the plane \(\zeta\) parallel to itself from position \(\zeta_u\) to position \(\zeta_v\), the triangle \(ABC\) will therefore change its sense either not at all or an even number of times, and at each change the area of \(ABC\) will pass through zero to the opposite sign. Consequently in the course of this motion of \(\zeta\) the three points \(A\), \(B\), \(C\) will come to lie on a straight line parallel to \(\varepsilon\) either not at all or an even number of times. This even number can only be \(2\). For if \(A\), \(B\), \(C\) lay on a straight line at three positions of \(\zeta\), they would have to do so at all of them. All these straight lines \(ABC\) would form the surface of a hyperbolic paraboloid, and the intersections of \(a\), \(b\), \(c\) with \(\varepsilon\) itself would then lie on a straight line, contrary to our assumption.

Now suppose there are indeed \Sp{two} positions of \(\zeta\) of the kind described. Call them \(\zeta_1\) and \(\zeta_2\), so that the intersections of \(a\), \(b\), \(c\) with \(\zeta_1\) (with \(\zeta_2\)) lie on a straight line \(f_1\) (on \(f_2\)). Then any fourth ray \(d\) of the system also meets the straight lines \(f_1\) and \(f_2\). For let \(A_1\), \(\ldots\) \(D_1\) be the intersections of \(a\), \(\ldots\) \(d\) with \(\zeta_1\), and \(A\), \(\ldots\) \(D\) the intersections of the same rays with any other position of \(\zeta\). Then, \NFolio{MB4}{576}by the affinity between the points of the plane \(\zeta\) and their corresponding points in \(\zeta_1\), the areas must be in the ratios
\[ABC:BCD=A_1B_1C_1:B_1C_1D_1.\]
But by our assumption \(A_1B_1C_1=0\), hence also \(B_1C_1D_1=0\); hence, etc. The proof for the line \(f_2\) proceeds in just the same way.

\emph{Thus in the system of rays assumed in} \Go{en-13-s2}{§ 2} \emph{there are two straight lines, real or imaginary, parallel to the reference plane \(\varepsilon\) but not to each other, each of which is cut by every ray of the system. We therefore call them the} \Sp{two focal lines} \emph{of the system. Conversely, every straight line meeting both these lines is a ray of the system}, since a ray passes through every point of space and since through a given point we can always draw one and only one straight line that meets two given straight lines lying in no common plane and not passing through the point.

Conversely, we can also infer this proposition, which is not uninteresting in itself. \emph{A system of straight lines each meeting two straight lines that lie in no common plane cuts any two planes parallel to both lines in two affine systems of points.}

\SecKey{13-s5}§ 5. We may also give an analytic derivation here of the results found by purely geometrical means in the preceding section.

Let \(O\) and \(O'\), \(A\) and \(A'\), \(M\) and \(M'\) be the intersections of three rays of the system with the plane \(\varepsilon\) and a plane \(\varepsilon'\) parallel to it. Take \(OO'\) as the \(z\)-axis, \(\varepsilon\) as the plane of \(x\), \(y\), and in it \(OA\) and \(OM\) as the \(x\)- and \(y\)-axes of a system of parallel coordinates. Accordingly set
\[\begin{aligned}O&=(0,0,0),&\quad O'&=(0,0,c')\\A&=(a,0,0),&\quad A'&=(a+a',b',c')\\M&=(0,n,0),&\quad M'&=(m',n+n',c').\end{aligned}\]

This gives the equations of the ray \(AA'\),
\[\frac{x-a}{a'}=\frac{y}{b'}=\frac{z}{c'}\]
and of the ray \(MM'\),
\[\frac{x}{m'}=\frac{y-n}{n'}=\frac{z}{c'}.\]

\NFolio{MB4}{577}Consequently, let \(O''\), \(A''\), \(M''\) designate the intersections of the three rays with a third plane \(\varepsilon''\) whose equation is \(z=\gamma c'\) and which is therefore likewise parallel to \(\varepsilon\). Then
\[O''=(0,0,\gamma c'),\quad A''=(a+\gamma a',\gamma b',\gamma c'),\quad M''=(\gamma m',n+\gamma n',\gamma c').\]

If the areas of the triangles \(OAM\), \(O'A'M'\), \(O''A''M''\) lying in \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\) are respectively set equal to \(\frac{1}{2}\Delta\), \(\frac{1}{2}\Delta'\), \(\frac{1}{2}\Delta''\), we find
\[\begin{gathered}\Delta=an,\quad \Delta'=(a+a')(n+n')-b'm',\\\Delta''=(a+\gamma a')(n+\gamma n')-\gamma^{2}b'm'.\end{gathered}\]

Thus for the intersections \(O''\), \(A''\), \(M''\) of the three rays with another plane \(\varepsilon''\) parallel to \(\varepsilon\) to lie on a straight line, given the intersections that determine these rays in the two parallel planes \(\varepsilon\) and \(\varepsilon'\), we must have \(\Delta''=0\), that is,
\[an+(an'+a'n)\gamma+(a'n'-b'm')\gamma^{2}=0.\]

Since this equation is of the second degree in the number \(\gamma\) that determines the position of \(\varepsilon''\), there are always two such planes as \(\varepsilon''\), either both real or both imaginary. For if \(\gamma_1\) and \(\gamma_2\) are the two roots of the last equation, and we mark off on the \(z\)-axis the line segments
\[OO_1=\gamma_1c'=\gamma_1\cdot OO',\text{ and }OO_2=\gamma_2\cdot OO'\]
then the intersections of the three rays with each of the two planes \(\varepsilon_1\) and \(\varepsilon_2\) drawn through \(O_1\) and \(O_2\), respectively, parallel to \(\varepsilon\) lie on a straight line. The resulting lines are the two focal lines of the system of rays we designated above by \(f_1\) and \(f_2\).

\SecKey{13-s6}§ 6. Another remarkable conclusion can be drawn from the quadratic equation just found. According to it, if we also set
\[a'n'-b'm'=d\]
we have
\[\gamma_1\gamma_2=\frac{an}{d}=\frac{\Delta}{d}\text{ and }\gamma_1+\gamma_2=-\frac{an'+a'n}{d}.\]

But
\[\begin{aligned}an'+a'n&=(a+a')(n+n')-an-a'n'\\&=\Delta'+b'm'-\Delta-a'n'=\Delta'-\Delta-d,\end{aligned}\]
hence \NFolio{MB4}{578}\[\gamma_1+\gamma_2=1-\frac{\Delta'-\Delta}{d}=1-\frac{\Delta'-\Delta}{\Delta}\gamma_1\gamma_2\]
that is,
\[\frac{\Delta'}{\Delta}=\frac{(\gamma_1-1)(\gamma_2-1)}{\gamma_1\gamma_2}=\frac{O'O_1\cdot O'O_2}{OO_1\cdot OO_2}\]
when for \(\gamma_1\) and \(\gamma_2\) we substitute their values from the end of the last section.

\emph{Thus if three rays cut} one of the two focal lines at \(O_1\), \(A_1\), \(M_1\), the other at \(O_2\), \(A_2\), \(M_2\), and \emph{any plane \(\varepsilon\) parallel to the two focal lines at \(O\), \(A\), \(M\), then the area of the triangle \(OAM\) is} \emph{proportional} to the product \(OO_1\cdot OO_2\), and hence \emph{to the product of the distances of the two focal lines from the plane of the triangle} (and thus also to the products \(AA_1\cdot AA_2\) and \(MM_1\cdot MM_2\)).

\Sp{Addition}. A remarkable proposition of plane geometry follows easily from this proposition of solid geometry. Imagine the points just named projected along lines parallel to \(O_1O_2\) onto a plane parallel to \(\varepsilon\). Then the projections of \(O\), \(O_1\), \(O_2\) coincide at one point, say \(\mathrm{O}\). If we designate the projections of the remaining points \(A\), \(A_1\), \(\ldots\) \(M_2\) by \(\mathrm{A}\), \(\mathrm{A}_1\), \(\ldots\) \(\mathrm{M}_2\), then \(\mathrm{OA}_1\mathrm{M}_1\), \(\mathrm{OA}_2\mathrm{M}_2\), \(\mathrm{AA}_1\mathrm{A}_2\), \(\mathrm{MM}_1\mathrm{M}_2\) are straight lines,
\[\mathrm{A}_1\mathrm{A}:\mathrm{AA}_2=\mathrm{M}_1\mathrm{M}:\mathrm{MM}_2=A_1A:AA_2=M_1M:MM_2\]
and the triangle \(\mathrm{OAM}\) is equal and similar to the triangle \(OAM\). This gives us the following proposition.

\emph{Let \(\mathrm{A}_1\mathrm{M}_1\mathrm{M}_2\mathrm{A}_2\) be a plane quadrilateral, let \(\mathrm{O}\) be the intersection of its opposite sides \(\mathrm{A}_1\mathrm{M}_1\) and \(\mathrm{A}_2\mathrm{M}_2\), and divide the two other opposite sides \(\mathrm{A}_1\mathrm{A}_2\) and \(\mathrm{M}_1\mathrm{M}_2\) at \(\mathrm{A}\) and \(\mathrm{M}\) in one and the same arbitrary ratio. Then the area of triangle \(\mathrm{OAM}\) is proportional to the product \(\mathrm{AA}_1\cdot \mathrm{AA}_2\) (and thus also to the product \(\mathrm{MM}_1\cdot \mathrm{MM}_2\)).}

It is not difficult to prove this proposition of plane geometry on its own, and it is clear how the proposition of solid geometry above can in turn be derived from it. In this investigation in the plane we also find that the area of the triangle is
\[\mathrm{OAM}=\frac{\mathrm{A}_1\mathrm{A}\cdot \mathrm{AA}_2}{(\mathrm{A}_1\mathrm{A}_2)^{2}}(\mathrm{OA}_1\mathrm{M}_2+\mathrm{OA}_2\mathrm{M}_1).\]

\SecKey{13-s7}\NFolio{MB4}{579}§ 7. The proposition proved in the preceding section also tells us how densely the rays of the system lie alongside one another at different distances from the two focal lines.

Suppose that any two neighboring rays are infinitely close to each other and that their intersections with a plane \(\varepsilon\) parallel to the two focal lines are distributed uniformly, so that any two equal regions \(g\) and \(h\) of this plane contain equally many intersections. Then in any other plane \(\varepsilon'\) parallel to \(\varepsilon\), the intersections of the rays with it are also distributed uniformly. For let \(g'\) and \(h'\) be the regions in which the plane \(\varepsilon'\) is cut by the rays incident within \(g\) and \(h\) in \(\varepsilon\). By the affinity between corresponding figures in the two planes,
\[g':h'=g:h\]
so \(g'=h'\), since we assumed \(g=h\).

Further, it is clear that since the intersections are uniformly distributed within \(\varepsilon\) and within \(\varepsilon'\), the densities of these systems of points are inversely as \(g\) and \(g'\). From this, taking for \(g\) the area of the triangle \(OAM\) considered before, we must conclude as follows.

\emph{For a system of rays infinitely close to one another, the density of their intersections with a plane parallel to the two focal lines is inversely proportional to the product of the distances of the focal lines from this plane.}

On the focal lines themselves the density is therefore infinitely great, and of all the planes parallel to both focal lines and lying between them the middle plane has the least density. If the focal lines are imaginary, their middle plane is nonetheless real and then has the greatest density of all the planes parallel to it.

\Sp{Addition}. An infinitely thin pencil of rays can be extended in infinitely many ways to a system of rays filling all of space, in the manner explained in \Go{en-13-s2}{§ 2}, depending on how we place the reference plane \(\varepsilon\) relative to it. But however the plane \(\varepsilon\) is placed, the infinitely thin pencil is always met at the same places \NFolio{MB4}{580}by the focal lines parallel to \(\varepsilon\) and by their middle plane, which is likewise parallel to it, since the density of the pencil is at a maximum or a minimum at these places.

\SecKey{13-s8}§ 8. Now suppose that the infinitely thin pencil has again been extended to a system. We will try to find the shortest distance between two rays and the position of the segment that realizes that distance. For this purpose, refer the system to three mutually perpendicular coordinate axes \(x\), \(y\), \(z\), with the \(z\)-axis being one of the two rays itself. Let the plane of \(x\), \(y\) perpendicular to \(z\) be the reference plane \(\varepsilon\), and pass it through the midpoint \(O\) of the points \(O_1\) and \(O_2\) where the two focal lines \(f_1\) and \(f_2\) meet the \(z\)-axis, a ray of the system. Finally let \(g_1\) and \(g_2\) be the orthogonal projections of \(f_1\) and \(f_2\) onto \(\varepsilon\), the plane of \(x\), \(y\), which intersect at \(O\). After fixing the positive directions of \(f_1\) and \(f_2\) and hence also those of the parallel lines \(g_1\) and \(g_2\), take the line bisecting the angle \(g_1^{\wedge}g_2\) as the \(x\)-axis. The position of \(f_1\) and \(f_2\) relative to the system of axes is then determined by the segment
\[OO_1=-OO_2=c\]
and the angle
\[x^{\wedge}g_1=x^{\wedge}f_1=-x^{\wedge}f_2=\vartheta.\]

Now let \(L_1\) and \(L_2\) be the two intersections of any ray \(l\) of the system with \(f_1\) and \(f_2\) and let us further set
\[O_1L_1=r_1\text{ and }O_2L_2=r_2\]
Then
\[L_1=(r_1\cos\vartheta,r_1\sin\vartheta,c),\quad L_2=(r_2\cos\vartheta,-r_2\sin\vartheta,-c)\]
and for every other point \((x,y,z)\) of \(l\) we have
\[\begin{gathered}x-r_1\cos\vartheta:y-r_1\sin\vartheta:z-c=\\=(r_1-r_2)\cos\vartheta:(r_1+r_2)\sin\vartheta:2c.\end{gathered}\]

The equations of \(l\) are consequently
\[\frac{x-r_1\cos\vartheta}{(r_1-r_2)\cos\vartheta}=\frac{y-r_1\sin\vartheta}{(r_1+r_2)\sin\vartheta}=\frac{z-c}{2c}\]
or \NFolio{MB4}{581}\[\frac{2x-(r_1+r_2)\cos\vartheta}{(r_1-r_2)\cos\vartheta}=\frac{2y-(r_1-r_2)\sin\vartheta}{(r_1+r_2)\sin\vartheta}=\frac{z}{c}.\]

They take a still simpler form if we set \(z=0\) to find the coordinates of the intersection of \(l\) with the plane of \(x\), \(y\) and introduce those coordinates, which we call \(p\) and \(q\), in place of \(r_1\) and \(r_2\) in the equations. This gives
\[2p=(r_1+r_2)\cos\vartheta,\quad 2q=(r_1-r_2)\sin\vartheta\]
and with it the equations for \(l\),
\[\frac{x-p}{q}\operatorname{tang}\vartheta=\frac{y-q}{p}\operatorname{cotg}\vartheta=\frac{z}{c}.\]

Notice also that if the two focal lines are imaginary (\Go{en-13-s4}{§ 4}), the two quantities \(c\) and \(\vartheta\) that determine their position are imaginary too. But for the two equations of a ray still to be real in this case, the values of \(c\operatorname{tang}\vartheta\) and \(c\operatorname{cotg}\vartheta\) must be real. Thus both \(c\) and \(\operatorname{tang}\vartheta\) must be of the form \(m\sqrt{-1}\).

The general equations of a ray can therefore always be expressed in the form
\[a\frac{x-p}{q}=b\frac{y-q}{p}=z\]
where \(p\) and \(q\) vary from one ray to another within a single system, while \(a\) and \(b\) vary only from one system to another. The two focal lines are real or imaginary according as \(a\) and \(b\) (that is, \(c\operatorname{tang}\vartheta\) and \(c\operatorname{cotg}\vartheta\)) have the same or different signs.

\SecKey{13-s9}§ 9. To find the shortest distance of the ray \(l\) from the chief ray, or the \(z\)-axis, project \(l\) orthogonally onto the plane of \(x\), \(y\), or the reference plane, and drop the perpendicular \(OP\) from \(O\) to this projection. If \(Q\) is where the perpendicular erected at \(P\) to the reference plane cuts the ray \(l\), mark off on the \(z\)-axis the segment
\[OR=PQ.\]
Then \(OPQR\) is a rectangle, and \(R\) and \(Q\) are the nearest points of the chief ray and the ray \(l\). Thus the shortest distance between them \(=RQ=OP\), and the distance from the reference plane of the segment \(RQ\) that realizes it and is parallel to that plane \(=PQ=OR\).

\NFolio{MB4}{582}Now by \Go{en-13-s8}{§ 8} the equation of the projection of \(l\) is
\[ap(x-p)=bq(y-q)\]
or, if for brevity we set
\[\EqKey{en-eq-2114-1}\frac{bq}{ap}=-t\tag{1}\]
it is
\[\EqKey{en-eq-2114-2}x-p=-t(y-q)\tag{2}\]
and hence the equation of the perpendicular \(OP\) from \(O\) to this projection is
\[\EqKey{en-eq-2114-3}y=tx.\tag{3}\]

From \Go{en-eq-2114-2}{(2)} and \Go{en-eq-2114-3}{(3)} we get the coordinates of the foot \(P\) of this perpendicular,
\[\EqKey{en-eq-2115-4}x=\frac{p+qt}{1+t^{2}},\quad y=\frac{t(p+qt)}{1+t^{2}}\tag{4}\]
and from them the square of the shortest distance of the ray \(l\) from the chief ray,
\[OP^{2}=x^{2}+y^{2}=\frac{(p+qt)^{2}}{1+t^{2}}.\]

We find the distance \(PQ\) of the segment realizing this shortest distance from the reference plane by substituting for \(x\) in the equation of \Go{en-13-s8}{§ 8},
\[z=a\frac{x-p}{q}\]
its value from \Go{en-eq-2115-4}{(4)}. Accordingly,
\[z=PQ=\frac{at(q-pt)}{q(1+t^{2})}\]
and if by \Go{en-eq-2114-1}{(1)} we eliminate from this the ratio \(p:q\),
\[PQ=(a+b)\frac{t}{1+t^{2}}.\]

But by \Go{en-eq-2114-3}{(3)}, \(t\) equals the tangent of the angle that the perpendicular \(OP\), dropped onto the projection of the ray \(l\), makes with the reference line, that is, with the \(x\)-axis. If we designate this angle by \(\lambda\) and accordingly set
\[t=\operatorname{tang}\lambda\]
we get
\[\EqKey{en-eq-2117-5}PQ=OR=\frac{1}{2}(a+b)\sin 2\lambda.\tag{5}\]

\NFolio{MB4}{583}From this simple formula we see

1) \emph{that for all rays of the system whose projections onto the reference plane are parallel to one another, and for which the angle \(\lambda\) therefore has a constant value, the segments \(QR\) realizing the shortest distances are at equal distances from the reference plane.}

2) \emph{that on either side of the reference plane these distances do not exceed the limit \(\frac{1}{2}(a+b)\).}

3) \emph{that these limiting values of \(PQ\) or \(OR\) occur for the rays for which \(\lambda=\pm 45^{\circ}\), that is, whose projections make half a right angle with the reference line on one side of it or the other. Thus for two rays belonging to the two different limits, their projections meet at right angles and are also situated symmetrically with respect to the projections of the two focal lines.}

4) \emph{that in general, if the projections of two rays, and thus also the perpendiculars \(OP\) to these projections, intersect at right angles, then the distances from the reference plane of the two segments realizing the shortest distances for those rays are equal and opposite.}

\SecKey{13-s10}§ 10. From equation \Go{en-eq-2117-5}{(5)} of the preceding section we can also derive without difficulty the formula established by \Sp{Hamilton},
\[r=r_1\cos\omega^{2}+r_2\sin\omega^{2}\]
(\Sp{Kummer}, p. 199, [16]).

Set
\[\lambda=45^{\circ}+\omega\text{ and }\frac{1}{2}(a+b)=m\]
and \Go{en-eq-2117-5}{(5)} becomes
\[OR=m\cos 2\omega.\]
In its place we can also write
\[n+OR=(n+m)\cos\omega^{2}+(n-m)\sin\omega^{2}\]
where \(n\) is an arbitrary length. Now mark off on the chief ray the line segments
\[SO=n\text{ and }OR_1=R_2O=m\]
and the latter equation becomes
\[SR=SR_1\cos\omega^{2}+SR_2\sin\omega^{2}\tag{\(H\)}\]
which is \Sp{Hamilton}'s formula. Here \(S\), \(R\), \(R_1\), \(R_2\) are points of the chief ray. The point \(S\) is arbitrary, \(R\) is \NFolio{MB4}{584}the point nearest to the ray \(l\), and \(R_1\) and \(R_2\) are the limiting points between which \(R\) always lies.

Further, just as the ray \(l\) belongs to the point \(R\), let \(l_1\) and \(l_2\) be rays belonging to the points \(R_1\) and \(R_2\). If \(l'\), \(l_1'\), \(l_2'\) denote the projections of these rays onto the reference plane, we have (\Go{en-13-s9}{§ 9})
\[x^{\wedge}OP=\lambda\text{ and }OP^{\wedge}l'=90^{\circ}\]
and consequently
\[x^{\wedge}l'=90^{\circ}+\lambda,\text{ and }\omega=\lambda-45^{\circ}=x^{\wedge}l'-135^{\circ}.\]

But for \(\omega=0\), by (\(H\)), the point \(R\) coincides with \(R_1\) and hence \(l'\) with \(l_1'\), so \(0=x^{\wedge}l_1'-135^{\circ}\). Consequently
\[\omega=x^{\wedge}l'-x^{\wedge}l_1'={l_1'}^{\wedge}l'\]
that is, in \Sp{Hamilton}'s formula the angle \(\omega\) equals the projection of the angle formed by the rays \(l_1\) and \(l\) onto the reference plane.

\SecKey{13-s11}§ 11. Equation \Go{en-eq-2117-5}{(5)} takes a remarkable form if we assume that the two focal lines \(f_1\) and \(f_2\) are real and substitute for \(a\) and \(b\) the values \(c\operatorname{tang}\vartheta\) and \(c\operatorname{cotg}\vartheta\), respectively (end of \Go{en-13-s8}{§ 8}). For this gives
\[\EqKey{en-eq-2127-6}PQ=OR=c\frac{\sin 2\lambda}{\sin 2\vartheta}.\tag{6}\]

We can also arrive at this equation by the following simple construction without starting from the equation of the ray \(l\), as we did before. As in \Go{en-13-s8}{§ 8}, let \(L_1\), \(L_2\) be the intersections of \(l\) with \(f_1\), \(f_2\). Call the projections of \(L_1\), \(L_2\) onto the reference plane \(K_1\), \(K_2\), and call the intersection of \(l\) with it \(C\). Then \(L_1\), \(C\), \(L_2\), and \(Q\) lie on a straight line, and so do \(K_1\), \(C\), \(K_2\), and \(P\). And \(K_1L_1\), \(K_2L_2\), \(PQ\), being perpendicular to the reference plane, are parallel to one another. Hence
\[K_1L_1:K_2L_2:PQ=CK_1:CK_2:CP.\]

\Figs{\OneFig{MB4_584.unnumbered}{}}
But
\[K_1L_1=L_2K_2=OO_1=O_2O=c\]
\NFolio{MB4}{585}(\Go{en-13-s8}{§ 8}). Thus \(C\) is the midpoint of \(K_1K_2\) (as well as of \(L_1L_2\)), and
\[PQ=OR=c\frac{CP}{CK_1}.\]

Further, \(OK_1\), \(OK_2\), \(K_1K_2\) are the projections of \(f_1\), \(f_2\), \(l\) onto the reference plane, and \(P\) is the foot of the perpendicular from \(O\) to \(K_1K_2\).

On \(K_1K_2\) also mark off the segment \(PK=K_1P\). Then \(P\) is the midpoint of \(K_1K\), just as \(C\) was the midpoint of \(K_2K_1\). Hence
\[K_2K=2CP,\text{ and likewise }K_2K_1=2CK_1\]
and the preceding equation becomes
\[PQ=c\frac{K_2K}{K_2K_1}.\]

Now
\[\begin{gathered}K_2K:KO=\sin K_2OK:\sin KK_2O,\\K_1O:K_2K_1=\sin K_1K_2O:\sin K_2OK_1,\end{gathered}\]
so, since \(K_1O=KO\),
\[\begin{aligned}K_2K:K_2K_1&=\sin K_2OK:\sin K_2OK_1,\\&=\sin 2XOP:\sin 2XOK_1,\end{aligned}\]
where \(OX\) is the \(x\)-axis that bisects the angle \(K_2OK_1\). For since the angle \(KOK_1\) is at the same time bisected by \(OP\), we have \(K_2OK=2XOP\).

Finally, since \(OK_1\) is the projection of the focal line \(f_1\) onto the reference plane parallel to it, the latter ratio then
\[=\sin 2\cdot x^{\wedge}OP:\sin 2\cdot x^{\wedge}f_1=\sin 2\lambda:\sin 2\vartheta\]
hence, etc.

Moreover, it follows from \Go{en-eq-2127-6}{(6)} that for the system of rays given by \(c\) and \(\vartheta\), the greatest possible value of \(PQ\)
\[=OR=\frac{c}{\sin 2\vartheta}.\]
\emph{The greatest possible distance from the reference plane of the segment realizing a ray's shortest distance is therefore never less than the distance of the focal lines from the reference plane}. Thus of the two line segments \NFolio{MB4}{586}\(R_1R_2\) (\Go{en-13-s10}{§ 10}) and \(O_1O_2\), which lie on the chief ray and share the midpoint \(O\), \(R_1R_2\) is always the longer unless the two coincide (when \(\vartheta=45^{\circ}\)).

\SecKey{13-s12}§ 12. Finally, let us consider an infinitely thin pencil whose rays are normals to a curved surface.

Take a point \(O\) on the infinitely small part of the surface whose normals are to form the pencil as the origin of a rectangular coordinate system. Let the \(z\)-axis of this system be the normal through \(O\), and hence the plane of \(x\), \(y\) the tangent plane of the surface at \(O\). Then for each point \((x',y',z')\) of the surface infinitely close to the point of tangency we have an equation
\[z'=.x'^{2}+.x'y'+.y'^{2}\]
which can generally be put in the simpler form
\[\EqKey{en-eq-2137-m}z'=\frac{x'^{2}}{a}+\frac{y'^{2}}{b}\tag{\(m\)}\]
by suitably rotating the right angle \(x^{\wedge}y\) in its plane about the point \(O\).

It follows that
\[\frac{dz'}{dx'}=2\frac{x'}{a},\quad \frac{dz'}{dy'}=2\frac{y'}{b}\]
With these values, and omitting \(z'\) as an infinitesimal of the second order compared with the generally finite \(z\), the general equations for the normal to a surface at the point \((x',y',z')\) of the surface,
\[\frac{x-x'}{z-z'}+\frac{dz'}{dx'}=0,\quad \frac{y-y'}{z-z'}+\frac{dz'}{dy'}=0\]
reduce to
\[a(x-x')+2x'z=0,\quad b(y-y')+2y'z=0.\]

If we set \(x=0\) in one case and \(y=0\) in the other, we get \(z=\frac{1}{2}a\) and \(z=\frac{1}{2}b\), respectively. But
\[x=0\text{ and }z=\frac{1}{2}a\]
\NFolio{MB4}{587}are the equations of a straight line, say \(f_1\), passing through the point \((0,0,\frac{1}{2}a)=O_1\) and running parallel to the \(y\)-axis. In the same way,
\[y=0\text{ and }z=\frac{1}{2}b\]
give a second straight line \(f_2\), parallel to the \(x\)-axis and passing through the point \((0,0,\frac{1}{2}b)=O_2\). Thus every normal to the surface infinitely close to the point \(O\) meets the lines \(f_1\) and \(f_2\), and we can therefore find the normal at any point infinitely close to \(O\) by drawing through it a straight line that meets both \(f_1\) and \(f_2\). All these normals thus form an infinitely thin pencil of rays whose chief ray is the \(z\)-axis and whose two focal lines are \(f_1\) and \(f_2\), which make a right angle with each other since they are parallel to the \(y\)- and \(x\)-axes.

\Sp{Consequences}. \emph{a}) Since the two constants \(a\) and \(b\) are independent, conversely every infinitely thin pencil of rays whose two focal lines are real and at right angles to one another can be regarded as a system of normals to an infinitely small portion of a curved surface.

\emph{b}) Given such a pencil, through any point \(O\) of its chief ray we can pass a surface to which the rays of the pencil are normals. By equation \Go{en-eq-2137-m}{(\(m\))} the curvature of this surface in the immediate vicinity of \(O\) is elliptic or hyperbolic according as the constants \(a=2OO_1\) and \(b=2OO_2\) have the same or different signs, that is, according as the surface meets the chief ray outside or between the two focal lines.

\emph{c}) For the curve in which the plane of \(x\), \(z\) cuts the surface, we have \(y'=0\). The two equations for the normal to the surface at any point on this curve infinitely close to \(O\) are therefore
\[a(x-x')+2x'z=0,\quad y=0.\]

This normal consequently meets the \(z\)-axis at \((0,0,\frac{1}{2}a)\), or \(O_1\). That is, \(O_1\) is the center of curvature of that curve at \(O\). Similarly we find that at the same point \(O\), the curve in which the plane of \(y\), \(z\) cuts the surface has \(O_2\) as its center of curvature.

\NFolio{MB4}{588}Moreover, among the radii of curvature at \(O\) of all curves in which planes through the \(z\)-axis cut the surface, the radii of curvature \(OO_1\) and \(OO_2\) of these two curves have the greatest or least values. In just the same way, among all diameters of the conic section given by \Go{en-eq-2137-m}{(\(m\))} for a constant value of \(z'\), the two lying on the \(x\)- and \(y\)-axes are the greatest or least.

\emph{d}) Finally, notice that in the system of rays formed by the normals to a surface, for two rays whose segments realizing the shortest distances from the chief ray lie farthest from the reference plane on either side, these segments lie on the two focal lines \(f_1\) and \(f_2\).

For in the coordinate system adopted in \Go{en-13-s8}{§ 8} we now have \(\vartheta=45^{\circ}\), and the equations for \(f_1\) and \(f_2\) are therefore
\[\EqKey{en-eq-2146-n}z=c,\quad y=x\text{ and }z=-c,\quad y=-x.\tag{\(n\)}\]

On the other hand, the equations of the segment realizing a ray's shortest distance are
\[z=c\frac{\sin 2\lambda}{\sin 2\vartheta},\quad y=x\operatorname{tang}\lambda\]
and for the two such segments that lie farthest from the reference plane, for which therefore \(\lambda=\pm 45^{\circ}\), and for the present value of \(\vartheta=45^{\circ}\), these equations reduce to the two preceding pairs of equations \Go{en-eq-2146-n}{(\(n\))}.

\selectlanguage{english}\frenchspacing
\UnitStart{14}{No. 14}{14. On a Special Kind of Inversion of Series (1831)}
\Source{\emph{Crelle’s Journal}~9 (1832). \emph{Gesammelte Werke}~IV (1887), pp.~589--612}
\PaperTitle{\NFolio{MB4}{589}On a Special Kind of Inversion of Series.}
\Center{[\Sp{Crelle's} Journal für die reine und angewandte Mathematik, vol. IX, pp. 105--123. 1831.]}
\NFolio{MB4}{591}As everyone knows, the famous problem of inversion of series is this. Given a function of a quantity as a series proceeding in powers of that quantity, we ask, conversely, for the quantity itself, or any other function of it, to be expressed as a series proceeding in powers of the given function. We know that it took no small analytical skill to discover the law by which the coefficients of the second series depend on those of the first. The following problem is much easier to solve.

\SecKey{14-s1}§ 1. \Sp{Problem}. \emph{Let a function \(fx\) of a quantity \(x\) be given by a series arranged in powers of \(x\)}
\[\EqKey{en-eq-2150-1}fx=a_1x+a_2x^{2}+a_3x^{3}+a_4x^{4}+\ldots\tag{1}\]

\emph{Express \(x\) by a series proceeding in the functions \(f\) of the powers of \(x\) instead of in powers of the function \(fx\):}
\[\EqKey{en-eq-2151-2}x=b_1fx+b_2f(x^{2})+b_3f(x^{3})+b_4f(x^{4})+\ldots\tag{2}\]

This problem can be compared with the proper problem of inversion of series just mentioned neither for the difficulty of solving it nor for its usefulness. The value of \(fx\) alone does not let us calculate the values of \(f(x^{2})\), \(f(x^{3})\), \(\ldots\) or, consequently, \(x\) by formula \Go{en-eq-2151-2}{(2)}, so the real purpose of the inversion problem goes unfulfilled here. Still, the solution of this new problem will lead us to several results of some importance both for the theory of series and for combinatorics.

The main task in our problem is to express the coefficients \(b_1\), \(b_2\), \(b_3\), \(\ldots\) of series \Go{en-eq-2151-2}{(2)} as functions of the coefficients \(a_1\), \(a_2\), \(a_3\), \(\ldots\) \NFolio{MB4}{592}of series \Go{en-eq-2150-1}{(1)}. The following very easy calculation does it. From \Go{en-eq-2150-1}{(1)} we have
\[\begin{gathered}\begin{aligned}f(x^{2})&=a_1x^{2}+a_2x^{4}+a_3x^{6}+a_4x^{8}+\ldots\\f(x^{3})&=a_1x^{3}+a_2x^{6}+a_3x^{9}+\ldots\\f(x^{4})&=a_1x^{4}+a_2x^{8}+\ldots\\f(x^{5})&=a_1x^{5}+a_2x^{10}+\ldots\\f(x^{6})&=a_1x^{6}+a_2x^{12}+\ldots\end{aligned}\\\text{etc.}\end{gathered}\]
Substituting these values of \(f(x^{2})\), \(f(x^{3})\), \(\ldots\) and the value of \(fx\) from \Go{en-eq-2150-1}{(1)} itself into equation \Go{en-eq-2151-2}{(2)} gives
\[\begin{array}{r|r|r|r|r|l}x=a_1b_1x+a_2b_1&x^{2}+a_3b_1&x^{3}+a_4b_1&x^{4}+a_5b_1&x^{5}+a_6b_1&x^{6}+\ldots\\+a_1b_2&+a_1b_3&+a_2b_2&+a_1b_5&+a_3b_2&\\&&+a_1b_4&&+a_2b_3&\\&&&&+a_1b_6&\end{array}\]

The rule of progression for the coefficients of this series is plain. To find the coefficient of \(x^{m}\), resolve the number \(m\) in all possible ways into two positive integer factors. Each of these products then gives a term of the desired coefficient by taking its two factors as the indices of the \(a\) and \(b\) to be multiplied together.

Since the equation we just found must hold for every value of \(x\), we have
\[\EqKey{en-eq-2155-3}\begin{gathered}\begin{aligned}&a_1b_1=1\\&a_2b_1+a_1b_2=0\\&a_3b_1+a_1b_3=0\\&a_4b_1+a_2b_2+a_1b_4=0\\&a_5b_1+a_1b_5=0\\&a_6b_1+a_3b_2+a_2b_3+a_1b_6=0\end{aligned}\\\text{etc.}\end{gathered}\tag{3}\]
which lets us compute each \(b\) with the help of the preceding \(b\).

To find the individual \(b\) from these equations independently of one another, set \(a_1=1\) for greater simplicity. This gives \NFolio{MB4}{593}\[\EqKey{en-eq-2156-4}\begin{gathered}\begin{aligned}b_1&=1\\b_2&=-a_2\\b_3&=-a_3\\b_4&=-a_4+a_2a_2\\b_5&=-a_5\\b_6&=-a_6+a_3a_2+a_2a_3\\b_7&=-a_7\\b_8&=-a_8+a_4a_2+a_2a_4-a_2a_2a_2\end{aligned}\\\text{etc.}\end{gathered}\tag{4}\]

\SecKey{14-s2}§ 2. These few expansions already show clearly how the values of the succeeding \(b\), too, will be made up from \(a_2\), \(a_3\), \(\ldots\). Resolve the index \(m\) of \(b_m\) into factors in every possible way, including \(m\) itself as the largest factor but leaving out unity, and count any two factorizations that differ only in the order of their factors as distinct. Or, to put it briefly in the language of combinatorics, \Sp{form all arrangements with repetition for the product \(m\)}. Each of these arrangements then gives a term in the value of \(b_m\) if we use the entries of the arrangement as the indices of \(a\). This term gets a positive or negative sign according as the number of its entries is even or odd.

For example, all the arrangements for the product \(12\) are
\[12,\quad 2\cdot 6,\quad 3\cdot 4,\quad 4\cdot 3,\quad 6\cdot 2,\quad 2\cdot 2\cdot 3,\quad 2\cdot 3\cdot 2,\quad 3\cdot 2\cdot 2\]
and hence
\[b_{12}=-a_{12}+2a_2a_6+2a_3a_4-3a_2a_2a_3.\]

The general validity of this law follows so readily from the recurrence formulas \Go{en-eq-2155-3}{(3)} that there is no need to linger over its proof.

By the way, we would have found the same relations between the coefficients \(a\) and \(b\) if in place of \Go{en-eq-2150-1}{(1)} and \Go{en-eq-2151-2}{(2)} we had compared the more general equations
\[\begin{aligned}fx&=a_1Fx+a_2F(x^{2})+a_3F(x^{3})+\ldots\\Fx&=b_1fx+b_2f(x^{2})+b_3f(x^{3})+\ldots\end{aligned}\]
\NFolio{MB4}{594}in the same way. Thus if relations \Go{en-eq-2155-3}{(3)} hold between the \(a\) and the \(b\), the second of these two equations follows from the first and the first follows from the second, whatever function of \(x\) is represented by \(Fx\) in the first case or by \(fx\) in the second.

Relations \Go{en-eq-2155-3}{(3)}, as one readily sees, still hold if we make the following substitutions
\[\begin{aligned}&\text{for }a_2,\quad a_3,\quad a_4,\quad \ldots\text{ use, respectively, }2^{n}a_2,\quad 3^{n}a_3,\quad 4^{n}a_4,\quad \ldots\text{ and}\\&\text{for }b_2,\quad b_3,\quad b_4,\quad \ldots\text{ use, respectively, }2^{n}b_2,\quad 3^{n}b_3,\quad 4^{n}b_4,\quad \ldots\end{aligned}\]
where \(n\) can be any positive or negative integer or fraction. Thus if
\[fx=a_1Fx+2^{n}a_2F(x^{2})+3^{n}a_3F(x^{3})+\ldots\tag{\(A\)}\]
then also
\[Fx=b_1fx+2^{n}b_2f(x^{2})+3^{n}b_3f(x^{3})+\ldots\tag{\(A^{*}\)}\]
and conversely.

The following two corresponding equations are even more general than these
\[\begin{aligned}fx&=a_1Fx+c_2a_2F(x^{2})+c_3a_3F(x^{3})+\ldots\\Fx&=b_1fx+c_2b_2f(x^{2})+c_3b_3f(x^{3})+\ldots\end{aligned}\tag{\(B\)}\]

In them the coefficients \(c_2\), \(c_3\), \(c_5\), \(\ldots\) whose indices are primes can be chosen at will. A coefficient \(c\) whose index is composite must then be taken equal to the product of the coefficients \(c\) whose indices are the prime factors of that composite number, so
\[c_4=c_2^{2},\quad c_6=c_2\cdot c_3,\quad \text{etc.}\]
The required relations between the \(a\) and the \(b\) are the same as before.

To give a very simple example of this new kind of inversion of series, let us set
\[a_1=a_2=a_3=\ldots=1\]
so that by \Go{en-eq-2150-1}{(1)} we have
\[fx=x+x^{2}+x^{3}+\ldots,\text{ and hence }fx=\frac{x}{1-x}.\]
With these values of \(a\), however, \Go{en-eq-2156-4}{(4)} gives
\[\begin{gathered}b_1=1,\quad b_2=-1,\quad b_3=-1,\quad b_4=0,\\b_5=-1,\quad b_6=1,\quad b_7=-1,\quad b_8=0,\text{ etc.}\end{gathered}\]
\NFolio{MB4}{595}and hence by \Go{en-eq-2151-2}{(2)}
\[\begin{aligned} x=\frac{x}{1-x}&-\frac{x^{2}}{1-x^{2}}-\frac{x^{3}}{1-x^{3}}-\frac{x^{5}}{1-x^{5}}+\frac{x^{6}}{1-x^{6}}-\frac{x^{7}}{1-x^{7}} \\ &+\frac{x^{10}}{1-x^{10}}-\frac{x^{11}}{1-x^{11}}-\frac{x^{13}}{1-x^{13}}+\ldots \end{aligned} \tag{C}\]

\SecKey{14-s3}§ 3. It will surely seem very striking that the only coefficients in this series, however far we continue it, are \(1\), \(0\), and \(-1\). The reason for this remarkable result, and the law by which the coefficients \(1\), \(0\), and \(-1\) alternate, can most easily be discovered with the help of the recurrence formulas \Go{en-eq-2155-3}{(3)}. Setting \(a_1\), \(a_2\), \(a_3\), \(\ldots=1\) in them, and then also \(b_1=1\) by the first of these formulas, we get
\[\begin{gathered} 1+b_2=0, \quad 1+b_3=0, \quad 1+b_2+b_4=0, \quad 1+b_5=0, \\ 1+b_2+b_3+b_6=0, \quad 1+b_7=0, \quad \text{etc.}, \end{gathered}\]
so that in general, if \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) are all the distinct factors of \(m\), we have the equation
\[1+b_{\alpha}+b_{\beta}+b_{\gamma}+\ldots+b_m=0\]
for determining \(b_m\). From this it is

1) immediately clear that if \(m\) denotes a prime, then \(1+b_m=0\), and therefore \(b_m=-1\). Let

2) \(m\) be a product of two distinct primes \(\alpha\) and \(\beta\) and thus have only \(\alpha\) and \(\beta\) as factors. Then the equation for \(b_{\alpha\beta}\) is
\[1+b_{\alpha}+b_{\beta}+b_{\alpha\beta}=0\]
so
\[1+b_{\alpha}+b_{\beta}+b_{\alpha}\cdot b_{\beta}=b_{\alpha}\cdot b_{\beta}-b_{\alpha\beta}.\]

But by 1) each of the two factors \(1+b_{\alpha}\) and \(1+b_{\beta}\) into which the left side of this equation can be resolved is zero on its own, so
\[b_{\alpha\beta}=b_{\alpha}\cdot b_{\beta}. \tag{a}\]

We get all the factors of a number that is a product of three distinct primes \(\alpha\), \(\beta\), \(\gamma\) by expanding the product
\[(1+\alpha)(1+\beta)(1+\gamma)\]
\NFolio{MB4}{596}and consequently
\[1+b_{\alpha}+b_{\beta}+b_{\gamma}+b_{\alpha\beta}+b_{\alpha\gamma}+b_{\beta\gamma}+b_{\alpha\beta\gamma}=0.\]
If in this equation, according to formula (\emph{a}), we substitute \(b_{\alpha}\cdot b_{\beta}\), \(b_{\alpha}\cdot b_{\gamma}\), \(b_{\beta}\cdot b_{\gamma}\) for \(b_{\alpha\beta}\), \(b_{\alpha\gamma}\), \(b_{\beta\gamma}\), respectively, we can also write it as
\[(1+b_{\alpha})(1+b_{\beta})(1+b_{\gamma})=b_{\alpha}\cdot b_{\beta}\cdot b_{\gamma}-b_{\alpha\beta\gamma}\]
and since each of the three factors on the left side of this equation is zero, we have
\[b_{\alpha\beta\gamma}=b_{\alpha}\cdot b_{\beta}\cdot b_{\gamma}. \tag{b}\]

Using this, it can be shown in just the same way that if \(\delta\) is a fourth prime distinct from \(\alpha\), \(\beta\), \(\gamma\), then
\[b_{\alpha\beta\gamma\delta}=b_{\alpha}\cdot b_{\beta}\cdot b_{\gamma}\cdot b_{\delta} \tag{c}\]
and so on. Now by 1), \(b_{\alpha}=b_{\beta}=b_{\gamma}=\text{ etc. }=-1\), so
\[b_{\alpha\beta}=+1, \quad b_{\alpha\beta\gamma}=-1, \quad b_{\alpha\beta\gamma\delta}=+1\]
and so on, alternating. Thus if \(m\) is the product of several distinct primes, then \(b_m=\pm 1\), with \(+1\) for an even number of primes and \(-1\) for an odd number.

3) Let \(m=\alpha^{2}\), the square of a prime. Then \(m\) has the factor \(\alpha\), and hence
\[1+b_{\alpha}+b_{\alpha^{2}}=0 \tag{d}\]
so that, since \(1+b_{\alpha}=0\),
\[b_{\alpha^{2}}=0.\]

Likewise, if \(m=\alpha^{3}\), so that it has \(\alpha\) and \(\alpha^{2}\) as factors, it follows that
\[1+b_{\alpha}+b_{\alpha^{2}}+b_{\alpha^{3}}=0\]
and so, by (\emph{d}), \(b_{\alpha^{3}}=0\). In the same way it is clear that, in general, if \(m\) is a power of a prime, then
\[b_m=0\]

\SecKey{14-s4}§ 4. We still have to examine the general case where \(m\) is made up of several primes, some equal and some distinct. Let
\[m=\alpha^{p}\beta^{q}\gamma^{r}\ldots\zeta^{z}\]
\NFolio{MB4}{597}so that \(p\), \(q\), \(r\), \(\ldots\) \(z\) are positive integers and at least one of them is greater than \(1\). This includes the preceding case, where \(m=\alpha^{p}\), as a special case. The total number of prime factors into which \(m\) can be resolved \(=p+q+r+\ldots+z\). Call it \(N\). I now claim that for any \(m\) of the kind described we always have \(b_m=0\), and I will prove it by showing that if the claim holds for every form \(m\) can take for all values of \(N\) less than a given number \(M\), it also holds for \(N=M\).

All the factors of \(\alpha^{p}\beta^{q}\gamma^{r}\ldots\zeta^{z}\) are exactly the terms we get by expanding the product
\[(1+\alpha+\alpha^{2}+\ldots+\alpha^{p})(1+\beta+\beta^{2}+\ldots+\beta^{q})(1+\gamma+\gamma^{2}+\ldots+\gamma^{r})\ldots(1+\zeta+\ldots+\zeta^{z})\]
and consequently
\[\begin{gathered} 1+b_{\alpha}+b_{\beta}+\ldots+b_{\zeta}+b_{\alpha\beta}+b_{\alpha\gamma}+b_{\beta\gamma}+\ldots+b_{\alpha\beta\gamma}+\ldots \\ +b_{\alpha\beta\gamma\ldots\zeta}+S+b_{\alpha^{p}\beta^{q}\gamma^{r}\ldots\zeta^{z}}=0, \end{gathered}\]
where \(S\) denotes the sum of all the terms of the form \(b_n\) that arise from the indicated expansion and in which \(n\) is of the same kind we just noted for \(m\), except that the sum of the exponents of the primes never reaches the sum of the exponents \(p\), \(q\), \(r\), \(\ldots\) \(z\) in the last term of the series. Now the indices from the first terms of the series through the term \(b_{\alpha\beta\gamma\ldots\zeta}\) are all the factors of the product made up of the primes \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) \(\zeta\) without their powers. Thus by 2) these terms on their own sum to zero. Consequently, if each of the terms included in \(S\) is zero, the last term \(b_{\alpha^{p}\beta^{q}\ldots\zeta^{z}}\) must itself also be zero, as we had to prove.

From \(b_{\alpha^{2}}=0\), found in 3), we therefore have
\[b_{\alpha^{2}\beta}=0\]
and from this and \(b_{\alpha^{3}}=0\)
\[b_{\alpha^{3}\beta}=0, \quad b_{\alpha^{2}\beta^{2}}=0, \quad b_{\alpha^{2}\beta\gamma}=0\]
and from this and \(b_{\alpha^{4}}=0\)
\[b_{\alpha^{4}\beta}, \quad b_{\alpha^{3}\beta^{2}}, \quad b_{\alpha^{3}\beta\gamma}, \quad b_{\alpha^{2}\beta^{2}\gamma}, \quad b_{\alpha^{2}\beta\gamma\delta}=0\]
and so on.

The law governing series (\(C\)) in \Go{en-14-s2}{§ 2}, whose general term is \(\frac{x^{m}}{1-x^{m}}\) and whose sum \(=x\), is therefore as follows.

\NFolio{MB4}{598}\emph{For \(m=1\) and for every \(m\) that is a product of an even number of distinct primes, the coefficient of the term is \(1\). Every term whose \(m\) is itself a prime or a product of an odd number of distinct primes has coefficient \(-1\). Finally, all terms whose exponents have squares or higher powers of primes as factors disappear.}

We developed this law with the help of the recurrence formulas \Go{en-eq-2155-3}{(3)}. Still, there is some point in looking here as well at the independent determinations \Go{en-eq-2156-4}{(4)}. Since we have
\[a_2=a_3=a_4=\text{ etc. }=1\]
in the present case, formulas \Go{en-eq-2156-4}{(4)} and the remarks immediately following them give
\[\begin{aligned} b_m=-1+{}&\text{the number of pairs or arrangements} \\ &\text{of the second class, }-\text{ the number of triples, or} \\ &\text{arrangements of the third class, }+\text{ etc.}, \end{aligned}\]
that can be formed with repetition for the product \(m\). From this, and from the fact that the first class consists only of the number \(m\) so that the number of singletons \(=1\), we get, together with the foregoing, the following remarkable theorem.

\emph{Form all arrangements with repetition for a given product \(m\) and order them by class, with \(m\) itself making up the first class and unity excluded as a factor} (since otherwise there would be infinitely many arrangements). \emph{The number of arrangements in the even classes is equal to, greater by \(1\) than, or less by \(1\) than the number of arrangements in the odd classes, according as some or all of the prime factors of \(m\) are equal, or \(m\) is a product entirely of distinct primes and their number is even or odd.}

\SecKey{14-s5}§ 5. This theorem is closely connected with the analogous theorem for arrangements with repetition for a given \Sp{sum} \(m\). The first class of these arrangements has only one configuration, namely \(m\) itself. The second class consists of the arrangements
\[1, m-1; \quad 2, m-2; \quad 3, m-3; \ldots \quad m-2, 2; \quad m-1, 1\]
\NFolio{MB4}{599}and their number \(=m-1\). The number of arrangements of the third class is found to be \(=\frac{m-1\cdot m-2}{1\cdot 2}\), and so on. And since
\[1-(m-1)+\frac{m-1\cdot m-2}{1\cdot 2}-\ldots=(1-1)^{m-1}=0\]
\emph{for arrangements with repetition for a given sum, the number of arrangements in the even classes is always equal to the number in the odd classes}, whereas for arrangements for a given \Sp{product}, one number was in some cases equal to the other, in some cases greater by \(1\), and in some cases less by \(1\).

Arrangements for given sums have been discussed sufficiently in the writings on combinatorics, while arrangements for given products seem to have gone uninvestigated, at least under that name. Still, the usefulness of the latter is plain, as we can see, among other things, from the fact that finding all arrangements of the \(n\)th class for the product \(\alpha^{p}\beta^{q}\gamma^{r}\ldots\) is exactly the same problem as distributing \(p+q+r+\ldots\) elements, of which \(p\) elements are alike, \(q\) elements are alike, and so on, in all possible ways into \(n\) distinct compartments. Likewise, forming the \(n\)th class of arrangements for the sum \(p\) is clearly no different from distributing \(p\) identical elements in all possible ways into \(n\) compartments. We can see at the same time that forming arrangements for a given sum can be treated as a special case of forming arrangements for a given product.

The theorem we have just found about arrangements for given products may be one of the most remarkable in this as yet uncultivated field of combinatorics. Although the foregoing considerations give quite a conclusive proof, I will give a second proof that rests more than the first on the nature of the arrangements themselves and that will also reveal another property of these arrangements related to the first.

\SecKey{14-s6}§ 6. First let the product for which we want to form arrangements be a power of a prime, hence \(=\alpha^{p}\), where \(p>1\). We can find any class of arrangements for this product by working out the corresponding class of arrangements for the sum \(p\) \NFolio{MB4}{600}and taking the elements of those arrangements as exponents of \(\alpha\). For example, this gives the second class
\[\alpha^{1}\cdot \alpha^{p-1}, \quad \alpha^{2}\cdot \alpha^{p-2}, \ldots \alpha^{p-2}\cdot \alpha^{2}, \quad \alpha^{p-1}\cdot \alpha^{1}.\]

The number of arrangements in the \(n\)th class for the product \(\alpha^{p}\) is therefore equal to the number of arrangements in the \(n\)th class for the sum \(p\). Now, as we noted above, when forming arrangements for a given sum, the number of arrangements in the even classes equals the number in the odd classes. The same must therefore hold when forming arrangements for a product that is a power of a prime.

Now denote the numbers of arrangements for a product \(m\) in the first, second, third, \(\ldots\) \(n\)th classes by \(A_m\), \(B_m\), \(C_m\), \(\ldots\) \(N_m\), respectively. Let \(n\) be the number of primes of which \(m\) is made up, whether they are all alike, only some are alike, or they are all distinct. Thus the \(n\)th class is the highest. Further, let \(\alpha\) be a prime absent from \(m\), and likewise denote the numbers of arrangements for the product \(m\alpha\) in the different classes, the highest of which is the \((n+1)\)th, by \(A_{m\alpha}\), \(B_{m\alpha}\), \(\ldots\) \(\overset{+1}{N}_{m\alpha}\). Then we have
\[\begin{aligned} A_{m\alpha}&=A_m=1, \\ B_{m\alpha}&=2A_m+2B_m, \\ C_{m\alpha}&=3B_m+3C_m, \\ \hdotsfor{2} \\ N_{m\alpha}&=n\overset{-1}{N}_m+nN_m, \\ \overset{+1}{N}_{m\alpha}&=(n+1)N_m. \end{aligned}\]

For we find the second class for the product \(m\alpha\) by first taking the first class for the product \(m\), that is, \(m\) itself, and placing \(\alpha\) before it in one case and after it in the other. This gives
\[2=2A_m \text{ arrangements: } \alpha, m \text{ and } m, \alpha.\]
We get the other arrangements of the second class for the product \(m\alpha\) from the arrangements of the same class for the product \(m\). Of the two entries of such an arrangement, say \(f\), \(g\) with \(fg=m\), we combine first one and then the other with \(\alpha\), giving \(f\alpha\cdot g\) and \(f\cdot g\alpha\). Thus each of these \(B_m\) arrangements gives two, and all \(B_m\) together give \(2B_m\) arrangements of the second class for the product \(m\alpha\), so that \NFolio{MB4}{601}the total number of all these arrangements
\[=2A_m+2B_m.\]
Likewise, from each of the \(B_m\) arrangements such as \(f\cdot g\) we get three
\[\alpha\cdot f\cdot g, \quad f\cdot \alpha\cdot g, \quad f\cdot g\cdot \alpha\]
and from each of the \(C_m\) arrangements such as \(h\cdot i\cdot k\) with \(hik=m\) we also get three
\[h\alpha\cdot i\cdot k, \quad h\cdot i\alpha\cdot k, \quad h\cdot i\cdot k\alpha\]
of the \(C_{m\alpha}\) arrangements; hence, etc.

Let us now add the equations above with alternating signs and write the sum whose value we are now trying to find as
\[A_m-B_m+C_m-\ldots\pm N_m=S_m\]
and likewise
\[A_{m\alpha}-B_{m\alpha}+C_{m\alpha}-\ldots\mp\overset{+1}{N}_{m\alpha}=S_{m\alpha}\]
Then we get
\[S_{m\alpha}=-S_m.\]

Now by what precedes, if \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) denote distinct primes, we have
\[S_{\alpha^{p}}=0\]
and consequently also
\[S_{\alpha^{p}\beta}=0, \quad \text{consequently } S_{\alpha^{p}\beta\gamma}=0, \quad S_{\alpha^{p}\beta\gamma\delta}=0, \quad \text{etc.}\]

Further, if \(m\) is a prime \(=\alpha\), then
\[B_m, C_m, \ldots=0\]
and hence
\[S_{\alpha}=A_{\alpha}=1, \quad S_{\alpha\beta}=-S_{\alpha}=-1, \quad S_{\alpha\beta\gamma}=-S_{\alpha\beta}=1\]
and so on. This all agrees with the results already obtained in another way above.

\SecKey{14-s7}§ 7. We still have to determine the values of \(S_m\) for which \(m\) has two or more powers of primes as factors. To this end let \(m\) be an arbitrary number and \(\alpha\) a prime absent from \(m\), and let us try \NFolio{MB4}{602}to derive the arrangements for the product \(m\alpha^{p}\) from those for the product \(m\). First we have
\[\EqKey{en-eq-2190-1}A_{m\alpha^{p}}=A_m. \tag{1}\]

We will get the \Sp{second} class for the product \(m\alpha^{p}\) as follows.

\Sp{First} from the first class for the product \(m\), that is, from \(m\) alone, by deriving from it arrangements of the forms
\[m\alpha^{q}\cdot \alpha^{r} \text{ and } \alpha^{r}\cdot m\alpha^{q}\]
where we successively take \(0\), \(1\), \(2\), \(\ldots\) \(p-1\) for \(q\), and \(1\), \(2\), \(\ldots\) \(p\) for \(r\), but always in such a way that \(q+r=p\). The number of these arrangements, which we can call \(a\), clearly depends only on \(p\).

\Sp{Second} from the second class for the product \(m\). Let \(f\cdot g\) be any arrangement of this class, so \(fg=m\). All the arrangements arising from it are then of the form
\[f\alpha^{q}\cdot g\alpha^{r}, \quad \text{where } q=0, 1, 2, \ldots p, \quad r=0, 1, 2, \ldots p\]
with \(q+r=p\) always. Their number therefore likewise depends only on \(p\). Call it \(b\). The same number of arrangements of the second class for \(m\alpha^{p}\) will also arise from each of the other arrangements of the second class for the product \(m\). Thus the total number of the former arrangements arising from the latter \(=bB_m\), and so altogether
\[\EqKey{en-eq-2193-2}B_{m\alpha^{p}}=aA_m+bB_m. \tag{2}\]

In the same way, all the arrangements of the \Sp{third} class for the product \(m\alpha^{p}\) come from the arrangements of the first three classes for the product \(m\), with each arrangement of any one class giving the same number. Thus we can set
\[\EqKey{en-eq-2194-3}C_{m\alpha^{p}}=a'A_m+b'B_m+c'C_m \tag{3}\]
where \(a'\), \(b'\), \(c'\) are numbers that depend only on \(p\). For example, \(b'\) is the number of arrangements of the third class for \(m\alpha^{p}\) that arise from one and the same arrangement of the second class for the product \(m\), whichever one we take.

Likewise we will have
\[\EqKey{en-eq-2195-4}D_{m\alpha^{p}}=a''A_m+b''B_m+c''C_m+d''D_m \tag{4}\]
where \(a''\), \(b''\), \(c''\), \(d''\) likewise depend only on \(p\), and so on.

Now add equations \Go{en-eq-2190-1}{(1)}, \Go{en-eq-2193-2}{(2)}, \Go{en-eq-2194-3}{(3)}, \Go{en-eq-2195-4}{(4)}, and so on, with alternating signs. This gives \NFolio{MB4}{603}\[\begin{aligned} S_{m\alpha^{p}}={}&(1-a+a'-a''+\ldots)A_m-(b-b'+b''-\ldots)B_m \\ &+(c'-c''+\ldots)C_m-(d''-\ldots)D_m+\text{etc.} \end{aligned}\]

Let \(m\) first be a prime. Then
\[A_m=1, \quad B_m, C_m, D_m, \ldots=0\]
and as we saw earlier, \(S_{m\alpha^{p}}=0\), so the present formula gives
\[1-a+a'-a''+\ldots=0\]
and this is still \(=0\) when \(m\) is not prime, since \(a\), \(a'\), \(a''\), \(\ldots\) depend only on \(p\). Thus in general
\[S_{m\alpha^{p}}=-(b-b'+b''-\ldots)B_m+(c'-c''+\ldots)C_m-(d''-\ldots)D_m+\text{etc.}\]

Next let \(m\) be a product of two distinct primes. Then, apart from \(B_m\), we have
\[C_m, D_m, \ldots=0\]
and since by the foregoing \(S_{m\alpha^{p}}=0\) in this case too, the number independent of \(m\) must satisfy
\[b-b'+b''-\ldots=0\]

In the same way, by taking \(m\) to be made up of three, four, or more distinct primes, we prove also that
\[c'-c''+\ldots=0, \quad \text{etc.}\]
Consequently, in general,
\[S_{m\alpha^{p}}=0\]
whatever positive integer \(m\) may be, and our theorem is thus once again fully established.

\SecKey{14-s8}§ 8. To illustrate the last part of this proof with an example, let us set \(p=2\). We then find
\[\begin{array}{rlrlrlrlrl} A_{m\alpha^{2}}={}&A_m, \\ B_{m\alpha^{2}}={}&4A_m&+&3B_m, \\ C_{m\alpha^{2}}={}&3A_m&+&9B_m&+&6C_m, \\ D_{m\alpha^{2}}={}&&&6B_m&+&16C_m&+&10D_m, \\ E_{m\alpha^{2}}={}&&&&&10C_m&+&25D_m&+&15E_m, \\ &&&\text{etc.}&&\text{etc.} \end{array}\]

\NFolio{MB4}{604}Indeed, from the first class for \(m\), that is, from \(m\) itself, we get \(4=4A_m\) arrangements of the second class for \(m\alpha^{2}\), namely
\[m\cdot \alpha^{2}, \quad \alpha^{2}\cdot m, \quad m\alpha\cdot \alpha, \quad \alpha\cdot m\alpha\]
and \(3=3A_m\) arrangements of the third class for \(m\alpha^{2}\), namely
\[m\cdot \alpha\cdot \alpha, \quad \alpha\cdot m\cdot \alpha, \quad \alpha\cdot \alpha\cdot m\]
but none of the higher classes for \(m\alpha^{2}\), since they require a power of \(\alpha\) beyond the second.

Further, if \(f\cdot g\) is one of the \(B_m\) arrangements, it gives three of the \(B_{m\alpha^{2}}\) arrangements
\[f\alpha^{2}\cdot g, \quad f\cdot g\alpha^{2}, \quad f\alpha\cdot g\alpha\]
\(9\) of the \(C_{m\alpha^{2}}\) arrangements
\[\begin{gathered} \alpha^{2}\cdot f\cdot g, \quad \alpha\cdot f\alpha\cdot g, \quad \alpha\cdot f\cdot g\alpha, \\ f\cdot \alpha^{2}\cdot g, \quad f\alpha\cdot \alpha\cdot g, \quad f\cdot \alpha\cdot g\alpha, \\ f\cdot g\cdot \alpha^{2}, \quad f\alpha\cdot g\cdot \alpha, \quad f\cdot g\alpha\cdot \alpha; \end{gathered}\]
\(6\) of the \(D_{m\alpha^{2}}\) arrangements
\[\begin{gathered} \alpha\cdot \alpha\cdot f\cdot g, \quad \alpha\cdot f\cdot \alpha\cdot g, \quad f\cdot \alpha\cdot \alpha\cdot g, \\ \alpha\cdot f\cdot g\cdot \alpha, \quad f\cdot \alpha\cdot g\cdot \alpha, \quad f\cdot g\cdot \alpha\cdot \alpha; \end{gathered}\]
and none of the higher classes for \(m\alpha^{2}\).

In a similar way we can also verify the coefficients of \(C_m\), \(D_m\), \(\ldots\) in the equations above.

The number of these equations is always equal to the number of arrangements of the highest class for the product \(m\alpha^{p}\), hence to the total number of prime factors of this product, and so it \(=p+q\) if \(m\) can be resolved into \(q\) prime factors. The \(q\)th class is the highest that can be formed for the product \(m\) and thus the highest to occur on the right side of the equations. For example, if \(p=2\) as before and \(m\) has three prime factors, the previous equations reduce to the following five
\[\begin{array}{rlrlrl} A_{m\alpha^{2}}={}&A_m, \\ B_{m\alpha^{2}}={}&4A_m&+&3B_m, \\ C_{m\alpha^{2}}={}&3A_m&+&9B_m&+&6C_m, \\ D_{m\alpha^{2}}={}&&&6B_m&+&16C_m, \\ E_{m\alpha^{2}}={}&&&&&10C_m. \end{array}\]

If we add them with alternating signs, the coefficients of \(A_m\), \(B_m\), \(C_m\) are each zero, in agreement with the general proof above.

\NFolio{MB4}{605}This cancellation of the coefficients of \(A_m\), \(\ldots\) gives us an opportunity to state a new theorem. To begin with just the coefficients \(3\), \(9\), \(6\) of \(B_m\), we got these numbers as the numbers of arrangements in the \(2\)nd, \(3\)rd, and \(4\)th classes for the product \(fg\alpha^{2}\), but in such a way that the entries \(f\), \(g\) never occurred together in one factor and their order, \(g\) after \(f\), always stayed the same. If in the same way we consider the coefficients of \(C_m\), \(D_m\), etc., take the power of \(\alpha\) in general \(=p\), and, since it makes no difference here to the number of arrangements, take the numbers \(f\), \(g\), \(\ldots\) all equal, each \(=\beta\) and their number \(=q\), then we can state the theorem that follows from these considerations as follows.

\emph{Form all arrangements for the product \(\alpha^{p}\beta^{q}\) in such a way that \(\beta\) occurs in no factor of any of these arrangements to a power higher than the first, and order the arrangements by class, so that the \(q\)th class is the lowest and the \((p+q)\)th the highest. Then the number of arrangements in the even classes equals the number in the odd classes.}

\SecKey{14-s9}§ 9. Countless other summable series can be derived from the remarkable series found in \Go{en-14-s2}{§ 2}, (\(C\)),
\[\EqKey{en-eq-2208-1}x=\frac{x}{1-x}-\frac{x^{2}}{1-x^{2}}-\frac{x^{3}}{1-x^{3}}-\frac{x^{5}}{1-x^{5}}+\frac{x^{6}}{1-x^{6}}-\ldots \tag{1}\]
and I will give here only those that seemed to me of interest for their simplicity.

Dividing by \(x\) gives the series
\[\EqKey{en-eq-2209-1S}1=\frac{1}{1-x}-\frac{x}{1-x^{2}}-\frac{x^{2}}{1-x^{3}}-\frac{x^{4}}{1-x^{5}}+\ldots. \tag{1*}\]
Taking \(x\) negative in it gives
\[1=\frac{1}{1+x}+\frac{x}{1-x^{2}}-\frac{x^{2}}{1+x^{3}}-\frac{x^{4}}{1+x^{5}}+\ldots\]
and if we add this equation term by term to the previous one, then divide by \(2\) and finally write \(y\) for \(x^{2}\), we have
\[\EqKey{en-eq-2209-2}1=\frac{1}{1-y}-\frac{y}{1-y^{3}}-\frac{y^{2}}{1-y^{5}}-\frac{y^{3}}{1-y^{7}}-\frac{y^{5}}{1-y^{11}}-\frac{y^{6}}{1-y^{13}}+\ldots \tag{2}\]

Each term of this series has the form \(\pm\frac{y^{\frac{1}{2}(m-1)}}{1-y^{m}}\), where \(m\) is any odd number that is either a prime or a product of \NFolio{MB4}{606}several distinct primes. The sign is determined as before by whether the number of factors of \(m\) is even or odd.

If we substitute \(-y\) for \(y\), \Go{en-eq-2209-2}{(2)} becomes
\[\EqKey{en-eq-2211-3}1=\frac{1}{1+y}+\frac{y}{1+y^{3}}-\frac{y^{2}}{1+y^{5}}+\frac{y^{3}}{1+y^{7}}+\frac{y^{5}}{1+y^{11}}-\frac{y^{6}}{1+y^{13}}-\ldots \tag{3}\]
where the terms have the same or the opposite signs as the corresponding terms in \Go{en-eq-2209-2}{(2)}, according as \(m\) is of the form \(4p+1\) or \(4p-1\).

Add \Go{en-eq-2209-2}{(2)} and \Go{en-eq-2211-3}{(3)}, divide by \(2\) and substitute \(z\) for \(y^{2}\). This gives
\[\EqKey{en-eq-2212-4}1=\frac{1}{1-z}-\frac{z^{2}}{1-z^{3}}-\frac{z}{1-z^{5}}-\frac{z^{5}}{1-z^{7}}-\frac{z^{8}}{1-z^{11}}-\frac{z^{3}}{1-z^{13}}+\ldots. \tag{4}\]
The denominators and signs here are the same as in \Go{en-eq-2209-2}{(2)}, but the exponents in the numerators \(=\frac{1}{4}(m-1)\) or \(=\frac{1}{4}(3m-1)\) according as \(m\), the exponent in the denominator, is of the form \(4p+1\) or \(4p-1\).

By the same procedure that gave \Go{en-eq-2209-2}{(2)} from \Go{en-eq-2209-1S}{(1*)} and \Go{en-eq-2212-4}{(4)} from \Go{en-eq-2209-2}{(2)}, we can now derive a new series from \Go{en-eq-2212-4}{(4)}, yet another from that one, and so on without end.

Let us now write \(x^{2}\) for \(x\) in the series \Go{en-eq-2208-1}{(1)} from which we started, so
\[x^{2}=\frac{x^{2}}{1-x^{2}}-\frac{x^{4}}{1-x^{4}}-\frac{x^{6}}{1-x^{6}}-\frac{x^{10}}{1-x^{10}}+\frac{x^{12}}{1-x^{12}}-\ldots \tag{a}\]
and add the result to \Go{en-eq-2208-1}{(1)}. We find
\[\begin{gathered} x+x^{2}= \\ =\frac{x}{1-x}-\frac{x^{3}}{1-x^{3}}-\frac{x^{4}}{1-x^{4}}-\frac{x^{5}}{1-x^{5}}-\frac{x^{7}}{1-x^{7}}-\frac{x^{11}}{1-x^{11}}+\frac{x^{12}}{1-x^{12}}-\ldots, \end{gathered} \tag{5}\]
a series that follows at once from \Go{en-eq-2208-1}{(1)} if we double all the even exponents occurring in \Go{en-eq-2208-1}{(1)}.

Subtracting (\emph{a}) from \Go{en-eq-2208-1}{(1)} term by term gives
\[x-x^{2}=\frac{x}{1-x^{2}}-\frac{x^{2}}{1-x^{4}}-\frac{x^{3}}{1-x^{6}}-\frac{x^{5}}{1-x^{10}}+\frac{x^{6}}{1-x^{12}}-\ldots \tag{6}\]
and subtracting twice (\emph{a}) from \Go{en-eq-2208-1}{(1)} gives
\[x-2x^{2}=\frac{x}{1+x}-\frac{x^{2}}{1+x^{2}}-\frac{x^{3}}{1+x^{3}}-\frac{x^{5}}{1+x^{5}}+\frac{x^{6}}{1+x^{6}}-\ldots \tag{7}\]

The way these two series differ from \Go{en-eq-2208-1}{(1)} is plain to see and needs no discussion.

\SecKey{14-s10}\NFolio{MB4}{607}§ 10. We can make yet another kind of transformation by setting
\[x=r(\cos\varphi+i\sin\varphi), \quad \text{where } i=\sqrt{-1}\]
in \Go{en-eq-2208-1}{(1)}. This gives
\[x^{m}=r^{m}(\cos m\varphi+i\sin m\varphi), \quad \frac{x^{m}}{1-x^{m}}=\frac{r^{m}(\cos m\varphi+i\sin m\varphi)-r^{2m}}{1-2r^{m}\cos m\varphi+r^{2m}}\]
and substituting these functions of \(r\) and \(\varphi\) for \(x\) in \Go{en-eq-2208-1}{(1)}, then separating the real part from the imaginary, gives the following two equations
\[r\cos\varphi=\frac{r\cos\varphi-r^{2}}{1-2r\cos\varphi+r^{2}}-\frac{r^{2}\cos 2\varphi-r^{4}}{1-2r^{2}\cos 2\varphi+r^{4}}-\text{etc.} \tag{8}\]
\[r\sin\varphi=\frac{r\sin\varphi}{1-2r\cos\varphi+r^{2}}-\frac{r^{2}\sin 2\varphi}{1-2r^{2}\cos 2\varphi+r^{4}}-\text{etc.} \tag{9}\]

A new and rich source of summable series opens up if we use the more general equations (\(A\)) and (\(A\)*) of \Go{en-14-s2}{§ 2}. If we set
\[a_1, a_2, a_3, \ldots=1\]
then
\[b_1=1, \quad b_2=-1, \quad b_3=-1, \quad b_4=0, \quad b_5=-1, \quad b_6=1, \quad \text{etc.}\]
and so in general we have, whenever
\[\begin{aligned} &fx=Fx+2^{n}F(x^{2})+3^{n}F(x^{3})+4^{n}F(x^{4})+\ldots \\ &\text{holds,} \\ &Fx=fx-2^{n}f(x^{2})-3^{n}f(x^{3})-5^{n}f(x^{5})+6^{n}f(x^{6})-\ldots \end{aligned} \tag{I}\]

If we set\Fn{On this cf. \Sp{Riemann} in the 1859 volume of the \emph{Berliner Monatsberichte}, p. 679, and \Sp{Thoman} in the \emph{Comptes rendus} of the Paris Academy, with a report by \Sp{Cauchy}, vol. 30, p. 162. Editor's note.}
\[F(x)=x, \quad \text{and } n=-1\]
in this equation, then
\[f(x)=x+\frac{1}{2}x^{2}+\frac{1}{3}x^{3}+\ldots=-\log(1-x)\]
and therefore
\[\EqKey{en-eq-2219-10}x=-\log(1-x)+\frac{1}{2}\log(1-x^{2})+\frac{1}{3}\log(1-x^{3})+\frac{1}{5}\log(1-x^{5})-\ldots. \tag{10}\]
Further, if we set
\[Fx=x-x^{2} \text{ and } n=-1\]
\NFolio{MB4}{608}then
\[\begin{aligned} fx&=x-x^{2}+\frac{1}{2}(x^{2}-x^{4})+\frac{1}{3}(x^{3}-x^{6})+\ldots \\ &=x-\frac{1}{2}x^{2}+\frac{1}{3}x^{3}-\ldots=\log(1+x), \end{aligned}\]
and consequently
\[\EqKey{en-eq-2219-11}x-x^{2}=\log(1+x)-\frac{1}{2}\log(1+x^{2})-\frac{1}{3}\log(1+x^{3})-\ldots. \tag{11}\]
Just as in \Go{en-eq-2219-10}{(10)}, we also have
\[y=-\log(1-y)+\frac{1}{2}\log(1-y^{2})+\frac{1}{3}\log(1-y^{3})+\ldots\]
and adding this equation to \Go{en-eq-2219-10}{(10)} gives
\[x+y=-\log(1-x)(1-y)+\frac{1}{2}\log(1-x^{2})(1-y^{2})+\ldots\]

Substitute
\[x=r(\cos\varphi+i\sin\varphi), \quad y=r(\cos\varphi-i\sin\varphi)\]
into this equation, and we get
\[\EqKey{en-eq-2220-12}2r\cos\varphi=-\log(1-2r\cos\varphi+r^{2})+\frac{1}{2}\log(1-2r^{2}\cos 2\varphi+r^{4})+\ldots \tag{12}\]

If \(e\) denotes the base of natural logarithms, it also follows from \Go{en-eq-2219-10}{(10)}, \Go{en-eq-2219-11}{(11)}, and \Go{en-eq-2220-12}{(12)} that
\[\EqKey{en-eq-2221-13}e^{x}=(1-x)^{-1}(1-x^{2})^{\frac{1}{2}}(1-x^{3})^{\frac{1}{3}}(1-x^{5})^{\frac{1}{5}}(1-x^{6})^{-\frac{1}{6}}\ldots \tag{13}\]
\[e^{x-x^{2}}=(1+x)(1+x^{2})^{-\frac{1}{2}}(1+x^{3})^{-\frac{1}{3}}(1+x^{5})^{-\frac{1}{5}}\ldots \tag{14}\]
\[\EqKey{en-eq-2221-15}e^{2r\cos\varphi}=(1-2r\cos\varphi+r^{2})^{-1}(1-2r^{2}\cos 2\varphi+r^{4})^{\frac{1}{2}}\ldots \tag{15}\]

\SecKey{14-s11}§ 11. Now substitute \(x^{2}\) for \(y\) in \Go{en-eq-2209-2}{(2)} and multiply the equation by \(x\). This gives
\[x=\frac{x}{1-x^{2}}-\frac{x^{3}}{1-x^{6}}-\frac{x^{5}}{1-x^{10}}-\frac{x^{7}}{1-x^{14}}-\ldots\]

But we have
\[\frac{x}{1-x^{2}}=x+x^{3}+x^{5}+x^{7}+\ldots.\]
Thus if
\[a_1=1, \quad a_2=0, \quad a_3=1, \quad a_4=0, \quad a_5=1, \quad a_6=0, \quad \text{etc.}\]
then
\[b_1=1, \quad b_2=0, \quad b_3=-1, \quad b_4=0, \quad b_5=-1, \quad b_6=0, \quad \text{etc.}\]
and hence each of the two equations \NFolio{MB4}{609}\[\begin{aligned} fx&=Fx+3^{n}F(x^{3})+5^{n}F(x^{5})+7^{n}F(x^{7})+\ldots \\ Fx&=fx-3^{n}f(x^{3})-5^{n}f(x^{5})-7^{n}f(x^{7})-11^{n}f(x^{11})-\ldots \end{aligned} \tag{II}\]
follows from the other. In the same way, the two corresponding equations below follow from \Go{en-eq-2211-3}{(3)}.
\[\begin{aligned} fx&=Fx-3^{n}F(x^{3})+5^{n}F(x^{5})-7^{n}F(x^{7})+\ldots \\ Fx&=fx+3^{n}f(x^{3})-5^{n}f(x^{5})+7^{n}f(x^{7})+11^{n}f(x^{11})-\ldots \end{aligned} \tag{III}\]

If we take
\[Fx=x \text{ and } n=-1\]
in these equations, then
\[fx=x-\frac{1}{3}x^{3}+\frac{1}{5}x^{5}-\ldots=\operatorname{arc}\operatorname{tang}x\]
and consequently
\[\EqKey{en-eq-2224-16}\begin{gathered} x=\operatorname{arc}\operatorname{tang}(x)+\frac{1}{3}\operatorname{arc}\operatorname{tang}(x^{3})-\frac{1}{5}\operatorname{arc}\operatorname{tang}(x^{5})+\frac{1}{7}\operatorname{arc}\operatorname{tang}(x^{7}) \\ +\frac{1}{11}\operatorname{arc}\operatorname{tang}(x^{11})-\ldots \end{gathered}. \tag{16}\]
The numbers \(3\), \(5\), \(7\), \(11\), \(\ldots\) here are all the odd numbers that are themselves prime or are products of distinct primes. Any term whose number is a product of an odd number of primes and is of the form \(4p-1\), or is a product of an even number of primes and is of the form \(4p+1\), has a positive sign. The remaining terms have a negative sign.

Consider what happens when numbers, some of the form \(4p+1\) and some of the form \(4p-1\), are multiplied together. The product is of the first or the second form according as the number of factors of the second form is even or odd. Consequently both a product of the form \(4p-1\) that has an odd number of factors and a product of the form \(4p+1\) whose number of factors is even must have an even number of factors of the form \(4p+1\). Thus we can readily see that the coefficients of series \Go{en-eq-2224-16}{(16)} are just the individual products that arise when we multiply out
\[\left(1+\frac{1}{3}\right)\left(1-\frac{1}{5}\right)\left(1+\frac{1}{7}\right)\left(1+\frac{1}{11}\right)\left(1-\frac{1}{13}\right)\left(1-\frac{1}{17}\right)\ldots\]
where the denominators of the fractions are all the odd primes and the fractions have positive or negative signs according as the denominator is of the form \(4p-1\) or \(4p+1\).

The series \Go{en-eq-2219-10}{(10)}, \Go{en-eq-2219-11}{(11)}, \Go{en-eq-2220-12}{(12)}, and \Go{en-eq-2224-16}{(16)} that we have now found can also be derived very simply from the preceding series by integration, \NFolio{MB4}{610}for example \Go{en-eq-2219-10}{(10)} from \Go{en-eq-2208-1}{(1)}, by first dividing \Go{en-eq-2208-1}{(1)} by \(x\) and multiplying it by \(dx\). It seemed better to me, though, to use a principle based on the very inversion method presented here in place of integration.

\SecKey{14-s12}§ 12. Let us end this paper with some numerical applications of the series we have developed. Writing \(\frac{1}{v}\) for \(x\) gives series \Go{en-eq-2208-1}{(1)} the slightly simpler form
\[\frac{1}{v}=\frac{1}{v-1}-\frac{1}{v^{2}-1}-\frac{1}{v^{3}-1}-\frac{1}{v^{5}-1}+\frac{1}{v^{6}-1}-\ldots.\]
If we set \(v=10\) here, we get
\[\frac{1}{10}=\frac{1}{9}-\frac{1}{99}-\frac{1}{999}-\frac{1}{99999}+\frac{1}{999999}-\ldots \tag{17}\]
hence
\[\frac{9}{10}=1-\frac{1}{11}-\frac{1}{111}-\ldots, \quad 1-\frac{9}{10}=\frac{1}{11}+\frac{1}{111}+\ldots\]
that is,
\[\frac{1}{10}=\frac{1}{11}+\frac{1}{111}+\frac{1}{11111}-\frac{1}{111111}+\ldots \tag{18}\]

This solves the \Sp{twofold problem} of \emph{expressing the fraction \(\frac{1}{10}\) as a sum of fractions whose numerators \(=1\) and whose denominators are written using only the digit \(9\) in one case and only the digit \(1\) in the other.} The law governing both series follows immediately from \Go{en-eq-2208-1}{(1)}. It is also easy to check by calculation that neither problem can be solved in any other way.

Now in the series we found for \(\frac{1}{v}\) set
\[v=1+w\]
with \(w\) denoting an infinitely small quantity. Keeping only the first power of \(w\) in the expansion gives
\[\frac{1}{1+w}=\frac{1}{w}-\frac{1}{2w}-\frac{1}{3w}-\frac{1}{5w}+\frac{1}{6w}-\ldots\]
and multiplying by \(w\) therefore gives
\[0=1-\frac{1}{2}-\frac{1}{3}-\frac{1}{5}+\frac{1}{6}-\frac{1}{7}+\frac{1}{10}-\frac{1}{11}-\ldots \tag{19}\]

From what we already know about the signs \NFolio{MB4}{611}and the denominators of this series, we see without difficulty that the series can also be expressed as a product of the factors
\[1-\frac{1}{2}, \quad 1-\frac{1}{3}, \quad 1-\frac{1}{5}, \quad 1-\frac{1}{7}, \quad \text{etc.}\]
where \(2\), \(3\), \(5\), \(7\), \(\ldots\) are the sequence of all primes. This gives
\[0=\frac{1}{2}\cdot\frac{2}{3}\cdot\frac{4}{5}\cdot\frac{6}{7}\cdot\frac{10}{11}\cdot\frac{12}{13}\cdot\frac{16}{17}\cdots \tag{20}\]

\emph{A product of all the fractions whose denominators are all the primes and whose numerators are \(1\) less than their denominators therefore has zero as its limit.} This result\Fn{[from which, incidentally, it follows that there must be infinitely many primes.]} is also found in \Sp{Euler's} \emph{Introductio}, vol. I, in the chapter \emph{de seriebus ex evolutione factorum ortis}\Qm{41}\Qt{41}{``On Series Arising from the Expansion of Factors''}, § 277, Example I.

\SecKey{14-s13}§ 13. Likewise, if in \Go{en-eq-2221-13}{(13)} we set
\[x=1-w\]
and leave out the higher powers of \(w\), we get
\[e^{1-w}=w^{-1}(2w)^{\frac{1}{2}}(3w)^{\frac{1}{3}}\ldots=w^{-1+\frac{1}{2}+\frac{1}{3}+\cdots}\cdot 2^{\frac{1}{2}}\cdot 3^{\frac{1}{3}}\ldots\]

Now the product on the right side of this equation must equal the term with the lowest power of \(w\) in the expansion of \(e^{1-w}\). Since
\[e^{1-w}=e\cdot e^{-w}=e(1-w+\ldots)\]
the product in question must be \(=e\) itself and thus independent of \(w\). But that is possible only if
\[-1+\frac{1}{2}+\frac{1}{3}+\ldots=0\]
as we already found above, and consequently
\[e=2^{\frac{1}{2}}\cdot 3^{\frac{1}{3}}\cdot 5^{\frac{1}{5}}\cdot 6^{-\frac{1}{6}}\cdot 7^{\frac{1}{7}}\cdot 10^{-\frac{1}{10}}\cdot 11^{\frac{1}{11}}\ldots\]

\emph{For each number that is a prime or a product of several distinct primes, take the root whose order is the number of units in the number. Multiply together the roots taken from all the numbers that are products of an even number of primes, and likewise multiply together the roots taken from all the numbers that are themselves prime or are products of an odd number of primes. Dividing the latter product by the former then gives the base of natural logarithms.}

\NFolio{MB4}{612}To get some idea how closely one can approximate \(e\) by this method, I went as far as \(51^{-\frac{1}{51}}\) in the sequence of factors and found \(e=2\cdot 7258\). The true value is \(e=2\cdot 7183\), so the product of the factors omitted from \(53^{\frac{1}{53}}\) onward
\[=\frac{2\cdot 7183}{2\cdot 7258}=\frac{1}{1\cdot 0028}.\]

That curious expression for \(e\), together with another, still more remarkable formula, can also be derived from \Go{en-eq-2221-15}{(15)}. Setting \(r=1\) and \(\varphi=2\psi\) in it gives
\[\begin{aligned} e^{2\cos 2\psi}&=(2-2\cos 2\psi)^{-1}(2-2\cos 4\psi)^{\frac{1}{2}}\ldots \\ &=4^{-1+\frac{1}{2}+\cdots}(\sin\psi^{2})^{-1}(\sin 2\psi^{2})^{\frac{1}{2}}\ldots, \end{aligned}\]
and since \(-1+\frac{1}{2}+\ldots=0\), taking the square root on both sides gives
\[e^{\cos 2\psi}=\sin\psi^{-1}\sin 2\psi^{\frac{1}{2}}\sin 3\psi^{\frac{1}{3}}\sin 5\psi^{\frac{1}{5}}\sin 6\psi^{-\frac{1}{6}}\ldots \tag{22}\]

If we now take \(\psi\) infinitely small here and thus set
\[\cos 2\psi=1 \text{ and } \sin\psi=\psi, \quad \sin 2\psi=2\psi, \quad \text{etc.}\]
we get, since
\[\psi^{-1+\frac{1}{2}+\frac{1}{3}+\cdots}=1,\]
the same expression for \(e\) as before.

It also follows from this equation, on taking logarithms of both sides, that
\[\cos 2\psi=-\log\sin\psi+\frac{1}{2}\log\sin 2\psi+\frac{1}{3}\log\sin 3\psi+\frac{1}{5}\log\sin 5\psi-\ldots \tag{23}\]

Finally, set \(x=1\) in \Go{en-eq-2224-16}{(16)}. This gives
\[\operatorname{arc}\operatorname{tang}x=\operatorname{arc}\operatorname{tang}(x^{3})=\text{ etc. }=\frac{1}{4}\pi\]
with \(\pi\) taken in its familiar meaning, and hence
\[\frac{4}{\pi}=1+\frac{1}{3}-\frac{1}{5}+\frac{1}{7}+\frac{1}{11}-\frac{1}{13}-\frac{1}{15}-\frac{1}{17}+\text{etc.} \tag{24}\]
a formula that, in view of the remarks on \Go{en-eq-2224-16}{(16)} above, is identical to the one \Sp{Euler} gives in § 285 of the chapter of the \emph{Introductio} cited earlier
\[\frac{\pi}{4}=\frac{3}{4}\cdot\frac{5}{4}\cdot\frac{7}{8}\cdot\frac{11}{12}\cdot\frac{13}{12}\cdot\frac{17}{16}\cdot\frac{19}{20}\cdot\frac{23}{24}\cdots \tag{25}\]

\selectlanguage{english}\frenchspacing
\UnitStart{15}{No. 15}{15. Geometric Properties of a Table of Factors (1841)}
\Source{\emph{Crelle’s Journal}~22 (1841). \emph{Gesammelte Werke}~IV (1887), pp.~613--624}
\PaperTitle{\NFolio{MB4}{613}Geometric Properties of a Table of Factors.}
\Center{[Crelle's Journal für die reine und angewandte Mathematik, vol. XXII, pp. 276--284. 1841.]}
\NFolio{MB4}{615}Divide the plane of the paper into square cells by horizontal and vertical lines. In the top horizontal row of cells write the numbers \(0\), \(1\), \(2\), \(3\), \(\ldots\) in their natural order from left to right. We will call this row the \Sp{principal row}. In every cell of the horizontal row beneath it write \(1\). In each cell of the next row that lies under a number in the principal row divisible by \(2\) write \(2\). Likewise, in all the cells of the following row that lie under the numbers in the principal row divisible by \(3\) write the number \(3\), and so on. (See \Go{en-fig-MB4_616.1}{Fig. 1}.)

In this way we get a \Sp{table of factors}, since the only numbers that come to stand vertically below each number in the principal row are its factors, including the number itself and unity.

An arrangement of the factors of this kind, admittedly not the most suitable in practice but perhaps the most natural in theory, also has several remarkable geometric properties. The purpose of this paper is to develop them.

To begin with, whenever we say below that a line passes through a certain number or a number lies on a certain line, the number means only the center of the cell in which it stands. Further, to distinguish equal numbers in the same horizontal row by their places, we add to each number in the text, as its index, the number in the principal row under which it is found. For example, the threes in the \(3\)rd row below the principal row are denoted by \(3_0\), \(3_3\), \(3_6\), \(3_9\), and so on, and in general \NFolio{MB4}{616}the number \(a\) in the \(a\)th row by
\[a_0, a_a, a_{2a}, a_{3a}, \ldots a_{ma}, \ldots\]
since they stand under the numbers
\[0, a, 2a, 3a, \ldots ma, \ldots\]
in the principal row. This also shows that the index of a number always has the number itself as a factor, and that a number and its index can be taken as the ordinate and abscissa of the center of the number's cell. We take the horizontal midline of the principal row as the axis of abscissas, the center of the cell containing zero as the origin of a rectangular coordinate system, and the side of one of the square cells as the unit of length.

\Figs{\OneFig{MB4_616.1}{1}}
The fundamental property of the table of factors, from which all the others can be derived, is \emph{that the straight line through two numbers \(a_{ma}\) and \(b_{nb}\) on different horizontal lines and the straight line through the numbers that are equally many places farther along those rows,} \NFolio{MB4}{617}\emph{\(a_{(m+r)a}\) and \(b_{(n+r)b}\), meet the axis of abscissas at the same point.}

Indeed, the numbers \(a_{ma}\) and \(a_{(m+r)a}\) have equal ordinates, both equal to \(a\), and the difference of their abscissas \(=ra\). That is, each is at a distance \(=a\) from the axis of abscissas, and their distance from each other \(=ra\). Likewise, each of the numbers \(b_{nb}\) and \(b_{(n+r)b}\) is at a distance \(b\) from the axis of abscissas, and their distance from each other \(=rb\). Thus the distances \(ra\) and \(rb\) within the pairs are in the same ratio as their distances \(a\) and \(b\) from the axis of abscissas. The rest follows at once.

An immediate consequence is that if three or more distinct numbers lie on a straight line, then moving from each of them by the same count of numbers in the same direction along its horizontal row again brings us to numbers on a straight line, and the two straight lines intersect on the axis of abscissas. For example, since the numbers \(1_0\), \(2_0\), \(3_0\), \(4_0\), \(\ldots\) lie on a vertical line below zero, the numbers
\[1_1, \quad 2_2, \quad 3_3, \quad 4_4, \ldots\]
and likewise
\[\begin{gathered} 1_2, \quad 2_4, \quad 3_6, \quad 4_8, \ldots \\ 1_3, \quad 2_6, \quad 3_9, \quad 4_{12}, \ldots \\ \text{etc.} \end{gathered}\]
must lie on straight lines that all meet at zero. This shows how to group all the numbers in the table into sequences, each containing the numbers \(1\), \(2\), \(3\), \(\ldots\) in their natural order and diverging from zero. These sequences also show themselves at the first glance at the table.

The numbers under a number in the principal row, say \(8\), are \(1_8\), \(2_8\), \(4_8\), \(8_8\), or \(1_{8.1}\), \(2_{4.2}\), \(4_{2.4}\), \(8_{1.8}\), the factors of that number \(8\). Thus the numbers
\[1_{(8+r)1}, \quad 2_{(4+r)2}, \quad 4_{(2+r)4}, \quad 8_{(1+r)8}\]
and no others must also be on a straight line with \(8\). For example, as we set \(r\) equal successively to \(-2\), \(-1\), \(1\), \(2\), \(\ldots\), these are the numbers
\[\begin{aligned} &1_6, \quad 2_4, \quad 4_0; & &1_7, \quad 2_6, \quad 4_4, \quad 8_0; \\ &1_9, \quad 2_{10}, \quad 4_{12}, \quad 8_{16}; & &1_{10}, \quad 2_{12}, \quad 4_{16}, \quad 8_{24}; \quad \text{etc.} \end{aligned}\]

Thus a straight line drawn through a number (\(8\)) in the principal row and one of its factors, whether that factor stands vertically below it or \NFolio{MB4}{618}off to the side (\(2_{12}\)), also meets the other factors (\(1_{10}\), \(4_{16}\), \(8_{24}\)) and no other numbers. Or, to say in part the same thing,

\emph{A straight line drawn through any number \(a_{ma}\) in the table and through a number in the principal row that is a multiple of \(a\), such as \(a\cdot b\), meets the multiplier \(b_{nb}\).}

The coefficient \(n\) in the index \(nb\) of \(b\) is evidently a number depending on \(a\), \(b\), and \(m\). To determine how it depends on them, consider that \(a_{ba}\) and \(b_{ab}\) also lie on a straight line with the number \(ab\) in the principal row, in this case on a vertical line, since their indices equal the number \(ab\) in the principal row itself. There must therefore be as many \(a\) in the horizontal row of the \(a\) between \(a_{ba}\) and \(a_{ma}\) as there are \(b\) in the row of the \(b\) between \(b_{ab}\) and \(b_{nb}\). That is,
\[m-b=n-a \text{ must hold,}\quad \text{giving } n=m+a-b.\]
The straight line through the number \(a_{ma}\) and its multiple \(ab\) in the principal row therefore meets the multiplier \(b_{(m+a-b)b}\).

The straight lines joining the number \(a_{ma}\) to the numbers \(1a\), \(2a\), \(3a\), \(\ldots\) \(aa\), \(\ldots\) in the principal row therefore meet, respectively, the numbers
\[1_{m+a-1}, \quad 2_{(m+a-2)2}, \quad 3_{(m+a-3)3}, \ldots a_{ma}, \quad \text{etc.} \tag{A}\]

We can call the numbers \(1\), \(2\), \(3\), \(4\), \(\ldots\), whose places in the table have thus been determined, \Sp{the numbers corresponding to \(a_{ma}\)}. They correspond to it by the rule that a straight line joining one of the former numbers to the latter meets the principal row at the product of the two. Note also that the number \(a\) corresponding to \(a_{ma}\) coincides with it in place too.

If the number \(b_{nb}\) is to correspond to the number \(a_{ma}\), then by the foregoing we must have
\[m+a=n+b.\]
Likewise, if \(a_{ma}\) and \(c_{pc}\) are to be corresponding numbers, we must have
\[m+a=p+c.\]
Thus if each of two numbers \(b_{nb}\) and \(c_{pc}\) corresponds to one and the same third number \(a_{ma}\), then also
\[n+b=p+c\]
and consequently they correspond to each other as well. In other words, if the two straight lines joining a number \(a\) in the table to two other numbers \(b\) and \(c\) in it meet the principal row at the products \(ab\) and \(ac\), then the straight line through \(b\) and \(c\) also meets the principal row at their product \(bc\).

\NFolio{MB4}{619}Accordingly, any two numbers of the sequence (\(A\)) are corresponding numbers, since each of them corresponds to \(a_{ma}\). The sequence therefore has the remarkable property that the straight line joining any two of its numbers always meets the principal row at their product.

Here are sequences of this kind when we take \(m+a\) equal successively to \(6\), \(7\), \(8\).
\[1_5, \quad 2_8, \quad 3_9, \quad 4_8, \quad 5_5, \quad 6_0 \tag{a}\]
\[1_6, \quad 2_{10}, \quad 3_{12}, \quad 4_{12}, \quad 5_{10}, \quad 6_6, \quad 7_0 \tag{b}\]
\[1_7, \quad 2_{12}, \quad 3_{15}, \quad 4_{16}, \quad 5_{15}, \quad 6_{12}, \quad 7_7, \quad 8_0. \tag{c}\]

This already makes it clear enough that we can group all the numbers in the table into such sequences and that no number belongs to two or more of them. For we get the numbers in (\emph{b}) from the numbers in sequence (\emph{a}), and from them the numbers in (\emph{c}), if we increase the indices of \(1\), \(2\), \(3\), \(\ldots\) by \(1\), \(2\), \(3\), \(\ldots\) respectively. That is, we replace each number by the one immediately following it in its own horizontal row.

As for the geometric form of sequence (\(A\)), it is easy to show that all its numbers can be joined by a \Sp{parabola}. Since the position of a number is determined by the number itself as ordinate (\(y\)) and its index as abscissa (\(x\)), the general expression for a number in the sequence gives
\[y=b, \quad x=(c-b)b\]
where for brevity we have put \(c\) in place of the earlier \(m+a\). Eliminating the variable \(b\) gives
\[x=cy-yy \text{ or } x-\frac{1}{4}cc=-\left(\frac{1}{2}c-y\right)^{2}\]
which is the equation of a parabola whose parameter \(=1\), equal to the side of one of the square cells of the table, whose axis is parallel to the axis of abscissas, that is, to the principal row, and runs in the opposite direction, and whose vertex has coordinates \(x=\frac{1}{4}cc\) and \(y=\frac{1}{2}c\).

\emph{We can therefore group all the numbers in the table into parabolas, each containing the numbers from \(1\) onward in their natural order. Each of these parabolas has a parameter \(=1\) and an axis parallel to the principal row, and passes through zero in the principal row. The numbers belonging to one and the same parabola are arranged in such a way that the} \NFolio{MB4}{620}\emph{straight line drawn through any two of them meets the principal row at their product, and consequently if we join a number to itself, that is, draw a tangent to the parabola at the point of that number, the tangent meets the principal row at the square of the number}\Fn{One could thus also use a parabola together with a straight line, both graduated in the way described above, as a \emph{multiplying machine}. A straightedge laid through the marks on the parabola at which the factors stand would meet the straight line at the mark of the product. \NPar We may also note here that for the same purpose we could use two straight lines in place of the parabola, one for one factor and the other for the other factor. This is based on the fact that if the three sides \(BC\), \(CA\), \(AB\) of a triangle are cut by a fourth straight line at \(F\), \(G\), \(H\) respectively, and we set
\[\frac{BF}{CF}=f, \quad \frac{CG}{AG}=g, \quad \frac{BH}{AH}=h\]
then we have \(fg=h\). Thus if at each point \(F\) of the line \(BC\) we write the number \(f\) determined by its position relative to \(B\) and \(C\), likewise at each point \(G\) of the line \(CA\) the number \(g\) and at each point \(H\) of the line \(AB\) the number \(h\), then a straightedge laid through any two numbers on the lines \(BC\) and \(CA\) will always cut the line \(AB\) at the product of those numbers.}.

The latter result also follows directly from this theorem, which is easy to prove. Draw two straight lines in the plane of a parabola, one parallel to the axis and therefore intersecting the parabola at just one point \(C\), the other meeting the parabola at two points \(A\) and \(B\) and the first line at \(D\). Then the product of the distances from \(A\) and \(B\) to the first line equals the product of the segment \(CD\) of that line and the parameter.

This theorem also shows the validity of the following one, which can be seen as the dual counterpart of the result we just found.

\emph{We can group all the numbers in the table into straight lines, each containing the numbers from \(1\) onward in their natural order. Each of these straight lines passes through zero in the principal row. The numbers belonging to one and the same straight line are arranged in such a way that a parabola drawn through any two of them, with a parameter \(=1\) and an axis parallel to the principal row, meets the principal row at their product. Consequently, if we draw a parabola of the same size and orientation relative to the principal row tangent to one of the straight rows, it meets the principal row at the square of the number at which it touches the straight row.}

\NFolio{MB4}{621}\Sp{Additions}. \emph{a}) Since the coordinates of the vertex of one of the first parabolas considered are
\[x=\frac{1}{4}cc \text{ and } y=\frac{1}{2}c\]
the vertices of all these parabolas themselves lie on a parabola whose equation is \(x=yy\). Its parameter is likewise \(=1\), its axis coincides with the axis of abscissas and has the positive direction, hence the direction opposite to those of the axes of the previous parabolas, and its vertex is the origin.

\emph{b}) For the previous parabolas \(c\) has the values \(1\), \(2\), \(3\), \(\ldots\). The vertices of those for which \(c\) is even will therefore fall on numbers in the table. These numbers in the table are
\[\EqKey{en-eq-2265-alpha}\begin{array}{rlllll} &0_0, &1_1, &2_4, &3_9, &4_{16}, \ldots \\ \text{for } c={}&0, &2, &4, &6, &8, \ldots \end{array} \tag{$\alpha$}\]

In this way we have also found a new sequence \Go{en-eq-2265-alpha}{(\(\alpha\))} of numbers that form a parabola.

\emph{c}) Just as we got the numbers of the next or previous parabola from the numbers of one of the preceding parabolas by increasing or decreasing the index of each number by the number itself, so we can derive from the sequence \Go{en-eq-2265-alpha}{(\(\alpha\))} new sequences of numbers lying on parabolas. The sequences arising from increasing the indices are
\[1_2, \quad 2_6, \quad 3_{12}, \quad 4_{20}, \ldots; \quad 1_3, \quad 2_8, \quad 3_{15}, \quad 4_{24}, \ldots; \quad \text{etc.}\]
those arising from decreasing them are
\[1_0, \quad 2_2, \quad 3_6, \quad 4_{12}, \ldots; \quad 2_0, \quad 3_3, \quad 4_8, \ldots; \quad \text{etc.}\]
and in general we have
\[\EqKey{en-eq-2267-beta}1_{c+1}, \quad 2_{(c+2)2}, \quad 3_{(c+3)3}, \ldots \tag{$\beta$}\]
where \(c\) can also be taken negative. We must simply keep the indices from becoming negative as long as we wish to stay within the bounds of the table constructed above.

As we see, these sequences also exhaust all the numbers in the table. The general equation of their parabolas is
\[x=cy+yy \text{ or } x+\frac{1}{4}cc=\left(\frac{1}{2}c+y\right)^{2}.\]

Thus all the parabolas of this new system likewise have parameters \(=1\). Their axes are parallel to the axis of abscissas and run in its positive direction. The coordinates of their vertices are
\[x=-\frac{1}{4}cc, \quad y=-\frac{1}{2}c\]
\NFolio{MB4}{622}so the vertices themselves lie on a parabola whose equation is \(yy=-x\) and thus lie beyond the bounds of our table. Finally, here too all the parabolas, when extended, pass through the origin.

\emph{d}) To get a clearer picture of how this new system of parabolas is related to the preceding one, let us imagine two parabolas \(N\) and \(P\), each with a parameter \(=1\), both with their axes on the axis of abscissas, the axis of \(N\) on the negative side and that of \(P\) on the positive, and with the origin of abscissas as their common vertex. Now move the parabola \(N\) so that its axis stays parallel to itself and its vertex moves along the parabola \(P\), and it successively takes the position of every parabola of the first system. But move the parabola \(P\) parallel to itself so that its vertex traces out the parabola \(N\), and it successively coincides with every parabola of the second system.

\emph{e}) Since the parabolas of the second system lie toward the negative side of the axis of abscissas just as those of the first system lie toward the positive side, a straight line through two numbers in the table that belong to a parabola of the second system meets the axis of abscissas on its extension to the left beyond the origin. It meets that extension again at the product of the two numbers, if the numbers of the principal row are continued past zero to the left.

\emph{f}) Besides the two systems of parabolas considered so far, the numbers in the table can be grouped in countless other ways into parabolas of smaller parameters. This is easiest to see by comparing the straight sequence
\[\EqKey{en-eq-2272-0}0_0, \quad 1_c, \quad 2_{2c}, \quad 3_{3c}, \ldots a_{ac}, \ldots \tag{0}\]
with the parabolic sequence
\[\EqKey{en-eq-2272-I}0_0, \quad 1_{c-1}, \quad 2_{2(c-2)}, \quad 3_{3(c-3)}, \ldots a_{a(c-a)}, \ldots \tag{I}\]
We recognize at once that we get from the numbers \(1\), \(2\), \(3\), \(\ldots\) of sequence \Go{en-eq-2272-0}{(0)} to the same numbers of sequence \Go{en-eq-2272-I}{(I)} by going \(1\), \(4\), \(9\), \(\ldots\) \(aa\), \(\ldots\) cells farther back in the horizontal rows of those numbers. By the same rule, we can now derive a third sequence \Go{en-eq-2272-II}{(II)} from sequence \Go{en-eq-2272-I}{(I)}, a fourth \Go{en-eq-2272-III}{(III)} from \Go{en-eq-2272-II}{(II)}, and so on. This gives the sequences
\[\EqKey{en-eq-2272-II}0_0, \quad 1_{c-2}, \quad 2_{2(c-4)}, \quad 3_{3(c-6)}, \ldots a_{a(c-2a)}, \ldots \tag{II}\]
\[\EqKey{en-eq-2272-III}0_0, \quad 1_{c-3}, \quad 2_{2(c-6)}, \quad 3_{3(c-9)}, \ldots a_{a(c-3a)}, \ldots \tag{III}\]
\NFolio{MB4}{623}and in general
\[0_0, \quad 1_{c-m}, \quad 2_{2(c-2m)}, \quad 3_{3(c-3m)}, \ldots a_{a(c-am)}, \ldots \tag{M}\]

It is also immediately clear that the first and second sequences, as well as each of the others, can represent all the numbers in the table exhaustively. We simply take for \(c\) in turn all the numbers that give positive indices.

To determine the curves that can be drawn through the numbers of sequences \Go{en-eq-2272-II}{(II)}, \Go{en-eq-2272-III}{(III)}, \(\ldots\), take the general term \(a_{a(c-am)}\) of the \(m\)th sequence and, as above, set its number \(a=y\) and its index \(a(c-am)=x\), and eliminate \(a\). This gives the equation
\[x=cy-myy \text{ or } \frac{1}{m}\left(x-\frac{1}{4}\frac{cc}{m}\right)=-\left(y-\frac{1}{2}\frac{c}{m}\right)^{2}.\]

Thus the numbers in each of the sequences that arise from (M) for the different values of \(c\) lie on a parabola whose axis, as in the first system considered above, is parallel to the axis of abscissas in the opposite direction. The parameter of each of these parabolas is the \(m\)th part of the side of a cell, and the coordinates of the vertex are
\[x=\frac{1}{4}\frac{cc}{m} \text{ and } y=\frac{1}{2}\frac{c}{m}.\]
Eliminating \(c\) gives \(yy=\frac{x}{m}\) as the equation of the curve of vertices. The vertices of all the parabolas therefore lie on a parabola of the same size as they are but of opposite orientation, with its vertex at the origin.

Finally, by the theorem on the parabola given above, the product of two numbers of sequence (M) equals the parameter times the number in the principal row where a straight line drawn through those two numbers cuts the principal row. That is, this straight line cuts the principal row at \(m\) times the product of the two numbers.

For example, the numbers in each sequence represented by \Go{en-eq-2272-II}{(II)} lie on a parabola whose parameter \(=\frac{1}{2}\). The sequence for which \(c=11\) consists of the numbers
\[0_0, \quad 1_9, \quad 2_{14}, \quad 3_{15}, \quad 4_{12}, \quad 5_5\]
so, for example, the straight line through \(2_{14}\) and \(3_{15}\) meets the principal row at twice the product of \(2\) and \(3\), that is, at \(12\).

\NFolio{MB4}{624}\emph{g}) Just as we have now derived the following sequences \Go{en-eq-2272-II}{(II)}, \(\ldots\) (M), \(\ldots\) from sequences \Go{en-eq-2272-0}{(0)} and \Go{en-eq-2272-I}{(I)}, we can also proceed in the opposite direction to new sequences \Go{en-eq-2278-IS}{(I*)}, (II*), \(\ldots\) (M*), \(\ldots\), each of which arises from its predecessor, hence \Go{en-eq-2278-IS}{(I*)} from \Go{en-eq-2272-0}{(0)}, (II*) from \Go{en-eq-2278-IS}{(I*)}, and so on, in the same way as \Go{en-eq-2272-0}{(0)} arises from \Go{en-eq-2272-I}{(I)}. The sequences \Go{en-eq-2278-IS}{(I*)} and (M*) will thus be
\[\EqKey{en-eq-2278-IS}0_0, \quad 1_{c+1}, \quad 2_{2(c+2)}, \ldots a_{a(c+a)}, \ldots \tag{I*}\]
\[0_0, \quad 1_{c+m}, \quad 2_{2(c+2m)}, \ldots a_{a(c+am)}, \ldots \tag{M*}\]
Thus sequence \Go{en-eq-2278-IS}{(I*)} is the same as \Go{en-eq-2267-beta}{(\(\beta\))} above, so the system of sequences we get from \Go{en-eq-2278-IS}{(I*)} for the different values of \(c\) is the one we called the second system above. As for the remaining sequences, it is enough to observe that (M*) is related to (M) in the same way as \Go{en-eq-2278-IS}{(I*)} is to \Go{en-eq-2272-I}{(I)}.

\selectlanguage{english}\frenchspacing
\UnitStart{16}{No. 16}{16. On the Phoronomic Interpretation of Taylor’s Theorem (1846)}
\Source{\emph{Leipziger Sitzungsberichte}~1 (1847); \emph{Crelle’s Journal}~36 (1848). \emph{Gesammelte Werke}~IV (1887), pp.~625--630}
\PaperTitle{\NFolio{MB4}{625}On the Phoronomic Interpretation of Taylor's Theorem.}
\Center{[Berichte über die Verhandlungen der K. Sächs. Gesellschaft der Wissenschaften zu Leipzig, vol. I, pp. 79--82, meeting of November 7, 1846, also reprinted in Crelle's Journal für Mathematik, vol. 36, pp. 91--94.]}
\NFolio{MB4}{627}Let \(Ft\) denote an arbitrary function of the variable \(t\), and let \(t_1\) and \(t_2\) be two fixed values of \(t\). Then, according to \Sp{Taylor},
\[\begin{gathered} Ft_2-Ft_1=F(t_1+t_2-t_1)-F(t_1) \\ =(t_2-t_1)F't_1+\frac{1}{2}(t_2-t_1)^{2}F''t_1+\frac{1}{2\cdot 3}(t_2-t_1)^{3}F'''t_1+\ldots, \end{gathered}\]
where \(F't_1\), \(F''t_1\), \(F'''t_1\), and so on denote the values of \(\frac{dFt}{dt}\), \(\frac{d^{2}Ft}{dt^{2}}\), \(\frac{d^{3}Ft}{dt^{3}}\), and so on for \(t=t_1\).

Now let \(t\) be the time reckoned from a certain epoch, so that \(Ft\) is some quantity changing in the course of time. Then \(Ft_2-Ft_1\) is the change in \(Ft\) during the time elapsing from \(t=t_1\) to \(t=t_2\). But \(F't_1\), or the change in \(Ft\) during the element \(dt\) following \(t_1\) divided by \(dt\), is just the rate at which \(Ft\) changes at the end of time \(t_1\). Likewise \(F''t_1\), or the value \(\frac{dF't}{dt}\) for \(t=t_1\), is the rate at which \(F't\) changes at the same time, \(F'''t_1\) the rate of change of \(F''t\) at the same time, and so on.

We will accordingly call the functions \(F't\), \(F''t\), \(F'''t\), and so on derived from \(Ft\) the first, second, third, and so on rates of change of \(Ft\), so that the \((m+1)\)th rate of change of \(Ft\) is the rate at which the \(m\)th rate of change changes.

The clearest example is a point \(P\) moving in a straight line according to a certain law. Let the law be that at the end of time \(t\) the distance of the point \(P\) from the point we take as the start of the line, call it \(A\), is \(Ft\). Let \(P_1\), \(P_2\) be the positions of \(P\) at the end of \(t_1\) and of \(t_2\). Then \NFolio{MB4}{628}\[Ft_2-Ft_1=AP_2-AP_1=P_1P_2\]
and so, if we denote the endpoints of the lengths of time \(t_1\) and \(t_2\) by \(T_1\) and \(T_2\) and use \(v_1'\), \(v_1''\), \(v_1'''\), and so on for the first, second, third, and so on rates of change of \(AP\) at time \(T_1\), we get
\[P_1P_2=T_1T_2\cdot v_1'+\frac{1}{2}T_1T_2^{2}\cdot v_1''+\frac{1}{2\cdot 3}T_1T_2^{3}\cdot v_1'''+\ldots\]
where we need only note that since the first rate at which \(AP\) changes is plainly the same as the velocity of \(P\) itself, the successive rates of change of \(AP\) likewise coincide with the corresponding velocities of \(P\).

It is easy to see that this formula for the length of the path traveled during \(T_1T_2\) still holds when the point moves along a curve, if its velocities are determined solely from the lengths of the paths it travels in the individual elements of time, without regard to their direction, which then changes continually. But when the motion is along a curve the formula can be interpreted in another way, by accounting for the change in direction of the path as well as its change in length.

Let the point \(P\) move along a curve, let \(P_1\) and \(P_2\) be the positions of \(P\) at times \(T_1\) and \(T_2\), and let \(A\) be a fixed point taken anywhere. The straight segment \(AP\) is then a line that changes both its length and its direction over time, at least in general. The change in \(AP\) during \(T_1T_2\) that takes \(AP_1\) into \(AP_2\) is the straight segment \(P_1P_2\), since adding it geometrically to \(AP_1\), that is, taking account of its direction as well as its length, gives the segment \(AP_2\). To find the rate at which \(AP\) changes at time \(T_1\), take the interval \(T_1T_2\) to be infinitely small and let \(m\) times this interval equal the unit of time, so that \(m\) denotes an infinitely large number. The segment \(P_1P_2\) is then also infinitely small. Placing copies of it end to end \(m\) times in the same direction gives the rate of change we seek. This rate is therefore represented by a segment of direction \(P_1P_2\) and length equal to \(m\cdot P_1P_2\), and so it is the very velocity that \(P\) itself has at time \(T_1\).

Thus for a straight segment \(AP\) whose length and direction change continuously, if the starting point \(A\) stays fixed, \NFolio{MB4}{629}its rate of change is equal in magnitude and direction to the velocity of its endpoint \(P\).

The second, third, and so on rates of change of \(AP\) are therefore also the same as the corresponding velocities of \(P\). To find these higher velocities, first let a point \(Q\) move relative to a fixed point \(B\) in such a way that the straight segment \(BQ\) is always equal in magnitude and direction to the velocity of \(P\). Then by the same theorem the velocity of \(Q\) will be equal in magnitude and direction to the rate at which \(BQ\), that is, the velocity of \(P\), changes, and thus equal to the second velocity of \(P\). Likewise, if we give a third point \(R\) such a motion relative to a fixed point \(C\) that the segment \(CR\) is always equal in magnitude and direction to the velocity of \(Q\), the velocity of \(R\) will equal the second velocity of \(Q\), and so the third velocity of \(P\), and so on. We may add only that the second velocity of \(P\) is, in direction as well as magnitude, the same as the so-called accelerating force that produces the motion of \(P\).

It can now easily be shown that \Sp{Taylor'}s series, in the form given above for the motion in a straight line of a point \(P\),
\[P_1P_2=T_1T_2\cdot v_1'+\frac{1}{2}T_1T_2^{2}\cdot v_1''+\frac{1}{2\cdot 3}T_1T_2^{3}\cdot v_1'''+\ldots\]
holds also for motion along a curve if we determine \(v_1'\), \(v_1''\), \(v_1'''\), \(\ldots\), that is, the first and subsequent velocities of \(P\) at time \(T_1\), in the way just shown and thus represent them as straight segments of definite length and direction. Express the interval \(T_1T_2\) as a pure number relative to the length of time chosen as unit. Multiply the segments \(v_1'\), \(v_1''\), \(\ldots\) respectively by the numbers \(T_1T_2\), \(\frac{1}{2}T_1T_2^{2}\), \(\ldots\), turning them into other segments in the same directions as the first, but \(T_1T_2\) times, \(\frac{1}{2}T_1T_2^{2}\) times, and so on their respective lengths. Then add these new segments geometrically, placing them end to end parallel to their directions, the start of each at the endpoint of the one immediately before it. The geometric sum, or the straight segment drawn from the starting point to the endpoint of the broken line formed by the addition, \NFolio{MB4}{630}is then equal in length and direction to \(P_1P_2\). Or, what comes to the same thing, if we begin forming the broken line at \(P_1\), its endpoint is \(P_2\).

To illustrate this theorem, whose proof I pass over here, with a very simple example, I will take the second velocity of \(P\), or the accelerating force driving \(P\), to have constant magnitude and direction. Let it be the force of gravity. Then the third and subsequent velocities of \(P\) are zero. The second velocity is directed vertically downward and has a magnitude of thirty Paris feet if one second of time is taken as the unit. We then have
\[P_1P_2=T_1T_2\cdot v_1'+\frac{1}{2}T_1T_2^{2}\cdot v_1''.\]
Here \(T_1T_2\cdot v_1'\) is the path the point \(P\) would travel if it went from \(P_1\), where it is at time \(T_1\), for the interval \(T_1T_2\) without any change in the magnitude or direction of the velocity \(v_1'\) that it has at \(T_1\). Let this path be represented by the segment \(P_1O\). The next term, equal to \(T_1T_2^{2}\cdot 15\) feet, is the distance fallen by a body during the time \(T_1T_2\) reckoned from the beginning of its fall. We will therefore get the position \(P_2\) of the point at time \(T_2\) if we place at \(O\) the vertically downward segment \(OP_2\) equal to this distance fallen. This agrees entirely with the familiar construction by which we find the position of a projectile at a given later time from its position and velocity at the beginning of the motion.

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{17}{From the papers left at his death}
\UnitStart{17}{No. 17}{17. On a Problem in Acoustics}
\Source{\emph{Gesammelte Werke}~IV (1887), pp.~631--639}
\PaperTitle{\NFolio{MB4}{631}On a Problem in Acoustics.}
\Center{From the posthumous papers of A. F. Möbius, 1855, with an excerpt from the correspondence between Möbius and Grassmann.}
\NFolio{MB4}{633}\Sp{Problem}. \emph{Construct a system of notes in which, for every note, there are other notes whose frequencies are to that of the given note as \(\frac{1}{5}\), \(\frac{1}{3}\), \(\frac{1}{2}\), \(2\), \(3\), \(5\) to \(1\), either exactly or so nearly that the difference from the exact ratio does not readily strike the ear, although the intervals between any two successive notes in the system must still be quite readily perceptible.}

Since \(1:2\) and \(1:\frac{1}{2}\) are the simplest of the ratios we have assumed, small departures from them are likely to be more perceptible than in any other ratio. We will therefore also stipulate that the ratios \(1:2\) and \(1:\frac{1}{2}\) must always be perfectly pure.

\Sp{Solution}. 1) For the moment, leave the ratios \(1:2\) and \(1:\frac{1}{2}\) aside. Then, for a certain note that we take as the fundamental note and set \(=1\), there must also be the notes
\[\frac{1}{5}, \frac{1}{3}, 3, 5.\]
The first of these four notes, \(\frac{1}{5}\), requires in turn that the four notes
\[\frac{1}{5}\cdot\frac{1}{5}=\frac{1}{25}, \quad \frac{1}{5}\cdot\frac{1}{3}=\frac{1}{15}, \quad \frac{1}{5}\cdot 3=\frac{3}{5}, \quad \frac{1}{5}\cdot 5=1\]
occur in the series. In the same way, the note
\[\begin{array}{ccccclllll} \frac{1}{3}&\text{leads to}&\text{the}&\text{four}&\text{notes:}&\frac{1}{15},&\frac{1}{9},&1,&\frac{5}{3}; \\[7pt] 3&\text{-}&\text{-}&\text{-}&\text{-}&\frac{3}{5},&1,&9,&15; \\[7pt] 5&\text{-}&\text{-}&\text{-}&\text{-}&1,&\frac{5}{3},&15,&25. \end{array}\]

\NFolio{MB4}{634}2) So far, then, we have the following thirteen notes
\[1, \frac{1}{5}, \frac{1}{3}, 3, 5, \frac{1}{25}, \frac{1}{15}, \frac{3}{5}, \frac{1}{9}, \frac{5}{3}, 9, 15, 25\]
which have still to be multiplied by the powers of \(2\) and \(\frac{1}{2}\), that is, taken in the various octaves. From \(1\) to \(2\) we then have the notes
\[1, \frac{8}{5}, \frac{4}{3}, \frac{3}{2}, \frac{5}{4}, \frac{32}{25}, \frac{16}{15}, \frac{6}{5}, \frac{16}{9}, \frac{5}{3}, \frac{9}{8}, \frac{15}{8}, \frac{25}{16}, 2\]
or, in order of magnitude,
\[1, \frac{16}{15}, \frac{9}{8}, \frac{6}{5}, \frac{5}{4}, \frac{32}{25}, \frac{4}{3}, \frac{3}{2}, \frac{25}{16}, \frac{8}{5}, \frac{5}{3}, \frac{16}{9}, \frac{15}{8}, 2.\]

3) The ratio of each of these notes, starting with the second, to the one immediately before it is
\[\begin{array}{l|l|l} \frac{16}{15}:1=\frac{16}{15}=1+\frac{1}{15}&\frac{32}{25}:\frac{5}{4}=\frac{128}{125}=1+\frac{1}{42}&\frac{8}{5}:\frac{25}{16}=\frac{128}{125}=1+\frac{1}{42} \\[7pt] \frac{9}{8}:\frac{16}{15}=\frac{135}{128}=1+\frac{1}{18}&\frac{4}{3}:\frac{32}{25}=\frac{100}{96}=1+\frac{1}{24}&\frac{5}{3}:\frac{8}{5}=\frac{25}{24}=1+\frac{1}{24} \\[7pt] \frac{6}{5}:\frac{9}{8}=\frac{48}{45}=1+\frac{1}{15}&\frac{3}{2}:\frac{4}{3}=\frac{9}{8}=1+\frac{1}{8}&\frac{16}{9}:\frac{5}{3}=\frac{48}{45}=1+\frac{1}{15} \\[7pt] \frac{5}{4}:\frac{6}{5}=\frac{25}{24}=1+\frac{1}{24}&\frac{25}{16}:\frac{3}{2}=\frac{50}{48}=1+\frac{1}{24}&\frac{15}{8}:\frac{16}{9}=\frac{135}{128}=1+\frac{1}{18} \\[7pt] &&2:\frac{15}{8}=\frac{16}{15}=1+\frac{1}{15} \end{array}\]
Of these ratios, the two in the first horizontal row
\[\frac{32}{25}:\frac{5}{4} \text{ and } \frac{8}{5}:\frac{25}{16}\]
depart from the ratio \(1:1\) far less than any of the others and only slightly in themselves. Thus we can treat the notes \(\frac{32}{25}\) and \(\frac{5}{4}\) as the same, and likewise \(\frac{8}{5}\) and \(\frac{25}{16}\), and omit one note from each pair. Leaving out the more complicated \(\frac{32}{25}\) and \(\frac{25}{16}\) therefore leaves us with the following series of notes between \(1\) and \(2\).
\[\EqKey{en-eq-2295-A}1, \frac{16}{15}, \frac{9}{8}, \frac{6}{5}, \frac{5}{4}, \frac{4}{3}, \frac{3}{2}, \frac{8}{5}, \frac{5}{3}, \frac{16}{9}, \frac{15}{8}, 2. \tag{A}\]

4) For brevity, call a note \(a\) of the system \Sp{complete} if the system also contains the notes \(\frac{1}{5}a\), \(\frac{1}{3}a\), \(3a\), \(5a\) (with their octaves, as well as the octaves of \(a\) itself), or at least the notes \NFolio{MB4}{635}\(\frac{1}{5}ax\), \(\frac{1}{3}ay\), \(3az\), \(5at\), where \(x\), \(y\), \(z\), \(t\) are fractions that differ very little from unity, by just \(\frac{1}{42}\), as the fraction \(\frac{128}{125}\) above does, or by even less. Our problem thus requires \Sp{every note in the system to be complete}.

By the construction of the series of notes \Go{en-eq-2295-A}{(A)}, the five notes \(\frac{1}{5}\), \(\frac{1}{3}\), \(1\), \(3\), \(5\) are complete, or, transposed into the octave from \(1\) to \(2\) and taken in order there, the five notes
\[1, \frac{5}{4}, \frac{4}{3}, \frac{3}{2}, \frac{8}{5}\]
that is, in addition to \(1\), the four middle notes of series \Go{en-eq-2295-A}{(A)}.

The notes \(\frac{6}{5}\) and \(\frac{5}{3}\), or those in \Go{en-eq-2295-A}{(A)} that enclose the four middle notes, are also complete. For \(\frac{6}{5}\) is made complete by \(\frac{1}{5}\cdot\frac{6}{5}\), \(\frac{1}{3}\cdot\frac{6}{5}\), \(3\cdot\frac{6}{5}\), \(5\cdot\frac{6}{5}\), or, in the octave from \(1\) to \(2\), by
\[\frac{48}{25}=\frac{\mathbf{15}}{\mathbf{8}}\cdot\frac{128}{125}, \quad \frac{\mathbf{8}}{\mathbf{5}}, \quad \frac{9}{5}=\frac{\mathbf{16}}{\mathbf{9}}\cdot\frac{81}{80}, \quad \frac{\mathbf{3}}{\mathbf{2}}.\FnM{en46}\]\par\nobreak \FnT{en46}{Here and below, notes that occur in \Go{en-eq-2295-A}{(A)} are printed in bold.}

Second, \(\frac{5}{3}\) is made complete by \(\frac{1}{5}\cdot\frac{5}{3}\), \(\frac{1}{3}\cdot\frac{5}{3}\), \(3\cdot\frac{5}{3}\), \(5\cdot\frac{5}{3}\), and thus in the octave from \(1\) to \(2\) by
\[\frac{\mathbf{4}}{\mathbf{3}}, \quad \frac{10}{9}=\frac{\mathbf{9}}{\mathbf{8}}\cdot\frac{80}{81}, \quad \frac{\mathbf{5}}{\mathbf{4}}, \quad \frac{25}{24}=\frac{\mathbf{16}}{\mathbf{15}}\cdot\frac{125}{128}.\]

5) There are therefore four notes of series \Go{en-eq-2295-A}{(A)} still to examine, two at the beginning and two at the end of the series,
\[\frac{16}{15}, \frac{9}{8} \text{ and } \frac{16}{9}, \frac{15}{8}.\]
\[\begin{array}{cccccrl} \text{The}&\text{note}&\frac{16}{15}&\text{is made}&\text{complete}&\text{by}&\frac{16}{75}, \frac{16}{45}, \frac{16}{5}, \frac{16}{3}, \\[7pt] &&&&&\text{that is, by}&\frac{128}{75}=\frac{\mathbf{5}}{\mathbf{3}}\cdot\frac{128}{125}, \frac{64}{45}, \frac{\mathbf{8}}{\mathbf{5}}, \frac{\mathbf{4}}{\mathbf{3}}. \\[7pt] \text{-}&\text{-}&\frac{9}{8}&\text{-}&\text{-}&\text{by}&\frac{9}{40}, \frac{3}{8}, \frac{27}{8}, \frac{45}{8}, \\[7pt] &&&&&\text{that is, by}&\frac{9}{5}=\frac{\mathbf{16}}{\mathbf{9}}\cdot\frac{81}{80}, \frac{\mathbf{3}}{\mathbf{2}}, \frac{27}{16}=\frac{\mathbf{5}}{\mathbf{3}}\cdot\frac{81}{80}, \frac{45}{32}. \end{array}\]
\NFolio{MB4}{636}\[\begin{array}{cccccrl} \text{The}&\text{note}&\frac{16}{9}&\text{is made}&\text{complete}&\text{by}&\frac{16}{45}, \frac{16}{27}, \frac{16}{3}, \frac{80}{9}, \\[7pt] &&&&&\text{that is, by}&\frac{64}{45}, \frac{32}{27}=\frac{\mathbf{6}}{\mathbf{5}}\cdot\frac{80}{81}, \frac{\mathbf{4}}{\mathbf{3}}, \frac{10}{9}=\frac{\mathbf{9}}{\mathbf{8}}\cdot\frac{80}{81}. \\[7pt] \text{-}&\text{-}&\frac{15}{8}&\text{-}&\text{-}&\text{by}&\frac{3}{8}, \frac{5}{8}, \frac{45}{8}, \frac{75}{8}, \\[7pt] &&&&&\text{that is, by}&\frac{\mathbf{3}}{\mathbf{2}}, \frac{\mathbf{5}}{\mathbf{4}}, \frac{45}{32}, \frac{75}{64}=\frac{\mathbf{6}}{\mathbf{5}}\cdot\frac{125}{128}. \end{array}\]

6) Of the four notes that make each of the four notes \(\frac{16}{15}\), \(\frac{9}{8}\), \(\frac{16}{9}\), and \(\frac{15}{8}\) complete, \Sp{three} are therefore always already present in \Go{en-eq-2295-A}{(A)}, some exactly, some very nearly. The \Sp{fourth} is in turn \(\frac{64}{45}\) or \(\frac{45}{32}\), but we can take a single note for both, since \(\frac{64}{45}:\frac{45}{32}=\frac{2048}{2025}=1+\frac{1}{88}\). Let this note be \(\frac{45}{32}\). It falls between \(\frac{4}{3}\) and \(\frac{3}{2}\) in \Go{en-eq-2295-A}{(A)}, so in the middle of the series, but it does not come near enough to either to be taken as the same note. For
\[\frac{3}{2}:\frac{45}{32}=\frac{16}{15}=1+\frac{1}{15} \text{ and } \frac{45}{32}:\frac{4}{3}=\frac{135}{128}=1+\frac{1}{18}.\]

We are therefore obliged to include \(\frac{45}{32}\) as a new note in \Go{en-eq-2295-A}{(A)}. The four notes that make it complete, however, are the four examined in 5), already present in \Go{en-eq-2295-A}{(A)}, \(\frac{16}{15}\), \(\frac{9}{8}\), \(\frac{16}{9}\), \(\frac{15}{8}\). For we had
\[\frac{1}{3}\cdot\frac{\mathbf{16}}{\mathbf{15}}=\frac{16}{45}=\frac{1}{4}\cdot\frac{64}{45}, \quad 5\cdot\frac{\mathbf{9}}{\mathbf{8}}=\frac{45}{8}=4\cdot\frac{45}{32}, \quad \frac{1}{5}\cdot\frac{\mathbf{16}}{\mathbf{9}}=\frac{1}{4}\cdot\frac{64}{45}, \quad 3\cdot\frac{\mathbf{15}}{\mathbf{8}}=4\cdot\frac{45}{32}\]
and so conversely
\[3\cdot\frac{64}{45}=4\cdot\frac{\mathbf{16}}{\mathbf{15}}, \quad \frac{1}{5}\cdot\frac{45}{32}=\frac{1}{4}\cdot\frac{\mathbf{9}}{\mathbf{8}}, \quad 5\cdot\frac{64}{45}=4\cdot\frac{\mathbf{16}}{\mathbf{9}}, \quad \frac{1}{3}\cdot\frac{45}{32}=\frac{1}{4}\cdot\frac{\mathbf{15}}{\mathbf{8}}\]
hence, etc.

7) With the note \(\frac{45}{32}\) and its octaves, the system of notes is therefore closed and the problem is solved. The notes between \(1\) and \(2\), counting \(1\), are the following twelve.
\[\EqKey{en-eq-2303-B}1, \frac{16}{15}, \frac{9}{8}, \frac{6}{5}, \frac{5}{4}, \frac{4}{3}, \frac{45}{32}, \frac{3}{2}, \frac{8}{5}, \frac{5}{3}, \frac{16}{9}, \frac{15}{8}. \tag{B}\]
All the other notes arise from these by repeated multiplication \NFolio{MB4}{637}and division by \(2\). If we imagine the series continued in both directions in this way, each note is, either exactly or very nearly,
\[\begin{array}{ccccrl} \text{to}&\text{the}&\text{note}&\text{that comes}&12^{\text{th}}&\text{after it as } 1:2 \text{ (exactly in this case)} \\ \text{-}&\text{-}&\text{-}&\text{-}&7^{\text{th}}&\text{after it as } 2:3 \\ \text{-}&\text{-}&\text{-}&\text{-}&4^{\text{th}}&\text{after it as } 4:5. \end{array}\]

\Sp{Addition}. After omitting the powers of \(2\), the series \Go{en-eq-2303-B}{(B)} of notes between \(1\) and \(2\) becomes
\[\frac{1}{3\cdot 5}, 3\cdot 3, \frac{3}{5}, 5, \frac{1}{3}, 3\cdot 3\cdot 5 \text{ or } \frac{1}{3\cdot 3\cdot 5}, 3, \frac{1}{5}, \frac{5}{3}, \frac{1}{3\cdot 3}, 3\cdot 5.\]
Here the product of the first and last notes \(=1\), of the second and next to last \(=1\), of the third and third from last \(=1\), and so on. Thus if we add \(2\) as the final term of \Go{en-eq-2303-B}{(B)}, the product of any two terms at the same distance inward from the two ends \(=2\). Multiplying the middle term by itself also gives \(2\). For we have approximately (see above) \(\frac{45}{32}\cdot\frac{45}{32}=\frac{45}{32}\cdot\frac{64}{45}\).

\ShortRule
The following passages from letters between \Sp{Möbius} and H. \Sp{Grassmann} concern the preceding problem in acoustics.

\Center{Möbius to Grassmann (Leipzig, February 26, 1855).}
``Reading your paper for the school program\Fn{\emph{Uebersicht der Akustik und niederen Optik.}\Qm{42} Paper for the program of the Stettin Gymnasium, 1854. In 1877, \Sp{Grassmann} (born April 15, 1809, died September 26, 1877) published a paper on acoustics in Wiedemann's Annalen, \emph{über die physikalische Natur der Sprachlaute.}\Qm{43} Editor's note.}\Qt{42}{``Survey of Acoustics and Elementary Optics''}\Qt{43}{``on the physical nature of the sounds of speech''} has reminded me of an attempt I made fifteen or more years ago to determine the notes of the chromatic scale by requiring that for each note there be both a fifth above and below it and a major third above and below it, so that if \(a\) is a note of the scale, the notes \(\frac{1}{5}a\), \(\frac{1}{3}a\), \(3a\), \(5a\) and their octaves also occur in the scale. I thus tried to construct the chromatic scale using only the primes \(2\), \(3\), \(5\). I take the liberty of sending you a copy of this attempt, which I have neither published nor yet shown to anyone with expertise in the subject. Perhaps you will be kind enough to send me a remark about it sometime.'' \(\ldots\)

\Center{Grassmann to Möbius (Stettin, May 17, 1855).}
``I read your paper on acoustics with great interest. A chromatic scale constructed using only the primes \(2\), \(3\) \NFolio{MB4}{638}and \(5\) is of no small importance, for it does indeed give only perfectly melodic intervals, that is, intervals that can occur in the course of a melody in perfect purity. Examples are the semitone \(\frac{25}{24}\) when the melody passes from the major third to the minor third or from the minor ninth to the octave, or the fifth \(\frac{40}{27}\) when the melody proceeds in the Dorian mode from \emph{d} to \emph{a}, and so on. Some of the intervals, of course, could occur more rarely, perhaps never, in a beautiful melody.

``The semitone \(\frac{135}{128}\) might still occur in melodies in which, for example, the succession \emph{f fis g} is imagined with the accompaniment of the major chords over \emph{f d g}, provided that these bass notes belong to the \emph{C} major scale, as shown. The least melodic interval that occurs in your scale is the unavoidable fifth \(\frac{1024}{675}\) between \emph{fis} and \emph{cis}, and it is impossible here to devise a melody that presents this interval in its purity. To be sure, it exceeds the pure fifth by only a tenth of a tone (by \(\frac{2048}{2025}\)), so it meets the usual requirements of approximate purity.

\Figs{\OneFig{MB4_638.unnumbered}{}}
``You were surely right to exclude the prime \(7\), since it gives no melodic intervals other than \(\frac{8}{7}\), \(\frac{7}{6}\), \(\frac{15}{14}\) and perhaps \(\frac{7}{5}\).

``As to how to carry out your idea, there are two notes about which one might have doubts. For if we set \emph{fis} \(=\frac{64}{45}\) in place of \(\frac{45}{32}\), the intervals would remain just as pure. The fifth \(\frac{1024}{675}\) would lie between \emph{h} and \emph{fis} instead of between \emph{fis} and \emph{cis}, and likewise the thirds from \emph{d} to \emph{fis} and from \emph{fis} to \emph{ais} would exchange places. But we would gain greater symmetry, since the chromatic progression within the first fourth from \emph{c} to \emph{f} would be exactly the same as within the next fourth from \emph{f} to \emph{b}, whereas in both scales the progression in the fourth downward from \emph{c} to \emph{g} is exactly the same as the one upward from \emph{c} to \emph{f}. This becomes especially clear if we denote the three semitones \(\frac{16}{15}\), \(\frac{135}{128}\), \(\frac{25}{24}\) by \(\alpha\), \(\beta\), \(\gamma\), respectively, and write the semitones of the chromatic scale side by side. We get
\[\begin{array}{ccccccccccccccc} |&\alpha\ \beta&|&\alpha\ \gamma&|&\alpha&|&\alpha\ \beta&|&\alpha\ \gamma&|&\alpha\ \beta&|&\alpha&| \\ c&&d&&e&&f&&g&&a&&h&&c \end{array}.\]
In your scale only the semitones between \emph{f} and \emph{g} are exchanged.

\NFolio{MB4}{639}``Further, we could take \emph{fis} as in your scale but set \emph{b} \(=\frac{9}{5}\) instead of \(\frac{16}{9}\). One more third, namely the one from \emph{b} to \emph{d}, would then become pure, while the fifths would remain just as pure. The symmetry mentioned above would of course be lost, but a new kind of symmetry would appear, especially in the progression of fifths. In the circle of fifths below the fifths would have the magnitudes shown
\[\begin{array}{ccccccccccccccccccccccccc} f&&c&&g&&d&&a&&e&&h&&\text{\emph{fis}}&&\text{\emph{cis}}&&\text{\emph{gis}}&&\text{\emph{dis}}&&b&&f \\ &\frac{3}{2}&&\frac{3}{2}&&\frac{3}{2}&&\frac{40}{27}&&\frac{3}{2}&&\frac{3}{2}&&\frac{3}{2}&&\frac{1024}{675}&&\frac{3}{2}&&\frac{3}{2}&&\frac{3}{2}&&\frac{40}{27}& \end{array},\]
so that three pure fifths always follow one another and the three impure fifths interrupt these successions.

``In this chromatic scale, of course, there is then a fourth semitone \(\frac{27}{25}\), between \emph{a} and \emph{b}, which exceeds \(\frac{16}{15}\) by a comma \(\left(\frac{81}{80}\right)\). It may be difficult to decide which of these three scales to prefer. I would be most inclined toward the last, because it contains the most consonant intervals and can be expressed by the smallest numbers.'' \(\ldots\)\Fn{The rest of the interesting letter by \Sp{Grassmann} concerns investigations into the physical nature of speech sounds and related matters.}.

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{18}{Papers}
\UnitStart{18}{No. 18}{18. The True and Apparent Paths of Halley’s Comet at Its Return in 1835 (1834)}
\Source{Leipzig, 1834. \emph{Gesammelte Werke}~IV (1887), pp.~641--642}
\PaperTitle{\NFolio{MB4}{641}The True and Apparent Paths of Halley's Comet at Its Return in 1835}
\Center{Illustrated and Explained for the General Reader}
\Center{by}
\Center{August Ferdinand Möbius}
\Center{Professor of Astronomy in Leipzig.}
\Center{With a Copperplate.}
\Center{Leipzig, 1834.}
\Center{Published by Georg Joachim Göschen.}
\NFolio{MB4}{642}\Head{\HeadMark{18-h2324}{Summary of Contents}Summary of Contents.}
Introduction, pp. 3--5.

Explanation of the first figure, pp. 5--17.

Explanation of the second figure, pp. 18--24.

Explanation of the third figure, with ephemeris, pp. 25--35.

\selectlanguage{english}\frenchspacing
\UnitStart{19}{No. 19}{19. The Principal Propositions of Astronomy for Use in His Lectures to an Educated Audience (1860)}
\Source{Leipzig: Göschen, fourth edition, 1860. \emph{Gesammelte Werke}~IV (1887), pp.~643--644}
\PaperTitle{\NFolio{MB4}{643}The Principal Propositions of Astronomy for Use in His Lectures to an Educated Audience}
\Center{Compiled}
\Center{by}
\Center{August Ferdinand Möbius.}
\Center{Fourth Edition, Revised and Enlarged.}
\Center{Leipzig}
\Center{Published by Georg Joachim Göschen}
\Center{1860.}
\NFolio{MB4}{644}\Head{\HeadMark{19-h2336}{Summary of Contents}Summary of Contents.}
On the Earth, pp. 3--7.

On the Sun, pp. 7--10.

On the Moon, pp. 11--14.

On the planets, pp. 14--23.

On comets, pp. 24--28.

On the fixed stars, pp. 28--33.

The first edition of this popular work appeared in 1836, the second in 1844, the third in 1853, the fourth in 1860, the fifth in 1868, and the sixth after \Sp{Möbius}'s death, published by G. J. \Sp{Göschen} in Stuttgart in 1874.

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{20}{From the papers left at his death}
\UnitStart{20}{No. 20}{20. Reserve fund of a life insurance company}
\Source{\emph{Gesammelte Werke}~IV (1887), pp.~647--658}
\PaperTitle{\NFolio{MB4}{645}Supplement.}
\NFolio{MB4}{647}\Head{\HeadMark{20-h2344}{I. On Calculating the Reserve Fund of a Life Insurance Society}I. On Calculating the Reserve Fund of a Life Insurance Society.}
\NFolio{MB4}{649}\Head{\HeadMark{20-h2345}{Preliminary Note}Preliminary Note.}
Not long after the \Sp{Leipzig Life Insurance Society} was founded in 1830, its board called on Möbius for help, asking him for rules and tables based on mathematical principles for calculating the reserve fund. He supplied them in 1831 in the form of six problems and four tables. In preparing them he used \Sp{Babbage}'s mortality table and the main ideas underlying L. A. \Sp{Scheibner}'s paper ``\emph{Ueber das Rechnungswesen bei Lebensversicherungs-Gesellschaften}''\Qm{44}\Qt{44}{``On Accounting in Life Insurance Companies''}. Later, in 1835, he revised and corrected those tables in view of a particular provision in the society's statutes, and in 1838 he also communicated the derivation of the formulas by which the tables submitted in 1831 had been calculated. We publish below this theory of the reserve fund, which Möbius himself believed he had developed with greater precision and clarity than L. A. Scheibner. In other writings on life insurance institutions he had found little or nothing useful for his purpose. The manuscript is also among his papers and agrees in all essential respects with the original paper on file at the Leipzig Life Insurance Society. Through Professor Dr. \Sp{Heym} of Leipzig, a student of Möbius and former amanuensis at the observatory, a copy was made of the original. Mr. \Sp{Kummer}, Commercial Councilor and the present director of the Leipzig Life Insurance Society, \NFolio{MB4}{650}gave this copy to Möbius's estate. I extend my warmest thanks to both gentlemen for their assistance.

At the special request of Mr. Kummer, Commercial Councilor, I add that for quite some time now the Leipzig Life Insurance Society has no longer used the tables drawn up by Möbius in making its calculations.

\Right{Dr. Curt Reinhardt.}
\NFolio{MB4}{651}Let \(A_m\) denote the number of people out of a certain number born at the same time who are still alive after \(m\) years, according to the mortality table we intend to use. After \(h\) years let all of them have died, and hence \(A_h=0\). In Babbage's table this highest age is \(h=99\).

Now let \(A_m\) people, each \(m\) years old, have joined a life insurance institution at the same time. Let each have insured their life for a capital sum \(=C\) and accordingly be liable for an annual (net) premium \(=p\). At the beginning of each new year the surviving members pay these premiums to the institution, which lends them out each year at a fixed rate of interest and at the same time pays the sum \(C\) on the death of each member. A fund thus builds up for the institution, the \Sp{reserve fund}, which keeps growing at first, then declines again, and must finally be reduced to zero, by the principle of mutuality, when all the members have died. We are to determine the probable amount of this reserve fund after \(n\) years have passed since the members joined.

To solve this problem, let us try to find from the amount \(R\) of the reserve fund \(n\) years after entry, when every surviving member is \(m+n\) years old, its amount \(R_1\) for the next year of life, the \((m+n+1)\)th, and from this its amount \(R_2\) for the \((m+n+2)\)th year of life, and so on up to the \(h\)th year. But we already know that the fund is zero at the end of the \(h\)th year. Thus if we set the reserve fund calculated from \(R\) for the \(h\)th year \(=0\), we get an equation whose solution gives the required value of \(R\).

To begin by finding the reserve fund \(R_1\) at the end of the \((m+n+1)\)th year from the reserve fund \(R\) at the end of the \((m+n)\)th year of life, \NFolio{MB4}{652}consider first that of the initial \(A_m\) members, \(A_{m+n}\) are still alive at the end of the \((m+n)\)th year. Each of them pays the premium \(p\) at the beginning of the next year, the \((m+n+1)\)th, and this increases the reserve fund \(R\) to \(R+A_{m+n}\cdot p\).

This enlarged reserve fund is increased further at the end of the latter year by the interest it has earned over the year. Let \(z\) be the interest factor, so that a capital sum \(C\) lent for one year at this rate becomes \(zC\). (At 3 percent interest, we would therefore have \(z=1\cdot 03\).) This makes the reserve fund \(=zR+zA_{m+n}\cdot p\), from which we must still deduct the capital payments for the members who died in the \((m+n+1)\)th year. Now of the \(A_{m+n}\) members alive at the beginning of the year, \(A_{m+n+1}\) are still alive at the end, so \(A_{m+n}-A_{m+n+1}\) have died. Since a sum \(=C\) must be paid out of the reserve fund for each of them, we finally get
\[R_1=zR+zA_{m+n}\cdot p-(A_{m+n}-A_{m+n+1})C.\]
Exactly the same reasoning gives for the following year of life, the \((m+n+2)\)th,
\[R_2=zR_1+zA_{m+n+1}\cdot p-(A_{m+n+1}-A_{m+n+2})\cdot C\]
and likewise in the subsequent years
\[\begin{array}{llll} R_3 & =zR_2 & +zA_{m+n+2}\cdot p & -(A_{m+n+2}-A_{m+n+3})\cdot C, \\ \hdotsfor{4} \\ R_{i-1} & =zR_{i-2} & +zA_{m+n+i-2}\cdot p & -(A_{m+n+i-2}-A_{m+n+i-1})\cdot C, \\ R_i & =zR_{i-1} & +zA_{m+n+i-1}\cdot p & -(A_{m+n+i-1}-A_{m+n+i})\cdot C. \end{array}\]

From these equations, \(i\) in number, we can immediately express \(R_i\), the reserve fund at the end of the \((m+n+i)\)th year of life, in terms of \(R\). Add all \(i\) equations after first multiplying them in order by \(z^{i-1}\), \(z^{i-2}\), \(z^{i-3}\), \(\ldots\) \(z\), \(1\). This gives
\[\begin{array}{lll} R_i=z^iR & +z^i\cdot A_{m+n}\cdot p & -z^{i-1}(A_{m+n}-A_{m+n+1})\cdot C \\ & +z^{i-1}A_{m+n+1}\cdot p & -z^{i-2}(A_{m+n+1}-A_{m+n+2})\cdot C \\ & +z^{i-2}A_{m+n+2}\cdot p & -z^{i-3}(A_{m+n+2}-A_{m+n+3})\cdot C \\ & \hdotsfor{2} \\ & +z^2\cdot A_{m+n+i-2}\cdot p & -z\cdot(A_{m+n+i-2}-A_{m+n+i-1})\cdot C \\ & +z\cdot A_{m+n+i-1}\cdot p & -(A_{m+n+i-1}-A_{m+n+i})\cdot C. \end{array}\]

Now set \(i=h-m-n\), so that \(m+n+i=h\), and we find the reserve fund for the end of the \(h\)th year of life. At this \NFolio{MB4}{653}time, however, the reserve fund \(=0\), and therefore we have the equation
\[\begin{array}{l} 0=z^{h-m-n}R+z^{h-m-n}A_{m+n}\cdot p-z^{h-m-n-1}(A_{m+n}-A_{m+n+1})C \\ \quad +z^{h-m-n-1}A_{m+n+1}\cdot p-z^{h-m-n-2}(A_{m+n+1}-A_{m+n+2})C \\ \quad +\ldots \\ \quad +z^2A_{h-2}\cdot p-z(A_{h-2}-A_{h-1})C \\ \quad +zA_{h-1}\cdot p-(A_{h-1}-A_h)C, \end{array}\tag{\(\Theta\)}\]
where \(A_h=0\) (see above).

To derive the value of \(R\) conveniently from this equation, first calculate the quantities
\[\EqKey{en-eq-2356-1}\begin{array}{ll} B_{h-1} & =A_{h-1}, \\ B_{h-2} & =A_{h-1}+zA_{h-2}, \\ B_{h-3} & =A_{h-1}+zA_{h-2}+z^2A_{h-3}, \\ \hdotsfor{2} \\ B_{m+n+1} & =A_{h-1}+zA_{h-2}+z^2A_{h-3}+\ldots+z^{h-m-n-2}A_{m+n+1}, \\ B_{m+n} & =A_{h-1}+zA_{h-2}+\ldots+z^{h-m-n-2}A_{m+n+1}+z^{h-m-n-1}A_{m+n}. \end{array}\tag{1}\]
This reduces equation \((\Theta)\) to
\[\EqKey{en-eq-2356-2}0=z^{h-m-n}\cdot R+z\cdot B_{m+n}\cdot p_m-(B_{m+n}-z\cdot B_{m+n+1})C\tag{2}\]
where \(p_m\) is written in place of the single letter \(p\) previously used for the premium, to show at the same time that the premium meant is the one payable by members who were \(m\) years old when they joined.

From \Go{en-eq-2356-2}{(2)} it follows that
\[\EqKey{en-eq-2357-3}R=\frac{(B_{m+n}-zB_{m+n+1})C-zB_{m+n}\cdot p_m}{z^{h-m-n}}.\tag{3}\]

\Sp{Further Consequences}. \emph{a}) The reserve fund \(R\) thus found applies at the end of the \((m+n)\)th year of life, that is, at the end of the \(n\)th year after the people, then \(m\) years old, joined, before the premiums for the \((m+n+1)\)th year have been paid. If we set \(n=0\), we therefore get the reserve fund at the end of the \(m\)th year of life, that is, at the time of entry itself, before the premiums for the next year are paid. Now since no premiums at all were paid earlier, \(R=0\) must hold for \(n=0\). By equation \Go{en-eq-2356-2}{(2)}, we therefore have
\[\EqKey{en-eq-2358-4}0=zB_mp_m-(B_m-zB_{m+1})C\tag{4}\]
an equation entirely free of the reserve fund, which serves to find the (net) premium each member must pay every year. For from this equation we have \NFolio{MB4}{654}\[\EqKey{en-eq-2358-5}p_m=\frac{B_m-zB_{m+1}}{zB_m}\cdot C.\tag{5}\]

\emph{b}) The premium found in this way is payable by members who are \(m\) years old when they join. If we want the premium payable by members whose age on joining is \(m+n\) years, and which by analogy should thus be written \(p_{m+n}\), we need only substitute \(m+n\) for \(m\) in \Go{en-eq-2358-4}{(4)}. This gives
\[0=zB_{m+n}p_{m+n}-(B_{m+n}-zB_{m+n+1})C.\]
With this formula we can express the required reserve fund \(R\) still a little more simply. Subtracting it from \Go{en-eq-2356-2}{(2)} gives
\[0=z^{h-m-n}R+zB_{m+n}(p_m-p_{m+n})\]
and from this
\[\EqKey{en-eq-2359-6}R=\frac{B_{m+n}(p_{m+n}-p_m)}{z^{h-m-n-1}}.\tag{6}\]

\emph{c}) The reserve fund \(R\) determined by \Go{en-eq-2357-3}{(3)} and \Go{en-eq-2359-6}{(6)} expresses how much the institution must have on hand for all \(A_{m+n}\) people still alive \(n\) years after the \(A_m\) people joined in their \(m\)th year. If we therefore set the amount that the reserve fund must contain for each one of these \(A_{m+n}\) people \(=R'\), we have
\[\EqKey{en-eq-2360-7}R'=\frac{R}{A_{m+n}}=\frac{B_{m+n}}{A_{m+n}}\cdot\frac{p_{m+n}-p_m}{z^{h-m-n-1}}.\tag{7}\]

\ShortRule
The value of \(R'\) just found can be derived in another very remarkable way. To do so, let us first ask what purchase price \(M\) a person of \(m\) years must pay an annuity institution to receive an annual annuity payment \(r\) until their death, with the first payment immediately after paying the purchase price. We also assume that this institution, like the previous one, lends the money it holds at an interest factor \(z\).

If \(A_m\) people join the institution instead of one, each of them \(m\) years old and wanting to receive an annual annuity payment \(=r\) on the stated terms, the purchase prices paid first form a fund \(=A_m\cdot M\) for the institution. Since the annuity payments are to be made for the first time immediately afterward, the fund decreases by \(A_m\cdot r\) and then \(=A_m\cdot M-A_m\cdot r\).

\NFolio{MB4}{655}This fund, which we can denote by \(F\), is lent out at interest for the next year of life, the \((m+1)\)th, and so rises to \(zF\). At the end of the \((m+1)\)th year the annuity payment \(r\) is paid from it to each of the \(A_{m+1}\) surviving members, and the fund is thus reduced to \(zF-A_{m+1}\cdot r\). Let \(F_1\) be this balance of the fund at the end of the \((m+1)\)th year, \(F_2\) its balance at the end of the \((m+2)\)th year, and so on. The preceding reasoning applies to each of the following years, so we have the equations
\[\begin{aligned} F&=A_m\cdot M-A_m\cdot r, \\ F_1&=zF-A_{m+1}\cdot r=zA_m\cdot M-zA_m\cdot r-A_{m+1}\cdot r, \\ F_2&=zF_1-A_{m+2}\cdot r=z^2A_m\cdot M-z^2A_m\cdot r-zA_{m+1}\cdot r-A_{m+2}\cdot r, \end{aligned}\]
and likewise
\[\begin{array}{c} F_3= \\ =z^3A_m\cdot M-z^3A_m\cdot r-z^2A_{m+1}\cdot r-zA_{m+2}\cdot r-A_{m+3}\cdot r, \\ \hdotsfor{1} \\ F_{h-m-1}= \\ =z^{h-m-1}A_m\cdot M-z^{h-m-1}A_m\cdot r-z^{h-m-2}A_{m+1}\cdot r-\ldots-zA_{h-2}\cdot r-A_{h-1}\cdot r \\ =z^{h-m-1}A_m\cdot M-B_m\cdot r, \end{array}\]
by formulas \Go{en-eq-2356-1}{(1)}.

Just as \(F\), \(F_1\), \(F_2\), \(F_3\) are the amounts of the fund at the end of the \(m\)th, \((m+1)\)th, \((m+2)\)th, \((m+3)\)th years of life, so \(F_{h-m-1}\) is its balance at the end of the \((h-1)\)th year. Since at the end of the \(h\)th year, the highest attainable, none of the people who joined the institution is still alive and thus no further annuity payments are made, the principle of mutuality requires \(F_{h-m-1}=0\). So we have the equation
\[0=z^{h-m-1}A_m\cdot M-B_m\cdot r\]
which gives the required purchase price
\[\EqKey{en-eq-2365-8}M=\frac{B_m}{A_m}\cdot\frac{r}{z^{h-m-1}}\tag{8}\]
or simply
\[M=\frac{B_m}{z^{h-m-1}\cdot A_m}\]
if, as in life annuity tables, we set the annual annuity payment \(=1\).

To solve the problem of the reserve fund of a life insurance institution with the help of this theory of life annuities, I reason as follows.

A person joined the life insurance institution at the end of their \(m\)th year \NFolio{MB4}{656}and has paid the required premium \(p_m\) for \(n\) years since then. From now on, when the member is \(m+n\) years old, they must still pay those premiums every year until their death, and the institution must pay the member (or rather their heirs) the sum \(C\) on their death. Both payments can also be made immediately after the close of the member's \((m+n)\)th year. The member pays the fund the present value of all the premiums \(p_m\) still due, and the fund pays the member the present value of the capital sum \(C\) to be paid eventually. If both payments have now been made, all obligations between the two parties are discharged, and consequently there will be nothing left in the reserve fund for the member in question. \emph{The share \(R'\) of the reserve fund required for the member now aged \((m+n)\) must therefore be such that, when increased by the present value of all the premiums still due, it is just enough to pay the member the present value of the capital sum due after death.}

Now the present value of all the premiums still due, each \(=p_m\), is plainly equal to the purchase price a person aged \((m+n)\) must pay an annuity institution to receive an annual annuity payment \(=p_m\), and thus by \Go{en-eq-2365-8}{(8)} it
\[=\frac{B_{m+n}}{A_{m+n}}\cdot\frac{p_m}{z^{h-m-n-1}}.\]

Further, the present value of the capital sum \(C\) to be paid on the death of the person now aged \((m+n)\) equals the present value of all the premiums the person would have to pay if they joined the institution only now, and each of those premiums \(=p_{m+n}\). The present value of the capital sum \(C\) is therefore also equal to a purchase price a person aged \((m+n)\) must pay an annuity institution to receive an annual annuity payment \(=p_{m+n}\), and that purchase price
\[=\frac{B_{m+n}}{A_{m+n}}\cdot\frac{p_{m+n}}{z^{h-m-n-1}}.\]

We thus have the equation
\[R'+\frac{B_{m+n}}{A_{m+n}}\cdot\frac{p_m}{z^{h-m-n-1}}=\frac{B_{m+n}}{A_{m+n}}\cdot\frac{p_{m+n}}{z^{h-m-n-1}}\]
and it gives the same value of \(R'\) as in \Go{en-eq-2360-7}{(7)}.
\[R'=\frac{B_{m+n}}{z^{h-m-n-1}\cdot A_{m+n}}(p_{m+n}-p_m).\]

\NFolio{MB4}{657}The required share \(R'\) of the reserve fund is therefore found by

1) subtracting the premium \(p_m\) for the age at entry from the premium \(p_{m+n}\) for the member's present age, and

2) multiplying the difference \(p_{m+n}-p_m\) by the purchase price
\[\frac{B_{m+n}}{z^{h-m-n-1}\cdot A_{m+n}}\]
that corresponds to the present age for an annuity payment \(=1\).

\ShortRule
We still have to look more closely at how to determine the reserve fund if we suppose the members are to be exempt from paying premiums from their \(85\)th year onward. Let us therefore return to equation \((\Theta)\), the first one we found for determining the reserve fund. Apart from the term \(z^{h-m-n}R\), which contains the reserve fund we are looking for, all the other terms in it fall into two groups. The terms of one group have \(p\) as a common factor and come from the premiums that the members who joined in their \(m\)th year and are now \((m+n)\) years old must pay from now until their eventual deaths. The terms of the other group have the common factor \(C\) and come from the fact that the institution must pay out a capital sum \(=C\) for every member who dies from now on. Under the present assumption that members \(85\) years old and over are to pay no more premiums, the terms of the latter group evidently stay the same. From the terms of the former group, however, we must now omit the last \(h-85\), namely
\[z^{h-85}A_{85}\cdot p+z^{h-86}A_{86}\cdot p+\ldots+z^2A_{h-2}\cdot p+zA_{h-1}\cdot p.\]
These terms come from the premiums payable after the end of the \(85\)th, \(86\)th, and later years of life, that is, at the beginning of the \(86\)th, \(87\)th, \(88\)th, and later years, up to the \(h\)th or last year, in which the sole remaining member according to the table dies. In the notation set in \Go{en-eq-2356-1}{(1)}, the sum of these terms \(=zB_{85}p_m\) (with \(p_m\) written instead of the single letter \(p\), see above). But it plainly comes to the same thing whether we strike these \(h-85\) terms from equation \((\Theta)\) or subtract their sum from \NFolio{MB4}{658}the right side of equation \Go{en-eq-2356-2}{(2)}, which is identical to \((\Theta)\). The latter gives
\[\EqKey{en-eq-2375-9}0=z^{h-m-n}R+z(B_{m+n}-B_{85})p_m-(B_{m+n}-zB_{m+n+1})C\tag{9}\]
and this formula contains everything needed to solve the present problem.

First, it is clear that here, as before, \(R=0\) must hold for \(n=0\), and consequently
\[\EqKey{en-eq-2376-10}0=z(B_m-B_{85})p_m-(B_m-zB_{m+1})C.\tag{10}\]
This gives us first the premium payable by a member \(m\) years old at entry,
\[\EqKey{en-eq-2376-11}p_m=\frac{B_m-zB_{m+1}}{z(B_m-B_{85})}\cdot C\tag{11}\]
which, as comparison with \Go{en-eq-2358-5}{(5)} shows, is a little greater here than in the previous case, when members have to pay premiums up to the highest age.

Further, writing \(m+n\) for \(m\) in \Go{en-eq-2376-10}{(10)} gives
\[0=z(B_{m+n}-B_{85})p_{m+n}-(B_{m+n}-zB_{m+n+1})C\]
and subtracting this equation from \Go{en-eq-2375-9}{(9)} gives
\[0=z^{h-m-n}R+z(B_{m+n}-B_{85})(p_m-p_{m+n})\]
hence
\[R=\frac{(B_{m+n}-B_{85})(p_{m+n}-p_m)}{z^{h-m-n-1}}\]
and consequently the share of the reserve fund for each member now \(m+n\) years old is
\[\EqKey{en-eq-2377-12}R'=\frac{(B_{m+n}-B_{85})(p_{m+n}-p_m)}{z^{h-m-n-1}A_{m+n}}.\tag{12}\]
Thus if we have used \Go{en-eq-2376-11}{(11)} to calculate the premium \(p_m\) corresponding under the present assumption to each age (\(m\) years), we can use \Go{en-eq-2377-12}{(12)} to find the share \(R'\) of the reserve fund required for each member who joined in their \(m\)th year and has been with the institution for \(n\) years.

\selectlanguage{english}\frenchspacing
\UnitStart{21}{No. 21}{21. Geometric addition and multiplication}
\Source{\emph{Gesammelte Werke}~IV (1887), pp.~659--697}
\PaperTitle{\NFolio{MB4}{659}II. On Geometric Addition and Multiplication.}
\NFolio{MB4}{661}\Head{\HeadMark{21-h2378}{Preliminary Note}Preliminary Note.}
The following paper, ``\emph{Ueber geometrische Addition und Multiplication}'', was found among the scientific papers Möbius left at his death and dates from 1862. It cannot be shown with certainty that Möbius planned to publish it, but it can be shown that as late as 1865 he revised his manuscript, making changes to the first draft in many places, some of them very far-reaching. This makes it highly probable that Möbius intended the paper for publication.

We now publish it here in accordance with the text of that manuscript. Only the last two sections are taken from the diary \(\mathrm{D}_{10}\). (For these diaries, cf. the remarks on p. 517 of vol. II.)

More will be said about how the following paper came to be written and how it relates to other scientific work by Möbius in the general account of his literary activity that closes this volume.

\Right{Dr. Curt Reinhardt.}
\NFolio{MB4}{663}\Head{\HeadMark{21-h2383}{I. On the Geometric Addition of Straight Line Segments}I. On the Geometric Addition of Straight Line Segments.}
\SecKey{21-s1}§ 1. A straight line segment is given in \Sp{length} and \Sp{position} when its two endpoints are given. It is also given in \Sp{direction} if we know which of its two endpoints is to be its initial point or which is to be its terminal point. Let a segment whose initial point is \(A\) and whose terminal point is \(B\) be denoted by \(AB\), writing the initial point first and the terminal point after it.

\SecKey{21-s2}§ 2. Let us express that two segments \(AB\) and \(CD\) are of equal length and have the same direction by writing
\[AB\equiv CD.\]

Thus if
\[AB\equiv CD\text{ and }CD\equiv EF\]
then also
\[AB\equiv EF.\]

\SecKey{21-s3}§ 3. If \(AB\) and \(CD\) are two arbitrary segments, \(O\) and \(O'\) two arbitrary points, and we make
\[\begin{aligned} OP&\equiv AB, & PQ&\equiv CD, \\ O'P'&\equiv AB, & P'Q'&\equiv CD, \end{aligned}\]
then
\[OQ\equiv O'Q'.\]

Thus wherever the point \(O\) is chosen, if we make \(OP\equiv AB\), \(PQ\equiv CD\), the length and direction of \(OQ\) depend only on the lengths and directions of the segments \(AB\) and \(CD\) and are independent of the position of \(O\).

This segment \(OQ\) is called the \Sp{geometric sum of the line segments} \(AB\) and \(CD\), or of the segments \(OP\) and \(PQ\) equal to them and in the same directions, and we express this by \NFolio{MB4}{664}\[AB+CD\equiv OQ\]
or
\[OP+PQ\equiv OQ.\]

The construction by which \(OQ\) is found from \(AB\) and \(CD\) is called the \Sp{geometric addition of the line segments} \(AB\) and \(CD\).

\SecKey{21-s4}§ 4. Just as two segments given in length and direction can be combined into a sum, so can three or more. The segment representing the sum always has the same length and direction, whatever the order in which the segments to be added are placed one after another.

If, in the broken line formed by placing the segments to be added end to end, the initial point of the first segment coincides with the terminal point of the last, then we must say that their sum is zero.

The sum of two segments is therefore \(=0\) only if they have equal lengths and opposite directions.

If the segments to be added are all parallel to one and the same straight line, their geometric addition coincides with so-called algebraic addition, provided we take any two segments as quantities with the same or opposite signs according as their directions are the same or opposite. Geometric addition can thus be considered a generalization of algebraic addition.

\ShortRule
\Head{\HeadMark{21-h2396}{II. On the Geometric Multiplication of Straight Line Segments}II. On the Geometric Multiplication of Straight Line Segments.}
\SecKey{21-s5}§ 5. If \(AB\) and \(CD\) are two straight segments given in length and direction and we make, as in \Go{en-21-s3}{§ 3},
\[OP\equiv AB\text{ and }PQ\equiv CD\]
then the area of the parallelogram of which \(OP\) and \(PQ\) are two consecutive sides is called the \Sp{geometric product} of \(OP\) by \(PQ\), or of \(AB\) by \(CD\), and is denoted by
\[\overline{OP\cdot PQ}\text{ or by }\overline{AB\cdot CD}\]
so that, including the sign,
\[\overline{AB\cdot CD}=2\cdot OPQ=OPQR\]
where \(R\) is the fourth vertex when the triangle \(OPQ\) is completed to a parallelogram. Such a product is to be \NFolio{MB4}{665}taken as positive or negative according as the order \(OPQ\) expresses the one or the other sense of a plane parallel to both segments \(AB\) and \(CD\).

\SecKey{21-s6}§ 6. \Sp{Consequences}. \emph{a}) We have
\[\overline{OP\cdot PQ}=2\cdot OPQ=OP\cdot PQ\cdot\sin OP^{\wedge}PQ\]
so, because by the preceding construction \(\overline{AB\cdot CD}=2\cdot OPQ\), we have
\[\overline{AB\cdot CD}=AB\cdot CD\cdot\sin AB^{\wedge}CD.\]
We have \(\overline{AB\cdot CD}=0\) if and only if either \(AB=0\) or \(CD=0\), or \(AB\) and \(CD\) are parts of the same straight line or of parallel lines.

\emph{b}) The product \(\overline{AB\cdot CD}\) takes a value equal in magnitude and opposite in sign to its original value if we take its two factors in reverse order or if we interchange the two endpoints of one or the other factor. Thus
\[\overline{CD\cdot AB}=-\overline{AB\cdot CD}\]
and likewise
\[\overline{BA\cdot CD}=\overline{AB\cdot DC}=-\overline{AB\cdot CD}.\]

\emph{c}) Since
\[ABC=BCA=CAB,\]
we have
\[\overline{AB\cdot BC}=\overline{BC\cdot CA}=\overline{CA\cdot AB}.\]

\emph{d}) Let \(m\), \(a\), \(b\), \(c\), \(d\), \(\ldots\) denote segments lying in a plane, of given length and direction. If we determine from them the lengths and directions of the segments \(b_1\), \(c_1\), \(d_1\), \(\ldots\) so that
\[\begin{aligned} b_1&\equiv a+b, \\ c_1&\equiv b_1+c\equiv a+b+c, \\ d_1&\equiv c_1+d\equiv a+b+c+d, \end{aligned}\]
and so on, then \(b_1\), \(c_1\), \(d_1\), \(\ldots\) likewise lie in that plane or are at least parallel to it, and we have
\[\begin{aligned} \overline{mb_1}&=\overline{ma}+\overline{mb}, \\ \overline{mc_1}&=\overline{mb_1}+\overline{mc}=\overline{ma}+\overline{mb}+\overline{mc}, \end{aligned}\]
and so on. Now
\[\overline{ma}=-\overline{am}\]
and if we further set \(m\equiv f+g\) we have \NFolio{MB4}{666}\[\overline{am}=\overline{af}+\overline{ag}=-\overline{fa}-\overline{ga}\]
consequently
\[\overline{ma}=\overline{fa}+\overline{ga}\]
and likewise
\[\begin{aligned} \overline{mb}&=\overline{fb}+\overline{gb}, \\ \overline{mc}&=\overline{fc}+\overline{gc}; \end{aligned}\]
so the equation
\[\overline{mc_1}=\overline{ma}+\overline{mb}+\overline{mc}\]
becomes
\[\overline{(f+g)(a+b+c)}=\overline{fa}+\overline{ga}+\overline{fb}+\overline{gb}+\overline{fc}+\overline{gc}\]
whatever the lengths and directions of the segments \(f\), \(g\) and \(a\), \(b\), \(c\). An analogous equation holds for any other number of these segments.

\SecKey{21-s7}§ 7. \Sp{Applications}. \emph{a}) Let \(A\), \(B\), \(C\), \(M\) be four points of a plane. Make
\[AD\equiv BC\]
and we have
\[AC\equiv AB+BC\equiv AB+AD\]
hence
\[\overline{MA\cdot AC}=\overline{MA\cdot AB}+\overline{MA\cdot AD}\]
that is (\Go{en-21-s6}{§ 6}, \emph{b}),
\[MAC=MAB+MAD\]
an equation which therefore always holds when \(ABCD\) is a parallelogram and \(M\) is an arbitrary point in its plane.

\emph{b}) If \(A\), \(B\), \(C\), \(D\) are four arbitrary points of a plane, then twice the area of the quadrilateral \(ABCD\) is
\[\begin{aligned} 2\,ABCD&=2\,ABC+2\,CDA \\ &=\overline{BC\cdot CA}+\overline{AC\cdot CD} \\ &=\overline{AC\cdot BC}+\overline{AC\cdot CD} \end{aligned}\]
by \Go{en-21-s6}{§ 6}, \emph{b}, so by \Go{en-21-s6}{§ 6}, \emph{d},
\[2\,ABCD=\overline{AC\cdot(BC+CD)}=\overline{AC\cdot BD}\]
that is,
\[2\,ABCD=AC\cdot BD\cdot\sin AC^{\wedge}BD.\]

\emph{c}) Proof of the Pythagorean theorem\Fn{According to a marginal note in the manuscript, this proof, taken from a letter to Apelt (January 5, 1846), was to be inserted here. R.}. Let \(ABC\) be a triangle with a right angle at \NFolio{MB4}{667}\(B\), and rotate it by \(90^{\circ}\) into position \(FGH\), so that
\[\begin{gathered} FG=AB,\quad GH=BC, \\ FH=AC, \end{gathered}\]
and \(FG\), \(GH\), \(FH\) are perpendicular to \(AB\), \(BC\), \(AC\) respectively, and thus \(FG\) and \(GH\) are parallel to \(BC\) and \(AB\) respectively. Then
\[\begin{aligned} AC&\equiv AB+BC, \\ FH&\equiv FG+GH, \end{aligned}\]
and consequently (\Go{en-21-s6}{§ 6}, \emph{d})
\[\begin{aligned} \overline{FH\cdot AC}&=\overline{(FG+GH)\cdot(AB+BC)} \\ &=\overline{FG\cdot AB}+\overline{GH\cdot AB}+\overline{FG\cdot BC}+\overline{GH\cdot BC}. \end{aligned}\]
But by \Go{en-21-s6}{§ 6}, \emph{a},
\[\begin{aligned} \overline{GH\cdot AB}&=0, \\ \overline{FG\cdot BC}&=0. \end{aligned}\]
Hence
\[\overline{FH\cdot AC}=\overline{FG\cdot AB}+\overline{GH\cdot BC}\]
or
\[AC^2=AB^2+BC^2.\]

\Figs{\OneFig{MB4_667.1}{1}}
\ShortRule
\Head{\HeadMark{21-h2407}{III. Geometric Addition of Plane Areas}III. Geometric Addition of Plane Areas.}
\SecKey{21-s8}§ 8. Let \(a\), \(b\), and \(m\) be three straight segments of given lengths and directions which lie in one plane or are at least parallel to one plane. Set the geometric sum \(a+b\equiv b_1\) and let \(\overline{ma}\) mean the area of a parallelogram in which two consecutive sides \(\equiv m\) and \(a\). Then by \Go{en-21-s6}{§ 6}, \emph{c},
\[\overline{ma}+\overline{mb}=\overline{mb_1}\]
from which, when the segments \(f\), \(g\), \(\ldots\) and \(a\), \(b\), \(\ldots\) all lay in one plane or were parallel to one and the same plane, the still more general formula \NFolio{MB4}{668}\[\overline{(f+g+\cdots)(a+b+\cdots)}=\overline{fa}+\overline{fb}+\cdots+\overline{ga}+\overline{gb}+\cdots\]
was derived there at once.

If, therefore, we take the formula \(\overline{ma}+\overline{mb}=\overline{mb}_1\) to hold also when \(a\), \(b\), and \(m\) have arbitrary directions, without all being parallel to one plane, then the expansion of \(\overline{(f+g+\cdots)(a+b+\cdots)}\) will also hold for any directions of the segments in it.

This addition of two or more plane areas, understood in this more general way, is entirely analogous to the geometric addition of straight line segments, and we will therefore call it the \Sp{geometric addition of plane areas}.

Indeed, if we start from an arbitrary point \(M\) and make (\Go{en-fig-MB4_668.2}{Fig. 2})
\[MN\equiv m,\quad NO\equiv a,\quad OQ\equiv b\]
then
\[b_1\equiv a+b\equiv NO+OQ\equiv NQ\]
and if we also make
\[OO_1\equiv QQ_1\equiv NM\]
we have
\[\begin{aligned} \overline{ma}&\equiv MNOO_1, \\ \overline{mb}&\equiv O_1OQQ_1, \\ \overline{mb}_1&\equiv MNQQ_1, \end{aligned}\]
and by the formula \(\overline{ma}+\overline{mb}=\overline{mb}_1\), or rather \(\equiv\overline{mb}_1\), since \(\overline{mb}_1\) now means the geometric sum instead of the algebraic sum, we have the formula
\[MNOO_1+O_1OQQ_1\equiv MNQQ_1\]
whose analogy with the formula \(NO+OQ\equiv NQ\) is plain to see.

\Figs{\OneFig{MB4_668.2}{2}}
To add two plane areas \(\alpha\) and \(\beta\) geometrically when their planes intersect, take an arbitrary segment \(OO_1\) on the line of intersection (\Go{en-fig-MB4_668.2}{Fig. 2}) and construct a parallelogram \(OO_1MN=\alpha\) in the plane of \(\alpha\) and a parallelogram \(O_1OQQ_1=\beta\) in the plane of \(\beta\). For the resulting parallelogram we then have \(MNQQ_1\equiv\alpha+\beta\).

\SecKey{21-s9}§ 9. \Sp{Additions}. \emph{a}) In adding plane areas, we treat two areas as identical if they are equal in magnitude, lie in parallel planes, and have the same sense in those planes. \NFolio{MB4}{669}If in the preceding construction we further make \(PP_1\equiv NM\) (cf. \Go{en-fig-MB4_668.2}{Fig. 2}), then \(O_1OQQ_1\equiv MNPP_1\), and hence
\[MNOO_1+MNPP_1\equiv MNQQ_1\]
and also
\[MNO+MNP\equiv MNQ\]
just as we had \(NO+NP\equiv NQ\).

\emph{b}) The geometric sum of two or more plane areas is independent of the order in which the areas are added one after the other (\(\alpha+\beta\equiv\beta+\alpha\)).

\emph{c}) The geometric sum of two or more plane areas is identical to their algebraic sum if and only if the areas lie in one and the same plane or in parallel planes.

\SecKey{21-s10}§ 10. If \(M\), \(N\), \(O\), \(P\) are any four points in space, then
\[MNO-NOP+OPM-PMN\equiv 0.\tag{\(\alpha\)}\]

\Sp{Proof}. We have
\[2\,MNO=2\,OMN=\overline{OM\cdot MN}\]
and
\[2\,OPM=2\,PMO=\overline{PM\cdot MO}=-\overline{MO\cdot PM}=\overline{OM\cdot PM}\]
hence
\[2\,MNO+2\,OPM\equiv\overline{OM(MN+PM)}\equiv\overline{OM\cdot PN}\]
and likewise, if we replace \(M\), \(N\), \(O\), \(P\) with \(N\), \(O\), \(P\), \(M\) respectively,
\[2\,NOP+2\,PMN\equiv\overline{PN\cdot MO}\equiv\overline{OM\cdot PN}\]
hence, etc.

\SecKey{21-s11}§ 11. \Sp{Additions}. \emph{a}) If \(M\), \(N\), \(O\), \(P\) lie in one plane, then (\Go{en-21-s9}{§ 9}, \emph{c})
\[MNO-NOP+OPM-PMN=0\]
which can also be proved easily in another way.

\emph{b}) Formula \((\alpha)\) proved in \Go{en-21-s10}{§ 10} can also be expressed as
\[MNO\equiv NOP+OMP+MNP\tag{\(\beta\)}\]
that is, the base \(MNO\) of a tetrahedron \(MNOP\) equals the geometric sum of its three lateral faces, provided these are written so that each of their edges which is also an edge \NFolio{MB4}{670}of the base has the same direction as it has in the expression for the base.

Formula \((\beta)\) is analogous to the formula for the triangle \(ABC\),
\[AB+BC\equiv AC\]
since \(A\) and \(C\) play the same roles on both sides of \(\equiv\), with \(A\) as the initial point and \(C\) as the terminal point on both sides.

\emph{c}) Yet another form we can give formula \((\alpha)\) is
\[MNO+NPO+OPM+PNM\equiv 0.\tag{\(\gamma\)}\]
Here, as in \((\alpha)\) and \((\beta)\), each edge of each of the four triangles occurs twice. But \((\gamma)\) differs from \((\alpha)\) and \((\beta)\) in that in \((\gamma)\) the two expressions for the same edge always have opposite directions.

\SecKey{21-s12}§ 12. Each edge of a polyhedron is shared by exactly two of the polygonal faces that bound it. If the polyhedron is ordinary, that is, if the whole surface bounding it does not intersect itself, then each of its polygons is ordinary in the analogous sense. If each polygon is then expressed by the order of its vertices along its perimeter, the vertices in each expression can be arranged so that, for every edge, the directions assigned to it in the expressions for the two polygons sharing it are opposite\Fn{For the proof the margin cites §§ 3 and 4 of the manuscript for the paper ``\emph{Ueber die Bestimmung des Inhalts eines Polyeders}''\Qm{45}. (Cf. vol. II, pp. 477 and 478.) R.}\Qt{45}{``On Determining the Volume of a Polyhedron''}.

\SecKey{21-s13}§ 13. Suppose each face of a polyhedron is expressed by an ordering of its vertices in such a way that for each edge of the polyhedron, which is an edge common to two faces, the two directions it has in the vertex orderings of the two faces are opposite. This is always possible for an ordinary polyhedron. We will say that the system of expressions for the faces of the polyhedron is written according to the \Sp{edge rule}.

\emph{For an ordinary polyhedron, the geometric sum of all its polygonal faces written according to the edge rule \(\equiv 0\)}\Fn{A marginal note points out the analogy between this theorem and the theorem
\[AB+BC+\ldots+MN+NA\equiv 0\]
for a polygon \(ABC\ldots MN\). R.}.

\NFolio{MB4}{671}We will first prove this theorem for polyhedra with triangular faces, that is, polyhedra whose faces are all triangles. Let \(BC\) be an edge of the polyhedron with triangular faces and \(A\) and \(D\) the apices of the two triangles of the polyhedron that meet at \(BC\). If one of these two triangles is expressed by \(ABC\), the other, to satisfy the edge rule, must have one of the equivalent expressions \(CBD\), \(BDC\), \(DCB\). Thus if \(\Sigma\) denotes the geometric sum of all the triangles of the polyhedron expressed according to the edge rule, we have
\[\Sigma\equiv ABC+CBD+\cdots.\]
Now by formula \((\beta)\) in \Go{en-21-s11}{§ 11}, if \(Z\) denotes a point chosen anywhere,
\[\begin{aligned} ABC&\equiv BCZ+CAZ+ABZ, \\ CBD&\equiv BDZ+DCZ+CBZ, \end{aligned}\]
and so on, and therefore
\[\Sigma\equiv BCZ+CAZ+ABZ+BDZ+DCZ+CBZ+\cdots.\]
But here
\[BCZ+CBZ=0\]
and likewise in the full expansion of \(\Sigma\) as a sum of triangles with common apex \(Z\), the other terms of the sum must cancel in pairs. For example, \(CAZ\) and \(ACZ\) cancel, since \(ACZ\) comes from the triangle of the polyhedron that shares the edge \(CA\) with \(ABC\) and that, if \(E\) is its third vertex, must be expressed in the sequence \(ABC+CBD+\ldots\equiv\Sigma\) by \(ACE\) and then changed to \(ACZ+CEZ+EAZ\). Thus we must have \(\Sigma\equiv 0\).

The same theorem also holds when the polyhedron is bounded by triangles together with polygons of more sides, or by such polygons alone. Every ordinary polygon with more sides can be expressed as a sum of triangles by drawing diagonals, making it possible to treat an ordinary polyhedron itself as a polyhedron with triangular faces.

\Go{en-21-s13}{§ 13}a. \Sp{Supplement}. Let \(a\), \(b\), \(c\) be three straight lines in one plane which do not all intersect at a single point (cf. \Go{en-fig-MB4_672.3}{Fig. 3} on p. 672), and \(a'\), \(b'\), \(c'\) three straight lines in the same plane perpendicular to \(a\), \(b\), \(c\) respectively. Hence the triangles \(abc\) and \(a'b'c'\) \NFolio{MB4}{672}are similar and have the same sense, since turning one triangle in its plane by a right angle makes its sides parallel to the corresponding sides of the other. Thus if we set the intersections
\[\begin{array}{lll} b\cdot c=A, & c\cdot a=B, & a\cdot b=C, \\ b'\cdot c'=A', & c'\cdot a'=B', & a'\cdot b'=C', \end{array}\]
then we have the ratios
\[BC:CA:AB=B'C':C'A':A'B'.\]

Erect the perpendiculars \(AF\), \(BG\), \(CH\) to the plane of the figure, all with the same length and direction. Then \(ABGF\), \(BCHG\), \(CAFH\) are three rectangles whose areas are in the ratio of \(AB\), \(BC\), \(CA\) and thus also in the ratio of \(A'B'\), \(B'C'\), \(C'A'\), and those last three segments are perpendicular to the faces of the rectangles. Now the directions \(A'B'\), \(B'C'\), \(C'A'\) either all run from the inner to the outer side or all from the outer to the inner side of the three segments \(AB\), \(BC\), \(CA\). The same holds if we replace the segments \(AB\), \(BC\), \(CA\) with the three rectangles \(ABGF\), \(BCHG\), \(CAFH\), treat them as the three lateral faces of a triangular prism and distinguish their outer sides from their inner sides accordingly.

\Figs{\OneFig{MB4_672.3}{3}}
Now
\[ABGF+BCHG+CAFH\equiv 0\]
and likewise
\[A'B'+B'C'+C'A'\equiv 0.\]

Take a straight segment \(A'B'\) perpendicular to a plane area \(ABGF\) given in position, magnitude, and sense of its perimeter. Give the segment a length proportional to the magnitude of the area, that is, a length such that, with arbitrary units of length and area fixed in advance, \(A'B'\) and \(ABGF\) are expressed by the same number. Choose its direction from \(A'\) to \(B'\) so that, with one's feet toward \(A'\) and head toward \(B'\), the sense of the perimeter appears to run, say, to the right. If we call such a segment the \Sp{representative of the area} \(ABGF\), we can conclude as follows.

\emph{If the geometric sum of three areas \(\equiv 0\), so is the geometric sum of their representatives, and conversely,}

\noindent from which we further conclude the following.

\NFolio{MB4}{673}\emph{If a plane area is the geometric sum of two other areas, then of their three representatives the first is also the geometric sum of the second and third, and conversely.}

Thus if three or more plane areas \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) are to be added geometrically, we get the same area \(\sigma\) as the sum whether we follow \Go{en-21-s8}{§ 8} and first combine the areas \(\alpha\) and \(\beta\) into the area \(\beta'\), then \(\beta'\) and \(\gamma\) into the area \(\gamma'\), then \(\gamma'\) and \(\delta\) into the area \(\delta'\), and so on, or let \(a\), \(b\), \(c\), \(d\), \(\ldots\) denote the representatives of \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) and find the geometric sums in succession
\[a+b\equiv b',\quad b'+c\equiv c',\quad c'+d\equiv d',\quad\text{etc.}\]
Here \(b'\) is the representative of \(\beta'\), that is, of \(\alpha+\beta\), \(c'\) the representative of \(\gamma'\), that is, of \(\alpha+\beta+\gamma\), and so on. Finally, the geometric sum \(s\) of all the segments \(a\), \(b\), \(c\), \(\ldots\) will be the representative of the geometric sum \(\sigma\) of all the areas \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), so we can use it to construct the area \(\sigma\) in position, sense, and magnitude.

But by \Go{en-21-s4}{§ 4} the geometric sum of the segments \(a\), \(b\), \(c\), \(\ldots\) is independent of the order in which we put them together one after the other. The same independence of order must therefore hold when adding any number of plane areas in succession according to \Go{en-21-s8}{§ 8}. For example, \(\alpha+\beta+\gamma+\delta=\delta+\beta+\gamma+\alpha\).

\ShortRule
\Head{\HeadMark{21-h2439}{IV. Geometric Multiplication of Straight Line Segments by Plane Areas}IV. Geometric Multiplication of Straight Line Segments by Plane Areas.}
\SecKey{21-s14}§ 14. By the \Sp{geometric product of a straight segment \(a\) by a plane area} \(\alpha\) we mean the volume of the solid generated by moving the area \(\alpha\) in such a way that each point of it traces a segment equal in length and direction to the segment \(a\). Denote this product by \(\overline{a\cdot\alpha}\) and take it as positive (negative) if, with one's head at the initial point of \(a\) and feet at the terminal point of \(a\), the sense of the perimeter of \(\alpha\) appears to run, say, to the right (left).

This product \(=0\) if and only if \(a\) lies in \(\alpha\) or is parallel to \(\alpha\).

Make the parallelogram \(ABEC\equiv\) the area \(\alpha\) and \(FG\equiv\) the segment \(a\), and also set \(DA\equiv FG\). Then \(\overline{a\cdot\alpha}\) equals the volume of the \NFolio{MB4}{674}parallelepiped whose base is \(ABEC\) and whose opposite face passes through \(D\), equal to six times the volume of the tetrahedron \(DABC\), taken as positive (negative) if, when one's head is toward \(D\) and feet toward \(A\) and one looks toward the segment \(BC\), the direction from \(B\) to \(C\) runs to the right (left).

Accordingly,
\[\begin{gathered} DABC=DBCA=DCAB \\ =-DCBA=-DACB=-DBAC \\ =-ADBC=-ABCD=-ACDB=+ACBD=\ldots \end{gathered}\]

\emph{The volume of a tetrahedron, expressed by placing the letters denoting its four vertices side by side, therefore changes sign whenever two of the four letters are interchanged.}

Consequently, if \(ABEC\) is a parallelogram, we have
\[\overline{DA\cdot ABEC}=2\cdot\overline{DA\cdot ABC}=6\cdot DABC\]
as well as
\[\overline{DA\cdot ABC}=3\cdot DABC.\]

\emph{All geometric products of an edge of a tetrahedron by either of the two faces that the edge does not bound are therefore equal apart from sign, since they are all equal to three times the positive or negative volume of the tetrahedron.}

For example, taking account of the signs,
\[\begin{gathered} \overline{DA\cdot ABC}=\overline{DB\cdot ABC}=\overline{DC\cdot ABC}=3\cdot DABC; \\ \overline{AB\cdot BCD}=3\cdot ABCD=-3\cdot DABC=-\overline{DA\cdot ABC}=\overline{AD\cdot ABC}. \end{gathered}\]

\Sp{Addition}. By \Go{en-21-s5}{§ 5} we have
\[2\cdot ABC=\overline{AB\cdot AC}\]
and therefore in place of
\[2\cdot\overline{AD\cdot ABC}=-6\cdot DABC\]
we can write
\[\overline{AD\cdot AB\cdot AC}=-6\cdot DABC=6\cdot ADBC\]
as well as
\[\overline{AB\cdot AC\cdot AD}=6\cdot ABCD.\]

In the same way, since
\[\overline{AB\cdot BC}=2\cdot ABC,\]
we get \NFolio{MB4}{675}\[\overline{DA\cdot AB\cdot BC}=2\,\overline{DA\cdot ABC}=6\cdot DABC\]
and likewise
\[\overline{AB\cdot BC\cdot CD}=2\cdot\overline{AB\cdot BCD}=6\cdot ABCD.\]

It also follows that \emph{the geometric product of three segments changes sign when two of the segments are interchanged.}

\SecKey{21-s15}§ 15. If of three straight line segments \(a\), \(b\), \(c\) given in length and direction the third is \(c\equiv a+b\), and if \(\zeta\) denotes an area given in magnitude, sense, and position, then
\[\overline{c\cdot\zeta}=\overline{a\cdot\zeta}+\overline{b\cdot\zeta}.\]

\Sp{Proof}. Make
\[a\equiv AB,\quad b\equiv BC\]
and we have
\[c\equiv AC\]
so we must prove that
\[\overline{AB\cdot\zeta}+\overline{BC\cdot\zeta}=\overline{AC\cdot\zeta}.\]

To this end, pass through \(A\), \(B\), \(C\) three planes \(\alpha\), \(\beta\), \(\gamma\) parallel to \(\zeta\) and add a straight line perpendicular to the planes \(\alpha\), \(\beta\), \(\gamma\), intersecting them at \(A'\), \(B'\), \(C'\). Now imagine the area \(\zeta\) represented by an arbitrary polygon. Then \(\overline{AB\cdot\zeta}\) equals a prism with its base \(\zeta\) in \(\alpha\) and its opposite face in \(\beta\), and therefore equals a prism \(A'B'\cdot\zeta\) with base \(\zeta\) and height \(A'B'\). Likewise \(\overline{BC\cdot\zeta}\) and \(\overline{AC\cdot\zeta}\) are equal to the prisms \(B'C'\cdot\zeta\) and \(A'C'\cdot\zeta\), with base \(\zeta\) and heights \(B'C'\) and \(A'C'\) respectively. But the three prisms \(A'B'\cdot\zeta\), \(B'C'\cdot\zeta\), \(A'C'\cdot\zeta\) are in the ratio of \(A'B'\), \(B'C'\), \(A'C'\), signs included. Since
\[A'B'+B'C'=A'C',\]
it follows that
\[A'B'\cdot\zeta+B'C'\cdot\zeta=A'C'\cdot\zeta\]
and consequently also
\[\overline{AB\cdot\zeta}+\overline{BC\cdot\zeta}=\overline{AC\cdot\zeta}.\]

\Sp{Additions}. \emph{a}) Let the plane area \(\zeta\) be the geometric product of the two straight segments \(f\) and \(g\). Then the equation
\[\overline{a\cdot\zeta}+\overline{b\cdot\zeta}=\overline{c\cdot\zeta}\]
\NFolio{MB4}{676}becomes
\[\overline{afg}+\overline{bfg}=\overline{cfg}.\]

But by \Go{en-21-s14}{§ 14}, Addition, the latter equation is equivalent to
\[\overline{fga}+\overline{fgb}=\overline{fgc}\]
since
\[\overline{afg}=-\overline{fag}=\overline{fga},\quad\text{u. s. w.;}\]
and so in place of
\[\overline{a\cdot\zeta}+\overline{b\cdot\zeta}=\overline{c\cdot\zeta}\]
we can also write
\[\overline{\zeta\cdot a}+\overline{\zeta\cdot b}=\overline{\zeta\cdot c}.\]

\emph{b}) In the same way, if the geometric sum of any three segments \(a\), \(b\), \(c\) is the segment \(d\), we have
\[\overline{a\cdot\zeta}+\overline{b\cdot\zeta}+\overline{c\cdot\zeta}=\overline{d\cdot\zeta}\]
as well as
\[\overline{\zeta\cdot a}+\overline{\zeta\cdot b}+\overline{\zeta\cdot c}=\overline{\zeta\cdot d}.\]

For if we set \(a+b\equiv b'\) and hence \(b'+c\equiv d\), then
\[\overline{a\cdot\zeta}+\overline{b\cdot\zeta}=\overline{b'\cdot\zeta}\]
and
\[\overline{b'\cdot\zeta}+\overline{c\cdot\zeta}=\overline{d\cdot\zeta}\]
hence, etc. Likewise, in general, for an arbitrary number of segments \(a\), \(b\), \(c\), \(\ldots\) we have
\[\overline{a\cdot\zeta}+\overline{b\cdot\zeta}+\overline{c\cdot\zeta}+\ldots=\overline{(a+b+c+\ldots)\cdot\zeta}.\]

\SecKey{21-s16}§ 16. In the equation above that comes from \(a+b\equiv c\),
\[\overline{fga}+\overline{fgb}=\overline{fgc}\]
we can choose \(a\), \(b\), \(g\) independently of each other and thus take the geometric products \(\overline{ga}\) and \(\overline{gb}\) as the expressions for any two areas \(\alpha\) and \(\beta\). Further, since \(a+b\equiv c\), we have (\Go{en-21-s6}{§ 6})
\[\overline{ga}+\overline{gb}\equiv\overline{gc}\]
so the area \(\overline{gc}\) is the geometric sum of \(\alpha\) and \(\beta\). Call it \(\gamma\).

Thus if the third of three plane areas \(\alpha\), \(\beta\), \(\gamma\) is the geometric sum of the first and second, and \(f\) denotes a bounded straight line, then
\[\overline{f\alpha}+\overline{f\beta}=\overline{f\gamma}\]
\NFolio{MB4}{677}or, what comes to the same thing,
\[\overline{f\alpha}+\overline{f\beta}=\overline{f(\alpha+\beta)}.\]
From this we can go on to conclude, as in the preceding section, that
\[\overline{f\alpha}+\overline{f\beta}+\overline{f\gamma}+\ldots=\overline{f(\alpha+\beta+\gamma+\ldots)}.\]
The two factors in each of these products can also be interchanged.

\SecKey{21-s17}§ 17. Let \(a\), \(a'\), \(a''\), \(\ldots\) and \(b\), \(b'\), \(b''\), \(\ldots\) and \(c\), \(c'\), \(c''\), \(\ldots\) be three sequences of segments of arbitrary lengths and directions. Set the geometric sums of these sequences
\[\begin{aligned} a+a'+a''+\ldots&\equiv f, \\ b+b'+b''+\ldots&\equiv g, \\ c+c'+c''+\ldots&\equiv h, \end{aligned}\]
and by \Go{en-21-s8}{§ 8} we have
\[\overline{fg}\equiv\overline{ab}+\overline{ab'}+\overline{a'b}+\overline{a'b'}+\ldots.\]
Multiplying this formula in turn by \(c\), \(c'\), \(c''\), \(\ldots\) gives, by \Go{en-21-s16}{§ 16},
\[\begin{aligned} \overline{fgc}&=\overline{abc}+\overline{ab'c}+\overline{a'bc}+\overline{a'b'c}+\ldots, \\ \overline{fgc'}&=\overline{abc'}+\overline{ab'c'}+\overline{a'bc'}+\overline{a'b'c'}+\ldots, \\ \overline{fgc''}&=\overline{abc''}+\overline{ab'c''}+\overline{a'bc''}+\overline{a'b'c''}+\ldots. \end{aligned}\]

If we now add all these equations, on the left we get, by \Go{en-21-s15}{§ 15},
\[\begin{aligned} \overline{fgc}+\overline{fgc'}+\overline{fgc''}+\ldots&=\overline{fg(c+c'+c''+\ldots)} \\ &=\overline{fgh}, \end{aligned}\]
and so
\[\begin{aligned} \overline{fgh}&=\overline{(a+a'+\ldots)(b+b'+\ldots)(c+c'+\ldots)} \\ &=\overline{abc}+\overline{ab'c}+\overline{a'bc}+\overline{a'b'c}+\overline{abc'}+\ldots. \end{aligned}\]
The algebraic expansion of the product of three sums \(f\), \(g\), \(h\) of arbitrary quantities into a sum of products of three factors each, with the first, second, and third factors taken from the terms of \(f\), \(g\), \(h\) respectively, is thus valid in the geometric sense too, provided the terms of \(f\), \(g\), \(h\) are arbitrary segments.

\ShortRule
\NFolio{MB4}{678}\Head{\HeadMark{21-h2463}{V. On the Projective Multiplication of Straight Line Segments}V. On the Projective Multiplication of Straight Line Segments.}
\SecKey{21-s18}§ 18. By projection let us understand only orthogonal projection. It follows that the projection of a point on a straight line is the foot of the perpendicular dropped from the point to the line or, what comes to the same thing, the intersection of the line with a plane through the point that cuts the line at right angles.

A point and its projections onto two or more parallel straight lines therefore all lie in a plane that cuts the lines at right angles.

If \(A'\) and \(B'\) are the projections of two points onto the straight line \(g\), then the segment \(A'B'\) is called the projection of the segment \(AB\) onto \(g\), and is taken as positive or negative according as the direction from \(A'\) to \(B'\) agrees or disagrees with the positive direction of \(g\) fixed in advance.

The projections of the same segment onto two or more lines of the same direction, and the projections of segments equal in length and direction onto one and the same straight line, are equal.

\SecKey{21-s19}§ 19. By the \Sp{projective product of the segment} \(AB\) \Sp{by the segment} \(CD\) we mean the number found as follows. Determine the projection \(A'B'\) of \(AB\) onto the line \(g\) on which \(C\) and \(D\) lie. Having fixed a certain unit of length, multiply the two numbers that then express \(A'B'\) and \(CD\), and give the product a positive or negative sign according as \(A'B'\) and \(CD\) have the same or opposite directions in \(g\). Use \(\underline{AB\cdot CD}\) to denote this product of \(AB\) by \(CD\).

\Sp{Consequences}. \emph{a}) The product \(\underline{AB\cdot CD}\) stays the same if we replace \(AB\) and \(CD\) with two segments equal to them and in the same directions.

\emph{b}) We have
\[\begin{gathered} \underline{AB\cdot CD}+\underline{BA\cdot CD}=0, \\ \underline{AB\cdot CD}+\underline{AB\cdot DC}=0, \\ \underline{AB\cdot CD}=\underline{BA\cdot DC}, \end{gathered}\]
and hence
\[\underline{AB\cdot CD}=-\underline{BA\cdot CD}=-\underline{AB\cdot DC}=\underline{BA\cdot DC}.\]

\NFolio{MB4}{679}\emph{c}) We have
\[\underline{AB\cdot CD}=\underline{CD\cdot AB}.\]
For if we start from an arbitrary point \(F\) (\Go{en-fig-MB4_679.4}{Fig. 4}) and make
\[FG\equiv AB,\quad FH\equiv CD\]
and drop from \(G\) and \(H\) onto \(FH\) and \(FG\) the perpendiculars \(GG'\) and \(HH'\), then
\[\underline{AB\cdot CD}=\underline{FG\cdot FH}=FG'\cdot FH\]
and
\[\underline{CD\cdot AB}=\underline{FH\cdot FG}=FH'\cdot FG.\]

\Figs{\OneFig{MB4_679.4}{4}}
But we have the proportion
\[FG':FG=FH':FH\]
and therefore, signs included,
\[FG'\cdot FH=FH'\cdot FG\]
that is,
\[\underline{AB\cdot CD}=\underline{CD\cdot AB}.\]

\emph{d}) If the segments \(AB\) and \(CD\) are parallel to each other, the projective product \(\underline{AB\cdot CD}\) equals the algebraic product \(AB\cdot CD\). But if \(AB\) and \(CD\) make a right angle, then \(\underline{AB\cdot CD}=0\).

\emph{e}) If \(A'\) and \(B'\), as above, denote the feet of the perpendiculars dropped from \(A\) and \(B\) onto \(CD\), then
\[A'B'=AB\cdot\cos AB^{\wedge}CD\]
and hence
\[\underline{AB\cdot CD}=AB\cdot CD\cdot\cos AB^{\wedge}CD\]
and likewise
\[\underline{CD\cdot AB}=CD\cdot AB\cdot\cos CD^{\wedge}AB.\]

But
\[\cos AB^{\wedge}CD=\cos CD^{\wedge}AB\]
so as in \emph{c},
\[\underline{AB\cdot CD}=\underline{CD\cdot AB}\]
whereas we had
\[\overline{AB\cdot CD}=AB\cdot CD\cdot\sin AB^{\wedge}CD\]
and thus
\[\overline{AB\cdot CD}=-\overline{CD\cdot AB}.\]

\SecKey{21-s20}\NFolio{MB4}{680}§ 20. If \(a\), \(b\), \(f\) (\Go{en-fig-MB4_680.5}{Fig. 5}) are any three segments and \(s\) is the geometric sum of \(a\) and \(b\), then
\[\underline{af}+\underline{bf}=\underline{sf}.\]
For if, starting from \(A\), we take
\[AB\equiv a,\quad BC\equiv b,\]
then
\[s\equiv AB+BC\equiv AC.\]
Now let the segment \(f\) be represented by \(DE\), and drop the perpendiculars \(AA'\), \(BB'\), and \(CC'\) from \(A\), \(B\), and \(C\) to \(DE\). Then \(A'B'\), \(B'C'\), \(A'C'\) are the projections of \(AB\), \(BC\), \(AC\) onto \(DE\), that is, of \(a\), \(b\), \(s\) onto \(f\), and the equation to be proved will be identical to the algebraic equation
\[A'B'\cdot DE+B'C'\cdot DE=A'C'\cdot DE.\]

\Figs{\OneFig{MB4_680.5}{5}}
But this last equation follows at once from the fact that its five points lie on one straight line. Thus, for any positions of \(A'\), \(B'\), \(C'\), the equation
\[A'B'+B'C'=A'C'\]
is correct in the algebraic sense.

\Sp{Corollary}. Accordingly, if the plus sign between two segments always denotes only their geometric addition, then
\[\underline{(a+b)f}=\underline{af}+\underline{bf}.\]
From this, as in \Go{en-21-s6}{§ 6}, \emph{c}, we can further conclude that for several segments \(a\), \(b\), \(c\), \(\ldots\) to be added,
\[\underline{(a+b+c+\ldots)f}=\underline{af}+\underline{bf}+\underline{cf}+\ldots,\]
and that, if we also express \(f\) as a geometric sum of segments \(a'\), \(b'\), \(c'\), \(\ldots\), then
\[\underline{(a+b+c+\ldots)(a'+b'+c'+\ldots)}=\underline{aa'}+\underline{ab'}+\underline{ba'}+\underline{bb'}+\ldots.\]

\SecKey{21-s21}§ 21. \Sp{Applications}. 1) Proof of the Pythagorean theorem. If \(ABC\) is a right triangle with hypotenuse \(AB\), then
\[AB\equiv AC+CB,\]
hence
\[\underline{AB}^2=\underline{(AC+CB)}^2\]
\NFolio{MB4}{681}or
\[\underline{AB}^2=\underline{AC}^2+2\,\underline{AC\cdot CB}+\underline{CB}^2.\tag{\(\alpha\)}\]

Now
\[\underline{AB}^2=AB\cdot AB\cdot\cos AB^{\wedge}AB=AB^2,\]
and likewise
\[\underline{AC}^2=AC^2,\quad\underline{CB}^2=CB^2,\]
and
\[\underline{AC\cdot CB}=AC\cdot CB\cdot\cos AC^{\wedge}CB=0,\]
since \(AC^{\wedge}CB=90^{\circ}\). Thus \((\alpha)\) becomes
\[AB^2=AC^2+CB^2,\]
which was to be proved.

2) The relation \((\alpha)\) also holds for a triangle \(ABC\) that is not right-angled. But in general
\[2\,\underline{AC\cdot CB}=2\,AC\cdot CB\cdot\cos AC^{\wedge}CB,\]
rather than \(=0\), so
\[AB^2=AC^2+CB^2+2\,AC\cdot CB\cdot\cos AC^{\wedge}CB,\]
where \(AC^{\wedge}CB\) denotes the angle between the straight lines taken in the directions \(AC\) and \(CB\).

3) If \(ABCD\) is a parallelogram (\Go{en-fig-MB4_681.6}{Fig. 6}) and \(M\) a point in its plane, then
\[\underline{AM\cdot AB}+\underline{AM\cdot AD}=\underline{AM\cdot AC}.\]
Now
\[\begin{gathered} \underline{AM\cdot AB}= \\ AM\cdot AB\cdot\cos MAB=AB'\cdot AB, \end{gathered}\]
if \(B'\) is the foot of the perpendicular from \(M\) to \(AB\). Likewise, if \(D'\), \(C'\) denote the feet of the perpendiculars from \(M\) to \(AD\) and \(AC\), then
\[\begin{aligned} \underline{AM\cdot AD}&=AD'\cdot AD, \\ \underline{AM\cdot AC}&=AC'\cdot AC. \end{aligned}\]
Since \(M\) is an arbitrary point and \(MC'A\), \(MB'A\), \(MD'A\) are right angles, this gives us the theorem:

\Figs{\OneFig{MB4_681.6}{6}}
\NFolio{MB4}{682}\emph{If a circle is drawn in the plane of a parallelogram \(ABCD\) through one of its vertices \(A\), and it meets the sides \(AB\) and \(AD\) and the diagonal \(AC\) drawn from \(A\) at \(B'\), \(D'\), and \(C'\), then}
\[AB\cdot AB'+AD\cdot AD'=AC\cdot AC'.\]

4) Let \(A\), \(B\), \(C\), \(D\) be four points in space. We have
\[AC\equiv AB+BC\equiv AD+DC,\]
hence
\[\begin{aligned} 2\,\underline{AC\cdot BD}&=\underline{(AB+BC+AD+DC)\cdot BD} \\ &=\underline{(AB+AD)\cdot BD}+\underline{(BC+DC)\cdot BD}. \end{aligned}\]
But
\[\begin{gathered} \underline{(AB+AD)\cdot BD} \\ =\underline{(AB+AD)(BA+AD)} \\ =\underline{AB\cdot BA}+\underline{AB\cdot AD}+\underline{AD\cdot BA}+\underline{AD\cdot AD} \\ =-AB^2+AD^2, \end{gathered}\]
since by \Go{en-21-s19}{§ 19}
\[\underline{AD\cdot BA}=\underline{BA\cdot AD}=-\underline{AB\cdot AD}.\]
Likewise
\[\begin{aligned} \underline{(BC+DC)\cdot BD}&=\underline{(BC+DC)(BC+CD)} \\ &=BC^2-CD^2, \end{aligned}\]
so
\[\begin{aligned} 2\,\underline{AC\cdot BD}&=2\,AC\cdot BD\cdot\cos AC^{\wedge}BD \\ &=-AB^2+BC^2-CD^2+DA^2. \end{aligned}\]

\ShortRule
\Head{\HeadMark{21-h2489}{VI. Relations Between Geometric and Projective Products of Segments in a Plane}VI. Relations Between Geometric and Projective Products of Segments in a Plane.}
\SecKey{21-s22}§ 22. If four segments \(u\), \(v\), \(a\), \(a'\) lie in one plane and \(u\) and \(v\) are perpendicular to each other, then
\[\EqKey{en-eq-2490-I}\underline{au}\cdot\underline{a'v}+\overline{av}\cdot\overline{a'u}=0.\tag{I}\]

\Sp{Proof}. Let (\Go{en-fig-MB4_683.7}{Fig. 7}) \(a\equiv FG\). Draw through \(F\) a parallel to \(u\) and through \(G\) a parallel to \(v\). Call the intersection \NFolio{MB4}{683}of these parallels \(H\), and set the values of the ratios
\[FH:u=\varkappa,\quad HG:v=\lambda.\]
Then
\[FG\equiv FH+HG,\]
that is,
\[a\equiv\varkappa u+\lambda v,\]
and we can likewise write the segment as
\[a'\equiv\mu u+\nu v,\]
where \(\mu\) and \(\nu\) are two numbers depending on the magnitudes and relative positions of the segments \(u\), \(v\), \(a'\). It follows from this, and from the assumption \(u^{\wedge}v=\pm 90^{\circ}\) for the angle, that
\[\begin{aligned} \underline{au}&=\varkappa\cdot\underline{uu}+\lambda\cdot\underline{vu}=\varkappa\cdot\underline{uu}, \\ \overline{av}&=\varkappa\cdot\overline{uv}+\lambda\cdot\overline{vv}=\varkappa\cdot\overline{uv}, \\ \overline{a'u}&=\mu\cdot\overline{uu}+\nu\cdot\overline{vu}=\nu\cdot\overline{vu}, \\ \underline{a'v}&=\mu\cdot\underline{uv}+\nu\cdot\underline{vv}=\nu\cdot\underline{vv}, \end{aligned}\]
hence
\[\begin{aligned} \overline{a'u}\cdot\overline{av}&=\nu\varkappa\cdot\overline{vu}\cdot\overline{uv}=-\nu\varkappa(\overline{uv})^2=-\nu\varkappa\cdot u^2v^2, \\ \underline{au}\cdot\underline{a'v}&=\varkappa\nu\cdot\underline{uu}\cdot\underline{vv}=\varkappa\nu\cdot u^2v^2, \end{aligned}\]
and so
\[\underline{au}\cdot\underline{a'v}+\overline{av}\cdot\overline{a'u}=0.\]

\Figs{\OneFig{MB4_683.7}{7}}
\SecKey{21-s23}§ 23. Let \(u\), \(v\), \(u'\), \(v'\), \(a\) be five segments in one plane, so placed that \(u^{\wedge}v=u'^{\wedge}v'=90^{\circ}\). Then equation \Go{en-eq-2490-I}{(I)} of \Go{en-21-s22}{§ 22}, which holds between the segments \(u\), \(v\), \(a\), \(a'\), can be applied both to the four segments \(u\), \(v\), \(a\), \(u'\) and to the four segments \(u'\), \(v'\), \(a\), \(u\). We have
\[\EqKey{en-eq-2493-I}\overline{av}\cdot\overline{u'u}=-\underline{au}\cdot\underline{u'v}\tag{I}\]
and
\[\EqKey{en-eq-2493-IS}\overline{av'}\cdot\overline{uu'}=-\underline{au'}\cdot\underline{uv'}.\tag{I*}\]
Subtracting \Go{en-eq-2493-I}{(I)} from \Go{en-eq-2493-IS}{(I*)} gives, since \(\overline{u'u}=-\overline{uu'}\),
\[\EqKey{en-eq-2493-II}\overline{uu'}(\overline{av}+\overline{av'})=\underline{au}\cdot\underline{u'v}-\underline{au'}\cdot\underline{uv'},\tag{II}\]
an equation between five segments \(a\), \(u\), \(u'\), \(v\), \(v'\) in one plane, of which \(u\) and \(v\) form a right angle, as do \(u'\) and \(v'\).

\NFolio{MB4}{684}Set also
\[v+v'\equiv b.\]
Then
\[\begin{gathered} \overline{av}+\overline{av'}=\overline{a(v+v')}=\overline{ab}, \\ \underline{bu'}=\underline{(v+v')u'}=\underline{vu'}+\underline{v'u'}=\underline{vu'}=\underline{u'v}, \end{gathered}\]
since \(v'^{\wedge}u'=\pm 90^{\circ}\) and hence \(\underline{v'u'}=0\). Likewise
\[\underline{bu}=\underline{(v+v')u}=\underline{v'u}=\underline{uv'},\]
since \(v^{\wedge}u=\pm 90^{\circ}\). With this, equation \Go{en-eq-2493-II}{(II)} becomes
\[\EqKey{en-eq-2494-III}\overline{ab}\cdot\overline{uu'}=\underline{au}\cdot\underline{bu'}-\underline{au'}\cdot\underline{bu},\tag{III}\]
an equation between any four segments \(a\), \(b\), \(u\), \(u'\) in one plane. For by constructing a parallelogram with \(b\) as its diagonal, we can represent \(b\) as the geometric sum of two other straight lines \(v\) and \(v'\) that lie in one plane with \(b\) and fall along two given straight lines in that plane (the lines perpendicular to \(u\) and \(u'\)).

\Sp{Additions}. \emph{a}) If, according to the definitions of the geometric and projective products of segments, we replace \(\overline{ab}\) by \(ab\sin ab\) and \(\underline{ab}\) by \(ab\cos ab\), equation \Go{en-eq-2494-III}{(III)} takes the form
\[\EqKey{en-eq-2495-IIIS}\sin ab\cdot\sin uu'=\cos au\cdot\cos bu'-\cos au'\cdot\cos bu.\tag{III*}\]

\emph{b}) If we set \(a^{\wedge}u'=0\) in equation \Go{en-eq-2495-IIIS}{(III*)}, or in other words assume that \(a\) and \(u'\) have the same direction, then
\[\begin{aligned} u^{\wedge}u'&=u^{\wedge}a+a^{\wedge}u'=u^{\wedge}a, \\ b^{\wedge}u'&=b^{\wedge}a+a^{\wedge}u'=b^{\wedge}a, \end{aligned}\]
and with this \Go{en-eq-2495-IIIS}{(III*)} becomes
\[\sin ab\cdot\sin ua=\cos au\cdot\cos ba-\cos bu\]
or
\[\begin{gathered} \cos bu= \\ \cos(ba+au)=\cos ba\cdot\cos au-\sin ba\cdot\sin au \end{gathered}.\]

\ShortRule
\NFolio{MB4}{685}\Head{\HeadMark{21-h2498}{VII. On Projective Multiplication of Plane Areas}VII. On Projective Multiplication of Plane Areas.}
\SecKey{21-s24}§ 24. Given two plane areas, take the orthogonal projection of one onto the plane of the other and multiply it by that other area. Call the resulting product the \Sp{projective product of the two areas}.

If, then, \(A'\), \(B'\), \(C'\), \(D'\), \(\ldots\) are the orthogonal projections of the points \(A\), \(B\), \(C\), \(D\), \(\ldots\) onto the plane \(FGH\), the projective product of the polygonal areas \(ABCD\ldots\) and \(FGHI\ldots\), which we denote by
\[\underline{ABCD\ldots\times FGHI\ldots},\]
is equal to \(A'B'C'D'\ldots\times FGHI\ldots\).

Since the lines \(AA'\), \(BB'\), \(CC'\) are parallel here (take the triangles \(ABC\) and \(FGH\) as the areas to be multiplied), \(ABB'A'\), \(BCC'B'\), \(CAA'C'\) are plane polygons, and by \Go{en-21-s13}{§ 13} we have
\[ABC\equiv A'B'C'+ABB'A'+BCC'B'+CAA'C'.\]

Now if the segments \(IK\), \(KL\), \(LM\), \(MN\) are the representatives of the four areas \(A'B'C'\), \(ABB'A'\), etc., respectively, then
\[IN\equiv IK+KL+LM+MN\]
is the representative of \(ABC\). If we further picture the triangle \(A'B'C'\) as horizontal, then the three quadrilaterals \(ABB'A'\), \(\ldots\) are vertical. Consequently \(IK\) is vertical, and \(KL\), \(LM\), \(MN\) are horizontal, so \(KN\), \(\equiv KL+LM+MN\), is horizontal as well. The triangle \(IKN\) therefore has a right angle at \(K\), and so
\[IN:IK=1:\cos IN^{\wedge}IK.\]

But \(IN\) and \(IK\) are in the same ratio as the areas \(ABC\) and \(A'B'C'\) that they represent, and
\[IN^{\wedge}IK=ABC^{\wedge}A'B'C',\]
so
\[A'B'C'=ABC\cdot\cos ABC^{\wedge}A'B'C'.\]

\SecKey{21-s25}§ 25. \Sp{Corollaries}.

\emph{a})
\[\begin{aligned} \underline{ABC\cdot FGH}&=A'B'C'\cdot FGH \\ &=ABC\cdot FGH\cdot\cos ABC^{\wedge}FGH. \end{aligned}\]

\emph{b}) \(\underline{ABC\cdot FGH}=\underline{FGH\cdot ABC}=-\underline{CBA\cdot FGH}\), etc.

\emph{c}) Let \(ABCD\) be a plane quadrilateral, let \(A'\), \(B'\), \(C'\), \(D'\) be the orthogonal projections of \(A\), \(B\), \(C\), \(D\) onto the plane \(FGH\), and set the angle \(ABCD^{\wedge}FGH=\varphi\). Then \NFolio{MB4}{686}\[\begin{aligned} A'B'C'&=ABC\cos\varphi, \\ C'B'D'&=CBD\cos\varphi, \end{aligned}\]
so
\[A'B'C'+C'B'D'=(ABC+CBD)\cos\varphi,\]
that is,
\[A'B'C'D'=ABCD\cos\varphi,\]
and consequently
\[\underline{ABCD\cdot FGH}=A'B'C'D'\cdot FGH=ABCD\cdot FGH\cdot\cos\varphi.\]

Likewise, if \(I\) is a fourth point in the plane \(FGH\), we have
\[A'B'C'D'\cdot GHI=ABCD\cdot GHI\cdot\cos\varphi.\]
Thus by addition
\[A'B'C'D'\cdot(FGH+HGI)=ABCD(FGH+HGI)\cos\varphi,\]
or
\[\begin{aligned} A'B'C'D'\cdot FGHI&=\underline{ABCD\cdot FGHI} \\ &=ABCD\cdot FGHI\cdot\cos\varphi. \end{aligned}\]

\emph{In general, the projective product of two plane polygonal areas is found by multiplying the product of the areas themselves by the cosine of the angle between their planes.}

\SecKey{21-s26}§ 26. Let \(ABC\) and \(FGH\) be two triangles that do not lie in one plane. Let \(A'\), \(B'\), \(C'\) be the orthogonal projections of \(A\), \(B\), \(C\) onto the plane \(FGH\), and set the four coplanar segments
\[C'A'=a,\quad C'B'=b,\quad HF=u,\quad HG=u'.\]
Then by equation \Go{en-eq-2494-III}{(III)} in \Go{en-21-s23}{§ 23},
\[\begin{gathered} \overline{C'A'\cdot C'B'}\cdot\overline{HF\cdot HG} \\ =\underline{C'A'\cdot HF}\cdot\underline{C'B'\cdot HG}-\underline{C'A'\cdot HG}\cdot\underline{C'B'\cdot HF}. \end{gathered}\tag{M}\]
Now (\Go{en-21-s6}{§ 6}, c)
\[\begin{aligned} \overline{C'A'\cdot C'B'}&=2\,A'B'C' \\ \overline{HF\cdot HG}&=2\,FGH \end{aligned},\]
and hence
\[\overline{C'A'\cdot C'B'}\cdot\overline{HF\cdot HG}=4\,A'B'C'\cdot FGH=4\,\underline{ABC\cdot FGH}.\]
Further,
\[C'A'\equiv C'C+CA+AA',\]
so
\[\underline{C'A'\cdot HF}=\underline{CA\cdot HF},\]
since \(C'C^{\wedge}HF\) and \(AA'^{\wedge}HF\) are right angles. Likewise \NFolio{MB4}{687}\[\begin{gathered} \underline{C'B'\cdot HG}=\underline{CB\cdot HG}, \\ \underline{C'A'\cdot HG}=\underline{CA\cdot HG}, \\ \underline{C'B'\cdot HF}=\underline{CB\cdot HF}, \end{gathered}\]
and hence by (M),
\[4\underline{ABC\cdot FGH}=\underline{CA\cdot HF}\cdot\underline{CB\cdot HG}-\underline{CA\cdot HG}\cdot\underline{CB\cdot HF}, \tag{N}\]
however the six points \(A\), \(B\), \(C\), \(F\), \(G\), \(H\) may lie in space.

But here, by \Go{en-21-s21}{§ 21},
\[\begin{aligned} -2\cdot\underline{CA\cdot HF}&=+CH^{2}-HA^{2}+AF^{2}-FC^{2}, \\ -2\cdot\underline{CB\cdot HG}&=+CH^{2}-HB^{2}+BG^{2}-GC^{2}, \end{aligned}\]
so
\[\begin{gathered} 4\underline{CA\cdot HF}\cdot\underline{CB\cdot HG} \\ =CH^{2}(CH^{2}-BH^{2}+BG^{2}-CG^{2})-AH^{2}(CH^{2}-BH^{2}+BG^{2}-CG^{2}) \\ +AF^{2}(CH^{2}-BH^{2}+BG^{2}-CG^{2})-CF^{2}(CH^{2}-BH^{2}+BG^{2}-CG^{2}) \end{gathered},\]
and likewise, if we interchange \(F\) and \(G\),
\[\begin{gathered} 4\underline{CA\cdot HG}\cdot\underline{CB\cdot HF} \\ =CH^{2}(CH^{2}-BH^{2}+BF^{2}-CF^{2})-AH^{2}(CH^{2}-BH^{2}+BF^{2}-CF^{2}) \\ +AG^{2}(CH^{2}-BH^{2}+BF^{2}-CF^{2})-CG^{2}(CH^{2}-BH^{2}+BF^{2}-CF^{2}). \end{gathered}\]
With this, (\(N\)) becomes
\[\begin{gathered} 16\underline{ABC\cdot FGH} \\ =AF^{2}\cdot BG^{2}-AG^{2}\cdot BF^{2}+AG^{2}\cdot BH^{2}-AH^{2}\cdot BG^{2}+AH^{2}\cdot BF^{2}-AF^{2}\cdot BH^{2} \\ +BF^{2}\cdot CG^{2}-BG^{2}\cdot CF^{2}+BG^{2}\cdot CH^{2}-BH^{2}\cdot CG^{2}+BH^{2}\cdot CF^{2}-BF^{2}\cdot CH^{2} \\ +CF^{2}\cdot AG^{2}-CG^{2}\cdot AF^{2}+CG^{2}\cdot AH^{2}-CH^{2}\cdot AG^{2}+CH^{2}\cdot AF^{2}-CF^{2}\cdot AH^{2}. \end{gathered}\]

This equation shows \emph{that the projective product of two triangular areas is an integral rational function of the squares of the distances from the vertices of one triangle to the vertices of the other.}

To expand this function easily, first form the product\Fn{The expressions sum and product here have neither their arithmetic nor their geometric meaning. The sole aim is to derive a suitable notation to make the foregoing aggregate of 32 terms easier to expand. R.} of the sum of the three sides of one triangle \(ABC\) and the sum of the three sides of the other \(FGH\). This gives
\[\begin{gathered} (AB+BC+CA)(FG+GH+HF) \\ \begin{aligned} &=ABFG+ABGH+ABHF \\ &+BCFG+BCGH+BCHF \\ &+CAFG+CAGH+CAHF, \end{aligned} \end{gathered},\]
\NFolio{MB4}{688}and all that remains is to put the difference of two quadratic terms in place of each of these nine terms, namely \(AF^{2}\cdot BG^{2}-AG^{2}\cdot BF^{2}\) in place of \(ABFG\), and so on.

\Sp{Addition}. The function expressed symbolically by \(ABFG\) has the properties that
\[ABFG=-BAFG=-ABGF=BAGF\]
and that
\[\begin{aligned} ABFA&=+AF^{2}\cdot AB^{2}, \\ ABFB&=-AB^{2}\cdot BF^{2}, \\ ABAB&=-AB^{4}, \\ ABBC&=+AB^{2}\cdot BC^{2}. \end{aligned}\]

\SecKey{21-s27}§ 27. If \(ABCD\) is a plane quadrilateral and \(\varphi\) is its inclination to the plane of the triangle \(FGH\), then
\[\begin{gathered} 16\cdot\underline{ABCD\cdot FGH} \\ =16\cdot ABCD\cdot FGH\cos\varphi=16(ABC+ACD)FGH\cos\varphi \\ =(AB+BC+CA)(FG+GH+HF)+(AC+CD+DA)(FG+GH+HF) \\ =(AB+BC+CD+DA)(FG+GH+HF), \end{gathered}\]
since the terms \(CAFG\), \(ACFG\), etc., arising from multiplying \(CA\) and \(AC\) by \((FG+GH+HF)\), cancel each other (\Go{en-21-s26}{§ 26}, Addition). Expanding the twelve individual products that follow from this and substituting the difference of two quadratic terms for each then gives what we sought.

We find in the same way, for a plane pentagon \(ABCDE\) and a triangle \(FGH\) inclined to it at the angle \(\varphi\), that
\[\begin{gathered} 16\cdot\underline{ABCDE\cdot FGH} \\ =16ABCDE\cdot FGH\cos\varphi=16(ABCD+ADE)FGH\cos\varphi \\ =(AB+BC+CD+DA)(FG+GH+HF)+(AD+DE+EA)(FG+GH+HF) \\ =(AB+BC+CD+DE+EA)(FG+GH+HF), \end{gathered}\]
which is a sum of 15 individual products, each to be converted, as before, into the difference of two quadratic terms.

The same holds for the projective product when one factor is a plane hexagon or heptagon, etc., and the other is a triangle or likewise a polygon with more sides. Thus, for example, if we replace the triangle \(FGH\) by the quadrilateral \(FGHI\), we have \NFolio{MB4}{689}\[\begin{gathered} 16\cdot\underline{ABC\ldots\times FGHI} \\ =16\cdot\underline{ABC\ldots\times(FGH+FHI)} \\ =(AB+BC+\ldots)(FG+GH+HF)+(AB+BC+\ldots)(FH+HI+IF) \\ =(AB+BC+\ldots)(FG+GH+HI+IF), \end{gathered}\]
since the terms multiplied by \(HF\) and \(FH\), arising from the products \(HF(AB+BC+\ldots)\) and \(FH(AB+BC+\ldots)\), cancel each other.

It further follows that \emph{the projective product of any two plane polygons, as in} \Go{en-21-s26}{§ 26} \emph{for two triangles, is an integral rational function of the squares of the distances from the vertices of one polygon to those of the other}.

\SecKey{21-s28}§ 28. If in the expansion of the projective product of two triangles \(ABC\) and \(FGH\) we let the vertices \(F\), \(G\), \(H\) of one coincide with the vertices \(A\), \(B\), \(C\) of the other, respectively, we get
\[\begin{gathered} 16\underline{ABC\cdot ABC}=16ABC^{2} \\ \begin{aligned} &=ABAB+ABBC+ABCA \\ &+BCAB+BCBC+BCCA \\ &+CAAB+CABC+CACA. \end{aligned} \end{gathered}.\]
Applying the Addition to \Go{en-21-s26}{§ 26}, we find from this the \Sp{square of the area of a triangle} by the formula
\[\begin{gathered} 16ABC^{2} \\ =-AB^{4}-BC^{4}-CA^{4}+2AB^{2}\cdot BC^{2}+2BC^{2}\cdot CA^{2}+2CA^{2}\cdot AB^{2} \end{gathered}\]
or, if the sides of the triangle are denoted by \(a\), \(b\), \(c\), by the formula
\[16ABC^{2}=-a^{4}-b^{4}-c^{4}+2b^{2}c^{2}+2c^{2}a^{2}+2a^{2}b^{2}.\]

In the same way we find the \Sp{square of the area of a plane quadrilateral} \(ABCD\), expressed in terms of the squares of its four sides and two diagonals, by letting the vertices \(F\), \(G\), \(H\), \(I\) of the second quadrilateral in the projective product of \(ABCD\) and \(FGHI\) coincide with the vertices \(A\), \(B\), \(C\), \(D\) of the first. For we then have
\[\begin{gathered} 16ABCD^{2}=(AB+BC+CD+DA)(AB+BC+CD+DA) \\ =ABAB+BCBC+CDCD+DADA \\ +2ABBC+2BCCD+2CDDA+2DAAB+2ABCD+2BCDA \\ =-AB^{4}-BC^{4}-CD^{4}-DA^{4} \\ +2(AB^{2}\cdot BC^{2}+BC^{2}\cdot CD^{2}+CD^{2}\cdot DA^{2}+DA^{2}\cdot AB^{2}) \\ +2(2AC^{2}\cdot BD^{2}-AD^{2}\cdot BC^{2}-AB^{2}\cdot CD^{2}), \end{gathered}\]
\NFolio{MB4}{690}or, more briefly, if we set the four sides
\[AB=a,\quad BC=b,\quad CD=c,\quad DA=d\]
and the two diagonals
\[AC=f,\quad BD=g,\]
\[\begin{gathered} 16\cdot ABCD^{2} \\ =-a^{4}-b^{4}-c^{4}-d^{4}+2(a^{2}b^{2}+b^{2}c^{2}+c^{2}d^{2}+d^{2}a^{2}-a^{2}c^{2}-b^{2}d^{2})+4f^{2}g^{2}. \end{gathered}\]

In general, for an \(n\)-sided polygon \(ABC\ldots MN\), the value of \(16\cdot(ABC\ldots MN)^{2}\), expressed in terms of the squares of its sides and diagonals, consists of

1) the \(n\) terms
\[-AB^{4}-BC^{4}-\ldots-MN^{4}-NA^{4}\]

2) the \(n\) terms
\[+2AB^{2}\cdot BC^{2}+2BC^{2}\cdot CD^{2}+\ldots+2MN^{2}\cdot NA^{2}+2NA^{2}\cdot AB^{2}\]
formed from each pair of successive sides,

3) \(n(n-3)\) terms, half positive and half negative. They arise from the terms of the product \((AB+BC+\ldots)(AB+BC+\ldots)\) formed from two nonadjacent sides. For since each side has \((n-3)\) other sides that are not adjacent to it, there are \(n(n-3)\) of these latter terms, or rather \(\frac{1}{2}n(n-3)\) of the form \(2\cdot ABFG\), since the \(n(n-3)\) terms are equal in pairs, like \(ABFG\) and \(FGAB\). But the symbolic form \(2\cdot ABFG\) gives rise to the two actual terms \(+2AF^{2}\cdot BG^{2}\) and \(-2AG^{2}\cdot BF^{2}\); hence, etc.

\ShortRule
\Head{\HeadMark{21-h2526}{VIII. On the Multiplication of Solid Regions}VIII. On the Multiplication of Solid Regions.}
\SecKey{21-s29}§ 29. Let the two regions to be multiplied be the tetrahedra \(ABCD\) and \(FGHI\). As we did just now for the projective product of the triangles \(ABC\) and \(FGH\), we will try to express their product in terms of the squares of the distances from the vertices of one tetrahedron to the vertices of the other.

To this end construct a parallelepiped (\Go{en-fig-MB4_691.8}{Fig. 8}) with \(DC\) as its diagonal, whose edges issuing from \(D\), \NFolio{MB4}{691}\[DF_{1},\quad DG_{1},\quad DH_{1},\]
are perpendicular to the planes
\[IGH,\quad IHF,\quad IFG,\]
and in which, conversely,
\[IF,\quad IG,\quad IH\]
will be perpendicular to
\[DG_{1}H_{1},\quad DH_{1}F_{1},\quad DF_{1}G_{1}.\]
Set
\[DF'\equiv IF\text{ and }DG'\equiv IG.\]
Then
\[DF'G'\equiv IFG,\]
and accordingly \(DH_{1}\), which is perpendicular to \(IFG\), is also perpendicular to \(DF'G'\). If we drop the perpendiculars \(AA'\) and \(BB'\) from \(A\) and \(B\) to \(DF'G'\), they are parallel to \(DH_{1}\). Thus
\[3\cdot DABH_{1}=3\cdot DA'B'H_{1}=DA'B'\cdot DH_{1},\]
and hence
\[\begin{gathered} 3\cdot DABH_{1}\cdot IFG=DA'B'\cdot DH_{1}\cdot DF'G' \\ =\underline{DAB\cdot DF'G'}\cdot DH_{1}=\underline{DAB\cdot IFG}\cdot DH_{1}. \end{gathered} \tag{\(\alpha\)}\]

\Figs{\OneFig{MB4_691.8}{8}}
If we also drop the perpendicular \(HK\) from \(H\) to \(IFG\), it is parallel to \(DH_{1}\), so \(IK\) is perpendicular to \(KH\) and \(DH_{1}\), and consequently
\[\underline{IH\cdot DH_{1}}=\underline{(IK+KH)DH_{1}}=\underline{KH\cdot DH_{1}}=KH\cdot DH_{1}.\]

Moreover, \(IH\) is perpendicular to \(DF_{1}G_{1}\), and because the parallelepiped \(DF_{1}G_{1}H_{1}\ldots C\) has been constructed with \(DC\) as its diagonal, the face diagonal \(CH_{1}\) is parallel to the plane of \(DF_{1}G_{1}\) and thus perpendicular to \(IH\). Hence
\[\underline{IH\cdot DH_{1}}=\underline{IH(DC+CH_{1})}=\underline{IH\cdot DC},\]
and so, using the preceding equation,
\[KH\cdot DH_{1}=\underline{IH\cdot DC}.\]
\NFolio{MB4}{692}Consequently
\[3\cdot IFGH\cdot DH_{1}=IFG\cdot KH\cdot DH_{1}=IFG\cdot\underline{IH\cdot DC}. \tag{\(\beta\)}\]

Combining \((\alpha)\) and \((\beta)\) gives
\[9\cdot DABH_{1}\cdot IFGH=\underline{DAB\cdot IFG}\cdot\underline{DC\cdot IH}, \tag{\(\gamma\)}\]
where the six mutually independent points \(D\), \(C\), \(I\), \(F\), \(G\), \(H\) determine the point \(H_{1}\) so that \(DH_{1}\) forms a right angle with \(IFG\) and \(CH_{1}\) with \(IH\). Now since \(DF_{1}\) is likewise perpendicular to \(IGH\) and \(CF_{1}\) to \(IF\), and likewise \(DG_{1}\) to \(IHF\) and \(CG_{1}\) to \(IG\), the formula \((\gamma)\) we found must still hold if we change \(H_{1}\), \(F\), \(G\), \(H\) first to \(F_{1}\), \(G\), \(H\), \(F\) and then to \(G_{1}\), \(H\), \(F\), \(G\). Hence we have
\[9\cdot DABF_{1}\cdot IGHF=\underline{DAB\cdot IGH}\cdot\underline{DC\cdot IF} \tag{\(\delta\)}\]
and
\[9\cdot DABG_{1}\cdot IHFG=\underline{DAB\cdot IHF}\cdot\underline{DC\cdot IG}. \tag{\(\varepsilon\)}\]

Since the parallelepiped with the three edges \(DF_{1}\), \(DG_{1}\), \(DH_{1}\) issuing from \(D\) has diagonal \(DC\), we have
\[\begin{gathered} DF_{1}+DG_{1}+DH_{1}\equiv DC, \\ \overline{DA\cdot DB\cdot DF_{1}}+\overline{DA\cdot DB\cdot DG_{1}}+\overline{DA\cdot DB\cdot DH_{1}}=\overline{DA\cdot DB\cdot DC}, \end{gathered}\]
and so by \Go{en-21-s14}{§ 14}, Addition,
\[DABF_{1}+DABG_{1}+DABH_{1}=DABC.\]
Further (\Go{en-21-s14}{§ 14}),
\[IFGH=IGHF=IHFG.\]

Adding \((\gamma)\), \((\delta)\), \((\varepsilon)\) therefore gives
\[\begin{gathered} 9\cdot DABC\cdot IFGH=9\cdot ABCD\cdot FGHI=9\cdot \Pi \\ =\underline{DAB\cdot IGH}\cdot\underline{DC\cdot IF}+\underline{DAB\cdot IHF}\cdot\underline{DC\cdot IG}+\underline{DAB\cdot IFG}\cdot\underline{DC\cdot IH}, \end{gathered} \tag{\(\zeta\)}\]
an equation that now contains only the points \(A\), \(B\), \(C\), \(D\), \(F\), \(G\), \(H\), \(I\).

But by \Go{en-21-s26}{§ 26},
\[\begin{gathered} 16\cdot \underline{DAB\cdot IGH}=(DA+AB+BD)(IG+GH+HI) \\ =DAIG+DAGH+\ldots \\ =DI^{2}\cdot AG^{2}-DG^{2}\cdot AI^{2}+DG^{2}\cdot AH^{2}-DH^{2}\cdot AG^{2}+\ldots, \end{gathered}\]
and by \Go{en-21-s21}{§ 21}, 4,
\[2\cdot \underline{DC\cdot IF}=DF^{2}+CI^{2}-DI^{2}-CF^{2},\]
etc. Consequently \NFolio{MB4}{693}\[\begin{gathered} 288\cdot \Pi \\ =(DI^{2}\cdot AG^{2}-DG^{2}\cdot AI^{2}+DG^{2}\cdot AH^{2}-DH^{2}\cdot AG^{2}+\cdots)(DF^{2}+CI^{2}-DI^{2}-CF^{2}) \\ +(DI^{2}\cdot AH^{2}-DH^{2}\cdot AI^{2}+DH^{2}\cdot AF^{2}-DF^{2}\cdot AH^{2}+\cdots)(DG^{2}+CI^{2}-DI^{2}-CG^{2}) \\ +(DI^{2}\cdot AF^{2}-DF^{2}\cdot AI^{2}+DF^{2}\cdot AG^{2}-DG^{2}\cdot AF^{2}+\cdots)(DH^{2}+CI^{2}-DI^{2}-CH^{2}). \end{gathered}\]
We see from this \emph{that the product \(\Pi\) of two tetrahedra can indeed be expressed as an integral rational function of the squares of the distances from the vertices of one tetrahedron to those of the other, since \(288\cdot \Pi\) consists of terms each of which is a product of three of these squares}.

\SecKey{21-s30}§ 30. We will first expand only those terms that connect the vertices \(A\), \(B\), \(C\) of one tetrahedron with the vertices \(F\), \(G\), \(H\) of the other and in which the vertices \(D\) and \(I\) do not occur. We will denote this aggregate of terms by \(ABCFGH\). Omitting the terms containing \(D\) and \(I\) reduces
\[\begin{aligned} 16\cdot \underline{DAB\cdot IGH}&\text{ to }ABGH=AG^{2}\cdot BH^{2}-AH^{2}\cdot BG^{2}, \\ 2\cdot \underline{DC\cdot IF}&\text{ to }-CF^{2}, \\ 16\cdot \underline{DAB\cdot IHF}&\text{ to }ABHF=AH^{2}\cdot BF^{2}-AF^{2}\cdot BH^{2}, \\ 2\cdot \underline{DC\cdot IG}&\text{ to }-CG^{2}, \\ 16\cdot \underline{DAB\cdot IFG}&\text{ to }ABFG=AF^{2}\cdot BG^{2}-AG^{2}\cdot BF^{2}, \\ 2\cdot \underline{DC\cdot IH}&\text{ to }-CH^{2}. \end{aligned}\]

With this we have
\[\begin{aligned} ABCFGH&=(AH^{2}\cdot BG^{2}-AG^{2}\cdot BH^{2})\cdot CF^{2} \\ &+(AF^{2}\cdot BH^{2}-AH^{2}\cdot BF^{2})\cdot CG^{2} \\ &+(AG^{2}\cdot BF^{2}-AF^{2}\cdot BG^{2})\cdot CH^{2}. \end{aligned} \tag{\(\eta\)}\]

Thus
\[288\cdot ABCD\cdot FGHI=ABCFGH+\ldots,\]
where \(+\ldots\) stands for the aggregate of all the remaining combinations of a triangle of the tetrahedron \(ABCD\) with a triangle of the other tetrahedron \(FGHI\). We can therefore separate the individual combinations by vertical bars and list the three vertices of each triangle in such an order \NFolio{MB4}{694}that for each of the two tetrahedra the senses thus expressed for its four triangles agree. Combining each of the triangles
\[ABC,\quad BDC,\quad CDA,\quad DBA\]
with each of the triangles
\[FGH,\quad GIH,\quad HIF,\quad IGF,\]
we can write
\[\begin{gathered} 288\cdot ABCD\cdot FGHI \\ =ABCFGH|ABCGIH|ABCHIF|ABCIGF|BDCFGH|BDCGIH|\ldots \end{gathered}.\]

To determine the signs of these combinations, consider that in the same way we must have
\[288\cdot ABCD\cdot GIHF=ABCGIH+\ldots\]
and
\[288\cdot BDCA\cdot FGHI=BDCFGH+\ldots.\]
But for the tetrahedra we have
\[GIHF=-FGIH=+FGHI\]
and
\[BDCA=-ABDC=+ABCD.\]

In the equation that is to express the value of \(288\cdot ABCD\cdot FGHI\) in terms of combinations of triangles, we must therefore take the terms \(ABCGIH\) and \(BDCFGH\) with the same sign as the term \(ABCFGH\). We can easily see that the same holds for the remaining terms of the equation, which we can therefore express symbolically as follows, much like the projective product of two triangles:
\[\begin{gathered} 288\cdot ABCD\cdot FGHI \\ =(ABC+BDC+CDA+DBA)(FGH+GIH+HIF+IGF). \end{gathered} \tag{\(\vartheta\)}\]

All that remains is to expand the right-hand side of this equation by ordinary multiplication into its 16 terms \(ABCFGH\), \(ABCGIH\), \(\ldots\), \(DBAIGF\), to substitute for the first of them its value given directly by \((\eta)\), and for each of the others its value taken from \((\eta)\) by suitably interchanging the letters.

\Sp{Addition}. The function \(ABCFGH\) has the following properties. If the two triples \(ABC\) and \(FGH\) are interchanged without changing the cyclic order of either, \NFolio{MB4}{695}the function remains unchanged, even in sign. If the cyclic order of either triple is reversed, however, the function changes sign, though its magnitude stays the same.

\SecKey{21-s31}§ 31. If we let the vertices of the tetrahedron \(FGHI\) coincide with the respective vertices of the tetrahedron \(ABCD\), expanding the formula \((\vartheta)\) gives the value of the \Sp{square of the tetrahedron} \(ABCD\), \Sp{expressed in terms of its edges}. We have
\[\begin{gathered} 288\cdot ABCD^{2} \\ =(ABC+BDC+CDA+DBA)(ABC+BDC+CDA+DBA) \\ =ABCABC+BDCBDC+CDACDA+DBADBA \\ +2ABCBDC+2ABCCDA+2ABCDBA \\ +2BDCCDA+2BDCDBA+2CDADBA. \end{gathered}\]

Set the edges of the tetrahedron
\[\begin{aligned} DA&=a, & DB&=b, & DC&=c, \\ BC&=a', & CA&=b', & AB&=c'. \end{aligned}\]
Then expanding the functions \(ABCABC\), \(\ldots\) by \((\eta)\) gives
\[\begin{aligned} ABCABC&=-2AB^{2}\cdot BC^{2}\cdot CA^{2}=-2a'^{2}b'^{2}c'^{2}, \\ BDCBDC&=-2BC^{2}\cdot DB^{2}\cdot DC^{2}=-2a'^{2}b^{2}c^{2}, \\ CDACDA&=-2DA^{2}\cdot CA^{2}\cdot DC^{2}=-2a^{2}b'^{2}c^{2}, \\ DABDAB&=-2DA^{2}\cdot DB^{2}\cdot AB^{2}=-2a^{2}b^{2}c'^{2}, \\ 2ABCBDC&=2BC^{2}(DB^{2}\cdot CA^{2}+AB^{2}\cdot DC^{2}-DA^{2}\cdot BC^{2}) \\ &=2a'^{2}(b^{2}b'^{2}+c^{2}c'^{2}-a^{2}a'^{2}), \\ 2ABCCDA&=2CA^{2}(AB^{2}\cdot DC^{2}+DA^{2}\cdot BC^{2}-DB^{2}\cdot CA^{2}) \\ &=2b'^{2}(c^{2}c'^{2}+a^{2}a'^{2}-b^{2}b'^{2}), \\ 2ABCDBA&=2BA^{2}(DA^{2}\cdot BC^{2}+DB^{2}\cdot CA^{2}-DC^{2}\cdot AB^{2}) \\ &=2c'^{2}(a^{2}a'^{2}+b^{2}b'^{2}-c^{2}c'^{2}), \\ 2BDCCDA&=2DC^{2}(DA^{2}\cdot BC^{2}+DB^{2}\cdot CA^{2}-DC^{2}\cdot AB^{2}) \\ &=2c^{2}(a^{2}a'^{2}+b^{2}b'^{2}-c^{2}c'^{2}), \\ 2BDCDBA&=2DB^{2}(DC^{2}\cdot AB^{2}+DA^{2}\cdot BC^{2}-DB^{2}\cdot CA^{2}) \\ &=2b^{2}(c^{2}c'^{2}+a^{2}a'^{2}-b^{2}b'^{2}), \\ 2CDADBA&=2DA^{2}(DB^{2}\cdot CA^{2}+DC^{2}\cdot AB^{2}-DA^{2}\cdot BC^{2}) \\ &=2a^{2}(b^{2}b'^{2}+c^{2}c'^{2}-a^{2}a'^{2}). \end{aligned}\]

\NFolio{MB4}{696}Adding these equations gives
\[\begin{gathered} 144\cdot ABCD^{2} \\ \begin{aligned} &=-a'^{2}b'^{2}c'^{2}-a'^{2}b^{2}c^{2}-a^{2}b'^{2}c^{2}-a^{2}b^{2}c'^{2} \\ &+(a^{2}+a'^{2})(b^{2}b'^{2}+c^{2}c'^{2}-a^{2}a'^{2}) \\ &+(b^{2}+b'^{2})(c^{2}c'^{2}+a^{2}a'^{2}-b^{2}b'^{2}) \\ &+(c^{2}+c'^{2})(a^{2}a'^{2}+b^{2}b'^{2}-c^{2}c'^{2}), \end{aligned} \end{gathered}\]
or
\[\begin{gathered} 144\cdot ABCD^{2} \\ \begin{aligned} &=a^{2}a'^{2}(b^{2}+b'^{2}+c^{2}+c'^{2}-a^{2}-a'^{2}) \\ &+b^{2}b'^{2}(c^{2}+c'^{2}+a^{2}+a'^{2}-b^{2}-b'^{2}) \\ &+c^{2}c'^{2}(a^{2}+a'^{2}+b^{2}+b'^{2}-c^{2}-c'^{2}) \\ &-a'^{2}b'^{2}c'^{2}-a'^{2}b^{2}c^{2}-a^{2}b'^{2}c^{2}-a^{2}b^{2}c'^{2}, \end{aligned} \end{gathered},\]
an equation that agrees, as it should, with the one \Sp{Carnot} gives in his \emph{Geometrie der Stellung}\Qm{46}\Qt{46}{``Geometry of Position''}, vol. II, p. 263.

\SecKey{21-s32}§ 32. The expansions in \Go{en-21-s29}{§§ 29} and \Go{en-21-s30}{30} show how to determine the product of two tetrahedra, so we can now easily carry out the \Sp{multiplication of a tetrahedron} \(ABCD\) \Sp{by a polyhedron with triangular faces}. Let \(GH\) be an edge of the polyhedron and \(FGH\), \(HGI\) its faces meeting at \(GH\). Draw lines from an arbitrary point \(N\) to all the vertices of the polyhedron. Then the product sought is
\[ABCD\cdot(\ldots+NFGH+NHGI+\ldots),\]
so if we set \(ABCD=T\) and the polyhedron \(=P\), then
\[\begin{gathered} 288\cdot T\cdot P= \\ \ldots+288\cdot ABCD\cdot NFGH+288\cdot ABCD\cdot NHGI+\ldots \\ =(ABC+BDC+CDA+DBA)\cdot\left\{\begin{matrix} \hdotsfor{1} \\ +FGH+NHG+NFH+NGF \\ +HGI+NIG+NHI+NGH \\ \hdotsfor{1} \end{matrix}\right\}. \end{gathered}\]

But we can omit from the second factor of this product all triangles that have \(N\) as one of their vertices. For example,
\[ABC(NHG+NGH)=ABCNHG+ABCNGH=0,\]
since of these two functions \(AB\ldots G\) and \(AB\ldots H\), the second is formed from the first by reversing the cyclic order of its triple \(NHG\) to \(NGH\) (\Go{en-21-s30}{§ 30}, Addition). Likewise
\[BDC(NHG+NGH)=0,\]
\NFolio{MB4}{697}etc. The term \(NFH\) of the second factor of the product drops out in the same way. For if the triangle \(FHK\) meets the edge \(FH\) of the polyhedron alongside the triangle \(FGH\), then the additional triangle requires the tetrahedron \(NFHK\) in the expression for the volume of the polyhedron, and this tetrahedron in turn requires the term \(NHF\) in the second factor of the product in question, and so on.

The value of the product thus reduces to
\[\begin{gathered} 288\cdot T\cdot P= \\ (ABC+BDC+CDA+DBA)(\ldots+FGH+HGI+FHK+\ldots), \end{gathered}\]
which can be expanded further by \Go{en-21-s30}{§ 30}.

Finally, we can express the \Sp{product of two polyhedra with triangular faces} \(P\) and \(Q\) in general in the same way. Namely,
\[288\cdot P\cdot Q=288\cdot\Sigma MABC\cdot\Sigma NFGH,\]
where for \(ABC\) we take in turn all the bounding triangles of \(P\), and for \(FGH\) all the bounding triangles of \(Q\), while \(M\) and \(N\) are two arbitrary points to which we refer the vertices of \(P\) and \(Q\), respectively. If \(P\) is bounded by the triangles \(\ldots\), \(ABC\), \(CBD\), \(ACE\), \(\ldots\) and \(Q\) by the triangles \(\ldots\), \(FGH\), \(HGI\), \(FHK\), \(\ldots\), we therefore have
\[\begin{gathered} 288\cdot P\cdot Q \\ =(\cdots+ABC+CBD+ACE+\cdots)(\cdots+FGH+HGI+FHK+\cdots). \end{gathered}\]

If \(Q\) is identical with \(P\), we get from this
\[\begin{gathered} 288\cdot P^{2}=(\cdots+ABC+CBD+ACE+\cdots)^{2} \\ =\cdots+ABCABC+CBDCBD+\cdots+2ABCCBD+2ABCACE+\cdots, \end{gathered}\]
and so, by expanding these functions according to \Go{en-21-s30}{§ 30}, the \Sp{square of the volume of a polyhedron with triangular faces}, expressed in terms of its edges.

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{22}{By Curt Reinhardt}
\UnitStart{22}{No. 22}{22. Origin of the writings, by C. Reinhardt}
\Source{\emph{Gesammelte Werke}~IV (1887), pp.~699--728}
\PaperTitle{\NFolio{MB4}{699}III. On When Möbius's Most Important Writings and Papers Were Written and How They Are Related}
\Center{[by Dr. \Sp{Curt Reinhardt}].}
\NFolio{MB4}{701}Until a few years ago the manuscripts that make up \Sp{Möbius's scientific papers left at his death} were in the possession of his sons, Professor Dr. \Sp{Theodor Möbius} in Kiel and Senior School Councilor Dr. \Sp{Paul Möbius} in Gotha. With a readiness that deserves our thanks, they made the manuscripts available for the edition of their father's collected works. Once arranged and catalogued, the manuscripts will be kept permanently in the archives of the University Observatory in Leipzig and, together with this edition of \Sp{Möbius}'s collected works, will form an important source for historians of nineteenth-century mathematics.

The first aim in sorting through the manuscripts was to order them so that we could gain a clear picture of the whole of \Sp{Möbius}'s scientific activity. The papers left at his death were generally well preserved, and their completeness, too, made this aim seem attainable. It was entirely in \Sp{Möbius}'s character to take care to keep his drafts, and after his death his sons, out of reverence for the work their father had devoted to science, likewise made sure that no sheet bearing his handwriting was destroyed.

The oldest surviving manuscripts date from \Sp{Möbius}'s schooldays in Pforta (1803--1809). They interest us only insofar as they show how he turned to mathematics out of inclination even at this stage of his studies. Scripta, elegies, and Commentationes of the kind produced in the course of instruction at a princely school alternate in these diaries with mathematical problems, especially from the analytic theory of conic sections, where \Sp{Wolf's} Anfangsgründe der Mathematik served as his guide.

\NFolio{MB4}{702}The papers left at his death tell us neither how nor to what extent \Sp{Möbius} pursued his studies under \Sp{Moritz v. Prasse} and \Sp{Mollweide} in Leipzig. When he returned to his mother in Naumburg in May 1813 after completing his studies in Leipzig, plundering French soldiers broke open his trunks and stole their contents. As we can read in some drafts of letters to \Sp{Mollweide} and \Sp{Prasse} found among his papers, all his books and manuscripts were lost in this incident.

The scientific papers proper contain \Sp{Möbius}'s handwritten notes from 1813 on, when he went to Göttingen to complete his studies under \Sp{Gauss}. These manuscripts have been arranged in 8 sections of varying size, containing

A. 11 scientific diaries from the years 1818--1865, designated \(\mathrm{D}_{1}\), \(\mathrm{D}_{2}\), \(\ldots\) \(\mathrm{D}_{11}\)\Fn{These little volumes marked D were already mentioned in the preliminary remarks to the papers from the author's estate in vol. 2 of the Works.},

B. the outlines and drafts of those publications by \Sp{Möbius} that were included in the collected works,

C. the notebooks for lectures in mathematics, astronomy, and mechanics,

D. handwritten records of astronomical observations and calendar manuscripts,

E. commentaries on the more important works of the mathematical literature,

F. official and biographical material,

G. a collection of letters from and to \Sp{Möbius},

H. miscellaneous material.

Most of the letters addressed to \Sp{Möbius} in section G had been given to the University Observatory for safekeeping some time before. The thought that these letters would be worth considerably more if they were joined by \Sp{Möbius}'s handwritten replies led me to collect those replies, in the original or in copies, wherever this was still possible. I did in fact succeed in many cases\Fn{For their willingness to make available the letters from \Sp{Möbius} to \Sp{Ernst Apelt}, \Sp{Baltzer}, \Sp{Gauss}, \Sp{Gerling}, \Sp{Grassmann}, and \Sp{W. Weber}, I feel bound to express here too my very special thanks to Professor \Sp{Apelt} in Weimar, Professor \Sp{Baltzer}, Professor \Sp{Schering}, Professor \Sp{E. Hess}, Dr. \Sp{H. Grassmann} in Halle, and Professor \Sp{W. Weber}. Unfortunately, I was unable to obtain the letters to Baron \Sp{v. Lindenau}, \Sp{Möbius}'s friend and patron, to whom he often reported on his work at length.}. In a few instances it was also possible \NFolio{MB4}{703}to pick out drafts of \Sp{Möbius}'s letters from the manuscripts and add them to the collection of letters.

Apart from the letters, anything that could not be put into sections A through F has been collected in section H. At his desk, besides his slate, \Sp{Möbius} used to take whatever blank paper lay to hand, receipts, forms, envelopes, and so on, for his calculations and drafts. It was not always possible to find out which manuscript these belonged to.

In looking through the manuscripts left by any author important to the development of science, the first question that attracts the most interest is whether any unpublished manuscripts can be found among their papers. The discoveries made among \Sp{Möbius}'s papers have been presented in vols. II and IV of the Works. Although those papers from the author's estate were still a long way from the finish with which \Sp{Möbius} usually sent his papers out into the world, it nevertheless seemed right to print them in the collected works. They can do much to fill out the picture of \Sp{Möbius}'s scientific activity, and he himself had prepared their publication, as can be shown for several of them. Apart from these, no manuscripts were found whose form and content would have justified publication.

Since the importance of \Sp{Möbius}'s achievements for the development of mathematics in the nineteenth century has already been described authoritatively in the first volume, this report can only deal with historical questions about when the writings and papers brought together in the collected works were composed and how they are related. The preliminary remarks attached to the individual papers from the author's estate have, of course, already covered some of the material that belongs here. A few points important to the history of mathematics will be discussed in particular detail below.

In 1813, after finishing his studies in Leipzig, \Sp{Möbius} went to Göttingen intending, as he writes to \Sp{Mollweide}, to deepen his knowledge of theoretical astronomy under \Sp{Gauss}. \NFolio{MB4}{704}That is indeed the chief subject of the two extensive manuscripts that can be identified with certainty as dating from his Göttingen period. One is a diary headed ``\Sp{Quodlibet Mathematicum, Gottingae 1813},''\Qm{47}\Qt{47}{``Mathematical Miscellany, Göttingen 1813''} and the other a notebook that \Sp{Möbius} kept in the winter semester of 1813/14 from \Sp{Gauss}'s lectures on practical astronomy, containing chiefly the theory of interpolation. At \Sp{Gauss}'s request he also undertook extensive computations on Pallas and Juno, the results of which appeared in vol. 28 of \Sp{Zach's} \emph{Monatlicher Correspondenz}. Yet what did more than anything else for \Sp{Möbius}'s mathematical education, as he himself says in the letter congratulating \Sp{Gauss} on the fiftieth anniversary of his doctorate, was the instruction his deeply revered teacher gave him in person. It was also this teacher who gave him the subject for several of his first writings. The mathematical specimen that \Sp{Möbius} had to submit as a recipient of the Kregel scholarship and that bears the title ``\emph{De computandis occultationibus fixarum per planetas}''\Qm{48}\Qt{48}{``On Calculating Occultations of Fixed Stars by Planets''} (W. vol. IV, pp. 343--379) was in fact written only in 1814, in Halle, but it grew directly out of a personal suggestion from \Sp{Gauss}. \Sp{Möbius} sent the first version of this study, written in German, to \Sp{Gauss} on December 29, 1814, hoping to receive from him, before putting the finishing touches to it, the information and instruction about his work that he had promised. \Sp{Gauss} granted this request, and the paper, drawing on his remarks about occultation calculations, appeared in the first half of September 1815 in the form in which it was reprinted in vol. 4 of the collected works.

That same work also led \Sp{Möbius} to his habilitation thesis, which he published as early as the spring of 1815. The fourth-degree equation, cast in trigonometric form, on which the solution of the problem of stellar occultations by planets is based (Works, vol. IV, ``\emph{De computandis occultationibus} etc.,''\Qm{49}\Qt{49}{``On Calculating Occultations''} \Go{en-4-s10}{§ 10}), led him to investigate trigonometric equations in general. The paper ``\emph{De peculiaribus quibusdam aequationum trigonometricarum affectionibus disquisitio analytica}''\Qm{50}\Qt{50}{``An Analytical Investigation of Certain Peculiar Properties of Trigonometric Equations''} (W. vol. IV, pp. 387--415) is the fruit of these investigations. It was thus also written in 1814, when \Sp{Möbius} held the post of teacher of mathematics and physics at the Pädagogium in Halle.

Earlier in origin than either of these two writings is the paper ``\emph{De minima variatione azimuthi stellarum \NFolio{MB4}{705}circulos parallelos uniformiter describentium commentatio}''\Qm{51}\Qt{51}{``On the Minimum Variation of Azimuth for Stars Moving Uniformly Along Parallel Circles''} (W. vol. IV, pp. 417--434), with which \Sp{Möbius} took up the extraordinary professorship of astronomy in Leipzig on May 1, 1816. Already on the first leaves of the Göttingen diary from 1813 mentioned above, ``\Sp{Quodlibet Mathematicum},'' we find investigations ``on the fastest and slowest change of azimuth,'' and it is clear beyond doubt from this manuscript that a suggestion from \Sp{Gauss} prompted him to write that paper.

The same diary goes on, following a note on \Sp{Gauss}'s independent inversion of series, to state clearly the problem whose solution \Sp{Möbius} gave only in 1831, in the paper ``\emph{Ueber eine besondere Art der Umkehrung der Reihen}'' in vol. 9 of \Sp{Crelle's} Journal (Works, vol. IV, pp. 589--612).

Thus in all respects \Sp{Möbius}'s scientific activity initially had its roots in the ideas \Sp{Gauss} suggested to him. He had also recognized \Sp{Möbius}'s exceptional mathematical talent and secured his pupil's entry into academic life, where alone his creative abilities could develop freely. As soon as news came of \Sp{Prasse}'s death, \Sp{Gauss} urged his young friend to apply for the vacant professorship of mathematics in Leipzig. But \Sp{Mollweide} had already beaten him to it, and with \Sp{Gauss}'s recommendations to support him, he managed to secure only the extraordinary professorship of astronomy and the post of observer in Leipzig. Later \Sp{Möbius} owed several further improvements in his position to recommendations from \Sp{Gauss}. It was also at \Sp{Gauss}'s proposal that he was named a corresponding member of the Göttingen Society of Sciences. For his part, \Sp{Möbius} never ceased to feel heartfelt gratitude to his much revered teacher, whom he honors in a letter to \Sp{Gerling} with the fine epithet ὁ πάνυ\Qm{52}\Qt{52}{``the great one''}, both for his instruction and for the goodwill he continued to show him. He often and gladly called himself his pupil, and he never failed to send him the fruits of his intellect regularly as visible signs of his gratitude, with expressions of deeply felt respect and admiration. The copies of the letters to \Sp{Gauss} preserved among his papers bear heartening witness to the great pupil's love for the still greater master.

And yet we cannot call \Sp{Möbius} a pupil of \Sp{Gauss} in the strict sense. In the first years of his independent work \Sp{Möbius} did, as we have seen, still draw on \NFolio{MB4}{706}his Göttingen studies, but his originality kept Gauss's ideas from developing further in his own work to the point of determining the course of his investigations. From the first, \Sp{Möbius} turned to geometry in his independent work.

Remarkably, the subject he had in view in his first purely geometric investigations is not far removed from the one his last publications address, the determination of the area of polygons and the volume of polyhedra. In the course of 1816 we see \Sp{Möbius} working on the problem of finding the radius of a circle and the area of a polygon inscribed in or circumscribed about it, given the sides of the polygon. From the start he also considers polygons whose perimeters cross themselves, and already in manuscripts from 1816 we find the general definition of the area of such an unusual polygon stated exactly as \Sp{Möbius} first gave it in his barycentric calculus, \GoV{I}{en-1.2-s165}{§ 165}, note. \Sp{Möbius} had already found in 1816 the essential results of his paper on ``\emph{Vielecke im Kreise}'' (W. vol. I, pp. 405--428), which appeared in 1828 in vol. 3 of \Sp{Crelle's} Journal. Thus, although one is bound to infer from a remark by \Sp{Crelle} (W. vol. I, p. 407) that the problem posed in vol. 2 of that journal first prompted the investigations, it merely gave him the external impetus to prepare the investigations he had made in earlier years for publication.

Although \Sp{Möbius} had already been appointed observer in the spring of 1816, he was unable to start work at once as a practical astronomer. The necessary reconstruction of the observatory was not completed until 1821. This period of involuntary leisure proved decisive for his mathematical studies. It was during this period that all the fundamental ideas that finally led to the writing of the ``\emph{Barycentrischen Calculs}'' (W. vol. I, pp. 1--388) gradually took shape.

As to when this major work by \Sp{Möbius}, which appeared in print only in 1827, was written, the geometric appendix (W. vol. I, pp. 389--398) to the short work ``\emph{Beobachtungen auf der Königlichen Universitätssternwarte zu Leipzig}''\Qm{53}\Qt{53}{``Observations at the Royal University Observatory in Leipzig''} (W. vol. IV, pp. 441--476), published in 1823, had until now only allowed us to surmise that in that year \Sp{Möbius} had already found his barycentric method \NFolio{MB4}{707}and was considering the theory of relationships between figures. The papers left at his death allow us to be more precise. As \Sp{Möbius} says in a surviving unpublished draft, he took the somewhat surprising step of appending purely geometric problems to a work on astronomy because he wanted to show publicly that he had not let his time free from official duties during the rebuilding of the observatory pass without using it for science. He reports that \Sp{already in the first years of his stay in Leipzig} he had been trying to look at the concept of the center of gravity, which had arisen in mechanics, from a purely mathematical standpoint and thus to transplant it into mathematics, specifically into geometry. All that survives of these attempts is a few leaves grown rather brittle with age, which to all appearances record \Sp{Möbius}'s first ideas about using the concept of the center of gravity in geometry, and which their author probably deemed worth keeping for that very reason. Such reverent care for the leaves from which the barycentric algorithm emerged seems quite plausible in \Sp{Möbius}'s case. After all, as we read in one place in the manuscripts, it was ``out of gratitude to mechanics,'' whose concept of the center of gravity had given the first impetus to his barycentric method, that he could not bring himself to follow \Sp{Carnot} and \Sp{L'Huilier} in calling the geometric center of gravity, stripped of all mechanical properties, the point of mean distances.

The view that these leaves, whose contents are given below for their historical interest, date from \Sp{before} 1818 finds solid support in the fact that \Sp{Möbius} does not yet use the principle of signs for segments in these notes.

``Draw straight lines through the point \(Z\) (\Go{en-fig-MB4_707.1}{Fig. 1}) in the triangle \(ABC\) to its vertices. Let them meet the sides at \(A'\), \(B'\), \(C'\).

\Figs{\OneFig{MB4_707.1}{1}}
Let
\[BA':A'C=c:b. \tag{1}\]

Let \(B\) be the center of gravity of a system of \(b\) points and \(C\) the center of gravity of a system of \(c\) points. Then \(A'\) is the common \NFolio{MB4}{708}center of gravity of the two systems, and we can think of \(b+c\) points as gathered there.

Let also
\[AB':B'C=c:a. \tag{2}\]
Let \(A\) be a point of weight \(a\), so that \(B'\), the center of gravity of \(A\) and \(C\), is a point of weight \((c+a)\). The center of gravity of \(A\), \(B\), and \(C\) must therefore lie both on \(AA'\) and on \(BB'\), and is thus none other than \(Z\). So
\[AZ:A'Z=b+c:a \tag{3}\]
and
\[BZ:B'Z=a+c:b. \tag{4}\]
But the center of gravity of \(A\), \(B\), \(C\) must also lie on the line joining the center of gravity of \(A\) and \(B\) to \(C\). This line must pass through \(Z\) and is therefore \(CC'\), so \(C'\) is the center of gravity of \(A\) and \(B\). Hence
\[BC':AC'=a:b \tag{5}\]
and
\[CZ:C'Z=a+b:c. \tag{6}\]
Draw \(B'C'\), which cuts \(AA'\) at \(A''\), and consider the triangle \(ABB'\), where \(A\) is a point of weight \(a\), \(B\) a point of weight \(b\), and \(B'\) a point of weight \((a+c)\). The center of gravity of \(A\), \(B\), \(B'\) therefore lies on \(AZ\) and \(B'C'\), so it is \(A''\). And since \(C'\) is a point of weight \((a+b)\) and \(Z\) a point of weight \((a+b+c)\), we have
\[AA'':ZA''=a+b+c:a \tag{7}\]
and
\[C'A'':B'A''=a+c:a+b. \tag{8}\]
Drawing the lines \(C'A'\) and \(A'B'\) gives similar proportions. Eliminating \(a\), \(b\), \(c\) from these ratios gives a wealth [of relations] among the lines of the figure alone. Among other things, the line \(AA'\) is cut in harmonic proportion. For we have
\[AZ:A'Z=b+c:a,\]
and so
\[AA':A'Z=a+b+c:a=AA'':A''Z.\text{«}\]

Möbius uses the same procedure to prove the theorem:

``If we draw the straight lines \(CA\), \(CD\), \(CE\), \(CB\) from \(C\) (\Go{en-fig-MB4_708.2}{Fig. 2}) to the points of a harmonically divided line \(ADEB\), the straight line \(AB'\) is also divided harmonically at \(D'\) and \(E'\). Set
\[AE:EB=b:a\]
and take \(A\) to be a point of weight \(a\) and \(B\) a point of weight \(b\). Then \(E\) is the center of gravity \NFolio{MB4}{709}of \(A\) and \(B\) and therefore has weight \((a+b)\). Now
\[AD:DE=AB:BE=a+b:a,\]
so \(D\) is the center of gravity of weight \((2a+b)\) between \(A\) of weight \(a\) and \(E\) of weight \((a+b)\). Let also
\[CB':BB'=b:c.\]
Let \(C\) be a point of weight \(c\). Then \(B'\) is the center of gravity of \(B\) and \(C\), and \(E'\) the center of gravity of \(A\), \(B\), \(C\), so
\[AE':B'E'=b+c:a.\]
It is also easy to see that \(D'\) is the center of gravity of \(A\), \(E\), \(C\), so
\[AD':E'D'=a+b+c:a=AB':B'E',\]
q. e. d.''

\Figs{\OneFig{MB4_708.2}{2}}
That is what those leaves contain. Seeing how easily he could prove geometric theorems in this way with the help of the center of gravity, \Sp{Möbius} was moved to devise an algorithm for his investigations. We can determine with certainty from the manuscripts when he invented it. The draft of the letter with which \Sp{Möbius} dedicated his first book to Baron \Sp{von Lindenau} in 1827 has survived among the papers he left. He writes there of his barycentric calculus:

``The first ideas for it took shape in my mind in the years 1818--1819, when the observatory was not yet set up and I therefore had more time to spare for other pursuits. Later on my official duties in astronomy often interrupted this work, and so it could advance only slowly. Only in the last few years, since \Sp{Mollweide's} death, did I work eagerly to bring the book to completion, because I flattered myself with the hope that by offering this proof of whatever abilities I might have, I would be given the vacant professorship of mathematics.''

The manuscripts give a clear picture of how \Sp{Möbius} gradually developed his barycentric method from 1818 on and adapted it for use in analytic geometry. As already mentioned, when doing scientific work \Sp{Möbius} would first use whatever blank sheet was at hand to jot down his ideas and calculations, and then each day write up the results in a diary, for the first time in a connected account. This is how the eleven diaries \(\mathrm{D}_{1}\), \(\mathrm{D}_{2}\), \(\ldots\) \(\mathrm{D}_{11}\) mentioned above came to be written between 1818 and 1865. They bear witness to the progress of the preparatory work for all the larger and more important books and papers. Of these \NFolio{MB4}{710}diaries, \(\mathrm{D}_{1}\) (274 pages) and \(\mathrm{D}_{2}\) (181 pages) deal exclusively with the barycentric calculus. \(\mathrm{D}_{1}\) covers the investigations from 1818 to 1821, and \(\mathrm{D}_{2}\) those from 1822--1824. The diary \(\mathrm{D}_{1}\) begins by using barycentric coordinates to determine the position of a point on a straight line relative to two fundamental points and in a plane relative to three fundamental points. It then shows that this new method of analytic geometry applies to the principal problems about straight lines and conic sections, and investigates its connection with the method of parallel coordinates. In \(\mathrm{D}_{1}\) we also find the foundations for the theory of relationships between plane figures and figures in space, in particular the theory of affinity and collineation, the algorithm of cross-ratios, and the theory of geometric nets. Finally, we find the extension of the barycentric calculus to figures in space and its application to the analytic treatment of surfaces of the second order and space curves of double curvature. We can therefore rightly say that the new ideas that give \Sp{Möbius}'s barycentric calculus its distinctive character were already fully formed in 1821, and we must count that year as the true year of the work's birth. In fact, \Sp{Möbius} was already thinking of publishing his new methods and discoveries in book form, as we can see from a few drafts for a preface and introduction in \(\mathrm{D}_{1}\). The completion of the observatory's reconstruction and the demands of his duties as a practical astronomer kept \Sp{Möbius} from doing so for the time being, and he contented himself with working out some parts of his geometric investigations in greater detail, as we can see from the diary \(\mathrm{D}_{2}\). He attached special importance to developing the theory of geometric relationships, which he himself later called the chief merit of his work.

During 1825 and 1826 \Sp{Möbius} put the results he had worked out in \(\mathrm{D}_{1}\) and \(\mathrm{D}_{2}\) into systematic order. Only a few leaves of this version remain. A second revision made the work ready for printing. Apart from a few sheets and the plates of figures neatly drawn by \Sp{Möbius} himself, it evidently fell victim to the typesetter. At the beginning of February 1827 the barycentric calculus came off the press.

Reviews of it appeared in the \emph{Leipziger Literaturzeitung} (1827, Nos. 219 and 220) by an anonymous author, and in the \emph{Jahrbüchern für wissenschaftliche Kritik} (1828, Nos. 21 \NFolio{MB4}{711}to 24) by \Sp{Spehr}. \Sp{Gauss}, too, had given \Sp{Möbius} hope, as can be seen from one of his letters, that he himself would provide a notice of the new work in the Göttinger Nachrichten. So \Sp{Möbius} writes to \Sp{Gauss} on December 2, 1827, on learning that he had spoken favorably about his book:

``In particular, it is not so much the barycentric calculus itself as the theory of relationships on which I would like to hear your opinion, because I believe that, of whatever new things the book may contain, the general theorems that follow from the relationships concerning the various kinds of relations that can hold between the parts of a figure are the most likely to be of some use to science.''

\Sp{Gauss} did not carry out his intention. Only in 1843, in a letter to \Sp{Schumacher} (cf. Works, vol. I, p. \Name{xii}), did he discuss the significance and value of the barycentric algorithm in more detail.

For its historical interest, let me also mention a fact that seems to have gone unnoticed until now. Some time before \Sp{Möbius}, F. A. \Sp{Förstemann}, a teacher at the Danzig Gymnasium, had also used the concept of the center of gravity in geometric investigations, in his inaugural dissertation ``\emph{Theoriae punctorum centralium primae lineae, Halae} 1817''\Qm{54}\Qt{54}{``First Outlines of the Theory of Central Points, Halle''}\Fn{What is distinctive about \Sp{Förstemann's} paper is its solution of the following problems (expressed in the notation of the barycentric calculus). \NPar Given, with respect to the three fundamental points \(A'\), \(A''\), \(A'''\), the points \(B'\), \(B''\), \(B'''\) and \(C\) by their expressions
\[\EqKey{en-eq-2594-1}B'\equiv\beta'A'+\beta''A''+\beta'''A''', \tag{1}\]
\[\EqKey{en-eq-2594-2}B''\equiv\gamma'A'+\gamma''A''+\gamma'''A''', \tag{2}\]
\[\EqKey{en-eq-2594-3}B'''\equiv\delta'A'+\delta''A''+\delta'''A''', \tag{3}\]
\[\EqKey{en-eq-2594-4}C\equiv n'A'+n''A''+n'''A''', \tag{4}\]
we are to find the expression for the point \(C\) when \(B'\), \(B''\), \(B'''\) are chosen as fundamental points, that is,
\[\EqKey{en-eq-2594-5}C\equiv p'B'+p''B''+p'''B'''. \tag{5}\]
\NPar Conversely, we are to find expression \Go{en-eq-2594-4}{(4)} from \Go{en-eq-2594-1}{(1)}, \Go{en-eq-2594-2}{(2)}, \Go{en-eq-2594-3}{(3)}, and \Go{en-eq-2594-5}{(5)}. \Sp{Förstemann} did not represent the points in space as central points of four fundamental points, although he was convinced this could be done.}. In 1822, \Sp{Möbius} learned of his work through a review by \Sp{Buzengeiger} in the Leipziger Literaturzeitung of May 22, 1822. Yet for all its closeness to the barycentric calculus, it falls far short of it in scope and achievement.

After completing his major work, \Sp{Möbius} intended for a time to prepare for publication the geometry notebooks of Professor \Sp{Joh. Friedr. Pfaff}, who had died in Halle in 1825 \NFolio{MB4}{712}and with whom he had been on friendly terms since 1814. But since the task gave him no room to follow his inclination to dress other people's ideas in a new form suited to his own way of thinking, he probably felt little real inclination for the task he had taken on. He left this plan unfulfilled and soon turned back to his own investigations.

\Sp{Möbius}'s second major work, the \emph{Lehrbuch der Statik} (W. vol. III, pp. 1--497), appeared in 1837, and it was therefore thought that his earlier papers on statics had prompted \Sp{Möbius} to undertake a comprehensive treatment of the subject. The papers left at his death show, however, that \Sp{Möbius} had formed this plan and done preparatory work on it much earlier.

Once the concept of the center of gravity, borrowed from statics, had served him so well in geometry, this success may have prompted him to explore the whole of statics from a geometric standpoint. And so as early as November 1, 1827, not long after the barycentric calculus appeared, the investigations into statics in the diary \(\mathrm{D}_{3}\) (168 pages) begin with the equilibrium of four forces in a plane. The contents of \(\mathrm{D}_{3}\), which ends on August 30, 1828, correspond fairly closely to those of chapters 3, 5, and 6 of the first part of the Statik. The discovery of the particular kind of reciprocity in which each point of space corresponds to a plane passing through it and each plane to a point lying in it belongs to this period of \Sp{Möbius}'s investigations into statics. On February 5, 1828, \Sp{Möbius} found that for an arbitrary given system of forces all axes in a plane for which the moment of the system is zero pass through a certain point in the plane, which he called the null point of the plane (the resulting arrangement is now called the null system). He immediately saw that the geometric theorems that follow from this theory of the axes in a plane could also be derived purely geometrically, independently of statics. This observation gave rise to the paper ``\emph{Ueber eine besondere Art dualer Verhältnisse zwischen Figuren im Raume}''\Qm{55}\Qt{55}{``On a Particular Kind of Dual Relations Between Figures in Space''} (W. vol. I, pp. 489--515), though it appeared only in 1833. A further result of these considerations on the null points of planes was his discovery on February 11, 1828, that one can construct two tetrahedra \NFolio{MB4}{713}each of which is at once circumscribed about and inscribed in the other. He published this discovery that very year (W. vol. I, pp. 439--446) without mentioning that it had arisen from investigations into statics.

The diary \(\mathrm{D}_{4}\) (215 pages), which was begun on September 15, 1828 and closed in January 1830, likewise deals solely with statics. It first develops the fundamental ideas about the center of nonparallel forces in space, the axes of equilibrium, the stability of equilibrium, and maxima and minima in equilibrium (Statik, pt. 1, chs. 7--10). The investigations that follow concern the first five chapters of the second part of the Statik. The theory of equilibrium with threads, as presented in chapters 6, 7, and 8, dates from a later period. In 1831 we find \Sp{Möbius} arranging the results found in \(\mathrm{D}_{3}\) and \(\mathrm{D}_{4}\). This first version of the Statik, of which only a few sheets relating to the theory of the null system survive among the papers, was later reworked several times and completed, especially by adding the theory of couples and of equilibrium with threads. The printer's manuscript of the Statik, which went on sale in the summer of 1837, is absent from the papers. Curiously enough, this second major work of \Sp{Möbius}'s attracted little attention at the time, so that the publisher was forced to have part of the print run pulped.

While working on statics, \Sp{Möbius} published several papers quite unrelated to it. Besides the 1831 paper ``\emph{Ueber eine besondere Art der Umkehrung der Reihen}'' (W. vol. IV, pp. 589--612), whose origin was discussed above, two related papers appeared in \Sp{Crelle's} Journal, ``\emph{Kurze Darstellung der Haupteigenschaften eines Systems von Linsengläsern}''\Qm{56}\Qt{56}{``A Brief Account of the Principal Properties of a System of Lenses''} in 1829 (W. vol. IV, pp. 477--501) and ``\emph{Beiträge zu der Lehre von den Kettenbrüchen}'' in 1830 (W. vol. IV, pp. 503--539). These were prompted by his lectures on catoptrics and dioptrics in the summer semester of 1829 and on the theory of telescopes in the winter semester of 1829/30, the fourth time this sequence had occurred since 1818. The papers ``\emph{Entwickelung der Lehre von den dioptrischen Bildern mit Hülfe der Collineationsverwandtschaft}'' in 1855 (W. vol. IV, pp. 541--568) and ``\emph{Geometrische Entwickelung der Eigenschaften unendlich dünner Strahlenbündel}''\Qm{57}\Qt{57}{``Geometrical Development of the Properties of Infinitely Thin Pencils of Rays''} in 1862 (W. vol. IV, pp. 569--588) also grew out of the interest \NFolio{MB4}{714}that \Sp{Möbius} continued to take in dioptric investigations for his lectures on telescopes.

Another undertaking, far removed from \Sp{Möbius}'s usual range of ideas, drew him away from his investigations into statics and geometry. Although he otherwise showed himself rather unreceptive to suggestions from outside, he could not turn down a request from \Sp{Gauss}. At his suggestion, \Sp{Möbius} set up a magnetic station at his observatory and from June 22, 1834 took an active part in the magnetic observations to be made according to \Sp{Gauss}'s plan. \Sp{Möbius} in Leipzig and \Sp{Encke} in Berlin were the first observers outside Göttingen to use the new magnetometer to measure variations in magnetic declination. \Sp{Möbius}'s observations agreed excellently with those in Göttingen, as W. \Sp{Weber} reports with delight in several letters. \Sp{Möbius} also contributed to the periodical ``\emph{Resultate aus den Beobachtungen des magnetischen Vereins},''\Qm{58}\Qt{58}{``Results from the Observations of the Magnetic Society''} edited by \Sp{Gauss} and \Sp{Weber} and published from 1836 on, but owing to particular circumstances his contribution has not become known until now. The second volume of the ``\emph{Resultate},'' from 1837, contains an article, ``\emph{Ueber die Reduction der Magnetometerbeobachtungen auf absolute Declinationen},''\Qm{59}\Qt{59}{``On the Reduction of Magnetometer Observations to Absolute Declinations''} which, as it is signed ``W.,'' has generally been attributed to W. \Sp{Weber}\Fn{According to a communication I received from Privy Councilor Mr. W. Weber, he was neither the author nor the editor of the article in question. R.}. Yet the main part of it is by \Sp{Möbius}. He writes to W. Weber about this on March 10, 1837:

``I have been much flattered by Gauss's wish that my paper on the theory of the magnetic apparatus be included in your Resultaten, etc. I am therefore sending it to you as it is, on two conditions:

1) that it first be gone through carefully and corrected wherever this is found necessary. It goes without saying that I am content with any correction made by Gauss or by you. And Gauss already drew my attention while I was in Göttingen to the fact that some such corrections are needed.

2) that the paper, or the part of it that is judged sound, be copied out with any corrections deemed necessary and appropriate, that this copy be sent to the printer, \NFolio{MB4}{715}and that my handwritten paper be returned to me just as it is, before the end of the coming month of April.''

And in a postscript to this letter he remarks:

``If I had time now, I would revise or even rewrite the paper quaestionis once more. But the printers are pressing me now about the printing of my Statik, which is nearing completion, and about getting calendars ready. And revising or rewriting goes rather slowly with me.''

The manuscript in question, headed ``\emph{Zur Theorie des magnetischen Apparats},''\Qm{60}\Qt{60}{``On the Theory of the Magnetic Apparatus''} was indeed found among the papers. Since it could not be printed, a summary of its contents may be given here, to show at the same time that it agrees in substance with section III of the article cited above, ``\emph{Ueber die Reduction} etc.'' \Sp{Möbius} treats five problems:

1) Given the torsional force \(T\) of the thread from which the magnetic bar is suspended and the ratio \(n\) of that force to the magnetic torque, find the true azimuth \(A\) for each observed azimuth \(A'\) of the bar. This gives
\[A=(1+n)A'-nT.\]

(``Ueber die Reduction etc.,'' section III, § 1).

2) Determine the constant \(n\), or the ratio of the torque of the thread to the magnetic torque (in the place cited, § 2).

3) Find the azimuth \(T\) of the unmagnetized bar (in the place cited, § 3).

4) Determine the angle between the axis of the mirror and the magnetic axis (in the place cited, § 4).

5) Determine the angle (the absolute magnetic declination) that the true magnetic axis would make with the meridian if the magnetic bar hung from a thread entirely free of torsion and followed only the Earth's magnetic force (in the place cited, § 6).

\Sp{Möbius} occasionally published the results of his observations with the magnetometer in the Leipziger Zeitung under the heading ``Science and Art News.'' From the beginning of his work at the observatory he had also often reported his astronomical observations there.

To the papers from the third decade\Fn{On the whole, \Sp{Möbius} had a great many demands on his time in this period. For a number of years, every winter he gave lectures on astronomy for educated audiences that were well attended and very favorably received. Here, as in his university lectures, he used as a guide a little book he had written, ``\emph{Die Hauptsätze der Astronomie zum Gebrauche bei seinen Vorlesungen für Gebildete}, Leipzig 1836,'' which went into a sixth edition in 1874. The work ``\emph{Die wahre und die scheinbare Bahn des Halley'schen Kometen bei seiner Wiederkunft im Jahre 1835}, Leipzig 1834'' was also meant primarily for the audience at those lectures and was therefore written for general readers. Hence only the titles and summaries of contents were included in the Gesammelten Werke, vol. IV, pp. 641--644.} of \Sp{Möbius}'s scientific \NFolio{MB4}{716}activity we should finally add the paper ``\emph{Ueber die Berechnung des Reservefonds einer Lebensversicherungsgesellschaft},''\Qm{61}\Qt{61}{``On the Calculation of the Reserve Fund of a Life Insurance Company''} reprinted in vol. IV of the collected works and discussed there in a preliminary note (W. vol. IV, pp. 647--658).

Soon after completing his Statik, \Sp{Möbius} again began an extensive investigation, out of which eventually grew his ``\emph{Elemente der Mechanik des Himmels}'' (W. vol. IV, pp. 1--318) and his astronomical dissertation on taking up the full professorship, ``\emph{Variationum quas elementa motus perturbati planetarum subeunt facilis evolutio}''\Qm{62}\Qt{62}{``An Easy Derivation of the Variations Undergone by the Elements of the Perturbed Motion of the Planets''} (W. vol. IV, pp. 325--342). In the diary \(\mathrm{D}_{5}\) (256 pages), begun in January 1838, he starts with the theorem that any motion can be composed of uniform circular motions to any desired degree of approximation, then uses this theory to represent both the elliptical and the perturbed courses of the planets and to determine the disturbing forces. The diary \(\mathrm{D}_{5}\) is devoted exclusively to the development of the theory of perturbations, on which \Sp{Möbius} worked for more than 5 years, until July 1843. The last entry in \(\mathrm{D}_{5}\) (July 11, 1843) is the paper ``\emph{Elementare Bestimmung der Kraft, durch welche die elliptische Planetenbewegung hervorgebracht wird}''\Qm{63}\Qt{63}{``Elementary Determination of the Force by Which the Elliptic Motion of the Planets Is Produced''} (W. vol. IV, pp. 320--324), published only in 1845. \Sp{Möbius} originally took up the theory of perturbations for his lectures, and it seems that only in the course of his work did it occur to him to publish his investigations as a book. As a remark in a letter from Baron \Sp{von Lindenau} shows, \Sp{Möbius}'s aim in writing his celestial mechanics was to make the somewhat more advanced parts of physical astronomy easier to understand, especially its most difficult subject, the theory of perturbations. At the beginning of November 1842 he had completed his new work, and it went on sale in the summer of 1843. As \Sp{Möbius} complains in a letter to his friend \Sp{Apelt}, he had the distressing experience of finding that even people he could expect to love the subject and to have enough background \NFolio{MB4}{717}put the book down again after reading a few pages. The unfamiliar course he took at the beginning of his work put them off, though he had thought that it would make the harder parts easier to understand. He was all the more surprised and pleased by the friendly reception \Sp{Gauss} gave the celestial mechanics despite its elementary aims. ``I am almost inclined to suppose,'' \Sp{Möbius} writes to him on October 25, 1843, ``that the reason why, after a first look at the book, you wished to get to know it a little better was the way in which I tried to treat the theory of the composition of motions right from the start. For I distinctly remember that when I had the honor of sending you my Lehrbuch der Statik, you wrote to me, among other things, that you found the previous treatment of that theory very unsatisfactory, but that an exact account of it might strike most readers as too abstract and thorny.''

In just the same way as in his celestial mechanics, \Sp{Möbius} had already based his account of the theory of the composition of motions on the theory of the composition of line segments in a lecture course on physical astronomy in the winter semester of 1838/39, which he opened with a chapter on the basic principles of mechanics. Yet in neither account did he introduce the concept of the geometric sum outright. \Sp{Möbius} first used the geometric addition of segments in his lectures on dynamics in the winter semester of 1841/42 to present phoronomy geometrically. In a letter to \Sp{Baltzer} he himself mentions this as an innovation. In introducing the concept of the geometric sum of segments, which \Sp{Möbius} reached through mechanics, he thus meets \Sp{Giusto Bellavitis}, whose calculus of equipollences he learned about in a letter from its inventor. This letter, dated Bassano, June 23, 1835, was found among the papers. In it \Sp{Bellavitis} reports that from several accounts of the barycentric calculus in \Sp{Férussac}'s \emph{Bulletin universel} he had recognized its great similarity to his method of equipollences, and that studying \Sp{Möbius}'s work had convinced him of the close connection between the two methods. He first discusses the principle of signs for segments, in agreement with \Sp{Möbius}, then explains the concept and symbol of equipollence. He goes on:

\NFolio{MB4}{718}``Vos formules (\GoV{I}{en-1.1-s1}{§ 1})\Qm{64}\Qt{64}{``Your formulas (\GoV{I}{en-1.1-s1}{§ 1}) \(BC+CA+AB\Libra 0\), \(AB+BC+CD\Libra AD\), etc. still hold for me, whatever the points \(A\), \(B\), \(\cdots\) in space, even if they do not lie on a straight line. So you see that I set the sum of the sides of any polygon, plane or skew, \(\Libra 0\). An equipollence does not change if one substitutes for one straight line another equipollent to the first.''} \(BC+CA+AB\Libra 0\), \(AB+BC+CD\Libra AD\), etc. subsistent pour moi, quelques soient les points \(A\), \(B\), \(\cdots\) de l'espace quoique non situés en ligne droite: vous voyez par conséquence que je mets \(\Libra 0\) la somme des côtés d'un polygone quelconque plan ou gauche. --- Un équipollence ne change pas si à une droite on substitue un autre équipollente à la première.

A chaque droite\Qm{65}\Qt{65}{``For each straight line \(AB\) I can always substitute its equipollent \(AZ-BZ\), where \(Z\) is a wholly arbitrary point. For brevity I can leave the common letter \(Z\) understood. In that case my equipollences become identical to your expressions. Conversely, the expression \(3G=A+B+C\), for example, is the same thing as the equipollence \(3\cdot GZ\Libra AZ+BZ+CZ\), in which the arbitrary letter \(Z\) can be changed at will, writing, for example, \(0\Libra AG+BG+CG\) or \(3\cdot GA\Libra BA+CA\), from which it would follow that \(2\cdot GA\Libra BA+CA-GA\Libra BA+CG\). When one disregards a factor of one member of an equipollence, one must change the sign \(\Libra\) to \(\LibraDots\). Thus your signs \(=\), \(\equiv\) correspond respectively to my \(\Libra\), \(\LibraDots\).''} \(AB\) je puis toujours substituer son équipollente \(AZ-BZ\), où \(Z\) est un point tout à fait arbitraire; et par abbréviation je puis sousentendre cette lettre commune \(Z\), dans ce cas mes équipollences déviennent identiques à vos Ausdrücke. Réciproquement le Ausdruck par exemple \(3G=A+B+C\) est la même chose de l'équipollence \(3\cdot GZ\Libra AZ+BZ+CZ\), dans laquelle on peut changer à plaisir la lettre arbitraire \(Z\) en écrivant p. ex. \(0\Libra AG+BG+CG\), ou \(3\cdot GA\Libra BA+CA\), d'où il résulterait \(2\cdot GA\Libra BA+CA-GA\Libra BA+CG\). --- Quand dans un équipollence on néglige un facteur d'un de ses membres on doit changer le signe \(\Libra\) dans le \(\LibraDots\); ainsi vos signes \(=\), \(\equiv\) correspondent respectivement aux miens \(\Libra\), \(\LibraDots\)''.

Similar ideas are what \Sp{Möbius} treats at length in the 1844 paper ``\emph{Ueber die Zusammensetzung gerader Linien und eine daraus entspringende neue Begründungsweise des barycentrischen Calculs}''\Qm{66}\Qt{66}{``On the Composition of Line Segments and a Resulting New Way to Establish the Barycentric Calculus''} (W. vol. I, pp. 601--612), where he gives them a firmer foundation than \Sp{Bellavitis} did in the excerpt from his letter printed above. He starts with the theorem already in the lecture notebook on dynamics (1841/42) that for any four points \(A\), \(B\), \(C\), \(D\),
\[AB+CD=AD+CB.\]
From this he found (in the place cited, art. 7) that to compose two lines one need only know which points are their initial points (\(A\) and \(C\)) and which their endpoints (\(B\) and \(D\)), without knowing how these are matched (whether \(B\) goes with \(A\) and \(D\) with \(C\), or \(D\) with \(A\) and \(B\) with \(C\)). And so he could take the difference \(A-B\) as the expression for the segment \(AB\).

At the same time as \Sp{Möbius}, \Sp{Grassmann} had also been working on the geometric addition of lines. This theory gave rise to a lively scientific exchange between the two men. \Sp{Grassman} had visited \Sp{Möbius} in Leipzig before the first edition of his Ausdehnungslehre had finished printing, and found in him a mathematician with much the same range of ideas. Soon afterward he writes to \Sp{Möbius} from Stettin (October 10, 1844):

\NFolio{MB4}{719}``Today I got hold of the latest issue of Crelle's Journal and read your paper. The kinship between our ideas, which in part extends even to notation and terminology, truly surprised and delighted me. It put me in much the same frame of mind as my first acquaintance with your barycentric calculus. I even always used the term geometric sum at first to distinguish it from arithmetic sum, and kept it in the Ausdehnungslehre wherever there was a risk of confusion. One difference remains. When only the direction and length of the line \(AB\) are to be retained, I do in fact set it equal to \(B-A\), and it was this identification that I described on p. 146 of my work as the necessary consequence of your barycentric calculus. That line (segment) could also have been set equal to \(A-B\), as you seem more inclined to do, since all that can be shown to be necessary is that it should be set proportional to this difference, and science requires only that this be done in the simplest way. In this respect the two assumptions are on an equal footing, but I would give the first preference, since the positive value seems more properly to belong to the endpoint, the negative value to the initial point, as we see, for example, in integration between definite limits.''

\Sp{Möbius} agreed with this view and adopted it as his own in a later course of lectures on the barycentric calculus (1845/46), setting \(AB=ZB-ZA\) and deriving from it this symbolic representation of the segment \(AB\) by the difference \(B-A\). He also meant to develop this notation further and, as he tells \Sp{Grassmann} in 1845, to show in a paper in \Sp{Crelle's} Journal how such formulas could be applied to phoronomy:

``Partly to correct mistaken views\Fn{Views of the phoronomic part of the Mechanik des Himmels that had appeared in reviews of it. R.} and partly, and chiefly, to develop several other matters relating to phoronomy for which there was no suitable place in my book, I will try to write the paper in question as soon as possible.''

The note ``\emph{Ueber die phoronomische Deutung des Taylor'schen Theorems}'' (W. vol. IV, pp. 625--630) is all that \Sp{Möbius} published of it. But a manuscript among his papers \NFolio{MB4}{720}that deals with phoronomy could be identified with certainty as intended for publication. It remained unfinished. In 17 pages divided into 3 chapters and 18 sections, with references to figures, it treats the theory of the composition of line segments, the composition of motions, and velocity. But since these chapters belong to a first section headed ``Elements of Dynamics,'' the surviving manuscript was very likely intended to be the beginning of a more extensive work on phoronomy. Nothing in the manuscripts or the letters suggests why \Sp{Möbius} did not work further on that book. Perhaps he was still unsatisfied with the way he had presented the subject. For while \Sp{Möbius} still used the formula \(AB\equiv CD\) here to express that the motion of the point \(A\) relative to another point \(B\) was to be the same as that of \(C\) relative to \(D\), in his course on phoronomy in the summer of 1854 he used the equation \(A-B=C-D\) for this, following the 1844 paper ``\emph{Ueber die Zusammensetzung gerader Linien u. s. w.}'' The lectures on phoronomy, repeated often from 1841/42 on,\Fn{\Sp{Möbius} lectured on phoronomy six times in all, in the semesters 1841/42, 1846, 1854, 1857/58, 1860/61, and 1863/64.} kept \Sp{Möbius}'s interest constantly alive in the theory of geometric addition, which he had made the basis for this part of mechanics, and in the geometric multiplication that \Sp{Grassmann} based on it. It was at \Sp{Möbius}'s urging that \Sp{Grassmann} entered the competition in 1845 for the prize set by the Jablonowsky Society on the geometric characteristic invented by \Sp{Leibniz}. He wrote a favorable report on the prize essay, setting out his reasons in detail, although he did criticize the author's style of presentation, which did not appeal to him and which he attributed to the close intermingling of philosophical ideas with purely mathematical concepts. In a commentary on \Sp{Grassmann}'s work, appended to it under the title ``\emph{Die Grassmann'sche Lehre von Punktgrössen und den davon abhängigen Grössenformen}'' (W. vol. I, pp. 613--633), \Sp{Möbius} undertook to make the prizewinning paper easier to understand. He also repeatedly sought in his letters to persuade \Sp{Grassmann} to rework the Ausdehnungslehre. But the second edition, which appeared in 1861, met \NFolio{MB4}{721}\Sp{Möbius}'s requirements for a presentation that could be grasped intuitively even less well than the first. That is probably why, in the last years of his life, he was still occupied in bringing together his own investigations into geometric addition and multiplication, possibly, indeed probably, for publication. The manuscript in question has been published for the first time above in vol. IV of the Works under the title ``\emph{Ueber geometrische Addition und Multiplication},'' as one of the papers from the author's estate.

We return to 1843. After completing his celestial mechanics and, in 1844, the closely related program for taking up the full professorship, ``\emph{Variationum quas elementa motus perturbati planetarum subeunt nova et facilis evolutio}''\Qm{67}\Qt{67}{``A New and Easy Derivation of the Variations Undergone by the Elements of the Perturbed Motion of the Planets''} (W. vol. IV, pp. 325--342), \Sp{Möbius} returned to his own field of work, purely geometric investigations. The diary \(D_{6}\) (182 pages), begun on September 15, 1844, starts with analytic spherical geometry. The geometric addition of segments is the starting point here too. The further remark on the meaning of spherical equations that stands at the end of the Sphärik (W. vol. II, p. 52), linking the spherical algorithm with the geometric addition of segments, opens the investigations in \(D_{6}\). \Sp{Möbius} made only the most important of his results known in the paper ``\emph{Ueber eine neue Behandlungsweise der analytischen Sphärik},''\Qm{68}\Qt{68}{``On a New Approach to Analytic Spherical Geometry''} which appeared in 1846 (W. vol. II, pp. 1--54). \(D_{6}\) also contains theorems on systems of points on the sphere related by collineation and the general theory of spherical curves of the second order. Intending to extend these investigations to spherical curves of the third order as well, \Sp{Möbius} began in early 1846 by applying the barycentric calculus to plane curves of the third order (\(D_{6}\), p. 129), whose projections onto the sphere are the spherical curves of the third order. Investigating the shape of the plane \(C_{3}\) and of higher-order curves in general led him (in January 1847) to project them from the center of a sphere onto its surface, since such questions are easier to handle there than in the plane. So now, reversing the original plan, he called on the spherical curves to help with the theory of plane curves. In \(D_{7}\) (277 pages, begun March 22, 1847) these investigations, which first became known from the paper ``\emph{Ueber die Gestalt sphärischer Curven, welche keine merkwürdigen Punkte haben}''\Qm{69}\Qt{69}{``On the Shape of Spherical Curves That Have No Special Points''} (W. vol. II, pp. 183--187), \NFolio{MB4}{722}are brought to completion, and that within the first half of 1847. The fruit of this work is the paper ``\emph{Ueber die Grundformen der Linien der} 3. \emph{Ordnung}'' (W. vol. II, pp. 89--176), which appeared only in 1852, although \Sp{Möbius} had already announced its composition in a notice of his own paper on February 11, 1848 (W. vol. II, pp. 177--182). As with all his more important works, \Sp{Möbius} wrote several versions of this paper, only some of which still survive.

Closely related to spherical geometry are the \Sp{crystallographic studies} that \Sp{Möbius} took up after completing his preparatory work for the paper on curves of the third order (\(D_{7}\), p. 43, July 17, 1848). These build on \Sp{Miller's} \emph{Crystallography} (Cambridge 1839) and occupied \Sp{Möbius} until the summer of 1849. The application of spherical geometry consists in his considering, like \Sp{Miller}, chiefly the projections of the crystal forms onto the sphere whose center coincides with that of the crystal, rather than the forms themselves. Since in each crystal we can specify three axes, intersecting at the center, to which the faces of the crystal bear a particularly simple relation, three of the six intersections of the axes with the sphere, \(A\), \(B\), \(C\), are chosen as fundamental points. The aim is to represent the vertices of the spherical net, using the spherical algorithm, by expressions of the form \(aA+bB+cC\), and they are denoted by \((a,b,c)\).

From these investigations arises the theory of symmetric polyhedra and symmetric figures in general, as it was presented in vol. II of the collected works from manuscripts found among his papers. For more detailed historical information on this, see the preliminary remarks to the second of the papers from the author's estate, ``\emph{Theorie der symmetrischen Figuren}''\Qm{70}\Qt{70}{``Theory of Symmetric Figures''} (W. vol. II, pp. 563--708). The conjecture made there that \Sp{Möbius} had intended this paper for publication has been fully confirmed by letters from \Sp{Möbius} that only came to light later. On April 10, 1852 he wrote to \Sp{Baltzer}:

``I will now take all the more pleasure in studying your work [on the equality and similarity of figures] more carefully, as I myself was recently\Fn{In 1852, then, rather than 1851, as surmised in W. vol. II, p. 565.} led, in writing \NFolio{MB4}{723}a longer paper on symmetric figures, to bring together the principal theorems of the theory of equality and similarity of figures in the introduction to this paper\Fn{\Sp{Möbius} introduced only the \Sp{first} version of the theory of symmetric figures in this way. The \Sp{second} version, intended for printing, begins as it was published in vol. II.}. I believe I have now gathered all the material for this paper, but putting it into shape will still cost me some effort.''

And on June 9, 1853, \Sp{Möbius} wrote on the same subject to \Sp{Grassmann}, after reporting on \Sp{Bravais}'s paper on the theory of regular systems of points:

``Last year I began working out a somewhat longer paper on symmetric figures myself, based on the definition of symmetry and the notation (for example \(ABC=ACB\)) you know from my little paper in Crelle's Journal. But as I was not quite satisfied with it, and as I came upon more interesting investigations, I have let it lie unfinished until now.''

These more interesting investigations are precisely those into the method of passing from rectilinear systems of points through the realm of the imaginary, the ``shadow realm of geometry,''\Fn{An expression of \Sp{Steiner}'s, which \Sp{Möbius} uses in a letter.} to systems of points in the plane. It has not been possible to determine how the paper ``\emph{Ueber eine Methode, um von Relationen, welche der Longimetrie angehören, zu entsprechenden Sätzen der Planimetrie zu gelangen}''\Qm{71}\Qt{71}{``On a Method for Passing from Relations in the Geometry of the Line to Corresponding Theorems in Plane Geometry''} (W. vol. II, pp. 189--204) is connected to \Sp{Möbius}'s previous work. In any case, he found this principle of transfer only in the summer of 1852. The draft of the talk he gave on the subject in the Society of Sciences on October 16, 1852 still survives. The published report goes further than the talk, as it was supplemented by the ``reduction of a quadrilateral to a triangle'' (\(D_{8}\), p. 113), which \Sp{Möbius} found only in November 1852. Applying that transfer principle to ranges of points related by collineation led, on December 29, 1852, to the discovery of the \Sp{circular transformation} (\(D_{8}\), p. 116). This was announced to the Society of Sciences on February 5, 1853 and published in April 1853 in the paper ``\emph{Ueber eine neue Verwandtschaft zwischen ebenen Figuren}''\Qm{72}\Qt{72}{``On a New Relationship between Plane Figures''} (W. vol. II, pp. 205--218).

Among the people to whom \Sp{Möbius} sent \NFolio{MB4}{724}the last two papers mentioned was \Sp{Grassmann}, whose keenest interest they aroused because both were intimately connected with ideas he had worked on before. The letter from \Sp{Grassmann} to \Sp{Möbius} dated January 23, 1854 provides striking evidence of how closely related the two men's lines of investigation were. \Sp{Grassmann} had repeatedly worked on transferring equations from the geometry of the line to plane geometry by means of the imaginary, though without, as he says, reaching results as fruitful as \Sp{Möbius}'s. The circular transformation also turned out to be a special case of the syncyclic correspondence discovered by \Sp{Grassmann} as early as 1848. He did not publish it, however, until the second edition of the Ausdehnungslehre (Nos. 392--409 there).

\Sp{Möbius} wished to mention it in the second paper on his new relationship, whose derivation from the properties of the circle occupied him during 1854 (\(D_{8}\), pp. 157--219). But \Sp{Grassmann}'s letter, which was to give him permission to do so, did not reach him until the ``\emph{Theorie der Kreisverwandtschaft in rein geometrischer Darstellung}'' (W. vol. II, pp. 243--314) had finished printing. It appeared in the summer of 1855, though the manuscript had already been completed early in that year. The papers still contain the first version from 1854.

\Sp{Möbius} then goes on to investigate involutions of points in a plane (\(D_{8}\), pp. 230--276). The three papers that belong here were written in the first half of 1855: ``\emph{Ueber Erweiterungen des Begriffs der Involution von Punkten}''\Qm{73}\Qt{73}{``On Extensions of the Concept of the Involution of Points''} (W. vol. II, pp. 373--382), ``\emph{Ueber Involutionen höherer Ordnung}''\Qm{74}\Qt{74}{``On Involutions of Higher Order''} (W. vol. II, pp. 383--408), and ``\emph{Theorie der collinearen Involution von Punktepaaren in einer Ebene und im Raume}''\Qm{75}\Qt{75}{``Theory of Projective Involution of Pairs of Points in a Plane and in Space''} (W. vol. II, pp. 409--432). These papers generalize the collinear involution of pairs of points on a straight line in three directions. First, other relationships replace collineation. Second, systems of points in a plane or in space are considered in place of rectilinear ranges. Finally, pairs of points are replaced by triples, quadruples, and so on, forming a ternary, quaternary, or higher cycle (in the sense of the ``Symmetrischen Figuren''). These investigations thus appear as continuations of the theory of symmetric figures that had occupied \Sp{Möbius} before. Conversely, they prompted him to resume work \NFolio{MB4}{725}on that theory, though once again he did not finish it.

From the diary \(D_{9}\) (begun on September 19, 1855, 278 pages), let me first report the note that \Sp{Möbius} was thinking of developing a calculus analogous to the barycentric calculus, with straight lines of definite position and direction now taking the place of points:

``We picture these straight lines as the directions of forces acting on a freely movable rigid body. Accordingly, let \(\alpha a\) denote a force with the same position and direction as the straight line \(a\) and with intensity \(=\alpha\). Let \(\beta b\) denote a similar force, and so on.

Let the equation
\[\alpha a+\beta b+\gamma c=0\]
express that the three forces \(\alpha a\), \(\beta b\), \(\gamma c\) are in equilibrium, so that the straight lines \(a\), \(b\), \(c\) meet at one point of the plane and
\[\alpha:\beta:\gamma=\sin bc:\sin ca:\sin ab.\]

In the same way, let
\[\alpha a+\beta b+\gamma c+\delta d=0\]
express equilibrium among \(\alpha a\), \(\cdots\) \(\delta d\). Set, as we can always do,
\[\alpha a+\beta b-\varrho r=0,\]
so that \(\varrho r\) is the resultant of \(\alpha a\) and \(\beta b\). From this it follows that
\[\varrho r+\gamma c+\delta d=0.\]
Thus \(a\), \(b\), \(r\) meet at a point, and so do \(c\), \(d\), \(r\), that is,
\[r=\overline{a\cdot b\quad c\cdot d}.\]
Here
\[\alpha:\beta=\sin br:\sin ra.\text{«}\]

Here \Sp{Möbius} breaks off. No further discussion of the dual counterpart of the barycentric calculus is found elsewhere among the papers.

The first half of \(D_{9}\) consists of notes and additions to \Sp{Chasles}'s \emph{Géométrie supérieure}, which \Sp{Möbius} spent two years studying. In particular, chapter 23 of this work led him to take up an earlier idea again, \NFolio{MB4}{726}about representing imaginary circles on a sphere by real points in space. (Kreisverw., \GoV{II}{en-11-s31}{§ 31}, 11.) At the end of 1856 he put these investigations together in the paper ``\emph{Ueber imaginäre}'' \emph{Kreise}'' (W. vol. II, pp. 315--328), on which he reported to the Society of Sciences on February 21, 1857. Closely connected to it is the paper ``\emph{Ueber conjugirte Kreise}'' (W. vol. II, pp. 329--348), written in 1857, which likewise has its roots in the circular transformation. \Sp{Möbius} gave talks on this on November 7, 1857 and February 20, 1858, and it then appeared in the Leipziger Sitzungsberichten that same year.

From this period we should also mention \Sp{Möbius}'s correspondence with \Sp{Siebeck}, who in 1857 sent him the manuscript of a paper on the geometric meaning of numbers for comment and appraisal. It won \Sp{Möbius}'s unreserved approval, as the draft of a letter to \Sp{Siebeck} found among his papers shows. Here \Sp{Möbius} discusses \Sp{Siebeck's} results in detail and gives him, among other things, a \Sp{geometric proof of the formula} \(e^{i\varphi}=\cos\varphi+i\sin\varphi\):

``Divide an angle \(x_{0}{}^{\wedge}x_{n}=\varphi\), with vertex at the origin \(O\) and side \(x_{0}\) along the positive axis of \(x\), into \(n\) equal parts, and label the \((n-1)\) dividing lines in order \(x_{1}\), \(x_{2}\), \(x_{3}\), \(\cdots\) \(x_{n-1}\). At the point \(A_{0}\) on the line \(x_{0}\), erect a perpendicular to it, meeting \(x_{1}\) at \(A_{1}\). Likewise erect a perpendicular to \(x_{1}\) at \(A_{1}\), meeting \(x_{2}\) at \(A_{2}\), and likewise one to \(x_{2}\) at \(A_{2}\), meeting \(x_{3}\) at \(A_{3}\), and so on. The triangles \(OA_{0}A_{1}\), \(OA_{1}A_{2}\), \(OA_{2}A_{3}\), and so on are then all similar to one another and of the same sense, so we have
\[A_{0}:A_{1}=A_{1}:A_{2}=A_{2}:A_{3}=\text{etc.},\]
and hence, if we take \(OA_{0}\) equal to the unit of length, which makes \(A_{0}=1\),
\[A_{2}=A_{1}^{2},\quad A_{3}=A_{1}^{3},\quad A_{4}=A_{1}^{4},\cdots\quad A_{n}=A_{1}^{n}.\]

Further, for the angle we have \(A_{0}OA_{1}=\frac{\varphi}{n}\), so
\[A_{0}A_{1}=\operatorname{tg}\frac{\varphi}{n},\]
and therefore
\[A_{1}=1+i\operatorname{tg}\frac{\varphi}{n}\]
and
\[A_{n}=\left(1+i\operatorname{tg}\frac{\varphi}{n}\right)^{n}. \tag{a}\]
\NFolio{MB4}{727}Now the larger we make the number \(n\) of parts of the angle \(\varphi\), the smaller \(\operatorname{tg}\frac{\varphi}{n}\) becomes and hence the less it differs from \(\frac{\varphi}{n}\), and the less each of the lines \(OA_{0}\), \(OA_{1}\), \(OA_{2}\), \(\cdots\) \(OA_{n}\) exceeds its predecessor. Thus for an infinitely large \(n\), \(\operatorname{tg}\frac{\varphi}{n}\) is infinitely small and \(=\frac{\varphi}{n}\), and \(OA_{0}=OA_{1}=OA_{2}=\cdots=OA_{n}=1\). For
\[OA_{1}=\sec\frac{\varphi}{n},\quad OA_{2}=\left(\sec\frac{\varphi}{n}\right)^{2},\cdots\quad OA_{n}=\left(\sec\frac{\varphi}{n}\right)^{n},\]
with this last quantity \(=1\) for \(n=\infty\). But then, since we have \(A_{0}OA_{n}=\varphi\) for the angle, the coordinates of \(A_{n}\) equal \(\cos\varphi\) and \(\sin\varphi\), and equation (a) becomes
\[\cos\varphi+i\sin\varphi=\left(1+i\frac{\varphi}{n}\right)^{n},\]
or, if we set the infinitely small angle \(\frac{\varphi}{n}=\omega\),
\[\begin{gathered} \cos\varphi+i\sin\varphi \\ =(1+i\omega)^{\frac{\varphi}{\omega}}=(1+i\omega)^{\frac{1}{i\omega}\cdot i\varphi} \\ =e^{i\varphi}, \end{gathered}\]
because, as can be shown rigorously, \((1+i\omega)^{\frac{1}{i\omega}}\), just like \((1+\omega)^{\frac{1}{\omega}}\), equals the base \(e\) of the natural logarithms for a vanishing \(\omega\).''

After taking up his theory of symmetric figures once more in 1858, \Sp{Möbius} soon laid it aside again when he learned of the Paris Academy's prize problem, ``Perfectionner en quelque point important la théorie géométrique des Polyèdres.''\Qm{76}\Qt{76}{``Improve the Geometric Theory of Polyhedra in Some Important Respect''} It seems that \Sp{Möbius} intended from the outset to enter the competition. The prize essay occupied him from the beginning of 1858 to June 1861 (cf. the contents of \(D_{9}\), \(D_{10}\), \(D_{11}\)). After \Sp{Möbius} had already laid down the main lines of his theory of polyhedra, these studies were interrupted in the summer of 1859 by the writing of the paper ``\emph{Neuer Beweis des in Hamilton's Lectures on Quaternions aufgestellten associativen Princips bei der Zusammensetzung von Bögen grösster Kreise auf der Kugel}'' (W. vol. II, pp. 55--70, cf. the end of \(D_{9}\)). He followed it \NFolio{MB4}{728}in October 1859 with the paper ``\emph{Entwickelung der Grundformeln der sphärischen Trigonometrie in grösstmöglicher Allgemeinheit}'' (W. vol. II, pp. 71--88). After completing the prize essay, then, in the second half of 1861, he turned to new investigations. \Sp{Möbius} studied the properties of infinitely thin pencils of rays, whose geometric development he published in the Leipziger Berichte in 1862 (W. vol. IV, pp. 569--588), and worked on bringing together his results on the theory of geometric addition and multiplication. Meanwhile the decision on the grand mathematical prize had been made in Paris. None of the eight papers submitted was judged worthy of it. \Sp{Möbius} therefore supplemented and carefully revised the essay he had sent to the Paris Academy, then published its principal results in the two papers that brought his career as a writer to a close, ``\emph{Theorie der elementaren Verwandtschaft}''\Qm{77}\Qt{77}{``Theory of Elementary Relationship''} (W. vol. II, pp. 433--472) and ``\emph{Ueber die Bestimmung des Inhalts eines Polyeders}'' (W. vol. II, pp. 473--512). Some of what \Sp{Möbius} set aside in dividing his prize essay into two was collected, together with related additions from the diaries \(D_{9}\), \(D_{10}\), \(D_{11}\), and published in the first of the papers from the author's estate, ``\emph{Zur Theorie der Polyeder und der Elementarverwandtschaft}'' (W. vol. II, pp. 513--560). The preliminary remarks that precede it also give a more precise account of how these last major works of \Sp{Möbius} arose. The remaining contents of \(D_{10}\) and \(D_{11}\) are chiefly notes and additions to \Sp{Hesse's} \emph{Analytische Geometrie}, \Sp{Delaunay's} \emph{Mécanique rationelle}, and \Sp{Hamilton's} \emph{Lectures on Quaternions}. The last entries in \(D_{11}\) are devoted to the research of this last mathematician, whose turn of mind was so close to \Sp{Möbius}'s. The unsteady handwriting clearly shows the writer's advanced age and rapidly diminishing strength.

\selectlanguage{english}\frenchspacing
\UnitStart{23}{No. 23}{23. Chronological list}
\Source{\emph{Gesammelte Werke}~IV (1887), pp.~729--731}
\PaperTitle{\NFolio{MB4}{729}IV. Chronological Register of Möbius's Collected Works}
\Center{of the writings and papers published in vols. I--IV.}
1815. On Calculating Occultations of Fixed Stars by Planets, \GoV{IV}{en-f-MB4-343}{IV. 343--379}

1815. An Analytical Investigation of Certain Peculiar Properties of Trigonometric Equations, \GoV{IV}{en-f-MB4-387}{IV. 387--415}

1816. On the Minimum Variation of Azimuth for Stars Moving Uniformly Along Parallel Circles, \GoV{IV}{en-f-MB4-417}{IV. 417--434}

1817. Author's Notice of A. F. Möbius's Paper on the Smallest Changes in Azimuth, \GoV{IV}{en-f-MB4-435}{IV. 435--440}

1823. Observations at the Royal University Observatory in Leipzig, \GoV{IV}{en-f-MB4-441}{IV. 441--476}

1823. Two Geometrical Problems (appendix to the work just mentioned), \GoV{I}{en-f-MB1-389}{I. 389--398}

1824. Letter to Schumacher, \GoV{I}{en-f-MB1-399}{I. 399--404}

1827. The Barycentric Calculus, \GoV{I}{en-f-MB1-1}{I. 1--388}

1828. On the Equations for Finding, from the Sides of a Polygon to Be Inscribed in a Circle, the Radius of the Circle and the Area of the Polygon, \GoV{I}{en-f-MB1-405}{I. 405--438}

1828. Can Each of Two Triangular Pyramids Be Both Circumscribed about and Inscribed in the Other?, \GoV{I}{en-f-MB1-439}{I. 439--446}

1829. On Metric Relations in Straightedge Geometry, \GoV{I}{en-f-MB1-447}{I. 447--480}

1829. Proof of a New Theorem in Statics Discovered by Mr. Chasles, with Some Additions, \GoV{III}{en-f-MB3-499}{III. 499--506}

1829. Barycentric Solution of Mr. Clausen's Problem, \GoV{I}{en-f-MB1-481}{I. 481--488}

1829. A Brief Account of the Principal Properties of a System of Lenses, \GoV{IV}{en-f-MB4-477}{IV. 477--501}

1830. Contributions to the Theory of Continued Fractions, with an Appendix on Dioptrics, \GoV{IV}{en-f-MB4-503}{IV. 503--539}

1831. Derivation of the Conditions of Equilibrium among Forces Acting on a Free Rigid Body, \GoV{III}{en-f-MB3-507}{III. 507--522}

1831. On a Special Kind of Inversion of Series, \GoV{IV}{en-f-MB4-589}{IV. 589--612}

1833. On a Particular Kind of Dual Relations between Figures in Space, \GoV{I}{en-f-MB1-489}{I. 489--515}

\NFolio{MB4}{730}1834. On a More General Kind of Affinity of Geometric Figures, \GoV{I}{en-f-MB1-517}{I. 517--544}

1834. The True and Apparent Paths of Halley's Comet [title and summary of contents], \GoV{IV}{en-f-MB4-641}{IV. 641--642}

1837. On the Center of Nonparallel Forces, \GoV{III}{en-f-MB3-523}{III. 523--534}

1837. Textbook of Statics, \GoV{III}{en-f-MB3-1}{III. 1--497}

1838. On the Composition of Infinitesimal Rotations, \GoV{I}{en-f-MB1-545}{I. 545--570}

1840. Applications of Statics to the Theory of Geometrical Relationships, \GoV{III}{en-f-MB3-535}{III. 535--566}

1841. Geometric Properties of a Table of Factors, \GoV{IV}{en-f-MB4-613}{IV. 613--624}

1842. Derivation of Some Trigonometric Formulas by Means of the Theory of Cross-Ratios, \GoV{I}{en-f-MB1-571}{I. 571--580}

1843. The Condition for Five Points to Lie on a Sphere, Reported by Dr. Luchterhand at the End of Volume 23, Derived from a Barycentric Principle, \GoV{I}{en-f-MB1-581}{I. 581--588}

1843. The Elements of Celestial Mechanics, \GoV{IV}{en-f-MB4-1}{IV. 1--318}

1844. On the Composition of Line Segments and a Resulting New Way to Establish the Barycentric Calculus, \GoV{I}{en-f-MB1-601}{I. 601--612}

1844. A New and Easy Derivation of the Variations Undergone by the Elements of the Perturbed Motion of the Planets, \GoV{IV}{en-f-MB4-325}{IV. 325--342}

1845. Elementary Derivation of Newton's Law from Kepler's Laws of Planetary Motion, \GoV{IV}{en-f-MB4-319}{IV. 319--324}

1846. On a New Approach to Analytic Spherical Geometry, \GoV{II}{en-f-MB2-1}{II. 1--54}

1846. On the Phoronomic Interpretation of Taylor's Theorem, \GoV{IV}{en-f-MB4-625}{IV. 625--630}

1847. Generalization of Pascal's Theorem on the Hexagon Inscribed in a Conic, \GoV{I}{en-f-MB1-589}{I. 589--595}

1847. Grassmann's Theory of Point Magnitudes and the Forms of Magnitude That Depend on Them, \GoV{I}{en-f-MB1-613}{I. 613--633}

1848. Author's Notice of the Paper: On the Fundamental Forms of Lines of the Third Order, \GoV{II}{en-f-MB2-177}{II. 177--182}

1848. On the Shape of Spherical Curves That Have No Special Points, \GoV{II}{en-f-MB2-183}{II. 183--188}

1848. Simple Proof of the Theorem in Statics Communicated by Mr. Schweins, Privy Court Councilor, in Vol. 32, No. 25 of This Journal, \GoV{III}{en-f-MB3-567}{III. 567--570}

1849. On the Law of Symmetry of Crystals and the Application of This Law to the Classification of Crystals into Systems, \GoV{II}{en-f-MB2-349}{II. 349--360}

1850. On a Proof of the Theorem of the Parallelogram of Forces, \GoV{III}{en-f-MB3-571}{III. 571--580}

1851. On Symmetric Figures, \GoV{II}{en-f-MB2-361}{II. 361--372}

1852. On the Fundamental Forms of Lines of the Third Order, \GoV{II}{en-f-MB2-89}{II. 89--176}

1852. A Contribution to the Theory of Solving Numerical Equations, \GoV{IV}{en-f-MB4-381}{IV. 381--386}

1852. On a Method for Passing from Relations in the Geometry of the Line to Corresponding Theorems in Plane Geometry, \GoV{II}{en-f-MB2-189}{II. 189--204}

\NFolio{MB4}{731}1853. On a New Relationship between Plane Figures, \GoV{II}{en-f-MB2-205}{II. 205--218}

1853. On the Involution of Points in a Plane, \GoV{II}{en-f-MB2-219}{II. 219--236}

1854. Two Purely Geometrical Proofs of Bodenmiller's Theorem, \GoV{II}{en-f-MB2-237}{II. 237--242}

1855. The Theory of Circular Transformation in a Purely Geometrical Exposition, \GoV{II}{en-f-MB2-243}{II. 243--314}

1855. Development of the Theory of Dioptric Images by Means of Collineation, \GoV{IV}{en-f-MB4-541}{IV. 541--568}

1855. On Extensions of the Concept of Involution of Points, \GoV{II}{en-f-MB2-373}{II. 373--382}

1855. On Involutions of Higher Order, \GoV{II}{en-f-MB2-383}{II. 383--408}

1856. On Dr. Baltzer's Paper in the 1855 Volume of the Berichte, p. 62, Concerning Leibniz's Quadrature of Sectors of Conic Sections, \GoV{I}{en-f-MB1-597}{I. 597--600}

1856. Theory of Projective Involution of Pairs of Points in a Plane and in Space, \GoV{II}{en-f-MB2-409}{II. 409--432}

1857. On Imaginary Circles, \GoV{II}{en-f-MB2-315}{II. 315--328}

1858. On Conjugate Circles, \GoV{II}{en-f-MB2-329}{II. 329--348}

1859. A New Proof of the Associative Principle Set Out in Hamilton's Lectures on Quaternions for the Composition of Arcs of Great Circles on a Sphere, \GoV{II}{en-f-MB2-55}{II. 55--70}

1860. The Principal Propositions of Astronomy, 4th edition [title and summary of contents], \GoV{IV}{en-f-MB4-643}{IV. 643--644}

1860. Derivation of the Fundamental Formulas of Spherical Trigonometry in the Greatest Possible Generality, \GoV{II}{en-f-MB2-71}{II. 71--88}

1862. Geometrical Development of the Properties of Infinitely Thin Pencils of Rays, \GoV{IV}{en-f-MB4-569}{IV. 569--588}

1863. Theory of Elementary Relationship, \GoV{II}{en-f-MB2-433}{II. 433--472}

1865. On Determining the Volume of a Polyhedron, \GoV{II}{en-f-MB2-473}{II. 473--512}

\Head{\HeadMark{23-h2707}{Papers from the Author’s Estate}Papers from the Author's Estate.}
1. On the Theory of Polyhedra and Elementary Relationship, \GoV{II}{en-f-MB2-513}{II. 513--560}

2. Theory of Symmetric Figures, \GoV{II}{en-f-MB2-561}{II. 561--708}

3. On a Problem in Acoustics, \GoV{IV}{en-f-MB4-631}{IV. 631--639}

4. On Calculating the Reserve Fund of a Life Insurance Company, \GoV{IV}{en-f-MB4-647}{IV. 647--658}

5. On Geometric Addition and Multiplication, \GoV{IV}{en-f-MB4-659}{IV. 659--697}

\clearpage

\endgroup
\pagestyle{guide}
\bookmark[dest=Moebius-I.glossary,level=0]{Glossary, notation, misprints, notes}
\Volume{I}{2}\bookmark[dest=Moebius-I.glossary,level=1]{Volume I}\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX, VOLUME I \quad / \quad 1}{Glossary}
\noindent Möbius wrote in German. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{The barycentric calculus and its coordinates}
\TermRow{1}{barycentrischer Calcul; barycentrische Calcul; barycentrischen Calcul}{barycentric calculus}{MB1-1}{p.~1. \Go{ref-5}{[5] Kormes}, p.~671. Calculation with points that carry coefficients, like weights with their center of gravity.}
\TermRow{2}{Schwerpunct}{center of gravity}{MB1-5}{p.~5. \Go{ref-5}{[5] Kormes}, p.~671 (\emph{centroid}); \Go{ref-1}{[1] Coolidge}, p.~21 (\emph{centre of gravity}). The coefficients may be negative. When their sum is zero the center lies at infinity or there is none.}
\TermRow{3}{Coefficient; Coefficienten; Coëfficient; Coëfficienten}{coefficient}{MB1-6}{p.~6. \Go{ref-5}{[5] Kormes}, p.~671. Of a point: its weight. Only the ratios matter.}
\TermRow{4}{Fundamentalpunct; Fundamentalpuncte; Fundamentalpuncten}{fundamental point}{MB1-6}{p.~6. \Go{ref-5}{[5] Kormes}, p.~672. A point of reference for all the others.}
\TermRow{5}{Fundamentaldreieck}{fundamental triangle}{MB1-6}{p.~6. \Go{ref-5}{[5] Kormes}, p.~673; \Go{ref-10}{[10] Veblen and Young}, p.~174 (\emph{triangle of reference})}
\TermRow{6}{Fundamentalpyramide}{fundamental pyramid}{MB1-6}{p.~6. \Go{ref-10}{[10] Veblen and Young}, p.~190 (\emph{tetrahedron of reference})}
\TermRow{7}{Fundamentallinie; Fundamentallinien}{fundamental line}{MB1-6}{p.~6. A line through two fundamental points.}
\TermRow{8}{Fundamentalebene; Fundamentalebenen}{fundamental plane}{MB1-14}{p.~14}
\TermRow{9}{Ausdruck; Ausdrücke}{expression}{MB1-7}{p.~7. A sum of points with coefficients that represents a point, a line or a surface. It is no equation.}
\TermRow{10}{unendlich entfernt; unendlich entfernter; unendlich entfernte}{infinitely distant, at infinity}{MB1-14}{p.~14. \Go{ref-5}{[5] Kormes}, p.~671}
\TermRow{11}{Punctgrösse; Punctgrössen}{point magnitude}{MB1-613}{p.~613. Grassmann’s word: a point with a weight.}
\TermRow{12}{Strecke; Strecken}{directed segment; segment}{MB1-620}{p.~620. A line of given length and direction, in the sense of Grassmann, in the papers that say so; elsewhere a segment.}
\TermRow{13}{geometrische Addition; geometrische Summe}{geometric addition, geometric sum}{MB1-612}{p.~612. The addition of segments with their directions, today of vectors.}
\Subhead{Relationships of figures}
\TermRow{14}{Verwandtschaft; Verwandtschaften; verwandt}{relationship; related}{MB1-9}{p.~9. A correspondence between two figures, each point of the one belonging to a point of the other. The word for what later became a transformation. \emph{Relation} is a relation between the parts of one figure.}
\TermRow{15}{Relation; Relationen}{relation}{MB1-9}{p.~9. Between quantities or parts of one figure.}
\TermRow{16}{gleich und ähnlich; gleiche und ähnliche}{equal and similar}{MB1-17}{p.~17. \Go{ref-7}{[7] Manning}, p.~525. All distances agree. Two such solids need not be brought to coincide by a motion, and he keeps this apart from congruence.}
\TermRow{17}{Gleichheit}{equality}{MB1-6}{p.~6. The relationship of figures whose corresponding parts have equal areas or volumes.}
\TermRow{18}{Aehnlichkeit}{similarity}{MB1-10}{p.~10}
\TermRow{19}{Congruenz; congruent}{congruence, congruent}{MB1-17}{p.~17. The figures can be brought to coincide.}
\TermRow{20}{Coincidenz; coincidiren}{coincidence, coincide}{MB1-77}{p.~77. \Go{ref-7}{[7] Manning}, p.~526}
\TermRow{21}{Affinität; affin}{affinity, affine}{MB1-9}{p.~9. \Go{ref-2}{[2] Cremona}, p.~18. The word is Euler’s. Parallel lines remain parallel.}
\TermRow{22}{Collineation; Collineationsverwandtschaft; collinear}{collineation, relationship of collineation; collinear}{MB1-10}{p.~10. \Go{ref-5}{[5] Kormes}, p.~674; \Go{ref-10}{[10] Veblen and Young}, p.~71. Points on a line go over into points on a line. The word is his, of 1827.}
\TermRow{23}{Kreisverwandtschaft; kreisverwandt}{circular transformation; related by a circular transformation}{MB1-XXI}{p.~XXI. \Go{ref-1}{[1] Coolidge}, p.~11; \Go{ref-8}{[8] Reye}, p.~208. Circles go over into circles. Today a Möbius transformation, or its product with a reflection.}
\TermRow{24}{duales Verhältniss; Dualität}{dual relationship, duality}{MB1-594}{p.~594. \Go{ref-3}{[3] Delphenich}, p.~1}
\Subhead{Ratios and nets}
\TermRow{25}{Doppelschnittsverhältniss; Doppelschnittsverhältnisse; Doppelschnittsverhältnissen}{cross-ratio}{MB1-11}{p.~11. \Go{ref-5}{[5] Kormes}, p.~675 (\emph{anharmonic ratio}); \Go{ref-11}{[11] Whittaker and Watson}, p.~531. His word of 1827, literally \emph{double division ratio}. Later he says \emph{Doppelverhältniss}.}
\TermRow{26}{Doppelverhältniss; Doppelverhältnisse}{cross-ratio}{MB1-XIV}{p.~XIV. \Go{ref-11}{[11] Whittaker and Watson}, p.~531; \Go{ref-8}{[8] Reye}, p.~65}
\TermRow{27}{Dreieckschnittsverhältniss; Dreieckschnittsverhältnisse; Vieleckschnittsverhältniss; Vieleckschnittsverhältnisse}{triangle division ratio, polygonal division ratio}{MB1-12}{p.~12. The product of the ratios in which the sides of a triangle or polygon are divided one after another.}
\TermRow{28}{Exponent; Exponenten}{exponent}{MB1-26}{p.~26. Of a ratio: its value, the quotient of its terms. The word was usual at the time.}
\TermRow{29}{harmonisch}{harmonic, harmonically}{MB1-240}{p.~240. \Go{ref-1}{[1] Coolidge}, p.~9. A cross-ratio of \(-1\).}
\TermRow{30}{geometrisches Netz; Netz; Netze}{net}{MB1-19}{p.~19. \Go{ref-5}{[5] Kormes}, p.~674. Of points: built up from four points in the plane by drawing lines and taking intersections, again and again. Of a polyhedron: its picture in the plane.}
\TermRow{31}{Hauptpunct; Hauptpuncte; Hauptpuncten}{principal point}{MB1-244}{p.~244. A point from which a net is begun.}
\Subhead{Lines, surfaces, contact}
\TermRow{32}{Gerade; gerade Linie}{straight line}{MB1-7}{p.~7. Often the segment between two points.}
\TermRow{33}{Linie; Linien}{line; curve}{MB1-5}{p.~5. Straight or curved. Of the third order: all that one equation represents, which can consist of several curves.}
\TermRow{34}{Grenzpunct; Grenzpuncte}{endpoint}{MB1-25}{p.~25. \Go{ref-5}{[5] Kormes}, p.~670}
\TermRow{35}{Durchschnitt; Durchschnittspunct; Durchschnittslinie}{intersection, point of intersection}{MB1-14}{p.~14}
\TermRow{36}{Berührung; Berührungspunct}{contact, point of contact}{MB1-7}{p.~7. \Go{ref-10}{[10] Veblen and Young}, p.~112}
\TermRow{37}{Asymptote; Asymptoten; Asymptosis}{asymptote; asymptotic contact}{MB1-15}{p.~15. \Go{ref-8}{[8] Reye}, p.~90. \emph{Asymptosis}: contact at an infinitely distant point, which has an order like other contact.}
\TermRow{38}{Wendungspunct; Wendepunct; Wendepuncte; Wendepuncten}{point of inflection}{MB1-15}{p.~15. \Go{ref-9}{[9] Salmon, space}, p.~236 (\emph{point of inflexion})}
\TermRow{39}{Spitze; Spitzen; Rückkehrpunct}{cusp; vertex, point}{MB1-13}{p.~13. \Go{ref-1}{[1] Coolidge}, p.~204. Of a curve; of a pyramid or a triangle it is a vertex.}
\TermRow{40}{Doppelpunct; Doppelpuncte}{double point}{MB1-18}{p.~18. \Go{ref-1}{[1] Coolidge}, p.~27. Of a curve. Of an involution: a point that belongs to itself.}
\TermRow{41}{Krümmungsebene}{osculating plane}{MB1-15}{p.~15. \Go{ref-1}{[1] Coolidge}, p.~159}
\TermRow{42}{abwickelbare Fläche; abwickelbare Flächen; abwickelbaren}{developable surface}{MB1-16}{p.~16. \Go{ref-9}{[9] Salmon, space}, p.~104; \Go{ref-4}{[4] Goursat}, p.~80}
\TermRow{43}{Wendungscurve}{edge of regression}{MB1-144}{p.~144. \Go{ref-9}{[9] Salmon, space}, p.~285. He adds the French \emph{arête de rebroussement}.}
\TermRow{44}{hyperbolisches Hyperboloid; hyperbolische Hyperboloid; hyperbolischen Hyperboloids}{hyperboloid of one sheet}{MB1-8}{p.~8. \Go{ref-8}{[8] Reye}, p.~130}
\TermRow{45}{Kegelschnitt; Kegelschnitte}{conic, conic section}{MB1-1}{p.~1. \Go{ref-10}{[10] Veblen and Young}, p.~36}
\TermRow{46}{Durchmesser}{diameter}{MB1-21}{p.~21. Also the line through the midpoints of parallel chords.}
\TermRow{47}{zugeordnete Durchmesser; zusammengehörige Durchmesser; zusammengehörige Halbmesser}{conjugate diameters}{MB1-156}{p.~156. \Go{ref-8}{[8] Reye}, p.~114}
\TermRow{48}{Mittelpunct}{center; midpoint}{MB1-21}{p.~21. The center of a circle, conic or body; the midpoint of a segment.}
\TermRow{49}{Ordnung}{order}{MB1-7}{p.~7. Of a line, a surface, an involution, a basis.}
\TermRow{50}{Gattung; Art; Arten}{genus; species}{MB1-5}{p.~5. In the classification of lines of the third order: \emph{Gattung} by collineation, \emph{Art} by affinity. The genus of a surface is another thing.}
\TermRow{51}{Polare; Pol}{polar, pole}{MB1-587}{p.~587. \Go{ref-10}{[10] Veblen and Young}, p.~52 (\emph{pole and polar})}
\TermRow{52}{Potenz}{power}{MB1-81}{p.~81. \Go{ref-1}{[1] Coolidge}, p.~13 (\emph{power of}). Of a point with respect to a circle, and of a number.}
\TermRow{53}{imaginärer Kreis; imaginäre Kreise}{imaginary circle}{MB1-XXII}{p.~XXII. \Go{ref-1}{[1] Coolidge}, p.~195. With a real center and a negative square of the radius.}
\TermRow{54}{conjugirte Kreise; conjugirt}{conjugate circles, conjugate}{MB1-8}{p.~8}
\TermRow{55}{Flächeninhalt; Inhalt}{area; volume}{MB1-13}{p.~13. \Go{ref-5}{[5] Kormes}, p.~672. With a sign that depends on the order of the letters.}
\TermRow{56}{Vieleck; Vielecke}{polygon}{MB1-12}{p.~12. Its sides may cross.}
\TermRow{57}{Polyëder; Polyeder}{polyhedron}{MB1-XXIII}{p.~XXIII}
\TermRow{58}{möglich; unmöglich}{real; imaginary}{MB1-32}{p.~32. Of roots, factors and values, as was usual at the time. In other places possible and impossible.}
\Subhead{The sphere}
\TermRow{59}{Sphärik}{spherical geometry}{MB1-XXI}{p.~XXI}
\TermRow{60}{Zwillingscurve}{twin curve}{MB1-XXI}{p.~XXI. Two closed curves on the sphere, each consisting of the antipodes of the other.}
\TermRow{61}{reciprok; reciproke; reciproken}{reciprocal}{MB1-230}{p.~230}
\Subhead{Involution and symmetry}
\TermRow{62}{Involution; Involutionen}{involution, involutory}{MB1-XXII}{p.~XXII. \Go{ref-1}{[1] Coolidge}, p.~12. First of pairs of points, then also of points in cycles of three, four and more.}
\TermRow{63}{Centralpunct}{central point}{MB1-XIX}{p.~XIX}
\TermRow{64}{Doppelwinkel}{double angle}{MB1-XXI}{p.~XXI. The difference of two angles that belong to four points. It is not twice an angle.}
\TermRow{65}{Quaternion; Quaternionen}{quaternion}{MB1-328}{p.~328. A quantity that depends on four points. In the paper on Hamilton’s quaternions the word has Hamilton’s sense.}
\TermRow{66}{Richtung; Sinn}{direction; sense}{MB1-6}{p.~6. \Go{ref-8}{[8] Reye}, p.~14}
\TermRow{67}{symmetrisch; Symmetrie}{symmetric, symmetry}{MB1-41}{p.~41. \Go{ref-1}{[1] Coolidge}, p.~22. A figure is symmetric when it is equal and similar to itself in more than one way.}
\TermRow{68}{regulär; reguläre; regulären}{regular}{MB1-402}{p.~402. \Go{ref-6}{[6] Lamb}, p.~164}
\TermRow{69}{Axe; Axen}{axis}{MB1-7}{p.~7}
\TermRow{70}{Hauptaxe; Hauptaxen}{principal axis}{MB1-135}{p.~135. \Go{ref-8}{[8] Reye}, p.~193 (\emph{principal axes})}
\TermRow{71}{Tetraeder; Octaëder}{tetrahedron, hexahedron, octahedron, dodecahedron, icosahedron}{MB1-160}{p.~160. \Go{ref-10}{[10] Veblen and Young}, p.~37. The hexahedron is the cube.}
\Subhead{Statics}
\TermRow{72}{Kraft; Kräfte}{force}{MB1-547}{p.~547. \Go{ref-6}{[6] Lamb}, p.~13}
\TermRow{73}{Gleichgewicht; Gleichgewichte}{equilibrium}{MB1-6}{p.~6. \Go{ref-6}{[6] Lamb}, p.~189}
\TermRow{74}{Angriffspunct; Angriffspuncte}{point of application}{MB1-XIX}{p.~XIX}
\TermRow{75}{gleichwirkend}{equivalent}{MB1-552}{p.~552. Of two systems of forces.}
\TermRow{76}{Resultante; resultirende}{resultant}{MB1-158}{p.~158}
\TermRow{77}{Kräftepaar; Kräftepaare}{couple}{MB1-548}{p.~548. \Go{ref-9}{[9] Salmon, space}, p.~579. Poinsot’s \emph{couple}: two equal parallel forces in opposite directions.}
\TermRow{78}{Moment}{moment}{MB1-558}{p.~558. \Go{ref-1}{[1] Coolidge}, p.~23}
\TermRow{79}{Zusammensetzung; Zerlegung}{composition; resolution}{MB1-185}{p.~185. Of forces, motions and rotations.}
\TermRow{80}{Nullpunct; Nullebene}{null point, null plane}{MB1-XIX}{p.~XIX. \Go{ref-10}{[10] Veblen and Young}, p.~324. The plane of all axes through a point about which the moment of the system is zero. The names are his, of 1837.}
\TermRow{81}{Centrallinie; Centralebene}{central line, central plane}{MB1-XIX}{p.~XIX. They contain the centers of the systems of parallel components.}
\TermRow{82}{Mittelpunct der Kräfte; Mittelpunct von Kräften}{center of forces}{MB1-XIX}{p.~XIX. The point through which the resultant always passes when the body is turned and the forces keep their directions.}
\TermRow{83}{Axe des Gleichgewichts; Axen des Gleichgewichts}{axis of equilibrium}{MB1-XIX}{p.~XIX. The body can be turned about it and the forces, which keep their directions, remain in equilibrium.}
\TermRow{84}{Verrückung}{displacement}{MB1-556}{p.~556. \Go{ref-6}{[6] Lamb}, p.~39}
\TermRow{85}{Drehung; Drehungen}{rotation}{MB1-545}{p.~545. \Go{ref-1}{[1] Coolidge}, p.~64}
\TermRow{86}{fortschreitende Bewegung; Fortrückung; Fortbewegung}{translation}{MB1-144}{p.~144. \Go{ref-1}{[1] Coolidge}, p.~311}
\TermRow{87}{virtuelle Geschwindigkeit; virtuellen Geschwindigkeiten}{virtual velocity}{MB1-XIX}{p.~XIX. A virtual displacement along the force.}
\TermRow{88}{Grundsatz; Grundsätze}{axiom, principle}{MB1-10}{p.~10}
\TermRow{89}{Unbeweglichkeit; Beweglichkeit; unendlich kleine Beweglichkeit}{immobility, mobility, infinitesimal mobility}{MB1-569}{p.~569}
\TermRow{90}{Bedingungsgleichung; Bedingungsgleichungen}{equation of condition}{MB1-14}{p.~14}
\Subhead{The form of the text}
\TermRow{91}{Zusatz; Zusätze}{Addition}{MB1-19}{p.~19. A paragraph that adds examples, remarks or consequences.}
\TermRow{92}{Lehrsatz; Lehrsätze}{theorem}{MB1-12}{p.~12}
\TermRow{93}{Aufgabe; Aufgaben}{problem}{MB1-1}{p.~1}
\TermRow{94}{folglich u. s. w}{hence, etc.}{MB1-526}{p.~526. He breaks off a proof whose end is plain.}
\TermRow{95}{Nachlass}{papers left by Möbius}{MB1-634}{p.~634}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX, VOLUME I \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in this volume or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each piece; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here.  A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{Points with weights}
\KSym{MB1-25}{p.~25}{\(AB\)}{The segment from \(A\) to \(B\) with its sign, positive when one goes from \(A\) to \(B\) in the direction chosen as positive on the line. Hence \(AB+BA=0\).}
\KSym{MB1-26}{p.~26}{\(a.AA'\)}{The point set low is a sign of multiplication, here between the weight \(a\) and the parallel segment \(AA'\). It is never a decimal point.}
\KSym{MB1-37}{p.~37}{\(aA+bB+cC+dD+\ldots=(a+b+c+d+\ldots)S\)}{\(S\) is the center of gravity of \(A,B,\ldots\) with the weights \(a,b,\ldots\). The sign of equality requires equal sums of the weights on both sides.}
\KSym{MB1-38}{p.~38}{\(aA+bB+cC+\ldots=0\)}{These points with these weights have no center of gravity at all. The sum of the weights is 0, and each point is the center of gravity of the others.}
\KSym{MB1-39}{p.~39}{\(\equiv\)}{Both sides have the same center of gravity, whatever the sums of the weights. Only the ratios of the weights on each side count, so the sign means the same point. It is no congruence and no identity.}
\KSym{MB1-40}{p.~40}{\(ABC\)}{The area of the triangle with its sign, positive when \(A,B,C\) follow one another in the sense chosen as positive. An exchange of two letters changes the sign.}
\KSym{MB1-41}{p.~41}{\(ABCD\)}{The volume of the triangular pyramid with its sign, which again depends on the order of the four letters. On \Go{en-f-MB1-42}{p.~42} the 24 orders are divided into two groups of 12.}
\KSym{MB1-52}{p.~52}{\(\overline{ABC},\ \overline{BC},\ \overline{A}\)}{Three of the seven regions into which the sides of the fundamental triangle divide the plane: the triangle, the region across the side \(BC\), and the region at the vertex \(A\) opposite to the triangle. The stroke does not mean a segment.}
\KSym{MB1-55}{p.~55}{\(\overline{\overline{ABCD}},\ \overline{\overline{A}}\)}{Two strokes mark the regions into which the four planes of the fundamental pyramid divide space.}
\KSym{MB1-58}{p.~58}{\(A_{\prime},\ B_{\prime}\)}{A stroke below, read like a prime. Here it marks new fundamental points, and on \Go{en-f-MB1-97}{p.~97} the points that belong to the value \(-i\) of the variable.}
\KSym{MB1-72}{p.~72}{\((AB)\)}{The point where a given plane cuts the line \(AB\). On \Go{en-f-MB1-257}{p.~257} the same sign returns for the point \(aA-bB\).}
\KSym{MB1-78}{p.~78}{\((bc),\ (abc)\)}{Determinants. \((bc)\) is the sum \(b'c''-b''c'+b''c-bc''+bc'-b'c\), and \((abc)\) is \(a(bc)+b(ca)+c(ab)\).}
\Subhead{Curves and surfaces}
\KSym{MB1-81}{p.~81}{\(v\)}{The variable in the expression of a curve. The weights of the fundamental points are polynomials in \(v\), and every value gives one point. The order is the degree of these polynomials after simplification.}
\KSym{MB1-96}{p.~96}{\(\mathfrak A,\ \mathfrak B,\ \mathfrak C,\ldots,\quad \mathfrak a,\ \mathfrak b,\ \mathfrak c,\ldots\)}{The points and weights found from the expression of a curve and its successive derivatives at the value \(v'\). \(\mathfrak A\) is the point of the curve, and \(\mathfrak A\mathfrak B\) is in general the tangent.}
\KSym{MB1-96}{p.~96}{\((N)\)}{The curve of order \(n\) written as a series in \(x\). Its beginnings I), II), III) are curves of order 1, 2, 3 that have contact with it. On \Go{en-f-MB1-104}{p.~104} the asterisk marks a second series \((N^{*})\), whose beginnings cut it in 2, 3 and 4 points instead of having contact with it at one.}
\KSym{MB1-96}{p.~96}{\(i\)}{An infinitely small value of the variable \(x\), and in \S~84, on \Go{en-f-MB1-104}{p.~104}, a finite constant. It is the imaginary unit only in the papers, as on \Go{en-f-MB1-423}{p.~423} and \Go{en-f-MB1-600}{p.~600}.}
\Subhead{Cross-ratios and nets}
\KSym{MB1-221}{p.~221}{\((A,B,C,D)\)}{The cross-ratio \(\frac{AC}{CB}:\frac{AD}{DB}\). The two ends come before the two points of division. Other books order the four points differently and then get another of the six values on \Go{en-f-MB1-223}{p.~223}.}
\KSym{MB1-228}{p.~228}{\((A,B,CE,DE)\)}{A cross-ratio in which a pair of letters stands for a point, the intersection of that line with the line of the two single points.}
\KSym{MB1-230}{p.~230}{\({}^{e}(c,d,b,a)\)}{The cross-ratio of the four points in which the line \(e\) is cut by the lines \(c,d,b,a\), in this order. In space \(e\) is replaced by a pair such as \(\alpha\beta\), the intersection of two planes (\Go{en-f-MB1-236}{p.~236}).}
\KSym{MB1-237}{p.~237}{\(BC\cdot AD\equiv A'\)}{The raised dot between two lines stands for their point of intersection. It is no product.}
\KSym{MB1-244}{p.~244}{\(\varphi,\ \chi,\ \psi\)}{The rational numbers by which the weights \(a,b,c\) of the fourth principal point are multiplied to give another point of the net. In \S~219 they may be irrational, and they stay the same for corresponding points of two planes.}
\KSym{MB1-252}{p.~252}{\([AB]\)}{The point where the line \(AB\) meets the plane through the other three of the five principal points in space.}
\KSym{MB1-263}{p.~263}{\(\frac{IP}{PK}\cdot\frac{KQ}{QL}\cdot\frac{LR}{RI}\)}{A triangle division ratio, the product of the ratios in which three points divide the sides in turn. Here the raised dot does multiply. On \Go{en-f-MB1-301}{p.~301} the same thing is written \((BA':A'C)(CB':B'A)(AC':C'B)\).}
\KSym{MB1-297}{p.~297}{\(\varepsilon A+\varepsilon'B+C+E=0\)}{In the abbreviated calculus each capital letter includes its own weight, so \(A\) stands for what was \(aA\). A letter alone therefore no longer has the weight 1.}
\Subhead{Conics and duality}
\KSym{MB1-336}{p.~336}{\(\mathfrak{d},\ \mathfrak{e}\)}{The fourth and the fifth of five straight lines that a conic is to touch. The other three are the fundamental lines.}
\KSym{MB1-360}{p.~360}{\(\mathrm{t}A\)}{The tangent of the conic at the point \(A\).}
\KSym{MB1-368}{p.~368}{\(a\cdot b^{-}d\cdot e\)}{The straight line through the points \(a\cdot b\) and \(d\cdot e\). The raised stroke joins two points as the raised dot joins two lines. It is no exponent.}
\Subhead{Polygons in a circle}
\KSym{MB1-402}{p.~402}{\(\sin\alpha^{2}\)}{The square of the sine. Möbius also writes \(\sin^{2}\alpha\), sometimes in the same formula.}
\KSym{MB1-411}{p.~411}{\(2\alpha,\ 2\beta,\ldots,\quad 2a,\ 2b,\ldots\)}{The arcs and the sides of the polygon. The letters \(a,b,\ldots\) are thus half the sides, which changes the numerical factors in known formulas such as that for the area on \Go{en-f-MB1-437}{p.~437}.}
\KSym{MB1-413}{p.~413}{\(\Sigma\sin(-\alpha+\beta+\gamma+\delta+\varepsilon)\)}{A product, although the sign is a capital sigma. One multiplies the five sines in which one arc at a time is negative. On \Go{en-f-MB1-621}{p.~621} the same letter is a sum.}
\KSym{MB1-427}{p.~427}{\(2m+1.2m\)}{The product \((2m+1)\,2m\). In such quotients the low dot binds less closely than the plus sign.}
\Subhead{The other papers on geometry}
\KSym{MB1-463}{p.~463}{\(Aa\)}{The triangle with the vertex \(A\) and the segment \(a\) as base, with its sign. \(\frac{Aa}{Ba}\) is a ratio of two areas.}
\KSym{MB1-510}{p.~510}{\([AB],\ [\alpha\beta]\)}{A force that acts along the line \(AB\), or along the intersection of the planes \(\alpha\) and \(\beta\). Its magnitude is not given by the letters.}
\KSym{MB1-525}{p.~525}{\(t_x,\ t_y,\ u_x,\ u_y\)}{The partial derivatives of \(t\) and \(u\). In \S~5, on \Go{en-f-MB1-528}{p.~528}, \(u_x\) changes its meaning, because \(u\) is then a function of \(t\) and \(x\).}
\KSym{MB1-557}{p.~557}{\(AB,\ CD,\ EF,\ldots\)}{In the paper on rotations \(AB\) is an infinitely small rotation about the line \(AB\). The length of the segment gives the angle, and the order of the letters the sense. \(BA\) cancels it.}
\KSym{MB1-562}{p.~562}{\(a_t,\ [a_tb_u]\)}{A segment of length \(t\) on the line \(a\), and the volume of the pyramid that has \(a_t\) and \(b_u\) as opposite edges.}
\KSym{MB1-575}{p.~575}{\([\alpha],\ [\beta],\ldots\)}{The reciprocal of the product of the sines of the differences between \(\alpha\) and each of the other angles.}
\KSym{MB1-599}{p.~599}{\(\operatorname{tr}OAB,\ \operatorname{sect}OAM\)}{The area of the triangle and of the sector of the conic.}
\KSym{MB1-608}{p.~608}{\(A-B+C-D+E-F\)}{The geometric sum \(AB+CD+EF\). In this paper of 1844 the initial point has the plus sign, so \(AB\) is written \(A-B\). In the paper of 1847, on \Go{en-f-MB1-621}{p.~621}, \(AB\) is \(B-A\), as is usual today.}
\KSym{MB1-616}{p.~616}{\(AB=CD\)}{The two segments have the same length and the same direction, as with vectors today.}
\KSym{MB1-618}{p.~618}{\(AB\times CD\)}{The inner product, the product of the lengths and the cosine of the angle. Today the cross usually marks the other product, whose length contains the sine.}
\KSym{MB1-620}{p.~620}{\(XA\)}{A point magnitude. \(X\) is an undetermined point common to all such segments in an equation, and the equation has to hold for every position of \(X\).}
\KSym{MB1-627}{p.~627}{\([X],\ [O]\)}{The sum \(\Delta+\sum\alpha XA^{2}\) as a function of the undetermined point \(X\), and its value at a fixed point \(O\).}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX, VOLUME I \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood 24 that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{1}{or-f-MB1-XV}{p.~XV}{Zeitgenossen \Hl{gefnnden} hat, liegen}{Zeitgenossen \Hl{gefunden} hat, liegen}{}
\Mis{2}{or-f-MB1-XVI}{p.~XVI}{les propriétés \Hl{d'une} système de}{les propriétés \Hl{d'un} système de}{}
\MisW{3}{or-f-MB1-XVI}{p.~XVI}{\Sp{Gergonne} a \Hl{établi.«} Diese Vermuthung}{\Sp{Gergonne} a \Hl{établie.«} Diese Vermuthung}{belongs to “la théorie”; Cauchy's own text was not compared}
\Mis{4}{or-f-MB1-XIX}{p.~XIX}{Functionen der \Hl{Kräftte} und der}{Functionen der \Hl{Kräfte} und der}{}
\Mis{5}{or-f-MB1-XXI}{p.~XXI}{einander so \Hl{entprechen}, dass je}{einander so \Hl{entsprechen}, dass je}{}
\Mis{6}{or-f-MB1-XXIII}{p.~XXIII}{\Sp{Möbius}'schen \Hl{Polydern} hat zehn}{\Sp{Möbius}'schen \Hl{Polyedern} hat zehn}{}
\Mis{7}{or-f-MB1-XXIII}{p.~XXIII}{dasselbe ist \Hl{zweiseitig}, so dass}{dasselbe ist \Hl{einseitig}, so dass}{\emph{Uncertain.} \(6-15+10=1\), and one comes to the other side of a triangle: the surface is one-sided. Perhaps Baltzer meant a “Doppelfläche”.}
\MisW{8}{or-f-MB1-XXIII}{p.~XXIII}{Oberfläche fortgehend \Hl{anf} die conträre}{Oberfläche fortgehend \Hl{auf} die conträre}{}
\MisW{9}{or-f-MB1-XXIV}{p.~XXIV}{gesammelten Werke \Hl{Werke }\Sp{Möbius}' neu}{gesammelten Werke \Sp{Möbius}' neu}{the word is printed twice}
\Mis{10}{or-f-MB1-21}{p.~21}{Eigenschaften \Hl{des} Asymptoten}{Eigenschaften \Hl{der} Asymptoten}{}
\MisW{11}{or-f-MB1-29}{p.~29}{\(B'\), \(C'\), \Hl{\(D\)} die resp. Durchschnittspuncte}{\(B'\), \(C'\), \Hl{\(D'\)} die resp. Durchschnittspuncte}{the point of intersection on the parallel through \(D\); so in the formula below}
\Mis{12}{or-f-MB1-31}{p.~31}{\(PP'+c.CC'+\ldots n.NN'\)}{\(PP'+c.CC'+\ldots\Hl{+} n.NN'\)}{so in the line above}
\Mis{13}{or-f-MB1-38}{p.~38}{\(a+b+c\ldots\)}{\(a+b+c\Hl{+}\ldots\)}{so everywhere else, as in \(f+g+\ldots\)}
\Mis{14}{or-f-MB1-42}{p.~42}{\(\Hl{ADBC}\)}{\(\Hl{ADCB}\)}{\(ADBC\) stands already in the left column; \(ADCB\) is missing and has the opposite sign}
\Mis{15}{or-f-MB1-42}{p.~42}{\(\Hl{ABDC}\)}{\(\Hl{BADC}\)}{the exchanges that follow start from \(BADC\); \(ABDC\) has the opposite sign}
\Mis{16}{or-f-MB1-53}{p.~53}{ob \(P\) in \Hl{\(\overline{PC}\)} oder \(\overline{A}\) enthalten}{ob \(P\) in \Hl{\(\overline{BC}\)} oder \(\overline{A}\) enthalten}{the direction passes through the fields \(\overline{BC}\) and \(\overline{A}\); there is no field \(\overline{PC}\)}
\Mis{17}{or-f-MB1-55}{p.~55}{die Pyramide Fig. \Hl{5} giebt Fig. 6}{die Pyramide Fig. \Hl{4} giebt Fig. 6}{Fig. 5 is the plane triangle; the pyramid is Fig. 4}
\MisW{18}{or-f-MB1-59}{p.~59}{Fundamentallinien \(B_{\prime}C_{\prime}\), \(A_{\prime}B_{\prime}\), d. h.}{Fundamentallinien \(B_{\prime}C_{\prime}\), \Hl{\(C_{\prime}A_{\prime}\),}\(A_{\prime}B_{\prime}\), d. h.}{the three new lines divide the plane into seven fields}
\Mis{19}{or-f-MB1-59}{p.~59}{dritte ist; in \Hl{\(B_{\prime}\)}, wenn u. s. w.}{dritte ist; in \Hl{\(\overline{B_{\prime}}\)}, wenn u. s. w.}{the field is meant, not the point}
\Mis{20}{or-f-MB1-73}{p.~73}{\(\displaystyle -\frac{1}{\beta})(BD+(\frac{1}{\beta}-\frac{1}{\gamma}\)}{\(\displaystyle -\frac{1}{\beta})(BD\Hl{)}+(\frac{1}{\beta}-\frac{1}{\gamma}\)}{}
\Mis{21}{or-f-MB1-74}{p.~74}{\(B+\delta yC-(\alpha+\beta x+\gamma y)\Hl{C}\)}{\(B+\delta yC-(\alpha+\beta x+\gamma y)\Hl{D}\)}{the intersections \((AD)\), \((BD)\), \((CD)\) give this term; so in the simplified expression below}
\Mis{22}{or-f-MB1-78}{p.~78}{\(xB+yC+a''+b''x+c''\)}{\(xB+yC+\Hl{(}a''+b''x+c''\)}{}
\Mis{23}{or-f-MB1-81}{p.~81}{\(B+(c+c'v+c''\Hl{v})C\)}{\(B+(c+c'v+c''\Hl{v^{2}})C\)}{the third coefficient is of the second degree like the other two}
\Mis{24}{or-f-MB1-84}{p.~84}{\(\displaystyle m=\Hl{\frac{1}{2}}\pm\frac{1}{2}\sqrt{\frac{4\alpha-1}{3}}\)}{\(\displaystyle m=\Hl{-\frac{1}{2}}\pm\frac{1}{2}\sqrt{\frac{4\alpha-1}{3}}\)}{from \(n+2mn=n^{2}\) follows \(m=\frac{1}{2}(n-1)\)}
\MisW{25}{or-f-MB1-86}{p.~86}{Im Ausdrucke VIII) ist die Summe}{\Hl{3)}Im Ausdrucke VIII) ist die Summe}{third of the three cases; 1) and 2) stand before VI) and VII)}
\Mis{26}{or-f-MB1-90}{p.~90}{intersectio \Hl{scctionem} conicam}{intersectio \Hl{sectionem} conicam}{}
\MisW{27}{or-f-MB1-91}{p.~91}{durch \Hl{Veränderuug} der Fundamentalpuncte}{durch \Hl{Veränderung} der Fundamentalpuncte}{}
\Mis{28}{or-f-MB1-91}{p.~91}{\(x^{n})B+(\gamma+\ldots+\gamma^{(n)}\Hl{x})C\)}{\(x^{n})B+(\gamma+\ldots+\gamma^{(n)}\Hl{x^{n}})C\)}{as in the other two coefficients}
\Mis{29}{or-f-MB1-97}{p.~97}{\(\Hl{v}=-i\)}{\(\Hl{x}=-i\)}{\(i\) is the value of \(x=v-v'\) in I), II), III)}
\MisW{30}{or-f-MB1-99}{p.~99}{nicht \Hl{vorhanhanden} zu betrachten.}{nicht \Hl{vorhanden} zu betrachten.}{syllable printed twice at the line break}
\Mis{31}{or-f-MB1-104}{p.~104}{\(\mathfrak{a}\mathfrak{A}+\mathfrak{b}i'\mathfrak{B}+\mathfrak{c}(i'-i)\mathfrak{C}\)}{\(\mathfrak{a}\mathfrak{A}+\mathfrak{b}i'\mathfrak{B}+\mathfrak{c}\Hl{i'}(i'-i)\mathfrak{C}\)}{\(x=i'\) put into \(\mathfrak{c}x(x-i)\); so in the next line with \(i''\)}
\Mis{32}{or-f-MB1-111}{p.~111}{\(\equiv\mathfrak{b}i\Hl{\mathfrak{B}}+\mathfrak{c}i^{2}\mathfrak{C}\equiv\mathfrak{b}\mathfrak{B}'+\mathfrak{c}i\mathfrak{C}\)}{\(\equiv\mathfrak{b}i\Hl{\mathfrak{B}'}+\mathfrak{c}i^{2}\mathfrak{C}\equiv\mathfrak{b}\mathfrak{B}'+\mathfrak{c}i\mathfrak{C}\)}{\(\mathfrak{a}\mathfrak{A}+\mathfrak{b}i\mathfrak{B}=\mathfrak{b}i\mathfrak{B}'\) for \(\mathfrak{a}=0\); so also \(\mathfrak{C}'\) in the next line and \(\mathfrak{B}'\) after the second \(\equiv\)}
\Mis{33}{or-f-MB1-114}{p.~114}{\(\mathfrak{F}'\equiv\Hl{\mathfrak{e}}\mathfrak{E}'+\mathfrak{f}i^{3}\mathfrak{F}\)}{\(\mathfrak{F}'\equiv\Hl{\mathfrak{c}}\mathfrak{E}'+\mathfrak{f}i^{3}\mathfrak{F}\)}{the coefficient sum of \(\mathfrak{E}'\) is \(\mathfrak{c}i^{2}\), as \(\mathfrak{E}'\equiv\mathfrak{c}\mathfrak{C}'+\ldots\) in the line before}
\Mis{34}{or-f-MB1-114}{p.~114}{\(\mathfrak{F}_{\prime}\equiv\Hl{\mathfrak{e}}\mathfrak{E}'-\mathfrak{f}i^{3}\mathfrak{F}\)}{\(\mathfrak{F}_{\prime}\equiv\Hl{\mathfrak{c}}\mathfrak{E}'-\mathfrak{f}i^{3}\mathfrak{F}\)}{the same as in \(\mathfrak{F}'\) beside it}
\Mis{35}{or-f-MB1-122}{p.~122}{hierin den \Hl{Coefficient} von \(D\)}{hierin den \Hl{Coefficienten} von \(D\)}{so in the same sentence}
\Mis{36}{or-f-MB1-122}{p.~122}{\(\displaystyle B+c(\frac{2}{3}v'^{2}+v'x\Hl{C)}\)}{\(\displaystyle B+c(\frac{2}{3}v'^{2}+v'x\Hl{)C}\)}{\(C\) belongs outside the bracket}
\Mis{37}{or-f-MB1-123}{p.~123}{l'Analyse à la \Hl{Géometrie}, partie II}{l'Analyse à la \Hl{Géométrie}, partie II}{}
\Mis{38}{or-f-MB1-125}{p.~125}{\(A+vB+\Hl{w^{3}}C\)}{\(A+vB+\Hl{v^{3}}C\)}{\(w=v^{2}\) put into \(vwC\)}
\MisW{39}{or-f-MB1-133}{p.~133}{sind, \(PQ\) und \Hl{und }\(RS\) zu den Axen}{sind, \(PQ\) und \(RS\) zu den Axen}{the word stands twice}
\Mis{40}{or-f-MB1-139}{p.~139}{\(cB+eC=\beta \Hl{B}\text{ und }dB+fC\)}{\(cB+eC=\beta \Hl{B_{\prime}}\text{ und }dB+fC\)}{\(B_{\prime}\), \(C_{\prime}\) are the new fundamental points of the next line}
\Mis{41}{or-f-MB1-139}{p.~139}{\(+eC=\beta B\text{ und }dB+fC=\gamma \Hl{C}\)}{\(+eC=\beta B\text{ und }dB+fC=\gamma \Hl{C_{\prime}}\)}{\(B_{\prime}\), \(C_{\prime}\) are the new fundamental points of the next line}
\Mis{42}{or-f-MB1-142}{p.~142}{den \Hl{Durchschnittpunct} (§. 48)}{den \Hl{Durchschnittspunct} (§. 48)}{so everywhere else}
\Mis{43}{or-f-MB1-149}{p.~149}{\(\Hl{DMCB}=DPBC\)}{\(\Hl{DMBC}=DPBC\)}{the order of the letters gives the sign; \(DMBC\) in the line before}
\Mis{44}{or-f-MB1-150}{p.~150}{dreigliedrige \Hl{\emph{A}usdruck} für einen}{dreigliedrige \Hl{Ausdruck} für einen}{letter from the italic type}
\Mis{45}{or-f-MB1-151}{p.~151}{sondern auch \Hl{dass} Verhältniss der}{sondern auch \Hl{das} Verhältniss der}{}
\Mis{46}{or-f-MB1-156}{p.~156}{Coefficienten von \Hl{\(B\)} und \(C\) einen}{Coefficienten von \Hl{\(A\)} und \(C\) einen}{the coefficients of \(A\) and \(C\) are \(2v\) and \(-2v(1-v)\)}
\Mis{47}{or-f-MB1-158}{p.~158}{derselben, und \Hl{umgehrt} aus der}{derselben, und \Hl{umgekehrt} aus der}{}
\MisW{48}{or-f-MB1-163}{p.~163}{vom zweiten \Hl{Gerade} sein, und würde}{vom zweiten \Hl{Grade} sein, und würde}{}
\Mis{49}{or-f-MB1-165}{p.~165}{\(v\), die \Hl{von} \(m^{2}\)ten Grade ist,}{\(v\), die \Hl{vom} \(m^{2}\)ten Grade ist,}{}
\Mis{50}{or-f-MB1-176}{p.~176}{auf \Hl{geometrischen} Wege gefunden}{auf \Hl{geometrischem} Wege gefunden}{}
\Mis{51}{or-f-MB1-177}{p.~177}{Seiten \Hl{der} Fundamentaldreiecks}{Seiten \Hl{des} Fundamentaldreiecks}{}
\Mis{52}{or-f-MB1-178}{p.~178}{aber leicht \Hl{zeigt }zeigen, dass}{aber leicht zeigen, dass}{the word stands twice}
\Mis{53}{or-f-MB1-180}{p.~180}{\(\displaystyle y'=\frac{C'B'}{CB}\Hl{x}\)}{\(\displaystyle y'=\frac{C'B'}{CB}\Hl{y}\)}{from the two formulas for \(y\) and \(y'\)}
\Mis{54}{or-f-MB1-183}{p.~183}{ausserhalb \Hl{jenen} Geraden gelegene}{ausserhalb \Hl{jener} Geraden gelegene}{the genitive follows ausserhalb everywhere else}
\MisW{55}{or-f-MB1-188}{p.~188}{bestimmten \Hl{Verhättnissen} stehende}{bestimmten \Hl{Verhältnissen} stehende}{}
\Mis{56}{or-f-MB1-190}{p.~190}{\(d'B+C\equiv (1+d+d')-dA\)}{\(d'B+C\equiv (1+d+d')\Hl{D}-dA\)}{the point \(D\) is missing; from \(dA+d'B+C=(1+d+d')D\)}
\MisW{57}{or-f-MB1-192}{p.~192}{entstehen, eine \Hl{unabhängige} Grösse (§.}{entstehen, eine \Hl{abhängige} Grösse (§.}{the other ratios are functions of these \(3(n-4)\) ratios, as § 151 shows and the conclusion requires}
\MisW{58}{or-f-MB1-202}{p.~202}{übrigen Puncte \Hl{\(E\)}, \(\ldots\) wird hierauf}{übrigen Puncte \Hl{\(E'\)}, \(\ldots\) wird hierauf}{a point of the system to be constructed, as in § 150}
\Mis{59}{or-f-MB1-203}{p.~203}{\(EDAB\), \(EABC\)\Hl{ gegeben}, welche \(E\)}{\(EDAB\), \(EABC\), welche \(E\)}{the word stands again at the end of the sentence}
\Mis{60}{or-f-MB1-205}{p.~205}{\(+rC+sD=e\Hl{F}+vfF+wgG\)}{\(+rC+sD=e\Hl{E}+vfF+wgG\)}{from the expression for \(E\) multiplied by 1; so two lines below}
\Mis{61}{or-f-MB1-205}{p.~205}{\(+\beta b''+\gamma \Hl{g''}+\delta d''=0\)}{\(+\beta b''+\gamma \Hl{c''}+\delta d''=0\)}{the coefficient of \(C\) in the expression for \(G\)}
\MisW{62}{or-f-MB1-207}{p.~207}{wie die \Hl{Dreicke} \(ABC\) und \(A'B'C'\).}{wie die \Hl{Dreiecke} \(ABC\) und \(A'B'C'\).}{}
\Mis{63}{or-f-MB1-211}{p.~211}{dem \Hl{einem} Ausdrucke dieselben}{dem \Hl{einen} Ausdrucke dieselben}{}
\MisW{64}{or-f-MB1-215}{p.~215}{Vierecken die \Hl{Spitze} gemein haben.}{Vierecken die \Hl{Spitzen} gemein haben.}{each pyramid has all four vertices of its quadrilateral}
\Mis{65}{or-f-MB1-217}{p.~217}{in \(A\) und \Hl{\(D\)} berührt wird; und}{in \(A\) und \Hl{\(B\)} berührt wird; und}{\(AD\) and \(BD\) are the tangents in \(A\) and \(B\), and meet in \(D\)}
\Mis{66}{or-f-MB1-221}{p.~221}{\(\Hl{ADBC}\)}{\(\Hl{ADCB}\)}{\(C\) and \(D\) both between \(A\) and \(B\); \(ADBC\) stands rightly among the negative cases below}
\Mis{67}{or-f-MB1-230}{p.~230}{\({}^{d}(a,b,\Hl{c,e}).{}^{e}(a,b\)}{\({}^{d}(a,b,\Hl{e,c}).{}^{e}(a,b\)}{the reciprocal of the right side of the formula before; so in § 185, I}
\Mis{68}{or-f-MB1-243}{p.~243}{\(BG\cdot C\Hl{B^{u}}\)}{\(BG\cdot C\Hl{B''}\)}{the point \(B''\)}
\Mis{69}{or-f-MB1-244}{p.~244}{merkwürdig \Hl{genng}, besonders aber}{merkwürdig \Hl{genug}, besonders aber}{}
\Mis{70}{or-f-MB1-246}{p.~246}{\(\displaystyle I+\frac{\varkappa_{\prime}}{\varkappa}k_{\prime}K+\frac{\lambda_{\prime}}{\lambda}\Hl{l}L\)}{\(\displaystyle I+\frac{\varkappa_{\prime}}{\varkappa}k_{\prime}K+\frac{\lambda_{\prime}}{\lambda}\Hl{l_{\prime}}L\)}{the coefficient in 3) is \(\lambda_{\prime}l\), and \(l_{\prime}=\lambda l\)}
\Mis{71}{or-f-MB1-246}{p.~246}{\(\frac{\iota_{\prime}}{\iota}\), \Hl{\(\frac{\varkappa'}{\varkappa}\), \(\frac{\lambda'}{\lambda}\)} rational}{\(\frac{\iota_{\prime}}{\iota}\), \Hl{\(\frac{\varkappa_{\prime}}{\varkappa}\), \(\frac{\lambda_{\prime}}{\lambda}\)} rational}{the strokes belong below, as in the formula before}
\Mis{72}{or-f-MB1-252}{p.~252}{übrigen Ebenen \Hl{geben} drei, \(ACD\),}{übrigen Ebenen \Hl{gehen} drei, \(ACD\),}{the planes pass through the end point \(A\)}
\Mis{73}{or-f-MB1-256}{p.~256}{\(aA+dD\Hl{=}bB+cC+eE\)}{\(aA+dD\Hl{\equiv}bB+cC+eE\)}{\emph{Uncertain.} By I) the two sides have opposite signs; either \(\equiv\) (as on p.~\Go{en-f-MB1-244}{244}), or a minus before the whole right side}
\Mis{74}{or-f-MB1-256}{p.~256}{\(f=a+\Hl{b}\)}{\(f=a+\Hl{d}\)}{from \(fF=aA+dD\)}
\Mis{75}{or-f-MB1-257}{p.~257}{\((BC)\equiv b\Hl{C}-cC\)}{\((BC)\equiv b\Hl{B}-cC\)}{as in \((AB)\equiv aA-bB\)}
\Mis{76}{or-f-MB1-265}{p.~265}{\(\displaystyle \frac{IP}{PK}\cdot\frac{KQ}{\Hl{QL}})(\frac{IQ}{QL}\)}{\(\displaystyle \frac{IP}{PK}\cdot\frac{KQ}{\Hl{QI}})(\frac{IQ}{QL}\)}{the factor is \((I,K,P,Q)\), as in 3]}
\Mis{77}{or-f-MB1-271}{p.~271}{\((A',B',C'D',\Hl{EF'})\)}{\((A',B',C'D',\Hl{E'F'})\)}{all points belong to the second figure}
\Mis{78}{or-f-MB1-273}{p.~273}{\(\varphi a:\chi b=-BCP\Hl{;}CPA\)}{\(\varphi a:\chi b=-BCP\Hl{:}CPA\)}{sign of proportion, as in the line for \(a:b\)}
\Mis{79}{or-f-MB1-276}{p.~276}{\(wC'+(i'v^{2}+m'w^{2})\Hl{D}\)}{\(wC'+(i'v^{2}+m'w^{2})\Hl{D'}\)}{the related surface has the fundamental points \(A',B',C',D'\)}
\Mis{80}{or-f-MB1-278}{p.~278}{\(\displaystyle \frac{CGHI}{GHIB}\cdot\frac{AKLM}{KLMB}\)}{\(\displaystyle \frac{CGHI}{GHIB}\cdot\Hl{\frac{BGHI}{GHIA}\cdot}\frac{AKLM}{KLMB}\)}{a factor is missing; so on p.~\Go{en-f-MB1-273}{273}. With it the minus sign is right, because \(GHIB=-BGHI\).}
\Mis{81}{or-f-MB1-282}{p.~282}{\(\Hl{O'}B'=y'\)}{\(\Hl{O}B'=y'\)}{the common point is \(O\)}
\Mis{82}{or-f-MB1-283}{p.~283}{\(d'D'=a'A'+b'B'+\Hl{c}C'\)}{\(d'D'=a'A'+b'B'+\Hl{c'}C'\)}{the ratio \(\frac{c}{c'}\) follows below}
\Mis{83}{or-f-MB1-293}{p.~293}{hierein \Hl{nach} \(EF:FA\) multiplicirt,}{hierein \Hl{noch} \(EF:FA\) multiplicirt,}{the product is multiplied by \(EF:FA\) as well}
\Mis{84}{or-f-MB1-309}{p.~309}{\((I, K, LMN, \Hl{POQ})\)}{\((I, K, LMN, \Hl{OPQ})\)}{transposed letters, \(OPQ\) in the formula below; the plane and the value are the same}
\Mis{85}{or-f-MB1-309}{p.~309}{\(LMN, OPQ)=\iota'\varkappa:\Hl{\varkappa\iota'}\)}{\(LMN, OPQ)=\iota'\varkappa:\Hl{\iota\varkappa'}\)}{the ratio is \(\frac{\varkappa}{\iota}:\frac{\varkappa'}{\iota'}\), by the rule of §. 237}
\Mis{86}{or-f-MB1-318}{p.~318}{Verbindungen \Hl{bestimmte} Puncte,}{Verbindungen \Hl{bestimmten} Puncte,}{grammar: \emph{der ... bestimmten Puncte}}
\Mis{87}{or-f-MB1-329}{p.~329}{\(\Hl{a}=\gamma\)}{\(\Hl{\alpha}=\gamma\)}{from \(a'=\frac{a}{\alpha}\), \(c'=\frac{c}{\gamma}\) in §. 250; there \(m\) has the denominator \(\gamma-\alpha\)}
\Mis{88}{or-f-MB1-336}{p.~336}{\(\displaystyle \frac{a'}{i}+\frac{b'}{k}+\frac{c'}{\Hl{l'}}=0\)}{\(\displaystyle \frac{a'}{i}+\frac{b'}{k}+\frac{c'}{\Hl{l}}=0\)}{the coefficients of the conic are \(i,k,l\)}
\Mis{89}{or-f-MB1-340}{p.~340}{wenn es \Hl{anderes} deren giebt, muss}{wenn es \Hl{anders} deren giebt, muss}{\emph{wenn anders}: if indeed there are any}
\Mis{90}{or-f-MB1-342}{p.~342}{Parabel \Hl{herührt}, die Coefficienten}{Parabel \Hl{berührt}, die Coefficienten}{}
\Mis{91}{or-f-MB1-348}{p.~348}{jedem ihrer \Hl{Durchmesscr} in zwei}{jedem ihrer \Hl{Durchmesser} in zwei}{}
\Mis{92}{or-f-MB1-354}{p.~354}{\(=(1+m)\Hl{(}C-(1-m)A\)}{\(=(1+m)C-(1-m)A\)}{one bracket too many; \(E+E'=C+A\) follows from the corrected formula}
\MisW{93}{or-f-MB1-360}{p.~360}{Beschreibt man \Hl{um} einen Kegelschnitt}{Beschreibt man \Hl{in} einen Kegelschnitt}{\(A, B, C, D\) lie on the conic, as the lines before say}
\Mis{94}{or-f-MB1-362}{p.~362}{\(OR\cdot MP\Hl{=}B\)}{\(OR\cdot MP\Hl{\equiv}B\)}{so in the two formulas beside it}
\MisW{95}{or-f-MB1-368}{p.~368}{schneiden sich \Hl{sich }die drei Geraden}{schneiden sich die drei Geraden}{word printed twice}
\Mis{96}{or-f-MB1-368}{p.~368}{\Hl{Kegelschuitt} entsprechenden}{\Hl{Kegelschnitt} entsprechenden}{}
\Mis{97}{or-f-MB1-375}{p.~375}{\(\displaystyle \left(q\frac{\Hl{dq}}{dx}-r\frac{dq}{dx}\right)A'\)}{\(\displaystyle \left(q\frac{\Hl{dr}}{dx}-r\frac{dq}{dx}\right)A'\)}{from the proportion \(s:t:u\) just before}
\MisW{98}{or-f-MB1-377}{p.~377}{einander \Hl{unabhänge} Puncte bestimmt}{einander \Hl{unabhängige} Puncte bestimmt}{}
\Mis{99}{or-f-MB1-379}{p.~379}{\(\Hl{A}C'\)}{\(\Hl{A'}C'\)}{the lines belong to the second plane; so a few lines below: \(B'C'\), \(A'C'\)}
\Mis{100}{or-f-MB1-386}{p.~386}{\(ad^{-}\Hl{ac}\equiv a'\)}{\(ad^{-}\Hl{bc}\equiv a'\)}{by symmetry with \(b'\), \(c'\); the line through the points \(ad\) and \(ac\) would be \(a\) itself}
\Mis{101}{or-f-MB1-387}{p.~387}{\Hl{Dreieckschnittsverhältnissen}}{\Hl{Doppelschnittsverhältnissen}}{the formula at the end of p.~\Go{en-f-MB1-386}{386} is an equation between two double ratios, \((m,n,a,b)=(m,n,d,c)\)}
\Mis{102}{or-f-MB1-388}{p.~388}{Weltaxe \Hl{parallen} Zeiger bringt,}{Weltaxe \Hl{parallelen} Zeiger bringt,}{}
\Mis{103}{or-f-MB1-392}{p.~392}{dergestalt nämlich, \Hl{das} nur das}{dergestalt nämlich, \Hl{dass} nur das}{}
\Mis{104}{or-f-MB1-396}{p.~396}{sich \Hl{aldann} durch fortgesetztes}{sich \Hl{alsdann} durch fortgesetztes}{}
\Mis{105}{or-f-MB1-397}{p.~397}{\(\displaystyle \frac{BDA}{CD\Hl{\ddot{A}}}:\frac{BFA}{CFA}\)}{\(\displaystyle \frac{BDA}{CD\Hl{A}}:\frac{BFA}{CFA}\)}{two dots stand over the letter; there is only one point \(A\), so \(CDA\) as in the ratio before}
\MisW{106}{or-f-MB1-402}{p.~402}{Bedingung hinzufügen, \Hl{das} das Fünfeck}{Bedingung hinzufügen, \Hl{dass} das Fünfeck}{}
\Mis{107}{or-f-MB1-404}{p.~404}{\(ABCDE\Hl{=}A'B'C'D'E'\)}{\(ABCDE\Hl{-}A'B'C'D'E'\)}{the areas are \(\sqrt{5}\), \(\frac{1}{2}(5+\sqrt{5})\) and \(\frac{1}{2}(5-\sqrt{5})\)}
\Mis{108}{or-f-MB1-408}{p.~408}{das \Hl{Entgegensetzte} übergehen,}{das \Hl{Entgegengesetzte} übergehen,}{}
\Mis{109}{or-f-MB1-410}{p.~410}{Bei dem \Hl{Seckseck} (Fig. 2) ist die}{Bei dem \Hl{Sechseck} (Fig. 2) ist die}{}
\Mis{110}{or-f-MB1-412}{p.~412}{man auf der \Hl{rechten} Seite von \emph{b})}{man auf der \Hl{linken} Seite von \emph{b})}{the product stands on the left of b), on the right is 0}
\Mis{111}{or-f-MB1-416}{p.~416}{Bogen zugleich \Hl{uegativ} setzt; u.}{Bogen zugleich \Hl{negativ} setzt; u.}{}
\Mis{112}{or-f-MB1-418}{p.~418}{\((1-2d^{2})\mp \Hl{2}cd\cos\gamma\cos\delta\)}{\((1-2d^{2})\mp \Hl{4}cd\cos\gamma\cos\delta\)}{\(\sin 2\gamma\sin 2\delta=4cd\cos\gamma\cos\delta\); the following formulas are calculated with 4}
\MisW{113}{or-f-MB1-419}{p.~419}{Nach diesen \Hl{Betrachungen} wird die}{Nach diesen \Hl{Betrachtungen} wird die}{}
\Mis{114}{or-f-MB1-420}{p.~420}{\(\displaystyle \beta+\gamma+\delta)\sin\Hl{(}\frac{1}{2}(-\alpha-\beta\)}{\(\displaystyle \beta+\gamma+\delta)\sin\frac{1}{2}(-\alpha-\beta\)}{one bracket too many}
\Mis{115}{or-f-MB1-422}{p.~422}{\(=A+Br^{2}+Cr^{4}+\ldots Pr^{2p}\)}{\(=A+Br^{2}+Cr^{4}+\ldots\Hl{+} Pr^{2p}\)}{plus sign missing before the last term}
\Mis{116}{or-f-MB1-428}{p.~428}{\(\displaystyle +(m\Hl{+}2)\frac{2m+1.2m}{1.2}\)}{\(\displaystyle +(m\Hl{-}2)\frac{2m+1.2m}{1.2}\)}{half of \(f-g-1=2m-4\) on p.~\Go{en-f-MB1-427}{427}; for the heptagon only \(m-2\) gives the 38 stated below}
\MisW{117}{or-f-MB1-434}{p.~434}{Zeichen von \Hl{\(2\alpha\) und \(2\beta\)}. Diese sind}{Zeichen von \Hl{\(\sin 2\alpha\) und \(\sin 2\beta\)}. Diese sind}{the arcs are both positive; only their sines change sign at \(180^{\circ}\), as the next sentence needs}
\Mis{118}{or-f-MB1-434}{p.~434}{\(d\Hl{a}+d\beta+d\gamma+\ldots=0\)}{\(d\Hl{\alpha}+d\beta+d\gamma+\ldots=0\)}{the sum \(\alpha+\beta+\gamma+\ldots\) is differentiated; so again a few lines below}
\Mis{119}{or-f-MB1-435}{p.~435}{rationale \Hl{Function} \(r^{2}\), \(a\),}{rationale \Hl{Function von} \(r^{2}\), \(a\),}{the word “von” is missing; so a few lines before}
\Mis{120}{or-f-MB1-437}{p.~437}{\(b^{2}(c^{2}+a^{2}\Hl{+}b^{2})\)}{\(b^{2}(c^{2}+a^{2}\Hl{-}b^{2})\)}{from the formula for \(a\) by cyclic exchange; only so is the sum equal to \(\frac{1}{Q}\)}
\Mis{121}{or-f-MB1-445}{p.~445}{\(DA\), \(cd\) in \Hl{\(AD\)}, \(da\) in \(BC\)}{\(DA\), \(cd\) in \Hl{\(AB\)}, \(da\) in \(BC\)}{so a few lines below and in Fig. 2; \(AD\) already contains \(bc\)}
\Mis{122}{or-f-MB1-456}{p.~456}{\(\Hl{B, A, C, D)=(B', A', C', D)}\)}{\(\Hl{(B, A, C, D)=(B', A', C', D')}\)}{the opening bracket and the prime of the last \(D\) are missing}
\Mis{123}{or-f-MB1-457}{p.~457}{der Punct \Hl{\(O\)} unendlich entfernt}{der Punct \Hl{\(o\)} unendlich entfernt}{the point of the second figure that corresponds to \(O\) is called \(o\); \(O\) itself lies at a finite distance}
\Mis{124}{or-f-MB1-460}{p.~460}{\(\Hl{\ddot{A}}B\ldots\)}{\(\Hl{A}B\ldots\)}{two points stand above the letter in the print}
\Mis{125}{or-f-MB1-461}{p.~461}{woraus sich \Hl{\(P\)} finden lässt, da}{woraus sich \Hl{\(P'\)} finden lässt, da}{\(P\) is known as the intersection of \(BE\) and \(AC\); \(P'\) is sought}
\Mis{126}{or-f-MB1-462}{p.~462}{\((B, C, N, Q)\Hl{)}\)}{\((B, C, N, Q)\)}{a second, damaged closing bracket too many}
\Mis{127}{or-f-MB1-480}{p.~480}{\(\displaystyle \frac{CA}{AD}\Hl{.}\frac{DB}{BC}=(\frac{CH}{HE}\)}{\(\displaystyle \frac{CA}{AD}\Hl{:}\frac{DB}{BC}=(\frac{CH}{HE}\)}{a proportion: from \(pq=1\) follows \(\frac{CA}{AD}.\frac{CB}{BD}\), which is \(\frac{CA}{AD}:\frac{DB}{BC}\), for the left side}
\Mis{128}{or-f-MB1-484}{p.~484}{\(\eta\zeta+\zeta\xi+\xi\eta=0,\)}{\(\eta\zeta+\zeta\xi+\xi\eta=0,\quad\Hl{\text{4)}}\)}{the number 4), by which the text cites this equation, is missing}
\Mis{129}{or-f-MB1-485}{p.~485}{\(b'c'yz+c\Hl{a'}zx+ab'x\)}{\(b'c'yz+c\Hl{a}zx+ab'x\)}{from \(\xi\eta=(b'y+cz)(c'z+ax)\); the equations that follow have \(ca+ca'+c'a'\)}
\MisW{130}{or-f-MB1-486}{p.~486}{des \Hl{Kegelschnittes} \(B'C'\), \(C'A'\),}{des \Hl{Kegelschnittes mit} \(B'C'\), \(C'A'\),}{the word “mit” is missing: the points where the conic touches the sides}
\Mis{131}{or-f-MB1-487}{p.~487}{\(L'\equiv \Hl{l}A'+kB'\)}{\(L'\equiv \Hl{i}A'+kB'\)}{so in VII), p.~\Go{en-f-MB1-486}{486}}
\Mis{132}{or-f-MB1-487}{p.~487}{für \(K'\) mit \Hl{\(v\)} und ziehe ihn von}{für \(K'\) mit \Hl{\(\nu\)} und ziehe ihn von}{the multiplier is \(\nu\), as the result shows; a Latin v is printed}
\MisW{133}{or-f-MB1-491}{p.~491}{geht, die \Hl{Richtung} in einer mit}{geht, die \Hl{Richtung der anderen} in einer mit}{the direction of the other force is meant; so in the sentence that follows}
\Mis{134}{or-f-MB1-491}{p.~491}{Raumes duale \Hl{Verhaltnisse}, die im}{Raumes duale \Hl{Verhältnisse}, die im}{}
\Mis{135}{or-f-MB1-492}{p.~492}{\(ax+by+c\Hl{x}+d)x'+(a'\)}{\(ax+by+c\Hl{z}+d)x'+(a'\)}{linear function of \(x\), \(y\), \(z\), like the other brackets}
\Mis{136}{or-f-MB1-493}{p.~493}{in der \Hl{Gegenebenen} von \(P\); oder}{in der \Hl{Gegenebene} von \(P\); oder}{singular, as in the line before}
\Mis{137}{or-f-MB1-500}{p.~500}{Ecke des \Hl{Polygons} ein Vieleck.}{Ecke des \Hl{Polyeders} ein Vieleck.}{\(S\) is a corner of the given polyhedron}
\Mis{138}{or-f-MB1-505}{p.~505}{Gegenebene von \Hl{\(u\)} ist. Um sich}{Gegenebene von \Hl{\(U\)} ist. Um sich}{\(U\) is the point, \(u\) a plane; the plane through \(U\) is meant}
\Mis{139}{or-f-MB1-513}{p.~513}{\(\Hl{TT'}\)}{\(\Hl{RR'}\)}{there are no forces \(T\), \(T'\); so a few lines before}
\Mis{140}{or-f-MB1-521}{p.~521}{Durchschnitte von \Hl{\(P_p\)} und \(U_p\)}{Durchschnitte von \Hl{\(T_p\)} und \(U_p\)}{the lines in \(N\) are \(T\), \(T_1\), \(\ldots\) and \(U\), \(U_1\), \(\ldots\)}
\Mis{141}{or-f-MB1-527}{p.~527}{\(e_1:\Hl{e}=1:m_1\)}{\(e_1:\Hl{e_2}=1:m_1\)}{\(m_1\) belongs to the second and third plane; only so does \(mm_1m_2=1\) follow}
\Mis{142}{or-f-MB1-527}{p.~527}{\(t_xu_y-\Hl{t_xu_y}=m\)}{\(t_xu_y-\Hl{t_yu_x}=m\)}{so in I), § 4; as printed the left side is zero}
\Mis{143}{or-f-MB1-528}{p.~528}{zwei Systemen \Hl{\(T'\), \(T\)}, \(\ldots\) und}{zwei Systemen \Hl{\(T\), \(T'\)}, \(\ldots\) und}{the order is reversed; compare \(U\), \(U'\), \(\ldots\) beside it}
\Mis{144}{or-f-MB1-534}{p.~534}{Linie \Hl{\(f_1t\) in \(M\)} entsprechen}{Linie \Hl{\(u=f_1t\) in \(N\)} entsprechen}{the corresponding line lies in the plane \(N\); \(u\) is then eliminated with this equation}
\Mis{145}{or-f-MB1-537}{p.~537}{dass daher, \Hl{indem} \(x\), \(y\), \(z\),}{dass daher, \Hl{indem man} \(x\), \(y\), \(z\),}{the subject “man” of “betrachtet” is missing}
\Mis{146}{or-f-MB1-539}{p.~539}{Function von \Hl{von }\(x\), \(t\), \(u\),}{Function von \(x\), \(t\), \(u\),}{the word is printed twice}
\Mis{147}{or-f-MB1-542}{p.~542}{\(\displaystyle \int\Hl{=}\frac{dt}{q_uq'_v-q_vq'_u}\)}{\(\displaystyle \int\frac{dt}{q_uq'_v-q_vq'_u}\)}{a stray sign of equality after the first integral sign; the other two integrals have none}
\Mis{148}{or-f-MB1-543}{p.~543}{\(\displaystyle \frac{v}{\gamma}\Hl{=}\frac{t}{\alpha}=\frac{bq'-b'q}{\gamma\alpha}\)}{\(\displaystyle \frac{v}{\gamma}\Hl{-}\frac{t}{\alpha}=\frac{bq'-b'q}{\gamma\alpha}\)}{from 1) and 2); \(\frac{v}{\gamma}-\frac{t}{\alpha}\) also stands in the last form of 3) below}
\MisW{149}{or-f-MB1-548}{p.~548}{anderen zur \Hl{Drehung} gebracht hat.}{anderen zur \Hl{Deckung} gebracht hat.}{the two triangles are to coincide; so below “zur Coincidenz”}
\Mis{150}{or-f-MB1-549}{p.~549}{\(\Hl{A'B}\)}{\(\Hl{A'B'}\)}{\(D\) is the intersection of \(AB\) and \(A'B'\), as in Fig. 2}
\MisW{151}{or-f-MB1-550}{p.~550}{Fig. 3, on the left: \(\Hl{\mathfrak{B}}\) below \(C\) and \(\Hl{\mathfrak{C}}\) below \(B\)}{\(\Hl{\mathfrak{C}}\) below \(C\) and \(\Hl{\mathfrak{B}}\) below \(B\)}{The right figure and the text have it so; the figure of the English part is corrected.}
\Mis{152}{or-f-MB1-553}{p.~553}{\(A\Hl{B'}\)}{\(A\Hl{B}\)}{the direction of the axis \(AB\) is meant; there is no point \(B'\) here or in Fig. 4}
\Mis{153}{or-f-MB1-553}{p.~553}{\(A\), \(B\), \(C\), \Hl{\(D\), \(\ldots\)} (Fig. 5) die}{\(A\), \(B\), \(C\), \Hl{\(D\)} (Fig. 5) die}{there are only the four corners \(A\), \(B\), \(C\), \(D\)}
\MisW{154}{or-f-MB1-554}{p.~554}{Perimeter \Hl{der} Vielecks beschreibenden}{Perimeter \Hl{des} Vielecks beschreibenden}{}
\MisW{155}{or-f-MB1-556}{p.~556}{eine aus \Hl{den} anderen durch fortgesetztes}{eine aus \Hl{der} anderen durch fortgesetztes}{of two complexions the one is derived from the other}
\Mis{156}{or-f-MB1-557}{p.~557}{von Drehungen \Hl{etc.}, Paaren von}{von Drehungen \Hl{d. i.}, Paaren von}{\emph{Uncertain.} What follows explains “Paaren von Drehungen”, so “etc.” makes no sense; “d. h.” is possible too}
\Mis{157}{or-f-MB1-559}{p.~559}{\(\Hl{ABM}\)}{\(\Hl{ABD}\)}{the plane \(ABD\) is cut at right angles by \(MN\) in \(D\)}
\Mis{158}{or-f-MB1-561}{p.~561}{auf jede \Hl{beliebige} gewählte Axe}{auf jede \Hl{beliebig} gewählte Axe}{}
\MisW{159}{or-f-MB1-566}{p.~566}{Pyramiden bei \Hl{acht} Puncten im Raume.}{Pyramiden bei \Hl{sechs} Puncten im Raume.}{in IV) only the six points \(A\), \(B\), \(C\), \(D\), \(P\), \(Q\) occur}
\Mis{160}{or-f-MB1-566}{p.~566}{stattfinden \Hl{müssen}, wenn sich}{stattfinden \Hl{muss}, wenn sich}{the subject is “die Relation”}
\Mis{161}{or-f-MB1-567}{p.~567}{\(\Hl{CB'}\)}{\(\Hl{CA'}\)}{the fifth axis is \(CA'\), as in the lines before; \(ab'\) is the pyramid \(DACA'\)}
\MisW{162}{or-f-MB1-569}{p.~569}{gewissen Ordnung \Hl{gewonnen}, je zwei}{gewissen Ordnung \Hl{genommen}, je zwei}{}
\Mis{163}{or-f-MB1-569}{p.~569}{einfaches \Hl{Beipiel} hierzu kann}{einfaches \Hl{Beispiel} hierzu kann}{}
\Mis{164}{or-f-MB1-575}{p.~575}{\(\beta)\sin(\alpha-\gamma)\Hl{(}\sin(\alpha-\delta)\sin\)}{\(\beta)\sin(\alpha-\gamma)\sin(\alpha-\delta)\sin\)}{a stray bracket that is never closed}
\Mis{165}{or-f-MB1-577}{p.~577}{\(+CA^3+AB^3)=BC.CA.A\)}{\(+CA^3+AB^3)=\Hl{-}BC.CA.A\)}{\(BC+CA+AB=0\) gives \(BC^3+CA^3+AB^3=3BC.CA.AB\)}
\MisW{166}{or-f-MB1-584}{p.~584}{Verbindung hiervon mit \Hl{den} in 1. vom}{Verbindung hiervon mit \Hl{dem} in 1. vom}{one theorem: “bewiesenen Satze”}
\Mis{167}{or-f-MB1-587}{p.~587}{\(r'''[1+e\cos(l'''-\omega\Hl{])}\)}{\(r'''[1+e\cos(l'''-\omega\Hl{)]}\)}{the brackets are closed in the wrong order}
\Mis{168}{or-f-MB1-588}{p.~588}{\(\displaystyle OA-OB)\Hl{OCED}+\sum(OA-O\)}{\(\displaystyle OA-OB)\Hl{OCDE}+\sum(OA-O\)}{\(BCDE\) contains \(+OCDE\), \(CDEA\) contains \(-OCDE\); the printed order of letters gives the wrong sign}
\Mis{169}{or-f-MB1-592}{p.~592}{und \(A'\) \Hl{derselben} aus irgend zwei}{und \(A'\) \Hl{desselben} aus irgend zwei}{points of the circle (“in einem Kreise”)}
\Mis{170}{or-f-MB1-593}{p.~593}{\(AA'=\ldots EE'=F'F\)}{\(AA'=\ldots\Hl{=} EE'=F'F\)}{as in the line of equal arcs before: \(AA'=\ldots=D'D=EE'\)}
\Mis{171}{or-f-MB1-594}{p.~594}{auf eine sich \Hl{sich }in einem Puncte}{auf eine sich in einem Puncte}{the word is printed twice}
\Mis{172}{or-f-MB1-609}{p.~609}{\(AB+CD=AD+\Hl{BC}\)}{\(AB+CD=AD+\Hl{CB}\)}{so on p.~\Go{en-f-MB1-608}{608}: \(AB+CD=AD+CB\)}
\Mis{173}{or-f-MB1-609}{p.~609}{\(AB+a.CD=a.AD+a.\Hl{BC}\)}{\(AB+a.CD=a.AD+a.\Hl{CB}\)}{follows from \(AB+CD=AD+CB\), p.~\Go{en-f-MB1-608}{608}}
\Mis{174}{or-f-MB1-610}{p.~610}{\(b.BD\) \Hl{zusammengesetze} Linie}{\(b.BD\) \Hl{zusammengesetzte} Linie}{}
\Mis{175}{or-f-MB1-620}{p.~620}{\(+b)=\Hl{(f+g)a+(f+g)b}\)}{\(+b)=\Hl{(f+g)\times a+(f+g)\times b}\)}{inner products of lines, with \(\times\) as in the next line}
\MisW{176}{or-f-MB1-621}{p.~621}{Glieder sind \Hl{Punctgrösssen}, mit den}{Glieder sind \Hl{Punctgrössen}, mit den}{}
\Mis{177}{or-f-MB1-627}{p.~627}{gegebenen \Hl{Summen} gleich \(\mu XM\),}{gegebenen \Hl{Summe} gleich \(\mu XM\),}{only one sum \([X]\) is given; so on p.~\Go{en-f-MB1-626}{626}}
\Mis{178}{or-f-MB1-632}{p.~632}{\(=AB\times XF+BC(XF+FG)\)}{\(=AB\times XF+BC\Hl{\times}(XF+FG)\)}{inner product, as in the next line}
\Mis{179}{or-f-MB1-633}{p.~633}{\(\displaystyle \sum\alpha \Hl{OA^{2}}\)}{\(\displaystyle \sum\alpha \Hl{XA^{2}}\)}{the sum in the equation before, with the variable point \(X\); its Mittelgrösse is \(\sum\alpha XA\)}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX, VOLUME I \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in this volume, and where one can read about it.\par
\Subhead{Barycentric coordinates and curves}
\KSym{MB1-51}{p.~51}{Who else had such coordinates?}{Only the ratios \(p:q:r\) count, so the three weights are homogeneous coordinates. With the points at infinity, where \(p+q+r=0\) (\Go{en-f-MB1-53}{p.~53}), they describe the whole projective plane. K.~W.~Feuerbach used four signed volumes in the same way for a point in space, in his work on the tetrahedron of the same year 1827. J.~Plücker began with the signed distances from the three sides of a triangle and then allowed any invertible linear substitution of such coordinates. See E.~Straume, \href{https://arxiv.org/abs/1409.1140}{\emph{A Survey of the Development of Geometry up to 1870}} (2014), \S\S~3.3.2 and 3.4.1, and M.~J.~Crowe's article on Möbius in the \href{https://mathshistory.st-andrews.ac.uk/DSB/Mobius.pdf}{\emph{Dictionary of Scientific Biography}}.}
\KSym{MB1-92}{p.~92}{How many such curves pass through eight points?}{For \(n=1\) and \(n=2\) there is one curve. From \(n=3\) on there are several, because the equations between the constants are not linear. For points in general position, with imaginary curves counted, the number is 12 for \(n=3\) and 8 points, 620 for \(n=4\) and 11 points, and 87304 for \(n=5\) and 14 points. M.~Kontsevich found a recursion that gives all these numbers (M.~Kontsevich and Yu.~Manin, \href{https://arxiv.org/abs/hep-th/9402147}{arXiv:hep-th/9402147}, claim 5.2.1). Through 8 real points in general position pass 8, 10 or 12 real cubics of this kind (A.~Degtyarev and V.~Kharlamov, \href{https://arxiv.org/abs/math/0004134}{arXiv:math/0004134}, proposition 4.7.3). An irreducible curve of order \(n\) that has \(\frac{1}{2}(n-1)(n-2)\) double points has a rational expression (A.~Clebsch, \href{https://doi.org/10.1515/crll.1865.64.43}{\emph{J.~reine angew.\ Math.} 64 (1865), 43--65}, pp.~43--44), and this number is the difference that Möbius finds on \Go{en-f-MB1-93}{p.~93} and \Go{en-f-MB1-166}{p.~166}.}
\KSym{MB1-94}{p.~94}{The same points in a method of 2020}{The points \(B',C'',D'',E'',\ldots\) are the centers of gravity of the terms taken from the beginning, two, three, four and so on. Each one lies on the line from the one before to the next of the points \(C,D,E,\ldots\), so the number of steps grows only in proportion to the order. P.~Woźny and F.~Chudy use these same points to compute points of Bézier curves (\href{https://doi.org/10.1016/j.cad.2019.102760}{\emph{Computer-Aided Design} 118 (2020), 102760}, \href{https://arxiv.org/abs/1803.06843}{arXiv:1803.06843}, theorem 2.1). Their curve of order \(n\) with control points \(W_k\), weights \(\omega_k\) and parameter \(t\) is Möbius's curve with \(v=t/(1-t)\) and the coefficients \(\binom{n}{k}\omega_k\). They find the position of each point on its line by a recursion with numbers, where Möbius draws lines.}
\Subhead{Relationships of figures}
\KSym{MB1-199}{p.~199}{What does the second root mean?}{C.~F.~Gauss solved the problem with the same equation (\Go{en-f-MB1-401}{p.~401}). One root is the area of \(ABCDE\). The other is the area of \(ABCDE\) less the area of the star pentagon \(ACEBD\), with signs. D.~Svrtan, D.~Veljan and V.~Volenec prove this in \href{https://arxiv.org/abs/math/0403503}{\emph{Geometry of pentagons: from Gauss to Robbins}} (2004), \S~3, after theorem 2. It agrees with the relation between the pentagons on \Go{en-f-MB1-404}{p.~404}. Equation 5) here, which Möbius puts into words on \Go{en-f-MB1-201}{p.~201}, is called the formula of Monge there, and they show that the equation of Gauss is equivalent to it (\S~2).}
\KSym{MB1-220}{p.~220}{Four names for one ratio}{J.~Steiner shortened Möbius's \emph{Doppelschnittsverhältniss} to \emph{Doppelverhältniss}. M.~Chasles wrote \emph{rapport anharmonique} in his \emph{Aperçu historique} of 1837, p.~35, and left out the signs, so that four harmonic points give \(+1\) with him and \(-1\) with Möbius. The English \emph{cross-ratio} is W.~K.~Clifford's, in \emph{Elements of Dynamic} (1878), p.~42. See the entries \href{https://mathshistory.st-andrews.ac.uk/Miller/mathword/a/}{\emph{anharmonic ratio}}, \href{https://mathshistory.st-andrews.ac.uk/Miller/mathword/c/}{\emph{cross-ratio}} and \href{https://mathshistory.st-andrews.ac.uk/Miller/mathword/d/}{\emph{Doppelverhältniss}} in J.~Miller, \emph{Earliest Known Uses of Some of the Words of Mathematics}.}
\KSym{MB1-254}{p.~254}{Can the whole net be proved without calculation?}{Möbius supposes that every case in which three points of the net lie in a line, or three lines meet in a point, follows from one theorem used again and again. The theorem is a case of Desargues's theorem on two triangles, which stands in general form on \Go{en-f-MB1-302}{p.~302}. With the general form the answer is yes. O.~Veblen and J.~W.~Young start from the axioms on points, lines and planes in space, from which Desargues's theorem follows. They prove that in a net the theorem of Pappus holds too, and that its points have coordinates that come from 0 and 1 by addition, subtraction, multiplication and division (\emph{Projective Geometry} \href{https://archive.org/details/in.ernet.dli.2015.152722}{I (1910)}, p.~97, theorem 20, and \href{https://archive.org/details/projectivegeome00youngoog}{II (1918)}, pp.~9--12). One more axiom, that a sequence of harmonic points has infinitely many points, makes these coordinates the rational numbers.}
\KSym{MB1-268}{p.~268}{Is continuity needed here?}{The net gives the corresponding point only for the points of the net. For every other point Möbius passes to the limit, which supposes that near points correspond to near points. In the real plane this need not be assumed, since every one-to-one correspondence of the whole projective plane with itself that takes points of a line to points of a line is a collineation in Möbius's sense of \Go{en-f-MB1-269}{p.~269} (S.~Artstein-Avidan and B.~Slomka, \href{https://arxiv.org/abs/1604.01762}{arXiv:1604.01762}, theorems 5.1 and 5.8). The reason is that such a correspondence respects the sums and products constructed with lines, so that it takes squares to squares and keeps the order of the real numbers. In the plane with complex coordinates it is false, since passing to conjugate coordinates takes lines to lines. K.~G.~C.~von~Staudt used Möbius's net for his own collineations, and F.~Klein noted that continuity was missing there (W.~Burau, \href{https://mathshistory.st-andrews.ac.uk/DSB/Von_Staudt.pdf}{\emph{Dictionary of Scientific Biography}, Staudt}).}
\KSym{MB1-316}{p.~316}{The table and Klein's groups}{The transformations that belong to each row of the table form a group, and the table contains the dimensions of these groups. In the plane \(n\) points depend on \(2n\) numbers, and the groups of motions, similarities, affinities that keep areas, affinities, and collineations have the dimensions 3, 4, 5, 6 and 8, which are the numbers subtracted from \(2n\). In space they are 6, 7, 11, 12 and 15. F.~Klein called properties geometric that a given group leaves unchanged and compared geometries by the inclusion of their groups (\emph{Erlangen Programme} of 1872, translated by M.~W.~Haskell, \emph{Bull.\ New York Math.\ Soc.} 2 (1893), 215--249, \href{https://arxiv.org/abs/0807.3161}{arXiv:0807.3161}, \S\S~1--2). The three classes of properties in \S~248 are ordered in this way. Möbius has no word for the group, and Klein later named him as a forerunner (R.~Ziegler, \href{https://www.reinesdenken.ch/wp-content/uploads/2020/02/Ziegler_Geometrische-Mechanik_1985.pdf-lesbar.pdf}{\emph{Die Geschichte der geometrischen Mechanik im 19.~Jahrhundert}} (1985), p.~32).}
\Subhead{Conics}
\KSym{MB1-331}{p.~331}{Five points at random}{No probability distribution treats all parts of the infinite plane alike, so the wager has no meaning until one says how the points are chosen. The answer then depends on the choice. For five points chosen independently and uniformly in a square, the conic is an ellipse with probability \(\frac{4}{9}\pi^{2}+\frac{22912}{315}\ln 2-\frac{40}{3}\zeta(3)-\frac{242521}{6300}=0.28077\ldots\), and otherwise a hyperbola. E.~Pegg, Jr., obtained this value by integration with a computer in December 2026, and it is given on the page \href{https://mathworld.wolfram.com/ConicThroughFiveRandomPoints.html}{\emph{Conic Through Five Random Points}} of \emph{MathWorld}. In a trial with 40 million sets of points the share of ellipses was 0.281 for the square, 0.298 for a circular disc and 0.216 for the normal distribution. The rule on \Go{en-f-MB1-330}{p.~330} decides the kind of conic whenever no three of the five points lie on a line.}
\KSym{MB1-365}{p.~365}{Pascal in 1640}{The editor, R.~Baltzer, corrects the name on \Go{en-f-MB1-634}{p.~634}, and Möbius himself names Pascal on \Go{en-f-MB1-591}{p.~591}. Baltzer adds that the \emph{Essay pour les coniques} does not contain the theorem, but it does, without a proof and without the word hexagon. Lemma~I takes a circle through four points \(P,O,N,Q\) and two further points \(K,V\), and says that the lines \(MS\), \(NO\), \(PQ\) meet in a point or are parallel. Here \(M\) and \(S\) are the intersections of two pairs of opposite sides of the hexagon \(PKNOVQ\), and \(NO\), \(PQ\) are the third pair. Lemma~III says the same for every conic. See the translation by F.~M.~Clarke in D.~E.~Smith, \href{https://archive.org/details/sourcebookinmath1929smit/page/326/mode/1up}{\emph{A Source Book in Mathematics} (1929), pp.~326--330}.}
\Subhead{Polygons and tetrahedra}
\KSym{MB1-428}{p.~428}{The numbers 7, 38, 187, 874}{D.~P.~Robbins met the same numbers in 1994 as the largest number of areas for given sides, and gave formulas for the area of the pentagon and hexagon (\href{https://doi.org/10.1007/BF02574377}{\emph{Discrete Comput.\ Geom.} 12 (1994), 223--236}). His conjecture that the irreducible equation for the area has exactly this degree was proved by M.~Fedorchuk and I.~Pak, and V.~V.~Varfolomeev proved that for an even number of sides the equation splits into two, as Möbius's two classes do. F.~M.~Maley, D.~P.~Robbins and J.~Roskies report these proofs and give formulas for seven and eight sides (\href{https://arxiv.org/abs/math/0407300}{arXiv:math/0407300}, pp.~2--3). D.~Svrtan describes Möbius's paper and continues it for the radius (\href{https://www.grad.hr/crocodays/proc_ccd4/Proceedings_2022.pdf\#page=132}{\emph{Proc.\ 4th Croatian Combinatorial Days} (2022)}, p.~124). All seven circles can be real. For the sides \(2, 2.06, 1.96, 2.10, 1.92\) the radii are about 1.062, 1.122, 1.142, 1.165, 1.180, 1.193 and 1.709.}
\KSym{MB1-446}{p.~446}{Two quadrilaterals, each inscribed in the other}{In the plane with complex coordinates the equation \(1-x+x^{2}=0\) has roots, and with either root the point \(I\) lies on \(BC\). The eight vertices and eight sides of the two quadrilaterals then form the configuration named after Möbius and S.~Kantor, with three points on every line and three lines through every point (G.~Gévay, \href{https://www.math.u-szeged.hu/~nagyg/GeoWS25/abstracts/Gevay.pdf}{\emph{The many faces of the Möbius--Kantor configuration}}, and \href{https://mathworld.wolfram.com/Moebius-KantorConfiguration.html}{\emph{MathWorld}}). For pentagons the thing is possible with real points. Take a figure of Desargues's theorem and call its ten points \(ij\), with \(i,j\) from 1 to 5, so that \(ij,jk,ik\) always lie in a line. Then each of the pentagons \(12,23,34,45,51\) and \(13,35,52,24,41\) has its vertices on the sides of the other. The two tetrahedra of \Go{en-f-MB1-443}{p.~443} are called Möbius tetrahedra (B.~Gambier, \href{https://www.numdam.org/item/10.24033/asens.876.pdf}{\emph{Ann.\ sci.\ \'Ec.\ norm.\ sup.} (3) 56 (1939), 71--118}).}
\Subhead{Dual relationship, areas and rotations}
\KSym{MB1-508}{p.~508}{The double lines}{In the coordinates of Plücker the condition for a double line is one linear equation, and Plücker calls such a system of lines a linear complex. The correspondence of points and planes is called a null system. F.~Klein describes both together with the forces and small rotations that produce them (\emph{Math.\ Ann.} 4 (1871), in \href{https://www.neo-classical-physics.info/uploads/3/0/6/5/3065888/klein_-_line_geom_rigid_bodies.pdf}{D.~H.~Delphenich's translation}, pp.~2--3). The differential equation \(xdy-ydx=kdz\) on \Go{en-f-MB1-509}{p.~509} assigns to every point its plane. Up to the scale and sign of \(z\) this is the standard contact structure of space in cylindrical form (H.~Geiges, \href{https://arxiv.org/abs/math/0307242}{\emph{Contact geometry}}, example 2.7). The double lines are the straight lines among its integral curves, and there are many curved ones, since \(x\) and \(y\) can be given as arbitrary functions and \(z\) follows by integration.}
\KSym{MB1-526}{p.~526}{A product of determinants}{The formula says that the functional determinants of two inverse substitutions are reciprocal, and \(mm_1m_2=1\) extends it to three. C.~G.~J.~Jacobi's memoir on functional determinants appeared in 1841. T.~Muir records Möbius's formula of 1834 in \href{https://archive.org/details/theoryofdetermin01muiruoft}{\emph{The Theory of Determinants} II (1911)}, p.~252 (bound with volume I in this copy), as one he should have noted before. For the correspondences themselves \S~5 gives the general solution near every point where \(t_y\) is not zero, with \(t\) an arbitrary function. For whole closed surfaces and spaces there is a theorem of J.~Moser of 1965. If two densities on the same closed connected oriented space have the same total, some differentiable correspondence of the space with itself takes one to the other (see R.~Cardona and E.~Miranda, \href{https://arxiv.org/abs/1812.03800}{arXiv:1812.03800}, p.~1).}
\KSym{MB1-569}{p.~569}{When are six axes independent?}{Six axes are dependent exactly when they belong to one linear complex, that is, when their six rows of Plücker coordinates have the determinant zero. J.~J.~Sylvester studied such lines in 1861 and called them lines in involution. R.~S.~Ball sets out his results and those of Möbius in \href{https://archive.org/details/theoryofscrewsst00ballrich}{\emph{The Theory of Screws} (1876)}, pp.~164--166 and 178--181. For the six edges of the cube on \Go{en-f-MB1-570}{p.~570}, and for those of the tetrahedron on \Go{en-f-MB1-564}{p.~564}, the determinant is not zero. For finite rotations the same chain of seven bodies is the usual model of a robot arm with six joints. If the position of the last body is prescribed, there are in general at most 16 positions of the arm (C.~Wampler and A.~Morgan, \href{https://doi.org/10.1016/0094-114X(91)90024-X}{\emph{Mech.\ Mach.\ Theory} 26 (1991), 91--106}, \href{https://www3.nd.edu/~cwample1/Preprints/MMT1991\%206R\%20Generic-Case\%20Solution.pdf}{authors' text}, pp.~91--92, with the proof credited to E.~J.~F.~Primrose).}
\Subhead{Later papers and the life of Möbius}
\KSym{MB1-594}{p.~594}{Other proofs and other numbers of sides}{M.~Acosta and J.-M.~Schlenker prove theorem~I in the hyperbolic plane, where the opposite sides of a polygon in a circle have common perpendiculars (\href{https://arxiv.org/abs/2012.14883}{arXiv:2012.14883}, \S~4). For a polygon of \(4m\) sides the statement with opposite sides fails, as they remark. W.~Traves finds a form for every even number \(2k\) of sides (\href{https://arxiv.org/abs/1108.3368}{arXiv:1108.3368}, theorem 9). Color the sides alternately red and blue, and take the intersections of red with blue sides that are not vertices. If \(k-1\) of these points lie in a line, then the line contains one more of them. The proof uses the theorem of Cayley and Bacharach on the intersections of two curves.}
\KSym{MB1-615}{p.~615}{Möbius and Grassmann}{H.~Grassmann visited Möbius in 1844 and asked him to review the \emph{Ausdehnungslehre}. Möbius declined, writing that he had not got beyond the opening pages, and named M.~W.~Drobisch as a better judge (D.~Flament, \href{https://www.numdam.org/item/PHSC_2005__9_S2_81_0/}{\emph{Philosophia Scienti\ae} 9 (2005), suppl.~2, 81--141}, pp.~107--108). It was he who suggested that Grassmann enter for the prize on Leibniz's geometric characteristic, and he was one of the judges in 1846. In this appendix he explains Grassmann's magnitudes of points, planes and the sphere as abbreviated expressions for ordinary ones that contain an undetermined point \(X\) (\Go{en-f-MB1-620}{p.~620}, W.~Burau and C.~J.~Scriba, \href{https://mathshistory.st-andrews.ac.uk/DSB/Grassmann.pdf}{\emph{Dictionary of Scientific Biography}, Grassmann}). According to M.~J.~Crowe it remained the only significant published analysis of Grassmann's ideas until the late 1860s (\href{https://mathshistory.st-andrews.ac.uk/DSB/Mobius.pdf}{\emph{ibid.}, Möbius}).}
\KSym{MB1-XXIII}{p.~XXIII}{One side or two?}{Baltzer's description fits a surface with one side. Möbius says so of this figure in \href{https://archive.org/details/gesammeltewerkeh02mbuoft}{\emph{Gesammelte Werke} II (1886)}, p.~485, and on pp.~482--483 he states that its faces cannot avoid cutting one another. With 6 vertices, 15 edges and 10 triangles one has \(6-15+10=1\), where a polyhedron with Euler's law has 2. The surface is the real projective plane, and no triangulation of the projective plane has fewer than 6 vertices (S.~Hougardy, F.~H.~Lutz and M.~Zelke, \href{https://arxiv.org/abs/math/0608538}{arXiv:math/0608538}, \S~1). The fourteen edges in Baltzer's comparison are those that Euler's law would require for 6 vertices and 10 faces.}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX, VOLUME I \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Julian Lowell Coolidge, \emph{A Treatise on the Circle and the Sphere} (Oxford: Clarendon Press, 1916).\enspace\href{https://archive.org/details/treatiseoncircle00cooluoft}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2}, \Go{g-23}{23}, \Go{g-29}{29}, \Go{g-39}{39}, \Go{g-40}{40}, \Go{g-41}{41}, \Go{g-52}{52}, \Go{g-53}{53}, \Go{g-62}{62}, \Go{g-67}{67}, \Go{g-78}{78}, \Go{g-85}{85}, \Go{g-86}{86}}
\GRef{2}{Luigi Cremona, \emph{Elements of Projective Geometry}, translated by Charles Leudesdorf (Oxford: Clarendon Press, 1885).\enspace\href{https://archive.org/details/elementsofprojec00cremuoft}{\sffamily\footnotesize [Online]}}{\Go{g-21}{21}}
\GRef{3}{A.~F.~Möbius, On a special kind of dual relationship between figures in space, translated by D.~H.~Delphenich.\enspace\href{https://www.neo-classical-physics.info/uploads/3/4/3/6/34363841/moebius_-_dual_figures_in_space.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-24}{24}}
\GRef{4}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~I, translated by Earle Raymond Hedrick. Boston: Ginn, 1904.\enspace\href{https://archive.org/details/courseinmathemat03gouruoft}{\sffamily\footnotesize [Online]}}{\Go{g-42}{42}}
\GRef{5}{A.~F.~Möbius, On the Barycentric Calculus, extracts translated by J.~P.~Kormes, in D.~E.~Smith (ed.), \emph{A Source Book in Mathematics} (New York: McGraw-Hill, 1929), pp.~670--676.\enspace\href{https://archive.org/details/sourcebookinmath1929smit/page/670/mode/2up}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-10}{10}, \Go{g-22}{22}, \Go{g-25}{25}, \Go{g-30}{30}, \Go{g-34}{34}, \Go{g-55}{55}}
\GRef{6}{Horace Lamb, \emph{Hydrodynamics}, fourth edition (Cambridge: University Press, 1916).}{\Go{g-68}{68}, \Go{g-72}{72}, \Go{g-73}{73}, \Go{g-84}{84}}
\GRef{7}{A.~F.~Möbius, On Higher Space, extracts translated by Henry P.~Manning, in D.~E.~Smith (ed.), \emph{A Source Book in Mathematics} (New York: McGraw-Hill, 1929), pp.~525--526.\enspace\href{https://archive.org/details/sourcebookinmath1929smit/page/524/mode/2up}{\sffamily\footnotesize [Online]}}{\Go{g-16}{16}, \Go{g-20}{20}}
\GRef{8}{Theodor Reye, \emph{Lectures on the Geometry of Position}, part~I, translated by Thomas F.~Holgate (New York: Macmillan, 1898). The projective geometry of von~Staudt, taught to engineers; its words are those of the generation after Steiner.\enspace\href{https://archive.org/details/lectgeomposition00reyerich}{\sffamily\footnotesize [Online]}}{\Go{g-23}{23}, \Go{g-26}{26}, \Go{g-37}{37}, \Go{g-44}{44}, \Go{g-47}{47}, \Go{g-66}{66}, \Go{g-70}{70}}
\GRef{9}{George Salmon, \emph{A Treatise on the Analytic Geometry of Three Dimensions}, fourth edition (Dublin: Hodges, Figgis, 1882).\enspace\href{https://archive.org/details/treatiseanalytic00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-38}{38}, \Go{g-42}{42}, \Go{g-43}{43}, \Go{g-77}{77}}
\GRef{10}{Oswald Veblen and John Wesley Young, \emph{Projective Geometry}, volume~I (Boston: Ginn, 1910).\enspace\href{https://archive.org/details/projectivegeomet01vebluoft}{\sffamily\footnotesize [Online]}}{\Go{g-5}{5}, \Go{g-6}{6}, \Go{g-22}{22}, \Go{g-36}{36}, \Go{g-45}{45}, \Go{g-51}{51}, \Go{g-71}{71}, \Go{g-80}{80}}
\GRef{11}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-25}{25}, \Go{g-26}{26}}

\Volume{II}{2}\bookmark[dest=Moebius-II.glossary,level=1]{Volume II}\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX, VOLUME II \quad / \quad 1}{Glossary}
\noindent Möbius wrote in German. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\providecommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\providecommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{The barycentric calculus and its coordinates}
\TermRow{1}{barycentrischer Calcul; barycentrische Calcul; barycentrischen Calcul}{barycentric calculus}{MB2-3}{p.~3. \Go{ref-4}{[4] Kormes}, p.~671. Calculation with points that carry coefficients, like weights with their center of gravity.}
\TermRow{2}{Schwerpunct}{center of gravity}{MB2-3}{p.~3. \Go{ref-4}{[4] Kormes}, p.~671 (\emph{centroid}); \Go{ref-1}{[1] Coolidge}, p.~21 (\emph{centre of gravity}). The coefficients may be negative. When their sum is zero the center lies at infinity or there is none.}
\TermRow{3}{Coefficient; Coëfficient; Coëfficienten}{coefficient}{MB2-3}{p.~3. \Go{ref-4}{[4] Kormes}, p.~671. Of a point: its weight. Only the ratios matter.}
\TermRow{4}{Fundamentalpunct; Fundamentalpuncte; Fundamentalpuncten}{fundamental point}{MB2-3}{p.~3. \Go{ref-4}{[4] Kormes}, p.~672. A point of reference for all the others.}
\TermRow{5}{Fundamentaldreieck}{fundamental triangle}{MB2-51}{p.~51. \Go{ref-4}{[4] Kormes}, p.~673; \Go{ref-9}{[9] Veblen and Young}, p.~174 (\emph{triangle of reference})}
\TermRow{6}{Fundamentalkreis; Fundamentalkreise}{fundamental circle}{MB2-32}{p.~32. On the sphere: a great circle through two fundamental points.}
\TermRow{7}{Ausdruck; Ausdrücke}{expression}{MB2-30}{p.~30. A sum of points with coefficients that represents a point, a line or a surface. It is no equation.}
\TermRow{8}{unendlich entfernt; unendlich entfernter; unendlich entfernte}{infinitely distant, at infinity}{MB2-91}{p.~91. \Go{ref-4}{[4] Kormes}, p.~671}
\TermRow{9}{Strecke; Strecken}{directed segment; segment}{MB2-57}{p.~57. A line of given length and direction, in the sense of Grassmann, in the papers that say so; elsewhere a segment.}
\TermRow{10}{geometrische Addition; geometrische Summe}{geometric addition, geometric sum}{MB2-53}{p.~53. The addition of segments with their directions, today of vectors.}
\TermRow{11}{associatives Princip; associative Princip; associativen Princips}{associative principle}{MB2-55}{p.~55. The word is Hamilton’s.}
\TermRow{12}{Repräsentant; Repräsentanten; Repräsentante}{representative}{MB2-93}{p.~93. Of an area: the segment at right angles to it whose length is its measure.}
\Subhead{Relationships of figures}
\TermRow{13}{Verwandtschaft; Verwandtschaften; verwandt}{relationship; related}{MB2-3}{p.~3. A correspondence between two figures, each point of the one belonging to a point of the other. The word for what later became a transformation. \emph{Relation} is a relation between the parts of one figure.}
\TermRow{14}{Relation; Relationen}{relation}{MB2-10}{p.~10. Between quantities or parts of one figure.}
\TermRow{15}{gleich und ähnlich; gleiche und ähnliche}{equal and similar}{MB2-97}{p.~97. \Go{ref-6}{[6] Manning}, p.~525. All distances agree. Two such solids need not be brought to coincide by a motion, and he keeps this apart from congruence.}
\TermRow{16}{Gleichheit}{equality}{MB2-3}{p.~3. The relationship of figures whose corresponding parts have equal areas or volumes.}
\TermRow{17}{Aehnlichkeit}{similarity}{MB2-3}{p.~3}
\TermRow{18}{Congruenz; congruent}{congruence, congruent}{MB2-224}{p.~224. The figures can be brought to coincide.}
\TermRow{19}{Coincidenz; coïncidiren}{coincidence, coincide}{MB2-63}{p.~63. \Go{ref-6}{[6] Manning}, p.~526}
\TermRow{20}{Affinität; affin}{affinity, affine}{MB2-91}{p.~91. \Go{ref-2}{[2] Cremona}, p.~18. The word is Euler’s. Parallel lines remain parallel.}
\TermRow{21}{Collineation; Collineationsverwandtschaft; collinear}{collineation, relationship of collineation; collinear}{MB2-3}{p.~3. \Go{ref-4}{[4] Kormes}, p.~674; \Go{ref-9}{[9] Veblen and Young}, p.~71. Points on a line go over into points on a line. The word is his, of 1827.}
\TermRow{22}{Kreisverwandtschaft; kreisverwandt}{circular transformation; related by a circular transformation}{MB2-213}{p.~213. \Go{ref-1}{[1] Coolidge}, p.~11; \Go{ref-7}{[7] Reye}, p.~208. Circles go over into circles. Today a Möbius transformation, or its product with a reflection.}
\TermRow{23}{duales Verhältniss; Dualität}{dual relationship, duality}{MB2-47}{p.~47. \Go{ref-3}{[3] Delphenich}, p.~1}
\Subhead{Ratios and nets}
\TermRow{24}{Doppelschnittsverhältniss; Doppelschnittsverhältnisse; Doppelschnittsverhältnissen}{cross-ratio}{MB2-150}{p.~150. \Go{ref-4}{[4] Kormes}, p.~675 (\emph{anharmonic ratio}); \Go{ref-10}{[10] Whittaker and Watson}, p.~531. His word of 1827, literally \emph{double division ratio}. Later he says \emph{Doppelverhältniss}.}
\TermRow{25}{Doppelverhältniss; Doppelverhältnisse}{cross-ratio}{MB2-152}{p.~152. \Go{ref-10}{[10] Whittaker and Watson}, p.~531; \Go{ref-7}{[7] Reye}, p.~65}
\TermRow{26}{Dreieckschnittsverhältniss; Vieleckschnittsverhältniss; Vieleckschnittsverhältnisse}{triangle division ratio, polygonal division ratio}{MB2-222}{p.~222. The product of the ratios in which the sides of a triangle or polygon are divided one after another.}
\TermRow{27}{Exponent; Exponenten}{exponent}{MB2-114}{p.~114. Of a ratio: its value, the quotient of its terms. The word was usual at the time.}
\TermRow{28}{harmonisch}{harmonic, harmonically}{MB2-41}{p.~41. \Go{ref-1}{[1] Coolidge}, p.~9. A cross-ratio of \(-1\).}
\TermRow{29}{geometrisches Netz; Netz; Netze}{net}{MB2-352}{p.~352. \Go{ref-4}{[4] Kormes}, p.~674. Of points: built up from four points in the plane by drawing lines and taking intersections, again and again. Of a polyhedron: its picture in the plane.}
\Subhead{Lines, surfaces, contact}
\TermRow{30}{Gerade; gerade Linie}{straight line}{MB2-5}{p.~5. Often the segment between two points.}
\TermRow{31}{Linie; Linien}{line; curve}{MB2-4}{p.~4. Straight or curved. Of the third order: all that one equation represents, which can consist of several curves.}
\TermRow{32}{Grenzpunct; Grenzpuncte}{endpoint}{MB2-191}{p.~191. \Go{ref-4}{[4] Kormes}, p.~670}
\TermRow{33}{Durchschnitt; Durchschnittspunct; Durchschnittslinie}{intersection, point of intersection}{MB2-9}{p.~9}
\TermRow{34}{Berührung; Berührungspunct}{contact, point of contact}{MB2-43}{p.~43. \Go{ref-9}{[9] Veblen and Young}, p.~112}
\TermRow{35}{Asymptote; Asymptoten}{asymptote; asymptotic contact}{MB2-105}{p.~105. \Go{ref-7}{[7] Reye}, p.~90. \emph{Asymptosis}: contact at an infinitely distant point, which has an order like other contact.}
\TermRow{36}{Wendungspunct; Wendepunct; Wendepuncte; Wendepuncten}{point of inflection}{MB2-95}{p.~95. \Go{ref-8}{[8] Salmon, space}, p.~236 (\emph{point of inflexion})}
\TermRow{37}{Spitze; Spitzen}{cusp; vertex, point}{MB2-20}{p.~20. \Go{ref-1}{[1] Coolidge}, p.~204. Of a curve; of a pyramid or a triangle it is a vertex.}
\TermRow{38}{Knoten}{node}{MB2-95}{p.~95. A point where a curve crosses itself. In astronomy the points where an orbit meets the plane of reference.}
\TermRow{39}{Doppelpunct; Doppelpuncte}{double point}{MB2-95}{p.~95. \Go{ref-1}{[1] Coolidge}, p.~27. Of a curve. Of an involution: a point that belongs to itself.}
\TermRow{40}{Doppellinie; Doppelebene}{double line, double plane}{MB2-376}{p.~376. A line or plane whose points belong to themselves, or a line that is its own opposite line.}
\TermRow{41}{hyperbolisches Hyperboloid; hyperbolischen Hyperboloids}{hyperboloid of one sheet}{MB2-428}{p.~428. \Go{ref-7}{[7] Reye}, p.~130}
\TermRow{42}{Kegelschnitt; Kegelschnitte}{conic, conic section}{MB2-62}{p.~62. \Go{ref-9}{[9] Veblen and Young}, p.~36}
\TermRow{43}{Durchmesser}{diameter}{MB2-51}{p.~51. Also the line through the midpoints of parallel chords.}
\TermRow{44}{Mittelpunct}{center; midpoint}{MB2-6}{p.~6. The center of a circle, conic or body; the midpoint of a segment.}
\TermRow{45}{Ordnung}{order}{MB2-32}{p.~32. Of a line, a surface, an involution, a basis.}
\TermRow{46}{Gattung; Gattungen; Art; Arten}{genus; species}{MB2-3}{p.~3. In the classification of lines of the third order: \emph{Gattung} by collineation, \emph{Art} by affinity. The genus of a surface is another thing.}
\TermRow{47}{Polare; Pol}{polar, pole}{MB2-22}{p.~22. \Go{ref-9}{[9] Veblen and Young}, p.~52 (\emph{pole and polar})}
\TermRow{48}{Gegenebene; Gegenpunct}{opposite plane, opposite point, opposite line}{MB2-6}{p.~6. \Go{ref-3}{[3] Delphenich}, p.~3. In the paper of 1833 the plane, point and line that belong together in his dual relationship. On the sphere \emph{Gegenpunct} is the antipode.}
\TermRow{49}{Potenz}{power}{MB2-319}{p.~319. \Go{ref-1}{[1] Coolidge}, p.~13 (\emph{power of}). Of a point with respect to a circle, and of a number.}
\TermRow{50}{Chordale; Chordalen; chordal}{radical axis; chordal}{MB2-240}{p.~240. \Go{ref-1}{[1] Coolidge}, p.~8}
\TermRow{51}{imaginärer Kreis; imaginären Kreise; imaginäre Kreise}{imaginary circle}{MB2-289}{p.~289. \Go{ref-1}{[1] Coolidge}, p.~195. With a real center and a negative square of the radius.}
\TermRow{52}{conjugirte Kreise; conjugirten Kreise; conjugirt}{conjugate circles, conjugate}{MB2-130}{p.~130}
\TermRow{53}{Flächeninhalt; Inhalt}{area; volume}{MB2-475}{p.~475. \Go{ref-4}{[4] Kormes}, p.~672. With a sign that depends on the order of the letters.}
\TermRow{54}{Vieleck; Vielecke}{polygon}{MB2-68}{p.~68. Its sides may cross.}
\TermRow{55}{Polyëder}{polyhedron}{MB2-465}{p.~465}
\TermRow{56}{möglich; unmöglich}{real; imaginary}{MB2-3}{p.~3. Of roots, factors and values, as was usual at the time. In other places possible and impossible.}
\Subhead{The sphere}
\TermRow{57}{Sphärik}{spherical geometry}{MB2-1}{p.~1}
\TermRow{58}{Hauptkreis; Hauptkreise}{great circle}{MB2-7}{p.~7. \Go{ref-1}{[1] Coolidge}, p.~151}
\TermRow{59}{sphärisches Dreieck; sphärischen Dreiecks; sphärische Dreieck}{spherical triangle}{MB2-21}{p.~21. \Go{ref-7}{[7] Reye}, p.~205}
\TermRow{60}{Zwillingscurve; Zwillingscurven}{twin curve}{MB2-97}{p.~97. Two closed curves on the sphere, each consisting of the antipodes of the other.}
\TermRow{61}{einfache Curve}{single curve}{MB2-97}{p.~97. A closed curve on the sphere that contains the antipode of each of its points. It may cross itself.}
\TermRow{62}{reciprok; reciproke; reciproken}{reciprocal}{MB2-49}{p.~49}
\TermRow{63}{stereographische Projection}{stereographic projection}{MB2-133}{p.~133. \Go{ref-1}{[1] Coolidge}, p.~134}
\Subhead{Involution and symmetry}
\TermRow{64}{Involution; Involutionen; involutorisch}{involution, involutory}{MB2-204}{p.~204. \Go{ref-1}{[1] Coolidge}, p.~12. First of pairs of points, then also of points in cycles of three, four and more.}
\TermRow{65}{Centralpunct}{central point}{MB2-130}{p.~130}
\TermRow{66}{Longimetrie; Planimetrie}{geometry of the line, plane geometry}{MB2-3}{p.~3}
\TermRow{67}{Doppelwinkel}{double angle}{MB2-260}{p.~260. The difference of two angles that belong to four points. It is not twice an angle.}
\TermRow{68}{Quaternion; Quaternionen}{quaternion}{MB2-55}{p.~55. A quantity that depends on four points. In the paper on Hamilton’s quaternions the word has Hamilton’s sense.}
\TermRow{69}{Ternion; Ternionen}{ternion; triple}{MB2-258}{p.~258. Three letters or points in a fixed order.}
\TermRow{70}{Union; Unionen; Binion; Binionen}{union, binion}{MB2-391}{p.~391. His names for surfaces with one and with two boundary curves; \emph{Ternion} for three.}
\TermRow{71}{Richtung; Sinn}{direction; sense}{MB2-4}{p.~4. \Go{ref-7}{[7] Reye}, p.~14}
\TermRow{72}{gleichsinnig; ungleichsinnig}{of the same sense, of opposite sense}{MB2-224}{p.~224. \Go{ref-7}{[7] Reye}, p.~44}
\TermRow{73}{symmetrisch; Symmetrie}{symmetric, symmetry}{MB2-11}{p.~11. \Go{ref-1}{[1] Coolidge}, p.~22. A figure is symmetric when it is equal and similar to itself in more than one way.}
\TermRow{74}{regulär; reguläre; regulären}{regular}{MB2-353}{p.~353. \Go{ref-5}{[5] Lamb}, p.~164}
\TermRow{75}{Cykel; cyklisch; Periode; Perioden}{cycle, cyclic; period}{MB2-62}{p.~62}
\TermRow{76}{Basis; basisch; basische; basischer}{basis, basic}{MB2-20}{p.~20. The point, line, plane or axis with angle that produces a symmetry. Today a symmetry element.}
\TermRow{77}{Axe; Axen}{axis}{MB2-54}{p.~54}
\TermRow{78}{binär; binäre; ternäre; quaternär; quaternäre; quinäre}{binary, ternary, quaternary, quinary}{MB2-380}{p.~380. Of order two, three, four, five.}
\TermRow{79}{Grad der Symmetrie}{degree of symmetry}{MB2-371}{p.~371. The number of the ways in which the figure is equal and similar to itself, less one.}
\TermRow{80}{Hauptaxe; Hauptaxen}{principal axis}{MB2-463}{p.~463. \Go{ref-7}{[7] Reye}, p.~193 (\emph{principal axes})}
\TermRow{81}{Grundfigur; Grundvieleck}{fundamental figure, fundamental polygon}{MB2-354}{p.~354}
\TermRow{82}{Krystall; Krystalle; Krystallform}{crystal, crystal form}{MB2-349}{p.~349}
\TermRow{83}{Gesetz der rationalen Verhältnisse}{law of rational ratios}{MB2-351}{p.~351. Of the faces of a crystal.}
\TermRow{84}{Tetraeder; Tetraëder; Hexaëder; Octaëder; Dodekaëder; Ikosaëder}{tetrahedron, hexahedron, octahedron, dodecahedron, icosahedron}{MB2-194}{p.~194. \Go{ref-9}{[9] Veblen and Young}, p.~37. The hexahedron is the cube.}
\Subhead{Polyhedra and surfaces}
\TermRow{85}{Gesetz der Kanten; Kantengesetz}{law of edges}{MB2-475}{p.~475. The faces can be run round so that every common edge is run through twice, in opposite directions. Today the condition that the surface is orientable.}
\TermRow{86}{einseitig; einseitige; einseitigen; zweiseitig; zweiseitige}{one-sided, two-sided}{MB2-483}{p.~483}
\TermRow{87}{Zone; Zonen}{zone}{MB2-481}{p.~481. A chain of triangles, each with a side in common with the next.}
\TermRow{88}{Trigonalpolyëder}{polyhedron with triangular faces}{MB2-479}{p.~479}
\TermRow{89}{Kante; Seite; Ecke}{edge; side; vertex}{MB2-4}{p.~4. He keeps \emph{Kante}, the edge, apart from \emph{Seite}, one of the two sides of a surface.}
\TermRow{90}{Grundform; Grundformen}{fundamental form}{MB2-4}{p.~4}
\TermRow{91}{Classe; Klasse}{class}{MB2-55}{p.~55. Of a closed surface: the sphere is of the first class, the ring surface of the second. Today one counts one less, the genus.}
\TermRow{92}{Grenzlinie; Grenzlinien}{boundary curve}{MB2-360}{p.~360}
\TermRow{93}{Perimeter}{perimeter}{MB2-27}{p.~27. The boundary itself, with its sense, and not its length.}
\TermRow{94}{Ringfläche; Ringflächen}{ring surface}{MB2-442}{p.~442. Today a torus.}
\Subhead{The form of the text}
\TermRow{95}{Zusatz; Zusätze; Zus}{Addition}{MB2-6}{p.~6. A paragraph that adds examples, remarks or consequences.}
\TermRow{96}{Lehrsatz; Lehrsätze}{theorem}{MB2-248}{p.~248}
\TermRow{97}{Aufgabe; Aufgaben}{problem}{MB2-13}{p.~13}
\TermRow{98}{folglich u. s. w}{hence, etc.}{MB2-22}{p.~22. He breaks off a proof whose end is plain.}
\TermRow{99}{Nachlass}{papers left by Möbius}{MB2-563}{p.~563}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX, VOLUME II \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in this volume or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each piece; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here.  A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{Points and arcs on the sphere}
\KSym{MB2-13}{p.~13}{\(aA+bB=pP\)}{Short for \(a\cos VA+b\cos VB=p\cos VP\), valid for every point \(V\) of the sphere. If \(A,B,P\) are read as unit vectors from the center, it is a linear relation between them.}
\KSym{MB2-14}{p.~14}{\(P'\)}{The antipode of \(P\). In a spherical equation one may write \(-pP'\) for \(pP\).}
\KSym{MB2-15}{p.~15}{\(\equiv\)}{Gives the point and leaves its coefficient aside. Between points it has nothing to do with congruences of numbers. From \Go{en-f-MB2-114}{p.~114} on it stands for a point together with its antipode.}
\KSym{MB2-20}{p.~20}{\([ABC]\)}{The product \(\sin AB\sin CA\sin AB^{\wedge}CA\) for a spherical triangle. Up to a sign that depends on the sense in which the angles are reckoned, it is the determinant of the three unit vectors. It changes sign when two letters change places. On \Go{en-f-MB2-663}{p.~663} the brackets collect the three points \(PQR,QRP,RPQ\).}
\KSym{MB2-47}{p.~47}{\(\mathrm{V},\ \mathrm{A},\ \mathrm{B},\ \mathrm{C}\)}{Upright letters denote the great circles, each with a direction, whose poles are the points \(V,A,B,C\).}
\KSym{MB2-59}{p.~59}{\((q+r)+s\)}{Addition of arcs of great circles, slid along their circles and joined end to end. The order of the terms matters. This is the multiplication of unit quaternions.}
\KSym{MB2-63}{p.~63}{\((A),\ (2AB)\)}{A half turn of the sphere about \(OA\), and the rotation about the axis of the circle \(AB\) through the angle \(2AB\). The plus sign between rotations means that the one on its right follows the one on its left.}
\KSym{MB2-75}{p.~75}{\(bc\)}{The angle through which the great circle \(b\) must be turned about the chosen intersection to fall on \(c\) in position and sense. It is no product, and \(cb\) is its opposite.}
\KSym{MB2-93}{p.~93}{\(\mathrm{P},\ P,\ P'\)}{An upright letter is a point of the plane or of space. The same letter in italics, with and without a prime, stands for its two images on the sphere.}
\Subhead{Curves, plane figures and circles}
\KSym{MB2-146}{p.~146}{\(g\)}{The characteristic of a curve of the third order with three points of inflection, equal to \(3/\sqrt[3]{e}\). The number \(e\) comes from the equation on \Go{en-f-MB2-139}{p.~139} and is not the base of the natural logarithms.}
\KSym{MB2-193}{p.~193}{\(\varphi(\alpha)\)}{The function \(\cos\alpha+\sqrt{-1}\sin\alpha\), written \(e^{i\alpha}\) today.}
\KSym{MB2-193}{p.~193}{\([AB]\)}{The complex value of the segment from \(A\) to \(B\), with its length and direction. If \(A,B\) are complex numbers, it is \(B-A\). Without brackets \(AB\) is the length with a sign.}
\KSym{MB2-195}{p.~195}{\(v^{\wedge}GH\)}{The angle from the positive direction of the line \(v\) to that of \(GH\). The hat separates the two directions.}
\KSym{MB2-207}{p.~207}{\(\frac{AC}{CB}:\frac{AD}{DB}\)}{The cross-ratio in the order of the barycentric calculus. The quotient on \Go{en-f-MB2-261}{p.~261} takes the four letters in another order.}
\KSym{MB2-253}{p.~253}{\(ABC\)}{The circle through three points together with the sense in which it is traced from \(A\) over \(B\) to \(C\). In formulas for angles the same three letters mean the angle at \(B\).}
\KSym{MB2-261}{p.~261}{\((ABCD)\)}{The cross-ratio \(AB\cdot CD:BC\cdot DA\) of the distances of four points in a plane.}
\KSym{MB2-263}{p.~263}{\(ABCD\)}{Without parentheses, the double angle \(ABC+CDA\), equal to \(ABC-ADC\). It changes sign when one begins with the second letter.}
\KSym{MB2-318}{p.~318}{\(S\)}{The vertex of an imaginary circle. It lies on the axis of the circle, and a sphere of radius zero about it cuts the plane in the imaginary circle. There is a second vertex on the other side of the plane, called \(T\) on \Go{en-f-MB2-331}{p.~331}. On \Go{en-f-MB2-317}{p.~317} \(S\) is still the center of any sphere that meets the plane in the circle.}
\KSym{MB2-390}{p.~390}{\(A_n\)}{A polynomial in \(a\) and \(b\). The map \(x_1=a+b/x\) returns to its start after \(n\) steps when \(A_n=0\).}
\KSym{MB2-397}{p.~397}{\(\sec\alpha^{2}\)}{The square of \(\sec\alpha\). Throughout the volume the exponent after the letter belongs to the function.}
\KSym{MB2-415}{p.~415}{\(LM\cdot AA'\)}{The point where the lines \(LM\) and \(AA'\) meet. The dot is no multiplication here.}
\KSym{MB2-427}{p.~427}{\(\ascnode\)}{The figures on the two sides are related by a collineation, with points in the same place corresponding to one another.}
\Subhead{Pieces of surfaces}
\KSym{MB2-444}{p.~444}{\((f),\ (fg),\ (fgh)\)}{A piece of surface with the boundary curves named in the parentheses, related to a sphere with one, two or three openings. The words are union, binion and ternion.}
\KSym{MB2-452}{p.~452}{\(+\)}{Between pieces of surface it means joining them along the boundary curves they share. A curve that has been used up in this way is left out of the result.}
\KSym{MB2-460}{p.~460}{\(u,\ s,\ t\)}{The numbers of pieces with one, two and three boundary curves. On \Go{en-f-MB2-462}{p.~462} \(u\) and \(t\) become the numbers of elliptic and hyperbolic points of contact with parallel planes.}
\KSym{MB2-461}{p.~461}{\(n\)}{The class of a closed surface, equal to \(\frac12(t-u)+2\). The genus used today is \(n-1\), so the sphere has class 1 and the ring surface class 2.}
\KSym{MB2-468}{p.~468}{\(E,\ F,\ K\)}{The numbers of vertices, faces and edges, after the German words \emph{Ecken}, \emph{Fl\"achen} and \emph{Kanten}. In English books \(E\) often counts the edges.}
\KSym{MB2-470}{p.~470}{\(\sigma\varrho\)}{The body between two surfaces, the outer one named first. It is no product. On \Go{en-f-MB2-471}{p.~471} \(\varrho'\sigma'\) is a solid ring without a ball.}
\Subhead{Polyhedra}
\KSym{MB2-477}{p.~477}{\(BCD,\ CAD,\ DAB,\ ACB\)}{The faces of a tetrahedron, each with a sense of going round. The law of edges holds if every edge occurs once in each direction.}
\KSym{MB2-480}{p.~480}{\(\ldots BCDABCDABC\ldots\)}{A periodic row of vertices. Any three neighboring letters are a triangle, and the triangles of one period form a zone.}
\KSym{MB2-488}{p.~488}{\(\Sigma\)}{The area swept out by a radius that follows the perimeter of a polygon, with signs. It is the area counted with winding numbers. On \Go{en-f-MB2-454}{p.~454} the same letter stands for a system of pieces of surface.}
\KSym{MB2-492}{p.~492}{\(ABCD\)}{The volume of a tetrahedron with a sign that changes when two letters change places. In a plane the same four letters can be a quadrilateral.}
\KSym{MB2-501}{p.~501}{\(\varkappa,\ \lambda\)}{Small Greek letters denote the faces of a polyhedron. A row of them is the vertex at which these faces meet, in order round the vertex.}
\KSym{MB2-504}{p.~504}{\(abc\)}{The area, with a sign, of the triangle formed by three straight lines \(a,b,c\). It is no product.}
\KSym{MB2-508}{p.~508}{\(\alpha\beta\gamma\delta\)}{The volume of the tetrahedron bounded by four planes. In \(\pi\beta\gamma\delta\) the plane \(\pi\) may be chosen freely.}
\KSym{MB2-511}{p.~511}{\([\pi E]\)}{The pyramid with its base in the plane \(\pi\) and its apex at the vertex \(E\) of the polyhedron.}
\KSym{MB2-517}{p.~517}{\(\mathrm{D}_{9}\)}{The ninth of Möbius's eleven mathematical diaries, cited by Reinhardt with its pages.}
\KSym{MB2-532}{p.~532}{\(\Pi_4,\ (4e_3)\)}{\(\Pi_n\) is a polyhedron with triangular faces and \(n\) vertices. The term \(4e_3\) says that four of its vertices have three edges each. The polyhedron \(\Pi'\) on \Go{en-f-MB2-530}{p.~530} has one vertex fewer than \(\Pi\).}
\KSym{MB2-554}{p.~554}{\(H,\ B\)}{German names of notes. \(H\) is the English B, and \(B\) is the English B flat.}
\Subhead{Symmetric figures}
\KSym{MB2-364}{p.~364}{\(ABCD\ldots=MNOP\ldots\)}{The two figures are equal and similar, and letters in the same place correspond. It stands for all equations between distances that follow, and \(ABC=BCA\) says that a triangle is equilateral.}
\KSym{MB2-569}{p.~569}{\(=+,\ =-\)}{The sign before the right side shows whether the two figures have the same sense or opposite senses.}
\KSym{MB2-643}{p.~643}{\(\dot l\)}{An axis on which only the center stays in its place. Its basic operation is a turn combined with the reflection in the plane through the center. The order of the axis is written below, as in \(\dot l_n\) on \Go{en-f-MB2-646}{p.~646}. The turn is \(360^{\circ}:n\), and the cycle has \(n\) points for even \(n\) and \(2n\) points for odd \(n\).}
\KSym{MB2-644}{p.~644}{\([l_n,\ 90^{\circ},\ l_2]\)}{The figure generated by an axis of order \(n\) and an axis of order 2 that meet at \(90^{\circ}\). The letters \(e\) and \(O\) stand for a plane and the center.}
\KSym{MB2-678}{p.~678}{\(T_1,\ T_2,\ H_1=O_1,\ H_2,\ O_2\)}{The systems of 12, 24, 24, 24 and 48 points that come from the tetrahedron, cube and octahedron. In Schoenflies's signs the groups are \(T,T_d,O,T_h,O_h\). The systems \(D_1=I_1\) and \(D_2=I_2\) on \Go{en-f-MB2-701}{p.~701} belong to \(I\) and \(I_h\).}
\KSym{MB2-700}{p.~700}{\(\overline{z}\)}{The coordinate \(-z\). The bar is no complex conjugation.}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX, VOLUME II \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood 21 that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{1}{or-f-MB2-IX}{p.~IX}{der \Hl{Grundformen} der sphärischen}{der \Hl{Grundformeln} der sphärischen}{so in the title on p.~\Go{en-f-MB2-71}{71}}
\Mis{2}{or-f-MB2-X}{p.~X}{Polyëders \Hl{1867}.}{Polyëders \Hl{1865}.}{so in the heading on p.~\Go{en-f-MB2-473}{473}; Band 17 is that of 1865}
\Mis{3}{or-f-MB2-22}{p.~22}{\(\displaystyle \frac{\sin CPA}{\sin BP}:\frac{\sin APB}{\sin \Hl{CB}}\)}{\(\displaystyle \frac{\sin CPA}{\sin BP}:\frac{\sin APB}{\sin \Hl{CP}}\)}{from \([PAB]=\sin PA\sin BP\sin APB\), as in the two other ratios}
\Mis{4}{or-f-MB2-25}{p.~25}{\(=\sin b\cos c_1\Hl{\mathit{cos}}\,BM\)}{\(=\sin b\cos c_1\Hl{\cos}\,BM\)}{the function sign is set in italics by mistake}
\MisW{5}{or-f-MB2-26}{p.~26}{welche unverändert \Hl{beiben}, wenn man}{welche unverändert \Hl{bleiben}, wenn man}{}
\MisW{6}{or-f-MB2-30}{p.~30}{\(\sin C(\Hl{1-\cos A-\cos B-\cos C})C\)}{\(\sin C(\Hl{-1-\cos A-\cos B+\cos C})C\)}{from the two preceding formulas, with \(\sin A.A+\sin B.B=qQ-\sin C.C\)}
\MisW{7}{or-f-MB2-31}{p.~31}{\Hl{Nuch} dem Satze in \(b\) begegnen sich}{\Hl{Nach} dem Satze in \(b\) begegnen sich}{}
\Mis{8}{or-f-MB2-38}{p.~38}{\(\displaystyle t)A-\sin\frac{1}{2}\Hl{BA^{2}}.t(1-t\)}{\(\displaystyle t)A-\sin\frac{1}{2}\Hl{CA^{2}}.t(1-t\)}{from \(1-\beta\), where \(\beta=\cos CA\) (§. 29)}
\MisW{9}{or-f-MB2-42}{p.~42}{Curve mit \(AB\) und \Hl{\(AC\)} in \(A\) und \(C\)}{Curve mit \(AB\) und \Hl{\(BC\)} in \(A\) und \(C\)}{\(f=0\) belongs to \(x=0\), that is to \(BC\); the curve is to touch \(AB\) and \(BC\)}
\Mis{10}{or-f-MB2-42}{p.~42}{\(\displaystyle z=1:\Hl{\frac{y}{z}}:-\frac{b}{g}\frac{yy}{xx}\)}{\(\displaystyle z=1:\Hl{\frac{y}{x}}:-\frac{b}{g}\frac{yy}{xx}\)}{the ratios are divided by \(x\); two lines below \(\frac{y}{x}=mt\)}
\Mis{11}{or-f-MB2-50}{p.~50}{\(\displaystyle x\Hl{\frac{dx}{dv}}+y\frac{dv}{dy}+z\frac{dv}{dz}\)}{\(\displaystyle x\Hl{\frac{dv}{dx}}+y\frac{dv}{dy}+z\frac{dv}{dz}\)}{from the identity for homogeneous functions just before}
\Mis{12}{or-f-MB2-50}{p.~50}{\Hl{nnd} damit wird der Ausdruck für}{\Hl{und} damit wird der Ausdruck für}{}
\Mis{13}{or-f-MB2-51}{p.~51}{\(BC\) in \Hl{\(C\) und \(A\)} berührt wird,}{\(BC\) in \Hl{\(A\) und \(C\)} berührt wird,}{by §. 32 \(AB\) is touched in \(A\) and \(BC\) in \(C\)}
\Mis{14}{or-f-MB2-52}{p.~52}{\(x\mathrm{A}+\ldots\) \Hl{dargesellten} Hauptkreise}{\(x\mathrm{A}+\ldots\) \Hl{dargestellten} Hauptkreise}{}
\Mis{15}{or-f-MB2-53}{p.~53}{différences \Hl{géometriques}, et}{différences \Hl{géométriques}, et}{French spelling}
\Mis{16}{or-f-MB2-64}{p.~64}{der Gleichung (\Hl{\(M\)}) lässt sich}{der Gleichung (\Hl{\(i\)}) lässt sich}{the equation \((2AB)+(2BC)=(2AC)\) is marked (i); there is no equation (M)}
\Mis{17}{or-f-MB2-66}{p.~66}{\(=\Hl{s+t}\)}{\(=\Hl{t+s}\)}{§§. 4 and 11 have \(t+s=v\), and by §. 3 the order matters}
\Mis{18}{or-f-MB2-78}{p.~78}{Proportion nicht \Hl{beinträchtigt}.}{Proportion nicht \Hl{beeinträchtigt}.}{}
\MisW{19}{or-f-MB2-85}{p.~85}{seinen Werth aus (\Hl{A}) nimmt und in}{seinen Werth aus (\Hl{B}) nimmt und in}{the formula for \(\cos BC\) is (B) in §. 11; (A) is used only afterwards for \(\sin BC\)}
\Mis{20}{or-f-MB2-95}{p.~95}{Seiten von \Hl{\(l\)} liegen, so werden}{Seiten von \Hl{\(g\)} liegen, so werden}{the parts of the curve \(l\) lie on opposite sides of the straight line \(g\)}
\Mis{21}{or-f-MB2-97}{p.~97}{beiden \Hl{Polarkeise} der Erdkugel.}{beiden \Hl{Polarkreise} der Erdkugel.}{}
\MisW{22}{or-f-MB2-99}{p.~99}{Raumes \Hl{des} Kugelfläche enthalten,}{Raumes \Hl{der} Kugelfläche enthalten,}{}
\Mis{23}{or-f-MB2-105}{p.~105}{einen \Hl{Kugelfläche} construirte}{einen \Hl{Kugelhälfte} construirte}{\emph{Uncertain.} The text goes on “auf der anderen Hälfte”; only half of the sphere can be meant, the exact word (perhaps Halbkugelfläche) is uncertain}
\Mis{24}{or-f-MB2-108}{p.~108}{bis \Hl{\(G\)} wieder erheben, dann aber,}{bis \Hl{\(\mathrm{G}\)} wieder erheben, dann aber,}{the points of the plane curve have upright letters, so on the page before}
\Mis{25}{or-f-MB2-109}{p.~109}{gelegter Hauptkreis \Hl{der} Curven in}{gelegter Hauptkreis \Hl{den} Curven in}{begegnet needs the dative}
\MisW{26}{or-f-MB2-117}{p.~117}{Gleichung des \Hl{Haupkreises} \(CA\); u.}{Gleichung des \Hl{Hauptkreises} \(CA\); u.}{}
\Mis{27}{or-f-MB2-119}{p.~119}{\Hl{uud}}{\Hl{und}}{}
\Mis{28}{or-f-MB2-121}{p.~121}{als die\Hl{ Gleichung einer} auf \(OA\),}{als die auf \(OA\),}{“Gleichung einer” stands twice; read “als die auf \(OA\), \(OB\), \(OC\) bezogene Gleichung einer Kegelfläche”}
\Mis{29}{or-f-MB2-121}{p.~121}{welche \Hl{der} Kugelmittelpunct \(O\)}{welche \Hl{den} Kugelmittelpunct \(O\)}{the cone has the centre as its vertex: accusative with “hat”}
\MisW{30}{or-f-MB2-132}{p.~132}{Ordnung, welcher \Hl{einer} Ovale zukommt,}{Ordnung, welcher \Hl{eine} Ovale zukommt,}{the oval belongs to the curve: “einer Linie, welcher eine Ovale zukommt”}
\Mis{31}{or-f-MB2-133}{p.~133}{derjenige, in \Hl{welchen} die drei}{derjenige, in \Hl{welchem} die drei}{dative with “liegen”}
\Mis{32}{or-f-MB2-139}{p.~139}{gedachten \Hl{Kugelfläche} wegen so}{gedachten \Hl{Symmetrie} wegen so}{\emph{Uncertain.} A surface gives no reason for this choice; § 30 gives the symmetry as the reason, but the exact word is not certain}
\Mis{33}{or-f-MB2-144}{p.~144}{geometrische \Hl{Mitttel} zwischen}{geometrische \Hl{Mittel} zwischen}{}
\Mis{34}{or-f-MB2-148}{p.~148}{\(axA+by\Hl{C}+czC\)}{\(axA+by\Hl{B}+czC\)}{so in expression (2), and four lines before}
\MisW{35}{or-f-MB2-152}{p.~152}{gerader Linie, und nach §. \Hl{25}, Anm. ist}{gerader Linie, und nach §. \Hl{24}, Anm. ist}{the equality is proved in the footnote on p.~\Go{en-f-MB2-122}{122}, in § 24; § 25 has no note}
\MisW{36}{or-f-MB2-154}{p.~154}{Ecken des \Hl{Dreicks} stossen und den}{Ecken des \Hl{Dreiecks} stossen und den}{}
\Mis{37}{or-f-MB2-158}{p.~158}{\(fxF+gyG+cz\Hl{Z}\)}{\(fxF+gyG+cz\Hl{C}\)}{the general expression is \(fxF+gyG+czC\)}
\Mis{38}{or-f-MB2-158}{p.~158}{\(-hxH+cz\Hl{Z}\)}{\(-hxH+cz\Hl{C}\)}{the point lies with \(H\) and \(C\) in a great circle}
\Mis{39}{or-f-MB2-159}{p.~159}{\(\equiv f\Hl{G}-gG\)}{\(\equiv f\Hl{F}-gG\)}{below: \(fF-gG=iJ\)}
\Mis{40}{or-f-MB2-159}{p.~159}{\(H)-y(iJ+hH)+2k\Hl{c}C\)}{\(H)-y(iJ+hH)+2k\Hl{z}C\)}{from \((\beta)\), doubled}
\Mis{41}{or-f-MB2-166}{p.~166}{zweite Ebene, so ist (§. \Hl{25}, Anm.)}{zweite Ebene, so ist (§. \Hl{24}, Anm.)}{the equality is proved in the footnote on p.~\Go{en-f-MB2-122}{122}, in § 24; § 25 has no note}
\Mis{42}{or-f-MB2-168}{p.~168}{\(a_1xA_1+\Hl{byB+czC}\)}{\(a_1xA_1+\Hl{b_1yB_1+c_1zC_1}\)}{the second curve is referred to \(A_1\), \(B_1\), \(C_1\), as in the expression above}
\MisW{43}{or-f-MB2-168}{p.~168}{\(a_1A_1+b_1B_1+c_1C_1\) \Hl{ensprächen}. Desshalb,}{\(a_1A_1+b_1B_1+c_1C_1\) \Hl{entsprächen}. Desshalb,}{}
\Mis{44}{or-f-MB2-168}{p.~168}{heisse \Hl{\(l_1\), \(l_2\), \(l_3\)}, jenachdem}{heisse \Hl{\(l\), \(l_1\), \(l_2\)}, jenachdem}{so called in the next paragraph}
\MisW{45}{or-f-MB2-173}{p.~173}{wird, und \Hl{und }die Linie dementsprechend}{wird, und die Linie dementsprechend}{“und” is printed twice}
\Mis{46}{or-f-MB2-179}{p.~179}{zu einer \Hl{nnd} derselben Hauptart}{zu einer \Hl{und} derselben Hauptart}{}
\MisW{47}{or-f-MB2-180}{p.~180}{Ordnung, \Hl{welcher} einander collinear}{Ordnung, \Hl{welche} einander collinear}{plural: “alle Linien, welche”}
\Mis{48}{or-f-MB2-181}{p.~181}{le \Hl{developpement} des méthodes}{le \Hl{développement} des méthodes}{accent missing in the French title}
\Mis{49}{or-f-MB2-187}{p.~187}{einem \Hl{Halbkreise} berührte Curve}{einem \Hl{Hauptkreise} berührte Curve}{the touching circle is a great circle throughout (§ 1), and it bounds a hemisphere below}
\Mis{50}{or-f-MB2-192}{p.~192}{ausdrücken, \Hl{welcher} einer ebenen}{ausdrücken, \Hl{welche} einer ebenen}{plural: the relations belong to a plane figure}
\Mis{51}{or-f-MB2-195}{p.~195}{\(p\sin\alpha+q\sin\beta+\Hl{q}\sin\gamma\)}{\(p\sin\alpha+q\sin\beta+\Hl{r}\sin\gamma\)}{imaginary part of the equation before}
\MisW{52}{or-f-MB2-198}{p.~198}{Construction des \Hl{Dreicecks} \(FGH\) mittelst}{Construction des \Hl{Dreiecks} \(FGH\) mittelst}{}
\Mis{53}{or-f-MB2-201}{p.~201}{ihrer \Hl{Ebenen} begriffenen Punct}{ihrer \Hl{Ebene} begriffenen Punct}{singular}
\Mis{54}{or-f-MB2-210}{p.~210}{welcher mit \Hl{\(R'\)} nicht auf einerlei}{welcher mit \Hl{\(R\)} nicht auf einerlei}{the point \(R\) of the line \(B'R\) introduced above; there is no \(R'\)}
\Mis{55}{or-f-MB2-222}{p.~222}{letzteren nicht \Hl{gehörigem} Puncte.}{letzteren nicht \Hl{gehörigen} Puncte.}{weak ending after “jedem”}
\MisW{56}{or-f-MB2-233}{p.~233}{so können in \Hl{I)} und (II) sowohl die}{so können in \Hl{(I)} und (II) sowohl die}{opening bracket missing}
\Mis{57}{or-f-MB2-236}{p.~236}{\(\displaystyle \frac{CA'}{A'B'}\cdot\frac{B'C'}{\Hl{C'A'}}\)}{\(\displaystyle \frac{CA'}{A'B'}\cdot\frac{B'C'}{\Hl{C'A}}\)}{so in (I*) on p.~\Go{en-f-MB2-234}{234}; follows from the collineation of \(ACBA'\) and \(A'C'B'A\)}
\Mis{58}{or-f-MB2-236}{p.~236}{mit \(A\), \(B'\) mit \Hl{\(A\)}, u. s. w. in}{mit \(A\), \(B'\) mit \Hl{\(B\)}, u. s. w. in}{\(B'\) corresponds to \(B\)}
\Mis{59}{or-f-MB2-252}{p.~252}{und die Puncte \Hl{\(M'\)} und \(N'\) sich}{und die Puncte \Hl{\(N\)} und \(N'\) sich}{the points \(N\) and \(N'\) of the sentence before; \(M'\) is infinitely distant here}
\MisW{60}{or-f-MB2-255}{p.~255}{Kreise von \Hl{unendlicher} Grösse sind.}{Kreise von \Hl{endlicher} Grösse sind.}{infinitely small circles were treated on p.~\Go{en-f-MB2-254}{254}; here the circles have an interior and any size}
\MisW{61}{or-f-MB2-255}{p.~255}{Centralpuncte ihrer \Hl{Ebene} aus-, oder}{Centralpuncte ihrer \Hl{Ebenen} aus-, oder}{the two circles lie in two planes; so above, and on p.~\Go{en-f-MB2-253}{253}}
\Mis{62}{or-f-MB2-259}{p.~259}{\(\Hl{N'B'C'}\)}{\(\Hl{N'C'B'}\)}{order of the corresponding corners, as \(MAB\) and \(N'B'A'\) on p.~\Go{en-f-MB2-258}{258} and the proportion below}
\MisW{63}{or-f-MB2-276}{p.~276}{\(h\), von \Hl{welchen} \(FG\) ein Durchmesser}{\(h\), von \Hl{welchem} \(FG\) ein Durchmesser}{singular: the circle \(h\)}
\Mis{64}{or-f-MB2-282}{p.~282}{gemachten \Hl{Voraussetzunng} ist}{gemachten \Hl{Voraussetzung} ist}{}
\MisW{65}{or-f-MB2-287}{p.~287}{einander ähnlich\Hl{ ähnlich} und entweder}{einander ähnlich und entweder}{the word is printed twice}
\Mis{66}{or-f-MB2-295}{p.~295}{der Richtung \Hl{\(c'\)} fallen soll,}{der Richtung \Hl{\(b'\)} fallen soll,}{III) fixes the side on which \(b'\) and \(B'\) lie; \(c'\) comes in IV)}
\Mis{67}{or-f-MB2-303}{p.~303}{\(-l^{2}-m^{2}-n^{2}\Hl{-}2lmn=0\)}{\(-l^{2}-m^{2}-n^{2}\Hl{+}2lmn=0\)}{condition for three directions in one plane; also needed for the equation in the text}
\MisW{68}{or-f-MB2-304}{p.~304}{bestimme man ihr einen Punct \(E_1\)}{bestimme man \Hl{in }ihr einen Punct \(E_1\)}{\(E_1\) is to lie in this plane, as is said below}
\Mis{69}{or-f-MB2-308}{p.~308}{\(\Hl{CB.BD}\)}{\(\Hl{CA.BD}\)}{product of the opposite sides \(CA\), \(BD\), paired with the angle \(CBA^{\wedge}CDA\)}
\Mis{70}{or-f-MB2-313}{p.~313}{\(C\), \(D\) und in\Hl{ in} \(F\), \(G\), \(H\), \(J\)}{\(C\), \(D\) und in \(F\), \(G\), \(H\), \(J\)}{the word is printed twice}
\Mis{71}{or-f-MB2-318}{p.~318}{der \Hl{Einfacheit} willen unendlich}{der \Hl{Einfachheit} willen unendlich}{}
\Mis{72}{or-f-MB2-319}{p.~319}{für jede \Hl{dnrch} \(P\) gelegte Ebene}{für jede \Hl{durch} \(P\) gelegte Ebene}{}
\Mis{73}{or-f-MB2-321}{p.~321}{\(R\) der Ebene \Hl{\(\varepsilon\)}, also auch für}{\(R\) der Ebene \Hl{\(\pi\)}, also auch für}{the plane through \(S\) at right angles to \(QS\) is \(\pi\); the polar is only its intersection with \(\varepsilon\)}
\MisW{74}{or-f-MB2-323}{p.~323}{\(AB\) einen \Hl{Durchmeser} des Kreises}{\(AB\) einen \Hl{Durchmesser} des Kreises}{}
\Mis{75}{or-f-MB2-324}{p.~324}{\(KK'^{2}=KA^{2}+\Hl{K'A^{2}}\)}{\(KK'^{2}=KA^{2}+\Hl{K'A'^{2}}\)}{from (2); the print has a gap where the prime is missing}
\Mis{76}{or-f-MB2-336}{p.~336}{zweier \Hl{nächtfolgender} Kreise}{zweier \Hl{nächstfolgender} Kreise}{}
\Mis{77}{or-f-MB2-338}{p.~338}{die \Hl{Abcisse} seines Mittelpunctes,}{die \Hl{Abscisse} seines Mittelpunctes,}{}
\Mis{78}{or-f-MB2-338}{p.~338}{Wenn die \Hl{Coordination} \(x\), \(\pm y\)}{Wenn die \Hl{Coordinaten} \(x\), \(\pm y\)}{}
\Mis{79}{or-f-MB2-341}{p.~341}{zwischen den \Hl{Abcissen} \(x\) und \(\xi\)}{zwischen den \Hl{Abscissen} \(x\) und \(\xi\)}{}
\Mis{80}{or-f-MB2-345}{p.~345}{\(\Hl{\sigma_{1234}}\)}{\(\Hl{\sigma_{2345}}\)}{consecutive surfaces of (II); \(\sigma_{2345}\) and \(\sigma_{3456}\) have \(k_{345}\) in common}
\MisW{81}{or-f-MB2-361}{p.~361}{für die \Hl{rein} und angewandte Mathematik,}{für die \Hl{reine} und angewandte Mathematik,}{title of the journal, so on p.~\Go{en-f-MB2-189}{189} and p.~\Go{en-f-MB2-349}{349}; a gap stands for the letter}
\Mis{82}{or-f-MB2-363}{p.~363}{Vergl. p. \Hl{394} ff. des vorliegenden}{Vergl. p. \Hl{349} ff. des vorliegenden}{the report of 1849 begins on p.~\Go{en-f-MB2-349}{349} of this volume}
\Mis{83}{or-f-MB2-364}{p.~364}{égale à \Hl{alle-même}, l'extrémité \(\Sigma\)}{égale à \Hl{elle-même}, l'extrémité \(\Sigma\)}{so in definition I}
\Mis{84}{or-f-MB2-367}{p.~367}{dass \(A\) auf\Hl{ auf} \(B\), \(B\) auf \(C\),}{dass \(A\) auf \(B\), \(B\) auf \(C\),}{the word is printed twice, at the turn of the line}
\MisW{85}{or-f-MB2-371}{p.~371}{§. \Hl{6}. Die bisher betrachteten symmetrischen}{§. \Hl{5}. Die bisher betrachteten symmetrischen}{\emph{Uncertain.} This paper has no § 5; where the numbering went wrong is uncertain: p.~\Go{en-f-MB2-377}{377} cites § 4, p.~\Go{en-f-MB2-376}{376} § 5, 2}
\Mis{86}{or-f-MB2-376}{p.~376}{insbesondere §. \Hl{5}, 2 daselbst.)}{insbesondere §. \Hl{4}, 2 daselbst.)}{\emph{Uncertain.} The construction in a plane stands on p.~\Go{en-f-MB2-369}{369} in § 4, 2); perhaps a heading § 5 is missing there}
\Mis{87}{or-f-MB2-379}{p.~379}{\Hl{**}}{\Hl{*}}{the note at the foot has the mark *)}
\Mis{88}{or-f-MB2-386}{p.~386}{stärkerem \Hl{Gerade} offenbart sich}{stärkerem \Hl{Grade} offenbart sich}{}
\Mis{89}{or-f-MB2-386}{p.~386}{\(\Hl{X_1X}\)}{\(\Hl{X_2X}\)}{third side of the triangle; \(X_1X\) is the first side again}
\Mis{90}{or-f-MB2-399}{p.~399}{\(A_n\) in \Hl{(4)} substituirt und zugleich}{\(A_n\) in \Hl{(5)} substituirt und zugleich}{(5) on p.~\Go{en-f-MB2-390}{390} is the general formula for \(A_n\); (4) is the recursion}
\Mis{91}{or-f-MB2-402}{p.~402}{\(NL:\Hl{NX}\)}{\(NL:\Hl{NX_1}\)}{\(NX_1\) is found from this ratio; p.~\Go{en-f-MB2-401}{401} has \(NL:NX_1\)}
\Mis{92}{or-f-MB2-402}{p.~402}{\(\Hl{ULN}X_1X_2\ldots X_{n-1}X\)}{\(\Hl{UNL}X_1X_2\ldots X_{n-1}X\)}{so on p.~\Go{en-f-MB2-395}{395}: \(U\), \(N\), \(L\) correspond to \(M\), \(U\), \(N\)}
\MisW{93}{or-f-MB2-405}{p.~405}{als \Hl{Durchmeser} zu beschreibenden}{als \Hl{Durchmesser} zu beschreibenden}{}
\Mis{94}{or-f-MB2-406}{p.~406}{§. 11 der \Hl{Kreis} \(\varepsilon\) durch seine \(n\)}{§. 11 der \Hl{Kreis in} \(\varepsilon\) durch seine \(n\)}{\(\varepsilon\) is the plane on which the circle is projected}
\Mis{95}{or-f-MB2-412}{p.~412}{\(\displaystyle \frac{a+bx'+cy'}{\Hl{h}+lx'+my'}\)}{\(\displaystyle \frac{a+bx'+cy'}{\Hl{k}+lx'+my'}\)}{the denominator is the same in both formulas}
\Mis{96}{or-f-MB2-413}{p.~413}{\(\displaystyle x=\frac{a+bx'+cy'}{\Hl{y}}\)}{\(\displaystyle x=\frac{a+bx'+cy'}{\Hl{y'}}\)}{so in (3*) and (4)}
\Mis{97}{or-f-MB2-419}{p.~419}{conjugirte \Hl{Punctc}, und trifft}{conjugirte \Hl{Puncte}, und trifft}{}
\Mis{98}{or-f-MB2-421}{p.~421}{Parallelen zu den \Hl{A\emph{x}en} der \(x\) und}{Parallelen zu den \Hl{Axen} der \(x\) und}{an italic x among upright letters}
\Mis{99}{or-f-MB2-426}{p.~426}{Seien hiernach \(A\), \(A'\), \(B\),}{\Hl{2)}Seien hiernach \(A\), \(A'\), \(B\),}{number 2) is missing between 1) on p.~\Go{en-f-MB2-425}{425} and \Go{en-f-MB2-3}{3}); 4) cites the paragraph before this one as 1)}
\Mis{100}{or-f-MB2-427}{p.~427}{\(A'BB'CC'\Hl{PD'}\ascnode A'AB'B\)}{\(A'BB'CC'\Hl{DP'}\ascnode A'AB'B\)}{the formula before, with the two sides exchanged and the pairs put in order; \(P'\) must correspond to \(P\)}
\Mis{101}{or-f-MB2-428}{p.~428}{durch die \Hl{letztere} gelegte Gerade}{durch die \Hl{letzteren} gelegte Gerade}{the two conjugate points are meant}
\Mis{102}{or-f-MB2-428}{p.~428}{\(\Hl{R'Q}\)}{\(\Hl{R'Q'}\)}{\(R'Q\) is the line \(AB\), which belongs to \(\sigma_1\); the next line has \(R'Q'\)}
\Mis{103}{or-f-MB2-431}{p.~431}{parallele Ebenen, \Hl{nnd} es werden,}{parallele Ebenen, \Hl{und} es werden,}{}
\Mis{104}{or-f-MB2-437}{p.~437}{\(F_n'\Hl{A}F_1'\)}{\(F_n'\Hl{A'}F_1'\)}{the sectors of \(\alpha'\) meet in \(A'\)}
\MisW{105}{or-f-MB2-438}{p.~438}{je zwei dieser \Hl{Ele-} in \(\alpha\) und \(\alpha'\),}{je zwei dieser \Hl{Elemente} in \(\alpha\) und \(\alpha'\),}{the end of the divided word was left out}
\MisW{106}{or-f-MB2-438}{p.~438}{Grenzlinien der einen \Hl{Ebene} der einen und}{Grenzlinien der einen \Hl{Fläche} der einen und}{the two surfaces \(\alpha\) and \(\alpha'\) are compared; so on p.~\Go{en-f-MB2-439}{439}}
\Mis{107}{or-f-MB2-439}{p.~439}{\(\alpha\) eine \Hl{geschlosse} Linie \(x\),}{\(\alpha\) eine \Hl{geschlossene} Linie \(x\),}{}
\Mis{108}{or-f-MB2-443}{p.~443}{der in diesen \Hl{vier} Lagen von \(\varepsilon\)}{der in diesen \Hl{fünf} Lagen von \(\varepsilon\)}{\(\varepsilon_0\) to \(\varepsilon_4\) are five positions, and five numbers follow}
\Mis{109}{or-f-MB2-446}{p.~446}{\(\varrho\), oder umgekehrt (§. \Hl{5} zu Ende).}{\(\varrho\), oder umgekehrt (§. \Hl{6} zu Ende).}{\emph{Uncertain.} §. 5 has nothing on this; the splitting and joining of lines stands at the end of §. 6, but also in §. 8, not at its end}
\Mis{110}{or-f-MB2-448}{p.~448}{Ternion \Hl{elementare} verwandte}{Ternion \Hl{elementar} verwandte}{“elementar verwandt” everywhere else}
\Mis{111}{or-f-MB2-449}{p.~449}{\((\Hl{fi'})\)}{\((\Hl{f'i})\)}{\(f'\) is the new line, \(i\) the line already there}
\MisW{112}{or-f-MB2-452}{p.~452}{Ebenen \(\varepsilon_0\) und \Hl{\(\varepsilon_1\), und \(\varepsilon\)}, u. s. w.}{Ebenen \(\varepsilon_0\) und \Hl{\(\varepsilon_1\), \(\varepsilon_1\text{ und }\varepsilon_2\)}, u. s. w.}{the spaces between successive planes are meant; a letter and an index are missing}
\Mis{113}{or-f-MB2-455}{p.~455}{von \(A'\), \(B'\), \Hl{\(C'\)}; und eben so}{von \(A'\), \(B'\), \Hl{\(C\)}; und eben so}{there is no \(C'\); the formulas before and after have \(A'\), \(B'\), \(C\)}
\Mis{114}{or-f-MB2-456}{p.~456}{die \Hl{geschlosssene} Fläche \(\varphi^{\text{V}}\)}{die \Hl{geschlossene} Fläche \(\varphi^{\text{V}}\)}{}
\MisW{115}{or-f-MB2-464}{p.~464}{\(OA\) ein \Hl{Mininum}, \(OD\) ein Maximum,}{\(OA\) ein \Hl{Minimum}, \(OD\) ein Maximum,}{}
\Mis{116}{or-f-MB2-470}{p.~470}{in welche \Hl{\(\sigma_1\)} durch \(k'\) getheilt}{in welche \Hl{\(\sigma'\)} durch \(k'\) getheilt}{the sphere of which \(k'\) is a great circle is \(\sigma'\)}
\Mis{117}{or-f-MB2-471}{p.~471}{der zwischen \Hl{\(\varrho\)} und \(\sigma'\) begriffene}{der zwischen \Hl{\(\varrho'\)} und \(\sigma'\) begriffene}{the body is \(\varrho'\sigma'\)}
\Mis{118}{or-f-MB2-487}{p.~487}{(vergl. Fig. \Hl{21}) ausserhalb, die}{(vergl. Fig. \Hl{2}) ausserhalb, die}{the figure on this page}
\Mis{119}{or-f-MB2-488}{p.~488}{oder was dasselbe sagt (§. \Hl{13}):}{oder was dasselbe sagt (§. \Hl{14}):}{the area swept by the radius vector stands in §. 14}
\Mis{120}{or-f-MB2-492}{p.~492}{Dreiecke in §. \Hl{12} analoge und, wie}{Dreiecke in §. \Hl{13} analoge und, wie}{the theorems on triangles stand in §. 13}
\MisW{121}{or-f-MB2-492}{p.~492}{einer Ebene, so hat man nach §. \Hl{12}}{einer Ebene, so hat man nach §. \Hl{13}}{formula (n) in §. 13}
\MisW{122}{or-f-MB2-493}{p.~493}{wie in §. \Hl{15}, wollen wir daher auch}{wie in §. \Hl{16}, wollen wir daher auch}{the definition stands in §. 16}
\Mis{123}{or-f-MB2-494}{p.~494}{\(PABC\ldots=P'ABC\)}{\(PABC\ldots=P'ABC\Hl{\ldots}\)}{the base is \(ABC\ldots\) on both sides}
\MisW{124}{or-f-MB2-494}{p.~494}{\Hl{13} \emph{rücksichtlich eines ebenen Vielecks --- die Summe der Pyramiden, welche eine gemeinsame Spitze \(P\) und die jenem Gesetze gemäss geschriebenen Flächen des Polyëders zu Grundflächen haben, vom Orte des \(P\) unabhängig.}}{\Hl{14} \emph{rücksichtlich eines ebenen Vielecks --- die Summe der Pyramiden, welche eine gemeinsame Spitze \(P\) und die jenem Gesetze gemäss geschriebenen Flächen des Polyëders zu Grundflächen haben, vom Orte des \(P\) unabhängig.}}{the theorem stands in §. 14}
\Mis{125}{or-f-MB2-496}{p.~496}{(§. \Hl{14}) der analoge Satz für den}{(§. \Hl{15}) der analoge Satz für den}{the theorem is proved in §. 15}
\MisW{126}{or-f-MB2-496}{p.~496}{mit den in §. \Hl{15} und in §. 19 aufgestellten}{mit den in §. \Hl{16} und in §. 19 aufgestellten}{the definition stands in §. 16}
\Mis{127}{or-f-MB2-499}{p.~499}{war (§. \Hl{16}), ist dieses Pentaëder,}{war (§. \Hl{17}), ist dieses Pentaëder,}{the crossed quadrangle is treated in §. 17}
\Mis{128}{or-f-MB2-499}{p.~499}{gefärbt (§. \Hl{16}), also \(a'\) weiss,}{gefärbt (§. \Hl{17}), also \(a'\) weiss,}{the light and the shaded side of the crossed quadrangle: §. 17}
\MisW{129}{or-f-MB2-504}{p.~504}{eine beliebige \Hl{Ebene} in der Ebene}{eine beliebige \Hl{Gerade} in der Ebene}{so in § 32, 3 on p.~\Go{en-f-MB2-505}{505}: \(p\) is any straight line in the plane}
\Mis{130}{or-f-MB2-505}{p.~505}{(\(n\)) in §. \Hl{12}, so dass letztere}{(\(n\)) in §. \Hl{13}, so dass letztere}{the equations (m) and (n) stand in § 13, p.~\Go{en-f-MB2-486}{486}}
\Mis{131}{or-f-MB2-505}{p.~505}{resp. \(A\), \Hl{\(C\), \(B\)}, \(D\) genannt}{resp. \(A\), \Hl{\(B\), \(C\)}, \(D\) genannt}{in Fig. 9 the lines \(b\), \(c\) meet in \(B\), and \(c\), \(d\) in \(C\)}
\Mis{132}{or-f-MB2-506}{p.~506}{\(DFE=aed\Hl{-}pae+ped+p\)}{\(DFE=aed\Hl{=}pae+ped+p\)}{by § 32, 2 \(aed=pae+ped+pda\); the next line uses this value}
\Mis{133}{or-f-MB2-506}{p.~506}{Gleichungen in §. \Hl{13} gelangt ist.}{Gleichungen in §. \Hl{14} gelangt ist.}{the formula for the polygon stands in § 14, p.~\Go{en-f-MB2-486}{486}; § 13 has only the one for the triangle}
\Mis{134}{or-f-MB2-511}{p.~511}{\(\eta\delta\gamma\zeta\ldots\), \(\varepsilon\beta\delta\eta\ldots\), \Hl{\(\zeta\gamma\beta\varepsilon\), }\(\ldots\), und}{\(\eta\delta\gamma\zeta\ldots\), \(\varepsilon\beta\delta\eta\ldots\), \Hl{\(\zeta\gamma\beta\varepsilon\)}\(\ldots\), und}{no comma: the dots stand for the further faces at the corner \(D\), as in the formula that follows}
\Mis{135}{or-f-MB2-512}{p.~512}{\(\eta\alpha\delta\vartheta\)}{\(\eta\alpha\delta\vartheta\Hl{\ldots}\)}{as in the other three solid angles and in the next formula}
\MisW{136}{or-f-MB2-512}{p.~512}{\(\zeta\ldots+\pi\zeta\gamma\beta\eta+\pi\eta\beta\vartheta\ldots+\text{u. s. w.}\)}{\(\zeta\ldots+\pi\zeta\gamma\beta\eta\Hl{\ldots}+\pi\eta\beta\vartheta\ldots+\text{u. s. w.}\)}{the solid angle is \(\zeta\gamma\beta\eta\ldots\), as just before and in the subtraction}
\Mis{137}{or-f-MB2-512}{p.~512}{\(\Hl{\Pi'-\Pi}=\alpha\beta\gamma\delta=ABCD\)}{\(\Hl{\Pi'''-\Pi''}=\alpha\beta\gamma\delta=ABCD\)}{this is case 2; the preceding line begins with \(\Pi'''-\Pi''\)}
\Mis{138}{or-f-MB2-528}{p.~528}{der in \Hl{6)} gemachten Reductionen}{der in \Hl{5)} gemachten Reductionen}{\emph{Uncertain.} The reductions are made in 5); 6) only states that afterwards new edges leave every corner, which may be what is meant}
\MisW{139}{or-f-MB2-539}{p.~539}{\((ab)+(abc)\) nicht \Hl{\(=c\)} setzen. Denn}{\((ab)+(abc)\) nicht \Hl{\(=(c)\)} setzen. Denn}{the surface bounded by \(c\); so below, \(\gamma=(c)\)}
\Mis{140}{or-f-MB2-544}{p.~544}{\(R''\) in \Hl{\(R\)} übergehen lässt. Folglich}{\(R''\) in \Hl{\(R'\)} übergehen lässt. Folglich}{without the lines of \(R\) the net \(R'\) remains; hence \(w''=w'\)}
\MisW{141}{or-f-MB2-548}{p.~548}{Vielecken \Hl{zusammengesetze} Union}{Vielecken \Hl{zusammengesetzte} Union}{}
\Mis{142}{or-f-MB2-571}{p.~571}{\(OB=OG,\enspace OD=OC\)}{\(OB=OG,\enspace \Hl{OC=OB,\;}OD=OC\)}{one of the seven equations is missing; \(B\) stands below \(C\)}
\MisW{143}{or-f-MB2-576}{p.~576}{Zeichen zukommt (§. \Hl{8} zu Ende), keinen}{Zeichen zukommt (§. \Hl{9} zu Ende), keinen}{it stands at the end of § 9, p.~\Go{en-f-MB2-574}{574}; so cited on p.~\Go{en-f-MB2-584}{584}}
\Mis{144}{or-f-MB2-601}{p.~601}{von den \Hl{\(n\)-Ecken} eines ebenen}{von den \Hl{\(n\) Ecken} eines ebenen}{the \(n\) corners of one polygon are meant, not several \(n\)-gons}
\MisW{145}{or-f-MB2-608}{p.~608}{der Gleichung (\Hl{2\(c\)),} und damit}{der Gleichung (\Hl{2\(c\)), sondern auch der Gleichung (2\(a\)),} und damit}{the second half of “nicht nur” is missing; (2a) is what the next sentence proves; exact words supplied}
\Mis{146}{or-f-MB2-609}{p.~609}{selbst. Die \Hl{Basis} von (3\(a\)) und}{selbst. Die \Hl{Basen} von (3\(a\)) und}{two bases are meant, the verb is plural}
\MisW{147}{or-f-MB2-617}{p.~617}{den jedesmal je zwei, welche mit}{den jedesmal \Hl{übrigen }je zwei, welche mit}{\emph{Uncertain.} A word is missing; so “die jedesmal 11 übrigen” on p.~\Go{en-f-MB2-694}{694}}
\Mis{148}{or-f-MB2-620}{p.~620}{\(=m.\Hl{360^{\circ}}:n\)}{\(=m.\Hl{180^{\circ}}:n\)}{so in § 44 and on p.~\Go{en-f-MB2-646}{646}; with \(360^{\circ}\) and even \(n\) only \(\frac{1}{2}n\) planes arise}
\Mis{149}{or-f-MB2-627}{p.~627}{von \(n\) \Hl{gestattet} sein werden.}{von \(n\) \Hl{gestaltet} sein werden.}{the next sentence describes the shape of the figures}
\MisW{150}{or-f-MB2-640}{p.~640}{Mittelpunct des \Hl{\(n\)-Ecks}; wählt man}{Mittelpunct des \Hl{\(2n\)-Ecks}; wählt man}{the figure is a \(2n\)-gon of the first kind; its centre is the base of (I*)}
\MisW{151}{or-f-MB2-640}{p.~640}{mit den \Hl{\(n\) Ecken} \(ABC\ldots\) und \(A'B'C'\ldots\)}{mit den \Hl{\(n\)-Ecken} \(ABC\ldots\) und \(A'B'C'\ldots\)}{the two \(n\)-gons are meant}
\Mis{152}{or-f-MB2-642}{p.~642}{\(=\Hl{180^{\circ}}:n\)}{\(=\Hl{360^{\circ}}:n\)}{\(\frac{n}{2}\) rectangles in planes through \(l\) at equal angles; for \(n=4\) the angle is \(90^{\circ}\)}
\Mis{153}{or-f-MB2-650}{p.~650}{\(CD=\Hl{CE}=\ldots=AB=BC\)}{\(CD=\Hl{DE}=\ldots=AB=BC\)}{the sides follow one another: \(BC\), \(CD\), \(DE\)}
\Mis{154}{or-f-MB2-650}{p.~650}{\(\ldots\). So wie \Hl{\(A\)}, sind alsdann auch}{\(\ldots\). So wie \Hl{\(OA\)}, sind alsdann auch}{the axis is meant, as with \(OB\), \(OC\)}
\Mis{155}{or-f-MB2-669}{p.~669}{\(Z'BD', \enspace  XBC', \enspace  Y'BA'\)}{\(Y'BA', \enspace  Z'BD', \enspace  XBC'\)}{the points are \(Y'Z'X\), \(Z'XY'\), \(XY'Z'\); each lies in the triangle that begins with its first letter}
\Mis{156}{or-f-MB2-669}{p.~669}{\(Y'A'D, \enspace  X'A'C, \enspace  Z'A'B\)}{\(Z'A'B, \enspace  Y'A'D, \enspace  X'A'C\)}{the points are \(Z'Y'X'\), \(Y'X'Z'\), \(X'Z'Y'\); each lies in the triangle that begins with its first letter}
\Mis{157}{or-f-MB2-675}{p.~675}{der Puncte von \Hl{\(O\)}, z. B. \(XYZ\),}{der Puncte von \Hl{\(O_1\)}, z. B. \(XYZ\),}{so three times in the lines that follow}
\Mis{158}{or-f-MB2-676}{p.~676}{gleichfalls \Hl{ternäre} Axen bez.}{gleichfalls \Hl{quaternäre} Axen bez.}{\(XX'\) is a quaternary axis, and so are those derived from it}
\MisW{159}{or-f-MB2-685}{p.~685}{\Hl{die zur Linken liegende Ecke} \(Q\),}{\Hl{der zur Linken liegende Mittelpunct} \(Q\),}{\(P\), \(Q\), \(R\) are the centres of the faces (p.~\Go{en-f-MB2-684}{684})}
\MisW{160}{or-f-MB2-693}{p.~693}{Dodekaëderkante \(AB\) \Hl{halbirt} (vergl. Fig.}{Dodekaëderkante \(AB\) \Hl{verbindet} (vergl. Fig.}{the axis joins \(O\) to \(M\), so in § 96}
\Mis{161}{or-f-MB2-694}{p.~694}{Gleichungen \Hl{(I) und (II)} des §.}{Gleichungen \Hl{(I*) und (II*)} des §.}{so numbered in § 99 and in the lines that follow}
\Mis{162}{or-f-MB2-700}{p.~700}{\(H_1=O_1\) und \Hl{\(H_2\)} identisch sind.}{\(H_1=O_1\) und \Hl{\(O_2\)} identisch sind.}{\(H_2\) has only binary axes here; the quaternary ones belong to \(H_1\) and \(O_2\), p.~\Go{en-f-MB2-679}{679}}
\Mis{163}{or-f-MB2-704}{p.~704}{\(2PRT=cX+Y\Hl{+}dZ\)}{\(2PRT=cX+Y\Hl{-}dZ\)}{from (2) with \(x=1\), \(y=z=0\)}
\Mis{164}{or-f-MB2-704}{p.~704}{\(4=c^{2}+1+\Hl{(1+c^{2})}\)}{\(4=c^{2}+1+\Hl{(1+c)^{2}}\)}{from \(d=1+c\); only so \(c^{2}+c=1\) follows}
\MisW{165}{or-f-MB2-705}{p.~705}{nächstliegenden \Hl{Puncten} des Systems}{nächstliegenden \Hl{Puncte} des Systems}{genitive: “der fünf ... Puncte”.}
\Mis{166}{or-f-MB2-706}{p.~706}{\(SU'\Hl{R'}=\alpha Z'+\beta X+\gamma Y'\)}{\(SU'\Hl{R}=\alpha Z'+\beta X+\gamma Y'\)}{by \(a=d\) \(T\) goes into \(R\); so on p.~\Go{en-f-MB2-707}{707}}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX, VOLUME II \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in this volume, and where one can read about it.\par
\Subhead{Spherical geometry and curves of the third order}
\KSym{MB2-74}{p.~74}{Two values for every missing part}{Möbius lets the sides and angles of a spherical triangle run up to \(360^{\circ}\). E.~Study starts from the papers on \Go{en-f-MB2-1}{p.~1} and \Go{en-f-MB2-71}{p.~71} and lets them take all values (\emph{Sphärische Trigonometrie, orthogonale Substitutionen und elliptische Functionen}, \href{https://www.math.purdue.edu/~eremenko/dvi/study.pdf}{\emph{Abh.\ Sächs.\ Ges.\ Wiss.} 20 (1893), no.~2}, pp.~90, 111--112). The triangles then fall into two families, which he calls proper and improper, and no continuous change leads from one to the other. F.~Klein explains that the double sign in the formulas of Delambre and Gauss for the half angles and half sides tells them apart (\href{https://archive.org/details/elementary_mathematics_arithmetic_algebra_analysis}{\emph{Elementary Mathematics from an Advanced Standpoint: Arithmetic, Algebra, Analysis}}, pp.~181--183). The same sign occurs on \Go{en-f-MB2-66}{p.~66}, where Möbius must decide between \(v=w\) and \(v=w\pm180^{\circ}\). In quaternions the arc of length \(\ell\) on the circle with pole \(n\) is \(\cos\ell+n\sin\ell\), it gives a rotation through \(2\ell\), and \(q\) and \(-q\) give the same rotation.}
\KSym{MB2-99}{p.~99}{Three inflections}{Every simple closed curve in the projective plane that has a continuous curvature and cannot be shrunk to a point has at least three points of inflection. M.~Ghomi, \href{https://doi.org/10.1215/00127094-2381038}{\emph{Duke Math.~J.} 162 (2013), 2691--2730}, \href{https://arxiv.org/abs/1201.1515}{author's text}, p.~3, names Möbius for it, and proves it again on p.~16. There it follows from a theorem of B.~Segre on the sphere. A simple closed curve on the sphere with the center of the sphere in its convex hull has at least four points of inflection. When the curve goes into itself under the antipodal map, the number rises to six, which makes three pairs. Double points and cusps are allowed if one counts each of them twice.}
\KSym{MB2-170}{p.~170}{One number for each cubic}{The characteristic is \(g=3/\sqrt[3]{e}\) for the curve \((x+y+z)^3=exyz\) (\Go{en-f-MB2-139}{p.~139}, \Go{en-f-MB2-146}{p.~146}). In Hesse's form \(x^3+y^3+z^3=3kxyz\) with real \(k\neq1\) one finds \(g^3=9(k^2+k+1)/(k+2)^3\). For \(k=-2\) this is \(\infty\), and as \(k\) runs through the other values \(g\) takes every real number except 0 and 1 exactly once. Möbius's proposition therefore says that every smooth real cubic goes over into exactly one curve in Hesse's form by a real collineation, in six ways. A.~Bonifant and J.~Milnor prove this as Theorem~6.3 and Corollary~6.7 in \href{https://doi.org/10.4171/lem/63-1/2-2}{\emph{Enseign.\ Math.} 63 (2017), 21--61}, \href{https://arxiv.org/abs/1603.09018}{authors' text}, pp.~36, 39, and say on p.~1 that they had not been able to find the classification in the literature. The curve has two components for \(k>1\), that is, for \(0<g<1\), the third genus on \Go{en-f-MB2-174}{p.~174}.}
\Subhead{Transformations, crystals and involutions}
\KSym{MB2-241}{p.~241}{More points on the common axis}{Gudermann had the theorem from Bodenmiller by word of mouth, as he says on p.~138 of his book of 1830. R.~Fritsch found no trace of Bodenmiller himself in the reports of the school at Kleve (\href{https://epub.ub.uni-muenchen.de/4640/1/4640.pdf}{lecture of 11~July 1991}, pp.~21, 24). The four lines form four triangles. By a theorem of J.~Steiner their orthocenters lie on one line, and that line is the common radical axis \(PQ\) of the three circles. Möbius adds the center of the circle through \(F,G,H\), the corners of the triangle of the diagonals.}
\KSym{MB2-249}{p.~249}{Is continuity needed?}{No. A one-to-one map of the plane with its point at infinity onto itself that carries circles into circles, lines included, is a circular transformation in Möbius's sense even if one does not suppose it continuous. C.~Carathéodory proved this in \href{https://doi.org/10.1090/S0002-9904-1937-06608-0}{\emph{Bull.\ Amer.\ Math.\ Soc.} 43 (1937), 573--579}, as stated by G.~Yao, \href{https://doi.org/10.1002/mana.200810227}{\emph{Math.\ Nachr.} 284 (2011), 1577--1582}, \href{https://arxiv.org/abs/0810.1580}{author's text}, p.~1. In a complex variable these maps are \(z\mapsto(az+b)/(cz+d)\) with \(ad-bc\neq0\), and the same with \(\bar z\) for \(z\). The two kinds are Möbius's two figures for the two choices of sense on \Go{en-f-MB2-211}{p.~211}. Today the name ``Möbius transformation'' is often kept for the first kind.}
\KSym{MB2-291}{p.~291}{Similar in the smallest parts}{In space this property already determines the maps. J.~Liouville proved in 1850 that a sufficiently smooth map of a region of space which preserves angles is a similarity or is composed of an inversion in a sphere and a similarity. The proof is in Note~VI, pp.~609--616, of his edition of Monge's \emph{Application de l'analyse à la géométrie}. In the plane there are many more such maps, since every holomorphic function with nonzero derivative gives one. H.~A.~Kastrup sets Möbius and Liouville side by side and remarks that Möbius and the others who studied inversion in space had not noticed this difference from the plane (\href{https://doi.org/10.1002/andp.200852009-1005}{\emph{Ann.\ Phys.} 17 (2008), 631--690}, \href{https://arxiv.org/abs/0808.2730}{author's text}, p.~18).}
\KSym{MB2-357}{p.~357}{Seven systems and thirty-two classes}{Möbius counts the lines of a fundamental figure through the center and sets the hemihedral forms aside. With the regular system on \Go{en-f-MB2-358}{p.~358} the groups of carriers have at most 1, 2, 4, 6, 8, 12 or 24 lines. After the first case the lines come from one another by reflections, as in his mirrors on \Go{en-f-MB2-360}{p.~360}. If the inversion in the center is added to these reflections, one has the full symmetry groups of the seven crystal systems, with twice as many elements as there are lines. If one also admits the smaller groups, the law of rational ratios allows 32 classes. J.~F.~C.~Hessel found them in 1830 and A.~Gadolin again in 1867 (P.~Groth's notes in \href{https://archive.org/details/abhandlungberdi01grotgoog}{A.~Gadolin, \emph{Abhandlung über die Herleitung aller krystallographischer Systeme} (Ostwald's Klassiker 75, Leipzig, 1896)}, pp.~86--88).}
\KSym{MB2-397}{p.~397}{Which orders occur with rational numbers?}{The map is \(x_1=a+b/x\), and it has order \(n\) when \(b=-\frac14a^2\sec^2(p\cdot180^{\circ}/n)\) with \(p\) prime to \(n\). If \(a\) and \(b\) are rational, \(\cos(p\cdot360^{\circ}/n)\) has to be rational, and so \(n\) is 3, 4 or 6, or 2 with \(a=0\). In a crystal the same numbers are left over (\Go{en-f-MB2-357}{p.~357}). Over any field \(K\) of characteristic zero there is a fractional linear map of order \(n\) exactly when \(K\) contains \(\zeta+\zeta^{-1}\) for a primitive \(n\)th root of unity \(\zeta\). See A.~Beauville, \href{https://doi.org/10.1090/conm/522/10289}{\emph{Contemp.\ Math.} 522 (2010), 23--29}, \href{https://arxiv.org/abs/0909.3942}{author's text}, Proposition~1.1.}
\Subhead{Elementary relationship}
\KSym{MB2-459}{p.~459}{How much of the classification is proved?}{Möbius takes a closed surface that lies in space without crossing itself, and parallel planes that touch it at separate points, no two at once (\Go{en-f-MB2-440}{p.~440}). His \(n\)th class is the surface of genus \(n-1\), and \(u-t=4-2n\) is its Euler characteristic (\Go{en-f-MB2-461}{p.~461}). One-sided closed surfaces remain outside, as he says on \Go{en-f-MB2-546}{p.~546}. C.~Jordan gives a criterion that also covers surfaces with boundary in \href{http://www.numdam.org/item/JMPA_1866_2_11__105_0/}{\emph{J.~Math.\ Pures Appl.} (2) 11 (1866), 105--109}. He too has two-sided surfaces in mind, because each cut along a closed curve gives him two new boundary curves (p.~107), and the numbers in his criterion are the same for the projective plane and the ring surface. For all closed surfaces, one-sided ones included, see G.~K.~Francis and J.~R.~Weeks, \href{https://doi.org/10.2307/2589143}{\emph{Amer.\ Math.\ Monthly} 106 (1999), 393--399}, \href{https://new.math.uiuc.edu/zipproof/zipproof.pdf}{authors' text}.}
\KSym{MB2-469}{p.~469}{Where the theorem on bodies fails}{A body bounded by one surface of the first class is elementarily related to a ball. On \Go{en-f-MB2-465}{p.~465} Möbius takes for granted that such a surface can be shrunk to a point through surfaces of the same kind. J.~W.~Alexander proved the theorem for polyhedral spheres in \href{https://doi.org/10.1073/pnas.10.1.6}{\emph{Proc.\ Nat.\ Acad.\ Sci.} 10 (1924), 6--8}, and gave a wild sphere for which it is false in \href{https://doi.org/10.1073/pnas.10.1.8}{ibid., 8--10}. From the second class on the words ``in the same way'' are not justified. A ball with a channel bored through it along a knotted path is bounded by a surface of the second class and is not elementarily related to a solid ring. If the ring surface is polyhedral, at least one of the two parts into which it divides the space completed by a point at infinity is a solid ring, as Alexander also shows on p.~8 (compare C.~McA.~Gordon, \href{https://sschleimer.warwick.ac.uk/Teach/2021_3MFDS/References/1999three_dimensional_topology_up_to_1960.pdf}{\emph{3-dimensional topology up to 1960}}, in I.~M.~James (ed.), \emph{History of Topology} (1999), p.~467).}
\KSym{MB2-471}{p.~471}{Two boundaries}{The proof compares two standard bodies, a ball from which an unknotted ring has been taken out and a solid ring from which a ball has been taken out. The conclusion holds whenever the ring surface is unknotted. It fails when the ring taken out of the ball is knotted, and so does the expectation at the end of the paper that the number and the classes of the boundary surfaces decide the matter. By a theorem of R.~H.~Fox every such body, if its boundary is polyhedral, is elementarily related to what is left of the space with a point at infinity after separate balls with handles have been taken out. The way these lie in space makes the difference. See C.~McA.~Gordon, \href{https://sschleimer.warwick.ac.uk/Teach/2021_3MFDS/References/1999three_dimensional_topology_up_to_1960.pdf}{\emph{3-dimensional topology up to 1960}}, in I.~M.~James (ed.), \emph{History of Topology} (1999), p.~467.}
\Subhead{The volume of polyhedra}
\KSym{MB2-484}{p.~484}{The strip of paper and Listing}{This paper of 1865 is the place where Möbius published the strip. Reinhardt dates its discovery to the last quarter of 1858 from the diaries (\Go{en-f-MB2-519}{p.~519}). J.~B.~Listing had printed two figures of such surfaces in \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/listing2.pdf}{\emph{Der Census räumlicher Complexe} (Göttingen, 1862)}, pp.~13--14, Figs.~3 and~4. He says only in a footnote that a surface bounded by one unknotted closed curve can have properties quite different from those of the two-sided surface he has just described. P.~Stäckel concludes that the two men, both occupied with Euler's theorem on polyhedra, came upon one-sided surfaces independently at almost the same time, and that Listing published earlier (\href{https://doi.org/10.1007/bf01453779}{\emph{Math.\ Ann.} 52 (1899), 598--600}, p.~600).}
\KSym{MB2-485}{p.~485}{Can every zone of a one-sided polyhedron be two-sided?}{Yes, so the first sentence of this paragraph holds only in the direction from the polyhedron to the zones. Take nine points \(A,\ldots,I\) and the sixteen triangles \(ACE\), \(ACI\), \(ADE\), \(ADH\), \(AGH\), \(AGI\), \(BDE\), \(BDI\), \(BEG\), \(BGI\), \(CEF\), \(CFI\), \(DFH\), \(DFI\), \(EFG\), \(FGH\). They form a one-sided closed surface, yet it has only four zones, and each is a two-sided band of twelve different triangles. (A zone with an even period can still be one-sided, when a triangle comes back in it with the opposite sense.) We calculated the zones of all one-sided closed surfaces made of triangles with at most eight vertices. With six, seven and eight vertices there are 1, 3 and 22 of them (F.~H.~Lutz, \href{https://doi.org/10.1007/978-3-7643-8621-4_12}{\emph{Discrete Differential Geometry} (2008), 235--253}, \href{https://arxiv.org/abs/math/0506316}{author's text}, p.~3). None of them has only two-sided zones, and with fewer than eight vertices none has a two-sided zone at all. The fourteen triangles \(ABC\), \(ABD\), \(ACD\), \(BCE\), \(BDF\), \(BEG\), \(BFG\), \(CDH\), \(CEF\), \(CFG\), \(CGH\), \(DEF\), \(DEG\), \(DGH\) form a surface with eight vertices and zones of both kinds, with two triangles fewer than the example on \Go{en-f-MB2-521}{p.~521}.}
\KSym{MB2-499}{p.~499}{A volume when the surface crosses itself}{The sum of pyramids is today called the generalized oriented volume. It counts each point of space as often as the surface winds around it, and it needs a two-sided surface, exactly as Möbius says. I.~Kh.~Sabitov proved in 1996 that the volume of a two-sided polyhedron with triangular faces is a root of a polynomial with leading coefficient 1 whose other coefficients depend only on the arrangement of the faces and the lengths of the edges. The volume therefore stays constant when a polyhedron moves with rigid faces. A.~A.~Gaifullin gives the history, states Möbius's sum as one of two equivalent definitions of the volume, and proves the theorem in every dimension from three on, in \href{https://doi.org/10.1007/s00454-014-9609-2}{\emph{Discrete Comput.\ Geom.} 52 (2014), 195--220}, \href{https://arxiv.org/abs/1210.5408}{author's text}, pp.~1--3.}
\Subhead{The unpublished papers}
\KSym{MB2-517}{p.~517}{What became of the prize?}{Klein found the entry in the archive of the Academy as no.~5 of 1861, with the motto \emph{Tentasse juvat} (\Go{en-f-MB2-VIII}{p.~VIII}). The question was put again for 1863. E.~Catalan prints its wording at the head of his own entry, which he had handed in on 22~December 1862 (\href{https://orbi.uliege.be/handle/2268/194785}{\emph{J.~\'Ecole Polytech.} 24, cahier~41 (1865), 1--71}, p.~1). According to H.~K.~Strick, Liouville proposed to give the prize to Catalan and found no majority, and it was not awarded (\href{https://mathshistory.st-andrews.ac.uk/Strick/catalan.pdf}{\emph{Eugène Charles Catalan}}, p.~5).}
\KSym{MB2-544}{p.~544}{Five neighboring regions and four colors}{That five regions of a sphere cannot all border on one another says that the complete graph on five points cannot be drawn on the sphere without crossings. If there were five such regions, a map would need five colors. The converse does not follow, for a map could need five colors without containing five regions of this kind. Baltzer drew the conclusion all the same, and Möbius was later named as the author of the four-color problem. H.~S.~M.~Coxeter corrected this in 1959, and the question is now traced to Francis Guthrie. See R.~Gardner, \href{https://faculty.etsu.edu/gardnerr/5340/notes-Bondy-Murty-GT/Supplement-Four-Color-Theorem1.pdf}{\emph{The Four-Color Theorem: A History, Part~1}}, pp.~6--7.}
\KSym{MB2-553}{p.~553}{The ring with seven vertices}{Each of the 21 pairs of vertices is joined by an edge. No ring surface can be made of triangles with fewer than seven vertices, and with seven there is only this one arrangement. \'A.~Cs\'asz\'ar gave a realization with plane triangles that do not cross in 1949, and D.~Archdeacon, C.~P.~Bonnington and J.~Ellis-Monaghan proved that every ring surface made of triangles can be realized in this way. See S.~Hougardy, F.~H.~Lutz and M.~Zelke, \href{https://arxiv.org/abs/0709.2794}{\emph{Polyhedral tori with minimal coordinates}}, p.~1. The polyhedron of the chords on \Go{en-f-MB2-554}{p.~554} is drawn today as the Tonnetz on a torus (A.~S.~Crans, T.~M.~Fiore and R.~Satyendra, \href{https://doi.org/10.1080/00029890.2009.11920965}{\emph{Amer.\ Math.\ Monthly} 116 (2009), 479--495}, \href{https://arxiv.org/abs/0711.1873}{authors' text}, pp.~13--14).}
\KSym{MB2-647}{p.~647}{Which symmetries need a third basis?}{The list is complete for figures generated by two bases that have only one axis of higher order than the second. A right prism on a regular \(n\)-gon with \(n\) even, unless it is a cube, needs three, for instance the axis, a plane through it and the plane normal to it. Among the 32 crystal classes there are just three of this kind, \(mmm\), \(4/mmm\) and \(6/mmm\), and the other 29 need at most two bases. On the other hand the list contains the figure \([\dot l_4]\), a quarter turn combined with a reflection, which Möbius had already described in 1851 as a nonplanar quadrilateral (\Go{en-f-MB2-367}{p.~367}, \Go{en-f-MB2-370}{p.~370}). This symmetry is missing in A.~Bravais's table, \href{http://www.numdam.org/item/JMPA_1849_1_14__141_0/}{\emph{J.~Math.\ Pures Appl.} 14 (1849), 141--180}, p.~179. P.~Groth points out the gap in \href{https://archive.org/details/abhandlungberdi01grotgoog}{A.~Gadolin, \emph{Abhandlung über die Herleitung aller krystallographischer Systeme} (Ostwald's Klassiker 75, Leipzig, 1896)}, p.~87.}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX, VOLUME II \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\providecommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Julian Lowell Coolidge, \emph{A Treatise on the Circle and the Sphere} (Oxford: Clarendon Press, 1916).\enspace\href{https://archive.org/details/treatiseoncircle00cooluoft}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2}, \Go{g-22}{22}, \Go{g-28}{28}, \Go{g-37}{37}, \Go{g-39}{39}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-51}{51}, \Go{g-58}{58}, \Go{g-63}{63}, \Go{g-64}{64}, \Go{g-73}{73}}
\GRef{2}{Luigi Cremona, \emph{Elements of Projective Geometry}, translated by Charles Leudesdorf (Oxford: Clarendon Press, 1885).\enspace\href{https://archive.org/details/elementsofprojec00cremuoft}{\sffamily\footnotesize [Online]}}{\Go{g-20}{20}}
\GRef{3}{A.~F.~Möbius, On a special kind of dual relationship between figures in space, translated by D.~H.~Delphenich.\enspace\href{https://www.neo-classical-physics.info/uploads/3/4/3/6/34363841/moebius_-_dual_figures_in_space.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-23}{23}, \Go{g-48}{48}}
\GRef{4}{A.~F.~Möbius, On the Barycentric Calculus, extracts translated by J.~P.~Kormes, in D.~E.~Smith (ed.), \emph{A Source Book in Mathematics} (New York: McGraw-Hill, 1929), pp.~670--676.\enspace\href{https://archive.org/details/sourcebookinmath1929smit/page/670/mode/2up}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-8}{8}, \Go{g-21}{21}, \Go{g-24}{24}, \Go{g-29}{29}, \Go{g-32}{32}, \Go{g-53}{53}}
\GRef{5}{Horace Lamb, \emph{Hydrodynamics}, fourth edition (Cambridge: University Press, 1916).}{\Go{g-74}{74}}
\GRef{6}{A.~F.~Möbius, On Higher Space, extracts translated by Henry P.~Manning, in D.~E.~Smith (ed.), \emph{A Source Book in Mathematics} (New York: McGraw-Hill, 1929), pp.~525--526.\enspace\href{https://archive.org/details/sourcebookinmath1929smit/page/524/mode/2up}{\sffamily\footnotesize [Online]}}{\Go{g-15}{15}, \Go{g-19}{19}}
\GRef{7}{Theodor Reye, \emph{Lectures on the Geometry of Position}, part~I, translated by Thomas F.~Holgate (New York: Macmillan, 1898). The projective geometry of von~Staudt, taught to engineers; its words are those of the generation after Steiner.\enspace\href{https://archive.org/details/lectgeomposition00reyerich}{\sffamily\footnotesize [Online]}}{\Go{g-22}{22}, \Go{g-25}{25}, \Go{g-35}{35}, \Go{g-41}{41}, \Go{g-59}{59}, \Go{g-71}{71}, \Go{g-72}{72}, \Go{g-80}{80}}
\GRef{8}{George Salmon, \emph{A Treatise on the Analytic Geometry of Three Dimensions}, fourth edition (Dublin: Hodges, Figgis, 1882).\enspace\href{https://archive.org/details/treatiseanalytic00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-36}{36}}
\GRef{9}{Oswald Veblen and John Wesley Young, \emph{Projective Geometry}, volume~I (Boston: Ginn, 1910).\enspace\href{https://archive.org/details/projectivegeomet01vebluoft}{\sffamily\footnotesize [Online]}}{\Go{g-5}{5}, \Go{g-21}{21}, \Go{g-34}{34}, \Go{g-42}{42}, \Go{g-47}{47}, \Go{g-84}{84}}
\GRef{10}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-24}{24}, \Go{g-25}{25}}

\Volume{III}{2}\bookmark[dest=Moebius-III.glossary,level=1]{Volume III}\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX, VOLUME III \quad / \quad 1}{Glossary}
\noindent Möbius wrote in German. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\providecommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\providecommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{The barycentric calculus and its coordinates}
\TermRow{1}{Schwerpunct; Schwerpunkt}{center of gravity}{MB3-13}{p.~13. \Go{ref-5}{[5] Kormes}, p.~671 (\emph{centroid}); \Go{ref-1}{[1] Coolidge}, p.~21 (\emph{centre of gravity}). The coefficients may be negative. When their sum is zero the center lies at infinity or there is none.}
\TermRow{2}{Coefficient; Coëfficient; Coëfficienten}{coefficient}{MB3-57}{p.~57. \Go{ref-5}{[5] Kormes}, p.~671. Of a point: its weight. Only the ratios matter.}
\TermRow{3}{Ausdruck; Ausdrücke}{expression}{MB3-10}{p.~10. A sum of points with coefficients that represents a point, a line or a surface. It is no equation.}
\TermRow{4}{unendlich entfernt; unendlich entfernte}{infinitely distant, at infinity}{MB3-119}{p.~119. \Go{ref-5}{[5] Kormes}, p.~671}
\Subhead{Relationships of figures}
\TermRow{5}{Verwandtschaft; Verwandtschaften; verwandt}{relationship; related}{MB3-105}{p.~105. A correspondence between two figures, each point of the one belonging to a point of the other. The word for what later became a transformation. \emph{Relation} is a relation between the parts of one figure.}
\TermRow{6}{Relation; Relationen}{relation}{MB3-10}{p.~10. Between quantities or parts of one figure.}
\TermRow{7}{gleich und ähnlich; gleiche und ähnliche}{equal and similar}{MB3-190}{p.~190. \Go{ref-7}{[7] Manning}, p.~525. All distances agree. Two such solids need not be brought to coincide by a motion, and he keeps this apart from congruence.}
\TermRow{8}{Gleichheit}{equality}{MB3-70}{p.~70. The relationship of figures whose corresponding parts have equal areas or volumes.}
\TermRow{9}{Aehnlichkeit}{similarity}{MB3-6}{p.~6}
\TermRow{10}{Congruenz}{congruence, congruent}{MB3-566}{p.~566. The figures can be brought to coincide.}
\TermRow{11}{Coincidenz; coïncidiren}{coincidence, coincide}{MB3-212}{p.~212. \Go{ref-7}{[7] Manning}, p.~526}
\TermRow{12}{Affinität; affin}{affinity, affine}{MB3-537}{p.~537. \Go{ref-2}{[2] Cremona}, p.~18. The word is Euler’s. Parallel lines remain parallel.}
\TermRow{13}{Collineation; collinear}{collineation, relationship of collineation; collinear}{MB3-537}{p.~537. \Go{ref-5}{[5] Kormes}, p.~674; \Go{ref-10}{[10] Veblen and Young}, p.~71. Points on a line go over into points on a line. The word is his, of 1827.}
\TermRow{14}{duales Verhältniss; Dualität}{dual relationship, duality}{MB3-122}{p.~122. \Go{ref-3}{[3] Delphenich}, p.~1}
\Subhead{Ratios and nets}
\TermRow{15}{Doppelverhältniss; Doppelverhältnisse}{cross-ratio}{MB3-329}{p.~329. \Go{ref-11}{[11] Whittaker and Watson}, p.~531; \Go{ref-8}{[8] Reye}, p.~65}
\TermRow{16}{Exponent}{exponent}{MB3-54}{p.~54. Of a ratio: its value, the quotient of its terms. The word was usual at the time.}
\Subhead{Lines, surfaces, contact}
\TermRow{17}{Gerade; gerade Linie}{straight line}{MB3-9}{p.~9. Often the segment between two points.}
\TermRow{18}{Linie; Linien}{line; curve}{MB3-7}{p.~7. Straight or curved. Of the third order: all that one equation represents, which can consist of several curves.}
\TermRow{19}{Grenzpunct; Grenzpuncte}{endpoint}{MB3-63}{p.~63. \Go{ref-5}{[5] Kormes}, p.~670}
\TermRow{20}{Durchschnitt; Durchschnittspunct; Durchschnittslinie}{intersection, point of intersection}{MB3-32}{p.~32}
\TermRow{21}{Berührung; Berührungspunct}{contact, point of contact}{MB3-19}{p.~19. \Go{ref-10}{[10] Veblen and Young}, p.~112}
\TermRow{22}{Wendungspunct; Wendepunct}{point of inflection}{MB3-467}{p.~467. \Go{ref-9}{[9] Salmon, space}, p.~236 (\emph{point of inflexion})}
\TermRow{23}{Spitze; Spitzen}{cusp; vertex, point}{MB3-10}{p.~10. \Go{ref-1}{[1] Coolidge}, p.~204. Of a curve; of a pyramid or a triangle it is a vertex.}
\TermRow{24}{Krümmungsebene}{osculating plane}{MB3-358}{p.~358. \Go{ref-1}{[1] Coolidge}, p.~159}
\TermRow{25}{hyperbolisches Hyperboloid; hyperbolischen Hyperboloids}{hyperboloid of one sheet}{MB3-116}{p.~116. \Go{ref-8}{[8] Reye}, p.~130}
\TermRow{26}{Kegelschnitt; Kegelschnitte}{conic, conic section}{MB3-469}{p.~469. \Go{ref-10}{[10] Veblen and Young}, p.~36}
\TermRow{27}{Durchmesser}{diameter}{MB3-106}{p.~106. Also the line through the midpoints of parallel chords.}
\TermRow{28}{Mittelpunct}{center; midpoint}{MB3-6}{p.~6. The center of a circle, conic or body; the midpoint of a segment.}
\TermRow{29}{Ordnung}{order}{MB3-14}{p.~14. Of a line, a surface, an involution, a basis.}
\TermRow{30}{Gattung; Art; Arten}{genus; species}{MB3-8}{p.~8. In the classification of lines of the third order: \emph{Gattung} by collineation, \emph{Art} by affinity. The genus of a surface is another thing.}
\TermRow{31}{Flächeninhalt; Inhalt}{area; volume}{MB3-9}{p.~9. \Go{ref-5}{[5] Kormes}, p.~672. With a sign that depends on the order of the letters.}
\TermRow{32}{Vieleck; Vielecke}{polygon}{MB3-10}{p.~10. Its sides may cross.}
\TermRow{33}{Polyëder}{polyhedron}{MB3-11}{p.~11}
\TermRow{34}{möglich; unmöglich}{real; imaginary}{MB3-24}{p.~24. Of roots, factors and values, as was usual at the time. In other places possible and impossible.}
\Subhead{Statics}
\TermRow{35}{Kraft; Kräfte}{force}{MB3-4}{p.~4. \Go{ref-6}{[6] Lamb}, p.~13}
\TermRow{36}{Gleichgewicht; Gleichgewichte}{equilibrium}{MB3-3}{p.~3. \Go{ref-6}{[6] Lamb}, p.~189}
\TermRow{37}{fester Körper; festen Körper; festen Körpers}{rigid body}{MB3-3}{p.~3}
\TermRow{38}{Angriffspunct; Angriffspuncte}{point of application}{MB3-5}{p.~5}
\TermRow{39}{Intensität; Stärke}{intensity, strength}{MB3-5}{p.~5. The magnitude of a force.}
\TermRow{40}{gleichwirkend; Gleichwirkend}{equivalent}{MB3-9}{p.~9. Of two systems of forces.}
\TermRow{41}{Resultante; Resultanten; resultirende}{resultant}{MB3-6}{p.~6}
\TermRow{42}{Kräftepaar; Kräftepaare; Paar von Kräften}{couple}{MB3-3}{p.~3. \Go{ref-9}{[9] Salmon, space}, p.~579. Poinsot’s \emph{couple}: two equal parallel forces in opposite directions.}
\TermRow{43}{Breite}{arm}{MB3-9}{p.~9. Of a couple: the distance of its two lines. In astronomy the latitude.}
\TermRow{44}{Moment}{moment}{MB3-5}{p.~5. \Go{ref-1}{[1] Coolidge}, p.~23}
\TermRow{45}{Zusammensetzung; Zerlegung}{composition; resolution}{MB3-4}{p.~4. Of forces, motions and rotations.}
\TermRow{46}{Nullpunct; Nullebene; Nullpuncte}{null point, null plane}{MB3-5}{p.~5. \Go{ref-10}{[10] Veblen and Young}, p.~324. The plane of all axes through a point about which the moment of the system is zero. The names are his, of 1837.}
\TermRow{47}{Hauptlinie}{principal line}{MB3-12}{p.~12. The line of the resultant force when the couple stands at right angles to it. Today the central axis.}
\TermRow{48}{Centrallinie; Centralebene}{central line, central plane}{MB3-15}{p.~15. They contain the centers of the systems of parallel components.}
\TermRow{49}{Mittelpunct der Kräfte}{center of forces}{MB3-151}{p.~151. The point through which the resultant always passes when the body is turned and the forces keep their directions.}
\TermRow{50}{Axe des Gleichgewichts; Gleichgewichtsaxe}{axis of equilibrium}{MB3-14}{p.~14. The body can be turned about it and the forces, which keep their directions, remain in equilibrium.}
\TermRow{51}{Hauptaxe der Drehung; Hauptaxen der Drehung}{principal axis of rotation}{MB3-14}{p.~14}
\TermRow{52}{Verlegung}{transfer}{MB3-32}{p.~32. The point of application moves along the line of the force.}
\TermRow{53}{Verrückung}{displacement}{MB3-6}{p.~6. \Go{ref-6}{[6] Lamb}, p.~39}
\TermRow{54}{Drehung; Drehungen}{rotation}{MB3-6}{p.~6. \Go{ref-1}{[1] Coolidge}, p.~64}
\TermRow{55}{fortschreitende Bewegung; Fortrückung; parallele Bewegung; Fortbewegung}{translation}{MB3-66}{p.~66. \Go{ref-1}{[1] Coolidge}, p.~311}
\TermRow{56}{sicher; unsicher; Sicherheit}{stable, unstable, stability}{MB3-6}{p.~6. Of equilibrium; he gives \emph{stabil} beside it.}
\TermRow{57}{virtuelle Geschwindigkeit; virtuellen Geschwindigkeiten}{virtual velocity}{MB3-7}{p.~7. A virtual displacement along the force.}
\TermRow{58}{Grundsatz; Grundsätze}{axiom, principle}{MB3-9}{p.~9}
\TermRow{59}{Gegenkraft; Gegenkräfte}{reaction force}{MB3-273}{p.~273}
\TermRow{60}{Pressung; Druck; Spannung}{pressure; tension}{MB3-208}{p.~208}
\TermRow{61}{Unbeweglichkeit; Beweglichkeit; unendlich kleine Beweglichkeit}{immobility, mobility, infinitesimal mobility}{MB3-7}{p.~7}
\TermRow{62}{Faden}{string}{MB3-8}{p.~8}
\TermRow{63}{Kette}{chain}{MB3-8}{p.~8}
\TermRow{64}{Kettenlinie}{catenary}{MB3-277}{p.~277. \Go{ref-4}{[4] Goursat}, p.~221}
\TermRow{65}{elastische Linie}{elastic line}{MB3-279}{p.~279. \Go{ref-11}{[11] Whittaker and Watson}, p.~428 (\emph{elastica})}
\TermRow{66}{Princip der kleinsten Wirkung}{principle of least action}{MB3-8}{p.~8}
\TermRow{67}{lebendige Kraft; lebendigen Kraft; lebendigen Kräfte}{vis viva}{MB3-8}{p.~8. Mass times the square of the velocity, twice the kinetic energy.}
\TermRow{68}{Bedingungsgleichung; Bedingungsgleichungen}{equation of condition}{MB3-3}{p.~3}
\Subhead{Celestial mechanics and astronomy}
\TermRow{69}{beschleunigende Kraft; beschleunigenden Kraft; beschleunigende Kräfte}{accelerating force}{MB3-431}{p.~431. The acceleration; the \emph{bewegende Kraft}, moving force, is mass times acceleration.}
\TermRow{70}{Geschwindigkeit}{velocity; rate of change}{MB3-7}{p.~7. Also of a quantity that is no path: the rate at which it changes.}
\Subhead{The form of the text}
\TermRow{71}{Zusatz; Zusätze; Zus}{Addition}{MB3-13}{p.~13. A paragraph that adds examples, remarks or consequences.}
\TermRow{72}{Lehrsatz}{theorem}{MB3-27}{p.~27}
\TermRow{73}{Aufgabe; Aufgaben}{problem}{MB3-3}{p.~3}
\TermRow{74}{folglich u. s. w}{hence, etc.}{MB3-77}{p.~77. He breaks off a proof whose end is plain.}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX, VOLUME III \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in this volume or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each piece; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here.  A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{Forces and moments}
\KSym{MB3-27}{p.~27}{\(AB\)}{A force drawn as a line. The letter that comes first marks the point of application, and the order of the letters gives the direction, so that \(BA\) is the opposite force.}
\KSym{MB3-49}{p.~49}{\(S,\ V,\ W\)}{\(S\) is the given system of forces, \(V\) the same forces moved to one point, and \(W\) the couples that arise in moving them. The three letters return for forces in space on \Go{en-f-MB3-81}{p.~81}.}
\KSym{MB3-51}{p.~51}{\(HOA\)}{The area of a triangle with a sign. Seen from the letter that comes first, the sign tells whether one goes from the second to the third vertex to the right or to the left.}
\KSym{MB3-54}{p.~54}{\((X,Y)\)}{A force given by its projections on the two axes. It has the same form as the sign \((x,y)\) for a point, and capitals mark the force.}
\KSym{MB3-55}{p.~55}{\((H)\)}{The moment of the whole system about the point \(H\). On \Go{en-f-MB3-68}{p.~68} the signs \((A),(B),(C)\) are used in the same way.}
\KSym{MB3-55}{p.~55}{\(A,\ B,\ N\)}{The sums of all \(X\), of all \(Y\) and of all \(xY-yX\). The axes may be oblique, and the moment about the origin is \(N\sin\alpha\), where \(\alpha\) is the angle between the axes.}
\KSym{MB3-84}{p.~84}{\(MN^{\wedge}AB\)}{The angle between the two lines, or between a line and a plane as on \Go{en-f-MB3-106}{p.~106}. The hat is no exponent and no exterior product.}
\KSym{MB3-84}{p.~84}{\(MNAB\)}{The volume of a triangular pyramid with a sign that depends on the order of the letters. Six times this volume is the moment of the force \(AB\) about the axis \(MN\), and from \Go{en-f-MB3-85}{p.~85} on the pyramid itself often stands for the moment.}
\KSym{MB3-88}{p.~88}{\(r\)}{The product \(\sin\alpha\sin\beta\), where \(\alpha\) is the angle between the axes of \(x\) and \(y\), and \(\beta\) the angle of the \(z\) axis with their plane. It equals 1 for rectangular axes.}
\KSym{MB3-92}{p.~92}{\(A,B,C,\ L,M,N\)}{The six sums that determine a system of forces in space. The first three are the sums of the projections, the last three belong to the moments about the axes.}
\KSym{MB3-116}{p.~116}{\(\varphi,\ \chi,\ \psi\)}{The angles of an axis with the three axes of coordinates. In Chapter Eight, from \Go{en-f-MB3-188}{p.~188} on, the same letters stand for the cosines of these angles.}
\KSym{MB3-129}{p.~129}{\(\cos AS^{2}\)}{The square of the cosine of the arc \(AS\). The exponent belongs to the cosine and not to the arc, here and in all similar expressions.}
\KSym{MB3-130}{p.~130}{\([AB]\)}{The moment of the system about an axis of unit length on the line \(AB\). The product \(AB.[AB]\) is the moment about the line \(AB\) with its own length.}
\KSym{MB3-145}{p.~145}{\(Px,\ ax,\ ab\)}{Pyramids that have the two named lines as opposite edges. They look like products and are none. In \(p.ax\) the dot separates the factor \(p\) from the pyramid \(ax\).}
\Subhead{Centers and axes of equilibrium}
\KSym{MB3-161}{p.~161}{\(a,\ b,\ p\)}{The distances of the points \(A,B,P\) from an arbitrary plane. An equation between small letters therefore holds for every plane.}
\KSym{MB3-177}{p.~177}{\(A.B\)}{The fixed point on the line \(AB\), where the circles belonging to \(A\) and \(B\) meet. It is a point and not a product.}
\KSym{MB3-181}{p.~181}{\(h\)}{The sum \(\sum(xX+yY)\) for forces in a plane. It decides whether the equilibrium lasts when the plane is turned in itself, and later whether it is stable (\Go{en-f-MB3-232}{p.~232}).}
\KSym{MB3-186}{p.~186}{\(\alpha,\ \beta,\ \gamma,\ \alpha',\ldots,\gamma''\)}{The nine cosines of the angles between the axes fixed in the body and the axes fixed in space. In modern terms they are the entries of the matrix of a rotation. On \Go{en-f-MB3-200}{p.~200} \(\alpha,\beta,\gamma\) are the cosines of another direction.}
\KSym{MB3-186}{p.~186}{\(F,\ G,\ H,\ l,\ m,\ n\)}{The sums of products of coordinates and forces such as \(\sum yZ=\sum zY=F\) and \(\sum xX=l\). They are the entries of a symmetric table as long as there is equilibrium.}
\KSym{MB3-188}{p.~188}{\(f,\ g,\ h\)}{The sums \(m+n,\ n+l,\ l+m\). Each belongs to a rotation about one of the three axes, \(h\) to the \(z\) axis.}
\KSym{MB3-188}{p.~188}{\(\varphi,\ \chi,\ \psi,\ \tau\)}{The cosines that give the direction of the axis of rotation, and a factor of proportionality. By \Go{en-f-MB3-191}{p.~191} \(\tau\) is twice the sine of the angle of rotation.}
\KSym{MB3-190}{p.~190}{\(\sigma\)}{The cosine of the angle of rotation. On \Go{en-f-MB3-129}{p.~129} the same letter was the greatest moment.}
\KSym{MB3-199}{p.~199}{\(\lambda,\ \mu,\ \nu,\ Q\)}{The cosines of the direction of the line \(A_1A_2\) between the two added forces, and the product \(rP_2\) of its length and one force.}
\KSym{MB3-200}{p.~200}{\(\varkappa,\ D\)}{\(\varkappa\) is the cosine of the angle between the axis of rotation and the line \(A_1A_2\). \(D\) is the length of the diagonal whose components are the three expressions in (\emph{d}).}
\KSym{MB3-205}{p.~205}{\(F',\ G',\ H'\)}{The sums \(\sum zY,\ \sum xZ,\ \sum yX\), which differ from \(F,G,H\) when there is no equilibrium. On \Go{en-f-MB3-199}{p.~199} and again on \Go{en-f-MB3-240}{p.~240} the primed letters have other meanings.}
\Subhead{Stability, rotations and least squares}
\KSym{MB3-236}{p.~236}{\(S\)}{The quadratic form in \(\varphi,\chi,\psi\) whose sign shows whether the equilibrium is stable for a turn about the axis in that direction. On \Go{en-f-MB3-260}{p.~260} the same letter stands for \(\sum(Xx+Yy+Zz)\).}
\KSym{MB3-241}{p.~241}{\(R\)}{The symmetric function of \(F,G,H,f,g,h\) that is zero when the system has an axis of equilibrium. It is the determinant of the form \(S\) with the sign changed.}
\KSym{MB3-255}{p.~255}{\(p,\ p'\)}{The virtual velocities of the points of application of the forces \(P,P'\), that is, their small paths measured along the directions of the forces.}
\KSym{MB3-260}{p.~260}{\(dp,\ dq,\ dr\)}{Small angles of rotation about the axes of \(x,y,z\). They are not the differentials of three quantities \(p,q,r\) with a meaning of their own.}
\Subhead{Connected bodies}
\KSym{MB3-331}{p.~331}{\(\mathrm{p},\ \mathrm{a}\)}{Upright letters are angles. They belong to the direction of the force \(p\) and to the side with the pressure \(a\), whose letters are in italics.}
\KSym{MB3-334}{p.~334}{\(RA.BS\)}{The point of intersection of the lines \(RA\) and \(BS\). It is not a product, although the dot also serves for multiplication.}
\KSym{MB3-336}{p.~336}{\((pq),\ (pqr)\)}{The resultant of the forces in the parentheses. On this page \(p.q\) is the intersection of the lines of \(p\) and \(q\), and \((pq).r\) that of the resultant with the line of \(r\).}
\KSym{MB3-362}{p.~362}{\(k,\ e,\ f\)}{The numbers of edges, vertices and faces of a polyhedron, from the German words \emph{Kante}, \emph{Ecke} and \emph{Fl\"ache}.}
\KSym{MB3-369}{p.~369}{\(\alpha=0\)}{The condition for mobility. \(\alpha\) is the coefficient of the last pressure left after elimination, in modern terms the determinant of the system up to factors.}
\KSym{MB3-390}{p.~390}{\(a,\ b,\ c,\ d\)}{For each side the difference of the two parts made by the fixed point, divided by the side, for example \(a=\frac{FB-AF}{AB}\). The value is zero when the fixed point is the midpoint.}
\Subhead{Strings}
\KSym{MB3-395}{p.~395}{\(m_{\prime},\ m,\ m',\ m''\)}{Successive links of a chain. The prime below the letter marks the link before \(m\), the primes above it the links that follow.}
\KSym{MB3-407}{p.~407}{\(\int Xds\)}{The integral along the string from its beginning to the point in question. The constant that is to be added is counted as part of the integral sign.}
\KSym{MB3-410}{p.~410}{\(\xi,\ \eta,\ \zeta\)}{The cosines \(\frac{dx}{ds},\frac{dy}{ds},\frac{dz}{ds}\) of the direction of the string.}
\KSym{MB3-419}{p.~419}{\(h,\ p\)}{\(p\) is the slope \(\frac{dy}{dx}\), and \(1:h\) is a length, the parameter of the catenary. The colon stands for division.}
\KSym{MB3-420}{p.~420}{\(\cos(hx\sqrt{-1})\)}{The hyperbolic cosine of \(hx\). On \Go{en-f-MB3-421}{p.~421} \(-\sqrt{-1}.\sin(hx\sqrt{-1})\) is the hyperbolic sine.}
\KSym{MB3-454}{p.~454}{\(E\)}{The extension of a string of length 1 under a pull of 1. It is the reciprocal of a modulus of elasticity.}
\KSym{MB3-465}{p.~465}{\(u,\ \varepsilon\)}{The moment of elasticity at a point of the string, and the constant in \(u=\varepsilon:r\) by which it is proportional to the curvature. In modern terms \(\varepsilon\) is the bending stiffness.}
\KSym{MB3-489}{p.~489}{\(v,\ \vartheta,\ d\chi\)}{The moment of the elasticity of twisting, its constant, and the small angle between two successive planes of curvature. The quotient \(d\chi:ds\) is the torsion of the curve.}
\Subhead{The papers}
\KSym{MB3-505}{p.~505}{\(pq,\ ap\)}{Tetrahedra with the two named lines as opposite edges. Hence \(pp=0\), and \(pq=qp\).}
\KSym{MB3-575}{p.~575}{\(S(DA')\)}{The system of the forces that arise by projecting \(DA\) on each of the \(m\) lines through \(D\). \(A'\) is the variable end point of the projection.}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX, VOLUME III \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood 21 that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\MisW{1}{or-f-MB3-12}{p.~12}{grössten Moments \Hl{vom} einem Puncte}{grössten Moments \Hl{von} einem Puncte}{}
\Mis{2}{or-f-MB3-34}{p.~34}{einzigen \Hl{Paaare} von demselben}{einzigen \Hl{Paare} von demselben}{}
\Mis{3}{or-f-MB3-39}{p.~39}{des \Hl{resultitirenden} Paares gleich,}{des \Hl{resultirenden} Paares gleich,}{The syllable ``ti'' is printed twice at the line break.}
\Mis{4}{or-f-MB3-40}{p.~40}{Kraft \(KL\) \Hl{der} anderen Paares in}{Kraft \(KL\) \Hl{des} anderen Paares in}{}
\Mis{5}{or-f-MB3-52}{p.~52}{eine \Hl{Dreicksfläche}, deren Ecken}{eine \Hl{Dreiecksfläche}, deren Ecken}{}
\Mis{6}{or-f-MB3-54}{p.~54}{wirkende Kraft \Hl{\(C\)} ihrer Intensität}{wirkende Kraft \Hl{\(P\)} ihrer Intensität}{The same force is called \(P\) in the rest of the paragraph: \(AB=P\).}
\Mis{7}{or-f-MB3-62}{p.~62}{\Hl{Letztererer} Ausdruck der Summe}{\Hl{Letzterer} Ausdruck der Summe}{}
\Mis{8}{or-f-MB3-68}{p.~68}{\(GH\) die \Hl{Gröse} der Resultante.}{\(GH\) die \Hl{Grösse} der Resultante.}{}
\Mis{9}{or-f-MB3-70}{p.~70}{Ebene des \Hl{andederen} Paares \(EF\),}{Ebene des \Hl{anderen} Paares \(EF\),}{The syllable ``de'' is printed twice at the line break.}
\MisW{10}{or-f-MB3-77}{p.~77}{dann nach §. \Hl{52}, \emph{a} ebenso wenig Gleichgewicht}{dann nach §. \Hl{51}, \emph{a} ebenso wenig Gleichgewicht}{The statement on two and three couples that cannot be in equilibrium is §. 51, a (p.~\Go{en-f-MB3-71}{71}); §. 52 has no part a.}
\MisW{11}{or-f-MB3-80}{p.~80}{leicht \Hl{ververmittelst} des Lehnsatzes}{leicht \Hl{vermittelst} des Lehnsatzes}{The syllable ``ver'' is printed twice at the line break.}
\Mis{12}{or-f-MB3-81}{p.~81}{im \Hl{zweiten} Falle, zurückbringen.}{im \Hl{dritten} Falle, zurückbringen.}{The single force is the third case in the enumeration just given, and again on p.~\Go{en-f-MB3-82}{82}; the second is the couple.}
\Mis{13}{or-f-MB3-83}{p.~83}{welche die \Hl{\emph{D}reiecke} \(NAB\), \(NCD\),}{welche die \Hl{Dreiecke} \(NAB\), \(NCD\),}{An italic letter in an upright word.}
\MisW{14}{or-f-MB3-84}{p.~84}{Kräften war (§. \Hl{49}) die Summe der}{Kräften war (§. \Hl{44}) die Summe der}{\emph{Uncertain.} Not in §. 49; the sum of the triangles is in §. 44, p.~\Go{en-f-MB3-61}{61}, but §. 33, A may be meant}
\Mis{15}{or-f-MB3-87}{p.~87}{\(f, g, \Hl{s} \text{ und } f+F\)}{\(f, g, \Hl{h} \text{ und } f+F\)}{The coordinates of \(N\) are \(f+F\), \(g+G\), \(h+H\); so also in §. 65.}
\Mis{16}{or-f-MB3-108}{p.~108}{des \Hl{grösssten} Moments liegend,}{des \Hl{grössten} Moments liegend,}{}
\Mis{17}{or-f-MB3-110}{p.~110}{ihren resp. \Hl{Seiten} nach einerlei}{ihren resp. \Hl{Kreisen} nach einerlei}{The points of division are counted on the circles; in 1) ``auf den Kreisen nach einerlei Seite hin''.}
\MisW{18}{or-f-MB3-111}{p.~111}{Kreises \(B\) und \Hl{nnd }der \((x+2p)\)te des}{Kreises \(B\) und der \((x+2p)\)te des}{The word ``und'' is printed twice at the line break, the second time with a turned letter.}
\Mis{19}{or-f-MB3-115}{p.~115}{parallel der \Hl{\(Ms'\)} ist; sie ist}{parallel der \Hl{\(M's'\)} ist; sie ist}{\(Os\) is equal to \(MQ\), and this to \(M's'\) on the principal line (Fig. 26).}
\Mis{20}{or-f-MB3-115}{p.~115}{auf dem von \Hl{\(N\)} auf die Hauptlinie}{auf dem von \Hl{\(M\)} auf die Hauptlinie}{The perpendicular \(M'M\) goes from \(M\) to the principal line; there is no point \(N\) here.}
\Mis{21}{or-f-MB3-118}{p.~118}{\(MQ\Hl{S}\)}{\(MQ\Hl{s}\)}{The right angle is at \(Q\) in the triangle \(MQs\) of Fig. 26.}
\Mis{22}{or-f-MB3-121}{p.~121}{den Schneidepunct \(a\) mit \(P_1\).}{den Schneidepunct \Hl{von }\(a\) mit \(P_1\).}{The point where the plane \(a\) meets \(P_1\), as on p.~\Go{en-f-MB3-120}{120}.}
\Mis{23}{or-f-MB3-121}{p.~121}{\(P\) und \Hl{\(P'\)} reducirt werden kann,}{\(P\) und \Hl{\(P_1\)} reducirt werden kann,}{The second force is called \(P_1\) later in the same sentence and in all of §. 85.}
\Mis{24}{or-f-MB3-125}{p.~125}{wollen \Hl{anch} gegenwärtig diese}{wollen \Hl{auch} gegenwärtig diese}{}
\Mis{25}{or-f-MB3-127}{p.~127}{\(AB\) des \Hl{Winkels} \(ABC\ldots\) auch zu}{\(AB\) des \Hl{Vielecks} \(ABC\ldots\) auch zu}{\(ABC\ldots\) is the polygon in the null plane of \(S\); its side \(AB\) belongs to a second polygon as well.}
\Mis{26}{or-f-MB3-129}{p.~129}{\(\Hl{a}=\sigma\cos AS\)}{\(\Hl{\alpha}=\sigma\cos AS\)}{The moments are \(\alpha\), \(\beta\), \(\gamma\), \(\delta\); \(a\) is a point on the sphere.}
\Mis{27}{or-f-MB3-132}{p.~132}{\(B']+CC'.[CC']\ldots=0\)}{\(B']+CC'.[CC']\Hl{+}\ldots=0\)}{The plus sign before the dots is missing; it stands in the two formulas before.}
\MisW{28}{or-f-MB3-137}{p.~137}{auch die \Hl{Momente} \(p\), \(p'\), \(\ldots\),}{auch die \Hl{Momente der Kräfte} \(p\), \(p'\), \(\ldots\),}{\(p\), \(p'\), \(\ldots\) are the forces along the axes, as the next sentence says; the products \(pM\), \(p'M'\), \(\ldots\) are their moments.}
\MisW{29}{or-f-MB3-144}{p.~144}{derselben Geraden \Hl{gesshnitten}, so sind}{derselben Geraden \Hl{geschnitten}, so sind}{}
\Mis{30}{or-f-MB3-146}{p.~146}{\(\Hl{AA}.A'B'.u\sin\varphi\)}{\(\Hl{AB}.A'B'.u\sin\varphi\)}{the opposite edges of the pyramid \(ABA'B'\) are \(AB\) and \(A'B'\)}
\Mis{31}{or-f-MB3-147}{p.~147}{\(\Hl{AA}.A'B'\)}{\(\Hl{AB}.A'B'\)}{\(ab=-ABA'B'\), p.~\Go{en-f-MB3-146}{146}; so also in the definition of \(f\), \(f'\)}
\Mis{32}{or-f-MB3-148}{p.~148}{\(\displaystyle \frac{P.R}{a.c}\cdot \Hl{ab}+\frac{Q.R}{b.c}\)}{\(\displaystyle \frac{P.R}{a.c}\cdot \Hl{ac}+\frac{Q.R}{b.c}\)}{so in the equation before; it is the pyramid with the edges \(P\) and \(R\)}
\Mis{33}{or-f-MB3-153}{p.~153}{liegenden \Hl{Mittelkunct} \(F\) der}{liegenden \Hl{Mittelpunct} \(F\) der}{}
\Mis{34}{or-f-MB3-159}{p.~159}{\Hl{nnd} ähnliche Gleichungen für \(\eta\)}{\Hl{und} ähnliche Gleichungen für \(\eta\)}{}
\Mis{35}{or-f-MB3-162}{p.~162}{ähnlichen \Hl{Paralellogrammen} \(BF\),}{ähnlichen \Hl{Parallelogrammen} \(BF\),}{}
\MisW{36}{or-f-MB3-162}{p.~162}{Mittelpunct der \Hl{drei} Diagonalen, also}{Mittelpunct der \Hl{vier} Diagonalen, also}{a parallelepiped has eight corners and therefore four diagonals}
\Mis{37}{or-f-MB3-163}{p.~163}{\(E\), \(A\) \Hl{ähnliche} liegende Puncte}{\(E\), \(A\) \Hl{ähnlich} liegende Puncte}{}
\Mis{38}{or-f-MB3-169}{p.~169}{um einen \Hl{beliegen} Winkel \(\alpha\) um}{um einen \Hl{beliebigen} Winkel \(\alpha\) um}{}
\Mis{39}{or-f-MB3-175}{p.~175}{\(AP\), \(AQ\), \Hl{\(AB\)}, \(\ldots\) mehrere sich}{\(AP\), \(AQ\), \Hl{\(AR\)}, \(\ldots\) mehrere sich}{the fixed points of these lines are \(P\), \(Q\), \(R\), \(\ldots\)}
\Mis{40}{or-f-MB3-180}{p.~180}{entsprechenden \Hl{Linie} keine drei}{entsprechenden \Hl{Linien} keine drei}{}
\Mis{41}{or-f-MB3-183}{p.~183}{Die zwei \Hl{Punete} selbst, oder auch}{Die zwei \Hl{Puncte} selbst, oder auch}{}
\Mis{42}{or-f-MB3-184}{p.~184}{\(\displaystyle y_{\Hl{2}}=\frac{\sum yP}{\sum P}\)}{\(\displaystyle y_{\Hl{1}}=\frac{\sum yP}{\sum P}\)}{it is the coordinate \(y_1\) of the formula above}
\Mis{43}{or-f-MB3-187}{p.~187}{\(\Hl{a}\beta+\alpha'\beta'+\alpha''\beta''\)}{\(\Hl{\alpha}\beta+\alpha'\beta'+\alpha''\beta''\)}{}
\MisW{44}{or-f-MB3-190}{p.~190}{Systems resp. in \(A_1\), \(B_1\), \(C_1\) und}{Systems resp. in \Hl{\(A\), \(B\), \(C\) und }\(A_1\), \(B_1\), \(C_1\) und}{the points \(A\), \(B\), \(C\) of the first system are missing; they are used in the next lines and in Fig. 41}
\Mis{45}{or-f-MB3-193}{p.~193}{\(\varphi:\chi:\psi=ghF^{2}:FG+Hh\)}{\(\varphi:\chi:\psi=gh\Hl{-}F^{2}:FG+Hh\)}{from the second and third of the equations (8); only so does (16) follow}
\Mis{46}{or-f-MB3-198}{p.~198}{\(\displaystyle 0,\text{ oder }\frac{\Hl{\psi'}}{F}+\frac{\chi'}{G}+\frac{\psi'}{H}\)}{\(\displaystyle 0,\text{ oder }\frac{\Hl{\varphi'}}{F}+\frac{\chi'}{G}+\frac{\psi'}{H}\)}{as in the equation before it}
\Mis{47}{or-f-MB3-206}{p.~206}{\((F'-z_1B)\Hl{-}(G'-x_1C)\)}{\((F'-z_1B)\Hl{+}(G'-x_1C)\)}{by elimination from (b); only with \(+\) do the terms of the third degree cancel}
\Mis{48}{or-f-MB3-208}{p.~208}{\((G-z_1A)\lambda+(\Hl{F}-z_1B)\mu\)}{\((G-z_1A)\lambda+(\Hl{F'}-z_1B)\mu\)}{the second value of \(F''\) in (7) is to be used; so also in \(N\), p.~\Go{en-f-MB3-209}{209}}
\Mis{49}{or-f-MB3-219}{p.~219}{\(\displaystyle \Hl{q''}=\frac{G'}{C}\)}{\(\displaystyle \Hl{p''}=\frac{G'}{C}\)}{\(p''=\Sigma xZ:\Sigma Z\), and \(q''\) follows directly}
\Mis{50}{or-f-MB3-234}{p.~234}{Lage dieser \Hl{Ebenen} nicht geändert}{Lage dieser \Hl{Ebene} nicht geändert}{only one plane is spoken of}
\Mis{51}{or-f-MB3-238}{p.~238}{von \(A_1E_1\), \Hl{\(AH\)} die Resultante}{von \(A_1E_1\), \Hl{\(A_1H\)} die Resultante}{the force was called \(A_1H\) just before and acts at \(A_1\)}
\MisW{52}{or-f-MB3-240}{p.~240}{§. \Hl{162, 3} mit \(S\) bezeichnete Function}{§. \Hl{163} mit \(S\) bezeichnete Function}{\(S\) is introduced in § 163, p.~\Go{en-f-MB3-236}{236}}
\Mis{53}{or-f-MB3-243}{p.~243}{\(G=g'':\Hl{g'}=F'':F=h''\)}{\(G=g'':\Hl{g}=F'':F=h''\)}{\(g\) is the coefficient in (d); \(g''=Rg\), p.~\Go{en-f-MB3-244}{244}}
\MisW{54}{or-f-MB3-260}{p.~260}{ihren \Hl{grössten} Werth erreicht,}{ihren \Hl{grössten oder kleinsten} Werth erreicht,}{``ersteren \(\ldots\) letzteren'' needs both; so also a few lines earlier}
\Mis{55}{or-f-MB3-264}{p.~264}{fortrückender \Hl{Bewewegung} wird}{fortrückender \Hl{Bewegung} wird}{}
\MisW{56}{or-f-MB3-268}{p.~268}{dieses Systems \Hl{beschriebenem} Wege.}{dieses Systems \Hl{beschriebenen} Wege.}{genitive plural}
\MisW{57}{or-f-MB3-278}{p.~278}{§. 308. \Hl{Ein} Kettenlinie zu beschreiben,}{§. 308. \Hl{Eine} Kettenlinie zu beschreiben,}{}
\Mis{58}{or-f-MB3-284}{p.~284}{\Hl{Ausdehung}}{\Hl{Ausdehnung}}{}
\Mis{59}{or-f-MB3-287}{p.~287}{Gleichgewicht \Hl{ahhängig} sein.}{Gleichgewicht \Hl{abhängig} sein.}{}
\Mis{60}{or-f-MB3-287}{p.~287}{erhält man \Hl{hierdnrch} zwei Paare}{erhält man \Hl{hierdurch} zwei Paare}{}
\Mis{61}{or-f-MB3-288}{p.~288}{Fläche beweglichen \Hl{Punet} eine die}{Fläche beweglichen \Hl{Punct} eine die}{}
\Mis{62}{or-f-MB3-289}{p.~289}{unbeweglichen \Hl{Pnncten} begegnet,}{unbeweglichen \Hl{Puncten} begegnet,}{}
\MisW{63}{or-f-MB3-292}{p.~292}{auch \Hl{dadadurch} ausgedrückt werden,}{auch \Hl{dadurch} ausgedrückt werden,}{syllable set twice at the line break}
\Mis{64}{or-f-MB3-304}{p.~304}{\(\cos\alpha'+V'\cos\beta'+W'\cos\Hl{\gamma}=0\)}{\(\cos\alpha'+V'\cos\beta'+W'\cos\Hl{\gamma'}=0\)}{the angles at \(F'\) are \(\alpha'\), \(\beta'\), \(\gamma'\)}
\Mis{65}{or-f-MB3-318}{p.~318}{§. 210), folglich}{\Hl{(}§. 210), folglich}{the opening bracket is missing}
\Mis{66}{or-f-MB3-320}{p.~320}{(§§. 182. \Hl{189}), dass jenachdem}{(§§. 182. \Hl{155}), dass jenachdem}{\emph{Uncertain.} §. 189 treats the contact of bodies. §. 155, where the two kinds of equilibrium are defined, §. 175 or §. 185 may be meant.}
\Mis{67}{or-f-MB3-323}{p.~323}{wirkenden Kraft \Hl{\(P_1\)}, also gleich}{wirkenden Kraft \Hl{\(P\)}, also gleich}{\(P_1\) is the single weight at \(G_1\); the force on \(A\) is \(P\) (p.~\Go{en-f-MB3-321}{321})}
\MisW{68}{or-f-MB3-328}{p.~328}{mittelst der \Hl{Proporportionen} (II) die}{mittelst der \Hl{Proportionen} (II) die}{syllable set twice at the line break}
\Mis{69}{or-f-MB3-329}{p.~329}{drei Geraden \Hl{\(AB\), \(CD\)}, \(l\) von}{drei Geraden \Hl{\(AC\), \(BD\)}, \(l\) von}{the diagonals meet all four lines, the sides do not; so in \(c\) below and on p.~\Go{en-f-MB3-330}{330}}
\Mis{70}{or-f-MB3-330}{p.~330}{welche drei \Hl{oder} vier Richtungen}{welche drei \Hl{der} vier Richtungen}{three of the four directions, as on p.~\Go{en-f-MB3-328}{328}}
\Mis{71}{or-f-MB3-331}{p.~331}{\(\displaystyle \frac{p\sin(\mathrm{p}-\mathrm{d})}{\sin(\Hl{a}-\mathrm{d})}\)}{\(\displaystyle \frac{p\sin(\mathrm{p}-\mathrm{d})}{\sin(\Hl{\mathrm{a}}-\mathrm{d})}\)}{the angle, not the pressure \(a\)}
\Mis{72}{or-f-MB3-332}{p.~332}{\(d\) und \Hl{\(a\)} identisch sein. Diese}{\(d\) und \Hl{\(b\)} identisch sein. Diese}{the two forces \(a\) cancel; \(d\) and \(b\) remain}
\Mis{73}{or-f-MB3-349}{p.~349}{in einem \Hl{Puucte} schneiden}{in einem \Hl{Puncte} schneiden}{}
\Mis{74}{or-f-MB3-375}{p.~375}{sein. Da \Hl{alo}}{sein. Da \Hl{also}}{}
\Mis{75}{or-f-MB3-375}{p.~375}{Ecken \Hl{\(AB\), \(BC\)}, \(\ldots\) Normalen}{Ecken \Hl{\(A\), \(B\)}, \(\ldots\) Normalen}{the corners move at right angles to \(OA\), \(OB\)}
\Mis{76}{or-f-MB3-377}{p.~377}{\(I\) dieser \Hl{Ebenen} drehbar. Man}{\(I\) dieser \Hl{Ebene} drehbar. Man}{there is only one horizontal plane}
\Mis{77}{or-f-MB3-382}{p.~382}{\(=f(u'+\Hl{u'}+u'''+\ldots)\)}{\(=f(u'+\Hl{u''}+u'''+\ldots)\)}{the sum is \(u'+u''+u'''+\ldots\)}
\Mis{78}{or-f-MB3-382}{p.~382}{Druck auf \Hl{\(a\)}; der vollständige}{Druck auf \Hl{\(c\)}; der vollständige}{\emph{Uncertain.} The direct pressure 1 at \(A\) is that of \(b\) on \(c\); the letter \(b\), on which the force acts, is possible too}
\Mis{79}{or-f-MB3-386}{p.~386}{\(B.\sin B:FA\Hl{\sin.A}=HC.\sin C\)}{\(B.\sin B:FA\Hl{.\sin A}=HC.\sin C\)}{the multiplication point stands on the wrong side of sin}
\Mis{80}{or-f-MB3-388}{p.~388}{die \Hl{Fignr} vollkommen beweglich,}{die \Hl{Figur} vollkommen beweglich,}{}
\Mis{81}{or-f-MB3-390}{p.~390}{\(90^{\circ}+\beta\), \Hl{\(90^{\circ}-\gamma\), \(90^{\circ}-\delta\)} machen.}{\(90^{\circ}+\beta\), \Hl{\(90^{\circ}+\gamma\), \(90^{\circ}+\delta\)} machen.}{so further down the page and in the equations on p.~\Go{en-f-MB3-391}{391}}
\Mis{82}{or-f-MB3-390}{p.~390}{\(\displaystyle \frac{FB-AF}{\Hl{BA}}=a\)}{\(\displaystyle \frac{FB-AF}{\Hl{AB}}=a\)}{from the two preceding equations; so on p.~\Go{en-f-MB3-393}{393}}
\Mis{83}{or-f-MB3-391}{p.~391}{\(u[\Hl{(\sin\gamma-2\beta+\alpha)}+b\sin(\gamma\)}{\(u[\Hl{\sin(\gamma-2\beta+\alpha)}+b\sin(\gamma\)}{from (1) by exchange of letters; so in \(U'\) below}
\Mis{84}{or-f-MB3-392}{p.~392}{\(=MF-a\Hl{BD}-cAD\)}{\(=MF-a\Hl{BC}-cAD\)}{from the value of \(T'\) on p.~\Go{en-f-MB3-391}{391}: \(\sin(\gamma-\beta)\sin(\delta-\gamma)=BC\); only so the next formula follows}
\Mis{85}{or-f-MB3-393}{p.~393}{\(CD\) an \(F\) und \Hl{\(G\)} verschieben.}{\(CD\) an \(F\) und \Hl{\(H\)} verschieben.}{\(H\) is the fixed point on \(CD\); \(G\) lies on \(BC\)}
\Mis{86}{or-f-MB3-395}{p.~395}{und \(-T'\), in \Hl{\(A'\)} an \(m'\) und \(m''\)}{und \(-T'\), in \Hl{\(A''\)} an \(m'\) und \(m''\)}{\(A''\) is the point of contact of \(m'\) and \(m''\)}
\MisW{87}{or-f-MB3-406}{p.~406}{Endpuncte frei \Hl{bewegliehen} Fadens eine}{Endpuncte frei \Hl{beweglichen} Fadens eine}{}
\Mis{88}{or-f-MB3-407}{p.~407}{drei \Hl{Bedingungungsgleichungen}:}{drei \Hl{Bedingungsgleichungen}:}{}
\MisW{89}{or-f-MB3-409}{p.~409}{bis zu \Hl{welchen} man die Integration}{bis zu \Hl{welchem} man die Integration}{refers to the single point \((x', y', z')\)}
\Mis{90}{or-f-MB3-409}{p.~409}{\(\displaystyle x:dy=\int Xd\Hl{x}:\int Yds=U\)}{\(\displaystyle x:dy=\int Xd\Hl{s}:\int Yds=U\)}{from \(\int Xds+U=0\)}
\Mis{91}{or-f-MB3-410}{p.~410}{\(\xi^{2}+\eta^{2}+\zeta^{2}=\Hl{0}\)}{\(\xi^{2}+\eta^{2}+\zeta^{2}=\Hl{1}\)}{\(\xi\), \(\eta\), \(\zeta\) are direction cosines; so on p.~\Go{en-f-MB3-445}{445}}
\Mis{92}{or-f-MB3-413}{p.~413}{drei \Hl{Coordinatenebenen} sind,}{drei \Hl{Coordinatenaxen} sind,}{\(X\), \(Y\), \(Z\) are the components along the axes; the length is taken from \(\sqrt{X^{2}+Y^{2}+Z^{2}}\)}
\Mis{93}{or-f-MB3-414}{p.~414}{\(\displaystyle dx\int Pdx+dy\int Pd\Hl{x}=0\)}{\(\displaystyle dx\int Pdx+dy\int Pd\Hl{y}=0\)}{from \(X=-P\frac{dy}{ds}\); so in the note below}
\Mis{94}{or-f-MB3-419}{p.~419}{besteht zwischen \Hl{den} von \(S\) aus}{besteht zwischen \Hl{dem} von \(S\) aus}{one arc \(s\) and one tangent \(p\)}
\Mis{95}{or-f-MB3-430}{p.~430}{wie \Hl{\(T_{\prime}\) zu \(P.AA'\)} verhält, so}{wie \Hl{\(P.AA'\) zu \(T_{\prime}\)} verhält, so}{the forces give the velocities in this order; so on p.~\Go{en-f-MB3-431}{431}}
\Mis{96}{or-f-MB3-442}{p.~442}{Werth von \Hl{\(V\)} nach der nämlichen}{Werth von \Hl{\(T\)} nach der nämlichen}{\(V\) is known at each point; the equation gives \(T\), and the next sentence uses these values of \(T\)}
\Mis{97}{or-f-MB3-443}{p.~443}{\(\delta ds=\xi d\delta \Hl{s}+\eta d\delta y+\zeta d\delta\)}{\(\delta ds=\xi d\delta \Hl{x}+\eta d\delta y+\zeta d\delta\)}{from the line before, with \(\delta dx=d\delta x\)}
\Mis{98}{or-f-MB3-443}{p.~443}{\(\displaystyle \delta\int Td\Hl{x}=A_2\delta x_2-A_1\delta x_1\)}{\(\displaystyle \delta\int Td\Hl{s}=A_2\delta x_2-A_1\delta x_1\)}{the integral is \(\int Tds\) throughout}
\MisW{99}{or-f-MB3-446}{p.~446}{Ebene, ein \Hl{Maximnm} oder Minimum.}{Ebene, ein \Hl{Maximum} oder Minimum.}{}
\Mis{100}{or-f-MB3-447}{p.~447}{gegebenen \Hl{Puncte} (vergl. Fig.}{gegebenen \Hl{Puncte\(A\)} (vergl. Fig.}{\(A\) is used at once as the name of this point}
\MisW{101}{or-f-MB3-459}{p.~459}{gemeinschaftliche Grösse \Hl{an} irgend zwei}{gemeinschaftliche Grösse \Hl{der an} irgend zwei}{the article belonging to “anzubringenden Kräfte” is missing}
\MisW{102}{or-f-MB3-461}{p.~461}{gleich Null \Hl{setzen}. Das Moment}{gleich Null \Hl{zu setzen}. Das Moment}{after “ist \ldots zu vereinigen und”}
\MisW{103}{or-f-MB3-465}{p.~465}{durch \Hl{Differentation} der Gleichung}{durch \Hl{Differentiation} der Gleichung}{}
\MisW{104}{or-f-MB3-466}{p.~466}{von der \Hl{rechten} Seite der Gleichung,}{von der \Hl{linken} Seite der Gleichung,}{the integrals stand on the left of (\emph{B}), p. 465}
\Mis{105}{or-f-MB3-466}{p.~466}{von der \Hl{linken} Seite, weil diese}{von der \Hl{rechten} Seite, weil diese}{the second differentials stand on the right of (\emph{B}), p. 465}
\Mis{106}{or-f-MB3-469}{p.~469}{\(\displaystyle \Hl{dz}=\frac{1-z^{2}}{z\sqrt{2-z^{2}}}dy\)}{\(\displaystyle \Hl{dx}=\frac{1-z^{2}}{z\sqrt{2-z^{2}}}dy\)}{from the equation for \(\frac{dx}{dy}\) before it}
\MisW{107}{or-f-MB3-470}{p.~470}{Potenzen von \Hl{\(x\)} fortlaufende Reihe,}{Potenzen von \Hl{\(z\)} fortlaufende Reihe,}{the coefficient of \(dy\) is a function of \(z\), and \(z\) is small}
\Mis{108}{or-f-MB3-470}{p.~470}{\(\displaystyle dx=\frac{dy}{\Hl{\sqrt{2.z}}}=\sqrt{\frac{\varepsilon}{A}}\cdot\frac{dy}{\sqrt{h^{2}-y^{2}}}\)}{\(\displaystyle dx=\frac{dy}{\Hl{\sqrt{2}.z}}=\sqrt{\frac{\varepsilon}{A}}\cdot\frac{dy}{\sqrt{h^{2}-y^{2}}}\)}{the root covers only 2: from p.~\Go{en-f-MB3-469}{469} for small \(z\), and from the next member}
\Mis{109}{or-f-MB3-478}{p.~478}{\Sp{die Axe} der Curve. \Hl{Nur} ist \(\Delta_1\) die}{\Sp{die Axe} der Curve. \Hl{Nun} ist \(\Delta_1\) die}{}
\MisW{110}{or-f-MB3-478}{p.~478}{\(\sin\chi\), wenn \(\chi\) \Hl{der} Winkel der Ebene}{\(\sin\chi\), wenn \(\chi\) \Hl{den} Winkel der Ebene}{object of “bedeutet”}
\Mis{111}{or-f-MB3-478}{p.~478}{(\emph{b}) ist \Hl{die} Gleichung \(Ay=\varepsilon:r\)}{(\emph{b}) ist \Hl{der} Gleichung \(Ay=\varepsilon:r\)}{dative with “analog”}
\MisW{112}{or-f-MB3-484}{p.~484}{durch \Hl{Differentation} sich ergebenden}{durch \Hl{Differentiation} sich ergebenden}{}
\MisW{113}{or-f-MB3-486}{p.~486}{Maximum oder \Hl{Mimimum} ist, so wird}{Maximum oder \Hl{Minimum} ist, so wird}{}
\Mis{114}{or-f-MB3-487}{p.~487}{\(d\psi:\Hl{du}\)}{\(d\psi:\Hl{ds}\)}{the curvature is \(d\psi:ds\); \(ds\) was just taken constant}
\Mis{115}{or-f-MB3-490}{p.~490}{das Moment \Hl{\(\vartheta\)} mit der Pyramide}{das Moment \Hl{\(v\)} mit der Pyramide}{the moment is \(v\), p.~\Go{en-f-MB3-489}{489}; \(\vartheta\) is the constant whose sign is being found}
\Mis{116}{or-f-MB3-492}{p.~492}{\(N^{2}=4(\Delta_1^{2}+\Delta_2^{2}+\Delta_3^{2}\Hl{)^{2}}\)}{\(N^{2}=4(\Delta_1^{2}+\Delta_2^{2}+\Delta_3^{2}\Hl{)}\)}{\(LMN^{2}=\Delta_1^{2}+\Delta_2^{2}+\Delta_3^{2}\), as the next line shows}
\Mis{117}{or-f-MB3-493}{p.~493}{\((dzd^{2}y\Hl{+}dyd^{2}z)^{2}+dx^{2}\)}{\((dzd^{2}y\Hl{-}dyd^{2}z)^{2}+dx^{2}\)}{from the expression for \(4LMN^{2}\) on p.~\Go{en-f-MB3-492}{492} with \(d^{2}x=0\)}
\Mis{118}{or-f-MB3-493}{p.~493}{\(\displaystyle dz\int Yds-dy\int Zds\)}{\(\displaystyle dz\int Yds-dy\int Zds\Hl{,\ \ldots}\)}{three expressions are announced and only the first is printed}
\MisW{119}{or-f-MB3-501}{p.~501}{der Kraft \Hl{\(P\)} dem doppelten Inhalte}{der Kraft \Hl{\(PQ\)} dem doppelten Inhalte}{the force is represented by the line \(PQ\); \(P\) is its initial point}
\Mis{120}{or-f-MB3-506}{p.~506}{die fünf Kräfte \Hl{in }\(p\), \(q\), \(r\),}{die fünf Kräfte \(p\), \(q\), \(r\),}{as in the parallel “wie die vier Kräfte \(p\), \(q\), \(r\), \(s\) in II”}
\Mis{121}{or-f-MB3-506}{p.~506}{\(n\) Kräfte \Hl{sieh} nicht auf eine,}{\(n\) Kräfte \Hl{sich} nicht auf eine,}{}
\Mis{122}{or-f-MB3-515}{p.~515}{dessen \Hl{Parallelogramme} nicht}{dessen \Hl{Parallelogramm} nicht}{a couple has one parallelogram}
\Mis{123}{or-f-MB3-515}{p.~515}{Parallelogramm \Hl{dass} grössere}{Parallelogramm \Hl{das} grössere}{}
\MisW{124}{or-f-MB3-525}{p.~525}{Wirkung \Hl{vvn} Kräften unterworfen.}{Wirkung \Hl{von} Kräften unterworfen.}{}
\MisW{125}{or-f-MB3-532}{p.~532}{Systems \Hl{paralleler} Kräfte. Oder}{Systems \Hl{mit einer Ebene paralleler} Kräfte. Oder}{the forces are parallel to a plane, not to one another; so on p.~\Go{en-f-MB3-217}{217}}
\Mis{126}{or-f-MB3-533}{p.~533}{\Hl{d}}{\Hl{D}}{the cases of this section are marked \emph{A}, \emph{B}, \emph{C}}
\Mis{127}{or-f-MB3-537}{p.~537}{des \Hl{Gleichgewischtes} zwischen}{des \Hl{Gleichgewichtes} zwischen}{}
\Mis{128}{or-f-MB3-541}{p.~541}{vier \Hl{Gleichungsbedingungen} sind}{vier \Hl{Bedingungsgleichungen} sind}{his word everywhere else, so on p.~\Go{en-f-MB3-543}{543}}
\Mis{129}{or-f-MB3-545}{p.~545}{die \Hl{Dnrchschnitte} dieser Ebenen}{die \Hl{Durchschnitte} dieser Ebenen}{}
\Mis{130}{or-f-MB3-547}{p.~547}{\(x, y)\)}{\(\Hl{(}x, y)\)}{}
\Mis{131}{or-f-MB3-552}{p.~552}{\(\Hl{ABC}\)}{\(\Hl{ACD}\)}{\(ABC\) is already used; p.~\Go{en-f-MB3-553}{553} goes on with the area of \(ACD\)}
\Mis{132}{or-f-MB3-553}{p.~553}{wirkenden Kräfte \Hl{\(Q\), \(R\), \(S\)} auf \(AB\)}{wirkenden Kräfte \Hl{\(R\), \(S\), \(T\)} auf \(AB\)}{the forces at \(A\), \(B\), \(C\), \(D\), \(E\) are \(P\), \(Q\), \(R\), \(S\), \(T\), as on p.~\Go{en-f-MB3-557}{557}}
\Mis{133}{or-f-MB3-557}{p.~557}{Kräfte, so muss \Hl{\(R\)} auf der Ebene}{Kräfte, so muss \Hl{\(S\)} auf der Ebene}{the force at \(D\) is \(S\); \(R\) at \(C\) follows in the same sentence}
\Mis{134}{or-f-MB3-557}{p.~557}{dieser \Hl{drei} Bedingungen erhellt}{dieser \Hl{zwei} Bedingungen erhellt}{the theorem names two conditions}
\MisW{135}{or-f-MB3-557}{p.~557}{man drei \Hl{oder} vier Puncte unbeweglich}{man drei \Hl{der} vier Puncte unbeweglich}{the fourth point must stay movable, as the next sentence says}
\Mis{136}{or-f-MB3-565}{p.~565}{\(\displaystyle \sum \Hl{Yy}=0\)}{\(\displaystyle \sum \Hl{Xy}=0\)}{from (1) on p.~\Go{en-f-MB3-564}{564}; all \(Y\) are zero there from the start}
\Mis{137}{or-f-MB3-574}{p.~574}{zwei \Hl{gleichgerichtetete} und gleich}{zwei \Hl{gleichgerichtete} und gleich}{}
\Mis{138}{or-f-MB3-577}{p.~577}{durch \(D\) \Hl{glegte} Gerade diese drei}{durch \(D\) \Hl{gelegte} Gerade diese drei}{}
\Mis{139}{or-f-MB3-580}{p.~580}{von \(DJ\) und \Hl{\(BD\)}, d. i. von \(DK\),}{von \(DJ\) und \Hl{\(DB\)}, d. i. von \(DK\),}{the force acts from \(D\) to \(B\), as in the next words}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX, VOLUME III \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in this volume, and where one can read about it.\par
\Subhead{Forces and moments}
\KSym{MB3-46}{p.~46}{Two reciprocal quadrilaterals}{The two quadrilaterals with their diagonals are what J.~C.~Maxwell later called reciprocal figures. Each of the six lines of one figure is parallel to a line of the other, and three lines that meet in a corner of one figure correspond to the sides of a triangle in the other. Maxwell calls the six lines that join four points in pairs the simplest plane figure with a reciprocal, and either figure then gives the forces for the other (\href{https://doi.org/10.1080/14786446408643663}{\emph{Philos.\ Mag.} 27 (1864), 250--261}, \href{https://archive.org/details/scientificpapers01maxw}{\emph{Scientific Papers} I}, pp.~514--515). The directions of five lines already fix the shape of the second figure, and the theorem that \(cd\) is parallel to \(CD\) says that the sixth line fits.}
\KSym{MB3-101}{p.~101}{Why is the volume constant?}{With rectangular axes, six times the volume of the pyramid is \(AL+BM+CN\) in the sums \(A,\ldots,N\) of \Go{en-f-MB3-92}{p.~92}. This expression is a quadratic form in the six sums, and it is zero for a single force. For several forces it is therefore the sum of its values for the forces taken two at a time, which is the theorem for \(n\) forces on \Go{en-f-MB3-506}{p.~506}. J.~D.~Gergonne also calculated with the components in the proof that M\"obius had not seen (\Go{en-f-MB3-501}{p.~501}). He warned that the converse fails, since two pairs of forces with pyramids of the same volume need not be equivalent (\href{https://www.numdam.org/item/AMPA_1827-1828__18__372_0/}{\emph{Ann.\ Math.\ Pures Appl.} 18 (1827/28), 372--377}, pp.~376--377).}
\KSym{MB3-110}{p.~110}{What does the parallelogram of forces assume?}{The proof here covers angles that are commensurable with a full turn, and the reader is to supply the rest. For the other angles M\"obius passes to a limit on \Go{en-f-MB3-577}{p.~577}, which assumes that the resultant depends continuously on the forces. In the postscript he replaces this by the condition that the resultant lies inside the angle of the two forces (\Go{en-f-MB3-579}{p.~579}), his Axiom~VII on \Go{en-f-MB3-25}{p.~25}. G.~Darboux showed that one or the other of these two assumptions has to be made, in addition to the grouping of forces in any order, the independence from the position in space, and the ordinary addition of forces along one line. See \href{https://www.numdam.org/item/BSMA_1875__9__281_1/}{\emph{Bull.\ Sci.\ Math.\ Astron.} 9 (1875), 281--288}, pp.~283 and 286--288, where he also mentions the proof in this book.}
\KSym{MB3-118}{p.~118}{What are null planes called now?}{The names null plane and null point were taken from this book, as E.~J.~Routh notes (\href{https://archive.org/details/treatiseonanalyt01routiala}{\emph{Analytical Statics} I, 2nd ed.}, Art.~298). L.~Cremona reports that G.~Giorgini had described the same correspondence of points, planes and lines in a memoir presented in 1828 (\href{https://www.neo-classical-physics.info/uploads/3/4/3/6/34363841/cremona_-_reciprocal_figures.pdf}{\emph{Reciprocal Figures in Graphical Statics}, English translation}, p.~35). The axes of zero moment form what J.~Pl\"ucker called a linear complex of lines. In the letters of \Go{en-f-MB3-92}{p.~92} its equation is \(FL+GM+HN+(gH-hG)A+(hF-fH)B+(fG-gF)C=0\) for rectangular axes, and it is linear in the six coordinates \(F,G,H,gH-hG,hF-fH,fG-gF\) of the line. F.~Klein makes this connection and refers to \S~84 of this book (\href{https://doi.org/10.1007/BF01455075}{\emph{Math.\ Ann.} 4 (1871), 403--415}, \href{https://www.neo-classical-physics.info/uploads/3/0/6/5/3065888/klein_-_line_geom_rigid_bodies.pdf}{English translation}, pp.~2--3).}
\KSym{MB3-142}{p.~142}{Six lines in involution}{Six lines along which forces can balance are said to be in involution, a name given by J.~J.~Sylvester in 1861. He quotes the result that the sixth lines through a point \(M\) fill a plane and supplies the construction that is missing here. Four of the five given lines have in general two common transversals, and the line through \(M\) that meets both of them lies in the plane (\emph{C.~R.\ Acad.\ Sci.\ Paris} 52 (1861), 741--745, \href{https://rcin.org.pl/impan//Content/115321/PDF/WA35_139769_11371-2_Art39.pdf}{\emph{Mathematical Papers} II, no.~39}, pp.~237--238). The same condition decides when two bodies joined by six bars, as on \Go{en-f-MB3-358}{p.~358}, can still move by an infinitesimal amount. In robotics these are the singular positions of the Gough--Stewart platform (M.~Coste and S.~Moussa, \href{https://doi.org/10.1137/19M1253277}{\emph{SIAM J.\ Appl.\ Algebra Geom.} 4 (2020), 401--421}, \href{https://arxiv.org/abs/1904.01837}{arXiv}, p.~2). For special choices of the end points the motion can be finite, and examples are given by M.~Gallet, G.~Nawratil and J.~Schicho (\href{https://doi.org/10.1007/s00022-014-0243-1}{\emph{J.~Geom.} 106 (2015), 211--228}, \href{https://arxiv.org/abs/1404.2149}{arXiv}, pp.~2--3).}
\Subhead{Centers and positions of equilibrium}
\KSym{MB3-174}{p.~174}{The point common to the circles}{The theorem on three circles in \emph{a}) is now called \href{https://mathworld.wolfram.com/MiquelsTheorem.html}{Miquel's theorem}. A.~Miquel published it with a proof in October 1838, a year after this book, together with the theorem that the circumcircles of the four triangles formed by four lines have a common point (\href{https://www.numdam.org/item/JMPA_1838_1_3__485_0/}{\emph{J.~Math.\ Pures Appl.} 3 (1838), 485--487}, p.~486). The general figure of \S\S~118 and 119 has a short description in complex numbers. Take \(Z\) as the origin. The circle belonging to a point \(A\) then has the center \(cA\), where \(c\) is a fixed number with real part \(\frac12\), and any two such circles meet again on the line joining their points.}
\KSym{MB3-198}{p.~198}{Four positions, but not every position}{In general a body is in equilibrium in exactly four positions, apart from translations. Let \(T\) be the symmetric table of the nine sums \(\sum xX,\sum xY,\ldots\) at equilibrium. After a turn \(R\) there is equilibrium again exactly when \(RT\) is symmetric, and then \((RT)^2=T^2\). If the three eigenvalues of \(T\) have different absolute values, it follows that \(R\) is the identity or a half-turn about one of three perpendicular axes. A half-turn is the case excepted on \Go{en-f-MB3-193}{p.~193} and \Go{en-f-MB3-196}{p.~196}, so these displacements do not yield the axes of equilibrium used in the argument. The number four was found by D.~A.~da~Silva in a memoir published in 1851 and again by G.~Darboux in 1877 (C.~Florentino, \href{https://www.cim.pt/magazines/bulletin/2/article/17/pdf}{\emph{CIM Bulletin} 40 (2018)}, pp.~13--14, and E.~J.~Routh, \href{https://archive.org/details/treatiseonanalyt02routiala}{\emph{Analytical Statics} II}, pp.~307, 318--320).}
\KSym{MB3-223}{p.~223}{Two points on the resultant}{F.~Minding, whose papers are cited on \Go{en-f-MB3-6}{p.~6}, proved a theorem that explains the two points and the two axes. Whenever the body is turned so that the forces have a single resultant, the line of that resultant meets two conics fixed in the body, an ellipse and a hyperbola. They lie in perpendicular planes, and each passes through the foci of the other. The two points here are the intersections with these conics, and the two axes are the tangents to the conics at these points. The central plane is perpendicular to the planes of both conics and passes through their common center. This center is in general not the central point of \Go{en-f-MB3-218}{p.~218}. For the theorem see E.~J.~Routh, \href{https://archive.org/details/treatiseonanalyt02routiala}{\emph{Analytical Statics} II}, pp.~307, 338, and P.~Appell, \href{https://archive.org/details/traitdemcani01appeuoft}{\emph{Trait\'e de m\'ecanique rationnelle} I, 2nd ed.\ (1902)}, p.~155.}
\Subhead{Stability and least squares}
\KSym{MB3-251}{p.~251}{A sum that became the virial}{The sum \(\sum(xX+yY+zZ)\) was studied by F.~Schweins in 1849 under the name \emph{Fliehmoment} (\href{https://doi.org/10.1515/crll.1849.38.77}{\emph{J.~reine angew.\ Math.} 38 (1849), 77--88}). R.~Clausius introduced it into the theory of heat in 1870, and there half of the sum with the opposite sign is called the virial. A.~Voss lists these papers and refers back to the present book (\emph{Encyklop\"adie der mathematischen Wissenschaften} IV~1, no.~48, note~311, \href{https://www.neo-classical-physics.info/uploads/3/4/3/6/34363841/voss_-_rational_mechanics.pdf}{English translation}, p.~75). Of the four positions of equilibrium described in the note to \Go{en-f-MB3-198}{p.~198}, the sum is greatest at one and least at another. The equilibrium is stable for every axis at the first and unstable for every axis at the second. At the other two it is stable for some axes and unstable for others.}
\KSym{MB3-266}{p.~266}{The best fit of two sets of points}{In a position of equilibrium the points \(A\) and the points \(F\) have the same center of gravity. If this is taken as the origin, the sum of squares differs from \(-2\sum(\xi x+\eta y+\zeta z)\) by a constant, and one looks for the turn that makes the sum in parentheses greatest. The same question for directions instead of points is called Wahba's problem, after G.~Wahba, who posed it for the attitude of a satellite (\href{https://doi.org/10.1137/1007077}{\emph{SIAM Rev.} 7 (1965), 409}). In general there are again four turns at which the sum of squares is stationary, a minimum, a maximum and two saddle points. M.~Izadi proves this for the case in which an exact fit exists (\href{https://arxiv.org/abs/1510.05294}{\emph{Stable Estimation of Rigid Body Motion Using Geometric Mechanics}}, 2015, pp.~56--59).}
\Subhead{Rigid and movable figures}
\KSym{MB3-363}{p.~363}{Do the edges determine a polyhedron?}{The count shows that the number of edges is the right one. It leaves open whether the equations are independent of one another. This was proved by M.~Adrian-Himmelmann, B.~Schulze and M.~Winter for every type of convex polyhedron in general position. If the edges keep their lengths and the faces stay plane, while the angles of the faces may change, the polyhedron moves only as a whole (\href{https://doi.org/10.1093/imrn/rnag055}{\emph{Int.\ Math.\ Res.\ Not.} 2026, no.~7, rnag055}, \href{https://arxiv.org/abs/2505.00874}{arXiv}, Theorem~1.2). Exceptions such as the prism exist in other shapes too, and the authors show moving examples of a cube, a zonotope and a cuboctahedron. For polyhedra bounded by triangles they refer to H.~Gluck for the general case and to R.~Bricard and R.~Connelly for flexible examples (p.~2).}
\KSym{MB3-364}{p.~364}{When is the count sufficient?}{If no bar is to be superfluous, the condition \(2e-k=3\) is necessary, but it does not guarantee rigidity. Join four points by all six bars and add a chain of three bars between two of them. Then \(e=6\) and \(k=9\), yet the chain can move. For points in general position \(k=2e-3\) bars fix the figure exactly when no set of \(e'\ge2\) points has more than \(2e'-3\) bars among them. This theorem carries the names of H.~Pollaczek-Geiringer (1927) and G.~Laman (1970), see B.~Jackson and T.~Jord\'an, \href{https://doi.org/10.1016/j.jctb.2004.11.002}{\emph{J.~Combin.\ Theory Ser.~B} 94 (2005), 1--29}, p.~4, and K.~Kim and J.~M.~Schwarz, \href{https://arxiv.org/abs/2410.00317}{arXiv:2410.00317}, Theorem~III.1. In space the corresponding conditions with \(3e'-6\) are not sufficient. An example consists of two groups of five points that share two points not joined by a bar, with all other pairs in each group joined, since the groups can turn about the line through the shared points.}
\KSym{MB3-372}{p.~372}{Infinitesimal mobility and projection}{A framework without infinitesimal mobility is now called infinitesimally rigid. J.~C.~Maxwell also connected a lower order of stiffness with a greatest or least length of one of the bars, and he stated the numbers \(2e-3\) and \(3e-6\) for the bars needed in general (\href{https://doi.org/10.1080/14786446408643668}{\emph{Philos.\ Mag.} 27 (1864), 294--299}, \href{https://archive.org/details/scientificpapers01maxw}{\emph{Scientific Papers} I}, p.~599). In the example on \Go{en-f-MB3-376}{p.~376}, two triangles joined by three bars can move when the bars meet in one point. Such a condition survives a collineation of the plane. This holds for frameworks in general, as W.~J.~M.~Rankine noticed in 1863 and H.~Liebmann and R.~Sauer proved. See I.~Izmestiev, \href{https://doi.org/10.1007/s10711-008-9339-9}{\emph{Geom.\ Dedicata} 140 (2009), 183--203}, \href{https://arxiv.org/abs/0804.2694}{arXiv}, pp.~1--2, 17--18.}
\Subhead{Strings}
\KSym{MB3-430}{p.~430}{The string and the moving point}{P.~Appell takes over the main theorems of this chapter in his \emph{Trait\'e de m\'ecanique rationnelle} and cites it (\href{https://archive.org/details/traitdemcani01appeuoft}{vol.~I, 2nd ed.\ (1902)}, pp.~205--206, 365--366). If the tension \(T\) and the speed \(v\) are proportional, the string in equilibrium under a force \(P\) per unit of length has the shape of the path of a point under the opposite force proportional to \(PT\). The integral \(\int T\,ds\) on \Go{en-f-MB3-443}{p.~443} then corresponds to \(\int v\,ds\) in the principle of least action. Appell says of \(\int T\,ds\) that it is in general a maximum or a minimum and that its variation is zero in every case. Only the second statement holds without exception.}
\KSym{MB3-448}{p.~448}{Two, one or no catenaries}{The integral \(\int y\,ds\), multiplied by \(2\pi\), is the area of the surface that the curve describes when it turns about \(CD\). The question is therefore that of a minimal surface of revolution between two equal circles. The upper catenary gives a stable surface and the lower one an unstable one (J.~Hoppe and P.~Moosavi, \href{https://doi.org/10.1007/s11040-022-09437-2}{\emph{Math.\ Phys.\ Anal.\ Geom.} 25 (2022), 28}, \href{https://arxiv.org/abs/2012.12217}{arXiv}, pp.~2, 5--7). They report that L.~Lindel\"of found the limiting case also for unequal circles, where the tangents at the two end points meet on the axis (\href{https://doi.org/10.1007/BF01443920}{\emph{Math.\ Ann.} 2 (1869), 160--166}). Here this is the case in which the line \(FA\) touches the catenary at \(A\). Even when two catenaries exist, the upper one need not give the least value of all. For \(FE<0.9475\,AB\) the broken line that runs from \(A\) straight down to \(CD\), along \(CD\), and straight up to \(B\) gives a smaller one.}
\KSym{MB3-478}{p.~478}{The elastic line in space}{The string of this section resists bending and does not resist twisting, since the moment about its own tangent is zero (\Go{en-f-MB3-475}{p.~475}). A.~E.~H.~Love describes how a twisting couple was added to the theory by J.~Binet, S.-D.~Poisson, A.~de~Saint-Venant and G.~Kirchhoff (\href{https://archive.org/details/cu31924001080542}{\emph{Mathematical Theory of Elasticity}, 2nd ed.\ (1906)}, p.~23). Without it the curves are those for which the integral of the squared curvature is stationary at given length. The law (\emph{b}), by which the squared curvature is a linear function of the squared distance from the axis, is a special case of formula~(5) of T.~Ivey and D.~Singer for curves with twisting (\href{https://doi.org/10.1112/S0024611599011983}{\emph{Proc.\ London Math.\ Soc.} 79 (1999), 429--450}, \href{https://arxiv.org/abs/math/9901131}{arXiv}, p.~3). Another consequence of the equations here is that the squared curvature multiplied by the torsion is constant along the curve. See A.~J.~Brizard and D.~Pfefferl\'e, \href{https://arxiv.org/abs/1807.04696}{arXiv:1807.04696}, eq.~(8).}
\Subhead{The papers}
\KSym{MB3-566}{p.~566}{The conditions for collineation}{The missing conditions follow from the principle of virtual velocities. In an infinitesimal collineation of the plane the point \((x,y)\) can also move by \((px+qy)x\) and \((px+qy)y\) with small constants \(p,q\), besides the affine displacements. This adds \(\sum x(xX+yY)=0\) and \(\sum y(xX+yY)=0\) to the six conditions on \Go{en-f-MB3-560}{p.~560}, which makes eight. In space the three equations \(\sum x(xX+yY+zZ)=0\), \(\sum y(xX+yY+zZ)=0\) and \(\sum z(xX+yY+zZ)=0\) join the twelve on \Go{en-f-MB3-564}{p.~564}, which makes fifteen. These are the numbers of constants in a collineation of the plane and of space. The new equations are of the second degree in the coordinates, as M\"obius says.}
\KSym{MB3-569}{p.~569}{All principal lines of two fixed lines}{Keep the lines \(p\) and \(q\) and change the ratio of the two forces. By the theorem of Schweins on \Go{en-f-MB3-570}{p.~570} the principal line always meets the common perpendicular of \(p\) and \(q\) at a right angle. All these principal lines form a cubic surface. With the common perpendicular as the \(z\) axis, the middle of the shortest distance as the origin and the \(x\) axis halfway between the two directions, its equation is \(z(x^2+y^2)=mxy\) with a constant \(m\). R.~S.~Ball calls the surface the cylindroid and says that G.~Battaglini obtained it in 1869 in this way from two forces of varying ratio on two given lines (\href{https://archive.org/details/theoryscrews00ballrich}{\emph{A Treatise on the Theory of Screws}}, pp.~19--20).}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX, VOLUME III \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\providecommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Julian Lowell Coolidge, \emph{A Treatise on the Circle and the Sphere} (Oxford: Clarendon Press, 1916).\enspace\href{https://archive.org/details/treatiseoncircle00cooluoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-44}{44}, \Go{g-54}{54}, \Go{g-55}{55}}
\GRef{2}{Luigi Cremona, \emph{Elements of Projective Geometry}, translated by Charles Leudesdorf (Oxford: Clarendon Press, 1885).\enspace\href{https://archive.org/details/elementsofprojec00cremuoft}{\sffamily\footnotesize [Online]}}{\Go{g-12}{12}}
\GRef{3}{A.~F.~Möbius, On a special kind of dual relationship between figures in space, translated by D.~H.~Delphenich.\enspace\href{https://www.neo-classical-physics.info/uploads/3/4/3/6/34363841/moebius_-_dual_figures_in_space.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-14}{14}}
\GRef{4}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~I, translated by Earle Raymond Hedrick. Boston: Ginn, 1904.\enspace\href{https://archive.org/details/courseinmathemat03gouruoft}{\sffamily\footnotesize [Online]}}{\Go{g-64}{64}}
\GRef{5}{A.~F.~Möbius, On the Barycentric Calculus, extracts translated by J.~P.~Kormes, in D.~E.~Smith (ed.), \emph{A Source Book in Mathematics} (New York: McGraw-Hill, 1929), pp.~670--676.\enspace\href{https://archive.org/details/sourcebookinmath1929smit/page/670/mode/2up}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-4}{4}, \Go{g-13}{13}, \Go{g-19}{19}, \Go{g-31}{31}}
\GRef{6}{Horace Lamb, \emph{Hydrodynamics}, fourth edition (Cambridge: University Press, 1916).}{\Go{g-35}{35}, \Go{g-36}{36}, \Go{g-53}{53}}
\GRef{7}{A.~F.~Möbius, On Higher Space, extracts translated by Henry P.~Manning, in D.~E.~Smith (ed.), \emph{A Source Book in Mathematics} (New York: McGraw-Hill, 1929), pp.~525--526.\enspace\href{https://archive.org/details/sourcebookinmath1929smit/page/524/mode/2up}{\sffamily\footnotesize [Online]}}{\Go{g-7}{7}, \Go{g-11}{11}}
\GRef{8}{Theodor Reye, \emph{Lectures on the Geometry of Position}, part~I, translated by Thomas F.~Holgate (New York: Macmillan, 1898). The projective geometry of von~Staudt, taught to engineers; its words are those of the generation after Steiner.\enspace\href{https://archive.org/details/lectgeomposition00reyerich}{\sffamily\footnotesize [Online]}}{\Go{g-15}{15}, \Go{g-25}{25}}
\GRef{9}{George Salmon, \emph{A Treatise on the Analytic Geometry of Three Dimensions}, fourth edition (Dublin: Hodges, Figgis, 1882).\enspace\href{https://archive.org/details/treatiseanalytic00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-22}{22}, \Go{g-42}{42}}
\GRef{10}{Oswald Veblen and John Wesley Young, \emph{Projective Geometry}, volume~I (Boston: Ginn, 1910).\enspace\href{https://archive.org/details/projectivegeomet01vebluoft}{\sffamily\footnotesize [Online]}}{\Go{g-13}{13}, \Go{g-21}{21}, \Go{g-26}{26}, \Go{g-46}{46}}
\GRef{11}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-15}{15}, \Go{g-65}{65}}

\Volume{IV}{2}\bookmark[dest=Moebius-IV.glossary,level=1]{Volume IV}\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX, VOLUME IV \quad / \quad 1}{Glossary}
\noindent Möbius wrote in German, and four of the papers here in Latin. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\providecommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\providecommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{The barycentric calculus and its coordinates}
\TermRow{1}{barycentrischer Calcul; barycentrische Calcul; barycentrischen Calcul}{barycentric calculus}{MB4-706}{p.~706. \Go{ref-3}{[3] Kormes}, p.~671. Calculation with points that carry coefficients, like weights with their center of gravity.}
\TermRow{2}{Schwerpunct; Schwerpunkt}{center of gravity}{MB4-4}{p.~4. \Go{ref-3}{[3] Kormes}, p.~671 (\emph{centroid}); \Go{ref-1}{[1] Coolidge}, p.~21 (\emph{centre of gravity}). The coefficients may be negative. When their sum is zero the center lies at infinity or there is none.}
\TermRow{3}{Coefficient; Coefficienten; Coëfficient; Coëfficienten}{coefficient}{MB4-12}{p.~12. \Go{ref-3}{[3] Kormes}, p.~671. Of a point: its weight. Only the ratios matter.}
\TermRow{4}{Ausdruck; Ausdrücke}{expression}{MB4-8}{p.~8. A sum of points with coefficients that represents a point, a line or a surface. It is no equation.}
\TermRow{5}{unendlich entfernt; unendlich entfernte}{infinitely distant, at infinity}{MB4-487}{p.~487. \Go{ref-3}{[3] Kormes}, p.~671}
\TermRow{6}{Strecke; Strecken}{directed segment; segment}{MB4-68}{p.~68. A line of given length and direction, in the sense of Grassmann, in the papers that say so; elsewhere a segment.}
\TermRow{7}{geometrische Addition; geometrische Summe}{geometric addition, geometric sum}{MB4-629}{p.~629. The addition of segments with their directions, today of vectors.}
\TermRow{8}{associatives Princip; associativen Princips}{associative principle}{MB4-727}{p.~727. The word is Hamilton’s.}
\TermRow{9}{geometrisches Product; geometrische Product; geometrischen Producte}{geometric product}{MB4-664}{p.~664. Of two segments: the parallelogram that they span, with a sign.}
\TermRow{10}{projectives Product; projective Product; projectiven Producte}{projective product}{MB4-679}{p.~679. Of two segments: the length of one times the projection of the other upon it. Today the scalar product.}
\TermRow{11}{Repräsentant; Repräsentanten; Repräsentante}{representative}{MB4-672}{p.~672. Of an area: the segment at right angles to it whose length is its measure.}
\Subhead{Relationships of figures}
\TermRow{12}{Verwandtschaft; Verwandtschaften; verwandt}{relationship; related}{MB4-435}{p.~435. A correspondence between two figures, each point of the one belonging to a point of the other. The word for what later became a transformation. \emph{Relation} is a relation between the parts of one figure.}
\TermRow{13}{Relation; Relationen}{relation}{MB4-9}{p.~9. Between quantities or parts of one figure.}
\TermRow{14}{gleich und ähnlich}{equal and similar}{MB4-20}{p.~20. \Go{ref-6}{[6] Manning}, p.~525. All distances agree. Two such solids need not be brought to coincide by a motion, and he keeps this apart from congruence.}
\TermRow{15}{Gleichheit}{equality}{MB4-24}{p.~24. The relationship of figures whose corresponding parts have equal areas or volumes.}
\TermRow{16}{Aehnlichkeit}{similarity}{MB4-59}{p.~59}
\TermRow{17}{Congruenz; congruent}{congruence, congruent}{MB4-324}{p.~324. The figures can be brought to coincide.}
\TermRow{18}{Coincidenz; coincidiren}{coincidence, coincide}{MB4-539}{p.~539. \Go{ref-6}{[6] Manning}, p.~526}
\TermRow{19}{Affinität; affin}{affinity, affine}{MB4-567}{p.~567. \Go{ref-2}{[2] Cremona}, p.~18. The word is Euler’s. Parallel lines remain parallel.}
\TermRow{20}{Collineation; Collineationsverwandtschaft; collinear}{collineation, relationship of collineation; collinear}{MB4-541}{p.~541. \Go{ref-3}{[3] Kormes}, p.~674; \Go{ref-10}{[10] Veblen and Young}, p.~71. Points on a line go over into points on a line. The word is his, of 1827.}
\TermRow{21}{Kreisverwandtschaft}{circular transformation; related by a circular transformation}{MB4-723}{p.~723. \Go{ref-1}{[1] Coolidge}, p.~11; \Go{ref-9}{[9] Reye}, p.~208. Circles go over into circles. Today a Möbius transformation, or its product with a reflection.}
\TermRow{22}{Elementarverwandtschaft}{elementary relationship; elementarily related}{MB4-728}{p.~728. \Go{ref-7}{[7] Moore}, p.~337. To every infinitely small part of the one figure belongs an infinitely small part of the other, neighbors to neighbors. Today such surfaces are called homeomorphic.}
\Subhead{Ratios and nets}
\TermRow{23}{Doppelschnittsverhältniss; Doppelschnittsverhältnisse; Doppelschnittsverhältnissen}{cross-ratio}{MB4-710}{p.~710. \Go{ref-3}{[3] Kormes}, p.~675 (\emph{anharmonic ratio}); \Go{ref-11}{[11] Whittaker and Watson}, p.~531. His word of 1827, literally \emph{double division ratio}. Later he says \emph{Doppelverhältniss}.}
\TermRow{24}{Doppelverhältniss; Doppelverhältnisse}{cross-ratio}{MB4-546}{p.~546. \Go{ref-11}{[11] Whittaker and Watson}, p.~531; \Go{ref-9}{[9] Reye}, p.~65}
\TermRow{25}{Exponent; Exponenten}{exponent}{MB4-130}{p.~130. Of a ratio: its value, the quotient of its terms. The word was usual at the time.}
\TermRow{26}{harmonisch}{harmonic, harmonically}{MB4-708}{p.~708. \Go{ref-1}{[1] Coolidge}, p.~9. A cross-ratio of \(-1\).}
\TermRow{27}{geometrisches Netz; Netz; Netze}{net}{MB4-451}{p.~451. \Go{ref-3}{[3] Kormes}, p.~674. Of points: built up from four points in the plane by drawing lines and taking intersections, again and again. Of a polyhedron: its picture in the plane.}
\Subhead{Lines, surfaces, contact}
\TermRow{28}{Gerade; gerade Linie}{straight line}{MB4-4}{p.~4. Often the segment between two points.}
\TermRow{29}{Linie; Linien}{line; curve}{MB4-4}{p.~4. Straight or curved. Of the third order: all that one equation represents, which can consist of several curves.}
\TermRow{30}{Durchschnitt; Durchschnittslinie}{intersection, point of intersection}{MB4-58}{p.~58}
\TermRow{31}{Berührung}{contact, point of contact}{MB4-120}{p.~120. \Go{ref-10}{[10] Veblen and Young}, p.~112}
\TermRow{32}{Spitze; Spitzen}{cusp; vertex, point}{MB4-118}{p.~118. \Go{ref-1}{[1] Coolidge}, p.~204. Of a curve; of a pyramid or a triangle it is a vertex.}
\TermRow{33}{Knoten}{node}{MB4-5}{p.~5. A point where a curve crosses itself. In astronomy the points where an orbit meets the plane of reference.}
\TermRow{34}{Krümmungsebene}{osculating plane}{MB4-49}{p.~49. \Go{ref-1}{[1] Coolidge}, p.~159}
\TermRow{35}{Kegelschnitt; Kegelschnitte}{conic, conic section}{MB4-10}{p.~10. \Go{ref-10}{[10] Veblen and Young}, p.~36}
\TermRow{36}{Durchmesser}{diameter}{MB4-8}{p.~8. Also the line through the midpoints of parallel chords.}
\TermRow{37}{Ordnung}{order}{MB4-21}{p.~21. Of a line, a surface, an involution, a basis.}
\TermRow{38}{Gattung; Art; Arten}{genus; species}{MB4-4}{p.~4. In the classification of lines of the third order: \emph{Gattung} by collineation, \emph{Art} by affinity. The genus of a surface is another thing.}
\TermRow{39}{Polare; Pol}{polar, pole}{MB4-89}{p.~89. \Go{ref-10}{[10] Veblen and Young}, p.~52 (\emph{pole and polar})}
\TermRow{40}{Potenz}{power}{MB4-5}{p.~5. \Go{ref-1}{[1] Coolidge}, p.~13 (\emph{power of}). Of a point with respect to a circle, and of a number.}
\TermRow{41}{imaginärer Kreis; imaginäre Kreise}{imaginary circle}{MB4-726}{p.~726. \Go{ref-1}{[1] Coolidge}, p.~195. With a real center and a negative square of the radius.}
\TermRow{42}{conjugirte Kreise; conjugirt}{conjugate circles, conjugate}{MB4-726}{p.~726}
\TermRow{43}{Flächeninhalt; Inhalt}{area; volume}{MB4-8}{p.~8. \Go{ref-3}{[3] Kormes}, p.~672. With a sign that depends on the order of the letters.}
\TermRow{44}{Vieleck; Vielecke}{polygon}{MB4-49}{p.~49. Its sides may cross.}
\TermRow{45}{Polyëder; Polyeder}{polyhedron}{MB4-670}{p.~670}
\TermRow{46}{möglich; unmöglich}{real; imaginary}{MB4-3}{p.~3. Of roots, factors and values, as was usual at the time. In other places possible and impossible.}
\Subhead{The sphere}
\TermRow{47}{Sphärik}{spherical geometry}{MB4-721}{p.~721}
\TermRow{48}{sphärisches Dreieck; sphärische Dreieck}{spherical triangle}{MB4-87}{p.~87. \Go{ref-9}{[9] Reye}, p.~205}
\TermRow{49}{reciprok; reciproke; reciproken}{reciprocal}{MB4-481}{p.~481}
\Subhead{Involution and symmetry}
\TermRow{50}{Involution; Involutionen}{involution, involutory}{MB4-724}{p.~724. \Go{ref-1}{[1] Coolidge}, p.~12. First of pairs of points, then also of points in cycles of three, four and more.}
\TermRow{51}{Longimetrie; Planimetrie}{geometry of the line, plane geometry}{MB4-723}{p.~723}
\TermRow{52}{Quaternion; Quaternionen}{quaternion}{MB4-724}{p.~724. A quantity that depends on four points. In the paper on Hamilton’s quaternions the word has Hamilton’s sense.}
\TermRow{53}{Ternion; Ternionen}{ternion; triple}{MB4-552}{p.~552. Three letters or points in a fixed order.}
\TermRow{54}{Richtung; Sinn}{direction; sense}{MB4-4}{p.~4. \Go{ref-9}{[9] Reye}, p.~14}
\TermRow{55}{symmetrisch; Symmetrie}{symmetric, symmetry}{MB4-132}{p.~132. \Go{ref-1}{[1] Coolidge}, p.~22. A figure is symmetric when it is equal and similar to itself in more than one way.}
\TermRow{56}{regulär; reguläre; regulären}{regular}{MB4-49}{p.~49. \Go{ref-4}{[4] Lamb}, p.~164}
\TermRow{57}{Axe; Axen}{axis}{MB4-6}{p.~6}
\TermRow{58}{binär; quaternär; quaternäre}{binary, ternary, quaternary, quinary}{MB4-724}{p.~724. Of order two, three, four, five.}
\TermRow{59}{Hauptaxe; Hauptaxen}{principal axis}{MB4-68}{p.~68. \Go{ref-9}{[9] Reye}, p.~193 (\emph{principal axes})}
\TermRow{60}{Tetraeder; Tetraëder}{tetrahedron, hexahedron, octahedron, dodecahedron, icosahedron}{MB4-669}{p.~669. \Go{ref-10}{[10] Veblen and Young}, p.~37. The hexahedron is the cube.}
\Subhead{Polyhedra and surfaces}
\TermRow{61}{Gesetz der Kanten; Kantengesetz}{law of edges}{MB4-670}{p.~670. The faces can be run round so that every common edge is run through twice, in opposite directions. Today the condition that the surface is orientable.}
\TermRow{62}{einseitig; einseitige}{one-sided, two-sided}{MB4-10}{p.~10}
\TermRow{63}{Trigonalpolyëder; Trigonalpolyeder}{polyhedron with triangular faces}{MB4-671}{p.~671}
\TermRow{64}{Kante; Seite; Ecke}{edge; side; vertex}{MB4-7}{p.~7. He keeps \emph{Kante}, the edge, apart from \emph{Seite}, one of the two sides of a surface.}
\TermRow{65}{Grundform; Grundformen}{fundamental form}{MB4-185}{p.~185}
\TermRow{66}{Perimeter}{perimeter}{MB4-21}{p.~21. The boundary itself, with its sense, and not its length.}
\Subhead{Statics}
\TermRow{67}{Breite}{arm}{MB4-9}{p.~9. Of a couple: the distance of its two lines. In astronomy the latitude.}
\Subhead{Celestial mechanics and astronomy}
\TermRow{68}{beschleunigende Kraft; beschleunigenden Kraft; beschleunigende Kräfte}{accelerating force}{MB4-8}{p.~8. The acceleration; the \emph{bewegende Kraft}, moving force, is mass times acceleration.}
\TermRow{69}{bewegende Kraft}{moving force}{MB4-103}{p.~103}
\TermRow{70}{Geschwindigkeit}{velocity; rate of change}{MB4-4}{p.~4. Also of a quantity that is no path: the rate at which it changes.}
\TermRow{71}{Epicykel; epicyklisch; epicyklische}{epicycle, epicyclic}{MB4-4}{p.~4}
\TermRow{72}{Anomalie}{anomaly}{MB4-10}{p.~10. \Go{ref-5}{[5] Loomis}, p.~108}
\TermRow{73}{Mittelpunctsgleichung; Mittelpunktsgleichung}{equation of the center}{MB4-13}{p.~13. \Go{ref-5}{[5] Loomis}, p.~108. The difference between true and mean anomaly.}
\TermRow{74}{Ungleichheit; Ungleichheiten}{inequality}{MB4-4}{p.~4. A periodic departure from uniform motion.}
\TermRow{75}{Störung; Störungen; störende Kraft; störenden Kraft}{perturbation; disturbing force}{MB4-5}{p.~5}
\TermRow{76}{Evection; Variation; jährliche Gleichung}{evection, variation, annual equation}{MB4-5}{p.~5. The three greatest inequalities of the Moon.}
\TermRow{77}{Säcularstörungen}{secular perturbations}{MB4-15}{p.~15}
\TermRow{78}{Knotenlinie; aufsteigenden Knotens}{line of nodes, ascending node}{MB4-14}{p.~14}
\TermRow{79}{Perihelium; Perihel; Perigäum}{perihelion, perigee}{MB4-79}{p.~79}
\TermRow{80}{Umlaufszeit}{period of revolution}{MB4-10}{p.~10}
\TermRow{81}{Polhöhe}{altitude of the pole}{MB4-435}{p.~435. It equals the latitude of the place.}
\TermRow{82}{Stundenwinkel}{hour angle}{MB4-435}{p.~435}
\TermRow{83}{Mittagsfernrohr}{transit telescope, transit instrument}{MB4-443}{p.~443}
\TermRow{84}{Meile; Meilen}{German mile}{MB4-29}{p.~29. About 7.5 kilometers.}
\TermRow{85}{perturbatio; perturbationes; perturbationum}{perturbation}{MB4-6}{p.~6}
\TermRow{86}{anomalia}{anomaly}{MB4-335}{p.~335. \Go{ref-5}{[5] Loomis}, p.~108}
\TermRow{87}{occultatio; occultationes; occultationum}{occultation}{MB4-343}{p.~343. The covering of a star by a planet.}
\TermRow{88}{azimuthum; azimuthi}{azimuth}{MB4-417}{p.~417. Counted from the south.}
\TermRow{89}{elevatio poli; elevationem poli}{altitude of the pole}{MB4-421}{p.~421}
\TermRow{90}{angulus parallacticus}{parallactic angle}{MB4-421}{p.~421}
\Subhead{Optics, series, numbers}
\TermRow{91}{Element; Elemente}{element}{MB4-4}{p.~4. Of a continued fraction, of a system of lenses, of an orbit.}
\TermRow{92}{Linse; Linsen; Linsenglas; Linsengläser; Linsengläsern}{lens}{MB4-477}{p.~477}
\TermRow{93}{Brennweite; Brennpunkt}{focal length, focal point}{MB4-77}{p.~77}
\TermRow{94}{Brennlinie; Brennlinien}{focal line}{MB4-576}{p.~576}
\TermRow{95}{Hauptstrahl}{chief ray}{MB4-497}{p.~497}
\TermRow{96}{Strahlenbündel}{pencil of rays}{MB4-569}{p.~569}
\TermRow{97}{Knotenpunct; Knotenpunkten}{nodal point}{MB4-490}{p.~490}
\TermRow{98}{Brechungsverhältniss}{ratio of refraction}{MB4-544}{p.~544}
\TermRow{99}{Umkehrung der Reihen; Umkehrung}{inversion of series}{MB4-500}{p.~500. \Go{ref-8}{[8] Pengelley}, p.~1. The paper of 1832 has the function that Mertens later called \(\mu(m)\).}
\TermRow{100}{Variation mit Wiederholung; Variationen mit Wiederholungen; Variationen mit Wiederholung}{arrangement with repetition}{MB4-593}{p.~593. \Go{ref-8}{[8] Pengelley}, p.~4 (\emph{variations with repetition})}
\TermRow{101}{Factorentafel}{table of factors}{MB4-613}{p.~613}
\TermRow{102}{Tonleiter; Quintencirkel; Terz}{scale, circle of fifths, third}{MB4-637}{p.~637}
\TermRow{103}{Sterblichkeitstabelle; Sterblichkeitstafel}{mortality table}{MB4-649}{p.~649}
\TermRow{104}{Prämie; Reservefonds; Rente}{premium, reserve fund, annuity}{MB4-647}{p.~647}
\Subhead{The form of the text}
\TermRow{105}{Zusatz; Zusätze; Zus}{Addition}{MB4-10}{p.~10. A paragraph that adds examples, remarks or consequences.}
\TermRow{106}{Lehrsatz}{theorem}{MB4-34}{p.~34}
\TermRow{107}{Aufgabe; Aufgaben}{problem}{MB4-8}{p.~8}
\TermRow{108}{folglich u. s. w}{hence, etc.}{MB4-34}{p.~34. He breaks off a proof whose end is plain.}
\TermRow{109}{Nachlass}{papers left by Möbius}{MB4-387}{p.~387}
\TermRow{110}{A. d. H}{Ed.}{MB4-78}{p.~78. \emph{Anmerkung des Herausgebers}, a note of the editor.}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX, VOLUME IV \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in this volume or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each piece; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here.  A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{The mechanics of the heavens}
\KSym{MB4-19}{p.~19}{\(AB\equiv A'B'\)}{The two segments have the same length and the same direction. The sign has nothing to do with congruence of numbers or figures.}
\KSym{MB4-24}{p.~24}{\(A_0,\ A_1,\ A_2,\ \ldots\)}{The places of the moving point \(A\) at the instants \(T_0,T_1,T_2,\ldots\). They are not different points.}
\KSym{MB4-30}{p.~30}{\(m\)}{The infinitely large number of equal elements of time in a unit of time, so that \(m.A_0A_1\) is a velocity. From \Go{en-f-MB4-104}{p.~104} \(m\) is mostly a mass.}
\KSym{MB4-32}{p.~32}{\(x',\ y',\ z'\)}{The rates of change of \(x,y,z\) with time, today \(\dot x,\dot y,\dot z\). On \Go{en-f-MB4-47}{p.~47} \(y''\) is the rate of change of \(y'\). In the theory of perturbations a stroke marks the disturbing body.}
\KSym{MB4-36}{p.~36}{\(2U\)}{The time of a whole revolution in a circle. From \Go{en-f-MB4-80}{p.~80} \(U\) itself is the whole period of a planet.}
\KSym{MB4-37}{p.~37}{\(44''8\)}{44.8 seconds of arc. The mark for the seconds stands in the place of the decimal point. Elsewhere the point stands at half height, as in \(30\cdot213\).}
\KSym{MB4-65}{p.~65}{\(T,\ V\)}{The force along the radius, positive outward, and the force at right angles to it in the plane of the motion. \(W\) is added on \Go{en-f-MB4-74}{p.~74} at right angles to a fixed plane, and on \Go{en-f-MB4-157}{p.~157} at right angles to the plane of the motion.}
\KSym{MB4-72}{p.~72}{\(OAB\)}{The area of the triangle with a sign that depends on the order of the letters. The footnote on this page gives the rule.}
\KSym{MB4-84}{p.~84}{\(\omega,\ l,\ \lambda\)}{The longitude of the perihelion, the true longitude and the mean longitude. The differences \(l-\omega\) and \(\lambda-\omega\) are the true and the mean anomaly.}
\KSym{MB4-89}{p.~89}{\(v,\ E\)}{The true anomaly at the Sun, and the eccentric anomaly at the center of the ellipse.}
\KSym{MB4-98}{p.~98}{\(kk:rr\)}{\(k^{2}/r^{2}\). A square is often written as a double letter, and the colon is a sign of division.}
\KSym{MB4-125}{p.~125}{\(S'A\equiv S'S+SA\)}{The plus sign adds segments with their directions, as one adds vectors today. The sign \(\equiv\) announces this meaning.}
\KSym{MB4-144}{p.~144}{\(\Gamma^{\wedge}F\)}{The angle between the planes \(\Gamma\) and \(F\). The same sign stands between lines, as in \(FG^{\wedge}GH\) on \Go{en-f-MB4-74}{p.~74}.}
\KSym{MB4-163}{p.~163}{\(w\)}{The ratio \(n'^{2}:n^{2}\) of the squares of the mean motions of the Sun and the Moon, about \(\frac{1}{179}\). It multiplies the disturbing forces.}
\KSym{MB4-163}{p.~163}{\(T_1,\ V_1,\ W_1\)}{The forces \(T,V,W\) divided by \(n^{2}a\). The index is no number of a body.}
\KSym{MB4-166}{p.~166}{\(a_{\prime}\)}{The mean distance of the disturbed Moon. The letter \(a\) belongs to an undisturbed motion with the same \(n\). The stroke is set low, and \(a'\) belongs to the Sun.}
\KSym{MB4-268}{p.~268}{\(\mathrm{B}_{i},\ B_{i}\)}{Two sets of coefficients. The upright and the italic letters agree except for \(i=0\), where \(B_0=\mathrm{B}_0-\frac{2}{a'^{3}}\).}
\KSym{MB4-291}{p.~291}{\((0,1)\)}{The function \(-\frac14aa'\mathrm{B}_2\) of the two mean distances \(a,a'\). In \((0,2)\) and \((1,2)\) the numbers name other pairs of planets.}
\Subhead{The Latin papers}
\KSym{MB4-362}{p.~362}{\(\nabla\)}{The greatest distance of the star from the center of the planet, seen from the center of the Earth, at which an observer somewhere on the Earth still sees the star touch the disk. It is no operator.}
\KSym{MB4-393}{p.~393}{\(\mathfrak a,\ \mathfrak b,\ \ldots\ \mathfrak m\)}{The numbers \(\cos\frac12\alpha+i\sin\frac12\alpha\) and so on for the roots \(\alpha,\beta,\ldots,\mu\).}
\KSym{MB4-400}{p.~400}{\(\operatorname{sc}P\)}{Either \(\sin P\) or \(\cos P\), with the same choice throughout an equation. One line stands for two. On \Go{en-f-MB4-411}{p.~411} \(\operatorname{cs}\) means the cosine where \(\operatorname{sc}\) is the sine, and the sine where it is the cosine.}
\Subhead{Lenses and pencils of rays}
\KSym{MB4-480}{p.~480}{\(AB+BA=0\)}{The order of the letters gives the direction of a segment on the axis, and with it the sign.}
\KSym{MB4-481}{p.~481}{\(g_1,\ h_1,\ g_2,\ h_2,\ \ldots\)}{The reciprocals \(g_i\) of the focal lengths and the distances \(h_i\) from one lens to the next.}
\KSym{MB4-482}{p.~482}{\([a,\ b,\ c,\ \ldots]\)}{The polynomial with \([a,b]=ab-1\) and \([a,b,c]=[a,b]c-a\), a continuant with minus signs. Euler's brackets have plus signs (\Go{en-f-MB4-513}{p.~513}).}
\KSym{MB4-483}{p.~483}{\(H_i,\ L_i,\ M_i,\ N_i\)}{The numbers of a system of lenses. The indices are shifted, and \(H_n,L_n,M_{n+1},N_{n+1}\) belong together.}
\KSym{MB4-484}{p.~484}{\((a,\ b,\ c,\ \ldots)\)}{In the paper of 1829 the continued fraction \(a-\frac{1}{(b,c,\ldots)}\). In the paper of 1830 the same sign means the reciprocal, \(\frac{1}{a-(b,c,\ldots)}\) (\Go{en-f-MB4-507}{p.~507}).}
\KSym{MB4-487}{p.~487}{\(F,\ G,\ f\)}{The two focal points and the focal length. \(F\) is the place of the object when the image is infinitely far away, and \(G\) that of the image when the object is.}
\KSym{MB4-550}{p.~550}{\(\varrho,\ \varrho_1,\ \varrho_2,\ \ldots\)}{The range of the objects and the ranges of their successive images on the axis. They are sets of points and not lengths.}
\KSym{MB4-554}{p.~554}{\(F'',\ G'',\ f''^{2}\)}{The elements for the range of the objects and the second range of images. The strokes count the images and mean no derivative.}
\KSym{MB4-581}{p.~581}{\(p,\ q;\ a,\ b\)}{In \(a\frac{x-p}{q}=b\frac{y-q}{p}=z\) the numbers \(p,q\) belong to the single ray and \(a,b\) to the whole system.}
\Subhead{Series, factors and notes}
\KSym{MB4-591}{p.~591}{\(fx,\ f(x^{2})\)}{The function \(f\) at \(x\) and at \(x^{2}\). The letters \(fx\) are no product.}
\KSym{MB4-595}{p.~595}{\(b_m\)}{From \S~3 the coefficient for \(a_1=a_2=\ldots=1\), today \(\mu(m)\).}
\KSym{MB4-600}{p.~600}{\(A_m,\ B_m,\ C_m,\ \ldots\ N_m\)}{The numbers of ways to write \(m\) as an ordered product of \(1,2,3,\ldots,n\) factors greater than 1.}
\KSym{MB4-600}{p.~600}{\(\overset{+1}{N}_{m\alpha}\)}{The number for the class after the \(n\)th. The mark \(-1\) above \(N\) means the class before it.}
\KSym{MB4-601}{p.~601}{\(S_m\)}{The sum \(A_m-B_m+C_m-\ldots\). For \(m>1\) it is \(-b_m\).}
\KSym{MB4-616}{p.~616}{\(a_{ma}\)}{The number \(a\) in the \(a\)th row under the number \(ma\) of the principal row. The value of the sign is \(a\), and the index gives the place.}
\KSym{MB4-628}{p.~628}{\(v_1',\ v_1'',\ v_1'''\)}{The successive velocities at the time \(T_1\), today the derivatives of the position. On \Go{en-f-MB4-629}{p.~629} they are segments with a direction.}
\KSym{MB4-635}{p.~635}{\(\frac{\mathbf{8}}{\mathbf{5}}\)}{A note that already stands in series (A). Bold figures have no other meaning.}
\KSym{MB4-638}{p.~638}{\(\alpha,\ \beta,\ \gamma\)}{Grassmann's letters for the semitones \(\frac{16}{15},\frac{135}{128},\frac{25}{24}\). In his names of notes \emph{h} is B and \emph{b} is B~flat.}
\Subhead{Posthumous papers and letters}
\KSym{MB4-653}{p.~653}{\(B_m\)}{In the paper on life insurance the sum of the numbers \(A\) of the living from age \(m\) to age \(h-1\), each multiplied by a power of the interest factor \(z\).}
\KSym{MB4-664}{p.~664}{\(\overline{AB\cdot CD}\)}{The geometric product, the area of the parallelogram of the two segments with a sign. The line above is no mean value and no conjugate.}
\KSym{MB4-668}{p.~668}{\(\alpha+\beta\)}{For plane areas the sum according to \S~8, by parallelograms on the line in which their planes meet.}
\KSym{MB4-678}{p.~678}{\(\underline{AB\cdot CD}\)}{The projective product, today the scalar product. The line stands below.}
\KSym{MB4-688}{p.~688}{\(ABFG\)}{A symbol for \(AF^{2}\cdot BG^{2}-AG^{2}\cdot BF^{2}\). It is no area and no volume. Likewise \(ABCFGH\) on \Go{en-f-MB4-693}{p.~693} stands for a sum of products of three squares.}
\KSym{MB4-718}{p.~718}{\(\Libra\)}{Bellavitis's sign of equipollence. It joins segments of the same length and direction, as \(\equiv\) does in the mechanics of 1843. With two dots it allows one member to lack a factor.}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX, VOLUME IV \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood 21 that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\MisW{1}{or-f-MB4-XI}{p.~XI}{stellarum \Hl{circulos} uniformiter}{stellarum \Hl{circulos parallelos} uniformiter}{so in the title on p.~\Go{en-f-MB4-417}{417}}
\MisW{2}{or-f-MB4-23}{p.~23}{dadurch zerlegt, \Hl{das} man ihre Endpunkte}{dadurch zerlegt, \Hl{dass} man ihre Endpunkte}{}
\MisW{3}{or-f-MB4-32}{p.~32}{\(\Delta t\) immer \Hl{keiner}, annimmt, immer}{\(\Delta t\) immer \Hl{kleiner}, annimmt, immer}{}
\Mis{4}{or-f-MB4-55}{p.~55}{die Grösse \Hl{und} Schwerkraft \(g\)}{die Grösse \Hl{der} Schwerkraft \(g\)}{}
\Mis{5}{or-f-MB4-56}{p.~56}{\(14159)^{2}.\Hl{3\cdot0162}=30\)}{\(14159)^{2}.\Hl{3\cdot0612}=30\)}{so in the text above; only this gives \(30\cdot213\)}
\Mis{6}{or-f-MB4-66}{p.~66}{\(-n_1^{2}af_1\sin(\lambda_1-\lambda)\ldots\)}{\(-n_1^{2}af_1\sin(\lambda_1-\lambda)\Hl{-}\ldots\)}{all terms have the minus sign, as in (\(c'\)) and (\(d'\))}
\MisW{7}{or-f-MB4-70}{p.~70}{\((n-l')\sin(\lambda-l)\text{ die von }\cos(\lambda-l),\quad\text{etc.}\)}{\(\Hl{-}(n-l')\sin(\lambda-l)\text{ die von }\cos(\lambda-l),\quad\text{etc.}\)}{§. 14, I.; the next formula has the right sign}
\Mis{8}{or-f-MB4-83}{p.~83}{dessen \Hl{Durchmesser} gleich der}{dessen \Hl{Halbmesser} gleich der}{with this radius the construction agrees with §. 43 to the first power of \(e\)}
\Mis{9}{or-f-MB4-86}{p.~86}{Kreis \Hl{\(AC\)} gefällte sphärische}{Kreis \Hl{\(BC\)} gefällte sphärische}{the circle is called \(BC\) before, and the figure has no \(A\)}
\Mis{10}{or-f-MB4-102}{p.~102}{§. \Hl{60} angestellten Betrachtung,}{§. \Hl{59} angestellten Betrachtung,}{this passage is itself in §. 60; the equality of the two forces is shown in §. 59}
\MisW{11}{or-f-MB4-103}{p.~103}{des §. \Hl{61} aufgeworfene, die gegenseitige}{des §. \Hl{60} aufgeworfene, die gegenseitige}{this passage is itself in §. 61; the question stands at the end of §. 60, p.~\Go{en-f-MB4-102}{102}}
\Mis{12}{or-f-MB4-104}{p.~104}{der \Hl{Enfernung} \(r\) befindlichen}{der \Hl{Entfernung} \(r\) befindlichen}{}
\Mis{13}{or-f-MB4-109}{p.~109}{\(398\cdot811)^{3}(\Hl{273\cdot217})^{2}\)}{\(398\cdot811)^{3}(\Hl{27\cdot3217})^{2}\)}{the sidereal month just given; so also on p.~\Go{en-f-MB4-110}{110}}
\Mis{14}{or-f-MB4-122}{p.~122}{\(\frac{1}{80}\), §. \Hl{67]}, anwendet. Denn}{\(\frac{1}{80}\), §. \Hl{66]}, anwendet. Denn}{the editors' note with this figure belongs to the end of §. 66, p.~\Go{en-f-MB4-111}{111}}
\Mis{15}{or-f-MB4-129}{p.~129}{\(+b.B_0B_1+\ldots\Hl{=}(a+b+\ldots)\)}{\(+b.B_0B_1+\ldots\Hl{\equiv}(a+b+\ldots)\)}{the lines are added geometrically, as in (\(a\)), p.~\Go{en-f-MB4-128}{128}}
\Mis{16}{or-f-MB4-131}{p.~131}{\(\Hl{a:b}\)}{\(\Hl{b:a}\)}{from \(a.SA+b.SB\equiv 0\): \(AS:SB=b:a\), as in § 74; the printed ratio belongs to \(BS:SA\)}
\Mis{17}{or-f-MB4-133}{p.~133}{die in §. \Hl{57} für den Mittelpunkt}{die in §. \Hl{75} für den Mittelpunkt}{the formula stands in §. 75, p.~\Go{en-f-MB4-128}{128}}
\Mis{18}{or-f-MB4-144}{p.~144}{leuchtet ein, \Hl{das} für alle Ebenen,}{leuchtet ein, \Hl{dass} für alle Ebenen,}{}
\Mis{19}{or-f-MB4-149}{p.~149}{\(m(A_1B_1-\Hl{A_0A_0})=r'\)}{\(m(A_1B_1-\Hl{A_0B_0})=r'\)}{\(r=A_0B_0\), and \(r'\) is the velocity of \(r\)}
\Mis{20}{or-f-MB4-149}{p.~149}{\(\Hl{A_0B_0}\)}{\(\Hl{A_0A_1}\)}{the whole force has the direction \(A_0B_0\); \(KPb:rr\) is its part along the path \(A_0A_1\)}
\MisW{21}{or-f-MB4-150}{p.~150}{nach §. \Hl{97} \((a+b+c+\ldots)\mathrm{OS}\) aus \(a.\mathrm{OA}\),}{nach §. \Hl{79} \((a+b+c+\ldots)\mathrm{OS}\) aus \(a.\mathrm{OA}\),}{§. 79 proves this for the common centre of gravity; §. 97 is the transition to the theory of the moon}
\Mis{22}{or-f-MB4-177}{p.~177}{\(33''5+6''7\cos 2(\lambda-\Hl{\lambda''})\)}{\(33''5+6''7\cos 2(\lambda-\Hl{\lambda'})\)}{so in the line before}
\Mis{23}{or-f-MB4-180}{p.~180}{\(\displaystyle =\frac{1}{2}+2\Hl{c_{1}}\)}{\(\displaystyle =\frac{1}{2}+2\Hl{c,}\)}{the constant terms of (3) and (4) contain only \(c\); so in §. 105, and \(c=-\frac{1}{6}\) follows}
\Mis{24}{or-f-MB4-181}{p.~181}{Die \Hl{Subsitution} hiervon in den}{Die \Hl{Substitution} hiervon in den}{}
\Mis{25}{or-f-MB4-195}{p.~195}{\(TX^{\wedge}cC=180^{\circ}+\Hl{\omega}\)}{\(TX^{\wedge}cC=180^{\circ}+\Hl{\omega_{\prime}}\)}{the projections just below and \(Tc^{\wedge}cC=\omega_{\prime}-\omega\) require it}
\Mis{26}{or-f-MB4-207}{p.~207}{\(\cos(\lambda_1-\alpha)\Hl{-}k_1k_5Gg_1ew\)}{\(\cos(\lambda_1-\alpha)\Hl{+}k_1k_5Gg_1ew\)}{the square of \(l'/n\) gives \(+\); so in the next line and in \(A\)}
\Mis{27}{or-f-MB4-208}{p.~208}{\(\displaystyle -\frac{9}{4}(G-\Hl{\frac{1}{4}}F)+\frac{1}{2}A\)}{\(\displaystyle -\frac{9}{4}(G-\Hl{\frac{1}{2}}F)+\frac{1}{2}A\)}{elimination of \(h\) from the two equations above; the value \(-1\cdot7834\) below is also calculated with \(\frac{1}{2}\)}
\Mis{28}{or-f-MB4-210}{p.~210}{mit dem Argumente \Hl{\(\alpha\)} in \(r\) und}{mit dem Argumente \Hl{\(\alpha'\)} in \(r\) und}{the term \(\frac{3}{2}e'w\cos\alpha'\) gives terms with the argument \(\alpha'\)}
\Mis{29}{or-f-MB4-213}{p.~213}{\(12''180t^{2}+\Hl{0\cdot013473}t^{3}\)}{\(12''180t^{2}+\Hl{0''013473}t^{3}\)}{seconds, as in the other terms of this kind on the page}
\Mis{30}{or-f-MB4-219}{p.~219}{\(9'\,22''\sin(\lambda-2\Hl{\lambda}+\vartheta')\)}{\(9'\,22''\sin(\lambda-2\Hl{\lambda'}+\vartheta')\)}{the argument is \(\Lambda_2=\lambda-2\lambda'+\vartheta'\), p.~\Go{en-f-MB4-218}{218}}
\Mis{31}{or-f-MB4-223}{p.~223}{\(\displaystyle \frac{360^{\circ}}{6793\cdot3911}=-3'\,\Hl{10''744}\)}{\(\displaystyle \frac{360^{\circ}}{6793\cdot3911}=-3'\,\Hl{10''774}\)}{\(1296000'':6793\cdot3911=190''774\)}
\Mis{32}{or-f-MB4-226}{p.~226}{\(\displaystyle =n^{2}a_{\prime}^{3}=\frac{\Hl{4^{2}\pi} a_{\prime}^{3}}{U^{2}}\)}{\(\displaystyle =n^{2}a_{\prime}^{3}=\frac{\Hl{4\pi^{2}} a_{\prime}^{3}}{U^{2}}\)}{\(n=2\pi/U\)}
\Mis{33}{or-f-MB4-234}{p.~234}{sechs Elemente \Hl{\(\alpha\)}, \(\varepsilon\), \(\ldots\) \(\vartheta\)}{sechs Elemente \Hl{\(a\)}, \(\varepsilon\), \(\ldots\) \(\vartheta\)}{the six elements are \(a\), \(\varepsilon\), \(e\), \(\omega\), \(\iota\), \(\vartheta\) (§. 53)}
\MisW{34}{or-f-MB4-234}{p.~234}{Länge des \Hl{Perihels} und die Länge}{Länge des \Hl{Perigäums} und die Länge}{the orbit of the moon about the earth is meant}
\Mis{35}{or-f-MB4-241}{p.~241}{\(\sin(\zeta-\alpha\Hl{+}\alpha')\)}{\(\sin(\zeta-\alpha\Hl{-}\alpha')\)}{\(\zeta-\alpha+\alpha'\) is already the argument of the second term; by the order of the list the terms with \(-\alpha'\) begin here}
\MisW{36}{or-f-MB4-249}{p.~249}{\(=4\cos3u\cos u-\cos2u=2\cos4u\)}{\(=4\cos3u\cos u-\Hl{2}\cos2u=2\cos4u\)}{\(x^{2}+\frac{1}{x^{2}}=2\cos2u\)}
\Mis{37}{or-f-MB4-254}{p.~254}{\(\displaystyle \frac{1.3.5}{2.4.6})^{2}\Hl{\frac{7}{9}}b^{6}\)}{\(\displaystyle \frac{1.3.5}{2.4.6})^{2}\Hl{\frac{7}{8}}b^{6}\)}{from \(\mathfrak{A}_1\) in §. 154 with \(s=\frac{1}{2}\): the factors are \(\frac{3}{4}\), \(\frac{5}{6}\), \(\frac{7}{8}\)}
\Mis{38}{or-f-MB4-257}{p.~257}{\(\displaystyle \frac{i\mathrm{A}_{i}}{a}+\frac{\partial\mathrm{A}_{i}}{\partial \Hl{u}})\sin i\)}{\(\displaystyle \frac{i\mathrm{A}_{i}}{a}+\frac{\partial\mathrm{A}_{i}}{\partial \Hl{a}})\sin i\)}{from [6]; so in the formula for \(P\) and in the next lines}
\Mis{39}{or-f-MB4-267}{p.~267}{\(\displaystyle a'(\frac{1}{2}\sum \Hl{B_{i}}\cos iu-\frac{1}{a'^{3}}\)}{\(\displaystyle a'(\frac{1}{2}\sum \Hl{\mathrm{B}_{i}}\cos iu-\frac{1}{a'^{3}}\)}{the series of §. 157; the italic \(B_{i}\) are introduced only on p.~\Go{en-f-MB4-268}{268}, with another \(B_{0}\)}
\Mis{40}{or-f-MB4-333}{p.~333}{\(NP=\Hl{\lambda}-\vartheta\)}{\(NP=\Hl{l}-\vartheta\)}{two lines earlier \(NP=l-\vartheta\); \(\lambda\) is the mean longitude from p.~\Go{en-f-MB4-337}{337} on}
\Mis{41}{or-f-MB4-333}{p.~333}{\(\cos\iota-\sin(d\sigma)\sin\iota\cos(\Hl{\lambda}-\vartheta)\)}{\(\cos\iota-\sin(d\sigma)\sin\iota\cos(\Hl{l}-\vartheta)\)}{the side \(NP\) is \(l-\vartheta\)}
\Mis{42}{or-f-MB4-333}{p.~333}{\(\sin(d\sigma)=\sin(\Hl{\lambda}-\vartheta):\sin(d\vartheta\)}{\(\sin(d\sigma)=\sin(\Hl{l}-\vartheta):\sin(d\vartheta\)}{the side \(NP\) is \(l-\vartheta\)}
\MisW{43}{or-f-MB4-333}{p.~333}{\(\displaystyle d\iota=\cos(\Hl{\lambda}-\vartheta)d\sigma\text{ et }d\vartheta=\frac{\sin(\lambda-\vartheta)}{\sin\iota}\)}{\(\displaystyle d\iota=\cos(\Hl{l}-\vartheta)d\sigma\text{ et }d\vartheta=\frac{\sin(\lambda-\vartheta)}{\sin\iota}\)}{the side \(NP\) is \(l-\vartheta\)}
\Mis{44}{or-f-MB4-333}{p.~333}{\(\displaystyle \text{ et }d\vartheta=\frac{\sin(\Hl{\lambda}-\vartheta)}{\sin\iota}d\sigma\)}{\(\displaystyle \text{ et }d\vartheta=\frac{\sin(\Hl{l}-\vartheta)}{\sin\iota}d\sigma\)}{the side \(NP\) is \(l-\vartheta\)}
\Mis{45}{or-f-MB4-333}{p.~333}{in \Hl{orbita} normalem experiuntur,}{in \Hl{orbitam} normalem experiuntur,}{\emph{Uncertain.} The ablative does not fit; perhaps “orbitae normalem” without “in”, as “plano orbitae normalem” on p.~\Go{en-f-MB4-332}{332}}
\Mis{46}{or-f-MB4-335}{p.~335}{\(\displaystyle \iota=\frac{r}{p}\cdot\cos(\Hl{\lambda}-\vartheta).R_{1}dt\)}{\(\displaystyle \iota=\frac{r}{p}\cdot\cos(\Hl{l}-\vartheta).R_{1}dt\)}{from (18), where \(NP=l-\vartheta\), p.~\Go{en-f-MB4-333}{333}}
\Mis{47}{or-f-MB4-335}{p.~335}{\(\displaystyle \frac{r}{p}\cdot\frac{\sin(\Hl{\lambda}-\vartheta)}{\sin\iota}\cdot R_{1}d\)}{\(\displaystyle \frac{r}{p}\cdot\frac{\sin(\Hl{l}-\vartheta)}{\sin\iota}\cdot R_{1}d\)}{from (18), where \(NP=l-\vartheta\), p.~\Go{en-f-MB4-333}{333}}
\Mis{48}{or-f-MB4-337}{p.~337}{\(\displaystyle \Hl{\frac{nnaa}{rr}}\frac{dE^{2}}{dt^{2}}=1\)}{\(\displaystyle \Hl{\frac{rr}{nnaa}}\frac{dE^{2}}{dt^{2}}=1\)}{from (23) and (25); the next line, \(ndt=\frac{r}{a}dE\), agrees}
\MisW{49}{or-f-MB4-355}{p.~355}{\Hl{terrestris orbitaeque planetaris projectae}}{\Hl{planetaris projectae orbitaeque terrestris}}{the first value belongs to the projected orbit of the planet, the second to that of the Earth (§. 25)}
\Mis{50}{or-f-MB4-356}{p.~356}{\(\displaystyle \frac{\Hl{\delta}}{\delta-\delta'}\)}{\(\displaystyle \frac{\Hl{\delta'}}{\delta-\delta'}\)}{so in the formula for \(g\) on p.~\Go{en-f-MB4-355}{355}}
\MisW{51}{or-f-MB4-358}{p.~358}{\Hl{planetae, anomaliae excentricae terrae}}{\Hl{terrae, anomaliae excentricae planetae}}{interchanged: before, \(E'\) of the Earth was found; this equation gives \(E\) of the planet}
\Mis{52}{or-f-MB4-360}{p.~360}{ut \Hl{satisfafaciant} aequationi}{ut \Hl{satisfaciant} aequationi}{a syllable printed twice at the turn of the line}
\Mis{53}{or-f-MB4-374}{p.~374}{\(x=\Hl{3'}\,47''5\)}{\(x=\Hl{2'}\,47''5\)}{\(8'\,54''2:3\cdot 19=2'\,47''5\), and below \(2x=5'\,35''0\)}
\Mis{54}{or-f-MB4-377}{p.~377}{secundum formulas (15) et 16):}{secundum formulas (15) et \Hl{(}16):}{the opening parenthesis is missing}
\Mis{55}{or-f-MB4-377}{p.~377}{\(\delta=(t-t')\,10'\,58''\)}{\(\delta=\Hl{-}(t-t')\,10'\,58''\)}{\emph{Uncertain.} The table below has the opposite sign, that of \(b-\beta\); (16) itself gives plus. The size, which alone is compared with the maximum, is right.}
\Mis{56}{or-f-MB4-377}{p.~377}{conjunctionis \Hl{obtinctur} ex formula}{conjunctionis \Hl{obtinetur} ex formula}{}
\Mis{57}{or-f-MB4-397}{p.~397}{\(\displaystyle \frac{a}{\mathfrak{A}}x^{4n-2}+\frac{\Hl{\mathfrak{b}}}{\mathfrak{B}}x^{4n-4}-\ldots\)}{\(\displaystyle \frac{a}{\mathfrak{A}}x^{4n-2}+\frac{\Hl{b}}{\mathfrak{B}}x^{4n-4}-\ldots\)}{the coefficient \(b\) of the equation, as in the next formula}
\Mis{58}{or-f-MB4-403}{p.~403}{\(\displaystyle \sin\frac{1}{2}(\Hl{\psi}-\alpha-\frac{2(p-1)\pi}{p}\)}{\(\displaystyle \sin\frac{1}{2}(\Hl{\frac{\psi}{p}}-\alpha-\frac{2(p-1)\pi}{p}\)}{as in the other factors}
\Mis{59}{or-f-MB4-404}{p.~404}{summis, \Hl{qui} conficiuntur sinubus}{summis, \Hl{quae} conficiuntur sinubus}{refers to “summis”}
\Mis{60}{or-f-MB4-408}{p.~408}{\(\displaystyle \Hl{a'S}\operatorname{sc}(A'-\frac{1}{2}\alpha)\)}{\(\displaystyle \Hl{Sa'}\operatorname{sc}(A'-\frac{1}{2}\alpha)\)}{\(a'\) changes from term to term; so in the formulas above and below}
\Mis{61}{or-f-MB4-409}{p.~409}{\(A)S\cos\alpha+a\Hl{\operatorname{sc}}(A-\Sigma)S\sin\)}{\(A)S\cos\alpha+a\Hl{\operatorname{cs}}(A-\Sigma)S\sin\)}{cosine where sc is sine and conversely, as on p.~\Go{en-f-MB4-411}{411}; so in all terms with sums of sines}
\Mis{62}{or-f-MB4-409}{p.~409}{\(S\cos 2\alpha+a\Hl{\operatorname{sc}}(A-\Sigma)S\sin\)}{\(S\cos 2\alpha+a\Hl{\operatorname{cs}}(A-\Sigma)S\sin\)}{see the line before}
\Mis{63}{or-f-MB4-409}{p.~409}{\(B)S\cos\alpha-b\Hl{\operatorname{sc}}(B-\Sigma)S\sin\)}{\(B)S\cos\alpha-b\Hl{\operatorname{cs}}(B-\Sigma)S\sin\)}{likewise}
\Mis{64}{or-f-MB4-409}{p.~409}{\(S\cos 3\alpha+a\Hl{\operatorname{sc}}(A-\Sigma)S\sin\)}{\(S\cos 3\alpha+a\Hl{\operatorname{cs}}(A-\Sigma)S\sin\)}{likewise}
\Mis{65}{or-f-MB4-409}{p.~409}{\(S\cos 2\alpha-b\Hl{\operatorname{sc}}(B-\Sigma)S\sin\)}{\(S\cos 2\alpha-b\Hl{\operatorname{cs}}(B-\Sigma)S\sin\)}{likewise}
\Mis{66}{or-f-MB4-409}{p.~409}{\(C)S\cos\alpha+c\Hl{\operatorname{sc}}(C-\Sigma)S\sin\)}{\(C)S\cos\alpha+c\Hl{\operatorname{cs}}(C-\Sigma)S\sin\)}{likewise}
\Mis{67}{or-f-MB4-410}{p.~410}{\(n-1)\alpha+a\Hl{\operatorname{sc}}(A-\Sigma)S\sin\)}{\(n-1)\alpha+a\Hl{\operatorname{cs}}(A-\Sigma)S\sin\)}{cosine where sc is sine and conversely, as on p.~\Go{en-f-MB4-411}{411}}
\Mis{68}{or-f-MB4-410}{p.~410}{\((p-n)\alpha-\Hl{\operatorname{sc}}(-2\Sigma)S\sin\)}{\((p-n)\alpha-\Hl{\operatorname{cs}}(-2\Sigma)S\sin\)}{likewise}
\Mis{69}{or-f-MB4-412}{p.~412}{\((2\alpha-A)-\Hl{\operatorname{sc}}(3\alpha-\Sigma)\)}{\((2\alpha-A)-\Hl{\operatorname{cs}}(3\alpha-\Sigma)\)}{as in the two formulas before}
\Mis{70}{or-f-MB4-412}{p.~412}{\(-\Hl{a[\cos(n-1)\varphi-A]}+b\cos\)}{\(-\Hl{a\cos[(n-1)\varphi-A]}+b\cos\)}{so in art. 4, p.~\Go{en-f-MB4-396}{396}}
\Mis{71}{or-f-MB4-413}{p.~413}{\(\displaystyle -\frac{1}{2}(m-2)\cos[\frac{1}{2}(m\)}{\(\displaystyle -\frac{1}{2}(m-2)\Hl{a}\cos[\frac{1}{2}(m\)}{the coefficient of this term in the equation, p.~\Go{en-f-MB4-396}{396}; so in (2)}
\Mis{72}{or-f-MB4-423}{p.~423}{Hinc duos \Hl{alias} ipsius \(\sin\eta\) limites}{Hinc duos \Hl{alios} ipsius \(\sin\eta\) limites}{agrees with “limites”}
\Mis{73}{or-f-MB4-435}{p.~435}{des \Hl{Stundenwinkels} Null setzt.}{des \Hl{Azimuths} Null setzt.}{on p.~\Go{en-f-MB4-436}{436} \(d^{2}\alpha:d\tau^{2}\) is set equal to zero, \(\alpha\) the azimuth}
\Mis{74}{or-f-MB4-439}{p.~439}{\(\operatorname{tang}\delta^{6}\Hl{-}3\operatorname{tang}\delta^{2}\operatorname{tang}\)}{\(\operatorname{tang}\delta^{6}\Hl{+}3\operatorname{tang}\delta^{2}\operatorname{tang}\)}{only with \(+\) do the stated \(\varphi=51^{\circ}\,19'\), \(\delta=23^{\circ}\,19'\) satisfy the equation}
\Mis{75}{or-f-MB4-439}{p.~439}{\(\displaystyle \tau=\Hl{\frac{\operatorname{tang}\delta^{3}}{\operatorname{tang}\varphi}}\)}{\(\displaystyle \tau=\Hl{-\frac{\operatorname{tang}\delta^{3}}{\operatorname{tang}\varphi}}\)}{the place lies north of the hour circle of \(90^{\circ}\); so with \(\delta=23^{\circ}\,19'\) one gets the stated \(\tau=93^{\circ}\,40'\)}
\MisW{76}{or-f-MB4-450}{p.~450}{astronomische Kreis von \Hl{Trougthon}}{astronomische Kreis von \Hl{Troughton}}{the name is spelled Troughton elsewhere}
\MisW{77}{or-f-MB4-463}{p.~463}{gratia \Hl{commemorarer} \(\ldots\) Altitudinem}{gratia \Hl{commorarer} \(\ldots\) Altitudinem}{stayed in Leipzig, from commorari}
\Mis{78}{or-f-MB4-463}{p.~463}{\(\Hl{2^{\circ}\,54'}\)}{\(\Hl{2'\,54''}\)}{minutes and seconds: \(2'\,54''\cos 62^{\circ}\) gives the \(1\frac{1}{3}\) minutes mentioned before}
\Mis{79}{or-f-MB4-472}{p.~472}{\(d\mathrm{AR}=+\Hl{1''37}\)}{\(d\mathrm{AR}=+\Hl{1''55}\)}{\emph{Uncertain.} The eleven values left in the table sum to \(+17''1\); p.~\Go{en-f-MB4-473}{473} goes on with \(1''37\), so a value in the table may be misprinted instead}
\Mis{80}{or-f-MB4-487}{p.~487}{Grösse des \Hl{Objectes} bei einem aus}{Grösse des \Hl{Bildes} bei einem aus}{the object is given, the image is sought}
\Mis{81}{or-f-MB4-490}{p.~490}{\((\alpha=QF):f=\Hl{(-1)^{n}}:1\)}{\((\alpha=QF):f=\Hl{(-1)^{n+1}}:1\)}{since \(FQ=f\), \(QF=-f\); so also the next sentence, upright for an odd number of glasses}
\Mis{82}{or-f-MB4-491}{p.~491}{\(\displaystyle \frac{1}{AP}\Hl{-}\frac{1}{PB}(=\frac{1}{Q'A}\)}{\(\displaystyle \frac{1}{AP}\Hl{+}\frac{1}{PB}(=\frac{1}{Q'A}\)}{from \(\frac{1}{AQ}+\frac{1}{RB}=\frac{1}{f}\) with \(Q=R=P\)}
\MisW{83}{or-f-MB4-492}{p.~492}{Bedingung, bei \Hl{weleher} ein System}{Bedingung, bei \Hl{welcher} ein System}{}
\Mis{84}{or-f-MB4-498}{p.~498}{\(\text{ und eben so }b>(b,\ \Hl{a})\)}{\(\text{ und eben so }b>(b,\ \Hl{c})\)}{the next line uses \(b>(b,\ c)\)}
\Mis{85}{or-f-MB4-499}{p.~499}{\(\displaystyle -\text{etc.}-\frac{1}{\Hl{h_{n1-}}-\frac{1}{g_n}}\)}{\(\displaystyle -\text{etc.}-\frac{1}{\Hl{h_{n-1}}-\frac{1}{g_n}}\)}{}
\Mis{86}{or-f-MB4-537}{p.~537}{\(XF:GF'\Hl{:}=XF'':YF'\)}{\(XF:GF'=XF'':YF'\)}{colon too many}
\MisW{87}{or-f-MB4-538}{p.~538}{ebenfalls unendlich \Hl{enfernt} sein. Die}{ebenfalls unendlich \Hl{entfernt} sein. Die}{}
\Mis{88}{or-f-MB4-546}{p.~546}{\(D\), \(P\) mit \Hl{\(R\), \(Q\)}, \(\ldots\) gleich.}{\(D\), \(P\) mit \Hl{\(Q\), \(R\)}, \(\ldots\) gleich.}{they answer in order to \(Q_1\), \(R_1\)}
\Mis{89}{or-f-MB4-560}{p.~560}{\(\displaystyle P_n:\frac{1}{\mu_n.\mu_{n-1}\ldots\Hl{\mu}}\cdot f\)}{\(\displaystyle P_n:\frac{1}{\mu_n.\mu_{n-1}\ldots\Hl{\mu_1}}\cdot f\)}{the numbers are \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_n\), p.~\Go{en-f-MB4-559}{559}}
\Mis{90}{or-f-MB4-563}{p.~563}{entwickelten \Hl{Formen} (17), (20),}{entwickelten \Hl{Formeln} (17), (20),}{the numbers name formulas; so on p.~\Go{en-f-MB4-555}{555}}
\Mis{91}{or-f-MB4-573}{p.~573}{wodurch \Hl{\(D\)} gefunden ist.}{wodurch \Hl{\(D_1\)} gefunden ist.}{\(D\) is given, \(D_1\) is sought}
\MisW{92}{or-f-MB4-589}{p.~589}{Mathematik, Band \Hl{X}, S. 105--123.}{Mathematik, Band \Hl{IX}, S. 105--123.}{so in the table of contents of the volume}
\Mis{93}{or-f-MB4-594}{p.~594}{\(+c_2b_2f(\Hl{x^{3}})+c_3b_3f\)}{\(+c_2b_2f(\Hl{x^{2}})+c_3b_3f\)}{so in \((A^{*})\) and in the line before}
\Mis{94}{or-f-MB4-597}{p.~597}{\(\gamma^{2}+\ldots+\gamma^{r})\ldots(1+\zeta+\ldots\zeta^{z})\)}{\(\gamma^{2}+\ldots+\gamma^{r})\ldots(1+\zeta+\ldots\Hl{+}\zeta^{z})\)}{the plus sign is missing before the last term}
\Mis{95}{or-f-MB4-603}{p.~603}{\(-b'+b''-\ldots=0\)}{\(\Hl{b}-b'+b''-\ldots=0\)}{the bracket that multiplies \(B_m\) in the line for \(S_{m\alpha^{p}}\) above}
\Mis{96}{or-f-MB4-604}{p.~604}{\(\Hl{m\alpha^{2}}\)}{\(\Hl{m.\alpha^{2}}\)}{a variation of the second class has two factors; without the point it is the product itself}
\Mis{97}{or-f-MB4-609}{p.~609}{\((x^{5})-7^{n}\Hl{F}(x^{7})-11^{n}f\)}{\((x^{5})-7^{n}\Hl{f}(x^{7})-11^{n}f\)}{the inverse series contains only values of \(f\), as in the other terms and in (III)}
\Mis{98}{or-f-MB4-612}{p.~612}{\(\displaystyle \Hl{53^{-\frac{1}{53}}}\)}{\(\displaystyle \Hl{53^{\frac{1}{53}}}\)}{53 is a prime number, so its exponent is positive, as for 2, 3, 5, 7, 11 on p.~\Go{en-f-MB4-611}{611}}
\Mis{99}{or-f-MB4-612}{p.~612}{\(\displaystyle \frac{2\cdot 7183}{2\cdot 7258}=\frac{1}{\Hl{1\cdot 0018}}\)}{\(\displaystyle \frac{2\cdot 7183}{2\cdot 7258}=\frac{1}{\Hl{1\cdot 0028}}\)}{\(2.7258:2.7183=1.00276\)}
\Mis{100}{or-f-MB4-612}{p.~612}{\(\operatorname{arc}\operatorname{tang}(\Hl{x^{2}})=\text{ etc. }\)}{\(\operatorname{arc}\operatorname{tang}(\Hl{x^{3}})=\text{ etc. }\)}{(16) contains only odd powers; its second term is \(\operatorname{arc}\operatorname{tang}(x^{3})\)}
\Mis{101}{or-f-MB4-612}{p.~612}{\(\displaystyle \Hl{\frac{4}{\pi}}=\frac{3}{4}\cdot\frac{5}{4}\cdot\frac{7}{8}\cdot\frac{11}{12}\)}{\(\displaystyle \Hl{\frac{\pi}{4}}=\frac{3}{4}\cdot\frac{5}{4}\cdot\frac{7}{8}\cdot\frac{11}{12}\)}{the product is the reciprocal of (24): \(1+\frac{1}{3}\) there answers to \(\frac{3}{4}\) here}
\Mis{102}{or-f-MB4-615}{p.~615}{der \Hl{Rechten nach der Linken} die}{der \Hl{Linken nach der Rechten} die}{so in Fig. 1 on p.~\Go{en-f-MB4-616}{616}, where 0 stands at the left}
\MisW{103}{or-f-MB4-629}{p.~629}{Geschwindigkeit von \Hl{\(P_1\)}, ändert, also}{Geschwindigkeit von \Hl{\(P\)}, ändert, also}{\(BQ\) was taken equal to the velocity of the moving point \(P\); \(P_1\) is a fixed position}
\Mis{104}{or-f-MB4-635}{p.~635}{\(\displaystyle \Hl{\frac{135}{128}}\)}{\(\displaystyle \Hl{\frac{128}{125}}\)}{on p.~\Go{en-f-MB4-634}{634} \(\frac{128}{125}=1+\frac{1}{42}\), but \(\frac{135}{128}=1+\frac{1}{18}\)}
\Mis{105}{or-f-MB4-635}{p.~635}{\(\displaystyle \frac{25}{24}=\frac{\mathbf{16}}{\Hl{\mathbf{25}}}\cdot\frac{125}{128}\)}{\(\displaystyle \frac{25}{24}=\frac{\mathbf{16}}{\Hl{\mathbf{15}}}\cdot\frac{125}{128}\)}{\(\frac{16}{15}\cdot\frac{125}{128}=\frac{25}{24}\), and \(\frac{16}{15}\) is the tone in (A)}
\Mis{106}{or-f-MB4-636}{p.~636}{\(\displaystyle \Hl{\frac{16}{5}}\)}{\(\displaystyle \Hl{\frac{16}{15}}\)}{the four tones examined in 5) are \(\frac{16}{15}\), \(\frac{9}{8}\), \(\frac{16}{9}\), \(\frac{15}{8}\)}
\Mis{107}{or-f-MB4-637}{p.~637}{\Hl{plication} und Division mit \(2\).}{\Hl{cation} und Division mit \(2\).}{the syllable is printed twice: p.~\Go{en-f-MB4-636}{636} ends with \emph{Multipli-}}
\Mis{108}{or-f-MB4-666}{p.~666}{\Hl{b}}{\Hl{a}}{that \(\overline{OP\cdot PQ}=2\cdot OPQ\) stands in § 6, a}
\Mis{109}{or-f-MB4-667}{p.~667}{\Hl{c}}{\Hl{d}}{the formula stands in §. 6, \emph{d}, which is cited for it on pp.~\Go{en-f-MB4-666}{666} and \Go{en-f-MB4-667}{667}}
\MisW{110}{or-f-MB4-671}{p.~671}{Trigonalpolyeder \Hl{betrachet} werden}{Trigonalpolyeder \Hl{betrachtet} werden}{}
\Mis{111}{or-f-MB4-675}{p.~675}{\(\Hl{A'B'}\cdot\zeta\)}{\(\Hl{A'C'}\cdot\zeta\)}{the prism equal to \(\overline{AC\cdot\zeta}\) has the height \(A'C'\), as the next clause says}
\Mis{112}{or-f-MB4-676}{p.~676}{ferner \(a+b\equiv c\) ist, so ist (§. \Hl{6})}{ferner \(a+b\equiv c\) ist, so ist (§. \Hl{8})}{\emph{Uncertain.} \(a\), \(b\), \(g\) are independent here: that is § 8; § 6 has lines parallel to one plane. Perhaps only the origin is meant.}
\Mis{113}{or-f-MB4-680}{p.~680}{\Hl{c}}{\Hl{d}}{the passage to more than two summands stands in §. 6, \emph{d}}
\Mis{114}{or-f-MB4-680}{p.~680}{\(AB\Hl{=}AC+CB\)}{\(AB\Hl{\equiv}AC+CB\)}{geometric sum, equal in length and direction (§. 2, §. 3), as in \(AC\equiv AB+BC\) on p.~\Go{en-f-MB4-682}{682}}
\Mis{115}{or-f-MB4-686}{p.~686}{\(C'A'\Hl{=}C'C+CA+AA'\)}{\(C'A'\Hl{\equiv}C'C+CA+AA'\)}{geometric sum, equal in length and direction (§. 2, §. 3)}
\Mis{116}{or-f-MB4-692}{p.~692}{\(DF_{1}+DG_{1}+DH_{1}\Hl{=}DC\)}{\(DF_{1}+DG_{1}+DH_{1}\Hl{\equiv}DC\)}{geometric sum of the three edges, equal to the diagonal in length and direction (§. 2, §. 3)}
\MisW{117}{or-f-MB4-697}{p.~697}{\(288\cdot P\cdot Q=\Sigma MABC\cdot\Sigma NF\)}{\(288\cdot P\cdot Q=\Hl{288\cdot}\Sigma MABC\cdot\Sigma NF\)}{\(P=\Sigma MABC\) and \(Q=\Sigma NFGH\), so the factor 288 belongs on both sides, as for \(T\cdot P\) on p.~\Go{en-f-MB4-696}{696}}
\MisW{118}{or-f-MB4-702}{p.~702}{sind in \Hl{7} Abtheilungen von verschiedenem}{sind in \Hl{8} Abtheilungen von verschiedenem}{the list that follows runs from A to H}
\Mis{119}{or-f-MB4-704}{p.~704}{Das \Hl{mathemathische} Specimen,}{Das \Hl{mathematische} Specimen,}{}
\Mis{120}{or-f-MB4-718}{p.~718}{\Hl{Grassman}}{\Hl{Grassmann}}{}
\Mis{121}{or-f-MB4-719}{p.~719}{mit \Hl{ihrem} barycentrischen Kalkül}{mit \Hl{Ihrem} barycentrischen Kalkül}{Grassmann addresses Möbius, as in \emph{Ihren Aufsatz} and \emph{Ihres barycentrischen Kalküls}}
\Mis{122}{or-f-MB4-721}{p.~721}{\Hl{eigentlichem} Schaffensgebiet,}{\Hl{eigentlichen} Schaffensgebiet,}{}
\Mis{123}{or-f-MB4-726}{p.~726}{\(x_{n-1}\). Im Punkte \Hl{\(A\)} der Linie \(x_{0}\)}{\(x_{n-1}\). Im Punkte \Hl{\(A_{0}\)} der Linie \(x_{0}\)}{the triangle \(OA_{0}A_{1}\) and \(OA_{0}=1\) below}
\MisW{124}{or-f-MB4-727}{p.~727}{jede folgende \Hl{kleiner} als die vorhergehende,}{jede folgende \Hl{grösser} als die vorhergehende,}{the lines are \(1\), \(\sec\frac{\varphi}{n}\), \(\left(\sec\frac{\varphi}{n}\right)^{2}\), \(\ldots\), which increase}
\Mis{125}{or-f-MB4-728}{p.~728}{Mécanique \Hl{rationelle}}{Mécanique \Hl{rationnelle}}{French title}
\Mis{126}{or-f-MB4-729}{p.~729}{festen Körper wirken, \Hl{IV}. 507--522}{festen Körper wirken, \Hl{III}. 507--522}{vol. IV has the continued fractions on these pages; the papers on statics stand in vol. III.}
\Mis{127}{or-f-MB4-730}{p.~730}{Planetenbewegung, IV. \Hl{320--324}}{Planetenbewegung, IV. \Hl{319--324}}{the paper begins on p.~\Go{en-f-MB4-319}{319}, so also in the contents of the volume}
\MisW{128}{or-f-MB4-730}{p.~730}{Taylor'schen Theorems, IV. \Hl{635--630}}{Taylor'schen Theorems, IV. \Hl{625--630}}{so in the contents of the volume and on p.~\Go{en-f-MB4-719}{719}}
\MisW{129}{or-f-MB4-730}{p.~730}{numerischer Gleichungen, IV. \Hl{379--386}}{numerischer Gleichungen, IV. \Hl{381--386}}{the paper begins on p.~\Go{en-f-MB4-381}{381}; p.~\Go{en-f-MB4-379}{379} belongs to the paper before it}
\Mis{130}{or-f-MB4-731}{p.~731}{akustische Aufgabe, IV. \Hl{631--638}}{akustische Aufgabe, IV. \Hl{631--639}}{the paper ends on p.~\Go{en-f-MB4-639}{639}, so also in the contents of the volume}
\Mis{131}{or-f-MB4-731}{p.~731}{Multiplication, IV. \Hl{658--697}}{Multiplication, IV. \Hl{659--697}}{so in the contents of the volume; the paper before it ends on p.~\Go{en-f-MB4-658}{658}}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX, VOLUME IV \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in this volume, and where one can read about it.\par
\Subhead{The mechanics of the heavens}
\KSym{MB4-47}{p.~47}{The curve of the velocities}{Möbius draws the velocity of a body from a fixed point \(O\) and lets its endpoint \(H\) move. For a constant force \(H\) moves on a straight line (\Go{en-f-MB4-57}{p.~57}). For Newton's law it moves on a circle with the radius \(k:\sqrt p\), because the velocity has the components \(-\frac{k}{\sqrt p}\sin v\) and \(\frac{k}{\sqrt p}(e+\cos v)\), with the letters of \Go{en-f-MB4-89}{p.~89}. W.~R.~Hamilton called the curve the hodograph and found this circle in 1846. In his \href{https://archive.org/details/lecturesonquater1853hami/page/614/mode/1up}{\emph{Lectures on Quaternions} (Dublin, 1853), pp.~613--614}, he says that he had been anticipated in the general conception by Möbius in this book, and that he had not noticed the theorem on the circle there.}
\KSym{MB4-146}{p.~146}{Where is the invariable plane?}{D.~Souami and J.~Souchay calculated the plane from the orbital motion of the Sun, the eight planets and Pluto. Relative to the ecliptic and equinox of 2000 its inclination is \(1^{\circ}\,34'\,43''\) and the longitude of its ascending node \(107^{\circ}\,34'\,56''\) (\href{https://syrte.obspm.fr/jsr/journees2011/pdf/souami.pdf}{\emph{Journées 2011}, pp.~231--232}). Referred to the ecliptic and equinox of 1750, as in Laplace's figures here, this becomes about \(1^{\circ}\,35'\,29''\) and \(105^{\circ}\,11'\). Laplace's inclination is within \(2''\) of this, and his node is \(2^{\circ}\,13'\) away. The rotation of the bodies, which Poinsot wanted to include, is left out of the calculation.}
\KSym{MB4-208}{p.~208}{The missing half of the motion of the apsides}{The term with \(w\) alone gives half the observed motion (\Go{en-f-MB4-202}{p.~202}). The evection, joined with the variation, supplies most of the rest and brings the period to 9.522 years against 8.850. G.~W.~Hill wrote the oscillation of the Moon about a periodic orbit as a linear differential equation with periodic coefficients, whose exponent gives the motion of the apsides as the root of an infinite determinant (\href{https://doi.org/10.1007/BF02417081}{\emph{Acta Math.} 8 (1886), 1--36}). With only two of these coefficients he already finds 0.008591 of the Moon's mean motion, where observation gives 0.008452. He explains there why neglecting the second coefficient gives so wrong a value (\href{https://archive.org/details/collectedmathema01hilluoft/page/260/mode/1up}{\emph{Collected Mathematical Works} I, p.~260}).}
\KSym{MB4-213}{p.~213}{Half of the acceleration of the Moon}{The coefficient \(10''50\) of \(t^{2}\) on \Go{en-f-MB4-211}{p.~211} comes from the leading term of a series. J.~C.~Adams showed in 1853 that the changing eccentricity of the Earth's orbit adds terms which Laplace, Damoiseau and Plana had left out. He later gave \(5''70\), and Delaunay \(6''11\) (\href{https://archive.org/details/scientificpapers01adamuoft}{Adams, \emph{Scientific Papers} I, pp.~xxxvi--xxxvii}). The rest of the observed effect belongs to the rotation of the Earth, as the editor suggests. Hansen's 84th of a second in 2000 years means that the day grows by 0.6 milliseconds in a century. From eclipses since 720~B.C. F.~R.~Stephenson, L.~V.~Morrison and C.~Y.~Hohenkerk find 1.8 milliseconds, and 2.3 would be expected from the tides alone (\href{https://doi.org/10.1098/rspa.2016.0404}{\emph{Proc.\ R.~Soc.~A} 472 (2016), 20160404}, abstract).}
\KSym{MB4-296}{p.~296}{Is the system stable for all time?}{The theorems of Laplace, Lagrange and Poisson hold for the powers of the masses that they take into account. A statement for all time does not follow from them. V.~I.~Arnold proved in 1963 for two planets in one plane, and M.~Herman and J.~Fejoz in 2004 for any number of planets, that for very small masses a set of initial positions and velocities of positive measure gives quasiperiodic motions. J.~Laskar and M.~Gastineau followed 2501 solutions for our planets over five billion years, and in about one in a hundred the orbit of Mercury becomes so eccentric that it can meet Venus or the Sun (J.~Laskar, \href{https://arxiv.org/abs/1209.5996}{\emph{Is the Solar System stable?}}, pp.~12, 16, 24). A.~Clarke, J.~Fejoz and M.~Guardia proved that in systems of a star and three planets there are motions in which the major axis of the outer orbit undergoes large changes (\href{https://doi.org/10.1007/s00205-024-01960-6}{\emph{Arch.\ Ration.\ Mech.\ Anal.} 248 (2024)}, \href{https://arxiv.org/abs/2303.05979}{arXiv:2303.05979}, pp.~1, 4).}
\Subhead{Occultations and numerical equations}
\KSym{MB4-379}{p.~379}{Venus and Regulus on 29 September 1817}{Möbius predicts a least distance of \(18''8\) at \(4^{\mathrm h}\,4'\,6''\) in the morning, in the time of the Seeberg observatory near Gotha. With the \href{https://ssd.jpl.nasa.gov/horizons/}{ephemeris DE441 of the Jet Propulsion Laboratory} the least distance of the center of Venus from the star, seen from the center of the Earth, is \(24''8\), at about \(4^{\mathrm h}\,7'\). The radius of the disk was \(7''3\), and an observer elsewhere on the Earth could gain at most \(7''7\) by parallax. So Venus passed by the star for every observer. The same calculation gives \(4''0\) for 7~July 1959. On that afternoon astronomers in Madrid saw Regulus disappear behind Venus for eleven minutes (\href{https://content.time.com/time/magazine/article/0,9171,892779,00.html}{\emph{Time}, 20~July 1959}).}
\KSym{MB4-385}{p.~385}{Interpolation backwards}{Formula (2*) is the value at \(X=0\) of the quadratic interpolation of \(x\) as a function of \(X\), when \(c\) has been found from \(a\) and \(b\) by (1). It is now called inverse quadratic interpolation. If one always passes the exact interpolation through the last three points, near a simple root the order of convergence is \(1.839\ldots\), the positive root of \(\varrho^{3}=\varrho^{2}+\varrho+1\) (R.~P.~Brent, \href{https://arxiv.org/abs/1004.3412}{\emph{Multiple-precision zero-finding methods}}, p.~7). The short form (3*) presupposes that \(d\) comes from (2). If \(d\) comes from (2*), it is only near the interpolation. In trials with \(x^{3}-2x-5=0\) repeated use of the short form had only the order of convergence of (1), near \(1.618\), although its errors were mostly smaller.}
\Subhead{Lenses and pencils of rays}
\KSym{MB4-483}{p.~483}{Four numbers for a system of lenses}{Optics now describes a system near its axis by a matrix \(\bigl(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\bigr)\) that turns the height and the slope of a ray at the entrance into those at the exit. For \(n\) lenses one has \(A=(-1)^{n-1}H_n\), \(B=(-1)^{n-1}L_n\), \(C=(-1)^{n}M_{n+1}\), \(D=(-1)^{n}N_{n+1}\). The recurrences on this page multiply the matrix by those of a lens and of an interval. The relation between the brackets on \Go{en-f-MB4-482}{p.~482} says that the determinant is~1. A telescope has \(C=0\) (\Go{en-f-MB4-492}{p.~492}), and then \(D\) is its magnification up to the sign. For the matrices compare J.~S.~Choi and J.~C.~Howell, \href{https://doi.org/10.1364/OE.22.029465}{\emph{Opt.\ Express} 22 (2014), 29465--29478}, \href{https://arxiv.org/abs/1409.4705}{author's text}, p.~4.}
\KSym{MB4-531}{p.~531}{Which elements can be struck out?}{The conditions (\emph{a}), (\emph{b}), (\emph{c}) say that the product of the matrices \(\bigl(\begin{smallmatrix}\alpha&-1\\1&0\end{smallmatrix}\bigr)\cdots\bigl(\begin{smallmatrix}\nu&-1\\1&0\end{smallmatrix}\bigr)\) is plus or minus the unit matrix. For positive integers V.~Ovsienko found all solutions. Cut a convex polygon by diagonals that do not cross, so that the number of vertices of every piece is a multiple of~3, and count the pieces at each vertex. These sequences are the solutions, and there are no others. The example \(2,1,3,1,2\) belongs to a pentagon divided into three triangles, and \(1,1,1\) on \Go{en-f-MB4-530}{p.~530} to a single triangle. For triangles the sequences come from J.~H.~Conway and H.~S.~M.~Coxeter (S.~Morier-Genoud and V.~Ovsienko, \href{https://doi.org/10.1365/s13291-019-00197-7}{\emph{Jahresber.\ Dtsch.\ Math.-Ver.} 121 (2019), 91--136}, \href{https://arxiv.org/abs/1811.01229}{arXiv:1811.01229}, Theorem~3.7).}
\KSym{MB4-537}{p.~537}{Lenses that cannot be noticed}{Möbius asks when the image of every object coincides with the object in place, size and direction. The matrix of the system must then be that of empty space over the same length. For three lenses at distances \(b\), \(d\) other than zero this forces \(a=c=e=0\), and the lower signs on \Go{en-f-MB4-536}{p.~536} give his three focal lengths and an inverted image. J.~S.~Choi and J.~C.~Howell state the same condition for hiding an object between lenses and say that at least four are needed. Four lenses with focal lengths \(4,1,1,4\) at distances \(5,\frac{10}{3},5\) satisfy it. They also built a device of four lenses (\href{https://doi.org/10.1364/OE.22.029465}{\emph{Opt.\ Express} 22 (2014), 29465--29478}, \href{https://arxiv.org/abs/1409.4705}{author's text}, pp.~4, 7--10).}
\KSym{MB4-580}{p.~580}{How many focal lines?}{On the central ray the two focal points are fixed. The lines through them depend on the plane \(\varepsilon\), as the addition says. E.~J.~Atzema reports that L.~Matthiessen from the 1880s and later A.~Gullstrand objected to the infinitely thin pencil, Matthiessen because this choice could not be decided (\href{https://doi.org/10.1007/978-3-7643-7990-2_4}{\emph{Charles François Sturm's Writings on Optics}} (2009), pp.~61--62). In the equations on \Go{en-f-MB4-581}{p.~581} the rays are the normals of a surface, to the order considered, just when \(a=b\). Then \(\vartheta=45^{\circ}\), and the two focal lines are at right angles to one another, as in \S~12 (\Go{en-f-MB4-586}{p.~586}).}
\Subhead{The inversion of series}
\KSym{MB4-598}{p.~598}{The Möbius function}{The coefficient \(b_m\) in series (\emph C) is now written \(\mu(m)\). F.~Mertens defined it with this sign in 1874. R.~Dedekind and J.~Liouville gave the inversion of sums over divisors in 1857, so that \(F(m)=\sum f(d)\) over the divisors \(d\) of \(m\) implies \(f(m)=\sum\mu\bigl(\frac{m}{d}\bigr)F(d)\) (L.~E.~Dickson, \href{https://archive.org/details/historyoftheoryo01dick}{\emph{History of the Theory of Numbers} I (1919)}, pp.~441--442). L.~Weisner, P.~Hall and M.~Ward extended the inversion to partially ordered sets, and G.-C.~Rota built a theory on it (\href{https://doi.org/10.1007/BF00531932}{\emph{Z.~Wahrscheinlichkeitstheorie verw.\ Gebiete} 2 (1964), 340--368}, pp.~342--344). The theorem on the numbers of variations in even and odd classes is a case of Hall's formula there, Proposition~6 on p.~346. A variation of the \(n\)th class is a chain of divisors from \(1\) to \(m\) in \(n\) steps.}
\KSym{MB4-607}{p.~607}{How large are the sums of the coefficients?}{Let \(M(x)\) be the sum of the \(b_m\) for \(m\leqq x\). F.~Mertens thought \(|M(x)|<\sqrt x\) very probable for \(x>1\). A.~M.~Odlyzko and H.~J.~J.~te~Riele disproved it (\href{https://doi.org/10.1515/crll.1985.357.138}{\emph{J.~reine angew.\ Math.} 357 (1985), 138--160}). The weaker statement that \(|M(x)|\) stays below a constant times \(x^{\frac12+\varepsilon}\) for each \(\varepsilon>0\) is equivalent to the Riemann hypothesis (K.~Soundararajan, \href{https://arxiv.org/abs/0705.0723}{\emph{Partial sums of the Möbius function}}, p.~1). L.~Alpöge published a formal proof of that hypothesis in November 2026. The Lean FRO and the Mathlib Initiative certified it (\href{https://leanprover-community.github.io/blog/posts/riemann-hypothesis/}{statement of 21~November 2026}).}
\KSym{MB4-611}{p.~611}{From \(x<1\) to \(x=1\)}{Series (10) and (13) hold for \(|x|<1\). At \(x=1\) Möbius lets the terms go to their limits one by one, and this needs a proof that the sums converge. In today's signs the results are \(\sum\frac{\mu(m)}{m}=0\) and, from the product for \(e\), \(\sum\frac{\mu(m)\log m}{m}=-1\). Both are true, and the former is equivalent to the prime number theorem, by an observation of E.~Landau (T.~Tao, \href{https://doi.org/10.1017/S0004972709000884}{\emph{Bull.\ Aust.\ Math.\ Soc.} 81 (2010), 343--349}, \href{https://arxiv.org/abs/0908.4323}{arXiv:0908.4323}, pp.~1--2). The latter implies it (M.~Müger, \href{https://doi.org/10.4171/LEM/61-1/2-3}{\emph{Enseign.\ Math.} 61 (2015), 45--69}, \href{https://arxiv.org/abs/1311.2491}{arXiv:1311.2491}, p.~1). The product comes near \(e\) slowly, with the value \(2.7258\) up to \(m=51\), as Möbius found, \(2.3577\) up to 100 and \(2.7107\) up to a million.}
\Subhead{The table of factors and the scale}
\KSym{MB4-620}{p.~620}{A straightedge that multiplies}{D.~Tournès knows no nomogram for multiplication like the parabola in the footnote before 1841, and he sees no sign that later authors took notice of it. The mathematics teacher J.~Clark came to such a parabola again in 1905 (\href{https://doi.org/10.1007/978-3-319-57150-8_8}{\emph{Calculating with hyperbolas and parabolas}}, \href{https://hal.science/hal-01484259v1}{author's text}, p.~13). In coordinates the line through \((i^{2},-i)\) and \((j^{2},j)\) on \(x=y^{2}\) meets the axis at \(ij\). If one draws all these lines for \(i,j=2,3,\ldots\), they cross out the composite numbers and leave the primes. Yu.~Matiyasevich and B.~Stechkin call this \href{https://logic.pdmi.ras.ru/~yumat/Journal/Sieve/Sieve.html}{\emph{A Visual Sieve for Prime Numbers}} (1999). The other device in the footnote, with three lines, is the theorem of Menelaus for the triangle \(ABC\).}
\KSym{MB4-636}{p.~636}{Why twelve notes?}{Apart from octaves every note is \(3^{p}5^{q}\) with integers \(p\), \(q\), so the notes form a plane lattice. In the text \(\frac{128}{125}\) and \(\frac{81}{80}\) count as no difference. These are the steps \((0,-3)\) and \((4,-1)\) in the lattice, and \(\frac{2048}{2025}\) is their quotient. The determinant of the two steps is 12, so there are twelve classes of notes, and series (B) has one note from each. A.~D.~Fokker calls such a selection a periodicity block, and in the plane a periodicity mesh. Among his examples for 12 is the determinant with these two rows (\emph{Proc.\ Kon.\ Ned.\ Akad.\ Wetensch.}~B 72, no.~3 (1969), \href{https://www.huygens-fokker.org/docs/fokkerpb.html}{\emph{Unison vectors and periodicity blocks}}).}
\Subhead{Geometric sums and products}
\KSym{MB4-670}{p.~670}{Areas that add up to zero}{Replace each face by its representative, a segment at right angles to it whose length is its area (\Go{en-f-MB4-672}{p.~672}). The theorem says that the vector sum of these segments is zero. For convex polyhedra H.~Minkowski proved a converse. If \(n_1,\ldots,n_k\) are different unit vectors not all in one plane, and \(F_1,\ldots,F_k\) are positive numbers with \(\sum F_jn_j=0\), there is a convex polyhedron with exactly these outward normals and these areas of the faces. It is unique up to a parallel displacement. See V.~Alexandrov, N.~Kopteva and S.~S.~Kutateladze, \href{https://arxiv.org/abs/math/0502345}{\emph{Blaschke addition and convex polyhedra}}, p.~2.}
\KSym{MB4-697}{p.~697}{Volume from the edges}{The formula uses the distances between all pairs of vertices, and the edges alone do not fix the volume. They leave only finitely many values if the faces are triangles and their arrangement is given. I.~Kh.~Sabitov proved in 1996 that the volume \(V\) then satisfies an equation with leading coefficient~1 whose other coefficients are polynomials in the squares of the edges. A polyhedron that can be moved with rigid faces therefore keeps its volume. A.~A.~Gaifullin extended both statements to higher dimensions (\href{https://arxiv.org/abs/1210.5408}{arXiv:1210.5408}, p.~1). If two tetrahedra with volumes \(V_1\) and \(V_2\) are joined at one face, the edges allow the two values \(V_1+V_2\) and, up to the sign, \(V_1-V_2\).}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX, VOLUME IV \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\providecommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Julian Lowell Coolidge, \emph{A Treatise on the Circle and the Sphere} (Oxford: Clarendon Press, 1916).\enspace\href{https://archive.org/details/treatiseoncircle00cooluoft}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2}, \Go{g-21}{21}, \Go{g-26}{26}, \Go{g-32}{32}, \Go{g-34}{34}, \Go{g-40}{40}, \Go{g-41}{41}, \Go{g-50}{50}, \Go{g-55}{55}}
\GRef{2}{Luigi Cremona, \emph{Elements of Projective Geometry}, translated by Charles Leudesdorf (Oxford: Clarendon Press, 1885).\enspace\href{https://archive.org/details/elementsofprojec00cremuoft}{\sffamily\footnotesize [Online]}}{\Go{g-19}{19}}
\GRef{3}{A.~F.~Möbius, On the Barycentric Calculus, extracts translated by J.~P.~Kormes, in D.~E.~Smith (ed.), \emph{A Source Book in Mathematics} (New York: McGraw-Hill, 1929), pp.~670--676.\enspace\href{https://archive.org/details/sourcebookinmath1929smit/page/670/mode/2up}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-5}{5}, \Go{g-20}{20}, \Go{g-23}{23}, \Go{g-27}{27}, \Go{g-43}{43}}
\GRef{4}{Horace Lamb, \emph{Hydrodynamics}, fourth edition (Cambridge: University Press, 1916).}{\Go{g-56}{56}}
\GRef{5}{Elias Loomis, \emph{A Treatise on Astronomy} (New York: Harper, 1880, printing of 1886).\enspace\href{https://archive.org/details/treatiseonastron00loom}{\sffamily\footnotesize [Online]}}{\Go{g-72}{72}, \Go{g-73}{73}, \Go{g-86}{86}}
\GRef{6}{A.~F.~Möbius, On Higher Space, extracts translated by Henry P.~Manning, in D.~E.~Smith (ed.), \emph{A Source Book in Mathematics} (New York: McGraw-Hill, 1929), pp.~525--526.\enspace\href{https://archive.org/details/sourcebookinmath1929smit/page/524/mode/2up}{\sffamily\footnotesize [Online]}}{\Go{g-14}{14}, \Go{g-18}{18}}
\GRef{7}{Gregory H.~Moore, The evolution of the concept of homeomorphism, \emph{Historia Mathematica} 34 (2007), 333--343.\enspace\href{https://doi.org/10.1016/j.hm.2006.07.006}{\sffamily\footnotesize [Online]}}{\Go{g-22}{22}}
\GRef{8}{A.~F.~Möbius, extracts translated by David Pengelley, in Carl Lienert, \emph{The Möbius Function and Möbius Inversion} (2021).\enspace\href{https://digitalcommons.ursinus.edu/triumphs_number/12/}{\sffamily\footnotesize [Online]}}{\Go{g-99}{99}, \Go{g-100}{100}}
\GRef{9}{Theodor Reye, \emph{Lectures on the Geometry of Position}, part~I, translated by Thomas F.~Holgate (New York: Macmillan, 1898). The projective geometry of von~Staudt, taught to engineers; its words are those of the generation after Steiner.\enspace\href{https://archive.org/details/lectgeomposition00reyerich}{\sffamily\footnotesize [Online]}}{\Go{g-21}{21}, \Go{g-24}{24}, \Go{g-48}{48}, \Go{g-54}{54}, \Go{g-59}{59}}
\GRef{10}{Oswald Veblen and John Wesley Young, \emph{Projective Geometry}, volume~I (Boston: Ginn, 1910).\enspace\href{https://archive.org/details/projectivegeomet01vebluoft}{\sffamily\footnotesize [Online]}}{\Go{g-20}{20}, \Go{g-31}{31}, \Go{g-35}{35}, \Go{g-39}{39}, \Go{g-60}{60}}
\GRef{11}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-23}{23}, \Go{g-24}{24}}

\NoVolume\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX}{Text, sources and credits}
\noindent The four volumes of the \emph{Gesammelte Werke} are here.\par
\noindent \Go{I.en-P}{Volume~I} has the \emph{Barycentric Calculus} of 1827 whole. Its first section introduces the calculus, in which a point is written as the center of gravity of weights at the corners of a triangle or a tetrahedron. The second orders the relationships of figures: equality, similarity, affinity and collineation. The third applies the calculus to conic sections. Fifteen shorter papers follow, from 1823 to 1856, among them the paper on two tetrahedra of which each is inscribed in the other, the one on polygons inscribed in circles, and the essay on Grassmann's theory of points. Before all this stands the \Go{I.en-B}{account of Möbius's life} by the editor.\par
\noindent \Go{II.en-P}{Volume~II} has the geometric papers that Möbius wrote between 1846 and 1865: spherical trigonometry in full generality, plane cubics seen as curves on a sphere, circular transformations, involutions, the symmetry of crystals, and the elementary relationship of figures, which today is called homeomorphism, with the classification of surfaces of 1863 and the one-sided surface of 1865. The last part, some 200~pages, was edited by Curt Reinhardt from the papers that Möbius left: on polyhedra, written for a prize question of the Paris Academy, and on symmetric figures.\par
\noindent \Go{III.en-P}{Volume~III} has the \emph{Textbook of Statics} of 1837 in its two parts: the equilibrium of forces on one rigid body, with couples, moments, centers of forces, axes of equilibrium and the stability of equilibrium, and connected bodies, chains and flexible strings, the likeness between a string and the motion of a point, and elastic strings. Six papers on statics of 1829 to 1850 follow.\par
\noindent \Go{IV.en-P}{Volume~IV} has the \emph{Elements of Celestial Mechanics} of 1843, in which Möbius explains the motions of the planets and the Moon without higher calculus, by adding directed lines and by epicycles. Papers on astronomy follow, three of them in Latin, then papers on systems of lenses, on continued fractions, on the inversion of series, with the coefficients that are now called the Möbius function, and on a table of factors. The supplement has two pieces from the papers that Möbius left, on the reserve fund of a life insurance company and on geometric addition and multiplication, and Curt Reinhardt's \Go{IV.en-22}{account of how the writings of Möbius came about}.\par
\Subhead{The author}
\noindent August Ferdinand Möbius was born in Schulpforta on 17~November 1790 and died in Leipzig on 26~September 1868. From 1816 he taught astronomy at the University of Leipzig, where he had the observatory in the tower of the Pleissenburg. The Royal Saxon Society of Sciences had his collected works published by S.~Hirzel in Leipzig in four volumes: I (1885), edited by Richard Baltzer, II and III (1886), edited by Felix Klein, and IV (1887), edited by Wilhelm Scheibner, with a supplement edited by Klein. Curt Reinhardt went through the papers that Möbius left and edited most of what is printed from them. Baltzer's account of his life stands at the \Go{I.en-B}{beginning of volume~I}.\par
\Subhead{Earlier translations}
\noindent \emph{Volume~I.} Two papers exist in English in translations by D.~H.~Delphenich, no.~8 whole and no.~15 up to the first paragraph of its section~6. We have not translated these parts again; in their place stand the links (\Go{I.en-8}{no.~8}, \Go{I.en-15}{no.~15}). Extracts from the \emph{Barycentric Calculus} stand in English in D.~E.~Smith's \emph{Source Book in Mathematics} (1929). H.~P.~Manning translated the passage on space of more than three dimensions from \S\S~139 and 140 (\href{https://archive.org/details/sourcebookinmath1929smit/page/524/mode/2up}{pp.~525--526}), and J.~P.~Kormes a selection from \S~2 to \S~221 on the calculus, affinity, nets and collineation (\href{https://archive.org/details/sourcebookinmath1929smit/page/670/mode/2up}{pp.~670--676}). We compared both with our translation. V.~Linis gives the pentagon problem of no.~2 in English, with Gauss's solution (\href{https://cms.math.ca/wp-content/uploads/crux-pdfs/Crux_v3n08_Oct.pdf\#page=31}{\emph{Crux Mathematicorum} 3 (1977), 238--240}). R.~E.~Allardice gave an account of the calculus in English (\href{https://doi.org/10.1017/s0013091500030923}{\emph{Proc.\ Edinburgh Math.\ Soc.} 10 (1891), 2--21}).\par
\noindent \emph{Volume~II.} G.~H.~Moore translates the definition of elementary relationship of no.~19 in \href{https://doi.org/10.1016/j.hm.2006.07.006}{\emph{Historia Mathematica} 34 (2007), 333--343}, p.~337.\par
\noindent \emph{Volume~III.} A French version of \S\S~79 and~80 of the \emph{Statics}, after Möbius and by an author who is not named, is in the \href{https://www.numdam.org/item/NAM_1852_1_11__281_0/}{\emph{Nouvelles annales de mathématiques} 11 (1852), 281--286}. Later works that build on it can be read in English in translations by D.~H.~Delphenich, among them L.~Cremona, \href{https://www.neo-classical-physics.info/uploads/3/4/3/6/34363841/cremona_-_reciprocal_figures.pdf}{\emph{Reciprocal Figures in Graphical Statics}} (1872), and F.~Klein, \href{https://www.neo-classical-physics.info/uploads/3/0/6/5/3065888/klein_-_line_geom_rigid_bodies.pdf}{on line geometry and the mechanics of rigid bodies} (1871). We compared their terms with ours for the \Go{III.glossary}{glossary}.\par
\noindent \emph{Volume~IV.} Of no.~4, the Latin dissertation of 1815 on occultations, \href{https://sourcelibrary.org/book/de-computandis-occultationibus-fixarum-per-planetas-mobius}{\emph{Source Library}} has an English translation, made with AI from the first print. We found it when our own was finished, and compared \S\S~1 to~4, where the two agree in what they say. The address to the faculty in Leipzig is longer in the first print; the collected works shorten it (\Go{IV.en-f-MB4-344}{p.~344}). Of no.~14, on the inversion of series, D.~Pengelley translated several passages for C.~Lienert, \href{https://tigerweb.towson.edu/nmcnew/m465s21/Triumphs4.pdf}{\emph{The Möbius Function and Möbius Inversion}} (2021), pp.~1--7, a unit for teaching from sources. We read them beside our own translation.\par
\noindent For the rest of the four volumes we found no English translation. We searched on 29 and 30~December 2026 in OpenAlex, Crossref, CiNii, HAL, Open Library, the Internet Archive, GitHub, Zenodo, Source Library, Scribd, KoreaScience and the English Wikisource, by the name of the author and the titles in German and English, and by hand in the archive of D.~H.~Delphenich.\par
\Subhead{Reading the text}
\noindent The pieces are numbered in the order of each volume; a book has no.~1, with its parts as 1.1, 1.2 and so on. The \Go{IV.en-23}{chronological register} at the end of volume~IV leads to the pieces in all four volumes. The \Go{list-1}{contents} give the page of each one in both languages. The words at the head of a page open the same piece in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words.\par
\noindent M\"obius's references to sections and to formulas with a number in brackets, such as (5) or (I), are links. Where a number stands more than once, the section that he names decided the place, or reading. Many references to formulas named by a letter, such as (A) or (b), and to steps and formulas numbered 1), 2) or I), II) have no link. The three books are numbered through by sections, and many references to one of them, such as ``Baryc.\ Calcul, \S.~198'', open it from the other volumes too.\par
\Subhead{The original text}
\noindent The text follows the \emph{Gesammelte Werke} (Leipzig: S.~Hirzel): volume~I (1885), edited by Richard Baltzer, II and III (1886), edited by Felix Klein, and IV (1887), edited by Wilhelm Scheibner, with the prefaces and all notes of the editors. Under each title stands where the piece was printed first, and for IV, no.~19 the fourth edition.\par
\noindent The text is an AI transcription of 2,606 printed pages. Two AI models read each page independently of each other. On 2,318 pages the two readings were the same, apart from different ways of writing the same print; the 923 differences on the other 288 were decided on the photographs. At the end five runs of Claude Opus 5.6 at effort high read 60~pages, drawn at random from these four volumes and from the three of Robert Fricke's \emph{Lehrbuch der Algebra}, sign by sign against the photographs; a program had put 120~errors into them. They found all of them, and no other wrong word or sign. \par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The misprints (\Go{I.misprints}{I}, \Go{II.misprints}{II}, \Go{III.misprints}{III}, \Go{IV.misprints}{IV}) are listed with their corrections, 598 in all, and besides them 17 uncertain places.
\par
\noindent The 479 figures were drawn anew from the photographs, in black for the original and in color for the English text. A program laid each drawing over its page and compared the lines; the few that it could not fit were compared by eye. Every letter in the drawings was compared with the print. In 113~places of the four volumes a letter was moved to where it stands in the print.\par
\noindent \emph{What was not checked.} Letters that look alike, such as \(a\) and \(\alpha\), can be mistaken for each other by both readers at once, and no special comparison of them was made. The misprints in the lists are those that came to light; nobody went through all proofs.\par
\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition. The model was asked to let the reader hear a quiet and patient teacher, who begins with the simplest case, explains each new word when he needs it, and never raises his voice. It had the glossary and the sentences in which the author explains his own words. The formulas were not given to the model to write: a program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph. In the text that these readers received, 372 words had been changed on purpose so that the sense was wrong; they found 371 of them. Titles of works stay in their own language, and so do quotations in a third language, with an English version at the foot of the page. The notes with a~Q are ours. The glossary (\Go{I.glossary}{I}, \Go{II.glossary}{II}, \Go{III.glossary}{III}, \Go{IV.glossary}{IV}) names works in English that use the terms.\par
\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 29 to 31~December 2026. Claude Opus 5.6 at effort low, in 63 runs, made the first reading, Claude Sonnet 5.6 at effort low, and for volume~I up to p.~196 OpenAI GPT-6.2 Sol in Codex at reasoning effort ultra, the second. Claude Opus 5.6 at effort medium decided the differences, in 15 runs. OpenAI GPT-6.2 Sol in Codex at reasoning effort max translated the text into English in 93~parts. OpenAI GPT-6.3 Astra in Codex at reasoning effort max assembled and checked the translation. Claude Opus 5.6 at effort medium, in 45 runs, read the English beside the original; besides the words changed on purpose these readers had 395 suggestions, of which 350 were taken in. OpenAI GPT-6.3 Astra in Codex at reasoning efforts ultra and max searched for earlier translations and drew the figures, and Claude Opus 5.6 at effort low compared their letters with the print. Claude Opus 5.6 at effort high looked up the sources for the notes and drafted the notes and the guide to the notation. Another run at effort high, which had not seen how they were made, compared every statement in them with the pages and with the sources they cite, and found all the errors that had been put in on purpose. Claude Opus 5.6 at effort max wrote the programs, compiled the glossary, edited the notes and the guide to the notation, looked through the results of the others and set the reader.\par\smallskip
\noindent The photographs come from the copy of the University of Toronto in the Internet Archive, \href{https://archive.org/details/gesammeltewerkeh01mbuoft}{gesammeltewerkeh01mbuoft}, \href{https://archive.org/details/gesammeltewerkeh02mbuoft}{gesammeltewerkeh02mbuoft}, \href{https://archive.org/details/gesammeltewerkeh03mbuoft}{gesammeltewerkeh03mbuoft}, \href{https://archive.org/details/gesammeltewerkeh04mbuoft}{gesammeltewerkeh04mbuoft}. The text was newly transcribed and typeset from them and the figures were drawn anew. No photographs are reproduced here. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/moebius-werke}{on GitHub}.\par\smallskip
\noindent The writings are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}